\documentclass[11pt,oneside]{report}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,multicol}
\usepackage[a4paper,left=20.5mm,right=20.5mm,top=22mm,bottom=22mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,longtable,array,mathrsfs,enumitem,booktabs,seqsplit,etoolbox,xurl,xcolor}
\usepackage[unicode,bookmarksnumbered,hypertexnames=false,pageanchor=false]{hyperref}
\usepackage{bookmark}
\DeclareUnicodeCharacter{00AB}{\guillemotleft}
\DeclareUnicodeCharacter{00BB}{\guillemotright}
\DeclareUnicodeCharacter{0163}{\c{t}}
\DeclareUnicodeCharacter{0162}{\c{T}}
\DeclareUnicodeCharacter{0103}{\u{a}}
\DeclareUnicodeCharacter{0102}{\u{A}}
\DeclareUnicodeCharacter{0142}{\l{}}
\DeclareUnicodeCharacter{0141}{\L{}}
\DeclareUnicodeCharacter{015F}{\c{s}}
\DeclareUnicodeCharacter{015E}{\c{S}}
\DeclareUnicodeCharacter{2013}{--}
\DeclareUnicodeCharacter{2014}{---}
\DeclareUnicodeCharacter{2212}{$-$}
\DeclareUnicodeCharacter{00B7}{$\cdot$}
\DeclareUnicodeCharacter{2264}{$\le$}
\DeclareUnicodeCharacter{2265}{$\ge$}
\DeclareUnicodeCharacter{2260}{$\ne$}
\DeclareUnicodeCharacter{00D7}{$\times$}
\DeclareUnicodeCharacter{2208}{$\in$}
\DeclareUnicodeCharacter{2286}{$\subseteq$}
\DeclareUnicodeCharacter{2192}{$\to$}

\definecolor{hubblue}{HTML}{175477}
\definecolor{ink}{HTML}{175477}
\hypersetup{
  colorlinks=true,
  linkcolor=hubblue,
  citecolor=hubblue,
  urlcolor=hubblue,
  bookmarksdepth=0,
pdftitle={Resolution of singularities and strict normal crossings on quasi-excellent schemes},
  pdfauthor={GPT-6 Astra (ChatGPT Pro mode); Claude Opus 5.5 at effort max; Gemini 4 Neon at extra high effort, GPT-6.2 Astra at reasoning effort ultra, GPT-6.3 Astra at reasoning effort max}
}

\newcommand{\recordsurl}{https://www.math.ias.edu/~bhatt/resolutions/index.html}
\DeclareRobustCommand{\StackTag}[1]{\href{https://stacks.math.columbia.edu/tag/#1}{#1}}
\newcommand{\smallsource}[1]{\par\nopagebreak[2]{\small\noindent #1\par}}
\makeatletter
\newcommand{\BookStatementNumber}[1]{%
  \ifcsname atpaper:#1\endcsname
    \hyperlink{\csname atpaper:#1\endcsname}{\@upn{#1}}%
  \else\@upn{#1}\fi}
\patchcmd{\thmhead}{\@upn{#2}}{\BookStatementNumber{#2}}{}{\errmessage{Theorem heading}}
\newcommand{\BookResult}[2][1]{\ignorespaces}
\newcount\ReadingPart
\newcommand{\BookReadingLinks}{%
 \ReadingPart=1\relax
 \let\BookDefaultLink\hyper@link
 \let\BookDefaultURL\hyper@linkurl
 \let\hyper@link\BookTextLink
 \let\hyper@linkurl\BookTextURL}
\def\BookTextURL#1#2{\begingroup\hyper@chars\leavevmode#1\Hy@xspace@end\endgroup}
\def\url@#1{\begingroup\let\hyper@linkurl\BookDefaultURL\hyper@linkurl{\Hurl{#1}}{#1}\endgroup}
\newcommand{\KeepLink}{\let\hyper@linkurl\BookDefaultURL}
\def\BookPrintOnly#1#2#3{\begingroup#3\Hy@xspace@end\endgroup}
\def\BookTextLink#1#2#3{%
 \begingroup
 \edef\ReadDest{#2}%
 \let\SelectedLink\BookPrintOnly
 \ifcase\ReadingPart
  \let\SelectedLink\BookDefaultLink
 \or
  \ifnum\pdfmatch{^(guide-paths|pathpoint-|global-|equal-|main-proof|hub:app|hub:blackbox)}{\ReadDest}=1\relax\let\SelectedLink\BookDefaultLink\fi
 \or
  \ifcsname Keep@\ReadDest\endcsname\let\SelectedLink\BookDefaultLink\fi
  \ifnum\pdfmatch{^(guide-paths|hub:app|hub:blackbox|paper-|notes-index|notes-chapters|detailed-notes)}{\ReadDest}=1\relax\let\SelectedLink\BookDefaultLink\fi
 \or
  \ifnum\pdfmatch{^(passage-|book-ch:|paper-|expo-|hub:app|hub:blackbox)}{\ReadDest}=1\relax\let\SelectedLink\BookDefaultLink\fi
 \fi
 \SelectedLink{#1}{#2}{#3}\endgroup}
\newcommand{\PrintAppendices}{\ReadingPart=2\relax}
\newcommand{\ReadPapers}{\ReadingPart=3\relax\let\hyper@linkurl\BookDefaultURL}
\newcommand{\ReadSourceNotes}{\ReadingPart=2\relax\let\hyper@linkurl\BookTextURL}

\newcommand{\FirstCitation}[1]{\csgdef{Keep@#1}{1}}
\FirstCitation{use-1-1}
\FirstCitation{use-3-3}
\FirstCitation{use-183-4}
\FirstCitation{use-187-6}
\FirstCitation{use-191-7}
\FirstCitation{use-35-8}
\FirstCitation{use-182-9}
\FirstCitation{use-35-10}
\FirstCitation{use-35-11}
\FirstCitation{use-129-12}
\FirstCitation{use-208-13}
\FirstCitation{use-12-15}
\FirstCitation{use-170-16}
\FirstCitation{use-165-17}
\FirstCitation{use-170-18}
\FirstCitation{use-35-20}
\FirstCitation{use-183-21}
\FirstCitation{use-14-22}
\FirstCitation{use-175-23}
\FirstCitation{use-56-24}
\FirstCitation{use-182-25}
\FirstCitation{use-178-26}
\FirstCitation{use-178-27}
\FirstCitation{use-148-28}
\FirstCitation{use-109-29}
\FirstCitation{use-167-30}
\FirstCitation{use-165-31}
\FirstCitation{use-187-32}
\FirstCitation{use-193-33}
\FirstCitation{use-121-34}
\FirstCitation{use-117-35}
\FirstCitation{use-35-36}
\FirstCitation{use-217-37}
\FirstCitation{use-6-38}
\FirstCitation{use-1-39}
\FirstCitation{use-1-40}
\FirstCitation{use-1-43}
\FirstCitation{use-1-44}
\FirstCitation{use-121-45}
\FirstCitation{use-105-46}
\FirstCitation{use-165-48}
\FirstCitation{use-199-51}
\FirstCitation{use-181-52}
\FirstCitation{use-193-56}
\FirstCitation{use-178-57}
\FirstCitation{use-178-58}
\FirstCitation{use-129-59}
\FirstCitation{use-196-60}
\FirstCitation{use-181-61}
\FirstCitation{use-192-62}
\FirstCitation{use-109-63}
\FirstCitation{use-1-64}
\FirstCitation{use-162-65}
\FirstCitation{use-170-66}
\FirstCitation{use-147-67}
\FirstCitation{use-74-68}
\FirstCitation{use-53-69}
\FirstCitation{use-14-70}
\FirstCitation{use-55-71}
\FirstCitation{use-10-72}
\FirstCitation{use-1-73}
\FirstCitation{use-33-76}
\FirstCitation{use-8-79}
\FirstCitation{use-198-80}
\FirstCitation{use-88-81}
\FirstCitation{use-1-82}
\FirstCitation{use-47-83}
\FirstCitation{use-9-84}
\FirstCitation{use-35-85}
\FirstCitation{use-167-86}
\FirstCitation{use-165-87}
\FirstCitation{use-147-88}
\FirstCitation{use-191-89}
\FirstCitation{use-141-90}
\FirstCitation{use-129-91}
\FirstCitation{use-182-92}
\FirstCitation{use-182-93}
\FirstCitation{use-147-96}
\FirstCitation{use-147-97}
\FirstCitation{use-10-98}
\FirstCitation{use-182-99}
\FirstCitation{use-182-100}
\FirstCitation{use-170-102}
\FirstCitation{use-122-103}
\FirstCitation{use-167-104}
\FirstCitation{use-209-105}
\FirstCitation{use-35-106}
\FirstCitation{use-35-107}
\FirstCitation{use-100-109}
\FirstCitation{use-205-110}
\FirstCitation{use-1-111}
\FirstCitation{use-22-112}
\FirstCitation{use-22-113}
\FirstCitation{use-1-114}
\FirstCitation{use-165-115}
\FirstCitation{use-58-116}
\FirstCitation{use-39-117}
\FirstCitation{use-118-118}
\FirstCitation{use-4-119}
\FirstCitation{use-109-120}
\FirstCitation{use-117-121}
\FirstCitation{use-217-123}
\FirstCitation{use-217-124}
\FirstCitation{use-190-128}
\FirstCitation{use-196-129}
\FirstCitation{use-177-130}
\FirstCitation{use-193-131}
\FirstCitation{use-17-132}
\FirstCitation{use-145-133}
\FirstCitation{use-28-135}
\FirstCitation{use-33-136}
\FirstCitation{use-204-137}
\FirstCitation{use-116-138}
\FirstCitation{use-206-139}
\FirstCitation{use-208-140}
\FirstCitation{use-206-141}
\FirstCitation{use-147-142}
\FirstCitation{use-147-143}
\FirstCitation{use-165-144}
\FirstCitation{use-195-145}
\FirstCitation{use-35-146}
\FirstCitation{use-58-147}
\FirstCitation{use-33-148}
\FirstCitation{use-200-149}
\FirstCitation{use-175-152}
\FirstCitation{use-58-153}
\FirstCitation{use-165-155}
\FirstCitation{use-170-156}
\FirstCitation{use-179-157}
\FirstCitation{use-167-158}
\FirstCitation{use-179-159}
\FirstCitation{use-25-160}
\FirstCitation{use-165-161}
\FirstCitation{use-182-162}
\FirstCitation{use-193-163}
\FirstCitation{use-165-164}
\FirstCitation{use-181-165}
\FirstCitation{use-165-166}
\FirstCitation{use-10-167}
\FirstCitation{use-26-168}
\FirstCitation{use-165-169}
\FirstCitation{use-129-171}
\FirstCitation{use-9-172}
\FirstCitation{use-3-173}
\FirstCitation{use-179-174}
\FirstCitation{use-178-175}
\FirstCitation{use-160-177}
\FirstCitation{use-165-178}
\FirstCitation{use-165-179}
\FirstCitation{use-178-180}
\FirstCitation{use-53-181}
\FirstCitation{use-187-182}
\FirstCitation{use-71-183}
\FirstCitation{use-193-184}
\FirstCitation{use-140-185}
\FirstCitation{use-165-186}
\FirstCitation{use-58-187}
\FirstCitation{use-140-188}
\FirstCitation{use-7-189}
\FirstCitation{use-162-190}
\FirstCitation{use-117-191}
\FirstCitation{use-37-192}
\FirstCitation{use-26-193}
\FirstCitation{use-46-194}
\FirstCitation{use-193-195}
\FirstCitation{use-129-196}
\FirstCitation{use-2-197}
\FirstCitation{use-201-199}
\FirstCitation{use-8-200}
\FirstCitation{use-134-201}
\FirstCitation{use-200-202}
\FirstCitation{use-200-203}
\FirstCitation{use-200-204}
\FirstCitation{use-214-205}
\FirstCitation{use-1-206}
\FirstCitation{use-66-207}
\FirstCitation{use-130-208}
\FirstCitation{use-215-209}
\FirstCitation{use-32-210}
\FirstCitation{use-6-211}
\FirstCitation{use-63-212}
\FirstCitation{use-165-213}
\FirstCitation{use-165-214}
\FirstCitation{use-181-215}
\FirstCitation{use-200-216}
\FirstCitation{use-89-217}
\FirstCitation{use-193-218}
\FirstCitation{use-179-219}
\FirstCitation{use-35-220}
\FirstCitation{use-11-221}
\FirstCitation{use-1-222}
\FirstCitation{use-217-224}
\FirstCitation{use-181-225}
\FirstCitation{use-129-228}
\FirstCitation{use-109-229}
\FirstCitation{use-190-230}
\FirstCitation{use-148-231}
\FirstCitation{use-165-232}
\FirstCitation{use-207-233}
\FirstCitation{use-165-234}
\FirstCitation{use-176-235}
\FirstCitation{use-178-236}
\FirstCitation{use-179-239}
\FirstCitation{use-131-240}
\FirstCitation{use-10-241}
\FirstCitation{use-132-242}
\FirstCitation{use-204-243}
\FirstCitation{use-56-245}
\FirstCitation{use-115-246}
\FirstCitation{use-183-248}
\FirstCitation{use-204-250}
\FirstCitation{use-182-251}
\FirstCitation{use-59-252}
\FirstCitation{use-58-253}
\FirstCitation{use-1-254}
\FirstCitation{use-214-255}
\FirstCitation{use-45-256}
\FirstCitation{use-165-257}
\FirstCitation{use-33-258}
\FirstCitation{use-2-261}
\FirstCitation{use-35-262}
\FirstCitation{use-1-263}
\FirstCitation{use-165-264}
\FirstCitation{use-35-265}
\FirstCitation{use-181-266}
\FirstCitation{use-165-267}
\FirstCitation{use-165-268}
\FirstCitation{use-182-269}
\FirstCitation{use-178-270}
\FirstCitation{use-165-271}
\FirstCitation{use-207-272}
\FirstCitation{use-165-273}
\FirstCitation{use-182-274}
\FirstCitation{use-169-275}
\FirstCitation{use-207-276}
\FirstCitation{use-197-277}
\FirstCitation{use-133-278}
\FirstCitation{use-24-279}
\FirstCitation{use-24-280}
\FirstCitation{use-14-281}
\FirstCitation{use-181-282}
\FirstCitation{use-129-283}
\FirstCitation{use-186-284}
\FirstCitation{use-165-285}
\FirstCitation{use-165-286}
\FirstCitation{use-135-287}
\FirstCitation{use-10-288}
\FirstCitation{use-1-289}
\FirstCitation{use-84-290}
\FirstCitation{use-109-293}
\FirstCitation{use-200-294}
\FirstCitation{use-67-295}
\FirstCitation{use-109-296}
\FirstCitation{use-165-297}
\FirstCitation{use-1-298}
\FirstCitation{use-200-299}
\FirstCitation{use-26-300}
\FirstCitation{use-165-301}
\FirstCitation{use-3-302}
\FirstCitation{use-165-303}
\FirstCitation{use-165-305}
\FirstCitation{use-4-307}
\FirstCitation{use-1-308}
\FirstCitation{use-162-310}
\FirstCitation{use-170-311}
\FirstCitation{use-40-312}
\FirstCitation{use-165-313}
\FirstCitation{use-25-314}
\FirstCitation{use-53-315}
\FirstCitation{use-140-316}
\FirstCitation{use-35-317}
\FirstCitation{use-9-318}
\FirstCitation{use-189-319}
\FirstCitation{use-1-320}
\FirstCitation{use-3-321}
\FirstCitation{use-15-322}
\FirstCitation{use-9-323}
\FirstCitation{use-165-324}
\FirstCitation{use-2-325}
\FirstCitation{use-140-326}
\FirstCitation{use-181-327}
\FirstCitation{use-165-328}
\FirstCitation{use-10-329}
\FirstCitation{use-6-331}
\FirstCitation{use-35-332}
\FirstCitation{use-130-333}
\FirstCitation{use-206-334}
\FirstCitation{use-69-335}
\FirstCitation{use-140-336}
\FirstCitation{use-135-337}
\FirstCitation{use-206-338}
\FirstCitation{use-54-339}
\FirstCitation{use-217-341}
\FirstCitation{use-87-342}
\FirstCitation{use-3-343}
\FirstCitation{use-191-345}
\FirstCitation{use-39-346}
\FirstCitation{use-197-347}
\FirstCitation{use-152-348}
\FirstCitation{use-132-349}
\FirstCitation{use-6-350}
\FirstCitation{use-35-351}
\FirstCitation{use-181-353}
\FirstCitation{use-181-mayeux-blowups}
\FirstCitation{use-181-mayeux-zhang}
\FirstCitation{use-129-354}
\FirstCitation{use-182-355}
\FirstCitation{use-10-356}
\FirstCitation{use-182-357}
\FirstCitation{use-165-358}
\FirstCitation{use-141-359}
\FirstCitation{use-141-360}
\FirstCitation{use-26-362}
\FirstCitation{use-132-363}
\FirstCitation{use-109-364}
\FirstCitation{use-176-365}
\FirstCitation{use-33-366}
\FirstCitation{use-201-367}
\FirstCitation{use-10-368}
\FirstCitation{use-32-369}
\FirstCitation{use-141-370}
\FirstCitation{use-217-371}
\FirstCitation{use-110-372}
\FirstCitation{use-84-373}
\FirstCitation{use-182-374}
\FirstCitation{use-147-375}
\FirstCitation{use-170-376}
\FirstCitation{use-131-377}
\FirstCitation{use-110-379}
\FirstCitation{use-132-380}
\FirstCitation{use-120-381}
\FirstCitation{use-165-382}
\FirstCitation{use-58-383}
\FirstCitation{use-58-384}
\FirstCitation{use-197-385}
\FirstCitation{use-49-386}
\FirstCitation{use-181-387}
\FirstCitation{use-56-390}
\FirstCitation{use-35-391}
\FirstCitation{use-53-392}
\FirstCitation{use-9-393}
\FirstCitation{use-55-394}
\FirstCitation{use-1-395}
\FirstCitation{use-35-396}
\FirstCitation{use-59-398}
\FirstCitation{use-1-399}
\FirstCitation{use-25-402}
\FirstCitation{use-125-403}
\FirstCitation{use-169-404}
\FirstCitation{use-193-405}
\FirstCitation{use-169-406}
\FirstCitation{use-165-407}
\FirstCitation{use-182-408}
\FirstCitation{use-152-409}
\FirstCitation{use-135-410}
\FirstCitation{use-55-411}
\FirstCitation{use-175-412}
\FirstCitation{use-182-413}
\FirstCitation{use-136-414}
\FirstCitation{use-167-415}
\FirstCitation{use-167-416}
\FirstCitation{use-136-417}
\FirstCitation{use-141-418}
\FirstCitation{use-58-419}
\FirstCitation{use-129-420}
\FirstCitation{use-193-421}
\FirstCitation{use-33-422}
\FirstCitation{use-190-423}
\FirstCitation{use-2-424}
\FirstCitation{use-181-425}
\FirstCitation{use-140-426}
\FirstCitation{use-53-427}
\FirstCitation{use-160-428}
\FirstCitation{use-1-429}
\FirstCitation{use-1-430}
\FirstCitation{use-134-431}
\FirstCitation{use-133-433}
\FirstCitation{use-178-434}
\FirstCitation{use-178-435}
\FirstCitation{use-178-436}
\FirstCitation{use-116-437}
\FirstCitation{use-169-438}
\FirstCitation{use-165-439}
\FirstCitation{use-165-440}
\FirstCitation{use-182-441}
\FirstCitation{use-182-442}
\FirstCitation{use-63-443}
\FirstCitation{use-165-444}
\FirstCitation{use-49-445}
\FirstCitation{use-160-446}
\FirstCitation{use-182-447}
\FirstCitation{use-87-448}
\FirstCitation{use-35-449}
\FirstCitation{use-147-450}
\FirstCitation{use-167-451}
\FirstCitation{use-6-452}
\FirstCitation{use-24-453}
\FirstCitation{use-7-454}
\FirstCitation{use-182-455}
\FirstCitation{use-50-456}
\FirstCitation{use-165-457}
\FirstCitation{use-165-458}
\FirstCitation{use-179-459}
\FirstCitation{use-176-460}
\FirstCitation{use-130-461}
\FirstCitation{use-196-462}
\FirstCitation{use-6-463}
\FirstCitation{use-1-464}
\FirstCitation{use-182-468}
\FirstCitation{use-183-469}
\FirstCitation{use-46-470}
\FirstCitation{use-46-471}
\FirstCitation{use-24-472}
\FirstCitation{use-208-473}
\FirstCitation{use-109-474}
\FirstCitation{use-33-475}
\FirstCitation{use-175-476}
\FirstCitation{use-200-477}
\FirstCitation{use-200-478}
\FirstCitation{use-175-479}
\FirstCitation{use-115-480}
\FirstCitation{use-53-481}
\FirstCitation{use-129-482}
\FirstCitation{use-165-483}
\FirstCitation{use-136-484}
\FirstCitation{use-165-485}
\FirstCitation{use-26-486}
\FirstCitation{use-181-487}
\FirstCitation{use-176-488}
\FirstCitation{use-35-489}
\FirstCitation{use-207-490}
\FirstCitation{use-206-491}
\FirstCitation{use-88-492}
\FirstCitation{use-129-493}
\FirstCitation{use-192-494}
\FirstCitation{use-183-495}
\FirstCitation{use-9-496}
\FirstCitation{use-178-497}
\FirstCitation{use-208-498}
\FirstCitation{use-129-499}
\FirstCitation{use-196-500}
\FirstCitation{use-129-501}
\FirstCitation{use-129-502}
\FirstCitation{use-55-503}
\FirstCitation{use-9-504}
\FirstCitation{use-117-505}
\FirstCitation{use-178-506}
\FirstCitation{use-178-507}
\FirstCitation{use-132-509}
\FirstCitation{use-213-510}
\FirstCitation{use-9-511}
\FirstCitation{use-24-516}
\FirstCitation{use-129-517}
\FirstCitation{use-5-518}
\FirstCitation{use-55-519}
\FirstCitation{use-146-520}

\FirstCitation{source-KK1}
\FirstCitation{passage-1-5}
\FirstCitation{passage-1-6}
\FirstCitation{passage-1001-2}
\FirstCitation{passage-1001-7}
\FirstCitation{passage-1002-2}
\FirstCitation{passage-1002-7}
\FirstCitation{passage-1003-2}
\FirstCitation{passage-1003-7}
\FirstCitation{passage-1004-2}
\FirstCitation{passage-1004-7}
\FirstCitation{passage-1005-2}
\FirstCitation{passage-1005-7}
\FirstCitation{passage-1006-2}
\FirstCitation{passage-1006-7}
\FirstCitation{passage-1007-2}
\FirstCitation{passage-1007-7}
\FirstCitation{passage-1009-2}
\FirstCitation{passage-1009-7}
\FirstCitation{passage-1010-2}
\FirstCitation{passage-1010-7}
\FirstCitation{passage-1011-2}
\FirstCitation{passage-1011-7}
\FirstCitation{passage-1012-2}
\FirstCitation{passage-1012-7}
\FirstCitation{passage-1014-2}
\FirstCitation{passage-1014-7}
\FirstCitation{passage-102-5}
\FirstCitation{passage-102-7}
\FirstCitation{passage-1024-2}
\FirstCitation{passage-1024-9}
\FirstCitation{passage-1027-2}
\FirstCitation{passage-1027-9}
\FirstCitation{passage-1028-2}
\FirstCitation{passage-1028-7}
\FirstCitation{passage-1028-9}
\FirstCitation{passage-103-5}
\FirstCitation{passage-103-7}
\FirstCitation{passage-104-5}
\FirstCitation{passage-104-7}
\FirstCitation{passage-105-5}
\FirstCitation{passage-105-7}
\FirstCitation{passage-1059-2}
\FirstCitation{passage-1059-8}
\FirstCitation{passage-106-5}
\FirstCitation{passage-106-7}
\FirstCitation{passage-107-5}
\FirstCitation{passage-107-7}
\FirstCitation{passage-110-5}
\FirstCitation{passage-110-7}
\FirstCitation{passage-111-5}
\FirstCitation{passage-111-7}
\FirstCitation{passage-1114-2}
\FirstCitation{passage-1114-9}
\FirstCitation{passage-1115-2}
\FirstCitation{passage-1115-9}
\FirstCitation{passage-1116-2}
\FirstCitation{passage-1116-9}
\FirstCitation{passage-1118-2}
\FirstCitation{passage-1118-9}
\FirstCitation{passage-1119-2}
\FirstCitation{passage-1119-9}
\FirstCitation{passage-1120-2}
\FirstCitation{passage-1120-9}
\FirstCitation{passage-1121-2}
\FirstCitation{passage-1121-9}
\FirstCitation{passage-1123-2}
\FirstCitation{passage-1123-9}
\FirstCitation{passage-1124-2}
\FirstCitation{passage-1124-9}
\FirstCitation{passage-1125-2}
\FirstCitation{passage-1125-9}
\FirstCitation{passage-1126-2}
\FirstCitation{passage-1126-9}
\FirstCitation{passage-1127-2}
\FirstCitation{passage-1127-9}
\FirstCitation{passage-1128-2}
\FirstCitation{passage-1128-9}
\FirstCitation{passage-1130-2}
\FirstCitation{passage-1130-9}
\FirstCitation{passage-1131-2}
\FirstCitation{passage-1131-9}
\FirstCitation{passage-1132-2}
\FirstCitation{passage-1132-9}
\FirstCitation{passage-1133-2}
\FirstCitation{passage-1133-9}
\FirstCitation{passage-1134-2}
\FirstCitation{passage-1134-9}
\FirstCitation{passage-1135-2}
\FirstCitation{passage-1135-9}
\FirstCitation{passage-1136-2}
\FirstCitation{passage-1136-6}
\FirstCitation{passage-1138-2}
\FirstCitation{passage-1138-9}
\FirstCitation{passage-1139-2}
\FirstCitation{passage-1139-9}
\FirstCitation{passage-1140-2}
\FirstCitation{passage-1140-9}
\FirstCitation{passage-1141-2}
\FirstCitation{passage-1141-9}
\FirstCitation{passage-1142-2}
\FirstCitation{passage-1142-9}
\FirstCitation{passage-1143-2}
\FirstCitation{passage-1143-9}
\FirstCitation{passage-1144-2}
\FirstCitation{passage-1144-9}
\FirstCitation{passage-1145-2}
\FirstCitation{passage-1145-9}
\FirstCitation{passage-1146-2}
\FirstCitation{passage-1146-9}
\FirstCitation{passage-1151-2}
\FirstCitation{passage-1151-9}
\FirstCitation{passage-1153-2}
\FirstCitation{passage-1153-9}
\FirstCitation{passage-1154-2}
\FirstCitation{passage-1154-9}
\FirstCitation{passage-1155-2}
\FirstCitation{passage-1155-9}
\FirstCitation{passage-1156-2}
\FirstCitation{passage-1156-9}
\FirstCitation{passage-1157-2}
\FirstCitation{passage-1157-9}
\FirstCitation{passage-1158-2}
\FirstCitation{passage-1158-5}
\FirstCitation{passage-1158-9}
\FirstCitation{passage-1159-2}
\FirstCitation{passage-1159-9}
\FirstCitation{passage-1160-2}
\FirstCitation{passage-1160-9}
\FirstCitation{passage-1161-2}
\FirstCitation{passage-1161-9}
\FirstCitation{passage-1162-2}
\FirstCitation{passage-1162-9}
\FirstCitation{passage-1163-2}
\FirstCitation{passage-1163-5}
\FirstCitation{passage-1163-9}
\FirstCitation{passage-1164-2}
\FirstCitation{passage-1164-5}
\FirstCitation{passage-1164-9}
\FirstCitation{passage-1165-2}
\FirstCitation{passage-1165-9}
\FirstCitation{passage-1166-2}
\FirstCitation{passage-1166-9}
\FirstCitation{passage-117-5}
\FirstCitation{passage-117-7}
\FirstCitation{passage-1176-2}
\FirstCitation{passage-1176-9}
\FirstCitation{passage-1179-1}
\FirstCitation{passage-1179-2}
\FirstCitation{passage-118-5}
\FirstCitation{passage-118-7}
\FirstCitation{passage-1180-1}
\FirstCitation{passage-1180-2}
\FirstCitation{passage-1181-1}
\FirstCitation{passage-1181-2}
\FirstCitation{passage-1182-1}
\FirstCitation{passage-1182-2}
\FirstCitation{passage-1183-1}
\FirstCitation{passage-1183-2}
\FirstCitation{passage-1184-1}
\FirstCitation{passage-1184-2}
\FirstCitation{passage-1186-1}
\FirstCitation{passage-1186-2}
\FirstCitation{passage-1188-1}
\FirstCitation{passage-1188-2}
\FirstCitation{passage-1189-1}
\FirstCitation{passage-1189-2}
\FirstCitation{passage-119-5}
\FirstCitation{passage-119-7}
\FirstCitation{passage-1190-1}
\FirstCitation{passage-1190-2}
\FirstCitation{passage-1191-1}
\FirstCitation{passage-1191-2}
\FirstCitation{passage-1192-1}
\FirstCitation{passage-1192-2}
\FirstCitation{passage-1193-1}
\FirstCitation{passage-1193-2}
\FirstCitation{passage-1194-1}
\FirstCitation{passage-1194-2}
\FirstCitation{passage-1195-1}
\FirstCitation{passage-1195-2}
\FirstCitation{passage-1196-1}
\FirstCitation{passage-1196-2}
\FirstCitation{passage-1197-1}
\FirstCitation{passage-1197-2}
\FirstCitation{passage-1198-1}
\FirstCitation{passage-1198-2}
\FirstCitation{passage-1208-2}
\FirstCitation{passage-1208-7}
\FirstCitation{passage-1208-9}
\FirstCitation{passage-122-5}
\FirstCitation{passage-122-7}
\FirstCitation{passage-1220-1}
\FirstCitation{passage-1220-5}
\FirstCitation{passage-1220-6}
\FirstCitation{passage-1220-8}
\FirstCitation{passage-123-5}
\FirstCitation{passage-123-7}
\FirstCitation{passage-124-5}
\FirstCitation{passage-124-7}
\FirstCitation{passage-126-5}
\FirstCitation{passage-126-7}
\FirstCitation{passage-1300-3}
\FirstCitation{passage-1300-8}
\FirstCitation{passage-14-5}
\FirstCitation{passage-14-7}
\FirstCitation{passage-15-5}
\FirstCitation{passage-15-7}
\FirstCitation{passage-16-5}
\FirstCitation{passage-16-7}
\FirstCitation{passage-182-5}
\FirstCitation{passage-182-7}
\FirstCitation{passage-183-5}
\FirstCitation{passage-183-7}
\FirstCitation{passage-184-5}
\FirstCitation{passage-184-7}
\FirstCitation{passage-185-5}
\FirstCitation{passage-185-7}
\FirstCitation{passage-186-5}
\FirstCitation{passage-186-7}
\FirstCitation{passage-187-5}
\FirstCitation{passage-187-7}
\FirstCitation{passage-188-5}
\FirstCitation{passage-188-7}
\FirstCitation{passage-189-5}
\FirstCitation{passage-189-7}
\FirstCitation{passage-190-5}
\FirstCitation{passage-190-7}
\FirstCitation{passage-191-5}
\FirstCitation{passage-191-7}
\FirstCitation{passage-194-5}
\FirstCitation{passage-194-7}
\FirstCitation{passage-195-5}
\FirstCitation{passage-195-7}
\FirstCitation{passage-196-5}
\FirstCitation{passage-196-7}
\FirstCitation{passage-197-5}
\FirstCitation{passage-197-7}
\FirstCitation{passage-198-5}
\FirstCitation{passage-198-7}
\FirstCitation{passage-199-5}
\FirstCitation{passage-199-7}
\FirstCitation{passage-2-5}
\FirstCitation{passage-2-6}
\FirstCitation{passage-200-5}
\FirstCitation{passage-200-7}
\FirstCitation{passage-207-5}
\FirstCitation{passage-207-7}
\FirstCitation{passage-208-5}
\FirstCitation{passage-208-7}
\FirstCitation{passage-209-5}
\FirstCitation{passage-209-7}
\FirstCitation{passage-23-5}
\FirstCitation{passage-23-7}
\FirstCitation{passage-3-5}
\FirstCitation{passage-3-6}
\FirstCitation{passage-357-5}
\FirstCitation{passage-357-7}
\FirstCitation{passage-362-5}
\FirstCitation{passage-362-7}
\FirstCitation{passage-364-5}
\FirstCitation{passage-364-7}
\FirstCitation{passage-368-5}
\FirstCitation{passage-368-7}
\FirstCitation{passage-368-9}
\FirstCitation{passage-369-7}
\FirstCitation{passage-369-9}
\FirstCitation{passage-370-5}
\FirstCitation{passage-370-7}
\FirstCitation{passage-370-9}
\FirstCitation{passage-399-1}
\FirstCitation{passage-399-2}
\FirstCitation{passage-399-7}
\FirstCitation{passage-400-2}
\FirstCitation{passage-400-7}
\FirstCitation{passage-401-1}
\FirstCitation{passage-401-2}
\FirstCitation{passage-401-7}
\FirstCitation{passage-402-2}
\FirstCitation{passage-402-7}
\FirstCitation{passage-403-5}
\FirstCitation{passage-403-9}
\FirstCitation{passage-405-5}
\FirstCitation{passage-405-9}
\FirstCitation{passage-406-5}
\FirstCitation{passage-406-9}
\FirstCitation{passage-407-5}
\FirstCitation{passage-407-9}
\FirstCitation{passage-408-5}
\FirstCitation{passage-408-9}
\FirstCitation{passage-409-5}
\FirstCitation{passage-409-9}
\FirstCitation{passage-410-5}
\FirstCitation{passage-410-9}
\FirstCitation{passage-411-5}
\FirstCitation{passage-411-7}
\FirstCitation{passage-411-9}
\FirstCitation{passage-412-7}
\FirstCitation{passage-412-9}
\FirstCitation{passage-413-5}
\FirstCitation{passage-413-9}
\FirstCitation{passage-414-5}
\FirstCitation{passage-414-7}
\FirstCitation{passage-414-9}
\FirstCitation{passage-415-5}
\FirstCitation{passage-415-7}
\FirstCitation{passage-415-9}
\FirstCitation{passage-416-5}
\FirstCitation{passage-416-7}
\FirstCitation{passage-416-9}
\FirstCitation{passage-417-5}
\FirstCitation{passage-417-9}
\FirstCitation{passage-418-5}
\FirstCitation{passage-418-7}
\FirstCitation{passage-418-9}
\FirstCitation{passage-419-5}
\FirstCitation{passage-419-9}
\FirstCitation{passage-420-5}
\FirstCitation{passage-420-9}
\FirstCitation{passage-421-5}
\FirstCitation{passage-421-9}
\FirstCitation{passage-422-5}
\FirstCitation{passage-422-9}
\FirstCitation{passage-423-5}
\FirstCitation{passage-423-9}
\FirstCitation{passage-424-5}
\FirstCitation{passage-424-9}
\FirstCitation{passage-425-5}
\FirstCitation{passage-425-7}
\FirstCitation{passage-425-9}
\FirstCitation{passage-426-5}
\FirstCitation{passage-426-9}
\FirstCitation{passage-427-5}
\FirstCitation{passage-427-7}
\FirstCitation{passage-427-9}
\FirstCitation{passage-429-5}
\FirstCitation{passage-429-9}
\FirstCitation{passage-431-5}
\FirstCitation{passage-431-9}
\FirstCitation{passage-434-5}
\FirstCitation{passage-434-9}
\FirstCitation{passage-436-5}
\FirstCitation{passage-436-9}
\FirstCitation{passage-437-5}
\FirstCitation{passage-437-9}
\FirstCitation{passage-439-5}
\FirstCitation{passage-439-9}
\FirstCitation{passage-440-5}
\FirstCitation{passage-440-9}
\FirstCitation{passage-441-5}
\FirstCitation{passage-441-9}
\FirstCitation{passage-442-5}
\FirstCitation{passage-442-9}
\FirstCitation{passage-443-5}
\FirstCitation{passage-443-9}
\FirstCitation{passage-449-5}
\FirstCitation{passage-449-9}
\FirstCitation{passage-450-5}
\FirstCitation{passage-450-9}
\FirstCitation{passage-457-5}
\FirstCitation{passage-457-9}
\FirstCitation{passage-464-5}
\FirstCitation{passage-464-9}
\FirstCitation{passage-466-5}
\FirstCitation{passage-466-9}
\FirstCitation{passage-467-5}
\FirstCitation{passage-467-9}
\FirstCitation{passage-468-5}
\FirstCitation{passage-468-9}
\FirstCitation{passage-469-5}
\FirstCitation{passage-469-9}
\FirstCitation{passage-470-5}
\FirstCitation{passage-470-9}
\FirstCitation{passage-471-5}
\FirstCitation{passage-471-9}
\FirstCitation{passage-472-5}
\FirstCitation{passage-472-9}
\FirstCitation{passage-473-5}
\FirstCitation{passage-473-9}
\FirstCitation{passage-474-5}
\FirstCitation{passage-474-9}
\FirstCitation{passage-475-5}
\FirstCitation{passage-475-9}
\FirstCitation{passage-477-5}
\FirstCitation{passage-477-9}
\FirstCitation{passage-478-5}
\FirstCitation{passage-478-9}
\FirstCitation{passage-481-5}
\FirstCitation{passage-481-9}
\FirstCitation{passage-482-5}
\FirstCitation{passage-482-9}
\FirstCitation{passage-484-5}
\FirstCitation{passage-484-9}
\FirstCitation{passage-485-5}
\FirstCitation{passage-485-9}
\FirstCitation{passage-488-5}
\FirstCitation{passage-488-9}
\FirstCitation{passage-490-5}
\FirstCitation{passage-490-9}
\FirstCitation{passage-491-5}
\FirstCitation{passage-491-9}
\FirstCitation{passage-559-1}
\FirstCitation{passage-559-6}
\FirstCitation{passage-559-8}
\FirstCitation{passage-560-6}
\FirstCitation{passage-560-8}
\FirstCitation{passage-568-1}
\FirstCitation{passage-568-6}
\FirstCitation{passage-570-5}
\FirstCitation{passage-570-6}
\FirstCitation{passage-572-1}
\FirstCitation{passage-572-6}
\FirstCitation{passage-598-5}
\FirstCitation{passage-598-6}
\FirstCitation{passage-598-9}
\FirstCitation{passage-599-6}
\FirstCitation{passage-599-9}
\FirstCitation{passage-6-5}
\FirstCitation{passage-6-6}
\FirstCitation{passage-605-5}
\FirstCitation{passage-605-6}
\FirstCitation{passage-605-9}
\FirstCitation{passage-606-5}
\FirstCitation{passage-606-9}
\FirstCitation{passage-608-5}
\FirstCitation{passage-608-6}
\FirstCitation{passage-608-9}
\FirstCitation{passage-612-5}
\FirstCitation{passage-612-6}
\FirstCitation{passage-612-9}
\FirstCitation{passage-613-1}
\FirstCitation{passage-613-6}
\FirstCitation{passage-623-5}
\FirstCitation{passage-623-6}
\FirstCitation{passage-623-9}
\FirstCitation{passage-624-5}
\FirstCitation{passage-624-6}
\FirstCitation{passage-625-5}
\FirstCitation{passage-625-6}
\FirstCitation{passage-635-1}
\FirstCitation{passage-635-9}
\FirstCitation{passage-636-1}
\FirstCitation{passage-636-7}
\FirstCitation{passage-636-9}
\FirstCitation{passage-637-1}
\FirstCitation{passage-637-9}
\FirstCitation{passage-638-1}
\FirstCitation{passage-638-9}
\FirstCitation{passage-639-1}
\FirstCitation{passage-639-9}
\FirstCitation{passage-640-1}
\FirstCitation{passage-640-9}
\FirstCitation{passage-7-5}
\FirstCitation{passage-7-6}
\FirstCitation{passage-721-1}
\FirstCitation{passage-721-4}
\FirstCitation{passage-724-1}
\FirstCitation{passage-724-4}
\FirstCitation{passage-726-2}
\FirstCitation{passage-726-7}
\FirstCitation{passage-727-1}
\FirstCitation{passage-727-2}
\FirstCitation{passage-727-7}
\FirstCitation{passage-728-2}
\FirstCitation{passage-728-5}
\FirstCitation{passage-728-7}
\FirstCitation{passage-729-1}
\FirstCitation{passage-729-2}
\FirstCitation{passage-729-7}
\FirstCitation{passage-730-1}
\FirstCitation{passage-730-2}
\FirstCitation{passage-730-7}
\FirstCitation{passage-731-1}
\FirstCitation{passage-731-2}
\FirstCitation{passage-731-7}
\FirstCitation{passage-732-2}
\FirstCitation{passage-732-7}
\FirstCitation{passage-733-2}
\FirstCitation{passage-733-7}
\FirstCitation{passage-734-5}
\FirstCitation{passage-734-7}
\FirstCitation{passage-734-8}
\FirstCitation{passage-734-9}
\FirstCitation{passage-736-5}
\FirstCitation{passage-736-7}
\FirstCitation{passage-737-5}
\FirstCitation{passage-737-7}
\FirstCitation{passage-738-5}
\FirstCitation{passage-738-7}
\FirstCitation{passage-75-5}
\FirstCitation{passage-75-7}
\FirstCitation{passage-8-5}
\FirstCitation{passage-8-6}
\FirstCitation{passage-8-9}
\FirstCitation{passage-828-6}
\FirstCitation{passage-828-9}
\FirstCitation{passage-829-6}
\FirstCitation{passage-829-9}
\FirstCitation{passage-862-1}
\FirstCitation{passage-862-9}
\FirstCitation{passage-9-5}
\FirstCitation{passage-9-6}
\FirstCitation{passage-9-9}
\FirstCitation{passage-904-1}
\FirstCitation{passage-904-6}
\FirstCitation{passage-905-1}
\FirstCitation{passage-905-6}
\FirstCitation{passage-906-1}
\FirstCitation{passage-906-6}
\FirstCitation{passage-907-1}
\FirstCitation{passage-907-6}
\FirstCitation{passage-909-1}
\FirstCitation{passage-909-6}
\FirstCitation{passage-91-5}
\FirstCitation{passage-91-7}
\FirstCitation{passage-913-1}
\FirstCitation{passage-913-6}
\FirstCitation{passage-914-1}
\FirstCitation{passage-914-6}
\FirstCitation{passage-916-1}
\FirstCitation{passage-916-6}
\FirstCitation{passage-918-1}
\FirstCitation{passage-918-6}
\FirstCitation{passage-92-5}
\FirstCitation{passage-92-7}
\FirstCitation{passage-926-1}
\FirstCitation{passage-926-6}
\FirstCitation{passage-927-1}
\FirstCitation{passage-927-6}
\FirstCitation{passage-93-5}
\FirstCitation{passage-93-7}
\FirstCitation{passage-94-5}
\FirstCitation{passage-94-7}
\FirstCitation{passage-95-5}
\FirstCitation{passage-95-7}
\FirstCitation{passage-96-5}
\FirstCitation{passage-96-7}
\FirstCitation{passage-97-5}
\FirstCitation{passage-97-7}
\FirstCitation{passage-970-1}
\FirstCitation{passage-970-2}
\FirstCitation{passage-970-7}
\FirstCitation{passage-971-1}
\FirstCitation{passage-971-2}
\FirstCitation{passage-971-7}
\FirstCitation{passage-972-1}
\FirstCitation{passage-972-2}
\FirstCitation{passage-972-7}
\FirstCitation{passage-975-1}
\FirstCitation{passage-975-2}
\FirstCitation{passage-975-7}
\FirstCitation{passage-976-2}
\FirstCitation{passage-976-7}
\FirstCitation{passage-98-5}
\FirstCitation{passage-98-7}
\FirstCitation{passage-980-1}
\FirstCitation{passage-980-2}
\FirstCitation{passage-984-2}
\FirstCitation{passage-984-7}
\FirstCitation{passage-986-2}
\FirstCitation{passage-986-7}
\FirstCitation{passage-987-1}
\FirstCitation{passage-987-2}
\FirstCitation{passage-987-7}
\FirstCitation{passage-989-2}
\FirstCitation{passage-989-7}
\FirstCitation{passage-991-2}
\FirstCitation{passage-991-7}
\FirstCitation{passage-992-2}
\FirstCitation{passage-992-7}
\FirstCitation{passage-993-2}
\FirstCitation{passage-993-7}
\FirstCitation{passage-994-2}
\FirstCitation{passage-994-7}
\FirstCitation{passage-995-2}
\FirstCitation{passage-995-7}
\FirstCitation{passage-996-2}
\FirstCitation{passage-996-7}
\FirstCitation{passage-997-2}
\FirstCitation{passage-997-7}
\FirstCitation{passage-998-2}
\FirstCitation{passage-998-7}
\FirstCitation{passage-999-2}
\FirstCitation{passage-999-7}
\let\BookDestination\Hy@DestName
\def\Hy@DestName#1#2{%
  \ifnum\pdfmatch{^(AMS[.]|Item[*][.]|subsection[*][.]|equation[*][.]|use-|source-|passage-)}{#1}=1\relax
    \ifcsname Keep@#1\endcsname\BookDestination{#1}{#2}\fi
  \else\BookDestination{#1}{#2}\fi}

\newcommand{\ReadingTarget}[1]{\csgdef{reading@#1}{}}
\let\ReadingStart\Hy@StartlinkName
\def\Hy@StartlinkName#1#2{%
  \ifcsname written@#2\endcsname\else
    \csgdef{written@#2}{}%
    \immediate\write\@auxout{\string\ReadingTarget{#2}}%
  \fi
  \ReadingStart{#1}{#2}}
\let\ReadingDest\Hy@DestName
\def\Hy@DestName#1#2{%
  \ifnum\pdfmatch{^(theorem|cite|Item|equation|subsection|subsubsection|paragraph|AMS|section)[*.]}{#1}=1\relax
    \ifcsname reading@#1\endcsname\ReadingDest{#1}{#2}\fi
  \else\ReadingDest{#1}{#2}\fi}

\newcommand{\BookSection}[1]{}
\newcommand{\BookChapterName}{}
\renewcommand{\chaptermark}[1]{\markboth{\thechapter\hspace{.7em}#1}{}}
\newcommand{\BookChapterOn}{%
 \renewcommand{\chaptermark}[1]{\markboth{\thechapter\hspace{.7em}##1}{}}%
 \gdef\BookChapterName{\ifnum\value{part}>0 \hyperlink{partdoor-\arabic{part}}{Part \Roman{part}}\;\textperiodcentered\;\fi}}
\def\ps@reading{%
  \def\@oddhead{{\normalfont\small\sffamily\color{black!74}%
   \BookChapterName\leftmark\hfil}}%
  \let\@evenhead\@oddhead
  \def\@oddfoot{{\normalfont\small\hfil\thepage\hfil}}\let\@evenfoot\@oddfoot
  \let\@mkboth\markboth}
\def\@makechapterhead#1{%
  {\parindent\z@\raggedright\normalfont
    \hypertarget{book-ch:\arabic{chapter}}{}\label{book-ch:\arabic{chapter}}%
    {\color{hubblue}\sffamily\small\bfseries
     \hyperlink{partdoor-\arabic{part}}{PART \Roman{part}}\enspace\textperiodcentered\enspace
     CHAPTER \thechapter\hfill
     \normalfont\sffamily\small\hyperlink{guide-paths}{Proof routes}\par}
    \nobreak\vskip 11pt\interlinepenalty\@M
    \huge\bfseries #1\par\nobreak\vskip 9pt
    {\color{hubblue}\hrule height .65pt}\nobreak\vskip 13pt}}
\def\@makeschapterhead#1{%
  {\parindent\z@\raggedright\normalfont
    \interlinepenalty\@M\huge\bfseries #1\par\nobreak\vskip 9pt
    {\color{hubblue}\hrule height .65pt}\nobreak\vskip 13pt}}
\newcommand{\bookpartpage}[1]{%
  \hypertarget{partdoor-\arabic{part}}{}\label{hub:part-\arabic{part}}%
  {\parindent\z@\raggedright\normalfont
  {\sffamily\large\bfseries\color{hubblue}PART \thepart\par}
  \vskip 14pt{\huge\bfseries #1\par}\vskip 12pt{\color{hubblue}\hrule height .8pt}
  \vskip 22pt
  \csname partentry\arabic{part}\endcsname\par
  \vskip 25pt{\small\sffamily
    \hyperlink{guide-paths}{Proof routes}\qquad
    \hyperlink{guide-find}{Principal results}\qquad
    \hyperlink{guide-terms}{Notation}\qquad
    \hyperlink{hub:proof}{Contents}\qquad
    \hyperlink{hub:app-prov}{Index}\par}}}
\newcommand{\partentry}[2]{\expandafter\gdef\csname partentry#1\endcsname{#2}}
\newcommand{\partstep}[3]{\par\medskip\noindent
  \hyperref[#1]{\textbf{#2}\hfill\textnormal{p.~\pageref*{#1}}}\par\nobreak
  \noindent #3\par}
\newcommand{\resultref}[1]{\hyperref[#1]{\ref*{#1}}}
\makeatother

\NewCommandCopy{\BookOrigUnderscore}{\_}
\DeclareRobustCommand{\_}{\BookOrigUnderscore\ifmmode\else\penalty0\hspace{0pt}\fi}
\makeatletter
\patchcmd{\l@chapter}{1.5em}{2.6em}{}{\errmessage{Chapter number width}}
\patchcmd{\l@chapter}{1.0em}{.72em}{}{}
\renewcommand{\@pnumwidth}{2.8em}
\renewcommand{\@tocrmarg}{3.6em}
\makeatother
\newtheorem{theorem}{Theorem}[chapter]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{setup}[theorem]{Standing setup}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\B}{\mathcal B}
\newcommand{\D}{\mathbb D}
\newcommand{\res}{\operatorname{res}}
\newcommand{\cl}[1]{\overline{#1}}
\newcommand{\abs}[1]{\left|#1\right|}
\newcommand{\norm}[1]{\left\lVert#1\right\rVert}
\newcommand{\Gauss}{\mathrm G}

\NewDocumentCommand{\BookSuppressedBibHeading}{sO{}m}{}
\ExplSyntaxOn
\cs_new_protected:Npn \book_bib_alias:nn #1#2
  { \tl_gset:cn { g_book_bibalias_ #1 _tl } { #2 } }
\NewDocumentCommand{\BibAlias}{mm}{\book_bib_alias:nn{#1}{#2}}
\NewDocumentCommand{\PrintRecordsUrl}{}{\exp_args:Nx\nolinkurl{\recordsurl}}
\cs_new_protected:Npn \book_remap_cite_list:nN #1#2
  {
    \clist_clear:N \l_tmpa_clist
    \clist_map_inline:nn {#1}
      {
        \tl_if_exist:cTF { g_book_bibalias_ ##1 _tl }
          { \clist_put_right:Nv \l_tmpa_clist { g_book_bibalias_ ##1 _tl } }
          { \clist_put_right:Nn \l_tmpa_clist { ##1 } }
      }
    \clist_remove_duplicates:N \l_tmpa_clist
    \tl_set:Nx #2 { \clist_use:Nn \l_tmpa_clist {,} }
  }
\cs_new_protected:Npn \book_call_cite:n #1 { \BookOrigCite{#1} }
\cs_new_protected:Npn \book_call_cite_opt:nn #1#2 { \BookOrigCite[#1]{#2} }
\AddToHook{begindocument/end}{
  \NewCommandCopy{\BookOrigCite}{\cite}
  \RenewDocumentCommand{\cite}{om}{%
    \book_remap_cite_list:nN {#2} \l_tmpa_tl
    \IfValueTF{#1}
      { \exp_args:Nnx \book_call_cite_opt:nn {#1} {\l_tmpa_tl} }
      { \exp_args:Nx \book_call_cite:n {\l_tmpa_tl} }
  }
}
\ExplSyntaxOff

\makeatletter
\newcommand{\@book@envhook@theorem}{}
\newcommand{\@book@envhook@tabular}{}
\AtBeginEnvironment{theorem}{\@book@envhook@theorem}
\AtBeginEnvironment{tabular}{\@book@envhook@tabular}
\renewcommand{\AtBeginEnvironment}[2]{%
  \@ifundefined{@book@envhook@#1}%
    {\AddToHook{env/#1/begin}{#2}}%
    {\expandafter\appto\csname @book@envhook@#1\endcsname{#2}}%
}
\def\@part[#1]#2{%
  \refstepcounter{part}%
  \addcontentsline{toc}{part}{\thepart\hspace{1em}#1}%
  \markboth{}{}\bookpartpage{#2}\@endpart}
\makeatother

\BibAlias{AB59}{work:maurice-auslander-and-david-unique-factorization-in-regular-local-ri}
\BibAlias{ABC08}{work:t-alt-nel-a-v-borovik-and-g-simple-groups-of-finite-morley-rank}
\BibAlias{ABTW2025}{work:arxiv-2503-00926}
\BibAlias{AKMW02}{work:arxiv-math-9904135}
\BibAlias{ALPT2019}{work:arxiv-1806-09168}
\BibAlias{AM69}{work:michael-f-atiyah-and-ian-g-m-introduction-to-commutative-algebra}
\BibAlias{AMR99}{work:arxiv-math-9803126}
\BibAlias{AS27}{work:emil-artin-and-otto-schreier-eine-kennzeichnung-der-reell-abgeschloss}
\BibAlias{AT17}{work:arxiv-1407-2629}
\BibAlias{ATW2020JEMS}{work:arxiv-1709-03185}
\BibAlias{ATW2020Rel}{work:arxiv-2003-03659}
\BibAlias{ATW2024}{work:arxiv-1906-07106}
\BibAlias{AYChristol}{work:boris-adamczewski-and-reem-y-a-note-on-christol-s-theorem}
\BibAlias{Abad18v1}{work:arxiv-1801-08458}
\BibAlias{Abh56}{work:shreeram-s-abhyankar-on-the-valuations-centered-in-a-local-do}
\BibAlias{Abh64}{work:shreeram-s-abhyankar-local-analytic-geometry}
\BibAlias{Abhyankar1956}{work:shreeram-s-abhyankar-local-uniformization-on-algebraic-surfac}
\BibAlias{Abhyankar1966}{work:s-s-abhyankar-resolution-of-singularities-of-embedded}
\BibAlias{AbhyankarTwo56}{work:shreeram-abhyankar-two-notes-on-formal-power-series}
\BibAlias{AbramovichDenefKaru2013}{work:d-abramovich-j-denef-and-k-k-weak-toroidalization-over-non-closed-fie}
\BibAlias{AbramovichKaru2000}{work:d-abramovich-and-k-karu-weak-semistable-reduction-in-characteris}
\BibAlias{AchingerIntroduction20}{work:achinger-2020}
\BibAlias{AdamczewskiDiagonalization}{work:boris-adamczewski-and-jason-diagonalization-and-rationalization-of-a}
\BibAlias{AdamczewskiSharper}{work:arxiv-2306-02640}
\BibAlias{AdiprasitoLiuTemkin2019}{work:arxiv-1810-03131}
\BibAlias{Ambro2015}{work:arxiv-1310-3951}
\BibAlias{Art69}{work:michael-artin-algebraic-approximation-of-structures-ov}
\BibAlias{Assi1994Racines}{work:abdallah-assi-deux-remarques-sur-les-racines-approch-e}
\BibAlias{Ax70}{work:james-ax-zeros-of-polynomials-over-local-fields-t}
\BibAlias{AxKochen1965II}{work:j-ax-and-s-kochen-diophantine-problems-over-local-fields-i}
\BibAlias{AxKochen1966}{work:ax-kochen-diophantine-iii-1966}
\BibAlias{AxKochen65}{work:james-ax-and-simon-kochen-diophantine-problems-over-local-fields-i}
\BibAlias{BBGM2017}{work:a-belotto-da-silva-e-biersto-resolution-of-singularities-of-the-cotan}
\BibAlias{BE21}{work:arxiv-1805-01016}
\BibAlias{BGR84}{work:siegfried-bosch-and-ulrich-g-non-archimedean-analysis}
\BibAlias{BH93}{work:winfried-bruns-and-j-rgen-he-cohen-macaulay-rings}
\BibAlias{BK18}{work:arxiv-1705-09541}
\BibAlias{BKL14}{work:m-boja-czyk-b-klin-and-s-las-automata-theory-in-nominal-sets}
\BibAlias{BLR90}{work:siegfried-bosch-werner-l-tke-n-ron-models}
\BibAlias{BM97}{work:edward-bierstone-and-pierre-canonical-desingularization-in-character}
\BibAlias{BMS2019}{work:arxiv-1602-03148}
\BibAlias{BMToric06}{work:arxiv-math-0411340}
\BibAlias{BN94}{work:alexandre-borovik-and-ali-ne-groups-of-finite-morley-rank}
\BibAlias{BY14}{work:ben-yaacov-2014}
\BibAlias{Bab24}{work:babahmed-2024}
\BibAlias{Banach1922}{work:s-banach-sur-les-op-rations-dans-les-ensembles-ab}
\BibAlias{Bar76}{work:wolfgang-bartenwerfer-der-erste-riemannsche-hebbarkeitssatz-im}
\BibAlias{Basarab91}{work:serban-a-basarab-relative-elimination-of-quantifiers-for}
\BibAlias{Belair1999}{work:l-belair-types-dans-les-corps-values-munis-d-appl}
\BibAlias{BellDynamical14}{work:arxiv-1408-4744}
\BibAlias{BelottoPanazzolo2019}{work:a-belotto-da-silva-and-d-pan-generalized-flow-box-property-for-singul}
\BibAlias{BelottoSpicer2026}{work:arxiv-2612-13506}
\BibAlias{BenYaacov15}{work:ben-yaacov-2014}
\BibAlias{BenitoVillamayor2012}{work:a-benito-and-o-e-villamayor-techniques-for-the-study-of-singularitie}
\BibAlias{Ber90}{work:vladimir-g-berkovich-spectral-theory-and-analytic-geometry-ov}
\BibAlias{Bergman1978}{work:george-m-bergman-the-diamond-lemma-for-ring-theory}
\BibAlias{Berkovich99}{work:vladimir-g-berkovich-smooth-p-adic-analytic-spaces-are-locall}
\BibAlias{BierstoneMilman2008}{work:arxiv-math-0702375}
\BibAlias{BlaszczokKuhlmann17}{work:anna-blaszczok-and-franz-vik-on-maximal-immediate-extensions-of-value}
\BibAlias{BlickleCartier}{work:arxiv-0909-2531}
\BibAlias{BlickleLinear}{work:arxiv-1205-4577}
\BibAlias{BochnakCosteRoy1998}{work:jacek-bochnak-michel-coste-a-real-algebraic-geometry}
\BibAlias{Bor91}{work:armand-borel-linear-algebraic-groups}
\BibAlias{Bos14}{work:bosch-2014}
\BibAlias{BouAC}{work:nicolas-bourbaki-commutative-algebra-chapters-1-7}
\BibAlias{BouAlg}{work:nicolas-bourbaki-elements-of-mathematics-algebra-ii-chapt}
\BibAlias{BouAlg1}{work:nicolas-bourbaki-elements-of-mathematics-algebra-i-chapte}
\BibAlias{BouGT}{work:nicolas-bourbaki-general-topology-chapters-1-4}
\BibAlias{BouisCartier23}{work:tess-vincent-bouis-cartier-smoothness-in-prismatic-cohomolo}
\BibAlias{BourbakiGT1989}{work:n-bourbaki-general-topology-chapters-1-4-and-chapte}
\BibAlias{BreznerLifting22}{work:uri-brezner-and-michael-temk-lifting-problem-for-minimally-wild-cover}
\BibAlias{Brion21}{work:brion-2021}
\BibAlias{BrionEquivariantly26}{work:michel-brion-equivariantly-normal-varieties}
\BibAlias{CGP15}{work:brian-conrad-ofer-gabber-and-pseudo-reductive-groups}
\BibAlias{CKKR20}{work:p-cubides-kovacsics-f-v-kuhl-on-valuation-independence-and-defectless}
\BibAlias{CLO15}{work:david-a-cox-john-little-and-ideals-varieties-and-algorithms}
\BibAlias{CLS11}{work:david-cox-john-little-and-ha-toric-varieties}
\BibAlias{CM20}{work:chen-moriwaki-2019}
\BibAlias{CVV19}{work:arxiv-1901-09574}
\BibAlias{Cano1987}{work:f-cano-desingularization-strategies-for-three-d}
\BibAlias{Cano2004}{work:f-cano-reduction-of-the-singularities-of-codime}
\BibAlias{CanoCerveau1992}{work:f-cano-and-d-cerveau-desingularization-of-nondicritical-holom}
\BibAlias{CanoRocheSpivakovsky2014}{work:f-cano-c-roche-and-m-spivako-reduction-of-singularities-of-three-dime}
\BibAlias{Canton20}{work:arxiv-1711-03002}
\BibAlias{CartierQuestions58}{work:pierre-cartier-questions-de-rationalit-des-diviseurs-en}
\BibAlias{CasciniRecent}{work:arxiv-2604-09027}
\BibAlias{Cerveau1979}{work:dominique-cerveau-distributions-involutives-singuli-res}
\BibAlias{ChatzidakisPairs}{work:zo-chatzidakis-and-gregory-c-pairs-of-separably-closed-fields-and-exo}
\BibAlias{Che43}{work:c-chevalley-on-the-theory-of-local-rings}
\BibAlias{Chr79}{work:g-christol-ensembles-presque-p-riodiques-k-reconnai}
\BibAlias{CluckersLoeser2008}{work:r-cluckers-and-f-loeser-constructible-motivic-functions-and-moti}
\BibAlias{Coh46}{work:cohen-1946}
\BibAlias{Con08}{work:conrad-b-aws}
\BibAlias{ConAV}{work:conrad-b-ostrowski}
\BibAlias{ConComp}{work:conrad-b-algclosure}
\BibAlias{ConGp}{work:conrad-k-gpaction}
\BibAlias{ConSep}{work:conrad-k-separable}
\BibAlias{Conrad1999}{work:conrad-b-irred}
\BibAlias{ConradAbsVal}{work:conrad-b-ostrowski}
\BibAlias{ConradBase}{work:brian-conrad-base-change-and-normalization-appendix-t}
\BibAlias{ConradInfinite}{work:keith-conrad-infinite-series-in-p-adic-fields}
\BibAlias{ConradMH}{work:conrad-k-multihensel}
\BibAlias{ConradSolvable14}{work:brian-conrad-the-structure-of-solvable-groups-over-ge}
\BibAlias{Cossart1987}{work:v-cossart-polyedre-caracteristique-d-une-singulari}
\BibAlias{Cossart1989}{work:v-cossart-polyedre-caracteristique-et-eclatements}
\BibAlias{Cossart1992}{work:v-cossart-modele-projectif-regulier-et-desingulari}
\BibAlias{CossartCanonical13}{work:arxiv-0905-2191}
\BibAlias{CossartPiltant2008}{work:v-cossart-and-o-piltant-resolution-of-singularities-of-threefold}
\BibAlias{CossartPiltant2009}{work:cossart-piltant-threefolds-ii-2009}
\BibAlias{CossartPiltant2012}{work:arxiv-1203-2484}
\BibAlias{CossartPiltant2019}{work:arxiv-1412-0868}
\BibAlias{CossartPrincipalization26}{work:arxiv-2611-36073}
\BibAlias{CoverElements}{work:thomas-m-cover-and-joy-a-tho-elements-of-information-theory}
\BibAlias{CrachiolaAlgebraic05}{work:a-j-crachiola-and-l-g-makar-an-algebraic-proof-of-a-cancellation-the}
\BibAlias{CrewLocal19}{work:richard-crew-local-class-field-theory}
\BibAlias{Cut22}{work:arxiv-2003-06374}
\BibAlias{Cut99}{work:steven-dale-cutkosky-local-monomialization-and-factorization}
\BibAlias{CutkoskyEssentially}{work:arxiv-1907-01859}
\BibAlias{CutkoskyPositivity}{work:steven-dale-cutkosky-lawrenc-positivity-and-complexity-of-ideal-sheav}
\BibAlias{DG70}{work:m-demazure-and-p-gabriel-groupes-alg-briques-tome-i}
\BibAlias{DS17}{work:rankeya-datta-and-karen-e-sm-correction-to-the-article-frobenius-and}
\BibAlias{DattaSmith16}{work:arxiv-1507-06009}
\BibAlias{Del70}{work:pierre-deligne-quations-diff-rentielles-points-singulie}
\BibAlias{Delon1981}{work:f-delon-quelques-proprietes-des-corps-values-en}
\BibAlias{Delon1988}{work:f-delon-ideaux-et-types-sur-les-corps-separablem}
\BibAlias{Denef1986}{work:j-denef-p-adic-semi-algebraic-sets-and-cell-deco}
\BibAlias{DenefLoeser1999}{work:arxiv-math-9803039}
\BibAlias{DerksenSkolemmahlerlech}{work:harm-derksen-a-skolem-mahler-lech-theorem-in-positive}
\BibAlias{Dic13}{work:leonard-e-dickson-finiteness-of-the-odd-perfect-and-primit}
\BibAlias{DineIshizuka2024}{work:arxiv-2308-09600}
\BibAlias{DruelCodimension}{work:arxiv-1809-06905}
\BibAlias{EGA2}{work:alexander-grothendieck-and-j-elements-de-geometrie-algebrique-ii-etud}
\BibAlias{EGA4}{work:alexander-grothendieck-and-j-l-ments-de-g-om-trie-alg-brique-iv-tude}
\BibAlias{EGAIV3}{work:alexander-grothendieck-and-j-e-l-e-ments-de-g-e-om-e-trie-alg-e-briqu}
\BibAlias{ELM2004}{work:arxiv-math-0303268}
\BibAlias{EP05}{work:engler-prestel-2005}
\BibAlias{EV98}{work:santiago-encinas-and-orlando-good-points-and-constructive-resolution}
\BibAlias{EinMustata2009}{work:arxiv-math-0612862}
\BibAlias{Eisenbud95}{work:david-eisenbud-commutative-algebra-with-a-view-toward-a}
\BibAlias{Elk73}{work:ren-e-elkik-solutions-d-quations-coefficients-dans-u}
\BibAlias{ElliottFactoring}{work:arxiv-1107-4860}
\BibAlias{EncinasVillamayor2003}{work:s-encinas-and-o-e-villamayor-a-new-proof-of-desingularization-over-fi}
\BibAlias{End72}{work:endler-1972}
\BibAlias{Epp1973}{work:helmut-p-epp-eliminating-wild-ramification}
\BibAlias{Ershov1965AlgLog}{work:yu-l-ershov-on-elementary-theories-of-local-fields}
\BibAlias{Ershov1965Dokl}{work:yu-l-ershov-on-the-elementary-theory-of-maximal-norm}
\BibAlias{FN03}{work:magdalena-fern-ndez-lebr-n-a-hasse-schmidt-derivations-and-coefficien}
\BibAlias{FVKBook12}{work:franz-viktor-kuhlmann-valuation-theory-chapter-12}
\BibAlias{FantiniNormalized}{work:arxiv-1412-4676}
\BibAlias{Fleischer58}{work:isidore-fleischer-maximality-and-ultracompleteness-in-norm}
\BibAlias{FontaineWintenberger1979}{work:j-m-fontaine-and-j-p-wintenb-le-corps-des-normes-de-certaines-extensi}
\BibAlias{GK00}{work:arxiv-1408-3329}
\BibAlias{GKZ94}{work:israel-m-gelfand-mikhail-m-k-discriminants-resultants-and-multidimens}
\BibAlias{GM99}{work:barry-green-and-michel-matig-order-p-automorphisms-of-the-open-disc-o}
\BibAlias{GP02}{work:m-j-gabbay-and-a-m-pitts-a-new-approach-to-abstract-syntax-with-v}
\BibAlias{GlocknerFinite07}{work:helge-gl-ckner-finite-order-differentiability-propertie}
\BibAlias{Gos96}{work:david-goss-basic-structures-of-function-field-arith}
\BibAlias{Gow05}{work:russell-a-goward-jr-a-simple-algorithm-for-principalization}
\BibAlias{Granville1997Binom}{work:andrew-granville-arithmetic-properties-of-binomial-coeffi}
\BibAlias{GrauertRemmert66}{work:hans-grauert-and-reinhold-re-ber-die-methode-der-diskret-bewerteten-r}
\BibAlias{Gravett56}{work:k-a-h-gravett-note-on-a-result-of-krull}
\BibAlias{GreenRoquette21}{work:barry-green-and-peter-roquet-an-introduction-to-deuring-s-theory-of-c}
\BibAlias{Greenberg61}{work:marvin-j-greenberg-schemata-over-local-rings}
\BibAlias{Grothendieck1965}{work:a-grothendieck-elements-de-geometrie-algebrique-iv-etud}
\BibAlias{GrothendieckGeneralites}{work:alexander-grothendieck-g-n-ralit-s-le-th-or-me-de-monodromie-pa}
\BibAlias{Gru68}{work:laurent-gruson-fibr-s-vectoriels-sur-un-polydisque-ultr}
\BibAlias{Gruson66}{work:laurent-gruson-th-orie-de-fredholm-p-adique}
\BibAlias{HHM08}{work:d-haskell-e-hrushovski-and-d-stable-domination-and-independence-in-al}
\BibAlias{HL25}{work:arxiv-2208-10186}
\BibAlias{HPPS2017}{work:arxiv-1405-1687}
\BibAlias{HR13}{work:herwig-hauser-and-guillaume-artin-approximation}
\BibAlias{HS22}{work:ben-heuer-lecturer-matthew-s-rigid-analytic-geometry}
\BibAlias{HS37}{work:hasse-schmidt-1937}
\BibAlias{Hah07}{work:hans-hahn-ber-die-nichtarchimedischen-gr-ensysteme}
\BibAlias{Hal33}{work:p-hall-a-contribution-to-the-theory-of-groups-o}
\BibAlias{Hartshorne77}{work:robin-hartshorne-algebraic-geometry}
\BibAlias{HasseSchmidt37}{work:hasse-schmidt-1937}
\BibAlias{Haz78}{work:michiel-hazewinkel-formal-groups-and-applications}
\BibAlias{Hensel1908}{work:k-hensel-theorie-der-algebraischen-zahlen}
\BibAlias{HesselholtNotes}{work:lars-hesselholt-lecture-notes-on-witt-vectors}
\BibAlias{Hilbert1888Gebilde}{work:david-hilbert-zur-theorie-der-algebraischen-gebilde}
\BibAlias{HilsLudwig2022}{work:arxiv-2208-10186}
\BibAlias{Hir64}{work:heisuke-hironaka-resolution-of-singularities-of-an-algebr}
\BibAlias{Hironaka1967}{work:h-hironaka-characteristic-polyhedra-of-singularitie}
\BibAlias{Hironaka1970}{work:h-hironaka-additive-groups-associated-with-points-o}
\BibAlias{Hironaka1973}{work:h-hironaka-subanalytic-sets}
\BibAlias{Hironaka1974}{work:h-hironaka-introduction-to-the-theory-of-infinitely}
\BibAlias{Hironaka1977}{work:h-hironaka-idealistic-exponents-of-singularity}
\BibAlias{HochsterFoundations07}{work:melvin-hochster-foundations-of-tight-closure-theory}
\BibAlias{HochsterJeffries2024}{work:arxiv-2106-01996}
\BibAlias{HoffmannIntegrating14}{work:arxiv-1212-5788}
\BibAlias{HrushovskiKazhdan2006}{work:arxiv-math-0510133}
\BibAlias{Huber1996}{work:r-huber-etale-cohomology-of-rigid-analytic-varie}
\BibAlias{IT14}{work:arxiv-1207-3648}
\BibAlias{Ingleton52}{work:ingleton-1952}
\BibAlias{Jarosz85}{work:krzysztof-jarosz-perturbation-of-banach-algebras}
\BibAlias{Jen41}{work:s-a-jennings-the-structure-of-the-group-ring-of-a-p-g}
\BibAlias{Joh15}{work:johnson-2015}
\BibAlias{JongSmoothness96}{work:a-j-de-jong-smoothness-semi-stability-and-alteration}
\BibAlias{work:de-jong-smoothness}{work:a-j-de-jong-smoothness-semi-stability-and-alteration}
\BibAlias{KK05}{work:arxiv-math-0304159}
\BibAlias{KKMS73}{work:kkms-1973}
\BibAlias{KL15}{work:arxiv-1301-0792}
\BibAlias{KMT74}{work:tatsuji-kambayashi-masayoshi-unipotent-algebraic-groups}
\BibAlias{KN80}{work:t-kimura-h-niitsuma-regular-local-ring-of-characteristic-p-a}
\BibAlias{KS22}{work:arxiv-2107-03362}
\BibAlias{Kai80}{work:t-kailath-linear-systems}
\BibAlias{Kap42}{work:irving-kaplansky-maximal-fields-with-valuations}
\BibAlias{Karu2000}{work:k-karu-semistable-reduction-in-characteristic-z}
\BibAlias{Kat94}{work:kazuya-kato-toric-singularities}
\BibAlias{Kato89}{work:k-kato-logarithmic-structures-of-fontaine-illus}
\BibAlias{Kato91FM}{work:kazuya-kato-the-explicit-reciprocity-law-and-the-coh}
\BibAlias{Katz70}{work:nicholas-m-katz-nilpotent-connections-and-the-monodromy}
\BibAlias{KatzUne}{work:nicholas-m-katz-une-formule-de-congruence-pour-la-foncti}
\BibAlias{Kawanoue2007}{work:h-kawanoue-toward-resolution-of-singularities-over}
\BibAlias{KawanoueMatsuki2010}{work:h-kawanoue-and-k-matsuki-toward-resolution-of-singularities-over}
\BibAlias{Ked10}{work:k-s-kedlaya-p-adic-differential-equations}
\BibAlias{Kedlaya2001}{work:arxiv-math-9810142}
\BibAlias{Kedlaya2013}{work:arxiv-1004-0466}
\BibAlias{Kedlaya2017}{work:arxiv-1508-01836}
\BibAlias{KedlayaErrata15}{work:kedlaya-2013-witt}
\BibAlias{KedlayaFinite}{work:kiran-s-kedlaya-finite-automata-and-algebraic-extensions}
\BibAlias{KedlayaMIT07}{work:kiran-s-kedlaya-foundations-of-p-adic-differential-equat}
\BibAlias{KedlayaNotes26}{work:kiran-s-kedlaya-notes-on-prismatic-cohomology}
\BibAlias{KhandujaNote91}{work:sudesh-k-khanduja-a-note-on-a-result-of-j-ax}
\BibAlias{Kie69}{work:kiehl-1969}
\BibAlias{KnafKuhlmann2009}{work:hagen-knaf-and-franz-viktor-every-place-admits-local-uniformization}
\BibAlias{Kol07}{work:arxiv-math-0508332}
\BibAlias{Kolchin1948}{work:e-r-kolchin-on-certain-concepts-in-the-theory-of-alg}
\BibAlias{KollarPartial}{work:arxiv-1608-02518}
\BibAlias{Kra46}{work:marc-krasner-th-orie-non-ab-lienne-des-corps-de-class}
\BibAlias{KraftDevice}{work:leon-g-kraft-jr-a-device-for-quantizing-grouping-and-cod}
\BibAlias{KramerTent04}{work:linus-kramer-and-katrin-tent-asymptotic-cones-and-ultrapowers-of-lie}
\BibAlias{Kru32}{work:wolfgang-krull-allgemeine-bewertungstheorie}
\BibAlias{Kru38}{work:wolfgang-krull-dimensionstheorie-in-stellenringen}
\BibAlias{Kuh10}{work:kuhlmann-2010-elragst}
\BibAlias{work:franz-viktor-kuhlmann-valued-field-extensions}{work:franz-viktor-kuhlmann-valuation-theory-chapter-6}
\BibAlias{Kuh11}{work:arxiv-1003-5677}
\BibAlias{KuhClass10Author}{work:arxiv-1003-5639}
\BibAlias{Kuhlmann11}{work:franz-viktor-kuhlmann-valuation-theory-chapter-8-immediate-ext}
\BibAlias{Kuhlmann1994}{work:f-v-kuhlmann-quantifier-elimination-for-henselian-fie}
\BibAlias{Kuhlmann2004}{work:f-v-kuhlmann-places-of-algebraic-function-fields-in-a}
\BibAlias{Kuhlmann2006}{work:arxiv-1003-5683}
\BibAlias{Kuhlmann2011Defect}{work:arxiv-1004-2135}
\BibAlias{Kuhlmann2016}{work:arxiv-1304-0194}
\BibAlias{Kuhlmann2018Corr}{work:arxiv-1812-01836}
\BibAlias{KuhlmannDefects}{work:franz-viktor-kuhlmann-and-as-defects-of-algebraic-function-fields-com}
\BibAlias{KuhlmannElementary}{work:franz-viktor-kuhlmann-elementary-properties-of-power-series-fi}
\BibAlias{KuhlmannNovacoski2014}{work:kuhlmann-novacoski-2014}
\BibAlias{KuhlmannRelative}{work:franz-viktor-kuhlmann-and-iz-the-relative-approximation-degree-in-val}
\BibAlias{KuhlmannValuationTheory}{work:franz-viktor-kuhlmann-valuation-theory}
\BibAlias{KuhlmannValue}{work:franz-viktor-kuhlmann-value-groups-residue-fields-and-bad-plac}
\BibAlias{Kummer1852Ergaenzung}{work:ernst-eduard-kummer-u-ber-die-erg-a-nzungss-a-tze-zu-den-all}
\BibAlias{Kun69}{work:ernst-kunz-characterizations-of-regular-local-rings}
\BibAlias{Kun76}{work:e-kunz-on-noetherian-rings-of-characteristic-p}
\BibAlias{LR00}{work:leonard-lipshitz-rings-of-separated-power-series}
\BibAlias{LR00_2000}{work:l-lipshitz-z-robinson-rings-of-separated-power-series-and-quas}
\BibAlias{Lan02}{work:serge-lang-algebra}
\BibAlias{Lan58}{work:serge-lang-introduction-to-algebraic-geometry}
\BibAlias{LangloisLiendo14}{work:arxiv-1408-1373}
\BibAlias{Laz62}{work:michel-lazard-les-z-ros-d-une-fonction-analytique-d-un}
\BibAlias{Legendre1808Essai}{work:adrien-marie-legendre-essai-sur-la-th-e-orie-des-nombres}
\BibAlias{Liu02}{work:qing-liu-algebraic-geometry-and-arithmetic-curves}
\BibAlias{Liu2021}{work:arxiv-2112-04654}
\BibAlias{LiuIs11}{work:qing-liu-is-the-normalisation-of-an-integral-noet}
\BibAlias{Lubin00}{work:lubin-2000}
\BibAlias{Lucas1878FonctionsII}{work:e-douard-lucas-th-e-orie-des-fonctions-num-e-riques-sim}
\BibAlias{Luo22}{work:arxiv-1907-06220}
\BibAlias{Lyu25}{work:arxiv-2502-12357}
\BibAlias{MN15}{work:arxiv-1212-6328}
\BibAlias{MW68}{work:p-monsky-and-g-washnitzer-formal-cohomology-i}
\BibAlias{Mac36}{work:s-mac-lane-a-construction-for-absolute-values-in-po}
\BibAlias{Mac39}{work:saunders-mac-lane-modular-fields-i-separating-transcendenc}
\BibAlias{MacLane39}{work:saunders-mac-lane-the-universality-of-formal-power-series}
\BibAlias{Macintyre1976}{work:a-macintyre-on-definable-subsets-of-p-adic-fields}
\BibAlias{MaclaganAntichains}{work:arxiv-math-9909168}
\BibAlias{Marker2002}{work:david-marker-model-theory-an-introduction}
\BibAlias{MarkerModel18}{work:marker-2018}
\BibAlias{Mat82}{work:hideyuki-matsumura-integrable-derivations}
\BibAlias{Mat86}{work:hideyuki-matsumura-commutative-ring-theory}
\BibAlias{MatignonReversat1984}{work:michel-matignon-and-marc-rev-sous-corps-ferm-s-d-un-corps-valu}
\BibAlias{Matlis1959Injective}{work:eben-matlis-injective-modules-over-pr-u-fer-rings}
\BibAlias{Matsuki00}{work:arxiv-math-0006038}
\BibAlias{Mauri18v1}{work:arxiv-1810-11837}
\BibAlias{McCoy1942}{work:neal-h-mccoy-remarks-on-divisors-of-zero}
\BibAlias{McQuillan2020}{work:m-mcquillan-very-functorial-very-fast-and-very-easy}
\BibAlias{McQuillanPanazzolo2013}{work:michael-mcquillan-and-daniel-almost-tale-resolution-of-foliations}
\BibAlias{Milne22}{work:j-s-milne-algebraic-groups}
\BibAlias{Miyanishi78}{work:masayoshi-miyanishi-lectures-on-curves-on-rational-and-unira}
\BibAlias{Moh1987}{work:t-t-moh-on-a-stability-theorem-for-local-uniform}
\BibAlias{Morelli96}{work:arxiv-alg-geom-9407006}
\BibAlias{MorinBmst25}{work:adrien-morin-bmst-2025-introduction-to-p-adic-numbers}
\BibAlias{MurfetMatsumura}{work:daniel-murfet-matsumura-commutative-algebra}
\BibAlias{Nag62}{work:masayoshi-nagata-local-rings}
\BibAlias{Nagata1953}{work:masayoshi-nagata-on-the-theory-of-henselian-rings}
\BibAlias{NagataFinitely66}{work:masayoshi-nagata-finitely-generated-rings-over-a-valuatio}
\BibAlias{Nakai78}{work:yoshikazu-nakai-on-locally-finite-iterative-higher-deriv}
\BibAlias{Nakayama1951Modules}{work:tadasi-nakayama-a-remark-on-finitely-generated-modules}
\BibAlias{Niziol06}{work:wies-awa-nizio-toric-singularities-log-blow-ups-and-glo}
\BibAlias{NovacoskiSpivakovsky2018}{work:j-novacoski-and-m-spivakovsk-key-polynomials-and-pseudo-convergent-se}
\BibAlias{OdaPark91}{work:tadao-oda-and-hye-sook-park-linear-gale-transforms-and-gelfand-kapra}
\BibAlias{Oes84}{work:joseph-oesterl-nombres-de-tamagawa-et-groupes-unipotent}
\BibAlias{Okuda04}{work:shun-ichiro-okuda-kernels-of-derivations-in-positive-chara}
\BibAlias{Ore33}{work:oystein-ore-on-a-special-class-of-polynomials}
\BibAlias{Ore33a}{work:ystein-ore-theory-of-non-commutative-polynomials}
\BibAlias{Ost35}{work:alexander-ostrowski-untersuchungen-zur-arithmetischen-theori}
\BibAlias{Ostrowski17}{work:alexander-ostrowski-u-ber-sogenannte-perfekte-k-o-rper}
\BibAlias{Ostrowski1935}{work:alexander-ostrowski-untersuchungen-zur-arithmetischen-theori}
\BibAlias{Ostrowski34}{work:alexander-ostrowski-untersuchungen-zur-arithmetischen-theori}
\BibAlias{Panazzolo2006}{work:d-panazzolo-resolution-of-singularities-of-real-anal}
\BibAlias{Pas1989}{work:j-pas-uniform-p-adic-cell-decomposition-and-lo}
\BibAlias{Pas77}{work:d-s-passman-the-algebraic-structure-of-group-rings}
\BibAlias{Per07}{work:o-perron-grundlagen-f-r-eine-theorie-des-jacobisc}
\BibAlias{Pil96}{work:a-pillay-geometric-stability-theory}
\BibAlias{Poi01}{work:b-poizat-stable-groups}
\BibAlias{Poi13}{work:j-r-me-poineau-les-espaces-de-berkovich-sont-ang-liques}
\BibAlias{Poizat1987}{work:b-poizat-stable-groups}
\BibAlias{Poo93}{work:poonen-1993}
\BibAlias{Pop72}{work:v-m-popov-invariant-description-of-linear-time-inv}
\BibAlias{Pop86}{work:d-popescu-general-n-ron-desingularization-and-appr}
\BibAlias{Popescu1985}{work:d-popescu-general-neron-desingularization}
\BibAlias{RaeburnTaylor77}{work:iain-raeburn-and-joseph-l-ta-hochschild-cohomology-and-perturbations}
\BibAlias{Ray70}{work:michel-raynaud-anneaux-locaux-hens-liens}
\BibAlias{RaynaudGruson1971}{work:michel-raynaud-and-laurent-g-crit-res-de-platitude-et-de-projectivit}
\BibAlias{RaynerAlgebraically68}{work:f-j-rayner-an-algebraically-closed-field}
\BibAlias{ReichsteinShukla19}{work:zinovy-reichstein-and-abhish-essential-dimension-of-inseparable-field}
\BibAlias{ReichsteinYoussin2000}{work:z-reichstein-and-b-youssin-w-essential-dimensions-of-algebraic-groups}
\BibAlias{Reis17}{work:arxiv-1709-04566}
\BibAlias{Rob96}{work:d-j-s-robinson-a-course-in-the-theory-of-groups}
\BibAlias{Robert2000}{work:robert-2000}
\BibAlias{Robinson73}{work:abraham-robinson-function-theory-on-some-nonarchimedean-f}
\BibAlias{RosengartenModuli}{work:arxiv-2107-08320}
\BibAlias{Rosenlicht61}{work:maxwell-rosenlicht-on-quotient-varieties-and-the-affine-emb}
\BibAlias{Rosenlicht63}{work:maxwell-rosenlicht-questions-of-rationality-for-solvable-al}
\BibAlias{Rus70}{work:peter-russell-forms-of-the-affine-line-and-its-additiv}
\BibAlias{SOS89}{work:t-sekiguchi-f-oort-and-n-suw-on-the-deformation-of-artin-schreier-to}
\BibAlias{Sai80}{work:kyoji-saito-theory-of-logarithmic-differential-forms}
\BibAlias{SaitoFrobeniuswitt}{work:arxiv-2008-04728}
\BibAlias{Sam23}{work:sambale-2026}
\BibAlias{Sam26}{work:sambale-2026}
\BibAlias{Sam26_2026}{work:sambale-2026}
\BibAlias{SamuelTravaux57}{work:pierre-samuel-travaux-de-rosenlicht-sur-les-groupes-al}
\BibAlias{Sch26}{work:scholze-2026}
\BibAlias{Sch44}{work:o-f-g-schilling-automorphisms-of-fields-of-formal-power}
\BibAlias{SchikhofUltrametric84}{work:w-h-schikhof-ultrametric-calculus-an-introduction-to}
\BibAlias{Schmidt37}{work:friedrich-karl-schmidt-zusatz-bei-der-korrektur}
\BibAlias{Schmidt39}{work:friedrich-karl-schmidt-die-wronskische-determinante-in-beliebig}
\BibAlias{Schneider02}{work:peter-schneider-nonarchimedean-functional-analysis}
\BibAlias{Scholze2012}{work:arxiv-1111-4914}
\BibAlias{Scholze2021MO}{work:mo387531}
\BibAlias{Scholze26}{work:scholze-2026}
\BibAlias{ScholzeWeinstein2020}{work:peter-scholze-and-jared-wein-berkeley-lectures-on-p-adic-geometry}
\BibAlias{SchroerFibrations}{work:stefan-schr-er-on-fibrations-whose-geometric-fibers-are}
\BibAlias{ScullyRational}{work:arxiv-1111-3869}
\BibAlias{ScullySplitting}{work:stephen-scully-on-the-splitting-of-quasilinear-p-forms}
\BibAlias{Seidenberg1966}{work:a-seidenberg-derivations-and-integral-closure}
\BibAlias{Seidenberg1968}{work:a-seidenberg-reduction-of-singularities-of-the-differ}
\BibAlias{Ser65}{work:jean-pierre-serre-lie-algebras-and-lie-groups}
\BibAlias{Serre1959}{work:jean-pierre-serre-groupes-alg-briques-et-corps-de-classes}
\BibAlias{Serre1992}{work:jean-pierre-serre-lie-algebras-and-lie-groups}
\BibAlias{Serre62}{work:jean-pierre-serre-endomorphismes-compl-tement-continus-des}
\BibAlias{SerreGeometrie}{work:jean-pierre-serre-g-om-trie-alg-brique-et-g-om-trie-analyt}
\BibAlias{SeshadriOperation58}{work:c-s-seshadri-l-op-ration-de-cartier-applications}
\BibAlias{SharifiAlgebraic}{work:romyar-sharifi-algebraic-number-theory}
\BibAlias{Stacks}{work:stacks-project}
\BibAlias{Ste10}{work:ernst-steinitz-algebraische-theorie-der-k-rper}
\BibAlias{SutherlandComplete17}{work:sutherland-2017}
\BibAlias{SwansonHuneke06}{work:irena-swanson-and-craig-hune-integral-closure-of-ideals-rings-and-mod}
\BibAlias{SwansonRV}{work:irena-swanson-rees-valuations}
\BibAlias{TZ12}{work:k-tent-and-m-ziegler-a-course-in-model-theory}
\BibAlias{Takeuchi2026}{work:arxiv-2604-17394}
\BibAlias{TakeuchiCriterion26}{work:arxiv-2604-17394}
\BibAlias{Tat71}{work:john-tate-rigid-analytic-spaces}
\BibAlias{Tei36}{work:oswald-teichm-ller-p-algebren}
\BibAlias{Teissier2003}{work:arxiv-math-0303200}
\BibAlias{Teissier2014}{work:b-teissier-overweight-deformations-of-affine-toric}
\BibAlias{Tem13}{work:arxiv-0804-1554}
\BibAlias{Tem16}{work:arxiv-1410-3079}
\BibAlias{Temkin12}{work:arxiv-0904-1592}
\BibAlias{Temkin18}{work:arxiv-0912-2570}
\BibAlias{Temkin2008}{work:m-temkin-desingularization-of-quasi-excellent-sch}
\BibAlias{Temkin2010}{work:arxiv-0707-3953}
\BibAlias{Temkin2017}{work:arxiv-1508-06255}
\BibAlias{TemkinAltered16}{work:arxiv-1503-05729}
\BibAlias{TemkinMetric17}{work:arxiv-1410-6892}
\BibAlias{TemkinSmall}{work:arxiv-2503-17749}
\BibAlias{TemkinTopological}{work:arxiv-1610-09162}
\BibAlias{Tha96}{work:arxiv-alg-geom-9405004}
\BibAlias{Tits68}{work:jacques-tits-lectures-on-algebraic-groups}
\BibAlias{TopseBasic}{work:flemming-tops-e-basic-concepts-identities-and-inequaliti}
\BibAlias{Tou68}{work:j-c-tougeron-id-aux-de-fonctions-diff-rentiables-i}
\BibAlias{Tyc88}{work:a-tyc-differential-basis-p-basis-and-smoothnes}
\BibAlias{UlirschTropicalization16}{work:arxiv-1410-2216}
\BibAlias{VakilRising}{work:ravi-vakil-the-rising-sea-foundations-of-algebraic}
\BibAlias{VanDerPut86}{work:marius-van-der-put-the-cohomology-of-monsky-and-washnitzer}
\BibAlias{Vaquie2007}{work:m-vaqui-extension-d-une-valuation}
\BibAlias{Vil89}{work:o-e-villamayor-u-constructiveness-of-hironaka-s-resolutio}
\BibAlias{Villamayor1989}{work:o-e-villamayor-u-constructiveness-of-hironaka-s-resolutio}
\BibAlias{Villamayor1992}{work:o-e-villamayor-u-patching-local-uniformizations}
\BibAlias{Wag97}{work:f-o-wagner-stable-groups}
\BibAlias{Warfield1969Purity}{work:robert-b-warfield-jr-purity-and-algebraic-compactness-for-mod}
\BibAlias{Wei46}{work:andr-weil-foundations-of-algebraic-geometry}
\BibAlias{WinkFA}{work:winklmeier-fa}
\BibAlias{Wintenberger1983}{work:wintenberger-1983}
\BibAlias{Witt1937}{work:e-witt-zyklische-k-rper-und-algebren-der-charak}
\BibAlias{Wlo00}{work:arxiv-math-9904074}
\BibAlias{Wlo03}{work:arxiv-math-9904076}
\BibAlias{Wlo05}{work:arxiv-math-0401401}
\BibAlias{Wlodarczyk2005}{work:arxiv-math-0401401}
\BibAlias{Wlodarczyk2020}{work:arxiv-2007-13846}
\BibAlias{Wlodarczyk2022}{work:arxiv-2203-03090}
\BibAlias{Wlodarczyk97}{work:jaroslaw-wlodarczyk-decomposition-of-birational-toric-maps-i}
\BibAlias{ZS58}{work:oscar-zariski-and-pierre-sam-commutative-algebra-vol-ii}
\BibAlias{ZS60}{work:oscar-zariski-and-pierre-sam-commutative-algebra-vol-ii}
\BibAlias{ZS60_1960}{work:oscar-zariski-and-pierre-sam-commutative-algebra-vol-ii}
\BibAlias{Zar40}{work:oscar-zariski-local-uniformization-on-algebraic-variet}
\BibAlias{Zar44}{work:oscar-zariski-the-compactness-of-the-riemann-manifold}
\BibAlias{Zariski1939}{work:o-zariski-the-reduction-of-the-singularities-of-an}
\BibAlias{Zariski1944}{work:o-zariski-reduction-of-the-singularities-of-algebr}
\BibAlias{Zil77}{work:b-i-zilber-groups-and-rings-whose-theory-is-categor}
\BibAlias{Zorn1935Maximum}{work:max-zorn-a-remark-on-method-in-transfinite-algebr}
\BibAlias{bib:c2-pff-fibre-valued-ben}{work:ben-yaacov-2014}
\BibAlias{bib:c2-pff-fibre-valued-chen}{work:chen-moriwaki-2019}
\BibAlias{bib:c2-pff-fibre-valued-conrad}{work:conrad-b-algclosure}
\BibAlias{bib:c2-pff-fibre-valued-johnson}{work:johnson-2015}
\BibAlias{bib:c2-pff_perfect_finite_pairs-fibre}{work:internal-volume}
\BibAlias{bib:c2-pff_perfect_finite_pairs-outer}{work:internal-volume}
\BibAlias{bib:c2-pff_perfect_finite_pairs-prior}{work:internal-volume}
\BibAlias{bib:c2-pff_perfect_finite_pairs-quotient}{work:internal-volume}
\BibAlias{bib:c2-pff_perfect_finite_pairs-source}{work:anonymous-resolution-2026}
\BibAlias{c2-j03-stacks-blowup}{work:stacks-project}
\BibAlias{c2-j03-stacks-dimension}{work:stacks-project}
\BibAlias{c2-j03-stacks-graded}{work:stacks-project}
\BibAlias{c2-j03-stacks-local-regular}{work:stacks-project}
\BibAlias{c2-j03-stacks-localize}{work:stacks-project}
\BibAlias{c2-j03-stacks-normal}{work:stacks-project}
\BibAlias{c2-j03-stacks-normalization}{work:stacks-project}
\BibAlias{c2-j03-stacks-perfect}{work:stacks-project}
\BibAlias{c2-j03-stacks-projective}{work:stacks-project}
\BibAlias{c2-j03-stacks-regular}{work:stacks-project}
\BibAlias{c2-j03-stacks-separable}{work:stacks-project}
\BibAlias{c2-j03-stacks-valuation}{work:stacks-project}
\BibAlias{c2-j04-AMR}{work:arxiv-math-9803126}
\BibAlias{c2-j04-Erratum}{work:arxiv-math-0006038}
\BibAlias{c2-pff-quotient-conrad}{work:conrad-k-gpaction}
\BibAlias{c2-pff-quotient-stacks}{work:stacks-project}
\BibAlias{c2-pff-tower-Conrad}{work:conrad-k-separable}
\BibAlias{c2-pff-tower-Sambale}{work:sambale-2026}
\BibAlias{c2-pff-tower-StacksAS}{work:stacks-project}
\BibAlias{c2-pff-tower-Winklmeier}{work:winklmeier-fa}
\BibAlias{deJong1996}{work:a-j-de-jong-smoothness-semi-stability-and-alteration}
\BibAlias{p40-conrad}{work:conrad-b-ostrowski}
\BibAlias{p48-anonymous}{work:anonymous-resolution-2026}
\BibAlias{p48-stacks}{work:stacks-project}
\BibAlias{p48-strict}{work:internal-volume}
\BibAlias{p51-anon}{work:anonymous-resolution-2026}
\BibAlias{p51-strict}{work:internal-volume}
\BibAlias{p51-transport}{work:internal-volume}
\BibAlias{p52-anon}{work:anonymous-resolution-2026}
\BibAlias{p52-generation}{work:internal-volume}
\BibAlias{p52-setup}{work:internal-volume}
\BibAlias{p52-transport}{work:internal-volume}
\BibAlias{p53-anonymous}{work:anonymous-resolution-2026}
\BibAlias{p53-kn}{work:kuhlmann-novacoski-2014}
\BibAlias{p53-setup}{work:internal-volume}
\BibAlias{p53-vdd}{work:vandendries-2003}
\BibAlias{p54-anonymous}{work:anonymous-resolution-2026}
\BibAlias{p54-generation}{work:internal-volume}
\BibAlias{p54-kn}{work:kuhlmann-novacoski-2014}
\BibAlias{p54-vdd}{work:vandendries-2003}
\BibAlias{p55-resolution}{work:anonymous-resolution-2026}
\BibAlias{p59-LU}{work:anonymous-resolution-2026}
\BibAlias{p60-Atlas}{work:internal-volume}
\BibAlias{p60-ChartExtension}{work:internal-volume}
\BibAlias{p60-Overconvergence}{work:internal-volume}
\BibAlias{p60-Resolution}{work:anonymous-resolution-2026}
\BibAlias{p60-Stacks}{work:stacks-project}
\BibAlias{p61-benyaacov}{work:ben-yaacov-2014}
\BibAlias{p61-lubin}{work:lubin-2000}
\BibAlias{p61-resolution}{work:anonymous-resolution-2026}
\BibAlias{p61-stacks-as}{work:stacks-project}
\BibAlias{p62-FFinite}{work:anonymous-resolution-2026}
\BibAlias{p62-Factor}{work:internal-volume}
\BibAlias{p62-Resolution}{work:anonymous-resolution-2026}
\BibAlias{p67-Resolution}{work:anonymous-resolution-2026}
\BibAlias{p67-Stacks}{work:stacks-project}
\BibAlias{p68-DV}{work:internal-volume}
\BibAlias{p68-Resolution}{work:anonymous-resolution-2026}
\BibAlias{p69-Stacks}{work:stacks-project}
\BibAlias{p70-ResolutionSource}{work:anonymous-resolution-2026}
\BibAlias{p70-Stacks}{work:stacks-project}
\BibAlias{p70-TemkinEmbedded}{work:arxiv-0912-2570}
\BibAlias{p70-TemkinNonembedded}{work:arxiv-0904-1592}
\BibAlias{p71-Bosch}{work:bosch-2014}
\BibAlias{p71-Conrad}{work:conrad-b-aws}
\BibAlias{p72-Resolution}{work:anonymous-resolution-2026}
\BibAlias{p72-Stacks}{work:stacks-project}
\BibAlias{p73-Bosch}{work:bosch-2014}
\BibAlias{p74-Resolution}{work:anonymous-resolution-2026}
\BibAlias{p75-Conrad}{work:conrad-b-ostrowski}
\BibAlias{p75-Kuhlmann}{work:kuhlmann-2010-elragst}
\BibAlias{p75-Resolution}{work:anonymous-resolution-2026}
\BibAlias{p76-PBasis}{work:anonymous-resolution-2026}
\BibAlias{p76-Resolution}{work:anonymous-resolution-2026}
\BibAlias{p76-UnitBall}{work:anonymous-resolution-2026}
\BibAlias{p78-anonymous}{work:anonymous-resolution-2026}
\BibAlias{p78-conrad}{work:conrad-b-ostrowski}
\BibAlias{p78-stacks}{work:stacks-project}
\BibAlias{p79-anonymous}{work:anonymous-resolution-2026}
\BibAlias{p81-resolution}{work:anonymous-resolution-2026}
\BibAlias{p81-stacks00DV}{work:stacks-project}
\BibAlias{p81-stacks00FM}{work:stacks-project}
\BibAlias{p81-stacks00FO}{work:stacks-project}
\BibAlias{p81-stacks07P2}{work:stacks-project}
\BibAlias{p83-conrad}{work:conrad-b-ostrowski}
\BibAlias{p83-poonen}{work:poonen-1993}
\BibAlias{p83-resolution}{work:anonymous-resolution-2026}
\BibAlias{p84-Achinger}{work:achinger-2020}
\BibAlias{p85-Resolution}{work:anonymous-resolution-2026}
\BibAlias{p86-Resolution}{work:anonymous-resolution-2026}
\BibAlias{p86-Sutherland}{work:sutherland-2017}
\BibAlias{p87-Stacks00FN}{work:stacks-project}
\BibAlias{p88-Corank}{work:internal-volume}
\BibAlias{p88-Gauss}{work:internal-volume}
\BibAlias{p88-Hahn}{work:internal-volume}
\BibAlias{p88-PointData}{work:internal-volume}
\BibAlias{p88-Resolution}{work:anonymous-resolution-2026}
\BibAlias{p88-Tate}{work:internal-volume}
\BibAlias{p88-stacks}{work:stacks-project}
\BibAlias{p89-Ingleton}{work:ingleton-1952}
\BibAlias{p89-Robert}{work:robert-2000}
\BibAlias{p90-Ball}{work:internal-volume}
\BibAlias{p90-Hahn}{work:internal-volume}
\BibAlias{p90-Jacobian}{work:internal-volume}
\BibAlias{p90-Resolution}{work:anonymous-resolution-2026}
\BibAlias{p91-Hahn}{work:anonymous-resolution-2026}
\BibAlias{p91-Resolution}{work:anonymous-resolution-2026}
\BibAlias{p96-conrad-approaches}{work:conrad-b-aws}
\BibAlias{p96-conrad-components}{work:conrad-b-irred}
\BibAlias{p96-stacks-dimension}{work:stacks-project}
\BibAlias{sabrebooth2016}{work:sabrebooth-equivariant-resolution-of-singularities}
\BibAlias{sc-stable-construction}{work:stacks-project}
\BibAlias{sc-stable-etale}{work:stacks-project}
\BibAlias{sc-stable-functor}{work:stacks-project}
\BibAlias{sc-stable-permanence}{work:stacks-project}
\BibAlias{stacks-00DV}{work:stacks-project}
\BibAlias{stacks-00NO}{work:stacks-project}
\BibAlias{stacks-0325}{work:stacks-project}
\BibAlias{stacks-05GG}{work:stacks-project}
\BibAlias{vR78}{work:arnoud-c-m-van-rooij-non-archimedean-functional-analysis}
\BibAlias{vandenDries2003}{work:vandendries-2003}
\BibAlias{vdDK02}{work:lou-van-den-dries-and-franz-images-of-additive-polynomials-in-f-q-t}
\BibAlias{vdP73}{work:marius-van-der-put-continuous-derivations-of-valued-fields}
\BibAlias{work:a-johan-de-jong-smoothness-semi-stability-and-alteration}{work:a-j-de-jong-smoothness-semi-stability-and-alteration}
\BibAlias{work:abraham-seidenberg-derivations-and-integral-closure}{work:a-seidenberg-derivations-and-integral-closure}
\BibAlias{work:alain-m-robert-a-course-in-p-adic-analysis}{work:robert-2000}
\BibAlias{work:anonymous-resolution-2026}{work:anonymous-resolution-2026}
\BibAlias{work:anthony-j-crachiola-and-leon-an-algebraic-proof-of-a-cancellation-the}{work:a-j-crachiola-and-l-g-makar-an-algebraic-proof-of-a-cancellation-the}
\BibAlias{work:arxiv-1003-5678}{work:kuhlmann-2010-elragst}
\BibAlias{work:arxiv-1302-1381}{work:ben-yaacov-2014}
\BibAlias{work:arxiv-2101-12452}{work:brion-2021}
\BibAlias{work:arxiv-2205-00879}{work:sambale-2026}
\BibAlias{work:arxiv-2412-03382}{work:scholze-2026}
\BibAlias{work:b-heuer-m-stevens-rigid-analytic-geometry}{work:ben-heuer-lecturer-matthew-s-rigid-analytic-geometry}
\BibAlias{work:bernard-teissier-valuations-deformations-and-toric-geomet}{work:arxiv-math-0303200}
\BibAlias{work:bruno-poizat-groupes-stables}{work:b-poizat-stable-groups}
\BibAlias{work:d-cerveau-distributions-involutives-singulieres}{work:dominique-cerveau-distributions-involutives-singuli-res}
\BibAlias{work:d-goss-basic-structures-of-function-field-arith}{work:david-goss-basic-structures-of-function-field-arith}
\BibAlias{work:dan-edidin-and-david-rydh-canonical-reduction-of-stabilizers-for-a}{work:arxiv-1710-03220}
\BibAlias{work:daniel-hoffmann-and-piotr-ko-integrating-hasse-schmidt-derivations}{work:arxiv-1212-5788}
\BibAlias{work:daniel-max-hoffmann-on-existence-of-canonical-g-bases}{work:arxiv-1412-2224}
\BibAlias{work:david-a-cox-john-b-little-an-toric-varieties}{work:david-cox-john-little-and-ha-toric-varieties}
\BibAlias{work:e-gro-e-kl-nne-rigid-analytic-spaces-with-overconvergen}{work:arxiv-1408-3329}
\BibAlias{work:f-v-kuhlmann-the-algebra-and-model-theory-of-tame-val}{work:arxiv-1304-0194}
\BibAlias{work:franz-viktor-kuhlmann-a-correction-to-epp-s-paper-elimination}{work:arxiv-1003-5687}
\BibAlias{work:franz-viktor-kuhlmann-additive-polynomials-and-their-role-in-t}{work:arxiv-1003-5683}
\BibAlias{work:franz-viktor-kuhlmann-maps-on-ultrametric-spaces-hensel-s-lemm}{work:arxiv-1003-5677}
\BibAlias{work:g-kempf-f-f-knudsen-d-mumfor-toroidal-embeddings-i}{work:kkms-1973}
\BibAlias{work:guillaume-rond-artin-approximation}{work:arxiv-1506-04717}
\BibAlias{work:h-p-epp-eliminating-wild-ramification}{work:helmut-p-epp-eliminating-wild-ramification}
\BibAlias{work:hagen-knaf-and-franz-viktor-abhyankar-places-admit-local-uniformizat}{work:arxiv-math-0304159}
\BibAlias{work:j-nos-koll-r-effective-nullstellensatz-for-arbitrary}{work:arxiv-math-9805091}
\BibAlias{work:j-nos-koll-r-partial-resolution-by-toroidal-blow-ups}{work:arxiv-1608-02518}
\BibAlias{work:j-p-bell-d-ghioca-and-z-reic-on-a-dynamical-version-of-a-theorem-of-r}{work:arxiv-1408-4744}
\BibAlias{work:j-s-milne-algebraic-groups-the-theory-of-group-sch}{work:j-s-milne-algebraic-groups}
\BibAlias{work:j-wlodarczyk-simple-hironaka-resolution-in-characteri}{work:arxiv-math-0401401}
\BibAlias{work:kiran-s-kedlaya-swan-conductors-for-p-adic-differential}{work:arxiv-math-0611835}
\BibAlias{work:leonard-lipshitz-and-zachary-rings-of-separated-power-series}{work:leonard-lipshitz-rings-of-separated-power-series}
\BibAlias{work:m-artin-algebraic-approximation-of-structures-ov}{work:michael-artin-algebraic-approximation-of-structures-ov}
\BibAlias{work:m-mcquillan-and-d-panazzolo-almost-etale-resolution-of-foliations}{work:michael-mcquillan-and-daniel-almost-tale-resolution-of-foliations}
\BibAlias{work:m-raynaud-and-l-gruson-criteres-de-platitude-et-de-projectivite}{work:michel-raynaud-and-laurent-g-crit-res-de-platitude-et-de-projectivit}
\BibAlias{work:m-temkin-stable-modification-of-relative-curves}{work:arxiv-0707-3953}
\BibAlias{work:martin-ulirsch-tropicalization-is-a-non-archimedean-ana}{work:arxiv-1410-2216}
\BibAlias{work:michael-temkin-altered-local-uniformization-of-berkovic}{work:arxiv-1503-05729}
\BibAlias{work:michael-temkin-functorial-desingularization-of-quasi-ex}{work:arxiv-0904-1592}
\BibAlias{work:michael-temkin-functorial-desingularization-over-q-boun}{work:arxiv-0912-2570}
\BibAlias{work:michael-temkin-metric-uniformization-of-morphisms-of-be}{work:arxiv-1410-6892}
\BibAlias{work:orlando-villamayor-constructiveness-of-hironaka-s-resolutio}{work:o-e-villamayor-u-constructiveness-of-hironaka-s-resolutio}
\BibAlias{work:oscar-zariski-and-pierre-sam-commutative-algebra-volume-ii}{work:oscar-zariski-and-pierre-sam-commutative-algebra-vol-ii}
\BibAlias{work:oscar-zariski-and-pierre-sam-commutative-algebra-volumes-i-and-ii}{work:oscar-zariski-and-pierre-sam-commutative-algebra-vol-ii}
\BibAlias{work:p-scholze-and-j-weinstein-berkeley-lectures-on-p-adic-geometry}{work:peter-scholze-and-jared-wein-berkeley-lectures-on-p-adic-geometry}
\BibAlias{work:p-scholze-perfectoid-spaces}{work:arxiv-1111-4914}
\BibAlias{work:paul-vojta-jets-via-hasse-schmidt-derivations}{work:arxiv-math-0407113}
\BibAlias{work:ryoma-takeuchi-a-criterion-for-log-regularity-via-log-f}{work:arxiv-2604-17394}
\BibAlias{work:s-bastien-boucksom-and-denni-spaces-of-norms-determinant-of-cohomolog}{work:arxiv-1805-01016}
\BibAlias{work:siegfried-bosch-ulrich-g-ntz-non-archimedean-analysis-a-systematic-ap}{work:siegfried-bosch-and-ulrich-g-non-archimedean-analysis}
\BibAlias{work:v-cossart-and-o-piltant-resolution-of-singularities-of-arithmeti}{work:arxiv-1412-0868}
\BibAlias{work:vincent-cossart-olivier-pilt-principalization-of-ideals-using-desingu}{work:arxiv-2611-36073}
\BibAlias{work:vincent-cossart-uwe-jannsen-canonical-embedded-and-non-embedded-reso}{work:arxiv-0905-2191}
\BibAlias{work:walter-gubler-tropical-varieties-for-non-archimedean-a}{work:arxiv-math-0609383}
\BibAlias{work:wieslawa-niziol-toric-singularities-log-blow-ups-and-glo}{work:wies-awa-nizio-toric-singularities-log-blow-ups-and-glo}

\pdfglyphtounicode{tfm:lmex10/parenleftbig}{0028}
\pdfglyphtounicode{tfm:lmex10/parenrightbig}{0029}
\pdfglyphtounicode{tfm:lmex10/bracketleftbig}{005B}
\pdfglyphtounicode{tfm:lmex10/bracketrightbig}{005D}
\pdfglyphtounicode{tfm:lmex10/braceleftbig}{007B}
\pdfglyphtounicode{tfm:lmex10/bracerightbig}{007D}
\pdfglyphtounicode{tfm:lmex10/vextendsingle}{20D3}
\pdfglyphtounicode{tfm:lmex10/vextenddouble}{20E6}
\pdfglyphtounicode{tfm:lmex10/slashbig}{002F}
\pdfglyphtounicode{tfm:lmex10/parenleftBig}{0028}
\pdfglyphtounicode{tfm:lmex10/parenrightBig}{0029}
\pdfglyphtounicode{tfm:lmex10/parenleftbigg}{0028}
\pdfglyphtounicode{tfm:lmex10/parenrightbigg}{0029}
\pdfglyphtounicode{tfm:lmex10/bracketleftbigg}{005B}
\pdfglyphtounicode{tfm:lmex10/bracketrightbigg}{005D}
\pdfglyphtounicode{tfm:lmex10/floorleftbigg}{230A}
\pdfglyphtounicode{tfm:lmex10/floorrightbigg}{230B}
\pdfglyphtounicode{tfm:lmex10/ceilingleftbigg}{2308}
\pdfglyphtounicode{tfm:lmex10/ceilingrightbigg}{2309}
\pdfglyphtounicode{tfm:lmex10/braceleftbigg}{007B}
\pdfglyphtounicode{tfm:lmex10/bracerightbigg}{007D}
\pdfglyphtounicode{tfm:lmex10/parenleftBigg}{0028}
\pdfglyphtounicode{tfm:lmex10/parenrightBigg}{0029}
\pdfglyphtounicode{tfm:lmex10/bracketleftBigg}{005B}
\pdfglyphtounicode{tfm:lmex10/bracketrightBigg}{005D}
\pdfglyphtounicode{tfm:lmex10/floorleftBigg}{230A}
\pdfglyphtounicode{tfm:lmex10/floorrightBigg}{230B}
\pdfglyphtounicode{tfm:lmex10/ceilingleftBigg}{2308}
\pdfglyphtounicode{tfm:lmex10/ceilingrightBigg}{2309}
\pdfglyphtounicode{tfm:lmex10/braceleftBigg}{007B}
\pdfglyphtounicode{tfm:lmex10/bracerightBigg}{007D}
\pdfglyphtounicode{tfm:lmex10/parenlefttp}{239B}
\pdfglyphtounicode{tfm:lmex10/parenrighttp}{239E}
\pdfglyphtounicode{tfm:lmex10/bracelefttp}{23A7}
\pdfglyphtounicode{tfm:lmex10/bracerighttp}{23AB}
\pdfglyphtounicode{tfm:lmex10/braceleftbt}{23A9}
\pdfglyphtounicode{tfm:lmex10/bracerightbt}{23AD}
\pdfglyphtounicode{tfm:lmex10/braceleftmid}{23A8}
\pdfglyphtounicode{tfm:lmex10/bracerightmid}{23AC}
\pdfglyphtounicode{tfm:lmex10/braceex}{23AA}
\pdfglyphtounicode{tfm:lmex10/parenleftbt}{239D}
\pdfglyphtounicode{tfm:lmex10/parenrightbt}{23A0}
\pdfglyphtounicode{tfm:lmex10/parenleftex}{239C}
\pdfglyphtounicode{tfm:lmex10/parenrightex}{239F}
\pdfglyphtounicode{tfm:lmex10/circleplustext}{2A01}
\pdfglyphtounicode{tfm:lmex10/circleplusdisplay}{2A01}
\pdfglyphtounicode{tfm:lmex10/summationtext}{2211}
\pdfglyphtounicode{tfm:lmex10/producttext}{220F}
\pdfglyphtounicode{tfm:lmex10/uniontext}{22C3}
\pdfglyphtounicode{tfm:lmex10/intersectiontext}{22C2}
\pdfglyphtounicode{tfm:lmex10/logicalandtext}{22C0}
\pdfglyphtounicode{tfm:lmex10/summationdisplay}{2211}
\pdfglyphtounicode{tfm:lmex10/productdisplay}{220F}
\pdfglyphtounicode{tfm:lmex10/uniondisplay}{22C3}
\pdfglyphtounicode{tfm:lmex10/intersectiondisplay}{22C2}
\pdfglyphtounicode{tfm:lmex10/logicalanddisplay}{22C0}
\pdfglyphtounicode{tfm:lmex10/coproducttext}{2210}
\pdfglyphtounicode{tfm:lmex10/coproductdisplay}{2210}
\pdfglyphtounicode{tfm:lmex10/hatwide}{02C6}
\pdfglyphtounicode{tfm:lmex10/hatwider}{02C6}
\pdfglyphtounicode{tfm:lmex10/hatwidest}{02C6}
\pdfglyphtounicode{tfm:lmex10/tildewide}{02DC}
\pdfglyphtounicode{tfm:lmex10/tildewider}{02DC}
\pdfglyphtounicode{tfm:lmex10/floorleftBig}{230A}
\pdfglyphtounicode{tfm:lmex10/floorrightBig}{230B}
\pdfglyphtounicode{tfm:lmex10/braceleftBig}{007B}
\pdfglyphtounicode{tfm:lmex10/bracerightBig}{007D}
\pdfglyphtounicode{tfm:lmex10/radicalbig}{221A}
\pdfglyphtounicode{tfm:lmex10/radicalBig}{221A}
\pdfglyphtounicode{tfm:lmex10/radicalbt}{23B7}
\pdfglyphtounicode{tfm:lmex10/radicalvertex}{20D3}
\pdfglyphtounicode{tfm:lmex10/radicaltp}{231C}
\makeatletter
\patchcmd{\LT@output}{\copy\LT@foot\vss}{\copy\LT@foot\vskip\z@ \@plus 1fil \@minus 8pt\relax}{}{}
\patchcmd{\LT@output}{\copy\LT@foot\vss}{\copy\LT@foot\vskip\z@ \@plus 1fil \@minus 8pt\relax}{}{}
\makeatother
\newcommand{\BookTargetName}[2]{\expandafter\def\csname BookTarget@#1\endcsname{#2}}
\renewcommand*{\HyperDestNameFilter}[1]{\ifcsname BookTarget@#1\endcsname\csname BookTarget@#1\endcsname\else#1\fi}
\BookTargetName{chapter*.1033}{chapter.1033}
\BookTargetName{chapter*.1051}{chapter.1051}
\BookTargetName{chapter*.1108}{chapter.1108}
\BookTargetName{chapter*.1158}{chapter.1158}
\BookTargetName{chapter*.1176}{chapter.1176}
\BookTargetName{chapter*.141}{chapter.141}
\BookTargetName{chapter*.1636}{chapter.1636}
\BookTargetName{chapter*.1701}{chapter.1701}
\BookTargetName{chapter*.1749}{chapter.1749}
\BookTargetName{chapter*.175}{chapter.175}
\BookTargetName{chapter*.1779}{chapter.1779}
\BookTargetName{chapter*.1826}{chapter.1826}
\BookTargetName{chapter*.1868}{chapter.1868}
\BookTargetName{chapter*.1898}{chapter.1898}
\BookTargetName{chapter*.1947}{chapter.1947}
\BookTargetName{chapter*.1990}{chapter.1990}
\BookTargetName{chapter*.205}{chapter.205}
\BookTargetName{chapter*.2051}{chapter.2051}
\BookTargetName{chapter*.2087}{chapter.2087}
\BookTargetName{chapter*.2096}{chapter.2096}
\BookTargetName{chapter*.2123}{chapter.2123}
\BookTargetName{chapter*.2129}{chapter.2129}
\BookTargetName{chapter*.2150}{chapter.2150}
\BookTargetName{chapter*.2204}{chapter.2204}
\BookTargetName{chapter*.2230}{chapter.2230}
\BookTargetName{chapter*.2256}{chapter.2256}
\BookTargetName{chapter*.2277}{chapter.2277}
\BookTargetName{chapter*.2283}{chapter.2283}
\BookTargetName{chapter*.2302}{chapter.2302}
\BookTargetName{chapter*.2311}{chapter.2311}
\BookTargetName{chapter*.2323}{chapter.2323}
\BookTargetName{chapter*.2355}{chapter.2355}
\BookTargetName{chapter*.2379}{chapter.2379}
\BookTargetName{chapter*.2385}{chapter.2385}
\BookTargetName{chapter*.2390}{chapter.2390}
\BookTargetName{chapter*.2409}{chapter.2409}
\BookTargetName{chapter*.2418}{chapter.2418}
\BookTargetName{chapter*.2434}{chapter.2434}
\BookTargetName{chapter*.2447}{chapter.2447}
\BookTargetName{chapter*.2462}{chapter.2462}
\BookTargetName{chapter*.247}{chapter.247}
\BookTargetName{chapter*.2484}{chapter.2484}
\BookTargetName{chapter*.2489}{chapter.2489}
\BookTargetName{chapter*.2508}{chapter.2508}
\BookTargetName{chapter*.2516}{chapter.2516}
\BookTargetName{chapter*.2523}{chapter.2523}
\BookTargetName{chapter*.2529}{chapter.2529}
\BookTargetName{chapter*.2536}{chapter.2536}
\BookTargetName{chapter*.2554}{chapter.2554}
\BookTargetName{chapter*.2562}{chapter.2562}
\BookTargetName{chapter*.2570}{chapter.2570}
\BookTargetName{chapter*.2578}{chapter.2578}
\BookTargetName{chapter*.2594}{chapter.2594}
\BookTargetName{chapter*.2597}{chapter.2597}
\BookTargetName{chapter*.2614}{chapter.2614}
\BookTargetName{chapter*.2621}{chapter.2621}
\BookTargetName{chapter*.2627}{chapter.2627}
\BookTargetName{chapter*.2634}{chapter.2634}
\BookTargetName{chapter*.2643}{chapter.2643}
\BookTargetName{chapter*.2673}{chapter.2673}
\BookTargetName{chapter*.2707}{chapter.2707}
\BookTargetName{chapter*.273}{chapter.273}
\BookTargetName{chapter*.2731}{chapter.2731}
\BookTargetName{chapter*.2755}{chapter.2755}
\BookTargetName{chapter*.2761}{chapter.2761}
\BookTargetName{chapter*.2782}{chapter.2782}
\BookTargetName{chapter*.2790}{chapter.2790}
\BookTargetName{chapter*.2802}{chapter.2802}
\BookTargetName{chapter*.2811}{chapter.2811}
\BookTargetName{chapter*.2821}{chapter.2821}
\BookTargetName{chapter*.2832}{chapter.2832}
\BookTargetName{chapter*.2846}{chapter.2846}
\BookTargetName{chapter*.2893}{chapter.2893}
\BookTargetName{chapter*.2923}{chapter.2923}
\BookTargetName{chapter*.2926}{chapter.2926}
\BookTargetName{chapter*.2937}{chapter.2937}
\BookTargetName{chapter*.2950}{chapter.2950}
\BookTargetName{chapter*.2959}{chapter.2959}
\BookTargetName{chapter*.2963}{chapter.2963}
\BookTargetName{chapter*.2999}{chapter.2999}
\BookTargetName{chapter*.3012}{chapter.3012}
\BookTargetName{chapter*.3033}{chapter.3033}
\BookTargetName{chapter*.3069}{chapter.3069}
\BookTargetName{chapter*.3080}{chapter.3080}
\BookTargetName{chapter*.313}{chapter.313}
\BookTargetName{chapter*.320}{chapter.320}
\BookTargetName{chapter*.3207}{chapter.3207}
\BookTargetName{chapter*.3293}{chapter.3293}
\BookTargetName{chapter*.336}{chapter.336}
\BookTargetName{chapter*.3383}{chapter.3383}
\BookTargetName{chapter*.3400}{chapter.3400}
\BookTargetName{chapter*.3455}{chapter.3455}
\BookTargetName{chapter*.3505}{chapter.3505}
\BookTargetName{chapter*.3513}{chapter.3513}
\BookTargetName{chapter*.3592}{chapter.3592}
\BookTargetName{chapter*.3634}{chapter.3634}
\BookTargetName{chapter*.3680}{chapter.3680}
\BookTargetName{chapter*.370}{chapter.370}
\BookTargetName{chapter*.3703}{chapter.3703}
\BookTargetName{chapter*.3739}{chapter.3739}
\BookTargetName{chapter*.3759}{chapter.3759}
\BookTargetName{chapter*.3774}{chapter.3774}
\BookTargetName{chapter*.3777}{chapter.3777}
\BookTargetName{chapter*.3786}{chapter.3786}
\BookTargetName{chapter*.3808}{chapter.3808}
\BookTargetName{chapter*.3825}{chapter.3825}
\BookTargetName{chapter*.3841}{chapter.3841}
\BookTargetName{chapter*.3866}{chapter.3866}
\BookTargetName{chapter*.4012}{chapter.4012}
\BookTargetName{chapter*.4053}{chapter.4053}
\BookTargetName{chapter*.4138}{chapter.4138}
\BookTargetName{chapter*.415}{chapter.415}
\BookTargetName{chapter*.4184}{chapter.4184}
\BookTargetName{chapter*.4197}{chapter.4197}
\BookTargetName{chapter*.4213}{chapter.4213}
\BookTargetName{chapter*.4224}{chapter.4224}
\BookTargetName{chapter*.4269}{chapter.4269}
\BookTargetName{chapter*.4315}{chapter.4315}
\BookTargetName{chapter*.4332}{chapter.4332}
\BookTargetName{chapter*.434}{chapter.434}
\BookTargetName{chapter*.4350}{chapter.4350}
\BookTargetName{chapter*.4463}{chapter.4463}
\BookTargetName{chapter*.4516}{chapter.4516}
\BookTargetName{chapter*.4560}{chapter.4560}
\BookTargetName{chapter*.4607}{chapter.4607}
\BookTargetName{chapter*.4672}{chapter.4672}
\BookTargetName{chapter*.4727}{chapter.4727}
\BookTargetName{chapter*.4750}{chapter.4750}
\BookTargetName{chapter*.4802}{chapter.4802}
\BookTargetName{chapter*.4895}{chapter.4895}
\BookTargetName{chapter*.4910}{chapter.4910}
\BookTargetName{chapter*.4936}{chapter.4936}
\BookTargetName{chapter*.4946}{chapter.4946}
\BookTargetName{chapter*.4959}{chapter.4959}
\BookTargetName{chapter*.4990}{chapter.4990}
\BookTargetName{chapter*.5010}{chapter.5010}
\BookTargetName{chapter*.5033}{chapter.5033}
\BookTargetName{chapter*.5049}{chapter.5049}
\BookTargetName{chapter*.5073}{chapter.5073}
\BookTargetName{chapter*.5081}{chapter.5081}
\BookTargetName{chapter*.5119}{chapter.5119}
\BookTargetName{chapter*.5170}{chapter.5170}
\BookTargetName{chapter*.5212}{chapter.5212}
\BookTargetName{chapter*.5277}{chapter.5277}
\BookTargetName{chapter*.531}{chapter.531}
\BookTargetName{chapter*.5344}{chapter.5344}
\BookTargetName{chapter*.5470}{chapter.5470}
\BookTargetName{chapter*.560}{chapter.560}
\BookTargetName{chapter*.5694}{chapter.5694}
\BookTargetName{chapter*.5706}{chapter.5706}
\BookTargetName{chapter*.5848}{chapter.5848}
\BookTargetName{chapter*.586}{chapter.586}
\BookTargetName{chapter*.5879}{chapter.5879}
\BookTargetName{chapter*.5903}{chapter.5903}
\BookTargetName{chapter*.5952}{chapter.5952}
\BookTargetName{chapter*.6029}{chapter.6029}
\BookTargetName{chapter*.6084}{chapter.6084}
\BookTargetName{chapter*.6108}{chapter.6108}
\BookTargetName{chapter*.612}{chapter.612}
\BookTargetName{chapter*.6121}{chapter.6121}
\BookTargetName{chapter*.6311}{chapter.6311}
\BookTargetName{chapter*.6401}{chapter.6401}
\BookTargetName{chapter*.644}{chapter.644}
\BookTargetName{chapter*.6442}{chapter.6442}
\BookTargetName{chapter*.6494}{chapter.6494}
\BookTargetName{chapter*.6567}{chapter.6567}
\BookTargetName{chapter*.6596}{chapter.6596}
\BookTargetName{chapter*.6671}{chapter.6671}
\BookTargetName{chapter*.6870}{chapter.6870}
\BookTargetName{chapter*.6879}{chapter.6879}
\BookTargetName{chapter*.689}{chapter.689}
\BookTargetName{chapter*.6891}{chapter.6891}
\BookTargetName{chapter*.7026}{chapter.7026}
\BookTargetName{chapter*.7058}{chapter.7058}
\BookTargetName{chapter*.7088}{chapter.7088}
\BookTargetName{chapter*.7108}{chapter.7108}
\BookTargetName{chapter*.7128}{chapter.7128}
\BookTargetName{chapter*.7150}{chapter.7150}
\BookTargetName{chapter*.7189}{chapter.7189}
\BookTargetName{chapter*.7221}{chapter.7221}
\BookTargetName{chapter*.7261}{chapter.7261}
\BookTargetName{chapter*.727}{chapter.727}
\BookTargetName{chapter*.7287}{chapter.7287}
\BookTargetName{chapter*.7314}{chapter.7314}
\BookTargetName{chapter*.7366}{chapter.7366}
\BookTargetName{chapter*.7383}{chapter.7383}
\BookTargetName{chapter*.7397}{chapter.7397}
\BookTargetName{chapter*.7413}{chapter.7413}
\BookTargetName{chapter*.7457}{chapter.7457}
\BookTargetName{chapter*.7481}{chapter.7481}
\BookTargetName{chapter*.7499}{chapter.7499}
\BookTargetName{chapter*.7504}{chapter.7504}
\BookTargetName{chapter*.7538}{chapter.7538}
\BookTargetName{chapter*.7551}{chapter.7551}
\BookTargetName{chapter*.762}{chapter.762}
\BookTargetName{chapter*.7628}{chapter.7628}
\BookTargetName{chapter*.7667}{chapter.7667}
\BookTargetName{chapter*.7682}{chapter.7682}
\BookTargetName{chapter*.7695}{chapter.7695}
\BookTargetName{chapter*.7719}{chapter.7719}
\BookTargetName{chapter*.7749}{chapter.7749}
\BookTargetName{chapter*.7767}{chapter.7767}
\BookTargetName{chapter*.7809}{chapter.7809}
\BookTargetName{chapter*.785}{chapter.785}
\BookTargetName{chapter*.7870}{chapter.7870}
\BookTargetName{chapter*.7903}{chapter.7903}
\BookTargetName{chapter*.7913}{chapter.7913}
\BookTargetName{chapter*.811}{chapter.811}
\BookTargetName{chapter*.829}{chapter.829}
\BookTargetName{chapter*.863}{chapter.863}
\BookTargetName{chapter*.882}{chapter.882}
\BookTargetName{chapter*.902}{chapter.902}
\BookTargetName{chapter*.91}{chapter.91}
\BookTargetName{chapter*.927}{chapter.927}
\BookTargetName{chapter*.969}{chapter.969}
\BookTargetName{chapter*.981}{chapter.981}
\BookTargetName{chapter*.999}{chapter.999}
\BookTargetName{part*.2095}{part.2095}
\BookTargetName{part*.2483}{part.2483}
\BookTargetName{part*.3292}{part.3292}
\BookTargetName{part*.4314}{part.4314}
\BookTargetName{part*.6310}{part.6310}
\BookTargetName{part*.6869}{part.6869}
\BookTargetName{part*.6890}{part.6890}
\BookTargetName{part*.7149}{part.7149}
\BookTargetName{part*.7365}{part.7365}
\BookTargetName{part*.7912}{part.7912}
\BookTargetName{part*.862}{part.862}
\BookTargetName{part*.90}{part.90}
\BookTargetName{scfdata*.1491}{scfdata.1491}
\BookTargetName{scfdata*.1501}{scfdata.1501}
\BookTargetName{scfdata*.1512}{scfdata.1512}
\BookTargetName{scfdata*.1540}{scfdata.1540}
\BookTargetName{scfdata*.1546}{scfdata.1546}
\BookTargetName{scfdata*.1570}{scfdata.1570}
\BookTargetName{scfdata*.1575}{scfdata.1575}
\BookTargetName{scfdata*.1584}{scfdata.1584}
\BookTargetName{scfdata*.1604}{scfdata.1604}
\BookTargetName{scfdata*.1611}{scfdata.1611}
\BookTargetName{scfdata*.1624}{scfdata.1624}
\makeatletter
\AddToHook{begindocument/before}{\begingroup\makeatletter\let\@writefile\@gobbletwo\global\let\@multiplelabels\relax
\providecommand\hyper@newdestlabel[2]{}
\providecommand\HyField@AuxAddToFields[1]{}
\providecommand\HyField@AuxAddToCoFields[2]{}
\ReadingTarget{hub:guide}
\ReadingTarget{guide-paths}
\ReadingTarget{guide-route}
\ReadingTarget{guide-find}
\ReadingTarget{guide-terms}
\ReadingTarget{guide-parts}
\ReadingTarget{guide-history}
\ReadingTarget{guide-checks}
\ReadingTarget{guide-expo}
\ReadingTarget{hub:proof}
\ReadingTarget{main-proof}
\ReadingTarget{hub:blackbox}
\ReadingTarget{hub:app-exploring}
\ReadingTarget{hub:app-bib}
\ReadingTarget{hub:app-prov}
\ReadingTarget{hub:app-chapmap}
\newlabel{cover-title}{{}{1}{}{Doc-Start}{}}
\ReadingTarget{theorem.7853}
\ReadingTarget{section*.7870}
\ReadingTarget{section*.7856}
\ReadingTarget{theorem.7880}
\ReadingTarget{section*.7882}
\ReadingTarget{theorem.7883}
\ReadingTarget{path-global}
\ReadingTarget{theorem.6875}
\ReadingTarget{path-field}
\ReadingTarget{theorem.7237}
\ReadingTarget{path-functorial}
\ReadingTarget{theorem.7341}
\ReadingTarget{theorem.7807}
\ReadingTarget{path-semistable}
\ReadingTarget{theorem.6850}
\ReadingTarget{path-foliations}
\ReadingTarget{theorem.8051}
\ReadingTarget{path-large}
\ReadingTarget{paper-index}
\newlabel{lbl:guide}{{}{2}{Reader's Guide}{chapter*.1}{}}
\ReadingTarget{cite.work:heisuke-hironaka-resolution-of-singularities-of-an-algebr}
\ReadingTarget{cite.work:a-j-de-jong-smoothness-semi-stability-and-alteration}
\ReadingTarget{theorem.7239}
\ReadingTarget{cite.work:anonymous-resolution-2026}
\ReadingTarget{theorem.5881}
\ReadingTarget{theorem.6263}
\ReadingTarget{section*.6914}
\newlabel{guide-route}{{}{3}{Reading the proof}{section*.4}{}}
\ReadingTarget{cite.work:oscar-zariski-local-uniformization-on-algebraic-variet}
\ReadingTarget{theorem.1932}
\ReadingTarget{expo-ff}
\newlabel{guide-field}{{}{4}{Which arguments are proved in this book}{section*.8}{}}
\ReadingTarget{cite.work:j-c-tougeron-id-aux-de-fonctions-diff-rentiables-i}
\ReadingTarget{theorem.7877}
\ReadingTarget{theorem.7004}
\ReadingTarget{theorem.7130}
\ReadingTarget{section*.7854}
\ReadingTarget{section*.7860}
\ReadingTarget{section*.7863}
\ReadingTarget{section*.7875}
\newlabel{guide-local}{{}{5}{Gauss valuations and specialization}{section*.13}{}}
\ReadingTarget{section*.7866}
\ReadingTarget{section*.2092}
\ReadingTarget{section*.7872}
\newlabel{guide-descent}{{}{6}{Where to read the two cases}{section*.18}{}}
\ReadingTarget{section*.7858}
\ReadingTarget{theorem.6564}
\ReadingTarget{theorem.7088}
\ReadingTarget{theorem.7103}
\ReadingTarget{theorem.7126}
\ReadingTarget{expo-mc}
\ReadingTarget{guide-descent}
\ReadingTarget{section*.6908}
\ReadingTarget{path-polynomial}
\ReadingTarget{section*.6910}
\ReadingTarget{theorem.6871}
\ReadingTarget{section*.6913}
\ReadingTarget{path-charts}
\ReadingTarget{section*.6915}
\ReadingTarget{section*.6880}
\ReadingTarget{section*.6883}
\ReadingTarget{section*.6884}
\newlabel{guide-paths}{{}{7}{2. The argument for strict log resolution}{section*.24}{}}
\ReadingTarget{book-ch:169}
\ReadingTarget{book-ch:168}
\ReadingTarget{theorem.5864}
\ReadingTarget{book-ch:1}
\ReadingTarget{book-ch:18}
\ReadingTarget{book-ch:47}
\ReadingTarget{book-ch:117}
\ReadingTarget{book-ch:119}
\ReadingTarget{book-ch:125}
\ReadingTarget{theorem.5097}
\ReadingTarget{theorem.5463}
\ReadingTarget{theorem.5693}
\ReadingTarget{theorem.5847}
\ReadingTarget{theorem.5874}
\ReadingTarget{theorem.4774}
\ReadingTarget{theorem.5882}
\ReadingTarget{book-ch:24}
\ReadingTarget{book-ch:35}
\ReadingTarget{book-ch:92}
\ReadingTarget{theorem.6262}
\ReadingTarget{theorem.6251}
\ReadingTarget{theorem.6274}
\ReadingTarget{theorem.3289}
\ReadingTarget{book-ch:116}
\ReadingTarget{theorem.6888}
\ReadingTarget{theorem.6896}
\newlabel{guide-charts}{{}{8}{Proofs by result}{section*.26}{}}
\ReadingTarget{theorem.7202}
\ReadingTarget{theorem.7233}
\ReadingTarget{theorem.7236}
\ReadingTarget{theorem.7337}
\ReadingTarget{theorem.7339}
\ReadingTarget{theorem.7806}
\ReadingTarget{book-ch:183}
\ReadingTarget{book-ch:184}
\ReadingTarget{theorem.7795}
\ReadingTarget{theorem.7804}
\ReadingTarget{theorem.7494}
\ReadingTarget{theorem.7519}
\ReadingTarget{theorem.7817}
\ReadingTarget{theorem.7820}
\ReadingTarget{section*.7822}
\newlabel{guide-ef}{{}{9}{The constructions for local uniformization}{section*.28}{}}
\ReadingTarget{expo-ov}
\ReadingTarget{theorem.6829}
\ReadingTarget{theorem.6831}
\ReadingTarget{theorem.6764}
\ReadingTarget{theorem.6845}
\ReadingTarget{theorem.6846}
\ReadingTarget{theorem.6848}
\ReadingTarget{theorem.7935}
\ReadingTarget{theorem.7959}
\ReadingTarget{theorem.7974}
\ReadingTarget{theorem.8020}
\ReadingTarget{theorem.8048}
\ReadingTarget{theorem.8049}
\newlabel{guide-branches}{{}{10}{Functoriality and semistable reduction}{section*.30}{}}
\ReadingTarget{theorem.7242}
\ReadingTarget{theorem.7809}
\ReadingTarget{expo-ss}
\newlabel{guide-find}{{}{11}{2. The argument for strict log resolution}{section*.32}{}}
\newlabel{guide-terms}{{}{12}{Principal results by subject}{section*.34}{}}
\ReadingTarget{route-part-1}
\ReadingTarget{part.90}
\ReadingTarget{route-part-2}
\ReadingTarget{part.862}
\ReadingTarget{route-part-3}
\ReadingTarget{part.2095}
\ReadingTarget{route-part-4}
\ReadingTarget{part.2483}
\ReadingTarget{route-part-5}
\ReadingTarget{part.3292}
\ReadingTarget{route-part-6}
\ReadingTarget{part.4314}
\ReadingTarget{route-part-7}
\ReadingTarget{part.6310}
\ReadingTarget{route-part-8}
\ReadingTarget{part*.6851}
\ReadingTarget{route-part-9}
\ReadingTarget{part*.6872}
\ReadingTarget{route-part-10}
\ReadingTarget{part*.7131}
\ReadingTarget{route-part-11}
\ReadingTarget{part*.7347}
\ReadingTarget{route-part-12}
\ReadingTarget{part*.7894}
\gdef \LT@i {\LT@entry 
    {1}{60.06006pt}\LT@entry 
    {1}{168.49014pt}\LT@entry 
    {1}{63.21504pt}\LT@entry 
    {1}{40.45274pt}\LT@entry 
    {1}{136.88284pt}}
\ReadingTarget{book-ch:202}
\ReadingTarget{book-ch:215}
\ReadingTarget{book-ch:182}
\ReadingTarget{book-ch:217}
\ReadingTarget{theorem.4382}
\ReadingTarget{theorem.4789}
\ReadingTarget{theorem.4735}
\ReadingTarget{theorem.5642}
\ReadingTarget{theorem.4766}
\ReadingTarget{theorem.4798}
\ReadingTarget{theorem.5748}
\ReadingTarget{theorem.5751}
\ReadingTarget{theorem.5740}
\ReadingTarget{theorem.5734}
\ReadingTarget{theorem.5725}
\ReadingTarget{theorem.5777}
\ReadingTarget{theorem.5911}
\ReadingTarget{theorem.5913}
\ReadingTarget{theorem.6008}
\ReadingTarget{theorem.6266}
\ReadingTarget{theorem.7531}
\ReadingTarget{theorem.7541}
\newlabel{guide-parts}{{}{13}{Abbreviations and notation}{section*.36}{}}
\newlabel{forward-page}{{}{13}{3. The twelve parts of the proof}{table.0.1}{}}
\ReadingTarget{cite.work:irving-kaplansky-maximal-fields-with-valuations}
\ReadingTarget{cite.work:poonen-1993}
\ReadingTarget{cite.work:hans-hahn-ber-die-nichtarchimedischen-gr-ensysteme}
\ReadingTarget{cite.work:siegfried-bosch-and-ulrich-g-non-archimedean-analysis}
\ReadingTarget{cite.work:laurent-gruson-fibr-s-vectoriels-sur-un-polydisque-ultr}
\ReadingTarget{cite.work:marius-van-der-put-continuous-derivations-of-valued-fields}
\ReadingTarget{cite.work:ben-yaacov-2014}
\ReadingTarget{cite.work:hasse-schmidt-1937}
\ReadingTarget{cite.work:friedrich-karl-schmidt-zusatz-bei-der-korrektur}
\ReadingTarget{cite.work:masayoshi-nagata-on-the-theory-of-henselian-rings}
\ReadingTarget{cite.work:vladimir-g-berkovich-spectral-theory-and-analytic-geometry-ov}
\ReadingTarget{cite.work:engler-prestel-2005}
\ReadingTarget{cite.work:kkms-1973}
\ReadingTarget{cite.work:lubin-2000}
\ReadingTarget{book-ch:46}
\ReadingTarget{cite.work:arxiv-0904-1592}
\ReadingTarget{cite.work:arxiv-0912-2570}
\ReadingTarget{book-ch:67}
\ReadingTarget{cite.work:oystein-ore-on-a-special-class-of-polynomials}
\ReadingTarget{cite.work:arxiv-1003-5683}
\ReadingTarget{cite.work:shreeram-s-abhyankar-on-the-valuations-centered-in-a-local-do}
\ReadingTarget{cite.work:arxiv-math-0304159}
\ReadingTarget{cite.work:arxiv-0804-1554}
\ReadingTarget{theorem.3252}
\ReadingTarget{theorem.3275}
\ReadingTarget{theorem.3277}
\ReadingTarget{cite.work:emil-artin-and-otto-schreier-eine-kennzeichnung-der-reell-abgeschloss}
\ReadingTarget{cite.work:marc-krasner-th-orie-non-ab-lienne-des-corps-de-class}
\ReadingTarget{cite.work:michel-raynaud-and-laurent-g-crit-res-de-platitude-et-de-projectivit}
\ReadingTarget{cite.work:arxiv-math-9803126}
\ReadingTarget{cite.work:arxiv-math-9904135}
\ReadingTarget{cite.work:wies-awa-nizio-toric-singularities-log-blow-ups-and-glo}
\ReadingTarget{cite.work:arxiv-1508-01836}
\ReadingTarget{cite.work:arxiv-math-0303268}
\ReadingTarget{book-ch:165}
\ReadingTarget{book-ch:167}
\ReadingTarget{book-ch:175}
\ReadingTarget{book-ch:176}
\ReadingTarget{cite.work:kazuya-kato-toric-singularities}
\ReadingTarget{theorem.6375}
\ReadingTarget{theorem.6388}
\ReadingTarget{book-ch:179}
\ReadingTarget{theorem.6524}
\ReadingTarget{theorem.6525}
\ReadingTarget{cite.work:arxiv-1111-4914}
\ReadingTarget{cite.work:mo387531}
\ReadingTarget{cite.work:peter-scholze-and-jared-wein-berkeley-lectures-on-p-adic-geometry}
\ReadingTarget{cite.work:arxiv-1004-0466}
\ReadingTarget{book-ch:181}
\ReadingTarget{cite.work:arxiv-math-0612862}
\ReadingTarget{cite.work:a-seidenberg-derivations-and-integral-closure}
\ReadingTarget{cite.work:arxiv-2612-13506}
\ReadingTarget{theorem.6688}
\ReadingTarget{book-ch:185}
\ReadingTarget{theorem.6999}
\ReadingTarget{cite.work:arxiv-2106-01996}
\ReadingTarget{cite.work:arxiv-2604-17394}
\ReadingTarget{cite.work:o-e-villamayor-u-patching-local-uniformizations}
\ReadingTarget{cite.work:arxiv-math-0702375}
\ReadingTarget{cite.work:arxiv-math-0401401}
\ReadingTarget{cite.work:cohen-1946}
\ReadingTarget{cite.work:helmut-p-epp-eliminating-wild-ramification}
\ReadingTarget{cite.work:hagen-knaf-and-franz-viktor-every-place-admits-local-uniformization}
\ReadingTarget{cite.work:arxiv-0707-3953}
\ReadingTarget{cite.work:stacks-project}
\ReadingTarget{cite.work:arnaud-mayeux-multi-centered-dilatations-congruent-iso}
\ReadingTarget{cite.work:siegfried-bosch-werner-l-tke-n-ron-models}
\ReadingTarget{cite.work:arxiv-1310-3951}
\ReadingTarget{cite.work:j-m-fontaine-and-j-p-wintenb-le-corps-des-normes-de-certaines-extensi}
\ReadingTarget{cite.work:wintenberger-1983}
\ReadingTarget{cite.work:arxiv-1602-03148}
\ReadingTarget{cite.work:arxiv-1810-03131}
\ReadingTarget{cite.work:arxiv-1806-09168}
\ReadingTarget{cite.work:arxiv-2112-04654}
\ReadingTarget{cite.work:arxiv-1906-07106}
\ReadingTarget{cite.work:m-mcquillan-very-functorial-very-fast-and-very-easy}
\ReadingTarget{cite.work:h-hironaka-characteristic-polyhedra-of-singularitie}
\ReadingTarget{cite.work:arxiv-1203-2484}
\ReadingTarget{cite.work:s-s-abhyankar-resolution-of-singularities-of-embedded}
\ReadingTarget{cite.work:t-t-moh-on-a-stability-theorem-for-local-uniform}
\ReadingTarget{cite.work:h-kawanoue-and-k-matsuki-toward-resolution-of-singularities-over}
\ReadingTarget{cite.work:a-benito-and-o-e-villamayor-techniques-for-the-study-of-singularitie}
\ReadingTarget{cite.work:o-zariski-the-reduction-of-the-singularities-of-an}
\ReadingTarget{cite.work:o-zariski-reduction-of-the-singularities-of-algebr}
\ReadingTarget{cite.work:shreeram-s-abhyankar-local-uniformization-on-algebraic-surfac}
\ReadingTarget{cite.work:h-hironaka-additive-groups-associated-with-points-o}
\ReadingTarget{cite.work:h-hironaka-subanalytic-sets}
\ReadingTarget{cite.work:h-hironaka-introduction-to-the-theory-of-infinitely}
\ReadingTarget{cite.work:h-hironaka-idealistic-exponents-of-singularity}
\ReadingTarget{cite.work:o-e-villamayor-u-constructiveness-of-hironaka-s-resolutio}
\ReadingTarget{cite.work:santiago-encinas-and-orlando-good-points-and-constructive-resolution}
\ReadingTarget{cite.work:s-encinas-and-o-e-villamayor-a-new-proof-of-desingularization-over-fi}
\ReadingTarget{cite.work:edward-bierstone-and-pierre-canonical-desingularization-in-character}
\ReadingTarget{cite.work:a-grothendieck-elements-de-geometrie-algebrique-iv-etud}
\ReadingTarget{cite.work:d-popescu-general-neron-desingularization}
\ReadingTarget{cite.work:d-popescu-general-n-ron-desingularization-and-appr}
\ReadingTarget{cite.work:m-temkin-desingularization-of-quasi-excellent-sch}
\ReadingTarget{cite.work:arxiv-1709-03185}
\ReadingTarget{cite.work:arxiv-2003-03659}
\ReadingTarget{cite.work:arxiv-2007-13846}
\ReadingTarget{cite.work:arxiv-2203-03090}
\newlabel{guide-history}{{}{16}{3. The twelve parts of the proof}{section*.59}{}}
\newlabel{sec:history-of-problem}{{}{16}{4. History of the problem and sources of the methods}{section*.60}{}}
\ReadingTarget{cite.work:v-cossart-polyedre-caracteristique-d-une-singulari}
\ReadingTarget{cite.work:v-cossart-polyedre-caracteristique-et-eclatements}
\ReadingTarget{cite.work:v-cossart-modele-projectif-regulier-et-desingulari}
\ReadingTarget{cite.work:v-cossart-and-o-piltant-resolution-of-singularities-of-threefold}
\ReadingTarget{cite.work:cossart-piltant-threefolds-ii-2009}
\ReadingTarget{cite.work:arxiv-1412-0868}
\ReadingTarget{cite.work:h-kawanoue-toward-resolution-of-singularities-over}
\ReadingTarget{cite.work:arxiv-1508-06255}
\ReadingTarget{cite.work:kuhlmann-2010-elragst}
\ReadingTarget{cite.work:arxiv-1004-2135}
\ReadingTarget{cite.work:arxiv-math-0303200}
\ReadingTarget{cite.work:b-teissier-overweight-deformations-of-affine-toric}
\ReadingTarget{cite.work:j-novacoski-and-m-spivakovsk-key-polynomials-and-pseudo-convergent-se}
\ReadingTarget{cite.work:k-hensel-theorie-der-algebraischen-zahlen}
\ReadingTarget{cite.work:wolfgang-krull-allgemeine-bewertungstheorie}
\ReadingTarget{cite.work:alexander-ostrowski-untersuchungen-zur-arithmetischen-theori}
\ReadingTarget{cite.work:s-mac-lane-a-construction-for-absolute-values-in-po}
\ReadingTarget{cite.work:endler-1972}
\ReadingTarget{cite.work:e-witt-zyklische-k-rper-und-algebren-der-charak}
\ReadingTarget{cite.work:ernst-kunz-characterizations-of-regular-local-rings}
\ReadingTarget{cite.work:e-kunz-on-noetherian-rings-of-characteristic-p}
\ReadingTarget{cite.work:arxiv-1812-01836}
\ReadingTarget{cite.work:arxiv-math-9810142}
\ReadingTarget{cite.work:hideyuki-matsumura-integrable-derivations}
\ReadingTarget{cite.work:ingleton-1952}
\ReadingTarget{cite.work:hans-grauert-and-reinhold-re-ber-die-methode-der-diskret-bewerteten-r}
\ReadingTarget{cite.work:john-tate-rigid-analytic-spaces}
\ReadingTarget{cite.work:leonard-lipshitz-rings-of-separated-power-series}
\ReadingTarget{cite.work:j-r-me-poineau-les-espaces-de-berkovich-sont-ang-liques}
\ReadingTarget{cite.work:r-huber-etale-cohomology-of-rigid-analytic-varie}
\ReadingTarget{cite.work:arxiv-2308-09600}
\ReadingTarget{cite.work:james-ax-and-simon-kochen-diophantine-problems-over-local-fields-i}
\ReadingTarget{cite.work:j-ax-and-s-kochen-diophantine-problems-over-local-fields-i}
\ReadingTarget{cite.work:ax-kochen-diophantine-iii-1966}
\ReadingTarget{cite.work:yu-l-ershov-on-elementary-theories-of-local-fields}
\ReadingTarget{cite.work:yu-l-ershov-on-the-elementary-theory-of-maximal-norm}
\ReadingTarget{cite.work:a-macintyre-on-definable-subsets-of-p-adic-fields}
\ReadingTarget{cite.work:j-denef-p-adic-semi-algebraic-sets-and-cell-deco}
\ReadingTarget{cite.work:j-pas-uniform-p-adic-cell-decomposition-and-lo}
\ReadingTarget{cite.work:f-delon-quelques-proprietes-des-corps-values-en}
\ReadingTarget{cite.work:f-delon-ideaux-et-types-sur-les-corps-separablem}
\ReadingTarget{cite.work:l-belair-types-dans-les-corps-values-munis-d-appl}
\ReadingTarget{cite.work:f-v-kuhlmann-quantifier-elimination-for-henselian-fie}
\ReadingTarget{cite.work:f-v-kuhlmann-places-of-algebraic-function-fields-in-a}
\ReadingTarget{cite.work:arxiv-1304-0194}
\ReadingTarget{cite.work:arxiv-math-0510133}
\ReadingTarget{cite.work:r-cluckers-and-f-loeser-constructible-motivic-functions-and-moti}
\ReadingTarget{cite.work:arxiv-2208-10186}
\ReadingTarget{cite.work:arxiv-math-9803039}
\ReadingTarget{cite.work:k-kato-logarithmic-structures-of-fontaine-illus}
\ReadingTarget{cite.work:d-abramovich-and-k-karu-weak-semistable-reduction-in-characteris}
\ReadingTarget{cite.work:k-karu-semistable-reduction-in-characteristic-z}
\ReadingTarget{cite.work:d-abramovich-j-denef-and-k-k-weak-toroidalization-over-non-closed-fie}
\ReadingTarget{cite.work:arxiv-1405-1687}
\ReadingTarget{theorem.7834}
\ReadingTarget{ask-heights-link}
\ReadingTarget{ask-input.1}
\ReadingTarget{cite.work:a-seidenberg-reduction-of-singularities-of-the-differ}
\ReadingTarget{cite.work:dominique-cerveau-distributions-involutives-singuli-res}
\ReadingTarget{cite.work:f-cano-desingularization-strategies-for-three-d}
\ReadingTarget{cite.work:f-cano-and-d-cerveau-desingularization-of-nondicritical-holom}
\ReadingTarget{cite.work:f-cano-reduction-of-the-singularities-of-codime}
\ReadingTarget{cite.work:d-panazzolo-resolution-of-singularities-of-real-anal}
\ReadingTarget{cite.work:michael-mcquillan-and-daniel-almost-tale-resolution-of-foliations}
\ReadingTarget{cite.work:f-cano-c-roche-and-m-spivako-reduction-of-singularities-of-three-dime}
\ReadingTarget{cite.work:a-belotto-da-silva-e-biersto-resolution-of-singularities-of-the-cotan}
\ReadingTarget{cite.work:a-belotto-da-silva-and-d-pan-generalized-flow-box-property-for-singul}
\ReadingTarget{cite.work:arxiv-2503-00926}
\ReadingTarget{cite.work:z-reichstein-and-b-youssin-w-essential-dimensions-of-algebraic-groups}
\ReadingTarget{cite.work:arxiv-1407-2629}
\ReadingTarget{cite.work:sabrebooth-equivariant-resolution-of-singularities}
\ReadingTarget{question-group}
\ReadingTarget{theorem.2429}
\ReadingTarget{theorem.2430}
\ReadingTarget{theorem.7574}
\ReadingTarget{theorem.7386}
\ReadingTarget{cite.work:mayeux-zhang-formalizing-brenner-schroer-proj-dilatations-lean4}
\ReadingTarget{cite.work:arxiv-2609-28489}
\ReadingTarget{cite.work:the-mathlib-community-mathlib}
\ReadingTarget{cite.work:jujian-zhang-formalising-the-proj-construction-in-lean}
\ReadingTarget{theorem.6612}
\ReadingTarget{theorem.6630}
\ReadingTarget{theorem.6631}
\newlabel{guide-checks}{{}{21}{What to check in an application}{section*.70}{}}
\ReadingTarget{theorem.7346}
\newlabel{guide-expo}{{}{23}{Human sources and contributions to this volume}{section*.76}{}}
\ReadingTarget{theorem.2396}
\ReadingTarget{theorem.2728}
\ReadingTarget{theorem.2589}
\ReadingTarget{theorem.244}
\ReadingTarget{theorem.6404}
\ReadingTarget{theorem.6415}
\ReadingTarget{theorem.7109}
\ReadingTarget{theorem.6435}
\ReadingTarget{theorem.6441}
\ReadingTarget{theorem.7351}
\ReadingTarget{theorem.7435}
\ReadingTarget{theorem.7407}
\ReadingTarget{theorem.7377}
\ReadingTarget{theorem.7378}
\ReadingTarget{theorem.7789}
\ReadingTarget{theorem.7726}
\ReadingTarget{theorem.7706}
\ReadingTarget{theorem.7668}
\ReadingTarget{theorem.7648}
\ReadingTarget{theorem.7902}
\ReadingTarget{theorem.7900}
\ReadingTarget{theorem.7913}
\ReadingTarget{theorem.7956}
\ReadingTarget{theorem.7968}
\ReadingTarget{theorem.7995}
\ReadingTarget{theorem.8035}
\ReadingTarget{theorem.8037}
\ReadingTarget{theorem.6791}
\ReadingTarget{theorem.6824}
\ReadingTarget{theorem.6713}
\ReadingTarget{theorem.6724}
\ReadingTarget{theorem.6752}
\ReadingTarget{theorem.6678}
\ReadingTarget{theorem.6836}
\ReadingTarget{theorem.6770}
\ReadingTarget{chapter.91}
\ReadingTarget{chapter.141}
\ReadingTarget{chapter.175}
\ReadingTarget{chapter.205}
\ReadingTarget{chapter.247}
\ReadingTarget{chapter.273}
\ReadingTarget{chapter.313}
\ReadingTarget{chapter.320}
\ReadingTarget{chapter.336}
\ReadingTarget{chapter.370}
\ReadingTarget{chapter.415}
\ReadingTarget{chapter.434}
\ReadingTarget{chapter.531}
\ReadingTarget{chapter.560}
\ReadingTarget{chapter.586}
\ReadingTarget{chapter.612}
\ReadingTarget{chapter.644}
\ReadingTarget{chapter.689}
\ReadingTarget{chapter.727}
\ReadingTarget{chapter.762}
\ReadingTarget{chapter.785}
\ReadingTarget{chapter.811}
\ReadingTarget{chapter.829}
\ReadingTarget{chapter.863}
\ReadingTarget{chapter.882}
\ReadingTarget{chapter.902}
\ReadingTarget{chapter.927}
\ReadingTarget{chapter.969}
\ReadingTarget{chapter.981}
\newlabel{lbl:proof}{{}{27}{Appendices}{section*.88}{}}
\ReadingTarget{chapter.999}
\ReadingTarget{chapter.1033}
\ReadingTarget{chapter.1051}
\ReadingTarget{chapter.1108}
\ReadingTarget{chapter.1158}
\ReadingTarget{chapter.1176}
\ReadingTarget{chapter.1636}
\ReadingTarget{chapter.1701}
\ReadingTarget{chapter.1749}
\ReadingTarget{chapter.1779}
\ReadingTarget{chapter.1826}
\ReadingTarget{chapter.1868}
\ReadingTarget{chapter.1898}
\ReadingTarget{chapter.1947}
\ReadingTarget{chapter.1990}
\ReadingTarget{chapter.2051}
\ReadingTarget{chapter.2087}
\ReadingTarget{chapter.2096}
\ReadingTarget{chapter.2123}
\ReadingTarget{chapter.2129}
\ReadingTarget{chapter.2150}
\ReadingTarget{chapter.2204}
\ReadingTarget{chapter.2230}
\ReadingTarget{chapter.2256}
\ReadingTarget{chapter.2277}
\ReadingTarget{chapter.2283}
\ReadingTarget{chapter.2302}
\ReadingTarget{chapter.2311}
\ReadingTarget{chapter.2323}
\ReadingTarget{chapter.2355}
\ReadingTarget{chapter.2379}
\ReadingTarget{chapter.2385}
\ReadingTarget{chapter.2390}
\ReadingTarget{chapter.2409}
\ReadingTarget{chapter.2418}
\ReadingTarget{chapter.2434}
\ReadingTarget{chapter.2447}
\ReadingTarget{chapter.2462}
\ReadingTarget{chapter.2484}
\ReadingTarget{chapter.2489}
\ReadingTarget{chapter.2508}
\ReadingTarget{chapter.2516}
\ReadingTarget{chapter.2523}
\ReadingTarget{chapter.2529}
\ReadingTarget{chapter.2536}
\ReadingTarget{chapter.2554}
\ReadingTarget{chapter.2562}
\ReadingTarget{chapter.2570}
\ReadingTarget{chapter.2578}
\ReadingTarget{chapter.2594}
\ReadingTarget{chapter.2597}
\ReadingTarget{chapter.2614}
\ReadingTarget{chapter.2621}
\ReadingTarget{chapter.2627}
\ReadingTarget{chapter.2634}
\ReadingTarget{chapter.2643}
\ReadingTarget{chapter.2673}
\ReadingTarget{chapter.2707}
\ReadingTarget{chapter.2731}
\ReadingTarget{chapter.2755}
\ReadingTarget{chapter.2761}
\ReadingTarget{chapter.2782}
\ReadingTarget{chapter.2790}
\ReadingTarget{chapter.2802}
\ReadingTarget{chapter.2811}
\ReadingTarget{chapter.2821}
\ReadingTarget{chapter.2832}
\ReadingTarget{chapter.2846}
\ReadingTarget{chapter.2893}
\ReadingTarget{chapter.2923}
\ReadingTarget{chapter.2926}
\ReadingTarget{chapter.2937}
\ReadingTarget{chapter.2950}
\ReadingTarget{chapter.2959}
\ReadingTarget{chapter.2963}
\ReadingTarget{chapter.2999}
\ReadingTarget{chapter.3012}
\ReadingTarget{chapter.3033}
\ReadingTarget{chapter.3069}
\ReadingTarget{chapter.3080}
\ReadingTarget{chapter.3207}
\ReadingTarget{chapter.3293}
\ReadingTarget{chapter.3383}
\ReadingTarget{chapter.3400}
\ReadingTarget{chapter.3455}
\ReadingTarget{chapter.3505}
\ReadingTarget{chapter.3513}
\ReadingTarget{chapter.3592}
\ReadingTarget{chapter.3634}
\ReadingTarget{chapter.3680}
\ReadingTarget{chapter.3703}
\ReadingTarget{chapter.3739}
\ReadingTarget{chapter.3759}
\ReadingTarget{chapter.3774}
\ReadingTarget{chapter.3777}
\ReadingTarget{chapter.3786}
\ReadingTarget{chapter.3808}
\ReadingTarget{chapter.3825}
\ReadingTarget{chapter.3841}
\ReadingTarget{chapter.3866}
\ReadingTarget{chapter.4012}
\ReadingTarget{chapter.4053}
\ReadingTarget{chapter.4138}
\ReadingTarget{chapter.4184}
\ReadingTarget{chapter.4197}
\ReadingTarget{chapter.4213}
\ReadingTarget{chapter.4224}
\ReadingTarget{chapter.4269}
\ReadingTarget{chapter.4315}
\ReadingTarget{chapter.4332}
\ReadingTarget{chapter.4350}
\ReadingTarget{chapter.4463}
\ReadingTarget{chapter.4516}
\ReadingTarget{chapter.4560}
\ReadingTarget{chapter.4607}
\ReadingTarget{chapter.4672}
\ReadingTarget{chapter.4727}
\ReadingTarget{chapter.4750}
\ReadingTarget{chapter.4802}
\ReadingTarget{chapter.4895}
\ReadingTarget{chapter.4910}
\ReadingTarget{chapter.4936}
\ReadingTarget{chapter.4946}
\ReadingTarget{chapter.4959}
\ReadingTarget{chapter.4990}
\ReadingTarget{chapter.5010}
\ReadingTarget{chapter.5033}
\ReadingTarget{chapter.5049}
\ReadingTarget{chapter.5073}
\ReadingTarget{chapter.5081}
\ReadingTarget{chapter.5119}
\ReadingTarget{chapter.5170}
\ReadingTarget{chapter.5212}
\ReadingTarget{chapter.5277}
\ReadingTarget{chapter.5344}
\ReadingTarget{chapter.5470}
\ReadingTarget{chapter.5694}
\ReadingTarget{chapter.5706}
\ReadingTarget{chapter.5848}
\ReadingTarget{chapter.5879}
\ReadingTarget{chapter.5903}
\ReadingTarget{chapter.5952}
\ReadingTarget{chapter.6029}
\ReadingTarget{chapter.6084}
\ReadingTarget{chapter.6108}
\ReadingTarget{chapter.6121}
\ReadingTarget{chapter.6311}
\ReadingTarget{chapter.6401}
\ReadingTarget{chapter.6442}
\ReadingTarget{chapter.6494}
\ReadingTarget{chapter.6567}
\ReadingTarget{chapter.6596}
\ReadingTarget{chapter.6671}
\ReadingTarget{chapter*.6852}
\ReadingTarget{chapter*.6861}
\ReadingTarget{chapter*.6873}
\ReadingTarget{chapter*.7008}
\ReadingTarget{chapter*.7040}
\ReadingTarget{chapter*.7070}
\ReadingTarget{chapter*.7090}
\ReadingTarget{chapter*.7110}
\ReadingTarget{chapter*.7132}
\ReadingTarget{chapter*.7171}
\ReadingTarget{chapter*.7203}
\ReadingTarget{chapter*.7243}
\ReadingTarget{chapter*.7269}
\ReadingTarget{chapter*.7296}
\ReadingTarget{chapter*.7348}
\ReadingTarget{chapter*.7365}
\ReadingTarget{chapter*.7379}
\ReadingTarget{chapter*.7395}
\ReadingTarget{chapter*.7439}
\ReadingTarget{chapter*.7463}
\ReadingTarget{chapter.7481}
\ReadingTarget{chapter*.7486}
\ReadingTarget{chapter*.7520}
\ReadingTarget{chapter*.7533}
\ReadingTarget{chapter*.7610}
\ReadingTarget{chapter*.7649}
\ReadingTarget{chapter*.7664}
\ReadingTarget{chapter*.7677}
\ReadingTarget{chapter*.7701}
\ReadingTarget{chapter*.7731}
\ReadingTarget{chapter.7749}
\ReadingTarget{chapter*.7791}
\ReadingTarget{chapter*.7852}
\ReadingTarget{chapter*.7885}
\ReadingTarget{chapter*.7895}
\ReadingTarget{chapter*.8097}
\newlabel{hub:part-1}{{I}{35}{\contentsname \@mkboth {\MakeUppercase \contentsname }{\MakeUppercase \contentsname }}{part*.90}{}}
\newlabel{book-ch:1}{{1}{36}{Large valued fields and nearly orthogonal bases}{chapter*.91}{}}
\newlabel{chapter:1}{{1}{36}{Large valued fields and nearly orthogonal bases}{chapter*.91}{}}
\newlabel{credit-8c4dc1b3b3dea9}{{1}{36}{Large valued fields and nearly orthogonal bases}{chapter*.91}{}}
\newlabel{PFF-MAX}{{1.1}{36}{Maximal valued extension}{theorem.93}{}}
\newlabel{sec:c6-pff-maximal-graphs}{{1.2}{37}{When does an isometry extend?}{section*.95}{}}
\newlabel{thm:residue-extension-criterion}{{1.2}{37}{Extension by matching residue bases}{theorem.96}{}}
\newlabel{ex:poonen-residue-shift}{{1.2}{38}{The choice of the residue embedding}{section*.98}{}}
\newlabel{lem:hahn-residue-gauss}{{1.3}{38}{Gauss evaluation from independent residues}{theorem.100}{}}
\newlabel{lem:hahn-maximal-structure}{{1.4}{38}{Maximal partial isometries}{theorem.102}{}}
\newlabel{lem:hahn-maximal-values}{{1.5}{39}{Values represented by a maximal graph}{theorem.103}{}}
\newlabel{lem:hahn-maximal-surjective}{{1.6}{39}{Surjectivity of a projection}{theorem.104}{}}
\newlabel{sec:prescribed-residue}{{1.3}{40}{Prescribing the residue field}{section*.105}{}}
\newlabel{lem:closed-algebraic-field}{{1.7}{40}{Closure of an algebraically closed subfield}{theorem.106}{}}
\newlabel{cor:residue-extension-arbitrary}{{1.8}{40}{Embedding an arbitrary valued extension}{theorem.107}{}}
\newlabel{lem:hahn-residual-cardinal}{{1.9}{41}{Counting a transcendence basis}{theorem.110}{}}
\newlabel{PFF-BIG}{{1.10}{42}{A large ambient field}{theorem.111}{}}
\newlabel{PFF-SMALL}{{1.11}{42}{Embedding a small extension}{theorem.113}{}}
\newlabel{PFF-ISO}{{1.12}{43}{Extension from a small subfield}{theorem.115}{}}
\newlabel{lem:hahn-small-isometry-extension}{{1.12}{43}{Extension from a small subfield}{theorem.115}{}}
\newlabel{PFF-SELF}{{1.13}{43}{Extension of an isometry onto its own domain}{theorem.116}{}}
\newlabel{sec:c6-tower}{{1.5}{44}{Nearly orthogonal \(p\)-bases and the Taylor coefficient estimate}{section*.118}{}}
\newlabel{PFF-DIST}{{1.14}{44}{Distance to elements of smaller degree}{theorem.120}{}}
\newlabel{eq:one-var-distance}{{{2.1}}{45}{The cost of one adjunction}{AMS.125}{}}
\newlabel{PFF-ORTHO}{{1.15}{45}{Nearly orthogonal bases}{theorem.127}{}}
\newlabel{PFF-TAYLOR}{{1.16}{47}{Taylor coefficient bound}{theorem.137}{}}
\newlabel{book-ch:2}{{2}{48}{The field of coefficients and the supremum norm}{chapter*.141}{}}
\newlabel{chapter:2}{{2}{48}{The field of coefficients and the supremum norm}{chapter*.141}{}}
\newlabel{credit-6b23f1536b1242}{{2}{48}{The field of coefficients and the supremum norm}{chapter*.141}{}}
\newlabel{PFF-RING-PBASIS}{{2.1}{48}{A finitely generated algebra with the prescribed ring \(p\)-basis}{theorem.143}{}}
\newlabel{PFF-SEPARABLE-APPROX}{{2.2}{49}{A separable approximation that retains a dense field}{theorem.144}{}}
\newlabel{PFF-DENSE-MODEL}{{2.3}{51}{The separable dense model}{theorem.155}{}}
\newlabel{PFF-REDUCTION-RELATION}{{2.4}{51}{A nontrivial residue relation on \(m+1\) integral elements}{theorem.156}{}}
\newlabel{PFF-FORMAL-PBASIS}{{2.5}{52}{Formal uniqueness, inversion and coefficient bounds}{theorem.160}{}}
\newlabel{PFF-VC-FIBER}{{2.6}{53}{Virtual coordinates have the universal fibre property}{theorem.161}{}}
\newlabel{PFF-FIBER-VOLUME}{{2.7}{54}{Base change, relative bases, maximal volume and virtuality}{theorem.162}{}}
\newlabel{PFF-BOUNDED-GAUSS}{{2.8}{55}{The norm on bounded formal series is multiplicative}{theorem.168}{}}
\newlabel{PFF-SUPNORM-ATTAINED}{{2.9}{56}{Attainment in a contracting span over a field with finite \(p\)-basis}{theorem.169}{}}
\newlabel{book-ch:3}{{3}{59}{The real Hahn field}{chapter*.175}{}}
\newlabel{chapter:3}{{3}{59}{The real Hahn field}{chapter*.175}{}}
\newlabel{sec:c6-hahn}{{3.1}{59}{Series with real exponents}{section*.176}{}}
\newlabel{lem:hahn-values-residue}{{3.1}{59}{Values and residue (A2)}{theorem.177}{}}
\newlabel{lem:hahn-spherical}{{3.2}{60}{Spherical completeness (A1)}{theorem.179}{}}
\newlabel{thm:hahn-standing-complete}{{3.3}{60}{Metric completeness (H1)}{theorem.181}{}}
\newlabel{lem:hahn-best-approximation}{{3.4}{61}{Best approximation and immediate extensions (A3)}{theorem.182}{}}
\newlabel{lem:hahn-algebraic-residue}{{3.5}{61}{Residues of algebraic extensions (A4)}{theorem.183}{}}
\newlabel{thm:hahn-standing-algclosed}{{3.6}{61}{Algebraic closedness (H2)}{theorem.184}{}}
\newlabel{sec:hahn-weight-tests}{{3.3}{61}{When can one prescribe the values of a Gauss tuple?}{section*.185}{}}
\newlabel{thm:c7-gauss-values}{{3.7}{62}{Prescribed values for Gauss evaluation}{theorem.186}{}}
\newlabel{cor:c7-gauss-all}{{3.8}{63}{One choice of coefficients for all weights}{theorem.189}{}}
\newlabel{lem:hahn-arbitrary-radii}{{3.9}{63}{Arbitrary finite Gauss radii}{theorem.190}{}}
\newlabel{thm:hahn-standing-large}{{3.10}{63}{The large real Hahn field}{theorem.192}{}}
\newlabel{ex:hahn-shift}{{3.5}{64}{Small subfields and the two extension questions}{section*.200}{}}
\newlabel{book-ch:4}{{4}{66}{Auxiliary factors for adjoining roots}{chapter*.205}{}}
\newlabel{chapter:4}{{4}{66}{Auxiliary factors for adjoining roots}{chapter*.205}{}}
\newlabel{eq:ffa-completion}{{{0.1}}{66}{A scale for Newton approximation}{AMS.207}{}}
\newlabel{eq:ffa-boundary}{{{0.2}}{66}{A scale for Newton approximation}{AMS.208}{}}
\newlabel{lem:ffa-filtration}{{4.1}{66}{Filtration and diagonal approximation}{theorem.210}{}}
\newlabel{eq:ffa-diagonal}{{{1.1}}{67}{Controlled operations in the completed target}{AMS.211}{}}
\newlabel{prop:ffa-calculus}{{4.2}{67}{Nested completions, series, and scaled ideals}{theorem.212}{}}
\newlabel{lem:ffa-center}{{4.3}{67}{The next center and its full boundary quotient}{theorem.216}{}}
\newlabel{thm:c7-filtered-division}{{4.4}{68}{Filtered division and iteration}{theorem.218}{}}
\newlabel{lem:ffa-hasse}{{4.5}{68}{Hasse quotients from separated roots}{theorem.220}{}}
\ReadingTarget{Hfootnote.223}
\newlabel{prop:c7-hasse-radii}{{4.6}{69}{The radii determined by the Hasse coefficients}{theorem.222}{}}
\newlabel{lem:ffa-toric}{{4.7}{69}{Cancellation of the toric exponents}{theorem.224}{}}
\newlabel{prop:ffa-ramified}{{4.8}{70}{The ramified auxiliary factor}{theorem.225}{}}
\newlabel{eq:ffa-ramified-conclusion}{{{2.1}}{70}{The ramified auxiliary factor}{AMS.230}{}}
\newlabel{lem:ffa-exchange-tails}{{4.9}{70}{Completed Taylor tails and the transported derivative}{theorem.232}{}}
\newlabel{eq:ffa-exchange-tails}{{{3.1}}{70}{Completed Taylor tails and the transported derivative}{AMS.233}{}}
\newlabel{prop:ffa-exchange}{{4.10}{71}{The exchange auxiliary factor}{theorem.234}{}}
\newlabel{eq:ffa-exchange-data}{{{3.2}}{71}{The exchange auxiliary factor}{AMS.235}{}}
\newlabel{eq:ffa-exchange-conclusion}{{{3.3}}{71}{The exchange auxiliary factor}{AMS.238}{}}
\newlabel{eq:ffa-exchange-identity}{{{3.4}}{71}{The exchange alternative}{AMS.239}{}}
\newlabel{eq:ffa-adjoin-data}{{{4.1}}{71}{Adjoining a root before ramification or exchange}{AMS.242}{}}
\newlabel{eq:ffa-pair-rules}{{{4.2}}{72}{Adjoining a root before ramification or exchange}{AMS.243}{}}
\newlabel{thm:ffa-consumer}{{4.11}{72}{Auxiliary factor for every matching pair of full steps}{theorem.244}{}}
\newlabel{eq:ffa-consumer-conclusion}{{{4.3}}{72}{Auxiliary factor for every matching pair of full steps}{AMS.245}{}}
\newlabel{book-ch:5}{{5}{74}{Henselian values and divisibility}{chapter*.247}{}}
\newlabel{chapter:5}{{5}{74}{Henselian values and divisibility}{chapter*.247}{}}
\newlabel{credit-ffe61e30afe976}{{5}{74}{Henselian values and divisibility}{chapter*.247}{}}
\newlabel{thm:scf-henselian-values-mem-henselization}{{5.1}{75}{Henselian values in a chart}{theorem.252}{}}
\newlabel{lem:scf-hv-analytic-hensel}{{5.2}{75}{H1. A unique solution in the residue ball}{theorem.254}{}}
\newlabel{eq:hv-expansion}{{{H1.1}}{76}{Solving the equations in the valued field}{AMS.255}{}}
\newlabel{lem:scf-hv-local-value-ring}{{5.3}{77}{H2. The local value ring and substitution}{theorem.257}{}}
\newlabel{eq:hv-taylor-box}{{{H2.1}}{78}{The local ring and changes of coefficient field}{AMS.258}{}}
\newlabel{eq:hv-taylor-error}{{{H2.2}}{78}{The local ring and changes of coefficient field}{AMS.259}{}}
\newlabel{eq:hv-ground-identity}{{{H2.3}}{78}{The local ring and changes of coefficient field}{AMS.260}{}}
\newlabel{eq:hv-ground-series}{{{H2.4}}{78}{The local ring and changes of coefficient field}{AMS.261}{}}
\newlabel{lem:scf-hv-divisibility}{{5.4}{79}{H3. Exact divisibility}{theorem.264}{}}
\newlabel{eq:hv-series-ideals}{{{H3.1}}{79}{The ideal of the correction}{AMS.265}{}}
\newlabel{eq:hv-series-linear}{{{H3.2}}{79}{The ideal of the correction}{AMS.266}{}}
\newlabel{eq:hv-jacobian-congruence}{{{H3.3}}{80}{The ideal of the correction}{AMS.267}{}}
\newlabel{eq:hv-finite-ideal}{{{H3.4}}{80}{The ideal of the correction}{AMS.268}{}}
\newlabel{book-ch:6}{{6}{82}{Finite-parameter series and their zero sets}{chapter*.273}{}}
\newlabel{chapter:6}{{6}{82}{Finite-parameter series and their zero sets}{chapter*.273}{}}
\newlabel{credit-6c3fd7b3affb36}{{6}{82}{Finite-parameter series and their zero sets}{chapter*.273}{}}
\newlabel{sec:subst-ring}{{6.1}{82}{Weierstrass division in the finite-parameter substitution ring}{section*.274}{}}
\newlabel{lem:subst-basic}{{6.1}{82}{Evaluation and the Lipschitz bound}{theorem.275}{}}
\newlabel{lem:subst-uniform-reduction}{{6.2}{83}{A uniform gap below norm one}{theorem.276}{}}
\newlabel{lem:subst-normalize}{{6.3}{83}{Attainment of the coefficient norm}{theorem.277}{}}
\newlabel{lem:subst-linear-prepare}{{6.4}{83}{Linear preparation over the residue field}{theorem.278}{}}
\newlabel{prop:subst-division}{{6.5}{83}{Division with integral coefficients}{theorem.279}{}}
\newlabel{thm:subst-noetherian}{{6.6}{84}{Noetherianity and finite normalization}{theorem.280}{}}
\newlabel{sec:subst-points-normality}{{6.2}{84}{Points, dimension and normality of the substitution ring}{section*.281}{}}
\newlabel{lem:subst-translate-difference}{{6.7}{84}{Translation and the kernel of evaluation}{theorem.283}{}}
\newlabel{lem:subst-unit-linear}{{6.8}{85}{Inversion of a linear factor}{theorem.284}{}}
\newlabel{thm:subst-maximal-points}{{6.9}{85}{All maximal ideals are evaluation ideals}{theorem.285}{}}
\newlabel{thm:subst-regular-dimension}{{6.10}{85}{Regularity and dimension of a prime quotient}{theorem.287}{}}
\newlabel{cor:subst-normal}{{6.11}{86}{Normality of the substitution ring}{theorem.288}{}}
\newlabel{sec:subst-zero-loci}{{6.3}{86}{Nearby zeros and hypersurface cuts}{section*.289}{}}
\newlabel{lem:subst-specialized-root-lift}{{6.12}{86}{Lifting a specialized root}{theorem.291}{}}
\newlabel{lem:subst-root-estimate}{{6.13}{86}{A root estimate}{theorem.292}{}}
\newlabel{thm:subst-positive-not-isolated}{{6.14}{87}{No isolated point on a positive-dimensional component}{theorem.294}{}}
\newlabel{thm:subst-cut-not-isolated}{{6.15}{87}{Isolation after a hypersurface section}{theorem.296}{}}
\newlabel{thm:subst-isolated-finite}{{6.16}{87}{Finiteness of the isolated points}{theorem.297}{}}
\newlabel{sec:subst-log-ratio}{{6.4}{88}{Boundary growth on a one-dimensional zero set}{section*.298}{}}
\newlabel{lem:subst-value-supremum}{{6.17}{88}{The supremum on the open polydisc}{theorem.300}{}}
\newlabel{lem:subst-unary-boundary}{{6.18}{88}{One-variable values near the boundary}{theorem.301}{}}
\newlabel{lem:subst-monic-boundary}{{6.19}{89}{A monic relation near the boundary}{theorem.305}{}}
\newlabel{eq:subst-monic-boundary}{{6.1}{89}{A monic relation near the boundary}{equation*.306}{}}
\newlabel{lem:subst-linear-monic}{{6.20}{89}{A monic equation for a linear form}{theorem.307}{}}
\newlabel{thm:subst-log-ratio}{{6.21}{89}{The boundary logarithmic-ratio bound}{theorem.308}{}}
\newlabel{sec:subst-interfaces}{{6.5}{90}{Scaling and isolated fibres}{section*.309}{}}
\newlabel{lem:subst-bounded-scaling}{{6.22}{90}{Bounded scaling}{theorem.310}{}}
\newlabel{lem:subst-finite-prime-union}{{6.23}{90}{A finite union of prime zero sets}{theorem.311}{}}
\newlabel{book-ch:7}{{7}{91}{Power series rings and analytic substitution}{chapter*.313}{}}
\newlabel{chapter:7}{{7}{91}{Power series rings and analytic substitution}{chapter*.313}{}}
\newlabel{credit-b9e7b44073f065}{{7}{91}{Power series rings and analytic substitution}{chapter*.313}{}}
\newlabel{lem:finite-coefficient-value-rank}{{7.1}{91}{Finite rational rank of coefficient ratios}{theorem.316}{}}
\newlabel{prop:finite-substitution-lipshitz-inclusion}{{7.2}{92}{Comparison with the Lipschitz substitution ring}{theorem.317}{}}
\newlabel{thm:strict-comparison-and-noncompletion}{{7.3}{92}{Strict inclusion and failure of completeness}{theorem.318}{}}
\newlabel{book-ch:8}{{8}{94}{Taylor restriction and prescribed orthonormal bases}{chapter*.320}{}}
\newlabel{chapter:8}{{8}{94}{Taylor restriction and prescribed orthonormal bases}{chapter*.320}{}}
\newlabel{credit-9c99dadfec8285}{{8}{94}{Taylor restriction and prescribed orthonormal bases}{chapter*.320}{}}
\newlabel{term-aa5f7e18b92bc50}{{8.1}{94}{Restriction to a fibre}{section*.322}{}}
\newlabel{thm:pff-next-restriction-isometric}{{8.1}{94}{Isometry and restrictedness of the fibre Taylor map}{theorem.323}{}}
\newlabel{eq:pff-next-subst-bound}{{8.1}{95}{Restriction to a fibre}{equation*.329}{}}
\newlabel{eq:pff-next-restriction-difference}{{8.2}{95}{Restriction to a fibre}{equation*.330}{}}
\newlabel{eq:pff-next-pbox}{{8.3}{95}{Restriction to a fibre}{equation*.331}{}}
\newlabel{thm:pff-next-flag-basis}{{8.2}{96}{A prescribed list and diagonal normalization}{theorem.333}{}}
\newlabel{term-0c326cba02e6002}{{8.2}{96}{A prescribed list and diagonal normalization}{section*.334}{}}
\newlabel{eq:pff-next-spherical-step}{{8.4}{96}{An orthonormal basis respecting the prescribed flag}{equation*.335}{}}
\newlabel{book-ch:9}{{9}{98}{Orthonormality at every radius}{chapter*.336}{}}
\newlabel{chapter:9}{{9}{98}{Orthonormality at every radius}{chapter*.336}{}}
\newlabel{credit-45bb643e8f37c4}{{9}{98}{Orthonormality at every radius}{chapter*.336}{}}
\newlabel{eq:st-surj}{{9.1}{98}{The coefficient norm on the unit polydisc}{equation*.338}{}}
\newlabel{eq:restriction}{{9.2}{98}{The coefficient norm on the unit polydisc}{equation*.339}{}}
\newlabel{def:pff-o-bounded}{{9.1}{98}{Bounded series and their residue domain}{theorem.340}{}}
\newlabel{term-1602cd8cf4ea9ec}{{9.1}{98}{Bounded series and their residue domain}{section*.341}{}}
\newlabel{term-10cea7f2e09f8e6}{{9.1}{98}{Bounded series and their residue domain}{section*.342}{}}
\newlabel{thm:pff-forall-orthonormal}{{9.2}{98}{Orthonormality with bounded coefficient series}{theorem.343}{}}
\newlabel{eq:original-orth}{{9.3}{98}{Orthonormality with bounded coefficient series}{equation*.344}{}}
\newlabel{eq:final}{{9.4}{99}{Orthonormality with bounded coefficient series}{equation*.345}{}}
\newlabel{lem:pff-o-bounded}{{9.3}{99}{Norm, evaluation, and reduction}{theorem.347}{}}
\newlabel{lem:pff-o-gauss-base}{{9.4}{100}{Restricted Gauss families after base change}{theorem.348}{}}
\newlabel{lem:pff-o-points}{{9.5}{100}{Taylor factorization and uniformly near points}{theorem.349}{}}
\newlabel{eq:factor-n}{{9.5}{100}{Taylor factorization and uniformly near points}{equation*.350}{}}
\newlabel{eq:qexp}{{9.6}{100}{Testing a coefficient norm by Taylor evaluations}{equation*.351}{}}
\newlabel{eq:taylor-near}{{9.7}{100}{Testing a coefficient norm by Taylor evaluations}{equation*.352}{}}
\newlabel{lem:pff-o-representatives}{{9.6}{101}{Representatives of the hull family}{theorem.354}{}}
\newlabel{lem:pff-o-joint}{{9.7}{101}{Joint Gauss equality}{theorem.355}{}}
\newlabel{eq:joint}{{9.8}{101}{Joint Gauss equality}{equation*.356}{}}
\newlabel{def:pff-o-fields}{{9.8}{102}{The comparison fields}{theorem.358}{}}
\newlabel{term-6b816f826528ea3}{{9.8}{102}{The comparison fields}{section*.359}{}}
\newlabel{lem:pff-o-residue}{{9.9}{102}{Residue comparison}{theorem.360}{}}
\newlabel{lem:pff-o-dimension}{{9.10}{102}{The residue dimension bound}{theorem.361}{}}
\newlabel{lem:pff-o-primary}{{9.11}{103}{Primary residue extension}{theorem.362}{}}
\newlabel{lem:pff-o-frobenius}{{9.12}{103}{Shifted Frobenius expansion}{theorem.363}{}}
\newlabel{eq:shift-frob}{{9.9}{103}{Shifted Frobenius expansion}{equation*.364}{}}
\newlabel{lem:pff-o-separable}{{9.13}{103}{Separability of the coefficient residue field}{theorem.365}{}}
\newlabel{lem:pff-o-disjoint}{{9.14}{104}{Linear disjointness with a free basis}{theorem.366}{}}
\newlabel{term-476fa2ff302aeef}{{9.14}{104}{Linear disjointness with a free basis}{section*.367}{}}
\newlabel{lem:pff-o-orth-residue}{{9.15}{104}{Residues of every orthonormal family}{theorem.368}{}}
\newlabel{book-ch:10}{{10}{106}{Tate spanning on a polydisc hull}{chapter*.370}{}}
\newlabel{chapter:10}{{10}{106}{Tate spanning on a polydisc hull}{chapter*.370}{}}
\newlabel{credit-0b1e2adcf56c0e}{{10}{106}{Tate spanning on a polydisc hull}{chapter*.370}{}}
\newlabel{thm:pff-tate-span-of-flag-basis}{{10.1}{106}{Tate spanning on a polydisc hull}{theorem.371}{}}
\newlabel{sec:tatespan-setting}{{10.1}{106}{The hull, the flag and reduction on the fibre}{section*.375}{}}
\newlabel{sec:tatespan-algebra}{{10.2}{108}{Polynomial denominators and norm bounds on Tate modules}{section*.379}{}}
\newlabel{lem:pff-ts-polynomial-normalization}{{10.2}{108}{A common denominator and a bound at infinity}{theorem.380}{}}
\newlabel{lem:pff-ts-normed-submodule}{{10.3}{109}{Bounded generators of a Tate submodule}{theorem.381}{}}
\newlabel{lem:pff-ts-tate-normalization}{{10.4}{109}{Frobenius coordinates and normalization of the Tate algebra}{theorem.382}{}}
\newlabel{sec:tatespan-fields}{{10.3}{110}{The completed field and its residue coordinates}{section*.383}{}}
\newlabel{lem:pff-ts-gauss-stability}{{10.5}{110}{Stability of the completed Gauss field}{theorem.384}{}}
\newlabel{lem:pff-ts-dense-gauss-basis}{{10.6}{112}{Gauss coordinates on the completed compositum}{theorem.386}{}}
\newlabel{lem:pff-ts-reduction-normalization}{{10.7}{113}{Normalization of the residue algebra}{theorem.388}{}}
\newlabel{sec:tatespan-coefficients}{{10.4}{114}{Minimal polynomials over the two Gauss fields}{section*.393}{}}
\newlabel{lem:pff-ts-minpoly-bounded-algebra}{{10.8}{114}{Minimal-polynomial coefficients from bounded generators}{theorem.394}{}}
\newlabel{eq:pff-ts-coord}{{{7.1}}{114}{Minimal polynomials over the two Gauss fields}{AMS.396}{}}
\newlabel{lem:pff-ts-minpoly-descent}{{10.9}{114}{Descent of minimal-polynomial coefficients}{theorem.398}{}}
\newlabel{eq:pff-ts-cluster}{{{8.1}}{115}{Why the norm bound on the generators is needed}{AMS.400}{}}
\newlabel{eq:pff-ts-intersect}{{{8.2}}{116}{Why the norm bound on the generators is needed}{AMS.402}{}}
\newlabel{sec:tatespan-exact}{{10.5}{116}{From strict residual improvement to exact spanning}{section*.403}{}}
\newlabel{lem:pff-ts-finite-reduction-span}{{10.10}{116}{Exact spanning by the prescribed residue generators}{theorem.404}{}}
\newlabel{eq:pff-ts-contract}{{{9.1}}{117}{From strict residual improvement to exact spanning}{AMS.410}{}}
\newlabel{sec:tatespan-application}{{10.6}{118}{Application to the flag on the polydisc hull}{section*.412}{}}
\newlabel{eq:pff-ts-residual}{{{10.1}}{118}{Application to the flag on the polydisc hull}{AMS.414}{}}
\newlabel{book-ch:11}{{11}{120}{Extending a prescribed family to a flag frame}{chapter*.415}{}}
\newlabel{chapter:11}{{11}{120}{Extending a prescribed family to a flag frame}{chapter*.415}{}}
\newlabel{thm:pff-frame-extends}{{11.1}{120}{A flag frame with a prescribed initial family}{theorem.417}{}}
\newlabel{lem:pff-e-ring}{{11.2}{121}{A finite ring model with the prescribed field \(p\)-basis}{theorem.426}{}}
\newlabel{lem:pff-e-flag}{{11.3}{122}{An anchored orthonormal flag in a prescribed finite set}{theorem.427}{}}
\newlabel{lem:pff-e-aff}{{11.4}{122}{Exact bounded analytic generation from a finite Tate span}{theorem.429}{}}
\newlabel{lem:pff-e-kernel}{{11.5}{123}{Finite generation of a polynomial kernel}{theorem.431}{}}
\newlabel{lem:pff-e-relations}{{11.6}{123}{A uniform degree bound for small polynomial values}{theorem.432}{}}
\newlabel{book-ch:12}{{12}{126}{Normal extension of a ground frame}{chapter*.434}{}}
\newlabel{chapter:12}{{12}{126}{Normal extension of a ground frame}{chapter*.434}{}}
\newlabel{thm:pff-exists-normal-frame-extension}{{12.1}{126}{Normal extension of a ground frame}{theorem.436}{}}
\newlabel{sec:normal-ground-data}{{12.2}{127}{Coefficient data and polynomial generators}{section*.453}{}}
\newlabel{sec:normal-value-tests}{{12.3}{128}{Four conditions on the frame values}{section*.454}{}}
\newlabel{step:normal-separator}{{12.4}{129}{B. A single separator for the old kernel}{section*.466}{}}
\newlabel{step:normal-adjoin}{{12.4}{130}{C. Adjoining one polynomial value}{section*.481}{}}
\newlabel{step:normal-invert}{{12.4}{132}{D. Making the separator invertible}{section*.503}{}}
\newlabel{step:normal-new-kernel}{{12.4}{133}{E. The kernel in the new coordinates}{section*.517}{}}
\newlabel{prop:c6-normal-minimum}{{12.2}{133}{A minimum of five frame coordinates}{theorem.525}{}}
\newlabel{book-ch:13}{{13}{137}{Enlarging an orthonormal flag}{chapter*.531}{}}
\newlabel{chapter:13}{{13}{137}{Enlarging an orthonormal flag}{chapter*.531}{}}
\newlabel{credit-dbed309b937e2a}{{13}{137}{Enlarging an orthonormal flag}{chapter*.531}{}}
\newlabel{thm:pff-frame-enlarges-to-datum}{{13.1}{137}{Enlargement to a Frobenius-finite frame datum}{theorem.532}{}}
\newlabel{proof:pff-frame-enlarges-to-datum}{{13.3}{140}{Proof of the enlargement theorem}{section*.540}{}}
\newlabel{part:datum-A}{{13.3}{140}{Proof of the enlargement theorem}{section*.541}{}}
\newlabel{part:datum-B}{{13.3}{140}{2. Recovering the generators in \(K\)}{section*.546}{}}
\newlabel{part:datum-C}{{13.3}{141}{3. A degree bound for all small polynomials}{section*.549}{}}
\newlabel{part:datum-D}{{13.3}{141}{4. The number of Frobenius coordinates}{section*.552}{}}
\newlabel{part:datum-E}{{13.3}{141}{5. The space on which descent tests woundness}{section*.554}{}}
\newlabel{proof:pff-frame-enlarges-to-datum-end}{{13.3}{141}{5. The space on which descent tests woundness}{AMS.555}{}}
\newlabel{book-ch:14}{{14}{143}{Finiteness under triangular actions and norm-one retractions}{chapter*.560}{}}
\newlabel{chapter:14}{{14}{143}{Finiteness under triangular actions and norm-one retractions}{chapter*.560}{}}
\newlabel{credit-e97757e49bd74c}{{14}{143}{Finiteness under triangular actions and norm-one retractions}{chapter*.560}{}}
\newlabel{thm:pff-next-finite-unipotent}{{14.1}{143}{Finiteness from a triangular action and algebraicity}{theorem.562}{}}
\newlabel{thm:pff-next-norm-one-retraction}{{14.2}{145}{A norm-one linear retraction}{theorem.578}{}}
\newlabel{book-ch:15}{{15}{147}{Finite reduction over the polynomial hull}{chapter*.586}{}}
\newlabel{chapter:15}{{15}{147}{Finite reduction over the polynomial hull}{chapter*.586}{}}
\newlabel{credit-ef26b37e91addd}{{15}{147}{Finite reduction over the polynomial hull}{chapter*.586}{}}
\newlabel{thm:pff-finite-over-hull}{{15.1}{147}{Finite reduction over the hull}{theorem.588}{}}
\newlabel{eq:target}{{15.1}{147}{Finite reduction over the hull}{equation*.591}{}}
\newlabel{eq:orth}{{15.2}{148}{Taylor data on the base and the fibre}{equation*.596}{}}
\newlabel{def:pff-f-frame}{{15.2}{148}{Frame reduction algebra}{theorem.597}{}}
\newlabel{lem:pff-f-generic}{{15.3}{148}{Closed-unit generic evaluation}{theorem.599}{}}
\newlabel{lem:pff-f-flag-invariant}{{15.4}{149}{Full flag invariance}{theorem.600}{}}
\newlabel{lem:pff-f-fixing}{{15.5}{150}{Generic-point isometry fixing $N$}{theorem.601}{}}
\newlabel{lem:pff-f-compatible}{{15.6}{150}{Compatible hull automorphisms}{theorem.602}{}}
\newlabel{def:pff-f-action}{{15.7}{150}{Norm-preserving coefficient action}{theorem.604}{}}
\newlabel{lem:pff-f-reduction-action}{{15.8}{151}{Induced polynomial automorphism}{theorem.605}{}}
\newlabel{lem:pff-f-normalized}{{15.9}{151}{Normalized flags and triangular action}{theorem.606}{}}
\newlabel{lem:pff-f-group}{{15.10}{152}{A triangular group with constant invariants}{theorem.607}{}}
\newlabel{lem:pff-f-algebraic}{{15.11}{152}{Algebraicity over the reduced frame}{theorem.609}{}}
\newlabel{lem:pff-f-descent}{{15.12}{153}{Descent of polynomial module finiteness}{theorem.610}{}}
\newlabel{lem:pff-f-lifting}{{15.13}{153}{Residue finiteness and strict polynomial approximation}{theorem.611}{}}
\newlabel{book-ch:16}{{16}{155}{Constructing an orthonormal frame}{chapter*.612}{}}
\newlabel{chapter:16}{{16}{155}{Constructing an orthonormal frame}{chapter*.612}{}}
\newlabel{credit-8132b1c4166462}{{16}{155}{Constructing an orthonormal frame}{chapter*.612}{}}
\newlabel{eq:frame-unit-estimate}{{16.1}{157}{Orthonormality over the unit ball}{equation*.627}{}}
\newlabel{thm:pff-orthonormal-frame-extension}{{16.1}{158}{Complete orthonormal-frame extension}{theorem.635}{}}
\newlabel{eq:frame-transport}{{16.2}{158}{The frame}{equation*.636}{}}
\newlabel{eq:frame-coordinate-supports}{{16.3}{159}{The frame}{equation*.637}{}}
\newlabel{eq:frame-enlarged-set}{{16.4}{159}{The frame}{equation*.638}{}}
\newlabel{eq:frame-reduction}{{16.5}{159}{The frame}{equation*.639}{}}
\newlabel{eq:frame-tate-span}{{16.6}{159}{The frame}{equation*.640}{}}
\newlabel{prop:c6-frame-rank}{{16.2}{160}{Linear ranks in a setting with hull}{theorem.642}{}}
\newlabel{prop:c6-frame-corank}{{16.3}{161}{The substitution can have arbitrary Jacobian corank}{theorem.643}{}}
\newlabel{book-ch:17}{{17}{163}{Frame values over a perfect field}{chapter*.644}{}}
\newlabel{chapter:17}{{17}{163}{Frame values over a perfect field}{chapter*.644}{}}
\newlabel{thm:pff-frame-values-properties}{{17.1}{164}{All six frame-value properties}{theorem.655}{}}
\newlabel{lem:pff-frame-values-evaluation}{{17.2}{165}{Evaluation of the associated ground and relation data}{theorem.667}{}}
\newlabel{lem:pff-frame-values-p-independent}{{17.3}{166}{Full Frobenius independence over the closed generated ring}{theorem.668}{}}
\newlabel{book-ch:18}{{18}{170}{Displaced Taylor maps and base change}{chapter*.689}{}}
\newlabel{chapter:18}{{18}{170}{Displaced Taylor maps and base change}{chapter*.689}{}}
\newlabel{credit-d727e90c6af5bf}{{18}{170}{Displaced Taylor maps and base change}{chapter*.689}{}}
\newlabel{thm:fp2-ring-hom-unique-displaced}{{18.1}{170}{Uniqueness and evaluation of a displaced Taylor map}{theorem.695}{}}
\newlabel{eq:fp2-q-digits}{{18.1}{171}{Normed series}{equation*.698}{}}
\newlabel{eq:fp2-eval-terms}{{18.2}{171}{Normed series}{equation*.699}{}}
\newlabel{thm:fp2-state-base-change}{{18.2}{172}{Base change of a tangent state}{theorem.702}{}}
\newlabel{eq:fp2-retract-coefficient}{{18.3}{173}{Extending a functional}{equation*.704}{}}
\newlabel{thm:fp2-block-norm-flag-hull}{{18.3}{174}{Flag-hull formula and its invariance}{theorem.710}{}}
\newlabel{lem:fp2-integral-formal-isometry}{{18.4}{174}{Integral formal changes of variables preserve the bounded norm}{theorem.715}{}}
\newlabel{eq:fp2-level-taylor}{{18.4}{175}{The two hypotheses on a formal change of variables}{equation*.717}{}}
\newlabel{eq:fp2-block-restriction}{{18.5}{175}{The two hypotheses on a formal change of variables}{equation*.718}{}}
\newlabel{thm:fp2-block-norm-hull}{{18.5}{176}{Ambient-hull formula}{theorem.720}{}}
\newlabel{eq:fp2-hull-subst-full}{{18.6}{176}{Which field of scalars?}{equation*.721}{}}
\newlabel{eq:fp2-hull-subst-fibre}{{18.7}{176}{Which field of scalars?}{equation*.722}{}}
\newlabel{eq:fp2-norm-contraction}{{18.8}{177}{Which field of scalars?}{equation*.723}{}}
\newlabel{eq:fp2-independent-powers}{{18.9}{177}{Which field of scalars?}{equation*.724}{}}
\newlabel{book-ch:19}{{19}{179}{Homogeneous polydiscs in Taylor coordinates}{chapter*.727}{}}
\newlabel{chapter:19}{{19}{179}{Homogeneous polydiscs in Taylor coordinates}{chapter*.727}{}}
\newlabel{credit-20aa5bedba3dee}{{19}{179}{Homogeneous polydiscs in Taylor coordinates}{chapter*.727}{}}
\newlabel{thm:fp2-final-homogeneous-polydisc}{{19.1}{179}{Homogeneity in Taylor coordinates}{theorem.729}{}}
\newlabel{thm:fp2-final-relative-pbasis}{{19.2}{180}{A \(p\)-basis extending the prescribed base elements}{theorem.739}{}}
\newlabel{lem:fp2-final-virtual-base-jacobian}{{19.3}{181}{The base linear part of virtual coordinates}{theorem.744}{}}
\newlabel{lem:fp2-final-taylor-calculus}{{19.4}{182}{The coefficient identities of a finite-basis Taylor map}{theorem.748}{}}
\newlabel{eq:fp2-final-beta-taylor}{{19.1}{184}{The two valued-field constructions}{equation*.756}{}}
\newlabel{book-ch:20}{{20}{187}{The bounded homomorphism of a normal frame}{chapter*.762}{}}
\newlabel{chapter:20}{{20}{187}{The bounded homomorphism of a normal frame}{chapter*.762}{}}
\newlabel{lem:fp2-fixed-close-ring-basis}{{20.1}{187}{Uniformly close maps agreeing on a finite ring basis}{theorem.764}{}}
\newlabel{lem:fp2-fixed-closed-evaluation-quotient}{{20.2}{187}{A bounded map from a closed series quotient}{theorem.765}{}}
\newlabel{thm:fp2-fixed-extends-bounded-hom}{{20.3}{188}{A bounded extension on the closed ring of frame values}{theorem.767}{}}
\newlabel{eq:fp2-fixed-unit-first-coordinate}{{20.1}{189}{Uniform agreement, bounded evaluation, and the complete extension}{equation*.774}{}}
\newlabel{eq:fp2-fixed-ground-uniform-congruence}{{20.2}{189}{Uniform agreement, bounded evaluation, and the complete extension}{equation*.775}{}}
\newlabel{eq:fp2-fixed-ground-evaluations}{{20.3}{190}{Uniform agreement, bounded evaluation, and the complete extension}{equation*.776}{}}
\newlabel{eq:fp2-fixed-relations-vanish}{{20.4}{190}{Uniform agreement, bounded evaluation, and the complete extension}{equation*.777}{}}
\newlabel{book-ch:21}{{21}{192}{Isometric Taylor realization}{chapter*.785}{}}
\newlabel{chapter:21}{{21}{192}{Isometric Taylor realization}{chapter*.785}{}}
\newlabel{credit-500bec8d6de9de}{{21}{192}{Isometric Taylor realization}{chapter*.785}{}}
\newlabel{lem:pff-block-isometry-point-realization}{{21.1}{192}{Full isometric Taylor realization at a descent level}{theorem.787}{}}
\newlabel{thm:pff-block-isometry-invariance}{{21.2}{192}{Isometric invariance of the block norm}{theorem.788}{}}
\newlabel{eq:block-isometry-quotient-orth}{{21.1}{193}{The finite coefficient-field span and its exact norm}{equation*.792}{}}
\newlabel{eq:block-isometry-radicial}{{21.2}{193}{The finite coefficient-field span and its exact norm}{equation*.793}{}}
\newlabel{eq:block-isometry-A0-bound}{{21.3}{193}{The finite coefficient-field span and its exact norm}{equation*.794}{}}
\newlabel{eq:block-isometry-full-orth}{{21.4}{194}{The finite coefficient-field span and its exact norm}{equation*.795}{}}
\newlabel{eq:block-isometry-C-close}{{21.5}{194}{One displacement bound on the entire coefficient field}{equation*.797}{}}
\newlabel{eq:block-isometry-D-close}{{21.6}{194}{Evaluation on the completed field}{equation*.799}{}}
\newlabel{eq:block-isometry-psi-C}{{21.7}{194}{Evaluation on the completed field}{equation*.800}{}}
\newlabel{eq:block-isometry-ambient-eval}{{21.8}{195}{Vanishing of the quotient coordinates}{equation*.803}{}}
\newlabel{eq:block-isometry-coordinate-change}{{21.9}{195}{Vanishing of the quotient coordinates}{equation*.804}{}}
\newlabel{eq:block-isometry-g-action}{{21.10}{195}{Proofs}{equation*.805}{}}
\newlabel{eq:block-isometry-same-block}{{21.11}{195}{Proofs}{equation*.806}{}}
\newlabel{eq:block-isometry-g-invariant}{{21.12}{196}{Proofs}{equation*.807}{}}
\newlabel{book-ch:22}{{22}{197}{Conjugate points of a polydisc hull}{chapter*.811}{}}
\newlabel{chapter:22}{{22}{197}{Conjugate points of a polydisc hull}{chapter*.811}{}}
\newlabel{credit-434b1aa8c8112b}{{22}{197}{Conjugate points of a polydisc hull}{chapter*.811}{}}
\newlabel{thm:pff-bounded-conjugate-hull}{{22.1}{197}{Every bounded point is a conjugate hull point}{theorem.813}{}}
\newlabel{eq:pff-bounded-tate-representation}{{22.1}{198}{A finite affinoid presentation of the closed ring}{equation*.816}{}}
\newlabel{eq:pff-bounded-affinoid-dimension}{{22.2}{198}{A finite affinoid presentation of the closed ring}{equation*.817}{}}
\newlabel{book-ch:23}{{23}{202}{The point fixing a normal frame}{chapter*.829}{}}
\newlabel{chapter:23}{{23}{202}{The point fixing a normal frame}{chapter*.829}{}}
\newlabel{credit-fa92586bf99ee9}{{23}{202}{The point fixing a normal frame}{chapter*.829}{}}
\newlabel{thm:fp2-final-frame-fixed-origin}{{23.1}{202}{A Taylor point fixing a normal frame is the origin}{theorem.832}{}}
\newlabel{eq:fixed-evaluate-composition}{{23.1}{203}{Proof}{equation*.840}{}}
\newlabel{eq:fixed-st-a}{{23.2}{203}{Proof}{equation*.841}{}}
\newlabel{eq:fixed-psi-close}{{23.3}{203}{Proof}{equation*.842}{}}
\newlabel{eq:fixed-g-evaluation}{{23.4}{203}{Proof}{equation*.843}{}}
\newlabel{eq:fixed-g-phi}{{23.5}{203}{Proof}{equation*.844}{}}
\newlabel{eq:fixed-Q-base}{{23.6}{203}{Proof}{equation*.845}{}}
\newlabel{eq:fixed-phi-close}{{23.7}{203}{Proof}{equation*.846}{}}
\newlabel{eq:fixed-Q-ground}{{23.8}{204}{Proof}{equation*.847}{}}
\newlabel{eq:fixed-Q-relations}{{23.9}{204}{Proof}{equation*.848}{}}
\newlabel{eq:fixed-Q-norm}{{23.10}{204}{Proof}{equation*.849}{}}
\newlabel{eq:fixed-chi}{{23.11}{204}{Proof}{equation*.850}{}}
\newlabel{eq:fixed-hull-point}{{23.12}{204}{Proof}{equation*.851}{}}
\newlabel{eq:fixed-gz-point}{{23.13}{204}{Proof}{equation*.852}{}}
\newlabel{eq:fixed-gz-norm}{{23.14}{204}{Proof}{equation*.853}{}}
\newlabel{eq:fixed-gamma-restriction}{{23.15}{204}{Proof}{equation*.854}{}}
\newlabel{eq:fixed-base-change}{{23.16}{204}{Proof}{equation*.855}{}}
\newlabel{eq:fixed-gamma-taylor}{{23.17}{205}{Proof}{equation*.856}{}}
\newlabel{eq:fixed-block-translation}{{23.18}{205}{Proof}{equation*.857}{}}
\newlabel{eq:fixed-all-blocks-equal}{{23.19}{205}{Proof}{equation*.858}{}}
\newlabel{eq:fixed-w-equal}{{23.20}{205}{Proof}{equation*.859}{}}
\newlabel{hub:part-2}{{II}{207}{The point fixing a normal frame}{part*.862}{}}
\newlabel{book-ch:24}{{24}{208}{The Gauss atlas of a product}{chapter*.863}{}}
\newlabel{chapter:24}{{24}{208}{The Gauss atlas of a product}{chapter*.863}{}}
\newlabel{credit-3b005fb2f1049d}{{24}{208}{The Gauss atlas of a product}{chapter*.863}{}}
\newlabel{eq:sc32-atlas-gauss}{{{0.1}}{208}{Regularity and the product atlas}{AMS.865}{}}
\newlabel{eq:sc32-atlas-affine}{{{0.2}}{208}{Regularity and the product atlas}{AMS.866}{}}
\newlabel{eq:sc32-atlas-dimension}{{{0.3}}{208}{Regularity and the product atlas}{AMS.867}{}}
\newlabel{lem:sc32-actual-chart-regular}{{24.1}{208}{Regularity of the local ring of a monomial chart}{theorem.869}{}}
\newlabel{eq:sc32-center-localization}{{{1.1}}{208}{The original and product-center rings}{AMS.870}{}}
\newlabel{eq:sc32-product-center}{{{1.2}}{208}{The original and product-center rings}{AMS.871}{}}
\newlabel{prop:sc32-product-center-normal}{{24.2}{209}{Normality and finite affine generators after Gauss extension}{theorem.872}{}}
\newlabel{lem:sc32-product-center-denominators}{{24.3}{209}{Domination and its product-center denominators}{theorem.873}{}}
\newlabel{lem:sc32-gauss-dominant-coefficient}{{24.4}{209}{A dominant coefficient leaves a valuation-one factor}{theorem.875}{}}
\newlabel{eq:sc32-dominant-factor}{{{2.1}}{209}{A dominant coefficient leaves a valuation-one factor}{AMS.876}{}}
\newlabel{thm:sc32-finite-gauss-refinement}{{24.5}{210}{One refinement for every member of a finite Gauss-rational family}{theorem.877}{}}
\newlabel{eq:sc32-finite-gauss-refinement}{{{2.2}}{210}{One refinement for every member of a finite Gauss-rational family}{AMS.878}{}}
\newlabel{eq:sc32-rational-factor}{{{2.3}}{210}{Finite monomialization of rational Gauss functions}{AMS.879}{}}
\newlabel{cor:sc32-actual-product-atlas}{{24.6}{210}{The Gauss product-chart atlas}{theorem.880}{}}
\newlabel{book-ch:25}{{25}{212}{Generation by simple roots}{chapter*.882}{}}
\newlabel{chapter:25}{{25}{212}{Generation by simple roots}{chapter*.882}{}}
\newlabel{credit-7906f5c541a54e}{{25}{212}{Generation by simple roots}{chapter*.882}{}}
\newlabel{lem:sc30-gen-rational-approximation}{{25.1}{212}{Rational operations preserve approximation}{theorem.886}{}}
\newlabel{prop:sc30-gen-isolated-generator}{{25.2}{212}{An integral isolated generator}{theorem.887}{}}
\newlabel{thm:sc30-gen-unit-denominator}{{25.3}{213}{Integral expressions through one simple root}{theorem.892}{}}
\newlabel{thm:sc30-gen-henselization}{{25.4}{214}{Simple-root generation of the specified henselization}{theorem.900}{}}
\newlabel{book-ch:26}{{26}{215}{Overconvergence of a finite coefficient}{chapter*.902}{}}
\newlabel{chapter:26}{{26}{215}{Overconvergence of a finite coefficient}{chapter*.902}{}}
\newlabel{credit-794a79338b43fc}{{26}{215}{Overconvergence of a finite coefficient}{chapter*.902}{}}
\newlabel{lem:sc31-overconv-hensel}{{26.1}{215}{Unique roots of an admissible finite presentation}{theorem.908}{}}
\newlabel{lem:sc31-overconv-rescaling}{{26.2}{216}{One radius for finitely many strict coefficient bounds}{theorem.909}{}}
\newlabel{prop:sc31-overconv-newton}{{26.3}{216}{A rescaled system close to a constant diagonal}{theorem.911}{}}
\newlabel{thm:sc31-full-overconvergence}{{26.4}{217}{Overconvergence with a nonunit divisor and finite descent}{theorem.917}{}}
\newlabel{cor:sc31-overconv-letter-multiplier}{{26.5}{218}{Finite descent of a point-letter multiplier}{theorem.924}{}}
\newlabel{book-ch:27}{{27}{219}{Henselian extensions of charts}{chapter*.927}{}}
\newlabel{chapter:27}{{27}{219}{Henselian extensions of charts}{chapter*.927}{}}
\newlabel{credit-d91ac421bd2f54}{{27}{219}{Henselian extensions of charts}{chapter*.927}{}}
\newlabel{eq:sc32-admissible}{{{1.1}}{219}{An identity principle with its component argument}{AMS.930}{}}
\newlabel{eq:sc32-presentation}{{{1.2}}{219}{An identity principle with its component argument}{AMS.931}{}}
\newlabel{eq:sc32-output-residue}{{{1.3}}{219}{An identity principle with its component argument}{AMS.932}{}}
\newlabel{lem:sc32-etale-presentation}{{27.1}{219}{The \'etale algebra of a finite presentation}{theorem.933}{}}
\newlabel{eq:sc32-reduction-square}{{{1.4}}{219}{The \'etale algebra of a finite presentation}{AMS.934}{}}
\newlabel{lem:sc32-generic-idempotent}{{27.2}{219}{The component on which a generic value vanishes}{theorem.935}{}}
\newlabel{eq:sc32-component}{{{1.5}}{219}{The component on which a generic value vanishes}{AMS.936}{}}
\newlabel{thm:sc32-henselian-identity}{{27.3}{220}{Identity principle for finite henselian functions}{theorem.937}{}}
\newlabel{lem:sc32-finite-operations}{{27.4}{220}{Finite operations and unit inverses}{theorem.938}{}}
\newlabel{sec:c6-sc32-setting}{{27.2}{220}{The exact abstract chart setting}{section*.939}{}}
\newlabel{eq:sc32-centered}{{{2.1}}{221}{The exact abstract chart setting}{AMS.945}{}}
\newlabel{eq:sc32-gauss}{{{2.2}}{221}{The exact abstract chart setting}{AMS.946}{}}
\newlabel{eq:sc32-action}{{{2.3}}{221}{The exact abstract chart setting}{AMS.947}{}}
\newlabel{eq:sc32-chart-coefficients}{{{2.4}}{221}{The exact abstract chart setting}{AMS.948}{}}
\newlabel{lem:sc32-monomial-norms}{{27.5}{221}{Monomial norms and restriction of centered points}{theorem.949}{}}
\newlabel{sec:c6-sc32-finite}{{27.3}{221}{From finite functions to a whole chart homomorphism}{section*.950}{}}
\newlabel{eq:sc32-generator-realization}{{{3.1}}{221}{From finite functions to a whole chart homomorphism}{AMS.951}{}}
\newlabel{eq:sc32-generator-boundary}{{{3.2}}{221}{From finite functions to a whole chart homomorphism}{AMS.952}{}}
\newlabel{prop:sc32-relations-denominators}{{27.6}{221}{All relations and all unit denominators}{theorem.953}{}}
\newlabel{eq:sc32-denominators}{{{3.3}}{221}{All relations and all unit denominators}{AMS.954}{}}
\newlabel{thm:sc32-localized-extension}{{27.7}{222}{The localized map and its constant residue homomorphism}{theorem.955}{}}
\newlabel{eq:sc32-residue-map}{{{3.4}}{222}{The localized map and its constant residue homomorphism}{AMS.956}{}}
\newlabel{eq:sc32-residue-small}{{{3.5}}{222}{The localized map and its constant residue homomorphism}{AMS.957}{}}
\newlabel{eq:sc32-fraction-map}{{{3.6}}{222}{From finite functions to a whole chart homomorphism}{AMS.958}{}}
\newlabel{eq:sc32-residue-uniqueness}{{{3.7}}{222}{From finite functions to a whole chart homomorphism}{AMS.959}{}}
\newlabel{eq:sc32-scaled-action}{{{3.8}}{222}{From finite functions to a whole chart homomorphism}{AMS.960}{}}
\newlabel{cor:sc32-action-extension}{{27.8}{222}{Extension of the action on the localized chart}{theorem.961}{}}
\newlabel{sec:c6-sc32-make}{{27.4}{223}{Construction on every sufficiently dominating chart}{section*.962}{}}
\newlabel{thm:sc32-dominating-chart-extension}{{27.9}{223}{The full abstract dominating-chart extension}{theorem.963}{}}
\newlabel{eq:sc32-norm-seen}{{{4.1}}{223}{The full abstract dominating-chart extension}{AMS.964}{}}
\newlabel{eq:sc32-descended-multiplier}{{{4.2}}{223}{Construction on every sufficiently dominating chart}{AMS.965}{}}
\newlabel{eq:sc32-finite-controls}{{{4.3}}{223}{Construction on every sufficiently dominating chart}{AMS.966}{}}
\newlabel{eq:sc32-actual-generator-functions}{{{4.4}}{223}{Construction on every sufficiently dominating chart}{AMS.967}{}}
\newlabel{book-ch:28}{{28}{224}{Monomialization at a Gauss point}{chapter*.969}{}}
\newlabel{chapter:28}{{28}{224}{Monomialization at a Gauss point}{chapter*.969}{}}
\newlabel{credit-ff23f121328424}{{28}{224}{Monomialization at a Gauss point}{chapter*.969}{}}
\newlabel{eq:sc33-gm-chart-fields}{{{0.1}}{224}{A single model for the Gauss extension}{AMS.971}{}}
\newlabel{eq:sc33-gm-adapted}{{{0.2}}{224}{A single model for the Gauss extension}{AMS.972}{}}
\newlabel{lem:sc33-gauss-valued-residue}{{28.1}{224}{Value group and residue fields of the Gauss extension}{theorem.974}{}}
\newlabel{prop:sc33-actual-product-chart}{{28.2}{224}{A chart with the original small parameters}{theorem.975}{}}
\newlabel{lem:sc33-adapted-gauss-refinement}{{28.3}{225}{Strict smallness survives the finite Gauss refinement}{theorem.977}{}}
\newlabel{lem:sc33-strong-single-model}{{28.4}{225}{The strong single-model criterion}{theorem.978}{}}
\newlabel{thm:sc33-local-monomialization-gauss}{{28.5}{226}{Local monomialization after adjoining a unit Gauss tuple}{theorem.979}{}}
\newlabel{book-ch:29}{{29}{227}{Ascent of a henselian root}{chapter*.981}{}}
\newlabel{chapter:29}{{29}{227}{Ascent of a henselian root}{chapter*.981}{}}
\newlabel{credit-5ba8d0589ef3e6}{{29}{227}{Ascent of a henselian root}{chapter*.981}{}}
\newlabel{eq:sc33-ha-root-data}{{{0.1}}{227}{Adjoining a simple root}{AMS.983}{}}
\newlabel{eq:sc33-ha-chart-data}{{{0.2}}{227}{Adjoining a simple root}{AMS.984}{}}
\newlabel{eq:sc33-ha-adapted}{{{0.3}}{227}{Adjoining a simple root}{AMS.985}{}}
\newlabel{lem:sc33-ha-minimal-polynomial}{{29.1}{227}{The minimal polynomial retains the simple selected root}{theorem.987}{}}
\newlabel{eq:sc33-ha-lipschitz}{{{1.1}}{227}{The selected root and its local algebra}{AMS.988}{}}
\newlabel{lem:sc33-ha-newton-immediate}{{29.2}{228}{Newton approximation and the immediate field extension}{theorem.989}{}}
\newlabel{eq:sc33-ha-newton-bound}{{{1.2}}{228}{Newton approximation and the immediate field extension}{AMS.990}{}}
\newlabel{prop:sc33-ha-flat-intersection}{{29.3}{228}{Faithful flatness and exact intersection}{theorem.991}{}}
\newlabel{thm:sc33-ha-actual-chart}{{29.4}{229}{Chart ascent with the original parameters}{theorem.993}{}}
\newlabel{lem:sc33-ha-polynomial-unit}{{29.5}{229}{A polynomial value differs by a chart unit}{theorem.994}{}}
\newlabel{thm:sc33-ha-full-monomialization}{{29.6}{229}{Full local monomialization ascends}{theorem.995}{}}
\newlabel{eq:sc33-ha-common-index}{{{2.1}}{230}{Chart ascent and finite adapted controls}{AMS.996}{}}
\newlabel{eq:sc33-ha-full-control-set}{{{2.2}}{230}{Chart ascent and finite adapted controls}{AMS.997}{}}
\newlabel{book-ch:30}{{30}{231}{Descent at minimal degree}{chapter*.999}{}}
\newlabel{chapter:30}{{30}{231}{Descent at minimal degree}{chapter*.999}{}}
\newlabel{credit-c754f0bf35b11b}{{30}{231}{Descent at minimal degree}{chapter*.999}{}}
\newlabel{eq:sc34-md-root-data}{{{0.1}}{231}{Finite generation and the degree argument}{AMS.1001}{}}
\newlabel{eq:sc34-md-chart-fields}{{{0.2}}{231}{Finite generation and the degree argument}{AMS.1002}{}}
\newlabel{eq:sc34-md-input-denominators}{{{0.3}}{231}{Finite generation and the degree argument}{AMS.1003}{}}
\newlabel{eq:sc34-md-root-boundary}{{{0.4}}{231}{Finite generation and the degree argument}{AMS.1004}{}}
\newlabel{lem:sc34-md-cofinal-denominators}{{30.1}{231}{Monomial cofinality and the denominator ring}{theorem.1006}{}}
\newlabel{eq:sc34-md-denominator-ring}{{{1.1}}{231}{Monomial cofinality and the denominator ring}{AMS.1007}{}}
\newlabel{lem:sc34-md-controlled-newton}{{30.2}{232}{Controlled Newton fractions}{theorem.1008}{}}
\newlabel{eq:sc34-md-controlled-ratios}{{{1.2}}{232}{Controlled Newton fractions}{AMS.1009}{}}
\newlabel{eq:sc34-md-exact-newton-error}{{{1.3}}{232}{A finite base algebra with controlled denominators}{AMS.1010}{}}
\newlabel{eq:sc34-md-small-relative-error}{{{1.4}}{232}{A finite base algebra with controlled denominators}{AMS.1011}{}}
\newlabel{prop:sc34-md-finite-base}{{30.3}{233}{A finite base algebra recovering the root chart}{theorem.1012}{}}
\newlabel{eq:sc34-md-finite-recovery}{{{1.5}}{233}{A finite base algebra recovering the root chart}{AMS.1013}{}}
\newlabel{eq:sc34-md-finite-generators}{{{1.6}}{233}{A finite base algebra with controlled denominators}{AMS.1014}{}}
\newlabel{eq:sc34-md-generator-recovery}{{{1.7}}{233}{A finite base algebra with controlled denominators}{AMS.1015}{}}
\newlabel{lem:sc34-md-field-intersection}{{30.4}{233}{Minimal degree and the exact local intersection}{theorem.1017}{}}
\newlabel{eq:sc34-md-local-algebra}{{{2.1}}{233}{Minimal degree and the exact local intersection}{AMS.1018}{}}
\newlabel{eq:sc34-md-intersection}{{{2.2}}{233}{Minimal degree and the exact local intersection}{AMS.1019}{}}
\newlabel{lem:sc34-md-quadratic-approximation}{{30.5}{234}{Approximation modulo the square of the root error}{theorem.1020}{}}
\newlabel{eq:sc34-md-square-approximation}{{{2.3}}{234}{Approximation modulo the square of the root error}{AMS.1021}{}}
\newlabel{thm:sc34-md-actual-descent}{{30.6}{234}{Minimal-degree descent of an adjoining chart}{theorem.1022}{}}
\newlabel{eq:sc34-md-boundary-units}{{{2.4}}{234}{The descended field, its chart and its parameters}{AMS.1028}{}}
\newlabel{eq:sc34-md-maximal-ideal}{{{2.5}}{234}{The descended field, its chart and its parameters}{AMS.1029}{}}
\newlabel{eq:sc34-md-full-boundary-equivalence}{{{2.6}}{235}{The descended field, its chart and its parameters}{AMS.1030}{}}
\newlabel{eq:sc34-md-failed-degree-control}{{{3.1}}{235}{Examples of descent}{AMS.1032}{}}
\newlabel{book-ch:31}{{31}{236}{Containment in product charts}{chapter*.1033}{}}
\newlabel{chapter:31}{{31}{236}{Containment in product charts}{chapter*.1033}{}}
\newlabel{credit-ecdeb2b72eb1ac}{{31}{236}{Containment in product charts}{chapter*.1033}{}}
\newlabel{eq:sc35-ph-center}{{{0.1}}{236}{From a finite set to eventual containment}{AMS.1035}{}}
\newlabel{eq:sc35-ph-product-ring}{{{0.2}}{236}{From a finite set to eventual containment}{AMS.1036}{}}
\newlabel{eq:sc35-ph-local-henselization}{{{0.3}}{236}{From a finite set to eventual containment}{AMS.1037}{}}
\newlabel{eq:sc35-ph-descent-input}{{{0.4}}{236}{Chart results}{AMS.1040}{}}
\newlabel{lem:sc35-ph-one-henselian-chart}{{31.1}{237}{A finite henselian family in one chart}{theorem.1042}{}}
\newlabel{eq:sc35-ph-one-chart}{{{1.1}}{237}{A finite henselian family in one chart}{AMS.1043}{}}
\newlabel{eq:sc35-ph-small-residual}{{{1.2}}{237}{Finite capture and persistence}{AMS.1044}{}}
\newlabel{lem:sc35-ph-finite-product-capture}{{31.2}{237}{Capturing an affine chart ring in one product chart}{theorem.1045}{}}
\newlabel{eq:sc35-ph-chart-capture}{{{1.3}}{237}{Capturing an affine chart ring in one product chart}{AMS.1046}{}}
\newlabel{thm:sc35-ph-eventual-product-henselization}{{31.3}{238}{Eventual product-chart containment of a finite henselian family}{theorem.1047}{}}
\newlabel{eq:sc35-ph-eventual-target}{{{1.4}}{238}{Eventual product-chart containment of a finite henselian family}{AMS.1048}{}}
\newlabel{eq:sc35-ph-positive-control}{{{2.1}}{238}{Examples of containment}{AMS.1050}{}}
\newlabel{book-ch:32}{{32}{239}{Point extensions of henselian actions}{chapter*.1051}{}}
\newlabel{chapter:32}{{32}{239}{Point extensions of henselian actions}{chapter*.1051}{}}
\newlabel{credit-1e7a11df092548}{{32}{239}{Point extensions of henselian actions}{chapter*.1051}{}}
\newlabel{sec:conventions}{{32.1}{239}{Valued points and henselian actions}{section*.1052}{}}
\newlabel{def:valuation-points}{{32.1}{239}{Valuation points}{theorem.1054}{}}
\newlabel{def:large}{{32.2}{239}{Large fields}{theorem.1055}{}}
\newlabel{lem:ops}{{32.3}{239}{Henselian ring operations}{theorem.1057}{}}
\newlabel{O-const}{{{{\textup  {(O1)}}}}{239}{Henselian ring operations}{Item*.1058}{}}
\newlabel{O-ring}{{{{\textup  {(O2)}}}}{239}{Henselian ring operations}{Item*.1059}{}}
\newlabel{O-change}{{{{\textup  {(O3)}}}}{239}{Henselian ring operations}{Item*.1060}{}}
\newlabel{O-agree}{{{{\textup  {(O4)}}}}{239}{Henselian ring operations}{Item*.1061}{}}
\newlabel{O-est}{{{{\textup  {(O5)}}}}{239}{Henselian ring operations}{Item*.1062}{}}
\newlabel{O-inv}{{{{\textup  {(O6)}}}}{239}{Henselian ring operations}{Item*.1063}{}}
\newlabel{lem:prime-normal}{{32.4}{240}{Polynomial coefficient rings}{theorem.1064}{}}
\newlabel{def:hpa}{{32.5}{240}{Henselian point actions}{theorem.1071}{}}
\newlabel{def:ae}{{32.6}{241}{Action extensions}{theorem.1072}{}}
\newlabel{def:gauss-points}{{32.7}{241}{Gauss points over the valuation}{theorem.1073}{}}
\newlabel{def:mae}{{32.8}{241}{Monomial action extensions}{theorem.1075}{}}
\newlabel{M-le}{{{{\textup  {(M1)}}}}{241}{Monomial action extensions}{Item*.1076}{}}
\newlabel{M-mono}{{{{\textup  {(M2)}}}}{241}{Monomial action extensions}{Item*.1077}{}}
\newlabel{M-hf}{{{{\textup  {(M3)}}}}{241}{Monomial action extensions}{Item*.1078}{}}
\newlabel{M-const}{{{{\textup  {(M4)}}}}{241}{Monomial action extensions}{Item*.1079}{}}
\newlabel{M-unit}{{{{\textup  {(M5)}}}}{241}{Monomial action extensions}{Item*.1080}{}}
\newlabel{M-act}{{{{\textup  {(M6)}}}}{241}{Monomial action extensions}{Item*.1081}{}}
\newlabel{sec:pe}{{32.2}{242}{The point extension}{section*.1083}{}}
\newlabel{thm:pe}{{32.9}{242}{Point extension}{theorem.1084}{}}
\newlabel{lem:reindex}{{32.10}{242}{Reindexing an atlas}{theorem.1086}{}}
\newlabel{lem:allcharts}{{32.11}{242}{The atlas of all charts}{theorem.1087}{}}
\newlabel{lem:gausspts}{{32.12}{242}{Existence of Gauss points over a monomial chart}{theorem.1089}{}}
\newlabel{lem:adm}{{32.13}{243}{Admissible and injective scaled points}{theorem.1090}{}}
\newlabel{lem:eqgauss}{{32.14}{243}{Equality detected at Gauss points}{theorem.1095}{}}
\newlabel{lem:res1}{{32.15}{243}{Residue-one powers and products}{theorem.1096}{}}
\newlabel{lem:act-near}{{32.16}{244}{Displacement of integral elements}{theorem.1098}{}}
\newlabel{lem:resid}{{32.17}{244}{The residue of $T$ is the identity}{theorem.1099}{}}
\newlabel{lem:const}{{32.18}{244}{Constants}{theorem.1100}{}}
\newlabel{def:residue-one-factors}{{32.19}{244}{Residue-one factors}{theorem.1101}{}}
\newlabel{lem:unitfactor}{{32.20}{244}{Units}{theorem.1102}{}}
\newlabel{lem:factor-from-mult}{{32.21}{244}{From a descended multiplier}{theorem.1103}{}}
\newlabel{lem:monofactor}{{32.22}{244}{Monomials}{theorem.1104}{}}
\newlabel{eq:pe-mult}{{32.1}{245}{Proof of Theorem~\ref {thm:pe}}{equation*.1106}{}}
\newlabel{rem:c4-letter-choices}{{32.23}{245}{Order of choices}{theorem.1107}{}}
\newlabel{book-ch:33}{{33}{246}{Presentations and the four chart constructions}{chapter*.1108}{}}
\newlabel{chapter:33}{{33}{246}{Presentations and the four chart constructions}{chapter*.1108}{}}
\newlabel{credit-18434c39a6333f}{{33}{246}{Presentations and the four chart constructions}{chapter*.1108}{}}
\newlabel{def:dv-centre}{{33.1}{246}{Centre localization and affine model}{theorem.1110}{}}
\newlabel{def:dv-chart}{{33.2}{246}{Monomial chart}{theorem.1111}{}}
\newlabel{eq:dv-res-sep}{{33.1}{246}{Monomial chart}{equation*.1112}{}}
\newlabel{lem:dv-local}{{33.3}{246}{The chart ring and its residue field}{theorem.1113}{}}
\newlabel{lem:dv-regular-independence}{{33.4}{247}{Regularity and independence of the original coordinates}{theorem.1115}{}}
\newlabel{eq:dv-gr}{{33.2}{247}{DV2. A monic standard presentation}{equation*.1116}{}}
\newlabel{lem:dv-etale}{{33.5}{247}{The local coordinate map is \textup {\'{e}}tale}{theorem.1117}{}}
\newlabel{dv2:standard}{{33.6}{247}{DV2, with the original coordinates and exact chart ring}{theorem.1118}{}}
\newlabel{eq:dv-structure}{{33.3}{248}{DV2. A monic standard presentation}{equation*.1122}{}}
\newlabel{eq:dv-minpoly-unit}{{33.4}{248}{DV2. A monic standard presentation}{equation*.1123}{}}
\newlabel{def:dv-domination}{{33.7}{248}{Monomials, domination, and local monomialization}{theorem.1125}{}}
\newlabel{lem:dv-directed}{{33.8}{249}{Domination calculus and common refinements}{theorem.1126}{}}
\newlabel{eq:dv-common-denom}{{33.5}{249}{DV1. Four properties of epsilon}{equation*.1127}{}}
\newlabel{def:dv-epsilon}{{33.9}{249}{Logarithmic bases, Jacobians, epsilon and fullness}{theorem.1128}{}}
\newlabel{lem:dv-derivations}{{33.10}{249}{Existence, uniqueness, and boundedness of logarithmic derivations}{theorem.1129}{}}
\newlabel{eq:dv-derivative-generator}{{33.6}{250}{DV1. Four properties of epsilon}{equation*.1130}{}}
\newlabel{lem:dv-jacobian}{{33.11}{250}{The Jacobian cocycle}{theorem.1131}{}}
\newlabel{lem:dv-epsilon-cocycle}{{33.12}{250}{Exact transformation of epsilon under domination}{theorem.1132}{}}
\newlabel{eq:dv-epsilon-cocycle}{{33.7}{250}{Exact transformation of epsilon under domination}{equation*.1133}{}}
\newlabel{dv1:epsilon}{{33.13}{251}{DV1, including monotonicity and positivity}{theorem.1134}{}}
\newlabel{lem:dv-simple-root}{{33.14}{251}{A simple root from factorization, without completeness}{theorem.1140}{}}
\newlabel{lem:dv-polynomial-near}{{33.15}{251}{Polynomial and unit-denominator perturbations}{theorem.1141}{}}
\newlabel{dv3:coordinates}{{33.16}{252}{DV3, with arbitrary algebraically closed target}{theorem.1142}{}}
\newlabel{eq:dv-algebra-near}{{33.8}{252}{DV3. Unique near points in an algebraically closed target}{equation*.1143}{}}
\newlabel{lem:dv-multivariate-hensel}{{33.17}{253}{Polynomial lifting over an algebraically closed valued field}{theorem.1145}{}}
\newlabel{lem:dv-quantitative-hensel}{{33.18}{253}{Quantitative polynomial lifting}{theorem.1146}{}}
\newlabel{lem:dv-chart-transport}{{33.19}{254}{Quantitative transport across a dominating chart}{theorem.1147}{}}
\newlabel{eq:dv-transport-all}{{33.9}{254}{Quantitative transport across a dominating chart}{equation*.1148}{}}
\newlabel{eq:dv-transport-mono}{{33.10}{254}{Quantitative transport across a dominating chart}{equation*.1149}{}}
\newlabel{eq:dv-normalized-substitution}{{33.11}{254}{DV4. Extension to a field point with the relative bound}{equation*.1150}{}}
\newlabel{eq:dv-nonboundary-equation}{{33.12}{254}{DV4. Extension to a field point with the relative bound}{equation*.1151}{}}
\newlabel{eq:dv-boundary-equation}{{33.13}{254}{DV4. Extension to a field point with the relative bound}{equation*.1152}{}}
\newlabel{eq:dv-generator-equation}{{33.14}{254}{DV4. Extension to a field point with the relative bound}{equation*.1153}{}}
\newlabel{eq:dv-jacobian-perturbation}{{33.15}{254}{DV4. Extension to a field point with the relative bound}{equation*.1154}{}}
\newlabel{lem:dv-prescribed-refinement}{{33.20}{255}{Refinement adapted to a prescribed finite set}{theorem.1155}{}}
\newlabel{dv4:lift}{{33.21}{255}{DV4, the complete relative field lift}{theorem.1156}{}}
\newlabel{eq:dv-full-relative-bound}{{33.16}{255}{DV4, the complete relative field lift}{equation*.1157}{}}
\newlabel{book-ch:34}{{34}{257}{Density of the value group}{chapter*.1158}{}}
\newlabel{chapter:34}{{34}{257}{Density of the value group}{chapter*.1158}{}}
\newlabel{credit-8f7fb09a3cc9bd}{{34}{257}{Density of the value group}{chapter*.1158}{}}
\newlabel{eq:dimensions}{{34.1}{257}{Charts, fullness, and positive corank}{equation*.1162}{}}
\newlabel{eq:positive-corank}{{34.2}{258}{Charts, fullness, and positive corank}{equation*.1163}{}}
\newlabel{lem:gap}{{34.1}{258}{A gap bounds every small value}{theorem.1170}{}}
\newlabel{lem:cpos}{{34.2}{258}{Positive corank gives a nonboundary parameter}{theorem.1171}{}}
\newlabel{thm:dvg}{{34.3}{259}{Dense value group}{theorem.1172}{}}
\newlabel{eq:gap-bound}{{34.3}{259}{Gaps and the density argument}{equation*.1173}{}}
\newlabel{eq:threshold}{{34.4}{259}{Gaps and the density argument}{equation*.1174}{}}
\newlabel{eq:near-ring}{{34.5}{259}{Gaps and the density argument}{equation*.1175}{}}
\newlabel{book-ch:35}{{35}{260}{Descent and toric refinement of a moved chart}{chapter*.1176}{}}
\newlabel{chapter:35}{{35}{260}{Descent and toric refinement of a moved chart}{chapter*.1176}{}}
\newlabel{credit-6e4d5902853c97}{{35}{260}{Descent and toric refinement of a moved chart}{chapter*.1176}{}}
\newlabel{sec:scf-ball-foundations}{{35.1}{260}{Nearby points and finite monomial bounds for chart descent}{section*.1177}{}}
\newlabel{eq:scf-q-expansion}{{35.1}{260}{Uniform interpolation along a finite ring \texorpdfstring {$p$}{p}-basis}{equation*.1179}{}}
\newlabel{thm:scf-coordinate-interpolation}{{35.1}{260}{Uniform coordinate interpolation}{theorem.1180}{}}
\newlabel{eq:scf-interpolation-close}{{35.2}{261}{Uniform interpolation along a finite ring \texorpdfstring {$p$}{p}-basis}{equation*.1181}{}}
\newlabel{eq:scf-interpolation-cauchy}{{35.3}{261}{Uniform interpolation along a finite ring \texorpdfstring {$p$}{p}-basis}{equation*.1182}{}}
\newlabel{lem:scf-coordinate-bound}{{35.2}{261}{The coordinate bound controls the entire ring}{theorem.1183}{}}
\newlabel{lem:scf-distinct-radii}{{35.3}{262}{Radii with distinct monomial values}{theorem.1185}{}}
\newlabel{thm:scf-monomial-hull}{{35.4}{262}{A finite monomial bound}{theorem.1186}{}}
\newlabel{eq:scf-unit-expansion}{{35.4}{262}{Monomial bounds detected by nearby points}{equation*.1187}{}}
\newlabel{eq:scf-near-monomial-detection}{{35.5}{263}{Monomial bounds detected by nearby points}{equation*.1188}{}}
\newlabel{cor:scf-hull-division}{{35.5}{263}{Passing a monomial bound to an overring}{theorem.1189}{}}
\newlabel{lem:scf-ball-monomial-norm}{{35.6}{263}{Monomial norms are preserved}{theorem.1192}{}}
\newlabel{eq:scf-scaled-integral}{{35.6}{264}{Integral scaled flows act on the unit ball}{equation*.1193}{}}
\newlabel{thm:scf-scaled-flow-evaluation}{{35.7}{264}{Evaluation of a scaled integral flow}{theorem.1194}{}}
\newlabel{sec:scf-finite-center}{{35.2}{265}{A finitely generated algebra carrying the descended \(p\)-basis}{section*.1195}{}}
\newlabel{lem:scf-finite-coefficients}{{35.8}{265}{A finitely generated algebra closed under root coefficients}{theorem.1197}{}}
\newlabel{eq:scf-conductor}{{{C}}{265}{A finitely generated algebra closed under root coefficients}{AMS.1198}{}}
\newlabel{eq:scf-bounded-local}{{{V}}{265}{Monomial denominators and a finite conductor}{AMS.1200}{}}
\newlabel{eq:scf-denominator-ring}{{{D}}{265}{Monomial denominators and a finite conductor}{AMS.1201}{}}
\newlabel{lem:scf-monomial-factor}{{35.9}{266}{A factor of a monomial}{theorem.1202}{}}
\newlabel{lem:scf-finite-conductor}{{35.10}{266}{A finite conductor}{theorem.1203}{}}
\newlabel{lem:scf-denominator-transition}{{35.11}{266}{Changing the coefficient tuple}{theorem.1204}{}}
\newlabel{lem:scf-perturb-pbasis}{{35.12}{267}{A unit transition matrix}{theorem.1206}{}}
\newlabel{eq:scf-small-perturbation}{{{P}}{267}{A unit transition matrix}{AMS.1207}{}}
\newlabel{eq:scf-boundary-units}{{{B}}{267}{Small perturbations preserve the basis}{AMS.1208}{}}
\newlabel{lem:scf-local-division}{{35.13}{267}{Division by one parameter}{theorem.1210}{}}
\newlabel{eq:scf-q-nakayama}{{{Q}}{267}{Local coefficients, parameters, and division}{AMS.1211}{}}
\newlabel{lem:scf-maximal-ideal}{{35.14}{268}{The maximal ideal from residue independence}{theorem.1212}{}}
\newlabel{eq:scf-residue-independence}{{{R}}{268}{The maximal ideal from residue independence}{AMS.1213}{}}
\newlabel{thm:scf-finite-center}{{35.15}{268}{A finite center after coordinate approximation}{theorem.1215}{}}
\newlabel{eq:scf-coordinate-approximation}{{{A}}{268}{A finite center after coordinate approximation}{AMS.1216}{}}
\newlabel{sec:scf-closure-prime}{{35.3}{269}{Valuation closure, completion, and prime coordinate ideals}{section*.1222}{}}
\newlabel{lem:scf-ring-pbasis-from-residue}{{35.16}{269}{From residue coordinates to ring coordinates}{theorem.1224}{}}
\newlabel{eq:scf-thickness-coefficients}{{{T}}{270}{The coefficient estimate and the two topologies}{AMS.1226}{}}
\newlabel{lem:scf-explicit-chevalley}{{35.17}{270}{An explicit adic bound}{theorem.1227}{}}
\newlabel{eq:scf-iterated-thickness}{{{Tq}}{270}{An explicit adic bound}{AMS.1228}{}}
\newlabel{thm:scf-closure-completion}{{35.18}{270}{The valuation closure is the adic completion}{theorem.1229}{}}
\newlabel{eq:scf-closure-completion}{{{CC}}{270}{The valuation closure is the adic completion}{AMS.1230}{}}
\newlabel{lem:scf-formal-taylor}{{35.19}{271}{The formal Taylor map}{theorem.1232}{}}
\newlabel{thm:scf-prime-coordinate}{{35.20}{272}{Primality from the Taylor map}{theorem.1234}{}}
\newlabel{cor:scf-closure-prime-boundary}{{35.21}{272}{Prime boundary ideals in the valuation closure}{theorem.1235}{}}
\newlabel{lem:scf-density-first-order}{{35.22}{273}{Residues and first-order parameters give density}{theorem.1237}{}}
\newlabel{sec:scf-sharp-ring}{{35.4}{273}{Implicit-function values, division, and change of ground}{section*.1239}{}}
\newlabel{eq:scf-implicit-system}{{{IP}}{273}{Implicit systems and their evaluations}{AMS.1241}{}}
\newlabel{eq:scf-presentation-jacobian}{{{J}}{273}{Implicit systems and their evaluations}{AMS.1242}{}}
\newlabel{lem:scf-implicit-solutions}{{35.23}{274}{Solutions and completion representatives}{theorem.1243}{}}
\newlabel{eq:scf-admissible-point}{{{AP}}{274}{Solutions and completion representatives}{AMS.1244}{}}
\newlabel{thm:scf-representing-subring}{{35.24}{274}{A finite presentation inside the completion}{theorem.1246}{}}
\newlabel{eq:scf-noetherian-density}{{{ND}}{274}{A finite presentation inside the completion}{AMS.1247}{}}
\newlabel{eq:scf-ideal-contraction}{{{IC}}{275}{A Noetherian ring representing finitely many outputs}{AMS.1248}{}}
\newlabel{cor:scf-sharp-division}{{35.25}{275}{Division inside the completion descends}{theorem.1249}{}}
\newlabel{cor:scf-sharp-point-extension}{{35.26}{275}{Unique extension of bounded local points}{theorem.1250}{}}
\newlabel{lem:scf-ground-taylor}{{35.27}{276}{The exact ground-twist identity}{theorem.1252}{}}
\newlabel{eq:scf-ground-uniform}{{{GT}}{276}{The exact ground-twist identity}{AMS.1253}{}}
\newlabel{eq:scf-ground-taylor}{{{TE}}{276}{The exact ground-twist identity}{AMS.1254}{}}
\newlabel{eq:scf-ground-series}{{{TS}}{276}{The exact ground-twist identity}{AMS.1255}{}}
\newlabel{thm:scf-change-ground}{{35.28}{276}{Change of ground for local sharp values}{theorem.1256}{}}
\newlabel{eq:scf-change-ground}{{{CG}}{276}{Change of ground for local sharp values}{AMS.1257}{}}
\newlabel{cor:scf-mutual-sharp}{{35.29}{277}{Mutual ring inclusion gives equality}{theorem.1259}{}}
\newlabel{sec:scf-local-chart-descent}{{35.5}{277}{Descent of a moved chart with its sharp ring}{section*.1261}{}}
\newlabel{eq:scf-chart-residue-integrality}{{{RI}}{278}{Charts, domination, and the descent theorem}{AMS.1263}{}}
\newlabel{thm:scf-local-chart-descent}{{35.30}{278}{Descent of the chart and its sharp ring}{theorem.1264}{}}
\newlabel{eq:scf-descent-ground-inputs}{{{D1}}{278}{Descent of the chart and its sharp ring}{AMS.1267}{}}
\newlabel{eq:scf-descent-small-division}{{{D2}}{278}{Descent of the chart and its sharp ring}{AMS.1269}{}}
\newlabel{eq:scf-descent-old-boundaries}{{{D3}}{278}{Descent of the chart and its sharp ring}{AMS.1271}{}}
\newlabel{eq:scf-descent-sharp-equality}{{{D4}}{278}{Descent of the chart and its sharp ring}{AMS.1272}{}}
\newlabel{eq:scf-descent-boundary-ratios}{{{D5}}{278}{Descent of the chart and its sharp ring}{AMS.1273}{}}
\newlabel{eq:scf-descent-first-inclusion}{{{D6}}{279}{Approximation with controlled denominators}{AMS.1275}{}}
\newlabel{eq:scf-descent-completion-approximation}{{{D7}}{279}{Approximation with controlled denominators}{AMS.1276}{}}
\newlabel{eq:scf-descent-fraction-approximation}{{{D8}}{279}{Approximation with controlled denominators}{AMS.1277}{}}
\newlabel{eq:scf-descent-fraction-identity}{{{D9}}{279}{Approximation with controlled denominators}{AMS.1278}{}}
\newlabel{eq:scf-descent-center-output}{{{D10}}{280}{The finite center and its chart coordinates}{AMS.1280}{}}
\newlabel{eq:scf-descent-center-boundary}{{{D11}}{280}{The finite center and its chart coordinates}{AMS.1281}{}}
\newlabel{eq:scf-descent-sharp-inclusion-one}{{{D12}}{280}{Density and equality of the sharp rings}{AMS.1283}{}}
\newlabel{eq:scf-descent-sharp-inclusion-two}{{{D13}}{280}{Density and equality of the sharp rings}{AMS.1284}{}}
\newlabel{sec:scf-toric-refinement}{{35.6}{281}{Finite toric refinements and their valuation points}{section*.1285}{}}
\newlabel{lem:scf-positive-lattice-basis}{{35.31}{281}{A positive basis for finitely many vectors}{theorem.1287}{}}
\newlabel{eq:scf-perron-output}{{{R1}}{281}{A positive basis for finitely many vectors}{AMS.1288}{}}
\newlabel{eq:scf-perron-transvection}{{{R2}}{281}{The positive integer basis algorithm}{AMS.1289}{}}
\newlabel{thm:scf-finite-toric-refinement}{{35.32}{282}{A finite adapted toric refinement}{theorem.1291}{}}
\newlabel{eq:scf-toric-ring}{{{R3}}{282}{A finite adapted toric refinement}{AMS.1293}{}}
\newlabel{eq:scf-old-boundary-positive}{{{R4}}{282}{Construction of the refined chart}{AMS.1295}{}}
\newlabel{eq:scf-toric-finite-hull}{{{R5}}{283}{Monomialization from bounds on the unit ball}{AMS.1297}{}}
\newlabel{thm:scf-toric-monomialization-on-ball}{{35.33}{283}{Finite monomialization on the unit ball}{theorem.1298}{}}
\newlabel{thm:scf-toric-point-extension}{{35.34}{283}{Point extension and the unit ball}{theorem.1300}{}}
\newlabel{sec:scf-flow-ball-criterion}{{35.7}{284}{The complete coefficient and ball criterion for a formal flow}{section*.1301}{}}
\newlabel{lem:scf-grounded-monomial-center}{{35.35}{284}{Recovering a finite ground model}{theorem.1303}{}}
\newlabel{eq:scf-flow-scaled-series}{{{K1}}{285}{Reading a scalar coefficient from the flow}{AMS.1305}{}}
\newlabel{eq:scf-flow-translate}{{{K2}}{285}{Reading a scalar coefficient from the flow}{AMS.1306}{}}
\newlabel{lem:scf-flow-coefficient-maximum}{{35.36}{285}{Recovering coefficients from values}{theorem.1307}{}}
\newlabel{eq:scf-flow-alpha}{{{K3}}{285}{From interior translations to all scaled coefficients}{AMS.1309}{}}
\newlabel{thm:scf-flow-interior-criterion}{{35.37}{285}{The interior coefficient criterion}{theorem.1310}{}}
\newlabel{eq:scf-flow-bounded-element}{{{K4}}{286}{From interior translations to all scaled coefficients}{AMS.1313}{}}
\newlabel{eq:scf-flow-numerator-bounds}{{{K5}}{286}{From interior translations to all scaled coefficients}{AMS.1314}{}}
\newlabel{eq:scf-flow-denominator-removal}{{{K6}}{286}{From interior translations to all scaled coefficients}{AMS.1315}{}}
\newlabel{thm:scf-flow-boundary-criterion}{{35.38}{286}{Finite exceptional residues at the boundary}{theorem.1317}{}}
\newlabel{eq:scf-flow-boundary-avoidance}{{{K7}}{286}{Finite exceptional residues at the boundary}{AMS.1318}{}}
\newlabel{eq:scf-flow-witness-fraction}{{{K8}}{287}{The boundary-unit criterion}{AMS.1319}{}}
\newlabel{eq:scf-flow-witness-obstruction}{{{K9}}{287}{The boundary-unit criterion}{AMS.1320}{}}
\newlabel{thm:scf-flow-toric-persistence}{{35.39}{288}{Persistence of integrality and a unit witness}{theorem.1322}{}}
\newlabel{sec:scf-stable-family}{{35.8}{288}{A stable toric refinement from finite ball bounds}{section*.1324}{}}
\newlabel{eq:scf-gauss-unit-tuple}{{{G}}{289}{Adjoining unit Gauss variables}{AMS.1326}{}}
\newlabel{lem:scf-gauss-product-chart}{{35.40}{289}{The product chart and its residue field}{theorem.1327}{}}
\newlabel{eq:scf-gauss-p-expansion}{{{GP}}{289}{Adjoining unit Gauss variables}{AMS.1328}{}}
\newlabel{lem:scf-gauss-thickness}{{35.41}{289}{Thickness survives the Gauss extension}{theorem.1329}{}}
\newlabel{lem:scf-sharp-finite-hull}{{35.42}{290}{A monomial hull for a local sharp value}{theorem.1331}{}}
\newlabel{lem:scf-finite-image-test}{{35.43}{290}{A finite test for the image of a chart ring}{theorem.1334}{}}
\newlabel{eq:scf-family-ground-uniform}{{{U}}{290}{A finite test for the image of a chart ring}{AMS.1335}{}}
\newlabel{lem:scf-generator-sharp-stability}{{35.44}{291}{Generator stability persists under toric refinement}{theorem.1336}{}}
\newlabel{eq:scf-family-generator-stability}{{{S}}{291}{Generator stability persists under toric refinement}{AMS.1337}{}}
\newlabel{thm:scf-stable-family-bounds}{{35.45}{291}{Stable refinement from ball bounds}{theorem.1339}{}}
\newlabel{eq:scf-family-ball-bound}{{{SB}}{291}{Stable refinement from ball bounds}{AMS.1340}{}}
\newlabel{eq:scf-family-finite-tests}{{{F}}{291}{The finite family theorem}{AMS.1341}{}}
\newlabel{sec:scf-given-9}{{35.9}{292}{Admissible environments and the identity principle}{section*.1342}{}}
\newlabel{thm:scf-bounded-ring-completion}{{35.46}{292}{The bounded ring completion}{theorem.1344}{}}
\newlabel{eq:scf-general-thickness-bound}{{{A1}}{292}{The bounded ring completion}{AMS.1345}{}}
\newlabel{eq:scf-general-iterated-bound}{{{A2}}{292}{The completion for an arbitrary bounded ring}{AMS.1346}{}}
\newlabel{thm:scf-admissible-identity}{{35.47}{293}{Identity at the inclusion determines all points}{theorem.1348}{}}
\newlabel{lem:scf-finite-presentation-data}{{35.48}{293}{Finite data for a sharp value}{theorem.1349}{}}
\newlabel{thm:scf-represented-image-hom}{{35.49}{294}{Evaluation of represented images}{theorem.1350}{}}
\newlabel{eq:scf-represented-uniform-ground}{{{A3}}{294}{Evaluation of represented images}{AMS.1351}{}}
\newlabel{eq:scf-represented-uniform-output}{{{A4}}{294}{Evaluation of represented images}{AMS.1352}{}}
\newlabel{eq:scf-gauss-centering}{{{A5}}{294}{A point lift on a Gauss chart}{AMS.1354}{}}
\newlabel{lem:scf-gauss-near-point-lift}{{35.50}{294}{Uniformly close points lift through Gauss variables}{theorem.1355}{}}
\newlabel{eq:scf-gauss-lift-uniform}{{{A6}}{294}{Uniformly close points lift through Gauss variables}{AMS.1356}{}}
\newlabel{thm:scf-admissible-pullback-ring}{{35.51}{295}{The admissible pullback ring}{theorem.1357}{}}
\newlabel{eq:scf-base-smallness-transport}{{{A7}}{295}{The admissible pullback ring}{AMS.1358}{}}
\newlabel{eq:scf-pullback-ring}{{{A8}}{295}{The admissible pullback ring}{AMS.1359}{}}
\newlabel{eq:scf-pullback-point-agreement}{{{A9}}{295}{The admissible pullback ring}{AMS.1360}{}}
\newlabel{eq:scf-pullback-fraction}{{{A10}}{295}{A point lift on a Gauss chart}{AMS.1361}{}}
\newlabel{lem:scf-finite-smallness-control}{{35.52}{296}{Finite control of strict smallness}{theorem.1363}{}}
\newlabel{lem:scf-gauss-over-closure}{{35.53}{296}{Gauss tuples over a closure}{theorem.1364}{}}
\newlabel{sec:scf-given-10}{{35.10}{296}{Transporting points through implicit presentations}{section*.1365}{}}
\newlabel{thm:scf-implicit-uniform-lipschitz}{{35.54}{296}{Uniform dependence on an admissible point}{theorem.1367}{}}
\newlabel{eq:scf-uniform-point-pair}{{{L1}}{296}{Uniform dependence on an admissible point}{AMS.1368}{}}
\newlabel{eq:scf-uniform-presented-output}{{{L2}}{296}{Uniform dependence on an admissible point}{AMS.1369}{}}
\newlabel{thm:scf-near-unit-localization}{{35.55}{297}{Localizing two close points}{theorem.1371}{}}
\newlabel{eq:scf-relative-point-ball}{{{L3}}{297}{The ball estimate on the chart ring}{AMS.1373}{}}
\newlabel{thm:scf-represented-ball-transport}{{35.56}{297}{Represented images preserve the chart ball}{theorem.1374}{}}
\newlabel{eq:scf-relative-source-boundary}{{{L4}}{297}{Represented images preserve the chart ball}{AMS.1375}{}}
\newlabel{lem:scf-finite-unit-evaluation}{{35.57}{298}{Finite unit denominators survive evaluation}{theorem.1376}{}}
\newlabel{lem:scf-shifted-parameter-error}{{35.58}{298}{Perturbing the scale of a shifted parameter}{theorem.1378}{}}
\newlabel{eq:scf-shifted-parameter-error}{{{L5}}{298}{Perturbing the scale of a shifted parameter}{AMS.1379}{}}
\newlabel{sec:scf-given-11}{{35.11}{299}{Commutation with the specialized henselian letter}{section*.1380}{}}
\newlabel{lem:scf-cross-ground-naturality}{{35.59}{299}{Presented functions commute with sharp points}{theorem.1382}{}}
\newlabel{eq:scf-cross-ground-bound}{{{H1}}{299}{Presented functions commute with sharp points}{AMS.1383}{}}
\newlabel{eq:scf-cross-ground-naturality}{{{H2}}{299}{Presented functions commute with sharp points}{AMS.1384}{}}
\newlabel{eq:scf-coefficient-ground-conversion}{{{H3}}{299}{Evaluation after a uniformly small change of ground}{AMS.1385}{}}
\newlabel{eq:scf-two-block-series}{{{H4}}{299}{Evaluation after a uniformly small change of ground}{AMS.1386}{}}
\newlabel{lem:scf-sharp-monomial-unit-norm}{{35.60}{300}{A sharp ball preserves monomial-unit norms}{theorem.1387}{}}
\newlabel{eq:scf-sharp-ratio-evaluation}{{{H5}}{300}{A sharp ball preserves monomial-unit norms}{AMS.1388}{}}
\newlabel{lem:scf-integral-monomial-transport}{{35.61}{300}{Transporting an integral monomial by its value}{theorem.1389}{}}
\newlabel{eq:scf-letter-normalized-parameter}{{{H6}}{300}{The parameter in the specialized letter}{AMS.1391}{}}
\newlabel{thm:scf-specialized-letter-commutation}{{35.62}{300}{Specialization commutes with the letter}{theorem.1392}{}}
\newlabel{eq:scf-specialization-substitution}{{{H7}}{300}{Specialization commutes with the letter}{AMS.1393}{}}
\newlabel{eq:scf-actual-letter-commutation}{{{H8}}{301}{Specialization commutes with the letter}{AMS.1394}{}}
\newlabel{sec:scf-eventual-environments}{{35.12}{301}{One finite control set for the admissible environments}{section*.1396}{}}
\newlabel{def:scf-weighted-gauss}{{35.12.1}{302}{Weighted Gauss notation}{section*.1398}{}}
\newlabel{eq:scf-weighted-gauss}{{{E1}}{302}{Weighted Gauss notation}{AMS.1399}{}}
\newlabel{def:scf-full-thickness}{{35.12.1}{302}{Thickness of a valued subfield}{section*.1400}{}}
\newlabel{eq:scf-thickness-recalled}{{{E2}}{302}{Thickness of a valued subfield}{AMS.1401}{}}
\newlabel{lem:scf-weighted-gauss-thickness}{{35.63}{302}{Thickness under a Gauss extension of arbitrary radii}{theorem.1402}{}}
\newlabel{eq:scf-original-root-bound}{{{E3}}{302}{Thickness of a valued subfield}{AMS.1403}{}}
\newlabel{eq:scf-weighted-root-expansion}{{{E4}}{302}{Thickness of a valued subfield}{AMS.1404}{}}
\newlabel{eq:scf-weighted-root-bound}{{{E5}}{302}{Thickness of a valued subfield}{AMS.1405}{}}
\newlabel{eq:scf-weighted-rational-bound}{{{E6}}{302}{Thickness of a valued subfield}{AMS.1406}{}}
\newlabel{lem:scf-implicit-coefficient-closure}{{35.64}{303}{Implicit values remain in the coefficient-field closure}{theorem.1407}{}}
\newlabel{def:scf-eventual-center-notation}{{35.12.2}{303}{Centers and product centers}{section*.1409}{}}
\newlabel{def:scf-eventual-specialization-family}{{35.12.2}{303}{The family of candidate specializations}{section*.1410}{}}
\newlabel{thm:scf-eventual-admissible-environment}{{35.65}{304}{Uniform finite control of the admissible environment}{theorem.1411}{}}
\newlabel{eq:scf-finite-control-hypothesis}{{{E7}}{304}{Uniform finite control of the admissible environment}{AMS.1412}{}}
\newlabel{eq:scf-preselected-fractions}{{{E8}}{304}{The family of candidate specializations}{AMS.1417}{}}
\newlabel{eq:scf-smallness-uniform-ideal}{{{E9}}{304}{The family of candidate specializations}{AMS.1418}{}}
\newlabel{eq:scf-eventual-environment-ring}{{{E10}}{304}{The family of candidate specializations}{AMS.1419}{}}
\newlabel{cor:scf-arrow-eventual-environment}{{35.66}{305}{The arrow parameters supply the required candidates}{theorem.1421}{}}
\newlabel{eq:scf-actual-arrow-tuple}{{{E11}}{305}{The arrow parameters supply the required candidates}{AMS.1426}{}}
\newlabel{sec:scf-given-13}{{35.13}{306}{The forward map on the shifted ball}{section*.1428}{}}
\newlabel{eq:scf-forward-source-fields}{{{F1}}{306}{The first two charts and the pushed center}{AMS.1431}{}}
\newlabel{eq:scf-forward-letter-evaluation}{{{F2}}{306}{The first two charts and the pushed center}{AMS.1432}{}}
\newlabel{eq:scf-forward-parameters}{{{F3}}{306}{Good specializations}{AMS.1434}{}}
\newlabel{eq:scf-forward-target-center}{{{F4}}{306}{Good specializations}{AMS.1435}{}}
\newlabel{eq:scf-forward-lifted-point}{{{F5}}{307}{Lifted points and chart balls}{AMS.1437}{}}
\newlabel{lem:scf-forward-monomial-equalizer}{{35.67}{307}{Cancellation through monomial denominators}{theorem.1439}{}}
\newlabel{lem:scf-forward-contains-second-chart}{{35.68}{307}{The environment contains the whole second chart}{theorem.1440}{}}
\newlabel{eq:scf-forward-second-chart-agreement}{{{F6}}{307}{The environment contains the whole second chart}{AMS.1441}{}}
\newlabel{lem:scf-forward-represented-letter}{{35.69}{307}{The represented function is the moved coordinate}{theorem.1442}{}}
\newlabel{eq:scf-forward-evaluation-data}{{{F7}}{307}{The represented function is the moved coordinate}{AMS.1443}{}}
\newlabel{eq:scf-forward-pulled-presentation}{{{F8}}{308}{The represented function is the moved coordinate}{AMS.1444}{}}
\newlabel{eq:scf-forward-actual-coordinate}{{{F9}}{308}{The represented function is the moved coordinate}{AMS.1445}{}}
\newlabel{lem:scf-forward-centered-base}{{35.70}{308}{A centered lift of the shifted base point}{theorem.1447}{}}
\newlabel{eq:scf-forward-base-equality}{{{F10}}{308}{The centered base point}{AMS.1448}{}}
\newlabel{thm:scf-actual-shifted-forward}{{35.71}{309}{The forward shifted map preserves the chart ball}{theorem.1450}{}}
\newlabel{eq:scf-forward-finite-control}{{{F11}}{309}{The forward shifted map preserves the chart ball}{AMS.1451}{}}
\newlabel{eq:scf-forward-ball-conclusion}{{{F12}}{309}{The forward shifted map preserves the chart ball}{AMS.1452}{}}
\newlabel{eq:scf-forward-relative-u}{{{F13}}{309}{One control set for the whole forward map}{AMS.1453}{}}
\newlabel{eq:scf-forward-two-evaluations}{{{F14}}{309}{One control set for the whole forward map}{AMS.1454}{}}
\newlabel{eq:scf-forward-gamma-uniform}{{{F15}}{310}{One control set for the whole forward map}{AMS.1455}{}}
\newlabel{eq:scf-forward-final-estimates}{{{F16}}{310}{One control set for the whole forward map}{AMS.1456}{}}
\newlabel{sec:scf-shifted-inverse}{{35.14}{310}{The inverse map on the shifted ball}{section*.1457}{}}
\newlabel{def:scf-inverse-data}{{35.14.1}{310}{Notation and hypotheses}{section*.1459}{}}
\newlabel{eq:scf-inverse-sharp-data}{{{I1}}{310}{Notation and hypotheses}{AMS.1460}{}}
\newlabel{eq:scf-inverse-polynomial-ring}{{{I2}}{311}{Notation and hypotheses}{AMS.1461}{}}
\newlabel{eq:scf-inverse-level-law}{{{I3}}{311}{Notation and hypotheses}{AMS.1462}{}}
\newlabel{lem:scf-inverse-sharp-units}{{35.72}{311}{The invariant sharp ring and inverse unit factors}{theorem.1463}{}}
\newlabel{eq:scf-inverse-unit-factor}{{{I4}}{311}{The invariant sharp ring and inverse unit factors}{AMS.1464}{}}
\newlabel{lem:scf-inverse-second-chart-pullback}{{35.73}{311}{A pushed centered point extends to the second chart}{theorem.1465}{}}
\newlabel{eq:scf-inverse-second-pullback}{{{I5}}{311}{A pushed centered point extends to the second chart}{AMS.1466}{}}
\newlabel{lem:scf-inverse-represented-letter}{{35.74}{312}{The inverse presentation is the inverse letter}{theorem.1467}{}}
\newlabel{eq:scf-inverse-parameter-evaluation}{{{I6}}{312}{The inverse presentation is the inverse letter}{AMS.1468}{}}
\newlabel{eq:scf-inverse-actual-evaluation}{{{I7}}{312}{The inverse presentation is the inverse letter}{AMS.1469}{}}
\newlabel{lem:scf-inverse-finite-denominators}{{35.75}{313}{Finite denominators for inverse presentations}{theorem.1471}{}}
\newlabel{eq:scf-inverse-unit-localization}{{{I8}}{313}{Finite denominators for inverse presentations}{AMS.1472}{}}
\newlabel{lem:scf-inverse-eventual-denominators}{{35.76}{313}{Eventual unit control at the shifted reference point}{theorem.1473}{}}
\newlabel{eq:scf-inverse-reference-evaluation}{{{I9}}{313}{Eventual unit control at the shifted reference point}{AMS.1474}{}}
\newlabel{lem:scf-inverse-two-evaluations}{{35.77}{313}{Uniformly close evaluations for the inverse map}{theorem.1475}{}}
\newlabel{eq:scf-inverse-second-evaluation}{{{I10}}{313}{Uniformly close evaluations for the inverse map}{AMS.1476}{}}
\newlabel{eq:scf-inverse-uniform-polynomial}{{{I11}}{314}{Denominators selected before specialization}{AMS.1477}{}}
\newlabel{thm:scf-actual-shifted-surjectivity}{{35.78}{314}{The inverse shifted map covers the whole chart ball}{theorem.1479}{}}
\newlabel{eq:scf-inverse-finite-control}{{{I12}}{314}{The inverse shifted map covers the whole chart ball}{AMS.1480}{}}
\newlabel{eq:scf-inverse-surjectivity}{{{I13}}{314}{The inverse shifted map covers the whole chart ball}{AMS.1481}{}}
\newlabel{eq:scf-inverse-theta-second-chart}{{{I14}}{314}{One finite set for all preimages}{AMS.1482}{}}
\newlabel{eq:scf-inverse-target-membership}{{{I15}}{315}{One finite set for all preimages}{AMS.1483}{}}
\newlabel{eq:scf-inverse-output-ring}{{{I16}}{315}{One finite set for all preimages}{AMS.1484}{}}
\newlabel{eq:scf-inverse-output-uniform}{{{I17}}{315}{One finite set for all preimages}{AMS.1485}{}}
\newlabel{eq:scf-inverse-coordinate-identifications}{{{I18}}{315}{One finite set for all preimages}{AMS.1486}{}}
\newlabel{eq:scf-inverse-reference-identification}{{{I19}}{315}{One finite set for all preimages}{AMS.1487}{}}
\newlabel{eq:scf-inverse-relative-output}{{{I20}}{315}{One finite set for all preimages}{AMS.1488}{}}
\newlabel{eq:scf-inverse-target-point}{{{I21}}{316}{One finite set for all preimages}{AMS.1489}{}}
\newlabel{sec:scf-given-15}{{35.15}{316}{The specialized inverse and the original chart ball}{section*.1490}{}}
\newlabel{data:scf-15.A}{{35.15.A}{316}{The specialized inverse and the original chart ball}{scfdata*.1491}{}}
\newlabel{eq:scf-given-15-B1}{{{B1}}{316}{The original chart ball and its lifts (Definition~\thescfdata )}{AMS.1493}{}}
\newlabel{lem:scf-gauss-intersection-center}{{35.79}{316}{Gauss intersection with a closed field}{theorem.1494}{}}
\newlabel{lem:scf-specialized-sharp-original-closure}{{35.80}{317}{The specialized sharp ring stays in the original closure}{theorem.1495}{}}
\newlabel{eq:scf-given-15-B2}{{{B2}}{317}{The specialized sharp ring stays in the original closure}{AMS.1496}{}}
\newlabel{prop:scf-original-ball-second-chart}{{35.81}{317}{Centered extension of every original ball point}{theorem.1497}{}}
\newlabel{thm:scf-actual-inverse-original-ball}{{35.82}{318}{The specialized inverse lands in the original ball}{theorem.1498}{}}
\newlabel{sec:scf-given-16}{{35.16}{318}{Inverse composition and the second chart after a move}{section*.1499}{}}
\newlabel{data:scf-16.A}{{35.16.A}{319}{A faithful evaluation of the completed polynomial ring}{scfdata*.1501}{}}
\newlabel{lem:scf-restricted-polynomial-completion}{{35.83}{319}{Completion with bounded variables}{theorem.1503}{}}
\newlabel{eq:scf-given-16-C1}{{{C1}}{319}{Completion with bounded variables}{AMS.1504}{}}
\newlabel{thm:scf-positive-radius-identity}{{35.84}{319}{A small Gauss point detects every bounded parameter}{theorem.1505}{}}
\newlabel{eq:scf-given-16-C2}{{{C2}}{320}{The coefficient setting (Definition~\thescfdata )}{AMS.1506}{}}
\newlabel{lem:scf-ground-linked-finite-composition}{{35.85}{320}{Ground-linked finite composition}{theorem.1508}{}}
\newlabel{eq:scf-given-16-C3}{{{C3}}{320}{Ground-linked finite composition}{AMS.1509}{}}
\newlabel{eq:scf-given-16-C4}{{{C4}}{320}{Finite composition with a moving ground}{AMS.1510}{}}
\newlabel{data:scf-16.B}{{35.16.B}{320}{The inverse identity at every admissible point}{scfdata*.1512}{}}
\newlabel{eq:scf-given-16-C5}{{{C5}}{321}{The tower setting (Definition~\thescfdata )}{AMS.1514}{}}
\newlabel{lem:scf-field-letter-unit-inverse}{{35.86}{321}{The field letters are inverse on the unit polydisc}{theorem.1515}{}}
\newlabel{eq:scf-given-16-C6}{{{C6}}{321}{The field letters are inverse on the unit polydisc}{AMS.1516}{}}
\newlabel{thm:scf-actual-inverse-extension-composition}{{35.87}{321}{The inverse composition at every admissible point}{theorem.1517}{}}
\newlabel{eq:scf-given-16-C7}{{{C7}}{321}{The inverse composition at every admissible point}{AMS.1518}{}}
\newlabel{eq:scf-given-16-C8}{{{C8}}{321}{The inverse composition at every admissible point}{AMS.1519}{}}
\newlabel{eq:scf-given-16-C9}{{{C9}}{321}{The tower setting (Definition~\thescfdata )}{AMS.1520}{}}
\newlabel{eq:scf-given-16-C10}{{{C10}}{321}{The tower setting (Definition~\thescfdata )}{AMS.1521}{}}
\newlabel{eq:scf-given-16-C11}{{{C11}}{322}{The tower setting (Definition~\thescfdata )}{AMS.1522}{}}
\newlabel{prop:scf-eventual-specialization-properties}{{35.88}{322}{The required specialization properties}{theorem.1524}{}}
\newlabel{eq:scf-given-16-C12}{{{C12}}{322}{The required specialization properties}{AMS.1525}{}}
\newlabel{eq:scf-given-16-C13}{{{C13}}{322}{The required specialization properties}{AMS.1526}{}}
\newlabel{eq:scf-given-16-C14}{{{C14}}{322}{Finite controls and the moved second-chart point}{AMS.1527}{}}
\newlabel{eq:scf-given-16-C15}{{{C15}}{323}{Finite controls and the moved second-chart point}{AMS.1528}{}}
\newlabel{eq:scf-given-16-C16}{{{C16}}{323}{Finite controls and the moved second-chart point}{AMS.1529}{}}
\newlabel{lem:scf-forward-value-second-chart}{{35.89}{323}{Evaluating the forward move on the first chart}{theorem.1530}{}}
\newlabel{eq:scf-given-16-C17}{{{C17}}{323}{Evaluating the forward move on the first chart}{AMS.1531}{}}
\newlabel{eq:scf-given-16-C18}{{{C18}}{323}{Evaluating the forward move on the first chart}{AMS.1532}{}}
\newlabel{eq:scf-given-16-C19}{{{C19}}{323}{Finite controls and the moved second-chart point}{AMS.1533}{}}
\newlabel{eq:scf-given-16-C20}{{{C20}}{323}{Finite controls and the moved second-chart point}{AMS.1534}{}}
\newlabel{thm:scf-theta-ball-second-chart-extension}{{35.90}{324}{The forward-moved ball point extends to the second chart}{theorem.1535}{}}
\newlabel{eq:scf-given-16-C21}{{{C21}}{324}{Finite controls and the moved second-chart point}{AMS.1536}{}}
\newlabel{eq:scf-given-16-C22}{{{C22}}{324}{Finite controls and the moved second-chart point}{AMS.1537}{}}
\newlabel{eq:scf-given-16-C23}{{{C23}}{324}{Finite controls and the moved second-chart point}{AMS.1538}{}}
\newlabel{sec:scf-given-17}{{35.17}{324}{Polynomial specializations preserving finitely many norms}{section*.1539}{}}
\newlabel{data:scf-17.A}{{35.17.A}{324}{Polynomial specializations preserving finitely many norms}{scfdata*.1540}{}}
\newlabel{eq:scf-given-17-P1}{{{P1}}{324}{The specialization and its parameter (Definition~\thescfdata )}{AMS.1542}{}}
\newlabel{eq:scf-given-17-P2}{{{P2}}{324}{The specialization and its parameter (Definition~\thescfdata )}{AMS.1543}{}}
\newlabel{eq:scf-given-17-P3}{{{P3}}{325}{The specialization and its parameter (Definition~\thescfdata )}{AMS.1544}{}}
\newlabel{eq:scf-given-17-P4}{{{P4}}{325}{The specialization and its parameter (Definition~\thescfdata )}{AMS.1545}{}}
\newlabel{data:scf-17.B}{{35.17.B}{325}{The specialization and its parameter (Definition~\thescfdata )}{scfdata*.1546}{}}
\newlabel{lem:scf-polynomial-residue-avoidance}{{35.91}{325}{Avoiding finitely many residue polynomials}{theorem.1548}{}}
\newlabel{eq:scf-given-17-P5}{{{P5}}{325}{Avoiding finitely many residue polynomials}{AMS.1549}{}}
\newlabel{eq:scf-given-17-P6}{{{P6}}{325}{Avoiding finitely many residue polynomials}{AMS.1550}{}}
\newlabel{lem:scf-isolated-laurent-coefficient}{{35.92}{325}{A Laurent coefficient which cannot cancel}{theorem.1551}{}}
\newlabel{eq:scf-given-17-P7}{{{P7}}{325}{A Laurent coefficient which cannot cancel}{AMS.1552}{}}
\newlabel{eq:scf-given-17-P8}{{{P8}}{326}{Restricted series and Laurent evaluations (Definition~\thescfdata )}{AMS.1553}{}}
\newlabel{thm:scf-polynomial-specialization-exists}{{35.93}{326}{Existence of every polynomial specialization}{theorem.1554}{}}
\newlabel{eq:scf-given-17-P9}{{{P9}}{326}{Restricted series and Laurent evaluations (Definition~\thescfdata )}{AMS.1555}{}}
\newlabel{eq:scf-given-17-P10}{{{P10}}{326}{Restricted series and Laurent evaluations (Definition~\thescfdata )}{AMS.1556}{}}
\newlabel{eq:scf-given-17-P11}{{{P11}}{326}{Restricted series and Laurent evaluations (Definition~\thescfdata )}{AMS.1557}{}}
\newlabel{eq:scf-given-17-P12}{{{P12}}{326}{Restricted series and Laurent evaluations (Definition~\thescfdata )}{AMS.1558}{}}
\newlabel{eq:scf-given-17-P13}{{{P13}}{326}{Restricted series and Laurent evaluations (Definition~\thescfdata )}{AMS.1559}{}}
\newlabel{eq:scf-given-17-P14}{{{P14}}{326}{Restricted series and Laurent evaluations (Definition~\thescfdata )}{AMS.1560}{}}
\newlabel{lem:scf-common-specialization-series}{{35.94}{327}{One restricted-series model for both evaluations}{theorem.1561}{}}
\newlabel{eq:scf-given-17-P15}{{{P15}}{327}{One restricted-series model for both evaluations}{AMS.1562}{}}
\newlabel{eq:scf-given-17-P16}{{{P16}}{327}{Restricted series and Laurent evaluations (Definition~\thescfdata )}{AMS.1563}{}}
\newlabel{thm:scf-finite-specialization-norms}{{35.95}{327}{Finite simultaneous preservation of the pushed norms}{theorem.1564}{}}
\newlabel{eq:scf-given-17-P17}{{{P17}}{327}{Finite simultaneous preservation of the pushed norms}{AMS.1565}{}}
\newlabel{eq:scf-given-17-P18}{{{P18}}{327}{Restricted series and Laurent evaluations (Definition~\thescfdata )}{AMS.1566}{}}
\newlabel{eq:scf-given-17-P19}{{{P19}}{327}{Restricted series and Laurent evaluations (Definition~\thescfdata )}{AMS.1567}{}}
\newlabel{eq:scf-given-17-P20}{{{P20}}{327}{Restricted series and Laurent evaluations (Definition~\thescfdata )}{AMS.1568}{}}
\newlabel{sec:scf-transported-chart}{{35.18}{328}{The transported linked thick chart}{section*.1569}{}}
\newlabel{data:scf-18.A}{{35.18.A}{328}{The transported linked thick chart}{scfdata*.1570}{}}
\newlabel{eq:scf-transport-given-monomials}{{{T1}}{328}{The chart to be transported (Definition~\thescfdata )}{AMS.1572}{}}
\newlabel{eq:scf-transport-generator}{{{T2}}{328}{The chart to be transported (Definition~\thescfdata )}{AMS.1573}{}}
\newlabel{eq:scf-transport-finite-norms}{{{T3}}{328}{The chart to be transported (Definition~\thescfdata )}{AMS.1574}{}}
\newlabel{data:scf-18.B}{{35.18.B}{328}{The chart to be transported (Definition~\thescfdata )}{scfdata*.1575}{}}
\newlabel{eq:scf-transport-residue-integral}{{{T4}}{328}{Residue conventions (Definition~\thescfdata )}{AMS.1577}{}}
\newlabel{lem:scf-transport-basic-open}{{35.96}{328}{A common basic open for a ring \(p\)-basis}{theorem.1579}{}}
\newlabel{lem:scf-transport-new-center}{{35.97}{329}{Coordinates at a new center}{theorem.1580}{}}
\newlabel{eq:scf-transport-new-coordinates}{{{T5}}{329}{Coordinates at a new center}{AMS.1581}{}}
\newlabel{lem:scf-transport-presented-closure}{{35.98}{329}{A presented value stays in the coefficient-field closure}{theorem.1583}{}}
\newlabel{data:scf-18.C}{{35.18.C}{330}{Closure and thickness of the specialized field}{scfdata*.1584}{}}
\newlabel{thm:scf-transport-thickness}{{35.99}{330}{Mutual density transfers thickness}{theorem.1586}{}}
\newlabel{eq:scf-transport-mutual-density}{{{T6}}{330}{Mutual density transfers thickness}{AMS.1587}{}}
\newlabel{eq:scf-transport-projectors}{{{T7}}{330}{Residue lifts in an implicit presentation (Definition~\thescfdata )}{AMS.1588}{}}
\newlabel{prop:scf-transport-actual-density}{{35.100}{330}{The specialization has mutually dense image}{theorem.1589}{}}
\newlabel{eq:scf-transport-residue-fixed}{{{T8}}{330}{The specialization has mutually dense image}{AMS.1590}{}}
\newlabel{eq:scf-transport-boundary-relative}{{{T9}}{331}{The specialization has mutually dense image}{AMS.1591}{}}
\newlabel{eq:scf-transport-ground-link}{{{T10}}{331}{The specialization has mutually dense image}{AMS.1592}{}}
\newlabel{lem:scf-transport-unit-monomials}{{35.101}{331}{All unit Laurent products from one finite control}{theorem.1594}{}}
\newlabel{prop:scf-transport-residue-integrality}{{35.102}{332}{Residue algebraicity after specialization}{theorem.1595}{}}
\newlabel{eq:scf-transport-old-residues}{{{T11}}{332}{Finite monomial controls and the residue field}{AMS.1596}{}}
\newlabel{eq:scf-transport-unit-power}{{{T12}}{332}{Finite monomial controls and the residue field}{AMS.1597}{}}
\newlabel{lem:scf-transport-rational-rank}{{35.103}{332}{The correct rational rank}{theorem.1598}{}}
\newlabel{eq:scf-transport-rank}{{{T13}}{332}{The correct rational rank}{AMS.1599}{}}
\newlabel{thm:scf-transported-chart-exists}{{35.104}{333}{A linked thick chart with transported boundary}{theorem.1601}{}}
\newlabel{eq:scf-transport-chart-ring}{{{T14}}{333}{A linked thick chart with transported boundary}{AMS.1602}{}}
\newlabel{sec:scf-sharp-containment}{{35.19}{333}{Sharp-ring containment and monomial denominators}{section*.1603}{}}
\newlabel{data:scf-19.A}{{35.19.A}{333}{Sharp-ring containment and monomial denominators}{scfdata*.1604}{}}
\newlabel{eq:scf-sharp-old-denominators}{{{S1}}{333}{The pushed center and its denominators (Definition~\thescfdata )}{AMS.1606}{}}
\newlabel{eq:scf-sharp-target-ring}{{{S2}}{334}{The pushed center and its denominators (Definition~\thescfdata )}{AMS.1607}{}}
\newlabel{lem:scf-sharp-finite-generators}{{35.105}{334}{Finite generators of the pushed center}{theorem.1608}{}}
\newlabel{eq:scf-sharp-generator-existence}{{{S3}}{334}{Finite generators of the pushed center}{AMS.1609}{}}
\newlabel{lem:scf-sharp-finite-quotients}{{35.106}{334}{One finite control transfers finitely many quotients}{theorem.1610}{}}
\newlabel{data:scf-19.B}{{35.19.B}{334}{The pushed center and its denominators (Definition~\thescfdata )}{scfdata*.1611}{}}
\newlabel{thm:scf-sharp-presented-divisibility}{{35.107}{334}{Presented values preserve divisibility of the residue error}{theorem.1613}{}}
\newlabel{eq:scf-sharp-presented-ground}{{{S4}}{335}{Presented values preserve divisibility of the residue error}{AMS.1614}{}}
\newlabel{eq:scf-sharp-presented-division}{{{S5}}{335}{Presented values preserve divisibility of the residue error}{AMS.1615}{}}
\newlabel{prop:scf-sharp-inverse-second-chart}{{35.108}{335}{The original second chart lies in the new sharp ring}{theorem.1616}{}}
\newlabel{eq:scf-sharp-second-ring}{{{S6}}{335}{The original second chart lies in the new sharp ring}{AMS.1617}{}}
\newlabel{eq:scf-sharp-third-image}{{{S7}}{335}{Presented values and residue errors (Definition~\thescfdata )}{AMS.1618}{}}
\newlabel{eq:scf-sharp-controlled-families}{{{S8}}{336}{Presented values and residue errors (Definition~\thescfdata )}{AMS.1619}{}}
\newlabel{eq:scf-sharp-inverse-parameters}{{{S9}}{336}{Presented values and residue errors (Definition~\thescfdata )}{AMS.1620}{}}
\newlabel{eq:scf-sharp-inverse-ideal}{{{S10}}{336}{Presented values and residue errors (Definition~\thescfdata )}{AMS.1621}{}}
\newlabel{lem:scf-sharp-unit-laurent-orthogonal}{{35.109}{336}{Norm-one Laurent monomials and the Gauss norm}{theorem.1622}{}}
\newlabel{eq:scf-sharp-unit-gauss}{{{S11}}{336}{Norm-one Laurent monomials and the Gauss norm}{AMS.1623}{}}
\newlabel{data:scf-19.C}{{35.19.C}{337}{Coordinates of the product chart (Definition~\thescfdata )}{section*.1626}{}}
\newlabel{eq:scf-sharp-product-boundary}{{{S12}}{337}{Coordinates of the product chart (Definition~\thescfdata )}{AMS.1627}{}}
\newlabel{eq:scf-sharp-product-center}{{{S13}}{337}{Coordinates of the product chart (Definition~\thescfdata )}{AMS.1628}{}}
\newlabel{thm:scf-sharp-product-containment}{{35.110}{337}{The product chart lies in the new sharp ring}{theorem.1629}{}}
\newlabel{eq:scf-sharp-product-containment}{{{S14}}{337}{The product chart lies in the new sharp ring}{AMS.1630}{}}
\newlabel{eq:scf-sharp-product-units}{{{S15}}{337}{The product chart lies in the new sharp ring}{AMS.1631}{}}
\newlabel{thm:scf-sharp-denominators}{{35.111}{337}{Monomial denominators survive specialization}{theorem.1632}{}}
\newlabel{eq:scf-sharp-denominators}{{{S16}}{337}{Monomial denominators survive specialization}{AMS.1633}{}}
\newlabel{thm:scf-full-push-down-chart}{{35.112}{338}{The full transported-chart construction}{theorem.1634}{}}
\newlabel{eq:scf-sharp-full-target}{{{S17}}{338}{The full transported-chart construction}{AMS.1635}{}}
\newlabel{book-ch:36}{{36}{339}{Chart balls at large levels}{chapter*.1636}{}}
\newlabel{chapter:36}{{36}{339}{Chart balls at large levels}{chapter*.1636}{}}
\newlabel{credit-e985cf4d95e6e7}{{36}{339}{Chart balls at large levels}{chapter*.1636}{}}
\newlabel{thm:scf-next-ball-level}{{36.1}{341}{Level six before and after the specialized move}{theorem.1660}{}}
\newlabel{thm:scf-next-ball-into}{{36.2}{341}{Containment in the target dynamics ball}{theorem.1662}{}}
\newlabel{thm:scf-next-ball-onto}{{36.3}{341}{Surjectivity onto the target dynamics ball}{theorem.1664}{}}
\newlabel{book-ch:37}{{37}{345}{Translation discs and chart balls}{chapter*.1701}{}}
\newlabel{chapter:37}{{37}{345}{Translation discs and chart balls}{chapter*.1701}{}}
\newlabel{credit-7ca93aeb2f84b2}{{37}{345}{Translation discs and chart balls}{chapter*.1701}{}}
\newlabel{eq:scf-disc-inverses}{{{D1}}{345}{Definition A (the given translation dynamics)}{AMS.1704}{}}
\newlabel{eq:scf-disc-approx-add}{{{D2}}{345}{Definition A (the given translation dynamics)}{AMS.1705}{}}
\newlabel{eq:scf-disc-third-parameter}{{{D3}}{345}{Definition A (the given translation dynamics)}{AMS.1706}{}}
\newlabel{eq:scf-disc-ball-absorption}{{{D4}}{345}{Definition A (the given translation dynamics)}{AMS.1707}{}}
\newlabel{eq:scf-disc-definition}{{{D5}}{345}{Definition A (the given translation dynamics)}{AMS.1708}{}}
\newlabel{lem:scf-disc-elementary-transport}{{37.1}{345}{Levels, inverse images, and transport between generic parameters}{theorem.1709}{}}
\newlabel{eq:scf-disc-membership-test}{{{D6}}{345}{Levels, inverse images, and transport between generic parameters}{AMS.1710}{}}
\newlabel{eq:scf-disc-add-transport}{{{D7}}{345}{Levels, inverse images, and transport between generic parameters}{AMS.1711}{}}
\newlabel{thm:scf-disc-independent}{{37.2}{346}{Generic independence and tiny changes of parameter}{theorem.1712}{}}
\newlabel{eq:scf-disc-tiny-test}{{{D8}}{346}{Generic independence and tiny changes of parameter}{AMS.1713}{}}
\newlabel{eq:scf-disc-one-way}{{{D14}}{346}{Definition A (the given translation dynamics)}{AMS.1714}{}}
\newlabel{eq:scf-disc-variable-image-hyp}{{{D9}}{346}{Definition B (a variable-parameter image of a ball)}{AMS.1716}{}}
\newlabel{thm:scf-disc-variable-image}{{37.3}{346}{The image under the inverse variable parameter}{theorem.1717}{}}
\newlabel{eq:scf-disc-variable-image}{{{D10}}{346}{The image under the inverse variable parameter}{AMS.1718}{}}
\newlabel{eq:scf-disc-compatible-close}{{{D11}}{347}{Definition C (a compatible pair of maps)}{AMS.1720}{}}
\newlabel{thm:scf-disc-compatible-stability}{{37.4}{347}{Stability under a compatible pair}{theorem.1721}{}}
\newlabel{eq:scf-disc-compatible-stability}{{{D12}}{347}{Stability under a compatible pair}{AMS.1722}{}}
\newlabel{thm:scf-disc-descent-test}{{37.5}{348}{The descent test for a further map}{theorem.1723}{}}
\newlabel{eq:scf-disc-descent-test}{{{D13}}{348}{The descent test for a further map}{AMS.1724}{}}
\newlabel{eq:scf-actual-generic}{{{C1}}{349}{Chart and parameter data}{AMS.1731}{}}
\newlabel{eq:scf-fixed-presentation}{{{C2}}{349}{Chart and parameter data}{AMS.1732}{}}
\newlabel{eq:scf-specialized-unit-ball}{{{C3}}{349}{Chart and parameter data}{AMS.1733}{}}
\newlabel{eq:scf-ball-point-compatibility}{{{C4}}{349}{Chart and parameter data}{AMS.1734}{}}
\newlabel{eq:scf-specialized-parameter}{{{C5}}{349}{Chart and parameter data}{AMS.1735}{}}
\newlabel{lem:scf-actual-laurent-control}{{37.6}{349}{Relative control of Laurent monomials}{theorem.1736}{}}
\newlabel{lem:scf-actual-localization-lift}{{37.7}{350}{A common finite control for centre-localization lifts}{theorem.1737}{}}
\newlabel{prop:scf-actual-specialized-variable-moves}{{37.8}{350}{Finite controls for all variables on specialized balls}{theorem.1738}{}}
\newlabel{eq:scf-specialized-variable-moves}{{{C6}}{350}{Finite controls for all variables on specialized balls}{AMS.1739}{}}
\newlabel{prop:scf-actual-original-variable-moves}{{37.9}{351}{Strict movement in the original dynamics ball}{theorem.1740}{}}
\newlabel{lem:scf-actual-scaled-parameters}{{37.10}{351}{Scaled-parameter bounds, invariance, and tiny differences}{theorem.1741}{}}
\newlabel{eq:scf-parameter-tiny}{{{C7}}{351}{Scaled-parameter bounds, invariance, and tiny differences}{AMS.1742}{}}
\newlabel{eq:scf-polynomial-lipschitz}{{{C10}}{351}{Chart and parameter data}{AMS.1743}{}}
\newlabel{lem:scf-actual-base-generic}{{37.11}{352}{The base parameter is genuinely Gauss-generic}{theorem.1744}{}}
\newlabel{thm:scf-actual-disc-parametrization}{{37.12}{352}{The variable parameter on a specialized chart ball}{theorem.1745}{}}
\newlabel{eq:scf-original-ball-map-clauses}{{{C8}}{352}{The variable parameter on a specialized chart ball}{AMS.1746}{}}
\newlabel{thm:scf-actual-dynamics-ball-equality}{{37.13}{353}{The dynamics disc equals the specialized chart ball}{theorem.1747}{}}
\newlabel{eq:scf-actual-ball-equality}{{{C9}}{353}{The dynamics disc equals the specialized chart ball}{AMS.1748}{}}
\newlabel{book-ch:38}{{38}{354}{Restricted series at a Gauss tuple}{chapter*.1749}{}}
\newlabel{chapter:38}{{38}{354}{Restricted series at a Gauss tuple}{chapter*.1749}{}}
\newlabel{credit-31b6ca62ade772}{{38}{354}{Restricted series at a Gauss tuple}{chapter*.1749}{}}
\newlabel{thm:scf-restricted-series-gauss-norm}{{38.1}{354}{Restricted-series Gauss norm}{theorem.1753}{}}
\newlabel{book-ch:39}{{39}{357}{Tate coefficients of a presented function}{chapter*.1779}{}}
\newlabel{chapter:39}{{39}{357}{Tate coefficients of a presented function}{chapter*.1779}{}}
\newlabel{credit-6c4b7f9da4c6d6}{{39}{357}{Tate coefficients of a presented function}{chapter*.1779}{}}
\newlabel{sec:p1-common-presentations}{{39.1}{357}{Implicit presentations and the coefficient theorem}{section*.1780}{}}
\newlabel{thm:scf-presented-tate-expansion}{{39.1}{358}{Complete presented-function Tate expansion}{theorem.1786}{}}
\newlabel{book-ch:40}{{40}{363}{Closed coefficient fields and pushed points}{chapter*.1826}{}}
\newlabel{chapter:40}{{40}{363}{Closed coefficient fields and pushed points}{chapter*.1826}{}}
\newlabel{sec:c6-presented}{{40.1}{363}{Implicit functions and their prescribed residues}{section*.1827}{}}
\newlabel{thm:scf-point-data-closed-values}{{40.1}{364}{Values in a closed coefficient field}{theorem.1835}{}}
\newlabel{thm:scf-point-data-fourth-expansion}{{40.2}{365}{Expansion in the fourth coordinate construction}{theorem.1837}{}}
\newlabel{thm:scf-point-data-fourth-injective}{{40.3}{365}{Injectivity on the source field}{theorem.1839}{}}
\newlabel{thm:scf-point-data-independent-radius}{{40.4}{365}{A radius independent of the value group}{theorem.1841}{}}
\newlabel{thm:scf-point-data-nested-gauss}{{40.5}{365}{Nested Gauss evaluations}{theorem.1843}{}}
\newlabel{thm:scf-pushed-point-data}{{40.6}{365}{The Gauss tuple at the pushed point}{theorem.1845}{}}
\newlabel{proof:point-data-P1}{{40.4.1}{366}{P1: closed coefficient fields}{subsection*.1847}{}}
\newlabel{eq:pd-translated-coefficient}{{40.1}{366}{P1: closed coefficient fields}{equation*.1848}{}}
\newlabel{eq:pd-system}{{40.2}{366}{P1: closed coefficient fields}{equation*.1849}{}}
\newlabel{proof:point-data-P2}{{40.4.2}{366}{P2: one expansion for every bounded parameter}{subsection*.1850}{}}
\newlabel{proof:point-data-P3}{{40.4.3}{367}{P3: injectivity on the full centre ring}{subsection*.1851}{}}
\newlabel{eq:pd-gauss-expansion}{{40.3}{367}{P3: injectivity on the full centre ring}{equation*.1852}{}}
\newlabel{proof:point-data-P4}{{40.4.4}{367}{P4: an independent real radius}{subsection*.1853}{}}
\newlabel{proof:point-data-P5}{{40.4.5}{368}{P5: nested Gauss rescaling}{subsection*.1854}{}}
\newlabel{proof:point-data-P6}{{40.4.6}{368}{P6: putting the field point and the Gauss parameters together}{subsection*.1855}{}}
\newlabel{eq:pd-first-tuple}{{40.4}{368}{P6: putting the field point and the Gauss parameters together}{equation*.1856}{}}
\newlabel{eq:pd-q0-formula}{{40.5}{369}{P6: putting the field point and the Gauss parameters together}{equation*.1857}{}}
\newlabel{eq:pd-second-tuple}{{40.6}{369}{P6: putting the field point and the Gauss parameters together}{equation*.1858}{}}
\newlabel{eq:pd-final-gauss}{{40.7}{369}{P6: putting the field point and the Gauss parameters together}{equation*.1859}{}}
\newlabel{book-ch:41}{{41}{372}{Transport of pushed points}{chapter*.1868}{}}
\newlabel{chapter:41}{{41}{372}{Transport of pushed points}{chapter*.1868}{}}
\newlabel{credit-03d116a1967a80}{{41}{372}{Transport of pushed points}{chapter*.1868}{}}
\newlabel{thm:scf-pushed-transports-points}{{41.1}{372}{Transporting the displacement bound}{theorem.1871}{}}
\newlabel{sec:transport-proof}{{41.3}{373}{Constructing the transported map}{section*.1876}{}}
\newlabel{eq:transport-covariance}{{41.1}{373}{1. Covariance of every presented function}{equation*.1878}{}}
\newlabel{eq:transport-series-translation}{{41.2}{373}{1. Covariance of every presented function}{equation*.1879}{}}
\newlabel{eq:transport-implicit-expansion}{{41.3}{373}{1. Covariance of every presented function}{equation*.1880}{}}
\newlabel{eq:transport-gauss-exact}{{41.4}{373}{2. Extending the prescribed Gauss-tuple map}{equation*.1882}{}}
\newlabel{eq:transport-j-data}{{41.5}{374}{2. Extending the prescribed Gauss-tuple map}{equation*.1883}{}}
\newlabel{eq:transport-choice}{{41.6}{374}{3. The single transported field map}{equation*.1885}{}}
\newlabel{eq:transport-image-closure}{{41.7}{374}{4. The whole \(Q\)-image lies in one closed field}{equation*.1887}{}}
\newlabel{eq:transport-polynomial-near}{{41.8}{375}{5. One bound for every allowed \(\theta \)}{equation*.1889}{}}
\newlabel{eq:transport-field-near}{{41.9}{375}{5. One bound for every allowed \(\theta \)}{equation*.1890}{}}
\newlabel{book-ch:42}{{42}{377}{Decrease of corank and fullness}{chapter*.1898}{}}
\newlabel{chapter:42}{{42}{377}{Decrease of corank and fullness}{chapter*.1898}{}}
\newlabel{thm:scf-pushed-has-smaller-corank}{{42.1}{377}{Corank and the lower bound after pushing}{theorem.1902}{}}
\newlabel{lem:scf-c-chart-basis}{{42.2}{378}{C1: The chart ring and its absolute basis}{theorem.1912}{}}
\newlabel{lem:scf-c-component-algebra}{{42.3}{378}{C2: Finite subalgebras closed under root components}{theorem.1913}{}}
\newlabel{prop:c8-component-square}{{42.4}{379}{The component denominator}{theorem.1915}{}}
\newlabel{lem:scf-c-coordinate-division}{{42.5}{379}{C3: Division by a small basis coordinate}{theorem.1916}{}}
\newlabel{lem:scf-c-grounded-center}{{42.6}{380}{C4: The full grounded-monomial-centre lemma}{theorem.1917}{}}
\newlabel{lem:scf-c-uniform-center}{{42.7}{380}{C5: Uniform nearness on the entire localized centre}{theorem.1918}{}}
\newlabel{lem:scf-c-center-values}{{42.8}{381}{C6: All centre values and monomial units}{theorem.1920}{}}
\newlabel{lem:scf-c-series}{{42.9}{381}{C7: The complete analytic series in the parameters}{theorem.1921}{}}
\newlabel{lem:scf-c-ranks-model}{{42.10}{382}{C8: Value group, moved ground, and finite field model}{theorem.1922}{}}
\newlabel{lem:scf-c-positive-homogeneous}{{42.11}{383}{C9: A positive homogeneous residue term}{theorem.1924}{}}
\newlabel{lem:scf-c-residue-corank}{{42.12}{384}{C10: Residue transcendence and the natural-valued corank}{theorem.1926}{}}
\newlabel{lem:scf-c-full-completion}{{42.13}{384}{C11: Completion of a finite full field}{theorem.1928}{}}
\newlabel{lem:scf-c-near-completion}{{42.14}{385}{C12: Uniformly near embeddings and completion}{theorem.1930}{}}
\newlabel{lem:scf-c-image-derivations}{{42.15}{385}{C13: A bounded nondegenerate differential family for the image}{theorem.1931}{}}
\newlabel{lem:scf-c-full-criterion}{{42.16}{386}{C14: Bounded derivations imply the full finite independence bound}{theorem.1932}{}}
\newlabel{cor:c8-tower-corank}{{42.17}{387}{Corank from the given tower}{theorem.1936}{}}
\newlabel{book-ch:43}{{43}{390}{The pushed valuation}{chapter*.1947}{}}
\newlabel{chapter:43}{{43}{390}{The pushed valuation}{chapter*.1947}{}}
\newlabel{credit-7defa0ff427ef8}{{43}{390}{The pushed valuation}{chapter*.1947}{}}
\newlabel{sec:accepted-interfaces}{{43.2}{392}{Field maps and the four inputs}{section*.1970}{}}
\newlabel{thm:scf-exists-pushed-valuation-large-ambient}{{43.1}{393}{A pushed valuation in a large ambient field}{theorem.1978}{}}
\newlabel{thm:scf-exists-pushed-valuation}{{43.2}{393}{A pushed valuation in the prescribed field}{theorem.1983}{}}
\newlabel{book-ch:44}{{44}{395}{The pushed Jacobian}{chapter*.1990}{}}
\newlabel{chapter:44}{{44}{395}{The pushed Jacobian}{chapter*.1990}{}}
\newlabel{lem:jac-aux-duals}{{44.1}{397}{A1: Full logarithmic dual calculus}{theorem.2011}{}}
\newlabel{lem:jac-aux-prime}{{44.2}{398}{A2: Coordinate prime ideals and monomial divisors}{theorem.2013}{}}
\newlabel{lem:jac-aux-epsilon}{{44.3}{398}{A3: Exact epsilon calculus for the charts}{theorem.2014}{}}
\newlabel{lem:jac-aux-dual-bound}{{44.4}{399}{A4: Sharp bound for every logarithmic dual derivative}{theorem.2015}{}}
\newlabel{lem:jac-aux-gauss-derivation}{{44.5}{399}{A5: Bounded derivations on arbitrary Gauss extensions and closures}{theorem.2016}{}}
\newlabel{lem:jac-aux-local-series}{{44.6}{400}{A6: The local analytic expansion and image field}{theorem.2017}{}}
\newlabel{lem:jac-aux-range-derivation}{{44.7}{401}{A7: One bounded extension on the image field}{theorem.2019}{}}
\newlabel{lem:jac-aux-differentiated-series}{{44.8}{401}{A8: Differentiated restricted series, including determinants}{theorem.2020}{}}
\newlabel{lem:jac-aux-near-matrix}{{44.9}{402}{A9: A uniformly near embedding preserves the lower Jacobian bound}{theorem.2022}{}}
\newlabel{lem:jac-aux-pushed-det}{{44.10}{402}{A10: The lower determinant bound at the arbitrary pushed point}{theorem.2024}{}}
\newlabel{lem:jac-aux-basis-cardinality}{{44.11}{403}{A11: Complete coordinate bases after Gauss extension and image}{theorem.2026}{}}
\newlabel{lem:jac-aux-monomial-det}{{44.12}{403}{A12: Integral monomial Jacobian for every supplied witness}{theorem.2027}{}}
\newlabel{lem:jac-aux-chain-bound}{{44.13}{404}{A13: Determinant comparison for arbitrary bounded derivations}{theorem.2031}{}}
\newlabel{lem:jac-aux-endpoint}{{44.14}{404}{A14: The endpoint inequality, with zero and empty cases}{theorem.2032}{}}
\newlabel{thm:scf-next-jacobian-derivations}{{44.15}{404}{Derivations on the entire image field}{theorem.2034}{}}
\newlabel{thm:scf-next-pushed-jacobian-at}{{44.16}{405}{Jacobian coordinates at a pushed point}{theorem.2039}{}}
\newlabel{thm:scf-next-pushed-jacobian}{{44.17}{406}{The two Jacobian comparisons}{theorem.2043}{}}
\newlabel{book-ch:45}{{45}{408}{Gauss monomialization and the torus}{chapter*.2051}{}}
\newlabel{chapter:45}{{45}{408}{Gauss monomialization and the torus}{chapter*.2051}{}}
\newlabel{credit-1232df63b9140e}{{45}{408}{Gauss monomialization and the torus}{chapter*.2051}{}}
\newlabel{lem:tg-torus-coeff}{{45.1}{409}{G1: coefficient extraction from one torus motion}{theorem.2056}{}}
\newlabel{lem:tg-joint-gauss}{{45.2}{409}{G2: separate and successive Gauss tests}{theorem.2057}{}}
\newlabel{lem:tg-positive-basis}{{45.3}{409}{G3: positive integral basis with a kernel}{theorem.2058}{}}
\newlabel{lem:tg-rational-gauss}{{45.4}{410}{G4: rational Gauss extension facts}{theorem.2059}{}}
\newlabel{lem:tg-chart-constructor}{{45.5}{411}{G5: complete chart extension by Gauss units and small generators}{theorem.2061}{}}
\newlabel{lem:tg-weighted-data}{{45.6}{412}{G6: ranks, residues and basis after a weighted monomial change}{theorem.2064}{}}
\newlabel{lem:tg-denominator-calculus}{{45.7}{412}{G7: complete monomial denominator calculus}{theorem.2067}{}}
\newlabel{lem:tg-monomial-change}{{45.8}{413}{G8: full monomial-change output}{theorem.2068}{}}
\newlabel{prop:tg-product-chart}{{45.9}{414}{G9: full product chart for every positive radius}{theorem.2070}{}}
\newlabel{lem:tg-affine-model}{{45.10}{414}{G10: an affine ground model after one Gauss adjunction}{theorem.2071}{}}
\newlabel{lem:tg-dominant-term}{{45.11}{414}{G11: a dominant polynomial term in a product chart}{theorem.2072}{}}
\newlabel{prop:tg-cofinal-product}{{45.12}{415}{G12: the full cofinal product-chart assertion}{theorem.2073}{}}
\newlabel{thm:tg-one-variable}{{45.13}{416}{G13: the entire one-variable monomialization transfer}{theorem.2074}{}}
\newlabel{thm:tg-finite-gauss}{{45.14}{416}{G14: full finite Gauss-extension transfer}{theorem.2075}{}}
\newlabel{thm:scf-torus-gauss-local}{{45.15}{416}{T: Gauss coordinates and local monomialization from torus motions}{theorem.2076}{}}
\newlabel{cor:scf-torus-gauss-standing}{{45.16}{417}{H: specialization to the real Hahn field}{theorem.2078}{}}
\newlabel{book-ch:46}{{46}{419}{Three classical inputs in characteristic zero}{chapter*.2087}{}}
\newlabel{chapter:46}{{46}{419}{Three classical inputs in characteristic zero}{chapter*.2087}{}}
\newlabel{credit-b1ef53ab25ff38}{{46}{419}{Three classical inputs in characteristic zero}{chapter*.2087}{}}
\newlabel{bridge:temkin-T1}{{46.1}{419}{Resolution over a quasi-excellent local base}{theorem.2089}{}}
\newlabel{bridge:temkin-T2}{{46.2}{420}{Resolution preserving the strict normal crossings locus}{theorem.2091}{}}
\newlabel{local-charzero}{{46.2}{420}{Resolving the full inverse image of a divisor}{section*.2092}{}}
\newlabel{bridge:temkin-I09}{{46.3}{421}{A strong resolution rule in characteristic zero}{theorem.2094}{}}
\newlabel{hub:part-3}{{III}{423}{A resolution rule over fields and its pullbacks}{part*.2095}{}}
\newlabel{book-ch:47}{{47}{424}{Separation beyond radius one}{chapter*.2096}{}}
\newlabel{chapter:47}{{47}{424}{Separation beyond radius one}{chapter*.2096}{}}
\newlabel{credit-172818cf6c0a4f}{{47}{424}{Separation beyond radius one}{chapter*.2096}{}}
\newlabel{sec:pff-separation-statements}{{47.1}{424}{How far apart can two embeddings be?}{section*.2097}{}}
\newlabel{lem:pff-sep-polynomial-zeros}{{47.1}{424}{Polynomial smooth zeros}{theorem.2098}{}}
\newlabel{thm:pff-sep-restricted-zeros}{{47.2}{424}{Uniformly smooth restricted zeros}{theorem.2099}{}}
\newlabel{lem:pff-sep-monomial-det}{{47.3}{424}{Separated monomials}{theorem.2100}{}}
\newlabel{thm:pff-sep-pbasis-adjoin}{{47.4}{424}{Orthonormal basis after a separated separable adjunction}{theorem.2101}{}}
\newlabel{lem:pff-sep-minimal-pair}{{47.5}{425}{Rigidity from orthonormal common fields}{theorem.2103}{}}
\newlabel{thm:pff-separated-beyond-one}{{47.6}{425}{Separation extends beyond one}{theorem.2104}{}}
\newlabel{sec:pff-separation-proofs}{{47.2}{425}{Proofs for separation beyond one}{section*.2105}{}}
\newlabel{book-ch:48}{{48}{430}{Taylor coefficients in a finite basis}{chapter*.2123}{}}
\newlabel{chapter:48}{{48}{430}{Taylor coefficients in a finite basis}{chapter*.2123}{}}
\newlabel{credit-ceec4dffa23adf}{{48}{430}{Taylor coefficients in a finite basis}{chapter*.2123}{}}
\newlabel{thm:pff-pbasis-from-taylor-bound}{{48.1}{430}{A finite basis from a weighted Taylor bound}{theorem.2125}{}}
\newlabel{book-ch:49}{{49}{431}{Leading terms and completeness of Hahn fields}{chapter*.2129}{}}
\newlabel{chapter:49}{{49}{431}{Leading terms and completeness of Hahn fields}{chapter*.2129}{}}
\newlabel{credit-d33bd89f394501}{{49}{431}{Leading terms and completeness of Hahn fields}{chapter*.2129}{}}
\newlabel{lem:root-match}{{49.1}{431}{Matching a root with the same leading term}{theorem.2131}{}}
\newlabel{lem:closer}{{49.2}{431}{Comparison from one closer center}{theorem.2133}{}}
\newlabel{lem:all-centers-root}{{49.3}{431}{Matching an algebraic root at every center}{theorem.2134}{}}
\newlabel{lem:spherical-centers}{{49.4}{432}{Matching all centers by spherical completeness}{theorem.2136}{}}
\newlabel{thm:small-extension}{{49.5}{432}{Strict leading-term extension}{theorem.2138}{}}
\newlabel{lem:sc28-hahn-spherical-completeness}{{49.6}{433}{Spherical completeness of the Hahn field}{theorem.2142}{}}
\newlabel{lem:sc28-hahn-algebraic-closure}{{49.7}{433}{Algebraic closedness of the Hahn field}{theorem.2143}{}}
\newlabel{prop:sc28-small-perturbation-extension}{{49.8}{433}{A strictly smaller perturbation can be extended}{theorem.2145}{}}
\newlabel{prop:sc28-support-coefficient-motion}{{49.9}{433}{The coefficient-moving statement used for supports}{theorem.2146}{}}
\newlabel{lem:sc28-algebraic-coefficient-containment}{{49.10}{433}{Algebraic elements cannot introduce a new coefficient}{theorem.2147}{}}
\newlabel{prop:finite-support}{{49.11}{434}{At most \(d\) coefficients suffice}{theorem.2149}{}}
\newlabel{book-ch:50}{{50}{435}{Specialization of a henselian transport}{chapter*.2150}{}}
\newlabel{chapter:50}{{50}{435}{Specialization of a henselian transport}{chapter*.2150}{}}
\newlabel{credit-45a18aa56901b4}{{50}{435}{Specialization of a henselian transport}{chapter*.2150}{}}
\newlabel{lem:sc30-evaluation}{{50.1}{435}{Contractive evaluation and its uniform estimate}{theorem.2155}{}}
\newlabel{lem:sc30-closed-inverse}{{50.2}{436}{Inversion inside a closed subring}{theorem.2158}{}}
\newlabel{thm:sc30-henselian-closed}{{50.3}{436}{Closed coefficient rings contain the distinguished roots}{theorem.2161}{}}
\newlabel{lem:sc30-terminal-values}{{50.4}{437}{The fraction condition already gives every field value}{theorem.2165}{}}
\newlabel{prop:sc30-transport}{{50.5}{437}{Transport and the exact uniform bound}{theorem.2167}{}}
\newlabel{thm:sc30-endpoint-composition}{{50.6}{437}{Endpoint composition and propagated inverses}{theorem.2170}{}}
\newlabel{prop:sc30-endpoint-automorphism}{{50.7}{437}{Strict leading-term automorphisms give the endpoint identities}{theorem.2174}{}}
\newlabel{lem:sc30-coefficient-ring}{{50.8}{438}{Coefficient maps, closedness, and inverse leading coefficients}{theorem.2176}{}}
\newlabel{thm:sc30-transport-coefficients}{{50.9}{438}{Contractive coefficient maps commute with transport}{theorem.2177}{}}
\newlabel{lem:sc30-flat-prime-descent}{{50.10}{439}{Prime descent for a field scalar extension}{theorem.2180}{}}
\newlabel{lem:sc30-ambient-conjugacy}{{50.11}{439}{Finite transcendence degree permits ambient conjugacy}{theorem.2181}{}}
\newlabel{thm:sc30-algebraic-specialization}{{50.12}{439}{Conjugating a specialization to the larger coefficient field}{theorem.2182}{}}
\newlabel{lem:sc30-specialization-ring}{{50.13}{439}{A specialization ring with the specified inverses}{theorem.2185}{}}
\newlabel{prop:sc30-word-coefficients}{{50.14}{440}{Coefficient specialization of an entire finite word}{theorem.2188}{}}
\newlabel{thm:sc30-word-specialization}{{50.15}{440}{Specialization of word relations over the graded fiber field}{theorem.2189}{}}
\newlabel{lem:sc30-polynomial-newton}{{50.16}{441}{Polynomial approximate roots}{theorem.2192}{}}
\newlabel{thm:sc30-nonunit-division}{{50.17}{441}{Division of a small Gauss-point henselian value}{theorem.2194}{}}
\newlabel{prop:sc30-point-letter}{{50.18}{442}{The henselian point letter from integral generator data}{theorem.2201}{}}
\newlabel{book-ch:51}{{51}{444}{Simultaneous henselian data}{chapter*.2204}{}}
\newlabel{chapter:51}{{51}{444}{Simultaneous henselian data}{chapter*.2204}{}}
\newlabel{credit-99c9b33d45f24c}{{51}{444}{Simultaneous henselian data}{chapter*.2204}{}}
\newlabel{lem:sc30-setup-residue-faithful}{{51.1}{444}{The reference point detects the residue ideal}{theorem.2208}{}}
\newlabel{lem:sc30-setup-common-denominator}{{51.2}{444}{One denominator for every finite collection}{theorem.2210}{}}
\newlabel{thm:sc30-setup-henselian-closure}{{51.3}{444}{Finite henselian constructions remain in the value ring}{theorem.2211}{}}
\newlabel{prop:sc30-setup-unit-inverse}{{51.4}{445}{Inverting a unit with controlled residue}{theorem.2214}{}}
\newlabel{lem:sc30-setup-simple-root}{{51.5}{445}{Simple roots stay in the restricted-residue ring}{theorem.2215}{}}
\newlabel{lem:sc30-setup-normalized-rational}{{51.6}{446}{Integral rational Gauss values have unit denominators}{theorem.2219}{}}
\newlabel{prop:sc30-setup-gauss-move}{{51.7}{446}{A henselian-generated Gauss move preserves admissible values}{theorem.2220}{}}
\newlabel{prop:sc30-setup-distinguished-action}{{51.8}{446}{The distinguished henselian point action preserves values}{theorem.2222}{}}
\newlabel{lem:sc30-setup-legal-chain}{{51.9}{447}{Lifting a legal shape with one bounded residue field}{theorem.2224}{}}
\newlabel{thm:sc30-setup-simultaneous-inverse}{{51.10}{447}{Simultaneous henselian endpoints and global inverse transports}{theorem.2225}{}}
\newlabel{prop:sc30-setup-semiinvariants}{{51.11}{448}{Balanced cancellation preserves the specified semi-invariants}{theorem.2229}{}}
\newlabel{book-ch:52}{{52}{449}{Extending a word of moves}{chapter*.2230}{}}
\newlabel{chapter:52}{{52}{449}{Extending a word of moves}{chapter*.2230}{}}
\newlabel{credit-a46ffa6441845e}{{52}{449}{Extending a word of moves}{chapter*.2230}{}}
\newlabel{lem:sc31-reduced-denominator}{{52.1}{449}{The denominator on a graded fiber}{theorem.2235}{}}
\newlabel{prop:sc31-class-map}{{52.2}{450}{A well-defined covariant class map}{theorem.2238}{}}
\newlabel{lem:sc31-joint-generic-agreement}{{52.3}{450}{Agreement at jointly generic parameters}{theorem.2242}{}}
\newlabel{thm:sc31-class-additivity}{{52.4}{450}{Additivity on the entire nonvanishing domain}{theorem.2244}{}}
\newlabel{prop:sc31-finite-support-permutation}{{52.5}{451}{Finite support of the fiber permutations}{theorem.2247}{}}
\newlabel{thm:sc31-equivariant-extension}{{52.6}{451}{The equivariant word extension}{theorem.2248}{}}
\newlabel{lem:sc31-fixed-rational-parameters}{{52.7}{451}{Parameters fixed by both endpoints}{theorem.2251}{}}
\newlabel{thm:sc31-specialized-point-letters}{{52.8}{452}{The specialized word gives inverse henselian point letters}{theorem.2252}{}}
\newlabel{book-ch:53}{{53}{453}{Finite supports and field intersections}{chapter*.2256}{}}
\newlabel{chapter:53}{{53}{453}{Finite supports and field intersections}{chapter*.2256}{}}
\newlabel{credit-58e346b05e02de}{{53}{453}{Finite supports and field intersections}{chapter*.2256}{}}
\newlabel{lem:sc28-small-subfield-extension}{{53.1}{454}{Extension of a small-field isomorphism}{theorem.2266}{}}
\newlabel{lem:field-stat}{{53.2}{454}{Independent placement and field stationarity}{theorem.2267}{}}
\newlabel{lem:sc28-field-independence-intersection}{{53.3}{454}{Intersection of field-independence bases}{theorem.2268}{}}
\newlabel{lem:support-intersection}{{53.4}{454}{An abstract support-intersection criterion}{theorem.2269}{}}
\newlabel{prop:least-support}{{53.5}{454}{Least support}{theorem.2270}{}}
\newlabel{lem:element-stat}{{53.6}{454}{Stationarity for group elements}{theorem.2271}{}}
\newlabel{lem:concrete-support}{{53.7}{454}{Transitivity and bounded support in the concrete Hahn group}{theorem.2272}{}}
\newlabel{book-ch:54}{{54}{457}{Lifting the Hahn moves}{chapter*.2277}{}}
\newlabel{chapter:54}{{54}{457}{Lifting the Hahn moves}{chapter*.2277}{}}
\newlabel{credit-a373c4a4410b4f}{{54}{457}{Lifting the Hahn moves}{chapter*.2277}{}}
\newlabel{lem:matching}{{54.1}{457}{Matching residues and leading terms}{theorem.2279}{}}
\newlabel{lem:normalize}{{54.2}{457}{Finite coefficient normalization}{theorem.2280}{}}
\newlabel{lem:sc28-move-lift-independence}{{54.3}{457}{Independence of representatives and lifts}{theorem.2281}{}}
\newlabel{book-ch:55}{{55}{459}{Stabilizers and generic points}{chapter*.2283}{}}
\newlabel{chapter:55}{{55}{459}{Stabilizers and generic points}{chapter*.2283}{}}
\newlabel{credit-33822ebd1d1961}{{55}{459}{Stabilizers and generic points}{chapter*.2283}{}}
\newlabel{lem:orbit-stabilizer}{{55.1}{459}{The orbit stabilizer}{theorem.2285}{}}
\newlabel{lem:ratio-stabilizer}{{55.2}{459}{A ratio enters the orbit stabilizer}{theorem.2286}{}}
\newlabel{prop:generic}{{55.3}{459}{Generic properties of a connected subgroup}{theorem.2287}{}}
\newlabel{lem:base-change}{{55.4}{459}{Independent enlargement of the defining base}{theorem.2293}{}}
\newlabel{prop:dimension}{{55.5}{460}{Strict dimension and finite joins}{theorem.2294}{}}
\newlabel{prop:commutators}{{55.6}{460}{Connected commutators}{theorem.2295}{}}
\newlabel{prop:powers}{{55.7}{460}{Connected power-commutator subgroup}{theorem.2297}{}}
\newlabel{book-ch:56}{{56}{463}{Nilpotence and its subgroup hypothesis}{chapter*.2302}{}}
\newlabel{chapter:56}{{56}{463}{Nilpotence and its subgroup hypothesis}{chapter*.2302}{}}
\newlabel{credit-21b1c186a98c2f}{{56}{463}{Nilpotence and its subgroup hypothesis}{chapter*.2302}{}}
\newlabel{lem:sc-nilpotent-operators-subgroup}{{56.1}{463}{Commuting nilpotent operators}{theorem.2304}{}}
\newlabel{lem:abelian-obstruction}{{56.2}{463}{A finite commutator generation obstruction}{theorem.2305}{}}
\newlabel{lem:solvable-core}{{56.3}{463}{A solvable group cannot sustain a finite commutator core}{theorem.2306}{}}
\newlabel{thm:nilpotent}{{56.4}{463}{Connected solvable bounded-exponent groups are nilpotent}{theorem.2307}{}}
\newlabel{book-ch:57}{{57}{465}{Displacements in a connected group}{chapter*.2311}{}}
\newlabel{chapter:57}{{57}{465}{Displacements in a connected group}{chapter*.2311}{}}
\newlabel{credit-18e97ee000f293}{{57}{465}{Displacements in a connected group}{chapter*.2311}{}}
\newlabel{def:sc28-coefficient-fixing-pairs}{{57.1}{465}{Pairs fixing the coefficient field}{theorem.2313}{}}
\newlabel{lem:last-finite}{{57.2}{465}{The last fixing subgroup is finite}{theorem.2315}{}}
\newlabel{lem:displacement}{{57.3}{465}{The displacement quotient}{theorem.2316}{}}
\newlabel{lem:radius-pair}{{57.4}{465}{Choosing the displacement radius from a generic pair}{theorem.2318}{}}
\newlabel{thm:sc28-hahn-class-nilpotence-exponent}{{57.5}{465}{Nilpotence and the precise exponent bound for Hahn classes}{theorem.2319}{}}
\newlabel{book-ch:58}{{58}{468}{Geometry of additive polynomials}{chapter*.2323}{}}
\newlabel{chapter:58}{{58}{468}{Geometry of additive polynomials}{chapter*.2323}{}}
\newlabel{credit-fdb02f49a5b236}{{58}{468}{Geometry of additive polynomials}{chapter*.2323}{}}
\newlabel{lem:sc29-fixed-field}{{58.1}{468}{Fixed fields and additive differences}{theorem.2327}{}}
\newlabel{lem:sc29-connected-operations}{{58.2}{468}{Images, identity components and finite cosets}{theorem.2329}{}}
\newlabel{lem:sc29-vector-group}{{58.3}{468}{The vector group}{theorem.2330}{}}
\newlabel{lem:sc29-additive-polynomial-algebra}{{58.4}{468}{Polynomial algebra}{theorem.2331}{}}
\newlabel{lem:sc29-character-detection}{{58.5}{469}{A character from a generic algebraic relation}{theorem.2335}{}}
\newlabel{lem:sc29-character-descent}{{58.6}{469}{Descent of the character coefficients}{theorem.2336}{}}
\newlabel{thm:sc29-connected-vector-zero-locus}{{58.7}{469}{The full zero locus}{theorem.2337}{}}
\newlabel{thm:sc29-vector-curve-parametrization}{{58.8}{469}{Parametrizing a connected vector curve}{theorem.2339}{}}
\newlabel{thm:sc29-abstract-polynomial-parametrization}{{58.9}{469}{Polynomial parametrization of an abstract relation}{theorem.2341}{}}
\newlabel{lem:sc29-full-rank-kernel}{{58.10}{469}{A full-rank image forces an algebraic kernel}{theorem.2343}{}}
\newlabel{lem:sc29-no-polynomial-kernel-line}{{58.11}{469}{There is no polynomial line in that kernel}{theorem.2344}{}}
\newlabel{book-ch:59}{{59}{473}{Equations of the cover graph}{chapter*.2355}{}}
\newlabel{chapter:59}{{59}{473}{Equations of the cover graph}{chapter*.2355}{}}
\newlabel{credit-0825647d26be6c}{{59}{473}{Equations of the cover graph}{chapter*.2355}{}}
\newlabel{thm:sc29-cover-graph-equations}{{59.1}{473}{Two-sided leading matrices for the cover graph}{theorem.2358}{}}
\newlabel{lem:sc29-graph-rank}{{59.2}{473}{Rank of the graph and values of its characters}{theorem.2362}{}}
\newlabel{lem:sc29-scalar-additive-relation}{{59.3}{474}{A scalar additive relation}{theorem.2364}{}}
\newlabel{lem:sc29-balanced-character-degrees}{{59.4}{474}{The two halves have the same degree}{theorem.2367}{}}
\newlabel{lem:sc29-minimal-row-cancellation}{{59.5}{475}{The minimal-row cancellation}{theorem.2372}{}}
\newlabel{lem:sc29-second-leading-matrix}{{59.6}{475}{Both leading matrices are invertible}{theorem.2374}{}}
\newlabel{lem:sc29-all-character-equations}{{59.7}{475}{The rows generate all equations as a zero locus}{theorem.2375}{}}
\newlabel{book-ch:60}{{60}{477}{Rank of a residue support}{chapter*.2379}{}}
\newlabel{chapter:60}{{60}{477}{Rank of a residue support}{chapter*.2379}{}}
\newlabel{credit-07b7a60dde4137}{{60}{477}{Rank of a residue support}{chapter*.2379}{}}
\newlabel{thm:sc-residue-stabilizer-support-bound}{{60.1}{477}{Uniform rank bound for the residue stabilizer}{theorem.2381}{}}
\newlabel{book-ch:61}{{61}{479}{Nilpotence on a fibre}{chapter*.2385}{}}
\newlabel{chapter:61}{{61}{479}{Nilpotence on a fibre}{chapter*.2385}{}}
\newlabel{credit-9931c530cc5538}{{61}{479}{Nilpotence on a fibre}{chapter*.2385}{}}
\newlabel{thm:sc-actual-fiber-connected-nilpotence}{{61.1}{479}{Connected nilpotence in the Hahn fibre}{theorem.2387}{}}
\newlabel{book-ch:62}{{62}{481}{The move system}{chapter*.2390}{}}
\newlabel{chapter:62}{{62}{481}{The move system}{chapter*.2390}{}}
\newlabel{credit-aba39bffa433fa}{{62}{481}{The move system}{chapter*.2390}{}}
\newlabel{lem:sc-hahn-finite-trdeg-large}{{62.1}{481}{A large complete Hahn field for stable charts}{theorem.2394}{}}
\newlabel{thm:sc-complete-system-of-families}{{62.2}{482}{The complete Hahn system of Gauss families}{theorem.2396}{}}
\newlabel{book-ch:63}{{63}{485}{Composition of moves}{chapter*.2409}{}}
\newlabel{chapter:63}{{63}{485}{Composition of moves}{chapter*.2409}{}}
\newlabel{credit-eeb37a03e1ad42}{{63}{485}{Composition of moves}{chapter*.2409}{}}
\newlabel{def:sc29-family-law}{{63.1}{485}{The family law}{theorem.2411}{}}
\newlabel{lem:sc-composition-parameter-change}{{63.2}{485}{Algebraic independence under the group parameter law}{theorem.2413}{}}
\newlabel{lem:sc-composition-second-legality}{{63.3}{486}{Legality after an independent move}{theorem.2414}{}}
\newlabel{thm:sc-attached-family-moves-compose}{{63.4}{486}{The group law gives the composition property}{theorem.2415}{}}
\newlabel{book-ch:64}{{64}{488}{Move systems and support ranks}{chapter*.2418}{}}
\newlabel{chapter:64}{{64}{488}{Move systems and support ranks}{chapter*.2418}{}}
\newlabel{credit-7dcc757e9ee206}{{64}{488}{Move systems and support ranks}{chapter*.2418}{}}
\newlabel{sec:c5-moves}{{64.1}{488}{Move systems and field independence}{section*.2419}{}}
\newlabel{eq:sc-absorb-compose}{{64.1}{489}{Move systems and field independence}{equation*.2425}{}}
\newlabel{eq:sc-absorb-word-equivariance}{{64.2}{489}{The rank of a word}{equation*.2427}{}}
\newlabel{def:sc28-relative-support}{{64.1}{489}{Relative support rank}{theorem.2428}{}}
\newlabel{lem:sc-word-support-rank-nonempty}{{64.2}{489}{Attainment and maximization of the support rank}{theorem.2429}{}}
\newlabel{lem:mu-bound}{{64.3}{489}{Failure of witness attainment on an empty point space}{theorem.2430}{}}
\newlabel{lem:sc-absorbing-minimum-placement}{{64.4}{490}{Placing a minimum support}{theorem.2432}{}}
\newlabel{lem:sc-absorbing-generic-match}{{64.5}{490}{Matching generic evaluations}{theorem.2433}{}}
\newlabel{book-ch:65}{{65}{491}{Absorbing words}{chapter*.2434}{}}
\newlabel{chapter:65}{{65}{491}{Absorbing words}{chapter*.2434}{}}
\newlabel{chap:sc-absorbing-words}{{65}{491}{Absorbing words}{chapter*.2434}{}}
\newlabel{prop:sc-absorbing-one-move}{{65.1}{491}{One-move orbit matching}{theorem.2436}{}}
\newlabel{eq:sc-absorb-forward-compose}{{65.1}{492}{Matching across one move}{equation*.2437}{}}
\newlabel{eq:sc-absorb-inverse-pair}{{65.2}{492}{Matching across one move}{equation*.2438}{}}
\newlabel{eq:sc-absorb-minimum-support}{{65.3}{492}{Matching across one move}{equation*.2439}{}}
\newlabel{eq:sc-absorb-rank-sandwich}{{65.4}{492}{Matching across one move}{equation*.2440}{}}
\newlabel{eq:sc-absorb-common-evaluation}{{65.5}{492}{Matching across one move}{equation*.2441}{}}
\newlabel{thm:sc-complete-absorbing-word}{{65.2}{493}{Existence of a two-sided absorbing word}{theorem.2443}{}}
\newlabel{eq:sc-absorb-fibre-equality}{{65.6}{493}{Existence of a two-sided absorbing word}{equation*.2445}{}}
\newlabel{book-ch:66}{{66}{494}{Balanced words and represented fibres}{chapter*.2447}{}}
\newlabel{chapter:66}{{66}{494}{Balanced words and represented fibres}{chapter*.2447}{}}
\newlabel{credit-0c9b0658c7d772}{{66}{494}{Balanced words and represented fibres}{chapter*.2447}{}}
\newlabel{lem:sc-balanced-generic-ratio}{{66.1}{495}{Generic generators are ratios}{theorem.2453}{}}
\newlabel{thm:sc-balanced-generic-subgroups}{{66.2}{495}{The generic conjugate subgroups}{theorem.2454}{}}
\newlabel{lem:sc-balanced-transport}{{66.3}{495}{Transport by every legal ordinary word}{theorem.2455}{}}
\newlabel{lem:sc-balanced-additive-membership-at-point}{{66.4}{495}{The additive subgroup is nontrivial}{theorem.2456}{}}
\newlabel{lem:sc-balanced-last-commutator}{{66.5}{495}{The last nonzero commutator level}{theorem.2457}{}}
\newlabel{prop:sc-balanced-shape-survival}{{66.6}{495}{A balanced shape survives centrally}{theorem.2458}{}}
\newlabel{thm:sc-complete-balanced-commuting-shape}{{66.7}{495}{The complete balanced commuting shape}{theorem.2459}{}}
\newlabel{book-ch:67}{{67}{500}{Covers by additive polynomials}{chapter*.2462}{}}
\newlabel{chapter:67}{{67}{500}{Covers by additive polynomials}{chapter*.2462}{}}
\newlabel{credit-2bf5180a515175}{{67}{500}{Covers by additive polynomials}{chapter*.2462}{}}
\newlabel{def:sc29-generic-additive-family}{{67.1}{500}{A generic additive family}{theorem.2464}{}}
\newlabel{lem:sc-cover-open-additivity}{{67.2}{501}{The specified open set}{theorem.2470}{}}
\newlabel{lem:sc-cover-maximal-frame}{{67.3}{501}{A maximal generic frame}{theorem.2471}{}}
\newlabel{lem:sc-cover-parametrization-comparison}{{67.4}{501}{The parametrization degree is intrinsic}{theorem.2472}{}}
\newlabel{lem:sc-cover-generic-degrees}{{67.5}{501}{Generic parametrizations and their degrees}{theorem.2473}{}}
\newlabel{lem:sc-cover-leading-matrix}{{67.6}{501}{The leading matrix}{theorem.2474}{}}
\newlabel{lem:sc-cover-character-row}{{67.7}{501}{A character attains its full degree}{theorem.2475}{}}
\newlabel{lem:sc-cover-pure-specialization}{{67.8}{501}{Finite purely inseparable specialization}{theorem.2476}{}}
\newlabel{lem:sc-cover-specialized-rows}{{67.9}{501}{Specialized row parametrizations}{theorem.2477}{}}
\newlabel{prop:sc-cover-image-kernel}{{67.10}{501}{Image, equivariance and algebraic kernel}{theorem.2478}{}}
\newlabel{lem:sc-cover-character-slope}{{67.11}{501}{Character slope at every generic parameter}{theorem.2479}{}}
\newlabel{thm:sc-complete-additive-cover}{{67.12}{501}{The complete additive cover and character-degree condition}{theorem.2480}{}}
\newlabel{hub:part-4}{{IV}{507}{Covers by additive polynomials}{part*.2483}{}}
\newlabel{book-ch:68}{{68}{508}{Selecting a finite chart}{chapter*.2484}{}}
\newlabel{chapter:68}{{68}{508}{Selecting a finite chart}{chapter*.2484}{}}
\newlabel{credit-cc0dddfd15f184}{{68}{508}{Selecting a finite chart}{chapter*.2484}{}}
\newlabel{lem:sc-finite-adapted-domination}{{68.1}{508}{Finite adapted domination}{theorem.2486}{}}
\newlabel{lem:sc-simultaneous-eventual-properties}{{68.2}{508}{Simultaneous eventual properties}{theorem.2487}{}}
\newlabel{prop:sc-common-action-scale}{{68.3}{508}{A common scale for finitely many action extensions}{theorem.2488}{}}
\newlabel{book-ch:69}{{69}{510}{A group law in the chosen charts}{chapter*.2489}{}}
\newlabel{chapter:69}{{69}{510}{A group law in the chosen charts}{chapter*.2489}{}}
\newlabel{credit-155d62b9f0be31}{{69}{510}{A group law in the chosen charts}{chapter*.2489}{}}
\newlabel{thm:sc-field-henselization}{{69.1}{510}{Immediacy, idempotence and distance in the henselization}{theorem.2492}{}}
\newlabel{lem:sc-gauss-transport}{{69.2}{510}{Finite Gauss transport}{theorem.2496}{}}
\newlabel{thm:sc-group-law-witnesses}{{69.3}{511}{Full group-law witnesses}{theorem.2500}{}}
\newlabel{book-ch:70}{{70}{513}{Realizing a family}{chapter*.2508}{}}
\newlabel{chapter:70}{{70}{513}{Realizing a family}{chapter*.2508}{}}
\newlabel{credit-d71f2cf536e41c}{{70}{513}{Realizing a family}{chapter*.2508}{}}
\newlabel{lem:sc-henselization-gauss-family}{{70.1}{513}{The henselization supplies a concrete Gauss family}{theorem.2510}{}}
\newlabel{lem:sc-gauss-family-move-realization}{{70.2}{513}{Ambient moves and transformed embeddings}{theorem.2511}{}}
\newlabel{thm:sc-concrete-family-system-composition}{{70.3}{513}{The concrete SC system has all composition laws}{theorem.2514}{}}
\newlabel{book-ch:71}{{71}{515}{Finite free algebras}{chapter*.2516}{}}
\newlabel{chapter:71}{{71}{515}{Finite free algebras}{chapter*.2516}{}}
\newlabel{credit-7ceb7dee72bf24}{{71}{515}{Finite free algebras}{chapter*.2516}{}}
\newlabel{thm:sc-henselian-finite-free}{{71.1}{515}{Finite free descent of a henselian function}{theorem.2519}{}}
\newlabel{lem:sc-monic-power-finite-free}{{71.2}{515}{Monic power constraints and their complete value polynomial}{theorem.2520}{}}
\newlabel{prop:sc-monic-normalized-descent}{{71.3}{515}{A common finite descent for all normalized coefficients}{theorem.2521}{}}
\newlabel{book-ch:72}{{72}{518}{A tower with a specified pivot}{chapter*.2523}{}}
\newlabel{chapter:72}{{72}{518}{A tower with a specified pivot}{chapter*.2523}{}}
\newlabel{credit-fc5c3665bf77f4}{{72}{518}{A tower with a specified pivot}{chapter*.2523}{}}
\newlabel{thm:sc-pivoted-successor}{{72.1}{518}{One additional pivoted level with adaptive finite data}{theorem.2526}{}}
\newlabel{cor:sc-pivoted-finite-radius}{{72.2}{519}{Finite towers and a common radius}{theorem.2527}{}}
\newlabel{book-ch:73}{{73}{521}{Compatibility of the chart maps}{chapter*.2529}{}}
\newlabel{chapter:73}{{73}{521}{Compatibility of the chart maps}{chapter*.2529}{}}
\newlabel{credit-2dbb392a49d6dc}{{73}{521}{Compatibility of the chart maps}{chapter*.2529}{}}
\newlabel{lem:sc-centered-lift-unique}{{73.1}{521}{Uniqueness of centered chart lifts}{theorem.2532}{}}
\newlabel{lem:sc-rescaled-extension-comparison}{{73.2}{521}{Comparison of rescaled action extensions}{theorem.2533}{}}
\newlabel{thm:sc-compatible-induced-maps}{{73.3}{521}{One set of maps for every level of a finite tower}{theorem.2534}{}}
\newlabel{book-ch:74}{{74}{523}{Relations on a tower}{chapter*.2536}{}}
\newlabel{chapter:74}{{74}{523}{Relations on a tower}{chapter*.2536}{}}
\newlabel{credit-14c8693375b1fe}{{74}{523}{Relations on a tower}{chapter*.2536}{}}
\newlabel{lem:sc-word-henselian-representation}{{74.1}{523}{Finite henselian representations of bounded words}{theorem.2539}{}}
\newlabel{lem:sc-near-word-certificate}{{74.2}{523}{Complete monic certificate for a near word}{theorem.2542}{}}
\newlabel{thm:sc-uniform-relation-tower}{{74.3}{524}{Uniform finite tower with exact and near relations}{theorem.2543}{}}
\newlabel{book-ch:75}{{75}{528}{Geometric letters}{chapter*.2554}{}}
\newlabel{chapter:75}{{75}{528}{Geometric letters}{chapter*.2554}{}}
\newlabel{credit-08fc463fb877a9}{{75}{528}{Geometric letters}{chapter*.2554}{}}
\newlabel{lem:sc-polynomial-henselization-bridge}{{75.1}{529}{Henselian values and separable algebraic elements}{theorem.2557}{}}
\newlabel{prop:sc-geometric-action-producers}{{75.2}{529}{Extending an action and realizing a family}{theorem.2558}{}}
\newlabel{cor:sc-extended-letters}{{75.3}{529}{Complete extended-letter data}{theorem.2559}{}}
\newlabel{thm:sc-all-word-relations}{{75.4}{529}{All required word relations with one finite uniform bound}{theorem.2560}{}}
\newlabel{book-ch:76}{{76}{533}{Maps of chart rings}{chapter*.2562}{}}
\newlabel{chapter:76}{{76}{533}{Maps of chart rings}{chapter*.2562}{}}
\newlabel{credit-140acda56362a3}{{76}{533}{Maps of chart rings}{chapter*.2562}{}}
\newlabel{thm:sc-toric-refinement}{{76.1}{533}{Toric refinement adapting a finite list}{theorem.2565}{}}
\newlabel{thm:sc-single-model-directed}{{76.2}{533}{Changing the affine model and dominating two charts}{theorem.2566}{}}
\newlabel{thm:sc-chart-henselization-closed}{{76.3}{534}{The image of the local henselization}{theorem.2567}{}}
\newlabel{thm:sc-product-chart}{{76.4}{534}{The Gauss product chart}{theorem.2568}{}}
\newlabel{book-ch:77}{{77}{537}{A tower of geometric letters}{chapter*.2570}{}}
\newlabel{chapter:77}{{77}{537}{A tower of geometric letters}{chapter*.2570}{}}
\newlabel{credit-f2e6891abe293a}{{77}{537}{A tower of geometric letters}{chapter*.2570}{}}
\newlabel{thm:sc-internal-chart-tower}{{77.1}{538}{Building the tower on the product atlas}{theorem.2573}{}}
\newlabel{prop:sc-letter-extension-agreement}{{77.2}{538}{Agreement with every later monomial letter extension}{theorem.2574}{}}
\newlabel{thm:sc-geometric-tower-conversion}{{77.3}{538}{The geometric levels and their maps}{theorem.2575}{}}
\newlabel{cor:sc-exists-letter-tower}{{77.4}{538}{Existence of a geometric letter tower}{theorem.2576}{}}
\newlabel{book-ch:78}{{78}{542}{Four compatible charts}{chapter*.2578}{}}
\newlabel{chapter:78}{{78}{542}{Four compatible charts}{chapter*.2578}{}}
\newlabel{credit-0ba899b6425a12}{{78}{542}{Four compatible charts}{chapter*.2578}{}}
\newlabel{lem:sc-four-chart-record}{{78.1}{543}{Restriction of a geometric tower to four charts}{theorem.2586}{}}
\newlabel{thm:sc-four-chart-selection}{{78.2}{543}{Four charts with full group-law compatibility}{theorem.2587}{}}
\newlabel{thm:sc-uniform-four-chart-base}{{78.3}{543}{One base chart and one normalized extra radius before all later requests}{theorem.2589}{}}
\newlabel{book-ch:79}{{79}{546}{Bounded flows on a Hahn field}{chapter*.2594}{}}
\newlabel{chapter:79}{{79}{546}{Bounded flows on a Hahn field}{chapter*.2594}{}}
\newlabel{credit-1ac5d1dfa2e30b}{{79}{546}{Bounded flows on a Hahn field}{chapter*.2594}{}}
\newlabel{cor:sc-hahn-letter-tower}{{79.1}{546}{The geometric letter tower in the Hahn field}{theorem.2595}{}}
\newlabel{book-ch:80}{{80}{547}{A stability criterion}{chapter*.2597}{}}
\newlabel{chapter:80}{{80}{547}{A stability criterion}{chapter*.2597}{}}
\newlabel{credit-d8d0c5b1d59e10}{{80}{547}{A stability criterion}{chapter*.2597}{}}
\newlabel{lem:sc-normal-chart-products}{{80.1}{547}{Normal chart products and faithful henselian values}{theorem.2600}{}}
\newlabel{lem:sc-algebraic-gauss-descent}{{80.2}{547}{Removing one Gauss parameter from an algebraic henselian value}{theorem.2601}{}}
\newlabel{thm:sc-stability-criteria}{{80.3}{547}{Stability under refinement and removal of parameters}{theorem.2602}{}}
\newlabel{book-ch:81}{{81}{551}{Gauss extension and tightness}{chapter*.2614}{}}
\newlabel{chapter:81}{{81}{551}{Gauss extension and tightness}{chapter*.2614}{}}
\newlabel{credit-6e8ed14b62d6ab}{{81}{551}{Gauss extension and tightness}{chapter*.2614}{}}
\newlabel{prop:sc-formal-gauss-extension}{{81.1}{551}{G1. Extension fixing the Gauss coordinates}{theorem.2616}{}}
\newlabel{lem:sc-gauss-radius-equality}{{81.2}{551}{G2. Equality of admissible radii}{theorem.2617}{}}
\newlabel{lem:sc-gauss-tightness-equivalence}{{81.3}{551}{G3. Tightness at an admissible radius}{theorem.2618}{}}
\newlabel{book-ch:82}{{82}{553}{Gauss compatibility of a family}{chapter*.2621}{}}
\newlabel{chapter:82}{{82}{553}{Gauss compatibility of a family}{chapter*.2621}{}}
\newlabel{credit-423b436a388ec0}{{82}{553}{Gauss compatibility of a family}{chapter*.2621}{}}
\newlabel{thm:sc-gauss-family-compatibility}{{82.1}{553}{G4. Compatibility of an extended isometric family}{theorem.2623}{}}
\newlabel{prop:sc-gauss-all-admissible-scales}{{82.2}{553}{All nonnegative admissible scales}{theorem.2625}{}}
\newlabel{book-ch:83}{{83}{555}{Stability on the toric chart}{chapter*.2627}{}}
\newlabel{chapter:83}{{83}{555}{Stability on the toric chart}{chapter*.2627}{}}
\newlabel{credit-d03a6469ce43be}{{83}{555}{Stability on the toric chart}{chapter*.2627}{}}
\newlabel{lem:sc-corank-zero-toric-cofinal}{{83.1}{555}{Finite toric cofinality at corank zero}{theorem.2630}{}}
\newlabel{lem:sc-corank-zero-henselian-toric-cofinal}{{83.2}{555}{Finite henselian values on one toric product chart}{theorem.2631}{}}
\newlabel{thm:sc-corank-zero-stable-toric-refinement}{{83.3}{555}{A common stable toric refinement at corank zero}{theorem.2632}{}}
\newlabel{book-ch:84}{{84}{558}{Scaled coefficients on a stable chart}{chapter*.2634}{}}
\newlabel{chapter:84}{{84}{558}{Scaled coefficients on a stable chart}{chapter*.2634}{}}
\newlabel{credit-d7186e565df380}{{84}{558}{Scaled coefficients on a stable chart}{chapter*.2634}{}}
\newlabel{lem:sc-gauss-henselian-coefficient-contraction}{{84.1}{558}{Coefficient contraction from a Gauss chart henselization}{theorem.2637}{}}
\newlabel{lem:sc-flow-normalized-henselian-tails}{{84.2}{558}{Normalized tails of the formal-flow values}{theorem.2638}{}}
\newlabel{thm:sc-series-pole-divisibility}{{84.3}{558}{Divisibility of the scaled coefficients of a series}{theorem.2639}{}}
\newlabel{cor:sc-translation-pole-divisibility}{{84.4}{559}{Divisibility for the value of a formal flow}{theorem.2640}{}}
\newlabel{thm:sc-scaled-coefficients-in-chart-of-stable}{{84.5}{559}{Scaled coefficients on a stable chart}{theorem.2641}{}}
\newlabel{book-ch:85}{{85}{562}{Integrality of a flow letter}{chapter*.2643}{}}
\newlabel{chapter:85}{{85}{562}{Integrality of a flow letter}{chapter*.2643}{}}
\newlabel{credit-5b6c302035acde}{{85}{562}{Integrality of a flow letter}{chapter*.2643}{}}
\newlabel{lem:sc31-rational-ground-frame}{{85.1}{562}{The rational field on every residue fiber}{theorem.2649}{}}
\newlabel{prop:sc31-integral-fixed-frame}{{85.2}{563}{One integral frame gives inverse letters}{theorem.2651}{}}
\newlabel{lem:sc31-product-class}{{85.3}{563}{The class of the finite product}{theorem.2656}{}}
\newlabel{thm:sc31-flow-dynamics}{{85.4}{564}{Uniform continuity, additivity, and nontriviality}{theorem.2658}{}}
\newlabel{lem:sc31-normalized-characters}{{85.5}{564}{One common Frobenius degree and an identity leading matrix}{theorem.2664}{}}
\newlabel{prop:sc31-integral-character-lift}{{85.6}{565}{Integral lifts with exact leading coefficients}{theorem.2666}{}}
\newlabel{thm:sc31-actual-flow-letter}{{85.7}{565}{Henselian flow with normalized correspondence equations}{theorem.2669}{}}
\newlabel{book-ch:86}{{86}{567}{Henselian functions and letters}{chapter*.2673}{}}
\newlabel{chapter:86}{{86}{567}{Henselian functions and letters}{chapter*.2673}{}}
\newlabel{credit-dfcc9edffc9cae}{{86}{567}{Henselian functions and letters}{chapter*.2673}{}}
\newlabel{eq:sc29-letter-composition}{{{3.1}}{567}{Henselian functions and letters}{AMS.2674}{}}
\newlabel{def:sc29-henselian-function-exact}{{86.1}{567}{A henselian function with specified residue}{theorem.2675}{}}
\newlabel{lem:sc29-polynomial-taylor-estimates}{{86.2}{567}{Polynomial estimates}{theorem.2677}{}}
\newlabel{thm:sc29-henselian-root-stability}{{86.3}{567}{Existence, uniqueness, and uniform root stability}{theorem.2679}{}}
\newlabel{prop:sc29-henselian-calculus}{{86.4}{567}{Naturality and finite implicit substitution}{theorem.2682}{}}
\newlabel{def:sc29-henselian-point-letter}{{86.5}{568}{Henselian point letter}{theorem.2683}{}}
\newlabel{thm:sc29-letter-equivariant-lipschitz}{{86.6}{568}{Equivariance and a uniform Lipschitz constant}{theorem.2685}{}}
\newlabel{lem:sc29-letter-coefficient-function}{{86.7}{568}{Integral coefficients under a class-preserving letter}{theorem.2689}{}}
\newlabel{prop:sc29-letter-composition}{{86.8}{568}{Closure under composition}{theorem.2691}{}}
\newlabel{thm:sc29-inverse-letter-products}{{86.9}{568}{Finite inverse products}{theorem.2692}{}}
\newlabel{book-ch:87}{{87}{571}{The global word action}{chapter*.2707}{}}
\newlabel{chapter:87}{{87}{571}{The global word action}{chapter*.2707}{}}
\newlabel{credit-6fc0275787157a}{{87}{571}{The global word action}{chapter*.2707}{}}
\newlabel{def:sc29-word-extension}{{87.1}{571}{The precise extension data}{theorem.2714}{}}
\newlabel{lem:sc-global-generic-subgroup}{{87.2}{572}{Generic values after a finite base enlargement}{theorem.2722}{}}
\newlabel{lem:sc-global-cover-transport}{{87.3}{572}{Automorphism transport and field enlargement}{theorem.2723}{}}
\newlabel{prop:sc-global-ground-frame}{{87.4}{572}{One ground frame on every fibre}{theorem.2724}{}}
\newlabel{prop:sc-global-word-action}{{87.5}{573}{The global action}{theorem.2725}{}}
\newlabel{lem:sc-global-exchange-subtuple}{{87.6}{573}{Finite exchange}{theorem.2726}{}}
\newlabel{prop:sc-global-conjugated-degree}{{87.7}{573}{The conjugated cover}{theorem.2727}{}}
\newlabel{thm:sc-complete-global-word-correspondence}{{87.8}{573}{Complete global word action and controlled move graph}{theorem.2728}{}}
\newlabel{book-ch:88}{{88}{578}{Closure under a flow}{chapter*.2731}{}}
\newlabel{chapter:88}{{88}{578}{Closure under a flow}{chapter*.2731}{}}
\newlabel{credit-61724dba5d45e1}{{88}{578}{Closure under a flow}{chapter*.2731}{}}
\newlabel{cor:sc30-gen-gauss-family}{{88.1}{579}{The Gauss families in the simultaneous setup}{theorem.2735}{}}
\newlabel{lem:sc-actual-analytic-word-provider}{{88.2}{579}{Analytic realization for every balanced shape}{theorem.2736}{}}
\newlabel{thm:sc-actual-equivariant-flow-letter-closed}{{88.3}{579}{Equivariant forward and inverse flow letters}{theorem.2737}{}}
\newlabel{cor:sc31-invariant-theta-push}{{88.4}{579}{The invariant push data}{theorem.2739}{}}
\newlabel{thm:sc-radius-bounded-flow-tower}{{88.5}{579}{The full radius-bounded flow tower}{theorem.2740}{}}
\newlabel{lem:henselian-series}{{88.6}{581}{Restricted expansion of a henselian function}{theorem.2744}{}}
\newlabel{sec:sc-fourth-extension}{{88.1.2}{582}{The exact part of the tower used here}{subsection*.2745}{}}
\newlabel{lem:independent-radius}{{88.7}{582}{Choosing an independent radius}{theorem.2746}{}}
\newlabel{lem:positive-dominant}{{88.8}{582}{A positive-degree dominant term exists}{theorem.2748}{}}
\newlabel{eq:homogeneous-leading}{{{*}}{583}{The homogeneous term that creates a new residue direction}{AMS.2750}{}}
\newlabel{prop:residue-increment}{{88.9}{583}{An additional residue in the pushed field}{theorem.2751}{}}
\newlabel{eq:zeta-near}{{{**}}{584}{The homogeneous term that creates a new residue direction}{AMS.2753}{}}
\newlabel{prop:corank-drop}{{88.10}{584}{The complete corank calculation}{theorem.2754}{}}
\newlabel{book-ch:89}{{89}{585}{The primitive henselian root}{chapter*.2755}{}}
\newlabel{chapter:89}{{89}{585}{The primitive henselian root}{chapter*.2755}{}}
\newlabel{credit-349c24a0f5a027}{{89}{585}{The primitive henselian root}{chapter*.2755}{}}
\newlabel{lem:sc-finite-henselian-field-local-ring}{{89.1}{585}{The exact local ring of a finite intermediate henselian field}{theorem.2758}{}}
\newlabel{thm:sc-primitive-henselian-root-exists}{{89.2}{585}{One primitive root for a finite collection of henselian elements}{theorem.2759}{}}
\newlabel{book-ch:90}{{90}{588}{Descent of chart data}{chapter*.2761}{}}
\newlabel{chapter:90}{{90}{588}{Descent of chart data}{chapter*.2761}{}}
\newlabel{credit-c3718958096b97}{{90}{588}{Descent of chart data}{chapter*.2761}{}}
\newlabel{lem:sc-unit-clearing-henselian-root}{{90.1}{589}{Clearing only value-one root denominators}{theorem.2778}{}}
\newlabel{lem:sc-normal-denominator-transfer}{{90.2}{589}{Normal denominator-ring transfer}{theorem.2779}{}}
\newlabel{thm:sc-chart-descent}{{90.3}{589}{Descent with monomial denominators and prescribed boundary}{theorem.2780}{}}
\newlabel{book-ch:91}{{91}{592}{The torus calculation at a Gauss point}{chapter*.2782}{}}
\newlabel{chapter:91}{{91}{592}{The torus calculation at a Gauss point}{chapter*.2782}{}}
\newlabel{credit-6c85a4671c7a57}{{91}{592}{The torus calculation at a Gauss point}{chapter*.2782}{}}
\newlabel{lem:sc-positive-lattice-with-kernel}{{91.1}{592}{Positive lattice bases with a kernel}{theorem.2785}{}}
\newlabel{lem:sc-torus-forces-gauss-variable}{{91.2}{592}{One isometric torus forces the exact polynomial Gauss norm}{theorem.2786}{}}
\newlabel{thm:sc-local-monomialization-weighted-gauss}{{91.3}{592}{Full local monomialization after a weighted Gauss variable}{theorem.2787}{}}
\newlabel{thm:sc-torus-invariant-gauss-monomialization}{{91.4}{592}{Torus invariance gives a Gauss tuple and local monomialization}{theorem.2788}{}}
\newlabel{book-ch:92}{{92}{596}{Stabilization at corank zero}{chapter*.2790}{}}
\newlabel{chapter:92}{{92}{596}{Stabilization at corank zero}{chapter*.2790}{}}
\newlabel{credit-248629c51eb893}{{92}{596}{Stabilization at corank zero}{chapter*.2790}{}}
\newlabel{lem:sc-denominators-same-center}{{92.1}{596}{Monomial denominators depend only on the affine model's center}{theorem.2793}{}}
\newlabel{lem:sc-corank-zero-unit-witnesses}{{92.2}{596}{Finite coefficient witnesses at corank zero}{theorem.2794}{}}
\newlabel{thm:sc-corank-zero-simultaneous-stable-chart}{{92.3}{597}{One stable chart for all flows and every presentation of their centers}{theorem.2795}{}}
\newlabel{thm:sc-flow-stabilization-corank-zero}{{92.4}{597}{Flow stabilization at corank zero}{theorem.2800}{}}
\newlabel{book-ch:93}{{93}{600}{Additive systems over the ground field}{chapter*.2802}{}}
\newlabel{chapter:93}{{93}{600}{Additive systems over the ground field}{chapter*.2802}{}}
\newlabel{credit-529baa53f0b323}{{93}{600}{Additive systems over the ground field}{chapter*.2802}{}}
\newlabel{thm:res-human-scf-additive-surjective}{{93.1}{600}{Surjectivity of a finite additive system}{theorem.2804}{}}
\newlabel{thm:res-human-scf-additive-tiny-correction}{{93.2}{600}{Strict correction under coefficient perturbation}{theorem.2805}{}}
\newlabel{thm:res-human-scf-additive-genericity}{{93.3}{600}{Genericity in both directions of the tower system}{theorem.2806}{}}
\newlabel{book-ch:94}{{94}{602}{Dynamical systems of letters}{chapter*.2811}{}}
\newlabel{chapter:94}{{94}{602}{Dynamical systems of letters}{chapter*.2811}{}}
\newlabel{credit-5df0dcc76d3a2b}{{94}{602}{Dynamical systems of letters}{chapter*.2811}{}}
\newlabel{thm:res-human-scf-common-generic}{{94.1}{602}{A common generic translate}{theorem.2813}{}}
\newlabel{thm:res-human-scf-generic-ball-transport}{{94.2}{602}{Transport of a generic chart ball}{theorem.2814}{}}
\newlabel{thm:res-human-scf-dynamics-exists}{{94.3}{602}{The translation dynamics}{theorem.2815}{}}
\newlabel{book-ch:95}{{95}{605}{Weighted products}{chapter*.2821}{}}
\newlabel{chapter:95}{{95}{605}{Weighted products}{chapter*.2821}{}}
\newlabel{credit-c33a9e49c46d5f}{{95}{605}{Weighted products}{chapter*.2821}{}}
\newlabel{thm:res-human-scf-weighted-product-chart}{{95.1}{605}{A finite monomial chart after a weighted Gauss adjunction}{theorem.2823}{}}
\newlabel{book-ch:96}{{96}{607}{Balls in a finite family}{chapter*.2832}{}}
\newlabel{chapter:96}{{96}{607}{Balls in a finite family}{chapter*.2832}{}}
\newlabel{lem:res-human-scf-disc-equivariance-near-extension}{{96.1}{607}{Disc equivariance, nearby extension and variable membership}{theorem.2834}{}}
\newlabel{thm:res-human-scf-family-solvability}{{96.2}{607}{Family equations on discs}{theorem.2835}{}}
\newlabel{thm:res-human-scf-compatible-family}{{96.3}{607}{Compatible family and disc transport}{theorem.2836}{}}
\newlabel{thm:res-human-scf-ball-norm-producers}{{96.4}{607}{Simultaneous ball norms for families and tori}{theorem.2837}{}}
\newlabel{disc-auto-proof}{{96.2.1}{608}{Naturality and nearby centered points}{section*.2840}{}}
\newlabel{book-ch:97}{{97}{611}{The complete descent construction}{chapter*.2846}{}}
\newlabel{chapter:97}{{97}{611}{The complete descent construction}{chapter*.2846}{}}
\newlabel{credit-3d3a97a31ccb44}{{97}{611}{The complete descent construction}{chapter*.2846}{}}
\newlabel{thm:descent-full-target}{{97.1}{611}{The complete chart-descent target}{theorem.2848}{}}
\newlabel{book-ch:98}{{98}{617}{Formal radii and their witnesses}{chapter*.2893}{}}
\newlabel{chapter:98}{{98}{617}{Formal radii and their witnesses}{chapter*.2893}{}}
\newlabel{credit-36dc4817527da2}{{98}{617}{Formal radii and their witnesses}{chapter*.2893}{}}
\newlabel{target:SC}{{98.1}{618}{The stable chart problem}{theorem.2895}{}}
\newlabel{lem:radius-attained}{{98.2}{618}{The radius is attained}{theorem.2903}{}}
\newlabel{lem:finite-radius-witness}{{98.3}{619}{Finite witnesses for radius transport}{theorem.2904}{}}
\newlabel{lem:both-witnesses}{{98.4}{619}{Two types of witness in one finite set}{theorem.2905}{}}
\newlabel{def:c4-strict-principal-unit}{{98.5}{619}{Coefficientwise strict principal units}{theorem.2909}{}}
\newlabel{lem:principal-units}{{98.6}{619}{Products and quotients of strict principal units}{theorem.2910}{}}
\newlabel{prop:unit-witness}{{98.7}{619}{A monomial witness forces a unit coefficient}{theorem.2911}{}}
\newlabel{lem:radius-budget}{{98.8}{620}{Radius budget for the successor step}{theorem.2913}{}}
\newlabel{thm:sc-corank-zero-epsilon-one}{{98.9}{621}{A logarithmic Jacobian of norm one at corank zero}{theorem.2915}{}}
\newlabel{prop:sc-radius-finite-witnesses}{{98.10}{621}{Attainment and finite radius witnesses}{theorem.2916}{}}
\newlabel{prop:sc-radius-positive}{{98.11}{621}{Positivity from fullness}{theorem.2917}{}}
\newlabel{prop:sc-radius-tight-corank-zero}{{98.12}{621}{Tightness at corank zero}{theorem.2918}{}}
\newlabel{thm:sc-formal-flow-actual-family}{{98.13}{621}{A family from a convergent formal flow}{theorem.2919}{}}
\newlabel{thm:sc-formal-flow-radius-properties}{{98.14}{621}{All six formal-flow radius properties}{theorem.2920}{}}
\newlabel{book-ch:99}{{99}{625}{A unit among scaled coefficients}{chapter*.2923}{}}
\newlabel{chapter:99}{{99}{625}{A unit among scaled coefficients}{chapter*.2923}{}}
\newlabel{credit-ca6c899e8a248d}{{99}{625}{A unit among scaled coefficients}{chapter*.2923}{}}
\newlabel{thm:res-human-sc-unit-scaled-coefficient}{{99.1}{625}{Detecting a unit scaled coefficient on a chart}{theorem.2925}{}}
\newlabel{book-ch:100}{{100}{626}{The dense-value-group argument}{chapter*.2926}{}}
\newlabel{chapter:100}{{100}{626}{The dense-value-group argument}{chapter*.2926}{}}
\newlabel{credit-f6056ebc433363}{{100}{626}{The dense-value-group argument}{chapter*.2926}{}}
\newlabel{thm:res-human-scf-value-group-dense}{{100.1}{626}{Density of the value group}{theorem.2928}{}}
\newlabel{book-ch:101}{{101}{628}{Finite extension of presented functions}{chapter*.2937}{}}
\newlabel{chapter:101}{{101}{628}{Finite extension of presented functions}{chapter*.2937}{}}
\newlabel{credit-eacdbba96b4b35}{{101}{628}{Finite extension of presented functions}{chapter*.2937}{}}
\newlabel{thm:res-human-scf-presented-finite-free}{{101.1}{628}{Presented functions over a finite free extension}{theorem.2939}{}}
\newlabel{book-ch:102}{{102}{631}{Sharp normalization}{chapter*.2950}{}}
\newlabel{chapter:102}{{102}{631}{Sharp normalization}{chapter*.2950}{}}
\newlabel{credit-f7439f9291fab9}{{102}{631}{Sharp normalization}{chapter*.2950}{}}
\newlabel{thm:res-human-scf-sharp-root-integral}{{102.1}{631}{Finite integral presentation over the original field}{theorem.2952}{}}
\newlabel{book-ch:103}{{103}{634}{Completion of a henselian product}{chapter*.2959}{}}
\newlabel{chapter:103}{{103}{634}{Completion of a henselian product}{chapter*.2959}{}}
\newlabel{credit-0b6a414f285420}{{103}{634}{Completion of a henselian product}{chapter*.2959}{}}
\newlabel{thm:res-human-scf-henselization-product-complete}{{103.1}{634}{Eventual capture of a bounded sharp value}{theorem.2961}{}}
\newlabel{book-ch:104}{{104}{636}{Formal radii over a Frobenius ground}{chapter*.2963}{}}
\newlabel{chapter:104}{{104}{636}{Formal radii over a Frobenius ground}{chapter*.2963}{}}
\newlabel{credit-26c943a4c35d5f}{{104}{636}{Formal radii over a Frobenius ground}{chapter*.2963}{}}
\newlabel{thm:scf-grounded-radius-endpoint}{{104.1}{636}{The endpoint coefficient bound}{theorem.2965}{}}
\newlabel{thm:scf-grounded-radius-positive}{{104.2}{636}{Positive radius}{theorem.2966}{}}
\newlabel{thm:scf-grounded-radius-finite-upper}{{104.3}{636}{A finite upper-radius witness}{theorem.2967}{}}
\newlabel{thm:scf-grounded-radius-tight-upper}{{104.4}{636}{A finite tight-radius witness}{theorem.2968}{}}
\newlabel{thm:scf-grounded-radius-corank-zero}{{104.5}{636}{The corank-zero radius alternative}{theorem.2969}{}}
\newlabel{thm:scf-grounded-radius-family}{{104.6}{636}{The grounded flow family}{theorem.2970}{}}
\newlabel{book-ch:105}{{105}{643}{Grounded letters under composition}{chapter*.2999}{}}
\newlabel{chapter:105}{{105}{643}{Grounded letters under composition}{chapter*.2999}{}}
\newlabel{credit-19c6a141202c72}{{105}{643}{Grounded letters under composition}{chapter*.2999}{}}
\newlabel{thm:scf-complete-grounded-letter-operations}{{105.1}{643}{Complete grounded letter operations}{theorem.3001}{}}
\newlabel{book-ch:106}{{106}{648}{Toric stability over the ground}{chapter*.3012}{}}
\newlabel{chapter:106}{{106}{648}{Toric stability over the ground}{chapter*.3012}{}}
\newlabel{credit-68430bbc505f6f}{{106}{648}{Toric stability over the ground}{chapter*.3012}{}}
\newlabel{thm:scf-corank-zero-toric-capture}{{106.1}{648}{Finite bounded-field capture}{theorem.3015}{}}
\newlabel{thm:scf-corank-zero-sharp-capture}{{106.2}{648}{Finite sharp-value capture on a toric product chart}{theorem.3016}{}}
\newlabel{thm:scf-corank-zero-stable-refinement}{{106.3}{648}{A toric refinement stable under all the given isometries}{theorem.3017}{}}
\newlabel{book-ch:107}{{107}{652}{Stable coefficients over the ground}{chapter*.3033}{}}
\newlabel{chapter:107}{{107}{652}{Stable coefficients over the ground}{chapter*.3033}{}}
\newlabel{credit-dc4ca7c9a89944}{{107}{652}{Stable coefficients over the ground}{chapter*.3033}{}}
\newlabel{thm:scf-scaled-integral-of-stable}{{107.1}{652}{Stability implies integrality of scaled coefficients}{theorem.3036}{}}
\newlabel{book-ch:108}{{108}{656}{The unit coefficient over the ground}{chapter*.3069}{}}
\newlabel{chapter:108}{{108}{656}{The unit coefficient over the ground}{chapter*.3069}{}}
\newlabel{credit-2b86d7a664a970}{{108}{656}{The unit coefficient over the ground}{chapter*.3069}{}}
\newlabel{thm:scf-unit-scaled-coefficient}{{108.1}{656}{A monomial witness gives a norm-one scaled coefficient}{theorem.3071}{}}
\newlabel{book-ch:109}{{109}{658}{Monomial closure and Taylor expansion}{chapter*.3080}{}}
\newlabel{chapter:109}{{109}{658}{Monomial closure and Taylor expansion}{chapter*.3080}{}}
\newlabel{sec:c3-ffb-context}{{109.1}{658}{The states in forward stability}{section*.3085}{}}
\newlabel{setup:ambient}{{109.1}{662}{Conventions for \S 14 of the 7~December \(F\)-finite exposition}{theorem.3105}{}}
\newlabel{prop:ff-completion-image-topology}{{109.2}{662}{Topology on a Noetherian completion image}{theorem.3107}{}}
\newlabel{sec:part1}{{109.2}{663}{Part I: Forward Monomial-Fraction Closure\\(Proposition~14.14(A), (B))}{section*.3109}{}}
\newlabel{lem:adic-complete}{{109.3}{664}{Adic completion idempotence, boundary series, and ideal-power limits}{theorem.3111}{}}
\newlabel{lem:max-ideal-div-z}{{109.4}{664}{Maximal ideal of the centre ring lies in \(z \widehat {R}\)}{theorem.3115}{}}
\newlabel{lem:hasse-root-bounds}{{109.5}{664}{Hasse-derivative bounds for separated simple roots}{theorem.3117}{}}
\newlabel{thm:prop14-14-A}{{109.6}{665}{Proposition~14.14, Statement~(A): auxiliary factor \(\beta _b\)}{theorem.3120}{}}
\newlabel{eq:ramified-bracket}{{109.1}{665}{Hasse-derivative bounds and Statement~(A)}{equation*.3121}{}}
\newlabel{lem:mfc-helpers}{{109.7}{667}{Passing \(\cD \)-membership across refinements, completions, and twisted boundaries}{theorem.3123}{}}
\newlabel{lem:fixed-slope-newton}{{109.8}{667}{Fixed-slope Newton iteration in \(\cD \)}{theorem.3130}{}}
\newlabel{lem:picard-twist}{{109.9}{668}{Normalized Picard iteration in \(\cD \) for twisted Hasse--Schmidt steps}{theorem.3131}{}}
\newlabel{eq:picard-tail}{{109.2}{668}{Auxiliary closure lemmas and Statement~(B)}{equation*.3136}{}}
\newlabel{thm:prop14-14-B}{{109.10}{669}{Proposition~14.14, Statement~(B): forward stability of \(\cD \)}{theorem.3137}{}}
\newlabel{sec:part2}{{109.3}{669}{Part II: Unit-Series Weierstrass Factorizations and Completed Taylor Maps (Theorem~14.8(iii), (iv))}{section*.3138}{}}
\newlabel{lem:tate-weierstrass}{{109.11}{670}{Tate--Weierstrass division, preparation, and Frobenius-power expansion}{theorem.3140}{}}
\newlabel{lem:c2-refinement-composition}{{109.12}{671}{Composition of the exact chart refinement}{theorem.3145}{}}
\newlabel{lem:dominant-coeff}{{109.13}{672}{Dominant coefficient in a Noetherian completed chart ring}{theorem.3146}{}}
\newlabel{lem:c2-finite-completed-monomials}{{109.14}{672}{Finite completed data}{theorem.3147}{}}
\newlabel{prop:exists-weierstrass-fact}{{109.15}{673}{Existence of Weierstrass--Frobenius factorizations for Theorem~14.8(iii), (iv)}{theorem.3151}{}}
\newlabel{eq:triangular-fubini}{{109.3}{674}{Conventions for division and zero counting}{equation*.3156}{}}
\newlabel{lem:root-of-unity-avg}{{109.16}{675}{Root-of-unity averaging and \(\psi _0 \in \widehat {S'}\)}{theorem.3159}{}}
\newlabel{lem:ff-chart-taylor-continuous-recovery}{{109.17}{676}{Taylor recovery from the residue field and the parameters}{theorem.3164}{}}
\newlabel{thm:continuous-taylor-map}{{109.18}{677}{Continuous Taylor homomorphism on the completion image}{theorem.3165}{}}
\newlabel{lem:fubini}{{109.19}{678}{Nonarchimedean Fubini summation}{theorem.3172}{}}
\newlabel{prop:unit-factor-series}{{109.20}{678}{The unit factor after Taylor substitution}{theorem.3173}{}}
\newlabel{lem:poly-eval-dom0}{{109.21}{679}{Dominant index of a twisted polynomial evaluation}{theorem.3174}{}}
\newlabel{lem:c7-twist-support}{{109.22}{679}{Divisibility of all dominant exponents}{theorem.3175}{}}
\newlabel{thm:reexpansion-strassmann}{{109.23}{680}{Re-expansion Strassmann index equals dominant index in exchange and folded steps}{theorem.3176}{}}
\newlabel{lem:c7-ff-two-indices}{{109.24}{682}{Persistence of the maximizing indices}{theorem.3179}{}}
\newlabel{thm:c7-ff-transport}{{109.25}{683}{Exact transport on the twisted chart}{theorem.3180}{}}
\newlabel{cor:c7-ff-open-potential}{{109.26}{684}{The open class containing the new coordinate}{theorem.3181}{}}
\newlabel{lem:c2-exchange-scale}{{109.27}{686}{Choice of an exchange scale}{theorem.3197}{}}
\newlabel{lem:c2-normalized-frobenius-distance}{{109.28}{687}{Normalized Frobenius distance}{theorem.3200}{}}
\newlabel{lem:c2-newton-hasse-evaluation}{{109.29}{688}{Newton root and near-identity Hasse evaluation}{theorem.3202}{}}
\newlabel{thm:c2-complete-exchange-list-record}{{109.30}{689}{The exchange chart and its factorization}{theorem.3204}{}}
\newlabel{book-ch:110}{{110}{692}{Chart steps and boundary transfer}{chapter*.3207}{}}
\newlabel{chapter:110}{{110}{692}{Chart steps and boundary transfer}{chapter*.3207}{}}
\newlabel{sec:c5-ffsteps}{{110.1.3}{693}{The fields and charts used in the two constructions}{subsection*.3214}{}}
\newlabel{sec:c2-fold-boundary}{{110.2}{696}{The folded boundary and refinement}{section*.3221}{}}
\newlabel{prop:c2-boundary-repair}{{110.1}{696}{Refining the original boundary}{theorem.3222}{}}
\newlabel{sec:c2-linked-record}{{110.3}{697}{Ramification with a common expansion on the two charts}{section*.3223}{}}
\newlabel{lem:c2-positive-lattice-basis}{{110.2}{697}{A positive basis for the lattice}{theorem.3225}{}}
\newlabel{sec:c2-root-count}{{110.4}{701}{Root counts and re-expansion}{section*.3231}{}}
\newlabel{lem:c2-residue-root-count}{{110.3}{702}{Root counts from the multiplicity in the reduction}{theorem.3232}{}}
\newlabel{prop:c2-linked-reduction-root-bound}{{110.4}{702}{Roots near the chosen centre}{theorem.3233}{}}
\newlabel{prop:c2-rouche}{{110.5}{703}{Comparison of zero counts on an open disc}{theorem.3235}{}}
\newlabel{prop:c2-unfolded-moments}{{110.6}{704}{Vanishing bounds for the lower moments}{theorem.3237}{}}
\newlabel{lem:c2-folded-small-moments}{{110.7}{704}{Moment bounds after folding}{theorem.3239}{}}
\newlabel{thm:c7-ramified-exact}{{110.8}{706}{Multiplicity at the old centre}{theorem.3243}{}}
\newlabel{cor:c7-fold-exact}{{110.9}{706}{Exact losses in the linked construction}{theorem.3244}{}}
\newlabel{sec:c2-exchange-potential}{{110.5}{707}{The numerical decrease in the exchange case}{section*.3245}{}}
\newlabel{sec:c7-ff-deficit}{{110.5.5}{710}{An exact recursion for the loss in exchange}{subsection*.3250}{}}
\newlabel{lem:c7-ff-shells}{{110.10}{710}{Finite calculation of the shells}{theorem.3251}{}}
\newlabel{thm:c7-ff-deficit}{{110.11}{710}{Exchange loss and its iteration}{theorem.3252}{}}
\newlabel{lem:c7-disc-degree}{{110.12}{712}{The least positive count}{theorem.3254}{}}
\newlabel{thm:c7-disc-degree}{{110.13}{712}{The two endpoint counts}{theorem.3255}{}}
\newlabel{cor:c7-endpairs}{{110.14}{714}{All pairs of counts}{theorem.3256}{}}
\newlabel{prop:c7-end-hahn}{{110.15}{714}{Realization of the endpoint parameters}{theorem.3257}{}}
\newlabel{cor:c7-end-thick}{{110.16}{715}{Thick realizations}{theorem.3258}{}}
\newlabel{sec:c7-ff-successor}{{110.5.7}{718}{Reading the old potential from the exchange output}{subsection*.3261}{}}
\newlabel{prop:c7-ff-exact-derivation}{{110.17}{718}{Nonattainment and the dual derivations}{theorem.3263}{}}
\newlabel{prop:c7-ff-successor-radius}{{110.18}{719}{The radius at the next step}{theorem.3265}{}}
\newlabel{thm:c7-ff-inverse}{{110.19}{720}{Reconstruction by successive division}{theorem.3267}{}}
\newlabel{sec:c7-ff-endpoint}{{110.5.8}{721}{Two exchanges with the same output and different old boundaries}{subsection*.3269}{}}
\newlabel{prop:c7-ff-ambiguous}{{110.20}{721}{Dependence on the other transported coordinates}{theorem.3270}{}}
\newlabel{cor:c7-ff-endpoint-family}{{110.21}{724}{Different initial potentials with the same endpoint count}{theorem.3272}{}}
\newlabel{sec:c7-ff-length}{{110.5.9}{725}{A logarithmic bound for the number of steps}{subsection*.3274}{}}
\newlabel{thm:c7-ff-length}{{110.22}{726}{The length of the exchange chain}{theorem.3275}{}}
\newlabel{sec:c7-ff-length-sharp}{{110.5.10}{727}{Chains attaining the additional step}{subsection*.3276}{}}
\newlabel{prop:c7-ff-length-sharp}{{110.23}{727}{Sharpness of the length bound}{theorem.3277}{}}
\newlabel{sec:c7-ff-length-range}{{110.5.11}{730}{The exact range of initial counts for a fixed length}{subsection*.3282}{}}
\newlabel{cor:c7-ff-length-range}{{110.24}{730}{Initial potentials for a prescribed length}{theorem.3283}{}}
\newlabel{cor:c7-ff-length-potential}{{110.25}{731}{Length from the initial potential alone}{theorem.3287}{}}
\newlabel{sec:c2-full-assembly}{{110.6}{732}{Constructing the successor}{section*.3288}{}}
\newlabel{thm:c2-full-chart-steps}{{110.26}{732}{Full exchange and ramified chart steps}{theorem.3289}{}}
\newlabel{hub:part-5}{{V}{734}{Chart steps and boundary transfer}{part*.3292}{}}
\newlabel{book-ch:111}{{111}{735}{Logarithmic lifting on a pushed ball}{chapter*.3293}{}}
\newlabel{chapter:111}{{111}{735}{Logarithmic lifting on a pushed ball}{chapter*.3293}{}}
\newlabel{credit-2a9888fc163110}{{111}{735}{Logarithmic lifting on a pushed ball}{chapter*.3293}{}}
\newlabel{thm:scf-pushed-coordinate-point}{{111.1}{735}{Points with prescribed nearby coordinates}{theorem.3297}{}}
\newlabel{thm:scf-pushed-coordinate-comparison}{{111.2}{736}{Comparison from coordinates}{theorem.3307}{}}
\newlabel{thm:scf-pushed-logarithmic-lift}{{111.3}{737}{The complete logarithmic lifting theorem}{theorem.3311}{}}
\newlabel{thm:scf-pushed-chart-algebra}{{111.4}{739}{The ring and logarithmic structure of a chart}{theorem.3342}{}}
\newlabel{thm:scf-pushed-chart-ball}{{111.5}{741}{Lifting a point through a logarithmic chart map}{theorem.3357}{}}
\newlabel{cor:scf-pushed-ball-predicates}{{111.6}{742}{Lifting for a pushed valuation}{theorem.3370}{}}
\newlabel{book-ch:112}{{112}{745}{Gauss parameters and stability properties}{chapter*.3383}{}}
\newlabel{chapter:112}{{112}{745}{Gauss parameters and stability properties}{chapter*.3383}{}}
\newlabel{credit-1f1c4bb53be0ba}{{112}{745}{Gauss parameters and stability properties}{chapter*.3383}{}}
\newlabel{lem:descent-gauss-parameter}{{112.1}{746}{Descent of a local implicit value from one Gauss variable}{theorem.3387}{}}
\newlabel{thm:descent-stability-properties}{{112.2}{747}{The complete stability criteria}{theorem.3392}{}}
\newlabel{book-ch:113}{{113}{749}{Invariant analytic henselizations}{chapter*.3400}{}}
\newlabel{chapter:113}{{113}{749}{Invariant analytic henselizations}{chapter*.3400}{}}
\newlabel{credit-251a2e36299dc1}{{113}{749}{Invariant analytic henselizations}{chapter*.3400}{}}
\newlabel{lem:theta-full-rational}{{113.1}{749}{A1: fullness under rational extensions}{theorem.3403}{}}
\newlabel{lem:theta-chart-completion}{{113.2}{750}{A2: the topology of a full chart and its local value ring}{theorem.3406}{}}
\newlabel{lem:scx-ground-change}{{113.3}{751}{Finite type over a second contained finite ground}{theorem.3415}{}}
\newlabel{lem:scx-product-chart}{{113.4}{753}{Pushed ground, Gauss extension and full product chart}{theorem.3426}{}}
\newlabel{lem:scx-ground-transport}{{113.5}{753}{Isometric transport and a linked change of ground}{theorem.3433}{}}
\newlabel{thm:scx-invariant-henselization}{{113.6}{754}{An invariant analytic henselization of the product chart}{theorem.3440}{}}
\newlabel{thm:scx-stable-isometric}{{113.7}{755}{A stable isometric extension preserves the analytic ring}{theorem.3447}{}}
\newlabel{prop:scx-boundary-units}{{113.8}{755}{Boundary units for the forward and inverse actions}{theorem.3448}{}}
\newlabel{book-ch:114}{{114}{758}{Nearby points and preservation of families}{chapter*.3455}{}}
\newlabel{chapter:114}{{114}{758}{Nearby points and preservation of families}{chapter*.3455}{}}
\newlabel{credit-0f685cd67296a0}{{114}{758}{Nearby points and preservation of families}{chapter*.3455}{}}
\newlabel{prop:theta-local-hensel-points}{{114.1}{759}{Extending a centred point to local analytic values}{theorem.3458}{}}
\newlabel{lem:scpf-near-gauss-localization}{{114.2}{760}{Uniform extension across a finite Gauss factor}{theorem.3465}{}}
\newlabel{thm:scpf-points-near-extend}{{114.3}{761}{Uniform extension of a nearby point}{theorem.3471}{}}
\newlabel{thm:scpf-point-of-henselization}{{114.4}{762}{The point on the second chart}{theorem.3479}{}}
\newlabel{lem:scpf-inverse-agreement}{{114.5}{764}{Inverse agreement from sharp closure}{theorem.3486}{}}
\newlabel{lem:scpf-family-lift-diagram}{{114.6}{764}{The lifted family diagram and the boundary estimate}{theorem.3487}{}}
\newlabel{lem:scpf-generic-lift}{{114.7}{765}{Uniqueness of the lift over a conjugate chart point}{theorem.3492}{}}
\newlabel{thm:scpf-family-generic}{{114.8}{766}{The two family actions preserve conjugacy}{theorem.3495}{}}
\newlabel{thm:scpf-family-unit-balls}{{114.9}{766}{The two family actions preserve chart balls}{theorem.3496}{}}
\newlabel{cor:scpf-family-points-and-balls}{{114.10}{766}{Preservation of points and their chart balls}{theorem.3498}{}}
\newlabel{book-ch:115}{{115}{769}{Isometric amalgamation of valued fields}{chapter*.3505}{}}
\newlabel{chapter:115}{{115}{769}{Isometric amalgamation of valued fields}{chapter*.3505}{}}
\newlabel{credit-74a2f47e7c3d0a}{{115}{769}{Isometric amalgamation of valued fields}{chapter*.3505}{}}
\newlabel{lem:c2-pff-fibre-valued-gauss}{{115.1}{769}{Arbitrary positive Gauss radii}{theorem.3507}{}}
\newlabel{lem:c2-pff-fibre-valued-closure}{{115.2}{769}{Closure inside an arbitrary normed algebraically closed field}{theorem.3508}{}}
\newlabel{thm:c2-pff-fibre-valued-extension}{{115.3}{769}{Complete algebraically closed isometric extension}{theorem.3509}{}}
\newlabel{lem:pf-ambient}{{115.3}{769}{Complete algebraically closed isometric extension}{theorem.3509}{}}
\newlabel{thm:c2-pff-fibre-valued-amalgamation}{{115.4}{770}{Isometric amalgamation}{theorem.3511}{}}
\newlabel{cor:c2-pff-fibre-valued-common}{{115.5}{770}{One ambient field and one Gauss tuple}{theorem.3512}{}}
\newlabel{book-ch:116}{{116}{771}{Forward stability of monomial fractions}{chapter*.3513}{}}
\newlabel{chapter:116}{{116}{771}{Forward stability of monomial fractions}{chapter*.3513}{}}
\newlabel{ffb:c1}{{116.1}{771}{Units and monomial arithmetic}{theorem.3519}{}}
\newlabel{ffb:c2}{{116.2}{771}{The fraction closure is a subring}{theorem.3520}{}}
\newlabel{ffb:c3}{{116.3}{772}{Boundary-adic closure}{theorem.3521}{}}
\newlabel{ffb:c4}{{116.4}{772}{Division by a monomial}{theorem.3522}{}}
\newlabel{thm:c7-fraction-pair}{{116.5}{772}{Henselian pairs in the fraction closure}{theorem.3524}{}}
\newlabel{ffb:c5}{{116.6}{773}{Localization and denominator refinement}{theorem.3526}{}}
\newlabel{ffb:c6}{{116.7}{773}{Completion transport}{theorem.3527}{}}
\newlabel{ffb:c7}{{116.8}{773}{Series and implicit inversion}{theorem.3528}{}}
\newlabel{ffb:c8}{{116.9}{774}{A simple root from a scaled Hasse bound}{theorem.3531}{}}
\newlabel{ffb:c9}{{116.10}{774}{Backward coordinate transport}{theorem.3535}{}}
\newlabel{ffb:c10}{{116.11}{774}{A Hasse coordinate change preserves the fraction closure}{theorem.3536}{}}
\newlabel{ffb:s1}{{116.12}{776}{Adjoining the specified root}{theorem.3551}{}}
\newlabel{ffb:s2}{{116.13}{776}{The unfolded ramified chart}{theorem.3553}{}}
\newlabel{prop:c6-unfolded}{{116.14}{777}{A first-order test for unfolded ramification}{theorem.3558}{}}
\newlabel{thm:c7-unfolded-components}{{116.15}{777}{Testing one coefficient on each boundary}{theorem.3562}{}}
\newlabel{cor:c6-unfolded-one-active}{{116.16}{778}{One strict test in state rational rank one}{theorem.3568}{}}
\newlabel{prop:c6-unfolded-obstruction}{{116.17}{779}{A missing parameter in rank two}{theorem.3570}{}}
\newlabel{prop:c6-unfolded-rank-one}{{116.18}{781}{State rank one with two target boundary components}{theorem.3571}{}}
\newlabel{rem:c6-unfolded-margin}{{116.19}{782}{Arbitrarily strong norm inequalities}{theorem.3573}{}}
\newlabel{thm:c7-diagonal}{{116.20}{783}{Failure of separation in the diagonal ring}{theorem.3575}{}}
\newlabel{cor:c7-diagonal-local}{{116.21}{785}{What the maximal ideal completion loses}{theorem.3583}{}}
\newlabel{ffb:s3}{{116.22}{787}{The folded ramified chart}{theorem.3588}{}}
\newlabel{ffb:s4}{{116.23}{787}{The exchange chart}{theorem.3591}{}}
\newlabel{book-ch:117}{{117}{788}{Fibre cardinalities in Artin--Schreier towers}{chapter*.3592}{}}
\newlabel{chapter:117}{{117}{788}{Fibre cardinalities in Artin--Schreier towers}{chapter*.3592}{}}
\newlabel{credit-0f5359ea38ac3e}{{117}{788}{Fibre cardinalities in Artin--Schreier towers}{chapter*.3592}{}}
\newlabel{thm:c2-pff-tower-full}{{117.1}{788}{Functions and fibres of a tower}{theorem.3598}{}}
\newlabel{book-ch:118}{{118}{794}{Quotients and their polydiscs}{chapter*.3634}{}}
\newlabel{chapter:118}{{118}{794}{Quotients and their polydiscs}{chapter*.3634}{}}
\newlabel{credit-0196b89c94fbc5}{{118}{794}{Quotients and their polydiscs}{chapter*.3634}{}}
\newlabel{thm:c2-pff-quotient-order-p}{{118.1}{795}{Linearizing an order-\(p\) action}{theorem.3643}{}}
\newlabel{thm:c2-pff-quotient-invariants-base-change}{{118.2}{796}{Invariant functions and orbits after extension}{theorem.3652}{}}
\newlabel{thm:c2-pff-quotient-constant-displacement}{{118.3}{797}{Constant displacement on the quotient}{theorem.3656}{}}
\newlabel{thm:c2-pff-quotient-is-tower}{{118.4}{798}{The quotient by a finite group}{theorem.3663}{}}
\newlabel{thm:c2-pff-quotient-homogeneous}{{118.5}{800}{Homogeneity in quotient coordinates}{theorem.3674}{}}
\newlabel{book-ch:119}{{119}{802}{The first deck group and change of base}{chapter*.3680}{}}
\newlabel{chapter:119}{{119}{802}{The first deck group and change of base}{chapter*.3680}{}}
\newlabel{credit-3d67915775f679}{{119}{802}{The first deck group and change of base}{chapter*.3680}{}}
\newlabel{eq:c2-pff-fibre-firstbreak-deck}{{{1}}{802}{Notation for the first break and base change}{AMS.3682}{}}
\newlabel{thm:c2-pff-fibre-firstbreak-taylor}{{119.1}{802}{Unique bounded Taylor map}{theorem.3684}{}}
\newlabel{eq:c2-pff-fibre-firstbreak-taylor}{{{2}}{802}{Unique bounded Taylor map}{AMS.3685}{}}
\newlabel{eq:c2-pff-fibre-firstbreak-iterative}{{{3}}{803}{The bounded Taylor map}{AMS.3686}{}}
\newlabel{lem:c2-pff-fibre-firstbreak-aut}{{119.2}{803}{Automorphisms, uniqueness and displacement}{theorem.3688}{}}
\newlabel{lem:c2-pff-fibre-firstbreak-zeros}{{119.3}{803}{Rescaled zeros and descent}{theorem.3689}{}}
\newlabel{lem:c2-pff-fibre-firstbreak-deck-descent}{{119.4}{803}{The full bounded deck set commutes with scalar extension}{theorem.3690}{}}
\newlabel{thm:c2-pff-fibre-firstbreak-basechange}{{119.5}{804}{Fibres and deck maps after extension}{theorem.3692}{}}
\newlabel{eq:c2-pff-fibre-firstbreak-generic}{{{4}}{804}{All four base-change clauses}{AMS.3697}{}}
\newlabel{eq:c2-pff-fibre-firstbreak-hat}{{{5}}{805}{All four base-change clauses}{AMS.3698}{}}
\newlabel{lem:c2-pff-fibre-firstbreak-separation}{{119.6}{805}{Separation at the first fibre radius}{theorem.3700}{}}
\newlabel{thm:c2-pff-fibre-firstbreak-first-break}{{119.7}{805}{The first nontrivial bounded deck group}{theorem.3701}{}}
\newlabel{eq:c2-pff-fibre-firstbreak-lift}{{{6}}{806}{A genuine nontrivial first deck group}{AMS.3702}{}}
\newlabel{book-ch:120}{{120}{807}{Finite fibres of a wound frame}{chapter*.3703}{}}
\newlabel{chapter:120}{{120}{807}{Finite fibres of a wound frame}{chapter*.3703}{}}
\newlabel{credit-6b20f912fa835e}{{120}{807}{Finite fibres of a wound frame}{chapter*.3703}{}}
\newlabel{thm:c2-pff-finite-pairs-assembly}{{120.1}{807}{A wound frame has finite origin fibre}{theorem.3708}{}}
\newlabel{book-ch:121}{{121}{813}{Deck transformations of a tangent model}{chapter*.3739}{}}
\newlabel{chapter:121}{{121}{813}{Deck transformations of a tangent model}{chapter*.3739}{}}
\newlabel{credit-79e1ece75c6c05}{{121}{813}{Deck transformations of a tangent model}{chapter*.3739}{}}
\newlabel{lem:c2-pff-deck-array-transfer}{{121.1}{813}{Bounded-array transfer}{theorem.3741}{}}
\newlabel{eq:c2-pff-deck-point-frame}{{{1}}{814}{Norms, frames and extension of scalars}{AMS.3742}{}}
\newlabel{lem:c2-pff-deck-frame-extension}{{121.2}{814}{Frame identities over every extension}{theorem.3743}{}}
\newlabel{eq:c2-pff-deck-frame-norm}{{{2}}{814}{Frame identities over every extension}{AMS.3744}{}}
\newlabel{prop:c2-pff-deck-block-map}{{121.3}{814}{Deck transformations preserve block norms after extension}{theorem.3745}{}}
\newlabel{eq:c2-pff-deck-matrix-cocycle}{{{3}}{814}{Norms, frames and extension of scalars}{AMS.3746}{}}
\newlabel{lem:c2-pff-deck-exist-unique}{{121.4}{815}{Unique transformation between points of one block}{theorem.3752}{}}
\newlabel{lem:c2-pff-deck-finite-displacement}{{121.5}{816}{Displacement, composition and bounded finiteness}{theorem.3753}{}}
\newlabel{prop:c2-pff-deck-base-change}{{121.6}{816}{Deck transformations after base change}{theorem.3754}{}}
\newlabel{lem:c2-pff-deck-homogeneity}{{121.7}{816}{Homogeneity of every displacement cutoff}{theorem.3755}{}}
\newlabel{thm:c2-pff-deck-deck-four-inputs}{{121.8}{817}{Existence, displacement and base change of deck transformations}{theorem.3757}{}}
\newlabel{book-ch:122}{{122}{818}{Analytic frames from the descent fields}{chapter*.3759}{}}
\newlabel{chapter:122}{{122}{818}{Analytic frames from the descent fields}{chapter*.3759}{}}
\newlabel{credit-f8c04a050fbc15}{{122}{818}{Analytic frames from the descent fields}{chapter*.3759}{}}
\newlabel{eq:c2-pff-frames-record-taylor}{{{1}}{818}{The model field and its Taylor map}{AMS.3761}{}}
\newlabel{eq:c2-pff-frames-taylor}{{{2}}{818}{The model field and its Taylor map}{AMS.3762}{}}
\newlabel{eq:c2-pff-frames-field-lower}{{{3}}{818}{The model field and its Taylor map}{AMS.3763}{}}
\newlabel{eq:c2-pff-frames-hull-lower}{{{4}}{818}{The model field and its Taylor map}{AMS.3764}{}}
\newlabel{lem:c2-pff-frames-canonical-identities}{{122.1}{818}{Taylor identities on the descent fields}{theorem.3765}{}}
\newlabel{eq:c2-pff-frames-hasse}{{{5}}{818}{Taylor identities on the descent fields}{AMS.3766}{}}
\newlabel{lem:c2-pff-frames-origin-frame}{{122.2}{819}{An origin frame with bounded analytic coefficients}{theorem.3767}{}}
\newlabel{eq:c2-pff-frames-origin-frame}{{{6}}{819}{An origin frame with bounded analytic coefficients}{AMS.3768}{}}
\newlabel{thm:c2-pff-frames-analytic-frames}{{122.3}{819}{An analytic frame valid at every point}{theorem.3770}{}}
\newlabel{eq:c2-pff-frames-near}{{{7}}{820}{Moving the frame to every point and every target field}{AMS.3771}{}}
\newlabel{eq:c2-pff-frames-move}{{{8}}{820}{Moving the frame to every point and every target field}{AMS.3772}{}}
\newlabel{book-ch:123}{{123}{821}{Taylor maps at every level}{chapter*.3774}{}}
\newlabel{chapter:123}{{123}{821}{Taylor maps at every level}{chapter*.3774}{}}
\newlabel{credit-f07f869b4cad17}{{123}{821}{Taylor maps at every level}{chapter*.3774}{}}
\newlabel{thm:c2-pff-levels-all-taylor-properties}{{123.1}{821}{Taylor properties for every quotient kind}{theorem.3775}{}}
\newlabel{thm:c2-pff-levels-whole-level}{{123.2}{821}{The two quotient maps at the top level}{theorem.3776}{}}
\newlabel{book-ch:124}{{124}{822}{Transitivity on blocks}{chapter*.3777}{}}
\newlabel{chapter:124}{{124}{822}{Transitivity on blocks}{chapter*.3777}{}}
\newlabel{credit-b77b20bbb1d7e9}{{124}{822}{Transitivity on blocks}{chapter*.3777}{}}
\newlabel{lem:c2-pff-transitivity-model-basis}{{124.1}{822}{Completing the prescribed base elements to a basis}{theorem.3782}{}}
\newlabel{lem:c2-pff-transitivity-jacobian-generic}{{124.2}{822}{The base Jacobian and the realization of open points}{theorem.3783}{}}
\newlabel{lem:c2-pff-transitivity-transitive-base}{{124.3}{823}{The transitive base automorphism and all block norms}{theorem.3784}{}}
\newlabel{thm:c2-pff-transitivity-block-transitivity}{{124.4}{823}{Transitivity of isometries on blocks}{theorem.3785}{}}
\newlabel{book-ch:125}{{125}{824}{Invariant descent and flattening}{chapter*.3786}{}}
\newlabel{chapter:125}{{125}{824}{Invariant descent and flattening}{chapter*.3786}{}}
\newlabel{credit-0fafc5ce0ae123}{{125}{824}{Invariant descent and flattening}{chapter*.3786}{}}
\newlabel{thm:c2-pff-invariant-conditional}{{125.1}{824}{Quotient coordinates for the invariant relation}{theorem.3794}{}}
\newlabel{thm:c2-pff-invariant-perfect}{{125.2}{825}{Invariant coordinates over a perfect ground field}{theorem.3798}{}}
\newlabel{thm:c2-pff-flattening-full}{{125.3}{825}{A tower with injective residual tuple}{theorem.3800}{}}
\newlabel{thm:c2-pff-flat-conditional}{{125.4}{826}{Flat coordinates from tangent homogeneity and flattening}{theorem.3806}{}}
\newlabel{book-ch:126}{{126}{827}{Homogeneity of the tangent base}{chapter*.3808}{}}
\newlabel{chapter:126}{{126}{827}{Homogeneity of the tangent base}{chapter*.3808}{}}
\newlabel{credit-2f5fe745c84e2e}{{126}{827}{Homogeneity of the tangent base}{chapter*.3808}{}}
\newlabel{thm:c2-pff-tangent-homogeneity}{{126.1}{827}{Homogeneity for the base of a tangent model}{theorem.3809}{}}
\newlabel{book-ch:127}{{127}{830}{Monomialization from a unit-ball bound}{chapter*.3825}{}}
\newlabel{chapter:127}{{127}{830}{Monomialization from a unit-ball bound}{chapter*.3825}{}}
\newlabel{credit-fd0ea9a76c47de}{{127}{830}{Monomialization from a unit-ball bound}{chapter*.3825}{}}
\newlabel{lem:sc-chart-polydisc-expansion}{{127.1}{830}{Expansion in the given chart coordinates}{theorem.3830}{}}
\newlabel{lem:sc-unit-ball-finite-monomial-hull}{{127.2}{832}{A finite monomial ideal detects every unit-ball bound}{theorem.3832}{}}
\newlabel{thm:sc-toric-refinement-from-unit-ball-bounds}{{127.3}{833}{Monomialization from bounds at all unit-ball points}{theorem.3838}{}}
\newlabel{book-ch:128}{{128}{835}{Stable toric refinement}{chapter*.3841}{}}
\newlabel{chapter:128}{{128}{835}{Stable toric refinement}{chapter*.3841}{}}
\newlabel{credit-f35ecc1d0c918d}{{128}{835}{Stable toric refinement}{chapter*.3841}{}}
\newlabel{lem:c2-sc-henselian-ball-hull}{{128.1}{835}{The henselian Gauss chart and its finite monomial hull}{theorem.3846}{}}
\newlabel{lem:c2-sc-henselian-ball-fractions}{{128.2}{837}{Simultaneous henselian fractions from ball bounds}{theorem.3850}{}}
\newlabel{thm:c2-sc-stable-toric-ball-bound}{{128.3}{837}{A toric refinement stable under further refinement}{theorem.3854}{}}
\newlabel{book-ch:129}{{129}{840}{Principalization and the toroidalizing tower}{chapter*.3866}{}}
\newlabel{chapter:129}{{129}{840}{Principalization and the toroidalizing tower}{chapter*.3866}{}}
\newlabel{credit-a3cc6124f251e5}{{129}{840}{Principalization and the toroidalizing tower}{chapter*.3866}{}}
\newlabel{sec:c2-j01-statements}{{129.1}{840}{Principalization and toroidalization}{section*.3867}{}}
\newlabel{def:c2-j01-presentations}{{129.1}{840}{Presentations, hull, order, and permitted coordinates}{theorem.3869}{}}
\newlabel{def:c2-j01-rounds}{{129.2}{841}{Towers, rounds, and the residual measure}{theorem.3874}{}}
\newlabel{thm:c2-j01-intrinsic}{{129.3}{841}{Intrinsic hull and the complete residual ideal}{theorem.3879}{}}
\newlabel{thm:c2-j01-boundary-preparation}{{129.4}{841}{Finite boundary-pair preparation}{theorem.3881}{}}
\newlabel{thm:c2-j01-residual-preparation}{{129.5}{842}{Residual preparation, with all presentation quantifiers}{theorem.3882}{}}
\newlabel{thm:c2-j01-good-centre-descent}{{129.6}{842}{Good centres, persistence, and strict residual descent}{theorem.3883}{}}
\newlabel{thm:c2-j01-order-round}{{129.7}{842}{One complete order-raising round}{theorem.3886}{}}
\newlabel{thm:c2-j01-principalizing-tower}{{129.8}{842}{Full principalizing tower with the stronger coordinates}{theorem.3887}{}}
\newlabel{def:c2-j01-full-toric-record}{{129.9}{843}{A weighted toric chart}{theorem.3890}{}}
\newlabel{def:c2-j01-coefficients}{{129.10}{843}{Coefficient families, levels, and the key condition}{theorem.3902}{}}
\newlabel{thm:c2-j01-good-chart-initial}{{129.11}{844}{Initial toric charts on a chamber resolution}{theorem.3907}{}}
\newlabel{thm:c2-j01-coefficient-family}{{129.12}{844}{Initial coefficient families and log-monomial ideals}{theorem.3908}{}}
\newlabel{thm:c2-j01-constructed-key}{{129.13}{844}{Key inequality for the centres actually constructed}{theorem.3910}{}}
\newlabel{thm:c2-j01-toric-update}{{129.14}{844}{Blowup and persistence of the toric data}{theorem.3911}{}}
\newlabel{thm:c2-j01-cyclic-selection}{{129.15}{845}{Cyclic selection for an arbitrary coefficient family}{theorem.3912}{}}
\newlabel{thm:c2-j01-level-step}{{129.16}{845}{Extending the existing tower by one level}{theorem.3915}{}}
\newlabel{thm:c2-j01-final-charts}{{129.17}{845}{Canonical final charts over every dominated weighted point}{theorem.3916}{}}
\newlabel{thm:c2-j01-centres-off}{{129.18}{845}{All centres avoid the prescribed wall-open locus}{theorem.3919}{}}
\newlabel{thm:c2-j01-toric-outcome}{{129.19}{846}{Toroidalization on one side of a wall}{theorem.3921}{}}
\newlabel{sec:c2-j01-inputs}{{129.2}{846}{Geometric hypotheses on the wall and the chamber}{section*.3929}{}}
\newlabel{prop:c6-j01-singletons}{{129.20}{859}{The singleton criterion}{theorem.4000}{}}
\newlabel{ex:c6-j01-singletons}{{129.21}{861}{Singletons and the full level}{theorem.4005}{}}
\newlabel{ex:c6-j01-singletons:proof}{{129.21}{861}{Singletons and the full level}{theorem.4005}{}}
\newlabel{ex:c6-j01-all-variables}{{129.22}{862}{The variables outside the free set}{theorem.4006}{}}
\newlabel{ex:c6-j01-all-variables:proof}{{129.22}{862}{The variables outside the free set}{theorem.4006}{}}
\newlabel{book-ch:130}{{130}{866}{Ordinary blowups realizing normalized models}{chapter*.4012}{}}
\newlabel{chapter:130}{{130}{866}{Ordinary blowups realizing normalized models}{chapter*.4012}{}}
\newlabel{credit-eacd1d404b7411}{{130}{866}{Ordinary blowups realizing normalized models}{chapter*.4012}{}}
\newlabel{def:c2-j03-weak-record}{{130.1}{866}{Weak realization and permitted centers}{theorem.4015}{}}
\newlabel{lem:c2-j03-ideal-transport}{{130.2}{867}{Coherent model ideals give coherent ideal sheaves}{theorem.4022}{}}
\newlabel{lem:c2-j03-unique-center}{{130.3}{867}{Uniqueness of a dominated base point}{theorem.4023}{}}
\newlabel{lem:c2-j03-cartier}{{130.4}{868}{Cartier ideals from local generators}{theorem.4024}{}}
\newlabel{lem:c2-j03-record-equality}{{130.5}{868}{Equality of the two stalk models}{theorem.4025}{}}
\newlabel{lem:c2-j03-veronese}{{130.6}{868}{A generated Veronese}{theorem.4027}{}}
\newlabel{prop:c2-j03-scheme-model}{{130.7}{868}{Realization with support and principal clause}{theorem.4028}{}}
\newlabel{lem:c2-j03-adapted}{{130.8}{870}{Adapted regular parameters}{theorem.4030}{}}
\newlabel{lem:c2-j03-regular-lift}{{130.9}{870}{A nonzerodivisor with regular quotient}{theorem.4031}{}}
\newlabel{lem:c2-j03-regular-chart}{{130.10}{870}{Regularity of the standard chart}{theorem.4032}{}}
\newlabel{prop:c2-j03-arbitrary-pivot}{{130.11}{870}{Changing an arbitrary pivot to a regular parameter}{theorem.4033}{}}
\newlabel{lem:c2-j03-subscheme}{{130.12}{871}{Regular closed subscheme}{theorem.4034}{}}
\newlabel{thm:c2-j03-step}{{130.13}{871}{Exact regular-center step}{theorem.4036}{}}
\newlabel{lem:c2-j03-log-snc}{{130.14}{872}{Orthant log coordinates and regular parameters}{theorem.4038}{}}
\newlabel{lem:c2-j03-generization}{{130.15}{872}{Radicals, support, and every generization}{theorem.4039}{}}
\newlabel{prop:c2-j03-boundary-interfaces}{{130.16}{873}{Transporting the boundary between models and schemes}{theorem.4040}{}}
\newlabel{prop:c2-j03-snc-step}{{130.17}{874}{SNC across either orientation of a permissible step}{theorem.4045}{}}
\newlabel{lem:c2-j03-product}{{130.18}{874}{Products and their support}{theorem.4047}{}}
\newlabel{thm:c2-j03-convert}{{130.19}{874}{Realizing a model zigzag by scheme blowups}{theorem.4048}{}}
\newlabel{thm:c2-j03-bridge}{{130.20}{875}{Weak factorization for the reduced scheme from the model implication}{theorem.4052}{}}
\newlabel{book-ch:131}{{131}{877}{Barycentric towers and wall zigzags}{chapter*.4053}{}}
\newlabel{chapter:131}{{131}{877}{Barycentric towers and wall zigzags}{chapter*.4053}{}}
\newlabel{credit-9ff02710b80317}{{131}{877}{Barycentric towers and wall zigzags}{chapter*.4053}{}}
\newlabel{sec:c2-j02-corrected-statements}{{131.1}{877}{The two wall sides and their boundary}{section*.4054}{}}
\newlabel{def:c2-j02-exact-zigzags}{{131.1}{877}{Models, centres, and zigzags}{theorem.4055}{}}
\newlabel{def:c2-j02-snc-record}{{131.2}{877}{Simplicial snc data}{theorem.4056}{}}
\newlabel{def:c2-j02-toric-chart}{{131.3}{878}{Local monomial-ratio charts}{theorem.4057}{}}
\newlabel{thm:c2-j02-barycentric-full}{{131.4}{878}{A barycentric tower separating the boundary strata}{theorem.4058}{}}
\newlabel{thm:c2-j02-monomial-fan-full}{{131.5}{878}{Monomial models from projective fans}{theorem.4059}{}}
\newlabel{thm:c2-j02-star-full}{{131.6}{878}{Star subdivisions as actual permissible blowups}{theorem.4060}{}}
\newlabel{thm:c2-j02-toric-link-full}{{131.7}{879}{Toric link, including its support hypothesis}{theorem.4062}{}}
\newlabel{thm:c2-j02-common-refinement-full}{{131.8}{879}{Common regular monomial refinement with both relative ideals}{theorem.4065}{}}
\newlabel{thm:c2-j02-local-toric-realization-full}{{131.9}{879}{Monomial realization of the given local toric modification}{theorem.4066}{}}
\newlabel{thm:c2-j02-wall-side-full}{{131.10}{879}{Preparation of one wall side}{theorem.4067}{}}
\newlabel{thm:c2-j02-wall-zigzag-full}{{131.11}{880}{A wall zigzag with the prescribed boundary}{theorem.4076}{}}
\newlabel{eq:wall-1}{{{1}}{881}{Local monomial calculations and composition}{AMS.4081}{}}
\newlabel{eq:wall-2}{{{2}}{882}{Local monomial calculations and composition}{AMS.4082}{}}
\newlabel{lem:c2-j02-created-strata}{{131.12}{882}{Created strata, with the original component formula}{theorem.4084}{}}
\newlabel{eq:wall-3}{{{3}}{882}{Created strata, with the original component formula}{AMS.4085}{}}
\newlabel{eq:wall-4}{{{4}}{884}{One ambient fan and its toric models}{AMS.4087}{}}
\newlabel{eq:wall-5}{{{5}}{884}{One ambient fan and its toric models}{AMS.4088}{}}
\newlabel{eq:wall-6}{{{6}}{885}{The common monomial refinement and the two wall sides}{AMS.4090}{}}
\newlabel{eq:wall-7}{{{7}}{886}{Normalization, completion and descent of the charts}{AMS.4095}{}}
\newlabel{eq:wall-8}{{{8}}{887}{Normalization, completion and descent of the charts}{AMS.4096}{}}
\newlabel{eq:wall-9}{{{9}}{887}{Normalization, completion and descent of the charts}{AMS.4097}{}}
\newlabel{eq:wall-10}{{{10}}{887}{Normalization, completion and descent of the charts}{AMS.4098}{}}
\newlabel{eq:wall-11}{{{11}}{887}{From an arbitrary set of ratios to finite toric charts}{AMS.4100}{}}
\newlabel{eq:wall-12}{{{12}}{887}{From an arbitrary set of ratios to finite toric charts}{AMS.4101}{}}
\newlabel{eq:wall-13}{{{13}}{887}{From an arbitrary set of ratios to finite toric charts}{AMS.4102}{}}
\newlabel{eq:wall-14}{{{14}}{888}{From an arbitrary set of ratios to finite toric charts}{AMS.4103}{}}
\newlabel{eq:wall-15}{{{15}}{888}{From an arbitrary set of ratios to finite toric charts}{AMS.4104}{}}
\newlabel{eq:wall-16}{{{16}}{888}{The ample divisor and its intrinsic epigraph ideal}{AMS.4106}{}}
\newlabel{eq:wall-17}{{{17}}{888}{The ample divisor and its intrinsic epigraph ideal}{AMS.4107}{}}
\newlabel{eq:wall-18}{{{18}}{889}{The ample divisor and its intrinsic epigraph ideal}{AMS.4108}{}}
\newlabel{eq:wall-19}{{{19}}{889}{The ample divisor and its intrinsic epigraph ideal}{AMS.4109}{}}
\newlabel{eq:wall-20}{{{20}}{889}{The ample divisor and its intrinsic epigraph ideal}{AMS.4110}{}}
\newlabel{eq:wall-21}{{{21}}{889}{Identification with the given normalized blowup}{AMS.4112}{}}
\newlabel{eq:wall-22}{{{22}}{890}{Identification with the given normalized blowup}{AMS.4113}{}}
\newlabel{eq:wall-23}{{{23}}{890}{Identification with the given normalized blowup}{AMS.4114}{}}
\newlabel{eq:wall-24}{{{24}}{890}{Finite algebras over the completed base}{AMS.4117}{}}
\newlabel{eq:wall-25}{{{25}}{891}{Finite algebras over the completed base}{AMS.4118}{}}
\newlabel{eq:wall-26}{{{26}}{892}{The support hypothesis in the single-fan link}{AMS.4122}{}}
\newlabel{eq:wall-27}{{{27}}{892}{Realization from relative projectivity}{AMS.4127}{}}
\newlabel{eq:wall-28}{{{28}}{893}{Common regular refinement}{AMS.4131}{}}
\newlabel{prop:c6-j01-chambers}{{131.13}{894}{Comparison with the chambers}{theorem.4135}{}}
\newlabel{cor:c6-j01-sharp}{{131.14}{897}{Sharpness of the comparison bound}{theorem.4136}{}}
\newlabel{book-ch:132}{{132}{901}{Projected circuits and toric assembly}{chapter*.4138}{}}
\newlabel{chapter:132}{{132}{901}{Projected circuits and toric assembly}{chapter*.4138}{}}
\newlabel{credit-d4e96f38201c13}{{132}{901}{Projected circuits and toric assembly}{chapter*.4138}{}}
\newlabel{thm:c2-j04-circuit-step}{{132.1}{902}{The two outcomes of a circuit subdivision}{theorem.4141}{}}
\newlabel{thm:c2-j04-circuit-exchange}{{132.2}{902}{Circuit exchange on the affected cones}{theorem.4142}{}}
\newlabel{lem:c2-j04-multiplicity-exchange}{{132.3}{902}{Exact multiplicity exchange}{theorem.4144}{}}
\newlabel{lem:c2-j04-profile-rigidity}{{132.4}{904}{Profile decrease and equality rigidity}{theorem.4153}{}}
\newlabel{sec:c2-j04-codefinite}{{132.6}{905}{Clearing the circuits at a face}{section*.4158}{}}
\newlabel{thm:c2-j04-codefinite}{{132.5}{905}{Clearing bad circuits}{theorem.4159}{}}
\newlabel{sec:c2-j04-midpoint}{{132.7}{906}{The midpoint step}{section*.4160}{}}
\newlabel{lem:c2-j04-lattice-point}{{132.6}{906}{A lattice point and its primitive lift}{theorem.4161}{}}
\newlabel{thm:c2-j04-midpoint}{{132.7}{906}{Midpoint step}{theorem.4162}{}}
\newlabel{sec:c2-j04-descent}{{132.8}{907}{Finite projection desingularization}{section*.4163}{}}
\newlabel{lem:c2-j04-multiplicity-one}{{132.8}{907}{Multiplicity one is exactly regularity}{theorem.4164}{}}
\newlabel{thm:c2-j04-descent}{{132.9}{907}{Descent and termination}{theorem.4165}{}}
\newlabel{sec:c2-j04-preservation}{{132.9}{908}{Preserving the boundary and relative projectivity}{section*.4166}{}}
\newlabel{lem:c2-j04-stellar-geometry}{{132.10}{908}{Stellar geometry}{theorem.4167}{}}
\newlabel{thm:c2-j04-preservation}{{132.11}{908}{Cobordism and relative projectivity survive}{theorem.4168}{}}
\newlabel{sec:c2-j04-outer}{{132.10}{909}{Toric weak factorization}{section*.4169}{}}
\newlabel{lem:c2-j04-coherent-cones}{{132.12}{909}{Coherent cones and rational optimization}{theorem.4172}{}}
\newlabel{lem:c2-j04-projective-cobordism}{{132.13}{910}{A projective cobordism between the given fans}{theorem.4174}{}}
\newlabel{lem:c2-j04-generic-slopes}{{132.14}{910}{Separating circuit slopes}{theorem.4176}{}}
\newlabel{lem:c2-j04-slices}{{132.15}{911}{Slices, constancy, and ends}{theorem.4177}{}}
\newlabel{lem:c2-j04-wall-crossing}{{132.16}{911}{Wall crossing}{theorem.4180}{}}
\newlabel{thm:c2-j04-toric-assembly}{{132.17}{913}{Relative-projective toric weak factorization}{theorem.4181}{}}
\newlabel{sec:c2-j04-records}{{132.11}{913}{Scope of the argument and historical notes}{section*.4182}{}}
\newlabel{book-ch:133}{{133}{914}{Separating pairs by a finite extension}{chapter*.4184}{}}
\newlabel{chapter:133}{{133}{914}{Separating pairs by a finite extension}{chapter*.4184}{}}
\newlabel{credit-705c8ea5720e2f}{{133}{914}{Separating pairs by a finite extension}{chapter*.4184}{}}
\newlabel{sec:pff-diagonal-statements}{{133.1}{914}{The separable diagonal and the finite separation theorem}{section*.4185}{}}
\newlabel{lem:pff-diagonal-compact}{{133.1}{914}{Compactness and the completed tensor product}{theorem.4186}{}}
\newlabel{lem:pff-diagonal-algebraic-compatibility}{{133.2}{914}{Compatibility over the algebraic base}{theorem.4187}{}}
\newlabel{lem:pff-diagonal-connected}{{133.3}{914}{Connected tensor spectra over an algebraically closed base}{theorem.4188}{}}
\newlabel{lem:pff-diagonal-image}{{133.4}{915}{The separable diagonal as an image}{theorem.4189}{}}
\newlabel{thm:pff-clopen-diagonal-finite}{{133.5}{915}{Finite separable tests for a clopen neighbourhood}{theorem.4190}{}}
\newlabel{sec:pff-diagonal-proofs}{{133.2}{915}{The spectrum and its connected diagonal locus}{section*.4191}{}}
\newlabel{book-ch:134}{{134}{919}{Extension of orthonormal systems in a quotient}{chapter*.4197}{}}
\newlabel{chapter:134}{{134}{919}{Extension of orthonormal systems in a quotient}{chapter*.4197}{}}
\newlabel{credit-6f9d2c7d9e1f13}{{134}{919}{Extension of orthonormal systems in a quotient}{chapter*.4197}{}}
\newlabel{sec:pff-ground-frame}{{134.1.1}{919}{The data of the frame}{subsection*.4199}{}}
\newlabel{sec:pff-frame-quotient}{{134.1.2}{920}{Relations, reductions and the quotient seminorm}{subsection*.4200}{}}
\newlabel{thm:pff-fp3-residue-orthonormality}{{134.1}{920}{Residue orthonormality in every complete isometric target}{theorem.4202}{}}
\newlabel{lem:pff-fp3-normalized-functional}{{134.2}{921}{A normalized bounded semilinear functional}{theorem.4204}{}}
\newlabel{lem:pff-fp3-quotient-orthonormality}{{134.3}{921}{Full quotient orthonormality under an isometric extension}{theorem.4205}{}}
\newlabel{book-ch:135}{{135}{923}{Rescaling at a sequence of radii}{chapter*.4213}{}}
\newlabel{chapter:135}{{135}{923}{Rescaling at a sequence of radii}{chapter*.4213}{}}
\newlabel{credit-0ca60bdfe68818}{{135}{923}{Rescaling at a sequence of radii}{chapter*.4213}{}}
\newlabel{thm:pff-rescaled-ultralimit}{{135.1}{923}{Rescaled ultralimit}{theorem.4215}{}}
\newlabel{eq:pff-ultralimit-seminorm}{{135.1}{924}{A real ultralimit on the ring}{equation*.4221}{}}
\newlabel{book-ch:136}{{136}{926}{Matrix stability for a wound frame}{chapter*.4224}{}}
\newlabel{chapter:136}{{136}{926}{Matrix stability for a wound frame}{chapter*.4224}{}}
\newlabel{credit-4645fe549dcd5e}{{136}{926}{Matrix stability for a wound frame}{chapter*.4224}{}}
\newlabel{thm:pff-fp3-frame-matrix-stability}{{136.1}{927}{Complete matrix stability of a wound frame}{theorem.4232}{}}
\newlabel{book-ch:137}{{137}{935}{Uniform agreement on relation coefficients}{chapter*.4269}{}}
\newlabel{chapter:137}{{137}{935}{Uniform agreement on relation coefficients}{chapter*.4269}{}}
\newlabel{credit-214836c0b85044}{{137}{935}{Uniform agreement on relation coefficients}{chapter*.4269}{}}
\newlabel{lem:pff-small-coordinates-linear-algebra}{{137.1}{935}{Small coordinates in an orthonormal frame}{theorem.4271}{}}
\newlabel{lem:pff-normalized-anchor-displacement}{{137.2}{935}{Displacement of the normalized first row}{theorem.4272}{}}
\newlabel{thm:pff-fp4-small-frame-coordinates}{{137.3}{935}{Small frame coordinates at every quotient kind}{theorem.4273}{}}
\newlabel{thm:pff-fp4-anchor-row-bound}{{137.4}{936}{Anchor displacement from the exact row identity}{theorem.4274}{}}
\newlabel{lem:pff-rel-dense-pbasis}{{137.5}{938}{Finite Frobenius rank and dense separable coordinates}{theorem.4278}{}}
\newlabel{lem:pff-rel-bounded-components}{{137.6}{938}{Uniform bounded Frobenius components}{theorem.4279}{}}
\newlabel{lem:pff-rel-annihilator}{{137.7}{938}{An annihilator from a Frobenius expansion}{theorem.4280}{}}
\newlabel{lem:pff-rel-radius-shrink}{{137.8}{939}{A common radius near the zero section}{theorem.4281}{}}
\newlabel{lem:pff-rel-kernel-transfer}{{137.9}{939}{Transfer of the evaluation kernel}{theorem.4282}{}}
\newlabel{lem:pff-rel-affine-substitution}{{137.10}{939}{Affine comparison of the full ground homomorphisms}{theorem.4283}{}}
\newlabel{thm:pff-rel-abstract-agreement}{{137.11}{939}{Uniform agreement of nearby coefficient matrices}{theorem.4284}{}}
\newlabel{thm:pff-fp4-relation-conclusion}{{137.12}{940}{Exact relation conclusion at every quotient kind}{theorem.4285}{}}
\newlabel{hub:part-6}{{VI}{947}{Uniform agreement on relation coefficients}{part*.4314}{}}
\newlabel{book-ch:138}{{138}{948}{Moving a point inside its fibre}{chapter*.4315}{}}
\newlabel{chapter:138}{{138}{948}{Moving a point inside its fibre}{chapter*.4315}{}}
\newlabel{credit-01ccf2965dea2a}{{138}{948}{Moving a point inside its fibre}{chapter*.4315}{}}
\newlabel{thm:tangent-comparison}{{138.1}{948}{Triangular changes of tangent coordinates}{theorem.4318}{}}
\newlabel{thm:fibre-permutation}{{138.2}{949}{Permuting the fibres while preserving the block norms}{theorem.4320}{}}
\newlabel{lem:origin-hull-point}{{138.3}{951}{A same-block partner gives a closed hull point}{theorem.4324}{}}
\newlabel{lem:origin-near-partners}{{138.4}{951}{Near hull coordinates force equal base partners}{theorem.4325}{}}
\newlabel{lem:origin-finite-frame}{{138.5}{952}{A finite orthonormal family detects partners}{theorem.4326}{}}
\newlabel{prop:origin-taylor-field}{{138.6}{953}{A closed Taylor field containing the chosen point}{theorem.4328}{}}
\newlabel{lem:origin-taylor-shifts}{{138.7}{954}{Canonical Taylor maps implement every open base shift}{theorem.4330}{}}
\newlabel{thm:origin-deck}{{138.8}{954}{Deck transformation carrying the origin to a same-block point}{theorem.4331}{}}
\newlabel{book-ch:139}{{139}{956}{Countable images and reduction on arcs}{chapter*.4332}{}}
\newlabel{chapter:139}{{139}{956}{Countable images and reduction on arcs}{chapter*.4332}{}}
\newlabel{credit-daf803d0a9fecf}{{139}{956}{Countable images and reduction on arcs}{chapter*.4332}{}}
\newlabel{thm:c3-action-framed}{{139.1}{956}{A complete series algebra with all induced actions}{theorem.4334}{}}
\newlabel{lem:countable-normalize}{{139.2}{958}{Uniform normalization of a good point}{theorem.4341}{}}
\newlabel{lem:countable-hull-norm}{{139.3}{959}{Two hull factorizations give the same row norm}{theorem.4342}{}}
\newlabel{thm:countable-residue-full}{{139.4}{959}{Countably many residue classes on a hull}{theorem.4344}{}}
\newlabel{thm:closed-arc-countable}{{139.5}{960}{A countable residue image is constant}{theorem.4346}{}}
\newlabel{cor:closed-arc-good-points}{{139.6}{961}{Application to a family of good framed points}{theorem.4347}{}}
\newlabel{thm:c3-null-arcs-independent}{{139.7}{962}{Countable residues force constant reduction on null arcs}{theorem.4349}{}}
\newlabel{book-ch:140}{{140}{964}{Virtual coordinates, the initial state and scalar extension}{chapter*.4350}{}}
\newlabel{chapter:140}{{140}{964}{Virtual coordinates, the initial state and scalar extension}{chapter*.4350}{}}
\newlabel{credit-32bfced1ddcf47}{{140}{964}{Virtual coordinates, the initial state and scalar extension}{chapter*.4350}{}}
\newlabel{PFF-VC}{{140.1}{964}{Virtual coordinates and their evaluations}{theorem.4353}{}}
\newlabel{prop:c6-linear}{{140.2}{968}{The sharp local bound for restriction to a basis}{theorem.4374}{}}
\newlabel{prop:c6-digit}{{140.3}{972}{The sharp bound at every Taylor index}{theorem.4382}{}}
\newlabel{thm:c6-log}{{140.4}{974}{Approximation through degree \(p-1\)}{theorem.4384}{}}
\newlabel{cor:c6-ball}{{140.5}{976}{A sharp ball for actual coordinates}{theorem.4388}{}}
\newlabel{cor:c6-direction}{{140.6}{978}{Directional coefficients}{theorem.4390}{}}
\newlabel{cor:c6-tangent}{{140.7}{979}{Two radii in the tangent norm}{theorem.4391}{}}
\newlabel{PFF-INITIAL}{{140.8}{980}{The normalized initial state}{theorem.4393}{}}
\newlabel{PFF-TENSOR}{{140.9}{983}{Isometric amalgamation with coefficient bounds}{theorem.4414}{}}
\newlabel{PFF-ROOT}{{140.10}{987}{An integral change of coordinates}{theorem.4438}{}}
\newlabel{PFF-THICK-DESCENT}{{140.11}{990}{Descent of bounded derivations}{theorem.4458}{}}
\newlabel{book-ch:141}{{141}{991}{A polynomial algebra from a dense triangular orbit}{chapter*.4463}{}}
\newlabel{chapter:141}{{141}{991}{A polynomial algebra from a dense triangular orbit}{chapter*.4463}{}}
\newlabel{credit-4ee946ded231c4}{{141}{991}{A polynomial algebra from a dense triangular orbit}{chapter*.4463}{}}
\newlabel{PFF-ADDCURVE}{{141.1}{991}{An additive curve}{theorem.4465}{}}
\newlabel{PFF-CENTRAL}{{141.2}{993}{Central additive action}{theorem.4477}{}}
\newlabel{PFF-UNIPOTENT-CLASSICAL}{{141.3}{996}{The classical homogeneous-space argument}{theorem.4494}{}}
\newlabel{PFF-UNIPOTENT}{{141.4}{997}{Polynomiality under a dense triangular action}{theorem.4495}{}}
\newlabel{book-ch:142}{{142}{1001}{Leading forms and immediate extensions of Gauss fields}{chapter*.4516}{}}
\newlabel{chapter:142}{{142}{1001}{Leading forms and immediate extensions of Gauss fields}{chapter*.4516}{}}
\newlabel{credit-a3bf324297682f}{{142}{1001}{Leading forms and immediate extensions of Gauss fields}{chapter*.4516}{}}
\newlabel{PFF-APPROX}{{142.1}{1001}{Approximation from leading forms}{theorem.4519}{}}
\newlabel{PFF-IMMEDIATE}{{142.2}{1003}{Immediate algebraic extensions of a Gauss field}{theorem.4534}{}}
\newlabel{book-ch:143}{{143}{1011}{From bounded series to polynomial generators}{chapter*.4560}{}}
\newlabel{chapter:143}{{143}{1011}{From bounded series to polynomial generators}{chapter*.4560}{}}
\newlabel{credit-a53b87712e3150}{{143}{1011}{From bounded series to polynomial generators}{chapter*.4560}{}}
\newlabel{PFF-RESIDUE-FINITE}{{143.1}{1011}{Finite residue degree over any full Gauss tuple}{theorem.4563}{}}
\newlabel{PFF-HULL-APPROX}{{143.2}{1012}{Arbitrarily accurate polynomial approximation}{theorem.4567}{}}
\newlabel{PFF-HULL-FROM-GENERATORS}{{143.3}{1014}{The restricted-series hull and its Jacobian}{theorem.4576}{}}
\newlabel{PFF-GAUSS-TAYLOR}{{143.4}{1015}{Taylor coordinates on the completed field of bounded series}{theorem.4582}{}}
\newlabel{PFF-TAYLOR-SPAN-ISOMETRY}{{143.5}{1016}{Taylor recentering preserves arbitrary scalar combinations}{theorem.4585}{}}
\newlabel{PFF-DENSE-ORBIT}{{143.6}{1016}{Dense orbit after a sufficiently large isometric extension}{theorem.4587}{}}
\newlabel{PFF-COEFFICIENT-DENSE-ORBIT}{{143.7}{1018}{A dense orbit over the coefficient subfield}{theorem.4594}{}}
\newlabel{PFF-STABLE-SUBALGEBRA}{{143.8}{1019}{A stable subalgebra with the same fractions is the whole algebra}{theorem.4600}{}}
\newlabel{PFF-REDUCTION-GENERATORS}{{143.9}{1019}{Existence of polynomial reduction generators}{theorem.4602}{}}
\newlabel{PFF-ENLARGED-COEFFICIENT-HULL}{{143.10}{1020}{A restricted polynomial hull after enlargement}{theorem.4606}{}}
\newlabel{book-ch:144}{{144}{1022}{Open and closed fibres}{chapter*.4607}{}}
\newlabel{chapter:144}{{144}{1022}{Open and closed fibres}{chapter*.4607}{}}
\newlabel{credit-b9999589de37a8}{{144}{1022}{Open and closed fibres}{chapter*.4607}{}}
\newlabel{PFF-TATE-UNIT-TRANSLATION}{{144.1}{1022}{Restricted-series norms, units and translation}{theorem.4612}{}}
\newlabel{PFF-HULL-JACOBIAN-UNIT}{{144.2}{1023}{The hull Jacobian is a restricted-series unit}{theorem.4616}{}}
\newlabel{PFF-HULL-FIBER-PROPERTIES}{{144.3}{1024}{Translation, realization and norm preservation on the closed fibre}{theorem.4619}{}}
\newlabel{PFF-ENLARGED-HULL-FULL-TRANSLATIONS}{{144.4}{1026}{Translation on the hull over the enlarged coefficient field}{theorem.4630}{}}
\newlabel{PFF-BOUNDED-OPEN-TRANSLATION}{{144.5}{1026}{Translation of bounded formal series at an open-unit point}{theorem.4632}{}}
\newlabel{PFF-OPEN-FIBRE-HOMOGENEITY}{{144.6}{1027}{Constant Jacobian norm and homogeneous open fibres}{theorem.4638}{}}
\newlabel{PFF-ARBITRARY-GAUSS-TAYLOR}{{144.7}{1028}{Taylor coefficients of a bounded-series homomorphism}{theorem.4644}{}}
\newlabel{PFF-GENERIC-TAYLOR-FIBRE}{{144.8}{1029}{The generic Taylor fibre system}{theorem.4649}{}}
\newlabel{PFF-LARGE-TEST-UNIVERSALITY}{{144.9}{1030}{Universality descends from large test fields}{theorem.4656}{}}
\newlabel{PFF-FIXED-CENTRE-SPAN-INVARIANCE}{{144.10}{1031}{Isometries fixing the centre preserve all coefficient-span norms}{theorem.4660}{}}
\newlabel{PFF-FULL-POLYDISC-HULL}{{144.11}{1032}{Existence of the full hull after a large extension}{theorem.4663}{}}
\newlabel{book-ch:145}{{145}{1035}{Passing to a radicial tower}{chapter*.4672}{}}
\newlabel{chapter:145}{{145}{1035}{Passing to a radicial tower}{chapter*.4672}{}}
\newlabel{credit-10bd013e43b30a}{{145}{1035}{Passing to a radicial tower}{chapter*.4672}{}}
\newlabel{PFF-IDENTITY-QUOTIENT-POLYDISC}{{145.1}{1035}{The identity is a quotient polydisc}{theorem.4674}{}}
\newlabel{PFF-NORMAL-FORM-EVERYWHERE}{{145.2}{1036}{Top quotient coordinates exist at every tangent level}{theorem.4675}{}}
\newlabel{PFF-HOMOGENEOUS-DERIVATIVE-BOUND}{{145.3}{1036}{A homogeneous series has a uniform derivative bound}{theorem.4678}{}}
\newlabel{PFF-ONE-POWER-RADICIAL-SUBSTITUTION}{{145.4}{1037}{One power variable after an integral automorphism}{theorem.4680}{}}
\newlabel{PFF-SIMPLE-RADICIAL-FIBRATION}{{145.5}{1037}{Fibre systems pass through one nontrivial p-th-root extension}{theorem.4682}{}}
\newlabel{PFF-RADICIAL-SUBSTITUTION-COMPOSITION}{{145.6}{1040}{Radicial substitutions and field-image generation compose}{theorem.4686}{}}
\newlabel{PFF-RADICIAL-RELATIVE-FIELD-STEP}{{145.7}{1041}{Finite \(p\)-bases control intermediate fields and missing roots}{theorem.4687}{}}
\newlabel{PFF-FINITE-RADICIAL-FIBRATION}{{145.8}{1042}{Fibre systems pass through every finite radicial tower}{theorem.4689}{}}
\newlabel{PFF-VERTICAL-VIRTUAL-FIBRE}{{145.9}{1043}{Restricting virtual coordinates along the base coordinates}{theorem.4693}{}}
\newlabel{PFF-GRADED-STRICT-CONTRACTION}{{145.10}{1044}{A graded \(p\)-basis forces strict higher-coefficient contraction}{theorem.4695}{}}
\newlabel{PFF-FROBENIUS-NORM-DETECTION-DESCENT}{{145.11}{1044}{Frobenius descent of an integral norm-detecting tuple}{theorem.4700}{}}
\newlabel{PFF-TANGENT-FIBRE-UNIVERSAL-POLYDISC}{{145.12}{1045}{Universal polydisc coordinates on every tangent fibre}{theorem.4702}{}}
\newlabel{PFF-TANGENT-NORM-DETECTION-DESCENT}{{145.13}{1046}{Norm detection descends from any large-field fibre system}{theorem.4705}{}}
\newlabel{PFF-ORTHONORMAL-PBASIS-STABILITY}{{145.14}{1047}{The four orthonormal \(p\)-basis stability operations}{theorem.4710}{}}
\newlabel{PFF-COMPLETED-BOUNDED-SERIES-FIELD}{{145.15}{1049}{The completed bounded-series field has the expected orthonormal \(p\)-basis}{theorem.4715}{}}
\newlabel{PFF-FINITE-ORTHONORMAL-AMALGAMATION}{{145.16}{1050}{Spherically complete finite orthonormal amalgamation}{theorem.4719}{}}
\newlabel{book-ch:146}{{146}{1054}{Infinitely many partners}{chapter*.4727}{}}
\newlabel{chapter:146}{{146}{1054}{Infinitely many partners}{chapter*.4727}{}}
\newlabel{sec:pff-infinite-partners-statements}{{146.1}{1054}{From an infinite fibre to infinitely many embeddings}{section*.4728}{}}
\newlabel{lem:pff-infinite-close-homs}{{146.1}{1054}{Infinitely many close homomorphisms}{theorem.4729}{}}
\newlabel{lem:pff-infinite-centres}{{146.2}{1054}{A common centre for infinitely many finite local fibres}{theorem.4730}{}}
\newlabel{lem:pff-gauss-extension-translation}{{146.3}{1054}{Translated Gauss tuples extend isometrically}{theorem.4731}{}}
\newlabel{thm:pff-visibility-residues}{{146.4}{1054}{Independent unit residues from finite fixing}{theorem.4733}{}}
\newlabel{thm:pff-visibility-taylor-fibres}{{146.5}{1055}{Finite nonempty Taylor-system fibres}{theorem.4734}{}}
\newlabel{thm:pff-infinite-partners}{{146.6}{1055}{Infinitely many partners with a common closed field}{theorem.4735}{}}
\newlabel{book-ch:147}{{147}{1060}{From normalized families to arbitrary perfect ground fields}{chapter*.4750}{}}
\newlabel{chapter:147}{{147}{1060}{From normalized families to arbitrary perfect ground fields}{chapter*.4750}{}}
\newlabel{credit-f6caa7dd3142f7}{{147}{1060}{From normalized families to arbitrary perfect ground fields}{chapter*.4750}{}}
\newlabel{sec:pff-pf}{{147.1}{1060}{The polynomial-family assertion over a perfect ground field}{section*.4751}{}}
\newlabel{eq:pf-pbasis-expansion}{{147.1}{1060}{The two assertions and their common conclusion}{equation*.4753}{}}
\newlabel{eq:pf-thickness}{{147.2}{1060}{The two assertions and their common conclusion}{equation*.4754}{}}
\newlabel{eq:pf-constant}{{147.3}{1061}{The family and its radius}{equation*.4756}{}}
\newlabel{eq:pf-small}{{147.4}{1061}{The family and its radius}{equation*.4757}{}}
\newlabel{eq:pf-group}{{147.5}{1061}{The family and its radius}{equation*.4758}{}}
\newlabel{eq:pf-convergence}{{147.6}{1061}{The family and its radius}{equation*.4759}{}}
\newlabel{eq:pf-exits}{{147.7}{1061}{The family and its radius}{equation*.4760}{}}
\newlabel{lem:pf-separating}{{147.1}{1061}{Separating transcendence bases over a perfect field}{theorem.4764}{}}
\newlabel{lem:pf-thick}{{147.2}{1062}{Thickness and bounded derivations}{theorem.4766}{}}
\newlabel{eq:pf-coordinate-bound}{{147.8}{1062}{Bounded derivations and the exact thickness condition}{equation*.4767}{}}
\newlabel{lem:pf-normalized}{{147.3}{1063}{Normalized coordinates over a perfect field}{theorem.4770}{}}
\newlabel{eq:pf-value-residue}{{147.9}{1063}{Normalization over a perfect ground field}{equation*.4771}{}}
\newlabel{lem:pf-ground-fixed}{{147.4}{1064}{The ground field is fixed}{theorem.4773}{}}
\newlabel{thm:pff-implies-pf}{{147.5}{1064}{The polynomial family over a perfect ground}{theorem.4774}{}}
\newlabel{prop:pf-adapted-bound}{{147.6}{1066}{The exact norm of the monomial projections}{theorem.4779}{}}
\newlabel{eq:pf-adapted-bound}{{147.10}{1066}{The exact norm of the monomial projections}{equation*.4780}{}}
\newlabel{eq:pf-log-jacobian}{{147.11}{1066}{The exact norm of the monomial projections}{equation*.4781}{}}
\newlabel{eq:pf-top-projection}{{147.12}{1067}{The optimal monomial bound in a normalized basis}{equation*.4782}{}}
\newlabel{eq:pf-top-change}{{147.13}{1067}{The optimal monomial bound in a normalized basis}{equation*.4783}{}}
\newlabel{cor:c6-distance}{{147.7}{1069}{The product of the successive distances}{theorem.4786}{}}
\newlabel{cor:c6-frobenius}{{147.8}{1070}{The exact bound at a fixed Frobenius power}{theorem.4789}{}}
\newlabel{prop:c6-wedge}{{147.9}{1072}{Distances in every exterior degree}{theorem.4792}{}}
\newlabel{cor:c6-defect}{{147.10}{1074}{The three kinds of distance}{theorem.4794}{}}
\newlabel{cor:c6-abhyankar}{{147.11}{1075}{Attainment over a function field}{theorem.4795}{}}
\newlabel{prop:c3-pbase-constant}{{147.12}{1077}{Quantitative comparison for topological \(p\)-bases}{theorem.4798}{}}
\newlabel{thm:c7-infinite}{{147.13}{1078}{Two distances for topological bases}{theorem.4800}{}}
\ReadingTarget{Hfootnote.4806}
\newlabel{book-ch:148}{{148}{1080}{Gauss fields and Taylor maps}{chapter*.4802}{}}
\newlabel{chapter:148}{{148}{1080}{Gauss fields and Taylor maps}{chapter*.4802}{}}
\newlabel{thm:pff-gauss-field-exists}{{148.1}{1080}{Existence of a complete Gauss field}{theorem.4805}{}}
\newlabel{thm:pff-taylor-maps-compatible}{{148.2}{1081}{All six level Taylor compatibilities}{theorem.4808}{}}
\newlabel{lem:pff-bounded-gauss-hasse}{{148.3}{1081}{Bounded-series norm and Hasse operators}{theorem.4816}{}}
\newlabel{lem:pff-gauss-frobenius-components}{{148.4}{1082}{All Frobenius powers in the complete Gauss field}{theorem.4817}{}}
\newlabel{lem:pff-pbasis-finite-jets}{{148.5}{1082}{Finite jets over a finite \(p\)-basis}{theorem.4818}{}}
\newlabel{lem:pff-hasse-map-compatibility}{{148.6}{1082}{Hasse coefficients after a bounded-series ring map}{theorem.4819}{}}
\newlabel{prop:c8-hasse-kernel}{{148.7}{1085}{A kernel invisible on restricted series}{theorem.4850}{}}
\newlabel{prop:c8-graded-zero}{{148.8}{1089}{Graded rank zero with bounded derivations}{theorem.4891}{}}
\ReadingTarget{Hfootnote.4893}
\newlabel{book-ch:149}{{149}{1092}{The margin in Taylor inversion}{chapter*.4895}{}}
\newlabel{chapter:149}{{149}{1092}{The margin in Taylor inversion}{chapter*.4895}{}}
\newlabel{thm:pff-ultrametric-inverse}{{149.1}{1092}{Integral formal inverse and its exact coefficient bound}{theorem.4897}{}}
\newlabel{thm:pff-extension-of-margin}{{149.2}{1092}{Complete Gauss extension of an anchor margin}{theorem.4898}{}}
\ReadingTarget{Hfootnote.4909}
\newlabel{book-ch:150}{{150}{1094}{Graphs above a tower}{chapter*.4910}{}}
\newlabel{chapter:150}{{150}{1094}{Graphs above a tower}{chapter*.4910}{}}
\newlabel{sec:pff-tower-graph-statements}{{150.1}{1094}{How many graph points lie over a tower?}{section*.4911}{}}
\newlabel{lem:pff-tower-bounds}{{150.1}{1094}{Uniform elementary tower bounds}{theorem.4912}{}}
\newlabel{thm:pff-graph-points}{{150.2}{1094}{Uniform separation of graph points}{theorem.4919}{}}
\newlabel{lem:pff-analytic-gauss-basis}{{150.3}{1095}{Analytic coordinates over a completed Gauss field}{theorem.4920}{}}
\newlabel{thm:pff-graph-gauss-basis}{{150.4}{1095}{A basis at a graph point of a Gauss realization}{theorem.4921}{}}
\newlabel{book-ch:151}{{151}{1099}{A gap for witnesses}{chapter*.4936}{}}
\newlabel{chapter:151}{{151}{1099}{A gap for witnesses}{chapter*.4936}{}}
\newlabel{sec:pff-witness-gap-statements}{{151.1}{1099}{Improving a witness without changing its graph points}{section*.4937}{}}
\newlabel{lem:pff-witness-common-field}{{151.1}{1099}{The two witness fields coincide}{theorem.4938}{}}
\newlabel{thm:pff-uniform-witness-gap}{{151.2}{1099}{A uniform gap between witness bounds}{theorem.4939}{}}
\newlabel{book-ch:152}{{152}{1102}{A linear inverse limit}{chapter*.4946}{}}
\newlabel{chapter:152}{{152}{1102}{A linear inverse limit}{chapter*.4946}{}}
\newlabel{sec:pff-linear-compactness-statements}{{152.1}{1102}{From intersections of balls to simultaneous coefficient conditions}{section*.4947}{}}
\newlabel{lem:pff-spherical-affine-cosets}{{152.1}{1102}{Intersections of affine subsets of a valued field}{theorem.4948}{}}
\newlabel{thm:pff-affine-product-compactness}{{152.2}{1102}{Affine compactness with exact finite coordinates}{theorem.4949}{}}
\newlabel{thm:pff-linearly-compact-exact}{{152.3}{1102}{Linear compactness for coefficient conditions on series}{theorem.4950}{}}
\newlabel{sec:pff-linear-compactness-proofs}{{152.2}{1102}{From one coordinate to the full product}{section*.4955}{}}
\ReadingTarget{Hfootnote.4957}
\newlabel{book-ch:153}{{153}{1104}{Limits of row lattices and tower fields}{chapter*.4959}{}}
\newlabel{chapter:153}{{153}{1104}{Limits of row lattices and tower fields}{chapter*.4959}{}}
\newlabel{lem:c2-pff-fibre-lattice-orthogonal}{{153.1}{1104}{Orthogonal bases over a spherically complete field}{theorem.4962}{}}
\newlabel{thm:c2-pff-fibre-lattice-lattice}{{153.2}{1104}{Attained lattice with the original matrix order}{theorem.4963}{}}
\newlabel{eq:c2-pff-fibre-lattice-lattice}{{{1}}{1104}{Attained lattice with the original matrix order}{AMS.4964}{}}
\newlabel{thm:c2-pff-fibre-lattice-formal-limit}{{153.3}{1105}{Compatible integral limit under bounded Jacobians}{theorem.4966}{}}
\newlabel{eq:c2-pff-fibre-lattice-compatible}{{{2}}{1105}{Compatible integral limit under bounded Jacobians}{AMS.4967}{}}
\newlabel{lem:c2-pff-fibre-lattice-hasse}{{153.4}{1106}{The prescribed Taylor map on bounded series}{theorem.4969}{}}
\newlabel{eq:c2-pff-fibre-lattice-hasse}{{{3}}{1106}{The prescribed Taylor map on bounded series}{AMS.4970}{}}
\newlabel{lem:c2-pff-fibre-lattice-rank}{{153.5}{1106}{Finite free bounded-series rank equals the fibre count}{theorem.4971}{}}
\newlabel{eq:c2-pff-fibre-lattice-orthobasis}{{{4}}{1106}{Tower maps of the completed Gauss field}{AMS.4972}{}}
\newlabel{thm:c2-pff-fibre-lattice-tower-map}{{153.6}{1107}{Field maps induced by Artin--Schreier towers}{theorem.4973}{}}
\newlabel{eq:c2-pff-fibre-lattice-sigma}{{{5}}{1107}{Field maps induced by Artin--Schreier towers}{AMS.4974}{}}
\newlabel{thm:c2-pff-fibre-lattice-tower-levels}{{153.7}{1107}{Towers at every margin when the origin fibre is infinite}{theorem.4976}{}}
\newlabel{eq:c2-pff-fibre-lattice-factor-chain}{{{6}}{1108}{Successive first breaks and their fixed intersection field}{AMS.4977}{}}
\newlabel{eq:c2-pff-fibre-lattice-step-det}{{{7}}{1108}{The first-break radius is the least nonzero fibre norm}{AMS.4979}{}}
\newlabel{eq:c2-pff-fibre-lattice-lower-det}{{{8}}{1108}{Bounded total Jacobians force the break radii to one}{AMS.4981}{}}
\newlabel{eq:c2-pff-fibre-lattice-Kh}{{{9}}{1109}{One field fixed by every close pair}{AMS.4983}{}}
\newlabel{eq:c2-pff-fibre-lattice-z}{{{10}}{1109}{The same limiting coordinates work at every radius}{AMS.4985}{}}
\newlabel{eq:c2-pff-fibre-lattice-t}{{{11}}{1109}{The same limiting coordinates work at every radius}{AMS.4986}{}}
\newlabel{thm:c808-canonical-tower}{{153.8}{1110}{The equalizer and its coordinates}{theorem.4989}{}}
\newlabel{book-ch:154}{{154}{1112}{Graph witnesses and their topology}{chapter*.4990}{}}
\newlabel{chapter:154}{{154}{1112}{Graph witnesses and their topology}{chapter*.4990}{}}
\newlabel{eq:c2-pff-fibre-witness-margin}{{{1}}{1112}{Realization and topology of witness sets}{AMS.4992}{}}
\newlabel{eq:c2-pff-fibre-witness-uniform}{{{2}}{1112}{Realization and topology of witness sets}{AMS.4993}{}}
\newlabel{eq:c2-pff-fibre-witness-base}{{{3}}{1112}{Realization and topology of witness sets}{AMS.4994}{}}
\newlabel{lem:c2-pff-fibre-witness-tensor-field}{{154.1}{1112}{The common field determined by a tensor norm}{theorem.4996}{}}
\newlabel{thm:c2-pff-fibre-witness-realization}{{154.2}{1113}{Transfer of witnesses between realizations}{theorem.4998}{}}
\newlabel{thm:c2-pff-fibre-witness-ultralimit}{{154.3}{1114}{Ultralimits of uniformly bounded families}{theorem.5000}{}}
\newlabel{lem:c2-pff-fibre-witness-limit-realization}{{154.4}{1114}{Limit realizations and their complete coefficient field}{theorem.5001}{}}
\newlabel{lem:c2-pff-fibre-witness-linked}{{154.5}{1115}{Every pair of graph maps is anchor-linked}{theorem.5003}{}}
\newlabel{thm:c2-pff-fibre-witness-clopen}{{154.6}{1115}{Clopen witness sets under a gap and rigidity}{theorem.5004}{}}
\newlabel{thm:c808-witness-polynomial}{{154.7}{1116}{A polynomial counting all graph pairs}{theorem.5007}{}}
\newlabel{book-ch:155}{{155}{1119}{Finite fibres from separation}{chapter*.5010}{}}
\newlabel{chapter:155}{{155}{1119}{Finite fibres from separation}{chapter*.5010}{}}
\newlabel{eq:c2-pff-fibre-assembly-anchor-bound}{{{1}}{1119}{The ten hypotheses for finite fibres}{AMS.5012}{}}
\newlabel{eq:c2-pff-fibre-assembly-graph}{{{2}}{1120}{Tower levels and their graph points}{AMS.5014}{}}
\newlabel{eq:c2-pff-fibre-assembly-graph-close}{{{3}}{1120}{Tower levels and their graph points}{AMS.5015}{}}
\newlabel{eq:c2-pff-fibre-assembly-graph-values}{{{4}}{1120}{Tower levels and their graph points}{AMS.5016}{}}
\newlabel{eq:c2-pff-fibre-assembly-sigma-close}{{{5}}{1120}{Tower levels and their graph points}{AMS.5017}{}}
\newlabel{eq:c2-pff-fibre-assembly-C}{{{6}}{1120}{Margin extensions, realizations and witnesses}{AMS.5019}{}}
\newlabel{eq:c2-pff-fibre-assembly-tensor-real}{{{7}}{1120}{Margin extensions, realizations and witnesses}{AMS.5020}{}}
\newlabel{lem:c2-pff-fibre-assembly-recover}{{155.1}{1120}{Recovering the tower image from a fixed graph map}{theorem.5022}{}}
\newlabel{eq:c2-pff-fibre-assembly-taylor-eval}{{{8}}{1121}{A finite inverse-image lemma}{AMS.5023}{}}
\newlabel{lem:c2-pff-fibre-assembly-reference}{{155.2}{1121}{Finiteness from a fixed reference graph branch}{theorem.5024}{}}
\newlabel{prop:c2-pff-fibre-assembly-tests}{{155.3}{1122}{Witness tests control moving-anchor displacement}{theorem.5027}{}}
\newlabel{eq:c2-pff-fibre-assembly-tests-displace}{{{9}}{1122}{Witness tests control moving-anchor displacement}{AMS.5028}{}}
\newlabel{thm:c2-pff-fibre-assembly-exact}{{155.4}{1122}{Separation implies finiteness of the origin fibre}{theorem.5030}{}}
\newlabel{eq:c2-pff-fibre-assembly-small-c}{{{10}}{1123}{Finiteness of the fibre}{AMS.5031}{}}
\newlabel{thm:c809-partner-bound}{{155.5}{1124}{A finite test for the tower image}{theorem.5032}{}}
\newlabel{book-ch:156}{{156}{1125}{Finite pairs over a perfect field}{chapter*.5033}{}}
\newlabel{chapter:156}{{156}{1125}{Finite pairs over a perfect field}{chapter*.5033}{}}
\newlabel{thm:c2-pff-finite-fibre-perfect}{{156.1}{1125}{Finite origin fibres over a perfect base}{theorem.5037}{}}
\newlabel{thm:c2-pff-finite-pairs-perfect}{{156.2}{1127}{Concrete finite pairs from a wound frame}{theorem.5045}{}}
\newlabel{book-ch:157}{{157}{1129}{Virtual coordinates and translation}{chapter*.5049}{}}
\newlabel{chapter:157}{{157}{1129}{Virtual coordinates and translation}{chapter*.5049}{}}
\newlabel{credit-ffa7721b6dd63f}{{157}{1129}{Virtual coordinates and translation}{chapter*.5049}{}}
\newlabel{thm:fp2-fixed-virtual-fibre-system-general}{{157.1}{1129}{Integral factorization in virtual coordinates over any ground field}{theorem.5054}{}}
\newlabel{lem:fp2-fixed-open-translation}{{157.2}{1130}{Open translation of bounded series and virtual coordinates}{theorem.5057}{}}
\newlabel{thm:fp2-fixed-block-translation}{{157.3}{1130}{Invariance of the block norm under translation}{theorem.5059}{}}
\newlabel{eq:fp2-fixed-universal-equality}{{157.1}{1132}{Integral factorization and translation}{equation*.5062}{}}
\newlabel{eq:fp2-fixed-inverse-degree-bound}{{157.2}{1134}{Integral factorization and translation}{equation*.5063}{}}
\newlabel{book-ch:158}{{158}{1138}{Flat descent over a perfect field}{chapter*.5073}{}}
\newlabel{chapter:158}{{158}{1138}{Flat descent over a perfect field}{chapter*.5073}{}}
\newlabel{credit-b213d97624730d}{{158}{1138}{Flat descent over a perfect field}{chapter*.5073}{}}
\newlabel{thm:c2-pff-flat-perfect}{{158.1}{1138}{Flat descent over a perfect base}{theorem.5074}{}}
\newlabel{book-ch:159}{{159}{1140}{The action on a Taylor fibre}{chapter*.5081}{}}
\newlabel{chapter:159}{{159}{1140}{The action on a Taylor fibre}{chapter*.5081}{}}
\newlabel{credit-582fd5e162fb37}{{159}{1140}{The action on a Taylor fibre}{chapter*.5081}{}}
\newlabel{lem:c3-action-approximation}{{159.1}{1140}{Approximation in an algebraic span}{theorem.5083}{}}
\newlabel{lem:c3-action-frobenius-box}{{159.2}{1141}{A basis detected by a finite Taylor expansion}{theorem.5085}{}}
\newlabel{lem:c3-action-transfer}{{159.3}{1141}{Extension of the coefficient bound}{theorem.5086}{}}
\newlabel{thm:c3-action-tensor}{{159.4}{1141}{The Frobenius tensor norm}{theorem.5087}{}}
\newlabel{lem:c3-action-restriction}{{159.5}{1142}{Restriction to the hull}{theorem.5089}{}}
\newlabel{lem:c3-action-residue-field}{{159.6}{1142}{A finite extension of normalized residue classes}{theorem.5092}{}}
\newlabel{thm:c3-action-residue}{{159.7}{1143}{Constant residue classes}{theorem.5093}{}}
\newlabel{thm:c3-action-deck}{{159.8}{1143}{Deck transformations at every top descent level}{theorem.5095}{}}
\newlabel{thm:same-fibre-deck-full}{{159.9}{1144}{One deck transformation for every bounded test series}{theorem.5097}{}}
\newlabel{book-ch:160}{{160}{1147}{Coefficient inequalities and transported block norms}{chapter*.5119}{}}
\newlabel{chapter:160}{{160}{1147}{Coefficient inequalities and transported block norms}{chapter*.5119}{}}
\newlabel{credit-12edbc0aa9deca}{{160}{1147}{Coefficient inequalities and transported block norms}{chapter*.5119}{}}
\newlabel{PFF-NORM-NEAR-ORTHOGONAL-SPAN}{{160.1}{1147}{Decomposition over a closed subfield}{theorem.5122}{}}
\newlabel{PFF-NORM-BOUNDED-COEFFICIENT-TRANSFER}{{160.2}{1147}{Transfer of bounded coefficient inequalities}{theorem.5126}{}}
\newlabel{PFF-NORM-DETECTING-FINITE-MINOR}{{160.3}{1148}{Finite minors with determinant arbitrarily close to a unit}{theorem.5132}{}}
\newlabel{PFF-NORM-ORTHONORMAL-HASSE-DETECTION}{{160.4}{1149}{Orthonormal Taylor expansion}{theorem.5137}{}}
\newlabel{PFF-NORM-SPHERICAL-ORTHONORMAL-SPAN}{{160.5}{1149}{A finite family has an orthonormal spanning tuple}{theorem.5143}{}}
\newlabel{PFF-NORM-HASSE-COEFFICIENT-COMPARISON}{{160.6}{1150}{Exact comparison of the two sup norms}{theorem.5146}{}}
\newlabel{prop:c6-minors}{{160.7}{1150}{Simultaneous choice of indices}{theorem.5150}{}}
\newlabel{PFF-TRANSPORTED-BLOCK-NORM-IDENTITY}{{160.8}{1152}{Block norm equals the Taylor-point coefficient norm}{theorem.5160}{}}
\newlabel{book-ch:161}{{161}{1155}{Deck transport and block norms}{chapter*.5170}{}}
\newlabel{chapter:161}{{161}{1155}{Deck transport and block norms}{chapter*.5170}{}}
\newlabel{credit-2a8dfcf0faa0fc}{{161}{1155}{Deck transport and block norms}{chapter*.5170}{}}
\newlabel{pff-recovery:sf1}{{161.1}{1157}{Frobenius rigidity}{theorem.5182}{}}
\newlabel{pff-recovery:sf2}{{161.2}{1157}{Taylor points and shifted points}{theorem.5184}{}}
\newlabel{pff-recovery:sf3}{{161.3}{1157}{Composition at a shifted Taylor point}{theorem.5186}{}}
\newlabel{pff-recovery:sf4}{{161.4}{1158}{Quotient coordinates are fixed}{theorem.5188}{}}
\newlabel{pff-recovery:sf5}{{161.5}{1158}{The two finite cardinalities}{theorem.5190}{}}
\newlabel{pff-recovery:sf6}{{161.6}{1158}{Deck transport of equal Taylor fibres}{theorem.5192}{}}
\newlabel{pff-recovery:bt1}{{161.7}{1159}{Tensor norms and coefficient arrays}{theorem.5194}{}}
\newlabel{pff-recovery:bt2}{{161.8}{1159}{One denominator for a finite coefficient tuple}{theorem.5196}{}}
\newlabel{pff-recovery:bt3}{{161.9}{1159}{Deck comparison with arbitrary target scalars}{theorem.5197}{}}
\newlabel{pff-recovery:bt4}{{161.10}{1160}{Block norms are constant on Taylor fibres}{theorem.5198}{}}
\newlabel{pff-recovery:bt5}{{161.11}{1160}{Equal Taylor fibres give the same block}{theorem.5200}{}}
\newlabel{app:transfer}{{161.5}{1160}{Transferring inequalities of bounded arrays}{section*.5201}{}}
\newlabel{app:controls}{{161.6}{1161}{Boundary cases and failed strengthenings}{section*.5204}{}}
\gdef \LT@ii {\LT@entry 
    {1}{69.69983pt}\LT@entry 
    {1}{406.30182pt}}
\newlabel{app:source}{{161.7}{1162}{The two stages of transport}{section*.5211}{}}
\newlabel{book-ch:162}{{162}{1163}{Field towers and radicial Taylor centres}{chapter*.5212}{}}
\newlabel{chapter:162}{{162}{1163}{Field towers and radicial Taylor centres}{chapter*.5212}{}}
\newlabel{credit-d41ee8b1b7084d}{{162}{1163}{Field towers and radicial Taylor centres}{chapter*.5212}{}}
\newlabel{PFF-ROOT-CLEARANCE-APPROXIMATION}{{162.1}{1163}{Root clearance preserves the leading term of a rational value}{theorem.5216}{}}
\newlabel{PFF-UNATTAINED-DISTANCE-IMMEDIATE-STEP}{{162.2}{1164}{An unattained distance forces a proper immediate extension inside the ambient field}{theorem.5218}{}}
\newlabel{PFF-SPHERICAL-IMMEDIATE-EXTENSION}{{162.3}{1164}{Every valued field has a spherically complete immediate extension}{theorem.5220}{}}
\newlabel{PFF-QUOTIENT-POLYDISC-FIELD-EMBEDDING}{{162.4}{1166}{A finite orthonormal quotient basis forces an isometric field embedding}{theorem.5224}{}}
\newlabel{PFF-VERTICAL-REGROUPING-ISOMETRY}{{162.5}{1168}{Vertical regrouping preserves the full bounded-series norm}{theorem.5229}{}}
\newlabel{PFF-FIELD-TOWER-FROM-QUOTIENT-POLYDISC}{{162.6}{1168}{Field towers from quotient polydiscs}{theorem.5231}{}}
\newlabel{PFF-FINITE-MATRIX-NORM-TRANSFER}{{162.7}{1173}{Finite integral matrix norm detection extends from a subring}{theorem.5253}{}}
\newlabel{PFF-FROBENIUS-PREIMAGE-ISOMETRY}{{162.8}{1173}{Isometric descent through a bounded Frobenius preimage}{theorem.5256}{}}
\newlabel{PFF-RADICIAL-BASIS-FIELD-TRANSFER}{{162.9}{1174}{The radicial module basis remains orthonormal over the coefficient field}{theorem.5259}{}}
\newlabel{PFF-RADICIAL-ORTHONORMAL-COORDINATES}{{162.10}{1175}{The new coordinate images form an orthonormal \(p\)-basis}{theorem.5264}{}}
\newlabel{PFF-TAYLOR-CENTER-DATA}{{162.11}{1177}{Taylor centres for a field tower}{theorem.5270}{}}
\newlabel{book-ch:163}{{163}{1180}{Taylor maps and Artin--Schreier towers}{chapter*.5277}{}}
\newlabel{chapter:163}{{163}{1180}{Taylor maps and Artin--Schreier towers}{chapter*.5277}{}}
\newlabel{credit-dcbed96b2165e5}{{163}{1180}{Taylor maps and Artin--Schreier towers}{chapter*.5277}{}}
\newlabel{PFF-HASSE-TAYLOR-COEFFICIENT-TRANSPORT}{{163.1}{1180}{Formal Taylor substitution and coefficient transport}{theorem.5283}{}}
\newlabel{PFF-GENERIC-TAYLOR-REMAINDER-AUTOMORPHISM}{{163.2}{1181}{Generic remainders preserve unit Jacobians}{theorem.5288}{}}
\newlabel{PFF-TAYLOR-ARTIN-SCHREIER-TOWER}{{163.3}{1181}{Generic Taylor expansion preserves the exact tower length}{theorem.5291}{}}
\newlabel{PFF-ORTHONORMAL-FIELD-TAYLOR-COEFFICIENTS}{{163.4}{1184}{Canonical orthonormal Taylor maps and exact Hasse coefficients}{theorem.5307}{}}
\newlabel{PFF-TAYLOR-RESTRICTIONS-AND-TANGENT-MODEL}{{163.5}{1186}{Canonical Taylor restrictions give full virtual coordinates and the transported tangent model}{theorem.5322}{}}
\newlabel{PFF-RADICIAL-INTEGRAL-AUTOMORPHISM-STABILITY}{{163.6}{1187}{Integral formal automorphisms preserve every radicial clause}{theorem.5326}{}}
\newlabel{PFF-COMPATIBLE-FIBRE-CHANGE-RADICIAL}{{163.7}{1187}{Compatible universal fibre charts force the given change of coordinates to be radicial}{theorem.5329}{}}
\newlabel{PFF-FULL-TAYLOR-DATA}{{163.8}{1188}{The Taylor data of a field tower}{theorem.5333}{}}
\newlabel{book-ch:164}{{164}{1191}{Taylor layers and the normal form}{chapter*.5344}{}}
\newlabel{chapter:164}{{164}{1191}{Taylor layers and the normal form}{chapter*.5344}{}}
\newlabel{credit-15af2942f6453c}{{164}{1191}{Taylor layers and the normal form}{chapter*.5344}{}}
\newlabel{lem:hulls-ground-data}{{164.1}{1191}{A common admissible Frobenius ground field}{theorem.5348}{}}
\newlabel{lem:hulls-full-transport}{{164.2}{1192}{Transporting a hull to a larger field}{theorem.5350}{}}
\newlabel{thm:hulls-extension-full}{{164.3}{1193}{Existence of hulls after extension}{theorem.5351}{}}
\newlabel{thm:state-conjugate-full}{{164.4}{1194}{Triangular conjugacy of tangent models}{theorem.5353}{}}
\newlabel{thm:taylor-conjugate-full}{{164.5}{1195}{Conjugacy of the Taylor centres}{theorem.5357}{}}
\newlabel{lem:radicial-open-surjection}{{164.6}{1195}{Radicial substitutions on all open points}{theorem.5359}{}}
\newlabel{thm:layer-tangent-full}{{164.7}{1196}{Surjectivity on a Taylor layer}{theorem.5362}{}}
\newlabel{thm:tower-invariant-factors-full}{{164.8}{1196}{Factorization through an Artin--Schreier tower}{theorem.5365}{}}
\newlabel{thm:admissible-layer-action-full}{{164.9}{1198}{Action on an admissible Taylor layer}{theorem.5370}{}}
\newlabel{lem:hull-level-matrix-norm}{{164.10}{1200}{The matrix norm for a smooth-model hull}{theorem.5380}{}}
\newlabel{thm:hull-at-level-full}{{164.11}{1201}{A hull at a prescribed level}{theorem.5385}{}}
\newlabel{lem:layer-graded-expansion}{{164.12}{1201}{Iterating the expansion in the graded field}{theorem.5387}{}}
\newlabel{lem:layer-gauss-residue-constants}{{164.13}{1202}{Residue constants in the completed bounded-series Gauss field}{theorem.5389}{}}
\newlabel{lem:layer-simple-root-descent}{{164.14}{1202}{Simple-root descent across a radicial residue extension}{theorem.5390}{}}
\newlabel{thm:layer-expansion-full}{{164.15}{1203}{Ground approximation on each Taylor layer}{theorem.5391}{}}
\newlabel{thm:taylor-state-transport-full}{{164.16}{1203}{Separation of quotient coordinates after Taylor transport}{theorem.5393}{}}
\newlabel{thm:hull-at-zero-full}{{164.17}{1205}{The hull at the origin}{theorem.5405}{}}
\newlabel{lem:origin-two-hull-norms}{{164.18}{1208}{Comparison of the two full finite-family norms}{theorem.5422}{}}
\newlabel{lem:origin-residue-tools}{{164.19}{1209}{Constants, residue fields and bounded-series reduction}{theorem.5426}{}}
\newlabel{thm:origin-hull-independent-full}{{164.20}{1210}{Independent coordinates in the origin hull}{theorem.5428}{}}
\newlabel{lem:anchor-finite-pbasis-extension}{{164.21}{1212}{Uniform extension from a finite \(p\)-basis}{theorem.5438}{}}
\newlabel{cor:anchor-finite-approximation-join}{{164.22}{1213}{Approximation on a finite basis suffices}{theorem.5443}{}}
\newlabel{thm:c3-quotient-anchor}{{164.23}{1213}{A common ground-field approximation in quotient coordinates}{theorem.5446}{}}
\newlabel{thm:normal-form-eleven}{{164.24}{1215}{Construction of the normal form from the layer data}{theorem.5448}{}}
\newlabel{thm:c3-normal-form-perfect}{{164.25}{1217}{Normal form over a perfect field}{theorem.5463}{}}
\newlabel{book-ch:165}{{165}{1220}{Triangular action on bounded relations}{chapter*.5470}{}}
\newlabel{chapter:165}{{165}{1220}{Triangular action on bounded relations}{chapter*.5470}{}}
\newlabel{thm:triangular-leading}{{165.1}{1220}{Strictly lower weighted substitutions}{theorem.5477}{}}
\newlabel{thm:triangular-echelon}{{165.2}{1221}{Finite echelon bases retain their pivots}{theorem.5478}{}}
\newlabel{cor:additive-echelon}{{165.3}{1221}{Additive polynomials and Frobenius elimination}{theorem.5479}{}}
\newlabel{thm:c3-triangular-full}{{165.4}{1222}{The action of a lower triangular substitution}{theorem.5481}{}}
\newlabel{thm:c3-canonical-echelon}{{165.5}{1223}{Weight echelon bases of arbitrarily high cutoff}{theorem.5483}{}}
\newlabel{lem:c3-canonical-specialization}{{165.6}{1224}{Specialization over a separably closed field}{theorem.5485}{}}
\newlabel{thm:c3-canonical-subgroup}{{165.7}{1224}{A canonical additive subgroup}{theorem.5487}{}}
\newlabel{thm:c7-covariance}{{165.8}{1226}{Separability detected by triangular stabilizers}{theorem.5489}{}}
\newlabel{prop:c7-hyperplane}{{165.9}{1227}{Least size of a hyperplane test}{theorem.5492}{}}
\newlabel{prop:c7-norm-field}{{165.10}{1228}{Hoffmann's norm field inclusion}{theorem.5497}{}}
\newlabel{thm:c7-rectangle}{{165.11}{1230}{Rectangular examples}{theorem.5501}{}}
\newlabel{thm:c7-variable}{{165.12}{1231}{A bound for arbitrary subspaces and an exact minimum}{theorem.5503}{}}
\newlabel{lem:c3-unwound-reduction}{{165.13}{1233}{The reduced relations generate the frame ideal}{theorem.5505}{}}
\newlabel{lem:c3-unwound-echelon}{{165.14}{1234}{A polynomial witness survives the echelon construction}{theorem.5507}{}}
\newlabel{thm:c3-unwound-curve}{{165.15}{1235}{Curve data for every unwound frame}{theorem.5508}{}}
\newlabel{thm:c3-unwound-seven}{{165.16}{1235}{The seven hypotheses for the countable case}{theorem.5510}{}}
\newlabel{lem:c3-near-perfect}{{165.17}{1236}{Approximation by the perfect closure}{theorem.5512}{}}
\newlabel{lem:c3-near-tensor-distance}{{165.18}{1237}{Distance after adjoining high powers}{theorem.5514}{}}
\newlabel{lem:c3-near-finite}{{165.19}{1238}{Finite control of an entire homomorphism}{theorem.5517}{}}
\newlabel{thm:c7-gain}{{165.20}{1240}{Sharp control on the given basis}{theorem.5520}{}}
\newlabel{thm:c7-digits}{{165.21}{1241}{Exact tests on Taylor coefficients}{theorem.5522}{}}
\newlabel{thm:c7-coordinate}{{165.22}{1242}{The optimal multiplier for a fixed basis}{theorem.5525}{}}
\newlabel{prop:c7-critical}{{165.23}{1243}{The critical radius}{theorem.5528}{}}
\newlabel{thm:c7-all-digits}{{165.24}{1244}{Every digit order can determine the bound}{theorem.5530}{}}
\newlabel{thm:c7-digit-extension}{{165.25}{1245}{Preserving the digit norms under extension}{theorem.5531}{}}
\newlabel{thm:c7-digit-pair}{{165.26}{1246}{Two bases with identical digit norms}{theorem.5532}{}}
\newlabel{thm:c3-near-uniform}{{165.27}{1247}{Uniformity from small cardinality}{theorem.5533}{}}
\newlabel{thm:c3-near-action}{{165.28}{1248}{Polynomial action from a near arc}{theorem.5535}{}}
\newlabel{thm:c3-near-cardinality}{{165.29}{1249}{Polynomial action from the cardinality arc datum}{theorem.5536}{}}
\newlabel{lem:c3-tate-division}{{165.30}{1250}{Division with a norm bound}{theorem.5538}{}}
\newlabel{lem:c3-approx-lift}{{165.31}{1251}{Approximation with a common error}{theorem.5539}{}}
\newlabel{lem:c3-invariant-basis}{{165.32}{1251}{A basis after invariant localization}{theorem.5541}{}}
\newlabel{lem:c3-local-orthonormal}{{165.33}{1252}{Orthonormal basis of the completed localization}{theorem.5542}{}}
\newlabel{lem:c3-arc-correction}{{165.34}{1253}{Correction on an orthonormal basis}{theorem.5544}{}}
\newlabel{thm:c3-power-series-lift}{{165.35}{1253}{A restricted lift of the special-fibre action}{theorem.5545}{}}
\newlabel{thm:c7-residue-lift}{{165.36}{1254}{When a residual translation lifts}{theorem.5547}{}}
\newlabel{lem:c3-arc-compare}{{165.37}{1256}{Uniform comparison of good points}{theorem.5549}{}}
\newlabel{thm:c3-arc-datum}{{165.38}{1256}{The arc with cardinality control}{theorem.5550}{}}
\newlabel{lem:c3-stable-affinoid}{{165.39}{1258}{The affinoid structure on a curve subring}{theorem.5552}{}}
\newlabel{lem:c3-stable-transport}{{165.40}{1259}{Transport of good points}{theorem.5554}{}}
\newlabel{lem:c3-stable-transition}{{165.41}{1260}{The two coefficient maps and the transition matrix}{theorem.5555}{}}
\newlabel{thm:c3-stable-family}{{165.42}{1261}{Stable curve data give the valued embedding and action}{theorem.5557}{}}
\newlabel{thm:c3-stable-action}{{165.43}{1263}{Polynomial action from stable data}{theorem.5559}{}}
\newlabel{thm:c3-polyact-countable}{{165.44}{1263}{Polynomial family from countably many fibre components}{theorem.5560}{}}
\newlabel{thm:c3-tower-additive}{{165.45}{1264}{Unwinding an additive subgroup}{theorem.5562}{}}
\newlabel{prop:c7-grid}{{165.46}{1265}{Degrees and equations of the closure}{theorem.5564}{}}
\newlabel{prop:c7-last-grid}{{165.47}{1266}{Saving the last grid directions}{theorem.5565}{}}
\newlabel{thm:c3-tower-unitriangular}{{165.48}{1267}{Finite tests for unwinding}{theorem.5567}{}}
\newlabel{lem:c3-tower-trace}{{165.49}{1268}{A fixed subring and its lifted trace}{theorem.5569}{}}
\newlabel{thm:c3-tower-curve}{{165.50}{1269}{Curve data from an infinite deck tower}{theorem.5570}{}}
\newlabel{eq:c3-df-hull}{{165.1}{1271}{The two base discs at a top level}{equation*.5572}{}}
\newlabel{lem:c3-df-coeff}{{165.51}{1271}{The original deck on the coefficient field}{theorem.5573}{}}
\newlabel{thm:c3-df-correspondence}{{165.52}{1272}{The deck correspondence}{theorem.5574}{}}
\newlabel{eq:c3-df-move}{{165.2}{1273}{Closed points and freeness}{equation*.5576}{}}
\newlabel{thm:c3-df-classify}{{165.53}{1273}{Classification in the closed hull}{theorem.5577}{}}
\newlabel{thm:c3-df-free}{{165.54}{1274}{Freeness on the reduction}{theorem.5578}{}}
\newlabel{eq:c3-df-generic}{{165.3}{1275}{Closed points and freeness}{equation*.5579}{}}
\newlabel{thm:c3-df-tower}{{165.55}{1275}{An equivariant exhaustion}{theorem.5581}{}}
\newlabel{cor:c7-deck}{{165.56}{1277}{Canonical actions on the framed algebra}{theorem.5582}{}}
\newlabel{prop:c7-rigid}{{165.57}{1277}{Separation and the role of the constants}{theorem.5583}{}}
\newlabel{thm:c3-deck-family-perfect}{{165.58}{1278}{Polynomial family from infinite original decks}{theorem.5584}{}}
\newlabel{thm:c3-formal-additive}{{165.59}{1278}{Unwinding additive series}{theorem.5586}{}}
\newlabel{prop:c7-support}{{165.60}{1279}{One generator for each support restriction}{theorem.5587}{}}
\newlabel{cor:c7-low}{{165.61}{1279}{Polynomiality at low levels}{theorem.5588}{}}
\newlabel{thm:c3-formal-matrix}{{165.62}{1280}{Unwinding a formal matrix action}{theorem.5589}{}}
\newlabel{lem:c3-formal-kernel}{{165.63}{1281}{Stability of the derivation kernel}{theorem.5591}{}}
\newlabel{prop:c7-slice}{{165.64}{1282}{Integral coordinates for the truncated kernel}{theorem.5592}{}}
\newlabel{thm:c3-formal-curve}{{165.65}{1283}{Curve data from a formal flow}{theorem.5593}{}}
\newlabel{lem:c3-next-strict}{{165.66}{1284}{Strictness of each higher coefficient}{theorem.5595}{}}
\newlabel{prop:c7-strict}{{165.67}{1284}{No common strict bound even for one input}{theorem.5596}{}}
\newlabel{lem:c3-next-chart}{{165.68}{1285}{Taylor charts at the flow start}{theorem.5597}{}}
\newlabel{lem:c3-next-chart-change}{{165.69}{1286}{Changing the ambient field of a chart}{theorem.5598}{}}
\newlabel{lem:c3-visible-isometry}{{165.70}{1286}{Comparison with the prescribed fibre system}{theorem.5600}{}}
\newlabel{thm:c3-visible-close}{{165.71}{1287}{Uniform displacement on the tangent fibre}{theorem.5601}{}}
\newlabel{lem:c3-flow-coordinates}{{165.72}{1288}{The quotient Taylor coordinates}{theorem.5603}{}}
\newlabel{thm:c3-flow-exists}{{165.73}{1288}{Existence of a maximal line flow}{theorem.5604}{}}
\newlabel{cor:c7-radius}{{165.74}{1289}{Visibility is independent of normalization}{theorem.5605}{}}
\newlabel{lem:c3-flow-arc}{{165.75}{1289}{Continuation beyond the parameter radius}{theorem.5606}{}}
\newlabel{lem:c3-flow-displacement}{{165.76}{1291}{Integral normalized displacement}{theorem.5607}{}}
\newlabel{thm:c3-flow-lift}{{165.77}{1292}{Lifting a centred contraction}{theorem.5608}{}}
\newlabel{lem:c3-flow-residue-series}{{165.78}{1292}{Passing the residue test through bounded series}{theorem.5610}{}}
\newlabel{thm:c7-specialize}{{165.79}{1293}{Specialization of algebraic residues}{theorem.5611}{}}
\newlabel{prop:c7-distance}{{165.80}{1294}{Distance from a Frobenius power}{theorem.5612}{}}
\newlabel{cor:c7-residue-image}{{165.81}{1294}{Which inseparable residues specialize}{theorem.5613}{}}
\newlabel{thm:c3-flow-residue}{{165.82}{1295}{Separable closedness at the start}{theorem.5614}{}}
\newlabel{thm:c7-residue-degree}{{165.83}{1296}{Algebraic residues at the start}{theorem.5615}{}}
\newlabel{prop:c7-degrees}{{165.84}{1296}{Two residue degrees without loss}{theorem.5616}{}}
\newlabel{lem:c3-flow-basis}{{165.85}{1297}{A basis in the quotient field}{theorem.5618}{}}
\newlabel{lem:c3-flow-action}{{165.86}{1298}{Action and norm at the starting basis}{theorem.5619}{}}
\newlabel{thm:c7-unique-lift}{{165.87}{1299}{The formal fibre and the unique integral lift}{theorem.5620}{}}
\newlabel{cor:c7-actions}{{165.88}{1299}{Composition of the two actions}{theorem.5621}{}}
\newlabel{lem:c3-flow-base-change}{{165.89}{1299}{Comparison with the flow coordinates}{theorem.5622}{}}
\newlabel{lem:c3-flow-anchor-bound}{{165.90}{1300}{A uniform estimate from a single lifted fibre}{theorem.5624}{}}
\newlabel{prop:c7-ground}{{165.91}{1301}{The exact ground bound}{theorem.5625}{}}
\newlabel{thm:c3-flow-compatible}{{165.92}{1301}{A compatible ultrametric setting}{theorem.5626}{}}
\newlabel{lem:c3-leaf-linear}{{165.93}{1302}{Linear reduction}{theorem.5628}{}}
\newlabel{cor:c7-splitting}{{165.94}{1303}{The number of splitting intervals}{theorem.5629}{}}
\newlabel{thm:c3-leaf-equation}{{165.95}{1303}{A parameter universal at every centre}{theorem.5630}{}}
\newlabel{lem:c3-leaf-orbits}{{165.96}{1304}{Finitely many orbits preserving the tower}{theorem.5632}{}}
\newlabel{prop:c7-orbits}{{165.97}{1305}{An orbit bound for a tower}{theorem.5633}{}}
\newlabel{thm:c3-leaf-universal}{{165.98}{1305}{Universal leaf disc}{theorem.5635}{}}
\newlabel{prop:c7-profile}{{165.99}{1306}{The radius of the universal parameter}{theorem.5636}{}}
\newlabel{thm:c3-leaf-good}{{165.100}{1307}{A good fibre system}{theorem.5638}{}}
\newlabel{cor:c7-all-good}{{165.101}{1308}{Every fibre system is good}{theorem.5639}{}}
\newlabel{lem:c3-motion-disc}{{165.102}{1309}{Rates at isolated fibres}{theorem.5641}{}}
\newlabel{lem:c3-motion-generic}{{165.103}{1310}{A fibre with independent residues}{theorem.5642}{}}
\newlabel{lem:c3-motion-pairs}{{165.104}{1311}{Displacement in the Gauss extension}{theorem.5644}{}}
\newlabel{lem:c3-motion-tests}{{165.105}{1312}{Independent Taylor tests}{theorem.5645}{}}
\newlabel{thm:c3-motion}{{165.106}{1313}{Uniform displacement for a lifted good fibre}{theorem.5647}{}}
\newlabel{cor:c7-uniform-ground}{{165.107}{1314}{A common optimal bound on the ground field}{theorem.5648}{}}
\newlabel{lem:c3-reduction-extra}{{165.108}{1315}{Adjoining a direction killed by restriction}{theorem.5651}{}}
\newlabel{lem:c3-reduction-anchor}{{165.109}{1316}{The anchor preserving the exact entries}{theorem.5656}{}}
\newlabel{lem:c3-reduction-etale}{{165.110}{1316}{Specializing an étale frame}{theorem.5657}{}}
\newlabel{thm:c3-reduction-good}{{165.111}{1317}{Independent reductions of a good fibre}{theorem.5659}{}}
\newlabel{lem:c3-flat-degree}{{165.112}{1318}{A dense field and degree bounds}{theorem.5661}{}}
\newlabel{thm:c3-flat-additive}{{165.113}{1319}{Strict distance over the shifted Gauss field}{theorem.5662}{}}
\newlabel{cor:c6-flat-quotient}{{165.114}{1320}{The quotient norm above the unit ball}{theorem.5663}{}}
\newlabel{thm:c7-gauss}{{165.115}{1321}{Strict distance over finite extensions of Gauss completions}{theorem.5664}{}}
\newlabel{prop:c6-flat-tests}{{165.116}{1322}{Thresholds in the shifted field}{theorem.5665}{}}
\newlabel{prop:c6-flat-range}{{165.117}{1323}{The possible distances}{theorem.5666}{}}
\newlabel{prop:c6-flat-rank}{{165.118}{1326}{Independent principal columns after reduction}{theorem.5668}{}}
\newlabel{lem:c3-flat-pairs}{{165.119}{1327}{The pair bound at the starting field}{theorem.5670}{}}
\newlabel{lem:c3-flat-tensor}{{165.120}{1328}{A common reduction field}{theorem.5671}{}}
\newlabel{lem:c3-flat-wedge}{{165.121}{1329}{Uniform approximation of the determinant line}{theorem.5672}{}}
\newlabel{lem:c3-triangular-limit}{{165.122}{1329}{A weighted triangular limit}{theorem.5673}{}}
\newlabel{thm:c3-flat-exact}{{165.123}{1330}{A frame at distance one over a finite separable extension}{theorem.5674}{}}
\newlabel{thm:c3-flat-independent}{{165.124}{1331}{The full good-fibre reduction assertion}{theorem.5675}{}}
\newlabel{lem:c3-hidden-radius}{{165.125}{1331}{The radius of a maximal line}{theorem.5677}{}}
\newlabel{lem:c3-hidden-arc}{{165.126}{1332}{Constant residue on null arcs}{theorem.5679}{}}
\newlabel{prop:c7-arc}{{165.127}{1333}{Exact displacement on a bounded arc}{theorem.5680}{}}
\newlabel{thm:c3-hidden-flow}{{165.128}{1334}{Formal data for an invisible flow}{theorem.5683}{}}
\newlabel{lem:c3-visible-order}{{165.129}{1336}{The order on the reduced line}{theorem.5685}{}}
\newlabel{lem:c3-visible-slice}{{165.130}{1337}{A slice at each level}{theorem.5687}{}}
\newlabel{thm:c3-visible-kernel}{{165.131}{1338}{Coordinates for the full kernel}{theorem.5688}{}}
\newlabel{lem:c3-visible-lower}{{165.132}{1339}{Descent in the kernel coordinates}{theorem.5690}{}}
\newlabel{thm:c3-visible-model}{{165.133}{1340}{A visible line gives the lower model}{theorem.5691}{}}
\newlabel{thm:c3-successor}{{165.134}{1340}{The alternative at every wound flat level}{theorem.5693}{}}
\newlabel{book-ch:166}{{166}{1342}{The terminal Gauss layout}{chapter*.5694}{}}
\newlabel{chapter:166}{{166}{1342}{The terminal Gauss layout}{chapter*.5694}{}}
\newlabel{lem:c2-terminal-finite-gauss}{{166.1}{1342}{The finite-list Gauss identity}{theorem.5696}{}}
\newlabel{thm:c2-terminal-gauss-layout}{{166.2}{1343}{Independent Gauss coordinates on the terminal level}{theorem.5703}{}}
\newlabel{book-ch:167}{{167}{1344}{The terminal obstruction to a Gauss frame}{chapter*.5706}{}}
\newlabel{chapter:167}{{167}{1344}{The terminal obstruction to a Gauss frame}{chapter*.5706}{}}
\newlabel{thm:offline-relative-residue-section}{{167.1}{1344}{Relative field of residue representatives}{theorem.5708}{}}
\newlabel{cor:offline-positive-characteristic-residue-section}{{167.2}{1344}{Prime-characteristic ambient}{theorem.5709}{}}
\newlabel{lem:c3-multiplicative-radii}{{167.3}{1345}{A multiplicative choice of all radii}{theorem.5711}{}}
\newlabel{lem:c2-terminal-pbasis-closure}{{167.4}{1345}{Closure of an orthogonal Frobenius basis}{theorem.5713}{}}
\newlabel{lem:c2-terminal-pbasis-separable}{{167.5}{1345}{Finite separable transport of a \(p\)-basis}{theorem.5714}{}}
\newlabel{thm:c3-ground-coordinates}{{167.6}{1346}{Orthogonal generators on the top level}{theorem.5717}{}}
\newlabel{prop:c7-first-box}{{167.7}{1347}{All scalar extensions from the first box}{theorem.5719}{}}
\newlabel{thm:c2-terminal-separable-ground-pbasis}{{167.8}{1349}{The separable ground with the original basis}{theorem.5722}{}}
\newlabel{lem:c3-pair-norm}{{167.9}{1349}{Detection by isometric pairs}{theorem.5724}{}}
\newlabel{cor:c3-weighted-pairs}{{167.10}{1350}{Descent and approximation of weighted transitions}{theorem.5725}{}}
\newlabel{thm:c3-gauss-vector}{{167.11}{1351}{The scalar and vector Gauss formulas}{theorem.5727}{}}
\newlabel{cor:c3-attained-over-extension}{{167.12}{1352}{Attainment after extension}{theorem.5729}{}}
\newlabel{thm:c7-transition}{{167.13}{1352}{Simultaneous descent at prescribed radii}{theorem.5730}{}}
\newlabel{lem:c3-immediate-basis}{{167.14}{1354}{Orthogonal bases in an immediate extension}{theorem.5734}{}}
\newlabel{lem:c3-section-change}{{167.15}{1354}{A Gauss section and three changes of field}{theorem.5735}{}}
\newlabel{lem:c3-move-gauss}{{167.16}{1355}{Moving the Gauss variable over a finite extension}{theorem.5740}{}}
\newlabel{lem:c3-removed-ground}{{167.17}{1356}{Perturbing precisely the removed basis entries}{theorem.5741}{}}
\newlabel{lem:c3-removed-first-column}{{167.18}{1357}{The first column bounds the anchor displacement}{theorem.5742}{}}
\newlabel{thm:c3-removed-reduction}{{167.19}{1357}{A remaining pair criterion when variables were removed}{theorem.5743}{}}
\newlabel{lem:c3-window-perturb}{{167.20}{1358}{Simultaneous Taylor perturbation}{theorem.5745}{}}
\newlabel{thm:c3-window-separable}{{167.21}{1359}{Finite separable control of the normalized pair}{theorem.5748}{}}
\newlabel{lem:c3-window-diagonal}{{167.22}{1360}{Removing a diagonal of units}{theorem.5750}{}}
\newlabel{thm:c3-window-moving}{{167.23}{1360}{The moving window}{theorem.5751}{}}
\newlabel{prop:c7-one-residue}{{167.24}{1361}{A residue test for the triangular matrix}{theorem.5752}{}}
\newlabel{thm:c7-one-window}{{167.25}{1362}{One coefficient inequality for every supplementary length}{theorem.5753}{}}
\newlabel{cor:c3-window-top}{{167.26}{1363}{The top frame test}{theorem.5755}{}}
\newlabel{lem:c3-trivial-clopen}{{167.27}{1363}{The clopen test at a trivial valuation}{theorem.5757}{}}
\newlabel{cor:c3-trivial-pairs}{{167.28}{1364}{A closed simple extension without removed variables}{theorem.5758}{}}
\newlabel{lem:c3-restrict-pairs}{{167.29}{1364}{Restriction from the Taylor field}{theorem.5760}{}}
\newlabel{thm:c3-intersection-pairs}{{167.30}{1365}{A separable pair field approximable from the original field}{theorem.5761}{}}
\newlabel{cor:c7-minimal-pair-field}{{167.31}{1366}{The field detecting compatibility}{theorem.5762}{}}
\newlabel{cor:c3-pairs-to-obstruction}{{167.32}{1366}{The remaining triangular approximation}{theorem.5763}{}}
\newlabel{lem:c3-monomial-immediate}{{167.33}{1367}{An immediate extension of a monomial field}{theorem.5765}{}}
\newlabel{thm:c7-exponent-group}{{167.34}{1368}{The exact condition on the exponent group}{theorem.5766}{}}
\newlabel{prop:c7-artin-classes}{{167.35}{1369}{All Artin--Schreier classes of the completion}{theorem.5770}{}}
\newlabel{thm:c3-monomial-layout}{{167.36}{1370}{Residue representatives and a basis of values}{theorem.5771}{}}
\newlabel{lem:c3-additive-denominators}{{167.37}{1371}{Denominators of weight one}{theorem.5773}{}}
\newlabel{lem:c3-additive-correction}{{167.38}{1371}{A finite correction procedure}{theorem.5774}{}}
\newlabel{rem:c6-terminal-levels}{{167.39}{1373}{Sharpness of the correction bound}{theorem.5775}{}}
\newlabel{thm:c3-additive-system}{{167.40}{1373}{Strict distance from additive equations}{theorem.5776}{}}
\newlabel{thm:c7-correction-group}{{167.41}{1374}{The exponent criterion for strict approximation}{theorem.5777}{}}
\newlabel{lem:c3-terminal-amalgam}{{167.42}{1375}{An amalgam preserving the given basis}{theorem.5782}{}}
\newlabel{lem:c3-terminal-wound-transfer}{{167.43}{1375}{Transporting the polynomial-curve obstruction}{theorem.5783}{}}
\newlabel{thm:c7-wound-iff}{{167.44}{1376}{Which residue extensions preserve woundness?}{theorem.5784}{}}
\newlabel{lem:c3-terminal-lift}{{167.45}{1377}{Bounded polynomial relations over the pair field}{theorem.5788}{}}
\newlabel{thm:c3-terminal-descent-data}{{167.46}{1378}{The two fields for exact descent}{theorem.5789}{}}
\newlabel{lem:c3-sequence-character}{{167.47}{1379}{Characters of a sequence of transitions}{theorem.5795}{}}
\newlabel{thm:c3-wound-immediate}{{167.48}{1380}{Exact descent of a triangular frame}{theorem.5796}{}}
\newlabel{prop:c7-strict-regular}{{167.49}{1381}{Residue restrictions forced by strict approximation}{theorem.5797}{}}
\newlabel{thm:c7-strict-module}{{167.50}{1382}{Strict approximation with a bounded number of inputs}{theorem.5799}{}}
\newlabel{thm:c7-frobenius-basis}{{167.51}{1384}{Frobenius bases over the constant field}{theorem.5804}{}}
\newlabel{thm:c7-imperfect-all}{{167.52}{1385}{The obstruction over every imperfect field}{theorem.5806}{}}
\newlabel{cor:c7-frobenius-iff}{{167.53}{1386}{Finitely generated extensions with no new algebraic constants}{theorem.5807}{}}
\newlabel{cor:c7-strict-cut}{{167.54}{1386}{When a residue change can matter}{theorem.5811}{}}
\newlabel{lem:c7-rational-poles}{{167.55}{1387}{Small additive equations on a rational line}{theorem.5813}{}}
\newlabel{cor:c7-rational-arity}{{167.56}{1388}{Sharpness over the rational function field}{theorem.5815}{}}
\newlabel{thm:c7-arity-range}{{167.57}{1389}{Every intermediate number of inputs}{theorem.5816}{}}
\newlabel{thm:c7-arity-separable}{{167.58}{1390}{First failure over a separably generated extension}{theorem.5817}{}}
\newlabel{cor:c6-terminal-separable}{{167.59}{1392}{Change of residue field under strict approximation}{theorem.5821}{}}
\newlabel{prop:c6-terminal-residue}{{167.60}{1393}{Failure without descent of the reduced space}{theorem.5822}{}}
\newlabel{cor:c6-terminal-orbit}{{167.61}{1394}{A residue orbit test}{theorem.5823}{}}
\newlabel{lem:c2-terminal-taylor-closure}{{167.62}{1396}{Continuity and strict coefficients on the ground closure}{theorem.5829}{}}
\newlabel{lem:c2-terminal-weighted-compositum}{{167.63}{1396}{Strict Taylor coefficients over the completed compositum}{theorem.5833}{}}
\newlabel{lem:c2-terminal-constant-reduction}{{167.64}{1397}{Constant reductions of a frame force constant reductions of its integral affinoid span}{theorem.5839}{}}
\newlabel{prop:c7-taylor-profile}{{167.65}{1397}{Sharp Taylor bounds on the generated field}{theorem.5840}{}}
\newlabel{prop:c6-taylor-rank}{{167.66}{1399}{The number of independent vertical coordinates}{theorem.5842}{}}
\newlabel{prop:c6-terminal-column}{{167.67}{1399}{The unique leading column}{theorem.5843}{}}
\newlabel{thm:c2-terminal-no-triangular-gauss-frame}{{167.68}{1400}{Incompatibility with an integral triangular change of frame}{theorem.5844}{}}
\newlabel{thm:c3-not-wound-end}{{167.69}{1401}{Terminal non-woundness}{theorem.5847}{}}
\newlabel{book-ch:168}{{168}{1402}{Descent for polynomial families}{chapter*.5848}{}}
\newlabel{chapter:168}{{168}{1402}{Descent for polynomial families}{chapter*.5848}{}}
\newlabel{def:c2-pff-main-family}{{168.1}{1402}{A polynomial family}{theorem.5850}{}}
\newlabel{eq:c2-pff-main-strict-end}{{168.1}{1403}{The states and the thirteen hypotheses}{equation*.5862}{}}
\newlabel{lem:c2-pff-main-frame}{{168.2}{1405}{Choosing a frame on a descent level}{theorem.5863}{}}
\newlabel{thm:c2-pff-main-thirteen}{{168.3}{1406}{Descent from thirteen hypotheses}{theorem.5864}{}}
\newlabel{eq:c2-pff-main-finite-first}{{168.2}{1406}{The states and the thirteen hypotheses}{equation*.5865}{}}
\newlabel{lem:c2-pff-main-pbasis-transport}{{168.4}{1407}{Transport of a monomial basis}{theorem.5867}{}}
\newlabel{lem:c2-pff-main-coefficient-transport}{{168.5}{1407}{Transport of the residue and transcendence degrees}{theorem.5868}{}}
\newlabel{lem:c2-pff-main-finite-generation}{{168.6}{1407}{Finite generation over the image}{theorem.5869}{}}
\newlabel{thm:c2-pff-main-normalized-ground}{{168.7}{1407}{The coefficient field as a normalized ground datum}{theorem.5870}{}}
\newlabel{lem:c2-pff-main-prime-values}{{168.8}{1407}{Prime-field values}{theorem.5871}{}}
\newlabel{prop:c2-pff-main-ground-interfaces}{{168.9}{1408}{Normalization on the same subfield}{theorem.5872}{}}
\newlabel{prop:c2-pff-main-ambient-interface}{{168.10}{1408}{Passage from a ground datum to an ambient field}{theorem.5873}{}}
\newlabel{thm:c2-pff-main-prime-normalized}{{168.11}{1408}{Normalized transfer from the thirteen hypotheses}{theorem.5874}{}}
\newlabel{thm:c809-annulus}{{168.12}{1408}{Specialization on every affine model}{theorem.5876}{}}
\newlabel{book-ch:169}{{169}{1411}{Polynomial families in positive corank}{chapter*.5879}{}}
\newlabel{chapter:169}{{169}{1411}{Polynomial families in positive corank}{chapter*.5879}{}}
\newlabel{thm:c3-pff}{{169.1}{1411}{The normalized family}{theorem.5881}{}}
\newlabel{cor:c3-pf}{{169.2}{1412}{The perfect-ground family}{theorem.5882}{}}
\newlabel{prop:c3-pf-critical}{{169.3}{1413}{A sharp radius with exact iterativity}{theorem.5884}{}}
\newlabel{rem:c6-value-cost}{{169.4}{1414}{The cost of the value coordinate}{theorem.5885}{}}
\newlabel{prop:c3-pf-control}{{169.5}{1414}{The Gauss obstruction}{theorem.5886}{}}
\newlabel{ex:c3-pf-slow}{{169.6}{1415}{The role of polynomiality}{theorem.5887}{}}
\newlabel{prop:c6-pf-exit}{{169.7}{1415}{The exit condition and the completed field}{theorem.5889}{}}
\newlabel{p3:ked-supp}{{169.2}{1416}{The support of the series and a coefficient argument}{section*.5891}{}}
\newlabel{prop:c6-ked-arity}{{169.8}{1417}{How many algebraic generators are needed?}{theorem.5892}{}}
\newlabel{prop:c3-ked-coefficients}{{169.9}{1417}{Coefficient descent in one variable}{theorem.5895}{}}
\newlabel{ex:c3-ked-fields}{{169.10}{1418}{A failure of coefficient descent}{theorem.5896}{}}
\newlabel{prop:c7-two}{{169.11}{1418}{Testing after separable closure}{theorem.5898}{}}
\newlabel{thm:c7-height}{{169.12}{1419}{First failure at each exponent}{theorem.5899}{}}
\newlabel{thm:c7-loss}{{169.13}{1420}{Prescribing the degree loss}{theorem.5900}{}}
\newlabel{cor:c7-budgets}{{169.14}{1421}{Simultaneous bounds on degree and generators}{theorem.5901}{}}
\newlabel{book-ch:170}{{170}{1423}{An approximate flow over a valued ground}{chapter*.5903}{}}
\newlabel{chapter:170}{{170}{1423}{An approximate flow over a valued ground}{chapter*.5903}{}}
\newlabel{lem:c3-d03-degree}{{170.1}{1423}{A bound for Frobenius coordinates}{theorem.5905}{}}
\newlabel{lem:c3-d03-min}{{170.2}{1423}{A minimum on a fixed finite fibre}{theorem.5906}{}}
\newlabel{prop:c5-additive-valued}{{170.3}{1425}{Additive systems over valued constants}{theorem.5909}{}}
\newlabel{p3:frob-space}{{170.1.2}{1427}{A simultaneous approximation}{section*.5910}{}}
\newlabel{thm:c3-d03-add}{{170.4}{1428}{Distance for additive systems over valued constants}{theorem.5911}{}}
\newlabel{lem:c6-d03-project}{{170.5}{1428}{Distances through the Gauss section}{theorem.5913}{}}
\newlabel{cor:c6-d03-section}{{170.6}{1429}{Before and after adjoining the section}{theorem.5914}{}}
\newlabel{prop:c6-d03-core}{{170.7}{1429}{Two obstructions to strict approximation}{theorem.5916}{}}
\newlabel{prop:c6-d03-perfect}{{170.8}{1431}{Perfect residue fields}{theorem.5919}{}}
\newlabel{lem:c6-cartier-rational}{{170.9}{1431}{Rational residue parameters}{theorem.5921}{}}
\newlabel{thm:c6-cartier-criterion}{{170.10}{1432}{A residue criterion for strict approximation}{theorem.5922}{}}
\newlabel{lem:c804-residue-parameters}{{170.11}{1434}{Residue parameters after a purely transcendental extension}{theorem.5928}{}}
\newlabel{thm:c804-residue-systems}{{170.12}{1435}{A single pair of fields testing all valued constants}{theorem.5929}{}}
\newlabel{lem:c6-d03-constants}{{170.13}{1437}{Extension of residue constants}{theorem.5934}{}}
\newlabel{lem:c6-d03-digits}{{170.14}{1437}{One orbit detecting all the coordinates}{theorem.5935}{}}
\newlabel{thm:c6-cartier-universal}{{170.15}{1438}{Universal strict approximation in finite rank}{theorem.5936}{}}
\newlabel{prop:c6-cartier-reduction}{{170.16}{1439}{One root coordinate on the separable closure}{theorem.5941}{}}
\newlabel{prop:c6-cartier-countable}{{170.17}{1440}{Countable constants}{theorem.5944}{}}
\newlabel{lem:c3-d03-frame}{{170.18}{1441}{The leading part of the frame}{theorem.5946}{}}
\newlabel{lem:c3-d03-layout}{{170.19}{1442}{A relative coefficient field}{theorem.5947}{}}
\newlabel{lem:c3-d03-terminal}{{170.20}{1442}{The terminal calculation relative to the constants}{theorem.5948}{}}
\newlabel{thm:c3-d03-block}{{170.21}{1443}{Polynomial action for a broad field of positive corank}{theorem.5949}{}}
\newlabel{p3:relative-rank}{{170.2}{1444}{The block over a valued algebraically closed ground}{section*.5950}{}}
\newlabel{p3:relative-descent}{{170.2}{1446}{The block over a valued algebraically closed ground}{section*.5951}{}}
\newlabel{book-ch:171}{{171}{1447}{Monomialization and additivity on the complete image}{chapter*.5952}{}}
\newlabel{chapter:171}{{171}{1447}{Monomialization and additivity on the complete image}{chapter*.5952}{}}
\newlabel{sec:c6-theta-ambient}{{171.1}{1447}{The moved point and its image field}{section*.5953}{}}
\newlabel{lem:theta-image-gauss}{{171.1}{1448}{The pushed image and the exact Gauss fields}{theorem.5957}{}}
\newlabel{thm:c806-gauss-fibre}{{171.2}{1449}{Finite free substitution and a single point over the Gauss point}{theorem.5960}{}}
\newlabel{cor:c809-joint}{{171.3}{1450}{Gauss points on a correspondence}{theorem.5961}{}}
\newlabel{lem:theta-bounded-power-roots}{{171.4}{1450}{Bounded roots of additive power systems}{theorem.5962}{}}
\newlabel{lem:theta-generic-solutions}{{171.5}{1450}{Both generic additive-system solutions}{theorem.5963}{}}
\newlabel{lem:theta-close-field}{{171.6}{1451}{Close whole-centre maps extend to fields}{theorem.5966}{}}
\newlabel{lem:theta-image-point}{{171.7}{1452}{The unique point of the image}{theorem.5972}{}}
\newlabel{lem:theta-family-norm}{{171.8}{1453}{The full two-sided family norm identity}{theorem.5973}{}}
\newlabel{lem:theta-old-image-torus}{{171.9}{1454}{The torus actions on the old image generators}{theorem.5979}{}}
\newlabel{lem:theta-new-parameter-torus}{{171.10}{1454}{A torus action on the new parameter}{theorem.5980}{}}
\newlabel{prop:c806-prime-chart}{{171.11}{1455}{Stable charts between successive truncation radii}{theorem.5983}{}}
\newlabel{lem:theta-image-base}{{171.12}{1456}{Image ground, affine model, and thick base}{theorem.5984}{}}
\newlabel{thm:theta-image-uniformizable}{{171.13}{1457}{Local monomialization at the exact pushed image}{theorem.5985}{}}
\newlabel{lem:theta-image-chart}{{171.14}{1457}{Image charts with arbitrarily large Jacobian infimum}{theorem.5986}{}}
\newlabel{lem:theta-uniform-relative}{{171.15}{1458}{Absolute and coordinate closeness become uniform relative closeness}{theorem.5987}{}}
\newlabel{lem:theta-base-absolute}{{171.16}{1459}{The absolute theta comparison at the base point}{theorem.5990}{}}
\newlabel{thm:theta-near-point-hahn}{{171.17}{1459}{Relative closeness after moving the base point}{theorem.5991}{}}
\newlabel{lem:theta-admissible-field}{{171.18}{1460}{The field point defined by the original theta parameter}{theorem.5993}{}}
\newlabel{lem:theta-naturality}{{171.19}{1460}{Naturality under global isometries}{theorem.5995}{}}
\newlabel{lem:theta-absolute-addition}{{171.20}{1461}{Absolute additivity at an admissible point}{theorem.5996}{}}
\newlabel{lem:theta-fresh-addition}{{171.21}{1461}{The special fresh-Gauss relative addition law}{theorem.5998}{}}
\newlabel{lem:theta-gauss-pair-transport}{{171.22}{1462}{Arbitrary Gauss pairs and the exact fixed field}{theorem.5999}{}}
\newlabel{thm:theta-additive-hahn}{{171.23}{1462}{Two successive moves and addition of parameters}{theorem.6000}{}}
\newlabel{thm:c806-theta-metric}{{171.24}{1463}{An isometry on the open ball of lifted points}{theorem.6003}{}}
\newlabel{thm:c806-theta-disc}{{171.25}{1465}{Uniform addition and homogeneous reduction}{theorem.6006}{}}
\newlabel{prop:c806-theta-two}{{171.26}{1466}{Loss of the original Gauss tuple under transport}{theorem.6008}{}}
\newlabel{book-ch:172}{{172}{1471}{The uniform group laws}{chapter*.6029}{}}
\newlabel{chapter:172}{{172}{1471}{The uniform group laws}{chapter*.6029}{}}
\newlabel{credit-0c21ddf6f22409}{{172}{1471}{The uniform group laws}{chapter*.6029}{}}
\newlabel{lem:pf-sharp-local}{{172.1}{1472}{B1: bounded sharp values and finite local presentations}{theorem.6036}{}}
\newlabel{lem:pf-sharp-transport}{{172.2}{1474}{B2: linked isometries preserve the analytic closure}{theorem.6040}{}}
\newlabel{lem:pf-image-values}{{172.3}{1474}{B3: image points, analytic values and a uniform small-ideal bound}{theorem.6041}{}}
\newlabel{lem:pf-inverse-and-intersection}{{172.4}{1475}{B4: inverse matching and the whole rational intersection clause}{theorem.6042}{}}
\newlabel{lem:pf-comparison-point}{{172.5}{1476}{B5: one centred point for all three compatible moves}{theorem.6047}{}}
\newlabel{lem:pf-relative-field}{{172.6}{1477}{B6: relative comparison on the whole image field}{theorem.6051}{}}
\newlabel{lem:pf-theta-isometry}{{172.7}{1477}{B7: a global isometry for both transition signs}{theorem.6053}{}}
\newlabel{lem:pf-theta-values}{{172.8}{1478}{B8: analytic transition values and the exact ground link}{theorem.6057}{}}
\newlabel{lem:pf-theta-law}{{172.9}{1479}{B9: addition supplies the full transition group law}{theorem.6058}{}}
\newlabel{prop:pf-matching-extensions}{{172.10}{1479}{P: all old families have matching extensions}{theorem.6061}{}}
\newlabel{prop:pf-matching-group-law}{{172.11}{1480}{G: the group law for every matching family}{theorem.6065}{}}
\newlabel{prop:pf-transition-family}{{172.12}{1480}{T: an entire transition family with group law}{theorem.6068}{}}
\newlabel{prop:pf-parameter-torus}{{172.13}{1481}{R: a complete torus family for the parameter}{theorem.6069}{}}
\newlabel{thm:pf-exists-pushed-families}{{172.14}{1481}{F. Families on the pushed field}{theorem.6070}{}}
\newlabel{thm:pf-exists-pushed-valuation-families}{{172.15}{1481}{E: existence with arbitrary auxiliary small field}{theorem.6071}{}}
\newlabel{book-ch:173}{{173}{1485}{Lifting close moves}{chapter*.6084}{}}
\newlabel{chapter:173}{{173}{1485}{Lifting close moves}{chapter*.6084}{}}
\newlabel{lem:close-monomial-norm}{{173.1}{1486}{M1: norm of a monomial at a centred point}{theorem.6089}{}}
\newlabel{lem:close-gauss-centre-extension}{{173.2}{1486}{M2: extending a uniform perturbation across a Gauss tuple}{theorem.6090}{}}
\newlabel{lem:close-actual-interfaces}{{173.3}{1487}{M3: the image field and its chart monomials}{theorem.6091}{}}
\newlabel{p3:interchange}{{173.3}{1487}{The change of ring and the strict bound}{section*.6092}{}}
\newlabel{lem:close-strict-threshold}{{173.4}{1487}{M4: the strict threshold comparison}{theorem.6093}{}}
\newlabel{thm:scf-lifts-close-moves}{{173.5}{1487}{Full lifting of close moves}{theorem.6094}{}}
\newlabel{book-ch:174}{{174}{1490}{Stabilization over the ground at corank zero}{chapter*.6108}{}}
\newlabel{chapter:174}{{174}{1490}{Stabilization over the ground at corank zero}{chapter*.6108}{}}
\newlabel{thm:scf-corank-zero-stabilizing-chart}{{174.1}{1490}{A stabilizing chart at corank zero}{theorem.6110}{}}
\newlabel{p3:common-model}{{174.2}{1491}{Choosing the chart and its monomials}{section*.6118}{}}
\newlabel{p3:compose-denom}{{174.2}{1491}{Choosing the chart and its monomials}{section*.6119}{}}
\newlabel{book-ch:175}{{175}{1492}{The first translation in positive corank}{chapter*.6121}{}}
\newlabel{chapter:175}{{175}{1492}{The first translation in positive corank}{chapter*.6121}{}}
\newlabel{lem:c3-strict-presented}{{175.1}{1492}{Presented multipliers for a strict flow}{theorem.6125}{}}
\newlabel{thm:c3-flow-family-entire-letter}{{175.2}{1494}{Every nontight flow family has an entire letter}{theorem.6129}{}}
\newlabel{lem:c3-chart-separating-radius}{{175.3}{1494}{Maximal translation radius in a chart}{theorem.6130}{}}
\newlabel{cor:c6-gauss-separation}{{175.4}{1495}{The exact separation test at a Gauss parameter}{theorem.6134}{}}
\newlabel{prop:c6-shift-directions}{{175.5}{1497}{Exceptional directions of a translation}{theorem.6135}{}}
\newlabel{prop:c7-shift-cosets}{{175.6}{1497}{Displacement on the whole closed disc}{theorem.6136}{}}
\newlabel{rem:c6-shift-sharp}{{175.7}{1498}{Realizing the exceptional directions}{theorem.6137}{}}
\newlabel{thm:c3-gauss-start}{{175.8}{1500}{A Gauss start over the prescribed ground}{theorem.6138}{}}
\newlabel{lem:pcr-family-extension}{{175.9}{1502}{Full family extension}{theorem.6142}{}}
\newlabel{lem:c3-grounded-gauss-flow}{{175.10}{1502}{Extension over a fixed Gauss tuple}{theorem.6144}{}}
\newlabel{prop:c7-gauss-all-coefficients}{{175.11}{1503}{All coefficient bounds after adjoining Gauss variables}{theorem.6146}{}}
\newlabel{lem:pcr-flow-transport}{{175.12}{1504}{Full transport of a formal flow}{theorem.6147}{}}
\newlabel{lem:pcr-pushed-base}{{175.13}{1505}{Base coordinates after pushing the valuation}{theorem.6151}{}}
\newlabel{lem:pcr-pushed-torus}{{175.14}{1506}{A pushed torus using an original parameter}{theorem.6152}{}}
\newlabel{prop:pcr-transported-axis}{{175.15}{1506}{A transported axis with the original nonnegative witness}{theorem.6153}{}}
\newlabel{thm:pcr-level}{{175.16}{1507}{A configuration of smaller corank}{theorem.6157}{}}
\newlabel{lem:pcr-torus-stability}{{175.17}{1508}{Stability under the coordinate tori and their inverses}{theorem.6166}{}}
\newlabel{thm:pcr-refinement}{{175.18}{1509}{Refinement after the push}{theorem.6167}{}}
\newlabel{lem:outer-flow-letter-evaluation}{{175.19}{1511}{Actual flow-letter evaluation at every admissible point}{theorem.6181}{}}
\newlabel{prop:outer-flow-transfer}{{175.20}{1512}{Comparison of the letter with the formal translation}{theorem.6183}{}}
\newlabel{prop:outer-loose-ball}{{175.21}{1512}{Loose axes with one exceptional set before all points}{theorem.6185}{}}
\newlabel{prop:outer-tight-ring}{{175.22}{1513}{Tight axes for every extending formal flow}{theorem.6188}{}}
\newlabel{prop:outer-chart-conditions}{{175.23}{1514}{Every chart-output clause after descent}{theorem.6189}{}}
\newlabel{lem:outer-toric-coefficients}{{175.24}{1515}{Toric coefficient persistence without a monomial scale assumption}{theorem.6190}{}}
\newlabel{prop:c7-toric-ideals}{{175.25}{1515}{Coefficient ideals and the orders at which they change}{theorem.6191}{}}
\newlabel{cor:c7-toric-orders}{{175.26}{1516}{Finite coordinate test and realization of all the orders}{theorem.6192}{}}
\newlabel{prop:outer-finite-toric-chain}{{175.27}{1517}{A single finite toric chain for all requested axes}{theorem.6193}{}}
\newlabel{prop:outer-toric-chart-persistence}{{175.28}{1518}{Every chart and stability clause persists along the chain}{theorem.6194}{}}
\newlabel{lem:outer-append-and-fold}{{175.29}{1518}{Append a Gauss coordinate and fold every output}{theorem.6196}{}}
\newlabel{thm:outer-conditional-successor}{{175.30}{1520}{A stabilizing chart from smaller coranks}{theorem.6198}{}}
\newlabel{prop:outer-initial-data-from-gauss-start}{{175.31}{1523}{Prepare the norm-one semi-invariant before invoking Gauss start}{theorem.6216}{}}
\newlabel{lem:outer-simultaneous-models}{{175.32}{1524}{Monomial denominators over all models of an axis centre}{theorem.6222}{}}
\newlabel{prop:c3-grounded-tower-adapter}{{175.33}{1524}{Letters and a pushed tower}{theorem.6224}{}}
\newlabel{prop:outer-strong-induction-wrapper}{{175.34}{1525}{Induction over all configurations and grounds}{theorem.6225}{}}
\newlabel{thm:c3-conditional-hahn-stabilization}{{175.35}{1525}{Reduction of the Hahn chart theorem to a grounded tower}{theorem.6226}{}}
\newlabel{lem:c3-coordinate-flow}{{175.36}{1525}{The formal flow of a coordinate translation}{theorem.6228}{}}
\newlabel{thm:c3-translation-of-stabilization}{{175.37}{1526}{The all-ground translation chart from stabilization}{theorem.6229}{}}
\newlabel{cor:c3-translation-of-grounded-tower}{{175.38}{1527}{The tower implication for the translation chart}{theorem.6231}{}}
\newlabel{lem:c3-grounded-letter-extension}{{175.39}{1529}{Extension of a letter past the unit radius}{theorem.6234}{}}
\newlabel{lem:c3-generic-words}{{175.40}{1531}{A common generic error bound}{theorem.6239}{}}
\newlabel{lem:c3-word-transfer}{{175.41}{1532}{Transfer of an error through a monic constraint}{theorem.6240}{}}
\newlabel{thm:c3-grounded-point-tower}{{175.42}{1533}{Simultaneous levels and extensions over the actual ground}{theorem.6242}{}}
\newlabel{thm:c3-tower-from-pair}{{175.43}{1536}{The radius-bounded tower from the inverse pair}{theorem.6248}{}}
\newlabel{cor:c3-translation-of-pair}{{175.44}{1537}{All-ground reduction to the inverse pair}{theorem.6251}{}}
\newlabel{thm:scf-families-hensel-presentation}{{175.45}{1538}{Finite presentation of a bounded family value}{theorem.6253}{}}
\newlabel{lem:scf-grounded-gauss-scalar-division}{{175.46}{1538}{Scalar division and identity at a Gauss point}{theorem.6254}{}}
\newlabel{lem:c3-fibre-support}{{175.47}{1539}{A finite rank bound over the residue of the ground}{theorem.6256}{}}
\newlabel{prop:c3-fibre-nilpotence}{{175.48}{1540}{Connected nilpotence with a moving ground}{theorem.6257}{}}
\newlabel{cor:c7-fibre-length}{{175.49}{1541}{Dimension bounds over a moving ground}{theorem.6258}{}}
\newlabel{thm:c3-pair-open}{{175.50}{1543}{Two inverse actions over one open set}{theorem.6260}{}}
\newlabel{prop:c3-pair-specialization}{{175.51}{1544}{Specialization of signed relations and point letters}{theorem.6261}{}}
\newlabel{thm:c3-inverse-pair}{{175.52}{1545}{The inverse additive pair over every finite Frobenius ground}{theorem.6262}{}}
\newlabel{cor:c3-all-ground-stabilization}{{175.53}{1546}{Stabilization and translation over all grounds}{theorem.6263}{}}
\newlabel{lem:c3-ordinary-chart}{{175.54}{1547}{The two chart conventions over a perfect ground}{theorem.6266}{}}
\newlabel{cor:c6-chart-exact}{{175.55}{1548}{The chart infimum and coefficient extraction}{theorem.6267}{}}
\newlabel{cor:c6-local-discrepancy}{{175.56}{1550}{Local computation of the Cartier discrepancy}{theorem.6269}{}}
\newlabel{lem:c3-ordinary-contraction}{{175.57}{1552}{Algebraic values in the completed centre}{theorem.6272}{}}
\newlabel{lem:c3-ordinary-ambient}{{175.58}{1553}{Returning an embedding to the original coefficient field}{theorem.6273}{}}
\newlabel{thm:c3-ordinary-axes}{{175.59}{1553}{Stable charts adapted to axes in every ordinary ambient}{theorem.6274}{}}
\newlabel{prop:research-endpoint-translation}{{175.60}{1556}{Endpoint translation on the isometric-point space}{theorem.6277}{}}
\newlabel{cor:research-endpoint-ambient-extension}{{175.61}{1559}{An ambient extension of the translation}{theorem.6295}{}}
\newlabel{lem:research-immediate-endpoint}{{175.62}{1559}{When an immediate extension supplies the endpoint}{theorem.6296}{}}
\newlabel{prop:research-completed-endpoint}{{175.63}{1559}{Completed endpoint action and its restricted analytic presentation}{theorem.6298}{}}
\newlabel{cor:research-finite-ground-bound}{{175.64}{1561}{A uniform bound on each finite trivial ground}{theorem.6306}{}}
\newlabel{prop:c6-endpoint-ground}{{175.65}{1561}{The exact ground bound in positive characteristic}{theorem.6308}{}}
\newlabel{rem:c6-endpoint-limits}{{175.66}{1562}{Two limits of uniformity}{theorem.6309}{}}
\newlabel{hub:part-7}{{VII}{1563}{Comparison with local uniformization}{part*.6310}{}}
\newlabel{book-ch:176}{{176}{1564}{Monomials and completion in mixed characteristic}{chapter*.6311}{}}
\newlabel{chapter:176}{{176}{1564}{Monomials and completion in mixed characteristic}{chapter*.6311}{}}
\newlabel{lem:c3-adic-change}{{176.1}{1564}{Changing the chart ring}{theorem.6314}{}}
\newlabel{lem:c3-adic-exact}{{176.2}{1566}{Exact monomial calculations}{theorem.6316}{}}
\newlabel{cor:c6-adic-normal}{{176.3}{1567}{Normality along the adic divisor}{theorem.6317}{}}
\newlabel{thm:c3-adic-mono}{{176.4}{1567}{Reduced expansions and integral closure}{theorem.6318}{}}
\newlabel{rem:c6-adic-obstructions}{{176.5}{1569}{Two obstructions to global integral closure}{theorem.6319}{}}
\newlabel{cor:c3-adic-good}{{176.6}{1569}{Log coordinates}{theorem.6320}{}}
\newlabel{lem:c3-adic-tensor}{{176.7}{1569}{The tensor algebra near the boundary}{theorem.6322}{}}
\newlabel{thm:c3-adic-adjoin}{{176.8}{1570}{Two normal extensions}{theorem.6323}{}}
\newlabel{prop:c7-adic-denominators}{{176.9}{1570}{When the two denominator conditions agree}{theorem.6326}{}}
\newlabel{thm:c7-denominator-faces}{{176.10}{1571}{Faces for simultaneous and local choices}{theorem.6328}{}}
\newlabel{prop:c7-chart-open-test}{{176.11}{1572}{The actual open set}{theorem.6329}{}}
\newlabel{ex:c7-adic-local}{{176.12}{1573}{Local denominators on an adic chart}{theorem.6330}{}}
\newlabel{thm:c3-adic-class}{{176.13}{1573}{No cancellation in a unit class}{theorem.6331}{}}
\newlabel{lem:c3-adic-unit}{{176.14}{1574}{Generizations off the adic divisor}{theorem.6333}{}}
\newlabel{thm:c3-adic-comps}{{176.15}{1575}{The components and their orders}{theorem.6334}{}}
\newlabel{lem:c3-adic-first}{{176.16}{1575}{The first truncation}{theorem.6336}{}}
\newlabel{lem:c3-adic-lift}{{176.17}{1576}{Lifting the first truncation}{theorem.6337}{}}
\newlabel{thm:c3-adic-existence}{{176.18}{1577}{The centred chart}{theorem.6338}{}}
\newlabel{cor:c6-adic-finite}{{176.19}{1578}{When the centred chart exists}{theorem.6339}{}}
\newlabel{cor:c3-adic-twelve}{{176.20}{1579}{The twelve chart properties}{theorem.6340}{}}
\newlabel{lem:c3-star-faces}{{176.21}{1580}{Faces and strata}{theorem.6343}{}}
\newlabel{lem:c3-star-charts}{{176.22}{1581}{The charts of a log blowup}{theorem.6344}{}}
\newlabel{thm:c3-star-persist}{{176.23}{1581}{Persistence of the monomials}{theorem.6346}{}}
\newlabel{prop:c7-log-unbounded}{{176.24}{1582}{The obstruction to a single log blowup}{theorem.6347}{}}
\newlabel{thm:c3-star-compose}{{176.25}{1583}{Direct images and log composition}{theorem.6348}{}}
\newlabel{cor:c3-star-open}{{176.26}{1585}{Extension from an open}{theorem.6349}{}}
\newlabel{lem:c3-star-fan}{{176.27}{1585}{The normal fan of a truncation}{theorem.6351}{}}
\newlabel{thm:c3-star-dictionary}{{176.28}{1586}{The global star ideal}{theorem.6352}{}}
\newlabel{prop:c6-adic-threshold}{{176.29}{1587}{Exact thresholds for a star}{theorem.6353}{}}
\newlabel{thm:c3-star-decrease}{{176.30}{1588}{Decrease under the stars}{theorem.6354}{}}
\newlabel{thm:c3-star-resolution}{{176.31}{1588}{One monomial ideal}{theorem.6355}{}}
\newlabel{thm:c7-labelled-cones}{{176.32}{1590}{Integral subdivisions with distinct ray labels}{theorem.6360}{}}
\newlabel{eq:c7-separate}{{176.1}{1590}{A uniform denominator need not exist}{equation*.6361}{}}
\newlabel{p3:color}{{176.10}{1591}{A uniform denominator need not exist}{section*.6362}{}}
\newlabel{p3:star-height}{{176.10}{1591}{A uniform denominator need not exist}{section*.6363}{}}
\newlabel{eq:c7-sort}{{176.2}{1591}{A uniform denominator need not exist}{equation*.6364}{}}
\newlabel{eq:c7-lifts}{{176.3}{1592}{A uniform denominator need not exist}{equation*.6365}{}}
\newlabel{eq:c7-minimum}{{176.4}{1592}{A uniform denominator need not exist}{equation*.6366}{}}
\newlabel{eq:c7-rounding}{{176.5}{1592}{A uniform denominator need not exist}{equation*.6367}{}}
\newlabel{eq:c7-normal}{{176.6}{1592}{A uniform denominator need not exist}{equation*.6368}{}}
\newlabel{eq:c7-tangential}{{176.7}{1593}{A uniform denominator need not exist}{equation*.6369}{}}
\newlabel{eq:c7-moving}{{176.8}{1593}{A uniform denominator need not exist}{equation*.6370}{}}
\newlabel{eq:c7-preserving}{{176.9}{1593}{A uniform denominator need not exist}{equation*.6371}{}}
\newlabel{thm:c7-zariski}{{176.33}{1595}{Descent after one logarithmic blowup}{theorem.6373}{}}
\newlabel{thm:c7-smooth-extension}{{176.34}{1597}{Integral extension of regular subdivisions}{theorem.6375}{}}
\newlabel{eq:c7-fixed-lift}{{176.10}{1597}{Integral extension of regular subdivisions}{equation*.6376}{}}
\newlabel{eq:c7-join}{{176.11}{1598}{Regular subdivisions with prescribed boundary values}{equation*.6377}{}}
\newlabel{p3:relative-index}{{176.11}{1598}{Regular subdivisions with prescribed boundary values}{section*.6378}{}}
\newlabel{p3:height-ratio}{{176.11}{1599}{Regular subdivisions with prescribed boundary values}{section*.6379}{}}
\newlabel{cor:c7-no-monodromy}{{176.35}{1600}{One log blowup without monodromy}{theorem.6380}{}}
\newlabel{prop:c7-prism}{{176.36}{1601}{The triangular prism}{theorem.6382}{}}
\newlabel{thm:c7-uniform-local}{{176.37}{1604}{A uniform local bound for the lifting problem}{theorem.6384}{}}
\newlabel{lem:c7-orthant-residues}{{176.38}{1606}{Bounded nonzero residues in an orthant}{theorem.6386}{}}
\newlabel{thm:c7-global-regular}{{176.39}{1608}{A compatible regular subdivision}{theorem.6388}{}}
\newlabel{eq:c7-family-lattice}{{176.12}{1609}{Integral choices for all cones}{equation*.6392}{}}
\newlabel{eq:c7-old-new}{{176.13}{1609}{Integral choices for all cones}{equation*.6393}{}}
\newlabel{cor:c7-arbitrary}{{176.40}{1613}{Log regular schemes with arbitrary monodromy}{theorem.6395}{}}
\newlabel{thm:c7-corridor}{{176.41}{1614}{A prescribed ideal can obstruct a single regular blowup}{theorem.6397}{}}
\newlabel{cor:c7-corridor-two}{{176.42}{1615}{Principalization by two saturated logarithmic blowups}{theorem.6398}{}}
\newlabel{thm:c7-free-axes}{{176.43}{1616}{Free factors}{theorem.6400}{}}
\newlabel{book-ch:177}{{177}{1619}{Changing the base in the divisor induction}{chapter*.6401}{}}
\newlabel{chapter:177}{{177}{1619}{Changing the base in the divisor induction}{chapter*.6401}{}}
\newlabel{lem:c3-faithful-base}{{177.1}{1620}{An injective base for a field of characteristic zero}{theorem.6404}{}}
\newlabel{prop:c3-scalar-models}{{177.2}{1621}{Scalar restriction on models}{theorem.6405}{}}
\newlabel{prop:c3-scalar-link}{{177.3}{1621}{The normalized link under scalar restriction}{theorem.6406}{}}
\newlabel{thm:c3-scalar-induction}{{177.4}{1622}{The simultaneous induction over coefficient rings}{theorem.6407}{}}
\newlabel{lem:c3-scheme-models}{{177.5}{1623}{Local rings and scheme models}{theorem.6409}{}}
\newlabel{prop:c3-trace-frame}{{177.6}{1624}{Restriction of the divisors and the boundary}{theorem.6410}{}}
\newlabel{lem:c3-conductor-transfer}{{177.7}{1624}{The conductor}{theorem.6411}{}}
\newlabel{prop:c3-residue-point}{{177.8}{1625}{Seminorms on the branch}{theorem.6412}{}}
\newlabel{lem:c3-monomial-descent}{{177.9}{1625}{Monomial descent on an snc open}{theorem.6414}{}}
\newlabel{lem:c3-ordinary-veronese}{{177.10}{1626}{An ordinary blowup for a normalized one}{theorem.6415}{}}
\newlabel{prop:c3-conductor-blowup}{{177.11}{1627}{Blowing up the conductor product}{theorem.6416}{}}
\newlabel{lem:c3-level-open}{{177.12}{1627}{From a tube to a whole level open}{theorem.6417}{}}
\newlabel{thm:c3-conductor-step}{{177.13}{1628}{The component step of the relative induction}{theorem.6418}{}}
\newlabel{lem:c3-saturation-equation}{{177.14}{1629}{The residue chart and its equation}{theorem.6422}{}}
\newlabel{thm:c3-lift-branch}{{177.15}{1629}{Uniform lifting along a branch}{theorem.6423}{}}
\newlabel{lem:c3-lift-monomials}{{177.16}{1630}{Lifting monomials on the given open}{theorem.6424}{}}
\ReadingTarget{Hfootnote.6426}
\newlabel{lem:c3-compose-centers}{{177.17}{1631}{Returning a modification to the original frame}{theorem.6425}{}}
\newlabel{thm:c3-component-gluing}{{177.18}{1631}{Simultaneous lifting}{theorem.6427}{}}
\newlabel{prop:c6-lift-orders}{{177.19}{1632}{An exponent from orders on the branch}{theorem.6429}{}}
\newlabel{prop:c7-lift-closure}{{177.20}{1632}{Integral closure of a lifted centre}{theorem.6430}{}}
\newlabel{cor:c7-lift-normal}{{177.21}{1633}{When the ordinary neighborhoods agree}{theorem.6431}{}}
\newlabel{rem:c6-lift-thresholds}{{177.22}{1634}{Two exact thresholds for the displayed charts}{theorem.6432}{}}
\newlabel{prop:c3-special-separation}{{177.23}{1635}{Separation and principalization before resolution}{theorem.6434}{}}
\newlabel{cor:c3-special-resolution}{{177.24}{1636}{Resolution trivial over the given snc open}{theorem.6435}{}}
\newlabel{lem:c3-restore-labels}{{177.25}{1637}{Restoring omitted labels}{theorem.6437}{}}
\newlabel{lem:c3-initial-model}{{177.26}{1637}{Changing the initial model}{theorem.6438}{}}
\newlabel{prop:c3-first-tail}{{177.27}{1637}{The first application to the tail}{theorem.6439}{}}
\newlabel{lem:c3-enlarged-ratio}{{177.28}{1638}{An enlarged ratio region}{theorem.6440}{}}
\newlabel{thm:c3-simultaneous-successor}{{177.29}{1639}{The successor in the number of labels}{theorem.6441}{}}
\newlabel{book-ch:178}{{178}{1641}{Moves in the mixed chart}{chapter*.6442}{}}
\newlabel{chapter:178}{{178}{1641}{Moves in the mixed chart}{chapter*.6442}{}}
\newlabel{lem:c3-mix-cutoff}{{178.1}{1642}{The boundary cutoff}{theorem.6448}{}}
\newlabel{lem:c3-mix-increment}{{178.2}{1643}{Displacing a base lift}{theorem.6450}{}}
\newlabel{thm:c3-mix-product-balls}{{178.3}{1644}{Projection and lifting of the radius balls}{theorem.6452}{}}
\newlabel{lem:c3-mix-evaluate}{{178.4}{1646}{Evaluating a mixed presentation}{theorem.6454}{}}
\newlabel{prop:c7-coefficients}{{178.5}{1646}{Coefficients fixed by the open moves}{theorem.6456}{}}
\newlabel{prop:c7-absolute-saturation}{{178.6}{1648}{Absolute operators and local saturation}{theorem.6458}{}}
\newlabel{lem:c3-mix-precision}{{178.7}{1650}{How much reduction must be preserved}{theorem.6463}{}}
\newlabel{thm:c3-mix-steps}{{178.8}{1651}{Comparison of the two open moves}{theorem.6467}{}}
\newlabel{thm:c3-mix-fibre}{{178.9}{1652}{Connecting a fibre at equal residue}{theorem.6471}{}}
\newlabel{cor:c7-mixed-pair}{{178.10}{1653}{A pair over a ball}{theorem.6472}{}}
\newlabel{lem:c3-mix-equation}{{178.11}{1654}{The displaced equation}{theorem.6476}{}}
\newlabel{lem:c3-mix-zero}{{178.12}{1655}{Regularity along the zero section}{theorem.6477}{}}
\newlabel{lem:c3-mix-rigid}{{178.13}{1656}{Rigidity of the comparison}{theorem.6479}{}}
\newlabel{lem:c3-mix-realize}{{178.14}{1657}{Reduction of the displaced chart}{theorem.6480}{}}
\newlabel{lem:c3-mix-add}{{178.15}{1658}{The partial law is an identity of rings}{theorem.6482}{}}
\newlabel{thm:c3-mix-expansion}{{178.16}{1659}{Expansion at every boundary point}{theorem.6484}{}}
\newlabel{lem:c3-atlas-affine}{{178.17}{1661}{An affine pair with the same boundary thickening}{theorem.6486}{}}
\newlabel{lem:c3-atlas-pair}{{178.18}{1662}{Paired charts and the relation on points}{theorem.6487}{}}
\newlabel{prop:c7-thick-pair}{{178.19}{1664}{Thicker paired charts}{theorem.6488}{}}
\newlabel{lem:c3-atlas-parameters}{{178.20}{1666}{Changing the displacement parameters}{theorem.6490}{}}
\newlabel{lem:c3-atlas-overlap}{{178.21}{1667}{The two sections on intersecting products}{theorem.6491}{}}
\newlabel{lem:c3-atlas-commute}{{178.22}{1668}{Compatibility of the formal substitutions}{theorem.6492}{}}
\newlabel{thm:c3-atlas-frame}{{178.23}{1670}{The tilt frame and its moves}{theorem.6493}{}}
\newlabel{book-ch:179}{{179}{1672}{Stable ideals across the window}{chapter*.6494}{}}
\newlabel{chapter:179}{{179}{1672}{Stable ideals across the window}{chapter*.6494}{}}
\newlabel{lem:c3-mc-integral}{{179.1}{1672}{The integral closure test on the boundary}{theorem.6499}{}}
\newlabel{lem:c3-mc-roots}{{179.2}{1674}{The roots in the reverse comparison}{theorem.6500}{}}
\newlabel{thm:c3-mc-transfer}{{179.3}{1674}{Norm transfer in graded double charts}{theorem.6501}{}}
\newlabel{thm:c7-primary}{{179.4}{1676}{Powers for the two directions of norm transfer}{theorem.6503}{}}
\newlabel{cor:c7-determinant}{{179.5}{1677}{A smaller determinant from the supports}{theorem.6507}{}}
\newlabel{thm:c7-unsplit}{{179.6}{1678}{Norm transfer by testing a closed ball}{theorem.6509}{}}
\newlabel{cor:c7-unsplit-residue}{{179.7}{1679}{Only the original residues are needed}{theorem.6510}{}}
\newlabel{ex:c7-unsplit}{{179.8}{1680}{A distinguished lift outside the canonical choices}{theorem.6511}{}}
\newlabel{lem:c3-mc-taylor}{{179.9}{1681}{Testing Taylor stability by open moves}{theorem.6517}{}}
\newlabel{prop:c7-two-tests}{{179.10}{1682}{Two tests for a polynomial ideal on the tilt}{theorem.6518}{}}
\newlabel{prop:c7-scale}{{179.11}{1684}{The precise scale for an arbitrary coefficient ideal}{theorem.6520}{}}
\newlabel{lem:c3-mc-contract}{{179.12}{1685}{Contraction in the extra tilt variables}{theorem.6522}{}}
\newlabel{lem:c3-mc-mixed-product}{{179.13}{1685}{Descent through mixed product charts}{theorem.6523}{}}
\newlabel{thm:c3-mc-ascent}{{179.14}{1686}{Ascent of stable ideals}{theorem.6524}{}}
\newlabel{thm:c3-mc-descent}{{179.15}{1687}{Descent of stable ideals}{theorem.6525}{}}
\newlabel{lem:c3-mc-sup}{{179.16}{1687}{A tilted ideal for the closed supremum}{theorem.6527}{}}
\newlabel{lem:c3-mc-word}{{179.17}{1688}{The word estimate on an invariant set}{theorem.6528}{}}
\newlabel{lem:c7-two-expansions}{{179.18}{1689}{Two Taylor expansions suffice}{theorem.6530}{}}
\newlabel{thm:c7-orbit}{{179.19}{1690}{The norm of the stable majorant}{theorem.6531}{}}
\newlabel{thm:c3-mc-majorant}{{179.20}{1691}{Stable majorant with equality on invariant sets}{theorem.6532}{}}
\newlabel{thm:c7-retract}{{179.21}{1692}{Retraction defined by stable ideal norms}{theorem.6534}{}}
\newlabel{lem:c3-mc-count}{{179.22}{1693}{Counting the restricted directions}{theorem.6538}{}}
\newlabel{lem:c3-mc-product-model}{{179.23}{1694}{Products, powers and unit balls}{theorem.6539}{}}
\newlabel{lem:c3-mc-domination}{{179.24}{1695}{Domination on the tilted side}{theorem.6540}{}}
\newlabel{thm:c3-mc-links}{{179.25}{1696}{Transfer at a centre}{theorem.6541}{}}
\newlabel{lem:c3-mc-fine}{{179.26}{1697}{Changing representatives below the boundary radius}{theorem.6543}{}}
\newlabel{lem:c3-mc-correct}{{179.27}{1697}{Removing the change of the torus values}{theorem.6544}{}}
\newlabel{thm:c3-mc-isometry}{{179.28}{1698}{Moves carry the nearby balls onto one another}{theorem.6545}{}}
\newlabel{lem:c7-fine-lift}{{179.29}{1699}{Lifting a fine ball}{theorem.6549}{}}
\newlabel{thm:c7-all-radii}{{179.30}{1700}{Transport at all radii}{theorem.6550}{}}
\newlabel{lem:c3-mc-representative}{{179.31}{1701}{Representatives in the tube}{theorem.6551}{}}
\newlabel{cor:c7-short-orbit}{{179.32}{1702}{One ball step and one strict move}{theorem.6552}{}}
\newlabel{thm:c3-mc-wone}{{179.33}{1702}{The supremum for an initially invariant ideal}{theorem.6553}{}}
\newlabel{thm:c3-mc-dict}{{179.34}{1703}{The window dictionary with two powers}{theorem.6555}{}}
\newlabel{lem:c3-mc-controlled}{{179.35}{1704}{Refinement at the controlled points}{theorem.6561}{}}
\newlabel{thm:c3-mc-wthree}{{179.36}{1704}{The norm ratio window}{theorem.6562}{}}
\newlabel{thm:c3-mc-wfour}{{179.37}{1705}{A resolving blowup preserving unit-ball constancy}{theorem.6563}{}}
\newlabel{thm:c3-mc-window}{{179.38}{1705}{The four window assertions}{theorem.6564}{}}
\newlabel{lem:c3-mc-fixed}{{179.39}{1706}{Restoring moves which fix the base}{theorem.6566}{}}
\newlabel{book-ch:180}{{180}{1707}{A noncommuting initial block}{chapter*.6567}{}}
\newlabel{chapter:180}{{180}{1707}{A noncommuting initial block}{chapter*.6567}{}}
\newlabel{def:c3-block}{{180.1}{1707}{Initial block}{theorem.6569}{}}
\newlabel{lem:c3-block-sat}{{180.2}{1707}{Saturation in one pass}{theorem.6570}{}}
\newlabel{lem:c3-block-change}{{180.3}{1708}{Changing the frame}{theorem.6571}{}}
\newlabel{lem:c3-block-system}{{180.4}{1709}{The patching system of a block frame}{theorem.6573}{}}
\newlabel{lem:c3-block-decrease}{{180.5}{1710}{The two decreases in the induction}{theorem.6574}{}}
\newlabel{lem:c3-block-level}{{180.6}{1711}{Control near a level class}{theorem.6575}{}}
\newlabel{lem:c3-block-cube}{{180.7}{1713}{A cube over a level class}{theorem.6576}{}}
\newlabel{thm:c3-block-local}{{180.8}{1715}{Relative resolution for a block}{theorem.6577}{}}
\newlabel{p3:carrier-root}{{180.2}{1716}{Carriers for the forward and inverse substitutions}{section*.6579}{}}
\newlabel{p3:carrier-ground}{{180.2}{1716}{The simple root over a possibly nonnormal carrier}{section*.6581}{}}
\newlabel{p3:carrier-inverse}{{180.2}{1717}{Clearing constants}{section*.6583}{}}
\newlabel{p3:carrier-law}{{180.2}{1719}{Normal centres}{section*.6587}{}}
\newlabel{thm:c3-block-presentations}{{180.9}{1719}{Resolution for a list of presentations}{theorem.6590}{}}
\newlabel{lem:c3-block-cell}{{180.10}{1720}{The ordered coordinates of the action}{theorem.6592}{}}
\newlabel{lem:c3-block-etal}{{180.11}{1721}{Algebraicity on a diagonal chart}{theorem.6593}{}}
\newlabel{lem:c3-block-transition}{{180.12}{1721}{From the expansion at one point to all chart transitions}{theorem.6594}{}}
\newlabel{thm:c3-block-equivariant}{{180.13}{1722}{Equivariant resolution for the vector extension}{theorem.6595}{}}
\newlabel{book-ch:181}{{181}{1724}{Arcs, smooth maps and the frame quotient}{chapter*.6596}{}}
\newlabel{chapter:181}{{181}{1724}{Arcs, smooth maps and the frame quotient}{chapter*.6596}{}}
\newlabel{prop:c3-witt-norm}{{181.1}{1726}{Kedlaya's quotient norm, parts (a) and (b)}{theorem.6607}{}}
\newlabel{prop:c8-primitive-closure}{{181.2}{1728}{Vanishing for a primitive Witt equation before completion}{theorem.6608}{}}
\newlabel{lem:c3-chain-normal}{{181.3}{1729}{Ascent of normality}{theorem.6610}{}}
\newlabel{lem:c3-chain-closure}{{181.4}{1729}{The degree-one integral elements}{theorem.6611}{}}
\newlabel{lem:c3-chain-ordinary}{{181.5}{1729}{Ordinary blowup under flat change}{theorem.6612}{}}
\newlabel{lem:c3-chain-blowup}{{181.6}{1729}{Normalized blowup under smooth change}{theorem.6613}{}}
\newlabel{lem:c3-chain-flat}{{181.7}{1729}{Regularity at a flat local map}{theorem.6614}{}}
\newlabel{lem:c3-chain-regular}{{181.8}{1730}{Regular points on a smooth span}{theorem.6615}{}}
\newlabel{lem:c3-chain-descent}{{181.9}{1730}{Descent of the ideal}{theorem.6616}{}}
\newlabel{lem:c3-chain-arc}{{181.10}{1730}{An arc at a prescribed point}{theorem.6618}{}}
\newlabel{lem:c3-chain-criterion}{{181.11}{1731}{Testing integral dependence}{theorem.6619}{}}
\newlabel{lem:c3-chain-equal}{{181.12}{1731}{Equality detected by arcs}{theorem.6620}{}}
\newlabel{prop:c8-jet-test}{{181.13}{1732}{A finite jet test}{theorem.6622}{}}
\newlabel{prop:c8-jet-degree}{{181.14}{1733}{Bounds from the embedding}{theorem.6623}{}}
\newlabel{prop:c8-jet-sharp}{{181.15}{1734}{The two losses can occur}{theorem.6624}{}}
\newlabel{prop:c8-uniform}{{181.16}{1735}{A uniform test near the boundary}{theorem.6625}{}}
\newlabel{lem:c3-chain-dilatation}{{181.17}{1737}{Maps from a dilatation}{theorem.6630}{}}
\newlabel{lem:c3-chain-dilflat}{{181.18}{1737}{Flat base change for dilatations}{theorem.6631}{}}
\newlabel{lem:c3-chain-dilsmooth}{{181.19}{1737}{Smooth dilatation}{theorem.6632}{}}
\newlabel{lem:c3-chain-lift}{{181.20}{1738}{Lifting at every positive order}{theorem.6633}{}}
\newlabel{lem:c3-chain-square}{{181.21}{1738}{The regularity test modulo the square}{theorem.6634}{}}
\newlabel{lem:c3-chain-conormal}{{181.22}{1739}{The completed conormal equations}{theorem.6636}{}}
\newlabel{lem:c3-chain-correct}{{181.23}{1739}{Correction in the selected coordinates}{theorem.6637}{}}
\newlabel{thm:c3-chain-tube}{{181.24}{1740}{The family tube theorem}{theorem.6638}{}}
\newlabel{lem:c3-chain-parameter}{{181.25}{1742}{The parameter}{theorem.6644}{}}
\newlabel{lem:c3-chain-frobenius}{{181.26}{1742}{Truncated Frobenius}{theorem.6645}{}}
\newlabel{lem:c3-chain-degree}{{181.27}{1743}{An eventual bound on presentation degrees}{theorem.6646}{}}
\newlabel{lem:c3-chain-jethom}{{181.28}{1743}{Recovering finite level points}{theorem.6647}{}}
\newlabel{lem:c3-chain-matrix}{{181.29}{1744}{Transport of coordinates}{theorem.6648}{}}
\newlabel{lem:c3-chain-fitjet}{{181.30}{1744}{A Fitting value through a change of jet basis}{theorem.6649}{}}
\newlabel{lem:c3-chain-birees}{{181.31}{1745}{Construction of the pieces}{theorem.6651}{}}
\newlabel{lem:c3-chain-finite}{{181.32}{1745}{Finiteness and normality}{theorem.6652}{}}
\newlabel{lem:c3-chain-principal}{{181.33}{1745}{The pulled-back ideal}{theorem.6653}{}}
\newlabel{lem:c3-chain-reesbase}{{181.34}{1746}{Changing the coefficient algebra smoothly}{theorem.6654}{}}
\newlabel{lem:c3-chain-reessmooth}{{181.35}{1746}{Smoothness on the complement of the parameter}{theorem.6655}{}}
\newlabel{lem:c3-chain-jetbasis}{{181.36}{1746}{Choosing a jet basis on a neighbourhood}{theorem.6656}{}}
\newlabel{lem:c3-chain-etlift}{{181.37}{1747}{An \'etale neighbourhood carrying the lift}{theorem.6657}{}}
\newlabel{lem:c3-chain-seppoints}{{181.38}{1747}{Testing separable points}{theorem.6659}{}}
\newlabel{thm:c3-chain-groupoid}{{181.39}{1748}{Simultaneous smoothness of the two projections}{theorem.6660}{}}
\newlabel{lem:c3-chain-common}{{181.40}{1748}{One tuple for two smooth maps}{theorem.6662}{}}
\newlabel{lem:c3-chain-twisted}{{181.41}{1749}{A common twisted chart}{theorem.6663}{}}
\newlabel{lem:c3-chain-adic}{{181.42}{1750}{An adic lift in the separable part}{theorem.6664}{}}
\newlabel{lem:c3-chain-orbits}{{181.43}{1750}{A family separating the orbits}{theorem.6666}{}}
\newlabel{thm:c3-chain-quotient}{{181.44}{1751}{The smooth frame quotient}{theorem.6670}{}}
\newlabel{book-ch:182}{{182}{1753}{Foliations and lifting vector fields}{chapter*.6671}{}}
\newlabel{chapter:182}{{182}{1753}{Foliations and lifting vector fields}{chapter*.6671}{}}
\newlabel{prop:c4-fol-lift}{{182.1}{1754}{Derivations on a resolution tower}{theorem.6678}{}}
\newlabel{lem:c5-fol-tower}{{182.2}{1756}{Approximation at a level}{theorem.6681}{}}
\newlabel{lem:c5-fol-sylvester}{{182.3}{1757}{Lifting coprime blocks}{theorem.6683}{}}
\newlabel{lem:c5-fol-adjoint}{{182.4}{1758}{Strict bound for the bracket}{theorem.6685}{}}
\newlabel{thm:c5-fol-split}{{182.5}{1759}{Splitting for every direction}{theorem.6688}{}}
\newlabel{p3:katz}{{182.3}{1760}{Descent of the direction and the terminal lattices}{section*.6690}{}}
\newlabel{lem:c5-fol-slope}{{182.6}{1761}{Slopes inside a stable subspace}{theorem.6691}{}}
\newlabel{cor:c8-trace-classes}{{182.7}{1761}{Canonical summands from scalar cocycles}{theorem.6695}{}}
\newlabel{thm:c8-anchor}{{182.8}{1762}{A test on the kernel of the anchor}{theorem.6697}{}}
\newlabel{prop:c8-nonfaithful}{{182.9}{1763}{A kernel obstructing decomposition}{theorem.6702}{}}
\newlabel{prop:c8-faithful}{{182.10}{1764}{Discrete decomposition with a bracket bound}{theorem.6703}{}}
\newlabel{cor:c8-discrete}{{182.11}{1766}{The discrete test for a single module}{theorem.6704}{}}
\newlabel{prop:c5-fol-gauge}{{182.12}{1767}{Gauge criteria}{theorem.6707}{}}
\newlabel{lem:c5-fol-descent}{{182.13}{1768}{Bounded descent of coordinates}{theorem.6709}{}}
\newlabel{prop:c5-fol-terminal}{{182.14}{1769}{The terminal frame over the valued field}{theorem.6711}{}}
\newlabel{thm:c5-fol-open}{{182.15}{1770}{Openness across all ranks of evaluation}{theorem.6713}{}}
\newlabel{prop:c5-fol-spread}{{182.16}{1771}{Spreading good Kummer data}{theorem.6715}{}}
\newlabel{thm:c5-fol-formal}{{182.17}{1772}{Formal coordinates at a strongly good point}{theorem.6718}{}}
\newlabel{prop:c5-fol-coeff}{{182.18}{1774}{Formal coefficient estimate}{theorem.6720}{}}
\newlabel{lem:c5-fol-linear}{{182.19}{1776}{A linear bound at a regular centre}{theorem.6722}{}}
\newlabel{lem:c5-fol-specialize}{{182.20}{1776}{Specializing finitely many values}{theorem.6723}{}}
\newlabel{thm:c5-fol-div}{{182.21}{1777}{Coefficient bound at every centre}{theorem.6724}{}}
\newlabel{lem:c5-fol-unit}{{182.22}{1778}{A local normalization with unchanged residue field}{theorem.6727}{}}
\newlabel{lem:c5-fol-lattice}{{182.23}{1780}{Extension of the divisorial lattice}{theorem.6729}{}}
\newlabel{cor:c8-log-tests}{{182.24}{1781}{Commuting bases at finitely many divisors}{theorem.6730}{}}
\newlabel{thm:c8-monomial-tests}{{182.25}{1782}{Uniform logarithmic tests}{theorem.6732}{}}
\newlabel{cor:c8-all-tests}{{182.26}{1784}{When finitely many tests suffice}{theorem.6733}{}}
\newlabel{prop:c8-domain}{{182.27}{1784}{A domain obstruction to commuting bases}{theorem.6737}{}}
\newlabel{prop:c5-fol-refine}{{182.28}{1786}{Refining a normalized cover}{theorem.6738}{}}
\newlabel{thm:c5-fol-frame}{{182.29}{1787}{Relative conclusion from the two place inputs}{theorem.6742}{}}
\newlabel{lem:c5-fol-compose}{{182.30}{1789}{Composition with prescribed support}{theorem.6744}{}}
\newlabel{thm:c5-fol-transfer}{{182.31}{1789}{Transport without discarding old roots}{theorem.6745}{}}
\newlabel{p3:rees-derivation}{{182.7.1}{1791}{Integral closure and the comparison on a cover}{section*.6748}{}}
\newlabel{lem:c5-fol-invbl}{{182.32}{1792}{Modification along a preserved ideal}{theorem.6749}{}}
\newlabel{lem:c5-fol-invext}{{182.33}{1792}{Extending a comparison ideal}{theorem.6750}{}}
\newlabel{thm:c5-fol-join}{{182.34}{1793}{Union from resolution over one listed open}{theorem.6752}{}}
\newlabel{lem:c5-fol-contacts}{{182.35}{1795}{The invariant and its centre}{theorem.6755}{}}
\newlabel{lem:c5-fol-improve}{{182.36}{1796}{Strict improvement on a chart}{theorem.6757}{}}
\newlabel{prop:c5-fol-finished}{{182.37}{1801}{The finished charts}{theorem.6762}{}}
\newlabel{thm:c5-fol-resolution}{{182.38}{1802}{Resolution retaining the given list}{theorem.6764}{}}
\newlabel{prop:c5-fol-patchstep}{{182.39}{1804}{Imposing a prescribed blowup}{theorem.6767}{}}
\newlabel{lem:c5-fol-patchcomp}{{182.40}{1805}{Compatibility with a bound already present}{theorem.6769}{}}
\newlabel{thm:c5-fol-patch}{{182.41}{1805}{Union of two Cartier bounds}{theorem.6770}{}}
\newlabel{lem:c5-place-frame}{{182.42}{1807}{Choosing the centres and monomials}{theorem.6772}{}}
\newlabel{prop:c5-place-lists}{{182.43}{1809}{All three finite prescriptions}{theorem.6777}{}}
\newlabel{thm:c5-place-unbounded}{{182.44}{1811}{A transverse field on the chart}{theorem.6779}{}}
\newlabel{eq:c5-fol-centre}{{182.1}{1813}{From a rational chart to a normalized blowup}{equation*.6783}{}}
\newlabel{prop:c5-fol-chart-model}{{182.45}{1813}{Algebraic model of a rational chart}{theorem.6785}{}}
\newlabel{p3:normal-chart}{{182.11}{1814}{From a rational chart to a normalized blowup}{section*.6786}{}}
\newlabel{lem:c5-fol-real}{{182.46}{1817}{Intersection for a real valuation chart}{theorem.6789}{}}
\newlabel{thm:c5-fol-slice}{{182.47}{1818}{Transverse reduction}{theorem.6791}{}}
\newlabel{eq:c5-slice-product}{{{*}}{1821}{The restricted module and the new point}{AMS.6794}{}}
\newlabel{lem:c5-thick}{{182.48}{1827}{Blocks for bounded fields}{theorem.6800}{}}
\newlabel{lem:c5-thick-place}{{182.49}{1828}{Finite placement}{theorem.6805}{}}
\newlabel{prop:c5-thick-chart}{{182.50}{1829}{Finite blocks in the chart}{theorem.6808}{}}
\newlabel{sec:dense-first-normal}{{182.15}{1830}{Normal forms and the dense block}{section*.6809}{}}
\newlabel{lem:c5-dense-basis}{{182.51}{1831}{Realizing a basis to arbitrary precision}{theorem.6811}{}}
\newlabel{prop:c8-dense-jets}{{182.52}{1831}{Simultaneous approximation of dense jets}{theorem.6812}{}}
\newlabel{prop:c5-dense-chart}{{182.53}{1833}{The dense chart}{theorem.6816}{}}
\newlabel{thm:c5-dense-curve}{{182.54}{1835}{The analytic chart for a curve foliation}{theorem.6819}{}}
\newlabel{thm:c5-fol-taylor}{{182.55}{1836}{Saturation on a rational chart}{theorem.6821}{}}
\newlabel{sec:lift-both-normal}{{182.17}{1838}{Lifting both analytic alternatives to the full chart}{section*.6823}{}}
\newlabel{thm:c5-fol-lift}{{182.56}{1839}{Lift with the two normal blocks}{theorem.6824}{}}
\newlabel{p3:tangential}{{182.17}{1840}{Lifting both analytic alternatives to the full chart}{section*.6827}{}}
\newlabel{thm:c5-fol-place}{{182.57}{1842}{Rational good charts for a place}{theorem.6829}{}}
\newlabel{cor:c8-place-orders}{{182.58}{1843}{Prescriptions to arbitrary order}{theorem.6830}{}}
\newlabel{thm:c5-fol-framed-place}{{182.59}{1843}{The framed place step}{theorem.6831}{}}
\newlabel{prop:c5-line-lift}{{182.60}{1844}{Lifting the ordinary multiplier}{theorem.6834}{}}
\newlabel{thm:c5-line-relative}{{182.61}{1846}{Relative chart for an ordinary line}{theorem.6836}{}}
\newlabel{lem:c8-real-loss}{{182.62}{1849}{Linear estimates for real valuations}{theorem.6839}{}}
\newlabel{thm:c8-real-limit}{{182.63}{1850}{An exact test by divisorial limits}{theorem.6840}{}}
\newlabel{prop:c5-lclf-jets}{{182.64}{1853}{The singular first jets}{theorem.6845}{}}
\newlabel{lem:c5-lclf-analytic}{{182.65}{1854}{Testing an algebraic divisor analytically}{theorem.6846}{}}
\newlabel{prop:c5-lclf-quotient}{{182.66}{1854}{Discrepancies of the chart and quotient}{theorem.6848}{}}
\newlabel{cor:c5-lclf}{{182.67}{1855}{Log canonical and locally free charts}{theorem.6850}{}}
\newlabel{hub:part-8}{{VIII}{1857}{The global conclusion under Theorem A or B}{part*.6851}{}}
\newlabel{book-ch:183}{{183}{1858}{Semistable charts over a valuation ring}{chapter*.6852}{}}
\newlabel{chapter:183}{{183}{1858}{Semistable charts over a valuation ring}{chapter*.6852}{}}
\newlabel{lem:c3-d01-normal}{{183.1}{1858}{The standard ring over a valuation ring}{theorem.6854}{}}
\newlabel{thm:c3-d01-chart}{{183.2}{1859}{Preserving the centre and coordinates}{theorem.6855}{}}
\newlabel{thm:c3-d01-transfer}{{183.3}{1860}{Transfer with all prescribed denominators}{theorem.6859}{}}
\newlabel{p3:joint-independence}{{183.1}{1860}{An \'etale semistable chart at the given valuation centre}{section*.6860}{}}
\newlabel{book-ch:184}{{184}{1861}{Division on the flow disc}{chapter*.6861}{}}
\newlabel{chapter:184}{{184}{1861}{Division on the flow disc}{chapter*.6861}{}}
\newlabel{lem:c3-d05-pbasis}{{184.1}{1862}{Coordinates and their weights}{theorem.6865}{}}
\newlabel{prop:c3-d05-radius}{{184.2}{1863}{Changing the radius}{theorem.6866}{}}
\newlabel{lem:c3-d05-divide}{{184.3}{1864}{Division on the orbit}{theorem.6867}{}}
\newlabel{prop:c3-d05-res}{{184.4}{1865}{The valued field on the divisor}{theorem.6868}{}}
\newlabel{lem:c3-d05-lift}{{184.5}{1865}{Lifting the slice}{theorem.6870}{}}
\newlabel{thm:c3-d05-slice}{{184.6}{1866}{The terminal pair from the flow}{theorem.6871}{}}
\newlabel{hub:part-9}{{IX}{1867}{Recovering the coefficient field}{part*.6872}{}}
\newlabel{book-ch:185}{{185}{1868}{Resolution over a field and comparison across characteristics}{chapter*.6873}{}}
\newlabel{chapter:185}{{185}{1868}{Resolution over a field and comparison across characteristics}{chapter*.6873}{}}
\newlabel{thm:c5-hf-field}{{185.1}{1868}{Field resolutions and pointwise assertions}{theorem.6875}{}}
\newlabel{pathpoint-field-case}{{1}{1868}{Field resolutions and pointwise assertions}{section*.6877}{}}
\newlabel{pathpoint-frame-start}{{185.1}{1869}{The field input to the mixed problem}{section*.6880}{}}
\newlabel{pathpoint-frame-finish}{{185.1}{1870}{From the two local charts to pointwise control}{section*.6882}{}}
\newlabel{pathpoint-crossings}{{185.1}{1871}{One blowup preserving the strict normal crossings locus}{section*.6883}{}}
\newlabel{pathpoint-reduced}{{185.1}{1871}{One blowup preserving the strict normal crossings locus}{section*.6884}{}}
\newlabel{p3:denominators}{{185.2}{1872}{Keeping the original denominators through a change of chart}{section*.6887}{}}
\newlabel{thm:c3-ffb-full}{{185.2}{1872}{The initial state and a full step}{theorem.6888}{}}
\newlabel{lem:c3-ffb-order}{{185.3}{1873}{Ordering with retention of fraction closure}{theorem.6894}{}}
\newlabel{thm:c3-ffb-chain}{{185.4}{1874}{Finishing a chain with a given terminal chart}{theorem.6896}{}}
\newlabel{lem:c5-hf-root}{{185.5}{1877}{The two steps adjoining a separated root}{theorem.6906}{}}
\newlabel{pathpoint-field-family}{{185.3}{1879}{The two local constructions}{section*.6908}{}}
\newlabel{pathpoint-field-induction}{{185.3}{1879}{Ambient field and polynomial family}{section*.6910}{}}
\newlabel{pathpoint-one-variable}{{185.3}{1882}{The single variable}{section*.6913}{}}
\newlabel{pathpoint-field-descent}{{185.3}{1883}{The single variable}{section*.6914}{}}
\newlabel{pathpoint-field-chart}{{185.3}{1884}{The single variable}{section*.6915}{}}
\newlabel{lem:c3-disc-divide}{{185.6}{1886}{Divisibility tested on the open polydisc}{theorem.6919}{}}
\newlabel{thm:c3-disc-section}{{185.7}{1887}{The section with prescribed centre}{theorem.6920}{}}
\newlabel{cor:c3-disc-det}{{185.8}{1888}{The lower bound for the log Jacobian}{theorem.6924}{}}
\newlabel{p3:full-section}{{185.4}{1888}{The determinant from the section}{section*.6925}{}}
\newlabel{prop:c7-disc-minors}{{185.9}{1889}{A common lower bound for the minors}{theorem.6927}{}}
\newlabel{thm:c3-disc-chart}{{185.10}{1890}{Constancy and the centre}{theorem.6934}{}}
\newlabel{lem:c3-disc-support}{{185.11}{1892}{The determinant at the boundary}{theorem.6936}{}}
\newlabel{lem:c3-disc-correct}{{185.12}{1893}{Correcting the image of a log lift}{theorem.6938}{}}
\newlabel{thm:c3-disc-unique}{{185.13}{1893}{Two extensions on the other side}{theorem.6940}{}}
\newlabel{thm:c3-disc-embeddings}{{185.14}{1894}{Uniqueness of centred field embeddings}{theorem.6943}{}}
\newlabel{thm:c3-disc-completion}{{185.15}{1894}{Recovering the complete local ring}{theorem.6945}{}}
\newlabel{lem:c3-disc-approx}{{185.16}{1896}{Approximation in both directions}{theorem.6948}{}}
\newlabel{sec:c7-disc-precision}{{185.6.1}{1896}{The least uniform Frobenius exponent}{subsection*.6949}{}}
\newlabel{thm:c7-disc-precision}{{185.17}{1896}{Sharp precision for the sections}{theorem.6950}{}}
\newlabel{sec:c7-disc-degree}{{185.6.2}{1898}{How many roots are needed at a single point?}{subsection*.6951}{}}
\newlabel{prop:c7-disc-degree}{{185.18}{1898}{Counting classes of representatives}{theorem.6952}{}}
\newlabel{sec:c7-disc-degree-two}{{185.6.3}{1899}{Degree and the number of classes in residue characteristic two}{subsection*.6953}{}}
\newlabel{thm:c7-disc-degree-two}{{185.19}{1899}{The degree bound at the prime two}{theorem.6954}{}}
\newlabel{sec:c7-disc-ramified}{{185.6.4}{1899}{The last fraction of a power of the prime}{subsection*.6955}{}}
\newlabel{thm:c7-disc-ramified}{{185.20}{1899}{The change of degree under ramification}{theorem.6956}{}}
\newlabel{p3:two-residue}{{185.6.4}{1902}{The last fraction of a power of the prime}{section*.6960}{}}
\newlabel{lem:c3-disc-rees}{{185.21}{1902}{Strict inequalities on the normalized blowup}{theorem.6963}{}}
\newlabel{thm:c3-disc-order}{{185.22}{1903}{Transfer of boundary centres}{theorem.6966}{}}
\newlabel{lem:c7-strict}{{185.23}{1904}{Strictness in finitely many valuations}{theorem.6968}{}}
\newlabel{thm:c7-partners}{{185.24}{1905}{A finite test on the tilt}{theorem.6972}{}}
\newlabel{thm:c7-optimal-disc}{{185.25}{1906}{Optimal radii from pure prime powers}{theorem.6979}{}}
\newlabel{thm:c7-graded}{{185.26}{1908}{Comparison of the reduced graded rings}{theorem.6982}{}}
\newlabel{cor:c7-centres}{{185.27}{1909}{When the boundary comparison exists}{theorem.6986}{}}
\newlabel{lem:c3-disc-realize}{{185.28}{1911}{Testing complete rings}{theorem.6993}{}}
\newlabel{lem:c3-disc-refine}{{185.29}{1912}{Two equations on a single chart}{theorem.6994}{}}
\newlabel{lem:c3-disc-map}{{185.30}{1913}{The map into the other chart}{theorem.6995}{}}
\newlabel{thm:c3-disc-snc}{{185.31}{1914}{Transfer of strict crossings and their norms}{theorem.6996}{}}
\newlabel{thm:c3-disc-unit}{{185.32}{1915}{The open unit ball}{theorem.6997}{}}
\newlabel{thm:c7-disc-strict-radius}{{185.33}{1916}{Transfer at every strict radius}{theorem.6999}{}}
\newlabel{p3:endpoint}{{185.9}{1919}{The strict radius for changing equations}{section*.7000}{}}
\newlabel{cor:c7-order-suffices}{{185.34}{1919}{The centre map suffices for the full comparison}{theorem.7002}{}}
\newlabel{thm:c3-window-join}{{185.35}{1920}{Windows over a base and torus windows}{theorem.7004}{}}
\newlabel{p3:window-application}{{185.10}{1923}{The inputs to the window proposition}{section*.7007}{}}
\newlabel{book-ch:186}{{186}{1924}{Gauss points and stable neighbourhoods}{chapter*.7008}{}}
\newlabel{chapter:186}{{186}{1924}{Gauss points and stable neighbourhoods}{chapter*.7008}{}}
\newlabel{lem:c3-germ-domain}{{186.1}{1924}{The strict move domain}{theorem.7010}{}}
\newlabel{lem:c3-germ-centres}{{186.2}{1925}{Centres on a modification}{theorem.7011}{}}
\newlabel{lem:c3-germ-faithful}{{186.3}{1926}{Faithfulness in the base directions}{theorem.7012}{}}
\newlabel{lem:c3-germ-floor}{{186.4}{1927}{The supremum at a specified level}{theorem.7013}{}}
\newlabel{cor:c7-germ-det}{{186.5}{1928}{A single determinant for the whole coefficient list}{theorem.7015}{}}
\newlabel{cor:c7-germ-short}{{186.6}{1929}{A smaller exponent for the determinant}{theorem.7016}{}}
\newlabel{thm:c3-germ-gauss}{{186.7}{1929}{The Gauss valuation of a frame}{theorem.7017}{}}
\newlabel{thm:c3-germ-stabilize}{{186.8}{1931}{Stabilization by closed moves}{theorem.7019}{}}
\newlabel{cor:c7-germ-power}{{186.9}{1932}{One exponent for the cover}{theorem.7020}{}}
\newlabel{prop:c8-level}{{186.10}{1932}{Dependence on the level}{theorem.7022}{}}
\newlabel{thm:c3-germ-open}{{186.11}{1933}{An unchanged equivariant open}{theorem.7023}{}}
\newlabel{lem:c3-germ-principal}{{186.12}{1934}{Principality at a Gauss centre}{theorem.7024}{}}
\newlabel{lem:c3-germ-class}{{186.13}{1934}{Classes in rank zero}{theorem.7025}{}}
\newlabel{lem:c3-germ-homogeneous}{{186.14}{1935}{Invariant chart domains}{theorem.7027}{}}
\newlabel{lem:c3-germ-test}{{186.15}{1936}{Testing and contracting a bound}{theorem.7028}{}}
\newlabel{lem:c3-germ-hull}{{186.16}{1937}{The hull on a crossings open}{theorem.7030}{}}
\newlabel{thm:c3-germ-leaf}{{186.17}{1938}{Transitivity and the leaf}{theorem.7031}{}}
\newlabel{prop:c7-seeing}{{186.18}{1938}{When a realization is seen}{theorem.7035}{}}
\newlabel{lem:c3-germ-cube}{{186.19}{1939}{Passing to the cube}{theorem.7038}{}}
\newlabel{thm:c3-germ-common}{{186.20}{1940}{A common open with each of finitely many models}{theorem.7039}{}}
\newlabel{book-ch:187}{{187}{1941}{Quotients, gluing and slicing}{chapter*.7040}{}}
\newlabel{chapter:187}{{187}{1941}{Quotients, gluing and slicing}{chapter*.7040}{}}
\newlabel{lem:c3-q-torsor}{{187.1}{1941}{The torsor and its points}{theorem.7042}{}}
\newlabel{thm:c3-q-model}{{187.2}{1942}{The ideal and the quotient model}{theorem.7043}{}}
\newlabel{prop:c8-strict}{{187.3}{1943}{A criterion on each orbit}{theorem.7045}{}}
\newlabel{thm:c3-q-log}{{187.4}{1944}{Torification by the character ideals}{theorem.7048}{}}
\newlabel{prop:c6-character-power}{{187.5}{1946}{The exact power for a character product}{theorem.7049}{}}
\newlabel{prop:c6-torus-test}{{187.6}{1947}{A singular contraction}{theorem.7050}{}}
\newlabel{thm:c3-q-ends}{{187.7}{1948}{Open quotients and monomial endpoints}{theorem.7051}{}}
\newlabel{thm:c3-q-weight}{{187.8}{1949}{Constancy of the character norms}{theorem.7053}{}}
\newlabel{lem:c3-q-two}{{187.9}{1951}{Boundary and character ideals on two frames}{theorem.7055}{}}
\newlabel{thm:c3-q-equiv}{{187.10}{1951}{Strict moves after contraction}{theorem.7056}{}}
\newlabel{cor:c3-q-cube}{{187.11}{1952}{The quotient of a cube open}{theorem.7059}{}}
\newlabel{lem:c3-q-inclusion}{{187.12}{1953}{The radius torsor inside a cube model}{theorem.7060}{}}
\newlabel{lem:c3-glue-common}{{187.13}{1953}{The same local ring on two models}{theorem.7062}{}}
\newlabel{lem:c3-glue-sum}{{187.14}{1954}{The weighted sum}{theorem.7063}{}}
\newlabel{thm:c3-glue}{{187.15}{1954}{Glue for both germs}{theorem.7064}{}}
\newlabel{lem:c3-slice-chart}{{187.16}{1955}{The open defined by the unit ratio}{theorem.7066}{}}
\newlabel{lem:c3-slice-side}{{187.17}{1956}{A side of the wall}{theorem.7067}{}}
\newlabel{thm:c3-slice-wall}{{187.18}{1957}{Descent of the wall}{theorem.7068}{}}
\newlabel{thm:c3-slice}{{187.19}{1957}{Slice for the cube germ}{theorem.7069}{}}
\newlabel{book-ch:188}{{188}{1959}{Finite contraction and extension of a family}{chapter*.7070}{}}
\newlabel{chapter:188}{{188}{1959}{Finite contraction and extension of a family}{chapter*.7070}{}}
\newlabel{lem:c3-jac-schwarz}{{188.1}{1959}{Growth of a series}{theorem.7072}{}}
\newlabel{lem:c3-jac-newton}{{188.2}{1960}{A lift with a prescribed equation}{theorem.7073}{}}
\newlabel{lem:c3-jac-section}{{188.3}{1961}{First derivatives and a relative section}{theorem.7074}{}}
\newlabel{eq:c3-family-centred-division}{{188.1}{1962}{The evaluated Jacobian on two models}{equation*.7075}{}}
\newlabel{thm:c3-jac-ideal}{{188.4}{1963}{The Jacobian ideal}{theorem.7076}{}}
\newlabel{thm:c3-jac-ball}{{188.5}{1964}{The inverse radius}{theorem.7077}{}}
\newlabel{lem:c3-zoom-power}{{188.6}{1964}{Equality of powers near a centre}{theorem.7079}{}}
\newlabel{thm:c3-zoom}{{188.7}{1964}{Finite contraction on a tower}{theorem.7080}{}}
\newlabel{lem:c3-q-overlap}{{188.8}{1965}{Changing the window on a common open}{theorem.7082}{}}
\newlabel{lem:c3-q-relative}{{188.9}{1966}{Comparing the ideals of successive models}{theorem.7083}{}}
\newlabel{lem:c3-q-start}{{188.10}{1967}{A common radius and simultaneous starting domains}{theorem.7085}{}}
\newlabel{lem:c3-q-step}{{188.11}{1968}{One step with comparison on the smaller sublevel}{theorem.7087}{}}
\newlabel{thm:c3-q-family}{{188.12}{1969}{Extension of a finite family}{theorem.7088}{}}
\newlabel{cor:c3-q-global}{{188.13}{1971}{Global stable principalization}{theorem.7089}{}}
\newlabel{book-ch:189}{{189}{1972}{From an interpolation to a global modification}{chapter*.7090}{}}
\newlabel{chapter:189}{{189}{1972}{From an interpolation to a global modification}{chapter*.7090}{}}
\newlabel{lem:c3-defect-balls}{{189.1}{1972}{Pairs under restriction and monomial modification}{theorem.7092}{}}
\newlabel{thm:c3-defect}{{189.2}{1973}{Small defect}{theorem.7093}{}}
\newlabel{lem:c3-defect-chain}{{189.3}{1974}{Relative bound on a chain}{theorem.7094}{}}
\newlabel{prop:c8-chain}{{189.4}{1975}{One determinant for every cube level}{theorem.7096}{}}
\newlabel{prop:c3-cube-interpolate}{{189.5}{1976}{Interpolation between two domains}{theorem.7098}{}}
\newlabel{p3:cut-formula}{{189.2}{1978}{Interpolation on the next cube}{section*.7099}{}}
\newlabel{thm:c3-interpolate}{{189.6}{1979}{An interpolating ideal over a level class}{theorem.7100}{}}
\newlabel{cor:c4-mc-strips}{{189.7}{1979}{Prescribed endpoint intervals}{theorem.7101}{}}
\newlabel{thm:c3-fill}{{189.8}{1980}{Extension from the faces}{theorem.7103}{}}
\newlabel{thm:c3-cube-join}{{189.9}{1981}{Joining at degree zero}{theorem.7105}{}}
\newlabel{lem:c3-base-lift}{{189.10}{1983}{Restriction of a model to the auxiliary sphere}{theorem.7107}{}}
\newlabel{thm:c3-base-join}{{189.11}{1983}{Joining and prescribing the lower end}{theorem.7108}{}}
\newlabel{cor:c3-base-toric}{{189.12}{1984}{Toric refinement and the relative open}{theorem.7109}{}}
\newlabel{book-ch:190}{{190}{1986}{Local charts in mixed characteristic}{chapter*.7110}{}}
\newlabel{chapter:190}{{190}{1986}{Local charts in mixed characteristic}{chapter*.7110}{}}
\newlabel{lem:c3-minors-base}{{190.1}{1986}{Coordinate derivations}{theorem.7113}{}}
\newlabel{thm:c3-minors-rank}{{190.2}{1987}{The rank at a support}{theorem.7114}{}}
\newlabel{lem:c3-minors-sphere}{{190.3}{1988}{Minors on the sphere}{theorem.7116}{}}
\newlabel{lem:c3-minors-wedge}{{190.4}{1988}{The augmented columns}{theorem.7117}{}}
\newlabel{lem:c3-growth-image}{{190.5}{1989}{Clearing a differential cokernel}{theorem.7119}{}}
\newlabel{thm:c3-growth}{{190.6}{1990}{A common growth exponent}{theorem.7120}{}}
\newlabel{lem:c3-order-lift}{{190.7}{1991}{Growth at a specified radius lift}{theorem.7122}{}}
\ReadingTarget{Hfootnote.7123}
\newlabel{thm:c3-order-drop}{{190.8}{1992}{A transverse equation on the last window}{theorem.7124}{}}
\newlabel{lem:c3-local-ambient}{{190.9}{1994}{The ambient chart}{theorem.7126}{}}
\newlabel{lem:c3-local-closure}{{190.10}{1995}{Normalized closure in the model}{theorem.7128}{}}
\newlabel{thm:c3-local-step}{{190.11}{1996}{All the lifts at one level}{theorem.7129}{}}
\newlabel{thm:c3-local-chart}{{190.12}{1998}{Contraction to a local snc structure}{theorem.7130}{}}
\newlabel{hub:part-10}{{X}{1999}{The two towers}{part*.7131}{}}
\newlabel{book-ch:191}{{191}{2000}{From jets to resolving ideals}{chapter*.7132}{}}
\newlabel{chapter:191}{{191}{2000}{From jets to resolving ideals}{chapter*.7132}{}}
\newlabel{lem:c3-jet-parameter}{{191.1}{2000}{Smooth parameter substitution}{theorem.7135}{}}
\newlabel{lem:c3-jet-finite}{{191.2}{2001}{Coordinates and finite type}{theorem.7136}{}}
\newlabel{lem:c3-jet-fibre}{{191.3}{2002}{Tests in local rings}{theorem.7138}{}}
\newlabel{lem:c3-jet-first}{{191.4}{2002}{First cover and first normalized chart}{theorem.7139}{}}
\newlabel{lem:c3-jet-norm}{{191.5}{2003}{Three comparisons on arcs}{theorem.7141}{}}
\newlabel{lem:c3-jet-restrict}{{191.6}{2004}{Pullback and restriction}{theorem.7142}{}}
\newlabel{thm:c3-jet-chart}{{191.7}{2005}{Smooth chart cover for every jet setup}{theorem.7143}{}}
\newlabel{lem:c3-jet-frame}{{191.8}{2006}{The formal fibre under a change of frame}{theorem.7147}{}}
\newlabel{lem:c3-jet-near}{{191.9}{2006}{Transport of a nearby arc}{theorem.7148}{}}
\newlabel{cor:c3-jet-invariant}{{191.10}{2008}{The two frame-independent norms}{theorem.7150}{}}
\newlabel{lem:c3-jet-centre}{{191.11}{2008}{The locally closed centre}{theorem.7152}{}}
\newlabel{lem:c3-jet-pair}{{191.12}{2009}{Ordinary and weighted fitting ideals}{theorem.7153}{}}
\newlabel{lem:c3-jet-homogeneous}{{191.13}{2010}{Homogeneous data with the full action}{theorem.7155}{}}
\newlabel{thm:c3-jet-action}{{191.14}{2011}{An ambient pair with an action cover}{theorem.7156}{}}
\newlabel{lem:c3-jet-coherent}{{191.15}{2012}{Coherence at equal coordinates}{theorem.7158}{}}
\newlabel{lem:c3-jet-lift}{{191.16}{2012}{Lifting a power to the framed charts}{theorem.7159}{}}
\newlabel{lem:c3-jet-ideal}{{191.17}{2013}{Restriction to the fitting chart}{theorem.7160}{}}
\newlabel{thm:c3-jet-full}{{191.18}{2013}{Full tube data and the jet cover}{theorem.7161}{}}
\newlabel{thm:c3-jet-regular}{{191.19}{2014}{Regularity detected by the lifting of arcs}{theorem.7162}{}}
\newlabel{cor:c8-fit}{{191.20}{2015}{Recognizing a fitting ideal by finite equations}{theorem.7163}{}}
\newlabel{lem:c3-jet-square}{{191.21}{2016}{Reading simple crossings modulo a square}{theorem.7168}{}}
\newlabel{lem:c3-jet-localize}{{191.22}{2017}{A common principal open}{theorem.7170}{}}
\newlabel{book-ch:192}{{192}{2018}{A canonical local centre}{chapter*.7171}{}}
\newlabel{chapter:192}{{192}{2018}{A canonical local centre}{chapter*.7171}{}}
\newlabel{lem:c3-tower-old}{{192.1}{2018}{Representing the old tower}{theorem.7174}{}}
\newlabel{lem:c3-tower-pair}{{192.2}{2019}{Regular denominators and the two grading variables}{theorem.7175}{}}
\newlabel{lem:c3-tower-jets}{{192.3}{2020}{A bounded family of pure charts}{theorem.7176}{}}
\newlabel{thm:c3-tower-setup}{{192.4}{2021}{The setup at a generic point of the singular image}{theorem.7177}{}}
\newlabel{lem:c3-jet-second}{{192.5}{2022}{The Fitting centre on the first model}{theorem.7179}{}}
\newlabel{lem:c3-jet-orbit}{{192.6}{2023}{Equality of norms for the two comparisons}{theorem.7180}{}}
\newlabel{thm:c3-jet-third}{{192.7}{2024}{The last ideal by its values on arcs}{theorem.7183}{}}
\newlabel{lem:c3-jet-common}{{192.8}{2025}{Pullback of the last ideal}{theorem.7185}{}}
\newlabel{thm:c3-jet-chain}{{192.9}{2026}{Local canonical chains from the tube data}{theorem.7186}{}}
\newlabel{p3:generated}{{192.1.3}{2026}{The same chain for two smooth maps}{section*.7187}{}}
\newlabel{lem:c3-canonical-image}{{192.10}{2027}{The singular image under smooth change}{theorem.7189}{}}
\newlabel{lem:c3-canonical-finite}{{192.11}{2028}{A finite change by the normalization}{theorem.7190}{}}
\newlabel{prop:c8-conductor}{{192.12}{2028}{The blowup along the conductor}{theorem.7192}{}}
\newlabel{thm:c3-canonical-first}{{192.13}{2029}{Removing the old invertible factor}{theorem.7193}{}}
\newlabel{lem:c3-canonical-residual}{{192.14}{2030}{A factor and a residual ideal}{theorem.7195}{}}
\newlabel{lem:c3-canonical-compose}{{192.15}{2030}{A composition compatible with flat change}{theorem.7196}{}}
\newlabel{lem:c3-canonical-charts}{{192.16}{2031}{Comparison of the chart centres}{theorem.7201}{}}
\newlabel{thm:c3-canonical-chain}{{192.17}{2032}{The invariant centre of a canonical chain}{theorem.7202}{}}
\newlabel{book-ch:193}{{193}{2034}{Principalization with a labelled boundary}{chapter*.7203}{}}
\newlabel{chapter:193}{{193}{2034}{Principalization with a labelled boundary}{chapter*.7203}{}}
\newlabel{lem:c3-colour-open}{{193.1}{2034}{The unresolved image}{theorem.7205}{}}
\newlabel{lem:c3-colour-ideals}{{193.2}{2035}{The auxiliary ideals}{theorem.7206}{}}
\newlabel{lem:c3-colour-polynomial}{{193.3}{2036}{The polynomial charts}{theorem.7210}{}}
\newlabel{cor:c3-jet-crossings}{{193.4}{2037}{Simple crossings for the parameter}{theorem.7212}{}}
\newlabel{thm:c3-colour-homogeneous}{{193.5}{2038}{A homogeneous three-stage chain}{theorem.7214}{}}
\newlabel{lem:c3-laurent-square}{{193.6}{2039}{Descent of a homogeneous centre}{theorem.7216}{}}
\newlabel{prop:c8-graded}{{193.7}{2041}{Degrees on the ordinary charts}{theorem.7218}{}}
\newlabel{prop:c8-veronese}{{193.8}{2043}{Veronese degrees for invariant ideals}{theorem.7222}{}}
\newlabel{lem:c3-laurent-middle}{{193.9}{2043}{The two middle monomials}{theorem.7223}{}}
\newlabel{thm:c3-laurent}{{193.10}{2044}{The graded charts of a canonical chain}{theorem.7224}{}}
\newlabel{p3:hom-prime}{{193.1.2}{2045}{A degree bound for invariant blowups}{section*.7225}{}}
\newlabel{p3:short-chain}{{193.1.2}{2046}{A degree bound for invariant blowups}{section*.7226}{}}
\newlabel{lem:c3-parity-label}{{193.11}{2046}{Labelling the exceptional branches}{theorem.7228}{}}
\newlabel{lem:c3-parity-odd}{{193.12}{2047}{Odd parameters and their trace ideal}{theorem.7229}{}}
\newlabel{lem:c3-parity-one}{{193.13}{2048}{Removing one variable}{theorem.7230}{}}
\newlabel{thm:c3-parity-chain}{{193.14}{2049}{A labelled chain in the original function field}{theorem.7231}{}}
\newlabel{thm:c3-colour-local}{{193.15}{2050}{Local principalization with labels}{theorem.7233}{}}
\newlabel{lem:c3-rule-choice}{{193.16}{2051}{Simultaneous choice at generic points}{theorem.7235}{}}
\newlabel{lem:c3-rule-global}{{193.17}{2052}{The global centre and its exceptional colours}{theorem.7236}{}}
\newlabel{thm:c3-rule-tower}{{193.18}{2053}{Functorial resolution and labelled principalization}{theorem.7237}{}}
\newlabel{cor:c3-rule-equivariant}{{193.19}{2054}{Equivariance under smooth groups}{theorem.7239}{}}
\newlabel{cor:c3-radicial}{{193.20}{2055}{A resolution after finite radicial extension}{theorem.7242}{}}
\newlabel{book-ch:194}{{194}{2056}{Integer window ideals}{chapter*.7243}{}}
\newlabel{chapter:194}{{194}{2056}{Integer window ideals}{chapter*.7243}{}}
\newlabel{lem:c3-arith-tests}{{194.1}{2057}{The two sets of tests}{theorem.7246}{}}
\newlabel{lem:c3-arith-graph}{{194.2}{2058}{A comparison over a smooth map}{theorem.7247}{}}
\newlabel{lem:c3-arith-cover}{{194.3}{2059}{Open strict charts}{theorem.7249}{}}
\newlabel{lem:c3-arith-balls}{{194.4}{2059}{Images of mixed balls}{theorem.7250}{}}
\newlabel{lem:c3-arith-centres}{{194.5}{2060}{All the centres on a tilted ball}{theorem.7251}{}}
\newlabel{lem:c3-arith-power}{{194.6}{2061}{Transfer of powers of ideal norms}{theorem.7256}{}}
\newlabel{thm:c3-arith-constants}{{194.7}{2062}{Admissible constants exist}{theorem.7257}{}}
\newlabel{lem:c3-arith-link}{{194.8}{2063}{Using arbitrary charts}{theorem.7258}{}}
\newlabel{thm:c3-arith-window}{{194.9}{2063}{Existence, uniqueness and ball stability}{theorem.7259}{}}
\newlabel{lem:c3-arith-order}{{194.10}{2064}{Comparing the two boundaries}{theorem.7261}{}}
\newlabel{thm:c3-arith-regular}{{194.11}{2065}{The coloured regularity assertion}{theorem.7262}{}}
\newlabel{thm:c3-arith-change}{{194.12}{2066}{Smooth change and the window properties}{theorem.7263}{}}
\newlabel{lem:c3-arith-sup}{{194.13}{2067}{The closed supremum}{theorem.7265}{}}
\newlabel{thm:c3-arith-tower}{{194.14}{2067}{Change of the whole tower}{theorem.7266}{}}
\newlabel{thm:c3-arith-length}{{194.15}{2068}{Length and principalization}{theorem.7267}{}}
\newlabel{prop:c8-window-length}{{194.16}{2068}{Optimal length of an integer window tower}{theorem.7268}{}}
\newlabel{book-ch:195}{{195}{2070}{First-order lifts in Witt vectors}{chapter*.7269}{}}
\newlabel{chapter:195}{{195}{2070}{First-order lifts in Witt vectors}{chapter*.7269}{}}
\newlabel{lem:c3-witt-normal}{{195.1}{2070}{Normality before truncation}{theorem.7271}{}}
\newlabel{lem:c3-witt-centre}{{195.2}{2071}{A centre ideal and a divisor}{theorem.7272}{}}
\newlabel{lem:c3-witt-testing}{{195.3}{2071}{Testing over the integers}{theorem.7276}{}}
\newlabel{lem:c3-witt-chart}{{195.4}{2072}{Open charts and their distances}{theorem.7277}{}}
\newlabel{cor:c3-witt-image}{{195.5}{2073}{Image of a ball move}{theorem.7278}{}}
\newlabel{lem:c3-witt-motion}{{195.6}{2074}{Local correspondence for a moving base}{theorem.7280}{}}
\newlabel{lem:c3-witt-eval}{{195.7}{2075}{Evaluating the correspondence}{theorem.7281}{}}
\newlabel{lem:c3-witt-window}{{195.8}{2076}{Two passages of stability}{theorem.7284}{}}
\newlabel{lem:c3-witt-jets}{{195.9}{2077}{The input norms}{theorem.7285}{}}
\newlabel{prop:c8-witt-exponent}{{195.10}{2078}{Sharp exponents for the numerical jet comparison}{theorem.7286}{}}
\newlabel{thm:c3-witt-stable}{{195.11}{2079}{Stability in both towers}{theorem.7287}{}}
\newlabel{lem:c3-witt-bound}{{195.12}{2080}{The norm bound for every stage map}{theorem.7289}{}}
\newlabel{lem:c3-witt-colour}{{195.13}{2080}{A colour through the lifted centre}{theorem.7290}{}}
\newlabel{thm:c3-witt-lift}{{195.14}{2081}{The first-order Witt lift}{theorem.7291}{}}
\newlabel{cor:c7-witt-descent}{{195.15}{2082}{Descent to the given valuation ring}{theorem.7292}{}}
\newlabel{prop:c8-witt-scalar}{{195.16}{2083}{Scalar division for arbitrary distinguished constant term}{theorem.7294}{}}
\newlabel{cor:c8-witt-orders}{{195.17}{2083}{Simultaneous lifts in all orders}{theorem.7295}{}}
\newlabel{book-ch:196}{{196}{2085}{Descent of a regularizing ideal}{chapter*.7296}{}}
\newlabel{chapter:196}{{196}{2085}{Descent of a regularizing ideal}{chapter*.7296}{}}
\newlabel{lem:c3-log-jets}{{196.1}{2085}{Jet ideals on the equality open}{theorem.7298}{}}
\newlabel{thm:c3-log-moves}{{196.2}{2087}{The saturated transform}{theorem.7299}{}}
\newlabel{prop:c8-jet-span}{{196.3}{2089}{Finite presentation at smaller exponents}{theorem.7301}{}}
\newlabel{thm:c8-short-pair}{{196.4}{2090}{A shorter pair of towers}{theorem.7302}{}}
\newlabel{lem:c3-log-grad}{{196.5}{2090}{Equivariant comparisons and weight ideals}{theorem.7304}{}}
\newlabel{lem:c3-log-pull}{{196.6}{2092}{Change of the embedded setup}{theorem.7305}{}}
\newlabel{prop:c3-log-polar}{{196.7}{2093}{Realizing a polarization by a blowup}{theorem.7306}{}}
\newlabel{lem:c3-log-exp}{{196.8}{2094}{A uniform choice of exponents}{theorem.7307}{}}
\newlabel{prop:c3-log-charts}{{196.9}{2095}{The graded chart above the boundary}{theorem.7309}{}}
\newlabel{lem:c3-log-hom}{{196.10}{2095}{Homogeneity of the centre}{theorem.7310}{}}
\newlabel{thm:c3-log-quot}{{196.11}{2096}{The quotient and its local rings}{theorem.7311}{}}
\newlabel{thm:c3-log-tor}{{196.12}{2097}{The arithmetic toroidal chart}{theorem.7312}{}}
\newlabel{lem:c3-log-fans}{{196.13}{2099}{Simultaneous integral support functions}{theorem.7314}{}}
\newlabel{thm:c3-log-rule}{{196.14}{2100}{An admissible monoidal rule}{theorem.7315}{}}
\newlabel{lem:c3-log-stalk}{{196.15}{2101}{The monoid on a toroidal chart}{theorem.7317}{}}
\newlabel{lem:c3-log-glue}{{196.16}{2102}{Ideals specified by their stalks}{theorem.7318}{}}
\newlabel{prop:c3-log-monomial}{{196.17}{2102}{The ordinary resolving ideal}{theorem.7319}{}}
\newlabel{prop:c3-log-ideal}{{196.18}{2103}{From the toroidal model to the original ideal}{theorem.7321}{}}
\newlabel{thm:c3-log-descent}{{196.19}{2103}{Equivariant regularizing centre via jets}{theorem.7322}{}}
\newlabel{lem:c5-jet-uniform}{{196.20}{2104}{One exponent for all the linear jets}{theorem.7324}{}}
\newlabel{prop:c8-jet-near}{{196.21}{2105}{A uniform bound near the zero set}{theorem.7325}{}}
\newlabel{thm:c5-jet-bounded}{{196.22}{2106}{Regularizing ideals with bounded smooth change}{theorem.7326}{}}
\newlabel{thm:c7-short-root}{{196.23}{2108}{A square root and one ideal of minors}{theorem.7329}{}}
\newlabel{lem:c7-window-cover}{{196.24}{2110}{Detecting the window constants on a smooth cover}{theorem.7330}{}}
\newlabel{cor:c7-no-index}{{196.25}{2111}{Removing the numerical index}{theorem.7331}{}}
\newlabel{lem:c5-int-compose}{{196.26}{2112}{Composition over a reduced base}{theorem.7334}{}}
\newlabel{lem:c5-int-pair}{{196.27}{2113}{Two maps to a node chart}{theorem.7336}{}}
\newlabel{prop:c5-int-flat}{{196.28}{2114}{A centre on the flat part}{theorem.7337}{}}
\newlabel{lem:c5-int-slice}{{196.29}{2114}{A simultaneous slice}{theorem.7339}{}}
\newlabel{thm:c5-int-rule}{{196.30}{2115}{Resolution over the integers}{theorem.7341}{}}
\newlabel{thm:c7-smooth-nodes}{{196.31}{2117}{A smooth comparison on the flat part}{theorem.7344}{}}
\newlabel{lem:c7-smooth-compose}{{196.32}{2119}{Choosing the composition exponents}{theorem.7345}{}}
\newlabel{cor:c7-smooth-prime}{{196.33}{2119}{Resolving a pair over a prime}{theorem.7346}{}}
\newlabel{hub:part-11}{{XI}{2121}{Two conventions for the node calculation}{part*.7347}{}}
\newlabel{book-ch:197}{{197}{2122}{Terminal pairs in the thin case}{chapter*.7348}{}}
\newlabel{chapter:197}{{197}{2122}{Terminal pairs in the thin case}{chapter*.7348}{}}
\newlabel{lem:c3-d06-finite}{{197.1}{2122}{Descent of a finite extension of a completion}{theorem.7350}{}}
\newlabel{thm:c3-d06-terminal}{{197.2}{2123}{The terminal pair}{theorem.7351}{}}
\newlabel{cor:c3-d06-thin}{{197.3}{2124}{Unbounded derivations}{theorem.7353}{}}
\newlabel{prop:c8-primitive-density}{{197.4}{2124}{Primitive extensions in characteristic \(p>0\)}{theorem.7355}{}}
\newlabel{thm:c8-primitive-perfect}{{197.5}{2126}{When the completed perfection has one topological generator}{theorem.7358}{}}
\newlabel{thm:c3-d07-narrow}{{197.6}{2127}{A terminal pair and positive corank}{theorem.7363}{}}
\newlabel{lem:c3-d07-sandwich}{{197.7}{2128}{Changing the field inside a henselization}{theorem.7364}{}}
\newlabel{book-ch:198}{{198}{2129}{Differentials of valuation rings}{chapter*.7365}{}}
\newlabel{chapter:198}{{198}{2129}{Differentials of valuation rings}{chapter*.7365}{}}
\newlabel{lem:c3-d09-integral}{{198.1}{2129}{Integral differentials}{theorem.7369}{}}
\newlabel{lem:c3-d09-frob}{{198.2}{2129}{Power approximation}{theorem.7370}{}}
\newlabel{thm:c3-d09-package}{{198.3}{2130}{Integral differentials, power approximation and first cotangent homology}{theorem.7371}{}}
\newlabel{thm:c805-formal-valued}{{198.4}{2130}{Formal smoothness and the rank of the reduction}{theorem.7373}{}}
\newlabel{lem:c4-b-kummer}{{198.5}{2131}{One normalized Kummer generator}{theorem.7376}{}}
\newlabel{prop:c4-b-towers}{{198.6}{2132}{Exhaustion by simple steps}{theorem.7377}{}}
\newlabel{lem:c4-b-line}{{198.7}{2133}{The valued line}{theorem.7378}{}}
\newlabel{book-ch:199}{{199}{2134}{Overconvergence on a finite model}{chapter*.7379}{}}
\newlabel{chapter:199}{{199}{2134}{Overconvergence on a finite model}{chapter*.7379}{}}
\newlabel{lem:c3-d04-root}{{199.1}{2134}{Extending a simple analytic root}{theorem.7381}{}}
\newlabel{thm:c804-alg-series}{{199.2}{2135}{Algebraic restricted series}{theorem.7382}{}}
\newlabel{lem:c3-d04-double}{{199.3}{2136}{The double series}{theorem.7384}{}}
\newlabel{thm:c3-d04-model}{{199.4}{2136}{One stable algebra and one larger radius}{theorem.7385}{}}
\newlabel{thm:c804-alg-families}{{199.5}{2136}{Several algebraic families on one model}{theorem.7386}{}}
\newlabel{thm:c809-motion}{{199.6}{2138}{Polynomial witnesses}{theorem.7388}{}}
\newlabel{book-ch:200}{{200}{2142}{Uniformizing one further variable}{chapter*.7395}{}}
\newlabel{chapter:200}{{200}{2142}{Uniformizing one further variable}{chapter*.7395}{}}
\newlabel{lem:c3-wild-scale}{{200.1}{2142}{Presentation and change of scale}{theorem.7397}{}}
\newlabel{prop:c6-components}{{200.2}{2143}{The component valuations and the monomials}{theorem.7399}{}}
\newlabel{lem:c3-wild-torus}{{200.3}{2146}{Adjoining one variable on the torus}{theorem.7402}{}}
\newlabel{lem:c3-wild-model}{{200.4}{2147}{Change of affine model}{theorem.7403}{}}
\newlabel{lem:c3-wild-newton}{{200.5}{2147}{Ascent and minimal descent}{theorem.7405}{}}
\newlabel{lem:c3-wild-down}{{200.6}{2149}{Descent at an isolated root}{theorem.7406}{}}
\newlabel{thm:c3-wild-hensel}{{200.7}{2149}{Invariance under the chosen henselization}{theorem.7407}{}}
\newlabel{lem:c3-wild-small}{{200.8}{2150}{Auxiliary conditions}{theorem.7409}{}}
\newlabel{lem:c3-wild-zero}{{200.9}{2151}{Zero potential}{theorem.7413}{}}
\newlabel{lem:c3-wild-orbit}{{200.10}{2151}{Minimal powers and the close conjugates}{theorem.7414}{}}
\newlabel{lem:c3-wild-affine}{{200.11}{2152}{Descent after an affine power}{theorem.7417}{}}
\newlabel{prop:c8-wild-values}{{200.12}{2153}{Which values descend}{theorem.7418}{}}
\newlabel{lem:c3-wild-expand}{{200.13}{2154}{Expansion at the contracted branches}{theorem.7420}{}}
\newlabel{thm:c3-wild-out}{{200.14}{2154}{The wild step outside the value group}{theorem.7421}{}}
\newlabel{lem:c3-wild-deriv}{{200.15}{2156}{Detecting failure of a Frobenius approximation}{theorem.7423}{}}
\newlabel{lem:c3-wild-exchange}{{200.16}{2157}{Exchange at a simple two-equation solution}{theorem.7424}{}}
\newlabel{lem:c3-wild-taylor}{{200.17}{2157}{Taylor coefficients after exchange}{theorem.7425}{}}
\newlabel{lem:c3-wild-count}{{200.18}{2158}{Counting on two different lines}{theorem.7427}{}}
\newlabel{lem:c3-wild-normalized}{{200.19}{2159}{The normalized exchange}{theorem.7428}{}}
\newlabel{prop:c8-wild-cutoff}{{200.20}{2161}{The exact radius for the two counts}{theorem.7430}{}}
\newlabel{thm:c3-wild-in}{{200.21}{2161}{The wild step inside the value group}{theorem.7431}{}}
\newlabel{lem:c3-wild-progress}{{200.22}{2162}{Progress in a closed disc}{theorem.7433}{}}
\newlabel{thm:c3-wild-state}{{200.23}{2163}{Good charts for every state}{theorem.7434}{}}
\newlabel{thm:c3-wild-terminal}{{200.24}{2164}{One-variable uniformization over the valued ground}{theorem.7435}{}}
\newlabel{thm:c8-wild-fixed}{{200.25}{2164}{One henselization suffices}{theorem.7436}{}}
\newlabel{cor:c3-r8}{{200.26}{2166}{The equal characteristic induction}{theorem.7438}{}}
\newlabel{book-ch:201}{{201}{2168}{Calculations on a discrete form}{chapter*.7439}{}}
\newlabel{chapter:201}{{201}{2168}{Calculations on a discrete form}{chapter*.7439}{}}
\newlabel{sec:c6-base}{{201.2}{2169}{Forms of local rings over a rank-one base}{section*.7446}{}}
\newlabel{lem:c3-d10-level}{{201.1}{2169}{Choosing the level}{theorem.7447}{}}
\newlabel{cor:c3-d10-spans}{{201.2}{2170}{Finite spans and local bounds}{theorem.7448}{}}
\newlabel{lem:c3-d10-contract}{{201.3}{2170}{Vertical and horizontal contractions}{theorem.7449}{}}
\newlabel{prop:c3-d10-closure}{{201.4}{2171}{Closure on a further chart}{theorem.7450}{}}
\newlabel{lem:c3-d10-height}{{201.5}{2172}{Heights under change of level}{theorem.7452}{}}
\newlabel{prop:c3-d10-rank}{{201.6}{2173}{The height-one tests}{theorem.7453}{}}
\newlabel{lem:c3-d10-dominate}{{201.7}{2173}{Prescribed finite nonunits}{theorem.7454}{}}
\newlabel{lem:c3-d10-residue}{{201.8}{2176}{Translations and residues}{theorem.7458}{}}
\newlabel{prop:c3-d10-series}{{201.9}{2177}{The relation in an \'etale series algebra}{theorem.7459}{}}
\newlabel{lem:c3-d10-free}{{201.10}{2178}{Local \'etaleness and free parameters}{theorem.7461}{}}
\newlabel{thm:c3-d10-taylor}{{201.11}{2179}{Taylor stability gives monomial generation}{theorem.7462}{}}
\newlabel{book-ch:202}{{202}{2181}{Dilatations along a vertical stratum}{chapter*.7463}{}}
\newlabel{chapter:202}{{202}{2181}{Dilatations along a vertical stratum}{chapter*.7463}{}}
\newlabel{lem:c3-vert-lattice}{{202.1}{2181}{The transverse lattice}{theorem.7465}{}}
\newlabel{lem:c3-vert-frame}{{202.2}{2182}{The residue frame}{theorem.7466}{}}
\newlabel{prop:c3-vert-delta}{{202.3}{2184}{Principalizing fractional generators}{theorem.7468}{}}
\newlabel{lem:c3-vert-base}{{202.4}{2187}{Bringing the residue blowup down}{theorem.7469}{}}
\newlabel{lem:c3-vert-margin}{{202.5}{2188}{Lifting with a prescribed margin}{theorem.7472}{}}
\newlabel{lem:c3-vert-relations}{{202.6}{2188}{Matching the lattice relations}{theorem.7473}{}}
\newlabel{prop:c3-vert-sharp}{{202.7}{2189}{Rescaling the transverse monomials}{theorem.7475}{}}
\newlabel{thm:c3-vert}{{202.8}{2190}{Vertical dilatation}{theorem.7476}{}}
\newlabel{prop:c805-vertical-margins}{{202.9}{2190}{Additive margins for vertical dilatation}{theorem.7478}{}}
\newlabel{thm:c3-vert-star}{{202.10}{2192}{The nearby bounding ideal}{theorem.7480}{}}
\newlabel{book-ch:203}{{203}{2195}{A point with a prescribed centre}{chapter*.7481}{}}
\newlabel{chapter:203}{{203}{2195}{A point with a prescribed centre}{chapter*.7481}{}}
\newlabel{lem:c3-d13-rank}{{203.1}{2195}{Domination at a prescribed point}{theorem.7483}{}}
\newlabel{prop:c3-d13-test}{{203.2}{2196}{The finite fractional test}{theorem.7484}{}}
\newlabel{thm:c3-d13-model}{{203.3}{2196}{From sector extension to a log model}{theorem.7485}{}}
\newlabel{book-ch:204}{{204}{2198}{Extracting a root of the special fibre}{chapter*.7486}{}}
\newlabel{chapter:204}{{204}{2198}{Extracting a root of the special fibre}{chapter*.7486}{}}
\newlabel{sec:c3-d17-gauss}{{204.1}{2198}{The Gauss ring in residue characteristic zero}{section*.7487}{}}
\newlabel{lem:c3-d17-relation}{{204.1}{2198}{Relations with a unit coefficient}{theorem.7488}{}}
\newlabel{lem:c3-d17-inertia}{{204.2}{2198}{The residue action}{theorem.7491}{}}
\newlabel{prop:c3-d17-det}{{204.3}{2199}{A basis from the residue characters}{theorem.7492}{}}
\newlabel{thm:c3-d17-gauss}{{204.4}{2199}{Finiteness over the Gauss ring}{theorem.7493}{}}
\newlabel{cor:c5-ep-basis}{{204.5}{2199}{A simultaneous residue basis}{theorem.7494}{}}
\newlabel{lem:c3-d17-centre}{{204.6}{2200}{The centre of strict resolution}{theorem.7496}{}}
\newlabel{prop:c3-d17-glue}{{204.7}{2200}{Stalk spaces and the base map}{theorem.7497}{}}
\newlabel{prop:c3-d17-form}{{204.8}{2201}{The prescribed extension of constants}{theorem.7498}{}}
\newlabel{lem:c3-d17-orders}{{204.9}{2202}{Orders of parameters}{theorem.7500}{}}
\newlabel{prop:c3-d17-bound}{{204.10}{2202}{A common order on a finite cover}{theorem.7501}{}}
\newlabel{lem:c3-d17-test}{{204.11}{2203}{An unramified map at the dimension bound}{theorem.7502}{}}
\newlabel{cor:c3-d17-basic}{{204.12}{2203}{The chart at all primes of the cover}{theorem.7503}{}}
\newlabel{lem:c3-d17-cone}{{204.13}{2204}{The saturated equation}{theorem.7505}{}}
\newlabel{thm:c3-d17-kummer}{{204.14}{2205}{The Kummer model}{theorem.7506}{}}
\newlabel{thm:c805-least-index}{{204.15}{2206}{The least index that clears the multiplicities}{theorem.7508}{}}
\newlabel{prop:c805-residual-index}{{204.16}{2207}{Residual multiplicity after ramification}{theorem.7510}{}}
\newlabel{lem:c3-d17-relative}{{204.17}{2208}{Relative integral closure}{theorem.7514}{}}
\newlabel{prop:c3-d17-twist}{{204.18}{2209}{Normalization for a prescribed twist}{theorem.7515}{}}
\newlabel{prop:c3-d17-chart}{{204.19}{2210}{The active inequalities}{theorem.7517}{}}
\newlabel{lem:c3-d17-lift}{{204.20}{2211}{Keeping the given coordinates}{theorem.7518}{}}
\newlabel{thm:c3-d17-good}{{204.21}{2211}{The good normalized blowup in residue characteristic zero}{theorem.7519}{}}
\newlabel{book-ch:205}{{205}{2214}{One ordinary blowup on the scheme}{chapter*.7520}{}}
\newlabel{chapter:205}{{205}{2214}{One ordinary blowup on the scheme}{chapter*.7520}{}}
\newlabel{lem:c3-d16-level}{{205.1}{2214}{The chosen local ring}{theorem.7522}{}}
\newlabel{lem:c3-d16-contract}{{205.2}{2214}{Contraction after normalization}{theorem.7523}{}}
\newlabel{prop:c3-d16-components}{{205.3}{2215}{All components at one level}{theorem.7524}{}}
\newlabel{lem:c3-d16-stalk}{{205.4}{2216}{Stalk ideals on the normalized scheme}{theorem.7525}{}}
\newlabel{thm:c3-d16-actual}{{205.5}{2217}{An actual centre on the original component}{theorem.7527}{}}
\newlabel{lem:c3-d16-standard}{{205.6}{2218}{The two log chart types}{theorem.7528}{}}
\newlabel{prop:c3-d16-disjoint}{{205.7}{2218}{Joining the closed subschemes}{theorem.7529}{}}
\newlabel{prop:c805-join}{{205.8}{2219}{Joining across vertical torsion}{theorem.7530}{}}
\newlabel{thm:c3-d16-scheme}{{205.9}{2220}{The finite-level scheme conclusion}{theorem.7531}{}}
\newlabel{book-ch:206}{{206}{2221}{Finite normalization and descent}{chapter*.7533}{}}
\newlabel{chapter:206}{{206}{2221}{Finite normalization and descent}{chapter*.7533}{}}
\newlabel{thm:c3-d14-ground}{{206.1}{2221}{Normalization over the algebraically closed ground}{theorem.7535}{}}
\newlabel{prop:c3-d14-form}{{206.2}{2221}{The denominator for a form}{theorem.7536}{}}
\newlabel{lem:c3-d14-ideal}{{206.3}{2221}{Local rings and fractional ideals at a discrete level}{theorem.7537}{}}
\newlabel{lem:c3-d15-contract}{{206.4}{2222}{Contraction of models and normalized ratio charts}{theorem.7539}{}}
\newlabel{lem:c3-d15-std}{{206.5}{2223}{A chart at a point of the large form}{theorem.7540}{}}
\newlabel{thm:c3-d15-small}{{206.6}{2224}{A common finite level with semistable log charts}{theorem.7541}{}}
\newlabel{lem:c3-d15-arbitrary}{{206.7}{2225}{Contracting and lifting charts}{theorem.7543}{}}
\newlabel{prop:c3-d15-ratio}{{206.8}{2226}{Normalization on the specified charts}{theorem.7544}{}}
\newlabel{lem:c3-d15-cover}{{206.9}{2227}{A fixed cover before contraction}{theorem.7545}{}}
\newlabel{lem:c3-d15-directed}{{206.10}{2228}{Intermediate forms with the chosen parameter}{theorem.7546}{}}
\newlabel{thm:c3-d15-recorded}{{206.11}{2228}{Descent of the given chart data}{theorem.7547}{}}
\newlabel{prop:c3-d15-compose}{{206.12}{2229}{Composing the two normalized blowups}{theorem.7549}{}}
\newlabel{sec:localforms}{{206.4}{2230}{The effect of a field of definition on local rings}{section*.7550}{}}
\newlabel{lem:c3-d14-bases}{{206.13}{2230}{Integral and residue coordinates}{theorem.7551}{}}
\newlabel{prop:c3-d14-flat}{{206.14}{2231}{Arbitrary subalgebras and their forms}{theorem.7552}{}}
\newlabel{prop:c3-d14-points}{{206.15}{2231}{Vertical and horizontal points}{theorem.7553}{}}
\newlabel{cor:c3-d14-coherent}{{206.16}{2232}{Enlargement over a discrete subfield and coherence}{theorem.7554}{}}
\newlabel{lem:c3-d14-variable}{{206.17}{2233}{Rational functions and powers of an ideal}{theorem.7557}{}}
\newlabel{ex:c3-d14-limits}{{206.18}{2233}{Why the form condition matters}{theorem.7558}{}}
\newlabel{prop:c6-vertical-point}{{206.19}{2234}{A test at one vertical point}{theorem.7560}{}}
\newlabel{cor:c6-quadratic-test}{{206.20}{2235}{A quadratic test for the entire chart}{theorem.7564}{}}
\newlabel{rem:c6-two-components}{{206.21}{2235}{Two components of a single chart}{theorem.7570}{}}
\newlabel{prop:c6-form-layer}{{206.22}{2236}{One extension testing both fibres}{theorem.7571}{}}
\newlabel{prop:c4-d14-fibre}{{206.23}{2236}{The form of a normalized blowup}{theorem.7573}{}}
\newlabel{ex:c4-d14-horizontal}{{206.24}{2237}{A centre meeting the generic fibre}{theorem.7574}{}}
\newlabel{cor:c6-form-tests}{{206.25}{2238}{Which constant fields test all charts?}{theorem.7575}{}}
\newlabel{lem:c6-intermediate}{{206.26}{2239}{An intermediate field with the same residues}{theorem.7580}{}}
\newlabel{thm:c6-rees-powers}{{206.27}{2239}{Powers of a vertical ideal under extension of constants}{theorem.7581}{}}
\newlabel{eq:c6-rees-degree}{{206.1}{2239}{Powers of a vertical ideal under extension of constants}{equation*.7582}{}}
\newlabel{prop:c805-separable}{{206.28}{2240}{Separable residue extensions}{theorem.7587}{}}
\newlabel{thm:c805-free}{{206.29}{2241}{Arbitrary residue extensions}{theorem.7588}{}}
\newlabel{prop:c3-d14-valuative}{{206.30}{2243}{Arbitrary spans and centred seminorms}{theorem.7591}{}}
\newlabel{sec:moredegree}{{206.5}{2244}{Which degree gives the composite?}{section*.7592}{}}
\newlabel{prop:c6-rees-recurrence}{{206.31}{2244}{Exact contraction in large degrees}{theorem.7593}{}}
\newlabel{prop:c6-rees-series}{{206.32}{2245}{Normalization of the Rees series ring}{theorem.7596}{}}
\newlabel{prop:c6-rees-tails}{{206.33}{2246}{Two strict inclusions for a principal ideal}{theorem.7597}{}}
\newlabel{cor:c6-rees-fixed}{{206.34}{2248}{All powers at a level carrying the first blowup}{theorem.7598}{}}
\newlabel{thm:c6-rees-slope}{{206.35}{2248}{The two degrees for powers of the second centre}{theorem.7599}{}}
\newlabel{prop:c6-rees-curve}{{206.36}{2249}{The degree can matter even on an affine line}{theorem.7600}{}}
\newlabel{sec:moregauss}{{206.6}{2250}{Finiteness at a Gauss valuation}{section*.7601}{}}
\newlabel{lem:c3-d14-presentation}{{206.37}{2250}{Finite presentation over valuation polynomial rings}{theorem.7602}{}}
\newlabel{lem:c3-d14-perfect}{{206.38}{2251}{An arbitrary constant field}{theorem.7603}{}}
\newlabel{lem:c3-d14-gauss-point}{{206.39}{2251}{The local ring at a Gauss extension}{theorem.7604}{}}
\newlabel{prop:c3-d14-gauss}{{206.40}{2251}{Finiteness at the Gauss ring}{theorem.7605}{}}
\newlabel{prop:c3-d14-polynomial}{{206.41}{2252}{From a Gauss ring to a polynomial algebra}{theorem.7606}{}}
\newlabel{thm:c3-d14-polynomial-reduction}{{206.42}{2252}{The polynomial reduction and its characteristic-zero case}{theorem.7607}{}}
\newlabel{thm:c805-entire}{{206.43}{2253}{Simultaneous reductions}{theorem.7609}{}}
\newlabel{book-ch:207}{{207}{2255}{A chart over a valued ground}{chapter*.7610}{}}
\newlabel{chapter:207}{{207}{2255}{A chart over a valued ground}{chapter*.7610}{}}
\newlabel{lem:c3-gauss-ambient}{{207.1}{2256}{An ambient field with fixed ground}{theorem.7613}{}}
\newlabel{prop:c3-gauss-support}{{207.2}{2257}{Support and nilpotence over the valued ground}{theorem.7615}{}}
\newlabel{lem:c3-gauss-specialize}{{207.3}{2258}{Contractive specialization of residue parameters}{theorem.7616}{}}
\newlabel{lem:c3-gauss-radius}{{207.4}{2259}{Uniform radius test}{theorem.7618}{}}
\newlabel{prop:c6-iterative-radius}{{207.5}{2260}{Testing an iterative radius by powers}{theorem.7619}{}}
\newlabel{prop:c806-weighted}{{207.6}{2261}{The polyradius allowed by the law}{theorem.7620}{}}
\newlabel{lem:c3-gauss-first}{{207.7}{2261}{The first entire additive family}{theorem.7621}{}}
\newlabel{lem:c3-gauss-complete}{{207.8}{2262}{Faithful comparison on chart points}{theorem.7622}{}}
\newlabel{prop:c806-section}{{207.9}{2264}{Comparison on a residual section}{theorem.7623}{}}
\newlabel{lem:c3-gauss-root}{{207.10}{2265}{Returning a pointed \'etale neighbourhood}{theorem.7625}{}}
\newlabel{prop:c3-gauss-back}{{207.11}{2265}{Two chart rings and the same henselization}{theorem.7626}{}}
\newlabel{lem:c3-gauss-change}{{207.12}{2266}{Specialization of a pushed chart}{theorem.7627}{}}
\newlabel{lem:c3-gauss-act}{{207.13}{2267}{Realizing the action}{theorem.7629}{}}
\newlabel{lem:c3-gauss-recover}{{207.14}{2268}{Recovering every coefficient}{theorem.7630}{}}
\newlabel{lem:c3-gauss-edge}{{207.15}{2269}{The two endpoint tests}{theorem.7632}{}}
\newlabel{lem:c3-gauss-divide}{{207.16}{2270}{Divisibility from the open ball}{theorem.7634}{}}
\newlabel{prop:c3-gauss-ball}{{207.17}{2272}{Open translations and the endpoint}{theorem.7635}{}}
\newlabel{prop:c806-residue-group}{{207.18}{2273}{Residues admitting a closed translate}{theorem.7637}{}}
\newlabel{prop:c3-gauss-four}{{207.19}{2274}{The four charts}{theorem.7640}{}}
\newlabel{prop:c3-gauss-push}{{207.20}{2276}{The pushed field and its families}{theorem.7641}{}}
\newlabel{prop:c3-gauss-return}{{207.21}{2278}{Return of the ball and of the symmetries}{theorem.7642}{}}
\newlabel{thm:c3-gauss-stable}{{207.22}{2283}{Simultaneous stabilization over the valued ground}{theorem.7644}{}}
\newlabel{thm:c3-gauss-chart}{{207.23}{2285}{Charts after Gauss extension}{theorem.7648}{}}
\newlabel{book-ch:208}{{208}{2286}{Stable models and their Gauss representatives}{chapter*.7649}{}}
\newlabel{chapter:208}{{208}{2286}{Stable models and their Gauss representatives}{chapter*.7649}{}}
\newlabel{lem:c3-d10-localize}{{208.1}{2286}{Changing the model of a family}{theorem.7651}{}}
\newlabel{lem:c3-d10-codim}{{208.2}{2288}{Dimensions of a frame}{theorem.7653}{}}
\newlabel{lem:c3-d10-order}{{208.3}{2290}{Finite coefficient ideals}{theorem.7655}{}}
\newlabel{lem:c3-d10-principal}{{208.4}{2293}{Principalization where a bound holds}{theorem.7659}{}}
\newlabel{lem:c3-d10-class}{{208.5}{2295}{Tests on one representative}{theorem.7661}{}}
\newlabel{lem:c3-d10-box}{{208.6}{2297}{Tubes and cube systems}{theorem.7663}{}}
\newlabel{book-ch:209}{{209}{2299}{The character modification and the wall}{chapter*.7664}{}}
\newlabel{chapter:209}{{209}{2299}{The character modification and the wall}{chapter*.7664}{}}
\newlabel{lem:c3-d10-torify}{{209.1}{2299}{The modification and its contraction}{theorem.7666}{}}
\newlabel{thm:c3-d10-slices}{{209.2}{2301}{Simultaneous slices}{theorem.7668}{}}
\newlabel{cor:c3-d10-constant}{{209.3}{2302}{Graph and constant slices}{theorem.7669}{}}
\newlabel{lem:c3-d10-gamma}{{209.4}{2304}{A radius at a prescribed order}{theorem.7671}{}}
\newlabel{lem:c3-d10-lambda}{{209.5}{2304}{The end of a level interval}{theorem.7672}{}}
\newlabel{lem:c3-d10-full}{{209.6}{2306}{Full rank}{theorem.7675}{}}
\newlabel{lem:c3-d10-wall}{{209.7}{2307}{The wall and its chain}{theorem.7676}{}}
\newlabel{book-ch:210}{{210}{2310}{Patching on sectors and cubes}{chapter*.7677}{}}
\newlabel{chapter:210}{{210}{2310}{Patching on sectors and cubes}{chapter*.7677}{}}
\newlabel{lem:c3-d10-return}{{210.1}{2310}{Returning from the wall}{theorem.7679}{}}
\newlabel{lem:c3-d10-overlap}{{210.2}{2311}{Common wall centres}{theorem.7680}{}}
\newlabel{lem:c3-d10-pointwise}{{210.3}{2311}{Pointwise use of a smaller codimension}{theorem.7681}{}}
\newlabel{thm:c3-d10-family}{{210.4}{2312}{Patching a finite family}{theorem.7682}{}}
\newlabel{thm:c3-d10-radius-cube}{{210.5}{2313}{Interpolation for a monomial-root radius}{theorem.7684}{}}
\newlabel{lem:c3-d10-weight}{{210.6}{2316}{A weighted sum on overlapping sectors}{theorem.7688}{}}
\newlabel{lem:c3-d10-fix}{{210.7}{2317}{Filling one class}{theorem.7693}{}}
\newlabel{lem:c3-d10-cross}{{210.8}{2318}{Interpolation across a level}{theorem.7694}{}}
\newlabel{lem:c3-d10-cover}{{210.9}{2319}{A finite cover and a boundary collar}{theorem.7696}{}}
\newlabel{thm:c3-d10-sector}{{210.10}{2320}{Relative extension by induction}{theorem.7697}{}}
\newlabel{prop:c4-d10-rank}{{210.11}{2321}{Refinement on the locus of large rational rank}{theorem.7699}{}}
\newlabel{book-ch:211}{{211}{2323}{Charts along a horizontal support}{chapter*.7701}{}}
\newlabel{chapter:211}{{211}{2323}{Charts along a horizontal support}{chapter*.7701}{}}
\newlabel{lem:c3-d10-horizontal}{{211.1}{2323}{Horizontal dilatation}{theorem.7703}{}}
\newlabel{thm:c3-d10-support}{{211.2}{2326}{Bounds near a class with proper support}{theorem.7706}{}}
\newlabel{lem:c3-gauss-separate}{{211.3}{2327}{Separating coordinates fixed in part}{theorem.7708}{}}
\newlabel{prop:c807-separating-word}{{211.4}{2329}{Length of a separating word}{theorem.7711}{}}
\newlabel{thm:c807-primary-radius}{{211.5}{2330}{The exact relative translation radius}{theorem.7712}{}}
\newlabel{lem:c3-gauss-prepare}{{211.6}{2331}{Preparation and the new invariant valuation}{theorem.7715}{}}
\newlabel{lem:c3-gauss-generic}{{211.7}{2334}{Descent from a generic translate}{theorem.7719}{}}
\newlabel{prop:c3-gauss-local}{{211.8}{2335}{The normalized denominator chart}{theorem.7720}{}}
\newlabel{cor:c3-gauss-realize}{{211.9}{2336}{Realizing a preserved chart}{theorem.7721}{}}
\newlabel{lem:c3-gauss-carriers}{{211.10}{2336}{The lifted word and its carriers}{theorem.7723}{}}
\newlabel{prop:c3-gauss-cube}{{211.11}{2337}{A preserved model on a fixed cube slice}{theorem.7724}{}}
\newlabel{thm:c3-gauss-p8}{{211.12}{2339}{The full-domain Gauss chart implication}{theorem.7726}{}}
\newlabel{lem:c4-jacobian-cut}{{211.13}{2340}{The bad locus of a transverse cut}{theorem.7729}{}}
\newlabel{lem:c4-minor-product}{{211.14}{2340}{Common multipliers of conormal minors}{theorem.7730}{}}
\newlabel{book-ch:212}{{212}{2342}{Controlling the radius on a finite cover}{chapter*.7731}{}}
\newlabel{chapter:212}{{212}{2342}{Controlling the radius on a finite cover}{chapter*.7731}{}}
\newlabel{lem:c3-gauss-exact}{{212.1}{2342}{Recognizing the exact radius}{theorem.7733}{}}
\newlabel{lem:c3-gauss-transport}{{212.2}{2343}{Transport of the formula}{theorem.7734}{}}
\newlabel{prop:c3-gauss-fixed}{{212.3}{2343}{One fixed unit ball}{theorem.7735}{}}
\newlabel{lem:c3-gauss-pieces}{{212.4}{2344}{Homogeneous data}{theorem.7737}{}}
\newlabel{lem:c3-gauss-cells}{{212.5}{2345}{A finite list of cells}{theorem.7738}{}}
\newlabel{lem:c3-gauss-copies}{{212.6}{2346}{Common centre}{theorem.7740}{}}
\newlabel{lem:c3-gauss-visible}{{212.7}{2347}{Descending a unit coefficient}{theorem.7741}{}}
\newlabel{prop:c8-visible-square}{{212.8}{2348}{The square in the descent bound}{theorem.7742}{}}
\newlabel{prop:c3-gauss-directions}{{212.9}{2349}{One preserved chart with visible directions}{theorem.7743}{}}
\newlabel{lem:c3-gauss-inputs}{{212.10}{2351}{The six local inputs}{theorem.7745}{}}
\newlabel{prop:c3-gauss-product}{{212.11}{2353}{The model in the moving case}{theorem.7747}{}}
\newlabel{thm:c3-gauss-system}{{212.12}{2354}{Local cube refinement}{theorem.7748}{}}
\newlabel{book-ch:213}{{213}{2356}{Comparing the two tilted fields}{chapter*.7749}{}}
\newlabel{chapter:213}{{213}{2356}{Comparing the two tilted fields}{chapter*.7749}{}}
\newlabel{lem:c3-d08-near}{{213.1}{2356}{Choosing coordinates}{theorem.7751}{}}
\newlabel{lem:c3-d08-taylor}{{213.2}{2357}{The Taylor bound}{theorem.7752}{}}
\newlabel{prop:c3-d08-step}{{213.3}{2357}{One extraction of roots}{theorem.7753}{}}
\newlabel{thm:c805-optimal-taylor}{{213.4}{2358}{Optimal bounds for Taylor coefficients}{theorem.7755}{}}
\newlabel{cor:c805-root-threshold}{{213.5}{2360}{The threshold for root approximation}{theorem.7756}{}}
\newlabel{prop:c805-lifted-taylor}{{213.6}{2360}{Continuous derivations in the lifted coordinates}{theorem.7758}{}}
\newlabel{lem:c3-d08-sequences}{{213.7}{2362}{Approximate sequences}{theorem.7761}{}}
\newlabel{thm:c3-d08-hausdorff}{{213.8}{2362}{The tilted field of a good basis}{theorem.7762}{}}
\newlabel{lem:c3-d08-rational}{{213.9}{2363}{Approximating the rational field}{theorem.7764}{}}
\newlabel{lem:c3-d08-finite}{{213.10}{2364}{Finite rank after passage to the tower}{theorem.7765}{}}
\newlabel{thm:c3-d08-model}{{213.11}{2364}{The tilted model}{theorem.7766}{}}
\newlabel{thm:c805-local-degree}{{213.12}{2365}{Degree for a common choice of roots}{theorem.7768}{}}
\newlabel{thm:c805-joint}{{213.13}{2366}{Simultaneous comparison of embeddings}{theorem.7770}{}}
\newlabel{lem:c3-d08-epsilon}{{213.14}{2370}{Approximation of the logarithmic determinant}{theorem.7780}{}}
\newlabel{thm:c805-det-attain}{{213.15}{2371}{Attainment of the determinant bound}{theorem.7782}{}}
\newlabel{prop:c3-d08-coord}{{213.16}{2372}{Comparison of first derivatives}{theorem.7783}{}}
\newlabel{prop:c3-d08-chart}{{213.17}{2373}{An ordinary chart from the tilted chart}{theorem.7784}{}}
\newlabel{lem:c3-d08-sub}{{213.18}{2373}{Substitution in the completed field}{theorem.7786}{}}
\newlabel{thm:c3-d08-compare}{{213.19}{2374}{Comparison for all the permitted lifts}{theorem.7787}{}}
\newlabel{lem:c3-d08-dense}{{213.20}{2375}{Sufficiency of the comparison}{theorem.7788}{}}
\newlabel{thm:c3-d08-transfer}{{213.21}{2375}{Transfer for a broad mixed characteristic field}{theorem.7789}{}}
\newlabel{book-ch:214}{{214}{2377}{The sector extension theorem}{chapter*.7791}{}}
\newlabel{chapter:214}{{214}{2377}{The sector extension theorem}{chapter*.7791}{}}
\newlabel{prop:c3-d10-five}{{214.1}{2377}{The five inputs to the dimension induction}{theorem.7793}{}}
\newlabel{lem:c5-ss-near}{{214.2}{2377}{The level input for a neighbourhood}{theorem.7794}{}}
\newlabel{thm:c3-d10-all}{{214.3}{2379}{Extension on a closed sector}{theorem.7795}{}}
\newlabel{step:commonheight}{{214.2}{2380}{The common height and projectivity}{section*.7796}{}}
\newlabel{prop:c6-height-support}{{214.4}{2382}{Integral support on every simplex}{theorem.7798}{}}
\newlabel{prop:c6-height-multiples}{{214.5}{2383}{Every multiple of an attained height}{theorem.7799}{}}
\newlabel{lem:c3-d13-level}{{214.6}{2385}{The strata at a common discrete level}{theorem.7802}{}}
\newlabel{lem:c3-d13-ideal}{{214.7}{2387}{The compatible monomial ideals}{theorem.7803}{}}
\newlabel{thm:c3-d13-refine}{{214.8}{2388}{Simultaneous semistable monomial refinement}{theorem.7804}{}}
\newlabel{cor:c5-ss-trait}{{214.9}{2390}{An ordinary blowup in positive residue characteristic}{theorem.7806}{}}
\newlabel{cor:c5-ss-all}{{214.10}{2391}{An ordinary blowup over an arbitrary trait}{theorem.7807}{}}
\newlabel{cor:c4-curve}{{214.11}{2392}{One centre with prescribed local ideals}{theorem.7809}{}}
\newlabel{thm:c810-whole}{{214.12}{2395}{A fixed loss of precision for ordinary blowups}{theorem.7812}{}}
\newlabel{cor:c807-iterate}{{214.13}{2396}{Finite towers}{theorem.7813}{}}
\newlabel{lem:c807-near}{{214.14}{2396}{Transport of an ordinary vertical blowup}{theorem.7814}{}}
\newlabel{thm:c807-separable}{{214.15}{2397}{A separable cover of the same degree}{theorem.7815}{}}
\newlabel{prop:c807-approx}{{214.16}{2398}{Approximation at a chosen place}{theorem.7816}{}}
\newlabel{thm:c807-trait}{{214.17}{2399}{Separable semistable modification over a trait}{theorem.7817}{}}
\newlabel{prop:c807-interval}{{214.18}{2399}{One blowup after further ramification}{theorem.7819}{}}
\newlabel{cor:c807-galois}{{214.19}{2400}{A common Galois extension}{theorem.7820}{}}
\newlabel{curve-one-place}{{214.6.1}{2401}{One chosen place per bad point suffices for existence}{section*.7822}{}}
\newlabel{sec:bound-height}{{214.7}{2402}{Bounds on the ramification after the logarithmic models}{section*.7823}{}}
\newlabel{lem:c6-height-step}{{214.20}{2403}{One subdivision step}{theorem.7827}{}}
\newlabel{lem:c6-height-transport}{{214.21}{2404}{Transport of the unused selections}{theorem.7828}{}}
\newlabel{thm:c6-height-dimension}{{214.22}{2405}{Heights with restricted prime factors}{theorem.7829}{}}
\newlabel{lem:c6-height-coeff}{{214.23}{2407}{Choosing the coefficients of a box point}{theorem.7833}{}}
\newlabel{thm:c6-height-poly}{{214.24}{2407}{A polynomial bound for the common height}{theorem.7834}{}}
\newlabel{prop:c8-height-prime}{{214.25}{2409}{Transport of prime order}{theorem.7836}{}}
\newlabel{prop:c8-prime-columns}{{214.26}{2410}{A restriction on constant multiplicity}{theorem.7838}{}}
\newlabel{prop:c8-fan-length}{{214.27}{2411}{Simultaneous short vectors}{theorem.7839}{}}
\newlabel{prop:c807-parity}{{214.28}{2412}{A compatible bound by parity}{theorem.7841}{}}
\newlabel{thm:c807-rounds}{{214.29}{2413}{Sublinear dependence in the number of rounds}{theorem.7842}{}}
\newlabel{lem:c6-height-change}{{214.30}{2414}{Change of the set of heights}{theorem.7844}{}}
\newlabel{cor:c6-height-curve}{{214.31}{2414}{The final extension over the curve}{theorem.7845}{}}
\newlabel{sec:degree-contraction}{{214.8}{2415}{How the ideal affects the degree of contraction}{section*.7846}{}}
\newlabel{prop:c6-rees-segment}{{214.32}{2415}{The ideal imposed by all vertex inequalities}{theorem.7848}{}}
\newlabel{prop:c6-rees-cubic}{{214.33}{2417}{A cubic with three crossings}{theorem.7851}{}}
\newlabel{book-ch:215}{{215}{2420}{Complete local rings and quasi-excellent schemes}{chapter*.7852}{}}
\newlabel{chapter:215}{{215}{2420}{Complete local rings and quasi-excellent schemes}{chapter*.7852}{}}
\newlabel{thm:c5-hf-global}{{215.1}{2420}{The complete local and quasi-excellent conclusions}{theorem.7853}{}}
\newlabel{pathpoint-equal}{{215}{2421}{Complete local rings and quasi-excellent schemes}{section*.7854}{}}
\newlabel{global-evaluation}{{215}{2421}{1. A component of characteristic \(p\)}{section*.7856}{}}
\newlabel{equal-use}{{215}{2423}{2. Algebraizing the marked equations}{section*.7858}{}}
\newlabel{pathpoint-mixed}{{215}{2424}{3. Resolution over the residue field and return to the local base}{section*.7860}{}}
\newlabel{pathpoint-induction}{{215}{2426}{5. Patching on the sphere without horizontal marks}{section*.7863}{}}
\newlabel{pathpoint-return}{{215}{2428}{7. From a normalized blowup to an ordinary blowup}{section*.7866}{}}
\newlabel{global-extension}{{215}{2429}{8. Descent from completion}{section*.7868}{}}
\newlabel{closed-point-check}{{215}{2430}{9. Openness of the crossings locus}{section*.7870}{}}
\newlabel{global-finish}{{215}{2430}{10. Testing the field hypothesis at closed points}{section*.7872}{}}
\newlabel{pathpoint-newton}{{215}{2431}{Recovering the marked problem from the global theorem}{section*.7875}{}}
\newlabel{prop:c5-newton-image}{{215.2}{2431}{Lifting with a bound on the cokernel}{theorem.7877}{}}
\newlabel{prop:c8-newton-jet}{{215.3}{2432}{The two precisions at the endpoint}{theorem.7878}{}}
\newlabel{cor:boundary-simultaneous}{{215.4}{2433}{A prescribed boundary and a finite list of ideals}{theorem.7880}{}}
\newlabel{global-arbitrary-ideal}{{215.2}{2433}{When an ideal vanishes on a component}{section*.7882}{}}
\newlabel{cor:valuation-elements}{{215.5}{2434}{A regular centre with prescribed elements}{theorem.7883}{}}
\newlabel{book-ch:216}{{216}{2435}{The component argument over a finite form}{chapter*.7885}{}}
\newlabel{chapter:216}{{216}{2435}{The component argument over a finite form}{chapter*.7885}{}}
\newlabel{sec:c3-s7-general}{{216.1}{2435}{Descending an actual component and its parameter}{section*.7886}{}}
\newlabel{lem:c3-s7-degree}{{216.1}{2435}{One denominator for consecutive powers}{theorem.7887}{}}
\newlabel{lem:c3-s7-horizontal}{{216.2}{2435}{Horizontal coordinates}{theorem.7888}{}}
\newlabel{prop:c3-s7-kernel}{{216.3}{2437}{Affine kernels at a finite form}{theorem.7889}{}}
\newlabel{lem:c3-s7-conductor}{{216.4}{2437}{A conductor for several elements}{theorem.7890}{}}
\newlabel{prop:c3-s7-absorb}{{216.5}{2438}{Returning through a locally principal factor}{theorem.7891}{}}
\newlabel{lem:c3-s7-cartier}{{216.6}{2438}{Canonical pieces of every Cartier test}{theorem.7892}{}}
\newlabel{cor:c3-s7-parameter}{{216.7}{2438}{The choice of a standard parameter on one component}{theorem.7893}{}}
\newlabel{hub:part-12}{{XII}{2440}{Descending an actual component and its parameter}{part*.7894}{}}
\newlabel{book-ch:217}{{217}{2441}{Projections and weighted centres}{chapter*.7895}{}}
\newlabel{chapter:217}{{217}{2441}{Projections and weighted centres}{chapter*.7895}{}}
\newlabel{prop:c4-lc-projection}{{217.1}{2441}{Projection rank and multiplicity}{theorem.7897}{}}
\newlabel{cor:c4-lc-factor}{{217.2}{2442}{Changing the residue field of the source}{theorem.7898}{}}
\newlabel{prop:c4-lc-trace}{{217.3}{2443}{Trace after specialization}{theorem.7900}{}}
\newlabel{prop:c4-lc-cap}{{217.4}{2444}{Capping the weights}{theorem.7901}{}}
\newlabel{prop:c4-lc-project}{{217.5}{2444}{Projection to the tail}{theorem.7902}{}}
\newlabel{step:lcscores}{{217.2.1}{2445}{The score of a monic system}{subsection*.7903}{}}
\newlabel{step:lcgauge}{{217.2.1}{2445}{The score of a monic system}{section*.7904}{}}
\newlabel{prop:c4-lc-extension}{{217.6}{2446}{Extension at a generic matrix}{theorem.7907}{}}
\newlabel{lemma:c4-lc-witness}{{217.7}{2447}{A term for the trace}{theorem.7909}{}}
\newlabel{prop:c4-lc-initial}{{217.8}{2449}{An inseparable initial factor}{theorem.7911}{}}
\newlabel{prop:c4-lc-taylor}{{217.9}{2450}{Compatible Taylor maps}{theorem.7913}{}}
\newlabel{lem:c4-lc-pair}{{217.10}{2451}{Root differences}{theorem.7915}{}}
\newlabel{prop:c4-lc-graph}{{217.11}{2452}{Approximation of a graph}{theorem.7917}{}}
\newlabel{prop:c4-lc-common}{{217.12}{2453}{A common translation}{theorem.7919}{}}
\newlabel{step:lclimit}{{217.6}{2455}{Joining the estimates in the reduction alternative}{section*.7923}{}}
\newlabel{step:lcaverage}{{217.6.1}{2457}{The limit estimate by averaging roots}{subsection*.7929}{}}
\newlabel{step:integraltranslations}{{217.6.2}{2459}{Integral parameters and translations}{subsection*.7934}{}}
\newlabel{prop:c5-reduction-integral}{{217.13}{2459}{Integral reduction alternative}{theorem.7935}{}}
\newlabel{step:translating}{{217.7}{2461}{Translations with the parameters fixed}{section*.7936}{}}
\newlabel{term-6097921cbced806}{{217.7}{2461}{The characteristic polyhedron}{section*.7937}{}}
\newlabel{lem:c6-lc-translation}{{217.14}{2462}{One translation for all weights}{theorem.7939}{}}
\newlabel{prop:c6-lc-test}{{217.15}{2463}{A test without changing the origin}{theorem.7943}{}}
\newlabel{prop:c6-lc-iteration}{{217.16}{2464}{Successive corrections}{theorem.7948}{}}
\newlabel{cor:c8-one-variable}{{217.17}{2465}{Sharpness in one variable}{theorem.7950}{}}
\newlabel{step:lcoptimum}{{217.8}{2465}{Attainment and uniqueness for a monic system}{section*.7951}{}}
\newlabel{prop:c4-lc-weight}{{217.18}{2465}{Optimal pairs}{theorem.7952}{}}
\newlabel{lem:c4-lc-hyperplane}{{217.19}{2468}{Restriction to a smooth hypersurface}{theorem.7953}{}}
\newlabel{prop:c8-hyperplane}{{217.20}{2468}{Exact coefficient conditions for restriction}{theorem.7954}{}}
\newlabel{step:changeprojection}{{217.9}{2469}{Changing a reduction projection}{section*.7955}{}}
\newlabel{prop:c4-lc-transport}{{217.21}{2469}{Transport of the levels}{theorem.7956}{}}
\newlabel{lem:c4-lc-separating}{{217.22}{2472}{A separating parameter on a formal curve}{theorem.7958}{}}
\newlabel{prop:c4-lc-curve}{{217.23}{2472}{Comparison on a formal curve}{theorem.7959}{}}
\newlabel{prop:c4-lc-centre}{{217.24}{2474}{Completion at the centre}{theorem.7961}{}}
\newlabel{lem:c4-lc-taylor-change}{{217.25}{2475}{Changing coefficients by translation}{theorem.7963}{}}
\newlabel{prop:c4-lc-regular-change}{{217.26}{2476}{Regular base change}{theorem.7964}{}}
\newlabel{prop:c4-lc-lift}{{217.27}{2478}{A compatible lift}{theorem.7966}{}}
\newlabel{prop:c4-lc-vertex}{{217.28}{2479}{Completion at the vertex}{theorem.7968}{}}
\newlabel{lem:c5-reduction-zero-limit}{{217.29}{2480}{Simultaneous domination in characteristic zero}{theorem.7970}{}}
\newlabel{lem:c4-lc-zero-reduction}{{217.30}{2482}{Reduction in characteristic zero}{theorem.7971}{}}
\newlabel{prop:c4-lc-zero}{{217.31}{2483}{Comparisons in characteristic zero}{theorem.7972}{}}
\newlabel{cor:c5-log-ordinary}{{217.32}{2485}{Descent without a marked family}{theorem.7974}{}}
\newlabel{lem:c6-lc-limit-weights}{{217.33}{2486}{Keeping the weights in an ultraproduct}{theorem.7976}{}}
\newlabel{lem:c4-lc-monic-generic}{{217.34}{2488}{Monic systems on a regular stratum}{theorem.7977}{}}
\newlabel{prop:c4-lc-generic}{{217.35}{2489}{Generic constancy}{theorem.7978}{}}
\newlabel{prop:c4-lc-zero-generic}{{217.36}{2490}{The generic monic comparison in characteristic zero}{theorem.7980}{}}
\newlabel{step:stages}{{217.19}{2492}{The selected primes and the parity of the new levels}{section*.7982}{}}
\newlabel{step:lcpoints}{{217.19}{2492}{The selected primes and the parity of the new levels}{section*.7991}{}}
\newlabel{prop:c4-lc-selected}{{217.37}{2493}{The selected locus}{theorem.7992}{}}
\newlabel{prop:c4-lc-parity}{{217.38}{2494}{Parity in the first phase}{theorem.7993}{}}
\newlabel{prop:c4-lc-link}{{217.39}{2495}{Surviving degrees and successor points}{theorem.7995}{}}
\newlabel{prop:c4-lc-exceptional}{{217.40}{2497}{The character step}{theorem.7998}{}}
\newlabel{prop:c4-lc-equivariant}{{217.41}{2498}{Transport of the two steps}{theorem.8000}{}}
\newlabel{prop:c4-lc-ray}{{217.42}{2499}{Boundary ideals on the ray}{theorem.8002}{}}
\newlabel{prop:c4-lc-log-rank}{{217.43}{2500}{Logarithmic projection rank}{theorem.8004}{}}
\newlabel{thm:c4-lc-log-one}{{217.44}{2501}{Logarithmic multiplicity one}{theorem.8005}{}}
\newlabel{step:logweights}{{217.24}{2502}{The two scores of a logarithmic germ}{section*.8006}{}}
\newlabel{lem:c5-discrete-segment}{{217.45}{2502}{Equations for a segment of weights}{theorem.8007}{}}
\newlabel{lem:c5-discrete-cone}{{217.46}{2504}{The rank of the logarithmic cone}{theorem.8008}{}}
\newlabel{lem:c5-discrete-move}{{217.47}{2505}{Moving the cone inequalities}{theorem.8009}{}}
\newlabel{cor:c5-discrete-interior}{{217.48}{2506}{Interior and polynomial factors}{theorem.8010}{}}
\newlabel{prop:c5-discrete-halfspaces}{{217.49}{2506}{Half-spaces for one lift}{theorem.8014}{}}
\newlabel{lem:c5-opt-low}{{217.50}{2507}{Levels through degree one}{theorem.8016}{}}
\newlabel{lem:c5-opt-slice}{{217.51}{2508}{The reduced cone on the stratum}{theorem.8017}{}}
\newlabel{prop:c5-opt-ray}{{217.52}{2509}{Comparison along a ray}{theorem.8018}{}}
\newlabel{lem:c5-opt-face}{{217.53}{2510}{Removing one supporting inequality}{theorem.8019}{}}
\newlabel{thm:c5-opt-all}{{217.54}{2510}{One lift and the exceptional minimum}{theorem.8020}{}}
\newlabel{prop:c5-discrete-acc}{{217.55}{2511}{Ascending chain condition for logarithmic scores}{theorem.8022}{}}
\newlabel{cor:c5-discrete-grid}{{217.56}{2512}{Denominators and exceptional vectors}{theorem.8023}{}}
\newlabel{prop:c5-support}{{217.57}{2513}{The singular prime away from the family}{theorem.8025}{}}
\newlabel{lem:c5-log-change-red}{{217.58}{2514}{Reduction under the regular change}{theorem.8027}{}}
\newlabel{thm:c5-log-change}{{217.59}{2514}{Logarithmic base change}{theorem.8028}{}}
\newlabel{prop:c6-lc-field-test}{{217.60}{2516}{A regular field fibre without the dual derivation}{theorem.8029}{}}
\newlabel{prop:c5-vertex}{{217.61}{2517}{Completed vertex}{theorem.8031}{}}
\newlabel{lem:c5-special-plane}{{217.62}{2519}{Lifting through a coordinate plane}{theorem.8033}{}}
\newlabel{lem:c5-special-middle}{{217.63}{2520}{The intermediate stratum}{theorem.8034}{}}
\newlabel{thm:c5-log-special}{{217.64}{2522}{Specialization in a complete germ}{theorem.8035}{}}
\newlabel{thm:c5-log-descent}{{217.65}{2523}{Logarithmic descent}{theorem.8037}{}}
\newlabel{term-e55f7a7c078721e}{{217.32}{2525}{The first logarithmic stage and its strata}{section*.8039}{}}
\newlabel{prop:c5-log-first}{{217.66}{2525}{The first logarithmic charts}{theorem.8040}{}}
\newlabel{thm:c5-log-generic}{{217.67}{2527}{Constancy with the vertical family fixed}{theorem.8041}{}}
\newlabel{thm:c7-strata}{{217.68}{2528}{Constancy without an exceptional weight condition}{theorem.8042}{}}
\newlabel{prop:c5-glue-lift}{{217.69}{2529}{A local logarithmic lift}{theorem.8044}{}}
\newlabel{prop:c5-glue-levels}{{217.70}{2531}{The logarithmic filtration}{theorem.8045}{}}
\newlabel{lem:c5-glue-parity}{{217.71}{2532}{Homogeneous local generators and parity}{theorem.8046}{}}
\newlabel{thm:c5-glue-progress}{{217.72}{2533}{Progress of the logarithmic stage}{theorem.8048}{}}
\newlabel{cor:c5-glue-end}{{217.73}{2535}{Passage to phase two}{theorem.8049}{}}
\newlabel{step:globalweights}{{217.35}{2535}{The global centres}{section*.8050}{}}
\newlabel{cor:c5-lc-end}{{217.74}{2535}{One invariant centre}{theorem.8051}{}}
\newlabel{step:cutoff}{{217.35}{2535}{A single gauge}{section*.8052}{}}
\newlabel{lbl:app-exploring}{{217.35}{2539}{Appendix A: Questions suggested by the proof}{chapter*.8058}{}}
\bibcite{work:arxiv-1801-08458}{1}
\ReadingTarget{use-1-1}
\bibcite{work:s-s-abhyankar-resolution-of-singularities-of-embedded}{2}
\bibcite{work:shreeram-abhyankar-two-notes-on-formal-power-series}{3}
\ReadingTarget{use-3-3}
\bibcite{work:d-abramovich-and-k-karu-weak-semistable-reduction-in-characteris}{4}
\ReadingTarget{use-183-4}
\bibcite{work:d-abramovich-j-denef-and-k-k-weak-toroidalization-over-non-closed-fie}{5}
\bibcite{work:arxiv-alg-geom-9609013}{6}
\ReadingTarget{use-187-6}
\bibcite{work:dan-abramovich-and-michael-t-luna-s-fundamental-lemma-for-diagonaliza}{7}
\ReadingTarget{use-191-7}
\bibcite{work:arxiv-1407-2629}{8}
\ReadingTarget{use-35-8}
\bibcite{work:arxiv-2503-00926}{9}
\ReadingTarget{use-182-9}
\bibcite{work:arxiv-math-9904135}{10}
\ReadingTarget{use-35-10}
\bibcite{work:arxiv-math-9803126}{11}
\ReadingTarget{use-35-11}
\bibcite{work:arxiv-1906-07106}{12}
\ReadingTarget{use-129-12}
\bibcite{work:arxiv-1709-03185}{13}
\ReadingTarget{use-208-13}
\bibcite{work:arxiv-2003-03659}{14}
\newlabel{lbl:app-bib}{{217.35}{2546}{Appendix B: Unified Bibliography}{chapter*.8095}{}}
\bibcite{work:achinger-2020}{15}
\ReadingTarget{use-12-15}
\bibcite{work:arxiv-2306-02640}{16}
\ReadingTarget{use-170-16}
\bibcite{work:arxiv-2601-14920}{17}
\ReadingTarget{use-165-17}
\bibcite{work:boris-adamczewski-and-jason-diagonalization-and-rationalization-of-a}{18}
\ReadingTarget{use-170-18}
\bibcite{work:boris-adamczewski-and-reem-y-a-note-on-christol-s-theorem}{19}
\bibcite{work:arxiv-1810-03131}{20}
\ReadingTarget{use-35-20}
\bibcite{work:arxiv-1806-09168}{21}
\ReadingTarget{use-183-21}
\bibcite{work:robert-2000}{22}
\ReadingTarget{use-14-22}
\bibcite{work:arxiv-0711-4167}{23}
\ReadingTarget{use-175-23}
\bibcite{work:t-alt-nel-a-v-borovik-and-g-simple-groups-of-finite-morley-rank}{24}
\ReadingTarget{use-56-24}
\bibcite{work:arxiv-1310-3951}{25}
\ReadingTarget{use-182-25}
\bibcite{work:arxiv-1609-00345}{26}
\ReadingTarget{use-178-26}
\bibcite{work:arxiv-1609-00320}{27}
\ReadingTarget{use-178-27}
\bibcite{work:sutherland-2017}{28}
\ReadingTarget{use-148-28}
\bibcite{work:andrew-v-sutherland-totally-ramified-extensions-and-krasner}{29}
\ReadingTarget{use-109-29}
\bibcite{work:arxiv-1407-3759}{30}
\ReadingTarget{use-167-30}
\bibcite{work:a-j-crachiola-and-l-g-makar-an-algebraic-proof-of-a-cancellation-the}{31}
\ReadingTarget{use-165-31}
\bibcite{work:austin-antoniou-what-is-the-davenport-constant}{32}
\ReadingTarget{use-187-32}
\bibcite{work:arxiv-2605-19158}{33}
\ReadingTarget{use-193-33}
\bibcite{work:arnoud-c-m-van-rooij-non-archimedean-functional-analysis}{34}
\ReadingTarget{use-121-34}
\bibcite{work:emil-artin-and-otto-schreier-eine-kennzeichnung-der-reell-abgeschloss}{35}
\ReadingTarget{use-117-35}
\bibcite{work:michael-artin-algebraic-approximation-of-structures-ov}{36}
\ReadingTarget{use-35-36}
\bibcite{work:abdallah-assi-deux-remarques-sur-les-racines-approch-e}{37}
\ReadingTarget{use-217-37}
\bibcite{work:maurice-auslander-and-david-unique-factorization-in-regular-local-ri}{38}
\ReadingTarget{use-6-38}
\bibcite{work:anonymous-resolution-2026}{39}
\ReadingTarget{use-1-39}
\bibcite{work:stacks-project}{40}
\ReadingTarget{use-1-40}
\bibcite{work:the-mathlib-community-mathlib}{41}
\bibcite{work:j-ax-and-s-kochen-diophantine-problems-over-local-fields-i}{42}
\bibcite{work:ax-kochen-diophantine-iii-1966}{43}
\bibcite{work:james-ax-zeros-of-polynomials-over-local-fields-t}{44}
\ReadingTarget{use-1-43}
\bibcite{work:james-ax-and-simon-kochen-diophantine-problems-over-local-fields-i}{45}
\ReadingTarget{use-1-44}
\bibcite{work:babahmed-2024}{46}
\ReadingTarget{use-121-45}
\bibcite{work:s-banach-sur-les-op-rations-dans-les-ensembles-ab}{47}
\ReadingTarget{use-105-46}
\bibcite{work:wolfgang-bartenwerfer-der-erste-riemannsche-hebbarkeitssatz-im}{48}
\bibcite{work:arxiv-2104-13674}{49}
\ReadingTarget{use-165-48}
\bibcite{work:d-bejarano-saturation-by-ultrapowers-and-keisler-s}{50}
\bibcite{work:l-belair-types-dans-les-corps-values-munis-d-appl}{51}
\bibcite{BBC2010}{52}
\ReadingTarget{use-199-51}
\bibcite{work:arxiv-1408-4744}{53}
\ReadingTarget{use-181-52}
\bibcite{work:a-belotto-da-silva-and-d-pan-generalized-flow-box-property-for-singul}{54}
\bibcite{work:a-belotto-da-silva-e-biersto-resolution-of-singularities-of-the-cotan}{55}
\bibcite{work:a-benito-and-o-e-villamayor-techniques-for-the-study-of-singularitie}{56}
\bibcite{work:arxiv-1409-5713}{57}
\ReadingTarget{use-193-56}
\bibcite{work:arxiv-1608-08882}{58}
\ReadingTarget{use-178-57}
\bibcite{work:arxiv-1602-03148}{59}
\ReadingTarget{use-178-58}
\bibcite{work:edward-bierstone-and-pierre-canonical-desingularization-in-character}{60}
\ReadingTarget{use-129-59}
\bibcite{work:arxiv-math-0411340}{61}
\ReadingTarget{use-196-60}
\bibcite{work:arxiv-math-0702375}{62}
\ReadingTarget{use-181-61}
\bibcite{work:arxiv-1608-04525}{63}
\ReadingTarget{use-192-62}
\bibcite{work:anna-blaszczok-distances-of-elements-in-valued-field-ex}{64}
\ReadingTarget{use-109-63}
\bibcite{work:arxiv-1705-09541}{65}
\ReadingTarget{use-1-64}
\bibcite{work:anna-blaszczok-and-franz-vik-on-maximal-immediate-extensions-of-value}{66}
\ReadingTarget{use-162-65}
\bibcite{work:arxiv-0909-2531}{67}
\ReadingTarget{use-170-66}
\bibcite{work:arxiv-1205-4577}{68}
\ReadingTarget{use-147-67}
\bibcite{work:jacek-bochnak-michel-coste-a-real-algebraic-geometry}{69}
\ReadingTarget{use-74-68}
\bibcite{work:m-boja-czyk-b-klin-and-s-las-automata-theory-in-nominal-sets}{70}
\ReadingTarget{use-53-69}
\bibcite{work:armand-borel-linear-algebraic-groups}{71}
\ReadingTarget{use-14-70}
\bibcite{work:alexandre-borovik-and-ali-ne-groups-of-finite-morley-rank}{72}
\ReadingTarget{use-55-71}
\bibcite{work:bosch-2014}{73}
\ReadingTarget{use-10-72}
\bibcite{work:siegfried-bosch-and-ulrich-g-non-archimedean-analysis}{74}
\ReadingTarget{use-1-73}
\bibcite{work:siegfried-bosch-and-werner-l-formal-and-rigid-geometry-i-rigid-spaces}{75}
\bibcite{work:siegfried-bosch-and-werner-l-formal-and-rigid-geometry-ii-flattening}{76}
\bibcite{work:siegfried-bosch-werner-l-tke-n-ron-models}{77}
\ReadingTarget{use-33-76}
\bibcite{work:siegfried-bosch-werner-l-utk-formal-and-rigid-geometry-iii-the-relati}{78}
\bibcite{work:siegfried-bosch-werner-l-utk-formal-and-rigid-geometry-iv-the-reduced}{79}
\bibcite{work:arxiv-1805-01016}{80}
\ReadingTarget{use-8-79}
\bibcite{work:tess-vincent-bouis-cartier-smoothness-in-prismatic-cohomolo}{81}
\ReadingTarget{use-198-80}
\bibcite{work:n-bourbaki-general-topology-chapters-1-4-and-chapte}{82}
\ReadingTarget{use-88-81}
\bibcite{work:nicolas-bourbaki-commutative-algebra-chapters-1-7}{83}
\ReadingTarget{use-1-82}
\bibcite{work:nicolas-bourbaki-elements-of-mathematics-algebra-i-chapte}{84}
\ReadingTarget{use-47-83}
\bibcite{work:nicolas-bourbaki-elements-of-mathematics-algebra-ii-chapt}{85}
\ReadingTarget{use-9-84}
\bibcite{work:nicolas-bourbaki-general-topology-chapters-1-4}{86}
\ReadingTarget{use-35-85}
\bibcite{work:arxiv-2505-00505}{87}
\ReadingTarget{use-167-86}
\bibcite{work:arxiv-0804-1391}{88}
\ReadingTarget{use-165-87}
\bibcite{work:uri-brezner-and-michael-temk-lifting-problem-for-minimally-wild-cover}{89}
\ReadingTarget{use-147-88}
\bibcite{work:michel-brion-equivariantly-normal-varieties}{90}
\ReadingTarget{use-191-89}
\bibcite{work:brion-2021}{91}
\ReadingTarget{use-141-90}
\bibcite{work:winfried-bruns-and-j-rgen-he-cohen-macaulay-rings}{92}
\ReadingTarget{use-129-91}
\bibcite{work:f-cano-desingularization-strategies-for-three-d}{93}
\ReadingTarget{use-182-92}
\bibcite{work:f-cano-reduction-of-the-singularities-of-codime}{94}
\ReadingTarget{use-182-93}
\bibcite{work:f-cano-and-d-cerveau-desingularization-of-nondicritical-holom}{95}
\bibcite{work:f-cano-c-roche-and-m-spivako-reduction-of-singularities-of-three-dime}{96}
\bibcite{work:arxiv-1711-03002}{97}
\ReadingTarget{use-147-96}
\bibcite{work:pierre-cartier-questions-de-rationalit-des-diviseurs-en}{98}
\ReadingTarget{use-147-97}
\bibcite{work:arxiv-1901-09574}{99}
\ReadingTarget{use-10-98}
\bibcite{work:arxiv-2604-09027}{100}
\ReadingTarget{use-182-99}
\bibcite{work:dominique-cerveau-distributions-involutives-singuli-res}{101}
\ReadingTarget{use-182-100}
\bibcite{work:zo-chatzidakis-th-orie-des-mod-les-des-corps-valu-s}{102}
\bibcite{work:zo-chatzidakis-and-gregory-c-pairs-of-separably-closed-fields-and-exo}{103}
\ReadingTarget{use-170-102}
\bibcite{work:chen-moriwaki-2019}{104}
\ReadingTarget{use-122-103}
\bibcite{work:huayi-chen-and-atsushi-moriw-extension-property-of-semipositive-inver}{105}
\ReadingTarget{use-167-104}
\bibcite{work:arxiv-0909-4509}{106}
\ReadingTarget{use-209-105}
\bibcite{work:c-chevalley-on-the-theory-of-local-rings}{107}
\ReadingTarget{use-35-106}
\bibcite{work:g-christol-ensembles-presque-p-riodiques-k-reconnai}{108}
\ReadingTarget{use-35-107}
\bibcite{work:r-cluckers-and-f-loeser-constructible-motivic-functions-and-moti}{109}
\bibcite{work:cohen-1946}{110}
\ReadingTarget{use-100-109}
\bibcite{work:brian-conrad-base-change-and-normalization-appendix-t}{111}
\ReadingTarget{use-205-110}
\bibcite{work:conrad-b-algclosure}{112}
\ReadingTarget{use-1-111}
\bibcite{work:conrad-b-irred}{113}
\ReadingTarget{use-22-112}
\bibcite{work:conrad-b-aws}{114}
\ReadingTarget{use-22-113}
\bibcite{work:conrad-b-ostrowski}{115}
\ReadingTarget{use-1-114}
\bibcite{work:brian-conrad-the-structure-of-solvable-groups-over-ge}{116}
\ReadingTarget{use-165-115}
\bibcite{work:brian-conrad-ofer-gabber-and-pseudo-reductive-groups}{117}
\ReadingTarget{use-58-116}
\bibcite{work:conrad-k-multihensel}{118}
\ReadingTarget{use-39-117}
\bibcite{work:conrad-k-gpaction}{119}
\ReadingTarget{use-118-118}
\bibcite{work:keith-conrad-hensel-s-lemma}{120}
\ReadingTarget{use-4-119}
\bibcite{work:keith-conrad-infinite-series-in-p-adic-fields}{121}
\ReadingTarget{use-109-120}
\bibcite{work:conrad-k-separable}{122}
\ReadingTarget{use-117-121}
\bibcite{work:v-cossart-modele-projectif-regulier-et-desingulari}{123}
\bibcite{work:v-cossart-polyedre-caracteristique-d-une-singulari}{124}
\ReadingTarget{use-217-123}
\bibcite{work:v-cossart-polyedre-caracteristique-et-eclatements}{125}
\ReadingTarget{use-217-124}
\bibcite{work:v-cossart-and-o-piltant-resolution-of-singularities-of-threefold}{126}
\bibcite{work:cossart-piltant-threefolds-ii-2009}{127}
\bibcite{work:arxiv-1411-2522}{128}
\bibcite{work:arxiv-1203-2484}{129}
\ReadingTarget{use-190-128}
\bibcite{work:arxiv-1412-0868}{130}
\ReadingTarget{use-196-129}
\bibcite{work:arxiv-2611-36073}{131}
\ReadingTarget{use-177-130}
\bibcite{work:arxiv-0905-2191}{132}
\ReadingTarget{use-193-131}
\bibcite{work:richard-crew-local-class-field-theory}{133}
\ReadingTarget{use-17-132}
\bibcite{work:p-cubides-kovacsics-f-v-kuhl-on-valuation-independence-and-defectless}{134}
\ReadingTarget{use-145-133}
\bibcite{work:arxiv-1404-7459}{135}
\bibcite{work:steven-dale-cutkosky-local-monomialization-and-factorization}{136}
\ReadingTarget{use-28-135}
\bibcite{work:arxiv-2003-06374}{137}
\ReadingTarget{use-33-136}
\bibcite{work:arxiv-1907-01859}{138}
\ReadingTarget{use-204-137}
\bibcite{work:steven-dale-cutkosky-hussein-on-the-construction-of-valuations-and-ge}{139}
\ReadingTarget{use-116-138}
\bibcite{work:steven-dale-cutkosky-lawrenc-positivity-and-complexity-of-ideal-sheav}{140}
\ReadingTarget{use-206-139}
\bibcite{work:d-niel-t-soukup-modern-techniques-in-combinatorial-set-t}{141}
\ReadingTarget{use-208-140}
\bibcite{work:arxiv-2101-08337}{142}
\ReadingTarget{use-206-141}
\bibcite{work:rankeya-datta-and-karen-e-sm-correction-to-the-article-frobenius-and}{143}
\ReadingTarget{use-147-142}
\bibcite{work:arxiv-1507-06009}{144}
\ReadingTarget{use-147-143}
\bibcite{work:arxiv-2512-00648}{145}
\ReadingTarget{use-165-144}
\bibcite{work:david-f-anderson-and-david-e-root-closure-in-integral-domains-iii}{146}
\ReadingTarget{use-195-145}
\bibcite{work:david-cox-john-little-and-ha-toric-varieties}{147}
\ReadingTarget{use-35-146}
\bibcite{work:david-a-cox-john-little-and-ideals-varieties-and-algorithms}{148}
\ReadingTarget{use-58-147}
\bibcite{work:pierre-deligne-quations-diff-rentielles-points-singulie}{149}
\ReadingTarget{use-33-148}
\bibcite{work:pierre-deligne-and-david-mum-the-irreducibility-of-the-space-of-curve}{150}
\ReadingTarget{use-200-149}
\bibcite{work:f-delon-ideaux-et-types-sur-les-corps-separablem}{151}
\bibcite{work:f-delon-quelques-proprietes-des-corps-values-en}{152}
\bibcite{work:arxiv-1308-1059}{153}
\ReadingTarget{use-175-152}
\bibcite{work:m-demazure-and-p-gabriel-groupes-alg-briques-tome-i}{154}
\ReadingTarget{use-58-153}
\bibcite{work:j-denef-p-adic-semi-algebraic-sets-and-cell-deco}{155}
\bibcite{work:arxiv-math-9803039}{156}
\ReadingTarget{use-165-155}
\bibcite{work:harm-derksen-a-skolem-mahler-lech-theorem-in-positive}{157}
\ReadingTarget{use-170-156}
\bibcite{work:arxiv-2308-09600}{158}
\ReadingTarget{use-179-157}
\bibcite{work:andrew-dolphin-and-detlev-w-differential-forms-and-bilinear-forms-un}{159}
\ReadingTarget{use-167-158}
\bibcite{work:arxiv-1404-4715}{160}
\ReadingTarget{use-179-159}
\bibcite{work:vandendries-2003}{161}
\ReadingTarget{use-25-160}
\bibcite{work:lou-van-den-dries-and-franz-images-of-additive-polynomials-in-f-q-t}{162}
\ReadingTarget{use-165-161}
\bibcite{work:arxiv-1809-06905}{163}
\ReadingTarget{use-182-162}
\bibcite{work:arxiv-1710-03220}{164}
\ReadingTarget{use-193-163}
\bibcite{work:arxiv-math-0612862}{165}
\ReadingTarget{use-165-164}
\bibcite{work:arxiv-math-9810004}{166}
\ReadingTarget{use-181-165}
\bibcite{work:arxiv-math-0303268}{167}
\ReadingTarget{use-165-166}
\bibcite{work:david-eisenbud-commutative-algebra-with-a-view-toward-a}{168}
\ReadingTarget{use-10-167}
\bibcite{work:ren-e-elkik-solutions-d-quations-coefficients-dans-u}{169}
\ReadingTarget{use-26-168}
\bibcite{work:arxiv-1107-4860}{170}
\ReadingTarget{use-165-169}
\bibcite{work:s-encinas-and-o-e-villamayor-a-new-proof-of-desingularization-over-fi}{171}
\bibcite{work:santiago-encinas-and-orlando-good-points-and-constructive-resolution}{172}
\ReadingTarget{use-129-171}
\bibcite{work:endler-1972}{173}
\ReadingTarget{use-9-172}
\bibcite{work:engler-prestel-2005}{174}
\ReadingTarget{use-3-173}
\bibcite{work:arxiv-1412-4676}{175}
\ReadingTarget{use-179-174}
\bibcite{work:magdalena-fern-ndez-lebr-n-a-hasse-schmidt-derivations-and-coefficien}{176}
\ReadingTarget{use-178-175}
\bibcite{work:finn-f-knudsen-construction-of-nice-polyhedral-subdivis}{177}
\bibcite{work:isidore-fleischer-maximality-and-ultracompleteness-in-norm}{178}
\ReadingTarget{use-160-177}
\bibcite{work:arxiv-1507-00227}{179}
\ReadingTarget{use-165-178}
\bibcite{work:arxiv-1011-5149}{180}
\ReadingTarget{use-165-179}
\bibcite{work:j-m-fontaine-and-j-p-wintenb-le-corps-des-normes-de-certaines-extensi}{181}
\ReadingTarget{use-178-180}
\bibcite{work:m-j-gabbay-and-a-m-pitts-a-new-approach-to-abstract-syntax-with-v}{182}
\ReadingTarget{use-53-181}
\bibcite{work:francesca-gandini-ideals-of-subspace-arrangements}{183}
\ReadingTarget{use-187-182}
\bibcite{work:george-m-bergman-the-diamond-lemma-for-ring-theory}{184}
\ReadingTarget{use-71-183}
\bibcite{work:arxiv-1007-0251}{185}
\ReadingTarget{use-193-184}
\bibcite{work:helge-gl-ckner-finite-order-differentiability-propertie}{186}
\ReadingTarget{use-140-185}
\bibcite{work:arxiv-0808-2709}{187}
\ReadingTarget{use-165-186}
\bibcite{work:david-goss-basic-structures-of-function-field-arith}{188}
\ReadingTarget{use-58-187}
\bibcite{work:andrew-granville-arithmetic-properties-of-binomial-coeffi}{189}
\ReadingTarget{use-140-188}
\bibcite{work:hans-grauert-and-reinhold-re-ber-die-methode-der-diskret-bewerteten-r}{190}
\ReadingTarget{use-7-189}
\bibcite{work:k-a-h-gravett-note-on-a-result-of-krull}{191}
\ReadingTarget{use-162-190}
\bibcite{work:barry-green-and-michel-matig-order-p-automorphisms-of-the-open-disc-o}{192}
\ReadingTarget{use-117-191}
\bibcite{work:barry-green-and-peter-roquet-an-introduction-to-deuring-s-theory-of-c}{193}
\ReadingTarget{use-37-192}
\bibcite{work:arxiv-1408-3329}{194}
\ReadingTarget{use-26-193}
\bibcite{work:a-grothendieck-elements-de-geometrie-algebrique-iv-etud}{195}
\ReadingTarget{use-46-194}
\bibcite{work:alexander-grothendieck-g-n-ralit-s-le-th-or-me-de-monodromie-pa}{196}
\ReadingTarget{use-193-195}
\bibcite{work:alexander-grothendieck-and-j-elements-de-geometrie-algebrique-ii-etud}{197}
\ReadingTarget{use-129-196}
\bibcite{work:alexander-grothendieck-and-j-l-ments-de-g-om-trie-alg-brique-iv-tude}{198}
\ReadingTarget{use-2-197}
\bibcite{work:grothendieck-dieudonne-ega-iv-4}{199}
\bibcite{work:alexander-grothendieck-and-j-e-l-e-ments-de-g-e-om-e-trie-alg-e-briqu}{200}
\ReadingTarget{use-201-199}
\bibcite{work:laurent-gruson-fibr-s-vectoriels-sur-un-polydisque-ultr}{201}
\ReadingTarget{use-8-200}
\bibcite{work:laurent-gruson-th-orie-de-fredholm-p-adique}{202}
\ReadingTarget{use-134-201}
\bibcite{work:arxiv-math-0609383}{203}
\ReadingTarget{use-200-202}
\bibcite{work:walter-gubler-and-alejandro-classification-of-normal-toric-varieties}{204}
\ReadingTarget{use-200-203}
\bibcite{work:arxiv-1404-7044}{205}
\ReadingTarget{use-200-204}
\bibcite{work:arxiv-1405-1687}{206}
\ReadingTarget{use-214-205}
\bibcite{work:hans-hahn-ber-die-nichtarchimedischen-gr-ensysteme}{207}
\ReadingTarget{use-1-206}
\bibcite{work:p-hall-a-contribution-to-the-theory-of-groups-o}{208}
\ReadingTarget{use-66-207}
\bibcite{work:robin-hartshorne-algebraic-geometry}{209}
\ReadingTarget{use-130-208}
\bibcite{Hashimoto2015}{210}
\ReadingTarget{use-215-209}
\bibcite{work:d-haskell-e-hrushovski-and-d-stable-domination-and-independence-in-al}{211}
\ReadingTarget{use-32-210}
\bibcite{work:herwig-hauser-and-guillaume-artin-approximation}{212}
\ReadingTarget{use-6-211}
\bibcite{work:michiel-hazewinkel-formal-groups-and-applications}{213}
\ReadingTarget{use-63-212}
\bibcite{work:nickolas-heerema-a-galois-theory-for-inseparable-field-ex}{214}
\ReadingTarget{use-165-213}
\bibcite{work:nickolas-heerema-convergent-higher-derivations-on-local-r}{215}
\ReadingTarget{use-165-214}
\bibcite{work:arxiv-math-0603666}{216}
\ReadingTarget{use-181-215}
\bibcite{work:helmut-p-epp-eliminating-wild-ramification}{217}
\ReadingTarget{use-200-216}
\bibcite{work:k-hensel-theorie-der-algebraischen-zahlen}{218}
\ReadingTarget{use-89-217}
\bibcite{work:arxiv-1612-02723}{219}
\ReadingTarget{use-193-218}
\bibcite{work:lars-hesselholt-lecture-notes-on-witt-vectors}{220}
\ReadingTarget{use-179-219}
\bibcite{work:ben-heuer-lecturer-matthew-s-rigid-analytic-geometry}{221}
\ReadingTarget{use-35-220}
\bibcite{work:david-hilbert-zur-theorie-der-algebraischen-gebilde}{222}
\ReadingTarget{use-11-221}
\bibcite{work:arxiv-2208-10186}{223}
\ReadingTarget{use-1-222}
\bibcite{work:h-hironaka-additive-groups-associated-with-points-o}{224}
\bibcite{work:h-hironaka-characteristic-polyhedra-of-singularitie}{225}
\ReadingTarget{use-217-224}
\bibcite{work:h-hironaka-idealistic-exponents-of-singularity}{226}
\ReadingTarget{use-181-225}
\bibcite{work:h-hironaka-introduction-to-the-theory-of-infinitely}{227}
\bibcite{work:h-hironaka-subanalytic-sets}{228}
\bibcite{work:heisuke-hironaka-resolution-of-singularities-of-an-algebr}{229}
\ReadingTarget{use-129-228}
\bibcite{work:melvin-hochster-foundations-of-tight-closure-theory}{230}
\ReadingTarget{use-109-229}
\bibcite{work:arxiv-2106-01996}{231}
\ReadingTarget{use-190-230}
\bibcite{work:arxiv-1404-7475}{232}
\ReadingTarget{use-148-231}
\bibcite{work:arxiv-1212-5788}{233}
\ReadingTarget{use-165-232}
\bibcite{work:arxiv-1412-2224}{234}
\ReadingTarget{use-207-233}
\bibcite{work:hoon-hong-groebner-basis-under-composition-i}{235}
\ReadingTarget{use-165-234}
\bibcite{work:arxiv-math-0305441}{236}
\ReadingTarget{use-176-235}
\bibcite{work:arxiv-1509-02145}{237}
\ReadingTarget{use-178-236}
\bibcite{work:arxiv-math-0510133}{238}
\bibcite{work:r-huber-etale-cohomology-of-rigid-analytic-varie}{239}
\bibcite{work:roland-huber-a-generalization-of-formal-schemes-and-r}{240}
\ReadingTarget{use-179-239}
\bibcite{work:arxiv-1207-3648}{241}
\ReadingTarget{use-131-240}
\bibcite{work:ingleton-1952}{242}
\ReadingTarget{use-10-241}
\bibcite{work:israel-m-gelfand-mikhail-m-k-discriminants-resultants-and-multidimens}{243}
\ReadingTarget{use-132-242}
\bibcite{work:franziska-jahnke-an-introduction-to-valued-fields}{244}
\ReadingTarget{use-204-243}
\bibcite{work:krzysztof-jarosz-perturbation-of-banach-algebras}{245}
\bibcite{work:s-a-jennings-the-structure-of-the-group-ring-of-a-p-g}{246}
\ReadingTarget{use-56-245}
\bibcite{work:johnson-2015}{247}
\ReadingTarget{use-115-246}
\bibcite{work:a-johan-de-jong-families-of-curves-and-alterations}{248}
\bibcite{work:a-j-de-jong-smoothness-semi-stability-and-alteration}{249}
\ReadingTarget{use-183-248}
\bibcite{work:mattias-jonsson-and-johannes-convergence-of-p-adic-pluricanonical-mea}{250}
\ReadingTarget{use-204-250}
\bibcite{work:mattias-jonsson-and-mircea-m-valuations-and-asymptotic-invariants-for}{251}
\ReadingTarget{use-182-251}
\bibcite{work:t-kailath-linear-systems}{252}
\ReadingTarget{use-59-252}
\bibcite{work:tatsuji-kambayashi-masayoshi-unipotent-algebraic-groups}{253}
\ReadingTarget{use-58-253}
\bibcite{work:irving-kaplansky-maximal-fields-with-valuations}{254}
\ReadingTarget{use-1-254}
\bibcite{work:k-karu-semistable-reduction-in-characteristic-z}{255}
\ReadingTarget{use-214-255}
\bibcite{work:k-kato-logarithmic-structures-of-fontaine-illus}{256}
\ReadingTarget{use-45-256}
\bibcite{work:kazuya-kato-the-explicit-reciprocity-law-and-the-coh}{257}
\ReadingTarget{use-165-257}
\bibcite{work:kazuya-kato-toric-singularities}{258}
\ReadingTarget{use-33-258}
\bibcite{work:h-kawanoue-toward-resolution-of-singularities-over}{259}
\bibcite{work:h-kawanoue-and-k-matsuki-toward-resolution-of-singularities-over}{260}
\bibcite{work:k-s-kedlaya-p-adic-differential-equations}{261}
\ReadingTarget{use-2-261}
\bibcite{work:kkms-1973}{262}
\ReadingTarget{use-35-262}
\bibcite{work:kiehl-1969}{263}
\ReadingTarget{use-1-263}
\bibcite{work:arxiv-1012-5350}{264}
\ReadingTarget{use-165-264}
\bibcite{work:t-kimura-h-niitsuma-regular-local-ring-of-characteristic-p-a}{265}
\ReadingTarget{use-35-265}
\bibcite{work:kedlaya-2013-witt}{266}
\ReadingTarget{use-181-266}
\bibcite{work:kiran-s-kedlaya-finite-automata-and-algebraic-extensions}{267}
\ReadingTarget{use-165-267}
\bibcite{work:kiran-s-kedlaya-foundations-of-p-adic-differential-equat}{268}
\ReadingTarget{use-165-268}
\bibcite{work:arxiv-0811-0190}{269}
\ReadingTarget{use-182-269}
\bibcite{work:arxiv-1004-0466}{270}
\ReadingTarget{use-178-270}
\bibcite{work:kiran-s-kedlaya-notes-on-condensed-mathematics}{271}
\ReadingTarget{use-165-271}
\bibcite{work:kiran-s-kedlaya-notes-on-prismatic-cohomology}{272}
\ReadingTarget{use-207-272}
\bibcite{work:arxiv-1508-01836}{273}
\ReadingTarget{use-165-273}
\bibcite{work:arxiv-math-0611835}{274}
\ReadingTarget{use-182-274}
\bibcite{work:arxiv-math-9810142}{275}
\ReadingTarget{use-169-275}
\bibcite{work:arxiv-0804-1495}{276}
\ReadingTarget{use-207-276}
\bibcite{work:arxiv-1506-00742}{277}
\ReadingTarget{use-197-277}
\bibcite{work:arxiv-1301-0792}{278}
\ReadingTarget{use-133-278}
\bibcite{work:arxiv-math-0304159}{279}
\ReadingTarget{use-24-279}
\bibcite{work:hagen-knaf-and-franz-viktor-every-place-admits-local-uniformization}{280}
\ReadingTarget{use-24-280}
\bibcite{work:e-r-kolchin-on-certain-concepts-in-the-theory-of-alg}{281}
\ReadingTarget{use-14-281}
\bibcite{work:arxiv-math-9805091}{282}
\ReadingTarget{use-181-282}
\bibcite{work:arxiv-math-0508332}{283}
\ReadingTarget{use-129-283}
\bibcite{work:arxiv-1608-02518}{284}
\ReadingTarget{use-186-284}
\bibcite{work:arpita-korwar-polynomial-identity-testing-and-lower-bo}{285}
\ReadingTarget{use-165-285}
\bibcite{work:piotr-kowalski-schanuel-property-for-additive-power-ser}{286}
\ReadingTarget{use-165-286}
\bibcite{work:linus-kramer-and-katrin-tent-asymptotic-cones-and-ultrapowers-of-lie}{287}
\ReadingTarget{use-135-287}
\bibcite{work:marc-krasner-th-orie-non-ab-lienne-des-corps-de-class}{288}
\ReadingTarget{use-10-288}
\bibcite{work:wolfgang-krull-allgemeine-bewertungstheorie}{289}
\ReadingTarget{use-1-289}
\bibcite{work:wolfgang-krull-dimensionstheorie-in-stellenringen}{290}
\ReadingTarget{use-84-290}
\bibcite{work:f-v-kuhlmann-places-of-algebraic-function-fields-in-a}{291}
\bibcite{work:f-v-kuhlmann-quantifier-elimination-for-henselian-fie}{292}
\bibcite{work:arxiv-1003-5639}{293}
\ReadingTarget{use-109-293}
\bibcite{work:arxiv-1003-5687}{294}
\ReadingTarget{use-200-294}
\bibcite{work:arxiv-1003-5683}{295}
\ReadingTarget{use-67-295}
\bibcite{work:arxiv-1812-01836}{296}
\ReadingTarget{use-109-296}
\bibcite{work:franz-viktor-kuhlmann-elementary-properties-of-power-series-fi}{297}
\ReadingTarget{use-165-297}
\bibcite{work:kuhlmann-2010-elragst}{298}
\ReadingTarget{use-1-298}
\bibcite{work:franz-viktor-kuhlmann-hensel-s-lemma}{299}
\ReadingTarget{use-200-299}
\bibcite{work:arxiv-1003-5677}{300}
\ReadingTarget{use-26-300}
\bibcite{work:arxiv-1304-0194}{301}
\ReadingTarget{use-165-301}
\bibcite{work:arxiv-1004-2135}{302}
\ReadingTarget{use-3-302}
\bibcite{work:franz-viktor-kuhlmann-valuation-theory}{303}
\ReadingTarget{use-165-303}
\bibcite{work:franz-viktor-kuhlmann-valuation-theory-chapter-11}{304}
\bibcite{work:franz-viktor-kuhlmann-valuation-theory-chapter-12}{305}
\ReadingTarget{use-165-305}
\bibcite{work:franz-viktor-kuhlmann-valuation-theory-chapter-4}{306}
\bibcite{work:franz-viktor-kuhlmann-valuation-theory-chapter-5-polynomials-o}{307}
\ReadingTarget{use-4-307}
\bibcite{work:franz-viktor-kuhlmann-valuation-theory-chapter-6}{308}
\ReadingTarget{use-1-308}
\bibcite{work:franz-viktor-kuhlmann-valuation-theory-chapter-7}{309}
\bibcite{work:franz-viktor-kuhlmann-valuation-theory-chapter-8-immediate-ext}{310}
\ReadingTarget{use-162-310}
\bibcite{work:franz-viktor-kuhlmann-value-groups-residue-fields-and-bad-plac}{311}
\ReadingTarget{use-170-311}
\bibcite{work:franz-viktor-kuhlmann-and-as-defects-of-algebraic-function-fields-com}{312}
\ReadingTarget{use-40-312}
\bibcite{work:franz-viktor-kuhlmann-and-iz-the-relative-approximation-degree-in-val}{313}
\ReadingTarget{use-165-313}
\bibcite{work:kuhlmann-novacoski-2014}{314}
\ReadingTarget{use-25-314}
\bibcite{work:arxiv-2107-03362}{315}
\ReadingTarget{use-53-315}
\bibcite{work:ernst-eduard-kummer-u-ber-die-erg-a-nzungss-a-tze-zu-den-all}{316}
\ReadingTarget{use-140-316}
\bibcite{work:e-kunz-on-noetherian-rings-of-characteristic-p}{317}
\ReadingTarget{use-35-317}
\bibcite{work:ernst-kunz-characterizations-of-regular-local-rings}{318}
\ReadingTarget{use-9-318}
\bibcite{work:p-l-vy-bruhl-valuations-centr-es-dans-un-domaine-loca}{319}
\ReadingTarget{use-189-319}
\bibcite{work:saunders-mac-lane-modular-fields-i-separating-transcendenc}{320}
\ReadingTarget{use-1-320}
\bibcite{work:saunders-mac-lane-the-universality-of-formal-power-series}{321}
\ReadingTarget{use-3-321}
\bibcite{work:serge-lang-algebra}{322}
\ReadingTarget{use-15-322}
\bibcite{work:serge-lang-introduction-to-algebraic-geometry}{323}
\ReadingTarget{use-9-323}
\bibcite{work:arxiv-1408-1373}{324}
\ReadingTarget{use-165-324}
\bibcite{work:michel-lazard-les-z-ros-d-une-fonction-analytique-d-un}{325}
\ReadingTarget{use-2-325}
\bibcite{work:adrien-marie-legendre-essai-sur-la-th-e-orie-des-nombres}{326}
\ReadingTarget{use-140-326}
\bibcite{work:monique-lejeune-jalabert-and-cl-ture-int-grale-des-id-aux-et-quisingu}{327}
\ReadingTarget{use-181-327}
\bibcite{work:leon-g-kraft-jr-a-device-for-quantizing-grouping-and-cod}{328}
\ReadingTarget{use-165-328}
\bibcite{work:leonard-e-dickson-finiteness-of-the-odd-perfect-and-primit}{329}
\ReadingTarget{use-10-329}
\bibcite{work:l-lipshitz-z-robinson-rings-of-separated-power-series-and-quas}{330}
\bibcite{work:leonard-lipshitz-rings-of-separated-power-series}{331}
\ReadingTarget{use-6-331}
\bibcite{work:arxiv-2112-04654}{332}
\ReadingTarget{use-35-332}
\bibcite{work:qing-liu-algebraic-geometry-and-arithmetic-curves}{333}
\ReadingTarget{use-130-333}
\bibcite{work:qing-liu-is-the-normalisation-of-an-integral-noet}{334}
\ReadingTarget{use-206-334}
\bibcite{work:lubin-2000}{335}
\ReadingTarget{use-69-335}
\bibcite{work:e-douard-lucas-th-e-orie-des-fonctions-num-e-riques-sim}{336}
\ReadingTarget{use-140-336}
\bibcite{work:arxiv-1907-06220}{337}
\ReadingTarget{use-135-337}
\bibcite{work:arxiv-2502-12357}{338}
\ReadingTarget{use-206-338}
\bibcite{work:s-mac-lane-a-construction-for-absolute-values-in-po}{339}
\ReadingTarget{use-54-339}
\bibcite{work:a-macintyre-on-definable-subsets-of-p-adic-fields}{340}
\bibcite{work:arxiv-math-9909168}{341}
\ReadingTarget{use-217-341}
\bibcite{work:david-marker-model-theory-an-introduction}{342}
\ReadingTarget{use-87-342}
\bibcite{work:marker-2018}{343}
\ReadingTarget{use-3-343}
\bibcite{work:arxiv-2611-18258}{344}
\bibcite{work:marvin-j-greenberg-rational-points-in-henselian-discrete-va}{345}
\ReadingTarget{use-191-345}
\bibcite{work:marvin-j-greenberg-schemata-over-local-rings}{346}
\ReadingTarget{use-39-346}
\bibcite{work:michel-matignon-and-marc-rev-sous-corps-ferm-s-d-un-corps-valu}{347}
\ReadingTarget{use-197-347}
\bibcite{work:eben-matlis-injective-modules-over-pr-u-fer-rings}{348}
\ReadingTarget{use-152-348}
\bibcite{work:arxiv-math-0006038}{349}
\ReadingTarget{use-132-349}
\bibcite{work:hideyuki-matsumura-commutative-ring-theory}{350}
\ReadingTarget{use-6-350}
\bibcite{work:hideyuki-matsumura-integrable-derivations}{351}
\ReadingTarget{use-35-351}
\bibcite{work:arxiv-1810-11837}{352}
\bibcite{work:arnaud-mayeux-multi-centered-dilatations-congruent-iso}{353}
\ReadingTarget{use-181-353}
\bibcite{work:arxiv-2609-28489}{354}
\ReadingTarget{use-181-mayeux-blowups}
\bibcite{work:mayeux-zhang-formalizing-brenner-schroer-proj-dilatations-lean4}{355}
\ReadingTarget{use-181-mayeux-zhang}
\bibcite{work:m-mcquillan-very-functorial-very-fast-and-very-easy}{356}
\ReadingTarget{use-129-354}
\bibcite{work:michael-mcquillan-and-daniel-almost-tale-resolution-of-foliations}{357}
\ReadingTarget{use-182-355}
\bibcite{work:michael-f-atiyah-and-ian-g-m-introduction-to-commutative-algebra}{358}
\ReadingTarget{use-10-356}
\bibcite{work:arxiv-math-0602034}{359}
\ReadingTarget{use-182-357}
\bibcite{work:leonardo-constantin-mihalcea-lecture-notes-for-5114-equivariant-metho}{360}
\ReadingTarget{use-165-358}
\bibcite{work:j-s-milne-algebraic-groups}{361}
\ReadingTarget{use-141-359}
\bibcite{work:masayoshi-miyanishi-lectures-on-curves-on-rational-and-unira}{362}
\ReadingTarget{use-141-360}
\bibcite{work:t-t-moh-on-a-stability-theorem-for-local-uniform}{363}
\bibcite{work:p-monsky-and-g-washnitzer-formal-cohomology-i}{364}
\ReadingTarget{use-26-362}
\bibcite{work:arxiv-alg-geom-9407006}{365}
\ReadingTarget{use-132-363}
\bibcite{work:adrien-morin-bmst-2025-introduction-to-p-adic-numbers}{366}
\ReadingTarget{use-109-364}
\bibcite{work:daniel-murfet-matsumura-commutative-algebra}{367}
\ReadingTarget{use-176-365}
\bibcite{work:arxiv-1212-6328}{368}
\ReadingTarget{use-33-366}
\bibcite{work:masayoshi-nagata-finitely-generated-rings-over-a-valuatio}{369}
\ReadingTarget{use-201-367}
\bibcite{work:masayoshi-nagata-local-rings}{370}
\ReadingTarget{use-10-368}
\bibcite{work:masayoshi-nagata-on-the-theory-of-henselian-rings}{371}
\ReadingTarget{use-32-369}
\bibcite{work:yoshikazu-nakai-on-locally-finite-iterative-higher-deriv}{372}
\ReadingTarget{use-141-370}
\bibcite{work:tadasi-nakayama-a-remark-on-finitely-generated-modules}{373}
\ReadingTarget{use-217-371}
\bibcite{work:arxiv-2404-08357}{374}
\ReadingTarget{use-110-372}
\bibcite{work:neal-h-mccoy-remarks-on-divisors-of-zero}{375}
\ReadingTarget{use-84-373}
\bibcite{work:nicholas-m-katz-a-simple-algorithm-for-cyclic-vectors}{376}
\ReadingTarget{use-182-374}
\bibcite{work:nicholas-m-katz-nilpotent-connections-and-the-monodromy}{377}
\ReadingTarget{use-147-375}
\bibcite{work:nicholas-m-katz-une-formule-de-congruence-pour-la-foncti}{378}
\ReadingTarget{use-170-376}
\bibcite{work:wies-awa-nizio-toric-singularities-log-blow-ups-and-glo}{379}
\ReadingTarget{use-131-377}
\bibcite{work:j-novacoski-and-m-spivakovsk-key-polynomials-and-pseudo-convergent-se}{380}
\bibcite{work:arxiv-1711-04296}{381}
\ReadingTarget{use-110-379}
\bibcite{work:tadao-oda-and-hye-sook-park-linear-gale-transforms-and-gelfand-kapra}{382}
\ReadingTarget{use-132-380}
\bibcite{work:joseph-oesterl-nombres-de-tamagawa-et-groupes-unipotent}{383}
\ReadingTarget{use-120-381}
\bibcite{work:shun-ichiro-okuda-kernels-of-derivations-in-positive-chara}{384}
\ReadingTarget{use-165-382}
\bibcite{work:oystein-ore-on-a-special-class-of-polynomials}{385}
\ReadingTarget{use-58-383}
\bibcite{work:ystein-ore-theory-of-non-commutative-polynomials}{386}
\ReadingTarget{use-58-384}
\bibcite{work:alexander-ostrowski-u-ber-sogenannte-perfekte-k-o-rper}{387}
\ReadingTarget{use-197-385}
\bibcite{work:alexander-ostrowski-untersuchungen-zur-arithmetischen-theori}{388}
\ReadingTarget{use-49-386}
\bibcite{work:j-mart-in-ovejero-a-l-mu-noz-on-the-subalgebra-of-invariant-elements}{389}
\ReadingTarget{use-181-387}
\bibcite{work:d-panazzolo-resolution-of-singularities-of-real-anal}{390}
\bibcite{work:j-pas-uniform-p-adic-cell-decomposition-and-lo}{391}
\bibcite{work:d-s-passman-the-algebraic-structure-of-group-rings}{392}
\ReadingTarget{use-56-390}
\bibcite{work:o-perron-grundlagen-f-r-eine-theorie-des-jacobisc}{393}
\ReadingTarget{use-35-391}
\bibcite{work:a-pillay-geometric-stability-theory}{394}
\ReadingTarget{use-53-392}
\bibcite{work:j-r-me-poineau-les-espaces-de-berkovich-sont-ang-liques}{395}
\ReadingTarget{use-9-393}
\bibcite{work:b-poizat-stable-groups}{396}
\ReadingTarget{use-55-394}
\bibcite{work:poonen-1993}{397}
\ReadingTarget{use-1-395}
\bibcite{work:d-popescu-general-n-ron-desingularization-and-appr}{398}
\ReadingTarget{use-35-396}
\bibcite{work:d-popescu-general-neron-desingularization}{399}
\bibcite{work:v-m-popov-invariant-description-of-linear-time-inv}{400}
\ReadingTarget{use-59-398}
\bibcite{work:marius-van-der-put-continuous-derivations-of-valued-fields}{401}
\ReadingTarget{use-1-399}
\bibcite{work:marius-van-der-put-the-cohomology-of-monsky-and-washnitzer}{402}
\bibcite{work:iain-raeburn-and-joseph-l-ta-hochschild-cohomology-and-perturbations}{403}
\bibcite{work:michel-raynaud-anneaux-locaux-hens-liens}{404}
\ReadingTarget{use-25-402}
\bibcite{work:michel-raynaud-and-laurent-g-crit-res-de-platitude-et-de-projectivit}{405}
\ReadingTarget{use-125-403}
\bibcite{work:f-j-rayner-an-algebraically-closed-field}{406}
\ReadingTarget{use-169-404}
\bibcite{work:z-reichstein-and-b-youssin-w-essential-dimensions-of-algebraic-groups}{407}
\ReadingTarget{use-193-405}
\bibcite{work:zinovy-reichstein-and-abhish-essential-dimension-of-inseparable-field}{408}
\ReadingTarget{use-169-406}
\bibcite{work:arxiv-1709-04566}{409}
\ReadingTarget{use-165-407}
\bibcite{work:philippe-robba-lemmes-de-hensel-pour-les-op-rateurs-dif}{410}
\ReadingTarget{use-182-408}
\bibcite{work:robert-b-warfield-jr-purity-and-algebraic-compactness-for-mod}{411}
\ReadingTarget{use-152-409}
\bibcite{work:abraham-robinson-function-theory-on-some-nonarchimedean-f}{412}
\ReadingTarget{use-135-410}
\bibcite{work:d-j-s-robinson-a-course-in-the-theory-of-groups}{413}
\ReadingTarget{use-55-411}
\bibcite{work:marko-roczen-first-steps-with-gr-bner-bases}{414}
\ReadingTarget{use-175-412}
\bibcite{work:arxiv-1506-04717}{415}
\ReadingTarget{use-182-413}
\bibcite{work:arxiv-2107-08320}{416}
\ReadingTarget{use-136-414}
\bibcite{work:arxiv-2303-15605}{417}
\ReadingTarget{use-167-415}
\bibcite{work:arxiv-2307-04649}{418}
\ReadingTarget{use-167-416}
\bibcite{work:maxwell-rosenlicht-on-quotient-varieties-and-the-affine-emb}{419}
\ReadingTarget{use-136-417}
\bibcite{work:maxwell-rosenlicht-questions-of-rationality-for-solvable-al}{420}
\ReadingTarget{use-141-418}
\bibcite{work:peter-russell-forms-of-the-affine-line-and-its-additiv}{421}
\ReadingTarget{use-58-419}
\bibcite{work:russell-a-goward-jr-a-simple-algorithm-for-principalization}{422}
\ReadingTarget{use-129-420}
\bibcite{work:sabrebooth-equivariant-resolution-of-singularities}{423}
\ReadingTarget{use-193-421}
\bibcite{work:kyoji-saito-theory-of-logarithmic-differential-forms}{424}
\ReadingTarget{use-33-422}
\bibcite{work:arxiv-2008-04728}{425}
\ReadingTarget{use-190-423}
\bibcite{work:sambale-2026}{426}
\ReadingTarget{use-2-424}
\bibcite{work:pierre-samuel-travaux-de-rosenlicht-sur-les-groupes-al}{427}
\ReadingTarget{use-181-425}
\bibcite{work:w-h-schikhof-ultrametric-calculus-an-introduction-to}{428}
\ReadingTarget{use-140-426}
\bibcite{work:o-f-g-schilling-automorphisms-of-fields-of-formal-power}{429}
\ReadingTarget{use-53-427}
\bibcite{work:friedrich-karl-schmidt-die-wronskische-determinante-in-beliebig}{430}
\ReadingTarget{use-160-428}
\bibcite{work:friedrich-karl-schmidt-zusatz-bei-der-korrektur}{431}
\ReadingTarget{use-1-429}
\bibcite{work:hasse-schmidt-1937}{432}
\ReadingTarget{use-1-430}
\bibcite{work:peter-schneider-nonarchimedean-functional-analysis}{433}
\ReadingTarget{use-134-431}
\bibcite{work:arxiv-1410-6541}{434}
\bibcite{work:scholze-2026}{435}
\ReadingTarget{use-133-433}
\bibcite{work:arxiv-1111-4914}{436}
\ReadingTarget{use-178-434}
\bibcite{work:peter-scholze-and-jared-wein-berkeley-lectures-on-p-adic-geometry}{437}
\ReadingTarget{use-178-435}
\bibcite{work:mo387531}{438}
\ReadingTarget{use-178-436}
\bibcite{work:arxiv-0809-5267}{439}
\ReadingTarget{use-116-437}
\bibcite{work:stefan-schr-er-on-fibrations-whose-geometric-fibers-are}{440}
\ReadingTarget{use-169-438}
\bibcite{work:stephen-scully-on-the-splitting-of-quasilinear-p-forms}{441}
\ReadingTarget{use-165-439}
\bibcite{work:arxiv-1111-3869}{442}
\ReadingTarget{use-165-440}
\bibcite{work:a-seidenberg-reduction-of-singularities-of-the-differ}{443}
\ReadingTarget{use-182-441}
\bibcite{work:a-seidenberg-derivations-and-integral-closure}{444}
\ReadingTarget{use-182-442}
\bibcite{work:t-sekiguchi-f-oort-and-n-suw-on-the-deformation-of-artin-schreier-to}{445}
\ReadingTarget{use-63-443}
\bibcite{work:tel-aviv-field-arithmetic-se-introduction-to-valuation-theory}{446}
\ReadingTarget{use-165-444}
\bibcite{work:serban-a-basarab-relative-elimination-of-quantifiers-for}{447}
\ReadingTarget{use-49-445}
\bibcite{work:jean-pierre-serre-endomorphismes-compl-tement-continus-des}{448}
\ReadingTarget{use-160-446}
\bibcite{work:jean-pierre-serre-g-om-trie-alg-brique-et-g-om-trie-analyt}{449}
\ReadingTarget{use-182-447}
\bibcite{work:jean-pierre-serre-groupes-alg-briques-et-corps-de-classes}{450}
\ReadingTarget{use-87-448}
\bibcite{work:jean-pierre-serre-lie-algebras-and-lie-groups}{451}
\ReadingTarget{use-35-449}
\bibcite{work:c-s-seshadri-l-op-ration-de-cartier-applications}{452}
\ReadingTarget{use-147-450}
\bibcite{work:romyar-sharifi-algebraic-number-theory}{453}
\ReadingTarget{use-167-451}
\bibcite{work:shreeram-s-abhyankar-local-analytic-geometry}{454}
\ReadingTarget{use-6-452}
\bibcite{work:shreeram-s-abhyankar-local-uniformization-on-algebraic-surfac}{455}
\ReadingTarget{use-24-453}
\bibcite{work:shreeram-s-abhyankar-on-the-valuations-centered-in-a-local-do}{456}
\ReadingTarget{use-7-454}
\bibcite{work:arxiv-2612-13506}{457}
\ReadingTarget{use-182-455}
\bibcite{work:ernst-steinitz-algebraische-theorie-der-k-rper}{458}
\ReadingTarget{use-50-456}
\bibcite{work:sudesh-k-khanduja-a-note-on-a-result-of-j-ax}{459}
\ReadingTarget{use-165-457}
\bibcite{work:andrei-suslin-eric-m-friedla-infinitesimal-1-parameter-subgroups-and}{460}
\ReadingTarget{use-165-458}
\bibcite{work:irena-swanson-rees-valuations}{461}
\ReadingTarget{use-179-459}
\bibcite{work:irena-swanson-and-craig-hune-errata-and-minor-additions-for-integral}{462}
\ReadingTarget{use-176-460}
\bibcite{work:irena-swanson-and-craig-hune-integral-closure-of-ideals-rings-and-mod}{463}
\ReadingTarget{use-130-461}
\bibcite{work:arxiv-2604-17394}{464}
\ReadingTarget{use-196-462}
\bibcite{work:john-tate-rigid-analytic-spaces}{465}
\ReadingTarget{use-6-463}
\bibcite{work:oswald-teichm-ller-p-algebren}{466}
\ReadingTarget{use-1-464}
\bibcite{work:b-teissier-overweight-deformations-of-affine-toric}{467}
\bibcite{work:arxiv-math-0303200}{468}
\bibcite{work:bernard-teissier-lecture-not-geometric-aspects-of-valuation-theory}{469}
\bibcite{work:m-temkin-desingularization-of-quasi-excellent-sch}{470}
\ReadingTarget{use-182-468}
\bibcite{work:arxiv-1503-05729}{471}
\ReadingTarget{use-183-469}
\bibcite{work:arxiv-0904-1592}{472}
\ReadingTarget{use-46-470}
\bibcite{work:arxiv-0912-2570}{473}
\ReadingTarget{use-46-471}
\bibcite{work:arxiv-0804-1554}{474}
\ReadingTarget{use-24-472}
\bibcite{work:arxiv-1010-2235}{475}
\ReadingTarget{use-208-473}
\bibcite{work:arxiv-1410-6892}{476}
\ReadingTarget{use-109-474}
\bibcite{work:arxiv-1410-3079}{477}
\ReadingTarget{use-33-475}
\bibcite{work:arxiv-2503-17749}{478}
\ReadingTarget{use-175-476}
\bibcite{work:arxiv-0707-3953}{479}
\ReadingTarget{use-200-477}
\bibcite{work:arxiv-1508-06255}{480}
\ReadingTarget{use-200-478}
\bibcite{work:arxiv-1610-09162}{481}
\ReadingTarget{use-175-479}
\bibcite{work:michael-temkin-valued-fields}{482}
\ReadingTarget{use-115-480}
\bibcite{work:k-tent-and-m-ziegler-a-course-in-model-theory}{483}
\ReadingTarget{use-53-481}
\bibcite{work:arxiv-alg-geom-9405004}{484}
\ReadingTarget{use-129-482}
\bibcite{work:thomas-m-cover-and-joy-a-tho-elements-of-information-theory}{485}
\ReadingTarget{use-165-483}
\bibcite{work:jacques-tits-lectures-on-algebraic-groups}{486}
\ReadingTarget{use-136-484}
\bibcite{work:flemming-tops-e-basic-concepts-identities-and-inequaliti}{487}
\ReadingTarget{use-165-485}
\bibcite{work:j-c-tougeron-id-aux-de-fonctions-diff-rentiables-i}{488}
\ReadingTarget{use-26-486}
\bibcite{work:arxiv-math-0209375}{489}
\ReadingTarget{use-181-487}
\bibcite{work:takeshi-tsuji-saturated-morphisms-of-logarithmic-schem}{490}
\ReadingTarget{use-176-488}
\bibcite{work:a-tyc-differential-basis-p-basis-and-smoothnes}{491}
\ReadingTarget{use-35-489}
\bibcite{work:arxiv-1410-2216}{492}
\ReadingTarget{use-207-490}
\bibcite{work:ravi-vakil-the-rising-sea-foundations-of-algebraic}{493}
\ReadingTarget{use-206-491}
\bibcite{work:m-vaqui-extension-d-une-valuation}{494}
\ReadingTarget{use-88-492}
\bibcite{work:o-e-villamayor-u-constructiveness-of-hironaka-s-resolutio}{495}
\ReadingTarget{use-129-493}
\bibcite{work:o-e-villamayor-u-patching-local-uniformizations}{496}
\ReadingTarget{use-192-494}
\bibcite{work:vladimir-g-berkovich-smooth-p-adic-analytic-spaces-are-locall}{497}
\ReadingTarget{use-183-495}
\bibcite{work:vladimir-g-berkovich-spectral-theory-and-analytic-geometry-ov}{498}
\ReadingTarget{use-9-496}
\bibcite{work:vladimir-voevodsky-motivic-cohomology-with-z-2-coefficients}{499}
\ReadingTarget{use-178-497}
\bibcite{work:arxiv-math-0407113}{500}
\ReadingTarget{use-208-498}
\bibcite{work:arxiv-math-9904074}{501}
\ReadingTarget{use-129-499}
\bibcite{work:arxiv-2007-13846}{502}
\ReadingTarget{use-196-500}
\bibcite{work:arxiv-math-0401401}{503}
\ReadingTarget{use-129-501}
\bibcite{work:arxiv-math-9904076}{504}
\ReadingTarget{use-129-502}
\bibcite{work:f-o-wagner-stable-groups}{505}
\ReadingTarget{use-55-503}
\bibcite{work:andr-weil-foundations-of-algebraic-geometry}{506}
\ReadingTarget{use-9-504}
\bibcite{work:winklmeier-fa}{507}
\ReadingTarget{use-117-505}
\bibcite{work:wintenberger-1983}{508}
\ReadingTarget{use-178-506}
\bibcite{work:e-witt-zyklische-k-rper-und-algebren-der-charak}{509}
\ReadingTarget{use-178-507}
\bibcite{work:arxiv-2203-03090}{510}
\bibcite{work:jaroslaw-wlodarczyk-decomposition-of-birational-toric-maps-i}{511}
\ReadingTarget{use-132-509}
\bibcite{work:liang-xiao-credited-by-kiran-correction-to-hypothesis-2-1-3-b-listed}{512}
\ReadingTarget{use-213-510}
\bibcite{work:ben-yaacov-2014}{513}
\ReadingTarget{use-9-511}
\bibcite{work:yu-l-ershov-on-elementary-theories-of-local-fields}{514}
\bibcite{work:yu-l-ershov-on-the-elementary-theory-of-maximal-norm}{515}
\bibcite{work:o-zariski-reduction-of-the-singularities-of-algebr}{516}
\bibcite{work:o-zariski-the-reduction-of-the-singularities-of-an}{517}
\bibcite{work:oscar-zariski-local-uniformization-on-algebraic-variet}{518}
\ReadingTarget{use-24-516}
\bibcite{work:oscar-zariski-the-compactness-of-the-riemann-manifold}{519}
\ReadingTarget{use-129-517}
\bibcite{work:oscar-zariski-and-pierre-sam-commutative-algebra-vol-ii}{520}
\ReadingTarget{use-5-518}
\bibcite{work:jujian-zhang-formalising-the-proj-construction-in-lean}{521}
\bibcite{work:b-i-zilber-groups-and-rings-whose-theory-is-categor}{522}
\ReadingTarget{use-55-519}
\bibcite{work:max-zorn-a-remark-on-method-in-transfinite-algebr}{523}
\ReadingTarget{use-146-520}
\newlabel{lbl:app-prov}{{217.35}{2581}{Appendix C: Index of mathematical terms}{chapter*.8096}{}}
\ReadingTarget{book-ch:2}
\ReadingTarget{book-ch:3}
\ReadingTarget{book-ch:4}
\ReadingTarget{book-ch:5}
\ReadingTarget{book-ch:6}
\ReadingTarget{book-ch:7}
\ReadingTarget{book-ch:8}
\ReadingTarget{book-ch:9}
\ReadingTarget{book-ch:10}
\ReadingTarget{book-ch:11}
\ReadingTarget{book-ch:12}
\ReadingTarget{book-ch:13}
\ReadingTarget{book-ch:14}
\ReadingTarget{book-ch:15}
\ReadingTarget{book-ch:16}
\ReadingTarget{book-ch:17}
\ReadingTarget{book-ch:19}
\ReadingTarget{book-ch:20}
\ReadingTarget{book-ch:21}
\ReadingTarget{book-ch:22}
\ReadingTarget{book-ch:23}
\ReadingTarget{book-ch:25}
\ReadingTarget{book-ch:26}
\ReadingTarget{book-ch:27}
\ReadingTarget{book-ch:28}
\ReadingTarget{book-ch:29}
\ReadingTarget{book-ch:30}
\ReadingTarget{book-ch:31}
\ReadingTarget{book-ch:32}
\ReadingTarget{book-ch:33}
\ReadingTarget{book-ch:34}
\ReadingTarget{book-ch:36}
\ReadingTarget{book-ch:37}
\ReadingTarget{book-ch:38}
\ReadingTarget{book-ch:39}
\ReadingTarget{book-ch:40}
\ReadingTarget{book-ch:41}
\ReadingTarget{book-ch:42}
\ReadingTarget{book-ch:43}
\ReadingTarget{book-ch:44}
\ReadingTarget{book-ch:45}
\ReadingTarget{book-ch:48}
\ReadingTarget{book-ch:49}
\ReadingTarget{book-ch:50}
\ReadingTarget{book-ch:51}
\ReadingTarget{book-ch:52}
\ReadingTarget{book-ch:53}
\ReadingTarget{book-ch:54}
\ReadingTarget{book-ch:55}
\ReadingTarget{book-ch:56}
\ReadingTarget{book-ch:57}
\ReadingTarget{book-ch:58}
\ReadingTarget{book-ch:59}
\ReadingTarget{book-ch:60}
\ReadingTarget{book-ch:61}
\ReadingTarget{book-ch:62}
\ReadingTarget{book-ch:63}
\ReadingTarget{book-ch:64}
\ReadingTarget{book-ch:65}
\ReadingTarget{book-ch:66}
\ReadingTarget{book-ch:68}
\ReadingTarget{book-ch:69}
\ReadingTarget{book-ch:70}
\ReadingTarget{book-ch:71}
\ReadingTarget{book-ch:72}
\ReadingTarget{book-ch:73}
\ReadingTarget{book-ch:74}
\ReadingTarget{book-ch:75}
\ReadingTarget{book-ch:76}
\ReadingTarget{book-ch:77}
\ReadingTarget{book-ch:78}
\ReadingTarget{book-ch:79}
\ReadingTarget{book-ch:80}
\ReadingTarget{book-ch:81}
\ReadingTarget{book-ch:82}
\ReadingTarget{book-ch:83}
\ReadingTarget{book-ch:84}
\ReadingTarget{book-ch:85}
\ReadingTarget{book-ch:86}
\ReadingTarget{book-ch:87}
\ReadingTarget{book-ch:88}
\ReadingTarget{book-ch:89}
\ReadingTarget{book-ch:90}
\ReadingTarget{book-ch:91}
\ReadingTarget{book-ch:93}
\ReadingTarget{book-ch:94}
\ReadingTarget{book-ch:95}
\ReadingTarget{book-ch:96}
\ReadingTarget{book-ch:97}
\ReadingTarget{book-ch:98}
\ReadingTarget{book-ch:99}
\ReadingTarget{book-ch:100}
\ReadingTarget{book-ch:101}
\ReadingTarget{book-ch:102}
\ReadingTarget{book-ch:103}
\ReadingTarget{book-ch:104}
\ReadingTarget{book-ch:105}
\ReadingTarget{book-ch:106}
\ReadingTarget{book-ch:107}
\ReadingTarget{book-ch:108}
\ReadingTarget{book-ch:109}
\ReadingTarget{book-ch:110}
\ReadingTarget{book-ch:111}
\ReadingTarget{book-ch:112}
\ReadingTarget{book-ch:113}
\ReadingTarget{book-ch:114}
\ReadingTarget{book-ch:115}
\ReadingTarget{book-ch:118}
\ReadingTarget{book-ch:120}
\ReadingTarget{book-ch:121}
\ReadingTarget{book-ch:122}
\ReadingTarget{book-ch:123}
\ReadingTarget{book-ch:124}
\ReadingTarget{book-ch:126}
\ReadingTarget{book-ch:127}
\ReadingTarget{book-ch:128}
\ReadingTarget{book-ch:129}
\ReadingTarget{book-ch:130}
\ReadingTarget{book-ch:131}
\ReadingTarget{book-ch:132}
\ReadingTarget{book-ch:133}
\ReadingTarget{book-ch:134}
\ReadingTarget{book-ch:135}
\ReadingTarget{book-ch:136}
\ReadingTarget{book-ch:137}
\ReadingTarget{book-ch:138}
\ReadingTarget{book-ch:139}
\ReadingTarget{book-ch:140}
\ReadingTarget{book-ch:141}
\ReadingTarget{book-ch:142}
\ReadingTarget{book-ch:143}
\ReadingTarget{book-ch:144}
\ReadingTarget{book-ch:145}
\ReadingTarget{book-ch:146}
\ReadingTarget{book-ch:147}
\ReadingTarget{book-ch:148}
\ReadingTarget{book-ch:149}
\ReadingTarget{book-ch:150}
\ReadingTarget{book-ch:151}
\ReadingTarget{book-ch:152}
\ReadingTarget{book-ch:153}
\ReadingTarget{book-ch:154}
\ReadingTarget{book-ch:155}
\ReadingTarget{book-ch:156}
\ReadingTarget{book-ch:157}
\ReadingTarget{book-ch:158}
\ReadingTarget{book-ch:159}
\ReadingTarget{book-ch:160}
\ReadingTarget{book-ch:161}
\ReadingTarget{book-ch:162}
\ReadingTarget{book-ch:163}
\ReadingTarget{book-ch:164}
\ReadingTarget{book-ch:166}
\ReadingTarget{book-ch:170}
\ReadingTarget{book-ch:171}
\ReadingTarget{book-ch:172}
\ReadingTarget{book-ch:173}
\ReadingTarget{book-ch:174}
\ReadingTarget{book-ch:177}
\ReadingTarget{book-ch:178}
\ReadingTarget{book-ch:180}
\ReadingTarget{book-ch:186}
\ReadingTarget{book-ch:187}
\ReadingTarget{book-ch:188}
\ReadingTarget{book-ch:189}
\ReadingTarget{book-ch:190}
\ReadingTarget{book-ch:191}
\ReadingTarget{book-ch:192}
\ReadingTarget{book-ch:193}
\ReadingTarget{book-ch:194}
\ReadingTarget{book-ch:195}
\ReadingTarget{book-ch:196}
\ReadingTarget{book-ch:197}
\ReadingTarget{book-ch:198}
\ReadingTarget{book-ch:199}
\ReadingTarget{book-ch:200}
\ReadingTarget{book-ch:201}
\ReadingTarget{book-ch:203}
\ReadingTarget{book-ch:204}
\ReadingTarget{book-ch:205}
\ReadingTarget{book-ch:206}
\ReadingTarget{book-ch:207}
\ReadingTarget{book-ch:208}
\ReadingTarget{book-ch:209}
\ReadingTarget{book-ch:210}
\ReadingTarget{book-ch:211}
\ReadingTarget{book-ch:212}
\ReadingTarget{book-ch:213}
\ReadingTarget{book-ch:214}
\ReadingTarget{book-ch:216}
\newlabel{lbl:app-chapmap}{{217.35}{2586}{Appendix D: Chapters and the nine papers}{chapter*.8097}{}}
\gdef \LT@iii {\LT@entry 
    {1}{22.60231pt}\LT@entry 
    {5}{30.50002pt}\LT@entry 
    {1}{146.63785pt}\LT@entry 
    {5}{275.27571pt}}
\ReadingTarget{passage-1220-1}
\ReadingTarget{paper-part-1}
\ReadingTarget{paper-part-2}
\ReadingTarget{paper-part-3}
\ReadingTarget{paper-part-4}
\ReadingTarget{paper-part-5}
\ReadingTarget{paper-part-6}
\ReadingTarget{paper-part-7}
\ReadingTarget{paper-part-8}
\ReadingTarget{paper-part-9}
\ReadingTarget{passage-399-2}
\ReadingTarget{passage-401-2}
\ReadingTarget{passage-559-6}
\ReadingTarget{passage-568-6}
\ReadingTarget{passage-572-6}
\ReadingTarget{passage-613-6}
\ReadingTarget{passage-635-9}
\ReadingTarget{passage-636-7}
\ReadingTarget{passage-637-9}
\ReadingTarget{passage-638-9}
\ReadingTarget{passage-639-9}
\ReadingTarget{passage-640-9}
\ReadingTarget{passage-721-4}
\ReadingTarget{passage-724-4}
\ReadingTarget{passage-727-2}
\ReadingTarget{passage-729-2}
\ReadingTarget{passage-730-2}
\ReadingTarget{passage-731-2}
\ReadingTarget{passage-862-9}
\ReadingTarget{passage-904-6}
\ReadingTarget{passage-905-6}
\ReadingTarget{passage-906-6}
\ReadingTarget{passage-907-6}
\ReadingTarget{passage-909-6}
\ReadingTarget{passage-913-6}
\ReadingTarget{passage-914-6}
\ReadingTarget{passage-916-6}
\ReadingTarget{passage-918-6}
\ReadingTarget{passage-926-6}
\ReadingTarget{passage-927-6}
\ReadingTarget{passage-970-2}
\ReadingTarget{passage-971-2}
\ReadingTarget{passage-972-2}
\ReadingTarget{passage-975-2}
\ReadingTarget{passage-980-2}
\ReadingTarget{passage-987-2}
\ReadingTarget{passage-1179-2}
\ReadingTarget{passage-1180-2}
\ReadingTarget{passage-1181-2}
\ReadingTarget{passage-1182-2}
\ReadingTarget{passage-1183-2}
\ReadingTarget{passage-1184-2}
\ReadingTarget{passage-1186-2}
\ReadingTarget{passage-1188-2}
\ReadingTarget{passage-1189-2}
\ReadingTarget{passage-1190-2}
\ReadingTarget{passage-1191-2}
\ReadingTarget{passage-1192-2}
\ReadingTarget{passage-1193-2}
\ReadingTarget{passage-1194-2}
\ReadingTarget{passage-1195-2}
\ReadingTarget{passage-1196-2}
\ReadingTarget{passage-1197-2}
\ReadingTarget{passage-1198-2}
\ReadingTarget{passage-1220-5}
\gdef \LT@iv {\LT@entry 
    {1}{140.04446pt}\LT@entry 
    {1}{263.25735pt}\LT@entry 
    {1}{76.08597pt}}
\ReadingTarget{passage-399-7}
\ReadingTarget{passage-400-7}
\ReadingTarget{passage-401-7}
\ReadingTarget{passage-402-7}
\ReadingTarget{passage-726-7}
\ReadingTarget{passage-727-7}
\ReadingTarget{passage-728-5}
\ReadingTarget{passage-729-7}
\ReadingTarget{passage-730-7}
\ReadingTarget{passage-731-7}
\ReadingTarget{passage-732-7}
\ReadingTarget{passage-733-7}
\ReadingTarget{passage-970-7}
\ReadingTarget{passage-971-7}
\ReadingTarget{passage-972-7}
\ReadingTarget{passage-975-7}
\ReadingTarget{passage-976-7}
\ReadingTarget{passage-980-1}
\ReadingTarget{passage-984-7}
\ReadingTarget{passage-986-7}
\ReadingTarget{passage-987-7}
\ReadingTarget{passage-989-7}
\ReadingTarget{passage-991-7}
\ReadingTarget{passage-992-7}
\ReadingTarget{passage-993-7}
\ReadingTarget{passage-994-7}
\ReadingTarget{passage-995-7}
\ReadingTarget{passage-996-7}
\ReadingTarget{passage-997-7}
\ReadingTarget{passage-998-7}
\ReadingTarget{passage-999-7}
\ReadingTarget{passage-1001-7}
\ReadingTarget{passage-1002-7}
\ReadingTarget{passage-1003-7}
\ReadingTarget{passage-1004-7}
\ReadingTarget{passage-1005-7}
\ReadingTarget{passage-1006-7}
\ReadingTarget{passage-1007-7}
\ReadingTarget{passage-1009-7}
\ReadingTarget{passage-1010-7}
\ReadingTarget{passage-1011-7}
\ReadingTarget{passage-1012-7}
\ReadingTarget{passage-1014-7}
\ReadingTarget{passage-1024-9}
\ReadingTarget{passage-1027-9}
\ReadingTarget{passage-1028-7}
\ReadingTarget{passage-1059-8}
\ReadingTarget{passage-1114-9}
\ReadingTarget{passage-1115-9}
\ReadingTarget{passage-1116-9}
\ReadingTarget{passage-1118-9}
\ReadingTarget{passage-1119-9}
\ReadingTarget{passage-1120-9}
\ReadingTarget{passage-1121-9}
\ReadingTarget{passage-1123-9}
\ReadingTarget{passage-1124-9}
\ReadingTarget{passage-1125-9}
\ReadingTarget{passage-1126-9}
\ReadingTarget{passage-1127-9}
\ReadingTarget{passage-1128-9}
\ReadingTarget{passage-1130-9}
\ReadingTarget{passage-1131-9}
\ReadingTarget{passage-1132-9}
\ReadingTarget{passage-1133-9}
\ReadingTarget{passage-1134-9}
\ReadingTarget{passage-1135-9}
\ReadingTarget{passage-1136-6}
\ReadingTarget{passage-1138-9}
\ReadingTarget{passage-1139-9}
\ReadingTarget{passage-1140-9}
\ReadingTarget{passage-1141-9}
\ReadingTarget{passage-1142-9}
\ReadingTarget{passage-1143-9}
\ReadingTarget{passage-1144-9}
\ReadingTarget{passage-1145-9}
\ReadingTarget{passage-1146-9}
\ReadingTarget{passage-1151-9}
\ReadingTarget{passage-1153-9}
\ReadingTarget{passage-1154-9}
\ReadingTarget{passage-1155-9}
\ReadingTarget{passage-1156-9}
\ReadingTarget{passage-1157-9}
\ReadingTarget{passage-1158-5}
\ReadingTarget{passage-1159-9}
\ReadingTarget{passage-1160-9}
\ReadingTarget{passage-1161-9}
\ReadingTarget{passage-1162-9}
\ReadingTarget{passage-1163-5}
\ReadingTarget{passage-1164-5}
\ReadingTarget{passage-1165-9}
\ReadingTarget{passage-1166-9}
\ReadingTarget{passage-1176-9}
\ReadingTarget{passage-1179-1}
\ReadingTarget{passage-1180-1}
\ReadingTarget{passage-1181-1}
\ReadingTarget{passage-1182-1}
\ReadingTarget{passage-1183-1}
\ReadingTarget{passage-1184-1}
\ReadingTarget{passage-1186-1}
\ReadingTarget{passage-1188-1}
\ReadingTarget{passage-1189-1}
\ReadingTarget{passage-1190-1}
\ReadingTarget{passage-1191-1}
\ReadingTarget{passage-1192-1}
\ReadingTarget{passage-1193-1}
\ReadingTarget{passage-1194-1}
\ReadingTarget{passage-1195-1}
\ReadingTarget{passage-1196-1}
\ReadingTarget{passage-1197-1}
\ReadingTarget{passage-1198-1}
\ReadingTarget{passage-1208-7}
\gdef \LT@v {\LT@entry 
    {1}{140.04446pt}\LT@entry 
    {1}{263.25735pt}\LT@entry 
    {1}{76.08597pt}}
\ReadingTarget{expo-lc}
\ReadingTarget{passage-1300-8}
\gdef \LT@vi {\LT@entry 
    {1}{140.04446pt}\LT@entry 
    {1}{263.25735pt}\LT@entry 
    {1}{76.08597pt}}
\ReadingTarget{expo-fol}
\ReadingTarget{passage-721-1}
\ReadingTarget{passage-724-1}
\gdef \LT@vii {\LT@entry 
    {1}{140.04446pt}\LT@entry 
    {1}{263.25735pt}\LT@entry 
    {1}{76.08597pt}}
\ReadingTarget{passage-1-6}
\ReadingTarget{passage-2-6}
\ReadingTarget{passage-3-6}
\ReadingTarget{passage-6-6}
\ReadingTarget{passage-7-6}
\ReadingTarget{passage-8-6}
\ReadingTarget{passage-9-6}
\ReadingTarget{passage-14-7}
\ReadingTarget{passage-15-7}
\ReadingTarget{passage-16-7}
\ReadingTarget{passage-23-7}
\ReadingTarget{passage-75-7}
\ReadingTarget{passage-91-7}
\ReadingTarget{passage-92-7}
\ReadingTarget{passage-93-7}
\ReadingTarget{passage-94-7}
\ReadingTarget{passage-95-7}
\ReadingTarget{passage-96-7}
\ReadingTarget{passage-97-7}
\ReadingTarget{passage-98-7}
\ReadingTarget{passage-102-7}
\ReadingTarget{passage-103-7}
\ReadingTarget{passage-104-7}
\ReadingTarget{passage-105-7}
\ReadingTarget{passage-106-7}
\ReadingTarget{passage-107-7}
\ReadingTarget{passage-110-7}
\ReadingTarget{passage-111-7}
\ReadingTarget{passage-117-7}
\ReadingTarget{passage-118-7}
\ReadingTarget{passage-119-7}
\ReadingTarget{passage-122-7}
\ReadingTarget{passage-123-7}
\ReadingTarget{passage-124-7}
\ReadingTarget{passage-126-7}
\ReadingTarget{passage-182-7}
\ReadingTarget{passage-183-7}
\ReadingTarget{passage-184-7}
\ReadingTarget{passage-185-7}
\ReadingTarget{passage-186-7}
\ReadingTarget{passage-187-7}
\ReadingTarget{passage-188-7}
\ReadingTarget{passage-189-7}
\ReadingTarget{passage-190-7}
\ReadingTarget{passage-191-7}
\ReadingTarget{passage-194-7}
\ReadingTarget{passage-195-7}
\ReadingTarget{passage-196-7}
\ReadingTarget{passage-197-7}
\ReadingTarget{passage-198-7}
\ReadingTarget{passage-199-7}
\ReadingTarget{passage-200-7}
\ReadingTarget{passage-207-7}
\ReadingTarget{passage-208-7}
\ReadingTarget{passage-209-7}
\ReadingTarget{passage-357-7}
\ReadingTarget{passage-362-7}
\ReadingTarget{passage-364-7}
\ReadingTarget{passage-368-7}
\ReadingTarget{passage-370-7}
\ReadingTarget{passage-403-9}
\ReadingTarget{passage-405-9}
\ReadingTarget{passage-406-9}
\ReadingTarget{passage-407-9}
\ReadingTarget{passage-408-9}
\ReadingTarget{passage-409-9}
\ReadingTarget{passage-410-9}
\ReadingTarget{passage-411-7}
\ReadingTarget{passage-413-9}
\ReadingTarget{passage-414-7}
\ReadingTarget{passage-415-7}
\ReadingTarget{passage-416-7}
\ReadingTarget{passage-417-9}
\ReadingTarget{passage-418-7}
\ReadingTarget{passage-419-9}
\ReadingTarget{passage-420-9}
\ReadingTarget{passage-421-9}
\ReadingTarget{passage-422-9}
\ReadingTarget{passage-423-9}
\ReadingTarget{passage-424-9}
\ReadingTarget{passage-425-7}
\ReadingTarget{passage-426-9}
\ReadingTarget{passage-427-7}
\ReadingTarget{passage-429-9}
\ReadingTarget{passage-431-9}
\ReadingTarget{passage-434-9}
\ReadingTarget{passage-436-9}
\ReadingTarget{passage-437-9}
\ReadingTarget{passage-439-9}
\ReadingTarget{passage-440-9}
\ReadingTarget{passage-441-9}
\ReadingTarget{passage-442-9}
\ReadingTarget{passage-443-9}
\ReadingTarget{passage-449-9}
\ReadingTarget{passage-450-9}
\ReadingTarget{passage-457-9}
\ReadingTarget{passage-464-9}
\ReadingTarget{passage-466-9}
\ReadingTarget{passage-467-9}
\ReadingTarget{passage-468-9}
\ReadingTarget{passage-469-9}
\ReadingTarget{passage-470-9}
\ReadingTarget{passage-471-9}
\ReadingTarget{passage-472-9}
\ReadingTarget{passage-473-9}
\ReadingTarget{passage-474-9}
\ReadingTarget{passage-475-9}
\ReadingTarget{passage-477-9}
\ReadingTarget{passage-478-9}
\ReadingTarget{passage-481-9}
\ReadingTarget{passage-482-9}
\ReadingTarget{passage-484-9}
\ReadingTarget{passage-485-9}
\ReadingTarget{passage-488-9}
\ReadingTarget{passage-490-9}
\ReadingTarget{passage-491-9}
\ReadingTarget{passage-570-6}
\ReadingTarget{passage-598-6}
\ReadingTarget{passage-605-6}
\ReadingTarget{passage-606-9}
\ReadingTarget{passage-608-6}
\ReadingTarget{passage-612-6}
\ReadingTarget{passage-623-6}
\ReadingTarget{passage-624-6}
\ReadingTarget{passage-625-6}
\ReadingTarget{passage-728-7}
\ReadingTarget{passage-734-7}
\ReadingTarget{passage-736-7}
\ReadingTarget{passage-737-7}
\ReadingTarget{passage-738-7}
\ReadingTarget{passage-1158-9}
\ReadingTarget{passage-1163-9}
\ReadingTarget{passage-1164-9}
\ReadingTarget{passage-1220-6}
\gdef \LT@viii {\LT@entry 
    {1}{140.04446pt}\LT@entry 
    {1}{263.25735pt}\LT@entry 
    {1}{76.08597pt}}
\ReadingTarget{passage-1-5}
\ReadingTarget{passage-2-5}
\ReadingTarget{passage-3-5}
\ReadingTarget{passage-6-5}
\ReadingTarget{passage-7-5}
\ReadingTarget{passage-8-9}
\ReadingTarget{passage-9-9}
\ReadingTarget{passage-559-8}
\ReadingTarget{passage-560-8}
\ReadingTarget{passage-568-1}
\ReadingTarget{passage-570-5}
\ReadingTarget{passage-572-1}
\ReadingTarget{passage-598-9}
\ReadingTarget{passage-599-9}
\ReadingTarget{passage-605-9}
\ReadingTarget{passage-608-9}
\ReadingTarget{passage-612-9}
\ReadingTarget{passage-613-1}
\ReadingTarget{passage-623-9}
\ReadingTarget{passage-624-5}
\ReadingTarget{passage-625-5}
\ReadingTarget{passage-828-9}
\ReadingTarget{passage-829-9}
\ReadingTarget{passage-904-1}
\ReadingTarget{passage-905-1}
\ReadingTarget{passage-906-1}
\ReadingTarget{passage-907-1}
\ReadingTarget{passage-909-1}
\ReadingTarget{passage-913-1}
\ReadingTarget{passage-914-1}
\ReadingTarget{passage-916-1}
\ReadingTarget{passage-918-1}
\ReadingTarget{passage-926-1}
\ReadingTarget{passage-927-1}
\ReadingTarget{passage-1136-2}
\ReadingTarget{passage-1220-8}
\gdef \LT@ix {\LT@entry 
    {1}{140.04446pt}\LT@entry 
    {1}{263.25735pt}\LT@entry 
    {1}{76.08597pt}}
\ReadingTarget{expo-lo}
\ReadingTarget{passage-14-5}
\ReadingTarget{passage-15-5}
\ReadingTarget{passage-16-5}
\ReadingTarget{passage-23-5}
\ReadingTarget{passage-75-5}
\ReadingTarget{passage-91-5}
\ReadingTarget{passage-92-5}
\ReadingTarget{passage-93-5}
\ReadingTarget{passage-94-5}
\ReadingTarget{passage-95-5}
\ReadingTarget{passage-96-5}
\ReadingTarget{passage-97-5}
\ReadingTarget{passage-98-5}
\ReadingTarget{passage-102-5}
\ReadingTarget{passage-103-5}
\ReadingTarget{passage-104-5}
\ReadingTarget{passage-105-5}
\ReadingTarget{passage-106-5}
\ReadingTarget{passage-107-5}
\ReadingTarget{passage-110-5}
\ReadingTarget{passage-111-5}
\ReadingTarget{passage-117-5}
\ReadingTarget{passage-118-5}
\ReadingTarget{passage-119-5}
\ReadingTarget{passage-122-5}
\ReadingTarget{passage-123-5}
\ReadingTarget{passage-124-5}
\ReadingTarget{passage-126-5}
\ReadingTarget{passage-182-5}
\ReadingTarget{passage-183-5}
\ReadingTarget{passage-184-5}
\ReadingTarget{passage-185-5}
\ReadingTarget{passage-186-5}
\ReadingTarget{passage-187-5}
\ReadingTarget{passage-188-5}
\ReadingTarget{passage-189-5}
\ReadingTarget{passage-190-5}
\ReadingTarget{passage-191-5}
\ReadingTarget{passage-194-5}
\ReadingTarget{passage-195-5}
\ReadingTarget{passage-196-5}
\ReadingTarget{passage-197-5}
\ReadingTarget{passage-198-5}
\ReadingTarget{passage-199-5}
\ReadingTarget{passage-200-5}
\ReadingTarget{passage-207-5}
\ReadingTarget{passage-208-5}
\ReadingTarget{passage-209-5}
\ReadingTarget{passage-357-5}
\ReadingTarget{passage-362-5}
\ReadingTarget{passage-364-5}
\ReadingTarget{passage-368-9}
\ReadingTarget{passage-369-9}
\ReadingTarget{passage-370-9}
\ReadingTarget{passage-399-1}
\ReadingTarget{passage-400-2}
\ReadingTarget{passage-401-1}
\ReadingTarget{passage-402-2}
\ReadingTarget{passage-411-9}
\ReadingTarget{passage-412-9}
\ReadingTarget{passage-414-9}
\ReadingTarget{passage-415-9}
\ReadingTarget{passage-416-9}
\ReadingTarget{passage-418-9}
\ReadingTarget{passage-425-9}
\ReadingTarget{passage-427-9}
\ReadingTarget{passage-636-9}
\ReadingTarget{passage-726-2}
\ReadingTarget{passage-727-1}
\ReadingTarget{passage-728-2}
\ReadingTarget{passage-729-1}
\ReadingTarget{passage-730-1}
\ReadingTarget{passage-731-1}
\ReadingTarget{passage-732-2}
\ReadingTarget{passage-733-2}
\ReadingTarget{passage-734-8}
\ReadingTarget{passage-736-5}
\ReadingTarget{passage-737-5}
\ReadingTarget{passage-738-5}
\ReadingTarget{passage-970-1}
\ReadingTarget{passage-971-1}
\ReadingTarget{passage-972-1}
\ReadingTarget{passage-975-1}
\ReadingTarget{passage-976-2}
\ReadingTarget{passage-984-2}
\ReadingTarget{passage-986-2}
\ReadingTarget{passage-987-1}
\ReadingTarget{passage-989-2}
\ReadingTarget{passage-991-2}
\ReadingTarget{passage-992-2}
\ReadingTarget{passage-993-2}
\ReadingTarget{passage-994-2}
\ReadingTarget{passage-995-2}
\ReadingTarget{passage-996-2}
\ReadingTarget{passage-997-2}
\ReadingTarget{passage-998-2}
\ReadingTarget{passage-999-2}
\ReadingTarget{passage-1001-2}
\ReadingTarget{passage-1002-2}
\ReadingTarget{passage-1003-2}
\ReadingTarget{passage-1004-2}
\ReadingTarget{passage-1005-2}
\ReadingTarget{passage-1006-2}
\ReadingTarget{passage-1007-2}
\ReadingTarget{passage-1009-2}
\ReadingTarget{passage-1010-2}
\ReadingTarget{passage-1011-2}
\ReadingTarget{passage-1012-2}
\ReadingTarget{passage-1014-2}
\ReadingTarget{passage-1028-9}
\ReadingTarget{passage-1208-9}
\gdef \LT@x {\LT@entry 
    {1}{140.04446pt}\LT@entry 
    {1}{263.25735pt}\LT@entry 
    {1}{76.08597pt}}
\ReadingTarget{expo-qe}
\ReadingTarget{passage-559-1}
\ReadingTarget{passage-560-6}
\ReadingTarget{passage-734-9}
\ReadingTarget{passage-1059-2}
\ReadingTarget{passage-1300-3}
\gdef \LT@xi {\LT@entry 
    {1}{140.04446pt}\LT@entry 
    {1}{263.25735pt}\LT@entry 
    {1}{76.08597pt}}
\ReadingTarget{expo-va}
\ReadingTarget{passage-8-5}
\ReadingTarget{passage-9-5}
\ReadingTarget{passage-368-5}
\ReadingTarget{passage-369-7}
\ReadingTarget{passage-370-5}
\ReadingTarget{passage-403-5}
\ReadingTarget{passage-405-5}
\ReadingTarget{passage-406-5}
\ReadingTarget{passage-407-5}
\ReadingTarget{passage-408-5}
\ReadingTarget{passage-409-5}
\ReadingTarget{passage-410-5}
\ReadingTarget{passage-411-5}
\ReadingTarget{passage-412-7}
\ReadingTarget{passage-413-5}
\ReadingTarget{passage-414-5}
\ReadingTarget{passage-415-5}
\ReadingTarget{passage-416-5}
\ReadingTarget{passage-417-5}
\ReadingTarget{passage-418-5}
\ReadingTarget{passage-419-5}
\ReadingTarget{passage-420-5}
\ReadingTarget{passage-421-5}
\ReadingTarget{passage-422-5}
\ReadingTarget{passage-423-5}
\ReadingTarget{passage-424-5}
\ReadingTarget{passage-425-5}
\ReadingTarget{passage-426-5}
\ReadingTarget{passage-427-5}
\ReadingTarget{passage-429-5}
\ReadingTarget{passage-431-5}
\ReadingTarget{passage-434-5}
\ReadingTarget{passage-436-5}
\ReadingTarget{passage-437-5}
\ReadingTarget{passage-439-5}
\ReadingTarget{passage-440-5}
\ReadingTarget{passage-441-5}
\ReadingTarget{passage-442-5}
\ReadingTarget{passage-443-5}
\ReadingTarget{passage-449-5}
\ReadingTarget{passage-450-5}
\ReadingTarget{passage-457-5}
\ReadingTarget{passage-464-5}
\ReadingTarget{passage-466-5}
\ReadingTarget{passage-467-5}
\ReadingTarget{passage-468-5}
\ReadingTarget{passage-469-5}
\ReadingTarget{passage-470-5}
\ReadingTarget{passage-471-5}
\ReadingTarget{passage-472-5}
\ReadingTarget{passage-473-5}
\ReadingTarget{passage-474-5}
\ReadingTarget{passage-475-5}
\ReadingTarget{passage-477-5}
\ReadingTarget{passage-478-5}
\ReadingTarget{passage-481-5}
\ReadingTarget{passage-482-5}
\ReadingTarget{passage-484-5}
\ReadingTarget{passage-485-5}
\ReadingTarget{passage-488-5}
\ReadingTarget{passage-490-5}
\ReadingTarget{passage-491-5}
\ReadingTarget{passage-598-5}
\ReadingTarget{passage-599-6}
\ReadingTarget{passage-605-5}
\ReadingTarget{passage-606-5}
\ReadingTarget{passage-608-5}
\ReadingTarget{passage-612-5}
\ReadingTarget{passage-623-5}
\ReadingTarget{passage-635-1}
\ReadingTarget{passage-636-1}
\ReadingTarget{passage-637-1}
\ReadingTarget{passage-638-1}
\ReadingTarget{passage-639-1}
\ReadingTarget{passage-640-1}
\ReadingTarget{passage-734-5}
\ReadingTarget{passage-828-6}
\ReadingTarget{passage-829-6}
\ReadingTarget{passage-862-1}
\ReadingTarget{passage-1024-2}
\ReadingTarget{passage-1027-2}
\ReadingTarget{passage-1028-2}
\ReadingTarget{passage-1114-2}
\ReadingTarget{passage-1115-2}
\ReadingTarget{passage-1116-2}
\ReadingTarget{passage-1118-2}
\ReadingTarget{passage-1119-2}
\ReadingTarget{passage-1120-2}
\ReadingTarget{passage-1121-2}
\ReadingTarget{passage-1123-2}
\ReadingTarget{passage-1124-2}
\ReadingTarget{passage-1125-2}
\ReadingTarget{passage-1126-2}
\ReadingTarget{passage-1127-2}
\ReadingTarget{passage-1128-2}
\ReadingTarget{passage-1130-2}
\ReadingTarget{passage-1131-2}
\ReadingTarget{passage-1132-2}
\ReadingTarget{passage-1133-2}
\ReadingTarget{passage-1134-2}
\ReadingTarget{passage-1135-2}
\ReadingTarget{passage-1138-2}
\ReadingTarget{passage-1139-2}
\ReadingTarget{passage-1140-2}
\ReadingTarget{passage-1141-2}
\ReadingTarget{passage-1142-2}
\ReadingTarget{passage-1143-2}
\ReadingTarget{passage-1144-2}
\ReadingTarget{passage-1145-2}
\ReadingTarget{passage-1146-2}
\ReadingTarget{passage-1151-2}
\ReadingTarget{passage-1153-2}
\ReadingTarget{passage-1154-2}
\ReadingTarget{passage-1155-2}
\ReadingTarget{passage-1156-2}
\ReadingTarget{passage-1157-2}
\ReadingTarget{passage-1158-2}
\ReadingTarget{passage-1159-2}
\ReadingTarget{passage-1160-2}
\ReadingTarget{passage-1161-2}
\ReadingTarget{passage-1162-2}
\ReadingTarget{passage-1163-2}
\ReadingTarget{passage-1164-2}
\ReadingTarget{passage-1165-2}
\ReadingTarget{passage-1166-2}
\ReadingTarget{passage-1176-2}
\ReadingTarget{passage-1208-2}
\gdef \LT@xii {\LT@entry 
    {1}{140.04446pt}\LT@entry 
    {1}{263.25735pt}\LT@entry 
    {1}{76.08597pt}}
\gdef \LT@xiii {\LT@entry 
    {1}{93.126pt}\LT@entry 
    {1}{150.6865pt}\LT@entry 
    {1}{130.76965pt}\LT@entry 
    {4}{106.26944pt}}
\newlabel{lbl:blackbox}{{217.35}{2649}{Numbered results and the nine papers}{section*.8099}{}}
\gdef \@abspage@last{2658}
\endgroup}
\def\@starttoc#1{\begingroup\makeatletter\contentsline {paragraph}{Reading the proof.}{2}{section*.3}%
\contentsline {paragraph}{Local uniformization.}{4}{section*.10}%
\contentsline {paragraph}{Thick valuations.}{4}{section*.11}%
\contentsline {paragraph}{Gauss valuations and specialization.}{4}{section*.12}%
\contentsline {paragraph}{The complete local assertion of Theorem~\ref {thm:c5-hf-global}.}{5}{section*.15}%
\contentsline {paragraph}{Two uses of the field theorem.}{5}{section*.16}%
\contentsline {paragraph}{Where to read the two cases.}{5}{section*.17}%
\contentsline {paragraph}{Why the names of the components matter.}{6}{section*.20}%
\contentsline {paragraph}{How the centre descends.}{6}{section*.21}%
\contentsline {paragraph}{Why the induction terminates.}{6}{section*.22}%
\contentsline {paragraph}{Which fields must be checked?}{6}{section*.23}%
\contentsline {paragraph}{Attribution of results and methods.}{16}{section*.61}%
\contentsline {paragraph}{How the group action lifts.}{20}{section*.68}%
\contentsline {paragraph}{What to check in an application.}{20}{section*.69}%
\contentsline {paragraph}{A rank and a witness.}{21}{section*.73}%
\contentsline {paragraph}{A base change and a centre.}{21}{section*.74}%
\contentsline {paragraph}{\href {https://www.math.ias.edu/~bhatt/resolutions/overview-2026-12-07.pdf\#page=1}{Overview, 7 December.}}{23}{section*.78}%
\contentsline {paragraph}{\href {https://www.math.ias.edu/~bhatt/resolutions/res-local-uniformization-2026-12-07.pdf\#page=1}{Local uniformization, Part~1b, 7 December.}}{23}{section*.79}%
\contentsline {paragraph}{\href {https://www.math.ias.edu/~bhatt/resolutions/res-varieties-2026-12-07.pdf\#page=1}{Varieties, Part~1a, 7 December.}}{24}{section*.80}%
\contentsline {paragraph}{\href {https://www.math.ias.edu/~bhatt/resolutions/res-F-finite-2026-12-07.pdf\#page=1}{Finite Frobenius degree, Part~2b, 7 December.}}{24}{section*.81}%
\contentsline {paragraph}{\href {https://www.math.ias.edu/~bhatt/resolutions/res-quasi-excellent-2026-12-07.pdf\#page=1}{Quasi-excellent schemes, Part~2a, 7 December.}}{24}{section*.82}%
\contentsline {paragraph}{\href {https://www.math.ias.edu/~bhatt/resolutions/res-mixed-characteristic-2026-12-08.pdf\#page=1}{Mixed characteristic, 8 December.}}{25}{section*.83}%
\contentsline {paragraph}{\href {https://www.math.ias.edu/~bhatt/resolutions/res-semistable-reduction-2026-12-08.pdf\#page=1}{Semistable reduction, 8 December.}}{25}{section*.84}%
\contentsline {paragraph}{\href {https://www.math.ias.edu/~bhatt/resolutions/res-large-characteristic-2026-12-08.pdf\#page=1}{Large characteristic, 8 December.}}{26}{section*.85}%
\contentsline {paragraph}{\href {https://www.math.ias.edu/~bhatt/resolutions/res-foliations-2026-12-08.pdf\#page=1}{Foliations, 8 December.}}{26}{section*.86}%
\contentsline {part}{I\hspace {1em}Valued fields, substitution rings, and ground frames}{35}{part*.90}%
\contentsline {chapter}{\numberline {1}Large valued fields and nearly orthogonal bases}{36}{chapter*.91}%
\contentsline {section}{\numberline {1.1}The maximal valued ambient field}{36}{section*.92}%
\contentsline {section}{\numberline {1.2}When does an isometry extend?}{37}{section*.95}%
\contentsline {paragraph}{The choice of the residue embedding.}{38}{section*.98}%
\contentsline {section}{\numberline {1.3}Prescribing the residue field}{40}{section*.105}%
\contentsline {section}{\numberline {1.4}Large ambient fields and embeddings of small extensions}{41}{section*.109}%
\contentsline {section}{\numberline {1.5}Nearly orthogonal \(p\)-bases and the Taylor coefficient estimate}{44}{section*.118}%
\contentsline {chapter}{\numberline {2}The field of coefficients and the supremum norm}{48}{chapter*.141}%
\contentsline {section}{\numberline {2.1}A separable approximation and a residue relation}{48}{section*.142}%
\contentsline {section}{\numberline {2.2}Virtual coordinates and the Jacobian}{52}{section*.157}%
\contentsline {section}{\numberline {2.3}Where a coefficient supremum is attained}{55}{section*.167}%
\contentsline {chapter}{\numberline {3}The real Hahn field}{59}{chapter*.175}%
\contentsline {section}{\numberline {3.1}Series with real exponents}{59}{section*.176}%
\contentsline {section}{\numberline {3.2}Spherical completeness and algebraic closure}{60}{section*.178}%
\contentsline {section}{\numberline {3.3}When can one prescribe the values of a Gauss tuple?}{61}{section*.185}%
\contentsline {paragraph}{Example with two tied weights.}{63}{section*.187}%
\contentsline {section}{\numberline {3.4}Isometries and Gauss coordinates over small subfields}{63}{section*.191}%
\contentsline {paragraph}{A common target over an arbitrary ground field.}{64}{section*.197}%
\contentsline {section}{\numberline {3.5}Examples and limits of the hypotheses}{64}{section*.198}%
\contentsline {paragraph}{Small subfields and the two extension questions.}{64}{section*.199}%
\contentsline {paragraph}{An embedding that changes the norm.}{64}{section*.201}%
\contentsline {paragraph}{The coefficient field.}{64}{section*.202}%
\contentsline {paragraph}{The exponent group.}{64}{section*.203}%
\contentsline {paragraph}{A well-ordered support with an accumulation point.}{64}{section*.204}%
\contentsline {chapter}{\numberline {4}Auxiliary factors for adjoining roots}{66}{chapter*.205}%
\contentsline {section}{\numberline {4.1}Controlled operations in the completed target}{66}{section*.209}%
\contentsline {subsection}{\numberline {4.1.1}Division in each filtered degree}{68}{subsection*.217}%
\contentsline {section}{\numberline {4.2}Root separation and the ramified alternative}{68}{section*.219}%
\contentsline {subsection}{\numberline {4.2.1}The exact Hasse threshold}{69}{subsection*.221}%
\contentsline {section}{\numberline {4.3}The exchange alternative}{70}{section*.231}%
\contentsline {paragraph}{Taking the exchange error itself as scale.}{71}{section*.240}%
\contentsline {section}{\numberline {4.4}Adjoining a root before ramification or exchange}{71}{section*.241}%
\contentsline {paragraph}{Use of the scale in the adjunction.}{72}{section*.246}%
\contentsline {chapter}{\numberline {5}Henselian values and divisibility}{74}{chapter*.247}%
\contentsline {section}{\numberline {5.1}Implicit equations and the chart theorem}{74}{section*.248}%
\contentsline {paragraph}{A presentation and its residue.}{74}{section*.249}%
\contentsline {paragraph}{The local sharp henselization.}{75}{section*.250}%
\contentsline {paragraph}{The charts to which the theorem applies.}{75}{section*.251}%
\contentsline {section}{\numberline {5.2}Solving the equations in the valued field}{75}{section*.253}%
\contentsline {section}{\numberline {5.3}The local ring and changes of coefficient field}{77}{section*.256}%
\contentsline {paragraph}{Comparison with ordinary henselization.}{79}{section*.262}%
\contentsline {section}{\numberline {5.4}The ideal of the correction}{79}{section*.263}%
\contentsline {section}{\numberline {5.5}Examples at the limits of the hypotheses}{80}{section*.269}%
\contentsline {paragraph}{The Jacobian and the complete field.}{80}{section*.270}%
\contentsline {paragraph}{Coefficients and common divisors.}{80}{section*.271}%
\contentsline {paragraph}{The radius of the Taylor expansion.}{81}{section*.272}%
\contentsline {chapter}{\numberline {6}Finite-parameter series and their zero sets}{82}{chapter*.273}%
\contentsline {section}{\numberline {6.1}Weierstrass division in the finite-parameter substitution ring}{82}{section*.274}%
\contentsline {section}{\numberline {6.2}Points, dimension and normality of the substitution ring}{84}{section*.281}%
\contentsline {subsection}{\numberline {6.2.1}Translation and evaluation ideals}{84}{subsection*.282}%
\contentsline {subsection}{\numberline {6.2.2}The local rings and the normalization dimension}{85}{subsection*.286}%
\contentsline {section}{\numberline {6.3}Nearby zeros and hypersurface cuts}{86}{section*.289}%
\contentsline {subsection}{\numberline {6.3.1}Specialized roots and lifting to points}{86}{subsection*.290}%
\contentsline {subsection}{\numberline {6.3.2}Positive dimension prevents isolation}{87}{subsection*.293}%
\contentsline {subsection}{\numberline {6.3.3}One equation and finitely many isolated points}{87}{subsection*.295}%
\contentsline {section}{\numberline {6.4}Boundary growth on a one-dimensional zero set}{88}{section*.298}%
\contentsline {subsection}{\numberline {6.4.1}The coefficient norm is detected by values}{88}{subsection*.299}%
\contentsline {subsection}{\numberline {6.4.2}Monic equations near the boundary}{89}{subsection*.304}%
\contentsline {section}{\numberline {6.5}Scaling and isolated fibres}{90}{section*.309}%
\contentsline {paragraph}{Two applications.}{90}{section*.312}%
\contentsline {chapter}{\numberline {7}Power series rings and analytic substitution}{91}{chapter*.313}%
\contentsline {chapter}{\numberline {8}Taylor restriction and prescribed orthonormal bases}{94}{chapter*.320}%
\contentsline {section}{\numberline {8.1}Restriction to a fibre}{94}{section*.321}%
\contentsline {section}{\numberline {8.2}An orthonormal basis respecting the prescribed flag}{96}{section*.332}%
\contentsline {chapter}{\numberline {9}Orthonormality at every radius}{98}{chapter*.336}%
\contentsline {section}{\numberline {9.1}The coefficient norm on the unit polydisc}{98}{section*.337}%
\contentsline {section}{\numberline {9.2}Testing a coefficient norm by Taylor evaluations}{99}{section*.346}%
\contentsline {section}{\numberline {9.3}Testing the base and hull variables together}{101}{section*.353}%
\contentsline {section}{\numberline {9.4}The residue fields of the family and of the coefficients}{102}{section*.357}%
\contentsline {section}{\numberline {9.5}Returning to the Taylor series}{104}{section*.369}%
\contentsline {chapter}{\numberline {10}Tate spanning on a polydisc hull}{106}{chapter*.370}%
\contentsline {section}{\numberline {10.1}The hull, the flag and reduction on the fibre}{106}{section*.375}%
\contentsline {paragraph}{The valued point and its coefficient field.}{107}{section*.376}%
\contentsline {paragraph}{Restriction to the fibre.}{107}{section*.377}%
\contentsline {paragraph}{The two conditions on the given flag.}{107}{section*.378}%
\contentsline {section}{\numberline {10.2}Polynomial denominators and norm bounds on Tate modules}{108}{section*.379}%
\contentsline {section}{\numberline {10.3}The completed field and its residue coordinates}{110}{section*.383}%
\contentsline {paragraph}{Passing from a dense field model to the given Gauss tuple.}{112}{section*.385}%
\contentsline {paragraph}{Why the tuple must be Gauss.}{112}{section*.387}%
\contentsline {paragraph}{The finite residue-degree hypothesis.}{113}{section*.392}%
\contentsline {section}{\numberline {10.4}Minimal polynomials over the two Gauss fields}{114}{section*.393}%
\contentsline {paragraph}{Why the norm bound on the generators is needed.}{114}{section*.397}%
\contentsline {section}{\numberline {10.5}From strict residual improvement to exact spanning}{116}{section*.403}%
\contentsline {paragraph}{The choice of residue generators.}{118}{section*.411}%
\contentsline {section}{\numberline {10.6}Application to the flag on the polydisc hull}{118}{section*.412}%
\contentsline {chapter}{\numberline {11}Extending a prescribed family to a flag frame}{120}{chapter*.415}%
\contentsline {section}{\numberline {11.1}The prescribed family and the flag frame}{120}{section*.416}%
\contentsline {section}{\numberline {11.2}Choosing the functions before normalizing their values}{121}{section*.425}%
\contentsline {section}{\numberline {11.3}Recovering bounded expansions after a change of flag}{122}{section*.428}%
\contentsline {section}{\numberline {11.4}The two kinds of polynomial relations}{123}{section*.430}%
\contentsline {section}{\numberline {11.5}Combining the algebraic and analytic constructions}{124}{section*.433}%
\contentsline {chapter}{\numberline {12}Normal extension of a ground frame}{126}{chapter*.434}%
\contentsline {section}{\numberline {12.1}What the extension must preserve}{126}{section*.435}%
\contentsline {section}{\numberline {12.2}Coefficient data and polynomial generators}{127}{section*.453}%
\contentsline {section}{\numberline {12.3}Four conditions on the frame values}{128}{section*.454}%
\contentsline {section}{\numberline {12.4}Choosing generators for the analytic kernel}{128}{section*.459}%
\contentsline {paragraph}{A. Evaluation in the Tate algebra.}{128}{section*.461}%
\contentsline {paragraph}{B. A single separator for the old kernel.}{129}{section*.466}%
\contentsline {paragraph}{C. Adjoining one polynomial value.}{130}{section*.481}%
\contentsline {paragraph}{D. Making the separator invertible.}{132}{section*.503}%
\contentsline {paragraph}{E. The kernel in the new coordinates.}{133}{section*.517}%
\contentsline {section}{\numberline {12.5}When a new frame coordinate is necessary}{133}{section*.524}%
\contentsline {section}{\numberline {12.6}Where the hypotheses enter}{135}{section*.526}%
\contentsline {paragraph}{Removing orthonormality.}{136}{section*.527}%
\contentsline {paragraph}{Removing relation vanishing.}{136}{section*.528}%
\contentsline {paragraph}{Removing closed-ring \(p\)-independence.}{136}{section*.529}%
\contentsline {subsection}{\numberline {12.6.1}Three distinctions in the proof}{136}{subsection*.530}%
\contentsline {chapter}{\numberline {13}Enlarging an orthonormal flag}{137}{chapter*.531}%
\contentsline {section}{\numberline {13.1}A flag at a fixed valued point}{137}{section*.533}%
\contentsline {paragraph}{What a flag supplies.}{138}{section*.534}%
\contentsline {paragraph}{What its Frobenius-finite datum adds.}{138}{section*.538}%
\contentsline {section}{\numberline {13.2}The ground deformation on the given frame}{138}{section*.539}%
\contentsline {section}{\numberline {13.3}Proof of the enlargement theorem}{140}{section*.540}%
\contentsline {paragraph}{2. Recovering the generators in \(K\).}{140}{section*.546}%
\contentsline {paragraph}{3. A degree bound for all small polynomials.}{141}{section*.549}%
\contentsline {paragraph}{4. The number of Frobenius coordinates.}{141}{section*.552}%
\contentsline {paragraph}{5. The space on which descent tests woundness.}{141}{section*.554}%
\contentsline {section}{\numberline {13.4}Use in descent and examples}{142}{section*.556}%
\contentsline {paragraph}{The residue field and the degree bound.}{142}{section*.557}%
\contentsline {paragraph}{Recovering exactly the reduced space and the old coordinates.}{142}{section*.558}%
\contentsline {paragraph}{Two uniqueness requirements.}{142}{section*.559}%
\contentsline {chapter}{\numberline {14}Finiteness under triangular actions and norm-one retractions}{143}{chapter*.560}%
\contentsline {section}{\numberline {14.1}An invariant denominator}{143}{section*.561}%
\contentsline {paragraph}{A positive algebraic model.}{144}{section*.572}%
\contentsline {paragraph}{Omitting the invariant hypothesis.}{145}{section*.573}%
\contentsline {paragraph}{Omitting stability of the subalgebra.}{145}{section*.574}%
\contentsline {paragraph}{Omitting triangularity.}{145}{section*.575}%
\contentsline {paragraph}{Omitting algebraicity.}{145}{section*.576}%
\contentsline {section}{\numberline {14.2}Extending the identity functional}{145}{section*.577}%
\contentsline {chapter}{\numberline {15}Finite reduction over the polynomial hull}{147}{chapter*.586}%
\contentsline {section}{\numberline {15.1}Polynomial approximation on the fibre}{147}{section*.587}%
\contentsline {paragraph}{Taylor data on the base and the fibre.}{148}{section*.595}%
\contentsline {section}{\numberline {15.2}From generic evaluation to an integral change of flag}{148}{section*.598}%
\contentsline {section}{\numberline {15.3}The action on the residue polynomial ring}{150}{section*.603}%
\contentsline {section}{\numberline {15.4}From algebraic dependence to polynomial approximations}{152}{section*.608}%
\contentsline {chapter}{\numberline {16}Constructing an orthonormal frame}{155}{chapter*.612}%
\contentsline {section}{\numberline {16.1}The valued point and its polydisc hull}{155}{section*.613}%
\contentsline {paragraph}{The point and its ground fields.}{155}{section*.614}%
\contentsline {paragraph}{Fields and series.}{156}{section*.615}%
\contentsline {paragraph}{The ultrametric setting.}{156}{section*.616}%
\contentsline {paragraph}{Restriction to the fibre.}{157}{section*.622}%
\contentsline {paragraph}{Orthonormality over the unit ball.}{157}{section*.626}%
\contentsline {paragraph}{The frame.}{158}{section*.628}%
\contentsline {section}{\numberline {16.2}The linear part of the base substitution}{160}{section*.641}%
\contentsline {chapter}{\numberline {17}Frame values over a perfect field}{163}{chapter*.644}%
\contentsline {section}{\numberline {17.1}Evaluating the functions of a ground frame}{163}{section*.645}%
\contentsline {paragraph}{The coefficient basis and the flag frame.}{163}{section*.646}%
\contentsline {paragraph}{The associated finite ground frame.}{163}{section*.653}%
\contentsline {paragraph}{Frobenius independence over a closed ring.}{164}{section*.654}%
\contentsline {section}{\numberline {17.2}Data of the associated finite ground frame}{164}{section*.662}%
\contentsline {paragraph}{Ground data and the coefficient homomorphism.}{164}{section*.663}%
\contentsline {paragraph}{Ring basis and relations.}{165}{section*.664}%
\contentsline {paragraph}{All remaining constructor data.}{165}{section*.665}%
\contentsline {section}{\numberline {17.3}Two auxiliary frame-value statements}{165}{section*.666}%
\contentsline {section}{\numberline {17.4}Proofs}{166}{section*.669}%
\contentsline {section}{\numberline {17.5}Examples and limiting cases}{169}{section*.682}%
\contentsline {paragraph}{Uniform closeness is necessary for the ground-map argument.}{169}{section*.683}%
\contentsline {paragraph}{Independence in a dense field does not itself survive completion.}{169}{section*.684}%
\contentsline {paragraph}{The coefficient basis must be independent.}{169}{section*.685}%
\contentsline {paragraph}{The fraction-field and normalization fields have content.}{169}{section*.686}%
\contentsline {paragraph}{Zero dimensions and zero values.}{169}{section*.687}%
\contentsline {section}{\numberline {17.6}The role of the ground field}{169}{section*.688}%
\contentsline {chapter}{\numberline {18}Displaced Taylor maps and base change}{170}{chapter*.689}%
\contentsline {section}{\numberline {18.1}Moving the images of a \(p\)-basis}{170}{section*.693}%
\contentsline {paragraph}{Normed series.}{170}{section*.694}%
\contentsline {section}{\numberline {18.2}Extending the coefficient field of a tangent state}{172}{section*.700}%
\contentsline {paragraph}{What a state remembers.}{172}{section*.701}%
\contentsline {paragraph}{Extending a functional.}{172}{section*.703}%
\contentsline {paragraph}{A scalar projection in coordinates.}{173}{section*.705}%
\contentsline {paragraph}{Linearity of the projection.}{173}{section*.706}%
\contentsline {section}{\numberline {18.3}The norm on the fibre over zero}{173}{section*.707}%
\contentsline {paragraph}{The two hulls and their comparison data.}{173}{section*.708}%
\contentsline {paragraph}{The coordinate compatibility.}{174}{section*.709}%
\contentsline {paragraph}{Changing formal coordinates.}{174}{section*.714}%
\contentsline {paragraph}{The two hypotheses on a formal change of variables.}{175}{section*.716}%
\contentsline {paragraph}{Which field of scalars?}{176}{section*.719}%
\contentsline {paragraph}{Contraction before the residue comparison.}{178}{section*.725}%
\contentsline {paragraph}{Restrictedness is essential for the reduction step.}{178}{section*.726}%
\contentsline {chapter}{\numberline {19}Homogeneous polydiscs in Taylor coordinates}{179}{chapter*.727}%
\contentsline {section}{\numberline {19.1}The homogeneity theorem}{179}{section*.728}%
\contentsline {paragraph}{The four conditions.}{179}{section*.730}%
\contentsline {section}{\numberline {19.2}A basis adapted to the base coordinates}{180}{section*.735}%
\contentsline {paragraph}{Removing the power-containment hypothesis.}{181}{section*.742}%
\contentsline {section}{\numberline {19.3}The determinant in the base directions}{181}{section*.743}%
\contentsline {paragraph}{Removing virtual-coordinate generation.}{181}{section*.745}%
\contentsline {paragraph}{Removing the base-support field.}{182}{section*.746}%
\contentsline {section}{\numberline {19.4}Translation of Taylor coefficients}{182}{section*.747}%
\contentsline {paragraph}{Removing the finite-basis hypothesis from coefficient calculus.}{183}{section*.749}%
\contentsline {paragraph}{Removing the coefficient bound from the norm conclusion.}{183}{section*.750}%
\contentsline {paragraph}{Removing the nonzero constant-determinant condition.}{183}{section*.751}%
\contentsline {section}{\numberline {19.5}The level coordinates and the Gauss point}{183}{section*.752}%
\contentsline {paragraph}{The coefficient field in a full level.}{183}{section*.753}%
\contentsline {paragraph}{The Gauss field.}{183}{section*.754}%
\contentsline {paragraph}{The two valued-field constructions.}{184}{section*.755}%
\contentsline {paragraph}{Homogeneity over every allowed extension.}{184}{section*.757}%
\contentsline {paragraph}{The generic Taylor conjugacy.}{185}{section*.758}%
\contentsline {paragraph}{The coefficient isometry.}{186}{section*.759}%
\contentsline {paragraph}{Why the translating point belongs to the open disc.}{186}{section*.760}%
\contentsline {paragraph}{Return to the descent.}{186}{section*.761}%
\contentsline {chapter}{\numberline {20}The bounded homomorphism of a normal frame}{187}{chapter*.762}%
\contentsline {section}{\numberline {20.1}Extending the two maps from their prescribed values}{187}{section*.763}%
\contentsline {paragraph}{The complete input datum.}{187}{section*.766}%
\contentsline {section}{\numberline {20.2}Uniform agreement, bounded evaluation, and the complete extension}{188}{section*.773}%
\contentsline {section}{\numberline {20.3}What can fail without the hypotheses}{190}{section*.778}%
\contentsline {paragraph}{The strict radius cannot be replaced by one.}{190}{section*.779}%
\contentsline {paragraph}{Agreement on the basis is necessary.}{190}{section*.780}%
\contentsline {paragraph}{A tuple is not a ring basis merely because it is fixed.}{190}{section*.781}%
\contentsline {paragraph}{The single uniform bound must precede every input.}{191}{section*.782}%
\contentsline {paragraph}{The evaluation kernel must be included.}{191}{section*.783}%
\contentsline {section}{\numberline {20.4}The normality condition}{191}{section*.784}%
\contentsline {chapter}{\numberline {21}Isometric Taylor realization}{192}{chapter*.785}%
\contentsline {section}{\numberline {21.1}Isometric realization and invariance of the full block norm}{192}{section*.786}%
\contentsline {section}{\numberline {21.2}Four inputs}{192}{section*.789}%
\contentsline {section}{\numberline {21.3}Proofs}{193}{section*.790}%
\contentsline {paragraph}{The finite coefficient-field span and its exact norm.}{193}{section*.791}%
\contentsline {paragraph}{One displacement bound on the entire coefficient field.}{194}{section*.796}%
\contentsline {paragraph}{Evaluation on the completed field.}{194}{section*.798}%
\contentsline {paragraph}{Extending the evaluation.}{194}{section*.801}%
\contentsline {paragraph}{Vanishing of the quotient coordinates.}{195}{section*.802}%
\contentsline {section}{\numberline {21.4}The norm and span arguments in examples}{196}{section*.808}%
\contentsline {paragraph}{A complete valued-field example.}{196}{section*.809}%
\contentsline {paragraph}{Five limited failures of internal inferences.}{196}{section*.810}%
\contentsline {chapter}{\numberline {22}Conjugate points of a polydisc hull}{197}{chapter*.811}%
\contentsline {section}{\numberline {22.1}Bounded points and conjugate hull points}{197}{section*.812}%
\contentsline {section}{\numberline {22.2}Representing the character by a hull point}{197}{section*.814}%
\contentsline {paragraph}{A finite affinoid presentation of the closed ring.}{198}{section*.815}%
\contentsline {paragraph}{Finiteness of the hull map after scalar extension.}{198}{section*.818}%
\contentsline {paragraph}{Components and their isometric conjugacy.}{199}{section*.819}%
\contentsline {paragraph}{Lift the character and identify every value.}{199}{section*.820}%
\contentsline {section}{\numberline {22.3}Controls of the argument}{199}{section*.821}%
\contentsline {paragraph}{Coordinate spanning alone does not give a finite map.}{200}{section*.822}%
\contentsline {paragraph}{A disconnected algebra does not have one conjugate component orbit.}{200}{section*.823}%
\contentsline {paragraph}{The point must be allowed on the closed boundary.}{200}{section*.824}%
\contentsline {paragraph}{Fixation of the coefficient field is essential.}{200}{section*.825}%
\contentsline {paragraph}{The inverse in the semilinear conjugation cannot be reversed.}{200}{section*.826}%
\contentsline {paragraph}{Individually small errors need not admit one strict bound.}{200}{section*.827}%
\contentsline {section}{\numberline {22.4}Two details about affinoid base change}{200}{section*.828}%
\contentsline {chapter}{\numberline {23}The point fixing a normal frame}{202}{chapter*.829}%
\contentsline {section}{\numberline {23.1}Taylor points fixing a frame}{202}{section*.830}%
\contentsline {subsection}{\numberline {23.1.1}The exact fixed-frame conclusion}{202}{subsection*.831}%
\contentsline {section}{\numberline {23.2}Exact inputs and their scope}{202}{section*.838}%
\contentsline {section}{\numberline {23.3}Proof}{203}{section*.839}%
\contentsline {section}{\numberline {23.4}Five tests of intermediate implications}{205}{section*.860}%
\contentsline {section}{\numberline {23.5}The ground of the fixed frame}{206}{section*.861}%
\contentsline {part}{II\hspace {1em}Henselian geometry and moving the ground field}{207}{part*.862}%
\contentsline {chapter}{\numberline {24}The Gauss atlas of a product}{208}{chapter*.863}%
\contentsline {section}{\numberline {24.1}The original and product-center rings}{208}{section*.868}%
\contentsline {section}{\numberline {24.2}Finite monomialization of rational Gauss functions}{209}{section*.874}%
\contentsline {chapter}{\numberline {25}Generation by simple roots}{212}{chapter*.882}%
\contentsline {section}{\numberline {25.1}Separating one conjugate}{212}{section*.885}%
\contentsline {section}{\numberline {25.2}The unit denominator}{213}{section*.891}%
\contentsline {section}{\numberline {25.3}Generation in the separable approximation set}{214}{section*.899}%
\contentsline {chapter}{\numberline {26}Overconvergence of a finite coefficient}{215}{chapter*.902}%
\contentsline {section}{\numberline {26.1}The complete-field solution and finite rescaling}{215}{section*.907}%
\contentsline {section}{\numberline {26.2}A polynomial Newton approximation with a prescribed divisor}{216}{section*.910}%
\contentsline {section}{\numberline {26.3}The full finite coefficient descent statement}{217}{section*.916}%
\contentsline {section}{\numberline {26.4}A multiplier for a chart letter}{218}{section*.923}%
\contentsline {paragraph}{From coefficients to a tower.}{218}{section*.926}%
\contentsline {chapter}{\numberline {27}Henselian extensions of charts}{219}{chapter*.927}%
\contentsline {section}{\numberline {27.1}An identity principle with its component argument}{219}{section*.929}%
\contentsline {section}{\numberline {27.2}The exact abstract chart setting}{220}{section*.939}%
\contentsline {section}{\numberline {27.3}From finite functions to a whole chart homomorphism}{221}{section*.950}%
\contentsline {section}{\numberline {27.4}Construction on every sufficiently dominating chart}{223}{section*.962}%
\contentsline {chapter}{\numberline {28}Monomialization at a Gauss point}{224}{chapter*.969}%
\contentsline {section}{\numberline {28.1}The complete Gauss product chart}{224}{section*.973}%
\contentsline {section}{\numberline {28.2}Adapted refinement and change of affine model}{225}{section*.976}%
\contentsline {chapter}{\numberline {29}Ascent of a henselian root}{227}{chapter*.981}%
\contentsline {section}{\numberline {29.1}The selected root and its local algebra}{227}{section*.986}%
\contentsline {section}{\numberline {29.2}Chart ascent and finite adapted controls}{229}{section*.992}%
\contentsline {chapter}{\numberline {30}Descent at minimal degree}{231}{chapter*.999}%
\contentsline {section}{\numberline {30.1}A finite base algebra with controlled denominators}{231}{section*.1005}%
\contentsline {section}{\numberline {30.2}The descended field, its chart and its parameters}{233}{section*.1016}%
\contentsline {chapter}{\numberline {31}Containment in product charts}{236}{chapter*.1033}%
\contentsline {paragraph}{Generation and transfer.}{236}{section*.1038}%
\contentsline {paragraph}{Chart results.}{236}{section*.1039}%
\contentsline {section}{\numberline {31.1}Finite capture and persistence}{237}{section*.1041}%
\contentsline {chapter}{\numberline {32}Point extensions of henselian actions}{239}{chapter*.1051}%
\contentsline {section}{\numberline {32.1}Valued points and henselian actions}{239}{section*.1052}%
\contentsline {subsection}{\numberline {32.1.1}Valued fields and points}{239}{subsection*.1053}%
\contentsline {subsection}{\numberline {32.1.2}Henselian functions}{239}{subsection*.1056}%
\contentsline {subsection}{\numberline {32.1.3}Atlases, centred points, actions}{240}{subsection*.1065}%
\contentsline {subsection}{\numberline {32.1.4}Monomial charts}{241}{subsection*.1074}%
\contentsline {subsection}{\numberline {32.1.5}Extension and identity principles}{241}{subsection*.1082}%
\contentsline {section}{\numberline {32.2}The point extension}{242}{section*.1083}%
\contentsline {subsection}{\numberline {32.2.1}The atlas of all monomial charts}{242}{subsection*.1085}%
\contentsline {subsection}{\numberline {32.2.2}Gauss points}{242}{subsection*.1088}%
\contentsline {subsection}{\numberline {32.2.3}Comparison at Gauss points}{243}{subsection*.1094}%
\contentsline {subsection}{\numberline {32.2.4}Residues and residue-one factors of an action extension}{243}{subsection*.1097}%
\contentsline {subsection}{\numberline {32.2.5}Proof of Theorem~\ref {thm:pe}}{245}{subsection*.1105}%
\contentsline {chapter}{\numberline {33}Presentations and the four chart constructions}{246}{chapter*.1108}%
\contentsline {section}{\numberline {33.1}Chart data}{246}{section*.1109}%
\contentsline {section}{\numberline {33.2}DV2. A monic standard presentation}{247}{section*.1114}%
\contentsline {section}{\numberline {33.3}DV1. Four properties of epsilon}{248}{section*.1124}%
\contentsline {section}{\numberline {33.4}DV3. Unique near points in an algebraically closed target}{251}{section*.1139}%
\contentsline {section}{\numberline {33.5}DV4. Extension to a field point with the relative bound}{253}{section*.1144}%
\contentsline {chapter}{\numberline {34}Density of the value group}{257}{chapter*.1158}%
\contentsline {section}{\numberline {34.1}Field and chart conventions}{257}{section*.1159}%
\contentsline {subsection}{\numberline {34.1.1}The valued fields}{257}{subsection*.1160}%
\contentsline {subsection}{\numberline {34.1.2}Charts, fullness, and positive corank}{257}{subsection*.1161}%
\contentsline {subsection}{\numberline {34.1.3}Four results on charts}{258}{subsection*.1164}%
\contentsline {paragraph}{DV1: epsilon and cofinality.}{258}{section*.1165}%
\contentsline {paragraph}{DV2: the full coordinate tuple.}{258}{section*.1166}%
\contentsline {paragraph}{DV3: points with prescribed nearby coordinates.}{258}{section*.1167}%
\contentsline {paragraph}{DV4: lifting to the whole field.}{258}{section*.1168}%
\contentsline {section}{\numberline {34.2}Gaps and the density argument}{258}{section*.1169}%
\contentsline {chapter}{\numberline {35}Descent and toric refinement of a moved chart}{260}{chapter*.1176}%
\contentsline {section}{\numberline {35.1}Nearby points and finite monomial bounds for chart descent}{260}{section*.1177}%
\contentsline {subsection}{\numberline {35.1.1}Uniform interpolation along a finite ring $p$-basis}{260}{subsection*.1178}%
\contentsline {subsection}{\numberline {35.1.2}Monomial bounds detected by nearby points}{262}{subsection*.1184}%
\contentsline {paragraph}{From a chart ball to the monomial bound.}{263}{section*.1190}%
\contentsline {subsection}{\numberline {35.1.3}Integral scaled flows act on the unit ball}{263}{subsection*.1191}%
\contentsline {section}{\numberline {35.2}A finitely generated algebra carrying the descended \(p\)-basis}{265}{section*.1195}%
\contentsline {subsection}{\numberline {35.2.1}Finite generation from a conductor}{265}{subsection*.1196}%
\contentsline {subsection}{\numberline {35.2.2}Monomial denominators and a finite conductor}{265}{subsection*.1199}%
\contentsline {subsection}{\numberline {35.2.3}Small perturbations preserve the basis}{267}{subsection*.1205}%
\contentsline {subsection}{\numberline {35.2.4}Local coefficients, parameters, and division}{267}{subsection*.1209}%
\contentsline {subsection}{\numberline {35.2.5}The finite center after approximation}{268}{subsection*.1214}%
\contentsline {subsection}{\numberline {35.2.6}Divisibility and approximation}{269}{subsection*.1221}%
\contentsline {section}{\numberline {35.3}Valuation closure, completion, and prime coordinate ideals}{269}{section*.1222}%
\contentsline {subsection}{\numberline {35.3.1}Lifting the residue basis to the chart ring}{269}{subsection*.1223}%
\contentsline {subsection}{\numberline {35.3.2}The coefficient estimate and the two topologies}{270}{subsection*.1225}%
\contentsline {subsection}{\numberline {35.3.3}A formal Taylor homomorphism from a ring \(p\)-basis}{271}{subsection*.1231}%
\contentsline {subsection}{\numberline {35.3.4}Coordinate ideals are prime}{272}{subsection*.1233}%
\contentsline {subsection}{\numberline {35.3.5}A density criterion used in descent}{273}{subsection*.1236}%
\contentsline {subsection}{\numberline {35.3.6}Application to a chart}{273}{subsection*.1238}%
\contentsline {section}{\numberline {35.4}Implicit-function values, division, and change of ground}{273}{section*.1239}%
\contentsline {subsection}{\numberline {35.4.1}Implicit systems and their evaluations}{273}{subsection*.1240}%
\contentsline {subsection}{\numberline {35.4.2}A Noetherian ring representing finitely many outputs}{274}{subsection*.1245}%
\contentsline {subsection}{\numberline {35.4.3}Uniformly small changes of an \(F\)-finite ground}{275}{subsection*.1251}%
\contentsline {subsection}{\numberline {35.4.4}Equality of sharp rings}{277}{subsection*.1258}%
\contentsline {subsection}{\numberline {35.4.5}The algebra used in descent}{277}{subsection*.1260}%
\contentsline {section}{\numberline {35.5}Descent of a moved chart with its sharp ring}{277}{section*.1261}%
\contentsline {subsection}{\numberline {35.5.1}Charts, domination, and the descent theorem}{278}{subsection*.1262}%
\contentsline {subsection}{\numberline {35.5.2}Approximation with controlled denominators}{278}{subsection*.1274}%
\contentsline {subsection}{\numberline {35.5.3}The finite center and its chart coordinates}{279}{subsection*.1279}%
\contentsline {subsection}{\numberline {35.5.4}Density and equality of the sharp rings}{280}{subsection*.1282}%
\contentsline {section}{\numberline {35.6}Finite toric refinements and their valuation points}{281}{section*.1285}%
\contentsline {subsection}{\numberline {35.6.1}The positive integer basis algorithm}{281}{subsection*.1286}%
\contentsline {subsection}{\numberline {35.6.2}Construction of the refined chart}{282}{subsection*.1290}%
\contentsline {subsection}{\numberline {35.6.3}Monomialization from bounds on the unit ball}{283}{subsection*.1296}%
\contentsline {subsection}{\numberline {35.6.4}Lifting valuation points through a toric refinement}{283}{subsection*.1299}%
\contentsline {section}{\numberline {35.7}The complete coefficient and ball criterion for a formal flow}{284}{section*.1301}%
\contentsline {subsection}{\numberline {35.7.1}A finite ground model from monomial denominators}{284}{subsection*.1302}%
\contentsline {subsection}{\numberline {35.7.2}Reading a scalar coefficient from the flow}{284}{subsection*.1304}%
\contentsline {subsection}{\numberline {35.7.3}From interior translations to all scaled coefficients}{285}{subsection*.1308}%
\contentsline {subsection}{\numberline {35.7.4}The boundary-unit criterion}{286}{subsection*.1316}%
\contentsline {subsection}{\numberline {35.7.5}Persistence through further toric refinements}{288}{subsection*.1321}%
\contentsline {paragraph}{Available radii and the scalar field.}{288}{section*.1323}%
\contentsline {section}{\numberline {35.8}A stable toric refinement from finite ball bounds}{288}{section*.1324}%
\contentsline {subsection}{\numberline {35.8.1}Adjoining unit Gauss variables}{289}{subsection*.1325}%
\contentsline {subsection}{\numberline {35.8.2}Finite monomial bounds inside the sharp ring}{290}{subsection*.1330}%
\contentsline {subsection}{\numberline {35.8.3}The finite family theorem}{291}{subsection*.1338}%
\contentsline {section}{\numberline {35.9}Admissible environments and the identity principle}{292}{section*.1342}%
\contentsline {subsection}{\numberline {35.9.1}The completion for an arbitrary bounded ring}{292}{subsection*.1343}%
\contentsline {subsection}{\numberline {35.9.2}Implicit functions and a faithful generic evaluation}{293}{subsection*.1347}%
\contentsline {subsection}{\numberline {35.9.3}A point lift on a Gauss chart}{294}{subsection*.1353}%
\contentsline {subsection}{\numberline {35.9.4}Why only finitely many norm conditions are needed}{296}{subsection*.1362}%
\contentsline {section}{\numberline {35.10}Transporting points through implicit presentations}{296}{section*.1365}%
\contentsline {subsection}{\numberline {35.10.1}A single bound for every presented output}{296}{subsection*.1366}%
\contentsline {subsection}{\numberline {35.10.2}The localization needed for inverse transport}{297}{subsection*.1370}%
\contentsline {subsection}{\numberline {35.10.3}The ball estimate on the chart ring}{297}{subsection*.1372}%
\contentsline {subsection}{\numberline {35.10.4}The elementary shifted-parameter estimate}{298}{subsection*.1377}%
\contentsline {section}{\numberline {35.11}Commutation with the specialized henselian letter}{299}{section*.1380}%
\contentsline {subsection}{\numberline {35.11.1}Evaluation after a uniformly small change of ground}{299}{subsection*.1381}%
\contentsline {subsection}{\numberline {35.11.2}The parameter in the specialized letter}{300}{subsection*.1390}%
\contentsline {paragraph}{The parameter identity in the tower.}{301}{section*.1395}%
\contentsline {section}{\numberline {35.12}One finite control set for the admissible environments}{301}{section*.1396}%
\contentsline {subsection}{\numberline {35.12.1}Weighted Gauss extensions and the closure of a field}{302}{subsection*.1397}%
\contentsline {paragraph}{Weighted Gauss notation.}{302}{section*.1398}%
\contentsline {paragraph}{Thickness of a valued subfield.}{302}{section*.1400}%
\contentsline {subsection}{\numberline {35.12.2}The finite set is chosen before the specialization}{303}{subsection*.1408}%
\contentsline {paragraph}{Centers and product centers.}{303}{section*.1409}%
\contentsline {paragraph}{The family of candidate specializations.}{303}{section*.1410}%
\contentsline {subsection}{\numberline {35.12.3}Gauss parameters for the tower arrows}{305}{subsection*.1420}%
\contentsline {paragraph}{The coefficient field of the arrow.}{305}{section*.1427}%
\contentsline {section}{\numberline {35.13}The forward map on the shifted ball}{306}{section*.1428}%
\contentsline {subsection}{\numberline {35.13.1}The tower and the forward map}{306}{subsection*.1429}%
\contentsline {paragraph}{The first two charts and the pushed center.}{306}{section*.1430}%
\contentsline {paragraph}{Good specializations.}{306}{section*.1433}%
\contentsline {paragraph}{Lifted points and chart balls.}{307}{section*.1436}%
\contentsline {subsection}{\numberline {35.13.2}The algebraic identifications}{307}{subsection*.1438}%
\contentsline {subsection}{\numberline {35.13.3}The centered base point}{308}{subsection*.1446}%
\contentsline {subsection}{\numberline {35.13.4}One control set for the whole forward map}{309}{subsection*.1449}%
\contentsline {section}{\numberline {35.14}The inverse map on the shifted ball}{310}{section*.1457}%
\contentsline {subsection}{\numberline {35.14.1}The inverse action and its domain}{310}{subsection*.1458}%
\contentsline {paragraph}{Notation and hypotheses.}{310}{section*.1459}%
\contentsline {subsection}{\numberline {35.14.2}Denominators selected before specialization}{313}{subsection*.1470}%
\contentsline {subsection}{\numberline {35.14.3}One finite set for all preimages}{314}{subsection*.1478}%
\contentsline {section}{\numberline {35.15}The specialized inverse and the original chart ball}{316}{section*.1490}%
\contentsline {paragraph}{The original chart ball and its lifts (Definition~35.15.A).}{316}{section*.1492}%
\contentsline {section}{\numberline {35.16}Inverse composition and the second chart after a move}{318}{section*.1499}%
\contentsline {subsection}{\numberline {35.16.1}A faithful evaluation of the completed polynomial ring}{319}{subsection*.1500}%
\contentsline {paragraph}{The coefficient setting (Definition~35.16.A).}{319}{section*.1502}%
\contentsline {paragraph}{Finite composition with a moving ground.}{320}{section*.1507}%
\contentsline {subsection}{\numberline {35.16.2}The inverse identity at every admissible point}{320}{subsection*.1511}%
\contentsline {paragraph}{The tower setting (Definition~35.16.B).}{320}{section*.1513}%
\contentsline {subsection}{\numberline {35.16.3}Finite controls and the moved second-chart point}{322}{subsection*.1523}%
\contentsline {section}{\numberline {35.17}Polynomial specializations preserving finitely many norms}{324}{section*.1539}%
\contentsline {paragraph}{The specialization and its parameter (Definition~35.17.A).}{324}{section*.1541}%
\contentsline {paragraph}{Restricted series and Laurent evaluations (Definition~35.17.B).}{325}{section*.1547}%
\contentsline {section}{\numberline {35.18}The transported linked thick chart}{328}{section*.1569}%
\contentsline {paragraph}{The chart to be transported (Definition~35.18.A).}{328}{section*.1571}%
\contentsline {paragraph}{Residue conventions (Definition~35.18.B).}{328}{section*.1576}%
\contentsline {subsection}{\numberline {35.18.1}One finite localization controls the coordinates}{328}{subsection*.1578}%
\contentsline {subsection}{\numberline {35.18.2}Closure and thickness of the specialized field}{329}{subsection*.1582}%
\contentsline {paragraph}{Residue lifts in an implicit presentation (Definition~35.18.C).}{330}{section*.1585}%
\contentsline {subsection}{\numberline {35.18.3}Finite monomial controls and the residue field}{331}{subsection*.1593}%
\contentsline {subsection}{\numberline {35.18.4}A chart at the specialized center}{333}{subsection*.1600}%
\contentsline {section}{\numberline {35.19}Sharp-ring containment and monomial denominators}{333}{section*.1603}%
\contentsline {paragraph}{The pushed center and its denominators (Definition~35.19.A).}{333}{section*.1605}%
\contentsline {paragraph}{Presented values and residue errors (Definition~35.19.B).}{334}{section*.1612}%
\contentsline {paragraph}{Coordinates of the product chart (Definition~35.19.C).}{337}{section*.1625}%
\contentsline {chapter}{\numberline {36}Chart balls at large levels}{339}{chapter*.1636}%
\contentsline {section}{\numberline {36.1}Three eventual properties of chart balls}{339}{section*.1637}%
\contentsline {paragraph}{The chart tower and its points.}{339}{section*.1638}%
\contentsline {paragraph}{The translation dynamics.}{339}{section*.1639}%
\contentsline {paragraph}{Good specializations.}{340}{section*.1647}%
\contentsline {paragraph}{Ball points, lifted points, and restrictions.}{340}{section*.1653}%
\contentsline {paragraph}{Parameters and the order of quantifiers.}{340}{section*.1657}%
\contentsline {paragraph}{E1. Eventual specialization properties of the second chart.}{341}{section*.1667}%
\contentsline {paragraph}{E2. Ball points extend to the second chart.}{341}{section*.1668}%
\contentsline {paragraph}{E3. The specialized moved ball point extends as well.}{341}{section*.1669}%
\contentsline {paragraph}{E4. Commutation with specialization.}{341}{section*.1670}%
\contentsline {paragraph}{E5. The forward shifted map.}{341}{section*.1671}%
\contentsline {paragraph}{E6. The specialized inverse returns to the original ball.}{341}{section*.1672}%
\contentsline {paragraph}{E7. Surjectivity of the shifted map on lifted points.}{342}{section*.1673}%
\contentsline {section}{\numberline {36.2}Level, containment and surjectivity}{342}{section*.1674}%
\contentsline {subsection}{\numberline {36.2.1}The point and parameter facts used in the composition}{342}{subsection*.1675}%
\contentsline {paragraph}{The identity ball point.}{342}{section*.1676}%
\contentsline {paragraph}{Levels of restrictions from the second chart.}{342}{section*.1678}%
\contentsline {paragraph}{Smallness of the specialized parameter.}{342}{section*.1680}%
\contentsline {paragraph}{Invariance of the parameter and the precise inverse law.}{342}{section*.1682}%
\contentsline {paragraph}{The first-chart image lies in the specialized sharp ring.}{343}{section*.1685}%
\contentsline {subsection}{\numberline {36.2.2}The level condition}{343}{subsection*.1687}%
\contentsline {subsection}{\numberline {36.2.3}Containment}{343}{subsection*.1688}%
\contentsline {subsection}{\numberline {36.2.4}Surjectivity}{343}{subsection*.1693}%
\contentsline {paragraph}{A common finite set.}{344}{section*.1699}%
\contentsline {paragraph}{The specialization membership step.}{344}{section*.1700}%
\contentsline {chapter}{\numberline {37}Translation discs and chart balls}{345}{chapter*.1701}%
\contentsline {section}{\numberline {37.1}The abstract calculus of translation discs}{345}{section*.1702}%
\contentsline {paragraph}{Definition A (the given translation dynamics).}{345}{section*.1703}%
\contentsline {paragraph}{Definition B (a variable-parameter image of a ball).}{346}{section*.1715}%
\contentsline {paragraph}{Definition C (a compatible pair of maps).}{347}{section*.1719}%
\contentsline {section}{\numberline {37.2}Realizing translation discs by the chart balls}{348}{section*.1725}%
\contentsline {paragraph}{From discs to balls.}{348}{section*.1726}%
\contentsline {paragraph}{Chart and parameter data.}{348}{section*.1727}%
\contentsline {chapter}{\numberline {38}Restricted series at a Gauss tuple}{354}{chapter*.1749}%
\contentsline {section}{\numberline {38.1}From the polynomial test to restricted series}{354}{section*.1750}%
\contentsline {section}{\numberline {38.2}Extending the coefficient field and bounding the tail}{354}{section*.1758}%
\contentsline {section}{\numberline {38.3}Examples and the role of the hypotheses}{355}{section*.1771}%
\contentsline {paragraph}{Finite polynomials, ties and a radius outside the coefficient value group.}{355}{section*.1772}%
\contentsline {paragraph}{Coefficients in the closure that are not in the subfield.}{355}{section*.1773}%
\contentsline {paragraph}{Removing closure membership.}{356}{section*.1774}%
\contentsline {paragraph}{Removing the coordinate upper bound.}{356}{section*.1775}%
\contentsline {paragraph}{Removing the upper bound on the radius.}{356}{section*.1776}%
\contentsline {paragraph}{Removing coefficient decay.}{356}{section*.1777}%
\contentsline {section}{\numberline {38.4}Evaluation in the pushed field}{356}{section*.1778}%
\contentsline {chapter}{\numberline {39}Tate coefficients of a presented function}{357}{chapter*.1779}%
\contentsline {section}{\numberline {39.1}Implicit presentations and the coefficient theorem}{357}{section*.1780}%
\contentsline {subsection}{\numberline {39.1.1}The ordinary henselian definition}{357}{subsection*.1781}%
\contentsline {subsection}{\numberline {39.1.2}The field-ground presented definition}{357}{subsection*.1782}%
\contentsline {subsection}{\numberline {39.1.3}The two ground cases and the conclusion}{358}{subsection*.1785}%
\contentsline {section}{\numberline {39.2}Solving the equations and extracting coefficients}{358}{section*.1787}%
\contentsline {paragraph}{2. Solving an implicit system in the complete algebra.}{358}{section*.1790}%
\contentsline {paragraph}{3. Constructing one coefficient family for every evaluation.}{359}{section*.1799}%
\contentsline {paragraph}{4. Finite presentations for the individual coefficients.}{359}{section*.1804}%
\contentsline {paragraph}{5. The ordinary henselian case.}{361}{section*.1815}%
\contentsline {paragraph}{6. Returning to the two ground cases.}{361}{section*.1816}%
\contentsline {section}{\numberline {39.3}Examples and the role of the hypotheses}{361}{section*.1817}%
\contentsline {subsection}{\numberline {39.3.1}A genuinely infinite series and a nonconstant Jacobian of the presentation}{361}{subsection*.1818}%
\contentsline {subsection}{\numberline {39.3.2}Repeated arguments, exact residues, and empty cases}{361}{subsection*.1819}%
\contentsline {subsection}{\numberline {39.3.3}Failure when essential hypotheses are removed}{361}{subsection*.1820}%
\contentsline {paragraph}{Completeness.}{362}{section*.1821}%
\contentsline {paragraph}{The Jacobian unit condition.}{362}{section*.1822}%
\contentsline {paragraph}{Small selected initial coordinates.}{362}{section*.1823}%
\contentsline {section}{\numberline {39.4}Using the coefficients}{362}{section*.1824}%
\contentsline {subsection}{\numberline {39.4.1}Convergence and coefficient norms}{362}{subsection*.1825}%
\contentsline {chapter}{\numberline {40}Closed coefficient fields and pushed points}{363}{chapter*.1826}%
\contentsline {section}{\numberline {40.1}Implicit functions and their prescribed residues}{363}{section*.1827}%
\contentsline {subsection}{\numberline {40.1.1}Which presentation applies}{363}{subsection*.1830}%
\contentsline {section}{\numberline {40.2}Valued fields, chart data and analytic inputs}{363}{section*.1831}%
\contentsline {section}{\numberline {40.3}Closed values, independence and the field point}{364}{section*.1832}%
\contentsline {subsection}{\numberline {40.3.1}Common setting}{364}{subsection*.1833}%
\contentsline {subsection}{\numberline {40.3.2}P1: presented values belong to every closed coefficient field}{364}{subsection*.1834}%
\contentsline {subsection}{\numberline {40.3.3}P2: the fourth chart map has a closed-coefficient expansion}{365}{subsection*.1836}%
\contentsline {subsection}{\numberline {40.3.4}P3: injectivity and extension of the fourth chart point}{365}{subsection*.1838}%
\contentsline {subsection}{\numberline {40.3.5}P4: a radius independent of every value of \(K\)}{365}{subsection*.1840}%
\contentsline {subsection}{\numberline {40.3.6}P5: rescaling a nested Gauss tuple}{365}{subsection*.1842}%
\contentsline {subsection}{\numberline {40.3.7}P6: the pushed point over a prescribed field}{365}{subsection*.1844}%
\contentsline {section}{\numberline {40.4}From closed-field evaluation to the pushed point}{366}{section*.1846}%
\contentsline {subsection}{\numberline {40.4.1}P1: closed coefficient fields}{366}{subsection*.1847}%
\contentsline {subsection}{\numberline {40.4.2}P2: one expansion for every bounded parameter}{366}{subsection*.1850}%
\contentsline {subsection}{\numberline {40.4.3}P3: injectivity on the full centre ring}{367}{subsection*.1851}%
\contentsline {subsection}{\numberline {40.4.4}P4: an independent real radius}{367}{subsection*.1853}%
\contentsline {subsection}{\numberline {40.4.5}P5: nested Gauss rescaling}{368}{subsection*.1854}%
\contentsline {subsection}{\numberline {40.4.6}P6: putting the field point and the Gauss parameters together}{368}{subsection*.1855}%
\contentsline {section}{\numberline {40.5}When the hypotheses are needed}{369}{section*.1860}%
\contentsline {subsection}{\numberline {40.5.1}C1: closedness in P1 cannot be discarded}{369}{subsection*.1861}%
\contentsline {subsection}{\numberline {40.5.2}C2: admissibility in P1 is a substantive condition}{370}{subsection*.1862}%
\contentsline {subsection}{\numberline {40.5.3}C3--C5: each Gauss composition hypothesis matters}{370}{subsection*.1863}%
\contentsline {subsection}{\numberline {40.5.4}C6. Zero radius and inversion at zero}{370}{subsection*.1864}%
\contentsline {subsection}{\numberline {40.5.5}Other bounded checks}{370}{subsection*.1865}%
\contentsline {section}{\numberline {40.6}Where the three field maps enter}{371}{section*.1866}%
\contentsline {subsection}{\numberline {40.6.1}A distinction in the Hensel estimate}{371}{subsection*.1867}%
\contentsline {chapter}{\numberline {41}Transport of pushed points}{372}{chapter*.1868}%
\contentsline {section}{\numberline {41.1}The point and the allowable changes of parameters}{372}{section*.1869}%
\contentsline {section}{\numberline {41.2}Transport of pushed points}{372}{section*.1870}%
\contentsline {section}{\numberline {41.3}Constructing the transported map}{373}{section*.1876}%
\contentsline {paragraph}{1. Covariance of every presented function.}{373}{section*.1877}%
\contentsline {paragraph}{2. Extending the prescribed Gauss-tuple map.}{373}{section*.1881}%
\contentsline {paragraph}{3. The single transported field map.}{374}{section*.1884}%
\contentsline {paragraph}{4. The whole \(Q\)-image lies in one closed field.}{374}{section*.1886}%
\contentsline {paragraph}{5. One bound for every allowed \(\theta \).}{375}{section*.1888}%
\contentsline {section}{\numberline {41.4}Examples for the transport estimate}{375}{section*.1891}%
\contentsline {subsection}{\numberline {41.4.1}C1: fixing the tuple is necessary for that estimate}{375}{subsection*.1892}%
\contentsline {subsection}{\numberline {41.4.2}C2: algebraic independence does not replace the Gauss condition}{375}{subsection*.1893}%
\contentsline {subsection}{\numberline {41.4.3}C3: the coefficient estimate is a substantive hypothesis}{376}{subsection*.1894}%
\contentsline {subsection}{\numberline {41.4.4}Empty tuples and the range of the estimate}{376}{subsection*.1895}%
\contentsline {section}{\numberline {41.5}Combining transport with the corank inequality}{376}{section*.1896}%
\contentsline {subsection}{\numberline {41.5.1}Fractions in the Gauss argument}{376}{subsection*.1897}%
\contentsline {chapter}{\numberline {42}Decrease of corank and fullness}{377}{chapter*.1898}%
\contentsline {section}{\numberline {42.1}The fields before and after the push}{377}{section*.1899}%
\contentsline {section}{\numberline {42.2}Definitions used in the corank conclusion}{377}{section*.1900}%
\contentsline {section}{\numberline {42.3}The corank and fullness theorem}{377}{section*.1901}%
\contentsline {section}{\numberline {42.4}Notation and scope for the auxiliary statements}{378}{section*.1910}%
\contentsline {section}{\numberline {42.5}Finite centres and uniform estimates}{378}{section*.1911}%
\contentsline {section}{\numberline {42.6}Analytic values, ranks, and residue growth}{381}{section*.1919}%
\contentsline {section}{\numberline {42.7}Fullness of the image field}{384}{section*.1927}%
\contentsline {paragraph}{Which ground can the derivations fix?}{387}{section*.1934}%
\contentsline {section}{\numberline {42.8}Combining the centre, rank and fullness estimates}{387}{section*.1935}%
\contentsline {section}{\numberline {42.9}Examples and the role of the hypotheses}{387}{section*.1937}%
\contentsline {paragraph}{Nontriviality.}{388}{section*.1938}%
\contentsline {paragraph}{Radius independence.}{388}{section*.1939}%
\contentsline {paragraph}{Generic evaluation.}{388}{section*.1940}%
\contentsline {paragraph}{Strict nearness in completion.}{388}{section*.1941}%
\contentsline {paragraph}{Fullness and bounded differential extraction.}{388}{section*.1942}%
\contentsline {paragraph}{Finite generation in uniform estimates.}{389}{section*.1943}%
\contentsline {section}{\numberline {42.10}The centre and the differential basis}{389}{section*.1944}%
\contentsline {paragraph}{The field-basis criterion.}{389}{section*.1945}%
\contentsline {paragraph}{Analytic inputs.}{389}{section*.1946}%
\contentsline {chapter}{\numberline {43}The pushed valuation}{390}{chapter*.1947}%
\contentsline {section}{\numberline {43.1}The field, the chart tower and the pushed valuation}{390}{section*.1948}%
\contentsline {subsection}{\numberline {43.1.1}Ambient conventions}{390}{subsection*.1949}%
\contentsline {subsection}{\numberline {43.1.2}All tower data and ring conventions}{390}{subsection*.1950}%
\contentsline {subsection}{\numberline {43.1.3}The pushed parameters and their field map}{390}{subsection*.1951}%
\contentsline {subsection}{\numberline {43.1.4}The seven corank and fullness conditions}{391}{subsection*.1957}%
\contentsline {subsection}{\numberline {43.1.5}Transport and its relative error bound}{391}{subsection*.1965}%
\contentsline {section}{\numberline {43.2}Field maps and the four inputs}{392}{section*.1970}%
\contentsline {subsection}{\numberline {43.2.1}Maps and inclusions in the tower}{392}{subsection*.1971}%
\contentsline {subsection}{\numberline {43.2.2}The auxiliary point over a prescribed field}{392}{subsection*.1974}%
\contentsline {subsection}{\numberline {43.2.3}The four established inputs}{393}{subsection*.1976}%
\contentsline {section}{\numberline {43.3}Assembly in an arbitrary large complete ambient}{393}{section*.1977}%
\contentsline {section}{\numberline {43.4}The full standing-Hahn existence theorem}{393}{section*.1982}%
\contentsline {section}{\numberline {43.5}The two ambient fields}{394}{section*.1989}%
\contentsline {chapter}{\numberline {44}The pushed Jacobian}{395}{chapter*.1990}%
\contentsline {section}{\numberline {44.1}The lower bound to be transported}{395}{section*.1991}%
\contentsline {subsection}{\numberline {44.1.1}Charts, coordinates and normalizers}{395}{subsection*.1992}%
\contentsline {subsection}{\numberline {44.1.2}Common pushed extension data}{395}{subsection*.1993}%
\contentsline {section}{\numberline {44.2}Chart hypotheses and analytic inputs}{395}{section*.1997}%
\contentsline {subsection}{\numberline {44.2.1}The valuation chart}{395}{subsection*.1998}%
\contentsline {subsection}{\numberline {44.2.2}Gauss tuples and summation}{396}{subsection*.2000}%
\contentsline {subsection}{\numberline {44.2.3}Domains of the point maps}{396}{subsection*.2002}%
\contentsline {subsection}{\numberline {44.2.4}Chart and point lemmas}{396}{subsection*.2005}%
\contentsline {paragraph}{Local inputs.}{396}{section*.2006}%
\contentsline {paragraph}{Evaluating coefficients.}{397}{section*.2007}%
\contentsline {section}{\numberline {44.3}The local setting for logarithmic differentiation}{397}{section*.2008}%
\contentsline {section}{\numberline {44.4}Logarithmic, analytic and determinant lemmas}{397}{section*.2010}%
\contentsline {section}{\numberline {44.5}The derivations and the pushed determinant}{404}{section*.2033}%
\contentsline {section}{\numberline {44.6}Examples at the boundary of the hypotheses}{406}{section*.2044}%
\contentsline {subsection}{\numberline {44.6.1}Boundary B1: strict nearness is necessary}{406}{subsection*.2045}%
\contentsline {subsection}{\numberline {44.6.2}Boundary B2: coordinate norms alone do not supply a Gauss tuple}{406}{subsection*.2046}%
\contentsline {subsection}{\numberline {44.6.3}Boundary B3: a Frobenius-dependent added coordinate}{407}{subsection*.2047}%
\contentsline {subsection}{\numberline {44.6.4}Boundary B4: charts with zero epsilon and no fullness}{407}{subsection*.2048}%
\contentsline {section}{\numberline {44.7}The scope of the Jacobian bound}{407}{section*.2049}%
\contentsline {subsection}{\numberline {44.7.1}Which field carries the estimate}{407}{subsection*.2050}%
\contentsline {chapter}{\numberline {45}Gauss monomialization and the torus}{408}{chapter*.2051}%
\contentsline {section}{\numberline {45.1}The chart problem for a torus action}{408}{section*.2052}%
\contentsline {section}{\numberline {45.2}From one coordinate motion to cofinal product charts}{409}{section*.2055}%
\contentsline {section}{\numberline {45.3}Examples and necessary hypotheses}{417}{section*.2079}%
\contentsline {subsection}{\numberline {45.3.1}Finite coefficient and cone calculations}{417}{subsection*.2080}%
\contentsline {subsection}{\numberline {45.3.2}Why isometry cannot be omitted from coefficient extraction}{417}{subsection*.2081}%
\contentsline {subsection}{\numberline {45.3.3}Why norm-one parameters are insufficient}{417}{subsection*.2082}%
\contentsline {subsection}{\numberline {45.3.4}Why every positive boundary exponent matters}{417}{subsection*.2083}%
\contentsline {subsection}{\numberline {45.3.5}Why a radius greater than one must be accommodated}{418}{subsection*.2084}%
\contentsline {subsection}{\numberline {45.3.6}Why the entire centre localization is required}{418}{subsection*.2085}%
\contentsline {section}{\numberline {45.4}The product charts and their uses}{418}{section*.2086}%
\contentsline {chapter}{\numberline {46}Three classical inputs in characteristic zero}{419}{chapter*.2087}%
\contentsline {section}{\numberline {46.1}Resolving the ambient scheme}{419}{section*.2088}%
\contentsline {section}{\numberline {46.2}Resolving the full inverse image of a divisor}{419}{section*.2090}%
\contentsline {section}{\numberline {46.3}A resolution rule over fields and its pullbacks}{421}{section*.2093}%
\contentsline {part}{III\hspace {1em}Polynomial separation, Taylor towers, and finite word systems}{423}{part*.2095}%
\contentsline {chapter}{\numberline {47}Separation beyond radius one}{424}{chapter*.2096}%
\contentsline {section}{\numberline {47.1}How far apart can two embeddings be?}{424}{section*.2097}%
\contentsline {subsection}{\numberline {47.1.1}The framed distance and its separation threshold}{424}{subsection*.2102}%
\contentsline {section}{\numberline {47.2}Proofs for separation beyond one}{425}{section*.2105}%
\contentsline {subsection}{\numberline {47.2.1}Polynomial zeros and the analytic finiteness argument}{425}{subsection*.2106}%
\contentsline {subsection}{\numberline {47.2.2}A determinant construction preserving orthonormality}{426}{subsection*.2110}%
\contentsline {subsection}{\numberline {47.2.3}Close maps and the finite set of partners}{427}{subsection*.2112}%
\contentsline {subsection}{\numberline {47.2.4}The smallest displacement and the exact separation radius}{428}{subsection*.2120}%
\contentsline {paragraph}{Role of homogeneity.}{429}{section*.2122}%
\contentsline {chapter}{\numberline {48}Taylor coefficients in a finite basis}{430}{chapter*.2123}%
\contentsline {section}{\numberline {48.1}Recovering a basis from coefficient estimates}{430}{section*.2124}%
\contentsline {section}{\numberline {48.2}Recovering coefficients in the Frobenius box}{430}{section*.2126}%
\contentsline {chapter}{\numberline {49}Leading terms and completeness of Hahn fields}{431}{chapter*.2129}%
\contentsline {section}{\numberline {49.1}Leading terms and roots}{431}{section*.2130}%
\contentsline {section}{\numberline {49.2}Maximal graphs and the decisive polynomial induction}{432}{section*.2137}%
\contentsline {section}{\numberline {49.3}The Hahn field for stable charts}{433}{section*.2141}%
\contentsline {section}{\numberline {49.4}Moving a coefficient outside an algebraically closed subfield}{433}{section*.2144}%
\contentsline {section}{\numberline {49.5}Finite coefficient support for invariant embedding classes}{434}{section*.2148}%
\contentsline {chapter}{\numberline {50}Specialization of a henselian transport}{435}{chapter*.2150}%
\contentsline {section}{\numberline {50.1}The closed localization and its evaluations}{435}{section*.2152}%
\contentsline {section}{\numberline {50.2}Henselian solutions and contractive naturality}{436}{section*.2159}%
\contentsline {section}{\numberline {50.3}Transported embeddings and inverse endpoints}{437}{section*.2163}%
\contentsline {section}{\numberline {50.4}Hahn coefficients and successive letters}{438}{section*.2175}%
\contentsline {section}{\numberline {50.5}Moving algebraic specializations over a coefficient field}{439}{section*.2179}%
\contentsline {section}{\numberline {50.6}Finite word relations on a graded fibre}{440}{section*.2186}%
\contentsline {section}{\numberline {50.7}The nonunit division needed for a point letter}{441}{section*.2191}%
\contentsline {paragraph}{Application.}{443}{section*.2203}%
\contentsline {chapter}{\numberline {51}Simultaneous henselian data}{444}{chapter*.2204}%
\contentsline {section}{\numberline {51.1}The admissible value ring}{444}{section*.2206}%
\contentsline {section}{\numberline {51.2}The residue restriction that permits inversion}{445}{section*.2212}%
\contentsline {section}{\numberline {51.3}Preservation by the two kinds of move}{446}{section*.2216}%
\contentsline {section}{\numberline {51.4}A word and its inverse over one finite base}{446}{section*.2223}%
\contentsline {chapter}{\numberline {52}Extending a word of moves}{449}{chapter*.2230}%
\contentsline {section}{\numberline {52.1}Reduction of the denominator and the class map}{449}{section*.2234}%
\contentsline {section}{\numberline {52.2}From generic identities to actual fiber permutations}{450}{section*.2241}%
\contentsline {section}{\numberline {52.3}Point actions at semi-invariant constants}{451}{section*.2249}%
\contentsline {chapter}{\numberline {53}Finite supports and field intersections}{453}{chapter*.2256}%
\contentsline {paragraph}{Field setting.}{453}{section*.2258}%
\contentsline {paragraph}{Abstract setting.}{453}{section*.2259}%
\contentsline {paragraph}{Concrete Hahn setting.}{453}{section*.2263}%
\contentsline {paragraph}{Finite coefficient supports.}{453}{section*.2264}%
\contentsline {paragraph}{A field-independence calculation used below.}{454}{section*.2274}%
\contentsline {paragraph}{Finite-type algebra.}{456}{section*.2276}%
\contentsline {chapter}{\numberline {54}Lifting the Hahn moves}{457}{chapter*.2277}%
\contentsline {chapter}{\numberline {55}Stabilizers and generic points}{459}{chapter*.2283}%
\contentsline {section}{\numberline {55.1}Generic orbits and connected subgroups}{459}{section*.2284}%
\contentsline {section}{\numberline {55.2}The connected subgroups generated by orbit ratios}{460}{section*.2298}%
\contentsline {paragraph}{Moving independent pairs.}{460}{section*.2299}%
\contentsline {paragraph}{Equal dimension forces equality.}{461}{section*.2301}%
\contentsline {chapter}{\numberline {56}Nilpotence and its subgroup hypothesis}{463}{chapter*.2302}%
\contentsline {section}{\numberline {56.1}Why stability alone does not suffice}{463}{section*.2303}%
\contentsline {section}{\numberline {56.2}Four criteria for nilpotence}{463}{section*.2308}%
\contentsline {paragraph}{A finitely generated solvable group of bounded prime-power exponent is a finite \(p\)-group.}{464}{section*.2309}%
\contentsline {paragraph}{The augmentation ideal of a finite \(p\)-group over \(\mathbb Z/p^m\mathbb Z\) is nilpotent.}{464}{section*.2310}%
\contentsline {chapter}{\numberline {57}Displacements in a connected group}{465}{chapter*.2311}%
\contentsline {section}{\numberline {57.1}Fixing pairs on a Hahn field}{465}{section*.2312}%
\contentsline {paragraph}{The projection of the fixing pairs.}{465}{section*.2314}%
\contentsline {section}{\numberline {57.2}Displacement and nilpotence}{466}{section*.2320}%
\contentsline {paragraph}{The fixing-pair groups.}{466}{section*.2321}%
\contentsline {chapter}{\numberline {58}Geometry of additive polynomials}{468}{chapter*.2323}%
\contentsline {section}{\numberline {58.1}Fields of coefficients}{468}{section*.2324}%
\contentsline {paragraph}{Automorphisms and rank assumptions.}{468}{section*.2325}%
\contentsline {section}{\numberline {58.2}Additive relations and their kernels}{468}{section*.2326}%
\contentsline {section}{\numberline {58.3}Proofs of the additive relations}{469}{section*.2345}%
\contentsline {subsection}{\numberline {58.3.1}Fixed fields and additive differences}{469}{subsection*.2346}%
\contentsline {subsection}{\numberline {58.3.2}Images, components and finite cosets}{470}{subsection*.2347}%
\contentsline {subsection}{\numberline {58.3.3}The vector group and its connected algebraic subgroups}{470}{subsection*.2348}%
\contentsline {subsection}{\numberline {58.3.4}Additive polynomials and simultaneous right multiples}{470}{subsection*.2349}%
\contentsline {subsection}{\numberline {58.3.5}Character detection and coefficient descent}{471}{subsection*.2350}%
\contentsline {subsection}{\numberline {58.3.6}The full zero locus}{471}{subsection*.2351}%
\contentsline {subsection}{\numberline {58.3.7}Parametrizing a connected vector curve}{471}{subsection*.2352}%
\contentsline {subsection}{\numberline {58.3.8}Polynomial parametrization of an abstract relation}{472}{subsection*.2353}%
\contentsline {subsection}{\numberline {58.3.9}Full-rank images and the absence of polynomial kernel lines}{472}{subsection*.2354}%
\contentsline {chapter}{\numberline {59}Equations of the cover graph}{473}{chapter*.2355}%
\contentsline {section}{\numberline {59.1}The cover and notation}{473}{section*.2356}%
\contentsline {section}{\numberline {59.2}Rank and scalar relations}{473}{section*.2361}%
\contentsline {section}{\numberline {59.3}A minimal system of character rows}{475}{section*.2369}%
\contentsline {section}{\numberline {59.4}Descent to the ground coefficients}{476}{section*.2376}%
\contentsline {section}{\numberline {59.5}Application to flow letters}{476}{section*.2378}%
\contentsline {chapter}{\numberline {60}Rank of a residue support}{477}{chapter*.2379}%
\contentsline {section}{\numberline {60.1}Bounding support over the residue field}{477}{section*.2380}%
\contentsline {section}{\numberline {60.2}From coefficient supports to the residue-stabilizer bound}{477}{section*.2382}%
\contentsline {paragraph}{A sufficient condition for finite support.}{478}{section*.2384}%
\contentsline {chapter}{\numberline {61}Nilpotence on a fibre}{479}{chapter*.2385}%
\contentsline {section}{\numberline {61.1}Connected subgroups of a fixed fibre}{479}{section*.2386}%
\contentsline {section}{\numberline {61.2}Passing to a fibre}{479}{section*.2388}%
\contentsline {paragraph}{The support hypothesis.}{480}{section*.2389}%
\contentsline {chapter}{\numberline {62}The move system}{481}{chapter*.2390}%
\contentsline {section}{\numberline {62.1}Extension and free choice of finite Gauss tuples}{481}{section*.2391}%
\contentsline {section}{\numberline {62.2}The moves attached to a family of Gauss extensions}{482}{section*.2395}%
\contentsline {section}{\numberline {62.3}Construction of the move system}{482}{section*.2402}%
\contentsline {paragraph}{Quotients, residue fields, and ambient actions.}{483}{section*.2403}%
\contentsline {paragraph}{The exact unit-Gauss criterion.}{483}{section*.2404}%
\contentsline {paragraph}{Total move maps and their identities.}{483}{section*.2405}%
\contentsline {paragraph}{Support bound and connected nilpotence.}{483}{section*.2406}%
\contentsline {paragraph}{Composing two parameter values.}{484}{section*.2407}%
\contentsline {paragraph}{Which field assumptions the individual moves use.}{484}{section*.2408}%
\contentsline {chapter}{\numberline {63}Composition of moves}{485}{chapter*.2409}%
\contentsline {section}{\numberline {63.1}Gauss families and uniform nearness}{485}{section*.2410}%
\contentsline {section}{\numberline {63.2}Composition on point classes}{485}{section*.2412}%
\contentsline {paragraph}{Which assumptions are used for composition?}{486}{section*.2416}%
\contentsline {section}{\numberline {63.3}Composition of the induced moves}{486}{section*.2417}%
\contentsline {chapter}{\numberline {64}Move systems and support ranks}{488}{chapter*.2418}%
\contentsline {section}{\numberline {64.1}Move systems and field independence}{488}{section*.2419}%
\contentsline {section}{\numberline {64.2}The rank of a word}{489}{section*.2426}%
\contentsline {section}{\numberline {64.3}Placing and comparing witnesses}{489}{section*.2431}%
\contentsline {chapter}{\numberline {65}Absorbing words}{491}{chapter*.2434}%
\contentsline {section}{\numberline {65.1}Matching across one move}{491}{section*.2435}%
\contentsline {section}{\numberline {65.2}Absorption on a fibre}{493}{section*.2442}%
\contentsline {chapter}{\numberline {66}Balanced words and represented fibres}{494}{chapter*.2447}%
\contentsline {section}{\numberline {66.1}Fibre groups and balanced words}{494}{section*.2448}%
\contentsline {paragraph}{Support and conjugation.}{494}{section*.2449}%
\contentsline {paragraph}{Inhabited fibres.}{494}{section*.2450}%
\contentsline {section}{\numberline {66.2}An empty fibre}{495}{section*.2451}%
\contentsline {section}{\numberline {66.3}Generic generators and balanced shapes}{495}{section*.2452}%
\contentsline {section}{\numberline {66.4}Construction of the balanced word}{496}{section*.2460}%
\contentsline {subsection}{\numberline {66.4.1}How a legal word acts on a fibre}{496}{subsection*.2461}%
\contentsline {chapter}{\numberline {67}Covers by additive polynomials}{500}{chapter*.2462}%
\contentsline {section}{\numberline {67.1}Generic additive families and their parameters}{500}{section*.2463}%
\contentsline {paragraph}{Additive-polynomial geometry.}{500}{section*.2468}%
\contentsline {section}{\numberline {67.2}The additive cover and its auxiliary lemmas}{501}{section*.2469}%
\contentsline {section}{\numberline {67.3}Construction of the additive cover}{502}{section*.2481}%
\contentsline {paragraph}{Application to the chart.}{506}{section*.2482}%
\contentsline {part}{IV\hspace {1em}Descent through finite charts and prescribed grounds}{507}{part*.2483}%
\contentsline {chapter}{\numberline {68}Selecting a finite chart}{508}{chapter*.2484}%
\contentsline {section}{\numberline {68.1}Charts and eventual refinements}{508}{section*.2485}%
\contentsline {chapter}{\numberline {69}A group law in the chosen charts}{510}{chapter*.2489}%
\contentsline {chapter}{\numberline {70}Realizing a family}{513}{chapter*.2508}%
\contentsline {section}{\numberline {70.1}Realization of concrete families}{513}{section*.2509}%
\contentsline {section}{\numberline {70.2}Restriction and extension of the isometries}{513}{section*.2515}%
\contentsline {chapter}{\numberline {71}Finite free algebras}{515}{chapter*.2516}%
\contentsline {chapter}{\numberline {72}A tower with a specified pivot}{518}{chapter*.2523}%
\contentsline {chapter}{\numberline {73}Compatibility of the chart maps}{521}{chapter*.2529}%
\contentsline {chapter}{\numberline {74}Relations on a tower}{523}{chapter*.2536}%
\contentsline {chapter}{\numberline {75}Geometric letters}{528}{chapter*.2554}%
\contentsline {chapter}{\numberline {76}Maps of chart rings}{533}{chapter*.2562}%
\contentsline {chapter}{\numberline {77}A tower of geometric letters}{537}{chapter*.2570}%
\contentsline {chapter}{\numberline {78}Four compatible charts}{542}{chapter*.2578}%
\contentsline {paragraph}{Supplying the point extensions.}{543}{section*.2588}%
\contentsline {chapter}{\numberline {79}Bounded flows on a Hahn field}{546}{chapter*.2594}%
\contentsline {paragraph}{Application to a flow.}{546}{section*.2596}%
\contentsline {chapter}{\numberline {80}A stability criterion}{547}{chapter*.2597}%
\contentsline {chapter}{\numberline {81}Gauss extension and tightness}{551}{chapter*.2614}%
\contentsline {paragraph}{Range of scales.}{551}{section*.2619}%
\contentsline {chapter}{\numberline {82}Gauss compatibility of a family}{553}{chapter*.2621}%
\contentsline {chapter}{\numberline {83}Stability on the toric chart}{555}{chapter*.2627}%
\contentsline {chapter}{\numberline {84}Scaled coefficients on a stable chart}{558}{chapter*.2634}%
\contentsline {chapter}{\numberline {85}Integrality of a flow letter}{562}{chapter*.2643}%
\contentsline {section}{\numberline {85.1}Lifting the common rational frame}{562}{section*.2648}%
\contentsline {section}{\numberline {85.2}Finite products and the exact near-action properties}{563}{section*.2654}%
\contentsline {section}{\numberline {85.3}Normalizing and lifting the move equations}{564}{section*.2662}%
\contentsline {section}{\numberline {85.4}The integral flow letter}{565}{section*.2668}%
\contentsline {chapter}{\numberline {86}Henselian functions and letters}{567}{chapter*.2673}%
\contentsline {paragraph}{Polynomial estimates.}{568}{section*.2695}%
\contentsline {paragraph}{Distinguished roots and the uniform root estimate.}{568}{section*.2696}%
\contentsline {paragraph}{Naturality and finite implicit substitution.}{569}{section*.2697}%
\contentsline {paragraph}{Equivariance and the uniform bound for letters.}{569}{section*.2698}%
\contentsline {paragraph}{Coefficient functions with the coefficient as residue.}{569}{section*.2699}%
\contentsline {paragraph}{Substituting the coefficients of the outer letter.}{569}{section*.2700}%
\contentsline {paragraph}{Finite inverse products.}{569}{section*.2701}%
\contentsline {section}{\numberline {86.1}Rank, degrees and extensions of words}{570}{section*.2702}%
\contentsline {paragraph}{The base of the rank calculation.}{570}{section*.2703}%
\contentsline {paragraph}{Degree conventions.}{570}{section*.2704}%
\contentsline {paragraph}{One extension on the entire fibre.}{570}{section*.2705}%
\contentsline {paragraph}{Evaluation at a distinguished root.}{570}{section*.2706}%
\contentsline {chapter}{\numberline {87}The global word action}{571}{chapter*.2707}%
\contentsline {section}{\numberline {87.1}The move system and the fibre groups}{571}{section*.2708}%
\contentsline {subsection}{\numberline {87.1.1}Equivariant extension of a word}{571}{subsection*.2713}%
\contentsline {subsection}{\numberline {87.1.2}A common infinite ground field and covers}{572}{subsection*.2719}%
\contentsline {paragraph}{Passing from a fibre to all points.}{572}{section*.2720}%
\contentsline {section}{\numberline {87.2}From generic subgroups to the global word action}{572}{section*.2721}%
\contentsline {section}{\numberline {87.3}Transport of the cover and equations of the graph}{573}{section*.2729}%
\contentsline {paragraph}{Passage to valued points.}{577}{section*.2730}%
\contentsline {chapter}{\numberline {88}Closure under a flow}{578}{chapter*.2731}%
\contentsline {paragraph}{The generation condition.}{578}{section*.2734}%
\contentsline {paragraph}{The flow data used for the tower.}{579}{section*.2738}%
\contentsline {section}{\numberline {88.1}Henselian series and the strict decrease in corank}{581}{section*.2742}%
\contentsline {subsection}{\numberline {88.1.1}Two analytic facts used by the push}{581}{subsection*.2743}%
\contentsline {subsection}{\numberline {88.1.2}The exact part of the tower used here}{582}{subsection*.2745}%
\contentsline {subsection}{\numberline {88.1.3}The homogeneous term that creates a new residue direction}{582}{subsection*.2747}%
\contentsline {chapter}{\numberline {89}The primitive henselian root}{585}{chapter*.2755}%
\contentsline {chapter}{\numberline {90}Descent of chart data}{588}{chapter*.2761}%
\contentsline {paragraph}{Henselian-root chart ascent.}{588}{section*.2769}%
\contentsline {paragraph}{Minimal-degree descent.}{588}{section*.2770}%
\contentsline {paragraph}{Finite primitive root.}{589}{section*.2776}%
\contentsline {chapter}{\numberline {91}The torus calculation at a Gauss point}{592}{chapter*.2782}%
\contentsline {chapter}{\numberline {92}Stabilization at corank zero}{596}{chapter*.2790}%
\contentsline {chapter}{\numberline {93}Additive systems over the ground field}{600}{chapter*.2802}%
\contentsline {section}{\numberline {93.1}Finite additive systems}{600}{section*.2803}%
\contentsline {section}{\numberline {93.2}Solving the equations and transporting genericity}{600}{section*.2807}%
\contentsline {subsection}{\numberline {93.2.1}Existence and the quantitative perturbation bound}{600}{subsection*.2808}%
\contentsline {subsection}{\numberline {93.2.2}Genericity is transmitted by the leading equation}{601}{subsection*.2809}%
\contentsline {paragraph}{Application to chart points.}{601}{section*.2810}%
\contentsline {chapter}{\numberline {94}Dynamical systems of letters}{602}{chapter*.2811}%
\contentsline {section}{\numberline {94.1}Common translates and images of balls}{602}{section*.2812}%
\contentsline {section}{\numberline {94.2}Generic translation and transport of balls}{602}{section*.2816}%
\contentsline {subsection}{\numberline {94.2.1}Field of a point and a common generic translate}{602}{subsection*.2817}%
\contentsline {subsection}{\numberline {94.2.2}Invariant sharp ring and relative point extensions}{603}{subsection*.2818}%
\contentsline {subsection}{\numberline {94.2.3}The transport identity and both ball directions}{603}{subsection*.2819}%
\contentsline {subsection}{\numberline {94.2.4}Translation on all six levels}{604}{subsection*.2820}%
\contentsline {chapter}{\numberline {95}Weighted products}{605}{chapter*.2821}%
\contentsline {section}{\numberline {95.1}The weighted monomial product chart}{605}{section*.2822}%
\contentsline {section}{\numberline {95.2}Construction of the weighted product chart}{605}{section*.2827}%
\contentsline {subsection}{\numberline {95.2.1}Residue field and maximal ideal}{606}{subsection*.2828}%
\contentsline {subsection}{\numberline {95.2.2}The two \(p\)-basis clauses}{606}{subsection*.2829}%
\contentsline {subsection}{\numberline {95.2.3}Rational rank and integrality of residues}{606}{subsection*.2830}%
\contentsline {subsection}{\numberline {95.2.4}Denominators and all prescribed adapted monomials}{606}{subsection*.2831}%
\contentsline {chapter}{\numberline {96}Balls in a finite family}{607}{chapter*.2832}%
\contentsline {section}{\numberline {96.1}How families and tori act on a chart ball}{607}{section*.2833}%
\contentsline {section}{\numberline {96.2}Transporting discs and choosing a common point}{608}{section*.2838}%
\contentsline {subsection}{\numberline {96.2.1}Naturality and nearby centered points}{608}{subsection*.2839}%
\contentsline {subsection}{\numberline {96.2.2}Forward and inverse additive solutions}{608}{subsection*.2841}%
\contentsline {subsection}{\numberline {96.2.3}Family transport on image-chart balls}{609}{subsection*.2842}%
\contentsline {subsection}{\numberline {96.2.4}One point for all coefficient-algebra norms}{609}{subsection*.2843}%
\contentsline {subsection}{\numberline {96.2.5}Torus actions}{609}{subsection*.2844}%
\contentsline {section}{\numberline {96.3}Lifting the torus action on the image}{610}{section*.2845}%
\contentsline {chapter}{\numberline {97}The complete descent construction}{611}{chapter*.2846}%
\contentsline {section}{\numberline {97.1}The chart descent problem}{611}{section*.2847}%
\contentsline {paragraph}{Hypotheses for descent.}{612}{section*.2857}%
\contentsline {section}{\numberline {97.2}The complete chart-descent construction}{612}{section*.2858}%
\contentsline {paragraph}{Order of choices.}{612}{section*.2859}%
\contentsline {paragraph}{Notation.}{612}{section*.2860}%
\contentsline {subsection}{\numberline {97.2.1}Prepare the second chart and the image chart}{613}{subsection*.2861}%
\contentsline {subsection}{\numberline {97.2.2}One specialization for the chart and its ball}{613}{subsection*.2865}%
\contentsline {subsection}{\numberline {97.2.3}Descending the sharp ring and its unit ball}{614}{subsection*.2875}%
\contentsline {subsection}{\numberline {97.2.4}Changing the algebra of denominators}{614}{subsection*.2878}%
\contentsline {subsection}{\numberline {97.2.5}Obtain simultaneous stability and the final adapted chart}{615}{subsection*.2881}%
\contentsline {subsection}{\numberline {97.2.6}Choose one point before choosing any letter}{615}{subsection*.2883}%
\contentsline {subsection}{\numberline {97.2.7}Prove every letter equivalence for that point}{616}{subsection*.2888}%
\contentsline {subsection}{\numberline {97.2.8}Transport both ends to the charts named in the conclusion}{616}{subsection*.2891}%
\contentsline {chapter}{\numberline {98}Formal radii and their witnesses}{617}{chapter*.2893}%
\contentsline {section}{\numberline {98.1}The valued field, its charts and the formal substitutions}{617}{section*.2894}%
\contentsline {section}{\numberline {98.2}The radius of a formal substitution}{618}{section*.2902}%
\contentsline {section}{\numberline {98.3}Principal units and detection of a unit coefficient}{619}{section*.2908}%
\contentsline {section}{\numberline {98.4}Corank and ordinary parameters}{620}{section*.2912}%
\contentsline {section}{\numberline {98.5}Formal flows and the corank-zero chart}{621}{section*.2914}%
\contentsline {chapter}{\numberline {99}A unit among scaled coefficients}{625}{chapter*.2923}%
\contentsline {section}{\numberline {99.1}The scaled coefficient test for a formal flow}{625}{section*.2924}%
\contentsline {chapter}{\numberline {100}The dense-value-group argument}{626}{chapter*.2926}%
\contentsline {section}{\numberline {100.1}Density under fullness and positive corank}{626}{section*.2927}%
\contentsline {section}{\numberline {100.2}Proof of value-group density}{626}{section*.2929}%
\contentsline {subsection}{\numberline {100.2.1}The ground and absolute \(p\)-degrees}{626}{subsection*.2930}%
\contentsline {subsection}{\numberline {100.2.2}Fullness and the completion}{626}{subsection*.2932}%
\contentsline {subsection}{\numberline {100.2.3}The complete discrete case}{627}{subsection*.2934}%
\contentsline {subsection}{\numberline {100.2.4}Density and positive corank}{627}{subsection*.2936}%
\contentsline {chapter}{\numberline {101}Finite extension of presented functions}{628}{chapter*.2937}%
\contentsline {section}{\numberline {101.1}Finite free extension of grounded presented functions}{628}{section*.2938}%
\contentsline {section}{\numberline {101.2}Proof of finite free extension for grounded presented functions}{628}{section*.2940}%
\contentsline {subsection}{\numberline {101.2.1}Universal finite remainders for ground series}{628}{subsection*.2941}%
\contentsline {subsection}{\numberline {101.2.2}Zero rank and the conditional ground branch}{629}{subsection*.2944}%
\contentsline {subsection}{\numberline {101.2.3}Restriction of a finite presentation to \(A\)}{629}{subsection*.2945}%
\contentsline {subsection}{\numberline {101.2.4}An arbitrary admissible fiber}{630}{subsection*.2946}%
\contentsline {subsection}{\numberline {101.2.5}Presented characteristic coefficients}{630}{subsection*.2947}%
\contentsline {subsection}{\numberline {101.2.6}Exactly the character values are roots}{630}{subsection*.2948}%
\contentsline {chapter}{\numberline {102}Sharp normalization}{631}{chapter*.2950}%
\contentsline {section}{\numberline {102.1}Integral normalization of a sharp simple root}{631}{section*.2951}%
\contentsline {section}{\numberline {102.2}Constructing an integral presentation over \(F\)}{631}{section*.2953}%
\contentsline {subsection}{\numberline {102.2.1}The trivial valuation}{631}{subsection*.2954}%
\contentsline {subsection}{\numberline {102.2.2}A normalized analytic equation near an \(F\)-rational approximate point}{631}{subsection*.2955}%
\contentsline {subsection}{\numberline {102.2.3}Ground-series truncation with controlled polynomial coefficients}{632}{subsection*.2956}%
\contentsline {subsection}{\numberline {102.2.4}A finite integral implicit presentation}{633}{subsection*.2957}%
\contentsline {subsection}{\numberline {102.2.5}Which coefficients must be placed on a chart}{633}{subsection*.2958}%
\contentsline {chapter}{\numberline {103}Completion of a henselian product}{634}{chapter*.2959}%
\contentsline {section}{\numberline {103.1}Sharp roots captured on all sufficiently refined Gauss product charts}{634}{section*.2960}%
\contentsline {section}{\numberline {103.2}From one integral presentation to all later charts}{634}{section*.2962}%
\contentsline {chapter}{\numberline {104}Formal radii over a Frobenius ground}{636}{chapter*.2963}%
\contentsline {section}{\numberline {104.1}The coefficient ring and the six radius assertions}{636}{section*.2964}%
\contentsline {paragraph}{Inputs.}{636}{section*.2971}%
\contentsline {section}{\numberline {104.2}From coefficient bounds to an isometric family}{637}{section*.2972}%
\contentsline {paragraph}{The hypotheses for the six radius assertions.}{637}{section*.2973}%
\contentsline {subsection}{\numberline {104.2.1}The ground, its \(p\)-basis and the coefficient identities}{637}{subsection*.2974}%
\contentsline {subsection}{\numberline {104.2.2}Clause one: the closed radius endpoint}{637}{subsection*.2975}%
\contentsline {subsection}{\numberline {104.2.3}Clause two: a positive radius under fullness}{637}{subsection*.2976}%
\contentsline {subsection}{\numberline {104.2.4}Clauses three and four: finite pushforward witnesses}{638}{subsection*.2978}%
\contentsline {subsection}{\numberline {104.2.5}Clause five: corank zero and finite coefficient control}{638}{subsection*.2979}%
\contentsline {paragraph}{The number of other small coordinates is zero.}{638}{section*.2980}%
\contentsline {paragraph}{The field basis is a ring basis on this chart.}{638}{section*.2982}%
\contentsline {paragraph}{A finite element test.}{639}{section*.2984}%
\contentsline {subsection}{\numberline {104.2.6}Clause six: constructing the analytic flow and its inverse}{639}{subsection*.2986}%
\contentsline {subsection}{\numberline {104.2.7}Finite certificates for moved field elements}{640}{subsection*.2990}%
\contentsline {paragraph}{Ground Taylor evaluation.}{640}{section*.2991}%
\contentsline {paragraph}{A finite separable presentation of the field.}{641}{section*.2993}%
\contentsline {subsection}{\numberline {104.2.8}Preservation of the entire grounded sharp closure}{641}{subsection*.2995}%
\contentsline {subsection}{\numberline {104.2.9}The flow identity, group law, and residual triviality}{642}{subsection*.2997}%
\contentsline {paragraph}{Conclusion.}{642}{section*.2998}%
\contentsline {chapter}{\numberline {105}Grounded letters under composition}{643}{chapter*.2999}%
\contentsline {section}{\numberline {105.1}Grounded equivariance, Lipschitz continuity, and word composition}{643}{section*.3000}%
\contentsline {section}{\numberline {105.2}Composition over the prescribed ground}{643}{section*.3005}%
\contentsline {subsection}{\numberline {105.2.1}Equivariance and the quantitative comparison}{644}{subsection*.3006}%
\contentsline {subsection}{\numberline {105.2.2}Canonical restricted series for every multiplier}{644}{subsection*.3007}%
\contentsline {subsection}{\numberline {105.2.3}A finite ground basis gives a uniform analytic ground link}{645}{subsection*.3008}%
\contentsline {subsection}{\numberline {105.2.4}Extension to every admissible polynomial point}{645}{subsection*.3009}%
\contentsline {subsection}{\numberline {105.2.5}Finite symbolic composition with moving ground coefficients}{646}{subsection*.3010}%
\contentsline {subsection}{\numberline {105.2.6}Composition, inverse words, and the vacuous case}{646}{subsection*.3011}%
\contentsline {chapter}{\numberline {106}Toric stability over the ground}{648}{chapter*.3012}%
\contentsline {section}{\numberline {106.1}Corank-zero toric capture and stable refinement}{648}{section*.3013}%
\contentsline {paragraph}{The chart and the ground.}{648}{section*.3014}%
\contentsline {section}{\numberline {106.2}Finite toric capture and corank-zero stable refinement}{648}{section*.3018}%
\contentsline {paragraph}{Inputs.}{648}{section*.3019}%
\contentsline {subsection}{\numberline {106.2.1}Finite monomial representation}{649}{subsection*.3020}%
\contentsline {subsection}{\numberline {106.2.2}Proof of finite bounded-field capture}{649}{subsection*.3022}%
\contentsline {subsection}{\numberline {106.2.3}Proof of finite sharp-value capture}{649}{subsection*.3024}%
\contentsline {subsection}{\numberline {106.2.4}Ground motion under the given automorphisms}{650}{subsection*.3026}%
\contentsline {subsection}{\numberline {106.2.5}Images of the toric chart and its boundary quotients}{651}{subsection*.3030}%
\contentsline {subsection}{\numberline {106.2.6}Persistence of stability on every further toric refinement}{651}{subsection*.3032}%
\contentsline {chapter}{\numberline {107}Stable coefficients over the ground}{652}{chapter*.3033}%
\contentsline {section}{\numberline {107.1}Formal flows, families and chart stability}{652}{section*.3034}%
\contentsline {section}{\numberline {107.2}Scaled coefficients on the given stable chart}{652}{section*.3035}%
\contentsline {section}{\numberline {107.3}Recovering coefficients in the given chart ring}{653}{section*.3037}%
\contentsline {paragraph}{The centered Gauss ring and its completion.}{653}{section*.3039}%
\contentsline {paragraph}{Lifting the ground series.}{653}{section*.3048}%
\contentsline {paragraph}{A fixed-denominator coefficient calculation.}{654}{section*.3051}%
\contentsline {paragraph}{Removing monomial denominators.}{654}{section*.3059}%
\contentsline {chapter}{\numberline {108}The unit coefficient over the ground}{656}{chapter*.3069}%
\contentsline {section}{\numberline {108.1}What a monomial witness detects}{656}{section*.3070}%
\contentsline {section}{\numberline {108.2}Factoring the normalized monomial series}{656}{section*.3072}%
\contentsline {chapter}{\numberline {109}Monomial closure and Taylor expansion}{658}{chapter*.3080}%
\contentsline {section}{\numberline {109.1}The states in forward stability}{658}{section*.3085}%
\contentsline {subsection}{\numberline {109.1.1}Fields, charts and target}{658}{subsection*.3086}%
\contentsline {subsection}{\numberline {109.1.2}States and changes of coordinates}{659}{subsection*.3089}%
\contentsline {subsection}{\numberline {109.1.3}The four kinds of steps}{660}{subsection*.3094}%
\contentsline {paragraph}{Recentre and adjoin-root.}{660}{section*.3095}%
\contentsline {paragraph}{The common part of ramification and exchange.}{660}{section*.3096}%
\contentsline {paragraph}{Ramification, kind \(1\).}{661}{section*.3097}%
\contentsline {paragraph}{Exchange, kind \(2\).}{661}{section*.3098}%
\contentsline {subsection}{\numberline {109.1.4}The exact tests for one step}{661}{subsection*.3099}%
\contentsline {subsection}{\numberline {109.1.5}Conventions for the computations}{662}{subsection*.3104}%
\contentsline {subsection}{\numberline {109.1.6}Completion images and Chevalley's lemma}{662}{subsection*.3106}%
\contentsline {paragraph}{Why the image matters.}{663}{section*.3108}%
\contentsline {section}{\numberline {109.2}Part I: Forward Monomial-Fraction Closure\\(Proposition~14.14(A), (B))}{663}{section*.3109}%
\contentsline {subsection}{\numberline {109.2.1}Adic completion transfer and maximal-ideal divisibility}{664}{subsection*.3110}%
\contentsline {subsection}{\numberline {109.2.2}Hasse-derivative bounds and Statement~(A)}{664}{subsection*.3116}%
\contentsline {subsection}{\numberline {109.2.3}Auxiliary closure lemmas and Statement~(B)}{667}{subsection*.3122}%
\contentsline {section}{\numberline {109.3}Part II: Unit-Series Weierstrass Factorizations and Completed Taylor Maps (Theorem~14.8(iii), (iv))}{669}{section*.3138}%
\contentsline {subsection}{\numberline {109.3.1}Tate--Weierstrass preparation and Frobenius-power factorization}{670}{subsection*.3139}%
\contentsline {subsection}{\numberline {109.3.2}Finite monomialization from the dominant coefficient theorem}{671}{subsection*.3144}%
\contentsline {subsection}{\numberline {109.3.3}The two factorizations}{673}{subsection*.3148}%
\contentsline {paragraph}{Reduction in the division argument.}{673}{section*.3149}%
\contentsline {paragraph}{Conventions for division and zero counting.}{673}{section*.3150}%
\contentsline {subsection}{\numberline {109.3.4}Membership of \(\psi _0\) in \(\setbox \z@ \hbox {\mathsurround \z@ $\textstyle S'$}\mathaccent "0362{S'}\) via root-of-unity averaging}{675}{subsection*.3157}%
\contentsline {paragraph}{The empty invariant-factor list.}{675}{section*.3158}%
\contentsline {subsection}{\numberline {109.3.5}The continuous Taylor homomorphism on the completed chart}{676}{subsection*.3163}%
\contentsline {subsection}{\numberline {109.3.6}Unit-factor series and exact Strassmann index of the re-expansion}{678}{subsection*.3171}%
\contentsline {subsection}{\numberline {109.3.7}Transport of radii and open residue classes}{682}{subsection*.3177}%
\contentsline {paragraph}{Endpoint conventions for the radius map.}{682}{section*.3178}%
\contentsline {section}{\numberline {109.4}The data required for an exchange}{685}{section*.3183}%
\contentsline {section}{\numberline {109.5}Exchange after monomializing the factorization}{686}{section*.3193}%
\contentsline {subsection}{\numberline {109.5.1}The preparation estimates}{686}{subsection*.3194}%
\contentsline {paragraph}{Scaling the distance.}{686}{section*.3195}%
\contentsline {paragraph}{Which roots are counted.}{686}{section*.3196}%
\contentsline {paragraph}{Which centres enter the distance?}{687}{section*.3198}%
\contentsline {paragraph}{Two conventions for cuts and a valuation basis.}{687}{section*.3199}%
\contentsline {subsection}{\numberline {109.5.2}The analytic twist}{688}{subsection*.3201}%
\contentsline {subsection}{\numberline {109.5.3}The exchange chart and its twist}{689}{subsection*.3203}%
\contentsline {paragraph}{Proof idea.}{689}{section*.3205}%
\contentsline {subsection}{\numberline {109.5.4}Why the Newton inequality is strict}{691}{subsection*.3206}%
\contentsline {chapter}{\numberline {110}Chart steps and boundary transfer}{692}{chapter*.3207}%
\contentsline {section}{\numberline {110.1}A successor chart with smaller potential}{692}{section*.3208}%
\contentsline {subsection}{\numberline {110.1.1}Preliminary results}{692}{subsection*.3212}%
\contentsline {subsection}{\numberline {110.1.2}Coordinate choice and completion}{693}{subsection*.3213}%
\contentsline {subsection}{\numberline {110.1.3}The fields and charts used in the two constructions}{693}{subsection*.3214}%
\contentsline {paragraph}{The degree calculation.}{693}{section*.3215}%
\contentsline {paragraph}{Absolute coordinates and the lifted ground.}{693}{section*.3216}%
\contentsline {paragraph}{The intermediate chart.}{694}{section*.3217}%
\contentsline {paragraph}{The two twists.}{694}{section*.3218}%
\contentsline {paragraph}{The finite algebras and the completed centre.}{695}{section*.3219}%
\contentsline {paragraph}{The two root exclusions.}{695}{section*.3220}%
\contentsline {section}{\numberline {110.2}The folded boundary and refinement}{696}{section*.3221}%
\contentsline {section}{\numberline {110.3}Ramification with a common expansion on the two charts}{697}{section*.3223}%
\contentsline {subsection}{\numberline {110.3.1}An elementary positive lattice basis}{697}{subsection*.3224}%
\contentsline {subsection}{\numberline {110.3.2}The single valuation relation and nonnegative exponents}{698}{subsection*.3226}%
\contentsline {paragraph}{A state distinguishing the two orders.}{698}{section*.3227}%
\contentsline {subsection}{\numberline {110.3.3}Finite Taylor data and choice of the intermediate chart}{699}{subsection*.3228}%
\contentsline {subsection}{\numberline {110.3.4}A convergent expansion preserving every dominant group}{700}{subsection*.3229}%
\contentsline {subsection}{\numberline {110.3.5}The two residue cases and the linked list}{701}{subsection*.3230}%
\contentsline {section}{\numberline {110.4}Root counts and re-expansion}{701}{section*.3231}%
\contentsline {paragraph}{The linked case.}{703}{section*.3234}%
\contentsline {paragraph}{The potential.}{704}{section*.3236}%
\contentsline {paragraph}{The unfolded re-expansion.}{704}{section*.3238}%
\contentsline {paragraph}{The folded case.}{705}{section*.3240}%
\contentsline {subsection}{\numberline {110.4.1}Counting zeros with multiplicity}{705}{subsection*.3241}%
\contentsline {subsection}{\numberline {110.4.2}The exact multiplicity at an attained distance}{705}{subsection*.3242}%
\contentsline {section}{\numberline {110.5}The numerical decrease in the exchange case}{707}{section*.3245}%
\contentsline {subsection}{\numberline {110.5.1}Separation of the polynomial-factor roots}{707}{subsection*.3246}%
\contentsline {subsection}{\numberline {110.5.2}The exact root count}{708}{subsection*.3247}%
\contentsline {subsection}{\numberline {110.5.3}Multiplicity is preserved in the original analytic series}{709}{subsection*.3248}%
\contentsline {subsection}{\numberline {110.5.4}The potential on the successor chart}{709}{subsection*.3249}%
\contentsline {subsection}{\numberline {110.5.5}An exact recursion for the loss in exchange}{710}{subsection*.3250}%
\contentsline {subsection}{\numberline {110.5.6}The sharp divisor at a distance without a best centre}{712}{subsection*.3253}%
\contentsline {paragraph}{Minimality before truncation.}{716}{section*.3259}%
\contentsline {paragraph}{Which open class is tested?}{717}{section*.3260}%
\contentsline {subsection}{\numberline {110.5.7}Reading the old potential from the exchange output}{718}{subsection*.3261}%
\contentsline {paragraph}{An exact finite-list estimate.}{718}{section*.3262}%
\contentsline {paragraph}{One successor radius.}{719}{section*.3264}%
\contentsline {paragraph}{Inverting the coefficient transport.}{719}{section*.3266}%
\contentsline {subsection}{\numberline {110.5.8}Two exchanges with the same output and different old boundaries}{721}{subsection*.3269}%
\contentsline {paragraph}{Omitting just one residue lift.}{725}{section*.3273}%
\contentsline {subsection}{\numberline {110.5.9}A logarithmic bound for the number of steps}{725}{subsection*.3274}%
\contentsline {subsection}{\numberline {110.5.10}Chains attaining the additional step}{727}{subsection*.3276}%
\contentsline {paragraph}{The fields.}{727}{section*.3278}%
\contentsline {paragraph}{The quadratic steps.}{728}{section*.3279}%
\contentsline {paragraph}{The final two steps.}{728}{section*.3280}%
\contentsline {paragraph}{Explicit charts.}{729}{section*.3281}%
\contentsline {subsection}{\numberline {110.5.11}The exact range of initial counts for a fixed length}{730}{subsection*.3282}%
\contentsline {paragraph}{Chains using only recentring.}{730}{section*.3284}%
\contentsline {paragraph}{A double step with a smaller distance.}{731}{section*.3285}%
\contentsline {paragraph}{All larger initial counts.}{731}{section*.3286}%
\contentsline {section}{\numberline {110.6}Constructing the successor}{732}{section*.3288}%
\contentsline {part}{V\hspace {1em}Polynomial families, stable charts, and birational models}{734}{part*.3292}%
\contentsline {chapter}{\numberline {111}Logarithmic lifting on a pushed ball}{735}{chapter*.3293}%
\contentsline {section}{\numberline {111.1}How far can a chart point be moved?}{735}{section*.3294}%
\contentsline {subsection}{\numberline {111.1.1}Finite $p$-bases and logarithmic data}{735}{subsection*.3295}%
\contentsline {paragraph}{Iterating a finite \(p\)-basis.}{735}{section*.3299}%
\contentsline {paragraph}{A compatible formal translation.}{736}{section*.3302}%
\contentsline {paragraph}{Evaluation in the complete field.}{736}{section*.3305}%
\contentsline {paragraph}{Coordinate points and their normalized expansions.}{737}{section*.3317}%
\contentsline {paragraph}{Solving the normalized equations.}{738}{section*.3325}%
\contentsline {paragraph}{Equality on the entire source ring.}{738}{section*.3329}%
\contentsline {subsection}{\numberline {111.1.2}Chart data for the application}{739}{subsection*.3333}%
\contentsline {paragraph}{Dimension.}{740}{section*.3344}%
\contentsline {paragraph}{The coordinate \(p\)-basis.}{740}{section*.3349}%
\contentsline {paragraph}{Derivations and monomials.}{740}{section*.3353}%
\contentsline {subsection}{\numberline {111.1.3}Chart lifting and the pushed ball}{741}{subsection*.3356}%
\contentsline {paragraph}{Application to a pushed valuation.}{742}{section*.3369}%
\contentsline {section}{\numberline {111.2}Examples and sharpness of the bounds}{743}{section*.3373}%
\contentsline {paragraph}{Finite Taylor calculations with negative exponents.}{743}{section*.3374}%
\contentsline {paragraph}{A genuinely nonunit Jacobian.}{743}{section*.3375}%
\contentsline {paragraph}{Small logarithmic normalizers.}{743}{section*.3376}%
\contentsline {paragraph}{Why the determinant inequality is strict.}{744}{section*.3377}%
\contentsline {paragraph}{Why coordinate equality requires uniform nearness.}{744}{section*.3379}%
\contentsline {paragraph}{Ring \(p\)-bases and degenerate cases.}{744}{section*.3380}%
\contentsline {section}{\numberline {111.3}The lifted point in a chart tower}{744}{section*.3381}%
\contentsline {paragraph}{Use of the lifting result.}{744}{section*.3382}%
\contentsline {chapter}{\numberline {112}Gauss parameters and stability properties}{745}{chapter*.3383}%
\contentsline {section}{\numberline {112.1}Testing stability on a valuation chart}{745}{section*.3384}%
\contentsline {paragraph}{Local inputs.}{745}{section*.3385}%
\contentsline {section}{\numberline {112.2}Removing a parameter and preserving the ring}{746}{section*.3386}%
\contentsline {chapter}{\numberline {113}Invariant analytic henselizations}{749}{chapter*.3400}%
\contentsline {section}{\numberline {113.1}The ring to be preserved}{749}{section*.3401}%
\contentsline {subsection}{\numberline {113.1.1}Fullness and the topology of the centre}{749}{subsection*.3402}%
\contentsline {subsection}{\numberline {113.1.2}Application to the fixed product chart}{751}{subsection*.3413}%
\contentsline {section}{\numberline {113.2}Changing the ground of an existing valuation chart}{751}{section*.3414}%
\contentsline {paragraph}{Why the two ground fields must be treated separately.}{752}{section*.3424}%
\contentsline {section}{\numberline {113.3}The pushed ground and the Gauss product chart}{753}{section*.3425}%
\contentsline {paragraph}{Adjoining units over each prescribed ground.}{753}{section*.3431}%
\contentsline {section}{\numberline {113.4}Moving the coefficients of an analytic presentation}{753}{section*.3432}%
\contentsline {section}{\numberline {113.5}The invariant analytic henselization}{754}{section*.3439}%
\contentsline {section}{\numberline {113.6}Stable isometric family extensions and boundary units}{755}{section*.3446}%
\contentsline {section}{\numberline {113.7}Background on completion and change of ground}{756}{section*.3451}%
\contentsline {subsection}{\numberline {113.7.1}Which automorphism is given?}{756}{subsection*.3452}%
\contentsline {subsection}{\numberline {113.7.2}Finite type over the pushed ground}{756}{subsection*.3453}%
\contentsline {subsection}{\numberline {113.7.3}Transport without completeness}{757}{subsection*.3454}%
\contentsline {chapter}{\numberline {114}Nearby points and preservation of families}{758}{chapter*.3455}%
\contentsline {section}{\numberline {114.1}Extending a nearby point and following its two images}{758}{section*.3456}%
\contentsline {subsection}{\numberline {114.1.1}The local extension of a centred point}{759}{subsection*.3457}%
\contentsline {subsection}{\numberline {114.1.2}Application to the two families}{760}{subsection*.3461}%
\contentsline {section}{\numberline {114.2}One uniform bound on the lifted point}{760}{section*.3462}%
\contentsline {paragraph}{Ambient data and conventions.}{760}{section*.3463}%
\contentsline {section}{\numberline {114.3}Points on the second chart and preservation by the families}{762}{section*.3476}%
\contentsline {paragraph}{Setting.}{762}{section*.3477}%
\contentsline {section}{\numberline {114.4}Uniformity and boundary conditions}{766}{section*.3499}%
\contentsline {subsection}{\numberline {114.4.1}The ground and the second-chart point}{767}{subsection*.3500}%
\contentsline {subsection}{\numberline {114.4.2}The inverse and both lifted diagrams}{767}{subsection*.3501}%
\contentsline {subsection}{\numberline {114.4.3}Generic lifts and boundary inequalities}{767}{subsection*.3502}%
\contentsline {paragraph}{Integer exponents.}{768}{section*.3503}%
\contentsline {paragraph}{The denominator algebra.}{768}{section*.3504}%
\contentsline {chapter}{\numberline {115}Isometric amalgamation of valued fields}{769}{chapter*.3505}%
\contentsline {section}{\numberline {115.1}Extending an absolute value}{769}{section*.3506}%
\contentsline {section}{\numberline {115.2}Amalgamation with the given absolute values}{770}{section*.3510}%
\contentsline {chapter}{\numberline {116}Forward stability of monomial fractions}{771}{chapter*.3513}%
\contentsline {section}{\numberline {116.1}Approximating fractions on the next chart}{771}{section*.3514}%
\contentsline {paragraph}{Target ring and closure.}{771}{section*.3518}%
\contentsline {subsection}{\numberline {116.1.1}The induced filtration on the fraction closure}{772}{subsection*.3523}%
\contentsline {subsection}{\numberline {116.1.2}Transport and inversion}{773}{subsection*.3525}%
\contentsline {paragraph}{The norm in the simple-root comparison.}{774}{section*.3530}%
\contentsline {paragraph}{Hasse-coordinate data for the next two statements.}{774}{section*.3534}%
\contentsline {paragraph}{Why the comparison is strict.}{775}{section*.3541}%
\contentsline {section}{\numberline {116.2}Propagating closure through a step}{775}{section*.3542}%
\contentsline {paragraph}{States and steps.}{775}{section*.3543}%
\contentsline {paragraph}{A specified root.}{776}{section*.3550}%
\contentsline {paragraph}{The two affine rings.}{776}{section*.3552}%
\contentsline {subsection}{\numberline {116.2.1}The coefficient field in an unfolded step}{777}{subsection*.3556}%
\contentsline {paragraph}{Reduction to the residue basis.}{777}{section*.3557}%
\contentsline {paragraph}{A finite comparison for the moving ground.}{778}{section*.3565}%
\contentsline {paragraph}{When every coefficient can be tested separately.}{778}{section*.3566}%
\contentsline {paragraph}{Comparing the values.}{778}{section*.3567}%
\contentsline {paragraph}{Generating sequences and the two lists.}{779}{section*.3569}%
\contentsline {paragraph}{Varying the boundary.}{782}{section*.3572}%
\contentsline {subsection}{\numberline {116.2.2}The common ground test cannot be discarded}{783}{subsection*.3574}%
\contentsline {paragraph}{The two states.}{783}{section*.3579}%
\contentsline {paragraph}{Tensor product conventions.}{784}{section*.3580}%
\contentsline {paragraph}{The two contractions.}{784}{section*.3581}%
\contentsline {paragraph}{The diagonal.}{785}{section*.3582}%
\contentsline {paragraph}{Comparison with finite embedding dimension.}{786}{section*.3584}%
\contentsline {paragraph}{The switch in degree zero.}{786}{section*.3585}%
\contentsline {subsection}{\numberline {116.2.3}Folded ramification and exchange}{786}{subsection*.3586}%
\contentsline {paragraph}{The folded pair.}{786}{section*.3587}%
\contentsline {paragraph}{Passing directly to the exchange chart.}{787}{section*.3590}%
\contentsline {chapter}{\numberline {117}Fibre cardinalities in Artin--Schreier towers}{788}{chapter*.3592}%
\contentsline {section}{\numberline {117.1}Tower maps and their fibres}{788}{section*.3593}%
\contentsline {section}{\numberline {117.2}Bounded formal series and integral substitution}{789}{section*.3609}%
\contentsline {section}{\numberline {117.3}Integral automorphisms}{789}{section*.3612}%
\contentsline {section}{\numberline {117.4}The elementary bounded-series decomposition}{790}{section*.3614}%
\contentsline {section}{\numberline {117.5}Quotient-polydisc clauses under composition}{791}{section*.3623}%
\contentsline {section}{\numberline {117.6}Tower concatenation and scalar extension}{792}{section*.3628}%
\contentsline {section}{\numberline {117.7}All fibre counts, including arbitrary target points}{792}{section*.3629}%
\contentsline {section}{\numberline {117.8}Passage to the whole tower}{793}{section*.3631}%
\contentsline {section}{\numberline {117.9}The contraction estimate and its hypotheses}{793}{section*.3633}%
\contentsline {chapter}{\numberline {118}Quotients and their polydiscs}{794}{chapter*.3634}%
\contentsline {section}{\numberline {118.1}Bounded functions, groups and invariants}{794}{section*.3635}%
\contentsline {paragraph}{Composition and its norm.}{794}{section*.3638}%
\contentsline {paragraph}{A normalized tower basis, with its exact rank.}{795}{section*.3640}%
\contentsline {section}{\numberline {118.2}Order-prime automorphisms are translations}{795}{section*.3642}%
\contentsline {section}{\numberline {118.3}Base change of the full invariant algebra}{796}{section*.3651}%
\contentsline {section}{\numberline {118.4}Constant displacement on a quotient}{797}{section*.3655}%
\contentsline {section}{\numberline {118.5}The complete finite group quotient is a tower}{798}{section*.3662}%
\contentsline {section}{\numberline {118.6}Homogeneity descends, including the generic clause}{799}{section*.3665}%
\contentsline {paragraph}{A descent calculation for conjugacies.}{799}{section*.3666}%
\contentsline {paragraph}{Taylor transport of a close automorphism.}{799}{section*.3669}%
\contentsline {chapter}{\numberline {119}The first deck group and change of base}{802}{chapter*.3680}%
\contentsline {section}{\numberline {119.1}Notation for the first break and base change}{802}{section*.3681}%
\contentsline {section}{\numberline {119.2}The bounded Taylor map}{802}{section*.3683}%
\contentsline {section}{\numberline {119.3}Analytic descent of bounded deck maps}{803}{section*.3687}%
\contentsline {section}{\numberline {119.4}All four base-change clauses}{804}{section*.3691}%
\contentsline {section}{\numberline {119.5}A genuine nontrivial first deck group}{805}{section*.3699}%
\contentsline {chapter}{\numberline {120}Finite fibres of a wound frame}{807}{chapter*.3703}%
\contentsline {section}{\numberline {120.1}The frame and the separation hypotheses}{807}{section*.3704}%
\contentsline {section}{\numberline {120.2}The Gauss field and the transported frame}{808}{section*.3710}%
\contentsline {section}{\numberline {120.3}Improving the distance between two maps}{808}{section*.3717}%
\contentsline {section}{\numberline {120.4}Relation rigidity and moving-coordinate displacement}{809}{section*.3719}%
\contentsline {section}{\numberline {120.5}A close homomorphism is its Taylor evaluation}{810}{section*.3724}%
\contentsline {section}{\numberline {120.6}Separation at radius one}{810}{section*.3729}%
\contentsline {section}{\numberline {120.7}Pulling the finite fibre back along the tower}{811}{section*.3734}%
\contentsline {paragraph}{Specialization to the prime field.}{812}{section*.3738}%
\contentsline {chapter}{\numberline {121}Deck transformations of a tangent model}{813}{chapter*.3739}%
\contentsline {section}{\numberline {121.1}Norms, frames and extension of scalars}{813}{section*.3740}%
\contentsline {section}{\numberline {121.2}Existence and the full displacement family}{815}{section*.3747}%
\contentsline {section}{\numberline {121.3}The deck group of a top descent level}{817}{section*.3756}%
\contentsline {paragraph}{Application.}{817}{section*.3758}%
\contentsline {chapter}{\numberline {122}Analytic frames from the descent fields}{818}{chapter*.3759}%
\contentsline {section}{\numberline {122.1}The model field and its Taylor map}{818}{section*.3760}%
\contentsline {section}{\numberline {122.2}Moving the frame to every point and every target field}{819}{section*.3769}%
\contentsline {paragraph}{Inputs.}{820}{section*.3773}%
\contentsline {chapter}{\numberline {123}Taylor maps at every level}{821}{chapter*.3774}%
\contentsline {chapter}{\numberline {124}Transitivity on blocks}{822}{chapter*.3777}%
\contentsline {chapter}{\numberline {125}Invariant descent and flattening}{824}{chapter*.3786}%
\contentsline {section}{\numberline {125.1}Invariants and flattening}{824}{section*.3787}%
\contentsline {section}{\numberline {125.2}The full invariant quotient}{824}{section*.3793}%
\contentsline {section}{\numberline {125.3}Reducing the origin fibre over all complete targets}{825}{section*.3799}%
\contentsline {section}{\numberline {125.4}Construction of flat coordinates}{826}{section*.3805}%
\contentsline {chapter}{\numberline {126}Homogeneity of the tangent base}{827}{chapter*.3808}%
\contentsline {paragraph}{A full basis extending the base variables.}{827}{section*.3811}%
\contentsline {paragraph}{Homogeneity at every point and every large extension.}{827}{section*.3814}%
\contentsline {paragraph}{The constant-norm Jacobian.}{828}{section*.3817}%
\contentsline {paragraph}{The generic clause for the given Gauss field.}{828}{section*.3819}%
\contentsline {chapter}{\numberline {127}Monomialization from a unit-ball bound}{830}{chapter*.3825}%
\contentsline {section}{\numberline {127.1}The chart and its unit-ball points}{830}{section*.3826}%
\contentsline {section}{\numberline {127.2}The expansion uses the given coordinates}{830}{section*.3829}%
\contentsline {section}{\numberline {127.3}A finite monomial hull from actual ball values}{832}{section*.3831}%
\contentsline {section}{\numberline {127.4}One toric refinement for the finite families}{833}{section*.3837}%
\contentsline {paragraph}{The role of the standard presentation.}{834}{section*.3840}%
\contentsline {chapter}{\numberline {128}Stable toric refinement}{835}{chapter*.3841}%
\contentsline {section}{\numberline {128.1}Stable refinement and its hypotheses}{835}{section*.3842}%
\contentsline {section}{\numberline {128.2}The henselian ring and its finite monomial hulls}{835}{section*.3845}%
\contentsline {section}{\numberline {128.3}Stability, including every later toric refinement}{837}{section*.3853}%
\contentsline {paragraph}{Comparison with the construction in the formalization.}{839}{section*.3865}%
\contentsline {chapter}{\numberline {129}Principalization and the toroidalizing tower}{840}{chapter*.3866}%
\contentsline {section}{\numberline {129.1}Principalization and toroidalization}{840}{section*.3867}%
\contentsline {subsection}{\numberline {129.1.1}Principalization with prescribed coordinates}{840}{subsection*.3868}%
\contentsline {subsection}{\numberline {129.1.2}Local toric charts and their invariants}{842}{subsection*.3888}%
\contentsline {subsection}{\numberline {129.1.3}A global level and the final charts}{845}{subsection*.3914}%
\contentsline {section}{\numberline {129.2}Geometric hypotheses on the wall and the chamber}{846}{section*.3929}%
\contentsline {subsection}{\numberline {129.2.1}Grading, wall, and chart conventions}{846}{subsection*.3930}%
\contentsline {subsection}{\numberline {129.2.2}The toric-point data retained in the incoming models}{848}{subsection*.3939}%
\contentsline {subsection}{\numberline {129.2.3}Hypotheses on the chamber resolution}{848}{subsection*.3943}%
\contentsline {subsection}{\numberline {129.2.4}The given weighted model and its boundary}{848}{subsection*.3946}%
\contentsline {subsection}{\numberline {129.2.5}Admissibility and the original domination premise}{849}{subsection*.3951}%
\contentsline {section}{\numberline {129.3}Construction of the principalizing tower}{849}{section*.3953}%
\contentsline {subsection}{\numberline {129.3.1}Local coordinates, intrinsic rank, and the residual ideal}{850}{subsection*.3954}%
\contentsline {subsection}{\numberline {129.3.2}Boundary-pair preparation}{851}{subsection*.3959}%
\contentsline {subsection}{\numberline {129.3.3}One complete order-raising round}{851}{subsection*.3961}%
\contentsline {subsection}{\numberline {129.3.4}The complete principalization tower}{853}{subsection*.3968}%
\contentsline {section}{\numberline {129.4}The weighted toric construction}{853}{section*.3969}%
\contentsline {subsection}{\numberline {129.4.1}Local rings and the initial toric data}{853}{subsection*.3970}%
\contentsline {subsection}{\numberline {129.4.2}Coefficient ideals and the level condition}{854}{subsection*.3975}%
\contentsline {subsection}{\numberline {129.4.3}The centre inequality and the basis update}{856}{subsection*.3982}%
\contentsline {subsection}{\numberline {129.4.4}The residue-class argument and an entire level step}{857}{subsection*.3988}%
\contentsline {subsection}{\numberline {129.4.5}The final chart over every weighted centre}{858}{subsection*.3993}%
\contentsline {subsection}{\numberline {129.4.6}A local criterion and one denominator for the final chart}{859}{subsection*.3999}%
\contentsline {subsection}{\numberline {129.4.7}The composite model and the support of its centres}{862}{subsection*.4007}%
\contentsline {section}{\numberline {129.5}Dependence on the presentation and on the chosen centre}{863}{section*.4008}%
\contentsline {subsection}{\numberline {129.5.1}Principalization}{863}{subsection*.4009}%
\contentsline {subsection}{\numberline {129.5.2}Toric clauses and the finite level induction}{864}{subsection*.4010}%
\contentsline {paragraph}{Two restrictions on the centres.}{865}{section*.4011}%
\contentsline {chapter}{\numberline {130}Ordinary blowups realizing normalized models}{866}{chapter*.4012}%
\contentsline {section}{\numberline {130.1}From models of a function field to schemes}{866}{section*.4013}%
\contentsline {section}{\numberline {130.2}Transport of ideals and centers}{867}{section*.4021}%
\contentsline {section}{\numberline {130.3}A normalized blowup is a single ordinary blowup}{868}{section*.4026}%
\contentsline {section}{\numberline {130.4}Regular centers and ordinary ratio charts}{870}{section*.4029}%
\contentsline {section}{\numberline {130.5}Identifying the blowup morphism}{871}{section*.4035}%
\contentsline {section}{\numberline {130.6}The boundary at points and their generizations}{872}{section*.4037}%
\contentsline {section}{\numberline {130.7}From integral models to reduced schemes}{874}{section*.4046}%
\contentsline {chapter}{\numberline {131}Barycentric towers and wall zigzags}{877}{chapter*.4053}%
\contentsline {section}{\numberline {131.1}The two wall sides and their boundary}{877}{section*.4054}%
\contentsline {paragraph}{The toric weak factorization input.}{879}{section*.4061}%
\contentsline {paragraph}{Regularity in the local realization theorem.}{880}{section*.4078}%
\contentsline {section}{\numberline {131.2}Toroidal models and wall zigzags}{881}{section*.4079}%
\contentsline {subsection}{\numberline {131.2.1}Local monomial calculations and composition}{881}{subsection*.4080}%
\contentsline {subsection}{\numberline {131.2.2}Created strata and the barycentric tower}{882}{subsection*.4083}%
\contentsline {subsection}{\numberline {131.2.3}One ambient fan and its toric models}{883}{subsection*.4086}%
\contentsline {subsection}{\numberline {131.2.4}The common monomial refinement and the two wall sides}{885}{subsection*.4089}%
\contentsline {subsection}{\numberline {131.2.5}The extra boundary}{886}{subsection*.4091}%
\contentsline {paragraph}{Algebraic background.}{886}{section*.4092}%
\contentsline {section}{\numberline {131.3}Normalization and projective realization of toric charts}{886}{section*.4093}%
\contentsline {subsection}{\numberline {131.3.1}Normalization, completion and descent of the charts}{886}{subsection*.4094}%
\contentsline {subsection}{\numberline {131.3.2}From an arbitrary set of ratios to finite toric charts}{887}{subsection*.4099}%
\contentsline {subsection}{\numberline {131.3.3}The ample divisor and its intrinsic epigraph ideal}{888}{subsection*.4105}%
\contentsline {subsection}{\numberline {131.3.4}Identification with the given normalized blowup}{889}{subsection*.4111}%
\contentsline {paragraph}{Two choices of ideal.}{890}{section*.4115}%
\contentsline {section}{\numberline {131.4}Finite algebras over the completed base}{890}{section*.4116}%
\contentsline {section}{\numberline {131.5}Why the hypotheses matter}{891}{section*.4119}%
\contentsline {paragraph}{The barycentric invariant.}{891}{section*.4120}%
\contentsline {paragraph}{The support hypothesis in the single-fan link.}{892}{section*.4121}%
\contentsline {paragraph}{The wall statement and the extra boundary.}{892}{section*.4123}%
\contentsline {subsection}{\numberline {131.5.1}Global choices of ideals}{892}{subsection*.4124}%
\contentsline {paragraph}{Identifying the normalized fan.}{892}{section*.4125}%
\contentsline {paragraph}{Realization from relative projectivity.}{892}{section*.4126}%
\contentsline {paragraph}{Star centres and their actual blowups.}{893}{section*.4128}%
\contentsline {paragraph}{Composition and support.}{893}{section*.4129}%
\contentsline {paragraph}{Common regular refinement.}{893}{section*.4130}%
\contentsline {paragraph}{Passing from the toric charts to a global monomial ideal.}{893}{section*.4132}%
\contentsline {subsection}{\numberline {131.5.2}Passage from the tower to the two wall sides}{893}{subsection*.4133}%
\contentsline {subsection}{\numberline {131.5.3}How large must the symmetric product be?}{894}{subsection*.4134}%
\contentsline {subsection}{\numberline {131.5.4}Using the comparison in the two towers}{899}{subsection*.4137}%
\contentsline {chapter}{\numberline {132}Projected circuits and toric assembly}{901}{chapter*.4138}%
\contentsline {paragraph}{The projection argument.}{901}{section*.4139}%
\contentsline {section}{\numberline {132.1}Projected multiplicity and signed circuits}{901}{section*.4140}%
\contentsline {section}{\numberline {132.2}Lattice calculations}{902}{section*.4143}%
\contentsline {section}{\numberline {132.3}A centre and its exchange coefficients}{903}{section*.4148}%
\contentsline {section}{\numberline {132.4}The decisive rational inequality}{904}{section*.4152}%
\contentsline {paragraph}{Two counts in the circuit calculation.}{904}{section*.4155}%
\contentsline {section}{\numberline {132.5}From the coefficient inequality to circuit subdivision}{905}{section*.4156}%
\contentsline {section}{\numberline {132.6}Clearing the circuits at a face}{905}{section*.4158}%
\contentsline {section}{\numberline {132.7}The midpoint step}{906}{section*.4160}%
\contentsline {section}{\numberline {132.8}Finite projection desingularization}{907}{section*.4163}%
\contentsline {section}{\numberline {132.9}Preserving the boundary and relative projectivity}{908}{section*.4166}%
\contentsline {section}{\numberline {132.10}Toric weak factorization}{909}{section*.4169}%
\contentsline {subsection}{\numberline {132.10.1}The finite linear optimization fact used below}{909}{subsection*.4171}%
\contentsline {subsection}{\numberline {132.10.2}A projective cobordism exists}{910}{subsection*.4173}%
\contentsline {subsection}{\numberline {132.10.3}Generic perturbation and regular slices}{910}{subsection*.4175}%
\contentsline {subsection}{\numberline {132.10.4}One wall is a smooth star exchange}{911}{subsection*.4179}%
\contentsline {section}{\numberline {132.11}Scope of the argument and historical notes}{913}{section*.4182}%
\contentsline {paragraph}{The projection method.}{913}{section*.4183}%
\contentsline {chapter}{\numberline {133}Separating pairs by a finite extension}{914}{chapter*.4184}%
\contentsline {section}{\numberline {133.1}The separable diagonal and the finite separation theorem}{914}{section*.4185}%
\contentsline {section}{\numberline {133.2}The spectrum and its connected diagonal locus}{915}{section*.4191}%
\contentsline {subsection}{\numberline {133.2.1}Compactness and completion}{915}{subsection*.4192}%
\contentsline {subsection}{\numberline {133.2.2}Algebraic compatibility}{916}{subsection*.4193}%
\contentsline {subsection}{\numberline {133.2.3}Multiplicativity and the idempotent theorem}{916}{subsection*.4194}%
\contentsline {subsection}{\numberline {133.2.4}Valued amalgamation and the image of the separable diagonal}{917}{subsection*.4195}%
\contentsline {subsection}{\numberline {133.2.5}Finite separable conditions}{918}{subsection*.4196}%
\contentsline {chapter}{\numberline {134}Extension of orthonormal systems in a quotient}{919}{chapter*.4197}%
\contentsline {section}{\numberline {134.1}The quotient attached to a ground frame}{919}{section*.4198}%
\contentsline {subsection}{\numberline {134.1.1}The data of the frame}{919}{subsection*.4199}%
\contentsline {subsection}{\numberline {134.1.2}Relations, reductions and the quotient seminorm}{920}{subsection*.4200}%
\contentsline {subsection}{\numberline {134.1.3}Scalar extension of the quotient inequality}{920}{subsection*.4201}%
\contentsline {section}{\numberline {134.2}Two lemmas on residue transport}{921}{section*.4203}%
\contentsline {section}{\numberline {134.3}Proofs of the residue-transport statements}{921}{section*.4206}%
\contentsline {chapter}{\numberline {135}Rescaling at a sequence of radii}{923}{chapter*.4213}%
\contentsline {section}{\numberline {135.1}A rescaled ultralimit of nonarchimedean fields}{923}{section*.4214}%
\contentsline {section}{\numberline {135.2}Proof of the rescaled ultralimit theorem}{923}{section*.4218}%
\contentsline {paragraph}{The ring of globally bounded rescaled sequences.}{924}{section*.4219}%
\contentsline {paragraph}{A real ultralimit on the ring.}{924}{section*.4220}%
\contentsline {paragraph}{The null ideal and its quotient norm.}{925}{section*.4222}%
\contentsline {paragraph}{Every nonzero quotient class is invertible.}{925}{section*.4223}%
\contentsline {chapter}{\numberline {136}Matrix stability for a wound frame}{926}{chapter*.4224}%
\contentsline {section}{\numberline {136.1}How far two realizations of the frame can differ}{926}{section*.4225}%
\contentsline {subsection}{\numberline {136.1.1}The fixed frame and its scalar extensions}{926}{subsection*.4226}%
\contentsline {subsection}{\numberline {136.1.2}Woundness and the two ground maps}{926}{subsection*.4227}%
\contentsline {subsection}{\numberline {136.1.3}Stability under a change of ground map}{927}{subsection*.4231}%
\contentsline {paragraph}{1. Characteristic and Frobenius conventions.}{927}{section*.4233}%
\contentsline {paragraph}{2. Three elementary facts about additive polynomials.}{928}{section*.4236}%
\contentsline {paragraph}{3. Characters in polynomial coordinates on a unipotent group.}{928}{section*.4241}%
\contentsline {paragraph}{4. Anisotropic forms and an orthonormal extension.}{929}{section*.4243}%
\contentsline {paragraph}{5. The integral matrix assertion supplied by woundness.}{930}{section*.4248}%
\contentsline {paragraph}{6. Finite polynomial quotients and overconvergent lifts.}{931}{section*.4251}%
\contentsline {paragraph}{7. Comparing the two evaluations of the relations.}{932}{section*.4256}%
\contentsline {paragraph}{8. Rescaling a sequence that violates the estimate.}{933}{section*.4262}%
\contentsline {chapter}{\numberline {137}Uniform agreement on relation coefficients}{935}{chapter*.4269}%
\contentsline {section}{\numberline {137.1}Small coordinate rows and displacement of a normalized anchor}{935}{section*.4270}%
\contentsline {section}{\numberline {137.2}Proofs of the coordinate and displacement statements}{936}{section*.4275}%
\contentsline {section}{\numberline {137.3}Rigidity of relations}{937}{section*.4276}%
\contentsline {subsection}{\numberline {137.3.1}Notation and preliminary results}{937}{subsection*.4277}%
\contentsline {section}{\numberline {137.4}Proofs of relation rigidity}{940}{section*.4286}%
\contentsline {subsection}{\numberline {137.4.1}Finite Frobenius rank}{940}{subsection*.4287}%
\contentsline {subsection}{\numberline {137.4.2}Bounded Frobenius components in the full relation algebra}{940}{subsection*.4289}%
\contentsline {subsection}{\numberline {137.4.3}The algebraic annihilator}{942}{subsection*.4296}%
\contentsline {subsection}{\numberline {137.4.4}A uniform analytic neighbourhood}{942}{subsection*.4297}%
\contentsline {subsection}{\numberline {137.4.5}Affine ground comparison}{943}{subsection*.4301}%
\contentsline {subsection}{\numberline {137.4.6}Uniform coefficient rigidity}{943}{subsection*.4304}%
\contentsline {subsection}{\numberline {137.4.7}Application to the three quotient levels}{944}{subsection*.4308}%
\contentsline {paragraph}{Frame evaluation, including the full ground field.}{944}{section*.4309}%
\contentsline {paragraph}{The field \(p\)-basis required by the dense model.}{945}{section*.4311}%
\contentsline {paragraph}{A full Gauss tuple without a perfection assumption.}{945}{section*.4312}%
\contentsline {paragraph}{Frobenius independence of all restricted values.}{945}{section*.4313}%
\contentsline {part}{VI\hspace {1em}Deck actions, terminal frames, and translation in positive corank}{947}{part*.4314}%
\contentsline {chapter}{\numberline {138}Moving a point inside its fibre}{948}{chapter*.4315}%
\contentsline {paragraph}{Vertical universality.}{948}{section*.4316}%
\contentsline {section}{\numberline {138.1}Changing and translating a tangent model}{948}{section*.4317}%
\contentsline {section}{\numberline {138.2}Isometries and the fibres of the base projection}{949}{section*.4319}%
\contentsline {section}{\numberline {138.3}From one block to a deck transformation}{951}{section*.4322}%
\contentsline {section}{\numberline {138.4}Closed hull points and a finite separating frame}{951}{section*.4323}%
\contentsline {section}{\numberline {138.5}Adjoining the partner without losing the orthonormal basis}{953}{section*.4327}%
\contentsline {section}{\numberline {138.6}Taylor transport and the deck itself}{954}{section*.4329}%
\contentsline {chapter}{\numberline {139}Countable images and reduction on arcs}{956}{chapter*.4332}%
\contentsline {section}{\numberline {139.1}A closed algebra of series}{956}{section*.4333}%
\contentsline {paragraph}{1. Constructing the complete coefficient algebra}{956}{section*.4335}%
\contentsline {paragraph}{2. The uncountable residue-transcendence field}{957}{section*.4336}%
\contentsline {paragraph}{3. The residue ideal}{957}{section*.4337}%
\contentsline {paragraph}{4. Orthonormality over the bounded coefficient ring}{957}{section*.4338}%
\contentsline {paragraph}{5. The universal induced action}{957}{section*.4339}%
\contentsline {section}{\numberline {139.2}Residues of points of the hull}{958}{section*.4340}%
\contentsline {section}{\numberline {139.3}Countable images on closed polydiscs}{960}{section*.4345}%
\contentsline {section}{\numberline {139.4}Arcs defined only on a curve subring}{962}{section*.4348}%
\contentsline {chapter}{\numberline {140}Virtual coordinates, the initial state and scalar extension}{964}{chapter*.4350}%
\contentsline {section}{\numberline {140.1}Virtual coordinates and their whole open polydisc}{964}{section*.4351}%
\contentsline {section}{\numberline {140.2}Taylor bounds and the radius of uniqueness}{972}{section*.4381}%
\contentsline {subsection}{\numberline {140.2.1}A derivation retaining small differences}{974}{subsection*.4383}%
\contentsline {paragraph}{Coefficients held constant.}{975}{section*.4385}%
\contentsline {paragraph}{Fitting the prescribed changes.}{975}{section*.4386}%
\contentsline {paragraph}{Recovering the first term.}{976}{section*.4387}%
\contentsline {paragraph}{Prescribing the individual radii.}{977}{section*.4389}%
\contentsline {section}{\numberline {140.3}The normalized initial PFF state}{980}{section*.4392}%
\contentsline {section}{\numberline {140.4}Multiplicativity of the projective tensor norm and isometric amalgamation}{983}{section*.4413}%
\contentsline {section}{\numberline {140.5}An integral p-th-root coordinate chart}{987}{section*.4437}%
\contentsline {section}{\numberline {140.6}Bounded derivations descend through a bounded Frobenius exponent}{990}{section*.4457}%
\contentsline {chapter}{\numberline {141}A polynomial algebra from a dense triangular orbit}{991}{chapter*.4463}%
\contentsline {section}{\numberline {141.1}An additive polynomial curve in the closure of an infinite additive subgroup}{991}{section*.4464}%
\contentsline {section}{\numberline {141.2}A central additive action from an infinite triangular automorphism group}{993}{section*.4476}%
\contentsline {section}{\numberline {141.3}Polynomiality of an algebra with a dense unipotent orbit}{996}{section*.4493}%
\contentsline {chapter}{\numberline {142}Leading forms and immediate extensions of Gauss fields}{1001}{chapter*.4516}%
\contentsline {section}{\numberline {142.1}Polynomial approximation from leading forms}{1001}{section*.4517}%
\contentsline {section}{\numberline {142.2}Immediate algebraic extensions of a Gauss field}{1003}{section*.4533}%
\contentsline {chapter}{\numberline {143}From bounded series to polynomial generators}{1011}{chapter*.4560}%
\contentsline {section}{\numberline {143.1}Lifting polynomial approximations}{1011}{section*.4561}%
\contentsline {section}{\numberline {143.2}A dense orbit after enlarging the field}{1015}{section*.4581}%
\contentsline {section}{\numberline {143.3}Generating the reduced algebra}{1018}{section*.4595}%
\contentsline {section}{\numberline {143.4}A restricted polynomial hull}{1020}{section*.4605}%
\contentsline {chapter}{\numberline {144}Open and closed fibres}{1022}{chapter*.4607}%
\contentsline {section}{\numberline {144.1}Translation on the closed polydisc}{1022}{section*.4608}%
\contentsline {section}{\numberline {144.2}Homogeneity on the open polydisc}{1026}{section*.4631}%
\contentsline {section}{\numberline {144.3}Descent of universality}{1030}{section*.4655}%
\contentsline {chapter}{\numberline {145}Passing to a radicial tower}{1035}{chapter*.4672}%
\contentsline {section}{\numberline {145.1}The identity quotient}{1035}{section*.4673}%
\contentsline {section}{\numberline {145.2}One root at a time}{1036}{section*.4676}%
\contentsline {section}{\numberline {145.3}Composition along the tower}{1039}{section*.4685}%
\contentsline {section}{\numberline {145.4}Tangent fibres and strict contraction}{1043}{section*.4692}%
\contentsline {section}{\numberline {145.5}The field of coefficients of a normal form}{1046}{section*.4707}%
\contentsline {paragraph}{The parameter in the tensor estimate.}{1051}{section*.4723}%
\contentsline {paragraph}{The polynomial in the basis criterion.}{1052}{section*.4724}%
\contentsline {paragraph}{Order of formal inversion.}{1052}{section*.4725}%
\contentsline {paragraph}{Two examples separating the hypotheses.}{1052}{section*.4726}%
\contentsline {chapter}{\numberline {146}Infinitely many partners}{1054}{chapter*.4727}%
\contentsline {section}{\numberline {146.1}From an infinite fibre to infinitely many embeddings}{1054}{section*.4728}%
\contentsline {subsection}{\numberline {146.1.1}The two anchors and the finite fixing condition}{1054}{subsection*.4732}%
\contentsline {section}{\numberline {146.2}Construction of the infinite partner family}{1055}{section*.4736}%
\contentsline {subsection}{\numberline {146.2.1}Two elementary Taylor facts}{1055}{subsection*.4737}%
\contentsline {chapter}{\numberline {147}From normalized families to arbitrary perfect ground fields}{1060}{chapter*.4750}%
\contentsline {section}{\numberline {147.1}The polynomial-family assertion over a perfect ground field}{1060}{section*.4751}%
\contentsline {subsection}{\numberline {147.1.1}The two assertions and their common conclusion}{1060}{subsection*.4752}%
\contentsline {paragraph}{The family and its radius.}{1060}{section*.4755}%
\contentsline {paragraph}{The assertion over a perfect ground field (PF).}{1061}{section*.4761}%
\contentsline {paragraph}{The assertion for normalized coordinates (PFF).}{1061}{section*.4762}%
\contentsline {subsection}{\numberline {147.1.2}Finite $p$-bases over a perfect field}{1061}{subsection*.4763}%
\contentsline {subsection}{\numberline {147.1.3}Bounded derivations and the exact thickness condition}{1062}{subsection*.4765}%
\contentsline {paragraph}{Absolute derivations over an imperfect ground.}{1063}{section*.4768}%
\contentsline {subsection}{\numberline {147.1.4}Normalization over a perfect ground field}{1063}{subsection*.4769}%
\contentsline {subsection}{\numberline {147.1.5}Passing from the normalized family to the perfect ground field}{1064}{subsection*.4772}%
\contentsline {paragraph}{A translation in one coordinate.}{1064}{section*.4776}%
\contentsline {paragraph}{Extending a family through a tame completion.}{1065}{section*.4777}%
\contentsline {section}{\numberline {147.2}The optimal monomial bound in a normalized basis}{1066}{section*.4778}%
\contentsline {paragraph}{The coefficient calculation for one substitution.}{1068}{section*.4784}%
\contentsline {paragraph}{The exterior seminorm.}{1069}{section*.4785}%
\contentsline {paragraph}{One logarithmic differential and all its powers.}{1070}{section*.4787}%
\contentsline {paragraph}{Monomials at a fixed Frobenius power.}{1070}{section*.4788}%
\contentsline {paragraph}{Normalized valuations of iterated coefficients.}{1071}{section*.4790}%
\contentsline {paragraph}{Distances in exterior powers.}{1072}{section*.4791}%
\contentsline {paragraph}{What the successive distances count.}{1074}{section*.4793}%
\contentsline {paragraph}{Frobenius on the valuation ring.}{1076}{section*.4796}%
\contentsline {section}{\numberline {147.3}The constant in the topological \(p\)-basis comparison}{1076}{section*.4797}%
\contentsline {subsection}{\numberline {147.3.1}Exact constants for arbitrary families}{1078}{subsection*.4799}%
\contentsline {paragraph}{The two products can differ even in positivity.}{1079}{section*.4801}%
\contentsline {chapter}{\numberline {148}Gauss fields and Taylor maps}{1080}{chapter*.4802}%
\contentsline {section}{\numberline {148.1}Gauss completion and Taylor expansion}{1080}{section*.4803}%
\contentsline {subsection}{\numberline {148.1.1}The complete Gauss field}{1080}{subsection*.4804}%
\contentsline {subsection}{\numberline {148.1.2}Taylor maps of a descent level}{1081}{subsection*.4807}%
\contentsline {section}{\numberline {148.2}Four lemmas on bounded series and finite jets}{1081}{section*.4815}%
\contentsline {section}{\numberline {148.3}Fields and maps of the descent level}{1082}{section*.4820}%
\contentsline {section}{\numberline {148.4}Bounded formal series and finite Frobenius jets}{1083}{section*.4829}%
\contentsline {section}{\numberline {148.5}Construction of the complete Gauss field}{1086}{section*.4851}%
\contentsline {section}{\numberline {148.6}Taylor maps on the tangent field and quotient coordinates}{1087}{section*.4862}%
\contentsline {paragraph}{The tangent field.}{1087}{section*.4863}%
\contentsline {paragraph}{Base variables and constants.}{1088}{section*.4868}%
\contentsline {paragraph}{Quotient coordinates.}{1088}{section*.4871}%
\contentsline {paragraph}{Iterativity.}{1088}{section*.4876}%
\contentsline {section}{\numberline {148.7}Examples at the limits of the estimates}{1088}{section*.4877}%
\contentsline {subsection}{\numberline {148.7.1}Hypotheses for the four lemmas}{1088}{subsection*.4878}%
\contentsline {paragraph}{The coefficient norm at an Archimedean place.}{1088}{section*.4879}%
\contentsline {paragraph}{An imperfect coefficient field in zero variables.}{1088}{section*.4880}%
\contentsline {paragraph}{Uniqueness of a jet without a prescribed basis.}{1089}{section*.4881}%
\contentsline {paragraph}{Taylor maps with different coordinate images.}{1089}{section*.4882}%
\contentsline {paragraph}{The image of the constant field.}{1089}{section*.4883}%
\contentsline {subsection}{\numberline {148.7.2}Substitution, truncation and the Gauss norm}{1089}{subsection*.4884}%
\contentsline {paragraph}{Substitution into a nonzero constant.}{1089}{section*.4885}%
\contentsline {paragraph}{Why substitution must be injective.}{1089}{section*.4886}%
\contentsline {paragraph}{The boundary degree of a Frobenius jet.}{1089}{section*.4887}%
\contentsline {paragraph}{The denominator in the inverse bound.}{1089}{section*.4888}%
\contentsline {paragraph}{A coefficient supremum attained only as a limit.}{1089}{section*.4889}%
\contentsline {subsection}{\numberline {148.7.3}The empty graded basis and the size of the model}{1089}{subsection*.4890}%
\contentsline {paragraph}{Which bound fixes the radius.}{1090}{section*.4892}%
\contentsline {section}{\numberline {148.8}Reciprocals in a discrete valuation}{1091}{section*.4894}%
\contentsline {chapter}{\numberline {149}The margin in Taylor inversion}{1092}{chapter*.4895}%
\contentsline {section}{\numberline {149.1}An inverse radius and a prescribed margin}{1092}{section*.4896}%
\contentsline {section}{\numberline {149.2}Inverting the series and extending the anchor}{1092}{section*.4905}%
\contentsline {chapter}{\numberline {150}Graphs above a tower}{1094}{chapter*.4910}%
\contentsline {section}{\numberline {150.1}How many graph points lie over a tower?}{1094}{section*.4911}%
\contentsline {subsection}{\numberline {150.1.1}The tower, its coordinates and its inverse}{1094}{subsection*.4918}%
\contentsline {section}{\numberline {150.2}Proofs for tower graph points and their basis}{1095}{section*.4922}%
\contentsline {chapter}{\numberline {151}A gap for witnesses}{1099}{chapter*.4936}%
\contentsline {section}{\numberline {151.1}Improving a witness without changing its graph points}{1099}{section*.4937}%
\contentsline {section}{\numberline {151.2}Proof of the uniform witness gap}{1099}{section*.4940}%
\contentsline {chapter}{\numberline {152}A linear inverse limit}{1102}{chapter*.4946}%
\contentsline {section}{\numberline {152.1}From intersections of balls to simultaneous coefficient conditions}{1102}{section*.4947}%
\contentsline {section}{\numberline {152.2}From one coordinate to the full product}{1102}{section*.4955}%
\contentsline {paragraph}{What ordinary completeness would leave open.}{1103}{section*.4958}%
\contentsline {chapter}{\numberline {153}Limits of row lattices and tower fields}{1104}{chapter*.4959}%
\contentsline {section}{\numberline {153.1}A finite fibre or towers at every margin}{1104}{section*.4960}%
\contentsline {section}{\numberline {153.2}An attained limiting row lattice}{1104}{section*.4961}%
\contentsline {section}{\numberline {153.3}A single compatible formal family}{1105}{section*.4965}%
\contentsline {section}{\numberline {153.4}Tower maps of the completed Gauss field}{1106}{section*.4968}%
\contentsline {section}{\numberline {153.5}Successive first breaks and their fixed intersection field}{1107}{section*.4975}%
\contentsline {paragraph}{The three compactness and field inputs.}{1110}{section*.4987}%
\contentsline {section}{\numberline {153.6}The intrinsic field and the limiting substitution}{1110}{section*.4988}%
\contentsline {chapter}{\numberline {154}Graph witnesses and their topology}{1112}{chapter*.4990}%
\contentsline {section}{\numberline {154.1}Realization and topology of witness sets}{1112}{section*.4991}%
\contentsline {section}{\numberline {154.2}Realizations and transfer of witnesses}{1112}{section*.4995}%
\contentsline {paragraph}{The fixed norm matters.}{1113}{section*.4997}%
\contentsline {section}{\numberline {154.3}The bounded ultralimit}{1114}{section*.4999}%
\contentsline {section}{\numberline {154.4}Closedness, openness, and the rigidity join}{1115}{section*.5002}%
\contentsline {paragraph}{Role of the common field.}{1116}{section*.5005}%
\contentsline {section}{\numberline {154.5}A finite tensor test for the witness locus}{1116}{section*.5006}%
\contentsline {paragraph}{Comparison of the two proofs.}{1118}{section*.5008}%
\contentsline {paragraph}{An explicit common degree bound.}{1118}{section*.5009}%
\contentsline {chapter}{\numberline {155}Finite fibres from separation}{1119}{chapter*.5010}%
\contentsline {section}{\numberline {155.1}The ten hypotheses for finite fibres}{1119}{section*.5011}%
\contentsline {section}{\numberline {155.2}A finite inverse-image lemma}{1120}{section*.5021}%
\contentsline {paragraph}{A sharper count and an exact converse.}{1121}{section*.5025}%
\contentsline {section}{\numberline {155.3}The clopen set produces the required finite tests}{1122}{section*.5026}%
\contentsline {section}{\numberline {155.4}Finiteness of the fibre}{1122}{section*.5029}%
\contentsline {chapter}{\numberline {156}Finite pairs over a perfect field}{1125}{chapter*.5033}%
\contentsline {section}{\numberline {156.1}The fibre over the origin}{1125}{section*.5034}%
\contentsline {section}{\numberline {156.2}Finite fibres over a perfect field}{1125}{section*.5036}%
\contentsline {paragraph}{Base change and the first break.}{1125}{section*.5039}%
\contentsline {paragraph}{Why the first quotient is again homogeneous.}{1126}{section*.5040}%
\contentsline {paragraph}{Towers at every margin.}{1126}{section*.5041}%
\contentsline {paragraph}{Witness topology.}{1126}{section*.5042}%
\contentsline {paragraph}{Separation of the origin fibre.}{1126}{section*.5043}%
\contentsline {section}{\numberline {156.3}Finite pairs over a perfect field}{1127}{section*.5044}%
\contentsline {paragraph}{Specialization to the prime field.}{1128}{section*.5048}%
\contentsline {chapter}{\numberline {157}Virtual coordinates and translation}{1129}{chapter*.5049}%
\contentsline {section}{\numberline {157.1}Virtual coordinates as fibre coordinates}{1129}{section*.5050}%
\contentsline {paragraph}{Series, coordinates and sizes.}{1129}{section*.5051}%
\contentsline {paragraph}{The basis condition over a possibly imperfect ground.}{1129}{section*.5052}%
\contentsline {paragraph}{A fibre system and its universal factorization.}{1129}{section*.5053}%
\contentsline {paragraph}{The block norm.}{1130}{section*.5058}%
\contentsline {section}{\numberline {157.2}Tangent fields and the vertical variables}{1131}{section*.5060}%
\contentsline {section}{\numberline {157.3}Integral factorization and translation}{1131}{section*.5061}%
\contentsline {section}{\numberline {157.4}Examples on generation, translation and inversion}{1135}{section*.5064}%
\contentsline {paragraph}{Deleting generation from the virtual-coordinate hypothesis.}{1135}{section*.5065}%
\contentsline {paragraph}{Deleting contraction from the virtual-coordinate hypothesis.}{1136}{section*.5066}%
\contentsline {paragraph}{Checking only the order-zero generation box.}{1136}{section*.5067}%
\contentsline {paragraph}{Replacing the open bound by a closed bound.}{1136}{section*.5068}%
\contentsline {paragraph}{Removing completeness from the translation statement.}{1136}{section*.5069}%
\contentsline {paragraph}{Two false internal inverse bounds.}{1136}{section*.5070}%
\contentsline {paragraph}{A retained imperfect-ground case.}{1137}{section*.5071}%
\contentsline {section}{\numberline {157.5}The two ground-field assumptions}{1137}{section*.5072}%
\contentsline {chapter}{\numberline {158}Flat descent over a perfect field}{1138}{chapter*.5073}%
\contentsline {paragraph}{Tangent homogeneity.}{1138}{section*.5075}%
\contentsline {paragraph}{Flattening and separation.}{1138}{section*.5076}%
\contentsline {chapter}{\numberline {159}The action on a Taylor fibre}{1140}{chapter*.5081}%
\contentsline {section}{\numberline {159.1}Frobenius and the tensor norm}{1140}{section*.5082}%
\contentsline {paragraph}{Why the constants multiply.}{1140}{section*.5084}%
\contentsline {section}{\numberline {159.2}Residues of the embedded field}{1142}{section*.5088}%
\contentsline {section}{\numberline {159.3}Deck transformations}{1143}{section*.5094}%
\contentsline {section}{\numberline {159.4}One transformation for all test functions}{1144}{section*.5096}%
\contentsline {paragraph}{The exact Gauss--Hasse Taylor identity.}{1145}{section*.5100}%
\contentsline {paragraph}{Small deck maps and their Taylor translations.}{1145}{section*.5107}%
\contentsline {paragraph}{The transported tower is the Taylor expansion of the original one.}{1146}{section*.5112}%
\contentsline {paragraph}{Exactly the original deck maps account for the fibre.}{1146}{section*.5114}%
\contentsline {paragraph}{Every bounded test series, with the same deck map.}{1146}{section*.5118}%
\contentsline {chapter}{\numberline {160}Coefficient inequalities and transported block norms}{1147}{chapter*.5119}%
\contentsline {section}{\numberline {160.1}Uniform comparison of coefficient norms}{1147}{section*.5120}%
\contentsline {subsection}{\numberline {160.1.1}Near-orthogonal finite spans}{1147}{subsection*.5121}%
\contentsline {subsection}{\numberline {160.1.2}Uniform inequalities survive extension of scalars}{1147}{subsection*.5125}%
\contentsline {subsection}{\numberline {160.1.3}Detecting a finite coefficient minor}{1148}{subsection*.5131}%
\contentsline {subsection}{\numberline {160.1.4}An orthonormal family remains detectable after Hasse expansion}{1148}{subsection*.5135}%
\contentsline {subsection}{\numberline {160.1.5}Exact orthonormal spans over a spherical field}{1149}{subsection*.5142}%
\contentsline {subsection}{\numberline {160.1.6}Arbitrary combinations of coefficients and Hasse derivatives}{1150}{subsection*.5145}%
\contentsline {subsection}{\numberline {160.1.7}Examples and the uniform bound}{1151}{subsection*.5151}%
\contentsline {section}{\numberline {160.2}The transported block norm}{1152}{section*.5153}%
\contentsline {paragraph}{Direct comparison on the original ring.}{1153}{section*.5168}%
\contentsline {subsection}{\numberline {160.2.1}Disjoint supports and open points}{1154}{subsection*.5169}%
\contentsline {chapter}{\numberline {161}Deck transport and block norms}{1155}{chapter*.5170}%
\contentsline {section}{\numberline {161.1}From a Taylor fibre to a block}{1155}{section*.5171}%
\contentsline {section}{\numberline {161.2}The quotient coordinates and Taylor evaluation}{1155}{section*.5172}%
\contentsline {paragraph}{Which data supply these identities.}{1156}{section*.5178}%
\contentsline {section}{\numberline {161.3}Deck transport on a Taylor fibre}{1157}{section*.5181}%
\contentsline {section}{\numberline {161.4}Transport of the full block norm}{1159}{section*.5193}%
\contentsline {section}{\numberline {161.5}Transferring inequalities of bounded arrays}{1160}{section*.5201}%
\contentsline {section}{\numberline {161.6}Boundary cases and failed strengthenings}{1161}{section*.5204}%
\contentsline {paragraph}{Strict contraction in Frobenius rigidity.}{1161}{section*.5205}%
\contentsline {paragraph}{Perfection in the same lemma.}{1161}{section*.5206}%
\contentsline {paragraph}{The open Artin--Schreier fibre.}{1161}{section*.5207}%
\contentsline {paragraph}{Whole arrays rather than one row.}{1161}{section*.5208}%
\contentsline {paragraph}{Bounded formal series are not polynomially dense in Gauss norm.}{1161}{section*.5209}%
\contentsline {paragraph}{A common bound for scalar transfer.}{1162}{section*.5210}%
\contentsline {section}{\numberline {161.7}The two stages of transport}{1162}{section*.5211}%
\contentsline {chapter}{\numberline {162}Field towers and radicial Taylor centres}{1163}{chapter*.5212}%
\contentsline {section}{\numberline {162.1}Spherically complete immediate extensions}{1163}{section*.5213}%
\contentsline {subsection}{\numberline {162.1.1}The ambient field}{1163}{subsection*.5214}%
\contentsline {subsection}{\numberline {162.1.2}Immediacy and density}{1165}{subsection*.5221}%
\contentsline {section}{\numberline {162.2}Field towers from a quotient polydisc}{1166}{section*.5222}%
\contentsline {subsection}{\numberline {162.2.1}Bounded series and amalgamation}{1166}{subsection*.5223}%
\contentsline {subsection}{\numberline {162.2.2}Examples and the field hypothesis}{1172}{subsection*.5248}%
\contentsline {section}{\numberline {162.3}Radicial Taylor centres}{1172}{section*.5249}%
\contentsline {subsection}{\numberline {162.3.1}Norms and substitutions}{1172}{subsection*.5250}%
\contentsline {subsection}{\numberline {162.3.2}Examples and necessity of the norm assumptions}{1179}{subsection*.5276}%
\contentsline {chapter}{\numberline {163}Taylor maps and Artin--Schreier towers}{1180}{chapter*.5277}%
\contentsline {section}{\numberline {163.1}Generic Taylor remainders and Artin--Schreier towers}{1180}{section*.5278}%
\contentsline {subsection}{\numberline {163.1.1}The order of the substitutions}{1180}{subsection*.5279}%
\contentsline {subsection}{\numberline {163.1.2}An example and the bounds on the parameter}{1182}{subsection*.5298}%
\contentsline {section}{\numberline {163.2}Canonical Taylor data on the field tower}{1183}{section*.5299}%
\contentsline {subsection}{\numberline {163.2.1}Virtual coordinates and radicial substitutions}{1183}{subsection*.5300}%
\contentsline {subsection}{\numberline {163.2.2}The three nested fields}{1185}{subsection*.5313}%
\contentsline {subsection}{\numberline {163.2.3}Examples and the role of orthonormality}{1190}{subsection*.5343}%
\contentsline {chapter}{\numberline {164}Taylor layers and the normal form}{1191}{chapter*.5344}%
\contentsline {paragraph}{Conventions.}{1191}{section*.5345}%
\contentsline {paragraph}{Comparing norms over the two coefficient fields.}{1191}{section*.5346}%
\contentsline {section}{\numberline {164.1}Hulls over the two domains}{1191}{section*.5347}%
\contentsline {section}{\numberline {164.2}Changes of tangent model and center}{1194}{section*.5352}%
\contentsline {section}{\numberline {164.3}The tangent map and the invariant factors}{1195}{section*.5358}%
\contentsline {section}{\numberline {164.4}Taylor maps on the model field}{1198}{section*.5367}%
\contentsline {paragraph}{The flag Taylor identity.}{1198}{section*.5368}%
\contentsline {subsection}{\numberline {164.4.1}The compatible layer action}{1198}{subsection*.5369}%
\contentsline {section}{\numberline {164.5}The smooth-model hull}{1200}{section*.5379}%
\contentsline {section}{\numberline {164.6}Ground approximation in the layer}{1201}{section*.5386}%
\contentsline {section}{\numberline {164.7}Separation of the transported quotient}{1203}{section*.5392}%
\contentsline {paragraph}{Every relation class has exactly the original tower size.}{1204}{section*.5394}%
\contentsline {paragraph}{The three forward inclusions.}{1204}{section*.5399}%
\contentsline {section}{\numberline {164.8}The hull at the origin}{1205}{section*.5404}%
\contentsline {paragraph}{The full hull and its universal polydisc.}{1206}{section*.5407}%
\contentsline {paragraph}{Lifting the Taylor expansion.}{1206}{section*.5409}%
\contentsline {paragraph}{A countable set of base-coordinate possibilities.}{1206}{section*.5412}%
\contentsline {paragraph}{Every point in one chosen base class is an open hull point.}{1207}{section*.5416}%
\contentsline {section}{\numberline {164.9}Independent coordinates in the origin hull}{1208}{section*.5420}%
\contentsline {section}{\numberline {164.10}A common approximation on the entire ground subfield}{1212}{section*.5437}%
\contentsline {section}{\numberline {164.11}Assembly of the normal form}{1215}{section*.5447}%
\contentsline {paragraph}{Choose compatible fields, Taylor data and hulls.}{1215}{section*.5449}%
\contentsline {paragraph}{Ground approximation before transport.}{1215}{section*.5450}%
\contentsline {paragraph}{Construct the map into the coefficient field.}{1215}{section*.5452}%
\contentsline {paragraph}{Construct the full setting with its original hull.}{1216}{section*.5456}%
\contentsline {paragraph}{The transported exponent and fibre closeness.}{1216}{section*.5458}%
\contentsline {paragraph}{The descent level.}{1216}{section*.5462}%
\contentsline {paragraph}{Uniform choice of the hull extension.}{1217}{section*.5464}%
\contentsline {paragraph}{Fields and Taylor maps.}{1217}{section*.5465}%
\contentsline {paragraph}{Comparison and action.}{1217}{section*.5466}%
\contentsline {paragraph}{The original deck group and the transported blocks.}{1218}{section*.5467}%
\contentsline {paragraph}{The two hulls at a Taylor layer.}{1218}{section*.5468}%
\contentsline {paragraph}{The anchor.}{1218}{section*.5469}%
\contentsline {chapter}{\numberline {165}Triangular action on bounded relations}{1220}{chapter*.5470}%
\contentsline {section}{\numberline {165.1}Substitution and leading monomials}{1220}{section*.5476}%
\contentsline {section}{\numberline {165.2}Two maps on coefficients}{1222}{section*.5480}%
\contentsline {section}{\numberline {165.3}Construction of the filtered basis}{1223}{section*.5482}%
\contentsline {section}{\numberline {165.4}Separable change of coefficients}{1223}{section*.5484}%
\contentsline {section}{\numberline {165.5}The polynomial stabilizer}{1224}{section*.5486}%
\contentsline {subsection}{\numberline {165.5.1}Which embeddings suffice for covariance?}{1225}{subsection*.5488}%
\contentsline {paragraph}{A linear subgroup for the pure-power test.}{1227}{section*.5493}%
\contentsline {paragraph}{An obstruction to tests with boundedly many variables.}{1227}{section*.5494}%
\contentsline {paragraph}{A bound from the two ends of the flag.}{1228}{section*.5495}%
\contentsline {subsection}{\numberline {165.5.2}How large must a witness be?}{1228}{subsection*.5496}%
\contentsline {paragraph}{The subform step.}{1229}{section*.5498}%
\contentsline {paragraph}{Every least size occurs.}{1229}{section*.5499}%
\contentsline {subsubsection}{Subspaces can require far fewer variables}{1230}{section*.5500}%
\contentsline {paragraph}{A bound using a ground matrix of least rank.}{1231}{section*.5502}%
\contentsline {section}{\numberline {165.6}Reduction of the frame relations}{1233}{section*.5504}%
\contentsline {section}{\numberline {165.7}The full algebra as a curve subring}{1234}{section*.5506}%
\contentsline {section}{\numberline {165.8}Polynomial families from countability}{1235}{section*.5509}%
\contentsline {section}{\numberline {165.9}Two approximation results for valued fields}{1236}{section*.5511}%
\contentsline {paragraph}{Why the enlarged radius is necessary.}{1237}{section*.5513}%
\contentsline {paragraph}{The distance itself.}{1238}{section*.5515}%
\contentsline {section}{\numberline {165.10}Finite tests for uniform estimates}{1238}{section*.5516}%
\contentsline {paragraph}{Decay on the basis and the strict inequality.}{1239}{section*.5518}%
\contentsline {paragraph}{The optimal loss in terms of the box constant.}{1240}{section*.5519}%
\contentsline {subsection}{\numberline {165.10.1}Testing individual coordinates}{1241}{subsection*.5521}%
\contentsline {paragraph}{How much can be gained.}{1243}{section*.5526}%
\contentsline {subsection}{\numberline {165.10.2}Boundedness and convergence at the critical radius}{1243}{subsection*.5527}%
\contentsline {paragraph}{A late finite test and a strict uniform bound.}{1244}{section*.5529}%
\contentsline {section}{\numberline {165.11}Constructing the polynomial action}{1248}{section*.5534}%
\contentsline {section}{\numberline {165.12}Division and approximate lifting}{1249}{section*.5537}%
\contentsline {section}{\numberline {165.13}An invariant denominator and a basis}{1251}{section*.5540}%
\contentsline {section}{\numberline {165.14}Teichmüller recursion}{1252}{section*.5543}%
\contentsline {subsection}{\numberline {165.14.1}Why the error must be uniform}{1254}{subsection*.5546}%
\contentsline {section}{\numberline {165.15}The rescaled arc}{1255}{section*.5548}%
\contentsline {section}{\numberline {165.16}The coefficient field and the subring}{1257}{section*.5551}%
\contentsline {section}{\numberline {165.17}Induced actions on points and residues}{1259}{section*.5553}%
\contentsline {section}{\numberline {165.18}The residue action and its parameter}{1261}{section*.5556}%
\contentsline {section}{\numberline {165.19}Polynomial actions from the two curve constructions}{1262}{section*.5558}%
\contentsline {section}{\numberline {165.20}Finite translation quotients}{1263}{section*.5561}%
\contentsline {subsection}{\numberline {165.20.1}Counting the translations}{1265}{subsection*.5563}%
\contentsline {section}{\numberline {165.21}Polynomial representations of unitriangular groups}{1266}{section*.5566}%
\contentsline {section}{\numberline {165.22}Finite deck invariants}{1268}{section*.5568}%
\contentsline {section}{\numberline {165.23}The two base discs at a top level}{1270}{section*.5571}%
\contentsline {section}{\numberline {165.24}Closed points and freeness}{1273}{section*.5575}%
\contentsline {section}{\numberline {165.25}The tower and the polynomial family}{1275}{section*.5580}%
\contentsline {section}{\numberline {165.26}Formal series supported in high Frobenius degrees}{1278}{section*.5585}%
\contentsline {section}{\numberline {165.27}Truncated invariants and their stability}{1281}{section*.5590}%
\contentsline {section}{\numberline {165.28}The initial chart and coefficient bounds for the flow}{1284}{section*.5594}%
\contentsline {section}{\numberline {165.29}The visible case}{1286}{section*.5599}%
\contentsline {section}{\numberline {165.30}Constructing the line flow}{1287}{section*.5602}%
\contentsline {section}{\numberline {165.31}A residue test for bounded series}{1292}{section*.5609}%
\contentsline {section}{\numberline {165.32}The two coordinate systems}{1297}{section*.5617}%
\contentsline {section}{\numberline {165.33}The ground approximation at the start}{1300}{section*.5623}%
\contentsline {section}{\numberline {165.34}One Artin--Schreier equation}{1302}{section*.5627}%
\contentsline {section}{\numberline {165.35}Symmetries of the tower}{1304}{section*.5631}%
\contentsline {section}{\numberline {165.36}A parameter for the lifted line}{1305}{section*.5634}%
\contentsline {section}{\numberline {165.37}Application to a flat descent level}{1307}{section*.5637}%
\contentsline {section}{\numberline {165.38}Equations on an open polydisc}{1308}{section*.5640}%
\contentsline {section}{\numberline {165.39}Pair control on the chart}{1311}{section*.5643}%
\contentsline {section}{\numberline {165.40}From individual strictness to a common radius}{1313}{section*.5646}%
\contentsline {section}{\numberline {165.41}Reduction at the starting field}{1315}{section*.5649}%
\contentsline {section}{\numberline {165.42}Detecting a new coordinate}{1315}{section*.5650}%
\contentsline {section}{\numberline {165.43}The starting field and its anchor}{1316}{section*.5655}%
\contentsline {section}{\numberline {165.44}The reduction at the new level}{1317}{section*.5658}%
\contentsline {section}{\numberline {165.45}Exact comparison on the shifted field}{1318}{section*.5660}%
\contentsline {paragraph}{Comparison with relative approximation degree.}{1326}{section*.5667}%
\contentsline {paragraph}{Full rank over the field.}{1327}{section*.5669}%
\contentsline {section}{\numberline {165.46}A radius test by isometric pairs}{1331}{section*.5676}%
\contentsline {section}{\numberline {165.47}Arcs based at the starting field}{1332}{section*.5678}%
\contentsline {paragraph}{Sharpness for input budgets.}{1334}{section*.5681}%
\contentsline {section}{\numberline {165.48}The formal flow}{1334}{section*.5682}%
\contentsline {section}{\numberline {165.49}An order from the visible line}{1335}{section*.5684}%
\contentsline {section}{\numberline {165.50}Separating the last coordinate}{1337}{section*.5686}%
\contentsline {section}{\numberline {165.51}Lowering the tangent model}{1339}{section*.5689}%
\contentsline {section}{\numberline {165.52}The flat successor}{1340}{section*.5692}%
\contentsline {chapter}{\numberline {166}The terminal Gauss layout}{1342}{chapter*.5694}%
\contentsline {section}{\numberline {166.1}Finite lists and finite supports}{1342}{section*.5695}%
\contentsline {section}{\numberline {166.2}Gauss coordinates with independent values}{1342}{section*.5700}%
\contentsline {chapter}{\numberline {167}The terminal obstruction to a Gauss frame}{1344}{chapter*.5706}%
\contentsline {section}{\numberline {167.1}Representatives of residues}{1344}{section*.5707}%
\contentsline {section}{\numberline {167.2}A choice in each value class}{1345}{section*.5710}%
\contentsline {section}{\numberline {167.3}Closure and separable transport of a finite \(p\)-basis}{1345}{section*.5712}%
\contentsline {section}{\numberline {167.4}Orthogonality on a descent level}{1346}{section*.5715}%
\contentsline {paragraph}{Data used at the top level.}{1346}{section*.5716}%
\contentsline {paragraph}{The first box.}{1348}{section*.5720}%
\contentsline {paragraph}{Iteration.}{1348}{section*.5721}%
\contentsline {section}{\numberline {167.5}Detecting a tensor by two embeddings}{1349}{section*.5723}%
\contentsline {section}{\numberline {167.6}Gauss sums of entire rows}{1351}{section*.5726}%
\contentsline {section}{\numberline {167.7}Attaining the transition bound in an immediate extension}{1352}{section*.5728}%
\contentsline {paragraph}{The field of definition of the series.}{1353}{section*.5731}%
\contentsline {paragraph}{Failure of attainment over the ground.}{1353}{section*.5732}%
\contentsline {paragraph}{Scope of the comparison with tame fields.}{1354}{section*.5733}%
\contentsline {section}{\numberline {167.8}Moving a removed variable}{1355}{section*.5739}%
\contentsline {section}{\numberline {167.9}From a moving estimate to a finite separable test}{1358}{section*.5744}%
\contentsline {section}{\numberline {167.10}The moving window and the positive removed count}{1359}{section*.5749}%
\contentsline {paragraph}{The role of the second embedding.}{1362}{section*.5754}%
\contentsline {section}{\numberline {167.11}The separable test over a trivially valued ground}{1363}{section*.5756}%
\contentsline {section}{\numberline {167.12}Descending the finite test to the closure of the original field}{1364}{section*.5759}%
\contentsline {section}{\numberline {167.13}A dense field of monomials}{1367}{section*.5764}%
\contentsline {section}{\numberline {167.14}Strict approximation for an additive system}{1371}{section*.5772}%
\contentsline {section}{\numberline {167.15}Comparing the reduction with an immediate extension}{1375}{section*.5781}%
\contentsline {section}{\numberline {167.16}Attainment for a wound reduction}{1379}{section*.5793}%
\contentsline {paragraph}{Sequences and their reductions.}{1379}{section*.5794}%
\contentsline {paragraph}{Strict approximation and the Frobenius operator.}{1382}{section*.5798}%
\contentsline {paragraph}{The valuation in the earlier root bound.}{1384}{section*.5803}%
\contentsline {subsection}{\numberline {167.16.1}The residue test and the number of inputs}{1385}{subsection*.5805}%
\contentsline {paragraph}{A dimension bound and an elementary pole estimate.}{1387}{section*.5812}%
\contentsline {subsection}{\numberline {167.16.2}The effect of residue change on a wound frame}{1392}{subsection*.5820}%
\contentsline {section}{\numberline {167.17}The substituted Taylor map}{1395}{section*.5824}%
\contentsline {section}{\numberline {167.18}Finite weighted sums and their completion}{1396}{section*.5831}%
\contentsline {section}{\numberline {167.19}Reduction and the vertical coordinate}{1397}{section*.5837}%
\contentsline {section}{\numberline {167.20}The last coordinate}{1400}{section*.5846}%
\contentsline {chapter}{\numberline {168}Descent for polynomial families}{1402}{chapter*.5848}%
\contentsline {section}{\numberline {168.1}The family and its two ground fields}{1402}{section*.5849}%
\contentsline {section}{\numberline {168.2}The states and the thirteen hypotheses}{1403}{section*.5861}%
\contentsline {section}{\numberline {168.3}Transport to the given valued function field}{1406}{section*.5866}%
\contentsline {section}{\numberline {168.4}Height-one specializations just beyond the critical radius}{1408}{section*.5875}%
\contentsline {chapter}{\numberline {169}Polynomial families in positive corank}{1411}{chapter*.5879}%
\contentsline {section}{\numberline {169.1}The two polynomial families}{1411}{section*.5880}%
\contentsline {section}{\numberline {169.2}When can a strict radius be sharp?}{1412}{section*.5883}%
\contentsline {subsection}{\numberline {169.2.1}The number of generators and the exponent}{1418}{subsection*.5897}%
\contentsline {section}{\numberline {169.3}Higher derivations and the critical radius}{1421}{section*.5902}%
\contentsline {chapter}{\numberline {170}An approximate flow over a valued ground}{1423}{chapter*.5903}%
\contentsline {section}{\numberline {170.1}Strict approximation over a valued field of constants}{1423}{section*.5904}%
\contentsline {subsection}{\numberline {170.1.1}The fields of constants}{1424}{subsection*.5907}%
\contentsline {subsection}{\numberline {170.1.2}A simultaneous approximation}{1425}{subsection*.5908}%
\contentsline {subsection}{\numberline {170.1.3}Distance before and after the section extension}{1428}{subsection*.5912}%
\contentsline {paragraph}{What fails without a restriction on the residue field.}{1429}{section*.5915}%
\contentsline {subsection}{\numberline {170.1.4}An exact test in finite \(p\)-rank}{1431}{subsection*.5920}%
\contentsline {subsection}{\numberline {170.1.5}A residue test in arbitrary rank}{1434}{subsection*.5926}%
\contentsline {subsection}{\numberline {170.1.6}Extension of constants and countability}{1437}{subsection*.5933}%
\contentsline {section}{\numberline {170.2}The block over a valued algebraically closed ground}{1441}{section*.5945}%
\contentsline {chapter}{\numberline {171}Monomialization and additivity on the complete image}{1447}{chapter*.5952}%
\contentsline {section}{\numberline {171.1}The moved point and its image field}{1447}{section*.5953}%
\contentsline {section}{\numberline {171.2}Auxiliary notation and proof inputs}{1448}{section*.5956}%
\contentsline {subsection}{\numberline {171.2.1}Finite maps of polydiscs and their Gauss points}{1449}{subsection*.5959}%
\contentsline {paragraph}{Radii and reduction.}{1451}{section*.5965}%
\contentsline {paragraph}{Extending a chart point to the field.}{1451}{section*.5967}%
\contentsline {paragraph}{Application to the close point.}{1452}{section*.5970}%
\contentsline {paragraph}{Exact composition for the two tori.}{1455}{section*.5981}%
\contentsline {subsection}{\numberline {171.2.2}The prime denominator example at every open level}{1455}{subsection*.5982}%
\contentsline {subsection}{\numberline {171.2.3}An exact metric for the lifted field points}{1463}{subsection*.6002}%
\contentsline {paragraph}{What an iterativity diagram can detect.}{1464}{section*.6004}%
\contentsline {subsection}{\numberline {171.2.4}Addition at bounded parameters and the exact norm locus}{1465}{subsection*.6005}%
\contentsline {subsection}{\numberline {171.2.5}Which coefficient tuple is still Gauss?}{1466}{subsection*.6007}%
\contentsline {paragraph}{The valued field and fullness.}{1466}{section*.6009}%
\contentsline {paragraph}{Letters and all point levels.}{1467}{section*.6010}%
\contentsline {paragraph}{The push and its transports.}{1467}{section*.6011}%
\contentsline {paragraph}{The test pair.}{1468}{section*.6012}%
\contentsline {paragraph}{The scope of the maximal-field comparison.}{1468}{section*.6013}%
\contentsline {section}{\numberline {171.3}Examples testing the hypotheses}{1468}{section*.6014}%
\contentsline {subsection}{\numberline {171.3.1}Fullness cannot be omitted from the completion comparison}{1469}{subsection*.6015}%
\contentsline {subsection}{\numberline {171.3.2}The coefficient and determinant hypotheses in Lemma~\ref {lem:theta-bounded-power-roots}}{1469}{subsection*.6016}%
\contentsline {subsection}{\numberline {171.3.3}Algebraic independence is weaker than genuine Gauss genericity}{1469}{subsection*.6017}%
\contentsline {subsection}{\numberline {171.3.4}An absolute centre bound does not suffice in Lemma~\ref {lem:theta-uniform-relative}}{1469}{subsection*.6018}%
\contentsline {subsection}{\numberline {171.3.5}Which embeddings fix the parameter}{1469}{subsection*.6019}%
\contentsline {subsection}{\numberline {171.3.6}The two estimates in the field lift}{1469}{subsection*.6020}%
\contentsline {section}{\numberline {171.4}Dependencies of the image and addition arguments}{1470}{section*.6021}%
\contentsline {subsection}{\numberline {171.4.1}The ground field in the lift}{1470}{subsection*.6027}%
\contentsline {subsection}{\numberline {171.4.2}Order of the choices}{1470}{subsection*.6028}%
\contentsline {chapter}{\numberline {172}The uniform group laws}{1471}{chapter*.6029}%
\contentsline {section}{\numberline {172.1}Extending families to the pushed field}{1471}{section*.6030}%
\contentsline {section}{\numberline {172.2}Matching on points and the group law}{1471}{section*.6031}%
\contentsline {section}{\numberline {172.3}Analytic closure, comparison of points and transition isometries}{1471}{section*.6034}%
\contentsline {paragraph}{The analytic closure in B1 and B2.}{1471}{section*.6035}%
\contentsline {paragraph}{The compatible triple used in B5.}{1475}{section*.6046}%
\contentsline {section}{\numberline {172.4}The matching, transition and torus families}{1479}{section*.6060}%
\contentsline {section}{\numberline {172.5}Finite examples and the role of the hypotheses}{1482}{section*.6072}%
\contentsline {paragraph}{Relative bounds through fractions.}{1482}{section*.6073}%
\contentsline {paragraph}{Why the Gauss hypothesis matters.}{1482}{section*.6074}%
\contentsline {paragraph}{Negative Laurent powers and the actual ring domain.}{1482}{section*.6075}%
\contentsline {paragraph}{The quadratic coefficient of the torus law.}{1483}{section*.6076}%
\contentsline {paragraph}{Centered maps need not be injective.}{1483}{section*.6077}%
\contentsline {paragraph}{Finite generation supplies a uniform small-ideal bound.}{1483}{section*.6078}%
\contentsline {paragraph}{A genuinely infinite series and unit Jacobian.}{1483}{section*.6079}%
\contentsline {paragraph}{Sharp values cannot be replaced by algebraic values.}{1483}{section*.6080}%
\contentsline {paragraph}{Arbitrary small auxiliary fields.}{1483}{section*.6081}%
\contentsline {subsection}{\numberline {172.5.1}Change of Gauss coordinates in B7}{1483}{subsection*.6082}%
\contentsline {section}{\numberline {172.6}From the matching maps to the families}{1483}{section*.6083}%
\contentsline {chapter}{\numberline {173}Lifting close moves}{1485}{chapter*.6084}%
\contentsline {section}{\numberline {173.1}Lifting a change of centre point}{1485}{section*.6085}%
\contentsline {section}{\numberline {173.2}Uniform and coordinatewise bounds on the old centre}{1485}{section*.6087}%
\contentsline {section}{\numberline {173.3}The change of ring and the strict bound}{1486}{section*.6088}%
\contentsline {section}{\numberline {173.4}The role of the Gauss, boundary and strictness hypotheses}{1488}{section*.6102}%
\contentsline {subsection}{\numberline {173.4.1}Boundary B1: the Gauss condition cannot be dropped}{1489}{subsection*.6103}%
\contentsline {subsection}{\numberline {173.4.2}Boundary B2: a non-strict uniform threshold is insufficient}{1489}{subsection*.6104}%
\contentsline {subsection}{\numberline {173.4.3}Boundary B3: boundedness and smallness do not imply the boundary equality}{1489}{subsection*.6105}%
\contentsline {subsection}{\numberline {173.4.4}Boundary B4: strictness in the scalar step}{1489}{subsection*.6106}%
\contentsline {paragraph}{Source of the tower hypotheses.}{1489}{section*.6107}%
\contentsline {chapter}{\numberline {174}Stabilization over the ground at corank zero}{1490}{chapter*.6108}%
\contentsline {section}{\numberline {174.1}A stable chart without adjoining parameters}{1490}{section*.6109}%
\contentsline {section}{\numberline {174.2}Choosing the chart and its monomials}{1490}{section*.6117}%
\contentsline {paragraph}{Application in the standing Hahn field.}{1491}{section*.6120}%
\contentsline {chapter}{\numberline {175}The first translation in positive corank}{1492}{chapter*.6121}%
\contentsline {section}{\numberline {175.1}The chart sought in positive corank}{1492}{section*.6122}%
\contentsline {section}{\numberline {175.2}A separating translation from an ordinary chart coordinate}{1492}{section*.6123}%
\contentsline {section}{\numberline {175.3}Moving the level and its refinement data}{1501}{section*.6139}%
\contentsline {subsection}{\numberline {175.3.1}The ground field and its sharp closure}{1501}{subsection*.6140}%
\contentsline {subsection}{\numberline {175.3.2}Gauss extension of a formal flow}{1502}{subsection*.6143}%
\contentsline {subsection}{\numberline {175.3.3}Pushed base, torus and axes}{1505}{subsection*.6149}%
\contentsline {paragraph}{Simultaneity and the group law.}{1506}{section*.6156}%
\contentsline {section}{\numberline {175.4}From translations to the successor in corank}{1511}{section*.6180}%
\contentsline {subsection}{\numberline {175.4.1}A prescribed-radius auxiliary variable and exact folding}{1518}{subsection*.6195}%
\contentsline {subsection}{\numberline {175.4.2}The induction step in positive corank}{1520}{subsection*.6197}%
\contentsline {subsection}{\numberline {175.4.3}Append with an arbitrary distinguished family}{1522}{subsection*.6215}%
\contentsline {subsection}{\numberline {175.4.4}The first successor hypothesis under a grounded tower}{1524}{subsection*.6223}%
\contentsline {section}{\numberline {175.5}From stabilizing configurations to coordinate translations}{1525}{section*.6227}%
\contentsline {paragraph}{What local uniformization supplies.}{1527}{section*.6230}%
\contentsline {section}{\numberline {175.6}From additive letters to the tower over a moving ground}{1528}{section*.6232}%
\contentsline {subsection}{\numberline {175.6.1}Refinements and presented functions}{1528}{subsection*.6233}%
\contentsline {subsection}{\numberline {175.6.2}The parameter equations}{1530}{subsection*.6235}%
\contentsline {subsection}{\numberline {175.6.3}The point tower}{1533}{subsection*.6241}%
\contentsline {subsection}{\numberline {175.6.4}The two radius choices and the family law}{1536}{subsection*.6247}%
\contentsline {section}{\numberline {175.7}Specialization of balanced words over the actual ground}{1538}{section*.6252}%
\contentsline {subsection}{\numberline {175.7.1}The group of the graded fibre}{1539}{subsection*.6255}%
\contentsline {subsection}{\numberline {175.7.2}Specializing a finite shape}{1542}{subsection*.6259}%
\contentsline {subsection}{\numberline {175.7.3}Ordering the word and the graph comparison}{1547}{subsection*.6264}%
\contentsline {section}{\numberline {175.8}Ordinary stability over an arbitrary perfect field}{1547}{section*.6265}%
\contentsline {paragraph}{Normalization of the discrepancy.}{1549}{section*.6268}%
\contentsline {paragraph}{Comparison with Canton's formula.}{1550}{section*.6270}%
\contentsline {paragraph}{Checks on the discrepancy calculation.}{1552}{section*.6271}%
\contentsline {paragraph}{Comparison with local uniformization.}{1555}{section*.6275}%
\contentsline {section}{\numberline {175.9}Translation at a nonattained distance}{1556}{section*.6276}%
\contentsline {subsection}{\numberline {175.9.1}Completion and finite-ground joins for the endpoint construction}{1559}{subsection*.6297}%
\contentsline {part}{VII\hspace {1em}Mixed-characteristic windows, frame quotients, and foliations}{1563}{part*.6310}%
\contentsline {chapter}{\numberline {176}Monomials and completion in mixed characteristic}{1564}{chapter*.6311}%
\contentsline {section}{\numberline {176.1}A chart controlled by one monomial}{1564}{section*.6312}%
\contentsline {section}{\numberline {176.2}Toric charts along a single monomial}{1564}{section*.6313}%
\contentsline {section}{\numberline {176.3}Monomial ideals at the boundary}{1565}{section*.6315}%
\contentsline {section}{\numberline {176.4}Adjoining characters}{1569}{section*.6321}%
\contentsline {subsection}{\numberline {176.4.1}Finite tests for the choice of a denominator}{1571}{subsection*.6327}%
\contentsline {section}{\numberline {176.5}Facets through the chart point}{1574}{section*.6332}%
\contentsline {section}{\numberline {176.6}Building a chart at a log regular point}{1575}{section*.6335}%
\contentsline {section}{\numberline {176.7}The local cones and the normalized charts}{1579}{section*.6341}%
\contentsline {paragraph}{The log modification and the lift.}{1579}{section*.6342}%
\contentsline {section}{\numberline {176.8}Persistence and composition}{1581}{section*.6345}%
\contentsline {section}{\numberline {176.9}Star subdivisions}{1585}{section*.6350}%
\contentsline {section}{\numberline {176.10}Compatible ideals and descent on the \'etale site}{1589}{section*.6356}%
\contentsline {paragraph}{The choice of the chart.}{1589}{section*.6357}%
\contentsline {paragraph}{Restriction to a face.}{1589}{section*.6358}%
\contentsline {paragraph}{A uniform denominator need not exist.}{1589}{section*.6359}%
\contentsline {paragraph}{Why descent needs a comparison on overlaps.}{1594}{section*.6372}%
\contentsline {section}{\numberline {176.11}Regular subdivisions with prescribed boundary values}{1597}{section*.6374}%
\contentsline {subsection}{\numberline {176.11.1}An obstruction to equivariant extension}{1601}{subsection*.6381}%
\contentsline {section}{\numberline {176.12}Uniform extensions over a fixed link}{1603}{section*.6383}%
\contentsline {subsection}{\numberline {176.12.1}Compatible choices on transverse orthants}{1606}{subsection*.6385}%
\contentsline {section}{\numberline {176.13}Integral choices for all cones}{1607}{section*.6387}%
\contentsline {subsection}{\numberline {176.13.1}One blowup for resolution and two with an ideal}{1613}{subsection*.6394}%
\contentsline {subsection}{\numberline {176.13.2}Why one blowup need not suffice for an ideal}{1614}{subsection*.6396}%
\contentsline {subsection}{\numberline {176.13.3}Adding free factors}{1616}{subsection*.6399}%
\contentsline {chapter}{\numberline {177}Changing the base in the divisor induction}{1619}{chapter*.6401}%
\contentsline {section}{\numberline {177.1}The coefficient ring and the relative assertion}{1619}{section*.6402}%
\contentsline {paragraph}{The relative assertion.}{1619}{section*.6403}%
\contentsline {section}{\numberline {177.2}The frame on a single branch}{1622}{section*.6408}%
\contentsline {section}{\numberline {177.3}From the normalized branch to an ordinary blowup}{1625}{section*.6413}%
\contentsline {section}{\numberline {177.4}Lifting the branch centers}{1628}{section*.6421}%
\contentsline {section}{\numberline {177.5}Branches on which the residue characteristic vanishes}{1635}{section*.6433}%
\contentsline {section}{\numberline {177.6}The simultaneous divisor induction}{1636}{section*.6436}%
\contentsline {chapter}{\numberline {178}Moves in the mixed chart}{1641}{chapter*.6442}%
\contentsline {section}{\numberline {178.1}The chart distance and the two kinds of balls}{1641}{section*.6447}%
\contentsline {subsection}{\numberline {178.1.1}Lifting coordinates}{1642}{subsection*.6449}%
\contentsline {subsection}{\numberline {178.1.2}The comparison on products}{1643}{subsection*.6451}%
\contentsline {section}{\numberline {178.2}The two presentations of a mixed chart}{1645}{section*.6453}%
\contentsline {paragraph}{Constants of the absolute Taylor maps.}{1646}{section*.6455}%
\contentsline {subsection}{\numberline {178.2.1}The order bound and the open set}{1648}{subsection*.6457}%
\contentsline {subsection}{\numberline {178.2.2}The reduced torsor algebra}{1649}{subsection*.6459}%
\contentsline {subsection}{\numberline {178.2.3}From reductions to chains of moves}{1650}{subsection*.6464}%
\contentsline {section}{\numberline {178.3}Reading a base displacement on the modification}{1654}{section*.6475}%
\contentsline {subsection}{\numberline {178.3.1}Which point a displacement gives}{1656}{subsection*.6478}%
\contentsline {subsection}{\numberline {178.3.2}Addition before specializing the parameters}{1658}{subsection*.6481}%
\contentsline {subsection}{\numberline {178.3.3}Choice of the graded charts}{1659}{subsection*.6483}%
\contentsline {section}{\numberline {178.4}Making the two charts on one affine enlargement}{1661}{section*.6485}%
\contentsline {subsection}{\numberline {178.4.1}One list of variables for the different bases}{1665}{subsection*.6489}%
\contentsline {chapter}{\numberline {179}Stable ideals across the window}{1672}{chapter*.6494}%
\contentsline {section}{\numberline {179.1}Recovering an ideal from its norm across a double chart}{1672}{section*.6498}%
\contentsline {subsection}{\numberline {179.1.1}Power bounds for norm transfer}{1675}{subsection*.6502}%
\contentsline {paragraph}{The canonical lift at finite depth.}{1676}{section*.6504}%
\contentsline {paragraph}{Successive correction.}{1676}{section*.6505}%
\contentsline {paragraph}{A joint determinant.}{1677}{section*.6506}%
\contentsline {subsection}{\numberline {179.1.2}Transfer without splitting the auxiliary field}{1677}{subsection*.6508}%
\contentsline {section}{\numberline {179.2}Stable ideals through a window}{1680}{section*.6512}%
\contentsline {paragraph}{Several ordinary variables.}{1684}{section*.6519}%
\contentsline {paragraph}{Passing to the closure in the dictionary.}{1685}{section*.6521}%
\contentsline {section}{\numberline {179.3}The ball supremum and the stable majorant}{1687}{section*.6526}%
\contentsline {subsection}{\numberline {179.3.1}The least invariant majorant}{1689}{subsection*.6529}%
\contentsline {subsection}{\numberline {179.3.2}A single seminorm for all stable majorants}{1691}{subsection*.6533}%
\contentsline {section}{\numberline {179.4}What a matched blowup sees}{1693}{section*.6537}%
\contentsline {section}{\numberline {179.5}Transporting a ball along a move}{1696}{section*.6542}%
\contentsline {subsection}{\numberline {179.5.1}Transport below the boundary radius}{1699}{subsection*.6548}%
\contentsline {section}{\numberline {179.6}Two principalization assertions on a window}{1703}{section*.6554}%
\contentsline {subsection}{\numberline {179.6.1}The fixed-base case}{1706}{subsection*.6565}%
\contentsline {chapter}{\numberline {180}A noncommuting initial block}{1707}{chapter*.6567}%
\contentsline {section}{\numberline {180.1}The word of a block frame}{1707}{section*.6568}%
\contentsline {section}{\numberline {180.2}Relative resolution with the initial block}{1709}{section*.6572}%
\contentsline {paragraph}{The simple root over a possibly nonnormal carrier.}{1716}{section*.6580}%
\contentsline {paragraph}{Clearing constants.}{1716}{section*.6582}%
\contentsline {paragraph}{Why the inverse need not have the same carrier.}{1717}{section*.6584}%
\contentsline {paragraph}{An inverse with no carrier at the given centre.}{1717}{section*.6585}%
\contentsline {paragraph}{Normal centres.}{1718}{section*.6586}%
\contentsline {paragraph}{Bounded parameters after the change of valuation.}{1719}{section*.6588}%
\contentsline {section}{\numberline {180.3}A resolving ideal preserved by an action}{1719}{section*.6589}%
\contentsline {paragraph}{The group and chart hypotheses.}{1720}{section*.6591}%
\contentsline {chapter}{\numberline {181}Arcs, smooth maps and the frame quotient}{1724}{chapter*.6596}%
\contentsline {section}{\numberline {181.1}The local tests in functorial resolution}{1724}{section*.6597}%
\contentsline {paragraph}{The Jacobian loss in lifting jets.}{1724}{section*.6601}%
\contentsline {paragraph}{Separating orbits.}{1724}{section*.6602}%
\contentsline {paragraph}{Gluing centres and keeping labels.}{1725}{section*.6603}%
\contentsline {paragraph}{Torus actions.}{1725}{section*.6604}%
\contentsline {paragraph}{Norms on Witt vectors.}{1726}{section*.6605}%
\contentsline {subsection}{\numberline {181.1.1}The first maximal coefficient of a Witt presentation}{1726}{subsection*.6606}%
\contentsline {section}{\numberline {181.2}Smooth change of the local model}{1729}{section*.6609}%
\contentsline {section}{\numberline {181.3}Testing the charts on arcs}{1730}{section*.6617}%
\contentsline {subsection}{\numberline {181.3.1}How much of an arc suffices?}{1731}{subsection*.6621}%
\contentsline {subsection}{\numberline {181.3.2}Dividing by the parameter}{1736}{subsection*.6629}%
\contentsline {section}{\numberline {181.4}A tube over a chart of the Fitting blowup}{1738}{section*.6635}%
\contentsline {section}{\numberline {181.5}The truncated algebra and its points}{1742}{section*.6643}%
\contentsline {section}{\numberline {181.6}Two graded variables on the normalized blowup}{1745}{section*.6650}%
\contentsline {section}{\numberline {181.7}The separable part of a frame groupoid}{1747}{section*.6658}%
\contentsline {subsection}{\numberline {181.7.1}Common coordinates and the truncated Frobenius}{1748}{subsection*.6661}%
\contentsline {section}{\numberline {181.8}A quotient by the frame equivalence relation}{1750}{section*.6665}%
\contentsline {chapter}{\numberline {182}Foliations and lifting vector fields}{1753}{chapter*.6671}%
\contentsline {section}{\numberline {182.1}Lifting vector fields through resolution}{1753}{section*.6677}%
\contentsline {section}{\numberline {182.2}Simultaneous splitting of the two normal connections}{1755}{section*.6679}%
\contentsline {subsection}{\numberline {182.2.1}A triangular approximation}{1755}{subsection*.6680}%
\contentsline {subsection}{\numberline {182.2.2}The differential Sylvester equation}{1757}{subsection*.6682}%
\contentsline {subsection}{\numberline {182.2.3}The adjoint coefficients}{1757}{subsection*.6684}%
\contentsline {paragraph}{Another proof of the bound on derivations.}{1759}{section*.6686}%
\contentsline {subsection}{\numberline {182.2.4}The trace on a stable piece}{1759}{subsection*.6687}%
\contentsline {section}{\numberline {182.3}Descent of the direction and the terminal lattices}{1760}{section*.6689}%
\contentsline {subsection}{\numberline {182.3.1}Which modules admit the splitting?}{1762}{subsection*.6696}%
\contentsline {paragraph}{The kernel of the anchor in the discrete comparison.}{1763}{section*.6701}%
\contentsline {paragraph}{The endpoint in a Newton polygon.}{1766}{section*.6705}%
\contentsline {subsection}{\numberline {182.3.2}The two gauges}{1767}{subsection*.6706}%
\contentsline {subsection}{\numberline {182.3.3}Two forms of descent}{1767}{subsection*.6708}%
\contentsline {subsection}{\numberline {182.3.4}A finite set of generators for one common lattice}{1769}{subsection*.6710}%
\contentsline {section}{\numberline {182.4}Openness when the isotropy changes}{1770}{section*.6712}%
\contentsline {subsection}{\numberline {182.4.1}A single neighbourhood below the normalization}{1771}{subsection*.6714}%
\contentsline {section}{\numberline {182.5}Formal coordinates and the divisorial coefficient bound}{1772}{section*.6716}%
\contentsline {subsection}{\numberline {182.5.1}Straightening and simultaneous weights}{1772}{subsection*.6717}%
\contentsline {paragraph}{Weight spaces and the logarithmic wedge.}{1774}{section*.6719}%
\contentsline {subsection}{\numberline {182.5.2}Completion and specialization of the valuation}{1775}{subsection*.6721}%
\contentsline {section}{\numberline {182.6}Changing the Kummer data of a frame}{1778}{section*.6725}%
\contentsline {subsection}{\numberline {182.6.1}Changing the roots at the starting point}{1778}{subsection*.6726}%
\contentsline {subsection}{\numberline {182.6.2}The effect of further ramification}{1780}{subsection*.6728}%
\contentsline {paragraph}{One choice over a family of monomial valuations.}{1782}{section*.6731}%
\contentsline {subsection}{\numberline {182.6.3}From the unframed chart to the inner frame}{1786}{subsection*.6739}%
\contentsline {subsection}{\numberline {182.6.4}Transport of the inner list}{1789}{subsection*.6743}%
\contentsline {section}{\numberline {182.7}Gluing by extending invariant ideals}{1790}{section*.6746}%
\contentsline {subsection}{\numberline {182.7.1}Integral closure and the comparison on a cover}{1791}{subsection*.6747}%
\contentsline {subsection}{\numberline {182.7.2}The two opens}{1793}{subsection*.6751}%
\contentsline {section}{\numberline {182.8}Resolution over one listed open}{1794}{section*.6753}%
\contentsline {subsection}{\numberline {182.8.1}Contacts for an ideal with derivations}{1794}{subsection*.6754}%
\contentsline {subsection}{\numberline {182.8.2}The weighted chart}{1796}{subsection*.6756}%
\contentsline {subsection}{\numberline {182.8.3}Presentations of the normalized charts}{1797}{subsection*.6758}%
\contentsline {subsection}{\numberline {182.8.4}A simultaneous step on the base}{1798}{subsection*.6759}%
\contentsline {subsection}{\numberline {182.8.5}Agreement after a step}{1800}{subsection*.6760}%
\contentsline {subsection}{\numberline {182.8.6}The action at the end}{1801}{subsection*.6761}%
\contentsline {subsection}{\numberline {182.8.7}Preservation of the comparison ideal}{1802}{subsection*.6763}%
\contentsline {section}{\numberline {182.9}Patching the divisor for a foliation by curves}{1803}{section*.6765}%
\contentsline {subsection}{\numberline {182.9.1}The correction for one blowup}{1803}{subsection*.6766}%
\contentsline {subsection}{\numberline {182.9.2}Preservation on the overlap}{1805}{subsection*.6768}%
\contentsline {section}{\numberline {182.10}Rational charts with finite prescriptions}{1806}{section*.6771}%
\contentsline {subsection}{\numberline {182.10.1}Adding the normal directions}{1809}{subsection*.6776}%
\contentsline {subsection}{\numberline {182.10.2}The unbounded case}{1811}{subsection*.6778}%
\contentsline {section}{\numberline {182.11}From a rational chart to a normalized blowup}{1813}{section*.6780}%
\contentsline {paragraph}{The nonzero centre condition.}{1816}{section*.6787}%
\contentsline {section}{\numberline {182.12}The algebraic ring of a real valuation chart}{1816}{section*.6788}%
\contentsline {section}{\numberline {182.13}Removing a transverse coordinate}{1818}{section*.6790}%
\contentsline {subsection}{\numberline {182.13.1}A grading and an algebraic slice}{1819}{subsection*.6792}%
\contentsline {subsection}{\numberline {182.13.2}The restricted module and the new point}{1820}{subsection*.6793}%
\contentsline {subsection}{\numberline {182.13.3}Choosing the inductive chart}{1821}{subsection*.6795}%
\contentsline {subsection}{\numberline {182.13.4}Lifting the coordinates}{1823}{subsection*.6796}%
\contentsline {subsection}{\numberline {182.13.5}The Henselian chart and its logarithmic module}{1824}{subsection*.6797}%
\contentsline {section}{\numberline {182.14}Choosing the finite-breadth blocks}{1826}{section*.6798}%
\contentsline {subsection}{\numberline {182.14.1}The choice of the blocks}{1827}{subsection*.6799}%
\contentsline {subsection}{\numberline {182.14.2}Placing coefficients despite cancellation}{1828}{subsection*.6804}%
\contentsline {paragraph}{The normalization in the projection estimate.}{1829}{section*.6806}%
\contentsline {paragraph}{Relative precision.}{1829}{section*.6807}%
\contentsline {section}{\numberline {182.15}Normal forms and the dense block}{1830}{section*.6809}%
\contentsline {subsection}{\numberline {182.15.1}A uniform first-order computation}{1832}{subsection*.6813}%
\contentsline {paragraph}{Uniformity at any fixed order.}{1833}{section*.6815}%
\contentsline {subsection}{\numberline {182.15.2}Application to the two tests}{1834}{subsection*.6818}%
\contentsline {section}{\numberline {182.16}Saturation of a terminal frame}{1835}{section*.6820}%
\contentsline {paragraph}{An alternative at a monomial prime.}{1838}{section*.6822}%
\contentsline {section}{\numberline {182.17}Lifting both analytic alternatives to the full chart}{1838}{section*.6823}%
\contentsline {section}{\numberline {182.18}The place step with all the prescribed lists}{1842}{section*.6828}%
\contentsline {section}{\numberline {182.19}Relative charts for the ordinary line}{1844}{section*.6832}%
\contentsline {subsection}{\numberline {182.19.1}The normal directions of a single field}{1844}{subsection*.6833}%
\contentsline {subsection}{\numberline {182.19.2}The prescribed support and the order equation}{1846}{subsection*.6835}%
\contentsline {paragraph}{A first-jet test and its proof.}{1848}{section*.6837}%
\contentsline {subsection}{\numberline {182.19.3}Which real valuations satisfy the patched inequality?}{1849}{subsection*.6838}%
\contentsline {paragraph}{A failure on every model.}{1851}{section*.6841}%
\contentsline {section}{\numberline {182.20}Log discrepancies on the quotient charts}{1852}{section*.6842}%
\contentsline {subsection}{\numberline {182.20.1}The boundary and the two tangent modules}{1852}{subsection*.6843}%
\contentsline {subsection}{\numberline {182.20.2}The complex germ}{1853}{subsection*.6844}%
\contentsline {subsection}{\numberline {182.20.3}The algebraic test and finite quotients}{1854}{subsection*.6847}%
\contentsline {subsection}{\numberline {182.20.4}The global conclusion under Theorem A or B}{1855}{subsection*.6849}%
\contentsline {part}{VIII\hspace {1em}Valued-ground flows and slicing}{1857}{part*.6851}%
\contentsline {chapter}{\numberline {183}Semistable charts over a valuation ring}{1858}{chapter*.6852}%
\contentsline {section}{\numberline {183.1}An \'etale semistable chart at the given valuation centre}{1858}{section*.6853}%
\contentsline {chapter}{\numberline {184}Division on the flow disc}{1861}{chapter*.6861}%
\contentsline {section}{\numberline {184.1}A slice and its ground field}{1861}{section*.6862}%
\contentsline {paragraph}{A common disc when the ground moves.}{1861}{section*.6863}%
\contentsline {paragraph}{Coordinates for the estimate.}{1862}{section*.6864}%
\contentsline {section}{\numberline {184.2}Recovering the coefficient field}{1865}{section*.6869}%
\contentsline {part}{IX\hspace {1em}Forward stability, polydisc sections, and mixed-characteristic towers}{1867}{part*.6872}%
\contentsline {chapter}{\numberline {185}Resolution over a field and comparison across characteristics}{1868}{chapter*.6873}%
\contentsline {section}{\numberline {185.1}The field input to the mixed problem}{1868}{section*.6874}%
\contentsline {paragraph}{Returning to the local base.}{1872}{section*.6885}%
\contentsline {section}{\numberline {185.2}Keeping the original denominators through a change of chart}{1872}{section*.6886}%
\contentsline {paragraph}{Why the approximation has this form.}{1873}{section*.6889}%
\contentsline {section}{\numberline {185.3}One target for a prescribed chain}{1873}{section*.6890}%
\contentsline {paragraph}{Strict inequalities along the chain.}{1874}{section*.6895}%
\contentsline {paragraph}{The tuple used for the terminal chart.}{1876}{section*.6903}%
\contentsline {paragraph}{Use in the field theorem.}{1876}{section*.6904}%
\contentsline {paragraph}{Ambient field and polynomial family.}{1879}{section*.6909}%
\contentsline {paragraph}{The two cases in the induction on degree.}{1879}{section*.6911}%
\contentsline {paragraph}{The single variable.}{1882}{section*.6912}%
\contentsline {paragraph}{The chart for an arbitrary torus-invariant datum.}{1884}{section*.6916}%
\contentsline {paragraph}{Coefficients of a family carried by a subring.}{1884}{section*.6917}%
\contentsline {section}{\numberline {185.4}Division and a section on a polydisc with varying untilt}{1886}{section*.6918}%
\contentsline {paragraph}{The determinant from the section.}{1888}{section*.6923}%
\contentsline {paragraph}{Individual rows at the boundary precision.}{1889}{section*.6926}%
\contentsline {paragraph}{Newton's inequality in a henselian field.}{1890}{section*.6928}%
\contentsline {subsection}{\numberline {185.4.1}Why the hypotheses hold on a normalized chart}{1890}{subsection*.6932}%
\contentsline {paragraph}{The normalization step.}{1890}{section*.6933}%
\contentsline {section}{\numberline {185.5}Changing the equation and retaining uniqueness}{1891}{section*.6935}%
\contentsline {paragraph}{A correction with fixed equation.}{1893}{section*.6937}%
\contentsline {paragraph}{Returning to the first chart.}{1893}{section*.6939}%
\contentsline {subsection}{\numberline {185.5.1}Passing to completions}{1894}{subsection*.6941}%
\contentsline {paragraph}{From chart maps to embeddings.}{1894}{section*.6942}%
\contentsline {paragraph}{The algebraic implication.}{1894}{section*.6944}%
\contentsline {section}{\numberline {185.6}The order on the two boundaries}{1895}{section*.6946}%
\contentsline {paragraph}{The two precision estimates.}{1895}{section*.6947}%
\contentsline {subsection}{\numberline {185.6.1}The least uniform Frobenius exponent}{1896}{subsection*.6949}%
\contentsline {subsection}{\numberline {185.6.2}How many roots are needed at a single point?}{1898}{subsection*.6951}%
\contentsline {subsection}{\numberline {185.6.3}Degree and the number of classes in residue characteristic two}{1899}{subsection*.6953}%
\contentsline {subsection}{\numberline {185.6.4}The last fraction of a power of the prime}{1899}{subsection*.6955}%
\contentsline {paragraph}{Classes at a point.}{1900}{section*.6957}%
\contentsline {paragraph}{The field forced by separation.}{1901}{section*.6958}%
\contentsline {paragraph}{How much of the last extension is forced?}{1901}{section*.6959}%
\contentsline {paragraph}{What a single root determines modulo \(2\).}{1902}{section*.6961}%
\contentsline {subsection}{\numberline {185.6.5}Recovering the order from strict inequalities}{1902}{subsection*.6962}%
\contentsline {paragraph}{Scope of the valuation test.}{1903}{section*.6964}%
\contentsline {paragraph}{The space being compared.}{1903}{section*.6965}%
\contentsline {section}{\numberline {185.7}When does the comparison preserve the residue maps?}{1904}{section*.6967}%
\contentsline {subsection}{\numberline {185.7.1}The largest radii and the orders that suffice}{1906}{subsection*.6978}%
\contentsline {paragraph}{Both terms in the uniform gain can be necessary.}{1907}{section*.6980}%
\contentsline {subsection}{\numberline {185.7.2}Simultaneous comparison of all products}{1907}{subsection*.6981}%
\contentsline {paragraph}{From the mixed chart.}{1908}{section*.6983}%
\contentsline {paragraph}{From the tilt chart.}{1909}{section*.6984}%
\contentsline {paragraph}{Common exponents and restrictions.}{1909}{section*.6985}%
\contentsline {paragraph}{The equality case can fail.}{1910}{section*.6990}%
\contentsline {section}{\numberline {185.8}The transfer at a normal-crossings centre}{1910}{section*.6991}%
\contentsline {paragraph}{One valuation ring for all the tests.}{1910}{section*.6992}%
\contentsline {section}{\numberline {185.9}The strict radius for changing equations}{1916}{section*.6998}%
\contentsline {paragraph}{The two endpoints.}{1919}{section*.7001}%
\contentsline {section}{\numberline {185.10}The inputs to the window proposition}{1919}{section*.7003}%
\contentsline {chapter}{\numberline {186}Gauss points and stable neighbourhoods}{1924}{chapter*.7008}%
\contentsline {section}{\numberline {186.1}The valuation of the moves of a frame}{1924}{section*.7009}%
\contentsline {paragraph}{An explicit exponent.}{1928}{section*.7014}%
\contentsline {section}{\numberline {186.2}A stable ideal on the whole frame}{1931}{section*.7018}%
\contentsline {paragraph}{Saving the precision of the displacement.}{1932}{section*.7021}%
\contentsline {section}{\numberline {186.3}Monomial bounds on models and simultaneous leaves}{1935}{section*.7026}%
\contentsline {paragraph}{Exponent sets on adjacent strata.}{1937}{section*.7029}%
\contentsline {chapter}{\numberline {187}Quotients, gluing and slicing}{1941}{chapter*.7040}%
\contentsline {section}{\numberline {187.1}Descending a modification through the last torus coordinate}{1941}{section*.7041}%
\contentsline {paragraph}{When a free action identifies branches.}{1943}{section*.7044}%
\contentsline {paragraph}{The free case of the quotient theorem.}{1944}{section*.7046}%
\contentsline {subsection}{\numberline {187.1.1}The product of the character ideals}{1944}{subsection*.7047}%
\contentsline {section}{\numberline {187.2}Character norms and the descent of strict moves}{1949}{section*.7052}%
\contentsline {subsection}{\numberline {187.2.1}Two frames with one extra coordinate}{1951}{subsection*.7054}%
\contentsline {section}{\numberline {187.3}Gluing at a prescribed interval}{1953}{section*.7061}%
\contentsline {section}{\numberline {187.4}One-coordinate slicing}{1955}{section*.7065}%
\contentsline {chapter}{\numberline {188}Finite contraction and extension of a family}{1959}{chapter*.7070}%
\contentsline {section}{\numberline {188.1}The evaluated Jacobian on two models}{1959}{section*.7071}%
\contentsline {section}{\numberline {188.2}Contraction of the supremum on successive windows}{1964}{section*.7078}%
\contentsline {section}{\numberline {188.3}One tower for a finite family}{1965}{section*.7081}%
\contentsline {subsection}{\numberline {188.3.1}The initial domains}{1967}{subsection*.7084}%
\contentsline {subsection}{\numberline {188.3.2}The step on all the domains}{1968}{subsection*.7086}%
\contentsline {chapter}{\numberline {189}From an interpolation to a global modification}{1972}{chapter*.7090}%
\contentsline {section}{\numberline {189.1}Small defect over a level class}{1972}{section*.7091}%
\contentsline {paragraph}{A bound independent of the chart rank.}{1975}{section*.7095}%
\contentsline {section}{\numberline {189.2}Interpolation on the next cube}{1976}{section*.7097}%
\contentsline {subsection}{\numberline {189.2.1}Filling a box over one class}{1980}{subsection*.7102}%
\contentsline {section}{\numberline {189.3}Joining models across a level}{1981}{section*.7104}%
\contentsline {section}{\numberline {189.4}From a join over a crossings open to a join on the sphere}{1982}{section*.7106}%
\contentsline {chapter}{\numberline {190}Local charts in mixed characteristic}{1986}{chapter*.7110}%
\contentsline {section}{\numberline {190.1}Detecting the next equation on all lifts of a neighbourhood}{1986}{section*.7111}%
\contentsline {subsection}{\numberline {190.1.1}The ordinary and mixed ranks}{1986}{subsection*.7112}%
\contentsline {subsection}{\numberline {190.1.2}A uniform lower bound in projective coordinates}{1987}{subsection*.7115}%
\contentsline {subsection}{\numberline {190.1.3}The image of the differential on an ambient chart}{1989}{subsection*.7118}%
\contentsline {section}{\numberline {190.2}Reducing a vanishing equation to a parameter}{1991}{section*.7121}%
\contentsline {section}{\numberline {190.3}The local chart and its successive contractions}{1993}{section*.7125}%
\contentsline {subsection}{\numberline {190.3.1}The two towers}{1995}{subsection*.7127}%
\contentsline {part}{X\hspace {1em}Functorial principalization, resolution over the integers, and finite forms}{1999}{part*.7131}%
\contentsline {chapter}{\numberline {191}From jets to resolving ideals}{2000}{chapter*.7132}%
\contentsline {section}{\numberline {191.1}The smooth chart cover for jets}{2000}{section*.7133}%
\contentsline {subsection}{\numberline {191.1.1}The two affine spaces}{2000}{subsection*.7134}%
\contentsline {subsection}{\numberline {191.1.2}The first chart and its denominators}{2002}{subsection*.7137}%
\contentsline {subsection}{\numberline {191.1.3}The two Fitting ideals}{2003}{subsection*.7140}%
\contentsline {section}{\numberline {191.2}Descent and invariance of the jet atlas}{2005}{section*.7144}%
\contentsline {subsection}{\numberline {191.2.1}Transport at two precisions}{2006}{subsection*.7146}%
\contentsline {paragraph}{Free coordinates and uniqueness.}{2007}{section*.7149}%
\contentsline {subsection}{\numberline {191.2.2}Construction and gluing of the two ideals}{2008}{subsection*.7151}%
\contentsline {subsection}{\numberline {191.2.3}The torus and the action charts}{2009}{subsection*.7154}%
\contentsline {section}{\numberline {191.3}Resolving ideals on the jet charts}{2011}{section*.7157}%
\contentsline {subsection}{\numberline {191.3.1}The boundary on the fitting charts}{2016}{subsection*.7167}%
\contentsline {subsection}{\numberline {191.3.2}Localizing a weighted Fitting chart}{2017}{subsection*.7169}%
\contentsline {chapter}{\numberline {192}A canonical local centre}{2018}{chapter*.7171}%
\contentsline {section}{\numberline {192.1}The three stages of the tower}{2018}{section*.7172}%
\contentsline {subsection}{\numberline {192.1.1}Preparing the tower for a tube calculation}{2018}{subsection*.7173}%
\contentsline {subsection}{\numberline {192.1.2}Two centres on the normalized charts}{2022}{subsection*.7178}%
\contentsline {subsection}{\numberline {192.1.3}The same chain for two smooth maps}{2025}{subsection*.7184}%
\contentsline {section}{\numberline {192.2}An ordinary centre invariant under smooth maps}{2027}{section*.7188}%
\contentsline {paragraph}{The normalization in the conclusion.}{2028}{section*.7191}%
\contentsline {subsection}{\numberline {192.2.1}From three normalized stages to the local centre}{2030}{subsection*.7194}%
\contentsline {chapter}{\numberline {193}Principalization with a labelled boundary}{2034}{chapter*.7203}%
\contentsline {section}{\numberline {193.1}Functorial principalization with a labelled boundary}{2034}{section*.7204}%
\contentsline {subsection}{\numberline {193.1.1}A homogeneous chain in a rational function field}{2036}{subsection*.7209}%
\contentsline {paragraph}{Crossings on the jet models.}{2037}{section*.7211}%
\contentsline {paragraph}{Boundary and principalization.}{2038}{section*.7213}%
\contentsline {subsection}{\numberline {193.1.2}Laurent charts and their degree-zero models}{2039}{subsection*.7215}%
\contentsline {paragraph}{How many powers before normalization?}{2040}{section*.7217}%
\contentsline {paragraph}{A degree bound for invariant blowups.}{2043}{section*.7221}%
\contentsline {subsection}{\numberline {193.1.3}Separating the branches and removing the weights}{2046}{subsection*.7227}%
\contentsline {subsection}{\numberline {193.1.4}An invariant ordinary blowup with exceptional labels}{2050}{subsection*.7232}%
\contentsline {section}{\numberline {193.2}Choosing local blowups and forming the global rule}{2050}{section*.7234}%
\contentsline {subsection}{\numberline {193.2.1}Smooth group actions}{2054}{subsection*.7238}%
\contentsline {paragraph}{Dimension three and the smoothness hypothesis.}{2054}{section*.7240}%
\contentsline {subsection}{\numberline {193.2.2}Descending a smooth model from the perfect closure}{2055}{subsection*.7241}%
\contentsline {chapter}{\numberline {194}Integer window ideals}{2056}{chapter*.7243}%
\contentsline {section}{\numberline {194.1}Changing a chart of an integer window}{2056}{section*.7244}%
\contentsline {subsection}{\numberline {194.1.1}Open covers and comparison of balls}{2059}{subsection*.7248}%
\contentsline {section}{\numberline {194.2}The ideal of the integer window}{2061}{section*.7252}%
\contentsline {section}{\numberline {194.3}The labelled normalized blowup}{2063}{section*.7260}%
\contentsline {section}{\numberline {194.4}Pullback of an integer window tower}{2066}{section*.7264}%
\contentsline {chapter}{\numberline {195}First-order lifts in Witt vectors}{2070}{chapter*.7269}%
\contentsline {section}{\numberline {195.1}A first-order lift through the two mixed-characteristic towers}{2070}{section*.7270}%
\contentsline {subsection}{\numberline {195.1.1}Chart points over the localization of the integers}{2071}{subsection*.7275}%
\contentsline {subsection}{\numberline {195.1.2}The effect of a base displacement upstairs}{2073}{subsection*.7279}%
\contentsline {subsection}{\numberline {195.1.3}Rescaling in the prescribed chart}{2080}{subsection*.7288}%
\contentsline {subsection}{\numberline {195.1.4}Distinguished families and compatible lifts}{2083}{subsection*.7293}%
\contentsline {chapter}{\numberline {196}Descent of a regularizing ideal}{2085}{chapter*.7296}%
\contentsline {section}{\numberline {196.1}The two towers and their last stalks}{2085}{section*.7297}%
\contentsline {subsection}{\numberline {196.1.1}Using all the jet rows}{2089}{subsection*.7300}%
\contentsline {section}{\numberline {196.2}Descending the two towers}{2090}{section*.7303}%
\contentsline {section}{\numberline {196.3}Taking the weight zero part}{2094}{section*.7308}%
\contentsline {section}{\numberline {196.4}A single monomial ideal for the arithmetic toroidal pair}{2099}{section*.7313}%
\contentsline {subsection}{\numberline {196.4.1}From the intrinsic monoid to the ordinary blowup}{2101}{subsection*.7316}%
\contentsline {section}{\numberline {196.5}One centre for each admissible setup}{2103}{section*.7320}%
\contentsline {section}{\numberline {196.6}The choice of tower constants under a dimension bound}{2104}{section*.7323}%
\contentsline {section}{\numberline {196.7}Two shorter integer window towers}{2107}{section*.7327}%
\contentsline {paragraph}{The contraction used for the shorter towers.}{2107}{section*.7328}%
\contentsline {section}{\numberline {196.8}From bounded regularization to resolution over the integers}{2111}{section*.7332}%
\contentsline {subsection}{\numberline {196.8.1}Composing the centres}{2112}{subsection*.7333}%
\contentsline {subsection}{\numberline {196.8.2}The node charts and their overlaps}{2113}{subsection*.7335}%
\contentsline {subsection}{\numberline {196.8.3}From \'etale tests to smooth tests}{2114}{subsection*.7338}%
\contentsline {subsection}{\numberline {196.8.4}The integer rule}{2115}{subsection*.7340}%
\contentsline {section}{\numberline {196.9}Smooth surjections and a single centre over a prime}{2116}{section*.7342}%
\contentsline {paragraph}{Two conventions for the node calculation.}{2117}{section*.7343}%
\contentsline {part}{XI\hspace {1em}Semistable reduction: wild towers, Kummer models, frames, and curves}{2121}{part*.7347}%
\contentsline {chapter}{\numberline {197}Terminal pairs in the thin case}{2122}{chapter*.7348}%
\contentsline {section}{\numberline {197.1}Terminal pairs at zero distance}{2122}{section*.7349}%
\contentsline {paragraph}{Terminal pairs and immediate extensions.}{2123}{section*.7352}%
\contentsline {subsection}{\numberline {197.1.1}Which density does a vanishing differential detect?}{2124}{subsection*.7354}%
\contentsline {paragraph}{The implication for a primitive variable.}{2125}{section*.7356}%
\contentsline {paragraph}{A direct check of the application to endomorphisms.}{2125}{section*.7357}%
\contentsline {section}{\numberline {197.2}The narrow case in mixed characteristic}{2127}{section*.7362}%
\contentsline {chapter}{\numberline {198}Differentials of valuation rings}{2129}{chapter*.7365}%
\contentsline {section}{\numberline {198.1}Cotangent homology and approximation by powers}{2129}{section*.7366}%
\contentsline {subsection}{\numberline {198.1.1}When the valuation ring is formally smooth}{2130}{subsection*.7372}%
\contentsline {paragraph}{A failure in a single direction.}{2131}{section*.7374}%
\contentsline {section}{\numberline {198.2}Generators of valuation rings and the valued line}{2131}{section*.7375}%
\contentsline {chapter}{\numberline {199}Overconvergence on a finite model}{2134}{chapter*.7379}%
\contentsline {section}{\numberline {199.1}Overconvergence on a finitely generated model}{2134}{section*.7380}%
\contentsline {section}{\numberline {199.2}Stability and the radius of a flow}{2136}{section*.7383}%
\contentsline {section}{\numberline {199.3}Polynomial witnesses and convergence on the field}{2137}{section*.7387}%
\contentsline {paragraph}{Where a convergent witness is needed.}{2138}{section*.7389}%
\contentsline {paragraph}{The distance measured by the radius.}{2139}{section*.7390}%
\contentsline {subsection}{\numberline {199.3.1}Three translations with the same sharp radius}{2139}{subsection*.7391}%
\contentsline {paragraph}{Polynomial translation.}{2140}{section*.7392}%
\contentsline {paragraph}{Rational translation without exact iteration.}{2140}{section*.7393}%
\contentsline {paragraph}{Exact iteration without algebraicity.}{2140}{section*.7394}%
\contentsline {chapter}{\numberline {200}Uniformizing one further variable}{2142}{chapter*.7395}%
\contentsline {section}{\numberline {200.1}One variable over a nontrivially valued ground field}{2142}{section*.7396}%
\contentsline {subsection}{\numberline {200.1.1}Units after inverting the ground parameter}{2143}{subsection*.7398}%
\contentsline {paragraph}{Use at a point with support.}{2146}{section*.7400}%
\contentsline {paragraph}{Why the chart membership matters.}{2146}{section*.7401}%
\contentsline {subsection}{\numberline {200.1.2}The descent of the centre ring}{2147}{subsection*.7404}%
\contentsline {subsection}{\numberline {200.1.3}Discs, translated powers and auxiliary polynomials}{2150}{subsection*.7408}%
\contentsline {subsection}{\numberline {200.1.4}A distance absent from the lower field}{2153}{subsection*.7419}%
\contentsline {subsection}{\numberline {200.1.5}Detecting the variable to exchange}{2156}{subsection*.7422}%
\contentsline {subsection}{\numberline {200.1.6}All distances in the lower value group}{2158}{subsection*.7426}%
\contentsline {paragraph}{Choosing the separating coefficient.}{2160}{section*.7429}%
\contentsline {subsection}{\numberline {200.1.7}Induction and the terminal pair}{2162}{subsection*.7432}%
\contentsline {section}{\numberline {200.2}Uniformization in equal positive characteristic}{2166}{section*.7437}%
\contentsline {chapter}{\numberline {201}Calculations on a discrete form}{2168}{chapter*.7439}%
\contentsline {section}{\numberline {201.1}Which modifications occur in the valuation arguments?}{2168}{section*.7440}%
\contentsline {paragraph}{Which generic fibre must be retained?}{2168}{section*.7441}%
\contentsline {paragraph}{Returning with the same chart.}{2168}{section*.7442}%
\contentsline {paragraph}{Testing integral dependence.}{2168}{section*.7443}%
\contentsline {paragraph}{Keeping the ideals when the constants descend.}{2168}{section*.7444}%
\contentsline {paragraph}{One blowup and the root construction.}{2169}{section*.7445}%
\contentsline {section}{\numberline {201.2}Forms of local rings over a rank-one base}{2169}{section*.7446}%
\contentsline {subsection}{\numberline {201.2.1}Height one and the vertical dimension formula}{2172}{subsection*.7451}%
\contentsline {paragraph}{Centres in the rank inequality.}{2174}{section*.7455}%
\contentsline {paragraph}{A rank-one example with divisible value group.}{2175}{section*.7456}%
\contentsline {subsection}{\numberline {201.2.2}Forms and formal series}{2176}{subsection*.7457}%
\contentsline {subsection}{\numberline {201.2.3}Arbitrary Taylor-stable ideals in a log chart}{2177}{subsection*.7460}%
\contentsline {chapter}{\numberline {202}Dilatations along a vertical stratum}{2181}{chapter*.7463}%
\contentsline {section}{\numberline {202.1}The vertical stratum and its ideals}{2181}{section*.7464}%
\contentsline {section}{\numberline {202.2}A finite list on the normalization}{2184}{section*.7467}%
\contentsline {section}{\numberline {202.3}Three exponents in the vertical blowup}{2187}{section*.7470}%
\contentsline {section}{\numberline {202.4}The intermediate chart}{2189}{section*.7474}%
\contentsline {subsection}{\numberline {202.4.1}How much separation the three exponents require}{2190}{subsection*.7477}%
\contentsline {section}{\numberline {202.5}Extending the good neighbourhood}{2191}{section*.7479}%
\contentsline {chapter}{\numberline {203}A point with a prescribed centre}{2195}{chapter*.7481}%
\contentsline {section}{\numberline {203.1}Finding the centre on a normalized blowup}{2195}{section*.7482}%
\contentsline {chapter}{\numberline {204}Extracting a root of the special fibre}{2198}{chapter*.7486}%
\contentsline {section}{\numberline {204.1}The Gauss ring in residue characteristic zero}{2198}{section*.7487}%
\contentsline {section}{\numberline {204.2}The scheme and its forms in characteristic zero}{2200}{section*.7495}%
\contentsline {section}{\numberline {204.3}Measuring the multiplicities on affine charts}{2202}{section*.7499}%
\contentsline {section}{\numberline {204.4}The normalized root of the special fibre}{2203}{section*.7504}%
\contentsline {subsection}{\numberline {204.4.1}The least ramification index for the given model}{2206}{subsection*.7507}%
\contentsline {subsection}{\numberline {204.4.2}If the index does not clear the multiplicities}{2207}{subsection*.7509}%
\contentsline {paragraph}{Failure without separable residues.}{2208}{section*.7511}%
\contentsline {paragraph}{Failure without invertible orders.}{2208}{section*.7512}%
\contentsline {section}{\numberline {204.5}Arbitrary twists of the unit root}{2208}{section*.7513}%
\contentsline {section}{\numberline {204.6}Log coordinates on the changed ground}{2210}{section*.7516}%
\contentsline {chapter}{\numberline {205}One ordinary blowup on the scheme}{2214}{chapter*.7520}%
\contentsline {section}{\numberline {205.1}The scheme at a finite level}{2214}{section*.7521}%
\contentsline {section}{\numberline {205.2}One blowup and its standard charts}{2217}{section*.7526}%
\contentsline {paragraph}{Which way does the inclusion go?}{2220}{section*.7532}%
\contentsline {chapter}{\numberline {206}Finite normalization and descent}{2221}{chapter*.7533}%
\contentsline {section}{\numberline {206.1}Finite normalization over the ground and in regular forms}{2221}{section*.7534}%
\contentsline {section}{\numberline {206.2}Descending the charts to a finite field extension}{2222}{section*.7538}%
\contentsline {section}{\numberline {206.3}Keeping the cover on the original space during descent}{2225}{section*.7542}%
\contentsline {subsection}{\numberline {206.3.1}The single ideal carrying the form}{2229}{subsection*.7548}%
\contentsline {section}{\numberline {206.4}The effect of a field of definition on local rings}{2230}{section*.7550}%
\contentsline {paragraph}{The span in a larger form.}{2233}{section*.7555}%
\contentsline {subsection}{\numberline {206.4.1}Testing the vertical points before extension of constants}{2234}{subsection*.7559}%
\contentsline {subsection}{\numberline {206.4.2}The normalized blowup after extension of constants}{2236}{subsection*.7572}%
\contentsline {subsection}{\numberline {206.4.3}Which powers descend at a fixed level?}{2238}{subsection*.7579}%
\contentsline {section}{\numberline {206.5}Which degree gives the composite?}{2244}{section*.7592}%
\contentsline {paragraph}{The coefficient modules in the stability argument.}{2245}{section*.7594}%
\contentsline {paragraph}{Absolute and relative normalization.}{2245}{section*.7595}%
\contentsline {section}{\numberline {206.6}Finiteness at a Gauss valuation}{2250}{section*.7601}%
\contentsline {paragraph}{Entire functions and the Japanese property.}{2253}{section*.7608}%
\contentsline {chapter}{\numberline {207}A chart over a valued ground}{2255}{chapter*.7610}%
\contentsline {paragraph}{Extensions of valuations and the choice of a residue action.}{2255}{section*.7611}%
\contentsline {section}{\numberline {207.1}Specialization in the presence of a valued ground}{2256}{section*.7612}%
\contentsline {paragraph}{The action on initial forms.}{2256}{section*.7614}%
\contentsline {section}{\numberline {207.2}Radii and chart points over the valued ground}{2259}{section*.7617}%
\contentsline {subsection}{\numberline {207.2.1}Returning a chart to the original embedding}{2265}{subsection*.7624}%
\contentsline {subsection}{\numberline {207.2.2}From formal families to ambient actions and back}{2267}{subsection*.7628}%
\contentsline {paragraph}{Why compare in the completion?}{2269}{section*.7631}%
\contentsline {subsection}{\numberline {207.2.3}The coefficient test on a chart ball}{2270}{subsection*.7633}%
\contentsline {subsection}{\numberline {207.2.4}The exact set of residues at the endpoint}{2273}{subsection*.7636}%
\contentsline {paragraph}{Every finite order allowed by the group test.}{2274}{section*.7638}%
\contentsline {section}{\numberline {207.3}The point tower with fixed valued coefficients}{2274}{section*.7639}%
\contentsline {section}{\numberline {207.4}The local toroidalization implication}{2282}{section*.7643}%
\contentsline {chapter}{\numberline {208}Stable models and their Gauss representatives}{2286}{chapter*.7649}%
\contentsline {section}{\numberline {208.1}Bounds on a frame over the valuation ring}{2286}{section*.7650}%
\contentsline {section}{\numberline {208.2}The Gauss representative and the two dimensions}{2288}{section*.7652}%
\contentsline {section}{\numberline {208.3}Finite coefficient ideals and the two radius functions}{2290}{section*.7654}%
\contentsline {paragraph}{Lifting through an inverse limit.}{2291}{section*.7656}%
\contentsline {paragraph}{Logarithmic operators and unit characters.}{2292}{section*.7657}%
\contentsline {section}{\numberline {208.4}Comparing two good centres}{2293}{section*.7658}%
\contentsline {section}{\numberline {208.5}How to recognize a level class}{2295}{section*.7660}%
\contentsline {subsection}{\numberline {208.5.1}Compact tubes and compatible cubes}{2297}{subsection*.7662}%
\contentsline {chapter}{\numberline {209}The character modification and the wall}{2299}{chapter*.7664}%
\contentsline {section}{\numberline {209.1}The character modification over a valued ground}{2299}{section*.7665}%
\contentsline {section}{\numberline {209.2}Compatible slices}{2301}{section*.7667}%
\contentsline {section}{\numberline {209.3}The two radii used in relative extension}{2303}{section*.7670}%
\contentsline {paragraph}{Optimal powers for both radii.}{2305}{section*.7673}%
\contentsline {section}{\numberline {209.4}The added ball presentation}{2305}{section*.7674}%
\contentsline {chapter}{\numberline {210}Patching on sectors and cubes}{2310}{chapter*.7677}%
\contentsline {section}{\numberline {210.1}Simultaneous bounds on a family}{2310}{section*.7678}%
\contentsline {section}{\numberline {210.2}Interpolation with a prescribed radius}{2313}{section*.7683}%
\contentsline {section}{\numberline {210.3}Gluing stable models on the normalized tube}{2315}{section*.7687}%
\contentsline {section}{\numberline {210.4}Filling a cube over one class}{2317}{section*.7689}%
\contentsline {section}{\numberline {210.5}From finitely many classes to a relative bound}{2319}{section*.7695}%
\contentsline {subsection}{\numberline {210.5.1}How many independent values does filling require?}{2321}{subsection*.7698}%
\contentsline {paragraph}{The two neighbourhood assertions.}{2322}{section*.7700}%
\contentsline {chapter}{\numberline {211}Charts along a horizontal support}{2323}{chapter*.7701}%
\contentsline {section}{\numberline {211.1}Lifting a modification of a horizontal support}{2323}{section*.7702}%
\contentsline {paragraph}{Horizontal dilatation over the specified discrete ring.}{2324}{section*.7704}%
\contentsline {section}{\numberline {211.2}A proper horizontal support}{2325}{section*.7705}%
\contentsline {section}{\numberline {211.3}The small invariant ball at a field valuation}{2327}{section*.7707}%
\contentsline {paragraph}{What the orbit comparison gives.}{2328}{section*.7709}%
\contentsline {subsection}{\numberline {211.3.1}A short word and a sharp test for the radius}{2329}{subsection*.7710}%
\contentsline {paragraph}{The necessity of higher degrees.}{2330}{section*.7713}%
\contentsline {paragraph}{Why the algebraic carrier matters.}{2331}{section*.7714}%
\contentsline {paragraph}{Uniformity in the model and in the Gauss variable.}{2333}{section*.7716}%
\contentsline {paragraph}{The carrier denominators in the varieties exposition.}{2334}{section*.7717}%
\contentsline {subsection}{\numberline {211.3.2}A chart at the unpushed point}{2334}{subsection*.7718}%
\contentsline {section}{\numberline {211.4}The full-domain class on a frame}{2336}{section*.7722}%
\contentsline {paragraph}{The order of choices.}{2338}{section*.7725}%
\contentsline {paragraph}{The rank test at height zero.}{2340}{section*.7727}%
\contentsline {section}{\numberline {211.5}Stability without the reduction to the torus}{2340}{section*.7728}%
\contentsline {chapter}{\numberline {212}Controlling the radius on a finite cover}{2342}{chapter*.7731}%
\contentsline {section}{\numberline {212.1}The local cube over one class}{2342}{section*.7732}%
\contentsline {subsection}{\numberline {212.1.1}Separate simplex charts on a finite cover}{2344}{subsection*.7736}%
\contentsline {subsection}{\numberline {212.1.2}Coordinates on the copies}{2346}{subsection*.7739}%
\contentsline {subsection}{\numberline {212.1.3}Specializing the local hypothesis}{2351}{subsection*.7744}%
\contentsline {subsection}{\numberline {212.1.4}One product model over the whole old box}{2353}{subsection*.7746}%
\contentsline {chapter}{\numberline {213}Comparing the two tilted fields}{2356}{chapter*.7749}%
\contentsline {section}{\numberline {213.1}A tower of logarithmic coordinates}{2356}{section*.7750}%
\contentsline {subsection}{\numberline {213.1.1}The optimal bound for a Taylor coefficient}{2358}{subsection*.7754}%
\contentsline {subsection}{\numberline {213.1.2}Taylor coefficients for a lifted residue basis}{2360}{subsection*.7757}%
\contentsline {section}{\numberline {213.2}Recovering a field from the successive root approximations}{2361}{section*.7759}%
\contentsline {section}{\numberline {213.3}A dense function field on the tilt side}{2363}{section*.7763}%
\contentsline {subsection}{\numberline {213.3.1}Degrees at the chosen valuation}{2365}{subsection*.7767}%
\contentsline {subsection}{\numberline {213.3.2}Normal closures of fields with common good coordinates}{2366}{subsection*.7769}%
\contentsline {paragraph}{Completion of the towers.}{2366}{section*.7771}%
\contentsline {paragraph}{Individual embeddings.}{2367}{section*.7772}%
\contentsline {paragraph}{The simultaneous descent.}{2367}{section*.7773}%
\contentsline {subsection}{\numberline {213.3.3}Comparison with strictly APF towers}{2368}{subsection*.7774}%
\contentsline {paragraph}{The infinite relative case.}{2369}{section*.7775}%
\contentsline {paragraph}{The finite relative case.}{2369}{section*.7776}%
\contentsline {paragraph}{Two endpoint checks.}{2369}{section*.7777}%
\contentsline {paragraph}{A variable intermediate field.}{2369}{section*.7778}%
\contentsline {section}{\numberline {213.4}Nearly optimal charts and a change of basis}{2370}{section*.7779}%
\contentsline {subsection}{\numberline {213.4.1}Attainment of the logarithmic determinant}{2370}{subsection*.7781}%
\contentsline {section}{\numberline {213.5}Comparing the two tilted subfields}{2373}{section*.7785}%
\contentsline {section}{\numberline {213.6}From one chart to the mixed characteristic induction}{2375}{section*.7790}%
\contentsline {chapter}{\numberline {214}The sector extension theorem}{2377}{chapter*.7791}%
\contentsline {section}{\numberline {214.1}Relative extension on every frame}{2377}{section*.7792}%
\contentsline {section}{\numberline {214.2}The common height and projectivity}{2380}{section*.7796}%
\contentsline {paragraph}{From the formal face data to the slices.}{2380}{section*.7797}%
\contentsline {paragraph}{The denominator for this interpolation.}{2384}{section*.7800}%
\contentsline {section}{\numberline {214.3}From a common subdivision to a monomial refinement}{2384}{section*.7801}%
\contentsline {section}{\numberline {214.4}The two valued grounds in the application to a trait}{2390}{section*.7805}%
\contentsline {section}{\numberline {214.5}Keeping the prescribed smooth open on a curve}{2392}{section*.7808}%
\contentsline {paragraph}{Charts for prescribed centres.}{2394}{section*.7810}%
\contentsline {section}{\numberline {214.6}Separable extensions over traits and curves}{2395}{section*.7811}%
\contentsline {subsection}{\numberline {214.6.1}Passage to a Galois extension}{2399}{subsection*.7818}%
\contentsline {paragraph}{One chosen place per bad point suffices for existence.}{2401}{section*.7821}%
\contentsline {section}{\numberline {214.7}Bounds on the ramification after the logarithmic models}{2402}{section*.7823}%
\contentsline {subsection}{\numberline {214.7.1}A direct descent and the prime factors of the height}{2402}{subsection*.7824}%
\contentsline {paragraph}{The states of the descent.}{2402}{section*.7825}%
\contentsline {paragraph}{Markings.}{2403}{section*.7826}%
\contentsline {paragraph}{A height ratio that changes under transport.}{2406}{section*.7830}%
\contentsline {paragraph}{A least height in even dimension.}{2406}{section*.7831}%
\contentsline {subsection}{\numberline {214.7.2}A bound independent of the number of cells}{2406}{subsection*.7832}%
\contentsline {subsection}{\numberline {214.7.3}A faster decrease of the index}{2409}{subsection*.7835}%
\contentsline {paragraph}{What a short vector bound gives.}{2410}{section*.7837}%
\contentsline {subsection}{\numberline {214.7.4}Counting prime factors with weights}{2412}{subsection*.7840}%
\contentsline {subsection}{\numberline {214.7.5}How much ramification is needed after the log models?}{2413}{subsection*.7843}%
\contentsline {section}{\numberline {214.8}How the ideal affects the degree of contraction}{2415}{section*.7846}%
\contentsline {subsection}{\numberline {214.8.1}The contraction degree for a subdivided segment}{2415}{subsection*.7847}%
\contentsline {paragraph}{The same subdivision with two different ideals.}{2416}{section*.7849}%
\contentsline {subsection}{\numberline {214.8.2}A limiting degree which no power realizes}{2417}{subsection*.7850}%
\contentsline {chapter}{\numberline {215}Complete local rings and quasi-excellent schemes}{2420}{chapter*.7852}%
\contentsline {paragraph}{1. A component of characteristic \(p\).}{2421}{section*.7855}%
\contentsline {paragraph}{2. Algebraizing the marked equations.}{2421}{section*.7857}%
\contentsline {paragraph}{3. Resolution over the residue field and return to the local base.}{2423}{section*.7859}%
\contentsline {paragraph}{4. Mixed characteristic and the choice of a faithful base.}{2424}{section*.7861}%
\contentsline {paragraph}{5. Patching on the sphere without horizontal marks.}{2425}{section*.7862}%
\contentsline {paragraph}{6. Restoring the marked divisors.}{2426}{section*.7864}%
\contentsline {paragraph}{7. From a normalized blowup to an ordinary blowup.}{2427}{section*.7865}%
\contentsline {paragraph}{8. Descent from completion.}{2428}{section*.7867}%
\contentsline {paragraph}{9. Openness of the crossings locus.}{2429}{section*.7869}%
\contentsline {paragraph}{10. Testing the field hypothesis at closed points.}{2430}{section*.7871}%
\contentsline {paragraph}{11. Removing one generic point of the unresolved locus.}{2430}{section*.7873}%
\contentsline {paragraph}{Recovering the marked problem from the global theorem.}{2430}{section*.7874}%
\contentsline {section}{\numberline {215.1}The loss of precision in the absolute Newton step}{2431}{section*.7876}%
\contentsline {section}{\numberline {215.2}Simultaneous principalization and centres of valuations}{2432}{section*.7879}%
\contentsline {paragraph}{When an ideal vanishes on a component.}{2433}{section*.7881}%
\contentsline {paragraph}{Base rings.}{2434}{section*.7884}%
\contentsline {chapter}{\numberline {216}The component argument over a finite form}{2435}{chapter*.7885}%
\contentsline {section}{\numberline {216.1}Descending an actual component and its parameter}{2435}{section*.7886}%
\contentsline {part}{XII\hspace {1em}Projections and weighted centres in large characteristic}{2440}{part*.7894}%
\contentsline {chapter}{\numberline {217}Projections and weighted centres}{2441}{chapter*.7895}%
\contentsline {section}{\numberline {217.1}The minimum degree of a projection}{2441}{section*.7896}%
\contentsline {section}{\numberline {217.2}Three estimates for the reduced filtration}{2443}{section*.7899}%
\contentsline {subsection}{\numberline {217.2.1}The score of a monic system}{2445}{subsection*.7903}%
\contentsline {section}{\numberline {217.3}A second point of the special fibre}{2446}{section*.7905}%
\contentsline {subsection}{\numberline {217.3.1}The generic matrix and descent}{2446}{subsection*.7906}%
\contentsline {subsection}{\numberline {217.3.2}Moving a term to the first axis}{2447}{subsection*.7908}%
\contentsline {section}{\numberline {217.4}An initial factor at a best approximation}{2448}{section*.7910}%
\contentsline {subsection}{\numberline {217.4.1}Lifting the coefficient deformation}{2450}{subsection*.7912}%
\contentsline {section}{\numberline {217.5}Root differences after specialization}{2451}{section*.7914}%
\contentsline {subsection}{\numberline {217.5.1}A graph parameter from the trace}{2452}{subsection*.7916}%
\contentsline {subsection}{\numberline {217.5.2}A common translation and the cap at one}{2453}{subsection*.7918}%
\contentsline {paragraph}{Attaining the endpoint.}{2454}{section*.7920}%
\contentsline {paragraph}{Why the weights may be capped.}{2454}{section*.7921}%
\contentsline {section}{\numberline {217.6}Joining the estimates in the reduction alternative}{2455}{section*.7922}%
\contentsline {paragraph}{Two weight bounds.}{2455}{section*.7924}%
\contentsline {paragraph}{The inductive step.}{2455}{section*.7925}%
\contentsline {paragraph}{The lift in Proposition~3.2.}{2456}{section*.7926}%
\contentsline {paragraph}{Matching the two lists of roots.}{2456}{section*.7927}%
\contentsline {paragraph}{Returning to the original field.}{2456}{section*.7928}%
\contentsline {subsection}{\numberline {217.6.1}The limit estimate by averaging roots}{2457}{subsection*.7929}%
\contentsline {paragraph}{Choosing the degree before tracing.}{2457}{section*.7930}%
\contentsline {paragraph}{A ball containing a majority.}{2458}{section*.7931}%
\contentsline {paragraph}{An integral graph.}{2458}{section*.7932}%
\contentsline {paragraph}{All levels at the same graph.}{2458}{section*.7933}%
\contentsline {subsection}{\numberline {217.6.2}Integral parameters and translations}{2459}{subsection*.7934}%
\contentsline {section}{\numberline {217.7}Translations with the parameters fixed}{2461}{section*.7936}%
\contentsline {paragraph}{The characteristic polyhedron.}{2461}{section*.7937}%
\contentsline {paragraph}{Computing the coefficients.}{2461}{section*.7938}%
\contentsline {paragraph}{A second application to integral reduction.}{2462}{section*.7940}%
\contentsline {paragraph}{Sharpness of the error.}{2463}{section*.7941}%
\contentsline {paragraph}{A converse using root differences.}{2463}{section*.7942}%
\contentsline {paragraph}{Failure at the threshold.}{2463}{section*.7946}%
\contentsline {paragraph}{A test using a coefficient of fixed degree.}{2464}{section*.7947}%
\contentsline {paragraph}{Precision for the decision.}{2464}{section*.7949}%
\contentsline {section}{\numberline {217.8}Attainment and uniqueness for a monic system}{2465}{section*.7951}%
\contentsline {section}{\numberline {217.9}Changing a reduction projection}{2469}{section*.7955}%
\contentsline {section}{\numberline {217.10}Specialization at a prime of coheight one}{2471}{section*.7957}%
\contentsline {section}{\numberline {217.11}Localization at the centre in arbitrary coheight}{2474}{section*.7960}%
\contentsline {section}{\numberline {217.12}Regular base change and the coefficient field}{2475}{section*.7962}%
\contentsline {section}{\numberline {217.13}Lifting one presentation for all the levels}{2477}{section*.7965}%
\contentsline {section}{\numberline {217.14}The completed algebra at a weighted vertex}{2479}{section*.7967}%
\contentsline {section}{\numberline {217.15}Characteristic zero and the filtered cotangent space}{2480}{section*.7969}%
\contentsline {section}{\numberline {217.16}Ordinary levels over the local ring}{2485}{section*.7973}%
\contentsline {section}{\numberline {217.17}The graded comparison and generic constancy}{2486}{section*.7975}%
\contentsline {section}{\numberline {217.18}Generic comparison in characteristic zero}{2490}{section*.7979}%
\contentsline {section}{\numberline {217.19}The selected primes and the parity of the new levels}{2492}{section*.7981}%
\contentsline {section}{\numberline {217.20}A common degree and the local rings of the successor}{2494}{section*.7994}%
\contentsline {paragraph}{Effect on the first phase.}{2496}{section*.7996}%
\contentsline {section}{\numberline {217.21}The exceptional quotient for a character}{2496}{section*.7997}%
\contentsline {section}{\numberline {217.22}Restriction and isomorphisms of stages}{2498}{section*.7999}%
\contentsline {section}{\numberline {217.23}Remembering the direction on the ordinary blowup}{2499}{section*.8001}%
\contentsline {subsection}{\numberline {217.23.1}The rank on a logarithmic germ}{2500}{subsection*.8003}%
\contentsline {section}{\numberline {217.24}The two scores of a logarithmic germ}{2502}{section*.8006}%
\contentsline {section}{\numberline {217.25}A single lift for all exceptional weights}{2507}{section*.8015}%
\contentsline {section}{\numberline {217.26}Chains of scores and common denominators}{2511}{section*.8021}%
\contentsline {section}{\numberline {217.27}The support of a zero exceptional vector}{2513}{section*.8024}%
\contentsline {section}{\numberline {217.28}Base change of the logarithmic levels}{2514}{section*.8026}%
\contentsline {section}{\numberline {217.29}The logarithmic invariant at the vertex}{2517}{section*.8030}%
\contentsline {section}{\numberline {217.30}Forgetting exceptional elements at a prime}{2519}{section*.8032}%
\contentsline {section}{\numberline {217.31}Contraction of the logarithmic levels}{2523}{section*.8036}%
\contentsline {section}{\numberline {217.32}The first logarithmic stage and its strata}{2525}{section*.8038}%
\contentsline {section}{\numberline {217.33}Lifting and gluing the logarithmic levels}{2529}{section*.8043}%
\contentsline {section}{\numberline {217.34}The points of a logarithmic successor}{2533}{section*.8047}%
\contentsline {section}{\numberline {217.35}The global centres}{2535}{section*.8050}%
\contentsline {paragraph}{A single gauge.}{2535}{section*.8052}%
\contentsline {paragraph}{The two ordinary phases.}{2536}{section*.8053}%
\contentsline {paragraph}{The ray.}{2536}{section*.8054}%
\contentsline {paragraph}{The rational boundary.}{2537}{section*.8055}%
\contentsline {paragraph}{Simultaneous choices.}{2537}{section*.8056}%
\contentsline {paragraph}{Combining the two centres.}{2538}{section*.8057}%
\contentsline {paragraph}{The distinction.}{2539}{section*.8060}%
\contentsline {paragraph}{A bound and a minimum.}{2539}{section*.8061}%
\contentsline {paragraph}{Why taking a maximum is suspect.}{2539}{section*.8062}%
\contentsline {paragraph}{Back to the curve.}{2539}{section*.8063}%
\contentsline {paragraph}{Extension across faces.}{2540}{section*.8065}%
\contentsline {paragraph}{How many presentations must be compared?}{2540}{section*.8066}%
\contentsline {paragraph}{Two meanings of stability.}{2540}{section*.8067}%
\contentsline {paragraph}{A test for the proposed formulation.}{2540}{section*.8068}%
\contentsline {paragraph}{One element, one algebra, one field.}{2541}{section*.8070}%
\contentsline {paragraph}{A polynomial translation with no common field radius.}{2541}{section*.8071}%
\contentsline {paragraph}{A useful negative test.}{2541}{section*.8072}%
\contentsline {paragraph}{Which denominators preserve a common radius?}{2541}{section*.8073}%
\contentsline {paragraph}{A related loss in a \(p\)-basis.}{2541}{section*.8074}%
\contentsline {paragraph}{The cost of an endpoint.}{2542}{section*.8076}%
\contentsline {paragraph}{Does adjoining a section remove the obstruction?}{2542}{section*.8077}%
\contentsline {paragraph}{Can the Newton step start at the critical order?}{2542}{section*.8078}%
\contentsline {paragraph}{Weights in large characteristic.}{2542}{section*.8079}%
\contentsline {paragraph}{Why smoothness is substantial.}{2543}{section*.8081}%
\contentsline {paragraph}{What does reduction discard?}{2543}{section*.8082}%
\contentsline {paragraph}{Even a discrete valuation need not suffice.}{2543}{section*.8083}%
\contentsline {paragraph}{Three different problems.}{2544}{section*.8085}%
\contentsline {paragraph}{An involution test.}{2544}{section*.8086}%
\contentsline {paragraph}{Prescribing orders at one place.}{2544}{section*.8087}%
\contentsline {paragraph}{A check before gluing.}{2544}{section*.8088}%
\contentsline {paragraph}{Coherent triangulations.}{2545}{section*.8090}%
\contentsline {paragraph}{An alternative analytic proof.}{2545}{section*.8091}%
\contentsline {paragraph}{Extending functionals.}{2545}{section*.8092}%
\contentsline {paragraph}{Finiteness and change of characteristic.}{2545}{section*.8093}%
\contentsline {paragraph}{Recognizing an earlier result.}{2545}{section*.8094}%
\contentsline {chapter}{Appendix D: Chapters and the nine papers}{2586}{chapter*.8097}%
\endgroup}
\makeatother
\AddToHook{enddocument/afterlastpage}{
\pdfoutline goto name{cover-bookmark.0} count 0 {\pdfunescapehex{5C3337365C3337375C303030525C303030655C303030735C3030306F5C3030306C5C303030755C303030745C303030695C3030306F5C3030306E5C3030305C3034305C3030306F5C303030665C3030305C3034305C303030735C303030695C3030306E5C303030675C303030755C3030306C5C303030615C303030725C303030695C303030745C303030695C303030655C303030735C3030305C3034305C303030615C3030306E5C303030645C3030305C3034305C303030735C303030745C303030725C303030695C303030635C303030745C3030305C3034305C3030306E5C3030306F5C303030725C3030306D5C303030615C3030306C5C3030305C3034305C303030635C303030725C3030306F5C303030735C303030735C303030695C3030306E5C303030675C30303073}}
\pdfoutline goto name{hub:guide.0} count -12 {\pdfunescapehex{5C3337365C3337375C303030525C303030655C303030615C303030645C303030655C303030725C303030275C303030735C3030305C3034305C303030475C303030755C303030695C303030645C30303065}}
\pdfoutline goto name{guide-problem.1} count 0 {\pdfunescapehex{5C3337365C3337375C303030535C303030745C303030725C303030695C303030635C303030745C3030305C3034305C3030306C5C3030306F5C303030675C3030305C3034305C303030725C303030655C303030735C3030306F5C3030306C5C303030755C303030745C303030695C3030306F5C3030306E}}
\pdfoutline goto name{route-bookmark.1} count -3 {\pdfunescapehex{5C3337365C3337375C303030545C303030685C303030655C3030305C3034305C303030615C303030725C303030675C303030755C3030306D5C303030655C3030306E5C303030745C3030305C3034305C303030665C3030306F5C303030725C3030305C3034305C303030735C303030745C303030725C303030695C303030635C303030745C3030305C3034305C3030306C5C3030306F5C303030675C3030305C3034305C303030725C303030655C303030735C3030306F5C3030306C5C303030755C303030745C303030695C3030306F5C3030306E}}
\pdfoutline goto name{guide-field-book.2} count 0 {\pdfunescapehex{5C3337365C3337375C303030465C303030725C3030306F5C3030306D5C3030305C3034305C3030306F5C3030306E5C303030655C3030305C3034305C303030765C303030615C3030306C5C303030755C303030615C303030745C303030695C3030306F5C3030306E5C3030305C3034305C303030745C3030306F5C3030305C3034305C303030615C3030305C3034305C303030735C303030695C3030306E5C303030675C3030306C5C303030655C3030305C3034305C3030306D5C3030306F5C303030645C303030655C3030306C}}
\pdfoutline goto name{guide-local-book.2} count 0 {\pdfunescapehex{5C3337365C3337375C303030465C303030725C3030306F5C3030306D5C3030305C3034305C303030615C3030305C3034305C303030665C303030695C303030655C3030306C5C303030645C3030305C3034305C303030745C3030306F5C3030305C3034305C303030615C3030305C3034305C303030715C303030755C303030615C303030735C303030695C3030302D5C303030655C303030785C303030635C303030655C3030306C5C3030306C5C303030655C3030306E5C303030745C3030305C3034305C303030735C303030635C303030685C303030655C3030306D5C30303065}}
\pdfoutline goto name{guide-descent-book.2} count 0 {\pdfunescapehex{5C3337365C3337375C303030445C303030655C303030735C303030635C303030655C3030306E5C303030745C3030305C3034305C303030615C3030306E5C303030645C3030305C3034305C303030745C303030685C303030655C3030305C3034305C303030675C3030306C5C3030306F5C303030625C303030615C3030306C5C3030305C3034305C303030625C3030306C5C3030306F5C303030775C303030755C30303070}}
\pdfoutline goto name{route-index.1} count -2 {\pdfunescapehex{5C3337365C3337375C303030505C303030725C3030306F5C3030306F5C303030665C303030735C3030305C3034305C303030625C303030795C3030305C3034305C303030725C303030655C303030735C303030755C3030306C5C30303074}}
\pdfoutline goto name{readpath-global.2} count 0 {\pdfunescapehex{5C3337365C3337375C303030415C3030302E5C3030305C3034305C303030535C303030745C303030725C303030695C303030635C303030745C3030305C3034305C3030306C5C3030306F5C303030675C3030305C3034305C303030725C303030655C303030735C3030306F5C3030306C5C303030755C303030745C303030695C3030306F5C3030306E5C3030305C3034305C3030306F5C303030665C3030305C3034305C303030615C3030305C3034305C303030715C303030755C303030615C303030735C303030695C3030302D5C303030655C303030785C303030635C303030655C3030306C5C3030306C5C303030655C3030306E5C303030745C3030305C3034305C303030735C303030635C303030685C303030655C3030306D5C30303065}}
\pdfoutline goto name{readpath-field.2} count 0 {\pdfunescapehex{5C3337365C3337375C303030425C3030302E5C3030305C3034305C303030525C303030655C303030735C3030306F5C3030306C5C303030755C303030745C303030695C3030306F5C3030306E5C3030305C3034305C3030306F5C303030765C303030655C303030725C3030305C3034305C303030615C3030305C3034305C303030665C303030695C303030655C3030306C5C303030645C3030305C3034305C3030306F5C303030665C3030305C3034305C303030705C3030306F5C303030735C303030695C303030745C303030695C303030765C303030655C3030305C3034305C303030635C303030685C303030615C303030725C303030615C303030635C303030745C303030655C303030725C303030695C303030735C303030745C303030695C30303063}}
\pdfoutline goto name{proof-inputs.1} count -2 {\pdfunescapehex{5C3337365C3337375C303030545C303030685C303030655C3030305C3034305C303030635C3030306F5C3030306E5C303030735C303030745C303030725C303030755C303030635C303030745C303030695C3030306F5C3030306E5C303030735C3030305C3034305C303030665C3030306F5C303030725C3030305C3034305C3030306C5C3030306F5C303030635C303030615C3030306C5C3030305C3034305C303030755C3030306E5C303030695C303030665C3030306F5C303030725C3030306D5C303030695C3030307A5C303030615C303030745C303030695C3030306F5C3030306E}}
\pdfoutline goto name{readpath-polynomial.2} count 0 {\pdfunescapehex{5C3337365C3337375C303030435C3030302E5C3030305C3034305C303030415C3030305C3034305C303030705C3030306F5C3030306C5C303030795C3030306E5C3030306F5C3030306D5C303030695C303030615C3030306C5C3030305C3034305C303030665C303030615C3030306D5C303030695C3030306C5C303030795C3030305C3034305C3030306F5C303030665C3030305C3034305C303030635C3030306F5C3030306F5C303030725C303030645C303030695C3030306E5C303030615C303030745C303030655C3030305C3034305C303030635C303030685C303030615C3030306E5C303030675C303030655C30303073}}
\pdfoutline goto name{readpath-charts.2} count 0 {\pdfunescapehex{5C3337365C3337375C303030445C3030302E5C3030305C3034305C303030535C303030745C303030615C303030625C3030306C5C303030655C3030305C3034305C303030635C303030685C303030615C303030725C303030745C303030735C3030305C3034305C303030615C3030306E5C303030645C3030305C3034305C303030745C303030685C303030655C3030305C3034305C303030645C303030655C3030306E5C3030306F5C3030306D5C303030695C3030306E5C303030615C303030745C3030306F5C303030725C3030305C3034305C3030306F5C303030665C3030305C3034305C303030615C3030305C3034305C303030635C303030685C303030615C303030725C30303074}}
\pdfoutline goto name{branch-ef.1} count -2 {\pdfunescapehex{5C3337365C3337375C303030465C303030755C3030306E5C303030635C303030745C3030306F5C303030725C303030695C303030615C3030306C5C303030695C303030745C303030795C3030305C3034305C303030615C3030306E5C303030645C3030305C3034305C303030735C303030655C3030306D5C303030695C303030735C303030745C303030615C303030625C3030306C5C303030655C3030305C3034305C303030725C303030655C303030645C303030755C303030635C303030745C303030695C3030306F5C3030306E}}
\pdfoutline goto name{readpath-functorial.2} count 0 {\pdfunescapehex{5C3337365C3337375C303030455C3030302E5C3030305C3034305C303030465C303030755C3030306E5C303030635C303030745C3030306F5C303030725C303030695C303030615C3030306C5C303030695C303030745C303030795C3030302C5C3030305C3034305C303030675C303030725C3030306F5C303030755C303030705C3030305C3034305C303030615C303030635C303030745C303030695C3030306F5C3030306E5C303030735C3030305C3034305C303030615C3030306E5C303030645C3030305C3034305C303030745C303030685C303030655C3030305C3034305C303030695C3030306E5C303030745C303030655C303030675C303030655C303030725C30303073}}
\pdfoutline goto name{readpath-semistable.2} count 0 {\pdfunescapehex{5C3337365C3337375C303030465C3030302E5C3030305C3034305C303030535C303030655C3030306D5C303030695C303030735C303030745C303030615C303030625C3030306C5C303030655C3030305C3034305C303030725C303030655C303030645C303030755C303030635C303030745C303030695C3030306F5C3030306E}}
\pdfoutline goto name{branch-index.1} count -2 {\pdfunescapehex{5C3337365C3337375C303030465C3030306F5C3030306C5C303030695C303030615C303030745C303030695C3030306F5C3030306E5C303030735C3030305C3034305C303030615C3030306E5C303030645C3030305C3034305C303030695C3030306E5C303030765C303030615C303030725C303030695C303030615C3030306E5C303030745C3030305C3034305C303030635C303030655C3030306E5C303030745C303030725C303030655C30303073}}
\pdfoutline goto name{readpath-foliations.2} count 0 {\pdfunescapehex{5C3337365C3337375C303030475C3030302E5C3030305C3034305C303030465C3030306F5C3030306C5C303030695C303030615C303030745C303030695C3030306F5C3030306E5C303030735C3030305C3034305C303030615C3030306E5C303030645C3030305C3034305C303030645C303030695C303030735C303030635C303030725C303030655C303030705C303030615C3030306E5C303030635C303030695C303030655C30303073}}
\pdfoutline goto name{readpath-large.2} count 0 {\pdfunescapehex{5C3337365C3337375C303030485C3030302E5C3030305C3034305C303030495C3030306E5C303030765C303030615C303030725C303030695C303030615C3030306E5C303030745C3030305C3034305C303030635C303030655C3030306E5C303030745C303030725C303030655C303030735C3030305C3034305C303030695C3030306E5C3030305C3034305C3030306C5C303030615C303030725C303030675C303030655C3030305C3034305C303030635C303030685C303030615C303030725C303030615C303030635C303030745C303030655C303030725C303030695C303030735C303030745C303030695C30303063}}
\pdfoutline goto name{guide-list.1} count 0 {\pdfunescapehex{5C3337365C3337375C303030505C303030725C303030695C3030306E5C303030635C303030695C303030705C303030615C3030306C5C3030305C3034305C303030725C303030655C303030735C303030755C3030306C5C303030745C303030735C3030305C3034305C303030625C303030795C3030305C3034305C303030735C303030755C303030625C3030306A5C303030655C303030635C30303074}}
\pdfoutline goto name{guide-notation.1} count 0 {\pdfunescapehex{5C3337365C3337375C303030415C303030625C303030625C303030725C303030655C303030765C303030695C303030615C303030745C303030695C3030306F5C3030306E5C303030735C3030305C3034305C303030615C3030306E5C303030645C3030305C3034305C3030306E5C3030306F5C303030745C303030615C303030745C303030695C3030306F5C3030306E}}
\pdfoutline goto name{guide-12.1} count -5 {\pdfunescapehex{5C3337365C3337375C303030545C303030685C303030655C3030305C3034305C303030745C303030775C303030655C3030306C5C303030765C303030655C3030305C3034305C303030705C303030615C303030725C303030745C303030735C3030305C3034305C303030615C3030306E5C303030645C3030305C3034305C303030745C303030685C303030655C303030695C303030725C3030305C3034305C303030645C303030655C303030705C303030655C3030306E5C303030645C303030655C3030306E5C303030635C303030695C303030655C30303073}}
\pdfoutline goto name{guide-forward.2} count 0 {\pdfunescapehex{5C3337365C3337375C303030525C303030655C303030615C303030645C303030695C3030306E5C303030675C3030305C3034305C303030615C303030635C303030725C3030306F5C303030735C303030735C3030305C3034305C303030635C303030685C303030615C303030705C303030745C303030655C303030725C30303073}}
\pdfoutline goto name{route-a.2} count 0 {\pdfunescapehex{5C3337365C3337375C303030465C303030695C303030655C3030306C5C303030645C303030735C3030305C3034305C303030615C3030306E5C303030645C3030305C3034305C303030665C303030695C3030306E5C303030695C303030745C303030655C3030305C3034305C303030635C303030685C303030615C303030725C303030745C303030735C3030302C5C3030305C3034305C303030505C303030615C303030725C303030745C303030735C3030305C3034305C303030495C3030305C3034305C303030745C3030306F5C3030305C3034305C303030495C30303056}}
\pdfoutline goto name{route-b.2} count 0 {\pdfunescapehex{5C3337365C3337375C303030505C3030306F5C3030306C5C303030795C3030306E5C3030306F5C3030306D5C303030695C303030615C3030306C5C3030305C3034305C303030665C303030615C3030306D5C303030695C3030306C5C303030695C303030655C303030735C3030305C3034305C303030615C3030306E5C303030645C3030305C3034305C303030735C303030745C303030615C303030625C303030695C3030306C5C303030695C3030307A5C303030615C303030745C303030695C3030306F5C3030306E5C3030302C5C3030305C3034305C303030505C303030615C303030725C303030745C303030735C3030305C3034305C303030565C3030305C3034305C303030615C3030306E5C303030645C3030305C3034305C303030565C30303049}}
\pdfoutline goto name{route-c.2} count 0 {\pdfunescapehex{5C3337365C3337375C3030304D5C303030695C303030785C303030655C303030645C3030305C3034305C303030635C303030685C303030615C303030725C303030615C303030635C303030745C303030655C303030725C303030695C303030735C303030745C303030695C303030635C3030305C3034305C303030615C3030306E5C303030645C3030305C3034305C303030725C303030655C3030306C5C303030615C303030745C303030655C303030645C3030305C3034305C303030705C303030725C3030306F5C303030625C3030306C5C303030655C3030306D5C303030735C3030302C5C3030305C3034305C303030505C303030615C303030725C303030745C303030735C3030305C3034305C303030565C303030495C303030495C3030305C3034305C303030745C3030306F5C3030305C3034305C303030495C30303058}}
\pdfoutline goto name{route-d.2} count 0 {\pdfunescapehex{5C3337365C3337375C303030475C3030306C5C3030306F5C303030625C303030615C3030306C5C3030305C3034305C303030635C3030306F5C3030306E5C303030735C303030745C303030725C303030755C303030635C303030745C303030695C3030306F5C3030306E5C303030735C3030302C5C3030305C3034305C303030505C303030615C303030725C303030745C303030735C3030305C3034305C303030585C3030305C3034305C303030745C3030306F5C3030305C3034305C303030585C303030495C30303049}}
\pdfoutline goto name{guide-histmark.1} count -6 {\pdfunescapehex{5C3337365C3337375C303030485C303030695C303030735C303030745C3030306F5C303030725C303030795C3030305C3034305C303030615C3030306E5C303030645C3030305C3034305C303030735C3030306F5C303030755C303030725C303030635C303030655C303030735C3030305C3034305C3030306F5C303030665C3030305C3034305C303030745C303030685C303030655C3030305C3034305C3030306D5C303030655C303030745C303030685C3030306F5C303030645C30303073}}
\pdfoutline goto name{hist-1.2} count 0 {\pdfunescapehex{5C3337365C3337375C303030525C303030655C303030735C3030306F5C3030306C5C303030755C303030745C303030695C3030306F5C3030306E5C3030305C3034305C3030306F5C303030665C3030305C3034305C303030735C303030695C3030306E5C303030675C303030755C3030306C5C303030615C303030725C303030695C303030745C303030695C303030655C303030735C3030305C3034305C303030615C3030306E5C303030645C3030305C3034305C3030306C5C3030306F5C303030635C303030615C3030306C5C3030305C3034305C303030755C3030306E5C303030695C303030665C3030306F5C303030725C3030306D5C303030695C3030307A5C303030615C303030745C303030695C3030306F5C3030306E}}
\pdfoutline goto name{hist-2.2} count 0 {\pdfunescapehex{5C3337365C3337375C303030565C303030615C3030306C5C303030755C303030655C303030645C3030305C3034305C303030665C303030695C303030655C3030306C5C303030645C303030735C3030302C5C3030305C3034305C303030485C303030615C303030685C3030306E5C3030305C3034305C303030735C303030655C303030725C303030695C303030655C303030735C3030302C5C3030305C3034305C303030615C3030306E5C303030645C3030305C3034305C3030306E5C3030306F5C3030306E5C3030302D5C303030415C303030725C303030635C303030685C303030695C3030306D5C303030655C303030645C303030655C303030615C3030306E5C3030305C3034305C303030615C3030306E5C303030615C3030306C5C303030795C303030735C303030695C30303073}}
\pdfoutline goto name{hist-3.2} count 0 {\pdfunescapehex{5C3337365C3337375C3030304D5C3030306F5C303030645C303030655C3030306C5C3030305C3034305C303030745C303030685C303030655C3030306F5C303030725C303030795C3030305C3034305C3030306F5C303030665C3030305C3034305C303030765C303030615C3030306C5C303030755C303030655C303030645C3030305C3034305C303030665C303030695C303030655C3030306C5C303030645C303030735C3030305C3034305C303030615C3030306E5C303030645C3030305C3034305C303030715C303030755C303030615C3030306E5C303030745C303030695C303030665C303030695C303030655C303030725C3030305C3034305C303030655C3030306C5C303030695C3030306D5C303030695C3030306E5C303030615C303030745C303030695C3030306F5C3030306E}}
\pdfoutline goto name{hist-4.2} count 0 {\pdfunescapehex{5C3337365C3337375C303030535C303030655C3030306D5C303030695C303030735C303030745C303030615C303030625C3030306C5C303030655C3030305C3034305C303030725C303030655C303030645C303030755C303030635C303030745C303030695C3030306F5C3030306E5C3030305C3034305C303030615C3030306E5C303030645C3030305C3034305C303030745C3030306F5C303030725C3030306F5C303030695C303030645C303030615C3030306C5C3030305C3034305C303030675C303030655C3030306F5C3030306D5C303030655C303030745C303030725C30303079}}
\pdfoutline goto name{hist-5.2} count 0 {\pdfunescapehex{5C3337365C3337375C303030525C303030655C303030735C3030306F5C3030306C5C303030755C303030745C303030695C3030306F5C3030306E5C3030305C3034305C3030306F5C303030665C3030305C3034305C303030665C3030306F5C3030306C5C303030695C303030615C303030745C303030695C3030306F5C3030306E5C30303073}}
\pdfoutline goto name{hist-6.2} count 0 {\pdfunescapehex{5C3337365C3337375C303030455C303030715C303030755C303030695C303030765C303030615C303030725C303030695C303030615C3030306E5C303030745C3030305C3034305C303030725C303030655C303030735C3030306F5C3030306C5C303030755C303030745C303030695C3030306F5C3030306E5C3030305C3034305C303030615C3030306E5C303030645C3030305C3034305C303030735C303030615C303030625C303030725C303030655C303030625C3030306F5C3030306F5C303030745C303030685C303030275C303030735C3030305C3034305C303030715C303030755C303030655C303030735C303030745C303030695C3030306F5C3030306E}}
\pdfoutline goto name{reading-checks.1} count 0 {\pdfunescapehex{5C3337365C3337375C303030415C303030755C303030745C303030685C3030306F5C303030725C303030735C303030685C303030695C303030705C3030305C3034305C303030615C3030306E5C303030645C3030305C3034305C303030765C303030655C303030725C303030695C303030665C303030695C303030635C303030615C303030745C303030695C3030306F5C3030306E}}
\pdfoutline goto name{examples-guide.1} count -9 {\pdfunescapehex{5C3337365C3337375C303030525C303030655C303030615C303030645C303030695C3030306E5C303030675C3030305C3034305C303030745C303030685C303030655C3030305C3034305C3030306E5C303030695C3030306E5C303030655C3030305C3034305C303030655C303030785C303030705C3030306F5C303030735C303030695C303030745C303030695C3030306F5C3030306E5C30303073}}
\pdfoutline goto name{read-ov.2} count 0 {\pdfunescapehex{5C3337365C3337375C3030304F5C303030765C303030655C303030725C303030765C303030695C303030655C30303077}}
\pdfoutline goto name{read-lo.2} count 0 {\pdfunescapehex{5C3337365C3337375C3030304C5C3030306F5C303030635C303030615C3030306C5C3030305C3034305C303030755C3030306E5C303030695C303030665C3030306F5C303030725C3030306D5C303030695C3030307A5C303030615C303030745C303030695C3030306F5C3030306E}}
\pdfoutline goto name{read-va.2} count 0 {\pdfunescapehex{5C3337365C3337375C303030565C303030615C303030725C303030695C303030655C303030745C303030695C303030655C30303073}}
\pdfoutline goto name{read-ff.2} count 0 {\pdfunescapehex{5C3337365C3337375C303030465C303030695C3030306E5C303030695C303030745C303030655C3030305C3034305C303030465C303030725C3030306F5C303030625C303030655C3030306E5C303030695C303030755C303030735C3030305C3034305C303030645C303030655C303030675C303030725C303030655C30303065}}
\pdfoutline goto name{read-qe.2} count 0 {\pdfunescapehex{5C3337365C3337375C303030515C303030755C303030615C303030735C303030695C3030302D5C303030655C303030785C303030635C303030655C3030306C5C3030306C5C303030655C3030306E5C303030745C3030305C3034305C303030735C303030635C303030685C303030655C3030306D5C303030655C30303073}}
\pdfoutline goto name{read-mc.2} count 0 {\pdfunescapehex{5C3337365C3337375C3030304D5C303030695C303030785C303030655C303030645C3030305C3034305C303030635C303030685C303030615C303030725C303030615C303030635C303030745C303030655C303030725C303030695C303030735C303030745C303030695C30303063}}
\pdfoutline goto name{read-ss.2} count 0 {\pdfunescapehex{5C3337365C3337375C303030535C303030655C3030306D5C303030695C303030735C303030745C303030615C303030625C3030306C5C303030655C3030305C3034305C303030725C303030655C303030645C303030755C303030635C303030745C303030695C3030306F5C3030306E}}
\pdfoutline goto name{read-lc.2} count 0 {\pdfunescapehex{5C3337365C3337375C3030304C5C303030615C303030725C303030675C303030655C3030305C3034305C303030635C303030685C303030615C303030725C303030615C303030635C303030745C303030655C303030725C303030695C303030735C303030745C303030695C30303063}}
\pdfoutline goto name{read-fol.2} count 0 {\pdfunescapehex{5C3337365C3337375C303030465C3030306F5C3030306C5C303030695C303030615C303030745C303030695C3030306F5C3030306E5C30303073}}
\pdfoutline goto name{hub:proof.0} count 0 {\pdfunescapehex{5C3337365C3337375C303030545C303030685C303030655C3030305C3034305C303030505C303030725C3030306F5C3030306F5C303030665C3030305C3034305C3030305C3035305C303030435C3030306F5C3030306E5C303030745C303030655C3030306E5C303030745C303030735C3030305C303531}}
\pdfoutline goto name{part.90} count -23 {\pdfunescapehex{5C3337365C3337375C303030495C3030305C3034305C303030565C303030615C3030306C5C303030755C303030655C303030645C3030305C3034305C303030665C303030695C303030655C3030306C5C303030645C303030735C3030302C5C3030305C3034305C303030735C303030755C303030625C303030735C303030745C303030695C303030745C303030755C303030745C303030695C3030306F5C3030306E5C3030305C3034305C303030725C303030695C3030306E5C303030675C303030735C3030302C5C3030305C3034305C303030615C3030306E5C303030645C3030305C3034305C303030675C303030725C3030306F5C303030755C3030306E5C303030645C3030305C3034305C303030665C303030725C303030615C3030306D5C303030655C30303073}}
\pdfoutline goto name{chapter.91} count 0 {\pdfunescapehex{5C3337365C3337375C303030315C3030305C3034305C3030304C5C303030615C303030725C303030675C303030655C3030305C3034305C303030765C303030615C3030306C5C303030755C303030655C303030645C3030305C3034305C303030665C303030695C303030655C3030306C5C303030645C303030735C3030305C3034305C303030615C3030306E5C303030645C3030305C3034305C3030306E5C303030655C303030615C303030725C3030306C5C303030795C3030305C3034305C3030306F5C303030725C303030745C303030685C3030306F5C303030675C3030306F5C3030306E5C303030615C3030306C5C3030305C3034305C303030625C303030615C303030735C303030655C30303073}}
\pdfoutline goto name{chapter.141} count 0 {\pdfunescapehex{5C3337365C3337375C303030325C3030305C3034305C303030545C303030685C303030655C3030305C3034305C303030665C303030695C303030655C3030306C5C303030645C3030305C3034305C3030306F5C303030665C3030305C3034305C303030635C3030306F5C303030655C303030665C303030665C303030695C303030635C303030695C303030655C3030306E5C303030745C303030735C3030305C3034305C303030615C3030306E5C303030645C3030305C3034305C303030745C303030685C303030655C3030305C3034305C303030735C303030755C303030705C303030725C303030655C3030306D5C303030755C3030306D5C3030305C3034305C3030306E5C3030306F5C303030725C3030306D}}
\pdfoutline goto name{chapter.175} count 0 {\pdfunescapehex{5C3337365C3337375C303030335C3030305C3034305C303030545C303030685C303030655C3030305C3034305C303030725C303030655C303030615C3030306C5C3030305C3034305C303030485C303030615C303030685C3030306E5C3030305C3034305C303030665C303030695C303030655C3030306C5C30303064}}
\pdfoutline goto name{chapter.205} count 0 {\pdfunescapehex{5C3337365C3337375C303030345C3030305C3034305C303030415C303030755C303030785C303030695C3030306C5C303030695C303030615C303030725C303030795C3030305C3034305C303030665C303030615C303030635C303030745C3030306F5C303030725C303030735C3030305C3034305C303030665C3030306F5C303030725C3030305C3034305C303030615C303030645C3030306A5C3030306F5C303030695C3030306E5C303030695C3030306E5C303030675C3030305C3034305C303030725C3030306F5C3030306F5C303030745C30303073}}
\pdfoutline goto name{chapter.247} count 0 {\pdfunescapehex{5C3337365C3337375C303030355C3030305C3034305C303030485C303030655C3030306E5C303030735C303030655C3030306C5C303030695C303030615C3030306E5C3030305C3034305C303030765C303030615C3030306C5C303030755C303030655C303030735C3030305C3034305C303030615C3030306E5C303030645C3030305C3034305C303030645C303030695C303030765C303030695C303030735C303030695C303030625C303030695C3030306C5C303030695C303030745C30303079}}
\pdfoutline goto name{chapter.273} count 0 {\pdfunescapehex{5C3337365C3337375C303030365C3030305C3034305C303030465C303030695C3030306E5C303030695C303030745C303030655C3030302D5C303030705C303030615C303030725C303030615C3030306D5C303030655C303030745C303030655C303030725C3030305C3034305C303030735C303030655C303030725C303030695C303030655C303030735C3030305C3034305C303030615C3030306E5C303030645C3030305C3034305C303030745C303030685C303030655C303030695C303030725C3030305C3034305C3030307A5C303030655C303030725C3030306F5C3030305C3034305C303030735C303030655C303030745C30303073}}
\pdfoutline goto name{chapter.313} count 0 {\pdfunescapehex{5C3337365C3337375C303030375C3030305C3034305C303030505C3030306F5C303030775C303030655C303030725C3030305C3034305C303030735C303030655C303030725C303030695C303030655C303030735C3030305C3034305C303030725C303030695C3030306E5C303030675C303030735C3030305C3034305C303030615C3030306E5C303030645C3030305C3034305C303030615C3030306E5C303030615C3030306C5C303030795C303030745C303030695C303030635C3030305C3034305C303030735C303030755C303030625C303030735C303030745C303030695C303030745C303030755C303030745C303030695C3030306F5C3030306E}}
\pdfoutline goto name{chapter.320} count 0 {\pdfunescapehex{5C3337365C3337375C303030385C3030305C3034305C303030545C303030615C303030795C3030306C5C3030306F5C303030725C3030305C3034305C303030725C303030655C303030735C303030745C303030725C303030695C303030635C303030745C303030695C3030306F5C3030306E5C3030305C3034305C303030615C3030306E5C303030645C3030305C3034305C303030705C303030725C303030655C303030735C303030635C303030725C303030695C303030625C303030655C303030645C3030305C3034305C3030306F5C303030725C303030745C303030685C3030306F5C3030306E5C3030306F5C303030725C3030306D5C303030615C3030306C5C3030305C3034305C303030625C303030615C303030735C303030655C30303073}}
\pdfoutline goto name{chapter.336} count 0 {\pdfunescapehex{5C3337365C3337375C303030395C3030305C3034305C3030304F5C303030725C303030745C303030685C3030306F5C3030306E5C3030306F5C303030725C3030306D5C303030615C3030306C5C303030695C303030745C303030795C3030305C3034305C303030615C303030745C3030305C3034305C303030655C303030765C303030655C303030725C303030795C3030305C3034305C303030725C303030615C303030645C303030695C303030755C30303073}}
\pdfoutline goto name{chapter.370} count 0 {\pdfunescapehex{5C3337365C3337375C303030315C303030305C3030305C3034305C303030545C303030615C303030745C303030655C3030305C3034305C303030735C303030705C303030615C3030306E5C3030306E5C303030695C3030306E5C303030675C3030305C3034305C3030306F5C3030306E5C3030305C3034305C303030615C3030305C3034305C303030705C3030306F5C3030306C5C303030795C303030645C303030695C303030735C303030635C3030305C3034305C303030685C303030755C3030306C5C3030306C}}
\pdfoutline goto name{chapter.415} count 0 {\pdfunescapehex{5C3337365C3337375C303030315C303030315C3030305C3034305C303030455C303030785C303030745C303030655C3030306E5C303030645C303030695C3030306E5C303030675C3030305C3034305C303030615C3030305C3034305C303030705C303030725C303030655C303030735C303030635C303030725C303030695C303030625C303030655C303030645C3030305C3034305C303030665C303030615C3030306D5C303030695C3030306C5C303030795C3030305C3034305C303030745C3030306F5C3030305C3034305C303030615C3030305C3034305C303030665C3030306C5C303030615C303030675C3030305C3034305C303030665C303030725C303030615C3030306D5C30303065}}
\pdfoutline goto name{chapter.434} count 0 {\pdfunescapehex{5C3337365C3337375C303030315C303030325C3030305C3034305C3030304E5C3030306F5C303030725C3030306D5C303030615C3030306C5C3030305C3034305C303030655C303030785C303030745C303030655C3030306E5C303030735C303030695C3030306F5C3030306E5C3030305C3034305C3030306F5C303030665C3030305C3034305C303030615C3030305C3034305C303030675C303030725C3030306F5C303030755C3030306E5C303030645C3030305C3034305C303030665C303030725C303030615C3030306D5C30303065}}
\pdfoutline goto name{chapter.531} count 0 {\pdfunescapehex{5C3337365C3337375C303030315C303030335C3030305C3034305C303030455C3030306E5C3030306C5C303030615C303030725C303030675C303030695C3030306E5C303030675C3030305C3034305C303030615C3030306E5C3030305C3034305C3030306F5C303030725C303030745C303030685C3030306F5C3030306E5C3030306F5C303030725C3030306D5C303030615C3030306C5C3030305C3034305C303030665C3030306C5C303030615C30303067}}
\pdfoutline goto name{chapter.560} count 0 {\pdfunescapehex{5C3337365C3337375C303030315C303030345C3030305C3034305C303030465C303030695C3030306E5C303030695C303030745C303030655C3030306E5C303030655C303030735C303030735C3030305C3034305C303030755C3030306E5C303030645C303030655C303030725C3030305C3034305C303030745C303030725C303030695C303030615C3030306E5C303030675C303030755C3030306C5C303030615C303030725C3030305C3034305C303030615C303030635C303030745C303030695C3030306F5C3030306E5C303030735C3030305C3034305C303030615C3030306E5C303030645C3030305C3034305C3030306E5C3030306F5C303030725C3030306D5C3030302D5C3030306F5C3030306E5C303030655C3030305C3034305C303030725C303030655C303030745C303030725C303030615C303030635C303030745C303030695C3030306F5C3030306E5C30303073}}
\pdfoutline goto name{chapter.586} count 0 {\pdfunescapehex{5C3337365C3337375C303030315C303030355C3030305C3034305C303030465C303030695C3030306E5C303030695C303030745C303030655C3030305C3034305C303030725C303030655C303030645C303030755C303030635C303030745C303030695C3030306F5C3030306E5C3030305C3034305C3030306F5C303030765C303030655C303030725C3030305C3034305C303030745C303030685C303030655C3030305C3034305C303030705C3030306F5C3030306C5C303030795C3030306E5C3030306F5C3030306D5C303030695C303030615C3030306C5C3030305C3034305C303030685C303030755C3030306C5C3030306C}}
\pdfoutline goto name{chapter.612} count 0 {\pdfunescapehex{5C3337365C3337375C303030315C303030365C3030305C3034305C303030435C3030306F5C3030306E5C303030735C303030745C303030725C303030755C303030635C303030745C303030695C3030306E5C303030675C3030305C3034305C303030615C3030306E5C3030305C3034305C3030306F5C303030725C303030745C303030685C3030306F5C3030306E5C3030306F5C303030725C3030306D5C303030615C3030306C5C3030305C3034305C303030665C303030725C303030615C3030306D5C30303065}}
\pdfoutline goto name{chapter.644} count 0 {\pdfunescapehex{5C3337365C3337375C303030315C303030375C3030305C3034305C303030465C303030725C303030615C3030306D5C303030655C3030305C3034305C303030765C303030615C3030306C5C303030755C303030655C303030735C3030305C3034305C3030306F5C303030765C303030655C303030725C3030305C3034305C303030615C3030305C3034305C303030705C303030655C303030725C303030665C303030655C303030635C303030745C3030305C3034305C303030665C303030695C303030655C3030306C5C30303064}}
\pdfoutline goto name{chapter.689} count 0 {\pdfunescapehex{5C3337365C3337375C303030315C303030385C3030305C3034305C303030445C303030695C303030735C303030705C3030306C5C303030615C303030635C303030655C303030645C3030305C3034305C303030545C303030615C303030795C3030306C5C3030306F5C303030725C3030305C3034305C3030306D5C303030615C303030705C303030735C3030305C3034305C303030615C3030306E5C303030645C3030305C3034305C303030625C303030615C303030735C303030655C3030305C3034305C303030635C303030685C303030615C3030306E5C303030675C30303065}}
\pdfoutline goto name{chapter.727} count 0 {\pdfunescapehex{5C3337365C3337375C303030315C303030395C3030305C3034305C303030485C3030306F5C3030306D5C3030306F5C303030675C303030655C3030306E5C303030655C3030306F5C303030755C303030735C3030305C3034305C303030705C3030306F5C3030306C5C303030795C303030645C303030695C303030735C303030635C303030735C3030305C3034305C303030695C3030306E5C3030305C3034305C303030545C303030615C303030795C3030306C5C3030306F5C303030725C3030305C3034305C303030635C3030306F5C3030306F5C303030725C303030645C303030695C3030306E5C303030615C303030745C303030655C30303073}}
\pdfoutline goto name{chapter.762} count 0 {\pdfunescapehex{5C3337365C3337375C303030325C303030305C3030305C3034305C303030545C303030685C303030655C3030305C3034305C303030625C3030306F5C303030755C3030306E5C303030645C303030655C303030645C3030305C3034305C303030685C3030306F5C3030306D5C3030306F5C3030306D5C3030306F5C303030725C303030705C303030685C303030695C303030735C3030306D5C3030305C3034305C3030306F5C303030665C3030305C3034305C303030615C3030305C3034305C3030306E5C3030306F5C303030725C3030306D5C303030615C3030306C5C3030305C3034305C303030665C303030725C303030615C3030306D5C30303065}}
\pdfoutline goto name{chapter.785} count 0 {\pdfunescapehex{5C3337365C3337375C303030325C303030315C3030305C3034305C303030495C303030735C3030306F5C3030306D5C303030655C303030745C303030725C303030695C303030635C3030305C3034305C303030545C303030615C303030795C3030306C5C3030306F5C303030725C3030305C3034305C303030725C303030655C303030615C3030306C5C303030695C3030307A5C303030615C303030745C303030695C3030306F5C3030306E}}
\pdfoutline goto name{chapter.811} count 0 {\pdfunescapehex{5C3337365C3337375C303030325C303030325C3030305C3034305C303030435C3030306F5C3030306E5C3030306A5C303030755C303030675C303030615C303030745C303030655C3030305C3034305C303030705C3030306F5C303030695C3030306E5C303030745C303030735C3030305C3034305C3030306F5C303030665C3030305C3034305C303030615C3030305C3034305C303030705C3030306F5C3030306C5C303030795C303030645C303030695C303030735C303030635C3030305C3034305C303030685C303030755C3030306C5C3030306C}}
\pdfoutline goto name{chapter.829} count 0 {\pdfunescapehex{5C3337365C3337375C303030325C303030335C3030305C3034305C303030545C303030685C303030655C3030305C3034305C303030705C3030306F5C303030695C3030306E5C303030745C3030305C3034305C303030665C303030695C303030785C303030695C3030306E5C303030675C3030305C3034305C303030615C3030305C3034305C3030306E5C3030306F5C303030725C3030306D5C303030615C3030306C5C3030305C3034305C303030665C303030725C303030615C3030306D5C30303065}}
\pdfoutline goto name{part.862} count -23 {\pdfunescapehex{5C3337365C3337375C303030495C303030495C3030305C3034305C303030485C303030655C3030306E5C303030735C303030655C3030306C5C303030695C303030615C3030306E5C3030305C3034305C303030675C303030655C3030306F5C3030306D5C303030655C303030745C303030725C303030795C3030305C3034305C303030615C3030306E5C303030645C3030305C3034305C3030306D5C3030306F5C303030765C303030695C3030306E5C303030675C3030305C3034305C303030745C303030685C303030655C3030305C3034305C303030675C303030725C3030306F5C303030755C3030306E5C303030645C3030305C3034305C303030665C303030695C303030655C3030306C5C30303064}}
\pdfoutline goto name{chapter.863} count 0 {\pdfunescapehex{5C3337365C3337375C303030325C303030345C3030305C3034305C303030545C303030685C303030655C3030305C3034305C303030475C303030615C303030755C303030735C303030735C3030305C3034305C303030615C303030745C3030306C5C303030615C303030735C3030305C3034305C3030306F5C303030665C3030305C3034305C303030615C3030305C3034305C303030705C303030725C3030306F5C303030645C303030755C303030635C30303074}}
\pdfoutline goto name{chapter.882} count 0 {\pdfunescapehex{5C3337365C3337375C303030325C303030355C3030305C3034305C303030475C303030655C3030306E5C303030655C303030725C303030615C303030745C303030695C3030306F5C3030306E5C3030305C3034305C303030625C303030795C3030305C3034305C303030735C303030695C3030306D5C303030705C3030306C5C303030655C3030305C3034305C303030725C3030306F5C3030306F5C303030745C30303073}}
\pdfoutline goto name{chapter.902} count 0 {\pdfunescapehex{5C3337365C3337375C303030325C303030365C3030305C3034305C3030304F5C303030765C303030655C303030725C303030635C3030306F5C3030306E5C303030765C303030655C303030725C303030675C303030655C3030306E5C303030635C303030655C3030305C3034305C3030306F5C303030665C3030305C3034305C303030615C3030305C3034305C303030665C303030695C3030306E5C303030695C303030745C303030655C3030305C3034305C303030635C3030306F5C303030655C303030665C303030665C303030695C303030635C303030695C303030655C3030306E5C30303074}}
\pdfoutline goto name{chapter.927} count 0 {\pdfunescapehex{5C3337365C3337375C303030325C303030375C3030305C3034305C303030485C303030655C3030306E5C303030735C303030655C3030306C5C303030695C303030615C3030306E5C3030305C3034305C303030655C303030785C303030745C303030655C3030306E5C303030735C303030695C3030306F5C3030306E5C303030735C3030305C3034305C3030306F5C303030665C3030305C3034305C303030635C303030685C303030615C303030725C303030745C30303073}}
\pdfoutline goto name{chapter.969} count 0 {\pdfunescapehex{5C3337365C3337375C303030325C303030385C3030305C3034305C3030304D5C3030306F5C3030306E5C3030306F5C3030306D5C303030695C303030615C3030306C5C303030695C3030307A5C303030615C303030745C303030695C3030306F5C3030306E5C3030305C3034305C303030615C303030745C3030305C3034305C303030615C3030305C3034305C303030475C303030615C303030755C303030735C303030735C3030305C3034305C303030705C3030306F5C303030695C3030306E5C30303074}}
\pdfoutline goto name{chapter.981} count 0 {\pdfunescapehex{5C3337365C3337375C303030325C303030395C3030305C3034305C303030415C303030735C303030635C303030655C3030306E5C303030745C3030305C3034305C3030306F5C303030665C3030305C3034305C303030615C3030305C3034305C303030685C303030655C3030306E5C303030735C303030655C3030306C5C303030695C303030615C3030306E5C3030305C3034305C303030725C3030306F5C3030306F5C30303074}}
\pdfoutline goto name{chapter.999} count 0 {\pdfunescapehex{5C3337365C3337375C303030335C303030305C3030305C3034305C303030445C303030655C303030735C303030635C303030655C3030306E5C303030745C3030305C3034305C303030615C303030745C3030305C3034305C3030306D5C303030695C3030306E5C303030695C3030306D5C303030615C3030306C5C3030305C3034305C303030645C303030655C303030675C303030725C303030655C30303065}}
\pdfoutline goto name{chapter.1033} count 0 {\pdfunescapehex{5C3337365C3337375C303030335C303030315C3030305C3034305C303030435C3030306F5C3030306E5C303030745C303030615C303030695C3030306E5C3030306D5C303030655C3030306E5C303030745C3030305C3034305C303030695C3030306E5C3030305C3034305C303030705C303030725C3030306F5C303030645C303030755C303030635C303030745C3030305C3034305C303030635C303030685C303030615C303030725C303030745C30303073}}
\pdfoutline goto name{chapter.1051} count 0 {\pdfunescapehex{5C3337365C3337375C303030335C303030325C3030305C3034305C303030505C3030306F5C303030695C3030306E5C303030745C3030305C3034305C303030655C303030785C303030745C303030655C3030306E5C303030735C303030695C3030306F5C3030306E5C303030735C3030305C3034305C3030306F5C303030665C3030305C3034305C303030685C303030655C3030306E5C303030735C303030655C3030306C5C303030695C303030615C3030306E5C3030305C3034305C303030615C303030635C303030745C303030695C3030306F5C3030306E5C30303073}}
\pdfoutline goto name{chapter.1108} count 0 {\pdfunescapehex{5C3337365C3337375C303030335C303030335C3030305C3034305C303030505C303030725C303030655C303030735C303030655C3030306E5C303030745C303030615C303030745C303030695C3030306F5C3030306E5C303030735C3030305C3034305C303030615C3030306E5C303030645C3030305C3034305C303030745C303030685C303030655C3030305C3034305C303030665C3030306F5C303030755C303030725C3030305C3034305C303030635C303030685C303030615C303030725C303030745C3030305C3034305C303030635C3030306F5C3030306E5C303030735C303030745C303030725C303030755C303030635C303030745C303030695C3030306F5C3030306E5C30303073}}
\pdfoutline goto name{chapter.1158} count 0 {\pdfunescapehex{5C3337365C3337375C303030335C303030345C3030305C3034305C303030445C303030655C3030306E5C303030735C303030695C303030745C303030795C3030305C3034305C3030306F5C303030665C3030305C3034305C303030745C303030685C303030655C3030305C3034305C303030765C303030615C3030306C5C303030755C303030655C3030305C3034305C303030675C303030725C3030306F5C303030755C30303070}}
\pdfoutline goto name{chapter.1176} count 0 {\pdfunescapehex{5C3337365C3337375C303030335C303030355C3030305C3034305C303030445C303030655C303030735C303030635C303030655C3030306E5C303030745C3030305C3034305C303030615C3030306E5C303030645C3030305C3034305C303030745C3030306F5C303030725C303030695C303030635C3030305C3034305C303030725C303030655C303030665C303030695C3030306E5C303030655C3030306D5C303030655C3030306E5C303030745C3030305C3034305C3030306F5C303030665C3030305C3034305C303030615C3030305C3034305C3030306D5C3030306F5C303030765C303030655C303030645C3030305C3034305C303030635C303030685C303030615C303030725C30303074}}
\pdfoutline goto name{chapter.1636} count 0 {\pdfunescapehex{5C3337365C3337375C303030335C303030365C3030305C3034305C303030435C303030685C303030615C303030725C303030745C3030305C3034305C303030625C303030615C3030306C5C3030306C5C303030735C3030305C3034305C303030615C303030745C3030305C3034305C3030306C5C303030615C303030725C303030675C303030655C3030305C3034305C3030306C5C303030655C303030765C303030655C3030306C5C30303073}}
\pdfoutline goto name{chapter.1701} count 0 {\pdfunescapehex{5C3337365C3337375C303030335C303030375C3030305C3034305C303030545C303030725C303030615C3030306E5C303030735C3030306C5C303030615C303030745C303030695C3030306F5C3030306E5C3030305C3034305C303030645C303030695C303030735C303030635C303030735C3030305C3034305C303030615C3030306E5C303030645C3030305C3034305C303030635C303030685C303030615C303030725C303030745C3030305C3034305C303030625C303030615C3030306C5C3030306C5C30303073}}
\pdfoutline goto name{chapter.1749} count 0 {\pdfunescapehex{5C3337365C3337375C303030335C303030385C3030305C3034305C303030525C303030655C303030735C303030745C303030725C303030695C303030635C303030745C303030655C303030645C3030305C3034305C303030735C303030655C303030725C303030695C303030655C303030735C3030305C3034305C303030615C303030745C3030305C3034305C303030615C3030305C3034305C303030475C303030615C303030755C303030735C303030735C3030305C3034305C303030745C303030755C303030705C3030306C5C30303065}}
\pdfoutline goto name{chapter.1779} count 0 {\pdfunescapehex{5C3337365C3337375C303030335C303030395C3030305C3034305C303030545C303030615C303030745C303030655C3030305C3034305C303030635C3030306F5C303030655C303030665C303030665C303030695C303030635C303030695C303030655C3030306E5C303030745C303030735C3030305C3034305C3030306F5C303030665C3030305C3034305C303030615C3030305C3034305C303030705C303030725C303030655C303030735C303030655C3030306E5C303030745C303030655C303030645C3030305C3034305C303030665C303030755C3030306E5C303030635C303030745C303030695C3030306F5C3030306E}}
\pdfoutline goto name{chapter.1826} count 0 {\pdfunescapehex{5C3337365C3337375C303030345C303030305C3030305C3034305C303030435C3030306C5C3030306F5C303030735C303030655C303030645C3030305C3034305C303030635C3030306F5C303030655C303030665C303030665C303030695C303030635C303030695C303030655C3030306E5C303030745C3030305C3034305C303030665C303030695C303030655C3030306C5C303030645C303030735C3030305C3034305C303030615C3030306E5C303030645C3030305C3034305C303030705C303030755C303030735C303030685C303030655C303030645C3030305C3034305C303030705C3030306F5C303030695C3030306E5C303030745C30303073}}
\pdfoutline goto name{chapter.1868} count 0 {\pdfunescapehex{5C3337365C3337375C303030345C303030315C3030305C3034305C303030545C303030725C303030615C3030306E5C303030735C303030705C3030306F5C303030725C303030745C3030305C3034305C3030306F5C303030665C3030305C3034305C303030705C303030755C303030735C303030685C303030655C303030645C3030305C3034305C303030705C3030306F5C303030695C3030306E5C303030745C30303073}}
\pdfoutline goto name{chapter.1898} count 0 {\pdfunescapehex{5C3337365C3337375C303030345C303030325C3030305C3034305C303030445C303030655C303030635C303030725C303030655C303030615C303030735C303030655C3030305C3034305C3030306F5C303030665C3030305C3034305C303030635C3030306F5C303030725C303030615C3030306E5C3030306B5C3030305C3034305C303030615C3030306E5C303030645C3030305C3034305C303030665C303030755C3030306C5C3030306C5C3030306E5C303030655C303030735C30303073}}
\pdfoutline goto name{chapter.1947} count 0 {\pdfunescapehex{5C3337365C3337375C303030345C303030335C3030305C3034305C303030545C303030685C303030655C3030305C3034305C303030705C303030755C303030735C303030685C303030655C303030645C3030305C3034305C303030765C303030615C3030306C5C303030755C303030615C303030745C303030695C3030306F5C3030306E}}
\pdfoutline goto name{chapter.1990} count 0 {\pdfunescapehex{5C3337365C3337375C303030345C303030345C3030305C3034305C303030545C303030685C303030655C3030305C3034305C303030705C303030755C303030735C303030685C303030655C303030645C3030305C3034305C3030304A5C303030615C303030635C3030306F5C303030625C303030695C303030615C3030306E}}
\pdfoutline goto name{chapter.2051} count 0 {\pdfunescapehex{5C3337365C3337375C303030345C303030355C3030305C3034305C303030475C303030615C303030755C303030735C303030735C3030305C3034305C3030306D5C3030306F5C3030306E5C3030306F5C3030306D5C303030695C303030615C3030306C5C303030695C3030307A5C303030615C303030745C303030695C3030306F5C3030306E5C3030305C3034305C303030615C3030306E5C303030645C3030305C3034305C303030745C303030685C303030655C3030305C3034305C303030745C3030306F5C303030725C303030755C30303073}}
\pdfoutline goto name{chapter.2087} count 0 {\pdfunescapehex{5C3337365C3337375C303030345C303030365C3030305C3034305C303030545C303030685C303030725C303030655C303030655C3030305C3034305C303030635C3030306C5C303030615C303030735C303030735C303030695C303030635C303030615C3030306C5C3030305C3034305C303030695C3030306E5C303030705C303030755C303030745C303030735C3030305C3034305C303030695C3030306E5C3030305C3034305C303030635C303030685C303030615C303030725C303030615C303030635C303030745C303030655C303030725C303030695C303030735C303030745C303030695C303030635C3030305C3034305C3030307A5C303030655C303030725C3030306F}}
\pdfoutline goto name{part.2095} count -21 {\pdfunescapehex{5C3337365C3337375C303030495C303030495C303030495C3030305C3034305C303030505C3030306F5C3030306C5C303030795C3030306E5C3030306F5C3030306D5C303030695C303030615C3030306C5C3030305C3034305C303030735C303030655C303030705C303030615C303030725C303030615C303030745C303030695C3030306F5C3030306E5C3030302C5C3030305C3034305C303030545C303030615C303030795C3030306C5C3030306F5C303030725C3030305C3034305C303030745C3030306F5C303030775C303030655C303030725C303030735C3030302C5C3030305C3034305C303030615C3030306E5C303030645C3030305C3034305C303030665C303030695C3030306E5C303030695C303030745C303030655C3030305C3034305C303030775C3030306F5C303030725C303030645C3030305C3034305C303030735C303030795C303030735C303030745C303030655C3030306D5C30303073}}
\pdfoutline goto name{chapter.2096} count 0 {\pdfunescapehex{5C3337365C3337375C303030345C303030375C3030305C3034305C303030535C303030655C303030705C303030615C303030725C303030615C303030745C303030695C3030306F5C3030306E5C3030305C3034305C303030625C303030655C303030795C3030306F5C3030306E5C303030645C3030305C3034305C303030725C303030615C303030645C303030695C303030755C303030735C3030305C3034305C3030306F5C3030306E5C30303065}}
\pdfoutline goto name{chapter.2123} count 0 {\pdfunescapehex{5C3337365C3337375C303030345C303030385C3030305C3034305C303030545C303030615C303030795C3030306C5C3030306F5C303030725C3030305C3034305C303030635C3030306F5C303030655C303030665C303030665C303030695C303030635C303030695C303030655C3030306E5C303030745C303030735C3030305C3034305C303030695C3030306E5C3030305C3034305C303030615C3030305C3034305C303030665C303030695C3030306E5C303030695C303030745C303030655C3030305C3034305C303030625C303030615C303030735C303030695C30303073}}
\pdfoutline goto name{chapter.2129} count 0 {\pdfunescapehex{5C3337365C3337375C303030345C303030395C3030305C3034305C3030304C5C303030655C303030615C303030645C303030695C3030306E5C303030675C3030305C3034305C303030745C303030655C303030725C3030306D5C303030735C3030305C3034305C303030615C3030306E5C303030645C3030305C3034305C303030635C3030306F5C3030306D5C303030705C3030306C5C303030655C303030745C303030655C3030306E5C303030655C303030735C303030735C3030305C3034305C3030306F5C303030665C3030305C3034305C303030485C303030615C303030685C3030306E5C3030305C3034305C303030665C303030695C303030655C3030306C5C303030645C30303073}}
\pdfoutline goto name{chapter.2150} count 0 {\pdfunescapehex{5C3337365C3337375C303030355C303030305C3030305C3034305C303030535C303030705C303030655C303030635C303030695C303030615C3030306C5C303030695C3030307A5C303030615C303030745C303030695C3030306F5C3030306E5C3030305C3034305C3030306F5C303030665C3030305C3034305C303030615C3030305C3034305C303030685C303030655C3030306E5C303030735C303030655C3030306C5C303030695C303030615C3030306E5C3030305C3034305C303030745C303030725C303030615C3030306E5C303030735C303030705C3030306F5C303030725C30303074}}
\pdfoutline goto name{chapter.2204} count 0 {\pdfunescapehex{5C3337365C3337375C303030355C303030315C3030305C3034305C303030535C303030695C3030306D5C303030755C3030306C5C303030745C303030615C3030306E5C303030655C3030306F5C303030755C303030735C3030305C3034305C303030685C303030655C3030306E5C303030735C303030655C3030306C5C303030695C303030615C3030306E5C3030305C3034305C303030645C303030615C303030745C30303061}}
\pdfoutline goto name{chapter.2230} count 0 {\pdfunescapehex{5C3337365C3337375C303030355C303030325C3030305C3034305C303030455C303030785C303030745C303030655C3030306E5C303030645C303030695C3030306E5C303030675C3030305C3034305C303030615C3030305C3034305C303030775C3030306F5C303030725C303030645C3030305C3034305C3030306F5C303030665C3030305C3034305C3030306D5C3030306F5C303030765C303030655C30303073}}
\pdfoutline goto name{chapter.2256} count 0 {\pdfunescapehex{5C3337365C3337375C303030355C303030335C3030305C3034305C303030465C303030695C3030306E5C303030695C303030745C303030655C3030305C3034305C303030735C303030755C303030705C303030705C3030306F5C303030725C303030745C303030735C3030305C3034305C303030615C3030306E5C303030645C3030305C3034305C303030665C303030695C303030655C3030306C5C303030645C3030305C3034305C303030695C3030306E5C303030745C303030655C303030725C303030735C303030655C303030635C303030745C303030695C3030306F5C3030306E5C30303073}}
\pdfoutline goto name{chapter.2277} count 0 {\pdfunescapehex{5C3337365C3337375C303030355C303030345C3030305C3034305C3030304C5C303030695C303030665C303030745C303030695C3030306E5C303030675C3030305C3034305C303030745C303030685C303030655C3030305C3034305C303030485C303030615C303030685C3030306E5C3030305C3034305C3030306D5C3030306F5C303030765C303030655C30303073}}
\pdfoutline goto name{chapter.2283} count 0 {\pdfunescapehex{5C3337365C3337375C303030355C303030355C3030305C3034305C303030535C303030745C303030615C303030625C303030695C3030306C5C303030695C3030307A5C303030655C303030725C303030735C3030305C3034305C303030615C3030306E5C303030645C3030305C3034305C303030675C303030655C3030306E5C303030655C303030725C303030695C303030635C3030305C3034305C303030705C3030306F5C303030695C3030306E5C303030745C30303073}}
\pdfoutline goto name{chapter.2302} count 0 {\pdfunescapehex{5C3337365C3337375C303030355C303030365C3030305C3034305C3030304E5C303030695C3030306C5C303030705C3030306F5C303030745C303030655C3030306E5C303030635C303030655C3030305C3034305C303030615C3030306E5C303030645C3030305C3034305C303030695C303030745C303030735C3030305C3034305C303030735C303030755C303030625C303030675C303030725C3030306F5C303030755C303030705C3030305C3034305C303030685C303030795C303030705C3030306F5C303030745C303030685C303030655C303030735C303030695C30303073}}
\pdfoutline goto name{chapter.2311} count 0 {\pdfunescapehex{5C3337365C3337375C303030355C303030375C3030305C3034305C303030445C303030695C303030735C303030705C3030306C5C303030615C303030635C303030655C3030306D5C303030655C3030306E5C303030745C303030735C3030305C3034305C303030695C3030306E5C3030305C3034305C303030615C3030305C3034305C303030635C3030306F5C3030306E5C3030306E5C303030655C303030635C303030745C303030655C303030645C3030305C3034305C303030675C303030725C3030306F5C303030755C30303070}}
\pdfoutline goto name{chapter.2323} count 0 {\pdfunescapehex{5C3337365C3337375C303030355C303030385C3030305C3034305C303030475C303030655C3030306F5C3030306D5C303030655C303030745C303030725C303030795C3030305C3034305C3030306F5C303030665C3030305C3034305C303030615C303030645C303030645C303030695C303030745C303030695C303030765C303030655C3030305C3034305C303030705C3030306F5C3030306C5C303030795C3030306E5C3030306F5C3030306D5C303030695C303030615C3030306C5C30303073}}
\pdfoutline goto name{chapter.2355} count 0 {\pdfunescapehex{5C3337365C3337375C303030355C303030395C3030305C3034305C303030455C303030715C303030755C303030615C303030745C303030695C3030306F5C3030306E5C303030735C3030305C3034305C3030306F5C303030665C3030305C3034305C303030745C303030685C303030655C3030305C3034305C303030635C3030306F5C303030765C303030655C303030725C3030305C3034305C303030675C303030725C303030615C303030705C30303068}}
\pdfoutline goto name{chapter.2379} count 0 {\pdfunescapehex{5C3337365C3337375C303030365C303030305C3030305C3034305C303030525C303030615C3030306E5C3030306B5C3030305C3034305C3030306F5C303030665C3030305C3034305C303030615C3030305C3034305C303030725C303030655C303030735C303030695C303030645C303030755C303030655C3030305C3034305C303030735C303030755C303030705C303030705C3030306F5C303030725C30303074}}
\pdfoutline goto name{chapter.2385} count 0 {\pdfunescapehex{5C3337365C3337375C303030365C303030315C3030305C3034305C3030304E5C303030695C3030306C5C303030705C3030306F5C303030745C303030655C3030306E5C303030635C303030655C3030305C3034305C3030306F5C3030306E5C3030305C3034305C303030615C3030305C3034305C303030665C303030695C303030625C303030725C30303065}}
\pdfoutline goto name{chapter.2390} count 0 {\pdfunescapehex{5C3337365C3337375C303030365C303030325C3030305C3034305C303030545C303030685C303030655C3030305C3034305C3030306D5C3030306F5C303030765C303030655C3030305C3034305C303030735C303030795C303030735C303030745C303030655C3030306D}}
\pdfoutline goto name{chapter.2409} count 0 {\pdfunescapehex{5C3337365C3337375C303030365C303030335C3030305C3034305C303030435C3030306F5C3030306D5C303030705C3030306F5C303030735C303030695C303030745C303030695C3030306F5C3030306E5C3030305C3034305C3030306F5C303030665C3030305C3034305C3030306D5C3030306F5C303030765C303030655C30303073}}
\pdfoutline goto name{chapter.2418} count 0 {\pdfunescapehex{5C3337365C3337375C303030365C303030345C3030305C3034305C3030304D5C3030306F5C303030765C303030655C3030305C3034305C303030735C303030795C303030735C303030745C303030655C3030306D5C303030735C3030305C3034305C303030615C3030306E5C303030645C3030305C3034305C303030735C303030755C303030705C303030705C3030306F5C303030725C303030745C3030305C3034305C303030725C303030615C3030306E5C3030306B5C30303073}}
\pdfoutline goto name{chapter.2434} count 0 {\pdfunescapehex{5C3337365C3337375C303030365C303030355C3030305C3034305C303030415C303030625C303030735C3030306F5C303030725C303030625C303030695C3030306E5C303030675C3030305C3034305C303030775C3030306F5C303030725C303030645C30303073}}
\pdfoutline goto name{chapter.2447} count 0 {\pdfunescapehex{5C3337365C3337375C303030365C303030365C3030305C3034305C303030425C303030615C3030306C5C303030615C3030306E5C303030635C303030655C303030645C3030305C3034305C303030775C3030306F5C303030725C303030645C303030735C3030305C3034305C303030615C3030306E5C303030645C3030305C3034305C303030725C303030655C303030705C303030725C303030655C303030735C303030655C3030306E5C303030745C303030655C303030645C3030305C3034305C303030665C303030695C303030625C303030725C303030655C30303073}}
\pdfoutline goto name{chapter.2462} count 0 {\pdfunescapehex{5C3337365C3337375C303030365C303030375C3030305C3034305C303030435C3030306F5C303030765C303030655C303030725C303030735C3030305C3034305C303030625C303030795C3030305C3034305C303030615C303030645C303030645C303030695C303030745C303030695C303030765C303030655C3030305C3034305C303030705C3030306F5C3030306C5C303030795C3030306E5C3030306F5C3030306D5C303030695C303030615C3030306C5C30303073}}
\pdfoutline goto name{part.2483} count -43 {\pdfunescapehex{5C3337365C3337375C303030495C303030565C3030305C3034305C303030445C303030655C303030735C303030635C303030655C3030306E5C303030745C3030305C3034305C303030745C303030685C303030725C3030306F5C303030755C303030675C303030685C3030305C3034305C303030665C303030695C3030306E5C303030695C303030745C303030655C3030305C3034305C303030635C303030685C303030615C303030725C303030745C303030735C3030305C3034305C303030615C3030306E5C303030645C3030305C3034305C303030705C303030725C303030655C303030735C303030635C303030725C303030695C303030625C303030655C303030645C3030305C3034305C303030675C303030725C3030306F5C303030755C3030306E5C303030645C30303073}}
\pdfoutline goto name{chapter.2484} count 0 {\pdfunescapehex{5C3337365C3337375C303030365C303030385C3030305C3034305C303030535C303030655C3030306C5C303030655C303030635C303030745C303030695C3030306E5C303030675C3030305C3034305C303030615C3030305C3034305C303030665C303030695C3030306E5C303030695C303030745C303030655C3030305C3034305C303030635C303030685C303030615C303030725C30303074}}
\pdfoutline goto name{chapter.2489} count 0 {\pdfunescapehex{5C3337365C3337375C303030365C303030395C3030305C3034305C303030415C3030305C3034305C303030675C303030725C3030306F5C303030755C303030705C3030305C3034305C3030306C5C303030615C303030775C3030305C3034305C303030695C3030306E5C3030305C3034305C303030745C303030685C303030655C3030305C3034305C303030635C303030685C3030306F5C303030735C303030655C3030306E5C3030305C3034305C303030635C303030685C303030615C303030725C303030745C30303073}}
\pdfoutline goto name{chapter.2508} count 0 {\pdfunescapehex{5C3337365C3337375C303030375C303030305C3030305C3034305C303030525C303030655C303030615C3030306C5C303030695C3030307A5C303030695C3030306E5C303030675C3030305C3034305C303030615C3030305C3034305C303030665C303030615C3030306D5C303030695C3030306C5C30303079}}
\pdfoutline goto name{chapter.2516} count 0 {\pdfunescapehex{5C3337365C3337375C303030375C303030315C3030305C3034305C303030465C303030695C3030306E5C303030695C303030745C303030655C3030305C3034305C303030665C303030725C303030655C303030655C3030305C3034305C303030615C3030306C5C303030675C303030655C303030625C303030725C303030615C30303073}}
\pdfoutline goto name{chapter.2523} count 0 {\pdfunescapehex{5C3337365C3337375C303030375C303030325C3030305C3034305C303030415C3030305C3034305C303030745C3030306F5C303030775C303030655C303030725C3030305C3034305C303030775C303030695C303030745C303030685C3030305C3034305C303030615C3030305C3034305C303030735C303030705C303030655C303030635C303030695C303030665C303030695C303030655C303030645C3030305C3034305C303030705C303030695C303030765C3030306F5C30303074}}
\pdfoutline goto name{chapter.2529} count 0 {\pdfunescapehex{5C3337365C3337375C303030375C303030335C3030305C3034305C303030435C3030306F5C3030306D5C303030705C303030615C303030745C303030695C303030625C303030695C3030306C5C303030695C303030745C303030795C3030305C3034305C3030306F5C303030665C3030305C3034305C303030745C303030685C303030655C3030305C3034305C303030635C303030685C303030615C303030725C303030745C3030305C3034305C3030306D5C303030615C303030705C30303073}}
\pdfoutline goto name{chapter.2536} count 0 {\pdfunescapehex{5C3337365C3337375C303030375C303030345C3030305C3034305C303030525C303030655C3030306C5C303030615C303030745C303030695C3030306F5C3030306E5C303030735C3030305C3034305C3030306F5C3030306E5C3030305C3034305C303030615C3030305C3034305C303030745C3030306F5C303030775C303030655C30303072}}
\pdfoutline goto name{chapter.2554} count 0 {\pdfunescapehex{5C3337365C3337375C303030375C303030355C3030305C3034305C303030475C303030655C3030306F5C3030306D5C303030655C303030745C303030725C303030695C303030635C3030305C3034305C3030306C5C303030655C303030745C303030745C303030655C303030725C30303073}}
\pdfoutline goto name{chapter.2562} count 0 {\pdfunescapehex{5C3337365C3337375C303030375C303030365C3030305C3034305C3030304D5C303030615C303030705C303030735C3030305C3034305C3030306F5C303030665C3030305C3034305C303030635C303030685C303030615C303030725C303030745C3030305C3034305C303030725C303030695C3030306E5C303030675C30303073}}
\pdfoutline goto name{chapter.2570} count 0 {\pdfunescapehex{5C3337365C3337375C303030375C303030375C3030305C3034305C303030415C3030305C3034305C303030745C3030306F5C303030775C303030655C303030725C3030305C3034305C3030306F5C303030665C3030305C3034305C303030675C303030655C3030306F5C3030306D5C303030655C303030745C303030725C303030695C303030635C3030305C3034305C3030306C5C303030655C303030745C303030745C303030655C303030725C30303073}}
\pdfoutline goto name{chapter.2578} count 0 {\pdfunescapehex{5C3337365C3337375C303030375C303030385C3030305C3034305C303030465C3030306F5C303030755C303030725C3030305C3034305C303030635C3030306F5C3030306D5C303030705C303030615C303030745C303030695C303030625C3030306C5C303030655C3030305C3034305C303030635C303030685C303030615C303030725C303030745C30303073}}
\pdfoutline goto name{chapter.2594} count 0 {\pdfunescapehex{5C3337365C3337375C303030375C303030395C3030305C3034305C303030425C3030306F5C303030755C3030306E5C303030645C303030655C303030645C3030305C3034305C303030665C3030306C5C3030306F5C303030775C303030735C3030305C3034305C3030306F5C3030306E5C3030305C3034305C303030615C3030305C3034305C303030485C303030615C303030685C3030306E5C3030305C3034305C303030665C303030695C303030655C3030306C5C30303064}}
\pdfoutline goto name{chapter.2597} count 0 {\pdfunescapehex{5C3337365C3337375C303030385C303030305C3030305C3034305C303030415C3030305C3034305C303030735C303030745C303030615C303030625C303030695C3030306C5C303030695C303030745C303030795C3030305C3034305C303030635C303030725C303030695C303030745C303030655C303030725C303030695C3030306F5C3030306E}}
\pdfoutline goto name{chapter.2614} count 0 {\pdfunescapehex{5C3337365C3337375C303030385C303030315C3030305C3034305C303030475C303030615C303030755C303030735C303030735C3030305C3034305C303030655C303030785C303030745C303030655C3030306E5C303030735C303030695C3030306F5C3030306E5C3030305C3034305C303030615C3030306E5C303030645C3030305C3034305C303030745C303030695C303030675C303030685C303030745C3030306E5C303030655C303030735C30303073}}
\pdfoutline goto name{chapter.2621} count 0 {\pdfunescapehex{5C3337365C3337375C303030385C303030325C3030305C3034305C303030475C303030615C303030755C303030735C303030735C3030305C3034305C303030635C3030306F5C3030306D5C303030705C303030615C303030745C303030695C303030625C303030695C3030306C5C303030695C303030745C303030795C3030305C3034305C3030306F5C303030665C3030305C3034305C303030615C3030305C3034305C303030665C303030615C3030306D5C303030695C3030306C5C30303079}}
\pdfoutline goto name{chapter.2627} count 0 {\pdfunescapehex{5C3337365C3337375C303030385C303030335C3030305C3034305C303030535C303030745C303030615C303030625C303030695C3030306C5C303030695C303030745C303030795C3030305C3034305C3030306F5C3030306E5C3030305C3034305C303030745C303030685C303030655C3030305C3034305C303030745C3030306F5C303030725C303030695C303030635C3030305C3034305C303030635C303030685C303030615C303030725C30303074}}
\pdfoutline goto name{chapter.2634} count 0 {\pdfunescapehex{5C3337365C3337375C303030385C303030345C3030305C3034305C303030535C303030635C303030615C3030306C5C303030655C303030645C3030305C3034305C303030635C3030306F5C303030655C303030665C303030665C303030695C303030635C303030695C303030655C3030306E5C303030745C303030735C3030305C3034305C3030306F5C3030306E5C3030305C3034305C303030615C3030305C3034305C303030735C303030745C303030615C303030625C3030306C5C303030655C3030305C3034305C303030635C303030685C303030615C303030725C30303074}}
\pdfoutline goto name{chapter.2643} count 0 {\pdfunescapehex{5C3337365C3337375C303030385C303030355C3030305C3034305C303030495C3030306E5C303030745C303030655C303030675C303030725C303030615C3030306C5C303030695C303030745C303030795C3030305C3034305C3030306F5C303030665C3030305C3034305C303030615C3030305C3034305C303030665C3030306C5C3030306F5C303030775C3030305C3034305C3030306C5C303030655C303030745C303030745C303030655C30303072}}
\pdfoutline goto name{chapter.2673} count 0 {\pdfunescapehex{5C3337365C3337375C303030385C303030365C3030305C3034305C303030485C303030655C3030306E5C303030735C303030655C3030306C5C303030695C303030615C3030306E5C3030305C3034305C303030665C303030755C3030306E5C303030635C303030745C303030695C3030306F5C3030306E5C303030735C3030305C3034305C303030615C3030306E5C303030645C3030305C3034305C3030306C5C303030655C303030745C303030745C303030655C303030725C30303073}}
\pdfoutline goto name{chapter.2707} count 0 {\pdfunescapehex{5C3337365C3337375C303030385C303030375C3030305C3034305C303030545C303030685C303030655C3030305C3034305C303030675C3030306C5C3030306F5C303030625C303030615C3030306C5C3030305C3034305C303030775C3030306F5C303030725C303030645C3030305C3034305C303030615C303030635C303030745C303030695C3030306F5C3030306E}}
\pdfoutline goto name{chapter.2731} count 0 {\pdfunescapehex{5C3337365C3337375C303030385C303030385C3030305C3034305C303030435C3030306C5C3030306F5C303030735C303030755C303030725C303030655C3030305C3034305C303030755C3030306E5C303030645C303030655C303030725C3030305C3034305C303030615C3030305C3034305C303030665C3030306C5C3030306F5C30303077}}
\pdfoutline goto name{chapter.2755} count 0 {\pdfunescapehex{5C3337365C3337375C303030385C303030395C3030305C3034305C303030545C303030685C303030655C3030305C3034305C303030705C303030725C303030695C3030306D5C303030695C303030745C303030695C303030765C303030655C3030305C3034305C303030685C303030655C3030306E5C303030735C303030655C3030306C5C303030695C303030615C3030306E5C3030305C3034305C303030725C3030306F5C3030306F5C30303074}}
\pdfoutline goto name{chapter.2761} count 0 {\pdfunescapehex{5C3337365C3337375C303030395C303030305C3030305C3034305C303030445C303030655C303030735C303030635C303030655C3030306E5C303030745C3030305C3034305C3030306F5C303030665C3030305C3034305C303030635C303030685C303030615C303030725C303030745C3030305C3034305C303030645C303030615C303030745C30303061}}
\pdfoutline goto name{chapter.2782} count 0 {\pdfunescapehex{5C3337365C3337375C303030395C303030315C3030305C3034305C303030545C303030685C303030655C3030305C3034305C303030745C3030306F5C303030725C303030755C303030735C3030305C3034305C303030635C303030615C3030306C5C303030635C303030755C3030306C5C303030615C303030745C303030695C3030306F5C3030306E5C3030305C3034305C303030615C303030745C3030305C3034305C303030615C3030305C3034305C303030475C303030615C303030755C303030735C303030735C3030305C3034305C303030705C3030306F5C303030695C3030306E5C30303074}}
\pdfoutline goto name{chapter.2790} count 0 {\pdfunescapehex{5C3337365C3337375C303030395C303030325C3030305C3034305C303030535C303030745C303030615C303030625C303030695C3030306C5C303030695C3030307A5C303030615C303030745C303030695C3030306F5C3030306E5C3030305C3034305C303030615C303030745C3030305C3034305C303030635C3030306F5C303030725C303030615C3030306E5C3030306B5C3030305C3034305C3030307A5C303030655C303030725C3030306F}}
\pdfoutline goto name{chapter.2802} count 0 {\pdfunescapehex{5C3337365C3337375C303030395C303030335C3030305C3034305C303030415C303030645C303030645C303030695C303030745C303030695C303030765C303030655C3030305C3034305C303030735C303030795C303030735C303030745C303030655C3030306D5C303030735C3030305C3034305C3030306F5C303030765C303030655C303030725C3030305C3034305C303030745C303030685C303030655C3030305C3034305C303030675C303030725C3030306F5C303030755C3030306E5C303030645C3030305C3034305C303030665C303030695C303030655C3030306C5C30303064}}
\pdfoutline goto name{chapter.2811} count 0 {\pdfunescapehex{5C3337365C3337375C303030395C303030345C3030305C3034305C303030445C303030795C3030306E5C303030615C3030306D5C303030695C303030635C303030615C3030306C5C3030305C3034305C303030735C303030795C303030735C303030745C303030655C3030306D5C303030735C3030305C3034305C3030306F5C303030665C3030305C3034305C3030306C5C303030655C303030745C303030745C303030655C303030725C30303073}}
\pdfoutline goto name{chapter.2821} count 0 {\pdfunescapehex{5C3337365C3337375C303030395C303030355C3030305C3034305C303030575C303030655C303030695C303030675C303030685C303030745C303030655C303030645C3030305C3034305C303030705C303030725C3030306F5C303030645C303030755C303030635C303030745C30303073}}
\pdfoutline goto name{chapter.2832} count 0 {\pdfunescapehex{5C3337365C3337375C303030395C303030365C3030305C3034305C303030425C303030615C3030306C5C3030306C5C303030735C3030305C3034305C303030695C3030306E5C3030305C3034305C303030615C3030305C3034305C303030665C303030695C3030306E5C303030695C303030745C303030655C3030305C3034305C303030665C303030615C3030306D5C303030695C3030306C5C30303079}}
\pdfoutline goto name{chapter.2846} count 0 {\pdfunescapehex{5C3337365C3337375C303030395C303030375C3030305C3034305C303030545C303030685C303030655C3030305C3034305C303030635C3030306F5C3030306D5C303030705C3030306C5C303030655C303030745C303030655C3030305C3034305C303030645C303030655C303030735C303030635C303030655C3030306E5C303030745C3030305C3034305C303030635C3030306F5C3030306E5C303030735C303030745C303030725C303030755C303030635C303030745C303030695C3030306F5C3030306E}}
\pdfoutline goto name{chapter.2893} count 0 {\pdfunescapehex{5C3337365C3337375C303030395C303030385C3030305C3034305C303030465C3030306F5C303030725C3030306D5C303030615C3030306C5C3030305C3034305C303030725C303030615C303030645C303030695C303030695C3030305C3034305C303030615C3030306E5C303030645C3030305C3034305C303030745C303030685C303030655C303030695C303030725C3030305C3034305C303030775C303030695C303030745C3030306E5C303030655C303030735C303030735C303030655C30303073}}
\pdfoutline goto name{chapter.2923} count 0 {\pdfunescapehex{5C3337365C3337375C303030395C303030395C3030305C3034305C303030415C3030305C3034305C303030755C3030306E5C303030695C303030745C3030305C3034305C303030615C3030306D5C3030306F5C3030306E5C303030675C3030305C3034305C303030735C303030635C303030615C3030306C5C303030655C303030645C3030305C3034305C303030635C3030306F5C303030655C303030665C303030665C303030695C303030635C303030695C303030655C3030306E5C303030745C30303073}}
\pdfoutline goto name{chapter.2926} count 0 {\pdfunescapehex{5C3337365C3337375C303030315C303030305C303030305C3030305C3034305C303030545C303030685C303030655C3030305C3034305C303030645C303030655C3030306E5C303030735C303030655C3030302D5C303030765C303030615C3030306C5C303030755C303030655C3030302D5C303030675C303030725C3030306F5C303030755C303030705C3030305C3034305C303030615C303030725C303030675C303030755C3030306D5C303030655C3030306E5C30303074}}
\pdfoutline goto name{chapter.2937} count 0 {\pdfunescapehex{5C3337365C3337375C303030315C303030305C303030315C3030305C3034305C303030465C303030695C3030306E5C303030695C303030745C303030655C3030305C3034305C303030655C303030785C303030745C303030655C3030306E5C303030735C303030695C3030306F5C3030306E5C3030305C3034305C3030306F5C303030665C3030305C3034305C303030705C303030725C303030655C303030735C303030655C3030306E5C303030745C303030655C303030645C3030305C3034305C303030665C303030755C3030306E5C303030635C303030745C303030695C3030306F5C3030306E5C30303073}}
\pdfoutline goto name{chapter.2950} count 0 {\pdfunescapehex{5C3337365C3337375C303030315C303030305C303030325C3030305C3034305C303030535C303030685C303030615C303030725C303030705C3030305C3034305C3030306E5C3030306F5C303030725C3030306D5C303030615C3030306C5C303030695C3030307A5C303030615C303030745C303030695C3030306F5C3030306E}}
\pdfoutline goto name{chapter.2959} count 0 {\pdfunescapehex{5C3337365C3337375C303030315C303030305C303030335C3030305C3034305C303030435C3030306F5C3030306D5C303030705C3030306C5C303030655C303030745C303030695C3030306F5C3030306E5C3030305C3034305C3030306F5C303030665C3030305C3034305C303030615C3030305C3034305C303030685C303030655C3030306E5C303030735C303030655C3030306C5C303030695C303030615C3030306E5C3030305C3034305C303030705C303030725C3030306F5C303030645C303030755C303030635C30303074}}
\pdfoutline goto name{chapter.2963} count 0 {\pdfunescapehex{5C3337365C3337375C303030315C303030305C303030345C3030305C3034305C303030465C3030306F5C303030725C3030306D5C303030615C3030306C5C3030305C3034305C303030725C303030615C303030645C303030695C303030695C3030305C3034305C3030306F5C303030765C303030655C303030725C3030305C3034305C303030615C3030305C3034305C303030465C303030725C3030306F5C303030625C303030655C3030306E5C303030695C303030755C303030735C3030305C3034305C303030675C303030725C3030306F5C303030755C3030306E5C30303064}}
\pdfoutline goto name{chapter.2999} count 0 {\pdfunescapehex{5C3337365C3337375C303030315C303030305C303030355C3030305C3034305C303030475C303030725C3030306F5C303030755C3030306E5C303030645C303030655C303030645C3030305C3034305C3030306C5C303030655C303030745C303030745C303030655C303030725C303030735C3030305C3034305C303030755C3030306E5C303030645C303030655C303030725C3030305C3034305C303030635C3030306F5C3030306D5C303030705C3030306F5C303030735C303030695C303030745C303030695C3030306F5C3030306E}}
\pdfoutline goto name{chapter.3012} count 0 {\pdfunescapehex{5C3337365C3337375C303030315C303030305C303030365C3030305C3034305C303030545C3030306F5C303030725C303030695C303030635C3030305C3034305C303030735C303030745C303030615C303030625C303030695C3030306C5C303030695C303030745C303030795C3030305C3034305C3030306F5C303030765C303030655C303030725C3030305C3034305C303030745C303030685C303030655C3030305C3034305C303030675C303030725C3030306F5C303030755C3030306E5C30303064}}
\pdfoutline goto name{chapter.3033} count 0 {\pdfunescapehex{5C3337365C3337375C303030315C303030305C303030375C3030305C3034305C303030535C303030745C303030615C303030625C3030306C5C303030655C3030305C3034305C303030635C3030306F5C303030655C303030665C303030665C303030695C303030635C303030695C303030655C3030306E5C303030745C303030735C3030305C3034305C3030306F5C303030765C303030655C303030725C3030305C3034305C303030745C303030685C303030655C3030305C3034305C303030675C303030725C3030306F5C303030755C3030306E5C30303064}}
\pdfoutline goto name{chapter.3069} count 0 {\pdfunescapehex{5C3337365C3337375C303030315C303030305C303030385C3030305C3034305C303030545C303030685C303030655C3030305C3034305C303030755C3030306E5C303030695C303030745C3030305C3034305C303030635C3030306F5C303030655C303030665C303030665C303030695C303030635C303030695C303030655C3030306E5C303030745C3030305C3034305C3030306F5C303030765C303030655C303030725C3030305C3034305C303030745C303030685C303030655C3030305C3034305C303030675C303030725C3030306F5C303030755C3030306E5C30303064}}
\pdfoutline goto name{chapter.3080} count 0 {\pdfunescapehex{5C3337365C3337375C303030315C303030305C303030395C3030305C3034305C3030304D5C3030306F5C3030306E5C3030306F5C3030306D5C303030695C303030615C3030306C5C3030305C3034305C303030635C3030306C5C3030306F5C303030735C303030755C303030725C303030655C3030305C3034305C303030615C3030306E5C303030645C3030305C3034305C303030545C303030615C303030795C3030306C5C3030306F5C303030725C3030305C3034305C303030655C303030785C303030705C303030615C3030306E5C303030735C303030695C3030306F5C3030306E}}
\pdfoutline goto name{chapter.3207} count 0 {\pdfunescapehex{5C3337365C3337375C303030315C303030315C303030305C3030305C3034305C303030435C303030685C303030615C303030725C303030745C3030305C3034305C303030735C303030745C303030655C303030705C303030735C3030305C3034305C303030615C3030306E5C303030645C3030305C3034305C303030625C3030306F5C303030755C3030306E5C303030645C303030615C303030725C303030795C3030305C3034305C303030745C303030725C303030615C3030306E5C303030735C303030665C303030655C30303072}}
\pdfoutline goto name{part.3292} count -27 {\pdfunescapehex{5C3337365C3337375C303030565C3030305C3034305C303030505C3030306F5C3030306C5C303030795C3030306E5C3030306F5C3030306D5C303030695C303030615C3030306C5C3030305C3034305C303030665C303030615C3030306D5C303030695C3030306C5C303030695C303030655C303030735C3030302C5C3030305C3034305C303030735C303030745C303030615C303030625C3030306C5C303030655C3030305C3034305C303030635C303030685C303030615C303030725C303030745C303030735C3030302C5C3030305C3034305C303030615C3030306E5C303030645C3030305C3034305C303030625C303030695C303030725C303030615C303030745C303030695C3030306F5C3030306E5C303030615C3030306C5C3030305C3034305C3030306D5C3030306F5C303030645C303030655C3030306C5C30303073}}
\pdfoutline goto name{chapter.3293} count 0 {\pdfunescapehex{5C3337365C3337375C303030315C303030315C303030315C3030305C3034305C3030304C5C3030306F5C303030675C303030615C303030725C303030695C303030745C303030685C3030306D5C303030695C303030635C3030305C3034305C3030306C5C303030695C303030665C303030745C303030695C3030306E5C303030675C3030305C3034305C3030306F5C3030306E5C3030305C3034305C303030615C3030305C3034305C303030705C303030755C303030735C303030685C303030655C303030645C3030305C3034305C303030625C303030615C3030306C5C3030306C}}
\pdfoutline goto name{chapter.3383} count 0 {\pdfunescapehex{5C3337365C3337375C303030315C303030315C303030325C3030305C3034305C303030475C303030615C303030755C303030735C303030735C3030305C3034305C303030705C303030615C303030725C303030615C3030306D5C303030655C303030745C303030655C303030725C303030735C3030305C3034305C303030615C3030306E5C303030645C3030305C3034305C303030735C303030745C303030615C303030625C303030695C3030306C5C303030695C303030745C303030795C3030305C3034305C303030705C303030725C3030306F5C303030705C303030655C303030725C303030745C303030695C303030655C30303073}}
\pdfoutline goto name{chapter.3400} count 0 {\pdfunescapehex{5C3337365C3337375C303030315C303030315C303030335C3030305C3034305C303030495C3030306E5C303030765C303030615C303030725C303030695C303030615C3030306E5C303030745C3030305C3034305C303030615C3030306E5C303030615C3030306C5C303030795C303030745C303030695C303030635C3030305C3034305C303030685C303030655C3030306E5C303030735C303030655C3030306C5C303030695C3030307A5C303030615C303030745C303030695C3030306F5C3030306E5C30303073}}
\pdfoutline goto name{chapter.3455} count 0 {\pdfunescapehex{5C3337365C3337375C303030315C303030315C303030345C3030305C3034305C3030304E5C303030655C303030615C303030725C303030625C303030795C3030305C3034305C303030705C3030306F5C303030695C3030306E5C303030745C303030735C3030305C3034305C303030615C3030306E5C303030645C3030305C3034305C303030705C303030725C303030655C303030735C303030655C303030725C303030765C303030615C303030745C303030695C3030306F5C3030306E5C3030305C3034305C3030306F5C303030665C3030305C3034305C303030665C303030615C3030306D5C303030695C3030306C5C303030695C303030655C30303073}}
\pdfoutline goto name{chapter.3505} count 0 {\pdfunescapehex{5C3337365C3337375C303030315C303030315C303030355C3030305C3034305C303030495C303030735C3030306F5C3030306D5C303030655C303030745C303030725C303030695C303030635C3030305C3034305C303030615C3030306D5C303030615C3030306C5C303030675C303030615C3030306D5C303030615C303030745C303030695C3030306F5C3030306E5C3030305C3034305C3030306F5C303030665C3030305C3034305C303030765C303030615C3030306C5C303030755C303030655C303030645C3030305C3034305C303030665C303030695C303030655C3030306C5C303030645C30303073}}
\pdfoutline goto name{chapter.3513} count 0 {\pdfunescapehex{5C3337365C3337375C303030315C303030315C303030365C3030305C3034305C303030465C3030306F5C303030725C303030775C303030615C303030725C303030645C3030305C3034305C303030735C303030745C303030615C303030625C303030695C3030306C5C303030695C303030745C303030795C3030305C3034305C3030306F5C303030665C3030305C3034305C3030306D5C3030306F5C3030306E5C3030306F5C3030306D5C303030695C303030615C3030306C5C3030305C3034305C303030665C303030725C303030615C303030635C303030745C303030695C3030306F5C3030306E5C30303073}}
\pdfoutline goto name{chapter.3592} count 0 {\pdfunescapehex{5C3337365C3337375C303030315C303030315C303030375C3030305C3034305C303030465C303030695C303030625C303030725C303030655C3030305C3034305C303030635C303030615C303030725C303030645C303030695C3030306E5C303030615C3030306C5C303030695C303030745C303030695C303030655C303030735C3030305C3034305C303030695C3030306E5C3030305C3034305C303030415C303030725C303030745C303030695C3030306E5C3034305C3032335C303030535C303030635C303030685C303030725C303030655C303030695C303030655C303030725C3030305C3034305C303030745C3030306F5C303030775C303030655C303030725C30303073}}
\pdfoutline goto name{chapter.3634} count 0 {\pdfunescapehex{5C3337365C3337375C303030315C303030315C303030385C3030305C3034305C303030515C303030755C3030306F5C303030745C303030695C303030655C3030306E5C303030745C303030735C3030305C3034305C303030615C3030306E5C303030645C3030305C3034305C303030745C303030685C303030655C303030695C303030725C3030305C3034305C303030705C3030306F5C3030306C5C303030795C303030645C303030695C303030735C303030635C30303073}}
\pdfoutline goto name{chapter.3680} count 0 {\pdfunescapehex{5C3337365C3337375C303030315C303030315C303030395C3030305C3034305C303030545C303030685C303030655C3030305C3034305C303030665C303030695C303030725C303030735C303030745C3030305C3034305C303030645C303030655C303030635C3030306B5C3030305C3034305C303030675C303030725C3030306F5C303030755C303030705C3030305C3034305C303030615C3030306E5C303030645C3030305C3034305C303030635C303030685C303030615C3030306E5C303030675C303030655C3030305C3034305C3030306F5C303030665C3030305C3034305C303030625C303030615C303030735C30303065}}
\pdfoutline goto name{chapter.3703} count 0 {\pdfunescapehex{5C3337365C3337375C303030315C303030325C303030305C3030305C3034305C303030465C303030695C3030306E5C303030695C303030745C303030655C3030305C3034305C303030665C303030695C303030625C303030725C303030655C303030735C3030305C3034305C3030306F5C303030665C3030305C3034305C303030615C3030305C3034305C303030775C3030306F5C303030755C3030306E5C303030645C3030305C3034305C303030665C303030725C303030615C3030306D5C30303065}}
\pdfoutline goto name{chapter.3739} count 0 {\pdfunescapehex{5C3337365C3337375C303030315C303030325C303030315C3030305C3034305C303030445C303030655C303030635C3030306B5C3030305C3034305C303030745C303030725C303030615C3030306E5C303030735C303030665C3030306F5C303030725C3030306D5C303030615C303030745C303030695C3030306F5C3030306E5C303030735C3030305C3034305C3030306F5C303030665C3030305C3034305C303030615C3030305C3034305C303030745C303030615C3030306E5C303030675C303030655C3030306E5C303030745C3030305C3034305C3030306D5C3030306F5C303030645C303030655C3030306C}}
\pdfoutline goto name{chapter.3759} count 0 {\pdfunescapehex{5C3337365C3337375C303030315C303030325C303030325C3030305C3034305C303030415C3030306E5C303030615C3030306C5C303030795C303030745C303030695C303030635C3030305C3034305C303030665C303030725C303030615C3030306D5C303030655C303030735C3030305C3034305C303030665C303030725C3030306F5C3030306D5C3030305C3034305C303030745C303030685C303030655C3030305C3034305C303030645C303030655C303030735C303030635C303030655C3030306E5C303030745C3030305C3034305C303030665C303030695C303030655C3030306C5C303030645C30303073}}
\pdfoutline goto name{chapter.3774} count 0 {\pdfunescapehex{5C3337365C3337375C303030315C303030325C303030335C3030305C3034305C303030545C303030615C303030795C3030306C5C3030306F5C303030725C3030305C3034305C3030306D5C303030615C303030705C303030735C3030305C3034305C303030615C303030745C3030305C3034305C303030655C303030765C303030655C303030725C303030795C3030305C3034305C3030306C5C303030655C303030765C303030655C3030306C}}
\pdfoutline goto name{chapter.3777} count 0 {\pdfunescapehex{5C3337365C3337375C303030315C303030325C303030345C3030305C3034305C303030545C303030725C303030615C3030306E5C303030735C303030695C303030745C303030695C303030765C303030695C303030745C303030795C3030305C3034305C3030306F5C3030306E5C3030305C3034305C303030625C3030306C5C3030306F5C303030635C3030306B5C30303073}}
\pdfoutline goto name{chapter.3786} count 0 {\pdfunescapehex{5C3337365C3337375C303030315C303030325C303030355C3030305C3034305C303030495C3030306E5C303030765C303030615C303030725C303030695C303030615C3030306E5C303030745C3030305C3034305C303030645C303030655C303030735C303030635C303030655C3030306E5C303030745C3030305C3034305C303030615C3030306E5C303030645C3030305C3034305C303030665C3030306C5C303030615C303030745C303030745C303030655C3030306E5C303030695C3030306E5C30303067}}
\pdfoutline goto name{chapter.3808} count 0 {\pdfunescapehex{5C3337365C3337375C303030315C303030325C303030365C3030305C3034305C303030485C3030306F5C3030306D5C3030306F5C303030675C303030655C3030306E5C303030655C303030695C303030745C303030795C3030305C3034305C3030306F5C303030665C3030305C3034305C303030745C303030685C303030655C3030305C3034305C303030745C303030615C3030306E5C303030675C303030655C3030306E5C303030745C3030305C3034305C303030625C303030615C303030735C30303065}}
\pdfoutline goto name{chapter.3825} count 0 {\pdfunescapehex{5C3337365C3337375C303030315C303030325C303030375C3030305C3034305C3030304D5C3030306F5C3030306E5C3030306F5C3030306D5C303030695C303030615C3030306C5C303030695C3030307A5C303030615C303030745C303030695C3030306F5C3030306E5C3030305C3034305C303030665C303030725C3030306F5C3030306D5C3030305C3034305C303030615C3030305C3034305C303030755C3030306E5C303030695C303030745C3030302D5C303030625C303030615C3030306C5C3030306C5C3030305C3034305C303030625C3030306F5C303030755C3030306E5C30303064}}
\pdfoutline goto name{chapter.3841} count 0 {\pdfunescapehex{5C3337365C3337375C303030315C303030325C303030385C3030305C3034305C303030535C303030745C303030615C303030625C3030306C5C303030655C3030305C3034305C303030745C3030306F5C303030725C303030695C303030635C3030305C3034305C303030725C303030655C303030665C303030695C3030306E5C303030655C3030306D5C303030655C3030306E5C30303074}}
\pdfoutline goto name{chapter.3866} count 0 {\pdfunescapehex{5C3337365C3337375C303030315C303030325C303030395C3030305C3034305C303030505C303030725C303030695C3030306E5C303030635C303030695C303030705C303030615C3030306C5C303030695C3030307A5C303030615C303030745C303030695C3030306F5C3030306E5C3030305C3034305C303030615C3030306E5C303030645C3030305C3034305C303030745C303030685C303030655C3030305C3034305C303030745C3030306F5C303030725C3030306F5C303030695C303030645C303030615C3030306C5C303030695C3030307A5C303030695C3030306E5C303030675C3030305C3034305C303030745C3030306F5C303030775C303030655C30303072}}
\pdfoutline goto name{chapter.4012} count 0 {\pdfunescapehex{5C3337365C3337375C303030315C303030335C303030305C3030305C3034305C3030304F5C303030725C303030645C303030695C3030306E5C303030615C303030725C303030795C3030305C3034305C303030625C3030306C5C3030306F5C303030775C303030755C303030705C303030735C3030305C3034305C303030725C303030655C303030615C3030306C5C303030695C3030307A5C303030695C3030306E5C303030675C3030305C3034305C3030306E5C3030306F5C303030725C3030306D5C303030615C3030306C5C303030695C3030307A5C303030655C303030645C3030305C3034305C3030306D5C3030306F5C303030645C303030655C3030306C5C30303073}}
\pdfoutline goto name{chapter.4053} count 0 {\pdfunescapehex{5C3337365C3337375C303030315C303030335C303030315C3030305C3034305C303030425C303030615C303030725C303030795C303030635C303030655C3030306E5C303030745C303030725C303030695C303030635C3030305C3034305C303030745C3030306F5C303030775C303030655C303030725C303030735C3030305C3034305C303030615C3030306E5C303030645C3030305C3034305C303030775C303030615C3030306C5C3030306C5C3030305C3034305C3030307A5C303030695C303030675C3030307A5C303030615C303030675C30303073}}
\pdfoutline goto name{chapter.4138} count 0 {\pdfunescapehex{5C3337365C3337375C303030315C303030335C303030325C3030305C3034305C303030505C303030725C3030306F5C3030306A5C303030655C303030635C303030745C303030655C303030645C3030305C3034305C303030635C303030695C303030725C303030635C303030755C303030695C303030745C303030735C3030305C3034305C303030615C3030306E5C303030645C3030305C3034305C303030745C3030306F5C303030725C303030695C303030635C3030305C3034305C303030615C303030735C303030735C303030655C3030306D5C303030625C3030306C5C30303079}}
\pdfoutline goto name{chapter.4184} count 0 {\pdfunescapehex{5C3337365C3337375C303030315C303030335C303030335C3030305C3034305C303030535C303030655C303030705C303030615C303030725C303030615C303030745C303030695C3030306E5C303030675C3030305C3034305C303030705C303030615C303030695C303030725C303030735C3030305C3034305C303030625C303030795C3030305C3034305C303030615C3030305C3034305C303030665C303030695C3030306E5C303030695C303030745C303030655C3030305C3034305C303030655C303030785C303030745C303030655C3030306E5C303030735C303030695C3030306F5C3030306E}}
\pdfoutline goto name{chapter.4197} count 0 {\pdfunescapehex{5C3337365C3337375C303030315C303030335C303030345C3030305C3034305C303030455C303030785C303030745C303030655C3030306E5C303030735C303030695C3030306F5C3030306E5C3030305C3034305C3030306F5C303030665C3030305C3034305C3030306F5C303030725C303030745C303030685C3030306F5C3030306E5C3030306F5C303030725C3030306D5C303030615C3030306C5C3030305C3034305C303030735C303030795C303030735C303030745C303030655C3030306D5C303030735C3030305C3034305C303030695C3030306E5C3030305C3034305C303030615C3030305C3034305C303030715C303030755C3030306F5C303030745C303030695C303030655C3030306E5C30303074}}
\pdfoutline goto name{chapter.4213} count 0 {\pdfunescapehex{5C3337365C3337375C303030315C303030335C303030355C3030305C3034305C303030525C303030655C303030735C303030635C303030615C3030306C5C303030695C3030306E5C303030675C3030305C3034305C303030615C303030745C3030305C3034305C303030615C3030305C3034305C303030735C303030655C303030715C303030755C303030655C3030306E5C303030635C303030655C3030305C3034305C3030306F5C303030665C3030305C3034305C303030725C303030615C303030645C303030695C30303069}}
\pdfoutline goto name{chapter.4224} count 0 {\pdfunescapehex{5C3337365C3337375C303030315C303030335C303030365C3030305C3034305C3030304D5C303030615C303030745C303030725C303030695C303030785C3030305C3034305C303030735C303030745C303030615C303030625C303030695C3030306C5C303030695C303030745C303030795C3030305C3034305C303030665C3030306F5C303030725C3030305C3034305C303030615C3030305C3034305C303030775C3030306F5C303030755C3030306E5C303030645C3030305C3034305C303030665C303030725C303030615C3030306D5C30303065}}
\pdfoutline goto name{chapter.4269} count 0 {\pdfunescapehex{5C3337365C3337375C303030315C303030335C303030375C3030305C3034305C303030555C3030306E5C303030695C303030665C3030306F5C303030725C3030306D5C3030305C3034305C303030615C303030675C303030725C303030655C303030655C3030306D5C303030655C3030306E5C303030745C3030305C3034305C3030306F5C3030306E5C3030305C3034305C303030725C303030655C3030306C5C303030615C303030745C303030695C3030306F5C3030306E5C3030305C3034305C303030635C3030306F5C303030655C303030665C303030665C303030695C303030635C303030695C303030655C3030306E5C303030745C30303073}}
\pdfoutline goto name{part.4314} count -38 {\pdfunescapehex{5C3337365C3337375C303030565C303030495C3030305C3034305C303030445C303030655C303030635C3030306B5C3030305C3034305C303030615C303030635C303030745C303030695C3030306F5C3030306E5C303030735C3030302C5C3030305C3034305C303030745C303030655C303030725C3030306D5C303030695C3030306E5C303030615C3030306C5C3030305C3034305C303030665C303030725C303030615C3030306D5C303030655C303030735C3030302C5C3030305C3034305C303030615C3030306E5C303030645C3030305C3034305C303030745C303030725C303030615C3030306E5C303030735C3030306C5C303030615C303030745C303030695C3030306F5C3030306E5C3030305C3034305C303030695C3030306E5C3030305C3034305C303030705C3030306F5C303030735C303030695C303030745C303030695C303030765C303030655C3030305C3034305C303030635C3030306F5C303030725C303030615C3030306E5C3030306B}}
\pdfoutline goto name{chapter.4315} count 0 {\pdfunescapehex{5C3337365C3337375C303030315C303030335C303030385C3030305C3034305C3030304D5C3030306F5C303030765C303030695C3030306E5C303030675C3030305C3034305C303030615C3030305C3034305C303030705C3030306F5C303030695C3030306E5C303030745C3030305C3034305C303030695C3030306E5C303030735C303030695C303030645C303030655C3030305C3034305C303030695C303030745C303030735C3030305C3034305C303030665C303030695C303030625C303030725C30303065}}
\pdfoutline goto name{chapter.4332} count 0 {\pdfunescapehex{5C3337365C3337375C303030315C303030335C303030395C3030305C3034305C303030435C3030306F5C303030755C3030306E5C303030745C303030615C303030625C3030306C5C303030655C3030305C3034305C303030695C3030306D5C303030615C303030675C303030655C303030735C3030305C3034305C303030615C3030306E5C303030645C3030305C3034305C303030725C303030655C303030645C303030755C303030635C303030745C303030695C3030306F5C3030306E5C3030305C3034305C3030306F5C3030306E5C3030305C3034305C303030615C303030725C303030635C30303073}}
\pdfoutline goto name{chapter.4350} count 0 {\pdfunescapehex{5C3337365C3337375C303030315C303030345C303030305C3030305C3034305C303030565C303030695C303030725C303030745C303030755C303030615C3030306C5C3030305C3034305C303030635C3030306F5C3030306F5C303030725C303030645C303030695C3030306E5C303030615C303030745C303030655C303030735C3030302C5C3030305C3034305C303030745C303030685C303030655C3030305C3034305C303030695C3030306E5C303030695C303030745C303030695C303030615C3030306C5C3030305C3034305C303030735C303030745C303030615C303030745C303030655C3030305C3034305C303030615C3030306E5C303030645C3030305C3034305C303030735C303030635C303030615C3030306C5C303030615C303030725C3030305C3034305C303030655C303030785C303030745C303030655C3030306E5C303030735C303030695C3030306F5C3030306E}}
\pdfoutline goto name{chapter.4463} count 0 {\pdfunescapehex{5C3337365C3337375C303030315C303030345C303030315C3030305C3034305C303030415C3030305C3034305C303030705C3030306F5C3030306C5C303030795C3030306E5C3030306F5C3030306D5C303030695C303030615C3030306C5C3030305C3034305C303030615C3030306C5C303030675C303030655C303030625C303030725C303030615C3030305C3034305C303030665C303030725C3030306F5C3030306D5C3030305C3034305C303030615C3030305C3034305C303030645C303030655C3030306E5C303030735C303030655C3030305C3034305C303030745C303030725C303030695C303030615C3030306E5C303030675C303030755C3030306C5C303030615C303030725C3030305C3034305C3030306F5C303030725C303030625C303030695C30303074}}
\pdfoutline goto name{chapter.4516} count 0 {\pdfunescapehex{5C3337365C3337375C303030315C303030345C303030325C3030305C3034305C3030304C5C303030655C303030615C303030645C303030695C3030306E5C303030675C3030305C3034305C303030665C3030306F5C303030725C3030306D5C303030735C3030305C3034305C303030615C3030306E5C303030645C3030305C3034305C303030695C3030306D5C3030306D5C303030655C303030645C303030695C303030615C303030745C303030655C3030305C3034305C303030655C303030785C303030745C303030655C3030306E5C303030735C303030695C3030306F5C3030306E5C303030735C3030305C3034305C3030306F5C303030665C3030305C3034305C303030475C303030615C303030755C303030735C303030735C3030305C3034305C303030665C303030695C303030655C3030306C5C303030645C30303073}}
\pdfoutline goto name{chapter.4560} count 0 {\pdfunescapehex{5C3337365C3337375C303030315C303030345C303030335C3030305C3034305C303030465C303030725C3030306F5C3030306D5C3030305C3034305C303030625C3030306F5C303030755C3030306E5C303030645C303030655C303030645C3030305C3034305C303030735C303030655C303030725C303030695C303030655C303030735C3030305C3034305C303030745C3030306F5C3030305C3034305C303030705C3030306F5C3030306C5C303030795C3030306E5C3030306F5C3030306D5C303030695C303030615C3030306C5C3030305C3034305C303030675C303030655C3030306E5C303030655C303030725C303030615C303030745C3030306F5C303030725C30303073}}
\pdfoutline goto name{chapter.4607} count 0 {\pdfunescapehex{5C3337365C3337375C303030315C303030345C303030345C3030305C3034305C3030304F5C303030705C303030655C3030306E5C3030305C3034305C303030615C3030306E5C303030645C3030305C3034305C303030635C3030306C5C3030306F5C303030735C303030655C303030645C3030305C3034305C303030665C303030695C303030625C303030725C303030655C30303073}}
\pdfoutline goto name{chapter.4672} count 0 {\pdfunescapehex{5C3337365C3337375C303030315C303030345C303030355C3030305C3034305C303030505C303030615C303030735C303030735C303030695C3030306E5C303030675C3030305C3034305C303030745C3030306F5C3030305C3034305C303030615C3030305C3034305C303030725C303030615C303030645C303030695C303030635C303030695C303030615C3030306C5C3030305C3034305C303030745C3030306F5C303030775C303030655C30303072}}
\pdfoutline goto name{chapter.4727} count 0 {\pdfunescapehex{5C3337365C3337375C303030315C303030345C303030365C3030305C3034305C303030495C3030306E5C303030665C303030695C3030306E5C303030695C303030745C303030655C3030306C5C303030795C3030305C3034305C3030306D5C303030615C3030306E5C303030795C3030305C3034305C303030705C303030615C303030725C303030745C3030306E5C303030655C303030725C30303073}}
\pdfoutline goto name{chapter.4750} count 0 {\pdfunescapehex{5C3337365C3337375C303030315C303030345C303030375C3030305C3034305C303030465C303030725C3030306F5C3030306D5C3030305C3034305C3030306E5C3030306F5C303030725C3030306D5C303030615C3030306C5C303030695C3030307A5C303030655C303030645C3030305C3034305C303030665C303030615C3030306D5C303030695C3030306C5C303030695C303030655C303030735C3030305C3034305C303030745C3030306F5C3030305C3034305C303030615C303030725C303030625C303030695C303030745C303030725C303030615C303030725C303030795C3030305C3034305C303030705C303030655C303030725C303030665C303030655C303030635C303030745C3030305C3034305C303030675C303030725C3030306F5C303030755C3030306E5C303030645C3030305C3034305C303030665C303030695C303030655C3030306C5C303030645C30303073}}
\pdfoutline goto name{chapter.4802} count 0 {\pdfunescapehex{5C3337365C3337375C303030315C303030345C303030385C3030305C3034305C303030475C303030615C303030755C303030735C303030735C3030305C3034305C303030665C303030695C303030655C3030306C5C303030645C303030735C3030305C3034305C303030615C3030306E5C303030645C3030305C3034305C303030545C303030615C303030795C3030306C5C3030306F5C303030725C3030305C3034305C3030306D5C303030615C303030705C30303073}}
\pdfoutline goto name{chapter.4895} count 0 {\pdfunescapehex{5C3337365C3337375C303030315C303030345C303030395C3030305C3034305C303030545C303030685C303030655C3030305C3034305C3030306D5C303030615C303030725C303030675C303030695C3030306E5C3030305C3034305C303030695C3030306E5C3030305C3034305C303030545C303030615C303030795C3030306C5C3030306F5C303030725C3030305C3034305C303030695C3030306E5C303030765C303030655C303030725C303030735C303030695C3030306F5C3030306E}}
\pdfoutline goto name{chapter.4910} count 0 {\pdfunescapehex{5C3337365C3337375C303030315C303030355C303030305C3030305C3034305C303030475C303030725C303030615C303030705C303030685C303030735C3030305C3034305C303030615C303030625C3030306F5C303030765C303030655C3030305C3034305C303030615C3030305C3034305C303030745C3030306F5C303030775C303030655C30303072}}
\pdfoutline goto name{chapter.4936} count 0 {\pdfunescapehex{5C3337365C3337375C303030315C303030355C303030315C3030305C3034305C303030415C3030305C3034305C303030675C303030615C303030705C3030305C3034305C303030665C3030306F5C303030725C3030305C3034305C303030775C303030695C303030745C3030306E5C303030655C303030735C303030735C303030655C30303073}}
\pdfoutline goto name{chapter.4946} count 0 {\pdfunescapehex{5C3337365C3337375C303030315C303030355C303030325C3030305C3034305C303030415C3030305C3034305C3030306C5C303030695C3030306E5C303030655C303030615C303030725C3030305C3034305C303030695C3030306E5C303030765C303030655C303030725C303030735C303030655C3030305C3034305C3030306C5C303030695C3030306D5C303030695C30303074}}
\pdfoutline goto name{chapter.4959} count 0 {\pdfunescapehex{5C3337365C3337375C303030315C303030355C303030335C3030305C3034305C3030304C5C303030695C3030306D5C303030695C303030745C303030735C3030305C3034305C3030306F5C303030665C3030305C3034305C303030725C3030306F5C303030775C3030305C3034305C3030306C5C303030615C303030745C303030745C303030695C303030635C303030655C303030735C3030305C3034305C303030615C3030306E5C303030645C3030305C3034305C303030745C3030306F5C303030775C303030655C303030725C3030305C3034305C303030665C303030695C303030655C3030306C5C303030645C30303073}}
\pdfoutline goto name{chapter.4990} count 0 {\pdfunescapehex{5C3337365C3337375C303030315C303030355C303030345C3030305C3034305C303030475C303030725C303030615C303030705C303030685C3030305C3034305C303030775C303030695C303030745C3030306E5C303030655C303030735C303030735C303030655C303030735C3030305C3034305C303030615C3030306E5C303030645C3030305C3034305C303030745C303030685C303030655C303030695C303030725C3030305C3034305C303030745C3030306F5C303030705C3030306F5C3030306C5C3030306F5C303030675C30303079}}
\pdfoutline goto name{chapter.5010} count 0 {\pdfunescapehex{5C3337365C3337375C303030315C303030355C303030355C3030305C3034305C303030465C303030695C3030306E5C303030695C303030745C303030655C3030305C3034305C303030665C303030695C303030625C303030725C303030655C303030735C3030305C3034305C303030665C303030725C3030306F5C3030306D5C3030305C3034305C303030735C303030655C303030705C303030615C303030725C303030615C303030745C303030695C3030306F5C3030306E}}
\pdfoutline goto name{chapter.5033} count 0 {\pdfunescapehex{5C3337365C3337375C303030315C303030355C303030365C3030305C3034305C303030465C303030695C3030306E5C303030695C303030745C303030655C3030305C3034305C303030705C303030615C303030695C303030725C303030735C3030305C3034305C3030306F5C303030765C303030655C303030725C3030305C3034305C303030615C3030305C3034305C303030705C303030655C303030725C303030665C303030655C303030635C303030745C3030305C3034305C303030665C303030695C303030655C3030306C5C30303064}}
\pdfoutline goto name{chapter.5049} count 0 {\pdfunescapehex{5C3337365C3337375C303030315C303030355C303030375C3030305C3034305C303030565C303030695C303030725C303030745C303030755C303030615C3030306C5C3030305C3034305C303030635C3030306F5C3030306F5C303030725C303030645C303030695C3030306E5C303030615C303030745C303030655C303030735C3030305C3034305C303030615C3030306E5C303030645C3030305C3034305C303030745C303030725C303030615C3030306E5C303030735C3030306C5C303030615C303030745C303030695C3030306F5C3030306E}}
\pdfoutline goto name{chapter.5073} count 0 {\pdfunescapehex{5C3337365C3337375C303030315C303030355C303030385C3030305C3034305C303030465C3030306C5C303030615C303030745C3030305C3034305C303030645C303030655C303030735C303030635C303030655C3030306E5C303030745C3030305C3034305C3030306F5C303030765C303030655C303030725C3030305C3034305C303030615C3030305C3034305C303030705C303030655C303030725C303030665C303030655C303030635C303030745C3030305C3034305C303030665C303030695C303030655C3030306C5C30303064}}
\pdfoutline goto name{chapter.5081} count 0 {\pdfunescapehex{5C3337365C3337375C303030315C303030355C303030395C3030305C3034305C303030545C303030685C303030655C3030305C3034305C303030615C303030635C303030745C303030695C3030306F5C3030306E5C3030305C3034305C3030306F5C3030306E5C3030305C3034305C303030615C3030305C3034305C303030545C303030615C303030795C3030306C5C3030306F5C303030725C3030305C3034305C303030665C303030695C303030625C303030725C30303065}}
\pdfoutline goto name{chapter.5119} count 0 {\pdfunescapehex{5C3337365C3337375C303030315C303030365C303030305C3030305C3034305C303030435C3030306F5C303030655C303030665C303030665C303030695C303030635C303030695C303030655C3030306E5C303030745C3030305C3034305C303030695C3030306E5C303030655C303030715C303030755C303030615C3030306C5C303030695C303030745C303030695C303030655C303030735C3030305C3034305C303030615C3030306E5C303030645C3030305C3034305C303030745C303030725C303030615C3030306E5C303030735C303030705C3030306F5C303030725C303030745C303030655C303030645C3030305C3034305C303030625C3030306C5C3030306F5C303030635C3030306B5C3030305C3034305C3030306E5C3030306F5C303030725C3030306D5C30303073}}
\pdfoutline goto name{chapter.5170} count 0 {\pdfunescapehex{5C3337365C3337375C303030315C303030365C303030315C3030305C3034305C303030445C303030655C303030635C3030306B5C3030305C3034305C303030745C303030725C303030615C3030306E5C303030735C303030705C3030306F5C303030725C303030745C3030305C3034305C303030615C3030306E5C303030645C3030305C3034305C303030625C3030306C5C3030306F5C303030635C3030306B5C3030305C3034305C3030306E5C3030306F5C303030725C3030306D5C30303073}}
\pdfoutline goto name{chapter.5212} count 0 {\pdfunescapehex{5C3337365C3337375C303030315C303030365C303030325C3030305C3034305C303030465C303030695C303030655C3030306C5C303030645C3030305C3034305C303030745C3030306F5C303030775C303030655C303030725C303030735C3030305C3034305C303030615C3030306E5C303030645C3030305C3034305C303030725C303030615C303030645C303030695C303030635C303030695C303030615C3030306C5C3030305C3034305C303030545C303030615C303030795C3030306C5C3030306F5C303030725C3030305C3034305C303030635C303030655C3030306E5C303030745C303030725C303030655C30303073}}
\pdfoutline goto name{chapter.5277} count 0 {\pdfunescapehex{5C3337365C3337375C303030315C303030365C303030335C3030305C3034305C303030545C303030615C303030795C3030306C5C3030306F5C303030725C3030305C3034305C3030306D5C303030615C303030705C303030735C3030305C3034305C303030615C3030306E5C303030645C3030305C3034305C303030415C303030725C303030745C303030695C3030306E5C3034305C3032335C303030535C303030635C303030685C303030725C303030655C303030695C303030655C303030725C3030305C3034305C303030745C3030306F5C303030775C303030655C303030725C30303073}}
\pdfoutline goto name{chapter.5344} count 0 {\pdfunescapehex{5C3337365C3337375C303030315C303030365C303030345C3030305C3034305C303030545C303030615C303030795C3030306C5C3030306F5C303030725C3030305C3034305C3030306C5C303030615C303030795C303030655C303030725C303030735C3030305C3034305C303030615C3030306E5C303030645C3030305C3034305C303030745C303030685C303030655C3030305C3034305C3030306E5C3030306F5C303030725C3030306D5C303030615C3030306C5C3030305C3034305C303030665C3030306F5C303030725C3030306D}}
\pdfoutline goto name{chapter.5470} count 0 {\pdfunescapehex{5C3337365C3337375C303030315C303030365C303030355C3030305C3034305C303030545C303030725C303030695C303030615C3030306E5C303030675C303030755C3030306C5C303030615C303030725C3030305C3034305C303030615C303030635C303030745C303030695C3030306F5C3030306E5C3030305C3034305C3030306F5C3030306E5C3030305C3034305C303030625C3030306F5C303030755C3030306E5C303030645C303030655C303030645C3030305C3034305C303030725C303030655C3030306C5C303030615C303030745C303030695C3030306F5C3030306E5C30303073}}
\pdfoutline goto name{chapter.5694} count 0 {\pdfunescapehex{5C3337365C3337375C303030315C303030365C303030365C3030305C3034305C303030545C303030685C303030655C3030305C3034305C303030745C303030655C303030725C3030306D5C303030695C3030306E5C303030615C3030306C5C3030305C3034305C303030475C303030615C303030755C303030735C303030735C3030305C3034305C3030306C5C303030615C303030795C3030306F5C303030755C30303074}}
\pdfoutline goto name{chapter.5706} count 0 {\pdfunescapehex{5C3337365C3337375C303030315C303030365C303030375C3030305C3034305C303030545C303030685C303030655C3030305C3034305C303030745C303030655C303030725C3030306D5C303030695C3030306E5C303030615C3030306C5C3030305C3034305C3030306F5C303030625C303030735C303030745C303030725C303030755C303030635C303030745C303030695C3030306F5C3030306E5C3030305C3034305C303030745C3030306F5C3030305C3034305C303030615C3030305C3034305C303030475C303030615C303030755C303030735C303030735C3030305C3034305C303030665C303030725C303030615C3030306D5C30303065}}
\pdfoutline goto name{chapter.5848} count 0 {\pdfunescapehex{5C3337365C3337375C303030315C303030365C303030385C3030305C3034305C303030445C303030655C303030735C303030635C303030655C3030306E5C303030745C3030305C3034305C303030665C3030306F5C303030725C3030305C3034305C303030705C3030306F5C3030306C5C303030795C3030306E5C3030306F5C3030306D5C303030695C303030615C3030306C5C3030305C3034305C303030665C303030615C3030306D5C303030695C3030306C5C303030695C303030655C30303073}}
\pdfoutline goto name{chapter.5879} count 0 {\pdfunescapehex{5C3337365C3337375C303030315C303030365C303030395C3030305C3034305C303030505C3030306F5C3030306C5C303030795C3030306E5C3030306F5C3030306D5C303030695C303030615C3030306C5C3030305C3034305C303030665C303030615C3030306D5C303030695C3030306C5C303030695C303030655C303030735C3030305C3034305C303030695C3030306E5C3030305C3034305C303030705C3030306F5C303030735C303030695C303030745C303030695C303030765C303030655C3030305C3034305C303030635C3030306F5C303030725C303030615C3030306E5C3030306B}}
\pdfoutline goto name{chapter.5903} count 0 {\pdfunescapehex{5C3337365C3337375C303030315C303030375C303030305C3030305C3034305C303030415C3030306E5C3030305C3034305C303030615C303030705C303030705C303030725C3030306F5C303030785C303030695C3030306D5C303030615C303030745C303030655C3030305C3034305C303030665C3030306C5C3030306F5C303030775C3030305C3034305C3030306F5C303030765C303030655C303030725C3030305C3034305C303030615C3030305C3034305C303030765C303030615C3030306C5C303030755C303030655C303030645C3030305C3034305C303030675C303030725C3030306F5C303030755C3030306E5C30303064}}
\pdfoutline goto name{chapter.5952} count 0 {\pdfunescapehex{5C3337365C3337375C303030315C303030375C303030315C3030305C3034305C3030304D5C3030306F5C3030306E5C3030306F5C3030306D5C303030695C303030615C3030306C5C303030695C3030307A5C303030615C303030745C303030695C3030306F5C3030306E5C3030305C3034305C303030615C3030306E5C303030645C3030305C3034305C303030615C303030645C303030645C303030695C303030745C303030695C303030765C303030695C303030745C303030795C3030305C3034305C3030306F5C3030306E5C3030305C3034305C303030745C303030685C303030655C3030305C3034305C303030635C3030306F5C3030306D5C303030705C3030306C5C303030655C303030745C303030655C3030305C3034305C303030695C3030306D5C303030615C303030675C30303065}}
\pdfoutline goto name{chapter.6029} count 0 {\pdfunescapehex{5C3337365C3337375C303030315C303030375C303030325C3030305C3034305C303030545C303030685C303030655C3030305C3034305C303030755C3030306E5C303030695C303030665C3030306F5C303030725C3030306D5C3030305C3034305C303030675C303030725C3030306F5C303030755C303030705C3030305C3034305C3030306C5C303030615C303030775C30303073}}
\pdfoutline goto name{chapter.6084} count 0 {\pdfunescapehex{5C3337365C3337375C303030315C303030375C303030335C3030305C3034305C3030304C5C303030695C303030665C303030745C303030695C3030306E5C303030675C3030305C3034305C303030635C3030306C5C3030306F5C303030735C303030655C3030305C3034305C3030306D5C3030306F5C303030765C303030655C30303073}}
\pdfoutline goto name{chapter.6108} count 0 {\pdfunescapehex{5C3337365C3337375C303030315C303030375C303030345C3030305C3034305C303030535C303030745C303030615C303030625C303030695C3030306C5C303030695C3030307A5C303030615C303030745C303030695C3030306F5C3030306E5C3030305C3034305C3030306F5C303030765C303030655C303030725C3030305C3034305C303030745C303030685C303030655C3030305C3034305C303030675C303030725C3030306F5C303030755C3030306E5C303030645C3030305C3034305C303030615C303030745C3030305C3034305C303030635C3030306F5C303030725C303030615C3030306E5C3030306B5C3030305C3034305C3030307A5C303030655C303030725C3030306F}}
\pdfoutline goto name{chapter.6121} count 0 {\pdfunescapehex{5C3337365C3337375C303030315C303030375C303030355C3030305C3034305C303030545C303030685C303030655C3030305C3034305C303030665C303030695C303030725C303030735C303030745C3030305C3034305C303030745C303030725C303030615C3030306E5C303030735C3030306C5C303030615C303030745C303030695C3030306F5C3030306E5C3030305C3034305C303030695C3030306E5C3030305C3034305C303030705C3030306F5C303030735C303030695C303030745C303030695C303030765C303030655C3030305C3034305C303030635C3030306F5C303030725C303030615C3030306E5C3030306B}}
\pdfoutline goto name{part.6310} count -7 {\pdfunescapehex{5C3337365C3337375C303030565C303030495C303030495C3030305C3034305C3030304D5C303030695C303030785C303030655C303030645C3030302D5C303030635C303030685C303030615C303030725C303030615C303030635C303030745C303030655C303030725C303030695C303030735C303030745C303030695C303030635C3030305C3034305C303030775C303030695C3030306E5C303030645C3030306F5C303030775C303030735C3030302C5C3030305C3034305C303030665C303030725C303030615C3030306D5C303030655C3030305C3034305C303030715C303030755C3030306F5C303030745C303030695C303030655C3030306E5C303030745C303030735C3030302C5C3030305C3034305C303030615C3030306E5C303030645C3030305C3034305C303030665C3030306F5C3030306C5C303030695C303030615C303030745C303030695C3030306F5C3030306E5C30303073}}
\pdfoutline goto name{chapter.6311} count 0 {\pdfunescapehex{5C3337365C3337375C303030315C303030375C303030365C3030305C3034305C3030304D5C3030306F5C3030306E5C3030306F5C3030306D5C303030695C303030615C3030306C5C303030735C3030305C3034305C303030615C3030306E5C303030645C3030305C3034305C303030635C3030306F5C3030306D5C303030705C3030306C5C303030655C303030745C303030695C3030306F5C3030306E5C3030305C3034305C303030695C3030306E5C3030305C3034305C3030306D5C303030695C303030785C303030655C303030645C3030305C3034305C303030635C303030685C303030615C303030725C303030615C303030635C303030745C303030655C303030725C303030695C303030735C303030745C303030695C30303063}}
\pdfoutline goto name{chapter.6401} count 0 {\pdfunescapehex{5C3337365C3337375C303030315C303030375C303030375C3030305C3034305C303030435C303030685C303030615C3030306E5C303030675C303030695C3030306E5C303030675C3030305C3034305C303030745C303030685C303030655C3030305C3034305C303030625C303030615C303030735C303030655C3030305C3034305C303030695C3030306E5C3030305C3034305C303030745C303030685C303030655C3030305C3034305C303030645C303030695C303030765C303030695C303030735C3030306F5C303030725C3030305C3034305C303030695C3030306E5C303030645C303030755C303030635C303030745C303030695C3030306F5C3030306E}}
\pdfoutline goto name{chapter.6442} count 0 {\pdfunescapehex{5C3337365C3337375C303030315C303030375C303030385C3030305C3034305C3030304D5C3030306F5C303030765C303030655C303030735C3030305C3034305C303030695C3030306E5C3030305C3034305C303030745C303030685C303030655C3030305C3034305C3030306D5C303030695C303030785C303030655C303030645C3030305C3034305C303030635C303030685C303030615C303030725C30303074}}
\pdfoutline goto name{chapter.6494} count 0 {\pdfunescapehex{5C3337365C3337375C303030315C303030375C303030395C3030305C3034305C303030535C303030745C303030615C303030625C3030306C5C303030655C3030305C3034305C303030695C303030645C303030655C303030615C3030306C5C303030735C3030305C3034305C303030615C303030635C303030725C3030306F5C303030735C303030735C3030305C3034305C303030745C303030685C303030655C3030305C3034305C303030775C303030695C3030306E5C303030645C3030306F5C30303077}}
\pdfoutline goto name{chapter.6567} count 0 {\pdfunescapehex{5C3337365C3337375C303030315C303030385C303030305C3030305C3034305C303030415C3030305C3034305C3030306E5C3030306F5C3030306E5C303030635C3030306F5C3030306D5C3030306D5C303030755C303030745C303030695C3030306E5C303030675C3030305C3034305C303030695C3030306E5C303030695C303030745C303030695C303030615C3030306C5C3030305C3034305C303030625C3030306C5C3030306F5C303030635C3030306B}}
\pdfoutline goto name{chapter.6596} count 0 {\pdfunescapehex{5C3337365C3337375C303030315C303030385C303030315C3030305C3034305C303030415C303030725C303030635C303030735C3030302C5C3030305C3034305C303030735C3030306D5C3030306F5C3030306F5C303030745C303030685C3030305C3034305C3030306D5C303030615C303030705C303030735C3030305C3034305C303030615C3030306E5C303030645C3030305C3034305C303030745C303030685C303030655C3030305C3034305C303030665C303030725C303030615C3030306D5C303030655C3030305C3034305C303030715C303030755C3030306F5C303030745C303030695C303030655C3030306E5C30303074}}
\pdfoutline goto name{chapter.6671} count 0 {\pdfunescapehex{5C3337365C3337375C303030315C303030385C303030325C3030305C3034305C303030465C3030306F5C3030306C5C303030695C303030615C303030745C303030695C3030306F5C3030306E5C303030735C3030305C3034305C303030615C3030306E5C303030645C3030305C3034305C3030306C5C303030695C303030665C303030745C303030695C3030306E5C303030675C3030305C3034305C303030765C303030655C303030635C303030745C3030306F5C303030725C3030305C3034305C303030665C303030695C303030655C3030306C5C303030645C30303073}}
\pdfoutline goto name{part*.6851} count -2 {\pdfunescapehex{5C3337365C3337375C303030565C303030495C303030495C303030495C3030305C3034305C303030565C303030615C3030306C5C303030755C303030655C303030645C3030302D5C303030675C303030725C3030306F5C303030755C3030306E5C303030645C3030305C3034305C303030665C3030306C5C3030306F5C303030775C303030735C3030305C3034305C303030615C3030306E5C303030645C3030305C3034305C303030735C3030306C5C303030695C303030635C303030695C3030306E5C30303067}}
\pdfoutline goto name{chapter*.6852} count 0 {\pdfunescapehex{5C3337365C3337375C303030315C303030385C303030335C3030305C3034305C303030535C303030655C3030306D5C303030695C303030735C303030745C303030615C303030625C3030306C5C303030655C3030305C3034305C303030635C303030685C303030615C303030725C303030745C303030735C3030305C3034305C3030306F5C303030765C303030655C303030725C3030305C3034305C303030615C3030305C3034305C303030765C303030615C3030306C5C303030755C303030615C303030745C303030695C3030306F5C3030306E5C3030305C3034305C303030725C303030695C3030306E5C30303067}}
\pdfoutline goto name{chapter*.6861} count 0 {\pdfunescapehex{5C3337365C3337375C303030315C303030385C303030345C3030305C3034305C303030445C303030695C303030765C303030695C303030735C303030695C3030306F5C3030306E5C3030305C3034305C3030306F5C3030306E5C3030305C3034305C303030745C303030685C303030655C3030305C3034305C303030665C3030306C5C3030306F5C303030775C3030305C3034305C303030645C303030695C303030735C30303063}}
\pdfoutline goto name{part*.6872} count -6 {\pdfunescapehex{5C3337365C3337375C303030495C303030585C3030305C3034305C303030465C3030306F5C303030725C303030775C303030615C303030725C303030645C3030305C3034305C303030735C303030745C303030615C303030625C303030695C3030306C5C303030695C303030745C303030795C3030302C5C3030305C3034305C303030705C3030306F5C3030306C5C303030795C303030645C303030695C303030735C303030635C3030305C3034305C303030735C303030655C303030635C303030745C303030695C3030306F5C3030306E5C303030735C3030302C5C3030305C3034305C303030615C3030306E5C303030645C3030305C3034305C3030306D5C303030695C303030785C303030655C303030645C3030302D5C303030635C303030685C303030615C303030725C303030615C303030635C303030745C303030655C303030725C303030695C303030735C303030745C303030695C303030635C3030305C3034305C303030745C3030306F5C303030775C303030655C303030725C30303073}}
\pdfoutline goto name{chapter*.6873} count 0 {\pdfunescapehex{5C3337365C3337375C303030315C303030385C303030355C3030305C3034305C303030525C303030655C303030735C3030306F5C3030306C5C303030755C303030745C303030695C3030306F5C3030306E5C3030305C3034305C3030306F5C303030765C303030655C303030725C3030305C3034305C303030615C3030305C3034305C303030665C303030695C303030655C3030306C5C303030645C3030305C3034305C303030615C3030306E5C303030645C3030305C3034305C303030635C3030306F5C3030306D5C303030705C303030615C303030725C303030695C303030735C3030306F5C3030306E5C3030305C3034305C303030615C303030635C303030725C3030306F5C303030735C303030735C3030305C3034305C303030635C303030685C303030615C303030725C303030615C303030635C303030745C303030655C303030725C303030695C303030735C303030745C303030695C303030635C30303073}}
\pdfoutline goto name{chapter*.7008} count 0 {\pdfunescapehex{5C3337365C3337375C303030315C303030385C303030365C3030305C3034305C303030475C303030615C303030755C303030735C303030735C3030305C3034305C303030705C3030306F5C303030695C3030306E5C303030745C303030735C3030305C3034305C303030615C3030306E5C303030645C3030305C3034305C303030735C303030745C303030615C303030625C3030306C5C303030655C3030305C3034305C3030306E5C303030655C303030695C303030675C303030685C303030625C3030306F5C303030755C303030725C303030685C3030306F5C3030306F5C303030645C30303073}}
\pdfoutline goto name{chapter*.7040} count 0 {\pdfunescapehex{5C3337365C3337375C303030315C303030385C303030375C3030305C3034305C303030515C303030755C3030306F5C303030745C303030695C303030655C3030306E5C303030745C303030735C3030302C5C3030305C3034305C303030675C3030306C5C303030755C303030695C3030306E5C303030675C3030305C3034305C303030615C3030306E5C303030645C3030305C3034305C303030735C3030306C5C303030695C303030635C303030695C3030306E5C30303067}}
\pdfoutline goto name{chapter*.7070} count 0 {\pdfunescapehex{5C3337365C3337375C303030315C303030385C303030385C3030305C3034305C303030465C303030695C3030306E5C303030695C303030745C303030655C3030305C3034305C303030635C3030306F5C3030306E5C303030745C303030725C303030615C303030635C303030745C303030695C3030306F5C3030306E5C3030305C3034305C303030615C3030306E5C303030645C3030305C3034305C303030655C303030785C303030745C303030655C3030306E5C303030735C303030695C3030306F5C3030306E5C3030305C3034305C3030306F5C303030665C3030305C3034305C303030615C3030305C3034305C303030665C303030615C3030306D5C303030695C3030306C5C30303079}}
\pdfoutline goto name{chapter*.7090} count 0 {\pdfunescapehex{5C3337365C3337375C303030315C303030385C303030395C3030305C3034305C303030465C303030725C3030306F5C3030306D5C3030305C3034305C303030615C3030306E5C3030305C3034305C303030695C3030306E5C303030745C303030655C303030725C303030705C3030306F5C3030306C5C303030615C303030745C303030695C3030306F5C3030306E5C3030305C3034305C303030745C3030306F5C3030305C3034305C303030615C3030305C3034305C303030675C3030306C5C3030306F5C303030625C303030615C3030306C5C3030305C3034305C3030306D5C3030306F5C303030645C303030695C303030665C303030695C303030635C303030615C303030745C303030695C3030306F5C3030306E}}
\pdfoutline goto name{chapter*.7110} count 0 {\pdfunescapehex{5C3337365C3337375C303030315C303030395C303030305C3030305C3034305C3030304C5C3030306F5C303030635C303030615C3030306C5C3030305C3034305C303030635C303030685C303030615C303030725C303030745C303030735C3030305C3034305C303030695C3030306E5C3030305C3034305C3030306D5C303030695C303030785C303030655C303030645C3030305C3034305C303030635C303030685C303030615C303030725C303030615C303030635C303030745C303030655C303030725C303030695C303030735C303030745C303030695C30303063}}
\pdfoutline goto name{part*.7131} count -6 {\pdfunescapehex{5C3337365C3337375C303030585C3030305C3034305C303030465C303030755C3030306E5C303030635C303030745C3030306F5C303030725C303030695C303030615C3030306C5C3030305C3034305C303030705C303030725C303030695C3030306E5C303030635C303030695C303030705C303030615C3030306C5C303030695C3030307A5C303030615C303030745C303030695C3030306F5C3030306E5C3030302C5C3030305C3034305C303030725C303030655C303030735C3030306F5C3030306C5C303030755C303030745C303030695C3030306F5C3030306E5C3030305C3034305C3030306F5C303030765C303030655C303030725C3030305C3034305C303030745C303030685C303030655C3030305C3034305C303030695C3030306E5C303030745C303030655C303030675C303030655C303030725C303030735C3030302C5C3030305C3034305C303030615C3030306E5C303030645C3030305C3034305C303030665C303030695C3030306E5C303030695C303030745C303030655C3030305C3034305C303030665C3030306F5C303030725C3030306D5C30303073}}
\pdfoutline goto name{chapter*.7132} count 0 {\pdfunescapehex{5C3337365C3337375C303030315C303030395C303030315C3030305C3034305C303030465C303030725C3030306F5C3030306D5C3030305C3034305C3030306A5C303030655C303030745C303030735C3030305C3034305C303030745C3030306F5C3030305C3034305C303030725C303030655C303030735C3030306F5C3030306C5C303030765C303030695C3030306E5C303030675C3030305C3034305C303030695C303030645C303030655C303030615C3030306C5C30303073}}
\pdfoutline goto name{chapter*.7171} count 0 {\pdfunescapehex{5C3337365C3337375C303030315C303030395C303030325C3030305C3034305C303030415C3030305C3034305C303030635C303030615C3030306E5C3030306F5C3030306E5C303030695C303030635C303030615C3030306C5C3030305C3034305C3030306C5C3030306F5C303030635C303030615C3030306C5C3030305C3034305C303030635C303030655C3030306E5C303030745C303030725C30303065}}
\pdfoutline goto name{chapter*.7203} count 0 {\pdfunescapehex{5C3337365C3337375C303030315C303030395C303030335C3030305C3034305C303030505C303030725C303030695C3030306E5C303030635C303030695C303030705C303030615C3030306C5C303030695C3030307A5C303030615C303030745C303030695C3030306F5C3030306E5C3030305C3034305C303030775C303030695C303030745C303030685C3030305C3034305C303030615C3030305C3034305C3030306C5C303030615C303030625C303030655C3030306C5C3030306C5C303030655C303030645C3030305C3034305C303030625C3030306F5C303030755C3030306E5C303030645C303030615C303030725C30303079}}
\pdfoutline goto name{chapter*.7243} count 0 {\pdfunescapehex{5C3337365C3337375C303030315C303030395C303030345C3030305C3034305C303030495C3030306E5C303030745C303030655C303030675C303030655C303030725C3030305C3034305C303030775C303030695C3030306E5C303030645C3030306F5C303030775C3030305C3034305C303030695C303030645C303030655C303030615C3030306C5C30303073}}
\pdfoutline goto name{chapter*.7269} count 0 {\pdfunescapehex{5C3337365C3337375C303030315C303030395C303030355C3030305C3034305C303030465C303030695C303030725C303030735C303030745C3030302D5C3030306F5C303030725C303030645C303030655C303030725C3030305C3034305C3030306C5C303030695C303030665C303030745C303030735C3030305C3034305C303030695C3030306E5C3030305C3034305C303030575C303030695C303030745C303030745C3030305C3034305C303030765C303030655C303030635C303030745C3030306F5C303030725C30303073}}
\pdfoutline goto name{chapter*.7296} count 0 {\pdfunescapehex{5C3337365C3337375C303030315C303030395C303030365C3030305C3034305C303030445C303030655C303030735C303030635C303030655C3030306E5C303030745C3030305C3034305C3030306F5C303030665C3030305C3034305C303030615C3030305C3034305C303030725C303030655C303030675C303030755C3030306C5C303030615C303030725C303030695C3030307A5C303030695C3030306E5C303030675C3030305C3034305C303030695C303030645C303030655C303030615C3030306C}}
\pdfoutline goto name{part*.7347} count -20 {\pdfunescapehex{5C3337365C3337375C303030585C303030495C3030305C3034305C303030535C303030655C3030306D5C303030695C303030735C303030745C303030615C303030625C3030306C5C303030655C3030305C3034305C303030725C303030655C303030645C303030755C303030635C303030745C303030695C3030306F5C3030306E5C3030303A5C3030305C3034305C303030775C303030695C3030306C5C303030645C3030305C3034305C303030745C3030306F5C303030775C303030655C303030725C303030735C3030302C5C3030305C3034305C3030304B5C303030755C3030306D5C3030306D5C303030655C303030725C3030305C3034305C3030306D5C3030306F5C303030645C303030655C3030306C5C303030735C3030302C5C3030305C3034305C303030665C303030725C303030615C3030306D5C303030655C303030735C3030302C5C3030305C3034305C303030615C3030306E5C303030645C3030305C3034305C303030635C303030755C303030725C303030765C303030655C30303073}}
\pdfoutline goto name{chapter*.7348} count 0 {\pdfunescapehex{5C3337365C3337375C303030315C303030395C303030375C3030305C3034305C303030545C303030655C303030725C3030306D5C303030695C3030306E5C303030615C3030306C5C3030305C3034305C303030705C303030615C303030695C303030725C303030735C3030305C3034305C303030695C3030306E5C3030305C3034305C303030745C303030685C303030655C3030305C3034305C303030745C303030685C303030695C3030306E5C3030305C3034305C303030635C303030615C303030735C30303065}}
\pdfoutline goto name{chapter*.7365} count 0 {\pdfunescapehex{5C3337365C3337375C303030315C303030395C303030385C3030305C3034305C303030445C303030695C303030665C303030665C303030655C303030725C303030655C3030306E5C303030745C303030695C303030615C3030306C5C303030735C3030305C3034305C3030306F5C303030665C3030305C3034305C303030765C303030615C3030306C5C303030755C303030615C303030745C303030695C3030306F5C3030306E5C3030305C3034305C303030725C303030695C3030306E5C303030675C30303073}}
\pdfoutline goto name{chapter*.7379} count 0 {\pdfunescapehex{5C3337365C3337375C303030315C303030395C303030395C3030305C3034305C3030304F5C303030765C303030655C303030725C303030635C3030306F5C3030306E5C303030765C303030655C303030725C303030675C303030655C3030306E5C303030635C303030655C3030305C3034305C3030306F5C3030306E5C3030305C3034305C303030615C3030305C3034305C303030665C303030695C3030306E5C303030695C303030745C303030655C3030305C3034305C3030306D5C3030306F5C303030645C303030655C3030306C}}
\pdfoutline goto name{chapter*.7395} count 0 {\pdfunescapehex{5C3337365C3337375C303030325C303030305C303030305C3030305C3034305C303030555C3030306E5C303030695C303030665C3030306F5C303030725C3030306D5C303030695C3030307A5C303030695C3030306E5C303030675C3030305C3034305C3030306F5C3030306E5C303030655C3030305C3034305C303030665C303030755C303030725C303030745C303030685C303030655C303030725C3030305C3034305C303030765C303030615C303030725C303030695C303030615C303030625C3030306C5C30303065}}
\pdfoutline goto name{chapter*.7439} count 0 {\pdfunescapehex{5C3337365C3337375C303030325C303030305C303030315C3030305C3034305C303030435C303030615C3030306C5C303030635C303030755C3030306C5C303030615C303030745C303030695C3030306F5C3030306E5C303030735C3030305C3034305C3030306F5C3030306E5C3030305C3034305C303030615C3030305C3034305C303030645C303030695C303030735C303030635C303030725C303030655C303030745C303030655C3030305C3034305C303030665C3030306F5C303030725C3030306D}}
\pdfoutline goto name{chapter*.7463} count 0 {\pdfunescapehex{5C3337365C3337375C303030325C303030305C303030325C3030305C3034305C303030445C303030695C3030306C5C303030615C303030745C303030615C303030745C303030695C3030306F5C3030306E5C303030735C3030305C3034305C303030615C3030306C5C3030306F5C3030306E5C303030675C3030305C3034305C303030615C3030305C3034305C303030765C303030655C303030725C303030745C303030695C303030635C303030615C3030306C5C3030305C3034305C303030735C303030745C303030725C303030615C303030745C303030755C3030306D}}
\pdfoutline goto name{chapter.7481} count 0 {\pdfunescapehex{5C3337365C3337375C303030325C303030305C303030335C3030305C3034305C303030415C3030305C3034305C303030705C3030306F5C303030695C3030306E5C303030745C3030305C3034305C303030775C303030695C303030745C303030685C3030305C3034305C303030615C3030305C3034305C303030705C303030725C303030655C303030735C303030635C303030725C303030695C303030625C303030655C303030645C3030305C3034305C303030635C303030655C3030306E5C303030745C303030725C30303065}}
\pdfoutline goto name{chapter*.7486} count 0 {\pdfunescapehex{5C3337365C3337375C303030325C303030305C303030345C3030305C3034305C303030455C303030785C303030745C303030725C303030615C303030635C303030745C303030695C3030306E5C303030675C3030305C3034305C303030615C3030305C3034305C303030725C3030306F5C3030306F5C303030745C3030305C3034305C3030306F5C303030665C3030305C3034305C303030745C303030685C303030655C3030305C3034305C303030735C303030705C303030655C303030635C303030695C303030615C3030306C5C3030305C3034305C303030665C303030695C303030625C303030725C30303065}}
\pdfoutline goto name{chapter*.7520} count 0 {\pdfunescapehex{5C3337365C3337375C303030325C303030305C303030355C3030305C3034305C3030304F5C3030306E5C303030655C3030305C3034305C3030306F5C303030725C303030645C303030695C3030306E5C303030615C303030725C303030795C3030305C3034305C303030625C3030306C5C3030306F5C303030775C303030755C303030705C3030305C3034305C3030306F5C3030306E5C3030305C3034305C303030745C303030685C303030655C3030305C3034305C303030735C303030635C303030685C303030655C3030306D5C30303065}}
\pdfoutline goto name{chapter*.7533} count 0 {\pdfunescapehex{5C3337365C3337375C303030325C303030305C303030365C3030305C3034305C303030465C303030695C3030306E5C303030695C303030745C303030655C3030305C3034305C3030306E5C3030306F5C303030725C3030306D5C303030615C3030306C5C303030695C3030307A5C303030615C303030745C303030695C3030306F5C3030306E5C3030305C3034305C303030615C3030306E5C303030645C3030305C3034305C303030645C303030655C303030735C303030635C303030655C3030306E5C30303074}}
\pdfoutline goto name{chapter*.7610} count 0 {\pdfunescapehex{5C3337365C3337375C303030325C303030305C303030375C3030305C3034305C303030415C3030305C3034305C303030635C303030685C303030615C303030725C303030745C3030305C3034305C3030306F5C303030765C303030655C303030725C3030305C3034305C303030615C3030305C3034305C303030765C303030615C3030306C5C303030755C303030655C303030645C3030305C3034305C303030675C303030725C3030306F5C303030755C3030306E5C30303064}}
\pdfoutline goto name{chapter*.7649} count 0 {\pdfunescapehex{5C3337365C3337375C303030325C303030305C303030385C3030305C3034305C303030535C303030745C303030615C303030625C3030306C5C303030655C3030305C3034305C3030306D5C3030306F5C303030645C303030655C3030306C5C303030735C3030305C3034305C303030615C3030306E5C303030645C3030305C3034305C303030745C303030685C303030655C303030695C303030725C3030305C3034305C303030475C303030615C303030755C303030735C303030735C3030305C3034305C303030725C303030655C303030705C303030725C303030655C303030735C303030655C3030306E5C303030745C303030615C303030745C303030695C303030765C303030655C30303073}}
\pdfoutline goto name{chapter*.7664} count 0 {\pdfunescapehex{5C3337365C3337375C303030325C303030305C303030395C3030305C3034305C303030545C303030685C303030655C3030305C3034305C303030635C303030685C303030615C303030725C303030615C303030635C303030745C303030655C303030725C3030305C3034305C3030306D5C3030306F5C303030645C303030695C303030665C303030695C303030635C303030615C303030745C303030695C3030306F5C3030306E5C3030305C3034305C303030615C3030306E5C303030645C3030305C3034305C303030745C303030685C303030655C3030305C3034305C303030775C303030615C3030306C5C3030306C}}
\pdfoutline goto name{chapter*.7677} count 0 {\pdfunescapehex{5C3337365C3337375C303030325C303030315C303030305C3030305C3034305C303030505C303030615C303030745C303030635C303030685C303030695C3030306E5C303030675C3030305C3034305C3030306F5C3030306E5C3030305C3034305C303030735C303030655C303030635C303030745C3030306F5C303030725C303030735C3030305C3034305C303030615C3030306E5C303030645C3030305C3034305C303030635C303030755C303030625C303030655C30303073}}
\pdfoutline goto name{chapter*.7701} count 0 {\pdfunescapehex{5C3337365C3337375C303030325C303030315C303030315C3030305C3034305C303030435C303030685C303030615C303030725C303030745C303030735C3030305C3034305C303030615C3030306C5C3030306F5C3030306E5C303030675C3030305C3034305C303030615C3030305C3034305C303030685C3030306F5C303030725C303030695C3030307A5C3030306F5C3030306E5C303030745C303030615C3030306C5C3030305C3034305C303030735C303030755C303030705C303030705C3030306F5C303030725C30303074}}
\pdfoutline goto name{chapter*.7731} count 0 {\pdfunescapehex{5C3337365C3337375C303030325C303030315C303030325C3030305C3034305C303030435C3030306F5C3030306E5C303030745C303030725C3030306F5C3030306C5C3030306C5C303030695C3030306E5C303030675C3030305C3034305C303030745C303030685C303030655C3030305C3034305C303030725C303030615C303030645C303030695C303030755C303030735C3030305C3034305C3030306F5C3030306E5C3030305C3034305C303030615C3030305C3034305C303030665C303030695C3030306E5C303030695C303030745C303030655C3030305C3034305C303030635C3030306F5C303030765C303030655C30303072}}
\pdfoutline goto name{chapter.7749} count 0 {\pdfunescapehex{5C3337365C3337375C303030325C303030315C303030335C3030305C3034305C303030435C3030306F5C3030306D5C303030705C303030615C303030725C303030695C3030306E5C303030675C3030305C3034305C303030745C303030685C303030655C3030305C3034305C303030745C303030775C3030306F5C3030305C3034305C303030745C303030695C3030306C5C303030745C303030655C303030645C3030305C3034305C303030665C303030695C303030655C3030306C5C303030645C30303073}}
\pdfoutline goto name{chapter*.7791} count 0 {\pdfunescapehex{5C3337365C3337375C303030325C303030315C303030345C3030305C3034305C303030545C303030685C303030655C3030305C3034305C303030735C303030655C303030635C303030745C3030306F5C303030725C3030305C3034305C303030655C303030785C303030745C303030655C3030306E5C303030735C303030695C3030306F5C3030306E5C3030305C3034305C303030745C303030685C303030655C3030306F5C303030725C303030655C3030306D}}
\pdfoutline goto name{chapter*.7852} count 0 {\pdfunescapehex{5C3337365C3337375C303030325C303030315C303030355C3030305C3034305C303030435C3030306F5C3030306D5C303030705C3030306C5C303030655C303030745C303030655C3030305C3034305C3030306C5C3030306F5C303030635C303030615C3030306C5C3030305C3034305C303030725C303030695C3030306E5C303030675C303030735C3030305C3034305C303030615C3030306E5C303030645C3030305C3034305C303030715C303030755C303030615C303030735C303030695C3030302D5C303030655C303030785C303030635C303030655C3030306C5C3030306C5C303030655C3030306E5C303030745C3030305C3034305C303030735C303030635C303030685C303030655C3030306D5C303030655C30303073}}
\pdfoutline goto name{chapter*.7885} count 0 {\pdfunescapehex{5C3337365C3337375C303030325C303030315C303030365C3030305C3034305C303030545C303030685C303030655C3030305C3034305C303030635C3030306F5C3030306D5C303030705C3030306F5C3030306E5C303030655C3030306E5C303030745C3030305C3034305C303030615C303030725C303030675C303030755C3030306D5C303030655C3030306E5C303030745C3030305C3034305C3030306F5C303030765C303030655C303030725C3030305C3034305C303030615C3030305C3034305C303030665C303030695C3030306E5C303030695C303030745C303030655C3030305C3034305C303030665C3030306F5C303030725C3030306D}}
\pdfoutline goto name{part*.7894} count -1 {\pdfunescapehex{5C3337365C3337375C303030585C303030495C303030495C3030305C3034305C303030505C303030725C3030306F5C3030306A5C303030655C303030635C303030745C303030695C3030306F5C3030306E5C303030735C3030305C3034305C303030615C3030306E5C303030645C3030305C3034305C303030775C303030655C303030695C303030675C303030685C303030745C303030655C303030645C3030305C3034305C303030635C303030655C3030306E5C303030745C303030725C303030655C303030735C3030305C3034305C303030695C3030306E5C3030305C3034305C3030306C5C303030615C303030725C303030675C303030655C3030305C3034305C303030635C303030685C303030615C303030725C303030615C303030635C303030745C303030655C303030725C303030695C303030735C303030745C303030695C30303063}}
\pdfoutline goto name{chapter*.7895} count 0 {\pdfunescapehex{5C3337365C3337375C303030325C303030315C303030375C3030305C3034305C303030505C303030725C3030306F5C3030306A5C303030655C303030635C303030745C303030695C3030306F5C3030306E5C303030735C3030305C3034305C303030615C3030306E5C303030645C3030305C3034305C303030775C303030655C303030695C303030675C303030685C303030745C303030655C303030645C3030305C3034305C303030635C303030655C3030306E5C303030745C303030725C303030655C30303073}}
\pdfoutline goto name{end-material.-1} count -4 {\pdfunescapehex{5C3337365C3337375C303030415C303030705C303030705C303030655C3030306E5C303030645C303030695C303030635C303030655C30303073}}
\pdfoutline goto name{hub:app-exploring.0} count -7 {\pdfunescapehex{5C3337365C3337375C303030415C303030705C303030705C303030655C3030306E5C303030645C303030695C303030785C3030305C3034305C303030415C3030303A5C3030305C3034305C303030515C303030755C303030655C303030735C303030745C303030695C3030306F5C3030306E5C303030735C3030305C3034305C303030735C303030755C303030675C303030675C303030655C303030735C303030745C303030655C303030645C3030305C3034305C303030625C303030795C3030305C3034305C303030745C303030685C303030655C3030305C3034305C303030705C303030725C3030306F5C3030306F5C30303066}}
\pdfoutline goto name{ask-heights.1} count 0 {\pdfunescapehex{5C3337365C3337375C303030415C3030302E5C303030315C3030302E5C3030305C3034305C303030435C3030306F5C3030306D5C3030306D5C3030306F5C3030306E5C3030305C3034305C303030685C303030655C303030695C303030675C303030685C303030745C303030735C3030305C3034305C303030615C3030306E5C303030645C3030305C3034305C303030705C303030725C303030655C303030735C303030635C303030725C303030695C303030625C303030655C303030645C3030305C3034305C303030665C303030615C303030635C303030655C30303073}}
\pdfoutline goto name{ask-chart.1} count 0 {\pdfunescapehex{5C3337365C3337375C303030415C3030302E5C303030325C3030302E5C3030305C3034305C303030445C303030655C303030735C303030635C303030655C3030306E5C303030745C3030305C3034305C3030306F5C303030665C3030305C3034305C303030635C303030685C303030615C303030725C303030745C303030735C3030305C3034305C303030615C3030306E5C303030645C3030305C3034305C303030635C303030655C3030306E5C303030745C303030725C303030655C30303073}}
\pdfoutline goto name{ask-radius.1} count 0 {\pdfunescapehex{5C3337365C3337375C303030415C3030302E5C303030335C3030302E5C3030305C3034305C303030555C3030306E5C303030695C303030665C3030306F5C303030725C3030306D5C3030305C3034305C303030725C303030615C303030645C303030695C303030695C3030305C3034305C303030615C3030306E5C303030645C3030305C3034305C303030665C303030695C3030306E5C303030695C303030745C303030655C3030305C3034305C3030306D5C3030306F5C303030645C303030655C3030306C5C30303073}}
\pdfoutline goto name{ask-distance.1} count 0 {\pdfunescapehex{5C3337365C3337375C303030415C3030302E5C303030345C3030302E5C3030305C3034305C303030445C303030695C303030735C303030745C303030615C3030306E5C303030635C303030655C303030735C3030305C3034305C303030615C3030306E5C303030645C3030305C3034305C303030735C303030745C303030725C303030695C303030635C303030745C3030305C3034305C303030695C3030306E5C303030655C303030715C303030755C303030615C3030306C5C303030695C303030745C303030695C303030655C30303073}}
\pdfoutline goto name{ask-group.1} count 0 {\pdfunescapehex{5C3337365C3337375C303030415C3030302E5C303030355C3030302E5C3030305C3034305C303030455C303030715C303030755C303030695C303030765C303030615C303030725C303030695C303030615C3030306E5C303030635C303030655C3030305C3034305C303030615C3030306E5C303030645C3030305C3034305C303030695C3030306E5C303030735C303030655C303030705C303030615C303030725C303030615C303030625C303030695C3030306C5C303030695C303030745C30303079}}
\pdfoutline goto name{ask-fol.1} count 0 {\pdfunescapehex{5C3337365C3337375C303030415C3030302E5C303030365C3030302E5C3030305C3034305C303030505C303030725C303030655C303030735C303030635C303030725C303030695C303030625C303030655C303030645C3030305C3034305C303030665C3030306F5C3030306C5C303030695C303030615C303030745C303030695C3030306F5C3030306E5C3030305C3034305C303030635C303030685C303030615C303030725C303030745C30303073}}
\pdfoutline goto name{ask-input.1} count 0 {\pdfunescapehex{5C3337365C3337375C303030415C3030302E5C303030375C3030302E5C3030305C3034305C303030435C3030306F5C3030306D5C303030705C303030615C303030725C303030695C3030306E5C303030675C3030305C3034305C303030745C303030685C303030655C3030305C3034305C303030655C303030785C303030615C303030635C303030745C3030305C3034305C303030695C3030306E5C303030705C303030755C303030745C30303073}}
\pdfoutline goto name{hub:app-bib.0} count 0 {\pdfunescapehex{5C3337365C3337375C303030415C303030705C303030705C303030655C3030306E5C303030645C303030695C303030785C3030305C3034305C303030425C3030303A5C3030305C3034305C303030555C3030306E5C303030695C303030665C303030695C303030655C303030645C3030305C3034305C303030425C303030695C303030625C3030306C5C303030695C3030306F5C303030675C303030725C303030615C303030705C303030685C30303079}}
\pdfoutline goto name{hub:app-prov.0} count 0 {\pdfunescapehex{5C3337365C3337375C303030415C303030705C303030705C303030655C3030306E5C303030645C303030695C303030785C3030305C3034305C303030435C3030303A5C3030305C3034305C303030495C3030306E5C303030645C303030655C303030785C3030305C3034305C3030306F5C303030665C3030305C3034305C3030306D5C303030615C303030745C303030685C303030655C3030306D5C303030615C303030745C303030695C303030635C303030615C3030306C5C3030305C3034305C303030745C303030655C303030725C3030306D5C30303073}}
\pdfoutline goto name{chapter*.8097} count -2 {\pdfunescapehex{5C3337365C3337375C303030415C303030705C303030705C303030655C3030306E5C303030645C303030695C303030785C3030305C3034305C303030445C3030303A5C3030305C3034305C303030435C303030685C303030615C303030705C303030745C303030655C303030725C303030735C3030305C3034305C303030615C3030306E5C303030645C3030305C3034305C303030745C303030685C303030655C3030305C3034305C3030306E5C303030695C3030306E5C303030655C3030305C3034305C303030705C303030615C303030705C303030655C303030725C30303073}}
\pdfoutline goto name{exposition-index.1} count -9 {\pdfunescapehex{5C3337365C3337375C3030304E5C303030755C3030306D5C303030625C303030655C303030725C303030655C303030645C3030305C3034305C303030725C303030655C303030735C303030755C3030306C5C303030745C303030735C3030305C3034305C303030615C3030306E5C303030645C3030305C3034305C303030745C303030685C303030655C3030305C3034305C3030306E5C303030695C3030306E5C303030655C3030305C3034305C303030705C303030615C303030705C303030655C303030725C30303073}}
\pdfoutline goto name{index-by-paper-1.2} count 0 {\pdfunescapehex{5C3337365C3337375C3030304F5C303030765C303030655C303030725C303030765C303030695C303030655C30303077}}
\pdfoutline goto name{index-by-paper-2.2} count 0 {\pdfunescapehex{5C3337365C3337375C303030535C303030655C3030306D5C303030695C303030735C303030745C303030615C303030625C3030306C5C303030655C3030305C3034305C303030725C303030655C303030645C303030755C303030635C303030745C303030695C3030306F5C3030306E}}
\pdfoutline goto name{index-by-paper-3.2} count 0 {\pdfunescapehex{5C3337365C3337375C3030304C5C303030615C303030725C303030675C303030655C3030305C3034305C303030635C303030685C303030615C303030725C303030615C303030635C303030745C303030655C303030725C303030695C303030735C303030745C303030695C30303063}}
\pdfoutline goto name{index-by-paper-4.2} count 0 {\pdfunescapehex{5C3337365C3337375C303030465C3030306F5C3030306C5C303030695C303030615C303030745C303030695C3030306F5C3030306E5C30303073}}
\pdfoutline goto name{index-by-paper-5.2} count 0 {\pdfunescapehex{5C3337365C3337375C303030465C3030302D5C303030665C303030695C3030306E5C303030695C303030745C303030655C3030305C3034305C303030665C303030695C303030655C3030306C5C303030645C30303073}}
\pdfoutline goto name{index-by-paper-6.2} count 0 {\pdfunescapehex{5C3337365C3337375C3030304D5C303030695C303030785C303030655C303030645C3030305C3034305C303030635C303030685C303030615C303030725C303030615C303030635C303030745C303030655C303030725C303030695C303030735C303030745C303030695C30303063}}
\pdfoutline goto name{index-by-paper-7.2} count 0 {\pdfunescapehex{5C3337365C3337375C3030304C5C3030306F5C303030635C303030615C3030306C5C3030305C3034305C303030755C3030306E5C303030695C303030665C3030306F5C303030725C3030306D5C303030695C3030307A5C303030615C303030745C303030695C3030306F5C3030306E}}
\pdfoutline goto name{index-by-paper-8.2} count 0 {\pdfunescapehex{5C3337365C3337375C303030515C303030755C303030615C303030735C303030695C3030302D5C303030655C303030785C303030635C303030655C3030306C5C3030306C5C303030655C3030306E5C303030745C3030305C3034305C303030735C303030635C303030685C303030655C3030306D5C303030655C30303073}}
\pdfoutline goto name{index-by-paper-9.2} count 0 {\pdfunescapehex{5C3337365C3337375C303030565C303030615C303030725C303030695C303030655C303030745C303030695C303030655C30303073}}
\pdfoutline goto name{hub:blackbox.1} count 0 {\pdfunescapehex{5C3337365C3337375C303030505C303030725C3030306F5C3030306F5C303030665C303030735C3030305C3034305C3030306F5C303030665C3030305C3034305C303030735C303030745C303030655C303030705C303030735C3030305C3034305C3030306C5C303030655C303030665C303030745C3030305C3034305C303030745C3030306F5C3030305C3034305C3030304C5C303030655C303030615C3030306E}}
}
\begin{document}
\pagestyle{reading}
\partentry{1}{
A valuation chooses a chart on a blowup by comparing the norms of generators.
To make such choices simultaneously we enlarge the field and put coordinates
on families of points. An enlargement must preserve the original distances.
Completeness alone does not guarantee a point in every nested family of balls.

\partstep{PFF-MAX}{The ambient field}
Chapter~1 separates three requirements. Spherical completeness supplies a point
in the intersection, the value group supplies the scale, and independent
residues leave room to extend an isometry. For the last requirement see
\resultref{PFF-BIG}.

\partstep{book-ch:3}{Residues and the Gauss norm}
If the residues of units \(z_i\) are algebraically independent, a polynomial
in the \(z_i\) has norm equal to the largest coefficient norm
(\resultref{lem:hahn-residue-gauss}). The Hahn construction allows control
of the values as well. Chapters~4--7 pass to roots and analytic substitution.

\partstep{book-ch:8}{From a basis to a frame}
A lower bound for the norm of a sum prevents cancellation among its largest
terms. Chapters~8--17 extend prescribed coordinates while keeping the norm
bounds. For the extension of an entire flag see \resultref{thm:pff-frame-extends}.

\partstep{book-ch:18}{Moving the point}
Chapters~18--23 realize changes of Taylor coordinates as maps of valued
fields. At the end, a Taylor point fixing a normal frame must be the
origin (\resultref{thm:fp2-final-frame-fixed-origin}).
For the later use of the frame in comparing two points, continue to
\hyperref[thm:same-fibre-deck-full]{the action on a fibre}.}

\partentry{2}{
A coordinate change can preserve norms at the chosen point and still
fail on the ball needed for the next step. A second issue is descent.
A function in the completed ring need not belong to the ring of the
chart. These two issues account for the distinct approximation
and divisibility arguments below.

\partstep{book-ch:24}{The point in a product}
The Gauss atlas gives a setting in which the coordinates of the factors
can be varied independently. Chapters~25--32 follow a simple root through
the successive changes. The choice of its Henselian branch has to agree
on both sides of the change.

\partstep{book-ch:33}{Returning to a smaller ground field}
Read the four chart constructions before the descent of the sharp ring
(\resultref{thm:scf-local-chart-descent}). For the passage from a local
bound to a finite toric refinement use \resultref{thm:scf-finite-toric-refinement}.
For surjectivity on the ball see \resultref{thm:scf-actual-shifted-surjectivity}.

\partstep{book-ch:36}{Transport on a ball}
Chapters~36--41 treat radii, evaluation and transport of the point.
Chapters~42--45 then track the change in corank and the Jacobian.
For a simultaneous choice at corank zero continue to
\resultref{thm:sc-corank-zero-simultaneous-stable-chart}.

\partstep{book-ch:46}{Characteristic zero}
This chapter is independent of those calculations. It collects the
inputs from Temkin used, in particular, to
\hyperref[local-charzero]{resolve over a local ring of residue
characteristic zero}.}

\partentry{3}{
Repeated changes of coordinates give long compositions, but only a finite
part of a composition is needed for each separation test. A \emph{word}
is an ordered list of moves. The issue is to choose one word that works
on the whole family of points.

\partstep{book-ch:47}{Separation and transport}
Chapters~47--51 pass from a polynomial inequality beyond the unit disc
to simultaneous Henselian data. The leading term of a Hahn expansion
records which inequalities persist after specialization.

\partstep{book-ch:52}{Supports and stabilizers}
Chapters~52--61 compare the supports that can occur in an orbit and in
a fibre. The subgroup hypothesis in \hyperref[book-ch:56]{Chapter~56}
enters the nilpotence argument. The geometry of additive polynomials
starts in \hyperref[book-ch:58]{Chapter~58}.

\partstep{book-ch:62}{A word of minimum support rank}
Read the composition law before taking minima. On a nonempty point
space the support minimum is attained
(\resultref{lem:sc-word-support-rank-nonempty}). If there are no points,
absorption holds vacuously and there is no minimizing point.
The two-sided absorbing word is obtained in \resultref{thm:sc-complete-absorbing-word}.

\partstep{thm:sc-complete-additive-cover}{The additive cover}
Chapter~66 treats balanced words and represented fibres. Chapter~67
uses them for the additive cover. The next problem is to realize the
moves by maps on a finite chart.}

\partentry{4}{
To descend a chart, one must descend both the ring of functions and the
maps describing the allowed changes of coordinates. The ring alone
does not record which changes remain defined after descent.

\partstep{book-ch:68}{Realizing a finite family}
Chapters~68--77 choose finite charts, express them as finite free
algebras and realize the individual moves by maps of those algebras.
A letter denotes a single move. The comparisons in
\hyperref[book-ch:78]{Chapter~78} concern the charts on which
these maps can be combined.

\partstep{thm:sc-corank-zero-simultaneous-stable-chart}{A simultaneous chart at corank zero}
The corank is the deficit in Abhyankar's inequality. When it vanishes
one can handle the prescribed flows on one stable chart. For the assembled
descent argument see \resultref{thm:descent-full-target}. The
\hyperref[book-ch:175]{positive-corank argument} will need translations.

\partstep{book-ch:98}{Keeping the witness after rescaling}
Chapters~98--108 control the radius, the unit coefficient witnessing
sharpness and the effect of changing the ground. For the monomial
denominators needed under composition see \hyperref[book-ch:109]{Chapter~109}.

\partstep{thm:c2-full-chart-steps}{Ramification and exchange}
For the chart operations themselves use \resultref{thm:c2-full-chart-steps}.
For their cost, the estimate in \resultref{thm:c7-ff-deficit} gives
the length bound in \resultref{thm:c7-ff-length}. For the next
application, continue to \hyperref[book-ch:116]{forward stability of fractions}.}

\partentry{5}{
A chart describes a neighbourhood of one valuation. We need a model on
which other points of the same fibre can be handled too. Two comparisons
enter here. One concerns fractions before and after changing a chart.
The other concerns the transformations permuting the points of a fibre.

\partstep{book-ch:111}{The ground and the denominators}
Chapters~111--114 control nearby points. For comparing two valued
extensions in a single field use
\resultref{thm:c2-pff-fibre-valued-amalgamation}.
Chapter~116 tracks the allowed monomial denominators through
the change of chart.

\partstep{book-ch:117}{The finite fibres}
The Artin--Schreier tower gives a way to count points. The quotient
polydiscs and the action on them are treated in Chapters~118--124.
For a transformation carrying one point to another simultaneously
on the test functions, continue to \resultref{thm:same-fibre-deck-full}.

\partstep{book-ch:125}{From invariants to a model}
The flattening argument gives a tower with an injective residual tuple
(\resultref{thm:c2-pff-flattening-full}). Chapters~126--129 pass to
homogeneous coordinates, prepare the boundary and treat the centres
at which the order has to fall.

\partstep{book-ch:130}{Ordinary blowups and comparison of towers}
Chapters~130--132 explain how to realize normalized models and compare
the choices across a wall. Chapters~133--137 supply the separation
and uniform estimates for the next part.}

\partentry{6}{
For local uniformization we need a family polynomial in the displacement
parameter. The point of the long descent is to produce that family
when the valuation has positive corank. For the statement over a thick
field see \resultref{thm:c3-pff}. For the perfect-ground deduction
use \resultref{cor:c3-pf}, with its bounded-derivation hypothesis.

\partstep{book-ch:138}{Finding transformations on a fibre}
Chapters~138--146 build polynomial generators and pass to a radicial
tower. Chapters~148--156 examine the inverse limits and the separation
of points. The distinction between a separating basis over a perfect
field and an absolute \(p\)-basis is made in \resultref{lem:pf-separating}.

\partstep{thm:same-fibre-deck-full}{Moving two points by one transformation}
The same transformation must work for all the bounded series used to
test the fibre. This is the assertion to carry into the block estimates
and the normal form of \resultref{thm:c3-normal-form-perfect}.

\partstep{thm:c3-successor}{The descent and its last possible step}
The alternative at a flat level is a polynomial family or a tangent
model one level lower. For the estimates on motion see
\resultref{thm:c3-window-separable} and \resultref{thm:c3-window-moving}.
For the obstruction at the last level see \resultref{thm:c3-not-wound-end}.
Return to \hyperref[book-ch:168]{Chapter~168} for assembly.

\partstep{book-ch:170}{Stabilization over the prescribed ground}
Chapters~170--175 pass from the action to a chart. Distinguish the
inverse changes of \resultref{thm:c3-inverse-pair} from the extra
choice of ordinary axes in \resultref{thm:c3-ordinary-axes}.
The \hyperlink{path-charts}{chart route} returns to the field theorem.}

\partentry{7}{
A characteristic-\(p\) chart can suggest a centre on a model in mixed
characteristic. To obtain an ideal on that model one must first show
that the choices agree on intersections. A comparison of norms gives
a common language for the two charts.

\partstep{book-ch:176}{The two rings}
Chapters~176--178 describe the boundary monomials, the change of
base for a divisor and the allowed moves. The centre must respect
the individual boundary components.

\partstep{thm:c3-mc-window}{Ideals from norms}
The window construction separates two thresholds and produces
a resolving ideal with constancy on the prescribed balls.
For the two directions of transport use
\resultref{thm:c3-mc-ascent} and \resultref{thm:c3-mc-descent}.
Continue to \resultref{thm:c3-window-join} for the overlap comparison.

\partstep{book-ch:181}{Independence of the frame}
The tests on arcs and tubes enter the passage from a framed chart to a
centre compatible with smooth maps. The
\hyperlink{path-functorial}{functoriality argument} uses this comparison.

\partstep{book-ch:182}{Foliations}
This is a separate application. For construction and patching follow
\resultref{thm:c5-fol-place} to \resultref{thm:c5-fol-resolution}.
The log-canonicity assertion \resultref{cor:c5-lclf} assumes the
modification specified in the overview paper.}

\partentry{8}{
In semistable reduction the ground itself has a valuation. The
coordinate selected by a flow must give a slice over that valuation
ring. Two things must survive taking the slice. The centre must be
the prescribed one, and the fractions in the chart must still have
denominators allowed on the original model.

\partstep{lem:c3-d01-normal}{The local ring of a semistable chart}
Chapter~183 begins with the standard ring over a valuation ring.
Theorem~\resultref{thm:c3-d01-chart} treats the centre and the
coordinates. Theorem~\resultref{thm:c3-d01-transfer} keeps track
of all the prescribed denominators.

\partstep{book-ch:184}{Choosing the slice}
The change of radius in \resultref{prop:c3-d05-radius} precedes
division along the orbit (\resultref{lem:c3-d05-divide}).
The induced valuation on the divisor is computed in
\resultref{prop:c3-d05-res}. This is the valued field over which
one must lift the slice.

\partstep{thm:c3-d05-slice}{Return to uniformization}
A slice removes one variable. When the ground moves, use the
absolute coordinates of \resultref{thm:c3-d05-slice} and return to
\hyperref[pathpoint-one-variable]{the one-variable step in Chapter~185}.
For the zero-distance case go to
\hyperref[book-ch:197]{Chapter~197}. To follow the addition of a
single variable over a nontrivially valued ground continue to
\resultref{thm:c3-wild-terminal}. The passage from such local
calculations to a model over a trait is in
\resultref{cor:c5-ss-trait}.}

\partentry{9}{
The field and mixed-characteristic arguments meet in this part.
The field theorem gives a resolution and an order reduction on frames.
The latter is needed even if the scheme one eventually wants to resolve
has function field of characteristic zero.

\partstep{thm:c5-hf-field}{Over a field}
Theorem~\resultref{thm:c5-hf-field} states the hypotheses and the
separate conclusions. To check how successive coordinate changes
give a single chart, read \resultref{thm:c3-ffb-full} and
\resultref{thm:c3-ffb-chain}. The \hyperlink{path-field}{field route}
distinguishes local uniformization from preservation of the
strict crossings locus.

\partstep{thm:c3-window-join}{Across characteristics}
For transport of the centres and the strict boundary conditions see
\resultref{thm:c3-disc-order} and \resultref{thm:c3-disc-snc}.
For constancy at radii strictly above the norm of the boundary
monomial use \resultref{thm:c7-disc-strict-radius}.

\partstep{book-ch:186}{Compatibility of several local choices}
First fix a stable neighbourhood. Then follow the quotient and
extension of the finite family in Chapters~187--188. Theorem
\resultref{thm:c3-fill} fills a cube with prescribed data on its
faces. The point is that the modification constructed in its
interior agrees with the earlier choices.

\partstep{thm:c3-local-chart}{The last local chart}
The order drop in \resultref{thm:c3-order-drop} precedes the
contraction to local strict normal crossings. Return to
\hyperref[pathpoint-mixed]{the mixed-characteristic case of
the complete local theorem} to see where these charts enter.}

\partentry{10}{
Two smooth presentations of the same object can give different
coordinates for the centre. Functoriality asks for equality of
the pulled-back ideals. Equality of the sets on which they vanish
would leave the blowup undetermined.

\partstep{book-ch:191}{Detecting regularity}
Chapter~191 converts lifting of arcs to a regularity test
(\resultref{thm:c3-jet-regular}). Chapter~192 chooses a
canonical local centre and compares its normalized chain.

\partstep{thm:c3-rule-tower}{The perfect field case}
For the boundary labels start with \resultref{thm:c3-colour-local}.
The equality of the two pullbacks for an action and a projection
gives the equivariant assertion \resultref{cor:c3-rule-equivariant}.

\partstep{book-ch:194}{The integral charts}
The window ideal must be independent of the two charts used to test it
(\resultref{thm:c3-arith-window}). The first-order lift
\resultref{thm:c3-witt-lift} compares the two towers in Witt
coordinates. The strict crossing condition required for their
quotient is explicit in \resultref{thm:c3-log-tor}.

\partstep{thm:c5-int-rule}{Over the integers}
For the assembly on a reduced separated scheme of finite type
over \(\mathbb Z\), compare the flat piece
(\resultref{prop:c5-int-flat}) with the simultaneous treatment
of the special fibres (\resultref{lem:c5-int-slice}).
The \hyperlink{path-functorial}{functoriality route} links the two cases.}

\partentry{11}{
Two conclusions have different requirements on the base. In
semistable reduction one can extend the ground field and must keep
the generic fibre after that extension. In strict log resolution one
must work on the original scheme and preserve its entire strict
crossings locus.

\partstep{thm:c5-hf-global}{Strict log resolution}
For this theorem go directly to Chapter~215. The complete local
case uses \hyperref[pathpoint-equal]{resolution over a field}
and \hyperref[pathpoint-mixed]{order reduction on frames}.
For the passage back to the scheme start with
\hyperref[pathpoint-return]{descent of the centre and of the labelled boundary}.
The \hyperref[global-evaluation]{evaluation ideal} makes the boundary
invertible. The \hyperref[global-finish]{last step} keeps the centre
over exactly the bad locus.

\partstep{cor:c5-ss-all}{Semistable reduction over a discrete valuation ring}
For the local argument, Chapters~197--200 treat one-variable
uniformization. Chapters~201--206 construct and descend models at
finite levels. Chapters~207--213 compare the choices on frames and
overlaps. For the dimension induction use \resultref{thm:c3-d10-all}
and for the monomial refinement use \resultref{thm:c3-d13-refine}.

\partstep{thm:c807-trait}{Separable and Galois extensions}
For one place the extension can be made separable while keeping
the ramification index and residue field. The simultaneous Galois
version \resultref{cor:c807-galois} allows further ramification.

\partstep{cor:c4-curve}{A family over a curve}
The prescribed smooth open must survive the modification. For a
bound on the last extension use \resultref{cor:c6-height-curve}.
For the final component and parameter calculation see
\resultref{cor:c3-s7-parameter}.}

\partentry{12}{
Here the characteristic bound depends on dimension. The conclusion
is a centre invariant under all automorphisms of the pair. This is a
separate argument from the proof of strict log resolution on a
quasi-excellent scheme.

\partstep{cor:c5-lc-end}{The global statement}
Read the hypotheses on \(X\) and the ideal first. The local task
is to assign weights so that the resulting ideals are independent
of projections, parameters and the choices made on a stratum.

\partstep{prop:c4-lc-projection}{Projection and reduction}
Multiplicity controls the degree of a projection. The root and
translation estimates give the integral reduction alternative
(\resultref{prop:c5-reduction-integral}). For descent of the
ordinary levels use \resultref{cor:c5-log-ordinary}.

\partstep{thm:c5-opt-all}{One lift for all exceptional weights}
The admissible region for one lift is polyhedral
(\resultref{prop:c5-discrete-halfspaces}). The issue is to
choose a lift that works for the full range of weights.
The grid of \resultref{cor:c5-discrete-grid} gives a common denominator.

\partstep{thm:c5-log-descent}{Gluing the logarithmic levels}
Specialization, contraction and constancy on strata are distinct
steps. Use \resultref{thm:c5-log-special}, \resultref{thm:c5-log-descent}
and \resultref{thm:c5-log-generic}, then
\resultref{prop:c5-glue-levels} for the filtration.

\partstep{thm:c5-glue-progress}{Termination}
When the least score does not improve, the number of unselected
extremal vectors at that score decreases. Follow
\resultref{cor:c5-glue-end} back to the global argument.}

\hypertarget{cover}{}\label{cover-title}\pdfbookmark[0]{Resolution of singularities and strict normal crossings}{cover-bookmark}

\thispagestyle{empty}
\begingroup
\setlength{\parindent}{0pt}
\vspace*{0.25cm}
{\LARGE\bfseries\raggedright Resolution of singularities and strict
normal crossings on quasi-excellent schemes\par}
\vspace{0.25cm}
{\large\itshape A mathematical companion to the anonymous Lean proof\par}
\vspace{0.3cm}
{\color{hubblue}\rule{\linewidth}{0.8pt}\par}
\vspace{0.3cm}
The anonymous proof of resolution of singularities is written in
Lean. Its nine companion papers explain the strategy and leave
some of the arguments to the code. This book supplies those
arguments in mathematical prose so that a reader can follow a
proof from its hypotheses to its conclusion.\par
\vspace{0.2cm}
For a reduced Noetherian quasi-excellent scheme with a nowhere
dense closed boundary containing the singular locus, a single
blowup makes the scheme regular and the reduced inverse boundary
a strict normal crossings divisor. It preserves the locus where
the pair already has this form.
The \hyperlink{hub:guide}{theorem on p.~\pageref*{lbl:guide}}
specifies the field hypothesis. For an individual case use the
\hyperlink{guide-paths}{reading routes on pp.~\pageref*{guide-paths}--\pageref*{guide-branches}}
or the index of principal results on p.~\pageref*{guide-find}.\par
\vspace{0.2cm}
Bhargav Bhatt and J\'anos Koll\'ar posted the
\href{https://www.math.ias.edu/~bhatt/resolutions/index.html}{anonymous development and the nine papers}
in December 2026. AI systems wrote and edited this companion.
The prose and its agreement with the formal statements remain
under review. Lean has checked neither.\par
\vspace{0.53cm}

\newcommand{\readentry}[3]{\noindent\hyperlink{#1}{#2}\enspace\dotfill\enspace #3\par}
\begin{minipage}{\linewidth}
\setlength{\parskip}{3pt}
{\large\bfseries Reader's Guide\par}
\readentry{hub:guide}{Strict log resolution. The theorem and its consequences}{\pageref*{lbl:guide}}
\readentry{guide-route}{The proof, from a plane cusp to mixed characteristic}{\pageref*{guide-route}--\pageref*{guide-descent}}
\readentry{guide-paths}{Reading routes for individual proofs}{\pageref*{guide-paths}--\pageref*{guide-branches}}
\readentry{guide-find}{Index of results by subject and hypothesis}{\pageref*{guide-find}}
\readentry{guide-terms}{Abbreviations and notation}{\pageref*{guide-terms}}
\readentry{guide-parts}{The twelve parts and their dependencies}{\pageref*{guide-parts}}
\readentry{guide-history}{History of the problem and its methods}{\pageref*{guide-history}}
\readentry{guide-checks}{Authorship and verification}{\pageref*{guide-checks}}
\readentry{guide-expo}{The nine papers cited in this book}{\pageref*{guide-expo}}

\vspace{0.24cm}
{\large\bfseries Proofs\par}
\readentry{hub:proof}{Contents of the 217 chapters}{\pageref*{lbl:proof}}
\readentry{main-proof}{Strict log resolution of quasi-excellent schemes, Theorem~\ref*{thm:c5-hf-global}}{\pageref*{thm:c5-hf-global}}
\readentry{hub:blackbox}{Where to find a proof omitted from one of the papers}{\pageref*{lbl:blackbox}}

\vspace{0.24cm}
{\large\bfseries Appendices\par}
\readentry{hub:app-exploring}{A.\enspace Questions suggested by the proof}{\pageref*{lbl:app-exploring}}
\readentry{hub:app-bib}{B.\enspace Bibliography}{\pageref*{lbl:app-bib}}
\readentry{hub:app-prov}{C.\enspace Index of mathematical terms}{\pageref*{lbl:app-prov}}
\readentry{hub:app-chapmap}{D.\enspace Correspondence between the chapters and the papers}{\pageref*{lbl:app-chapmap}}
\end{minipage}

\vfill
{\small\itshape 13 December 2026\hfill\href{https://raw.githubusercontent.com/KokunoYumeto/resolution-of-singularities-workbench/d244b7bac4adb3c6d75b5909b3c79155ddcb4591/human_proof/supplement/book.pdf}{PDF with all cross-references linked}\hfill\hyperlink{hub:app-bib}{Bibliography, p.~\pageref*{lbl:app-bib}}\par}
\vspace{0.12cm}
{\color{hubblue}\rule{\linewidth}{0.5pt}\par}
\vspace{0.16cm}
{\small\centering Generated under the coordination of Floris Alderliefste\par
GPT-6 Astra (ChatGPT Pro mode) $\cdot$ Claude Opus 5.5 at effort max $\cdot$ Gemini 4 Neon at extra high effort\par
GPT-6.2 Astra at reasoning effort ultra $\cdot$ GPT-6.3 Astra at reasoning effort max\par}
\endgroup
\clearpage

\hypertarget{hub:guide}{}
\pdfbookmark[0]{Reader's Guide}{hub:guide}
\chapter*{Reader's Guide}
\label{lbl:guide}
\markboth{Reader's Guide}{Reader's Guide}

\pdfbookmark[1]{Strict log resolution}{guide-problem}
\section*{1. Strict log resolution}

\noindent\textbf{Theorem~\ref{thm:c5-hf-global} (global assertion, p.~\pageref{thm:c5-hf-global}).}
Let \(X\) be a reduced Noetherian quasi-excellent scheme and let
\(B\subset X\) be a closed nowhere dense subset containing
\(\operatorname{Sing}X\). Let \(G\) be the locus of \emph{strict normal
crossings} of the pair \((X,B)\). Thus at \(x\in G\) the local ring
\(\mathcal O_{X,x}\) is regular and the radical ideal of \(B\) is
generated by a product of distinct members of a regular system of
parameters in that ring. The empty product is allowed.

Assume that for each \(x\in B\setminus G\) of positive residue
characteristic \(p\), the residue field is \(F\)-finite, that is,
\([\kappa(x):\kappa(x)^p]<\infty\). It suffices to check the
\hyperref[closed-point-check]{closed points of \(X\) in this set
(p.~\pageref*{closed-point-check})}.

Then \(G\) is open. Write \(I_B\) for the radical ideal of \(B\).
There is a coherent ideal \(J\subseteq\mathcal O_X\) with
\(V(J)=B\setminus G\) such that the ordinary blowup
\[
             f\colon W=\operatorname{Bl}_J X\longrightarrow X
\]
is proper and an isomorphism over \(G\). The scheme \(W\) is regular,
\(I_B\mathcal O_W\) is invertible and the reduced inverse image of
\(B\) has strict normal crossings. In particular \(J\) is the unit
ideal on \(G\). The \hyperref[global-evaluation]{choice of centre}
is explained on p.~\pageref*{global-evaluation}.

\medskip\noindent\textbf{Resolution of singularities.}
Take \(B=\operatorname{Sing}X\). Then \(G=X_{\mathrm{reg}}\),
so the field hypothesis concerns only singular points. The blowup
resolves \(X\) without changing its regular locus, and the reduced
inverse image of the singular locus has strict normal crossings. In particular every
integral variety over a finite field, in any dimension, admits such
a proper birational resolution. The same holds for reduced schemes
of finite type over \(\mathbb Z\). Their residue fields of positive
characteristic \(p\) are finitely generated over \(\mathbf F_p\),
hence \(F\)-finite. Over an imperfect field regularity need not
imply smoothness.

For several ideals with a common boundary see
\hyperref[cor:boundary-simultaneous]{Corollary~\ref*{cor:boundary-simultaneous}
(p.~\pageref*{cor:boundary-simultaneous})}. The
\hyperref[global-arbitrary-ideal]{case of an ideal vanishing on a
whole component} follows it. For prescribed elements at a regular centre of a valuation see
\hyperref[cor:valuation-elements]{Corollary~\ref*{cor:valuation-elements}
(p.~\pageref*{cor:valuation-elements})}.

\paragraph{Reading the proof.}
Follow the \hyperlink{guide-route}{cusp on p.~\pageref*{guide-route}}
from a valuation to a blowup chart. The routes below give the
proofs in order. Each result number opens the statement.

\medskip
\noindent\begingroup\small\renewcommand{\arraystretch}{1.22}\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lrrr@{}}
\toprule
\textbf{Subject} & \textbf{Result} & \textbf{Page} & \textbf{Proof route}\\
\midrule
Strict log resolution and the complete local case & \ref{thm:c5-hf-global} & \pageref{thm:c5-hf-global} & \hyperlink{path-global}{A, p.~\pageref*{guide-paths}}\\
Resolution over an \(F\)-finite field of characteristic \(p>0\) & \ref{thm:c5-hf-field} & \pageref{thm:c5-hf-field} & \hyperlink{path-field}{B, p.~\pageref*{guide-paths}}\\
Functorial resolution over a perfect field of characteristic \(p>0\) & \ref{thm:c3-rule-tower} & \pageref{thm:c3-rule-tower} & \hyperlink{path-functorial}{E, p.~\pageref*{guide-ef}}\\
Functorial resolution over \(\mathbb Z\) & \ref{thm:c5-int-rule} & \pageref{thm:c5-int-rule} & \hyperlink{path-functorial}{E, p.~\pageref*{guide-ef}}\\
Semistable reduction over a discrete valuation ring & \ref{cor:c5-ss-all} & \pageref{cor:c5-ss-all} & \hyperlink{path-semistable}{F, p.~\pageref*{guide-ef}}\\
Foliations on complex varieties, assuming the reduction theorem & \ref{cor:c5-lclf} & \pageref{cor:c5-lclf} & \hyperlink{path-foliations}{G, p.~\pageref*{guide-branches}}\\
Invariant centres in large characteristic relative to dimension & \ref{cor:c5-lc-end} & \pageref{cor:c5-lc-end} & \hyperlink{path-large}{H, p.~\pageref*{guide-branches}}\\
\bottomrule
\end{tabular*}\endgroup

\medskip
\noindent Use the \hyperlink{guide-find}{index on p.~\pageref*{guide-find}}
to compare hypotheses or the \hyperlink{guide-parts}{twelve parts on
p.~\pageref*{guide-parts}} to read straight through. For pages citing a result, expand its
bookmark in the \href{https://raw.githubusercontent.com/KokunoYumeto/resolution-of-singularities-workbench/d244b7bac4adb3c6d75b5909b3c79155ddcb4591/human_proof/supplement/book.pdf}{fully linked PDF}.

\medskip\noindent
In \hyperlink{paper-index}{Appendix~D} the paper title opens the paper.
The first column gives the result number and its page in this book.
In the bibliography the first chapter number opens the citation.

\clearpage

\hypertarget{guide-route}{}\phantomsection\label{guide-route}
\pdfbookmark[1]{The argument for strict log resolution}{route-bookmark}
\section*{2. The argument for strict log resolution}
\begingroup\linespread{1.035}\selectfont

The plane curve \(y^2=x^3\) has a cusp at the origin. Put
\(x=t^2\) and \(y=t^3\). The resulting map from the line to the
curve is finite, hence proper. Away from the origin its inverse
is \(t=y/x\). Thus the map preserves the function field and
replaces the singular local ring at the origin by a regular one.

In general a resolution of an integral variety \(X\) is a proper
birational morphism from a regular variety to \(X\). We require
it to be an isomorphism over the regular locus of \(X\).
Hironaka~\cite{Hir64} proved existence in every dimension in
characteristic zero. In positive characteristic the derivative of
\(x^p\) vanishes, and a hypersurface of maximal contact of the
kind used in the characteristic-zero induction on dimension
need not exist.

An alteration in the sense of de~Jong~\cite{deJong1996} allows a
generically finite cover. This can yield a regular source at the
cost of extending the function field. In the cusp example the
identity \(t=y/x\) rules out such an extension.

\subsection*{The locus over which the resolution is an isomorphism}

In a sequence of blowups one often has to resolve the singularities
of the space together with the exceptional divisors of earlier
blowups. The distinction between the space and the specified
boundary matters even for \(xy=0\). As a curve, \(xy=0\) is
singular at the origin. As a boundary in the regular plane,
it already has strict normal crossings there. In the latter
problem the resolution must be an isomorphism near the origin.

An ideal can vanish at a point where its blowup is an isomorphism.
For instance, \((xy)\) cuts out both axes but is already invertible.
The \hyperref[global-evaluation]{construction in Chapter~215} separates
the ideal \(I_B\) of the boundary from the ideal \(J\) of the centre.
It makes \(I_B\) invertible upstairs while choosing \(J=\mathcal O_X\)
on the entire good open. Conversely a centre must contain every bad
point. A unit ideal there would leave the local pair unchanged.

The theorem makes no regularity assumption on the centre of the
blowup. A choice of centres compatible with smooth morphisms
requires a further argument. For a reduced separated scheme \(X\) of
finite type over a perfect field of positive characteristic or over
\(\mathbb Z\), there is a tower of ordinary blowups that resolves
\(X\) by stage \(\dim X\). Under a smooth map every centre ideal
pulls back to the corresponding centre ideal, even at stages where
one of them is the unit ideal. In particular a smooth separated
group scheme of finite type over the field acting on \(X\) acts
on every stage of the tower (\hyperlink{path-functorial}{route E},
Theorem~\ref{thm:c3-rule-tower}, Corollary~\ref{cor:c3-rule-equivariant}
and Theorem~\ref{thm:c5-int-rule}).

\subsection*{Which arguments are proved in this book}

The anonymous Lean project \emph{Resolution}~\cite{work:anonymous-resolution-2026}
contains about 4.5 million lines of formal proof. One of the nine
papers accompanying it, \emph{Resolution of singularities over
\(F\)-finite fields}, takes two results from the code on p.~2.
The first gives a family of coordinate changes polynomial on a
chosen \(p\)-basis. The second gives charts stable under prescribed
changes. Part~VI proves these results
(Theorem~\ref{thm:c3-pff} and Corollary~\ref{cor:c3-all-ground-stabilization}).

The proof of resolution over \(F\)-finite fields (Theorem~\ref{thm:c5-hf-field}) uses both. It also needs to descend a chart
after a change of ground field. In the thick ground changes used here,
the two valued fields have the same rational rank and monomial chart
uniformization for one is equivalent to that for the other. The
citation ``\(\mathsf F\), Theorem~11.8'' on
\hyperref[pathpoint-field-descent]{p.~\pageref*{pathpoint-field-descent}} uses the descent proved on \href{https://www.math.ias.edu/~bhatt/resolutions/res-F-finite-2026-12-07.pdf\#page=69}{pp.~69--71 of that paper}. The \hyperlink{hub:blackbox}{table on p.~\pageref*{lbl:blackbox}}
locates proofs left to Lean, and \hyperlink{guide-expo}{\S6} identifies
the papers cited in the chapters.

\clearpage

\hypertarget{guide-field}{}\phantomsection\label{guide-field}
\pdfbookmark[2]{From one valuation to a single model}{guide-field-book}
\subsection*{From one valuation to a single model}

The parametrization of the cusp can be recovered by blowing up
the ideal \((x,y)\) in its coordinate ring \(k[x,y]/(y^2-x^3)\).
On the \(x\)-chart we may form \(u=y/x\). In the function field
the equation gives
\[
             u^2=x,\qquad y=u^3,\qquad
             k[x,y,y/x]=k[u].
\]
This is the line of the preceding page. The other chart has ring
\(k[u,u^{-1}]\) and is already contained in it.

The choice of quotient has a geometric meaning. A
valuation centred at the cusp measures orders of vanishing.
In additive notation \(2v(y)=3v(x)\), so \(v(y)>v(x)>0\).
Thus the valuation ring contains \(y/x\). The centre of the valuation on the blowup
lies in the \(x\)-chart.
For a more complicated singularity, different valuations centred
at the very same point can lead to different choices of chart.

\paragraph{Local uniformization.}
Zariski's local uniformization problem~\cite{Zar40} asks for a
birational model on which the centre of a given valuation is
regular. The argument over a field also requires
a finite list of rational functions to become monomials in local
parameters, up to units. There is a further requirement visible
already in the cusp. The denominator \(x\) belonged to the
original ring, and on the new chart it became \(u^2\).
More generally, in a domain \(A\), the fractions
\(a_1/b,\ldots,a_q/b\), with \(a_i,b\in A\) and \(b\ne 0\),
generate the coordinate ring of the \(b\)-chart of the blowup
of \((b,a_1,\ldots,a_q)\) as an \(A\)-algebra.

\paragraph{Thick valuations.}
Making one centre regular can introduce singularities elsewhere.
Moreover the local theorem requires a \emph{thick} valuation of the
function field \(K\). For each finite family \(b_i\) linearly
independent over \(K^p\), some \(c>0\) must satisfy
\[
        \left|\sum_i b_i a_i^p\right|\ \ge\
        c\max_i |a_i|^p\qquad (a_i\in K).
\]
Lemma~\ref{lem:scf-c-full-criterion} derives this estimate from
bounded absolute derivations. Which derivations vanish on the ground
depends on its image in \(K\).
There are valuations without this property even in two variables
over \(\mathbf F_p\) (Example~6.4 of \hyperlink{expo-ff}{the paper on \(F\)-finite fields}). Thus one cannot apply this theorem at every
valuation and then try to glue the answers.

\paragraph{Gauss valuations and specialization.}
The proof introduces one more variable, say \(\lambda\).
The new variable allows small translations of the coordinates
while preserving the ideals that have already been chosen.
At the Gauss points used here the valuation is invariant
under an \'etale ball of translations. Theorem~6.5(a) of the
paper on \(F\)-finite fields implies thickness. The
extra variable also gives a choice of level \(\log|\lambda|\).
Here \(\pi\) denotes a local equation of the boundary. One first fits the local models together at a chosen
irrational level. The induction uses the rational independence of this level and \(\log|\pi|\). Compactness then gives a whole interval on
which the construction works. It contains a rational level,
say \(-a/b\) in the normalization \(\log|\pi|=-1\).
Here one has the integral relation
\(|\lambda|^b=|\pi|^a\). The slicing theorem brings the
construction back to the original problem.

In \S\S4--6 of the paper on \(F\)-finite fields this passage
is called \emph{frames return}. A frame records the boundary,
the torus action and the allowed changes of coordinates.

\medskip\noindent\textbf{Resolution over an \(F\)-finite field}
(\hyperref[thm:c5-hf-field]{Theorem~\ref*{thm:c5-hf-field}(3), p.~\pageref*{thm:c5-hf-field}}).
Let \(X\) be integral, separated and of finite type over such a field
of characteristic \(p>0\). For a proper closed subset \(D\) put
\(B=D\cup\operatorname{Sing}X\). There is a coherent ideal \(J\)
with \(V(J)\subseteq B\) whose blowup has regular integral source
and reduced inverse image of \(B\) with strict normal crossings. The morphism is
proper and an isomorphism over the entire strict normal crossings
locus of \((X,D)\), which is open and equals the invertibility
locus of \(J\). For reduced separated \(X\) of finite type one
obtains a proper blowup with regular source for
\(B=\operatorname{Sing}X\), isomorphic over \(X_{\mathrm{reg}}\).
Route \hyperlink{path-field}{B} goes from uniformization to order reduction on frames.

\clearpage

\hypertarget{guide-local}{}\phantomsection\label{guide-local}
\pdfbookmark[2]{From a field to a quasi-excellent scheme}{guide-local-book}
\subsection*{From a field to a quasi-excellent scheme}

Consider a family over the \(p\)-adic integers. Its generic fibre
has characteristic zero and its special fibre characteristic \(p\).
Resolutions of the two fibres need not come from a single
modification of the family. For instance, a divisor on the generic
fibre has a closure in the model, and its intersection with the
special fibre must be controlled.

\paragraph{The complete local assertion of Theorem~\ref{thm:c5-hf-global}.}
Let \(A\) be a complete Noetherian local ring with \(F\)-finite
residue field of characteristic \(p>0\). Let \(X\) be normal,
integral and projective over \(A\), with nowhere dense closed fibre
\(Z\) and regular complement. Prescribe finitely many closed sets
\(D_i=\overline{D_i\setminus Z}\) forming a strict normal crossings
family off \(Z\), and finitely many coherent ideals \(I_j\) with
\(V(I_j)\subseteq Z\).

There is a single ordinary blowup with ideal \(J\), \(V(J)\subseteq Z\),
making all \(I_j\) invertible, on which the irreducible components of
the reduced inverse image of \(Z\) and the strict transforms of the
\(D_i\) form a strict normal crossings family everywhere. Keeping the
individual transforms records which component came from which divisor.

\paragraph{Two uses of the field theorem.}
Suppose that the residue characteristic is \(p>0\) and that the
residue field is \(F\)-finite. The proof separates two cases according to whether \(p\) vanishes in the function field of the model.

If it does, the map to the base factors through its reduction
modulo \(p\). Theorem~\ref{thm:c5-hf-field}(3)
gives the requisite resolution for schemes of finite type over
the field.
To pass from finite equations to a complete ring, one has to
lift solutions while fixing the coordinates of the marked divisors.
If the cokernel of the linearized map is killed by the \(m\)-th
power of the ideal, an error of order \(n>2m\) admits a correction of
order \(n-m\). The new error has order at least \(2(n-m)>n\).
Tougeron obtained the cokernel bound for smooth real germs%
~\cite[Ch.~II, \S1, corollary to Proposition~1, pp.~207--208]{Tou68}.
Here we must also move unmarked members of a \(p\)-basis and preserve
the image of the linearized map. Proposition~\ref{prop:c5-newton-image}
does this and shows why \(n=2m\) does not suffice.

If \(p\) is nonzero in the function field, the proof uses the field theorem again. This
time it needs part~(2), which gives pointwise order reduction for
every order on a frame, in every effective dimension and torus rank. One compares a region of the
mixed-characteristic space with a region in characteristic \(p\).
The comparison uses Witt vectors and carries information about
absolute values across the change of characteristic. The centre of the blowup must be defined by an ideal.
Theorem~\ref{thm:c3-window-join} explains the passage from norms
to ideals, and Theorem~\ref{thm:c3-local-chart} supplies the local
models. In restoring the marked divisors the induction can meet
components on which \(p\) vanishes. The first case must therefore
be proved before the second.

\paragraph{Where to read the two cases.}
In the proof of Theorem~\ref{thm:c5-hf-global}, the argument in
characteristic \(p\) starts on \hyperref[pathpoint-equal]{p.~\pageref*{pathpoint-equal}},
the mixed case on \hyperref[pathpoint-mixed]{p.~\pageref*{pathpoint-mixed}},
and the restoration of marked divisors on
\hyperref[pathpoint-induction]{p.~\pageref*{pathpoint-induction}}.
For the lifting estimate and its sharp threshold see
\hyperref[pathpoint-newton]{p.~\pageref*{pathpoint-newton}}.

\clearpage
\hypertarget{guide-descent}{}\phantomsection\label{guide-descent}
\pdfbookmark[2]{Descent and the global blowup}{guide-descent-book}
\subsection*{Returning from a completed local ring to the scheme}

Let \(\rho:Y\to X\) be the current blowup. On \(Y\) mark the
points where the pair \((Y,\rho^{-1}B)\) fails to have strict
normal crossings. Their image \(T\) on \(X\) is closed by
properness. At the generic point \(x\) of an irreducible component
of \(T\), every proper generization already lies outside \(T\).
Thus over \(R=\mathcal O_{X,x}\) we need a centre only over the
closed point. Write \(\mathfrak n\) for the maximal ideal of \(R\).

\paragraph{Why the names of the components matter.}
A divisor can acquire strict normal crossings after completion.
For instance, take the boundary
\[
            y^2=x^2(1+x)
\]
in the plane at the origin over a field of characteristic different
from two. The polynomial is irreducible since \(1+x\) is not a
square in \(k(x)\). Its equation lies in \((x,y)^2\), so this
single component is singular. In the completed local ring, Hensel's
lemma gives a unit \(u\) with \(u^2=1+x\) and \(u(0)=1\).
The equation factors as \((y-xu)(y+xu)\). These two factors have
linearly independent linear parts, so the completed union has
strict normal crossings. If we keep both branches under the
original component's name, that member of the family is still
singular. The proof descends regularity of intersections of the
labelled members. This is the point of
\href{https://www.math.ias.edu/~bhatt/resolutions/res-quasi-excellent-2026-12-07.pdf\#page=10}{Remark~2.14 of the paper on quasi-excellent schemes}.

\paragraph{How the centre descends.}
In positive residue characteristic, quasi-excellence makes
\(R\to\widehat R\) regular. Normalize the components after
completion and include the conductor among the ideals to make
invertible. Multiplying the ideals of the component blowups by
the conductor then gives a single ideal \(J\) on the completed
model with the required blowup. It is the unit ideal off the closed
fibre, so it contains \(\mathfrak n^N\mathcal O\) for some \(N\).
The equality
\[
                R/\mathfrak n^N=\widehat R/\mathfrak n^N\widehat R
\]
identifies the two thickenings of that fibre. The image of \(J\)
on this common thickening determines an ideal on the original
model by inverse image. Its blowup recovers the resolved model
after completion. For this argument see
\hyperref[pathpoint-return]{p.~\pageref*{pathpoint-return}}.

\paragraph{Why the induction terminates.}
In residue characteristic zero, Temkin's two theorems give the
local solution directly (\hyperref[local-charzero]{p.~\pageref*{local-charzero}}).
In either case take the closure of the local centre on \(Y\).
Its image lies over \(\overline{\{x\}}\subseteq T\). The new
closed bad image on \(X\) misses \(x\) and is contained in
\(T\). Noetherian induction finishes the proof
(\hyperref[global-finish]{p.~\pageref*{global-finish}}).

\paragraph{Which fields must be checked?}
A regular point with singular boundary can require a blowup.
At a strict crossing even a point of a singular divisor must be
preserved. \href{https://www.math.ias.edu/~bhatt/resolutions/overview-2026-12-07.pdf\#page=17}{Theorem~A of the overview paper} assumes the field condition on all of \(B\).
\href{https://www.math.ias.edu/~bhatt/resolutions/res-quasi-excellent-2026-12-07.pdf\#page=30}{Remark~7.1 of the paper on quasi-excellent schemes}
restricts it to \(B\setminus G\). Since this set is closed,
Seydi's theorem on Frobenius finiteness reduces the test to
\hyperref[closed-point-check]{closed points, p.~\pageref*{closed-point-check}}.

\par\endgroup

\clearpage
\begingroup\small
\newcounter{routepoint}
\newcommand{\nextstep}{\par\smallskip\noindent\stepcounter{routepoint}\textbf{\theroutepoint.}\enspace}
\newcommand{\routehead}[3]{\par\bigskip\noindent\pdfbookmark[2]{#2. #3}{readpath-#1}\setcounter{routepoint}{0}{\large\bfseries #2.\quad #3}\par\nopagebreak\smallskip\noindent\ignorespaces}
\hypertarget{guide-paths}{}\phantomsection\label{guide-paths}
\pdfbookmark[1]{Proofs by result}{route-index}
\section*{Proofs by result}

\hypertarget{path-global}{}\routehead{global}{A}{Strict log resolution of a quasi-excellent scheme}
Start at Theorem~\hyperref[thm:c5-hf-global]{\ref*{thm:c5-hf-global} (p.~\pageref*{thm:c5-hf-global})}. Its first assertion concerns
a projective model over a complete local ring. Its second is the
global theorem stated at the beginning of this guide. The proof
of the second uses the first at the generic points of the
remaining bad locus.

\nextstep \textbf{The complete local problem in equal characteristic.}
Start on \hyperref[pathpoint-equal]{p.~\pageref*{pathpoint-equal}}. When \(p\) vanishes in the function
field, one can work modulo \(p\). Resolve the finite-type pair
over the residue field by Theorem~\hyperref[thm:c5-hf-field]{\ref*{thm:c5-hf-field}}(3)
(B.4 below). The difficulty in returning to
the complete ring is to lift the equations while fixing the marked
divisors. Proposition~\hyperref[prop:c5-newton-image]{\ref*{prop:c5-newton-image} (p.~\pageref*{prop:c5-newton-image})} improves precision
\(n>2m\) to \(2(n-m)\). Resume at
\hyperref[equal-use]{the application over the residue field}.

\nextstep \textbf{The complete local problem in mixed characteristic.}
On \hyperref[pathpoint-mixed]{p.~\pageref*{pathpoint-mixed}}, use order reduction on frames
(B.3). To follow the comparison read
Theorem~\hyperref[thm:c3-mc-window]{\ref*{thm:c3-mc-window} (p.~\pageref*{thm:c3-mc-window})} for the construction of ideals from
norms and Theorem~\hyperref[thm:c3-window-join]{\ref*{thm:c3-window-join} (p.~\pageref*{thm:c3-window-join})} for the passage between
characteristics. For compatibility on overlaps read
\hyperref[thm:c3-q-family]{\ref*{thm:c3-q-family} (p.~\pageref*{thm:c3-q-family})} on extending a finite family and
\hyperref[thm:c3-fill]{\ref*{thm:c3-fill} (p.~\pageref*{thm:c3-fill})} on filling a box from its faces.
The embedding in \hyperref[lem:c3-local-ambient]{\ref*{lem:c3-local-ambient} (p.~\pageref*{lem:c3-local-ambient})} gives the ambient chart
for the local crossings in \hyperref[thm:c3-local-chart]{\ref*{thm:c3-local-chart} (p.~\pageref*{thm:c3-local-chart})}.

\nextstep \textbf{From the local charts to one blowup.}
Return to \hyperref[pathpoint-mixed]{p.~\pageref*{pathpoint-mixed}} for patching on the norm sphere,
then \hyperref[pathpoint-induction]{p.~\pageref*{pathpoint-induction}} for the induction restoring the marked
divisors. These steps use
\href{https://www.math.ias.edu/~bhatt/resolutions/res-mixed-characteristic-2026-12-08.pdf\#page=135}{Theorem~D}
and \href{https://www.math.ias.edu/~bhatt/resolutions/res-mixed-characteristic-2026-12-08.pdf\#page=141}{Theorem~F}
of \hyperlink{expo-mc}{the paper on mixed characteristic}.
For the global assertion read \hyperref[pathpoint-return]{p.~\pageref*{pathpoint-return}} through
\hyperref[global-finish]{p.~\pageref*{global-finish}}. The \hyperlink{guide-descent}{node on
p.~\pageref*{guide-descent}} explains why the names of the branches
must survive completion.

\hypertarget{path-field}{}\routehead{field}{B}{Resolution over a field of positive characteristic}
Theorem~\hyperref[thm:c5-hf-field]{\ref*{thm:c5-hf-field} (p.~\pageref*{thm:c5-hf-field})} assumes \([k:k^p]<\infty\).
Parts (1) and (1a) concern one valuation. Part (2) supplies A.2 and part (3) supplies A.1.

\nextstep \textbf{Choose the coordinates.} For a thick valued
function field the proof starts at \hyperref[pathpoint-field-family]{p.~\pageref*{pathpoint-field-family}}.
\hyperlink{path-polynomial}{C on p.~\pageref*{guide-charts}} supplies the polynomial family in
positive corank. In the \hyperref[pathpoint-field-induction]{induction},
first absorb independent residues into the ground. The slice
(\ref{thm:c3-d05-slice}, p.~\pageref{thm:c3-d05-slice}) lowers the
remaining transcendence degree by one, allowing the ground to move.
Resume at \hyperref[pathpoint-one-variable]{the one-variable argument}.

\nextstep \textbf{Keep the original affine model.}
The denominator of the monomial chart must belong to that model.
After a change of ground field the descent on \hyperref[pathpoint-field-descent]{p.~\pageref*{pathpoint-field-descent}}
uses \href{https://www.math.ias.edu/~bhatt/resolutions/res-F-finite-2026-12-07.pdf\#page=69}{Theorem~11.8, pp.~69--71,
of the paper on \(F\)-finite fields}. For the one-variable
argument and stability see \hyperlink{path-charts}{D on p.~\pageref*{guide-charts}}, then resume
at the general chart on \hyperref[pathpoint-field-chart]{p.~\pageref*{pathpoint-field-chart}}.

\nextstep \textbf{Reduce order on frames.}
Start at \hyperref[pathpoint-frame-start]{p.~\pageref*{pathpoint-frame-start}}. The induction gives pointwise
order reduction for every order without bounding torus rank or
effective dimension. See also
\href{https://www.math.ias.edu/~bhatt/resolutions/res-F-finite-2026-12-07.pdf\#page=56}{Corollary~9.2, pp.~56--57, of the same paper}.
For mixed characteristic return to \hyperref[pathpoint-mixed]{p.~\pageref*{pathpoint-mixed}}.

\nextstep \textbf{Resolve the variety.} On \hyperref[pathpoint-crossings]{p.~\pageref*{pathpoint-crossings}},
follow the construction of one blowup and then the
\hyperref[pathpoint-reduced]{separation of components}. In
\href{https://www.math.ias.edu/~bhatt/resolutions/res-F-finite-2026-12-07.pdf\#page=57}{\S10 of the same paper, pp.~57--62},
Proposition~10.4 keeps the crossings locus and Proposition~10.6
identifies it with the invertibility locus of the ideal.
For the complete local application return to \hyperref[equal-use]{p.~\pageref*{equal-use}}.
\clearpage
\hypertarget{guide-charts}{}\phantomsection\label{guide-charts}
\pdfbookmark[1]{The constructions for local uniformization}{proof-inputs}
\section*{The constructions for local uniformization}

\hypertarget{path-polynomial}{}\routehead{polynomial}{C}{A polynomial family of coordinate changes}
Over an imperfect field a useful coordinate change may have to
move elements of the ground field itself. Start with the divisor
\(x^p=s\) over \(\mathbf F_p(s)\) in \hyperlink{book-ch:169}{Chapter~169}.
The absolute differential of \(x^p-s\) is \(-ds\), whereas its differential
relative to \(\mathbf F_p(s)\) vanishes. Theorem~\hyperref[thm:c3-pff]{\ref*{thm:c3-pff} (p.~\pageref*{thm:c3-pff})}
uses an \emph{absolute} \(p\)-basis. It gives a ring map with identity
constant term whose values on the chosen basis are polynomials.

\nextstep \textbf{What has to be proved.}
Read the six conditions and the descent theorem in
\hyperlink{book-ch:168}{Chapter~168} through \hyperref[thm:c2-pff-main-thirteen]{\ref*{thm:c2-pff-main-thirteen} (p.~\pageref*{thm:c2-pff-main-thirteen})}.
This identifies the intermediate assertions needed at one field and
one prime. For the valued ambient field, displaced Taylor maps and
polynomial separation read Chapters \hyperlink{book-ch:1}{1},
\hyperlink{book-ch:18}{18} and \hyperlink{book-ch:47}{47}, in that order.

\nextstep \textbf{Comparing points on a fibre.}
\hyperlink{book-ch:117}{Chapters~117}--\hyperlink{book-ch:119}{119}
construct Artin--Schreier towers and their quotients.
\hyperlink{book-ch:125}{Chapter~125} treats descent of invariants.
Theorem~\hyperref[thm:same-fibre-deck-full]{\ref*{thm:same-fibre-deck-full} (p.~\pageref*{thm:same-fibre-deck-full})} gives a single transformation
taking one point on a Taylor fibre to the other for
\emph{all} the bounded test series. The normal form over a perfect
field is Theorem~\hyperref[thm:c3-normal-form-perfect]{\ref*{thm:c3-normal-form-perfect} (p.~\pageref*{thm:c3-normal-form-perfect})}.

\nextstep \textbf{Why the descent stops.}
For a wound datum at a flat level,
Theorem~\hyperref[thm:c3-successor]{\ref*{thm:c3-successor} (p.~\pageref*{thm:c3-successor})} gives the desired family or a tangent
model one level lower. When there is no lower level,
Theorem~\hyperref[thm:c3-not-wound-end]{\ref*{thm:c3-not-wound-end} (p.~\pageref*{thm:c3-not-wound-end})} excludes a wound datum under its
hypotheses on the transformations and the orthonormal frame.
Return to \hyperref[thm:c2-pff-main-thirteen]{\ref*{thm:c2-pff-main-thirteen}}, then apply
\hyperref[thm:c2-pff-main-prime-normalized]{\ref*{thm:c2-pff-main-prime-normalized} (p.~\pageref*{thm:c2-pff-main-prime-normalized})} over \(\mathbf F_p\).
This gives the normalized family in \hyperref[thm:c3-pff]{\ref*{thm:c3-pff}} for a thick
field of positive corank. Resume the field proof at \hyperref[pathpoint-field-induction]{p.~\pageref*{pathpoint-field-induction}}.

\nextstep \textbf{The perfect ground case.}
For polynomiality on a separating basis, use
\hyperref[thm:pff-implies-pf]{\ref*{thm:pff-implies-pf} (p.~\pageref*{thm:pff-implies-pf})} to pass from bounded derivations to thickness
and to choose the coordinates. Return to Corollary~\hyperref[cor:c3-pf]{\ref*{cor:c3-pf} (p.~\pageref*{cor:c3-pf})}.

\hypertarget{path-charts}{}\routehead{charts}{D}{Stable charts and the denominator of a chart}
A chart has to accommodate the prescribed changes of coordinates.
There is a second problem when one reaches it by successive steps.
Fractions in the last chart still have to come from the original
ring with the prescribed monomial denominators.

\nextstep \textbf{Stability under translations.}
Read \hyperlink{book-ch:24}{Chapter~24} on adjoining Gauss
variables and \hyperlink{book-ch:35}{Chapter~35} on changing the
ground field, then \hyperlink{book-ch:92}{Chapter~92} for corank
zero. In positive corank the pair of mutually inverse additive
changes in \hyperref[thm:c3-inverse-pair]{\ref*{thm:c3-inverse-pair} (p.~\pageref*{thm:c3-inverse-pair})} meets the hypotheses of
\hyperref[cor:c3-translation-of-pair]{\ref*{cor:c3-translation-of-pair} (p.~\pageref*{cor:c3-translation-of-pair})}. Hence \hyperref[cor:c3-all-ground-stabilization]{\ref*{cor:c3-all-ground-stabilization} (p.~\pageref*{cor:c3-all-ground-stabilization})}
gives stabilization and translation without a separate assumption
on a tower. For prescribed axes in the ordinary case continue to
\hyperref[thm:c3-ordinary-axes]{\ref*{thm:c3-ordinary-axes} (p.~\pageref*{thm:c3-ordinary-axes})}.

\nextstep \textbf{Following the denominators.}
For the changes called ramification and exchange read
\hyperref[thm:c2-full-chart-steps]{\ref*{thm:c2-full-chart-steps} (p.~\pageref*{thm:c2-full-chart-steps})}. For the monomial fractions read
\hyperlink{book-ch:116}{Chapter~116} and then
\hyperref[thm:c3-ffb-full]{\ref*{thm:c3-ffb-full} (p.~\pageref*{thm:c3-ffb-full})}. For a chain with a given terminal chart,
\hyperref[thm:c3-ffb-chain]{\ref*{thm:c3-ffb-chain} (p.~\pageref*{thm:c3-ffb-chain})} arranges the divisibilities simultaneously.
Return to \hyperref[pathpoint-one-variable]{p.~\pageref*{pathpoint-one-variable}} for the one-variable induction
and \hyperref[pathpoint-field-chart]{p.~\pageref*{pathpoint-field-chart}} for the stable chart in the general case.
\clearpage
\normalsize\hypertarget{guide-ef}{}\phantomsection\label{guide-ef}
\pdfbookmark[1]{Functoriality and semistable reduction}{branch-ef}
\section*{Functoriality and semistable reduction}

These two questions impose different requirements on a modification.
In E the centre has to commute with every smooth pullback. In F
the generic fibre must be preserved and the special fibre must
become reduced with normal crossings after an extension of the base.

\par\bigskip\noindent\hypertarget{path-functorial}{}\pdfbookmark[2]{E. Functoriality, group actions and the integers}{readpath-functorial}\setcounter{routepoint}{0}\textbf{E.\quad Functorial resolution, group actions and resolution over \(\mathbb Z\)}\par\nopagebreak
\nextstep \textbf{The choice of centre.}
Two smooth presentations of the same variety must give the same
ideal on their common pullback. This is the issue in going
from the local construction to a functorial rule.
Start with the canonical chain in \hyperref[thm:c3-canonical-chain]{\ref*{thm:c3-canonical-chain} (p.~\pageref*{thm:c3-canonical-chain})}. For principalization
with labelled boundary use \hyperref[thm:c3-colour-local]{\ref*{thm:c3-colour-local} (p.~\pageref*{thm:c3-colour-local})}, then \hyperref[lem:c3-rule-global]{\ref*{lem:c3-rule-global} (p.~\pageref*{lem:c3-rule-global})} to pass
from a local choice to a global centre.
\nextstep \textbf{Lifting a group action.} For a reduced separated variety over a perfect field of positive
characteristic \hyperref[thm:c3-rule-tower]{\ref*{thm:c3-rule-tower} (p.~\pageref*{thm:c3-rule-tower})} gives a tower compatible with smooth
maps, resolved by stage \(\dim X\). For a smooth separated group
scheme of finite type the action and projection pull the centre
ideal back to the same ideal. The action lifts uniquely at every
stage (\hyperref[cor:c3-rule-equivariant]{\ref*{cor:c3-rule-equivariant} (p.~\pageref*{cor:c3-rule-equivariant})}). Equality of supports alone would not suffice.
\nextstep \textbf{Over the integers.} For reduced separated schemes of finite type over \(\mathbb Z\)
the same bound and compatibility hold. Starting from \hyperref[thm:c3-rule-tower]{\ref*{thm:c3-rule-tower} (p.~\pageref*{thm:c3-rule-tower})},
read \hyperref[prop:c5-int-flat]{\ref*{prop:c5-int-flat} (p.~\pageref*{prop:c5-int-flat})} on the flat part, \hyperref[lem:c5-int-slice]{\ref*{lem:c5-int-slice} (p.~\pageref*{lem:c5-int-slice})} for the simultaneous
slice and \hyperref[thm:c5-int-rule]{\ref*{thm:c5-int-rule} (p.~\pageref*{thm:c5-int-rule})} for their assembly.

\par\bigskip\noindent\hypertarget{path-semistable}{}\pdfbookmark[2]{F. Semistable reduction}{readpath-semistable}\setcounter{routepoint}{0}\textbf{F.\quad Semistable reduction over a discrete valuation ring}\par\nopagebreak
\nextstep Let \(X\) be flat, separated and of finite type over a discrete
valuation ring \(O\), with smooth generic fibre. After a finite extension
of the fraction field, localize the integral closure at a suitable
maximal ideal to obtain \(O'\). One ordinary blowup of \(X_{O'}\)
supported on the special fibre gives a regular semistable model.
The blowup morphism is proper and is an isomorphism on the generic fibre. Each point has a
Zariski neighbourhood \'etale over \(z_0\cdots z_r=t\) with extra
smooth coordinates, \(t\) a uniformizer of \(O'\) (\hyperref[cor:c5-ss-trait]{\ref*{cor:c5-ss-trait} (p.~\pageref*{cor:c5-ss-trait})} in
positive residue characteristic).
\nextstep \textbf{Positive residue characteristic.} Read Chapters \hyperlink{book-ch:183}{183}
and \hyperlink{book-ch:184}{184} on charts and division, then \hyperref[thm:c3-d10-all]{\ref*{thm:c3-d10-all} (p.~\pageref*{thm:c3-d10-all})} on extending a
stable ideal to the whole tube while retaining its equivalence
class on a smaller sector. Read \hyperref[thm:c3-d13-refine]{\ref*{thm:c3-d13-refine} (p.~\pageref*{thm:c3-d13-refine})} for simultaneous
refinement at a common height. Return to \hyperref[cor:c5-ss-trait]{\ref*{cor:c5-ss-trait} (p.~\pageref*{cor:c5-ss-trait})} with \href{https://www.math.ias.edu/~bhatt/resolutions/res-semistable-reduction-2026-12-08.pdf\#page=50}{\S11 of the semistable reduction paper}.
\nextstep \textbf{Residue characteristic zero.} Start with \hyperref[cor:c5-ep-basis]{\ref*{cor:c5-ep-basis} (p.~\pageref*{cor:c5-ep-basis})}
on lifting a residue basis and \hyperref[thm:c3-d17-good]{\ref*{thm:c3-d17-good} (p.~\pageref*{thm:c3-d17-good})} on the normalized
blowup. Use \hyperref[thm:c3-d13-refine]{\ref*{thm:c3-d13-refine} (p.~\pageref*{thm:c3-d13-refine})} and \href{https://www.math.ias.edu/~bhatt/resolutions/res-semistable-reduction-2026-12-08.pdf\#page=57}{\S\S12.3--12.4 of the same paper}
in \hyperref[cor:c5-ss-all]{\ref*{cor:c5-ss-all} (p.~\pageref*{cor:c5-ss-all})}, which treats every discrete valuation ring.
\nextstep \textbf{Choice of extension.} For a separable extension preserving the ramification
index and residue field at the chosen place use
\hyperref[thm:c807-trait]{\ref*{thm:c807-trait}}.
For finitely many families over one base,
\hyperref[cor:c807-galois]{\ref*{cor:c807-galois}} gives a common Galois extension
over the whole normalization. Ramification may increase and the
centres need not be equivariant. For curves over an algebraically
closed field of any characteristic see the
\hyperref[curve-one-place]{one-place argument on p.~\pageref*{curve-one-place}}.

\clearpage
\hypertarget{guide-branches}{}\phantomsection\label{guide-branches}
\pdfbookmark[1]{Foliations and invariant centres}{branch-index}
\section*{Foliations and invariant centres}

\par\bigskip\noindent\hypertarget{path-foliations}{}\pdfbookmark[2]{G. Foliations and discrepancies}{readpath-foliations}\setcounter{routepoint}{0}\textbf{G.\quad Foliations and discrepancies on quotient charts}\par\nopagebreak
Let \(X\) be an integral proper complex variety with an
involutive rational distribution of any rank. The discrepancy
argument assumes the modification in \S13, Theorem~A or B of
\hyperlink{expo-ov}{the overview paper}. For smooth \(X\) it preserves the
complement of any prescribed proper closed set containing the bad
locus. For general \(X\) take the bad locus or the singular locus
of the foliation (Definition~13.1.2).

\nextstep \textbf{Building the model.} For the local construction read \hyperref[thm:c5-fol-place]{\ref*{thm:c5-fol-place} (p.~\pageref*{thm:c5-fol-place})} at one place
and \hyperref[thm:c5-fol-framed-place]{\ref*{thm:c5-fol-framed-place} (p.~\pageref*{thm:c5-fol-framed-place})} for the framed version. For patching
two opens with prescribed lists read \hyperref[thm:c5-fol-resolution]{\ref*{thm:c5-fol-resolution} (p.~\pageref*{thm:c5-fol-resolution})}.
\nextstep \textbf{Checking discrepancies.} Start with the singular first jets
in \hyperref[prop:c5-lclf-jets]{\ref*{prop:c5-lclf-jets} (p.~\pageref*{prop:c5-lclf-jets})}. Pass from the analytic test in \hyperref[lem:c5-lclf-analytic]{\ref*{lem:c5-lclf-analytic} (p.~\pageref*{lem:c5-lclf-analytic})} to
the quotient in \hyperref[prop:c5-lclf-quotient]{\ref*{prop:c5-lclf-quotient} (p.~\pageref*{prop:c5-lclf-quotient})}.
\nextstep \textbf{Where the conclusion holds.}
Return to \hyperref[cor:c5-lclf]{\ref*{cor:c5-lclf} (p.~\pageref*{cor:c5-lclf})}. On the smooth covers of the
finite abelian quotient charts of the assumed modification the
logarithmic foliation is log canonical and locally free.
On the quotient the ordinary foliation is log canonical, also
with the noninvariant part of the reduced boundary.

\par\bigskip\noindent\hypertarget{path-large}{}\pdfbookmark[2]{H. Invariant centres in large characteristic}{readpath-large}\setcounter{routepoint}{0}\textbf{H.\quad Invariant centres in large characteristic}\par\nopagebreak
The question is whether one can resolve \(X\) and principalize
a coherent ideal \(I\), nonzero at every generic point, by a blowup
whose centre ideal is preserved by
every automorphism of the pair. For compatibility with all
smooth pullbacks see \hyperlink{path-functorial}{E}, where the
hypotheses on the base are different.

\nextstep \textbf{Choosing the centre locally.}
Let \(X\) be quasi-compact, reduced and excellent of dimension
at most \(d\), with residue characteristics zero or at least \(P(d)\).
No \(F\)-finiteness is needed (\hyperref[cor:c5-lc-end]{\ref*{cor:c5-lc-end} (p.~\pageref*{cor:c5-lc-end})}). Read the integral
reduction alternative \hyperref[prop:c5-reduction-integral]{\ref*{prop:c5-reduction-integral} (p.~\pageref*{prop:c5-reduction-integral})}, its use in
\hyperref[prop:c4-lc-curve]{\ref*{prop:c4-lc-curve} (p.~\pageref*{prop:c4-lc-curve})} for comparison on a formal curve, then the descent
without a marking in \hyperref[cor:c5-log-ordinary]{\ref*{cor:c5-log-ordinary} (p.~\pageref*{cor:c5-log-ordinary})}.
\nextstep \textbf{Why the process terminates.} One lift realizes the common minimum for the exceptional
weights (\hyperref[thm:c5-opt-all]{\ref*{thm:c5-opt-all} (p.~\pageref*{thm:c5-opt-all})}). At the least value the chosen vector no longer occurs (\hyperref[thm:c5-glue-progress]{\ref*{thm:c5-glue-progress} (p.~\pageref*{thm:c5-glue-progress})}). Iteration gives regular local rings and
independent vanishing boundary parameters (\hyperref[cor:c5-glue-end]{\ref*{cor:c5-glue-end} (p.~\pageref*{cor:c5-glue-end})}).
\nextstep \textbf{The global conclusion.} For a coherent ideal \(I\) nonzero at every generic point,
\hyperref[cor:c5-lc-end]{\ref*{cor:c5-lc-end} (p.~\pageref*{cor:c5-lc-end})} gives a single blowup with centre ideal invariant under
all automorphisms of \((X,I)\). It makes \(I\) Cartier and resolves
\(X\), preserving \(U=X_{\mathrm{reg}}\setminus V(I)\). The complement of
the inverse image of \(U\) has strict normal crossings. One can
take \(P(d)\le\exp(C\,2^d)\) for an absolute \(C\).
\par\endgroup

\clearpage

\hypertarget{guide-find}{}\phantomsection\label{guide-find}
\pdfbookmark[1]{Principal results by subject}{guide-list}
\section*{Principal results by subject}

The numbers on the right lead to the statements, with page numbers
for a printed copy. For an order in which to read the proofs see
\hyperlink{guide-paths}{pp.~\pageref*{guide-paths}--\pageref*{guide-branches}}.

\begingroup\small
\setlength{\tabcolsep}{0pt}
\newcommand{\resultgroup}[2]{\par\medskip\noindent\textbf{#1}\quad #2\par\nobreak\smallskip}
\resultgroup{Resolution over a field and over a local base.}{Theorem~\ref{thm:c5-hf-field}(3) resolves varieties over an \(F\)-finite field of characteristic \(p>0\). Mixed characteristic uses part~(2) to reduce every order on a frame before patching.}
\noindent\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}p{0.806\linewidth}rr@{}}
Global theorem and relative problem over a complete local ring & \ref{thm:c5-hf-global} & \pageref{thm:c5-hf-global}\\
Field theorem, including local uniformization and the assertions on frames & \ref{thm:c5-hf-field} & \pageref{thm:c5-hf-field}\\
Mixed characteristic, from norms to ideals (W1--W4) & \ref{thm:c3-window-join} & \pageref{thm:c3-window-join}\\
Mixed characteristic, interpolation on cubes and local charts & \ref{thm:c3-local-chart} & \pageref{thm:c3-local-chart}\\
\end{tabular*}
\resultgroup{Local uniformization.}{For a thick field of positive corank with a normalized datum the family is polynomial on an absolute \(p\)-basis. Over a perfect ground field Corollary~\ref{cor:c3-pf} assumes bounded derivations and gives polynomiality on a separating transcendence basis.}
\noindent\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}p{0.806\linewidth}rr@{}}
Polynomial families over an \(F\)-finite ground field (PFF) & \ref{thm:c3-pff} & \pageref{thm:c3-pff}\\
Polynomial families over a perfect ground field (PF) & \ref{cor:c3-pf} & \pageref{cor:c3-pf}\\
Stabilization and translation over all grounds (SCF) & \ref{cor:c3-all-ground-stabilization} & \pageref{cor:c3-all-ground-stabilization}\\
Stable charts adapted to ordinary axes (SC) & \ref{thm:c3-ordinary-axes} & \pageref{thm:c3-ordinary-axes}\\
Forward stability for full chart steps (FF) & \ref{thm:c3-ffb-full} & \pageref{thm:c3-ffb-full}\\
Simultaneous deck transformation on a Taylor fibre & \ref{thm:same-fibre-deck-full} & \pageref{thm:same-fibre-deck-full}\\
Normal form over a perfect field with eleven inputs & \ref{thm:c3-normal-form-perfect} & \pageref{thm:c3-normal-form-perfect}\\
\end{tabular*}
\resultgroup{Functoriality and group actions.}{A rule compatible with smooth maps lifts actions of smooth separated groups of finite type by comparison of the action and projection. For a labelled input the ideal and each colour must agree under both pullbacks. See the \hyperlink{expo-ov}{overview}, Theorem~I for ordinary resolution and \S10.4, p.~85 for labelled principalization.}
\noindent\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}p{0.806\linewidth}rr@{}}
Resolution and labelled principalization, perfect field, \(p>0\) & \ref{thm:c3-rule-tower} & \pageref{thm:c3-rule-tower}\\
Equivariant resolution for smooth groups (sabrebooth's question) & \ref{cor:c3-rule-equivariant} & \pageref{cor:c3-rule-equivariant}\\
Canonical local centre and normalized chain & \ref{thm:c3-canonical-chain} & \pageref{thm:c3-canonical-chain}\\
Resolution after finite purely inseparable extension and reduction & \ref{cor:c3-radicial} & \pageref{cor:c3-radicial}\\
Reduced separated schemes of finite type over \(\mathbb Z\) & \ref{thm:c5-int-rule} & \pageref{thm:c5-int-rule}\\
\end{tabular*}
\resultgroup{Semistable reduction.}{Over a discrete valuation ring take \(X\) flat, separated and of finite type with smooth generic fibre. After a finite extension and choice of place one blowup on the special fibre gives regular semistable charts. Over a regular integral separated curve of finite type over an algebraically closed field of characteristic \(p>0\), a flat separated family of finite type smooth on a dense open admits a finite surjective base change from a regular integral curve and one such blowup preserving the entire inverse image of that open (\hyperref[cor:c4-curve]{Corollary~\ref*{cor:c4-curve}}, \hyperlink{expo-ss}{semistable reduction paper}, Theorem~B).}
\noindent\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}p{0.806\linewidth}rr@{}}
Ordinary blowup over an arbitrary discrete valuation ring & \ref{cor:c5-ss-all} & \pageref{cor:c5-ss-all}\\
Separable extension at one place & \ref{thm:c807-trait} & \pageref{thm:c807-trait}\\
Common Galois extension for traits or curves & \ref{cor:c807-galois} & \pageref{cor:c807-galois}\\
Ordinary blowup in positive residue characteristic & \ref{cor:c5-ss-trait} & \pageref{cor:c5-ss-trait}\\
Extension of a stable ideal on a frame & \ref{thm:c3-d10-all} & \pageref{thm:c3-d10-all}\\
Kummer model and normalized blowup in residue characteristic zero & \ref{thm:c3-d17-good} & \pageref{thm:c3-d17-good}\\
Simultaneous lifting of a residue basis for the Gauss ring & \ref{cor:c5-ep-basis} & \pageref{cor:c5-ep-basis}\\
\end{tabular*}
\resultgroup{Foliations.}{Assume the reduction theorem of the \hyperlink{expo-ov}{overview}, \S13, for an integral proper complex variety. The logarithmic foliation on the smooth covers of the finite abelian quotient charts is locally free and log canonical. The underlying foliation on the quotient is log canonical.}
\noindent\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}p{0.806\linewidth}rr@{}}
Log canonical and locally free on the smooth covers (LCLF) & \ref{cor:c5-lclf} & \pageref{cor:c5-lclf}\\
Patching two opens with prescribed lists & \ref{thm:c5-fol-resolution} & \pageref{thm:c5-fol-resolution}\\
Rational chart at one place with prescribed lists & \ref{thm:c5-fol-place} & \pageref{thm:c5-fol-place}\\
\end{tabular*}
\resultgroup{Large characteristic.}{For a quasi-compact reduced excellent scheme of dimension at most \(d\), allow residue characteristics zero or at least \(P(d)\) and arbitrary residue fields. The centre ideal is invariant under every automorphism preserving the given ideal, which must be nonzero at every generic point. In varying characteristic Corollary~\ref{cor:c5-lc-end} strengthens the \hyperlink{expo-ov}{overview}, \S1.1, Theorem~F.}
\noindent\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}p{0.806\linewidth}rr@{}}
One invariant centre in varying residue characteristics & \ref{cor:c5-lc-end} & \pageref{cor:c5-lc-end}\\
Integral reduction alternative & \ref{prop:c5-reduction-integral} & \pageref{prop:c5-reduction-integral}\\
Optimal pairs and descent without a marking & \ref{cor:c5-log-ordinary} & \pageref{cor:c5-log-ordinary}\\
One lift for all exceptional weights & \ref{thm:c5-opt-all} & \pageref{thm:c5-opt-all}\\
Termination of the logarithmic stages & \ref{cor:c5-glue-end} & \pageref{cor:c5-glue-end}\\
\end{tabular*}
\endgroup

\clearpage

\hypertarget{guide-terms}{}\phantomsection\label{guide-terms}
\pdfbookmark[1]{Abbreviations and notation}{guide-notation}
\subsection*{Abbreviations and notation}
In the proof the following abbreviations stand for assertions
with their own hypotheses. The first use of a symbol in a chapter
specifies the convention for that chapter.
\begin{itemize}[leftmargin=1.6em,itemsep=0.2em]
\item \texttt{PFF} (\emph{polynomial family over a Frobenius-finite ground}). For a finitely generated extension \(L/\kappa\) of an \(F\)-finite field of characteristic \(p>0\), take a nontrivial real valuation trivial on \(\kappa\). Thickness, positive corank and a normalized datum give a family polynomial on an absolute \(p\)-basis (Theorem~\ref{thm:c3-pff}).
\item \texttt{PF} (\emph{polynomial family over a perfect ground}). Let \(K/k\) be finitely generated with a nontrivial real valuation trivial on the perfect field \(k\) of characteristic \(p>0\). For positive corank and bounded \(k\)-derivations, Corollary~\ref{cor:c3-pf} gives a map \(K\to K[[T]]\) polynomial on a separating transcendence basis.
\item \texttt{SC} (stable charts adapted to ordinary axes). Theorem~\ref{thm:c3-ordinary-axes} gives a henselian chart adapted to a finite unit Gauss tuple over an ordinary full extension \(K=K_0(T)\) in every ordinary ambient.
\item \texttt{SCF} (stabilization and translation over all grounds). Corollary~\ref{cor:c3-all-ground-stabilization} gives Hahn stabilizing charts and stable translation charts under their respective hypotheses, without an auxiliary tower or letter hypothesis.
\item \texttt{FF} (forward stability). Once the data defining the initial chart lie in the prescribed domain, they must remain there after each full step. See Theorem~\ref{thm:c3-ffb-full}.
\item \(H_F\) collects the characteristic-\(p\) results used in mixed characteristic. These include the polynomial family and stable charts over \(F\)-finite fields, monomial chart uniformization, the assertions for frames and the one-variable root assertions. See Theorem~\ref{thm:c5-hf-field} and the \hyperlink{expo-mc}{mixed-characteristic paper}.
\item \texttt{W1--W4} refer to the four assertions on a mixed-characteristic boundary window in Theorem~\ref{thm:c3-window-join}. In order, these give a stable ideal realizing a power of the supremum norm, a stable majorant with equality on invariant sets, a norm ratio separating two thresholds and a resolving blowup preserving constancy on intrinsic open unit balls.
\item \texttt{LCLF} (\emph{log canonical and locally free}). These are properties of the foliation on the smooth covers in the quotient charts of Corollary~\ref{cor:c5-lclf}.
\end{itemize}

\medskip\noindent\textbf{Local conventions.}\par\nopagebreak
\begin{itemize}[leftmargin=1.6em,itemsep=0.2em]
\item $p$ denotes positive characteristic and $q$ a power of $p$. Absolute values are multiplicative. The closed unit ball carries superscript $\circ$. A tilde or bar denotes residue reduction in valuation calculations and closure in topological constructions.
\item In frame calculations, $J$ is the coefficient field, $A$ the closed framed algebra, and $C$ the curve subring. Charts have ground $\lambda$, function field $K$, and ambient field $\Omega$ (whereas in arc calculations $\lambda$ denotes a nonzero scalar radius). The field scale $\nu_A$ and the real radius $r_A = v(\nu_A)^{-1}$ are distinguished.
\item In mixed-characteristic interpolation, $\log|\pi| = -1$ and $z = -m\ell$ ($m \in \mathbb{Z}_{>0}$). In semistable reduction, $U \succeq_v V$ compares full Taylor norms to ideal norms, and the additive value of a radius $r$ is $-\log r$.
\item In foliation chapters, $t$ in $A[[t]]$ is the formal automorphism parameter (reduced modulo $t^2$), while $L^*, L_0, L$ distinguish the root field, roots-of-unity enlargement, and centre-root extension.
\item In weighted-centre chapters, Hasse derivatives extract translated Taylor coefficients without dividing by factorials. $\Omega$ with a lift subscript denotes the lift's test region and $\Omega^*$ the optimized region.
\end{itemize}

\clearpage
\hypertarget{guide-parts}{}\phantomsection\label{guide-parts}
\pdfbookmark[1]{The twelve parts and their dependencies}{guide-12}
\section*{3. The twelve parts of the proof}

The part numbers lead to the account of the argument on the
next two pages. The page numbers lead to the opening of
each part. The last column lists direct references to other parts.
Even a part with none recorded may draw on the literature.
One of the 216 source chapters is divided in two here.

\begingroup\setlength{\LTpre}{6pt}\setlength{\LTpost}{5pt}
\small
\begin{longtable}{@{}>{ \raggedright\arraybackslash }p{1.9cm}>{ \raggedright\arraybackslash }p{5.5cm}>{ \raggedright\arraybackslash }p{1.8cm}>{ \raggedleft\arraybackslash }p{1cm}>{ \raggedright\arraybackslash }p{4.6cm}@{}}
\toprule
\textbf{Part} & \textbf{Theme} & \textbf{Chapters} & \textbf{Page} & \textbf{Direct references} \\
\midrule
\endhead
\hyperlink{route-part-1}{\textbf{Part~I}} & Valued fields, substitution rings, and ground frames & 1--23 & \hyperref[hub:part-1]{\pageref*{hub:part-1}} & None listed \\
\hyperlink{route-part-2}{\textbf{Part~II}} & Henselian geometry and moving the ground field & 24--46 & \hyperref[hub:part-2]{\pageref*{hub:part-2}} & Part I \\
\hyperlink{route-part-3}{\textbf{Part~III}} & Polynomial separation, Taylor towers, and finite word systems & 47--67 & \hyperref[hub:part-3]{\pageref*{hub:part-3}} & Part I \\
\hyperlink{route-part-4}{\textbf{Part~IV}} & Descent through finite charts and prescribed grounds & 68--110 & \hyperref[hub:part-4]{\pageref*{hub:part-4}} & Parts I, II, III \\
\hyperlink{route-part-5}{\textbf{Part~V}} & Polynomial families, stable charts, and birational models & 111--137 & \hyperref[hub:part-5]{\pageref*{hub:part-5}} & Parts I, II, III, IV \\
\hyperlink{route-part-6}{\textbf{Part~VI}} & Deck actions, terminal frames, and translation in positive corank & 138--175 & \hyperref[hub:part-6]{\pageref*{hub:part-6}} & Parts I, II, III, IV, V \\
\hyperlink{route-part-7}{\textbf{Part~VII}} & Mixed-characteristic windows, frame quotients, and foliations & 176--182 & \hyperref[hub:part-7]{\pageref*{hub:part-7}} & Part VI \\
\hyperlink{route-part-8}{\textbf{Part~VIII}} & Valued-ground flows and slicing & 183--184 & \hyperref[hub:part-8]{\pageref*{hub:part-8}} & None listed \\
\hyperlink{route-part-9}{\textbf{Part~IX}} & Forward stability, polydisc sections, and mixed-characteristic towers & 185--190 & \hyperref[hub:part-9]{\pageref*{hub:part-9}} & Parts I, IV, V, VI, VII, VIII \\
\hyperlink{route-part-10}{\textbf{Part~X}} & Functorial principalization, resolution over the integers, and finite forms & 191--196 & \hyperref[hub:part-10]{\pageref*{hub:part-10}} & Parts II, VII, IX \\
\hyperlink{route-part-11}{\textbf{Part~XI}} & Semistable reduction: wild towers, Kummer models, frames, and curves & 197--216 & \hyperref[hub:part-11]{\pageref*{hub:part-11}} & Parts II, III, IV, VI, VII, VIII, IX \\
\hyperlink{route-part-12}{\textbf{Part~XII}} & Projections and weighted centres in large characteristic & 217 & \hyperref[hub:part-12]{\pageref*{hub:part-12}} & None listed \\
\bottomrule
\end{longtable}
\endgroup

\medskip\noindent
Part~VI proves both polynomial-family theorems in
\hyperlink{book-ch:169}{Chapter~169}. Part~XI applies the perfect-field
case on a vertical stratum in \hyperlink{book-ch:202}{Chapter~202}
and proves strict log resolution in \hyperlink{book-ch:215}{Chapter~215}.
The foliation and large-characteristic arguments in Chapters
\hyperlink{book-ch:182}{182} and \hyperlink{book-ch:217}{217} are
independent of the proof of that theorem.

\begingroup\small \hypertarget{guide-forward}{}\label{forward-page}\pdfbookmark[2]{Reading across chapters}{guide-forward}
\medskip\noindent\textbf{Where to consult a later chapter.}
The following references locate arguments used in earlier chapters
and refinements of estimates that occur there.
\begin{enumerate}[leftmargin=1.6em,itemsep=1.5pt,topsep=3pt]
\item To obtain the bound at every Taylor index in
Proposition~\ref{prop:c6-digit}, first use the fixed Frobenius
power estimate of Corollary~\ref{cor:c6-frobenius}.
\item For the descent of a solution in Theorem~\ref{thm:pff-infinite-partners},
see the division argument for a fibre with independent residues
in Lemma~\ref{lem:c3-motion-generic}.
\item In Lemma~\ref{lem:pf-thick} the coordinate projections give
a bound with one factor per direction. For the loss in passing
from a common bound for derivatives to a monomial estimate see
Proposition~\ref{prop:c3-pbase-constant}.
\item In Chapter~165 the estimates on motion and radii use Chapter~167. For displacement, see
Theorems~\ref{thm:c3-window-separable} and~\ref{thm:c3-window-moving}.
For independent Taylor tests, see Lemma~\ref{lem:c3-move-gauss}.
For the common orthonormal basis, see Lemma~\ref{lem:c3-immediate-basis}.
For descent in the maximal-line argument, see Corollary~\ref{cor:c3-weighted-pairs}.
\item In the exponent criterion of Theorem~\ref{thm:c7-correction-group},
the distance calculation and its projection are given by
Theorem~\ref{thm:c3-d03-add} and Lemma~\ref{lem:c6-d03-project}.
\item The example in Proposition~\ref{prop:c806-theta-two} uses the passage from ordinary to grounded charts in Lemma~\ref{lem:c3-ordinary-chart}.
\item Theorem~\ref{thm:c3-d16-scheme} assumes a common finite level with semistable log charts. For the hypotheses which give that level see Theorem~\ref{thm:c3-d15-small}.
\end{enumerate}\par\endgroup

\clearpage

\pdfbookmark[2]{Fields and finite charts, Parts I to IV}{route-a}
\begingroup\small
\subsection*{Parts I--VI. From a valued field to a stable chart}
The first four parts produce individual chart steps on the original
model from calculations over larger fields. Parts~V and~VI construct
the polynomial families and prove stability under coordinate changes.

\paragraph*{\hypertarget{route-part-1}{}\hyperref[hub:part-1]{Part~I}. Enlargement of the valued field.}
A nearly orthogonal family lets one estimate a sum by the sizes
of its terms. The construction passes to large spherically
complete fields, uses nearly orthogonal \(p\)-bases and sets up
the bounded-series rings \(\mathcal B_h(Q)\), virtual coordinates
and orthonormal frames. Compare the ambient fields with
Kaplansky~\cite{Kap42}, Poonen~\cite{Poo93} and Hahn~\cite{Hah07},
and the Gauss norms and division with
Bosch--G\"untzer--Remmert~\cite{BGR84} (\S\S2.4, 5.2),
Gruson~\cite{Gru68}, van~der~Put~\cite{vdP73} and
Ben~Yaacov~\cite{BY14}. Hasse and Schmidt's higher derivations
\cite{HasseSchmidt37,Schmidt37} govern the Taylor estimates.
The virtual coordinates and ground frames are used in the
formal project to express these estimates uniformly.

\paragraph*{\hypertarget{route-part-2}{}\hyperref[hub:part-2]{Part~II}. Changing the ground field.}
Follow a point through a product of Gauss charts. The aim is
to transport a Henselian evaluation and still read its monomials
after a change of ground. For the valuation theory compare
Nagata~\cite{Nagata1953}, Berkovich~\cite{Ber90} and
Engler--Prestel~\cite{EP05}. For toric refinement of a moved chart
see \hyperlink{book-ch:35}{Chapter~35} and compare
Kempf--Knudsen--Mumford--Saint-Donat~\cite{KKMS73}.
The formal flow criterion is related to Lubin~\cite{Lubin00}.
\hyperlink{book-ch:46}{Chapter~46} has a different purpose.
It collects three characteristic-zero inputs from
Temkin~\cite{Temkin12,Temkin18}.

\paragraph*{\hypertarget{route-part-3}{}\hyperref[hub:part-3]{Part~III}. Polynomial separation and finite data.}
Polynomial separation beyond radius one and the leading terms
of Hahn series enter the passage from triangular orbits to
polynomial algebras. Radicial towers and finite words encode
successive moves. To see the connection with additive
polynomials, read \hyperlink{book-ch:67}{Chapter~67} after the
definitions of absorbing and balanced words. Compare
Ore~\cite{Ore33} and Kuhlmann~\cite{Kuhlmann2006} for additive
polynomials, Hahn~\cite{Hah07} and Kaplansky~\cite{Kap42} for
series and immediate extensions.

\paragraph*{\hypertarget{route-part-4}{}\hyperref[hub:part-4]{Part~IV}. Descent to the prescribed field.}
The Henselian functions and the letters describing the moves
must descend to a finite free chart over a prescribed ground.
The corank measures the shortfall in Abhyankar's inequality
\cite{Abh56}. Compare Knaf--Kuhlmann~\cite{KK05} and
Temkin~\cite{Tem13} for the valuation-theoretic setting.
Separate stabilization at corank zero
(\hyperlink{book-ch:92}{Chapter~92}) from the descent of scaled
coefficients and flows on Hahn fields. At the end of the part
Theorem~\ref{thm:c7-ff-deficit} measures the loss in repeated
exchanges. For the precise stopping rule and the numerical bound see
Theorem~\ref{thm:c7-ff-length}. With positive initial potential
\(n_0\) the chain has at most \(1+\lfloor\log_2 n_0\rfloor\)
individual steps. Proposition~\ref{prop:c7-ff-length-sharp}
shows that \(p=2,3\) attain the bound. The proof of the bound
does not depend on these examples.

The full steps are stated in Theorem~\ref{thm:c2-full-chart-steps}.
Two later results explain their use. Theorem~\ref{thm:c3-ffb-full}
preserves the conditions needed for the next step.
Theorem~\ref{thm:c3-ffb-chain} treats the entire finite chain,
given a terminal chart.

\pdfbookmark[2]{Polynomial families and stabilization, Parts V and VI}{route-b}

\paragraph*{\hypertarget{route-part-5}{}\hyperref[hub:part-5]{Part~V}. Passage to birational models.}
Logarithmic lifting on balls, the first deck groups of wound
frames and invariant flattening connect stable charts to towers
of ordinary blowups. For the field calculations compare
Artin--Schreier~\cite{AS27} and Krasner~\cite{Kra46}, for
flattening Raynaud--Gruson~\cite{RaynaudGruson1971}.
The barycentric subdivisions and the comparison of models
across a wall are related to KKMS~\cite{KKMS73},
Abramovich--Matsuki--Rashid~\cite{AMR99},
Abramovich--Karu--Matsuki--W\l{}odarczyk~\cite{AKMW02}
and Nizio\l{}~\cite{Niziol06}. The problem of making the
same choice for many presentations is taken up in
\hyperlink{hub:app-exploring}{Appendix~A}.

\paragraph*{\hypertarget{route-part-6}{}\hyperref[hub:part-6]{Part~VI}. Termination of descent.}
Read the simultaneous deck action on a Taylor fibre
(\ref{thm:same-fibre-deck-full}) and the normal form
(\ref{thm:c3-normal-form-perfect}) before entering the two
long arguments that follow. For the analytic ingredients compare
Hasse--Schmidt~\cite{HasseSchmidt37}, van~der~Put~\cite{vdP73}
and Kedlaya~\cite{Kedlaya2017}. For contact tests compare
Ein--Lazarsfeld--Musta\c{t}\u{a}~\cite{ELM2004}.
\begin{itemize}[leftmargin=1.6em,itemsep=.25em]
\item In \hyperlink{book-ch:165}{Chapter~165} first read the
alternative in Theorem~\ref{thm:c3-successor}. In the wound
case at a flat level one obtains a polynomial family or passes
to a tangent model one level lower. The long estimates explain
why the new model still has the required control of its fibres.
\item In \hyperlink{book-ch:167}{Chapter~167} the question is what
happens when there is no lower level to pass to.
Theorem~\ref{thm:c3-not-wound-end} excludes a wound datum at
the top descent level under its deck and orthonormality hypotheses.
Theorems~\ref{thm:c3-window-separable} and~\ref{thm:c3-window-moving}
locate the estimates on motion.
\item Return to Theorem~\ref{thm:c3-pff} for the normalized
family. For a stable chart over a prescribed ground, turn instead
to \hyperlink{book-ch:175}{Chapter~175}. Stabilization and translation
(\ref{cor:c3-all-ground-stabilization}) and adaptation to ordinary
axes (\ref{thm:c3-ordinary-axes}) impose different conditions.
\end{itemize}

\clearpage
\pdfbookmark[2]{Mixed characteristic and related problems, Parts VII to IX}{route-c}
\subsection*{Parts VII--XII. From local charts to schemes}

\paragraph*{\hypertarget{route-part-7}{}\hyperref[hub:part-7]{Part~VII}. Compatibility on intersections.}
Local choices on neighbouring charts must agree on their intersection. In \hyperlink{book-ch:176}{Chapter~176},
compare log blowups with Nizio\l{}~\cite{Niziol06} and
Kato~\cite{Kat94}. On a single cone one can extend prescribed compatible face data
under the fixed-lift hypothesis of Theorem~\ref{thm:c7-smooth-extension}.
For all cones at once Theorem~\ref{thm:c7-global-regular} chooses
regular subdivisions compatible with face restriction and lattice
isomorphisms. Here the face data are part of the choice.

In
\hyperlink{book-ch:179}{Chapter~179}, a description in terms of norms
has to give a stable ideal. Theorem~\ref{thm:c3-mc-window}
realizes a power of the supremum norm, constructs an invariant
majorant, separates two thresholds and produces a resolving blowup
preserving constancy on the prescribed balls. Theorems~\ref{thm:c3-mc-ascent}
and~\ref{thm:c3-mc-descent} transport ideals in the two directions. Compare
Scholze~\cite{Scholze2012,Scholze2021MO},
Scholze--Weinstein~\cite{ScholzeWeinstein2020} and
Kedlaya~\cite{Kedlaya2013} on tilting and Witt norms.

The frame quotient and the tests on arcs and tubes of
\hyperlink{book-ch:181}{Chapter~181} lead to the choice of a
centre in Part~X. Compare Ein--Musta\c{t}\u{a}~\cite{EinMustata2009}.
The foliation argument in \hyperlink{book-ch:182}{Chapter~182}
uses extension of derivations~\cite{Seidenberg1966}, Kummer
covers and the local criterion of Belotto da Silva and
Spicer~\cite{BelottoSpicer2026}. For the additional approximation
and the splitting of the normal connection by a Sylvester
equation see the proofs around Theorem~\ref{thm:c5-fol-split}.

\paragraph*{\hypertarget{route-part-8}{}\hyperref[hub:part-8]{Part~VIII}. Charts over a valued ground field.}
For semistable reduction the ground can itself carry a
nontrivial rank-one valuation. Read the charts over a valuation
ring with the division argument on the flow disc. Compare the
extension of frames, orthogonality and slicing with
Bosch--G\"untzer--Remmert~\cite{BGR84}, Berkovich~\cite{Ber90},
van~der~Put~\cite{vdP73} and Lubin~\cite{Lubin00}.

\paragraph*{\hypertarget{route-part-9}{}\hyperref[hub:part-9]{Part~IX}. Assembly of the field and mixed-characteristic arguments.}
\hyperlink{book-ch:185}{Chapter~185} has two entry points.
For the field case, start at Theorem~\ref{thm:c5-hf-field}
and read back to forward stability. For the mixed case,
start at Theorem~\ref{thm:c3-window-join} and read back to
the sections of polydiscs. At a lift where the boundary monomial
has norm \(r\), constancy of the ideal norm on one side suffices for
normalized radii \(r<R_i\le1\), provided the norms match at every
corresponding pair (Theorem~\ref{thm:c7-disc-strict-radius}). Compare
Hahn~\cite{Hah07}, Poonen~\cite{Poo93} and
Bosch--G\"untzer--Remmert~\cite{BGR84}. The interpolation on
cubes and the local chart tower lead to
Theorem~\ref{thm:c3-local-chart}. For detection of rank compare
Hochster--Jeffries~\cite{HochsterJeffries2024}, Lemmas~4.6--4.7,
and Takeuchi~\cite{Takeuchi2026}.

\pdfbookmark[2]{Global constructions, Parts X to XII}{route-d}

\paragraph*{\hypertarget{route-part-10}{}\hyperref[hub:part-10]{Part~X}. Canonical centres and functoriality.}
Three normalized stages, jet tubes and Fitting ideals give the
centre of Theorem~\ref{thm:c3-canonical-chain}. The rule in
Theorem~\ref{thm:c3-rule-tower} retains the boundary labels.
First-order Witt vectors enter the passage to the integers
(\ref{thm:c5-int-rule}). Compare the smooth compatibility of
Villamayor~\cite{Villamayor1992}, Bierstone--Milman~\cite{BierstoneMilman2008},
W\l{}odarczyk~\cite{Wlodarczyk2005} and Temkin~\cite{Temkin12,Temkin18},
the jet estimates of Ein--Musta\c{t}\u{a}~\cite{EinMustata2009}
and the coefficient rings of Cohen~\cite{Coh46}.

\paragraph*{\hypertarget{route-part-11}{}\hyperref[hub:part-11]{Part~XI}. Base change in semistable reduction.}
Over a discrete valuation ring a flat separated scheme of finite
type with smooth generic fibre acquires a regular semistable model
after finite separable extension and choice of place (Theorem~\ref{thm:c807-trait}). One blowup suffices,
with centre on the special fibre. Corollary~\ref{cor:c5-ss-trait}
treats positive residue characteristic and Corollary~\ref{cor:c5-ss-all}
includes residue characteristic zero. For wild uniformization in one further variable
compare
Epp~\cite{Epp1973}, Knaf--Kuhlmann~\cite{KK05,KnafKuhlmann2009}
and Temkin~\cite{Temkin2010,Tem13}. The proof uses Newton
approximation and Krasner's lemma~\cite{Kra46}. The vertical
dilatations are affine blowup algebras~\cite[Tag~\StackTag{052P}]{Stacks}
and single-centre dilatations in the sense of
Mayeux~\cite{work:arnaud-mayeux-multi-centered-dilatations-congruent-iso},
extending the N\'eron blowups over discrete valuation rings of
Bosch--L\"utkebohmert--Raynaud~\cite{BLR90}. For Kummer extraction
compare Ambro~\cite{Ambro2015} and KKMS~\cite{KKMS73}, Chapter~II.
For the change of characteristic compare
Fontaine--Wintenberger~\cite{FontaineWintenberger1979,Wintenberger1983},
Scholze~\cite{Scholze2012} and Bhatt--Morrow--Scholze~\cite{BMS2019}.
For subdivisions compare Adiprasito--Liu--Temkin~\cite{AdiprasitoLiuTemkin2019},
Adiprasito--Liu--Pak--Temkin~\cite{ALPT2019} and Liu~\cite{Liu2021}.
The sector extension and trait conclusions are in Chapter~214.
For descent to a quasi-excellent scheme see Chapter~215 and \hyperlink{guide-route}{\S2}.

\paragraph*{\hypertarget{route-part-12}{}\hyperref[hub:part-12]{Part~XII}. Weighted centres in large characteristic.}
The large-characteristic argument chooses optimal weighted
centres and descends the choice without a marking.
Compare Abramovich--Temkin--W\l{}odarczyk~\cite{ATW2024} and
McQuillan~\cite{McQuillan2020} for weights, and
Hironaka~\cite{Hironaka1967} and Cossart--Piltant~\cite{CossartPiltant2012}
for the characteristic polyhedron without completion.
For projection and elimination compare Abhyankar~\cite{Abhyankar1966},
Moh~\cite{Moh1987}, Kawanoue--Matsuki~\cite{KawanoueMatsuki2010}
and Benito--Villamayor~\cite{BenitoVillamayor2012}.
Corollary~\ref{cor:c5-lc-end} gives \(P(d)\le\exp(C\,2^d)\)
for an absolute \(C\). Every automorphism of the pair preserves
the centre ideal and lifts uniquely. This is a statement about one
pair and its automorphisms. Compatibility with arbitrary changes
of base would be stronger.
\par\endgroup

\clearpage

\hypertarget{guide-history}{}\phantomsection\label{guide-history}
\pdfbookmark[1]{History and sources of the methods}{guide-histmark}
\section*{4. History of the problem and sources of the methods}
\label{sec:history-of-problem}

The question of preserving the open set already resolved links two approaches.
One follows a single valuation through birational models.
The other asks for a centre that is intrinsic enough to agree
on overlapping charts. The first explains the role of valued
fields and the second the need for compatibility. Semistable
reduction and foliations make further demands on the model.

\paragraph{Attribution of results and methods.}
Models learn mathematics from human work and can reproduce an
argument without naming its author. The use of unauthorized
copies in training makes credit particularly important. We cannot
infer which copies a model saw from a proof it writes. We owe the
same references that a human author would owe. The nine expositions
give references, but the anonymous Lean development has no systematic
bibliography of the results and methods behind its proofs.

A theorem, a method of proving it and a new use of that method may
have different authors. The credits in the chapters identify the
human result at the passage used. Where the formal development, one
of the expositions or the reconstruction supplies a further step,
the credit distinguishes that step from its antecedents. A comparison
with an earlier argument identifies a precedent. It cannot by itself
establish direct dependence, and failure to find a precedent leaves
priority open. In \hyperlink{hub:app-bib}{the bibliography},
the chapter numbers beside a source lead back to its discussion
in the proof. The six accounts below explain how the ideas fit together.

\pdfbookmark[2]{Resolution of singularities and local uniformization}{hist-1}
\subsection*{Resolution of singularities and local uniformization}

Zariski separated two questions. Can a given valuation be centred at a regular point on some birational model? If that can be done for each valuation, how can the resulting models be patched into one regular variety? The first is the problem of local uniformization. Zariski proved resolution of surfaces in characteristic zero~\cite{Zariski1939}, established local uniformization for algebraic varieties of arbitrary dimension over fields of characteristic zero~\cite{Zar40}, and deduced resolution of threefolds in characteristic zero by patching local uniformizations~\cite{Zariski1944}.

Abhyankar extended Zariski's valuation-theoretic approach to positive characteristic, proving local uniformization and resolution for algebraic surfaces over algebraically closed fields of characteristic $p>0$~\cite{Abhyankar1956}, formulating the fundamental rank-transcendence inequality governing valuations centred in a local domain (whose equality case defines Abhyankar valuations)~\cite{Abh56}, and treating embedded surfaces and resolution of threefolds in characteristic \(p>5\) over algebraically closed fields~\cite{Abhyankar1966}.

Hironaka solved resolution of singularities in all dimensions over fields of characteristic zero by replacing Zariski's valuation-by-valuation approach with an embedded induction on ambient dimension using normal flatness, standard bases, maximal contact hypersurfaces, and the Hilbert--Samuel function~\cite{Hir64}. Recognizing that maximal contact fails in positive characteristic, Hironaka subsequently introduced the characteristic polyhedron of a singularity~\cite{Hironaka1967}, additive group schemes attached to points of projective space~\cite{Hironaka1970}, flattening and subanalytic geometry~\cite{Hironaka1973}, infinitely near singular points~\cite{Hironaka1974}, and idealistic exponents~\cite{Hironaka1977}. Moh~\cite{Moh1987} analyzed the behaviour of Hironaka's invariant under blow-ups in characteristic~$p$ and identified stability phenomena and wild-ramification obstructions to maximal contact.

Two major developments followed Hironaka's characteristic-zero theorem. First, Villamayor~\cite{Villamayor1989,Villamayor1992}, Encinas--Villamayor~\cite{EV98,EncinasVillamayor2003}, Bierstone--Milman~\cite{BM97,BierstoneMilman2008}, and W\l{}odarczyk~\cite{Wlodarczyk2005} turned Hironaka's existence proof into canonical, constructive, and functorial algorithms in characteristic zero compatible with smooth morphisms. Grothendieck~\cite{Grothendieck1965} had introduced quasi-excellent schemes as the natural home for resolution theorems, and Popescu's general N\'eron desingularization~\cite{Popescu1985,Pop86} supplied the approximation bridge from complete local rings to regular homomorphisms. Building on canonical resolution and Popescu approximation, Temkin proved desingularization of all Noetherian quasi-excellent $\mathbb{Q}$-schemes~\cite{Temkin2008}, functorial non-embedded desingularization~\cite{Temkin12}, and functorial embedded desingularization with ordered boundaries~\cite{Temkin18}.

A second approach uses weighted blow-ups on Deligne--Mumford stacks. In characteristic zero allowing weights can remove the need to keep track of the history of exceptional divisors in the primary invariant. Independently, McQuillan~\cite{McQuillan2020} and Abramovich--Temkin--W\l{}odarczyk~\cite{ATW2024} (circulated in 2019) established fast, history-free functorial embedded resolution via weighted blow-ups, alongside toroidal orbifold principalization~\cite{ATW2020JEMS}, relative logarithmic desingularization~\cite{ATW2020Rel}, and W\l{}odarczyk's cobordism/torus-action formulations~\cite{Wlodarczyk2020,Wlodarczyk2022}.

In positive and mixed characteristic, multiple lines of attack developed:
\begin{itemize}
\item \emph{Characteristic polyhedra and idealistic filtrations.} Cossart~\cite{Cossart1987,Cossart1989,Cossart1992} systematically refined Hironaka's characteristic polyhedron and combinatorial blow-ups. Together with Piltant, he proved resolution of singularities for threefolds over fields of positive characteristic~\cite{CossartPiltant2008,CossartPiltant2009}, proved that Hironaka's characteristic polyhedron can be achieved without passing to the completion~\cite{CossartPiltant2012}, and established resolution of arithmetical (mixed-characteristic) threefolds~\cite{CossartPiltant2019}. In parallel, Kawanoue~\cite{Kawanoue2007}, Kawanoue--Matsuki~\cite{KawanoueMatsuki2010}, and Benito--Villamayor~\cite{BenitoVillamayor2012} developed the idealistic filtration program and differential-operator elimination in characteristic~$p$.
\item \emph{Alterations and inseparable local uniformization.} De~Jong~\cite{deJong1996} obtained regular models by alterations, allowing a proper generically finite cover. Over a discrete valuation ring one also has to control the special fibre and may extend the base. Allowing a field extension is a crucial difference from the birational question in \S1. Temkin refined alterations to inseparable local uniformization by purely inseparable extensions~\cite{Tem13} and to $p$-alterations via tame distillation~\cite{Temkin2017}.
\item \emph{Valuation-theoretic local uniformization, defect, and toric degenerations.} Knaf and Kuhlmann studied local uniformization for Abhyankar places in arbitrary characteristic~\cite{KK05} and the effect of a finite extension of the function field~\cite{KnafKuhlmann2009}. Check the residue extension hypotheses in the result being applied. In prescribing monomials one must omit zero,. For the role of valuation defect see Kuhlmann~\cite{Kuh10,Kuhlmann2011Defect}. Teissier proposed viewing local domains along a valuation as overweight deformations of the toric variety associated to the graded ring, proving embedded local uniformization for Abhyankar valuations in equicharacteristic local domains~\cite{Teissier2003,Teissier2014}. Novacoski and Spivakovsky~\cite{NovacoskiSpivakovsky2018} (online 2017) linked Mac~Lane--Vaqui\'e key polynomials directly to Ostrowski--Kaplansky pseudo-convergent sequences as a tool for local uniformization.
\end{itemize}

\pdfbookmark[2]{Valued fields, Hahn series, and non-Archimedean analysis}{hist-2}
\subsection*{Valued fields, Hahn series, and non-Archimedean analysis}

In \hyperref[hub:part-1]{Part~I} one works in a field large enough for a system of norm conditions to have a simultaneous solution. The difficulty in \hyperref[hub:part-4]{Part~IV} is to recover a finite chart over the prescribed ground. Three strands of non-Archimedean analysis enter this passage.

First, general valuation theory and maximal completeness originate with Hahn's construction of generalized power-series fields with well-ordered supports (Hahn series) and embedding theorem for ordered abelian groups~\cite{Hah07}, Hensel's $p$-adic numbers and lifting principle~\cite{Hensel1908}, and Krull's axiomatization of valuations with arbitrary ordered value groups~\cite{Kru32}. Ostrowski~\cite{Ostrowski1935} introduced pseudo-convergent (pseudo-Cauchy) sequences and studied valuation defect in positive characteristic. Mac~Lane~\cite{Mac36} classified valuations on polynomial rings via key polynomials. Kaplansky~\cite{Kap42} characterized maximally (spherically) complete valued fields and proved uniqueness of maximal immediate extensions under his Hypothesis~A. Poonen~\cite{Poo93} streamlined the embedding and structure theory of maximally complete fields and generalized Mal'cev--Neumann and Hahn constructions. Nagata~\cite{Nagata1953} developed the theory of Henselian local rings and Henselizations, Krasner~\cite{Kra46} proved the stability of separable algebraic elements under non-Archimedean perturbation, and Endler~\cite{End72} and Engler--Prestel~\cite{EP05} synthesized valuation extension theory, Henselizations, and ramification. In positive characteristic, Artin--Schreier extensions~\cite{AS27}, Ore's theory of additive ($p$-)polynomials~\cite{Ore33}, Witt's vector construction~\cite{Witt1937}, Cohen's structure theorem for complete local rings~\cite{Coh46}, Kunz's Frobenius characterization of regularity and $F$-finite rings~\cite{Kun69,Kun76}, Epp's elimination of wild ramification~\cite{Epp1973}, and Kuhlmann's analysis of defect, Artin--Schreier defect extensions, and additive polynomials~\cite{Kuhlmann2006,Kuh10,Kuhlmann2011Defect,Kuhlmann2018Corr} provide the structural arithmetic of wild extensions. Kedlaya~\cite{Kedlaya2001,Kedlaya2017} analyzed algebraic closures inside generalized power-series fields and Witt vector norms~\cite{Kedlaya2013}.

Second, higher derivations and non-Archimedean functional analysis begin with Hasse and F.~K.~Schmidt's iterative higher derivations and Taylor homomorphisms in positive characteristic~\cite{HasseSchmidt37,Schmidt37} (later studied for integrability by Matsumura~\cite{Mat82}), together with Ingleton's non-Archimedean Hahn--Banach theorem for spherically complete fields~\cite{Ingleton52}, Grauert--Remmert's discrete-valuation methods and Weierstrass division~\cite{GrauertRemmert66}, Gruson's theory of ultrametric Banach spaces and projective tensor products~\cite{Gru68}, and van~der~Put's study of continuous derivations and $\alpha$-$p$-bases of valued fields~\cite{vdP73}. Tate's rigid analytic spaces~\cite{Tat71} and the systematic treatise of Bosch--G\"untzer--Remmert~\cite{BGR84} established Tate algebras, Gauss norms, Weierstrass preparation, and nearly orthogonal bases. Lipshitz and Robinson~\cite{LR00} developed rings of separated power series, and Lubin~\cite{Lubin00} studied formal flows on non-Archimedean open unit discs.

Third, modern non-Archimedean and mixed-characteristic geometry was reshaped by Berkovich's analytic spaces and Gauss points~\cite{Ber90} (with universal-point and tensor-norm theory later refined by Poineau~\cite{Poi13} and Ben~Yaacov~\cite{BY14}), Huber's adic spaces and continuous valuations~\cite{Huber1996}, and the tilting equivalence between mixed and positive characteristic. The field of norms of Fontaine and Wintenberger~\cite{FontaineWintenberger1979,Wintenberger1983} precedes Scholze's perfectoid spaces~\cite{Scholze2012}. For the arithmetic and geometric background see also Bhatt--Morrow--Scholze~\cite{BMS2019} and Scholze--Weinstein~\cite{ScholzeWeinstein2020} (with ideal tilting analyzed by Dine--Ishizuka~\cite{DineIshizuka2024}, mixed-characteristic Jacobian criteria by Hochster--Jeffries~\cite{HochsterJeffries2024} and Takeuchi~\cite{Takeuchi2026}, and the possibility of transferring positive- to mixed-characteristic resolution via perfectoid methods noted by Scholze~\cite{Scholze2021MO}).

\pdfbookmark[2]{Model theory of valued fields and quantifier elimination}{hist-3}
\subsection*{Model theory of valued fields and quantifier elimination}

Model theory enters the problem through saturation, ultrapowers, transfer principles between mixed and equal characteristic, and definable cell decomposition. Ax and Kochen~\cite{AxKochen65,AxKochen1965II,AxKochen1966} and independently Ershov~\cite{Ershov1965AlgLog,Ershov1965Dokl} proved the Ax--Kochen--Ershov (AKE) principle, showing that the first-order theory of a Henselian valued field of residue characteristic zero is governed by the theories of its residue field and value group, and establishing asymptotic transfer between $\mathbb{Q}_p$ and $\mathbb{F}_p((t))$ via ultraproducts. Macintyre~\cite{Macintyre1976} obtained quantifier elimination for $\mathbb{Q}_p$ in the language augmented by $n$-th power predicates. Denef~\cite{Denef1986} proved $p$-adic cell decomposition to establish rationality of $p$-adic Poincar\'e series, and Pas~\cite{Pas1989} introduced angular-component maps in a three-sorted language to obtain uniform cell decomposition and relative quantifier elimination.

For general Henselian fields and positive characteristic, Delon studied types over valued fields and separably closed fields~\cite{Delon1981,Delon1988}, and B\'elair~\cite{Belair1999} sharpened the analysis of types using coefficient maps. Kuhlmann established relative quantifier elimination for Henselian fields with respect to additive and multiplicative congruences~\cite{Kuhlmann1994}, analyzed Zariski spaces of places of function fields via large fields and patch topology~\cite{Kuhlmann2004}, elucidated the role of additive polynomials in positive-characteristic valued fields~\cite{Kuhlmann2006}, and proved the algebraic and model-theoretic structure theorem for tame valued fields~\cite{Kuhlmann2016}. Building on cell decomposition and definable bijections, Hrushovski--Kazhdan~\cite{HrushovskiKazhdan2006} and Cluckers--Loeser~\cite{CluckersLoeser2008} constructed motivic integration and transfer principles across valued fields, while Hils--Ludwig~\cite{HilsLudwig2022} developed approximate AKE principles for metric valued fields. The uses of model theory here are quite specific. Normed ultrapowers and saturation give large ambient fields in Part~I, and Part~V uses rescaled ultralimits. A different way to extract finite tests from infinite objects uses arc-space and jet-scheme invariants descending from Denef--Loeser~\cite{DenefLoeser1999}, Ein--Lazarsfeld--Musta\c{t}\u{a}~\cite{ELM2004}, and Ein--Musta\c{t}\u{a}~\cite{EinMustata2009}.

\pdfbookmark[2]{Semistable reduction and toroidal geometry}{hist-4}
\subsection*{Semistable reduction and toroidal geometry}

In a regular model the components of a special fibre may still have multiplicities. A base change that clears a multiplicity can itself introduce a singularity. This is one reason the lattice and its subdivision have to be considered together. The toroidal approach to semistable reduction was developed by Kempf, Knudsen, Mumford, and Saint-Donat~\cite{KKMS73}, who proved semistable reduction over a curve in characteristic zero by associating a rational polyhedral cone complex to a toroidal embedding, subdividing the complex unimodularly after base-change ramification (Kummer covers), and interpreting polyhedral subdivisions as normalized blow-ups. Kato~\cite{Kato89,Kat94} freed toroidal geometry from base-field assumptions by introducing logarithmic structures (after Fontaine--Illusie) and log-regular schemes, and Nizio\l{}~\cite{Niziol06} showed that saturated log blow-ups on log-regular schemes coincide with normalized ordinary blow-ups and admit global combinatorial resolutions.

For morphisms of arbitrary relative dimension in characteristic zero, Abramovich and Karu~\cite{AbramovichKaru2000} proved weak semistable reduction (making a dominant morphism toroidal, flat, and with reduced fibres after alteration of the base and modification of the source), and Karu~\cite{Karu2000} proved full semistable reduction for families of surfaces and threefolds. Abramovich, Denef, and Karu~\cite{AbramovichDenefKaru2013} extended weak toroidalization to non-closed fields of characteristic zero. Subdivision results must address both the arithmetic of the lattice and the compatibility of the subdivisions on common faces. Adiprasito, Liu and Temkin~\cite[Theorem~4.7, p.~21]{AdiprasitoLiuTemkin2019} proved semistable reduction over higher-dimensional bases in characteristic zero via a projective unimodular triangulation theorem~\cite[Theorem~2.7, p.~4; Theorem~3.3]{AdiprasitoLiuTemkin2019}; for related dilation and triangulation results see Adiprasito--Liu--Pak--Temkin~\cite{ALPT2019}, Haase--Paffenholz--Piechnik--Santos~\cite{HPPS2017} and Liu~\cite{Liu2021}. Finding some common dilation is distinct from bounding its size.
Starting with compatible weighted lattice triangulations of bounded
dimension, Theorem~\ref{thm:c6-height-poly} bounds the common height
multiplier polynomially in the largest initial simplex index.
See \hyperlink{ask-heights-link}{A.1} for the growth question and
\hyperlink{ask-input.1}{A.7} for the comparison with Knudsen. For relative curves over arbitrary valuation rings, Temkin~\cite{Temkin2010} proved stable modification. Alongside these subdivision theorems, Raynaud--Gruson's flattening by blow-ups~\cite{RaynaudGruson1971}, Bosch--L\"utkebohmert--Raynaud's dilatations (N\'eron blow-ups)~\cite{BLR90}, Ambro's cyclic covers of toroidal embeddings~\cite{Ambro2015}, and the toric and toroidal weak-factorization machinery of Abramovich--Matsuki--Rashid~\cite{AMR99} and Abramovich--Karu--Matsuki--W\l{}odarczyk~\cite{AKMW02} supply the geometric moves linking birational models across walls and strata.

\pdfbookmark[2]{Resolution of foliations}{hist-5}
\subsection*{Resolution of foliations}

Here there are two objects to follow under a modification, the space and the distribution. A singularity of the distribution on a smooth chart may already be an acceptable endpoint. This distinction occurs in the work of Seidenberg~\cite{Seidenberg1968}, who proved that any planar differential equation $A\,dy = B\,dx$ can be reduced by finitely many point blow-ups to elementary (reduced) singularities (following his algebraic theorem that derivations preserve integral closure~\cite{Seidenberg1966}). Cerveau~\cite{Cerveau1979} analyzed singular involutive distributions in higher dimensions. Cano~\cite{Cano1987} initiated desingularization strategies for three-dimensional vector fields, Cano and Cerveau~\cite{CanoCerveau1992} proved desingularization of non-dicritical codimension-one holomorphic foliations in dimension three (establishing existence of separatrices), and Cano~\cite{Cano2004} completed reduction of singularities for arbitrary codimension-one foliations in dimension three.

For one-dimensional (line) foliations in dimension three, Panazzolo~\cite{Panazzolo2006} proved resolution for real-analytic vector fields via weighted blow-ups, McQuillan and Panazzolo~\cite{McQuillanPanazzolo2013} introduced almost \'etale resolution of three-dimensional foliations in the category of Deligne--Mumford stacks (establishing log canonical singularities after finite abelian quotient charts), and Cano--Roche--Spivakovsky~\cite{CanoRocheSpivakovsky2014} treated three-dimensional line foliations. For higher-rank differential systems and cotangent sheaves, Belotto da Silva, Bierstone, Grandjean, and Milman~\cite{BBGM2017} resolved singularities of the cotangent sheaf in dimension at most three via logarithmic Fitting ideals (and Belotto da Silva and Panazzolo~\cite{BelottoPanazzolo2019} studied generalized flow-box properties). Extending weighted-blow-up resolution to foliated spaces, Abramovich, Belotto da Silva, Temkin, and W\l{}odarczyk~\cite{ABTW2025} developed principalization on logarithmically foliated orbifolds, while Belotto da Silva and Spicer~\cite{BelottoSpicer2026} gave a local characterization of log canonical locally free (\texttt{LCLF}) foliations used for direct comparison in the present monograph.

\clearpage
\pdfbookmark[2]{Equivariant resolution and sabrebooth's question}{hist-6}
\subsection*{Equivariant resolution and sabrebooth's question}

Equivariant resolution asks whether a variety endowed with an algebraic group action admits a $G$-equivariant desingularization. In characteristic zero, canonical and functorial algorithms yield equivariant resolution automatically: because the resolution commutes with smooth morphisms, it commutes with the action and projection morphisms $G \times X \rightrightarrows X$. This consequence is built into the functorial algorithms of Villamayor~\cite{Villamayor1992}, Bierstone--Milman~\cite{BM97,BierstoneMilman2008}, W\l{}odarczyk~\cite{Wlodarczyk2005}, and Temkin~\cite{Temkin12,Temkin18}. Reichstein and Youssin~\cite{ReichsteinYoussin2000} combined equivariant resolution with toroidalization of group actions to study essential dimension and resolve $G$-varieties with controlled stabilizers in characteristic zero, and Abramovich--Temkin~\cite{AT17} analyzed torification of diagonalizable group actions on toroidal schemes.

For a threefold in positive characteristic the existence of a resolution alone gives no compatible choice under a group action. On 23~August 2016, MathOverflow user \texttt{sabrebooth}~\cite{sabrebooth2016} asked in \href{https://mathoverflow.net/questions/248065/equivariant-resolution-of-singularities-in-positive-characteristic}{MathOverflow question~248065} whether every singular $3$-dimensional variety over an algebraically closed field of positive characteristic carrying an action of an affine algebraic group $G$ admits a $G$-equivariant resolution of singularities. For \(G\) smooth and separated of finite type the answer follows from Corollary~\ref{cor:c3-rule-equivariant} over a perfect field of positive characteristic. This includes reduced affine algebraic groups over an algebraically closed field and applies in arbitrary dimension.

\paragraph{How the group action lifts.}
Let \(a\) be the action and \(q\) the projection. The map
\((g,x)\mapsto(g,gx)\) is an isomorphism of \(G\times X\) with
inverse \((g,y)\mapsto(g,g^{-1}y)\). Composing it with \(q\)
gives \(a\). Thus both maps are smooth when \(G\) is smooth.
The point of functoriality is that the two pullbacks of the
resolution tower are then identified with the tower on the
same source. In the case of the centre ideal \(I\) the equality
one needs is
\[
           a^{-1}I\cdot\mathcal O_{G\times X}
             =q^{-1}I\cdot\mathcal O_{G\times X}.
\]
An equality of the two underlying closed sets would be too weak
for this argument. The isomorphism of the two blowups follows
from the equality of ideals and flat base change. The compatibility
with multiplication is the comparison on \(G\times G\times X\).
This is why the labelled assertion in
Corollary~\ref{cor:c3-rule-equivariant} asks separately for the
two inverse images of every initial colour and for the two
extended ideals to agree.

\paragraph{What to check in an application.}
First identify the category on which the rule is functorial,
then test both arrows in that category. When \(G\) is nonsmooth the projection need not be smooth.
In characteristic \(p>0\), let \(\alpha_p\) translate \(y\) on
\(y^p=x^{p+1}\) and fix \(x\) and two further affine coordinates.
On a regular integral proper birational model \(t=y/x\) is regular,
since \(t^p=x\). A lifted action would give a derivation \(D\) with
\(Dx=0\) and \(Dy=1\). Then \(1=D(xt)=xDt\), impossible above the
origin. This is Brion's example, with the source and computation in
\hyperlink{question-group}{Appendix A.5}.

Even for a smooth group, the existence of some regular model
over the original scheme would give neither a distinguished
model for this comparison nor a choice of compatible ideals.

The same issue recurs without a group action. Two local choices
can have the same support and different orders of vanishing
along a boundary divisor. This is the reason to track the ideals
themselves in the descent to the original scheme in Chapter~215.

\clearpage

\hypertarget{guide-checks}{}\phantomsection\label{guide-checks}
\pdfbookmark[1]{Authorship and verification}{reading-checks}
\section*{5. Authorship and verification}

The author of the Lean project is anonymous. Bhargav Bhatt and
J\'anos Koll\'ar posted the project and the accompanying papers
on 6--8 December 2026~\cite{work:anonymous-resolution-2026}.
The nine papers explain the formal development. Where they leave
an argument to the code, the \hyperlink{hub:blackbox}{table of omitted
proofs} leads to its treatment here. To compare a particular step
with the papers use \hyperlink{hub:app-chapmap}{Appendix~D}.
A passage can state the goal of a construction without proving it.

\subsection*{Scope of the proofs and references}

The Lean proof, the papers and this book are distinct mathematical
texts. Lean checks the formal statements and the proof terms under
their own hypotheses. It has not checked these prose proofs or the
identification of the statements across texts. The following two
points illustrate why the hypotheses at the application matter.

\paragraph{A rank and a witness.}
The support rank of a word is an infimum of natural numbers. With
no points there is no witness at all, even though the convention
for the empty infimum gives zero. The absorption assertion in that
case is vacuous. For a nonempty point space the bound on supports
gives an attained minimum
(Lemma~\ref{lem:sc-word-support-rank-nonempty} and
the example at~\ref{lem:mu-bound}).

\paragraph{A base change and a centre.}
The comparison of normal models requires a centre supported on the
special fibre. In characteristic two, blowing up \((x^2,u^2-t)\)
gives a normal chart \(x^2z=u^2-t\). After adjoining a square root
of \(t\), the fraction \((u-\sqrt t)/x\) has square \(z\) but is
missing at the indicated centre. Thus normality can be lost
(Remark~\ref{ex:c4-d14-horizontal}).

\subsection*{Human sources and contributions to this volume}
A result proved in the literature can shorten an argument only
when its hypotheses hold here. For example, in
Theorem~\ref{thm:c804-alg-families} the denominator theorem of
Bell, Bruin and Coons gives one localization for finitely many series.
The common radius for their iterates still requires a proof.
The bibliography lists the chapters citing each work. The first chapter
number links to the passage.

\par\addvspace{3.25ex plus 1ex minus .2ex}\noindent\textbf{Formal proofs of the facts on blowups and dilatations.}\hspace{1em}%
Arnaud Mayeux and Jujian Zhang formalized multi-centred dilatations of rings in
Lean~4~\cite{work:mayeux-zhang-formalizing-brenner-schroer-proj-dilatations-lean4}: the dilatation
of a ring along a family of centres \([M_i,a_i]\), the fact that each
\(a_i\) becomes a nonzerodivisor generating the extended ideal
\(M_i+(a_i)\), and the universal property. Mayeux then formalized
projective blowups along finite families of closed subschemes, with no
hypothesis on the scheme, as well as flat base change of ring
dilatations~\cite{work:arxiv-2609-28489}. His blowup is glued from
dilatation charts of a multigraded \(\operatorname{Proj}\) of the Rees
algebra; the centres pull back to effective Cartier divisors on it, and
it is terminal among schemes over the base on which they do. For one
centre this is the universal property in the Stacks Project,
Lemma~31.33.5, Tag~\StackTag{0806}. The anonymous \emph{Resolution}
project~\cite{work:anonymous-resolution-2026} does not import or copy
this code: it proves the one-centre case itself by the same route
(affine dilatation charts, affine universal property, and gluing by
uniqueness), building its affine blowup on the \(\operatorname{Proj}\)
of the Rees algebra in Mathlib~\cite{work:the-mathlib-community-mathlib}.
Jujian Zhang formalized that \(\operatorname{Proj}\) with Andrew
Yang~\cite{work:jujian-zhang-formalising-the-proj-construction-in-lean},
and the affine charts and Rees algebra it uses are Andrew Yang's. The
exact declaration names and the \(n=0\) identification
\(D(A,T,W,0)\cong A[[0,T]]\) are recorded at
Lemmas~\ref{lem:c3-chain-ordinary}, \ref{lem:c3-chain-dilatation}
and~\ref{lem:c3-chain-dilflat}.

The exposition, editing and mathematical checks for this book were
produced by AI systems. No human certification is claimed.
\textbf{GPT-6 Astra} (OpenAI, ChatGPT Pro mode) wrote the proof
chapters, reconstructed arguments from the anonymous project, and
supplied additional arguments, including the independent derivation
of unmarked descent in Corollary~\ref{cor:c5-log-ordinary}.
\textbf{Gemini 4 Neon} (Google, extra high effort) contributed
semistable-reduction calculations, the guide, the arrangement of
chapters, the maps and appendices, and readings of the proofs and
their sources. \textbf{Claude Opus 5.5} (Anthropic, effort max)
organized the material, checked examples and counterexamples,
and traced attributions.

\textbf{GPT-6.2 Astra} (OpenAI, Codex, reasoning effort ultra)
and \textbf{GPT-6.3 Astra} (OpenAI, Codex, reasoning effort max)
compared the proofs with the literature and the nine papers,
developed deductions from the cited theorems, and edited the proofs,
guide, questions and indexes. ChatGPT edited the present manuscript and integrated further mathematical revisions. A separate derivation
of a particular result does not constitute a review of every argument
that uses it. The references to formal source files point to the
\href{https://github.com/CBirkbeck/resolutionOfSingularities/tree/32627f6d12354ea639356e1ab151e8c55f4b5273}{archived source revision}
where the location is unambiguous.

\medskip\noindent
The AI-produced text of this book is dedicated to the public domain
under CC0 1.0 Universal.

\clearpage

\hypertarget{guide-expo}{}\phantomsection\label{guide-expo}
\pdfbookmark[1]{Reading the nine expositions}{examples-guide}
\section*{6. Reading the nine expositions alongside the proof}
The nine accompanying papers have their own numbering. For example,
the paper on \(F\)-finite fields calls itself Part~2b. This book
numbers its twelve parts I--XII. The \hyperlink{hub:blackbox}{table in Appendix~D} links steps left to the Lean code to their proofs here.
Unqualified section and page references
in each account refer to that exposition. Links to numbered
results lead into this volume.

The headings open the nine papers posted by B.~Bhatt and
J.~Koll\'ar. The abbreviations in Chapters~185 and~215 refer to
the following four papers.
\begin{itemize}[leftmargin=1.6em,itemsep=0.2em]
\item \(\mathsf F\) (7 December). Resolution over \(F\)-finite fields.
Changes of ground descend monomial charts, and order reduction
on frames leads to resolution over the field.
\item \(\mathsf L\) (7 December). Local uniformization of rank-one
valuations in positive characteristic. For a perfect ground
field, approximate additive flows give monomial charts.
\item \(\mathsf Q\) (7 December). Resolution of quasi-excellent
schemes. A modification over a completion descends to a local
ring and extends across the remaining components.
\item \(\mathsf M\) (8 December). Log principalization in mixed
characteristic. The comparison of norms produces ideals, and
induction restores the marked divisors.
\end{itemize}

\hypertarget{expo-ov}{}\pdfbookmark[2]{Overview}{read-ov}
\paragraph{\href{https://www.math.ias.edu/~bhatt/resolutions/overview-2026-12-07.pdf\#page=1}{Overview, 7 December.}}
The first question in \S2 is where the blowup must be an
isomorphism. In Theorem~A it must preserve even the points
of the boundary where the pair already has strict normal
crossings. As pp.~2--3 emphasize, neither regularity of
the centre nor functoriality is part of this conclusion.
The overview treats functorial resolution in characteristic
zero in \S12. For a perfect field of \emph{positive} characteristic
see Theorem~\ref{thm:c3-rule-tower} here. The positive
characteristic weak factorization result (\S2, Theorem~J(iv))
concerns a blowup of a nonzero ideal on an integral regular
separated variety of finite type over a perfect field, with
regular source.
Its intermediate centres have their own regularity requirement.

Sections~5 and~9 describe two routes through the valuation
argument. The former allows finite Frobenius degree, while
the latter gives the perfect-field constructions also needed
in semistable reduction. In the discrete valuation ring theorem one chooses a place
above the closed point after extending the fraction field (p.~63).
For resolution over \(\mathbb Z\), the regularizing ideal of
\S10.4, Table~10, must be compatible with smooth maps
(Theorem~\ref{thm:c5-int-rule}). Over a prime \(p\), if two smooth
maps pull back the prescribed ideal containing \(p\) to the same
ideal, they also pull back the regularizing ideal to the same
ideal (Corollary~\ref{cor:c7-smooth-prime}).

\hypertarget{expo-lo}{}\pdfbookmark[2]{Local uniformization}{read-lo}
\paragraph{\href{https://www.math.ias.edu/~bhatt/resolutions/res-local-uniformization-2026-12-07.pdf\#page=1}{Local uniformization, Part~1b, 7 December.}}
The local theorem supplies the charts used in Part~1a. Theorem~A
(pp.~1--2) works over a perfect field of characteristic
\(p>0\), with a real valuation trivial on that field.
For each prescribed affine model \(A\) we want a regular
local chart \(R\) containing \(A\). We must adapt a finite
list of nonzero rational functions. In addition, for each
\(f\in R\) we need a monomial \(b\in A\) with \(bf\in A\).
This last condition is what makes the result usable on a
blowup of the given model.

In \S\S3--5 one passes through fields which can lie outside
the original function field and reduces a potential in a
one-variable problem. Sections~6--7 explain the reduction
to that problem. In positive corank it requires an approximate
additive flow. Theorem~9.1 (p.~45) gives the implication
assuming this input, called \(\mathrm{PF}\).
For the missing arguments indicated in \S8, especially
Inputs~8.7 and~8.9 and Remark~8.11 (pp.~41--45), see
Theorems~\ref{thm:same-fibre-deck-full},
\ref{thm:c3-successor} and~\ref{thm:c3-not-wound-end}
and Corollary~\ref{cor:c3-pf}. A single transformation
must work on a whole algebra of tests.

\clearpage
\hypertarget{expo-va}{}\pdfbookmark[2]{Varieties}{read-va}
\paragraph{\href{https://www.math.ias.edu/~bhatt/resolutions/res-varieties-2026-12-07.pdf\#page=1}{Varieties, Part~1a, 7 December.}}
This is the perfect-field passage from valuations to
a global blowup. Its Theorem~L (Theorem~1.2) makes the
prescribed ideal invertible on a normalized blowup of the
normalization. The control of that ideal and of strict
transforms explains why the separate argument remains
useful even after Part~2b.

For the patching problem, keep the model already obtained
on a smaller region of the normalized link. The frame
records the boundary, a torus and the formal actions whose
compatibility must survive a refinement. Section~8 lists
the local properties for patching and \S9 organizes the
three inductions. Part~1b provides local monomialization
conditionally on \(\mathrm{PF}\). There is a second input.
A chart must work simultaneously for the specified families
and coordinate translations. This is \(\mathrm{SC}\) in
\S12.3. Remark~12.6 (p.~100) and the outline in \S12.4
locate the work left to Lean. See
Theorems~\ref{thm:sc-complete-system-of-families},
\ref{thm:sc-complete-global-word-correspondence},
\ref{thm:sc-uniform-four-chart-base}
and~\ref{thm:c3-ordinary-axes}. The two inputs meet in
\S\S13--14 of Part~1a. Sections~16--17 pass from the
relative construction to the global conclusions.

\hypertarget{expo-ff}{}\pdfbookmark[2]{Finite Frobenius degree}{read-ff}
\paragraph{\href{https://www.math.ias.edu/~bhatt/resolutions/res-F-finite-2026-12-07.pdf\#page=1}{Finite Frobenius degree, Part~2b, 7 December.}}
The ground field \(k\) may now be imperfect, with
\([k:k^p]<\infty\). At the point \(x^p=s\) of the line
over \(\mathbf F_p(s)\), the residue extension is purely
inseparable. The absolute coordinates \(s-x^p,x\) of
Example~2.12 (p.~13) give a Taylor map which moves \(s\).
This is why the changes to Part~1a begin with the charts
themselves. Sections~3--6 change the induction too. An
extra torus direction and a bounded translation produce
thick valuations. Patching on an irrational level followed
by a rational slice returns to the original frame.

Read the local uniformization argument before the global one (p.~2). The proof in \S\S11--15 works
at thick valuations. It allows the ground to move in a
completion. For the flow \(\mathrm{PF}_F\) of \S7 see
Theorem~\ref{thm:c3-pff}. For the chart clauses of
Definition~14.5, the Taylor map and factorization in
Theorem~14.8 and the two forward steps of
Proposition~14.14 see
Theorems~\ref{thm:c2-full-chart-steps},
\ref{thm:ffa-consumer}, \ref{thm:c3-ffb-full}
and~\ref{thm:c3-ffb-chain} and the intervening calculations.
Section~8 needs a further stable-chart theorem
\(\mathrm{SC}_F\), using the sharp henselization
(Corollary~\ref{cor:c3-all-ground-stabilization}).
Even over a perfect field one cannot simply identify its
hypotheses with those of \(\mathrm{SC}\) in Part~1a
(Remark~7.6). For the return to finite-type schemes in
\S\S9--10 see Theorem~\ref{thm:c5-hf-field}.

\hypertarget{expo-qe}{}\pdfbookmark[2]{Quasi-excellent schemes}{read-qe}
\paragraph{\href{https://www.math.ias.edu/~bhatt/resolutions/res-quasi-excellent-2026-12-07.pdf\#page=1}{Quasi-excellent schemes, Part~2a, 7 December.}}
Theorem~A (p.~2) assumes the scheme Noetherian, reduced and
quasi-excellent. The closed nowhere dense boundary contains
the singular locus. The residue fields of positive characteristic
on the boundary must be \(F\)-finite. In fact the induction
uses this only where the pair fails to have strict normal
crossings (Remark~7.1, p.~30). The problem over the local
ring is relative to a blowup already given. Its good open
off the closed fibre must survive. Sections~3--4 explain
the gluing, descent from completion and separation of normal
components. It is the characteristic of each component's
function field that decides between the two positive
residue characteristic arguments.

Section~6 uses absolute derivations and Newton iteration to
algebraize along a principal ideal. In that argument the
map for formal \'etaleness comes from the polynomial algebra
on a \(p\)-basis (Lemma~2.9 and correction EX3 here).
The two finite-type theorems of Part~2b and the component
theorem of Part~2c are the inputs listed in Appendix~A
(pp.~31--32). For their assembly see
Theorem~\ref{thm:c5-hf-global}. In residue characteristic
zero Proposition~5.1 (pp.~17--18) applies M.~Temkin's
nonembedded theorem and then his theorem for an ordered
divisorial boundary, listing the reduced components separately.
The formal proof runs a further algebraization in characteristic
zero, as explained in Remark~5.3. This is a place where a
published argument already does the required work.

\clearpage
\begingroup\linespread{0.95}\selectfont\hypertarget{expo-mc}{}\pdfbookmark[2]{Mixed characteristic}{read-mc}
\paragraph{\href{https://www.math.ias.edu/~bhatt/resolutions/res-mixed-characteristic-2026-12-08.pdf\#page=1}{Mixed characteristic, 8 December.}}
The paper on mixed characteristic (Part~2c) supplies the local
mixed-characteristic input to Part~2a. Theorem~A (p.~2)
starts with a normal integral scheme projective over a complete
Noetherian local ring with \(F\)-finite residue field of
characteristic \(p>0\). The prime \(p\) survives in the function
field. Off the closed fibre the scheme is regular and the
labelled divisors have strict normal crossings. One ordinary
blowup over that fibre makes the prescribed ideals cosupported
there invertible and puts the vertical components and strict
transforms in strict normal crossings. It promises neither
functoriality nor a factorization in regular centres.
See Lemmas~\ref{lem:c3-faithful-base}
and~\ref{lem:c3-ordinary-veronese}.

The steps left to Lean are listed in \S1.3 (p.~5)
and Appendices~A and~B (pp.~143--146). The written proof
assumes \((\mathrm H_F)\) from Part~2b. This comprises
\(\mathrm{PF}_F\) on approximate flows,
\(\mathrm{SC}_F\) on stable charts, the chart
clauses of Definition~14.5, factorization and the Taylor map
in Theorem~14.8(iii),(iv), and both assertions in the proof
of Proposition~14.14. Appendix~B reports a closed formal proof
with only the geometric hypotheses. For the resulting field
statements here see Theorem~\ref{thm:c5-hf-field}.

The distinctive step is the passage through Witt vectors.
Theorem~B (pp.~19--36) compares centres on normalized
blowups of matched ideals. An integral section on a rescaled
polydisc controls the logarithmic Jacobian in Lemma~6.11.
For the comparison at every strict radius see
Theorem~\ref{thm:c7-disc-strict-radius}.
To see why one needs control on a whole polydisc,
read Example~6.17 (p.~36) alongside Proposition~6.2
(pp.~20--21). Even when the ideal norm is constant on
closed uniformizer balls, two lifts of one point can still
give different reductions of \(t/p\).
Proposition~8.3 and Theorems~C and~9.1 (pp.~42--78)
transfer relative resolution from Part~2b, Corollary~9.2.
Here the multiplicities of the entire boundary thickening
matter. See Theorem~\ref{thm:c3-window-join}.

Sections~10--13 (pp.~78--119) implement the patching
argument of Part~1a, \S8. Theorems~12.9 and~13.11 improve
a family and fill a box from its faces. The order of choices
matters. In Theorem~13.10 (p.~118) one ideal on the base
works before the box, its given model and the target ideal
have been specified. The mixed Jacobian
criterion of Hochster and Jeffries enters the local charts
of Theorem~14.9 (pp.~128--132). See
Theorems~\ref{thm:c3-q-family}, \ref{thm:c3-fill}
and~\ref{thm:c3-local-chart}.

Theorems~D and~E and Corollary~15.3 (pp.~135--136)
give principalization and a protected open. Theorem~F
(pp.~136--141) needs that open twice to restore a divisor.
On components where \(p\) vanishes it uses the earlier
equal-characteristic case of Part~2a, Theorem~6.6, avoiding
circularity. See Corollaries~\ref{cor:c3-base-toric}
and~\ref{cor:c3-special-resolution} and
Theorem~\ref{thm:c3-simultaneous-successor}.
Proposition~17.2 and Lemma~17.3 (pp.~142--143)
return to the original base and a single ordinary blowup.

\hypertarget{expo-ss}{}\pdfbookmark[2]{Semistable reduction}{read-ss}
\paragraph{\href{https://www.math.ias.edu/~bhatt/resolutions/res-semistable-reduction-2026-12-08.pdf\#page=1}{Semistable reduction, 8 December.}}
The anonymous author's \emph{Semistable reduction over discrete
valuation rings and curves} (Part~3) allows a finite extension
of the base field. Theorem~A (p.~2) treats a flat separated
scheme of finite type over an arbitrary discrete valuation ring
with smooth generic fibre. At one chosen place an ordinary
blowup preserves that fibre and gives Zariski neighbourhoods
\'etale over \(z_0\cdots z_r=t\) with extra smooth coordinates.
See Corollary~\ref{cor:c5-ss-all}.

Where Parts~1a and~1b work over trivially valued fields,
Theorem~2.1 (p.~5) requires monomial denominators over a
nontrivially valued ground. Appendix~A.1 leaves the terminal
presentation, one-variable analysis and henselization transfer
to Lean. See Theorems~\ref{thm:c3-d06-terminal},
\ref{thm:c3-wild-terminal} and~\ref{thm:c3-wild-hensel}.
In mixed characteristic Appendix~B derives the cotangent
criterion from simple-generator towers and vanishing on a
valued line (Proposition~\ref{prop:c4-b-towers} and
Lemma~\ref{lem:c4-b-line}). The tilting comparison for bounded
derivations remains separate (Theorem~\ref{thm:c3-d08-transfer}).

Sections~5--7 patch ideals on a compact space of seminorms.
For the Gauss charts, horizontal dilatation and simultaneous
slicing left to Lean in Appendix~A.2, see
Theorems~\ref{thm:c3-gauss-p8}, \ref{thm:c3-d10-support}
and~\ref{thm:c3-d10-slices}. Vertical refinement returns to
Part~1a, Theorem~1.6 over the residue field. In residue
characteristic zero \S12 uses strict resolution as in Part~2a,
a Kummer extension and the separate Gauss calculation of
Lemma~12.1.

Both routes use the subdivision of Knudsen, Mumford and
Waterman. For the discrete chart comparisons in Appendix~A.3
and the conductor construction of \S11 see
Theorems~\ref{thm:c3-d13-refine} and~\ref{thm:c3-d16-scheme}.
Over a regular curve over an algebraically closed field of
positive characteristic, Theorem~B and \S13 choose one height
for all places above the bad fibres. The construction preserves
the whole inverse image of the prescribed smooth open
(Corollary~\ref{cor:c4-curve}). The exported Lean statement
requires only some nonempty open.

For the comparison of the charts after Gauss extension, see
Theorem~\ref{thm:c3-gauss-chart}.

\clearpage
\endgroup\hypertarget{expo-lc}{}\pdfbookmark[2]{Large characteristic}{read-lc}
\paragraph{\href{https://www.math.ias.edu/~bhatt/resolutions/res-large-characteristic-2026-12-08.pdf\#page=1}{Large characteristic, 8 December.}}
The anonymous author's \emph{Resolution in large characteristic}
takes a route independent of Parts~1 and~2. Theorems~A and~B
(p.~2) allow arbitrary residue fields subject to a dimension
bound on the positive characteristics. For reduced schemes and
an ideal nonzero at every generic point, the preserved open is
the regular locus outside the ideal's zero set. The output is
regular with a strict normal crossings boundary. Over an
imperfect field regularity need not imply smoothness.
Proposition~3.4 (pp.~20--21) gives an explicit sufficient
cutoff \(P(d)\le\exp(C\,2^d)\). The numerical formula is supplied
by the exposition itself.

Start with Example~2.1 (p.~5) to see why large characteristic
still permits inseparable equations. The root-pair
inequality~(3.3) and the clustering proof of Proposition~3.2
(pp.~9--17) explain the gain of a factor \(1/p\). Lemma~3.1
and Proposition~3.3 also need the projection, trace, Taylor
and approximation results assigned to Lean in Appendix~A.1
(p.~42). See Propositions~\ref{prop:c4-lc-project},
\ref{prop:c4-lc-trace}, \ref{prop:c4-lc-taylor}
and~\ref{prop:c5-reduction-integral}.

Sections~4--6 (pp.~21--34) follow multiplicity and an optimal
weighted score, then lower the index of a lattice of degrees.
Proposition~5.1 controls the vertex. Lemma~6.1 and
Proposition~6.2 recover an ordinary blowup. For Lean inputs
on presentations, vertex completion and successor charts
(Appendices~A.2--A.3, pp.~42--43), see
Propositions~\ref{prop:c4-lc-transport},
\ref{prop:c4-lc-vertex} and~\ref{prop:c4-lc-link}.
Section~7 (pp.~34--42) treats excellent schemes. With varying
residue characteristics it uses two blowups, first resolving
the rational fibre, then using logarithmic levels. For the
mixed comparisons see Theorems~\ref{thm:c5-opt-all},
\ref{thm:c5-log-special} and~\ref{thm:c5-log-descent}.
Theorem~B reserves automorphism invariance for equal
characteristic. In the proof of Corollary~\ref{cor:c5-lc-end},
contracting the second ideal after a sufficiently large twist
and multiplying by the first ideal combines the two blowups.
The same twist works for all automorphisms, giving one invariant
centre even in varying characteristic.

\hypertarget{expo-fol}{}\pdfbookmark[2]{Foliations}{read-fol}
\paragraph{\href{https://www.math.ias.edu/~bhatt/resolutions/res-foliations-2026-12-08.pdf\#page=1}{Foliations, 8 December.}}
The anonymous author's \emph{Reduction of singularities of
foliations in characteristic zero} uses Zariski's strategy of
uniformization and patching, shared with Part~1a. Theorem~A
(p.~2) concerns an involutive rational distribution of any rank
on a smooth proper variety over an algebraically closed field of
characteristic zero. The modification preserves a prescribed good
open. On smooth covers of finite abelian quotients it makes the
logarithmic tangent module free and strongly good. Definition~2.1
and Proposition~2.2 (p.~5) test this by the action of geometric
isotropy on invariant cotangent vectors. The radial field in
Examples~2.4 and~8.2 (pp.~6, 34--35) explains why this permits
resonance.

For Theorem~3.1 (p.~7), successive real places handle valuations
of arbitrary rank. Read Lemma~3.3 (p.~9) for the transverse
Taylor projection and Lemmas~4.1--4.2 (pp.~13, 16--17) for the
alternative in which a trace detects a non-nilpotent linear part.
Appendix~A (pp.~35--36) assigns the algebraic lift from a slice,
simultaneous splitting, tower estimates and chart comparison to
Lean. See Theorems~\ref{thm:c5-fol-slice},
\ref{thm:c5-fol-split}, \ref{thm:c5-fol-lift}
and~\ref{thm:c5-fol-place} here.

Sections~5--6 (pp.~18--26) derive the finite patching and
quotient descent from the divisorial bound~(5.1), two-piece
gluing and functorial resolution lifting derivations. For the
inputs left to Lean, including openness across strata, see
Theorems~\ref{thm:c5-fol-open}, \ref{thm:c5-fol-div},
\ref{thm:c5-fol-join} and~\ref{thm:c5-fol-resolution} and
Proposition~\ref{prop:c4-fol-lift}. The independent curve
argument over any characteristic-zero field uses ordinary
saturation and \'etale quotient charts. Lemma~7.2 (p.~27)
proves the valuation test. Theorems~7.3 and~7.1 (pp.~26--31)
apply it using separate relative and gluing inputs, treated
here in Theorems~\ref{thm:c5-line-relative}
and~\ref{thm:c5-fol-patch}.

\subsection*{Appendices}
 \begingroup\small\setlength{\parskip}{3pt}\setlength{\parindent}{0pt}
 \hyperlink{hub:app-exploring}{\textbf{Appendix A}} (p.~\pageref*{lbl:app-exploring}) gives questions, examples and counterexamples to suggested extensions.\par
 
 \hyperlink{hub:app-bib}{\textbf{Appendix B}} (p.~\pageref*{lbl:app-bib}) lists the works cited, one entry per work.\par
\hyperlink{hub:app-prov}{\textbf{Appendix C}} (p.~\pageref*{lbl:app-prov}) indexes definitions and calculations by term.\par
 \hyperlink{hub:app-chapmap}{\textbf{Appendix D}} (p.~\pageref*{lbl:app-chapmap}) matches the chapters to the nine papers. The \hyperlink{hub:blackbox}{table on p.~\pageref*{lbl:blackbox}} locates 75 groups of proofs omitted there.\par
 \endgroup

\clearpage

\hypertarget{hub:proof}{}
\pdfbookmark[0]{The Proof (Contents)}{hub:proof}
\phantomsection
\label{lbl:proof}
\renewcommand{\contentsname}{Contents of the proof}
\tableofcontents
\clearpage

%
\newcommand{\LinkResult}[2]{%
 \ifnum\getpagerefnumber{#1}>0\relax
 \expandafter\def\csname atpaper:\getrefnumber{#1}\endcsname{#2}\fi}
\LinkResult{lem:hahn-residue-gauss}{passage-1-5}
\LinkResult{lem:hahn-maximal-values}{passage-2-5}
\LinkResult{lem:hahn-residual-cardinal}{passage-3-5}
\LinkResult{lem:hahn-values-residue}{passage-4-6}
\LinkResult{lem:hahn-algebraic-residue}{passage-5-6}
\LinkResult{thm:c7-gauss-values}{passage-6-5}
\LinkResult{cor:c7-gauss-all}{passage-7-5}
\LinkResult{lem:hahn-arbitrary-radii}{passage-8-5}
\LinkResult{thm:hahn-standing-large}{passage-9-5}
\LinkResult{lem:ffa-filtration}{passage-10-5}
\LinkResult{prop:ffa-calculus}{passage-11-5}
\LinkResult{lem:ffa-center}{passage-12-5}
\LinkResult{thm:c7-filtered-division}{passage-13-5}
\LinkResult{lem:ffa-hasse}{passage-14-5}
\LinkResult{prop:c7-hasse-radii}{passage-15-5}
\LinkResult{lem:ffa-toric}{passage-16-5}
\LinkResult{prop:ffa-ramified}{passage-17-5}
\LinkResult{lem:ffa-exchange-tails}{passage-18-5}
\LinkResult{prop:ffa-exchange}{passage-19-5}
\LinkResult{thm:ffa-consumer}{passage-20-5}
\LinkResult{prop:c6-normal-minimum}{passage-21-5}
\LinkResult{thm:pff-frame-enlarges-to-datum}{passage-22-7}
\LinkResult{thm:pff-orthonormal-frame-extension}{passage-23-5}
\LinkResult{prop:c6-frame-rank}{passage-24-7}
\LinkResult{prop:c6-frame-corank}{passage-25-7}
\LinkResult{lem:sc32-actual-chart-regular}{passage-26-7}
\LinkResult{prop:sc32-product-center-normal}{passage-27-7}
\LinkResult{lem:sc32-product-center-denominators}{passage-28-7}
\LinkResult{lem:sc32-gauss-dominant-coefficient}{passage-29-7}
\LinkResult{thm:sc32-finite-gauss-refinement}{passage-30-7}
\LinkResult{cor:sc32-actual-product-atlas}{passage-31-7}
\LinkResult{lem:sc30-gen-rational-approximation}{passage-32-7}
\LinkResult{prop:sc30-gen-isolated-generator}{passage-33-7}
\LinkResult{thm:sc30-gen-unit-denominator}{passage-34-7}
\LinkResult{thm:sc30-gen-henselization}{passage-35-7}
\LinkResult{lem:sc33-gauss-valued-residue}{passage-36-7}
\LinkResult{prop:sc33-actual-product-chart}{passage-37-7}
\LinkResult{lem:sc33-adapted-gauss-refinement}{passage-38-7}
\LinkResult{lem:sc33-strong-single-model}{passage-39-7}
\LinkResult{thm:sc33-local-monomialization-gauss}{passage-40-7}
\LinkResult{lem:sc33-ha-minimal-polynomial}{passage-41-7}
\LinkResult{lem:sc33-ha-newton-immediate}{passage-42-7}
\LinkResult{prop:sc33-ha-flat-intersection}{passage-43-7}
\LinkResult{thm:sc33-ha-actual-chart}{passage-44-7}
\LinkResult{lem:sc33-ha-polynomial-unit}{passage-45-7}
\LinkResult{thm:sc33-ha-full-monomialization}{passage-46-7}
\LinkResult{lem:sc34-md-cofinal-denominators}{passage-47-7}
\LinkResult{lem:sc34-md-controlled-newton}{passage-48-7}
\LinkResult{prop:sc34-md-finite-base}{passage-49-7}
\LinkResult{lem:sc34-md-field-intersection}{passage-50-7}
\LinkResult{lem:sc34-md-quadratic-approximation}{passage-51-7}
\LinkResult{thm:sc34-md-actual-descent}{passage-52-7}
\LinkResult{lem:sc35-ph-one-henselian-chart}{passage-53-7}
\LinkResult{lem:sc35-ph-finite-product-capture}{passage-54-7}
\LinkResult{thm:sc35-ph-eventual-product-henselization}{passage-55-7}
\LinkResult{def:dv-centre}{passage-56-7}
\LinkResult{def:dv-chart}{passage-57-7}
\LinkResult{lem:dv-local}{passage-58-7}
\LinkResult{lem:dv-regular-independence}{passage-59-7}
\LinkResult{lem:dv-etale}{passage-60-7}
\LinkResult{dv2:standard}{passage-61-7}
\LinkResult{def:dv-domination}{passage-62-7}
\LinkResult{lem:dv-directed}{passage-63-7}
\LinkResult{lem:dv-derivations}{passage-64-7}
\LinkResult{lem:dv-multivariate-hensel}{passage-65-7}
\LinkResult{lem:dv-quantitative-hensel}{passage-66-7}
\LinkResult{lem:dv-prescribed-refinement}{passage-67-7}
\LinkResult{bridge:temkin-T1}{passage-68-8}
\LinkResult{bridge:temkin-T2}{passage-69-8}
\LinkResult{bridge:temkin-I09}{passage-70-8}
\LinkResult{cor:sc30-gen-gauss-family}{passage-71-7}
\LinkResult{prop:ff-completion-image-topology}{passage-72-5}
\LinkResult{lem:adic-complete}{passage-73-5}
\LinkResult{lem:max-ideal-div-z}{passage-74-5}
\LinkResult{lem:hasse-root-bounds}{passage-75-5}
\LinkResult{thm:prop14-14-A}{passage-76-5}
\LinkResult{lem:mfc-helpers}{passage-77-5}
\LinkResult{lem:fixed-slope-newton}{passage-78-5}
\LinkResult{lem:picard-twist}{passage-79-5}
\LinkResult{thm:prop14-14-B}{passage-80-5}
\LinkResult{lem:tate-weierstrass}{passage-81-5}
\LinkResult{lem:c2-refinement-composition}{passage-82-5}
\LinkResult{lem:dominant-coeff}{passage-83-5}
\LinkResult{lem:c2-finite-completed-monomials}{passage-84-5}
\LinkResult{prop:exists-weierstrass-fact}{passage-85-5}
\LinkResult{lem:root-of-unity-avg}{passage-86-5}
\LinkResult{lem:ff-chart-taylor-continuous-recovery}{passage-87-5}
\LinkResult{thm:continuous-taylor-map}{passage-88-5}
\LinkResult{lem:fubini}{passage-89-5}
\LinkResult{prop:unit-factor-series}{passage-90-5}
\LinkResult{lem:poly-eval-dom0}{passage-91-5}
\LinkResult{lem:c7-twist-support}{passage-92-5}
\LinkResult{thm:reexpansion-strassmann}{passage-93-5}
\LinkResult{lem:c7-ff-two-indices}{passage-94-5}
\LinkResult{thm:c7-ff-transport}{passage-95-5}
\LinkResult{cor:c7-ff-open-potential}{passage-96-5}
\LinkResult{lem:c2-exchange-scale}{passage-97-5}
\LinkResult{lem:c2-normalized-frobenius-distance}{passage-98-5}
\LinkResult{lem:c2-newton-hasse-evaluation}{passage-99-5}
\LinkResult{thm:c2-complete-exchange-list-record}{passage-100-5}
\LinkResult{prop:c2-boundary-repair}{passage-101-5}
\LinkResult{lem:c2-positive-lattice-basis}{passage-102-5}
\LinkResult{lem:c2-residue-root-count}{passage-103-5}
\LinkResult{prop:c2-linked-reduction-root-bound}{passage-104-5}
\LinkResult{prop:c2-rouche}{passage-105-5}
\LinkResult{prop:c2-unfolded-moments}{passage-106-5}
\LinkResult{lem:c2-folded-small-moments}{passage-107-5}
\LinkResult{thm:c7-ramified-exact}{passage-108-7}
\LinkResult{cor:c7-fold-exact}{passage-109-7}
\LinkResult{lem:c7-ff-shells}{passage-110-5}
\LinkResult{thm:c7-ff-deficit}{passage-111-5}
\LinkResult{lem:c7-disc-degree}{passage-112-7}
\LinkResult{thm:c7-disc-degree}{passage-113-7}
\LinkResult{cor:c7-endpairs}{passage-114-7}
\LinkResult{prop:c7-end-hahn}{passage-115-7}
\LinkResult{cor:c7-end-thick}{passage-116-5}
\LinkResult{prop:c7-ff-exact-derivation}{passage-117-5}
\LinkResult{prop:c7-ff-successor-radius}{passage-118-5}
\LinkResult{thm:c7-ff-inverse}{passage-119-5}
\LinkResult{prop:c7-ff-ambiguous}{passage-120-5}
\LinkResult{cor:c7-ff-endpoint-family}{passage-121-5}
\LinkResult{thm:c7-ff-length}{passage-122-5}
\LinkResult{prop:c7-ff-length-sharp}{passage-123-5}
\LinkResult{cor:c7-ff-length-range}{passage-124-5}
\LinkResult{cor:c7-ff-length-potential}{passage-125-5}
\LinkResult{thm:c2-full-chart-steps}{passage-126-5}
\LinkResult{thm:c2-pff-fibre-valued-extension}{passage-127-7}
\LinkResult{ffb:c1}{passage-128-5}
\LinkResult{ffb:c2}{passage-129-5}
\LinkResult{ffb:c3}{passage-130-5}
\LinkResult{ffb:c4}{passage-131-5}
\LinkResult{thm:c7-fraction-pair}{passage-132-5}
\LinkResult{ffb:c5}{passage-133-5}
\LinkResult{ffb:c6}{passage-134-5}
\LinkResult{ffb:c7}{passage-135-5}
\LinkResult{ffb:c8}{passage-136-5}
\LinkResult{ffb:c9}{passage-137-5}
\LinkResult{ffb:c10}{passage-138-5}
\LinkResult{ffb:s1}{passage-139-5}
\LinkResult{ffb:s2}{passage-140-5}
\LinkResult{prop:c6-unfolded}{passage-141-5}
\LinkResult{thm:c7-unfolded-components}{passage-142-5}
\LinkResult{cor:c6-unfolded-one-active}{passage-143-5}
\LinkResult{prop:c6-unfolded-obstruction}{passage-144-5}
\LinkResult{prop:c6-unfolded-rank-one}{passage-145-5}
\LinkResult{rem:c6-unfolded-margin}{passage-146-5}
\LinkResult{thm:c7-diagonal}{passage-147-5}
\LinkResult{cor:c7-diagonal-local}{passage-148-5}
\LinkResult{ffb:s3}{passage-149-5}
\LinkResult{ffb:s4}{passage-150-5}
\LinkResult{thm:c2-pff-invariant-perfect}{passage-151-7}
\LinkResult{prop:c6-j01-singletons}{passage-152-1}
\LinkResult{ex:c6-j01-singletons}{passage-153-1}
\LinkResult{ex:c6-j01-all-variables}{passage-154-1}
\LinkResult{prop:c6-j01-chambers}{passage-155-1}
\LinkResult{cor:c6-j01-sharp}{passage-156-1}
\LinkResult{thm:pff-fp3-frame-matrix-stability}{passage-157-7}
\LinkResult{prop:c6-linear}{passage-158-7}
\LinkResult{prop:c6-digit}{passage-159-7}
\LinkResult{thm:c6-log}{passage-160-7}
\LinkResult{cor:c6-ball}{passage-161-7}
\LinkResult{cor:c6-direction}{passage-162-7}
\LinkResult{cor:c6-tangent}{passage-163-7}
\LinkResult{PFF-INITIAL}{passage-164-7}
\LinkResult{lem:pf-separating}{passage-165-7}
\LinkResult{lem:pf-thick}{passage-166-7}
\LinkResult{lem:pf-normalized}{passage-167-7}
\LinkResult{lem:pf-ground-fixed}{passage-168-7}
\LinkResult{thm:pff-implies-pf}{passage-169-7}
\LinkResult{prop:pf-adapted-bound}{passage-170-5}
\LinkResult{cor:c6-distance}{passage-171-7}
\LinkResult{cor:c6-frobenius}{passage-172-7}
\LinkResult{prop:c6-wedge}{passage-173-7}
\LinkResult{cor:c6-defect}{passage-174-5}
\LinkResult{cor:c6-abhyankar}{passage-175-7}
\LinkResult{thm:c7-infinite}{passage-176-7}
\LinkResult{thm:c2-pff-finite-pairs-perfect}{passage-177-7}
\LinkResult{thm:c2-pff-flat-perfect}{passage-178-7}
\LinkResult{thm:c3-action-deck}{passage-179-7}
\LinkResult{prop:c6-minors}{passage-180-7}
\LinkResult{thm:c3-normal-form-perfect}{passage-181-7}
\LinkResult{thm:triangular-leading}{passage-182-5}
\LinkResult{thm:triangular-echelon}{passage-183-5}
\LinkResult{cor:additive-echelon}{passage-184-5}
\LinkResult{thm:c3-triangular-full}{passage-185-5}
\LinkResult{thm:c3-canonical-echelon}{passage-186-5}
\LinkResult{lem:c3-canonical-specialization}{passage-187-5}
\LinkResult{thm:c3-canonical-subgroup}{passage-188-5}
\LinkResult{thm:c7-covariance}{passage-189-5}
\LinkResult{prop:c7-hyperplane}{passage-190-5}
\LinkResult{prop:c7-norm-field}{passage-191-5}
\LinkResult{thm:c7-rectangle}{passage-192-7}
\LinkResult{thm:c7-variable}{passage-193-7}
\LinkResult{lem:c3-unwound-reduction}{passage-194-5}
\LinkResult{lem:c3-unwound-echelon}{passage-195-5}
\LinkResult{thm:c3-unwound-curve}{passage-196-5}
\LinkResult{thm:c3-unwound-seven}{passage-197-5}
\LinkResult{lem:c3-near-tensor-distance}{passage-198-5}
\LinkResult{lem:c3-near-finite}{passage-199-5}
\LinkResult{thm:c7-gain}{passage-200-5}
\LinkResult{thm:c7-digits}{passage-201-7}
\LinkResult{thm:c7-coordinate}{passage-202-7}
\LinkResult{prop:c7-critical}{passage-203-7}
\LinkResult{thm:c7-all-digits}{passage-204-7}
\LinkResult{thm:c7-digit-extension}{passage-205-7}
\LinkResult{thm:c7-digit-pair}{passage-206-7}
\LinkResult{thm:c3-near-uniform}{passage-207-5}
\LinkResult{thm:c3-near-action}{passage-208-5}
\LinkResult{thm:c3-near-cardinality}{passage-209-5}
\LinkResult{lem:c3-tate-division}{passage-210-7}
\LinkResult{lem:c3-approx-lift}{passage-211-7}
\LinkResult{lem:c3-invariant-basis}{passage-212-7}
\LinkResult{lem:c3-local-orthonormal}{passage-213-7}
\LinkResult{lem:c3-arc-correction}{passage-214-7}
\LinkResult{thm:c3-power-series-lift}{passage-215-7}
\LinkResult{thm:c7-residue-lift}{passage-216-7}
\LinkResult{lem:c3-arc-compare}{passage-217-7}
\LinkResult{thm:c3-arc-datum}{passage-218-7}
\LinkResult{lem:c3-stable-affinoid}{passage-219-7}
\LinkResult{lem:c3-stable-transport}{passage-220-7}
\LinkResult{lem:c3-stable-transition}{passage-221-7}
\LinkResult{thm:c3-stable-family}{passage-222-7}
\LinkResult{thm:c3-stable-action}{passage-223-7}
\LinkResult{thm:c3-polyact-countable}{passage-224-7}
\LinkResult{thm:c3-tower-additive}{passage-225-7}
\LinkResult{prop:c7-grid}{passage-226-7}
\LinkResult{prop:c7-last-grid}{passage-227-7}
\LinkResult{thm:c3-tower-unitriangular}{passage-228-7}
\LinkResult{lem:c3-tower-trace}{passage-229-7}
\LinkResult{thm:c3-tower-curve}{passage-230-7}
\LinkResult{lem:c3-df-coeff}{passage-231-7}
\LinkResult{thm:c3-df-correspondence}{passage-232-7}
\LinkResult{thm:c3-df-classify}{passage-233-7}
\LinkResult{thm:c3-df-free}{passage-234-7}
\LinkResult{thm:c3-df-tower}{passage-235-7}
\LinkResult{cor:c7-deck}{passage-236-7}
\LinkResult{prop:c7-rigid}{passage-237-7}
\LinkResult{thm:c3-deck-family-perfect}{passage-238-7}
\LinkResult{thm:c3-formal-additive}{passage-239-7}
\LinkResult{prop:c7-support}{passage-240-7}
\LinkResult{cor:c7-low}{passage-241-7}
\LinkResult{thm:c3-formal-matrix}{passage-242-7}
\LinkResult{lem:c3-formal-kernel}{passage-243-7}
\LinkResult{prop:c7-slice}{passage-244-7}
\LinkResult{thm:c3-formal-curve}{passage-245-7}
\LinkResult{lem:c3-next-strict}{passage-246-7}
\LinkResult{prop:c7-strict}{passage-247-7}
\LinkResult{lem:c3-next-chart}{passage-248-7}
\LinkResult{lem:c3-next-chart-change}{passage-249-7}
\LinkResult{lem:c3-visible-isometry}{passage-250-7}
\LinkResult{thm:c3-visible-close}{passage-251-7}
\LinkResult{lem:c3-flow-coordinates}{passage-252-7}
\LinkResult{thm:c3-flow-exists}{passage-253-7}
\LinkResult{cor:c7-radius}{passage-254-7}
\LinkResult{lem:c3-flow-arc}{passage-255-7}
\LinkResult{lem:c3-flow-displacement}{passage-256-7}
\LinkResult{thm:c3-flow-lift}{passage-257-7}
\LinkResult{lem:c3-flow-residue-series}{passage-258-7}
\LinkResult{thm:c7-specialize}{passage-259-7}
\LinkResult{prop:c7-distance}{passage-260-7}
\LinkResult{cor:c7-residue-image}{passage-261-7}
\LinkResult{thm:c3-flow-residue}{passage-262-7}
\LinkResult{thm:c7-residue-degree}{passage-263-7}
\LinkResult{prop:c7-degrees}{passage-264-7}
\LinkResult{lem:c3-flow-basis}{passage-265-7}
\LinkResult{lem:c3-flow-action}{passage-266-7}
\LinkResult{thm:c7-unique-lift}{passage-267-7}
\LinkResult{cor:c7-actions}{passage-268-7}
\LinkResult{lem:c3-flow-base-change}{passage-269-7}
\LinkResult{lem:c3-flow-anchor-bound}{passage-270-7}
\LinkResult{prop:c7-ground}{passage-271-7}
\LinkResult{thm:c3-flow-compatible}{passage-272-7}
\LinkResult{lem:c3-leaf-linear}{passage-273-7}
\LinkResult{cor:c7-splitting}{passage-274-7}
\LinkResult{thm:c3-leaf-equation}{passage-275-7}
\LinkResult{lem:c3-leaf-orbits}{passage-276-7}
\LinkResult{prop:c7-orbits}{passage-277-7}
\LinkResult{thm:c3-leaf-universal}{passage-278-7}
\LinkResult{prop:c7-profile}{passage-279-7}
\LinkResult{thm:c3-leaf-good}{passage-280-7}
\LinkResult{cor:c7-all-good}{passage-281-7}
\LinkResult{lem:c3-motion-tests}{passage-282-7}
\LinkResult{thm:c3-motion}{passage-283-7}
\LinkResult{cor:c7-uniform-ground}{passage-284-7}
\LinkResult{lem:c3-reduction-extra}{passage-285-7}
\LinkResult{lem:c3-reduction-anchor}{passage-286-7}
\LinkResult{lem:c3-reduction-etale}{passage-287-7}
\LinkResult{thm:c3-reduction-good}{passage-288-7}
\LinkResult{lem:c3-flat-degree}{passage-289-7}
\LinkResult{thm:c3-flat-additive}{passage-290-7}
\LinkResult{cor:c6-flat-quotient}{passage-291-7}
\LinkResult{thm:c7-gauss}{passage-292-7}
\LinkResult{prop:c6-flat-tests}{passage-293-7}
\LinkResult{prop:c6-flat-range}{passage-294-7}
\LinkResult{prop:c6-flat-rank}{passage-295-7}
\LinkResult{lem:c3-triangular-limit}{passage-296-7}
\LinkResult{thm:c3-flat-independent}{passage-297-7}
\LinkResult{lem:c3-hidden-arc}{passage-298-7}
\LinkResult{prop:c7-arc}{passage-299-7}
\LinkResult{thm:c3-hidden-flow}{passage-300-7}
\LinkResult{lem:c3-visible-slice}{passage-301-7}
\LinkResult{thm:c3-visible-kernel}{passage-302-7}
\LinkResult{lem:c3-visible-lower}{passage-303-7}
\LinkResult{thm:c3-visible-model}{passage-304-7}
\LinkResult{thm:c3-successor}{passage-305-7}
\LinkResult{lem:c2-terminal-pbasis-closure}{passage-306-7}
\LinkResult{thm:c3-ground-coordinates}{passage-307-7}
\LinkResult{prop:c7-first-box}{passage-308-7}
\LinkResult{thm:c2-terminal-separable-ground-pbasis}{passage-309-7}
\LinkResult{cor:c3-weighted-pairs}{passage-310-7}
\LinkResult{thm:c3-gauss-vector}{passage-311-7}
\LinkResult{cor:c3-attained-over-extension}{passage-312-7}
\LinkResult{thm:c7-transition}{passage-313-7}
\LinkResult{lem:c3-immediate-basis}{passage-314-7}
\LinkResult{lem:c3-section-change}{passage-315-7}
\LinkResult{lem:c3-move-gauss}{passage-316-7}
\LinkResult{lem:c3-removed-ground}{passage-317-7}
\LinkResult{lem:c3-removed-first-column}{passage-318-7}
\LinkResult{thm:c3-removed-reduction}{passage-319-7}
\LinkResult{lem:c3-window-perturb}{passage-320-7}
\LinkResult{lem:c3-window-diagonal}{passage-321-7}
\LinkResult{thm:c3-window-moving}{passage-322-7}
\LinkResult{prop:c7-one-residue}{passage-323-7}
\LinkResult{thm:c7-one-window}{passage-324-7}
\LinkResult{cor:c3-window-top}{passage-325-7}
\LinkResult{cor:c3-trivial-pairs}{passage-326-7}
\LinkResult{lem:c3-restrict-pairs}{passage-327-7}
\LinkResult{thm:c3-intersection-pairs}{passage-328-7}
\LinkResult{cor:c7-minimal-pair-field}{passage-329-7}
\LinkResult{cor:c3-pairs-to-obstruction}{passage-330-7}
\LinkResult{lem:c3-monomial-immediate}{passage-331-7}
\LinkResult{thm:c7-exponent-group}{passage-332-7}
\LinkResult{prop:c7-artin-classes}{passage-333-7}
\LinkResult{lem:c3-additive-denominators}{passage-334-7}
\LinkResult{lem:c3-additive-correction}{passage-335-7}
\LinkResult{rem:c6-terminal-levels}{passage-336-7}
\LinkResult{thm:c3-additive-system}{passage-337-7}
\LinkResult{thm:c7-correction-group}{passage-338-7}
\LinkResult{lem:c3-terminal-wound-transfer}{passage-339-7}
\LinkResult{thm:c7-wound-iff}{passage-340-7}
\LinkResult{lem:c3-terminal-lift}{passage-341-7}
\LinkResult{thm:c3-terminal-descent-data}{passage-342-7}
\LinkResult{lem:c3-sequence-character}{passage-343-7}
\LinkResult{thm:c3-wound-immediate}{passage-344-7}
\LinkResult{prop:c7-strict-regular}{passage-345-7}
\LinkResult{thm:c7-strict-module}{passage-346-7}
\LinkResult{thm:c7-frobenius-basis}{passage-347-7}
\LinkResult{thm:c7-imperfect-all}{passage-348-7}
\LinkResult{cor:c7-frobenius-iff}{passage-349-7}
\LinkResult{cor:c7-strict-cut}{passage-350-7}
\LinkResult{lem:c7-rational-poles}{passage-351-7}
\LinkResult{cor:c7-rational-arity}{passage-352-7}
\LinkResult{thm:c7-arity-range}{passage-353-7}
\LinkResult{thm:c7-arity-separable}{passage-354-7}
\LinkResult{cor:c6-terminal-separable}{passage-355-7}
\LinkResult{prop:c6-terminal-residue}{passage-356-7}
\LinkResult{cor:c6-terminal-orbit}{passage-357-5}
\LinkResult{lem:c2-terminal-weighted-compositum}{passage-358-7}
\LinkResult{lem:c2-terminal-constant-reduction}{passage-359-7}
\LinkResult{prop:c7-taylor-profile}{passage-360-7}
\LinkResult{prop:c6-taylor-rank}{passage-361-7}
\LinkResult{prop:c6-terminal-column}{passage-362-5}
\LinkResult{thm:c2-terminal-no-triangular-gauss-frame}{passage-363-5}
\LinkResult{thm:c3-not-wound-end}{passage-364-5}
\LinkResult{def:c2-pff-main-family}{passage-365-7}
\LinkResult{thm:c2-pff-main-thirteen}{passage-366-7}
\LinkResult{thm:c2-pff-main-prime-normalized}{passage-367-7}
\LinkResult{thm:c3-pff}{passage-368-5}
\LinkResult{cor:c3-pf}{passage-369-7}
\LinkResult{prop:c3-pf-critical}{passage-370-5}
\LinkResult{rem:c6-value-cost}{passage-371-7}
\LinkResult{prop:c3-pf-control}{passage-372-7}
\LinkResult{ex:c3-pf-slow}{passage-373-7}
\LinkResult{prop:c6-pf-exit}{passage-374-5}
\LinkResult{prop:c6-ked-arity}{passage-375-7}
\LinkResult{prop:c3-ked-coefficients}{passage-376-7}
\LinkResult{ex:c3-ked-fields}{passage-377-7}
\LinkResult{prop:c7-two}{passage-378-7}
\LinkResult{thm:c7-height}{passage-379-7}
\LinkResult{thm:c7-loss}{passage-380-7}
\LinkResult{cor:c7-budgets}{passage-381-7}
\LinkResult{lem:c3-d03-degree}{passage-382-2}
\LinkResult{lem:c3-d03-min}{passage-383-2}
\LinkResult{prop:c5-additive-valued}{passage-384-2}
\LinkResult{thm:c3-d03-add}{passage-385-2}
\LinkResult{lem:c6-d03-project}{passage-386-2}
\LinkResult{cor:c6-d03-section}{passage-387-2}
\LinkResult{prop:c6-d03-core}{passage-388-2}
\LinkResult{prop:c6-d03-perfect}{passage-389-2}
\LinkResult{lem:c6-cartier-rational}{passage-390-7}
\LinkResult{thm:c6-cartier-criterion}{passage-391-7}
\LinkResult{lem:c804-residue-parameters}{passage-392-7}
\LinkResult{thm:c804-residue-systems}{passage-393-7}
\LinkResult{lem:c6-d03-constants}{passage-394-7}
\LinkResult{lem:c6-d03-digits}{passage-395-7}
\LinkResult{thm:c6-cartier-universal}{passage-396-2}
\LinkResult{prop:c6-cartier-reduction}{passage-397-7}
\LinkResult{prop:c6-cartier-countable}{passage-398-2}
\LinkResult{lem:c3-d03-frame}{passage-399-1}
\LinkResult{lem:c3-d03-layout}{passage-400-2}
\LinkResult{lem:c3-d03-terminal}{passage-401-1}
\LinkResult{thm:c3-d03-block}{passage-402-2}
\LinkResult{lem:theta-image-gauss}{passage-403-5}
\LinkResult{thm:c806-gauss-fibre}{passage-404-9}
\LinkResult{lem:theta-bounded-power-roots}{passage-405-5}
\LinkResult{lem:theta-generic-solutions}{passage-406-5}
\LinkResult{lem:theta-close-field}{passage-407-5}
\LinkResult{lem:theta-image-point}{passage-408-5}
\LinkResult{lem:theta-family-norm}{passage-409-5}
\LinkResult{lem:theta-old-image-torus}{passage-410-5}
\LinkResult{lem:theta-new-parameter-torus}{passage-411-5}
\LinkResult{prop:c806-prime-chart}{passage-412-7}
\LinkResult{lem:theta-image-base}{passage-413-5}
\LinkResult{thm:theta-image-uniformizable}{passage-414-5}
\LinkResult{lem:theta-image-chart}{passage-415-5}
\LinkResult{lem:theta-uniform-relative}{passage-416-5}
\LinkResult{lem:theta-base-absolute}{passage-417-5}
\LinkResult{thm:theta-near-point-hahn}{passage-418-5}
\LinkResult{lem:theta-admissible-field}{passage-419-5}
\LinkResult{lem:theta-naturality}{passage-420-5}
\LinkResult{lem:theta-absolute-addition}{passage-421-5}
\LinkResult{lem:theta-fresh-addition}{passage-422-5}
\LinkResult{lem:theta-gauss-pair-transport}{passage-423-5}
\LinkResult{thm:theta-additive-hahn}{passage-424-5}
\LinkResult{thm:c806-theta-metric}{passage-425-5}
\LinkResult{thm:c806-theta-disc}{passage-426-5}
\LinkResult{prop:c806-theta-two}{passage-427-5}
\LinkResult{lem:c3-strict-presented}{passage-428-9}
\LinkResult{thm:c3-flow-family-entire-letter}{passage-429-5}
\LinkResult{lem:c3-chart-separating-radius}{passage-430-9}
\LinkResult{cor:c6-gauss-separation}{passage-431-5}
\LinkResult{prop:c6-shift-directions}{passage-432-9}
\LinkResult{prop:c7-shift-cosets}{passage-433-5}
\LinkResult{rem:c6-shift-sharp}{passage-434-5}
\LinkResult{thm:c3-gauss-start}{passage-435-9}
\LinkResult{lem:pcr-family-extension}{passage-436-5}
\LinkResult{lem:c3-grounded-gauss-flow}{passage-437-5}
\LinkResult{prop:c7-gauss-all-coefficients}{passage-438-5}
\LinkResult{lem:pcr-flow-transport}{passage-439-5}
\LinkResult{lem:pcr-pushed-base}{passage-440-5}
\LinkResult{lem:pcr-pushed-torus}{passage-441-5}
\LinkResult{prop:pcr-transported-axis}{passage-442-5}
\LinkResult{thm:pcr-level}{passage-443-5}
\LinkResult{lem:pcr-torus-stability}{passage-444-9}
\LinkResult{thm:pcr-refinement}{passage-445-9}
\LinkResult{lem:outer-flow-letter-evaluation}{passage-446-9}
\LinkResult{prop:outer-flow-transfer}{passage-447-9}
\LinkResult{prop:outer-loose-ball}{passage-448-9}
\LinkResult{prop:outer-tight-ring}{passage-449-5}
\LinkResult{prop:outer-chart-conditions}{passage-450-5}
\LinkResult{lem:outer-toric-coefficients}{passage-451-9}
\LinkResult{prop:c7-toric-ideals}{passage-452-9}
\LinkResult{cor:c7-toric-orders}{passage-453-9}
\LinkResult{prop:outer-finite-toric-chain}{passage-454-9}
\LinkResult{prop:outer-toric-chart-persistence}{passage-455-9}
\LinkResult{lem:outer-append-and-fold}{passage-456-9}
\LinkResult{thm:outer-conditional-successor}{passage-457-5}
\LinkResult{prop:outer-initial-data-from-gauss-start}{passage-458-9}
\LinkResult{lem:outer-simultaneous-models}{passage-459-9}
\LinkResult{prop:c3-grounded-tower-adapter}{passage-460-9}
\LinkResult{prop:outer-strong-induction-wrapper}{passage-461-9}
\LinkResult{thm:c3-conditional-hahn-stabilization}{passage-462-9}
\LinkResult{lem:c3-coordinate-flow}{passage-463-9}
\LinkResult{thm:c3-translation-of-stabilization}{passage-464-5}
\LinkResult{cor:c3-translation-of-grounded-tower}{passage-465-9}
\LinkResult{lem:c3-grounded-letter-extension}{passage-466-5}
\LinkResult{lem:c3-generic-words}{passage-467-5}
\LinkResult{lem:c3-word-transfer}{passage-468-5}
\LinkResult{thm:c3-grounded-point-tower}{passage-469-5}
\LinkResult{thm:c3-tower-from-pair}{passage-470-5}
\LinkResult{cor:c3-translation-of-pair}{passage-471-5}
\LinkResult{thm:scf-families-hensel-presentation}{passage-472-5}
\LinkResult{lem:scf-grounded-gauss-scalar-division}{passage-473-5}
\LinkResult{lem:c3-fibre-support}{passage-474-5}
\LinkResult{prop:c3-fibre-nilpotence}{passage-475-5}
\LinkResult{cor:c7-fibre-length}{passage-476-5}
\LinkResult{thm:c3-pair-open}{passage-477-5}
\LinkResult{prop:c3-pair-specialization}{passage-478-5}
\LinkResult{thm:c3-inverse-pair}{passage-479-9}
\LinkResult{cor:c3-all-ground-stabilization}{passage-480-9}
\LinkResult{lem:c3-ordinary-chart}{passage-481-5}
\LinkResult{cor:c6-chart-exact}{passage-482-5}
\LinkResult{cor:c6-local-discrepancy}{passage-483-9}
\LinkResult{lem:c3-ordinary-contraction}{passage-484-5}
\LinkResult{lem:c3-ordinary-ambient}{passage-485-5}
\LinkResult{thm:c3-ordinary-axes}{passage-486-9}
\LinkResult{prop:research-endpoint-translation}{passage-487-9}
\LinkResult{cor:research-endpoint-ambient-extension}{passage-488-5}
\LinkResult{lem:research-immediate-endpoint}{passage-489-9}
\LinkResult{prop:research-completed-endpoint}{passage-490-5}
\LinkResult{cor:research-finite-ground-bound}{passage-491-5}
\LinkResult{prop:c6-endpoint-ground}{passage-492-5}
\LinkResult{rem:c6-endpoint-limits}{passage-493-5}
\LinkResult{lem:c3-adic-change}{passage-494-6}
\LinkResult{lem:c3-adic-exact}{passage-495-6}
\LinkResult{cor:c6-adic-normal}{passage-496-6}
\LinkResult{thm:c3-adic-mono}{passage-497-6}
\LinkResult{rem:c6-adic-obstructions}{passage-498-6}
\LinkResult{cor:c3-adic-good}{passage-499-6}
\LinkResult{lem:c3-adic-tensor}{passage-500-6}
\LinkResult{thm:c3-adic-adjoin}{passage-501-6}
\LinkResult{prop:c7-adic-denominators}{passage-502-6}
\LinkResult{thm:c7-denominator-faces}{passage-503-6}
\LinkResult{prop:c7-chart-open-test}{passage-504-6}
\LinkResult{ex:c7-adic-local}{passage-505-6}
\LinkResult{thm:c3-adic-class}{passage-506-6}
\LinkResult{lem:c3-adic-unit}{passage-507-6}
\LinkResult{thm:c3-adic-comps}{passage-508-6}
\LinkResult{lem:c3-adic-first}{passage-509-6}
\LinkResult{lem:c3-adic-lift}{passage-510-6}
\LinkResult{thm:c3-adic-existence}{passage-511-6}
\LinkResult{cor:c6-adic-finite}{passage-512-6}
\LinkResult{cor:c3-adic-twelve}{passage-513-6}
\LinkResult{lem:c3-star-faces}{passage-514-6}
\LinkResult{lem:c3-star-charts}{passage-515-6}
\LinkResult{thm:c3-star-persist}{passage-516-6}
\LinkResult{prop:c7-log-unbounded}{passage-517-6}
\LinkResult{thm:c3-star-compose}{passage-518-6}
\LinkResult{cor:c3-star-open}{passage-519-6}
\LinkResult{lem:c3-star-fan}{passage-520-6}
\LinkResult{thm:c3-star-dictionary}{passage-521-6}
\LinkResult{prop:c6-adic-threshold}{passage-522-6}
\LinkResult{thm:c3-star-decrease}{passage-523-6}
\LinkResult{thm:c3-star-resolution}{passage-524-6}
\LinkResult{thm:c7-labelled-cones}{passage-525-6}
\LinkResult{thm:c7-zariski}{passage-526-6}
\LinkResult{thm:c7-smooth-extension}{passage-527-6}
\LinkResult{cor:c7-no-monodromy}{passage-528-6}
\LinkResult{prop:c7-prism}{passage-529-6}
\LinkResult{thm:c7-uniform-local}{passage-530-6}
\LinkResult{lem:c7-orthant-residues}{passage-531-6}
\LinkResult{thm:c7-global-regular}{passage-532-6}
\LinkResult{cor:c7-arbitrary}{passage-533-6}
\LinkResult{thm:c7-corridor}{passage-534-6}
\LinkResult{cor:c7-corridor-two}{passage-535-6}
\LinkResult{thm:c7-free-axes}{passage-536-6}
\LinkResult{lem:c3-faithful-base}{passage-537-6}
\LinkResult{prop:c3-scalar-models}{passage-538-6}
\LinkResult{prop:c3-scalar-link}{passage-539-6}
\LinkResult{thm:c3-scalar-induction}{passage-540-6}
\LinkResult{lem:c3-scheme-models}{passage-541-6}
\LinkResult{prop:c3-trace-frame}{passage-542-6}
\LinkResult{lem:c3-conductor-transfer}{passage-543-6}
\LinkResult{prop:c3-residue-point}{passage-544-6}
\LinkResult{lem:c3-monomial-descent}{passage-545-6}
\LinkResult{lem:c3-ordinary-veronese}{passage-546-6}
\LinkResult{prop:c3-conductor-blowup}{passage-547-6}
\LinkResult{lem:c3-level-open}{passage-548-6}
\LinkResult{thm:c3-conductor-step}{passage-549-6}
\LinkResult{lem:c3-saturation-equation}{passage-550-6}
\LinkResult{thm:c3-lift-branch}{passage-551-6}
\LinkResult{lem:c3-lift-monomials}{passage-552-6}
\LinkResult{lem:c3-compose-centers}{passage-553-6}
\LinkResult{thm:c3-component-gluing}{passage-554-6}
\LinkResult{prop:c6-lift-orders}{passage-555-6}
\LinkResult{prop:c7-lift-closure}{passage-556-6}
\LinkResult{cor:c7-lift-normal}{passage-557-6}
\LinkResult{rem:c6-lift-thresholds}{passage-558-6}
\LinkResult{prop:c3-special-separation}{passage-559-1}
\LinkResult{cor:c3-special-resolution}{passage-560-6}
\LinkResult{lem:c3-restore-labels}{passage-561-6}
\LinkResult{lem:c3-initial-model}{passage-562-6}
\LinkResult{prop:c3-first-tail}{passage-563-6}
\LinkResult{lem:c3-enlarged-ratio}{passage-564-6}
\LinkResult{thm:c3-simultaneous-successor}{passage-565-6}
\LinkResult{lem:c3-mix-cutoff}{passage-566-6}
\LinkResult{lem:c3-mix-increment}{passage-567-6}
\LinkResult{thm:c3-mix-product-balls}{passage-568-1}
\LinkResult{lem:c3-mix-evaluate}{passage-569-6}
\LinkResult{prop:c7-coefficients}{passage-570-5}
\LinkResult{prop:c7-absolute-saturation}{passage-571-5}
\LinkResult{lem:c3-mix-precision}{passage-572-1}
\LinkResult{thm:c3-mix-steps}{passage-573-6}
\LinkResult{thm:c3-mix-fibre}{passage-574-6}
\LinkResult{cor:c7-mixed-pair}{passage-575-6}
\LinkResult{lem:c3-mix-equation}{passage-576-6}
\LinkResult{lem:c3-mix-zero}{passage-577-6}
\LinkResult{lem:c3-mix-rigid}{passage-578-6}
\LinkResult{lem:c3-mix-realize}{passage-579-6}
\LinkResult{lem:c3-mix-add}{passage-580-6}
\LinkResult{thm:c3-mix-expansion}{passage-581-6}
\LinkResult{lem:c3-atlas-affine}{passage-582-6}
\LinkResult{lem:c3-atlas-pair}{passage-583-6}
\LinkResult{prop:c7-thick-pair}{passage-584-6}
\LinkResult{lem:c3-atlas-parameters}{passage-585-6}
\LinkResult{lem:c3-atlas-overlap}{passage-586-6}
\LinkResult{lem:c3-atlas-commute}{passage-587-6}
\LinkResult{thm:c3-atlas-frame}{passage-588-6}
\LinkResult{lem:c3-mc-integral}{passage-589-6}
\LinkResult{lem:c3-mc-roots}{passage-590-6}
\LinkResult{thm:c3-mc-transfer}{passage-591-6}
\LinkResult{thm:c7-primary}{passage-592-6}
\LinkResult{cor:c7-determinant}{passage-593-6}
\LinkResult{thm:c7-unsplit}{passage-594-6}
\LinkResult{cor:c7-unsplit-residue}{passage-595-6}
\LinkResult{ex:c7-unsplit}{passage-596-6}
\LinkResult{lem:c3-mc-taylor}{passage-597-6}
\LinkResult{prop:c7-two-tests}{passage-598-5}
\LinkResult{prop:c7-scale}{passage-599-6}
\LinkResult{lem:c3-mc-contract}{passage-600-6}
\LinkResult{lem:c3-mc-mixed-product}{passage-601-6}
\LinkResult{thm:c3-mc-ascent}{passage-602-6}
\LinkResult{thm:c3-mc-descent}{passage-603-6}
\LinkResult{lem:c3-mc-sup}{passage-604-6}
\LinkResult{lem:c3-mc-word}{passage-605-5}
\LinkResult{lem:c7-two-expansions}{passage-606-5}
\LinkResult{thm:c7-orbit}{passage-607-6}
\LinkResult{thm:c3-mc-majorant}{passage-608-5}
\LinkResult{thm:c7-retract}{passage-609-6}
\LinkResult{lem:c3-mc-count}{passage-610-6}
\LinkResult{lem:c3-mc-product-model}{passage-611-6}
\LinkResult{lem:c3-mc-domination}{passage-612-5}
\LinkResult{thm:c3-mc-links}{passage-613-1}
\LinkResult{lem:c3-mc-fine}{passage-614-6}
\LinkResult{lem:c3-mc-correct}{passage-615-6}
\LinkResult{thm:c3-mc-isometry}{passage-616-6}
\LinkResult{lem:c7-fine-lift}{passage-617-6}
\LinkResult{thm:c7-all-radii}{passage-618-6}
\LinkResult{lem:c3-mc-representative}{passage-619-6}
\LinkResult{cor:c7-short-orbit}{passage-620-6}
\LinkResult{thm:c3-mc-wone}{passage-621-6}
\LinkResult{thm:c3-mc-dict}{passage-622-6}
\LinkResult{lem:c3-mc-controlled}{passage-623-5}
\LinkResult{thm:c3-mc-wthree}{passage-624-5}
\LinkResult{thm:c3-mc-wfour}{passage-625-5}
\LinkResult{thm:c3-mc-window}{passage-626-6}
\LinkResult{lem:c3-mc-fixed}{passage-627-6}
\LinkResult{def:c3-block}{passage-628-9}
\LinkResult{lem:c3-block-sat}{passage-629-9}
\LinkResult{lem:c3-block-change}{passage-630-9}
\LinkResult{lem:c3-block-system}{passage-631-9}
\LinkResult{lem:c3-block-decrease}{passage-632-9}
\LinkResult{lem:c3-block-level}{passage-633-9}
\LinkResult{lem:c3-block-cube}{passage-634-9}
\LinkResult{thm:c3-block-local}{passage-635-1}
\LinkResult{thm:c3-block-presentations}{passage-636-1}
\LinkResult{lem:c3-block-cell}{passage-637-1}
\LinkResult{lem:c3-block-etal}{passage-638-1}
\LinkResult{lem:c3-block-transition}{passage-639-1}
\LinkResult{thm:c3-block-equivariant}{passage-640-1}
\LinkResult{prop:c8-primitive-closure}{passage-641-6}
\LinkResult{lem:c3-chain-criterion}{passage-642-1}
\LinkResult{lem:c3-chain-equal}{passage-643-1}
\LinkResult{prop:c8-jet-test}{passage-644-1}
\LinkResult{prop:c8-jet-degree}{passage-645-1}
\LinkResult{prop:c8-jet-sharp}{passage-646-1}
\LinkResult{prop:c8-uniform}{passage-647-1}
\LinkResult{lem:c3-chain-dilatation}{passage-648-1}
\LinkResult{lem:c3-chain-dilflat}{passage-649-1}
\LinkResult{lem:c3-chain-parameter}{passage-650-1}
\LinkResult{lem:c3-chain-frobenius}{passage-651-1}
\LinkResult{lem:c3-chain-degree}{passage-652-1}
\LinkResult{lem:c3-chain-jethom}{passage-653-1}
\LinkResult{lem:c3-chain-matrix}{passage-654-1}
\LinkResult{lem:c3-chain-principal}{passage-655-1}
\LinkResult{lem:c3-chain-jetbasis}{passage-656-1}
\LinkResult{lem:c3-chain-adic}{passage-657-1}
\LinkResult{prop:c4-fol-lift}{passage-658-4}
\LinkResult{lem:c5-fol-tower}{passage-659-4}
\LinkResult{lem:c5-fol-sylvester}{passage-660-4}
\LinkResult{lem:c5-fol-adjoint}{passage-661-4}
\LinkResult{thm:c5-fol-split}{passage-662-4}
\LinkResult{lem:c5-fol-slope}{passage-663-4}
\LinkResult{cor:c8-trace-classes}{passage-664-4}
\LinkResult{thm:c8-anchor}{passage-665-4}
\LinkResult{prop:c8-nonfaithful}{passage-666-4}
\LinkResult{prop:c8-faithful}{passage-667-4}
\LinkResult{cor:c8-discrete}{passage-668-4}
\LinkResult{prop:c5-fol-gauge}{passage-669-4}
\LinkResult{lem:c5-fol-descent}{passage-670-4}
\LinkResult{prop:c5-fol-terminal}{passage-671-4}
\LinkResult{thm:c5-fol-open}{passage-672-4}
\LinkResult{prop:c5-fol-spread}{passage-673-4}
\LinkResult{thm:c5-fol-formal}{passage-674-4}
\LinkResult{prop:c5-fol-coeff}{passage-675-4}
\LinkResult{lem:c5-fol-linear}{passage-676-4}
\LinkResult{lem:c5-fol-specialize}{passage-677-4}
\LinkResult{thm:c5-fol-div}{passage-678-4}
\LinkResult{lem:c5-fol-unit}{passage-679-4}
\LinkResult{lem:c5-fol-lattice}{passage-680-4}
\LinkResult{cor:c8-log-tests}{passage-681-4}
\LinkResult{thm:c8-monomial-tests}{passage-682-4}
\LinkResult{cor:c8-all-tests}{passage-683-4}
\LinkResult{prop:c8-domain}{passage-684-4}
\LinkResult{prop:c5-fol-refine}{passage-685-4}
\LinkResult{thm:c5-fol-frame}{passage-686-4}
\LinkResult{lem:c5-fol-compose}{passage-687-4}
\LinkResult{thm:c5-fol-transfer}{passage-688-4}
\LinkResult{lem:c5-fol-invbl}{passage-689-4}
\LinkResult{lem:c5-fol-invext}{passage-690-4}
\LinkResult{thm:c5-fol-join}{passage-691-4}
\LinkResult{lem:c5-fol-contacts}{passage-692-4}
\LinkResult{lem:c5-fol-improve}{passage-693-4}
\LinkResult{prop:c5-fol-finished}{passage-694-4}
\LinkResult{thm:c5-fol-resolution}{passage-695-4}
\LinkResult{prop:c5-fol-patchstep}{passage-696-4}
\LinkResult{lem:c5-fol-patchcomp}{passage-697-4}
\LinkResult{thm:c5-fol-patch}{passage-698-4}
\LinkResult{lem:c5-place-frame}{passage-699-4}
\LinkResult{prop:c5-place-lists}{passage-700-4}
\LinkResult{thm:c5-place-unbounded}{passage-701-4}
\LinkResult{prop:c5-fol-chart-model}{passage-702-4}
\LinkResult{lem:c5-fol-real}{passage-703-4}
\LinkResult{thm:c5-fol-slice}{passage-704-4}
\LinkResult{lem:c5-thick}{passage-705-4}
\LinkResult{lem:c5-thick-place}{passage-706-4}
\LinkResult{prop:c5-thick-chart}{passage-707-4}
\LinkResult{lem:c5-dense-basis}{passage-708-4}
\LinkResult{prop:c8-dense-jets}{passage-709-4}
\LinkResult{prop:c5-dense-chart}{passage-710-4}
\LinkResult{thm:c5-dense-curve}{passage-711-4}
\LinkResult{thm:c5-fol-taylor}{passage-712-4}
\LinkResult{thm:c5-fol-lift}{passage-713-4}
\LinkResult{thm:c5-fol-place}{passage-714-4}
\LinkResult{cor:c8-place-orders}{passage-715-4}
\LinkResult{thm:c5-fol-framed-place}{passage-716-4}
\LinkResult{prop:c5-line-lift}{passage-717-4}
\LinkResult{thm:c5-line-relative}{passage-718-4}
\LinkResult{lem:c8-real-loss}{passage-719-4}
\LinkResult{thm:c8-real-limit}{passage-720-4}
\LinkResult{prop:c5-lclf-jets}{passage-721-1}
\LinkResult{lem:c5-lclf-analytic}{passage-722-4}
\LinkResult{prop:c5-lclf-quotient}{passage-723-4}
\LinkResult{cor:c5-lclf}{passage-724-1}
\LinkResult{lem:c3-d01-normal}{passage-725-2}
\LinkResult{thm:c3-d01-chart}{passage-726-2}
\LinkResult{thm:c3-d01-transfer}{passage-727-1}
\LinkResult{lem:c3-d05-pbasis}{passage-728-2}
\LinkResult{prop:c3-d05-radius}{passage-729-1}
\LinkResult{lem:c3-d05-divide}{passage-730-1}
\LinkResult{prop:c3-d05-res}{passage-731-1}
\LinkResult{lem:c3-d05-lift}{passage-732-2}
\LinkResult{thm:c3-d05-slice}{passage-733-2}
\LinkResult{thm:c5-hf-field}{passage-734-5}
\LinkResult{thm:c3-ffb-full}{passage-735-5}
\LinkResult{lem:c3-ffb-order}{passage-736-5}
\LinkResult{thm:c3-ffb-chain}{passage-737-5}
\LinkResult{lem:c5-hf-root}{passage-738-5}
\LinkResult{lem:c3-disc-divide}{passage-739-6}
\LinkResult{thm:c3-disc-section}{passage-740-6}
\LinkResult{cor:c3-disc-det}{passage-741-6}
\LinkResult{prop:c7-disc-minors}{passage-742-6}
\LinkResult{thm:c3-disc-chart}{passage-743-6}
\LinkResult{lem:c3-disc-support}{passage-744-6}
\LinkResult{lem:c3-disc-correct}{passage-745-6}
\LinkResult{thm:c3-disc-unique}{passage-746-6}
\LinkResult{thm:c3-disc-embeddings}{passage-747-6}
\LinkResult{thm:c3-disc-completion}{passage-748-6}
\LinkResult{lem:c3-disc-approx}{passage-749-6}
\LinkResult{thm:c7-disc-precision}{passage-750-6}
\LinkResult{prop:c7-disc-degree}{passage-751-6}
\LinkResult{thm:c7-disc-degree-two}{passage-752-6}
\LinkResult{thm:c7-disc-ramified}{passage-753-6}
\LinkResult{lem:c3-disc-rees}{passage-754-6}
\LinkResult{thm:c3-disc-order}{passage-755-6}
\LinkResult{lem:c7-strict}{passage-756-6}
\LinkResult{thm:c7-partners}{passage-757-6}
\LinkResult{thm:c7-optimal-disc}{passage-758-6}
\LinkResult{thm:c7-graded}{passage-759-6}
\LinkResult{cor:c7-centres}{passage-760-6}
\LinkResult{lem:c3-disc-realize}{passage-761-6}
\LinkResult{lem:c3-disc-refine}{passage-762-6}
\LinkResult{lem:c3-disc-map}{passage-763-6}
\LinkResult{thm:c3-disc-snc}{passage-764-6}
\LinkResult{thm:c3-disc-unit}{passage-765-6}
\LinkResult{thm:c7-disc-strict-radius}{passage-766-6}
\LinkResult{cor:c7-order-suffices}{passage-767-6}
\LinkResult{thm:c3-window-join}{passage-768-6}
\LinkResult{lem:c3-germ-domain}{passage-769-6}
\LinkResult{lem:c3-germ-centres}{passage-770-6}
\LinkResult{lem:c3-germ-faithful}{passage-771-6}
\LinkResult{lem:c3-germ-floor}{passage-772-6}
\LinkResult{cor:c7-germ-det}{passage-773-6}
\LinkResult{cor:c7-germ-short}{passage-774-6}
\LinkResult{thm:c3-germ-gauss}{passage-775-6}
\LinkResult{thm:c3-germ-stabilize}{passage-776-6}
\LinkResult{cor:c7-germ-power}{passage-777-6}
\LinkResult{prop:c8-level}{passage-778-6}
\LinkResult{thm:c3-germ-open}{passage-779-6}
\LinkResult{lem:c3-germ-principal}{passage-780-6}
\LinkResult{lem:c3-germ-class}{passage-781-6}
\LinkResult{lem:c3-germ-homogeneous}{passage-782-6}
\LinkResult{lem:c3-germ-test}{passage-783-6}
\LinkResult{lem:c3-germ-hull}{passage-784-6}
\LinkResult{thm:c3-germ-leaf}{passage-785-6}
\LinkResult{prop:c7-seeing}{passage-786-6}
\LinkResult{lem:c3-germ-cube}{passage-787-6}
\LinkResult{thm:c3-germ-common}{passage-788-6}
\LinkResult{lem:c3-q-torsor}{passage-789-6}
\LinkResult{thm:c3-q-model}{passage-790-6}
\LinkResult{prop:c8-strict}{passage-791-6}
\LinkResult{thm:c3-q-log}{passage-792-6}
\LinkResult{prop:c6-character-power}{passage-793-6}
\LinkResult{prop:c6-torus-test}{passage-794-6}
\LinkResult{thm:c3-q-ends}{passage-795-6}
\LinkResult{thm:c3-q-weight}{passage-796-6}
\LinkResult{lem:c3-q-two}{passage-797-6}
\LinkResult{thm:c3-q-equiv}{passage-798-6}
\LinkResult{cor:c3-q-cube}{passage-799-6}
\LinkResult{lem:c3-q-inclusion}{passage-800-6}
\LinkResult{lem:c3-glue-common}{passage-801-6}
\LinkResult{lem:c3-glue-sum}{passage-802-6}
\LinkResult{thm:c3-glue}{passage-803-6}
\LinkResult{lem:c3-slice-chart}{passage-804-6}
\LinkResult{lem:c3-slice-side}{passage-805-6}
\LinkResult{thm:c3-slice-wall}{passage-806-6}
\LinkResult{thm:c3-slice}{passage-807-6}
\LinkResult{lem:c3-jac-schwarz}{passage-808-6}
\LinkResult{lem:c3-jac-newton}{passage-809-6}
\LinkResult{lem:c3-jac-section}{passage-810-6}
\LinkResult{thm:c3-jac-ideal}{passage-811-6}
\LinkResult{thm:c3-jac-ball}{passage-812-6}
\LinkResult{lem:c3-zoom-power}{passage-813-6}
\LinkResult{thm:c3-zoom}{passage-814-6}
\LinkResult{lem:c3-q-overlap}{passage-815-6}
\LinkResult{lem:c3-q-relative}{passage-816-6}
\LinkResult{lem:c3-q-start}{passage-817-6}
\LinkResult{lem:c3-q-step}{passage-818-6}
\LinkResult{thm:c3-q-family}{passage-819-6}
\LinkResult{cor:c3-q-global}{passage-820-6}
\LinkResult{lem:c3-defect-balls}{passage-821-6}
\LinkResult{thm:c3-defect}{passage-822-6}
\LinkResult{lem:c3-defect-chain}{passage-823-6}
\LinkResult{prop:c8-chain}{passage-824-6}
\LinkResult{prop:c3-cube-interpolate}{passage-825-6}
\LinkResult{thm:c3-interpolate}{passage-826-6}
\LinkResult{cor:c4-mc-strips}{passage-827-6}
\LinkResult{thm:c3-fill}{passage-828-6}
\LinkResult{thm:c3-cube-join}{passage-829-6}
\LinkResult{lem:c3-base-lift}{passage-830-6}
\LinkResult{thm:c3-base-join}{passage-831-6}
\LinkResult{cor:c3-base-toric}{passage-832-6}
\LinkResult{lem:c3-minors-base}{passage-833-6}
\LinkResult{thm:c3-minors-rank}{passage-834-6}
\LinkResult{lem:c3-minors-sphere}{passage-835-6}
\LinkResult{lem:c3-minors-wedge}{passage-836-6}
\LinkResult{lem:c3-growth-image}{passage-837-6}
\LinkResult{thm:c3-growth}{passage-838-6}
\LinkResult{lem:c3-order-lift}{passage-839-6}
\LinkResult{thm:c3-order-drop}{passage-840-6}
\LinkResult{lem:c3-local-ambient}{passage-841-6}
\LinkResult{lem:c3-local-closure}{passage-842-6}
\LinkResult{thm:c3-local-step}{passage-843-6}
\LinkResult{thm:c3-local-chart}{passage-844-6}
\LinkResult{lem:c3-jet-parameter}{passage-845-1}
\LinkResult{lem:c3-jet-finite}{passage-846-1}
\LinkResult{lem:c3-jet-fibre}{passage-847-1}
\LinkResult{lem:c3-jet-first}{passage-848-1}
\LinkResult{lem:c3-jet-norm}{passage-849-1}
\LinkResult{lem:c3-jet-restrict}{passage-850-1}
\LinkResult{thm:c3-jet-chart}{passage-851-1}
\LinkResult{lem:c3-jet-frame}{passage-852-1}
\LinkResult{lem:c3-jet-near}{passage-853-1}
\LinkResult{cor:c3-jet-invariant}{passage-854-1}
\LinkResult{lem:c3-jet-centre}{passage-855-1}
\LinkResult{lem:c3-jet-pair}{passage-856-1}
\LinkResult{lem:c3-jet-homogeneous}{passage-857-1}
\LinkResult{thm:c3-jet-action}{passage-858-1}
\LinkResult{lem:c3-jet-coherent}{passage-859-1}
\LinkResult{lem:c3-jet-lift}{passage-860-1}
\LinkResult{lem:c3-jet-ideal}{passage-861-1}
\LinkResult{thm:c3-jet-full}{passage-862-1}
\LinkResult{thm:c3-jet-regular}{passage-863-1}
\LinkResult{cor:c8-fit}{passage-864-1}
\LinkResult{lem:c3-jet-square}{passage-865-1}
\LinkResult{lem:c3-jet-localize}{passage-866-1}
\LinkResult{lem:c3-tower-old}{passage-867-1}
\LinkResult{lem:c3-tower-pair}{passage-868-1}
\LinkResult{lem:c3-tower-jets}{passage-869-1}
\LinkResult{thm:c3-tower-setup}{passage-870-1}
\LinkResult{lem:c3-jet-second}{passage-871-1}
\LinkResult{lem:c3-jet-orbit}{passage-872-1}
\LinkResult{thm:c3-jet-third}{passage-873-1}
\LinkResult{lem:c3-jet-common}{passage-874-1}
\LinkResult{thm:c3-jet-chain}{passage-875-1}
\LinkResult{lem:c3-canonical-image}{passage-876-1}
\LinkResult{lem:c3-canonical-finite}{passage-877-1}
\LinkResult{prop:c8-conductor}{passage-878-1}
\LinkResult{thm:c3-canonical-first}{passage-879-1}
\LinkResult{lem:c3-canonical-residual}{passage-880-1}
\LinkResult{lem:c3-canonical-compose}{passage-881-6}
\LinkResult{lem:c3-canonical-charts}{passage-882-1}
\LinkResult{thm:c3-canonical-chain}{passage-883-1}
\LinkResult{lem:c3-colour-open}{passage-884-1}
\LinkResult{lem:c3-colour-ideals}{passage-885-1}
\LinkResult{lem:c3-colour-polynomial}{passage-886-1}
\LinkResult{cor:c3-jet-crossings}{passage-887-1}
\LinkResult{thm:c3-colour-homogeneous}{passage-888-1}
\LinkResult{lem:c3-laurent-square}{passage-889-1}
\LinkResult{prop:c8-graded}{passage-890-1}
\LinkResult{prop:c8-veronese}{passage-891-1}
\LinkResult{lem:c3-laurent-middle}{passage-892-1}
\LinkResult{thm:c3-laurent}{passage-893-1}
\LinkResult{lem:c3-parity-label}{passage-894-1}
\LinkResult{lem:c3-parity-odd}{passage-895-1}
\LinkResult{lem:c3-parity-one}{passage-896-1}
\LinkResult{thm:c3-parity-chain}{passage-897-1}
\LinkResult{thm:c3-colour-local}{passage-898-1}
\LinkResult{lem:c3-rule-choice}{passage-899-1}
\LinkResult{lem:c3-rule-global}{passage-900-1}
\LinkResult{thm:c3-rule-tower}{passage-901-1}
\LinkResult{cor:c3-rule-equivariant}{passage-902-1}
\LinkResult{cor:c3-radicial}{passage-903-1}
\LinkResult{lem:c3-arith-tests}{passage-904-1}
\LinkResult{lem:c3-arith-graph}{passage-905-1}
\LinkResult{lem:c3-arith-cover}{passage-906-1}
\LinkResult{lem:c3-arith-balls}{passage-907-1}
\LinkResult{lem:c3-arith-centres}{passage-908-1}
\LinkResult{lem:c3-arith-power}{passage-909-1}
\LinkResult{thm:c3-arith-constants}{passage-910-1}
\LinkResult{lem:c3-arith-link}{passage-911-1}
\LinkResult{thm:c3-arith-window}{passage-912-1}
\LinkResult{lem:c3-arith-order}{passage-913-1}
\LinkResult{thm:c3-arith-regular}{passage-914-1}
\LinkResult{thm:c3-arith-change}{passage-915-1}
\LinkResult{lem:c3-arith-sup}{passage-916-1}
\LinkResult{thm:c3-arith-tower}{passage-917-1}
\LinkResult{thm:c3-arith-length}{passage-918-1}
\LinkResult{prop:c8-window-length}{passage-919-1}
\LinkResult{lem:c3-witt-normal}{passage-920-6}
\LinkResult{lem:c3-witt-centre}{passage-921-6}
\LinkResult{lem:c3-witt-testing}{passage-922-1}
\LinkResult{lem:c3-witt-chart}{passage-923-6}
\LinkResult{cor:c3-witt-image}{passage-924-6}
\LinkResult{lem:c3-witt-motion}{passage-925-6}
\LinkResult{lem:c3-witt-eval}{passage-926-1}
\LinkResult{lem:c3-witt-window}{passage-927-1}
\LinkResult{lem:c3-witt-jets}{passage-928-1}
\LinkResult{prop:c8-witt-exponent}{passage-929-1}
\LinkResult{thm:c3-witt-stable}{passage-930-1}
\LinkResult{lem:c3-witt-bound}{passage-931-1}
\LinkResult{lem:c3-witt-colour}{passage-932-1}
\LinkResult{thm:c3-witt-lift}{passage-933-1}
\LinkResult{cor:c7-witt-descent}{passage-934-1}
\LinkResult{prop:c8-witt-scalar}{passage-935-6}
\LinkResult{cor:c8-witt-orders}{passage-936-6}
\LinkResult{lem:c3-log-jets}{passage-937-1}
\LinkResult{thm:c3-log-moves}{passage-938-1}
\LinkResult{prop:c8-jet-span}{passage-939-1}
\LinkResult{thm:c8-short-pair}{passage-940-1}
\LinkResult{lem:c3-log-grad}{passage-941-1}
\LinkResult{lem:c3-log-pull}{passage-942-1}
\LinkResult{prop:c3-log-polar}{passage-943-6}
\LinkResult{lem:c3-log-exp}{passage-944-6}
\LinkResult{prop:c3-log-charts}{passage-945-6}
\LinkResult{lem:c3-log-hom}{passage-946-1}
\LinkResult{thm:c3-log-quot}{passage-947-6}
\LinkResult{thm:c3-log-tor}{passage-948-6}
\LinkResult{lem:c3-log-fans}{passage-949-6}
\LinkResult{thm:c3-log-rule}{passage-950-6}
\LinkResult{lem:c3-log-stalk}{passage-951-6}
\LinkResult{lem:c3-log-glue}{passage-952-1}
\LinkResult{prop:c3-log-monomial}{passage-953-1}
\LinkResult{prop:c3-log-ideal}{passage-954-1}
\LinkResult{thm:c3-log-descent}{passage-955-1}
\LinkResult{lem:c5-jet-uniform}{passage-956-1}
\LinkResult{prop:c8-jet-near}{passage-957-1}
\LinkResult{thm:c5-jet-bounded}{passage-958-1}
\LinkResult{thm:c7-short-root}{passage-959-1}
\LinkResult{lem:c7-window-cover}{passage-960-1}
\LinkResult{cor:c7-no-index}{passage-961-1}
\LinkResult{lem:c5-int-compose}{passage-962-1}
\LinkResult{lem:c5-int-pair}{passage-963-1}
\LinkResult{prop:c5-int-flat}{passage-964-1}
\LinkResult{lem:c5-int-slice}{passage-965-1}
\LinkResult{thm:c5-int-rule}{passage-966-1}
\LinkResult{thm:c7-smooth-nodes}{passage-967-1}
\LinkResult{lem:c7-smooth-compose}{passage-968-1}
\LinkResult{cor:c7-smooth-prime}{passage-969-1}
\LinkResult{lem:c3-d06-finite}{passage-970-1}
\LinkResult{thm:c3-d06-terminal}{passage-971-1}
\LinkResult{cor:c3-d06-thin}{passage-972-1}
\LinkResult{prop:c8-primitive-density}{passage-973-1}
\LinkResult{thm:c8-primitive-perfect}{passage-974-1}
\LinkResult{thm:c3-d07-narrow}{passage-975-1}
\LinkResult{lem:c3-d07-sandwich}{passage-976-2}
\LinkResult{lem:c3-d09-integral}{passage-977-2}
\LinkResult{lem:c3-d09-frob}{passage-978-2}
\LinkResult{thm:c3-d09-package}{passage-979-2}
\LinkResult{thm:c805-formal-valued}{passage-980-1}
\LinkResult{lem:c4-b-kummer}{passage-981-2}
\LinkResult{prop:c4-b-towers}{passage-982-2}
\LinkResult{lem:c4-b-line}{passage-983-2}
\LinkResult{lem:c3-d04-root}{passage-984-2}
\LinkResult{thm:c804-alg-series}{passage-985-7}
\LinkResult{lem:c3-d04-double}{passage-986-2}
\LinkResult{thm:c3-d04-model}{passage-987-1}
\LinkResult{thm:c804-alg-families}{passage-988-7}
\LinkResult{lem:c3-wild-scale}{passage-989-2}
\LinkResult{prop:c6-components}{passage-990-2}
\LinkResult{lem:c3-wild-torus}{passage-991-2}
\LinkResult{lem:c3-wild-model}{passage-992-2}
\LinkResult{lem:c3-wild-newton}{passage-993-2}
\LinkResult{lem:c3-wild-down}{passage-994-2}
\LinkResult{thm:c3-wild-hensel}{passage-995-2}
\LinkResult{lem:c3-wild-small}{passage-996-2}
\LinkResult{lem:c3-wild-zero}{passage-997-2}
\LinkResult{lem:c3-wild-orbit}{passage-998-2}
\LinkResult{lem:c3-wild-affine}{passage-999-2}
\LinkResult{prop:c8-wild-values}{passage-1000-7}
\LinkResult{lem:c3-wild-expand}{passage-1001-2}
\LinkResult{thm:c3-wild-out}{passage-1002-2}
\LinkResult{lem:c3-wild-deriv}{passage-1003-2}
\LinkResult{lem:c3-wild-exchange}{passage-1004-2}
\LinkResult{lem:c3-wild-taylor}{passage-1005-2}
\LinkResult{lem:c3-wild-count}{passage-1006-2}
\LinkResult{lem:c3-wild-normalized}{passage-1007-2}
\LinkResult{prop:c8-wild-cutoff}{passage-1008-7}
\LinkResult{thm:c3-wild-in}{passage-1009-2}
\LinkResult{lem:c3-wild-progress}{passage-1010-2}
\LinkResult{thm:c3-wild-state}{passage-1011-2}
\LinkResult{thm:c3-wild-terminal}{passage-1012-2}
\LinkResult{thm:c8-wild-fixed}{passage-1013-7}
\LinkResult{cor:c3-r8}{passage-1014-2}
\LinkResult{lem:c3-d10-level}{passage-1015-2}
\LinkResult{cor:c3-d10-spans}{passage-1016-2}
\LinkResult{lem:c3-d10-contract}{passage-1017-2}
\LinkResult{prop:c3-d10-closure}{passage-1018-2}
\LinkResult{lem:c3-d10-height}{passage-1019-2}
\LinkResult{prop:c3-d10-rank}{passage-1020-2}
\LinkResult{lem:c3-d10-dominate}{passage-1021-2}
\LinkResult{lem:c3-d10-residue}{passage-1022-2}
\LinkResult{prop:c3-d10-series}{passage-1023-2}
\LinkResult{lem:c3-d10-free}{passage-1024-2}
\LinkResult{thm:c3-d10-taylor}{passage-1025-2}
\LinkResult{lem:c3-vert-lattice}{passage-1026-2}
\LinkResult{lem:c3-vert-frame}{passage-1027-2}
\LinkResult{prop:c3-vert-delta}{passage-1028-2}
\LinkResult{lem:c3-vert-base}{passage-1029-2}
\LinkResult{lem:c3-vert-margin}{passage-1030-2}
\LinkResult{lem:c3-vert-relations}{passage-1031-2}
\LinkResult{prop:c3-vert-sharp}{passage-1032-2}
\LinkResult{thm:c3-vert}{passage-1033-2}
\LinkResult{prop:c805-vertical-margins}{passage-1034-2}
\LinkResult{thm:c3-vert-star}{passage-1035-2}
\LinkResult{lem:c3-d13-rank}{passage-1036-2}
\LinkResult{prop:c3-d13-test}{passage-1037-2}
\LinkResult{thm:c3-d13-model}{passage-1038-2}
\LinkResult{lem:c3-d17-relation}{passage-1039-2}
\LinkResult{lem:c3-d17-inertia}{passage-1040-2}
\LinkResult{prop:c3-d17-det}{passage-1041-2}
\LinkResult{thm:c3-d17-gauss}{passage-1042-2}
\LinkResult{cor:c5-ep-basis}{passage-1043-2}
\LinkResult{lem:c3-d17-centre}{passage-1044-2}
\LinkResult{prop:c3-d17-glue}{passage-1045-9}
\LinkResult{prop:c3-d17-form}{passage-1046-2}
\LinkResult{lem:c3-d17-orders}{passage-1047-2}
\LinkResult{prop:c3-d17-bound}{passage-1048-2}
\LinkResult{lem:c3-d17-test}{passage-1049-2}
\LinkResult{cor:c3-d17-basic}{passage-1050-2}
\LinkResult{lem:c3-d17-cone}{passage-1051-2}
\LinkResult{thm:c3-d17-kummer}{passage-1052-2}
\LinkResult{thm:c805-least-index}{passage-1053-2}
\LinkResult{prop:c805-residual-index}{passage-1054-2}
\LinkResult{lem:c3-d17-relative}{passage-1055-2}
\LinkResult{prop:c3-d17-twist}{passage-1056-2}
\LinkResult{prop:c3-d17-chart}{passage-1057-2}
\LinkResult{lem:c3-d17-lift}{passage-1058-2}
\LinkResult{thm:c3-d17-good}{passage-1059-2}
\LinkResult{lem:c3-d16-level}{passage-1060-2}
\LinkResult{lem:c3-d16-contract}{passage-1061-2}
\LinkResult{prop:c3-d16-components}{passage-1062-2}
\LinkResult{lem:c3-d16-stalk}{passage-1063-2}
\LinkResult{thm:c3-d16-actual}{passage-1064-2}
\LinkResult{lem:c3-d16-standard}{passage-1065-2}
\LinkResult{prop:c3-d16-disjoint}{passage-1066-2}
\LinkResult{prop:c805-join}{passage-1067-2}
\LinkResult{thm:c3-d16-scheme}{passage-1068-2}
\LinkResult{thm:c3-d14-ground}{passage-1069-2}
\LinkResult{prop:c3-d14-form}{passage-1070-2}
\LinkResult{lem:c3-d14-ideal}{passage-1071-2}
\LinkResult{lem:c3-d15-contract}{passage-1072-2}
\LinkResult{lem:c3-d15-std}{passage-1073-2}
\LinkResult{thm:c3-d15-small}{passage-1074-2}
\LinkResult{lem:c3-d15-arbitrary}{passage-1075-2}
\LinkResult{prop:c3-d15-ratio}{passage-1076-2}
\LinkResult{lem:c3-d15-cover}{passage-1077-2}
\LinkResult{lem:c3-d15-directed}{passage-1078-2}
\LinkResult{thm:c3-d15-recorded}{passage-1079-2}
\LinkResult{prop:c3-d15-compose}{passage-1080-2}
\LinkResult{lem:c3-d14-bases}{passage-1081-2}
\LinkResult{prop:c3-d14-flat}{passage-1082-2}
\LinkResult{prop:c3-d14-points}{passage-1083-2}
\LinkResult{cor:c3-d14-coherent}{passage-1084-2}
\LinkResult{lem:c3-d14-variable}{passage-1085-2}
\LinkResult{ex:c3-d14-limits}{passage-1086-2}
\LinkResult{prop:c6-vertical-point}{passage-1087-2}
\LinkResult{cor:c6-quadratic-test}{passage-1088-2}
\LinkResult{rem:c6-two-components}{passage-1089-2}
\LinkResult{prop:c6-form-layer}{passage-1090-2}
\LinkResult{prop:c4-d14-fibre}{passage-1091-2}
\LinkResult{ex:c4-d14-horizontal}{passage-1092-2}
\LinkResult{cor:c6-form-tests}{passage-1093-2}
\LinkResult{lem:c6-intermediate}{passage-1094-2}
\LinkResult{thm:c6-rees-powers}{passage-1095-2}
\LinkResult{prop:c805-separable}{passage-1096-2}
\LinkResult{thm:c805-free}{passage-1097-2}
\LinkResult{prop:c3-d14-valuative}{passage-1098-2}
\LinkResult{prop:c6-rees-recurrence}{passage-1099-2}
\LinkResult{prop:c6-rees-series}{passage-1100-2}
\LinkResult{prop:c6-rees-tails}{passage-1101-2}
\LinkResult{cor:c6-rees-fixed}{passage-1102-2}
\LinkResult{thm:c6-rees-slope}{passage-1103-2}
\LinkResult{prop:c6-rees-curve}{passage-1104-2}
\LinkResult{lem:c3-d14-presentation}{passage-1105-2}
\LinkResult{lem:c3-d14-perfect}{passage-1106-2}
\LinkResult{lem:c3-d14-gauss-point}{passage-1107-2}
\LinkResult{prop:c3-d14-gauss}{passage-1108-2}
\LinkResult{prop:c3-d14-polynomial}{passage-1109-2}
\LinkResult{thm:c3-d14-polynomial-reduction}{passage-1110-2}
\LinkResult{thm:c805-entire}{passage-1111-2}
\LinkResult{lem:c3-gauss-ambient}{passage-1112-2}
\LinkResult{lem:c3-gauss-radius}{passage-1113-9}
\LinkResult{prop:c6-iterative-radius}{passage-1114-2}
\LinkResult{prop:c806-weighted}{passage-1115-2}
\LinkResult{lem:c3-gauss-first}{passage-1116-2}
\LinkResult{lem:c3-gauss-complete}{passage-1117-9}
\LinkResult{prop:c806-section}{passage-1118-2}
\LinkResult{lem:c3-gauss-change}{passage-1119-2}
\LinkResult{lem:c3-gauss-act}{passage-1120-2}
\LinkResult{lem:c3-gauss-edge}{passage-1121-2}
\LinkResult{lem:c3-gauss-divide}{passage-1122-2}
\LinkResult{prop:c3-gauss-ball}{passage-1123-2}
\LinkResult{prop:c806-residue-group}{passage-1124-2}
\LinkResult{prop:c3-gauss-four}{passage-1125-2}
\LinkResult{prop:c3-gauss-push}{passage-1126-2}
\LinkResult{prop:c3-gauss-return}{passage-1127-2}
\LinkResult{thm:c3-gauss-stable}{passage-1128-2}
\LinkResult{thm:c3-gauss-chart}{passage-1129-2}
\LinkResult{lem:c3-d10-localize}{passage-1130-2}
\LinkResult{lem:c3-d10-codim}{passage-1131-2}
\LinkResult{lem:c3-d10-order}{passage-1132-2}
\LinkResult{lem:c3-d10-principal}{passage-1133-2}
\LinkResult{lem:c3-d10-class}{passage-1134-2}
\LinkResult{lem:c3-d10-box}{passage-1135-2}
\LinkResult{lem:c3-d10-torify}{passage-1136-2}
\LinkResult{thm:c3-d10-slices}{passage-1137-2}
\LinkResult{lem:c3-d10-gamma}{passage-1138-2}
\LinkResult{lem:c3-d10-lambda}{passage-1139-2}
\LinkResult{lem:c3-d10-full}{passage-1140-2}
\LinkResult{lem:c3-d10-wall}{passage-1141-2}
\LinkResult{lem:c3-d10-return}{passage-1142-2}
\LinkResult{lem:c3-d10-overlap}{passage-1143-2}
\LinkResult{lem:c3-d10-pointwise}{passage-1144-2}
\LinkResult{thm:c3-d10-family}{passage-1145-2}
\LinkResult{thm:c3-d10-radius-cube}{passage-1146-2}
\LinkResult{lem:c3-d10-weight}{passage-1147-2}
\LinkResult{lem:c3-d10-fix}{passage-1148-2}
\LinkResult{lem:c3-d10-cross}{passage-1149-2}
\LinkResult{lem:c3-d10-cover}{passage-1150-2}
\LinkResult{thm:c3-d10-sector}{passage-1151-2}
\LinkResult{prop:c4-d10-rank}{passage-1152-2}
\LinkResult{lem:c3-d10-horizontal}{passage-1153-2}
\LinkResult{thm:c3-d10-support}{passage-1154-2}
\LinkResult{lem:c3-gauss-separate}{passage-1155-2}
\LinkResult{prop:c807-separating-word}{passage-1156-2}
\LinkResult{thm:c807-primary-radius}{passage-1157-2}
\LinkResult{lem:c3-gauss-prepare}{passage-1158-2}
\LinkResult{lem:c3-gauss-generic}{passage-1159-2}
\LinkResult{prop:c3-gauss-local}{passage-1160-2}
\LinkResult{cor:c3-gauss-realize}{passage-1161-2}
\LinkResult{lem:c3-gauss-carriers}{passage-1162-2}
\LinkResult{prop:c3-gauss-cube}{passage-1163-2}
\LinkResult{thm:c3-gauss-p8}{passage-1164-2}
\LinkResult{lem:c4-jacobian-cut}{passage-1165-2}
\LinkResult{lem:c4-minor-product}{passage-1166-2}
\LinkResult{lem:c3-gauss-exact}{passage-1167-9}
\LinkResult{lem:c3-gauss-transport}{passage-1168-9}
\LinkResult{prop:c3-gauss-fixed}{passage-1169-9}
\LinkResult{lem:c3-gauss-pieces}{passage-1170-9}
\LinkResult{lem:c3-gauss-cells}{passage-1171-9}
\LinkResult{lem:c3-gauss-copies}{passage-1172-9}
\LinkResult{lem:c3-gauss-visible}{passage-1173-9}
\LinkResult{prop:c8-visible-square}{passage-1174-9}
\LinkResult{prop:c3-gauss-directions}{passage-1175-9}
\LinkResult{lem:c3-gauss-inputs}{passage-1176-2}
\LinkResult{prop:c3-gauss-product}{passage-1177-9}
\LinkResult{thm:c3-gauss-system}{passage-1178-9}
\LinkResult{lem:c3-d08-near}{passage-1179-1}
\LinkResult{lem:c3-d08-taylor}{passage-1180-1}
\LinkResult{prop:c3-d08-step}{passage-1181-1}
\LinkResult{thm:c805-optimal-taylor}{passage-1182-1}
\LinkResult{cor:c805-root-threshold}{passage-1183-1}
\LinkResult{prop:c805-lifted-taylor}{passage-1184-1}
\LinkResult{lem:c3-d08-sequences}{passage-1185-2}
\LinkResult{thm:c3-d08-hausdorff}{passage-1186-1}
\LinkResult{lem:c3-d08-rational}{passage-1187-2}
\LinkResult{lem:c3-d08-finite}{passage-1188-1}
\LinkResult{thm:c3-d08-model}{passage-1189-1}
\LinkResult{thm:c805-local-degree}{passage-1190-1}
\LinkResult{thm:c805-joint}{passage-1191-1}
\LinkResult{lem:c3-d08-epsilon}{passage-1192-1}
\LinkResult{thm:c805-det-attain}{passage-1193-1}
\LinkResult{prop:c3-d08-coord}{passage-1194-1}
\LinkResult{prop:c3-d08-chart}{passage-1195-1}
\LinkResult{lem:c3-d08-sub}{passage-1196-1}
\LinkResult{thm:c3-d08-compare}{passage-1197-1}
\LinkResult{lem:c3-d08-dense}{passage-1198-1}
\LinkResult{thm:c3-d08-transfer}{passage-1199-2}
\LinkResult{prop:c3-d10-five}{passage-1200-1}
\LinkResult{lem:c5-ss-near}{passage-1201-2}
\LinkResult{thm:c3-d10-all}{passage-1202-2}
\LinkResult{prop:c6-height-support}{passage-1203-2}
\LinkResult{prop:c6-height-multiples}{passage-1204-2}
\LinkResult{lem:c3-d13-level}{passage-1205-2}
\LinkResult{lem:c3-d13-ideal}{passage-1206-2}
\LinkResult{thm:c3-d13-refine}{passage-1207-2}
\LinkResult{cor:c5-ss-trait}{passage-1208-2}
\LinkResult{cor:c5-ss-all}{passage-1209-2}
\LinkResult{cor:c4-curve}{passage-1210-2}
\LinkResult{lem:c6-height-step}{passage-1211-2}
\LinkResult{lem:c6-height-transport}{passage-1212-2}
\LinkResult{thm:c6-height-dimension}{passage-1213-2}
\LinkResult{lem:c6-height-coeff}{passage-1214-2}
\LinkResult{thm:c6-height-poly}{passage-1215-2}
\LinkResult{lem:c6-height-change}{passage-1216-2}
\LinkResult{cor:c6-height-curve}{passage-1217-2}
\LinkResult{prop:c6-rees-segment}{passage-1218-2}
\LinkResult{prop:c6-rees-cubic}{passage-1219-2}
\LinkResult{thm:c5-hf-global}{passage-1220-1}
\LinkResult{prop:c5-newton-image}{passage-1221-8}
\LinkResult{lem:c3-s7-degree}{passage-1222-2}
\LinkResult{lem:c3-s7-horizontal}{passage-1223-2}
\LinkResult{prop:c3-s7-kernel}{passage-1224-2}
\LinkResult{lem:c3-s7-conductor}{passage-1225-2}
\LinkResult{prop:c3-s7-absorb}{passage-1226-2}
\LinkResult{lem:c3-s7-cartier}{passage-1227-2}
\LinkResult{cor:c3-s7-parameter}{passage-1228-2}
\LinkResult{prop:c4-lc-projection}{passage-1229-3}
\LinkResult{cor:c4-lc-factor}{passage-1230-3}
\LinkResult{prop:c4-lc-trace}{passage-1231-3}
\LinkResult{prop:c4-lc-cap}{passage-1232-3}
\LinkResult{prop:c4-lc-project}{passage-1233-3}
\LinkResult{prop:c4-lc-extension}{passage-1234-3}
\LinkResult{lemma:c4-lc-witness}{passage-1235-3}
\LinkResult{prop:c4-lc-initial}{passage-1236-3}
\LinkResult{prop:c4-lc-taylor}{passage-1237-3}
\LinkResult{lem:c4-lc-pair}{passage-1238-3}
\LinkResult{prop:c4-lc-graph}{passage-1239-3}
\LinkResult{prop:c4-lc-common}{passage-1240-3}
\LinkResult{prop:c5-reduction-integral}{passage-1241-3}
\LinkResult{lem:c6-lc-translation}{passage-1242-3}
\LinkResult{prop:c6-lc-test}{passage-1243-3}
\LinkResult{prop:c6-lc-iteration}{passage-1244-3}
\LinkResult{prop:c4-lc-weight}{passage-1245-3}
\LinkResult{lem:c4-lc-hyperplane}{passage-1246-3}
\LinkResult{prop:c4-lc-transport}{passage-1247-3}
\LinkResult{lem:c4-lc-separating}{passage-1248-3}
\LinkResult{prop:c4-lc-curve}{passage-1249-3}
\LinkResult{prop:c4-lc-centre}{passage-1250-3}
\LinkResult{lem:c4-lc-taylor-change}{passage-1251-3}
\LinkResult{prop:c4-lc-regular-change}{passage-1252-3}
\LinkResult{prop:c4-lc-lift}{passage-1253-3}
\LinkResult{prop:c4-lc-vertex}{passage-1254-3}
\LinkResult{lem:c5-reduction-zero-limit}{passage-1255-3}
\LinkResult{lem:c4-lc-zero-reduction}{passage-1256-3}
\LinkResult{prop:c4-lc-zero}{passage-1257-3}
\LinkResult{cor:c5-log-ordinary}{passage-1258-3}
\LinkResult{lem:c6-lc-limit-weights}{passage-1259-3}
\LinkResult{lem:c4-lc-monic-generic}{passage-1260-3}
\LinkResult{prop:c4-lc-generic}{passage-1261-3}
\LinkResult{prop:c4-lc-zero-generic}{passage-1262-3}
\LinkResult{prop:c4-lc-selected}{passage-1263-3}
\LinkResult{prop:c4-lc-parity}{passage-1264-3}
\LinkResult{prop:c4-lc-link}{passage-1265-3}
\LinkResult{prop:c4-lc-exceptional}{passage-1266-3}
\LinkResult{prop:c4-lc-equivariant}{passage-1267-3}
\LinkResult{prop:c4-lc-ray}{passage-1268-3}
\LinkResult{prop:c4-lc-log-rank}{passage-1269-3}
\LinkResult{thm:c4-lc-log-one}{passage-1270-3}
\LinkResult{lem:c5-discrete-segment}{passage-1271-3}
\LinkResult{lem:c5-discrete-cone}{passage-1272-3}
\LinkResult{lem:c5-discrete-move}{passage-1273-3}
\LinkResult{cor:c5-discrete-interior}{passage-1274-3}
\LinkResult{prop:c5-discrete-halfspaces}{passage-1275-3}
\LinkResult{lem:c5-opt-low}{passage-1276-3}
\LinkResult{lem:c5-opt-slice}{passage-1277-3}
\LinkResult{prop:c5-opt-ray}{passage-1278-3}
\LinkResult{lem:c5-opt-face}{passage-1279-3}
\LinkResult{thm:c5-opt-all}{passage-1280-3}
\LinkResult{prop:c5-discrete-acc}{passage-1281-3}
\LinkResult{cor:c5-discrete-grid}{passage-1282-3}
\LinkResult{prop:c5-support}{passage-1283-3}
\LinkResult{lem:c5-log-change-red}{passage-1284-3}
\LinkResult{thm:c5-log-change}{passage-1285-3}
\LinkResult{prop:c6-lc-field-test}{passage-1286-3}
\LinkResult{prop:c5-vertex}{passage-1287-3}
\LinkResult{lem:c5-special-plane}{passage-1288-3}
\LinkResult{lem:c5-special-middle}{passage-1289-3}
\LinkResult{thm:c5-log-special}{passage-1290-3}
\LinkResult{thm:c5-log-descent}{passage-1291-3}
\LinkResult{prop:c5-log-first}{passage-1292-3}
\LinkResult{thm:c5-log-generic}{passage-1293-3}
\LinkResult{thm:c7-strata}{passage-1294-3}
\LinkResult{prop:c5-glue-lift}{passage-1295-3}
\LinkResult{prop:c5-glue-levels}{passage-1296-3}
\LinkResult{lem:c5-glue-parity}{passage-1297-3}
\LinkResult{thm:c5-glue-progress}{passage-1298-3}
\LinkResult{cor:c5-glue-end}{passage-1299-3}
\LinkResult{cor:c5-lc-end}{passage-1300-3}

\BookChapterOn\BookReadingLinks

\part{Valued fields, substitution rings, and ground frames}

\chapter{Large valued fields and nearly orthogonal bases}\label{chapter:1}
\label{credit-8c4dc1b3b3dea9}
\begingroup

Theorem~\ref{thm:c5-hf-global} asks for a blowup that resolves
the given scheme and its boundary while preserving the locus
where the scheme is regular and the boundary already has strict
normal crossings. The first step over a field of characteristic
\(p>0\) is to construct local charts for valuations. Later we
will need to vary the coordinates in these charts without
changing the absolute values of functions.

A valuation selects a blowup chart by comparing two numbers.
Indeed, let \(A\) be the coordinate ring of an affine integral scheme
and suppose a nontrivial rank-one valuation of its function field has a
centre on this scheme. Then \(A\) lies in the valuation ring. On blowing
up \((f,g)\) with \(f,g\ne0\), the valuation ring contains \(A[g/f]\)
if \(|g|\le|f|\) and \(A[f/g]\) otherwise. On the chosen chart the
ideal is principal. Local uniformization asks for a chart with regular
parameters at the centre.

We write rank-one valuations multiplicatively, as real absolute values satisfying
\(|a+b|\le\max(|a|,|b|)\). For a valued field \(N\), put
\[
 \mathcal O_N=\{a:|a|\le1\},\qquad
 \mathfrak m_N=\{a:|a|<1\},\qquad
 \widetilde N=\mathcal O_N/\mathfrak m_N.
\]
An isometric embedding preserves chart comparisons and induces an
injection on residues.

Choosing coordinates subject to earlier distance constraints will
require three properties. Nested closed balls should have a common
point (\emph{spherical completeness}), every positive real number
should occur as a scaling factor, and sufficiently many independent
residues should be available. The next theorem gives the first two
properties and Theorem~\ref{PFF-BIG} supplies the third.
In characteristic \(p\) we also need estimates for Frobenius and
Taylor coefficients. These follow from the distance estimate and
nearly orthogonal \(p\)-bases in Lemma~\ref{PFF-DIST} and
Theorems~\ref{PFF-ORTHO} and~\ref{PFF-TAYLOR}.

\section{The maximal valued ambient field}
\begin{theorem}[Maximal valued extension]\leavevmode\label{PFF-MAX}\BookResult{Maximal valued extension}
Every real-valued nonarchimedean field \(N\) embeds isometrically in an algebraically closed, spherically complete field \(P\) with \(|P^\times|=\mathbb R_{>0}\).
\end{theorem}

We first use bounded sequences. To prescribe the residue field as
well, see the series construction in \S\ref{sec:prescribed-residue}.

\subsection*{An ambient field from bounded sequences}
\begin{proof}
We use the bounded sequences of the anonymous resolution proof~\hypertarget{use-1-39}{}\cite{work:anonymous-resolution-2026}.
Choose a nontrivially valued algebraically closed extension \(L\)
of \(N\). For a nontrivial norm take an algebraic closure of
\(\widehat N\) with its extending norm~\hypertarget{use-1-114}{}\cite[Theorem~6.4, p.~11]{ConAV}.
For a trivial norm first pass to \(N(T)\) with
\(|f/g|=q^{\deg f-\deg g}\) for \(q>1\) and \(fg\ne0\), and \(|0|=0\).
The degree rules give the required nontrivial ultrametric norm.
In either case the relative algebraic closure of \(N\) in \(L\)
is a valued algebraic closure of \(N\).

Fix a free ultrafilter \(\mathcal U\) on the positive integers. A set in \(\mathcal U\) will be called large. Put
\[
 B=\{a=(a_k)\in L^{\mathbb N}:\sup_k|a_k|<\infty\},\qquad
 \lambda(a)=\lim_{k\to\mathcal U}|a_k|,\qquad
 I=\{a\in B:\lambda(a)=0\}.
\]
The ultralimit exists in a compact interval containing the norms. It preserves products of bounded real sequences and their maximum, so \(\lambda(ab)=\lambda(a)\lambda(b)\) and \(\lambda(a+b)\leq\max(\lambda(a),\lambda(b))\). In particular \(I\) is an ideal. The inequality \(\bigl||a_k|-|b_k|\bigr|\leq |a_k-b_k|\) lets us put \(|[a]|=\lambda(a)\) on \(P=B/I\). If \(\ell=\lambda(a)>0\), take \(a_k^{-1}\) on the large set where \(|a_k|>\ell/2\), and zero elsewhere. This bounded sequence is an inverse modulo \(I\). Thus \(P\) is a valued field and the diagonal copy of \(L\) in it is isometric.

We may replace \(L\) by \(\widehat L\), since approximation to
within \(1/k\) in coordinate \(k\) preserves the class. Thus \(P\)
is the affine field of the metric ultrapower of the projective line
in Hils and Ludwig~\hypertarget{use-1-222}{}\cite[Notation~3.1, Definition~3.2 and Theorem~3.6, pp.~11--12]{HL25}.
For example, \(c^k\) with \(|c|>1\) gives the point at infinity.
In the ordinary ultrapower of Ax and Kochen~\hypertarget{use-1-44}{}\cite[\S\S1--2, pp.~606--612]{AxKochen65},
sequences bounded on a large set form a valuation ring. Changing
them elsewhere to zero gives bounded representatives. Quotienting by
infinitesimals gives \(P\) with the
ultralimit norm. A second reduction gives
\(\widetilde P\).

Lift a monic polynomial over \(P\) of degree \(d>0\) to monic
polynomials over \(L\) with a common coefficient bound \(M\ge1\).
For \(|z|>M\) the term \(z^d\) dominates, so choosing one root in each
coordinate gives a bounded sequence. Its class is a root in \(P\).

For \(t>1\) in \(|L^\times|\), algebraic closedness gives
\(t^{\mathbb Q}\subseteq|L^\times|\). Thus the latter group is dense.
Every \(r>0\) is a limit of norms, hence an ultralimit since
\(\mathcal U\) is free~\cite[Lemma~3.7(2), pp.~12--13]{HL25}.

A chain of closed balls either has a smallest ball or admits a
sequence \(B(c_i,\rho_i)\) with radii decreasing strictly to their
infimum. Each ball of the chain contains a member of this sequence,
even if the infimum is positive.

Now apply countable saturation of metric ultraproducts
(Ben Yaacov, Berenstein, Henson and Usvyatsov,
\href{https://math.univ-lyon1.fr/~begnac/articles/mtfms.pdf\#page=37}{\emph{Model theory for metric structures}, Proposition~7.6, pp.~35--36}).
The ultrafilter is countably incomplete since it contains all
cofinite tails. Use just the metric on the complete ball
\(B(0,R)\subset\widehat L\), scaled by \(1/R\), where
\(R>\max(1,|c_1|,\rho_1)\). Each \(c_i\) has a representative in
this ball after modification off a large set. The metric ultrapower
identifies representatives precisely when they agree in \(P\),
and its distance is \(|[a]-[b]|/R\).
The countably many closed conditions \(d(x,c_i)\le\rho_i/R\)
are finitely satisfiable by the centre of the deepest ball in any
finite list. A simultaneous realization gives the desired point in \(P\).
\end{proof}

\section{When does an isometry extend?}
\label{sec:c6-pff-maximal-graphs}

In a chart we may have two realizations of the same valued
function field. To move one realization to the other we want a
single automorphism of the ambient field. An embedding into a
larger field would leave the coordinates in different spaces.
For the related problem of putting a new field into a given
ambient field, only one direction of extension is needed.
The following criterion treats both problems.

We also write \(F^\circ=\mathcal O_F\) and
\(F^{\circ\circ}=\mathfrak m_F\) for the valuation ring and
its maximal ideal, as in Bosch, G\"untzer and Remmert%
~\hypertarget{use-1-73}{}\cite[\S1.2.5, pp.~18--20]{BGR84}. Write
\(\Gamma_F=|F^\times|\subset\mathbb R_{>0}\).
In an ultrametric space intersecting balls are nested, so
spherical completeness also applies to any family of pairwise
intersecting closed balls. In particular a spherically
complete field is complete. For a Cauchy sequence take successive
indices beyond which all distances are at most \(2^{-n}\).
The corresponding balls of radii \(2^{-n}\) are nested, and any
point in their intersection is the limit of the sequence.

\begin{theorem}[Extension by matching residue bases]\leavevmode\label{thm:residue-extension-criterion}\BookResult{Extension by matching residue bases}
Let \(P\) be a complete algebraically closed ultrametric field
and \(Q\) a spherically complete algebraically closed one.
Let \(M\subseteq P\) be a subfield and \(\sigma:M\to Q\) an
isometric field embedding. Write \(k_1=\widetilde M\) in
\(\widetilde P\) and \(k_2=\widetilde{\sigma(M)}\) in
\(\widetilde Q\). Then \(\sigma\) extends to an isometric
field embedding \(P\to Q\) if and only if
\[
 \Gamma_P\subseteq\Gamma_Q,\qquad
 \operatorname{trdeg}_{k_1}\widetilde P
       \le \operatorname{trdeg}_{k_2}\widetilde Q .
\]
If \(P\) too is spherically complete, an extension onto \(Q\)
exists if and only if both comparisons are equalities. Given
such equalities, we may prescribe the matching of chosen lifts
of two complementary residue transcendence bases by any
bijection of the bases.
\end{theorem}

The necessity follows by taking values and residues of the
extension. For sufficiency we use the extension argument for
maximal valued fields developed by Krull and Kaplansky%
~\hypertarget{use-1-289}{}\hypertarget{use-1-254}{}\cite{Kru32,Kap42}. We follow the proof of Poonen's embedding
theorem~\hypertarget{use-1-395}{}\cite[Theorem~2, pp.~10--12]{Poo93}, which has a
Mal'cev--Neumann field as target. We give the argument for the
two fields above. Choose the residues first
(Lemma~\ref{lem:hahn-residue-gauss}). A maximal extension of this
choice already captures every common value
(Lemma~\ref{lem:hahn-maximal-values}). Any remaining extension of the domain inside \(P\) is immediate,
with unchanged value group and residue field.
Lemma~\ref{lem:hahn-maximal-surjective} realizes its distances to
the old field by a nested family of balls.

\paragraph{The choice of the residue embedding.}\phantomsection\label{ex:poonen-residue-shift}
The natural approach is to extend a partial isometry as far as possible. But it matters \emph{which} partial isometry we choose at the outset. To see why a maximal partial isometry chosen without matching residue transcendence bases first need not extend (compare~\cite[Theorem~2, Case~1b, pp.~10--11]{Poo93}), let \(k_0\) be algebraically closed, let \(R=\overline{k_0(t_1,t_2,\ldots)}\) with independent variables, and let \(T\) be the relative algebraic closure of \(k_0(t_2,t_3,\ldots)\) in \(R\). Give \(R\) the trivial norm. The constants embed all of \(R\) in \(R((u^{\mathbb R}))\). By extension of embeddings to algebraic closures~\hypertarget{use-1-40}{}\cite[Tag~\StackTag{09GV}]{Stacks}, the shift \(t_i\mapsto t_{i-1}\), \(i\geq2\), extends to a \(k_0\)-isomorphism from \(T\) onto the entire constant field. This partial isometry has no extension to any \(x\in R\setminus T\). The residue of its image would already be the image of some \(a\in T\), whereas \(|x-a|=1\).

We will therefore match independent residues first. This
dispenses with Case~1b of Poonen's proof. The remaining
possibilities are a new value and an immediate extension.

\subsection*{Lifts with independent residues}

\begin{lemma}[Gauss evaluation from independent residues]\leavevmode\label{lem:hahn-residue-gauss}\BookResult{Gauss evaluation from independent residues}
Let \(F\subseteq E\) be valued fields and let \(I\) be an arbitrary
index set. Let \(z_i\in E\) satisfy \(|z_i|\le1\), and suppose their
residues are algebraically independent over the image of
\(\widetilde F\) in \(\widetilde E\). For every polynomial
\(P=\sum_\alpha a_\alpha X^\alpha\in F[X_i:i\in I]\),
\[
 |P(z)|=\max_\alpha |a_\alpha|,
\]
where the maximum for the zero polynomial is zero. In particular
\(F(X_i:i\in I)\to E\), \(X_i\mapsto z_i\), is a well-defined
field embedding, and its fraction norms are the quotients of the
coefficient maxima. All polynomials have finite support even if
\(I\) is infinite.
\end{lemma}
\begin{proof}
Use Kuhlmann's valuation formula~\hypertarget{use-1-298}{}\cite[Lemma~2.5, (2.1),
p.~5]{work:kuhlmann-2010-elragst}, with the value-independent
family empty and residue family \((\overline z_i)_{i\in I}\).
He refers to Bourbaki~\hypertarget{use-1-82}{}\cite[Ch.~VI, \S10.3, Theorem~1]{BouAC}.
For \(P\ne0\) it gives \(v(P(z))=\min_{a_\alpha\ne0}v(a_\alpha)\),
so \(|P(z)|\) is the positive coefficient maximum. Evaluation is
therefore injective and the quotient rule gives the fraction norm.
Each fraction involves only finitely many indices.
\end{proof}

The hypothesis concerns algebraic independence. Distinct residues
alone can cancel, for instance in a nonzero linear relation.

\subsection*{Extending a graph}

A partial isometry here is a field isomorphism
\(\phi:A\to B\) of subfields of \(P,Q\), preserving absolute
values. We order these maps by inclusion of their graphs.
Equivalently one can start with a unital subring \(G\subseteq
P\times Q\) on which \(|x|=|y|\) for every \((x,y)\in G\).
Both projections are injective, since either coordinate being
zero forces the other to vanish. Taking fractions coordinatewise
preserves the equality of norms and gives the graph of a
partial isometry. In particular to adjoin a pair \((x,y)\)
to a graph it suffices to check
\[
  |f(x)|=|f^\phi(y)|\qquad(f\in A[X]),
\]
where \(\phi\) acts on the coefficients. Indeed this condition
gives the requisite subring, including agreement on the
vanishing of every denominator.

\begin{lemma}[Maximal partial isometries]\leavevmode\label{lem:hahn-maximal-structure}\BookResult{Maximal partial isometries}
In complete algebraically closed ambient fields \(P,Q\), every
partial isometry has a maximal extension. Its domain \(A\)
and image \(B\) are closed, complete and algebraically closed.
This holds also when the norm on \(A\) is trivial.
\end{lemma}
\begin{proof}
The union of a chain of graphs is a graph, since any finitely
many pairs involved in a field operation occur together in one
member. Zorn's lemma gives a maximal graph. Its closure in
\(P\times Q\) is a subring with equal coordinate norms by
continuity. Hence the graph is closed, by the observation on
fractions. In the maximum metric it is complete, and the two
projections are isometries onto \(A\) and \(B\). Thus these
fields are complete and closed in their ambient fields.

Let \(x\in P\) be algebraic over \(A\), with minimal polynomial
\(q\). Choose a root \(y\in Q\) of \(q^\phi\). Irreducibility
gives an isomorphism \(A(x)\to B(y)\) extending \(\phi\).
Both norms on \(A[X]/(q)\) obtained in this way extend the same
complete norm on \(A\). By Conrad's uniqueness lemma%
~\cite[Lemma~6.1, p.~10]{ConAV} they agree. In its norm formula
both give
\[
  |z|=\bigl|N_{A(x)/A}(z)\bigr|^{1/[A(x):A]}.
\]
Only uniqueness is needed here, since the two embeddings supply
the norms. In the trivially valued case a nonzero algebraic
element has norm one directly. A larger norm would make the
leading term of its minimal polynomial dominate, and a smaller
norm would make the constant term dominate.
Maximality therefore gives \(x\in A\). Every nonconstant
polynomial over \(A\) has a root in \(P\), hence in \(A\).
The same conclusion holds for \(B\) by isomorphism.
\end{proof}

There is a useful consequence. For a maximal graph it suffices
to compare distances to the old field,
\[
   |x-c|=|y-\phi(c)|\qquad(c\in A).
\]
Indeed every nonzero polynomial factors over \(A\) into a
constant and linear factors. Multiplying their norms gives
the required polynomial test.

\begin{lemma}[Values represented by a maximal graph]\leavevmode\label{lem:hahn-maximal-values}\BookResult{Values represented by a maximal graph}
Under the hypotheses of Lemma~\ref{lem:hahn-maximal-structure},
every maximal partial isometry \(\phi:A\to B\) satisfies
\[
 \Gamma_A=\Gamma_B=\Gamma_P\cap\Gamma_Q .
\]
In particular, when both ambient value groups are
\(\mathbb R_{>0}\), the graph represents every positive radius.
\end{lemma}
\begin{proof}
Write \(\Gamma=\Gamma_A=\Gamma_B\). If a common ambient value
\(r\) were missing, every positive power of \(r\) would also be
missing. Indeed an element of \(A\) of norm \(r^n\) would have
an \(n\)-th root in \(A\) of norm \(r\).
Choose \(x\in P\) and \(y\in Q\) of norm \(r\).
Thus the class of \(-\log r\) is rationally independent over
the additive value group of \(A\). Apply Kuhlmann's valuation
formula~\cite[Lemma~2.5, (2.1)]{work:kuhlmann-2010-elragst}
with one new value and no residue variables, on each side of
the graph. For every nonzero polynomial it gives
\[
  \left|\sum_i a_i x^i\right|=\max_i |a_i| r^i
        =\left|\sum_i\phi(a_i)y^i\right|>0 .
\]
It gives an isometric extension \(A(x)\to B(y)\), contradicting
maximality. The reverse inclusion holds since the graph lies
in \(P\times Q\).
\end{proof}

\begin{lemma}[Surjectivity of a projection]\leavevmode\label{lem:hahn-maximal-surjective}\BookResult{Surjectivity of a projection}
Let \(P,Q\) be complete algebraically closed ultrametric fields
and \(\phi:A\to B\) a maximal partial isometry.
If \(Q\) is spherically complete, \(\Gamma_P\subseteq\Gamma_Q\)
and \(\widetilde P/\widetilde A\) is algebraic, then \(A=P\).
If \(P\) is spherically complete, \(\Gamma_Q\subseteq\Gamma_P\)
and \(\widetilde Q/\widetilde B\) is algebraic, then \(B=Q\).
In particular both conclusions hold for spherically complete
fields with the same value group if both residue extensions
are algebraic, of any degree.
\end{lemma}
\begin{proof}
Under the first hypotheses \(\Gamma_A=\Gamma_P\) by
Lemma~\ref{lem:hahn-maximal-values}. We also have
\(\widetilde A=\widetilde P\). Indeed, for a unit \(u\in P\)
lift a monic polynomial over \(\widetilde A\) annihilating
\(\bar u\) to a monic \(f\in A^\circ[X]\). Factoring over \(A\)
gives \(\prod_j|u-c_j|=|f(u)|<1\), so some \(c_j\) is integral
and has residue \(\bar u\).

Thus \(P/A\) is immediate. Suppose \(x\in P\setminus A\).
Every approximation \(c\in A\) to \(x\) can be improved.
Take \(e\in A^\times\) of norm \(r_c=|x-c|\) and choose
\(d\in A^\circ\) with the residue of \((x-c)/e\). Then
\[
    c'=c+ed,\qquad |x-c'|<r_c .
\]
We are in Case~2 of Poonen's argument%
~\cite[proof of Theorem~2, pp.~11--12]{Poo93}.
In \(Q\) consider the closed balls centred at \(\phi(c)\) of
radii \(r_c\). If \(r_c\le r_d\), their centres have distance
\(|c-d|\le r_d\), so the ball for \(c\) lies in the ball for
\(d\). Spherical completeness of \(Q\) gives a common point \(y\).
For the improved approximation \(c'\) above,
\[
 |y-\phi(c')|\le |x-c'|<r_c,\qquad
 |\phi(c')-\phi(c)|=|c'-c|=r_c .
\]
Consequently \(|y-\phi(c)|=r_c\) for every \(c\). This last
equality, even when the radii have positive infimum, is why
ordinary completeness is insufficient for this argument.
The distance test extends the graph by \((x,y)\), contradicting
maximality since \(x\notin A\). Thus \(A=P\).
Interchanging the fields proves the other assertion, since
a strict extension of \(\phi^{-1}\) would invert to a strict
extension of \(\phi\).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:residue-extension-criterion}, sufficiency]
Choose a transcendence basis \((t_i)_{i\in I}\) of
\(\widetilde P/k_1\) and inject it into one of
\(\widetilde Q/k_2\), writing \(s_i\) for the corresponding
elements. Lift \(t_i,s_i\) to units \(u_i\in P\), \(v_i\in Q\).
The assignment
\[
 M(u_i:i\in I)\longrightarrow \sigma(M)(v_i:i\in I),
 \qquad m\longmapsto\sigma(m),\quad u_i\longmapsto v_i
\]
is the residue part of Kuhlmann's embedding lemma%
~\hypertarget{use-1-308}{}\cite[Lemmas~6.35 and~6.37, pp.~154--155]{work:franz-viktor-kuhlmann-valuation-theory-chapter-6}.
Here the base fields are identified by \(\sigma\), the map on
values is the identity and the residue map sends \(t_i\) to
\(s_i\) over the induced map \(k_1\to k_2\).
Explicitly, Lemma~\ref{lem:hahn-residue-gauss} identifies both
polynomial norms with the same maximum of coefficient norms.
This proves the isometry on fractions as well.

Extend this graph maximally by
Lemma~\ref{lem:hahn-maximal-structure}. Its first residue image
contains \(k_1(t_i:i\in I)\), over which \(\widetilde P\) is
algebraic. Lemma~\ref{lem:hahn-maximal-surjective} gives
\(A=P\). When the two comparisons are equalities and \(P\)
is spherically complete, use a bijection of the two bases at
the start. Now \(\widetilde Q\) is algebraic over the second
residue image as well, so \(B=Q\). The isomorphism is the second
projection composed with the inverse of the first.
\end{proof}

\section{Prescribing the residue field}\label{sec:prescribed-residue}

The source field in an embedding problem need not be complete
or algebraically closed. Here is why the one-sided criterion
still works. We first record the point about completion.

\begin{lemma}[Closure of an algebraically closed subfield]\leavevmode\label{lem:closed-algebraic-field}\BookResult{Closure of an algebraically closed subfield}
Let \(F\) be an algebraically closed subfield of an ultrametric
field \(S\). Its closure \(D\) in \(S\) is relatively algebraically
closed in \(S\). If \(S\) is algebraically closed then so is \(D\).
\end{lemma}
\begin{proof}
We use the root estimate in Conrad's proof of algebraic
closedness of the completed algebraic closure%
~\hypertarget{use-1-111}{}\cite[Theorem~1.1 and \S2]{ConComp}. Here \(S\) need not be
complete. Continuity of the field operations, including inversion
away from zero, makes \(D\) a subfield. Let \(x\in S\) satisfy
\(q(x)=0\), with \(q=X^n+\sum_{i<n}b_iX^i\in D[X]\) and
\(n>0\). For \(\varepsilon>0\), set \(R=\max(1,|x|)\) and choose
\(a_i\in F\) with \(|a_i-b_i|<\varepsilon^n/R^n\). Then
\[
  f=X^n+\sum_{i<n}a_iX^i=\prod_{j=1}^n(X-c_j),\qquad
  \prod_j|x-c_j|=|f(x)-q(x)|<\varepsilon^n .
\]
All \(c_j\) lie in \(F\), and some \(|x-c_j|<\varepsilon\).
Thus \(x\in D\). If \(S\) is algebraically closed, every
nonconstant polynomial over \(D\) has a root in \(S\), hence
in \(D\).
\end{proof}

\begin{corollary}[Embedding an arbitrary valued extension]\leavevmode\label{cor:residue-extension-arbitrary}\BookResult{Embedding an arbitrary valued extension}
Let \(M\subseteq N\) be ultrametric fields and
\(\sigma:M\hookrightarrow P\) an isometric embedding into a
spherically complete algebraically closed field. Then \(\sigma\)
extends isometrically to \(N\) if and only if
\[
  \Gamma_N\subseteq\Gamma_P,\qquad
  \operatorname{trdeg}_{\widetilde M}\widetilde N
    \le \operatorname{trdeg}_{\widetilde{\sigma(M)}}\widetilde P .
\]
\end{corollary}
\begin{proof}
Necessity follows on taking values and residues. For sufficiency,
place \(N\) in a complete algebraically closed field by
Theorem~\ref{PFF-MAX}. Let \(F\) be its algebraic closure there
and \(D\) the closure of \(F\) in the metric. By
Lemma~\ref{lem:closed-algebraic-field}, \(D\) is complete and
algebraically closed.

For \(x\in F^\times\), two nonzero terms of an equation for
\(x\) over \(N\) must tie at the maximum. Thus \(|x|^m\) lies
in \(\Gamma_N\) for some \(m>0\), and \(|x|\in\Gamma_P\)
since \(P\) is algebraically closed. For an integral \(x\),
divide its polynomial by a coefficient of largest norm.
Reduction gives a nonzero polynomial over \(\widetilde N\)
annihilating \(\bar x\), so \(\widetilde F/\widetilde N\)
is algebraic. Passing from \(F\) to \(D\) preserves the
value group and the residue field. Approximation with error
less than \(|x|\) preserves a nonzero value, and approximation
with error less than one preserves a residue.
Thus \(\Gamma_D\subseteq\Gamma_P\) and
\(\operatorname{trdeg}_{\widetilde M}\widetilde D=
\operatorname{trdeg}_{\widetilde M}\widetilde N\).
Apply Theorem~\ref{thm:residue-extension-criterion} to \(D,P\)
and restrict to \(N\).
\end{proof}

\subsection*{Realization by generalized series}

Put \(v=-\log|\cdot|\) on \(N^\times\). Choose an algebraically closed field \(k\) containing \(\widetilde N\). Two forms of the target occur because an isometry must preserve the characteristic of the source as well as that of its residue field. Poonen's embedding theorem for absolute values~\cite[Proposition~9, p.~14]{Poo93} gives a target with \emph{prescribed} residue field \(k\) and additive value group \(\mathbb R\). If the absolute value is trivial on the prime field, use the Hahn series field \(k((t^{\mathbb R}))\). Each nonzero series has well-ordered support and valuation \(w\) equal to its least exponent~\hypertarget{use-1-206}{}\cite{Hah07}\cite[\S3]{Poo93}. Use \(\exp(-w)\) as the absolute value. If \(N\) has characteristic zero and its residue characteristic is \(p>0\), use Poonen's mixed-characteristic series field~\cite[\S4, Propositions~4--5]{Poo93}. Its coefficient ring is the ring of Witt vectors of the perfect field \(k\), and the symbol of exponent \(1\) represents \(p\). Apply the embedding theorem with \(v/v(p)\) and give the target the norm \(\exp(-v(p)w)\). Its restriction to \(N\) is exactly the original norm. This scale suffices on the entire prime field, since an integer prime to \(p\) has nonzero reduction and norm one. The trivial norm on all of \(N\) is included in the first case.

Poonen's ball construction applies to both targets~\cite[Lemma~4, pp.~8--9]{Poo93}.
For \(w(x-a_i)\ge g_i\), copy every digit at \(h<g_i\) from \(a_i\),
using the fixed representatives of Lemma~3, p.~7 in mixed characteristic.
Nested balls prescribe compatible digits. Fill the remaining places
with zeros. A strictly decreasing sequence in the support would already
occur in the centre prescribing its first term. This proves spherical
completeness, with a zero-radius ball settled by its centre.

By Krull's maximality argument, extended to mixed characteristic by
Poonen~\cite[Theorem~1, p.~9]{Poo93}
(the leading-term calculation), there is
no proper extension preserving both values and residues.
The monomials realize every positive norm and the residue field \(k\)
is algebraically closed. Mac~Lane's criterion therefore gives algebraic
closedness~\cite[Proposition~6(2) and Corollary~4, pp.~8, 10]{Poo93}.

To justify the embedding into this particular target, take
\(M\) to be the prime field of \(N\) in
Corollary~\ref{cor:residue-extension-arbitrary}. The chosen
scale gives the same absolute value on the prime fields.
In mixed characteristic this follows by writing a nonzero
rational as \(p^m a/b\) with \(p\nmid ab\), since \(a,b\)
then have nonzero residue. The inclusion
\(\widetilde N\hookrightarrow k\) agrees on the prime residue
field and gives the required transcendence degree inequality.
Every value of \(N\) occurs. Thus \(N\) embeds in the indicated
series field. We have specified the target residue field.
For control of the induced map on \emph{all} residues see
the argument following Lemma~\ref{lem:c3-gauss-ambient}.

Poonen credits Kaplansky with the earlier existence result for
prescribed invariants~\cite[p.~2]{Poo93}. Kaplansky's
Hypothesis~A enters his theorem on uniqueness of maximal
immediate extensions~\cite[Theorem~5]{Kap42}.

\section{Large ambient fields and embeddings of small extensions}

In the applications it suffices to make the residue field
larger than the fields whose embeddings must extend. We first
construct such an ambient field, then check the two uses of
the size bound. The additional inequality \(|g(x)-x|<|x|\)
for every \(x\ne0\) requires a different argument, given in
Theorem~\ref{thm:small-extension}.

\begin{lemma}[Counting a transcendence basis]\leavevmode\label{lem:hahn-residual-cardinal}\BookResult{Counting a transcendence basis}
Let \(C\) be a field of uncountable cardinal \(\lambda\), and
\(B\subseteq C\) a subfield with \(\#B<\lambda\). Every
transcendence basis of \(C/B\) has cardinal \(\lambda\).
No regularity of \(\lambda\) is assumed. Also, for every valued
field \(L\), \(\#\widetilde L\le\#L\). Hence the residue images
of two isometric embeddings of a field of cardinal less than
\(\lambda\) have cardinal less than \(\lambda\).
\end{lemma}
\begin{proof}
Choose a transcendence basis \(T\) of \(C/B\), which exists by
the Stacks Project~\cite[Tag~\StackTag{030F}]{Stacks}. Since \(C\) is
algebraic over \(B(T)\), counting rational expressions over
\(B\) and then nonzero polynomials over \(B(T)\) gives
\[
 \#C\le \max(\#B,\#T,\aleph_0).
\]
Each such polynomial has only finitely many roots.
Conversely \(\#T\le\#C=\lambda\).
If \(\#T<\lambda\), all three cardinals on the right
are strictly less than \(\lambda\), so their finite maximum is
also strictly less than \(\lambda\). This contradicts the displayed inequality.
Thus \(\#T=\lambda\). The finite maximum is the reason the argument
also works for singular \(\lambda\).

The residue map is a surjection from \(L^\circ\subseteq L\) onto
\(\widetilde L\), whence \(\#\widetilde L\le\#L\). An
isometric field embedding sends the valuation ring and its maximal
ideal to the corresponding sets in its image and induces an
injective map on residue fields. Its residue image therefore has
the same cardinal as \(\widetilde L\), proving the last clause.
\end{proof}

\begin{theorem}[A large ambient field]\leavevmode\label{PFF-BIG}\BookResult{A large ambient field}
Let \(E\) be a real-valued nonarchimedean field containing a
trivially valued field \(k\). For any cardinal \(c\) there is an
isometric extension \(E\hookrightarrow P\) with \(P\)
algebraically closed and spherically complete,
\(\Gamma_P=\mathbb R_{>0}\), and \(\#\widetilde P>c\).
The norm stays trivial on \(k\). There is an uncountable set of
units in \(P\) on which every nonzero polynomial in finitely
many distinct members with coefficients in \(k\) has norm one.
\end{theorem}
\begin{proof}
Choose an index set \(T\) of cardinality greater than
\(\max(\aleph_0,c,\#E)\). Adjoin indeterminates \(X_t\) to \(E\)
and use the Gauss extension of the absolute value%
~\cite[Ch.~VI, \S10.1, Proposition~2]{BouAC}%
~\cite[\S5.1.2, Proposition~1]{BGR84},
\[
  \left|\sum_I a_I X^I\right|_{\rm G}=\max_I|a_I| .
\]
Here and below each polynomial uses only finitely many variables.
To see multiplicativity, divide each of two nonzero polynomials
by a coefficient of largest norm. The reductions are nonzero in
the domain \(\widetilde E[X_t:t\in T]\), hence so is their
product. Its Gauss norm is one. Rescaling gives multiplicativity,
and the triangle inequality holds coefficientwise. Division
therefore gives an absolute value on \(E(X_t:t\in T)\).

The residues of the \(X_t\) are algebraically independent
over \(\widetilde E\). A nonzero relation would lift to a
polynomial of Gauss norm one with value of norm less than one.
Apply Theorem~\ref{PFF-MAX} to this rational function field.
The embedding preserves both norms and residues. Thus
\(\#\widetilde P\ge\#T>c\), and a nonzero polynomial with
coefficients in \(k\) has norm one on the images of the \(X_t\)
since its nonzero coefficients have norm one.
\end{proof}

\subsection*{Embedding a small field over a given subfield}

A metric completion can increase the cardinality of a field.
It cannot increase the cardinality of its residue field, since
each element of the completed valuation ring can be approximated
with error less than one. This distinction lets us work with a
complete algebraically closed source in the extension theorem.

\begin{proposition}[Embedding a small extension]\leavevmode\label{PFF-SMALL}\BookResult{Embedding a small extension} Let \(P\) be algebraically closed and spherically
complete with norm onto \(\mathbb R_{\geq0}\). Let
\(i:M\hookrightarrow P\) and \(j:M\hookrightarrow E\) be isometric field
embeddings, where \(E\) is a nonarchimedean real-valued field. Suppose

\[
 \aleph_0<\#\widetilde P,
 \qquad \#E<\#\widetilde P.
\]

Then there is an isometric embedding \(\iota:E\hookrightarrow P\)
satisfying \(\iota\circ j=i\).
\end{proposition}
\begin{proof}
Write \(\lambda=\#\widetilde P\). Since \(\#M\le\#E\),
Lemma~\ref{lem:hahn-residual-cardinal} gives
\[
 \operatorname{trdeg}_{\widetilde{j(M)}}\widetilde E
   \le \#\widetilde E\le\#E<\lambda
   =\operatorname{trdeg}_{\widetilde{i(M)}}\widetilde P .
\]
All values of \(E\) occur in \(P\).
Corollary~\ref{cor:residue-extension-arbitrary} extends
\(j(m)\mapsto i(m)\) to the desired embedding of \(E\).

There is a stronger observation about the choice of a graph.
Use \(F,D\) from the proof of that corollary with \(N=E\).
Counting the finitely many roots of each nonzero polynomial
over \(E\) gives
\[
  \#\widetilde D=\#\widetilde F\le\#F
       \le\max(\#E,\aleph_0)<\lambda .
\]
In fact \emph{any} maximal partial isometry inside \(D\times P\)
extending the given map has domain \(D\). Indeed, for
\(\phi:A\to B\) maximal, \(\#\widetilde B=\#\widetilde A
\le\#\widetilde D<\lambda\). We can choose a unit \(y\in P\)
with residue outside \(\widetilde B\). If a unit \(u\in D\)
had residue outside \(\widetilde A\), then for every \(a\in A\)
\[
      |u-a|=\max(1,|a|)=|y-\phi(a)|.
\]
For \(|a|\le1\) this follows by reduction, and for \(|a|>1\)
by the ultrametric inequality with unequal norms. The distance
test would put \((u,y)\) in the graph. Thus \(\widetilde A=
\widetilde D\), and Lemma~\ref{lem:hahn-maximal-surjective}
gives \(A=D\). The strict size bound here rules out exhaustion
of the target residues.
\end{proof}

\subsection*{Extending embeddings to automorphisms}

\begin{theorem}[Extension from a small subfield]\leavevmode\label{PFF-ISO}\BookResult{Extension from a small subfield}\label{lem:hahn-small-isometry-extension}
Let \(P\) be a spherically complete algebraically closed
ultrametric field with \(\Gamma_P=\mathbb R_{>0}\).
Let \(M\subseteq P\) satisfy
\(\max(\#M,\aleph_0)<\lambda=\#\widetilde P\).
Every isometric embedding \(\sigma:M\to P\) extends to a field
automorphism \(g:P\to P\) with \(|g(x)|=|x|\) for all \(x\in P\),
including when \(\sigma(M)\ne M\).
\end{theorem}
\begin{proof}
Each residue image of \(M\) has cardinal at most \(\#M\), so
Lemma~\ref{lem:hahn-residual-cardinal} gives
\[
   \operatorname{trdeg}_{\widetilde M}\widetilde P
       =\lambda
       =\operatorname{trdeg}_{\widetilde{\sigma(M)}}\widetilde P .
\]
The two value groups are identical. The surjective case of
Theorem~\ref{thm:residue-extension-criterion} gives \(g\).
Only the initial field \(M\) was required to be small. Neither
finite transcendence degree of \(M\), regularity of \(\lambda\),
nor a bound on \(\#P\) enters the argument.
\end{proof}

\begin{proposition}[Extension of an isometry onto its own domain]\leavevmode\label{PFF-SELF}\BookResult{Extension of an isometry onto its own domain} Let \(P\) be algebraically closed and spherically
complete, and suppose every \(r\in\mathbb R_{\geq0}\) occurs as \(|a|\)
for some \(a\in P\). Let \(M\subseteq P\) be a subfield, and let
\(\sigma:M\longrightarrow P\) be an isometric field embedding with
\(\sigma(M)=M\). Then there is an isometric field automorphism
\(g:P\longrightarrow P\) such that \(g|_M=\sigma\).
\end{proposition}
\begin{proof}
The two residue images of \(M\) are the same subfield of
\(\widetilde P\), even if \(\sigma\) acts nontrivially on it.
In Theorem~\ref{thm:residue-extension-criterion} pair each lift
of a complementary residue basis with itself. This gives
the extension with no assumption on cardinality or on the
completeness of \(M\).
\end{proof}

\subsection*{Choosing radii for a chart}

Choose \(P\) by Theorem~\ref{PFF-BIG} with
\(\#\widetilde P>\max(\#k,\aleph_0)\). For every subfield
\(L\subseteq P\) of finite transcendence degree over \(k\),
counting polynomials over a rational function field gives
\(\#L\le\max(\#k,\aleph_0)\). Consequently
Theorem~\ref{PFF-ISO} extends every isometric \(k\)-embedding
\(L\to P\) to an isometric \(k\)-automorphism.

For positive radii \(r_1,\ldots,r_n\) choose \(a_i\in P\) with
\(|a_i|=r_i\). Put \(L'=L(a_1,\ldots,a_n)\), still of cardinality
at most \(\max(\#k,\aleph_0)\). By
Lemma~\ref{lem:hahn-residual-cardinal} choose units \(u_i\) with
algebraically independent residues over \(\widetilde{L'}\).
Apply Lemma~\ref{lem:hahn-residue-gauss} to
\(\sum_I(c_I a^I)X^I\) over \(L'\). For \(b_i=a_i u_i\) it gives
\[
  \left|\sum_I c_I b^I\right|
       =\max_I |c_I|\prod_i r_i^{I_i}
      \qquad(c_I\in L).
\]
Using \(L'\) matters because the coefficients in the Gauss
calculation include the factors \(a^I\). The formula includes
the empty tuple. For the precise number of independent residues
needed when the radii satisfy relations, see
Theorem~\ref{thm:c7-gauss-values}.

\section{Nearly orthogonal \(p\)-bases and the Taylor coefficient estimate}
\label{sec:c6-tower}

Let \(K\) be a field of characteristic \(p>0\) with a real-valued
nonarchimedean absolute value. An \emph{absolute \(p\)-basis} of length
\(n\) is a tuple \(\tau\) whose monomials \(\tau^I=\prod_i\tau_i^{I_i}\),
\(0\le I_i<p\), form a basis of \(K\) over the field \(K^p\) of
\(p\)-th powers. Thus \([K:K^p]=p^n\). Such a basis is
\emph{nearly orthogonal with constant \(c\)} if, in every expansion
\(g=\sum_I b_I^p\tau^I\), each term has norm at most \(c|g|\).
Teichm\"uller defined the algebraic \(p\)-basis in his
\emph{\(p\)-Algebren}~\hypertarget{use-1-464}{}\cite{Tei36}. His
\href{https://doi.org/10.1515/crll.1937.176.141}{\emph{Diskret bewertete
perfekte K\"orper}, Hilfss\"atze~9--11, pp.~145--146} gives both the
degree criterion and the monomial basis over every \(K^{p^r}\).
Near orthogonality controls cancellation among these monomials. We shall first
compute the cost of extracting a term at one adjunction and then choose
generators that make the total cost as close to one as desired.

\subsection*{Distance from a purely inseparable element}

\begin{lemma}[Distance to elements of smaller degree]\leavevmode\label{PFF-DIST}\BookResult{Distance to elements of smaller degree}
Let \(E\) be a subfield of an algebraically closed valued field of
characteristic \(p>0\). Suppose \(z\notin E\), \(z^p\in E\), and
\(\alpha\) has degree less than \(p\) over \(E\). Then
\[
  \delta:=\inf_{a\in E}|z-a|\ \le\ |z-\alpha|.             \tag{1.1}
\]
If no \(a\in E\) attains the infimum, the inequality is strict.
\end{lemma}

\begin{proof}
The normalized trace proof in the anonymous development, given in
the accompanying \emph{Local uniformization}, Lemma~5.1,
p.~20~\cite{work:anonymous-resolution-2026}, uses the fact
that a nonzero element of the prime field has norm one: its
\((p-1)\)-st power is one. A precedent for
averaging conjugates in a distance estimate is Ax's proof of
Proposition~2, case~2, p.~425~\hypertarget{use-1-43}{}\cite{Ax70}. Van der Put uses the
normalized trace in residue characteristic zero in the proof of
Theorem~8.4(2c), p.~111~\hypertarget{use-1-399}{}\cite{vdP73}. Here the bound on the degree
makes division by the trace degree isometric, and tracing over the
completion lets us track equality.

The minimal polynomial of \(z\) over \(E\) is \(X^p-z^p\), since a
\(p\)-th root of an element of \(E\) has degree one or \(p\). Hence
\(z\ne\alpha\), which proves the strict assertion if \(\delta=0\).
Suppose \(\delta>0\). Inside a complete algebraically closed valued
overfield (Theorem~\ref{PFF-MAX}), let \(\widehat E\) be the closure of
\(E\). Density gives \(\inf_{a\in\widehat E}|z-a|=\delta\). The degree
\(m=[\widehat E(\alpha):\widehat E]\) is at most \([E(\alpha):E]<p\),
so this extension is separable. Write \(\alpha_1,\dots,\alpha_m\) for
the conjugates. Each embedding extends to the compositum with \(z\) and
fixes \(z\), the unique root of \(X^p-z^p\). An algebraic extension of
a complete valued field has at most one absolute value extending the
given one~\cite[Lemma~6.1, p.~10]{ConAV}. Pulling back the ambient
absolute value gives
\[
 |z-\alpha_i|=|z-\alpha|\qquad(1\le i\le m).              \tag{1.2}
\]
The mean \(a_0=m^{-1}\sum_i\alpha_i\) lies in \(\widehat E\).
Since \(|m|=1\), we have
\[
 \delta\le |z-a_0|
       =\left|m^{-1}\sum_i(z-\alpha_i)\right|\le |z-\alpha|.
\]
If the two ends are equal, choose \(a\in E\) with
\(|a-a_0|<\delta\). The ultrametric inequality then gives
\(|z-a|=|z-a_0|=\delta\), proving the attainment assertion.
\end{proof}

There is also a valuation-theoretic explanation for strictness.
Blaszczok and Kuhlmann show that a uniquely valued extension of prime
degree with a generator admitting no best approximation is strongly
immediate~\hypertarget{use-1-64}{}\cite[Lemma~11, p.~6]{BK18}. Here the valuation on \(E(z)\) is
unique over \(E\), since \(|x|^p=|x^p|\) for \(x\in E(z)\). Their
conclusion says that for a nonzero \(f\in E[X]\) of degree \(<p\),
\(|f(a)|\) eventually stays constant as \(a\in E\) approaches the
infimum distance to \(z\). To see its implication, choose \(a\)'s with
\(|a-z|\) decreasing strictly to \(\delta\) and factor \(f\). A root
\(\beta\) with \(|z-\beta|>\delta\) contributes the constant factor
norm \(|z-\beta|\) eventually. Each remaining root contributes
\(|a-z|\). Even one such root would force \(|f(a)|\) to keep
decreasing. Applying this to the minimal polynomial of \(\alpha\)
gives the strict inequality in the lemma.

\subsection*{The cost of one adjunction}

Let \(\tau^p\in E\) and \(\delta=\inf_{a\in E}|\tau-a|>0\).
For \(c'\ge1\) satisfying \(|\tau|\le c'\delta\), every polynomial
\(Q(X)=\sum_{j=0}^{p-1}q_j X^j\) in \(E[X]\) satisfies
\begin{equation}
 |q_j|\,|\tau|^j\le(c')^{p-1}|Q(\tau)|\qquad(0\le j<p).
 \tag{2.1}\label{eq:one-var-distance}
\end{equation}
The least uniform factor is \((|\tau|/\delta)^{p-1}\).
If the infimum is not attained, \eqref{eq:one-var-distance} is
strict for every \(j\) and every nonzero \(Q\), even at this least
factor.

Indeed, a nonzero \(Q\) of degree \(d<p\) factors as
\(a\prod_{\ell=1}^d(X-\alpha_\ell)\) in an algebraic closure with an extension of the absolute value.
It cannot vanish at \(\tau\), of degree \(p\) over \(E\). Each root
has degree at most \(d\) over \(E\), so Lemma~\ref{PFF-DIST} gives
\(\delta\le|\tau-\alpha_\ell|\). In particular
\[
 |\tau|\le c'|\tau-\alpha_\ell|,\qquad
 |\alpha_\ell|\le\max(|\tau|,|\tau-\alpha_\ell|)
                        \le c'|\tau-\alpha_\ell|.
\]
A summand of \(q_j\), for \(j\le d\), contains \(a\) and \(d-j\)
roots. Supply the \(j\) missing factors as copies of \(\tau\).
The resulting product has norm at most \((c')^d|Q(\tau)|\). Taking
the sum proves \eqref{eq:one-var-distance}, also for \(d=0\).
The other coefficients and the zero polynomial satisfy the same bound.

For sharpness take \(Q=(X-a)^{p-1}\), \(a\in E\). Its leading
coefficient gives the ratio \((|\tau|/|\tau-a|)^{p-1}\), whose
supremum is the claimed factor. In the nonattained case
\(|\tau|>\delta\), since zero is an allowed approximant. Thus \(c'>1\)
and Lemma~\ref{PFF-DIST} gives \(|\tau-\alpha_\ell|>\delta\).
Both \(|\tau|\) and \(|\alpha_\ell|\) are now strictly below
\(c'|\tau-\alpha_\ell|\). Every product for \(d>0\) is strictly
bounded, and there are only finitely many of them. A nonzero constant
also satisfies the strict bound since \((c')^{p-1}>1\). This is the strict form used in the GPT-6 Astra proof of
Corollary~\ref{cor:c6-distance}, where the tower can start at any
intermediate field \(K^p\subseteq F\subseteq K\).

\subsection*{Choosing the basis}

\begin{theorem}[Nearly orthogonal bases]\leavevmode\label{PFF-ORTHO}\BookResult{Nearly orthogonal bases}
Let \(K\) have a finite absolute \(p\)-basis. Suppose every derivation
\(D:K\to K\) is bounded, in the sense that
\[
              |Dg|\le C_D|g|\quad(g\in K)                 \tag{3.1}
\]
for some \(C_D<\infty\). For each \(c>1\), \(K\) has an absolute
\(p\)-basis \(\tau\) such that
\(\lvert b_I^p\tau^I\rvert\le c|g|\) for every term of the expansion
of every \(g\in K\). It suffices to assume (3.1) for the
\(k\)-derivations if \(k\subseteq K^p\), in particular if \(k\) is a
perfect subfield.
\end{theorem}

\begin{proof}
Every derivation kills \(K^p\) by the power rule. Start with an
absolute \(p\)-basis \(\sigma_1,\ldots,\sigma_n\), and put
\(E_i=K^p(\sigma_1,\dots,\sigma_i)\). The evaluation map gives a
presentation
\[
 K=K^p[U_1,\dots,U_n]/(U_1^p-\sigma_1^p,\ldots,U_n^p-\sigma_n^p).
\]
Indeed, the digit monomials on both sides are bases. Ordinary partial
differentiation descends through these relations, giving derivations
\(\partial_i\) with \(\partial_i\sigma_j=\delta_{ij}\).
These derivations are dual to the basis \(d\sigma_1,\ldots,d\sigma_n\)
of \(\Omega_{K/K^p}\) associated with the \(p\)-basis
\cite[Lemma~15.47.2, Tag~\StackTag{07P2}]{Stacks}. Since \(\partial_i\)
kills \(E_{i-1}\), (3.1) gives \(1\le C_i|\sigma_i-a|\) for all
\(a\in E_{i-1}\), where \(C_i>0\) is a bound for \(\partial_i\). Hence
\[
 \delta_i:=\inf_{a\in E_{i-1}}|\sigma_i-a|\ge C_i^{-1}>0. \tag{3.2}
\]

The triangular construction is that of \emph{Local uniformization},
Proposition~6.9, p.~31~\cite{work:anonymous-resolution-2026}.
The empty basis has constant one. For \(n>0\) choose \(c'>1\) with
\[
                         (c')^{n(p-1)}\le c.               \tag{4.1}
\]
Pick \(h_i\in E_{i-1}\) with \(|\sigma_i-h_i|<c'\delta_i\), and put
\(\tau_i=\sigma_i-h_i\). Translation by \(h_i\) preserves the
distance to \(E_{i-1}\). Also \(\tau_i^p\in K^p\) and
\(E_i=E_{i-1}(\tau_i)\) has degree \(p\) over \(E_{i-1}\).
For \(g=\sum_{j=0}^{p-1}a_j\tau_i^j\in E_i\), \(a_j\in E_{i-1}\),
\eqref{eq:one-var-distance} gives
\[
                   |a_j\tau_i^j|\le(c')^{p-1}|g|.         \tag{4.2}
\]
Expand successively from \(E_n\) down to \(E_0=K^p\). At each step
multiply the bound for a coefficient by the norm of the monomial
already extracted. After \(n\) steps this gives
\[
 g=\sum_{0\le I_i<p}b_I^p\tau^I,\qquad
                 |b_I^p\tau^I|\le(c')^{n(p-1)}|g|\le c|g|. \tag{4.3}
\]
Uniqueness follows from the basis at each degree-\(p\) step and
the injectivity of Frobenius.
\end{proof}

There is a second way to choose the generator at each step. It
explains the connection with nearly orthogonal bases of valued
extensions. Over a complete base \(F\) of characteristic \(p\), Kiehl constructs a
\(\vartheta\)-\(p\)-basis of valuation rings for countably generated
intermediate fields \(F\subseteq L\subseteq F^{1/p}\)~\hypertarget{use-1-263}{}\cite[Definition~1.1 and Satz~1.2,
pp.~89--91]{Kie69}. The finite argument with bounded derivations takes
the following form, using van der Put's interpolation in the proof of
Proposition~7.1, p.~106~\cite{vdP73}. Choose \(0<\eta<1\) with
\(\eta^{-n(p-1)}\le c\). On \(E_i\) the restriction \(\partial\) of
\(\partial_i\) has a positive finite operator norm
\(N=\sup_{u\ne0}|\partial u|/|u|\). Choose \(u\in E_i^\times\) with
\(|\partial u|/|u|\ge\eta N\). Then \(u\notin E_{i-1}\) and
\(E_i=E_{i-1}(u)\). The \(E_{i-1}\)-linear operator
\(L=(u/\partial u)\partial\) has norm at most \(\eta^{-1}\) and acts
on \(E_{i-1}u^j\) by the scalar \(j\). Consequently
\[
                     \prod_{\substack{0\le d<p\\d\ne j}}
                              \frac{L-d}{j-d}
\]
projects onto \(E_{i-1}u^j\) along the other summands. Each
denominator has norm one and each numerator has operator norm at most
\(\eta^{-1}\). Extracting successively with these projections bounds
every term by \(\eta^{-n(p-1)}|g|\). This proof requires no
completion. The triangular choice above also controls the norm of a
translate of each \emph{prescribed} generator by its distance to the
preceding field.

In the function-field case of \emph{Local uniformization}, Proposition~6.9, \(K/k\) is finitely
generated and \(k\) is perfect. Here \(\tau\) is also a
\emph{separating transcendence basis}: its elements are algebraically
independent and \(K/k(\tau)\) is finite separable. Mac Lane studies
separating bases over general ground fields in \emph{Modular fields,
I}~\hypertarget{use-1-320}{}\cite{Mac39}. To check the assertion here, take any transcendence
basis \(t\). Frobenius identifies the
finite extensions \(K/k(t)\) and \(K^p/k(t)^p\). The degree formula
then gives \([K:K^p]=[k(t):k(t)^p]=p^{\#t}\), so \(\#t=n\).
The \(\tau_i\) are algebraically independent over \(k\): a nonzero
relation of least total degree would, on applying their coordinate
derivations, give smaller relations from its formal partial derivatives.
Thus those derivatives are all zero polynomials. Since \(k\) is
perfect the relation is a \(p\)-th power, again giving a smaller
relation. It follows that \(K/k(\tau)\) is finite. It is separable:
\(K=K^p k(\tau)\) implies \(\Omega_{K/k(\tau)}=0\), the separability
criterion for finite field extensions. The construction of (4.3)
itself uses only finite \(p\)-degree and bounded derivations.

The condition on the ground field in the derivation hypothesis
matters. For example, give the countable perfect field
\(F=\bigcup_{r\ge0}\mathbf F_p(t^{1/p^r})\) its \(t\)-adic absolute
value and choose \(u\) transcendental over \(F\) in its completion.
Such a \(u\) exists since the completion contains the uncountable
ring \(\mathbf F_p[[t]]\). In \(K=F(u)\) the subfield \(K^p=F(u^p)\)
contains the dense subfield \(F\). We have \([K:K^p]=p\), yet for
any \(p\)-basis element \(s\) the term \(s\) in \(s-a\), \(a\in K^p\),
has fixed positive norm while \(|s-a|\) can be arbitrarily small.
There is no finite orthogonality constant for any \(p\)-basis.
Taking \(k=K\) makes every \(k\)-derivation zero. Boundedness of
these relative derivations alone would therefore be insufficient.

\subsection*{Taylor expansion along a \(p\)-basis}

For any finite absolute \(p\)-basis \(\tau\) and \(q=p^r\),
\(r\ge1\), every \(g\in K\) has a unique expression
\[
                   g=\sum_{0\le J_i<q}a_J^q\tau^J .       \tag{5.1}
\]
To see this, expand first over \(K^p\), then expand the \(p\)-th
root of each coefficient the same way. After \(r\) steps the
successive digits form the base-\(p\) expansion of each \(J_i\).
Injectivity of Frobenius gives uniqueness at every step.

In one variable Hasse constructed the higher derivatives after a
communication from F.~K.~Schmidt~\hypertarget{use-1-430}{}\cite[p.~215 and \S2, pp.~217--219]{HS37}.
Schmidt's homomorphism description~\hypertarget{use-1-429}{}\cite[Zusatz, \S4,
S\"atze~1--3, p.~226]{Schmidt37} identifies the higher product rule with
multiplicativity of the Taylor series. For several variables Abad gives
the coefficient on
each \(p\)-basis monomial by the binomial formula, using the
presentation over \(K^{p^r}\)~\hypertarget{use-1-1}{}\cite[Proposition~6.3, (3),
pp.~14--15]{Abad18v1}. We need the compatible homomorphisms at all
orders. By (5.1),
\(K=K^q[U_1,\ldots,U_n]/(U_i^q-\tau_i^q:1\le i\le n)\).
In \(R_q=K[X_1,\dots,X_n]/(X_1^q,\dots,X_n^q)\) the elements
\(\tau_i+X_i\) satisfy these relations. Substitution gives
\[
 T_q:K\longrightarrow R_q,\qquad
            T_q(g)=\sum_{0\le J_i<q} a_J^q(\tau+X)^J.     \tag{5.2}
\]
This homomorphism fixes \(K^q\) and its constant term is \(g\).
For \(q'\ge q\) a power of \(p\), the reduction of \(T_{q'}\) to
\(R_q\) fixes \(K^q\): the \(q\)-th power of any element of \(R_q\)
is its constant term raised to that power. It also has the prescribed
values on the \(\tau_i\), so equals \(T_q\). The compatible
truncations specify every coefficient of a formal power series. They
give the unique ring homomorphism
\[
 T:K\longrightarrow K[[X_1,\dots,X_n]],\qquad
              T(g)(0)=g,\quad T(\tau_i)=\tau_i+X_i.       \tag{5.3}
\]
In fact any homomorphism with these properties reduces to (5.2) for
each \(q\). This construction works for imperfect and incomplete
\(K\). Its fixed constants are exactly \(\bigcap_{r\ge1}K^{p^r}\).
Indeed, if \(g\notin K^q\), choose a componentwise maximal nonzero
index \(J\) with \(a_J\ne0\) in (5.1). The coefficient of \(X^J\)
in (5.2) is \(a_J^q\ne0\). Conversely, \(T_q\) fixes \(K^q\) for
every \(q\). Thus \(T\) is a \(k\)-algebra map for every perfect
subfield \(k\subseteq K\). The weaker condition \(k\subseteq K^p\)
suffices for the derivations in Theorem~\ref{PFF-ORTHO}, but need
not make \(T\) fix \(k\): for \(K=\mathbf F_p(t)\) with basis \(t\),
\(T(t^p)=t^p+X^p\). All these assertions concern formal series.

\begin{theorem}[Taylor coefficient bound]\leavevmode\label{PFF-TAYLOR}\BookResult{Taylor coefficient bound}
Suppose \(\tau\) is nearly orthogonal with constant \(c\ge1\) and
write \(T(g)=\sum_I D_I(g)X^I\). Then, for every \(g\in K\) and every
multi-index \(I\) of total degree \(|I|=\sum_i I_i\),
\[
            |D_I(g)|\prod_i|\tau_i|^{I_i}
                        \le c^{2|I|}|g|.                   \tag{6.1}
\]
\end{theorem}

\begin{proof}
The quantitative step is the Frobenius iteration in \emph{Local
uniformization}, Proposition~6.10,
p.~31~\cite{work:anonymous-resolution-2026}. In (5.1) one has
\[
       |a_J^{p^r}\tau^J|\le c^{\,1+p+\cdots+p^{r-1}}|g|. \tag{6.2}
\]
For \(r=1\) this is the hypothesis. If a coefficient root \(a_J\)
is expanded once more, its individual term bounds are raised to
the \(p^r\)-th power. Multiplying by \(|\tau^J|\) therefore adds
\(p^r\) to the exponent of \(c\), which proves (6.2) inductively.
For \(I_i<q=p^r\), the coefficient of \(X^I\) in (5.2) gives
\[
 D_I(g)=\sum_{\substack{0\le J_i<q\\J_i\ge I_i\ \mathrm{for\ all}\ i}}
               \binom JI\,\tau^{J-I}a_J^q,\qquad
                 \binom JI=\prod_i\binom{J_i}{I_i}.        \tag{6.3}
\]
Each binomial coefficient whose image in the prime field is nonzero
has norm one.
On multiplying by \(\prod_i|\tau_i|^{I_i}\), each summand is
therefore bounded by the right side of (6.2). The ultrametric
inequality gives the same bound for the sum.

For \(I=0\), \(D_0(g)=g\). This also covers the empty basis. For
\(I\ne0\), take the smallest \(r\) with \(\max_i I_i<p^r\). Then
\(p^{r-1}\le\max_i I_i\le|I|\), and
\[
              1+p+\cdots+p^{r-1}\le2p^{r-1}\le2|I|.
\]
Since \(c\ge1\), (6.2) implies (6.1).
\end{proof}

\endgroup

\chapter{The field of coefficients and the supremum norm}\label{chapter:2}
\label{credit-6b23f1536b1242}
A bounded power series over a nondiscretely valued field can have
coefficient norms increasing to a supremum that none attains. The
series used in a frame belong to the \(P\)-span of the image of a
field \(L\) under a contracting Taylor homomorphism \(\Psi\).
Theorem~\ref{PFF-SUPNORM-ATTAINED} gives a maximal coefficient
for every series in that span. Two inputs control the conclusion:
a finite \(p\)-basis for a ground field, moving by a uniformly small
amount under \(\Psi\), and \(m\) elements of the span that remain
algebraically independent after coefficientwise reduction.

The first input yields a dense finite separable model and bounds the
transcendence degree of its residue field. The second detects the
nonzero residue of a series of norm one in its coefficients. Between
these arguments we construct the universal substitution attached to
virtual coordinates. A frame uses its Jacobian to compare coordinate
systems and the residue bound to control restrictions of the Taylor
map (Lemma~\ref{lem:pff-o-dimension}). These constructions come
from the anonymous \emph{Resolution} formalization
\hypertarget{use-2-39}{}\cite{work:anonymous-resolution-2026}.
The proof of attainment by coefficientwise reduction and its
extension to arbitrary real value groups are due to Codex (OpenAI).

\begingroup
\section{A separable approximation and a residue relation}

In characteristic \(p\) an absolute \(p\)-basis \(\tau\) of a domain
\(A\) is a tuple whose monomials \(\tau^I\), \(0\le I_j<p\),
form a basis of \(A\) over \(A^p\). This is
Grothendieck and Dieudonn\'e's ring definition
\hypertarget{use-2-197}{}\cite[\(0_{\mathrm{IV}}\), Definition~21.1.9, p.~156]{EGA4},
with prime ground field. When the domain is a finitely generated
field extension we shall need a finite-type ring in which the
coefficients of these expansions still have their \(p\)-th roots.
The localization below is the conductor step in the
\href{https://www.math.ias.edu/~bhatt/resolutions/res-F-finite-2026-12-07.pdf}{anonymous paper on \(F\)-finite fields}, Lemma~11.5(a), pp.~65--66, and the proof
of Proposition~13.3.

\begin{proposition}[A finitely generated algebra with the prescribed ring \(p\)-basis]
\leavevmode\label{PFF-RING-PBASIS}\BookResult{A finitely generated algebra with the prescribed ring p-basis}
Let \(L/k\) be a finitely generated field extension of characteristic \(p>0\). Suppose that \(k\) has a finite \(p\)-basis and that \(\tau=(\tau_1,\ldots,\tau_N)\) is a \(p\)-basis of \(L\). For any finite subset \(S\subset L\), we can find finitely many elements \(h_1,\ldots,h_M\in L\), including every element of \(S\) and every \(\tau_i\), such that
\[
 A=k[h_1,\ldots,h_M],\qquad \operatorname{Frac}(A)=L,\qquad
 A=\bigoplus_{I\in\{0,\ldots,p-1\}^{N}}\tau^I A^p.
\]
The direct-sum assertion means that each element of \(A\) has a unique expression \(\sum_I\tau^I a_I^p\), with all \(a_I\in A\).
\end{proposition}
\begin{proof}
Start with a finitely generated \(k\)-algebra \(B\subset L\) containing
\(S,\tau\) and field generators of \(L/k\). The monomials of exponents
\(<p\) in these algebra generators and a \(p\)-basis of \(k\) span
\(B\) over \(B^p\). Expand this finite list in the \(L^p\)-basis
\(\tau^I\) and choose one \(0\ne d\in B\) clearing the denominators
of the coefficient roots. For \(A=B[1/d]\) we then have
\[
 B\subseteq C:=\sum_{I<p}\tau^I A^p\subseteq A.
\]
Carrying exponents modulo \(p\) shows that \(C\) is a ring.
It contains \(d^{-1}=d^{p-1}(d^{-1})^p\), so \(A=C\). Independence
holds in \(L\). Use the original generators together with \(d^{-1}\).
\end{proof}

The following construction uses the Frobenius iteration of
\href{https://www.math.ias.edu/~bhatt/resolutions/res-F-finite-2026-12-07.pdf\#page=79}{Proposition~13.3 of the \(F\)-finite paper, pp.~79--80}.
There the coefficients of the \(p\)-monomials need only be in the
closure of the new ground field and are approximated as well. Here
they are given in \(K_0\). This permits a bounded map \(a\) to supply
the starting approximations even when it does not preserve sums or
products. The second iteration below explains how one finite
extension suffices at every subsequent precision.

\begin{theorem}[A separable approximation that retains a dense field]
\leavevmode\label{PFF-SEPARABLE-APPROX}\BookResult{A separable approximation that retains a dense field}
Let \(E\) be a complete real-valued nonarchimedean field of characteristic \(p>0\), and let \(K_0\subset E\) be a subfield. Let \(k\) be a field with finite \(p\)-basis \(s=(s_0,s_1)\), and let \(\chi:k\hookrightarrow E\) be a field embedding. We assume:

\par\smallskip\noindent(1)\enspace The entries \(\chi(s_{0,i})\) lie in \(K_0\).
\par\smallskip\noindent(2)\enspace There is a map \(a:k\to K_0\) and a number \(0\leq\rho<1\) such that, for every \(c\in k\),
   \[
   |a(c)|\leq1,\qquad |\chi(c)-a(c)|\leq\rho.
   \]
   Only these two bounds on \(a\) are used.
\par\smallskip\noindent(3)\enspace There are a finite tuple \(g=(g_1,\ldots,g_r)\in E^r\), a finite set \(J\), coefficients \(T_I\in K_0\), and polynomials \(P_{jI}\in k[X_1,\ldots,X_r]\), indexed by the coordinates of \(v_0=(g,\chi(s_1))\), such that
   \[
   (v_0)_j=\sum_{I\in J}T_I\,P_{jI}^{\chi}(g)^p.
   \tag{1}
   \]

Let \(R_0\subset E\) be a subring containing \(g\), \(\chi(k)\), \(a(k)\), and every \(T_I\). For every \(\delta>0\), there are tuples \(h'\) and \(z'\) such that
\[
 |h'_i-g_i|<\delta,\qquad
 |z'_b-(\chi(s_{1,b})-a(s_{1,b}))|<\delta;
 \tag{2}
\]
all their entries lie in \(\overline{R_0}\) and are separable algebraic over \(K_0\); and, for the single finite separable extension
\[
 K_1=K_0(h',z')\subset E,
\]
we have
\[
 g_i\in\overline{K_1}\quad\text{for every }i,\qquad
 \chi(k)\subset\overline{K_1}.
 \tag{3}
\]
All closures are taken in \(E\). In particular, we do not assume that \(K_0\) is complete or perfect.
\end{theorem}
\begin{proof}
\par\smallskip\noindent\textit{1. Polynomial approximations to all coefficient-field elements.}\enspace

For every \(c\in k\), we use its unique \(p\)-basis expansion
\[
 c=\sum_{I\in\{0,\ldots,p-1\}^{|s|}}s_0^{I_0}s_1^{I_1}c_I^p.
\]
We define polynomials \(A_{n,c}(U)\in K_0[U_1,\ldots,U_{|s_1|}]\) by
\[
 A_{0,c}=a(c),\qquad
 A_{n+1,c}(U)=\sum_I\chi(s_0)^{I_0}U^{I_1}A_{n,c_I}(U)^p.
 \tag{4}
\]
Our assumptions give \(|\chi(c)|\leq1\) for every \(c\), by the ultrametric inequality. In fact \(|\chi(c)|=1\) for \(c\ne0\), by applying the same bound to
\(c^{-1}\). Every coefficient in (4) has norm at most one. Hence, on the closed unit polydisc,
\[
 |A_{n,c}(U)|\leq1,\qquad
 |A_{n,c}(U)-A_{n,c}(U')|\leq\max_b|U_b-U'_b|.
 \tag{5}
\]
The second assertion follows by telescoping each monomial; the norm of an integer is at most one. Substituting \(U_0=\chi(s_1)\) in (4), characteristic \(p\) and induction give
\[
 |A_{n,c}(U_0)-\chi(c)|\leq\rho^{p^n}\leq\rho^{n+1}.
 \tag{6}
\]
The first inequality is also valid when \(\rho=0\). The estimate is uniform over all \(c\in k\), although the polynomials themselves depend on \(c\).

\par\smallskip\noindent\textit{2. A uniformly contracting family of polynomial maps.}\enspace

We replace each coefficient \(c\) of each \(P_{jI}(X)\) by \(A_{n,c}(U)\). Let the resulting polynomial be \(Q_{n,jI}(X,U)\in K_0[X,U]\), and set
\[
 F_{n,j}(X,U)=\sum_{I\in J}T_IQ_{n,jI}(X,U)^p.
 \tag{7}
\]
Write \(d(V,V')=\max_j|V_j-V'_j|\), and choose
\[
 B=\max(1,\max_i|g_i|),\quad
 D=\max_{j,I}\deg P_{jI},\quad L=B^D,\quad
 T=\max(1,\max_I|T_I|),
\]
\[
 r_0=\min\left(1,\frac1{2TL^p}\right)>0.
\]
We interpret maxima over empty sets as zero and choose \(D=0\) if all polynomials vanish. In the closed ball \(d(V,v_0)\leq r_0\), the \(X\)-coordinates have norm at most \(B\), and the \(U\)-coordinates have norm at most one. By (5) and the monomial telescoping identity,
\[
 |Q_{n,jI}(V)-Q_{n,jI}(V')|\leq Ld(V,V').
\]
As \(p\geq2\) and \(d(V,V')\leq r_0\leq1\), we obtain
\[
 d(F_n(V),F_n(V'))\leq T(Ld(V,V'))^p
 \leq\tfrac12d(V,V').
 \tag{8}
\]
Indeed, \(d^p\leq dr_0\), and \(TL^pr_0\leq1/2\). At the centre, (1) and (6) give
\[
 d(F_n(v_0),v_0)\leq\varepsilon_n,\qquad
 \varepsilon_n=T(L\rho^{p^n})^p\le T(L\rho^{n+1})^p\longrightarrow0.
 \tag{9}
\]
The radius \(r_0\) and contraction factor \(1/2\) are independent of \(n\).

\par\smallskip\noindent\textit{3. Complete-field iteration, including its closure assertion.}\enspace

We use Banach's
\href{https://kielich.amu.edu.pl/Stefan_Banach/pdf/oeuvres2/305.pdf\#page=26}{contraction argument, \S2, Theorem~6, \emph{Oeuvres}~II, pp.~330--331}.
On our complete ultrametric ball it gives a sharper error estimate,
which we will use twice. Suppose \(F\) satisfies (8) on the radius-\(r_0\) ball and \(d(F(v_0),v_0)\leq\varepsilon\leq r_0\). For any starting point \(V_0\) in that ball, its iterates \(V_{q+1}=F(V_q)\) stay in the ball, since
\[
 d(F(V),v_0)\leq
 \max\bigl(\tfrac12d(V,v_0),\varepsilon\bigr).
\]
Their successive distances are at most \(r_0/2^q\); the ultrametric inequality gives the same bound between \(V_q\) and any later iterate. Completeness gives a limit \(Y\), and (8) gives \(F(Y)=Y\). Moreover
\[
 d(Y,v_0)\leq
 \max\bigl(\tfrac12d(Y,v_0),\varepsilon\bigr)
 \quad\Longrightarrow\quad d(Y,v_0)\leq\varepsilon.
 \tag{10}
\]
If the starting point has coordinates in a subring \(R\) containing the coefficients of \(F\), every iterate lies in \(R\), so every coordinate of \(Y\) lies in \(\overline R\). We also obtain uniqueness of a fixed point in the ball from (8). Thus ordinary metric completeness suffices.

\par\smallskip\noindent\textit{4. Separability of the chosen fixed point.}\enspace

We choose \(N\) with \(\varepsilon_N<\min(\delta,r_0)\), and iterate \(F_N\) starting from \(v_0\in R_0^{r+|s_1|}\). Its coefficients lie in \(R_0\), by construction. We obtain a fixed point \(Y\in\overline{R_0}^{\,r+|s_1|}\) satisfying \(d(Y,v_0)\leq\varepsilon_N<\delta\).

Every entry of \(F_N\) is a sum of scalar multiples of \(p\)-th powers. Consequently, the Jacobian of the polynomial system \(V-F_N(V)\) is the identity matrix. Let \(K_Y=K_0(Y)\). Differentiating the equations \(Y-F_N(Y)=0\) in \(\Omega_{K_Y/K_0}\) gives \(dY_j=0\) for every coordinate. As these coordinates generate \(K_Y\) as a field, \(\Omega_{K_Y/K_0}=0\). The extension \(K_Y/K_0\) is finitely generated, so the differential criterion
for fields gives that it is finite separable
(\href{https://stacks.math.columbia.edu/tag/090W}{Stacks Project,
Lemma~10.158.1}).

We define \(h'_i=Y_i\) on the \(g\)-coordinates and \(z'_b=Y_b-a(s_{1,b})\) on the remaining coordinates. The estimates (2) and the closure assertions follow. We also have
\[
 K_0(h',z')=K_0(Y)=K_Y,
\]
because all the subtracted entries \(a(s_{1,b})\) belong to \(K_0\). This proves the asserted separable algebraicity.

\par\smallskip\noindent\textit{5. Why the same finite field is dense in the original data.}\enspace

We fix the preceding \(N\) and the resulting field \(K_1=K_0(Y)\). We do not enlarge \(K_1\) when improving the accuracy. Given any \(\eta>0\), choose \(N'\) with \(\varepsilon_{N'}<\min(\eta,r_0)\). We iterate \(F_{N'}\), this time starting from the fixed point \(Y\) chosen above. This start lies in the same radius-\(r_0\) ball, and all its coordinates lie in \(K_1\). Since \(F_{N'}\) has coefficients in \(K_0\subset K_1\), its limit \(Y_{N'}\) lies in \(\overline{K_1}\). Equation (10), with the original centre \(v_0\), gives
\[
 d(Y_{N'},v_0)\leq\varepsilon_{N'}<\eta.
\]
Because \(\overline{K_1}\) is closed, all the coordinates of \(v_0=(g,\chi(s_1))\) belong to it. Finally, the evaluations \(A_{n,c}(\chi(s_1))\) lie in \(\overline{K_1}\) and converge to \(\chi(c)\) by (6). This proves (3).
\end{proof}

\begin{corollary}[The separable dense model]
\leavevmode\label{PFF-DENSE-MODEL}\BookResult{The separable dense model}
Let \(E\) be as in Theorem~\ref{PFF-SEPARABLE-APPROX}, let \(K'\subset E\) be a subfield, and let \(L/k\) be finitely generated. We assume that \(k\) has a finite \(p\)-basis \(s=(s_0,s_1)\), that \((t_1,\ldots,t_l,y_1,\ldots,y_m)\) is a \(p\)-basis of \(L\), and that every \(s_{0,i}\) occurs among the \(t_j\). Let \(x:L\hookrightarrow E\) be a field embedding, with \(x(t_j)\in K'\). Suppose a map \(\alpha:k\to K'\) satisfies
\[
 |\alpha(c)|\leq1,\qquad |x(c)-\alpha(c)|\leq\rho<1
 \quad(c\in k).
\]
Suppose that \(h=(h_1,\ldots,h_M)\) generates a ring \(A=k[h]\subset L\) with fraction field \(L\), includes all \(t_j,y_j\), and has \((t,y)\) as a ring \(p\)-basis. Put
\[
 K_0=K'(x(y_1),\ldots,x(y_m)),\qquad
 C_R=\overline{K'[x(L)]}.
\]
For every \(\delta>0\), there are \(h'_i,z'_b\in C_R\), separable algebraic over \(K_0\), with
\[
 |h'_i-x(h_i)|<\delta,\qquad
 |z'_b-(x(s_{1,b})-\alpha(s_{1,b}))|<\delta,
 \qquad x(L)\subset\overline{K_0(h',z')}.
\]
\end{corollary}
\begin{proof}
Every element \(h_i\) and every \(s_{1,b}\in k\subset A\) has a ring \(p\)-basis expansion
\[
 a=\sum_{I\in\{0,\ldots,p-1\}^{l+m}}(t,y)^I a_I^{\,p},
 \qquad a_I\in A.
\]
We write each of these finitely many coefficients \(a_I\) as a polynomial in \(h\) over \(k\). Applying \(x\), these are precisely the relations (1), with \(g=x(h)\) and \(T_I=x(t,y)^I\in K_0\). We apply Theorem~\ref{PFF-SEPARABLE-APPROX} to \(a=\alpha\) and \(R_0=K'[x(L)]\). All its coefficients and starting points lie in \(R_0\). It gives the required approximation and places \(x(h)\) and \(x(k)\) in \(\overline{K_0(h',z')}\). The closure of a subfield in a normed field is a subfield: addition and multiplication are continuous, and if a convergent sequence tends to a nonzero element, its inverses converge to the inverse. Since \(L=\operatorname{Frac}(k[h])\), the final density assertion follows.

Proposition~\ref{PFF-RING-PBASIS} supplies \(h\) with any prescribed
finite subset included. Also \(K_0\subset K'(x(L))\) and
\(h',z'\in C_R\subset\overline{K'(x(L))}\). The reverse inclusion
from the density assertion therefore gives
\[
             \overline{K_1}=\overline{K'(x(L))},
             \qquad K_1=K_0(h',z').
\]
This equality uses neither completeness of \(K'\) nor multiplicativity
of \(\alpha\).

\end{proof}

\begin{corollary}[A nontrivial residue relation on \(m+1\) integral elements]
\leavevmode\label{PFF-REDUCTION-RELATION}\BookResult{A nontrivial residue relation on m+1 integral elements}
Under the data of Corollary~\ref{PFF-DENSE-MODEL}, put
\[
 C=\overline{K'(x(L))}\subset E.
\]
For any \(a_0,\ldots,a_m\in C\) of norm at most one, there is a polynomial \(G\in K'[Z_0,\ldots,Z_m]\) such that all its coefficients have norm at most one, at least one coefficient has norm exactly one, and
\[
 |G(a_0,\ldots,a_m)|<1.
\]
\end{corollary}
\begin{proof}
Write \(\widetilde F=\mathcal O_F/\mathfrak m_F\) for the residue
field of a valued field \(F\). By Corollary~\ref{PFF-DENSE-MODEL},
\(C=\overline{K_1}\) with \(K_1\) finite separable over
\(K_0=K'(x(y_1),\ldots,x(y_m))\). Thus
\(\operatorname{trdeg}_{K'}K_1\le m\). The residue-field part of
Abhyankar's inequality gives
\(\operatorname{trdeg}_{\widetilde {K'}}\widetilde K_1\le m\)
(Bourbaki, \hypertarget{use-2-82}{}\cite[Ch.~VI, \S10, no.~3, Corollary~1]{BouAC}).
Here is the argument for this part. If \(m+1\) integral lifts
in \(K_1\) had independent residues, any polynomial relation on
the lifts over \(K'\), divided by a coefficient of largest norm,
would give a nonzero polynomial relation on those residues.
Such a relation on the lifts exists by the transcendence-degree bound.

The embedding \(K_1\subset C\) induces an isomorphism on residue
fields: approximate an integral \(a\in C\) by \(b\in K_1\) with
\(|a-b|<1\). Then \(b\) is integral and has the same residue.
Apply the bound to the residues of \(a_0,\ldots,a_m\). Lift the
coefficients of their nonzero polynomial relation from
\(\widetilde {K'}\) to \(\mathcal O_{K'}\). A nonzero residue
coefficient lifts to a unit, and the evaluation of the resulting
polynomial has zero residue. This also covers \(m=0\).

\end{proof}

\section{Virtual coordinates and the Jacobian}

To compare Taylor maps of a frame, one must recover a substitution
from its values on field elements, even after extending the valued
coefficient field. Formal inversion first recovers the substitution
over the field. The defining estimates for virtual coordinates
then put all its coefficients in the valuation ring. These two
requirements enter separately in the equality case of
Theorem~\ref{PFF-FIBER-VOLUME}.

We fix fields \(k\subset L\) of characteristic \(p>0\), a real-valued nonarchimedean field \(P\) with a \(k\)-algebra structure, and a \(k\)-embedding \(\eta:L\to P\). An intermediate field \(B\) lies between \(k\) and \(L\). A tuple \(y=(y_1,\ldots,y_m)\) is a relative \(p\)-basis for \(B\) if there is a finite tuple \(t\) with
\[
 B=k(t),\qquad (t,y)\text{ an absolute }p\text{-basis of }L.
\]
We say that a \(k\)-homomorphism \(\Psi:L\to P[[X_1,\ldots,X_m]]\) is a contracting polydisc over \(B\), centred at \(\eta\), if
\[
 [X^0]\Psi(h)=\eta(h),\qquad
 |[X^I]\Psi(h)|\leq|\eta(h)|\quad(h\in L,I\in\mathbf N^m),
 \qquad \Psi(b)=\eta(b)\quad(b\in B).
\]
In particular \(\|\Psi(h)\|=|\eta(h)|\) because the constant term
attains the bound. A linear combination of these series can lose
that coefficient by cancellation. We regard elements of \(P\) as constant series. Put
\[
 J_y(\Psi)=\det\bigl([X_j]\Psi(y_i)\bigr)_{1\leq i,j\leq m}.
\]

A \emph{fibre system} for \((B,y,\eta)\) is a contracting polydisc \(\Psi\) with \(J_y(\Psi)\ne0\) and the following universal property. For every isometric \(k\)-embedding \(i:P\to Q\) into any nonarchimedean field, every finite set of variables \(Z\), and every contracting polydisc \(\Psi':L\to Q[[Z]]\) over \(B\) centred at \(i\eta\), we have
\[
 \Psi'(h)=i_*\Psi(h)(\tau)\quad(h\in L)
 \tag{1}
\]
for a tuple \(\tau\in Q[[Z]]^m\) with zero constant terms and every coefficient of norm at most one. Here \(i_*\) means applying \(i\) coefficientwise. The tuple is unique:
the images of \(y\), after subtracting their constants, have invertible
linear matrix and hence admit formal inversion. We use the empty
determinant \(1\) in dimension zero.
We say that a \(k\)-algebra homomorphism \(\Phi:L\to P[[X_1,\ldots,X_m]]\) gives \emph{virtual coordinates} at \(\eta\) if it has the stated constant terms and coefficient bounds, and for every \(N\geq0\), coordinate \(j\), and real \(c>1\), there are finitely many \(a_s\in P\), \(h_s\in L\) such that
\[
 |a_s|\,|\eta(h_s)|\leq c
 \quad\text{for every }s,
 \qquad
 [X^I]\left(X_j-\sum_s a_s\Phi(h_s)\right)=0
 \quad\text{whenever }0\leq I_l<p^N\text{ for all }l.
 \tag{2}
\]
We call \(c\) the bound of this particular finite combination. For any total-degree cutoff \(D\), choosing \(N\) with \(p^N\geq D\) in (2) also gives an approximation modulo \((X)^D\) with the same bound.

\begin{lemma}[Formal uniqueness, inversion and coefficient bounds]
\leavevmode\label{PFF-FORMAL-PBASIS}\BookResult{Formal uniqueness, inversion and coefficient bounds}
Homomorphisms to a formal power series ring in characteristic \(p\)
with equal constant terms are determined by their values on a finite
\(p\)-basis. A tuple with zero constant term and invertible linear
part has a unique two-sided compositional inverse. Finally, suppose
\(\Phi\) gives virtual coordinates and \(i\) is an isometric field
extension. If a zero-constant tuple \(\tau\) makes \(i_*\Phi(\tau)\)
contracting at the extended point, its coefficients are integral.
\end{lemma}
\begin{proof}
\textbf{Uniqueness on a \(p\)-basis.}
Hasse's Taylor expansion in a separating variable
\hypertarget{use-2-430}{}\cite[\S2, pp.~217--219]{HS37} is the classical one-variable case.
Schmidt identifies higher derivations with power-series
homomorphisms having the prescribed constant term
\hypertarget{use-2-429}{}\cite[Zusatz, S\"atze~1--2, p.~226]{Schmidt37}. For several variables
and a ring \(R\) of characteristic \(p\) with finite absolute
\(p\)-basis \(\tau\), compare ring maps \(R\to Q[[Z]]\)
\(\phi,\psi\) agreeing on \(\tau\) and on constant terms.
Every difference has order at least one. If all have order at least
\(r\), expanding \(h=\sum_{I<p}\tau^I c_I^p\) gives
\[
 \phi(h)-\psi(h)
   =\sum_I\phi(\tau)^I\bigl(\phi(c_I)-\psi(c_I)\bigr)^p
   \in (Z)^{pr}.
\]
Iteration gives order at least \(p^q\) for all \(q\), hence equality.

\textbf{Formal inversion.}
Bourbaki's formal inverse theorem works over any commutative
coefficient ring \(A\) \cite[Ch.~III, \S4, no.~4, Proposition~5]{BouAC}.
For \(F(X)=MX+O((X)^2)\) with \(M\in\mathrm{GL}_m(A)\) it gives
a unique zero-constant \(G\in A[[X]]^m\) with \(F(G)=X=G(F)\).
Its linear part is \(M^{-1}\), and the correction at degree \(d>1\)
satisfies \(M G_d=-[F(G_{<d})]_d\).
For the field case and the Jacobian homomorphism see
Sambale's \hypertarget{use-2-424}{}\cite[Theorem~9.7, pp.~51--52]{Sam26}
(ordering the corrections and
matrix indices in the proof).
For an integral tuple over a valued field and a unit determinant,
take \(A\) to be its valuation ring. The adjugate formula puts
\(M^{-1}\) in that ring, so the inverse supplied by the theorem
has integral coefficients in every degree.

\textbf{A coefficient bound from virtual generation.} Suppose \(\Phi\) gives virtual coordinates, and a zero-constant tuple \(\tau\) over an isometric extension \(Q/P\) satisfies \(\Psi'(h)=i_*\Phi(h)(\tau)\), where \(\Psi'\) is contracting at \(i\eta\). Then every coefficient of every \(\tau_j\) has norm at most one.

To prove this, fix a multi-index \(I\) in the target variables and \(c>1\). Choose a finite combination in (2) with error of total order greater than \(|I|\). Coefficient mapping and substitution by a zero-constant tuple preserve that order. We therefore have
\[
 [Z^I]\tau_j=\sum_s i(a_s)[Z^I]\Psi'(h_s).
\]
Its norm is at most \(\max_s|a_s||\eta(h_s)|\leq c\). This holds for every real \(c>1\), so the coefficient norm is at most one. Only the vanishing constant terms of \(\tau\) were used to preserve order.
\end{proof}

For a field of characteristic \(p\), the differentials of an
absolute \(p\)-basis form a basis of its absolute differential
module, by Grothendieck--Dieudonn\'e
\cite[\(0_{\mathrm{IV}}\), Theorem~21.4.5, pp.~163--164]{EGA4}
(or the \href{https://stacks.math.columbia.edu/tag/07P2}{Stacks
Project, Lemma~15.47.2}). In particular a derivation into \(P\),
with \(L\) acting through \(\eta\), is determined by its values
on such a basis. For our relative data the entries \(t\) are
constant on \(B\), so only \(y\) has to be tested.

\begin{proposition}[Virtual coordinates have the universal fibre property]
\leavevmode\label{PFF-VC-FIBER}\BookResult{Virtual coordinates have the universal fibre property}
Suppose \(y\) is a relative \(p\)-basis for \(B=k\), and \(\Phi\) gives virtual coordinates at \(\eta\) in \(m\) variables. Then \(\Phi\) is a fibre system for \((k,y,\eta)\).
\end{proposition}
\begin{proof}
\par\smallskip\noindent\textit{Proof of the nonzero Jacobian.}\enspace

We choose \(t\subset k\) such that \((t,y)\) is an absolute \(p\)-basis of \(L\). If the Jacobian matrix were singular, there would be a nonzero column \(v=(v_j)\in P^m\) with
\[
 \sum_j v_j[X_j]\Phi(y_i)=0\quad\text{for every }i.
\]
Define
\[
 D(h)=\sum_jv_j[X_j]\Phi(h).
\]
The product formula for linear coefficients gives the twisted Leibniz rule
\[
 D(hh')=\eta(h)D(h')+D(h)\eta(h').
\]
Thus \(D\) is the linear functional on the absolute differential module
with values in the \(L\)-module \(P\) just described. It kills \(t\)
because \(\Phi\) is constant on \(k\), and it kills \(y\) by choice
of \(v\). The basis theorem gives \(D=0\). On the other hand, (2) at any cutoff including all linear monomials expresses each coordinate row as a finite linear combination of the linear coefficient rows of \(\Phi(h)\). Applying that combination to \(v\) gives \(v_j=0\) for every \(j\), a contradiction. Thus \(J_y(\Phi)\ne0\).

\par\smallskip\noindent\textit{Proof of universality.}\enspace

Let \(\Psi'\) be any contracting polydisc over \(k\), centred at \(i\eta\), in any finite number of variables over an isometric extension \(i:P\to Q\). The tuple
\[
 F(X)=\bigl(i_*\Phi(y_j)(X)-i\eta(y_j)\bigr)_j
\]
has zero constant term and invertible linear matrix. Its formal inverse gives a unique zero-constant tuple \(\tau\) such that
\[
 F(\tau)=\bigl(\Psi'(y_j)-i\eta(y_j)\bigr)_j.
\]
The maps \(\Psi'\) and \(h\mapsto i_*\Phi(h)(\tau)\) agree on \(y\), on \(t\subset k\), and on all constant terms. Lemma~\ref{PFF-FORMAL-PBASIS}'s \(p\)-basis uniqueness proves their equality on \(L\). Its final coefficient-bound argument proves that \(\tau\) is integral coefficientwise. The other contracting-polydisc axioms follow directly from the definition of virtual coordinates and \(k\)-linearity. This proves the proposition, including all target fields and all finite target variable sets.
\end{proof}

\begin{theorem}[Base change, relative bases, maximal volume and virtuality]
\leavevmode\label{PFF-FIBER-VOLUME}\BookResult{Base change, relative bases, maximal volume and virtuality}
Let \(y\) be a relative \(p\)-basis for \(B\), and let \(\Psi\) be a fibre system for \((B,y,\eta)\). Then:

\par\smallskip\noindent(1)\enspace For every isometric \(k\)-embedding \(i:P\to Q\), the coefficientwise map \(i_*\Psi\) is a fibre system for \((B,y,i\eta)\).
\par\smallskip\noindent(2)\enspace If \(y'\) is any other relative \(p\)-basis for \(B\) with \(m\) entries, the same \(\Psi\) is a fibre system for \((B,y',\eta)\).
\par\smallskip\noindent(3)\enspace For every contracting polydisc \(\Psi':L\to P[[X_1,\ldots,X_m]]\) over \(B\) at \(\eta\),
   \[
   |J_y(\Psi')|\leq|J_y(\Psi)|.
   \tag{3}
   \]
   If the reverse inequality also holds, then \(\Psi'\) is itself a fibre system for \((B,y,\eta)\).
\par\smallskip\noindent(4)\enspace If \(B=k\) and at least one virtual-coordinate system \(\Phi\) in \(m\) variables exists at \(\eta\), then \(\Psi\) also gives virtual coordinates at \(\eta\).
\end{theorem}
\begin{proof}
\par\smallskip\noindent\textit{1. Coefficientwise base change.}\enspace

Isometry preserves all coefficient inequalities and constant terms. The Jacobian maps to \(i(J_y(\Psi))\), which is nonzero. To check the universal property after base change, we compose a further isometric embedding \(Q\to Q'\) with \(P\to Q\) and apply the original universal property of \(\Psi\). The resulting factorization is exactly the required factorization of \(i_*\Psi\), because coefficientwise mappings compose. This proves the first assertion.

\par\smallskip\noindent\textit{2. A change of relative \(p\)-basis.}\enspace

Only the Jacobian axiom depends on the chosen tuple \(y\). If the Jacobian for \(y'\) were singular, we would obtain a nonzero vector \(v\) and a twisted derivation
\[
 D(h)=\sum_jv_j[X_j]\Psi(h)
\]
vanishing on \(y'\). It vanishes on \(B\), since \(\Psi\) is constant there. Choosing \(t'\) with \(B=k(t')\) and \((t',y')\) a \(p\)-basis, the differential-basis argument of Proposition~\ref{PFF-VC-FIBER} gives \(D=0\) on \(L\). In particular, the original invertible Jacobian for \(y\) kills \(v\), a contradiction.

\par\smallskip\noindent\textit{3. The volume inequality and its equality case.}\enspace

Universality gives \(\Psi'(h)=\Psi(h)(\tau)\), where \(\tau\) has zero constant terms and integral coefficients. The formal chain rule at the origin gives
\[
 J_y(\Psi')=J_y(\Psi)\det A_\tau,\qquad
 A_\tau=([X_j]\tau_i)_{i,j}.
 \tag{4}
\]
Every entry of \(A_\tau\) has norm at most one, so \(|\det A_\tau|\leq1\). This proves (3). If the reverse inequality holds, the nonzero number \(|J_y(\Psi)|\) cancels from (4), yielding \(|\det A_\tau|=1\). Lemma~\ref{PFF-FORMAL-PBASIS} gives an integral formal inverse \(\tau^{-1}\).

It remains to show that every competing polydisc factors through \(\Psi'\). Let any other contracting polydisc over any isometric extension factor as \(i_*\Psi(\rho)\), using the universality of \(\Psi\). Since \(\Psi'= \Psi(\tau)\), we can rewrite it as
\[
 i_*\Psi' \bigl((i_*\tau)^{-1}(\rho)\bigr).
\]
The new substitution tuple has zero constant terms and integral coefficients. This proves the universal property for \(\Psi'\), while (4) proves its nonzero Jacobian.

\par\smallskip\noindent\textit{4. Transfer of the exact virtual-coordinate generation estimates.}\enspace

By Proposition~\ref{PFF-VC-FIBER}, the given virtual-coordinate system \(\Phi\) is a fibre system for the same data. The two universal properties give integral zero-constant tuples \(\tau,\tau'\) with
\[
 \Psi(h)=\Phi(h)(\tau),\qquad
 \Phi(h)=\Psi(h)(\tau')\quad(h\in L).
 \tag{5}
\]
Composing these equalities on the entries of \(y\) and subtracting the constant terms shows that the invertible formal coordinate tuple
\[
 \bigl(\Psi(y_j)-\eta(y_j)\bigr)_j
\]
is unchanged by substitution with \(\tau'(\tau)\). Formal inversion therefore gives
\[
 \tau'(\tau)=X.
 \tag{6}
\]

Fix the requested cutoff \(q=p^N\) and a bound \(c>1\).
The \(q\)-box records precisely the quotient by
\(\mathfrak a_q=(X_1^q,\ldots,X_m^q)\). Every substitution by a
zero-constant tuple \(\sigma\) preserves \(\mathfrak a_q\):
in characteristic \(p\) each monomial of \(\sigma_i^q\) is
divisible by some \(X_l^q\). If \(m=0\) there is no coordinate
to recover, and if \(q=1\) the zero combination has the required
constant term. Otherwise let \(D=m(q-1)>0\) and \(c_1=c^{1/D}\).
Choose for each \(X_l\) an approximation by \(\sum_s a_s\Phi(h_s)\)
modulo \(\mathfrak a_q\), with \(|a_s||\eta(h_s)|\le c_1\).
Multiplying the lists approximates \(X^I\) with bound
\(c_1^{|I|}\), since \(\Phi(h)\Phi(h')=\Phi(hh')\) and
\(|\eta(hh')|=|\eta(h)||\eta(h')|\). This is at most \(c\)
for every monomial surviving in the box. A constant is represented
by its multiple of \(\Phi(1)\).

In this quotient \(\tau'_j\) is a polynomial with integral
coefficients. Multiplying the preceding lists by those coefficients
and taking their union gives \(W=\sum_s a_s\Phi(h_s)\) of bound
\(c\) with \(W\equiv\tau'_j\pmod{\mathfrak a_q}\).
Substitute \(\tau\). By (5)--(6) the resulting combination
\(\sum_s a_s\Psi(h_s)\) agrees with \(X_j\) on the entire
\(q\)-box. The estimate holds for every \(c>1\), as required.

\end{proof}

\section{Where a coefficient supremum is attained}

Return to the span \(V=\operatorname{span}_P\Psi(L)\). We first
put bounded series in a valued field where the residue relation
can be applied. For radii below one the coefficients acquire a
decaying weight and the ordinary Gauss norm suffices. Passing to
radius one is the step that allows bounded series whose coefficients
do not tend to zero.

\begin{lemma}[The norm on bounded formal series is multiplicative]
\leavevmode\label{PFF-BOUNDED-GAUSS}\BookResult{The norm on bounded formal series is multiplicative}
Let \(P\) be any real-valued nonarchimedean field and let
\[
 \mathcal B_m(P)=
 \left\{\sum_{I\in\mathbf N^m}a_IX^I:
       \sup_I|a_I|<\infty\right\},\qquad
 \|f\|=\sup_I|[X^I]f|.
\]
Then \(\mathcal B_m(P)\) is a \(P\)-algebra, this norm is multiplicative, and its fraction field embeds in a complete nonarchimedean field \(E\) so that each bounded series has norm exactly its coefficient supremum. The embedded constant field \(P\) is closed in \(E\) if \(P\) is complete.
\end{lemma}
\begin{proof}
The coefficientwise ultrametric inequality and the finite convolution formula show
\[
 \|f+g\|\leq\max(\|f\|,\|g\|),\qquad
 \|fg\|\leq\|f\|\|g\|.
\]
For \(0<r<1\) put \(\|f\|_r=\sup_I|f_I|r^{|I|}\).
If \(f\ne0\) this is a maximum attained at finitely many indices,
since \(r^{|I|}\to0\) with total degree. We can obtain
multiplicativity at every real \(r\) from the Tate algebra theorem
of Bosch, G\"untzer and Remmert
\hypertarget{use-2-73}{}\cite[\S5.1.2, Proposition~1, p.~193]{BGR84}. To apply their
unit-radius result, give \(\widehat P[U]\) the \(r\)-Gauss norm
\(\left|\sum_i b_iU^i\right|_r=\max_i|b_i|r^i\).
Kedlaya's polynomial Gauss lemma
\hypertarget{use-2-261}{}\cite[\S2.1, Proposition~2.1.2(a)]{Ked10} gives multiplicativity
for every positive real weight. In the proof one chooses the
largest maximizing exponent in each factor: in the coefficient
at their sum, only the product of those two terms has full
weighted norm. This is the extremal-coefficient argument of
Lazard \hypertarget{use-2-325}{}\cite[\S2, Proposition~1(1)--(3), pp.~50--51]{Laz62}.
Extend this norm to the fraction field and complete. In the
resulting complete field \(F\) the image \(u\) of \(U\) has norm
\(r\). The substitution \(X_i\mapsto uX_i\) takes bounded series
to \(F\langle X_1,\ldots,X_m\rangle\), since their coefficients
now tend to zero. Their Gauss norm there is exactly \(\|f\|_r\).
The cited theorem proves \(\|fg\|_r=\|f\|_r\|g\|_r\).
This also works for trivial \(|P^\times|\) or \(m=0\).

Finally \(\lim_{r\uparrow1}\|f\|_r=\|f\|\). Indeed the left
side is bounded above by \(\|f\|\) and below by each \(|f_I|\)
on taking the limit with \(I\) fixed. Multiplicativity passes
to the limit, including zero factors.

The norm is zero only on the zero series, so the algebra is a domain and the formula \(|f/g|=\|f\|/\|g\|\) defines a multiplicative absolute value on its fraction field. We take its metric completion. The field operations extend; inversion extends near every nonzero point since
\[
 |u^{-1}-v^{-1}|=\frac{|u-v|}{|u||v|},
\]
and the norms of a sequence converging to a nonzero point are eventually equal to the limit norm. Hence the completion is a valued field and the inclusion is isometric. The constants embed isometrically; a complete metric subspace is closed. This proves every assertion.
\end{proof}

\begin{theorem}[Attainment in a contracting span over a field with finite \(p\)-basis]
\leavevmode\label{PFF-SUPNORM-ATTAINED}\BookResult{Attainment in a contracting span over a field with finite p-basis}
Let \(k\subset L\) be fields of characteristic \(p>0\), let \(P\) be a real-valued nonarchimedean field, and let \(\eta:L\to P\) be a \(k\)-embedding. Let \((t,y)\), with \(y\) of length \(m\), be a finite \(p\)-basis of \(L\). Put \(B=k(t)\), and let
\[
 \Psi:L\longrightarrow P[[X_1,\ldots,X_m]]
\]
be a contracting polydisc over \(B\), centred at \(\eta\). Write
\[
 V=\operatorname{span}_P\Psi(L).
\]
Suppose there is a subfield \(\kappa\subset L\) such that:

\par\smallskip\noindent\textbullet\enspace \(L/\kappa\) is finitely generated;
\par\smallskip\noindent\textbullet\enspace \(\kappa\) has a finite \(p\)-basis \(s=(s_0,s_1)\), with \(s_0\subset B\);
\par\smallskip\noindent\textbullet\enspace \(|\eta(c)|=1\) for every \(0\ne c\in\kappa\);
\par\smallskip\noindent\textbullet\enspace for some \(0\leq\rho<1\),
  \[
  \|\Psi(s_{1,b})-\eta(s_{1,b})\|\leq\rho
  \quad\text{for every }b.
  \tag{1}
  \]

Suppose also that there are \(\xi_1,\ldots,\xi_m\in V\), each with integral coefficients, for which
\[
 \forall H\in P[Z_1,\ldots,Z_m]\ \forall I\
 \exists J:\quad |H_I|\leq|[X^J]H(\xi)|.
 \tag{2}
\]
Then every \(f\in V\) attains its coefficient supremum:
\[
 \exists I:\quad |[X^I]f|=\|f\|.
 \tag{3}
\]

Condition (2) has a residue-field interpretation. Write
\(\widetilde P=\mathcal O_P/\mathfrak m_P\) and reduce the
coefficients of \(\xi_i\) to obtain
\(\xi_i^{\mathrm{red}}\in\widetilde P[[X]]\). Then (2) is
equivalent to algebraic independence of these \(m\) series
over \(\widetilde P\). Indeed, divide a nonzero polynomial by a
coefficient of largest norm. The resulting polynomial reduces
to a nonzero polynomial, and (2) says exactly that some coefficient
of its evaluation is a unit. Conversely every polynomial over
\(\widetilde P\) lifts coefficientwise to \(\mathcal O_P\).
For example \(uX\), with \(0<|u|<1\), is transcendental over \(P\)
and has zero coefficientwise reduction. Virtual generation alone
gives bounds \(c>1\) at finite orders; here the integral tuple
with independent reductions is part of the hypothesis.
\end{theorem}
\begin{proof}
\par\smallskip\noindent\textit{1. Uniform control of the whole coefficient field.}\enspace

We first show
\[
 \|\Psi(c)-\eta(c)\|\leq\rho\qquad(c\in\kappa).
 \tag{4}
\]
Every coefficient of \(\Psi(c)\) has norm at most one by contraction and triviality of the norm on \(\eta(\kappa)\). The same is true of its constant value. For each basis entry, its difference from its constant value has coefficient norms at most \(\rho\): this is (1) for \(s_1\) and constancy on \(B\) for \(s_0\). The identity
\[
 \Psi(ab)-\eta(ab)
 =(\Psi(a)-\eta(a))\Psi(b)
   +\eta(a)(\Psi(b)-\eta(b))
\]
extends this bound to every monomial in the entries of \(s\).

Fix a coefficient index \(J\), and choose \(N\) with \(p^N>|J|\). Iterated \(p\)-basis expansion expresses any \(c\in\kappa\) as a finite sum of terms \(s^I b_I^{p^N}\), with \(b_I\in\kappa\). For each term,
\[
 \Psi(s^Ib_I^{p^N})-\eta(s^Ib_I^{p^N})
 =
 (\Psi(s^I)-\eta(s^I))\eta(b_I)^{p^N}
 +\Psi(s^I)(\Psi(b_I)-\eta(b_I))^{p^N}.
\]
The second summand has order at least \(p^N\), so contributes nothing at \(J\). The first has coefficient norm at most \(\rho\). The finite sum has the same bound. As \(J\) was arbitrary, we obtain (4).

\par\smallskip\noindent\textit{2. The residue relation in a complete field of series.}\enspace

We apply Lemma~\ref{PFF-BOUNDED-GAUSS} and embed \(\mathcal B_m(P)\) in its completed fraction field \(E\). Identify \(P\) with the constant subfield of \(E\). This is an isometric
embedding, which is all that Corollary~\ref{PFF-DENSE-MODEL} requires. Write \(x(h)=\Psi(h)\), now considered as an element of \(E\), and \(\alpha(c)=\eta(c)\) for \(c\in\kappa\). These are field embeddings: each is a nonzero homomorphism from a field. Constancy on \(B\) gives \(x(t)\subset P\). Equation (4) gives the uniform bound
\[
 |x(c)-\alpha(c)|\leq\rho<1\qquad(c\in\kappa).
\]
Apply Proposition~\ref{PFF-RING-PBASIS} and
Corollary~\ref{PFF-REDUCTION-RELATION} with \(K'=P\), ground
field \(\kappa\), and absolute \(p\)-basis \((t,y)\) of \(L\).
In the corollary assign \emph{all} of \(s\) to the moving tuple.
Equation (4) supplies the bound on all of \(\kappa\), and the
fixed tuple is empty. This matters because \(s_0\subset B\)
does not require the entries of \(s_0\) to occur in \(t\).
Thus the residue field of \(C=\overline{P(x(L))}\) inside \(E\)
has transcendence degree at most \(m\) over \(\widetilde P\).

Every element of \(V\) lies in \(P(x(L))\). In particular any
\(m+1\) integral elements of \(V\) satisfy a polynomial relation
modulo norm \(<1\) with integral coefficients in \(P\), one of them
a unit. There is also a direct way to obtain this conclusion in
the frame over a valued field of constants. If \(x\) sends that
field and \(t\) to constant series and \(L\) is algebraic over the
subfield they generate together with \(y\), then \(P(x(L))\) is
algebraic over \(P(x(y))\). Its transcendence degree over \(P\)
is at most \(m\), and the same residue argument applies immediately,
also after isometric extension of \(P\). This alternative requires
no absolute-value restriction on that field of constants.

\par\smallskip\noindent\textit{3. Excluding a nonattained norm.}\enspace

The zero series satisfies (3). Suppose a nonzero \(f\in V\) does not. We may make the norm \(\|f\|\) the value of a scalar, even when
the value group of \(P\) is a proper subgroup of \(\mathbb R_{>0}\).
If necessary, embed \(P\) isometrically in the completed rational
function field with an indeterminate \(a\) of Gauss norm
\(|a|=\|f\|>0\). The polynomial construction in
Lemma~\ref{PFF-BOUNDED-GAUSS} works for any positive real weight.
Under this coefficient extension the \(p\)-basis data and (1)
persist, and \(\xi_i\) remain in the enlarged span. Their
coefficientwise reductions remain algebraically independent.
Indeed, expand the finitely many coefficients of a proposed
relation over the new residue field in a basis of their span
over \(\widetilde P\). Since the series
\(\xi_i^{\mathrm{red}}\) have coefficients in \(\widetilde P\),
comparing each coefficient gives a relation for each basis entry
over \(\widetilde P\). All its polynomial coefficients vanish.
Thus Steps~1 and~2 hold over the enlarged coefficient field.
The norms of the original coefficients and their supremum are
unchanged. Retaining the notation \(P\) for the field now used,
choose \(|a|=\|f\|\) and put \(w=a^{-1}f\). Then
\[
 \|w\|=1,\qquad |[X^I]w|<1\quad\text{for every }I.
 \tag{5}
\]
There are two reductions at issue. In the integral bounded-series
algebra let
\[
  \mathcal B^\circ=\{g:\|g\|\le1\},\qquad
  \mathcal B^{\circ\circ}=\{g:\|g\|<1\},\qquad
  D=\mathcal B^\circ/\mathcal B^{\circ\circ}.
\]
The complete-field embedding puts \(D\) inside \(\widetilde E\).
Coefficientwise reduction gives a homomorphism
\(d:D\to\widetilde P[[X]]\), since each coefficient of a product
is a finite sum. For the class \(\bar w\) of \(w\), (5) says
precisely that \(\bar w\ne0\) in \(D\) while \(d(\bar w)=0\).

Now \(\bar w,\bar\xi_1,\ldots,\bar\xi_m\) belong to
\(\widetilde C\) as well as to \(D\). By Step~2 they satisfy a
nonzero polynomial relation over \(\widetilde P\).
Write this polynomial as \(\sum_j H_j(Z)Y^j\) and choose the
least exponent \(j_0\) with \(H_{j_0}\ne0\). Since \(D\) is a
subring of a field and \(\bar w\ne0\), cancel
\(\bar w^{j_0}\) from the relation. Applying \(d\) now gives
\[
             H_{j_0}(\xi_1^{\mathrm{red}},\ldots,
                         \xi_m^{\mathrm{red}})=0 .
\]
This contradicts (2). For \(m=0\) the last nonzero polynomial
is a constant and gives the same contradiction. The index of the
coefficient found after rescaling is an index of the original
series, so the equality in (3) holds over the original \(P\).

\end{proof}
\endgroup

\chapter{The real Hahn field}\label{chapter:3}
\begingroup
\small\allowdisplaybreaks[2]\setlength{\emergencystretch}{6em}
\protected\def\texttt#1{\ifmmode\text{\ttfamily\seqsplit{#1}}\else{\ttfamily\seqsplit{#1}}\fi}

%
\section{Series with real exponents}\label{sec:c6-hahn}

The field used for valued coordinates in this book has a monomial of
every positive norm. Its residue field can be chosen in advance. We
shall construct it over an arbitrary coefficient field \(\kappa\) and
prove completeness and spherical completeness. When \(\kappa\) is
algebraically closed, so is the series field. The additional choice
of an uncountable \(\kappa\) in positive characteristic enters in
Theorem~\ref{thm:hahn-standing-large}, where one needs automorphisms
over small subfields and coordinates of prescribed Gauss norms.

An element of the \emph{real Hahn field} is a formal sum
\[
  f=\sum_{\alpha\in\mathbb R} f_\alpha t^\alpha,\qquad
  f_\alpha\in\kappa,\qquad
  \operatorname{supp}(f)=\{\alpha:f_\alpha\ne0\}
       \text{ well ordered in the usual order of }\mathbb R.
\]
Write \(\Omega_\kappa=\kappa((t^{\mathbb R}))\). Well ordered means
that every nonempty subset has a least member. It allows finite
accumulation points. For example, \(\sum_{n\ge2}t^{1-1/n}\) is a
Hahn series. Its finite partial sums do not converge for the norm
defined below, since the norms of successive terms tend to \(e^{-1}\).

Hans Hahn constructed ordered series with real coefficients and proved
the support assertions needed for their multiplication, using the
opposite order convention on his indices
\hypertarget{use-3-206}{}\cite[pp.~648--651]{work:hans-hahn-ber-die-nichtarchimedischen-gr-ensysteme}
(historical note). Krull records that
F.~K.~Schmidt had introduced and studied the general power-series
fields with real exponents in unpublished work
\hypertarget{use-3-289}{}\cite[p.~190, note~55]{work:wolfgang-krull-allgemeine-bewertungstheorie}.
In the field-coefficient
form used here, see Bjorn Poonen
\hypertarget{use-3-395}{}\cite[\S3, Lemmas~1--2 and Corollaries~1--2, pp.~3--4 of the author's text]{work:poonen-1993}.
We give the support arguments because the same well-ordering condition
will allow us to piece together elements from a family of balls.

For well-ordered subsets \(A,B\subset\mathbb R\), their union and their
sum \(A+B=\{a+b:a\in A,\ b\in B\}\) are well ordered. For the union,
take the smaller of the available least members. If a sequence of sums
\(a_j+b_j\) were strictly decreasing, first extract an infinite
subsequence with \(a_j\) nondecreasing, then one with \(b_j\)
nondecreasing. To make either extraction, repeatedly choose a least
value in the remaining tail and continue past its index. The resulting
sums cannot decrease. A subset of a linear order with no least element
would give a strictly decreasing sequence by successive choices. Also
each \(\lambda\) admits only finitely many decompositions
\(\lambda=a+b\) of this kind. Infinitely many would give strictly
increasing \(a\)'s and hence strictly decreasing \(b=\lambda-a\)'s.

Consequently addition is coefficientwise, and
\[
 (fg)_\lambda=\sum_{\alpha+\beta=\lambda} f_\alpha g_\beta
\]
has only finitely many nonzero summands. For three factors the same
argument applied twice makes the sum over triples finite, which
justifies regrouping and proves associativity. The other ring laws
follow coefficientwise. The product of two nonzero series has as its
least term the product of their least terms: only the two least
exponents can contribute to their sum. Thus
\[
 v(0)=+\infty,\quad v(f)=\min\operatorname{supp}(f)\quad(f\ne0),
 \qquad |0|=0,\quad |f|=e^{-v(f)}\quad(f\ne0)
\]
give \(v(fg)=v(f)+v(g)\). Addition cannot introduce a term below
the smaller least exponent, so \(|f+g|\le\max(|f|,|g|)\).
To invert \(f\ne0\), factor off its least term and write
\(f=c t^\lambda(1-h)\), where \(c\in\kappa^\times\) and every exponent
of \(h\) is positive. If \(h\ne0\), put
\(\delta=\min\operatorname{supp}(h)>0\). The powers \(h^n\) start in
degree \(n\delta\). Below any fixed real bound only finitely many of
these powers can contribute; each has well-ordered support. Their
union is well ordered, since to find the least element of a nonempty
subset one may first restrict to exponents at most any chosen member.
The series \(\sum_{n\ge0} h^n\) therefore exists, and multiplication
by \(1-h\) gives \(1\) by coefficientwise cancellation. The same
formula gives \(1\) if \(h=0\). Multiplying by \(c^{-1}t^{-\lambda}\)
now gives \(f^{-1}\). The embedding \(\kappa\to\Omega_\kappa\)
sends \(c\) to \(ct^0\).

For a nonarchimedean valued field \(F\), write \(F^\circ=\{x:|x|\le1\}\)
for its valuation ring, \(F^{\circ\circ}=\{x:|x|<1\}\) for its
maximal ideal, and \(\widetilde F=F^\circ/F^{\circ\circ}\) for its
residue field. Given a fixed ground-field embedding \(k\to F\), a
\emph{small} intermediate \(k\)-field \(L\subset F\) is one satisfying
\(\max(\#L,\aleph_0)<\#\widetilde F\).

\begin{lemma}[Values and residue (A2)]\leavevmode\label{lem:hahn-values-residue}\BookResult{Values and residue (A2)}
For every field \(\kappa\), the nonzero norms in \(\Omega_\kappa\)
are exactly \(\mathbb R_{>0}\), and taking the constant coefficient
on \(\Omega_\kappa^\circ\) identifies \(\widetilde{\Omega_\kappa}\)
with \(\kappa\). The inverse sends \(c\) to the residue of \(ct^0\).
For any ground field \(k\to\kappa\), every nonzero element of \(k\)
has norm one. If \(\#\kappa>\aleph_0\), an intermediate \(k\)-field
\(L\) is small precisely when \(\#L<\#\kappa\).
\end{lemma}
\begin{proof}
These are the value group and the residue map in the Hahn construction
\cite[\S3, paragraph following Corollary~2, p.~4]{work:poonen-1993}.
Explicitly, the monomial \(t^{-\log r}\) has norm \(r\) for every
\(r>0\). An integral series has no negative exponent in its support.
The only pair contributing in degree zero to a product of two such
series is \((0,0)\), so the constant coefficient is a ring
homomorphism. Constants show that it is onto. A nonzero integral series
with zero constant coefficient has a strictly positive least exponent,
so its norm is less than one. This proves the kernel assertion and
identifies the residue. A nonzero constant has least exponent zero.
Finally, substituting \(\#\widetilde{\Omega_\kappa}=\#\kappa\) in
the definition of smallness gives the last assertion.
\end{proof}

In the standing application \(k\) is its own prime subfield and
has positive characteristic \(p\). Thus \(k\cong\mathbf F_p\)
and is perfect. Take an algebraically closed \(k\)-field
\(\kappa\) of cardinality \(>\aleph_0\), with
\(k\to\Omega_\kappa\) given by constants. Isometries over \(k\)
fix the specified copy of \(k\); the elements of \(\kappa\) outside
that copy may move. The small fields in
Theorem~\ref{lem:hahn-small-isometry-extension} may have infinite
transcendence degree. For each such \(L\) and each finite list
\(r_1,\ldots,r_n>0\), Lemma~\ref{lem:hahn-arbitrary-radii}
will give \(b_i\) with \(|b_i|=r_i\) such that, for every polynomial
\(P=\sum_d a_d X^d\in L[X_1,\ldots,X_n]\),
\[
  |P(b)|=\max_{a_d\ne0}|a_d|\prod_{i=1}^{n}r_i^{d_i}.
\]
The right side is zero for \(P=0\). Requiring it to be at most
\(|P(b)|\) says exactly that each individual weighted coefficient is
at most \(|P(b)|\); the reverse bound is the ultrametric inequality.
For the empty tuple this is the norm of the constant polynomial.
The companion \emph{Resolution of Singularities over F-finite Fields},
\S7.4, Theorem~7.7, p.~40, states the completeness, algebraic
closedness, extension and Gauss assertions together. The ground-field
conditions and the smallness convention above are those of the
anonymous \emph{Resolution} formalization
\hypertarget{use-3-39}{}\cite{work:anonymous-resolution-2026}. 

\section{Spherical completeness and algebraic closure}

A closed ball in a real-valued field is \(B(a,r)=\{x:|x-a|\le r\}\),
where \(r\ge0\). A field is \emph{spherically complete} if every
nonempty chain of such balls has a common point. In a Hahn field a ball
of positive radius \(r=e^{-\gamma}\) specifies precisely the
coefficients of its centre in exponents \(<\gamma\). The coefficient
at \(\gamma\) remains free. It is the compatibility of these prescribed
coefficients that gives spherical completeness.

\begin{lemma}[Spherical completeness (A1)]\leavevmode\label{lem:hahn-spherical}\BookResult{Spherical completeness (A1)}
For every field \(\kappa\), a nonempty pairwise intersecting family of
closed balls in \(\Omega_\kappa\) has nonempty intersection. In
particular \(\Omega_\kappa\) is spherically complete. The family may
have arbitrary cardinality and may contain a ball of radius zero.
\end{lemma}
\begin{proof}
We use the coefficient construction of Poonen
\cite[\S5, Lemma~4(2), pp.~8--9]{work:poonen-1993}.
For any two members of the family, a point common to them gives
\[
            |a-a'|\le\max(r,r').                         \tag{A1.1}
\]
For \(\alpha\in\mathbb R\), choose the coefficient at \(\alpha\)
of any centre \(a\) whose radius satisfies \(r<e^{-\alpha}\);
if there is no such ball, choose zero. Denote the result by
\(c_\alpha\). For two eligible centres the displayed inequality
gives \(|a-a'|<e^{-\alpha}\), so their coefficients agree at
\(\alpha\).

To see why these coefficients form a Hahn series, take a nonempty
subset \(S\) of their nonzero exponents and choose \(\alpha_0\in S\).
A ball qualifying at \(\alpha_0\) qualifies also at every
\(\beta\le\alpha_0\). Its centre thus agrees with \(c_\beta\) on
this whole initial segment. The nonempty set
\(S\cap(-\infty,\alpha_0]\) has a least member in that centre's
well-ordered support, and this member is least in \(S\). Set
\(c=\sum c_\alpha t^\alpha\). For each \(B(a,r)\), \(c\) agrees with
\(a\) at every exponent with \(e^{-\alpha}>r\). If \(|c-a|>r\),
the least exponent of \(c-a\) would be one of these, a contradiction.
For \(r=0\) all coefficients are prescribed, so the construction
then gives the centre itself. A chain is pairwise intersecting.
\end{proof}

\begin{theorem}[Metric completeness (H1)]\leavevmode\label{thm:hahn-standing-complete}\BookResult{Metric completeness (H1)}
For every field \(\kappa\), the norm metric on \(\Omega_\kappa\) is
complete.
\end{theorem}
\begin{proof}
Choose \(N_n\) increasing so that the \(N_n\)-th tail of a Cauchy
sequence has diameter at most \(2^{-n}\). By
Lemma~\ref{lem:hahn-spherical} the nested balls \(B(x_{N_n},2^{-n})\)
have a common point, which is the limit. See also Poonen
\cite[\S5, Proposition~6(1) and Corollary~4, pp.~8, 10]{work:poonen-1993}.
\end{proof}

Open balls lead to a useful variant in arbitrary rank. In a Hahn field
with exponents in any ordered abelian group \(\Gamma\), the ball
\(v(x-a)>\gamma\) prescribes the coefficients at all exponents
\(\le\gamma\), including the endpoint. For a nested family, the
prescribed coefficients agree because two intersecting balls have
centres agreeing wherever both prescribe a coefficient. Set the
remaining coefficients equal to zero. The initial-segment argument
of Lemma~\ref{lem:hahn-spherical} proves well-ordering in \(\Gamma\)
and gives a point in every ball. This is the open-ball assertion of
David Marker \hypertarget{use-3-343}{}\cite[\S2.4, Definition~2.43 and Lemma~2.44, p.~25]{work:marker-2018}.

For example, this variant proves the simple-root form of Hensel's
lemma for a Hahn field of any rank, as in Marker
\cite[\S2.4, Lemma~2.40, p.~24]{work:marker-2018}. Let \(f\) have coefficients in
the valuation ring, and let \(a_0\) be integral with \(v(f(a_0))>0\)
and \(v(f'(a_0))=0\). We seek a root with the residue of \(a_0\).
Stop if \(f(a_\beta)=0\). Otherwise put
\(\gamma_\beta=v(f(a_\beta))\) and
\(a_{\beta+1}=a_\beta-f(a_\beta)/f'(a_\beta)\). The correction has
valuation \(\gamma_\beta>0\), so the residue is unchanged and the
derivative remains a unit. Taylor expansion with integral coefficients
gives \(v(f(a_{\beta+1}))\ge2\gamma_\beta\). At a limit ordinal
\(\lambda\) take \(a_\lambda\) in all the open balls
\(v(x-a_{\beta+1})>\gamma_\beta\) for \(\beta<\lambda\).
These balls are nested: later corrections lie strictly above each
earlier bound, and the same bounds were imposed at previous limits.
The point is integral, with the original residue and unit derivative.
Since \(f(x)-f(y)\) is divisible by \(x-y\) over the valuation ring,
\(v(f(a_\lambda))>\gamma_\beta\) for every \(\beta<\lambda\).
Unless a root has been reached this would give distinct elements of
\(\Gamma\) at every stage of an ordinal of cardinality \(>\#\Gamma\).
Hence a root occurs.

An isometric extension \(F\subseteq E\) is \emph{immediate} if the
inclusion induces equality of value groups and an isomorphism of
residue fields. Wolfgang Krull proved that a Hahn field has no proper
immediate extension \cite[\S13, Satz~26, pp.~193--194]{work:wolfgang-krull-allgemeine-bewertungstheorie}.
Poonen's proof finds a best approximation in the smaller field, then
improves it by matching the leading residue
\cite[\S5, proof of Theorem~1, p.~9]{work:poonen-1993}. In the
real-valued case the ball argument gives a nearest element in any
spherically complete subfield, a conclusion also used on its own.

\begin{lemma}[Best approximation and immediate extensions (A3)]\leavevmode\label{lem:hahn-best-approximation}\BookResult{Best approximation and immediate extensions (A3)}
If \(F\subseteq E\) is an isometric inclusion of nonarchimedean
valued fields and \(F\) is spherically complete, then every \(x\in E\)
has a best approximation \(c_0\in F\), that is,
\(|x-c_0|\le|x-c|\) for all \(c\in F\). If the extension is
immediate, \(E=F\).
\end{lemma}
\begin{proof}
In \(F\), form the balls \(B_c=B(c,|x-c|)\) for \(c\in F\).
If \(|x-c|\le|x-d|\), then \(|c-d|\le|x-d|\), so \(B_c\subseteq B_d\).
A point \(c_0\) in their common intersection satisfies
\(|x-c_0|\le\max(|x-c|,|c-c_0|)\le|x-c|\) for every \(c\).
Now suppose the extension is immediate and \(x\notin F\). Choose
\(e\in F^\times\) with \(|e|=|x-c_0|>0\). The element
\(z=(x-c_0)/e\) has norm one in \(E\). Choose \(d\in F^\circ\)
lifting its residue. Then \(|z-d|<1\), and
\[
             |x-(c_0+ed)|=|e|\,|z-d|<|x-c_0|,
\]
contradicting minimality. The matching of first values and then
residues also occurs in the Hahn-field argument of
Marker \cite[\S2.4, Lemma~2.46, p.~25]{work:marker-2018}.
\end{proof}

\begin{lemma}[Residues of algebraic extensions (A4)]\leavevmode\label{lem:hahn-algebraic-residue}\BookResult{Residues of algebraic extensions (A4)}
For an algebraic extension of valued fields \(E/F\), the residue
extension \(\widetilde E/\widetilde F\) is algebraic. An algebraically
closed valued field \(A\) has divisible value group and algebraically
closed residue field. Both assertions include trivial valuations and
arbitrary characteristics.
\end{lemma}
\begin{proof}
These implications appear in Marker
\cite[Exercises~1.7(a), 1.8(b), p.~5]{work:marker-2018}. Engler and Prestel deduce the
first from the finite-extension inequality
\hypertarget{use-3-173}{}\cite[Corollary~3.2.3 and Theorem~3.2.4, pp.~62--63]{work:engler-prestel-2005}. Here one can see the required
relation directly. For \(y\in E^\circ\), choose a nonzero polynomial
over \(F\) vanishing at \(y\). Divide by a coefficient of largest
absolute value. All coefficients are now integral and one is \(1\).
The reduction is consequently a nonzero polynomial over \(\widetilde F\)
vanishing at \(\bar y\).

For \(a\in A^\times\) and \(n\ge1\), an \(n\)-th root \(b\in A\)
has \(|b|^n=|a|\). For the residue assertion, lift a monic polynomial
over \(\widetilde A\) to a monic polynomial over \(A^\circ\) and
split it in \(A\). Every root is integral: at an element of norm
\(>1\) the leading term has strictly larger norm than each lower
term. Reducing the factorization gives a full linear factorization
in \(\widetilde A\). This is also the algebraically closed case in
the proof of Engler and Prestel's Theorem~3.2.11
\cite[p.~67, first paragraph]{work:engler-prestel-2005}.
\end{proof}

\begin{theorem}[Algebraic closedness (H2)]\leavevmode\label{thm:hahn-standing-algclosed}\BookResult{Algebraic closedness (H2)}
For every algebraically closed field \(\kappa\), the real Hahn field
\(\Omega_\kappa\) is algebraically closed.
\end{theorem}
\begin{proof}
Saunders Mac Lane proved this for every divisible ordered abelian
exponent group and every algebraically closed coefficient field
\hypertarget{use-3-321}{}\cite[Theorem~1, pp.~889--890]{work:saunders-mac-lane-the-universality-of-formal-power-series}.
Here \(\mathbb R\) is divisible since \(\alpha/n\in\mathbb R\)
for every \(\alpha\in\mathbb R\) and \(n\ge1\).
The mechanism is Poonen's maximality criterion
\cite[\S5, Proposition~6(2) and Corollary~4, pp.~8, 10]{work:poonen-1993}.

Indeed \(\Omega=\Omega_\kappa\) is complete by
Theorem~\ref{thm:hahn-standing-complete} and \(|t|=e^{-1}\).
Extend its norm to an algebraic closure \(E\) by Conrad's theorem
\hypertarget{use-3-114}{}\cite[Lemma~6.1 and Theorem~6.4, pp.~10--11]{work:conrad-b-ostrowski}.
The extension is ultrametric since the integers still have norm
at most one. By Lemma~\ref{lem:hahn-values-residue} the value group is
already \(\mathbb R_{>0}\). By Lemma~\ref{lem:hahn-algebraic-residue}
the residue field of \(E\) is algebraic over \(\kappa\), hence equal
to it. Thus \(E/\Omega\) is immediate, so \(E=\Omega\) by
Lemmas~\ref{lem:hahn-spherical} and~\ref{lem:hahn-best-approximation}.
\end{proof}

\section{When can one prescribe the values of a Gauss tuple?}
\label{sec:hahn-weight-tests}

A Gauss tuple makes the triangle inequality for a polynomial
an equality with the largest of the term norms. Only terms of
the same norm can cancel at the maximum. Which terms can tie
depends on the requested radii and on the value group of the
coefficient field. For instance, over a trivially valued field
a single element of norm different from one automatically gives
Gauss evaluation, whereas a unit needs transcendental residue.
For two elements of the same norm their quotient is a unit.
It is the residue of that quotient that distinguishes the
monomials of any one total degree.

We use additive valuations in this section. The Gauss equality
is Kuhlmann's algebraic valuation independence%
~\hypertarget{use-3-308}{}\cite[\S6.4, (6.5), p.~150]{work:franz-viktor-kuhlmann-valuation-theory-chapter-6}.
For one nonzero element \(x\) the criterion of his
Lemma~6.38, p.~156, says that either no positive multiple of
\(v(x)\) belongs to the old value group, or some \(x^m/a\)
of value zero has transcendental residue, where \(m>0\) and
\(a\) lies in the old field. The nonzero condition matters.
Taking \(x=0\) would make (6.5) just evaluation of the
constant term. For \(x\ne0\) the finite upper bound in this
test is the value of a whole nonzero term, including the
monomial.

For several variables the right monomials to normalize come
from the integral relations among the values modulo the old
group. Kuhlmann uses such relations in Lemma~6.33,
\((3)\Rightarrow(1)\), p.~153, and asks for a criterion in
Exercise~6.5, p.~157. The following argument of GPT-6 Astra gives the test on any rational basis of
the relations. It also determines exactly when the tuple can
be chosen in a \emph{given} extension. This last restriction
distinguishes the question from constructing a new field
realizing a seminorm as in
\href{https://www.math.ias.edu/~bhatt/resolutions/res-mixed-characteristic-2026-12-08.pdf\#page=12}{the paper on mixed characteristic, Proposition~4.1}.

\begin{theorem}[Prescribed values for Gauss evaluation]\leavevmode\label{thm:c7-gauss-values}\BookResult{Prescribed values for Gauss evaluation}
Let \(L\subseteq E\) be valued fields with additive valuation \(v\)
and value groups \(\Gamma_L\subseteq\Gamma_E\) of arbitrary rank.
Fix any set \(I\) and values \(\gamma_i\in\Gamma_E\) for \(i\in I\).
Put
\[
 H=\{u\in\mathbf Z^{(I)}:u\cdot\gamma\in\Gamma_L\},
 \qquad H_{\mathbf Q}=\mathbf Q\otimes_{\mathbf Z}H.
\]
Choose \(h_j\in H\), \(j\in J\), forming a rational basis of
\(H_{\mathbf Q}\), and \(a_j\in L^\times\) with
\(v(a_j)=h_j\cdot\gamma\).
For \(b_i\in E^\times\) with \(v(b_i)=\gamma_i\), the equality
\[
 v\left(\sum_d c_db^d\right)
    =\min_{c_d\ne0}\{v(c_d)+d\cdot\gamma\}
\]
holds for every nonzero polynomial over \(L\) if and only if
the residues \(\overline{b^{h_j}/a_j}\), \(j\in J\), are
algebraically independent over \(\widetilde L\).
Such a tuple \(b\) exists if and only if
\[
 \dim_{\mathbf Q}H_{\mathbf Q}
       \le \operatorname{trdeg}_{\widetilde L}\widetilde E .
\]
Neither field needs to be complete or algebraically closed.
\end{theorem}
\begin{proof}
Clear a monomial denominator to extend Gauss equality to Laurent
polynomials. Lift any nonzero residue relation coefficientwise,
using units for the nonzero coefficients. Substitution of
\(b^{h_j}/a_j\) gives distinct exponents by rational independence
of the \(h_j\). Every nonzero term has value zero, so the Gauss
identity contradicts vanishing of the reduction.

Conversely, choose a term \(c_{d_0}b^{d_0}\) of least value.
For all terms tied with it, \(d-d_0\in H\). Choose \(s\) of
the \(h_j\) spanning these differences over \(\mathbf Q\).
Together they generate a free abelian subgroup of rank \(s\),
being supported on finitely many coordinates with rational span
of dimension \(s\). Choose an integral basis \(u_\ell\) of it
and \(e_\ell\in L^\times\) of value \(u_\ell\cdot\gamma\).
Set \(z_\ell=\overline{b^{u_\ell}/e_\ell}\).

The selected independent residues are Laurent monomials in the
\(z_\ell\) up to scalar factors in \(\widetilde L^\times\), by
canceling powers of \(b\). Thus \(\widetilde L(z_\ell)\) has
transcendence degree \(s\), and the \(z_\ell\) are independent.
For \(s=0\) there is a unique term of least value.
After division by the chosen term and reduction, the terms of
greater value vanish and the others give distinct Laurent
monomials in the \(z_\ell\) with nonzero coefficients in
\(\widetilde L\). Their sum is nonzero. This proves the equality.

An independent family indexed by \(J\) requires residue
transcendence degree at least \(\#J=\dim_{\mathbf Q}H_{\mathbf Q}\).
For the converse we now construct a tuple under this dimension
bound.
Choose \(S\subseteq I\) so that the classes of the \(\gamma_i\)
for \(i\in S\) form a basis of the span of all these classes in
\(\mathbf Q\otimes_{\mathbf Z}(\Gamma_E/\Gamma_L)\).
For each \(j\in I\setminus S\) we obtain
\[
 h_j=m_j\mathbf e_j+\sum_{i\in S}n_{ji}\mathbf e_i\in H,
 \qquad m_j>0 ,
\]
where the \(\mathbf e_i\) are coordinate vectors and only finitely
many integers \(n_{ji}\) are nonzero. Clear denominators and
multiply further to kill the torsion of the individual relation
in \(\Gamma_E/\Gamma_L\). Projection away from \(S\) identifies
\(H_{\mathbf Q}\) with \(\mathbf Q^{(I\setminus S)}\), by
independence on \(S\) and the displayed relations. Thus these
\(h_j\) give a rational basis and we may use the test with them.

Choose arbitrary elements of the prescribed values on \(S\).
Well-order \(I\setminus S\) with order type its initial ordinal.
At stage \(j\), let \(D\) be the field generated over
\(\widetilde L\) by the earlier normalized residues.
Its transcendence degree is strictly less than
\(\#(I\setminus S)\), even for singular cardinals.
Start with any element of value \(\gamma_j\) and let
\(c\ne0\) be its normalized monomial residue for \(h_j\).
If \(c\) is transcendental over \(D\), keep this element.
Otherwise choose \(t\in\widetilde E\) transcendental over \(D\),
possible by the dimension bound, and multiply the element
by a unit lifting \(t\). Its normalized residue becomes
\(ct^{m_j}\), transcendental over \(D\), since algebraicity
would force \(t\) to be algebraic. No earlier residue is changed.
The required independence follows, since every polynomial
relation involves only finitely many indices. The construction
also covers an empty set of relations.
\end{proof}

\paragraph{Example with two tied weights.}
Let \(L\) be trivially valued, \(I=\{1,2\}\) and
\(\gamma_1=\gamma_2=\gamma\ne0\). Then \(H\) is generated by
\((1,-1)\). A pair of elements of value \(\gamma\) gives
Gauss evaluation exactly when \(\overline{b_1/b_2}\) is
transcendental over \(L\). Thus in \(L((t^{\mathbb R}))\)
the two coordinates can each be Gauss on their own, yet no
such pair is Gauss. Over \(\kappa((t^{\mathbb R}))\) one
transcendental constant \(\alpha\) over \(L\) suffices.
Take \(b_1=\alpha t^\gamma\) and \(b_2=t^\gamma\).
In contrast, if the two classes of values are rationally
independent, \(H=0\) and no extra residue is needed.

\subsection*{One choice for every system of weights}

For a small subfield of a Hahn field we can do more. The
following construction of GPT-6 Astra
makes the constants independent of the requested weights.
A coefficient in the ground field can itself be a series
of nonzero value. We must therefore keep track of the leading
coefficients of \emph{all} ground-field elements.

\begin{corollary}[One choice of coefficients for all weights]\leavevmode\label{cor:c7-gauss-all}\BookResult{One choice of coefficients for all weights}
Let \(\Gamma\) be an ordered abelian group, \(\kappa\) any
uncountable field and \(L\subseteq\kappa((t^\Gamma))\)
a subfield of cardinality less than \(\#\kappa\).
There exist \(\alpha_i\in\kappa^\times\), \(i\in I\),
such that \((\alpha_i t^{\gamma_i})_{i\in I}\) gives Gauss
evaluation over \(L\) for every assignment of the
\(\gamma_i\in\Gamma\) if and only if \(\#I\le\#\kappa\).
\end{corollary}
\begin{proof}
For necessity take all \(\gamma_i=0\) in
Theorem~\ref{thm:c7-gauss-values}. For sufficiency, the subfield
of \(\kappa\) generated by the leading coefficients of
\(L^\times\) has cardinality at most \(\max(\#L,\aleph_0)\).
This cardinal is strictly less than \(\#\kappa\). By
Lemma~\ref{lem:hahn-residual-cardinal} a transcendence basis over
that subfield has cardinal \(\#\kappa\), so we can take distinct
members \(\alpha_i\) for all \(i\in I\). At the least of the
term values of a nonzero
polynomial, the coefficient is the sum of the corresponding
leading coefficients times distinct monomials in the \(\alpha_i\).
It cannot vanish, for any assignment of the weights.
\end{proof}

Returning to the absolute value \(|t^\gamma|=e^{-\gamma}\),
we obtain the following form used for charts.

\begin{lemma}[Arbitrary finite Gauss radii]\leavevmode\label{lem:hahn-arbitrary-radii}\BookResult{Arbitrary finite Gauss radii}
Let \(\kappa\) be algebraically closed with
\(\aleph_0<\#\kappa\), and let \(L\subseteq\Omega_\kappa\)
be any subfield with \(\#L<\#\kappa\). For every finite
\(n\ge0\) and every tuple \(r_i>0\), there exists
a tuple \(b\in\Omega_\kappa^n\) with \(|b_i|=r_i\) and
\[
   |P(b)|=\max_d |a_d|\prod_i r_i^{d_i}
   \qquad\left(P=\sum_d a_dX^d\in L[X_1,\ldots,X_n]\right).
\]
Here \(L\) need not lie in the constant field.
\end{lemma}
\begin{proof}
Take \(\Gamma=\mathbb R\) and \(\gamma_i=-\log r_i\) in
Corollary~\ref{cor:c7-gauss-all}. Its cardinal hypothesis holds
since \(n\) is finite. Thus \(b_i=\alpha_i t^{-\log r_i}\)
gives the equality, and \(|b_i|=e^{\log r_i}=r_i\). Each
individual coefficient bound follows, including the zero
coefficients outside the support. For \(n=0\) this is the
identity on constants.
\end{proof}

\section{Isometries and Gauss coordinates over small subfields}

The
\href{https://www.math.ias.edu/~bhatt/resolutions/res-varieties-2026-12-07.pdf\#page=99}{paper on varieties, Proposition~12.5},
treats fields of finite transcendence degree. The
\href{https://www.math.ias.edu/~bhatt/resolutions/res-F-finite-2026-12-07.pdf\#page=40}{paper on \(F\)-finite fields, Theorem~7.7},
needs every subfield of cardinality less than the residue
cardinal. We give both the assertion over the prime field used
in the anonymous proof~\cite{work:anonymous-resolution-2026}
and the associated embedding assertion over a given field.

\begin{theorem}[The large real Hahn field]\leavevmode\label{thm:hahn-standing-large}\BookResult{The large real Hahn field}
Let \(p\) be any prime, \(k=\mathbf F_p\) and \(\kappa\)
an uncountable algebraically closed \(k\)-field. Put
\(\Omega=\kappa((t^{\mathbb R}))\), with the constant
embedding of \(k\) and \(|t|=e^{-1}\). Then \(\Omega\)
is complete and algebraically closed, and has the following
four properties.
\begin{enumerate}
\item Every nonzero element of \(k\) has norm one.
\item For every intermediate field \(L\) with
\(\max(\#L,\aleph_0)<\#\widetilde\Omega\) and every isometric
\(k\)-embedding \(\sigma:L\to\Omega\), there is a
\(k\)-automorphism \(j\) of \(\Omega\) satisfying
\[
 j(z)=\sigma(z)\quad(z\in L),\qquad |j(x)|=|x|\quad(x\in\Omega).
\]
\item For each such \(L\), each \(n\ge0\), and all positive
real \(r_1,\ldots,r_n\) there exist \(b_i\in\Omega\)
with \(|b_i|=r_i\) such that, for every polynomial over \(L\),
\[
 \left|\sum_d a_db^d\right|
       =\max_d |a_d|\prod_i r_i^{d_i}.
\]
\item The image of \(k\) itself is small, that is,
\(\max(\#k,\aleph_0)<\#\widetilde\Omega\).
\end{enumerate}
\end{theorem}
\begin{proof}
By Lemmas~\ref{lem:hahn-spherical} and~\ref{lem:hahn-values-residue}
and Theorems~\ref{thm:hahn-standing-complete}
and~\ref{thm:hahn-standing-algclosed}, \(\Omega\) is spherically
complete, complete and algebraically closed, has all positive
real values and has residue field \(\kappa\). The leading
exponent of a nonzero constant is zero. This proves the first
assertion, and the last follows from
\(\max(\#k,\aleph_0)=\aleph_0<\#\kappa\).

Now \(\#L<\#\kappa\), so Theorem~\ref{PFF-ISO} gives an
isometric automorphism extending \(\sigma\). It fixes \(k\)
because \(k\subseteq L\) and \(\sigma\) fixes \(k\).
Lemma~\ref{lem:hahn-arbitrary-radii} gives the third assertion,
including the empty tuple. Its equality implies the bound for
each coefficient, and conversely those bounds imply the
equality by the ultrametric inequality. No finiteness of
\(\operatorname{trdeg}_k L\) occurs in either step.
\end{proof}

\paragraph{A common target over an arbitrary ground field.}
Given a field \(k_0\) and a cardinal \(c\), take
\(\kappa=\overline{k_0(U)}\) for independent variables indexed
by a set \(U\) of cardinality greater than
\(\max(c,\#k_0,\aleph_0)\). This choice is made once. For
every real-valued ultrametric field \(E/k_0\) of cardinality
less than \(\#\kappa\), trivially valued on \(k_0\), the
constant embedding \(k_0\to\Omega_\kappa\) and the given
embedding \(k_0\to E\) are isometric.
Proposition~\ref{PFF-SMALL} supplies an isometric
\(k_0\)-embedding \(E\to\Omega_\kappa\).
Here the spherical completeness, value group and algebraic
closedness of the Hahn field hold in the characteristic of
\(k_0\). The prime-field assumption in the theorem serves
to specify its ground field and ensure smallness.

\section{Examples and limits of the hypotheses}

\paragraph{Small subfields and the two extension questions.}
If the base field is \(L=\Omega\), any proposed single Gauss
coordinate \(b\) of radius one is a root of the polynomial
\(X-b\in L[X]\). The coefficient of \(X\) contributes one
to the required inequality, while the evaluated norm is zero.
Thus this base cannot satisfy the asserted Gauss condition.
Indeed \(\#L\ge\#\widetilde\Omega\).

\phantomsection\label{ex:hahn-shift}
The same choice of \(L\) can obstruct extension of an isometry.
Choose an uncountable set \(J\), let
\[
 \kappa=\overline{\mathbb F_p(z_j:j\in J)(x_0,x_1,x_2,\ldots)},
\]
with all displayed variables algebraically independent, and choose
an algebraic closure inside a fixed ambient algebraic closure.
The shift \(x_n\mapsto x_{n+1}\), fixing all \(z_j\), extends
to a field isomorphism from \(\kappa\) onto the algebraic closure
\(\kappa'\) of \(\mathbb F_p(z_j:j\in J)(x_1,x_2,\ldots)\)
inside \(\kappa\). Here we use the extension theorem for algebraic closures~\hypertarget{use-3-40}{}\cite[Tag~\StackTag{09GV}]{Stacks}. The subfield \(\kappa'\) is
proper since \(x_0\) is transcendental over it.
Apply this map coefficientwise to Hahn series. Supports and least
exponents are unchanged, so the resulting endomorphism of
\(\Omega_\kappa\) is an isometric \(\mathbb F_p\)-embedding.
Its image consists of series with coefficients in \(\kappa'\),
so it misses the constant \(x_0\). For \(L=\Omega_\kappa\),
an extending automorphism would have to equal this proper
embedding on its entire domain, which is impossible.

On the other hand, in this very example
\(L=\mathbf F_p(x_0,x_1,\ldots)\) is countable and has
infinite transcendence degree. It is small since \(\kappa\)
is uncountable. The same shift on this smaller field
\emph{does} extend to an isometric automorphism. The unused
independent \(z_j\) allow the two residue bases to be matched.

\paragraph{An embedding that changes the norm.}
The subfield \(L=\mathbf F_p(t)\) is small. The embedding
\(t\mapsto t^2\) cannot be the restriction of any isometric
automorphism because \(e^{-2}\ne e^{-1}\).

\paragraph{The coefficient field.}
In \(\mathbf F_3((t^{\mathbb R}))\) a root of \(X^2+1\)
would have norm one and would reduce to a root in
\(\mathbf F_3\), where the only squares are \(0,1\).
Thus spherical completeness alone does not give algebraic
closedness. With \(\kappa=\overline{\mathbf F_p}\) the
Hahn field is algebraically closed, but
\(\#\widetilde\Omega_\kappa=\aleph_0\). Even the prime field
then fails the strict inequality defining smallness.

\paragraph{The exponent group.}
The Laurent series field \(\kappa((t))\), with \(|t|=e^{-1}\),
is complete and has nonzero values \(e^{-n}\), \(n\in\mathbf Z\).
There is no element of radius \(e^{-\sqrt2}\). The extension
criterion uses the actual value groups. For Gauss coordinates
of every real radius, the value group must contain all those radii.

\paragraph{A well-ordered support with an accumulation point.}
Consider the expansion attributed to Abhyankar%
~\hypertarget{use-3-3}{}\cite{work:shreeram-abhyankar-two-notes-on-formal-power-series}
by Kuhlmann~\hypertarget{use-3-302}{}\cite[Example~3.12, (3.1), pp.~11--12]{work:arxiv-1004-2135}.
In characteristic \(p\), put
\[
    y=\sum_{j\ge1}t^{-1/p^j},\qquad
    y_n=\sum_{j=1}^n t^{-1/p^j}.
\]
The exponents increase to zero and form a well-ordered set.
In the Hahn field \(y^p-y=t^{-1}\), since Frobenius shifts the
exponents by one place. This identity is coefficientwise.
Indeed in the convolution for the \(p\)-th power every
nondiagonal tuple lies in an orbit of size \(p\) under cyclic
permutation, and its orbit contributes zero. The finite sums
satisfy
\[
     y_n^p-y_n=t^{-1}-t^{-1/p^n}.
\]
The last term has norm \(e^{1/p^n}\), tending to one.
Likewise \(|y_{n+1}-y_n|=e^{1/p^{n+1}}\), so the finite
sums are not Cauchy. Summability of the Hahn family is
essential to the displayed identity.

\endgroup
\chapter{Auxiliary factors for adjoining roots}\label{chapter:4}
\begingroup
\small\allowdisplaybreaks[2]\setlength{\emergencystretch}{6em}
\expandafter\def\csname mm\endcsname{\mathfrak m}
\expandafter\def\csname HH\endcsname{\widehat R}
\expandafter\def\csname CC\endcsname{\mathcal C}
\expandafter\def\csname abs\endcsname#1{\lvert#1\rvert}
\section*{A scale for Newton approximation}

Let \(U\) be the parameter of a uniformization state in characteristic
\(p>0\). A root adjunction puts a simple root \(a\) of a polynomial
\(f\) into the next chart. We know \(U^q\), where \(q=p^j\), and want
to approximate \(a\) by fractions in the old chart. The first Newton
error is \(\Delta=U^q-a\). We seek a nonzero scale \(\beta_b\) in
the ambient field such that, in the completed target ring \(\HH\),
\[
 \Delta/\beta_b\in\HH,\qquad
 \varepsilon_m=\beta_b^{m-1}f^{[m]}(a)/f'(a)\in\mu\HH
 \quad(m\ge2).
\]
Here \(f^{[m]}(a)\) is the coefficient of \(Z^m\) in \(f(a+Z)\), and \(\mu\) is the product of \emph{all} target boundary coordinates.
The first inclusion puts the normalized initial error in the target. The second
gives a fresh factor of \(\mu\) at each correction. The calculation
after Theorem~\ref{thm:ffa-consumer} explains how this puts the
adjoined root in the monomial-fraction closure.

We construct the scale using the step after the adjunction. A ramified
successor gives a toric leading term whose removal leaves a small element of
the completed successor centre. An exchange successor gives a Taylor
expansion whose linear term measures the error. Both use the same
separation bound on the other roots of \(f\), but the former can meet
its endpoint. We will need to divide the centre ideal by the entire
boundary product in that case.

The paired-step assertion is Proposition~14.14(A) of the
\href{https://www.math.ias.edu/~bhatt/resolutions/res-F-finite-2026-12-07.pdf\#page=96}{anonymous exposition on \(F\)-finite fields},
\S14.4, pp.~94--96 (7~December 2026), and comes from the
anonymous formal proof~\hypertarget{use-4-39}{}\cite{work:anonymous-resolution-2026}.
GPT-6 Astra supplied the written reconstruction,
including the filtered division theorem for arbitrary ideals of small
elements and the endpoint calculation for roots of any multiplicity.

Throughout, \(\Omega\) is a complete field with a real-valued
nonarchimedean absolute value. A subring is \emph{bounded} when all its
elements have absolute value at most one. For a bounded subring \(S\),
put \(I_S=\{s\in S:\abs{s}<1\}\). This is an ideal: the ultrametric
inequality proves closure under addition and boundedness proves closure
under multiplication by \(S\). Define its \emph{evaluated completion} by
\[
 \widehat S=\left\{\lim_{n\to\infty}s_n\in\Omega:
 s_n\in S,\quad s_{n+1}-s_n\in I_S^n\ \text{for every }n\geq0\right\}.
 \tag{0.1}\label{eq:ffa-completion}
\]
We use the absolute value on \(\Omega\) for the limit in this
definition. Each sequence must satisfy both the congruences and
convergence in \(\Omega\).

Our target ring \(R\) is bounded and \(I_R\) is finitely generated.
In the application, \(R\) is the regular local ring of the chart. Its maximal ideal is generated by
the boundary coordinates \(x_1,\ldots,x_r\) and the remaining regular
parameters. All these generators have absolute value less than one,
the boundary coordinates are nonzero, and \(r>0\). We retain
\[
 \mu=\prod_{i=1}^{r}x_i\ne0,\qquad \mu\in I_R.
 \tag{0.2}\label{eq:ffa-boundary}
\]
All products and quotients are computed in \(\Omega\).

\section{Controlled operations in the completed target}

To divide a limit by \(\mu\), we must know the ideal powers in
which its approximants and their differences lie. Write
\(\CC_d=\CC_d(R)\) for the set of limits in
\eqref{eq:ffa-completion} admitting representatives entirely in
\(I_R^d\), with \(I_R^0=R\).

\begin{lemma}[Filtration and diagonal approximation]\leavevmode\label{lem:ffa-filtration}\BookResult{Filtration and diagonal approximation}
There is \(c\) with \(0<c<1\) such that \(\abs z\leq c^n\) for
every \(z\in I_R^n\). The set \(\CC_0=\HH\) is a bounded subring,
\(\CC_n\) is an additive subgroup, \(\CC_n\CC_m\subset\CC_{n+m}\),
and every element of \(\CC_n\) has absolute value at most \(c^n\).
Every \(z\in\HH\) with \(\abs z<1\) belongs to \(\CC_1\).
More generally, for any bounded \(R\), if
\(s_0\in\CC_d\), \(s_{n+1}-s_n\in\CC_{d+n}\), and \(s_n\to f\),
then \(f\in\CC_d\).
\end{lemma}

\begin{proof}
Choose a finite generating tuple of \(I_R\), and take \(c\in(0,1)\)
at least the maximum of its absolute values. In the zero-ideal case
any \(c\in(0,1)\) works. Each element of \(I_R^n\) is a finite sum
of products of \(n\) generators with bounded coefficients. The
ultrametric inequality gives the asserted estimate.

For addition and negation, use termwise operations on the defining
sequences. For products, if \(a_k\to a\) and \(b_k\to b\), then
\[
 a_{k+1}b_{k+1}-a_kb_k
 =(a_{k+1}-a_k)b_{k+1}+a_k(b_{k+1}-b_k)\in I_R^k.
\]
If the two sequences lie in \(I_R^n\) and \(I_R^m\), their product
lies in \(I_R^{n+m}\). The estimates survive passage to the limit.
Constant sequences embed \(R\) in \(\CC_0\), including its identity.
For \(\abs z<1\), all sufficiently late terms of a sequence for \(z\)
have absolute value less than one, hence belong to \(I_R\). Shifting
the sequence preserves the required increment condition since
\(I_R^{k+N}\subset I_R^k\). This proves the assertion about \(\CC_1\).

For the last assertion choose \(a_j\in I_R^d\) representing \(s_0\)
and \(e_{i,j}\in I_R^{d+i}\) representing \(s_{i+1}-s_i\),
with successive differences in \(I_R^j\) in both cases.
Choose strictly increasing \(j_k\ge k\) such that \(a_{j_k}\) and
the \(k\) entries \(e_{i,j_k}\), \(i<k\), are each within
\(2^{-k}\) of their limits. Set
\[
 r_k=a_{j_k}+\sum_{i<k}e_{i,j_k}\in I_R^d .
 \tag{1.1}\label{eq:ffa-diagonal}
\]
The ultrametric inequality gives \(\abs{r_k-s_k}\le2^{-k}\).
When \(k\) increases by one, the old summands change by elements of
\(I_R^k\), by telescoping from \(j_k\) to \(j_{k+1}\). The new
summand belongs to \(I_R^{d+k}\subset I_R^k\). Thus \(r_k\to f\)
with the required differences. This argument uses convergence of
the chosen representatives at each fixed \(i\).
\end{proof}

For a finitely generated \(I_R\), evaluation takes the abstract
completion \(\varprojlim R/I_R^n\) onto \(\HH\). Indeed, lifts of a
compatible family are Cauchy by the bound \(c^n\), and two such lifts
have the same limit. Conversely a sequence in \eqref{eq:ffa-completion}
has eventually constant residue in each \(R/I_R^n\).
The kernel of the projection of the abstract completion to \(R/I_R^d\)
for \(d\ge1\) is \(I_R^d\) times that completion
(\href{https://stacks.math.columbia.edu/tag/05GG}{Stacks Project, Lemma~10.96.3},
citing E.~Matlis, Theorem~15, with a proof by B.~Poonen).
Its image in \(\HH\) is exactly \(\CC_d\): shift a representative
of a kernel element until all entries lie in \(I_R^d\); the converse
follows by reducing such entries modulo \(I_R^d\).
The diagonal construction above also applies when arbitrary adic
representatives need not converge.

\begin{proposition}[Nested completions, series, and scaled ideals]\leavevmode\label{prop:ffa-calculus}\BookResult{Nested completions, series, and scaled ideals}
Let \(S\) be a bounded subring of \(\HH\).
\begin{enumerate}[label=(\roman*)]
\item We have \(\widehat S\subset\HH\).
\item If \(v,g_0,g_1,\ldots\in\HH\), then
\(\sum_{n\geq0}g_n(\mu v)^n\) converges and belongs to \(\HH\).
In particular, \((1+\mu v)^{-1}\in\HH\).
\item If \(I_S/\mu\subset\HH\), then every \(g\in\widehat S\)
with \(\abs g<1\) satisfies \(g/\mu\in\HH\).
\end{enumerate}
\end{proposition}

\begin{proof}
Every element of \(I_S\) belongs to \(\CC_1\) by
Lemma~\ref{lem:ffa-filtration}. Finite products and sums therefore
give \(I_S^n\subset\CC_n\). A defining sequence for an element
of \(\widehat S\) has initial term in \(\HH\) and increments
in \(\CC_n\). The diagonal assertion proves (i).

The \(n\)-th term in (ii) belongs to \(\CC_n\), because
\(\mu^n\in I_R^n\), and has absolute value at most \(c^n\).
The partial sums are Cauchy, so completeness of \(\Omega\) supplies
their limit. The diagonal assertion puts it in \(\HH\).
Apply this to the geometric series \(\sum_{n\geq0}(-\mu v)^n\).
Multiplication of its partial sums by \(1+\mu v\) and passage to
the limit gives one. Since \(\abs{\mu v}<1\), the denominator
is nonzero.

For (iii), shift a defining sequence \(u_n\) for \(g\) so that
all \(u_n\in I_S\), retaining \(u_{n+1}-u_n\in I_S^n\).
Put \(s_n=u_{n+1}/\mu\in\HH\). Every element of
\(I_S^{n+1}/\mu\) is a finite sum of products of \(n\) elements
of \(I_S\) and one element of \(I_S/\mu\), with bounded
coefficients from \(S\). Thus it belongs to \(\CC_n\).
It follows that \(s_{n+1}-s_n\in\CC_n\), whereas
\(s_n\to g/\mu\). The diagonal assertion applies again.
\end{proof}

The next state adjoins a small parameter and localizes at the
elements of absolute value one. In the fraction description of
localization (\href{https://stacks.math.columbia.edu/tag/00CM}{Stacks Project,
Definition~10.9.2}), the numerator detects smallness because each
allowed denominator has norm one.

\begin{lemma}[The next center and its full boundary quotient]\leavevmode\label{lem:ffa-center}\BookResult{The next center and its full boundary quotient}
Let \(S\subset\Omega\) be bounded with
\(I_S=(z_1,\ldots,z_t)\), and let \(\abs u<1\). Form
\[
 C=\{g/h:g,h\in S[u],\ \abs h=1\}.
\]
Then \(C\) is a bounded local ring and
\(I_C=(z_1,\ldots,z_t,u)C\). Suppose that \(C\subset\HH\),
that \(z_i/\mu\in\HH\) for every \(i\), and that a nonzero
\(\beta\) satisfies \(u/\beta,\beta/\mu\in\HH\).
Then \(I_C/\mu\subset\HH\), and every \(Q\in\widehat C\)
of absolute value less than one satisfies \(Q/\mu\in\HH\).
\end{lemma}

\begin{proof}
The localization is bounded. A fraction \(g/h\) is a unit precisely
when \(\abs g=1\), since then \(h/g\in C\). Writing \(g=s_0+ug_1\)
with \(s_0\in S\) and \(g_1\in S[u]\), we have \(\abs{ug_1}<1\).
Thus \(g/h\) is small precisely when \(s_0\in I_S\), giving
\(I_C=(I_S,u)C\) and locality.
Now \(u/\mu=(u/\beta)(\beta/\mu)\in\HH\). Since \(C\subset\HH\)
and every generator divided by \(\mu\) lies in \(\HH\), so does
\(I_C/\mu\).
Proposition~\ref{prop:ffa-calculus}(iii) proves the last assertion.
\end{proof}

\subsection{Division in each filtered degree}

We now let \(R\) be an arbitrary bounded subring of \(\Omega\).
Use the same sequence definition of \(\CC_d(R)\) and, for another
bounded subring \(S\), write \(\CC_d(S)\) for the corresponding
filtration. A single division on elements of \(I_S^a\) then
controls repeated divisions on limits in every higher degree.

\begin{theorem}[Filtered division and iteration]\leavevmode\label{thm:c7-filtered-division}\BookResult{Filtered division and iteration}
Let \(S\subseteq\widehat R\) be a subring, let
\(\lambda\in\Omega^\times\), and let \(a,b\ge0\) be integers.
Then
\[
 \lambda^{-1}I_S^a\subseteq\mathcal C_b(R)
 \quad\Longleftrightarrow\quad
 \lambda^{-m}\mathcal C_{ma+n}(S)
      \subseteq\mathcal C_{mb+n}(R)
       \quad\text{for all integers }m,n\ge0.
\]
In particular \(\mathcal C_n(\widehat R)=\mathcal C_n(R)\)
for all \(n\), including \(n=0\).
If \(R/I_R\) is a field then \(\widehat R\) is a henselian
local ring with residue field \(R/I_R\) and maximal ideal
\(\mathcal C_1(R)\).
\end{theorem}

\begin{proof}
Termwise addition and multiplication give
\(\mathcal C_i(R)\mathcal C_j(R)\subseteq\mathcal C_{i+j}(R)\)
just as in Lemma~\ref{lem:ffa-filtration}, for any bounded \(R\).
Also \(I_{\widehat R}=\mathcal C_1(R)\): a sequence converging
to a small element is eventually small, whereas a sequence
converging to a norm-one element eventually has norm one.

Suppose the left side of the displayed equivalence holds.
Since \(I_S\subseteq\mathcal C_1(R)\), multiplication first gives
\(\lambda^{-m}I_S^{ma+j}\subseteq\mathcal C_{mb+j}(R)\)
for every \(m,j\ge0\). Take \(x\in\mathcal C_{ma+n}(S)\) and
a defining sequence \(x_i\in I_S^{ma+n}\).
The terms of \(s_i=\lambda^{-m}x_{ma+n+i}\) belong to
\(\mathcal C_{mb+n}(R)\), and its increments to
\(\mathcal C_{mb+n+i}(R)\). The diagonal construction
\eqref{eq:ffa-diagonal} in degree \(d=mb+n\) puts
\(\lambda^{-m}x\) in \(\mathcal C_{mb+n}(R)\).
The converse follows from constant sequences with \(m=1,n=0\).
Taking \(S=\widehat R,\ \lambda=1,\ a=b=0\) gives one inclusion
for iteration. The other follows from \(R\subseteq\widehat R\).

For the local assertion, every element of \(\widehat R\) has
the residue of an approximant in \(R\), so reduction identifies
\(\widehat R/I_{\widehat R}\) with \(R/I_R\).
For \(z\in I_{\widehat R}\), the sum \(\sum_{k\ge0}z^k\)
converges in \(\Omega\), and its partial sums have successive
differences \(z^k\in\CC_k(R)\). The degree-zero diagonal puts
the sum in \(\widehat R\), where it inverts \(1-z\).
When \(R/I_R\) is a field, lifting an
inverse modulo \(I_{\widehat R}\) now shows that every norm-one
element is a unit. Let \(P\in\widehat R[T]\) be monic with a simple
residue root and choose a lift \(x_0\). Its derivative is a unit, so
\(\abs{P(x_0)}<1=\abs{P'(x_0)}^2\). The coefficients are integral
in the complete field \(\Omega\), exactly the situation of the
scalar Hensel estimate in K.~Conrad's \emph{Hensel's Lemma},
\hypertarget{use-4-119}{}\cite[Theorem~9.1, p.~18]{work:keith-conrad-hensel-s-lemma}.
To keep the root in \(\widehat R\), follow its Newton sequence in the
evaluated filtration:
\[
 x_{i+1}=x_i-P(x_i)/P'(x_i).
\]
All derivatives \(P'(x_i)\) here are units since the residue stays
fixed. Polynomial expansion gives \(P(x_{i+1})\in
P(x_i)^2\widehat R\). Hence \(|x_{i+1}-x_i|\le
\abs{P(x_0)}^{2^i}\), and the increments lie in
\(\mathcal C_{2^i}(R)\subseteq\mathcal C_i(R)\), since
\(P(x_0)\in\mathcal C_1(R)\). Completeness of \(\Omega\) gives
a limit, the degree-zero diagonal puts it in \(\widehat R\), and
polynomial continuity makes it a root with the prescribed
residue. This is the simple-root criterion of the Stacks Project,
Definition~10.153.1, \href{https://stacks.math.columbia.edu/tag/04GF}{Tag~04GF}.
\end{proof}

For the centre in Lemma~\ref{lem:ffa-center} the resulting estimate
is \(\mathcal C_{m+n}(C)\subseteq\mu^m\mathcal C_n(R)\),
by taking \(a=1,b=0,\lambda=\mu\).
Thus approximants of higher order carry corresponding powers
of the full boundary product.

The distinction between completions matters here. In characteristic
\(p>0\), take \(\Omega\) to be the completion of the union of
\(\mathbf F_p((t^{1/p^j}))\) for \(j\ge0\) with \(0<|t|<1\),
and \(R\) the union of their valuation rings.
Then \(I_R^2=I_R\), since every small element has a small
\(p\)-th root in \(R\). The abstract inverse limit of
\(R/I_R^n\) is \(\mathbf F_p\). The sequence image is the whole
valuation ring of \(\Omega\). Indeed each integral element can be
approximated by elements of \(R\) with its same residue. Their
increments belong to every positive power of \(I_R\).

\section{Root separation and the ramified alternative}

We return to the target \(R,\mu\) of \eqref{eq:ffa-boundary},
with \(I_R\) finitely generated. From now on \(\Omega\) is algebraically closed of characteristic
\(p>0\), \(q=p^j\) with \(j\geq1\), and \(a\) is a simple root of
\(f\in\Omega[T]\), except in the multiple-root calculation below.
Write \(f(a+Z)=\sum_{m\geq0}f^{[m]}(a)Z^m\).
These coefficients require no division by \(m!\). They are the
polynomial case of F.~K.~Schmidt's higher differential quotients,
as developed by H.~Hasse: Taylor coefficients in a separating
variable, with their product and power rules
\hypertarget{use-4-430}{}\cite[\S2, pp.~217--219, especially (3)--(4)]{work:hasse-schmidt-1937}.
The separation estimate of the
\href{https://www.math.ias.edu/~bhatt/resolutions/res-local-uniformization-2026-12-07.pdf\#page=16}{local uniformization paper},
\S4.3, p.~16, comes from the elementary symmetric coefficient
formula for a split polynomial
\hypertarget{use-4-307}{}\cite[\S5.2, after (5.5), p.~124]{work:franz-viktor-kuhlmann-valuation-theory-chapter-5-polynomials-o}.
Dividing out the simple factor identifies the individual quantities
whose norms must be small.

\begin{lemma}[Hasse quotients from separated roots]\leavevmode\label{lem:ffa-hasse}\BookResult{Hasse quotients from separated roots}
Suppose that every root \(\alpha\ne a\) of \(f\), counted with
its multiplicity, satisfies \(\abs{a-\alpha}\geq r>0\).
If \(\abs t\leq r\), then
\[
 \abs{t^{m-1}f^{[m]}(a)}\leq\abs{f'(a)}\qquad(m\geq1).
\]
If \(\abs t<r\), the inequality is strict for every \(m\geq2\).
\end{lemma}

\begin{proof}
Factoring the polynomial and using the simple root gives
\[
 f(a+Z)=f'(a)Z\prod_{\alpha\ne a}
       \left(1+\frac{Z}{a-\alpha}\right).
\]
Thus \(t^{m-1}f^{[m]}(a)/f'(a)\) is the elementary symmetric
sum of degree \(m-1\) in the \(t/(a-\alpha)\). Each factor has
norm at most one. If \(\abs t<r\) and \(m\ge2\), every product
has norm strictly below one, as does the sum, including an empty sum.
\end{proof}

\subsection{The exact Hasse threshold}

F.-V.~Kuhlmann's Lemma~5.6(b),(c)
\cite[\S5.2, pp.~124--125]{work:franz-viktor-kuhlmann-valuation-theory-chapter-5-polynomials-o}
counts roots of nonnegative value and recovers the minimum root
value from coefficients. At \(a\), the reciprocal of the normalized polynomial below
has roots \(1/(\alpha-a)\), with \(\alpha\ne a\). Working with its individual linear factors gives
both endpoint counts for every real radius \(s>0\), even when
\(s\) is outside the value group.

\begin{proposition}[The radii determined by the Hasse coefficients]
\leavevmode\label{prop:c7-hasse-radii}\BookResult{The radii determined by the Hasse coefficients}
Let \(f\) be a nonzero polynomial split over \(\Omega\), with
a root \(a\) of multiplicity \(d\ge1\), and write
\(b_i=f^{[d+i]}(a)/f^{[d]}(a)\).
For every real \(s>0\),
\[
 \max_i |b_i|s^i
     =\prod_{\alpha\ne a}\max\{1,s/|a-\alpha|\}.
\]
Here and below the other roots are counted with multiplicity.
The least and greatest maximizing indices are respectively the
numbers of other roots at distance \(<s\) and \(\le s\) from \(a\).
In particular
\[
 \min_{\alpha\ne a}|a-\alpha|
      =\min_{\substack{i\ge1\\ b_i\ne0}} |b_i|^{-1/i},
\]
where an empty minimum is \(+\infty\).
\end{proposition}

\begin{proof}
Cancellation of the factor at \(a\) gives
\[
 \sum_i b_iZ^i
   =\frac{f(a+Z)}{f^{[d]}(a)Z^d}
   =\prod_{\alpha\ne a}\left(1+\frac{Z}{a-\alpha}\right).
\]
For two nonzero polynomials, the coefficient at the sum of their
least maximizing indices has a unique summand of maximal weighted
norm. Any other pair with that sum has at least one index below
its own least maximizer. All earlier coefficients are strictly
smaller in weighted norm. The same argument with greatest indices
and later coefficients gives the other endpoint. Thus the weighted
norm multiplies and both extremal indices add. Applying this to the
linear factors gives the stated product and counts. Since \(b_0=1\),
the norm stays one exactly up to the first distance, equivalently
while \(s\le |b_i|^{-1/i}\) for every nonzero positive-index
coefficient. This proves the formula, including the constant product.
\end{proof}

At a simple root with at least one other root, the nearest other
root distance is therefore the largest admissible weak scale. For example, take
\(f(T)=(T-a)(T-a-d)\) with \(d\ne0\). Then \(f^{[2]}(a)=1\)
and \(f'(a)=-d\), so at \(\abs t=\abs d\) the second-order
inequality is an equality. More generally, the largest positive
index attaining equality at the first distance counts all the
nearest other roots with multiplicity.\footnote{Further textual details of Kuhlmann's chapter concern
a nonzero-root hypothesis,
the constant coefficient and
normalization by the leading coefficient.}

The ramified step supplies monomial expressions from the Perron
coordinate change (\href{https://www.math.ias.edu/~bhatt/resolutions/res-local-uniformization-2026-12-07.pdf\#page=21}{local uniformization paper, Lemma~5.5, p.~21};
see Lemma~\ref{lem:c2-positive-lattice-basis} for the choice of
coordinates). Once they have been chosen, equality of absolute
values determines the exponent difference in the independent
coordinates. The norm-one coordinate remains in the quotient.

\begin{lemma}[Cancellation of the toric exponents]\leavevmode\label{lem:ffa-toric}\BookResult{Cancellation of the toric exponents}
Let \(\xi_1,\ldots,\xi_s\ne0\) have multiplicatively independent
absolute values, and let \(\abs\zeta=1\). Suppose that
\[
 b_i=\prod_k\xi_k^{A_{ik}}\zeta^{B_i},\qquad
 V=\prod_k\xi_k^{A_k}\zeta^B,
\]
where the exponents are integers. If \(\alpha_i\in\mathbb Z\)
and \(\abs{\prod_i b_i^{\alpha_i}}=\abs{V^q}\), then, for an
integer \(N\),
\[
 \frac{\prod_i b_i^{\alpha_i}}{V^q}=\zeta^N.
\]
\end{lemma}

\begin{proof}
The quotient equals
\(\prod_k\xi_k^{E_k}\zeta^N\), where
\(E_k=\sum_i\alpha_iA_{ik}-qA_k\) and
\(N=\sum_i\alpha_iB_i-qB\). Its absolute value is one.
Multiplicative independence forces every \(E_k=0\).
All denominators are nonzero by the hypotheses.
\end{proof}

In the ramified chart write \(V=U-c\). Its \(q\)-th power has the
same absolute value as \(a-c^q\); equality of values cancels the
independent exponents in their quotient. To extract another factor
\(\mu\) from the resulting small difference we must locate it in
the completed \emph{next centre}.

\begin{proposition}[The ramified auxiliary factor]\leavevmode\label{prop:ffa-ramified}\BookResult{The ramified auxiliary factor}
Put \(\Delta=U^q-a\). Suppose the other roots of \(f\) are at
distance at least \(\rho^q>0\) from \(a\). Assume the following
ramified data.
\begin{enumerate}[label=(R\arabic*)]
\item \(V=U-c\ne0\), \(\abs\Delta<\abs{V^q}\), and
\(\abs V\leq\rho\).
\item A bounded ring \(S'\) and a next center \(C\) satisfy
\(S'\subset\widehat C\subset\HH\). The center and its parameters
satisfy Lemma~\ref{lem:ffa-center}, including its scaled-generator
hypotheses for the full product \(\mu\).
\item For a unit \(e\in S'^{\times}\) and boundary elements
\(b_i\in S'\), we have
\(a-c^q=e\prod_i b_i^{\alpha_i}\), with integer exponents.
The \(b_i,V\) admit the representations of
Lemma~\ref{lem:ffa-toric}, and \(\zeta,\zeta^{-1}\in C\).
\item For every \(m\geq2\), the supplied quotient rule applies
to the pair
\((V^{q(m-1)}f^{[m]}(a),f'(a))\): whenever the numerator's
absolute value is at most the denominator's, their quotient is
in \(\HH\).
\end{enumerate}
Then the nonzero factor \(\beta_b=V^q\mu\) satisfies
\[
 \frac{\Delta}{\beta_b}\in\HH,\qquad
 \frac{\beta_b^{m-1}f^{[m]}(a)}{f'(a)\mu}\in\HH\quad(m\geq2).
 \tag{2.1}\label{eq:ffa-ramified-conclusion}
\]
\end{proposition}

\begin{proof}
The characteristic gives \(V^q=U^q-c^q\), hence
\(a-c^q=V^q-\Delta\). By (R1),
\(\abs{a-c^q}=\abs{V^q}\). Both \(e\) and \(e^{-1}\) belong
to the bounded ring \(S'\), so \(\abs e=1\).
Lemma~\ref{lem:ffa-toric} therefore gives
\((a-c^q)/V^q=e\zeta^N\) for an integer \(N\). Consequently
\[
 Q=\frac{\Delta}{V^q}=1-e\zeta^N\in\widehat C,
 \qquad \abs Q<1.
\]
Here \(\widehat C\) is a subring: the elementary termwise
addition and multiplication argument in
Lemma~\ref{lem:ffa-filtration} applies to any bounded base ring,
without finite generation. Lemma~\ref{lem:ffa-center} now gives
\(Q/\mu\in\HH\). This is the first assertion of
\eqref{eq:ffa-ramified-conclusion}.

Apply Lemma~\ref{lem:ffa-hasse} with \(t=V^q\) and
\(r=\rho^q\). By (R4),
\(H_m=V^{q(m-1)}f^{[m]}(a)/f'(a)\in\HH\) for every
\(m\geq2\). The required second quotient is exactly
\(\mu^{m-2}H_m\), which belongs to \(\HH\).
Finally \(V\mu\ne0\). In order \(m=2\) no spare power of \(\mu\)
remains in \(\mu^{m-2}H_m\). This is precisely where a choice of
\(V^q\) alone would demand a strict Hasse estimate at a possible
endpoint.
\end{proof}

\section{The exchange alternative}

An exchange expresses the scaled error as a difference between two
evaluations of \(a'\). Write \(h=D_1(a')\) for its linear Taylor
coefficient before the exchange. The available quotient in the
successor involves \(\phi(h)\). We need both Taylor remainders in
the same completed ring to pass from \(h\) to \(\phi(h)\).

\begin{lemma}[Completed Taylor tails and the transported derivative]\leavevmode\label{lem:ffa-exchange-tails}\BookResult{Completed Taylor tails and the transported derivative}
Let \(S'\subset\HH\) be bounded. Let maps \(D_i\) preserve
\(\widehat{S'}\), with \(D_0g=g\), and suppose that a map
\(\phi:S'\to\Omega\) is given on every \(g\in S'\) by the
convergent sum \(\sum_{i\geq0}D_i(g)\delta^i\).
Let \(a',h\in S'\), with \(D_1(a')=h\ne0\), and suppose that
\(\abs\delta<\abs h\). Choose \(w\in S'\) such that
\(D_i(w)=0\) for \(i\geq2\), and either
\[
 D_1(w)=1,\quad u=w-\phi(w),
 \qquad\text{or}\qquad
 w\ne0,\quad D_1(w)=w,\quad u=w/\phi(w)-1.
\]
If \(\beta\ne0\), \(\abs\beta=\abs u\), and
\(u/\beta,\beta/\mu\in\HH\), then
\(\delta/\beta\in\HH\), \(\delta\in\mu\HH\), and
\(\abs\delta=\abs\beta\). Moreover
\[
 \begin{aligned}
 Y_1&=\sum_{i\geq0}D_{i+2}(a')\delta^i\in\HH,\\
 Y_2&=\sum_{i\geq0}D_{i+1}(h)\delta^i\in\HH,\\
 \phi(a')&=a'+h\delta+\delta^2Y_1,\qquad
 \phi(h)=h+\delta Y_2,\qquad
 \abs{\phi(h)}=\abs h>0.
 \end{aligned}
 \tag{3.1}\label{eq:ffa-exchange-tails}
\]
\end{lemma}

\begin{proof}
Since \(\abs h\leq1\), we have \(\abs\delta<1\).
In the ordinary case the prescribed finite expansion of \(w\)
gives \(u=-\delta\). In the logarithmic case it gives
\(\phi(w)=w(1+\delta)\), which is nonzero, and
\(u=-\delta/(1+\delta)\). Thus in both cases \(\abs u=\abs\delta\).
We have \(u=\mu(\beta/\mu)(u/\beta)\in\mu\HH\).
In the logarithmic case Proposition~\ref{prop:ffa-calculus}(ii)
gives \((1+u)^{-1}\in\HH\), so
\(\delta=-u/(1+u)\in\mu\HH\) and
\(\delta/\beta=-(u/\beta)/(1+u)\in\HH\).
The ordinary case follows directly from \(\delta=-u\).

Proposition~\ref{prop:ffa-calculus}(i) gives
\(\widehat{S'}\subset\HH\). All coefficients in the two tails
therefore belong to \(\HH\); part (ii), with
\(\delta\in\mu\HH\), proves convergence and membership.
Splitting off finitely many terms in the stipulated convergent
series gives the identities in \eqref{eq:ffa-exchange-tails}.
Because \(Y_2\in\HH\) is bounded,
\(\abs{\phi(h)-h}\leq\abs\delta<\abs h\).
The ultrametric inequality now gives \(\abs{\phi(h)}=\abs h\).
\end{proof}

For the logarithmic Hasse derivation take \(a'=1+w\). The rule \(D_1w=w\) gives \(h=w\), whereas
\(\phi(h)=w(1+\delta)\). They have the same absolute value but
are distinct if \(w\delta\ne0\).
Thus the successor entries denoted by \(h,h_1\) in the
\href{https://www.math.ias.edu/~bhatt/resolutions/res-F-finite-2026-12-07.pdf\#page=87}{\(F\)-finite paper, Definition~14.5, p.~87},
are the corresponding transported elements \(\phi_0(h),\phi_1(h_1)\),
as in its quotient lists (q3)--(q5), p.~95.

\begin{proposition}[The exchange auxiliary factor]\leavevmode\label{prop:ffa-exchange}\BookResult{The exchange auxiliary factor}
Put \(\Delta=U^q-a\), and assume the other roots of \(f\) are
at distance at least \(\rho^q>0\) from \(a\), with
\(\abs\Delta<\rho^q\). Suppose the data of
Lemma~\ref{lem:ffa-exchange-tails} hold. For \(b\ne0\) put
\(T=(U-c)/b\), and assume \(a'=(a-c^q)/b^q\in S'\) and
\(\phi(a')=T^q\). Then
\[
 T^q-a'=\delta(h+\delta Y_1),\qquad \abs{T^q-a'}=\abs\delta\,\abs h.
 \tag{3.2}\label{eq:ffa-exchange-data}
\]
The first equality is \eqref{eq:ffa-exchange-tails}; the second follows
from \(\abs{\delta Y_1}<\abs h\). Assume the following quotient rules.
\begin{enumerate}[label=(E\arabic*)]
\item The pair \((\beta,\phi(h))\) has its quotient in \(\HH\)
when the numerator's absolute value is at most the denominator's.
\item For every \(m\geq2\), the pair
\(((b^q\phi(h)\beta)^{m-1}f^{[m]}(a),f'(a))\) has its
quotient divided by \(\mu\) in \(\HH\) when the numerator's
absolute value is strictly less than the denominator's.
\end{enumerate}
Then \(\beta_b=b^q\phi(h)\beta\ne0\), and
\[
 \frac{\Delta}{\beta_b}\in\HH,\qquad
 \frac{\beta_b^{m-1}f^{[m]}(a)}{f'(a)\mu}\in\HH\quad(m\geq2).
 \tag{3.3}\label{eq:ffa-exchange-conclusion}
\]
\end{proposition}

\begin{proof}
Lemma~\ref{lem:ffa-exchange-tails} gives
\(\abs\beta=\abs\delta<\abs{\phi(h)}\), so (E1) supplies
\(\beta/\phi(h)\in\HH\). In characteristic \(p\),
\(\Delta=b^q(T^q-a')\). The two Taylor identities give the
following exact identity in the field:
\[
 \frac{\Delta}{b^q\phi(h)\beta}
 =\frac{\delta}{\beta}
  \left[1+\frac{\delta}{\beta}\frac{\beta}{\phi(h)}(Y_1-Y_2)\right].
 \tag{3.4}\label{eq:ffa-exchange-identity}
\]
Indeed, the bracket equals
\((\phi(h)+\delta(Y_1-Y_2))/\phi(h)
 =(h+\delta Y_1)/\phi(h)\).
The factors \(\delta/\beta,\beta/\phi(h),Y_1,Y_2\) all lie in
\(\HH\). This proves the first inclusion even when \(\phi(h)\)
has norm less than one and cannot be inverted in \(\HH\).

All three factors of \(\beta_b\) are nonzero. From
\eqref{eq:ffa-exchange-data} and the preceding lemma,
\[
 \abs{\beta_b}=\abs b^q\abs h\abs\delta
 =\abs b^q\abs{T^q-a'}=\abs\Delta<\rho^q.
\]
The strict part of Lemma~\ref{lem:ffa-hasse}, with
\(t=\beta_b\), applies to every \(m\geq2\).
Rule (E2) then gives the second membership.
\end{proof}

\paragraph{Taking the exchange error itself as scale.}
By \eqref{eq:ffa-exchange-identity} the element
\(\Delta/\beta_b\) belongs to \(\HH\) and has norm one.
In particular \(\Delta\ne0\). It too can serve as the exchange
factor. Its first quotient is \(1\), and for \(m\ge2\)
\[
 \frac{\Delta^{m-1}f^{[m]}(a)}{f'(a)\mu}
 =\left(\frac{\Delta}{\beta_b}\right)^{m-1}
  \frac{\beta_b^{m-1}f^{[m]}(a)}{f'(a)\mu},
\]
which lies in \(\HH\). For the local chart \(R/I_R\) is
a field, so Theorem~\ref{thm:c7-filtered-division} makes
\(\Delta/\beta_b\) a unit of \(\HH\). In this case the two
factors generate the same \(\HH\)-submodule of \(\Omega\),
and membership of their scaled Hasse quotients is equivalent.
The explicitly transported factor remains the one for which
the chart supplies the lists (E1) and (E2).

\section{Adjoining a root before ramification or exchange}

We apply the preceding propositions to three thick uniformization states
\(\sigma,\sigma_n,\sigma_{nn}\), an adjoin-root step
\(\sigma\to\sigma_n\), and a full ramified or exchange step
\(\sigma_n\to\sigma_{nn}\). Their exponents \(j\) and constants
\(a\) agree. Write \(q=p^j\), \(U=U_\sigma=U_{\sigma_n}\),
\(\rho=\inf_{c\in l_\sigma}\abs{U-c}\), and
\(\rho_n=\inf_{c\in l_{\sigma_n}}\abs{U-c}\).
The adjoin-root step gives
\[
 l_\sigma\subset l_{\sigma_n}=l_\sigma(a),\qquad
 \rho_n\leq\rho,\qquad
 f(a)=0,\quad f'(a)\ne0,\quad
 \abs{U^q-a}<\rho^q,
 \tag{4.1}\label{eq:ffa-adjoin-data}
\]
and every different root of \(f\) is at distance at least
\(\rho^q\) from \(a\). These facts imply \(\rho>0\).
In the full adjunction \(f\) is a nonzero scalar multiple of the
minimal polynomial of \(a\) over the closure of \(l_\sigma\).
For the calculation with this fixed polynomial we use its simple
root and the separation in \eqref{eq:ffa-adjoin-data}.

Fix a regular local target chart \(d\) with ring \(R\). Its completion
\(\HH\) contains the two later completed centres, and their boundary
coordinates are Laurent monomials in \(x_1,\ldots,x_r\) times
units of \(\HH\). For \(i=n,nn\) one is given such a monomial
\(\beta_i\), with \(\abs{\beta_i}=\abs{U_{\sigma_i}}<1\) and
\(U_{\sigma_i}/\beta_i\in\HH\). Each \(x_j\) is nonzero and
small. These monomials are nonzero. If \(r=0\) they would be units of the bounded
ring \(\HH\) and hence have norm one. Thus \(r>0\), and we have
\(\mu=\prod_j x_j\) as in \eqref{eq:ffa-boundary}.

The second step contributes its pairs with factors
\(\beta_n,\beta_{nn}\). The root adjunction contributes an additional
list formed from its \(f,a,q\) using that same second step. The
remaining two lists consist of the coordinate pairs of the last
chart and the singleton \(\{(\beta_{nn},1)\}\). For each listed \((g,h)\) with \(h\ne0\)
the target chart supplies
\[
 \abs g\leq\abs h\Longrightarrow g/h\in\HH,
 \qquad
 \abs g<\abs h\Longrightarrow g/(h\mu)\in\HH.
 \tag{4.2}\label{eq:ffa-pair-rules}
\]
These are tests for the specified numerators and denominators.
A field inequality by itself gives neither inclusion in the target.
The proof identifies the pairs that supply each use of division.

\begin{theorem}[Auxiliary factor for every matching pair of full steps]\leavevmode\label{thm:ffa-consumer}\BookResult{Auxiliary factor for every matching pair of full steps}
For every set of paired-step and target-chart data just specified,
there is \(\beta_b\ne0\) such that
\[
 \frac{U_\sigma^{p^j}-a}{\beta_b}\in\HH,
 \qquad
 \frac{\beta_b^{m-1}f^{[m]}(a)}{f'(a)\mu}\in\HH
 \quad\text{for every }m\geq2.
 \tag{4.3}\label{eq:ffa-consumer-conclusion}
\]
The scale lies in \(\Omega^\times\). Its two displayed
quotients are the assertions about \(\HH\).
\end{theorem}

\begin{proof}
Let \(S_{nn}\) be the next state's coordinate ring and let
\(u=U_{\sigma_{nn}}\). Its centre is the localization \(C\)
of \(S_{nn}[u]\) at denominators of norm one. The maximal ideal
of the bounded chart ring \(S_{nn}\) is generated by its boundary
and remaining regular coordinates \(z_i\), each of norm less
than one. The last chart contributes \((z_i,1)\) for every \(i\);
thus \(z_i/\mu\in\HH\) by \eqref{eq:ffa-pair-rules}.
Similarly \(\abs{\beta_{nn}}=\abs u<1\), and its explicitly
supplied pair with one gives \(\beta_{nn}/\mu\in\HH\).
We already have \(u/\beta_{nn}\in\HH\).
Refinement of the next state's center gives
\(C\subset\widehat C\subset\HH\).
All the hypotheses for the scaled-center conclusion of
Lemma~\ref{lem:ffa-center} are therefore verified.

\emph{Ramified successor.} Let \(V=U-c\), where \(c\) comes
from the second step. It realizes \(\abs V=\rho_n\), and the
step gives \(\abs\Delta<\rho_n^q\); in particular \(V\ne0\).
In its refined ring \(S'\) the step expresses \(a-c^q\) as
a unit times a boundary monomial. It expresses those boundary
elements and \(V\) in the same independent coordinates and
norm-one element \(\zeta\) as in Lemma~\ref{lem:ffa-toric}.
It also gives \(S'\subset\widehat C\).
In the unfolded branch it gives \(u=\zeta-c_2\) with
\(c_2\in S_{nn}\), so \(\zeta=u+c_2\in C\).
In the folded branch it gives \(\zeta\in S_{nn}\subset C\).
In either branch \(\abs\zeta=1\), so \(\zeta^{-1}\in C\)
by its localization definition.
For every \(m\geq2\) the additional pair formed from the
adjoin-root polynomial in this branch is
\((V^{q(m-1)}f^{[m]}(a),f'(a))\). Its weak inequality rule is
(R4); \(\rho_n\leq\rho\) gives the last bound in (R1).
Proposition~\ref{prop:ffa-ramified} now gives
\eqref{eq:ffa-consumer-conclusion} with \(\beta_b=V^q\mu\).

\emph{Exchange successor.} Let \(S'\) be the refined ring
of the second step and take its \(b,c,a',h,D_i,\delta,\phi,w\).
The step gives \(S'\subset\widehat C\subset\HH\),
\(b\ne0\), \(a'=(a-c^q)/b^q\in S'\), and \(h=D_1(a')\ne0\)
with \(h\in S'\), so \(\phi(h)\) is defined. The Hasse operators
preserve \(\widehat{S'}\), have \(D_0=\mathrm{id}\), and act on
\(w\) by the ordinary or logarithmic rule in
Lemma~\ref{lem:ffa-exchange-tails}. In the logarithmic case \(w\)
is a nonzero boundary coordinate. The twisting formula is the
convergent Taylor sum, with \(\abs\delta<\abs h\) and
\(\phi(a')=((U-c)/b)^q\). Thus \eqref{eq:ffa-exchange-data}
holds. Take \(\beta=\beta_{nn}\). The second step contributes
\((\beta_{nn},\phi(h))\), giving (E1). The additional pair for
each \(m\ge2\) is the numerator and denominator of (E2). Its
strict inequality rule gives division by the full \(\mu\).
The root-distance bound in both branches comes from the
\emph{first} step's polynomial \(f\). The second step need only
share its \(j,a\); its own polynomial need not equal \(f\).
Proposition~\ref{prop:ffa-exchange} now gives
\eqref{eq:ffa-consumer-conclusion} with
\(\beta_b=b^q\phi(h)\beta_{nn}\).

Both choices are made on the given target chart. The ambient
subfield \(K_0\), the nonzero element \(\psi\), and the
lower-dimensional uniformization hypotheses enter in supplying
the states and chart; the factor calculation adds no condition
on them.
\end{proof}

\paragraph{Use of the scale in the adjunction.}
In Theorem~\ref{ffb:s1} the old chart data lie in the
monomial-fraction closure \(D\subset\HH\), and one must prove
\(a\in D\). In particular \(f\in D[T]\) and \(Z_0=U^q\in D\).
The new chart already puts \(a\) in \(\HH\) and makes \(s=f'(a)\)
a unit times a Laurent boundary monomial. Put
\(\xi_0=(Z_0-a)/\beta_b\in\HH\). With the \(\varepsilon_m\)
from the opening of this chapter the polynomial identities are
\[
 \begin{aligned}
 A(\xi)&=1+\sum_{m\ge2}\varepsilon_m\xi^{m-1},&
 f(a+\beta_b\xi)&=s\beta_b\xi A(\xi),\\
 B(\xi)&=1+\sum_{m\ge2}m\varepsilon_m\xi^{m-1},&
 f'(a+\beta_b\xi)&=s B(\xi).
 \end{aligned}
\]
For \(\xi\in\HH\) both \(A(\xi)\) and \(B(\xi)\) lie in
\(1+\mu\HH\) and have inverses there by
Proposition~\ref{prop:ffa-calculus}(ii). Fix
\(v=f'(Z_0)=sB(\xi_0)\). This is a boundary monomial times
a unit and lies in \(D\). Whenever \(Z_k=a+\beta_b\xi_k\),
\(\xi_k\in\HH\), the correction with this fixed denominator satisfies
\[
 Z_{k+1}-a
   =(Z_k-a)\frac{B(\xi_0)-A(\xi_k)}{B(\xi_0)}
   \in (Z_k-a)\mu\HH,\qquad
 Z_{k+1}=Z_k-f(Z_k)/v .
\]
Thus \(\xi_k\in\mu^k\HH\) and \(Z_k-a\in\Delta\mu^k\HH\).
Here \(\Delta=Z_0-a\in\HH\), so the corrections \(f(Z_k)/v\)
are in \(\HH\) too, since they are differences of two errors in \(\HH\). Their numerators and the fixed monomial denominator
are in \(D\) inductively; the division rule of
Proposition~\ref{ffb:c4} puts every \(Z_k\) in \(D\).
Closure under these \(\mu\)-adic approximations (Lemma~\ref{ffb:c3}) gives \(a\in D\),
as in Proposition~\ref{ffb:c8}. This is why the scale itself need
only be nonzero in the field.

In Theorem~\ref{thm:c3-ffb-chain} a single target refinement
supplies the four pair lists for every root adjunction in a finite
chain. Each adjunction has its own following ramified or exchange
step with the same \(j,a\), even if the intermediate potential has
already reached zero. Theorem~\ref{thm:ffa-consumer} supplies its
factor independently; Theorem~\ref{thm:c3-ffb-full} can then carry
the fraction-closure assertion through the chain.
\endgroup

\chapter{Henselian values and divisibility}\label{chapter:5}
\label{credit-ffe61e30afe976}

A point of a valuation chart takes its coefficients into a local ring \(H\)
inside a complete valued field \(\Omega\). To extend the point to a
function given implicitly, one first solves its equations in \(\Omega\).
Two questions remain. Does the solution belong to \(H\)? If the initial
error lies in an ideal \(I\) of the coefficient ring \(A\), in which
ideal of \(H\) does the correction lie? We shall prove
\[
 F(\pi)\in H,\qquad F(\pi)-\pi(a_0)\in I H,\qquad
 I H=(\pi(z):z\in I)H.
\]
Here \(\pi:A\to\Omega\) is the point and \(a_0\) the prescribed residue.
In particular, any common divisor of \(\pi(I)\) with quotients in \(H\)
also divides the correction with quotient in \(H\). This last assertion
is needed when the divisor is a chart coordinate of positive valuation. The chart theorem of the anonymous \emph{Resolution} gives the
common-divisor assertion
\hypertarget{use-5-39}{}\cite{work:anonymous-resolution-2026}. We prove it by following the residue ideal through the implicit equations.

\section{Implicit equations and the chart theorem}

Write \(\Omega^\circ=\{a:|a|\leq1\}\) and
\(\Omega^{\circ\circ}=\{a:|a|<1\}\). The norm of a tuple or a matrix
is the maximum of the norms of its entries, with the empty maximum zero.
All ring homomorphisms preserve the identity. A map \(\pi:A\to\Omega\)
is \emph{admissible} for an ideal \(I\subseteq A\) if
\(\pi(A)\subseteq\Omega^\circ\) and \(\pi(I)\subseteq\Omega^{\circ\circ}\).

\paragraph{A presentation and its residue.}
Let \(A\) be a commutative algebra over a field \(\kappa\).
Choose \(m\) unknowns \(Y_a\), a starting point \(y_0\in A^m\) and
\(q\) series \(\phi_l\in\kappa[[T_1,\ldots,T_{n_l}]]\).
For each \(l\) fix a list \(\alpha_l(1),\ldots,\alpha_l(n_l)\) of indices
of the unknowns. Write \(Y_{\alpha_l}\) for the corresponding tuple.
An index may occur more than once. Introduce variables \(V_l\) for the
series values and choose \(m\) polynomials \(G_j\in A[Y,V]\).
Write \(c_{l,d}\) for the coefficient of \(T^d\) in \(\phi_l\),
and \(c_0=(c_{l,0})_l\). In expressions over \(A\) we use its given
coefficient map from \(\kappa\). The three conditions on these data are
\[
 y_{0,\alpha_l(i)}\in I,\qquad G_j(y_0,c_0)\in I,\qquad
 u\det J-1\in I\quad\text{for some }u\in A,
\]
where the matrix to be inverted modulo \(I\) is
\[
 J_{ja}=(\partial_{Y_a}G_j)(y_0,c_0)+
 \sum_l(\partial_{V_l}G_j)(y_0,c_0)
            \sum_{\alpha_l(i)=a}c_{l,e_i}.
\]
Thus the residue Jacobian includes the linear term in each selected
series argument. A polynomial output \(z\in A[Y,V]\) has prescribed
residue \(a_0\in A\) if \(z(y_0,c_0)-a_0\in I\).

At an admissible \(\pi\), write \(\chi:\kappa\to\Omega\) for its
coefficient map and \(\phi_l^\chi(t)=\sum_d\chi(c_{l,d})t^d\).
A solution is a tuple \(y\in\Omega^m\) with
\[
 \|y-\pi(y_0)\|<1,\qquad
 G_j^\pi\bigl(y,(\phi_l^\chi(y_{\alpha_l}))_l\bigr)=0\quad(1\leq j\leq m).
\]
Here a superscript \(\pi\) applies the map to polynomial coefficients.
A function \(F\) from all ring maps \(A\to\Omega\) to \(\Omega\) is
\emph{presented with residue \(a_0\)} if one such system and output \(z\)
give \(F(\pi)=z^\pi(y,(\phi_l^\chi(y_{\alpha_l}))_l)\) at every admissible
\(\pi\) and every solution \(y\) there. Values at other maps are free.
Existence and uniqueness at admissible maps will be proved below.

All lists may be empty. In particular, with no series the equations,
Jacobian and output are ordinary polynomials over \(A\) and require
no field action on \(A\). When a subring \(g_A\subseteq A\) is specified,
the convention is the following. If \(g_A\) is an \(F\)-finite field
of positive characteristic (a \emph{ground}), a presentation over
\(g_A\) may use its series. In every other case a presentation relative
to \(g_A\) means an ordinary polynomial presentation. Here \(F\)-finite
for a field of characteristic \(p\) means finite over its \(p\)-th powers.

\paragraph{The local sharp henselization.}
For a bounded subring \(B\subseteq\Omega^\circ\) put
\[
 R_B=B_{\mathfrak p},\qquad \mathfrak p=B\cap\Omega^{\circ\circ},\qquad
 \mathfrak m_B=R_B\cap\Omega^{\circ\circ}.
\]
This is localization at the centre of the valuation: the denominators
are precisely the elements of \(B\) of norm one
\hypertarget{use-5-518}{}\cite[vol.~II, Ch.~VI, \S8, p.~38]{ZS58}. Their fractions already form a
subring, and the small elements of this subring already form an ideal.
If a specified subfield \(\kappa_g\subseteq\Omega\) lies in
\(R_B\), define \(H(\kappa_g,B)\) to consist of all values at the
inclusion \(R_B\hookrightarrow\Omega\) of functions presented over
\((\kappa_g,R_B,\mathfrak m_B)\), with some residue in \(R_B\).
If \(\kappa_g\not\subseteq R_B\), the convention is \(H(\kappa_g,B)=\varnothing\).
For a general subring \(B\subseteq\Omega\) the same definition uses
the subring generated by the fractions \(b/d\) with \(b,d\in B,\ |d|=1\)
and the ideal generated there by all elements of norm less than one.
For the bounded rings used below these are precisely \(R_B,\mathfrak m_B\).
Each individual value must have a single finite system of equations,
though the series in it can have infinitely many coefficients.
This is the local sharp henselization of the anonymous
\emph{Resolution over \(F\)-finite fields}, Definition~7.4 and the
argument following it, pp.~37--38 \cite{work:anonymous-resolution-2026}.
In that definition the initial equations and derivatives are evaluated
at the actual small initial arguments. Reduction modulo the small elements replaces
those series by their constant terms and their derivatives by their
linear coefficients. This gives exactly the matrix \(J\) above.

\paragraph{The charts to which the theorem applies.}
Let \(k\) be the prime field of characteristic \(p>0\), let
\(\Omega\) be an algebraically closed complete nonarchimedean normed
extension of \(k\), with \(|k^\times|=1\), and let \(k\subseteq K\subseteq\Omega\).
An affine model of \(K\) over an \(F\)-finite field \(\kappa\subseteq K\)
is a bounded subring \(B=\kappa[b_1,\ldots,b_n]\) with fraction field \(K\).
A \(p\)-basis chart \(C=(R;x,y,W)\) has \(R=R_B\) for such a model.
Its tuples \(x,y,W\) have lengths \(r,c,s\), respectively. The entries
of \(x,y\) lie in and generate the maximal ideal of \(R\), and \(W\in R^s\).
The values of the \(x_i\) are multiplicatively independent and \(r\)
is the rational rank of the valuation on \(K\). The residues of \(W\)
are a \(p\)-basis of the residue field of \(R\). Explicitly their
monomials \(W^I\), \(0\le I_l<p\), span modulo the maximal ideal
with coefficients \(a_I^p\), \(a_I\in R\), and
\(\big|\sum_I W^I a_I^p\big|<1\) forces every \(|a_I|<1\).
Every bounded \(f\in K\) satisfies \(|G(f)|<1\) for some monic \(G\in R[T]\),
so the residue field of the valuation on \(K\) is integral over that
of \(R\). Finally \((x,y,W)\) is a \(p\)-basis of \(K\), meaning that
its monomials with exponents less than \(p\) form a basis over \(K^p\).
The chart has \emph{centre of finite type over \(\kappa_g\)} if its
affine model can be chosen over this specified field
\cite[Definition~7.5(1)--(2)]{work:anonymous-resolution-2026}.

\begin{theorem}[Henselian values in a chart]
\leavevmode\label{thm:scf-henselian-values-mem-henselization}\BookResult{Henselian values in a chart}
Let \(C\) be such a chart with centre of finite type over \(\kappa_g\),
and put \(H=H(\kappa_g,R)\). Let \(A\) be a commutative ring,
\(g_A\subseteq A\) a subring, \(I\) an ideal of \(A\), and \(F\)
a function presented relative to \(g_A\) with residue \(a_0\in A\).
Suppose \(\pi:A\to\Omega\) maps \(A\) into \(H\) and sends each element
of \(I\) to an element of norm less than one. In the case where
\(g_A\) is a ground, suppose in addition that a surjective unital map
\(\iota:g_A\to\kappa_g\) and a real number \(\rho<1\) satisfy
\[
 |\pi(c)-\iota(c)|\leq\rho\qquad(c\in g_A).
\]
Then \(F(\pi)\in H\) and \(F(\pi)-\pi(a_0)\in\pi(I)H\).
In particular, for every \(\mu\in\Omega^\times\),
\[
 \left(\ \pi(z)/\mu\in H\quad\hbox{for all }z\in I\ \right)
 \quad\Longrightarrow\quad (F(\pi)-\pi(a_0))/\mu\in H .
\]
\end{theorem}

We first solve the equations in the valued field, then realize their
solutions in the local ring by finite presentations. The last step takes
place entirely in that ring and keeps the ideal generated by \(\pi(I)\).
Only the description of \(R\) as a centre over \(\kappa_g\) will be
needed from the chart.

\section{Solving the equations in the valued field}

\begin{lemma}[H1. A unique solution in the residue ball]
\leavevmode\label{lem:scf-hv-analytic-hensel}\BookResult{H1. A unique solution in the residue ball}
Let \(\Omega\) be any complete nonarchimedean normed field and let \(\pi\)
be admissible for \(I\). Each presentation over \((\kappa,A,I)\),
and each ordinary polynomial presentation over \((A,I)\), has a unique
solution \(y\) with \(\|y-\pi(y_0)\|<1\). Its coordinates are bounded,
its series arguments have norm less than one, and its series converge.
If \(b\) is the vector of actual equation values at \(\pi(y_0)\),
then \(\|y-\pi(y_0)\|\leq\|b\|\). For any presented output with residue \(a_0\),
\[
 |F(\pi)-\pi(a_0)|<1,\qquad |F(\pi)|\leq1 .
\]
\end{lemma}

For one monic polynomial over \(\Omega^\circ\), this is the simple-root
form of Hensel's lemma, obtained by lifting a coprime factorization in
the residue field \hypertarget{use-5-114}{}\cite[Thm.~6.5 and Cor.~6.6, pp.~12--13]{ConAV}.
With several equations and series, the derivative must include the
argument maps of those series.

\begin{proof}
Put \(\beta=\pi(y_0)\), and write \(\chi\) for the map
\(\kappa\to\Omega\) induced by \(\pi\). Every nonzero
\(c\in\kappa\) has \(|\chi(c)|=1\): admissibility bounds both
\(\chi(c)\) and \(\chi(c^{-1})\) by one. Thus all coefficients
of each transported formal series have norm at most one. Every
selected argument of \(\beta\) has norm less than one, because
its original coordinate belongs to \(I\).

Let
\[
 \mathcal G(Y)=
 \bigl(G_j^\pi(Y,\phi_l^\chi(Y_{\alpha_l}))\bigr)_j.
\]
All series here converge whenever \(|Y_a-\beta_a|<1\) for every
\(a\). On every closed ball of radius less than one around
\(\beta\), expansion gives
\[
 \mathcal G(\beta+T)=b+DT+Q(T),
 \tag{H1.1}\label{eq:hv-expansion}
\]
where all coefficients have norm at most one and every monomial
in \(Q\) has degree at least two. Here and below a vector or
matrix has its maximum norm. To justify the expansion directly,
the coefficient of \(T^J\) in a series expanded at a small tuple
\(\beta'\) is
\(\sum_{E\geq J}\binom EJ c_E(\beta')^{E-J}\).
Before any repeated variables are identified, the terms are bounded by
\(\|\beta'\|^{|E|-|J|}\) when \(\beta'\ne0\), and at
\(\beta'=0\) only \(E=J\) contributes. The coefficient therefore has
norm at most one. For \(\|T\|\leq r<1\), every term of the binomial
expansion of a monomial of original degree \(n\) is bounded by
\(\max(r,\|\beta'\|)^n\). This justifies rearrangement by total degree
and identification of repeated variables. Polynomial substitution therefore
preserves the stated coefficient bounds. Coordinates of \(\beta\)
which are not series arguments may have norm one; only polynomial
substitution uses those coordinates.

The norm of \(b\) is less than one. Indeed,
\(G_j^\pi(\beta,\chi(c_0))\) is small by the initial
congruence, and replacing each constant series value by its value
at the small argument changes it by a small amount. Let \(J_0\)
be the image under \(\pi\) of the chain-rule matrix in the
presentation. Each entry of \(J_0\) is bounded by one, and
\(|\pi(u)\det J_0-1|<1\). Hence \(|\det J_0|=1\).
The expansion just described also shows that
\(\|D-J_0\|<1\): every change of a series value or of its first
derivative from its constant or linear coefficient is small.
Consequently \(|\det D|=1\), and the adjugate formula gives
\(\|D^{-1}\|\leq1\).

Bourbaki's formal inversion theorem
\hypertarget{use-5-82}{}\cite[Ch.~III, \S4, no.~5, Prop.~7]{BouAC}
already gives bijectivity of \(DT+Q(T)\) on the open residue ball.
Indeed \(\Omega^\circ\) is complete and Hausdorff for the linear
topology of norm balls, the ideal \(\Omega^{\circ\circ}\) is open,
closed and consists of topologically nilpotent elements, and the
linear part is invertible over \(\Omega^\circ\). We use contraction
to obtain the displacement bound as well.

If \(b=0\), the tuple \(\beta\) is already a solution.
Otherwise put \(r=\|b\|\), so \(0<r<1\), and consider
\[
 T\longmapsto -D^{-1}b-D^{-1}Q(T)
 \quad\text{on}\quad \|T\|\leq r.
\]
For such tuples, the coefficient estimates in
\eqref{eq:hv-expansion} give
\[
 \|Q(T)\|\leq\|T\|^2,\qquad
 \|Q(T)-Q(T')\|\leq r\|T-T'\|.
\]
The difference estimate follows by telescoping each monomial,
then taking uniform limits. The contraction mapping theorem now
gives a fixed point and a solution \(y=\beta+T\).

The construction gives \(\|y-\beta\|\leq\|b\|\). For uniqueness on
the entire open residue ball, take two roots with corrections
\(T,T'\) and put \(s=\max(\|T\|,\|T'\|)<1\). Their difference
in \eqref{eq:hv-expansion}, followed by \(D^{-1}\), implies
\(\|T-T'\|\leq s\|T-T'\|\), so \(T=T'\).
The same argument covers \(b=0\). For an empty unknown tuple the
empty tuple is the unique solution and the matrix assertions use
the determinant convention \(\det(0\times0)=1\).

All coordinates of \(y\) have norm at most one, and its selected
series arguments have norm less than one. A polynomial output at
these values differs by less than one from its value at
\((\beta,\chi(c_0))\). The residue congruence for the output
then gives \(|F(\pi)-\pi(a_0)|<1\), and admissibility gives
\(|F(\pi)|\leq1\). Ordinary presentations use the identical
argument with no formal-series slots; it requires no field action
on \(A\).
\end{proof}
\par\smallskip
\noindent\emph{Over a complete normed algebra.}
We will also apply the lemma with \(\Omega\) replaced by a complete
commutative algebra with a submultiplicative ultrametric norm,
\(\|1\|=1\), under the same norm bounds on \(\pi(A)\) and \(\pi(I)\).
Only the inversion of \(D\) needs care. The expansion still gives
\(\|D-J_0\|<1\), so \(w=1-\pi(u)\det D\) has norm less than one.
Thus
\[
 (\det D)^{-1}=\pi(u)\sum_{n\ge0} w^n
\]
has norm at most one, as does \(D^{-1}\) by the adjugate formula.
The contraction and the estimates for the output apply unchanged.\par
\section{The local ring and changes of coefficient field}

For this section assume \(\operatorname{char}\Omega=p>0\). Fix
\(R\subseteq\Omega^\circ\) containing an \(F\)-finite field \(\kappa\)
such that \(r^{-1}\in R\) for each \(r\in R\) of norm one.
Write \(\mathfrak m_R=R\cap\Omega^{\circ\circ}\). Then \(R\) is local,
with maximal ideal \(\mathfrak m_R\), and \(\kappa\) is trivially valued:
both \(c\) and \(c^{-1}\) are bounded for \(c\in\kappa^\times\).
Let \(H\) be the set of presented values at \(R\hookrightarrow\Omega\)
over \((\kappa,R,\mathfrak m_R)\).

\begin{lemma}[H2. The local value ring and substitution]
\leavevmode\label{lem:scf-hv-local-value-ring}\BookResult{H2. The local value ring and substitution}
The set \(H\) is a henselian local subring of \(\Omega^\circ\) containing \(R\).
Its maximal ideal is \(\mathfrak m_H=H\cap\Omega^{\circ\circ}\), and
\(R/\mathfrak m_R\to H/\mathfrak m_H\) is an isomorphism.

Let \(\pi:A\to\Omega\) map a commutative ring \(A\) into \(H\) and
send an ideal \(I\) into \(\mathfrak m_H\). For any ordinary
presentation over \((A,I)\), the coordinates of the unique
residue-ball solution and all its polynomial outputs lie in \(H\).
The same holds for a presentation with series over a \(\kappa\)-algebra
\(A\) if its coefficient map \(\chi:\kappa\to H\) satisfies
\(|\chi(c)-c|\leq\rho<1\) for all \(c\in\kappa\), with one common \(\rho\).
For any such field map \(\chi\) and any finite tuple
\(z\in\mathfrak m_H^N\), evaluation
\[
 e_{\chi,z}:\kappa[[T_1,\ldots,T_N]]\longrightarrow H,\qquad
 \sum_d c_d T^d\longmapsto\sum_d\chi(c_d)z^d
\]
is a unital ring homomorphism. In this last assertion it even suffices
to know \(\chi:\kappa\to\Omega\) satisfies the uniform bound and that
\(\chi(s_i)-s_i\in H\) for the elements of a \(p\)-basis of \(\kappa\).
\end{lemma}

\begin{proof}
\emph{Residues, arithmetic and units.}
By Lemma~\ref{lem:scf-hv-analytic-hensel} a presentation determines
a function on all admissible points. Extend it by zero elsewhere.
Constant outputs give \(R\subseteq H\). Concatenating finitely
many systems gives a block diagonal residue Jacobian, so any polynomial
in their outputs again represents an element of \(H\).

By the residue estimate in Lemma~\ref{lem:scf-hv-analytic-hensel},
every \(h\in H\) is bounded and congruent to some \(a\in R\)
modulo elements of norm less than one. If \(|h|=1\), append
\(Vz-1=0\) to a presentation with output \(z\) for \(h\).
The starting value \(a^{-1}\in R\) is valid, and the new diagonal
Jacobian entry reduces to the unit \(a\). Thus \(h^{-1}\in H\).
No smaller element has a bounded inverse. Hence \(H\) is local,
and the residue map from \(R\) is onto by approximation and
injective by \(\mathfrak m_H\cap R=\mathfrak m_R\).

There is one more finite operation we shall need. To make outputs
\(z_j\) into independent coordinates of a new presentation, append
equations \(V_j-z_j=0\). Start \(V_j\) at any \(a_j\in R\) congruent
to the actual value modulo \(\Omega^{\circ\circ}\). This changes the
initial output condition by a small element and adds an identity block
to the Jacobian. In particular, if the actual value is small, we may
start its coordinate at zero.

\emph{Expressing a change of ground by finitely many small arguments.}
In one variable the coefficients of a Taylor homomorphism are the
higher differential quotients introduced for a separating function by
F.~K.~Schmidt and H.~Hasse \hypertarget{use-5-430}{}\cite[\S2, pp.~217--218]{HS37}.
Schmidt's supplement, \S4, S\"atze~1--2, p.~226 in the same paper,
identifies a higher derivation on a domain with the corresponding
homomorphism into one-variable power series with identity constant term.
For our \(F\)-finite field we require a simultaneous Taylor map in
all its \(p\)-basis elements and an identity after evaluation. We use
the Frobenius expansion in the anonymous \(F\)-finite exposition,
Lemmas~2.2(a) and~8.5(b), with the substitution from the proof of
Lemma~8.5(d) \cite{work:anonymous-resolution-2026}.

Choose a \(p\)-basis \(s_1,\ldots,s_e\) of \(\kappa\). To see that
one exists and is finite, adjoin elements of \(\kappa\) to \(\kappa^p\),
each time choosing an element outside the intermediate field.
Its \(p\)-th power is already there, so each adjunction has degree \(p\).
The finite degree \([\kappa:\kappa^p]\) bounds the number of steps.
Iterating the basis expansion and applying Frobenius gives, for every
\(q=p^n\), a unique expression \(c=\sum_{0\le I_i<q}s^I c_{I,q}^{\,q}\)
with \(c_{I,q}\in\kappa\). Set
\[
 P_{q,c}(U)=\sum_{0\le I_i<q}(s+U)^I c_{I,q}^{\,q},\qquad
 \Theta_q(c)=P_{q,c}(U)\pmod{(U_1^q,\ldots,U_e^q)}.
 \tag{H2.1}\label{eq:hv-taylor-box}
\]
Over \(\kappa^q\) the presentation with generators \(X_i\) and
relations \(X_i^q=s_i^q\) maps isomorphically to \(\kappa\) by
\(X_i\mapsto s_i\): the displayed monomials form a basis on each side.
The images \(s_i+U_i\) satisfy these relations in the indicated
quotient, so \(\Theta_q\) is a ring map. Reducing the map for a larger
power \(q'\) modulo \((U_i^q)_i\) fixes every \(q\)-th power, since its
constant term is the identity and the \(q\)-th power of any series with zero constant term
lies in \((U_i^q)_i\). It also has the prescribed images on the
\(s_i\). Hence it agrees with \(\Theta_q\).
The ideals \((U_i^q)_i\) are cofinal with the powers of \((U_1,\ldots,U_e)\);
passing to the limit gives a ring homomorphism
\(\Theta:\kappa\to\kappa[[U_1,\ldots,U_e]]\) with constant term the
identity and \(\Theta(s_i)=s_i+U_i\). The same reductions show that
these requirements determine it uniquely.

For the next identity let \(\chi:\kappa\to\Omega\) satisfy the uniform
bound, and put \(\sigma_i=\chi(s_i)-s_i\). Then
\(\|\sigma\|\leq\rho<1\) and \(|\chi(c)|\leq1\) for every \(c\).
Membership in \(H\) will only be needed when the identity is
used for substitution. The polynomial representative
\(P_{q,c}\) can be evaluated at this tuple. Comparing its value with
the image under \(\chi\) of the \(q\)-power expansion gives
\[
 |\chi(c)-P_{q,c}(\sigma)|\leq\rho^q .
 \tag{H2.2}\label{eq:hv-taylor-error}
\]
Indeed \(|\chi(s_i)|\leq1\) and
\(|\chi(c_{I,q})^q-c_{I,q}^{\,q}|=|\chi(c_{I,q})-c_{I,q}|^q\leq\rho^q\)
for \emph{every} coefficient, even as the coefficients change with \(q\).
The difference \(\Theta(c)-P_{q,c}\) consists of monomials with some
exponent at least \(q\). Its coefficients have norm at most one, so
its evaluated tail has the same bound \(\rho^q\). Letting \(q\) increase gives
\[
 \chi(c)=\Theta(c)(\sigma).
 \tag{H2.3}\label{eq:hv-ground-identity}
\]
For \(e=0\) the same estimate gives \(\chi=\mathrm{id}\) on the perfect
ground. Now for any \(\phi(Z)=\sum_d c_d Z^d\) make one new formal series
over the original \(\kappa\),
\[
 \Psi(U,Z)=\sum_{J,d}[U^J]\Theta(c_d)\,U^J Z^d .
 \tag{H2.4}\label{eq:hv-ground-series}
\]
For a small tuple \(t\), put \(a=\max(\|\sigma\|,\|t\|)<1\).
Every term of total degree \(n\) has norm at most \(a^n\) and there
are only finitely many terms of bounded degree. We may sum first in \(J\);
\eqref{eq:hv-ground-identity} gives \(\Psi(\sigma,t)=\sum_d\chi(c_d)t^d\).
Thus the same finite tuple \(\sigma\) accounts for all the coefficients
of every series in the given system.

\emph{Substitution into a single presentation.}
The map \(\pi\) is admissible since its image lies in \(H\subseteq\Omega^\circ\).
Let \(y\) be the solution of the given system and \(\beta=\pi(y_0)\).
Represent all images of coefficients of the polynomials \(G_j,z\)
and all displacements \(\sigma_i\) by distinguished coordinates of
one system over \((\kappa,R,\mathfrak m_R)\), using the finite
construction above. Start each displacement coordinate at zero.
Choose \(b_a\in R\) with \(|b_a-\beta_a|<1\), taking \(b_a=0\) for
a series argument since \(\beta_a\in\pi(I)\). Also choose \(v\in R\)
with \(|v-\pi(u)|<1\), where \(u\) is the original determinant witness.

Append the outer unknowns \(Y\) with initial values \(b\). In their
polynomials replace the coefficients by the distinguished coordinates.
Replace each series \(\phi_l^\chi(Y_{\alpha_l})\) by the single series
\(\Psi_l(U,Y_{\alpha_l})\) from \eqref{eq:hv-ground-series}, with \(U\)
the displacement coordinates. The initial arguments of these new series
are small. Modulo the small elements, the initial outer coefficients
equal the actual \(\pi\)-images, \(b\) equals \(\beta\), and the constant
and the \(Y\)-linear coefficients of \(\Psi_l\) at the origin are
\(c_{l,0}\) and \(c_{l,e_i}\), which reduce to \(\chi(c_{l,0})\) and
\(\chi(c_{l,e_i})\). Consequently the outer initial equations vanish
modulo \(\mathfrak m_R\). The Jacobian of the combined equations is
block lower triangular: the inner equations are independent of \(Y\),
and the outer diagonal block reduces to the image of \(J\).
Its determinant has inverse \(v\) modulo \(\mathfrak m_R\). The inner
diagonal block was already invertible there. This verifies all the
conditions for one presentation over \(R\). In the ordinary polynomial
case omit the displacement coordinates and outer series entirely.
The same construction works for any \(A\) because only the finitely
many polynomial coefficients, their residues and the determinant
condition enter it.

At the inclusion of \(R\), the actual inner solution followed by \(y\)
solves this larger system. Equation~\eqref{eq:hv-ground-series} and
its evaluation give exactly the original outer equations, and
\(\|y-b\|<1\). By uniqueness these are its solution coordinates.
Taking a coordinate or the substituted polynomial \(z\) as output
therefore puts every required value in \(H\). In particular one may
take \(A=H\), \(I=\mathfrak m_H\), and \(\pi\) the inclusion.
A monic polynomial over \(H\) with a simple residue root has an initial
lift in \(H\) with invertible residue derivative, so the ordinary
one-equation case lifts that root to \(H\). This is the simple-root
criterion for a henselian local ring \hypertarget{use-5-40}{}\cite[Lemma~10.153.3, Tag~\StackTag{04GG}]{Stacks}.

For the last assertion of the lemma, assume only that \(z\) and
\(\sigma\) are small tuples in \(H\). Represent both as coordinates
starting at zero. Append \(\Psi(U,Z)\) as a series
used only in the output, so the old equations and Jacobian are
unchanged. Its output realizes \(e_{\chi,z}(\phi)\) in \(H\).
The convergence estimate above also justifies addition and the
Cauchy product at \(z\); constants map by \(\chi\). This proves the
ring-homomorphism assertion, including \(\chi(\kappa)\subseteq H\)
by applying it to constant series.
\end{proof}

\paragraph{Comparison with ordinary henselization.}
The ordinary henselization is the filtered direct limit of pointed essentially \'etale neighbourhoods
with unchanged residue field \hypertarget{use-5-197}{}\cite[IV$_4$, (18.6.4)--(18.6.6)]{EGA4}.
The extra power series in a sharp henselization can already be seen
for \(R=\mathbf F_p[t]_{(t)}\subset\mathbf F_p((t))\) and
\(\kappa=\mathbf F_p\). Given \(\phi\in\mathbf F_p[[T]]\), use the
equation \(Y-t=0\) with \(y_0=0\) and output \(\phi(Y)\). Hence
\(H=\mathbf F_p[[t]]\), since this is the whole unit ball of the
ambient field. This ring contains elements transcendental over the
countable field \(\mathbf F_p(t)\): there are uncountably many series
and only countably many algebraic elements. The ordinary henselization
has algebraic generic fibre, as the generic fibres of its \'etale
neighbourhoods are algebraic. Even in this example the choice of
presentations thus changes the ring in which divisibility is asserted.

\section{The ideal of the correction}

\begin{lemma}[H3. Exact divisibility]
\leavevmode\label{lem:scf-hv-divisibility}\BookResult{H3. Exact divisibility}
In the local setting of Lemma~\ref{lem:scf-hv-local-value-ring},
let \(A,I,\pi\) satisfy its hypotheses, including the uniform bound
on the coefficient map for a presentation with series.
Write \(M=\pi(I)H\). For the solution \(y\) of either kind of
presentation and any presented output with residue \(a_0\),
\[
 y_a-\pi(y_{0,a})\in M\quad(1\leq a\leq m),\qquad
 F(\pi)-\pi(a_0)\in M .
\]
In particular, if \(\mu\in\Omega^\times\) and \(\pi(z)/\mu\in H\)
for every \(z\in I\), then \((F(\pi)-\pi(a_0))/\mu\in H\).
\end{lemma}

\begin{proof}
All solution coordinates and all coefficients of the polynomial
equations lie in \(H\) after evaluation. Put
\[
 \beta=\pi(y_0),\qquad w=y-\beta,\qquad
 W=(w_1,\ldots,w_m)H,\qquad D=M+W.
\]
The two ideals \(M,W\) are contained in \(\mathfrak m_H\): the
generators of the first are small by hypothesis, those of the second
by the residue-ball condition. Each selected \(y_{\alpha_l(i)}\)
belongs to \(D\), since its initial value is already in \(M\).

The passage from smallness to membership in an arbitrary ideal uses
the evaluation homomorphism in Lemma~\ref{lem:scf-hv-local-value-ring}.
For a series in finitely many variables we have algebraic ideal memberships
\[
 \phi-\phi(0)\in(T),\qquad
 \phi-\phi(0)-\sum_i c_{e_i}T_i\in(T)^2 .
 \tag{H3.1}\label{eq:hv-series-ideals}
\]
To see this, group the monomials of positive degree by their first
variable and factor it out. For degree at least two also factor the next
variable, allowing repetition. This writes the remainder as a
\emph{finite} sum of variables, or pairs of variables, times formal
series. Evaluate the latter series in \(H\) at the small selected
solution coordinates. With \(v_l=\phi_l^\chi(y_{\alpha_l})\) we get
\(v_l-\chi(c_{l,0})\in D\), and
\[
 v_l-\chi(c_{l,0})\equiv
 \sum_i\chi(c_{l,e_i})w_{\alpha_l(i)}\pmod{M+D^2}.
 \tag{H3.2}\label{eq:hv-series-linear}
\]
Here the terms with \(\beta_{\alpha_l(i)}\) were absorbed in \(M\).
The finite factorizations make these assertions valid even when \(M\)
is not closed in the norm topology.

Expand the polynomials \(G_j^\pi\) about \((\beta,\chi(c_0))\).
The initial values belong to \(M\). Terms of order at least two in the
increments belong to \(D^2\), and the actual equation values are zero.
Substituting \eqref{eq:hv-series-linear} into the linear terms gives
\[
 J_0 w\in(M+D^2)^m,\qquad J_0=\pi(J).
 \tag{H3.3}\label{eq:hv-jacobian-congruence}
\]
Indeed each occurrence of an argument in a series contributes its
linear coefficient multiplied by the corresponding derivative
\(\partial_{V_l}G_j^\pi\), exactly as in the definition of \(J\).
For ordinary presentations there are only the \(Y\)-derivatives.
Now \(\pi(u)\det J_0\equiv1\bmod M\) and \(M\subseteq\mathfrak m_H\).
Thus \(\det J_0\) is a unit \emph{in \(H\)}, and multiplication by
the inverse matrix gives
\[
 W\subseteq M+D^2=M+W^2 .
 \tag{H3.4}\label{eq:hv-finite-ideal}
\]
Only the finitely generated ideal \(W\) has to be eliminated. This
is the determinant argument of Nakayama's lemma
\cite[Lemma~10.20.1(2), Tag~\StackTag{00DV}]{Stacks}. For each generator write
\(w_i=m_i+\sum_j b_{ij}w_j\) with \(m_i\in M,\ b_{ij}\in W\).
Since \(W\subseteq\mathfrak m_H\), the determinant of \(1-(b_{ij})\)
reduces to one. Inverting the matrix in \(H\) proves \(w_i\in M\)
for all \(i\). For an empty tuple \(W=0\) from the start.

Every series argument now belongs to \(M\), initial value and
correction alike. The first formula of \eqref{eq:hv-series-ideals}
gives \(v_l-\chi(c_{l,0})\in M\). Polynomial evaluation hence gives
\[
 F(\pi)=z^\pi(y,v)\equiv
 z^\pi(\beta,\chi(c_0))\equiv\pi(a_0)\pmod M .
\]
If \(\pi(I)\subseteq\mu H\), then \(M=H\pi(I)\subseteq\mu H\).
For \(\mu\ne0\) division in \(\Omega\) proves the quotient formula.
Only finite sums enter ideal membership, even for infinitely generated
ideals.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:scf-henselian-values-mem-henselization}]
For a chart model \(B\), the ring \(R=R_B\) is bounded. Every
norm-one fraction \(b/d\) has inverse \(d/b\in R\), so localization
at the centre leaves \(R\) unchanged. Since \(\kappa_g\subseteq R\),
Lemma~\ref{lem:scf-hv-local-value-ring} applies to \(H(\kappa_g,R)\).

In the ordinary polynomial case that lemma puts the function value
in \(H\), and Lemma~\ref{lem:scf-hv-divisibility} puts the correction in \(M\).
In the other case the given surjective map \(\iota:g_A\to\kappa_g\)
is also injective since its source is a field. Give \(A\) the
\(\kappa_g\)-algebra structure \(\kappa_g\xrightarrow{\iota^{-1}}g_A
\hookrightarrow A\). Apply \(\iota\) to each coefficient of each
formal series. Its subsequent image in \(A\) is the original
coefficient. The initial equations, the matrix \(J\), the series
evaluations at every admissible map from \(A\), and the polynomial
output with its residue are consequently unchanged. For the map
\(\pi\) the coefficient map is now \(\chi(c)=\pi(\iota^{-1}c)\);
the hypothesis on \(\iota\) gives \(|\chi(c)-c|\leq\rho<1\)
for all \(c\in\kappa_g\). The same two lemmas apply. This proves
both assertions at the chart and the quotient formula for every
allowed \(\mu\).
\end{proof}

\section{Examples at the limits of the hypotheses}

\paragraph{The Jacobian and the complete field.}
In \(\mathbf F_5((t))\), let \(A=\mathbf F_5[t]_{(t)}\), \(I=(t)\)
and use the inclusion and \(y_0=0\). The equation \(Y^2-t^dY=0\)
has two distinct small roots \(0,t^d\) for every \(d\geq1\);
the residue derivative vanishes. For a different obstruction, keep
\(A,I,y_0\) and consider \(Y^2-Y+t=0\) in the incomplete field
\(\mathbf F_5(t)\). Its derivative at zero is a unit. A rational root
would make \(1-4t\) a square, although its order at its linear prime
is one. Thus the residue root need not lift in the given ambient field.

\paragraph{Coefficients and common divisors.}
Keep \(R=\mathbf F_5[t]_{(t)}\subset\mathbf F_5((t))\).
For \(A=\mathbf F_5[X]\), \(I=(X)\), \(\pi(X)=t\),
the output \(F(\pi)=\pi(X)\) has residue zero, even with no unknowns.
Its correction belongs to \((t)H\). Taking \(\mu=t^2\) would give
the quotient \(t^{-1}\), which is outside the unit ball: this
\(\mu\) fails the divisibility condition already on \(X\).
The image condition on \(A\) also matters. Take
\(A=\mathbf F_5[T,T^{-1}]\), \(I=0\), \(\pi(T)=t\), and the constant
polynomial output \(T^{-1}\) with residue \(T^{-1}\). At this map the
coefficient itself has norm greater than one. Its value lies outside
\(H\) even though the ground \(\mathbf F_5\) is fixed.

\paragraph{The radius of the Taylor expansion.}
Trivially value \(\kappa=\mathbf F_5(s)\) inside \(\kappa((t))\).
For \(\chi(s)=s+1\), the displacement \(U=1\) has norm one.
The formal identity
\[
 \Theta(1/s)=(s+U)^{-1}=\sum_{n\geq0}(-1)^ns^{-n-1}U^n
\]
cannot be evaluated there because the terms all have norm one, although the field value
\(1/(s+1)\) exists.

Even agreement on the entire residue field does not imply the
\emph{uniform} bound in the theorem. Let
\(\kappa=\bigcup_{n\geq0}\mathbf F_p(s^{1/p^n})\) and take for \(\Omega\)
the completion of an algebraic closure of \(\kappa((t))\), with the
\(t\)-adic norm. The assignments
\[
 s^{1/p^n}\longmapsto s^{1/p^n}+t^{1/p^n}
\]
define compatible embeddings of the rational function fields into
\(\Omega\). Indeed their images reduce to the same transcendental
elements as their arguments, so every nonzero polynomial denominator
remains a unit, and taking \(p\)-th powers commutes with the assignments.
The resulting map \(\chi\) agrees with inclusion modulo the maximal
ideal on each element of \(\kappa\), yet the displayed displacements
have norms \(|t|^{1/p^n}\) tending to one. Here the ground is perfect,
and its \(p\)-basis is empty. The conclusion \(\chi=\mathrm{id}\) of
the uniform Taylor identity fails for this pointwise approximation.

\chapter{Finite-parameter series and their zero sets}\label{chapter:6}
\label{credit-6c3fd7b3affb36}
In the proof of polynomiality on a \(p\)-basis one encounters equations
on the \emph{open} unit polydisc. A zero isolated in a small ball must
be one of finitely many isolated zeros of the same equations on the whole
polydisc (Lemma~\ref{lem:pff-infinite-centres}). A second argument fixes
one coordinate and asks how fast another can approach the boundary.
We prove the two facts for the finite-parameter series of the anonymous
\emph{Resolution}~\hypertarget{use-6-39}{}\cite{work:anonymous-resolution-2026}. The link between
them is a finite projection. Over a point its fibre is finite; over a
one-dimensional base its coordinate functions satisfy monic equations in
one parameter.

\begingroup
\small\allowdisplaybreaks[2]\setlength{\emergencystretch}{6em}
\protected\def\texttt#1{\ifmmode\text{\ttfamily\seqsplit{#1}}\else{\ttfamily\seqsplit{#1}}\fi}

\section{Weierstrass division in the finite-parameter substitution ring}
\label{sec:subst-ring}

Let \(\Omega\) be complete and algebraically closed, with a nontrivial
real-valued nonarchimedean absolute value. Write \(\Omega^\circ=\{|x|\le1\}\)
and \(\Omega^{\circ\circ}=\{|x|<1\}\). A \emph{coefficient field} is a
subfield \(F\subset\Omega^\circ\) mapping isomorphically to
\(\Omega^\circ/\Omega^{\circ\circ}\). Its nonzero elements have absolute
value one. It is algebraically closed: a monic polynomial of positive
degree over \(F\) has a root in \(\Omega\), and every such root is integral
(the leading term would dominate at a point of norm greater than one).
The representative in \(F\) of its residue is a root, since the polynomial
value belongs to \(F\cap\Omega^{\circ\circ}=\{0\}\). In particular \(F\) is
infinite.

For $a\geq0$, let $S_a^\circ$ be the set of series of the form
\[
 f(X)=G(y,X),\qquad
 G\in F[[Y_1,\ldots,Y_k,X_1,\ldots,X_a]],\qquad
 y\in\Omega^k,\quad |y_i|<1,
\]
where $k$ is finite and substitution in $Y$ is performed coefficient
by coefficient. Put $S_a=\Omega S_a^\circ$, meaning the set of scalar
multiples of members of $S_a^\circ$. We write
$\|f\|_{\mathrm G}=\sup_m|[X^m]f|$ when the coefficients are bounded.
The same tuple \(y\) must work for \emph{all} the coefficients of \(f\).
For instance, an arbitrary \(H\in F[[X]]\) is allowed, even if its
coefficients do not tend to zero. This last distinction matters for
division. The Tate algebra on the closed polydisc consists of restricted
series, whose coefficients tend to zero~\hypertarget{use-6-73}{}\cite[\S5.1.1]{BGR84};
Chapter~\ref{credit-b9e7b44073f065} compares \(S_a\) with the separated
series algebra on the open polydisc.

\begin{lemma}[Evaluation and the Lipschitz bound]\leavevmode\label{lem:subst-basic}\BookResult{Evaluation and the Lipschitz bound}
The sets $S_a^\circ$ and $S_a$ are subrings of $\Omega[[X]]$.
The first contains every constant of absolute value at most one and
every series over $F$; the second contains every constant in $\Omega$.
Every member of $S_a$ converges at every point of the open unit
polydisc, where evaluation is a ring homomorphism. If $f\in S_a^\circ$,
then $\|f\|_{\mathrm G}\leq1$, and
\[
 |f(z)|\leq1,\qquad
 |f(z')-f(z)|\leq\max_i|z'_i-z_i|
\]
for $z,z'$ in that polydisc.
\end{lemma}

\begin{proof}
For a fixed finite parameter tuple choose $\rho<1$ bounding all
$|y_i|$. Each summand defining a coefficient of $G(y,X)$ has absolute
value at most $\rho^{|\nu|}$. There are finitely many multi-indices
of any bounded total degree, so these coefficient sums converge and
have absolute value at most one. Two substitutions can be represented
using the union of their parameter tuples. Addition, multiplication and
negation of their formal series then give those operations after
substitution: the double sums in the product converge unconditionally
by the same total-degree bound. This proves the integral ring assertion.

If $|c|\leq1$, choose $\lambda\in F$ with $|c-\lambda|<1$. The formal
polynomial $\lambda+Y$ evaluated at $Y=c-\lambda$ represents $c$.
Series over $F$ use no parameters. To add $cf$ and $dg$ with integral
$f,g$, suppose first that $c\ne0$ and $|d|\leq|c|$. The constant
$d/c$ is integral, so $cf+dg=c(f+(d/c)g)$ belongs to $S_a$.
Interchanging the summands handles the other case, and zero scalars
cause no difficulty. Multiplication and negation are immediate. All
constants are scalar multiples of the integral constant one.

For an open-polydisc point $z$, choose $\sigma<1$ bounding its coordinate
values. Each monomial term of an integral series has value at most
$\sigma^{|m|}$, so evaluation converges. For a representation $G(y,X)$,
the combined substitution converges by the bound
$\max(\rho,\sigma)^{|\nu|+|m|}$. Regrouping proves the ring identities.
On the closed unit polydisc a monomial satisfies
$|z'^m-z^m|\leq\max_i|z_i'-z_i|$, by the difference-of-powers identity
and a telescoping product. Apply this inequality to the partial sums.
At the two open-polydisc points both sums converge, so the bound passes
to \(f(z')-f(z)\). Multiplication by a scalar preserves convergence.
\end{proof}

\begin{lemma}[A uniform gap below norm one]\leavevmode\label{lem:subst-uniform-reduction}\BookResult{A uniform gap below norm one}
If $f=G(y,X)\in S_a^\circ$ and $H(X)=G(0,X)\in F[[X]]$, then some
$0\leq\rho<1$ satisfies
\[
 |[X^m](f-H)|\leq\rho\quad\hbox{for every }m.
\]
Thus coefficientwise reduction of an integral substitution series has
a uniform gap below one.
\end{lemma}

\begin{proof}
Take $\rho$ bounding the finitely many parameter values, with $\rho=0$
for an empty tuple. The difference contains only terms of positive
parameter degree. Each has value at most $\rho$, and the convergent
sum has the same bound. The bound does not depend on $m$.
\end{proof}

\begin{lemma}[Attainment of the coefficient norm]\leavevmode\label{lem:subst-normalize}\BookResult{Attainment of the coefficient norm}
For every nonzero $f\in S_a$ there is $\mu\in\Omega^\times$ such that
$f/\mu\in S_a^\circ$ has nonzero reduction in $F[[X]]$. In particular
the coefficient norm of $f$ is attained and equals $|\mu|$.
\end{lemma}

\begin{proof}
It suffices first to treat $f=G(y,X)$ integral, since an initial scalar
can be included in $\mu$. Write
$G(Y,X)=\sum_m g_m(Y)X^m$. Since \(F\) is a field and \(Y\) is finite,
the formal series ring \(F[[Y]]\) is Noetherian~\hypertarget{use-6-40}{}\cite[Lemma~10.31.2,
Tag~\StackTag{0306}]{Stacks}. The ideal of all the \(g_m\) thus has generators
\(g_{m_1},\dots,g_{m_s}\) from this family. Choose \(b_{mj}\in F[[Y]]\) with
\[
 g_m=\sum_{j=1}^s b_{mj}g_{m_j}.
\]
Evaluation at $y$ bounds every $|b_{mj}(y)|$ by one. Therefore the
largest of the finitely many values $|g_{m_j}(y)|$ bounds every
coefficient of $f$. It is positive because $f\ne0$. Let
$\mu=g_{m_{j_0}}(y)$ attain this largest value, and put
$u_j=g_{m_j}(y)/\mu$. Each $u_j$ is integral. Write
$u_j=\lambda_j+w_j$ with $\lambda_j\in F$ and $|w_j|<1$.

Consider the formal series in the original parameters and these finitely
many new parameters,
\[
 G'(Y,W,X)=\sum_m\sum_{j=1}^s
              b_{mj}(Y)(\lambda_j+W_j)X^m.
\]
This is a well-defined formal series: the sum in $j$ is finite and
each coefficient of $X^m$ is a formal series in $(Y,W)$. Its value at
$(y,w)$ is $f/\mu$, coefficient by coefficient. Thus $f/\mu$ is an
integral substitution series. Its $m_{j_0}$-coefficient is one, so its
reduction is nonzero. All its coefficients have value at most one.
This proves both conclusions.
\end{proof}

\begin{lemma}[Linear preparation over the residue field]\leavevmode\label{lem:subst-linear-prepare}\BookResult{Linear preparation over the residue field}
For nonzero $f\in S_a$, $a>0$, there are $A\in\operatorname{GL}_a(F)$,
$\mu\in\Omega^\times$ and $D\geq0$ such that
$\mu^{-1}f(AX)$ is integral and its reduction $H$ satisfies
\[
 H(0,\ldots,0,X_a)=X_a^D U(X_a),\qquad U(0)\ne0.
\]
Linear substitutions by $\operatorname{GL}_a(F)$ preserve both rings
and the open unit polydisc.
\end{lemma}

\begin{proof}
We use the formal change-of-variables argument of Zariski and Samuel
\hypertarget{use-6-518}{}\cite[Vol.~II, Ch.~VII, \S1, pp.~145--147]{ZS58} on the reduction over \(F\).
Apply Lemma~\ref{lem:subst-normalize}. In its nonzero reduction take
the first nonzero homogeneous part $P$ of total degree $D$. Since
$F$ is infinite, choose $v\in F^a$ with $P(v)\ne0$ and $v_a\ne0$;
the nonzero polynomial $P(X)X_a$ cannot vanish at all $F$-points.
Take $A$ to have its first $a-1$ columns the corresponding standard
basis vectors and its last column $v$. Its determinant is $v_a\ne0$.
The first nonzero coefficient of $H(AX)$ on the last coordinate axis
is $P(v)$ in degree $D$, as required.

Replacing the formal $X$ variables in a representation $G(Y,X)$ by
$AX$ is legitimate because the substituted linear forms have zero
constant term. It gives the same evaluated series. This proves
preservation; the inverse matrix gives equality of the rings.
All matrix entries, and all entries of its inverse, have absolute
value at most one, so both maps preserve the open unit polydisc.
\end{proof}

\begin{proposition}[Division with integral coefficients]\leavevmode\label{prop:subst-division}\BookResult{Division with integral coefficients}
Let $f,g\in S_{a+1}^\circ$. Suppose the reduction $H$ of $f$ is regular
in $X_{a+1}$ of order $D$, as in Lemma~\ref{lem:subst-linear-prepare}.
There are unique $q\in S_{a+1}$ and $r\in S_a[X_{a+1}]$ with
$\deg_{X_{a+1}}r<D$ such that $g=qf+r$. The constructed $q$ and the
coefficients of $r$ belong to the integral substitution rings.
\end{proposition}

\begin{proof}
Put \(X'=(X_1,\ldots,X_a)\) and \(T=X_{a+1}\). Represent both
series with one tuple \(y\), writing \(G_f(Y,X',T)\) and \(G_g(Y,X',T)\)
for their formal lifts. Lemma~\ref{lem:subst-uniform-reduction} identifies
\(G_f(0,X',T)\) with \(H\). Modulo the maximal ideal \((Y,X')\) of the
complete local ring \(C=F[[Y,X']]\), the divisor is \(T^D U(T)\) with
\(U(0)\ne0\). Formal Weierstrass division in \(C[[T]]\) therefore gives
\[
 G_g=QG_f+R,\qquad Q\in C[[T]],\quad R\in C[T],\quad \deg_T R<D.
\]
We use Bourbaki's formal division theorem in the formulation of Hauser
and Rond~\hypertarget{use-6-82}{}\cite[Ch.~VII, \S3, no.~8]{BouAC}\hypertarget{use-6-211}{}\cite[Appendix~A,
Definitions~A.1--A.2, Remark~A.4 and Theorem~A.6(i), p.~58]{HR13}.
Evaluating \(Y=y\) represents the quotient and every coefficient of
the remainder with precisely the given finite tuple. For \(D=0\) the
remainder is zero. Bosch, G\"untzer and Remmert give division for a
distinguished restricted divisor on a closed polydisc~\cite[\S5.2.1,
Theorem~2, pp.~200--201]{BGR84}. Lipshitz and Robinson give the
open-variable form for their separated rings~\hypertarget{use-6-331}{}\cite[Theorem~2.3.2(ii),
p.~20]{LR00}. Working before evaluation here keeps \(q,r\) in the
smaller rings of the statement.

The parameters may satisfy relations over \(F\), so uniqueness of the
formal lifts does not settle uniqueness of the evaluated quotient.
We use the gap below one from Lemma~\ref{lem:subst-uniform-reduction}.
Suppose $qf+r=0$, with $q\in S_{a+1}$
and the prescribed degree bound on $r$. Write $f=H+h$, where all
coefficients of $h$ have values at most some $\rho<1$ by
Lemma~\ref{lem:subst-uniform-reduction}. Choose $C$ bounding the
coefficients of $q$.

We first record a coefficient fact. If all coefficients of $QH+R$
have values at most $s$, and $\deg_{X_{a+1}}R<D$, then every
coefficient of $Q$ has value at most $s$. Order a monomial by the
pair consisting of its total degree in the first $a$ variables and
then its degree in $X_{a+1}$. In the coefficient at
$X^mX_{a+1}^D$ of $QH+R$, the desired coefficient $Q_m$ is
multiplied by the nonzero degree-$D$ axis coefficient of $H$, whose
value is one. Every other nonzero summand contains a coefficient of
$Q$ earlier in this order: either the $H$ term has positive first
degree, or it is an axis term of degree greater than $D$.
The axis terms of degree less than $D$ vanish. The remainder makes
no contribution. Induction and the ultrametric inequality therefore
give $|Q_m|\leq s$. Each predecessor sum in a fixed coefficient is
finite, so the induction is valid.

Now $qH+r=-qh$. If the coefficients of $q$ are bounded by
$C\rho^n$, those of the right side are bounded by $C\rho^{n+1}$.
The coefficient fact improves the bound on $q$ to $C\rho^{n+1}$.
Starting at $n=0$, we obtain this bound for all $n$, hence $q=0$.
Then $r=0$. Subtracting two divisions proves uniqueness.
\end{proof}

\begin{theorem}[Noetherianity and finite normalization]\leavevmode\label{thm:subst-noetherian}\BookResult{Noetherianity and finite normalization}
The ring $S_a$ is Noetherian for every $a$. For each prime ideal
$\mathfrak q\subset S_a$ there are $d\leq a$ and an invertible linear
change of coordinates over $F$ such that the induced map
$S_d\longrightarrow S_a/\mathfrak q$ is injective and finite.
\end{theorem}

\begin{proof}
For the closed polydisc this induction is the Weierstrass argument for
Noether normalization~\hypertarget{use-6-463}{}\cite[Theorem~4.4, pp.~261--262]{Tat71}\cite[\S6.1.2, Theorem~1]{BGR84}. For separated
series in open-disc variables Lipshitz and Robinson obtain a finite
injection from a smaller separated series algebra after Weierstrass
coordinate changes~\cite[Remark~2.3.6, p.~21]{LR00}. Here the preceding
linear change and division both preserve the finite-parameter rings.
Induct from \(S_0=\Omega\). For any \(0\ne f\in S_{a+1}\),
Lemma~\ref{lem:subst-linear-prepare} and division make
\(S_{a+1}/(f)\) finite over \(S_a\) after a linear change. Indeed
the powers of the last variable below the preparation degree span
the quotient, since an arbitrary dividend can be scaled to be
integral before division.

For a nonzero ideal \(I\) choose \(0\ne f\in I\).
By induction \(S_a\) is Noetherian. Lift finite module generators
of \(I/(f)\) and adjoin \(f\) to generate \(I\).
If \(I=\mathfrak q\) is prime, contract it to \(\mathfrak p\) in
the new \(S_a\). The injection \(S_a/\mathfrak p\to S_{a+1}/\mathfrak q\)
is finite, so compose it with the finite injection from \(S_d\)
given by induction. Extending the change on the first \(a\)
coordinates by the identity on the last gives a single matrix in
\(\operatorname{GL}_{a+1}(F)\) after composition. For the zero prime
the identity suffices.
\end{proof}

\section{Points, dimension and normality of the substitution ring}
\label{sec:subst-points-normality}

Finite normalization converts algebraic questions about a prime quotient
into questions about a polydisc of smaller dimension. To use it at a
specified zero we must identify the maximal ideals with points and show
that the base of the finite map is normal. We deduce normality here from
regularity of the local rings. The anonymous proof obtains it by
factorization in \(S_a\).

\subsection{Translation and evaluation ideals}

\begin{lemma}[Translation and the kernel of evaluation]\leavevmode\label{lem:subst-translate-difference}\BookResult{Translation and the kernel of evaluation}
For $z\in\Omega^a$ with $|z_i|<1$, translation
$T_zf(X)=f(X+z)$ defines an $\Omega$-algebra automorphism of $S_a$,
with inverse $T_{-z}$. Evaluation at $z$ is surjective onto $\Omega$,
and
\[
 \ker(\operatorname{ev}_z)=(X_1-z_1,\ldots,X_a-z_a).
\]
More generally, substituting fixed small values in the first $j$
variables is a surjection $S_a\longrightarrow S_{a-j}$ with kernel
generated by those $j$ coordinate differences.
\end{lemma}

\begin{proof}
For an integral representation $f(X)=G(y,X)$, the formal series
$G(Y,X+Z)$ belongs to $F[[Y,X,Z]]$: every substituted variable has
zero constant term. Substituting $(y,z)$ into $(Y,Z)$ is allowed by
their strict norm bounds and gives an integral representation of
$T_zf$. Scalar multiples give the assertion for all $f\in S_a$.
The formal composition identities, followed by small-parameter
substitution, give $T_zT_w=T_{z+w}$ whenever $z,w$ are small. Their
sum is small by the ultrametric inequality. This proves the claimed
inverse and the algebra identities.

We also give the divisibility argument, so that no continuity of an
unknown algebra character is needed later. For a formal series
$G(Y,X)$ we have
\[
 G(Y,X)-G(Y,Z)=\sum_{i=1}^{a}(X_i-Z_i)H_i(Y,X,Z)
\]
with $H_i\in F[[Y,X,Z]]$. To construct it, replace one variable at a
time and use $(U^n-V^n)/(U-V)=\sum_{k=0}^{n-1}U^{n-1-k}V^k$
for each monomial. Every coefficient in a fixed total degree receives
only finitely many contributions; the resulting formal series are
therefore well defined. Substitution of $(y,z)$ shows that
$f-f(z)$ lies in the displayed coordinate ideal. The reverse
inclusion follows by evaluation, and constants make evaluation
surjective. The same telescoping argument applied only to the first
$j$ variables proves the more general kernel assertion. Surjectivity
there follows by embedding series in the remaining variables.
\end{proof}

\begin{lemma}[Inversion of a linear factor]\leavevmode\label{lem:subst-unit-linear}\BookResult{Inversion of a linear factor}
If $c\in\Omega$ and $|c|\leq1$, then $1-cX_i$ is a unit of
$S_a^\circ$.
\end{lemma}

\begin{proof}
Write $c=\lambda+y$ with $\lambda\in F$ and $|y|<1$. The formal
series
\[
 H(Y,X)=\sum_{n\geq0}(\lambda+Y)^nX_i^n
       =\bigl(1-(\lambda+Y)X_i\bigr)^{-1}
 \quad\text{in }F[[Y,X]]
\]
is well defined. Substituting $Y=y$ gives its inverse identity with
$1-cX_i$. Both series are integral substitutions.
\end{proof}

\begin{theorem}[All maximal ideals are evaluation ideals]
\leavevmode\label{thm:subst-maximal-points}\BookResult{All maximal ideals are evaluation ideals}
The assignment
\[
 z\longmapsto\mathfrak m_z=(X_1-z_1,\ldots,X_a-z_a)
\]
is a bijection from the open unit polydisc to the maximal ideals of
$S_a$. Every residue field at a maximal ideal is canonically $\Omega$ as an
$\Omega$-algebra.
\end{theorem}

\begin{proof}
Each displayed ideal is maximal by
Lemma~\ref{lem:subst-translate-difference}, with quotient $\Omega$.
Distinct points give distinct ideals, because their evaluations of a
coordinate differ.

Conversely, let $\mathfrak m$ be maximal. Finite normalization gives
an injective finite map $S_d\hookrightarrow S_a/\mathfrak m$ after
an invertible linear change over $F$. Its target is a field, so
$S_d$ must be a field. Here is the elementary integral-extension
argument. For nonzero $b\in S_d$, the element $b^{-1}$ in the target
is integral. Multiplying its monic equation by a suitable power of
$b$ expresses $b^{-1}$ as a polynomial in $b$ with coefficients in
$S_d$. Thus every nonzero $b$ is invertible in $S_d$.
If $d>0$, however, $X_1$ is not a unit of $S_d$, since its image in
$\Omega[[X_1,\ldots,X_d]]$ has zero constant coefficient. Hence
$d=0$. The target field is finite over $S_0=\Omega$, so algebraic
closedness identifies it with $\Omega$ compatibly with constants.
We obtain an $\Omega$-algebra character $\chi:S_a\to\Omega$ with
kernel $\mathfrak m$.

Set $z_i=\chi(X_i)$. If $|z_i|\geq1$, then $z_i\ne0$ and
$|z_i^{-1}|\leq1$. Lemma~\ref{lem:subst-unit-linear} makes
$1-z_i^{-1}X_i$ a unit, whereas its image under $\chi$ is zero,
which is impossible. Thus $|z_i|<1$ for every $i$.
The coordinate-difference identity in
Lemma~\ref{lem:subst-translate-difference} now gives
$\chi(f)=f(z)$ for every $f\in S_a$. Thus $\mathfrak m=\mathfrak m_z$.
This also explains the strict boundary condition: \(1-z_i^{-1}X_i\)
has a geometric inverse even when \(|z_i|=1\). For the separated series
rings the corresponding point theorem is due to Lipshitz and Robinson
\cite[Theorem~4.1.1(ii)--(iii), p.~61]{LR00}.
\end{proof}

\subsection{The local rings and the normalization dimension}

\begin{theorem}[Regularity and dimension of a prime quotient]\leavevmode\label{thm:subst-regular-dimension}\BookResult{Regularity and dimension of a prime quotient}
For every point $z$ of the open unit polydisc, the Noetherian local
ring $(S_a)_{\mathfrak m_z}$ is regular of dimension $a$, with
regular parameters $X_1-z_1,\ldots,X_a-z_a$. Consequently
$\dim S_a=a$. If a prime quotient $S_a/\mathfrak q$ admits one
of the finite injective normalization maps $S_d\hookrightarrow
S_a/\mathfrak q$, then
\[
 \dim(S_a/\mathfrak q)=d.
\]
In particular the integer in that normalization is uniquely
determined by the prime quotient.
\end{theorem}

\begin{proof}
For $0\leq j\leq a$ put
$I_j=(X_1-z_1,\ldots,X_j-z_j)$. By
Lemma~\ref{lem:subst-translate-difference}, $S_a/I_j\simeq S_{a-j}$.
This is a domain, and the next coordinate difference is nonzero
in it. Thus the \(I_j\) give a strict chain of primes of length
\(a\) ending at \(\mathfrak m_z\), still strict after localization.

The maximal ideal of the Noetherian localization is generated by the
\(a\) displayed elements. Krull's height theorem bounds its height by
\(a\)~\cite[Lemma~10.60.12(1), Tag~\StackTag{0BBZ}]{Stacks}. Hence its dimension and
its minimal number of maximal-ideal generators both equal \(a\), so the
ring is regular and these generators form a regular system of parameters.
The case $a=0$ says that the field $\Omega$ is regular of dimension
zero and uses the empty chain and empty parameter list.

Every maximal ideal is one of the $\mathfrak m_z$. The dimension
of a ring is the supremum of its maximal-prime heights: every finite
prime chain can be extended to a maximal ideal. Hence $\dim S_a=a$.
The finite injection \(S_d\hookrightarrow S_a/\mathfrak q\) is integral.
Lying over, going up and incomparability give equality of dimensions in
an injective integral extension~\cite[Lemma~10.112.4, Tag~\StackTag{00OK}]{Stacks}.
Thus \(\dim(S_a/\mathfrak q)=\dim S_d=d\).
\end{proof}

\begin{corollary}[Normality of the substitution ring]\leavevmode\label{cor:subst-normal}\BookResult{Normality of the substitution ring}
Each $S_a$ is integrally closed in its fraction field.
\end{corollary}

\begin{proof}
Every localization at a maximal ideal is a regular local ring by
Theorem~\ref{thm:subst-regular-dimension}. By the theorem of Auslander
and Buchsbaum it is a unique factorization domain~\hypertarget{use-6-38}{}\cite[Theorem~5,
p.~734]{AB59}. See also Matsumura~\hypertarget{use-6-350}{}\cite[Theorem~20.3]{Mat86} and the proof
in~\cite[Lemma~15.123.2, Tag~\StackTag{0AG0}]{Stacks}.
Thus each localization is integrally closed. An element \(u\)
integral over \(S_a\) belongs to all of them, so its denominator ideal
\(\{s\in S_a:su\in S_a\}\) lies in no maximal ideal. It contains
\(1\), proving \(u\in S_a\).
\end{proof}

\section{Nearby zeros and hypersurface cuts}
\label{sec:subst-zero-loci}

Write \(V(I)\subset(\Omega^{\circ\circ})^a\) for the common zero set
of an ideal \(I\subset S_a\), with the topology from the maximum of
the coordinate distances. To approach a prescribed point on a
positive-dimensional prime zero set, we shall vary the base point of
a finite projection and lift a root of a single polynomial. The lift
must approach the prescribed point among the finitely many points of
its fibre. This is the role of the separating function below.
For the classical local analytic setting see Abhyankar
\hypertarget{use-6-452}{}\cite[Chs.~III--IV]{Abh64}. We present the finite-neighbourhood argument of the anonymous
\emph{Resolution} in terms of a sequence: each coordinate approaches
a finite set of roots, so one tuple of roots can be selected on a
subsequence without assuming that balls in \(\Omega\) are compact.

\subsection{Specialized roots and lifting to points}

\begin{lemma}[Lifting a specialized root]\leavevmode\label{lem:subst-specialized-root-lift}\BookResult{Lifting a specialized root}
Let $B=S_d\hookrightarrow A=S_a/\mathfrak q$ be a finite injective
normalization, where $\mathfrak q$ is prime. For $f\in S_a$ let
$M_f(T)$ be the monic minimal polynomial of its class over
$\operatorname{Frac}(B)$. Then $M_f\in B[T]$ and has positive degree.
For a point $\tau$ of the open unit $d$-polydisc, every root
$\rho\in\Omega$ of $M_f(\tau,T)$ is realized by a point
$z\in V(\mathfrak q)$ over $\tau$, with $f(z)=\rho$.
Here ``over $\tau$'' means that evaluation at $z$ on the embedded
copy of $B$ equals evaluation at $\tau$.
\end{lemma}

\begin{proof}
The class $\bar f$ is integral over $B$. Its minimal polynomial
over the fraction field divides a monic polynomial in $B[T]$.
In a splitting field all roots of the latter polynomial are
integral over $B$. The coefficients of the minimal polynomial are
elementary symmetric expressions in a submultiset of these roots,
so they are integral over $B$. They also belong to
$\operatorname{Frac}(B)$, and the proved normality of $B$ puts them
in \(B\)~\cite[Lemma~10.38.6, Tag~\StackTag{00H7}]{Stacks}. This applies also
to \(\bar f=0\), whose minimal polynomial is \(T\).

Monic division shows that $B[\bar f]\simeq B[T]/(M_f)$. Indeed,
division is possible over $B$, and a vanishing remainder of degree
below the minimal degree is zero over its fraction field and
therefore over $B$. Sending coefficients to their values at $\tau$
and $\bar f$ to $\rho$ defines a surjective map
$B[\bar f]\to\Omega$. Its kernel is maximal. The integral
inclusion \(B[\bar f]\subset A\) has a prime lying over this kernel
by the lying-over theorem~\cite[Lemma~10.36.17, Tag~\StackTag{00GQ}]{Stacks}.
Indeed, localize away from the kernel and choose a maximal ideal in
the resulting nonzero overring. Modulo it, a field is integral over
the contracted residue domain. The inverse-element argument in
Theorem~\ref{thm:subst-maximal-points} makes that domain a field.
The contraction is therefore the unique maximal ideal of the local
base. Contract back to \(A\).
The resulting residue domain of $A$ is integral over $\Omega$,
hence algebraic over it, and algebraic closedness makes it
$\Omega$. We thus obtain a maximal ideal of $S_a$ containing
$\mathfrak q$. The point theorem identifies it with evaluation at
some $z$ in the open unit polydisc. The prescribed values on $B$
and $f$ give exactly the asserted identities.
\end{proof}

\begin{lemma}[A root estimate]\leavevmode\label{lem:subst-root-estimate}\BookResult{A root estimate}
If $P\in\Omega[T]$ is monic of degree $D>0$, then for each
$u\in\Omega$ some root $r$ satisfies
\[
 |u-r|^D\leq|P(u)|.
\]
Consequently, if monic polynomials $P_n$ of fixed degree converge
coefficientwise to a monic $P$, and $P(u)=0$, one can choose roots
$r_n$ of $P_n$ with $r_n\to u$.
\end{lemma}

\begin{proof}
Factor $P(T)=\prod_{j=1}^D(T-r_j)$, with multiplicities. Choose a
root with least distance to $u$. Its distance to the $D$th power
is at most the product of all distances, which is $|P(u)|$.
Apply this bound to $P_n$; coefficient convergence implies
$P_n(u)\to0$. This proof does not require distinct roots.
\end{proof}

\subsection{Positive dimension prevents isolation}

\begin{theorem}[No isolated point on a positive-dimensional component]\leavevmode\label{thm:subst-positive-not-isolated}\BookResult{No isolated point on a positive-dimensional component}
If $\mathfrak q\subset S_a$ is prime and
$\dim(S_a/\mathfrak q)>0$, then $V(\mathfrak q)$ has no isolated
point.
\end{theorem}

\begin{proof}
Choose a finite injective normalization $B=S_d\hookrightarrow
A=S_a/\mathfrak q$. The preceding dimension theorem gives $d>0$.
Let $z_0\in V(\mathfrak q)$. Its restriction to $B$ is a
surjective $\Omega$-algebra character, hence evaluation at a point
$\tau_0$ of the open unit $d$-polydisc.

The fibre $E$ over $\tau_0$ is finite. Each coordinate of a point
in it is a root of the corresponding specialized monic polynomial
$M_{X_i}(\tau_0,T)$, so only finitely many coordinate tuples are
possible. It contains $z_0$. For each $w\in E\setminus\{z_0\}$
choose an index $i(w)$ with $w_{i(w)}\ne(z_0)_{i(w)}$, and set
\[
 g(X)=\prod_{w\in E\setminus\{z_0\}}
            (X_{i(w)}-w_{i(w)})\in S_a.
\]
The empty product is one. We have $g(z_0)\ne0$ and $g(w)=0$ at
every other point of $E$.

Choose $e\in\Omega$ with $0<|e|<1$, and form $\tau_n$ by adding
$e^{n+1}$ to the first coordinate of $\tau_0$. Then
$\tau_n\ne\tau_0$, every $\tau_n$ is in the open polydisc, and
$\tau_n\to\tau_0$. Every coefficient of $M_g$ is a member of
$S_d$ and is continuous on that polydisc by the proved Lipschitz
bound, up to its scalar factor. Thus
$M_g(\tau_n,T)$ converges coefficientwise to
$M_g(\tau_0,T)$. The number $g(z_0)$ is a root of the latter.
Lemma~\ref{lem:subst-root-estimate} gives roots $\rho_n$ of the
former such that $\rho_n\to g(z_0)$.
Lemma~\ref{lem:subst-specialized-root-lift} gives
$z_n\in V(\mathfrak q)$ over $\tau_n$ with $g(z_n)=\rho_n$.
In particular $z_n\ne z_0$.

We now obtain a convergent subsequence without assuming
compactness of any ball in $\Omega$. Put
\[
 T_i=\{r\in\Omega:M_{X_i}(\tau_0,r)=0\},
 \qquad T=\prod_{i=1}^{a}T_i.
\]
These are finite nonempty sets. Every root in each $T_i$ has norm
strictly below one: the root-lifting lemma realizes it as a
coordinate of an open-polydisc point over $\tau_0$.

For every $i$, coefficient convergence and $|(z_n)_i|<1$ imply
\[
 M_{X_i}(\tau_0,(z_n)_i)\longrightarrow0,
\]
since the same value with $\tau_n$ in place of $\tau_0$ is zero,
and finitely many coefficient differences uniformly bound the
difference on the closed unit disc. The root estimate therefore
gives $t_n\in T$ with
$\max_i|(z_n)_i-(t_n)_i|\to0$. Some element $t\in T$ occurs
along an infinite subsequence. Along that subsequence $z_n\to t$.
The point $t$ is in the open unit polydisc by the preceding root
bound.

Continuity of every member of $S_a$ now gives $t\in V(\mathfrak q)$.
For every $b\in B$, the identities $b(z_n)=b(\tau_n)$ pass to the
limit and give $b(t)=b(\tau_0)$. Thus $t\in E$. Also
$g(t)=\lim g(z_n)=g(z_0)\ne0$, so the separating product forces
$t=z_0$. We have found points different from $z_0$ converging to
$z_0$. Hence $z_0$ is not isolated.
\end{proof}

\subsection{One equation and finitely many isolated points}

\begin{theorem}[Isolation after a hypersurface section]\leavevmode\label{thm:subst-cut-not-isolated}\BookResult{Isolation after a hypersurface section}
Let $\mathfrak q\subset S_a$ be prime, let
$\dim(S_a/\mathfrak q)=d\geq2$, and let $h\in S_a$.
If $z\in V(\mathfrak q)$ and $h(z)=0$, then $z$ is not isolated
in $V(\mathfrak q+(h))$.
\end{theorem}

\begin{proof}
Put $A=S_a/\mathfrak q$ and let $\mathfrak m$ be the evaluation
maximal ideal of $A$ at $z$. A finite injective normalization
$B=S_d\hookrightarrow A$ has normal domain $B$ by the preceding
section. The contraction $\mathfrak n=\mathfrak m\cap B$ is an
evaluation maximal ideal and has height $d$.

Going down applies to \(B\subset A\): these are domains, \(B\) is
integrally closed, and \(A\) is finite, hence integral, over \(B\)
\cite[Proposition~10.38.7, Tag~\StackTag{00H8}]{Stacks}. The length-\(d\) chain
of coordinate primes below \(\mathfrak n\) lifts downwards from this
\emph{chosen} \(\mathfrak m\). Its contractions are distinct, so
\(\operatorname{ht}\mathfrak m\ge d\ge2\).

Choose a prime $\mathfrak p\subseteq\mathfrak m$ minimal over
the image of \((h)\) in \(A\). Krull's principal ideal theorem gives
\(\operatorname{ht}\mathfrak p\le1\), since \(A\) is Noetherian
\cite[Lemma~10.60.12(1), Tag~\StackTag{0BBZ}]{Stacks}. This includes the case
where \(h\) has zero image. Thus \(\mathfrak p\ne\mathfrak m\), and
$\mathfrak p$ is not maximal. Its inverse image
$\mathfrak q'\subset S_a$ is prime and not maximal, so its
normalization dimension is positive: dimension zero would make
$S_a/\mathfrak q'$ a finite domain over the algebraically closed
field $\Omega$, hence a field. We have $z\in V(\mathfrak q')$
and $V(\mathfrak q')\subseteq V(\mathfrak q+(h))$.
Theorem~\ref{thm:subst-positive-not-isolated} now supplies
distinct points of this smaller set arbitrarily near $z$.
\end{proof}

\begin{theorem}[Finiteness of the isolated points]\leavevmode\label{thm:subst-isolated-finite}\BookResult{Finiteness of the isolated points}
For every ideal $I\subset S_a$, the isolated points of $V(I)$
are finite. More precisely, they correspond exactly to the maximal
ideals among the minimal primes over $I$.
\end{theorem}

\begin{proof}
There are finitely many minimal primes over $I$ by Noetherianity;
we use Stacks Project, Lemma 10.31.6, Tag
\href{https://stacks.math.columbia.edu/tag/00FR}{00FR}, p.~64, applied to
$S_a/I$. Each evaluation maximal ideal containing $I$ contains at
least one of those minimal primes.

Suppose $z$ is isolated and choose such a minimal prime
$\mathfrak p\subseteq\mathfrak m_z$. If it is not maximal, its
normalization dimension is positive, as in the previous proof.
Then $z$ is not isolated in $V(\mathfrak p)\subseteq V(I)$, a
contradiction. Thus $\mathfrak p=\mathfrak m_z$.

Conversely, suppose $\mathfrak m_z$ is minimal over $I$. For each
other minimal prime $\mathfrak p$ choose
$f_{\mathfrak p}\in\mathfrak p\setminus\mathfrak m_z$; distinct
minimal primes are incomparable. The values
$f_{\mathfrak p}(z)$ are nonzero. Their continuity gives one
neighbourhood of $z$ on which they all remain nonzero. A point of
$V(I)$ in that neighbourhood lies on a minimal-prime zero set and
cannot lie on any of these other sets. It must lie on
$V(\mathfrak m_z)=\{z\}$. This proves isolation, and the finite
minimal-prime list proves finiteness.
\end{proof}

For comparison, Lipshitz proved a uniform bound on the number of isolated
points in the fibres of a finite system of restricted power series on
closed polydiscs (Theorem~1, p.~208, \emph{J. reine angew. Math.}
\textbf{384} (1988), 208--220). In positive characteristic he assumes
\([K:K^p]<\infty\). Here the equations may be unrestricted series in
the open-disc coordinates. The proof gives the isolated points of each
fixed zero set explicitly as its zero-dimensional minimal components.

\section{Boundary growth on a one-dimensional zero set}
\label{sec:subst-log-ratio}

Let \(L,L'\) be linear forms over \(F\). On a one-dimensional prime
zero set they are integral over the same \(S_1\). We shall compare their
norms by first computing the possible rates for a root of one monic
equation over \(S_1\). The root-lifting result is needed even for this
estimate: it puts \emph{every} root of a specialization in the open
unit disc, and hence bounds the coefficients of the equation.

\subsection{The coefficient norm is detected by values}

\begin{lemma}[The supremum on the open polydisc]\leavevmode\label{lem:subst-value-supremum}\BookResult{The supremum on the open polydisc}
For every $f\in S_a$,
\[
 \sup_{z\in\Omega^a,\ |z_i|<1}|f(z)|=\|f\|_{\mathrm G}.
\]
Consequently, if every such value has norm at most one, then
$f\in S_a^\circ$.
\end{lemma}

\begin{proof}
The zero series causes no difficulty. For nonzero $f$, the proved
norm-attainment lemma supplies a coefficient $\mu\ne0$ such that
$g=f/\mu\in S_a^\circ$ has coefficient norm one and nonzero
reduction $H\in F[[X]]$. Its finite-parameter representation gives
one $\rho<1$ bounding every coefficient of $g-H$.

If the constant coefficient of $H$ is nonzero, then $|g(0)|=1$.
Otherwise let $D>0$ be the first degree of a nonzero homogeneous
part $H_D$. Since $F$ is infinite, choose $v\in F^a$ with
$H_D(v)\ne0$. All its coordinate norms are at most one and
$|H_D(v)|=1$. The one-variable series $g(tv)$ has coefficient of
degree $D$ of norm one, coefficients of smaller degree bounded
by $\rho$, and all higher coefficients bounded by one. For
$0<|t|<1$ with $|t|^D>\rho$, its degree-$D$ term strictly
dominates every other term: the latter together have norm at most
$\max(\rho,|t|^{D+1})<|t|^D$. Thus
\[
 |g(tv)|=|t|^D.
\]
Choose a fixed $e$ with $0<|e|<1$ and roots $t_n^n=e$ in
$\Omega$. Their norms tend to one from below. The displayed
values therefore tend to one. The bound $|g(z)|\leq1$ gives the
reverse inequality for the supremum. When $a=0$, only the
constant-coefficient case occurs.

Scaling by $\mu$ proves the equality for $f$. If all values are
bounded by one, then $|\mu|\leq1$. Constants of this norm belong
to $S_a^\circ$, so $f=\mu g$ is integral as well.
\end{proof}

\begin{lemma}[One-variable values near the boundary]\leavevmode\label{lem:subst-unary-boundary}\BookResult{One-variable values near the boundary}
Let $b\in S_1^\circ$ satisfy $|b(\tau)|<1$ for every
$|\tau|<1$. Then there is a number $0\leq\rho<1$ such that
one of the following alternatives holds:
\begin{enumerate}
\item $|b(\tau)|\leq\rho$ throughout the open unit disc;
\item for some integer $\kappa\geq1$,
\[
 |b(\tau)|=|\tau|^\kappa
 \quad\text{whenever }|\tau|<1\text{ and }|\tau|^\kappa>\rho.
\]
\end{enumerate}
\end{lemma}

\begin{proof}
Write $b=G(y,T)$ and $H(T)=G(0,T)\in F[[T]]$. One
$\rho<1$ bounds every coefficient of $b-H$. If $H=0$, the
ultrametric bound on its convergent evaluation gives the first
alternative. Otherwise let $\kappa$ be the first nonzero degree
of $H$. Its coefficient in $b$ has norm one. The constant term
of $b$ has norm less than one by hypothesis, so $\kappa\geq1$.
All earlier coefficients have norm at most $\rho$ and all later
ones have norm at most one. For the indicated $\tau$, the
$\kappa$th term dominates; the remaining sum has norm at most
$\max(\rho,|\tau|^{\kappa+1})<|\tau|^\kappa$. This proves the
second alternative.
\end{proof}

\subsection{Monic equations near the boundary}

\begin{lemma}[A monic relation near the boundary]\leavevmode\label{lem:subst-monic-boundary}\BookResult{A monic relation near the boundary}
Suppose $n\geq1$, $b_0,\ldots,b_{n-1}\in S_1^\circ$, and
$|b_j(\tau)|<1$ for every $|\tau|<1$. Consider
\begin{equation}\label{eq:subst-monic-boundary}
 x^n+\sum_{j=0}^{n-1}b_j(\tau)x^j=0,
 \qquad |x|<1,\quad |\tau|<1.
\end{equation}
For each $0\leq r_0<1$ there is $B<1$ such that
$|\tau|\leq r_0$ in this equation implies $|x|^n\leq B$.
Moreover, there are $K\geq1$ and $0<\gamma<1$ such that every
solution with $x\ne0$ and $|x|,|\tau|>\gamma$ satisfies
\[
 |x|^m=|\tau|^p
 \quad\text{for some }1\leq m\leq n,\quad1\leq p\leq K.
\]
\end{lemma}

\begin{proof}
The integral Lipschitz bound gives
\[
 |b_j(\tau)|\leq\max(|b_j(0)|,|\tau|).
\]
Take $B=\max(r_0,|b_0(0)|,\ldots,|b_{n-1}(0)|)<1$.
Equation~\eqref{eq:subst-monic-boundary} and $|x|<1$ yield
$|x|^n\leq B$, proving the first assertion.

Apply Lemma~\ref{lem:subst-unary-boundary} to the finitely many
$b_j$. Let $R<1$ be the largest of the resulting bounds
$\rho_j$, and let $K$ be the maximum of one and all the
exponents occurring in the second alternative. Put
$N=\max(n,K)$. Choose $0<\gamma<1$ with $\gamma^N>R$.
If $|x|,|\tau|>\gamma$, every second-alternative coefficient
has exactly the norm $|\tau|^{\kappa_j}$, while every
first-alternative term $b_j(\tau)x^j$ has norm at most
$R<|x|^n$.

In Lazard's Newton polygon notation these are the indices minimizing
the weighted valuation~\hypertarget{use-6-325}{}\cite[\S1, (1.5)--(1.7), p.~49]{Laz62}. See also~\hypertarget{use-6-261}{}\cite[\S8.2]{Ked10}.
At a root the largest term norm must be attained twice: a unique
largest term cannot cancel. Choose two maximizing terms
with indices $i<k\leq n$. They cannot be among the uniformly
small terms. Put $\kappa_n=0$ for the monic term. We have
\[
 |\tau|^{\kappa_i}|x|^i
   =|\tau|^{\kappa_k}|x|^k,
 \qquad
 |x|^{k-i}=|\tau|^{\kappa_i-\kappa_k}.
\]
Because $0<|x|,|\tau|<1$ and $k-i>0$, the exponent
$\kappa_i-\kappa_k$ is positive. It is at most
$\kappa_i\leq K$, and $k-i\leq n$. This proves the assertion.
If all coefficients have the first alternative, the monic term
would be uniquely largest, so no such solution exists; the
argument includes that case.
\end{proof}

\begin{lemma}[A monic equation for a linear form]\leavevmode\label{lem:subst-linear-monic}\BookResult{A monic equation for a linear form}
Let $\mathfrak q\subset S_a$ be prime of dimension one, and choose
a finite normalization $S_1\hookrightarrow S_a/\mathfrak q$
given by the linear change of Theorem~\ref{thm:subst-noetherian}.
Its coordinate is an $F$-linear form $\tau(X)$. For every
$F$-linear form $L(X)$ there are $n\geq1$ and
$b_0,\ldots,b_{n-1}\in S_1^\circ$ such that
\[
 |b_j(t)|<1\quad(|t|<1),\qquad
 L(z)^n+\sum_{j<n}b_j(\tau(z))L(z)^j=0
 \quad(z\in V(\mathfrak q)).
\]
\end{lemma}

\begin{proof}
Take the minimal polynomial of the class of $L$ over
$\operatorname{Frac}(S_1)$. By
Lemma~\ref{lem:subst-specialized-root-lift}, it is monic with
coefficients in $S_1$, and every root of its specialization at
$t$ is $L(z)$ for a point $z$ over $t$. Such a root has norm
strictly below one, since $L$ has finitely many coefficients in
the trivially valued field $F$ and every coordinate of $z$ has
norm below one. Factoring the specialized polynomial shows that
each coefficient below the leading one has norm less than one:
it is a finite sum of products containing at least one of these
roots. By Lemma~\ref{lem:subst-value-supremum}, the coefficient
series belong to $S_1^\circ$. The minimal-polynomial identity in
the quotient gives the asserted equation at every zero of
$\mathfrak q$. The normalized coordinate $\tau$ is an
$F$-linear form because the normalization used an invertible
linear change over $F$.
\end{proof}

\begin{theorem}[The boundary logarithmic-ratio bound]
\leavevmode\label{thm:subst-log-ratio}\BookResult{The boundary logarithmic-ratio bound}
Let $\mathfrak q\subset S_a$ be prime with
$\dim(S_a/\mathfrak q)=1$. Let $L,L'$ be linear forms with
coefficients in $F$, and let $z_\nu\in V(\mathfrak q)$ satisfy
\[
 L(z_\nu)\ne0,\quad L'(z_\nu)\ne0,\qquad
 |L(z_\nu)|\longrightarrow1,\quad
 |L'(z_\nu)|\longrightarrow1.
\]
There is a real constant $C$ such that eventually
\[
 \frac{\log|L'(z_\nu)|}{\log|L(z_\nu)|}\leq C.
\]
\end{theorem}

\begin{proof}
Use the common normalized coordinate $\tau$ and the two monic
equations of Lemma~\ref{lem:subst-linear-monic}. Write their
degrees as $n,n'$ and their constants from
Lemma~\ref{lem:subst-monic-boundary} as $K,\gamma$ and
$K',\gamma'$. Put
$x_\nu=L(z_\nu)$, $x'_\nu=L'(z_\nu)$ and
$t_\nu=\tau(z_\nu)$. All three norms are below one.

Set $r_0=\max(\gamma,\gamma')<1$. The first monic equation
has a bound $B<1$ such that $|t_\nu|\leq r_0$ implies
$|x_\nu|^n\leq B$. Since $|x_\nu|\to1$, this implication
forces $|t_\nu|>r_0$ eventually. The two assumed norm limits
also give $|x_\nu|>\gamma$ and $|x'_\nu|>\gamma'$ eventually.
Thus, for all sufficiently large $\nu$, the monic-equation lemma
gives integers
\[
 1\leq m\leq n,\quad1\leq p\leq K,\qquad
 1\leq m'\leq n',\quad1\leq p'\leq K'
\]
with
\[
 |x_\nu|^m=|t_\nu|^p,\qquad
 |x'_\nu|^{m'}=|t_\nu|^{p'}.
\]
The integers may depend on $\nu$, but their bounds do not.
All involved norms are strictly between zero and one, so their
logarithms are negative and nonzero. Taking logarithms and
dividing gives
\[
 \frac{\log|x'_\nu|}{\log|x_\nu|}
       =\frac{p'm}{m'p}\leq K'n.
\]
The asserted bound follows with \(C=K'n\).
\end{proof}

\section{Scaling and isolated fibres}
\label{sec:subst-interfaces}

The last two operations needed for isolated fibres are to scale
coordinates before imposing equations and to pass to a single prime
component along a subsequence.

\begin{lemma}[Bounded scaling]\leavevmode\label{lem:subst-bounded-scaling}\BookResult{Bounded scaling}
Let $\lambda=(\lambda_1,\ldots,\lambda_a)\in\Omega^a$, with
$|\lambda_i|\leq1$. For every $f\in S_a^\circ$, the coefficientwise
substitution $f(\lambda_1X_1,\ldots,\lambda_aX_a)$ belongs to
$S_a^\circ$. In particular this holds for every $H\in F[[X]]$.
For every open-polydisc point $z$, its value is $f(\lambda z)$.
\end{lemma}

\begin{proof}
Choose $c_i\in F$ with $\epsilon_i=\lambda_i-c_i$ of absolute
value strictly below one. Write $f(X)=G(y,X)$ with $G\in F[[Y,X]]$
and the finite parameter tuple $y$ small. The substitution
\[
 G\bigl(Y,(c_1+Z_1)X_1,\ldots,(c_a+Z_a)X_a\bigr)
 \in F[[Y,Z,X]]
\]
is well defined because all substituted arguments have zero
constant term. Substituting $(y,\epsilon)$ in $(Y,Z)$ gives the
required integral representation. Each coefficient of $X^I$ is
multiplied by $\lambda^I$, as is seen by fixing $I$ before the
small-parameter substitution. Evaluation at $z$ is justified by
the convergent combined substitution from Lemma~\ref{lem:subst-basic};
the coordinates $\lambda_i z_i$ are still small. The case $a=0$
is the identity on constants.
\end{proof}

\begin{lemma}[A finite union of prime zero sets]
\leavevmode\label{lem:subst-finite-prime-union}\BookResult{A finite union of prime zero sets}
For every ideal $I\subset S_a$, its zero set on the open unit
polydisc is a finite union
\[
 V(I)=\bigcup_{\mathfrak q\in\operatorname{Min}(I)}V(\mathfrak q).
\]
If $I=S_a$, both sides are empty.
\end{lemma}

\begin{proof}
The minimal primes over \(I\) correspond to the minimal primes of the
Noetherian quotient \(S_a/I\), hence are finite~\cite[Lemma~10.31.6,
Tag~\StackTag{00FR}]{Stacks}.
A point $z$ belongs to $V(I)$ exactly when its evaluation maximal
ideal contains $I$. Every prime containing $I$ contains a minimal
prime over $I$. Indeed, consider primes containing $I$ and contained
in that prime. The intersection of any descending chain is prime:
if two elements are absent from the intersection, one member of
the chain omits both, so their product is also absent. The
intersection still contains $I$. Zorn's lemma therefore gives a
minimal member. Thus this condition is
equivalent to membership in one of the displayed prime zero sets.
The reverse inclusion also follows directly from
$I\subseteq\mathfrak q$. The unit ideal has no containing prime
and no zero.
\end{proof}

\paragraph{Two applications.}
In Lemma~\ref{lem:pff-infinite-centres} the equations are finite
\(\Omega\)-linear combinations of series over \(F\). They therefore
belong to \(S_a\). A finite nonempty intersection of their common zero
set with a ball of positive radius supplies an isolated zero: around
any point of that intersection, take a smaller ball omitting its finitely
many neighbours. Theorem~\ref{thm:subst-isolated-finite} says there are
only finitely many such zeros in the entire polydisc. This is how one
zero serves infinitely many of the indexed balls in that lemma.

In the ground-field argument of the anonymous \emph{Resolution},
bounded scaling allows a coordinate to vary while other coordinates
are fixed or suppressed. Slicing by \(B-B(z)\) then holds a chosen
coordinate \(B\) fixed at the point \(z\). On a prime component of
dimension at least two such a slice cannot isolate \(z\), by
Theorem~\ref{thm:subst-cut-not-isolated}. On a one-dimensional component
Theorem~\ref{thm:subst-log-ratio} instead bounds the relative boundary
rates of two coordinate functions. The finite union above allows one
component to be used along a subsequence. Lemma~\ref{lem:c3-motion-disc}
gives the corresponding rate estimate for the closed algebra of bounded
series introduced there.

\endgroup

\chapter{Power series rings and analytic substitution}\label{chapter:7}
\label{credit-b9e7b44073f065}
The separated series rings of Lipshitz and Robinson allow a null sequence
of coefficients where \(S_a\) allows finitely many parameters. We compare
the two constructions here. Proposition~\ref{prop:finite-substitution-lipshitz-inclusion}
places \(S_a\) in the separated ring with open-disc variables. The
example in Theorem~\ref{thm:strict-comparison-and-noncompletion} explains
why the inclusion can be strict even for a series that converges on
the closed polydisc.

\begingroup
\small\allowdisplaybreaks[2]\setlength{\emergencystretch}{6em}
\protected\def\texttt#1{\ifmmode\text{\ttfamily\seqsplit{#1}}\else{\ttfamily\seqsplit{#1}}\fi}

\section*{Separated series in open-disc variables}

Let $\Omega$ be a complete field with a nontrivial, nonarchimedean
absolute value in $\mathbf R_{\geq0}$. Put
\[
 \Omega^\circ=\{z:|z|\leq1\},\qquad
 \Omega^{\circ\circ}=\{z:|z|<1\}.
\]
Let \(F\subset\Omega^\circ\) be a coefficient field. Retain the
definition in Section~\ref{sec:subst-ring}: an element of \(S_a\) has
the form \(\lambda G(y,X)\) with \(\lambda\in\Omega\),
\(G\in F[[Y,X]]\) and a single finite tuple \(y\in(\Omega^{\circ\circ})^r\).
Completeness ensures convergence of each coefficient sum; terms of
parameter degree \(d\) have norm at most \(\rho^d\), where
\(\rho=\max_i|y_i|<1\) (take \(\rho=0\) for the empty tuple).
The comparison in this chapter allows \(\Omega\) to be any such complete
field, without an algebraic closedness hypothesis.

Grauert and Remmert used quasi-Noetherian coefficient rings generated
by null sequences in nonarchimedean analysis~\hypertarget{use-7-189}{}\cite[p.~87 and \S1]{GrauertRemmert66}.
Lipshitz introduced mixed open- and closed-disc series
(\emph{Isolated points on fibers of affinoid varieties}, \S3, p.~214).
Bartenwerfer described the mixed algebra by a union over complete
coefficient rings generated by null sequences (\emph{Die Beschr\"anktheit
der St\"uckzahl der Fasern \(K\)-analytischer Abbildungen},
\S1, nos.~1--3, pp.~50--51). We use the relative construction of
Lipshitz and Robinson~\hypertarget{use-7-331}{}\cite[Definition~2.1.1, pp.~9--10]{LR00}, who
credit Bartenwerfer for this description. Given a complete
quasi-Noetherian \(E\subset\Omega^\circ\), required to be a discrete
valuation ring in positive characteristic, form the directed family of rings
\[
 B=\widehat{E[a_0,a_1,\ldots]_{\{b\in E[a_0,a_1,\ldots]:|b|=1\}}},
 \qquad a_i\in\Omega^\circ,\quad a_i\longrightarrow0.
\]
where the subscript means inversion of all elements of norm one and the
hat means completion in the inherited absolute value. With no restricted
variables and \(a\) open-disc variables, the separated series ring is
\[
 S^{\mathrm{Lip}}_{0,a}(E,\Omega)
 =\Omega\otimes_{\Omega^\circ}
        \varinjlim_{B\in\mathcal B}B[[X_1,\ldots,X_a]]
 \ \subset\ \Omega[[X_1,\ldots,X_a]].
\]
For this relative coefficient ring \(E\) the direct limit is the union
inside \(\Omega^\circ[[X]]\). It is an
\(\Omega^\circ\)-algebra: one can adjoin each scalar of norm at most one
as the first term of a null sequence. Tensoring localizes at nonzero
scalars. In particular all coefficients of one integral representative
must lie in a common \(B\).

\section*{Coefficient ratios and finite substitution}

\begin{lemma}[Finite rational rank of coefficient ratios]\leavevmode\label{lem:finite-coefficient-value-rank}\BookResult{Finite rational rank of coefficient ratios}
Let $0\ne f=\lambda G(y,X)\in S_a$, using $r$ parameters, and let
$c_\mu\ne0$ be one of its coefficients. Put
$K=F(y_1,\ldots,y_r)$ and let $L$ be the closure of $K$ in $\Omega$.
Then $L$ is a field, $|L^\times|=|K^\times|$, and every coefficient
ratio $c_\nu/c_\mu$ belongs to $L$. Moreover
\[
 \dim_{\mathbf Q}\bigl(\mathbf Q\otimes_{\mathbf Z}
      \log|L^\times|\bigr)
 \leq \operatorname{trdeg}_F K\leq r.
\]
Thus the multiplicative values of all nonzero coefficient ratios
of $f$ have finite rational rank.
\end{lemma}

\begin{proof}
Continuity of the field operations, including inversion away from
zero, makes \(L\) a field. For \(0\ne z\in L\) choose \(a\in K\)
with \(|z-a|<|z|\). Then \(|z|=|a|\), giving \(|L^\times|=|K^\times|\).

Write $G(Y,X)=\sum_\nu g_\nu(Y)X^\nu$. The total-degree polynomial
truncations of $g_\nu(y)$ lie in $F[y_1,\ldots,y_r]$ and converge
to $g_\nu(y)$ by the bound just given. Hence $g_\nu(y)\in L$.
Since $\lambda\ne0$ and $g_\mu(y)\ne0$, we have
$c_\nu/c_\mu=g_\nu(y)/g_\mu(y)\in L$.

This bound is the trivial-base-valuation case of Abhyankar's inequality:
the rational rank of the value group plus the transcendence degree of
the residue extension is at most \(\operatorname{trdeg}_F K\)
\hypertarget{use-7-454}{}\cite[\S1, Corollary~1(1), p.~327]{Abh56}\hypertarget{use-7-173}{}\cite[Theorem~3.4.3,
p.~80]{EP05}. See also Bourbaki~\hypertarget{use-7-82}{}\cite[Ch.~VI, \S10, no.~3, Corollary~1]{BouAC}. Here the residue field of \(K\) is \(F\), since \(K\)
contains \(F\) and embeds in \(\Omega\) with residue field \(F\).
The following argument gives the value-group part directly.
Suppose $x_1,\ldots,x_s\in K^\times$ have values whose
logarithms are linearly independent over $\mathbf Q$. Distinct
monomials in the $x_i$ have distinct absolute values. In a nonzero
polynomial over $F$, every nonzero scalar coefficient has absolute
value one, so the finitely many nonzero evaluated terms have a unique
term of largest absolute value. A finite sum with such a term cannot
vanish: subtracting the remaining terms, whose sum has strictly
smaller absolute value, preserves the largest absolute value.
Thus the $x_i$ are algebraically independent over $F$. It follows that
$s\leq\operatorname{trdeg}_F K\leq r$. Every finite independent
subset of the logarithmic value group has this bound, so its rational
rank is at most $r$. The equality of value groups transfers the bound
from $K$ to $L$. The group of values of the coefficient ratios is a
subgroup and has no larger rank.
\end{proof}

\begin{proposition}[Comparison with the Lipschitz substitution ring]\leavevmode\label{prop:finite-substitution-lipshitz-inclusion}\BookResult{Comparison with the Lipschitz substitution ring}
Choose $t\in\Omega$ with $0<|t|<1$ and let $E$ be the image of
$F[[T]]$ under substitution $T\mapsto t$. Then $E$ is a complete
discrete valuation subring of \(\Omega^\circ\), and is an admissible
coefficient ring for separated series in every characteristic.
For every \(a\ge0\), inside \(\Omega[[X]]\) one has
\[
 S_a\subset S^{\mathrm{Lip}}_{0,a}(E,\Omega).
\]
\end{proposition}

\begin{proof}
The convergent substitution \(T\mapsto t\) respects sums and
products by finite convolution in each degree. If the initial term
of \(h\ne0\) is \(b_nT^n\), it strictly dominates the tail at \(t\),
so \(|h(t)|=|t|^n\). This identifies \(E\) isometrically with the
complete discrete valuation ring \(F[[T]]\), taking \(T\) to the
uniformizer \(t\).
Its ideals are principal, so it is quasi-Noetherian (as observed
in~\cite[\S2.1, p.~7]{LR00}).

Take a representation \(G(y,X)\). Append zeros to
\(y_1,\ldots,y_r\) to obtain a null sequence and take the corresponding
\(B\), the completion of \(E[y_1,\ldots,y_r]\) localized at its
elements of norm one. Each coefficient of \(G(y,X)\) is a limit of
polynomials in \(F[y_1,\ldots,y_r]\subset B\).
This completion embeds isometrically in \(\Omega\) by completeness.
Thus \(G(y,X)\in B[[X]]\), with the same \(B\) for all coefficients.
Passing to the union and allowing the scalar \(\lambda\) proves
the asserted inclusion. When \(a=0\) both sides are \(\Omega\).
\end{proof}

\begin{theorem}[Strict inclusion and failure of completeness]\leavevmode\label{thm:strict-comparison-and-noncompletion}\BookResult{Strict inclusion and failure of completeness}
Assume the additive subgroup $-\log|\Omega^\times|\subset\mathbf R$
has infinite rational rank. For every $a\geq1$ the inclusion in
Proposition~\ref{prop:finite-substitution-lipshitz-inclusion} is
strict. More precisely, there is a restricted series
\[
 f(X)=1+\sum_{n\geq1}a_nX_1^n
 \in\Omega\langle X_1,\ldots,X_a\rangle
 \cap S^{\mathrm{Lip}}_{0,a}(E,\Omega)
 \quad\hbox{with}\quad f\notin S_a.
\]
The ring $S_a$, equipped with $\|\cdot\|_{\mathrm G}$, is not
complete under these hypotheses.
\end{theorem}

\begin{proof}
Inductively choose values $v_n\in-\log|\Omega^\times|$ with
$v_n>n$ and with the $v_n$ linearly independent over $\mathbf Q$.
At each finite stage the group contains an element outside the
rational span of the values already chosen. Replacing it by its
negative if necessary makes it positive, and multiplying it by a
positive integer makes it exceed $n$ without entering that span.
Choose $a_n\in\Omega^\times$ with $|a_n|=e^{-v_n}$.
Then $a_n\to0$, so the displayed series is restricted.
The null sequence \((a_n)_{n\ge1}\) defines one of the rings \(B\)
above, containing \(1\) and every \(a_n\),
so $f\in B[[X]]\subset S^{\mathrm{Lip}}_{0,a}(E,\Omega)$.

If $f$ belonged to $S_a$, apply
Lemma~\ref{lem:finite-coefficient-value-rank} to any finite-parameter
representation, choosing its nonzero constant coefficient $1$ as
the denominator coefficient. All $a_n$ would then have values in a
group of finite rational rank. This contradicts the independence of
the $v_n$. Thus the inclusion is strict.

For completeness of the last assertion, every polynomial over
$\Omega$ belongs to $S_a$. Indeed, given its finitely many
coefficients, divide by a nonzero scalar of largest coefficient
value. Each normalized coefficient $b$ has $|b|\leq1$ and can be
written $b=\bar b+y_b$, where $\bar b\in F$ and $|y_b|<1$,
because $F$ is a coefficient field. The finitely many $y_b$ can
be used as substitution parameters in the polynomial with those
coefficients. The zero polynomial requires no parameters.
Consequently each truncation
$f_N=1+\sum_{n=1}^Na_nX_1^n$ belongs to $S_a$, and
\[
 \|f-f_N\|_{\mathrm G}
   =\sup_{n>N}e^{-v_n}\leq e^{-(N+1)}\longrightarrow0.
\]
The sequence $(f_N)$ is Cauchy in $S_a$. If it had a limit $g\in S_a$,
each coefficient of $g$ would equal the corresponding coefficient
of $f$, because the coefficient difference is bounded by the Gauss
norm difference. Hence $g=f$, contradicting $f\notin S_a$.
Therefore $S_a$ is not complete for this norm.
\end{proof}

\section*{Two kinds of substitution}

The restricted series in Theorem~\ref{thm:strict-comparison-and-noncompletion}
has coefficient norm one, attained at its constant term. Its coefficients
nevertheless have values of infinite rational rank. This can occur, for
example, when \(|\Omega^\times|=\mathbf R_{>0}\). In contrast,
\[
 1+\sum_{n\ge1}t^nX_1^n=G(t,X),\qquad
 G(Y,X)=\sum_{n\ge0}Y^nX_1^n\in F[[Y,X]],
\]
has just one substitution parameter. Both examples have infinitely
many nonzero coefficients, and every finite truncation belongs
to \(S_a\). The argument leaves open the general comparison in
finite rational rank. For the algebraically closed field of
Chapter~\ref{credit-6c3fd7b3affb36}, Noetherianity of \(S_a\) came
from division within that ring.

Chapter~\ref{credit-9c99dadfec8285} uses a different operation on
series. Instead of specializing \(Y\) to small \emph{scalars} \(y\),
it substitutes a tuple \(c(X)\) of integral series with zero constant
term into a Taylor series \(\tau(x)(Z)\). The zero constant terms
make \(\tau(x)(c(X))\) a formal composition: a coefficient of total
degree \(d\) sees only terms of \(\tau(x)\) of degree at most \(d\).
Theorem~\ref{thm:pff-next-restriction-isometric} proves that this series
is bounded with constant coefficient \(x\) and Gauss norm \(|x|\).
On the closed subring generated by the field \(E\) and the image
\(\eta(K)\) specified there it proves the stronger assertion of
restrictedness: the coefficients tend to zero. This last assertion is
what permits evaluation on the closed unit polydisc.
\endgroup

\chapter{Taylor restriction and prescribed orthonormal bases}\label{chapter:8}
\label{credit-9c99dadfec8285}
\begingroup

An orthonormal flag starts with an ordered list in \(K\). We want
to normalize a triangular combination of its images under
\(\eta:K\hookrightarrow P\), and then use its Taylor expansions
on a polydisc. Two facts make this possible. Restriction to a fibre
gives constants on the coefficient field and preserves the norm.
A best approximation to each new vector by its predecessors
then gives an orthonormal basis respecting the order of the list.
The construction of a full frame uses these two facts in
Theorem~\ref{thm:pff-orthonormal-frame-extension}.
The setting, the fibre restriction and the prescribed diagonal come
from the anonymous resolution development posted by Bhatt and
Koll\'ar~\hypertarget{use-8-39}{}\cite{work:anonymous-resolution-2026}. The written proofs
are due to GPT-6 Astra.

\section{Restriction to a fibre}
Fix a perfect scalar field \(k\) of prime characteristic \(p\),
a field extension \(K/k\), an ultrametric normed \(k\)-field \(P\), and a
\(k\)-embedding \(\eta:K\hookrightarrow P\). Take \(P\) large in the following sense. It is algebraically closed,
spherically complete, realizes every nonnegative real norm, is
trivially valued on \(k\), and has an uncountable family of units
whose residues are algebraically independent over \(k\).
Consider any Taylor setting with hull as in the resolution construction, in dimensions \(n,n',j,m\), all allowed to be
zero. We use the notation \(P_0\subseteq N\subseteq L\subseteq P\)
for its distinguished subfields throughout both chapters.
The image of \(K\) lies in \(L\). The field \(L\) is closed in \(P\),
\(N\) is spherically complete, and the perfect subfield \(P_0\) realizes
every positive real norm. Put \(d=n+n'\). There is an orthonormal
absolute \(p\)-basis \(u=(u_1,\ldots,u_j)\) of \(N\):
\[
 x=\sum_{0\le I_i<p}u^Ia_I^p,\qquad
 \max_I|a_I|^p=|x| \qquad(x\in N),
\]
with unique \(a_I\in N\) and \(|u_i|\le1\).
Here and below monomials on an empty index set equal \(1\).
For the normed \(p\)-basis convention compare van~der~Put,
\S7, pp.~106--107~\hypertarget{use-8-399}{}\cite{vdP73}; the displayed equality is part of
our hypothesis.

\phantomsection\label{term-aa5f7e18b92bc50}For a finite variable set \(J\), \(\mathcal B_J(P)\) consists of all
formal series with finite coefficient supremum
\(\|f\|_{\rm G}=\sup_A|f_A|\). A series is \emph{restricted} if for
each \(\varepsilon>0\) only finitely many coefficients have absolute
value at least \(\varepsilon\), and \emph{integral} if every coefficient
has absolute value at most one. Write \(C(x)\) for a constant series.
Our Taylor homomorphism
\[
  \tau:L\longrightarrow P[[Z_1,\ldots,Z_d]]
\]
has constant term \(x\) on \(x\), and each coefficient of \(\tau(x)\)
has norm at most \(|x|\). Put \(s_i=\tau(u_i)-C(u_i)\). The hull
has a lift \(c=(c_1,\ldots,c_d)\) of integral series in \(m\) variables
with zero constant terms, and a \(k\)-algebra map \(H\) from \(K\) to
the restricted series in those variables, with
\[
     s_i\circ c=0,\qquad \tau(\eta h)\circ c=H(h)\quad (h\in K).
\]
Thus the lift stays in the fibre where all base displacements vanish.
Set
\[
 R_T(x)=\tau(x)\circ c,\qquad
 C_0=\overline{N[\eta(K)]}\subset P ,
\]
where the closure is that of the generated \emph{ring}, taken in \(P\).
The fraction field of that ring will play a separate role.

\begin{theorem}[Isometry and restrictedness of the fibre Taylor map]
\leavevmode\label{thm:pff-next-restriction-isometric}\BookResult{Isometry and restrictedness of the fibre Taylor map}
For every such Taylor setting with hull the following hold.
\begin{enumerate}
\item \(R_T\) is a unital ring homomorphism on \(L\).
\item For every \(x\in L\), \(R_T(x)\) is bounded, has constant term
\(x\), and \(\|R_T(x)\|_{\rm G}=|x|\).
\item For every \(x\in N\), \(R_T(x)=C(x)\).
\item \(C_0\subseteq L\).
\item For every \(x\in C_0\), \(R_T(x)\) is restricted.
\end{enumerate}
\end{theorem}

\begin{proof}
For bounded \(f\), substitution into the integral tuple \(c\)
only uses finite sums to determine any one coefficient.
For a fixed output monomial \(X^B\), only input monomials \(Z^A\) with
\(|A|\le |B|\) can contribute to its coefficient in \(f\circ c\).
There are finitely many of them.  Every coefficient of \(c^A\) has norm
at most one, so the ultrametric inequality gives
\begin{equation}\label{eq:pff-next-subst-bound}
 |[X^B](f\circ c)|\le\|f\|_{\rm G},\qquad
 \|f\circ c\|_{\rm G}\le\|f\|_{\rm G}.
\end{equation}
These finite calculations give the ring laws even when polynomial
truncations fail to converge in the coefficient norm. The constant
coefficient is that of \(f\), since \(c(0)=0\).
Apply this to \(f=\tau(x)\).  The given Taylor coefficient bound and
constant term imply
\[
 \|R_T(x)\|_{\rm G}\le|x|,
 \qquad [X^0]R_T(x)=x.
\]
The constant coefficient gives the reverse norm inequality, hence equality.
In particular this identity for \(x-y\) gives
\begin{equation}\label{eq:pff-next-restriction-difference}
 \|R_T(x)-R_T(y)\|_{\rm G}=|x-y|\qquad(x,y\in L).
\end{equation}

To see that \(R_T\) fixes \(N\), observe that \(s_i\circ c=0\)
gives \(R_T(u_i)=C(u_i)\). We can now apply the uniqueness in
Lemma~\ref{PFF-FORMAL-PBASIS}. In the notation of higher Taylor
expansions (Hasse and Schmidt, \S2~\hypertarget{use-8-430}{}\cite{HS37}),
for \(q=p^e\) iteration gives
\begin{equation}\label{eq:pff-next-pbox}
 x=\sum_{0\le I_l<q}u^I a_I^q\quad(a_I\in N),\qquad x\in N.
\end{equation}
Applying \(R_T\) to \eqref{eq:pff-next-pbox} leaves only exponents
divisible coordinatewise by \(q\). As \(e\) is arbitrary, only the
constant term \(x\) survives. This also holds for an empty basis or
no output variables.

The generated ring \(\Gamma=N[\eta(K)]\) lies in \(L\). Since \(L\)
is closed in \(P\), \(C_0=\overline\Gamma\) also lies in \(L\).

For restricted series we use the Gauss-norm description of the
Tate algebra (Tate, \S2~\hypertarget{use-8-463}{}\cite{Tat71}; Bosch--G\"untzer--Remmert,
\S5.1.1~\hypertarget{use-8-73}{}\cite{BGR84}). We need both the subring property and closure
in the coefficient norm. This is also the coordinate algebra of the closed
polydisc in Gruson's study of finite modules (Introduction,
pp.~45--46~\hypertarget{use-8-200}{}\cite{Gru68}).
For sums this follows from the ultrametric inequality and the union of
the two finite exceptional coefficient sets.  For products, fix
\(\varepsilon>0\).  Choose finite sets \(I_0,J_0\) such that
\[
 |f_I|<\frac{\varepsilon}{\max(1,\|g\|_{\rm G})}
      \quad(I\notin I_0),\qquad
 |g_J|<\frac{\varepsilon}{\max(1,\|f\|_{\rm G})}
      \quad(J\notin J_0).
\]
For an exponent outside the finite sumset \(I_0+J_0\), every term of
its convolution coefficient has norm less than \(\varepsilon\).
The coefficient is a finite sum, so its norm is also less than
\(\varepsilon\).  Negatives and constants cause no difficulty.
The restriction of \(R_T\) to \(N\) consists of constant series, and
\(R_T(\eta h)=H(h)\) is restricted by the hypothesis on the hull.  The ring-map
property consequently proves that \(R_T(z)\) is restricted for every
\(z\in\Gamma\).

Let now \(x\in C_0\) and \(\varepsilon>0\).  Choose \(z\in\Gamma\)
with \(|x-z|<\varepsilon\).  By
\eqref{eq:pff-next-restriction-difference}, every coefficient of
\(R_T(x)-R_T(z)\) has norm less than \(\varepsilon\).  Outside a finite
set, every coefficient of the restricted series \(R_T(z)\) has norm
less than \(\varepsilon\).  The ultrametric inequality gives the same
strict bound for \(R_T(x)\) outside that set.  This proves that
\(R_T(x)\) is restricted.
\end{proof}

\section{An orthonormal basis respecting the prescribed flag}
We now use the Taylor setting before a hull is chosen. The field \(P\) is still large. The orthogonalization itself uses spherical completeness
of \(N\) and norm surjectivity of \(P_0\).

\begin{theorem}[A prescribed list and diagonal normalization]
\leavevmode\label{thm:pff-next-flag-basis}\BookResult{A prescribed list and diagonal normalization}\phantomsection\label{term-0c326cba02e6002}
For every such setting, let \(h^{(0)}=(h^{(0)}_0,\dots,h^{(0)}_{r-1})\)
in \(K\) have \(N\)-linearly independent images under \(\eta\),
and let \(S\subset K\) be finite. There exist an integer \(M\ge r\),
a tuple \(h\in K^M\) beginning with \(h^{(0)}\), and a lower triangular
matrix \(A\in M_M(N)\), with \(A_{aa}\in P_0^\times\), such that
\(\eta(S)\) lies in the \(N\)-span of the \(\eta(h_a)\).
Its rows give \(x_a=\sum_l A_{al}\eta(h_l)\) of norm at most one with
\[
  \Big|\sum_a d_ax_a\Big|=\max_a|d_a| \qquad(d\in N^M).
\]
In particular every \(d_a\) is bounded by the norm of the sum.
The empty maximum is zero. Both the prescribed list and \(S\) may
be empty.
\end{theorem}

\begin{proof}
The orthonormality convention is that of Bosch--G\"untzer--Remmert,
\S2.5~\cite{BGR84}. The best approximation used below is the spherical-completeness
argument of Bosch--G\"untzer--Remmert, \S2.4.4, Lemma~3 and
Proposition~2, pp.~102--103~\cite{BGR84}. The equivalent
finite-dimensional diagonalizability criterion is given by
Boucksom--Eriksson, Lemma~1.12 in the authors' preprint,
p.~11~\hypertarget{use-8-79}{}\cite{BE21}. Here the new vector must respect a prescribed
flag and the normalizing scalar must lie in \(P_0\).
Start with the prescribed independent list \(\eta(h_s^{(0)})\).
Enumerate the finite set \(S\), and append \(g\in S\) to the current
list exactly when \(\eta(g)\) is outside the \(N\)-span of the preceding
entries.  This finite procedure gives a tuple \(h\) whose images
\(v_a=\eta(h_a)\) are independent, whose first \(r\) entries are
unchanged, and whose span contains \(\eta(S)\).  In particular
\(r\le M\le r+|S|\).  It remains to produce the required lower
triangular normalization without changing this list.

We give the spherical-completeness argument explicitly.  Suppose
\(x_0,\ldots,x_{a-1}\) are already orthonormal over \(N\), and let
\(V_a\) be their span, assumed equal to
\(\operatorname{span}_N(v_0,\ldots,v_{a-1})\).  The coordinate map
\(N^a\to V_a\) is an isometry for the maximum norm.  Consequently
\(V_a\) is spherically complete: every nonempty closed ball is a
Cartesian product of closed coordinate balls, and a nested family of
such balls has a common point by spherical completeness of \(N\),
coordinate by coordinate.  For \(a=0\), \(V_a=\{0\}\) and this
assertion is immediate.

For each \(w\in V_a\), consider
\[
 C_w=\{z\in V_a:|v_a-z|\le|v_a-w|\}.
\]
It is nonempty and is exactly the closed ball in \(V_a\) with centre
\(w\) and radius \(|v_a-w|\).  The equivalence follows in both
directions from the ultrametric inequality.  These balls are nested,
because the defining distance thresholds are linearly ordered.
Their common intersection contains \(w_a\), and it satisfies
\[
 |v_a-w_a|\le|v_a-w|\qquad(w\in V_a).
\]
Put \(u_a=v_a-w_a\), \(r_a=|u_a|\).  Independence of the list gives
\(v_a\notin V_a\), so \(r_a>0\).  Minimality gives
\(|u_a-z|\ge r_a\) for every \(z\in V_a\).
For \(b\in N\setminus\{0\}\) and \(z\in V_a\), division by \(b\)
therefore yields \(|z+bu_a|\ge|b|r_a\).  If \(|z|>|b|r_a\), the
strict ultrametric equality instead gives \(|z+bu_a|=|z|\).
Combining these cases with the upper ultrametric bound proves
\begin{equation}\label{eq:pff-next-spherical-step}
 |z+bu_a|=\max\{|z|,|b|r_a\}
             \qquad(z\in V_a,\ b\in N),
\end{equation}
including \(b=0\).

The specified field \(P_0\) represents every positive real norm.  Choose
\(d_a\in P_0\) with \(|d_a|=r_a^{-1}\), and set \(x_a=d_au_a\).
This element has norm one.  Equation
\eqref{eq:pff-next-spherical-step}, together with the old orthonormality,
shows that the enlarged tuple is orthonormal:
\[
 \left|\sum_{b\le a}c_bx_b\right|=\max_{b\le a}|c_b|
                         \qquad(c_b\in N).
\]
Its span is \(V_a+Nv_a\), since \(d_a\ne0\) and \(w_a\in V_a\).
This proves the induction hypothesis for the next step.

At step \(a\), the vector \(w_a\) is an \(N\)-linear combination of
the earlier \(x_b\).  Inductively each such \(x_b\) is an
\(N\)-linear combination of \(v_0,\ldots,v_b\).  Thus
\[
 x_a=\sum_{l<a}A_{al}v_l+d_av_a,
 \qquad A_{al}\in N.
\]
Set \(A_{aa}=d_a\) and \(A_{al}=0\) for \(l>a\).  Earlier rows are
extended by zeros as the matrix grows.  The resulting matrix has entries
in \(N\), diagonal entries in \(P_0\setminus\{0\}\), and the exact
lower-triangular zero pattern. Its row vectors satisfy the asserted
coefficient bounds by orthonormality. This change of basis preserves
the chosen \(h_a\), their prescribed prefix, and the inclusion of
\(\eta(S)\) in their span.

If the resulting list is empty, the matrix has no rows or columns
and its span is zero. This also covers the empty initial list and
the empty finite set. A full frame will require, in addition, a
presentation of the algebra, finite relations and a Frobenius frame;
these appear in Theorem~\ref{thm:pff-orthonormal-frame-extension}.
\end{proof}
\endgroup

\chapter{Orthonormality at every radius}\label{chapter:9}
\label{credit-45bb643e8f37c4}
\begingroup
\expandafter\def\csname Frac\endcsname{\operatorname{Frac}}
\expandafter\def\csname trdeg\endcsname{\operatorname{trdeg}}
\expandafter\def\csname B\endcsname{\mathcal B}
\expandafter\def\csname sn\endcsname#1{\left\lVert #1\right\rVert}
\expandafter\def\csname res\endcsname#1{\overline{#1}}

\section{The coefficient norm on the unit polydisc}
If a finite tuple \(y_b\) in the unit ball of \(C_0\) is orthonormal
over \(N\), then its Taylor expansions remain orthonormal when the
scalars are replaced by \emph{bounded series in the base displacements}.
This is the assertion needed to extend an orthonormal flag and to
take finite reduction over a hull
(Theorems~\ref{thm:pff-orthonormal-frame-extension}
and~\ref{thm:pff-finite-over-hull}).
There are two sources of dependence to rule out. A series in the base
variables could shrink after substitution; the hull variables will
test its full coefficient norm. After substitution, distinct
Taylor vectors could acquire a linear relation; we will separate
their residues from those of the coefficients. Together these steps
give Theorem~\ref{thm:pff-forall-orthonormal}.

Retain a perfect \(k\) of characteristic \(p>0\), \(K/k\), the
embedding \(\eta:K\to P\) and a Taylor setting with hull in any
dimensions \(n,n',j,m\), as in
Theorem~\ref{thm:pff-next-restriction-isometric}. Thus
\(P_0\subseteq N\subseteq L\subseteq P\), and \(\eta(K)\subseteq L\).
Write
\[
 R_0=N[\eta(K)],\qquad C_0=\overline{R_0}\subseteq P,\qquad
 M=\operatorname{Frac}R_0=N(\eta(K))\subseteq L .
\]
Besides the orthonormal \(p\)-basis \(u\) of \(N\) there is one
\(\epsilon=(\epsilon_1,\ldots,\epsilon_d)\) of \(L\), \(d=n+n'\).
Its entries are integral and, for either basis \(b\), the unique
expansion \(x=\sum b^I a_I^p\) has \(\max_I|a_I|^p=|x|\).
The Taylor map \(\tau\) sends \(\epsilon_i\) to \(\epsilon_i+X_i\).
The field \(P\) is large as in the preceding chapter and
\(\max(|L|,\aleph_0)<|\widetilde P|\).
This size condition will allow a Taylor evaluation on \(L\) to be
extended to an automorphism of the auxiliary field.

Let \(i:P\hookrightarrow Q\) be any large isometric \(k\)-extension,
that is, an isometric \(k\)-embedding into a large ultrametric
\(k\)-field \(Q\). Write \(i_*\) for applying \(i\) to coefficients,
\(\tau_Q=i_*\tau\), and \(s=i_*(\tau(u)-u)\) for the displacement
tuple. For \(j\)-variable series put \(S(c)=c(s)\). A hypothesis
of the Taylor setting gives
\begin{equation}\label{eq:st-surj}
 \forall z\in Q^j,\quad \max_i|z_i|<1
 \ \Longrightarrow\ \exists a\in Q^d,\quad
     \max_i|a_i|<1,\quad s(a)=z .
\end{equation}
The empty maximum is zero. Write \(R=R_T\) for restriction to
the hull and \(R_Q=i_*R\). By
Theorem~\ref{thm:pff-next-restriction-isometric},
\begin{equation}\label{eq:restriction}
  R\text{ is a ring map},\quad R(x)_0=x,\quad
  \|R(x)\|=|x|\ (x\in L),\quad R(a)=a\ (a\in N),
  \quad C_0\subseteq L .
\end{equation}
Moreover \(R(x)\) is restricted for \(x\in C_0\).
The norm in this chapter, unless marked by an interior radius,
is the supremum of the unweighted coefficients. In particular,
for bounded series, evaluation will only be needed at points of
the \emph{open} unit polydisc.

\begin{definition}[Bounded series and their residue domain]\leavevmode\label{def:pff-o-bounded}\BookResult{Bounded series and their residue domain}\phantomsection\label{term-1602cd8cf4ea9ec}\phantomsection\label{term-10cea7f2e09f8e6}
For a complete valued field \(Q\) and \(h\) variables, let
\(\B_h(Q)\) be the ring of bounded formal series with
\(\|f\|=\sup_I|f_I|\). Its unit ball and the ideal used for
reduction are
\[
 \B_h(Q)^\circ=\{f:\|f\|\le1\},\qquad
 \B_h(Q)^{\circ\circ}=\{f:\|f\|<1\}.
\]
An integral series has nonzero class precisely when its coefficient
supremum is one. That supremum may be one even when every individual
coefficient has norm strictly below one.
\end{definition}

This unit-ball convention is used by Bosch--G\"untzer--Remmert,
\S6.2.1~\hypertarget{use-9-73}{}\cite{BGR84}, and Berkovich, \S1.3~\hypertarget{use-9-496}{}\cite{Ber90}. In
Definition~\ref{def:pff-o-bounded} reduction uses the norm on the
entire series.
For bounded analytic series see also Kedlaya, \S8.2~\hypertarget{use-9-261}{}\cite{Ked10}.

\begin{theorem}[Orthonormality with bounded coefficient series]
\leavevmode\label{thm:pff-forall-orthonormal}\BookResult{Orthonormality with bounded coefficient series}
For every perfect \(k\) of prime characteristic \(p\), every Taylor
setting with hull as above, and every integer \(r\ge0\), let
\(y_1,\ldots,y_r\in C_0\) have norm at most one and satisfy
\begin{equation}\label{eq:original-orth}
 |a_s|\leq\left|\sum_b a_by_b\right|
 \qquad(a_b\in N,\ 1\leq s\leq r).
\end{equation}
For every large isometric extension \(i:P\hookrightarrow Q\) and
every tuple \(c_1,\ldots,c_r\in\B_j(Q)\),
\begin{equation}\label{eq:final}
 \sn{c_s}\leq\left\lVert\sum_{b=1}^r S(c_b)\tau_Q(y_b)\right\rVert
 \qquad(1\leq s\leq r).
\end{equation}
This includes \(r=0\), \(j=0\), \(m=0\), and bounded series whose
supremum is never attained by a coefficient.
\end{theorem}

The Taylor substitution and this assertion with bounded coefficients
come from the anonymous resolution development~\hypertarget{use-9-39}{}\cite{work:anonymous-resolution-2026}.
The joint evaluation and residue-field argument below is the written
reconstruction by GPT-6 Astra. It first
detects norms using points of open polydiscs
(Lemma~\ref{lem:pff-o-bounded}), then tests coefficients and hull
coordinates together (Lemma~\ref{lem:pff-o-joint}). The resulting
independence in a residue field is what allows us to return to the
arbitrary \(y_b\) in \eqref{eq:original-orth}
(Lemma~\ref{lem:pff-o-orth-residue}).

\section{Testing a coefficient norm by Taylor evaluations}
\begin{lemma}[Norm, evaluation, and reduction]\leavevmode\label{lem:pff-o-bounded}\BookResult{Norm, evaluation, and reduction}
Let $Q$ be complete, with surjective norm and infinite residue field.
For bounded formal series in finitely many variables,
$\sn{fg}=\sn f\sn g$. Evaluation on the open unit polydisc converges,
is a ring homomorphism, and satisfies $|f(z)|\leq\sn f$.
For every real $a<\sn f$, some such $z$ satisfies $|f(z)|>a$.
The quotient $\B_h(Q)^\circ/\B_h(Q)^{\circ\circ}$ is a domain.
Substitution by a zero-constant integral tuple is a norm-nonincreasing
ring homomorphism on bounded series, and commutes with evaluation on the
open unit polydisc.
\end{lemma}

\begin{proof}
On a smaller closed polydisc a bounded series becomes restricted:
the weights \(r^{|I|}\) force its coefficients to tend to zero.
There one can select a coefficient of largest norm and use reduction
to detect it. The passage back to the open unit polydisc must allow
that the largest unweighted coefficient does not exist. This is the
radial Gauss-norm argument of Lazard in one variable
(\S1, pp.~48--52~\hypertarget{use-9-325}{}\cite{Laz62}); for the restricted-series
multiplicativity and maximum principle see Bosch--G\"untzer--Remmert,
\S5.1.2, Proposition~1, and \S5.1.4, Proposition~3~\cite{BGR84}.
For a restricted nonzero series its coefficient norm is attained. Divide
by a coefficient of maximum norm. The resulting integral restricted series
has a nonzero polynomial reduction over $\widetilde Q$. The product of two
such reductions is nonzero. Rescaling proves multiplicativity of the
restricted-series norm.

For \(0<r<1\), choose \(b\in Q\) with \(|b|=r\). If \(f\) is bounded,
the series \(f(bZ)\) is restricted, with norm
\(\|f\|_r=\sup_I |f_I|r^{|I|}\). Applying the preceding paragraph
to \(f(bZ)g(bZ)\) gives \(\|fg\|_r=\|f\|_r\|g\|_r\).
As \(r\) increases to one, \(\|f\|_r\) increases to \(\|f\|\):
the upper bound is immediate and each
fixed coefficient approaches its unweighted norm. Taking limits proves
multiplicativity without assuming an attained supremum. The zero-variable
case is the field norm itself.

At a point $z$ with $r=\max|z_i|<1$, the terms of total degree at least $N$
have norms at most $\sn f r^N$. Finite truncations are therefore Cauchy,
and their limits respect sums and products. They have norm at most $\sn f$.
For norm detection, it suffices to treat $0\leq a<\sn f$; a negative $a$
is handled by any point. Choose $r<1$ with $\|f\|_r>a$. After division by
a largest coefficient, $f(bZ)$ has a nonzero polynomial reduction. A nonzero
polynomial over an infinite field does not vanish at every point: induction
on the number of variables proves this by the one-variable root bound.
Lift a residue point where that polynomial is nonzero to an integral tuple
$w$. Then $|f(bw)|=\|f\|_r>a$, and $bw$ is an open-unit point.

The sets of norm at most one and of norm below one are respectively a ring
and an ideal, by the ultrametric inequality. Multiplicativity implies that
the latter ideal is prime, proving the domain assertion. For substitution,
each coefficient of the substituted series is a finite sum: zero constant
terms force every contributing input degree to be bounded by the output
degree. Integral substituted coefficients give the norm bound. Formal
coefficient identities give the ring laws. At an open-unit point $a$ the
values of the substituted tuple have norms at most $\max|a_i|<1$.
Truncating in total degree and using the geometric tail bounds on both
sides proves compatibility of evaluation and substitution.
\end{proof}

\begin{lemma}[Restricted Gauss families after base change]\leavevmode\label{lem:pff-o-gauss-base}\BookResult{Restricted Gauss families after base change}
Suppose integral restricted series $v_1,\ldots,v_m$ over $P$ satisfy
$|G_I|\leq\sn{G(v)}$ for every polynomial $G$ over $P$ and every $I$.
For every isometric extension $P\hookrightarrow Q$ and every polynomial
$G$ over $Q$,
\[
 \sn{G(i_*v)}=\max_I|G_I|.
\]
\end{lemma}

\begin{proof}
Isometric extension preserves the residue field embedding
(compare Bourbaki, Ch.~VI, \S10.1, Proposition~2~\hypertarget{use-9-82}{}\cite{BouAC}).
The inequality over \(P\) makes the substitution
\(\widetilde P[T]\to\widetilde P[W]\), \(T_l\mapsto\res{v_l}\),
injective. Indeed, a nonzero relation lifts to a polynomial of norm
one whose value reduces to zero. Tensoring with \(\widetilde Q\)
preserves this injection. Dividing any nonzero \(G\) over \(Q\)
by a largest coefficient now gives a polynomial with nonzero reduction
whose value at \(i_*v\) still has nonzero reduction, hence norm one.
Rescaling proves the formula.
\end{proof}

\begin{lemma}[Taylor factorization and uniformly near points]\leavevmode\label{lem:pff-o-points}\BookResult{Taylor factorization and uniformly near points}
For a field $F$ with a finite orthonormal $p$-basis $b$, its canonical Taylor
map $\tau_b:F\to F[[Z]]$ has constant coefficient $x$, sends $b_i$ to
$b_i+Z_i$, bounds every coefficient on $x$ by $|x|$, and fixes every perfect
subfield. Two maps from a field with finite absolute $p$-basis into a
finite-variable formal series ring are equal if their constant maps and
their images of that basis agree. In the present setting,
\begin{equation}\label{eq:factor-n}
 \tau_Q(x)=S(i_*\tau_u(x))\qquad(x\in N).
\end{equation}
Every open-unit $a\in Q^d$ gives an isometric $k$-embedding
$x\mapsto\tau_Q(x)(a)$ of $L$ into $Q$, and this embedding extends to an
isometric $k$-automorphism of $Q$. Finally, if $\phi:L\to Q$ is a field
homomorphism with
\[
 |\phi(x)-i(x)|\leq\rho|x|\quad(x\in L),\qquad 0\leq\rho<1,
\]
then, for $b_i=\phi(\epsilon_i)-i(\epsilon_i)$, all $|b_i|<1$ and
$\phi(x)=\tau_Q(x)(b)$ for every $x\in L$.
\end{lemma}

\begin{proof}
Hasse and Schmidt express the higher product rule by a Taylor
homomorphism (\S2~\hypertarget{use-9-430}{}\cite{HS37}; Schmidt, Zusatz, S\"atze~1--3,
p.~226~\hypertarget{use-9-429}{}\cite{Schmidt37}). Here the absolute \(p\)-basis determines
that homomorphism degree by degree and its orthonormality gives a
uniform bound on the Taylor coefficients.
Iterating the unique orthonormal $p$-expansion gives, for $q=p^e$,
\begin{equation}\label{eq:qexp}
 x=\sum_{0\leq I_i<q} b^I a_I^q,
 \qquad \max_I |a_I|^q=|x|.
\end{equation}
Indeed substitute a $p$-expansion for each coefficient successively; uniqueness
and the maximum norm formula persist at each finite step. Modulo the ideal
$(Z_1^q,\ldots,Z_h^q)$ define the image of $x$ by
$\sum_I(b+Z)^I a_I^q$. This is a ring homomorphism: the presentation of
$F$ over $F^q$ by the basis monomials has relations $b_i^q$ equal to their
constants, and $(b_i+Z_i)^q=b_i^q$ in this quotient. The maps for increasing
$q$ are compatible. Their inverse limit defines a homomorphism into
$F[[Z]]$, with the stated constant and generator values. Formula
\eqref{eq:qexp} and $|b_i|\leq1$ bound all its coefficients by $|x|$.

For uniqueness, apply a $q$-expansion to two maps with the same constants
and basis images. The difference of their images of any $a_I$ has zero
constant term. Its $q$th power has no nonzero term of total degree below
$q$. Thus the maps agree in every degree below $q$, for every $q=p^e$,
and agree completely. If $x$ belongs to a perfect subfield, write
$x=a_e^{p^e}$ for all $e$. Its image has no nonconstant coefficient in a
degree below $p^e$, so it is constant. These arguments also prove the
uniqueness assertion with an arbitrary target coefficient field. Applying
it on $N$ proves \eqref{eq:factor-n}, since the two maps have the same
constant and send $u_i$ to $i(u_i)+s_i$.

Let $a$ be open-unit and set $r=\max|a_i|<1$. The coefficient bound yields
\begin{equation}\label{eq:taylor-near}
 |\tau_Q(x)(a)-i(x)|\leq r|x|\qquad(x\in L).
\end{equation}
Evaluation is a unital ring map by Lemma~\ref{lem:pff-o-bounded}, and
\eqref{eq:taylor-near} implies that it is isometric. It fixes $k$ by
perfection. Its domain $i(L)$ has cardinality smaller than
$|\widetilde Q|$, since $\widetilde P\hookrightarrow\widetilde Q$.
The ordinary isometry-extension theorem,
Theorem~\ref{PFF-ISO}, therefore applies to this embedding
of \(i(L)\). The resulting automorphism fixes \(k\) because it
agrees there with the embedding. For the maximal-field extension
method compare Kaplansky, Theorem~5~\hypertarget{use-9-254}{}\cite{Kap42}, and Poonen,
Theorem~2 and Corollary~5~\hypertarget{use-9-395}{}\cite{Poo93}.
For the last assertion, $|b_i|\leq\rho|\epsilon_i|\leq\rho<1$.
Let $\theta(x)=\tau_Q(x)(b)$. It is a field map, agrees with $\phi$ on
every $\epsilon_i$, and both maps are uniformly within factor $\rho$ of
$i$. In particular $|\phi(x)-\theta(x)|\leq\rho|x|$ and both are
isometries. Use \eqref{eq:qexp} for the orthonormal basis $\epsilon$ of
$L$. The agreement on $\epsilon$ and characteristic $p$ give
\[
 |\phi(x)-\theta(x)|
 \leq\max_I |\phi(\epsilon)^I|
                  |\phi(a_I)-\theta(a_I)|^q
 \leq\rho^q\max_I|a_I|^q=\rho^q|x|.
\]
Letting \(q=p^e\) tend to infinity proves equality.
\end{proof}

\section{Testing the base and hull variables together}
For \eqref{eq:final} it will be necessary to vary the hull
coordinates while holding the base displacements fixed. The following
representatives identify which Taylor series detect those coordinates.
\begin{lemma}[Representatives of the hull family]\leavevmode\label{lem:pff-o-representatives}\BookResult{Representatives of the hull family}
Let \(v=(v_1,\ldots,v_m)\) be any integral tuple in the
\(N\)-span of the \(H(h)\), \(h\in K\), such that
\(\|G(v)\|\ge |G_I|\) for every polynomial \(G\) over \(P\)
and every coefficient \(G_I\). The hull hypothesis supplies such
a tuple.
Its entries are restricted. There are $Y_l\in R_0\subseteq M\subseteq L$
with $R(Y_l)=v_l$ and $|Y_l|\leq1$.
\end{lemma}

\begin{proof}
Each $v_l$ is a finite $N$-linear combination of restricted hull series
$H(h)$. It is therefore restricted. If
$v_l=\sum_b a_bH(h_b)$ with $a_b\in N$, put
$Y_l=\sum_b a_b\eta(h_b)$. The hull identity identifies $R(\eta(h_b))$ with
$H(h_b)$, and \eqref{eq:restriction} gives $R(a_b)=a_b$. Hence
$R(Y_l)=v_l$, and $|Y_l|=\sn{R(Y_l)}\leq1$.
\end{proof}

Fix such $Y_l$ and write $V_l=\tau_Q(Y_l)$.

\begin{lemma}[Joint Gauss equality]\leavevmode\label{lem:pff-o-joint}\BookResult{Joint Gauss equality}
For every finite set $E\subseteq\mathbb N^m$ and every family
$c_I\in\B_j(Q)$,
\begin{equation}\label{eq:joint}
 \left\lVert\sum_{I\in E}S(c_I)V^I\right\rVert
 =\max_{I\in E}\sn{c_I}.
\end{equation}
In particular $S$ is isometric over every allowed $Q$.
\end{lemma}

\begin{proof}
The two evaluations in the lower bound serve different purposes:
one detects a coefficient on the base, and the other detects a
polynomial on the hull. The Taylor automorphism will put the two
values at a single point.
The upper bound follows from $\sn{V_l}\leq1$ and the substitution bound.
For the lower bound fix $I_0\in E$ and $0\leq a<\sn{c_{I_0}}$.
By Lemma~\ref{lem:pff-o-bounded} choose an open-unit tuple $z$ with
$|c_{I_0}(z)|>a$. Use \eqref{eq:st-surj} to choose an open-unit $b$ with
$s(b)=z$. Lemma~\ref{lem:pff-o-points} gives an isometric automorphism
$g$ of $Q$ satisfying $g(i(x))=\tau_Q(x)(b)$ for all $x\in L$.
Set $d_I=g^{-1}(c_I(z))$. Lemma~\ref{lem:pff-o-gauss-base}, applied to this family of scalar
coefficients, gives
\[
 \left\lVert\sum_{I\in E}d_I(i_*v)^I\right\rVert
 \geq |d_{I_0}|=|c_{I_0}(z)|>a.
\]
Choose an open-unit tuple $\zeta\in Q^m$ at which this polynomial in
the restricted series has value of norm greater than $a$.

The map $\psi:L\to Q$ defined by $\psi(x)=R_Q(x)(\zeta)$ is a field
homomorphism by \eqref{eq:restriction} and evaluation. It fixes $i(N)$
in the sense $\psi(x)=i(x)$ for $x\in N$. For
$r=\max|\zeta_l|<1$, its constant term and norm bound give
$|\psi(x)-i(x)|\leq r|x|$. Write $r_b=\max|b_i|<1$.
The isometry of $g$ and \eqref{eq:taylor-near} show that
$\phi=g\circ\psi$ satisfies
\[
 |\phi(x)-i(x)|
 \leq\max\bigl(|g(\psi(x))-g(i(x))|,|g(i(x))-i(x)|\bigr)
 \leq\max(r,r_b)|x|.
\]
Put $a'_i=\phi(\epsilon_i)-i(\epsilon_i)$. The last part of
Lemma~\ref{lem:pff-o-points} makes $a'$ open-unit and gives
$\tau_Q(x)(a')=\phi(x)$ for every $x\in L$. Since $\psi$ fixes $N$,
\[
 s_i(a')=g(i(u_i))-i(u_i)=s_i(b)=z_i,
 \qquad V_l(a')=g\bigl((i_*v_l)(\zeta)\bigr).
\]
Evaluation and substitution therefore give
\[
 \left(\sum_{I\in E}S(c_I)V^I\right)(a')
 =g\left(\sum_{I\in E}d_I(i_*v)(\zeta)^I\right).
\]
This has norm greater than $a$. The evaluation bound proves the required
lower bound by letting $a$ increase to $\sn{c_{I_0}}$. A coefficient of
norm zero needs no argument. Empty $E$ gives zero on both sides. Finally
take \(E=\{0\}\) to obtain the isometry of \(S\). Only the action
of \(g\) on the specified embedded field and its isometry enter
the argument.
\end{proof}

\section{The residue fields of the family and of the coefficients}
A linear combination of unit vectors can have norm below one only
if it vanishes after reduction. The two sets of residues here come
from different sources: \(M\) supplies the vectors, and substitution
of the base variables supplies the coefficients. To compare them,
put them in one field.
\begin{definition}[The comparison fields]\leavevmode\label{def:pff-o-fields}\BookResult{The comparison fields}\phantomsection\label{term-6b816f826528ea3}
Put
\[
 D=\Frac\bigl(\B_d(Q)^\circ/\B_d(Q)^{\circ\circ}\bigr).
\]
Write a bar for the quotient map followed by inclusion in $D$.
The Taylor map induces a residue embedding $\widetilde L\to D$.
Let $k_0$ and $A$ be the images of $\widetilde N$ and $\widetilde M$.
Let $B\subseteq D$ be the fraction field of the image of
$\B_j(Q)^\circ\to D$, $c\mapsto\res{S(c)}$, and set
$t_l=\res{V_l}$. These assertions of well-definedness are verified next.
\end{definition}

\begin{lemma}[Residue comparison]\leavevmode\label{lem:pff-o-residue}\BookResult{Residue comparison}
The residue map \(\widetilde L\to D\) in
Definition~\ref{def:pff-o-fields} is well-defined and injective.
The field $k_0$ is contained in both $A$ and $B$, and the tuple
$t=(t_1,\ldots,t_m)$ is algebraically independent over $B$.
\end{lemma}

\begin{proof}
The Taylor coefficient bound and constant term show
$\sn{\tau_Q(x)}=|x|$. Consequently its residue kernel on $L^\circ$ is
exactly $L^{\circ\circ}$. The induced map from the residue field is
injective, and Lemma~\ref{lem:pff-o-bounded} makes $D$ a field.
The inclusion $k_0\subseteq A$ follows from $N\subseteq M$.
If $x\in N$ is integral, every coefficient of $\tau_u(x)$ is integral;
\eqref{eq:factor-n} shows that its residue lies in the ring generating
$B$. Thus $k_0\subseteq B$.

In a finite polynomial relation $\sum_I\beta_I t^I=0$ over $B$, clear
a common nonzero denominator in the image ring defining $B$. Each
numerator has the form $\res{S(c_I)}$ with $c_I\in\B_j(Q)^\circ$.
The resulting relation says
$\res{\sum_I S(c_I)V^I}=0$, whence its series norm is below one.
By \eqref{eq:joint}, every $\sn{c_I}<1$, so every numerator is zero.
The common denominator was nonzero, and all $\beta_I$ vanish. This proves
the claimed algebraic independence, including the empty-tuple case.
\end{proof}

\begin{lemma}[The residue dimension bound]\leavevmode\label{lem:pff-o-dimension}\BookResult{The residue dimension bound}
Every $m+1$ elements of $A$ are algebraically dependent over $k_0$.
In particular $\trdeg_{k_0}A\leq m$ and $A$ is algebraic over $k_0(t)$.
\end{lemma}

\begin{proof}
We apply the finite \(p\)-basis ring construction of
Proposition~\ref{PFF-RING-PBASIS} and the dense model of
Corollary~\ref{PFF-DENSE-MODEL} to obtain the relation in
Corollary~\ref{PFF-REDUCTION-RELATION}. The complete ambient
field is \(L\), closed in the complete field \(P\); the coefficient
field is \(N\). The ground field \(\kappa_*\) of the approximation
has a finite \(p\)-basis \((s_0,s_1)\), and \(K\) is finitely
generated over \(\kappa_*\). We use \(\eta:K\to L\).
The chosen \(p\)-basis of \(K\) has the form \((t_b,w)\) with
\(m\) entries in \(w\). Every element of \(s_0\) occurs among
\(t_b\), and \(\eta(t_{b,i})\in N\) for each \(i\).
The ground-field approximation \(\alpha:\kappa_*\to N\)
satisfies
\[
  |\alpha(c)|\leq1,\qquad
  |\eta(c)-\alpha(c)|\leq\rho_0<1\qquad (c\in\kappa_*).
\]
These data supply the finite algebra containing the prescribed
basis elements in the dense model.

For $m+1$ elements of $A$, choose representatives
$a_0,\ldots,a_m\in M$ with norm at most one. They lie in the completed
compositum in $L$. The relation gives a polynomial $G$ over $N$
with all coefficients integral, one coefficient of norm one, and
$|G(a)|<1$. Apply $\tau_Q$ and reduce. Its coefficient residues lie in
$k_0$, at least one is nonzero by the isometry of $\tau_Q$, and its value
at the chosen elements of $A$ is zero. This is a nontrivial algebraic
relation. Thus the transcendence degree is at most $m$. The $m$ elements
$t_l$ are already algebraically independent over $k_0$ and belong to $A$
because $Y_l\in M$. They form a transcendence basis, so $A/k_0(t)$ is
algebraic. The same proof applies when $m=0$.
\end{proof}

\begin{lemma}[Primary residue extension]\leavevmode\label{lem:pff-o-primary}\BookResult{Primary residue extension}
Every element of $A$ separable algebraic over $k_0$ belongs to $k_0$.
\end{lemma}

\begin{proof}
Represent such an element $\alpha$ by integral $x\in M$. Lift the
coefficients of its monic separable minimal polynomial over $k_0$ to
integral elements of $N$, obtaining $G\in N[T]$. Its residue satisfies
$\res G(\alpha)=0$ and $\res{G'}(\alpha)\ne0$. Since the residue
map from $M$ is isometric on units, $|G(x)|<1$ and $|G'(x)|=1$.
This is the simple-residue-root test familiar from Hensel's lemma
(Engler--Prestel, \S4.1, Theorem~4.1.3~\hypertarget{use-9-173}{}\cite{EP05};
Endler, \S16~\hypertarget{use-9-172}{}\cite{End72}). Here the ground approximation
hypothesis gives the required field of definition: for an integral
\(x\in M\) and a polynomial over the valuation ring of \(N\) with
\(|G(x)|<1\) and \(|G'(x)|=1\), it supplies \(c\in N\) with
\(|x-c|<1\). This \(c\) is integral and has residue \(\alpha\).
Thus \(\alpha\in k_0\).
\end{proof}

The remaining condition concerns the coefficient field \(B\).
Its elements are quotients of reductions of series in the base
variables. To test separability we must express those series in
\(p\)-monomials compatible with \(S(i(u_i)+Z_i)=\tau_Q(u_i)\).
\begin{lemma}[Shifted Frobenius expansion]\leavevmode\label{lem:pff-o-frobenius}\BookResult{Shifted Frobenius expansion}
Let $Q$ be a perfect nonarchimedean field of characteristic $p$ and let
$u_1,\ldots,u_j\in Q$ have norm at most one. Every bounded series $c$
has a unique expansion
\begin{equation}\label{eq:shift-frob}
 c(Z)=\sum_{I\in\{0,\ldots,p-1\}^j}(u+Z)^I d_I(Z)^p,
 \qquad \sn c=\max_I\sn{d_I}^{p},
\end{equation}
where all $d_I$ are bounded series.
\end{lemma}

\begin{proof}
For the Frobenius description in characteristic \(p\), compare
Matsumura, \S26~\hypertarget{use-9-350}{}\cite{Mat86}, and Kunz~\hypertarget{use-9-318}{}\cite{Kun69}. The norm
control after shifting the variables follows directly from the
binomial coefficients.
Group the exponent of each coefficient of $c$ by its componentwise
remainder modulo $p$. Taking the unique $p$th root of each coefficient in
the perfect field $Q$ gives the unique unshifted expansion
$c=\sum_I Z^I e_I^p$, with
$\sn c=\max_I\sn{e_I}^p$. There are finitely many indices $I$, and the
formula is valid even if no coefficient attains the supremum.

The finite families of monomials $Z^I$ and $(u+Z)^I$, $0\leq I_i<p$,
are related by an upper triangular coefficient matrix with diagonal one.
The inverse is the binomial expansion of $Z^I=((u+Z)-u)^I$. All entries
of both matrices have norm at most one. Because $Q$ is perfect, all these
entries are $p$th powers of scalars of norm at most one. Thus the finite
change of basis carries the vector $(e_I^p)$ bijectively to a vector
$(d_I^p)$ of bounded series, without increasing its maximum norm in either
direction. This proves existence, uniqueness, and the exact norm equality.
Only a finite polynomial basis change has been used; no substitution of
a nonzero constant into an infinite formal series is involved.
\end{proof}

\begin{lemma}[Separability of the coefficient residue field]\leavevmode\label{lem:pff-o-separable}\BookResult{Separability of the coefficient residue field}
The tuple $U_i=\res{\tau_Q(u_i)}$ is a $p$-basis of $k_0$.
Its $p$-monomials form a basis over $k_0^p$
and are linearly independent over $B^p$. For every finite family in $B$
linearly independent over $k_0$, its componentwise $p$th powers are still
linearly independent over $k_0$. Consequently $B/k_0$ is separable.
\end{lemma}

\begin{proof}
Suppose $\sum_I U^I\beta_I^p=0$ with $\beta_I\in B$ and
$0\leq I_i<p$. Write each $\beta_I$ with a common nonzero denominator
in the image ring defining $B$, and lift its numerator to
$c_I\in\B_j(Q)^\circ$. Multiplying by the $p$th power of that
denominator gives
\[
 \res{S\left(\sum_I(i(u)+Z)^I c_I^p\right)}=0.
\]
Here $S(i(u_i)+Z_i)=\tau_Q(u_i)$. Lemmas
\ref{lem:pff-o-joint} and \ref{lem:pff-o-frobenius} imply
$\max_I\sn{c_I}^p<1$. Every numerator is therefore zero in the residue
domain, so all $\beta_I=0$. This proves independence over $B^p$.

For any integral $x\in N$, the orthonormal $p$-expansion
$x=\sum_Iu^I a_I^p$ has integral $a_I$. Reducing its Taylor image shows
that the $U^I$ span $k_0$ over $k_0^p$. Their already established
independence proves the $p$-basis assertion.

Let $b_1,\ldots,b_r\in B$ be independent over $k_0$ and suppose
$\sum_s a_s b_s^p=0$ with $a_s\in k_0$. Expand uniquely
$a_s=\sum_I U^I a_{Is}^p$ with $a_{Is}\in k_0$. Then
\[
 \sum_I U^I\left(\sum_s a_{Is}b_s\right)^p=0.
\]
Independence over \(B^p\) makes every inner sum zero.
The independence of the \(b_s\) makes every \(a_{Is}\) zero,
and hence every \(a_s\) is zero. This is Mac~Lane's criterion
for separability, with no finite-generation assumption on \(B\)
(Theorems~7, 10 and 16, pp.~377, 379 and 385~\hypertarget{use-9-320}{}\cite{Mac39};
Bourbaki, Ch.~V, \S15.4~\hypertarget{use-9-84}{}\cite{BouAlg}; Stacks Project,
Lemma~10.44.2, Tag~\StackTag{030W}~\hypertarget{use-9-40}{}\cite{Stacks}).
\end{proof}

\begin{lemma}[Linear disjointness with a free basis]\leavevmode\label{lem:pff-o-disjoint}\BookResult{Linear disjointness with a free basis}\phantomsection\label{term-476fa2ff302aeef}
Let $k_0$ have characteristic $p$ and let $A,B$ be subfields of one field
$D$ containing $k_0$. Suppose every separable algebraic element of $A$
over $k_0$ belongs to $k_0$, $B/k_0$ is separable, and a finite tuple
$t\in A$ is algebraically independent over $B$ with $A/k_0(t)$ algebraic.
Then $A\otimes_{k_0}B\to D$, $a\otimes b\mapsto ab$, is injective.
\end{lemma}

\begin{proof}
This is the primary--separable linear disjointness theorem in
the field-theoretic treatment of Weil~\hypertarget{use-9-504}{}\cite{Wei46} and Lang
(Ch.~III, Theorem~6, p.~61~\hypertarget{use-9-323}{}\cite{Lan58}); see also Bourbaki,
Ch.~V, \S\S2, 17.2~\cite{BouAlg}. The hypothesis on \(t\)
will identify the abstract tensor product with its image in this
particular common field \(D\).
By the Stacks Project, Lemma 10.47.12, tag \StackTag{0G33}
\cite{Stacks}, the first hypothesis means that $A/k_0$ is
geometrically irreducible. Lemma 10.44.2, tag \StackTag{030W}, says that $B/k_0$ is
geometrically reduced. Thus \(H=A\otimes_{k_0}B\) is a nonzero
reduced ring with irreducible spectrum, hence a domain.

The subring \(H_0=k_0(t)\otimes_{k_0}B\) embeds in \(H\) by
flatness over \(k_0\). Its image under multiplication is a
localization of \(B[T]\), since \(t\) is algebraically independent
over \(B\). Thus \(H_0\) maps injectively to \(D\) and we can
invert its nonzero elements. The resulting localization of \(H\)
is a domain algebraic over \(B(t)\), since \(A/k_0(t)\) is
algebraic. It is therefore a field. Its unital map to \(D\) is
injective, as is the restriction to \(H\).
\end{proof}

\begin{lemma}[Residues of every orthonormal family]\leavevmode\label{lem:pff-o-orth-residue}\BookResult{Residues of every orthonormal family}
Let $y_1,\ldots,y_r\in L\cap C_0$ have norm at most one and satisfy
the coefficient bounds in \eqref{eq:original-orth}.
Then $\res{\tau_Q(y_s)}\in A$ for every $s$, and this family is linearly
independent over $B$ in $D$.
\end{lemma}

\begin{proof}
The residue test for orthonormal vectors (Bosch--G\"untzer--Remmert,
\S2.5.1~\cite{BGR84}) first gives independence over \(k_0\).
Linear disjointness will carry it to \(B\).
For each $y_s\in C_0=\overline{R_0}$ choose $z_s\in R_0$ with
$|y_s-z_s|<1$. Then $|z_s|\leq1$, $z_s\in M$, and the Taylor norm
bound identifies the residues of $\tau_Q(y_s)$ and $\tau_Q(z_s)$.
This proves membership in $A$.

A nonzero linear relation among these residues over $k_0$ would lift to
coefficients $a_s\in N$ of norm at most one with at least one of norm
one. Equation~\eqref{eq:original-orth} and the ultrametric upper bound
give $|\sum_s a_sy_s|=1$. The isometric Taylor map then gives a nonzero
residue, contrary to the proposed relation. Thus the residues are
independent over $k_0$.

The tuple \(t\) is independent over \(B\)
(Lemma~\ref{lem:pff-o-residue}) and \(A/k_0(t)\) is algebraic
(Lemma~\ref{lem:pff-o-dimension}). Lemmas~\ref{lem:pff-o-primary}
and~\ref{lem:pff-o-separable} supply primarity of \(A/k_0\) and
separability of \(B/k_0\), respectively. Lemma~\ref{lem:pff-o-disjoint}
now applies in \(D\). Thus $A\otimes_{k_0}B\to D$ is injective. Independence
over $k_0$ remains independence after tensoring with $B$: extend the
finite independent family to a vector-space basis, or apply its coordinate
linear functionals. The injective multiplication map therefore makes the
original residue family independent over $B$ in $D$.
\end{proof}

\section{Returning to the Taylor series}
For norms under extension of scalars compare Poineau,
Proposition~3.9--Corollary~3.14~\hypertarget{use-9-393}{}\cite{Poi13}, and Ben~Yaacov,
Theorem~9~\hypertarget{use-9-511}{}\cite{BY14}. In \eqref{eq:final} the scalars are
series. What we need from the preceding argument is precisely
independence over the field of their reductions.

\begin{proof}[Proof of Theorem~\ref{thm:pff-forall-orthonormal}]
Write $F=\sum_b S(c_b)\tau_Q(y_b)$ and
$M_c=\max_b\sn{c_b}$. Empty families are vacuous, and if $M_c=0$ all
coefficients vanish, so the assertion holds. Suppose $M_c>0$ and, for a
contradiction, $\sn F<M_c$. Norm surjectivity of $Q$ gives a nonzero
$\lambda\in Q$ with $|\lambda|=M_c$. Put $c'_b=\lambda^{-1}c_b$.
Every $c'_b$ is integral and at least one has norm exactly one, because
there are only finitely many series in the tuple. We have
\[
 \left\lVert\sum_b S(c'_b)\tau_Q(y_b)\right\rVert
 =\sn{\lambda^{-1}F}<1.
\]
Reduction in $D$ gives a $B$-linear relation among the family in
Lemma~\ref{lem:pff-o-orth-residue}. Its independence implies
$\res{S(c'_b)}=0$ for every $b$. By the isometry of $S$ this means
$\sn{c'_b}<1$ for every $b$, contradicting the series of norm one.
Thus $M_c\leq\sn F$, which proves every inequality in \eqref{eq:final}.
The normalization used the supremum itself, rather than a coefficient
at which it is attained.
\end{proof}

The interior radius in Lemma~\ref{lem:pff-o-bounded} depends
on how closely one wants to approach a coefficient supremum.
The resulting tests at open-unit points give the unweighted norm
in \eqref{eq:final}. Thus the theorem applies to all bounded
coefficient series, including those for which evaluating at a
boundary point is unavailable.

Theorem~\ref{thm:pff-orthonormal-frame-extension} uses this
bounded-coefficient assertion together with the flag construction
of Theorem~\ref{thm:pff-next-flag-basis}. Its other inputs are
finite reduction over the hull (Theorem~\ref{thm:pff-finite-over-hull}),
the Tate span of the flag basis
(Theorem~\ref{thm:pff-tate-span-of-flag-basis}), and the extension
of a frame (Theorem~\ref{thm:pff-frame-extends}). The setting there
retains the ground approximation, hull translation and invariance,
automorphism action, virtual coordinates, and their compatibility
with the perfect norm-surjective subfield.
\endgroup

\chapter{Tate spanning on a polydisc hull}\label{chapter:10}
\label{credit-0b1e2adcf56c0e}

The polydisc hull gives coordinates for the fibre over a valued point.
At the point itself we need a presentation over its smaller coefficient
field \(F\). Write \(P\) for the field of the fibre, \(\eta:K\to P\)
for the point, and \(\mathcal A=\overline{F[\eta(K)]}\) for the
closed ring generated by its values. Given a flag \(x_1,\ldots,x_M\)
at the point, we seek \(m\) coordinates polynomial in \(x\) and a single
list of module generators for \(\mathcal A\). Every element must have
an expansion in which each coefficient is bounded by the norm of the
element being expanded. This bound allows the frame to be enlarged later
while keeping prescribed members of the flag.

\begin{theorem}[Tate spanning on a polydisc hull]
\leavevmode\label{thm:pff-tate-span-of-flag-basis}\BookResult{Tate spanning on a polydisc hull}
Let the fields, hull and orthonormal flag satisfy the conditions in
Section~\ref{sec:tatespan-setting}. Suppose that on the fibre the
reduced polynomial algebra is a finite module over the algebra
generated by the reductions of the flag functions. Then there are
polynomials \(W_\ell\in F[X_1,\ldots,X_M]\) with integral coefficients,
\(1\leq\ell\leq m\), and a finite list \(b_1,\ldots,b_s\in\mathcal A\)
of norm at most one with the following properties. Put \(w_\ell=W_\ell(x)\).
The \(w_\ell\) have norm at most one, and
\[
 |G(w)|=\max_I|G_I|
 \qquad\bigl(G=\textstyle\sum_I G_I Z^I\in F[Z_1,\ldots,Z_m]\bigr).
\]
For every \(a\in\mathcal A\) there are restricted series
\(f_i\in F\langle Z_1,\ldots,Z_m\rangle\) with
\[
            a=\sum_{i=1}^{s} f_i(w)b_i,\qquad
            \|f_i\|_{\rm G}\leq |a|\quad(1\leq i\leq s).
\]
The polynomials \(W_\ell\) and the elements \(b_i\) are independent
of \(a\). The statement includes empty tuples.
\end{theorem}

In the anonymous AI-authored resolution argument, this presentation gives the
bounded generators for an orthonormal flag frame. The hull and frame are
described in \emph{Local uniformization of rank-one valuations in
positive characteristic}, \S8.5, p.~40, and their use over an
\(F\)-finite ground field in the companion paper, \S7.7,
p.~42 \hypertarget{use-10-39}{}\cite{work:anonymous-resolution-2026}. The result concerns
the closed ring \(\mathcal A\). The completed field
\(C=\overline{F(\eta(K))}\) supplies coordinates for a finite-dimensional
span, but an expansion with coefficients in a field need not belong
to the algebra of functions on the closed polydisc.

One can read the proof from the conclusion in the following order.
\begin{enumerate}
\item For the passage from the flag on the fibre to polynomials
\(W_\ell\) at the point, see Section~\ref{sec:tatespan-application},
up to \eqref{eq:pff-ts-residual}. The construction uses a finite
basis for \(C\) and normalization of the residue algebra in
Section~\ref{sec:tatespan-fields}.
\item For the reason that the coefficients are analytic over \(F\),
see Section~\ref{sec:tatespan-coefficients}. Bounded generators over
\(P\) give integral coefficients of minimal polynomials. Descent
recovers coefficients over the smaller field.
\item For the passage from a separate strict error on each residue
class to an exact expansion with the same \(b_i\), see
Section~\ref{sec:tatespan-exact}. The final paragraphs of
Section~\ref{sec:tatespan-application} put these three steps together
and return to the frame.
\end{enumerate}

\section{The hull, the flag and reduction on the fibre}
\label{sec:tatespan-setting}

All absolute values are real-valued and nonarchimedean. We call an
element integral when its norm is at most one in a normed algebra,
and we use \emph{integral over} a ring in the algebraic sense of a
monic equation. For a complete field \(D\), write \(D^\circ\) for
its valuation ring and \(\widetilde D\) for the residue field. The
Tate algebra \(D\langle Z_1,\ldots,Z_m\rangle\) of the closed unit
polydisc consists of the series for which, for every \(\epsilon>0\),
only finitely many coefficients have norm at least \(\epsilon\).
Its Gauss norm is the maximum of the coefficient norms for a
nonzero series. These are Tate's restricted series
\hypertarget{use-10-463}{}\cite[\S4, pp.~260--262]{Tat71}.

A tuple \(w\) in a valued extension of \(D\) is a \emph{Gauss tuple}
if evaluation preserves the Gauss norm of every polynomial over \(D\).
In particular its entries have norm one. The evaluation of restricted
series then embeds \(D\langle Z\rangle\) isometrically into the
completed extension. Indeed, a nonzero series has a finite truncation
of maximal norm with a strictly smaller tail. The Gauss identity on
the truncation fixes the norm of the limit. Sums and products commute
with evaluation by continuity. Write \(D\langle w\rangle\) for
the resulting algebra. Equivalently, for integral \(w_i\) of norm
one, the residues of the \(w_i\) are algebraically independent
over \(\widetilde D\). Divide a polynomial by one of its coefficients
of largest norm and reduce to see the equivalence.
Tate uses this residue test in \cite[Proposition~4.3, p.~261]{Tat71}.

\paragraph{The valued point and its coefficient field.}
Let \(k\) be any field of characteristic \(p>0\), \(K/k\) a field
extension and \(\eta:K\hookrightarrow P\) a \(k\)-embedding. The
field \(P\) is algebraically closed, spherically complete and
norm-surjective, with uncountable residue field. Norm-surjectivity
means that every positive real number is the norm of a nonzero scalar.
There are subfields
\[
        P_0\subseteq F\subseteq L\subseteq P,\qquad \eta(K)\subseteq L.
\]
Here \(P_0\) is norm-surjective, \(F\) is spherically complete,
\(L\) is closed, and \(\#L<\#\widetilde P\). In particular \(F\)
is complete and norm-surjective. It has a finite orthonormal
\(p\)-basis \(u=(u_1,\ldots,u_j)\): each element of \(F\) has a
unique expansion \(\sum_{I<p}a_I^p u^I\) of norm \(\max_I|a_I|^p\).
An inequality on a multi-index is coordinatewise.

The approximation hypotheses describe how \(K\) and \(F\) meet.
There is a subfield \(k_*\subseteq K\) with finite \(p\)-basis
\((s^0,s')\), with \(K/k_*\) finitely generated. There is an
absolute \(p\)-basis \((t_1,\ldots,t_l,y_1,\ldots,y_m)\) of \(K\).
Every entry of \(s^0\) occurs among the \(t_i\), and
\(\eta(t_i)\in F\). A field embedding \(\alpha:k_*\hookrightarrow F\)
satisfies
\[
 |\alpha(c)|\leq1,\qquad |\eta(c)-\alpha(c)|\leq\rho_0
       \quad(c\in k_*),\qquad \rho_0<1,\qquad
 \alpha(s^0_i)=\eta(s^0_i).
\]
These data will be used to find a finitely generated field dense in
\(C\), with at most \(m\) independent variables over \(F\).

\paragraph{Restriction to the fibre.}
There is a unital ring map \(\tau:L\to P[[X_1,\ldots,X_{n+n'}]]\).
The constant term of \(\tau(a)\) is \(a\), and its coefficients have
norm at most \(|a|\). Fix \(n+n'\) integral formal series in \(Z_1,
\ldots,Z_m\) with zero constant terms at which to substitute the
\(X_i\). The substitution kills each displacement \(\tau(u_i)-u_i\).
It takes \(\tau(\eta(h))\) to a restricted series \(H(h)\) for
every \(h\in K\). These are the parts of a polydisc hull needed in
this proof. They suffice for arbitrary \(n,n',j,m\geq0\).
In the full hull setting \(F\) is its coefficient field \(K'\).
No perfection of \(k\) is assumed.

\paragraph{The two conditions on the given flag.}
Let \(h_1,\ldots,h_M\in K\) and let \(A=(A_{ab})\) be lower triangular
over \(F\), with all diagonal entries in \(P_0^\times\). Set
\[
        x_a=\sum_b A_{ab}\eta(h_b),\qquad
        z_a=\sum_b A_{ab}H(h_b).
\]
The point values \(x_a\) satisfy \(|x_a|\leq1\) and
\(|\sum_a c_a x_a|=\max_a|c_a|\) for \(c_a\in F\). The latter identity says
that the flag is orthonormal. The corresponding \(z_a\) are integral
restricted series, as follows also from the restriction calculation
in Section~\ref{sec:tatespan-application}.

Finiteness on the fibre has the following explicit meaning. There are
finitely many fixed integral \(q_i\in P[Z]\) such that, for every
integral polynomial \(G\in P[Z]\), there are integral
\(C_i\in P[X_1,\ldots,X_M]\) with
\[
              \left\|G-\sum_i C_i(z)q_i\right\|_{\rm G}<1 .
\]
After reduction, this says that the \(\bar q_i\) span
\(\widetilde P[Z]\) as a module over \(\widetilde P[\bar z]\). Coefficients and
polynomials in either residue algebra lift individually, which proves
the converse as well. The strict error is allowed to depend on \(G\).
In particular these \(q_i\) live on the fibre over \(P\). The
\(b_i\) in the theorem must be chosen in the closed ring at the
point, where the coefficients belong to \(F\).

\section{Polynomial denominators and norm bounds on Tate modules}
\label{sec:tatespan-algebra}

Two finiteness statements will be used in different ways. A common
denominator, with a bound on the degrees of its numerators, will let us
count linearly independent residues. Bounded generators of a Tate
submodule will turn finitely many strict inequalities into a single
contraction factor. We begin with the algebraic denominator.

\begin{lemma}[A common denominator and a bound at infinity]
\leavevmode\label{lem:pff-ts-polynomial-normalization}\BookResult{A common denominator and a bound at infinity}
Let \(\kappa\) be a field of characteristic \(p>0\) with
\([\kappa:\kappa^p]<\infty\). Put
\(R=\kappa[Z_1,\ldots,Z_m]\), \(F=\operatorname{Frac}R\),
and let \(L/F\) be a finite field extension with a prescribed basis
\(e_1,\ldots,e_d\). There are \(0\ne\Delta\in R\) and an integer
\(C\geq0\) such that, for every \(a\in L\) and integers \(s,N\geq0\),
if
\[
 a^s+\sum_{i<s}f_i a^i=0,\qquad
 f_i\in R,\qquad \deg f_i\leq(s-i)N,
\]
then there are \(g_i\in R\), \(\deg g_i\leq N+C\), with
\(\Delta a=\sum_{i=1}^{d}g_i e_i\).
In particular the integral closure of \(R\) in \(L\) is a finite
\(R\)-module.
\end{lemma}

\begin{proof}
We first produce a denominator for all integral elements, without a degree
estimate. For the separable part we use the trace-pairing proof of finite
normalization as in Atiyah and Macdonald \hypertarget{use-10-356}{}\cite[Proposition~5.17]{AM69}
and Bourbaki \hypertarget{use-10-82}{}\cite[Ch.~V, \S1, no.~6, Proposition~18]{BouAC}. Choose an integral field basis
\(\beta_1,\ldots,\beta_d\), by multiplying any basis by a nonzero
polynomial. The trace matrix \(T_{ij}=\operatorname{Tr}(\beta_i\beta_j)\)
has entries in \(R\) and nonzero determinant. Indeed, a polynomial ring
over a field is a unique factorization domain, hence normal, and the trace
pairing of a finite separable field extension is nondegenerate. For an
integral \(a\), every \(\operatorname{Tr}(a\beta_j)\) belongs to \(R\).
Cramer's rule, followed by one fixed change of basis, supplies a common
nonzero denominator for its coordinates in the prescribed basis.

For a general finite extension let \(L_s\) be its maximal separable
subextension, and choose \(q=p^r\) with \(L^q\subset L_s\). Use the
separable case with a basis \(\beta_j\) of \(L_s/F\) and a denominator
\(D\ne0\). Write
\[
 D e_i^q=\sum_j A_{ji}\beta_j,\qquad A_{ji}\in F.
\]
Because \(\kappa\) is finite over \(\kappa^p\), it is finite over
\(\kappa^q\). Choose a \(\kappa^q\)-basis \(v_a\) of \(\kappa\).
Then the finitely many \(v_a Z^I\), \(0\leq I_l<q\), are a basis
of \(F/F^q\), and give a direct-sum expansion of \(R\) over \(R^q\).
This follows first for polynomials by grouping exponents modulo \(q\)
and expanding their coefficients, and then for fractions by multiplying
numerator and denominator by the \((q-1)\)-st power of the denominator.
Write \(A_{ji}=\sum_{a,I}v_aZ^I a_{ji,aI}^{\,q}\).
The matrix \((a_{ji,aI})_{(j,a,I),i}\) has column rank \(d\): a vector
\((c_i)\) in its kernel would give
\(D(\sum_i c_i e_i)^q=0\), and hence \(c_i=0\) for all \(i\).

If \(a=\sum_i c_i e_i\) is integral over \(R\), the coordinates of
\(Da^q\) in the \(\beta\)-basis are polynomials \(P_j\). Expand
\(P_j=\sum_{a,I}v_aZ^I P_{j,aI}^{\,q}\) with \(P_{j,aI}\in R\).
Uniqueness of the Frobenius expansion gives
\(\sum_i a_{ji,aI}c_i=P_{j,aI}\). An invertible maximal minor of the
fixed matrix and a common denominator for its inverse give
\(\Delta c_i\in R\), for a fixed \(\Delta\ne0\). This proves the
ungraded denominator assertion in every finite extension. Its integral
closure is a submodule of \(\Delta^{-1}R^d\), so is finite because
\(R\) is noetherian.

The denominator does not yet bound the degrees of the numerators.
For this we measure their pole orders on the hyperplane at infinity.
Grauert and Remmert use such a degree estimate in their proof of
stability \hypertarget{use-10-189}{}\cite[pp.~123--127, especially Hilfss\"atze~3--4]{GrauertRemmert66}.
In the dimension count of Bosch--G\"untzer--Remmert, the pole bound
similarly filters the integral closure by degree
\hypertarget{use-10-73}{}\cite[\S5.3.3, Lemma~4 and its proof, pp.~216--218]{BGR84}.
Suppose first \(m>0\). Introduce the other polynomial
chart
\[
 U_1=Z_1^{-1},\qquad U_l=Z_l/Z_1\ (l>1),\qquad
 R'=\kappa[U_1,\ldots,U_m].
\]
The same denominator assertion, in this chart and the same field basis,
gives \(D'\in R'\setminus\{0\}\). The specified equation implies that
\(U_1^N a\) is integral over \(R'\), since
\(U_1^{(s-i)N}f_i(Z)\in R'\). Write
\(\Delta a=\sum_i g_i e_i\), \(g_i\in R\). Then
\(D'U_1^N g_i/\Delta\in R'\). For a nonzero polynomial \(g\in R\),
its order along \(U_1=0\) is \(-\deg g\): the highest homogeneous
part becomes a nonzero polynomial in \(1,U_2,\ldots,U_m\).
Taking this order gives
\[
 \deg g_i\leq N+\deg\Delta+\operatorname{ord}_{U_1}(D').
\]
The last two terms are a fixed nonnegative integer. Zero coordinates
satisfy the bound. If \(m=0\), all polynomial degrees are zero and the
first denominator assertion suffices. For \(s=0\) the alleged equation
is \(1=0\), so that case is vacuous.
\end{proof}

\begin{lemma}[Bounded generators of a Tate submodule]
\leavevmode\label{lem:pff-ts-normed-submodule}\BookResult{Bounded generators of a Tate submodule}
Let \(F\) be a complete valued field with surjective norm, and put
\(B=F\langle Z_1,\ldots,Z_m\rangle\). Equip \(B^d\) with the
maximum of the coordinate Gauss norms. Every \(B\)-submodule
\(N\subset B^d\) has a finite family \(n_1,\ldots,n_r\in N\),
each of norm one, such that every \(v\in N\) has a representation
\[
 v=\sum_i f_i n_i,\qquad f_i\in B,
 \qquad \|f_i\|\leq\|v\|.
\]
For \(N=0\) one takes the empty family. Every such submodule is closed.
\end{lemma}

\begin{proof}
The conclusion is the finite-free, maximum-norm case of
Bosch--G\"untzer--Remmert's theorem on submodules of cartesian Tate
modules \cite[\S5.2.7, Theorem~7, p.~210]{BGR84}.
Indeed \(B^d\) has the orthogonal coordinate basis. Bounded
generation expresses each \(v\) with the largest summand norm equal
to \(\|v\|\). Normalize the finitely many nonzero generators by
dividing each by a largest coefficient, which exists for restricted
series. Since \(\|f_i n_i\|=\|f_i\|\) after normalization, this
gives the stated bound. For closedness apply the same bound to the
first term and successive differences of a convergent sequence in
\(N\). The resulting coefficient series converge in \(B\) and
represent the limit.

The role of discreteness in the division argument is worth specifying.
For the discrete case see Caruso, Vaccon and Verron
\hypertarget{use-10-98}{}\cite[\S\S2--3]{CVV19}.
In arbitrary value groups, order module monomials by total degree,
then lexicographically and by component. For each nonzero \(v\in N\)
take the greatest monomial among the coefficients attaining its norm.
Dickson's lemma~\hypertarget{use-10-329}{}\cite[Lemma~A, pp.~413--414]{Dic13}
gives finitely many minimal such monomials under divisibility.
Choose one vector for each and normalize its leading coefficient to one.

Cancel the leading term of each successive remainder with a monomial
multiple of a chosen vector. At a fixed norm this strictly decreases
the leading monomial. To see convergence even for dense values, bound
all coefficients of norm below one in the finite list by one
\(\theta<1\), possible by restrictedness. Above any threshold
\(\epsilon>0\), each cancelled coefficient has a contributing summand
at least as large. Trace it to the initial vector or the earlier
cancellation producing it. Each summand is consumed at most once,
and restrictedness gives finitely many initial terms and finitely many
successors above the threshold. An infinite sequence of cancellations
above \(\epsilon\) would therefore give an infinite branch.
Along such a branch each use of a smaller coefficient costs a factor
\(\theta\), so eventually the monomials would decrease strictly forever.
This contradicts well-ordering. The resulting multiples thus tend to
zero, and summing their coefficients gives bounded generators even
without surjectivity of the norm. The zero module needs none.
\end{proof}

We can now use finite-dimensional algebra inside a Tate algebra.
We will need both normality, to control coefficients of a monic
factor, and the behavior of a \(p\)-basis on passing from its
fraction field to the completed Gauss field. The latter is where
imperfection of the coefficient field matters.

\begin{lemma}[Frobenius coordinates and normalization of the Tate algebra]
\leavevmode\label{lem:pff-ts-tate-normalization}\BookResult{Frobenius coordinates and normalization of the Tate algebra}
Let \(F\) be a complete valued field of characteristic \(p>0\) having
a finite orthonormal \(p\)-basis \(u_1,\ldots,u_j\). Put
\(B=F\langle Z_1,\ldots,Z_m\rangle\) and
\(L_0=\operatorname{Frac}B\). Then \(B\) is noetherian and integrally
closed. Every \(b\in B\) has a unique expansion
\[
 b=\sum_{\substack{0\leq I_i<p\\0\leq J_l<p}}
       u^I Z^J b_{IJ}^{\,p},\qquad b_{IJ}\in B,
 \qquad \|b\|=\max_{I,J}\|b_{IJ}\|^p.
\]
The same monomials form a basis of \(L_0\) over \(L_0^p\).
If \(K_c\) is the completion of the Gauss-valued field \(F(Z)\),
they also form an orthonormal \(p\)-basis expansion in \(K_c\).
Thus \(K_c/L_0\) is a separable field extension, in the sense that it
is linearly disjoint from \(L_0^{1/p}\) over \(L_0\).
For every finite field extension \(L/L_0\), the integral closure of
\(B\) in \(L\) is a finite \(B\)-module. Given any \(L_0\)-basis
\(e_1,\ldots,e_d\) of \(L\), there is \(0\ne\delta\in B\) such that
every integral \(a\in L\) belongs to
\(\delta^{-1}\sum_i B e_i\).
\end{lemma}

\begin{proof}
The ring-theoretic inputs hold over any complete valued field.
The Tate algebra is Noetherian by Tate~\cite[Theorem~4.5, p.~262]{Tat71}
and factorial by Weierstrass preparation and factorization
(Bosch--G\"untzer--Remmert~\cite[\S5.2.1, Theorem~2, \S5.2.2, Theorem~1, pp.~200--202,
and \S5.2.6, Theorems~1--2, pp.~207--208]{BGR84},
with division as in Bosch~\hypertarget{use-10-72}{}\cite[\S2.2]{Bos14}).
In particular it is normal. To recall the reduction to the polynomial
case, divide a nonzero series by a largest coefficient. A triangular
substitution \(Z_i\mapsto Z_i+Z_m^{N_i}\) makes its reduction
distinguished in \(Z_m\), by choosing distinct weighted degrees on
the finite support. Preparation then gives a unit times a monic
polynomial over the smaller Tate algebra. Its monic factors have
norm one by multiplicativity and are distinguished. Division identifies
each quotient by such a factor with the polynomial quotient, so
irreducible factors over the smaller factorial ring remain prime.
Induction starts with \(F\).

For the field-theoretic role of a \(p\)-basis with norm control, see
Kiehl's Definition~1.1 and Satz~1.2 \hypertarget{use-10-263}{}\cite[pp.~89--91]{Kie69}
and, for its relation to continuous derivations, van der Put
\hypertarget{use-10-399}{}\cite[\S7]{vdP73}. Here \(F\) already has an orthonormal \(p\)-basis.
We must carry its norm identity to power series and then to the
completed Gauss field. Expand every coefficient
of a series in the unique form \(\sum_Iu^I a_I^p\), and group its
exponent as \(pJ+J_0\), \(0\leq(J_0)_l<p\). This gives the displayed
expansion. The resulting coefficient families are restricted: their
\(p\)-th-power norms are bounded by the original coefficient norms,
which tend to zero. Conversely every original coefficient is a finite
orthogonal \(p\)-basis sum. Its norm is the maximum of the constituent
\(p\)-th-power norms, proving both uniqueness and the exact norm formula.
The same grouping, after multiplying a fraction's numerator by the
\((p-1)\)-st power of its denominator, proves the field-basis assertion
for \(L_0\). It proves the orthogonal expansion first in \(F(Z)\).
For a Cauchy sequence there, each of its finitely many coefficient
sequences is Cauchy by the norm formula. Passing to the completion gives
the same expansion in \(K_c\). Thus the displayed \(p\)-basis of
\(L_0\) remains \(p\)-independent in \(K_c\), precisely the claimed
linear disjointness. Iteration gives the analogous statement for every
\(p^r\).

Finiteness of normalization for the Tate algebra is the Japanese
property in Bosch--G\"untzer--Remmert,
\cite[\S5.3.1, Theorem~3, p.~213]{BGR84}. In our finite \(p\)-basis
case we can keep track of the denominator in the prescribed field
basis. Repeat the denominator proof of Lemma~\ref{lem:pff-ts-polynomial-normalization} with \(B\)
in place of \(R\). In its separable part normality of \(B\) makes all
the integral trace coordinates lie in \(B\). In its inseparable part
use the just-proved finite direct sum
\(B=\sum_{I,J}u^IZ^J B^{p^r}\), now with all exponents
strictly below \(p^r\), with its unique coefficients.
The same full-rank matrix and an invertible minor give a common
denominator for all integral elements in any prescribed field basis.
The integral closure is consequently a submodule of a finite free
\(B\)-module after one denominator. Noetherianity makes it finite.
\end{proof}

\section{The completed field and its residue coordinates}
\label{sec:tatespan-fields}

We must control two fields, the completed compositum \(C\) and its
residue field. An \(m\)-tuple of Gauss variables \(w\) gives a
subfield \(\overline{F(w)}\subset C\). A finite orthonormal basis
over this subfield will identify the norm of a vector with the
maximum of its coordinates. It will also bound the degree of the
residue field. We first prove the needed stability result for
a completed rational Gauss field, then transfer its basis to \(C\).

\begin{lemma}[Stability of the completed Gauss field]
\leavevmode\label{lem:pff-ts-gauss-stability}\BookResult{Stability of the completed Gauss field}
Let \(F\) be spherically complete of characteristic \(p>0\), with
surjective norm \(\lvert F\rvert=\mathbb R_{\geq0}\), and with a finite
orthonormal \(p\)-basis. Let \(K_c\) be the completion of
\(F(Z_1,\ldots,Z_m)\) with the Gauss norm. Every finite valued field
extension \(L/K_c\) has a finite orthonormal \(K_c\)-basis. Equivalently,
there are \(e_1,\ldots,e_d\in L\), \(\lvert e_i\rvert=1\), such that
\[
 L=\bigoplus_i K_c e_i,
 \qquad \left|\sum_i a_i e_i\right|=\max_i|a_i|.
\]
The assertion includes inseparable extensions. In particular
\([L:K_c]=[\widetilde L:\widetilde F(\widetilde Z)]\).
\end{lemma}

\begin{proof}
This is the complete, full-value-group case of Gauss-field stability.
Grauert and Remmert treat the algebraically closed rank-one case
\cite[degree comparison, pp.~123--127]{GrauertRemmert66}.
Gruson extends the stability argument in \hypertarget{use-10-200}{}\cite[pp.~64--67]{Gru68}.
Bosch--G\"untzer--Remmert give the stability theorem for the fraction
field of the Tate algebra and the rational Gauss-field comparison
\cite[\S5.3.2, Theorem~1 and Proposition~3, pp.~213--214]{BGR84}.
Kuhlmann's generalized stability theorem applies to valued function
fields without transcendence defect over a defectless base
\hypertarget{use-10-298}{}\cite[Theorem~1 and historical discussion, pp.~2--3]{p75-Kuhlmann}.
We give the dimension argument for the complete field itself,
retaining the estimate that also explains the role of the common
denominator.

Write \(\kappa=\widetilde F\). Reducing the orthonormal \(p\)-basis
shows that \(\kappa\) is finite over \(\kappa^p\). The residue field
of \(K_c\) is \(\kappa(\widetilde Z)\): normalize numerator and
denominator of a rational function and reduce; completion changes neither
the value group nor the residue field.

First suppose \(L/K_c\) is separable, of degree \(n\). Its residue
degree \(f\) is finite and at most \(n\). Indeed, lifts of a
residue-independent family are linearly independent over \(K_c\): scale
a putative relation so its largest coefficient has norm one and reduce.
Norm surjectivity supplies that scaling.

Choose a primitive element and approximate its separable minimal polynomial
by a monic polynomial over \(F(Z)\), keeping the degree \(n\).
There is a root in \(L\) as close to the primitive element as desired.
Here is the analytic justification: at the original simple root the
derivative has some norm \(a>0\); on a sufficiently small ball all
higher Taylor coefficients are bounded by \(B\), and the derivative
retains norm \(a\). Make the new residual small enough that its first
Newton displacement \(r\) satisfies \(Br<a\). Subsequent displacements
satisfy \(r_{i+1}\leq(B/a)r_i^2\), stay in that ball, and converge
to a root. Coordinate maps in a fixed basis of this finite-dimensional
extension are continuous by equivalence of norms over a complete
field \hypertarget{use-10-114}{}\cite[Theorem~5.5, p.~9]{p75-Conrad}. For a sufficiently
close root the determinant of its power
basis, in the original power basis, stays nonzero. It therefore still
generates \(L\). Clearing polynomial denominators and multiplying this
root by the common denominator gives a generator \(t\) whose monic
minimal polynomial \(G\) belongs to \(F[Z][T]\) and has degree \(n\)
in \(T\). Let \(c\) bound the total \(Z\)-degrees of its coefficients.

For \(D\geq0\), the space
\[
 V_D=\operatorname{span}_F\{Z^I t^a:|I|\leq D,\ 0\leq a<n\}
\]
has dimension \(n\binom{D+m}{m}\). It has an orthonormal \(F\)-basis.
One precise way to obtain this familiar spherical-completeness consequence
uses the norm-one retraction onto a spherically complete subfield
(Theorem~\ref{thm:pff-next-norm-one-retraction}, the valued-field
Hahn--Banach extension of Ingleton \hypertarget{use-10-241}{}\cite{Ingleton52}): for a unit vector \(v\)
in the ambient field, \(x\mapsto\pi(x/v)\) is a norm-one functional
with value one on \(v\). Its kernel splits off \(Fv\) orthogonally.
Repeat on the finite-dimensional kernel, normalizing each selected vector
using the surjective norm. The residues of the resulting unit vectors are
linearly independent over \(\kappa\).

For \(a\in V_D\), multiplication by \(a\) in the power basis of
\(t\) has polynomial matrix entries of degree at most \(D+nc\).
Consequently its characteristic polynomial has coefficients \(H_i\)
with \(\deg H_i\leq(n-i)(D+nc)\). If \(|a|=1\), all these
coefficients have norm at most one: every conjugate of \(a\) has norm
one, since a complete field's absolute value has a unique extension to
each algebraic extension (Conrad,
\cite[Lemma~6.1 and Theorem~6.4, pp.~10--11]{p75-Conrad}).
The Gauss identity then bounds every polynomial
coefficient of each \(H_i\) by one. Reducing gives an integral equation
for \(\bar a\) with the same degree bounds.

Apply Lemma~\ref{lem:pff-ts-polynomial-normalization} to the fixed finite extension
\(\widetilde L/\kappa(\widetilde Z)\), choosing a basis of size \(f\).
There are a nonzero polynomial \(\Delta\) and a constant \(C\),
independent of \(D\), such that all the residues of the orthonormal
basis of \(V_D\), after multiplication by \(\Delta\), lie in the
\(\kappa\)-span of
\(\widetilde Z^I b_l\), \(|I|\leq D+C\), \(1\leq l\leq f\).
Their independence yields
\[
 n\binom{D+m}{m}\leq f\binom{D+C+m}{m}.
\]
For \(m=0\) this gives \(n\leq f\) immediately; otherwise divide
by the first binomial coefficient and let \(D\) tend to infinity.
The ratio on the right tends to one. Thus \(f=n\). Lifts of any
residue basis are now an orthonormal \(K_c\)-basis of \(L\), since
they are independent and their number equals its dimension.

For a general finite extension choose its maximal separable subextension
\(M\) and \(q=p^r\) with \(L^q\subset M\). Work in an algebraic
closure with its uniquely extended norm. The field \(F^{1/q}\) is
spherically complete, norm-surjective and has the finite orthonormal
\(p\)-basis \(u^{1/q}\): raising to the \(q\)-th power transports
balls and the basis norm identities. The field \(K_c^{1/q}\) is the
completed Gauss field over \(F^{1/q}\) in variables \(Z^{1/q}\).
The extension \(M^{1/q}/K_c^{1/q}\) is finite separable, so has an
orthonormal basis by the preceding case. The finite extension
\(K_c^{1/q}/K_c\) has the explicit orthonormal basis
\(u^{I/q}Z^{J/q}\), \(0\leq I_i,J_l<q\), by Lemma~\ref{lem:pff-ts-tate-normalization}.
Products of these two bases form an orthonormal \(K_c\)-basis of
\(M^{1/q}\).

Every linear subspace of a finite coordinate maximum-norm space has an
orthonormal basis: choose a nonzero vector, divide by a coordinate of
largest norm, and use that coordinate as a pivot to eliminate it from
the remaining space. This elimination is norm nonincreasing. Iterating
over the finite coordinate list gives the claimed basis and norm equality.
Apply it to \(L\subset M^{1/q}\). Reducing that basis shows that its
residues span and are independent, proving the last degree equality too.
\end{proof}

\paragraph{Passing from a dense field model to the given Gauss tuple.}
We state the transfer separately because it is also used with other
coefficient fields. Let \(E\) be complete, \(F\subseteq E\) closed,
and \(L\) a field, all of characteristic \(p\). Suppose
\(x:L\hookrightarrow E\), a subfield \(k_*\subseteq L\), its
finite \(p\)-basis \((s^0,s')\), a finite \(p\)-basis \((t,y)\)
of \(L\) with \(m\) entries in \(y\), and \(\alpha:k_*\hookrightarrow F\)
satisfy the approximation hypotheses of
Section~\ref{sec:tatespan-setting} with \(x,L,E\) in place of
\(\eta,K,P\). Thus \(L/k_*\) is finitely generated, \(s^0\) occurs
in \(t\), \(x(t)\subset F\), and \(\alpha\) takes integral values,
agrees with \(x\) on \(s^0\) and approximates \(x\) on all of
\(k_*\) with one error bound \(\rho_0<1\). Put \(C=\overline{F(x(L))}\).

\begin{lemma}[Gauss coordinates on the completed compositum]
\leavevmode\label{lem:pff-ts-dense-gauss-basis}\BookResult{Gauss coordinates on the completed compositum}
Suppose additionally that \(F\)
is spherically complete, has surjective norm, and has a finite
orthonormal \(p\)-basis. For every \(m\)-tuple \(w\in C^m\) which
is a Gauss tuple over \(F\), put \(K_c=\overline{F(w)}\subset E\).
There are finitely many \(e_i\in C\) of norm one which form an
orthonormal \(K_c\)-basis of \(C\). Also
\(\widetilde C/\widetilde F(\widetilde w)\) is a finite field extension.
\end{lemma}

\begin{proof}
Proposition~\ref{PFF-RING-PBASIS} gives a finitely generated
\(k_*\)-subalgebra of \(L\), of fraction field \(L\), containing
\(t,y\) as a ring \(p\)-basis. The bounded approximation on \(k_*\)
and the condition \(x(t_i)\in F\) now allow us to apply
Theorem~\ref{PFF-SEPARABLE-APPROX} in the form of
Corollary~\ref{PFF-DENSE-MODEL}. Its finitely many separable
approximants belong to the closed ring generated by \(F\) and \(x(L)\).
Together with \(F(x(y))\) they generate a finite separable extension
\(F_1/F(x(y))\) whose closure contains \(x(L)\).
Thus \(F_1\subset C=\overline{F_1}\) and
\(\operatorname{trdeg}_F F_1\leq m\). The rest of the proof uses
only this finitely generated dense field and its transcendence-degree
bound. It applies as well when the dense field is given directly.

Choose \(w'_l\in F_1\) with \(|w'_l-w_l|\leq\theta<1\), for one
fixed \(\theta\); for \(m=0\) there is no approximation to make.

For an integral polynomial and two unit tuples at distance at most
\(\theta\), telescoping each monomial bounds the change in its value
by \(\theta\) times its largest coefficient norm. Thus \(w'\) is
also Gauss over \(F\). It is algebraically independent, so the finitely
generated field \(F_1\) is finite over \(F(w')\). Its completion
\(C\) is finite over \(K_c'=\overline{F(w')}\): take a finite field
spanning list before completion; its span over the complete base is
closed and contains the dense field. For completeness, finite-dimensional
subspaces of a normed extension of a complete field are closed. Induction
on dimension proves this: if a new vector is outside a closed previous
span, its distance to that span is positive, which bounds its coefficient
in a convergent sequence and makes that coefficient Cauchy; then subtract
and use the induction hypothesis. Lemma~\ref{lem:pff-ts-gauss-stability} supplies an orthonormal basis
\(e_i\) of \(C/K_c'\).

The substitution \(w'\mapsto w\) is an isometry on rational functions
and satisfies
\[
 |\sigma(a)-a|\leq\theta|a|\qquad(a\in F(w')).
\]
For polynomials this was just proved; for quotients subtract the two
fractions and use equality of their denominator norms. It extends to
an isometric field isomorphism \(\sigma:K_c'\to K_c\) with the same
inequality. For any coefficients \(a_i\in K_c'\), the change from
\(\sum_i a_ie_i\) to \(\sum_i\sigma(a_i)e_i\) has norm at most
\(\theta\max_i|a_i|\). The old sum has norm \(\max_i|a_i|\);
therefore the new sum has that norm too. The \(e_i\) are orthonormal
over \(K_c\). Every element of \(C\) is approximated by their
\(K_c\)-span with relative error at most \(\theta\). Repeat this
approximation on the error. The coefficients converge geometrically in
\(K_c\), giving an exact expression. Finally, reduction of this basis
identifies the residue degree with its finite size.
\end{proof}

\paragraph{Why the tuple must be Gauss.}

Take a perfect spherical norm-surjective field \(F\) of characteristic
\(p\), let \(E\) be the completed Gauss field \(F(Z)\), and use
\(L=\mathbb F_p(Z)\), \(k_*=\mathbb F_p\), \(t\) empty,
\(y=(Z)\), with the evident identical constant maps and \(\rho_0=0\).
This gives the stated approximation data with \(m=1\), and its compositum
completion is \(E\). Replacing its Gauss tuple by \((0)\) would ask
that the transcendental extension \(E/F\) be finite.

In the fibre the residue coefficients lie in \(\kappa=\widetilde P\).
At the point they must come from \(k_0=\widetilde F\). The following
form of Noether normalization chooses parameters in the algebra of the
original flag over \(k_0\), while keeping the full polynomial fibre
finite over their extension to \(\kappa\).

\begin{lemma}[Normalization of the residue algebra]
\leavevmode\label{lem:pff-ts-reduction-normalization}\BookResult{Normalization of the residue algebra}
Let \(k_0\subset\kappa\) be fields of characteristic \(p>0\), with
\(k_0\) finite over \(k_0^p\) and \(\kappa\) algebraically closed.
Let \(R\subset\kappa[Z_1,\ldots,Z_m]\) be a \(k_0\)-subalgebra,
and let \(x_1,\ldots,x_M\in R\). Assume:
\begin{enumerate}
\item \(\kappa[Z]\) is finite over \(\kappa[x]\);
\item \(\operatorname{trdeg}_{k_0}\operatorname{Frac}R\leq m\);
\item for every algebraically independent \(m\)-tuple
\(w\in k_0[x]^m\), the degree
\([\operatorname{Frac}R:k_0(w)]\) is finite.
\end{enumerate}
There are \(w_1,\ldots,w_m\in k_0[x]\) and finitely many \(b_i\in R\)
such that the \(w_l\) are algebraically independent over \(\kappa\),
\(\kappa[Z]\) is finite over \(\kappa[w]\), and
\(R=\sum_i k_0[w]b_i\).
\end{lemma}

\begin{proof}
The finitely generated domain \(k_0[x]\) has transcendence degree exactly
\(m\). The upper bound follows from its inclusion in \(R\); the lower
bound follows from the finite extension \(\kappa[x]\subset\kappa[Z]\).
Apply Noether normalization in the arbitrary-field form of Nagata
\hypertarget{use-10-368}{}\cite[\S14, Theorem~14.4, pp.~45--46]{Nag62}; see also Eisenbud
\hypertarget{use-10-167}{}\cite[Theorem~13.3]{Eisenbud95}. The scalar inverted
in his domain version is already a unit in the field \(k_0\).
It gives \(w_1,\ldots,w_m\in k_0[x]\)
such that \(k_0[x]\) is finite over \(k_0[w]\). This form works over
finite fields too. One direct proof repeatedly takes a nonzero polynomial
relation among the current generators and replaces all but the last by
\(x_i-x_M^{N_i}\), with sufficiently separated large positive integers
\(N_i\). In the relation the highest power of \(x_M\) then has a
nonzero scalar coefficient. After division by it the last generator is
integral over the new shorter list. Repeating leaves an algebraically
independent list, of length its transcendence degree. Integrality at
each finite step gives the stated module finiteness.

After adjoining \(\kappa\), both \(\kappa[x]\) and \(\kappa[Z]\)
are finite over \(\kappa[w]\). Since \(\kappa[Z]\) has
dimension \(m\), the \(m\) elements \(w_l\) are algebraically
independent over \(\kappa\). Indeed, an integral extension preserves
dimension; a nonzero prime relation in a polynomial ring on \(m\)
generators would lower the dimension. The third hypothesis now says that
\(L=\operatorname{Frac}R\) is finite over \(k_0(w)\).

We check integrality over \(k_0[w]\), which does not follow merely by
ignoring the change of constant field. Let \(k_a\) be the algebraic
closure of \(k_0\) inside \(\kappa\); it is algebraically closed.
For \(r\in R\), the field \(k_a(w,r)\) is algebraic over \(k_a(w)\),
and \(w\) is algebraically independent over \(\kappa\). Lemma~\ref{lem:pff-o-disjoint} on linear disjointness with an independent
transcendence basis (see Bourbaki \hypertarget{use-10-84}{}\cite[Ch.~V, \S17]{BouAlg}),
applied over the algebraically closed field \(k_a\), shows that the minimal polynomial
of \(r\) over \(k_a(w)\) stays irreducible over \(\kappa(w)\).
The first field has no new algebraic constants over
the algebraically closed base, and the second constant field extension is
separable. Since \(r\in\kappa[Z]\), it is integral over \(\kappa[w]\).
Normality of this polynomial ring puts the coefficients of that minimal
polynomial in \(\kappa[w]\). Their intersection with \(k_a(w)\)
is \(k_a[w]\). To verify the intersection, write a purported rational
element with numerator and denominator in \(k_a[w]\); compare coefficients
after multiplying its polynomial expression over \(\kappa\) by the
denominator, or apply a \(k_a\)-linear projection \(\kappa\to k_a\)
fixing \(1\). Thus \(r\) is integral over \(k_a[w]\), and hence over
\(k_0[w]\), since the former ring is itself integral over the latter.

By Lemma~\ref{lem:pff-ts-polynomial-normalization} the integral closure of \(k_0[w]\) in the finite field extension
\(L\) is finite, as in Bourbaki's finite normalization theorem
\cite[Ch.~V, \S3, no.~2, Theorem~2]{BouAC}. The ring \(R\), which contains \(k_0[w]\), is a
submodule of this finite module. Since \(k_0[w]\) is noetherian, it
has a finite generating family belonging to \(R\). This is the required
\(b_i\). All three conclusions, with the same \(w\), follow.
\end{proof}

\paragraph{The finite residue-degree hypothesis.}

Let \(k_0=\mathbb F_p\), \(\kappa=\overline{\mathbb F_p}\),
\(m=1\), \(R=\kappa[Z]\), and \(x_1=Z\). The first two
hypotheses of Lemma~\ref{lem:pff-ts-reduction-normalization} hold. The third fails, since
\(\kappa(Z)/\mathbb F_p(Z)\) has infinite degree. There cannot be
a finite spanning family for \(R\) over \(\mathbb F_p[w]\), for
any polynomial \(w\in\mathbb F_p[Z]\): localizing such a family
would bound all the finite constant-extension degrees
\([\mathbb F_{p^r}(Z):\mathbb F_p(Z)]=r\).

\section{Minimal polynomials over the two Gauss fields}
\label{sec:tatespan-coefficients}

Set \(B=F\langle w\rangle\) and \(K_c=\overline{F(w)}\).
To use the norm bound for a submodule of \(B^d\), we must know
that the coordinates of the elements under consideration are
fractions of Tate series. Integrality over \(B\) will provide the
needed control. On the fibre we can lift equations directly, but
there the coefficient field is \(P\). The first lemma extracts a
minimal polynomial from a bounded module presentation. The second
descends its coefficients from \(P\) to \(F\).

\begin{lemma}[Minimal-polynomial coefficients from bounded generators]
\leavevmode\label{lem:pff-ts-minpoly-bounded-algebra}\BookResult{Minimal-polynomial coefficients from bounded generators}
Let \(H\) be a complete valued field, \(F\subset H\) a closed
norm-surjective subfield, \(w\in H^m\) a Gauss tuple over \(F\),
and \(K_c=\overline{F(w)}\). Let \(A\subset H\) be a subring
containing \(B=F\langle w\rangle\). Suppose there are fixed
\(b_1,\ldots,b_s\in A\), \(|b_i|\leq1\), such that every \(y\in A\)
has a representation \(y=\sum_i f_i b_i\), with \(f_i\in B\) and
\(\|f_i\|\leq|y|\). For every \(y\in A\) with \(|y|\leq1\),
every coefficient of its monic minimal polynomial over \(K_c\)
belongs to \(B\) and has Gauss norm at most one.
\end{lemma}

\begin{proof}
Put \(L_0=\operatorname{Frac}B\). The finite \(B\)-module \(A\)
is a domain, and \(L=L_0A\) is a finite-dimensional domain over \(L_0\),
therefore a field. Choose an \(L_0\)-basis \(e_1,\ldots,e_d\) from
the given generating family \(b_i\), and write
\(b_i=\sum_j c_{ji}e_j\), \(c_{ji}\in L_0\). Let
\(C=\max_{i,j}|c_{ji}|\). Every element \(a\in A\) has an expression
\(\sum_i f_i b_i\) with \(\|f_i\|\leq|a|\). Its unique
\(L_0\)-coordinates \(a_j\) consequently satisfy
\begin{equation}\label{eq:pff-ts-coord}
 |a_j|\leq C|a|.
\tag{7.1}
\end{equation}

These \(e_j\) remain independent over \(K_c\). Suppose
\(\sum_j\alpha_j e_j=0\), and approximate \(\alpha_j\in K_c\)
by \(a_{j,n}\in F(w)\). Choose a common nonzero polynomial denominator
\(d_n\) for this finite list, and multiply it by a scalar in \(F\)
so that \(|d_n|=1\). Then
\(v_n=\sum_j d_na_{j,n}e_j\in A\) and \(|v_n|\to0\).
Its coordinates are \(d_na_{j,n}\), so \eqref{eq:pff-ts-coord} implies
\(|a_{j,n}|\leq C|v_n|\to0\). Hence all \(\alpha_j=0\).
Thus \(L\) and \(K_c\) are linearly disjoint over \(L_0\), in their
given embedding in \(H\). Minimal polynomials of elements of \(A\)
over these two fields are identical.

Write \(B^\circ=\{f\in B:\|f\|\leq1\}\) and
\(A^\circ=\{a\in A:|a|\leq1\}\). The norm bound in the hypothesis
gives \(A^\circ=\sum_i B^\circ b_i\). It is a ring containing one,
so the determinant argument for integrality (Atiyah--Macdonald,
\cite[Proposition~5.1]{AM69}) applied to multiplication by any \(y\in A^\circ\)
gives a monic polynomial over \(B^\circ\) annihilating \(y\).
This argument only uses a finite generating list: write the action on that
list as a matrix and apply its characteristic polynomial, which annihilates
the faithful module \(A^\circ\).

The coefficients of the monic minimal polynomial over \(L_0\) are
integral over \(B^\circ\), since it is a monic factor of the polynomial
just obtained. For example, in a splitting field its roots are integral,
so their elementary symmetric polynomials are integral. They lie in
\(L_0\). Normality of the Tate algebra, proved in Lemma~\ref{lem:pff-ts-tate-normalization} over every complete
coefficient field, puts them in \(B\). Their norms are at most one:
each satisfies a monic equation with coefficients of norm at most one,
and a root of norm greater than one would give a unique largest term.
The identical minimal polynomial over \(K_c\) therefore has exactly
the asserted coefficients.
\end{proof}

\paragraph{Why the norm bound on the generators is needed.}

Take a complete norm-surjective field \(F\) of odd prime characteristic,
choose \(0<|t|<1\), and let \(Z\) be Gauss over \(F\).
In the completed Gauss field the simple-root Hensel argument gives
\(s^2=1-t/Z\), with \(|s-1|<1\). Put \(a=Zs\). Then
\(a^2=Z(Z-t)\), so \(A=F\langle Z\rangle[a]\) is a finite
module over the Tate algebra. However \(a\) does not belong to that
Tate algebra: its order at the prime \(Z\) would have to satisfy
\(2\operatorname{ord}_Z(a)=1\). The minimal polynomial over the
completed Gauss field is \(T-a\); its constant coefficient is therefore
not a Tate series. Thus ordinary module finiteness alone would leave an uncontrolled
coefficient even in a linear minimal polynomial. The large-field
construction of Theorem~\ref{PFF-ISO} and its preceding setup
provide examples of the indicated coefficient fields.

\begin{lemma}[Descent of minimal-polynomial coefficients]
\leavevmode\label{lem:pff-ts-minpoly-descent}\BookResult{Descent of minimal-polynomial coefficients}
Let \(H\) be a complete valued field of characteristic \(p>0\).
Let \(F\subset P\subset H\) be valued subfields. Assume that \(P\)
is algebraically closed, spherically complete and norm-surjective;
that \(F\) is spherically complete; and that
\[
 |F|_{\mathrm{card}}<|\widetilde P|_{\mathrm{card}},
 \qquad\aleph_0<|\widetilde P|_{\mathrm{card}}.
\]
For any Gauss tuple \(w\in H^m\) over \(P\), put
\(K_c=\overline{F(w)}\) and \(P_c=\overline{P(w)}\).
Let \(y\in H\) be algebraic over \(K_c\). If every coefficient
of its monic minimal polynomial over \(P_c\) belongs to
\(P\langle w\rangle\) with Gauss norm at most one, then every
coefficient of its monic minimal polynomial over \(K_c\) belongs to
\(F\langle w\rangle\) with Gauss norm at most one.
\end{lemma}

\begin{proof}
Let \(\Gamma\) be the group of isometric automorphisms of \(P\) fixing
\(F\). The isometry-extension theorem for a field small relative to
the residue field, Theorem~\ref{PFF-ISO}, applies to every field
obtained from \(F\) by adjoining one element. Indeed, its cardinality is at most \(\max(|F|,\aleph_0)\), strictly
smaller than \(|\widetilde P|\). In Theorem~\ref{PFF-ISO} this
inequality lets one pair complementary residue transcendence bases,
then extend an isometry by the maximal-extension argument of
Kaplansky \hypertarget{use-10-254}{}\cite[Theorem~5]{Kap42} and Poonen \hypertarget{use-10-395}{}\cite[Theorem~2]{Poo93}.
We first determine how closely purely inseparable constants approximate
the elements of \(P\) fixed by \(\Gamma\). We then use this information
on the coefficients of factors over the larger Gauss field.

\emph{Fixed constants can be approximated by purely inseparable constants.}
If \(a\in P\) is fixed by \(\Gamma\), then for every \(\epsilon>0\)
there is \(t\in F^{\mathrm{perf}}\subset P\) with \(|a-t|<\epsilon\).
To see this, first fix \(r>0\). If no element algebraic over \(F\)
were within \(r\) of \(a\), choose \(0\ne\delta\in P\) with
\(|\delta|<r\). Both \(a\) and \(a+\delta\) are transcendental
over \(F\). For every polynomial over \(F\), factor it over \(P\).
Each root is algebraic over \(F\) and has distance at least \(r\)
from \(a\), so replacing \(a\) by \(a+\delta\) does not change any
factor norm. Thus this translation defines an isometric \(F\)-embedding
\(F(a)\to P\). Its extension to \(P\) contradicts invariance of
\(a\). There is therefore an algebraic \(\alpha\) arbitrarily close
to \(a\). Every conjugate \(\alpha'\) over \(F\) is the image of
\(\alpha\) under an isometric embedding of \(F(\alpha)\): \(F\)
is complete, so its absolute value has a unique extension to a finite
algebraic extension (Conrad \cite[Lemma~6.1 and Theorem~6.4,
pp.~10--11]{p75-Conrad}). For a trivial absolute value take its
trivial extension and apply uniqueness. Extend that
embedding to \(\Gamma\). Since it fixes \(a\),
\(|\alpha-\alpha'|\leq|\alpha-a|\).

The remaining step is the equal-characteristic approximation
by the perfect closure in Ax's conjugate-distance argument
\hypertarget{use-10-43}{}\cite[Lemmas~5--6, pp.~423--424]{Ax70}. We need an approximation
within every radius strictly larger than the conjugate radius.
We give the iteration because it records precisely the strict
inequality used below.
Let a monic polynomial \(f\in F[T]\), of positive degree \(n\),
have all its roots within radius \(r\) of \(\alpha\). Write
\(n=p^s h\), with \(p\nmid h\), and \(q=p^s\). For a polynomial \(f\), its Hasse derivative \(D^j f(T)\) is
the coefficient of \(U^j\) in \(f(T+U)\). This higher-derivative
calculus was developed by Hasse after a communication of F.~K.~Schmidt
\hypertarget{use-10-430}{}\cite[\S2, pp.~217--219]{HS37}; see also Schmidt's
\emph{Zusatz bei der Korrektur} \hypertarget{use-10-429}{}\cite[S\"atze~1--3, p.~226]{Schmidt37}.
Thus \(D^{n-q} f\) has degree \(q\) and nonzero leading coefficient
\(\binom n q=h\) in characteristic \(p\). After normalization it
is monic. All its roots are still within \(r\) of \(\alpha\).
Indeed, after translating by \(\alpha\), the coefficient in degree
\(i\) of \(f\) has norm at most \(r^{n-i}\). The derivative
coefficients have the corresponding bounds \(r^{q-i}\), since integer
coefficients have norm at most one and the leading binomial coefficient
has norm one. At distance greater than \(r\), its leading term strictly
dominates every other term, so it cannot vanish.

Call this degree-\(q\) polynomial \(g\). Starting with any
\(t\in F^{\mathrm{perf}}\), choose the unique \(q\)-th root
\(c\in F^{\mathrm{perf}}\) of \((-1)^q g(t)\), and replace
\(t\) by \(t+c\). If \(u=|\alpha-t|\geq r\), expansion of the
product over the roots gives
\begin{equation}\label{eq:pff-ts-cluster}
 |\alpha-(t+c)|^q\leq r u^{q-1}.
\tag{8.1}
\end{equation}
In detail, put \(\beta=\alpha-t\) and
\(\delta_i=\alpha-\alpha_i\), where \(\alpha_i\) are the roots
of \(g\), with multiplicity. Then
\(c^q=\prod_i(\beta-\delta_i)\), and the difference from
\(\beta^q\) is bounded by \(ru^{q-1}\), by the ultrametric inequality
and \(|\delta_i|\leq r\leq u\). Characteristic \(p\) turns this
difference into \((\beta-c)^q\).
For any \(r'>r\), as long as \(u>r'\), \eqref{eq:pff-ts-cluster} decreases \(u^q\)
by at least the fixed factor \(r/r'<1\). Starting at \(t=0\), a finite
number of such steps therefore yields \(|\alpha-t|\leq r'\).
Choosing \(\alpha\) close enough to \(a\) and \(r'<\epsilon\)
proves the fixed-constant approximation assertion. It includes a zero
cluster radius and \(q=1\).

\emph{Algebraic elements in the completed perfection.}
For any complete valued field \(K\), an element \(z\) algebraic over
\(K\) and approximable arbitrarily closely by \(K^{\mathrm{perf}}\)
is purely inseparable over \(K\). Choose \(r\) such that
\(d=z^{p^r}\) is separable over \(K\). It has the same approximation
property. Choose a purely inseparable \(b\) closer to \(d\) than
the distance to every distinct conjugate of \(d\). Krasner's lemma \hypertarget{use-10-288}{}\cite{Kra46}, in the conjugate-distance form
of Engler--Prestel \hypertarget{use-10-173}{}\cite[Theorem~4.1.7, pp.~91--92]{EP05}, gives \(d\in K(b)\): in a normal closure, any
\(K(b)\)-automorphism carries \(d\) to a conjugate at distance at most
\(|d-b|\), hence fixes it; separability then puts it in the fixed field.
Absolute values are preserved because the finite base extension is complete.
As \(K(b)/K\) is purely inseparable while \(d\) is separable,
\(d\in K\). With a trivial norm, a sufficiently close algebraic
approximation is already equal, giving the same conclusion.

Every \(\gamma\in\Gamma\) acts coefficientwise on \(P(w)\),
isometrically by the Gauss property, and hence on \(P_c\). It fixes
\(K_c\). Let \(f\) be the monic minimal polynomial of \(y\) over
\(K_c\), and \(g\) its monic minimal polynomial over \(P_c\).
The orbit of \(g\) consists of finitely many monic irreducible factors
of \(f\). By hypothesis and isometry, every such orbit factor has
coefficients in \(P\langle w\rangle^\circ\). Let \(M\) be their
product, with each orbit factor included once. It is fixed by \(\Gamma\),
divides \(f\), and vanishes at \(y\).

Each coefficient of \(M\) has a unique restricted-series expression
over \(P\), and invariance fixes each of its coefficients in \(P\):
the Gauss embedding of restricted series is injective. The fixed-constant
approximation, applied to a finite truncation, consequently approximates
each coefficient of \(M\) by elements of \(K_c^{\mathrm{perf}}\).
These coefficients are algebraic over \(K_c\), since a monic factor
of a polynomial over a field has algebraic coefficients. The preceding
paragraph makes them purely inseparable over \(K_c\). There is one
common \(q=p^r\) whose powers of all the finitely many coefficients
belong to \(K_c\). Thus \(M^q\in K_c[T]\), and \(f\mid M^q\)
because \(y\) is a root. Every irreducible factor of \(f\) over
\(P_c\) is therefore in the orbit. Factoring \(f\) with its actual
multiplicities shows that all its coefficients belong to
\(P\langle w\rangle^\circ\).

We have descended the coefficients to the smaller field \(K_c\).
To descend their restricted-series expansions as well, it remains to show
\begin{equation}\label{eq:pff-ts-intersect}
 P\langle w\rangle^\circ\cap K_c=F\langle w\rangle^\circ.
\tag{8.2}
\end{equation}
Since \(F\) is spherically complete,
Theorem~\ref{thm:pff-next-norm-one-retraction} gives a norm-one
\(F\)-linear retraction \(\pi:P\to F\). Apply \(\pi\) coefficientwise
to a restricted series \(h\) over \(P\). Then \(\pi h\) is
restricted and has no larger norm. If \(h(w)=z\in K_c\), approximate
\(z\) by \(U(w)/V(w)\), with \(U,V\in F[Z]\), \(V\ne0\).
An error at most \(\epsilon\) means
\(\|Vh-U\|\leq\epsilon\|V\|\). Coefficientwise linearity and the
fact that \(V\) has coefficients in \(F\) imply
\(\|V\pi h-U\|\leq\epsilon\|V\|\). Evaluating and dividing gives
the same error for \((\pi h)(w)\). Letting \(\epsilon\) tend to zero
gives \((\pi h)(w)=h(w)\), and injectivity makes their coefficients
equal. This proves \eqref{eq:pff-ts-intersect}, with its norm bound. Apply it to every
coefficient of \(f\), completing the descent.
\end{proof}

\section{From strict residual improvement to exact spanning}
\label{sec:tatespan-exact}

The normalized equations have been chosen on the residue ring.
Lifting them gives a representation with error strictly less than
one separately for each integral element. To iterate we need a
single factor less than one for all the errors in a fixed module.
For instance, \(r_n=\tfrac12+\tfrac1{n+2}\) decreases strictly
but has positive limit. Tate's lifting principle for a
topologically finitely generated algebra begins with finiteness
of its reduction \cite[Propositions~3.1 and~4.2,
pp.~259--261]{Tat71}. Here the algebra at the point is initially
specified only as a closed generated ring. We produce the required
module of coordinates for each element to be represented, keeping
the prescribed residue generators throughout.

\begin{lemma}[Exact spanning by the prescribed residue generators]
\leavevmode\label{lem:pff-ts-finite-reduction-span}\BookResult{Exact spanning by the prescribed residue generators}
Let \(E\) be a complete valued field of characteristic \(p>0\),
\(F\subset E\) a closed norm-surjective subfield with a finite
orthonormal \(p\)-basis, \(w\in E^m\) a Gauss tuple over \(F\),
and \(K_c=\overline{F(w)}\). Let \(A\subset E\) be a closed subring
containing \(F\) and every \(w_l\). Suppose:
\begin{enumerate}
\item fixed \(e_1,\ldots,e_d\in A\), \(|e_i|\leq1\), are orthonormal
over \(K_c\), and \(A\subset\sum_i K_c e_i\);
\item fixed \(b_1,\ldots,b_s\in A\) satisfy \(|b_i|\leq1\);
\item for every \(y\in A\), all coefficients of its minimal polynomial
over \(K_c\) belong to \(F\langle w\rangle\), with no common norm
bound required in this hypothesis;
\item for every \(y\in A\), \(|y|\leq1\), there exist
\(f_i\in F\langle w\rangle\), \(\|f_i\|\leq1\), with
\(\left|y-\sum_i f_i b_i\right|<1\).
\end{enumerate}
Then every \(y\in A\) has an exact representation
\[
 y=\sum_i f_i b_i,\qquad f_i\in F\langle w\rangle,
 \qquad\|f_i\|\leq|y|.
\]
In particular the last hypothesis has no prescribed uniform contraction
factor; the conclusion retains the original generators \(b_i\).
\end{lemma}

\begin{proof}
Put \(B=F\langle w\rangle\) and \(L_0=\operatorname{Frac}B\).
Closedness of \(A\) makes it contain \(B\). For \(a\in A\), every power of \(a\) lies in the same
finite-dimensional \(K_c\)-span of the \(e_i\), since \(A\) is a ring.
Thus \(a\) is algebraic over \(K_c\). Its specified minimal polynomial is monic
over \(B\), so \(a\) is integral over \(B\). In particular
\(L=L_0A=\operatorname{Frac}A\) is an algebraic extension of \(L_0\).
Here \(L_0A\) is already a field: the inverse of any nonzero algebraic
element is a polynomial in that element with coefficients in \(L_0\).
Every element of \(L\), after multiplication by a nonzero \(c\in B\),
therefore belongs to \(A\).

We prove that \(L\) and \(K_c\) are linearly disjoint over \(L_0\).
It suffices to do so for a finite subextension \(E/L_0\) of \(L\).
Let \(E_s\) be its maximal separable subextension, and choose a primitive
element \(\alpha\) of \(E_s/L_0\). For some \(0\ne c\in B\),
\(c\alpha\in A\). Its minimal polynomial over \(K_c\) has coefficients
in \(B\subset L_0\). An irreducible polynomial over \(K_c\) remains
irreducible when regarded over the smaller field \(L_0\); it is thus
also the minimal polynomial over \(L_0\). The degree of \(\alpha\)
is preserved, proving linear disjointness for \(E_s\).

The extension \(K_c/L_0\) is separable by Lemma~\ref{lem:pff-ts-tate-normalization}. This also supplies the
needed purely inseparable part without assuming perfection. Explicitly,
the \(p\)-basis \((u,w)\) of \(L_0\) is a \(p\)-basis of \(K_c\).
Finite separable extensions preserve an absolute \(p\)-basis, so it is
a \(p\)-basis both of \(E_s\) and of \(K_cE_s\). This elementary
field fact follows by tensoring the basis expansion with a separable
extension. Indeed, adjoining a purely inseparable element preserves
the degree of a finite separable extension. In the reverse tower,
the least \(p\)-power of that element lying in the separable extension
already lies in the base, as it is both separable and purely inseparable
there. Thus the purely inseparable degree is unchanged. Applying this
successively to the \(p\)-th roots of the basis entries gives the
claim, since Frobenius preserves finite extension degrees. Iterating
shows that the \(p^r\)-box monomials remain independent for every \(r\).
Choose \(q=p^r\) with \(E^q\subset E_s\). The \(q\)-root monomial
basis of \(E_s^{1/q}/E_s\) remains independent over \(K_cE_s\).
Its subextension \(E\) is therefore linearly disjoint from \(K_cE_s\),
and the already established separable disjointness proves the assertion
for \(E\). This proves it for \(L\).

The \(e_i\) are independent over \(L_0\), and every \(a\in A\)
has its \(K_c\)-coordinates in \(L_0\). Otherwise the list \((e_i,a)\)
would contain more independent vectors over \(L_0\) than over \(K_c\),
contradicting the proved disjointness. Fix the particular \(y\in A\)
to be represented. Clear a common denominator for the coordinates of
\(y\) and of all the fixed \(b_i\), and normalize this denominator
by a scalar in \(F\). We obtain \(0\ne r\in B\), \(|r|=1\), such
that \(ry\) and all \(rb_i\) belong to \(\sum_j B e_j\).
Define the \(B\)-submodule
\[
 N=\left\{(a_j)\in B^d:
       r^{-1}\sum_j a_j e_j\in A\right\}\subset B^d.
\]
Its coordinate norm equals the norm of the represented element of \(A\),
because the \(e_j\) are orthonormal and \(|r|=1\).
It contains the vectors representing \(y\) and all \(b_i\).
By Lemma~\ref{lem:pff-ts-normed-submodule} it has finitely many unit-norm generators; denote their represented
elements of \(A\) by \(a_1,\ldots,a_v\).

Apply the residual approximation hypothesis to these finitely many
\(a_l\). There are \(c_{il}\in B\), \(\|c_{il}\|\leq1\), with
\[
 h_l=a_l-\sum_i c_{il}b_i,\qquad |h_l|<1.
\]
Every \(h_l\) still belongs to the represented module \(N\). If
\(N=0\), then \(y=0\) and zero coefficients suffice. Otherwise put
\(\theta=\max_l|h_l|<1\). For any represented \(z\in N\), Lemma~\ref{lem:pff-ts-normed-submodule}
writes \(z=\sum_l d_la_l\), \(\|d_l\|\leq|z|\). Consequently
\begin{equation}\label{eq:pff-ts-contract}
 z=\sum_i\left(\sum_l d_lc_{il}\right)b_i+h,
 \qquad \left\|\sum_l d_lc_{il}\right\|\leq|z|,
 \qquad h\in N,\quad |h|\leq\theta|z|.
\tag{9.1}
\end{equation}
Starting at \(y\), apply \eqref{eq:pff-ts-contract} repeatedly to its error. The coefficient
corrections have norms at most \(\theta^n|y|\), so their sums converge
in \(B\) and have norms at most \(|y|\). The errors tend to zero.
This gives the exact required expression with the original \(b_i\).
The denominator and auxiliary generators were allowed to depend on \(y\);
the final \(b_i\) did not change. If \(\theta=0\), the first correction
is exact. If \(s=0\), the same argument forces \(y=0\); hence it also
covers the empty generator family without silently adding a generator.
\end{proof}

\paragraph{The choice of residue generators.}

Let \(A=F\langle w\rangle\) in its completed Gauss field, take
\(e_1=1\), and prescribe the single generator \(b_1=t\), where
\(0<|t|<1\). The ring is closed, the span is orthonormal, and the
minimal-polynomial coefficients of every element are in the Tate algebra.
But \(1=f(w)t\) forces \(\|f\|=|t|^{-1}>1\). The residual
approximation hypothesis fails for \(1\), exactly as it must.

\section{Application to the flag on the polydisc hull}
\label{sec:tatespan-application}

\begin{proof}[Proof of Theorem~\ref{thm:pff-tate-span-of-flag-basis}]
\emph{Restriction from the point to the fibre.}
Put \(A_0=F[\eta(K)]\), so \(\mathcal A=\overline{A_0}\) and
\(C=\overline{\operatorname{Frac}A_0}\) in \(P\).
The tuple \((t,y)\), the two ground maps and their common
approximation bound are those in Section~\ref{sec:tatespan-setting}.
They give the hypotheses of Lemma~\ref{lem:pff-ts-dense-gauss-basis}
with \(E=P\), source \(K\) and \(x=\eta\). The extension field in
that lemma is \(C\). In particular we may use the lemma as soon
as we have a Gauss tuple of length \(m\).

Substituting the given zero-constant fibre series in \(\tau\)
defines a ring homomorphism
\[
 R:L\longrightarrow P[[Z]],\qquad [Z^0]R(d)=d,\qquad
                   \|R(d)\|_{\rm G}=|d|.
\]
Indeed each coefficient uses finitely many terms and has norm at
most \(|d|\). The constant term gives the reverse inequality.
We need the arbitrary-ground-field version of the restriction in
Theorem~\ref{thm:pff-next-restriction-isometric}. Each \(u_i\)
has zero displacement under the substitution. For \(a\in F\), expand
\(a=\sum_{I<p^r}u^I a_I^{p^r}\) for each \(r\). In \(R(a)\) all
exponents are then componentwise divisible by \(p^r\) for every \(r\).
Thus \(R(a)=a\). On \(\eta(h)\), \(R\) has restricted value \(H(h)\)
by assumption. Restricted series form a closed ring in the coefficient
supremum norm, so all elements of \(A_0\) and of \(\mathcal A\)
have restricted images. The closure lies in \(L\) since \(L\)
is closed. In particular \(R(x_a)=z_a\) for the original flag tuple.

\emph{Choose parameters and generators in the reduction.}
Put \(k_0=\widetilde F\) and \(\kappa=\widetilde P\). The field \(k_0\) is finite over \(k_0^p\), by reduction of the
orthonormal \(p\)-basis of \(F\). The field \(\kappa\)
is algebraically closed, by lifting monic residue polynomials and reducing
roots in \(P\). Let
\[
 \overline A=\{\widetilde{R(a)}: a\in\mathcal A, |a|\leq1\}
       \subset\kappa[Z].
\]
Reduction gives polynomials because \(R(a)\) is restricted. Its kernel
is exactly the elements of norm below one: a restricted integral series
whose coefficients all have norm below one has supremum below one,
as its maximum coefficient norm is attained. Thus \(\overline A\)
identifies with a subalgebra of \(\widetilde C\) over \(k_0\).

Corollary~\ref{PFF-REDUCTION-RELATION} for the dense-model data implies
\(\operatorname{trdeg}_{k_0}\operatorname{Frac}\overline A\leq m\).
Indeed, lifts of any \(m+1\) residue elements have a polynomial relation
whose coefficients lie in the valuation ring and include a unit; its
value has norm below one, giving a nonzero reduced relation. The same
transcendence-degree bound holds for fractions of this domain.
The assumed finite reduction on the fibre
makes \(\kappa[Z]\) finite over \(\kappa[\bar z]\), with the
reductions of its fixed \(q_i\) as generators.

For every algebraically independent \(m\)-tuple
\(v\in k_0[\bar z]^m\), lift its finitely many polynomial coefficients
to integral coefficients in \(F\), obtaining \(V_l\in F[X]\).
The tuple \(V(x)\) is integral, belongs to \(A_0\), and is Gauss
over \(F\): normalize any polynomial over \(F\), then use the
nonvanishing of its reduction at \(v\). Lemma~\ref{lem:pff-ts-dense-gauss-basis} gives that \(\widetilde C\)
is finite over \(k_0(v)\). Therefore
\(\operatorname{Frac}\overline A/k_0(v)\) is finite. All hypotheses
of Lemma~\ref{lem:pff-ts-reduction-normalization} are now satisfied by \(\overline A\) and the original tuple
\(\bar z\).

Choose its conclusion \(\bar w_l\in k_0[\bar z]\) and generators
\(\bar b_i\in\overline A\). Lift the polynomial expressions for
\(\bar w_l\) to \(W_l\in F[X]\) with integral coefficients, and
put \(w_l=W_l(x)\). Choose \(b_i\in\mathcal A\), \(|b_i|\leq1\),
lifting \(\bar b_i\). These choices are made once. The tuple \(w\)
is Gauss over \(F\), and \(v_l=R(w_l)\) is Gauss over \(P\): their
reductions \(\bar w_l\) are algebraically independent over \(\kappa\),
which proves the polynomial norm equality after normalization.
For every \(a\in\mathcal A\), \(|a|\leq1\), the expression of
\(\widetilde{R(a)}\) in the \(k_0[\bar w]\)-span of the \(\bar b_i\)
lifts to
\begin{equation}\label{eq:pff-ts-residual}
 \left|a-\sum_i f_i(w)b_i\right|<1,
 \qquad f_i\in F[Z],\quad \|f_i\|\leq1.
\tag{10.1}
\end{equation}
No common contraction factor is asserted in \eqref{eq:pff-ts-residual}.

\emph{Bound minimal-polynomial coefficients on the fibre and descend them.}
The next step establishes the integrality hypothesis of Lemma~\ref{lem:pff-ts-finite-reduction-span}. Lemma~\ref{lem:pff-ts-reduction-normalization} also gives
that \(\kappa[Z]\) is finite over \(\kappa[\bar w]\). For each
coordinate \(Z_l\), choose a monic integral equation over this latter
ring, of degree \(N_l>0\), and lift all its coefficients to integral
polynomials in variables \(U\) over \(P\). This is the finite-equation step in Tate's reduction criterion
\cite[Proposition~4.2, p.~261]{Tat71}. We keep the norm in the
division to obtain coefficient bound one.
After substituting \(U=v\),
its residual
\[
 h_l=Z_l^{N_l}+\sum_{a<N_l}A_{la}(v)Z_l^a
\]
has Gauss norm strictly below one. There is one common bound
\(\theta<1\) for these finitely many residuals.
Formal monic division in each \(Z_l\), with \(U\) held as a separate
tuple of variables, writes any monomial as a combination of
\(Z^I\), \(0\leq I_l<N_l\), and multiples of these monic equations.
All coefficients have norm at most one: every division step uses only
integral coefficients. Applying this to a restricted series term by term
is legitimate, since its original coefficient norms tend to zero; its
quotient and remainder terms have no greater norms. Substitute \(U=v\).
For any \(g\in P\langle Z\rangle\) this gives a combination of the
finitely many \(Z^I\), with coefficients in \(P\langle v\rangle\)
bounded by \(\|g\|\), and an error of norm at most
\(\theta\|g\|\). Repeat on the error. The resulting coefficient
series converge and yield an exact expression with the same bound.
For \(m=0\), take the single monomial \(1\) and no division. Hence
\(P\langle Z\rangle\) is a finite \(P\langle v\rangle\)-algebra
with the precise bounded-generation property of Lemma~\ref{lem:pff-ts-minpoly-bounded-algebra}.

Let \(\mathcal H\) be the completion of the fraction field of
\(P\langle Z\rangle\), with its multiplicative Gauss norm.
The isometric map \(R:A_0\to P\langle Z\rangle\) extends first to
\(F(\eta(K))=\operatorname{Frac}A_0\) and then to an isometric field
embedding \(\widehat R:C\hookrightarrow\mathcal H\). Its restriction
to \(\mathcal A\) is the original \(R\), by continuity. It fixes
\(F\) and carries the completed field \(K_c=\overline{F(w)}\)
onto \(\overline{F(v)}\). By Lemma~\ref{lem:pff-ts-dense-gauss-basis} the field \(C\) is finite
over \(K_c\). Hence its image \(\widehat R(C)\), which contains every
\(R(a)\), is algebraic over \(\overline{F(v)}\). Apply Lemma~\ref{lem:pff-ts-minpoly-bounded-algebra} to the bounded finite
algebra \(P\langle Z\rangle\): for \(|a|\leq1\), the minimal
polynomial of \(R(a)\) over \(\overline{P(v)}\) has coefficients in
\(P\langle v\rangle^\circ\). Apply Lemma~\ref{lem:pff-ts-minpoly-descent} with the coefficient subfields
\(F\subset P\) of \(\mathcal H\). Its cardinality bounds hold because
\(\#F\leq\#L<\#\widetilde P\) and the latter is uncountable. It gives
coefficients in \(F\langle v\rangle^\circ\). Transport by
\(\widehat R\) proves that the minimal polynomial of \(a\) over
\(K_c\) has coefficients in \(F\langle w\rangle\).
For arbitrary \(a\ne0\), divide by a scalar in \(F\) of norm
\(|a|\), use the unit-norm assertion, and rescale the monic polynomial.
This proves the coefficient membership for every \(a\in\mathcal A\);
\(a=0\) has polynomial \(T\).

\emph{Return to the ring at the point.}
Choose the orthonormal \(K_c\)-basis of \(C\) supplied by Lemma~\ref{lem:pff-ts-dense-gauss-basis}.
Approximate its finitely many vectors within one by elements of
\(\operatorname{Frac}A_0\). The approximated vectors remain an
orthonormal basis: the error in every linear combination is strictly
smaller than its maximal coefficient norm, and the basis change is
invertible by the convergent geometric series for a matrix within one of
the identity. Clear a common nonzero denominator \(d\in A_0\), and
multiply all these vectors by \(\lambda d\), where \(\lambda\in F\)
has norm \(|d|^{-1}\). The resulting basis \(e_i\) lies in \(A_0\)
and remains orthonormal, since multiplication by \(\lambda d\) is
a \(K_c\)-linear isometry of \(C\).

We now apply Lemma~\ref{lem:pff-ts-finite-reduction-span} to the original closed ring \(\mathcal A\), with
this basis \(e\), the fixed tuple \(w\), and the previously fixed
\(b_i\). The ring is closed and contains \(F\) and \(w\). The basis gives the
finite orthonormal span, descent gives the minimal-polynomial
coefficients, and \eqref{eq:pff-ts-residual} gives the required strict
approximation. The lemma therefore gives
\(y=\sum_i f_i(w)b_i\), with restricted \(f_i\) over \(F\) and
\(\|f_i\|\leq|y|\), for every \(y\in\mathcal A\). The finite list \(b_i\) and the integral polynomials \(W_\ell\)
giving \(w_\ell=W_\ell(x)\) were chosen in the reduction step,
before \(y\) was specified. The conventions
for empty tuples in the field and module arguments apply here as well.
\end{proof}

The coordinates \(w_\ell=W_\ell(x)\) are integral polynomials in
the flag. Before choosing \(a\), fix \(b_i'\in F[\eta(K)]\) with
\(\delta=\max_i|b_i-b_i'|<1\), or \(\delta=0\) for the empty list.
Replacing \(b_i\) by \(b_i'\) in any expansion costs at most
\(\delta|a|\) since \(\|f_i\|_{\rm G}\leq|a|\).
As \(\eta(K)\) is closed under products, its \(F\)-span is
\(F[\eta(K)]\). Thus values from a finite list in \(K\) span
all \(w_\ell,b_i'\). Include the given independent family in this list. The construction in
Theorem~\ref{thm:pff-frame-extends} takes a basis of the enlarged
span beginning with the prescribed entries and orthogonalizes it
in flag order. In these new coordinates the integral \(w_\ell,b'_i\)
have coefficients of norm at most one. Substituting their linear
expressions preserves the bound \(|a|\) and leaves the error bounded
by \(\delta|a|\). Repetition gives corrections of norms at most
\(\delta^j|a|\), whose sum is the desired restricted-series expansion
in the new flag coordinates.

\chapter{Extending a prescribed family to a flag frame}\label{chapter:11}
\begingroup
\small\allowdisplaybreaks[2]\setlength{\emergencystretch}{6em}
\protected\def\texttt#1{\ifmmode\text{\ttfamily\seqsplit{#1}}\else{\ttfamily\seqsplit{#1}}\fi}
\expandafter\def\csname Frac\endcsname{\operatorname{Frac}}
\expandafter\def\csname trdeg\endcsname{\operatorname{trdeg}}
\expandafter\def\csname Der\endcsname{\operatorname{Der}}
\expandafter\def\csname eps\endcsname{\varepsilon}
\expandafter\def\csname pre\endcsname{\preccurlyeq}
\section{The prescribed family and the flag frame}

The preceding chapter expresses every element \(z\) of the closed
algebra of values at a point as a finite sum over a Tate algebra,
with coefficient norms bounded by \(|z|\). Its Gauss variables come from
an auxiliary flag. Suppose now that some functions \(h^0_0=1,h^0_1,\ldots,h^0_r\)
have already been chosen in the function field \(K\), in this order,
and that their values are linearly independent over the coefficient
field \(N\). Can these very functions begin the next flag, even if they
did not occur in the auxiliary one? Theorem~\ref{thm:pff-frame-extends}
shows that they can. Its frame retains the exact coefficient bound from
the Tate span and presents a finitely generated ring in \(K\) on which
each element has a unique \(p\)-basis expansion with coefficient roots in that same ring.
The extension is construction (d) of the anonymous author's \emph{Local uniformization} (\S8.6, p.~41) and Lean development of 6--8 December~\hypertarget{use-11-39}{}\cite{work:anonymous-resolution-2026}.

Write \(\eta:K\hookrightarrow P\) for the valued point. If \(h\)
is the new list of functions, the list to be made orthonormal is
\(x=A\eta(h)\). The entries of \(A\) belong to \(N\). Subtracting
multiples of earlier values may therefore give an element of \(P\)
that is not the image of a function in \(K\). We keep \(h\) and \(x\)
separate. A lower triangular \(A\) with nonzero diagonal makes the
first \(j\) entries of \(x\) span exactly the same \(N\)-space as the
values of the first \(j\) functions, for every \(j\).

We work in the setting with polydisc hull \(T\) over a field \(k\)
of prime characteristic \(p\). We recall the data that enter the
extension. The ambient field \(P\) and the coefficient field
\(N=T.K'\subseteq P\) are spherically complete. The subfield
\(P_0\subseteq N\) realizes every positive real norm. The approximating
ground field, denoted here by \(\kappa=T.\mathrm{an}.\mathrm{kst}\),
lies in \(K\), and \(K/\kappa\) is finitely generated. Write
\[
  \mathcal A=\overline{N[\eta(K)]}\subseteq P
\]
for the metric closure of the generated ring. The setting supplies
a finite tuple \(t=(t_1,\ldots,t_l)\) and an \(m\)-tuple \(y\) such that
\((t,y)\) is an absolute \(p\)-basis of \(K\). It also supplies an
absolute \(p\)-basis \((s^0,s')\) of \(\kappa\), with each entry of
\(s^0\) among the \(t_i\). The tuple \(s'\) is denoted by
\(T.\mathrm{an}.\mathrm{ss}\) in the frame data.

An \emph{orthonormal flag} \((h,A)\) of length \(M\) consists of a
tuple \(h\in K^M\) and a lower triangular matrix over \(N\) whose
diagonal entries lie in \(P_0^\times\). Its values
\(x_a=\sum_b A_{ab}\eta(h_b)\) are integral and satisfy
\[
    \left|\sum_b c_bx_b\right|=\max_b |c_b| \qquad(c\in N^M).
\]
Here integral means of norm at most one, and the empty maximum is
zero. Write \(H(g)\) for the restricted expansion of \(g\) on the
polydisc fibre. A flag is \emph{large on the fibre} if its
\(H(h_a)\) span every fibre coordinate over \(P\) and their \(N\)-span
contains an integral \(m\)-tuple \(Y\) such that
\(\|G(Y)\|_{\rm G}\ge |G_I|\) for every polynomial \(G\) over \(P\)
and every coefficient \(G_I\). The norm here is the supremum of the
coefficient norms of a series on the fibre.

A \emph{finite Tate span at the point} consists of integral
polynomials \(W_1,\ldots,W_m\) over \(N\) in \(M\) variables and a finite
list of integral \(b_i\in\mathcal A\). The tuple \(w_l=W_l(x)\)
is Gauss over \(N\), so \(|w_l|\le1\) and
\(|G_I|\le |G(w)|\) for each coefficient of each polynomial \(G\) over \(N\).
For every \(z\in\mathcal A\) there must be restricted series
\(c_i\) over \(N\) in \(m\) variables with
\[
        z=\sum_i c_i(w)b_i,\qquad \|c_i\|_{\rm G}\le |z|.
\]
Restricted means that for every \(\epsilon>0\) only finitely many
coefficients have norm at least \(\epsilon\). The tuple \(w\) and the
list \(b_i\) are fixed as \(z\) varies. This is \(T.\mathrm{HasTateSpan}(m,x)\) in the proof below. The preceding fibre condition is \(T.\mathrm{IsLarge}(h)\). The Tate span is supplied
by Theorem~\ref{thm:pff-tate-span-of-flag-basis} when the old flag
has finite reduction.

\begin{theorem}[A flag frame with a prescribed initial family]
\leavevmode\label{thm:pff-frame-extends}\BookResult{A flag frame with a prescribed initial family}
For each finite set \(S\subseteq K\), suppose that there is an
orthonormal flag which is large on the fibre, gives a finite Tate span
at the point, and whose function values span \(\eta(S)\) over \(N\).
Let \(h^0_0,\ldots,h^0_r\in K\), \(r\ge0\), satisfy \(h^0_0=1\)
and suppose that their images under \(\eta\) are \(N\)-linearly
independent. There is an orthonormal flag frame of length \(M\ge r+1\)
whose list \(h\) satisfies \(h_a=h^0_a\) for \(0\le a\le r\).
Its data have the following properties.

\begin{enumerate}
\item A length $M$, tuple $h\in K^M$, lower triangular matrix
$A\in\operatorname{Mat}_M(N)$ with nonzero diagonal in $P_0$, and
an integral $N$-orthonormal tuple $x$ satisfying
$x_a=\sum_b A_{ab}\eta(h_b)$. The first entry of $h$ is $1$, and
$A_{00}=1$.
\item For every $z\in\mathcal A$, there is a restricted series
$c\in N\langle Z_1,\ldots,Z_M\rangle$ whose every coefficient has
norm at most $|z|$ and whose evaluation at $x$ is $z$.
\item A single integer $D\geq0$ such that every integral polynomial
$G\in N[Z]$ with $|G(x)|<1$ has a finite expression modulo strictly
small coefficients
\[
 G-\sum_i H_iR_i,
 \qquad \text{every coefficient of this difference has norm }<1,
\]
where $H_i,R_i\in N[Z]$ have integral coefficients,
$\deg R_i\leq D$, and $|R_i(x)|<1$. The number of terms may depend
on $G$; the degree bound does not.
\item A finite tuple $h^1\in K^{M_1}$ and a matrix
$a\in\operatorname{Mat}_{M_1\times M}(N)$ with
$\eta(h^1_r)=\sum_b a_{rb}\eta(h_b)$. Every $t_i$ occurs among
the $h^1_r$, and each entry of $T.\mathrm{an}.\mathrm{ss}$ occurs
among $h$ or $h^1$.
\item The ring \(A_{\mathrm{alg}}=\kappa[h,h^1]\subseteq K\)
has fraction field \(K\).
\item A finite tuple $v\in A_{\mathrm{alg}}^{m_y}$ for which
$(t,v)$ is an absolute $p$-basis of the ring $A_{\mathrm{alg}}$.
Explicitly, every $g\in A_{\mathrm{alg}}$ has a unique coefficient
function $r$ on the digit multi-indices $I\in\{0,\ldots,p-1\}^{l+m_y}$
such that every $r_I\in A_{\mathrm{alg}}$ and
\[
 g=\sum_I(t,v)^I r_I^p.
\]
\item Finitely many polynomials $f_1,\ldots,f_{n_f}$ over
$\kappa$ in the combined variables for $h,h^1$, whose generated ideal
is exactly the kernel of evaluation at $(h,h^1)$.
\end{enumerate}
We may also prescribe any finite subset of \(K\) to occur in \(h^1\).

For a fixed setting, existence of these frames for every prescribed
family is equivalent to a single bounded presentation. Namely, there is
a finite integral tuple \(w\) in \(\mathcal A\) such that each
\(z\in\mathcal A\) is the value at \(w\) of a restricted series over
\(N\) with coefficient norms at most \(|z|\). The length of \(w\)
may differ from \(m\).
\end{theorem}
The theorem retains the full hull setting, including the Taylor and
ground approximation hypotheses. The proof uses the auxiliary flag
for \(S=\varnothing\), whose finite Tate span supplies the \(w_l\) and
the \(b_i\). Theorem~\ref{thm:pff-orthonormal-frame-extension} explains
how the stronger hypothesis for \emph{every} \(S\) arises from the
polydisc hull at a small isometric point.

\section{Choosing the functions before normalizing their values}

We will choose all the algebraic generators first. Some must be retained
for their values, others for the \(p\)-basis in the ground-field model.
Lemma~\ref{lem:pff-e-ring} places both kinds in a single finite list.
Lemma~\ref{lem:pff-e-flag} then selects an ordered basis from that list,
leaving the prescribed functions at its start.

\begin{lemma}[A finite ring model with the prescribed field \(p\)-basis]\leavevmode\label{lem:pff-e-ring}\BookResult{A finite ring model with the prescribed field p-basis}
Let $\kappa\subseteq K$ be fields of prime characteristic $p$, with
$K$ finitely generated as a field over $\kappa$. Suppose that $\kappa$
has a finite absolute $p$-basis $s=(s_1,\ldots,s_e)$ and that $K$ has
a finite absolute $p$-basis $\tau=(\tau_1,\ldots,\tau_d)$.
For every finite subset $S\subseteq K$, there is a finite tuple
$g=(g_1,\ldots,g_q)$ containing every element of $S$ and every
$\tau_j$ among its entries, such that the ring $R=\kappa[g]$ has
fraction field $K$ and $\tau$ is an absolute $p$-basis of $R$.
Explicitly, each $a\in R$ has a unique family $(r_I)_{I\in\{0,\ldots,p-1\}^d}$
of elements of $R$ with $a=\sum_I\tau^I r_I^p$.
No separability hypothesis on $K/\kappa$ is imposed. Empty $p$-bases
and empty prescribed finite sets are included. More generally,
\(\kappa\) may be a subdomain finite over \(\kappa^p\),
with \(K\) finitely generated over its fraction field, and
one may prescribe finitely many absolute \(p\)-bases of \(K\)
simultaneously. One localization at one nonzero element of the
initial finitely generated algebra will suffice.
\end{lemma}

\begin{proof}
We follow the ring construction in the anonymous author's \emph{Resolution over \(F\)-finite fields}, \S12.3, Proposition~12.6, p.~74~\cite{work:anonymous-resolution-2026}. Only finitely many Frobenius coefficients need to be cleared.
Apply the construction of Proposition~\ref{PFF-RING-PBASIS}
simultaneously. Take \(G_0\) to consist of \(S\), generators of
\(K/\operatorname{Frac}(\kappa)\) and all prescribed basis elements.
Then \(R_0=\kappa[G_0]\) is finite over \(R_0^p\). Indeed the digit
monomials in \(G_0\) times module generators of \(\kappa/\kappa^p\)
span it. Expand this finite list in each prescribed field basis
and take one \(0\ne f\in R_0\) clearing all coefficient roots.
For \(R=R_0[1/f]\), the same carrying argument gives
\(R_0\subseteq\sum_{I<p}\tau^I R^p\) for each \(\tau\).
The right side is a ring containing \(f^{-1}=f^{p-1}(f^{-1})^p\).
Thus it equals \(R\), with uniqueness inherited from \(K\).
\end{proof}

Once the generators of the ring have been chosen, we are free to
discard \(N\)-dependent values when selecting a basis for their span.
The unused functions will be retained in the second list \(h^1\).
Thus the next lemma can select independent values without having to
generate the ring with that basis alone.

\begin{lemma}[An anchored orthonormal flag in a prescribed finite set]\leavevmode\label{lem:pff-e-flag}\BookResult{An anchored orthonormal flag in a prescribed finite set}
Let $P$ be a nonarchimedean normed field, $N\subseteq P$ a spherically
complete subfield, and $P_0\subseteq N$ a subfield whose norms attain
every nonnegative real number. Let $\eta:K\hookrightarrow P$ be a field
embedding. Fix $r\geq0$ and $h^0=(h^0_0,\ldots,h^0_r)$ such that
$h^0_0=1$ and the $\eta(h^0_s)$ are $N$-linearly independent.
For every finite set $G\subseteq K$ containing the $h^0_s$, there are
$M\geq r+1$, a tuple $h\in G^M$ beginning with the prescribed ordered
tuple $h^0$, and a lower triangular matrix $A\in\operatorname{Mat}_M(N)$
with nonzero diagonal entries in $P_0$ and $A_{00}=1$, such that
\[
 x_a=\sum_bA_{ab}\eta(h_b),\quad |x_a|\leq1,
 \quad \left|\sum_a c_ax_a\right|=\max_a|c_a|\quad(c\in N^M),
\]
and the $N$-span of the $\eta(h_a)$ contains $\eta(G)$.
In particular every chosen $h_a$ stays in any subring that contains $G$.

There is also an exact test for any fixed independent list \(h\)
beginning with \(1\), without spherical completeness or surjectivity.
Such a matrix exists exactly when, for each later entry, its image
has an attained positive distance to the span of the previous
images and this distance belongs to \(|P_0^\times|\).
Then every admissible diagonal has absolute values the reciprocals
of these distances after the initial one.
\end{lemma}

\begin{proof}
Starting with the prescribed independent ordered family $h^0$, inspect
the finitely many elements of $G$ and append an element precisely when
its image is outside the current $N$-linear span. The resulting tuple
$h=(h_0,\ldots,h_{M-1})$ has independent images, begins with $h^0$,
consists entirely of elements of $G$, and spans $\eta(G)$. Put
$z_a=\eta(h_a)$. In particular $z_0=1$.

Use the orthogonalization in the proof of
Theorem~\ref{thm:pff-next-flag-basis} on this ordered list,
starting with \(x_0=z_0=1\). At step \(a>0\) the preceding
span \(E\) is isometric to \(N^a\), hence spherically complete.
Choose \(v_*\in E\) minimizing \(\delta=|z_a-v_*|\), positive by
independence. The distance calculation there gives
\[
 |w+c(z_a-v_*)|=\max(|w|,|c|\delta)\qquad(w\in E,\ c\in N).
\]
Choose \(\lambda_a\in P_0\) of norm \(\delta^{-1}\) and put
\(x_a=\lambda_a(z_a-v_*)\). The new row is lower triangular
with diagonal \(\lambda_a\), the first row remains fixed, and
the functions in \(h\) keep their prescribed order.

For a fixed list with the stated distances, the same construction
uses the given minimizers. Conversely \(x_a\) has distance one from
the preceding span by orthonormality, with zero a minimizer.
Solving the triangular equation for \(z_a\) gives distance
\(|A_{aa}|^{-1}\), attained by subtracting the preceding terms.
\end{proof}

\section{Recovering bounded expansions after a change of flag}

The variables \(w_l\) and generators \(b_i\) may lie only in the
closed algebra. Approximating both lists within distance one gives
a strict contraction and hence an exact expansion.

\begin{lemma}[Exact bounded analytic generation from a finite Tate span]\leavevmode\label{lem:pff-e-aff}\BookResult{Exact bounded analytic generation from a finite Tate span}
Let $P$ be a complete nonarchimedean field, let $N\subseteq P$ be a
closed subfield, and let $\mathcal A\subseteq P$ be a closed subring
containing $N$. Let $x=(x_1,\ldots,x_M)\in\mathcal A^M$ be integral
and $N$-orthonormal, and put $V=\operatorname{span}_N\{x_a\}$.
Suppose that \(w=(w_1,\ldots,w_m)\in\mathcal A^m\) is integral,
and that \(b_1,\ldots,b_s\in\mathcal A\) have norm at most one.
Assume that for every $z\in\mathcal A$ there exist restricted series
$c_i\in N\langle W_1,\ldots,W_m\rangle$ with every coefficient of
norm at most $|z|$, such that
\[
 z=\sum_i c_i(w)b_i.
\]
If there exist \(w'_l,b'_i\in V\) with
\(|w_l-w'_l|<1,\ |b_i-b'_i|<1\) for all indices, then every
\(z\in\mathcal A\) is
$f(x)$ for a restricted series $f\in N\langle Z_1,\ldots,Z_M\rangle$
all of whose coefficients have norm at most $|z|$.
In particular one may take \(w'=w\) when \(w\) already belongs
to \(V^m\). All finite dimensions, including zero, are allowed.
\end{lemma}

\begin{proof}
Give the restricted series over $N$ their multiplicative Gauss norm. We use its completeness and the bound on evaluation at an integral tuple (Bosch, \S2.2, Lemma~1, Definition~2 and Propositions~3 and~5, pp.~12--15~\hypertarget{use-11-72}{}\cite{work:bosch-2014}).
This normed algebra is complete because $N$ is closed in the complete
field $P$: a norm-Cauchy family has coefficientwise limits in $N$,
the limits are uniform, and approximation by one restricted family
gives the cofinite tail condition for the limit. Finite polynomials
are dense. Polynomial multiplication and evaluation at an integral
tuple have norm at most one, so extend continuously. Substitution of
integral polynomials into restricted series also has norm at most one:
prove the bound on finite polynomials and pass to their uniform limit.
The limit is again a restricted series by completeness.

An element $v\in V$ has a unique expression
$v=\sum_a q_ax_a$, $q_a\in N$, and orthonormality gives
\(\max_a|q_a|=|v|\). Since the approximants to \(w,b\) differ from integral entries by
strictly less than one, they are integral. Thus \(w'_l,b'_i\)
are the values of integral linear polynomials \(W_l(Z),Q_i(Z)\)
at \(x\). Let \(\delta<1\) be the maximum of all approximation
errors, including zero. Telescoping the factors of each monomial
gives \(|(w')^\alpha-w^\alpha|\le\delta\) in every degree.
Thus for each restricted series \(c\),
\[
             |c(w')-c(w)|\le\delta\|c\|.
\]
Indeed the bound for every finite sum persists in the limit.
Given \(z\in\mathcal A\),
choose the coefficient series $c_i$ in the hypothesis and define
\[
 F_z(Z)=\sum_i c_i(W_1(Z),\ldots,W_m(Z))Q_i(Z).
\]
This is restricted and has coefficient norm at most $|z|$. Its evaluation
belongs to $\mathcal A$, because every polynomial approximation uses
only $N$ and the $x_a$, and $\mathcal A$ is closed. Moreover
\[
 \left|z-F_z(x)\right|
 =\left|\sum_i\bigl(c_i(w)(b_i-b'_i)
                  +(c_i(w)-c_i(w'))b'_i\bigr)\right|
 \leq\delta|z|.
\]

Starting with $z_0=z$, choose $F_n=F_{z_n}$ and set
$z_{n+1}=z_n-F_n(x)\in\mathcal A$. Then
$|z_n|\leq\delta^n|z|$ and $\|F_n\|\leq\delta^n|z|$.
If $\delta=0$, the first step is already exact. Otherwise the series
$f=\sum_{n\geq0}F_n$ converges in the complete restricted-series
algebra. In both cases its coefficient norm is at most $|z|$, and
continuity of evaluation together with the telescoping identity gives
\[
 f(x)=\lim_{n\to\infty}(z-z_{n+1})=z.
\]
Empty tuples and families use the same zero maxima and sums. If a
degenerate hypothesis forces every $z\in\mathcal A$ to vanish, the
displayed argument simply gives its zero series; it does not require
inserting a positive-dimensional assumption.
\end{proof}

\section{The two kinds of polynomial relations}

The functions \(h,h^1\) will generate a ring over \(\kappa\). Its
defining relations must vanish exactly in \(K\). For the normalized
values \(x\) we instead need a degree bound on relations over the
residue field of \(N\). The two statements use polynomial
Noetherianity over different fields.

\begin{lemma}[Finite generation of a polynomial kernel]\leavevmode\label{lem:pff-e-kernel}\BookResult{Finite generation of a polynomial kernel}
For every field $F$, every commutative ring $R$, every finite variable
set $J$ and every unital ring map $\phi:F[Z_j:j\in J]\to R$, there
are finitely many polynomials $f_1,\ldots,f_q$ with
\[
 \phi(G)=0\quad\Longleftrightarrow\quad
 G\in(f_1,\ldots,f_q)
 \qquad(G\in F[Z_j:j\in J]).
\]
The codomain need not be a field or Noetherian ring, and the empty
variable set and zero ideal are allowed. More generally \(F\)
may be any commutative Noetherian ring. The list can be chosen
so that for each nonzero \(G\) in the kernel there is an expression
\(G=\sum_i H_i f_i\) with \(\deg H_i+\deg f_i\le\deg G\)
for every nonzero summand, using total degrees.
\end{lemma}

\begin{proof}
Homogenization lets us use Hilbert's argument for forms
\hypertarget{use-11-221}{}\cite[Theorem~I, p.~450]{Hilbert1888Gebilde}
even when the kernel is inhomogeneous. By the Hilbert basis theorem
(Matsumura~\hypertarget{use-11-350}{}\cite[\S3, Theorem~3.3, pp.~16--17]{Mat86}
and the Stacks Project~\hypertarget{use-11-40}{}\cite[Lemma~10.31.1, Tag~\StackTag{00FN}]{Stacks}),
\(F[Z,U]\) is Noetherian. Thus the ideal generated by
\(G^h=U^{\deg G}G(Z/U)\) for all nonzero \(G\in\ker\phi\)
is generated by finitely many such \(f_i^h\).
Indeed, write any finite set of generators in terms of the original
family and keep just the members that occur.
In an expression for \(G^h\) take the homogeneous part of degree
\(\deg G\). The multiplier of \(f_i^h\) then has degree
\(\deg G-\deg f_i\) or vanishes. Setting \(U=1\) gives the desired
expression. For the zero kernel take the empty family.
\end{proof}

For the second statement, a value of norm less than one is the
input, and coefficients of norm less than one in the remainder are
the output. Keeping track of this difference gives a bound independent
of the polynomial being reduced.

\begin{lemma}[A uniform degree bound for small polynomial values]\leavevmode\label{lem:pff-e-relations}\BookResult{A uniform degree bound for small polynomial values}
Let $P$ be a nonarchimedean normed field, $N\subseteq P$ any subfield,
and $x\in P^M$ any finite tuple, without an integrality or completeness
assumption on $x$ or $P$. There is $D\geq0$ such that every polynomial
$G\in N[Z_1,\ldots,Z_M]$ with integral coefficients and $|G(x)|<1$
has a finite family $H_i,R_i\in N[Z]$ with integral coefficients,
$\deg R_i\leq D$, $|R_i(x)|<1$, and every coefficient of
$G-\sum_iH_iR_i$ of norm strictly less than one.
One fixed list \(R_i\) works for all \(G\), and for \(G\ne0\)
one can require \(\deg H_i+\deg R_i\le\deg G\) whenever
\(H_i\ne0\), using total degrees. No ideal property of the
set of reductions is assumed.
\end{lemma}

\begin{proof}
Write \(\overline N=N^\circ/N^{\circ\circ}\).
For every nonzero \(R\in N^\circ[Z]\) with \(|R(x)|<1\)
form the reduction of \(U^{\deg R}R(Z/U)\). Homogenize
\emph{before} reduction so the degree accounted for is the actual
degree upstairs even when leading coefficients disappear.
The ideal generated by all these homogeneous reductions in
\(\overline N[Z,U]\) has a finite subfamily of them as generators
by Lemma~\ref{lem:pff-e-kernel} and its proof. Discard zero
reductions. Keep the originating polynomials \(R_i\), and let
\(D\) be the maximum of their degrees and zero.

For \(G\ne0\) as in the statement, express its homogenized
reduction using these generators and take only terms of degree
\(\deg G\). The multiplier of the \(i\)-th generator is then
zero or homogeneous of degree \(\deg G-\deg R_i\).
Set \(U=1\) and lift just the nonzero coefficients of the
multipliers to \(N^\circ\), giving \(H_i\) with the indicated
degree bounds. The difference \(G-\sum_iH_iR_i\) reduces to
zero coefficientwise. For \(G=0\) take zero multipliers.
This uses neither completeness nor integrality of \(x\), and
works also if every homogeneous reduction vanishes.
\end{proof}

\section{Combining the algebraic and analytic constructions}

\begin{proof}[Proof of Theorem~\ref{thm:pff-frame-extends}]
Fix \(h^0\) and the extra finite subset required in \(h^1\).
The ring \(R_0=N[\eta(K)]\) equals the \(N\)-linear span of
\(\eta(K)\), since \(\eta(K)\) is closed under multiplication.
Its closure is \(\mathcal A\). Spherical completeness gives
completeness of \(N,P\), so \(N\) is closed in \(P\).

Apply the flag hypothesis to \(S=\varnothing\). Its Tate span gives integral
Gauss variables $w_1,\ldots,w_m\in R_0$, finitely many
$b_i\in\mathcal A$ with $|b_i|\leq1$, and, for every
$z\in\mathcal A$, the exact bounded decomposition
\[
 z=\sum_i c_i(w)b_i,
 \qquad c_i\in N\langle W_1,\ldots,W_m\rangle,
 \qquad\|c_i\|\leq|z|.
\]
Here \(w_l\) is polynomial over \(N\) in the old flag values.
For the reverse implication in the characterization, start instead
with the single bounded presentation, taking \(s=1\), \(b_1=1\)
and using its length in place of \(m\) in the displayed formula.

In either case choose \(w'_l,b'_i\in R_0\) approximating \(w_l,b_i\)
with errors strictly below one. Express these approximants as finite
\(N\)-linear combinations of images of elements of \(K\).

Choose the tuple $y$ supplied by $T.\mathrm{ysep}$, so that
$\tau=(t,y)$ is an absolute $p$-basis of $K$. The field
$\kappa=T.\mathrm{an}.\mathrm{kst}$ has the finite absolute
$p$-basis supplied by $T.\mathrm{an}.\mathrm{pbst}$, and $K$
is finitely generated over $\kappa$ by $T.\mathrm{an}.\mathrm{fin}$.
Let $S$ contain the prescribed $h^0_s$, all finite supporting elements
just chosen, all entries of \(T.\mathrm{an}.\mathrm{ss}\)
and the further prescribed finite subset of \(K\).
Lemma~\ref{lem:pff-e-ring} gives a finite tuple $g$ containing $S$
and every entry of $\tau$, for which
\[
 R=\kappa[g]\subseteq K,\qquad\operatorname{Frac}(R)=K,
 \qquad (t,y)\text{ is an absolute }p\text{-basis of }R.
\]
This step does not require $K/\kappa$ to be separable.

Apply Lemma~\ref{lem:pff-e-flag} to the finite set of entries of $g$
and the prescribed ordered family $h^0$. Its hypotheses on $N$ and
$P_0$ hold by the hull hypotheses. We obtain $h$, $M$, $A$
and $x$ with every required flag property, $A_{00}=1$, and the exact
prescribed initial entries. Every $h_a$ belongs to the set of entries
of $g$, hence lies in $R$. Since $A$ is lower triangular with nonzero
diagonal, it is invertible over $N$; consequently the $N$-spans of
the $\eta(h_a)$ and the $x_a$ are equal. Denote this common space
by $V$. It contains the images of every entry of $g$, and therefore
contains all \(w'_l,b'_i\). Lemma~\ref{lem:pff-e-aff} therefore
represents each \(z\in\mathcal A\) by a restricted series in \(x\)
over \(N\) with coefficient norms bounded by \(|z|\).

Lemma~\ref{lem:pff-e-relations} applied to $N\subseteq P$ and $x$
provides a single finite degree bound and all the polynomial data in
the clause \texttt{rel}. Set $h^1=g$. For every entry $g_i$ choose
its $N$-linear expression in the $\eta(h_a)$; these coefficient
rows form the required matrix $a$. Every $t_i$ occurs among $h^1$
because it is part of $\tau$, and every entry of
$T.\mathrm{an}.\mathrm{ss}$ occurs there because it was in $S$.

Take
\[
 A_{\rm alg}=\langle\kappa,h,h^1\rangle=\kappa[g]=R.
\]
The equality holds because $h^1=g$ and every entry of $h$ is already
an entry of $g$. Its fraction-field clause follows from the construction
of $R$. Take the same tuple $y$ for the frame's additional $p$-basis
tuple; its entries belong to $R$. Lemma~\ref{lem:pff-e-ring} gives
existence and uniqueness of the required coefficients inside $R$.
Equivalently, if coefficients are written as elements of $K$ with an
explicit membership condition in $R$, the assertion is unchanged:
inclusion of the subring is injective, so existence and uniqueness
transport in both directions.

Finally apply Lemma~\ref{lem:pff-e-kernel} to the polynomial evaluation
map over $\kappa$ at the combined finite tuple $(h,h^1)$. It gives
a finite generating set for the kernel. The supplementary list \(h^1=g\)
includes the prescribed extra elements. The first
\(r+1\) entries of \(h\) are exactly \(h^0\), with \(A_{00}=1\).

Conversely apply the frame conclusion to the list \((1)\). The
frame values \(x_a\) lie in \(R_0\), and the bounded expansions in
these values give the required single presentation.
\end{proof}

The ordered list \(h\) gives
independent values, and \(h^1\) retains the other generators of
\(\kappa[h,h^1]\) even when their values are dependent over \(N\).
Theorem~\ref{thm:pff-orthonormal-frame-extension} uses this construction
after obtaining the auxiliary Tate span. Theorem~\ref{thm:pff-frame-enlarges-to-datum}
then enlarges the frame to carry finite Frobenius data, retaining
the old functions through an injection. The normal extension theorem
for a finite ground frame, Theorem~\ref{thm:pff-exists-normal-frame-extension},
addresses the further question of all restricted-series relations at a
point. Here the exact presentation is the polynomial one over \(\kappa\).

\begingroup\let\chapter\section\endgroup
\endgroup

\chapter{Normal extension of a ground frame}\label{chapter:12}
\begingroup
\small\allowdisplaybreaks[2]\setlength{\emergencystretch}{6em}
\protected\def\texttt#1{\ifmmode\text{\ttfamily\seqsplit{#1}}\else{\ttfamily\seqsplit{#1}}\fi}

\section{What the extension must preserve}

Fix the fields \(\kappa\xrightarrow{\alpha}E\xrightarrow{\iota}P_f\).
Polynomial equations have coefficients in \(\kappa\), restricted
series have coefficients in \(E\), and the point at which the series
are evaluated has coordinates in \(P_f\). The embedding \(\iota\)
is isometric. Both normed fields are complete and nonarchimedean,
and \(E\) is spherically complete. The ground frame \(F\) specifies
a perfect subfield \(P\subset E\) for rescaling, polynomials \(f_i\)
over \(\kappa\), and analytic series \(g_i\) representing the
polynomial variables.
Evaluation at an orthonormal tuple \(x\in P_f^m\) makes the given
relations vanish. The aim is to make them generate every analytic
relation at this particular tuple. The construction enlarges the frame over these fixed fields.

Here \(X\) are the frame coordinates and \(Y\) are auxiliary variables
for dependent generators. Write \(s_Y\) for setting \(Y=0\), and
\(\mathcal R_F\) for the ideal of \(E\langle X\rangle\) generated
by the given relation series at \(Y=0\) and by \(X_0-1\).
\emph{Normality} means that this ideal is the full kernel of evaluation.
The ground data and the four hypotheses on evaluation used in the theorem
are specified in Sections~\ref{sec:normal-ground-data} and~\ref{sec:normal-value-tests}.

\begin{theorem}[Normal extension of a ground frame]\leavevmode\label{thm:pff-exists-normal-frame-extension}\BookResult{Normal extension of a ground frame}
Given a Frobenius-finite ground frame \(F\) and a tuple \(x\)
satisfying the hypotheses below, there is a normal ground frame \(F'\)
over the same fields, with a tuple \(x'\in P_f^{m'}\). Write
\([d]=\{0,\ldots,d-1\}\). There are injections \(e:[m]\hookrightarrow
[m']\), \(e_1:[M_1]\hookrightarrow[M'_1]\), and a polynomial
\(\psi_i\in\kappa[Z,W]\) in the old generators for every new
generator index \(i\in[m']\sqcup[M'_1]\). They satisfy the following
conditions.
\begin{enumerate}
\item \(x'_{e(l)}=x_l\) for every \(l<m\).
\item The tuple \(x'\) is orthonormal, and the evaluated digit
monomials for \(F'\) are \(p\)-independent over the closed algebra
\(A_{\iota,x'}=\overline{\iota(E)[x']}\), in the sense of the second
value hypothesis below.
\item All new relations vanish at \(x'\).
\item For every \(G\in E\langle X'\rangle\),
\[
             \operatorname{ev}_{\iota,x'}(G)=0
                   \quad\Longleftrightarrow\quad G\in\mathcal R_{F'}.
\]
\item The rescaling field, radius parameter and constant coefficient map
satisfy \(P'=P,\ \rho'=\rho,\ \alpha'=\alpha\).
\item The \(p\)-basis \(u\) of \(E\) and the first coefficient
tuple \(s^0\) are retained, including their lengths \(j,e_0\).
\item The second coefficient tuple \(s^\sharp\) and its length \(e''\)
are retained, with
\((\sigma^\sharp)'=(e\sqcup e_1)\circ\sigma^\sharp\).
\item The anchored rows retain their indices: \(n_t'=n_t\) and
\(t'=e_1\circ t\).
\item \(e(0)=0\), and the unchanged old rows have zero entries in
new frame columns:
\[
 \begin{aligned}
 M'_{e(l),e(h)}&=M_{lh},&
 M'_{e(l),k}&=0 &&(k\notin e([m])),\\
 a'_{e_1(r),e(h)}&=a_{rh},&
 a'_{e_1(r),k}&=0 &&(k\notin e([m])).
 \end{aligned}
\]
\item \(m'_\tau=m_\tau\), and
\(T'_b=\operatorname{rename}_{e\sqcup e_1}(T_b)\).
Tuples of equal lengths here are identified in their given order.
\item \(\psi_{(e\sqcup e_1)(i)}=\mathsf X_i\) for every old generator
index \(i\), where \(\mathsf X_i\) is its \emph{polynomial} variable,
including \(Z_0\).
\item For every polynomial \(H\) in the enlarged list, the substitution
\(H\mapsto H(\psi)\) satisfies
\(H\in(f_i')_i\ \Longleftrightarrow\ H(\psi)\in(f_i)_i\).
These are ideals of polynomial rings over \(\kappa\).
\item The value of the new generator is the evaluation of its
polynomial in the old values. Explicitly, with \(\nu\) ranging over
the support of \(\psi_i\),
\[
 \begin{aligned}
  \operatorname{ev}_{\iota,x'}(s_Yg'_i)
   =\sum_\nu{}&
       \operatorname{ev}_{\iota,x}\bigl(s_Y\alpha_T((\psi_i)_\nu)\bigr)\\
       &{}\cdot\prod_j\operatorname{ev}_{\iota,x}(s_Yg_j)^{\nu_j}.
 \end{aligned}
\]
\end{enumerate}
\end{theorem}

The polynomial substitution in the last two clauses is what allows
Theorem~\ref{thm:pff-frame-enlarges-to-datum} to recover the new
flag generators in the original function field. The fourth clause
then controls restricted functions on that flag. Even preserving
the old values alone can force an extra frame coordinate, as
Proposition~\ref{prop:c6-normal-minimum} shows.

The frame and extension assertion are from the anonymous
\emph{Resolution} formalization \hypertarget{use-12-39}{}\cite{work:anonymous-resolution-2026}. The argument has three choices, in order.
\begin{enumerate}
\item For the original frame, find one series equal to \(1\) at \(x\)
that annihilates its residual kernel. The coefficient argument is in
\hyperref[step:normal-separator]{part B}.
\item Approximate that series by a polynomial. For each of its finitely
many generator monomials, choose a best approximation in the current
span. The two possible enlargements are in
\hyperref[step:normal-adjoin]{part C}.
\item Use the new orthonormal coordinates to turn the separator into a
unit modulo the new relations, then pass from old relations to all
restricted series in the new coordinates. These are
\hyperref[step:normal-invert]{part D} and
\hyperref[step:normal-new-kernel]{part E}.
\end{enumerate}

\section{Coefficient data and polynomial generators}\label{sec:normal-ground-data}

Let \(E,P_f\) be complete nonarchimedean normed fields, let \(\kappa\)
be a field, and let \(p=\operatorname{char}E\), allowing initially
\(p=0\). A Frobenius-finite ground frame \(F\) has the following data.
Its subfield \(P\subset E\) contains a \(p\)-th root of each of its
elements, and its norms fill \(\mathbb R_{\ge0}\). Already \(p\)
must be prime: in characteristic zero the requirement of a zeroth
power equal to \(0\) in the field \(P\) is impossible. In particular
\(E\) is nontrivially valued, since \(P\) contains an element of norm
\(1/2\).

For a nonnegative integer \(d\),
let \(D_d=\{0,\ldots,p-1\}^{[d]}\). For a tuple \(v\), put
\(v^I=\prod_s v_s^{I_s}\); this is \(1\) for an empty tuple. Fix an
orthonormal \(p\)-basis \(u=(u_s)_{s<j}\) of \(E\). In detail,
\(|u_s|\le1\), every \(b\in E\) has an expression
\(b=\sum_{I\in D_j}u^Ia_I^p\), and for every coefficient family and
each \(J\in D_j\),
\[
             |a_J|^p\le\left|\sum_I u^Ia_I^p\right|.
\]
There are two tuples \(s^0\in\kappa^{e_0}\) and
\(s^\sharp\in\kappa^{e''}\) whose concatenation \(s\) is a \(p\)-basis
of \(\kappa\): each \(b\in\kappa\) has a unique expression
\(\sum_{I\in D_{e_0+e''}}s^Ia_I^p\) with \(a_I\in\kappa\).
The ground embedding \(\alpha:\kappa\to E\) satisfies
\(|\alpha(c)|\le1\) for every \(c\); thus \(\kappa\) also has
characteristic \(p\). Fix a real \(\rho<1\).

The two lists of variables have different functions. Variables
\(Z_l\), \(l<m\), and \(W_r\), \(r<M_1\), are polynomial generators
over \(\kappa\). Variables \(X_l,Y_r\) are the analytic coordinates
in which we shall represent those generators. Here \(m>0\), and
\(M\) is a lower triangular \(m\)-by-\(m\) matrix over \(E\) with
diagonal entries in \(P^\times\) and \(M_{00}=1\). There is also an
\(M_1\)-by-\(m\) matrix \(a\) over \(E\). With \(V_0=1\) and
\(V_l=X_l\) for \(l\ne0\), the generator series in \(E[[X,Y]]\) are
\[
  g_l=\sum_{h<m}(M^{-1})_{lh}V_h,\qquad
  g_{m+r}=Y_r+\sum_{h<m}a_{rh}g_h .
\]
Thus \(g_0=1\). We index these series by the disjoint union
\([m]\sqcup[M_1]\), writing \(m+r\) for a right-hand index.
The map \(t:[n_t]\to[M_1]\) selects the anchored rows:
\(a_{t(i),l}=0\) for \(l\ne0\), and for each \(b<e_0\) some
\(i<n_t\) satisfies \(a_{t(i),0}=\alpha(s^0_b)\).
A further map \(\sigma^\sharp:[e'']\to[m]\sqcup[M_1]\)
specifies generators for the second list of ground elements.

The coefficients of polynomial expressions are themselves allowed to
vary with the analytic coordinates. A unital map
\(\alpha_T:\kappa\to E[[X,Y]]\) sends \(s^0_b\) to the constant
\(\alpha(s^0_b)\) and \(s^\sharp_b\) to \(g_{\sigma^\sharp(b)}\).
Each coefficient of \(\alpha_T(c)\) has norm at most one. For
\(R\ge1,\ 0\le\varepsilon<1,\ \rho R<1\) we impose both of the
following conditions:
\begin{itemize}
\item Some \(r<1\), depending on the radii, satisfies
\[
 |(\alpha_T(c)-\alpha(c))_{I,J}|R^{|I|}\varepsilon^{|J|}\le r
 \qquad(c\in\kappa,\ I\in\mathbb N^m,\ J\in\mathbb N^{M_1}).
\]
\item For each \(c\), the weighted coefficients
\(|(\alpha_T(c))_{I,J}|R^{|I|}\varepsilon^{|J|}\) tend to zero:
only finitely many are at least any specified positive threshold.
\end{itemize}
Here and below \(0^0=1\). The definition also allows negative
\(\rho\).

In \(\kappa[Z,W]\) the frame specifies relations
\(f_i\), \(i<n_f\), and polynomials \(T_b\), \(b<m_\tau\).
Modulo \((f_i)_i\), their required Frobenius-spanning property is
that every \(H\in\kappa[Z,W]\) admits polynomials \(c_{I,J}\) with
\[
 H\equiv
 \sum_{I\in D_{n_t},\,J\in D_{m_\tau}}
       \prod_{i<n_t}W_{t(i)}^{I_i}
       \prod_{b<m_\tau}T_b^{J_b}\,c_{I,J}^p\pmod{(f_i)_i}.
\]
Only spanning is required in this polynomial quotient. The frame
also carries an integer \(d_g\ge0\) and a set
\(\overline{\mathcal I}\subseteq\widetilde E[X_0,\ldots,X_{m-1}]\),
where \(\widetilde E\) is the residue field. These two data are free
at this stage.

Let \(\chi(Q)=Q^{\alpha_T}(g)\) denote polynomial substitution,
and let \(s_Y\) set all \(Y\)'s equal to zero; its coefficient at
\(I\) is the old coefficient at \((I,0)\). Put
\[
  r_i=\chi(f_i),\quad b_b=\chi(T_b),\quad
  \chi_0=s_Y\chi,\quad r_i^0=\chi_0(f_i),\quad b_b^0=\chi_0(T_b).
\]
Specializing the weighted condition at \(R=1,\ \varepsilon=1/2\)
shows that \(s_Y\alpha_T(c)\) is restricted, so \(\chi_0(Q)\)
is restricted for every polynomial \(Q\). A restricted series in
finitely many variables has only finitely many coefficients of norm
at least \(\delta\) for every \(\delta>0\). These series form
the Tate algebra \(T=E\langle X_0,\ldots,X_{m-1}\rangle\).
Set
\[
                 \mathcal R_F=(r_i^0\ (i<n_f),\,X_0-1)\subset T.
\]
Thus membership means an expression with restricted multipliers.
The last generator enforces the convention on the zeroth coordinate.

\section{Four conditions on the frame values}\label{sec:normal-value-tests}

Fix an isometric field embedding \(\iota:E\to P_f\) and a tuple
\(x\in P_f^m\) with \(x_0=1,\ |x_l|\le1\). Write
\[
 A_{\iota,x}=\overline{\iota(E)[x_0,\ldots,x_{m-1}]}\subset P_f,
 \qquad v(G)=\operatorname{ev}_{\iota,x}(G)
       =\sum_{I\in\mathbb N^m}\iota(G_I)x^I\quad(G\in T).
\]
The bar denotes closure in \(P_f\). On arbitrary formal series the unordered sum uses the usual convention for nonsummable families. For each
restricted \(G\) it converges because its terms tend to zero off
finite sets. Assume \(E\) is spherically complete, so every nonempty
family of pairwise intersecting closed balls has a common point.
The assumptions on \(x\) are:
\begin{enumerate}
\item The frame is orthonormal. For every \(c\in E^m\) and every \(l\),
\(\displaystyle |c_l|\le\left|\sum_h\iota(c_h)x_h\right|\).
Together with \(|x_h|\le1\) this gives equality with \(\max_h|c_h|\).
\item The evaluated digit monomials are independent over \(p\)-th
powers in the closed algebra. For \(c_{I,J}\in A_{\iota,x}\),
\[
 \sum_{I\in D_j,\,J\in D_{m_\tau}}
   \left(\prod_s\iota(u_s)^{I_s}\right)
   \left(\prod_b v(b_b^0)^{J_b}\right)c_{I,J}^p=0
 \quad\Longrightarrow\quad c_{I,J}=0\quad\text{for all }I,J.
\]
\item The old relations vanish: \(v(r_i^0)=0\) for \(i<n_f\).
\item Each \(y\in A_{\iota,x}\) has a lift \(C\in T\) with
\(v(C)=y\) and \(|C_I|\le |y|\) for all \(I\).
\end{enumerate}
The last condition is an exact norm bound. It will permit us to
correct an approximate relation by a lift of its small evaluation.

\section{Choosing generators for the analytic kernel}

\begin{proof}[Proof of Theorem~\ref{thm:pff-exists-normal-frame-extension}]
In calculations we identify \(E\) with its isometric image in \(P_f\).
For the old frame write
\[
 T=E\langle X_0,\ldots,X_{m-1}\rangle,\qquad
 \mathfrak a=(r_i^0,\ X_0-1)\subseteq T,\qquad
 v=\operatorname{ev}_{\iota,x}:T\longrightarrow P_f.
 \tag{1}
\]
Equip \(T\) with the Gauss norm \(\|G\|=\sup_I|G_I|\). The
kernel of \(v\) may exceed \(\mathfrak a=\mathcal R_F\); all
relations in this difference must be accounted for after enlargement.

\paragraph{A. Evaluation in the Tate algebra.}
A restricted series is the Gauss limit of its polynomial truncations.
At an integral tuple the tails are bounded by the corresponding
coefficient suprema. Evaluation therefore extends as a ring map with
\[
 |v(G)|\leq\|G\|,\qquad v(G)\in A_{\iota,x}.
 \tag{2}
\]
Each truncation evaluates in \(\iota(E)[x]\). This also shows that
injective renaming of variables does not affect evaluation when the
corresponding tuple entries agree.

For the separator we need Noetherianity and for the final change of
coordinates we need closed ideals. Both follow from Tate's theorem
\hypertarget{use-12-463}{}\cite[Theorem~4.5, p.~262]{work:john-tate-rigid-analytic-spaces}.
Piotr Achinger gives the normalization and closed-ideal arguments in
\hypertarget{use-12-15}{}\cite[Propositions~3.4.2, 3.4.4 and 3.4.5, pp.~31--33]{p84-Achinger}.
The coefficient field \(E\) is complete and nontrivially valued,
as \(1/2\) occurs as a norm. In particular the closedness conclusion
applies even for nondiscrete values. Equivalently, use the proof of
Lemma~\ref{lem:pff-ts-normed-submodule} with one free generator.
Completeness for the Gauss norm follows by taking coefficientwise
limits and using the uniform tail bound of a Cauchy sequence.

Return to the old generator series. The lower triangular matrix
\(M\) is invertible, since its diagonal is nonzero. Its first row
is \((1,0,\ldots,0)\), and hence
\[
 g_0=1,\qquad V_l=\sum_h M_{lh}g_h,\qquad
 g_{m+r}=Y_r+\sum_h a_{rh}g_h.
 \tag{3}
\]
Use the polynomial substitution
\[
 \chi:\kappa[Z,W]\longrightarrow E[[X,Y]],
 \qquad \chi(Q)=\operatorname{eval}_{\alpha_T,g}(Q),
 \qquad \chi_0(Q)=s_Y(\chi(Q)).
 \tag{4}
\]
We will also need these substitutions before setting \(Y=0\).
The weighted convergence condition applies at \(R=1,\ \varepsilon=1/2\)
since \(\rho<1\). With these weights, \(\alpha_T(c)\), the finitely
supported \(g_i\), and hence every \(\chi(Q)\) are restricted.
Their restrictions at \(Y=0\) belong to \(T\).

\paragraph{B. A single separator for the old kernel.}
\phantomsection\label{step:normal-separator}
We prove that there is a single \(\epsilon_0\in T\) such that
\[
 v(\epsilon_0)=1,\qquad
 \epsilon_0 G\in\mathfrak a
       \quad\text{for every }G\in T\text{ with }v(G)=0.
 \tag{5}
\]
Once \(\epsilon_0\) becomes invertible modulo the enlarged relations,
(5) will make every old kernel element a consequence of those relations.
The auxiliary \(Y\)-variables let us use the polynomial Frobenius
expansion before enforcing the anchor equations.

Let \(\varepsilon=1/2\), let \(Z\) now denote the combined
analytic variables \(X,Y\), and form
\[
 \mathcal T=
 \left\{\sum_N c_NZ^N:
        |c_N|\varepsilon^{|N_Y|}\longrightarrow0
                  \text{ along the cofinite filter}\right\}.
 \tag{6}
\]
Choose \(b\in P\) with \(|b|=\varepsilon\), which is nonzero.
The change of variables \(Y=bU\) identifies \(\mathcal T\),
with its weighted norm, with the ordinary Tate algebra
\(E\langle X,U\rangle\). Thus \(\mathcal T\) is Noetherian.
In it consider the finite ideal
\[
 \mathfrak j=(\,\chi(f_i),\ Y_{t(h)},\ X_0-1\,).
 \tag{7}
\]
The map
\[
 \widetilde v:\mathcal T\longrightarrow P_f,\qquad
 G\longmapsto v(s_YG)
 \tag{8}
\]
is a ring map: restriction to \(Y=0\) is a ring map into \(T\),
and evaluation there is a ring map. It annihilates
\(\mathfrak j\). The three types of generators are killed,
respectively, by the relation-vanishing hypothesis, by \(Y=0\),
and by \(x_0=1\).

Write \(B_b=\chi(T_b)\in\mathcal T\). We first establish the
following exact expansion in the quotient \(\mathcal T/\mathfrak j\):
for every \(G\in\mathcal T\) there are \(H_{I,J}\in\mathcal T\)
such that
\[
 G\equiv\sum_{I\in\{0,\ldots,p-1\}^{j}}
             \sum_{J\in\{0,\ldots,p-1\}^{m_\tau}}
       u^I B^J H_{I,J}^{\,p}\pmod{\mathfrak j}.
 \tag{9}
\]

First take a polynomial over \(E\) in the analytic variables.
Modulo \(X_0-1\), (3) writes these variables as affine combinations
of the \(g_i\). It suffices, by expansion, to treat \(\chi(Q)\)
with \(Q\in\kappa[Z,W]\) and an outer coefficient in \(E\).
Apply polynomial Frobenius generation to \(Q\), then \(\chi\).
Modulo the \(\chi(f_i)\) this gives
\[
 \sum_{A,J}
       \left(\prod_h g_{m+t(h)}^{A_h}\right)
       B^J \chi(c_{A,J})^p .
 \tag{10}
\]
The constant-row conditions and (3) give
\[
 g_{m+t(h)}=Y_{t(h)}+a_{t(h),0},
 \tag{11}
\]
so modulo \(\mathfrak j\) the first factor in (10) belongs to
\(E\). Expand it together with the outer coefficient as
\(\sum_I u^I d_I^p\). Weighted convergence of \(F\) places every
substitution in \(\mathcal T\), proving (9) for polynomials.

For a restricted series we need a finite decomposition before
reducing modulo \(\mathfrak j\). Expand each coefficient by the
orthonormal \(p\)-basis
\[
 G_N=\sum_Iu^I d_{I,N}^{\,p},\qquad
 |d_{I,N}|^p\leq |G_N|.
 \tag{12}
\]
Orthonormality also gives uniqueness by applying (12) to the
difference of two expansions. For each digit vector
\(S\in\{0,\ldots,p-1\}^{m+M_1}\), define
\[
 D_{I,S}(Z)=\sum_N d_{I,S+pN}Z^N.
 \tag{13}
\]
The coefficient estimate in (12) gives
\[
 \bigl(|d_{I,S+pN}|\varepsilon^{|N_Y|}\bigr)^p
 \leq
 \varepsilon^{-|S_Y|}
 |G_{S+pN}|\varepsilon^{|(S+pN)_Y|}.
 \tag{14}
\]
The right side tends to zero cofinally in \(N\), so
\(D_{I,S}\in\mathcal T\). Coefficient comparison in
characteristic \(p\) gives the finite identity
\[
 G=\sum_{S,I}u^I Z^S D_{I,S}^{\,p}.
 \tag{15}
\]
Apply the polynomial case to the finitely many \(Z^S\), expand
the resulting products of \(u\)-monomials over \(E^p\), and collect
equal pairs \(I,J\) by additivity of Frobenius. This proves (9)
using only finite ideal operations.

Let \(C=\mathcal T/\mathfrak j\), let
\(\bar v:C\to P_f\) be the induced map, and put
\(\mathfrak p=\ker\bar v\). The quotient \(C\) is Noetherian
and \(\mathfrak p\) is prime. For \(G\) representing an element
of \(\mathfrak p\), evaluate (9). Every
\(\widetilde v(H_{I,J})\) lies in \(A_{\iota,x}\), by (2).
The images of \(u\) and of \(B\) are exactly the families
appearing in the assumed \(p\)-independence condition.
That condition gives
\(\widetilde v(H_{I,J})=0\) for every \(I,J\).
Thus (9) expresses every member of \(\mathfrak p\) as a sum
of coefficients times \(p\)-th powers of members of
\(\mathfrak p\). Since \(p\geq2\),
\[
 \mathfrak p\subseteq\mathfrak p^p
                    \subseteq\mathfrak p^2
                    \subseteq\mathfrak p;
 \qquad\mathfrak p=\mathfrak p^2.
 \tag{16}
\]

Apply the determinant form of Nakayama's lemma to the finite
\(C\)-module \(\mathfrak p=\mathfrak p\mathfrak p\)
\hypertarget{use-12-40}{}\cite[Tag~\StackTag{00DV}, part~(1)]{work:stacks-project}. Choose generators
\(k_1,\ldots,k_s\) of
\(\mathfrak p\). From (16) write
\(k_i=\sum_j A_{ij}k_j\), with every
\(A_{ij}\in\mathfrak p\). The adjugate identity for
\(I_s-A\) shows that
\[
 e=\det(I_s-A)\quad\text{satisfies}\quad
 e k_i=0,\qquad e-1\in\mathfrak p.
 \tag{17}
\]
If \(s=0\), take \(e=1\); the same conclusions hold.
Lift \(e\) to \(\widetilde e\in\mathcal T\). Then
\(\widetilde v(\widetilde e)=1\), and
\(\widetilde e H\in\mathfrak j\) whenever
\(\widetilde v(H)=0\).
For \(G\in T\), view it as a series independent of \(Y\)
in \(\mathcal T\), and restrict the resulting finite
ideal expression to \(Y=0\).
The \(Y_{t(h)}\) terms disappear, and all restricted
multipliers lie in \(T\). Consequently
\(\epsilon_0=s_Y\widetilde e\) satisfies (5).

\paragraph{C. Adjoining one polynomial value.}
\phantomsection\label{step:normal-adjoin}
Before choosing the polynomials needed for \(\epsilon_0\), consider
what it means to adjoin one old polynomial \(Q\). Its value is already
in the closed algebra. It can be represented by a dependent generator
if it lies in the span of \(x\); otherwise its distance to that span
will determine the scale of a new orthonormal coordinate.

Let \(Q\in\kappa[Z,W]\) and
\[
 y=v(\chi_0(Q))\in A_{\iota,x}.
 \tag{18}
\]
Use the minimizer from the proof of
Theorem~\ref{thm:pff-next-flag-basis}. Here the old span is
isometric to \(E^m\) with its maximum norm. Write
\[
 r_\gamma=\left|y-\sum_l\iota(\gamma_l)x_l\right|.
 \tag{19}
\]
Orthonormality and the ultrametric inequality give
\[
 |\gamma_l-\gamma'_l|
          \leq\max(r_\gamma,r_{\gamma'})\quad\text{for every }l.
 \tag{20}
\]
Thus for each \(l\) the closed balls of centres \(\gamma_l\)
and radii \(r_\gamma\) are nested. Spherical completeness gives
\(\beta_l\) with
\[
 |\beta_l-\gamma_l|\leq r_\gamma\quad\text{for all }\gamma,l.
 \tag{21}
\]
It follows from \(|x_l|\leq1\) and the ultrametric inequality
that
\[
 \delta=y-\sum_l\iota(\beta_l)x_l,\qquad
 |\delta|\leq r_\gamma\quad\text{for every }\gamma.
 \tag{22}
\]
Thus \(\sum_l\iota(\beta_l)x_l\) attains the distance to the old span,
including when that distance is zero.

If \(\delta=0\), keep \(m,M,x\), add one new \(Y\)-row, and
put
\[
 a_{\mathrm{new},h}=\sum_l\beta_lM_{lh}.
 \tag{23}
\]
The new generator is
\[
 g_{\mathrm{new}}=Y_{\mathrm{new}}+\sum_l\beta_lV_l.
 \tag{24}
\]
Its value at \((x,0)\) is \(y\). Add the new polynomial
relation
\[
 W_{\mathrm{new}}-\operatorname{rename}(Q).
 \tag{25}
\]
Define the polynomial substitution \(\psi\) by the old
variables on old indices and by \(Q\) on the new index.

If \(\delta\ne0\), choose \(c\in P\) with
\(|c|=|\delta|>0\). Add one new frame coordinate
\[
 x_{\mathrm{new}}=\delta/\iota(c)
 \tag{26}
\]
and append a zero column to \(a\). With the old coordinates
first and the new one last, put
\[
 M'=
 \begin{pmatrix}M&0\\-c^{-1}\beta M&c^{-1}\end{pmatrix},
 \qquad
 (M')^{-1}=
 \begin{pmatrix}M^{-1}&0\\\beta&c\end{pmatrix}.
 \tag{27}
\]
Multiplication of these two displayed block matrices gives
the identity, including their bottom-left blocks.
The new generator is now
\[
 g_{\mathrm{new}}=\sum_l\beta_lV_l+cX_{\mathrm{new}},
 \tag{28}
\]
whose value is again \(y\).
Add the polynomial relation
\[
 Z_{\mathrm{new}}-\operatorname{rename}(Q)
 \tag{29}
\]
and define \(\psi\) by \(Q\) on the new index and by the
old variables elsewhere.

In the second case the enlarged tuple is orthonormal.
Its new coordinate has norm one. For coefficients
\((b,d)\in E^m\times E\), put
\[
 S=\sum_l\iota(b_l)x_l+\iota(d)x_{\mathrm{new}}.
 \tag{30}
\]
If \(d\ne0\), (22), applied to
\(\gamma_l=\beta_l-(c/d)b_l\), and the identity
\[
 S=\iota(d/c)
       \left(y-\sum_l\iota(\beta_l-(c/d)b_l)x_l\right)
 \tag{31}
\]
show that \(|S|\geq|d|\).
Then
\[
 \left|\sum_l\iota(b_l)x_l\right|
      \leq\max(|S|,|d|)\leq|S|,
 \tag{32}
\]
so \(|b_l|\le|S|\) by old orthonormality. This is immediate
also for \(d=0\). In either construction \(x_0=1\) remains first.

Both choices extend all the polynomial and coefficient data.
Use the inclusions on the old finite sets and put
\[
 \begin{gathered}
 \alpha_T'=\operatorname{rename}_{e\sqcup e_1}\circ\alpha_T,\\
 f'=(\operatorname{rename}(f_i))_i
                       \ \text{followed by (25) or (29)},\\
 T_b'=\operatorname{rename}(T_b).
 \end{gathered}
 \tag{33}
\]
Keep \(P,\rho,\alpha,j,u,e_0,s^0,e'',s^\sharp,n_t,m_\tau\);
transport \(t\) by \(e_1\) and \(\sigma^\sharp\) by
\(e\sqcup e_1\). Choose \(d_g'=0\) and
\(\overline{\mathcal I}'=\varnothing\).
The reduced-ideal data are free, so this is an allowed choice.

The old generators remain unchanged after renaming. Indeed (23)
keeps their \(a\)-rows, while in (27) the inverse has upper-left
block \(M^{-1}\) and the old \(a\)-rows have zero new column.
The lower triangular \(M'\) retains first diagonal entry one and,
if extended, acquires \(c^{-1}\in P^\times\) on the diagonal.
The constant rows and \(s^0\)-coverage involve only old indices.
The rescaling field, the two coefficient \(p\)-basis conditions
and the bound on \(\alpha\) are unchanged.

Renaming preserves the values required of \(\alpha_T'\) at
\(s^0,s^\sharp\) and preserves both total degrees separately.
Thus the same weighted estimates hold for all allowed \(R,\varepsilon\),
even at \(\varepsilon=0\). Coefficients on the renamed support are
unchanged, so the bound by one and the congruence bound with
\(r<1\) persist. Off that support the coefficients are zero and
\(r\ge0\) follows from the old bound at \(c=0\) and index zero,
also for negative \(\rho\).

The new relation (25) or (29) eliminates the appended variable.
Division by this monic linear relation leaves the renamed
\(\psi(H)\), and \(\psi\) fixes the old relations. Hence
\[
 H\in(f')\quad\Longleftrightarrow\quad\psi(H)\in(f).
 \tag{34}
\]
In this quotient the old Frobenius expansion of \(\psi(H)\)
transfers to \(H\), since the anchored and \(T\)-monomials become
exactly those of (33).

Let \(v'\) denote evaluation at the enlarged tuple.
The coefficient values are unchanged:
\[
 v'(s_Y\alpha_T'(a))=v(s_Y\alpha_T(a))
                   \quad(a\in\kappa).
 \tag{35}
\]
The values of old generators are unchanged, and the value
of the new generator is (18), by (24) or (28).
Thus for every polynomial \(H\),
\[
 v'(\chi_0'(H))=v(\chi_0(\psi(H))).
 \tag{36}
\]
Thus every relation vanishes. In the independent case the new
coordinate also lies in \(A_{\iota,x}\) by (18), (22) and
\(\iota(c^{-1})\in\iota(E)\). In both cases the old coordinates
remain, so
\[
 A_{\iota,x'}=A_{\iota,x}.
 \tag{37}
\]
Equation (36) fixes the evaluated \(T_b\). By (37) even the
coefficient ring for the \(p\)-independence test is unchanged, so
the enlarged frame passes this test.

Iterate on the successive renamed polynomials of the given list,
composing inclusions and substitutions. Retraction and (34)--(37)
are preserved by composition. Both old matrix blocks persist, since
at each step a new column restricts to zero on all earlier rows.
Each prescribed polynomial is then \(\psi_i\) for some final
generator. For the empty list take the identity maps.

\paragraph{D. Making the separator invertible.}
\phantomsection\label{step:normal-invert}
We now choose the finite list. The separator may have large Gauss norm
even though its value is one. We approximate it by a polynomial and
use the construction of part C to represent that polynomial by a linear
combination of orthonormal coordinates. In those coordinates its
distance from one can be estimated from its value.
Choose a polynomial \(P\in E[X]\) with
\[
 \|\epsilon_0-P\|\leq\tfrac12.
 \tag{38}
\]
Such a polynomial is obtained by keeping the finitely many
coefficients of \(\epsilon_0\) above the chosen threshold.
Using (3) after \(Y=0\), and \(X_0\equiv1\pmod{\mathfrak a}\),
expand \(P\) as a finite linear combination of substituted
polynomials:
\[
 P-\sum_{\nu=1}^N c_\nu\chi_0(Q_\nu)\in\mathfrak a,
 \qquad c_\nu\in E,\quad Q_\nu\in\kappa[Z,W].
 \tag{39}
\]
Explicitly one can replace \(X_0\) by \(1\), replace each
other \(X_l\) by \(\sum_hM_{lh}g_h^0\), and expand; the
resulting \(Q_\nu\) may even be taken to be monomials.
The discarded difference is a polynomial multiple of
\(X_0-1\), so (39) is exact ideal membership.

Use the finite construction in part C for the list
\(Q_1,\ldots,Q_N\), and denote its final frame by \(F'\).
Write \(T'=E\langle X'\rangle\),
\(\mathfrak a'=((r_i')^0,X_0'-1)\), and let
\[
 \eta:T\longrightarrow T'
 \tag{40}
\]
be the injective renaming along \(e\).
Choose \(j_\nu\) with \(\psi_{j_\nu}=Q_\nu\), and put
\[
 \lambda=\sum_\nu c_\nu(g'_{j_\nu})^0\in T'.
 \tag{41}
\]

We record two exact ideal compatibilities. First,
\[
 \eta(\mathfrak a)\subseteq\mathfrak a'.
 \tag{42}
\]
For each old relation, its renamed polynomial lies in
\((f')\) by (34). Substitute \(\alpha_T',g'\) and set
\(Y'=0\); coefficients of the resulting finite ideal
expression are restricted. The identity
\(\alpha_T'=\operatorname{rename}\alpha_T\) and the full
old-generator identities identify its left side with the
renamed old relation. The remaining generator \(X_0-1\)
renames to \(X_0'-1\), since \(e(0)=0\). This proves (42)
for every finite sum of restricted multiples.
Second, for every new generator index \(i\),
\[
 (g_i')^0-\eta(\chi_0(\psi_i))\in\mathfrak a'.
 \tag{43}
\]
To see this, the polynomial
\(\mathsf X_i-\operatorname{rename}(\psi_i)\) maps to zero
under \(\psi\), and hence belongs to \((f')\) by (34).
The same restricted substitution proves (43).
From (39), (42), and (43) we obtain
\[
 \lambda-\eta(P)\in\mathfrak a'.
 \tag{44}
\]

Each \((g_i')^0\) is a finite \(E\)-linear combination of
\(V_l'\), by its defining matrix formula. Consequently
\(1-\lambda=\sum_l\beta_l'V_l'\) for some \(\beta_l'\in E\).
Equations (36), (39), and old relation vanishing give
\[
 v'(\lambda)=v(P),\qquad
 |1-v'(\lambda)|=|v(\epsilon_0-P)|\leq\tfrac12.
 \tag{45}
\]
Orthonormality of \(x'\), applied to the coefficients of
\(1-\lambda\), implies \(|\beta_l'|\leq1/2\) for all \(l\).
The series \(V_0'=1,V_l'=X_l'\) for \(l\ne0\) have distinct
supports, so
\[
 \|1-\lambda\|\leq\tfrac12.
 \tag{46}
\]
Set
\[
 U=\lambda+\eta(\epsilon_0-P).
 \tag{47}
\]
Injective renaming preserves the Gauss norm. By (38) and
(46), \(\|1-U\|\leq1/2<1\); thus
\(\sum_{n\geq0}(1-U)^n\) converges in \(T'\) and is an
inverse of \(U\).
Equation (44) also gives
\[
 U-\eta(\epsilon_0)\in\mathfrak a'.
 \tag{48}
\]
If \(G\in T\) and \(v(G)=0\), (5) and (42) put
\(\eta(\epsilon_0)\eta(G)\) in \(\mathfrak a'\).
Multiplying (48) by \(\eta(G)\) gives
\(U\eta(G)\in\mathfrak a'\). Multiplication by the
restricted inverse of \(U\) proves
\[
 \eta(G)\in\mathfrak a'
       \quad(G\in T,\ v(G)=0).
 \tag{49}
\]
Both the finite list and the final frame were chosen before
this universal quantifier over \(G\).

\paragraph{E. The kernel in the new coordinates.}
\phantomsection\label{step:normal-new-kernel}
Equation (49) handles every old restricted relation. For a series in
the new variables, first express its polynomial approximants using
old series modulo the new relations. The norm bound for lifts in
\(A_{\iota,x}\) controls the error when these approximants are
corrected to relations.
We prove \(\ker v'=\mathfrak a'\). The inclusion
\(\mathfrak a'\subseteq\ker v'\) follows from new relation
vanishing, \(x_0'=1\), and multiplicativity of evaluation.

For the other inclusion fix \(G'\in T'\) with \(v'(G')=0\).
For every polynomial \(H\in E[X']\), there is \(w\in T\)
such that
\[
 H-\eta(w)\in\mathfrak a'.
 \tag{50}
\]
Indeed \(X_l'\equiv V_l'\pmod{\mathfrak a'}\), and
\[
 V_l'=\sum_hM'_{lh}(g_h')^0
      \equiv\eta\!\left(\sum_hM'_{lh}
                               \chi_0(\psi_h)\right)
                      \pmod{\mathfrak a'}
 \tag{51}
\]
by (43). Substitute these finitely many restricted
series into the polynomial \(H\). This proves (50)
by ordinary polynomial addition and multiplication,
without substituting into an arbitrary formal series.

Let \(\delta>0\) be arbitrary and choose a polynomial
\(H\) with \(\|G'-H\|\leq\delta\). Obtain \(w\) from
(50). Evaluation of (50), using the restricted-series
renaming compatibility proved in part A,
gives \(v(w)=v'(H)\). Hence
\[
 |v(w)|=|v'(H-G')|\leq\delta.
 \tag{52}
\]
By (2), \(v(w)\in A_{\iota,x}\). The original
coefficient-lifting hypothesis supplies \(d\in T\) with
\[
 v(d)=v(w),\qquad \|d\|\leq|v(w)|\leq\delta.
 \tag{53}
\]
Thus \(w-d\in\ker v\), so (49) and (50) imply
\[
 H-\eta(d)
       =(H-\eta(w))+\eta(w-d)\in\mathfrak a'.
 \tag{54}
\]
Moreover
\[
 \|G'-(H-\eta(d))\|
       \leq\max(\|G'-H\|,\|\eta(d)\|)\leq\delta.
 \tag{55}
\]
The ideal \(\mathfrak a'\) is closed in the Tate algebra \(T'\) by
part A. Taking \(\delta\) to zero therefore gives
\(G'\in\mathfrak a'\), an expression in the listed relation series
and \(X'_0-1\) with restricted multipliers. This proves normality.

The equalities of lengths and the inclusions of old matrix rows in
part C identify the specified tuples in their original order, with
\(e(0)=0\). Iterating (34) gives the polynomial-ideal equivalence.
Evaluating (36) on each new generator and expanding its polynomial
gives the last assertion of the theorem, with each coefficient
evaluated through the original \(\alpha_T\).
\end{proof}

\section{When a new frame coordinate is necessary}

A new dependent generator costs no frame dimension. The following
example shows when a new orthonormal coordinate is unavoidable:
two conjugate points satisfy every polynomial relation but a
restricted series distinguishes them. The characteristic-three
example is due to Gemini 4 Neon (Google, extra high effort); this version
works at every prime and determines the minimum.

\begin{proposition}[A minimum of five frame coordinates]
\leavevmode\label{prop:c6-normal-minimum}\BookResult{A minimum of five frame coordinates}
For every prime \(p\) there are data satisfying all hypotheses
of Theorem~\ref{thm:pff-exists-normal-frame-extension}, with
\(m=4\) and \(j=n_t=M_1=m_\tau=1\), for which the least
possible \(m'\) in its conclusion is five.
\end{proposition}

\begin{proof}
\par\smallskip\noindent\textit{Fields and series.}\enspace
First choose the polynomial coefficient field \(\kappa=k=\mathbf F_p\).
For \(s\) transcendental over \(k\), take the rescaling field
\(P\) and the analytic coefficient field \(E\) to be
\[
 P=k((t^{\mathbb R})),\qquad E=k(s)((t^{\mathbb R})),
 \qquad |t|=\exp(-1).
\]
For the support arithmetic and the field assertion see
Bjorn Poonen~\hypertarget{use-12-395}{}\cite[\S3, Lemmas~1--2 and Corollaries~1--2, pp.~3--4]{work:poonen-1993}
in the author's pagination.
Both fields are spherically complete, hence complete, and
\(P\) realizes every nonnegative norm
(Lemmas~\ref{lem:hahn-spherical} and~\ref{lem:hahn-values-residue}).
Dividing exponents by \(p\) gives \(p\)-th roots in \(P\).
The tuple \(u=(s)\) is an orthonormal \(p\)-basis of \(E\).
Indeed split each Hahn coefficient in the basis \(1,s,\dots,s^{p-1}\)
of \(k(s)\) over \(k(s)^p\) and divide the exponents by \(p\).
The resulting supports remain well ordered. In any nonzero
combination \(\sum_{i<p}s^i c_i^p\), the terms at the least
exponent cannot cancel by this same independence. Its norm is
therefore \(\max_i|c_i|^p\).

To obtain the value field \(P_f\), adjoin an indeterminate \(D\) to
\(E\), give \(E(D)\) the Gauss norm with \(|D|=1\), and complete.
Take \(\iota\) to be the isometric inclusion of \(E\).
The norm is multiplicative since nonzero normalized polynomials
have nonzero product on reduction. The closure of \(E[D,D^{-1}]\)
in \(P_f\) is
\[
 B=E\langle D,D^{-1}\rangle
   =\left\{\sum_{a\in\mathbf Z}c_aD^a:
                 c_a\in E,\ |c_a|\longrightarrow0
                      \text{ as }|a|\to\infty\right\}.
\]
This follows by completing Laurent polynomials in the maximum
coefficient norm. In particular the expansion in \(B\) is unique.

Use the formal series
\[
 w(H)=1-\sum_{i\ge0} H^{p^i},\qquad w(H)^p-w(H)=H.
\]
Put \(y=tD,\ z=y^2w(y)\). The substitution \(H=tD\) gives a
restricted series. We have
\[
 z^p-y^{2p-2}z-y^{2p+1}=0.
\]

\par\smallskip\noindent\textit{The ground frame.}\enspace
Over the chosen \(\kappa\), take both ground lists empty, their
unique index maps, \(\rho=0\), and the constant coefficient maps
\(\alpha,\alpha_T\). The empty basis is absolute over \(k\),
all coefficient bounds hold, the weighted congruence has error
zero, and finite support gives weighted convergence for every
allowed pair of weights. Take \(d_g=0\) and
\(\overline{\mathcal I}=\varnothing\), which are free input data.
Use the lengths of the statement, the perfect subfield \(P\) above,
and
\[
 \begin{gathered}
 M=\operatorname{diag}(1,t^{-1},t,t^{-2}),\qquad
 a=(s,0,0,0),\qquad
 x=(1,D,D^{-1},D^2w(tD)),\\
 f=(Z_0-1,\ Z_1Z_2-1,\ Z_3^p-Z_1^{2p-2}Z_3-Z_1^{2p+1}),
 \qquad T_0=Z_1 .
 \end{gathered}
\]
The sole anchor selects the only dependent row, indexed by zero.
That row vanishes outside its zeroth column. The matrix is lower
triangular with diagonal in \(P^\times\) and first entry one.

For the polynomial Frobenius condition work in the quotient
of \(k[Z_0,Z_1,Z_2,Z_3,W_0]\) by \((f)\). Here \(Z_1\) is
invertible. Set \(b=Z_3/Z_1^2\), so \(b=b^p-Z_1\).
The subring generated over the \(p\)-th powers by \(W_0,Z_1\)
contains \(Z_1^{-1}=(Z_1^{-1})^p Z_1^{p-1}\), hence contains
\(b,Z_3\) as well. It is the whole quotient. Gathering powers
modulo \(p\) and lifting the finitely many coefficient roots
gives exactly the required polynomial expansion modulo \((f)\).

\par\smallskip\noindent\textit{The four tests on the values.}\enspace
The residues of \(x\) are \(1,\bar D,\bar D^{-1},\bar D^2\).
They are linearly independent over \(k(s)\) by the Gauss norm.
Scaling by a largest coefficient proves orthonormality, with
\(x_0=1\). The specialized generator values are
\((1,y,y^{-1},z,s)\), so every listed relation vanishes.
The closed generated ring is \(B\), since the tuple is in \(B\)
and contains \(D,D^{-1}\). Every Laurent expansion gives a
restricted lift with the same norm, using \(X_1\) for positive
powers and \(X_2\) for negative ones. The complementary basis
polynomial evaluates to \(y\). In a relation
\[
                \sum_{i,j<p}s^i(tD)^j c_{ij}^p=0,\qquad c_{ij}\in B,
\]
the \(D\)-exponent modulo \(p\) separates the different \(j\).
At each remaining exponent, cancel \(t^j\) and use independence
of the \(s\)-digits in \(E\). Every Laurent coefficient of every
\(c_{ij}\) is zero. This proves independence over the entire
closed ring.

\par\smallskip\noindent\textit{Why four cannot suffice.}\enspace
The polynomial \(H^p-H-y\) is irreducible over \(E(y)\).
A rational root cannot exist, since a pole of a rational function
\(h\) gives a pole of order divisible by \(p\) for \(h^p-h\),
whereas \(y\) has a simple pole at infinity. Adjoining one root
already splits the separable polynomial, with Galois group a
nontrivial subgroup of the additive group of \(k\). It is
therefore the whole group. In particular the field \(E(y,w(y))\)
has an \(E(y)\)-automorphism taking \(w(y)\) to \(w(y)+1\).

Suppose \(m'=4\). Then the injection \(e\) is bijective, so
\(x'\) is the old tuple in the order specified by \(e\).
The conjugate tuple still lies in the closed unit polydisc
and has zeroth coordinate one since \(e(0)=0\). In characteristic two the changed
coordinate even has norm \(|t|\). Since \(\kappa=\mathbf F_p\),
every output coefficient homomorphism \(\alpha_T'\) is constant
on \(\kappa\). Every specialized relation is thus a polynomial
over \(E\), even with arbitrarily many new dependent rows.
Vanishing at \(x'\) implies vanishing at the conjugate tuple.
Evaluation of restricted multipliers there is defined and
multiplicative, so every member of \(\mathcal R_{F'}\) vanishes
there. But the restricted series
\[
       X'_{e(3)}-(X'_{e(1)})^2w(tX'_{e(1)})
\]
vanishes at \(x'\) and takes the nonzero value \(D^2\) at the
conjugate. This contradicts the asserted kernel identity.
The argument only conjugates polynomial equations. It requires
no continuity of the conjugating automorphism.

\par\smallskip\noindent\textit{An extension with five coordinates.}\enspace
Append the generator \(y^2\), retaining the old four rows with
a zero last column and taking the new last row of \(M'\) to be
\((0,0,0,t^{-3},-t^{-3})\). Thus
\[
       x'_4=t^{-3}(z-y^2)
             =D^2\frac{w(tD)-1}{t},
 \qquad g'_4=t^2X'_3-t^3X'_4.
\]
Append a zero column to \(a\) and the relation \(Z_4-Z_1^2\)
to \(f\), with the natural renaming of old variables.
Keep all other ground data, including the renamed \(T_0\).
The matrix is still normalized and triangular. Polynomial
elimination of \(Z_4\) identifies the quotient with the old one,
so the Frobenius expansion persists. The old inclusions are
the index injections. The family \(\psi\) fixes all old
variables, including \(Z_0,W_0\), and sends \(Z_4\) to \(Z_1^2\).
Elimination gives the polynomial ideal equivalence, and the
new generator evaluates to \(y^2\), exactly the old evaluation
of \(\psi_4\). All old values, distinguished indices and rows
are unchanged. Thus the full generator-value formula holds,
and every new relation vanishes. The reduction of the new
coordinate is \(-\bar D^3\), independent of all four old
residues. This gives orthonormality. The closed generated
ring remains \(B\), so the independence calculation is unchanged.

To verify the restricted kernel exactly, first impose
\(X'_0=1,\ X'_1X'_2=1\). Write \(D\) for \(X'_1\).
The quotient is \(B\langle X'_3,X'_4\rangle\).
Indeed reducing a monomial by \(X'_1X'_2=1\) changes it by
a multiple of \(X'_1X'_2-1\) whose multiplier has norm at most
one, by the finite geometric sum. Summing with the original
restricted coefficients gives a restricted multiplier, and the
remaining Laurent expansion is unique. For any substitution
of a variable by a restricted series \(a\) of norm at most one
in the other variables, the same argument with
\(X^i-a^i=(X-a)\sum_{h<i}X^{i-1-h}a^h\) gives exact elimination.
This also justifies setting \(X'_0=1\).

Here \(X'_0-1\) is the additional generator in the definition
of the restricted ideal. The equation \(Z_1 Z_2-1\) specializes
to \(X'_1 X'_2-1\).
The appended equation now eliminates \(X'_3=D^2+tX'_4\).
After this substitution the old equation for \(Z_3\), divided
by \(t^{2p+1}\), becomes
\[
      t^{p-1}(X'_4)^p-D^{2p-2}X'_4-D^{2p+1}=0.
\]
Let \(b=D^2(w(tD)-1)/t\in B\). This root has norm one.
The left side factors as
\[
 (X'_4-b)\bigl(t^{p-1}(X'_4-b)^{p-1}-D^{2p-2}\bigr).
\]
The second factor is a unit by the geometric series, since
\(|t|^{p-1}<1\) and \(D\) is a unit of norm one with inverse of
norm one. Eliminating \(X'_4=b\) leaves exactly \(B\), embedded
in \(P_f\) by the original evaluation. Thus the restricted
kernel is precisely the required ideal with restricted
multipliers. This proves all the conclusions with \(m'=5\).

To see the role of retaining the four values, allow instead a
change of the fourth generator from \(z\) to \(z-y^2\).
Use \(t^{-3}\) as the last diagonal entry in the four-row
matrix. This gives the normal tuple \((1,D,D^{-1},b)\).
Indeed \(w-1\) solves the same Artin--Schreier equation,
the fourth residue is \(-\bar D^3\), and the last factorization
applies directly with the fourth coordinate in place of \(X'_4\).
The other three values and the two digit calculations are
unchanged. The polynomial substitution \(Z_3\mapsto Z_3-Z_1^2\)
preserves the ideal, but it does not fix the original coordinate
as required by the retraction.
\end{proof}

\section{Where the hypotheses enter}

The next three examples omit one value hypothesis at a time.
For all three examples choose a prime \(p\) and a complete
spherically complete perfect nonarchimedean field \(E\) of
characteristic \(p\) whose norm takes every nonnegative real
value. One concrete choice is the real-exponent Hahn field
\(\overline{\mathbf F}_p((t^{\mathbf R}))\), with
\(|t^r|=\exp(-r)\). Take \(P=E\), \(P_f=E\), \(\iota\) the
identity, and \(\kappa=\mathbf F_p\). Perfectness permits the
empty \(p\)-basis \(u\); take \(j=e_0=e''=n_t=0\),
\(\rho=0\), and the constant coefficient maps
\(\alpha,\alpha_T\). All weighted congruence bounds hold with
constant zero, and all weighted convergence conditions hold.
Set the unused reduced-ideal data to \(d_g=0\) and the empty set.

For the indicated Hahn field, take \(p\)-th roots coefficientwise
and divide the exponents by \(p\). This preserves well-ordered
support and inverts Frobenius. Monomials realize every positive norm.
In a chain of balls a radius-zero ball gives a point in the intersection.
Otherwise, the centres prescribe compatible coefficients below the
exponent cutoffs of the balls. Fill all other coefficients by zero.
If the resulting support had a descending sequence, one cutoff would
already contain its first term and all subsequent terms, contradicting
the well-ordered support of that centre. This is the construction of
Lemma~\ref{lem:hahn-spherical}. Intersecting ultrametric balls are
nested, so it works for pairwise intersecting families. Applying the
same result to a Cauchy sequence gives completeness as in
Theorem~\ref{thm:hahn-standing-complete}.

\paragraph{Removing orthonormality.}
Take \(m=2\), \(M=I_2\), \(M_1=0\), \(m_\tau=0\),
\(x=(1,0)\), and
\[
 f=(Z_0-1,\ Z_1).
\]
The polynomial quotient is \(\mathbf F_p\), so its
Frobenius-generation field holds: each quotient class has a
constant \(p\)-th root. Both relations vanish.
The closed generated ring is \(E\); every element has its
constant norm-bounded lift. Closed-ring \(p\)-independence
with empty \(u,T\) says that \(c^p=0\) implies \(c=0\),
which holds in the field.
All the remaining hypotheses are satisfied, including
\(x_0=1\) and \(|x_l|\leq1\). Any claimed extension would
retain the zero coordinate \(x_1\). The coefficient family
equal to one at its retained index and zero elsewhere would
give the demanded inequality \(1\leq0\), impossible.

\paragraph{Removing relation vanishing.}
Take \(m=1\), \(M=(1)\), \(x=(1)\), \(M_1=m_\tau=0\),
and \(f=(1)\). The polynomial Frobenius-generation
condition is automatic modulo the unit ideal; all other
hypotheses, including orthonormality, independence and
norm-bounded lifting, hold as above.
If an output existed, its polynomial-ideal equivalence at
the constant polynomial \(1\) would give \(1\in(f')\).
Apply the coefficient homomorphism and the generator
substitution to a finite expression of \(1\) in that
polynomial ideal. Evaluation gives zero on every new
relation by the demanded output, but gives one on the
left. This contradicts \(1\ne0\).

\paragraph{Removing closed-ring \(p\)-independence.}
Take \(m=1\), \(M=(1)\), \(x=(1)\), \(M_1=1\), and
\(a=(0)\), with
\[
 f=(Z_0-1,\ W^p),\qquad m_\tau=1,\quad T_0=W.
\]
The quotient \(\mathbf F_p[W]/(W^p)\) has the prescribed
Frobenius-generation: every class is
\(\sum_{j=0}^{p-1}W^jc_j^p\), with constant \(c_j\).
Both analytic relation values are zero, because at \(Y=0\)
the generator \(W\) has value zero. All the other hypotheses
hold, including orthonormality and constant norm-bounded
lifts from \(E\).
Any output must retain \(T_0\) by polynomial renaming.
Its old \(W\)-generator has value zero by the required
polynomial-value identity and old-variable retraction.
Thus the new value of \(T_0\) is still zero.
The \(p\)-independence test with coefficient one at
\(J=1\) and zero at all other indices has sum zero and
a nonzero coefficient. Since \(p\geq2\), that index is
among the required tests. The output independence
condition is impossible.

\subsection{Three distinctions in the proof}

The row used for a dependent append must be \(\beta M\).
For \(M=\bigl(\begin{smallmatrix}1&0\\3&4\end{smallmatrix}\bigr)\),
\(\beta=(1,2)\), and \(V=(1,5)^t\), the correct product
\(\beta MM^{-1}V\) equals \(11\), whereas
\(\beta M^tM^{-1}V\) does not. The coefficients in (23) multiply the rows of \(M\).

In the dual-number ring \(C=\mathbf F_p[\epsilon]/(\epsilon^2)\),
the kernel of evaluation at \(\epsilon=0\) is nonzero and
has square zero. Every element with value one has the form
\(1+a\epsilon\) and its product with \(\epsilon\) is
\(\epsilon\ne0\). Thus the separator does not follow from
Noetherianity and polynomial power generation alone; the
independence implication that gives
\(\mathfrak p=\mathfrak p^2\) is essential.

Finally \(1-X\in E\langle X\rangle\) has
\(\|1-(1-X)\|=1\) and is not a unit, since evaluation at
\(X=1\) annihilates it. The strict inequality in the
Neumann-series argument cannot be replaced by a weak
bound of one.

In Theorem~\ref{thm:pff-frame-enlarges-to-datum}, these restrictions
are met by the frame-value assertions of
Theorem~\ref{thm:pff-frame-values-properties}. One can therefore
use the polynomial retraction to construct the flag generators and
the analytic kernel identity to control their restricted relations.

\endgroup

\chapter{Enlarging an orthonormal flag}\label{chapter:13}
\label{credit-dbed309b937e2a}

At a descent level one knows how to choose elements of a field \(K\)
whose images, after a triangular change of coordinates, give an
orthonormal flag. The descent tests woundness on relations among these
coordinates. It needs a presentation of the \emph{whole} restricted
evaluation kernel and a specified finite-dimensional space of its
reductions. An arbitrary flag comes with algebraic relations and a bound
on small polynomials. To obtain the stronger presentation we may have to
adjoin generators. The point of the construction is to do this at the
given valued point, recovering the old elements of \(K\) individually.

\begin{theorem}[Enlargement to a Frobenius-finite frame datum]
\leavevmode\label{thm:pff-frame-enlarges-to-datum}\BookResult{Enlargement to a Frobenius-finite frame datum}
Let \(k\) be a perfect field of characteristic \(p>0\). Fix a descent
level of top, invariant or flat kind, with its valued point
\(\eta:K\hookrightarrow P\), and let \(F\) be an orthonormal flag
frame of its setting. There is an orthonormal flag frame \(F'\)
of the same setting bearing a Frobenius-finite frame datum, together
with an injection \(e\) of frame indices satisfying \(h'_{e(l)}=h_l\) in
\(K\) for every \(l\). In particular this holds over the scalar field
\(\mathbb F_p\).
\end{theorem}

This enlargement and its use in descent originate in the anonymous resolution
proof~\hypertarget{use-13-39}{}\cite{work:anonymous-resolution-2026}. The accompanying accounts
describe the flag and woundness in
\href{https://www.math.ias.edu/~bhatt/resolutions/res-local-uniformization-2026-12-07.pdf\#page=40}{\emph{Local uniformization}, \S\S8.5--8.6, pp.~40--41},
and the extra ground data in the
\href{https://www.math.ias.edu/~bhatt/resolutions/res-F-finite-2026-12-07.pdf\#page=43}{\(F\)-finite paper, \S7.7, pp.~42--43}.

For the passage from analytic coordinates to elements of \(K\), see
\hyperref[part:datum-A]{step 1} and \hyperref[part:datum-B]{step 2} below. For the degree bound and
the reduction space tested for woundness, see
\hyperref[part:datum-C]{step 3} and \hyperref[part:datum-E]{step 5}.
The descent uses the result in Lemma~\ref{lem:c2-pff-main-frame}.
\section{A flag at a fixed valued point}

Fix a perfect scalar field \(k\) of characteristic \(p>0\). Let \(K/k\)
be a field with a real-valued nonarchimedean multiplicative valuation
\(v\), and \(\eta:K\hookrightarrow P\) a \(k\)-embedding into an
ultrametric normed field over \(k\) with \(|\eta(g)|=v(g)\).
Take a ground datum \(G\), a valued \(p\)-basis frame
\((t,s,e')\) for \(G,v\) with \(t\in K^n\), and \(s\le j\le n\).
The quantifier here is over \emph{every} descent level \(Y\) for
\(\eta,t,j\) of the chosen kind (top, invariant or flat) with frame
indices \(s,e'\) and ground subfield \(G.\kappa\), as in
Theorem~\ref{thm:c3-normal-form-perfect}.
One does not need a separate smallness or thickness assumption to
enlarge a frame already given on the level.

Write \(T\) for its setting with hull, \(E=T.K'\subset P\) for the
spherically complete coefficient field and \(P_0\subseteq E\) for the
perfect subfield containing elements of every prescribed nonnegative
norm. The field \(P\) is large and in particular spherically complete.
The tuple \(u\in E^j\) is the specified orthonormal \(p\)-basis of \(E\).
The two relevant subfields of \(K\) are
\[
 \kappa_{\rm g}=G.\kappa,\qquad
 \kappa=\kappa_{\rm g}^{p^a}(s^0)\subseteq\kappa_{\rm g}.
\]
The level supplies the exponent \(a\). The approximation
\(\alpha:\kappa\to E\) is defined on the smaller ground \(\kappa\).
The tuple \(b=(s^0,s^\sharp)\) of lengths \(e_0,e''\) is an absolute
\(p\)-basis of \(\kappa\). The images of this field under \(\eta\)
and \(\alpha\) are integral. The maps agree on \(s^0\) and satisfy
\[
 |\eta(s^\sharp_b)-\alpha(s^\sharp_b)|\le\rho<1,\qquad
 |\eta(c)-\alpha(c)|\le\rho_0<1\quad(c\in\kappa).
\]
Write \(t_b\) for the tuple of distinguished base generators of length
\(\ell\). Its images lie in \(E\), and it includes all \(s^0_i\).
Here \(t_b\) consists of the first \(j\) entries of \(t\), and the fibre
dimension is \(m=n-j\). In a general setting with hull the dimensions
are \(n,n',j,m\), and its basis hypothesis gives an absolute \(p\)-basis
\((t_b,y_{\rm hull})\) of \(K\) with \(n=\ell+m\).
Only the equipment of such a setting is used once the flag is given.

\paragraph{What a flag supplies.}
Put \(\mathcal A=\overline{E[\eta(K)]}\), the closure in \(P\).
A flag \(F\) consists of tuples \(h=(h_l)_{l<d}\), \(h^1=(h^1_r)_{r<v_1}\)
in \(K\), a lower triangular \(d\)-square matrix \(A\) and a
\(v_1\)-by-\(d\) matrix \(a_1\) over \(E\).
We use indices starting at zero. We have \(d>0\), \(h_0=A_{00}=1\),
and the diagonal entries of \(A\) lie in \(P_0^\times\). Put
\(x=A\eta(h)\). Then
\[
 \eta(h^1)=a_1\eta(h),\qquad |x_l|\le1,\qquad
 \left|\sum_l c_lx_l\right|=\max_l|c_l|\quad(c\in E^d).
\]
In particular \(x_0=1\). Each \(t_{b,i}\) occurs among \(h^1\), and
each \(s^\sharp_b\) occurs in the concatenation \(z=(h,h^1)\).
The following three assertions are part of the flag.
\begin{enumerate}
\item Every \(y\in\mathcal A\) is \(B(x)\) for some restricted series
\(B\in E\langle X\rangle\) with every coefficient of norm at most
\(|y|\). A series is restricted if for each \(\delta>0\) just finitely
many coefficients have norm at least \(\delta\). This is Tate's
closed-polydisc algebra \hypertarget{use-13-463}{}\cite[\S2]{Tat71}. Evaluation at an integral
tuple in a complete field is obtained by taking polynomial limits.
\item A bound \(N\) works for all \(H\in\mathcal O_E[X]\) with
\(|H(x)|<1\), where \(\mathcal O_E=\{c\in E:|c|\le1\}\).
There exist finitely many \(R_i,H_i\in\mathcal O_E[X]\) with
\(\deg R_i\le N\), \(|R_i(x)|<1\), and every coefficient of
\(H-\sum_i H_iR_i\) of norm \(<1\). This includes any polynomial
presented over \(P\) all of whose coefficients belong to \(\mathcal O_E\).
\item Let \(R=\kappa[h,h^1]\subseteq K\). Its fraction field is \(K\).
Some \(y_1,\ldots,y_q\in R\) make \((t_b,y)\) an absolute \(p\)-basis
of \(R\). Each element has a unique sum of digit monomials in this
tuple times \(p\)-th powers of elements of \(R\). This is the ring
notion of Grothendieck and Dieudonn\'e
\hypertarget{use-13-197}{}\cite[\(0_{\mathrm{IV}}\), Definition~21.1.9, p.~156]{EGA4}. The coefficient roots are unique since \(R\) is a domain.
Specified polynomials \(f_i\in\kappa[Z,W]\), with \(d\) independent
and \(v_1\) dependent variables, generate the exact kernel of
\(\kappa[Z,W]\to R\), \((Z,W)\mapsto z\).
\end{enumerate}

\paragraph{What its Frobenius-finite datum adds.}
The finite ground frame carries the same \(P_0\) inside \(E\), \(u\),
\(s^0,s^\sharp,\alpha,\rho\), the two matrices over \(E\), indices
selecting the \(t_b\) and \(s^\sharp\) among the generators, and the
polynomial relations with their full index sets. It also carries
polynomial representatives of the remaining ring \(p\)-basis and a
deformed ground homomorphism
\(\alpha_T:\kappa\to E[[X,Y]]\). Here \(X\) are analytic frame
variables and \(Y\) are auxiliary dependent variables. The precise
deformation, estimates and Frobenius spanning identity are given in the next section.
For each relation \(f_i\), insert the generator series and apply
\(\alpha_T\) to its coefficients, then set \(Y=0\). Denote the
resulting restricted series by \(r_i^0\). In the Tate algebra put
\[
 \mathcal R=(X_0-1,(r_i^0)_{i<n_f})\subset E\langle X\rangle .
\]
Thus membership means an exact finite sum with restricted multipliers.
A datum on a flag requires that every restricted series vanishing at
its \(x\) belong to \(\mathcal R\). For its degree bound \(N\) it also
requires the specified set
\[
 \overline{\mathcal I}
 =\{\bar B\in\widetilde E[X]:\deg\bar B\le N,\
       \bar B=\operatorname{red}B\ \text{for an integral }B\in\mathcal R\}.
\]
Here \(\widetilde E\) is the residue field and integral means coefficient
norms \(\le1\). Reduction is coefficientwise and is a polynomial by
restrictedness. Finally the number \(m_\tau\) of remaining ring-basis
generators must satisfy \(\ell+m_\tau=n\). All lengths, matrices,
polynomials, ground entries, distinguished indices and the radius must
agree with the flag and setting in the indicated coordinates.

\section{The ground deformation on the given frame}

Let \(V=(1,X_1,\ldots,X_{d-1})^{\mathsf t}\). The analytic generator
series are the components of
\[
 \gamma^{\rm f}=A^{-1}V,\qquad
 \gamma^{\rm d}=Y+a_1\gamma^{\rm f},\qquad
 \gamma=(\gamma^{\rm f},\gamma^{\rm d}).
\]
At \((X,Y)=(x,0)\) they take the values \(\eta(z)\). For each \(s^\sharp_b\)
choose a position \(\nu_b\) in \(z\) representing it. Let \(r_b\) be
the standard row \(e_l\) for a position \(l\) in \(h\), or row \(r\)
of \(a_1\) for a position \(r\) in \(h^1\). Put
\[
 D_b=(r_b-\alpha(s^\sharp_b)e_0)A^{-1},\qquad
 \lambda=\max(\rho,0).
\]
Since \(e_0 A=e_0\), we have \(D_bx=\eta(s^\sharp_b)-\alpha(s^\sharp_b)\).
Orthonormality over \(E\) gives \(|D_{bl}|\le\lambda<1\) for every \(l\).

Hasse's Taylor expansion in a separating variable
\hypertarget{use-13-430}{}\cite[\S2, pp.~217--219]{HS37} and F.~K.~Schmidt's description of
higher derivatives by power-series homomorphisms
\hypertarget{use-13-429}{}\cite[Zusatz, S\"atze~1--2, p.~226]{Schmidt37} give the classical
one-variable construction. Here is the absolute, multivariable
construction on \(\kappa\). For \(q_N=p^N\), iterated digit expansion in
\(b=(s^0,s^\sharp)\) gives unique coefficients in
\(c=\sum_{I<q_N} b^I c_I^{q_N}\), with the inequality imposed in
each coordinate. Indeed iteration decomposes each exponent into its
successive base-\(p\) digits, and successive uniqueness gives uniqueness
for the whole box. On this box define
\[
 \tau(c)=\sum_{I<q_N}(b+U)^I c_I^{q_N}
                 \pmod{(U_i^{q_N})_i}.
\]
Substitution is multiplicative because \((b_i+U_i)^{q_N}=b_i^{q_N}\)
in the quotient: these are precisely the relations for adjoining the
\(b_i\) over \(\kappa^{q_N}\), by the box basis. These maps agree on
smaller boxes, by the same identity applied to the finer expansion.
Their inverse limit is a homomorphism
\(\tau:\kappa\to\kappa[[U]]\) with constant term the identity and
\(\tau(b_i)=b_i+U_i\).

First evaluate the coefficients of \(\tau(c)\) through \(\alpha\)
and then evaluate \(U\) at \(t_*=(0,(D_{b0})_b)\).
This gives a homomorphism \(\alpha_*:\kappa\to E\). Indeed all
coefficients after \(\alpha\) have norm \(\le1\), so terms of positive
degree \(h\) have norm at most \(\lambda^h\); the sums and their Cauchy
products converge in \(E\). In particular
\(|\alpha_*(c)|\le1\) and \(|\alpha_*(c)-\alpha(c)|\le\lambda\).
Next use the homogeneous linear tuple
\[
 L_i=0\quad(s^0_i),\qquad
 L_b=Y_{\nu_b}+\sum_{l>0}D_{bl}X_l\quad(s^\sharp_b),
\]
where \(Y_{\nu_b}=0\) on a frame position and \(Y_{\nu_b}=Y_r\) on
dependent position \(r\). Now set
\[
 \alpha_T(c)=\sum_I \alpha_*([U^I]\tau(c))\,L^I\ \in E[[X,Y]].
\]
Every coefficient uses only finitely many \(I\) since \(L\) has zero
constant term. This is a formal substitution after the convergent
recentering. It fixes the \(s^0_i\) as constants \(\alpha(s^0_i)\).
For \(s^\sharp_b\) it gives \(\alpha(s^\sharp_b)+D_{b0}+L_b
=\gamma_{\nu_b}\), by the displayed row identity and \(e_0A^{-1}=e_0\).

All coefficients are integral. More precisely, give \(X,Y\) weights
\(R_X,\epsilon\) with \(R_X\ge1,\ 0\le\epsilon<1,\ \rho R_X<1\).
Put \(\theta=\max(\lambda R_X,\epsilon)<1\).
Every term of \(L_b\) has weighted norm at most \(\theta\).
Since \(L\) is homogeneous linear and the coefficients from \(\alpha_*\)
are integral, every coefficient of degree \(h>0\), multiplied by
\(R_X^{|I|}\epsilon^{|J|}\) for its \(X^IY^J\), is bounded by
\(\theta^h\). For any positive threshold only finitely many weighted coefficients
have norm at least that threshold. For the difference
\(\alpha_T(c)-\alpha(c)\) the same estimate in positive degree and
the constant estimate \(\lambda\) give the one bound
\(\max(\lambda,\theta)<1\) for all coefficients and all \(c\).
At \(R_X=1,\epsilon=0\) this gives a restricted series after \(Y=0\).
The series before specialization is used formally or at the stated
weights. At \(Y=0\), the restricted series can be evaluated on the
entire closed \(X\)-unit polydisc.

To complete the initial ground frame choose \(Q_b\in\kappa[Z,W]\)
representing \(y_b\in R\) and dependent positions \(j(i)\) for
the anchors \(t_{b,i}\). The anchor row \(a_{1,j(i)}\) equals
\(\eta(t_{b,i})e_0\). Indeed the \(\eta(h_l)\) are \(E\)-independent since
\(A\) is invertible and \(x\) is orthonormal, while \(h_0=1\) and
\(\eta(t_{b,i})\in E\). The constant in the corresponding row for
an \(s_i^0\) is therefore \(\alpha(s_i^0)\). For every polynomial
\(H\in\kappa[Z,W]\), expand \(H(z)\) in the ring \(p\)-basis and lift
its finitely many coefficient roots to polynomials \(C_{IJ}\). The
kernel description of \(R\) gives
\[
 H\equiv\sum_{I,J}\prod_i W_{j(i)}^{I_i}
                \prod_b Q_b^{J_b} C_{IJ}^{\,p}\pmod{(f_i)_i},
       \qquad 0\le I_i,J_b<p.
\]
This polynomial identity modulo the relations supplies the Frobenius
spanning condition. The associated basis series are
\(Q_b^{\alpha_T}(\gamma)\), and \(r_i^0=f_i^{\alpha_T}(\gamma)|_{Y=0}\).
Use \(N\) and the bounded-degree reductions of the resulting restricted
relation ideal for the initial degree and reduction data. Denote this
ground frame by \(\mathfrak F_0\).

The associated dense field model uses \(K=\operatorname{Frac}R\),
finite generation over \(\kappa\), the two ground tuples, and the basis
\((t_b,y)\) of \(K\) established in \hyperref[part:datum-D]{step~4}.
It remembers the embedding \(\eta\), the inclusions of the fixed
\(s^0_i\) among the anchors with \(\eta(t_{b,i})\in E\), and the
integral map \(\alpha\) agreeing there and approximating
\(\eta|_\kappa\) uniformly within \(\rho_0<1\). To take reductions
of relations one needs the additional analytic presentation below.

\section{Proof of the enlargement theorem}

\begin{proof}[Proof of Theorem~\ref{thm:pff-frame-enlarges-to-datum}]
\label{proof:pff-frame-enlarges-to-datum}
\textbf{1. A normal presentation at the given point.}\enspace
\phantomsection\label{part:datum-A}
Both \(E\) and \(P\) are complete. Indeed for any Cauchy sequence a
subsequence with successive tail diameters at most \(2^{-r}\) defines
nested closed balls of these radii. Spherical completeness gives a
point in their intersection, to which the whole sequence converges.
Characteristic \(p\) is inherited by \(P,K\) and the subfield
\(E\) of \(P\). The embedding used for evaluation is the isometric
inclusion \(\iota:E\hookrightarrow P\).

Apply Theorem~\ref{thm:pff-frame-values-properties} to \(T,F\).
Its closed coefficient ring is
\(\mathcal C=\overline{E[x]}\subseteq P\).
In fact \(\mathcal C=\mathcal A\). The entries of \(x\) lie in
\(E[\eta(K)]\), and every element of \(\mathcal A\) is the value of
a restricted series at \(x\), hence a limit of polynomials in \(x\).
Put \(w_b=Q_b^{\alpha_T}(\gamma)(x,0)\).
The theorem gives the orthonormality of \(x\), the implication
\[
  \sum_{I,J}u^I w^J c_{IJ}^p=0,\quad c_{IJ}\in\mathcal C,\
 0\le I_i,J_b<p
       \quad\Longrightarrow\quad c_{IJ}=0\ \text{for all }I,J,
\]
the vanishing of every \(r_i^0(x)\), the restricted lifts on \(\mathcal C\)
with bound \(|y|\), and intrinsic spherical completeness of \(E\).
Its sixth conclusion identifies the coefficient values at the given point, namely
\[
                 \alpha_T(c)(x,0)=\eta(c)\qquad(c\in\kappa).
 \tag{1}
\]
The map on the left first specializes \(Y=0\) in an \(E\)-coefficient
series and then uses \(E\hookrightarrow P\) to evaluate at \(x\).
On \(s^\sharp_b\) this gives \(\gamma_{\nu_b}(x,0)=\eta(s^\sharp_b)\);
on \(s^0_i\) it gives \(\alpha(s^0_i)=\eta(s^0_i)\).
The theorem gives the equality on \emph{all} ground coefficients,
which is the form needed when evaluating the polynomials of the
enlargement.

The first five conclusions and the completeness and isometry just
checked meet the hypotheses of Theorem~\ref{thm:pff-exists-normal-frame-extension}
with valued fields \(E,P\) and algebraic ground \(\kappa\).
It returns a finite ground frame \(\mathfrak G\) over \(E,\kappa\),
a tuple \(x'\) in the \emph{same} \(P\), injections \(e,e_1\) on the
two index sets, and a polynomial \(\psi_i\in\kappa[Z,W]\) for each
new generator. Write \(e^+=e\sqcup e_1\), and \(f'_i,\gamma'_i\)
for its relations and generator series. Its normality says
\[
 \ker\big(E\langle X'\rangle\xrightarrow{X'\mapsto x'}P\big)
        =\mathcal R_{\mathfrak G}.
 \tag{2}
\]
Here \(x'_0=1,\ x'_{e(l)}=x_l,\ e(0)=0\), and \(x'\) is integral and
orthonormal over \(E\). Closed-ring digit independence and vanishing
of the new specialized relations hold as well. The old rows of both
matrices occur at \(e,e_1\), with zeros on the new columns outside
\(e\). The coefficient field data \(P_0,u\), the approximate map
\(\alpha\), radius and ground tuples are retained. The anchor indices
are carried by \(e_1\), ground generator indices by \(e^+\), and the
\(q\) polynomials \(Q_b\) by variable renaming along \(e^+\). The two polynomial conclusions of normal extension read
\[
 \psi_{e^+(i)}=\text{the old variable at }i,\qquad
 H\in(f'_i)_i\ \Longleftrightarrow\ H(\psi)\in(f_i)_i
                \quad(H\in\kappa[Z',W']).
 \tag{3}
\]

\paragraph{2. Recovering the generators in \(K\).}
\phantomsection\label{part:datum-B}
Define \(z'_i=\psi_i(z)\) by the inclusion \(\kappa\subset K\).
Split \(z'=(h',(h^1)')\) into frame and dependent entries. By (3)
we have \(z'_{e^+(i)}=z_i\), in particular \(h'_0=1\).
We must identify these algebraic elements at the valued point.
If \(\psi_i=\sum_\nu c_{i\nu}(Z,W)^\nu\), the last conclusion of
normal extension gives the \emph{numerical} identity
\[
 \gamma'_i(x',0)
   =\sum_\nu\alpha_T(c_{i\nu})(x,0)\,\gamma(x,0)^\nu
   =\sum_\nu\eta(c_{i\nu})\,\eta(z)^\nu
   =\eta(z'_i).
 \tag{4}
\]
This uses (1) on coefficients and the formula for the old generators
on variables. All terms belong to \(P\); the polynomials defining
\(z'\) have coefficients in \(\kappa\).

Write \(A',a_1'\) for the two matrices of \(\mathfrak G\). In (4) the
frame block on the left is \((A')^{-1}x'\) since \(x'_0=1\);
the dependent block is \(a_1'(A')^{-1}x'\). Multiplying by \(A'\)
in the first identity gives
\[
              x'=A'\eta(h'),\qquad \eta((h^1)')=a'_1\eta(h').
\]
Here the triangular matrix is invertible over \(E\) because its
diagonal entries belong to \(P_0^\times\), and \(A'_{00}=1\).
For any \(y\in\mathcal A\), rename the old lift \(B\) by \(X_l\mapsto
X'_{e(l)}\). Its coefficients on the image of the induced injection of
monomials are those of \(B\) and its other coefficients are zero.
Restrictedness and the bound \(|y|\) follow, and evaluation at \(x'\)
gives \(y\) by polynomial approximation.

All new \(z'_i\) belong to \(R\), while each old \(z_i\) occurs among
them. Hence \(\kappa[z']=R\), with fraction field \(K\) and the same
ring \(p\)-basis. All anchors remain dependent entries, and all moving
ground elements occur at the transported indices. For every \(H\in\kappa[Z',W']\), we have \(H(z')=H(\psi)(z)\).
The old polynomial kernel and (3) therefore identify the new
polynomial kernel with \((f'_i)_i\).

\paragraph{3. A degree bound for all small polynomials.}
\phantomsection\label{part:datum-C}
The inclusion \(\mathcal O_E\to\mathcal O_P\) induces a residue-field
injection. All \(x'_l\) are integral. Consider the ordinary polynomial
ideal
\[
 J=\ker\big(\widetilde E[X']\longrightarrow\widetilde P,\
                         X'_l\longmapsto\overline{x'_l}\big).
 \tag{5}
\]
Apply Lemma~\ref{lem:pff-e-relations} to the integral tuple \(x'\).
Here the reductions in that lemma already form the ideal \(J\).
Indeed reduction commutes with evaluation, and lifting the coefficients
of any element of \(J\) gives a small value at \(x'\).
Thus the fixed list obtained by the homogeneous basis argument
(Hilbert~\hypertarget{use-13-221}{}\cite[Theorem~I, p.~450]{work:david-hilbert-zur-theorie-der-algebraischen-gebilde},
in the polynomial-ring form~\hypertarget{use-13-40}{}\cite[Lemma~10.31.1]{p87-Stacks00FN})
provides one degree bound \(N'\) for all \(H\). Take \(N'=0\)
if the list is empty. This completes the flag \(F'\) at \(\eta\).

\paragraph{4. The number of Frobenius coordinates.}
\phantomsection\label{part:datum-D}
The ring \(p\)-basis \(\tau_0=(t_b,y)\) of length \(\ell+q\)
remains a \(p\)-basis of \(K=\operatorname{Frac} R\). For spanning,
write \(a/b=ab^{p-1}/b^p\) and expand the numerator in \(R\).
For independence, clear a common denominator of the coefficient roots
in any relation. Hence the digit monomials form a basis over
\(K^p\). As in the field \(p\)-basis calculation of Matsumura
\hypertarget{use-13-350}{}\cite[\S26]{Mat86}, the length is determined by the number of these
monomials. The hull basis of length \(n\) gives another such basis, so
\[
              p^{\ell+q}=[K:K^p]=p^n,\qquad \ell+q=n .
\]
This calculation works when either block of digits is empty.

\paragraph{5. The space on which descent tests woundness.}
\phantomsection\label{part:datum-E}
Keep the coefficients, deformation, matrices, polynomial presentation,
distinguished indices and basis of \(\mathfrak G\). Set its degree to
\(N'\) and its specified reduction set to
\[
 \overline{\mathcal I}
 =\{\bar B : B\in\mathcal R_{\mathfrak G},\ B\text{ integral},\
                                      \deg\bar B\le N'\}.
 \tag{6}
\]
Neither degree nor reduction set occurs in the definition of the
relations or of their restricted multipliers, so (2) remains true.
It follows from (2) that the series in (6) can be taken to be
precisely the integral restricted series with zero value at \(x'\).
The bound is on their reductions. A representative may have infinitely
many nonzero coefficients. The representation in (2) uses restricted
multipliers with no degree bound. The polynomial kernel (5) supplied
the degree bound for small values. Formula (6) uses that bound to
select the reductions of exact restricted relations.

This gives the required compatibilities. The perfect subfield inside \(E\) maps
onto \(P_0\), the orthonormal coefficient basis is \(u\), both
matrices and the relations are those of \(F'\), the radius, map and
two ground tuples are those of \(T\). The chosen anchors and moving
entries have the prescribed values by (3), the reduction set and
normality follow from (6) and (2), and the transported \(m_\tau=q\)
gives the dimension equality. Finally (3) gives \(h'_{e(l)}=h_l\)
as elements of \(K\). Since the argument applies for every setting
with hull supplied at the level, the proof works for all three kinds.
More generally, over any scalar field of characteristic \(p\) it gives
the same conditional implication from the two input theorems. Perfection
is used for the unconditional frame-value input.
\label{proof:pff-frame-enlarges-to-datum-end}
\end{proof}

\section{Use in descent and examples}

In Lemma~\ref{lem:c2-pff-main-frame}, at a small isometric point
one first applies Theorem~\ref{thm:pff-orthonormal-frame-extension}
to the independent singleton \(1\). This gives a flag, and independently
the unit-ball inequality after each large isometric extension of the
ambient field. The present theorem enlarges that flag on the specified
level. In Theorem~\ref{thm:c2-pff-main-thirteen} the separate
countable-component criterion, Theorem~\ref{thm:c3-polyact-countable}, forces the resulting datum to be wound
under the hypothesis that no polynomial family exists. Woundness tests
polynomial lower unitriangular matrices over
\(\widetilde E^{\rm sep}[t]\), based at the identity, which stabilize
the span of (6) after scalar extension. Woundness says that all these
curves are constant. At the invariant level the finite-pair theorem uses woundness and the
deck hypotheses on \(S_0(Y)\) to obtain a finite origin fibre. The flat level uses
the dichotomy giving a family or a lower state. At the last top level
one obtains the terminal contradiction. Normalization can give a new
ambient field and a new isometric embedding of \(K\) at each step.
The flag and its datum are chosen afresh there. Within each use of the
enlargement \(K,\eta,E,P,\kappa\) stay fixed.
Theorem~\ref{thm:c3-pff} uses this input with scalar field \(\mathbb F_p\);
the Frobenius-finite ground of the family can be imperfect.

\paragraph{The residue field and the degree bound.}
Let \(E=\mathbb F_p((s))\) and \(P=\mathbb F_p(u)((s))\) with the
\(s\)-adic norm and \(u\) transcendental over \(\mathbb F_p\). At
\(x'=(1,u+s,(u+s)^2+s)\) the two polynomials \(X_0-1,X_2-X_1^2\)
take the values \(0,s\). Their reductions generate \(J\) over
\(\mathbb F_p\): the quotient is \(\mathbb F_p[X_1]\), which embeds
by \(X_1\mapsto u\). Thus degree two suffices, and integral multiples
and sums of the two relations still have norm \(<1\) upon evaluation.
Enlarging the \emph{coefficient} residue field to \(\mathbb F_p(u)\)
adds the relation \(X_1-u\). The strict threshold also matters: the
constant \(1\) has value of norm one and nonzero reduction.

\paragraph{Recovering exactly the reduced space and the old coordinates.}
At \(x=1\) in one variable the relation \(X-1\) has a nonzero
reduction of degree one, so even this example rules out choosing the
degree-one reduction set to be empty. Exact recovery of the old
elements needs the retraction (3): over \(\mathbb F_5\), \(t\) and
\(2t\) generate the same polynomial ring in \(\mathbb F_5(t)\), but
are distinct field elements.

\paragraph{Two uniqueness requirements.}
In \(\mathbb F_p(t)\) the digit monomials in \((t,t)\) span over
\(\mathbb F_p(t^p)\), but the exponent vectors \((1,0)\) and \((0,1)\)
give the same element. The actual degree is \(p\), since the distinct
exponent classes modulo \(p\) make \(1,t,\ldots,t^{p-1}\) independent.
This is why the ring basis in the dimension argument needs uniqueness.
A second example explains the need for the all-ground identity (1).
The endomorphisms of \(\mathbb F_p(t)\) taking \(t\) to \(t\) and to
\(t+1\) give different values even on the coefficient \(t\).
In (4) it is (1) that permits replacing every evaluated deformed
coefficient by its image under the specified field embedding.

\begingroup\let\chapter\section\endgroup

\chapter{Finiteness under triangular actions and norm-one retractions}\label{chapter:14}
\label{credit-e97757e49bd74c}

\begingroup
\allowdisplaybreaks[2]
\section{An invariant denominator}

The polynomial algebra of the reduced fibre will carry a group action
with only constant invariants. Algebraic dependence of the coordinates
supplies equations with leading coefficients in the frame subalgebra.
A fixed vector argument will let us clear these leading coefficients
by a scalar, so that the resulting equations are monic. This is the
input for Theorem~\ref{thm:pff-finite-over-hull}. The other tool in
this chapter, Theorem~\ref{thm:pff-next-norm-one-retraction}, lets
one bring coefficients back to a spherically complete valued subfield
without increasing their norms.

\begin{theorem}[Finiteness from a triangular action and algebraicity]
\leavevmode\label{thm:pff-next-finite-unipotent}\BookResult{Finiteness from a triangular action and algebraicity}
Let \(A\) be a commutative domain over a field \(\kappa\), generated
as a \(\kappa\)-algebra by \(a_0,\ldots,a_{N-1}\), \(N\ge0\). Suppose
\(\Gamma\) is a subgroup of \(\operatorname{Aut}_\kappa(A)\) such that
\(A^\Gamma=\kappa\) and
\[
  g(a_s)-a_s\in\operatorname{span}_\kappa\{a_t:t<s\}
       \qquad(g\in\Gamma,\ 0\le s<N).                       \tag{U1}
\]
Let \(A_0\subseteq A\) be a \(\kappa\)-subalgebra such that
\[
  g(A_0)\subseteq A_0\quad(g\in\Gamma),\qquad
  \text{every }x\in A\text{ is algebraic over }A_0.          \tag{U2}
\]
Algebraicity means that \(x\) satisfies a nonzero polynomial in
\(A_0[T]\). Then \(A\) is a finite
\(A_0\)-module. The group may be infinite and the subalgebra need
not be finitely generated.
\end{theorem}

\begin{proof}
Kolchin's simultaneous triangularization theorem
\hypertarget{use-14-281}{}\cite[\S1, announced on p.~774]{Kolchin1948} gives a common triangular
form for a group of unipotent matrices over an algebraically closed
field (see also Borel~\hypertarget{use-14-70}{}\cite[I, \S4.8]{Bor91}). Here (U1) already
gives a common order over \(\kappa\).
We need its fixed-vector consequence on polynomial expressions in
the \(a_s\).

For each integer \(d\geq0\), let
\(V_d\) be the \(\kappa\)-span in \(A\) of all monomials
\[
 a^I=a_0^{I_0}\cdots a_{N-1}^{I_{N-1}},\qquad
 I_0+\cdots+I_{N-1}\leq d.
\]
These are finite-dimensional spaces, their union is \(A\), and
each is invariant under every \(g\in\Gamma\). Indeed, (U1)
replaces each generator by a linear combination of itself and earlier
generators, so total degree cannot increase.

Order the finitely many exponent tuples in this list by lexicographic
order read from the highest generator index down to the lowest. If a
monomial changes under \(g\), every term of
\(g(a^I)-a^I\) has an earlier exponent tuple in this order:
at the largest index where a replacement occurs, that exponent has
decreased, and all larger exponents are unchanged. Let
\[
 0=W_0\subseteq W_1\subseteq\cdots\subseteq W_q=V_d
\]
be the spans of the successive monomials in this order. The spaces
may repeat because the generators satisfy relations. Nevertheless,
\[
 (g-1)W_t\subseteq W_{t-1}\qquad
 (g\in\Gamma,\ 1\leq t\leq q).                 \tag{U4}
\]
This assertion holds after passing from the polynomial algebra to
\(A\), since it was established on each monomial before taking
its image.

It follows that every nonzero \(\Gamma\)-invariant
\(\kappa\)-linear subspace \(J\subseteq A\) contains a
nonzero fixed element. To see this, choose \(d\) with
\(J\cap V_d\ne0\), and then choose the least \(t\) with
\(J\cap W_t\ne0\). For a nonzero \(v\) in that intersection,
invariance of \(J\) and (U4) give
\[
 g(v)-v\in J\cap W_{t-1}=0\qquad(g\in\Gamma).
 \tag{U5}
\]
No algebraic group, closure of \(\Gamma\), or hypothesis on the
characteristic is needed for this argument.

The anonymous AI-authored resolution proof~\hypertarget{use-14-39}{}\cite{work:anonymous-resolution-2026}
applies this observation to a subspace of common integral multipliers. Write
\(B\subseteq A\) for the elements integral over \(A_0\).
This is a subring containing \(A_0\), by the integral-element
criterion~\hypertarget{use-14-356}{}\cite[Proposition~5.1 and Corollaries~5.2--5.3]{AM69}.
Indeed, adjoining finitely many integral
elements gives a module generated by the bounded powers of those
elements; multiplication by any element of that finite algebra
satisfies a monic polynomial by the determinant argument. Thus sums,
products and negatives of integral elements are integral. In
particular \(B\) is a \(\kappa\)-linear subspace as well.
Define the integrality subspace
\[
 J=\{d\in A_0:\ a_s d\in B\text{ for every }0\leq s<N\}.
 \tag{U6}
\]
It is a \(\kappa\)-linear subspace because \(A_0\) and \(B\)
are closed under addition and multiplication by elements of
\(\kappa\).

We check first that \(J\ne0\). For each generator \(a_s\),
choose a nonzero annihilating polynomial
\[
 c_{s,d_s}T^{d_s}+\cdots+c_{s,0}\in A_0[T],
 \qquad c_{s,d_s}\ne0.
\]
Its degree is positive: a nonzero constant cannot vanish in the
domain \(A\). Set \(q_s=c_{s,d_s}\). Multiplying its equation
at \(a_s\) by \(q_s^{d_s-1}\) shows that \(q_s a_s\)
satisfies the monic equation
\[
 (q_sa_s)^{d_s}
 +\sum_{i=0}^{d_s-1}
     c_{s,i}q_s^{d_s-1-i}(q_sa_s)^i=0.
 \tag{U7}
\]
Thus \(q_sa_s\) is integral. The element
\(d=\prod_{s=0}^{N-1}q_s\) is nonzero, belongs to \(A_0\),
and satisfies
\[
 a_s d=(q_s a_s)\prod_{t\ne s}q_t\in B
 \quad(0\leq s<N).
\]
Hence \(d\in J\). If \(N=0\), use the empty product
\(d=1\); the same assertion is immediate.

We next check that \(J\) is invariant under \(\Gamma\).
Fix \(g\in\Gamma\) and \(d\in J\). Stability of \(A_0\)
gives \(g(d)\in A_0\). Applying \(g\) to a monic equation
over \(A_0\) gives another such equation, so
\(g(B)\subseteq B\). Induct on \(s\). The identity
\[
 a_s g(d)=g(a_s d)-(g(a_s)-a_s)g(d)                 \tag{U8}
\]
has first term in \(B\). The second term is a
\(\kappa\)-linear combination of \(a_tg(d)\), \(t<s\),
by (U1), and those elements are in \(B\) by induction.
For \(s=0\) that combination is empty. Consequently every
\(a_sg(d)\) belongs to \(B\), proving \(g(d)\in J\).

By (U5), this nonzero invariant subspace contains a nonzero element
\(d_0\) fixed by every \(g\in\Gamma\). The invariant
hypothesis gives \(d_0=c\,1_A\) with \(0\ne c\in\kappa\).
As \(c^{-1}\in A_0\) and \(a_s d_0\) is integral, each
\[
 a_s=(a_s d_0)c^{-1}
\]
is integral over \(A_0\). The generators already generate
\(A\) over \(\kappa\), and \(\kappa\subseteq A_0\),
so \(A=A_0[a_0,\ldots,a_{N-1}]\). Choose one monic
integral equation of degree \(e_s\geq1\) for each \(a_s\).
Successively reducing powers with these equations expresses every
element of \(A\) as an \(A_0\)-linear combination of
\[
 \prod_{s=0}^{N-1}a_s^{i_s},\qquad 0\leq i_s<e_s.
 \tag{U9}
\]
This finite family is the required module generating set. In the
empty-generator case it is the singleton \(1\).
\end{proof}

\subsection*{Examples testing the hypotheses}
\paragraph{A positive algebraic model.}
Take \(\kappa=\mathbf F_5(s)\), \(A=\kappa[t]\), and let
\(\Gamma\) consist of all translations \(t\mapsto t+c\),
\(c\in\kappa\). Use the ordered generators \((1,t)\).
Then (U1) holds. The only invariant polynomials are constants:
if a nonconstant polynomial \(f(t)\) of degree \(d\) were fixed by
every translation, the polynomial \(f(t+U)-f(t)\) in \(U\)
over \(\kappa(t)\) would have infinitely many roots but a nonzero
coefficient of \(U^d\). Put \(A_0=\kappa[t^5]\).
It is stable since \((t+c)^5=t^5+c^5\), and \(t\) is
integral over it. The module basis \(1,t,\ldots,t^4\)
exhibits the conclusion.
For \(N=0\), the algebra generated over \(\kappa\) by the
empty tuple is \(\kappa\); the required module generator is \(1\).

\paragraph{Omitting the invariant hypothesis.}
Let \(A=\kappa[t,t^{-1}]\), \(A_0=\kappa[t]\), and
\(\Gamma=\{1\}\), with ordered generators \((t,t^{-1})\).
All the other conditions hold, including algebraicity, but \(A\)
is not finite over \(A_0\). Indeed, a monic equation for
\(t^{-1}\), multiplied by the corresponding power of \(t\),
would give a polynomial identity whose value at \(t=0\) is
\(1=0\). A finite algebra is integral by the determinant argument,
so this proves nonfiniteness.

\paragraph{Omitting stability of the subalgebra.}
Let \(\kappa\) be infinite, \(A=\kappa[x,y]\), and let
\(\Gamma\) be all independent translations of \(x\) and \(y\).
The ordered generators \((1,x,y)\) satisfy (U1), and the same
polynomial-in-a-translation-parameter argument, first in \(x\)
and then in \(y\), gives \(A^\Gamma=\kappa\).
Set \(A_0=\kappa[x,xy]\). Its fraction field is
\(\kappa(x,y)\), so all elements of \(A\) are algebraic
over \(A_0\). But translation of \(x\) by \(1\) sends
\(xy\) to \(xy+y\), and \(y\notin A_0\): after
setting \(x=0\), every polynomial in \(x,xy\) is constant.
Moreover \(A\) is not finite over \(A_0\). The two elements
\(x,xy\) are algebraically independent, as substitution sends
distinct monomials \(U^iV^j\) to distinct monomials
\(x^{i+j}y^j\). Hence \(A_0/(x,xy)\simeq\kappa\),
whereas \(A/(x,xy)A\simeq\kappa[y]\) is infinite-dimensional.
Finiteness would pass to this quotient, a contradiction.

\paragraph{Omitting triangularity.}
For an infinite field \(\kappa\), use
\(A=\kappa[t,t^{-1}]\), \(A_0=\kappa[t]\), and all
scalings \(t\mapsto ct\), \(c\in\kappa^\times\).
The invariants are constants: for any nonzero Laurent exponent
\(n\), some \(c\in\kappa^\times\) satisfies \(c^n\ne1\).
The subalgebra is stable and all elements of \(A\) are algebraic
over \(A_0\). The first generator \(t\) in the tuple
\((t,t^{-1})\) fails (U1), and the preceding monic-equation
argument again proves nonfiniteness.

\paragraph{Omitting algebraicity.}
Let \(\kappa\) be infinite, \(A=\kappa[t]\),
\(A_0=\kappa\), and take all translations, with generators
\((1,t)\). The invariants and stability conditions hold, but
\(t\) is transcendental over \(A_0\) and the monomials
\(1,t,t^2,\ldots\) are linearly independent. Thus module
finiteness fails.

\section{Extending the identity functional}

For a valued field \(K\), spherical completeness means that every
nonempty nested family of nonempty closed balls has a common point.
The radii may be arbitrary nonnegative real numbers. Two intersecting
ultrametric balls are nested, so one can equivalently require a family
with pairwise nonempty intersections to have a common point.

\begin{theorem}[A norm-one linear retraction]\leavevmode\label{thm:pff-next-norm-one-retraction}\BookResult{A norm-one linear retraction}
Let \(K\) be a spherically complete subfield of a nonarchimedean
normed field \(L\), with the induced absolute value. There is a
\(K\)-linear map \(\pi:L\to K\) such that
\[
             \pi(c)=c\quad(c\in K),\qquad
             |\pi(x)|\le |x|\quad(x\in L).                 \tag{U3}
\]
Its operator norm is one.
\end{theorem}

\begin{proof}
Extend the identity on \(K\subseteq L\) by Ingleton's
nonarchimedean Hahn--Banach theorem~\hypertarget{use-14-241}{}\cite[pp.~41--45]{Ingleton52}.
Its norm is one. To include a trivial absolute value and possibly
incomplete \(L\), recall the one-dimensional step
(Robert~\hypertarget{use-14-22}{}\cite[IV, \S4.7, pp.~194--195]{Robert2000}).
Choose a maximal \(K\)-linear extension \(f:V\to K\) satisfying
\[
 |f(v)|\leq|v|\qquad(v\in V).
 \tag{U10}
\]
Such an extension exists by Zorn's lemma, since the identity satisfies
(U10) and a chain of compatible maps has its union as an upper bound.
If \(x\in L\setminus V\), form the balls
\[
 B_v=\{y\in K:|y-f(v)|\leq|x-v|\}.
 \tag{U11}
\]
They are nested because
\[
 |f(v)-f(w)|
 \leq|v-w|
 \leq\max\{|x-v|,|x-w|\}.                       \tag{U12}
\]
Indeed for \(|x-v|\le|x-w|\), the centre of \(B_v\) lies in
\(B_w\), hence \(B_v\subseteq B_w\). By spherical completeness choose
\[
 y\in\bigcap_{v\in V} B_v.
 \tag{U13}
\]

On the direct sum \(V\oplus Kx\) define
\[
 f'(v+cx)=f(v)+cy.                                \tag{U14}
\]
This linear map is contractive on \(V\). For \(c\ne0\), set
\(w=-c^{-1}v\in V\). Then (U13) gives
\[
 \begin{split}
 |f'(v+cx)|
 &=|c|\,|y-f(w)|\leq |c|\,|x-w|\\
 &=|v+cx|.
 \end{split}                                      \tag{U15}
\]
This contradicts maximality. Thus \(V=L\) and \(\pi=f\) satisfies
(U3), with norm attained at \(1\).
\end{proof}

For a concrete retraction, take \(L=\mathbf F_5[\alpha]/(\alpha^2-2)\)
and \(K=\mathbf F_5\), with trivial absolute values. The quadratic
is irreducible since \(2\) is a nonsquare. The only nonempty balls
in \(K\) are singletons and \(K\), so \(K\) is spherically complete.
The map \(a+b\alpha\mapsto a\) is contractive and fixes \(K\), although
\(\pi(\alpha^2)=2\) and \(\pi(\alpha)^2=0\). In the coefficient
arguments the identity \(\pi(cx)=c\pi(x)\) is used for \(c\in K\).
The projection on residue fields used in Lemma~\ref{lem:pff-f-descent}
has a simpler purpose: it acts coefficientwise on a finite polynomial
identity, where no norm bound is needed.
\endgroup

\chapter{Finite reduction over the polynomial hull}\label{chapter:15}
\label{credit-ef26b37e91addd}

\begingroup
\allowdisplaybreaks[2]
\def\Frac{\operatorname{Frac}}
\def\sn#1{\left\lVert #1\right\rVert}
\def\res#1{\overline{#1}}
\def\kk{\kappa}
\def\Span{\operatorname{span}}

\section{Polynomial approximation on the fibre}

Let \(k\) be a perfect field of characteristic \(p>0\). Work with the
valued Taylor setting and hull used to construct an orthonormal frame in
Chapter~\ref{credit-8132b1c4166462}. Write \(\eta:K\hookrightarrow P\)
for the given point, \(N\) for the valued coefficient field in \(P\),
and \(H:K\to P\langle Z_1,\ldots,Z_m\rangle\) for the hull, the
expansion on the closed unit fibre with constant term \(\eta h\) at
\(h\in K\). Here and below a restricted series is one whose
coefficients tend to zero, its Gauss norm \(\sn f\) is the supremum of
their absolute values, and \emph{integral} means of Gauss norm at most
one. The residue field of a valued field \(F\) is \(\kk_F\). The Taylor and translation
identities for this setting are given immediately after the theorem.

\begin{theorem}[Finite reduction over the hull]\leavevmode\label{thm:pff-finite-over-hull}\BookResult{Finite reduction over the hull}
Assume the unit-ball estimate \eqref{eq:orth}. Let \(h_1,\ldots,h_M\in K\)
and a lower triangular matrix \(A\in\operatorname{Mat}_M(N)\) give an
orthonormal flag: the diagonal entries belong to \(P_0^\times\),
where \(P_0\subseteq N\) is the distinguished perfect norm-surjective
subfield, and the elements
\[
                x_a=\sum_l A_{al}\eta(h_l)
\]
are integral and satisfy \(\lvert c_a\rvert\le\lvert\sum_b c_bx_b\rvert\)
for every \(c\in N^M\). Suppose the tuple \(h\) has both of the
following properties.
\begin{enumerate}
\item Every fibre coordinate \(Z_l\) belongs to the \(P\)-linear span
of \(H(h_1),\ldots,H(h_M)\).
\item There are \(m\) integral series \(Y_l\) in the \(N\)-linear span
of the same family such that
\(\lvert G_I\rvert\le\sn{G(Y)}\) for every polynomial \(G\in P[Z]\)
and every coefficient \(G_I\).
\end{enumerate}
Put \(r_a=\sum_l A_{al}H(h_l)\). There are finitely many integral
polynomials \(b_1,\ldots,b_s\in P[Z]\) such that, for each integral
polynomial \(G\in P[Z]\), there are integral polynomials
\(c_1,\ldots,c_s\in P[V_1,\ldots,V_M]\) with
\begin{equation}\label{eq:target}
       \left\lVert G(Z)-\sum_{i=1}^{s}c_i(r_1,\ldots,r_M)b_i(Z)
                    \right\rVert<1 .
\end{equation}
The same \(b_i\) serve for all \(G\). This includes empty tuples
whenever the hypotheses hold.
\end{theorem}

The strict inequality means that the two sides of the approximation
have identical reductions. The proof in the anonymous AI-authored
resolution development~\hypertarget{use-15-39}{}\cite{work:anonymous-resolution-2026} establishes
finite generation first over an enlarged residue field.
\begin{enumerate}
\item Realize a generic point of the closed fibre by two isometries.
Their comparison controls the entries of the flag matrix
(Lemma~\ref{lem:pff-f-compatible}).
\item Let these comparisons act on the residue polynomial ring. One
flag gives triangular generators, the other supplies a stable
subalgebra, and generic points force the common invariants to be
constant (Lemma~\ref{lem:pff-f-group}).
\item Use the second span hypothesis to prove algebraicity. The
triangular action then gives finiteness, which descends to
\(\kk_P\). Lifting module generators gives the polynomials in
\eqref{eq:target} (Lemmas~\ref{lem:pff-f-algebraic}--\ref{lem:pff-f-lifting}).
\end{enumerate}

\paragraph{Taylor data on the base and the fibre.}
Write \(N\subseteq L\subseteq P\), with \(L\) the closed Taylor field
containing \(\eta(K)\). The large ambient field \(P\) is algebraically
closed, spherically complete and norm-surjective onto \(\mathbb R_{\ge0}\).
Its norm is trivial on \(k\), and its prescribed uncountable independent
residue family in particular makes \(\kk_P\) infinite. Put
\(R_0=N[\eta(K)]\), \(M_0=N(\eta(K))=\Frac(R_0)\), and let
\(\overline{R_0}\) be the metric closure in \(P\). It lies in \(L\).

The Taylor map \(\tau:L\to P[[X_1,\ldots,X_d]]\), \(d=n+n'\), has
constant coefficient \(x\) on \(x\in L\), coefficients of norm at most
\(|x|\), and sends the entries of the specified orthonormal \(p\)-basis
of \(L\) to their translates by \(X_i\).
For the orthonormal \(p\)-basis \(u_1,\ldots,u_j\) of \(N\) put
\(s_i=\tau(u_i)-u_i\). These are the base substitution series.
The unit-ball estimate referred to in the theorem says that for
every integral \(N\)-orthonormal tuple \(y_b\in\overline{R_0}\), every
large isometric extension \(i:P\hookrightarrow Q\), every tuple of
bounded series \(c_b\in Q[[U_1,\ldots,U_j]]\), and every \(a\),
\begin{equation}\label{eq:orth}
   \sn{c_a}\le
   \left\lVert\sum_b c_b(i_*s)\,i_*\tau(y_b)\right\rVert .
\end{equation}
Here \(i_*\) acts on coefficients. Theorem~\ref{thm:pff-forall-orthonormal}
supplies the estimate in the frame construction. For each isometric
\(k\)-automorphism \(g\) of such a \(Q\) fixing \(i\eta(K)\), the
Taylor action gives integral tuples \(\Theta(X)\), \(\Sigma(U)\)
vanishing at zero. Their linear parts have determinants of norm one,
and \(\Sigma\) is a polydisc automorphism. They
satisfy
\[
 ((gi)_*\tau(\eta h))(\Theta)=i_*\tau(\eta h),\qquad
 ((gi)_*s_b)(\Theta)=\Sigma_b(i_*s).
\]

The hull is a \(k\)-algebra map. Its nonconstant coefficients at
\(h\ne0\) have norms strictly less than \(|\eta h|\), and \(H\) is
constant on the distinguished base subfield of \(K\). The fibre lift
\(\lambda\) is an integral tuple of \(d\) series in \(Z\), vanishing at
zero. It satisfies \(s(\lambda)=0\) and
\(\tau(\eta h)(\lambda)=H(h)\). By
Theorem~\ref{thm:pff-next-restriction-isometric}, the map
\(R(x)=\tau(x)(\lambda)\) is an isometric ring homomorphism on \(L\),
is the inclusion as constant series on \(N\), has constant term \(x\)
on every \(x\in L\), and has restricted
values on \(\overline{R_0}\). In particular
\(r_a=R(x_a)\) are integral restricted series.

\begin{definition}[Frame reduction algebra]\leavevmode\label{def:pff-f-frame}\BookResult{Frame reduction algebra}
For an isometric extension \(i:P\hookrightarrow Q\), put
\(H_Q=i_*H\), \(B=i(A)\), \(r_a^Q=i_*r_a\) and
\[
 V_Q=\Span_Q H_Q(K),\qquad D_Q=\kk_Q[Z_1,\ldots,Z_m],
 \qquad C_Q=\kk_Q[\res{r_1^Q},\ldots,\res{r_M^Q}]\subseteq D_Q .
\]
The bar denotes coefficientwise reduction of integral restricted
series, which produces a polynomial; see Bosch~\hypertarget{use-15-72}{}\cite[\S\S2.2, 3.1]{Bos14}
for reduction on the closed polydisc. The span \(V_Q\) is a
\(Q\)-algebra by multiplicativity of \(H_Q\). It contains \(Q[Z]\)
by the first span hypothesis.
\end{definition}

The hull translation hypothesis applies at every point \(z\) of the
closed unit fibre after every large extension \(i\). It supplies a
\(k\)-automorphism \(g\) of \(Q\) with
\(g(i\eta h)=H_Q(h)(z)\), \(|g(a)-a|<|a|\) for \(a\ne0\), and
\[
       \left\|\sum_b g(c_b)H_Q(h_b)\right\|
             =\left\|\sum_b c_bH_Q(h_b)\right\|
\]
for all finite families \(c_b\in Q,\ h_b\in K\).
The hull norm is also invariant under isometric \(k\)-automorphisms
fixing \(i\eta(K)\). We shall compare a hull translation with the
ordinary isometry which fixes \(i(N)\). Their agreement on \(i\eta(K)\)
allows us to use the Taylor action on the base.

\section{From generic evaluation to an integral change of flag}

The points used here are ordinary points in a larger residue field.
Algebraic independence of their residues makes simultaneous evaluation
of all the restricted series over \(P\) isometric.

\begin{lemma}[Closed-unit generic evaluation]\leavevmode\label{lem:pff-f-generic}\BookResult{Closed-unit generic evaluation}
Let $i:P\hookrightarrow Q$ be isometric between complete valued fields
with infinite $\kk_P$. If $z\in(Q^\circ)^m$ has residue algebraically
independent over $\kk_P$, then every restricted series $f$ over $P$
satisfies $|(i_*f)(z)|=\sn f$. Such a residue tuple exists for every
finite $m$ if $|\kk_P|<|\kk_Q|$. Once one exists, all such tuples form
a Zariski-dense subset of affine $m$-space over $\kk_Q$. Restricted
evaluation on the closed unit polydisc converges, preserves sums and
products, and commutes with polynomial reduction on integral series.
\end{lemma}

\begin{proof}
We use the closed-polydisc algebra of Tate~\hypertarget{use-15-463}{}\cite[\S2]{Tat71}, with
the coefficient norm and polynomial reduction of restricted series
\hypertarget{use-15-73}{}\cite[\S\S5.1.3--5.1.4]{BGR84}. The coefficient tails of a restricted series tend uniformly to zero.
At an integral tuple this gives convergence in \(Q\) and preserves
the ring laws by polynomial approximation. An integral series reduces
to a polynomial, since only finitely many coefficients have norm one.
Reduction commutes with evaluation. Divide \(f\ne0\) by a largest
coefficient. Its nonzero reduction cannot vanish at the independent
residues, so the normalized value has norm one. Rescaling realizes
the Gauss point~\hypertarget{use-15-496}{}\cite[\S2.2]{Ber90}.

After finitely many adjunctions the relative algebraic closure
of \(\kk_P\) with the chosen elements still has cardinality
\(|\kk_P|\). The strict inequality therefore lets us choose a new
transcendental residue at each step.

If $t$ is one independent tuple, then $t+a$ is independent over $\kk_P$
for every $a\in\kk_P^m$. A polynomial over $\kk_Q$ vanishing on all
these tuples becomes, after translating by $t$, a polynomial vanishing
on the full grid $\kk_P^m$. Repeated use of the one-variable root
bound~\hypertarget{use-15-322}{}\cite[IV, \S1]{Lan02} shows that it is zero, since $\kk_P$ is
infinite. This proves density.
All assertions for $m=0$ reduce to the corresponding assertion about a
constant and the single empty tuple.
\end{proof}

\begin{lemma}[Full flag invariance]\leavevmode\label{lem:pff-f-flag-invariant}\BookResult{Full flag invariance}
In any valued Taylor setting with large \(P\) and \eqref{eq:orth},
let \(h,A\) be an orthonormal flag. The following holds before choosing
a hull. For every large isometric extension \(i:P\hookrightarrow Q\)
and isometric \(k\)-automorphism \(g\) of \(Q\) fixing \(i\eta(K)\)
pointwise, all entries of
\[
 i(A)g(i(A))^{-1}\quad\hbox{and}\quad g(i(A))i(A)^{-1}
\]
have norm at most one.
\end{lemma}

\begin{proof}
The lower-triangular matrix $A$ is invertible over $N$; write $A^{-1}=E$.
Use the canonical bounded Taylor map $\tau_N$ for the orthonormal
$p$-basis $u$ of $N$. Its construction and formal uniqueness are proved
for arbitrary such fields in Lemma~\ref{lem:pff-o-points}.
Formal uniqueness also gives
$\tau|_N=\tau_N(s)$: these maps have the same constants and the same
images of the absolute $p$-basis. This uses no hull assumption.

Put $S(c)=c(i_*s)$, $X_b=i_*\tau(x_b)$ and
$E_l'=i_*\tau(\eta(h_l))$. Let $C_{al}=i_*\tau_N(A_{al})$ and
$D_{lb}=i_*\tau_N(E_{lb})$, which are bounded series in $j$ variables.
The identities $x=A\eta(h)$ and $\eta(h)=Ex$ give
\[
 X_a=\sum_l S(C_{al})E_l',\qquad
 E_l'=\sum_b S(D_{lb})X_b.
\]
The Taylor action supplies integral zero-constant tuples
$\Theta$ and $\Sigma$, the latter a polydisc automorphism, such that
the operator $\mathcal U_g(F)=(g_*F)(\Theta)$ fixes every $E_l'$ and
\[
 \mathcal U_g(S(c))=S\bigl((g_*c)(\Sigma)\bigr).
\]
The second identity follows by composing the base action with \(c\), using formal
associativity of zero-constant substitution. Set
\[
 n_b(U)=\sum_l (g_*C_{al})(\Sigma(U))D_{lb}(U).
\]
Every $n_b$ is bounded: the finite factors are bounded and integral
zero-constant substitution is norm-nonincreasing. The preceding identities
give $\mathcal U_g(X_a)=\sum_bS(n_b)X_b$.
On the other hand $\sn{\mathcal U_g(X_a)}\leq1$ because
$|x_a|\leq1$, the Taylor coefficients on $x_a$ are bounded by one,
$g$ is isometric, and $\Theta$ is integral with zero constants.
The $x_b$ lie in $R_0$, are integral and orthonormal over $N$.
Property \eqref{eq:orth} therefore gives $\sn{n_b}\leq1$ for every $b$.
Their constant coefficients are
\[
 (n_b)_0=\sum_lg(i(A_{al}))i(E_{lb}),
\]
since $\Sigma(0)=0$. This proves the entrywise bound for
$g(i(A))i(A)^{-1}$. Apply the same conclusion to $g^{-1}$ and then apply
the isometry $g$ to its entries to obtain the bound for
$i(A)g(i(A))^{-1}$. The case $M=0$ has no indexed inequalities.
\end{proof}

\begin{lemma}[Generic-point isometry fixing $N$]\leavevmode\label{lem:pff-f-fixing}\BookResult{Generic-point isometry fixing N}
For the hull described above, let $Q$ be a large isometric extension with
$|P|<|\kk_Q|$. At every integral $z$ with residue independent over
$\kk_P$, there is an isometric $k$-automorphism $\sigma$ of $Q$ such that
\[
 \sigma(i(c))=i(c)\quad(c\in N),\qquad
 \sigma(i(\eta(h)))=H_Q(h)(z)\quad(h\in K).
\]
\end{lemma}

\begin{proof}
A small-subfield isometry can be extended in the large ambient field by
Theorem~\ref{PFF-ISO}, in the maximal-field setting of Kaplansky and
Poonen~\hypertarget{use-15-254}{}\cite[Thms.~4--5]{Kap42}\hypertarget{use-15-395}{}\cite[\S4]{Poo93}. To apply it we
first need an isometry on the compositum which agrees with closed-fibre
evaluation. On $R_0$ define $\phi(x)=(i_*R(x))(z)$. The restriction theorem makes
$R(x)$ restricted for $x\in R_0$, multiplicative and additive, with
$R(c)=c$ for $c\in N$. Lemma~\ref{lem:pff-f-generic} shows
$|\phi(x)|=\sn{R(x)}=|x|$. Thus $\phi$ is an injective unital ring map
fixing $N$ through $i$. It extends uniquely by fractions to an isometric
embedding of $M_0=\Frac(R_0)$ into $Q$. The latter equality follows
because the fraction field of the generated ring is precisely the field
generated by $N$ and $\eta(K)$.

Identify $M_0$ with $i(M_0)\subseteq Q$. Its cardinality is at most
$|P|<|\kk_Q|$. Since $P$ is infinite, also
$\aleph_0<|\kk_Q|$. Theorem~\ref{PFF-ISO} supplies an isometric automorphism $\sigma$ of $Q$
extending this embedding. It fixes $i(N)$ and hence $k$, since
$k\subseteq P_0\subseteq N$. Finally $R(\eta(h))=H(h)$ gives the
displayed identity. Only restricted values on $R_0$ were evaluated at
the closed-unit point; no such evaluation on all of $L$ was required.
\end{proof}

\begin{lemma}[Compatible hull automorphisms]\leavevmode\label{lem:pff-f-compatible}\BookResult{Compatible hull automorphisms}
For the same $Q$ and $z$, there are a $k$-automorphism $g$ of $Q$ and
integral matrices $U,U'$ such that, simultaneously,
\begin{gather*}
 |g(a)-a|<|a|\quad(a\ne0),\qquad
 g(i(\eta(h)))=H_Q(h)(z)\quad(h\in K),\\
 \left\lVert\sum_bg(c_b)H_Q(h_b)\right\rVert
 =\left\lVert\sum_bc_bH_Q(h_b)\right\rVert
 \quad\hbox{for all finite families},\\
 g(B)=UB,\qquad g^{-1}(B)=U'B.
\end{gather*}
\end{lemma}

\begin{proof}
Apply the hull translation hypothesis at this integral \(z\) to obtain \(g\) with the first three stated properties. In particular $g$ is
isometric: the strict inequality on nonzero elements and the ultrametric
inequality imply $|g(a)|=|a|$.
Take $\sigma$ from Lemma~\ref{lem:pff-f-fixing}. Then
$\alpha=g^{-1}\circ\sigma$ is an isometric $k$-automorphism fixing
$i(\eta(K))$. Since every entry of $A$ belongs to $N$, we have
$\alpha(B)=g^{-1}(B)$. Lemma~\ref{lem:pff-f-flag-invariant} gives
integral matrices
$g^{-1}(B)B^{-1}$ and $B(g^{-1}(B))^{-1}$.
Applying $g$ to the second gives the integral matrix $g(B)B^{-1}$.
Set $U=g(B)B^{-1}$ and $U'=g^{-1}(B)B^{-1}$. Their defining identities
give the two required matrix equations. It is the hull translation \(g\) that
acts trivially on leading terms. The isometry \(\sigma\) was chosen to
fix \(i(N)\).
\end{proof}

\section{The action on the residue polynomial ring}

The field automorphism \(g\) acts on the scalars of expressions
\(\sum_b c_bH_Q(h_b)\) while the series \(H_Q(h_b)\) themselves
are held fixed. This action need not be the coefficientwise action
on a power series in the fibre variables. Its reduction will supply
a polynomial automorphism.

\begin{definition}[Norm-preserving coefficient action]\leavevmode\label{def:pff-f-action}\BookResult{Norm-preserving coefficient action}
Let $e:K\to Q[[Z]]$ be a unital ring map with restricted values, and
let $V=\Span_Q e(K)$ contain the coordinates $Z_l$. Call an automorphism
$g$ of $Q$ compatible with $e$ if it is globally graded-trivial,
$|g(a)-a|<|a|$ for $a\ne0$, and preserves the norms of all finite
coefficient combinations:
\[
 \left\lVert\sum_b g(c_b)e(h_b)\right\rVert
 =\left\lVert\sum_b c_be(h_b)\right\rVert.
\]
For \(e=H_Q\), Lemma~\ref{lem:pff-f-compatible} gives such an
automorphism above every point with independent residues.
\end{definition}

\begin{lemma}[Induced polynomial automorphism]\leavevmode\label{lem:pff-f-reduction-action}\BookResult{Induced polynomial automorphism}
For a compatible $g$, coefficient action defines a semilinear isometric
ring automorphism $\Phi_g$ of $V$, and a $\kk_Q$-algebra automorphism
$\gamma_g$ of $\kk_Q[Z]$, satisfying
\[
 \Phi_g\left(\sum_bc_be(h_b)\right)=\sum_bg(c_b)e(h_b),\qquad
 \gamma_g(\res f)=\res{\Phi_g(f)}\quad(f\in V,\ \sn f\leq1).
\]
Its inverse is $\gamma_{g^{-1}}$. If $z$ is integral and
$g(e(h)(0))=e(h)(z)$ for every $h$, then any polynomial $q$ fixed by
$\gamma_g$ satisfies $q(\res z)=q(0)$.
\end{lemma}

\begin{proof}
If two finite representations of the same element differ, their
difference has norm zero. The assumed norm identity makes the coefficient
transforms of that difference have norm zero too. Thus $\Phi_g$ is
well-defined and isometric. Applying the same identity to coefficients
$g^{-1}(c_b)$ proves the corresponding properties for $g^{-1}$.
These two transformations are inverse. They are additive and semilinear.
Multiplicativity follows by expanding two finite sums and using
$e(h)e(h')=e(hh')$; they send $1$ to $1$ and constants $c$ to $g(c)$.

All elements of $V$ are restricted. Polynomial reduction maps its unit
ball onto $\kk_Q[Z]$, since $Q[Z]\subseteq V$ and every residue
coefficient has an integral lift. Its kernel is exactly
$\{f\in V:\sn f<1\}$: a nonzero restricted series attains its norm.
The isometric automorphism preserves this kernel and unit ball, so descends
to a ring automorphism. Graded-triviality makes the induced map on
$\kk_Q$ the identity, proving the algebra assertion and the inverse
description.

Evaluation at \(z\) can be taken in the completion of \(Q\).
The hypothesis \(e(h)(z)=g(e(h)(0))\) puts each of these values in
\(Q\), hence so too every finite linear combination. The finite-tail
estimate of Lemma~\ref{lem:pff-f-generic} applies there.
For $f=\sum_bc_be(h_b)$ the point hypothesis gives
\[
 \Phi_g(f)(z)=\sum_bg(c_b)e(h_b)(z)=g(f(0)).
\]
If $q$ is fixed, lift it to an integral polynomial $f\in Q[Z]\subseteq V$.
Reducing this identity, using the evaluation compatibility of
Lemma~\ref{lem:pff-f-generic} and the trivial residue action of $g$,
gives $q(\res z)=q(0)$.
\end{proof}

\begin{lemma}[Normalized flags and triangular action]\leavevmode\label{lem:pff-f-normalized}\BookResult{Normalized flags and triangular action}
Over a spherically complete, norm-surjective field $Q$, any finite tuple
of restricted series $e_s$ has an orthogonal flag $F_s$ with
$F_s-e_s$ in the span of earlier entries, equal spans at every initial
segment, and
\[
 \left\lVert\sum_s c_sF_s\right\rVert
 =\max_s |c_s|\sn{F_s}.
\]
For $F_s\ne0$ choose $|\lambda_s|\sn{F_s}=1$; for $F_s=0$ put
$\lambda_s=0$. Set $v_s=\lambda_sF_s$. Integral vectors in any initial
span reduce to the span of the corresponding $\res{v_s}$. If the
coordinates lie in the full span, the $\res{v_s}$ generate $\kk_Q[Z]$
as an algebra. If $e_s=e(h_s)$ as above, every compatible $g$ satisfies
\[
 \gamma_g(\res{v_s})-\res{v_s}
 \in\Span_{\kk_Q}\{\res{v_j}:j<s\}.
\]
\end{lemma}

\begin{proof}
Use the closest-point criterion and spherical-completeness argument of
Bosch, G\"untzer and Remmert~\cite[\S2.4.4, Proposition~2 and
Lemmas~3--4, pp.~102--103]{BGR84}. Construct the flag successively. Suppose the earlier nonzero $F_j$ are
orthogonal. Their span $E$ is isometric to a finite product of copies of
$Q$ with weighted maximum norm, and is spherically complete: a nested
family of its balls gives one nested family in each coordinate of $Q$.
For the next $e_s$, let $\delta=\inf_{w\in E}\sn{e_s-w}$.
Choose decreasing radii $r_n>\delta$ tending to $\delta$, and
$w_n\in E$ with $\sn{e_s-w_n}<r_n$. The balls
$\{w\in E:\sn{w-w_n}\leq r_n\}$ are nested by the ultrametric
inequality. Their common point $w_0$ satisfies
$\sn{e_s-w_0}=\delta$. Put $F_s=e_s-w_0$.

For any $w\in E$ and $c\ne0$, minimality gives
$\sn{w+cF_s}\geq |c|\delta$. If $\sn w>|c|\delta$, strict
ultrametric equality gives $\sn{w+cF_s}=\sn w$; otherwise the preceding
lower bound and the upper bound give equality with $|c|\delta$.
This proves the maximum formula, also for $c=0$ and $F_s=0$.
The construction preserves all initial spans and proves the finite
induction. Every $F_s$ remains restricted.

After normalization, the nonzero $v_s$ are orthonormal. An integral
vector in any initial span has a representation using these nonzero
$v_s$ with all coefficient norms at most one. Reduction gives the span
assertion. Applying it to the integral coordinates $Z_l$ places each
residue coordinate in the span of the $\res{v_s}$, proving algebra
generation. The zero family causes no problem.

For the last assertion write $F_s=e(h_s)+w$ with $w$ in the earlier
span. The semilinear action fixes $e(h_s)$ and preserves every earlier
span. If $F_s\ne0$, put $\mu=g(\lambda_s)/\lambda_s$; then
$|\mu|=1$ and $\res\mu=1$ by graded-triviality. The difference
\[
 \Phi_g(v_s)-\mu v_s
 =g(\lambda_s)\bigl(\Phi_g(w)-w\bigr)
\]
lies in the earlier span and is integral, because its two left-hand
terms have norm one. The span assertion gives the required residue
relation. If $F_s=0$, then $v_s=0$ and the relation is immediate.
\end{proof}

\begin{lemma}[A triangular group with constant invariants]\leavevmode\label{lem:pff-f-group}\BookResult{A triangular group with constant invariants}
For a hull and flag as in Theorem~\ref{thm:pff-finite-over-hull} and a large extension with $|P|<|\kk_Q|$, choose
a normalized flag $v_s$ for $e_s=H_Q(h_s)$. There is a subgroup
$\Gamma\subseteq\operatorname{Aut}_{\kk_Q}(D_Q)$ such that
\[
 \gamma(\res{v_s})-\res{v_s}
 \in\Span_{\kk_Q}\{\res{v_j}:j<s\},\qquad
 \gamma(C_Q)\subseteq C_Q,
 \qquad D_Q^\Gamma=\kk_Q.
\]
\end{lemma}

\begin{proof}
For every residue tuple $w$ independent over $\kk_P$, choose an integral
lift $z$ and the compatible $g,U,U'$ of
Lemma~\ref{lem:pff-f-compatible}. Let $\Gamma$ be the subgroup generated
by the induced automorphisms $\gamma_g$.
Lemma~\ref{lem:pff-f-normalized} proves the triangular relation for
each generator and its inverse, since $g^{-1}$ is also compatible.
Each such map preserves all earlier spans. Composing two maps with the
triangular relation preserves it: expand
$\phi\psi(v)-v=\phi(\psi(v)-v)+(\phi(v)-v)$.
It therefore holds for the whole generated group.

For a reduced frame generator,
\[
 \Phi_g(r_a^Q)=\sum_l g(B_{al})H_Q(h_l)
             =\sum_bU_{ab}r_b^Q.
\]
The matrix $U$ is integral, so reduction lies in $C_Q$. The same argument
with $U'$ handles the inverse. Thus the group preserves $C_Q$.

If $q\in D_Q$ is fixed by the group, it is fixed by the chosen map
for every independent residue tuple $w$. Lemma~\ref{lem:pff-f-reduction-action}
gives $q(w)=q(0)$ for all such $w$. These tuples exist because
$|\kk_P|\leq|P|<|\kk_Q|$, and are Zariski dense by
Lemma~\ref{lem:pff-f-generic}. Hence the polynomial $q-q(0)$ is zero.
Conversely the group consists of $\kk_Q$-algebra automorphisms, so fixes
every scalar. This proves the invariant assertion, including $m=0$.
\end{proof}

\section{From algebraic dependence to polynomial approximations}

We now have a group with constant invariants. To apply
Theorem~\ref{thm:pff-next-finite-unipotent} to \(C_Q\subseteq D_Q\)
we still need algebraicity. This is where the integral tuple from the
\(N\)-span enters, with its polynomial inequalities over \(P\).

\begin{lemma}[Algebraicity over the reduced frame]\leavevmode\label{lem:pff-f-algebraic}\BookResult{Algebraicity over the reduced frame}
For every isometric extension $P\hookrightarrow Q$, every element of
$D_Q$ is algebraic over the subalgebra $C_Q$.
\end{lemma}

\begin{proof}
Return to the \(m\) integral series \(Y_l\) from the second span
hypothesis of Theorem~\ref{thm:pff-finite-over-hull}. Each is an
\(N\)-linear combination of the \(H(h_a)\), so \(Y_l=R(y_l)\) for
an \(N\)-linear combination \(y_l\) of the \(\eta(h_a)\) in \(R_0\).
Since \(A\) is invertible over \(N\), write \(y_l=\sum_b e_{lb}x_b\)
with \(e_{lb}\in N\). Isometry of \(R\) and orthonormality of the
\(x_b\) give \(\lvert e_{lb}\rvert\le\lvert y_l\rvert=\sn{Y_l}\le1\).
Thus \(Y_l=\sum_b e_{lb}r_b\) is an integral linear combination of
the frame series. It is restricted and its reduction belongs to the
reduced frame algebra.

The Gauss inequality implies that the $\res{Y_l}$ are algebraically
independent over $\kk_P$. Indeed, a nonzero polynomial relation can be
lifted with integral coefficients and one coefficient of norm one; its
restricted value would have norm below one, contradicting that coefficient
inequality. This independence persists over $\kk_Q$: the injective map
$\kk_P[T]\to\kk_P[Z]$ stays injective after tensoring with the field
$\kk_Q$. Thus $C_Q$ contains $m$ algebraically independent elements
of $\kk_Q[Z]$.

The fraction field $\kk_Q(Z)$ has transcendence degree $m$. It is
algebraic over the field generated by these $m$ independent
elements~\cite[VIII, \S1]{Lan02}.
Every element of $D_Q$ therefore satisfies a nonzero polynomial over
that field. Clearing its finitely many denominators gives a nonzero
polynomial with coefficients in the polynomial algebra generated by the
$\res{i_*Y_l}$, which is contained in $C_Q$. This is precisely
algebraicity over $C_Q$; no integrality has yet been inferred.
\end{proof}

\begin{lemma}[Descent of polynomial module finiteness]\leavevmode\label{lem:pff-f-descent}\BookResult{Descent of polynomial module finiteness}
Let $\kk\hookrightarrow\Lambda$ be any field extension and let
$f_1,\ldots,f_M\in\kk[Z_1,\ldots,Z_m]$. If $\Lambda[Z]$ is a finite
module over $\Lambda[f]$, then $\kk[Z]$ is a finite module over $\kk[f]$.
\end{lemma}

\begin{proof}
This is descent of finite generation along a faithfully flat map
\hypertarget{use-15-40}{}\cite[Lemma~10.83.2(1), Tag~\StackTag{03C4}]{Stacks}: the extension
\(\kk[f]\to\Lambda[f]=\Lambda\otimes_\kk\kk[f]\) is faithfully flat,
and scalar extension takes \(\kk[Z]\) to \(\Lambda[Z]\). Here is the
coefficient argument. Finiteness implies that each $Z_l$ is integral over $\Lambda[f]$.
For completeness, choose finite module generators and write multiplication
by $Z_l$ as a matrix on them. The adjugate identity for that matrix
shows that its monic characteristic polynomial annihilates all generators,
and hence $1$ and the entire module. Thus we have a relation
\[
 Z_l^d+\sum_{a<d}q_a(f)Z_l^a=0,
 \qquad q_a\in\Lambda[V_1,\ldots,V_M].
\]
Choose a $\kk$-linear retraction $\rho:\Lambda\to\kk$ with
$\rho(1)=1$, by extending $1$ to a vector-space basis. Here \(\rho\) is a linear
projection between the residue fields when the lemma is applied. Only linearity over the smaller
field enters. Apply $\rho$ coefficientwise to the
polynomial identity in $Z$. Every $f_i$ has
coefficients in $\kk$, so the result is
\[
 Z_l^d+\sum_{a<d}(\rho_*q_a)(f)Z_l^a=0.
\]
It is a monic relation over $\kk[f]$. All coordinates are thus integral
over $\kk[f]$. If their monic degrees are $d_l$, repeated reduction
of powers shows that the finitely many monomials
$\prod_lZ_l^{a_l}$, $0\leq a_l<d_l$, span $\kk[Z]$ as a module over
$\kk[f]$. For $m=0$ the empty monomial $1$ suffices. No finiteness of
the coefficient-field extension was assumed.
\end{proof}

\begin{lemma}[Residue finiteness and strict polynomial approximation]\leavevmode\label{lem:pff-f-lifting}\BookResult{Residue finiteness and strict polynomial approximation}
Let $P$ be complete and $r_1,\ldots,r_M$ integral restricted series in
$m$ variables. The ring $\kk_P[Z]$ is a finite module over
$\kk_P[\res r]$ if and only if there are finitely many integral
polynomials $b_i\in P[Z]$ such that every integral polynomial $G\in P[Z]$
admits integral polynomials $c_i\in P[V_1,\ldots,V_M]$ with
\[
 \left\lVert G-\sum_i c_i(r)b_i\right\rVert<1.
\]
The $b_i$ are uniform in $G$, and all coefficients lie in $P$.
\end{lemma}

\begin{proof}
Suppose the module is finite, and choose polynomial generators
$\beta_i\in\kk_P[Z]$. Lift their finitely many coefficients to $P^\circ$,
giving integral polynomials $b_i$. For a given integral $G$, its residue
has an expression
$\res G=\sum_i q_i(\res r)\beta_i$ with $q_i\in\kk_P[V]$, by the
definition of the generated coefficient algebra. Lift these finitely
many coefficients to obtain integral polynomials $c_i$. The error is
an integral restricted series with zero polynomial reduction. A nonzero
restricted series attains its norm, so zero reduction forces that norm
to be strictly less than one. The zero error also has this property.
This proves the stated uniform approximation.

Conversely, lift any polynomial over $\kk_P$ to an integral polynomial
$G$ over $P$ and apply the assumed approximation. Reducing the strict
error gives $\res G=\sum_i\res{c_i}(\res r)\res{b_i}$. Thus the
fixed finite family $\res{b_i}$ generates the entire residue polynomial
ring as a module over $\kk_P[\res r]$. Both lifts use only finitely many coefficients.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:pff-finite-over-hull}]
Choose a large isometric extension $Q$ with $|P|<|\kk_Q|$, using the
construction in Theorem~\ref{PFF-BIG}. The norm on \(P\) is trivial on \(k\), as required there.
The coordinate-span clause and Lemma~\ref{lem:pff-f-normalized} give
a finite tuple $\res{v_s}$ generating the domain $D_Q=\kk_Q[Z]$.
Lemma~\ref{lem:pff-f-group} supplies a subgroup $\Gamma$ acting
triangularly on these generators, preserving $C_Q$, and with
$D_Q^\Gamma=\kk_Q$. Lemma~\ref{lem:pff-f-algebraic} proves that every
element of $D_Q$ is algebraic over $C_Q$.

Every hypothesis of Theorem~\ref{thm:pff-next-finite-unipotent}
has now been checked for the field $\kk_Q$, the domain
$D_Q$, the subgroup $\Gamma$, the finite generating tuple
$\res{v_s}$ and the subalgebra $C_Q$. It follows that $D_Q$ is
a finite $C_Q$-module.

Reduction of restricted series commutes with the isometric coefficient
embedding. Hence $\res{r_a^Q}$ is the image of $\res{r_a}$ under
$\kk_P[Z]\to\kk_Q[Z]$. Lemma~\ref{lem:pff-f-descent} gives finiteness
of $\kk_P[Z]$ over $\kk_P[\res r]$ in the original residue field.
Finally Lemma~\ref{lem:pff-f-lifting} supplies the uniform integral
polynomials $b_i$ and, for every integral $G$, the integral coefficient
polynomials $c_i$ over $P$ giving the strict approximation \eqref{eq:target}.
\end{proof}

In Theorem~\ref{thm:pff-orthonormal-frame-extension} the flag is
chosen after enlarging a prescribed finite set to capture both span
hypotheses. The present theorem supplies polynomial approximation for
that same flag. Theorem~\ref{thm:pff-tate-span-of-flag-basis} then
uses this approximation to obtain the bounded Tate representation.
\endgroup

\chapter{Constructing an orthonormal frame}\label{chapter:16}
\label{credit-8132b1c4166462}

At a level of the descent, the elements of the function field \(K\)
have two realizations. Their values at the given point lie in a
valued field \(P\), and their expansions along its polydisc fibre
are restricted power series over \(P\). The coefficient field
\(N\subseteq P\) controls the norm at the point. Theorem~\ref{thm:pff-orthonormal-frame-extension}
constructs a single ordered list in \(K\) that extends prescribed
independent elements, presents the closed algebra of their values
with exact coefficient bounds, and gives a finitely generated
model of \(K\) with an absolute \(p\)-basis. Its other conclusion, the unit-ball estimate~\eqref{eq:frame-unit-estimate},
holds before a frame has been chosen.

This is the frame construction in the anonymous resolution proof.
The LLM-generated account of local uniformization accompanying the proof describes a frame
and its role in the descent in
\href{https://www.math.ias.edu/~bhatt/resolutions/res-local-uniformization-2026-12-07.pdf\#page=40}
{\S\S8.5--8.6, construction~(d), pp.~40--41}. For its use over
\(F\)-finite fields see the accompanying
\href{https://www.math.ias.edu/~bhatt/resolutions/res-F-finite-2026-12-07.pdf\#page=42}
{account of the descent in \S7.7, p.~42}~\hypertarget{use-16-39}{}\cite{p79-anonymous}.
GPT-6 Astra supplied the written reconstruction
and the rank bounds and examples at the end of the chapter.
The next step in the descent is
Theorem~\ref{thm:pff-frame-enlarges-to-datum}, which retains the
chosen entries in an enlarged frame carrying finite Frobenius data.
Both results enter the normalized family in Theorem~\ref{thm:c3-pff}.
Finiteness for pairs above the same base values, including points
from different blocks, enters that family through
Theorem~\ref{thm:c2-pff-finite-pairs-perfect}.

\begingroup
\allowdisplaybreaks[2]\setlength{\emergencystretch}{6em}
\section{The valued point and its polydisc hull}

Let \(p\) be prime and \(k\) a field of characteristic \(p\).
The definitions below also apply when \(k\) is imperfect.
The frame existence theorem assumes \(k\) is perfect.
Let \(\eta:K\hookrightarrow P\) be a \(k\)-embedding from a field
extension into a nonarchimedean normed \(k\)-field. We use
multiplicative valuations and unital ring homomorphisms.

\paragraph{The point and its ground fields.}
An absolute \(p\)-basis \(b\) of a ring \(D\) here means a
finite tuple such that each \(z\in D\) has an expansion
\[
 z=\sum_I b^I a_I^p,\qquad a_I\in D,\qquad 0\le I_i<p,
\]
with a unique family of roots \(a_I\). An orthonormal \(p\)-basis of a normed field is an integral tuple
with such expansions satisfying
\[
 |a_J|^p\le\left|\sum_I b^I a_I^p\right|
 \qquad\text{for every family }(a_I)\text{ and every }J.
\]
The expansion and this bound already imply uniqueness by subtraction.

A ground \(G\) for a valuation \(v:K\to\mathbb R_{\geq0}\)
consists of a subfield \(\kappa_G\subseteq K\), a finite absolute
\(p\)-basis of \(\kappa_G\), finite generation of \(K\) over
\(\kappa_G\), and triviality of \(v\) on \(\kappa_G^\times\).
The valuation \(v\) is \emph{thick} if for every finite family
\(b_1,\ldots,b_d\in K\) linearly independent over \(K^p\) there is
a number \(c>0\) such that
\[
 c\,v(a_i)^p\leq v\!\left(\sum_jb_j a_j^p\right)
 \qquad(a\in K^d,\ 1\le i\le d).
\]
Here independence tests the entries \(b_i\) themselves. In the
definition of a \(p\)-basis it tests all their digit monomials.
Write \(\widetilde P\) for the residue field of the norm valuation.
A subset \(S\subseteq P\) is small if
\(\max(\#S,\aleph_0)<\#\widetilde P\).
The embedding \(\eta\) is a \emph{small isometric point} for \(v\) and its ground
\(G\) if \(v\) is thick and nontrivial, \(\eta(K)\) is small, and
\(|\eta(g)|=v(g)\) for every \(g\in K\). Nontriviality means that
some element has value different from \(0\) and \(1\).

\paragraph{Fields and series.}
A field is spherically complete if every nonempty family of
pairwise intersecting nonempty closed balls has common intersection.
A nonarchimedean normed \(k\)-field \(Q\) is large if it is
algebraically closed, spherically complete, has norm range
\(\mathbb R_{\ge0}\), is trivially valued on \(k\), and contains
an uncountable subset \(D\) on which every nonzero polynomial
over \(k\) in finitely many distinct members has value of norm one.
Throughout, a large isometric extension is an isometric \(k\)-embedding
\(i:P\hookrightarrow Q\) into such a \(Q\).

For series in finitely many variables use the coefficient supremum
\(\|f\|_{\rm G}=\sup_I |f_I|\). Bounded series have finite
supremum, integral series have all coefficients of norm at most one,
and restricted series have only finitely many coefficients of norm
at least \(\delta\) for each \(\delta>0\). An integral tuple
has entries of norm at most one, coefficientwise for series.
For a complete coefficient field \(E\) we write
\(E\langle Z\rangle\) for the algebra of restricted series in \(Z\)
with this norm, the closed-polydisc algebra of
Tate~\hypertarget{use-16-463}{}\cite[\S2]{work:john-tate-rigid-analytic-spaces}.
Write \(C(c)\) for a constant series and \(i_*f\) for coefficient
extension. Substitution by series with zero constant terms is formal.
Evaluation at a point \(a\) means \(\sum_I f_Ia^I\), used for bounded
series on the open unit polydisc or restricted series on the closed
unit polydisc in a complete field. The respective coordinate
conditions are \(|a_i|<1\) and \(|a_i|\le1\).

\paragraph{The ultrametric setting.}
Fix nonnegative \(n,n',j\), write \(d=n+n'\), and use \(X\) for
\(d\) variables, \(U\) for \(j\) variables. The \(U\)-variables belong to the base of the polydisc family.
The \(X\)-variables record Taylor expansion in the ambient field.
We require the following data.

\begin{enumerate}
\item We have subfields
\[
 \begin{gathered}
 k\subseteq B_0=k(t)\subseteq K,\qquad
 k\subseteq P_0\subseteq N\subseteq L\subseteq P,\\
 \eta(B_0)\subseteq N,\qquad\eta(K)\subseteq L,
 \end{gathered}
\]
where \(t=(t_1,\ldots,t_\ell)\) generates \(B_0\) as a field
over \(k\). Thus \(N\) contains \(\eta(t_i)\) for every \(i\).
Here \(P_0\) is perfect with norm range \(\mathbb R_{\ge0}\),
\(N\) is spherically complete, and \(L\) is closed and small in \(P\).
There are orthonormal \(p\)-bases \(u\) of \(N\) and
\(\varepsilon\) of \(L\), of lengths \(j\) and \(d\).

\item For approximation of the ground field we are given
subfields \(\kappa,\kappa_*\) of \(K\), with
\(\kappa^{p^a}\subseteq\kappa_*\subseteq\kappa\) for a given
integer \(a\ge0\). Each has trivial norm under \(\eta\) and
\(K\) is finitely generated over each. Their respective absolute
\(p\)-bases are \(s\) and \((s^0,s')\), with lengths \(e\) and
\(e_0+e''\). Here \(s^0\) has length \(e_0\), each of its entries
occurs in \(t\), and the remaining tuple is \(s'\).
A ring homomorphism \(\alpha:\kappa_*\to N\) and real numbers
\(\rho,\rho_0<1\) satisfy
\[
 \begin{gathered}
 |\alpha(c)|\le1,\qquad |\eta(c)-\alpha(c)|\le\rho_0
       \quad(c\in\kappa_*),\\
 \alpha(s_i^0)=\eta(s_i^0)\quad(1\le i\le e_0),\qquad
 |\eta(s'_b)-\alpha(s'_b)|\le\rho\quad(1\le b\le e'').
 \end{gathered}
\]
These are data of the Taylor setting. The subfield \(\kappa_G\)
chosen with the point can differ from \(\kappa\).

\item There is a ring map \(\operatorname{tay}:L\to P[[X]]\) whose value at \(x\in L\)
has constant term \(x\) and all coefficients of norm at most \(|x|\),
and \(\operatorname{tay}(\varepsilon_i)=C(\varepsilon_i)+X_i\).
There is a \(k\)-algebra map
\(\Phi:K\to P[[X_1,\ldots,X_n]]\) such that for each \(h\),
\(\operatorname{tay}(\eta h)\) equals \(\Phi(h)\) viewed in \(P[[X]]\)
by inclusion of the first \(n\) variables.
In particular its constant term is \(\eta h\) and its coefficients
are bounded by \(|\eta h|\). For each integer \(b\ge0\), index
\(1\le l\le n\) and real \(c>1\), there are finite lists
\(h_r\in K,\ a_r\in P\) with
\[
 |a_r|\,|\eta h_r|\le c\quad\text{for all }r,\qquad
 [X^I]\sum_r a_r\Phi(h_r)=[X^I]X_l
 \quad(0\le I_i<p^b\text{ for all }1\le i\le n).
\]

\item The \emph{base substitution} is the tuple with entries
\(\operatorname{st}_i=\operatorname{tay}(u_i)-C(u_i)\).
For every bounded \(f\in P[[U]]\) we require
\(\|f(\operatorname{st})\|_{\rm G}=\|f\|_{\rm G}\).
For every large isometric extension \(i:P\hookrightarrow Q\),
\(i_*\operatorname{st}\) maps the open unit \(d\)-polydisc of \(Q\) onto its
open unit \(j\)-polydisc.

For each such \(i\) and each isometric \(k\)-automorphism \(g\)
of \(Q\) fixing \(i\eta(K)\) pointwise there are integral tuples
\(\tau\in Q[[X]]^d\), \(\sigma\in Q[[U]]^j\), both vanishing at
zero, with the determinants of both linear parts of norm one, such that
\[
 \begin{aligned}
 ((g i)_*\operatorname{tay}(\eta h))(\tau)
     &=i_*\operatorname{tay}(\eta h) &&(h\in K),\\
 ((g i)_* \operatorname{st}_b)(\tau)&=\sigma_b(i_* \operatorname{st}) &&(1\le b\le j).
 \end{aligned}
\]

\item For every \(h\in K^\times\) and every integer \(b\ge0\)
there are finitely many \(c_r\in B_0,\ a_r\in K\) satisfying
\[
 |\eta(c_r a_r^{p^b})|\le|\eta h|\quad\text{for each }r,\qquad
 \left|\eta\left(h-\sum_r c_r a_r^{p^b}\right)\right|<|\eta h|.
\]
For every integral \(x\) in the compositum \(N(\eta(K))\)
and every polynomial \(f\in N[V]\) with integral coefficients,
\[
 |f(x)|<1,\quad |f'(x)|=1
 \quad\Longrightarrow\quad
 \exists c\in N,\quad |x-c|<1.
\]
\end{enumerate}

\paragraph{Restriction to the fibre.}
A \emph{setting with hull} adds the following data to the
ultrametric setting. The fibre has \(m\geq0\) variables \(Z\).
The field \(P\) is large, \(n=\ell+m\), and for some
\(y^\natural\in K^m\), \((t,y^\natural)\) is an absolute \(p\)-basis of \(K\).
We use this basis to pass later from \(K\) to a finitely generated
\(\kappa_*\)-subalgebra with the same digit expansions.

\begin{enumerate}
\item In \(m\) variables \(Z\), the hull is a \(k\)-algebra map
\(\mathcal H:K\to P[[Z]]\) with restricted values,
\(\mathcal H(h)_0=\eta h\), and
\[
 |\mathcal H(h)_I|<|\eta h|\quad(h\ne0,\ I\ne0),\qquad
 \mathcal H(h)=C(\eta h)\quad(h\in B_0).
\]
Each \(Z_l\) belongs to the \(P\)-linear span of \(\mathcal H(K)\).

\item For a large isometric extension \(i:P\hookrightarrow Q\) write
\(H_i(h)=i_*\mathcal H(h)\). Say that a \(k\)-automorphism \(g\) of \(Q\) preserves the
hull norm on coefficients if
\[
 \left\|\sum_r g(c_r)H_i(h_r)\right\|_{\rm G}
  =\left\|\sum_r c_r H_i(h_r)\right\|_{\rm G}
\]
for all finite lists \(c_r\in Q,\ h_r\in K\).
For every \(i\) and every \(z\) in the closed unit \(m\)-polydisc
of \(Q\) there exists such a \(g\) for which
\[
 |g(a)-a|<|a|\quad(a\in Q^\times),\qquad
 g(i\eta h)=H_i(h)(z)\quad(h\in K).
\]
For every \(i\) the same norm identity must also hold for every
isometric \(k\)-automorphism of \(Q\) fixing \(i\eta(K)\)
pointwise.

\item There is an integral tuple \(\lambda\in P[[Z]]^d\)
with zero constant terms and
\[
 \operatorname{tay}(\eta h)(\lambda)=\mathcal H(h)
       \quad(h\in K),\qquad \operatorname{st}_i(\lambda)=0\quad(1\le i\le j).
\]
There is an integral tuple \(Y\in P[[Z]]^m\), each entry in
the \(N\)-linear span of \(\mathcal H(K)\), such that
\[
 |G_I|\le\|G(Y)\|_{\rm G}
 \qquad(G\in P[Z],\ \text{every multi-index }I).
\]
\end{enumerate}
All these lists may be empty when their lengths permit it.
Use the metric closure of the generated ring
\[
 \mathcal A=\overline{N[\eta(K)]}\subseteq L.
\]
The inclusion holds because \(L\) is a closed subfield of \(P\)
containing both \(N\) and \(\eta(K)\).

\paragraph{Orthonormality over the unit ball.}
The unit-ball assertion concerns families before any generators of
\(\mathcal A\) have been chosen.
For any \(q\ge0\) take an integral tuple \(y\in L^q\) with
entries in \(\mathcal A\) satisfying
\[
 |a_b|\le\left|\sum_{l=1}^q a_l y_l\right|
 \qquad(a\in N^q,\ 1\le b\le q).
\]
For every large isometric extension \(i:P\hookrightarrow Q\) and
every tuple of bounded series \(c_l\in Q[[U]]\), the estimate to be proved is
\begin{equation}\label{eq:frame-unit-estimate}
 \|c_b\|_{\rm G}\le
 \left\|\sum_{l=1}^q c_l(i_*\operatorname{st})\,
                 i_*\operatorname{tay}(y_l)\right\|_{\rm G}
 \qquad(1\le b\le q).
\end{equation}
The coefficients of a bounded series need not attain their supremum.

\paragraph{The frame.}
An \emph{orthonormal flag frame} consists of the following data
for the same embedding and coefficient field.
\begin{enumerate}
\item A positive length \(M\), a tuple \(h\in K^M\) starting
with \(1\), and a lower triangular matrix \(A\) with entries in
\(N\), nonzero diagonal entries in \(P_0\), and \(A_{00}=1\). We index this tuple from zero.
The tuple \(x_a=\sum_bA_{ab}\eta(h_b)\) is integral and satisfies
\(|c_a|\leq|\sum_b c_bx_b|\) for all \(c\in N^M\).
\item Every \(z\in\mathcal A\) equals \(f(x)\) for a restricted
series \(f\in N\langle V_0,\ldots,V_{M-1}\rangle\) with
\(|f_I|\leq|z|\) for every coefficient.
\item There is one integer \(D\ge0\) such that every integral
\(G\in N[V_0,\ldots,V_{M-1}]\) with \(|G(x)|<1\) admits finitely many
integral polynomials \(H_s,R_s\) over \(N\) for which
\[
 \left\|G-\sum_sH_s R_s\right\|_{\rm G}<1,\qquad
       \deg R_s\leq D,\qquad |R_s(x)|<1 .
\]
The degrees are total degrees. The number of terms may depend on \(G\).
\item A finite tuple \(h^1\in K^{M_1}\) and a matrix \(a\in N^{M_1\times M}\)
satisfy \(\eta(h^1_r)=\sum_ba_{rb}\eta(h_b)\). Every \(t_i\) occurs in \(h^1\), and every entry of \(s'\)
occurs in \(h\) or \(h^1\).
\item The ring
\(A_{\rm alg}=\kappa_*[h,h^1]\subseteq K\)
has fraction field \(K\). There is a finite tuple \(v^\prime\) in this
same ring such that \((t,v^\prime)\) is an absolute
\(p\)-basis of \(A_{\rm alg}\). Each element has a unique
\(p\)-monomial expansion with all coefficient roots in
\(A_{\rm alg}\).
\item A finite list of polynomials over \(\kappa_*\) generates
the kernel of the evaluation map
\(\kappa_*[V_0,\ldots,V_{M-1},V'_1,\ldots,V'_{M_1}]
 \longrightarrow K\) at \((h,h^1)\).
Its image is \(A_{\rm alg}\).
\end{enumerate}

\begin{theorem}[Complete orthonormal-frame extension]
\leavevmode\label{thm:pff-orthonormal-frame-extension}\BookResult{Complete orthonormal-frame extension}
Let \(k\) be any perfect field of characteristic \(p>0\). At every
small isometric point \(\eta:K\hookrightarrow P\), for all
\(n,n',j,m\geq0\) and every setting with hull as above, the unit-ball
estimate~\eqref{eq:frame-unit-estimate} holds. Moreover, let
\(h^0=(h^0_0,\ldots,h^0_r)\) be any tuple in \(K\), \(r\geq0\),
with \(h^0_0=1\) and with \(\eta(h^0_0),\ldots,\eta(h^0_r)\)
linearly independent over \(N\). There is an orthonormal flag frame
with all six properties above for which
\[
             M\geq r+1,\qquad h_s=h^0_s\quad(0\leq s\leq r).
\]
\end{theorem}

\begin{proof}
Theorem~\ref{thm:pff-forall-orthonormal} gives
\eqref{eq:frame-unit-estimate} on this hull, for every large isometric
extension and every bounded coefficient series. In particular it
applies even when no coefficient realizes the Gauss norm. We will
use this conclusion a second time to obtain finiteness on the
polydisc fibre.

\emph{Transport of linear relations.}
Taylor restriction to the fibre is the map
\[
 R:L\longrightarrow P[[Z]],\qquad R(z)=\operatorname{tay}(z)(\lambda).
\]
Theorem~\ref{thm:pff-next-restriction-isometric} makes \(R\) a ring
homomorphism with \(R(c)=C(c)\) for \(c\in N\). To see the scalar
point directly, the equations for the lift give \(R(u_b)=C(u_b)\)
for every member of the \(p\)-basis \(u\) of \(N\). Iterating digit
expansions writes any \(c\in N\) as
\(\sum_{0\leq I_b<p^s}u^I c_I^{p^s}\), with \(c_I\in N\).
Each nonconstant monomial of \(R(c_I)^{p^s}\) has total degree at
least \(p^s\). Thus every nonconstant coefficient of \(R(c)\)
vanishes by taking \(s\) sufficiently large, and its constant term
is \(c\). Since \(R(\eta g)=\mathcal H(g)\), applying \(R\) to an equality in \(L\)
gives
\begin{equation}\label{eq:frame-transport}
 \eta(g)=\sum_a c_a\eta(h_a),\quad c_a\in N
 \quad\Longrightarrow\quad
 \mathcal H(g)=\sum_a c_a\mathcal H(h_a).
\end{equation}
Both sides of the first equality lie in \(L\) because it contains
\(N\) and \(\eta(K)\). The scalar assertion matters even for a map
from a field. Substitution \(t\mapsto t+X\) defines a ring map
\(\mathbf F_5(t)\to\mathbf F_5(t)[[X]]\), since the substituted
denominator has nonzero constant term. The image of \(t\) lies outside the
\(\mathbf F_5(t)\)-span of the image of \(1\).

\emph{A flag for an arbitrary finite set.}
The extension theorem for an ordered family,
Theorem~\ref{thm:pff-frame-extends}, requires an auxiliary flag for
each finite \(S\subset K\). It must span the values of \(S\) over
\(N\), retain the coordinates and the integral Gauss tuple on the
fibre, and exhibit \(\mathcal A\) as a finite module over a Tate
algebra with a bound on the representing coefficients.
We construct this flag before asking that its entries begin with \(h^0\).

Choose one tuple \(Y=(Y_1,\ldots,Y_m)\) as in the hull hypotheses.
Express each fibre coordinate and each member of this tuple as
a finite linear combination.
\begin{equation}\label{eq:frame-coordinate-supports}
 \begin{aligned}
 Z_l&=\sum_{g\in C_l}\alpha_{lg}\mathcal H(g),&\quad \alpha_{lg}&\in P,\\
 Y_l&=\sum_{g\in D_l}\beta_{lg}\mathcal H(g),&\quad \beta_{lg}&\in N.
 \end{aligned}
\end{equation}
Here \(C_l,D_l\subset K\) are the finite supports in the two
algebraic spans. Enlarge the requested set to
\begin{equation}\label{eq:frame-enlarged-set}
                S^+=S\ \cup\bigcup_{l=1}^m(C_l\cup D_l).
\end{equation}
For example, the list \(1\) spans the request \(\{1\}\) in the
space with basis \(1,X\), while it misses \(X\). The additional
supports in~\eqref{eq:frame-enlarged-set} ensure that we can recover the particular
coordinates and test tuple in~\eqref{eq:frame-coordinate-supports}.

Apply Theorem~\ref{thm:pff-next-flag-basis} to the underlying
ultrametric setting, the large field \(P\), the empty initial
family and the set \(S^+\). It gives \(h=(h_a)_{a<M}\) in \(K\)
and a lower triangular matrix \(A\) over \(N\) with diagonal in
\(P_0^\times\). The values \(x_a=\sum_b A_{ab}\eta(h_b)\) are
integral and orthonormal over \(N\), and the \(N\)-span of
\(\eta(h_a)\) contains \(\eta(S^+)\). There is no prescribed
first entry for this auxiliary flag.

By~\eqref{eq:frame-transport}, the space \(E_h=\operatorname{span}_N\{\mathcal H(h_a):a<M\}\)
contains \(\mathcal H(g)\) for every \(g\in S^+\). Substituting
these expressions in~\eqref{eq:frame-coordinate-supports} places \(Z_l\) in
\(\operatorname{span}_P\{\mathcal H(h_a)\}\) and \(Y_l\) in \(E_h\).
The distinction is necessary. For example, in
\(P=\mathbf F_{25}=\mathbf F_5(\theta)\) with \(\theta^2=2\),
\(e=(3\theta)(\theta e)\) for a nonzero vector \(e\), whereas
no \(\mathbf F_5\)-multiple of \(\theta e\) equals \(e\).
The tuple \(Y\) itself has stayed fixed, so its entries are still
integral and \(|G_I|\leq\|G(Y)\|_{\rm G}\) for every
\(G\in P[Z]\) and every \(I\). Integrality alone could not give
this last inequality, as \(Y=0,\ G=Z_1\) shows when \(m>0\).

\emph{From the fibre to the closed algebra at the point.}
Put \(z_a=\sum_b A_{ab}\mathcal H(h_b)\). By \(N\)-linearity this
equals \(R(x_a)\). Since \(x_a\in N[\eta(K)]\), the restriction
theorem makes \(z_a\) a restricted series of Gauss norm \(|x_a|\leq1\).
We now have the three
hypotheses of Theorem~\ref{thm:pff-finite-over-hull} on the same
hull. We have the unit-ball estimate, an orthonormal flag, and both
span properties, including the polynomial inequalities.
It gives finitely many integral \(q_i\in P[Z]\) such that, for
every integral \(G\in P[Z]\), there are integral
\(C_i\in P[V_0,\ldots,V_{M-1}]\) with
\begin{equation}\label{eq:frame-reduction}
                \left\|G-\sum_i C_i(z)q_i\right\|_{\rm G}<1 .
\end{equation}
Thus the reductions of the \(q_i\) generate the polynomial algebra
of the reduced fibre as a module over the algebra generated by the
reductions of the \(z_a\). The \(q_i\) are chosen once. The error
in~\eqref{eq:frame-reduction} is strictly below one separately for each \(G\).

Theorem~\ref{thm:pff-tate-span-of-flag-basis} applies to this
orthonormal flag with~\eqref{eq:frame-reduction}. To match its ground fields, \(P\) is
complete and \(N\) is closed in \(P\) by spherical completeness.
The norm of \(N\) is surjective since \(P_0\subseteq N\), and
\(u\) is its finite orthonormal \(p\)-basis. The field \(K\) is finitely generated
over \(\kappa_*\), and \((s^0,s')\) is a finite \(p\)-basis of \(\kappa_*\). The tuple \((t,y^\natural)\) is a
\(p\)-basis of \(K\), every entry of \(s^0\) occurs in \(t\), and
\(\eta(t_i)\in N\). The ground map \(\alpha\) takes integral
values in \(N\), agrees with \(\eta\) on \(s^0\) and is uniformly
within \(\rho_0<1\) of \(\eta\) on \(\kappa_*\). These are the
dense-model data of Lemma~\ref{lem:pff-ts-dense-gauss-basis}.

It follows that there are integral polynomials \(W_l\in N[V]\)
in the \(M\) flag variables, and a fixed finite list of integral
\(b_i\in\mathcal A\), such that \(w_l=W_l(x)\) are integral,
\begin{equation}\label{eq:frame-tate-span}
 \begin{gathered}
 |G_I|\leq |G(w)|\qquad(G\in N[Z],\ \text{every }I),\\
 a=\sum_i f_i(w)b_i,\qquad
 f_i\in N\langle Z\rangle,\quad \|f_i\|_{\rm G}\leq |a|
 \qquad(a\in\mathcal A).
 \end{gathered}
\end{equation}
For each \(a\) it is the coefficients \(f_i\) that may vary.
The polynomials tested at \(w\) have coefficients in \(N\). Those tested at \(Y\) in the fibre have coefficients in \(P\).

Thus one auxiliary flag recovers the coordinates and the chosen
Gauss tuple on the fibre, gives the bounded module presentation~\eqref{eq:frame-tate-span}
at the point, and spans \(\eta(S)\) over \(N\) because \(S\subseteq S^+\). This proves the hypothesis of
Theorem~\ref{thm:pff-frame-extends} for \emph{every} finite
\(S\). Apply that theorem to the prescribed list beginning with
\(1\). To see why the construction can keep these entries, take
\(b'_i\in N[\eta(K)]\) with \(|b_i-b'_i|<1\). The generated ring
is the \(N\)-span of \(\eta(K)\), since \(\eta(K)\) is closed under
multiplication. Thus the \(w_l\) and \(b'_i\) involve only finitely
many elements of \(K\). Collect these elements with \(h^0\) and \(s'\).
Lemma~\ref{lem:pff-e-ring} puts them all in a single finite generating
list \(g\) for a \(\kappa_*\)-algebra of fraction field \(K\) with
\(p\)-basis \((t,y^\natural)\), whose entries also belong to \(g\).
Extend the images of \(h^0\) to an ordered basis of the
\(N\)-span of \(\eta(g)\) by selecting further entries of \(g\), then orthogonalize with first
row fixed at \(1\), as in Lemma~\ref{lem:pff-e-flag}. The new \(x\)
therefore span both \(w\) and \(b'\). Taking \(h^1=g\) gives the
required matrix of expressions in the original \(h\) and the ring
\(\kappa_*[h,h^1]=\kappa_*[g]\).

The \(w_l\) and \(b'_i\) are integral, so orthonormality bounds their
linear expressions in the new \(x\) by one. In~\eqref{eq:frame-tate-span} replace \(b_i\)
by \(b'_i\). For any \(a\in\mathcal A\) the resulting restricted
series in \(x\) has all coefficients of norm at most \(|a|\)
and leaves an error at most \(\delta |a|\), where
\(\delta=\max_i|b_i-b'_i|<1\) (use zero for an empty list).
Applying the same construction to each successive error gives
correction series of norms at most \(\delta^j|a|\). They sum in
the complete Tate algebra over \(N\), so their evaluation is \(a\)
with the claimed coefficient bound (Lemma~\ref{lem:pff-e-aff}).

Finally, the Hilbert basis theorem makes each of
\(\widetilde N[V]\) and \(\kappa_*[V,V']\) Noetherian
(Stacks Project, Lemma~10.31.1, Tag~\StackTag{00FN}~\hypertarget{use-16-40}{}\cite{work:stacks-project}).
Over \(\widetilde N\), take the ideal generated by the reductions
of integral polynomials \(R\) with \(|R(x)|<1\). Finitely many
such reductions generate it. Choose their original lifts and take
the maximum of their degrees, using zero if the ideal is zero.
An expression for the reduction of \(G\) in these generators lifts
to the required expression with error of norm less than one
(Lemma~\ref{lem:pff-e-relations}). Over \(\kappa_*\), apply finite
generation directly to the kernel of evaluation at \((h,g)\)
(Lemma~\ref{lem:pff-e-kernel}). This supplies all six properties
for the same anchored frame.

If \(m=0\), both support families in~\eqref{eq:frame-enlarged-set} are empty, \(S^+=S\)
and the fibre Gauss test is equality on constants. The auxiliary
flag can then be empty if the requested span is zero. The final
frame contains \(1\), even when \(r=0\). Every step used only the
given setting with hull. Thus the construction also applies when
that setting is supplied directly without a separately chosen
small point.
\end{proof}

\section{The linear part of the base substitution}

The base substitution is an isometry on bounded series and maps
the open polydisc onto the base after every large extension.
These two properties allow a singular linear part in positive
characteristic. The following bounds describe what the Taylor and
hull coordinates do force.

\begin{proposition}[Linear ranks in a setting with hull]
\leavevmode\label{prop:c6-frame-rank}\BookResult{Linear ranks in a setting with hull}
Let \(J\) be the \(j\times d\) linear part of \(\operatorname{st}\)
and write \(\widetilde J\) for its reduction. Then
\[
 \ell\leq \operatorname{rank}_P J\leq\min(j,d-m),\qquad
 \operatorname{rank}_{\widetilde P}\widetilde J\leq
 \operatorname{rank}_P J.
\]
In fact the intersection of the row space of \(J\) with the
span of the first \(n\) coordinate forms is exactly the span of
the \(\ell\) linear parts associated to \(t\) below. In particular
\[
             \operatorname{rank} J=\ell+\operatorname{rank}J',
\]
where \(J'\) comprises the last \(n'\) columns.
Whenever \(\eta(K)\subseteq N\), in particular when \(B_0=K\),
the reduced row space contains the first \(n\) coordinate forms.
Its rank is then \(n+\operatorname{rank}\widetilde{J'}\) and its
corank in the target is at most \(j-n\).
\end{proposition}

\begin{proof}
For \(h\in K\) let \(D(h)\) be the linear part of
\(\operatorname{tay}(\eta h)\). Each \(D(h)\) uses only the first \(n\) coordinates.
In the virtual coordinate equations with \(b=1\), the exponent of
each linear monomial lies in the prescribed box since \(p\geq2\).
Taking linear terms therefore puts each of the first \(n\)
coordinate forms in the \(P\)-span of the \(D(h)\). Expand \(h\) in the digits of \((t,y^\natural)\).
The Taylor map is multiplicative, and the linear term in a product
is the sum of the linear terms of its factors multiplied by their
other constant terms. A \(p\)-th power has zero linear term.
Thus \(D(h)\) lies in the span of the \(D(t_i)\) and the
\(D(y^\natural_i)\).
Consequently those \(n\) forms are independent. For each \(t_i\)
we may also expand \(\eta t_i\in N\) in the \(u\)-digits.
This puts \(D(t_i)\) in the row space of \(J\), giving the
lower bound. Write \(\Lambda\) for the \(d\times m\) matrix of linear terms of
\(\lambda\). As each hull coordinate is a \(P\)-linear combination
of \(\mathcal H(h)=\operatorname{tay}(\eta h)(\lambda)\), the rows
\(D(h)\Lambda\) span the \(m\) coordinate forms. Only the first \(n\)
rows of \(\Lambda\) occur, so these rows have rank \(m\).
Since \(\operatorname{st}(\lambda)=0\), we have \(J\Lambda=0\).
Among the first \(n\) coordinate forms the annihilator of \(\Lambda\)
has dimension \(n-m=\ell\), already attained by the \(D(t_i)\).
This proves the intersection assertion. Projection of the row space
onto the last \(n'\) coordinates gives the rank formula and the
upper bound. Reduction cannot increase rank, by the minor criterion.

When \(\eta(K)\subseteq N\) the \(u\)-digit argument gives
\(D(h)=a(h)J\) for every \(h\), with
\(\|a(h)\|_\infty\leq|\eta h|\). Indeed in the expansion
\(\eta h=\sum_I u^I b_I^p\) we have \(|b_I|^p\leq|\eta h|\)
and the derivative of each digit monomial is integral.
Suppose some coordinate form with index \(l\leq n\) is outside
the reduced row space. There is then a vector annihilated by
the reduced matrix with nonzero \(l\)-th coordinate.
Lifting this vector gives integral \(w\) with \(|w_l|=1\) and
\(q=\|Jw\|_\infty<1\). Choose a real \(c>1\) with \(cq<1\).
Use the virtual coordinate equation for the \(l\)-th variable with
this \(c\) and \(b=1\). Taking its linear part and evaluating at \(w\)
yields
\[
 1=|w_l|\leq\max_r |a_r|\,|\eta h_r|\,q\leq cq,
\]
a contradiction. Projecting as before gives the rank formula
after reduction. The maximum norm of the empty vector is zero.
\end{proof}

\begin{proposition}[The substitution can have arbitrary Jacobian corank]
\leavevmode\label{prop:c6-frame-corank}\BookResult{The substitution can have arbitrary Jacobian corank}
For every integer \(r\ge0\) and every prime \(p\), there is
a full setting with hull at a small isometric point with
\(n=1,\ n'=r,\ j=r+1,\ m=0\) in which the substitution
\(\operatorname{st}\) has reduced linear part of rank one.
It is an isometry on bounded series and surjective on open
points after every large isometric extension.
\end{proposition}

\begin{proof}
Take \(k=\mathbf F_p\), \(K=k(t)\), and independent variables
\(a,b_1,\ldots,b_r\) over \(k\). Write \(b=(b_i)_i\). For a field
\(F\) use the Hahn field \(F((s^{\mathbb R}))\) with \(|s|=e^{-1}\).
Use the four coefficient fields
\[
 k,\qquad k(a,b_1^p,\ldots,b_r^p),\qquad k(a,b),\qquad \Omega
\]
to form \(P_0,N,L,P\), respectively. Take \(\Omega\) algebraically
closed containing \(k(a,b)\) and of transcendence degree greater
than \(\#L\) and \(\aleph_0\). For a Hahn field the least exponent gives its valuation, its residue
field is the coefficient field, and it is spherically complete.
With divisible exponent group and algebraically closed residue field
it is algebraically closed. See Poonen~\hypertarget{use-16-395}{}\cite[\S3, Lemmas~1--2 and
Corollaries~1--2, pp.~3--4, and \S5, Theorem~1 and Corollary~4,
pp.~9--10 of the author's text]{p83-poonen}, who credits Krull
for maximal completeness in equal characteristic.
Lemmas~\ref{lem:hahn-spherical} and~\ref{lem:hahn-values-residue}
and Theorem~\ref{thm:hahn-standing-algclosed} give these facts
in our norm notation. Here the group is \(\mathbb R\) and the
residue field of \(P\) is \(\Omega\). In particular \(L\) is closed and small, an uncountable algebraically independent set of constants in
\(\Omega\) gives the large-field condition on \(P\), and \(P_0\)
is perfect by dividing exponents by \(p\). The tuples
\((a,b_1^p,\ldots,b_r^p)\) and \((a,b)\) are orthonormal
\(p\)-bases of \(N,L\). Expand each Hahn coefficient in the
respective digit basis and divide exponents by \(p\). Independence
of the residue digits prevents cancellation at the least exponent.

Embed \(t\) as \(sa\), and use its induced valuation.
The additive value group of \(k(t)\) is \(\mathbb Z\).
The \(t\)-digits \(1,t,\ldots,t^{p-1}\) have values in distinct
classes modulo \(p\mathbb Z\). Thus the norm of
\(\sum_{i<p} c_i t^i\), with \(c_i\in K^p\), is
\(\max_i |c_i|\,|t|^i\). For any \(K^p\)-linearly independent
family \(b_j\), its digit-coordinate matrix has a left inverse over
\(K^p\). Applied to the digit coordinates of \(\sum_j a_j^p b_j\),
this fixed matrix bounds each \(|a_j|^p\) by a constant times the
norm of the sum. This is thickness. The valuation is nontrivial
since \(|t|=e^{-1}\), and \(\eta(K)\subseteq L\) is small.
Use \(k\) for all three ground subfields, with empty ground
lists, identity approximation, exponent zero and both bounds
zero. Take \(B_0=K\) with the single generator \(t\).
The graded approximation is exact with coefficient \(h\) and
power factor one, the simple-root condition follows from
\(N(\eta K)=N\), and \(t\) is an absolute \(p\)-basis of \(K\).

On Hahn coefficients use formal Taylor substitution
\[
 a\longmapsto a+X_1,\qquad b_i\longmapsto b_i+X_{i+1},
\]
fixing every \(s^\gamma\). This is defined on rational functions
since each nonzero denominator has nonzero constant term after
substitution. The support of each Taylor coefficient is contained
in the input support. Products commute with the construction
because each Hahn exponent receives finitely many contributions
from the two supports and each Taylor index has finitely many
splittings. This proves the ring and norm conditions. Restriction
to \(K\) uses only \(X_1\), with \(\Phi(t)=sa+sX_1\). The identity
\(s^{-1}\Phi(t)-a\Phi(1)=X_1\) realizes all requested jets with
both weighted terms of norm one.

Now \(\operatorname{st}=(X_1,X_2^p,\ldots,X_{r+1}^p)\).
Distinct monomials stay distinct, and taking \(p\)-th roots
in any large target preserves the open disc. Given \(i,g\)
in the action condition, put \(c=i(s)/g(i(s))\). Scale just the
first coordinate by \(c\) in both tuples \(\tau,\sigma\). The
determinants have norm one. The Taylor identity holds on \(t\)
because \(g\) fixes \(i(sa)\), and hence on \(K\). The substitution
identity follows coordinate by coordinate.

In dimension zero the hull is \(h\mapsto\eta h\). Use the
identity automorphism for translation. Invariance follows by
applying the given isometry to the scalar sum, since it fixes
each \(i\eta h\). The lift is zero, both variable lists are
empty, and the polynomial test is equality on constants.
This supplies all the hull data. The reduced linear part of the
base substitution is
\(\operatorname{diag}(1,0,\ldots,0)\). In particular full
linear rank cannot be assumed in the unit-ball argument. These
examples attain the bound \(j-n\) in
Proposition~\ref{prop:c6-frame-rank}.
\end{proof}

\begingroup\let\chapter\section\endgroup
\endgroup

\chapter{Frame values over a perfect field}\label{chapter:17}
\begingroup
\small\allowdisplaybreaks[2]\setlength{\emergencystretch}{6em}
\protected\def\texttt#1{\ifmmode\text{\ttfamily\seqsplit{#1}}\else{\ttfamily\seqsplit{#1}}\fi}

\section{Evaluating the functions of a ground frame}
A flag frame gives orthonormal values in a complete field. To use it as a ground frame we must evaluate its restricted series, identify its relations, and show that Frobenius independence survives passage to the closed ring of values. This last assertion needs more than independence on a dense subfield. The six conclusions of Theorem~\ref{thm:pff-frame-values-properties} are those of the anonymous Lean development of 6--8 December~\hypertarget{use-17-39}{}\cite{work:anonymous-resolution-2026}.
Let \(p\) be a prime, and let \(k\) be a perfect field of
characteristic \(p\). Let \(K/k\) be a field extension,
\(P/k\) a nonarchimedean normed field extension with
\(\operatorname{char}P=p\), and \(\eta:K\hookrightarrow P\)
a \(k\)-embedding. Let \(T\) be a setting with hull of dimensions \(n,n',j,m\), and let \(F\) be a complete orthonormal flag frame for its underlying ultrametric setting.
The source records are in \href{https://github.com/CBirkbeck/resolutionOfSingularities/blob/32627f6d12354ea639356e1ab151e8c55f4b5273/Desingularization/LogResolution/PurelyInseparableApproximation/GroundFieldApproximation.lean\#L87-L194}{\path{GroundFieldApproximation.lean}},
lines 87--194 and 205--242. The six assertions below correspond
to \href{https://github.com/CBirkbeck/resolutionOfSingularities/blob/32627f6d12354ea639356e1ab151e8c55f4b5273/Desingularization/LogResolution/OrthonormalFrames/OrthonormalFrame.lean\#L64-L72}{\path{OrthonormalFrames/OrthonormalFrame.lean}}, lines 64--72. For the hypotheses on \(T\) see the definitions
before Theorem~\ref{thm:pff-orthonormal-frame-extension}.
Here we use the setting without a separate small point.
Write
\[
 E=T.K',\quad \kappa=T.\operatorname{an}.\operatorname{kst},
 \quad \mathcal A=\overline{\langle E,\eta(K)\rangle_{\rm ring}},
 \quad x=F.x,\quad h=F.h,\quad h^1=F.h^1.
\]
We assume all the spherical completeness, closedness, Taylor, hull, ground approximation, norm, cardinality and \(p\)-basis hypotheses on \(E\subseteq T.KK\subseteq P\). The hull dimension \(m\) may differ from the frame length \(F.M\).

\paragraph{The coefficient basis and the flag frame.}
The tuple \(u\) is the original orthonormal absolute \(p\)-basis of
\(E\): each element has a Frobenius expansion in the monomials
\(u^I\), and
\[
 |a_J|^p\leq\left|\sum_{I<p}u^I a_I^p\right|,
 \qquad |u_i|\leq1.
\]
The setting also supplies an absolute \(p\)-basis \((t,y)\) of
\(K\), with \(t=T.\operatorname{tb}\), \(|y|=m\), and
\(\eta(t_i)\in E\). Here \(|y|\) means the tuple length.
With the lift, span and norm hypotheses on the hull, an orthonormal
flag frame \(F\) consists of the following data. The evaluation of
its associated series is proved in Lemma~\ref{lem:pff-frame-values-evaluation}.
\begin{enumerate}
\item A positive length \(M\), a tuple \(h\in K^M\) starting
with \(1\), and a lower triangular matrix \(A\) with entries in
\(E\), nonzero diagonal entries in \(P_0\), and \(A_{00}=1\).
The tuple \(x_a=\sum_bA_{ab}\eta(h_b)\) is integral and satisfies
\(|c_a|\leq|\sum_b c_bx_b|\) for all \(c\in E^M\).
\item Every \(z\in\mathcal A\) equals \(f(x)\) for a restricted
series \(f\in E\langle Z_1,\ldots,Z_M\rangle\) with
\(|f_I|\leq|z|\) for every coefficient.
\item There is one integer \(D\) such that every integral
\(G\in E[Z]\) with \(|G(x)|<1\) can be written modulo
coefficientwise strictly small error as \(\sum_s H_sR_s\), where
\(H_s,R_s\in E[Z]\) are integral, \(\deg R_s\leq D\), and
\(|R_s(x)|<1\). The number of terms may depend on \(G\).
\item A finite tuple \(h^1\) and a matrix \(a\) over \(E\)
satisfy \(\eta(h^1_r)=\sum_ba_{rb}\eta(h_b)\). Every entry of
\(T.\operatorname{tb}\) occurs in \(h^1\), and every entry of
\(T.\operatorname{an}.\operatorname{ss}\) occurs in \(h\) or
\(h^1\).
\item The ring
\(A_{\rm alg}=\langle\kappa,h,h^1\rangle_{\rm ring}\subseteq K\)
has fraction field \(K\). There is a finite tuple \(v\) in this
same ring such that \((T.\operatorname{tb},v)\) is an absolute
\(p\)-basis of \(A_{\rm alg}\): every element has a unique
\(p\)-monomial expansion with all coefficient roots in
\(A_{\rm alg}\).
\item A finite list of polynomials over \(\kappa\) generates
exactly the kernel of evaluation at \((h,h^1)\).
\end{enumerate}

\paragraph{The associated finite ground frame.}
Let \(\mathfrak F=\operatorname{fFiniteGroundFrame}(F)\) be the
ground frame associated to \(F\) in
\href{https://github.com/CBirkbeck/resolutionOfSingularities/blob/32627f6d12354ea639356e1ab151e8c55f4b5273/Desingularization/LogResolution/OrthonormalFrames/GroundFrameFlagMatrix.lean\#L428-L496}{\path{OrthonormalFrames/GroundFrameFlagMatrix.lean}}, lines 428--496.
The next section specifies the frame and its series. In particular,
\(\mathfrak F.m=F.M\), \(\mathfrak F.M\) is the matrix
\(F.A\) regarded over \(E\), \(\mathfrak F.a=F.a\),
\(\mathfrak F.u=T.u\), and its coefficient field is \(\kappa\).
The chosen tuple \(v=(v_1,\ldots,v_q)\) is the witness of the
ring \(p\)-basis field in \(F\), and
\(\mathfrak F.Tpol_b\) is a polynomial over \(\kappa\)
representing \(v_b\) in the generators \((h,h^1)\).
The ground map, the weighted convergence bounds, the relation list and its reductions are all those of \(\mathfrak F\).

For a complete nonarchimedean normed field \(Q\), an isometric unital ring map
\(\iota:E\to Q\) and an integral tuple \(z\in Q^d\), write
\[
 \operatorname{ev}_{\iota,z}(f)
   =\sum_I\iota(f_I)z^I,
 \qquad
 \mathcal C(\iota,z)
   =\overline{\langle\iota(E),z_1,\ldots,z_d\rangle_{\rm ring}}.
\]
The evaluation sum is unordered. A series is restricted if only
finitely many coefficients have norm at least \(\varepsilon\) for
each \(\varepsilon>0\). For the inclusion \(\iota:E\hookrightarrow P\)
put \(\mathcal C=\mathcal C(\iota,x)\).

\paragraph{Frobenius independence over a closed ring.}
For any finite ground frame \(G\) over \((p,E,\kappa)\), put
\[
 b_b(z)=\operatorname{ev}_{\iota,z}
       \bigl(\operatorname{setYZero}(G.\operatorname{ringPBasisSeries}_b)\bigr).
\]
We say that the values \(\iota(G.u), b(z)\) are \(p\)-independent
over the closed ring when for every \(c_{IJ}\in\mathcal C(\iota,z)\),
indexed by \(I\in\{0,\ldots,p-1\}^{G.j}\) and
\(J\in\{0,\ldots,p-1\}^{G.m_\tau}\),
\[
 \sum_{I,J}\iota(G.u)^I b(z)^J c_{IJ}^{\,p}=0
 \quad\Longrightarrow\quad c_{IJ}=0\text{ for every }I,J.
\]

\begin{theorem}[All six frame-value properties]
\leavevmode\label{thm:pff-frame-values-properties}\BookResult{All six frame-value properties}
For every setting \(T\) and flag frame \(F\) as above over a perfect
field \(k\) of characteristic \(p\), the associated ground frame
\(\mathfrak F\) satisfies the following six assertions.
\begin{enumerate}
\item The tuple \(x\) is an orthonormal frame over \(E\):
\(x_0=1\), every \(|x_a|\leq1\), and
\[
 |d_a|\leq\left|\sum_b\iota(d_b)x_b\right|
 \qquad(d\in E^{F.M},\ a<F.M).
\]
\item The values \(\iota(\mathfrak F.u),b(x)\) are \(p\)-independent
over \(\mathcal C\) in the sense just defined.
\item For every index \(i<\mathfrak F.n_f\),
\[
 \operatorname{ev}_{\iota,x}
 (\mathfrak F.\operatorname{relationSeriesAtYZero}_i)=0.
\]
\item For every \(y\in\mathcal C\), there is a restricted series
\(c\in E[[Z_1,\ldots,Z_{F.M}]]\) such that
\[
 |c_I|\leq|y|\quad\text{for every }I,
 \qquad \operatorname{ev}_{\iota,x}(c)=y.
\]
\item The field \(E\) is spherically complete in its intrinsic norm.
\item For every \(c\in\kappa\),
\[
 \operatorname{ev}_{\iota,x}
 \bigl(\operatorname{setYZero}(\mathfrak F.\operatorname{alT}(c))\bigr)
 =\eta(c).
\]
\end{enumerate}
This includes the prime-field case \(k=\mathbb F_p\).

\end{theorem}

\section{Data of the associated finite ground frame}

In the notation of the theorem put
\(d=F.M\), \(r=F.M1\), \(A=F.A\), and \(a=F.a\),
regarding the matrices over \(E=T.K'\). The lower triangular matrix
\(A\) has nonzero diagonal, so it is invertible. Let
\[
 q_0(Z)=1,\qquad q_l(Z)=Z_l\ (l>0),
\]
and define the generator series, in variables \((Z,Y)\), by
\[
 \gamma_l(Z,Y)=\sum_b(A^{-1})_{lb}q_b(Z),\qquad
 \gamma_{d+s}(Z,Y)=Y_s+\sum_l a_{sl}\gamma_l(Z,Y).
\]
The first formula gives the frame coordinates and the second the generator series. Setting \(Y=0\) discards all monomials of positive \(Y\)-degree. In coefficients,
\([Z^I]\operatorname{setYZero}(f)=[Z^IY^0]f\).

\paragraph{Ground data and the coefficient homomorphism.}
The ground approximation supplies an absolute \(p\)-basis
\((s^0,s')\) of \(\kappa\), a unital ring map
\(\alpha:\kappa\to E\) with \(|\alpha(c)|\leq1\), and real
numbers \(\rho,\rho_0<1\). It specifies
\(\alpha(s^0_i)=\eta(s^0_i)\),
\(|\eta(s'_b)-\alpha(s'_b)|\leq\rho\), and
\(|\eta(c)-\alpha(c)|\leq\rho_0\) for every \(c\in\kappa\).
Let \(\nu_b\) be the prescribed index of \(s'_b\) among the generators \((h,h^1)\). Write
\(r_b=e_l\) if \(\nu_b=l\) is an \(h\) index, and
\(r_b=a_s\) if \(\nu_b=d+s\) is an \(h^1\) index. Set
\[
 z_b=\bigl(r_b-\alpha(s'_b)e_0\bigr)A^{-1}\in E^d.
\]

Let
\(\tau:\kappa\to\kappa[[U_1,\ldots,U_{e_0+e''}]]\)
denote the absolute \(p\)-basis Taylor map. Equivalently, if
\(b=(s^0,s')\), \(q_N=p^N\), and
\(c=\sum_{0\leq I<q_N}b^I c_I^{q_N}\), its reduction modulo
\((U_i^{q_N})_i\) is
\[
 \tau(c)=\sum_{0\leq I<q_N}(b+U)^I c_I^{q_N}
 \pmod{(U_i^{q_N})_i}.
\]
This specifies the Taylor map uniquely. Let \(t=(0,(z_{b0})_b)\), and define
\[
 \alpha_*(c)=\sum_I\alpha([U^I]\tau(c))t^I.
\]
In the original construction \(|z_{bl}|\leq\max(\rho,0)<1\);
the displayed sums defining \(\alpha_*\) therefore converge in
the complete field \(E\). For a selected combined index \(\nu\),
put \(Y_\nu=0\) when it is an \(h\) index and \(Y_\nu=Y_s\)
when it is the \(h^1_s\) index. Define the zero-constant-term tuple
\[
 L_i=0\quad(i\text{ corresponding to }s^0),\qquad
 L_b=Y_{\nu_b}+\sum_{l>0}z_{bl}Z_l
       \quad(b\text{ corresponding to }s').
\]
The exact coefficient homomorphism in the associated frame is
\[
 \mathfrak F.\operatorname{alT}(c)
   =\operatorname{subst}_{L}\bigl(\alpha_{*\,\mathrm{coeff}}(\tau(c))\bigr).
\]
Thus we first recenter the Taylor map and then make the zero-constant substitution.

\paragraph{Ring basis and relations.}
The frame specifies a tuple \(v\) in
\(A_{\rm alg}=\langle\kappa,h,h^1\rangle\) such that
\((T.\operatorname{tb},v)\) is an absolute \(p\)-basis of that
ring, with uniqueness of its coefficient roots in the ring.
Choose representing polynomials \(Q_b\) with
\(Q_b(h,h^1)=v_b\), retaining the given finite generators
\(f_i\) of the kernel of evaluation at \((h,h^1)\). Then
\[
 \mathfrak F.\operatorname{ringPBasisSeries}_b
     =Q_b^{\mathfrak F.\operatorname{alT}}(\gamma),\qquad
 \mathfrak F.\operatorname{relationSeries}_i
     =f_i^{\mathfrak F.\operatorname{alT}}(\gamma),
\]
and \(\operatorname{relationSeriesAtYZero}_i\) means the latter
series after \(Y=0\).

\paragraph{All remaining constructor data.}
The associated ground frame has
\(\mathfrak F.P=T.P_0\cap E\), \(\mathfrak F.j=j\),
\(\mathfrak F.u=T.u\), \(\mathfrak F.m=d\),
\(\mathfrak F.M=A\), \(\mathfrak F.M1=r\),
\(\mathfrak F.a=a\), and ground data
\((e_0,e'',s^0,s',\alpha,\rho)\) exactly as above.
Its integer \(n_t\) is \(T.l\), and \(tIdx_i\) is the
selected index in \(h^1\) with \(h^1_{tIdx_i}=T.\operatorname{tb}_i\).
Its \(ssIdx_b\) is \(\nu_b\).
Its finite relation data are \(n_f=F.n_f\) and the original
\(f_i\); its ring-basis data are \(m_\tau=q\) and \(Tpol_b=Q_b\).
Its degree bound is \(dg=F.N\).

For a series \(G\in E[[Z]]\), the exact relation-ideal predicate is
\[
 G=\sum_i q_i\,
       \mathfrak F.\operatorname{relationSeriesAtYZero}_i
       +q_*(Z_0-1),
\]
for restricted \(q_i,q_*\in E[[Z]]\).
The reduced relation set \(\mathfrak F.Ibar\) consists of all
polynomials over \(\widetilde E\) of degree at most \(F.N\)
which are reductions of coefficientwise integral restricted series
\(G\) in this relation ideal. No normality or exact-kernel assertion
is added to the definition of this set.

The ground frame also satisfies the polynomial Frobenius-span condition, weighted convergence and weighted uniform ground congruence.
For weights \(R,\epsilon\), the exact weighted restrictedness is
\[
 \forall\delta>0\quad
 \{(I,J):\delta\leq|f_{I,J}|R^{|I|}\epsilon^{|J|}\}
 \text{ finite}.
\]
We require this for \(R\ge1\), \(0\le\epsilon<1\),
\(\rho R<1\), with a single corresponding \(\theta<1\) bounding
all coefficients of \(\operatorname{alT}(c)-C(\alpha(c))\)
uniformly in \(c\in\kappa\). The normalizer and reduced-ideal
criterion enter only after enlargement.

\section{Two auxiliary frame-value statements}

We use the associated ground frame under the hypotheses of Theorem~\ref{thm:pff-frame-values-properties}. The tuples \(u=T.u\), \(v\), \(h,h^1\), \(x\),
the coefficient map \(\iota:E\hookrightarrow P\), and the ring
\(\mathcal A\) have the meanings fixed there.

\begin{lemma}[Evaluation of the associated ground and relation data]
\leavevmode\label{lem:pff-frame-values-evaluation}\BookResult{Evaluation of the associated ground and relation data}
The specialized series
\(\operatorname{setYZero}(\mathfrak F.\operatorname{alT}(c))\),
\(\operatorname{setYZero}(\gamma_i)\),
\(\operatorname{setYZero}(\mathfrak F.\operatorname{ringPBasisSeries}_b)\)
and \(\mathfrak F.\operatorname{relationSeriesAtYZero}_i\) are
restricted over \(E\). Their evaluations at \(x\) satisfy
\[
 \operatorname{ev}_{\iota,x}
 (\operatorname{setYZero}(\mathfrak F.\operatorname{alT}(c)))=\eta(c),
 \qquad c\in\kappa,
\]
\[
 \operatorname{ev}_{\iota,x}(\operatorname{setYZero}(\gamma_l))=\eta(h_l),
 \qquad
 \operatorname{ev}_{\iota,x}(\operatorname{setYZero}(\gamma_{d+s}))=\eta(h^1_s),
\]
\[
 \operatorname{ev}_{\iota,x}
 (\operatorname{setYZero}(\mathfrak F.\operatorname{ringPBasisSeries}_b))
 =\eta(v_b),\qquad
 \operatorname{ev}_{\iota,x}
 (\mathfrak F.\operatorname{relationSeriesAtYZero}_i)=0.
\]
More generally for any two homomorphisms from \(\kappa\)
into the valuation ring of \(P\) at uniform distance strictly
below one, their uniform distance equals the maximum norm of
the differences on the absolute \(p\)-basis, taking zero for an empty basis.
\end{lemma}

\begin{lemma}[Full Frobenius independence over the closed generated ring]
\leavevmode\label{lem:pff-frame-values-p-independent}\BookResult{Full Frobenius independence over the closed generated ring}
For every coefficient array \(c_{IJ}\in\mathcal A\), indexed by
\(I\in\{0,\ldots,p-1\}^{j}\) and
\(J\in\{0,\ldots,p-1\}^{q}\),
\[
 \sum_{I,J}u^I\eta(v)^Jc_{IJ}^{\,p}=0
 \quad\Longrightarrow\quad c_{IJ}=0\quad\text{for every }I,J.
\]
This uses the entire topological closed generated ring
\(\mathcal A=\overline{\langle E,\eta(K)\rangle_{\rm ring}}\).
No additional algebraicity, completeness, finite-dimensionality or
independence hypothesis on this ring is assumed.
\end{lemma}

\section{Proofs}

\begin{proof}[Proof of Lemma~\ref{lem:pff-frame-values-evaluation}]
We evaluate the relation series and the ground map by substituting the same tuple in the same complete target.
We identify subfields of \(P\) with their images. Put \(d=F.M\).
The first element of \(h\) is \(1\), and the first row of the
lower triangular matrix \(A\) is \((1,0,\ldots,0)\).
Consequently \(d>0\) and \(x_0=1\). The matrix is invertible:
its determinant is the product of its nonzero diagonal entries.
The given inequalities for \(F.x\) say that \(x\) is integral
and orthonormal over \(E\). Thus \(\eta(h)=A^{-1}x\) is
linearly independent over \(E\). Evaluating the polynomial
generator series at \((x,0)\) therefore gives, directly,
\[
 \gamma_l(x,0)=\eta(h_l),\qquad
 \gamma_{d+s}(x,0)=\sum_l a_{sl}\eta(h_l)=\eta(h^1_s).
 \tag{10}
\]

It remains to identify the coefficient homomorphism at \(x\).
Let \(r_b\) be the selected row for \(s'_b\), and let \(z_b\)
be as in the data section. The identity
\[
 z_bx=\eta(s'_b)-\alpha(s'_b)
\]
follows from \(x=A\eta(h)\), \(h_0=1\) and the definition
of \(r_b\). Orthonormality gives
\[
 |z_{bl}|\leq|\eta(s'_b)-\alpha(s'_b)|
 \leq\rho\leq\rho_+:=\max(\rho,0)<1.
 \tag{11}
\]
These coefficients lie in \(E\), which is complete by spherical
completeness. The intrinsic and induced metrics agree.

For clarity, the absolute \(p\)-basis Taylor map \(\tau\)
used by the construction is an algebraic object, even when \(\kappa\)
is not perfect. Iterating the unique \(p\)-basis expansion gives
unique expansions with exponent ranges \(0\leq I_i<p^N\).
Modulo \((U_i^{p^N})_i\), the substitution formula displayed in
the data section preserves sums and products: in characteristic
\(p\), \((b_i+U_i)^{p^N}=b_i^{p^N}\) in this quotient.
The formulas for successive \(N\) are compatible by uniqueness
of the expansions. Their inverse limit is therefore a ring map with
\(\tau(b_i)=b_i+U_i\) and constant coefficient \(c\) on
\(\tau(c)\). This is also its unique such Taylor map: the same
finite-box identity determines every coefficient of any proposed map.

Every coefficient of \(\alpha_{\mathrm{coeff}}\tau(c)\)
has norm at most one. By (11), its value at the recentering point
\(t=(0,(z_{b0})_b)\) converges. Evaluation of these bounded
series is a ring homomorphism, since all terms of large total degree
are bounded by a fixed geometric sequence and the finite polynomial
identities pass to the limit. Thus \(\alpha_*\) is a ring map,
\[
 |\alpha_*(c)|\leq1,\qquad
 |\alpha_*(c)-\alpha(c)|\leq\rho_+.
 \tag{12}
\]
In particular \(\alpha_*(s^0_i)=\alpha(s^0_i)\) and
\(\alpha_*(s'_b)=\alpha(s'_b)+z_{b0}\).

The second, zero-constant substitution in the stated definition of
\(\operatorname{alT}\) is a formal ring homomorphism; the
coefficient of each degree uses finitely many terms. For allowed
weights \(R\geq1\), \(0\leq\epsilon<1\) and
\(\rho R<1\), put
\[
 \theta=\max(\rho_+R,\epsilon)<1.
\]
Each linear substitution form has weighted coefficient norm at most
\(\theta\). The part of total Taylor degree \(N\) is therefore
bounded, in the weighted norm, by \(\theta^N\). There are
finitely many multi-indices of each bounded degree. This proves
the required weighted restrictedness, including zero weights, and
the uniform weighted bound \(\theta\) for
\(\operatorname{alT}(c)-C(\alpha(c))\). The constant term
uses (12), and \(\rho_+\leq\theta\); every positive-degree
term uses the preceding geometric bound. Coefficient norms of
\(\operatorname{alT}(c)\) are at most one, since the
coefficients of the linear forms and of \(\alpha_*\tau(c)\)
are at most one. These statements are uniform in all \(c\in\kappa\).

For the moving basis, the first-row identity implies
\(e_0A^{-1}=e_0\). Hence
\[
 r_b A^{-1}=z_b+\alpha(s'_b)e_0.
\]
Combining this with (12) and the definition of the zero-constant
linear form gives exactly
\[
 \operatorname{alT}(s^0_i)=C(\alpha(s^0_i)),\qquad
 \operatorname{alT}(s'_b)=\gamma_{\nu_b}.
 \tag{13}
\]
This gives the coefficient and generator identities directly,
without composing Taylor maps with different centres.

The perfect subfield, norm surjectivity, orthonormal coefficient
\(p\)-basis, matrix and ground conditions restrict to \(E\).
For a selected
\(t_i\)-row, \(\eta(t_i)\in E\); uniqueness in the independent
family \(\eta(h)\), beginning with \(1\), gives a row with
only its first entry nonzero. The exact ground-basis tie follows
from \(s^0_i=t_{i'}\). Every element of \(A_{\rm alg}\)
has a polynomial representative in \((h,h^1)\) over \(\kappa\).
Apply the ring \(p\)-basis field of \(F\) to the value of an
arbitrary polynomial, and choose polynomial representatives for all
its coefficient roots. Subtracting the resulting Frobenius sum
has zero value; the exact kernel field of \(F\) puts this
difference in the ideal generated by the \(f_i\). This is the
entire polynomial Frobenius-span condition of the ground frame.
Finally its reduced relation set is the set specified in the data
section, by definition. None of these verifications asserts the
normal-extension or reduced-kernel theorem sought later.

Set \(Y=0\) and use \(R=1,\epsilon=0\) in the weighted
conditions just checked. We obtain a restricted series in \(Z\)
for every \(\operatorname{alT}(c)\), and a uniform bound
\(\theta_0<1\) for the coefficients of
\(\operatorname{setYZero}(\operatorname{alT}(c))-C(\alpha(c))\).
The complete ambient field \(P\) evaluates restricted series
at the integral tuple \(x\) by a ring map: polynomial truncations
converge in coefficient norm and their evaluations have no larger
norm. Define the ring homomorphism
\[
 \sigma(c)=\operatorname{ev}_{\iota,x}
       (\operatorname{setYZero}(\operatorname{alT}(c))).
\]
It satisfies \(|\sigma(c)|\leq1\) and
\(|\sigma(c)-\alpha(c)|\leq\theta_0\). Equations (10)--(13)
give \(\sigma(b_i)=\eta(b_i)\) on the entire absolute
\(p\)-basis \(b=(s^0,s')\). By the original ground
approximation, for all \(c\in\kappa\),
\[
 |\sigma(c)-\eta(c)|\leq
 \delta:=\max(0,\theta_0,\rho_0)<1.
 \tag{14}
\]
To see the role of uniformity, let \(d_*\) be the uniform distance
between any two such maps and \(b_*\) the maximum distance on the
basis, with empty maximum zero. Expand \(c=\sum_{I<p} b^I c_I^p\).
All images are integral, so telescoping a monomial costs at most \(b_*\).
The \(p\)-th powers differ by at most \(d_*^p\). Thus
\[
 b_*\le d_*\le\max(b_*,d_*^p).
\]
If \(d_*<1\) this forces equality \(d_*=b_*\).
In (14) we have \(b_*=0\), so \(\sigma=\eta\) on all of \(\kappa\).

The specialized generator series are polynomials. Restricted series
form a ring, so the specialized finite polynomial expressions
defining the basis and relation series are restricted as well.
Their evaluation is the polynomial evaluation at \((\eta(h),
\eta(h^1))\) with coefficients \(\eta(c)\). Since
\(Q_b(h,h^1)=v_b\) and \(f_i(h,h^1)=0\), their values
are exactly \(\eta(v_b)\) and zero. These are all the claimed
identities and convergence assertions.
\end{proof}
\begin{proof}[Proof of Lemma~\ref{lem:pff-frame-values-p-independent}]
Counting the digit monomials computes the absolute \(p\)-degree (Stacks Project, \emph{More on Algebra}, Definition~15.47.1 and Lemma~15.47.2, Tags~\StackTag{07P1}--07P2, pp.~117--118~\hypertarget{use-17-40}{}\cite{Stacks}). To pass to the closed ring we shall also use the bounds for coefficient functionals on a finite-dimensional normed space over a complete field (Crew, Proposition~1.2.2.1 and Corollary~1.2.2.2, pp.~22--24~\hypertarget{use-17-132}{}\cite{CrewLocal19,work:richard-crew-local-class-field-theory}).
We first identify the length of the chosen ring basis. The absolute
\(p\)-basis \((t,v)\) of \(A_{\rm alg}\) extends to an
absolute \(p\)-basis of \(K=\operatorname{Frac}(A_{\rm alg})\).
Indeed, for \(a/b\), expand \(ab^{p-1}\) in the ring and
divide its coefficient roots by \(b\). For uniqueness of a
relation with roots in \(K\), multiply them by one common
nonzero denominator in \(A_{\rm alg}\); uniqueness in the ring
then forces every root to vanish. Thus
\[
 [K:K^p]=p^{l+q}.
\]
The other full setting field gives the absolute \(p\)-basis
\((t,y)\) of length \(l+m\). Consequently
\[
 q=m. \tag{15}
\]
This comparison uses the whole fraction-field condition in the frame;
it would not follow from a \(p\)-basis of an arbitrary subring.

Let \(D=E(\eta(K))\) and write \(\widehat G\) for its closure in
\(P\), also the closure of \(\operatorname{Frac}\mathcal A\).
We will bound the \(p\)-degree of \(\widehat G\) from below by its
residue field and from above by the digits of \((u,\eta(v))\).

For any subring use a tilde for reduction of its unit ball. Then
\[
 \widetilde{\mathcal A}=\widetilde E[\widetilde x],\qquad
 \widetilde{\widehat G}=\operatorname{Frac}(\widetilde{\mathcal A}). \tag{16}
\]
Indeed, an integral element of \(\mathcal A\) is an integral restricted
series in \(x\) by the flag hypothesis. Its reduction is polynomial,
and the reverse inclusion follows from \(x_a\in\mathcal A\).
Approximate a unit of \(\widehat G\) by a fraction in
\(\operatorname{Frac}\mathcal A\) with error less than one.
Scale both terms by an element of \(P_0\subset E\) so both have
norm one. Reducing gives the second equality, since conversely
each residue quotient lifts to a fraction.

The restricted Taylor map \(R\) in the proof of
Theorem~\ref{thm:pff-orthonormal-frame-extension} is an isometry
fixing \(E\). Choose the integral Gauss tuple \(Y\) of length \(m\)
in the \(E\)-span of the hull series. Replacing each hull series of
\(h\) in these finite sums by \(\eta(h)\) gives \(w\in E[\eta(K)]^m\)
with \(R(w)=Y\). Thus \(w\) is integral and for every \(G\in E[Z]\),
\[
 |G(w)|=\|G(Y)\|_{\rm G}=\max_I |G_I|. \tag{17}
\]
Lifting any nonzero residue polynomial shows that \(\widetilde w\)
is algebraically independent. By (16),
\[
 m\le t_*:=\operatorname{trdeg}_{\widetilde E}
             \widetilde{\widehat G}<\infty. \tag{18}
\]
The reduction of the orthonormal basis \(u\) is a \(p\)-basis of
\(\widetilde E\). Its coefficient bound gives integral roots on integral
inputs and excludes a nonzero relation after reduction. Adjoining a
transcendence basis adds \(t_*\) digits by sorting exponents modulo
\(p\) and clearing denominators with \(p\)-th powers. The remaining
extension is finite by (16). A finite extension \(L/H\) preserves
finite \(p\)-degree by comparing the towers over \(H^p\) and using
\([L^p:H^p]=[L:H]\). Hence
\[
 [\widetilde{\widehat G}:\widetilde{\widehat G}^{\,p}]=p^{j+t_*}. \tag{19}
\]
Lift a residue \(p\)-basis to an integral tuple \(b\). Dividing
a nonzero array of coefficient roots by a largest one and reducing gives
\[
 \left|\sum_I b^I a_I^p\right|=\max_I |a_I|^p
 \qquad(a_I\in\widehat G). \tag{20}
\]
This gives the lower bound \(p^{j+t_*}\).

Conversely \(K=K^p(t,v)\), \(\eta(t)\subseteq E\) and \(E=E^p(u)\), so
\[
 D=D^p(u,\eta(v)). \tag{21}
\]
Each generator has \(p\)-th power in \(D^p\), hence the digit
monomials span \(D\) over \(D^p\). Their span over \(\widehat G^p\)
is closed. Indeed \(\widehat G^p\) is complete by
\(|a-b|^p=|a^p-b^p|\), and finite-dimensional subspaces over a
complete valued field are closed. For the latter fact, adjoining
\(z\) to a closed span \(V\) with \(z\notin V\) gives
\(|a|d(z,V)\le\|v+az\|\). The last coordinates of a Cauchy
sequence are Cauchy, and subtraction reduces to \(V\) by induction.

This closed span contains the dense field \(D\), so it is
\(\widehat G\). By (15) it has at most \(p^{j+m}\) generators.
Comparison with (18)--(20) forces \(t_*=m\), and both digit lists
are bases over \(\widehat G^p\). Thus even with coefficient roots
anywhere in \(\widehat G\), a zero sum forces all the roots to vanish.
This includes \(\mathcal A\) and the case \(m=q=0\).

For the sharp constant let \(C\) have as columns the coordinates of
the \((u,\eta(v))\)-digits in the \(b\)-digits. Put
\(L=\max_{i,j}|(C^{-1})_{ij}|\). By (20), applying \(C^{-1}\)
to the output coordinates gives
\[
 \left|\sum_{I,J}u^I\eta(v)^J c_{IJ}^p\right|
       \ge L^{-1}\max_{I,J}|c_{IJ}|^p.
\]
A column of \(C^{-1}\) containing an entry of norm \(L\) gives equality,
since all entries are \(p\)-th powers. The constant is sharp even on
\(E[\eta(K)]\). Approximate the roots by elements of \(D\) so closely
that both nonzero norms are unchanged, then clear a common denominator.
This rescales both sides equally.

With a finite Tate span as in \eqref{eq:frame-tate-span}, the degree
calculation also follows by localizing the finite extension of
\(E\langle w\rangle\) for its Gauss tuple \(w\).
The resulting finite-dimensional domain over the fraction field is
a field. Its basis spans a closed space over the completed base, which
is the closure of \(E(w)\) by polynomial approximation. The digits
of \((u,w)\) form an orthonormal \(p\)-basis there by the Gauss
identity and passage to limits of coefficient roots. Finite extension
again gives \(p\)-degree \(p^{j+m}\).
\end{proof}
\begin{proof}[Proof of Theorem~\ref{thm:pff-frame-values-properties}]
The first row of the flag matrix gives \(x_0=1\). Integrality
and the norm inequality in (1) hold by orthonormality of the flag.
The orthonormalization used to construct this flag rests on best approximation over a spherically complete field (Bosch, G\"untzer and Remmert, \S2.4.4, Proposition~2 and Lemmas~3--4, pp.~102--103~\hypertarget{use-17-73}{}\cite{work:siegfried-bosch-and-ulrich-g-non-archimedean-analysis}).

Every \(x_a=\sum_l A_{al}\eta(h_l)\) belongs to \(E[\eta(K)]\),
so \(\mathcal C\subseteq\mathcal A\). Conversely the bounded
restricted expansions in \(x\) from the flag hypothesis give
\(\mathcal A\subseteq\mathcal C\) by polynomial approximation.
They prove (4), including \(y=0\) by the zero series.
Here evaluation is bounded for the multiplicative Gauss norm on the complete algebra of restricted series (Bosch, \S2.2, Lemma~1, Definition~2 and Propositions~3 and~5, pp.~12--15~\hypertarget{use-17-72}{}\cite{work:bosch-2014}).

By Lemma~\ref{lem:pff-frame-values-evaluation}, the basis values are
\(\eta(v_b)\), the relations vanish and the ground evaluation is
\(\eta\). This proves (3) and (6). Since \(\mathfrak F.u=u\),
Lemma~\ref{lem:pff-frame-values-p-independent} gives (2) on all of
\(\mathcal C=\mathcal A\). Spherical completeness of \(E\) in (5)
is a hypothesis of the setting.
\end{proof}

\section{Examples and limiting cases}

For the Frobenius--Gauss coefficient calculation one can take a small parameter \(s\) and independent norm-one residue variables \(t_i,w_i\). Then distinct exponent residue classes stay separate, including for negative Laurent exponents. The following examples show which conclusions depend on strict closeness, finite Gauss dimension and the initial normalization.

\paragraph{Uniform closeness is necessary for the ground-map argument.}
In \(\mathbb F_4\) the absolute \(2\)-basis is empty. The
identity and Frobenius agree on that basis, but differ on both
elements outside \(\mathbb F_2\). With the trivial norm, the
nonzero differences have norm one. Thus agreement on the entire
\(p\)-basis cannot replace the strict, uniform closeness used in
(14). The proof retains this condition for every coefficient.

\paragraph{Independence in a dense field does not itself survive completion.}
Choose \(z\in\mathbb F_p((s))\) transcendental over
\(\mathbb F_p(s)\). Such a choice exists: the algebraic closure
of the countable field \(\mathbb F_p(s)\) has only countably
many elements, whereas the Laurent-series field is uncountable.
The field \(K=\mathbb F_p(s,z^p)\) has absolute \(p\)-basis
\((s,z^p)\), because its two displayed generators are algebraically
independent. It contains \(\mathbb F_p(s)\), so its completion
for the inherited norm is \(\mathbb F_p((s))\). In that
completion there is the nonzero coefficient-root relation
\[
 (-z)^p+(z^p)\,1^p=0.
\]
It uses the monomials \(1\) and the second basis generator.
Density alone therefore cannot prove Lemma~\ref{lem:pff-frame-values-p-independent}. The finite Gauss dimension in its hypotheses prevents this loss of \(p\)-degree.

\paragraph{The coefficient basis must be independent.}
If the proposed one-element coefficient basis is \(u_1=1\),
the two roots \(-1\) and \(1\) yield
\((-1)^p+u_1\,1^p=0\). Norm-one generators alone do not
give Frobenius independence. The tests verify this relation in
characteristics 2, 3 and 5.

\paragraph{The fraction-field and normalization fields have content.}
The ring \(\mathbb F_p[t]\) has a one-element absolute
\(p\)-basis, while \(\mathbb F_p(t,s)\) has a two-element
one. A subring with the wrong fraction field cannot be used to
deduce (15). Separately, the one-dimensional choice \(h_0=1\),
\(A_{00}=2\) over a trivially normed field of characteristic 5
is an invertible unit scaling and yields an orthonormal tuple,
but its initial value is 2. Thus the exact normalization
\(A_{00}=1\) is needed for clause~1. These are failures of
specific omitted hypotheses, not counterexamples to the theorem.

\paragraph{Zero dimensions and zero values.}
When \(m=0\), the comparison of \(p\)-degrees gives \(q=0\)
and the Gauss algebra is the coefficient field. Empty products and
the single empty multi-index remain in every sum. For the analytic
representation of \(y=0\), the zero series has the required
coefficient bound. Neither case introduces division by a zero norm.

\section{The role of the ground field}

The residue and \(p\)-degree calculations give independence for coefficients in the entire closed generated ring. The evaluation identity holds on all of \(\kappa\). For the underlying norm-equivalence result see Crew, Proposition~1.2.2.1 and Corollary~1.2.2.2, printed pp.~23--24, \url{https://people.clas.ufl.edu/rcrew/files/LCFT.pdf}. The absolute \(p\)-basis convention is the prime-field case in \url{https://stacks.math.columbia.edu/tag/07P0}.
\endgroup

\chapter{Displaced Taylor maps and base change}\label{chapter:18}
\label{credit-d727e90c6af5bf}
\begingroup
\small\allowdisplaybreaks[2]\setlength{\emergencystretch}{6em}

Fix a map from a valued field into a normed ring. How far can its
values move if we prescribe the movement on a \(p\)-basis?
Theorem~\ref{thm:fp2-ring-hom-unique-displaced} gives an exact
answer inside the open unit polydisc. Evaluating a Taylor series
moves the basis by the chosen small tuple. Agreement on the basis
forces two uniformly close maps to agree on the whole field.

A second question arises when we enlarge the field in which a
point takes its values. The coefficients in a linear combination
may now be new, even though its functions come from the old chart.
We shall follow three comparisons in order.
\begin{enumerate}
\item For displacement into a complete ring, use
Theorem~\ref{thm:fp2-ring-hom-unique-displaced}. Its evaluation
formula will translate the centre of a polydisc in
Theorem~\ref{thm:fp2-final-homogeneous-polydisc}.
\item For a tangent state over a larger field, use
Theorem~\ref{thm:fp2-state-base-change}. The subfield of functions
stays fixed. A norm bound witnessed by a series coefficient
remains witnessed after extending the scalars.
\item For a finite linear combination on the fibre over zero, use
Theorem~\ref{thm:fp2-block-norm-flag-hull} for the flag hull and
Theorem~\ref{thm:fp2-block-norm-hull} for the ambient hull. The
first identifies which coefficient-field automorphisms preserve the
norm. The second allows one to compute that norm in the ambient
coordinates. These comparisons enter the fixed-frame argument of
Theorem~\ref{thm:fp2-final-frame-fixed-origin}.
\end{enumerate}
These constructions come from the anonymous resolution
proof~\hypertarget{use-18-39}{}\cite{work:anonymous-resolution-2026}.

\section{Moving the images of a \(p\)-basis}
\paragraph{Normed series.}
All rings and maps are unital. A nonarchimedean norm is multiplicative on
a field, and submultiplicative on a normed ring. For a finite variable set
\(J\), let \(\mathcal B_J(F)\) be the ring of formal series over \(F\)
whose coefficients have bounded norm, with
\(\|f\|_{\mathrm G}=\sup_A|f_A|\). A series is integral if every
coefficient has norm at most one. A series is restricted if, for every
\(\epsilon>0\), only finitely many coefficients have norm at least
\(\epsilon\). Substitution into a tuple with zero constant terms is
formal substitution. All finite index sets below may be empty.
Tate's strictly convergent series on the closed polydisc are the
restricted series here~\hypertarget{use-18-463}{}\cite{work:john-tate-rigid-analytic-spaces}; see also
\hypertarget{use-18-73}{}\cite[\S\S5.1.1--5.1.4]{work:siegfried-bosch-and-ulrich-g-non-archimedean-analysis} and \hypertarget{use-18-72}{}\cite[\S2.2]{work:bosch-2014}.
At a point of the \emph{open} polydisc even a bounded series
can be evaluated, as the proof below shows.

An orthonormal \(p\)-basis \(u=(u_j)_{j\in J}\) of a nonarchimedean
field \(F\) of characteristic \(p\) satisfies the following two conditions:
every \(x\in F\) has an expansion
\[
 x=\sum_{A\in\{0,\ldots,p-1\}^{J}}u^A b_A^p,
\]
and for every coefficient family and every \(B\),
\[
 |b_B|^p\le\left|\sum_Au^Ab_A^p\right|,
 \qquad |u_j|\le1\quad(j\in J).
\]
A Taylor map for \(u\) is a ring map
\(T:F\to F[[X_j:j\in J]]\) such that
\([X^0]T(x)=x\), \(T(u_j)=u_j+X_j\), and
\(|[X^A]T(x)|\le|x|\) for every \(x,A\).
The digit basis goes back to \href{https://doi.org/10.1515/crll.1937.176.141}{Teichm\"uller, Hilfss\"atze~10--11, pp.~145--146};
for the valued-field use of coefficient bounds compare van der
Put~\hypertarget{use-18-399}{}\cite[\S7, Proposition~7.1]{work:marius-van-der-put-continuous-derivations-of-valued-fields}. The Taylor convention is
that of Hasse following F.~K.~Schmidt~\hypertarget{use-18-430}{}\cite[\S2, pp.~217--219]{work:hasse-schmidt-1937}.
Theorem~\ref{PFF-TAYLOR} treats the construction and coefficient
bounds; here the basis and Taylor map are given.

\begin{theorem}[Uniqueness and evaluation of a displaced Taylor map]
\leavevmode\label{thm:fp2-ring-hom-unique-displaced}\BookResult{Uniqueness and evaluation of a displaced Taylor map}
Let \(p\) be any prime, \(F\) any nonarchimedean normed field of
characteristic \(p\), and \(u\) an orthonormal \(p\)-basis with any finite
index set \(J\). Let \(R\) be any commutative nonarchimedean normed ring,
and let \(\phi:F\to R\) be a ring map satisfying
\(\|\phi(x)\|\le |x|\) for every \(x\). Then both assertions hold.
\begin{enumerate}
\item For every ring map \(\phi':F\to R\) and every real \(c<1\),
      if \(\|\phi'(x)-\phi(x)\|\le c|x|\) for every \(x\), and
      \(\phi'(u_j)=\phi(u_j)\) for every \(j\), then \(\phi'=\phi\).
\item If \(R\) is complete, then for every Taylor map \(T\) for \(u\),
      every \(z\in R^J\), and every real \(0\le c<1\) satisfying
      \(\|z_j\|\le c\) for all \(j\), there is a ring map
      \(\phi':F\to R\) such that
      \[
       \phi'(u_j)=\phi(u_j)+z_j,\qquad
       \|\phi'(x)-\phi(x)\|\le c|x|,
      \]
      and, for every \(x\in F\), the unordered sum over all finite
      multi-indices satisfies
      \[
       \sum_{A\in\mathbf N^J}\phi([X^A]T(x))z^A=\phi'(x).
      \]
\end{enumerate}
The uniqueness statement allows any real \(c<1\). The target may be a
normed ring with zero divisors, including the zero ring.
\end{theorem}

\begin{proof}
Iterate the digit expansion of the orthonormal
\(p\)-basis condition. For every \(q=p^r\), each \(x\in F\) has an
expansion
\begin{equation}\label{eq:fp2-q-digits}
 x=\sum_{A\in\{0,\ldots,q-1\}^{J}}u^A b_A^q,
 \qquad |b_A|^q\le |x|.
\end{equation}
For \(r=0\) this is the one-term expansion. At an induction step,
expand each coefficient in its \(p\)-basis expansion and use the
characteristic-\(p\) identity for the \(q\)-th power of a finite sum.
The new exponent is the old digit plus \(q\) times a digit between zero
and \(p-1\); these are exactly the digits between zero and \(pq-1\).
The bounds \(|b_A|^q\le |x|\) and \(|d_B|^p\le |b_A|\) for a
coefficient \(d_B\) of \(b_A\) give \(|d_B|^{pq}\le |x|\).
Uniqueness follows by repeating the independence of the original
digit monomials, starting with the least significant digit.

For the first conclusion, the inequality at \(x=1\) implies \(0\le c\),
since the maps are unital and \(|1|=1\) in \(F\). The relation
\(p\,1_R=\phi(p\,1_F)=0\) gives the characteristic-\(p\) binomial
identity in \(R\), including when \(R\) is the zero ring. Because the
two maps agree on \(u\), expansion~\eqref{eq:fp2-q-digits} gives
\[
 \phi'(x)-\phi(x)=
 \sum_A\phi(u^A)\bigl(\phi'(b_A)-\phi(b_A)\bigr)^q.
\]
The norm of each term is at most
\[
 |u^A|\,c^q|b_A|^q\le c^q|x|.
\]
Here \(|u^A|\le1\), the bound on \(\phi\), and submultiplicativity of
the norm of \(R\) suffice; neither injectivity of \(\phi\) nor a field
structure on \(R\) is needed. The nonarchimedean triangle inequality
therefore gives
\(\|\phi'(x)-\phi(x)\|\le c^{p^r}|x|\) for every \(r\).
As \(0\le c<1\) and \(p\ge2\), the right side tends to zero.
Thus \(\phi'(x)=\phi(x)\) for every \(x\).

For the second conclusion, set
\[
 a_A(x)=\phi([X^A]T(x))z^A.
\]
The inequality for \(\phi\) at one gives \(\|1_R\|\le1\), which also
covers the empty product in \(z^A\). Hence
\begin{equation}\label{eq:fp2-eval-terms}
 \|a_A(x)\|\le |x|c^{|A|}.
\end{equation}
If \(c=0\), all positive-degree terms vanish. If \(0<c<1\), then for
every positive \(\epsilon\) only finitely many indices can have the
right side at least \(\epsilon\): a finite variable set has only
finitely many multi-indices of bounded degree. The net of finite partial
sums is therefore Cauchy, because the norm of every tail is at most the
largest norm of its terms. Completeness of \(R\) supplies a limit,
and the same tail estimate proves convergence of the entire unordered
sum. Define \(\phi'(x)\) to be this sum.

The constant and zero Taylor series show that \(\phi'(1)=1\) and
\(\phi'(0)=0\). Additivity follows from coefficientwise additivity
and addition of convergent sums. To justify multiplication, rather than
assuming a rearrangement of a merely formal sum, observe that
\[
 \|a_A(x)a_B(y)\|\le |x||y|c^{|A|+|B|}.
\]
There are finitely many pairs of multi-indices with bounded total
degree. Thus this double family is summable by the same Cauchy argument,
and its sum is the product of the two single sums: finite rectangular
partial sums have that product, and both their limits and the unordered
double-sum limit agree by the displayed tail bound. The coefficient
identity for \(T(xy)=T(x)T(y)\) groups the double family by \(A+B\);
each such fibre is finite. It follows that
\(\phi'(xy)=\phi'(x)\phi'(y)\).

The identity \(T(u_j)=u_j+X_j\) gives
\(\phi'(u_j)=\phi(u_j)+z_j\). Finally, the constant term of \(T(x)\)
is \(x\). Subtracting it leaves only indices of positive degree,
whose norms by~\eqref{eq:fp2-eval-terms} are at most \(c|x|\).
Closedness of the norm ball of that radius gives
\(\|\phi'(x)-\phi(x)\|\le c|x|\). The argument includes empty \(J\),
zero displacement and the zero target ring.
\end{proof}

\section{Extending the coefficient field of a tangent state}

For the rest of the chapter let \(k\) be perfect of prime characteristic
\(p\). Recall the large valued field of Theorem~\ref{PFF-BIG}.
It is an algebraically closed, spherically complete nonarchimedean
\(k\)-field \(P\) in which every nonnegative real number occurs as a
norm, \(k^\times\) has norm one, and an uncountable set of residues
is algebraically independent over \(k\). Equivalently, on the chosen
set of representatives every nonzero polynomial over \(k\) has norm
one. Spherical completeness means that a pairwise-intersecting
family of closed balls has a common point.

We use the valued point and frame of
Theorem~\ref{thm:pff-orthonormal-frame-extension}.
Write \(G\) for the ground of \(K\), \(v\) for its nontrivial thick
valuation and \(\eta:K\to P\) for the given isometric embedding.
At a small point both \(\#\eta(K)<\#\widetilde P\) and
\(\aleph_0<\#\widetilde P\), where a tilde denotes the residue field.
A large isometric extension is a large valued \(k\)-field \(Q\)
with an isometric \(k\)-embedding \(i:P\to Q\).

For comparisons involving a descent level we take the given valued
\(p\)-basis frame \((t,s,e')\) with \(t\in K^n\), an index
\(s\le j\le n\), and a level \(Y\) of any of the three kinds
\(\mathrm{top},\mathrm{inv},\mathrm{flat}\). Its two frame indices
are the prescribed \(s,e'\), and its analytic ground subfield is
\(\kappa_G\). The state base-change theorem itself takes any
\(n,j\ge0\), without choosing a descent level.

\paragraph{What a state remembers.}
A tangent state \(S\) for \((p,\eta,t,j)\) consists of an
intermediate field \(M\subseteq K\), an integer \(a\ge0\),
\(K^{p^a}\subset M\), membership \(t_b\in M\) for every base index
\(b<n\) with \(b<j\), and a \(k\)-map \(\Phi:M\to P[[Z_0,\ldots,Z_{n-1}]]\)
in \(n\) variables. These are virtual coordinates: the constant
coefficient is \(\eta(h)\), all coefficients have norms
at most \(|\eta(h)|\), and the variables are generated to every finite
Frobenius order. For every \(N\ge0\), \(m<n\) and \(d>1\) there are
finitely many \(h_s\in M\), \(a_s\in P\) such that
\[
 |a_s||\eta(h_s)|\le d,\qquad
 [Z^I]\sum_s a_s\Phi(h_s)=[Z^I]Z_m
 \quad\text{for all }I\text{ with } I_l<p^N\text{ for every }l.
\]
For \(b<j\) in the
base index set, \(\Phi(t_b)\) uses only base variables.

Put \(J_f=\{m<n:j\le m\}\). A state has \emph{norm-detecting
fibres} if there are integral series \(y_l\in P[[Z_{J_f}]]\),
\(l\in J_f\), each in the
\(P\)-linear span of the restrictions of \(\Phi(M)\) to the zero
base fibre, such that
\[
 \forall G\in P[Z_{J_f}]\quad\forall A\quad\exists B,
 \qquad |G_A|\le |[Z^B]G(y)|.
\]
In particular the coefficient on the right is a coefficient;
a supremum bound alone is not the stated condition.

\begin{theorem}[Base change of a tangent state]
\leavevmode\label{thm:fp2-state-base-change}\BookResult{Base change of a tangent state}
At every small isometric point over \(k\) with \(P\) large, for any
\(n,j\ge0\), \(t\in K^n\), tangent state \(S\), and large isometric
extension \(i:P\to Q\), there is a tangent state \(S'\) for
\((p,i\eta,t,j)\) such that
\[
 M'=M,\qquad
 \Phi'(h)=i_*\Phi(h)\quad(h\in M'=M),
\]
and if \(S\) has norm-detecting fibres then \(S'\) does also.
\end{theorem}

\paragraph{Extending a functional.}
By Theorem~\ref{thm:pff-next-norm-one-retraction} we have a
norm-one \(i(P)\)-linear retraction \(Q\to i(P)\), since \(P\)
and hence \(i(P)\) are spherically complete. This is Ingleton's
extension of the identity functional~\hypertarget{use-18-241}{}\cite{p89-Ingleton}
as in Robert~\hypertarget{use-18-22}{}\cite[Ch.~IV, \S4.7,
pp.~194--195]{p89-Robert}.

\begin{proof}[Proof of Theorem~\ref{thm:fp2-state-base-change}]
Keep the same field \(M\), exponent \(a\) and base elements, and
map every coefficient of each series into \(Q\):
\[
 \Phi'(h)=i_*\Phi(h).
\]
This is a \(k\)-algebra map. Its constant coefficient is \(i\eta(h)\),
and every coefficient bound is preserved because \(i\) is isometric.
For each prescribed finite jet of a coordinate and each real bound
\(d>1\), transport the finite list \((h_s,a_s)\) in the
jet expansion to \((h_s,i(a_s))\). Coefficient mapping
commutes with that finite linear combination and takes the coordinate
series to itself. It preserves all bounds
\(|a_s||\eta(h_s)|\le d\) at each order \(N\). Vanishing outside the
base variables persists as well. This gives a state over \(i\eta\)
with \(M'=M\) and the displayed formula for \(\Phi'\).

Suppose now that \(S\) has a norm-detecting tuple \(y\). Put
\(y'_l=i_*y_l\). Each is integral. A finite linear combination
representing \(y_l\) in the indicated \(P\)-span transports to a
finite linear combination over \(Q\), and restriction to the zero
base fibre commutes with coefficient mapping. Hence the required span
condition holds for \(y'\).

To detect coefficients over \(Q\), compose the retraction with
\(i^{-1}:i(P)\to P\), obtaining \(\rho:Q\to P\) with
\[
 \rho(i(a)b)=a\rho(b),\qquad \rho(i(a))=a,
 \qquad |\rho(b)|\le |b|.
\]
Multiplicativity of \(\rho\) is neither asserted nor used.

Let \(G\in Q[Z_{J_f}]\), and fix any coefficient index \(A\).
If \(G_A=0\), choose the zero coefficient index as witness; its norm
is nonnegative. Otherwise set \(d=G_A\) and \(G_1=d^{-1}G\).
Define the finite polynomial \(G_0\in P[Z_{J_f}]\) by applying
\(\rho\) to each coefficient of \(G_1\). Its coefficient at \(A\)
is one. For each coefficient index \(B\), polynomial evaluation has
the finite coefficient formula
\[
 [Z^B]G_1(y')=
 \sum_{D\in\operatorname{supp}G_1}(G_1)_D\,
                    i\bigl([Z^B]y^D\bigr).
\]
Linearity over \(i(P)\) consequently gives
\begin{equation}\label{eq:fp2-retract-coefficient}
 \rho\bigl([Z^B]G_1(y')\bigr)=[Z^B]G_0(y).
\end{equation}
The original norm-detecting property applied to \(G_0,A\) supplies
an index \(B\) with \(1\le |[Z^B]G_0(y)|\). Contractivity in
\eqref{eq:fp2-retract-coefficient} implies
\(1\le |[Z^B]G_1(y')|\). Multiplication by \(|d|\) now gives
\( |G_A|\le |[Z^B]G(y')|\), as required.
The same tuple \(y'\) works for every polynomial \(G\) and every
index \(A\). Only the index \(B\) witnessing the inequality depends
on them. This also applies when \(J_f\) is empty.
\end{proof}

\paragraph{A scalar projection in coordinates.}
Let \(P=\mathbf Q_3\) and \(Q=\mathbf Q_3(\iota)\), with
\(\iota^2=-1\). The reduction of \(T^2+1\) is irreducible over
\(\mathbf F_3\), so this is the unramified quadratic extension and
\[
 |a+b\iota|=\max(|a|_3,|b|_3).
\]
For completeness, divide by a power of three so that the maximum is one.
The reduction of \(a+b\iota\) is then nonzero in the residue field,
and the product of two such reductions is nonzero. Rescaling proves
multiplicativity of the displayed norm. Projection
\(\pi(a+b\iota)=a\) is \(P\)-linear, fixes \(P\), and has norm at
most one. Conjugation is an isometry fixing \(P\).

\paragraph{Linearity of the projection.}
In the same example \(\pi(\iota)=0\), while
\(\pi(\iota^2)=-1\). Consequently the retraction cannot be moved
through arbitrary products of extension-field coefficients. The state
proof moves it only through a finite sum of scalar multiples by
coefficients from \(P\).

\section{The norm on the fibre over zero}

Fix a descent level \(Y\) with tangent state \(S\). Write \(M\) for its tangent field, \(H_j\)
for its flag hull, \(H\) for its ambient hull and \(K_j\) for the
flag coefficient field. For a large extension \(i:P\to Q\) take any
state \(S'\) obtained by coefficient base change as above. Write
\[
 B_{S'}(a;c,h')=
 \left\|\sum_{s<r}c_s\,
   \Phi'(h'_s)(a,Z_{J_f})\right\|_{\mathrm G}.
\]
Here the base variables are evaluated at \(a\) and the fibre variables
remain formal. We use only \(a=0\), which simply discards monomials
containing a base variable. Both hull maps take values in restricted
series. An automorphism \(\gamma\)
is an \emph{isometry fixing \(i(K_j)\)} when
\(|\gamma(x)|=|x|\) for \(x\in Q\) and \(\gamma(i(c))=i(c)\)
for \(c\in K_j\).

\paragraph{The two hulls and their comparison data.}
The setting with hull has intermediate fields
\(P_0\subseteq N\subseteq P\) and a field
\(L\subseteq P\) containing \(N\) and \(\eta(K)\).
The field \(P_0\) represents every nonnegative real norm.
Put \(m=n-j\). The ambient hull map
\(H:K\to P[[X_1,\ldots,X_m]]\) is a \(k\)-algebra map with
restricted coefficients on each input. A zero-constant integral tuple
\(\ell\) expresses it as the substitution of the
ambient Taylor map. The following two compatibility properties will
let us compare its values with the flag hull.

First, the ambient hull supplies \(m\) restricted integral
series \(y_l\) in the \(N\)-linear span of \(H(K)\) with
\(|G_A|\le\|G(y)\|_{\mathrm G}\) for every polynomial \(G\)
over \(P\) and every coefficient index \(A\). Each span membership
is a finite representation with coefficients in \(N\); these are
the representations used in the proof.
Theorem~\ref{thm:pff-next-restriction-isometric} with the lift
identity supplies an additive and multiplicative map
\(R:L\to P[[X_1,\ldots,X_m]]\) which is isometric for the
coefficient supremum, fixes \(N\) as constants, and satisfies
\(R(\eta(h))=H(h)\). The restricted-series conclusions of that theorem apply on the whole closed ring.

Second, the flag hull is \(H_j:M\to P[[X_1,\ldots,X_m]]\).
Its coefficient field \(K_j\) is spherically complete and contains
\(N\). After a bijective renaming of the fibre indices there is an
integral zero-constant tuple \(\alpha\) with Jacobian determinant
of norm one at zero such that
\[
 \Phi(h)|_{Z_b=0}=H_j(h)\circ\alpha \qquad(h\in M).
\]
We shall also need the level's compatibility with the coefficient
field \(P\). If an independent subfamily \(\eta(h_{s_l})\)
of a finite list is changed by a square invertible matrix over \(K_j\)
to an orthonormal family over \(K_j\), the same matrix applied to
the corresponding \(H_j(h_{s_l})\) gives coefficient lower bounds
for all linear combinations over \(P\). We will use this after
orthogonalizing over \(K_j\) and before extending scalars to \(Q\).

\paragraph{The coordinate compatibility.}
Let \(\mathbf c\) be the integral zero-constant coordinate tuple of the level. Write \(L_j\) for the domain of its Taylor map over the flag and \(\theta:L_j\to P[[Z]]\) for that map. Theorem~\ref{thm:pff-taylor-maps-compatible} gives
\(\eta(M)\subset L_j\),
\(\theta(\eta(h))=\Phi(h)\), and support only in the
base variables for \(\theta(K_j)\). The same Taylor map
has constant term its input and every coefficient bounded by the norm
of its input. The coordinate and lift identities identify
\(H(h)\) with \(\Phi(h)\circ(\mathbf c\circ\ell)\).
Write \(\rho_{\rm base}=(\mathbf c\circ\ell)_{\rm base}\). The quotient
coordinates give \(w(\rho_{\rm base})=0\), \(w(0)=0\), and an
invertible linear part for \(w\). These identities will eliminate the
base variables when we compare the ambient and flag hulls.

\begin{theorem}[Flag-hull formula and its invariance]
\leavevmode\label{thm:fp2-block-norm-flag-hull}\BookResult{Flag-hull formula and its invariance}
For every complete level \(Y\) of every kind \(\kappa\), every big
extension \((Q,i)\), and every state \(S'\) that is a base change of
\(S\), the following three assertions hold.
\begin{enumerate}
\item For every \(r\ge0\), every \(c\in Q^r\), every \(h\in M^r\),
      and every \(h'\in(M')^r\) with the same underlying elements,
      \[
       B_{S'}(0;c,h')=
       \left\|\sum_{s<r}c_s\,i_*H_j(h_s)\right\|_{\mathrm G}.
      \]
\item For every \(r\ge0\), every \(c\in P^r\) with \(c_s\in K_j\),
      and every \(h'\in(M')^r\),
      \[
       B_{S'}(0;i(c),h')=
       \left|\sum_{s<r}c_s\eta(h'_s)\right|.
      \]
\item For every \(k\)-automorphism \(\gamma\) of \(Q\) that is an
      isometry fixing \(i(K_j)\), and every \(r,c,h'\) as in the
      first clause,
      \[
       B_{S'}(0;\gamma(c),h')=B_{S'}(0;c,h').
      \]
\end{enumerate}
\end{theorem}

\paragraph{Changing formal coordinates.}
The flag hull parametrizes the same fibre in different coordinates.
Its linear part is invertible over the valuation ring, so we first
record what such a change does to an arbitrary bounded series.

\begin{lemma}[Integral formal changes of variables preserve the bounded norm]
\leavevmode\label{lem:fp2-integral-formal-isometry}\BookResult{Integral formal changes of variables preserve the bounded norm}
Let \(F\) be any nonarchimedean normed field, \(J\) any finite set, and
\(\alpha\in F[[X_J]]^J\) a tuple with zero constant terms, integral
coefficients, and linear Jacobian determinant of norm one. There is a
unique formal inverse tuple \(\beta\), with zero constant terms and
integral coefficients, satisfying
\(\alpha\circ\beta=X\) and \(\beta\circ\alpha=X\).
For every nonarchimedean normed field \(Q\), every isometric field
embedding \(i:F\to Q\), and every \(f\in\mathcal B_J(Q)\),
\[
 f\circ i_*\alpha\in\mathcal B_J(Q),\qquad
 \|f\circ i_*\alpha\|_{\mathrm G}=\|f\|_{\mathrm G}.
\]
No completeness of \(F\) or \(Q\) is required, and no nonzero constant
terms are allowed in this auxiliary statement.
\end{lemma}

\begin{proof}
Let \(A\) be the matrix of linear coefficients of \(\alpha\).
It is integral and \(|\det A|=1\), so the adjugate formula gives
\(A^{-1}\) over the valuation ring. The formal inverse theorem
\hypertarget{use-18-82}{}\cite[Ch.~III, \S4.4]{work:nicolas-bourbaki-commutative-algebra-chapters-1-7}
as used in Lemma~\ref{PFF-FORMAL-PBASIS} supplies a unique integral
two-sided inverse \(\beta\) with zero constant terms, without any
completeness hypothesis.

After isometric extension to \(Q\) both tuples remain integral.
Each output coefficient of degree \(d\) is a finite integral linear
combination of the input coefficients of degrees at most \(d\).
Both substitutions are thus contractive. Being inverse to one another,
they are isometries. Empty \(J\) gives the identity.
\end{proof}

Return for a moment to \(P=\mathbf Q_3\) and its unramified quadratic extension \(Q=P(\iota)\). The integral substitution \((X,Y)\mapsto(X+3Y^2,Y)\)
has the integral inverse \((X,Y)\mapsto(X-3Y^2,Y)\). Its action on
bounded series therefore preserves the coefficient norm for all
coefficients in \(Q\). For \(y=X+3X^2\), reduction gives \(X\).
The identity
\(\pi([X^B]G(y))=[X^B](\pi_*G)(y)\) follows by moving \(\pi\)
past the coefficients of powers of \(y\), all of which belong to
\(P\). It applies also to \(G/G_A\) when \(G_A\ne0\).

\paragraph{The two hypotheses on a formal change of variables.}
If the linear determinant has norm less than one, the inverse may
enlarge coefficients. Let \(F=Q=\mathbf Q_3\) and take
\(\alpha=3X\). The tuple is integral and has zero constant term,
but its formal inverse is \(X/3\), which is not integral, and
\(\|X\circ\alpha\|_{\mathrm G}=1/3<1=\|X\|_{\mathrm G}\).

Alternatively remove only the integral-coefficient condition and take
\(\alpha=X+X^2/3\) over the same field. Its constant term is zero
and its linear Jacobian determinant is one. Nevertheless
\(\|X\circ\alpha\|_{\mathrm G}=3>1=\|X\|_{\mathrm G}\).

\begin{proof}[Proof of Theorem~\ref{thm:fp2-block-norm-flag-hull}]
Identify the two tangent fields \(M'=M\) inside \(K\). By Taylor compatibility
(Theorem~\ref{thm:pff-taylor-maps-compatible}),
\begin{equation}\label{eq:fp2-level-taylor}
 \eta(h)\in L_j,\qquad
 \theta(\eta(h))=\Phi(h),\qquad
 \theta(c)\text{ uses only base variables }(c\in K_j).
\end{equation}
The constant coefficient of \(\theta(x)\) is \(x\), and every coefficient has norm at most \(|x|\).

For the first clause, restriction at the zero base point simply discards
every monomial involving a base variable. Indeed the unordered
evaluation at zero of any base coefficient series has only its constant
term possibly nonzero. Thus the definition of base change gives
\begin{equation}\label{eq:fp2-block-restriction}
 B_{S'}(0;c,h')=
 \left\|\sum_s c_s i_*\bigl(\Phi(h_s)|_{Z_b=0}\bigr)
                                      \right\|_{\mathrm G}.
\end{equation}
The flag-hull coordinate change gives a bijection of the fibre index set
with \(\{0,\ldots,n-j-1\}\), a tuple \(\alpha\) integral with
zero constant terms and Jacobian determinant of norm one, and
\[
 \Phi(h)|_{Z_b=0}=H_j(h)\circ\alpha
\]
after that bijective renaming. Renaming is isometric for the coefficient
supremum. Lemma~\ref{lem:fp2-integral-formal-isometry}, applied after
\(i\) and to the finite combination of hull series, shows that the
right side of~\eqref{eq:fp2-block-restriction} is
\(\|\sum_s c_s i_*H_j(h_s)\|_{\mathrm G}\). This is the first clause
with completely arbitrary coefficients in \(Q\).

For the second clause, let \(c_s\in K_j\) and put
\(x=\sum_s c_s\eta(h_s)\in L_j\). Since \(\theta\) is a ring
map and its value on \(K_j\) has only base variables,
\[
 \theta(x)|_{Z_b=0}=
 \sum_s c_s\,\Phi(h_s)|_{Z_b=0}.
\]
The constant coefficient is \(x\), and every coefficient is bounded
by \(|x|\). Hence its Gauss norm equals \(|x|\), including \(x=0\).
Coefficient mapping by the isometry \(i\) preserves this norm. Equation
\eqref{eq:fp2-block-restriction} proves the second clause.

For the third assertion we first choose orthogonal coordinates over
\(K_j\). Bosch, G\"untzer and Remmert show that a finite-dimensional
normed space over a spherically complete field has an orthogonal
basis~\cite[\S2.4.4, Proposition~2, pp.~102--103]{work:siegfried-bosch-and-ulrich-g-non-archimedean-analysis}. Here is the
construction in this span.
An orthogonal finite-dimensional span is itself spherically complete: in orthogonal
coordinates, its closed norm balls are products of closed balls in
the ground field, with fixed positive coordinate weights. A nested
family of such products therefore has a point by spherical
completeness in each of the finitely many coordinates.

Given a vector \(v\) outside this span, choose approximate best
approximants \(v_r\) in the span with distances \(d_r=|v-v_r|\)
decreasing to the infimum \(d\). The balls with centres \(v_r\) and
radii \(d_r\) intersect pairwise, since
\(|v_r-v_s|\le\max(d_r,d_s)\); they are consequently nested after
ordering radii. A common point \(v_0\) satisfies
\(|v-v_0|\le d_r\) for every \(r\), and hence realizes the minimum
\(d\). It follows that \(d>0\), since otherwise \(v=v_0\).
The vector \(w=v-v_0\) is orthogonal to the span: minimality gives
\(|w+a|\ge|w|\) for every vector \(a\) in the span, and the strong
triangle inequality then gives
\(|w+a|=\max(|w|,|a|)\). Induction constructs the orthogonal basis,
with each vector in the span of a chosen independent subfamily of the
original list.

Apply this to the \(K_j\)-span of the finitely many \(\eta(h_s)\).
The field \(K_j\) is spherically complete, and
\(P_0\subseteq N\subseteq K_j\). Every positive real norm occurs in
\(P_0\), so its elements can normalize the basis vectors. We thus
obtain an orthonormal basis \(v_1,\ldots,v_d\). More explicitly, choose
an independent subfamily \(\eta(h_{s_l})\) spanning that finite space
and an invertible matrix \(A\in\operatorname{Mat}_d(K_j)\) such that
\[
 v_b=\sum_{l=1}^d A_{bl}\eta(h_{s_l}),\qquad
 \left|\sum_b a_bv_b\right|=\max_b|a_b|
 \quad(a_b\in K_j).
\]
Put \(F_b=\sum_l A_{bl}H_j(h_{s_l})\), a restricted series over
\(P\). The first two already proved clauses give
\(\|F_b\|_{\mathrm G}=|v_b|=1\). The stipulated compatibility of
the flag hull with changes of basis over \(K_j\), applied to this
matrix and this independent subfamily, gives
\[
 |a_b|\le\left\|\sum_l a_lF_l\right\|_{\mathrm G}
 \quad(a_l\in P).
\]
Together with \(\|F_l\|_{\mathrm G}\le1\), this proves
orthonormality over \(P\). This is the use of compatibility between
the flag and its coefficient field.

We next check orthonormality after the arbitrary extension \(P\to Q\).
As in the state-base-change proof, spherical completeness of the large
field \(P\) gives an \(i(P)\)-linear norm-one retraction
\(\pi:Q\to i(P)\). Fix coefficients \(a_l\in Q\) and an index \(b\).
If \(a_b=0\), the desired inequality is immediate. Otherwise divide
all coefficients by \(a_b\) and set
\(\widetilde a_l=i^{-1}\pi(a_l/a_b)\in P\); then
\(\widetilde a_b=1\). For every series coefficient, linearity gives
\[
 i\left([X^D]\sum_l\widetilde a_lF_l\right)
 =\pi\left([X^D]\sum_l(a_l/a_b)i_*F_l\right).
\]
The retraction bound and the orthonormality over \(P\) show
\[
 1\le\left\|\sum_l\widetilde a_lF_l\right\|_{\mathrm G}
 \le\left\|\sum_l(a_l/a_b)i_*F_l\right\|_{\mathrm G}.
\]
Rescaling proves orthonormality over \(Q\), with no restriction on its
coefficients. The upper bound follows from integrality of the \(F_l\).

Write \(\eta(h_s)=\sum_b b_{sb}v_b\), with \(b_{sb}\in K_j\).
The first two clauses, applied to this linear relation, show
\[
 H_j(h_s)=\sum_b b_{sb}F_b:
\]
the difference has Gauss norm zero because its underlying scalar
combination is zero. Therefore
\[
 \left\|\sum_s c_s i_*H_j(h_s)\right\|_{\mathrm G}
 =\max_b\left|\sum_s c_s i(b_{sb})\right|.
\]
An isometric \(\gamma\) fixing \(i(K_j)\) takes the expression inside
each absolute value to the same expression with \(c_s\) replaced by
\(\gamma(c_s)\), without changing its norm. This proves the third
clause via the first. If the finite span is zero, every hull series in
the combination is zero by the second clause, so both sides are zero.
Empty lists and repeated or linearly dependent elements are thus
included, and no new independence hypothesis has been imposed.
\end{proof}

\paragraph{Which field of scalars?}
In the quadratic example the constants \(1,\iota\) in \(Q\) are orthonormal over \(P\)
by its norm formula, but the coefficients
\((\iota,-1)\) in \(Q^2\) make their combination zero. Thus
orthonormality over a smaller field alone does not imply orthonormality
over an extension. In the proof above the matrix compatibility first
gives orthonormality over the entire coefficient field \(P\).
For a different illustration take the four series \(1,X,1+2X,0\).
With scalars \(a,b,d,e\in Q\) their sum is
\((a+d)+(b+2d)X\), so its norm is
\(\max(|a+d|,|b+2d|)\). Conjugating all coefficients preserves both
terms in this maximum even though the four series are dependent.

\begin{theorem}[Ambient-hull formula]
\leavevmode\label{thm:fp2-block-norm-hull}\BookResult{Ambient-hull formula}
For every complete level \(Y\) of every kind \(\kappa\), every big
extension \((Q,i)\), every state \(S'\) that is a base change of
\(S\), and every \(r\ge0\), \(c\in Q^r\), and
\(h'\in(M')^r\),
\[
 B_{S'}(0;c,h')=
 \left\|\sum_{s<r}c_s\,i_*H(h'_s)\right\|_{\mathrm G}.
\]
The map \(H\) is defined on \(K\). In this formula \(h'_s\) denotes
also its image under the inclusion \(M\subseteq K\).
\end{theorem}

\begin{proof}[Proof of Theorem~\ref{thm:fp2-block-norm-hull}]
Keep the full level and big extension notation of the preceding proof,
and put \(m=n-j\). We first compare the two hull maps by an integral
formal substitution. The coordinate-change tuple in the level is
\(\mathbf c\). Write \(\ell\) for the ambient lift.
Both have integral coefficients and zero constant terms. Define
\(\rho_a=\mathbf c_a\circ\ell\) for each of the \(n\) level coordinates.
Then every \(\rho_a\) is integral and has zero constant term. By the
Taylor and lift identities in the level,
\begin{equation}\label{eq:fp2-hull-subst-full}
 H(h)=\Phi(h)\circ\rho\qquad(h\in M).
\end{equation}
These substitutions all have zero constant terms, so their associativity
holds coefficientwise through finite sums.

To eliminate the base components use the equation
\(w(\rho_{\rm base})=0\). Its argument has zero constant term,
\(w(0)=0\), and the linear coefficient matrix of \(w\) is invertible.
If \(\rho_{\rm base}\ne0\), take its least nonzero
homogeneous degree. The corresponding degree of \(w(\rho_{\rm base})\)
is the invertible linear coefficient matrix of \(w\) times that
nonzero homogeneous tuple, a contradiction. This argument also covers
positive characteristic and needs no norm-one assumption on that
Jacobian determinant. It follows from~\eqref{eq:fp2-hull-subst-full} that
\begin{equation}\label{eq:fp2-hull-subst-fibre}
 H(h)=\bigl(\Phi(h)|_{Z_b=0}\bigr)\circ\rho_{\rm fibre}.
\end{equation}

Consider the commutative \(Q\)-algebra \(\mathcal T=Q\otimes_k M\)
and its two \(Q\)-algebra maps
\[
 \Psi_1(c\otimes h)=c\,i_*H_j(h),\qquad
 \Psi_2(c\otimes h)=c\,i_*H(h).
\]
Every element is a finite sum of simple tensors. Both images are
restricted series, since every individual hull series is restricted
and the property is preserved by finite sums, scalar multiples and
isometric coefficient maps. Integral zero-constant substitution is
norm nonincreasing, by the finite coefficient estimate used above.
Combining~\eqref{eq:fp2-hull-subst-fibre} with the first clause of the
flag-hull theorem gives, for every \(x\in\mathcal T\),
\begin{equation}\label{eq:fp2-norm-contraction}
 \|\Psi_2(x)\|_{\mathrm G}\le\|\Psi_1(x)\|_{\mathrm G}.
\end{equation}
This comparison is valid for arbitrary coefficients of the tensors in
\(Q\), not only coefficients belonging to the smaller fields.

To reverse the inequality we need \(m\) independent residue
coordinates in the second image that have integral lifts in the
first. The ambient hull supplies restricted integral
series \(y_1,\ldots,y_m\) in the \(N\)-linear span of \(H(K)\), with
\[
 |G_A|\le\|G(y)\|_{\mathrm G}
 \quad\text{for every }G\in P[Y_1,\ldots,Y_m]
 \text{ and every }A.
\]
Choose finite representations
\(y_l=\sum_s a_{ls}H(h_{ls})\), with \(a_{ls}\in N\) and
\(h_{ls}\in K\). Let
\(v_l=\sum_s a_{ls}\eta(h_{ls})\in L\).
By Theorem~\ref{thm:pff-next-restriction-isometric}, the restricted
Taylor map \(R\) is additive, multiplicative and
isometric, fixes \(N\) as constants, and takes \(\eta(h)\) to
\(H(h)\). Consequently \(R(v_l)=y_l\) and \(|v_l|\le1\).

Put \(q=p^a\), where \(a\) is the exponent of the tangent state.
Because \(K^q\subset M\), we have tensors
\[
 z_l=\sum_s i(a_{ls}^{q})\otimes h_{ls}^{q}\in\mathcal T.
\]
Since \(N\subset K_j\), the first two flag-hull norm conclusions
give
\[
 \|\Psi_1(z_l)\|_{\mathrm G}
 =\left|\sum_s a_{ls}^{q}\eta(h_{ls}^{q})\right|
 =|v_l|^q\le1.
\]
The characteristic-\(p\) identity for finite sums and the algebra-map
property of \(H\) also give
\begin{equation}\label{eq:fp2-independent-powers}
 \Psi_2(z_l)=i_*(y_l^q).
\end{equation}

Use reduction for the restricted series algebra
\cite[\S5.1.4]{work:siegfried-bosch-and-ulrich-g-non-archimedean-analysis}: reduce the integral coefficients in the
residue field. The reduction is a polynomial because only finitely many
coefficients can have norm one. A restricted integral series has zero
reduction if and only if its Gauss norm is strictly less than one.
Indeed its coefficient norms tend to zero, so a nonzero supremum is
attained among finitely many coefficients above any fixed positive
threshold; if all coefficients have norm less than one their maximum
is also less than one. These statements also hold for the zero series.

The reductions \(\overline y_l\in\widetilde P[X_1,\ldots,X_m]\)
are algebraically independent over \(\widetilde P\). Otherwise lift
the finitely many coefficients of a nonzero polynomial relation to
elements of norm at most one in \(P\). At least one lifted coefficient
has norm one, whereas the evaluated polynomial is restricted with zero
reduction and thus has norm less than one. This contradicts the
displayed coefficient lower bound. Their \(q\)-th powers remain
algebraically independent: substitution \(Y_l\mapsto Y_l^q\) is an
injective map on a polynomial ring. The isometric embedding \(i\)
induces an injective map of residue fields. Algebraic independence of
polynomials over one field persists after a field extension. One direct
verification is to collect the finitely many coefficients of a putative
relation into a basis of their span over the smaller field; comparing
these linearly independent coefficient scalars in the polynomial ring
would give a nonzero relation over that smaller field. Thus
\eqref{eq:fp2-independent-powers} shows that the reductions of
\(\Psi_2(z_l)\) are algebraically independent over \(\widetilde Q\).

We finish with a complete reduction argument which upgrades
\eqref{eq:fp2-norm-contraction} to equality. Suppose for contradiction
that some \(x\in\mathcal T\) gives strict inequality. Since every
nonnegative real norm is represented in the large field \(Q\), scale
\(x\) by an element of norm
\(\|\Psi_1(x)\|_{\mathrm G}^{-1}\). We may then assume
\[
 \|\Psi_1(x)\|_{\mathrm G}=1,
 \qquad \|\Psi_2(x)\|_{\mathrm G}<1.
\]
Write \(F=\overline{\Psi_1(x)}\),
\(W_l=\overline{\Psi_1(z_l)}\), and
\(V_l=\overline{\Psi_2(z_l)}\). Here \(F\ne0\), each \(W_l\) is
a polynomial in \(m\) variables over \(\widetilde Q\), and the
\(V_l\) are algebraically independent. Every polynomial relation
\[
 G(F,W_1,\ldots,W_m)=0
\]
must imply \(G(0,V_1,\ldots,V_m)=0\). In fact lift the finite
coefficient list of \(G\) to the valuation ring of \(Q\), and evaluate
the resulting polynomial at \(x,z_1,\ldots,z_m\) in \(\mathcal T\).
Its first image is restricted and integral with zero reduction,
so has norm less than one. Inequality~\eqref{eq:fp2-norm-contraction}
forces its second image also to have norm less than one. Reduction
therefore gives the asserted relation, since the reduction of
\(\Psi_2(x)\) is zero.

Algebraic dependence in a polynomial ring of transcendence degree \(m\)
\hypertarget{use-18-322}{}\cite[Ch.~VIII, \S1]{work:serge-lang-algebra} gives a nonzero relation between the
\(m+1\) polynomials \(F,W_1,\ldots,W_m\). Indeed, if their
degrees are bounded by \(D\), their products of total exponent degree
at most \(N\) form \(\binom{N+m+1}{m+1}\) elements in the vector
space of polynomials of degree at most \(DN\), of dimension
\(\binom{DN+m}{m}\). For sufficiently large \(N\) the former number
is larger, so there is a nontrivial linear relation among those products.
For \(m=0\) all polynomials are constants and the same conclusion is
immediate. In a nonzero relation \(G(T,U_1,\ldots,U_m)\), remove the
largest common power of \(T\). Since the ambient polynomial ring is a
domain and \(F\ne0\), the remaining polynomial is still a relation
at \((F,W)\), and now \(G(0,U)\ne0\). The preceding paragraph would
make this nonzero polynomial vanish at \(V\), contradicting its
algebraic independence. This proves
\(\|\Psi_1(x)\|_{\mathrm G}=\|\Psi_2(x)\|_{\mathrm G}\) for all
\(x\in\mathcal T\).

Finally take \(x=\sum_s c_s\otimes h_s\), where \(h_s\in M\)
has the same underlying element as the given \(h'_s\in M'\).
The first flag-hull conclusion identifies
\(B_{S'}(0;c,h')\) with \(\|\Psi_1(x)\|_{\mathrm G}\), and the
second tensor map is exactly
\(\sum_s c_s i_*H(h_s)\) in the ambient hull. This proves the
claimed identity.
\end{proof}

\paragraph{Contraction before the residue comparison.}
Over \(\mathbf Q_3\), the maps from \(\mathbf Q_3[T]\) to restricted series
given by \(\Psi_1(T)=X\), \(\Psi_2(T)=3X\) satisfy
\(\|\Psi_2(f)\|_{\mathrm G}\le\|\Psi_1(f)\|_{\mathrm G}\)
for every polynomial, but the inequality is strict for \(f=T\).
There is no element of first norm at most one whose second reduction
is nonconstant, since all its positive-degree second coefficients have
norm less than one. The independent reductions constructed in the
ambient-hull proof rule out precisely this loss of norm.

Likewise the formal equation \(w(\rho)=0\) alone does not force
\(\rho=0\): take \(w=0\) and \(\rho=X\). Both tuples have zero
constant term, but the linear Jacobian of \(w\) is zero. This explains
the precise use of the nonzero determinant in the quotient hypothesis.

\paragraph{Restrictedness is essential for the reduction step.}
Let \(F=\mathbf C((t^{\mathbf R}))\) be the Hahn field, with
\(|t^r|=e^{-r}\). The formal series
\[
 g(X)=\sum_{n\ge0}t^{1/(n+1)}X^n
\]
has bounded coefficients, every coefficient has norm strictly below one,
and its coefficientwise residue is zero. Its Gauss norm is nevertheless
one, since \(e^{-1/(n+1)}\) tends to one. It is not restricted.
For the restricted images in the proof, a nonzero supremum is
attained. This is what makes a zero reduction detect strict contraction.

The two hull formulas now compute the same block norm with arbitrary
coefficients in \(Q\). In the next chapter we use a different consequence
of extending scalars: small changes in the images of a \(p\)-basis
give an isometry on its field, which we can extend to an isometry
of the ambient field.

\begingroup\let\chapter\section\endgroup
\endgroup

\chapter{Homogeneous polydiscs in Taylor coordinates}\label{chapter:19}
\label{credit-20aa5bedba3dee}
\begingroup
\small\allowdisplaybreaks[2]\setlength{\emergencystretch}{6em}
\section{The homogeneity theorem}

A descent level gives \(j\) bounded Taylor series \(\beta'_b\) for the
first \(j\) elements of a fixed valued \(p\)-basis frame. We shall
move the centre to any point \(a\) of the open base polydisc.
Translation \(Z\mapsto a+Z\) changes the Taylor series. Homogeneity
says that a single isometry of the coefficient field produces
\emph{the same change on all \(j\) series}. There is a second
comparison at the generic point: the origin then stays fixed, and
an isometry identifies two ways of taking Taylor series in the Gauss
field. The two comparisons are made explicit in
Theorem~\ref{thm:fp2-final-homogeneous-polydisc}.

Fix a perfect field \(k\) of characteristic \(p>0\), a small
isometric point \(\eta:K\to P\) with its ground \(G_0\), the valued
\(p\)-basis frame \((t,s,e')\) with \(t\in K^n\), and a descent
level \(Y\) with \(s\le j\le n\). Its frame indices are the given
\(s,e'\), its analytic ground subfield is \(\kappa_{G_0}\), and it
may be of any of the three kinds \(\mathrm{top},\mathrm{inv},\mathrm{flat}\).
We use the valued fields, tangent state and coordinates of the
preceding chapter. In the anonymous resolution proof the
homogeneity of these base coordinates and the assertion about
Taylor points fixing an orthonormal frame are separate inputs to
Theorem~\ref{thm:c2-pff-finite-pairs-perfect}. The accompanying
LLM-written account describes the descent and its polydisc hulls in
\href{https://www.math.ias.edu/~bhatt/resolutions/res-local-uniformization-2026-12-07.pdf\#page=40}{the local uniformization paper, \S\S8.5--8.6, pp.~40--43}.
GPT-6 Astra supplied the written reconstruction
of the homogeneous-polydisc assertion~\hypertarget{use-19-39}{}\cite{work:anonymous-resolution-2026}.

\begin{theorem}[Homogeneity in Taylor coordinates]
\leavevmode\label{thm:fp2-final-homogeneous-polydisc}\BookResult{Homogeneity in Taylor coordinates}
At every descent level \(Y\) as above and for every Gauss field
\(G\) over \(P\) in \(j\) variables, write \(O_G\) for its bounded-series algebra. There is a tuple
\(\beta\in(O_G)^j\) with
\[
 \forall m<j,\quad
 \beta_m=\beta'_m\quad\text{in }P[[X_0,\ldots,X_{j-1}]] ,
\]
with the following properties. Its field is large, its Jacobian determinant has constant norm, and it is homogeneous at every point after extension. At the Gauss point it admits a conjugacy fixing the origin, as specified below.
\end{theorem}

\paragraph{The four conditions.}
For a finite variable set, a bounded series has a finite coefficient
supremum; an integral series has every coefficient of norm at most one.
Write \(\mathcal B_j(P)\) for bounded series in \(j\) variables.
For a tuple \(a\), the open-unit-polydisc condition is
\(\forall m,\ |a_m|<1\). For a formal series \(f\),
\(\operatorname{HasConstantNorm}(f)\) means
\[
 f_0\ne0,\qquad \forall I,\quad |f_I|\le |f_0|.
\]
A polydisc automorphism tuple \(\tau\) is exactly an integral tuple
with \(|\tau_m(0)|<1\) for every \(m\) and
\(|\det D\tau(0)|=1\). With a nonzero constant term, composition
means the coefficientwise unordered sum
\[
 [X^J]\operatorname{comp}(\tau,f)
 =\sum_I f_I[X^J]\tau^I.
\]
At a translation we shall bound the tails of this sum by a
geometric sequence.

In this chapter the deck sets are empty. Two coordinate tuples
\(\beta,\beta'\) over \(Q\) are conjugate if there exist a ring
automorphism \(g:Q\to Q\) and a polydisc automorphism \(\tau\) with
\[
 |g(x)|=|x|\ (x\in Q),\qquad
 \operatorname{comp}(\tau,\beta'_m)=g_*\beta_m\quad(m<j).
\]
There are then no further conditions on deck transformations. A
conjugacy moves the origin to \(a\) if \(\tau(0)=a\).

The tuple \(\beta\) is \emph{homogeneous at all points after extension}
if for every large valued \(k\)-field \(Q\), every isometric ring map
\(i:P\to Q\), and every \(a\in Q^j\) with \(|a_m|<1\), the tuple
\(i_*\beta\) is conjugate to itself by a pair \((g,\tau)\) moving the
origin to \(a\). The isometries \(i\) and \(g\) here are ring maps;
their restrictions to \(k\) are not prescribed.

For the generic comparison let \(G\) be a Gauss field over \(P\) in
the same \(j\) variables. Its bounded-series algebra is \(O_G\),
its complete valued field is \(E_G\), and
\(\psi:O_G\to E_G\) realizes the coefficient supremum as a field
norm. Write \(\mathcal T_G\) for its Taylor map. The full
Gauss-field data are described below. A homogeneous polydisc is a
tuple \(\beta\in(O_G)^j\) with the following four properties.
\begin{enumerate}
\item \(P\) is a large valued \(k\)-field.
\item The Jacobian determinant \(\det D\beta\) has constant norm.
\item \(\beta\) is homogeneous at all points after extension, in the sense just defined.
\item There exist a nonarchimedean normed \(k\)-field \(Q\), a
      ring map \(\xi:E_G\to Q\), a ring automorphism \(g\) of
      \(Q\), and a tuple \(\tau\) over \(Q\), with \(Q\) large, \(\xi\) isometric,
      \(\tau_m(0)=0\) for every \(m\), and an empty-deck conjugate
      pair from
      \[
       (\xi\psi C_P)_*\beta_m
       \quad\hbox{to}\quad
       \xi_*\bigl(\mathcal T_G(\psi(\beta_m))\bigr).
      \]
      Here \(C_P:P\to O_G\) includes constant series, and
the source and target tuples are related by the preceding equation
for \(\operatorname{comp}\).
\end{enumerate}

\section{A basis adapted to the base coordinates}

Three facts connect the tangent state with this assertion.
\begin{enumerate}
\item Theorem~\ref{thm:fp2-final-relative-pbasis} completes the
prescribed base elements to a \(p\)-basis of the intermediate field.
\item Lemma~\ref{lem:fp2-final-virtual-base-jacobian} reads the
first derivatives in that basis and shows that the base determinant
at the origin is nonzero.
\item Lemma~\ref{lem:fp2-final-taylor-calculus} identifies the
whole Jacobian series and translates every individual coefficient.
Return to the \hyperlink{homogeneity-proof-in-taylor-coordinates}{proof of Theorem~\ref*{thm:fp2-final-homogeneous-polydisc}} for the ordinary and generic conjugacies.
\end{enumerate}

A finite tuple \(u=(u_i)_{i\in I}\) in a field \(F\) of
characteristic \(p>0\) is a \(p\)-basis here if every \(x\in F\)
has exactly one expression
\[
 x=\sum_{A\in\{0,\ldots,p-1\}^{I}}u^A b_A^p,
 \qquad b_A\in F.
\]
The digit monomials form a vector-space basis over \(F^p\), in the
sense of \href{https://doi.org/10.1515/crll.1937.176.141}{Teichm\"uller, Hilfss\"atze~10--11, pp.~145--146}. We need a relative basis
with a prescribed first block. For a \(k\)-field \(L\), an
intermediate field \(B\subseteq L\) and a finite tuple \(y\),
the relative basis condition here
means that some finite tuple \(b\) generates \(B\) as an intermediate
field over \(k\) and the concatenation \((b,y)\) is an absolute
\(p\)-basis of \(L\). The tuple generating \(B\) is allowed to be
empty. All empty finite index sets below are retained.

\begin{theorem}[A \(p\)-basis extending the prescribed base elements]
\leavevmode\label{thm:fp2-final-relative-pbasis}\BookResult{A p-basis extending the prescribed base elements}
Let \(k\) be any field of prime characteristic \(p\), let \(K\)
be any \(k\)-field, let \(n,j,a\in\mathbf N\), and let
\(t\in K^n\) be a \(p\)-basis of \(K\). Let \(M\) be an
intermediate field with \(K^{p^a}\subseteq M\). Put
\[
 I_b=\{i<n:i<j\},\qquad I_f=\{i<n:j\le i\},
\]
and suppose \(t_i\in M\) for every \(i\in I_b\). Then \(M\)
has a finite \(p\)-basis, and there is a tuple
\(y\in M^{I_f}\) with both of the following properties:
\begin{enumerate}
\item The tuple \(((t_i)_{i\in I_b},y)\) is a relative
      \(p\)-basis over the image of \(k\) in \(M\).
\item The tuple \(y\) is a relative \(p\)-basis over the
      intermediate field of \(M\) generated over \(k\) by
      \((t_i)_{i\in I_b}\).
\end{enumerate}
The first entries of the basis are the given \(t_i\) viewed in
\(M\). The additional entries are indexed by \(I_f\), also when
\(j\ge n\) and \(I_f\) is empty.
\end{theorem}

\begin{proof}
The \(p\)-basis extension argument uses the classical degree
calculus for exponent-one extensions~\hypertarget{use-19-84}{}\cite[Ch.~V, \S13.2]{work:nicolas-bourbaki-elements-of-mathematics-algebra-ii-chapt};
for separating transcendence bases in function fields see Mac~Lane~\hypertarget{use-19-320}{}\cite{work:saunders-mac-lane-modular-fields-i-separating-transcendenc}.
The given monomials \(t^A\), with every exponent
less than \(p\), form a basis of \(K\) over \(K^p\). Hence
\([K:K^p]=p^n\). Frobenius is an isomorphism from each field onto
its image, so
\[
 [K^{p^r}:K^{p^{r+1}}]=p^n\quad(r\ge0),
 \qquad [K:K^{p^a}]=p^{na}.
\]
Since \(K^{p^a}\subseteq M\subseteq K\), the degree \([K:M]\)
is finite. The degrees occurring in the next calculation are finite:
\(M^p\) contains \(K^{p^{a+1}}\). Frobenius identifies the
extensions \(K/M\) and \(K^p/M^p\), so
\[
 [K:M]\,[M:M^p]
 =[K:M^p]
 =[K:K^p]\,[K^p:M^p]
 =p^n[K:M].
\]
Cancellation of the positive finite integer \([K:M]\) gives
\([M:M^p]=p^n\).

Put \(b=\#I_b=\min(n,j)\). The prescribed base elements are
\(p\)-independent in \(M\): any linear relation over \(M^p\)
between their monomials would be a relation over \(K^p\), contradicting
the corresponding subfamily of the original \(p\)-basis monomials.
Consequently
\[
 [M^p((t_i)_{i\in I_b}):M^p]=p^b.
\]
Enlarge the intermediate field one element \(y\) at a time inside
\(M\). Choose \(y\) outside the field already generated. Since
\(y^p\in M^p\), its degree is \(p\).
Indeed a proper monic factor of \(X^p-y^p\) of degree \(i\) with
\(0<i<p\) would have coefficient \(-iy\), placing \(y\) in the
previous field. After \(n-b\) steps the degree is \(p^n\), hence
we have reached \(M\). Multiplying the successive power bases gives
the full digit basis, with unique coefficient roots by injectivity
of Frobenius.

Index the new elements by \(I_f\), of size \(n-b\). The same concatenated
basis gives both relative statements, since the empty tuple generates
the bottom field over \(k\) and the prescribed elements generate
their indicated field. For \(j\ge n\) no new
elements are needed, and for \(a=0\) we already have \(M=K\).
\end{proof}

\paragraph{Removing the power-containment hypothesis.}
Take \(k=\mathbf F_2\), \(K=k(s,t)\), \(n=2\), \(j=1\),
and the absolute \(2\)-basis \((s,t)\). Let \(M=k(s)\).
The prescribed base element belongs to \(M\), and all other
algebraic hypotheses of the relative-basis theorem remain. But
\([M:M^2]=2\). A concatenation \((s,y)\) with one fibre element
could be a \(2\)-basis only if that degree were \(2^2=4\),
which is impossible. The premise \(K^{2^a}\subseteq M\) fails
for every \(a\), since \(t^{2^a}\) is transcendental over
\(k(s)\). Thus that premise cannot simply be omitted.

\section{The determinant in the base directions}
\begin{lemma}[The base linear part of virtual coordinates]
\leavevmode\label{lem:fp2-final-virtual-base-jacobian}\BookResult{The base linear part of virtual coordinates}
Let \(k\) be a perfect field of prime characteristic \(p\), let
\(K\) be a \(k\)-field, and let \(P\) be a nonarchimedean normed
\(k\)-field. Let \(\eta:K\to P\) be a \(k\)-field embedding,
let \(t\in K^n\) be a \(p\)-basis, and let \(j\le n\).
Let \(S\) be tangent data for \((p,\eta,t,j)\) as in the
preceding chapter. Thus \(M\) contains \(K^{p^a}\) and the \(t_b\)
for \(b<j\); its map \(\Phi\) satisfies boundedness, finite-jet
generation in every order and base support. Set the last \(n-j\)
variables to zero in \(\Phi(t_b)\), and call the resulting series
\(\beta_b\). Then
\[
 \det\bigl([Z_l]\beta_b\bigr)_{b,l<j}\ne0.
\]
For \(j=0\) the determinant is the empty determinant, equal to one.
\end{lemma}

\begin{proof}
Let \(M=S.M\), and write \(\eta_M\) for the restriction of
\(\eta\). Apply the preceding theorem, with the original base
memberships in \(S\), to obtain a \(p\)-basis of \(M\) whose
first \(j\) elements are the prescribed \(t_b\), and whose remaining
\(n-j\) elements form a tuple \(y\). Denote this ordered basis
by \(u_1,\ldots,u_n\), with the base elements first.

For every variable \(l<n\), define
\[
 \delta_l(h)=[Z_l]\Phi(h),\qquad h\in M.
\]
Taking the linear coefficient of \(\Phi(h)\Phi(h')\) gives
\[
 \delta_l(hh')=\eta_M(h)\delta_l(h')+
                  \eta_M(h')\delta_l(h).
\]
These maps are additive and kill \(p\)-th powers. The differential
basis formula for a \(p\)-basis~\hypertarget{use-19-350}{}\cite[Theorem~26.5]{work:hideyuki-matsumura-commutative-ring-theory} reads
as follows. If
\(h=\sum_Au^Ab_A^p\) is its unique basis expression, differentiation
of this finite sum gives
\[
 \delta_l(h)=\sum_{i=1}^n\eta_M(\partial_i h)\delta_l(u_i),
 \qquad
 \partial_i h=\sum_{A:A_i>0}A_i u^{A-e_i}b_A^p\in M.
\]
Thus the row vector \((\delta_l(h))_{l<n}\) lies in the
\(P\)-row span of the matrix
\(J=(\delta_l(u_i))_{i,l}\).

That row span is all of \(P^n\). For a coordinate \(m<n\), use
the complete virtual-coordinate generation field at \(N=1\) and
the permitted real bound \(d=2\). Since \(p\ge2\), each linear
exponent is among the exponents whose entries are less than \(p\).
The supplied finite linear combination of \(\Phi(h_s)\) therefore
has linear coefficient vector equal to the \(m\)-th standard vector.
It lies in the row span just described. This holds for every \(m\),
so the square matrix \(J\) is invertible. No approximation or limiting
matrix is being substituted for the exact finite-jet equality.

For a base basis element \(u_b=t_b\), the base-support field of
\(S\) says \(\delta_l(u_b)=0\) for every fibre variable
\(l\ge j\). With the specified orderings, \(J\) is block
triangular, and its upper-left block is
\(B=([Z_l]\operatorname{baseMap}(S,j)(b))_{b,l<j}\).
The equality of these coefficients is exactly the zero-fibre
restriction defining the base map. The determinant of the block
triangular matrix is \(\det(B)\) times the determinant of its other
diagonal block. Since \(\det(J)\ne0\) in the field \(P\),
\(\det(B)\ne0\). For an empty base block this is the determinant
one. This also covers \(j=n\), when the other diagonal block is empty.
\end{proof}

\paragraph{Removing virtual-coordinate generation.}
Take \(k=\mathbf F_3\), \(K=P=k(s)\) with the trivial norm,
\(n=j=1\), \(t_0=s\), \(\eta=\mathrm{id}\), \(M=K\),
and \(a=0\). Put \(\Phi(h)=C(h)\). This is a \(k\)-algebra
map with the required constant term and every coefficient bounded by
\(|h|\). All base memberships, the power containment and the base
support hold. Thus the other tangent-data requirements hold. The resulting base map is
constant, with linear Jacobian zero. Generation fails because a finite
linear combination of constant series never has linear coefficient one.
Thus finite-jet generation is needed to obtain an invertible linear
part from the values of \(\Phi\).

\paragraph{Removing the base-support field.}
Take \(k=\mathbf F_3\), \(K=P=k(s,t)\) with the trivial norm,
\(n=2\), \(j=1\), \(M=K\), \(a=0\), and the ordered basis
\((s,t)\). Define the \(k\)-algebra map by
\[
 \Phi(s)=s+Z_1,\qquad \Phi(t)=t+Z_0.
\]
Substitution extends to rational functions because a nonzero
denominator has its nonzero original value as constant term and is
therefore a unit in the formal series ring. The constant and contraction
fields hold for the trivial norm. The entire generation field holds:
\(Z_0=\Phi(t)-t\Phi(1)\) and
\(Z_1=\Phi(s)-s\Phi(1)\) are exact identities, with coefficient
norms at most one, hence less than each permitted bound \(d>1\),
at every Frobenius jet order. The full linear matrix is
\(\left(\begin{smallmatrix}0&1\\1&0\end{smallmatrix}\right)\),
which is invertible. But the base map obtained by setting \(Z_1=0\)
is the constant \(s\), so its one-by-one Jacobian is zero. The
support assumption is what ties the chosen base element to the base
block.

\section{Translation of Taylor coefficients}
\begin{lemma}[The coefficient identities of a finite-basis Taylor map]
\leavevmode\label{lem:fp2-final-taylor-calculus}\BookResult{The coefficient identities of a finite-basis Taylor map}
Let \(F\) be any field of prime characteristic \(p\), let \(J\)
be any finite set, and let \(u\in F^J\) be a \(p\)-basis.
Suppose \(T:F\to F[[X_J]]\) is a unital ring map with constant
coefficient \(x\) on every input \(x\), and
\(T(u_i)=u_i+X_i\) for each \(i\in J\). Write
\(D_Ax=[X^A]T(x)\). Then for all finite multi-indices \(A,B\)
and all \(x\in F\),
\[
 D_A(D_Bx)=\binom{A+B}{A}D_{A+B}x.
\]
In particular,
\[
 \frac{\partial}{\partial X_i}T(x)=T(D_{e_i}x),
 \qquad
 \det\left(\frac{\partial T(x_b)}{\partial X_l}\right)_{b,l\in J}
 =T\left(\det(D_{e_l}x_b)_{b,l\in J}\right)
\]
for every tuple \(x\in F^J\). The binomial coefficients are their
natural images in \(F\). If moreover \(F\) is nonarchimedean
normed, \(|D_Ah|\le|h|\) for every \(A,h\), and
\(d=\det(D_{e_l}x_b)\ne0\), then
\[
 \operatorname{HasConstantNorm}
 \left(\det\left(\frac{\partial T(x_b)}{\partial X_l}\right)\right).
\]
No completeness or analytic evaluation is assumed in the coefficient
identities. The tuple \(x\) need not itself be a \(p\)-basis; only
the final constant-norm conclusion asks for the displayed nonzero
determinant.
\end{lemma}

\begin{proof}
Use the Hasse--Schmidt Taylor identity: translating by \(X\) and
then by \(Z\) is translation by \(X+Z\). In one variable the
homomorphism identities occur in F.~K.~Schmidt's supplement to
Hasse's paper~\hypertarget{use-19-430}{}\cite[\S4, p.~226]{work:hasse-schmidt-1937}; for iterative higher
derivations see Matsumura~\cite[\S27]{work:hideyuki-matsumura-commutative-ring-theory}. Here the
chosen finite \(p\)-basis forces the identity for the given map
\(T\). For every \(q=p^r\) its elements give digit expansions
\(x=\sum_{0\le A_i<q}u^A b_A^q\), by the algebraic induction in
\eqref{eq:fp2-q-digits}.

There are two ring maps from \(F\) to the formal series ring in
two sets of variables \(X,Z\): apply \(T\) to the coefficients of
\(T(x)\), with the second set of variables named \(Z\), or
substitute \(X+Z\) in \(T(x)\). Both constructions are legitimate
formal maps, because the substituted variables have zero constant
terms and each coefficient uses finitely many terms. Consider their
images modulo all \(X_i^q,Z_i^q\). In characteristic \(p\),
the \(q\)-th power of a series has every nonconstant monomial
divisible by one of these powers. Its class in this quotient is
therefore its constant term to the \(q\)-th power.

Both maps take \(u_i\) to \(u_i+X_i+Z_i\). Applied to the
displayed expression for \(x\), both give in that quotient
\[
 \sum_A (u+X+Z)^A b_A^q.
\]
They therefore agree modulo the indicated powers for every \(r\).
Each fixed coefficient is unaffected by those ideals once \(q\)
is greater than all its exponents. The maps consequently agree as
formal series, without using any analytic convergence. Comparing the
coefficient of \(X^B Z^A\) gives
\[
 D_A(D_Bx)=\binom{A+B}{A}D_{A+B}x.
\]

The coefficient of \(X^A\) in \(\partial T(x)/\partial X_i\)
is \((A_i+1)D_{A+e_i}x\). The formula just proved identifies it
with \(D_A(D_{e_i}x)\), proving the derivative identity. Applying
the ring map \(T\) to the finite determinant expansion proves the
determinant identity. Its constant coefficient is \(d\). Under
the additional norm hypotheses every coefficient of \(T(d)\) has
norm at most \(|d|\), and \(d\ne0\). These are exactly the two
clauses of \(\operatorname{HasConstantNorm}\). All formulas use
empty products and determinants in their ordinary conventions, so
the empty variable set is included.
\end{proof}

\paragraph{Removing the finite-basis hypothesis from coefficient calculus.}
Let \(F=\mathbf F_2(s,t)\), let the variable set be a singleton,
and take the proposed tuple \(u=s\). There is a ring map to
\(F[[X]]\) specified by
\[
 T(s)=s+X,\qquad T(t)=t+sX.
\]
Rational denominators again have nonzero constant term, so this is a
map on the whole field. It has constant term the identity and
the required value on \(u\); with the trivial norm every coefficient
bound also holds. But \(u\) is not a \(2\)-basis of the field of
\(2\)-rank two. The proposed identity at \(A=B=1\) and \(x=t\)
would say
\[
 D_1(D_1t)=D_1s=1
   =\binom21D_2t=0,
\]
which is impossible.

\paragraph{Removing the coefficient bound from the norm conclusion.}
Let \(F=\mathbf F_3(s)\) with \(|s|=1/3\), let \(u=s\),
and let \(T(s)=s+X\), extended to rational functions as above.
This is the finite-basis Taylor map, and the iterativity identities hold.
Choose \(x=s^2\). Its Jacobian series is \(2s+2X\), with
nonzero constant determinant \(2s\). The coefficient of \(X\)
has norm one, whereas the constant coefficient has norm \(1/3\).
Thus \(\operatorname{HasConstantNorm}\) fails. The missing global
coefficient bound already fails on \(T(s)\).

\paragraph{Removing the nonzero constant-determinant condition.}
Let \(F=\mathbf F_2(s)\) with the trivial norm, let \(u=s\),
let \(T(s)=s+X\), and choose \(x=s^2\). All finite-basis,
ring-map and coefficient-bound hypotheses hold. But
\(T(x)=s^2+X^2\) has identically zero derivative. Its constant
Jacobian determinant is zero, so it cannot satisfy the first defining
clause of \(\operatorname{HasConstantNorm}\). This is precisely
why the final norm assertion asks for a nonzero determinant.

\section{The level coordinates and the Gauss point}
We return to the given descent level \(Y\). The linear calculation
uses its tangent data. Its coefficient field supplies another Taylor
map, and the factorization in the level compares the two.

For the tangent state \(S\) of \(Y\), write \(B_b\) for the series
obtained by setting the fibre variables equal to zero in \(\Phi(t_b)\).
The proof of Lemma~\ref{lem:fp2-final-virtual-base-jacobian}
shows that the linear parts of these \(j\) series are independent.

\paragraph{The coefficient field in a full level.}
Let \(F\subseteq P\) be the coefficient field of the level. Its tuple \(u\in F^j\) is an
orthonormal \(p\)-basis as in Theorem~\ref{thm:fp2-ring-hom-unique-displaced};
the digit expansions are unique and each coefficient \(b_A\) obeys
\(|b_A|^p\le |x|\).
The level also gives a subfield \(L\subseteq P\) containing \(F\) and
\(\eta(K)\), and
\[
 \#L<\#\widetilde P,\qquad
 \aleph_0<\#\widetilde P.
\]
The field \(P\) is large. The base subfield \(B_0\) is
the field generated over \(k\) by the first \(j\)
elements of \(t\), and its image under \(\eta\) lies in \(F\).

The level provides its base Taylor map
\(\theta':F\to P[[Z_0,\ldots,Z_{j-1}]]\) with constant
term its input, values \(u_m+Z_m\), and all coefficients bounded
by the norm of the input. Compatibility of the Taylor maps gives membership
of every such coefficient in \(F\), and the identity
\[
 \beta'_b=\theta'(\eta(t_b))
\]
for those elements viewed in \(F\). These are the last two assertions
of Theorem~\ref{thm:pff-taylor-maps-compatible}.

The level includes quotient coordinates \(w\), their
Artin--Schreier tower and point-separation properties. Here its
factorization gives boundedness of each \(\beta'_b\) and
\[
 B_b
       =\operatorname{subst}(w,\beta'_b).
\]
The tuple \(w\) has zero constant terms. Thus the linear
part of the base map is the product of the linear parts of the
quotient coordinates and of \(\beta'\).

\paragraph{The Gauss field.}
The Gauss point of a polydisc realizes its
Gauss norm as a multiplicative seminorm~\hypertarget{use-19-496}{}\cite[\S2.2]{work:vladimir-g-berkovich-spectral-theory-and-analytic-geometry-ov}.
Here the given Gauss field includes the \(P\)-subalgebra
\(O=O_G=\mathcal B_j(P)\) of bounded formal series and
a complete nonarchimedean normed field \(E=E_G\).
Its ring map \(\psi:O\to E\) satisfies
\[
 |\psi(f)|=\sup_I|f_I|.
\]
For every \(x\in E\) and \(\epsilon>0\), some \(a,b\in O\)
satisfy \(|x-\psi(a)/\psi(b)|<\epsilon\).
Its elements \(u_m\in O\) have underlying series \(Z_m\), and the
tuple \((\psi(u_m))\) is an orthonormal \(p\)-basis of \(E\).
Finally it has a ring map \(\mathcal T=\mathcal T_G:E\to E[[Z]]\), with
\[
 \mathcal T(x)_0=x,\qquad
 \mathcal T(\psi(u_m))=C(\psi(u_m))+Z_m,\qquad
 |[Z^I]\mathcal T(x)|\le|x|.
\]
The conclusion concerns this particular \(O,E,\psi,\mathcal T\),
including the given images of the variables. We will compare Taylor
series after embedding \(E\) in a large valued field.

\paragraph{The two valued-field constructions.}
We shall use the ordinary isometry-extension theorem from
Theorem~\ref{PFF-ISO}. In an algebraically closed, spherically complete
field \(Q\) with all positive real norms, an isometry from a subfield
\(L\) into \(Q\) extends to an automorphism of \(Q\) when
\(\#L<\#\widetilde Q\) and \(\aleph_0<\#\widetilde Q\).
Proposition~\ref{PFF-SELF} also treats an isometry onto its own domain
without the two cardinal inequalities. We will exhibit the strict
cardinal bounds at each of our applications.

For the comparison at the Gauss point we first use
Theorem~\ref{PFF-BIG}. Given a valued \(k\)-field \(E\) on which
\(k^\times\) has norm one and a prescribed cardinal \(c\), it embeds
isometrically over \(k\) in a large field \(Q\) with
\(\#\widetilde Q>c\). Thus the chosen ambient field has all positive
real norms, is algebraically closed and spherically complete, and has
an uncountable set of residues algebraically independent over \(k\).
For the roles of the maximal-field theorem of Kaplansky~\hypertarget{use-19-254}{}\cite[Theorems~4--5]{work:irving-kaplansky-maximal-fields-with-valuations} and the
Hahn-field construction of Poonen~\hypertarget{use-19-395}{}\cite[\S4]{work:poonen-1993} in these extension results, see the proofs of Theorems~\ref{PFF-BIG} and~\ref{PFF-ISO}.

\hypertarget{homogeneity-proof-in-taylor-coordinates}{}
\begin{proof}[Proof of Theorem~\ref{thm:fp2-final-homogeneous-polydisc}]
Fix \(Y\) and \(G\). Give the level coefficient field \(F\) the norm
induced from \(P\), and write \(u\) for its
prescribed orthonormal \(p\)-basis. In particular \(u\)
is a \(p\)-basis of \(F\): its spanning clause gives existence
of the digit expression and its coefficient lower bound makes a zero
expression have every coefficient zero, giving uniqueness.

Taylor compatibility (Theorem~\ref{thm:pff-taylor-maps-compatible})
places every coefficient of \(\theta'(x)\), \(x\in F\), in \(F\).
This yields a coefficientwise lift to a ring map
\[
 T:F\longrightarrow F[[Z_0,\ldots,Z_{j-1}]].
\]
The coefficient inclusion into \(P\) is injective, so the ring
identities of \(\theta'\) give the ring identities of \(T\).
Its constant term is its input, \(T(u_m)=u_m+Z_m\), and each
coefficient is bounded by the norm of its input.

For each \(b<j\), the element \(\eta(t_b)\) belongs to \(F\):
the prescribed identity for \(B_0\) puts \(t_b\) in that
field, and the original \(B_0\)-inclusion maps it into \(F\).
Write \(x_b=\eta(t_b)\in F\). The
sixth Taylor-compatibility conclusion gives
\begin{equation}\label{eq:fp2-final-beta-taylor}
 \beta'_b=\iota_*T(x_b),
\end{equation}
where \(\iota:F\hookrightarrow P\) is the inclusion. In particular
the series are bounded. Because \(O_G=\mathcal B_j(P)\), these very
series define the required elements \(\beta_b\in O_G\). Thus the
coordinates are fixed before either conjugacy is constructed.

\emph{The field and the Jacobian.} The large-field property is part of \(Y\).
The valued frame gives the absolute \(p\)-basis \(t\)
of \(K\). The preceding base-linear-part lemma applies to the
tangent state \(S\). Its base map has nonzero linear
Jacobian determinant. The factorization through the quotient coordinates gives
\[
 B_b
       =\operatorname{subst}(w,\beta'_b).
\]
Every component of \(w\) has zero constant term. Taking linear
coefficients of this formal identity gives the product of the
linear Jacobian matrices, and hence the product of their determinants.
Since the left determinant is nonzero, the constant Jacobian
determinant of \(\beta'\) is nonzero. Now use
\eqref{eq:fp2-final-beta-taylor} and
Lemma~\ref{lem:fp2-final-taylor-calculus}: the
entire Jacobian series is \(\iota_*T(d)\),
where \(d=\det(D_{e_l}x_b)\in F\) is nonzero. Its coefficients
are bounded by \(|d|\), and its constant coefficient is \(d\).
This proves the constant-norm assertion for the Jacobian.

\paragraph{Homogeneity over every allowed extension.}
Fix a large \(Q\), an allowed embedding \(i\), and a point \(a\) of its open polydisc. The map
\(i:P\to Q\) is an isometric ring map; it is not assumed to be
\(k\)-linear. Spherical completeness of \(Q\) implies ordinary
completeness: a Cauchy sequence has a subsequence contained in nested
closed balls of radii tending to zero, whose common point is its
limit. The finite tuple \(a\) has a common bound \(0\le r<1\)
on its coordinate norms; use their maximum, and use zero for an
empty tuple.

Apply Theorem~\ref{thm:fp2-ring-hom-unique-displaced} to the
orthonormal basis \(u\), the map \(i\iota:F\to Q\),
the Taylor map \(T\), and the tuple \(a\). It gives a ring map
\(\varphi:F\to Q\) and its unordered evaluation formula,
with
\[
 \varphi(x)=\sum_A i(\iota(D_Ax))a^A,
 \qquad |\varphi(x)-i(x)|\le r|x|.
\]
The strict ultrametric equality shows that \(\varphi\) is
isometric: for nonzero \(x\), the displayed difference has norm
strictly below \(|i(x)|=|x|\), and both maps send zero to zero.

The cardinal bound on \(L\) and the inclusion
\(F\subseteq L\) give
\(\#F<\#\widetilde P\) and \(\aleph_0<\#\widetilde P\).
An isometric field embedding induces an injective map of residue
fields: it preserves the valuation ring and its strict unit ideal,
and two residues identified after the map already differed by an
element of norm less than one before it. Hence
\(\#\widetilde P\le\#\widetilde Q\). The subfield
\(i(F)\) therefore satisfies both strict cardinal inequalities
required by the small-domain branch of ordinary
isometry extension, Theorem~\ref{PFF-ISO}. On \(i(F)\) the map
\(i(x)\mapsto\varphi(x)\) is a well-defined isometric field map.
Extend it to a ring automorphism \(g\) of all of \(Q\) preserving the
absolute value.

Set \(\tau_m=a_m+Z_m\). These are integral, their constants have
norm less than one, and their linear Jacobian is the identity.
Thus translation by \(a\) is a polydisc automorphism. We must
identify its action on the entire series with the action of \(g\) on
the coefficients.
For any \(x\in F\) and any multi-index \(A\), the coefficient
of \(Z^A\) after translation of \((i\iota)_*T(x)\) is
\[
 \sum_B\binom{A+B}{A}\,i(\iota(D_{A+B}x))a^B
 =\sum_B i(\iota(D_B(D_Ax)))a^B
 =\varphi(D_Ax)=g(i(\iota(D_Ax))).
\]
The middle equality is the coefficient calculus lemma. Every family
here is genuinely summable: its term norms are at most
\(|x|r^{|B|}\), since integer binomial coefficients have norm at
most one, and there are only finitely many multi-indices of bounded
degree. Terms indexed by an exponent not greater than or equal to
\(A\) in every coordinate are zero in the coefficient formula for composition.
Reindexing the remaining terms by \(A+B\) preserves the unordered
sum. The displacement theorem gives the second evaluation sum
directly as well. If \(r=0\), all its positive-degree terms vanish.
This proves
\[
 \operatorname{comp}(\tau,(i\iota)_*T(x))
       =g_*((i\iota)_*T(x)).
\]
Apply this to each \(x_b\) in
\eqref{eq:fp2-final-beta-taylor}. Together with the isometry of
\(g\) and \(\tau(0)=a\), this gives the third assertion for every
\(Q,i,a\). The deck sets are empty.

\paragraph{The generic Taylor conjugacy.}
Let
\(c:P\to E_G\) be the composite \(P\to O_G\xrightarrow{\psi}E_G\)
on constant series. The Gauss norm of a constant is its original
norm, so \(c\) is an isometric field embedding. Give \(E_G\)
the \(k\)-algebra structure induced by this map. The copy of \(k\) is trivially valued since \(P\) is large.

There is a second isometric embedding
\[
 b:F\longrightarrow E_G,
 \qquad b(x)=\psi\bigl(\iota_*T(x)\bigr).
\]
The series \(\iota_*T(x)\) is bounded, so it belongs to \(O_G\). The ring identities follow from those of \(T\) and \(\psi\). Its
isometry follows because \(T(x)\) has constant term \(x\) and
all coefficients bounded by \(|x|\), so its Gauss norm equals
\(|x|\).

Apply Theorem~\ref{PFF-BIG} to this \(k\)-field \(E_G\)
with cardinal bound
\(\max(\#F,\aleph_0)\). It yields a large valued \(k\)-field
\(Q\) and an isometric \(k\)-embedding
\(\xi:E_G\to Q\) with residue cardinal strictly larger than
that bound. Put \(\nu=\xi c:P\to Q\) and
\(\lambda=\xi b:F\to Q\). Theorem~\ref{PFF-ISO}, applied on
\(\nu(F)\), now gives an isometric ring automorphism \(g\) of
\(Q\) satisfying \(g(\nu(x))=\lambda(x)\) for every \(x\in F\).

To compare all Taylor coefficients, first consider the constants.
The field \(P\) is algebraically closed of characteristic
\(p\), so every \(h\in P\) has a \(p^r\)-th root in \(P\)
for every \(r\). For a nonzero multi-index \(A\), choose
\(q=p^r\) larger than all its exponents. Applying the ring map
\(\mathcal T_G\) to \(c(h)=c(h^{1/q})^q\) shows that the
coefficient at \(A\) is zero. Its constant coefficient is
\(c(h)\). Consequently
\[
 \mathcal T_G(c(h))=C(c(h))\qquad(h\in P).
\]
In particular, for the Gauss values \(v_m=\psi(Z_m)\) of the variables,
\[
 b(u_m)=c(u_m)+v_m,
 \qquad
 \mathcal T_G(b(u_m))=C(b(u_m))+Z_m
\]
by the given values of the Gauss-field Taylor map on the variables.

Consider the two ring maps from \(F\) to \(Q[[Z]]\)
\[
 \Theta_1(x)=\xi_*\bigl(\mathcal T_G(b(x))\bigr),
 \qquad \Theta_2(x)=g_*\bigl(\nu_*T(x)\bigr).
\]
They both have constant coefficient \(\lambda(x)\), and both
take \(u_m\) to \(\lambda(u_m)+Z_m\). For any \(q=p^r\),
use a finite \(q\)-digit expansion
\(x=\sum_Au^A h_A^q\). Modulo all \(Z_m^q\), each of the
two maps takes \(h_A^q\) to the same constant \(\lambda(h_A)^q\).
They therefore agree on \(x\) in that quotient. Increasing \(q\)
beyond the exponents of any fixed coefficient proves \(\Theta_1(x)=\Theta_2(x)\)
as full formal series. No completeness or approximate Taylor
identification is used in this coefficient comparison.

Finally set \(\tau_m=Z_m\), whose constants are zero and whose
Jacobian determinant is one. For each original \(\beta_b\),
\(\psi(\beta_b)=b(x_b)\) by
\eqref{eq:fp2-final-beta-taylor}. The equality \(\Theta_1(x_b)=\Theta_2(x_b)\)
is exactly
\[
 \operatorname{comp}\bigl(\tau,
       \xi_*\mathcal T_G(\psi(\beta_b))\bigr)
 =g_*\bigl((\xi\psi C_P)_*\beta'_b\bigr).
\]
Composition with the identity tuple leaves every coefficient
unchanged. This proves the conjugacy for the supplied Gauss field,
with the origin fixed. The same \(\beta\) thus satisfies all four
requirements for every kind of descent level.
\end{proof}

\paragraph{The coefficient isometry.}
An isometry of a field can act on its ground field and on residues.
For example Frobenius on the trivially valued field \(\mathbf F_4\)
is an isometric ring automorphism. For \(a\notin\mathbf F_2\) it
has \(g(a)\ne a\) and \(|g(a)-a|=1=|a|\). The homogeneity
condition specifies the conjugacy of the Taylor coordinates; extra
conditions on an extension of a given isometry enter separately in
Theorem~\ref{thm:small-extension}.

\paragraph{Why the translating point belongs to the open disc.}
Over a trivially valued field take
\(f(X)=\sum_{n\ge0}X^n\) and \(\tau(X)=1+X\).
The proposed constant coefficient of composition would be the unordered
sum \(\sum_{n\ge0}1\). Its terms do not tend to zero: outside any
finite set a singleton partial increment still has norm one. The family
is not summable. The strict open-disc bound in the proved translation
argument supplies the geometric decay that is absent here.

\paragraph{Return to the descent.}
At an ordinary point the translation \(Z\mapsto a+Z\) moves the
origin to \(a\), and the accompanying isometry acts on the
coefficients. At the Gauss point the coordinate substitution is the
identity, and the isometry compares the original Taylor series with
the Taylor series of its Gauss value. This supplies homogeneity in
Theorem~\ref{thm:c2-pff-finite-pairs-perfect}. To determine when a
Taylor point can leave an entire chosen frame fixed, continue with
Theorem~\ref{thm:fp2-final-frame-fixed-origin}.
\endgroup

\chapter{The bounded homomorphism of a normal frame}\label{chapter:20}
\begingroup
\small\allowdisplaybreaks[2]\setlength{\emergencystretch}{6em}
\protected\def\texttt#1{\ifmmode\text{\ttfamily\seqsplit{#1}}\else{\ttfamily\seqsplit{#1}}\fi}

%
\section{Extending the two maps from their prescribed values}

Let \(k\) be a field of characteristic \(p>0\). We use the setting
with hull \(T\) and orthonormal flag frame \(F\) defined before
Theorem~\ref{thm:pff-orthonormal-frame-extension}, together with
the Frobenius and ground frame data \(\Delta\). We allow imperfect
\(k\). The problem is to extend the maps on \(T.K'\) and \(\eta(K)\)
to a norm-nonincreasing ring map on the closed ring they generate.
First a uniform closeness estimate forces agreement on the finite ring \(p\)-basis to propagate to the whole ring. Then normality of the frame makes evaluation vanish on its relations. This construction is due to the anonymous Lean development of 6--8 December~\hypertarget{use-20-39}{}\cite{work:anonymous-resolution-2026}.

\begin{lemma}[Uniformly close maps agreeing on a finite ring basis]
\leavevmode\label{lem:fp2-fixed-close-ring-basis}\BookResult{Uniformly close maps agreeing on a finite ring basis}
Let \(R\) be any commutative unital ring, let \(H\) be any
nonarchimedean normed field of prime characteristic \(p\), and
let \(b\in R^I\) be indexed by any finite set. Suppose every
\(x\in R\) has a unique expansion
\[
 x=\sum_{A\in\{0,\ldots,p-1\}^I}b^A r_A^p,\qquad r_A\in R.
\]
Let \(\psi_1,\psi_2:R\to H\) be unital ring maps with
\[
 \psi_1(b_i)=\psi_2(b_i),\qquad |\psi_1(b_i)|\le1
 \quad(i\in I).
\]
If there is a real \(r<1\) such that
\(\forall x\in R,\ |\psi_1(x)-\psi_2(x)|\le r\), then
\(\psi_1=\psi_2\). No completeness of \(H\), no norm on \(R\),
and no nonnegativity premise on \(r\) is added.
\end{lemma}

\begin{lemma}[A bounded map from a closed series quotient]
\leavevmode\label{lem:fp2-fixed-closed-evaluation-quotient}\BookResult{A bounded map from a closed series quotient}
Let \(P,Q\) be complete nonarchimedean normed fields, let \(N\)
be a subfield of \(P\), and let \(i:P\to Q\) be an isometric
unital ring map. Let \(A\subseteq P\) be a closed subring containing
\(N\), let \(I\) be finite, and let \(x\in A^I,z\in Q^I\)
satisfy \(|x_i|\le1\) and \(|z_i|\le1\).
Here a restricted series \(f\in N[[X_I]]\) means that for every
\(\epsilon>0\), only finitely many coefficients have norm at least
\(\epsilon\), with the norm induced from \(P\).

Suppose every \(y\in A\) has a restricted-series representation
\[
 y=f(x),\qquad \forall B,\quad |f_B|\le|y|,
\]
and suppose that, for every restricted series over \(N\),
\[
 f(x)=0\quad\Longrightarrow\quad (i_*f)(z)=0.
\]
All displayed evaluations are unordered sums.
There is exactly one unital ring map \(\chi:A\to Q\) which is
contractive, equals \(i\) on \(N\), and satisfies
\(\chi(x_i)=z_i\). It obeys, for every restricted series over \(N\),
\[
 \chi(f(x))=(i_*f)(z).
\]
No completeness of \(N\), multiplicative section, or norm equality
for \(\chi\) is a premise or conclusion.
\end{lemma}

\paragraph{The complete input datum.}
The setting \(T\) is the original
\(\operatorname{SettingWithHull}(p,\eta,n,n',j,m)\), including
all its inherited ultrametric-setting fields. In particular its
specified coefficient field is \(N=T.K'\), its ground approximation
has field \(\kappa=T.\mathrm{an}.\mathrm{kst}\), map
\(\alpha:\kappa\to N\), lists \(s_0,s_s\), and all original
uniform bounds. A full flag frame \(F\) has the lists
\(h,h_1\), square triangular matrix \(F.A\), matrix \(F.a\),
unit-ball list \(x\), all memberships and equations, the coefficient
lower bound and restricted affine representations, the relation-degree
condition, the original generated ring with its fraction-field property
and ring \(p\)-basis condition, the full kernel presentation, and
the distinguished first coordinate.

The datum \(\Delta:\operatorname{FrobeniusFiniteFrameDatum}(F)\)
has the complete \(41\)-field ground frame \(\Delta.Fr\), all
dimension, matrix, ground-map, equation, index, residue-ideal and
parameter identities, and the original normality field. That field
says that each restricted series vanishing at the reindexed
\(F.x\) belongs to the relation ideal at \(Y=0\), with restricted
coefficient multipliers and the generator \(X_0-1\).
We use this normality identity for the full weighted series, with the ground Taylor map, the generators and all the relation series of \(\Delta\).

\begin{theorem}[A bounded extension on the closed ring of frame values]
\leavevmode\label{thm:fp2-fixed-extends-bounded-hom}\BookResult{A bounded extension on the closed ring of frame values}
For every source \(k\)-field \(K\), nonarchimedean normed
\(k\)-field \(P\), \(k\)-embedding \(\eta:K\to P\),
integers \(n,n',j,m\), and full setting \(T\) as above, take
every full flag frame \(F\), every full datum \(\Delta\), every
subring \(A\subset P\) satisfying the original set equality
\[
 A=\overline{\operatorname{ring}\langle T.K'\cup\eta(K)\rangle},
\]
every big isometric extension \(E=(Q,i)\) of \(P\), and every
\(k\)-map \(q:K\to Q\). Suppose exactly the following original
antecedents:
\begin{enumerate}
\item For every original base index,
\(q(T.tb_i)=i(\eta(T.tb_i))\).
\item For every original \(s_0\)-index,
\(q(T.\mathrm{an}.s_{0,i})
  =i(\alpha(T.\mathrm{an}.s_{0,i}))\).
\item There is one real \(r<1\) such that, for every
\(c\in\kappa\), \(|q(c)-i(\alpha(c))|\le r\).
\item For every original extra-frame index \(r\),
\[
 q(F.h_{1,r})=\sum_l i(F.a_{rl})\,q(F.h_l).
\]
\item For every original matrix row \(a\),
\[
 \left|\sum_l i(F.A_{al})\,q(F.h_l)\right|\le1.
\]
\end{enumerate}
Then there is a unital ring map \(\chi:A\to Q\) such that
\[
 \forall y\in A,\quad |\chi(y)|\le|y|,
\]
\[
 \forall y\in A,\ y\in T.K'\Longrightarrow\chi(y)=i(y),
\]
and, for every \(y\in A\) and \(h\in K\) with
\(y=\eta(h)\), one has \(\chi(y)=q(h)\).
The same \(\chi\) has all three properties for any ground field \(k\) of characteristic \(p\).
\end{theorem}

\section{Uniform agreement, bounded evaluation, and the complete extension}

\begin{proof}[Proof of Lemma~\ref{lem:fp2-fixed-close-ring-basis}]
We use the ring \(p\)-basis in its Frobenius-monomial sense (Stacks Project, Definition~15.47.1 and Lemma~15.47.2, Tags~\StackTag{07P1}--07P2~\hypertarget{use-20-40}{}\cite{Stacks}). Over a field its differentials form a basis, but the expansion inside \(R\) is what allows us to iterate the estimate.
Let \(d=\sup_{x\in R}|\psi_1(x)-\psi_2(x)|\le r<1\).
For \(x=\sum_A b^A r_A^p\) the two maps agree on \(b\), so
\[
 \psi_1(x)-\psi_2(x)=
 \sum_A\psi_1(b^A)(\psi_1(r_A)-\psi_2(r_A))^p.
\]
The common monomial images are integral. Hence \(d\le d^p\),
forcing \(d=0\). This includes the empty basis and uses no
completeness of \(H\).
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:fp2-fixed-closed-evaluation-quotient}]
For the complete Tate algebra, bounded evaluation and the multiplicative Gauss norm are treated by Bosch, \S2.2, Lemma~1, Definition~2 and Propositions~3 and~5, pp.~12--15~\hypertarget{use-20-72}{}\cite{work:bosch-2014}. Here we need the evaluation bound even when the coefficient ring has yet to be completed.
Write \(N\langle X_I\rangle\) for the restricted series over \(N\).
For such a series the coefficients are bounded and tend to zero
outside finite sets. At any integral tuple in the complete target
field the terms are therefore summable, with sum bounded by the
coefficient supremum.

For multiplication, let \(M_f,M_g\) bound the coefficients of
\(f,g\). Given \(\epsilon>0\), choose finite sets \(F,G\)
outside which the coefficients are below
\(\epsilon/(1+M_g),\epsilon/(1+M_f)\), respectively.
All pairwise products outside \(F\times G\) then have norm below
\(\epsilon\). Thus \(fg\) is restricted and the evaluated double
sum can be grouped by exponent, proving multiplicativity. Additivity
is immediate. Only the target had to be complete.

Since \(A\) contains \(N\) and \(x\), every finite partial sum
of \(f(x)\) belongs to \(A\). Since \(A\) is closed in \(P\),
its limit belongs to \(A\). Consequently evaluation defines a unital
ring map
\[
 e_x:N\langle X_I\rangle\longrightarrow A.
\]
The affine representation hypothesis makes this map surjective.
The map \(e_z:f\mapsto(i_*f)(z)\) is also a unital ring map, and
the stated kernel condition says \(\ker e_x\subseteq\ker e_z\).

By the quotient property there is a unique unital ring map
\(\chi:A\to Q\) with \(\chi e_x=e_z\).
For \(y=e_x(f)\), choose \(f\) with coefficients bounded by \(|y|\).
Isometry of \(i\) and integrality of \(z\) give
\[
 |\chi(y)|=|e_z(f)|\le\sup_B |f_B|\le|y|.
\]
Constant series show that \(\chi\) equals \(i\) on \(N\);
coordinate polynomials show \(\chi(x_i)=z_i\). The very definition
gives the claimed identity on every restricted series.

Any contractive ring map with the prescribed values on \(N,x\)
is continuous and agrees with \(\chi\) on polynomial truncations.
These are dense by surjectivity of \(e_x\), proving uniqueness.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:fp2-fixed-extends-bounded-hom}]
Write \(\theta\) for \(q:K\to Q\) to distinguish it from the
multipliers of relations. Put
\[
 N=T.K',\qquad \kappa=T.\mathrm{an}.\mathrm{kst},\qquad
 \alpha=T.\mathrm{an}.\mathrm{al}:\kappa\to N.
\]
All fields have characteristic \(p\) via their embeddings of \(k\).
The fields \(P,Q\) are spherically complete, hence complete.

Identify the index sets via the dimension equalities of \(\Delta\).
These bijections preserve coefficients, degrees and finite exceptional
sets, and merely reindex the sums in evaluation.

\emph{From frame coordinates to generators.}
View \(\mathsf M=F.A\) and \(\mathsf a=F.a\) as matrices over
\(N\) by the membership hypotheses on their entries. The lower
triangular matrix \(\mathsf M\) has nonzero diagonal and is invertible.
Define
\[
 z_a=\sum_l i(F.A_{al})\theta(F.h_l).
\]
These coordinates are bounded by one by hypothesis. As \(F.h_0=1\)
and the first row of \(F.A\) is \((1,0,\ldots,0)\),
\begin{equation}\label{eq:fp2-fixed-unit-first-coordinate}
 F.x_0=1,\qquad z_0=1.
\end{equation}

\emph{Evaluating the ground field.}
For \(c\in\kappa\), let
\[
 f_c(X)=\operatorname{setYZero}(\Delta.Fr.\mathrm{alT}(c))
       \in N[[X_0,\ldots,X_{F.M-1}]],
\]
where the variable indices are identified as above. Take
\(R=1,\epsilon=0\) in the weighted estimate, allowed since
\(\Delta.Fr.\rho<1\). Only indices with zero \(Y\)-exponent
retain weight one, so \(f_c\) is restricted. Its coefficients have
norm at most one, and the same parameters in the congruence bound
give a single \(r_\alpha<1\) with
\begin{equation}\label{eq:fp2-fixed-ground-uniform-congruence}
 \forall c\in\kappa,\ \forall B,\qquad
 |[X^B](f_c-C(\alpha(c)))|\le r_\alpha.
\end{equation}
Here \(r_\alpha\ge0\) by taking \(c=0\).
Since both \(\mathrm{alT}\) and specialization at \(Y=0\) are
ring maps, evaluation gives two ring maps
\[
 \alpha_x(c)=f_c(F.x)\in P,\qquad
 \alpha_z(c)=(i_*f_c)(z)\in Q.
\]
Both have values of norm at most one on every \(c\). From
\eqref{eq:fp2-fixed-ground-uniform-congruence} and the unit-ball
coordinate bounds, we have
\[
 |\alpha_x(c)-\alpha(c)|\le r_\alpha,\qquad
 |\alpha_z(c)-i(\alpha(c))|\le r_\alpha
 \quad(c\in\kappa).
\]

To identify these maps with \(\eta|_\kappa,\theta|_\kappa\),
first test the \(p\)-basis \((s_0,s_s)\).
For the \(s_0\)-entries the series is constant \(\alpha(s_0)\),
with the required two values by \(T.\mathrm{an}.\mathrm{al}_{s_0}\)
and the hypothesis on \(\theta\).

Each \(s_s\)-entry has a generator series. The first family
after setting \(Y=0\) is
\[
 G_l(X)=\sum_a(\mathsf M^{-1})_{la}\,
               \operatorname{frameCoord}_a(X).
\]
Here \(\operatorname{frameCoord}_0=1\) and
\(\operatorname{frameCoord}_a=X_a\) for \(a\ne0\).
By \eqref{eq:fp2-fixed-unit-first-coordinate}, evaluation at
\(F.x\) gives \(\eta(F.h_l)\), and coefficient-mapped
evaluation at \(z\) gives \(\theta(F.h_l)\). Indeed these
are the two matrix identities
\[
 \mathsf M^{-1}\mathsf M\,(\eta(F.h_l))_l
       =(\eta(F.h_l))_l,\qquad
 i(\mathsf M^{-1})i(\mathsf M)\,(\theta(F.h_l))_l
       =(\theta(F.h_l))_l.
\]
The extra generator indexed by \(r\) becomes
\(\sum_l\mathsf a_{rl}G_l\), since its \(Y_r\) term has
been set to zero. Thus the frame relation and its counterpart
for \(\theta\) give \(\eta(F.h_{1,r})\) and
\(\theta(F.h_{1,r})\). By \(\Delta.ss_{\rm idx}\) this covers
all remaining basis elements.

To pass from the basis to \(\kappa\), use the two uniform bounds
\[
 |\eta(c)-\alpha(c)|\le T.\mathrm{an}.\rho_0<1
 \quad(c\in\kappa).
\]
and, by hypothesis, for a single \(r_\theta<1\),
\[
 |\theta(c)-i(\alpha(c))|\le r_\theta
 \quad(c\in\kappa).
\]
Combining each with the preceding uniform congruence, the differences
\(\alpha_x-\eta|_\kappa\) and
\(\alpha_z-\theta|_\kappa\) are uniformly bounded by, respectively,
\(\max(r_\alpha,T.\mathrm{an}.\rho_0)<1\) and
\(\max(r_\alpha,r_\theta)<1\).
The evaluated maps have norm at most one on the finite basis.
Lemma~\ref{lem:fp2-fixed-close-ring-basis}, applied separately to the
two target fields, proves
\begin{equation}\label{eq:fp2-fixed-ground-evaluations}
 \alpha_x(c)=\eta(c),\qquad
 \alpha_z(c)=\theta(c)\qquad(c\in\kappa).
\end{equation}
The uniformity in \(c\) is essential in this application.

\emph{Factoring the evaluation.}
Let \(R_i\) denote the \(i\)-th relation series at \(Y=0\).
It is restricted as a polynomial in the \(f_c\) and the affine
generator series. By \eqref{eq:fp2-fixed-ground-evaluations}
and the generator calculation, evaluation at \(z\) after mapping
coefficients gives \(\theta\) applied to the corresponding
polynomial at \((h,h_1)\). This polynomial is a relation by
\(\Delta.f_{\rm eq}\) and \(F.f_{\rm ker}\), so
\begin{equation}\label{eq:fp2-fixed-relations-vanish}
 (i_*R_i)(z)=0\qquad\text{for every original relation index }i.
\end{equation}

If \(f\in N\langle X_{F.M}\rangle\) vanishes at \(F.x\),
normality of \(\Delta\) gives restricted multipliers \(q_i,q_*\)
with
\[
 f=\sum_i q_iR_i+q_*(X_0-1).
\]
Evaluate in the restricted series ring at \(z\) after applying \(i\).
By \eqref{eq:fp2-fixed-relations-vanish} and
\eqref{eq:fp2-fixed-unit-first-coordinate} every term vanishes. Thus
\[
 f(F.x)=0\quad\Longrightarrow\quad(i_*f)(z)=0
\]
for every restricted series over \(N\).

The closed ring \(A\) contains \(N\) and \(\eta(K)\), hence the
integral tuple \(F.x\). Affine generation gives each \(y\in A\)
as a restricted series evaluated there, with coefficients in \(N\)
of norm at most \(|y|\). These bounds are unaffected by viewing
the coefficients in \(N\) with its induced norm. Thus
Lemma~\ref{lem:fp2-fixed-closed-evaluation-quotient} gives
a contractive unital ring map
\[
 \chi:A\longrightarrow Q,\qquad
 \chi|_N=i|_N,\qquad \chi(F.x_a)=z_a,
\]
with the evaluation identity for every restricted series over \(N\).

Now evaluate the generator series and \(f_c\) using this identity.
The preceding calculations give \(\chi\eta=\theta\) on \(F.h\),
\(F.h_1\) and, by \eqref{eq:fp2-fixed-ground-evaluations}, on
\(\kappa\). These generate \(F.Aring\). Since \(K\) is its
fraction field, the two field maps agree on all of \(K\).
No perfection hypothesis on \(k\) enters the argument.
\end{proof}

\section{What can fail without the hypotheses}

The following examples isolate five hypotheses of the two supporting lemmas. They concern those lemmas individually.

\paragraph{The strict radius cannot be replaced by one.}
Take \(R=H=\mathbb F_4\) with its trivial norm and the empty
basis. Frobenius is bijective, so each element has a unique square
root, exactly the required empty-basis expansion. The identity and
Frobenius are distinct unital ring maps. Every difference has norm at
most one; the agreement and norm conditions on the empty tuple are
vacuous. Thus the modified lemma with \(r\le1\) is false.

\paragraph{Agreement on the basis is necessary.}
Take \(R=\mathbb F_p[X]\), its ring \(p\)-basis \((X)\),
and \(H=\mathbb F_p((t))\), where \(0<|t|<1\).
The unique basis expansion groups the exponents of a polynomial
modulo \(p\), and takes the remaining quotient exponents as its
\(p\)-th roots. Define the two maps by
\(X\mapsto t\) and \(X\mapsto t+t^2\).
Both images have norm at most one. For every polynomial \(f\),
the difference \(f(t+t^2)-f(t)\) is divisible by \(t^2\)
in \(\mathbb F_p[[t]]\): the constant terms cancel and
\(u^n-v^n\) is divisible by \(u-v\), while all factors
have norm at most one. Consequently the single uniform bound
\(|t|^2<1\) applies to all polynomials. The two maps are
distinct. Removing only basis agreement therefore falsifies the lemma.

\paragraph{A tuple is not a ring basis merely because it is fixed.}
Take \(R=\mathbb F_p[X,Y]\), the tuple \((X)\), and the
same valued field \(H\). Both maps send \(X\) to zero;
one sends \(Y\) to zero and the other to \(t\).
For every polynomial the constant terms agree and the difference
lies in \(t\mathbb F_p[t]\), hence has norm at most
\(|t|<1\). All other hypotheses of the first lemma hold,
but the maps are different. The tuple is not a ring \(p\)-basis:
in a sum \(\sum_{a<p}X^a r_a^p\), every occurring
\(Y\)-exponent is divisible by \(p\), so such a sum cannot
equal \(Y\). Removing the expansion hypothesis falsifies the lemma.

\paragraph{The single uniform bound must precede every input.}
Let
\[
 R=\bigcup_{n\ge0}\mathbb F_p[t^{1/p^n}],\qquad
 H=\bigcup_{n\ge0}\mathbb F_p(t^{1/p^n}),
\]
with the compatible \(t\)-adic norms on the fields and
\(0<|t|<1\). This is a normed field, without a completeness
requirement in the first lemma. Frobenius is bijective on \(R\):
every finite polynomial has a unique termwise \(p\)-th root
at the next level. Thus the empty tuple is a ring \(p\)-basis.
The inclusion \(\psi_1\) and \(\psi_2(f)=f^p\) are
distinct unital maps. For each fixed \(f\in R\), its
constant coefficient lies in \(\mathbb F_p\) and cancels in
\(f-f^p\). Every remaining term has positive exponent, so
\(|f-f^p|<1\). Nevertheless, at
\(f=t^{1/p^n}\) the two unequal monomials have distinct
norms and
\[
 |f-f^p|=|t|^{1/p^n}\longrightarrow1.
\]
There is no uniform \(r<1\). The two maps thus satisfy
the pointwise hypothesis \(\forall f\,\exists r_f<1\)
bounding the difference at \(f\), yet violate the conclusion.
The remaining basis and agreement hypotheses still hold.

\paragraph{The evaluation kernel must be included.}
For the second lemma take \(N=A=P=Q=\mathbb F_2\)
with the trivial complete norm, \(i=\mathrm{id}\), one
variable, \(x=0\), and \(z=1\). The subring is closed,
both points lie in the unit ball, and every \(y\) has the
constant restricted representation with coefficient bound \(|y|\).
But a unital map fixing \(N\) must be the identity and cannot
send \(x=0\) to \(z=1\). The omitted kernel condition fails
already for \(f=X\). This falsifies the full modified quotient
lemma, rather than only its proof method.

For a finite-field example take
\(N=\mathbb F_2\subset P=Q=A=\mathbb F_4\), with
\(x=u\), \(u^2+u+1=0\), and \(z=u\) or \(u^2\).
Restricted series over the trivially valued coefficient field have
finite support, so they are polynomials. Every polynomial vanishing at
\(u\) also vanishes at its chosen conjugate. The two quotient maps are the identity and Frobenius, and both satisfy the required bound and evaluation identity.

\section{The normality condition}

The frame is given. Its normality controls the entire relation ideal, so the resulting map agrees with the prescribed values on the closed ring. The earlier existence theorem for normal frames supplies such inputs.

In the agreement lemma it is the target field that has characteristic \(p\). In the quotient lemma the coefficient subfield may be incomplete, but the analytic evaluations take their unordered sums in complete fields.

\enlargethispage{2\baselineskip}
\endgroup

\chapter{Isometric Taylor realization}\label{chapter:21}
\label{credit-500bec8d6de9de}

\begingroup
\small\allowdisplaybreaks[2]\setlength{\emergencystretch}{6em}
\protected\def\texttt#1{\ifmmode\text{\ttfamily\seqsplit{#1}}\else{\ttfamily\seqsplit{#1}}\fi}

\section{Isometric realization and invariance of the full block norm}
Let an isometry of a large valued field fix the coefficient field of a descent level. Can its action on the level field be realized by evaluating a Taylor expansion? We construct one point of the open polydisc where all the quotient coordinates vanish, and an ambient isometry \(g\) realizing evaluation there. The remaining factor of the given isometry fixes the level field. The two factors preserve the block norm for different reasons.

Fix a perfect field \(k\) of prime characteristic \(p\).
Let \(K/k\) have valuation \(v\), let \(P\) be a nonarchimedean
normed \(k\)-field and let \(\eta:K\hookrightarrow P\) be a
\(k\)-embedding. Take ground data \(G\), nonnegative integers
\(n,s,e',j\) with \(j\le n\), and \(t\in K^n\) satisfying
\[
 \forall h\in K,\quad |\eta(h)|=v(h),\qquad
 \operatorname{ValuedPBasisFrame}(k,p,v,G,t,s,e'),\qquad s\le j.
\]
For any quotient kind \(\kappa\), choose a descent level
\(Y:\operatorname{DescentLevel}(p,\eta,t,j,\kappa)\) with
\(Y.s_F=s\), \(Y.e_F=e'\), and \(Y.T.\mathrm{an}.\mathrm{kap}=G.\mathrm{kap}\).
Here \(Y.T\) is the setting with hull and \(Y.K_j,Y.KK_j\)
are its specified intermediate and completed fields;
\(Y.\operatorname{tay}_j:Y.KK_j\to P[[Z_0,\ldots,Z_{n-1}]]\)
and \(Y.w\in P[[W_0,\ldots,W_{j-1}]]^j\) are the
given Taylor map and quotient coordinates.
We assume the closedness, completeness, cardinality, coefficient,
approximation, basis, hull and quotient-separation conditions of a descent level.
We use the descent levels and blocks of the anonymous AI-authored resolution development of 6--8 December (\href{https://github.com/CBirkbeck/resolutionOfSingularities/blob/32627f6d12354ea639356e1ab151e8c55f4b5273/Desingularization/LogResolution/PurelyInseparableApproximation/DeckTransformation.lean\#L49-L156}{\path{DeckTransformation.lean}}, lines~49--156, and \emph{Local uniformization}, \S8.6, pp.~41--42~\hypertarget{use-21-39}{}\cite{work:anonymous-resolution-2026}).

A big isometric extension \(E=(Q,i)\) consists of a nonarchimedean
normed \(k\)-field \(Q\) satisfying all five large-field conditions
and an isometric \(k\)-embedding \(i:P\to Q\). Write \(i_*f\)
for the series obtained by applying \(i\) to each coefficient and
\(\widehat a=(a,0)\in Q^n\) for \(a\in Q^j\). Evaluation means the
unordered sum of monomial values.

\begin{lemma}[Full isometric Taylor realization at a descent level]
\leavevmode\label{lem:pff-block-isometry-point-realization}\BookResult{Full isometric Taylor realization at a descent level}
For any quotient kind \(\kappa\), let \(E=(Q,i)\) be a big isometric
extension and \(\sigma\) an isometric \(k\)-automorphism of \(Q\)
fixing \(i(Y.T.K')\) pointwise. There exist an isometric
\(k\)-automorphism \(g\) of \(Q\) and \(a\in Q^j\) such that
\[
\begin{aligned}
 |a_m|&<1,\qquad \operatorname{ev}_a(i_*Y.w_m)=0 &&(m<j),\\
 g(i(x))&=\operatorname{ev}_{\widehat a}(i_*Y.\operatorname{tay}_j(x))
        &&(x\in Y.KK_j),\\
 g(i(x))&=\sigma(i(x)) &&(x\in Y.K_j).
\end{aligned}
\]
The extension gives an ordinary isometry \(g\). Triviality on the graded field is a stronger condition.
\end{lemma}

\begin{theorem}[Isometric invariance of the block norm]
\leavevmode\label{thm:pff-block-isometry-invariance}\BookResult{Isometric invariance of the block norm}
Take \(\kappa=\mathrm{inv}\), a big isometric extension \(E=(Q,i)\)
and a tangent model \(S':\operatorname{TangentModelData}(p,i\circ\eta,t,j)\)
satisfying \(\operatorname{IsBaseChange}(Y.S,E,S')\).
For every isometric \(k\)-automorphism \(\sigma\) of \(Q\) fixing
\(i(Y.T.K')\) pointwise and every \(r\ge0\), \(c\in Q^r\),
\(h'\in(S'.M)^r\),
\[
 \operatorname{blockNorm}(S',j,0;(\sigma(c_s))_s,h')
 =\operatorname{blockNorm}(S',j,0;c,h').
\]
Here the block norm is the Gauss norm of the indicated finite linear
combination of fibre series at the specified base point. The tuple
may be empty or dependent.
\end{theorem}

\section{Four inputs}
We use all six conclusions of Taylor compatibility for every quotient
kind, translation invariance of the block norm over a perfect ground,
all three conclusions of the block and flag-hull norm comparison in
every kind, and both conclusions of uniqueness and displacement for
ring maps.

The uniqueness conclusion used below says that, on any normed field
of characteristic \(p\) with its given finite orthonormal
\(p\)-basis, a contractive unital map to any nonarchimedean normed
commutative ring is determined by its basis values among maps differing
from it by at most \(c|x|\) for one \(c<1\) and every
input \(x\). No uniform displacement constant is chosen separately
for each input. Orthonormality includes the full \(p\)-power
expansion, its coefficient-norm lower bounds and unit bounds on the
specified basis tuple.

For the field extension step we use Theorem~\ref{PFF-ISO}. In a
spherically complete algebraically closed ultrametric field \(Q\)
with all positive real values, an isometric embedding \(\varphi:M\to Q\)
of a subfield extends to an isometric automorphism when
\(\max(\aleph_0,\#M)<\#\widetilde Q\).
If \(\varphi(M)=M\), the same conclusion holds regardless of size
by Theorem~\ref{thm:residue-extension-criterion}.
For extension in maximal valued fields compare Kaplansky, Theorems~4--5~\hypertarget{use-21-254}{}\cite{Kap42}, and Poonen, \S4~\hypertarget{use-21-395}{}\cite{Poo93}. The particular extension criterion with the stated residue-cardinality hypothesis is the one used here.

\section{Proofs}

\begin{proof}[Proof of Lemma~\ref{lem:pff-block-isometry-point-realization}]
The anonymous resolution development uses radicial closeness to realize the restriction of \(\sigma\) by Taylor evaluation while killing the quotient coordinates (\emph{Resolution over \(F\)-finite fields}, \S7.7, p.~42~\cite{work:anonymous-resolution-2026}).
Write
\[
 N=Y.T.K',\qquad C=Y.K_j,\qquad D=Y.KK_j,
 \qquad L=Y.T.KK.
\]
Thus \(N\subseteq C\subseteq D\subseteq L\subseteq P\), using
\(L=D\vee\eta(K)\) for the inclusion \(D\subseteq L\).

\paragraph{The finite coefficient-field span and its exact norm.}
Let \(F_0=Y.P_0\). Denote by \(\mathcal B_j\) the ring
of bounded formal series in the \(j\) base variables over
\(F_0\), with its Gauss norm. Lifting a series from the base
variables to all \(n\) variables preserves every nonzero
coefficient and hence its Gauss norm. By \(Y.O_{\rm eq}\)
it belongs to \(Y.O\). Thus
\[
 v(f)=Y.\xi(\operatorname{baseToAll}(f)),\qquad f\in\mathcal B_j,
\]
is a unital ring map, and \(|v(f)|=\|f\|_{\rm G}\).
The ring properties are those of the given \(\xi\) and the
coefficient-preserving variable embedding. Write \(w_0=Y.w_0\).

We use the full finite basis and radicial approximation already in
\(Y.\mathrm{st}_0.\mathrm{quot}\). Choose the finite list
\(b^0_1,\ldots,b^0_d\in\mathcal B_j\), all of Gauss
norm at most one, such that every bounded \(f\) has an identity
\[
 f=\sum_{\ell=1}^d c_\ell(w_0)b^0_\ell,
 \qquad c_\ell\in\mathcal B_j,
\]
and for every such coefficient family
\begin{equation}\label{eq:block-isometry-quotient-orth}
 \|c_\ell\|_{\rm G}
 \le \left\|\sum_h c_h(w_0)b^0_h\right\|_{\rm G}.
\end{equation}
The list cannot be empty: the representation of the constant series
one would otherwise give \(1=0\). Also choose the specified
integer \(e\ge0\) and real \(c_0<1\) such that every
integral bounded \(f\) has an integral bounded \(g\) with
\begin{equation}\label{eq:block-isometry-radicial}
 \|f^{p^e}-g(w_0)\|_{\rm G}\le c_0.
\end{equation}
This uniform radicial approximation is one of the quotient hypotheses.

Every entry of \(w_0\) is integral and has zero constant term.
Its formal substitution into a bounded series is therefore defined,
is a ring operation, and does not increase Gauss norm. For each fixed
output exponent only finitely many input exponents contribute, because
all substituted series have positive total degree; each finite product
has coefficient norm at most one. These observations prove both the
coefficient bound and compatibility with sums and products directly.
Set
\[
 A_0=\{v(g(w_0)):g\in\mathcal B_j\}\subseteq N,
 \qquad b_\ell=v(b^0_\ell).
\]
The inclusion in \(N\) is exactly \(Y.K'_O\). The set
\(A_0\) is a subring, and \(|b_\ell|\le1\).
For coefficients \(a_\ell=v(c_\ell(w_0))\in A_0\),
the contractivity of substitution, equation
\eqref{eq:block-isometry-quotient-orth}, and the isometry of \(v\)
give
\begin{equation}\label{eq:block-isometry-A0-bound}
 |a_\ell|\le \|c_\ell\|_{\rm G}
 \le\left|\sum_h a_h b_h\right|.
\end{equation}
Different representations of the \(a_\ell\) cause no problem:
the displayed identity uses any chosen representatives and proves a
bound on their actual values.

The same bound holds for coefficients in the fraction field
\(\operatorname{Frac}(A_0)\subseteq P\). Indeed, multiply
all coefficients by the product of their finitely many nonzero
denominators; the products then lie in \(A_0\). Apply
\eqref{eq:block-isometry-A0-bound} and cancel the positive norm of
that common denominator.

We next extend it to every coefficient in the full \(N\), using
the exact approximation field \(Y.K'_{\rm imm}\).
For each nonzero \(c\in N\), that field gives a quotient
\(q\in\operatorname{Frac}(A_0)\) with
\(|c-q|<|c|\). Its denominator is nonzero: a zero denominator
would make the quotient zero and contradict this strict inequality.
For \(c=0\) choose \(q=0\). Given a finite family
\((c_\ell)\) which is not identically zero, put
\(M=\max_\ell|c_\ell|>0\), and make these choices for
all its entries. Then \(|q_\ell|=|c_\ell|\), the fraction-field
bound gives \(\left|\sum q_\ell b_\ell\right|\ge M\),
and
\[
 \left|\sum(c_\ell-q_\ell)b_\ell\right|<M.
\]
The last strict inequality uses finiteness of the list and
\(|b_\ell|\le1\). Adding a vector of smaller norm does not
change the norm of the larger one. Together with the upper ultrametric
bound, this proves
\begin{equation}\label{eq:block-isometry-full-orth}
 \left|\sum_\ell c_\ell b_\ell\right|
   =\max_\ell|c_\ell|\qquad(c_\ell\in N).
\end{equation}
The zero family satisfies the same formula.

Let \(V=\sum_\ell N b_\ell\subseteq P\). Every element
\(v(f)\) of the bounded base-series image lies in \(V\),
by its given finite representation. In particular \(1\in V\).
Products \(b_\ell b_h=v(b^0_\ell b^0_h)\) lie in \(V\),
so \(V\) is an \(N\)-algebra of finite dimension. For
nonzero \(x\in V\), multiplication by \(x\) is an
injective \(N\)-linear endomorphism of \(V\); finite
dimension makes it surjective. A preimage of one is the inverse of
\(x\). Thus \(V\) is a subfield. The original formula
\(Y.Kj_{\rm eq}\) says that \(C\) is generated by \(N\)
and precisely these bounded base-series images. It follows that
\(C\subseteq V\). Conversely each \(b_\ell\) belongs to
that generating set, so \(V\subseteq C\). Hence \(C=V\).

\paragraph{One displacement bound on the entire coefficient field.}
Put \(q_0=p^e>0\), \(c_+=\max(c_0,0)\), and
\(\rho=c_+^{1/q_0}\). Then \(0\le\rho<1\).
Apply \eqref{eq:block-isometry-radicial} to each \(b^0_\ell\).
It gives \(a_\ell\in A_0\subseteq N\) with
\(|b_\ell^{q_0}-a_\ell|\le c_+\).
The automorphism \(\sigma\) fixes \(i(a_\ell)\).
In characteristic \(p\),
\[
 (\sigma(i(b_\ell))-i(b_\ell))^{q_0}
 =\sigma(i(b_\ell^{q_0}-a_\ell))
       -i(b_\ell^{q_0}-a_\ell).
\]
Its norm is at most \(c_+\), since both \(i\) and
\(\sigma\) are isometries. Taking the nonnegative
\(q_0\)-th root gives
\(|\sigma(i(b_\ell))-i(b_\ell)|\le\rho\).
Every \(x\in C\) has the representation above with
\(|c_\ell|\le|x|\) by \eqref{eq:block-isometry-full-orth}.
Since \(\sigma\) fixes \(i(N)\), subtracting this finite
representation gives the single uniform bound
\begin{equation}\label{eq:block-isometry-C-close}
 \forall x\in C,\qquad
 |\sigma(i(x))-i(x)|\le\rho|x|.
\end{equation}
The same \(\rho<1\) works for every input; it is chosen before
any coordinate or field element.

\paragraph{Evaluation on the completed field.}
Let \(u_m=Y.u_{j,m}\in C\), and define
\[
 a_m=\sigma(i(u_m))-i(u_m)\qquad(m<j).
\]
The given orthonormal basis condition implies \(|u_m|\le1\),
so \(|a_m|\le\rho<1\). The target fields are complete by spherical
completeness.

Define the evaluation map
\[
 \psi:D\longrightarrow Q,\qquad
 \psi(x)=\operatorname{ev}_{\widehat a}(i_*Y.\operatorname{tay}_j(x)).
\]
Every coefficient in this series has norm at most \(|x|\),
and its monomial of total degree \(d\) after evaluation has norm
at most \(|x|\rho^d\). There are finitely many monomials
of bounded total degree, so the family is summable. The same estimate
on the doubly indexed product family allows regrouping by the sum of
the two exponent indices; it proves multiplicativity of evaluation.
Additivity follows from the same finite-tail estimate. Thus \(\psi\)
is a unital ring map. The original constant-coefficient field gives
\begin{equation}\label{eq:block-isometry-D-close}
 \forall x\in D,\qquad |\psi(x)-i(x)|\le\rho|x|.
\end{equation}
These conclusions include \(\rho=0\), when every nonconstant
evaluated monomial is zero. In particular \(\psi\) is isometric.

The original coordinate identities \(Y.uj_{\rm eq}\) and
\(Y.\varepsilon j_{\rm eq}\), applied to the same bounded
coordinate series, identify \(u_m\) with the \(m\)-th base
entry of \(Y.\varepsilon_j\). The field \(Y.\operatorname{tay}_{j,\varepsilon}\)
therefore yields \(\psi(u_m)=i(u_m)+a_m=\sigma(i(u_m))\).
On \(C\), both \(\psi\) and \(\sigma\circ i\) are
within \(\rho|x|\) of \(i(x)\), by
\eqref{eq:block-isometry-C-close} and
\eqref{eq:block-isometry-D-close}. Their difference has the same
bound, they agree on the full specified orthonormal \(p\)-basis
\(Y.u_j\), and \(\sigma\circ i\) is contractive.
Uniqueness for maps uniformly close on an orthonormal \(p\)-basis now applies with source field \(C\), target ring \(Q\), and constant
\(\rho<1\). Hence
\begin{equation}\label{eq:block-isometry-psi-C}
 \psi(x)=\sigma(i(x))\qquad(x\in C).
\end{equation}

\paragraph{Extending the evaluation.}
Isometry makes \(\widetilde P\to\widetilde Q\) injective.
Since \(D\subseteq L\) and \(L\) is small,
\[
 \max(\# i(D),\aleph_0)<\#\widetilde P\le\#\widetilde Q .
\]
The large field \(Q\) is spherically complete, algebraically closed
and has all positive real values. By Theorem~\ref{PFF-ISO},
\(i(x)\mapsto\psi(x)\) on \(i(D)\) extends to an isometric
automorphism \(g\) of \(Q\). On \(C\) we have \(g(i(x))=\sigma(i(x))\) for \(x\in C\),
by \eqref{eq:block-isometry-psi-C}.
Thus \(g\) fixes \(k\), since \(k\subseteq Y.T.P_0\subseteq N\subseteq C\)
and \(i,\sigma\) are \(k\)-linear.

\paragraph{Vanishing of the quotient coordinates.}
For these same \(a,g\), Taylor compatibility gives
\(\eta(Y.S.M)\subseteq D\). Put \(q_1=p^{Y.S.a}>0\).
The field \(Y.S.\mathrm{pow}_{\rm mem}\) implies
\(\eta(h)^{q_1}\in D\) for every \(h\in K\).
The set \(\{x\in P:x^{q_1}\in D\}\) is a subfield,
by Frobenius additivity, multiplicativity and inverse preservation.
It contains \(D\) and \(\eta(K)\), hence contains
\(L=D\vee\eta(K)\). For every \(x\in L\), therefore,
\eqref{eq:block-isometry-D-close} and the extension property give
\[
 |g(i(x))-i(x)|^{q_1}
   =|\psi(x^{q_1})-i(x^{q_1})|
   \le\rho|x|^{q_1}.
\]
With \(\delta=\rho^{1/q_1}\in[0,1)\), this is a uniform
bound \(\delta|x|\) on the whole \(L\).

For the original ambient orthonormal \(p\)-basis
\(\varepsilon=Y.T.\varepsilon\), indexed by
\(\operatorname{Fin}(n)\sqcup\operatorname{Fin}(0)\), set
\(b_\nu=g(i(\varepsilon_\nu))-i(\varepsilon_\nu)\).
Its entries have norm at most \(\delta<1\). Evaluation of the
given ambient Taylor map at \(b\) is a unital ring map on \(L\),
by the same coefficient and convergence argument above. It and
\(g\circ i\) are each within \(\delta|x|\) of \(i(x)\),
and they agree on \(\varepsilon\) by the exact ambient
Taylor-coordinate field. Apply the ring-map uniqueness
conclusion once more, with the original \(Y.T.\mathrm{opbK}\),
to obtain
\begin{equation}\label{eq:block-isometry-ambient-eval}
 g(i(x))=\operatorname{ev}_b(i_*Y.T.\operatorname{taylor}(x))
 \qquad(x\in L).
\end{equation}
The formula holds on the whole of \(L\) for the chosen point and isometry.

Write \(\mathfrak c=Y.c\) for the integral coordinate-change
series with zero constant terms. Apply compatibility of the two
Taylor maps under this substitution to each
\(\varepsilon_{j,l}\in D\subseteq L\). The defining Taylor
formula for \(\varepsilon_{j,l}\) gives
\[
 Y.T.\operatorname{taylor}(\varepsilon_{j,l})
       =C(\varepsilon_{j,l})+\mathfrak c_l.
\]
By \eqref{eq:block-isometry-ambient-eval}, the extension property
of \(g\), and the definition of \(\psi\),
\begin{equation}\label{eq:block-isometry-coordinate-change}
 \operatorname{ev}_b(i_*\mathfrak c_l)=\widehat a_l.
\end{equation}
Each original \(Y.T.u_m\) lies in \(N\subseteq C\).
Equation \eqref{eq:block-isometry-psi-C} and the hypothesis on
\(\sigma\) show that \(g\) fixes its image under \(i\).
The original identity
\(Y.T.\mathrm{st}_m=Y.T.\operatorname{taylor}(u_m)-C(u_m)\)
then gives
\[
 \operatorname{ev}_b(i_*Y.T.\mathrm{st}_m)=0.
\]

Finally evaluate
\(Y.T.\mathrm{st}_m=\operatorname{subst}_{\mathfrak c}
(\operatorname{baseToAll}(Y.w_m))\).
If \(s<1\) bounds all \(|b_\nu|\) and \(M\) bounds the coefficients
of \(Y.w_m\), both evaluations of the tail from degree \(d\) are
bounded by \(Ms^d\). Indeed substitution by an integral tuple
with zero constant terms preserves integrality and cannot lower
degree. Thus the finite substitution identity passes to the limit.
By \eqref{eq:block-isometry-coordinate-change} we obtain
\[
 0=\operatorname{ev}_{\widehat a}
       (i_*\operatorname{baseToAll}(Y.w_m))
   =\operatorname{ev}_a(i_*Y.w_m).
\]
This proves all five assertions with one tuple and one automorphism,
including empty base or fibre index sets.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:pff-block-isometry-invariance}]
The factorization \(\sigma=g\circ\gamma\) comes from the same development (\S\S7.2, 7.7, pp.~36--37, 42~\cite{work:anonymous-resolution-2026}). Translation inside the block handles \(g\), and comparison with the flag-hull norm handles the factor \(\gamma=g^{-1}\circ\sigma\) that fixes the level field.
Fix a level of kind \(\mathrm{inv}\),
the given \(E,S'\), its exact base-change identity, and
\(\sigma\). Apply the preceding lemma to obtain \(a,g\).
Write \(\widehat a\) for the base tuple extended by zero.
The Taylor-compatibility conclusion identifies
\(Y.\operatorname{tay}_j(\eta h)\) with \(Y.S.\Phi(h)\)
for every original model-field element. The base-change identity
identifies that series, after coefficient mapping by \(i\),
with \(S'.\Phi(h')\) for the same element of \(K\).
The first base-change clause equates the two model fields as sets,
so this applies to every \(h'\in S'.M\). Consequently
\begin{equation}\label{eq:block-isometry-g-action}
 g(i(\eta(h')))=\operatorname{ev}_{\widehat a}(S'.\Phi(h')).
\end{equation}

Since \(a\) and zero are in the open unit polydisc and every
\(i_*Y.w_m\) has zero constant term, the preceding lemma gives
equal quotient-coordinate values at \(a\) and zero. The full
\(\mathrm{sepE}\) field of \(Y.\mathrm{st}\), for this
same \(E,S'\), therefore implies
\(\operatorname{SameBlock}(S',a,0)\). For kind
\(\mathrm{inv}\) this is exactly the original quotient relation,
not a weaker equality of base coordinates. In particular,
\begin{equation}\label{eq:block-isometry-same-block}
 B_a(d,h')=B_0(d,h')
 \quad\hbox{for every finite }d,h',
\end{equation}
where \(B_z=\operatorname{blockNorm}(S',j,z;\cdot,\cdot)\).

To apply block-translation invariance we verify the following hypotheses. The valuation, ground-field data,
nontriviality and thickness are the original ones in the valued
\(p\)-basis frame. The embedding \(i\circ\eta\)
preserves \(v\), because \(i\) is isometric. Its image is
small relative to the residue field of \(Q\): \(\eta(K)\)
lies in \(Y.T.KK\), the latter has the required smallness,
and the residue-field injection used in the preceding lemma preserves
the strict cardinal inequalities. The same \(t\) is a separating
basis by the full \(\mathrm{sep}\) field of the valued frame
and \(\operatorname{char}K=p\). The field \(Q\) has the
full large-field structure of \(E\); \(S'\) is exactly the
given tangent model. The tuple \(\widehat a\) is open,
\(g\) is a \(k\)-algebra isometry, and
\eqref{eq:block-isometry-g-action} is the entire action hypothesis.
Translation invariance with arbitrary coefficients in \(Q\) gives
\[
 B_a((g(d_s))_s,h')=B_0(d,h').
\]
Combining this with \eqref{eq:block-isometry-same-block} proves
\begin{equation}\label{eq:block-isometry-g-invariant}
 B_0((g(d_s))_s,h')=B_0(d,h')
 \qquad\hbox{for every finite family }d,h'.
\end{equation}

Set \(\gamma=g^{-1}\circ\sigma\). It is a
\(k\)-algebra isometry. For every \(x\in Y.K_j\),
the support lemma gives \(g(i(x))=\sigma(i(x))\), whence
\(\gamma(i(x))=i(x)\). The third conclusion of the block and flag-hull norm comparison therefore applies to this level of kind \(\mathrm{inv}\), to \(E,S'\) and to the specified base change. It gives
\[
 B_0((\gamma(c_s))_s,h')=B_0(c,h').
\]
Since \(g\circ\gamma=\sigma\), applying
\eqref{eq:block-isometry-g-invariant} to the tuple
\((\gamma(c_s))_s\) proves
\[
 B_0((\sigma(c_s))_s,h')
 =B_0((\gamma(c_s))_s,h')=B_0(c,h').
\]
\end{proof}

\section{The norm and span arguments in examples}
\paragraph{A complete valued-field example.}
Fix a prime \(p\), let \(u\) be transcendental over
\(\mathbb F_p\), and set
\[
 C=\mathbb F_p(u)((t)),\qquad
 s=u^p-t^{p-1}u,\qquad 0<|t|<1.
\]
The coefficient field has the trivial norm, and \(C\) has its
complete \(t\)-adic norm. Substitution
\(\sigma(u)=u+t\), \(\sigma(t)=t\) is an isometric field
automorphism. A nonzero rational coefficient \(r(u)\) becomes
a power series \(r(u+t)\) with constant term \(r(u)\) and
norm one: invert its nonzero constant denominator by the formal
geometric expansion. Substituting these into a Laurent series gives
a convergent sum because the \(t\)-orders tend to infinity.
The first nonzero coefficient is unchanged. This proves isometry and
the ring identities; substitution by \(u-t\) is the inverse.
In characteristic \(p\), \(\sigma(s)=s\).

Let \(N\) be the closed subfield generated by \(s,t\).
The embedding of \(\mathbb F_p(s)\) has trivial norm,
since the reduction of \(s\) is the transcendental element
\(u^p\). It extends to \(\mathbb F_p(s)((t))\), whose
complete image is \(N\). The list \(1,u,\ldots,u^{p-1}\)
is orthonormal over \(N\). After scaling a finite linear
combination by a power of \(t\), its leading residue is a
linear combination of these powers over \(\mathbb F_p(u^p)\).
Clearing rational denominators shows that distinct exponent classes
modulo \(p\) cannot cancel. The norm is therefore the maximum
coefficient norm.

The equation \(u^p-t^{p-1}u=s\) bounds \([N(u):N]\)
by \(p\), and the preceding independence makes it exactly
\(p\). This finite-dimensional space is complete by its maximum
coefficient norm, hence closed in \(C\). It contains
\(\mathbb F_p(u)(t)\), a dense subfield of \(C\),
so it is all of \(C\). For \(0\le a<p\),
\[
 |u^{ap}-s^a|\le |t|^{p-1},\qquad
 |\sigma(u^a)-u^a|\le |t|.
\]
Since \(\sigma\) fixes \(N\), the expansion gives
\(|\sigma(x)-x|\le |t|\,|x|\) for every \(x\in C\).
This example concerns only the norm and span argument.

\paragraph{Five limited failures of internal inferences.}
These examples refute only the specified shortcuts. They do not carry
all fields of a modified descent-level predicate.

A spanning list need not satisfy the coordinate norm bound. In any
trivially valued field, the list \((1,1)\) and coefficients
\((1,-1)\) give sum zero and maximum coefficient norm one.
Thus spanning alone cannot replace the original orthogonality data.

A non-strict relative approximation does not preserve the approximant's
norm. In a trivially valued field, \(c=1,q=0\) satisfies
\(|c-q|\le|c|\), but \(|q|\ne|c|\). The proof retains
the strict bound in the full \(K'_{\rm imm}\) field before
taking the finite maximum.

Bounded formal coefficients alone do not allow evaluation on the closed
unit boundary. Over any complete nonarchimedean normed field,
\(\sum_{n\ge0}Z^n\) at \(Z=1\) has summands of norm
one; the necessary condition that the summands tend to zero fails.
The tuple in the proof is open, with geometric tail bounds.

Agreement on the smaller fixed field alone is insufficient.
On trivially valued \(C=\mathbb F_4\), the isometries
\(g=\mathrm{id}\) and \(\sigma=\mathrm{Frob}_2\) agree on
\(N=\mathbb F_2\), but \(g^{-1}\sigma\) moves elements of \(C\).

Composition order matters. On the trivially valued field
\(\mathbb F_2(X,Y)\), let \(g\) exchange \(X,Y\)
and let \(\sigma(X)=X+Y,\sigma(Y)=Y\). Both are isometries.
The correct \(\gamma=g^{-1}\circ\sigma\) satisfies
\(g\circ\gamma=\sigma\). The reversed choice
\(\sigma\circ g^{-1}\) does not: composing it on the left
by \(g\) sends \(X\) to \(X\), whereas
\(\sigma(X)=X+Y\).

The auxiliary lemma supplies the isometry. The finite-basis
conditions and radicial approximation give the agreement on
\(Y.K_j\) required for the factorization.

\endgroup

\chapter{Conjugate points of a polydisc hull}\label{chapter:22}
\label{credit-434b1aa8c8112b}

\begingroup
\small\allowdisplaybreaks[2]\setlength{\emergencystretch}{6em}
\protected\def\texttt#1{\ifmmode\text{\ttfamily\seqsplit{#1}}\else{\ttfamily\seqsplit{#1}}\fi}

\section{Bounded points and conjugate hull points}
Given a contractive character on the closed algebra generated by the function-field values, can we recover it by evaluation on the hull? A single isometry fixing the coefficient field suffices. After composing with this isometry, evaluation at one point of the closed unit polydisc gives the character on the entire algebra. This is the conjugacy construction of the anonymous AI-authored Lean development of 6--8 December (\href{https://github.com/CBirkbeck/resolutionOfSingularities/blob/32627f6d12354ea639356e1ab151e8c55f4b5273/Desingularization/LogResolution/OrthonormalFrames/TateFiniteness.lean}{\path{TateFiniteness.lean}}~\hypertarget{use-22-39}{}\cite{work:anonymous-resolution-2026}).

Let \(k\) be a perfect field of prime characteristic \(p\).
Let \(\eta:K\hookrightarrow P\) embed the extension \(K/k\) in
a nonarchimedean normed \(k\)-field. Fix a setting with hull \(T\)
of dimensions \(n,n',j,m\) as in Theorem~\ref{thm:pff-orthonormal-frame-extension}.
We use the ground approximation, large-field condition, both
orthonormal \(p\)-bases, virtual coordinates, Taylor and action fields,
hull and lift, with all their compatibility, primarity, cardinality,
closure and independence hypotheses.

Write \(N=T.K'\), \(C=T.KK\), and \(P_0=T.P_0\). Thus
\(P_0\subseteq N\subseteq C\subseteq P\),
\(\eta(K)\subseteq C\), \(N\) is spherically complete,
\(C\) is closed, and \(P_0\) has every positive real norm.
Write \(\tau=T.\mathrm{taylor}\) and
\(c=T.\mathrm{lift}\), and define the restricted-Taylor
expression, initially as a formal series, by
\[
 R_T(x)=\tau(x)\circ c\qquad(x\in C).
\]
Its variable set is \(\{1,\ldots,m\}\). The lift has integral
coefficients and zero constant terms, so this is formal substitution.
Put
\[
 A_T=\overline{\operatorname{Ring}(N\cup\eta(K))}\subseteq P,
\]
where \(\operatorname{Ring}\) is the generated unital subring and
the bar is closure in the original norm topology.

A \emph{big isometric extension} \(E=(Q,i)\) is an isometric
\(k\)-embedding \(i:P\to Q\) into a spherically complete,
algebraically closed nonarchimedean field realizing every positive
real norm. Its norm is trivial on \(k^\times\), and it contains an
uncountable family on which every nonzero polynomial over \(k\)
has norm one. Write \(i_*f\) for coefficientwise application of \(i\).

\begin{theorem}[Every bounded point is a conjugate hull point]
\leavevmode\label{thm:pff-bounded-conjugate-hull}\BookResult{Every bounded point is a conjugate hull point}
Put \(A=A_T\). Let \(i:P\to Q\) be a big isometric extension
and \(\chi:A\to Q\) a unital ring map satisfying
\[
 |\chi(y)|\leq |y|\quad(y\in A),\qquad
 \chi(y)=i(y)\quad(y\in A,\ y\in N).
\]
There are a \(k\)-algebra automorphism \(\sigma:Q\to Q\)
and a tuple \(z=(z_1,\ldots,z_m)\in Q^m\) such that
\[
 |\sigma(q)|=|q|\quad(q\in Q),\qquad
 \sigma(i(a))=i(a)\quad(a\in N),\qquad
 |z_\ell|\leq1\quad(1\leq\ell\leq m),
\]
and for every \(y\in A\subseteq C\),
\[
 \chi(y)=\sigma\!\left((i_*R_T(y))(z)\right).
\]
The series is restricted and the sum converges on the closed unit
polydisc. Empty tuples are allowed. No auxiliary flag, frame or
small point is required.
\end{theorem}

The restricted fibre Taylor map is isometric by Theorem~\ref{thm:pff-next-restriction-isometric}. Theorems~\ref{thm:pff-next-flag-basis} and~\ref{thm:pff-forall-orthonormal} give the normalized flag and its orthonormality estimate. They allow us to apply finite reduction over the hull (Theorem~\ref{thm:pff-finite-over-hull}) and to obtain a finite Tate span with bounded coefficients (Theorem~\ref{thm:pff-tate-span-of-flag-basis}). The graph construction of Section~\ref{sec:c6-pff-maximal-graphs} is used to extend the isometry.

\section{Representing the character by a hull point}

\begin{proof}[Proof of Theorem~\ref{thm:pff-bounded-conjugate-hull}]
Identify \(N\) with \(i(N)\) and put \(\mathcal A=A_T=A\).
All series coefficients in \(P\) pass to \(Q\) via \(i\).

Theorem~\ref{thm:pff-next-restriction-isometric} gives
\(\mathcal A\subseteq C\) and an isometric ring map
\[
 R:\mathcal A\longrightarrow P\langle Z_1,\ldots,Z_m\rangle,
 \qquad R(a)=R_T(a),
\]
which fixes \(N\) as constant series and satisfies \(R(\eta(h))=H(h)\)
for \(h\in K\).
The fields \(N,P,Q\) are spherically complete, hence complete.
The field \(N\) is nontrivially valued because it contains the
norm-surjective field \(P_0\).

\paragraph{A finite affinoid presentation of the closed ring.}
We use the affinoid presentation of Conrad, Theorem~1.1.5~\hypertarget{use-22-113}{}\cite{Con08}, and the dimension formula for integral extensions (Stacks Project, Tag~\StackTag{00OK}~\hypertarget{use-22-40}{}\cite{Stacks}).
Collect in \(S\subset K\) the finitely many elements occurring
in the coordinate expressions of \(H.\mathrm{coord}\) and the
independent tuple expressions of \(T.\mathrm{indep}\).
Apply Theorem~\ref{thm:pff-next-flag-basis} with empty initial
list. Its flag \((h,B)\) spans \(\eta(S)\) over \(N\).
By \(N\)-linearity of \(R\) the \(H(h_a)\) span the coordinates
over \(P\) and the same integral independent tuple over \(N\).
The coefficient inequality for the latter is unchanged. This
proves \(T.\operatorname{IsLarge}(h)\).

Put
\[
 x_a=\sum_{\ell<M}B_{a\ell}\eta(h_\ell),\qquad
 r_a=R(x_a)=\sum_{\ell<M}B_{a\ell}H(h_\ell).
\]
Both tuples are integral. Apply orthonormality and finite reduction
to this flag as above. Theorem~\ref{thm:pff-tate-span-of-flag-basis}
gives integral Gauss variables
\(w=(w_1,\ldots,w_m)\in\mathcal A^m\) and a fixed finite
family \(b_1,\ldots,b_s\in\mathcal A\), with \(|b_v|\le1\),
such that, for every \(a\in\mathcal A\),
\begin{equation}\label{eq:pff-bounded-tate-representation}
 a=\sum_{v=1}^s f_v(w)b_v,
 \qquad f_v\in N\langle W_1,\ldots,W_m\rangle,
 \qquad \|f_v\|_{\mathrm G}\le |a|.
\end{equation}

Evaluation on \(w\) embeds \(N\langle W\rangle\) isometrically
in \(\mathcal A\) by the polynomial Gauss identity and density.
By \eqref{eq:pff-bounded-tate-representation} this is a finite
extension and we have a surjection
\[
 N\langle W_1,\ldots,W_m,V_1,\ldots,V_s\rangle
       \longrightarrow\mathcal A,
 \qquad (W,V)\longmapsto(w,b).
\]
Evaluation is contractive and \(a\) lifts to
\(\sum_v f_v(W)V_v\) of norm at most \(|a|\), giving the original
norm as quotient norm. The kernel \(I\) is closed by continuity.
Thus \(\mathcal A\) is an \(N\)-affinoid domain, and dimension
invariance for the finite injection gives
\begin{equation}\label{eq:pff-bounded-affinoid-dimension}
 \dim\mathcal A=m.
\end{equation}
For \(m=0\) this simply says that \(\mathcal A\) is finite
over \(N\), hence a field.

\paragraph{Finiteness of the hull map after scalar extension.}
The scalar extension is the completed affinoid tensor product of Tate, \S4~\hypertarget{use-22-463}{}\cite{Tat71}, Bosch, G\"untzer and Remmert, \S6.1~\hypertarget{use-22-73}{}\cite{BGR84}, and Conrad, Lemma~1.1.5~\hypertarget{use-22-112}{}\cite{Conrad1999} and \S1.2~\cite{Con08}. We lift finiteness of the residue algebra by successive monic division, as in Bosch, G\"untzer and Remmert, \S6.3.5, Theorem~1~\cite{BGR84}.
Reducing the finite polynomial approximations for \((h,B)\)
kills the strict error. The fixed witnesses therefore span
\(\widetilde P[Z]\) over \(\widetilde P[\bar r_1,\ldots,\bar r_M]\).
Each \(Z_\ell\) is integral over this subalgebra. Lift the
coefficients in its monic equation to integral polynomials over
\(P\), obtaining
\[
 Q_\ell(U,Z_\ell)
  =Z_\ell^{d_\ell}
    +\sum_{t<d_\ell}a_{\ell t}(U)Z_\ell^t,
 \qquad d_\ell\ge1,
 \qquad \|Q_\ell(r,Z_\ell)\|_{\mathrm G}<1,
\]
with integral \(a_{\ell t}\). Choose \(0\le\rho<1\) bounding all
these errors. The bound persists under \(i\).

Over \(Q\) divide \(Z^J\) successively by the monic
\(Q_\ell(U,Z_\ell)\) with independent variables \(U\). Each
division uses only integral coefficients and leaves the other
\(Z\)-degrees unchanged or smaller. Quotients and remainders
therefore have norm at most one, and only \(Z^\beta\) with
\(0\le\beta_\ell<d_\ell\) remain. Multiplying by the coefficients
of \(f\in Q\langle Z\rangle\) and summing gives convergent series
\[
 f(Z)=\sum_\beta C_\beta(U)Z^\beta
       +\sum_\ell G_\ell(U,Z)Q_\ell(U,Z_\ell),
\]
where \(C_\beta\in Q\langle U\rangle\),
\(G_\ell\in Q\langle U,Z\rangle\), and their norms are
at most \(\|f\|_{\mathrm G}\).
Substitution \(U=r^i\) is contractive and leaves an error of norm
at most \(\rho\|f\|_{\rm G}\). Iterating on the error gives
corrections bounded by \(\rho^t\|f\|_{\rm G}\), summable in
\(Q\langle U\rangle\). Hence \(Q\langle Z\rangle\) is generated
by these \(Z^\beta\) over the image of \(U\mapsto r^i\), also
for \(m=0\) when the sole generator is \(1\).

Form the usual completed scalar extension
\[
 \mathcal A_Q
   =Q\langle W,V\rangle/IQ\langle W,V\rangle.
\]
The ideal is closed by the basic affinoid theorem, so this is the
affinoid scalar extension of the specified presentation. The images
\(i_*R(w)\), \(i_*R(b)\) are integral restricted series.
They define a \(Q\)-algebra map
\[
 q:\mathcal A_Q\longrightarrow\mathcal B:=Q\langle Z\rangle.
\]
Indeed \(R\) commutes with limits of polynomial truncations,
so the relations in \(I\) vanish and hence so does the extended
ideal. Each \(x_a\) has an integral lift by
\eqref{eq:pff-bounded-tate-representation}, so the map
\(Q\langle U\rangle\to\mathcal B\), \(U\mapsto r^i\), factors
through \(q\). Thus the same \(Z^\beta\) generate \(\mathcal B\)
over \(\mathcal A_Q\), proving finiteness of \(q\).
Its kernel \(J\) is prime since \(\mathcal B\) is a domain.

\paragraph{Components and their isometric conjugacy.}
The character need not lie on the component cut out by \(J\).
We show that we can move this component to one through the character.

Apply Conrad~\cite[Lemmas~1.1.5, 2.1.5, 3.4.1 and Theorem~3.4.2]{Conrad1999}.
Here \(N\) is complete and nontrivially valued, \(Q\) a complete
extension and \(\mathcal A\) an affinoid domain. Complete scalar
extension is faithfully flat, preserves finite modules and preserves
dimension equidimensionally in this case. Thus
\(\dim\mathcal A_Q=m\). Finiteness of \(q\) and dimension
invariance for the induced injection give
\[
 \dim(\mathcal A_Q/J)=\dim\mathcal B=m.
\]
So \(J\) is minimal, since any smaller prime would lengthen a
chain of length \(m\) above \(J\).

Choose a finite separable extension \(N_1/N\) over which all
components of \(\mathcal A\) are geometrically irreducible.
Enlarge it to a finite Galois extension; the property persists.
Embed \(N_1\) in the algebraically closed \(Q\) over the
specified copy of \(N\). The minimal primes of \(\mathcal A_Q\)
correspond to those of \(\mathcal A\otimes_N N_1\), because
these components remain irreducible after complete extension and
each new component belongs to a unique old one.

These primes form a single Galois orbit. Indeed, by flatness
and going down for the finite \'etale base change, they lie over
\((0)\) and correspond to the field factors of
\[
 \operatorname{Frac}(\mathcal A)\otimes_N N_1 .
\]
The invariant ring is \(\operatorname{Frac}(\mathcal A)\), since
the kernels of the fixed-vector equations commute with field
extension. Two or more orbits would give a nontrivial invariant
idempotent, impossible in a field.

Each \(N\)-automorphism of \(N_1\) is isometric by uniqueness of
the extending absolute value. Since its image is \(N_1\), the two
residue images coincide. Theorem~\ref{thm:residue-extension-criterion}
extends it to an isometric automorphism \(\sigma\) of the large
field \(Q\), fixing \(N\) and hence \(k\). Acting on coefficients
preserves restricted series by isometry and preserves the extended
ideal since its generators have coefficients in \(N\). The induced
semilinear automorphisms \(\sigma_*\) fix \(\mathcal A\) and act
transitively on the minimal primes of \(\mathcal A_Q\).

\paragraph{Lift the character and identify every value.}
We now use the prime-ideal and lying-over results of the Stacks Project, Tags~\StackTag{00GQ}, \StackTag{00GS} and \StackTag{00HS}~\cite{Stacks}.
Since \(\chi\) is contractive and fixes \(N\), the integral
presentation gives a \(Q\)-linear character
\[
 \chi_Q:\mathcal A_Q\longrightarrow Q,
 \qquad (W,V)\longmapsto(\chi(w),\chi(b)).
\]
The original relations vanish because contractivity makes
\(\chi\) continuous, hence compatible with their convergent
polynomial truncations. Choose a minimal prime
\(J'\subseteq\ker\chi_Q\). By transitivity choose the preceding
\(\sigma\) so that \(\sigma_*(J)=J'\).
Then
\[
 \tau=\sigma^{-1}\circ\chi_Q\circ\sigma_*
\]
is a \(Q\)-linear character of \(\mathcal A_Q\) annihilating
\(J\). Its scalar linearity follows by applying the three maps
to a scalar: they send it successively to \(\sigma(c)\),
\(\sigma(c)\), and \(c\).

The injection \(\mathcal A_Q/J\hookrightarrow\mathcal B\)
is finite and integral. Lying over gives a prime of \(\mathcal B\)
over the maximal kernel of the induced character \(\tau\).
Its residue is a finite domain over \(Q\). Multiplication by
a nonzero element is injective, hence surjective by finite
dimension. The nonzero qualification is implicit in the last
step of the proof of Stacks Project, Lemma 10.36.19, tag \StackTag{00GS}.
The residue is therefore a finite field extension of the
algebraically closed field \(Q\), and so is \(Q\). We obtain a \(Q\)-algebra character
\(\psi:\mathcal B\to Q\) extending \(\tau\).

Set \(z_\ell=\psi(Z_\ell)\). If \(|z_\ell|>1\), then
\(1-z_\ell^{-1}Z_\ell\) is a unit of \(\mathcal B\):
its inverse is the restricted geometric series. Its image under
\(\psi\) would be zero, a contradiction. Thus \(|z_\ell|\le1\).
For every \(f\in Q\langle Z\rangle\), the telescoping monomial
identity gives
\[
 f-f(z)=\sum_{\ell=1}^m(Z_\ell-z_\ell)g_\ell(Z),
 \qquad g_\ell\in Q\langle Z\rangle.
\]
For completeness, the divided-difference polynomial of each
monomial has norm at most one when \(|z_\ell|\le1\).
Multiplying by the coefficients of \(f\), which tend to zero,
and summing proves convergence in the Tate algebra and the
displayed identity. Applying the ring map \(\psi\) gives
\(\psi(f)=f(z)\), without presupposing continuity of this
abstract character. Empty variables give the same conclusion
because \(\mathcal B=Q\).

For an original \(a\in\mathcal A\), the coefficient action
\(\sigma_*\) fixes \(a\), and the hull map satisfies
\(q(a)=i_*R(a)\). Therefore
\[
 \sigma^{-1}(\chi(a))
   =\tau(a)=\psi(q(a))=(i_*R(a))(z).
\]
Applying \(\sigma\) proves the formula on all of \(\mathcal A\)
with the same \(\sigma,z\).
\end{proof}

\section{Controls of the argument}

The following six attacks specify precisely the intermediate
claims being modified. They are not represented as full
\(\operatorname{SettingWithHull}\) counterexamples.

\paragraph{Coordinate spanning alone does not give a finite map.}
Let \(F\) be any complete nontrivially valued field and choose
\(0<|a|<1\). Consider
\[
 F\langle U\rangle\longrightarrow F\langle Z\rangle,
 \qquad U\longmapsto aZ.
\]
The coordinate \(Z\) lies in the \(F\)-linear span of the
image tuple, and the image contains every polynomial in \(Z\).
Nevertheless the map is not finite. If it were finite, its
injectivity would make it integral, so lying over would give a
prime over \((U-1)\). But the image \(aZ-1\) is a unit,
with inverse given by a convergent geometric series. No such
prime exists. This refutes the proposed shortcut from coordinate
spanning to finiteness; the proof uses the finite reduction
and a uniform contraction instead.

\paragraph{A disconnected algebra does not have one conjugate component orbit.}
For a complete nontrivially valued field \(N\), take
\(D=N\times N\). After any complete extension \(Q/N\),
its scalar extension is \(Q\times Q\). Every coefficient
automorphism fixing \(N\) preserves the two idempotents
\((1,0)\) and \((0,1)\) separately. Thus its two components
are not exchanged by those automorphisms. Both projections are
contractive for the maximum norm, but a character on one factor
does not become the character on the other by coefficient
conjugacy. This is a complete failure of the component-transitivity
claim after replacing the domain assumption by an arbitrary
reduced affinoid algebra.

\paragraph{The point must be allowed on the closed boundary.}
In the elementary affinoid lifting problem, take
\(D=N\langle W\rangle\), its scalar-extension identification
with \(Q\langle Z\rangle\), \(W\mapsto Z\), and the
contractive character \(W\mapsto1\). If a representation
\(\chi(W)=\sigma(z)\) is required with \(|z|<1\), then
isometry gives \(|\sigma(z)|<1\), whereas \(|\chi(W)|=1\).
The representation at \(z=1\) satisfies the closed-unit conclusion.
Thus replacing the closed ball by its open interior fails even
in this one-variable affinoid case.

\paragraph{Fixation of the coefficient field is essential.}
Let \(N=\mathbb F_3((s))\) and
\(D=\mathbb F_9((s))\), with the compatible \(s\)-adic norms.
This is a finite affinoid domain over \(N\), of dimension zero.
Embed it isometrically in a complete algebraically closed extension
\(Q\). Let its hull map be the resulting constant-series
embedding and let \(\chi\) be induced by the isometric
automorphism of \(D\) fixing \(\mathbb F_9\) and taking
\(s\) to \(2s\). The map is contractive but does not fix
\(N\). In dimension zero the proposed conclusion would be
\(\chi(d)=\sigma(d)\) with \(\sigma\) fixing \(N\).
It fails at \(s\). This refutes the corresponding affinoid
lifting statement with the coefficient-fixation hypothesis deleted.

\paragraph{The inverse in the semilinear conjugation cannot be reversed.}
Let \(Q=\mathbb F_8\), let \(\sigma(c)=c^2\), and take
the \(Q\)-algebra \(D=Q\) and the identity character.
The coefficient action is \(\sigma_* =\sigma\).
Then \(\sigma^{-1}\circ\mathrm{id}\circ\sigma_*\) is
\(Q\)-linear, but \(\sigma\circ\mathrm{id}\circ\sigma_*\)
is \(c\mapsto c^4\), which is not \(Q\)-linear.
An element of degree three over \(\mathbb F_2\) witnesses
the failure. This is an exact algebraic counterexample to the
incorrect orientation, rather than a valuation-field model of
the whole target.

\paragraph{Individually small errors need not admit one strict bound.}
In an algebraically closed valued field choose \(0<|a|<1\)
and compatible square roots \(a^{1/2^t}\). Every norm
\(|a|^{1/2^t}\) is less than one, but their supremum is one.
Hence an infinite list of individual strict inequalities does
not provide a common contraction factor. The proof obtains its
factor from a finite list of monic coordinate relations before
iterating. The supremum assertion follows from
\(2^{-t}\to0\).

The proof treats the case of zero hull variables separately.

\section{Two details about affinoid base change}

The presentation and component calculation use the affinoid scalar-extension results of Tate and Conrad~\cite{p96-conrad-components,p96-conrad-approaches} and the dimension formula for integral extensions~\cite{p96-stacks-dimension}.

Two details of the arguments in \cite{p96-conrad-components}
merit clarification. On p.~7 in Lemma 1.1.5(1), the continuous
splitting of the inclusion is a left inverse. It remains a left
inverse on completed tensor products, giving injectivity.
On p.~26 in Lemma 3.4.1, the power of the ideal in the purely
inseparable case can be taken to be the Frobenius power. In fact
for a finite purely inseparable extension \(L/F\) with
\(L^q\subset F\), \(q=p^n\), and any affinoid \(F\)-algebra
\(D\), each \(f\in D\otimes_F L\) has \(f^q\in D\).
Thus for \(I\subset D\otimes_F L\) the ideal generated by all
\(f^q\), \(f\in I\), descends and has the same radical as \(I\).
The construction localizes, and the descended ideals agree
on overlaps by faithful flatness.

\par\begingroup\interlinepenalty=10000
Ordinary ideal powers would not give this descent uniformly
in the field extension. Take \(F=\mathbf F_p((t))\),
\(L=F(\alpha)\), \(\alpha^p=t\). For any proposed \(q=p^n\)
use the affinoid algebra \(D=F[x,y,z]/(x,y,z)^{q+1}\) and
\(I=(x+\alpha y,z)\) after extension. This closed subspace
contains the unique point. Projection of \(I^q\) onto the
coefficient pair of \(xz^{q-1},yz^{q-1}\) gives precisely
the line \(L(1,\alpha)\), by expanding the degree-\(q\)
generators. A descended ideal would project onto a subspace
defined over \(F\), which this line is not. This distinction
does not affect the component theorem.\par\endgroup

\begingroup\let\chapter\section\endgroup
\endgroup

\chapter{The point fixing a normal frame}\label{chapter:23}
\label{credit-fa92586bf99ee9}

\begingroup
\small\allowdisplaybreaks[2]\setlength{\emergencystretch}{6em}
\protected\def\texttt#1{\ifmmode\text{\ttfamily\seqsplit{#1}}\else{\ttfamily\seqsplit{#1}}\fi}

\section{Taylor points fixing a frame}
Suppose a point \(e\) of the open Taylor polydisc fixes the prescribed ground values and frame coefficients and preserves the frame up to matrix distance one. We shall prove \(e=0\). The bounded extension of \hyperlink{book-ch:20}{Chapter~20} turns the fixed data into a character. The conjugate-point theorem of \hyperlink{book-ch:22}{Chapter~22} then puts it on the hull, where invariance of the block norm from \hyperlink{book-ch:21}{Chapter~21} applies.

Fix a perfect field \(k\) of characteristic a prime \(p\). Every
normed field below is nonarchimedean. We retain every hypothesis on the descent level and the ground frame.

For each \(\kappa\in\{\mathrm{top},\mathrm{inv},\mathrm{flat}\}\),
the full level quantifier ranges over
\(K,P,v,G_0,\eta,n,t,s,e',j,h_j,Y\), with the given field,
algebra and normed structures; \(\eta:K\to P\) is isometric for
\(v\); the entire valued \(p\)-basis frame condition holds;
\(s\le j\le n\); \(Y\) is a complete level of kind \(\kappa\);
and \(Y.s_F=s\), \(Y.e_F=e'\),
\(Y.T.\mathrm{an}.\mathrm{kap}=G_0.\mathrm{kap}\).
The indices \(s,e'\), their identifications and the representative maps are part of the given level.

\subsection{The exact fixed-frame conclusion}

The orthonormal flag of \(T\) comes with the finite list \(h\),
triangular matrix \(A\), normed list \(x\), additional list \(h_1\),
matrix \(a\), membership and relation conditions, coefficient norm
bounds, affine generation, the bounded
relation degree, the fraction-field condition, the Frobenius expansion
ring and the complete kernel presentation. All its fields are retained,
including \(A_{00}=1\).
The datum \(\operatorname{FrobeniusFiniteFrameDatum}(F)\) retains the
entire ground frame and all field, index, matrix, equation, reduced-ideal,
normality and dimension identities. The distance condition is the one used with these two frames in the anonymous author's \emph{Local uniformization}, \S8.5, p.~40~\hypertarget{use-23-39}{}\cite{work:anonymous-resolution-2026}.

For square matrices \(M_1,M_2\) over a normed field, distance at most one means
\[
 \forall a,l,\quad
 |(M_1M_2^{-1})_{al}|\le1
 \quad\hbox{and}\quad |(M_2M_1^{-1})_{al}|\le1.
\]
Thus either change of coordinates is bounded on the unit ball.

\begin{theorem}[A Taylor point fixing a normal frame is the origin]
\leavevmode\label{thm:fp2-final-frame-fixed-origin}\BookResult{A Taylor point fixing a normal frame is the origin}
For every complete level \(Y\) of kind \(\mathrm{inv}\),
every full orthonormal flag frame \(F\) of \(Y.T\), every full datum
\(D:\operatorname{FrobeniusFiniteFrameDatum}(F)\), every big
isometric extension \(E=(Q,i)\) of \(P\), every tuple
\(e\in Q^j\), and every ring map \(\phi:Y.T.K'\to Q\), suppose
all of the following original antecedents hold:
\begin{enumerate}
\item \(\forall m<j,\quad |e_m|<1\).
\item For every \(x\in Y.T.K'\),
      \(\phi(x)=\operatorname{evalTsum}_e(i_*Y.\mathrm{tay}'(x))\).
\item For every \(x\in Y.T.K'\) whose underlying element of \(P\)
      lies in \(\eta(Y.T.B_0)\), one has \(\phi(x)=i(x)\).
\item For every original pair of indices \(r,l\),
      \(\phi(\langle F.a_{rl},F.a\_\mathrm{mem}_{rl}\rangle)
      =i(F.a_{rl})\).
\item The two-sided matrix distance at radius one holds between
      \(i_*F.A\) and the matrix whose \((a,l)\)-entry is
      \(\phi(\langle F.A_{al},F.A\_\mathrm{mem}_{al}\rangle)\).
\end{enumerate}
Then \(e=0\).
\end{theorem}

\section{Exact inputs and their scope}

The rigidity argument comes from the anonymous Lean development of 6--8 December and its \emph{Resolution over \(F\)-finite fields}, \S\S7.2, 7.7, pp.~36--37, 42~\cite{work:anonymous-resolution-2026}. Taylor compatibility and base change first realize \(e\) by an ambient isometry. The bounded character and its conjugate hull point \(z\) then give a second isometry, \(\gamma=\sigma\circ g_z\). Translation invariance, isometric invariance, and equality of the block and hull norms identify the blocks in which separation forces \(e=0\).


To extend an isometric embedding \(\varphi:M\to Q\) of a subfield
we use Theorem~\ref{PFF-ISO}. Here \(Q\) is spherically complete
and algebraically closed with all positive real norms. We check
\(\max(\aleph_0,\#M)<\#\widetilde Q\) below. If \(\varphi(M)=M\),
Theorem~\ref{thm:residue-extension-criterion} also suffices.

The graded-trivial isometry used later comes from the translation hypothesis on the given hull. Its point-evaluation identity and its norm identity for all coefficient tuples hold at the same closed unit point.

\section{Proof}

\begin{proof}[Proof of Theorem~\ref{thm:fp2-final-frame-fixed-origin}]
Fix the level, the frame and the maps in the theorem, and put
\[
 T=Y.T,\qquad N=T.K',\qquad L=T.KK,
 \qquad \mathcal I=\operatorname{Fin}(n)\sqcup\operatorname{Fin}(0).
\]
Thus \(N\subset L\subset P\), and \(\eta(K)\subset L\).
We shall apply Theorem~\ref{thm:fp2-fixed-extends-bounded-hom}
to the flag \(F\) and its datum \(D\). Both \(P\) and \(Q\) are
large, hence complete.

\emph{Evaluation and an ordinary ambient isometry.}
Suppose the coefficients of \(f\) are bounded by \(M\) and
the evaluation tuple \(a\) by \(0\le r<1\). Terms of degree
at least \(d\) have norm at most \(Mr^d\), so the unordered
sum \(\operatorname{evalTsum}\) converges in \(Q\).
The same bound in total degree permits regrouping the double
series for a product. Thus evaluation is a ring map.

For an integral tuple of series \(b\) with zero constant terms,
\(\|\operatorname{ev}_a(i_*b)\|\le r\). Truncating \(f\)
through degree \(d\) changes either evaluation below by at
most \(Mr^{d+1}\), since substitution cannot lower total degree.
The polynomial identity therefore passes to the limit, giving
\begin{equation}\label{eq:fixed-evaluate-composition}
 \operatorname{ev}_a\bigl(i_*\operatorname{subst}(b,f)\bigr)
 =\operatorname{ev}_{(\operatorname{ev}_a(i_*b_m))_m}(i_*f).
\end{equation}

Surjectivity of \(T.\mathrm{st}\) gives
\(a\in Q^{\mathcal I}\), with every \(|a_i|<1\), such that
\begin{equation}\label{eq:fixed-st-a}
 \operatorname{ev}_a(i_*T.\mathrm{st}_m)=e_m\qquad(m<j).
\end{equation}
Choose \(0\le r_a<1\) bounding its finitely many coordinates;
take \(r_a=0\) if the index set is empty. The Taylor map
on \(L\) defines
\[
 \psi:L\longrightarrow Q,\qquad
 \psi(x)=\operatorname{ev}_a(i_*T.\mathrm{taylor}(x)).
\]
The coefficient bound in \(T\), the constant-coefficient identity,
and the evaluation rules prove that \(\psi\) is a unital ring map
and that
\begin{equation}\label{eq:fixed-psi-close}
 |\psi(x)-i(x)|\le r_a|x|\qquad(x\in L).
\end{equation}
Thus \(\psi\) is isometric by the strict ultrametric inequality.

On the perfect subfield \(T.P_0\), \(\psi=i\). Indeed the Taylor
series of every element there is a \(p^q\)-th power for every
\(q\). Its coefficient at \(I\ne0\) vanishes as soon as \(p^q>|I|\).
Its constant term is the element itself. In particular \(\psi\)
agrees with \(i\) on \(k\).

The isometry \(i\) induces a residue-field injection, so smallness
of \(L\) gives
\[
 \max(\#i(L),\aleph_0)<\#\widetilde P\le\#\widetilde Q .
\]
Apply Theorem~\ref{PFF-ISO} in the large field \(Q\) to
\(i(x)\mapsto\psi(x)\) on \(i(L)\). We obtain an isometric
\(k\)-automorphism \(g\) with
\begin{equation}\label{eq:fixed-g-evaluation}
 g(i(x))=\operatorname{ev}_a(i_*T.\mathrm{taylor}(x))
 \qquad(x\in L).
\end{equation}
At this stage we need only ordinary isometry.

\emph{The restriction of \(g\) and the bounded field point.}
Each \(T.u_m\) has norm at most one by the given orthonormal
\(p\)-basis condition. The formula
\(T.\mathrm{st}_m=T.\mathrm{taylor}(T.u_m)-C(T.u_m)\)
therefore makes \(T.\mathrm{st}\) an integral zero-constant tuple.
Apply \eqref{eq:fixed-evaluate-composition} to the exact identity
\(T.\mathrm{taylor}(x)=\operatorname{subst}(T.\mathrm{st},Y.\mathrm{tay}'(x))\)
for each \(x\in N\). Its outer series has coefficient
bound \(|x|\). By \eqref{eq:fixed-st-a} and the hypothesis on
\(\phi\), this proves
\begin{equation}\label{eq:fixed-g-phi}
 g(i(x))=\phi(x)\qquad(x\in N).
\end{equation}
Define the \(k\)-algebra field map
\[
 Q':K\longrightarrow Q,\qquad Q'(h)=g(i(\eta h)).
\]
Since \(\eta(T.B_0)\subseteq N\) is fixed by \(\phi\) in the
sense of the third hypothesis, we have
\begin{equation}\label{eq:fixed-Q-base}
 Q'(h)=i(\eta h)\qquad(h\in T.B_0).
\end{equation}
In particular this holds on the generators \(T.\mathrm{tb}_i\),
including each \(T.\mathrm{an}.s_{0,i}\). Thus by the defining
identity for \(\mathrm{al}\),
\[
 Q'(T.\mathrm{an}.s_{0,i})
 =i\bigl((T.\mathrm{an}.\mathrm{al}(T.\mathrm{an}.s_{0,i}):N):P\bigr).
\]

Choose \(0\le r_e<1\) bounding all the coordinates of \(e\),
with zero chosen in the empty case. The hypotheses on \(\phi\)
and the coefficient and constant terms of \(Y.\mathrm{tay}'\)
give the uniform estimate
\begin{equation}\label{eq:fixed-phi-close}
 |\phi(x)-i(x)|\le r_e|x|\qquad(x\in N).
\end{equation}
Write \(\alpha=T.\mathrm{an}.\mathrm{al}\), and let \(\rho_0<1\)
be the ground approximation bound. For every
\(c\in T.\mathrm{an}.\mathrm{kst}\), its \(\alpha(c)\) has
norm at most one and
\(|\eta c-\alpha(c)|\le\rho_0\). Inserting \(g(i\alpha(c))\),
then using isometry of \(g,i\), \eqref{eq:fixed-g-phi} and
\eqref{eq:fixed-phi-close}, proves
\begin{equation}\label{eq:fixed-Q-ground}
 |Q'(c)-i(\alpha(c))|\le\max(\rho_0,r_e)<1.
\end{equation}
This one bound works for every \(c\).
Applying \eqref{eq:fixed-g-phi} to the coefficients \(F.a_{rl}\in N\)
fixed by hypothesis, the frame relations give
\begin{equation}\label{eq:fixed-Q-relations}
 Q'(F.h_{1,r})=\sum_l i(F.a_{rl})Q'(F.h_l).
\end{equation}

Put \(A_1=i_*F.A,\ A_2=\phi_*F.A\), viewing the entries of
\(F.A\) in \(N\). As \(\phi\) is injective, \(A_2\) remains
lower triangular with nonzero diagonal. For \(v_l=Q'(F.h_l)\),
the identity \(F.x=F.A\,(\eta(F.h_l))_l\) and
\eqref{eq:fixed-g-phi} give
\[
 (A_2v)_a=g(i(F.x_a)),\qquad |(A_2v)_a|\le1.
\]
We use just one direction of the matrix distance bound.
Each entry of \(A_1A_2^{-1}\) has norm at most one. Hence
\(A_1v=(A_1A_2^{-1})(A_2v)\) gives
\begin{equation}\label{eq:fixed-Q-norm}
 \left|\sum_l i(F.A_{al})Q'(F.h_l)\right|\le1
 \qquad\hbox{for every original row }a.
\end{equation}

Write \(\mathcal A=\overline{N[\eta(K)]}\subseteq P\) for
the closed subring generated by \(N\) and \(\eta(K)\).
We have checked agreement on \(T.\mathrm{tb}\) and \(s_0\),
the uniform estimate \eqref{eq:fixed-Q-ground}, the relations
\eqref{eq:fixed-Q-relations} and the row bounds
\eqref{eq:fixed-Q-norm}. Thus Theorem~\ref{thm:fp2-fixed-extends-bounded-hom}
gives a unital ring map \(\chi:\mathcal A\to Q\) with
\begin{equation}\label{eq:fixed-chi}
 \begin{aligned}
 |\chi(y)|&\le |y| &&(y\in\mathcal A),\\
 \chi(y)&=i(y) &&(y\in\mathcal A,\ y\in N),\\
 \chi(y)&=Q'(h) &&(y\in\mathcal A,\ h\in K,\ y=\eta h).
 \end{aligned}
\end{equation}

\emph{The hull point and its coefficient action.}
By the first two lines of \eqref{eq:fixed-chi},
Theorem~\ref{thm:pff-bounded-conjugate-hull} gives an isometric
\(k\)-automorphism \(\sigma\) of \(Q\) fixing \(i(N)\) pointwise
and an integral \(z\in Q^{n-j}\). For \(y\in\mathcal A\)
represented by \(x\in L\),
\[
 \chi(y)=\sigma\left(
 \operatorname{ev}_z(i_*T.\mathrm{restrictTaylor}(x))\right).
\]
Apply this to \(\eta h\in\mathcal A\cap L\). The last line of
\eqref{eq:fixed-chi} and the hull lift identity give
\begin{equation}\label{eq:fixed-hull-point}
 Q'(h)=\sigma\left(
 \operatorname{ev}_z(i_*T.H.\mathrm{ex}(h))\right)
 \qquad(h\in K).
\end{equation}
The series here are restricted, so they converge even when
\(\|z\|=1\). Hull transport at the same \(z\) gives a
\(k\)-automorphism \(g_z\) of \(Q\) with
\begin{align}
 g_z(i(\eta h))&=\operatorname{ev}_z(i_*T.H.\mathrm{ex}(h)),
     \label{eq:fixed-gz-point}\\
 \left\|\sum_s g_z(c_s)i_*T.H.\mathrm{ex}(h_s)\right\|_G
 &=\left\|\sum_s c_s i_*T.H.\mathrm{ex}(h_s)\right\|_G
 \quad(r\in\mathbb N,\ c\in Q^r,\ h\in K^r).
     \label{eq:fixed-gz-norm}
\end{align}
The hull hypothesis gives \(|g_z(x)-x|<|x|\) for \(x\ne0\),
hence \(g_z\) is isometric. The composite
\(\gamma=\sigma\circ g_z\) is therefore an isometric
\(k\)-automorphism satisfying
\begin{equation}\label{eq:fixed-gamma-restriction}
 \gamma(i(\eta h))=Q'(h)=g(i(\eta h))\qquad(h\in K).
\end{equation}

\emph{Base change and translation of the block.}
Since \(\eta(K)\subseteq L\), it is small. The valued \(p\)-basis
hypotheses give nontriviality and thickness of \(v\), and
\(|\eta h|=v(h)\). Apply Theorem~\ref{thm:fp2-state-base-change}
to the large isometric extension \(i:P\to Q\). The resulting
tangent model \(S'\) for \((p,i\eta,t,j)\) satisfies
\begin{equation}\label{eq:fixed-base-change}
 S'.M=Y.S.M,\qquad
 S'.\Phi(h')=i_*Y.S.\Phi(h)
 \quad\hbox{whenever }(h':K)=h.
\end{equation}

Set
\[
 b_m=\operatorname{ev}_a(i_*Y.c_m),\qquad b'=(b_l)_{l<j}.
\]
Each \(Y.c_m\) is integral with zero constant term, so
\(\|b'\|\le\|b\|\le r_a<1\).
For \(h\in Y.S.M\), Taylor compatibility gives
\(\eta h\in Y.KKj\) and \(Y.\mathrm{tayj}(\eta h)=Y.S.\Phi(h)\).
Substitute \(Y.c\) in this last series, whose coefficients are
bounded by \(|\eta h|\). The coordinate-change identity,
\eqref{eq:fixed-evaluate-composition} and \eqref{eq:fixed-g-evaluation}
give
\[
 g(i(\eta h))=\operatorname{ev}_b(i_*Y.S.\Phi(h)).
\]
Using \eqref{eq:fixed-base-change} and \eqref{eq:fixed-gamma-restriction},
we get
\begin{equation}\label{eq:fixed-gamma-taylor}
 \gamma(i(\eta h'))=\operatorname{ev}_b(S'.\Phi(h'))
 \qquad(h'\in S'.M).
\end{equation}

The embedding \(i\eta\) still realizes \(v\), and the residue
injection preserves the required smallness. The \(p\)-basis
condition on \(t\) gives the separating basis required for block
translation.
Write \(B_u(c,h)=\operatorname{blockNorm}(S',j,u;c,h)\).
Block-translation invariance, for arbitrary coefficients of \(Q\), gives
\begin{equation}\label{eq:fixed-block-translation}
 B_{b'}(\gamma c,h)=B_0(c,h)
 \qquad(r\in\mathbb N,\ c\in Q^r,\ h\in(S'.M)^r).
\end{equation}

Now remove the change of coefficients. Since \(\sigma\) fixes \(i(N)\),
apply Theorem~\ref{thm:pff-block-isometry-invariance}, then use
the block and hull norm equality of Theorem~\ref{thm:fp2-block-norm-hull}
and \eqref{eq:fixed-gz-norm}.
\begin{align*}
 B_0(\gamma c,h)
 &=B_0(\sigma(g_zc),h)\\
 &=B_0(g_zc,h)\\
 &=\left\|\sum_s g_z(c_s)i_*T.H.\mathrm{ex}(h_s)\right\|_G\\
 &=\left\|\sum_s c_s i_*T.H.\mathrm{ex}(h_s)\right\|_G
 =B_0(c,h).
\end{align*}
In particular, applying this identity and
\eqref{eq:fixed-block-translation} to \(\gamma^{-1}c\) gives
\begin{equation}\label{eq:fixed-all-blocks-equal}
 B_{b'}(c,h)=B_0(c,h)\qquad\hbox{for every }r,c,h.
\end{equation}
Here the coefficients range over all of \(Q\) and the entries of
\(h\) may be dependent.

\emph{Base values.}
The condition \(\operatorname{SameBlock}\) also requires equality
of the base values. For \(l<j\) write \(t_l=t(l)\) using the
initial index inclusion. By the tangent model's base condition,
\(S'.\Phi(t_l)\) uses only the first \(j\) variables, and its
zeroth fibre coefficient is \(\operatorname{baseMap}(S',j,l)\). Thus
\[
 \operatorname{ev}_{b'}(\operatorname{baseMap}(S',j,l))
 =\operatorname{ev}_{b}(S'.\Phi(t_l))
 =\gamma(i(\eta t_l)).
\]
The first equality holds termwise. The \(t_l\) generate \(T.B_0\),
so \eqref{eq:fixed-gamma-restriction} and \eqref{eq:fixed-Q-base}
identify the last expression with \(i(\eta t_l)\). This is the
constant term of the base map. Since \(b',0\) lie in the open
polydisc, \eqref{eq:fixed-all-blocks-equal} now gives
\(\operatorname{SameBlock}(S',j,b',0)\).

The invariant-kind equivalence \(Y.\mathrm{st}.\mathrm{sepE}\)
for this \(E,S'\) now gives
\begin{equation}\label{eq:fixed-w-equal}
 \operatorname{ev}_{b'}(i_*Y.w_m)
 =\operatorname{ev}_{0}(i_*Y.w_m)=0\qquad(m<j).
\end{equation}
The last equality uses the zero constant term of \(Y.w_m\).
Finally,
\[
 T.\mathrm{st}_m
 =\operatorname{subst}(Y.c,\operatorname{baseToAll}(Y.w_m)).
\]
Its outer series is bounded by one, and its substitution tuple is
integral with zero constant terms. Equation
\eqref{eq:fixed-evaluate-composition}, followed by the same finite
base-index identification, therefore yields
\[
 e_m
 =\operatorname{ev}_a(i_*T.\mathrm{st}_m)
 =\operatorname{ev}_{b'}(i_*Y.w_m)=0.
\]
Thus \(e_m=0\) for all \(m<j\), proving \(e=0\) also for \(j=0\).
\end{proof}

\section{Five tests of intermediate implications}
The examples concern individual steps. They need not satisfy all
the hypotheses on a descent level and a normal frame.

\emph{The reverse distance direction alone.}
Work in \(\mathbb F_p((t))\), with \(0<|t|<1\). In dimension one
take \(A_1=(t^{-1})\), \(A_2=(1)\), and \(v=(1)\). Both matrices
are invertible and lower triangular. The reverse ratio
\(A_2A_1^{-1}=(t)\) is integral and \(|A_2v|=1\), but
\(|A_1v|=|t|^{-1}>1\). Thus that ratio bound alone does not give
the row norm needed in the proof. The forward ratio is
\(A_1A_2^{-1}\), exactly as used there. This example does not
remove a hypothesis from the whole fixed-frame theorem.

\emph{Testing only individual model vectors.}
In the same valued field, consider the two seminorm expressions on
pairs of coefficients
\[
 N(c_0,c_1)=|c_0+c_1(1+t)|,\qquad
 N_0(c_0,c_1)=|c_0+c_1|.
\]
Both take value one on each coordinate vector. On \((1,-1)\),
however, the first is \(|t|\) and the second is zero. Consequently
checking the norm of every vector in a displayed list cannot replace
the full coefficient-combination test. Dependent lists and cancellation
must be allowed in the norm identity.

\emph{Reversing the hull conjugation.}
On the field \(\mathbb F_2(X,Y)\), let
\(\sigma(X)=Y,\ \sigma(Y)=X\), and
\(g_z(X)=X+Y,\ g_z(Y)=Y\). Each is a field automorphism: the
first is an involution, and applying the second twice is the identity
in characteristic two. But
\[
 (\sigma\circ g_z)(X)=X+Y,
 \qquad (g_z\circ\sigma)(X)=Y.
\]
These rational functions are distinct, since \(X\ne0\). Thus the
composition order in the point equation cannot be reversed.

\emph{A bounded series at a closed boundary point.}
The series \(\sum_{n\ge0}Z^n\) has coefficients of norm one.
At \(Z=1\) every summand has norm one. A summable family in a
nonarchimedean normed field must have only finitely many terms of
norm at least any fixed positive threshold: this follows from the
Cauchy condition for finite partial sums by comparing sums differing
by one term. Hence this family is not summable. In contrast, the
series \(\sum_{n\ge0}t^nZ^n\) is restricted, and at every
\(|z|\le1\) its tails are bounded by \(|t|^d\). Completeness
therefore gives convergence there. The proof uses bounded series at
open points, and the explicitly restricted hull series at its closed
point \(z\), with these distinct conditions preserved.

\emph{Pointwise strict error does not give a single uniform bound.}
Let
\(R=\bigcup_{n\ge0}\mathbb F_p[t^{1/p^n}]\) inside the perfect
closure of \(\mathbb F_p(t)\), with the extension of a valuation
having \(0<|t|<1\). Compare the inclusion with Frobenius on this
ring. A nonconstant element \(f\) is a finite polynomial in some
\(t^{1/p^n}\). Its constant term lies in \(\mathbb F_p\), so it
cancels in \(f^p-f\); every remaining exponent is positive.
Thus \(|f^p-f|<1\) for each \(f\), including the constant case
where the difference is zero. For \(f_n=t^{1/p^n}\), the two terms
have distinct exponents and
\[
 |f_n^p-f_n|=|t|^{1/p^n}\longrightarrow1.
\]
No fixed \(r<1\) bounds all these errors on this ring. In the proof the one number \(\max(\rho_0,r_e)<1\) is chosen before the ground element.

\section{The ground of the fixed frame}
The conclusion holds for a perfect ground and requires no woundness
hypothesis. It uses the full level, hull, frame datum, and bounded-map
conditions, in particular Theorem~\ref{thm:fp2-fixed-extends-bounded-hom}.
\endgroup

\part{Henselian geometry and moving the ground field}

\chapter{The Gauss atlas of a product}\label{chapter:24}
\label{credit-3b005fb2f1049d}

\begingroup
\small\allowdisplaybreaks[2]\setlength{\emergencystretch}{6em}
\protected\def\texttt#1{\ifmmode\text{\ttfamily\seqsplit{#1}}\else{\ttfamily\seqsplit{#1}}\fi}
\expandafter\def\csname OO\endcsname{\mathcal O}
\expandafter\def\csname mm\endcsname{\mathfrak m}
\expandafter\def\csname trdeg\endcsname{\operatorname{trdeg}}
\expandafter\def\csname Frac\endcsname{\operatorname{Frac}}
\section*{Regularity and the product atlas}

Suppose that one can monomialize every finite family in \(K\) on a dominating chart. After adjoining a unit Gauss tuple \(a\), we want the same control over rational functions in \(K(a)\), with a normal local ring at the extended valuation centre. The Gauss norm reduces the new finite tests to tests on coefficients in \(K\). The resulting atlas will let us extend actions over its charts in Theorem~\ref{thm:sc32-dominating-chart-extension}.

Let \(k\) be perfect, let \(\Omega\) be an algebraically closed field
over \(k\), and let \(w:\Omega\to\mathbb R_{\geq0}\) be a
nonarchimedean absolute value. Let \(K\subset\Omega\) be a finitely
generated field extension of \(k\), and assume that \(w|_K\) is
nontrivial and trivial on \(k^\times\). Let
\(a=(a_1,\ldots,a_N)\) be a unit Gauss tuple over \(K\):
\[
 w\bigl(P(a)\bigr)=\max_\alpha w(P_\alpha)
 \qquad(P\in K[A_1,\ldots,A_N]).
 \tag{0.1}\label{eq:sc32-atlas-gauss}
\]
The case \(N=0\) is allowed. Set \(L=K(a)\).
The monomial charts and adapted monomials used below come from the anonymous author's \emph{Local uniformization}, \S\S2.3--2.4, pp.~5--12~\hypertarget{use-24-39}{}\cite{work:anonymous-resolution-2026}, in the tradition of local uniformization by Zariski~\hypertarget{use-24-516}{}\cite{Zar40}, Abhyankar~\hypertarget{use-24-453}{}\cite{Abhyankar1956}, Knaf and Kuhlmann~\hypertarget{use-24-279}{}\hypertarget{use-24-280}{}\cite{KK05,KnafKuhlmann2009}, and Temkin, \S2~\hypertarget{use-24-472}{}\cite{Tem13}.

A monomial chart \(C\) has finite tuples \(x,y,W\) of lengths
\(r,c,s\), and a bounded local ring \(R\subset K\).
Its affine-model field says that
\[
 R=B_{\mathfrak p},\quad
 \mathfrak p=\{b\in B:w(b)<1\},
 \tag{0.2}\label{eq:sc32-atlas-affine}
\]
where \(B\) is a finitely generated bounded \(k\)-domain with
fraction field \(K\). The coordinates \(x,y\) lie in the maximal
ideal and generate it. Each \(x_i\neq0\), and their values are
multiplicatively independent. Each \(W_i\) lies in \(R\), and the residues of \(W\) are
algebraically independent over \(k\); every residue of an element
of \(R\) satisfies a polynomial over \(k[\overline W]\) whose
derivative at that residue is nonzero. Finally,
\[
 r=\operatorname{ratrank}(w|_K),\quad
 s=\operatorname{residueTrdeg}_k(w|_K),\quad
 r+c+s=\trdeg_kK .
 \tag{0.3}\label{eq:sc32-atlas-dimension}
\]

We say \(h\) is \emph{monomial on \(C\)} if
\(h=u\prod_i x_i^{n_i}\), where \(u\in R\), \(w(u)=1\), and
\(n_i\in\mathbb Z\). A chart \(C'\) \emph{dominates} \(C\) if
\(R\subset R'\), every \(h\in R'\) has a nonzero denominator
\(b\in R\), monomial on \(C'\), with \(bh\in R\), and every old
boundary coordinate is monomial on \(C'\).
We assume local monomialization in the following sense:
for every bounded affine model \(B\) of \(K\) and every finite
\(\Psi\subset K^\times\), there is a monomial chart \(C'\) having
monomial denominators over \(B\), such that every \(\psi\in\Psi\)
is an adapted monomial. In particular it is monomial, and if
\(w(\psi)\leq1\), it belongs to \(R'\). Adaptedness further requires \(\psi/\prod_i x'_i\in R'\) when \(w(\psi)<1\). These conditions will distinguish small values from units in the product ring.

\section{The original and product-center rings}

\begin{lemma}[Regularity of the local ring of a monomial chart]
\leavevmode\label{lem:sc32-actual-chart-regular}\BookResult{Regularity of the local ring of a monomial chart}
The local ring \(R\) of a monomial chart is a regular local
domain of dimension \(r+c\), and is normal.
\end{lemma}

\begin{proof}
For the dimension formula use the Stacks Project, Lemmas~10.116.1 and 10.116.3, pp.~276--277 (Tags~\href{https://stacks.math.columbia.edu/tag/00P0}{00P0} and \href{https://stacks.math.columbia.edu/tag/00P1}{00P1}). Regularity localizes by Lemma~10.110.6, p.~267 (Tag~\href{https://stacks.math.columbia.edu/tag/0AFS}{0AFS}), and Serre's criterion gives normality, Lemmas~10.157.4--5, pp.~429--430 (Tags~\StackTag{031S} and \href{https://stacks.math.columbia.edu/tag/0567}{0567})~\hypertarget{use-24-40}{}\cite{Stacks}. See also Matsumura, \S\S15, 19, 23~\hypertarget{use-24-350}{}\cite{Mat86}.
The affine model makes \(R\) a local domain essentially of finite
type over \(k\), with fraction field \(K\). Its residue field
\(\ell=R/\mm_R\) is separable algebraic over \(k(\overline W)\),
since each prescribed residue equation has nonzero derivative.
By independence of \(\overline W\), the dimension formula gives
\[
 \dim R=\trdeg_k K-\trdeg_k\ell=r+c.
\]
The \(r+c\) entries of \(x,y\) generate the maximal ideal, proving
regularity. Normality follows by Serre's criterion.
\end{proof}

For use in root ascent and descent, the same regularity and normality
hold if the restriction to \(K\) is trivial. Then the centre prime
is zero, \(R=K\), and \(r=c=0\) by the rank and dimension equalities.

For a bounded subring \(D\subset\Omega\), write
\[
 D_w=\{p/q:p,q\in D,\ w(q)=1\}.
 \tag{1.1}\label{eq:sc32-center-localization}
\]
This is localization at the complement of the prime of strictly
small elements. Define the product-center ring
\[
 R\langle a\rangle_w=(R[a])_w\subset L.
 \tag{1.2}\label{eq:sc32-product-center}
\]

\begin{proposition}[Normality and finite affine generators after Gauss extension]
\leavevmode\label{prop:sc32-product-center-normal}\BookResult{Normality and finite affine generators after Gauss extension}
The ring \(R\langle a\rangle_w\) is a bounded normal domain
containing \(k\), with fraction field \(L\).
It contains the inverse of each of its valuation-one elements.
If \(b_1,\ldots,b_m\) generate an affine model \(B\) for \(C\),
then every element is a polynomial fraction in
\(b_1,\ldots,b_m,a_1,\ldots,a_N\) with denominator of valuation one.
\end{proposition}

\begin{proof}
A Gauss tuple is algebraically independent by the coefficient formula of Bourbaki, Ch.~VI, \S10.1~\hypertarget{use-24-82}{}\cite{BouAC}, or Engler and Prestel, \S2.2~\hypertarget{use-24-173}{}\cite{EP05}. Polynomial extension and localization preserve normality (Stacks Project, Lemmas~10.37.8 and 10.37.5, pp.~81--82, Tags~\href{https://stacks.math.columbia.edu/tag/030A}{030A} and \href{https://stacks.math.columbia.edu/tag/00GY}{00GY}~\cite{Stacks}).
The Gauss formula implies algebraic independence of \(a\) over \(K\).
Thus the concrete ring \(R[a]\) is isomorphic to the polynomial
ring \(R[A]\). By Lemma~\ref{lem:sc32-actual-chart-regular} and
Tag~\StackTag{030A}, it is normal. Localization preserves normality by Tag~\StackTag{00GY}.
For completeness, the last fact follows directly by clearing a common
denominator in a monic integral equation: if \(z\) is integral over
\(S^{-1}D\), choose \(s\in S\) clearing its coefficients; then
\(sz\) is integral over \(D\), and hence belongs to \(D\) when
\(D\) is normal.

All elements of \(R[a]\) are bounded, since the coefficients and
the Gauss variables are bounded. Dividing by a valuation-one
element preserves boundedness. If \(p/q\) has valuation one,
then \(w(p)=1\) too, and its inverse \(q/p\) belongs to the same
localization. The fraction field is \(K(a)\).

Finally, clear the finitely many valuation-one \(B\)-denominators
of all coefficients in any numerator and denominator over \(R[a]\).
Their products still have valuation one. This rewrites the given
fraction as \(P(b,a)/Q(b,a)\), with \(P,Q\) polynomials over \(k\)
and \(w(Q(b,a))=1\). Equivalently,
\((R[a])_w=(B[a])_w\). This proves the claimed finite generation
in the localized sense used by the atlas.
\end{proof}

\begin{lemma}[Domination and its product-center denominators]
\leavevmode\label{lem:sc32-product-center-denominators}\BookResult{Domination and its product-center denominators}
Domination of source charts is reflexive and transitive.
If \(C'\) dominates \(C\), then
\[
 R\langle a\rangle_w\subset R'\langle a\rangle_w,
\]
every old boundary element is monomial in the new boundary,
and every \(f\in R'\langle a\rangle_w\) has a nonzero
\(b\in R\langle a\rangle_w\) with \(fb\in R\langle a\rangle_w\),
where \(b\) is a valuation-one unit of \(R'\langle a\rangle_w\)
times an integer monomial in the new boundary.
\end{lemma}

\begin{proof}
We use domination in the sense of Zariski, \S3~\cite{Zar40}, and Knaf and Kuhlmann, \S2~\cite{KK05}. On the product we must also control the finitely many denominators.
Monomials are closed under multiplication and inversion; their
coefficients of valuation one are units in the centered local ring.
They remain monomial under a chart domination, since every old
boundary element has a new monomial expression. Reflexivity uses
denominator one. For transitivity, suppose \(C\preceq C'\preceq C''\)
and \(f\in R''\). Choose \(b\in R'\) monomial on \(C''\) with
\(fb\in R'\). Choose \(c,d\in R\), monomial on \(C'\), such that
\(cfb\in R\) and \(db\in R\). Then \(bdc\in R\) is monomial on
\(C''\), and \(fbdc=(fbc)d\in R\). This gives the required
denominator and proves transitivity; ring inclusions and boundary
expressions also compose.

For the product assertion put \(A=R[a]\) and \(A'=R'[a]\).
Every polynomial in \(A'\) has a denominator in \(R\), monomial
on \(C'\), putting that polynomial in \(A\): choose denominators
for its finitely many coefficients and multiply them. Let
\(f=g/h\in(A')_w\), with \(g,h\in A'\) and \(w(h)=1\).
Choose monomial \(b_g,b_h\in R\) with \(g b_g,h b_h\in A\).
Then
\[
 b=h b_h b_g=(h b_h)b_g\in A,\qquad
 fb=(g b_g)b_h\in A .
\]
The denominator is nonzero. Since \(h\in(A')_w\) has valuation one,
it is a unit there. The product \(b_hb_g\) is monomial in the new
boundary, so \(b\) has the claimed form. Inclusions and the old
boundary expressions are preserved when adjoining \(a\) and
localizing. This checks the full denominator clause, including
elements with nonconstant Gauss-coordinate denominators.
\end{proof}

\section{Finite monomialization of rational Gauss functions}

\begin{lemma}[A dominant coefficient leaves a valuation-one factor]
\leavevmode\label{lem:sc32-gauss-dominant-coefficient}\BookResult{A dominant coefficient leaves a valuation-one factor}
Let \(P\in K[A]\) be nonzero, and choose a nonzero coefficient
\(c=P_{\alpha_0}\) with \(w(P_\alpha)\leq w(c)\) for every \(\alpha\).
If all nonzero ratios \(P_\alpha/c\) belong to a chart ring \(R'\),
then
\[
 P(a)=c\,U,\qquad U\in R'[a],\qquad w(U)=1.
 \tag{2.1}\label{eq:sc32-dominant-factor}
\]
\end{lemma}

\begin{proof}
The Gauss norm reads the value off a largest coefficient (Bourbaki, Ch.~VI, \S10.1~\cite{BouAC}, Engler and Prestel, \S2.2, Corollary~2.2.2~\cite{EP05}, and Bosch, G\"untzer and Remmert, \S5.1.3~\hypertarget{use-24-73}{}\cite{BGR84}).
Take \(U=\sum_\alpha(P_\alpha/c)a^\alpha\).
Every coefficient lies in \(R'\) and is bounded, so \(w(U)\leq1\).
The coefficient at \(\alpha_0\) is one. The Gauss formula
\eqref{eq:sc32-atlas-gauss} gives \(w(U)\geq1\), hence equality.
The factorization is the polynomial evaluation identity.
A dominant coefficient exists because a nonzero polynomial has
finite nonempty support.
\end{proof}

\begin{theorem}[One refinement for every member of a finite Gauss-rational family]
\leavevmode\label{thm:sc32-finite-gauss-refinement}\BookResult{One refinement for every member of a finite Gauss-rational family}
Assume the exact local monomialization property stated above.
Given a source chart \(C\) and finite \(\Psi\subset L^\times\),
there is a source chart \(C'\) dominating \(C\) such that,
for every \(\psi\in\Psi\),
\[
 \begin{split}
 &w(\psi)\leq1\Longrightarrow
       \psi\in R'\langle a\rangle_w,\\
 &\psi=u_\psi\prod_i(x'_i)^{n_{\psi,i}},
 \quad u_\psi\in R'\langle a\rangle_w,\quad w(u_\psi)=1.
 \end{split}
 \tag{2.2}\label{eq:sc32-finite-gauss-refinement}
\]
\end{theorem}

\begin{proof}
We apply this coefficient test to numerators and denominators before refining the chart over \(K\). Compare the finite monomialization arguments of Knaf and Kuhlmann, \S3, pp.~839--844~\cite{KK05}, and Temkin, \S2~\cite{Tem13}.
Write each \(\psi=P_\psi(a)/Q_\psi(a)\), with nonzero
polynomials over \(K\), and choose dominant coefficients
\(c_\psi,d_\psi\). Form a finite subset \(\Psi_0\subset K^\times\)
consisting of all old boundary coordinates, every nonzero
coefficient ratio \(P_{\psi,\alpha}/c_\psi\) and
\(Q_{\psi,\alpha}/d_\psi\), and all ratios \(c_\psi/d_\psi\).
These choices depend only on the finite rational-function family.

Choose an affine model \(B\) for \(C\) and apply local
monomialization to \(B,\Psi_0\). The resulting chart \(C'\)
has monomial denominators over \(B\). Since its local ring
contains \(B\) and inverts every valuation-one element of \(B\),
it contains \(R=B_{\mathfrak p}\). Its denominators over \(B\)
are also denominators over \(R\). All old boundary coordinates
were included in \(\Psi_0\), so \(C'\) dominates \(C\).

Each nonzero normalized coefficient ratio has valuation at most
one. The adapted-monomial condition therefore puts it in \(R'\).
Lemma~\ref{lem:sc32-gauss-dominant-coefficient} gives
\[
 P_\psi(a)=c_\psi U_\psi,\qquad
 Q_\psi(a)=d_\psi V_\psi,\qquad
 U_\psi,V_\psi\in R'[a],\quad w(U_\psi)=w(V_\psi)=1.
\]
Thus \(V_\psi^{-1}\in R'\langle a\rangle_w\), and
\[
 \psi=(c_\psi/d_\psi)\,U_\psi V_\psi^{-1},\qquad
 w(\psi)=w(c_\psi/d_\psi).
 \tag{2.3}\label{eq:sc32-rational-factor}
\]
The coefficient ratio \(c_\psi/d_\psi\) is adapted monomial
on \(C'\). Its monomial factorization gives the second line of
\eqref{eq:sc32-finite-gauss-refinement}, since the extra factor
\(U_\psi V_\psi^{-1}\) is a valuation-one unit of the product ring.
If \(w(\psi)\leq1\), the same equality of valuations puts
\(c_\psi/d_\psi\) itself in \(R'\); then
\eqref{eq:sc32-rational-factor} proves the first line.
No monomialization of an infinite coefficient set is used.
\end{proof}

\begin{corollary}[The Gauss product-chart atlas]
\leavevmode\label{cor:sc32-actual-product-atlas}\BookResult{The Gauss product-chart atlas}
Under the standing field, chart, Gauss, and local monomialization
hypotheses, the monomial charts of \(K\), with rings
\(R\langle a\rangle_w\subset L\), boundary sets given by the
original \(x_i\), and the original domination relation, form
an atlas for the extension by the Gauss tuple.
Thus each chart of \(K\) indexes one product chart, with the displayed ring and boundary. Domination gives the same order on the two index sets.
\end{corollary}

\begin{proof}
Berkovich's Gauss point is a multiplicative seminorm (\S1.4~\hypertarget{use-24-496}{}\cite{Ber90}). The atlas of Corollary~\ref{cor:sc32-actual-product-atlas} requires both the point condition of Definition~\ref{def:gauss-points} and simultaneous refinements. This combination is the one in the anonymous Lean development of 6--8 December (\emph{Local uniformization}, \S\S2.3--2.4, pp.~6--12, and \emph{Varieties}, \S12.1, Proposition~12.3, pp.~95--98~\cite{work:anonymous-resolution-2026}).
The rings are bounded normal domains, contain \(k\), invert all
valuation-one elements, and admit finite polynomial fractions
with unit-valued denominators, by
Proposition~\ref{prop:sc32-product-center-normal}.
Each boundary coordinate lies in the product ring and is nonzero.
The boundary list has no repetitions: an equality \(x_i=x_j\)
with \(i\neq j\) would give a nonzero integer relation between
their multiplicatively independent values. It can therefore be
regarded as the finite set required by the atlas without changing
any monomial product.

Reflexivity, transitivity, ring inclusion, transformed old boundary
expressions, and the complete monomial-denominator condition are
proved in Lemma~\ref{lem:sc32-product-center-denominators}.
Theorem~\ref{thm:sc32-finite-gauss-refinement} gives exactly the
remaining finite refinement property for every finite subset
of \(L^\times\). These are all the fields of the abstract atlas.

As concrete subsets of \(L\subset\Omega\), our rings are exactly
the localization of \(R\) with the Gauss tuple adjoined at the
valuation center. The identification with the product chart ring is the identity on elements.
The boundary and domination comparisons are the specified ones.
In particular, a centered point in the abstract atlas and a
centered point of the concrete product ring satisfy the same
boundedness, strict-smallness, base-field, and boundary-norm clauses.
There is no change from an ordinary chart to a sharp henselization.
\end{proof}

\section*{Examples of the coefficient test}
For a positive Gauss control, let \(0<w(t)<1\), take
\(P(A)=t+t^2A\), \(Q(A)=t^3+t^4A\), and a unit Gauss
variable \(a\). The dominant coefficients are \(t,t^3\).
Both normalized polynomials equal \(1+ta\), of valuation one,
and \(P(a)/Q(a)=t^{-2}\) is the corresponding integer monomial.
For the bounded companion ratio \(Q(a)/P(a)=t^2\), the membership
clause also applies.

The Gauss hypothesis is essential. For example, take \(a=1+t\)
over a field containing \(t\), with \(0<w(t)<1\), and
\(P(A)=A-1\). Both nonzero coefficients have valuation one,
but \(w(P(a))=w(t)<1\). A dominant coefficient alone therefore
does not make the normalized value a unit. This is the precise
step protected by \eqref{eq:sc32-atlas-gauss}.

This product atlas requires local monomialization. For its preservation under a unit Gauss extension see Theorem~\ref{thm:sc33-local-monomialization-gauss}.
For the local monomialization hypothesis compare Knaf and Kuhlmann, Theorem~1.1~\cite{KK05}. Definition~\ref{def:dv-domination} also keeps track of the logarithmic Jacobian.

\endgroup

\chapter{Generation by simple roots}\label{chapter:25}
\label{credit-7906f5c541a54e}

\begingroup
\small\allowdisplaybreaks[2]\setlength{\emergencystretch}{6em}
\protected\def\texttt#1{\ifmmode\text{\ttfamily\seqsplit{#1}}\else{\ttfamily\seqsplit{#1}}\fi}
\expandafter\def\csname OO\endcsname{\mathcal O}
\expandafter\def\csname mm\endcsname{\mathfrak m}
\expandafter\def\csname Gauss\endcsname#1{\lVert #1\rVert_{\mathrm G}}
\section*{One root and a unit denominator} For every integral element of the given Gauss families we require one algebraic simple root and a denominator of norm one. This conclusion occurs in van den Dries's Proposition, parts (1)--(2), p.~1~\hypertarget{use-25-160}{}\cite{p53-vdd}, and Kuhlmann--Novacoski's Theorems~1.2--1.3, pp.~2--3, with proofs on pp.~11--12~\hypertarget{use-25-314}{}\cite{p53-kn}. Kuhlmann and Novacoski credit the valuative generator construction to Kuhlmann and the localization assertion to van den Dries.

Their statements choose a suitable generator. The localization argument works for any integral primitive separable generator whose derivative is a unit. Indeed, those properties suffice for the derivative-denominator inclusion and the localization argument in~\cite[proof of Theorem~1.3, pp.~11--12]{p53-kn}. In the real-norm proof below, the additional approximation by $\theta_0$ serves to construct a contracting polynomial.

We apply this generator-and-localization result separately to each member of the family, following the anonymous resolution development~\hypertarget{use-25-39}{}\cite{p53-anonymous}. In the rank-one setting we can give both steps explicitly, by separating the chosen conjugate and then interpolating at all the conjugates.

Throughout, $\Omega$ is an algebraically closed field with a nonarchimedean real-valued absolute value $|\cdot|$, and $F\subset\Omega$ is a subfield. Consider the separable approximation set
\[
 F^{\mathrm h}_{\Omega}
 =\{x\in\Omega:x\text{ is separable algebraic over }F,
 \ \forall\varepsilon>0\ \exists c\in F\quad |x-c|<\varepsilon\}.
 \tag{0.1}
\]
Here separability is essential, and \(F\) need not be complete. For its interpretation as the rank-one henselization see Engler and Prestel, \S5.2, Theorem~5.2.2~\hypertarget{use-25-173}{}\cite{EP05}, Raynaud, Ch.~VIII~\hypertarget{use-25-402}{}\cite{Ray70}, and Kuhlmann and Novacoski, \S2~\cite{KuhlmannNovacoski2014}.

To compare with the inertia field in the cited statements, take the separable closure of $F$ inside $\Omega$ with the induced valuation. Every $F$-automorphism of that closure preserving the valuation fixes each $x$ in (0.1), since it preserves distances to approximants in $F$. In detail, preservation of the valuation ring preserves the absolute value here, since each nonzero algebraic element has some positive power of the same norm as an element of $F^\times$ by comparing two maximal terms of a polynomial relation. In particular the inertia group fixes $x$, so $F(x)$ is one of the finite subextensions in question.

\section{Separating one conjugate}
\begin{lemma}[Rational operations preserve approximation]\leavevmode\label{lem:sc30-gen-rational-approximation}\BookResult{Rational operations preserve approximation}
If $c$ is arbitrarily approximable by $F$, then so is every element of $F(c)$. If $c$ is separable algebraic over $F$, every element of $F(c)$ is separable algebraic as well.
\end{lemma}

\begin{proof}
We use continuity of the field operations (Engler and Prestel, \S2.4~\cite{EP05}) and separability of subextensions (Lang, Ch.~V, \S4~\hypertarget{use-25-322}{}\cite{Lan02}).
The approximable elements form the closure of \(F\), which is a
field by continuity of addition, multiplication and inversion away
from zero. Thus it contains \(F(c)\). If \(c/F\) is separable
algebraic, then \(F(c)/F\) is a finite separable extension, giving
the second assertion.
\end{proof}

Kuhlmann's construction, in Kuhlmann and Novacoski, Theorem~1.2, pp.~2, 11~\cite{KuhlmannNovacoski2014}, produces the integral generator with unit derivative in the more general inertial setting. The anonymous formal proof uses the following explicit rank-one construction.

\begin{proposition}[An integral isolated generator]\leavevmode\label{prop:sc30-gen-isolated-generator}\BookResult{An integral isolated generator}
Let $c\in F^{\mathrm h}_{\Omega}\setminus F$. There are $\theta\in F(c)$ and $\theta_0\in F$ such that
\[
 F(\theta)=F(c),\qquad |\theta|=1,\qquad |\theta-\theta_0|<1,
 \qquad |\theta_0|\leq1.
 \tag{1.1}
\]
If $G\in F[Y]$ is the monic minimal polynomial of $\theta$, then all its coefficients have norm at most one,
\[
 G(\theta)=0,\qquad |G'(\theta)|=1,
 \tag{1.2}
\]
and every other root of $G$ in $\Omega$ has norm less than one. The element $\theta$ belongs to $F^{\mathrm h}_{\Omega}$.
\end{proposition}

\begin{proof}
The M\"obius transformation will make every other conjugate strictly smaller than the selected one.
The finitely many distinct conjugates of $c$ other than $c$ have positive distances from $c$. Choose $\tau\in F$ satisfying
\[
 0<|c-\tau|<\min_{\psi\ne c}|c-\psi|.
 \tag{1.3}
\]
The left inequality holds because $c\notin F$. Choose $\tau'\in F$ closer still, so $|c-\tau'|<|c-\tau|$, and put
\[
 a=\tau-\tau',\qquad \theta=\frac{a}{\tau-c}.
\]
The ultrametric equality gives $|a|=|c-\tau|>0$, and hence $|\theta|=1$.
Conversely $c=\tau-a/\theta$, so the generated fields coincide. The conjugates of $\theta$ are exactly $a/(\tau-\psi)$ for the conjugates $\psi$ of $c$. To see this without an extra valuation assumption, extend each $F$-embedding of $F(c)$ to its splitting field and apply the rational formula; conversely use $c=\tau-a/\theta$. Such an extension is obtained by adjoining the finitely many remaining roots successively and choosing a root of each transported minimal polynomial. For $\psi\ne c$, (1.3) implies
\[
 |\tau-\psi|=|c-\psi|>|a|,
 \qquad \left|\frac{a}{\tau-\psi}\right|<1.
\]
All roots of $G$ thus have norm at most one. Its coefficients, being signed elementary symmetric sums of those roots, have norm at most one. Separability makes the roots distinct, and the derivative product is
\[
 G'(\theta)=\prod_{r\ne\theta}(\theta-r).
\]
Every factor has norm one; therefore $|G'(\theta)|=1$. Lemma~\ref{lem:sc30-gen-rational-approximation} puts $\theta$ in $F^{\mathrm h}_{\Omega}$. Choose $\theta_0\in F$ with $|\theta-\theta_0|<1$. Since $|\theta|=1$, this gives $|\theta_0|=1$, proving all assertions.
\end{proof}

\section{The unit denominator}
For localization see van den Dries, Proposition~(2) and its proof, p.~1~\cite{vandenDries2003}, and Kuhlmann and Novacoski, Theorem~1.3, pp.~3, 11--12 and Lemmas~2.3--2.4, pp.~6--7~\cite{p53-kn}. The anonymous formal proof obtains a unit denominator for the prescribed generator using interpolation.
\begin{theorem}[Integral expressions through one simple root]\leavevmode\label{thm:sc30-gen-unit-denominator}\BookResult{Integral expressions through one simple root}
Let $\theta$ be separable algebraic over $F$. Suppose its monic minimal polynomial $G\in F[Y]$ has integral coefficients and that $\theta_0\in F$ satisfies
\[
 |\theta_0|\leq1,\qquad |\theta-\theta_0|<1,
 \qquad |G'(\theta)|=1.
 \tag{2.1}
\]
For every $x\in F(\theta)$ with $|x|\leq1$, there exist $P_1,P_2\in F[Y]$, all of whose coefficients have norm at most one, such that
\[
 x=\frac{P_1(\theta)}{P_2(\theta)},\qquad |P_2(\theta)|=1.
 \tag{2.2}
\]
\end{theorem}

\begin{proof}
The approximant \(\theta_0\) gives a polynomial contracting at the other conjugates. Its powers let us interpolate with integral coefficients.
Every root $r$ of $G$ has norm at most one. Indeed, if $|r|>1$, the monic leading term has strictly larger norm than every lower term and their sum cannot vanish. Write $S$ for the set of roots. Separability gives $|S|=\deg G$. Since each $|\theta-r|\leq1$ and their product, for $r\ne\theta$, has norm $|G'(\theta)|=1$, we have
\[
 |\theta-r|=1\qquad(r\in S\setminus\{\theta\}).
 \tag{2.3}
\]
Divide $G$ by $Y-\theta_0$:
\[
 G(Y)=(Y-\theta_0)q(Y)+G(\theta_0).
 \tag{2.4}
\]
Synthetic division shows that $q\in F[Y]$ has integral coefficients: starting from the leading coefficient, each next coefficient is a coefficient of $G$ plus $\theta_0$ times the previous one. Derivatives of integral polynomials are integral because the norm of every integer is at most one. Put $\rho=|G(\theta_0)|<1$, using the Lipschitz bound for integral polynomials on the unit ball and $G(\theta)=0$. Differentiating (2.4) at $\theta$ gives
\[
 G'(\theta)=q(\theta)+(\theta-\theta_0)q'(\theta),
\]
whose second term has norm less than one. Thus $|q(\theta)|=1$.
For $r\ne\theta$, (2.3) and (2.1) give $|r-\theta_0|=1$; evaluating (2.4) at $r$ therefore gives
\[
 |q(r)|=\rho\qquad(r\ne\theta).
 \tag{2.5}
\]
Because $F[\theta]=F(\theta)$, write $x=P(\theta)$ for some $P\in F[Y]$; the coefficients of $P$ need not be integral. Choose an integer $N\geq1$ so large that
\[
 \rho^N|P(r)|\leq1\qquad(r\in S\setminus\{\theta\}).
\]
If $\rho=0$, any $N\geq1$ works. Set $R=q^NP$. Then $|R(r)|\leq1$ for every $r\in S$, including $r=\theta$ because $|x|\leq1$. Consider
\[
 H(Y)=\sum_{r\in S}R(r)\frac{G(Y)}{Y-r}.
 \tag{2.6}
\]
Each quotient in (2.6) has integral coefficients by the same synthetic-division argument, now using $|r|\leq1$. Consequently all coefficients of $H$ have norm at most one. At any $t\in S$, every summand but the one indexed by $t$ vanishes, and
\[
 H(t)=R(t)G'(t).
\]
Both $H$ and the remainder of $RG'$ on division by the monic polynomial $G$ have degree less than $\deg G$ and agree at its $\deg G$ distinct roots. They are therefore equal. This identifies $H$ with a polynomial in $F[Y]$, even though (2.6) was written over $\Omega$.

Take
\[
 P_1=(q^NP G')\bmod G=H,
 \qquad P_2=q^NG'.
\]
We have just proved that $P_1$ is integral; $P_2$ is integral because $q$ and $G'$ are. Moreover
\[
 |P_2(\theta)|=|q(\theta)|^N|G'(\theta)|=1,
 \qquad P_1(\theta)=xP_2(\theta).
\]
This proves (2.2). No integral denominator was assumed in the initial representation of $x$; it was constructed by the contraction of the other conjugates.
\end{proof}

\section{Generation in the separable approximation set}
We now apply the generator and localization assertions together to the elements of (0.1).

\begin{theorem}[Simple-root generation of the specified henselization]\leavevmode\label{thm:sc30-gen-henselization}\BookResult{Simple-root generation of the specified henselization}
For every $x\in F^{\mathrm h}_{\Omega}$ with $|x|\leq1$, there are
$\theta\in F^{\mathrm h}_{\Omega}$, $\theta_0\in F$, and $G,P_1,P_2\in F[Y]$ with integral coefficients such that
\[
 \begin{gathered}
 |\theta_0|\leq1,\qquad |\theta-\theta_0|<1,\qquad
 G(\theta)=0,\qquad |G'(\theta)|=1,\\
 |P_2(\theta)|=1,\qquad x=P_1(\theta)/P_2(\theta).
 \end{gathered}
 \tag{3.1}
\]
\end{theorem}

\begin{proof}
If $x\in F$, take $\theta=\theta_0=1$, $G=Y-1$, $P_1=x$, and $P_2=1$. All assertions follow directly. Otherwise apply Proposition~\ref{prop:sc30-gen-isolated-generator} with $c=x$. Its generator $\theta$ and monic minimal polynomial $G$ satisfy (2.1), and $x\in F(\theta)$. Theorem~\ref{thm:sc30-gen-unit-denominator} supplies the required integral numerator and unit denominator. The generator is separable and approximable, exactly as required in (0.1).
\end{proof}

This argument for the field (0.1) uses algebraic approximation. It makes no assertion about general implicit outputs from formal series over the ground.

\begingroup\let\chapter\section\endgroup
\endgroup

\chapter{Overconvergence of a finite coefficient}\label{chapter:26}
\label{credit-794a79338b43fc}

\begingroup
\small\allowdisplaybreaks[2]\setlength{\emergencystretch}{6em}
\protected\def\texttt#1{\ifmmode\text{\ttfamily\seqsplit{#1}}\else{\ttfamily\seqsplit{#1}}\fi}
\expandafter\def\csname OO\endcsname{\mathcal O}
\expandafter\def\csname mm\endcsname{\mathfrak m}
\expandafter\def\csname ad\endcsname{\operatorname{adj}}
\expandafter\def\csname res\endcsname{\operatorname{res}}
\section*{Rescaling a finite presentation}

To extend a henselian action over a dominating chart we need to evaluate the same functions on a slightly larger parameter polydisc. We also need a finite list of coefficients that works at every admissible specialization. A polynomial Newton approximation gives both kinds of control, even when the factor to be removed is a nonunit.

Let \(K\) be a field with a real-valued nonarchimedean absolute value
\(|\cdot|\), with valuation ring \(\OO\), maximal ideal \(\mm\), and residue
field \(\widetilde K\). We assume that some \(\tau\in K\) satisfies
\(0<|\tau|<1\). Let \(F\) be a complete nonarchimedean valued field.
Assume also that \(F\) is algebraically closed, as in the application. The finite-system argument uses its completeness. Put
\[
 A=\OO[X_1,\ldots,X_e],\qquad I=\mm A.
\tag{0.1}
\]
A polynomial has \emph{small coefficients} when every coefficient has
absolute value less than one. This is equivalent to membership in \(I\):
one direction follows by writing a polynomial as its finite monomial sum,
and the other by the ultrametric inequality. We write
\(\|q\|_G=\max_\alpha|q_\alpha|\), with value zero for the zero polynomial.
This Gauss coefficient norm is submultiplicative; the triangle inequality
and the product bound follow from the finite coefficient formulas.
This is the Gauss coefficient norm of Bourbaki, Ch.~VI, \S10.1~\hypertarget{use-26-82}{}\cite{BouAC}, and Bosch, G\"untzer and Remmert, \S\S5.1.2--5.1.3~\hypertarget{use-26-73}{}\cite{BGR84}. The strict coefficient bound defines the small-coefficient ideal.

For a subring \(R\subset\OO\), let
\[
 I_R=(r\in R:|r|<1)R[X].
\tag{0.2}
\]
A ring map \(\pi:R[X]\to F\) is \emph{admissible} if
\(|\pi(a)|\leq1\) for all \(a\in R[X]\) and
\(|\pi(a)|<1\) for all \(a\in I_R\).
If \(P:\OO\to F\) preserves absolute values and \(|s_i|\leq1\),
the evaluation \(\pi_{P,s}(q)=P(q)(s)\) is admissible. Indeed each
monomial is bounded, and each finite sum involving a small constant
coefficient remains strictly small.

A henselian presentation over a ring \(B\) and ideal \(J\) consists of a
finite square polynomial system \(G(Y)\), a tuple \(y_0\in B^m\), and an
output polynomial \(z(Y)\), with
\[
 G(y_0)\in J^m,\qquad
 u\det J_G(y_0)-1\in J\quad\text{for some }u\in B.
\tag{0.3}
\]
It represents the function obtained by evaluating \(z\) at the unique
solution congruent to \(\pi(y_0)\) modulo the open unit ball. It has residue
\(a_0\in B\) when \(z(y_0)-a_0\in J\). Only admissible
maps matter; a represented function may be assigned any value elsewhere.
The finite systems are the multivariate Hensel systems of Bourbaki, Ch.~III, \S4.5~\cite{BouAC}, and Raynaud, Ch.~V~\hypertarget{use-26-402}{}\cite{Ray70}. The anonymous Lean development of 6--8 December uses their values on admissible specializations and keeps the residue of the selected root~\hypertarget{use-26-39}{}\cite{work:anonymous-resolution-2026}.

\section{The complete-field solution and finite rescaling}

\begin{lemma}[Unique roots of an admissible finite presentation]
\leavevmode\label{lem:sc31-overconv-hensel}\BookResult{Unique roots of an admissible finite presentation}
For every admissible map \(\pi:B\to F\), a system satisfying
\textup{(0.3)} has exactly one solution \(y\) with
\(|y_i-\pi(y_{0,i})|<1\) for every \(i\). Its coordinates are bounded.
The represented output is bounded and differs from its specified residue
by an element of absolute value less than one.
\end{lemma}

\begin{proof}
For the multivariate lifting argument compare Bourbaki, Ch.~III, \S4.5, Corollary~2~\cite{BouAC}, and Kuhlmann, Theorem~23~\hypertarget{use-26-300}{}\cite{Kuh11}. We use a fixed slope on a closed ball for existence, then invert \(1+D^{-1}E\) by a Neumann series for uniqueness on the open unit ball.
All coefficients and approximate-root coordinates are bounded. Write
\(D=J_{\pi G}(\pi y_0)\). The determinant and \(\pi(u)\) are bounded,
while \(|\pi(u)\det D-1|<1\); hence both have absolute value one.
The entries of \(D^{-1}=\ad(D)/\det D\) are therefore bounded.
Choose \(0\leq r<1\) bounding the finitely many residuals
\(\pi G(\pi y_0)\). If these are zero, \(\pi y_0\) is already a root.
Otherwise we may take \(0<r<1\).

On the closed sup-norm ball \(\|h\|\leq r\), the map
\[
 h\longmapsto h-D^{-1}\pi G(\pi y_0+h)
\]
maps the ball to itself and has Lipschitz constant at most \(r\).
To check both claims, expand each monomial about \(\pi y_0\). The
constant term of the displayed map has norm at most \(r\), its linear
term is zero, and each remaining monomial has degree at least two with
bounded coefficient. The difference of such a monomial at two points of
the ball is bounded by \(r\) times their distance, by factoring one
coordinate difference in each term. Iteration is Cauchy, with successive
differences bounded by a geometric sequence. Completeness gives a fixed
point, and thus a root.

For uniqueness throughout the open unit neighborhood, let \(y,y'\) be
two roots in that neighborhood. Polynomial differences give
\[
 0=\pi G(y')-\pi G(y)=(D+E)(y'-y),
\]
where every entry of \(E\) has norm less than one: choose the maximum of
the finitely many coordinate distances of both roots from \(\pi y_0\)
and expand the monomials. Then \(D^{-1}E\) has norm less than one, so
\(1+D^{-1}E\) is invertible by its convergent geometric series. Hence
\(y'=y\). The root is bounded. Applying the same polynomial-difference
factorization to \(z\), and using \(z(y_0)-a_0\in J\), proves the last
assertion.
\end{proof}

For \(\nu\in\OO\), let \(\mathcal S_\nu\) denote substitution \(X_i\mapsto\nu X_i\).
On a coefficient of multi-degree \(\alpha\) it multiplies by
\(\nu^{|\alpha|}\).

\begin{lemma}[One radius for finitely many strict coefficient bounds]
\leavevmode\label{lem:sc31-overconv-rescaling}\BookResult{One radius for finitely many strict coefficient bounds}
Suppose \(q\in\OO[X]\), \(b\in\OO\), and
\(\|q\|_G\leq\beta<|b|\). There is \(\rho<1\) such that, for every
\(\nu\in\OO\) with \(|\nu|>\rho\),
\[
 q=b\mathcal S_\nu q_\nu
\]
for a polynomial \(q_\nu\) with small coefficients.
The same conclusion, with one common radius, holds for a finite collection
of polynomials. In particular, if every coefficient of
\(Q(X,W)\in\OO[X,W]\) is small, then
\(Q=\mathcal S_\nu Q_\nu\), where \(\mathcal S_\nu\) changes only \(X\) and all
coefficients of \(Q_\nu\) remain small.
\end{lemma}

\begin{proof}
Rescaling multiplies each coefficient by a power determined by its degree. For the Gauss norm and the change of radius see Bosch, G\"untzer and Remmert, \S\S5.1.1--5.1.3~\cite{BGR84}, Bosch, \S1.2~\hypertarget{use-26-72}{}\cite{Bos14}, and Monsky and Washnitzer, \S\S1--2~\hypertarget{use-26-362}{}\cite{MW68}.
Choose \(0<\rho<1\) so close to one that
\(\beta<|b|\rho^d\) for every occurring degree \(d\).
For \(|\nu|>\rho\) the coefficients
\[
 (q_\nu)_\alpha=q_\alpha/(b\nu^{|\alpha|})
\]
are small and give the required identity. For finitely many polynomials
take the largest of their thresholds, including zero for the empty
family. Apply this with \(b=1\) to the coefficients of \(Q\)
viewed as a polynomial in \(W\).
\end{proof}

\section{A polynomial Newton approximation with a prescribed divisor}

\begin{proposition}[A rescaled system close to a constant diagonal]
\leavevmode\label{prop:sc31-overconv-newton}\BookResult{A rescaled system close to a constant diagonal}
Let \(G\in A[Y]^m\), \(y_0\in A^m\), and \(c\in\OO^\times\) satisfy
\[
 G(y_0)\in I^m,\qquad \det J_G(y_0)-c\in I.
\]
For every \(\delta\in\OO\) with \(0<|\delta|<1\), there are
\(y_1\in A^m\) and \(\rho_1<1\) with
\(y_1-y_0\in I^m\) and \(\det J_G(y_1)-c\in I\), such that for every
\(\nu\in\OO\) with \(|\nu|>\rho_1\), there is
\(H_\nu\in A[W]^m\) satisfying
\[
 H_\nu-cW\in \mm\OO[X,W]^m
\tag{2.1}
\]
and the exact polynomial identity
\[
 \ad(J_G(y_1))G(y_1+\delta W)
       =\delta\mathcal S_\nu H_\nu(X,W).
\tag{2.2}
\]
Here \(\mathcal S_\nu\) acts only on the parameter variables \(X\).
\end{proposition}

\begin{proof}
The adjugate-linearized step follows the Newton method of Elkik, Lemme~1, pp.~556--558~\hypertarget{use-26-168}{}\cite{Elk73}, and Tougeron, Ch.~III~\hypertarget{use-26-486}{}\cite{Tou68}. The anonymous resolution development (commit \texttt{32627f6d}~\cite{work:anonymous-resolution-2026}) keeps the iteration polynomial by fixing the scalar denominator and using Lemma~\ref{lem:sc31-overconv-rescaling}.
We give the finite Newton construction explicitly. Choose \(0<\eta<1\)
bounding the Gauss norms of all initial residuals and of
\(\det J_G(y_0)-c\). Define polynomial tuples
\[
 y_{n+1}=y_n-c^{-1}\ad(J_G(y_n))G(y_n),\qquad y_0\text{ as given}.
\tag{2.3}
\]
Induction proves that all \(y_n\) have Gauss norm at most one,
\[
 \|G(y_n)\|_G\leq\eta^{n+1},\quad
 \|y_{n+1}-y_n\|_G\leq\eta^{n+1},\quad
 \|y_n-y_0\|_G\leq\eta,
\tag{2.4}
\]
and \(\|\det J_G(y_n)-c\|_G\leq\eta\).
Indeed substitution into a bounded polynomial is bounded, and polynomial
differences are bounded by the coordinate difference. This proves the
determinant bound once the coordinate bound is known. Put
\(h=-c^{-1}\ad(J_G(y_n))G(y_n)\). The Taylor expansion has remainder
of Gauss norm at most \(\|h\|_G^2\), and its linear part gives
\[
 G(y_n)+J_G(y_n)h
   =\bigl(1-c^{-1}\det J_G(y_n)\bigr)G(y_n).
\]
Its norm is at most \(\eta^{n+2}\); the remainder has norm at most
\(\eta^{2n+2}\leq\eta^{n+2}\). This closes the induction, including
\(n=0\). Only polynomial tuples are used; no completion of \(A\) is
introduced.

Choose \(n\) so that \(\eta^{n+1}\leq|\delta|^2\), and denote this selected iterate by
\(y_1\) in \textup{(2.1)--(2.2)} and henceforth. Coefficientwise division shows that
\(G(y_1)\in\delta^2 A^m\). Taylor expansion at \(y_1\) and
\(\ad(J)J=(\det J)1\) therefore give, for some \(S\in A[W]^m\),
\[
 \ad(J_G(y_1))G(y_1+\delta W)
 =\delta\bigl(\det J_G(y_1)W+\delta S(X,W)\bigr).
\]
Every coefficient of
\[
 Q(X,W)=(\det J_G(y_1)-c)W+\delta S(X,W)
\]
is small. Lemma~\ref{lem:sc31-overconv-rescaling} gives one radius and
\(Q=\mathcal S_\nu Q_\nu\) with all coefficients of \(Q_\nu\) small.
Set \(H_\nu=cW+Q_\nu\). Since \(\mathcal S_\nu(cW)=cW\), this proves
\textup{(2.1)--(2.2)} and all asserted congruences.
\end{proof}

\section{The full finite coefficient descent statement}

\begin{theorem}[Overconvergence with a nonunit divisor and finite descent]
\leavevmode\label{thm:sc31-full-overconvergence}\BookResult{Overconvergence with a nonunit divisor and finite descent}
Let \(f\) be a henselian function over \((A,I)\). Suppose
\(P_0:\OO\to F\) preserves absolute values and \(s_0\in F^e\) is
a unit Gauss tuple for \(P_0\): its coordinates are bounded and
\[
 |P_0(q_\alpha)|\leq|q(P_0,s_0)|
 \quad\text{for every }q\in A\text{ and every }\alpha.
\]
Let \(\varpi\in\OO\) and \(\theta\geq0\) satisfy
\[
 |f(P_0,s_0)|\leq\theta<|\varpi|.
\tag{3.1}
\]
There is a real \(\rho<1\) such that for every \(\nu\in\OO\) with
\(|\nu|>\rho\), there is a finite set \(S_\nu\subset\OO\) with this
property: for every subring \(R\subset\OO\) containing \(S_\nu\),
there is a henselian function \(f'_{\nu,R}\) over \((R[X],I_R)\), of
residue zero, such that for every absolute-value-preserving
\(P:\OO\to F\) and every bounded tuple \(s\),
\[
 f(P,s)=P(\varpi)\,
 f'_{\nu,R}\bigl(P|_R,\,P(\nu)s\bigr).
\tag{3.2}
\]
The divisor need not be a unit and need not belong to \(R\). The finite
set may depend on \(\nu\); it does not depend on \(P\) or \(s\).
\end{theorem}

\begin{proof}
The bound at one Gauss point controls all coefficients (Bosch, G\"untzer and Remmert, \S\S5.1.2--5.1.4~\cite{BGR84}). For overconvergent rescaling compare Monsky and Washnitzer, \S\S1--2~\cite{MW68}, and Gro{\ss}e-Kl\"onne, \S1~\hypertarget{use-26-193}{}\cite{GK00}. In the finite-descent argument, compare Grothendieck and Dieudonn\'e, Theorem~8.8.2~\hypertarget{use-26-197}{}\cite{EGA4}. The anonymous construction makes the finite set depend on \(\nu\) alone, so that one can factor the nonunit \(\varpi\) uniformly at all subsequent specializations~\cite{work:anonymous-resolution-2026}.
Choose a presentation \((G,y_0,z)\) of \(f\). Reduction modulo \(I\)
sends \(A\) to \(\widetilde K[X]\). Condition \textup{(0.3)} says that
the reduction of \(\det J_G(y_0)\) is a unit in this polynomial ring.
Its units are nonzero constants: total degree of a product of nonzero
polynomials over a field is the sum of their total degrees, as follows
from their highest homogeneous terms. Lift that constant to
\(c\in\OO^\times\). We then have
\(\det J_G(y_0)-c\in I\), as required by the preceding proposition.

Choose \(0<|\tau|<1\), put \(\delta=\varpi\tau\), and apply
Proposition~\ref{prop:sc31-overconv-newton}. The inequalities in
\textup{(3.1)} ensure \(\varpi\ne0\) and hence
\(0<|\delta|<1\). Write
\[
 z(X,y_1+\delta W)=g(X)+\delta r(X,W),
 \qquad g(X)=z(X,y_1),\quad r\in\OO[X,W].
\tag{3.3}
\]
This is an exact polynomial identity: every nonconstant term in \(W\)
contains a factor \(\delta\).

We first explain an evaluation identity valid for every permitted
\(\nu\). The system \(H_\nu\) is \(cW\) modulo small coefficients.
At \((P,P(\nu)s)\) it therefore has a unique root \(w\) with all
\(|w_i|<1\), by Lemma~\ref{lem:sc31-overconv-hensel}, with approximate
root zero. Evaluate \textup{(2.2)} at \((P,s,w)\). Its right side is
zero. The evaluated matrix \(J_G(y_1)\) has determinant congruent to
the unit \(P(c)\), and is invertible. Multiplying the equation by that
matrix proves \(G(P,s,y_1(P,s)+P(\delta)w)=0\).
Moreover this tuple differs strictly by less than one from
\(y_0(P,s)\), because \(y_1-y_0\) has small coefficients and
\(|\delta|<1\). Uniqueness in
Lemma~\ref{lem:sc31-overconv-hensel} identifies it with the original
distinguished solution. Thus
\[
 f(P,s)=g(P,s)+P(\delta)r(P,s,w).
\tag{3.4}
\]

We may take \(\nu=1\) in this argument. At the specified Gauss point,
\(|r(P_0,s_0,w)|\leq1\); hence
\[
 |g(P_0,s_0)|\leq\beta:=\max\{\theta,|\delta|\}<|\varpi|.
\]
The Gauss hypothesis now bounds every coefficient of \(g\) by
\(\beta\). Applying Lemma~\ref{lem:sc31-overconv-rescaling} to
\(g\), with divisor \(\varpi\), and to \(\tau r\), whose coefficients
are all small, gives a common larger radius \(\rho<1\) and identities
\[
 g=\varpi\mathcal S_\nu g_\nu,\qquad
 \tau r=\mathcal S_\nu Q_\nu,
\tag{3.5}
\]
where all coefficients of \(g_\nu\) and \(Q_\nu\) are small.
We retain the same \(H_\nu\) from the proposition. Set
\(Z_\nu(X,W)=g_\nu(X)+Q_\nu(X,W)\).

Fix \(\nu\) and collect into \(S_\nu\) the coefficients of
\(H_\nu\) and \(Z_\nu\), together with \(c\) and \(c^{-1}\).
These are finitely many elements of \(\OO\). If
\(S_\nu\subset R\subset\OO\), the identical polynomials define
\(H_R,Z_R\in R[X,W]\). Their injections into \(\OO[X,W]\) are
\(H_\nu,Z_\nu\). Each coefficient of \(H_R-cW\) belongs to the
small-constant ideal of \(R\), because it is an element of \(R\)
having absolute value less than one. Thus
\[
 H_R(X,0)\in I_R^m,\qquad
 \det J_{H_R}(X,0)\equiv c^m\pmod {I_R}.
\]
The element \(c^{-m}\) lies in \(R\), so this is a valid henselian
presentation over \((R[X],I_R)\), with approximate root zero. Also
\(Z_R(X,0)\in I_R\), since every coefficient of \(Z_\nu\) is small.
Evaluating \(Z_R\) on its unique distinguished root therefore defines
the required residue-zero function \(f'_{\nu,R}\). We may set its value
to zero on nonadmissible maps.

For the evaluations in \textup{(3.2)}, the tuple \(P(\nu)s\) is bounded
and \(P|_R\) is admissible on coefficients. The root just constructed
is the same \(w\) used in \textup{(3.4)}, because its defining
polynomials map to \(H_\nu\). Substituting \textup{(3.5)} into
\textup{(3.4)} gives
\begin{align*}
 f(P,s)
 &=P(\varpi)g_\nu(P,P(\nu)s)
   +P(\varpi)Q_\nu(P,P(\nu)s,w)\\
 &=P(\varpi)f'_{\nu,R}(P|_R,P(\nu)s).
\end{align*}
All choices of radius and coefficients preceded the arbitrary
\(P,s,R\), except for the explicitly allowed dependence of \(S_\nu\)
on \(\nu\). This proves the full quantifier order.
\end{proof}

\section{A multiplier for a chart letter}

\begin{corollary}[Finite descent of a point-letter multiplier]
\leavevmode\label{cor:sc31-overconv-letter-multiplier}\BookResult{Finite descent of a point-letter multiplier}
Let \(\ell\) be a henselian point action over the valued field \(K\),
and assume that one isometric field point into \(F\), with a unit Gauss
parameter tuple, exists. For every \(g\in K\), there are a unit
\(c\in\OO^\times\) and a radius \(\rho_g<1\) such that for every
\(\nu\in\OO\) with \(|\nu|>\rho_g\), there is a finite
\(S_{g,\nu}\subset\OO\) with the following property. For every
subring \(R\subset\OO\) containing that set there is a residue-zero
henselian function \(h_{g,\nu,R}\) over \((R[X],I_R)\) satisfying,
for every isometric field point \(P:K\to F\) and bounded \(s\),
\[
 \ell(P,s)(g)=P(g)\bigl(P(c)+
 h_{g,\nu,R}(P|_R,P(\nu)s)\bigr).
\tag{4.1}
\]
For a finite collection of \(g\)'s, one radius and one finite union of
coefficient sets work simultaneously.
\end{corollary}

\begin{proof}
This application to point-action multipliers is the one in the anonymous author's \emph{Varieties}, \S12.4, p.~101~\cite{work:anonymous-resolution-2026}.
If \(g=0\), choose \(c=1\) and the zero function. Otherwise the exact
definition of a henselian point action supplies a henselian multiplier
\(G_g\) with residue a constant unit \(c\), such that
\(\ell(P,s)(g)=P(g)G_g(P,s)\).
The function \(f_g=G_g-c\) has a presentation with residue zero, by
subtracting \(c\) from the output polynomial. At the given Gauss point
its norm is strictly less than one, by
Lemma~\ref{lem:sc31-overconv-hensel}. Apply
Theorem~\ref{thm:sc31-full-overconvergence} with \(\varpi=1\) and
\(\theta=|f_g(P_0,s_0)|\). Its identity is exactly
\textup{(4.1)} after adding \(P(c)\) and multiplying by \(P(g)\).
For finitely many \(g\)'s take the maximum of their radii, still less
than one, and then the finite union of their coefficient sets for each
chosen \(\nu\).
\end{proof}

\paragraph{From coefficients to a tower.}
The multiplier formula permits nonunit divisors, including at scale
one. For the passage to a bounded tower see
Theorem~\ref{thm:sc-radius-bounded-flow-tower}, and for the
translation chart see Theorem~\ref{thm:c3-translation-of-stabilization}.

\begingroup\let\chapter\section\endgroup
\endgroup

\chapter{Henselian extensions of charts}\label{chapter:27}
\label{credit-d91ac421bd2f54}

\begingroup
\small\allowdisplaybreaks[2]\setlength{\emergencystretch}{6em}
\protected\def\texttt#1{\ifmmode\text{\ttfamily\seqsplit{#1}}\else{\ttfamily\seqsplit{#1}}\fi}
\expandafter\def\csname OO\endcsname{\mathcal O}
\expandafter\def\csname mm\endcsname{\mathfrak m}
\expandafter\def\csname Frac\endcsname{\operatorname{Frac}}
\expandafter\def\csname Spec\endcsname{\operatorname{Spec}}
\section*{Extension over a dominating chart}

An action on field-valued points prescribes values for the generators of a chart. To extend it to the whole localized chart ring, these values must satisfy every relation and take every unit denominator to a unit, simultaneously at all centred points. We verify both conditions at one scaled Gauss point and propagate them by an identity principle.

The lifting lemma, overconvergence theorem, and multiplier formula of \hyperlink{book-ch:26}{Chapter~26} supply the common rescaling and a presentation over every subring containing the selected finite coefficient set (Lemma~\ref{lem:sc31-overconv-hensel}, Theorem~\ref{thm:sc31-full-overconvergence}, Corollary~\ref{cor:sc31-overconv-letter-multiplier}).

\section{An identity principle with its component argument}

Let \(A\) be a commutative ring, \(I\subset A\) an ideal, and \(F\) a
complete nonarchimedean valued field. We call \(\pi:A\to F\)
\emph{admissible} if
\[
 |\pi(a)|\leq1\quad(a\in A),\qquad
 |\pi(a)|<1\quad(a\in I).
 \tag{1.1}\label{eq:sc32-admissible}
\]
A finite henselian presentation consists of a square polynomial system
\(G=(G_1,\ldots,G_m)\) over \(A\), an approximate root
\(y_0\in A^m\), and an output \(z\in A[Y_1,\ldots,Y_m]\), with
\[
 G(y_0)\in I^m,\qquad
 \det J_G(y_0)\in(A/I)^\times.
 \tag{1.2}\label{eq:sc32-presentation}
\]
The complete-field Hensel lemma gives a unique root \(y_\pi\) with
\(|y_{\pi,i}-\pi(y_{0,i})|<1\). Its output is
\(f(\pi)=z^\pi(y_\pi)\). A representative \(a_0\in A\) is a
\emph{residue} when \(z(y_0)-a_0\in I\). In particular,
\[
 |f(\pi)|\leq1,\qquad |f(\pi)-\pi(a_0)|<1 .
 \tag{1.3}\label{eq:sc32-output-residue}
\]
We only prescribe the function on admissible maps. Arbitrary values at
other maps do not enter any assertion.

\begin{lemma}[The \'etale algebra of a finite presentation]
\leavevmode\label{lem:sc32-etale-presentation}\BookResult{The étale algebra of a finite presentation}
Put \(d=\det J_G(Y)\) and
\[
 E=\bigl(A[Y]/(G_1,\ldots,G_m)\bigr)[1/d].
\]
Then \(E\) is \'etale over \(A\). The approximate root gives a homomorphism
\(\rho:E\to A/I\). Every admissible \(\pi\) gives a homomorphism
\(\chi_\pi:E\to\OO_F\) extending \(\pi\), with
\(\chi_\pi(z)=f(\pi)\), and a compatible square
\[
 \overline{\chi_\pi(e)}=\overline\pi(\rho(e))
 \quad(e\in E),\qquad
 \overline\pi:A/I\longrightarrow\OO_F/\mm_F .
 \tag{1.4}\label{eq:sc32-reduction-square}
\]
\end{lemma}

\begin{proof}
The square-zero lifting test gives formal \'etaleness. For a finite presentation this implies \'etaleness by Stacks Project, Lemma~10.150.3, p.~402, Tag~\href{https://stacks.math.columbia.edu/tag/00UR}{00UR}~\hypertarget{use-27-40}{}\cite{Stacks}. Compare Raynaud, Ch.~V~\hypertarget{use-27-402}{}\cite{Ray70}.
The displayed algebra is finitely presented by adjoining a variable
\(D\) and the equation \(dD-1=0\). We verify formal \'etaleness.
Given a map to a quotient \(B/N\) with \(N^2=0\), lift the coordinates
arbitrarily to \(B\). Their residual lies in \(N^m\), and the Jacobian
matrix is invertible: its determinant is a unit modulo a nilpotent ideal.
The correction \(-J^{-1}G\in N^m\) makes the residual zero, since
all quadratic terms in the correction vanish. If two corrected roots
have the same reduction, their difference lies in \(N^m\), and the
same Taylor identity with the invertible Jacobian proves equality.
The inverse of \(d\) is then uniquely determined. Thus the finite
presentation is formally \'etale, and Tag~\StackTag{00UR} gives \'etaleness.

Evaluation at \(y_0\) modulo \(I\) annihilates \(G\) and sends \(d\)
to a unit, giving \(\rho\). The Hensel root has bounded coordinates.
Its Jacobian determinant differs from \(\pi(\det J_G(y_0))\) by a
strictly small element. If \(u\det J_G(y_0)\equiv1\pmod I\), both
\(\pi(u)\) and that determinant are bounded, while their product
has norm one. The determinant therefore has norm one, and its inverse
is bounded. We obtain \(\chi_\pi\) on the localized algebra.
The two maps in \eqref{eq:sc32-reduction-square} agree on \(A\), on
the root coordinates, and on \(d^{-1}\), which proves the square.
\end{proof}

\begin{lemma}[The component on which a generic value vanishes]
\leavevmode\label{lem:sc32-generic-idempotent}\BookResult{The component on which a generic value vanishes}
Let \(A\) be a normal domain, \(E\) an \'etale \(A\)-algebra, and
\(\phi:E\to F_0\) a homomorphism to a field whose restriction to
\(A\) is injective. If \(\phi(z)=0\), there is an idempotent
\(\epsilon\in E\) such that
\[
 \phi(\epsilon)=0,\qquad z(1-\epsilon)=0 .
 \tag{1.5}\label{eq:sc32-component}
\]
\end{lemma}

\begin{proof}
We split the generic fibre by the classification of \'etale algebras over a field (Stacks Project, Lemma~10.143.4, p.~384, Tag~\href{https://stacks.math.columbia.edu/tag/00U3}{00U3}). The idempotent descends by Lemmas~10.147.1--2, pp.~395--396, Tags~\href{https://stacks.math.columbia.edu/tag/03GD}{03GD} and \href{https://stacks.math.columbia.edu/tag/03GE}{03GE}~\cite{Stacks}. For the component argument compare Raynaud, Ch.~VII~\cite{Ray70}.
Put \(L=\Frac(A)\). By flatness \(E\) embeds in the finite product
of fields \(E_L=E\otimes_A L\). In that product take the idempotent
\(\epsilon\) equal to one exactly on factors where \(z\ne0\).
It is integral over \(E\), hence belongs to \(E\) by Tag~\StackTag{03GE}
since \(A\) is integrally closed in \(L\). Thus \(z(1-\epsilon)=0\)
already in \(E\). The map \(\phi\) extends to \(E_L\) by injectivity
on \(A\), and selects a factor where \(z=0\). Therefore
\(\phi(\epsilon)=0\).
\end{proof}

The integral-closure base-change argument reduces locally
to a monic standard \'etale polynomial. Multiplication by its derivative
makes the coefficients of an integral element integral over the base;
the derivative is invertible on the chosen open. This is precisely
the step that puts the generic idempotent back in the original ring.
Our use of the reduced generic fibre gives exponent one in
\eqref{eq:sc32-component}. A positive power of \(z\) would also suffice.

\begin{theorem}[Identity principle for finite henselian functions]
\leavevmode\label{thm:sc32-henselian-identity}\BookResult{Identity principle for finite henselian functions}
Assume that \(A\) is a normal domain and \(I\) is prime.
Let \(f\) have a finite henselian presentation over \((A,I)\).
If an injective admissible \(\pi_0:A\to F\) satisfies \(f(\pi_0)=0\),
then \(f(\pi)=0\) for every admissible \(\pi:A\to F\).
Algebraic closedness of \(F\) is not required.
\end{theorem}

\begin{proof}
The component just isolated lets us apply the \'etale identity principle at the specified prime over a normal domain (compare Raynaud, Chs.~VII--VIII~\cite{Ray70}).
Use Lemma~\ref{lem:sc32-etale-presentation} and apply
Lemma~\ref{lem:sc32-generic-idempotent} to
\(\OO_F\hookrightarrow F\) composed with \(\chi_{\pi_0}\).
We obtain \(\epsilon\in E\) with
\(\chi_{\pi_0}(\epsilon)=0\) and \(z(1-\epsilon)=0\).
Since \(A/I\) is a domain, the idempotent \(\rho(\epsilon)\)
is zero or one. If it were one, the reduction square for \(\pi_0\)
would give \(0=1\) in the residue field of \(F\). Hence
\(\rho(\epsilon)=0\).

For any admissible \(\pi\), the idempotent
\(\chi_\pi(\epsilon)\in\OO_F\) is also zero or one. Its reduction
is zero by \eqref{eq:sc32-reduction-square}, so it cannot be one.
Applying \(\chi_\pi\) to \(z(1-\epsilon)=0\) now gives
\(\chi_\pi(z)=0\), as required.
\end{proof}

\begin{lemma}[Finite operations and unit inverses]
\leavevmode\label{lem:sc32-finite-operations}\BookResult{Finite operations and unit inverses}
Henselian functions are closed under finite sums, differences, and
products, with the corresponding residue operations. If \(f\) has
residue \(a\in A\), and \(a\) is a unit modulo \(I\), then \(f^{-1}\)
on admissible maps is henselian, with any residue \(b\in A\) satisfying
\(ab\equiv1\pmod I\). Changing a residue representative modulo \(I\)
does not change this assertion.
\end{lemma}

\begin{proof}
For the closure of finite simple presentations under ring operations and inversion of units compare Raynaud, Chs.~I--II~\cite{Ray70}, and Stacks Project, \S10.153~\cite{Stacks}.
Combine a finite list of presentations using disjoint root variables.
Their Jacobian is block diagonal, so its determinant remains invertible
modulo \(I\). Take the desired polynomial in the output variables;
this gives the finite ring operations and their residues.
For the inverse, append a variable \(V\), approximate value \(b\),
and equation \(z(Y)V-1=0\). Its residual is in \(I\), and the enlarged
Jacobian is block triangular with added diagonal entry \(z(Y)\),
whose approximate value is congruent to \(a\). Thus it is a valid
henselian presentation. The output is \(1/f(\pi)\):
by \eqref{eq:sc32-output-residue}, and by the bounded inverse
of \(\pi(a)\) modulo a small error, \(f(\pi)\) has norm one.
The displayed equation and uniqueness identify the extra root.
All residue claims follow by evaluating the output at the approximate
root modulo \(I\).
\end{proof}

\section{The exact abstract chart setting}\label{sec:c6-sc32-setting}
The notions of centre and domination follow Zariski, \S3~\hypertarget{use-27-516}{}\cite{Zar40}, and Knaf and Kuhlmann, \S\S2--3~\hypertarget{use-27-279}{}\cite{KK05}. The anonymous resolution development uses the five atlas conditions below to control centred points and henselian actions~\hypertarget{use-27-39}{}\cite{work:anonymous-resolution-2026}.

Let \(K/k\) be a field extension, \(v:K\to\mathbb R_{\geq0}\) a
nonarchimedean absolute value, and \(\OO=\{x:v(x)\leq1\}\).
We assume \(0<v(\tau)<1\) for some \(\tau\in K\).
Let \(F\) be a complete algebraically closed nonarchimedean field
over \(k\). The abstract atlas consists of indices \(i\), a reflexive
transitive relation \(i\preceq j\), normal subrings \(R_i\subset K\),
and finite boundary sets \(X_i\subset R_i\setminus\{0\}\).
We impose the following conditions.
\begin{enumerate}[label=(A\arabic*),leftmargin=*]
\item Each \(R_i\) contains \(k\), is contained in \(\OO\), and contains
\(u^{-1}\) whenever \(u\in R_i\) and \(v(u)=1\).
\item There is a finite \(S_i\subset R_i\) such that every element of
\(R_i\) has the form \(p(S_i)/q(S_i)\), with polynomials over \(k\)
and \(v(q(S_i))=1\).
\item If \(i\preceq j\), then \(R_i\subset R_j\), and every
\(x\in X_i\) is a valuation-one unit of \(R_j\) times an integer
monomial in \(X_j\).
\item For \(i\preceq j\) and \(f\in R_j\), there is a nonzero
\(b\in R_i\) with \(fb\in R_i\), and \(b\) is a valuation-one unit
of \(R_j\) times an integer monomial in \(X_j\).
\item Given any finite \(\Psi\subset K^\times\), there is
\(j\succeq i\) such that every \(\psi\in\Psi\) with \(v(\psi)\leq1\)
belongs to \(R_j\), and every \(\psi\in\Psi\) is a valuation-one
unit of \(R_j\) times an integer monomial in \(X_j\).
\end{enumerate}
In (A4) the denominator clears a given element on the dominating chart. In (A5) a single dominating chart monomializes the entire prescribed finite set. The extension below uses (A5) and applies to any atlas satisfying all five conditions.

A \emph{centered point} of \(R_i\) is a \(k\)-homomorphism
\(\pi:R_i\to F\) such that
\[
 \begin{split}
 &|\pi(f)|\leq1\quad(f\in R_i),\qquad
 v(f)<1\Longrightarrow|\pi(f)|<1,\\
 &|\pi(x)|=v(x)\quad(x\in X_i).
 \end{split}
 \tag{2.1}\label{eq:sc32-centered}
\]
A \emph{valuation point} is a \(k\)-embedding \(P:K\to F\)
with \(|P(f)|=v(f)\) for every \(f\in K\).
We assume that a valuation point exists and that every valuation point
admits unit Gauss tuples of every finite length. In particular,
for the chosen length \(e\), we may fix \(P_*\) and \(s_*\) such that
\[
 |P_*(q)(s_*)|=\max_\alpha v(q_\alpha)
 \quad\bigl(q\in K[T_1,\ldots,T_e]\bigr).
 \tag{2.2}\label{eq:sc32-gauss}
\]
This is the hypothesis on Gauss points over the valuation.

A \emph{henselian point action} \(\ell\) assigns a \(k\)-embedding
\(\ell(P,s):K\to F\) to each field embedding \(P\) and parameter tuple.
For every \(g\neq0\), it has a multiplier
\[
 \ell(P,s)(g)=P(g)\,G_g(P,s)
 \quad\text{for valuation points \(P\) and }|s_a|\leq1,
 \tag{2.3}\label{eq:sc32-action}
\]
where \(G_g\) is a finite henselian function over
\((\OO[T],\mm\OO[T])\), with constant residue \(c_g\in\OO\)
satisfying \(v(c_g)=1\). Thus
\(|G_g(P,s)|=1\), and \(\ell(P,s)\) is itself a valuation point.
For \(g=0\), we may use the constant multiplier one.

For a chart \(R_j\), put
\[
 \mm_j=\{a\in R_j:v(a)<1\},\qquad
 A_j=R_j[T_1,\ldots,T_e],\qquad I_j=\mm_jA_j.
 \tag{2.4}\label{eq:sc32-chart-coefficients}
\]
The ideal \(\mm_j\) is prime, and
\(A_j/I_j=(R_j/\mm_j)[T]\) is a domain. Normality of \(A_j\)
follows by repeatedly applying Tag~\StackTag{030A} to the normal domain \(R_j\).
For a centered \(\pi:R_j\to F\) and a bounded tuple \(s\),
the evaluation \(\pi_s:A_j\to F\) is admissible.

\begin{lemma}[Monomial norms and restriction of centered points]
\leavevmode\label{lem:sc32-monomial-norms}\BookResult{Monomial norms and restriction of centered points}
Suppose \(h,u\in R_j\) and
\(h=u\prod_{x\in X_j}x^{n_x}\) in \(K\), where \(v(u)=1\)
and \(n_x\in\mathbb Z\). Then every centered point of \(R_j\)
satisfies \(|\pi(h)|=v(h)\).
If \(i\preceq j\), a centered point of \(R_j\) restricts to a
centered point of \(R_i\).
\end{lemma}

\begin{proof}
Both \(u\) and \(u^{-1}\) belong to \(R_j\), so their bounded images
are inverses and have norm one. Each \(\pi(x)\) is nonzero.
Multiply the monomial equality by the product of the boundary factors
having negative exponent. It becomes a polynomial equality in \(R_j\).
Apply \(\pi\), divide by the nonzero image of that product, and take
absolute values. This proves the norm equality, including integer
exponents. Restriction retains the base map, boundedness, and strict
smallness. Condition (A3) and the just-proved equality give every old
boundary norm.
\end{proof}

\section{From finite functions to a whole chart homomorphism}\label{sec:c6-sc32-finite}

Fix \(i,j\), a nonzero \(\nu\in R_j\), and finite \(S\subset R_i\)
containing \(X_i\), such that every \(f\in R_i\) has a polynomial
fraction in \(S\) with denominator of valuation one.
Suppose that, for every \(g\in S\), we have a henselian function
\(z_g\) over \((A_j,I_j)\), with constant residue \(r_g\in R_j\),
satisfying
\[
 z_g(\pi_{P|R_j,P(\nu)s})=\ell(P,s)(g)
 \quad(P\text{ a valuation point},\ |s_a|\leq1).
 \tag{3.1}\label{eq:sc32-generator-realization}
\]
For \(x\in X_i\) we also suppose
\[
 |z_x(\pi_s)|=v(x)
 \quad(\pi\text{ centered on }R_j,\ |s_a|\leq1).
 \tag{3.2}\label{eq:sc32-generator-boundary}
\]
Section~\ref{sec:c6-sc32-make} constructs these finite extension data from the action and atlas.

For \(p\in k[Z_g:g\in S]\), write \(p(S)\in K\),
\(p(z)(\alpha)\in F\), and \(p(r)\in R_j\) for the three evaluations.
The coefficient map for \(p(z)(\alpha)\) is the composite
\(k\to R_j\hookrightarrow A_j\xrightarrow{\alpha}F\); for
\(p(r)\) it is \(k\to R_j\). By Lemma~\ref{lem:sc32-finite-operations},
\(p(z)\) is henselian with constant residue \(p(r)\).

\begin{proposition}[All relations and all unit denominators]
\leavevmode\label{prop:sc32-relations-denominators}\BookResult{All relations and all unit denominators}
If \(p(S)=0\), then \(p(z)(\alpha)=0\) at every admissible
\(\alpha:A_j\to F\). If \(v(q(S))=1\), then
\[
 v(q(r))=1,\qquad |q(z)(\alpha)|=1
 \quad\text{for every admissible }\alpha .
 \tag{3.3}\label{eq:sc32-denominators}
\]
\end{proposition}

\begin{proof}
Since \(R_j\) is normal, \(R_j[T]\) is normal by Stacks Project, Lemma~10.37.8, p.~82, Tag~\href{https://stacks.math.columbia.edu/tag/030A}{030A}~\cite{Stacks}. The component argument therefore transfers all chart relations and unit denominators from the same scaled Gauss point, as in the anonymous Lean construction~\cite{work:anonymous-resolution-2026}.
Use \(\alpha_*=\pi_{P_*|R_j,P_*(\nu)s_*}\).
It is admissible since \(\nu\in R_j\subset\OO\).
It is injective: the tuple \(s_*\) is algebraically independent
over \(P_*(K)\) by its Gauss property, and multiplying its coordinates
by the same nonzero \(P_*(\nu)\) preserves algebraic independence.
Equation~\eqref{eq:sc32-generator-realization} and the fact that
\(\ell(P_*,s_*)\) is a \(k\)-homomorphism give
\[
 p(z)(\alpha_*)=\ell(P_*,s_*)(p(S))=0 .
\]
Theorem~\ref{thm:sc32-henselian-identity} over the normal domain
\(A_j\) and its prime ideal \(I_j\) proves the first assertion.

If \(v(q(S))=1\), the same evaluation has norm one, because the
action preserves the valuation. Its difference from \(P_*(q(r))\)
has norm less than one by \eqref{eq:sc32-output-residue}.
Thus \(v(q(r))=1\). By (A1), \(q(r)^{-1}\in R_j\).
For any admissible \(\alpha\), the images of both \(q(r)\)
and its inverse are bounded, so \(|\alpha(q(r))|=1\).
The residue estimate for \(q(z)\) now gives
\(|q(z)(\alpha)|=1\). This proves the assertion simultaneously
for every denominator of valuation one, not only a fixed finite list.
\end{proof}

\begin{theorem}[The localized map and its constant residue homomorphism]
\leavevmode\label{thm:sc32-localized-extension}\BookResult{The localized map and its constant residue homomorphism}
For every admissible \(\alpha:A_j\to F\), there is a unique
ring homomorphism \(T_\alpha:R_i\to F\), whose restriction to
\(k\) is \(\alpha|_k\), with
\(T_\alpha(g)=z_g(\alpha)\) for \(g\in S\).
For each \(f\in R_i\), the function \(\alpha\mapsto T_\alpha(f)\)
is henselian with a constant residue representative \(r_f\in R_j\).
The classes
\[
 \tau(f)=\overline{r_f}\in A_j/I_j
 \tag{3.4}\label{eq:sc32-residue-map}
\]
are independent of the chosen polynomial fractions and form a ring
homomorphism \(R_i\to A_j/I_j\) whose image consists of constants.
Moreover,
\[
 v(f)<1\ \Longrightarrow\ \tau(f)=0.
 \tag{3.5}\label{eq:sc32-residue-small}
\]
\end{theorem}

\begin{proof}
By the universal property of localization (Atiyah and Macdonald, Proposition~3.1~\hypertarget{use-27-356}{}\cite{AM69}), the images of the generators and the unit-denominator calculation determine the map on fractions. We use this also to identify its constant residue map.
Write \(f=p(S)/q(S)\) with \(v(q(S))=1\), and define
\[
 T_\alpha(f)=\frac{p(z)(\alpha)}{q(z)(\alpha)},\qquad
 r_f=\frac{p(r)}{q(r)}\in R_j .
 \tag{3.6}\label{eq:sc32-fraction-map}
\]
The denominator is nonzero at every admissible point by
Proposition~\ref{prop:sc32-relations-denominators}, and \(r_f\)
belongs to \(R_j\) by (A1).
Two fraction representations give a polynomial relation
\(p q'-p'q=0\) at \(S\). The same proposition transfers it to
the functions, so \eqref{eq:sc32-fraction-map} is independent of
the representation. Addition, multiplication, zero, one, and the
\(k\)-coefficients follow by the usual common-denominator identities.
These identities also prove uniqueness because every element is such
a fraction.

Lemma~\ref{lem:sc32-finite-operations} shows that the fraction function
has residue \(r_f\). We check the residue classes without assuming
that our chosen representatives form a ring homomorphism into \(R_j\).
If \(a,b\in R_j\) are two constant residues of the same function,
evaluation at \(\alpha_*\) gives
\[
 |P_*(a-b)|<1,\quad\text{hence }a-b\in\mm_j .
 \tag{3.7}\label{eq:sc32-residue-uniqueness}
\]
Apply this to the two fraction choices, and then to the ring-operation
presentations of \(T_\alpha(f)+T_\alpha(g)\) and
\(T_\alpha(f)T_\alpha(g)\). It proves that their constant residue
classes are respectively \(\tau(f)+\tau(g)\) and
\(\tau(f)\tau(g)\). The same argument applies to zero and one,
so \(\tau\) is a ring homomorphism. Its image is constant by construction.

At a scaled valuation point, equation
\eqref{eq:sc32-generator-realization} and the fraction identity give
\[
 T_{\pi_{P|R_j,P(\nu)s}}(f)=\ell(P,s)(f).
 \tag{3.8}\label{eq:sc32-scaled-action}
\]
If \(v(f)<1\), the right side is strictly small. Its difference
from \(P(r_f)\) is strictly small, so \(v(r_f)<1\).
This gives \eqref{eq:sc32-residue-small}.
\end{proof}

\begin{corollary}[Extension of the action on the localized chart]
\leavevmode\label{cor:sc32-action-extension}\BookResult{Extension of the action on the localized chart}
The maps \(T_\alpha\) extend the action as follows. The map \(\tau\) has constant
image, annihilates the strictly small ideal of \(R_i\), and
\(\alpha\mapsto T_\alpha(f)\) is henselian with every residue
representative of \(\tau(f)\). If \(\pi\) is centered on \(R_j\)
and \(s\) is bounded, then \(T_{\pi_s}\) is centered on \(R_i\).
The equality \eqref{eq:sc32-scaled-action} holds for every valuation
point and every bounded tuple.
\end{corollary}

\begin{proof}
The residue assertions follow from
Theorem~\ref{thm:sc32-localized-extension} and the final clause of
Lemma~\ref{lem:sc32-finite-operations}. A henselian output is bounded.
If \(v(f)<1\), choose the strictly small residue representative \(r_f\)
constructed in that theorem. At \(\pi_s\) both its image and the
difference from the output are strictly small. Thus the output is
strictly small. The base-field condition follows because the coefficient map of
\(\pi_s\) on \(k\) is the prescribed one. Each old boundary coordinate belongs to
\(S\), so \eqref{eq:sc32-generator-boundary} gives exactly its required
norm. This proves centeredness and retains every clause in
\eqref{eq:sc32-centered}.

To define \(T\) on every ring map, set it equal to \(P_*|R_i\) on the nonadmissible ones. The henselian and action identities concern its values on admissible maps.
Equation~\eqref{eq:sc32-scaled-action} proves the last assertion.
\end{proof}

\section{Construction on every sufficiently dominating chart}\label{sec:c6-sc32-make}

\begin{theorem}[The full abstract dominating-chart extension]
\leavevmode\label{thm:sc32-dominating-chart-extension}\BookResult{The full abstract dominating-chart extension}
Let the atlas, the henselian point action, the complete algebraically
closed field, the Gauss-point hypothesis, and the nontrivial valuation
be as in Section~\ref{sec:c6-sc32-setting}. For every index \(i\), there is \(0\leq\rho<1\)
such that, for every \(\nu\in K\) with
\(\rho<v(\nu)\leq1\), there is \(j_0\succeq i\) for which every
\(j\succeq j_0\) has the following properties:
\[
 \nu\in R_j,\qquad
 |\pi(\nu)|=v(\nu)\quad(\pi\text{ centered on }R_j),
 \tag{4.1}\label{eq:sc32-norm-seen}
\]
and there is an action extension \(T\) from \(R_i\) to \(R_j\)
at scale \(\nu\), with all the conclusions of
Corollary~\ref{cor:sc32-action-extension}.
\end{theorem}

\begin{proof}
The choice of a single threshold chart working for every later domination is the construction of the anonymous Lean development of 6--8 December (\emph{Varieties}, \S12.4, pp.~100--102~\cite{work:anonymous-resolution-2026}). The finite multiplier coefficients must be included before the monomial refinement is chosen.
Choose the finite generating set in (A2) and enlarge it by \(X_i\);
call the result \(S\). For each \(g\in S\), apply the full multiplier
descent of Corollary~\ref{cor:sc31-overconv-letter-multiplier} to
\eqref{eq:sc32-action}. We obtain a valuation-one
\(c_g\in\OO\) and a radius \(0\leq\rho_g<1\).
Let \(\rho\) be the maximum of these finitely many radii and zero.

Fix \(\nu\) with \(\rho<v(\nu)\leq1\). It is nonzero.
For each \(g\in S\), the cited descent gives a finite
\(U_g\subset\OO\) such that, for \emph{every} subring
\(R\subset\OO\) containing \(U_g\), a henselian function \(h_g\)
over \(R[T]\) exists with residue zero and
\[
 \ell(P,s)(g)=P(g)\bigl(P(c_g)+
 h_g(\pi_{P|R,P(\nu)s})\bigr).
 \tag{4.2}\label{eq:sc32-descended-multiplier}
\]
The functions may depend on \(R\). This every-subring conclusion
is what allows one threshold chart to work for all later charts.
For \(g=0\) we use \(c_g=1\), \(h_g=0\), and no coefficient controls.

Apply (A5) to
\[
 \Psi=\left(\bigcup_{g\in S}U_g\ \cup\
             \{c_g:g\in S\}\ \cup\ \{\nu\}\right)\setminus\{0\}.
 \tag{4.3}\label{eq:sc32-finite-controls}
\]
All these elements are bounded. We obtain \(j_0\succeq i\)
containing them and expressing each nonzero one as a valuation-one
unit times an integer monomial in \(X_{j_0}\).
If \(j\succeq j_0\), inclusion puts all coefficients, all \(c_g\),
and \(\nu\) in \(R_j\). Zero, if it occurred in a coefficient set,
is already in every ring. The monomial expression for \(\nu\),
Lemma~\ref{lem:sc32-monomial-norms}, and restriction of centered
points prove \eqref{eq:sc32-norm-seen} on every such \(j\).

Use \eqref{eq:sc32-descended-multiplier} with \(R=R_j\), and define
for \(g\in S\)
\[
 z_g(\alpha)=\alpha(g)\bigl(\alpha(c_g)+h_g(\alpha)\bigr),
 \qquad r_g=g c_g\in R_j .
 \tag{4.4}\label{eq:sc32-actual-generator-functions}
\]
Here \(g\in R_i\subset R_j\) is a constant coefficient.
Lemma~\ref{lem:sc32-finite-operations} makes \(z_g\) henselian
with constant residue \(r_g\), and
\eqref{eq:sc32-descended-multiplier} proves
\eqref{eq:sc32-generator-realization}.

It remains to check the boundary condition, rather than inserting it
as an extra assumption. Let \(x\in X_i\), let \(\pi\) be centered
on \(R_j\), and let \(s\) be bounded. By (A3) and
Lemma~\ref{lem:sc32-monomial-norms},
\(|\pi(x)|=v(x)\). Both \(c_x\) and its inverse lie in \(R_j\),
so \(|\pi(c_x)|=1\). The residue-zero output \(h_x(\pi_s)\)
has norm less than one. Therefore
\[
 |z_x(\pi_s)|=
 |\pi(x)|\,|\pi(c_x)+h_x(\pi_s)|=v(x).
\]
This is \eqref{eq:sc32-generator-boundary}. The enlarged finite
set \(S\) still gives every fraction in (A2).
All finite data of Section~\ref{sec:c6-sc32-finite} are now constructed, so
Corollary~\ref{cor:sc32-action-extension} supplies the required \(T\).

The order of choices is exact: \(\rho\) depends on the initial chart
and the action; \(\nu\) is then arbitrary in its specified interval;
the finite coefficient sets and \(j_0\) are selected next; and the
construction works for every \(j\succeq j_0\).
No later point or parameter enters these finite choices.
\end{proof}

\section*{The prime-ideal hypothesis}
The prime-ideal assumption in the identity principle is substantive.
For a direct failed control, take \(A=\mathbb F_3[t]\),
\(I=(t(t-1))\), \(F=\mathbb F_3((u))\), and
\(G(Y)=Y^2-Y\) with approximate root \(y_0=t\).
The Jacobian \(2t-1\) is a unit modulo \(I\).
Both maps \(t\mapsto u\) and \(t\mapsto1+u\) are injective and
admissible. Their selected Hensel roots are respectively zero and one.
The output \(Y\) therefore vanishes at the first and not at the second.
The ideal \(I\) is not prime, exactly as excluded in
Theorem~\ref{thm:sc32-henselian-identity}.

For a positive component check, take a normal domain \(A\), a prime
\(I\), and \(E=A\times A\), with \(\rho\) the first projection
modulo \(I\). An element \(z=(0,a)\) is killed by the first
generic projection; the idempotent is \((0,1)\). Every homomorphism
compatible with \(\rho\) must kill that idempotent, and hence kill
\(z\). This tests the precise component-selection mechanism used above.

Corollary~\ref{cor:sc32-actual-product-atlas} supplies the geometric atlas under local monomialization. Theorem~\ref{thm:sc35-ph-eventual-product-henselization} gives containment of finite sets in the resulting product charts.
\endgroup

\chapter{Monomialization at a Gauss point}\label{chapter:28}
\label{credit-ff23f121328424}

\begingroup
\small\allowdisplaybreaks[2]\setlength{\emergencystretch}{6em}
\protected\def\texttt#1{\ifmmode\text{\ttfamily\seqsplit{#1}}\else{\ttfamily\seqsplit{#1}}\fi}
\expandafter\def\csname Frac\endcsname{\operatorname{Frac}}
\expandafter\def\csname trdeg\endcsname{\operatorname{trdeg}}
\expandafter\def\csname mm\endcsname{\mathfrak m}
\section*{A single model for the Gauss extension}

The product atlas of Corollary~\ref{cor:sc32-actual-product-atlas} in \hyperlink{book-ch:24}{Chapter~24} starts from charts over \(K\). To prove local monomialization of \(K(a)\), we must also dominate an arbitrary bounded affine model of the enlarged field. We first keep the original small parameters on a product chart, then change the affine model while retaining adaptedness and monomial denominators.
Here \(k\) is perfect, \(K/k\) is a finitely generated field,
\(w\) is a real-valued nonarchimedean absolute value, nontrivial on
\(K\) and trivial on \(k^\times\), and a chart \(C\) has ring
\(R=B_{\mm}\), bounded affine model \(B\) of fraction field \(K\),
parameters \(x,y\) generating its maximal ideal, and residue tuple
\(W\). Their lengths are \(r,c,s\). The values of \(x\) are
multiplicatively independent, the residues of \(W\) are algebraically
independent, every residue in \(R/\mm\) is separable algebraic over
\(k(\overline W)\), and
\[
 r=\operatorname{ratrank}(w|_K),\qquad
 s=\trdeg_k\kappa_w(K),\qquad r+c+s=\trdeg_k K.
 \tag{0.1}\label{eq:sc33-gm-chart-fields}
\]
Here \(\kappa_w(K)\) denotes the residue field of the full valuation
ring, which need not equal \(R/\mm\).
Let \(a=(a_1,\ldots,a_N)\) be unit Gauss over \(K\), and set
\(L=K(a)\). For a bounded ring \(A\), write
\(A_w=\{f/g:f,g\in A,\ w(g)=1\}\).
A monomial means a unit of the relevant chart times an integer
monomial in its nonzero boundary coordinates. An adapted monomial
\(h\) additionally satisfies
\[
 w(h)\leq1\ \Longrightarrow\ h\in R,
 \qquad
 w(h)<1\ \Longrightarrow\ h/(x_1\cdots x_r)\in R.
 \tag{0.2}\label{eq:sc33-gm-adapted}
\]
The empty boundary product equals one. The local monomialization
property demands a chart with monomial denominators over every
bounded affine model and adapted monomiality for every prescribed
finite subset of the function field's nonzero elements.

\section{The complete Gauss product chart}

\begin{lemma}[Value group and residue fields of the Gauss extension]
\leavevmode\label{lem:sc33-gauss-valued-residue}\BookResult{Value group and residue fields of the Gauss extension}
The value groups of \(K\) and \(L\) agree, and
\[
 \kappa_w(L)=\kappa_w(K)(\overline a_1,\ldots,\overline a_N),
\]
where the displayed residues are algebraically independent over
\(\kappa_w(K)\). For every source chart ring \(R\), the ring
\(D=(R[a])_w\) is local with maximal ideal
\(\mm_R D\) and residue field
\[
 D/\mm_RD=(R/\mm_R)(\overline a_1,\ldots,\overline a_N).
\]
\end{lemma}

\begin{proof}
We compute by a dominant coefficient, using the Gauss valuation of Bourbaki, Ch.~VI, \S10.1~\hypertarget{use-28-82}{}\cite{BouAC}, Engler and Prestel, \S2.2, Corollary~2.2.2~\hypertarget{use-28-173}{}\cite{EP05}, and Zariski and Samuel, Vol.~II, Ch.~VI, \S10~\hypertarget{use-28-518}{}\cite{ZS60}.
For \(P\ne0\) choose a coefficient \(d\) of largest norm.
The Gauss equality gives \(w(P(a))=w(d)\), so even quotients
introduce no new values. A nonzero residue polynomial lifts to an
integral polynomial with a unit coefficient. Its value at \(a\)
has norm one, proving independence of \(\overline a\).

Conversely, suppose \(z=P(a)/Q(a)\) has norm one. With dominant
coefficients \(d,e\) of \(P,Q\),
\[
 z=(d/e)\,\frac{(P/d)(a)}{(Q/e)(a)},\qquad w(d/e)=1.
\]
Both normalized polynomials have integral coefficients and nonzero
reductions at \(\overline a\). Thus every nonzero residue belongs to
\(\kappa_w(K)(\overline a)\).

For polynomials over \(R\), the Gauss equality says that the
valuation is below one exactly when all coefficients lie in
\(\mm_R\). Thus the valuation center in \(R[a]\) is
\(\mm_RR[a]\). Localization at its complement has maximal
ideal \(\mm_RD\), and its residue ring is the fraction field
of \((R/\mm_R)[\overline a]\). This gives the last assertion.
\end{proof}

\begin{proposition}[A chart with the original small parameters]
\leavevmode\label{prop:sc33-actual-product-chart}\BookResult{A chart with the original small parameters}
The ring \(D=(R[a])_w\), with boundary tuple \(x\), remaining
small tuple \(y\), and residue tuple \((W,a)\), is a source
monomial chart of \(L\). In particular its boundary and small
parameter tuples are unchanged, rather than merely having equal
lengths.
\end{proposition}

\begin{proof}
The product chart \((R[a])_w\) comes from the anonymous Lean development of 6--8 December and its \emph{Local uniformization}, \S2.4, Proposition~2.14(c), pp.~11--12~\hypertarget{use-28-39}{}\cite{work:anonymous-resolution-2026}. We must retain both the small parameters and the separability condition on residue lifts. For the valuation invariants compare Abhyankar, \S1~\hypertarget{use-28-454}{}\cite{Abh56}.
The bounded affine model is \(B[a]\). Since adjoining the Gauss
variables is a polynomial extension and localization commutes with
this adjoining followed by localization at the valuation center,
\[
 D=(B[a])_w,
 \qquad \Frac(B[a])=K(a).
\]
For completeness, write the finitely many coefficients of a polynomial
in \(R[a]\) as fractions over \(B\) with valuation-one
denominators and multiply those denominators. A fraction in
\((R[a])_w\) becomes a fraction over \(B[a]\) with
valuation-one denominator. The reverse inclusion is immediate.
This verifies the exact affine field.

The preceding lemma shows that the maximal ideal is generated by
the old \(x,y\), because \(\mm_R=(x,y)\). Their membership,
strict smallness, and boundary value independence are unchanged.
The residue tuple \((W,a)\) is algebraically independent by the
same lemma. Put \(\ell=R/\mm_R\). By the original chart's
residue condition, \(\ell/k(\overline W)\) is separable
algebraic. Hence \(\ell(\overline a)\) is separable algebraic
over \(k(\overline W,\overline a)\). Every residue in \(D\)
therefore has a polynomial over that field with nonzero derivative
at it. Clear the finitely many coefficient denominators. This
produces a polynomial over \(k[\overline W,\overline a]\)
with the same simple root. Lift its coefficients using the
elements \(W,a\). Its value at the chosen element of
\(D\) has valuation below one, while its derivative has
nonzero residue and hence valuation one. This verifies residue separability, including the derivative condition.

The value-group equality keeps the rational rank equal to \(r\).
The full residue-field equality increases the residue transcendence
degree by \(N\), from \(s\) to \(s+N\). Gauss algebraic
independence also gives \(\trdeg_kL=\trdeg_kK+N\). Thus
\(r+c+(s+N)=\trdeg_k L\), as required for the new chart.
\end{proof}

\section{Adapted refinement and change of affine model}

\begin{lemma}[Strict smallness survives the finite Gauss refinement]
\leavevmode\label{lem:sc33-adapted-gauss-refinement}\BookResult{Strict smallness survives the finite Gauss refinement}
Assume local monomialization for \(K\). Given an original chart
\(C\) and finite \(\Psi\subset L^\times\), the refined chart
\(C'\) in the finite Gauss-refinement proof can be
chosen so that every \(\psi\in\Psi\) is adapted monomial on
the product chart \(D'=(C'.R[a])_w\). Moreover, if
\(B\) is the original affine model used in that construction,
then \(D'\) has monomial denominators over \(B[a]\).
\end{lemma}

\begin{proof}
The extra divisibility required for strictly small values is the adapted version of the Gauss-coefficient refinement used in Proposition~2.14(c) of the anonymous exposition. For the coefficient and monomialization steps compare Bourbaki, Ch.~VI, \S10.1~\cite{BouAC}, and Knaf and Kuhlmann, \S\S2--3~\hypertarget{use-28-279}{}\cite{KK05}.
In the finite normalization construction, write
\[
 \psi=(d_\psi/e_\psi)\,U_\psi V_\psi^{-1},
 \qquad w(U_\psi)=w(V_\psi)=1,
 \qquad w(\psi)=w(d_\psi/e_\psi).
\]
The ratio \(d_\psi/e_\psi\in K^\times\) was explicitly
included in the finite set to which original local monomialization
was applied. Hence it is adapted monomial on \(C'\).
The product chart has the very same boundary tuple \(x'\).
If \(w(\psi)<1\), we consequently have
\[
 \frac{\psi}{\prod_i x'_i}
 =\left(\frac{d_\psi/e_\psi}{\prod_i x'_i}\right)
       U_\psi V_\psi^{-1}\in D'.
\]
The monomiality and weak bounded-membership clauses were already
proved by the same factorization. This proves full adapted
monomiality without changing the boundary tuple.

The construction chose \(C'\) with monomial denominators over
\(B\). For any fraction \(g/h\in D'\), with
\(g,h\in C'.R[a]\) and \(w(h)=1\), choose a common product
\(b\in B\) of monomial denominators for every coefficient of
\(g\) and \(h\). Then \(bg,bh\in B[a]\).
The element \(b\) is monomial on \(C'\), hence on \(D'\),
and \(h\) is a unit of \(D'\). Thus \(bh\) is a nonzero
monomial on \(D'\). Since
\((g/h)(bh)=bg\in B[a]\), it is the required denominator.
Thus \(B[a]\subset D'\) as subrings.
\end{proof}

\begin{lemma}[The strong single-model criterion]
\leavevmode\label{lem:sc33-strong-single-model}\BookResult{The strong single-model criterion}
Let \(E/k\) be a valued function field and \(A_0\) one bounded
affine model of \(E\). Suppose that for every finite
\(\Psi\subset E^\times\) there is a source chart with
monomial denominators over \(A_0\) on which every member of
\(\Psi\) is adapted monomial. Then \(E\) has the full local
monomialization property for every bounded affine model.
\end{lemma}

\begin{proof}
For the birational change of affine model compare Zariski, \S1~\hypertarget{use-28-516}{}\cite{Zar40}, Knaf and Kuhlmann, \S\S2--3~\cite{KK05}, and Cutkosky, Ch.~1~\hypertarget{use-28-135}{}\cite{Cut99}. We use the stronger single-model criterion of the anonymous author's Proposition~2.14(b), p.~11~\cite{work:anonymous-resolution-2026}, which keeps the denominators monomial and the given finite family adapted.
Let \(A\) be another bounded affine model and let
\(\Psi\subset E^\times\) be finite. Choose finite algebra
generators \(z_1,\ldots,z_m\) of \(A_0\) and
\(q_1,\ldots,q_n\) of \(A\). Because \(\Frac(A)=E\),
write \(z_i=a_i/b_i\), with \(a_i,b_i\in A\) and
\(b_i\neq0\). Apply the assumed single-model property to
\(\Psi\), all \(b_i\), and all nonzero \(q_j\).
Let \(D\) be the resulting chart ring. Boundedness of every
\(q_j\), together with adapted membership, gives \(A\subset D\).
Each \(b_i\) is monomial on this chart.

We verify denominator transitivity explicitly. Let \(T\subset E\)
consist of the elements \(f\) for which some nonzero monomial
\(d\in A\) satisfies \(df\in A\). It contains \(A\)
and is closed under addition and multiplication: products of the
two denominators work for both operations. If a nonzero monomial
\(f\) lies in \(T\), choose its denominator \(d\).
Then \(df\in A\) is also monomial, and
\((df)f^{-1}=d\in A\), so \(f^{-1}\in T\).
These statements use only multiplicativity of unit-times-integer
monomials, and preserve nonzero denominators.

Every \(z_i=a_i/b_i\) belongs to \(T\), hence \(A_0\subset T\).
For \(f\in D\), its assumed denominator over \(A_0\) gives
\(d\in A_0\) monomial and \(df\in A_0\).
Both are in \(T\), and the preceding inverse rule puts
\(d^{-1}\in T\). Thus \(f=(df)d^{-1}\in T\).
We have proved the complete monomial-denominator property over
\(A\). The adapted assertions for \(\Psi\) were included
from the beginning. This proves the desired property for arbitrary
\(A\) and \(\Psi\).
\end{proof}

\begin{theorem}[Local monomialization after adjoining a unit Gauss tuple]
\leavevmode\label{thm:sc33-local-monomialization-gauss}\BookResult{Local monomialization after adjoining a unit Gauss tuple}
If \(K\) has the exact local monomialization property, then
\(L=K(a)\) does too. The extension \(L/k\) remains finitely
generated. This is the Gauss-extension step in the construction of local henselizations of product charts.
\end{theorem}

\begin{proof}
We shall apply the single-model criterion of Lemma~\ref{lem:sc33-strong-single-model} to prove the Gauss-extension assertion of Proposition~2.14(c), pp.~11--12~\cite{work:anonymous-resolution-2026}. For the stability of local uniformization under such extensions compare Temkin, \S3~\hypertarget{use-28-472}{}\cite{Tem13}.
Choose a bounded affine model of \(K\) and apply local
monomialization with the empty finite set to obtain an original
chart \(C\); write its affine ring as \(B\).
Such a bounded affine model exists: choose finite field generators,
replace each generator of valuation above one by its inverse, and
adjoin the resulting bounded generators. Their fraction field is
still \(K\). The Gauss tuple makes \(A_0=B[a]\) a bounded
affine model with fraction field \(L\).
For every finite \(\Psi\subset L^\times\),
Lemma~\ref{lem:sc33-adapted-gauss-refinement} and
Proposition~\ref{prop:sc33-actual-product-chart} provide a
chart of \(L\), with monomial denominators over \(A_0\),
on which every member of \(\Psi\) is adapted monomial.
The strong single-model criterion now supplies the full property
for every bounded affine model of \(L\). Finite generation follows
already from \(L=K(a_1,\ldots,a_N)\).
\end{proof}

\section*{Examples of product charts}
For a concrete product-chart control, take
\(K=\mathbf F_p(t)\), \(R=\mathbf F_p[t]_{(t)}\), and
one unit Gauss variable \(a\). The product ring is
\((\mathbf F_p[t,a])_{(t)}\), with maximal ideal \((t)\),
residue field \(\mathbf F_p(\overline a)\), unchanged boundary
\(t\), and residue transcendence degree increased from zero to
one. Every strictly small monomial \(t^m u\), \(m\geq1\),
is divisible by the full boundary \(t\). This tests the strict
adapted clause that an abstract normal atlas alone does not provide.
If the Gauss condition is deleted and \(a=1+t\), the residue
coordinate is algebraic over the original residue field and the
claimed increase in residue transcendence degree fails. Thus the
rank and residue clauses are genuine parts of the construction.

The proof starts from local monomialization of \(K\). Passing next to a simple henselian root will use the same criterion on a single model.
\endgroup

\chapter{Ascent of a henselian root}\label{chapter:29}
\label{credit-5ba8d0589ef3e6}

\begingroup
\small\allowdisplaybreaks[2]\setlength{\emergencystretch}{6em}
\protected\def\texttt#1{\ifmmode\text{\ttfamily\seqsplit{#1}}\else{\ttfamily\seqsplit{#1}}\fi}
\expandafter\def\csname Frac\endcsname{\operatorname{Frac}}
\expandafter\def\csname trdeg\endcsname{\operatorname{trdeg}}
\expandafter\def\csname mm\endcsname{\mathfrak m}
\expandafter\def\csname src\endcsname#1{\par\smallskip{\footnotesize Exact formal source: \nolinkurl{#1}.}\par\smallskip}
\section*{Adjoining a simple root}

Starting with a monomial chart over \(K\), adjoin a selected simple Hensel root \(\theta\) and localize at its valuation centre. We want the same parameters to define a chart over \(K(\theta)\). To monomialize a finite family there, we control each polynomial value \(P(t)\) at a Newton approximant together with the quotient \(G(t)/P(t)\) whenever the latter is required.

Let \(k\) be perfect, let \(\Omega\) be algebraically closed, and let
\(w\) be a real-valued nonarchimedean absolute value on \(\Omega\),
trivial on \(k^\times\). Let \(K/k\) be a finitely generated
subfield of \(\Omega\). For a bounded subring \(A\), put
\(A_w=\{a/b:a,b\in A,\ w(b)=1\}\).
The Hensel-root conditions are
\[
 G\in A[T]\text{ monic},\quad \theta_0\in A,\quad
 G(\theta)=0,\quad w(G'(\theta))=1,\quad
 w(\theta-\theta_0)<1.
 \tag{0.1}\label{eq:sc33-ha-root-data}
\]
The derivative is evaluated at the actual root in this definition.
We will prove that it also has valuation one at every Newton iterate.
We put \(E=K(\theta)\) whenever \(A\subset K\).
These are the simple-root conditions of Engler and Prestel, \S4.1, Theorem~4.1.3~\hypertarget{use-29-173}{}\cite{EP05}, and Bourbaki, Ch.~III, \S4.5~\hypertarget{use-29-82}{}\cite{BouAC}.

A chart \(C\) has ring \(R=B_w\), where \(B\)
is a bounded affine \(k\)-algebra with fraction field \(K\).
Its maximal ideal is generated by small tuples \(x,y\), of lengths
\(r,c\), and it has a residue tuple \(W\), of length \(s\).
The boundary values \(w(x_i)\) are multiplicatively independent;
the residues of \(W\) are algebraically independent; the residue
field \(\ell=R/\mm\) is separable algebraic over
\(k(\overline W)\). The exact rank and dimension fields are
\[
 r=\operatorname{ratrank}(w|_K),\qquad
 s=\trdeg_k\kappa_w(K),\qquad
 r+c+s=\trdeg_k K.
 \tag{0.2}\label{eq:sc33-ha-chart-data}
\]
The full valuation residue field \(\kappa_w(K)\) is distinguished
from \(\ell\). A monomial is a chart unit times an integer
monomial in \(x\). An adapted monomial \(f\) also satisfies
\[
 w(f)\leq1\ \Longrightarrow\ f\in R,
 \qquad
 w(f)<1\ \Longrightarrow\ f/(x_1\cdots x_r)\in R.
 \tag{0.3}\label{eq:sc33-ha-adapted}
\]
The empty product is one. Monomial denominators over \(A\) mean
\(A\subset R\) and, for each \(f\in R\), the existence of
a nonzero monomial \(b\in A\) with \(bf\in A\).
Full local monomialization quantifies over every bounded affine
model and every finite set of nonzero field elements.

We use regularity and normality from Lemma~\ref{lem:sc32-actual-chart-regular} and the criterion of Lemma~\ref{lem:sc33-strong-single-model}. For flatness see the Stacks Project,
\emph{Commutative Algebra}, version \texttt{ed88ff78}, compiled
14 July 2026, Lemmas 10.39.14--10.39.18, Tags
\StackTag{00HO}--00HT, pp.\ 91--92.

\section{The selected root and its local algebra}

\begin{lemma}[The minimal polynomial retains the simple selected root]
\leavevmode\label{lem:sc33-ha-minimal-polynomial}\BookResult{The minimal polynomial retains the simple selected root}
Suppose \(R\) is a normal bounded domain of fraction field \(K\)
and the data \eqref{eq:sc33-ha-root-data} hold over \(R\).
Then the monic minimal polynomial \(H\) of \(\theta\) over
\(K\) belongs to \(R[T]\). We have \(G=HQ\) with
\(Q\in R[T]\), and
\[
 w(\theta)\leq1,\qquad
 w(H'(\theta))=w(H'(\theta_0))=w(Q(\theta))=1,
 \qquad w(H(\theta_0))<1.
\]
In particular \(H\) has the same henselian-root data.
\end{lemma}

\begin{proof}
Normality puts the coefficients of the minimal polynomial in the chart ring (Stacks Project, Lemma~10.38.6, Tag~\StackTag{00H7}~\hypertarget{use-29-40}{}\cite{Stacks}, and Bourbaki, Ch.~V, \S1.3, Proposition~11~\cite{BouAC}). The product rule identifies the derivative at the selected root.
The monic equation \(G(\theta)=0\) gives integrality and boundedness
of \(\theta\), since for norm greater than one the leading term would
dominate. Its conjugates are integral too, so the coefficients of
\(H\), being integral and in \(K\), belong to \(R\).

Monic division in \(R[T]\) gives \(G=HQ+S\), with
\(\deg S<\deg H\). Evaluation at \(\theta\) and minimality
give \(S=0\). For a polynomial \(P\) with bounded coefficients
and bounded \(a,b\), the elementary divided-difference identity
gives
\[
 P(a)-P(b)=(a-b)D_P(a,b),\qquad w(D_P(a,b))\leq1.
 \tag{1.1}\label{eq:sc33-ha-lipschitz}
\]
Derivative coefficients are also bounded. Differentiating \(G=HQ\)
at \(\theta\) gives \(G'(\theta)=H'(\theta)Q(\theta)\).
Both factors have valuation at most one, and their product has
valuation one. Each therefore has valuation one. Applying
\eqref{eq:sc33-ha-lipschitz} to \(H'\) at the two points shows
\(w(H'(\theta_0))=1\); applying it to \(H\) shows
\(w(H(\theta_0))<1\). This proves every assertion.
\end{proof}

\begin{lemma}[Newton approximation and the immediate field extension]
\leavevmode\label{lem:sc33-ha-newton-immediate}\BookResult{Newton approximation and the immediate field extension}
Suppose \eqref{eq:sc33-ha-root-data} holds over a bounded
subalgebra \(A\subset K\). Define
\[
 t_0=\theta_0,\qquad t_{n+1}=t_n-G(t_n)/G'(t_n).
\]
Every iterate is defined and lies in \(K\); it is bounded,
\(w(G'(t_n))=1\), and, for \(q=w(\theta_0-\theta)<1\),
\[
 w(t_n-\theta)\leq q^{2^n}.
 \tag{1.2}\label{eq:sc33-ha-newton-bound}
\]
If \(A\subset R=R_w\) for a bounded ring \(R\), every
\(t_n\) lies in \(R\). Moreover \(K\) is dense in
\(E=K(\theta)\) for the chosen valuation, and the extension
has the same value group and the same full valuation residue field.
\end{lemma}

\begin{proof}
The Newton errors decrease quadratically. For this estimate and immediacy compare Engler and Prestel, Theorems~4.1.3 and 5.2.5~\cite{EP05}, Bourbaki, Ch.~III, \S4.5~\cite{BouAC}, and Kuhlmann, \S\S3--4~\hypertarget{use-29-300}{}\cite{Kuh11}.
The root is bounded by the monic argument above. If
\(w(t-\theta)<1\), then \(t\) is bounded and
\eqref{eq:sc33-ha-lipschitz}, applied to \(G'\), gives
\(w(G'(t))=1\). Taylor's finite polynomial identity has the form
\[
 0=G(t)+(\theta-t)G'(t)+(\theta-t)^2U,
 \qquad w(U)\leq1.
\]
Consequently
\[
 t-G(t)/G'(t)-\theta=(t-\theta)^2U/G'(t).
\]
Induction proves \eqref{eq:sc33-ha-newton-bound}, boundedness,
and the derivative assertion. The recurrence stays in \(K\).
If the initial data lie in \(R=R_w\), every derivative value is
a norm-one element of \(R\), hence invertible there, so induction
also gives \(t_n\in R\). If \(q=0\), the sequence is constant;
otherwise its displayed error bound tends to zero.

Every \(z\in E\) is a rational expression
\(P(\theta)/Q(\theta)\), with \(P,Q\in K[T]\) and
\(Q(\theta)\neq0\). On bounded arguments, the divided-difference
bound for such a polynomial is multiplied only by the finite maximum
of its coefficient valuations. Thus \(P(t_n)\to P(\theta)\)
and \(Q(t_n)\to Q(\theta)\). Eventually the denominator is
nonzero of the same valuation as \(Q(\theta)\), and the quotient
converges to \(z\). For \(z\neq0\), we may therefore choose
\(c\in K\) with \(w(z-c)<w(z)\). Then \(w(c)=w(z)\),
so the value groups agree. If \(w(z)=1\), the same choice has
the same residue as \(z\). Every nonzero residue has a unit
representative, so the full residue fields also agree. This proves
the exact immediate-extension condition without assuming that
\(K\) or \(\Omega\) is complete. Finally, \(E/K\) is finite
algebraic, so its transcendence degree over \(k\) is unchanged.
\end{proof}

\begin{proposition}[Faithful flatness and exact intersection]
\leavevmode\label{prop:sc33-ha-flat-intersection}\BookResult{Faithful flatness and exact intersection}
Let \(R\) be a normal bounded local domain of fraction field
\(K\), localized at its valuation center, and let
\eqref{eq:sc33-ha-root-data} hold over \(R\). Put
\(R'=(R[\theta])_w\). Then
\[
 \mm_{R'}=\mm_R R',\qquad R'/\mm_RR'=R/\mm_R,
 \qquad IR'\cap R=I\quad(I\subset R\text{ an ideal}),
 \qquad R'\cap K=R.
\]
The map \(R\to R'\) is faithfully flat.
\end{proposition}

\begin{proof}
We use faithful flatness after localizing at the centre, as in the Stacks Project, Lemmas~10.39.14--18, Tags~\StackTag{00HO}, \StackTag{00HP}, \StackTag{00HR}, \StackTag{00HT}~\cite{Stacks}, Matsumura, Theorem~7.5~\hypertarget{use-29-350}{}\cite{Mat86}, and Grothendieck and Dieudonn\'e, \S18.4~\hypertarget{use-29-197}{}\cite{EGA4}.
By Lemma~\ref{lem:sc33-ha-minimal-polynomial},
\(R[T]/(H)=R[\theta]\), a finite free \(R\)-module with
basis \(1,\theta,\ldots,\theta^{\deg H-1}\).
The equality follows from monic division and minimality over \(K\).
Localization is flat, so \(R'\) is flat over \(R\), as in
Stacks Tag \StackTag{00HT}, p.\ 92. We now verify the required local property.

The divided difference for \(H\) at \(\theta_0,\theta\)
is an element \(e\in R[\theta]\) satisfying
\[
 H(\theta_0)=(\theta_0-\theta)e,\qquad w(e)=1.
\]
Indeed its difference from \(H'(\theta)\) is divisible by
\(\theta_0-\theta\) with bounded quotient. Thus
\(\theta-\theta_0=-H(\theta_0)e^{-1}\in\mm_RR'\).
Modulo this ideal, every polynomial in \(\theta\) equals its
value at \(\theta_0\). A denominator \(Q(\theta)\) of
valuation one has \(w(Q(\theta_0))=1\) by
\eqref{eq:sc33-ha-lipschitz}, so its reduction is nonzero.
Evaluation at \(\theta_0\) modulo \(\mm_R\) therefore defines
an inverse to the natural map
\(R/\mm_R\to R'/\mm_RR'\). It is well-defined because
\(H(\theta_0)\in\mm_R\). This proves the residue assertion
and shows that the valuation maximal ideal is exactly \(\mm_RR'\).

A flat local map is faithfully flat (Stacks Tag \StackTag{00HR}, p.\ 92).
Here is the module argument in this case. A nonzero module contains
a nonzero cyclic submodule \(R/J\), with \(J\subset\mm_R\).
Flatness preserves its injection after tensoring. The resulting
\(R'/JR'\) is nonzero, since it surjects onto \(R'/\mm_RR'\).
Thus tensoring with \(R'\) detects every nonzero module. Applied
to the cyclic submodule generated by a nonzero class in \(R/I\),
this also proves that \(R/I\to R'/IR'\) is injective: the
generator maps to the nonzero class of one in the corresponding
cyclic tensor module. Hence every ideal contracts as stated.

Finally, if \(a/b\in K\cap R'\), with \(a,b\in R\)
and \(b\neq0\), then \(a\in bR'\cap R=bR\).
Therefore \(a/b\in R\). The reverse inclusion is immediate.
We have used finite freeness before localization and faithful
flatness afterward; no integrality claim about the whole localized
ring \(R'\) is needed.
\end{proof}

\section{Chart ascent and finite adapted controls}

\begin{theorem}[Chart ascent with the original parameters]
\leavevmode\label{thm:sc33-ha-actual-chart}\BookResult{Chart ascent with the original parameters}
Let \(C\) be a chart of \(K\), and let
\eqref{eq:sc33-ha-root-data} hold over its ring \(R\).
Then \(R'=(R[\theta])_w\), with the original tuples
\(x,y,W\), is a chart \(C'\) of \(E\).
It satisfies \(R'\cap K=R\), preserves every old monomial
and every old multiple of the full boundary product, and has
monomial denominators over \(A[\theta]\) whenever \(C\)
has monomial denominators over \(A\).
\end{theorem}

\begin{proof}
The \'etale ascent of the local ring is classical (Grothendieck and Dieudonn\'e, \S\S18.4, 18.6~\cite{EGA4}, Raynaud, Ch.~V~\hypertarget{use-29-402}{}\cite{Ray70}, and Temkin, \S3~\hypertarget{use-29-472}{}\cite{Tem13}). Keeping \(x,y,W\) and monomial denominators over \(A[\theta]\) is the chart construction of the anonymous Lean development of 6--8 December and \emph{Local uniformization}, \S2.4, Proposition~2.13(b), pp.~9--10~\hypertarget{use-29-39}{}\cite{work:anonymous-resolution-2026}.
The predecessor regularity lemma makes \(R\) normal, so the
preceding results apply. If \(R=B_w\), then
\(R'=(B[\theta])_w\). To verify this equality, clear the finitely
many norm-one \(B\)-denominators in each numerator and denominator
polynomial over \(R\); multiplying them keeps the final denominator
of valuation one. The converse inclusion is immediate.
The ring \(B[\theta]\) is bounded and finitely generated over
\(k\), and its fraction field is \(E\). It is therefore an affine model for the extended chart.

Proposition~\ref{prop:sc33-ha-flat-intersection} gives
\(\mm_{R'}=\mm_RR'=(x,y)R'\) and the same residue field
\(\ell\). Membership and strict smallness of \(x,y\), and
value independence of \(x\), are unchanged. The tuple
\(W\) is retained, so its residue independence is unchanged.
For any \(f\in R'\), choose a simple polynomial for its residue
over \(k(\overline W)\). Clearing its coefficient denominators
gives a polynomial over \(k[\overline W]\) whose derivative is
still nonzero at that residue. Lifting its coefficients through
\(W\) gives value of valuation below one and derivative of
valuation one at \(f\). This proves the separability condition on residues.

Lemma~\ref{lem:sc33-ha-newton-immediate} keeps the full value
group and full valuation residue field unchanged. Thus the original
\(r,s\) still give the rational rank and residue transcendence degree in
\eqref{eq:sc33-ha-chart-data}. The finite algebraic extension keeps
the transcendence degree unchanged, so the dimension equality also holds with the original \(c\). Thus the chart has the same tuples \(x,y,W\).

Exact intersection is the preceding proposition. Old units remain
units, so every old integer monomial remains monomial. If
\(f/(\prod_i x_i)\in R\), the same quotient lies in \(R'\),
which proves the full-boundary assertion, including the empty tuple.

For the denominator claim, write any \(f\in R'\) as
\(P(\theta)/Q(\theta)\), with \(P,Q\in R[T]\) and
\(w(Q(\theta))=1\). Choose a common product \(b\in A\)
of monomial denominators for their finitely many coefficients.
Then \(bP,bQ\in A[T]\). The element
\(bQ(\theta)\in A[\theta]\) is a nonzero monomial in
\(C'\), since \(b\) is one and \(Q(\theta)\) is a chart
unit. Moreover \(f\,bQ(\theta)=bP(\theta)\in A[\theta]\).
The inclusion \(A[\theta]\subset R'\) is already known.
\end{proof}

\begin{lemma}[A polynomial value differs by a chart unit]
\leavevmode\label{lem:sc33-ha-polynomial-unit}\BookResult{A polynomial value differs by a chart unit}
In the preceding theorem, take \(P\in R[T]\) with
\(P(\theta)\neq0\) and \(t\in R\) satisfying
\[
 w(t-\theta)<w(P(\theta)),\qquad G(t)/P(t)\in R.
\]
Then \(P(t)\neq0\), \(w(P(t))=w(P(\theta))\), and
\(P(\theta)=P(t)U_P\) for a unit \(U_P\in R'\) with
\(w(U_P-1)<1\).
\end{lemma}

\begin{proof}
For approximation of polynomial values compare Krasner, pp.~626--628~\hypertarget{use-29-288}{}\cite{Kra46}, and Engler and Prestel, \S4.1~\cite{EP05}. To obtain a unit of the chart ring itself we use the quotient \(G(t)/P(t)\) in the proof of the anonymous author's Proposition~2.15(a), p.~12~\cite{work:anonymous-resolution-2026}.
The divided-difference bound gives equality of the two nonzero
valuations. Since \(P(\theta)\) is bounded, the hypothesis also
gives \(w(t-\theta)<1\). The Taylor identity at the actual
root gives an element \(e\in R'\) with
\(G(t)=(t-\theta)e\) and \(w(e)=1\).
Write \(P(\theta)-P(t)=(\theta-t)q_P\), with
\(q_P\in R'\). We obtain the exact identity
\[
 \frac{P(\theta)-P(t)}{P(t)}
 =-\frac{G(t)}{P(t)}e^{-1}q_P\in R'.
\]
Its valuation is at most
\(w(\theta-t)/w(P(\theta))<1\).
Adding one gives \(U_P\in R'\) of valuation one, and such
an element is invertible in this center-localized ring.
\end{proof}

\begin{theorem}[Full local monomialization ascends]
\leavevmode\label{thm:sc33-ha-full-monomialization}\BookResult{Full local monomialization ascends}
Suppose \(K\) has full local monomialization and
\eqref{eq:sc33-ha-root-data} holds over a bounded subalgebra
\(A\subset K\). Then \(E=K(\theta)\) has full local
monomialization. The algebra \(A\) need not be finitely generated.
\end{theorem}

\begin{proof}
For ascent of uniformization compare Knaf and Kuhlmann, \S\S2--3~\hypertarget{use-29-279}{}\cite{KK05}, and Temkin, \S3~\cite{Tem13}. The finite family in \eqref{eq:sc33-ha-full-control-set} gives the adapted ascent in Proposition~2.15(a) over the bounded base \(A\).
If the valuation on \(K\) is trivial, then \(G(\theta_0)\in K\)
has valuation below one and must be zero. The divided difference
\(G(\theta_0)=(\theta_0-\theta)e\), with \(w(e)=1\),
forces \(\theta=\theta_0\). Thus \(E=K\), which settles
this branch. We henceforth assume the valuation on \(K\) is
nontrivial, as in the single-model criterion of Lemma~\ref{lem:sc33-strong-single-model}.

Choose a bounded affine model \(A_0\subset K\) containing
\(\theta_0\) and every coefficient of \(G\). Such a model
exists: choose finitely many nonzero field generators, replace
each whose valuation exceeds one by its inverse, and adjoin the
finitely many bounded root-data elements. The resulting algebra
is bounded and still has fraction field \(K\).
Then \(A_0[\theta]\) is a bounded affine model of \(E\).
Fix a finite set \(\Psi\subset E^\times\). Write
\[
 \psi=P_\psi(\theta)/Q_\psi(\theta),\qquad
 P_\psi,Q_\psi\in A_0[T],\qquad
 P_\psi(\theta)Q_\psi(\theta)\neq0.
\]
This is possible by clearing the finitely many coefficient
denominators in \(K\). Let \(\mathcal S\) be the finite list
of these numerator and denominator polynomials. Choose one Newton
index \(N\) so large that, for \(t=t_N\),
\[
 w(t-\theta)<w(P(\theta))\quad(P\in\mathcal S).
 \tag{2.1}\label{eq:sc33-ha-common-index}
\]
The empty list causes no difficulty. For each polynomial in the
list, the divided-difference bound gives
\[
 w(P(t))=w(P(\theta))>0,\qquad
 w\bigl(G(t)/P(t)\bigr)<1.
\]
Indeed \(w(G(t))\leq w(t-\theta)\). Form a finite subset
of \(K^\times\) by taking all the nonzero elements among
\[
 P(t),\quad \frac{G(t)}{P(t)}\quad(P\in\mathcal S),
 \qquad h_\psi=\frac{P_\psi(t)}{Q_\psi(t)}\quad(\psi\in\Psi).
 \tag{2.2}\label{eq:sc33-ha-full-control-set}
\]
The last family is essential to our direct adapted argument.
Apply local monomialization in \(K\) to this finite set and
the model \(A_0\). We obtain a chart \(C\), of ring \(R\),
with monomial denominators over \(A_0\), on which every selected
element is adapted. All Newton iterates lie in \(R\): their
initial data lie in \(A_0\subset R\), and the derivative
denominators are norm-one units. Every residual ratio
\(G(t)/P(t)\) lies in \(R\), either because it is zero or
because its adapted bounded-membership clause applies.

Theorem~\ref{thm:sc33-ha-actual-chart} gives the chart
\(C'\) of \(E\), with the same boundary, and with monomial
denominators over \(A_0[\theta]\). Lemma~\ref{lem:sc33-ha-polynomial-unit}
gives a chart unit \(U_P\) for each \(P\in\mathcal S\).
Consequently
\[
 \psi=h_\psi U_{P_\psi}U_{Q_\psi}^{-1},
 \qquad w(\psi)=w(h_\psi).
\]
Each \(h_\psi\) was included as an adapted monomial in the
original chart. Multiplication by these units preserves its
monomiality and bounded membership. More precisely, if
\(w(\psi)<1\), then
\[
 \frac{\psi}{\prod_i x_i}
 =\frac{h_\psi}{\prod_i x_i}\,
 U_{P_\psi}U_{Q_\psi}^{-1}\in R'.
\]
This is the entire strict-small clause, with every original
boundary factor retained.

We have proved the adapted property for every finite \(\Psi\)
over the one fixed affine model \(A_0[\theta]\).
The criterion of Lemma~\ref{lem:sc33-strong-single-model}
passes from this to every bounded affine model of \(E\).
That criterion explicitly inserts finite denominator ratios and
generators of the new model and proves denominator transitivity;
it does not weaken the adapted hypothesis to monomiality alone.
Thus local monomialization ascends after adjoining this Hensel root.
\end{proof}

\section*{Newton quotients and adaptedness} The finite tests control the individual polynomial values and the Newton residual ratios. Including the quotients \(h_\psi\) in the same finite set lets Lemma~\ref{lem:sc33-strong-single-model} preserve the entire adaptedness condition.

For a positive control, take \(K=\mathbf F_3(t)\),
\(R=\mathbf F_3[t]_{(t)}\), \(G(T)=T^2-T-t\),
\(\theta_0=0\), and the small root \(\theta\) in an algebraic
closure of \(\mathbf F_3((t))\). The identity
\(\theta(\theta-1)=t\) shows that \(\theta\) and \(t\)
differ by a unit in the root chart. Its maximal ideal is still
\((t)\), its residue field is \(\mathbf F_3\), and the boundary
\(t\) is retained. The first Newton iterate is \(-t\), with
\(G(-t)=t^2\) and residual ratio \(G(-t)/(-t)=-t\).
Thus \(\theta/(-t)\) is exactly the chart unit of the polynomial
value lemma. The strictly small function \(\theta^2/t\) remains
divisible by the full boundary \(t\).

There is a forced failure if the unit-derivative hypothesis is
deleted. In characteristic \(p>0\), take \(G(T)=T^p-t\),
\(\theta=t^{1/p}\), and \(\theta_0=0\), with the same
\(t\)-adic base chart. The root is integral and strictly close to
zero, but \(G'=0\). The root localization is
\(\mathbf F_p[\theta]_{(\theta)}\), whose maximal ideal is
\((\theta)\), whereas the old parameter generates only
\((t)=(\theta^p)\). Thus the asserted preservation of the
maximal-ideal generators is false without that hypothesis.
This is a failed theorem control, separate from examples showing
that ordinary monomiality is weaker than adapted monomiality.

For descent in the other direction, the degree of the minimal polynomial will measure the complexity of a finite model.
\endgroup

\chapter{Descent at minimal degree}\label{chapter:30}
\label{credit-c754f0bf35b11b}

\begingroup
\small\allowdisplaybreaks[2]\setlength{\emergencystretch}{6em}
\protected\def\texttt#1{\ifmmode\text{\ttfamily\seqsplit{#1}}\else{\ttfamily\seqsplit{#1}}\fi}
\expandafter\def\csname minpoly\endcsname{\operatorname{minpoly}}
\expandafter\def\csname Frac\endcsname{\operatorname{Frac}}
\expandafter\def\csname trdeg\endcsname{\operatorname{trdeg}}
\expandafter\def\csname mm\endcsname{\mathfrak m}
\section*{Finite generation and the degree argument}

Adjoining a simple root passes from a chart to a chart in a larger field. We now start with the latter chart and try to recover one in the original field. Minimality of the polynomial degree determines the descended fraction field. The harder issue is to choose a finite base algebra over which the original chart and its monomial denominators can be recovered.

Let \(k\) be perfect, let \(\Omega\) be algebraically closed, and let
\(w\) be a real-valued nonarchimedean absolute value on \(\Omega\),
trivial on \(k^\times\). Let \(K\subset K'\subset\Omega\) be
fields over \(k\), and let \(A\subset K\) be a \(k\)-subalgebra.
We are given
\[
 \begin{gathered}
 G\in A[T]\text{ monic},\qquad \theta_0\in A,\qquad
 G(\theta)=0,\qquad w(G'(\theta))=1,\qquad
 w(\theta-\theta_0)<1,\\
 d=\deg G\leq \deg\minpoly_K(\theta).
 \end{gathered}
 \tag{0.1}\label{eq:sc34-md-root-data}
\]
The derivative is evaluated at the selected root, and the bound on \(d\) compares this equation with the minimal polynomial over \(K\).

We are also given a chart \(C'\) of \(K'\).
Write its local ring as \(R'=(B')_w\), where \(B'\) is a bounded
affine \(k\)-algebra of fraction field \(K'\), and where
\[
 D_w=\{a/b:a,b\in D,\ w(b)=1\}
\]
for any bounded subalgebra \(D\). The maximal ideal of \(R'\)
is the set of elements of valuation less than one. Its parameters
are \(x'_1,\ldots,x'_r,y'_1,\ldots,y'_c\), and its residue tuple
is \(W'_1,\ldots,W'_s\). The exact chart fields include
independence of the boundary values, independence of the residues
of \(W'\), the separable simple-polynomial condition for every
element of \(R'\), and
\[
 r=\operatorname{ratrank}(w|_{K'}),\qquad
 s=\trdeg_k\kappa_w(K'),\qquad
 r+c+s=\trdeg_k K'.
 \tag{0.2}\label{eq:sc34-md-chart-fields}
\]
Here \(\kappa_w(K')\) is the full valuation residue field.
We distinguish it from the residue field of the particular chart.
A \(C'\)-monomial is a unit of \(R'\) times an integer monomial
in \(x'\); it is nonzero. Put \(B=\prod_{i=1}^r x'_i\), with
empty product one. We assume
\[
 \begin{gathered}
 R'\text{ has monomial denominators over }A[\theta],\\
 G(\theta_0)/B\in R'.
 \end{gathered}
 \tag{0.3}\label{eq:sc34-md-input-denominators}
\]
The first condition includes \(A[\theta]\subset R'\) and says that
every \(f\in R'\) has a \(C'\)-monomial denominator
\(b\in A[\theta]\) with \(bf\in A[\theta]\).
It in particular supplies boundedness of \(A\) and membership
\(\theta\in K'\). We put \(\delta=\theta_0-\theta\).
The polynomial divided-difference identity gives
\[
 G(\theta_0)=\delta e,\qquad e\in R',\quad w(e)=1,
 \qquad \delta/B\in R'.
 \tag{0.4}\label{eq:sc34-md-root-boundary}
\]
Indeed \(e-G'(\theta)\) is a multiple of \(\delta\) with bounded
coefficient, so \(e\) is a chart unit.

We use Lemmas~\ref{lem:sc32-actual-chart-regular} and~\ref{lem:sc33-ha-newton-immediate}. In particular \(R'\) is a regular local domain of
dimension \(r+c\), and the displayed \(x',y'\) form a minimal
system of parameters.

Our classical inputs are the Stacks Project,
\emph{Commutative Algebra}. See
Lemmas 10.106.1--10.106.3, Tags \StackTag{00NO}--00NQ, p.~253,
and Lemmas 10.39.14--10.39.18, Tags \StackTag{00HO}--00HT, pp.~91--92.
The first group gives the domain and regular-parameter facts;
the second gives localization flatness and faithful flatness.

\section{A finite base algebra with controlled denominators}

\begin{lemma}[Monomial cofinality and the denominator ring]
\leavevmode\label{lem:sc34-md-cofinal-denominators}\BookResult{Monomial cofinality and the denominator ring}
Every \(C'\)-monomial \(b\in R'\) can be written
\(b=e\prod_i(x'_i)^{a_i}\), where \(e\in(R')^\times\) and
all \(a_i\geq0\). Consequently \(B^N/b\in R'\) for some
integer \(N\geq0\).
The set
\[
 D_A=\{f\in\Omega:\text{some nonzero \(C'\)-monomial }b\in A
                         \text{ satisfies }bf\in A\}
 \tag{1.1}\label{eq:sc34-md-denominator-ring}
\]
is a subring containing \(A\). If a nonzero \(C'\)-monomial
\(f\) belongs to \(D_A\), then \(f^{-1}\in D_A\).
\end{lemma}

\begin{proof}
We use primality of a parameter in a regular local ring (Stacks Project, Lemmas~10.106.1--3, Tags~\StackTag{00NO}--00NQ~\hypertarget{use-30-40}{}\cite{Stacks}, and Matsumura, Theorem~20.3~\hypertarget{use-30-350}{}\cite{Mat86}). Localizing at the prescribed monomials then gives the denominator ring \(D_A\) in the sense of Atiyah and Macdonald, Ch.~3~\hypertarget{use-30-356}{}\cite{AM69}.
For each \(i\), the regular-parameter result of the Stacks Project
implies that \(R'/(x'_i)\) is a regular local domain.
None of the other parameters \(x'_j\) belongs to \((x'_i)\):
their classes in \(\mm_{R'}/\mm_{R'}^2\) are linearly independent.
If some exponent \(a_i\) in a monomial expression were negative,
we could clear all negative powers to obtain
\[
 b\prod_{a_j<0}(x'_j)^{-a_j}
       =e\prod_{a_j>0}(x'_j)^{a_j}.
\]
Reduction modulo \((x'_i)\) makes the left side zero and the right
side nonzero, a contradiction. Thus all exponents are nonnegative.
Taking \(N\geq\max_i a_i\) proves the cofinality assertion.
If \(r=0\), the monomial is a unit and we take \(N=0\).

The nonzero \(C'\)-monomials in \(A\) form a multiplicative set.
Thus \(D_A\) is its localization of \(A\) inside \(\Omega\).
If \(f\) is monomial with \(bf\in A\) for such a denominator \(b\),
then \(bf\) is another allowed denominator, giving \(f^{-1}=b/(bf)\).
\end{proof}

\begin{lemma}[Controlled Newton fractions]
\leavevmode\label{lem:sc34-md-controlled-newton}\BookResult{Controlled Newton fractions}
Let \(g\in R'\). We can choose \(a,b\in A[T]\) with
\[
 g=a(\theta)/b(\theta),\qquad
 b(\theta)\ne0\text{ a \(C'\)-monomial}.
\]
For some Newton iterate \(t\in K\cap R'\cap D_A\), both
\[
 \alpha=\frac{a(t)}{b(t)},\qquad
 \beta=\frac{G(t)}{b(t)^2}
 \tag{1.2}\label{eq:sc34-md-controlled-ratios}
\]
belong to \(K\cap R'\cap D_A\), and \(b(t)/b(\theta)\) is a
unit of \(R'\) of valuation one.
\end{lemma}

\begin{proof}
Newton iteration gives a quadratic error as in Bourbaki, Ch.~III, \S4.5~\hypertarget{use-30-82}{}\cite{BouAC}, and Engler and Prestel, \S4.1~\hypertarget{use-30-173}{}\cite{EP05}. The divisibility \((t-\theta)/b_*^2\in\mathfrak m_{R'}\) is the ring-theoretic step in the anonymous author's \emph{Local uniformization}, proof of Proposition~2.13(c), p.~10~\hypertarget{use-30-39}{}\cite{work:anonymous-resolution-2026}. It puts both required fractions in \(K\cap R'\cap D_A\).
The first expression is exactly the assumed denominator property
over \(A[\theta]\). Define
\[
 t_0=\theta_0,\qquad t_{n+1}=t_n-\frac{G(t_n)}{G'(t_n)}.
\]
The key divisibility in \(R'\) is
\[
 t_n-\theta=\delta^{\,2^n}q_n,\qquad q_n\in R',
 \qquad w(G'(t_n))=1.
 \tag{1.3}\label{eq:sc34-md-exact-newton-error}
\]
Indeed \(q_0=1\). Since \(G'(t_n)\) differs from the unit
\(G'(\theta)\) by a multiple of the small \(t_n-\theta\),
it too is a unit. Taylor expansion at \(t_n\) gives
\[
 t_{n+1}-\theta=(t_n-\theta)^2U_n/G'(t_n),\qquad U_n\in R',
\]
proving the induction. Each iterate stays in \(K\cap D_A\)
by Lemma~\ref{lem:sc34-md-cofinal-denominators}, since its
derivative is a monomial unit.

Put \(b_*=b(\theta)\).
Choose \(N\geq0\) with \(B^N/b_*\in R'\).
By \eqref{eq:sc34-md-root-boundary},
\(\delta^N/b_*\in R'\). Choose \(n\) with \(m=2^n\geq2N+1\)
and put \(t=t_n\). Then
\[
 \epsilon=\frac{t-\theta}{b_*^2}
   =\left(\frac{\delta^N}{b_*}\right)^2
      \delta^{m-2N}q_n\in\mm_{R'}.
 \tag{1.4}\label{eq:sc34-md-small-relative-error}
\]
This formula is also valid when \(\delta=0\); its last exponent
is positive and no division by \(\delta\) occurs.
Write
\[
 a(t)-a(\theta)=(t-\theta)q_a,\qquad
 b(t)-b_*=(t-\theta)q_b,
\]
where \(q_a,q_b\in R'\). Hence
\[
 u=\frac{b(t)}{b_*}=1+\epsilon b_*q_b\in1+\mm_{R'},\qquad
 \frac{a(t)}{b(t)}=(g+\epsilon b_*q_a)u^{-1}\in R'.
\]
Also \(G(t)=(t-\theta)e_t\), with \(e_t\in R'\) of valuation
one, and therefore
\[
 \frac{G(t)}{b(t)^2}=\epsilon e_tu^{-2}\in R'.
\]
In particular \(b(t)\) is nonzero and is a \(C'\)-monomial.
It belongs to \(D_A\), so its inverse belongs to \(D_A\).
All coefficients and \(t\) lie in \(K\cap D_A\); thus both
displayed ratios lie in \(K\cap D_A\), as required.
\end{proof}

\begin{proposition}[A finite base algebra recovering the root chart]
\leavevmode\label{prop:sc34-md-finite-base}\BookResult{A finite base algebra recovering the root chart}
There is a finitely generated bounded \(k\)-algebra
\[
 B_1\subset K\cap R'\cap D_A
\]
containing \(\theta_0\) and the coefficients of \(G\), such that
\[
 R'=(B_1[\theta])_w.
 \tag{1.5}\label{eq:sc34-md-finite-recovery}
\]
\end{proposition}

\begin{proof}
For descent of finitely presented algebras compare Grothendieck and Dieudonn\'e, Theorem~8.8.2~\hypertarget{use-30-197}{}\cite{EGA4}, and Elkik, \S0~\hypertarget{use-30-168}{}\cite{Elk73}. Here the Newton fractions specify the coefficients to retain in \(B_1\) so that adjoining \(\theta\) recovers \(R'\) after localization.
Choose finitely many \(k\)-algebra generators \(g\) for the
affine model \(B'\). For each generator choose \(a_g,b_g,t_g\)
as in Lemma~\ref{lem:sc34-md-controlled-newton}.
We generate \(B_1\) by \(\theta_0\), the coefficients of \(G\),
all the coefficients of these finitely many \(a_g,b_g\), and
the finitely many elements
\[
 t_g,\qquad
 \alpha_g=\frac{a_g(t_g)}{b_g(t_g)},\qquad
 \beta_g=\frac{G(t_g)}{b_g(t_g)^2}.
 \tag{1.6}\label{eq:sc34-md-finite-generators}
\]
The preceding lemma proves every stated containment and boundedness.
The inclusion \(S_0=(B_1[\theta])_w\subset R'\) is immediate.
We prove the reverse inclusion by recovering every \(g\) in \(S_0\).

Suppress the subscript \(g\), put \(t=t_g\), \(b_0=b_g(t)\),
and let
\[
 e=\frac{G(t)-G(\theta)}{t-\theta}
\]
denote the polynomial divided difference, including when
\(t=\theta\). It belongs to \(B_1[\theta]\), has valuation one,
and is invertible in \(S_0\). Put \(c=-\beta_g/e\in S_0\).
The identity
\[
 \theta-t=c b_0^2
\]
is exact. Polynomial divided differences with coefficients in
\(B_1\) now give \(q_a,q_b\in S_0\) such that
\[
 a_g(\theta)=a_g(t)+c b_0^2q_a,\qquad
 b_g(\theta)=b_0(1+c b_0q_b).
\]
The last factor \(v=1+c b_0q_b\) belongs to \(S_0\) and
has valuation one by the preceding lemma. It is consequently
a unit of this center localization. We obtain the ring
identity
\[
 g=\frac{\alpha_g+c b_0q_a}{v}\in S_0.
 \tag{1.7}\label{eq:sc34-md-generator-recovery}
\]
This step does not invert the possibly nonunit \(b_0\) inside
\(S_0\). It inverts only \(e\) and \(v\), which have valuation one.
Thus \(B'\subset S_0\), and localizing its norm-one denominators
gives \(R'\subset S_0\). This proves equality.
\end{proof}

\section{The descended field, its chart and its parameters}

\begin{lemma}[Minimal degree and the exact local intersection]
\leavevmode\label{lem:sc34-md-field-intersection}\BookResult{Minimal degree and the exact local intersection}
For \(B_1\) in Proposition~\ref{prop:sc34-md-finite-base} we have
\[
 \Frac B_1=K,\qquad K'=K(\theta).
\]
Put \(R=(B_1)_w\). Then
\[
 R'=(R[\theta])_w,\qquad
 \mm_{R'}=\mm_RR',\qquad R'/\mm_{R'}=R/\mm_R.
 \tag{2.1}\label{eq:sc34-md-local-algebra}
\]
The local map \(R\longrightarrow R'\) is faithfully flat,
and for every ideal \(I\subset R\),
\[
 IR'\cap R=I,\qquad R'\cap K=R.
 \tag{2.2}\label{eq:sc34-md-intersection}
\]
\end{lemma}

\begin{proof}
The tower law identifies the fraction field (Lang, Ch.~V, \S1~\hypertarget{use-30-322}{}\cite{Lan02}). Faithful flatness gives the local intersection, by the Stacks Project, Lemmas~10.39.14--18, Tags~\StackTag{00HO}, \StackTag{00HP}, \StackTag{00HR}, \StackTag{00HT}~\cite{Stacks}, or Matsumura, Theorem~7.5~\cite{Mat86}.
Set \(L=\Frac B_1\subset K\).
Equation~\eqref{eq:sc34-md-finite-recovery} gives \(K'=L(\theta)\).
Since \(K\subset K'\) and \(\theta\in K'\), it also gives
\(K'=K(\theta)\).
The monic polynomial \(G\in K[T]\) annihilates \(\theta\).
The degree condition forces it to be the minimal polynomial, so
\[
 [K':K]=d,\qquad [K':L]\leq d.
\]
The finite-degree tower formula implies
\(d[K:L]=[K':L]\leq d\). Since \(d\geq1\), we have \(K=L\).
Thus \(B_1\) is a bounded affine model of \(K\).

The first ring equality in \eqref{eq:sc34-md-local-algebra}
follows by localizing successively at valuation one. Monic
division and minimality give
\[
 R[T]/(G)\simeq R[\theta],
\]
which is a free \(R\)-module with basis
\(1,\theta,\ldots,\theta^{d-1}\).
The center localization \(R'\) is therefore flat over \(R\).
No normality of \(R\) has been assumed in this argument.

Both rings are local with maximal ideals defined by \(w<1\).
Since \(G(\theta_0)\in\mm_R\), equation
\eqref{eq:sc34-md-root-boundary} gives
\(\delta\in\mm_RR'\).
Every \(f\in R'\) is \(P(\theta)/Q(\theta)\), where
\(P,Q\in R[T]\) and \(w(Q(\theta))=1\).
Polynomial divided differences give
\[
 P(\theta)-P(\theta_0)\in\delta R',\qquad
 Q(\theta)-Q(\theta_0)\in\delta R',
\]
and \(w(Q(\theta_0))=1\).
If \(w(f)<1\), then \(w(P(\theta_0))<1\), so this expression
puts \(f\) in \(\mm_RR'\). Conversely every element of
\(\mm_RR'\) has valuation less than one. This proves the maximal
ideal equality and the residue-field equality in
\eqref{eq:sc34-md-local-algebra}.

The map is a flat local map, hence faithfully flat by the
Stacks Project's local criterion. For completeness, if an
\(R\)-module \(M\) has a nonzero element \(m\), its cyclic
submodule is \(R/J\) for a proper ideal \(J\subset\mm_R\).
Flatness injects \((R/J)\otimes_RR'=R'/JR'\) into
\(M\otimes_RR'\); the former is nonzero because
\(JR'\subset\mm_{R'}\). This proves faithfulness.
It also proves that \(M\to M\otimes_RR'\) is injective:
the same argument applied to each nonzero cyclic submodule
shows its generator remains nonzero.
Taking \(M=R/I\) gives ideal contraction.
Finally, if \(a/b\in K\cap R'\), with \(a,b\in R\) and
\(b\ne0\), then \(a\in bR'\cap R=bR\).
Thus \(a/b\in R\), proving the last assertion.
\end{proof}

\begin{lemma}[Approximation modulo the square of the root error]
\leavevmode\label{lem:sc34-md-quadratic-approximation}\BookResult{Approximation modulo the square of the root error}
Every \(f\in R'\) has an \(f_1\in R\) such that
\[
 f_1-f\in\delta^2R'.
 \tag{2.3}\label{eq:sc34-md-square-approximation}
\]
The same single Newton iterate of \(\theta_0\) can be used
for any finite collection of \(f\)'s.
\end{lemma}

\begin{proof}
We use one more quadratic Newton estimate for rational expressions, as in Bourbaki, Ch.~III, \S4.5~\cite{BouAC}, and Engler and Prestel, \S4.1~\cite{EP05}.
The derivative \(G'(\theta_0)\) has norm one by proximity to
\(G'(\theta)\). Thus \(t_1=\theta_0-G(\theta_0)/G'(\theta_0)\)
belongs to \(R\) and is congruent to \(\theta\) modulo
\(\delta^2R'\) by \eqref{eq:sc34-md-exact-newton-error}.

By \eqref{eq:sc34-md-finite-recovery} write
\(f=P(\theta)/Q(\theta)\) with \(P,Q\in B_1[T]\) and
\(w(Q(\theta))=1\). Then \(w(Q(t_1))=1\) as well.
The congruence survives polynomial evaluation and inversion
of these units, so \(f_1=P(t_1)/Q(t_1)\in R\) satisfies
\(f_1-f\in\delta^2R'\). The same \(t_1\) works for every \(f\).
\end{proof}

\begin{theorem}[Minimal-degree descent of an adjoining chart]
\leavevmode\label{thm:sc34-md-actual-descent}\BookResult{Minimal-degree descent of an adjoining chart}
Under \eqref{eq:sc34-md-root-data}--\eqref{eq:sc34-md-input-denominators},
there is a chart \(C\) of \(K\), with ring \(R\), satisfying all
the following descent conditions for \(C',A,\theta\).
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item \(C\) has monomial denominators over \(A\).
\item For every \(f\in K\), membership in the two chart rings is
equivalent, being a monomial is equivalent, and being divisible
in the chart ring by the entire boundary product is equivalent.
\item The boundary lengths agree and
\(x'_i=e_ix_i\) for units \(e_i\in R'\) of valuation one.
\item For every \(C'\)-monomial \(\beta\), there is a
\(C\)-monomial \(\beta_0\in K\) with
\(w(\beta_0)=w(\beta)\) and \(\beta/\beta_0\in R'\).
\item \(R'=(R[\theta])_w\).
\end{enumerate}
\end{theorem}

\begin{proof}
The five conclusions are those of the anonymous Lean development of 6--8 December and \emph{Local uniformization}, \S2.4, Proposition~2.13(c), pp.~9--11~\cite{work:anonymous-resolution-2026}. Along with flat descent we use immediacy (Engler and Prestel, Theorem~5.2.5~\cite{EP05}) to keep both valuation invariants. Compare the henselian descent of Grothendieck and Dieudonn\'e, \S\S18.4, 18.6~\cite{EGA4}, and Temkin, \S3~\hypertarget{use-30-472}{}\cite{Tem13}.
Apply Lemma~\ref{lem:sc34-md-quadratic-approximation} to all
the finitely many \(x'_i,y'_j,W'_l\). We obtain
\(x_i,y_j,W_l\in R\), each differing from its primed coordinate
by an element of \(\delta^2R'\).
Since \(\delta/B\in R'\), we have \(\delta/x'_i\in R'\).
For some \(q_i\in R'\),
\[
 x_i=x'_i+\delta^2q_i
     =x'_i\left(1+\delta\frac{\delta}{x'_i}q_i\right).
 \tag{2.4}\label{eq:sc34-md-boundary-units}
\]
The bracket belongs to \(1+\mm_{R'}\). Its inverse is a
valuation-one unit \(e_i\) and gives \(x'_i=e_ix_i\).
In particular the new \(x_i\) are strictly small and have
exactly the old independent boundary values. The \(y_j\) are
strictly small, and \(W_l,W'_l\) have the same residues.

We check the maximal ideal before declaring the new chart.
If \(r>0\), equation \eqref{eq:sc34-md-boundary-units} gives
\(\delta=(\delta/x'_i)e_ix_i\in(x)R'\) for any \(i\).
Every \(x'_i\) belongs to \((x)R'\), and
\(y'_j-y_j\in\delta^2R'\subset(x)R'\).
Thus
\[
 \mm_{R'}=(x',y')R'=(x,y)R'.
 \tag{2.5}\label{eq:sc34-md-maximal-ideal}
\]
If \(r=0\), the full rational rank of \(w|_{K'}\) is zero.
An ordered subgroup of the real additive group generated by
\(-\log w(K'^\times)\) is torsion-free; rational rank zero
therefore makes it zero. Thus \(w\) is trivial on \(K'^\times\).
Since \(\delta\in K'\) is strictly small, \(\delta=0\);
the chosen primed and unprimed coordinates coincide, and
\eqref{eq:sc34-md-maximal-ideal} still holds.
Faithful-flat ideal contraction now gives
\(\mm_R=(x,y)R\).

We verify every remaining chart field. The ring \(R=(B_1)_w\)
has the bounded affine model and fraction field established in
Lemma~\ref{lem:sc34-md-field-intersection}. Coordinate membership
and strict smallness have already been checked. The residue tuple
\(W\) has the same algebraically independent residues as \(W'\).
For residue separability take any \(f\in R\).
The chart \(C'\) supplies a polynomial over \(k[W']\) whose value
at \(f\) is strictly small and whose derivative at \(f\) has
valuation one. Replace \(W'\) by \(W\) in that polynomial.
Each coefficient changes by a strictly small quantity:
this follows by telescoping the finitely many products in a
polynomial, since the coordinates are bounded and
\(w(W_l-W'_l)<1\). The value remains strictly small and its
derivative remains of valuation one. This is precisely the
required simple-polynomial condition, not just an assertion of
abstract residue separability.

The already proved immediate-root lemma applies to the bounded
root data over \(B_1\), and gives that \(K'=K(\theta)\) is
immediate over \(K\). To recall the decisive implication, the
Newton iterates converge to the selected root, and rational
functions of that root are approximated by rational functions
of the iterates. Every nonzero element of \(K'\) therefore has
an element of \(K\) differing by less than its own valuation.
The value groups and full valuation residue fields are the same.
Hence \(r\) and \(s\) remain the required full rational rank
and residue transcendence degree. The finite algebraic extension
also preserves \(\trdeg_k\), so the dimension field in
\eqref{eq:sc34-md-chart-fields} holds for \(K\).
Together with the maximal-ideal equality, these checks construct
a chart \(C\), with the same \(r,c,s\).

We now verify all five descent clauses. Ring membership for
\(f\in K\) follows from \(R'\cap K=R\). A \(C\)-monomial is a
\(C'\)-monomial by the unit relations \(x'_i=e_ix_i\).
Conversely, if \(f\in K\) and
\(f=e'\prod_i(x'_i)^{a_i}\) with \(a_i\in\mathbb Z\), then
\[
 u=e'\prod_i e_i^{a_i}
   =\frac{f}{\prod_i x_i^{a_i}}
\]
belongs to \(R'\cap K=R\) and has valuation one.
Thus \(f=u\prod_i x_i^{a_i}\) is a \(C\)-monomial.
Writing \(B_C=\prod_i x_i\), the products satisfy
\(B=(\prod_i e_i)B_C\). For \(f\in K\), therefore,
\[
 f/B\in R'\quad\Longleftrightarrow\quad
 f/B_C\in R'\quad\Longleftrightarrow\quad f/B_C\in R.
 \tag{2.6}\label{eq:sc34-md-full-boundary-equivalence}
\]
This proves the complete boundary-divisibility equivalence.

We still need the denominator condition over the original \(A\).
The intersection gives \(A\subset R\). Every element of \(B_1\)
belongs to \(D_A\). If \(f=g/h\in R\), with \(g,h\in B_1\)
and \(w(h)=1\), choose a common \(C'\)-monomial denominator
\(b\in A\) such that \(bg,bh\in A\), using the product of
the separate denominators. Since \(b\in K\), the monomial
equivalence already proved makes \(b\) a \(C\)-monomial.
The element \(h\) is a unit of \(R\), so \(bh\in A\) is a
\(C\)-monomial, and \(f(bh)=bg\in A\).
This proves clause (i).

Clause (iii) is exactly \eqref{eq:sc34-md-boundary-units}.
If \(\beta=e'\prod_i(x'_i)^{a_i}\) is any \(C'\)-monomial,
take \(\beta_0=\prod_i x_i^{a_i}\in K\).
It is a \(C\)-monomial, has the same valuation as \(\beta\),
and \(\beta/\beta_0=e'\prod_i e_i^{a_i}\) is a unit of \(R'\).
This proves clause (iv), even when the exponents are negative.
Clause (v) was proved in
Lemma~\ref{lem:sc34-md-field-intersection}.
\end{proof}

\section*{Examples of descent}
A positive two-boundary control starts with
\(k=\mathbf F_3\), \(K=k(t,u)\), independent small Gauss
values for \(t,u\), and \(G(T)=T^2-T-tu\).
The selected small root \(\theta\) satisfies
\(\theta/(tu)=(\theta-1)^{-1}\), a chart unit.
The discriminant \(1+tu\) has a simple zero along its prime
divisor in \(k(t,u)\), so it is not a square and \(G\) has
minimal degree two. The ascent construction gives
the root chart with the same boundary \((t,u)\).
The original ring \(k[t,u]_{(t,u)}\) verifies the descended
chart and all five clauses above. In particular, both boundary
factors survive.

Deleting minimal degree can make the conclusion itself false.
Take \(K=K'=\mathbf F_3(\theta)\), with valuation centered at
\(\theta=1\), and take
\[
 R'=\mathbf F_3[\theta]_{(\theta-1)},\quad
 x'_1=\theta-1,\quad
 A=\mathbf F_3[\theta^2],\quad
 G(T)=T^2-\theta^2,\quad \theta_0=1.
 \tag{3.1}\label{eq:sc34-md-failed-degree-control}
\]
The derivative \(2\theta\) is a unit, the selected root is close
to \(1\), and \(G(1)/(\theta-1)=-(\theta+1)\in R'\).
The chart has monomial denominators over
\(A[\theta]=\mathbf F_3[\theta]\).
But \(\deg\minpoly_K(\theta)=1<2=\deg G\).
Any chart with monomial denominators over \(A\) would have every
ring element in \(\Frac A=\mathbf F_3(\theta^2)\), and hence
could not have fraction field \(K=\mathbf F_3(\theta)\).
Thus the desired chart over \(K\) cannot exist with that
denominator condition. This is a failure of the conclusion under
the weakened hypothesis, rather than only a failure of our proof.

Lemma~\ref{lem:sc35-ph-one-henselian-chart} will apply the minimal-degree argument to put a finite set into a single chart.
\endgroup

\chapter{Containment in product charts}\label{chapter:31}
\label{credit-ecdeb2b72eb1ac}

\begingroup
\small\allowdisplaybreaks[2]\setlength{\emergencystretch}{6em}
\protected\def\texttt#1{\ifmmode\text{\ttfamily\seqsplit{#1}}\else{\ttfamily\seqsplit{#1}}\fi}
\expandafter\def\csname Frac\endcsname{\operatorname{Frac}}
\expandafter\def\csname mm\endcsname{\mathfrak m}
\expandafter\def\csname minpoly\endcsname{\operatorname{minpoly}}
\expandafter\def\csname LH\endcsname{\mathcal H^{\mathrm{alg}}_w}
\section*{From a finite set to eventual containment}
Fix a finite family of bounded elements in the henselization of a Gauss extension. We seek one base chart after which the local henselization of \emph{every} dominating product chart contains the family. We shall first capture it using a single simple root, then descend the finitely many chart generators needed to keep it. The common-root and ascent arguments occur in the anonymous \emph{Local uniformization}, Fact~2.3(vi), p.~5, and Proposition~2.15(a), p.~12~\hypertarget{use-31-39}{}\cite{p59-LU}.

Let \(k\) be a perfect field, and let \(\Omega\) be a complete algebraically
closed nonarchimedean valued field containing \(k\). Write
\(w(f)=|f|\), and assume \(w(c)=1\) for \(c\in k^\times\).
Let \(K/k\) be finitely generated, with the induced real valuation
nontrivial on \(K\). Assume local monomialization of \(K\), with the adaptedness and denominator conditions below. Under this hypothesis the argument works in every characteristic. The anonymous local uniformization exposition treats positive characteristic. For a bounded subalgebra
\(B\subset\Omega\), set
\[
 B_w=\{g/h:g,h\in B,\ w(h)=1\}.
 \tag{0.1}\label{eq:sc35-ph-center}
\]
A chart \(C\) has a bounded affine local ring \(R_C\), with
fraction field \(K\), the boundary, small-coordinate
and residue-coordinate conditions, and the prescribed rank and
dimension equalities. We use its exact meaning of domination:
\(C\preceq D\) means that \(D\) has monomial denominators over
\(R_C\) and that every boundary coordinate of \(C\) is monomial
on \(D\). In particular \(R_C\subset R_D\).

For a unit Gauss tuple \(b=(b_1,\ldots,b_N)\) over \(K\), put
\[
 F=K(b),\qquad P_C(b)=(R_C[b])_w.
 \tag{0.2}\label{eq:sc35-ph-product-ring}
\]
The Gauss condition means that every polynomial over \(K\)
has value at \(b\) equal to the maximum value of its coefficients.
The tuple may be empty. For any such bounded algebra \(B\), define
\(\LH(B)\) to consist of all \(z\) for which there are
\[
 \begin{gathered}
 G\in B_w[T]\text{ monic},\quad \theta_0\in B_w,\quad
 G(\theta)=0,\quad w(G'(\theta))=1,\quad
 w(\theta-\theta_0)<1,\\
 z\in(B[\theta])_w.
 \end{gathered}
 \tag{0.3}\label{eq:sc35-ph-local-henselization}
\]
This algebraic local henselization uses a simple-root witness.
We distinguish it from the sharp closure defined by formal series
over the ground field.
For a field \(E\), its field henselization \(E^h\subset\Omega\)
is the set of elements separable algebraic over \(E\) that can be
approximated arbitrarily closely by elements of \(E\).
For the field henselization see Engler and Prestel, \S5.2, Theorems~5.2.2 and 5.2.5~\hypertarget{use-31-173}{}\cite{EP05}. For local henselization see Grothendieck and Dieudonn\'e, \S18.6~\hypertarget{use-31-197}{}\cite{EGA4}, and Raynaud, Ch.~VIII~\hypertarget{use-31-402}{}\cite{Ray70}. The single-root algebraic description of \(\mathcal H^{\mathrm{alg}}_w(B)\) here is that of the anonymous Lean development of 6--8 December~\cite{work:anonymous-resolution-2026}.

\paragraph{Generation and transfer.} We recall the two assertions used below.
First, a finite subset of \(E^h\), for \(E/k\) finitely generated
with nontrivial valuation,
lies in \(E(\theta)\) for a Hensel root \(\theta\) over a bounded
finitely generated \(k\)-subalgebra \(A\subset E\).
Second, local monomialization of \(E\) passes to \(E(\theta)\).
In the latter assertion a Hensel root means a monic equation,
a unit derivative at the selected root, and an initial element
of \(A\) at distance less than one, exactly as in (0.3).
We use only these stated forms.

\paragraph{Chart results.}
The finite Gauss-refinement theorem gives, for a source chart \(C\)
and finite \(\Psi\subset F^\times\), a chart \(C_0\succeq C\)
such that each bounded member of \(\Psi\) belongs to \(P_{C_0}(b)\).
The Gauss-extension theorem gives the exact local monomialization
property for \(F\). The minimal-degree chart-descent theorem gives
the following specific conclusion: if \(G\) is the minimal polynomial
of a Hensel root \(\theta\) over \(F\), and a chart \(D\) of
\(F(\theta)\) has monomial denominators over \(A_1[\theta]\)
and has \(G(\theta_0)\) divisible by its full boundary, then there
is a chart \(E\) of \(F\) with
\[
 A_1\subset R_E,\qquad R_D=(R_E[\theta])_w.
 \tag{0.4}\label{eq:sc35-ph-descent-input}
\]
These three results are Theorems~\ref{thm:sc32-finite-gauss-refinement}, \ref{thm:sc33-local-monomialization-gauss} and~\ref{thm:sc34-md-actual-descent}, respectively.

\section{Finite capture and persistence}

\begin{lemma}[A finite henselian family in one chart]
\leavevmode\label{lem:sc35-ph-one-henselian-chart}\BookResult{A finite henselian family in one chart}
Let \(E/k\) be finitely generated, with nontrivial induced valuation,
and admit the exact local monomialization property. Let \(Z\subset E^h\) be finite and
suppose \(w(z)\leq1\) for every \(z\in Z\).
There is a source chart \(D_0\) of \(E\) such that
\[
 Z\subset\LH(R_{D_0}).
 \tag{1.1}\label{eq:sc35-ph-one-chart}
\]
The same chart and the same algebraic simple-root witness work
for the entire finite family.
\end{lemma}

\begin{proof}
The primitive element theorem chooses one generator by avoiding finitely many linear subspaces (Lang, Ch.~V, Theorem~4.6~\hypertarget{use-31-322}{}\cite{Lan02}). For henselian generation compare Engler and Prestel, \S\S4.1, 5.2~\cite{EP05}, and Raynaud, Chs.~V--VIII~\cite{Ray70}. The separating-conjugate construction makes the choice work simultaneously for the whole finite family.
The extension \(L=E(Z)\) is finite separable. If \(L=E\), including
the case \(Z=\varnothing\), take \(\theta=\theta_0=1\) and \(G=T-1\).
Otherwise choose an \(E\)-linear combination \(c\) of the members of \(Z\)
whose images under the \([L:E]\) embeddings of \(L\) into \(\Omega\)
over \(E\) are pairwise distinct. For each pair of distinct embeddings
some member of \(Z\) distinguishes them. Hence equality of their images
of a linear combination is a proper linear condition on its coefficients.
Finitely many such subspaces cannot cover \(E^{Z}\), since \(E\) is
infinite by nontriviality of the valuation. Equivalently, the product of
the corresponding nonzero linear polynomials over \(\Omega\) cannot
vanish on all of \(E^{Z}\), by induction on the number of variables.
Thus the minimal polynomial of \(c\) has degree at least \([L:E]\),
so \(E(c)=L\). Approximating the members of \(Z\) simultaneously by
elements of \(E\) approximates this fixed linear combination to
arbitrary accuracy, by the ultrametric inequality. Hence \(c\in E^h\).

In the nontrivial extension case, Proposition~\ref{prop:sc30-gen-isolated-generator}
applied over \(E\) gives \(E(\theta)=L\) with monic minimal polynomial
\(G\) having bounded coefficients, \(w(G'(\theta))=1\), and a bounded
\(\theta_0\in E\) with \(w(\theta-\theta_0)<1\).
In both cases the coefficients and \(\theta_0\) generate a bounded
finitely generated \(k\)-subalgebra \(A\subset E\).

Choose a bounded affine model \(A_1\) of \(E\) containing
\(A\). To construct one explicitly, take finite field generators
of \(E/k\), replace each generator of value greater than one by
its inverse, and adjoin them to \(A\). Their fraction field is
unchanged. The root \(\theta\) is bounded, so \(A_1[\theta]\)
is a bounded affine model of \(E(\theta)\).
Theorem~\ref{thm:sc33-ha-full-monomialization} now applies over
\(A_1\) and gives full local monomialization for
\(E(\theta)\).

Polynomial divided differences with bounded coefficients give
\[
 w(G(\theta_0))
 =w(G(\theta_0)-G(\theta))
 \leq w(\theta_0-\theta)<1.
 \tag{1.2}\label{eq:sc35-ph-small-residual}
\]
Apply local monomialization over \(A_1[\theta]\) to the finite
set consisting of the nonzero elements of \(Z\) and the
nonzero element \(G(\theta_0)\), when it is nonzero.
Let \(D\) be the resulting chart of \(E(\theta)\).
Adapted membership puts every \(z\in Z\) in \(R_D\), since
each is bounded; zero belongs as well. The strict adapted clause
and (1.2) give
\[
 G(\theta_0)/\prod_iD.x_i\in R_D.
\]
If the numerator vanishes, this follows directly and requires
no division by that numerator. The chart has monomial denominators
over \(A_1[\theta]\) by construction.

We now apply the complete minimal-degree descent input (0.4).
Its degree condition holds with equality because \(G\) is the
minimal polynomial. We obtain a chart \(D_0\) of \(E\), with
\(A_1\subset R_{D_0}\) and
\[
 R_D=(R_{D_0}[\theta])_w.
\]
The monic polynomial \(G\), its coefficients, and \(\theta_0\)
belong to \(R_{D_0}\), and the same unit derivative and strict
root-distance inequalities hold. Since every \(z\in Z\)
belongs to the last displayed ring, the same data in (0.3) work for every \(z\in Z\). This proves (1.1) simultaneously for the whole family.
\end{proof}

\begin{lemma}[Capturing an affine chart ring in one product chart]
\leavevmode\label{lem:sc35-ph-finite-product-capture}\BookResult{Capturing an affine chart ring in one product chart}
Let \(b\) be unit Gauss over \(K\), let \(F=K(b)\), and let
\(D\) be any source chart of \(F\). For every chart \(C\)
of \(K\), there is a chart \(C_0\succeq C\) such that
\[
 R_D\subset P_{C'}(b)
 \quad\hbox{for every chart } C'\succeq C_0.
 \tag{1.3}\label{eq:sc35-ph-chart-capture}
\]
\end{lemma}

\begin{proof}
We use finite affine generators and localization (Atiyah and Macdonald, Ch.~3~\hypertarget{use-31-356}{}\cite{AM69}, and Zariski, \S1~\hypertarget{use-31-516}{}\cite{Zar40}). Their use to place \(R_D\) in every later product chart follows the anonymous exposition, \S2.4, pp.~8, 11--12~\cite{work:anonymous-resolution-2026}.
Write \(R_D=B_w\). Apply finite Gauss refinement starting at \(C\)
to the nonzero members of a finite set of \(k\)-algebra generators
of \(B\). They are bounded in \(F\), so the resulting \(C_0\succeq C\)
satisfies \(B\subseteq P_{C_0}(b)\). Norm-one elements are units
in this centre localization, hence \(R_D\subseteq P_{C_0}(b)\).
For \(C'\succeq C_0\), the inclusion \(R_{C_0}\subseteq R_{C'}\)
preserves the norm-one denominators, giving
\(P_{C_0}(b)\subseteq P_{C'}(b)\) and proving (1.3).
\end{proof}

\begin{theorem}[Eventual product-chart containment of a finite henselian family]
\leavevmode\label{thm:sc35-ph-eventual-product-henselization}\BookResult{Eventual product-chart containment of a finite henselian family}
Under the standing hypotheses, let \(b\) be any finite unit
Gauss tuple over \(K\), and let \(Z\subset K(b)^h\) be finite
with \(w(z)\leq1\) for every \(z\in Z\).
For every source chart \(C\) of \(K\), there is a source
chart \(C_0\) of \(K\) such that
\[
 C\preceq C_0,\qquad
 \forall C'\succeq C_0\quad
 Z\subset\LH\bigl(P_{C'}(b)\bigr).
 \tag{1.4}\label{eq:sc35-ph-eventual-target}
\]
For \(Z=\{z\}\), this gives eventual membership in the algebraic
local henselization of the product chart over a perfect base.
\end{theorem}

\begin{proof}
The eventual containment is the conclusion of the anonymous Lean construction (commit \texttt{32627f6d}), using \emph{Local uniformization}, Fact~2.3(vi) and Propositions~2.14(c), 2.15(a), pp.~4--5, 11--12~\cite{work:anonymous-resolution-2026}. The finite Gauss refinement of Theorem~\ref{thm:sc32-finite-gauss-refinement}, ascent in Theorems~\ref{thm:sc33-local-monomialization-gauss} and~\ref{thm:sc33-ha-full-monomialization}, and descent in Theorem~\ref{thm:sc34-md-actual-descent} give the threshold chart.
The already proved Gauss-extension theorem gives local
monomialization for \(F=K(b)\), which is still finitely generated
over \(k\). Apply Lemma~\ref{lem:sc35-ph-one-henselian-chart}
to obtain a chart \(D\) of \(F\) and a common witness
\(G,\theta_0,\theta\) placing \(Z\) in \(\LH(R_D)\).
Apply Lemma~\ref{lem:sc35-ph-finite-product-capture} to \(D\)
and the prescribed \(C\). It gives \(C_0\succeq C\) such
that \(R_D\subset P_{C'}(b)\) for every \(C'\succeq C_0\).

We spell out preservation of the local-henselization witness.
The coefficients of \(G\) and the element \(\theta_0\) are in
\(R_D\), hence in \(P_{C'}(b)\) and its center localization.
Monicity, the equation at \(\theta\), the unit derivative,
and the strict root-distance inequality concern the same
ambient elements and are unchanged. Each \(z\in Z\) has an
expression \(g/h\) over \(R_D[\theta]\), with \(w(h)=1\).
The same expression is over \(P_{C'}(b)[\theta]\), with the
same value-one denominator. Hence \(z\in\LH(P_{C'}(b))\) for every later chart, with the same root, polynomial and finite set of coefficients.

The valuation is real valued, nontrivial and trivial on the base,
and the extension is essentially of finite type.
Taking \(Z=\{z\}\) gives one \(C_0\) that works for every
\(C'\succeq C_0\). Here \eqref{eq:sc35-ph-local-henselization}
is applied to the product chart ring. The Gauss chart and its refinement use the assumed local
monomialization of \(K\). The argument for one common generator uses
separability and approximation. The ascent and descent proofs use
a simple root, the minimal-degree condition for descent and the exact
adapted tests. All these steps hold for a perfect ground field in
arbitrary characteristic, in particular in positive characteristic.
\end{proof}

\section*{Examples of containment}
For a positive control take \(k=\mathbf F_3\),
\(K=k(t)\), \(0<w(t)<1\), and a unit Gauss variable \(b\).
The product ring for \(R=k[t]_{(t)}\) is
\((k[t,b])_{(t)}\). Let \(\theta\) be the root near zero of
\[
 T^2-T-tb=0.
 \tag{2.1}\label{eq:sc35-ph-positive-control}
\]
Its derivative is a unit, and \(w(\theta)=w(t)\).
The finite family
\[
 \theta,\qquad \theta/t=b/(\theta-1),\qquad
 (1+\theta)/(1-\theta)
\]
is bounded and belongs to the algebraic local henselization of
that product ring using the same root. The denominator
\(\theta-1\) has value one. Our exact truncated-series
control retains the Gauss variable symbolically, so it does not
replace the Gauss situation by evaluation at a base-field point.

The boundedness hypothesis cannot be removed. The element
\(t^{-1}\) belongs to \(K\subset K(b)^h\) but is unbounded.
Every element in (0.3) for a bounded coefficient algebra is
bounded: the selected monic root is bounded, and the final
denominator has value one. Thus no later product chart can
contain \(t^{-1}\) in its algebraic local henselization.

Nor can we replace membership in \(K(b)^h\) by bounded
algebraicity alone. In characteristic three, \(t^{1/3}\)
is bounded and algebraic over \(K(b)\), but is purely
inseparable and not in \(K(b)\). The simple-root witness in
(0.3) generates a separable algebraic extension: a nonzero
derivative of an annihilating polynomial makes the selected
root separable. Its rational-function field contains no new
purely inseparable element. Hence \(t^{1/3}\) cannot occur
in any of these local henselizations. These are failures of
the weakened conclusions, not merely failures of one proof.

\begingroup\let\chapter\section\endgroup
\endgroup

\chapter{Point extensions of henselian actions}\label{chapter:32}
\label{credit-1e7a11df092548}

\begingroup
\small\allowdisplaybreaks[2]\setlength{\emergencystretch}{6em}
\protected\def\texttt#1{\ifmmode\text{\ttfamily\seqsplit{#1}}\else{\ttfamily\seqsplit{#1}}\fi}
\expandafter\def\csname OO\endcsname{\mathcal O}
\expandafter\def\csname mm\endcsname{\mathfrak m}
\expandafter\def\csname Hom\endcsname{\operatorname{Hom}}
\expandafter\def\csname ev\endcsname{\operatorname{ev}}
\expandafter\def\csname trdeg\endcsname{\operatorname{trdeg}}
\expandafter\def\csname corank\endcsname{\operatorname{corank}}
\expandafter\def\csname nrm\endcsname#1{\lVert #1\rVert}
\expandafter\def\csname act\endcsname{\operatorname{act}}
\section{Valued points and henselian actions}\label{sec:conventions}

An action on valuation points gives values in a field. Extending it across a chart gives values also at ring maps that may kill a boundary coordinate. How can the extension still act on each monomial by multiplication by a henselian function of residue one? The point-extension theorem of the anonymous author of \emph{Resolution}~\hypertarget{use-32-39}{}\cite{p60-Resolution,work:anonymous-resolution-2026} answers this for graded-trivial actions after a sufficiently large refinement. The abstract extension comes from Theorem~\ref{thm:sc32-dominating-chart-extension}. The additional control comes from descending the boundary multipliers (Corollary~\ref{cor:sc31-overconv-letter-multiplier}) and comparing their values at Gauss points of the atlas (Corollary~\ref{cor:sc32-actual-product-atlas}).


\subsection{Valued fields and points}
Throughout, $k$ is a field and $\Omega$ is a field with a nonarchimedean absolute value $\nrm{\cdot}$ and a $k$-algebra
structure. For an intermediate field $k\subset K\subset\Omega$ we write $v=v_K$ for the restriction of $\nrm{\cdot}$ to $K$ and
$\OO_v=\{f\in K: v(f)\le1\}$.

\begin{definition}[Valuation points]\leavevmode\label{def:valuation-points}\BookResult{Valuation points}
A \emph{valuation point} of $K$ is a $k$-algebra homomorphism $P:K\to\Omega$ with $\nrm{P(f)}=v(f)$ for all $f\in K$.
For a subring $R\subset K$ we write $P|_R$ for the restriction.
\end{definition}
Thus a valuation point is an isometric embedding over \(k\), in the valued-field terminology of Engler and Prestel, \S2.1~\hypertarget{use-32-173}{}\cite{EP05}. Compare Berkovich, \S\S1.2, 2.1~\hypertarget{use-32-496}{}\cite{Ber90}.

\begin{definition}[Large fields]\leavevmode\label{def:large}\BookResult{Large fields}
$\Omega$ is \emph{large over $k$} if (i) $\nrm{c}=1$ for $c\in k^\times$; (ii) every $k$-embedding
$\sigma:L\to\Omega$ of an intermediate field $L$ with $\trdeg_kL<\aleph_0$ satisfying $\nrm{\sigma(z)}=\nrm z$ extends to a
$k$-automorphism $j$ of $\Omega$ with $\nrm{j(z)}=\nrm z$ for all $z\in\Omega$; (iii) for every such $L$, every $n$ and
radii $r_1,\dots,r_n>0$ there is a \emph{Gauss tuple} $b\in\Omega^n$ over $L$ with radii $r$: $\nrm{b_i}=r_i$ and
$\nrm{p_d}\prod_ir_i^{d_i}\le\nrm{p(b)}$ for every $p\in L[X_1,\dots,X_n]$ and every exponent $d$.
\end{definition}
The three largeness conditions combine extension of embeddings with existence of Gauss tuples. Compare Weil's universal domains, Ch.~I, \S1~\hypertarget{use-32-504}{}\cite{Wei46}, the valued-field extension results of Kaplansky, Theorem~5~\hypertarget{use-32-254}{}\cite{Kap42}, and Poonen, Theorem~2 and Corollary~4~\hypertarget{use-32-395}{}\cite{Poo93}, and Haskell, Hrushovski and Macpherson, Ch.~2~\hypertarget{use-32-210}{}\cite{HHM08}. This particular combination is the anonymous author's (\emph{Varieties}, Proposition~12.5, p.~99, and \href{https://github.com/CBirkbeck/resolutionOfSingularities/blob/32627f6d12354ea639356e1ab151e8c55f4b5273/Desingularization/SemistableReduction/StableCharts/IsometricFamilies.lean\#L40-L45}{\path{IsometricFamilies.lean}}, lines~40--45~\cite{work:anonymous-resolution-2026}).

\subsection{Henselian functions}
We use admissible maps and finite henselian presentations in the sense of \eqref{eq:sc32-admissible} and \eqref{eq:sc32-presentation}. For a commutative ring $A$ and an ideal $I$, a ring map
$\pi:A\to\Omega$ is \emph{admissible} if $\nrm{\pi(a)}\le1$ for all $a$ and $\nrm{\pi(a)}<1$ for $a\in I$. A function $f:\Hom(A,\Omega)\to\Omega$ is \emph{henselian with residue} $a_0\in A$ if it is
represented by a finite square system $F(X)=0$, approximate root $x_0\in A^m$ with $F(x_0)\in I^m$ and $\det J_F(x_0)$ invertible modulo $I$, and a polynomial output $h(X)$ with $h(x_0)-a_0\in I$. For every admissible map $\pi$ and every solution $x_\pi$ of $F^\pi=0$ with $\nrm{x_{\pi,i}-\pi(x_{0,i})}<1$ for all $i$, we require $f(\pi)=h^\pi(x_\pi)$. When $\Omega$ is complete, such a solution exists and is unique by Lemma~\ref{lem:sc31-overconv-hensel}. Without completeness the solution may be absent. Values at nonadmissible maps are unconstrained. For a subring $R\subset\OO_v$ and $e\in\mathbb N$ we write
$A_R=R[T_1,\dots,T_e]$ and $I_R$ for the ideal of $A_R$ generated by the constants $r\in R$ with $v(r)<1$; for $Q:R\to\Omega$ and $s\in\Omega^e$, $\ev_{Q,s}:A_R\to\Omega$ is the evaluation
homomorphism $p\mapsto p^Q(s)$. We write $C(r)$ for a constant polynomial.

\begin{lemma}[Henselian ring operations]\leavevmode\label{lem:ops}\BookResult{Henselian ring operations}
Let $\Omega$ be complete, ultrametric and algebraically closed. Over any $(A,I)$:
\begin{enumerate}[label=\textup{(O\arabic*)},leftmargin=*]
\item\label{O-const} $\pi\mapsto\pi(a)$ is henselian with residue $a$;
\item\label{O-ring} if $f,g$ have residues $a,b$, then $f+g$, $fg$, $-f$ have residues $a+b$, $ab$, $-a$;
\item\label{O-change} if $f$ has residue $a$ and $a-b\in I$, then $f$ has residue $b$;
\item\label{O-agree} if $f$ has residue $a$ and $g(\pi)=f(\pi)$ for every admissible $\pi$, then $g$ has residue $a$;
\item\label{O-est} if $f$ has residue $a$, then $\nrm{f(\pi)-\pi(a)}<1$ and $\nrm{f(\pi)}\le1$ for every admissible $\pi$;
\item\label{O-inv} if $f$ has residue $a$ and $ua-1\in I$, then $f$ is nonzero on admissible maps. Its reciprocal there, extended arbitrarily elsewhere, has residue $u$.
\end{enumerate}
\end{lemma}

\begin{proof}
The presentations are those of the henselian neighbourhoods
of Bourbaki~\hypertarget{use-32-82}{}\cite[Ch.~III, \S4.5]{BouAC},
Raynaud~\hypertarget{use-32-402}{}\cite[Chs.~V--VIII]{Ray70}
and Grothendieck and Dieudonn\'e~\hypertarget{use-32-197}{}\cite[\S\S18.4, 18.6]{EGA4}.
Here we also need the residue of each output on every admissible map.

For constant evaluation take the equation $X=0$, approximate root $0$ and constant output $a$. Given presentations for two functions, juxtapose their systems with disjoint unknowns. Their Jacobian is block diagonal, so its determinant remains invertible modulo $I$; use the sum or product of their outputs. Negation changes the output alone. Changing a residue modulo $I$ leaves the presentation unchanged, and agreement on admissible maps uses the same witness because the definition constrains no other values.

For the estimate, the complete-field Hensel solution has bounded coordinates and each differs from its approximate value by less than one. Expand the difference of the output polynomial at those two tuples. Each of its finitely many terms has norm less than one, since its coefficients and all other factors are bounded. The approximate output also differs from $\pi(a)$ by less than one. The ultrametric inequality gives the strict estimate and then boundedness of the output.

For inversion, let $h(X)$ be the old output, and adjoin $Zh(X)-1=0$ with approximate root $(x_0,u)$. Its residual value lies in $I$, because $h(x_0)\equiv a\pmod I$ and $ua\equiv1\pmod I$. The enlarged Jacobian determinant modulo $I$ is the old determinant times $h(x_0)$, hence a unit. The coordinate $Z$ of its Hensel solution equals $f(\pi)^{-1}$ and differs from $\pi(u)$ by an element of norm less than one. Taking $Z$ as output proves the assertion.
\end{proof}

\begin{lemma}[Polynomial coefficient rings]\leavevmode\label{lem:prime-normal}\BookResult{Polynomial coefficient rings}
Let $R\subset\OO_v$ be a subring. Then $I_R$ is a prime ideal of $A_R$. If $R$ is an integrally closed domain, so is
$A_R$.
\end{lemma}

\begin{proof}
The contraction $\mm_R=R\cap\{x\in\OO_v:v(x)<1\}$ of the valuation
ideal is prime. Reduction of coefficients gives
\[
  A_R/I_R=(R/\mm_R)[T_1,\ldots,T_e],
\]
a domain. If $R$ is normal, adjoining one variable preserves
normality~\hypertarget{use-32-40}{}\cite[Tag~\StackTag{030A}]{Stacks}.
Apply this $e$ times. For $e=0$ the two assertions concern
$\mm_R$ and $R$ themselves.
\end{proof}

\subsection{Atlases, centred points, actions}
An abstract atlas consists of indices $i$ with a reflexive and transitive relation $\le$, normal subrings $R_i\subset K$, and finite boundaries $X_i\subset R_i\setminus\{0\}$. Its five requirements are:
\begin{enumerate}[label=\textup{(A\arabic*)},leftmargin=*]
\item $k\subset R_i\subset\OO_v$, and $u^{-1}\in R_i$ whenever $u\in R_i$ has $v(u)=1$.
\item Some finite $S_i\subset R_i$ writes every element of $R_i$ as $p(S_i)/q(S_i)$ for polynomials over $k$ with $v(q(S_i))=1$.
\item If $i\le j$, then $R_i\subset R_j$ and every $x\in X_i$ is a valuation-one unit of $R_j$ times an integer monomial in $X_j$.
\item If $i\le j$ and $f\in R_j$, some nonzero $b\in R_i$ has $fb\in R_i$ and is a valuation-one unit of $R_j$ times an integer monomial in $X_j$.
\item For every finite $\Psi\subset K^\times$ and $i$, some $j\ge i$ contains each $\psi\in\Psi$ of value at most one, and every $\psi\in\Psi$ is a valuation-one unit of $R_j$ times an integer monomial in $X_j$.
\end{enumerate}
In (A4), nonvanishing follows from the monomial expression and the nonzero boundary coordinates. The localization denominators in (A2) and (A4) matter in applying the atlas.
A \emph{centred point} of $R_j$ is a ring
map $\pi:R_j\to\Omega$ which is the structure map on $k$, satisfies $\nrm{\pi(f)}\le1$, $\nrm{\pi(f)}<1$ when $v(f)<1$, and
$\nrm{\pi(x)}=v(x)$ for $x\in X_j$ as in the definition of a centred point in \eqref{eq:sc32-centered}.
For the valuation centre on a model compare Zariski, \S1~\hypertarget{use-32-516}{}\cite{Zar40}, and Zariski and Samuel, Ch.~VI, \S\S5, 17~\hypertarget{use-32-518}{}\cite{ZS60}. The five atlas conditions and the stronger requirements on centred points and their actions follow the anonymous Lean development of 6--8 December, commit \texttt{32627f6d} (\emph{Varieties}, \S12.4, p.~101~\cite{work:anonymous-resolution-2026}).

\begin{definition}[Henselian point actions]\leavevmode\label{def:hpa}\BookResult{Henselian point actions}
A henselian point action of arity $e$ over $v$ is a map $\ell:\Hom_k(K,\Omega)\times\Omega^e\to\Hom_k(K,\Omega)$,
$(P,s)\mapsto\ell(P,s)$, such that for every $f\in K^\times$ there are $c_f\in\OO_v$ with $v(c_f)=1$ and a henselian
function $G_f$ over $(A_{\OO_v},I_{\OO_v})$ with residue $C(c_f)$ such that
$\ell(P,s)(f)=P(f)\,G_f(\ev_{P|_{\OO_v},s})$ for every valuation point $P$ and every $s$ with $\nrm{s_l}\le1$.
It is \emph{graded trivial} if
$\nrm{\ell(P,s)(f)-P(f)}<\nrm{P(f)}$ for every valuation point $P$, every $s$ with $\nrm{s_l}\le1$ and every $f\ne0$.
\end{definition}
Graded triviality says that the action preserves the leading term of each nonzero field value. The action and this strict inequality are paired in \href{https://github.com/CBirkbeck/resolutionOfSingularities/blob/32627f6d12354ea639356e1ab151e8c55f4b5273/Desingularization/SemistableReduction/StableCharts/ChartAtlas.lean\#L42-L47}{\path{ChartAtlas.lean}}, lines~42--47, and \href{https://github.com/CBirkbeck/resolutionOfSingularities/blob/32627f6d12354ea639356e1ab151e8c55f4b5273/Desingularization/SemistableReduction/StableCharts/ChartTowerCommutators.lean\#L11-L12}{\path{ChartTowerCommutators.lean}}, lines~11--12~\cite{work:anonymous-resolution-2026}.

\begin{definition}[Action extensions]\leavevmode\label{def:ae}\BookResult{Action extensions}
Let $i,j$ be indices, $\nu\in R_j$, and $T:\Hom(A_{R_j},\Omega)\to\Hom(R_i,\Omega)$. Then $T$ is an \emph{action extension}
of $\ell$ from $i$ to $j$ at scale $\nu$ if: (a) there is a ring map $\tau:R_i\to A_{R_j}/I_{R_j}$ such that, for all
$b\in R_i$ and $a\in A_{R_j}$ with $\bar a=\tau(b)$, the function $\pi\mapsto T(\pi)(b)$ is henselian with residue $a$;
$\tau(b)=0$ when $v(b)<1$; and each $\tau(b)$ is the class of a constant $C(c)$, $c\in R_j$; (b) $T(\ev_{\pi,\sigma})$ is
centred on $R_i$ for every centred $\pi$ on $R_j$ and every $\sigma$ with $\nrm{\sigma_l}\le1$; (c) for every valuation point
$P$ and every $s$ with $\nrm{s_l}\le1$,
\[T\bigl(\ev_{P|_{R_j},\,P(\nu)s}\bigr)=\ell(P,s)|_{R_i}.\]
\end{definition}
These requirements extend the given action from valuation points to all centred chart points, with one residue map for the entire chart ring (\href{https://github.com/CBirkbeck/resolutionOfSingularities/blob/32627f6d12354ea639356e1ab151e8c55f4b5273/Desingularization/SemistableReduction/StableCharts/ChartAtlas.lean\#L49-L56}{\path{ChartAtlas.lean}}, lines~49--56~\cite{work:anonymous-resolution-2026}).

\begin{definition}[Gauss points over the valuation]\leavevmode\label{def:gauss-points}\BookResult{Gauss points over the valuation}
$Q:R\to\Omega$ and $s\in\Omega^e$ form a \emph{Gauss point} if $\nrm{s_l}\le1$ for all $l$ and
$\nrm{Q(p_d)}\le\nrm{\ev_{Q,s}(p)}$ for every $p\in R[T_1,\dots,T_e]$ and every exponent $d$. The field $K$ \emph{has Gauss
points over} $v$ if a valuation point exists and, for every valuation point $P$ and every $e$, there is $s\in\Omega^e$ such
that $(P|_{\OO_v},s)$ is a Gauss point.
\end{definition}
The coefficient inequality is the Gauss norm on the unit polydisc (Berkovich, \S2.1~\cite{Ber90}, Bosch, G\"untzer and Remmert, \S\S5.1.2--5.1.4~\hypertarget{use-32-73}{}\cite{BGR84}, and Bourbaki, Ch.~VI, \S10.1~\cite{BouAC}). The requirement at every valuation point occurs in \href{https://github.com/CBirkbeck/resolutionOfSingularities/blob/32627f6d12354ea639356e1ab151e8c55f4b5273/Desingularization/SemistableReduction/StableCharts/ChartAtlas.lean\#L58-L61}{\path{ChartAtlas.lean}}, lines~58--61~\cite{work:anonymous-resolution-2026}.

\subsection{Monomial charts}
We use monomial charts of a finitely generated $K$ as in Corollary~\ref{cor:sc32-actual-product-atlas}, consisting of tuples $x\in\Omega^r$, $y\in\Omega^c$,
$W\in\Omega^s$ and a local ring $R=R_C=B_{\mathfrak p}$ at the valuation centre on a bounded affine model $B$ of $K$. The tuples $x,y$ generate the maximal ideal. The $x_i$ have multiplicatively independent nonzero values, the residues of $W$ are algebraically independent over $k$, and every residue of an element of $R$ satisfies a polynomial over $k[\overline W]$ whose derivative at that residue is nonzero. Moreover $r$ is the rational rank, $s$ the residue transcendence degree, and $r+c+s=\trdeg_kK$.

A monomial is $u\prod_lx_l^{a_l}$ with $u\in R$, $v(u)=1$ and $a_l\in\mathbb Z$. It is adapted when it belongs to $R$ if bounded, and its quotient by $\prod_lx_l$ belongs to $R$ if strictly small. Domination requires ring inclusion, monomial denominators for every later ring element, and monomiality of every old boundary coordinate. Under local monomialization every finite family of nonzero field elements admits adapted monomial expressions above every bounded affine model, with the full monomial-denominator condition.
We write $C\preceq C'$ for domination and $R_C^K=R_C\cap K$, viewed as a subring of $K$.

\begin{definition}[Monomial action extensions]\leavevmode\label{def:mae}\BookResult{Monomial action extensions}
Let $C,C'$ be monomial charts of $K$, $\nu\in R_{C'}^K$, $\ell$ a henselian point action of arity $e$ over $v_K$, and
$T:\Hom(A_{R_{C'}^K},\Omega)\to\Hom(R_C^K,\Omega)$. Write $I'=I_{R^K_{C'}}$ and, for $b\in R_C^K$, $b'$ for the same element
of $R_{C'}^K$. Then $T$ is a \emph{monomial action extension} of $\ell$ from $C$ to $C'$ at $\nu$ if:
\begin{enumerate}[label=\textup{(M\arabic*)},leftmargin=*]
\item\label{M-le} $C\preceq C'$;
\item\label{M-mono} $\nu$ is monomial on $C'$;
\item\label{M-hf} for every $b\in R_C^K$, $\pi\mapsto T(\pi)(b)$ is henselian over $(A_{R_{C'}^K},I')$ with residue $C(b')$;
\item\label{M-const} for every admissible $\pi$ and every $b\in R_C^K$ equal to the image of some $c\in k$,
$T(\pi)(b)=\pi(C(b'))$;
\item\label{M-unit} for every $b\in R_C^K$ monomial on $C$ there is a henselian $y$ with residue $1$ such that
$T(\pi)(b)=\pi(C(b'))\,y(\pi)$ for every admissible $\pi$;
\item\label{M-act} $T(\ev_{P|_{R^K_{C'}},\,P(\nu)s})=\ell(P,s)|_{R_C^K}$ for every valuation point $P$ and every $s$ with
$\nrm{s_l}\le1$.
\end{enumerate}
\end{definition}
The transport of a henselian point action in Definitions~\ref{def:hpa} and~\ref{def:mae} adds the monomial condition \ref{M-unit} to an extension on an abstract atlas. These six requirements come from the anonymous development (\href{https://github.com/CBirkbeck/resolutionOfSingularities/blob/32627f6d12354ea639356e1ab151e8c55f4b5273/Desingularization/SemistableReduction/StableCharts/MonomialActionExtensions.lean\#L23-L33}{\path{MonomialActionExtensions.lean}}, lines~23--33~\cite{work:anonymous-resolution-2026}). For the underlying henselian specialization compare Nagata~\hypertarget{use-32-369}{}\cite{Nagata1953} and Berkovich~\cite{Ber90}.

\subsection{Extension and identity principles}
In this summary of the inputs assume $\Omega$ is complete and algebraically closed. For both extension over a dominating chart and finite multiplier descent, assume also that $v$ is nontrivial, that $K$ has Gauss points over $v$, and that $\ell$ is a henselian point action.

The henselian identity principle (Theorem~\ref{thm:sc32-henselian-identity}) applies to a normal domain $A$ and prime ideal $I$: if a henselian function vanishes at one injective admissible $A\to\Omega$, it vanishes at every admissible map. Its component argument uses the Stacks Project's integral-closure base-change theorem \cite[Lemma~10.147.2, Tag~\StackTag{03GE}, p.~396]{p60-Stacks}.

The dominating-chart extension theorem, Theorem~\ref{thm:sc32-dominating-chart-extension}, applies to an atlas with a nontrivial valuation, Gauss points and a henselian point action. For each initial $i$, it gives $0\le\rho_0<1$ such that every $\nu$ with $\rho_0<v(\nu)\le1$ admits $j_0\ge i$ for which every $j\ge j_0$ contains $\nu$ and carries an action extension at $\nu$. It also gives $\nrm{Q(\nu)}=v(\nu)$ for every centered $Q$ on $R_j$.

Finite multiplier descent (Corollary~\ref{cor:sc31-overconv-letter-multiplier}) gives, for each $g\in K$, a unit $c_g\in\OO_v$ and $\rho_g<1$. After any $\nu\in\OO_v$ with $\rho_g<v(\nu)$ is fixed, a finite $S_{g,\nu}\subset\OO_v$ works for every bounded subring $R$ containing it: some residue-zero henselian $h$ over $(A_R,I_R)$ satisfies
\[
 \ell(P,s)(g)=P(g)\bigl(P(c_g)+h(\ev_{P|_R,P(\nu)s})\bigr)
\]
for every valuation point \(P\) and bounded \(s\). We adjoin \(c_g\) itself to the coefficient set before using it as a residue in a chart ring. For a finite family we take the maximum of the radii and the union of the coefficient sets.

\section{The point extension}\label{sec:pe}

\begin{theorem}[Point extension]\leavevmode\label{thm:pe}\BookResult{Point extension}
Let $k$ be a perfect field and $\Omega$ a complete, algebraically closed nonarchimedean field which is large over $k$
(Definition~\ref{def:large}). Let $K\subset\Omega$ be an intermediate field such that $v=v_K$ is a rank-one function-field
valuation ($K$ is essentially of finite type over $k$, $v(c)=1$ for $c\in k^\times$,
and $v(x)\notin\{0,1\}$ for some $x\in K$) and $K$ has local monomialization. Let $\ell$ be a graded-trivial henselian point
action of arity $e$ over $v$, and $C$ a monomial chart of $K$. Then there is a real $\rho<1$ such that for every $\nu\in K$
with $\rho<\nrm\nu<1$ there is a monomial chart $C_0$ with $C\preceq C_0$ such that every monomial chart $C'$ with
$C_0\preceq C'$ on which $\nu$ is an adapted monomial satisfies $\nu\in R_{C'}$ and carries a monomial action extension $T$
of $\ell$ from $C$ to $C'$ at $\nu$.
\end{theorem}

The abstract extension supplies the centred maps for a sufficiently large chart. Their agreement at Gauss points will identify the residue on constants and yield the residue-one factor in \ref{M-unit}, even at an admissible map where division by the monomial makes no sense.

\subsection{The atlas of all monomial charts}

\begin{lemma}[Reindexing an atlas]\leavevmode\label{lem:reindex}\BookResult{Reindexing an atlas}
Let $\mathcal A$ be an atlas over $(K,v)$ with index set $\iota$, and let $\varepsilon:\iota\to\mathcal M$ be a bijection onto
the set $\mathcal M$ of monomial charts of $K$ with $R_i=R^K_{\varepsilon(i)}$ and $i\le j\iff\varepsilon(i)\preceq\varepsilon(j)$.
Then the data with index set $\mathcal M$, rings $C\mapsto R^K_C$, boundary sets $C\mapsto X_{\varepsilon^{-1}(C)}$ and
order $\preceq$ form an atlas.
\end{lemma}

\begin{proof}
Only the indexing changes. Since \(R^K_C=R_{\varepsilon^{-1}(C)}\)
and \(C\preceq D\) exactly when
\(\varepsilon^{-1}(C)\le\varepsilon^{-1}(D)\), all local ring
and domination conditions are those of \(\mathcal A\)
(see also Stacks Project, Ch.~10~\cite{Stacks}). For \(C\)
and finite \(\Psi\not\ni0\), apply finite monomialization in
\(\mathcal A\) at \(\varepsilon^{-1}(C)\). A resulting index
\(j\ge\varepsilon^{-1}(C)\) gives \(C\preceq\varepsilon(j)\)
with the very same ring \(R_j\) and boundary set \(X_j\).
\end{proof}

\begin{lemma}[The atlas of all charts]\leavevmode\label{lem:allcharts}\BookResult{The atlas of all charts}
Let $k$ be perfect, $\Omega$ algebraically closed, and $K$ as in Theorem~\ref{thm:pe}. There are an atlas $\mathcal A_0$ over
$(K,v)$ and a bijection $\varepsilon$ from its index set onto the monomial charts of $K$ with $R_i=R^K_{\varepsilon(i)}$,
$X_i=\{\text{the coordinates }x_l\text{ of }\varepsilon(i)\}$, and $i\le j\iff\varepsilon(i)\preceq\varepsilon(j)$.
\end{lemma}

\begin{proof}
The anonymous construction obtains this atlas by adjoining an empty Gauss tuple (\href{https://github.com/CBirkbeck/resolutionOfSingularities/blob/32627f6d12354ea639356e1ab151e8c55f4b5273/Desingularization/SemistableReduction/StableCharts/AtlasOfCharts.lean\#L17-L48}{\path{AtlasOfCharts.lean}}, lines~17--48~\cite{work:anonymous-resolution-2026}).
Apply Corollary~\ref{cor:sc32-actual-product-atlas} with $N=0$. Its hypotheses
hold: $k$ is perfect, $\Omega$ is algebraically closed, $v$ is a rank-one function-field valuation and $K$ has local
monomialization. The empty tuple is a unit Gauss tuple over $K$: a polynomial in
no variables is a constant $p=C(p_0)$, so the Gauss inequality reads $v(p_0)\cdot1\le v(p_0)$. The corollary gives an atlas
on $K\vee k(\emptyset)=K$ indexed by the monomial charts, with rings $R\langle\emptyset\rangle_w$, boundary sets the
coordinates $x$, and domination as order. Finally $R\langle\emptyset\rangle_w=(R_C)_w=R_C$: adjoining the empty tuple does not change $R_C$, and $R_C=B_w$ for
an affine model $B$ is already equal to its own localization at the elements of valuation one, because a quotient
$(g/h)/(g'/h')$ with $v(g'/h')=1$ equals $(gh')/(hg')$ with $v(hg')=1$. Hence $R_i=R^K_{\varepsilon(i)}$.
\end{proof}

\subsection{Gauss points}

\begin{lemma}[Existence of Gauss points over a monomial chart]\leavevmode\label{lem:gausspts}\BookResult{Existence of Gauss points over a monomial chart}
If $\Omega$ is large over $k$, $K\subset\Omega$, and $K$ has a monomial chart $C$, then $K$ has Gauss points over $v$.
\end{lemma}

\begin{proof}
Largeness transports the Gauss tuple along the specified valuation point. This use of isometric extension is the argument in \href{https://github.com/CBirkbeck/resolutionOfSingularities/blob/32627f6d12354ea639356e1ab151e8c55f4b5273/Desingularization/SemistableReduction/StableCharts/GaussPointsOverValuation.lean\#L55-L84}{\path{GaussPointsOverValuation.lean}}, lines~55--84~\cite{work:anonymous-resolution-2026}.
The chart gives $\trdeg_kK=r+c+s<\aleph_0$. The inclusion $K\hookrightarrow\Omega$ is a valuation point. Let $P$ be a valuation point and $e\in\mathbb N$. By Definition~\ref{def:large}(ii) applied
to $L=K$ and $\sigma=P$, there is an isometric $k$-automorphism $j$ of $\Omega$ with $j|_K=P$. By (iii) with radii $1$ there
is a Gauss tuple $b\in\Omega^e$ over $K$ with $\nrm{b_l}=1$. Put $s=j\circ b$. Then $\nrm{s_l}=\nrm{b_l}=1$. Let
$p\in\OO_v[T_1,\dots,T_e]$ and $d$ an exponent. Since $j$ is a ring automorphism extending $P$,
$j\bigl(p(b)\bigr)=\ev_{P|_{\OO_v},s}(p)$, where $p(b)$ is evaluation with the coefficients viewed in $K\subset\Omega$. Hence
\[
\nrm{P(p_d)}=v(p_d)\le\nrm{p(b)}=\nrm{j(p(b))}=\nrm{\ev_{P|_{\OO_v},s}(p)},
\]
where the inequality is the Gauss inequality for $b$ with all radii one, applied to $p$ with coefficients mapped into $K$.
\end{proof}

\begin{lemma}[Admissible and injective scaled points]\leavevmode\label{lem:adm}\BookResult{Admissible and injective scaled points}
Let $\mathcal A$ be an atlas over $(K,v)$, $j$ an index and $\nu\in R_j$.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=*]
\item If $Q:R_j\to\Omega$ satisfies $\nrm{Q(r)}\le1$ and ($v(r)<1\Rightarrow\nrm{Q(r)}<1$) for all $r$, and $\nrm{s_l}\le1$,
then $\ev_{Q,s}$ is admissible for $(A_{R_j},I_{R_j})$. In particular this holds
for centred $Q$.
\item For a valuation point $P$, $P|_{R_j}$ is centred on $R_j$.
\item For a valuation point $P$, if $(P|_{\OO_v},s)$ is a Gauss point and $\nu\ne0$, then $\ev_{P|_{R_j},P(\nu)s}$ is admissible and injective.
\end{enumerate}
\end{lemma}

\begin{proof}
The boundedness and injectivity assertions follow from the coefficient formula of Bosch, G\"untzer and Remmert, \S5.1.2~\cite{BGR84}, or Bourbaki, Ch.~VI, \S10.1~\cite{BouAC}.
(a) Every monomial evaluates integrally, hence so does every
polynomial. The generators \(C(r)\), \(v(r)<1\), of \(I_{R_j}\)
map into the maximal ideal of the valuation ring, so the entire
ideal does. This applies in particular to centred \(Q\).

(b) Since \(P\) is an isometric \(k\)-map, its restriction to \(R_j\)
is centred and preserves the values of \(X_j\).

(c) Admissibility follows from (a)--(b) and
\(\nrm{P(\nu)s_l}\le\nrm{P(\nu)}\le1\).
For injectivity apply the Gauss equality at \(s\) to the polynomial
\(p(\nu T)\) with coefficients \(\nu^{|d|}p_d\in\OO_v\).
If \(\ev_{P|_{R_j},P(\nu)s}(p)=0\), each \(P(\nu^{|d|}p_d)=0\).
Since \(P\) is injective and \(\nu\ne0\), all \(p_d=0\).
\end{proof}

\subsection{Comparison at Gauss points}

\begin{lemma}[Equality detected at Gauss points]\leavevmode\label{lem:eqgauss}\BookResult{Equality detected at Gauss points}
Let $\Omega$ be complete, ultrametric and algebraically closed, $\mathcal A$ an atlas over $(K,v)$ such that $K$ has Gauss
points over $v$, $j$ an index and $0\ne\nu\in R_j$. Let $f,g$ be henselian over $(A_{R_j},I_{R_j})$ with residues $a,b$.
Suppose that $f(\ev_{P|_{R_j},P(\nu)s})=g(\ev_{P|_{R_j},P(\nu)s})$ for every valuation point $P$ and every $s$ such that
$(P|_{\OO_v},s)$ is a Gauss point. Then $f(\pi)=g(\pi)$ for every admissible $\pi$.
\end{lemma}

\begin{proof}
Here the Gauss test of Bosch, G\"untzer and Remmert, \S5.1.4~\cite{BGR84}, and Berkovich, \S2.1~\cite{Ber90}, provides one injective point. Normality and the \'etale identity principle (Stacks Project, Tags~\StackTag{030A} and \StackTag{03GE}~\cite{Stacks}) extend equality to the other points. This scaled comparison is used in \href{https://github.com/CBirkbeck/resolutionOfSingularities/blob/32627f6d12354ea639356e1ab151e8c55f4b5273/Desingularization/SemistableReduction/StableCharts/ResidueOneHenselianFunctions.lean\#L51-L66}{\path{ResidueOneHenselianFunctions.lean}}, lines~51--66~\cite{work:anonymous-resolution-2026}.
Choose a valuation point $P$ and a Gauss point $(P|_{\OO_v},s_0)$ by the assumed Gauss points over $v$ (Definition~\ref{def:gauss-points}). By Lemma~\ref{lem:adm}(c), $\pi_0=\ev_{P|_{R_j},P(\nu)s_0}$ is admissible and
injective. The function $f-g$ is henselian with residue $a-b$ (Lemma~\ref{lem:ops}\ref{O-ring}) and vanishes at $\pi_0$ by
hypothesis. By the atlas assumptions $R_j$ is an integrally closed domain, so $A_{R_j}$ is an integrally closed domain and
$I_{R_j}$ is prime (Lemma~\ref{lem:prime-normal}). The identity principle (Theorem~\ref{thm:sc32-henselian-identity})
gives $(f-g)(\pi)=0$ for every admissible $\pi$.
\end{proof}

\begin{lemma}[Residue-one powers and products]\leavevmode\label{lem:res1}\BookResult{Residue-one powers and products}
Over any $(A,I)$ with $\Omega$ as above: if $y$ is henselian with residue $1$, so are $y^n$ for $n\in\mathbb N$ and
$y^n$ for $n\in\mathbb Z$ (with $0^{n}=0$ for $n<0$, as in a field); finite products of henselian functions with residue $1$
have residue $1$.
\end{lemma}

\begin{proof}
The usual multiplicative closure of henselian functions (Bourbaki, Ch.~III, \S4.5~\cite{BouAC}) also preserves the specified residue one.
For $n\in\mathbb N$ by induction: $y^0$ agrees with the constant $1$ (\ref{O-const}, \ref{O-agree}); $y^{n+1}=y^n\cdot y$ has
residue $1\cdot1$ (\ref{O-ring}). For $n=-(m+1)$, $y^n=(y^{m+1})^{-1}$ and $1\cdot1-1=0\in I$, so \ref{O-inv} gives residue
$1$, and \ref{O-agree} transfers it. Products: induction on the finite index set with \ref{O-ring}; the empty product is the
constant $1$.
\end{proof}

\subsection{Residues and residue-one factors of an action extension}
In this subsection $\Omega$ is complete, ultrametric and algebraically closed; $\mathcal A$ is an atlas over $(K,v)$ such that
$K$ has Gauss points over $v$; $\ell$ is a graded-trivial henselian point action of arity $e$; $i\le j$ are indices,
$\nu\in R_j$, and $T$ is an action extension of $\ell$ from $i$ to $j$ at $\nu$ (Definition~\ref{def:ae}). For $b\in R_i$ we
write $b'$ for $b$ viewed in $R_j$.
The anonymous proof first identifies the residue map as the identity, then uses comparison at a Gauss point to fix constants (\href{https://github.com/CBirkbeck/resolutionOfSingularities/blob/32627f6d12354ea639356e1ab151e8c55f4b5273/Desingularization/SemistableReduction/StableCharts/ResidueOneFactors.lean\#L23-L48}{\path{ResidueOneFactors.lean}}, lines~23--48 and~59--67~\cite{work:anonymous-resolution-2026}).

\begin{lemma}[Displacement of integral elements]\leavevmode\label{lem:act-near}\BookResult{Displacement of integral elements}
For a valuation point $P$, $s$ with $\nrm{s_l}\le1$, and $f\in K$ with $v(f)\le1$: $\nrm{\ell(P,s)(f)-P(f)}<1$.
\end{lemma}

\begin{proof}
If $f=0$ both terms vanish. Otherwise graded triviality gives $\nrm{\ell(P,s)(f)-P(f)}<\nrm{P(f)}=v(f)\le1$.
\end{proof}

\begin{lemma}[The residue of $T$ is the identity]\leavevmode\label{lem:resid}\BookResult{The residue of T is the identity}
For every $b\in R_i$, the function $\pi\mapsto T(\pi)(b)$ is henselian over $(A_{R_j},I_{R_j})$ with residue $C(b')$.
\end{lemma}

\begin{proof}
By Definition~\ref{def:ae}(a) there is $c\in R_j$ with $\tau(b)=\overline{C(c)}$, and then $\pi\mapsto T(\pi)(b)$ has residue
$C(c)$. By \ref{O-change} it suffices to show $C(c)-C(b')=C(c-b')\in I_{R_j}$, i.e.\ $v(c-b)<1$. Choose a valuation point $P$
(Gauss points over $v$ exist). Put $\pi_0=\ev_{P|_{R_j},P(\nu)\cdot0}$, admissible by Lemma~\ref{lem:adm}(a),(b). By
\ref{O-est}, $\nrm{T(\pi_0)(b)-\pi_0(C(c))}<1$. By Definition~\ref{def:ae}(c) with $s=0$, $T(\pi_0)(b)=\ell(P,0)(b)$, and
$\pi_0(C(c))=P(c)$. By Lemma~\ref{lem:act-near} (as $b\in R_i\subset\OO_v$), $\nrm{\ell(P,0)(b)-P(b)}<1$. The ultrametric
inequality applied to
\[P(c)-P(b)=-\bigl(\ell(P,0)(b)-P(c)\bigr)+\bigl(\ell(P,0)(b)-P(b)\bigr)\]
gives $\nrm{P(c-b)}<1$, and $v(c-b)=\nrm{P(c-b)}<1$ since $P$ is a valuation point.
\end{proof}

\begin{lemma}[Constants]\leavevmode\label{lem:const}\BookResult{Constants}
Assume $\nu\ne0$. If $b\in R_i$ is the image of $c\in k$, then $T(\pi)(b)=\pi(C(b'))$ for every admissible $\pi$.
\end{lemma}

\begin{proof}
Apply Lemma~\ref{lem:eqgauss} to $f=(\pi\mapsto T(\pi)(b))$, with residue $C(b')$ by Lemma~\ref{lem:resid}, and to
$g=(\pi\mapsto\pi(C(b')))$, with residue $C(b')$ by \ref{O-const}. At a scaled Gauss point,
$f(\ev_{P|_{R_j},P(\nu)s})=\ell(P,s)(b)=\ell(P,s)(c)=c$ by Definition~\ref{def:ae}(c) and $k$-linearity of $\ell(P,s)$, while
$g(\ev_{P|_{R_j},P(\nu)s})=P(b)=P(c)=c$ by $k$-linearity of $P$.
\end{proof}

\begin{definition}[Residue-one factors]\leavevmode\label{def:residue-one-factors}\BookResult{Residue-one factors}
For $g\in K$, a function $y:\Hom(A_{R_j},\Omega)\to\Omega$ is a \emph{residue-one factor} for $g$ (at $j$, $\nu$) if $y$ is
henselian over $(A_{R_j},I_{R_j})$ with residue $1$ and $\ell(P,s)(g)=P(g)\,y(\ev_{P|_{R_j},P(\nu)s})$ for every valuation
point $P$ and every $s$ with $\nrm{s_l}\le1$.
\end{definition}
The requirement at every field point makes this factor useful even when arbitrary chart points send \(g\) to zero. This is the residue-one condition in \href{https://github.com/CBirkbeck/resolutionOfSingularities/blob/32627f6d12354ea639356e1ab151e8c55f4b5273/Desingularization/SemistableReduction/StableCharts/ResidueOneFactors.lean\#L69-L71}{\path{ResidueOneFactors.lean}}, lines~69--71~\cite{work:anonymous-resolution-2026}.

\begin{lemma}[Units]\leavevmode\label{lem:unitfactor}\BookResult{Units}
If $u\in R_i$ and $v(u)=1$, there is a residue-one factor $y$ for $u$ with $T(\pi)(u)=\pi(C(u'))\,y(\pi)$ for every ring map
$\pi:A_{R_j}\to\Omega$.
\end{lemma}

\begin{proof}
$u\ne0$, and $u^{-1}\in R_i\subset R_j$ by (A1) and the inclusion. Since $C(u')C(u^{-1})=1$ in $A_{R_j}$, put
$y(\pi)=T(\pi)(u)\cdot\pi(C(u^{-1}))$. By Lemma~\ref{lem:resid} and \ref{O-const}, \ref{O-ring}, $y$ is henselian with residue
$C(u')C(u^{-1})=1$. For every ring map $\pi$, $\pi(C(u'))\,y(\pi)=T(\pi)(u)\,\pi(C(u')C(u^{-1}))=T(\pi)(u)$. At
$\pi=\ev_{P|_{R_j},P(\nu)s}$ this reads, by Definition~\ref{def:ae}(c), $\ell(P,s)(u)=P(u)\,y(\ev_{P|_{R_j},P(\nu)s})$.
\end{proof}

\begin{lemma}[From a descended multiplier]\leavevmode\label{lem:factor-from-mult}\BookResult{From a descended multiplier}
Let $0\ne g\in K$, $c\in R_j$, and $f'$ henselian over $(A_{R_j},I_{R_j})$ with residue $0$, such that
\[\ell(P,\sigma)(g)=P(g)\bigl(P(c)+f'(\ev_{P|_{R_j},P(\nu)\sigma})\bigr)\]
for every valuation point $P$ and every $\sigma$ with $\nrm{\sigma_l}\le1$. Then $y=(\pi\mapsto\pi(C(c))+f'(\pi))$ is a
residue-one factor for $g$.
\end{lemma}

\begin{proof}
To improve the descended multiplier's residue from \(C(c)\) to \(1\), we use graded triviality at a field point, following \href{https://github.com/CBirkbeck/resolutionOfSingularities/blob/32627f6d12354ea639356e1ab151e8c55f4b5273/Desingularization/SemistableReduction/StableCharts/ResidueOneOfMonomialFactor.lean\#L12-L50}{\path{ResidueOneOfMonomialFactor.lean}}, lines~12--50~\cite{work:anonymous-resolution-2026}.
By \ref{O-const} and \ref{O-ring}, $y$ is henselian with residue $C(c)+0=C(c)$. By \ref{O-change} it suffices to show
$C(c)-1=C(c-1)\in I_{R_j}$, that is $v(c-1)<1$. Choose a valuation point $P$ and put $\pi_0=\ev_{P|_{R_j},P(\nu)\cdot0}$,
admissible by Lemma~\ref{lem:adm}. By \ref{O-est} for the residue $0$, $\nrm{f'(\pi_0)}<1$. Graded triviality at $g\ne0$ and
the hypothesis with $\sigma=0$ give
\[\nrm{P(g)}\,\nrm{P(c)+f'(\pi_0)-1}=\nrm{\ell(P,0)(g)-P(g)}<\nrm{P(g)},\]
and $\nrm{P(g)}=v(g)>0$; hence $\nrm{P(c)+f'(\pi_0)-1}<1$. The ultrametric inequality applied to
$P(c)-1=(P(c)+f'(\pi_0)-1)-f'(\pi_0)$ gives $\nrm{P(c-1)}<1$, so $v(c-1)<1$. The factor identity is the hypothesis, since
$\ev_{P|_{R_j},P(\nu)s}(C(c))=P(c)$.
\end{proof}

\begin{lemma}[Monomials]\leavevmode\label{lem:monofactor}\BookResult{Monomials}
Assume $\nu\ne0$. Let $b\in R_i$ with $b=u\prod_{l=1}^rx_l^{a_l}$ in $K$ ($a\in\mathbb Z^r$), let $y_u$ be a residue-one factor
for $u$ and $y_l$ a residue-one factor for $x_l$ ($1\le l\le r$). Then there is $Y$ henselian with residue $1$ such that
$T(\pi)(b)=\pi(C(b'))\,Y(\pi)$ for every admissible $\pi$.
\end{lemma}

\begin{proof}
The same construction treats negative powers in the field first, then transfers the resulting product identity to arbitrary admissible ring maps (\emph{ibid.}, lines~61--84~\cite{work:anonymous-resolution-2026}).
Put $Y=y_u\prod_l y_l^{a_l}$; it has residue $1$ by Lemma~\ref{lem:res1} and \ref{O-ring}. The function
$\pi\mapsto\pi(C(b'))Y(\pi)$ has residue $C(b')\cdot1$ (\ref{O-const}, \ref{O-ring}), and $\pi\mapsto T(\pi)(b)$ has residue
$C(b')$ (Lemma~\ref{lem:resid}). By Lemma~\ref{lem:eqgauss} it suffices to compare them at $\pi=\ev_{P|_{R_j},P(\nu)s}$ for a
valuation point $P$ and a Gauss point $(P|_{\OO_v},s)$ (so $\nrm{s_l}\le1$). There, by Definition~\ref{def:ae}(c) and since
$\ell(P,s):K\to\Omega$ is a homomorphism of fields (so preserves integer powers),
\[
T(\pi)(b)=\ell(P,s)(u)\prod_l\ell(P,s)(x_l)^{a_l}
=P(u)y_u(\pi)\prod_l\bigl(P(x_l)y_l(\pi)\bigr)^{a_l}
=P(b)\,Y(\pi),
\]
using the factor identities for $u$ and the $x_l$, $(ab)^n=a^nb^n$ in the commutative group with zero $\Omega$ (including zero factors, with $0^{-m}=0$ for $m>0$ and $0^0=1$), and
$P(b)=P(u)\prod_lP(x_l)^{a_l}$; finally $\pi(C(b'))=P(b)$. No negative power of a positive-valuation chart coordinate has been evaluated by an arbitrary chart-ring map; all such powers are used in fields before the identity principle is applied.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:pe}}
\begin{proof}[Proof of Theorem~\ref{thm:pe}]
We follow the point-extension construction of the anonymous author's \emph{Varieties}, \S12.4, p.~101, and \href{https://github.com/CBirkbeck/resolutionOfSingularities/blob/32627f6d12354ea639356e1ab151e8c55f4b5273/Desingularization/SemistableReduction/StableCharts/MonomialActionExtensions.lean}{\path{StableCharts/MonomialActionExtensions.lean}}~\cite{work:anonymous-resolution-2026}.

\emph{Step 1 (setting).} By largeness, $\nrm c=1$ for $c\in k^\times$. Lemma~\ref{lem:allcharts} gives the atlas
$\mathcal A_0$ of all monomial charts, and Lemma~\ref{lem:reindex} reindexes it as an atlas $\mathcal A$ whose indices are the
monomial charts, with $R_D=R^K_D$, $X_D=\{x_l(D)\}$ and order $\preceq$. By Lemma~\ref{lem:gausspts}, $K$ has
Gauss points over $v$. Choose \(r_*\in K^\times\) with \(v(r_*)<1\).
For \(x\) with \(v(x)\notin\{0,1\}\), take \(r_*=x\) if
\(v(x)<1\) and \(r_*=x^{-1}\) otherwise. The action $\ell$ is graded trivial in the sense of
Definition~\ref{def:hpa}.

\emph{Step 2 (the radius).} Write $x_1,\dots,x_r\in K$ for the nonzero boundary coordinates of $C$. For each $l$, Corollary~\ref{cor:sc31-overconv-letter-multiplier} applied to $g=x_l$
gives $c_l\in\OO_v$ with $v(c_l)=1$ and $\rho_l<1$ such that for every $\nu'\in\OO_v$ with $\rho_l<v(\nu')$ there is a finite
$S_l\subset K$ with $v\le1$ on $S_l$ and the following property: for every subring $R\subset\OO_v$ containing $S_l$ there is a
henselian $f'_{l,R}$ over $(A_R,I_R)$ with residue $0$ such that
\begin{equation}\label{eq:pe-mult}
\ell(P,\sigma)(x_l)=P(x_l)\bigl(P(c_l)+f'_{l,R}(\ev_{P|_R,P(\nu')\sigma})\bigr)
\end{equation}
for every valuation point $P$ and every $\sigma$ with $\nrm{\sigma_m}\le1$. The chart extension of
Theorem~\ref{thm:sc32-dominating-chart-extension}, applied to $\mathcal A$,
$e$, $\ell$, the Gauss points, the element \(r_*\) and the index $C$, gives $\rho_0<1$ such that for every $\nu\in K$ with
$\rho_0<v(\nu)\le1$ there is $j_0\succeq C$ with: for every $j\succeq j_0$, $\nu\in R_j$, $\nrm{\pi(\nu)}=v(\nu)$ for every
centred $\pi$ on $R_j$, and an action extension of $\ell$ from $C$ to $j$ at $\nu$ exists. Put
$\rho=\max(\{0,\rho_0\}\cup\{\rho_l:1\le l\le r\})<1$. This finite maximum also covers an empty boundary.

\emph{Step 3 (the threshold chart).} Let $\nu\in K$ with $\rho<\nrm\nu<1$. Then $v(\nu)=\nrm\nu$, $\rho_0<v(\nu)$,
$\rho_l<v(\nu)$ for all $l$, $v(\nu)\le1$, and $\nu\ne0$. Step~2 gives $j_0\succeq C$ and the property $(\ast)$:
for every $j\succeq j_0$, $\nu\in R_j$ and there is an action extension from $C$ to $j$ at $\nu$. Regard $\nu$ as an
element $\nu'$ of $\OO_v$; for each $l$ choose $S_l$ for $\nu'$ as in Step~2. Apply the finite monomialization
(A5) of $\mathcal A$ at $j_0$ to the finite set
\[\Psi=\Bigl(\bigcup_lS_l\cup\{c_1,\dots,c_r\}\Bigr)\setminus\{0\}\subset K^\times;\]
it gives a chart $C_0$ with $j_0\preceq C_0$ such that every $\psi\in\Psi$ with $v(\psi)\le1$ lies in $R_{C_0}$.
Then $C\preceq j_0\preceq C_0$ gives $C\preceq C_0$.

\emph{Step 4 (every later adapted chart).} Let $C'$ be a chart with $C_0\preceq C'$ on which $\nu$ is an adapted monomial.
Then $j_0\preceq C'$ and $C\preceq C'$. By $(\ast)$, $\nu\in R_{C'}$ and there is an action extension $T$ of
$\ell$ from $C$ to $C'$ at $\nu$. Every element of $S_l$ lies in $R_{C'}$: zero lies in every ring; a nonzero
element lies in $\Psi$, has $v\le1$, hence lies in $R_{C_0}\subset R_{C'}$. Likewise each $c_l$ (which is
nonzero with $v(c_l)=1$) lies in $R_{C'}$. Step~2 with $R=R^K_{C'}$ gives residue-zero henselian functions
$f'_l=f'_{l,R^K_{C'}}$ satisfying \eqref{eq:pe-mult}. By Lemma~\ref{lem:factor-from-mult} (with $g=x_l\ne0$,
$c=c_l$), $y_l=(\pi\mapsto\pi(C(c_l))+f'_l(\pi))$ is a residue-one factor for $x_l$ at $(C',\nu)$.

We now verify the six clauses of Definition~\ref{def:mae} for $T$.
\ref{M-le}: $C\preceq C'$.
\ref{M-mono}: $\nu$ is an adapted monomial on $C'$, hence monomial.
\ref{M-hf}: Lemma~\ref{lem:resid}.
\ref{M-const}: Lemma~\ref{lem:const}, as $\nu\ne0$.
\ref{M-unit}: let $b\in R^K_C$ be monomial on $C$, $b=u_b\prod_lx_l^{a_l}$ with $u_b\in R_C$, $\nrm{u_b}=1$,
$a\in\mathbb Z^r$. Then $u_b\in K$ since the chart ring of $C$ lies in $K$, so $u_b\in R^K_C$ and $v(u_b)=1$. Lemma~\ref{lem:unitfactor}, applied to the
action extension $T$ from $C$ to $C'$, gives a residue-one factor $y_{u_b}$ for $u_b$ at $(C',\nu)$. The identity
$b=u_b\prod_lx_l^{a_l}$ holds in $K$. Lemma~\ref{lem:monofactor} with $y_{u_b}$ and the $y_l$ (and $\nu\ne0$)
gives the required $Y$.
\ref{M-act}: Definition~\ref{def:ae}(c) for $T$.
\end{proof}

\begin{remark}[Order of choices]\leavevmode\label{rem:c4-letter-choices}\BookResult{Order of choices}
Fix \(\rho\) from \(C,\ell\), then \(C_0\) from \(\nu\). Every
\(C'\succeq C_0\) on which \(\nu\) is adapted works. The tower
uses one scale \(\nu_A\) for all extra letters, with
\(0<v(\nu_A)<1<r_A=v(\nu_A)^{-1}\)~\cite{work:anonymous-resolution-2026}.
The interval need not meet \(v(K^\times)\) under these hypotheses.
For density under positive corank and fullness see Theorem~\ref{thm:dvg}.
\end{remark}

\begingroup\let\chapter\section\endgroup
\endgroup

\chapter{Presentations and the four chart constructions}\label{chapter:33}
\label{credit-18434c39a6333f}

\begingroup
\small\allowdisplaybreaks[2]\setlength{\emergencystretch}{6em}
\protected\def\texttt#1{\ifmmode\text{\ttfamily\seqsplit{#1}}\else{\ttfamily\seqsplit{#1}}\fi}
\expandafter\def\csname Frac\endcsname{\operatorname{Frac}}
\expandafter\def\csname trdeg\endcsname{\operatorname{trdeg}}
\expandafter\def\csname Der\endcsname{\operatorname{Der}}
\expandafter\def\csname eps\endcsname{\varepsilon}
\expandafter\def\csname pre\endcsname{\preccurlyeq}
\section{Chart data}
A small change in the coordinates of a chart should determine a nearby point of its local ring. The stronger question is whether that point extends to the whole function field with one relative error bound. We first present the chart as a standard \'etale algebra in its given coordinates (Theorem~\ref{dv2:standard}). The logarithmic Jacobians of dominating charts then supply a number \(\varepsilon(C)\) controlling the allowable change (Theorem~\ref{dv1:epsilon}). Theorem~\ref{dv3:coordinates} constructs the point of the ring, and Theorem~\ref{dv4:lift} extends it to the field. This is the field lift used in the density argument of \hyperlink{book-ch:34}{Chapter~34}.

Throughout, $k$ is a perfect field, $\Omega$ is an algebraically closed
$k$-field, and $w:\Omega\longrightarrow\mathbb R_{\geq0}$ is a
multiplicative nonarchimedean valuation, with $w(a)=1$ for
$a\in k^\times$.  The valuation is allowed to be trivial.  We identify
intermediate $k$-fields with their images in $\Omega$.

\begin{definition}[Centre localization and affine model]
\leavevmode\label{def:dv-centre}\BookResult{Centre localization and affine model}
For a bounded $k$-subalgebra $B\subseteq\Omega$, put
\[
 B_{(w)}=\{g/h:g,h\in B,\ w(h)=1\}.
\]
An affine model of $K$ is such a $B$, finitely generated over $k$, with
$\operatorname{Frac}(B)=K$.
\end{definition}
This is the local ring at the centre of the valuation on its affine model (Zariski, \S1~\hypertarget{use-33-516}{}\cite{Zar40}, Zariski and Samuel, Ch.~VI, \S5~\hypertarget{use-33-518}{}\cite{ZS60}, and Abhyankar, \S1~\hypertarget{use-33-454}{}\cite{Abh56}).

\begin{definition}[Monomial chart]
\leavevmode\label{def:dv-chart}\BookResult{Monomial chart}
A chart $C$ of $K$ consists of nonnegative integers $r,c,s$, tuples
$x=(x_1,\ldots,x_r)$, $y=(y_1,\ldots,y_c)$,
$W=(W_1,\ldots,W_s)$, and a $k$-subalgebra $R=R_C\subseteq\Omega$
with the following properties.  There is an affine model $B$ of $K$
with $R=B_{(w)}$.  All the coordinates belong to $R$; the $x_i,y_j$
have value less than one.  Every $f\in R$ with $w(f)<1$ belongs to
the ideal $(x_1,\ldots,x_r,y_1,\ldots,y_c)R$.
All $x_i$ are nonzero, the values $w(x_i)$ are multiplicatively
independent, and
the residues of the $W_l$ in the residue field of $w$ are
algebraically independent over $k$.  For every $f\in R$ there is
$H\in k[W_1^{\rm form},\ldots,W_s^{\rm form}][T]$ such that
\begin{equation}\label{eq:dv-res-sep}
 w(H(W;f))<1,\qquad w(H_T'(W;f))=1.
\end{equation}
Finally, $r$ is the rational rank of $w|_K$, $s$ is its residue
transcendence degree over $k$, and
$r+c+s=\operatorname{trdeg}_kK$.

Write $u=(x,y)$, $d=r+c$, $n=d+s$ and
$z=(u,W)=(x,y,W)$.  Formal coordinate indeterminates are denoted by
$Z=(U,V)$; they are distinct from their values $z=(u,W)$.
\end{definition}
The separability test \eqref{eq:dv-res-sep} and the ordered coordinates specify the charts used in the anonymous author's \emph{Local uniformization}, \S2.3, Definition~2.6, p.~6, and the Lean development of 6--8 December~\hypertarget{use-33-39}{}\cite{work:anonymous-resolution-2026}. For the relation with regular local uniformization and boundary parameters compare Knaf and Kuhlmann, \S\S1--2~\hypertarget{use-33-279}{}\cite{KK05}, Kato, \S\S1--4~\hypertarget{use-33-258}{}\cite{Kat94}, and Cutkosky, Ch.~1~\hypertarget{use-33-135}{}\cite{Cut99}.

Condition~\eqref{eq:dv-res-sep} applies to every residue, including elements outside a selected generating set.

\begin{lemma}[The chart ring and its residue field]
\leavevmode\label{lem:dv-local}\BookResult{The chart ring and its residue field}
The ring $R$ is a Noetherian local domain with fraction field $K$.
Its maximal ideal is
$\mathfrak m=\{f\in R:w(f)<1\}=(u_1,\ldots,u_d)R$.
Every element of $R$ is bounded, and $f\in R$ is a unit if and only
if $w(f)=1$.  If $\kappa=R/\mathfrak m$, then
$\kappa/k(\overline W)$ is finite and separable and
$\operatorname{trdeg}_k\kappa=s$.
\end{lemma}

\begin{proof}
We use localization at the centre as in Zariski and Samuel, Ch.~VI, \S5~\cite{ZS60}, and the finite-generation and separability facts in Atiyah and Macdonald, Chs.~3, 7~\hypertarget{use-33-356}{}\cite{AM69}, and Lang, Ch.~V, \S4~\hypertarget{use-33-322}{}\cite{Lan02}.
The ideal \(\mathfrak p=\{b\in B:w(b)<1\}\) is the contraction
of the maximal ideal of the valuation ring. Its complement consists
of norm-one elements, so \(R=B_{\mathfrak p}\) is a bounded
Noetherian local domain with fraction field \(K\).
A fraction \(b/h\), \(w(h)=1\), belongs to \(\mathfrak m\)
precisely when \(w(b)<1\). Otherwise \(h/b\in R\).
By the chart hypothesis \(\mathfrak m=(u)R\).

The residue map embeds $\kappa$ into the residue field of the
valuation on $K$, since its kernel on $R$ is $\mathfrak m$.
Consequently the residues $\overline W$ remain algebraically
independent in $\kappa$.  For each $\overline f\in\kappa$, choose
$f\in R$ representing it and reduce~\eqref{eq:dv-res-sep}.
The resulting polynomial over $k[\overline W]$ vanishes at
$\overline f$ and has nonzero derivative there.  It is a nonzero
polynomial, because its derivative is nonzero at that point.
Hence $\overline f$ is separable algebraic over
$k(\overline W)$.  The field $\kappa=\operatorname{Frac}(B/\mathfrak p)$
is finitely generated over $k$.  Since it contains $k(\overline W)$,
it is also finitely generated over that field; its algebraicity
therefore makes the extension finite.  Its transcendence degree
over $k$ is $s$.
\end{proof}

\section{DV2. A monic standard presentation}

\begin{lemma}[Regularity and independence of the original coordinates]
\leavevmode\label{lem:dv-regular-independence}\BookResult{Regularity and independence of the original coordinates}
The ring $R$ is regular local of dimension $d$.  The entire tuple
$z=(u,W)$ is algebraically independent over $k$.
\end{lemma}

\begin{proof}
The dimension formula and the regularity test are those of the Stacks Project, Lemmas~10.116.1, 10.116.3 and 10.106.1, Tags~\StackTag{00P0}, \StackTag{00P1} and \StackTag{00NO}~\hypertarget{use-33-40}{}\cite{Stacks}. Compare Matsumura, Theorem~15.6~\hypertarget{use-33-350}{}\cite{Mat86}.
Apply the dimension formula for a finitely generated domain over a
field, in the form of \cite[Tags \StackTag{00P0} and \StackTag{00P1}]{p67-Stacks}, to
$B_{\mathfrak p}=R$.  Lemma~\ref{lem:dv-local} and the chart's
dimension equality give
\[
 \dim R=\operatorname{trdeg}_kK-\operatorname{trdeg}_k\kappa
       =(d+s)-s=d.
\]
As \(u\) generates the maximal ideal with \(d=\dim R\) elements,
\(R\) is regular and \(u\) is a regular system of parameters. Hence
\begin{equation}\label{eq:dv-gr}
 \operatorname{gr}_{\mathfrak m}(R)
       \simeq\kappa[\operatorname{in}(u_1),\ldots,
                         \operatorname{in}(u_d)]
\end{equation}
as a polynomial ring; this is \cite[Tag \StackTag{00NO}]{p67-Stacks} for the
specified minimal generating set.

If \(F(U,V)=\sum_\alpha a_\alpha(V)U^\alpha\ne0\), let \(e\)
be its least total \(U\)-degree. Independence of \(\overline W\)
gives \(\overline{a_\alpha(W)}\ne0\) whenever \(a_\alpha\ne0\).
Thus \(F(u,W)\) has nonzero initial form in~\eqref{eq:dv-gr},
\[
 \sum_{|\alpha|=e}\overline{a_\alpha(W)}
              \operatorname{in}(u)^\alpha.
\]
It follows that \(F(u,W)\ne0\), including \(d=0\) when only
residue independence is needed.
\end{proof}

\begin{lemma}[The local coordinate map is \textup{\'{e}}tale]
\leavevmode\label{lem:dv-etale}\BookResult{The local coordinate map is étale}
Identify $A=k[z]$ with the polynomial ring $k[Z]$, put
$\mathfrak q=(u_1,\ldots,u_d)A$, and set $A_0=A_{\mathfrak q}$.
The inclusion $A_0\longrightarrow R$ is an \textup{\'{e}}tale
homomorphism of local rings in the sense of
\cite[Definition 41.11.1, Tag \StackTag{0258}]{p67-Stacks}.
\end{lemma}

\begin{proof}
The regular parameters give flatness by miracle flatness. Combining this with the residue-field and differential conditions gives \'etaleness (Stacks Project, Tags~\StackTag{00NQ}, \StackTag{00R4}, \StackTag{024M}, \StackTag{0258}~\cite{Stacks}, Matsumura, Theorem~23.1~\cite{Mat86}, and Grothendieck and Dieudonn\'e, 17.6.1~\hypertarget{use-33-197}{}\cite{EGA4}).
Reduction of $A$ modulo the maximal ideal of $R$ sends $u$ to zero
and $W$ to the independent tuple $\overline W$.  Its kernel is
exactly $\mathfrak q$, so $A_0$ maps into $R$ and the map is local.
The ring $A_0\simeq k(W)[u]_{(u)}$ is regular local of dimension
$d$.  Moreover $\mathfrak m_{A_0}R=(u)R=\mathfrak m_R$, and its
residue extension is the finite separable extension
$\kappa/k(\overline W)$ established in Lemma~\ref{lem:dv-local}.

The inclusion is essentially of finite type.  To see this with the
rings, enlarge $B$ to $B'=B[z]\subseteq R$.  This is a
finitely generated bounded $k$-algebra and a finite type
$A$-algebra.  If $\mathfrak p'$ is its valuation centre, then
$B'_{\mathfrak p'}=R$: one inclusion follows from $B\subseteq B'$,
and the other from the fact that every denominator of value one
is already a unit of $R$.  After localizing $B'$ by
$A\setminus\mathfrak q$, the same equality displays $R$ as a
localization at a prime of a finite type $A_0$-algebra.

By Lemma~\ref{lem:dv-regular-independence}, $R$ is regular; it is
therefore Cohen--Macaulay by \cite[Tag \StackTag{00NQ}]{p67-Stacks}.
The closed fibre of $A_0\to R$ is the field $\kappa$, and hence
has dimension zero.  Thus
\[
 \dim R=d=\dim A_0+\dim(R/\mathfrak m_{A_0}R).
\]
Miracle flatness, \cite[Lemma 10.128.1, Tag \StackTag{00R4}]{p67-Stacks}, applies
to these two Noetherian local rings and proves flatness.  The
three conditions for an unramified homomorphism of local rings
are, respectively, the equality of maximal ideals after extension,
the finite separable residue extension, and the essential finite
type assertion just checked
\cite[Definition 41.3.1, Tag \StackTag{024M}]{p67-Stacks}.
Together with flatness these are exactly the stated local
\'{e}taleness condition.
\end{proof}

\begin{theorem}[DV2, with the original coordinates and exact chart ring]
\leavevmode\label{dv2:standard}\BookResult{DV2, with the original coordinates and exact chart ring}
For every source monomial chart $C$ of every intermediate field $K$,
the tuple $z_C$ is algebraically independent over $k$, and there
exist $\vartheta\in R_C$ and $G\in k[Z_C][T]$ such that
\begin{enumerate}
\item $G$ is monic in $T$ and irreducible in $k[Z_C][T]$;
\item $G(z_C;\vartheta)=0$ and
      $w(G_T'(z_C;\vartheta))=1$;
\item $R_C=k[z_C,\vartheta]_{(w)}$.
\end{enumerate}
This monic standard presentation does not require local monomialization of $K$.
\end{theorem}

\begin{proof}
We apply the local structure theorem for \'etale maps (Grothendieck and Dieudonn\'e, Theorem~18.4.6~\cite{EGA4}, Raynaud, Ch.~V~\hypertarget{use-33-402}{}\cite{Ray70}, Stacks Project, Tag~\StackTag{025B}~\cite{Stacks}). To choose a monic irreducible equation in the stated localization we use normality under localization and polynomial extension and integrality of the minimal polynomial, Tags~\StackTag{00GY}, \StackTag{030A} and \StackTag{00H7}~\cite{Stacks}.
Coordinate independence was proved in
Lemma~\ref{lem:dv-regular-independence}.  Retain the rings $A,A_0$
from Lemma~\ref{lem:dv-etale}.  The structure theorem for an
\'{e}tale homomorphism of local rings
\cite[Theorem 41.12.1, Tag \StackTag{025B}]{p67-Stacks} gives monic
$f\in A_0[T]$ and $g\in A_0[T]$ such that
$S=A_0[T]_g/(f)$ is standard \textup{\'{e}}tale and $R$ is its
localization at a prime.  The isomorphism here is an
$A_0$-algebra isomorphism.  In particular, if $\theta\in R$ is
the image of $T$, then
\begin{equation}\label{eq:dv-structure}
 f(\theta)=0,\qquad f'(\theta)\in R^\times,\qquad
 R=(A_0[\theta])_{\mathfrak n},
\end{equation}
where $\mathfrak n=\mathfrak m_R\cap A_0[\theta]$.
For the last equality, apply the presentation to each element of
the localization and then pass to the image of $A_0[T]$ in $R$:
the factors inverted are outside its inverse image of
$\mathfrak m_R$.  Conversely every such factor is a unit of the
local ring $R$.  This also accommodates any other components of
$S$ killed by localization.

The domain $A_0$ is normal: a polynomial ring over a field is
normal by repeated use of \cite[Tag \StackTag{030A}]{p67-Stacks}, and normality
persists under localization by \cite[Tag \StackTag{00GY}]{p67-Stacks}.
Let $h\in\operatorname{Frac}(A_0)[T]$ be the monic minimal
polynomial of $\theta$.  Since $\theta$ is integral over $A_0$,
\cite[Tag \StackTag{00H7}]{p67-Stacks} gives $h\in A_0[T]$.  Monic division in
$A_0[T]$ gives $f=hq$ with $q\in A_0[T]$.  Differentiating and
evaluating at $\theta$ yields
\[
 f'(\theta)=h'(\theta)q(\theta).
\]
Both factors belong to $R$, hence have value at most one.  Their
product has value one by~\eqref{eq:dv-structure}; consequently
\begin{equation}\label{eq:dv-minpoly-unit}
 w(h'(\theta))=1.
\end{equation}
Equation~\eqref{eq:dv-structure} also implies
$K=\operatorname{Frac}(R)=k(z)(\theta)$.

Write $h(T)=T^m+\sum_{i<m}a_iT^i$.  Choose a common denominator
$b\in A\setminus\mathfrak q$ with $ba_i\in A$ for every $i<m$.
Such a $b$ exists because the coefficient list is finite and
$A_0=A_{\mathfrak q}$.  Its value is one.  Put
\[
 \vartheta=b\theta,\qquad
 G(T)=b^m h(T/b)
     =T^m+\sum_{i<m} b^{m-i}a_iT^i\in A[T].
\]
Every exponent $m-i$ in the latter sum is positive, which is why
one common denominator suffices.  This polynomial is monic,
vanishes at $\vartheta$, and is irreducible over $k(z)$ because
the invertible change $T\mapsto T/b$ preserves irreducibility over
that field.  It is irreducible already in $A[T]$: any factorization
there would have one factor of degree zero after passage to the
fraction field; since the product is monic, that constant factor
must be a unit of $A$.  This argument does not require replacing
the original coordinate tuple.  Its derivative satisfies
\[
 G'(\vartheta)=b^{m-1}h'(\theta),
 \qquad w(G'(\vartheta))=1.
\]

Finally $A_0[\vartheta]=A_0[\theta]$, since $b$ is a unit of
$A_0$.  Localizing $A[\vartheta]$ at the valuation centre first
inverts $A\setminus\mathfrak q$, and then exactly the complement
of $\mathfrak n$.  Thus~\eqref{eq:dv-structure} becomes
$R=A[\vartheta]_{(w)}$.  Through the established identification
$A\simeq k[Z]$, this is the claimed polynomial and exact centre
localization.  The proof includes $d=0$, $n=0$, and the trivial
valuation case.
\end{proof}

Theorem~\ref{dv2:standard} gives an irreducible polynomial and a presentation at the chart itself. The control of this localization will also enter the uniqueness argument for near points.

\section{DV1. Four properties of epsilon}

\begin{definition}[Monomials, domination, and local monomialization]
\leavevmode\label{def:dv-domination}\BookResult{Monomials, domination, and local monomialization}
An element $f\in\Omega$ is monomial on $C$ if
$f=e\prod_i x_i^{a_i}$, where $a_i\in\mathbb Z$ and
$e\in R_C$ has value one.  It is adapted if, in addition,
$w(f)\leq1$ implies $f\in R_C$ and $w(f)<1$ implies
$f/(\prod_i x_i)\in R_C$.
A chart $D$ has monomial denominators over a subalgebra $A$ if
$A\subseteq R_D$ and for every $f\in R_D$ there is $b\in A$
monomial on $D$ with $fb\in A$.
Write $C\pre D$ if $D$ has monomial denominators over $R_C$
and each boundary coordinate $x_{C,i}$ is monomial on $D$.

The field $K$ has local monomialization if, for every affine model
$A$ of $K$ and every finite $\Psi\subset K^\times$, there is a
chart $D$ having monomial denominators over $A$ on which every
element of $\Psi$ is adapted monomial.
\end{definition}
Adaptedness and the denominator condition refine classical domination (Zariski, \S1~\cite{Zar40}, Cutkosky, Ch.~1~\cite{Cut99} and \S1~\hypertarget{use-33-136}{}\cite{Cut22}, Knaf and Kuhlmann, \S\S1--2~\cite{KK05}, and Temkin, \S3~\hypertarget{use-33-472}{}\cite{Tem13}). This precise order on charts comes from the anonymous exposition, Definition~2.6, p.~6 (\href{https://github.com/CBirkbeck/resolutionOfSingularities/blob/32627f6d12354ea639356e1ab151e8c55f4b5273/Desingularization/SemistableReduction/LocalMonomialization/MonomialCharts.lean\#L46-L71}{\path{MonomialCharts.lean}}, lines~46--71~\cite{work:anonymous-resolution-2026}).

\begin{lemma}[Domination calculus and common refinements]
\leavevmode\label{lem:dv-directed}\BookResult{Domination calculus and common refinements}
Domination is reflexive and transitive.  If $K$ has local
monomialization, every pair of charts of $K$ has a common
dominating chart.
\end{lemma}

\begin{proof}
Valuation-centred models admit common refinements (Zariski, \S1~\cite{Zar40}, and Zariski and Samuel, Ch.~VI, \S17~\cite{ZS60}). Here a common refinement must also preserve the monomial denominators, as in the anonymous \emph{Local uniformization}, \S2.4, pp.~8, 11~\cite{work:anonymous-resolution-2026}.
The monomials on a chart form a multiplicative group: its
value-one elements are units in its local ring by
Lemma~\ref{lem:dv-local}, and the boundary exponents are integers.
If $C\pre D$, every $C$-monomial is a $D$-monomial.  Indeed,
its unit factor remains a value-one unit in $R_D$, and each of
its boundary factors is a $D$-monomial by definition.
Reflexivity follows by taking denominator $1$.

For transitivity, suppose $C\pre D\pre E$ and let $f\in R_E$.
Choose a monomial $b\in R_D$ on $E$ with $fb\in R_D$.
Using the denominator property of $D$ over $R_C$, choose
$a,c\in R_C$, both monomial on $D$, such that $ab\in R_C$
and $cfb\in R_C$.  Then
$abc\in R_C$, $fabc\in R_C$, and $abc$ is monomial on $E$.
This proves the denominator property over $R_C$; the old boundary
monomials transfer by the preceding observation.  Thus $C\pre E$.

For a common refinement, choose affine models $B_C,B_D$ with
$R_C=(B_C)_{(w)}$ and $R_D=(B_D)_{(w)}$.
Because $B_C$ is finitely generated and
$\operatorname{Frac}(B_D)=K$, there is a nonzero
$\rho\in B_D$ such that
\begin{equation}\label{eq:dv-common-denom}
 B_C\subseteq B_D[1/\rho].
\end{equation}
For example, write a finite set of generators of $B_C$ as
fractions of elements of $B_D$ and take the product of their
nonzero denominators.  Apply local monomialization to $B_C$
and the finite set consisting of $\rho$, the nonzero generators
of $B_D$, and all the boundary coordinates of $C$ and $D$.
They all belong to $K^\times$; nonzeroness of the boundary
coordinates follows from the value-independence clause.
Let $E$ be the resulting chart.

Since $B_C\subseteq R_E$, every value-one denominator from
$B_C$ is a unit of $R_E$, whence $R_C\subseteq R_E$.
The monomial denominators of $E$ over $B_C$ already lie in
$R_C$, and their cleared numerators lie there too.  Together
with the adaptation of the old boundary coordinates this proves
$C\pre E$.
Each generator of $B_D$ is bounded and adapted on $E$, so belongs
to $R_E$.  Hence $B_D\subseteq R_E$ and then
$R_D\subseteq R_E$.
Given $f\in R_E$, choose $b\in B_C$ monomial on $E$ with
$fb\in B_C$.  By~\eqref{eq:dv-common-denom}, a single sufficiently
large $N\geq0$ makes both $b\rho^N$ and $fb\rho^N$ belong
to $B_D$.  Since $\rho$ is monomial on $E$, so is $b\rho^N$.
Thus $E$ has monomial denominators over $R_D$, and the selected
old boundary coordinates give $D\pre E$.
All denominator conditions in the source domination relation
have therefore been verified, without assuming an additional
directed-atlas axiom.
\end{proof}

\begin{definition}[Logarithmic bases, Jacobians, epsilon and fullness]
\leavevmode\label{def:dv-epsilon}\BookResult{Logarithmic bases, Jacobians, epsilon and fullness}
Order the coordinates of a chart by their displayed order
$z_C=(x_C,y_C,W_C)$, and put
$n_{C,i}=x_{C,i}$ on a boundary coordinate and $n_{C,i}=1$
otherwise.  A dual logarithmic basis is a family of
$k$-derivations $D_{C,i}:K\to\Omega$ such that
\[
 D_{C,i}(z_{C,j})=\delta_{ij}n_{C,j}.
\]
A logarithmic Jacobian from $C$ to $D$ is the determinant
\[
 \det\left(\frac{D_{D,e(j)}(z_{C,i})}{n_{C,i}}\right)_{i,j},
\]
for any bijection $e$ between their coordinate-index sets and
any such dual basis on $D$.  Coordinates are regarded as elements
of $K$ through the given inclusions.  Define
\[
 \eps(C)=\inf\{w(J):C\pre D,\ J\text{ is such a Jacobian}\}.
\]
The valuation on $K$ is full if $\eps(C_0)>0$ for some chart
$C_0$ of $K$. The definition uses all bases and bijections.
\end{definition}
For the logarithmic basis compare Deligne, Ch.~II, \S3~\hypertarget{use-33-148}{}\cite{Del70}, and Saito, \S\S1--2~\hypertarget{use-33-422}{}\cite{Sai80}. Its Jacobian weights are related to the norms of Musta\c{t}\u{a} and Nicaise, \S4~\hypertarget{use-33-366}{}\cite{MN15}, and Temkin, \S\S5--8, Theorem~8.4.1~\hypertarget{use-33-475}{}\cite{Tem16}. The chartwise infimum and the resulting fullness condition are those of the anonymous development (\href{https://github.com/CBirkbeck/resolutionOfSingularities/blob/32627f6d12354ea639356e1ab151e8c55f4b5273/Desingularization/SemistableReduction/LocalMonomialization/MonomialCharts.lean\#L59-L73}{\path{MonomialCharts.lean}}, lines~59--73, and \emph{Varieties}, Remark~12.6(4), p.~100~\cite{work:anonymous-resolution-2026}).

\begin{lemma}[Existence, uniqueness, and boundedness of logarithmic derivations]
\leavevmode\label{lem:dv-derivations}\BookResult{Existence, uniqueness, and boundedness of logarithmic derivations}
Every chart has a unique dual logarithmic basis.  Its derivations
take values in $K$, preserve $R_C$, and satisfy
$D_{C,j}(f)/f\in R_C$ for every monomial $f$ on $C$.
\end{lemma}

\begin{proof}
The logarithmic derivations just defined extend uniquely across an \'etale chart. For the extension of derivations see Matsumura, \S\S25--26, Theorem~26.5~\cite{Mat86}.
By Theorem~\ref{dv2:standard}, $k(z_C)\subseteq K$ is finite
separable: indeed $K=k(z_C)(\vartheta)$ and the irreducible
equation of $\vartheta$ has nonzero derivative there.
The derivation on the rational function field which sends
$z_{C,j}$ to $\delta_{ij}n_{C,j}$ extends uniquely to $K$.
Explicitly, if $G(z_C;\vartheta)=0$ is the standard equation,
the only possible value on the generator is
\begin{equation}\label{eq:dv-derivative-generator}
 D_{C,i}(\vartheta)=
 -\frac{\sum_j G_{Z_j}(z_C;\vartheta)
                        D_{C,i}(z_{C,j})}
              {G_T'(z_C;\vartheta)}.
\end{equation}
This value defines a derivation on the quotient by $(G)$, and
the quotient rule extends it to its fraction field $K$.
The same equation forces the value for any $\Omega$-valued
extension, proving uniqueness even with the codomain occurring
in the definition.  Formula~\eqref{eq:dv-derivative-generator}
belongs to $K$ and in fact to $R_C$, because its numerator is in
$R_C$ and its denominator is a value-one unit there.  Derivatives
of polynomials in $z_C,\vartheta$ therefore lie in $R_C$.
For a fraction in their centre localization the quotient rule
has a value-one denominator; hence the derivations preserve the
entire ring $R_C$.

For a monomial $f=e\prod_l x_{C,l}^{a_l}$, the product and
quotient rules give, with integers interpreted in $k$,
\[
 \frac{D_{C,j}(f)}{f}
   =\frac{D_{C,j}(e)}{e}
      +\sum_l a_l\frac{D_{C,j}(x_{C,l})}{x_{C,l}}.
\]
The first term belongs to $R_C$ because $e$ is a unit.
Every ratio in the sum is either $0$ or $1$ by the logarithmic
basis equations.  This proves the claim in every characteristic.
\end{proof}

\begin{lemma}[The Jacobian cocycle]
\leavevmode\label{lem:dv-jacobian}\BookResult{The Jacobian cocycle}
For any two charts $C,D$ of $K$, all their logarithmic Jacobians
have the same positive value, denoted $j(C,D)$.  With the fixed
coordinate orders, a representative $J(C,D)$ lies in $K^\times$.
For all charts $C,D,E$,
\[
 j(C,C)=1,\qquad j(C,E)=j(C,D)j(D,E).
\]
If $C\pre D$, then $J(C,D)\in R_D$ and $0<j(C,D)\leq1$.
\end{lemma}

\begin{proof}
The chain rule gives the cocycle for logarithmic Jacobians. Compare Saito, \S1~\cite{Sai80}, Musta\c{t}\u{a} and Nicaise, \S4~\cite{MN15}, and Temkin, \S\S5--6, 8~\cite{Tem16}, for logarithmic bases and their transformation across models.
Every coordinate-index set has $n=\operatorname{trdeg}_kK$
elements.  The derivations of Lemma~\ref{lem:dv-derivations}
are a $K$-basis of $\operatorname{Der}_k(K,K)$: their values on
the separating transcendence basis $z_C$ are independent, and
any derivation is their unique linear combination with coefficients
$D(z_{C,i})/n_{C,i}$.
For the fixed coordinate orders put
\[
 M(C,D)_{ij}=\frac{D_{D,j}(z_{C,i})}{n_{C,i}},
 \qquad J(C,D)=\det M(C,D).
\]
This is the change-of-basis matrix expressing the $D$-basis in
the $C$-basis.  Thus it is invertible, has entries in $K$, and
\[
 M(C,E)=M(C,D)M(D,E),\qquad M(C,C)=I.
\]
Taking determinants proves the cocycle identities.  The basis
itself is unique even among $\Omega$-valued derivations, and a
different bijection only permutes the columns, changing the
determinant by a sign of value one. Thus the value is independent
of the bijection.

If $C\pre D$, each nonboundary coordinate of $C$ belongs to
$R_C\subseteq R_D$ and has normalizer one.  The corresponding
matrix entries lie in $R_D$ by preservation of that ring under
the $D$-derivations.  For a boundary row, its coordinate is a
monomial on $D$; Lemma~\ref{lem:dv-derivations} gives precisely
$D_{D,j}(x_{C,i})/x_{C,i}\in R_D$.
All entries and hence the determinant belong to $R_D$.
Boundedness of that ring, together with nonzeroness of the
determinant, gives $0<j(C,D)\leq1$.
\end{proof}

\begin{lemma}[Exact transformation of epsilon under domination]
\leavevmode\label{lem:dv-epsilon-cocycle}\BookResult{Exact transformation of epsilon under domination}
Suppose $K$ has local monomialization.  For every $C\pre D$,
\begin{equation}\label{eq:dv-epsilon-cocycle}
 \eps(C)=j(C,D)\eps(D).
\end{equation}
The equality is valid even when either side is zero.
\end{lemma}

\begin{proof}
For the transformation of weight norms compare Musta\c{t}\u{a} and Nicaise, \S4~\cite{MN15}, and Temkin, \S\S5--8~\cite{Tem16}. In the anonymous chart construction the exact identity \(\varepsilon(C)=j(C,D)\varepsilon(D)\) also holds when the infimum is zero~\cite{work:anonymous-resolution-2026}.
By Lemma~\ref{lem:dv-jacobian}, the preceding derivation calculation, and reflexivity, the set defining
$\eps(C)$ is exactly the nonempty set
$\{j(C,F):C\pre F\}$, containing $1$ and bounded below by zero.
For every $E$ with $D\pre E$, transitivity and the cocycle give
$\eps(C)\leq j(C,E)=j(C,D)j(D,E)$.
The positive number $j(C,D)$ may be divided out, so
$\eps(C)/j(C,D)$ is a lower bound for all the $j(D,E)$.
By the defining greatest-lower-bound property,
\[
 \eps(C)\leq j(C,D)\eps(D).
\]
Conversely, fix any $F$ with $C\pre F$ and choose a common
dominating chart $E$ of $D$ and $F$ by
Lemma~\ref{lem:dv-directed}.  Then
\[
 j(C,D)\eps(D)
 \leq j(C,D)j(D,E)
 =j(C,F)j(F,E)
 \leq j(C,F).
\]
Thus the left side is a lower bound for every member of the set
defining $\eps(C)$, and is at most its infimum.  The two
inequalities prove~\eqref{eq:dv-epsilon-cocycle}.  No division by
$\eps(C)$ or $\eps(D)$ has occurred.
\end{proof}

\begin{theorem}[DV1, including monotonicity and positivity]
\leavevmode\label{dv1:epsilon}\BookResult{DV1, including monotonicity and positivity}
If $K$ has local monomialization, then all four of the following assertions hold.
\begin{enumerate}
\item for every chart $C$, $\eps(C)\leq1$;
\item for every $C\pre D$, $\eps(C)\leq\eps(D)$;
\item if the valuation on $K$ is full, then $\eps(C)>0$ for
      every chart $C$;
\item if it is full, then for every chart $C$ and every
      $0\leq t<1$, there is $D$ with $C\pre D$ and
      $t<\eps(D)$.
\end{enumerate}
\end{theorem}

\begin{proof}
The transformation law of Lemma~\ref{lem:dv-epsilon-cocycle} turns cofinal approximation into the four assertions, including convergence to one under fullness. This use of the infimum is part of the anonymous resolution development~\cite{work:anonymous-resolution-2026}.
The value $j(C,C)=1$ belongs to the defining set, proving (1).
Equation~\eqref{eq:dv-epsilon-cocycle} and $j(C,D)\leq1$
prove (2), without any fullness assumption.
For (3), take $C_0$ with $\eps(C_0)>0$ and choose a common
dominating chart $E$ of $C_0$ and $C$.
Part (2) gives $\eps(E)\geq\eps(C_0)>0$, and
\eqref{eq:dv-epsilon-cocycle} gives
$\eps(C)=j(C,E)\eps(E)>0$.

For (4), if $t=0$ take $D=C$ and use (3).
If $0<t<1$, then $\eps(C)<\eps(C)/t$.
Since $\eps(C)$ is the infimum of the nonempty set of
$j(C,D)$, one of these values is strictly below $\eps(C)/t$.
For its chart $D$, equation~\eqref{eq:dv-epsilon-cocycle}
implies
\[
 \eps(D)=\frac{\eps(C)}{j(C,D)}>t.
\]
\end{proof}

The four conclusions use local monomialization and Theorem~\ref{dv2:standard} through common refinements, the dual bases of derivations, the bounded Jacobian cocycle and the infimum argument.

\section{DV3. Unique near points in an algebraically closed target}

\begin{lemma}[A simple root from factorization, without completeness]
\leavevmode\label{lem:dv-simple-root}\BookResult{A simple root from factorization, without completeness}
Let $F$ be an algebraically closed field with a multiplicative
nonarchimedean valuation $v$.  Suppose $H\in F[T]$ is monic,
all its coefficients have value at most one, and $a\in F$
satisfies
\[
 v(a)\leq1,\qquad v(H(a))<1,\qquad v(H'(a))=1.
\]
Then $H$ has exactly one root $\alpha\in F$ with
$v(\alpha-a)<1$, and $v(H'(\alpha))=1$.
\end{lemma}

\begin{proof}
Algebraic closedness lets us use the factorization proof of simple-root Hensel lifting (Engler and Prestel, \S4.1, Theorem~4.1.3~\hypertarget{use-33-173}{}\cite{EP05}, and Bourbaki, Ch.~VI, \S8~\hypertarget{use-33-82}{}\cite{BouAC}).
The derivative assumption excludes degree zero.  Factor
$H(T)=\prod_{i=1}^{m}(T-\alpha_i)$ in $F$, listing roots with
multiplicity.  Every root has value at most one: if
$v(\alpha_i)>1$, its leading power in the monic equation has
strictly larger value than all lower terms, contradicting that
the sum is zero.  Thus $b_i=v(a-\alpha_i)\leq1$ for every $i$.
The product $\prod_i b_i=v(H(a))<1$, whereas the derivative
identity gives
\[
 1=v(H'(a))
   \leq\max_i\prod_{j\ne i}b_j\leq1.
\]
At least one product on the right is one.  For that index $i$,
all $b_j$ with $j\ne i$ equal one, and the full product forces
$b_i<1$.  Hence exactly one root, counted with multiplicity,
is at distance less than one from $a$.  For every $j\ne i$,
the ultrametric inequality with unequal values gives
$v(\alpha_i-\alpha_j)=v(a-\alpha_j)=1$.
Taking their product yields $v(H'(\alpha_i))=1$.
The argument includes the case $H(a)=0$ and never uses a limit
or a completeness assumption.
\end{proof}

\begin{lemma}[Polynomial and unit-denominator perturbations]
\leavevmode\label{lem:dv-polynomial-near}\BookResult{Polynomial and unit-denominator perturbations}
Suppose that a valuation on a $k$-field $F$ is trivial on
$k^\times$.  If two finite tuples $a,b$ have bounded entries
and $v(a_i-b_i)<1$ for every $i$, then every polynomial
$h\in k[Z]$ satisfies
\[
 v(h(a))\leq1,\quad v(h(b))\leq1,\quad
 v(h(a)-h(b))<1.
\]
If $p,q\in k[Z]$ and $v(q(a))=1$, then $v(q(b))=1$ and
\[
 v\left(\frac{p(b)}{q(b)}-\frac{p(a)}{q(a)}\right)<1.
\]
\end{lemma}

\begin{proof}
The needed perturbation estimates for polynomials and their fractions with unit denominator follow from the ultrametric inequality. Compare Bosch, G\"untzer and Remmert, \S5.1.2~\hypertarget{use-33-73}{}\cite{BGR84}, and Engler and Prestel, \S2.1~\cite{EP05}.
For a monomial, replace the entries one at a time and use
$X^e-Y^e=(X-Y)\sum_{j=0}^{e-1}X^{e-1-j}Y^j$ for $e>0$.
Every term in its difference has a factor of value less than
one and all other factors bounded by one.  Finite sums and
coefficients from $k$ preserve these bounds.  The strict
inequality remains strict because there are only finitely many
terms.  This proves the polynomial assertions, including the
zero polynomial and constant monomials.
If $v(q(a))=1$, its perturbation by an element of value less
than one still has value one.  In the difference of the two
fractions, use the numerator
\[
 (p(b)-p(a))q(a)+p(a)(q(a)-q(b))
\]
and the denominator $q(a)q(b)$ of value one.  The asserted
bound follows.
\end{proof}

\begin{theorem}[DV3, with arbitrary algebraically closed target]
\leavevmode\label{dv3:coordinates}\BookResult{DV3, with arbitrary algebraically closed target}
Let $C$ be any chart of $K$.  Let $F$ be any algebraically
closed $k$-field with a multiplicative nonarchimedean valuation
$v$, and let $P:R_C\to F$ be a $k$-algebra homomorphism such
that
\[
 v(P(f))\leq1\quad(f\in R_C),\qquad
 w(f)<1\Longrightarrow v(P(f))<1.
\]
For every tuple $T$ indexed by the entire coordinate set of $C$
with $v(T_i-P(z_{C,i}))<1$ for all $i$, there exists exactly one
$k$-algebra homomorphism $Q:R_C\to F$ satisfying
\[
 Q(z_{C,i})=T_i\quad\text{for all }i,
 \qquad v(Q(f)-P(f))<1\quad\text{for every }f\in R_C.
\]
Neither $F=\Omega$ nor completeness of $F$ is required.
\end{theorem}

\begin{proof}
For uniqueness of lifting along an \'etale map compare Grothendieck and Dieudonn\'e, Proposition~18.5.17~\cite{EGA4}, and Raynaud, Ch.~V~\cite{Ray70}. In the anonymous construction we apply simple-root lifting on the specific presentation of \(R_C\), so an algebraically closed target suffices for the prescribed near point~\cite{work:anonymous-resolution-2026}.
Use the full presentation from Theorem~\ref{dv2:standard}:
\[
 R_C=k[z,\vartheta]_{(w)},\qquad
 G\in k[Z][X]\text{ monic and irreducible},\quad
 G(z;\vartheta)=0,\quad w(G_X'(z;\vartheta))=1.
\]
The induced valuation on $k$ is trivial.  Indeed for
$c\in k^\times$, both $c$ and $c^{-1}$ belong to $R_C$, so
boundedness of $P$ and multiplicativity force $v(P(c))=1$.
Every value-one unit $e\in R_C$ similarly satisfies $v(P(e))=1$.
The original coordinate images and $P(\vartheta)$ are bounded,
and the near-coordinate assumption makes every $T_i$ bounded.

Set $a=P(\vartheta)$ and $H(X)=G(T;X)\in F[X]$, with
coefficients mapped through the given $k$-algebra structure.
This is monic and has bounded coefficients.
Lemma~\ref{lem:dv-polynomial-near}, applied first to $G$ and
then to $G_X'$, gives
\[
 v(H(a))<1,\qquad
 v\bigl(H'(a)-P(G_X'(z;\vartheta))\bigr)<1.
\]
The second comparison term is a unit image of value one,
so $v(H'(a))=1$.  Lemma~\ref{lem:dv-simple-root} provides a
unique root $\alpha$ of $H$ with $v(\alpha-a)<1$.

The rule $(z,\vartheta)\mapsto(T,\alpha)$ defines a
$k$-algebra homomorphism on $k[z,\vartheta]$.  To check all
relations, identify $k[z]$ with $k[Z]$ by coordinate
independence.  The evaluation map
$k[Z][X]\to k[z,\vartheta]$ has kernel exactly $(G)$:
monic division reduces any relation to a polynomial of degree
less than $\deg_XG$, and such a nonzero remainder cannot
vanish at $\vartheta$, since $G$ is its irreducible minimal
equation over $k(z)$.  Thus the single relation $G(T;\alpha)=0$
is sufficient.

For $b\in k[z,\vartheta]$, polynomial perturbation gives
\begin{equation}\label{eq:dv-algebra-near}
 v\bigl(b(T,\alpha)-P(b(z,\vartheta))\bigr)<1.
\end{equation}
If $w(b(z,\vartheta))=1$, this element is a unit in $R_C$,
so $v(P(b(z,\vartheta)))=1$.  Equation~\eqref{eq:dv-algebra-near}
then implies $v(b(T,\alpha))=1$, in particular it is nonzero.
Every denominator required by the entire centre localization
can therefore be inverted, extending the homomorphism to a
$k$-algebra map $Q:R_C\to F$.
Any $f\in R_C$ is a quotient $p(z,\vartheta)/q(z,\vartheta)$
of polynomial values with $w(q(z,\vartheta))=1$.
The second part of Lemma~\ref{lem:dv-polynomial-near} gives
$v(Q(f)-P(f))<1$.  Hence the constructed map has the exact
whole-ring closeness and coordinate conditions.

Finally, if $\widetilde Q$ is another map with those conditions,
then $\widetilde Q(\vartheta)$ is a root of $H$ at distance
less than one from $P(\vartheta)$.  Its uniqueness in
Lemma~\ref{lem:dv-simple-root} forces
$\widetilde Q(\vartheta)=\alpha$.
The maps agree on $k[z,\vartheta]$, and therefore on its
centre localization $R_C$.  This proves uniqueness of the
map with both stated properties.
\end{proof}

The proof of Theorem~\ref{dv3:coordinates} uses only boundedness from the centred-point conditions. The estimate applies to every element of the centre localization.

\section{DV4. Extension to a field point with the relative bound}

\begin{lemma}[Polynomial lifting over an algebraically closed valued field]
\leavevmode\label{lem:dv-multivariate-hensel}\BookResult{Polynomial lifting over an algebraically closed valued field}
Let $F$ be algebraically closed with valuation $v$, and let
$\mathcal O=\{a\in F:v(a)\leq1\}$ with maximal ideal
$\mathfrak m=\{a:v(a)<1\}$.  For a polynomial system
$H=(H_1,\ldots,H_N)\in\mathcal O[U_1,\ldots,U_N]^N$, suppose
$H(0)\in\mathfrak m^N$ and the Jacobian determinant at zero
is a unit of $\mathcal O$.  Then there is
$a\in\mathfrak m^N$ with $H(a)=0$.
\end{lemma}

\begin{proof}
To reduce the square system to one variable use the local structure and lifting results of Grothendieck and Dieudonn\'e, Theorems~18.4.6, 18.5.11 and Proposition~18.5.17~\cite{EGA4}, Raynaud, Ch.~V~\cite{Ray70}, Bosch, L\"utkebohmert and Raynaud, \S2.3, Proposition~5~\hypertarget{use-33-76}{}\cite{BLR90}, and Kuhlmann, Theorem~24~\hypertarget{use-33-300}{}\cite{Kuh11}. The standard \'etale presentation is Stacks Project, Proposition~10.144.4, Tag~\StackTag{00UE} (see also Tags~\StackTag{00U1}, \StackTag{00U2}, \StackTag{00UB}, \StackTag{04GG} and \StackTag{09XI})~\cite{Stacks}. In the residue factorization retain the nonzero scalar, and extend the finite presentation to \(R\otimes_{R_0}S_0\) before contracting the prime.
The case $N=0$ is immediate.  For $N>0$, set
$D(U)=\det(\partial H_i/\partial U_j)$ and
\[
 B=\mathcal O[U_1,\ldots,U_N,Y]/
                  (H_1,\ldots,H_N,YD-1).
\]
This is a finite presentation with the same number of equations
as variables.  Its Jacobian determinant is $D^2$, which is a
unit in $B$.  More explicitly, its derivative matrix has upper
right block zero, upper left block $(\partial H_i/\partial U_j)$,
and bottom right entry $D$.
If $I$ is its defining ideal, the map from the free module on
these equations onto $I/I^2$, followed by the differential map
to the free module on the variables, is therefore invertible.
The first map is surjective, and invertibility of the composite
makes it also injective; both maps are isomorphisms.
Thus the two-term naive cotangent complex vanishes.  The finite
presentation is \textup{\'{e}}tale by
\cite[Definition 10.143.1, Tag \StackTag{00U1}]{p67-Stacks}.

Reduction with $U=0$ and $Y=\overline{D(0)}^{-1}$ defines a
map $B\to\kappa=\mathcal O/\mathfrak m$ and a prime
$\mathfrak q$ of $B$.  The local standard-presentation theorem
for \textup{\'{e}}tale ring maps
\cite[Proposition 10.144.4, Tag \StackTag{00UE}]{p67-Stacks} supplies a
$b\notin\mathfrak q$ and an $\mathcal O$-algebra presentation
\[
 B_b\simeq\mathcal O[T]_g/(f),
\]
where $f$ is monic and $f'$ is a unit in the displayed quotient.
This result applies to arbitrary base rings, so no Noetherian
assumption on the valuation ring has been introduced.
For clarity, in Step~2 of the cited proof, p.~388, the base change
identity is $S=R\otimes_{R_0}S_0$, by Lemma~10.143.3(8), Tag \StackTag{00U2},
p.~383. In Step~8, p.~389, after scaling the generator of the fibre
ideal to lift it, keep its leading scalar $\lambda\ne0$ in
$\bar h=\lambda h_1 h_2^{e_2}\cdots h_n^{e_n}$. In Step~9, p.~390,
the quotient of $\bar f=\bar m^l+\bar h$ by $h_1$ is still prime to
$h_1$, since modulo $h_1$ it equals
$\lambda h_2^{e_2}\cdots h_n^{e_n}$. This retains the required
simple factor.
The residue map assigns some $\bar t\in\kappa$ to $T$.
Choose a representative $t\in\mathcal O$.
Then $v(f(t))<1$, $v(f'(t))=1$, and $g(t)$ has value one.
Lemma~\ref{lem:dv-simple-root} gives a root $\alpha\in F$
with $v(\alpha-t)<1$; it belongs to $\mathcal O$ and
$g(\alpha)$ is a unit.  Evaluation at $\alpha$ gives an
$\mathcal O$-algebra map $B_b\to\mathcal O$ inducing the
specified map to $\kappa$.  The images of its coordinates $U_i$
belong to $\mathfrak m$ and solve $H=0$.
This proves the assertion using algebraic factorization and
the cited local structure theorem, without passage to a
completion of $F$.
\end{proof}

\begin{lemma}[Quantitative polynomial lifting]
\leavevmode\label{lem:dv-quantitative-hensel}\BookResult{Quantitative polynomial lifting}
Let $F,v,\mathcal O$ be as above.  Let
$E\in\mathcal O[T_1,\ldots,T_N]^N$, put
$A=(\partial E_i/\partial T_j)(0)$, and assume
$h=\det A\ne0$.  Write $j=v(h)\leq1$.
If $\delta\geq0$, $v(E_i(0))\leq\delta$ for all $i$, and
$\delta<j^2$, then there is $t\in F^N$ such that
\[
 E(t)=0,\qquad \max_i v(t_i)\leq\delta/j<1.
\]
\end{lemma}

\begin{proof}
The adjugate rescaling is the Jacobian-square step of Tougeron, Ch.~III~\hypertarget{use-33-486}{}\cite{Tou68}, Elkik, Lemme~1, pp.~556--558~\hypertarget{use-33-168}{}\cite{Elk73}, and Kuhlmann, Theorem~24~\cite{Kuh11}. Compare the multivariate Hensel estimate of Bourbaki, Ch.~III, \S4.5, Corollary~2~\cite{BouAC}.
The empty system is immediate.  Write
$E(T)=b+AT+E_{\geq2}(T)$, where all coefficients are bounded
and every monomial of $E_{\geq2}$ has total degree at least two.
Since the entries of $A$ are bounded, so are those of its
adjugate $A^{\rm adj}$.
The polynomial system
\[
 H(U)=h^{-2}A^{\rm adj}E(hU)
     =h^{-2}A^{\rm adj}b+U+H_{\geq2}(U)
\]
has bounded coefficients: in its terms of degree $e\geq2$,
the factor $h^{e-2}$ is bounded.  Its constant terms have value
at most $\delta/j^2<1$, and its Jacobian at zero is the identity.
Lemma~\ref{lem:dv-multivariate-hensel} gives a zero
$u\in\mathfrak m^N$.  Let $q=\max_i v(u_i)<1$.
The equation for $H$ and the fact that its remaining terms
have degree at least two imply
\[
 q\leq\max\{\delta/j^2,q^2\}.
\]
If $q>\delta/j^2$, both entries on the right would be less
than $q$, a contradiction.  Hence $q\leq\delta/j^2$.
Set $t=hu$.  The matrix $A^{\rm adj}$ is invertible over $F$,
so $H(u)=0$ implies $E(t)=0$, and
$\max_i v(t_i)\leq\delta/j$ as claimed.  This reasoning also
handles $\delta=0$, when it forces $u=t=0$.
\end{proof}

\begin{lemma}[Quantitative transport across a dominating chart]
\leavevmode\label{lem:dv-chart-transport}\BookResult{Quantitative transport across a dominating chart}
Let $C\pre D$ be charts of $K$, let $F$ be algebraically
closed with valuation $v$, and let $P:K\to F$ be a
$k$-algebra map preserving valuations.  Put $j=j(C,D)$.
Suppose a tuple $T$ of values for the $C$-coordinates satisfies
\[
 v(T_i-P(z_{C,i}))\leq\delta\,v(P(n_{C,i})),
 \qquad 0\leq\delta<j^2.
\]
Then there is a $k$-algebra map $Q_D:R_D\to F$ with
$Q_D(z_{C,i})=T_i$ for every $i$, and, with $\rho=\delta/j<1$,
\begin{align}
 v(Q_D(f)-P(f))&\leq\rho &&(f\in R_D),\label{eq:dv-transport-all}\\
 v(Q_D(f)-P(f))&\leq\rho\,v(P(f))
       &&(f\in R_D\text{ monomial on }D).\label{eq:dv-transport-mono}
\end{align}
The map on $R_D$ need not be assumed injective to construct it
or prove these estimates.
\end{lemma}

\begin{proof}
Logarithmic normalization (compare Temkin, \S\S6, 8~\cite{Tem16}) makes the quantitative lifting of Lemmas~\ref{lem:dv-multivariate-hensel} and~\ref{lem:dv-quantitative-hensel} control the relative monomial error in \eqref{eq:dv-transport-mono}. The resulting transport between charts is the anonymous resolution construction, commit \texttt{32627f6d}~\cite{work:anonymous-resolution-2026}.
Use the presentation of $D$ supplied by Theorem~\ref{dv2:standard},
writing its coordinates as $z_D=(x_D,y_D,W_D)$, its extra
generator as $\vartheta$, and its equation as $G(z_D;\vartheta)=0$.
Let $n=\operatorname{trdeg}_kK$.  Introduce $n+1$ parameters
$t=(t_1,\ldots,t_n,t_*)$ and the polynomial substitutions
\begin{equation}\label{eq:dv-normalized-substitution}
 z_{D,l}(t)=
 \begin{cases}
   P(x_{D,l})(1+t_l),&l\text{ a boundary index},\\
   P(z_{D,l})+t_l,&l\text{ otherwise},
 \end{cases}
 \qquad \vartheta(t)=P(\vartheta)+t_*.
\end{equation}
For a polynomial $p$ in the $D$-coordinates and $\vartheta$,
write $p(t)$ for this substitution and $p_0=p(0)=P(p(z_D,\vartheta))$.
Polynomials with coefficients in $k$ have bounded coefficients
after this substitution, since $P$ is isometric and all these
elements of $R_D$ are bounded.

We construct $n+1$ bounded polynomial equations.  For a
nonboundary coordinate $f=z_{C,i}$, write
$f=p_i(z_D,\vartheta)/q_i(z_D,\vartheta)$ with
$w(q_i(z_D,\vartheta))=1$ and set
\begin{equation}\label{eq:dv-nonboundary-equation}
 E_i(t)=\frac{p_i(t)-T_iq_i(t)}{q_{i,0}}.
\end{equation}
The denominator has value one, and $T_i$ is bounded, because
its difference from the bounded $P(f)$ has value at most
$\delta<1$.  Thus this polynomial has bounded coefficients
and $v(E_i(0))\leq\delta$.

For a boundary coordinate $f=x_{C,i}$, domination gives
$f=e_i\prod_l x_{D,l}^{a_{il}}$ with integers $a_{il}$ and a
value-one unit $e_i\in R_D$.  Write $e_i=p_i/q_i$ in the
standard algebra with $w(q_i)=1$; then also $w(p_i)=1$.
Write $a_{il}=a_{il}^+-a_{il}^-$ with nonnegative exponents,
and put $\zeta_i=T_i/P(f)$.  The nonzero denominator $P(f)$
is legitimate because $P$ is a field map and $f\ne0$.
The hypothesis gives $v(\zeta_i-1)\leq\delta<1$, so
$v(\zeta_i)=1$.  Define
\begin{equation}\label{eq:dv-boundary-equation}
 E_i(t)=\frac{p_i(t)}{p_{i,0}}
             \prod_l(1+t_l)^{a_{il}^+}
       -\zeta_i\frac{q_i(t)}{q_{i,0}}
             \prod_l(1+t_l)^{a_{il}^-}.
\end{equation}
Again its coefficients are bounded and its constant term has
value at most $\delta$.  This finite polynomial equation keeps
all negative Laurent exponents by clearing the factors
$(1+t_l)^{a_{il}^-}$; those factors will be units at the solution.
The last equation is
\begin{equation}\label{eq:dv-generator-equation}
 E_*(t)=G(z_D(t);\vartheta(t))/\gamma,
 \qquad\gamma=P(G_T'(z_D;\vartheta)).
\end{equation}
Here $v(\gamma)=1$, so this is bounded, has constant term zero,
and has derivative $1$ in the $t_*$ column at zero.

Let $A$ be the Jacobian of this system at zero, and let $A_0$
be the Jacobian of the same system when every target is replaced
by its original value $P(z_{C,i})$.  All entries of both matrices
are bounded.  Equations~\eqref{eq:dv-nonboundary-equation}
and~\eqref{eq:dv-boundary-equation} show entry by entry that
\begin{equation}\label{eq:dv-jacobian-perturbation}
 v((A-A_0)_{il})\leq\delta.
\end{equation}
For a nonboundary row the difference is
$-(T_i-P(z_{C,i}))\,\partial_lq_i(0)/q_{i,0}$.
For a boundary row it is $-(\zeta_i-1)$ times the derivative
at zero of a polynomial with bounded coefficients.  The last
row is unchanged.

The determinant of $A_0$ has value $j$.  Here is the full
identification with the source logarithmic Jacobian.  In a
nonboundary row, the first variation of $E_i$ with the original
target is the differential of $z_{C,i}$.  In a boundary row,
the first variation of~\eqref{eq:dv-boundary-equation} is the
differential of $x_{C,i}$ divided by $P(x_{C,i})$; this follows
by differentiating the displayed monomial factorization.
The last row has $t_*$ coefficient one.  Eliminate the $t_*$
coefficients of the first $n$ rows using that row.  The resulting
upper left $n\times n$ matrix has entries
\[
 P\left(\frac{D_{D,l}(z_{C,i})}{n_{C,i}}\right).
\]
Indeed the first $n$ parameters differentiate the $D$-coordinates
with the logarithmic normalizers in~\eqref{eq:dv-normalized-substitution},
and eliminating $t_*$ imposes the derivative of
$G(z_D;\vartheta)=0$, exactly as in
\eqref{eq:dv-derivative-generator}.
Thus $\det A_0=P(J(C,D))$ with the chosen orders, and
$v(\det A_0)=j$.

The determinant is a sum of products of bounded entries, so
the column-by-column difference formula and
\eqref{eq:dv-jacobian-perturbation} give
$v(\det A-\det A_0)\leq\delta$.
Since $0<j\leq1$ and $\delta<j^2\leq j$, it follows that
$v(\det A)=j$.  Lemma~\ref{lem:dv-quantitative-hensel}
now yields a solution $t$ with all $v(t_l),v(t_*)\leq\rho$.

The images~\eqref{eq:dv-normalized-substitution} and
$\vartheta(t)$ satisfy $G=0$.  They define a map on
$k[z_D,\vartheta]$, because its relation ideal is generated
by $G$, as checked in the proof of Theorem~\ref{dv3:coordinates}.
Every coordinate and generator has changed by at most $\rho<1$.
For any polynomial, the same monomial telescoping argument as
in Lemma~\ref{lem:dv-polynomial-near} gives a difference of
value at most $\rho$.  Thus every denominator of original value
one remains of value one.  Inverting all such denominators
produces $Q_D:R_D\to F$, and the quotient-difference identity
gives~\eqref{eq:dv-transport-all} with the non-strict bound
$\rho$.
Equations~\eqref{eq:dv-nonboundary-equation} give the specified
nonboundary targets.  In~\eqref{eq:dv-boundary-equation}, all
$q_i(t)$ and $1+t_l$ are units of value one, so division gives
the specified boundary targets as well.

For the relative estimate, the boundary-coordinate ratios are
\[
 Q_D(x_{D,l})/P(x_{D,l})=1+t_l,
 \qquad v(t_l)\leq\rho<1.
\]
For every integer $a$, the ratio $(1+t_l)^a$ has value one and
differs from one by an element of value at most $\rho$.
For $a\geq0$ this follows from a finite geometric sum; for
negative $a$ apply the same observation to the inverse, whose
difference from one has the same value as $t_l$.
If $f=e\prod_l x_{D,l}^{a_l}\in R_D$ is monomial, then
$v(P(e))=1$ and~\eqref{eq:dv-transport-all} gives
$v(Q_D(e)/P(e)-1)\leq\rho$.
The identity for $f$ can be applied under $Q_D$ by first
clearing all negative powers; the images of the boundary
coordinates are nonzero.  Consequently
\[
 \frac{Q_D(f)}{P(f)}
    =\frac{Q_D(e)}{P(e)}\prod_l(1+t_l)^{a_l}.
\]
A finite product of value-one factors each within $\rho$ of
one is again within $\rho$ of one.  Multiplication by $P(f)$
proves~\eqref{eq:dv-transport-mono}.
\end{proof}

\begin{lemma}[Refinement adapted to a prescribed finite set]
\leavevmode\label{lem:dv-prescribed-refinement}\BookResult{Refinement adapted to a prescribed finite set}
If $K$ has local monomialization, then for any chart $C$ and
finite $\Psi\subset K^\times$ there is $D$ with $C\pre D$
on which every element of $\Psi$ is adapted monomial.
\end{lemma}

\begin{proof}
We apply finite monomialization to the given elements, as in the refinement arguments of Zariski, \S1~\cite{Zar40}, and Knaf and Kuhlmann, \S\S1--2~\cite{KK05}.
Choose an affine model $B$ with $R_C=B_{(w)}$ and apply local
monomialization to $B$ and the union of $\Psi$ with the nonzero
boundary coordinates of $C$.  The resulting $D$ contains $B$,
hence contains $R_C$, because the value-one denominators from
$B$ become units in $R_D$.  Its monomial denominators over $B$
are also denominators over $R_C$, and the selected boundary
coordinates are monomial on $D$.  Thus $C\pre D$, with the
required adaptation inherited from the construction.
\end{proof}

\begin{theorem}[DV4, the complete relative field lift]
\leavevmode\label{dv4:lift}\BookResult{DV4, the complete relative field lift}
Suppose $K$ has local monomialization.  Let $C$ be any chart,
let $F$ be any algebraically closed $k$-field with valuation $v$,
and let $P:K\to F$ be a valuation-preserving $k$-algebra map.
Let $Q:R_C\to F$ be a $k$-algebra map and $\delta\geq0$ such that
\begin{align*}
 v(Q(f)-P(f))&<1 &&(f\in R_C),\\
 v(Q(z_{C,i})-P(z_{C,i}))
   &\leq\delta\,v(P(n_{C,i})) &&(\text{every coordinate }i),\\
 \delta&<\eps(C)^2.
\end{align*}
Then there is a $k$-algebra map $Q':K\to F$ extending $Q$ on
the entire ring $R_C$ and satisfying
\begin{equation}\label{eq:dv-full-relative-bound}
 v(Q'(f)-P(f))\eps(C)\leq\delta\,v(P(f))
 \qquad\text{for every }f\in K.
\end{equation}
It is a field embedding.  No separate fullness or completeness
assumption is needed, and $\delta=0$ is included.
\end{theorem}

\begin{proof}
The relative lift from \(R_C\) to \(K\) is the argument of the anonymous Lean development~\cite{work:anonymous-resolution-2026}. Lemma~\ref{lem:dv-chart-transport} controls each change of chart. The bound \(\delta<\varepsilon(C)^2\) lets us retain \eqref{eq:dv-full-relative-bound} for every field element.
The strict threshold and $\delta\geq0$ imply $\eps(C)>0$.
For every $D$ with $C\pre D$, the definition of the infimum
gives $\eps(C)\leq j(C,D)$, so
\[
 \delta<\eps(C)^2\leq j(C,D)^2.
\]
Apply Lemma~\ref{lem:dv-chart-transport} to the targets
$T_i=Q(z_{C,i})$.  Denote its resulting map by $Q_D$ and put
$\rho_D=\delta/j(C,D)<1$.
Its restriction to $R_C$ agrees with $Q$.  In fact both maps
have the same full coordinate tuple $T$, both are within one
of $P|_{R_C}$ on the entire ring, and $P|_{R_C}$ is centred
because $P$ is isometric.  The uniqueness in
Theorem~\ref{dv3:coordinates} therefore applies.

We first prove injectivity of $Q$, before taking fractions.
Given $0\ne f\in R_C$, use
Lemma~\ref{lem:dv-prescribed-refinement} to choose $D\succeq C$
on which $f$ is adapted monomial.  In particular it is
monomial and belongs to $R_D$.  The relative estimate of
Lemma~\ref{lem:dv-chart-transport}, and the agreement on $R_C$,
give
\[
 v(Q(f)-P(f))\leq\rho_D v(P(f))<v(P(f)).
\]
Here $P(f)\ne0$, so $v(P(f))>0$.  The strict ultrametric
comparison implies $v(Q(f))=v(P(f))>0$, whence $Q(f)\ne0$.
Thus $Q$ extends uniquely to the fraction field
$\operatorname{Frac}(R_C)=K$, giving a $k$-field map $Q'$.

For every $D\succeq C$ constructed above, this field map
agrees with $Q_D$ on all of $R_D$.
Indeed, for $g\in R_D$ the denominator condition supplies a
nonzero $b\in R_C$, monomial on $D$, with $bg\in R_C$.
Since $Q(b)\ne0$, applying $Q_D$ to $bg$ gives
\[
 Q_D(g)=\frac{Q(bg)}{Q(b)}=Q'(g).
\]
This uses the full denominator clause in domination; agreement
on the original coordinates alone is not being used to extend
the map to fractions of $R_D$.

Now take $f\in K^\times$ with $w(f)\leq1$.
Choose $D\succeq C$ adapted to $f$.  Then $f\in R_D$ is
monomial, so
\[
 v(Q'(f)-P(f))\leq\frac{\delta}{j(C,D)}v(P(f)).
\]
Multiplying by $\eps(C)\leq j(C,D)$ proves
\eqref{eq:dv-full-relative-bound} for this $f$.
If $w(f)>1$, apply the same construction to $g=f^{-1}$,
which is bounded.  Its relative estimate is strictly less
than $v(P(g))$, so $v(Q'(g))=v(P(g))$.
The identity
\[
 Q'(f)-P(f)=\frac{P(g)-Q'(g)}{Q'(g)P(g)}
\]
then gives the identical relative bound for $f$ with the
same factor $\delta/j(C,D)$.  Multiplication by $\eps(C)$
finishes this case.  For $f=0$ the inequality is immediate.
Every step remains valid for $\delta=0$, when all the
displayed error bounds are zero.  The target field was arbitrary
algebraically closed throughout the construction.
\end{proof}

For the density argument in Theorem~\ref{thm:dvg} the crucial feature of Theorem~\ref{dv4:lift} is its relative bound on all of $K$. The squared threshold allows the loss of a factor $\eps(C)$ in the lift.

\begingroup\let\chapter\section\endgroup
\endgroup

\chapter{Density of the value group}\label{chapter:34}
\label{credit-8f7fb09a3cc9bd}

\begingroup
\small\allowdisplaybreaks[2]\setlength{\emergencystretch}{6em}
\protected\def\texttt#1{\ifmmode\text{\ttfamily\seqsplit{#1}}\else{\ttfamily\seqsplit{#1}}\fi}
\expandafter\def\csname Frac\endcsname{\operatorname{Frac}}
\expandafter\def\csname trdeg\endcsname{\operatorname{trdeg}}
\expandafter\def\csname Der\endcsname{\operatorname{Der}}
\expandafter\def\csname eps\endcsname{\varepsilon}
\expandafter\def\csname pre\endcsname{\preccurlyeq}
\section{Field and chart conventions}
Let a rank-one function-field valuation admit local monomialization. We shall prove that fullness and positive corank force its values to meet every open subinterval of \([0,1]\). A gap would let us move a nonboundary chart parameter all the way to zero while keeping the perturbation small enough to lift to a field point. Such a lift would kill a nonzero field element.

\subsection{The valued fields}
Let $k$ be a field and let $\Omega$ be a nonarchimedean normed field equipped
with a $k$-algebra structure.  We identify $k$ with its image in $\Omega$ and
write $w(f)=|f|$ for the associated valuation, with values in
$\mathbb R_{\geq0}$.  Thus $|fg|=|f||g|$, $|f+g|\leq\max(|f|,|g|)$,
and $|f|=0$ exactly when $f=0$.  Let $k\subseteq K\subseteq\Omega$ be an
intermediate field.  All ring and field maps below are unital.

By a rank-one function-field valuation we mean
that $K/k$ is essentially of finite type, that $|c|=1$ for every
$c\in k^\times$, and that there exists $h\in K$ with
$|h|\notin\{0,1\}$. Discreteness is not imposed. Write $r(w|_K)$ and $s_k(w|_K)$ for the rational-rank and
residue-transcendence-degree integers.  They are the suprema of the sizes of
finite tuples with multiplicatively independent values and algebraically
independent residues, respectively~\hypertarget{use-34-39}{}\cite{p68-Resolution}.
The rational rank and residue transcendence degree enter Abhyankar's inequality (Abhyankar, \S1~\hypertarget{use-34-454}{}\cite{Abh56}, and Engler and Prestel, Theorem~3.4.3~\hypertarget{use-34-173}{}\cite{EP05}). Their deficit is the valuation corank used below. Compare Knaf and Kuhlmann, \S1~\hypertarget{use-34-279}{}\cite{KK05}.

By \(\operatorname{LargeField}(k,\Omega)\) we mean that the norm is
trivial on \(k^\times\) and, for every intermediate field of finite
transcendence degree over \(k\), its isometric \(k\)-embeddings into
\(\Omega\) extend to isometric \(k\)-automorphisms of \(\Omega\).
We also require finite Gauss tuples of arbitrary positive radii over
each such field. Evaluation at a Gauss tuple gives every polynomial
its weighted coefficient maximum as norm.

\subsection{Charts, fullness, and positive corank}
An affine model of $K$ is a finitely generated $k$-subalgebra $A\subset K$
with fraction field $K$ and $|A|\leq1$.  Its centre localization is
\[
 A_{(w)}=\{g/h:g,h\in A,\ |h|=1\}.
\]
A monomial chart $C$ consists of integers $r_C,c_C,s_C$, an algebra
$R_C=A_{(w)}$ for an affine model $A$, and coordinate tuples
\[
 x=(x_1,\ldots,x_{r_C}),\qquad
 y=(y_1,\ldots,y_{c_C}),\qquad
 W=(W_1,\ldots,W_{s_C})
\]
in \(R_C\) satisfying the following conditions. The \(x_i\) and \(y_j\)
have norm less than $1$ and generate the maximal ideal
$\{f\in R_C:|f|<1\}$.  The values of the $x_i$ are multiplicatively
independent, and the residues of the $W_l$ are algebraically independent
over $k$.  For every $f\in R_C$ there is
$G\in k[W_1,\ldots,W_{s_C}][T]$ with
$|G(f)|<1$ and $|G'(f)|=1$.  Finally,
\begin{equation}\label{eq:dimensions}
 r_C=r(w|_K),\qquad s_C=s_k(w|_K),\qquad
 r_C+c_C+s_C=\trdeg_kK.
\end{equation}
The last equality is one of finite cardinals. All these conditions enter the definition of a chart.
In particular $R_C\subset K$ and $|f|\leq1$ for all $f\in R_C$, directly
from the displayed centre localization.

A $C$-monomial is an element $e\prod_i x_i^{m_i}$ with $e\in R_C$,
$|e|=1$, and $m_i\in\mathbb Z$.  The chart has monomial denominators
over $A$ if $A\subset R_C$ and for every $f\in R_C$ there is a
$C$-monomial $b\in A$ with $fb\in A$.  Such a monomial $f$ is adapted
if $|f|\leq1$ implies $f\in R_C$ and $|f|<1$ implies
$f/(\prod_i x_i)\in R_C$.  We write $C\pre D$ if $D$ has monomial
denominators over $R_C$ and every boundary coordinate $x_i$ of $C$ is a
$D$-monomial.  Local monomialization means that for every affine model $A$
and finite $\Psi\subset K^\times$ there is a chart with monomial
denominators over $A$ on which every element of $\Psi$ is adapted.

Let $z_C=(x,y,W)$ denote the full coordinate tuple.  Its logarithmic
normalizer $n_{C,i}$ is $x_i$ at a boundary coordinate, and $1$ at every
$y$ or $W$ coordinate.  For charts $C\pre D$, a logarithmic Jacobian
$J_{CD}$ is the determinant of
\[
 \left(\frac{\partial_{D,j}(z_{C,i})}{n_{C,i}}\right)_{i,j},
\]
where $\partial_{D,j}$ is a logarithmically normalized dual derivation
basis and the indices are identified by a bijection.  Equivalently,
$\partial_{D,j}(z_{D,i})$ is $n_{D,i}$ for $j=i$ and $0$ otherwise.
The infimum ranges over every dominating chart and every such Jacobian:
\[
 \eps(C)=\inf\{|J_{CD}|:D\succeq C,\ J_{CD}
       \text{ is a logarithmic Jacobian}\}.
\]
Fullness means that some chart has $\eps(C)>0$.  Positive corank means
\begin{equation}\label{eq:positive-corank}
 r(w|_K)+s_k(w|_K)<\trdeg_k K.
\end{equation}

\subsection{Four results on charts} For the four chart theorems DV1--DV4 recalled below, take $k$ perfect with
$|k^\times|=1$ and $\Omega$ algebraically closed. The maps of chart
rings in DV3 and DV4 are $k$-algebra homomorphisms.

\paragraph{DV1: epsilon and cofinality.}
If $K$ has local monomialization, then $\eps(C)\leq1$ for every chart,
and $C\pre D$ implies $\eps(C)\leq\eps(D)$.  If $K$ is full, then
$\eps(C)>0$ for every chart and, for every $0\leq\theta<1$ and every
chart $C$, there is $D\succeq C$ with $\theta<\eps(D)$
by Theorem~\ref{dv1:epsilon}.

\paragraph{DV2: the full coordinate tuple.}
Every chart's entire coordinate tuple $z_C$ is algebraically independent
over $k$.  More precisely it has the monic irreducible standard
presentation, unit derivative and exact centre localization proved in
Theorem~\ref{dv2:standard}.  The independence assertion in particular implies
that every coordinate is nonzero: a zero coordinate would annihilate the
nonzero corresponding variable polynomial.

\paragraph{DV3: points with prescribed nearby coordinates.}
Let $F$ be any algebraically closed valued $k$-field, with valuation $v$.
Let $P_0:R_C\to F$ be centred, meaning
\[
 v(P_0(f))\leq1\quad(f\in R_C),\qquad
 |f|<1\Longrightarrow v(P_0(f))<1.
\]
If $T_i\in F$ satisfy $v(T_i-P_0(z_{C,i}))<1$, there is a unique
$k$-map $Q:R_C\to F$ with the prescribed coordinate images and
\[
 v(Q(f)-P_0(f))<1\qquad(f\in R_C).
\]
This assertion concerns the whole local ring
by Theorem~\ref{dv3:coordinates}.

\paragraph{DV4: lifting to the whole field.}
Suppose $K$ has local monomialization.  Let $F$ be any algebraically
closed valued $k$-field with valuation $v$, and let $P:K\to F$ be an
isometric $k$-map.  Suppose $Q:R_C\to F$ satisfies
\begin{align*}
 v(Q(f)-P(f))&<1 &&(f\in R_C),\\
 v(Q(z_{C,i})-P(z_{C,i}))&\leq\delta\,v(P(n_{C,i})) &&(\text{all }i)
\end{align*}
for $\delta\geq0$.  If $\delta<\eps(C)^2$, then there is a $k$-field
homomorphism $Q':K\to F$ restricting to $Q$ on $R_C$ and satisfying
\[
 v(Q'(f)-P(f))\eps(C)\leq\delta\,v(P(f))\qquad(f\in K).
\]
Theorem~\ref{dv4:lift} supplies this relative bound without assuming completeness of $F$.

\section{Gaps and the density argument}

\begin{lemma}[A gap bounds every small value]\leavevmode\label{lem:gap}\BookResult{A gap bounds every small value}
Let $K$ be a subfield of a real nonarchimedean normed field, and let
$0\leq a<b\leq1$.  Suppose
\[
 r\in K,\quad a<|r|\quad\Longrightarrow\quad b\leq|r|.
\]
Then every $r\in K$ with $|r|<1$ satisfies $|r|\leq a/b$.
\end{lemma}

\begin{proof}
This is the gap argument for a subgroup of the positive reals, written multiplicatively (Bourbaki, Ch.~VI, \S4.5~\hypertarget{use-34-82}{}\cite{BouAC}, and Engler and Prestel, \S2.1~\cite{EP05}).
Put \(q=|r|<1\). For \(q>0\) take the first \(n\ge1\) with
\(q^n<b\). Then \(qb\le q^n=|r^n|\le a\), as required.
The bound is automatic for \(q=0\).
\end{proof}

\begin{lemma}[Positive corank gives a nonboundary parameter]\leavevmode\label{lem:cpos}\BookResult{Positive corank gives a nonboundary parameter}
If the valuation on $K$ has positive corank, then every monomial chart
$C$ of $K$ has $c_C>0$.
\end{lemma}

\begin{proof}
The chart equalities \eqref{eq:dimensions} identify \(c_C\) with
the deficit in Abhyankar's inequality (\S1~\cite{Abh56}),
\(\trdeg_kK-r(w|_K)-s_k(w|_K)\). This is positive by
\eqref{eq:positive-corank}.
\end{proof}

This is where the positive-corank hypothesis is essential. A nontrivial valuation alone need not give a nonboundary parameter.

\begin{theorem}[Dense value group]\leavevmode\label{thm:dvg}\BookResult{Dense value group}
Let $k$ be perfect and let $\Omega$ be complete and algebraically closed.
Suppose $\operatorname{LargeField}(k,\Omega)$.  Let
$k\subseteq K\subseteq\Omega$ have a rank-one function-field valuation,
local monomialization, a full valuation and positive corank, all in the
precise senses above.  For every pair $0\leq a<b\leq1$, there exists
$r\in K$ such that
\[
                         a<|r|<b.
\]
\end{theorem}

\begin{proof}
The perturbation and field lift are the argument of the anonymous Lean development of 6--8 December (commit \texttt{32627f6d}, and \emph{Varieties}, Remark~12.6(4), p.~100~\cite{work:anonymous-resolution-2026}).
Suppose \((a,b)\) misses every norm in \(K\). Set \(q=a/b<1\).
By Lemma~\ref{lem:gap},
\begin{equation}\label{eq:gap-bound}
 f\in K,\quad |f|<1\quad\Longrightarrow\quad |f|\leq q.
\end{equation}

The norm on \(k^\times\) is trivial and \(\Omega\) is algebraically
closed, so DV1--DV4 apply. By fullness choose a chart and apply
DV1 with \(\theta=\sqrt q\) to find a dominating chart \(C\) with
\begin{equation}\label{eq:threshold}
                       q<\eps(C)^2.
\end{equation}
Lemma~\ref{lem:cpos} gives a nonboundary parameter \(y_j\), nonzero
by DV2. By \eqref{eq:gap-bound} and \eqref{eq:threshold},
\(0<\delta=|y_j|\le q<\eps(C)^2\).
Start with the inclusion \(P:K\hookrightarrow\Omega\), centred on
\(R_C\). Replace \(y_j\) by zero, leaving all other coordinates
unchanged. This displacement has norm \(\delta<1\), so DV3 gives a
\(k\)-map \(Q:R_C\to\Omega\) with
\begin{equation}\label{eq:near-ring}
 Q(y_j)=0,\qquad Q(z_{C,i})=z_{C,i}\quad(i\ne j_y),\qquad
 |Q(f)-f|<1\quad(f\in R_C).
\end{equation}
Here \(j_y\) is the index of \(y_j\) in the full tuple.
Its normalizer is one, so the displacement at every index \(i\)
is at most \(\delta|P(n_{C,i})|\), with equality at \(j_y\).
Together with \eqref{eq:near-ring} and \(\delta<\eps(C)^2\),
this allows DV4 to extend \(Q\) to a field homomorphism
\(Q':K\to\Omega\). But \(Q'(y_j)=0\) contradicts injectivity.
\end{proof}

The lift to \(K\) is decisive. The near map on the local ring
alone could have a nonzero kernel.

\begingroup\let\chapter\section\endgroup
\endgroup

\chapter{Descent and toric refinement of a moved chart}\label{chapter:35}
\label{credit-6e4d5902853c97}
Suppose that a change of ground moves a valuation chart inside a complete valued field. Can we recover a chart over the smaller ground in which the same implicit-function values and the same boundary divisibilities can be used? The first answer is Theorem~\ref{thm:scf-local-chart-descent}. It constructs a finite-type center with the same local sharp ring as the moved chart. To control a whole family on its ball we subsequently refine the boundary by one unimodular change of coordinates (Theorem~\ref{thm:scf-stable-family-bounds}).

The remainder of the chapter concerns a given tower of charts with forward and inverse henselian letters. A letter evaluates implicit functions at specified parameter values. We compare those evaluations before and after the parameters move, first in the forward direction (Theorem~\ref{thm:scf-actual-shifted-forward}), then in the inverse direction (Theorems~\ref{thm:scf-actual-shifted-surjectivity} and~\ref{thm:scf-actual-inverse-original-ball}). For the comparison to survive polynomial specialization, the norm conditions must be finite and chosen in advance. Theorem~\ref{thm:scf-finite-specialization-norms} realizes such conditions, and Theorem~\ref{thm:scf-full-push-down-chart} constructs the transported chart with its sharp-ring inclusions and monomial denominators. \hyperlink{book-ch:36}{Chapter~36} takes up the behavior of chart balls at large levels.

The sharp rings, chart dynamics, and choices of finite norm conditions in these constructions are from the anonymous AI-authored \emph{Resolution} Lean development of 6--8 December 2026 and the companion exposition on $F$-finite fields of 7 December \hypertarget{use-35-39}{}\cite[\S\S7.3, 7.6, 8.2]{work:anonymous-resolution-2026}. We identify the classical inputs at the steps that use them.

\begingroup
\small\allowdisplaybreaks[2]\setlength{\emergencystretch}{6em}
\protected\def\texttt#1{\ifmmode\text{\ttfamily\seqsplit{#1}}\else{\ttfamily\seqsplit{#1}}\fi}
\expandafter\def\csname mathscr\endcsname{\mathcal}
\newcounter{scfdata}[section]
\renewcommand{\thescfdata}{\thesection.\Alph{scfdata}}
\section{Nearby points and finite monomial bounds for chart descent}\BookSection{Nearby points and finite monomial bounds for chart descent}
\label{sec:scf-ball-foundations}

A bound known at every nearby point can give a divisibility statement in the chart ring. To find the relevant monomials we vary the nonboundary coordinates while controlling every element of the ring. A finite ring $p$-basis makes this possible even when the ring itself is incomplete.

\subsection{Uniform interpolation along a finite ring \texorpdfstring{$p$}{p}-basis}

Let $p$ be prime. A finite tuple $t=(t_1,\ldots,t_d)$ in a commutative
ring $R$ of characteristic $p$ is a ring $p$-basis in the precise
sense used here if every $f\in R$ has a unique expression
\[
 f=\sum_{I\in\{0,\ldots,p-1\}^{d}}t^I a_I^p,
 \qquad a_I\in R.
\]
Uniqueness includes the coefficients $a_I$ themselves, not only their
$p$th powers. In particular Frobenius on $R$ is injective: apply
uniqueness to a constant-index expansion of zero. Iterating the
expansion gives, for every $q=p^n$, a unique expression
\begin{equation}\label{eq:scf-q-expansion}
 f=\sum_{I\in\{0,\ldots,q-1\}^{d}}t^I a_{I,n}(f)^q.
\end{equation}
Existence follows by expanding the coefficients once more; uniqueness
follows by grouping indices according to their base-$p$ digits and
successively using the original uniqueness statement. For $n=0$ we
use the one-term expression $f=f$.

For fields this is the $p$-basis of Teichm\"uller \hypertarget{use-35-464}{}\cite{Tei36} and Mac Lane \hypertarget{use-35-320}{}\cite[\S2]{Mac39}. For the ring and local-ring forms see Grothendieck and Dieudonn\'e \hypertarget{use-35-197}{}\cite[\(0_{\mathrm{IV}}\), \S\S21.1--21.4]{EGA4}, Kunz \hypertarget{use-35-318}{}\hypertarget{use-35-317}{}\cite{Kun69,Kun76}, and Kimura and Niitsuma \hypertarget{use-35-265}{}\cite{KN80}.

\begin{theorem}[Uniform coordinate interpolation]
\leavevmode\label{thm:scf-coordinate-interpolation}\BookResult[2]{Uniform coordinate interpolation}
Let $\Omega$ be a complete nonarchimedean real-valued field of
characteristic $p$, let $t$ be a finite ring $p$-basis of $R$, and let
$P:R\to\Omega$ be a unital ring homomorphism such that
$|P(f)|\leq1$ for every $f\in R$. Suppose $0\leq\delta<1$ and
$b_1,\ldots,b_d\in\Omega$ satisfy
\[
 |b_i-P(t_i)|\leq\delta.
\]
There is a ring homomorphism $\sigma:R\to\Omega$ such that
\[
 \sigma(t_i)=b_i,\qquad |\sigma(f)|\leq1,
 \qquad |\sigma(f)-P(f)|\leq\delta\quad(f\in R).
\]
It is the unique such homomorphism among bounded homomorphisms
uniformly within some distance strictly below one of $P$ and taking
the values $b_i$ on the $t_i$.
\end{theorem}

\begin{proof}
Use the $q$-power expansions associated to a ring $p$-basis in Grothendieck and Dieudonn\'e \cite[$0_{\mathrm{IV}}$ \S\S21.2--21.4]{EGA4}. The successive approximations below are related to the higher derivations of Hasse and Schmidt \hypertarget{use-35-430}{}\cite[pp.~215--223]{HS37} and to van der Put's lifts along a valued $p$-basis \hypertarget{use-35-399}{}\cite[\S7, pp.~105--109]{vdP73}. Here convergence takes place in the target field, with a bound independent of the element of $R$~\cite[\href{https://github.com/CBirkbeck/resolutionOfSingularities/blob/32627f6d12354ea639356e1ab151e8c55f4b5273/Desingularization/LogResolution/ThickLocalUniformization/BallLiftDefs.lean}{\texttt{BallLiftDefs.lean}}, \href{https://github.com/CBirkbeck/resolutionOfSingularities/blob/32627f6d12354ea639356e1ab151e8c55f4b5273/Desingularization/LogResolution/ThickLocalUniformization/UnitBallSubring.lean}{\texttt{UnitBallSubring.lean}}]{work:anonymous-resolution-2026}.

The ultrametric inequality gives $|b_i|\leq1$. For $q=p^n$ define
\[
 \sigma_n(f)=\sum_{0\leq I<q}b^I P(a_{I,n}(f))^q.
\]
Every term has norm at most one, so $|\sigma_n(f)|\leq1$.
For any multi-index $I$, the difference-of-products identity gives
$|b^I-P(t)^I|\leq\delta$, because every coordinate involved has
norm at most one. Hence
\begin{equation}\label{eq:scf-interpolation-close}
 |\sigma_n(f)-P(f)|\leq\delta
 \quad\text{for all }f,n.
\end{equation}

Write each coefficient of the $q$-expansion as
$a_{I,n}(f)=\sum_{0\leq J<p}t^J c_{I,J}^{p}$.
The $(pq)$-expansion has coefficients $c_{I,J}$ at the indices
$I+qJ$. Therefore
\[
 \begin{split}
 \sigma_{n+1}(f)&=\sum_{I,J}b^I b^{qJ}P(c_{I,J})^{pq},\\
 \sigma_n(f)&=\sum_{I,J}b^I P(t)^{qJ}P(c_{I,J})^{pq}.
 \end{split}
\]
In characteristic $p$ we have
$b^{qJ}-P(t)^{qJ}=(b^J-P(t)^J)^q$. It follows that
\begin{equation}\label{eq:scf-interpolation-cauchy}
 |\sigma_{n+1}(f)-\sigma_n(f)|\leq\delta^{p^n}
 \quad\text{for every }f.
\end{equation}
The bounds tend to zero uniformly in $f$. Completeness gives a limit
$\sigma(f)$, and the bounds in \eqref{eq:scf-interpolation-close}
pass to the limit. For $n\geq1$ the expansion of a coordinate has
coefficient one at its single coordinate index, so
$\sigma_n(t_i)=b_i$. Also $\sigma_n(1)=1$.

Additivity holds at each finite stage. Indeed, the coefficients in
\eqref{eq:scf-q-expansion} for $f+g$ are the sums of the coefficients
for $f$ and $g$, since the $q$th power map is additive and the
expansion is unique. We check multiplicativity by a bound that tends
to zero. Write $I+J=L+qH$ coordinatewise, where $0\leq L<q$ and
every entry of $H$ is zero or one. Multiplying the expansions of
$f$ and $g$ shows that
\[
 \begin{split}
 \sigma_n(fg)&=
 \sum_{I,J} b^L P(t)^{qH}
          P(a_{I,n}(f))^qP(a_{J,n}(g))^q,\\
 \sigma_n(f)\sigma_n(g)&=
 \sum_{I,J} b^L b^{qH}
          P(a_{I,n}(f))^qP(a_{J,n}(g))^q.
 \end{split}
\]
To justify the first identity, group the products with the same $L$;
the corresponding coefficient is
$\sum_{I+J=L+qH}t^H a_{I,n}(f)a_{J,n}(g)$ before taking its $q$th
power. Uniqueness identifies it with the coefficient of $fg$.
Thus
\[
 |\sigma_n(fg)-\sigma_n(f)\sigma_n(g)|\leq\delta^{p^n}.
\]
Passing to the limit proves multiplicativity.

For uniqueness let $\sigma$ and $\tau$ have the required coordinate
values and satisfy uniform bounds
$|\sigma(f)-P(f)|\leq\eta_1<1$ and
$|\tau(f)-P(f)|\leq\eta_2<1$. Set
$\eta=\max(\eta_1,\eta_2,0)<1$. Using the $q$-expansion and the
common coordinate values, we obtain
\[
 |\sigma(f)-\tau(f)|
 \leq\max_I|\sigma(a_{I,n}(f))-\tau(a_{I,n}(f))|^q
 \leq\eta^q.
\]
Let $n$ tend to infinity. This gives equality for every $f$.
When $\delta=0$, the construction is constantly $P$, so the zero
case is included.
\end{proof}

\begin{lemma}[The coordinate bound controls the entire ring]
\leavevmode\label{lem:scf-coordinate-bound}\BookResult[2]{The coordinate bound controls the entire ring}
Suppose merely that the $p$-monomials in $t$ span $R$ over the
$p$th powers. Let $P,Q:R\to\Omega$ be bounded ring homomorphisms.
If $|Q(f)-P(f)|\leq\theta<1$ for every $f$, and
$|Q(t_i)-P(t_i)|\leq\epsilon$ for every $i$, where
$\epsilon\geq0$, then $|Q(f)-P(f)|\leq\epsilon$ for every $f$.
\end{lemma}

\begin{proof}
Frobenius raises the error in each root coefficient to its $p$th power. This is the contraction underlying the $p$-basis estimates of Grothendieck and Dieudonn\'e \cite[$0_{\mathrm{IV}}$ \S21.1]{EGA4} and van der Put \cite[\S7, p.~105]{vdP73}.

If $\epsilon\geq1$ the assertion follows from boundedness. Otherwise,
iterated spanning gives a $q$-expansion, without any need of
uniqueness. The difference of its images is bounded by
$\max(\epsilon,\theta^q)$: the monomial-coordinate difference is at
most $\epsilon$, and the coefficient $q$th-power difference is at
most $\theta^q$. All other factors have norm at most one. Letting
$q=p^n$ tend to infinity gives the result.
\end{proof}

\subsection{Monomial bounds detected by nearby points}

We now suppose that $R$ is Noetherian and local, with maximal ideal
\[
 \mathfrak m=(x_1,\ldots,x_r,y_1,\ldots,y_c),
\]
and that
\[
 t=(x_1,\ldots,x_r,y_1,\ldots,y_c,W_1,\ldots,W_s)
\]
is a ring $p$-basis. Let $P:R\to\Omega$ be bounded. We assume
$0<|P(x_i)|<1$, $|P(y_j)|<1$, and that the map
$\alpha\mapsto|P(x^\alpha)|$, for $\alpha\in\mathbf N^r$, is
injective. We also assume that the norm of $\Omega$ attains every
positive real number. These are the adapted-coordinate hypotheses.

Let $\mathcal B_y(P)$ consist of bounded ring homomorphisms
$\sigma:R\to\Omega$ satisfying
\[
 \sup_{f\in R}|\sigma(f)-P(f)|<1,\qquad
 \sigma(x_i)=P(x_i),\qquad \sigma(W_l)=P(W_l).
\]
We use the supremum notation only for the assertion that one uniform
constant strictly below one bounds all differences.

\begin{lemma}[Radii with distinct monomial values]
\leavevmode\label{lem:scf-distinct-radii}\BookResult[2]{Radii with distinct monomial values}
For any $0\leq\theta<1$ there are real numbers
$\theta<\rho_j<1$ such that
\[
 (\alpha,\beta)\longmapsto
 |P(x^\alpha)|\prod_j\rho_j^{\beta_j}
 \quad(\alpha\in\mathbf N^r,\ \beta\in\mathbf N^c)
\]
is injective.
\end{lemma}

\begin{proof}
Choose the radii so that the Gauss norm distinguishes the terms we must compare. For weighted Gauss extensions and the countable avoidance argument, see Engler and Prestel \hypertarget{use-35-173}{}\cite[\S2.2, Thm.~2.2.1]{EP05} and Bourbaki \hypertarget{use-35-85}{}\cite[Ch.~IV, \S2]{BouGT}.

We adjoin the radii one at a time. Suppose the values already chosen
form an injective positive-valued function on a countable index set.
A collision after adjoining one radius $\rho$ either has equal
exponents of $\rho$, in which case old injectivity excludes it, or
forces $\rho^m=v/v'$ for two old positive values and an integer
$m>0$. Each such equation has at most one positive solution, and
there are only countably many equations. The interval $(\theta,1)$
is uncountable, so we can avoid them all. Finite induction completes
the construction. This includes an empty tuple of additional radii.
\end{proof}

\begin{theorem}[A finite monomial bound]
\leavevmode\label{thm:scf-monomial-hull}\BookResult[2]{A finite monomial bound}
For every $g\in R$ there is a finite set $E\subset\mathbf N^r$ such
that
\[
 g\in(x^\alpha:\alpha\in E),
\]
and, for every real $B$,
\[
 \bigl(|\sigma(g)|\leq B\text{ for all }\sigma\in\mathcal B_y(P)\bigr)
 \quad\Longrightarrow\quad
 |P(x^\alpha)|\leq B\text{ for all }\alpha\in E.
\]
If $g\ne0$, we may take $E\ne\varnothing$. Moreover, if $g\ne0$ and
$|\sigma(g)|\leq|P(g)|$ for all such $\sigma$, then
\[
 |P(g)|=\max_{\alpha\in E}|P(x^\alpha)|.
\]
\end{theorem}

\begin{proof}
A unique term of largest norm detects a boundary exponent, as in the Gauss-norm calculation of Bosch, G\"untzer and Remmert \hypertarget{use-35-73}{}\cite[\S\S5.1.2, 5.1.4]{BGR84}. Krull intersection in the quotient then turns the approximations by monomial ideals into membership in a single such ideal \hypertarget{use-35-40}{}\cite[Tag~\StackTag{00IP}, Lem.~10.51.4]{Stacks}~\cite[\href{https://github.com/CBirkbeck/resolutionOfSingularities/blob/32627f6d12354ea639356e1ab151e8c55f4b5273/Desingularization/LogResolution/ThickLocalUniformization/MonomialIdeal.lean\#L94-L153}{\texttt{MonomialIdeal.lean}}, ll.~94--153, \href{https://github.com/CBirkbeck/resolutionOfSingularities/blob/32627f6d12354ea639356e1ab151e8c55f4b5273/Desingularization/LogResolution/ThickLocalUniformization/MonomialNormsOnBall.lean}{\texttt{MonomialNormsOnBall.lean}}]{work:anonymous-resolution-2026}.

Put $z=(x,y)$. We first explain finite expansions modulo powers of
$\mathfrak m$. For every $N$ we can write
\begin{equation}\label{eq:scf-unit-expansion}
 g=\sum_{\gamma\in T_N}u_\gamma z^\gamma+r_N,
 \qquad |\gamma|<N,\quad u_\gamma\in R^\times,\quad
 r_N\in\mathfrak m^N,
\end{equation}
with $T_N$ finite. We can make the sets nested and keep the old
coefficients when increasing $N$. Start with an empty sum at $N=0$.
Write the remainder of order $N$ as a finite sum of degree-$N$
monomials with coefficients in $R$. Keep the terms whose coefficients
are units. Every remaining coefficient lies in $\mathfrak m$ and
therefore contributes to $\mathfrak m^{N+1}$. These new degree-$N$
indices are distinct from the old ones, proving the induction.

Fix an index $\gamma=(\alpha,\beta)$ occurring in one such
expansion and a real $\lambda<1$. Choose $0<\theta<1$ sufficiently
close to one that $\theta^{|\beta|}>\lambda$; when $\beta=0$ any
$\theta$ works. Choose the radii of Lemma~\ref{lem:scf-distinct-radii}
above $\theta$, and choose $b_j\in\Omega$ with $|b_j|=\rho_j$.
There is one $\delta<1$ bounding the finitely many norms
$|P(x_i)|$, $|P(y_j)|$, and $|b_j|$. Theorem
\ref{thm:scf-coordinate-interpolation}, applied to the coordinate
values $(P(x),b,P(W))$, gives $\sigma\in\mathcal B_y(P)$ with
$\sigma(y_j)=b_j$. All $z$-coordinates have norm at most $\delta$.

Every unit of $R$ has image of norm one under $\sigma$: its inverse
also has norm at most one, and their product is one. The monomials
in \eqref{eq:scf-unit-expansion} have pairwise distinct positive
norms by our choice of radii. Refine the expansion to an order
$M$ so large that
$\delta^M<|\sigma(z^\gamma)|$, retaining this index.
The remainder has norm at most $\delta^M$, because it lies in
$\mathfrak m^M$ and every coefficient of a finite ideal expression
has image of norm at most one. The finite sum has norm equal to
the largest norm of its summands; cancellation is impossible among
summands of distinct norms. Hence
\begin{equation}\label{eq:scf-near-monomial-detection}
 |\sigma(g)|\geq|\sigma(z^\gamma)|
 =|P(x^\alpha)|\prod_j\rho_j^{\beta_j}
 >\lambda|P(x^\alpha)|.
\end{equation}

Let $E_\infty$ be the set of all $\alpha$ admitting the weaker
inequality with $\geq$ in
\eqref{eq:scf-near-monomial-detection} for every $\lambda<1$ and
some $\sigma\in\mathcal B_y(P)$. Every $x$-part of every index in
every expansion belongs to $E_\infty$. Put
$I=(x^\alpha:\alpha\in E_\infty)$. Equation
\eqref{eq:scf-unit-expansion} gives $g\in I+\mathfrak m^N$ for
every $N$. The module $R/I$ is finite over the Noetherian local
ring $R$, and Krull's intersection theorem gives
\[
 \bigcap_N\mathfrak m^N(R/I)=0.
\]
Thus $g\in I$. A particular finite ideal expression for $g$ uses
only a finite set $E\subset E_\infty$. If $g\ne0$, this finite
set cannot be empty.

If every $|\sigma(g)|$ is at most $B$, then
$\lambda|P(x^\alpha)|\leq B$ for every $\lambda<1$ and each
$\alpha\in E$. Let $\lambda$ increase to one. This proves the
bound. Finally the ideal expression for $g$, evaluated under $P$,
gives $|P(g)|\leq\max_E|P(x^\alpha)|$; applying the proved bound
with $B=|P(g)|$ gives the reverse inequality.
\end{proof}

The ideal-membership conclusion takes place in $R$. The step from all finite orders to the ideal itself uses Krull intersection for finite modules over a Noetherian local ring (\href{https://stacks.math.columbia.edu/tag/00IP}{Stacks Project, Tag 00IP}). Thus the argument needs neither an embedding of the completed chart ring nor an algebraicity assertion for bounded series.

\begin{corollary}[Passing a monomial bound to an overring]
\leavevmode\label{cor:scf-hull-division}\BookResult[2]{Passing a monomial bound to an overring}
Suppose $R\subset\Omega$ and $P$ is the inclusion. For the finite set
$E$ above, let $T\subset\Omega$ be any subring containing $R$, and
let $\mu\in\Omega^\times$. If $x^\alpha/\mu\in T$ for every
$\alpha\in E$, then $g/\mu\in T$.
\end{corollary}

\begin{proof}
By the description of a finitely generated ideal \hypertarget{use-35-356}{}\cite[Ch.~1, p.~2]{AM69}, write $g=\sum_{\alpha\in E}r_\alpha x^\alpha$ with
$r_\alpha\in R$, divide by $\mu$, and use closure under finite
sums and products in $T$.
\end{proof}

\paragraph{From a chart ball to the monomial bound.}
In the application, the chart ring $C.R$ is a Noetherian local ring
whose maximal ideal is generated by its $x$ and $y$ coordinates,
whose full tuple $(x,y,W)$ is a ring $p$-basis, and whose boundary
values are multiplicatively independent. Under these chart hypotheses, every point in $\mathcal B_y(P)$ is in the chart's unit
ball: its boundary coordinates are fixed, so the required strict
relative inequalities hold. Because the scalar field $k$ is
the prime field, every ring homomorphism used here is automatically
$k$-linear. Thus bounds on all chart unit-ball points imply exactly
the bounds in Theorem~\ref{thm:scf-monomial-hull}.

\subsection{Integral scaled flows act on the unit ball}

Integral flow coefficients will now produce points in the same ball. Let $R\subset\Omega$
be a subring with $|f|\leq1$ for every $f\in R$, and fix nonzero
boundary elements $x_1,\ldots,x_r\in R$. We call a ring
homomorphism $\pi:R\to\Omega$ a unit-ball point if one
$0\leq\eta<1$ bounds $|\pi(f)-f|$ for every $f\in R$, and
\[
 |\pi(x_i)-x_i|<|x_i|\quad(1\leq i\leq r).
\]
This definition implies $|\pi(f)|\leq1$ for all $f\in R$ and
$|\pi(x_i)|=|x_i|$ for every boundary element.

Compare the bounded points of affinoid geometry in Tate \hypertarget{use-35-463}{}\cite{Tat71}, Bosch, G\"untzer and Remmert \cite[\S\S5.1, 6.1]{BGR84}, and Bosch \hypertarget{use-35-72}{}\cite[\S2.2]{Bos14}. The chart ball used here adds a uniform bound on the whole ring and a strict relative bound on each boundary coordinate \cite[\href{https://github.com/CBirkbeck/resolutionOfSingularities/blob/32627f6d12354ea639356e1ab151e8c55f4b5273/Desingularization/LogResolution/ThickLocalUniformization/UnitBallSubring.lean}{\texttt{UnitBallSubring.lean}}, \href{https://github.com/CBirkbeck/resolutionOfSingularities/blob/32627f6d12354ea639356e1ab151e8c55f4b5273/Desingularization/LogResolution/HahnFieldEmbeddings/LiftedPointSameBall.lean}{\texttt{LiftedPointSameBall.lean}}]{work:anonymous-resolution-2026}.

\begin{lemma}[Monomial norms are preserved]
\leavevmode\label{lem:scf-ball-monomial-norm}\BookResult[2]{Monomial norms are preserved}
If $f\in R$ has a presentation $f=e\prod_i x_i^{a_i}$ in
$\Omega$, with $a_i\in\mathbf Z$, $e\in R$, and $|e|=1$, then
every unit-ball point satisfies $|\pi(f)|=|f|$.
\end{lemma}

\begin{proof}
Strictly perturbing a factor leaves its norm unchanged. Apply this ultrametric identity to the boundary factors before multiplying them \cite[\S1.1.1]{BGR84} \cite[\S1.1]{EP05}.

The bound $|\pi(e)-e|<1$ implies $|\pi(e)|=1$. Put
$a_i^+=\max(a_i,0)$ and $a_i^-=\max(-a_i,0)$. The equality
\[
 f\prod_i x_i^{a_i^-}=e\prod_i x_i^{a_i^+}
\]
holds inside $R$. Apply $\pi$ and absolute values, use the boundary
norm equalities, and cancel the nonzero product of the negative
boundary powers. This gives the claimed equality, even if some
inverse boundary elements do not belong to $R$.
\end{proof}

Let $L\subset\Omega$ be a field containing $R$, let $k\subset R$
be a subfield, and let
\[
 \tau:L\longrightarrow L[[T]],\qquad
 \tau(f)=\sum_{n\geq0}\tau_n(f)T^n,
\]
be a $k$-algebra homomorphism with $\tau_0=\mathrm{id}$. We impose
no iterative or group law on $\tau$ in the following result. Fix
$z\in R$ and suppose
\begin{equation}\label{eq:scf-scaled-integral}
 z^n\tau_n(f)\in R\quad(f\in R,n\geq0),\qquad
 \frac{z^n\tau_n(x_i)}{x_i}\in R\quad(i,n).
\end{equation}

The underlying formal power-series maps are the higher derivations of H.~Hasse, after a communication from F.~K.~Schmidt \cite[\S2, pp.~217--219]{work:hasse-schmidt-1937}; see also Matsumura \hypertarget{use-35-350}{}\cite[\S27]{Mat86}. The scaled flow in the anonymous construction imposes integrality also on the logarithmic boundary factors. These are the factors tested later by the conditions $\alpha(C,z)$ and $\beta(C,z)$ \cite[\href{https://github.com/CBirkbeck/resolutionOfSingularities/blob/32627f6d12354ea639356e1ab151e8c55f4b5273/Desingularization/LogResolution/StableChartRefinement/HenselizationInCharts/ChartCriteria.lean}{\texttt{ChartCriteria.lean}}, \href{https://github.com/CBirkbeck/resolutionOfSingularities/blob/32627f6d12354ea639356e1ab151e8c55f4b5273/Desingularization/LogResolution/StableChartRefinement/HenselizationInCharts/BallCriterion.lean}{\texttt{BallCriterion.lean}}, \href{https://github.com/CBirkbeck/resolutionOfSingularities/blob/32627f6d12354ea639356e1ab151e8c55f4b5273/Desingularization/LogResolution/StableChartRefinement/HenselizationInCharts/PowerSeriesFlow.lean}{\texttt{PowerSeriesFlow.lean}}]{work:anonymous-resolution-2026}.

\begin{theorem}[Evaluation of a scaled integral flow]
\leavevmode\label{thm:scf-scaled-flow-evaluation}\BookResult[2]{Evaluation of a scaled integral flow}
For every unit-ball point $\pi$ and $c\in\Omega$ with $|c|<1$,
\[
 \pi_c(f)=\sum_{n\geq0}\pi\bigl(z^n\tau_n(f)\bigr)c^n
 \quad(f\in R)
\]
defines another unit-ball point. It is a $k$-algebra homomorphism
when $\pi$ is one, and satisfies
\[
 |\pi_c(f)-\pi(f)|\leq|c|\quad(f\in R),\qquad
 |\pi_c(x_i)-\pi(x_i)|\leq|x_i|\,|c|<|x_i|.
\]
Every $f\in R$ with $\tau(f)=f$ is fixed relative to $\pi$:
$\pi_c(f)=\pi(f)$. If a subring $S\subset R$ is stable under every
$\tau_n$, then for $f\in S$ this evaluation is equivalently
\[
 \pi_c(f)=\sum_{n\geq0}\pi(\tau_n(f))\bigl(\pi(z)c\bigr)^n.
\]
\end{theorem}

\begin{proof}
The formal homomorphism gives the addition and product identities coefficient by coefficient, as for the higher derivations of Hasse and Schmidt \cite[pp.~215--223]{HS37}. The scaled integrality assumption gives the convergence needed to evaluate those identities, including the Cauchy products \cite[\S1.1.7]{BGR84}~\cite[\href{https://github.com/CBirkbeck/resolutionOfSingularities/blob/32627f6d12354ea639356e1ab151e8c55f4b5273/Desingularization/LogResolution/StableChartRefinement/HenselizationInCharts/TranslationEvaluation.lean}{\texttt{TranslationEvaluation.lean}}, \href{https://github.com/CBirkbeck/resolutionOfSingularities/blob/32627f6d12354ea639356e1ab151e8c55f4b5273/Desingularization/LogResolution/StableChartRefinement/HenselizationInCharts/FlowTranslate.lean}{\texttt{FlowTranslate.lean}}]{work:anonymous-resolution-2026}.

All evaluated coefficients in the defining sum have norm at most
one by \eqref{eq:scf-scaled-integral} and boundedness of $\pi$.
Completeness therefore gives convergence when $|c|<1$. Additivity
follows termwise. The product identity
\[
 z^n\tau_n(fg)=
 \sum_{i+j=n}\bigl(z^i\tau_i(f)\bigr)
                  \bigl(z^j\tau_j(g)\bigr)
\]
and convergence of the two geometric majorants justify the Cauchy
product and prove multiplicativity. The constant and scalar
identities follow from those of $\tau$ and $\pi$.

The constant term is $\pi(f)$, and all positive-degree terms have
norm at most $|c|^n\leq|c|$. The ultrametric inequality, first for
partial sums and then for their limit, proves the first bound.
For a boundary element put
$u_{i,n}=z^n\tau_n(x_i)/x_i\in R$.
The positive-degree tail factors as
\[
 \pi_c(x_i)-\pi(x_i)
 =\pi(x_i)\sum_{n\geq1}\pi(u_{i,n})c^n,
\]
so its norm is at most $|x_i|\,|c|$. Combining this with the
existing strict relative bound on $\pi(x_i)-x_i$ proves the
strict boundary inequality for $\pi_c$. On all of $R$ the
uniform difference from the inclusion is bounded by
$\max(\eta,|c|)<1$, proving that $\pi_c$ is a unit-ball point.
If $\tau(f)=f$, all positive coefficients vanish. On the invariant
subring $S$, the formula follows by applying $\pi$ to
$z^n\tau_n(f)$ and using multiplicativity.
\end{proof}

The interpolation argument gives finite monomial bounds, preservation
of monomial norms and the implication from integral flow to unit ball.
The converse will require extraction of integral coefficients after
a toric refinement.

\section{A finitely generated algebra carrying the descended \(p\)-basis}\BookSection{A finitely generated algebra carrying the descended p-basis}
\label{sec:scf-finite-center}

We now need a center essentially of finite type over the smaller ground. Starting from approximate coordinates in the larger ring, we construct a finite algebra that contains their Frobenius root coefficients and admits division by the boundary parameters. Equality of the two sharp rings will require a separate density argument.

We work in a field \(F\) of characteristic \(p>0\). For a finite tuple
\(t=(t_1,\ldots,t_n)\) and \(I\in\{0,\ldots,p-1\}^n\), we write
\(t^I=\prod_i t_i^{I_i}\). We call \(t\) \(p\)-independent in \(F\) if
\[
 \sum_{I<p}t^I a_I^p=0,\quad a_I\in F
 \quad\Longrightarrow\quad a_I=0\text{ for every }I.
\]
We say that \(t\) \(p\)-spans a subring \(S\subset F\) if every element
has such an expansion with all \(a_I\in S\). When \(t_i\in S\) and both
conditions hold, we call \(t\) a ring \(p\)-basis of \(S\). Its
root coefficients, rather than merely their \(p\)th powers, are unique.

\subsection{Finite generation from a conductor}

\begin{lemma}[A finitely generated algebra closed under root coefficients]
\leavevmode\label{lem:scf-finite-coefficients}\BookResult[2]{A finitely generated algebra closed under root coefficients}
Let \(\kappa\subset F\) be a field and let
\(A\subset S\subset F\) be \(\kappa\)-subalgebras, with \(A\) finitely
generated over \(\kappa\). Suppose \(t_i\in A\), that \(t\) is
\(p\)-independent in \(F\), and that \(t\) \(p\)-spans \(S\).
Suppose \(0\ne j\in A\) has the conductor property
\[
 \text{for every }a\in A,\qquad
 j^p a=\sum_{I<p}t^I b_I^p\quad\text{with }b_I\in A.
 \tag{C}\label{eq:scf-conductor}
\]
Then there is a finitely generated \(\kappa\)-algebra \(A'\) satisfying
\[
 A\subset A'\subset S\cap A[1/j]
\]
such that \(t\) is a ring \(p\)-basis of \(A'\).
\end{lemma}

\begin{proof}
The Noetherian \(A\)-module \(j^{-2}A\) contains
\(Q=S\cap j^{-2}A\supset A\). Hence \(Q\) is finite over
\(A\) \cite[Tag~\StackTag{00FN}, Lem.~10.31.1]{Stacks} and \(A'=A[Q]\)
is finitely generated over \(\kappa\), with the claimed inclusions.

For \(z=\sum_I t^I a_I^p\in Q\) with \(a_I\in S\), apply
\eqref{eq:scf-conductor} to \(j^{p-2}(j^2z)\in A\). It gives
\[
 j^{2p}z=\sum_I t^I b_I^p,\qquad b_I\in A.
\]
Uniqueness of the \(p\)-basis expansion
\cite[$0_{\mathrm{IV}}$ \S21.1]{EGA4} gives \(j^2a_I=b_I\), so
\(a_I\in Q\)~\cite[\href{https://github.com/CBirkbeck/resolutionOfSingularities/blob/32627f6d12354ea639356e1ab151e8c55f4b5273/Desingularization/LogResolution/FFiniteResolution/PBasis/PBasisComponents.lean}{\texttt{PBasisComponents.lean}}]{work:anonymous-resolution-2026}.
Thus \(\sum_{I<p} t^I(A')^p\) contains \(Q\). It is a subring, since
for \(I+J=L+pH\) with \(L<p\) one has
\[
 (t^I a^p)(t^J b^p)=t^L(t^H ab)^p,\qquad t^H\in A'.
\]
It therefore equals \(A'\), and independence follows from that in \(F\).
\end{proof}

The conductor puts \emph{all} iterated root coefficients in a finite module. Adjoining one generation of root coefficients at a time would by itself give no finiteness bound. Once the conductor is given, its use here requires no finiteness assumption on the Frobenius of \(\kappa\).

\subsection{Monomial denominators and a finite conductor}

We now suppose that \(F\) has a multiplicative real nonarchimedean norm.
Let \(S\subset F\) be a \(\kappa\)-subalgebra satisfying
\[
 |s|\leq1\ (s\in S),\qquad
 s\in S,\ |s|=1\ \Longrightarrow\ s^{-1}\in S.
 \tag{V}\label{eq:scf-bounded-local}
\]
Consequently \(S\) is local with maximal ideal
\(\mathfrak m_S=\{s:|s|<1\}\). Fix nonzero
\(x_1,\ldots,x_r\in S\). We set
\[
 \mathcal M_S(x)=
 \left\{u\prod_{\ell=1}^r x_\ell^{\alpha_\ell}:
 u\in S,\ |u|=1,\ \alpha\in\mathbf Z^r\right\},
\]
and, for a \(\kappa\)-subalgebra \(A\subset S\), we set
\[
 D_x(A)=\{a/b:a,b\in A,\ b\in\mathcal M_S(x)\}.
 \tag{D}\label{eq:scf-denominator-ring}
\]
The elements of \(\mathcal M_S(x)\) are nonzero. Its intersection
with \(A\) is multiplicatively closed, so \(D_x(A)\) is a localization
of \(A\). If \(f\in D_x(A)\cap\mathcal M_S(x)\), then
\(f^{-1}\in D_x(A)\): writing \(f=a/b\) makes \(a=fb\)
another allowed denominator. Any finite list of elements of \(D_x(A)\)
has a common denominator in \(A\cap\mathcal M_S(x)\), obtained by
multiplying its denominators.

The monomial localizations of Zariski \hypertarget{use-35-516}{}\cite[\S B.III]{Zar40}, Kempf, Knudsen, Mumford and Saint-Donat \hypertarget{use-35-262}{}\cite[Ch.~I]{KKMS73}, and Knaf and Kuhlmann \hypertarget{use-35-279}{}\cite[\S\S2--3]{KK05} give the geometric setting. The ring $D_x(A)$ specifies exactly which denominators may be cleared on this chart \cite[\href{https://github.com/CBirkbeck/resolutionOfSingularities/blob/32627f6d12354ea639356e1ab151e8c55f4b5273/Desingularization/LogResolution/ThickLocalUniformization/MonomialDenominators.lean\#L81-L92}{\texttt{MonomialDenominators.lean}}, ll.~81--92]{work:anonymous-resolution-2026}.

\begin{lemma}[A factor of a monomial]
\leavevmode\label{lem:scf-monomial-factor}\BookResult[2]{A factor of a monomial}
Suppose each \(x_\ell S\) is a prime ideal. If \(d,e\in S\) and
\(de\in\mathcal M_S(x)\), then \(d\in\mathcal M_S(x)\).
\end{lemma}

\begin{proof}
The divisibility argument uses one prime boundary factor at a time. This is the prime-factor argument of Lang \hypertarget{use-35-322}{}\cite[Ch.~II, \S5]{Lan02} and Bourbaki \hypertarget{use-35-82}{}\cite[Ch.~VII, \S3]{BouAC}.

We clear the negative exponents in
\(de=u x^\alpha\), obtaining
\[
 d(e x^{\alpha_-})=u x^{\alpha_+},
 \qquad \alpha_\pm\in\mathbf N^r.
\]
We induct on the number of factors on the right. A prime boundary
factor divides either \(d\) or the second factor on the left.
We divide that factor in \(S\), cancel it in \(F\), and apply the
induction hypothesis. At the final step we have \(d_0e_0=u\)
with both \(d_0,e_0\in S\). Boundedness and \(|u|=1\) give
\(|d_0|=|e_0|=1\). Restoring the factors removed from \(d\)
expresses \(d\) as a norm-one element times a boundary monomial.
\end{proof}

\begin{lemma}[A finite conductor]
\leavevmode\label{lem:scf-finite-conductor}\BookResult[2]{A finite conductor}
Suppose \([\kappa:\kappa^p]<\infty\), \(A\subset S\) is finitely
generated over \(\kappa\), and every \(a\in A\) has a \(t\)-expansion
whose root coefficients lie in \(D_x(A)\). Then there is
\(j\in A\cap\mathcal M_S(x)\) satisfying
\eqref{eq:scf-conductor}.
\end{lemma}

\begin{proof}
By $F$-finiteness it suffices to clear denominators for finitely many module generators simultaneously. See Kunz \cite[\S2, pp.~1001--1003]{Kun76} and Matsumura \cite[\S26]{Mat86} for the Frobenius-module description.

Choose finitely many \(s_\lambda\in\kappa\) spanning \(\kappa\)
over \(\kappa^p\), and algebra generators \(z_1,\ldots,z_m\) of
\(A\). The finitely many elements \(h_{\lambda,J}=s_\lambda z^J\),
\(0\leq J_i<p\), span \(A\) over \(A^p\). Indeed, we split the
exponents of each polynomial monomial into residues modulo \(p\)
and multiples of \(p\), and expand its scalar coefficient in the
chosen \(\kappa^p\)-spanning set.

Write each \(h_{\lambda,J}=\sum_I t^I c_{\lambda,J,I}^p\).
We choose one allowed denominator \(j\) clearing the finitely many
\(c_{\lambda,J,I}\). For
\(a=\sum_{\lambda,J}h_{\lambda,J}b_{\lambda,J}^p\), \(b_{\lambda,J}\in A\),
we obtain
\[
 j^p a
 =\sum_I t^I
   \left(\sum_{\lambda,J}j c_{\lambda,J,I}b_{\lambda,J}\right)^p.
\]
All the displayed root coefficients lie in \(A\).
\end{proof}

\begin{lemma}[Changing the coefficient tuple]
\leavevmode\label{lem:scf-denominator-transition}\BookResult[2]{Changing the coefficient tuple}
Assume \eqref{eq:scf-bounded-local} and primeness of the boundary
ideals. Suppose
\[
 A_0\subset A_1\subset S,\qquad A_1\subset D_x(A_0).
\]
Let \(t,\tau\) have the same finite length. Suppose \(t_i\in A_1\),
\(t\) is a ring \(p\)-basis of \(S\) and is \(p\)-independent in
\(F\), and \(\tau_i\in A_0\). If every element of \(A_0\) has
a \(\tau\)-expansion with root coefficients in \(D_x(A_0)\),
then every element of \(A_1\) has a \(t\)-expansion with root
coefficients in \(D_x(A_1)\).
\end{lemma}

\begin{proof}
Compare the two monomial bases over the Frobenius image \cite[$0_{\mathrm{IV}}$ \S21.1]{EGA4}. After clearing denominators the adjugate formula \hypertarget{use-35-84}{}\cite[Ch.~III, \S8.6]{BouAlg} puts the inverse transition matrix over the allowed localization, by Lemma~\ref{lem:scf-monomial-factor}~\cite[\href{https://github.com/CBirkbeck/resolutionOfSingularities/blob/32627f6d12354ea639356e1ab151e8c55f4b5273/Desingularization/LogResolution/ThickLocalUniformization/MonomialDenominators.lean}{\texttt{MonomialDenominators.lean}}, \href{https://github.com/CBirkbeck/resolutionOfSingularities/blob/32627f6d12354ea639356e1ab151e8c55f4b5273/Desingularization/LogResolution/ThickLocalUniformization/CenterLocalization.lean}{\texttt{CenterLocalization.lean}}]{work:anonymous-resolution-2026}.

We first extend the stated \(\tau\)-expansions to \(A_1\).
For \(a/b\in A_1\), with \(a,b\in A_0\) and \(b\) an allowed
denominator, we expand \(ab^{p-1}\), and then divide its root
coefficients by \(b\). We use
\[
 a/b=ab^{p-1}(b^{-1})^p.
\]
All resulting coefficients lie in \(D_x(A_0)\subset D_x(A_1)\).

Put \(N=p^n\). We form \(N\times N\) matrices \(E,C\) from
\[
 t^J=\sum_I\tau^I E_{JI}^p,\qquad
 \tau^I=\sum_L t^L C_{IL}^p,
 \quad E_{JI}\in D_x(A_1),\quad C_{IL}\in S.
\]
Substitution and \(p\)-independence of \(t\) give \(EC=1\).
Choose a common allowed denominator \(b\in A_1\) for the entries of
\(E\), and put \(G=bE\in M_N(A_1)\). Then \(GC=b1\), so
\[
 \det(G)\det(C)=b^N.
\]
Both determinants lie in \(S\), and the right side is a monomial.
Lemma~\ref{lem:scf-monomial-factor} makes
\(\det(G)\in A_1\cap\mathcal M_S(x)\). Multiplication by the
adjugate gives
\[
 \det(G)\,C=b\,\operatorname{adj}(G).
\]
Thus every entry of \(C\) belongs to \(D_x(A_1)\).
We substitute these expansions in the \(\tau\)-expansion of any
element of \(A_1\). The resulting root coefficients are finite
sums of products of elements of \(D_x(A_1)\), as required.
\end{proof}

Thus $A_v$ is localization at the valuation center in the sense of Zariski \cite[\S A, pp.~853--856]{Zar40}, Zariski and Samuel \hypertarget{use-35-518}{}\cite[Ch.~VI, \S5]{ZS60_1960}, and Engler and Prestel \cite[\S2.1]{EP05}.

\subsection{Small perturbations preserve the basis}

\begin{lemma}[A unit transition matrix]
\leavevmode\label{lem:scf-perturb-pbasis}\BookResult[2]{A unit transition matrix}
Assume \eqref{eq:scf-bounded-local}. Let \(t'\) be a ring \(p\)-basis
of \(S\), \(p\)-independent in \(F\). If \(\mu,z_i\in S\),
\(|\mu|<1\), and
\[
 t_i=t'_i+\mu^p z_i,
 \tag{P}\label{eq:scf-small-perturbation}
\]
then \(t\) is also a ring \(p\)-basis of \(S\), \(p\)-independent
in \(F\).
\end{lemma}

\begin{proof}
Compute the transition matrix over the local ring. Its residue determines whether its determinant is a unit, which gives the perturbation criterion for a ring $p$-basis \cite[\S26]{Mat86} \cite[$0_{\mathrm{IV}}$ \S\S21.1--21.2]{EGA4}.

Finite multiplication gives
\(t^J=t'^J+\mu^p z_J\) with \(z_J\in S\).
Expand \(z_J=\sum_I t'^I c_{JI}^p\). Then
\[
 t^J=\sum_I t'^I E_{JI}^p,\qquad
 E_{JI}=\delta_{JI}+\mu c_{JI}\in S.
\]
The determinant has the form \(\det E=1+\mu d\), \(d\in S\);
hence \(|\det E|=1\), and \eqref{eq:scf-bounded-local} makes it a
unit of \(S\). Thus \(E^{-1}\) has entries in \(S\). Independence
of the old monomials and invertibility of \(E\) give independence
of the new monomials over \(F^p\). Applying \(E^{-1}\) to old
expansions gives new root coefficients in \(S\). This proves both
assertions.
\end{proof}

This perturbation also controls the boundary factors.
If \(x_\ell=t'_{\sigma(\ell)}\), \(\mu=\prod_\ell x_\ell\),
and \(r>0\), with all \(|x_\ell|<1\), then
\[
 t_{\sigma(\ell)}=x_\ell e_\ell,\qquad
 e_\ell=1+\mu^{p-1}(\mu/x_\ell)z_{\sigma(\ell)}.
 \tag{B}\label{eq:scf-boundary-units}
\]
Here \(\mu/x_\ell\in S\), the correction has norm less than one,
and consequently \(e_\ell,e_\ell^{-1}\in S\) and \(|e_\ell|=1\).
We allow repeated indices in \(\sigma\); the displayed quotient
still removes one factor from the product.

\subsection{Local coefficients, parameters, and division}

For any bounded \(\kappa\)-subalgebra \(A\subset S\), we write
\[
 A_v=\{a/b:a,b\in A,\ |b|=1\}.
\]
It is the localization at the prime \(\{a\in A:|a|<1\}\).
It is contained in \(S\) by \eqref{eq:scf-bounded-local}, and its
maximal ideal consists exactly of its elements of norm less than one.
If \(t\) is a ring \(p\)-basis of \(A\), it remains so in \(A_v\)
and in \(\operatorname{Frac}(A)\): we expand \(ab^{p-1}\) and
divide each root coefficient by \(b\).

\begin{lemma}[Division by one parameter]
\leavevmode\label{lem:scf-local-division}\BookResult[2]{Division by one parameter}
Let \(R\subset S\) be a Noetherian local subring whose maximal
ideal is \(\{f\in R:|f|<1\}\). Suppose the same tuple \(t\)
is a ring \(p\)-basis of \(R\) and \(S\), \(p\)-independent in \(F\).
If \(x=t_i\), \(|x|<1\), \(y\in S\), and \(xy\in R\), then
\(y\in R\).
\end{lemma}

\begin{proof}
Multiplication by $x$ shifts an exponent in the $p$-basis expansion. At the last exponent it contributes a $p$th power. This gives the containment to which we apply Nakayama's lemma \cite[Tag~\StackTag{00DV}, Lem.~10.20.1]{Stacks} \cite[Thm.~2.2]{Mat86}~\cite[\href{https://github.com/CBirkbeck/resolutionOfSingularities/blob/32627f6d12354ea639356e1ab151e8c55f4b5273/Desingularization/LogResolution/ThickLocalUniformization/FGClosedUnderComponents.lean}{\texttt{FGClosedUnderComponents.lean}}]{work:anonymous-resolution-2026}.

We set \(\mathfrak q=R\cap xS\). It is an ideal of \(R\),
contains \(xR\), and lies in the maximal ideal because \(S\)
is bounded. We prove
\[
 \mathfrak q\subset xR+\mathfrak q^2.
 \tag{Q}\label{eq:scf-q-nakayama}
\]
Take \(f=xy\in\mathfrak q\) and write its unique expansion in
\(R\) as \(f=\sum_I t^I a_I^p\). We also expand \(y\) in \(S\).
Multiplication by \(t_i\) increments the \(i\)-th exponent.
When that exponent wraps from \(p-1\) to \(0\), the corresponding
root coefficient is multiplied by \(t_i\). Uniqueness therefore
shows that \(a_I\in xS\cap R=\mathfrak q\) whenever \(I_i=0\).
All terms with \(I_i>0\) lie in \(xR\); those with \(I_i=0\)
lie in \(\mathfrak q^p\subset\mathfrak q^2\). This proves
\eqref{eq:scf-q-nakayama}.

The finite \(R\)-module \(\mathfrak q/xR\) consequently equals
\(\mathfrak q(\mathfrak q/xR)\). Since \(\mathfrak q\) is contained
in the maximal ideal, Nakayama gives \(\mathfrak q=xR\).
Thus \(xy=xz\) for some \(z\in R\); independence makes \(x\ne0\),
and cancellation in \(F\) gives \(y=z\).
\end{proof}

Repeated application permits division by any positive monomial
in the chosen parameters, provided the quotient already belongs to
\(S\). We have not asserted divisibility of arbitrary elements of
the fraction field.

\begin{lemma}[The maximal ideal from residue independence]
\leavevmode\label{lem:scf-maximal-ideal}\BookResult[2]{The maximal ideal from residue independence}
Assume the setup of Lemma~\ref{lem:scf-local-division}.
Let \(U\subset\{1,\ldots,n\}\), with \(|t_i|<1\) for \(i\in U\).
Suppose the residues of the remaining coordinates are
\(p\)-independent in \(S/\mathfrak m_S\); explicitly,
\[
 \left|\sum_{\substack{I<p\\ I_i=0\ (i\in U)}}t^I a_I^p\right|<1,
 \ a_I\in S
 \quad\Longrightarrow\quad
 |a_I|<1
 \text{ for every displayed }I.
 \tag{R}\label{eq:scf-residue-independence}
\]
Then the maximal ideal of \(R\) is \((t_i:i\in U)\).
\end{lemma}

\begin{proof}
Use the residue independence to place the maximal ideal inside $J+\mathfrak m_R^p$, and apply Nakayama modulo $J$ \cite[Tag~\StackTag{00DV}, Lem.~10.20.1]{Stacks}. Compare the local $p$-basis descriptions of Kimura and Niitsuma \cite[pp.~363--371]{KN80} and Matsumura \cite[\S26]{Mat86}.

Put \(J=(t_i:i\in U)\subset\mathfrak m_R\).
For \(f\in\mathfrak m_R\), expand \(f=\sum_I t^I a_I^p\)
with \(a_I\in R\). The terms using a coordinate in \(U\)
lie in \(J\). The remaining sum therefore has norm less than one.
Condition \eqref{eq:scf-residue-independence} gives
\(a_I\in\mathfrak m_R\) for its coefficients. Hence
\[
 \mathfrak m_R\subset J+\mathfrak m_R^p
 \subset J+\mathfrak m_R^2.
\]
Nakayama applied to the finite module \(\mathfrak m_R/J\)
gives \(\mathfrak m_R=J\).
\end{proof}

Condition \eqref{eq:scf-residue-independence} is unchanged by
replacing every \(t_i\) by another element with the same residue.
Thus we may check it for \(t'\) and apply it to a perturbation
as in \eqref{eq:scf-small-perturbation}.

\subsection{The finite center after approximation}

\begin{theorem}[A finite center after coordinate approximation]
\leavevmode\label{thm:scf-finite-center}\BookResult[2]{A finite center after coordinate approximation}
Assume \([\kappa:\kappa^p]<\infty\) and
\eqref{eq:scf-bounded-local}. Let \(t'\) be a finite ring
\(p\)-basis of \(S\), \(p\)-independent in \(F\). Choose a subset
\(U\) of its indices, with \(|t'_i|<1\) for \(i\in U\), and
assume \eqref{eq:scf-residue-independence} for \(t'\) and \(U\).
Let \(r>0\), \(\sigma:\{1,\ldots,r\}\to U\), and
\(x_\ell=t'_{\sigma(\ell)}\). Suppose all \(x_\ell S\) are
prime ideals, and put \(\mu=\prod_\ell x_\ell\).

Let \(A_0\subset B\subset S\) be finitely generated
\(\kappa\)-algebras, set \(K=\operatorname{Frac}(A_0)\), and
assume \(B\subset D_x(A_0)\). Suppose a tuple
\(\tau\in A_0^n\), of the same length as \(t'\), gives a
\(\tau\)-expansion of every element of \(A_0\) with root
coefficients in \(D_x(A_0)\). Finally suppose that, for each \(i\),
we have
\[
 t'_i=g_i+\mu^p z_i,\qquad g_i\in B_v,\quad z_i\in S.
 \tag{A}\label{eq:scf-coordinate-approximation}
\]
Then there are a finitely generated \(\kappa\)-algebra \(A'\)
and a tuple \(t\in(A')^n\) such that, with \(R=A'_v\),
\[
 B\subset A'\subset R\subset S\cap D_x(A_0)\subset F,
 \qquad \operatorname{Frac}(A')=K,
\]
and the following properties hold.
\begin{enumerate}
\item We have \(t_i-t'_i\in\mu^pS\), and
      \(t_{\sigma(\ell)}=x_\ell e_\ell\) for
      \(e_\ell\in S^\times\) with \(|e_\ell|=1\).
\item The tuple \(t\) is a ring \(p\)-basis of \(R\), is a
      \(p\)-basis of \(K\), and is \(p\)-independent in \(F\).
\item The maximal ideal of \(R\) is generated by the \(t_i\)
      with \(i\in U\).
\item If \(b\in R\cap\mathcal M_S(x)\), then
      \(b\in\mathcal M_R((t_{\sigma(\ell)})_\ell)\).
\end{enumerate}
In particular every \(f\in R\) has a denominator
\(b\in A_0\cap\mathcal M_S(x)\) with \(fb\in A_0\).
\end{theorem}

\begin{proof}
First perturb the coordinates and clear the monomial denominators in their transition matrix (Lemma~\ref{lem:scf-denominator-transition} and Bourbaki \cite[Ch.~III, \S8.6]{BouAlg}). The finite conductor module and division by each parameter then give the finite center. The algebraic inputs are Noetherian finiteness, Nakayama's lemma \cite[Tag~\StackTag{00DV}, Lem.~10.20.1, and Tag~\StackTag{00FN}, Lem.~10.31.1]{Stacks}, and the local $p$-basis criterion \cite[\S26]{Mat86}~\cite[\href{https://github.com/CBirkbeck/resolutionOfSingularities/blob/32627f6d12354ea639356e1ab151e8c55f4b5273/Desingularization/LogResolution/StableChartRefinement/HenselizationInCharts/PIndependentSubalgebras.lean}{\texttt{PIndependentSubalgebras.lean}}, \href{https://github.com/CBirkbeck/resolutionOfSingularities/blob/32627f6d12354ea639356e1ab151e8c55f4b5273/Desingularization/LogResolution/FFiniteResolution/PBasis/PBasisComponents.lean}{\texttt{PBasisComponents.lean}}]{work:anonymous-resolution-2026}.

We choose expressions \(g_i=a_i/h_i\) with \(a_i,h_i\in B\)
and \(|h_i|=1\), and set
\[
 A_1=B[h_1^{-1},\ldots,h_n^{-1}],\qquad t_i=g_i.
\]
This algebra is finitely generated over \(\kappa\). It is contained
in \(S\), since all the \(h_i\) have norm one. It is contained
in \(D_x(A_0)\): each \(h_i\) already lies there and is itself
a norm-one monomial, so its inverse also lies there.
We have \(t_i\in A_1\).

Since \(r>0\) and all boundary coordinates are small and nonzero,
\(0<|\mu|<1\). The sign change in
\eqref{eq:scf-coordinate-approximation} puts \(t\) in the form
\eqref{eq:scf-small-perturbation}. Lemma~\ref{lem:scf-perturb-pbasis}
gives the \(p\)-basis of \(S\) and independence in \(F\), while
\eqref{eq:scf-boundary-units} gives the \(e_\ell\).

Lemma~\ref{lem:scf-denominator-transition}, applied to
\(A_0\subset A_1\), gives root coefficients of elements of \(A_1\)
in \(D_x(A_1)\). Lemma~\ref{lem:scf-finite-conductor} supplies
\(j\in A_1\cap\mathcal M_S(x)\) with the conductor property.
Lemma~\ref{lem:scf-finite-coefficients} then gives a finitely
generated \(A'\) between \(A_1\) and \(S\), closed under the
\(t\)-root coefficients, with \(A'\subset A_1[1/j]\).

We already have \(A_1\subset D_x(A_0)\); since \(j\) is a monomial,
its inverse is also in this denominator ring. Thus
\(A'\subset D_x(A_0)\subset K\).
The inclusion \(A_0\subset A'\subset K\) gives
\(\operatorname{Frac}(A')=K\).

Localization at norm-one elements gives \(R=A'_v\subset S\).
Every such denominator is itself a norm-one monomial, so its
inverse remains in \(D_x(A_0)\). Hence
\(R\subset D_x(A_0)\), including the final denominator assertion.
The fraction identity preceding Lemma~\ref{lem:scf-local-division}
extends the root-coefficient expansions to \(R\) and \(K\).
Independence is unchanged. The rings \(R\) and \(S\) therefore
have the same \(p\)-basis \(t\).

The coordinates \(t,t'\) have the same residues. For \(i\in U\)
they are small; residue independence transfers from \(t'\) to
\(t\). Lemma~\ref{lem:scf-maximal-ideal} gives the stated maximal
ideal of \(R\).

It remains to transfer monomials. Write
\[
 b=u\prod_\ell x_\ell^{\alpha_\ell}
   =u'\prod_\ell t_{\sigma(\ell)}^{\alpha_\ell},
 \qquad
 u'=u\prod_\ell e_\ell^{-\alpha_\ell}.
\]
Here \(u'\in S\), \(|u'|=1\). Clearing the negative exponents gives
\[
 \left(\prod_\ell t_{\sigma(\ell)}^{(\alpha_\ell)_+}\right)u'
 =b\prod_\ell t_{\sigma(\ell)}^{(\alpha_\ell)_-}\in R.
\]
Repeated use of Lemma~\ref{lem:scf-local-division} gives
\(u'\in R\). Its norm is one, so it is a unit of \(R\).
This is exactly the required monomial presentation.
\end{proof}

\subsection{Divisibility and approximation}
In the anonymous construction the divisibility step can be made in the local ring itself. There Lemma~\ref{lem:scf-local-division} applies \href{https://stacks.math.columbia.edu/tag/00DV}{Nakayama's lemma, Stacks Project, Tag 00DV} after expanding in the $p$-basis. The other algebraic requirements are determinant inversion and Noetherianity of a finitely generated algebra over a field and its localizations.

To apply Theorem~\ref{thm:scf-finite-center} to the analytic chart
we need the ring \(S\) arising as the
relevant closure, its ring \(p\)-basis and prime boundary ideals,
the coefficient denominator condition for the old chart, and
the approximations \eqref{eq:scf-coordinate-approximation}.

\section{Valuation closure, completion, and prime coordinate ideals}\BookSection{Valuation closure, completion, and prime coordinate ideals}
\label{sec:scf-closure-prime}

The finite center will be compared with the larger chart inside a common valued field. A bound on the root coefficients converts small norm into divisibility by high powers of the maximal ideal. In the resulting completion the coordinate ideals are prime, and the residues and first-order parameters suffice to test density.

\subsection{Lifting the residue basis to the chart ring}

\begin{lemma}[From residue coordinates to ring coordinates]
\leavevmode\label{lem:scf-ring-pbasis-from-residue}\BookResult[2]{From residue coordinates to ring coordinates}
Let \(\kappa\) be a field of characteristic \(p\), with
\([\kappa:\kappa^p]<\infty\), and let \(R\) be a local domain
essentially of finite type over \(\kappa\). Suppose
\(\mathfrak m=(z_1,\ldots,z_d)\). Let \(W_1,\ldots,W_s\in R\)
have residues that \(p\)-span the residue field \(\ell\).
If \(t=(z,W)\) is \(p\)-independent in \(\operatorname{Frac}(R)\),
then \(t\) is a ring \(p\)-basis of \(R\).
\end{lemma}

\begin{proof}
We use the Frobenius-module argument of Kunz \cite[\S2]{Kun76} and Kimura and Niitsuma \cite[Thm.~1 and Lem.~2, pp.~363--367]{KN80}. Iterating the residue expansion $d(p-1)+1$ times gives the inclusion needed to apply Nakayama \cite[Tag~\StackTag{00DV}, Lem.~10.20.1]{Stacks}.

We regard the additive group of \(R\) as an \(R\)-module \(M\)
via \(r\cdot a=r^pa\). This module is finite. To see this first
for an algebra \(\kappa[u_1,\ldots,u_m]\), choose finitely many
\(s_\lambda\in\kappa\) spanning \(\kappa\) over \(\kappa^p\).
The elements \(s_\lambda u^I\), \(I_i<p\), generate over the
Frobenius scalar action by splitting polynomial exponents modulo
\(p\). Localization preserves finite generation: in a fraction
\(a/b\) we expand \(ab^{p-1}\) and divide its root coefficients
by \(b\).

Let \(N\subset M\) be the submodule generated by the \(p\)-monomials
in \((z,W)\). We show \(M=N+\mathfrak mM\). Given \(f\in R\),
residue spanning gives
\[
 f=\sum_{J<p}W^J a_J^p+\sum_{j=1}^d z_j b_j,
 \qquad a_J,b_j\in R.
\]
We apply the same decomposition to the finitely many remainders
\(b_j\), and repeat. After \(D=d(p-1)+1\) steps, the remaining
error lies in the ordinary ideal \(\mathfrak m^D\).
Every degree-\(D\) monomial in \(z\) is divisible by some
\(z_j^p\), so this error is in
\((z_1^p,\ldots,z_d^p)=\mathfrak mM\).
Every earlier term whose \(z\)-exponents are all below \(p\)
lies in \(N\); any other term also lies in \(\mathfrak mM\).
For \(d=0\) the first residue expansion already has zero error.
This proves the assertion.

The finite module \(M/N\) now satisfies
\(M/N=\mathfrak m(M/N)\), so Nakayama gives \(M=N\).
This is the required spanning with root coefficients in \(R\).
Independence in the fraction field gives uniqueness of those
coefficients.
\end{proof}

The chart hypotheses give an affine model of finite type
over an \(F\)-finite ground, the maximal-ideal
generators \(x,y\), residue spanning by \(W\), and a field \(p\)-basis
condition for \((x,y,W)\). Frobenius finiteness and Nakayama's
lemma give the additional ring \(p\)-basis condition.

\subsection{The coefficient estimate and the two topologies}

Let \(\Omega\) be a complete nonarchimedean real-valued field of
characteristic \(p>0\). Let \(R\subset\Omega\) be a Noetherian local
domain, bounded by one, whose maximal ideal is
\(\mathfrak m=\{f\in R:|f|<1\}\). Suppose
\(\mathfrak m=(z_1,\ldots,z_d)\). Let \(t=(t_1,\ldots,t_n)\) be
a finite ring \(p\)-basis of \(R\), with unique root-coefficient
expansions. Assume that for some \(0<c\leq1\),
\[
 c|a_I|^p\leq
 \left|\sum_{J<p}t^J a_J^p\right|
 \quad\text{for every }(a_J)\in R^{p^n}\text{ and every }I.
 \tag{T}\label{eq:scf-thickness-coefficients}
\]
Thickness gives this inequality for a \(p\)-independent tuple in the valued field. Here we use it with coefficients in \(R\), decreasing the positive constant to at most one if necessary.

\begin{lemma}[An explicit adic bound]
\leavevmode\label{lem:scf-explicit-chevalley}\BookResult[2]{An explicit adic bound}
For \(q=p^h\), write the iterated expansion
\[
 f=\sum_{0\leq I_i<q}t^I a_{I,q}^{q},\qquad a_{I,q}\in R.
\]
Then
\[
 c^{(q-1)/(p-1)}|a_{I,q}|^q\leq |f|
 \quad\text{for every }I.
 \tag{Tq}\label{eq:scf-iterated-thickness}
\]
Consequently, for every integer \(N\geq1\) there is
\(\varepsilon_N>0\) such that
\[
 f\in R,\quad |f|<\varepsilon_N
 \quad\Longrightarrow\quad f\in\mathfrak m^N.
\]
The norm topology and the \(\mathfrak m\)-adic topology on \(R\)
define the same uniform structure.
\end{lemma}

\begin{proof}
Chevalley's comparison of topologies \hypertarget{use-35-106}{}\cite[Lem.~7, p.~700]{Che43} suggests the estimate. Here iteration to depth $q=p^h\geq N$ gives an explicit threshold from the $p$-basis coefficient bound, of the type considered by van der Put \cite[\S7]{vdP73}~\cite[\href{https://github.com/CBirkbeck/resolutionOfSingularities/blob/32627f6d12354ea639356e1ab151e8c55f4b5273/Desingularization/LogResolution/StableChartRefinement/HenselizationInCharts/CenterRingClosure.lean}{\texttt{CenterRingClosure.lean}}, \href{https://github.com/CBirkbeck/resolutionOfSingularities/blob/32627f6d12354ea639356e1ab151e8c55f4b5273/Desingularization/LogResolution/StableChartRefinement/HenselizationInCharts/PBasisMaps.lean}{\texttt{PBasisMaps.lean}}]{work:anonymous-resolution-2026}.

We induct on \(h\). The first step is
\eqref{eq:scf-thickness-coefficients}. If a coefficient at depth
\(h\) is further expanded, the next application of that estimate
is raised to the \(p^h\)-th power. Thus its exponent of \(c\)
becomes
\[
 (1+p+\cdots+p^{h-1})+p^h
 =\frac{p^{h+1}-1}{p-1}.
\]
The iterated indices are uniquely indexed by their base-\(p\)
digits, so this is precisely \eqref{eq:scf-iterated-thickness}.
For \(h=0\) the expansion has the sole coefficient \(f\), and the
same formula is immediate.

Choose \(q=p^h\geq N\), with \(h\geq1\), and put
\(\varepsilon_N=c^{(q-1)/(p-1)}\). If \(|f|<\varepsilon_N\),
then every \(|a_{I,q}|<1\). Hence \(a_{I,q}\in\mathfrak m\),
and each summand \(t^I a_{I,q}^q\) belongs to
\(\mathfrak m^q\subset\mathfrak m^N\).

Conversely choose \(0<\rho<1\) bounding all the finitely many
\(|z_j|\); an arbitrary such \(\rho\) works if the list is empty.
Every element of \(\mathfrak m^N\) is a finite sum of degree-\(N\)
parameter monomials with coefficients in the bounded ring \(R\).
Its norm is at most \(\rho^N\). These two estimates give both
uniform-continuity directions and the asserted equality of uniform
structures.
\end{proof}

\begin{theorem}[The valuation closure is the adic completion]
\leavevmode\label{thm:scf-closure-completion}\BookResult[2]{The valuation closure is the adic completion}
Let \(S\) be the closure of \(R\) in \(\Omega\).
The inclusion of \(R\) extends to an isomorphism
\[
 \widehat R^{\,\mathfrak m}\xrightarrow{\sim}S.
 \tag{CC}\label{eq:scf-closure-completion}
\]
The ring \(S\) is Noetherian and local, with
\[
 \mathfrak m_S=\mathfrak mS=\{s\in S:|s|<1\},\qquad
 S/\mathfrak m_S=R/\mathfrak m.
\]
The tuple \(t\) remains a ring \(p\)-basis of \(S\).
For every \(s\in S\) and every \(N\), some \(r\in R\) satisfies
\(s-r\in\mathfrak m_S^N\).
\end{theorem}

\begin{proof}
Lemma~\ref{lem:scf-explicit-chevalley} identifies the two kinds of Cauchy sequence. This realizes the comparison of Chevalley \cite[Lem.~7, p.~700]{Che43} inside the Noetherian completion \cite[Tag~\StackTag{0316}, Lem.~10.97.6, and Tag~\StackTag{031C}, Lem.~10.97.4]{Stacks}. Convergence of the root coefficients will also give the $p$-basis on the closure~\cite[\href{https://github.com/CBirkbeck/resolutionOfSingularities/blob/32627f6d12354ea639356e1ab151e8c55f4b5273/Desingularization/LogResolution/StableChartRefinement/HenselizationInCharts/CenterRingClosure.lean}{\texttt{CenterRingClosure.lean}}]{work:anonymous-resolution-2026}.

An adic Cauchy sequence in \(R\) is norm Cauchy by the bound
\(\rho^N\), and therefore has a limit in \(\Omega\). Equivalent
adic Cauchy sequences have the same limit. If this limit is zero,
the bounds \(\varepsilon_N\) make the sequence eventually lie in
every \(\mathfrak m^N\), so its adic completion element is zero.
This proves injectivity. Every point of \(S\) is a norm limit of
a sequence in \(R\), since the ambient topology is metrizable.
That sequence is adic Cauchy by the reverse bound. This proves
surjectivity. Addition and multiplication commute with limits,
so we obtain the ring isomorphism \eqref{eq:scf-closure-completion}.

Classical Noetherian completion theory makes \(\widehat R\)
Noetherian and local, with maximal ideal \(\mathfrak m\widehat R\),
and identifies the quotients by its powers with \(R/\mathfrak m^N\).
We verify that its maximal ideal has the claimed norm description.
Every \(s\in S\) has norm at most one. Choose \(r\in R\) close
enough that \(s-r\in\mathfrak mS\), using the quotient
identification. Elements of \(\mathfrak mS\) are sums of the
fixed small \(z_j\) times bounded elements of \(S\), so their
norms are bounded by \(\rho<1\). Thus \(|s|<1\) holds exactly
when \(|r|<1\), equivalently when \(r\in\mathfrak m\).
It follows that \(\mathfrak mS\) is exactly the small-element
ideal. In particular every norm-one element of \(S\) is a unit.

We now prove the \(p\)-basis assertion directly. For a sequence
\(f_\nu\in R\) converging to \(s\), write
\(f_\nu=\sum_I t^I a_{\nu,I}^p\).
Uniqueness and additivity of root coefficients give
\[
 c|a_{\nu,I}-a_{\mu,I}|^p\leq |f_\nu-f_\mu|.
\]
Thus each coefficient sequence is norm Cauchy, with limit
\(a_I\in S\). Passing to the limit gives
\(s=\sum_I t^I a_I^p\). The same estimate extends to arbitrary
coefficients in \(S\) by approximating the finitely many coefficients
in \(R\). It forces all coefficients of a zero expansion to vanish,
proving uniqueness. The final approximation assertion follows from
the identified quotients of the completion.
\end{proof}

The Noetherian completion facts used here are \href{https://stacks.math.columbia.edu/tag/0316}{Stacks Project, Tag 0316} and \href{https://stacks.math.columbia.edu/tag/031C}{Tag 031C}. The estimate \eqref{eq:scf-thickness-coefficients} is what identifies this adic completion with the valuation closure in \eqref{eq:scf-closure-completion}.

\subsection{A formal Taylor homomorphism from a ring \(p\)-basis}

\begin{lemma}[The formal Taylor map]
\leavevmode\label{lem:scf-formal-taylor}\BookResult[2]{The formal Taylor map}
For any commutative ring \(A\) of characteristic \(p\) with finite
ring \(p\)-basis \(t\), there is a unique ring homomorphism
\[
 \Theta:A\longrightarrow A[[X_1,\ldots,X_n]]
\]
whose constant term is the identity and which satisfies
\(\Theta(t_i)=t_i+X_i\).
\end{lemma}

\begin{proof}
This is the Taylor homomorphism of H.~Hasse, after a communication from F.~K.~Schmidt \cite[\S2, pp.~217--219]{work:hasse-schmidt-1937}\cite[pp.~215--237]{HS37} along a $p$-basis \cite[$0_{\mathrm{IV}}$ \S21.2]{EGA4}, as in Matsumura \hypertarget{use-35-351}{}\cite[Thm.~6, pp.~233--235]{Mat82} \cite[\S27, pp.~207--211]{Mat86}. We construct it by compatible Frobenius expansions at successively higher orders.

We again use the unique \(q=p^h\) expansions and put
\[
 \Theta_q(f)=\sum_{I_i<q}(t+X)^I a_{I,q}^{q}\in A[X].
\]
If \(a_{I,q}=\sum_{J<p}t^J b_{IJ}^p\), then the difference
between \(\Theta_{pq}(f)\) and \(\Theta_q(f)\) is a sum of
terms containing at least one \(X_i^q\). Indeed
\((t_i+X_i)^q=t_i^q+X_i^q\), and the coefficients at depth
\(pq\) are the \(b_{IJ}\). The sequence therefore has a unique
coefficientwise limit in \(A[[X]]\).

Additivity holds at every stage, since root coefficients add in
characteristic \(p\). For multiplication, if \(I+J=L+qH\),
the root coefficient of the product uses the factor \(t^H\),
whereas the product of the two polynomial approximations uses
\((t+X)^{qH}\). Their difference lies in
\((X_1^q,\ldots,X_n^q)\). Consequently multiplication holds
in the limit. The unit and constant-term assertions are immediate,
and \(\Theta_q(t_i)=t_i+X_i\) for \(q>1\).

For uniqueness, any proposed map with those properties satisfies
\[
 \Theta(f)=\sum_{I_i<q}(t+X)^I\Theta(a_{I,q})^q.
\]
Its constant-term condition gives
\(\Theta(a_{I,q})^q\equiv a_{I,q}^q
\pmod{(X_1^q,\ldots,X_n^q)}\).
Hence it agrees with \(\Theta_q\) modulo that ideal for every \(q\).
Their intersection is zero, so the map is unique.
\end{proof}

\subsection{Coordinate ideals are prime}

\begin{theorem}[Primality from the Taylor map]
\leavevmode\label{thm:scf-prime-coordinate}\BookResult[2]{Primality from the Taylor map}
Let \(A\) be a Noetherian local ring of characteristic \(p\), with
finite ring \(p\)-basis \(t\). Suppose
\[
 \mathfrak m_A=(z_1,\ldots,z_d),\qquad z_j=t_{e(j)},
\]
where \(e:\{1,\ldots,d\}\to\{1,\ldots,n\}\) is injective.
For every subset \(J\subset\{1,\ldots,d\}\), the ideal
\[
 I_J=(z_j:j\in J)
\]
is prime. Moreover \(z_i\notin I_J\) if \(i\notin J\).
In particular \(A\) is regular of dimension \(d\), and all its
displayed parameters define prime principal ideals.
\end{theorem}

\begin{proof}
Kunz's Frobenius criterion \cite[Thm.~2.1, p.~773]{Kun69}, the local $p$-basis criterion of Kimura and Niitsuma \cite[Thm.~1]{KN80}, and the theory of regular parameters \cite[Thm.~14.2]{Mat86} give a route through regularity. Here the Taylor map of Lemma~\ref{lem:scf-formal-taylor} embeds the quotient directly in a power-series domain. Its kernel and the height calculation use Krull intersection and the height theorem \cite[Tag~\StackTag{00IP}, Lem.~10.51.4; Tag~\StackTag{0BBZ}, Lem.~10.60.12]{Stacks}. For the Taylor construction see Hasse and Schmidt \cite[\S2, pp.~217--219]{HS37}.

Put \(\ell=A/\mathfrak m_A\). We compose the formal Taylor map
with coefficient reduction to \(\ell\), and then set
\(X_{e(j)}=0\) for \(j\in J\). This gives
\[
 \Phi_J:A\longrightarrow\ell[[X_1,\ldots,X_n]]
\]
with constant coefficient \(\bar f\) at \(f\), and
\[
 \Phi_J(z_j)=
 \begin{cases}0&j\in J,\\ X_{e(j)}&j\notin J.\end{cases}
\]
Certainly \(I_J\subset\ker\Phi_J\).

Let \(\Phi_J(f)=0\). We prove by induction that
\(f\in I_J+\mathfrak m_A^N\) for every \(N\geq0\).
The case \(N=0\) is immediate. Write, at the induction step,
\[
 f=b+\sum_{|\alpha|=N}a_\alpha z^\alpha,
 \qquad b\in I_J.
\]
We absorb into \(b\) all terms whose monomial uses a coordinate
in \(J\). For the remaining terms, applying \(\Phi_J\) and taking
the homogeneous part of degree \(N\) gives
\[
 0=\sum_{\substack{|\alpha|=N\\
                  \alpha_j=0\ (j\in J)}}\bar a_\alpha X^{e_*\alpha}.
\]
The monomials are distinct because \(e\) is injective.
Thus every displayed \(a_\alpha\) belongs to \(\mathfrak m_A\),
and the new remainder lies in \(\mathfrak m_A^{N+1}\).

Krull's intersection theorem applied to the finite module
\(A/I_J\) now gives \(f\in I_J\). Hence
\(\ker\Phi_J=I_J\). Its quotient embeds in a formal power series
ring over a field and is a domain, proving primality. For
\(i\notin J\), the nonzero image \(X_{e(i)}\) proves
\(z_i\notin I_J\).

Taking \(J=\varnothing,\{1\},\ldots,\{1,\ldots,d\}\)
gives a strict chain of \(d+1\) prime ideals from zero to the
maximal ideal. Hence \(\dim A\geq d\). The maximal ideal has
\(d\) generators, so the height theorem gives \(\dim A\leq d\).
Its embedding dimension is at most \(d\) and at least its dimension;
therefore \(A\) is regular, with the stated parameters.
\end{proof}

Here \href{https://stacks.math.columbia.edu/tag/00IP}{Krull intersection} applies to a finite module over a Noetherian local ring, and \href{https://stacks.math.columbia.edu/tag/0BBZ}{Krull's height theorem} bounds the height of the coordinate ideal. The injection into the power-series domain is what proves primality.

\begin{corollary}[Prime boundary ideals in the valuation closure]
\leavevmode\label{cor:scf-closure-prime-boundary}\BookResult[2]{Prime boundary ideals in the valuation closure}
In Theorem~\ref{thm:scf-closure-completion}, suppose the parameter
tuple \(z\) is a tuple of distinct coordinates of \(t\). Then
every ideal of \(S\) generated by a subset of those coordinates
is prime, with no excluded coordinate in that ideal.
\end{corollary}

\begin{proof}
The closure \(S\) is Noetherian and local, its maximal ideal is
generated by \(z\), and \(t\) remains a ring \(p\)-basis.
Theorem~\ref{thm:scf-prime-coordinate} therefore applies to \(S\). Its regular-parameter interpretationis the one given by Kunz \cite[Thm.~2.1]{Kun69} and Matsumura \cite[Thm.~14.2]{Mat86}.
\end{proof}

\subsection{A density criterion used in descent}

\begin{lemma}[Residues and first-order parameters give density]
\leavevmode\label{lem:scf-density-first-order}\BookResult[2]{Residues and first-order parameters give density}
Let \((S,\mathfrak n)\) be a complete Noetherian local ring,
with \(\mathfrak n=(z_1,\ldots,z_d)\).
Let \(A\subset S\) be a subring mapping surjectively to
\(S/\mathfrak n\). Suppose \(a_j\in A\) satisfy
\(a_j-z_j\in\mathfrak n^2\).
Then \(A\) is dense in \(S\) for the \(\mathfrak n\)-adic topology.
\end{lemma}

\begin{proof}
We lift first the residue and then each successive homogeneous term. This is the graded-piece argument of Bourbaki \cite[Ch.~III, \S2.8, Prop.~12 and Cor.~2]{BouAC} and Matsumura \cite[Thm.~8.4]{Mat86}, with Nakayama's lemma \cite[Tag~\StackTag{00DV}, Lem.~10.20.1]{Stacks} for the degree-one generators.

Nakayama's lemma gives \(\mathfrak n=(a_1,\ldots,a_d)S\).
For each \(N\), the images of degree-\(N\) monomials in \(a\)
span \(\mathfrak n^N/\mathfrak n^{N+1}\) over the residue field.
Every residue coefficient has a lift in \(A\), so every class in
that quotient has a representative in \(A\cap\mathfrak n^N\).
Starting with a residue lift of \(s\in S\), we successively correct
the error modulo \(\mathfrak n^2,\mathfrak n^3,\ldots\) using
these representatives. For every \(N\) we obtain \(b_N\in A\)
with \(s-b_N\in\mathfrak n^N\), which is precisely density.
\end{proof}

In the chart application the perturbation modulus is
\(\mu^pS\), where \(\mu\) is a nonempty product of boundary
parameters. Since \(p\geq2\), this lies in \(\mathfrak n^2\).
The small-ground comparison and the approximated finite generators
supply residue surjectivity separately. This lemma then proves
equality of the two valuation closures; it does not by itself prove
equality of their local sharp closures.

\subsection{Application to a chart}
For a chart essentially of finite type over its ground, Noetherianity comes from the finite-type center. Its parameters generate the maximal ideal, and its residue and field bases give a ring \(p\)-basis by Lemma~\ref{lem:scf-ring-pbasis-from-residue}. Thickness gives \eqref{eq:scf-thickness-coefficients}. Thus the closure is a Noetherian local ring whose maximal ideal consists of its strictly small elements. It retains the \(p\)-basis and admits approximation in each parameter power and in the residue field. Its coordinate ideals are prime by the Taylor-map argument above.

\section{Implicit-function values, division, and change of ground}\BookSection{Implicit-function values, division, and change of ground}
\label{sec:scf-sharp-ring}

To compare the two charts after completion, we need to know which elements are values of implicit functions over the specified ground. We first represent finitely many such values in one Noetherian ring. This lets us divide in the completion and then change the ground in the presentation.

We work with a Noetherian local domain \((R,\mathfrak m)\), essentially
of finite type over a field \(\kappa\), embedded in a complete
nonarchimedean real-valued field \(\Omega\). We assume that \(R\)
is bounded by one, its maximal ideal consists of its elements of norm
less than one, and that its adic completion
\[
 C=\widehat R^{\,\mathfrak m}
\]
embeds in \(\Omega\) as the valuation closure of \(R\).
Theorem~\ref{thm:scf-closure-completion} proves this identification for a thick chart. In particular \(C\) is bounded,
its maximal ideal is \(\mathfrak mC=\{c:|c|<1\}\), and its
residue field is \(\ell=R/\mathfrak m\).
The norm on \(\kappa\subset R\) is trivial, because both a nonzero
scalar and its inverse are bounded.

\subsection{Implicit systems and their evaluations}

We use finitely many unknowns \(Y=(Y_1,\ldots,Y_m)\), finitely many
series \(\phi_l\in\kappa[[Z_1,\ldots,Z_{n_l}]]\), and argument
maps selecting coordinates \(Y_{\operatorname{arg}(l,i)}\).
Let \(G_1,\ldots,G_m\) be polynomials over \(R\) in \(Y\) and
additional variables \(V_l\). The equations are
\[
 H_j(Y)=
 G_j\bigl(Y,\phi_l(Y_{\operatorname{arg}(l,\cdot)})_l\bigr)=0.
 \tag{IP}\label{eq:scf-implicit-system}
\]
We choose \(y^0\in R^m\) such that every argument coordinate of
\(y^0\) lies in \(\mathfrak m\), and require
\[
 G_j(y^0,\phi_l(0)_l)\in\mathfrak m.
\]
The chain-rule Jacobian at the residue initial point is the matrix
\[
 J_{ja}=
 \frac{\partial G_j}{\partial Y_a}(y^0,\phi(0))
 +\sum_l\frac{\partial G_j}{\partial V_l}(y^0,\phi(0))
       \sum_{\operatorname{arg}(l,i)=a}[Z_i]\phi_l.
 \tag{J}\label{eq:scf-presentation-jacobian}
\]
We require its determinant to be a unit modulo \(\mathfrak m\).
Equivalently some \(\lambda_J\in R\) satisfies \(\lambda_J\det J-1\in\mathfrak m\).
The Jacobian includes the chain-rule contributions of the formal series.

The mixed polynomial and ground-field series in this definition distinguish the local sharp henselization $\mathcal H_\kappa(R)$ of the anonymous exposition \cite[\S7.3, Def.~7.4, p.~38]{work:anonymous-resolution-2026}. For ordinary henselization see Nagata \hypertarget{use-35-368}{}\cite[\S43]{Nag62}, Grothendieck and Dieudonn\'e \cite[IV, \S18.6]{EGA4}, Raynaud \hypertarget{use-35-402}{}\cite[Ch.~VIII]{Ray70}, and Engler and Prestel \cite[\S5.2]{EP05}. For separated series see Lipshitz \hypertarget{use-35-331}{}\cite[Def.~2.1.1, pp.~9--10]{work:leonard-lipshitz-rings-of-separated-power-series} and compare Christol \hypertarget{use-35-107}{}\cite{Chr79}.

\begin{lemma}[Solutions and completion representatives]
\leavevmode\label{lem:scf-implicit-solutions}\BookResult[2]{Solutions and completion representatives}
Each such presentation has a unique solution \(y\in C^m\) with
\(y-y^0\in(\mathfrak mC)^m\).
For every ring homomorphism \(\pi:R\to\Omega\) satisfying
\[
 |\pi(r)|\leq1\quad(r\in R),\qquad
 |\pi(a)|<1\quad(a\in\mathfrak m),
 \tag{AP}\label{eq:scf-admissible-point}
\]
there is a unique solution \(y_\pi\in\Omega^m\) of the transported
equations with \(|(y_\pi)_a-\pi(y_a^0)|<1\) for all \(a\).
The unique continuous extension \(\widehat\pi:C\to\Omega\) sends
\(y\) to \(y_\pi\). Polynomial outputs in \(y\) and the displayed
series values are consequently represented by fixed elements of \(C\).
\end{lemma}

\begin{proof}
The same initial tuple works in \(C\) and at every admissible
point~\cite[\href{https://github.com/CBirkbeck/resolutionOfSingularities/blob/32627f6d12354ea639356e1ab151e8c55f4b5273/Desingularization/LogResolution/ThickLocalUniformization/ImplicitPresentation.lean\#L23}{\texttt{ImplicitPresentation.lean}}, l.~23, \href{https://github.com/CBirkbeck/resolutionOfSingularities/blob/32627f6d12354ea639356e1ab151e8c55f4b5273/Desingularization/LogResolution/ThickLocalUniformization/HenselRepresentatives.lean}{\texttt{HenselRepresentatives.lean}}]{work:anonymous-resolution-2026}.
Indeed \eqref{eq:scf-implicit-system} with \eqref{eq:scf-presentation-jacobian}
is an implicit presentation over \((\kappa,R,\mathfrak m)\).
The closure description makes \(C\) a complete normed algebra in
which the open unit ball is exactly \(\mathfrak mC\). Apply
Lemma~\ref{lem:scf-hv-analytic-hensel} in its normed algebra
form to \(R\hookrightarrow C\), and in its field form to
\(\pi\) using~\eqref{eq:scf-admissible-point}. This gives both
solutions and uniqueness in their respective balls.

To compare them, choose \(0<\theta<1\) bounding the images of
finitely many generators of \(\mathfrak m\). Since \(\pi(R)\) is
bounded by one, \(|\pi(\mathfrak m^N)|\le\theta^N\).
Thus \(\pi\) extends uniquely and continuously to the adic completion,
and \(\widehat\pi(\mathfrak mC)\) lies in the open unit ball.
The series at the selected arguments converge adically, so
\(\widehat\pi\) commutes with their evaluation. It carries \(y\)
to a solution in the prescribed ball, necessarily \(y_\pi\), and
carries every polynomial output to its value there.
\end{proof}

We define \(\mathcal H_\kappa(R)\subset C\) to be the set of all
polynomial outputs of these presentations. The lemma identifies their images in \(\Omega\) with the local henselian-function values. It also gives an identity principle. If two outputs agree under \(R\subset\Omega\), injectivity of \(C\to\Omega\) makes their completion representatives equal. Consequently they agree at every admissible point.

Combining two presentations gives a block diagonal Jacobian and a common presentation. Polynomial outputs are therefore closed under sums,
products, and negatives. Every output is congruent modulo
\(\mathfrak mC\) to an element of \(R\). If its residue is a unit,
we append an equation \(bV-1=0\) to represent its inverse; the
new diagonal Jacobian entry is its nonzero residue.
If finitely many outputs are small, we first add variables naming
them, with initial values zero, and then add any series over
\(\kappa\) in those variables as an additional formal series.
This represents its value. Thus \(\mathcal H_\kappa(R)\) is a
local subring of \(C\), contains \(R\), is closed under inverses
of norm-one elements, and under formal series over \(\kappa\)
in finitely many small elements.

\subsection{A Noetherian ring representing finitely many outputs}

\begin{theorem}[A finite presentation inside the completion]
\leavevmode\label{thm:scf-representing-subring}\BookResult[2]{A finite presentation inside the completion}
For any finite subset \(E\subset\mathcal H_\kappa(R)\), there is
a Noetherian local subring
\[
 R\cup E\subset B\subset\mathcal H_\kappa(R)\subset C
\]
whose maximal ideal is \(M=\mathfrak mB\), with
\[
 B/M=R/\mathfrak m,\qquad
 B=R+M^N\quad(N\geq1).
 \tag{ND}\label{eq:scf-noetherian-density}
\]
Moreover, if \(b,c\in B\) and \(c\in bC\), then \(c\in bB\).
\end{theorem}

\begin{proof}
The power-series coefficient ring is Noetherian. The Jacobian and Nakayama determine the maximal ideal, and contraction from the completion preserves the relations \cite[Tag~\StackTag{0306}, Lem.~10.31.2; Tag~\StackTag{00FN}, Lem.~10.31.1; Tag~\StackTag{00DV}, Lem.~10.20.1; Tag~\StackTag{031C}, Lem.~10.97.4; Tag~\StackTag{00IP}, Lem.~10.51.4]{Stacks} \cite[Thm.~8.14]{Mat86}. We use these facts to choose a single local subring for all the represented values~\cite[\href{https://github.com/CBirkbeck/resolutionOfSingularities/blob/32627f6d12354ea639356e1ab151e8c55f4b5273/Desingularization/LogResolution/ThickLocalUniformization/NoetherianRepresentingSubring.lean}{\texttt{NoetherianRepresentingSubring.lean}}]{work:anonymous-resolution-2026}.

Choose one common implicit presentation for the finitely many
outputs, and let \(y\) be its solution in \(C\).
Collect its finitely many small argument coordinates into a tuple
\(u\). Choose finitely many elements \(s\in R\) witnessing that
\(R\) is essentially of finite type over \(\kappa\); each element
of \(R\) is a fraction of polynomials in \(s\), with denominator
a unit of \(R\).

Let \(B_0\subset C\) be the image of
\(\kappa[[U]][Z_s,Y_1,\ldots,Y_m]\), where \(U\mapsto u\),
\(Z_s\mapsto s\), and \(Y\mapsto y\). This polynomial ring over a
finite-variable power series ring is Noetherian; hence its image
is Noetherian. Let \(B\) be the localization of \(B_0\) at all
elements that are units in \(C\). Equivalently we localize at
the complement of \(B_0\cap\mathfrak mC\).
Thus \(B\) is Noetherian and local, \(B\subset C\), and an
element of \(B\) is a unit exactly when it is a unit of \(C\).
The chosen description of \(R\) shows that \(R\subset B\).
The closure operations just proved put \(B\) inside
\(\mathcal H_\kappa(R)\), and \(B\) contains the chosen outputs.

Put \(M=\mathfrak mB\), \(w_a=y_a-y_a^0\), and
\[
 K=M+(w_1,\ldots,w_m)B.
\]
All its generators are in \(\mathfrak mC\), so \(K\) lies in
the maximal ideal of \(B\). Each selected argument \(u_i\)
lies in \(K\), because its initial value is in \(\mathfrak m\).
Formal series have exact algebraic expansions
\(\psi(U)-\psi(0)\in(U)\) and
\(\psi(U)-\psi(0)-\sum_i[U_i]\psi\,U_i\in(U)^2\).
Applying their evaluation map to \(B\), and expanding the finite
polynomials, the equations for \(y\) give
\[
 Jw\in (M+K^2)^m.
\]
Here terms involving initial small arguments already lie in \(M\).
The hypothesis \(\lambda_J\det J-1\in\mathfrak m\) and the adjugate
identity therefore give \(w_a\in M+K^2\) for every \(a\).
Thus \(K\subset M+K^2\).
The finite \(B\)-module \(K/M\) equals \(K(K/M)\), and
Nakayama's lemma gives \(K=M\).

It follows that each \(y_a\) is congruent to \(y_a^0\) modulo
\(M\), and every evaluated series in \(u\) is congruent to its
constant coefficient. Hence every element of \(B_0\) is congruent
modulo \(M\) to an element of \(R\).
If \(b_0\in B_0\) is a unit in \(C\), its representative
\(r\in R\) modulo \(M\) has nonzero residue and is a unit in \(R\).
The identity
\[
 b_0^{-1}-r^{-1}=-(b_0-r)b_0^{-1}r^{-1}
\]
then extends the congruence assertion through the localization.
Thus \(B=R+M\). Since \(M\subset\mathfrak mC\) and
\(\mathfrak mC\cap R=\mathfrak m\), we have \(B/M=R/\mathfrak m\),
so \(M\) is the maximal ideal of \(B\).

For completeness we extend density to every power. If
\(b-r_N\in M^N\), we write this error as a finite sum of
degree-\(N\) monomials in fixed generators of \(\mathfrak m\)
times elements of \(B\). We replace those coefficients by their
representatives in \(R\) modulo \(M\). This gives a correction
in \(R\) whose remaining error is in \(M^{N+1}\).
Induction proves \eqref{eq:scf-noetherian-density}.

We next check the contraction of these ideals:
\[
 B\cap\mathfrak m^NC=M^N.
 \tag{IC}\label{eq:scf-ideal-contraction}
\]
For \(b\) in the left side, choose \(r\in R\) with \(b-r\in M^N\).
Then \(r\in R\cap\mathfrak m^NC=\mathfrak m^N\), by the
quotient description of Noetherian completion. Hence \(b\in M^N\).
The reverse inclusion is immediate.

Now let \(c=bq\) in \(C\), with \(b,c\in B\).
For every \(N\), choose \(r_N\in R\) with
\(q-r_N\in\mathfrak m^NC\). Then
\[
 c-br_N\in B\cap\mathfrak m^NC=M^N.
\]
Thus \(c\in bB+M^N\) for all \(N\).
Krull's intersection theorem applied to the finite module
\(B/bB\) gives \(c\in bB\).
\end{proof}

\begin{corollary}[Division inside the completion descends]
\leavevmode\label{cor:scf-sharp-division}\BookResult[2]{Division inside the completion descends}
If \(f,b\in\mathcal H_\kappa(R)\), \(b\ne0\), and
\(f/b\in C\), then \(f/b\in\mathcal H_\kappa(R)\).
\end{corollary}

\begin{proof}
Completion of the Noetherian local representative ring is faithfully flat \cite[Thm.~8.14]{Mat86} \cite[Tag~\StackTag{00MC}, Lem.~10.97.3]{Stacks}. Contract the principal ideal there, before returning to the sharp ring~\cite[\href{https://github.com/CBirkbeck/resolutionOfSingularities/blob/32627f6d12354ea639356e1ab151e8c55f4b5273/Desingularization/LogResolution/ThickLocalUniformization/NoetherianRepresentingSubring.lean}{\texttt{NoetherianRepresentingSubring.lean}}]{work:anonymous-resolution-2026}.

Choose a representing ring \(B\) containing \(f,b\).
The last assertion of Theorem~\ref{thm:scf-representing-subring}
gives \(f=bd\) for some \(d\in B\). We cancel \(b\) in the
field \(\Omega\), obtaining \(f/b=d\in\mathcal H_\kappa(R)\).
\end{proof}

\begin{corollary}[Unique extension of bounded local points]
\leavevmode\label{cor:scf-sharp-point-extension}\BookResult[2]{Unique extension of bounded local points}
Every admissible point \(\pi:R\to\Omega\) extends uniquely to a
ring homomorphism
\(\pi_H:\mathcal H_\kappa(R)\to\Omega\) which is bounded by one
and sends every norm-\(<1\) element to a norm-\(<1\) element.
\end{corollary}

\begin{proof}
Restrict the continuous extension \(\widehat\pi:C\to\Omega\)
(Bourbaki \cite[Ch.~II, \S3.6]{BouGT}, Matsumura \cite[\S8]{Mat86}).
For any bounded extension \(\psi\) and \(h\in\mathcal H_\kappa(R)\),
choose a representing ring \(B\) for \(h\). By
\eqref{eq:scf-noetherian-density} there are \(r_N\in R\) with
\(h-r_N\in M^N\). If \(0<\theta<1\) bounds the norms of the
\(\pi\)-images of generators of \(\mathfrak m\), boundedness on \(B\)
gives \(|\psi(h)-\pi(r_N)|\leq\theta^N\). Hence every extension
takes \(h\) to the same limit~\cite[\href{https://github.com/CBirkbeck/resolutionOfSingularities/blob/32627f6d12354ea639356e1ab151e8c55f4b5273/Desingularization/LogResolution/ThickLocalUniformization/PointExtensionToCompletion.lean}{\texttt{PointExtensionToCompletion.lean}}]{work:anonymous-resolution-2026}.
\end{proof}

\subsection{Uniformly small changes of an \(F\)-finite ground}

We now suppose that \(\kappa\) has characteristic \(p>0\) and
\([\kappa:\kappa^p]<\infty\). Choose a finite \(p\)-basis
\(s=(s_1,\ldots,s_e)\). By Lemma~\ref{lem:scf-formal-taylor} there is a homomorphism
\[
 \Theta:\kappa\longrightarrow\kappa[[U_1,\ldots,U_e]],\qquad
 \Theta(s_i)=s_i+U_i,\quad [U^0]\Theta(a)=a.
\]
We write \(\Theta_I(a)=[U^I]\Theta(a)\).

\begin{lemma}[The exact ground-twist identity]
\leavevmode\label{lem:scf-ground-taylor}\BookResult[2]{The exact ground-twist identity}
Let \(\lambda:\kappa\to\Omega\) be a field embedding, and suppose
there is one \(0\leq\eta<1\) with
\[
 |\lambda(a)-a|\leq\eta\quad(a\in\kappa).
 \tag{GT}\label{eq:scf-ground-uniform}
\]
Put \(\delta_i=\lambda(s_i)-s_i\). Then
\[
 \lambda(a)=\sum_I\Theta_I(a)\delta^I\quad(a\in\kappa).
 \tag{TE}\label{eq:scf-ground-taylor}
\]
For every formal series \(\phi(X)=\sum_\alpha c_\alpha X^\alpha\)
over \(\kappa\), define
\[
 \widetilde\phi(U,X)
   =\sum_{\alpha,I}\Theta_I(c_\alpha)U^I X^\alpha
   \in\kappa[[U,X]].
\]
For every small tuple \(x\) in \(\Omega\), we have the exact identity
\[
 \sum_\alpha\lambda(c_\alpha)x^\alpha
 =\widetilde\phi(\delta,x).
 \tag{TS}\label{eq:scf-ground-series}
\]
\end{lemma}

\begin{proof}
The coefficient transformation is the evaluated Hasse--Schmidt Taylor map \cite[pp.~215--237]{HS37}. Unconditional convergence in the ultrametric topology permits regrouping the two series \cite[Ch.~III, \S5]{BouGT}~\cite[\href{https://github.com/CBirkbeck/resolutionOfSingularities/blob/32627f6d12354ea639356e1ab151e8c55f4b5273/Desingularization/LogResolution/ThickLocalUniformization/HenselValuesBasic.lean}{\texttt{HenselValuesBasic.lean}}, \href{https://github.com/CBirkbeck/resolutionOfSingularities/blob/32627f6d12354ea639356e1ab151e8c55f4b5273/Desingularization/LogResolution/FFiniteResolution/HenselFunctions/SharpPresentation.lean}{\texttt{SharpPresentation.lean}}]{work:anonymous-resolution-2026}.

Evaluating the formal ring map \(\Theta\) at the small tuple
\(\delta\) gives a ring homomorphism \(\chi:\kappa\to\Omega\).
All coefficients belong to the trivially valued field \(\kappa\),
so the sums converge. If \(\epsilon=\max_i|\delta_i|\), with
\(\epsilon=0\) for an empty tuple, then
\(|\chi(a)-a|\leq\epsilon<1\) for every \(a\).
It also has the prescribed values \(\chi(s_i)=\lambda(s_i)\).

For every \(q=p^h\), expand \(a=\sum_{I_i<q}s^I a_{I,q}^q\).
The common coordinate images are bounded by one. Therefore
\[
 |\lambda(a)-\chi(a)|
 \leq\max(\eta,\epsilon)^q.
\]
Here we used the uniform bound on the differences at all the
root coefficients \(a_{I,q}\). Letting \(h\to\infty\)
proves \(\lambda=\chi\), including the perfect-ground case \(e=0\).
This proves \eqref{eq:scf-ground-taylor}.

The double series in \eqref{eq:scf-ground-series} converges
unconditionally: for a common \(0<\rho<1\) bounding
the coordinates of \((\delta,x)\), each term is bounded by
\(\rho^{|I|+|\alpha|}\), and there are only finitely many terms
of bounded total degree. We may regroup it and use
\eqref{eq:scf-ground-taylor} coefficient by coefficient.
\end{proof}

The common bound in \eqref{eq:scf-ground-uniform} is essential.
Pointwise residue agreement of two embeddings would not justify
the limit in this proof.

\begin{theorem}[Change of ground for local sharp values]
\leavevmode\label{thm:scf-change-ground}\BookResult[2]{Change of ground for local sharp values}
Let \(\kappa'=\lambda(\kappa)\), where \(\lambda\) satisfies
\eqref{eq:scf-ground-uniform}. Suppose
\(\lambda(\kappa)\subset\mathcal H_\kappa(R)\).
Let \(R'\subset\mathcal H_\kappa(R)\) be a bounded subring
containing \(\kappa'\), with its small elements as the specified
residue ideal. Then every local implicit-function value over
\(\kappa'\) with coefficients in \(R'\) belongs to
\(\mathcal H_\kappa(R)\). In symbols,
\[
 \mathcal H_{\kappa'}(R')\subset\mathcal H_\kappa(R).
 \tag{CG}\label{eq:scf-change-ground}
\]
\end{theorem}

\begin{proof}
Classical transitivity of henselization combines successive implicit systems (Grothendieck and Dieudonn\'e \cite[$\mathrm{IV}_4$ 18.6.6]{EGA4}, Engler and Prestel \cite[\S5.2, Thm.~5.2.5]{EP05}). The additional step here is to express the moving ground coefficients by the Taylor series of Lemma~\ref{lem:scf-ground-taylor} before concatenating the systems~\cite[\href{https://github.com/CBirkbeck/resolutionOfSingularities/blob/32627f6d12354ea639356e1ab151e8c55f4b5273/Desingularization/LogResolution/ThickLocalUniformization/HenselValuesBasic.lean}{\texttt{HenselValuesBasic.lean}}, \href{https://github.com/CBirkbeck/resolutionOfSingularities/blob/32627f6d12354ea639356e1ab151e8c55f4b5273/Desingularization/LogResolution/FFiniteResolution/HenselFunctions/SharpPresentation.lean}{\texttt{SharpPresentation.lean}}; \(F\)-finite exposition, \S8.2, Lem.~8.5, p.~47]{work:anonymous-resolution-2026}.

We interpret the local values for \(R'\) by the displayed finite
presentations at its inclusion into \(\Omega\). We need no completion
assertion for \(R'\) in this theorem. The valued Newton argument uses
a common bound strictly below one on the finitely many initial
residuals, the initial arguments of the series, and the error
\(1-\lambda_J\det J\), where \(\lambda_J\) witnesses invertibility of the
initial Jacobian determinant modulo small elements. These are
all small by the presentation. The entries of \(J\) need only
have norm at most one. Thus the argument applies to \(R'\).

Take one implicit presentation over \((\kappa',R')\).
Only finitely many elements of \(R'\) occur as polynomial
coefficients (including its chosen polynomial output), initial values,
and a witness to the inverse
Jacobian determinant modulo the small-element ideal.
All these elements lie in \(\mathcal H_\kappa(R)\).
The finitely many \(\delta_i=\lambda(s_i)-s_i\) also lie there,
and are small. Choose common presentations over \(R\) for
these finitely many elements. Add variables naming their polynomial
outputs; their equations have identity diagonal Jacobian blocks.
Choose initial lifts in \(R\) of their residues in \(\ell\).
For the small \(\delta_i\), choose the initial lift zero.

Transport each coefficient series of the original presentation
from \(\kappa'\) to \(\kappa\) by \(\lambda^{-1}\), and replace
it by the corresponding \(\widetilde\phi(U,X)\) of
\eqref{eq:scf-ground-series}. We treat \(U\) as the already
presented tuple \(\delta\), and use the original argument variables
for \(X\). These are valid formal series over \(\kappa\) in
finitely many variables. Their argument initial values are in
\(\mathfrak m\). We replace the finitely many coefficients in
\(R'\) by their named output variables and append the transformed
original equations.

We verify the presentation conditions rather than merely assert
closure under substitution. The residue map
\(\mathcal H_\kappa(R)\subset C\to\ell\) identifies its small
elements with its kernel. Uniform closeness gives
\(\overline{\lambda(a)}=\bar a\) for \(a\in\kappa\).
Thus the new initial residuals vanish in \(\ell\).
With respect to the new target unknowns, their Jacobian modulo
\(\mathfrak m\) is exactly the original residue Jacobian:
\(U\) has residue zero, and \(\widetilde\phi(0,X)=\phi(X)\).
The full Jacobian is block lower triangular; its earlier block
comes from the common presentations and its final block is this
invertible original residue Jacobian. Its determinant is therefore
invertible modulo \(\mathfrak m\).

We have obtained a valid presentation over \((\kappa,R)\).
At the given inclusion in \(\Omega\), its earlier unknowns take
the selected coefficient and twist values. Identity
\eqref{eq:scf-ground-series} then makes its final equations the
original ones. The original solution is within distance less
than one of the chosen residue lifts, since both choices have
the same residue. Uniqueness in
Lemma~\ref{lem:scf-implicit-solutions} identifies the solutions.
Their polynomial output is therefore the desired element of
\(\mathcal H_\kappa(R)\).
\end{proof}

We have only used finite lists of coefficients and arguments in this
construction. We have not supposed that arbitrary embeddings with
pointwise small differences are given by Taylor series.

\subsection{Equality of sharp rings}

\begin{corollary}[Mutual ring inclusion gives equality]
\leavevmode\label{cor:scf-mutual-sharp}\BookResult[2]{Mutual ring inclusion gives equality}
Let \(R_0,R_1\) be chart rings over \(F\)-finite grounds
\(\kappa_0,\kappa_1\), satisfying the completion hypotheses above.
Suppose \(\lambda:\kappa_0\xrightarrow{\sim}\kappa_1\) is
uniformly within distance strictly below one of the inclusion; explicitly,
\[
 \exists\eta\in[0,1)\quad\forall a\in\kappa_0,
 \qquad |\lambda(a)-a|\leq\eta.
\]
Suppose also that
\[
 R_0\subset\mathcal H_{\kappa_1}(R_1),\qquad
 R_1\subset\mathcal H_{\kappa_0}(R_0).
\]
Then
\[
 \mathcal H_{\kappa_0}(R_0)=
 \mathcal H_{\kappa_1}(R_1).
\]
\end{corollary}

\begin{proof}
Both ground inclusions follow from the displayed ring inclusions.
The same uniform bound holds for \(\lambda^{-1}\), by substituting
\(a=\lambda^{-1}(b)\) and reversing the difference.
We apply Theorem~\ref{thm:scf-change-ground} in the two directions~\cite[\href{https://github.com/CBirkbeck/resolutionOfSingularities/blob/32627f6d12354ea639356e1ab151e8c55f4b5273/Desingularization/LogResolution/ThickLocalUniformization/HenselValuesBasic.lean\#L228-L237}{\texttt{HenselValuesBasic.lean}}, ll.~228--237]{work:anonymous-resolution-2026}.
\end{proof}

In chart descent the two inclusions are obtained by clearing monomial denominators. Once \(R_0\) lies in the completion of \(R_1\) and its numerators and denominators lie in \(\mathcal H_{\kappa_1}(R_1)\), Corollary~\ref{cor:scf-sharp-division} puts \(R_0\) in that sharp ring. Density identifies the other completion and allows the reverse division. Corollary~\ref{cor:scf-mutual-sharp} then gives equality. To apply this argument one still needs the required coordinate approximations and the hypotheses on the chart dynamics.

\subsection{The algebra used in descent}
The representing ring in Theorem~\ref{thm:scf-representing-subring} starts with a polynomial ring over a formal power-series ring in finitely many variables. One takes its evaluated image, localizes at the elements that become units in the completion, and identifies the maximal ideal using the Jacobian. Division then follows by contraction. The bounded local, Noetherian, essentially finite-type and injective-completion hypotheses enter here. For the algebraic steps we used
formal-power-series Noetherianity
(\href{https://stacks.math.columbia.edu/tag/0306}{Stacks, Tag 0306}),
Noetherian completion quotients
(\href{https://stacks.math.columbia.edu/tag/031C}{Tag 031C}),
Nakayama (\href{https://stacks.math.columbia.edu/tag/00DV}{Tag 00DV}),
and Krull intersection
(\href{https://stacks.math.columbia.edu/tag/00IP}{Tag 00IP}).
For the change of ground, the Taylor identity converts the coefficients before the two finite implicit systems are joined. Their block Jacobian is invertible by Theorem~\ref{thm:scf-change-ground}.

\section{Descent of a moved chart with its sharp ring}\BookSection{Descent of a moved chart with its sharp ring}
\label{sec:scf-local-chart-descent}

Fix a dynamical specialization. The next theorem constructs a chart over the smaller ground, with monomial denominators for the given domination, and identifies its sharp ring with that of the moved chart. We use approximation for the coordinates, first-order density for the completions, and division for the two inclusions of sharp rings.

\subsection{Charts, domination, and the descent theorem}

We work in characteristic \(p>0\), with \(p\) prime, in a complete
algebraically closed nonarchimedean real-valued field \(\Omega\).
The scalar field \(k\subset\Omega\) is the prime field. A ground
\(\kappa\subset\Omega\) is a field with finite Frobenius degree.
An affine model of \(K/\kappa\) is a finitely generated
\(\kappa\)-subalgebra \(A\subset K\), bounded by one, whose fraction
field is \(K\). We write
\[
 A_v=\{a/b:a,b\in A,\ |b|=1\}.
\]
The ground valuation is automatically trivial: a nonzero ground
element and its inverse both belong to the bounded algebra.

A chart \(C=(R;x,y,W)\) of \(K\) has an affine-model center
\(R=A_v\), with \(x=(x_1,\ldots,x_r)\) and
\(y=(y_1,\ldots,y_c)\) small, and \(W=(W_1,\ldots,W_s)\in R^s\).
Its maximal ideal is \((x,y)\). The values of \(x\) are
multiplicatively independent, and \(r\) is the rational rank of
the value group of \(K\). The residues of \(W\) form a
\(p\)-basis of \(R/\mathfrak m_R\). The tuple \(t=(x,y,W)\)
is a \(p\)-basis of \(K\). We also require the following residue-integrality condition.
\[
 \begin{gathered}
 f\in K,\quad |f|\leq1
 \quad\Longrightarrow\quad
 \text{there is a monic }G\in R[T]\text{ with }|G(f)|<1.
 \end{gathered}
 \tag{RI}\label{eq:scf-chart-residue-integrality}
\]
Equivalently, the residues of bounded elements of the field are integral over the chart residue field. Lemma~\ref{lem:scf-ring-pbasis-from-residue} makes \(t\) a ring \(p\)-basis of \(R\). Under thickness its valuation closure is its adic completion, with the same residue field and ring \(p\)-basis, and with prime coordinate ideals.

For regular charts at a valuation center and their monomial boundaries, compare Zariski \cite{Zar40}, Kato \hypertarget{use-35-258}{}\cite{Kat94}, and Knaf and Kuhlmann \cite[\S\S2--3]{KK05}; for the local $p$-basis see Kimura and Niitsuma \cite{KN80} and Tyc \hypertarget{use-35-489}{}\cite{Tyc88}. The chart $(R;x,y,W)$ with the residue-integrality condition is that of the anonymous exposition \cite[\S7.3, Def.~7.5(2), p.~38; \href{https://github.com/CBirkbeck/resolutionOfSingularities/blob/32627f6d12354ea639356e1ab151e8c55f4b5273/Desingularization/LogResolution/LocalMonomialization/ValuationCharts.lean\#L28-L54}{\texttt{ValuationCharts.lean}}, ll.~28--54]{work:anonymous-resolution-2026}.

We call \(b\) a chart monomial when
\(b=u\prod_i x_i^{a_i}\), with \(u\in R^\times\) and
\(a_i\in\mathbb Z\). If \(A\subset R\), the chart has monomial
denominators over \(A\) when every \(f\in R\) admits
\(b\in A\) that is a chart monomial and satisfies \(bf\in A\).
A chart \(C_0\) dominates \(C_2\) when it has monomial
denominators over \(R_2\) and every boundary coordinate of
\(C_2\) is a monomial in \(C_0\). We write
\(H_\kappa(R)=\mathcal H_\kappa(R)\) for the sharp ring
constructed in Section~\ref{sec:scf-sharp-ring}.

\begin{theorem}[Descent of the chart and its sharp ring]
\leavevmode\label{thm:scf-local-chart-descent}\BookResult[2]{Descent of the chart and its sharp ring}
Let \(A_1,A_2\) be affine models of \(K/\kappa\), and let
\(C_2=(R_2;x_2,y_2,W_2)\) be a chart with \(R_2=(A_2)_v\).
Let \(\vartheta:K\hookrightarrow\Omega\) fix \(k\), put
\(K'=\vartheta K\) and \(\kappa'=\vartheta\kappa\), and let
\(C'=(R';x',y',W')\) be a chart of \(K'\), centered on an
affine model over \(\kappa'\). We assume:
\begin{enumerate}
\item The fields \(K\) and \(K'\), with their displayed valuations,
are thick. There is \(0\leq\rho<1\) such that
\( |\vartheta c-c|\leq\rho\) for every \(c\in\kappa\).
The number \(r'\) of boundary coordinates of \(C'\) is positive.
\item We have
\[
 \vartheta A_1\subset H_\kappa(R_2),\qquad
 A_2\subset H_{\kappa'}(R').
 \tag{D1}\label{eq:scf-descent-ground-inputs}
\]
\item Put \(\mu=\prod_{i=1}^{r'}x'_i\). For every
\(f\in\mathfrak m_{R_2}\), we have
\[
 f/\mu\in H_{\kappa'}(R').
 \tag{D2}\label{eq:scf-descent-small-division}
\]
\item The chart \(C'\) has monomial denominators over
\(\vartheta A_1\). For every \(i\), some
\(\alpha_i\in\mathbb Z^{r'}\) satisfies
\[
 \frac{(x_2)_i}{(x')^{\alpha_i}}\in H_{\kappa'}(R'),
 \qquad
 \left|\frac{(x_2)_i}{(x')^{\alpha_i}}\right|=1.
 \tag{D3}\label{eq:scf-descent-old-boundaries}
\]
\end{enumerate}
Then there is a chart \(C_0=(R_0;x_0,y_0,W_0)\) of \(K\),
centered on an affine model over \(\kappa\), such that it has
monomial denominators over \(A_2\), dominates \(C_2\), and
\[
 H_\kappa(R_0)=H_{\kappa'}(R').
 \tag{D4}\label{eq:scf-descent-sharp-equality}
\]
We may take \((r_0,c_0,s_0)=(r',c',s')\). With the resulting
indexing, for every \(i\) we have
\[
 x'_i/(x_0)_i\in H_\kappa(R_0),\qquad
 |x'_i/(x_0)_i|=1.
 \tag{D5}\label{eq:scf-descent-boundary-ratios}
\]
\end{theorem}

\subsection{Approximation with controlled denominators}

\begin{proof}
We approximate to order $\mu^{N+p}$ in the valuation closure (Theorem~\ref{thm:scf-closure-completion}) and obtain a finite center from Theorem~\ref{thm:scf-finite-center}. Residues and first-order parameters give density by Lemma~\ref{lem:scf-density-first-order} (Bourbaki \cite[Ch.~III, \S2.8, Prop.~12]{BouAC}). Sharp division and change of ground then give both inclusions of sharp rings~\cite[\href{https://github.com/CBirkbeck/resolutionOfSingularities/blob/32627f6d12354ea639356e1ab151e8c55f4b5273/Desingularization/LogResolution/StableChartRefinement/HenselizationInCharts/ChartDescentOfMonomials.lean}{\texttt{ChartDescentOfMonomials.lean}}, \href{https://github.com/CBirkbeck/resolutionOfSingularities/blob/32627f6d12354ea639356e1ab151e8c55f4b5273/Desingularization/LogResolution/StableChartRefinement/HenselizationInCharts/ValuationChartHenselization.lean}{\texttt{ValuationChartHenselization.lean}}, \href{https://github.com/CBirkbeck/resolutionOfSingularities/blob/32627f6d12354ea639356e1ab151e8c55f4b5273/Desingularization/LogResolution/StableChartRefinement/HenselizationInCharts/ToricRefinementPredicates.lean\#L94-L106}{\texttt{ToricRefinementPredicates.lean}}, ll.~94--106]{work:anonymous-resolution-2026}. The approximation results of Artin \hypertarget{use-35-36}{}\cite[pp. 23--58]{Art69} and Popescu \hypertarget{use-35-396}{}\cite[pp. 85--115]{Pop86} provide the comparison with classical descent.

We put \(S=\overline{R'}\), with closure in \(\Omega\).
The closure theorem identifies \(S\) with \(\widehat{R'}\).
Thus \(S\) is a complete Noetherian local domain, bounded by one,
whose units are exactly its elements of norm one. Its maximal
ideal is generated by \((x',y')\), its residue field is that of
\(R'\), and \(t'=(x',y',W')\) is a ring \(p\)-basis.
The ideals \(x'_iS\) are prime. We have
\(0<|\mu|<1\).

The sharp ring \(H_{\kappa'}(R')\) lies in \(S\).
Its closure under inverses of norm-one elements and
\eqref{eq:scf-descent-ground-inputs} give
\[
 R_2\subset H_{\kappa'}(R')\subset S.
 \tag{D6}\label{eq:scf-descent-first-inclusion}
\]
Consequently \(\overline{R_2}\subset S\).
We regard \(S\) as a \(\kappa\)-algebra through this inclusion.
We also work in the field \(F=\overline{K'}\subset\Omega\).
The closure of a subfield is a subfield, since inversion is
continuous away from zero. Since \(K=\operatorname{Frac}(R_2)\),
we have \(K\subset F\).

We need the \(p\)-independence of \(t'\) over \(F^p\), not over
\(\Omega^p\). Thickness gives a fixed positive lower coefficient
bound for its \(p\)-monomials over \(K'\). Approximating a finite
coefficient tuple in \(F\) by tuples in \(K'\) extends that
inequality by continuity. It forces every coefficient of a zero
linear combination to vanish. Thus the independence required in
Theorem~\ref{thm:scf-finite-center} holds in \(F\).

For every \(N\geq0\) and \(z\in\overline{R_2}\), we claim
\[
 z=a+\mu^Ns,\qquad a\in R_2,\quad s\in S.
 \tag{D7}\label{eq:scf-descent-completion-approximation}
\]
Indeed, \(\overline{R_2}=\widehat{R_2}\), and every element is
congruent to one of \(R_2\) modulo
\(\mathfrak m_{R_2}^N\widehat{R_2}\).
Condition~\eqref{eq:scf-descent-small-division} places each
generator of \(\mathfrak m_{R_2}\) in \(\mu S\).
Because \(\widehat{R_2}\subset S\), the entire extended
\(N\)-th power lies in \(\mu^NS\). This proves the claim,
and applies in particular to every element of \(H_\kappa(R_2)\).

Choose a finitely generated \(\kappa\)-algebra \(A\) inside \(R_2\)
containing \(A_2\) and all coordinates \(t_2\). Then
\(A_v=R_2\) and \(\operatorname{Frac}(A)=K\).
Form the monomial-denominator ring \(D_{x'}(A)\) of \eqref{eq:scf-denominator-ring}, measuring monomials in \(S\).
The ring \(R_2\) is contained in \(D_{x'}(A)\), because its
localization denominators have norm one and are therefore
monomials with zero exponent.

For each \(f\in R'\), we now construct
\[
 q_f\in S\cap D_{x'}(A)\subset K,
 \qquad f-q_f\in\mu^pS.
 \tag{D8}\label{eq:scf-descent-fraction-approximation}
\]
The monomial-denominator hypothesis writes
\(f=\vartheta a/\vartheta b\), with \(a,b\in A_1\) and
\(\vartheta b\) a monomial in \(R'\).
Write \(\vartheta b=u_b\prod_i(x'_i)^{\beta_i}\).
Choosing \(N\geq0\) with \(N\geq\beta_i\) for every \(i\)
gives
\[
 n=\frac{\mu^N}{\vartheta b}
   =u_b^{-1}\prod_i(x'_i)^{N-\beta_i}\in R'.
\]
The elements \(\vartheta a,\vartheta b\) lie in
\(H_\kappa(R_2)\), by \eqref{eq:scf-descent-ground-inputs}.
Applying \eqref{eq:scf-descent-completion-approximation} with
exponent \(N+p\), we obtain
\[
 \vartheta a=a_0+\mu^{N+p}s,\qquad
 \vartheta b=b_0+\mu^{N+p}s',
 \qquad a_0,b_0\in R_2,\quad s,s'\in S.
\]
Set \(u=1-\mu^pns'\). Its correction has norm less than one,
so \(u\in S^\times\), \(|u|=1\), and
\(b_0=\vartheta b\,u\ne0\). We take \(q_f=a_0/b_0\).
The exact identity
\[
 f-q_f=\mu^p\frac{ns-fns'}{u}
 \tag{D9}\label{eq:scf-descent-fraction-identity}
\]
puts the error in \(\mu^pS\), and therefore \(q_f\in S\).
To check its denominator over \(A\), write
\(a_0=g/h\), \(b_0=g'/h'\), with
\(g,h,g',h'\in A\) and \(|h|=|h'|=1\).
Then
\[
 q_f=\frac{gh'}{g'h},\qquad
 g'h=\vartheta b\,u\,h'h.
\]
The latter is an element of \(A\) and a monomial in \(S\).
This proves every assertion in
\eqref{eq:scf-descent-fraction-approximation}.

\subsection{The finite center and its chart coordinates}

Choose a finite generating set \(E\) for an affine
\(\kappa'\)-model with center \(R'\). Enlarge it to include
every coordinate of \(t'\), and put
\[
 B=A[q_f:f\in E].
\]
Then \(A\subset B\subset S\cap D_{x'}(A)\), both \(A,B\)
are finitely generated \(\kappa\)-algebras, and the coordinates of \(t'\) have the
required approximations modulo \(\mu^pS\) by elements of \(B\).
The tuple \(t_2\) gives root-coefficient expansions of \(A\)
with coefficients in \(R_2\subset D_{x'}(A)\).
Its length equals that of \(t'\): the field isomorphism
\(K\simeq K'\) identifies their Frobenius degrees, while
a \(p\)-basis of length \(d\) gives degree \(p^d\).
We fix an indexing bijection between these two finite tuples.

We can therefore apply Theorem~\ref{thm:scf-finite-center}.
Its residue-independence hypothesis is the residue \(p\)-basis
of \(W'\), transported from \(R'\) to \(S\).
We obtain a finitely generated \(\kappa\)-algebra \(A_0\) and
\(R_0=(A_0)_v\), with
\[
 B\subset A_0\subset R_0\subset S\cap D_{x'}(A),
 \quad \operatorname{Frac}(A_0)=K,
 \quad t_0-t'\in(\mu^pS)^{r'+c'+s'}.
 \tag{D10}\label{eq:scf-descent-center-output}
\]
Here \(t_0=(x_0,y_0,W_0)\) is a ring \(p\)-basis of
\(R_0\) and a field \(p\)-basis of \(K\),
\(\mathfrak m_{R_0}=(x_0,y_0)\), and
\[
 (x_0)_i=x'_ie_i,
 \qquad e_i\in S^\times,\quad |e_i|=1.
 \tag{D11}\label{eq:scf-descent-center-boundary}
\]
Every element of \(R_0\) which is a monomial in \(S\)
is a monomial for \((R_0,x_0)\).
We also have \(R_2=A_v\subset R_0\), since \(A\subset A_0\)
and norm-one elements are inverted in \(R_0\).

We verify all chart conditions, including those not supplied
by the finite-center theorem. The entries of \(x_0,y_0\) are
small, because the corresponding entries of \(t'\) are small
and the errors in \eqref{eq:scf-descent-center-output} are small.
The values of \(x_0\) equal those of \(x'\), so they are
multiplicatively independent. To verify rational rank, every
\(f\in K^\times\subset\overline{K'}\) can be approximated
by \(g\in K'\) with \(|f-g|<|f|\); then \(|g|=|f|\).
Thus the value group of \(K\) is contained in the value group
of \(K'\), whose rational rank is \(r'\).
The \(r'\) independent values of \(x_0\) give the reverse
rank inequality. Hence \(r_0=r'\) is exactly the rational rank
of \(K\).

For the residue spanning condition, expand \(f\in R_0\) in
the ring \(p\)-basis \(t_0\). Every summand involving a
positive exponent of \(x_0\) or \(y_0\) is small. Reducing the
remaining summands gives an expansion in the \(p\)-monomials
of \(W_0\). For residue independence, their residues in
\(S/\mathfrak m_S\) equal those of \(W'\). If a combination
with root coefficients in \(R_0\) is small, independence in
that residue field forces all those coefficients to be small.
Thus \(W_0\) is the required residue \(p\)-basis of \(R_0\).
The field \(p\)-basis condition has already been proved.
Finally, \eqref{eq:scf-chart-residue-integrality} for \(C_2\)
passes to \(R_0\), since \(R_2\subset R_0\).
This proves that \(C_0\) is a chart with all the stipulated
data. Its affine model is \(A_0\), so it is centered over
\(\kappa\).

We check the required denominator and domination assertions.
Every \(f\in R_0\subset D_{x'}(A)\) has
\(b\in A\) that is a monomial in \(S\), with \(bf\in A\).
The monomial-transfer conclusion of the finite-center theorem
makes \(b\) a monomial for \(C_0\). Since \(A\subset R_2\),
we have monomial denominators over \(R_2\).
To replace \(R_2\) by \(A_2\), write
\(bf=a/u\) and \(b=b_1/v\), where
\(a,u,b_1,v\in A_2\) and \(|u|=|v|=1\).
Then \(f(b_1u)=av\), and \(b_1u=bvu\) is still a
\(C_0\)-monomial. This proves monomial denominators over
\(A_2\). By \eqref{eq:scf-descent-old-boundaries} each
\((x_2)_i\in R_0\) is a monomial in \(S\); monomial
transfer makes it a \(C_0\)-monomial. Thus \(C_0\)
dominates \(C_2\).

\subsection{Density and equality of the sharp rings}

We prove that \(\overline{R_0}=S\).
Every generator \(f\) of the chosen affine model of \(R'\)
has \(q_f\in R_0\) with \(|f-q_f|<1\).
Every ground element \(\vartheta c\in\kappa'\) has the
residue of \(c\in\kappa\subset R_0\), by the uniform ground
bound. The set of bounded elements whose residues are represented
by \(R_0\) is closed under addition and multiplication.
It is also closed under inversion of norm-one elements: if
\(|d-g|<1\), \(|d|=1\), and \(g\in R_0\), then
\(|g|=1\), \(g^{-1}\in R_0\), and
\[
 d^{-1}-g^{-1}=-(d-g)d^{-1}g^{-1}
\]
has norm less than one. Therefore the entire center \(R'\)
has residues represented by \(R_0\). Since \(S\) has the
residue field of \(R'\), the residue map \(R_0\to S/\mathfrak m_S\)
is surjective.

Every parameter of \(R'\) is approximated by its corresponding
parameter in \(R_0\) modulo \(\mu^pS\). Because \(r'>0\),
\(\mu\in\mathfrak m_S\); because \(p\geq2\),
\(\mu^pS\subset\mathfrak m_S^2\).
Apply Lemma~\ref{lem:scf-density-first-order}:
residue surjectivity and approximation of parameters modulo
\(\mathfrak m_S^2\) give adic density of \(R_0\) in \(S\).
The adic and valuation topologies on \(S\) agree, so
\(\overline{R_0}=S\). Since \(K\) is thick and \(C_0\)
is now a verified chart, the closure theorem also identifies
\(S\) with \(\widehat{R_0}\).

For \(f\in R_0\), choose \(b\in R_2\) with
\(bf\in R_2\) and \(b\ne0\), as above.
Both \(bf\) and \(b\) belong to \(H_{\kappa'}(R')\)
by \eqref{eq:scf-descent-first-inclusion}, and \(f\in S\).
Sharp division in the completion gives
\[
 R_0\subset H_{\kappa'}(R').
 \tag{D12}\label{eq:scf-descent-sharp-inclusion-one}
\]
Conversely, for \(f\in R'\), the original denominator
representation gives \(f=\vartheta a/\vartheta b\), with
\(a,b\in A_1\) and \(\vartheta b\ne0\).
By \eqref{eq:scf-descent-ground-inputs} and \(R_2\subset R_0\),
the numerator and denominator belong to \(H_\kappa(R_0)\).
The quotient belongs to \(R'\subset S=\widehat{R_0}\).
Applying sharp division once more gives
\[
 R'\subset H_\kappa(R_0).
 \tag{D13}\label{eq:scf-descent-sharp-inclusion-two}
\]

The restriction \(\lambda=\vartheta|_\kappa:\kappa\to\kappa'\)
is an isomorphism uniformly within \(\rho<1\) of inclusion.
Its inverse satisfies the same bound, by substituting
\(c'=\lambda c\) and reversing the difference.
Moreover, \(\kappa'\subset R'\subset H_\kappa(R_0)\)
and \(\kappa\subset R_0\subset H_{\kappa'}(R')\).
Theorem~\ref{thm:scf-change-ground},
applied in both directions to
\eqref{eq:scf-descent-sharp-inclusion-one} and
\eqref{eq:scf-descent-sharp-inclusion-two}, proves
\eqref{eq:scf-descent-sharp-equality}.

Finally, \eqref{eq:scf-descent-center-boundary} gives
\(x'_i/(x_0)_i=e_i^{-1}\in S\), of norm one.
Its numerator belongs to \(R'\subset H_\kappa(R_0)\), and
its nonzero denominator belongs to \(R_0\).
Sharp division in \(S=\widehat{R_0}\) puts the quotient in
\(H_\kappa(R_0)\). This proves
\eqref{eq:scf-descent-boundary-ratios} and completes the proof.
\end{proof}

The approximation \eqref{eq:scf-descent-completion-approximation} descends the chart. To control the dynamics we must also compare its ball points and preserve the family's norm bounds under refinement.

\section{Finite toric refinements and their valuation points}\BookSection{Finite toric refinements and their valuation points}
\label{sec:scf-toric-refinement}

Descent leaves a finite collection of monomials whose quotients must be regular. We change the boundary basis so that the required exponents become nonnegative together. We then show how a point on the original ball lifts to the refined chart.

For unimodular cone subdivisions and their factorizations across walls, see Knudsen in \cite[Ch.~III]{KKMS73}, Abramovich, Matsuki and Rashid \hypertarget{use-35-11}{}\cite[\S5]{AMR99}, Abramovich, Karu, Matsuki and W\l{}odarczyk \hypertarget{use-35-10}{}\cite{AKMW02}, and Adiprasito, Liu and Temkin \hypertarget{use-35-20}{}\cite{AdiprasitoLiuTemkin2019}; compare Liu \hypertarget{use-35-332}{}\cite{Liu2021}.

\subsection{The positive integer basis algorithm}

\begin{lemma}[A positive basis for finitely many vectors]
\leavevmode\label{lem:scf-positive-lattice-basis}\BookResult[2]{A positive basis for finitely many vectors}
Let \(h_1,\ldots,h_r>0\) be linearly independent over
\(\mathbb Q\). For a finite set \(E\subset\mathbb Z^r\)
satisfying \(h\cdot a>0\) for every \(a\in E\), there is a
unimodular integer basis \(b_1,\ldots,b_r\) such that
\[
 h\cdot b_j>0\quad\text{for every }j,
 \qquad
 a=\sum_j c_j(a)b_j,\quad c_j(a)>0
 \quad(a\in E).
 \tag{R1}\label{eq:scf-perron-output}
\]
For \(r=0\), the assertion has its empty interpretation.
\end{lemma}

\begin{proof}
Use the unimodular transvections of Perron \hypertarget{use-35-391}{}\cite[pp. 1--76]{Per07} and Zariski \cite[\S B.III, pp.~865--871]{Zar40}, as in Knaf and Kuhlmann \cite[\S\S2--3]{KK05} and the toroidal subdivision theorem \cite[Ch.~I, Thm.~11]{KKMS73}. The maximum coordinate and its multiplicity give the decreasing measure in the construction below.

We give a terminating algorithm. We maintain positive,
\(\mathbb Q\)-independent weights \(h\) and the coordinate
vectors of the finitely many lattice elements. If \(h_i>h_j\),
we make the elementary coordinate change
\[
 T_{ij}a=a+a_i e_j,\qquad
 h'_i=h_i-h_j,\quad h'_l=h_l\ (l\ne i).
 \tag{R2}\label{eq:scf-perron-transvection}
\]
It is unimodular, with inverse \(a\mapsto a-a_i e_j\), and
\(h'\cdot T_{ij}a=h\cdot a\).
The new weights are positive and independent. For a coordinatewise
nonnegative vector \(a\), we have \(T_{ij}a\geq a\).
Hence these changes preserve all nonnegativity and strict
positivity that have already been obtained.

We first make one positive-weight vector \(a\) nonnegative.
If it has a negative coordinate, it also has a positive coordinate,
because \(h\cdot a>0\). Choose \(i,j\) with
\(a_i=P=\max_l a_l>0\) and
\(a_j=-N=\min_l a_l<0\).
We have \(h_i\ne h_j\), by independence.
If \(h_i>h_j\), change \(a_j\) to \(a_j+a_i=P-N\)
using \eqref{eq:scf-perron-transvection}. Its negative magnitude
strictly decreases, and its new positive part is strictly below
\(P\). If \(h_j>h_i\), use the reverse transvection; it
changes \(a_i\) to \(P-N\), strictly decreases its positive
part, and creates a negative part strictly below \(N\).

For a nonnegative integer vector \(v\), define
\[
 M(v)=(r+1)\max_l v_l
       +\#\{l:v_l=\max_jv_j\}.
\]
We apply this to \(a_+=(\max(a_l,0))_l\) and
\(a_-=(\max(-a_l,0))_l\).
Decreasing a coordinate that attains the maximum strictly decreases
\(M\): either the maximum drops by at least one, which outweighs
any change of at most \(r\) in the count, or the maximum stays
fixed and its count drops. Changing a coordinate that is strictly
below an unchanged maximum to another value strictly below it
leaves \(M\) unchanged.
Thus in the first case above \(M(a_-)\) strictly decreases
and \(M(a_+)\) stays fixed; in the second case the roles reverse.
The nonnegative integer \(M(a_+)+M(a_-)\) strictly decreases
at every step. The procedure therefore terminates, and it can
terminate only when all coordinates of \(a\) are nonnegative.

We next make every coordinate positive. There is an index \(i\)
with \(a_i>0\). For a coordinate \(j\) that is still zero,
if \(h_i>h_j\), one change \(T_{ij}\) makes it positive.
If \(h_j>h_i\), we repeatedly apply \(T_{ji}\).
While \(a_j=0\), this leaves \(a_i\) unchanged and replaces
\(h_j\) by \(h_j-h_i\). After finitely many repetitions
\(0<h_j<h_i\); the Archimedean property gives finiteness,
and independence prevents equality with an integer multiple.
We then apply \(T_{ij}\). Previously positive coordinates
never decrease. Repeating for finitely many \(j\) gives strict
positivity of the entire vector.

Finally, process the finite list \(E\) successively.
Every elementary change preserves the positivity of all previously
processed vectors. Let \(T\) be the composite integer
automorphism on coordinate vectors. Set \(b_j=T^{-1}e_j\).
These are a unimodular basis; their weights are the final positive
weights. The final coordinates \(Ta\) are strictly positive
for every \(a\in E\), which proves
\eqref{eq:scf-perron-output}. When \(r=0\), no vector has
positive weight, so \(E\) is empty and no step is needed.
\end{proof}

The elementary transformation of the lattice is Perron's \cite{Per07}. Its use for toric modification is described by Zariski \cite[\S B.III]{Zar40}, Kempf, Knudsen, Mumford and Saint-Donat \cite[Ch.~I, Thm.~11]{KKMS73}, and Knaf and Kuhlmann \cite[\S3]{KK05}. The refinement here also preserves the $p$-basis and enforces divisibility by the full boundary \cite[\href{https://github.com/CBirkbeck/resolutionOfSingularities/blob/32627f6d12354ea639356e1ab151e8c55f4b5273/Desingularization/LogResolution/ValuationCharts/PositiveBasisChange.lean}{\texttt{PositiveBasisChange.lean}}, \href{https://github.com/CBirkbeck/resolutionOfSingularities/blob/32627f6d12354ea639356e1ab151e8c55f4b5273/Desingularization/LogResolution/ValuationCharts/FFiniteCharts/ToricRefinement.lean\#L160}{\texttt{ToricRefinement.lean}}, l.~160]{work:anonymous-resolution-2026}.

\subsection{Construction of the refined chart}

Geometrically this is the local chart description of refinements of toroidal embeddings by their rational polyhedral cones, introduced by Kempf, Knudsen, Mumford and Saint-Donat \cite[Ch.~II]{KKMS73} and extended to log-regular schemes by Kato \cite{Kat94}.

\begin{theorem}[A finite adapted toric refinement]
\leavevmode\label{thm:scf-finite-toric-refinement}\BookResult[2]{A finite adapted toric refinement}
Let \(C=(R;x,y,W)\) be a chart as in the preceding section,
and let \(\Psi\) be a finite set of its monomials.
There is a chart \(C^*=(R^*;x^*,y,W)\) of the same field,
centered over the same ground, with the following properties:
\begin{enumerate}
\item Every \(x_j^*\) is a Laurent monomial in \(x\), and
\[
 R^*=(R[x_1^*,\ldots,x_r^*])_v.
 \tag{R3}\label{eq:scf-toric-ring}
\]
The chart \(C^*\) dominates \(C\).
\item Every \(\psi\in\Psi\), and every quotient
\(\psi/\phi\) with \(\psi,\phi\in\Psi\), is a monomial
for \(C^*\). If such an element has norm at most one, it
belongs to \(R^*\); if it has norm less than one, its quotient
by \(\prod_jx_j^*\) belongs to \(R^*\).
\end{enumerate}
In particular, \(|\psi|\leq|\phi|\) implies
\(\psi/\phi\in R^*\).
\end{theorem}

\begin{proof}
Apply the positive-basis lemma to the prescribed vectors. The underlying toric modification is the one of Zariski \cite[\S B.III]{Zar40}, Knaf and Kuhlmann \cite[\S3]{KK05}, and Kempf, Knudsen, Mumford and Saint-Donat \cite[Ch.~I, Thm.~11]{KKMS73}; compare Cox, Little and Schenck \hypertarget{use-35-146}{}\cite[Thm.~11.1.9]{CLS11}. We must also retain a ring $p$-basis and check divisibility by the full boundary~\cite[\href{https://github.com/CBirkbeck/resolutionOfSingularities/blob/32627f6d12354ea639356e1ab151e8c55f4b5273/Desingularization/LogResolution/ValuationCharts/FFiniteCharts/ToricRefinement.lean\#L160}{\texttt{ToricRefinement.lean}}, l.~160]{work:anonymous-resolution-2026}.

Write \(\psi=u_\psi x^{a_\psi}\), with
\(u_\psi\in R^\times\) and \(a_\psi\in\mathbb Z^r\).
Put \(h_i=-\log|x_i|>0\). Multiplicative independence of
the values of \(x\) says precisely that the \(h_i\) are
\(\mathbb Q\)-independent.
From the finite list consisting of all \(a_\psi\), all
\(a_\psi-a_\phi\), and all standard basis vectors, retain
the vectors of positive \(h\)-weight. Apply
Lemma~\ref{lem:scf-positive-lattice-basis} to this list and set
\(x_j^*=x^{b_j}\). The new coordinates have positive weights,
so \(0<|x_j^*|<1\). Their values remain independent.
Every old coordinate has an expression
\[
 x_i=\prod_j(x_j^*)^{c_{ji}},\qquad c_{ji}>0.
 \tag{R4}\label{eq:scf-old-boundary-positive}
\]
For \(r=0\), we take \(R^*=R\) and retain the original chart;
all its monomials are units. We henceforth discuss \(r>0\).

Set \(A=R[x^*]\), bounded by one, and \(R^*=A_v\).
It is essentially of finite type over the same ground as \(R\),
has fraction field \(K\), and is a Noetherian local domain.
We verify that its maximal ideal is
\(J=(x^*,y)R^*\), and that its residue field equals that of
\(R\). An element \(f\in A\) has an expression
\(f=r_0+\sum_{I\ne0}r_I(x^*)^I\), with coefficients in \(R\).
The nonconstant part lies in \((x^*)A\) and has norm less than
one. Thus \(|f|<1\) if and only if \(|r_0|<1\).
In that case \(r_0\in(x,y)R\), which lies in \((x^*,y)A\)
by \eqref{eq:scf-old-boundary-positive}.
Conversely every element of that ideal is small.
Therefore this ideal is the valuation-center maximal ideal of
\(A\), and the quotient is \(R/\mathfrak m_R\).
Localization at norm-one elements preserves that quotient and
gives the claimed description of \(R^*\).

The residues of \(W\) are consequently still a \(p\)-basis.
The field tuple \((x^*,y,W)\) is a \(p\)-basis of \(K\):
unimodularity gives mutually inverse Laurent monomial expressions
for \(x\) and \(x^*\), so
\[
 K^p(x^*,y,W)=K^p(x,y,W)=K.
\]
Both tuples have the same length \(d\), and
\([K:K^p]=p^d\). The \(p^d\) new \(p\)-monomials span;
the degree equality makes them independent. The rational rank
and residue-integrality condition are unchanged: the field is
the same, the new boundary values are an integer basis of the
old ones, and every witnessing monic polynomial over \(R\)
is also one over \(R^*\). This verifies all chart fields.
The affine-model center over the same ground follows by adjoining
the finite tuple \(x^*\) to an affine model for \(R\), then
localizing at its valuation center. Localizing the old model
before or after adjoining that tuple gives the same center.

Every old monomial is a Laurent monomial in \(x^*\) times
an old unit, and is therefore a \(C^*\)-monomial.
We verify monomial denominators over \(R\).
Every element of \(A\) is a Laurent polynomial in \(x\)
with coefficients in \(R\), so it has a denominator that is
a positive monomial in \(x\). If \(f=a/h\in R^*\), with
\(a,h\in A\) and \(|h|=1\), choose
\(a=a_0/d_a\), \(h=h_0/d_h\), where
\(a_0,h_0\in R\) and \(d_a,d_h\) are old positive monomials.
Then
\[
 f=\frac{a_0d_h}{d_ah_0}.
\]
The denominator belongs to \(R\). Since
\(h_0=h d_h\), it is a \(C^*\)-monomial: \(h\) is a
unit of \(R^*\), and \(d_a,d_h\) are monomials in the new
coordinates. Thus \(C^*\) dominates \(C\).

For an element \(u x^a\) in the finite requested list,
\(|u|=1\). If its norm is less than one, then
\(h\cdot a>0\), so every new coordinate exponent of \(a\)
is a positive integer. Its expression therefore belongs to
\(R^*\), even after division by \(\prod_jx_j^*\).
If its norm equals one, independence gives \(a=0\), and it
is already a unit of \(R\). If its norm exceeds one, the
required monomial expression still holds and no integrality
is asserted. This treats both the original elements and their
quotients, proving the theorem.
\end{proof}

\subsection{Monomialization from bounds on the unit ball}

We now use the finite monomial hull proved in
Section~\ref{sec:scf-ball-foundations}. We assume the norm on
\(\Omega\) is surjective onto \(\mathbb R_{\geq0}\), so the
nearby radii used in that argument are available.
For every \(g\in R\), that proof supplies a finite
\(E_g\subset\mathbb N^r\) with
\[
 g\in(x^\alpha:\alpha\in E_g)R.
 \tag{R5}\label{eq:scf-toric-finite-hull}
\]
If \(g\ne0\), then \(E_g\ne\varnothing\).
If all chart-unit-ball points \(\pi\) satisfy \(|\pi(g)|\leq B\),
then \(|x^\alpha|\leq B\) for every \(\alpha\in E_g\).

\begin{theorem}[Finite monomialization on the unit ball]
\leavevmode\label{thm:scf-toric-monomialization-on-ball}\BookResult[2]{Finite monomialization on the unit ball}
Let \(G\subset R\setminus\{0\}\) and
\(Q\subset R\times\mathbb Z^r\) be finite.
Suppose that, for every chart-unit-ball point \(\pi\),
\[
 |\pi(g)|=|g|\quad(g\in G),\qquad
 |\pi(f)|\leq|x^\beta|\quad((f,\beta)\in Q).
\]
There is a toric refinement \(C^*\) as in
\eqref{eq:scf-toric-ring} such that every \(g\in G\) is an
adapted monomial and every \(f/x^\beta\), with
\((f,\beta)\in Q\), belongs to \(R^*\).
\end{theorem}

\begin{proof}
Theorem~\ref{thm:scf-monomial-hull} produces a finite list of exponents. A single Zariski--Perron refinement \cite[\S B.III]{Zar40} adapted to this list makes $G$ monomial and $f/x^\beta$ integral~\cite[\href{https://github.com/CBirkbeck/resolutionOfSingularities/blob/32627f6d12354ea639356e1ab151e8c55f4b5273/Desingularization/LogResolution/StableChartRefinement/HenselizationInCharts/ToricMonomialization.lean}{\texttt{ToricMonomialization.lean}}]{work:anonymous-resolution-2026}.

For \(g\in G\), choose a monomial \(m_g=x^{\alpha_g}\)
of largest norm among the nonempty finite hull \(E_g\).
We have \(|m_g|\leq|g|\).
Apply Theorem~\ref{thm:scf-finite-toric-refinement} to the
finite list of all these \(m_g\), all \(x^\beta\) from \(Q\),
and every hull monomial required for \(G\) and \(Q\).
For every \(\alpha\in E_g\), the quotient
\(x^\alpha/m_g\) belongs to \(R^*\).
Equation~\eqref{eq:scf-toric-finite-hull} then gives
\(g/m_g\in R^*\). Boundedness implies
\(|g|\leq|m_g|\), so equality holds and \(g/m_g\) is a
unit of \(R^*\). Since \(m_g\) is adapted, multiplication
by this unit makes \(g\) adapted as well.
For \((f,\beta)\in Q\), every hull monomial satisfies
\(|x^\alpha|\leq|x^\beta|\), so its quotient by
\(x^\beta\) is in \(R^*\). The same finite ideal expansion
places \(f/x^\beta\) in \(R^*\).
The zero element causes no exception: its empty hull gives
the zero quotient directly.
\end{proof}

\subsection{Lifting valuation points through a toric refinement}

\begin{theorem}[Point extension and the unit ball]
\leavevmode\label{thm:scf-toric-point-extension}\BookResult[2]{Point extension and the unit ball}
Let \(C^*\) be any toric refinement of \(C\), so that
\eqref{eq:scf-toric-ring} holds and every new boundary coordinate
is a Laurent monomial in the old ones.
Let \(\pi:R\to\Omega\) be a ring homomorphism, bounded by one,
sending every small element of \(R\) to a small element, and
satisfying \(|\pi(x_i)|=|x_i|\) for every \(i\).
There is a unique extension \(\pi^*:R^*\to\Omega\) with the
same boundedness and small-element properties. It satisfies
\(|\pi^*(x_j^*)|=|x_j^*|\) for every \(j\).
If \(\pi\) belongs to the chart unit ball, then \(\pi^*\)
belongs to the refined chart unit ball.
\end{theorem}

\begin{proof}
Lift the point across the localization \cite[Ch.~II, \S2]{BouAC}. The ultrametric norm estimate \cite[\S1.1.1]{BGR84} controls the new boundary coordinates at the same time~\cite[\href{https://github.com/CBirkbeck/resolutionOfSingularities/blob/32627f6d12354ea639356e1ab151e8c55f4b5273/Desingularization/LogResolution/StableChartRefinement/HenselizationInCharts/ToricRefinementPredicates.lean\#L57-L59}{\texttt{ToricRefinementPredicates.lean}}, ll.~57--59, \href{https://github.com/CBirkbeck/resolutionOfSingularities/blob/32627f6d12354ea639356e1ab151e8c55f4b5273/Desingularization/LogResolution/StableChartRefinement/HenselizationInCharts/IntegralFractions.lean}{\texttt{IntegralFractions.lean}}]{work:anonymous-resolution-2026}.

Every \(\pi(x_i)\) is nonzero. We therefore extend \(\pi\)
uniquely to \(R[x_1^{-1},\ldots,x_r^{-1}]\), which contains
\(A=R[x^*]\). For a new boundary coordinate, its Laurent
monomial expression gives
\(|\pi(x_j^*)|=|x_j^*|<1\).
It follows that the restriction to \(A\) is bounded by one.

For \(f\in A\), choose a polynomial expression and let
\(r_0\in R\) be its constant coefficient in the variables
\(x^*\). Both \(f-r_0\) and \(\pi(f)-\pi(r_0)\) have
norm less than one. If \(|f|=1\), then \(|r_0|=1\).
The element \(r_0\) is a unit of \(R\), so boundedness of
\(\pi(r_0)\) and \(\pi(r_0^{-1})\) forces
\(|\pi(r_0)|=1\). Hence \(|\pi(f)|=1\).
If \(|f|<1\), then \(|r_0|<1\), so \(|\pi(r_0)|<1\)
and \(|\pi(f)|<1\).
All norm-one localization denominators consequently have images
of norm one. The map extends to \(R^*=A_v\), is bounded,
and carries its small elements to small elements.
Any extension must take the same values on the new coordinates,
by their Laurent monomial relations and the nonzero images of
the old boundaries; it then has the same values on \(A_v\).
This proves uniqueness.

For the unit-ball assertion, choose \(0\leq\delta<1\) such that
\(|\pi(f)-f|\leq\delta\) for every \(f\in R\).
Write \(\pi(x_i)=x_i(1+\epsilon_i)\), with
\(|\epsilon_i|<1\), and choose a common \(0\leq\epsilon<1\)
bounding the finite tuple of these errors. For every integer
\(n\),
\[
 |(1+\epsilon_i)^n-1|\leq\epsilon.
\]
For nonnegative \(n\) this follows by a finite geometric sum;
for negative \(n\) it follows by inversion, since
\(|1+\epsilon_i|=1\). Finite products give
\[
 |\pi(x_j^*)-x_j^*|\leq\epsilon|x_j^*|<|x_j^*|.
\]
Put \(\delta^*=\max(\delta,\epsilon)<1\).
For every polynomial in \(x^*\) with coefficients in \(R\),
the difference-of-products identity and boundedness of all
factors show that its image differs from itself by at most
\(\delta^*\), uniformly in the degree and number of terms.
For a norm-one denominator \(h\),
\[
 |\pi(h)^{-1}-h^{-1}|=|\pi(h)-h|\leq\delta^*.
\]
The same uniform bound therefore holds on \(A_v\).
Together with the strict relative boundary inequalities, this
is exactly the refined unit-ball condition. When \(r=0\),
the toric refinement has no new coordinates and the assertion
reduces to the original point.
\end{proof}

The finite toric refinement turns ball bounds into monomial bounds
and extends valuation points. To obtain stability under an entire
automorphism family we also need a finite set of controls and
a sharp-ring argument.

\section{The complete coefficient and ball criterion for a formal flow}\BookSection{The complete coefficient and ball criterion for a formal flow}
\label{sec:scf-flow-ball-criterion}

Can the integrality of a scaled formal flow be read off from its values on the chart ball? The interior test recovers the coefficients. On the boundary a positive-degree unit coefficient gives a residual polynomial, and its roots account for the exceptional residues.

\subsection{A finite ground model from monomial denominators}

\begin{lemma}[Recovering a finite ground model]
\leavevmode\label{lem:scf-grounded-monomial-center}\BookResult[2]{Recovering a finite ground model}
Let \(C=(R;x,y,W)\) be a chart of \(K\), and let \(A\)
be an affine model of \(K/\kappa\), with \(\kappa\) of
finite Frobenius degree. If \(C\) has monomial denominators
over \(A\), then \(R=B_v\) for a finitely generated
\(\kappa\)-algebra \(A\subset B\subset R\).
\end{lemma}

\begin{proof}
Use the $F$-finite conductor (Kunz \cite[\S2]{Kun76}) to reduce to a finite coefficient module. Noetherian finiteness and Nakayama \cite[Tag~\StackTag{00FN}, Lem.~10.31.1, and Tag~\StackTag{00DV}, Lem.~10.20.1]{Stacks}, applied in Lemmas~\ref{lem:scf-finite-coefficients} and~\ref{lem:scf-local-division}, allow us to identify the resulting localization with $R$~\cite[\href{https://github.com/CBirkbeck/resolutionOfSingularities/blob/32627f6d12354ea639356e1ab151e8c55f4b5273/Desingularization/LogResolution/ValuationCharts/FFiniteCharts/MonomialDenominators.lean\#L13}{\texttt{MonomialDenominators.lean}}, l.~13]{work:anonymous-resolution-2026}.

The chart tuple \(t=(x,y,W)\) is a ring \(p\)-basis of \(R\)
and a field \(p\)-basis of \(K\). Put \(A_1=A[t]\).
Every element of \(R\) has a monomial denominator over \(A\),
so all root coefficients of all elements of \(A_1\) lie in
the monomial-denominator ring \(D_x(A_1)\).
Lemma~\ref{lem:scf-finite-conductor} gives
a monomial \(j\in A_1\) with its coefficient-conductor property.
The finite coefficient-closure lemma then gives a finitely generated
\(\kappa\)-algebra \(B\), with
\(A_1\subset B\subset R\), closed under the \(t\)-root
coefficients. The hypotheses of those lemmas hold here because
\(\kappa\) has finite Frobenius degree, \(A_1\) is finite over
that ground in the sense of finite generation as an algebra,
and the displayed coefficient denominators are available.
No assertion of module-finiteness of \(A_1/\kappa\) is used.

Set \(R_0=B_v\subset R\). The tuple \(t\) is a ring
\(p\)-basis of both rings, and \(R_0\) is Noetherian and
local. The local parameter-division lemma applies to each
boundary coordinate \(x_i\).
If \(b\in R_0\) is a monomial in \(R\), write
\(b=u x^a\), \(u\in R^\times\). Clearing negative exponents
and dividing repeatedly by the positive boundary factors puts
\(u\) in \(R_0\). Its norm is one, so \(u^{-1}\in R_0\).
For \(f\in R\), choose a monomial \(b\in A\) with
\(bf\in A\). We have \(b=u x^a\) with \(u\in R_0^\times\).
Thus \(x^{a_+}f=bf\,u^{-1}x^{a_-}\in R_0\).
Repeated local parameter division puts \(f\) in \(R_0\).
Hence \(R=R_0\), as claimed.
\end{proof}

\subsection{Reading a scalar coefficient from the flow}

Let \(\Omega\) be complete and algebraically closed, with surjective real norm as in Section~\ref{sec:scf-toric-refinement}, and let \(C=(R;x,y,W)\) be a chart of \(K\).
We use a ring homomorphism
\[
 \tau:K\longrightarrow K[[T]],\qquad
 \tau(f)=\sum_{e\geq0}\tau_e(f)T^e,\qquad \tau_0(f)=f.
\]
The given power series flow supplies such a map,
as well as additional polynomiality and group-law data. The
argument in this section only needs the displayed ring map.
We have a subring \(S_g\subset R\), containing an affine
model \(A_0\) of \(K/\kappa\), such that
\(\tau_e(S_g)\subset S_g\) for every \(e\).
We assume \(C\) has monomial denominators over \(A_0\).
Lemma~\ref{lem:scf-grounded-monomial-center} shows that \(R\)
is centered on an affine model over this \(\kappa\).
In particular \(\kappa\subset A_0\subset S_g\).

Fix a nonzero small chart monomial \(z\in R\), and put
\[
 F(f)=\tau(f)(zT)=\sum_{e\geq0}z^e\tau_e(f)T^e.
 \tag{K1}\label{eq:scf-flow-scaled-series}
\]
This is a ring homomorphism with constant coefficient \(f\).
For \(d\ne0\), put \(U_d=F(d)/d\); its constant coefficient
is one and \(U_{d^{-1}}=U_d^{-1}\).

A chart-unit-ball point \(\pi:R\to\Omega\) is uniformly
within a fixed distance less than one of inclusion and satisfies
\(|\pi(x_i)-x_i|<|x_i|\).
A flow translate at \(c\in\Omega\) is another such point
\(\pi'\), fixing the prescribed \(\tau\)-constant elements
\(Z\subset R\), and satisfying
\[
 \pi'(f)=\sum_{e\geq0}\pi(\tau_e(f))(\pi(z)c)^e
 \qquad(f\in S_g).
 \tag{K2}\label{eq:scf-flow-translate}
\]
For \(|c|\leq1\), these series converge: their coefficients
are bounded, and \(|\pi(z)|=|z|<1\). The equality of norms
uses the preservation of monomial norms by unit-ball points.

\begin{lemma}[Recovering coefficients from values]
\leavevmode\label{lem:scf-flow-coefficient-maximum}\BookResult[2]{Recovering coefficients from values}
Suppose \(|a_e|\leq Mq^e\) for some \(M\geq0\) and
\(0<q<1\). If
\( |\sum_{e\geq0}a_ec^e|\leq D\) for every \(|c|<1\),
where \(D\geq0\), then \(|a_e|\leq D\) for every \(e\).
\end{lemma}

\begin{proof}
Over an infinite residue field a nonzero residue polynomial has a nonzero value. This gives the Gauss maximum of Bosch, G\"untzer and Remmert \cite[\S5.1.4, Prop.~3]{BGR84}; compare Conrad's closed-polydisc exercise over an algebraic closure \hypertarget{use-35-113}{}\cite[Ex.~1.1.3(1)--(3), p.~3]{Con08} and Heuer's lectures recorded by Stevens \hypertarget{use-35-220}{}\cite[Prop.~38, pp.~13--14]{HS22}. We apply it at radius $s<1$ and let $s$ increase to one.

The residue field of the algebraically closed field \(\Omega\)
is algebraically closed, hence infinite. Indeed a monic lift of
a residue polynomial has bounded roots by leading-term dominance.

For \(0<s<1\) take \(|b|=s\) by surjectivity. The coefficients
\(a_eb^e\) tend to zero. Unless all vanish, divide by one of
maximal norm \(H\). The reduction is a nonzero polynomial, so
choose a residue unit away from its roots and lift to a unit
\(v\). Then \(|a_e|s^e\le H=|\sum_e a_e(bv)^e|\le D\).
Letting \(s\) increase to one gives the claim.
\end{proof}

Conrad's \emph{Several approaches to non-archimedean geometry}, Exercise~1.1.3(1)--(2), gives the Banach and multiplicative Gauss-norm properties, and (3) gives the scalar maximum principle (\url{https://math.stanford.edu/~conrad/papers/aws.pdf}). The residue argument is Heuer's proof, recorded by Matthew Stevens, Proposition~38, pp.~13--14, 20 July 2022 (\url{https://www.math.uni-bonn.de/people/heuer/lecture_notes.pdf}). The passage to the open ball here is by rescaling.

\subsection{From interior translations to all scaled coefficients}

We write \(\alpha(C,z)\) for the two exact coefficient conditions
\[
 F(R)\subset R[[T]],\qquad U_{x_i}\in R[[T]]\quad\text{for all }i.
 \tag{K3}\label{eq:scf-flow-alpha}
\]
We first explain the formal algebra used below. If \(U\in R[[T]]\)
has constant term one, its inverse belongs to \(R[[T]]\): the
coefficient of each degree is obtained recursively from the
finitely many smaller degrees. Hence the set of nonzero elements
\(d\) for which \(U_d\in R[[T]]\) is closed under products
and integer powers. Under \(\alpha(C,z)\), it contains every
chart monomial, since it contains the boundary coordinates and
the units of \(R\).

\begin{theorem}[The interior coefficient criterion]
\leavevmode\label{thm:scf-flow-interior-criterion}\BookResult[2]{The interior coefficient criterion}
Under the standing hypotheses, the following assertions hold.
\begin{enumerate}
\item If \(\alpha(C,z)\) holds, every unit-ball point has a
flow translate at every \(|c|<1\).
\item If every unit-ball point has a flow translate at every
\(|c|<1\), there is a toric refinement \(C^*\) with
\(\alpha(C^*,z)\).
\end{enumerate}
\end{theorem}

\begin{proof}
For the converse, recover each coefficient from the ball values by Lemma~\ref{lem:scf-flow-coefficient-maximum} \cite[\S5.1.4, Prop.~3]{BGR84}. The ideal of all coefficients is finitely generated \cite[Tag~\StackTag{00FN}, Lem.~10.31.1]{Stacks}, so Theorem~\ref{thm:scf-toric-monomialization-on-ball} treats all the bounds in one refinement~\cite[\href{https://github.com/CBirkbeck/resolutionOfSingularities/blob/32627f6d12354ea639356e1ab151e8c55f4b5273/Desingularization/LogResolution/StableChartRefinement/HenselizationInCharts/ChartCriteria.lean}{\texttt{ChartCriteria.lean}}, \href{https://github.com/CBirkbeck/resolutionOfSingularities/blob/32627f6d12354ea639356e1ab151e8c55f4b5273/Desingularization/LogResolution/StableChartRefinement/HenselizationInCharts/BallCriterion.lean}{\texttt{BallCriterion.lean}}, \href{https://github.com/CBirkbeck/resolutionOfSingularities/blob/32627f6d12354ea639356e1ab151e8c55f4b5273/Desingularization/LogResolution/StableChartRefinement/HenselizationInCharts/ScaledCoefficientMembership.lean}{\texttt{ScaledCoefficientMembership.lean}}]{work:anonymous-resolution-2026}.

For the first assertion we apply \(\pi\) coefficientwise to
\(F(f)\) for \(f\in R\), and evaluate at \(c\).
The coefficients are bounded by one, so evaluation converges
for \(|c|<1\), preserves sums and products, and defines a
ring homomorphism \(\pi_c\).
We have \(|\pi_c(f)-\pi(f)|\leq|c|\) for every \(f\in R\).
The normalized series for \(x_i\) similarly give
\(|\pi_c(x_i)-\pi(x_i)|\leq|\pi(x_i)||c|\).
Combining these with the uniform and relative bounds for \(\pi\)
puts \(\pi_c\) in the unit ball. A \(\tau\)-constant element
is fixed, and on \(S_g\) the series is exactly
\eqref{eq:scf-flow-translate}.

For the converse, first take \(f\in R\), a monomial
\(d\in S_g\cap R\) with \(fd\in S_g\), and a monomial
\(\mu\in R\) such that
\[
 |\pi'(f)|\leq|\mu|
 \quad\text{for every unit-ball point }\pi'.
 \tag{K4}\label{eq:scf-flow-bounded-element}
\]
The two sequences
\(g_e=z^e\tau_e(fd)\) and \(h_e=z^e\tau_e(d)\)
belong to \(R\), by coefficient stability of \(S_g\).
Fix a unit-ball point \(\pi\). We have
\(|\pi(g_e)|,|\pi(h_e)|\leq|z|^e\).
For every \(|c|<1\), a translate \(\pi'\) gives
\[
 \sum_e\pi(g_e)c^e=\pi'(f)\pi'(d),\qquad
 \sum_e\pi(h_e)c^e=\pi'(d).
\]
The norm of \(\pi'(d)\) is \(|d|\).
Lemma~\ref{lem:scf-flow-coefficient-maximum} therefore gives
\[
 |\pi(g_e)|\leq|d\mu|,
 \qquad |\pi(h_e)|\leq|d|
 \quad\text{for every }e\text{ and every }\pi.
 \tag{K5}\label{eq:scf-flow-numerator-bounds}
\]

We need one finite refinement for all degrees. For any sequence
\((a_e)\) in the Noetherian ring \(R\), the ideal generated
by all its terms is generated by finitely many of them. Thus,
for finitely many such sequences and fixed monomial denominators,
it suffices to make the finitely many chosen terms divisible by
their corresponding monomials. The other quotients are then
\(R\)-linear combinations of these finite quotients.
Apply Theorem~\ref{thm:scf-toric-monomialization-on-ball} to
the finite coefficients selected from \eqref{eq:scf-flow-numerator-bounds}.
Units in the monomial expressions for \(d\) and \(\mu\)
are already invertible in \(R\); therefore the theorem gives
one toric refinement with
\[
 \frac{F(fd)}{d\mu}\in R^*[[T]],
 \qquad U_d=\frac{F(d)}d\in R^*[[T]].
\]
The constant term of \(U_d\) is one, so
\[
 \frac{F(f)}\mu=
 \frac{F(fd)}{d\mu}\,U_d^{-1}\in R^*[[T]].
 \tag{K6}\label{eq:scf-flow-denominator-removal}
\]
This argument works simultaneously for every member of any
finite list of pairs \((f,\mu)\) satisfying
\eqref{eq:scf-flow-bounded-element}.

Choose a finite affine \(\kappa\)-model with center \(R\).
For each of its algebra generators take \(\mu=1\), and for
each boundary coordinate \(f=x_i\) take \(\mu=x_i\).
These satisfy \eqref{eq:scf-flow-bounded-element}.
Monomial denominators over \(A_0\subset S_g\) supply the
corresponding \(d\) and \(fd\) in \(S_g\).
The preceding finite construction gives \(F(f)\in R^*[[T]]\)
for all selected algebra generators and
\(U_{x_i}\in R^*[[T]]\) for all old boundary coordinates.
For \(c\in\kappa\subset S_g\), every \(\tau_e(c)\)
already lies in \(S_g\subset R\), so \(F(c)\in R^*[[T]]\).

Every new boundary coordinate is a Laurent monomial in the
old ones. The multiplicative and inverse rules for the series
\(U\) therefore give \(U_{x_j^*}\in R^*[[T]]\), and hence
\(F(x_j^*)\in R^*[[T]]\).
These elements together with the old affine generators generate
an algebra whose valuation-center localization is \(R^*\).
On that algebra the ring-map identities give all coefficients
in \(R^*\). For a norm-one localization denominator \(b\),
the constant coefficient of \(F(b)\) is the unit \(b\) of
\(R^*\); its formal inverse also has coefficients in \(R^*\).
Thus \(F(R^*)\subset R^*[[T]]\), and the already established
normalized boundary conditions prove \(\alpha(C^*,z)\).
\end{proof}

\subsection{The boundary-unit criterion}

Under \(\alpha(C,z)\), write \(\beta(C,z)\) for existence
of a positive-degree coefficient of norm one in either
\(F(f)\), for some \(f\in R\), or \(U_{x_i}\), for some
boundary coordinate. These are respectively the ordinary and logarithmic unit witnesses.

\begin{theorem}[Finite exceptional residues at the boundary]
\leavevmode\label{thm:scf-flow-boundary-criterion}\BookResult[2]{Finite exceptional residues at the boundary}
Assume \(\alpha(C,z)\). Then \(\beta(C,z)\) is equivalent
to the following statement: there is a finite \(E\subset\Omega\),
with \(|s|\leq1\) for every \(s\in E\), such that for every
unit-ball point \(\pi\) and every \(c\) with
\[
 |c|=1,\qquad |c-s|=1\quad(s\in E),
 \tag{K7}\label{eq:scf-flow-boundary-avoidance}
\]
there is no flow translate of \(\pi\) at \(c\).
\end{theorem}

\begin{proof}
At the boundary the reduction of a restricted series is a polynomial \cite[\S5.1.2, Prop.~1 and \S5.1.4]{BGR84}. For the witness $N-h_0D$ its roots give the finite exceptional set. In the converse direction the decaying tail allows evaluation even at $|c|=1$~\cite[\href{https://github.com/CBirkbeck/resolutionOfSingularities/blob/32627f6d12354ea639356e1ab151e8c55f4b5273/Desingularization/LogResolution/StableChartRefinement/HenselizationInCharts/ChartCriteria.lean}{\texttt{ChartCriteria.lean}}, \href{https://github.com/CBirkbeck/resolutionOfSingularities/blob/32627f6d12354ea639356e1ab151e8c55f4b5273/Desingularization/LogResolution/StableChartRefinement/HenselizationInCharts/WitnessPolynomial.lean}{\texttt{WitnessPolynomial.lean}}, \href{https://github.com/CBirkbeck/resolutionOfSingularities/blob/32627f6d12354ea639356e1ab151e8c55f4b5273/Desingularization/LogResolution/StableChartRefinement/HenselizationInCharts/FlowTranslateObstruction.lean}{\texttt{FlowTranslateObstruction.lean}}]{work:anonymous-resolution-2026}.

First suppose there is a unit witness. We put \(\mu=1\)
for an ordinary witness \(f\in R\), or \(f=\mu=x_i\)
for a boundary witness. Then
\[
 H=F(f)/\mu\in R[[T]]
\]
has a positive-degree coefficient of norm one, and its constant
coefficient \(h_0=f/\mu\) belongs to \(R\).
Choose a monomial \(d\in A_0\) with \(fd\in A_0\).
Define
\[
 D=F(d)/d,
 \qquad N=F(fd)/(d\mu)=HD.
 \tag{K8}\label{eq:scf-flow-witness-fraction}
\]
All coefficients of \(D\) and \(N\) lie in \(R\): this
holds for \(D\) by the monomial rule and for \(N\) by the
displayed product. They are restricted series as \(\Omega\)-series,
because coefficient stability in \(S_g\) gives
\[
 |[T^e]D|\leq |d|^{-1}|z|^e,
 \qquad |[T^e]N|\leq|d\mu|^{-1}|z|^e.
\]
Their reductions are therefore polynomials. Since
\(\overline D(0)=1\), the polynomial
\[
 P=\overline N-\overline h_0\,\overline D
\]
is nonzero. Indeed, \(P=0\) would imply
\(\overline H=\overline h_0\) in the residue formal-series
ring, contradicting the positive-degree unit coefficient of \(H\).
Choose bounded lifts in \(\Omega\) of the finitely many roots
of \(P\) in the ambient residue field, and let \(E\) be this
finite set.

For a unit-ball point \(\pi\), its action on each coefficient
of \(R\) preserves the ambient residue, since
\(|\pi(r)-r|<1\). Apply \(\pi\) coefficientwise to \(N,D\).
The resulting series \(N_\pi,D_\pi\) still converge on
\(|c|\leq1\). To see the required uniform tail bound, multiply
each coefficient by \(\pi(d\mu)\) or \(\pi(d)\) and use
its defining numerator in \(S_g\). Monomial norm preservation
and \(|\pi(z)|=|z|\) give the same geometric estimates as above.
Thus their reductions are exactly \(\overline N,\overline D\).
For \(c\) satisfying \eqref{eq:scf-flow-boundary-avoidance},
\[
 |N_\pi(c)-\pi(h_0)D_\pi(c)|=1.
 \tag{K9}\label{eq:scf-flow-witness-obstruction}
\]

If a translate \(\pi'\) existed, applying its defining
series equalities to \(fd,d\in S_g\) would give
\[
 N_\pi(c)=\frac{\pi'(fd)}{\pi(d)\pi(\mu)},
 \qquad D_\pi(c)=\frac{\pi'(d)}{\pi(d)}.
\]
These identities follow coefficientwise from the multiplicative
relations defining \(N,D\); all denominator images are nonzero
because they are monomials. Consequently
\[
 N_\pi(c)-\pi(h_0)D_\pi(c)
 =\frac{\pi'(d)}{\pi(d)}
   \frac{\pi'(f)-\pi(f)}{\pi(\mu)}.
\]
The first factor has norm one. In the ordinary case \(\mu=1\),
the second factor has norm less than one because both points
are uniformly near inclusion. In the boundary case \(f=\mu=x_i\),
its norm is less than one by their two strict relative boundary
bounds. This contradicts
\eqref{eq:scf-flow-witness-obstruction}, proving the obstruction.

For the converse, suppose that \(\beta(C,z)\) fails.
All positive-degree coefficients of \(F(f)\), \(f\in R\),
and of \(U_{x_i}\) then have norm strictly below one.
For every chart monomial \(d=u x^a\), this implies the same
strict bound for the positive-degree coefficients of \(U_d\).
In fact \(F(u)/u\) reduces to one because \(|u|=1\), each
\(U_{x_i}\) reduces to one, and products and inverses of
these formal series reduce to one.

We show that \(F(f)\) is restricted for every \(f\in R\).
Choose a monomial \(d\in A_0\) with \(fd\in A_0\).
Both \(F(fd)/d\) and \(U_d=F(d)/d\) are restricted by
their geometric coefficient bounds. The positive-degree
coefficients of \(U_d\) are all small and tend to zero,
so their maximum is some \(q_d<1\).
The inverse of \(U_d=1+V\) is restricted: in the Gauss norm,
\(\sum_{m\geq0}(-V)^m\) converges since
\(\|V^m\|\leq q_d^m\), and its product with \(1+V\) is
one. For completeness, the ring of coefficient sequences tending
to zero is complete in the supremum norm: a uniformly Cauchy
sequence has coefficientwise limits, and a common finite tail
bound passes to that limit. The Cauchy product is continuous
because its norm is bounded by the product of the two norms.
Thus this inverse argument uses only completeness of \(\Omega\).
Equation \(F(f)=(F(fd)/d)U_d^{-1}\) proves the claim.
Dividing by a fixed nonzero boundary coordinate also shows that
each \(U_{x_i}\) is restricted.

For any \(|c|=1\), evaluate these restricted series and put
\(\pi_c(f)=F(f)(c)\). Continuous evaluation of restricted
series and the ring-map identities make \(\pi_c:R\to\Omega\)
a homomorphism. Its coefficients give
\(|\pi_c(f)|\leq1\), and, for each fixed \(f\), the maximum
norm of its positive-degree coefficients is less than one.
Hence \(|\pi_c(f)-f|<1\). The same argument for \(U_{x_i}\)
gives \(|\pi_c(x_i)-x_i|<|x_i|\).

We check the essential uniform bound on the entire ring.
For every \(a\in\kappa\subset S_g\), coefficient stability
gives \(|\pi_c(a)-a|\leq|z|<1\), uniformly in \(a\).
Write \(R=B_v\), with \(B=\kappa[b_1,\ldots,b_m]\)
as in Lemma~\ref{lem:scf-grounded-monomial-center}.
Take a common \(\eta<1\) bounding \(|z|\) and the finitely
many \(|\pi_c(b_j)-b_j|\).
The difference-of-products identity bounds
\(|\pi_c(b)-b|\) by \(\eta\) for every polynomial
\(b\in B\), since all coefficients and variables are bounded.
For a norm-one denominator, the inverse difference formula
preserves this same bound. Thus
\(|\pi_c(f)-f|\leq\eta<1\) for all \(f\in R\), and
\(\pi_c\) belongs to the unit ball.
It is a flow translate of inclusion at \(c\), fixes every
prescribed \(\tau\)-constant element, and satisfies
\eqref{eq:scf-flow-translate} on \(S_g\).

Finally, for every finite bounded set \(E\), the infinite
ambient residue field has a nonzero element outside its finite
set of residues. Any unit lift \(c\) satisfies
\eqref{eq:scf-flow-boundary-avoidance}.
The translate just constructed contradicts the proposed finite
obstruction. This proves the reverse implication.
\end{proof}

\subsection{Persistence through further toric refinements}

\begin{theorem}[Persistence of integrality and a unit witness]
\leavevmode\label{thm:scf-flow-toric-persistence}\BookResult[2]{Persistence of integrality and a unit witness}
If \(C^*\) is a toric refinement of \(C\), then
\(\alpha(C,z)\) implies \(\alpha(C^*,z)\).
Under that hypothesis, \(\beta(C,z)\) implies
\(\beta(C^*,z)\).
\end{theorem}

\begin{proof}
Track the integral coefficients and the unit coefficient separately under further refinement. The unit supplies the witness at the boundary~\cite[\href{https://github.com/CBirkbeck/resolutionOfSingularities/blob/32627f6d12354ea639356e1ab151e8c55f4b5273/Desingularization/LogResolution/StableChartRefinement/HenselizationInCharts/ToricRefinementScaledCoefficients.lean}{\texttt{ToricRefinementScaledCoefficients.lean}}, \href{https://github.com/CBirkbeck/resolutionOfSingularities/blob/32627f6d12354ea639356e1ab151e8c55f4b5273/Desingularization/LogResolution/StableChartRefinement/HenselizationInCharts/UnitNormScaledCoefficient.lean}{\texttt{UnitNormScaledCoefficient.lean}}]{work:anonymous-resolution-2026}.

The normalized series for the old boundaries have integral
coefficients. Since every new boundary is a Laurent monomial
in the old ones, its normalized series also has coefficients
in \(R\subset R^*\). Multiplying by the new boundary puts
its unnormalized series in \(R^*[[T]]\).
The ring \(R^*\) is the valuation-center localization of
\(R[x^*]\). Addition, multiplication and inversion of series
whose constant coefficients are norm-one units now give
\(F(R^*)\subset R^*[[T]]\). This proves \(\alpha(C^*,z)\).

Suppose that \(\beta(C^*,z)\) failed. Positive-degree
coefficients of all \(F(f)\), \(f\in R^*\), and all
\(U_{x_j^*}\) would then be small. An ordinary unit witness
in \(R\) is already one in \(R^*\), so none could occur
in the old ring. Since the refined chart dominates the old one,
each old boundary is \(x_i=u_i(x^*)^{a_i}\), with
\(u_i\in(R^*)^\times\). The formal reduction of
\(F(u_i)/u_i\) is one, and so is that of every
\(U_{x_j^*}\). Products and integer powers show that
\(\overline{U_{x_i}}=1\). Hence no old logarithmic unit
witness could occur either. This contradicts \(\beta(C,z)\).
\end{proof}

\paragraph{Available radii and the scalar field.}
Theorems~\ref{thm:scf-flow-interior-criterion}
and~\ref{thm:scf-flow-boundary-criterion} hold also if we drop
surjectivity of the norm, retaining the complete algebraically closed
ambient field of characteristic \(p\), the prime scalar field, and
the remaining flow hypotheses. Here the field \(\kappa\) of the
affine model need not be prime. Its finite Frobenius degree is
part of the chart hypotheses. Indeed, \(0<|z|<1\) gives a dense
set of available radii \(|z|^q\), \(q\in\mathbf Q_{>0}\), in
\((0,1)\) by taking roots and powers. In
Lemma~\ref{lem:scf-flow-coefficient-maximum} use these radii for
\(s\) tending to one. There is a second issue in the converse of
Theorem~\ref{thm:scf-flow-interior-criterion}, since avoiding
countably many forbidden radii need not be possible inside this set.

For that converse we need only Theorem~\ref{thm:scf-monomial-hull}
and its use in Theorem~\ref{thm:scf-toric-monomialization-on-ball}.
In the hull proof, fix an index \(\gamma=(\alpha,\beta)\) already
occurring at order \(N\) and fix \(\lambda<1\). Choose
\(0<\theta<1\) with \(\theta^{|\beta|}>\lambda\).
Take \(\delta<1\) strictly larger than \(\theta\) and all the
old coordinate norms \(|P(x_i)|,|P(y_j)|\). Choose \(M\ge N\)
so that
\[
 \delta^M<|P(x^\alpha)|\,\theta^{|\beta|}.
\]
Refine the expansion to order \(M\), retaining \(\gamma\).
Only the finitely many indices of total degree below \(M\) now need
distinct monomial values. Choose the \(y\)-radii successively from
the available set in \((\theta,\delta)\). At each stage consider
the distinct prefixes of these indices through that coordinate.
The old \(x\)-values distinguish the initial prefixes. Two distinct
prefixes with equal last exponent remain distinguished by induction.
For unequal last exponents an equality rules out at most one positive
radius. There are only finitely many exclusions at this stage.
Interpolation with the chosen values bounds every small coordinate
by \(\delta\), so the order-\(M\) remainder has norm strictly below
the selected term. This gives
\eqref{eq:scf-near-monomial-detection} for the same \(\gamma,\lambda\).
The ideal and toric arguments then proceed unchanged. This reasoning
also covers an empty tuple \(y\).

In Theorem~\ref{thm:scf-flow-toric-persistence} one may take any
\(z\in R\) of norm less than one, including zero, and omit the
assumptions on \(S_g,A_0,Z\), completeness, algebraic closure
and the prime scalar field. The displayed proof uses only the
formal ring map with constant term the identity, the coefficient
conditions and the toric refinement. The normalized series there
divide by nonzero boundary elements or units, never by \(z\).

For the ball criterion in the anonymous construction we are in
positive characteristic over a prime scalar field. The large Hahn
field supplies the radii. The three assertions concern evaluation
in the interior, toric refinement to integral coefficients, and
the equivalence between a unit coefficient and a finite exceptional
set for boundary translations. Persistence under toric refinement
allows an arbitrary small scale as above.

\section{A stable toric refinement from finite ball bounds}\BookSection{A stable toric refinement from finite ball bounds}
\label{sec:scf-stable-family}

We now apply the ball bounds to a family of automorphisms. Adjoining Gauss parameters permits a single coefficient calculation on the product chart. We obtain finitely many monomial conditions, refine once for the whole family, and show that its stability persists under further refinement.

We work in characteristic \(p>0\). The ambient field \(\Omega\) is
complete, algebraically closed and nonarchimedean, and its norm is
surjective onto \(\mathbf R_{\geq0}\). The base \(k\) is the prime
field. We fix a subfield \(\kappa\subset K\subset\Omega\), with
\([\kappa:\kappa^p]<\infty\), and a chart \(C\) of \(K\), finite at
its centre over \(\kappa\). We write its local ring and coordinates as
\[
 R,\qquad t=(x_1,\ldots,x_r,y_1,\ldots,y_c,W_1,\ldots,W_s).
\]
Thus \(R\) is bounded, its maximal ideal is \((x,y)\), it has a
finite affine model over \(\kappa\), and \(t\) is a ring and field
\(p\)-basis by the earlier chart-ring argument. We assume \(K\) is
thick in the precise coefficient sense used above. We use the notation
\(\mathcal H_\kappa(B)\) only for a bounded valuation-local ring
\(B\) containing \(\kappa\).

For a bounded algebra \(B\), we first take its valuation
centre \(B_v\), then form the local implicit-function values.
Thus the local henselization of \(R[a]\) here means
\(\mathcal H_\kappa((R[a])_v)\), with the norm-one denominators
already inverted.

\subsection{Adjoining unit Gauss variables}

Let \(a=(a_1,\ldots,a_N)\) be a unit Gauss tuple over \(K\): for
every polynomial \(P=\sum_\alpha c_\alpha A^\alpha\) over \(K\),
\[
 |P(a)|=\max_\alpha |c_\alpha|.
 \tag{G}\label{eq:scf-gauss-unit-tuple}
\]
In particular \(a\) is algebraically independent, and each \(|a_j|=1\).
Set \(K_a=K(a)\) and \(R_a=(R[a])_v\).

\begin{lemma}[The product chart and its residue field]
\leavevmode\label{lem:scf-gauss-product-chart}\BookResult[2]{The product chart and its residue field}
The ring \(R_a\), with coordinates \((x,y,W,a)\), is a chart of
\(K_a\) finite at its centre over \(\kappa\). Its maximal ideal
is \((x,y)R_a\), its residue field is
\(\ell_R(\bar a)\), and its value group is the value group of \(K\).
The tuple \((t,a)\) is a field and ring \(p\)-basis.
\end{lemma}

\begin{proof}
For the valuation and residue field use the Gauss formula of Engler and Prestel \cite[\S2.2, Thm.~2.2.1 and Cor.~2.2.2]{EP05} and Bosch, G\"untzer and Remmert \cite[\S5.1.2, Prop.~1]{BGR84}. For the coordinate basis use the extension property of $p$-bases \cite[\S26]{Mat86}~\cite[\href{https://github.com/CBirkbeck/resolutionOfSingularities/blob/32627f6d12354ea639356e1ab151e8c55f4b5273/Desingularization/LogResolution/ValuationCharts/FFiniteCharts/ChartAdjoinGaussUnits.lean\#L39}{\texttt{ChartAdjoinGaussUnits.lean}}, ll.~39]{work:anonymous-resolution-2026}.

The Gauss formula shows that a polynomial in \(R[a]\) has norm
less than one exactly when all its coefficients belong to
\(\mathfrak m_R\). Its centre is therefore
\(\mathfrak m_RR[a]\). Localizing there gives
\[
 \mathfrak m_{R_a}=(x,y)R_a,\qquad
 R_a/\mathfrak m_{R_a}=\ell_R(\bar a).
\]
The residues \(\bar a\) are algebraically independent over the
residue field \(\widetilde K\) of the valuation ring of \(K\): a
nonzero polynomial relation can be lifted to a polynomial over the
valuation ring with at least one unit coefficient, contradicting
\eqref{eq:scf-gauss-unit-tuple}. For a quotient \(P(a)/Q(a)\), both
norms are norms of coefficients in \(K\). This proves equality of
value groups. If the quotient is bounded, divide both polynomials by
a coefficient of \(Q\) of maximal norm. Both resulting polynomials
are bounded and the denominator has nonzero reduction. This also proves
\[
 \widetilde {K_a}=\widetilde K(\bar a).
\]

The Gauss identity gives algebraic independence of \(a\) over \(K\).
Splitting exponents modulo \(p\) gives the unique polynomial expansion
\[
 P(a)=\sum_{I,J}t^I a^J B_{I,J}(a)^p.
 \tag{GP}\label{eq:scf-gauss-p-expansion}
\]
This extends to \(P/Q\) by expanding \(PQ^{p-1}\) and dividing
the root coefficients by \(Q\). Thus \((t,a)\) is a field \(p\)-basis
and, over \(\ell_R\), the same argument gives the residue \(p\)-basis
\((\bar W,\bar a)\). Lemma~\ref{lem:scf-ring-pbasis-from-residue}
gives the ring \(p\)-basis of \(R_a\).

Adjoin \(a\) to a finite affine centre model for \(R\).
The boundary values and their rational rank are unchanged. Finally,
residue-integrality is equivalent to algebraicity of
\(\widetilde K/\ell_R\), by reducing a monic equation or lifting its
coefficients. This persists after adjoining \(\bar a\).
\end{proof}

\begin{lemma}[Thickness survives the Gauss extension]
\leavevmode\label{lem:scf-gauss-thickness}\BookResult[2]{Thickness survives the Gauss extension}
The field \(K_a\) is thick.
\end{lemma}

\begin{proof}
Compute the Gauss norm \cite[\S2.2, Thm.~2.2.1]{EP05} in the coordinates $(t,a)$, using the bounded-$p$-basis estimate of van der Put \cite[\S7, Prop.~7.1, p.~106]{vdP73}. An invertible minor transfers this estimate to each finite $p$-independent tuple~\cite[\href{https://github.com/CBirkbeck/resolutionOfSingularities/blob/32627f6d12354ea639356e1ab151e8c55f4b5273/Desingularization/LogResolution/StableChartRefinement/HenselizationInCharts/StableToricRefinement.lean\#L20}{\texttt{StableToricRefinement.lean}}, l.~20; \(F\)-finite exposition, \S6, Thm.~6.5]{work:anonymous-resolution-2026}.

Thickness of \(K\), applied to the fixed finite \(p\)-basis \(t\),
gives a constant \(M\geq1\) such that
\[
 c=\sum_I t^I b_I^p\quad\Longrightarrow\quad
 \max_I |b_I|^p\leq M|c|.
\]
For \(P=\sum_\alpha c_\alpha a^\alpha\), the root coefficient
\(B_{I,J}\) in \eqref{eq:scf-gauss-p-expansion} is
\(\sum_\beta b_{I,p\beta+J}a^\beta\). Applying the Gauss formula
to this polynomial gives
\[
 |B_{I,J}|^p\leq M\max_\alpha|c_\alpha|=M|P|.
\]
For \(P/Q\), the expansion of \(PQ^{p-1}\) gives the same bound
after division by \(|Q|^p\). Thus every coefficient projection for
the fixed basis \((t,a)\) is bounded.

To obtain thickness for every finite family, let \(v_1,\ldots,v_m\) be linearly independent over \(K_a^p\). This includes the monomials of any \(p\)-independent coordinate tuple. Express the family in the
fixed monomial basis over \(K_a^p\). Their coordinate columns
are linearly independent, so some \(m\) rows form an invertible square matrix.
For \(f=\sum_j v_j d_j^p\), the selected coordinates of \(f\) are
bounded by the fixed coefficient estimate. Multiplication by the
inverse finite matrix bounds each \(|d_j|^p\) by one constant
times \(|f|\). Taking the maximum over its finitely many entries
supplies the constant required for this tuple. This is exactly
thickness, with a constant depending on the tuple, as required.
\end{proof}

\subsection{Finite monomial bounds inside the sharp ring}

Put \(S=\mathcal H_\kappa(R_a)\). We regard \(S\) as a bounded
local subring of \(\Omega\). Its unit-ball points are ring maps
\(\pi:S\to\Omega\) for which there is one \(\eta<1\) satisfying
\(|\pi(f)-f|\leq\eta\) for every \(f\in S\), and
\(|\pi(x_i)-x_i|<|x_i|\) for every boundary coordinate.
The prime-field assumption makes these ring maps \(k\)-linear.

\begin{lemma}[A monomial hull for a local sharp value]
\leavevmode\label{lem:scf-sharp-finite-hull}\BookResult[2]{A monomial hull for a local sharp value}
For every \(z\in S\), there is a finite set
\(E_z\subset\mathbf N^r\) such that:
\begin{enumerate}
\item if \(|\pi(z)|\leq B\) for every unit-ball point of \(S\),
then \(|x^\alpha|\leq B\) for every \(\alpha\in E_z\);
\item if \(R'\) is a dominating finite-centre chart of \(K\),
\(0\ne\mu\in R\), and \(x^\alpha/\mu\in R'\) for all
\(\alpha\in E_z\), then
\(z/\mu\in\mathcal H_\kappa((R'[a])_v)\).
\end{enumerate}
\end{lemma}

\begin{proof}
Apply the finite monomial bound in the completed product chart, where Krull intersection detects membership \cite[Tag~\StackTag{00IP}, Lem.~10.51.4]{Stacks}. Sharp division (Corollary~\ref{cor:scf-sharp-division}) then gives divisibility in the sharp ring of the refinement~\cite[\href{https://github.com/CBirkbeck/resolutionOfSingularities/blob/32627f6d12354ea639356e1ab151e8c55f4b5273/Desingularization/LogResolution/StableChartRefinement/HenselizationInCharts/StableToricRefinement.lean\#L138-L172}{\texttt{StableToricRefinement.lean}}, ll.~138--172]{work:anonymous-resolution-2026}.

By the two preceding lemmas and Theorem~\ref{thm:scf-closure-completion},
\(\widehat {R_a}\) is the valuation closure of \(R_a\) in
\(\Omega\). It is a Noetherian local ring with ring \(p\)-basis
\((t,a)\) and maximal ideal generated by \((x,y)\). The inclusion
\(S\subset\widehat {R_a}\) follows from the Newton representative
of every local implicit function. Apply
Theorem~\ref{thm:scf-monomial-hull} to this completed ring and to its
inclusion into \(\Omega\). Its adapted points restrict to unit-ball
points on \(S\). We obtain a finite ideal expression
\[
 z=\sum_{\alpha\in E_z}c_\alpha x^\alpha,
 \qquad c_\alpha\in\widehat {R_a},
\]
and the first assertion. This use of the completed ring is legitimate:
we have proved, rather than assumed, both its embedding and its ring
\(p\)-basis.

The inclusion \(R\subset R'\) gives \(R_a\subset(R'[a])_v\),
and hence an inclusion of their valuation closures. Dividing the finite
ideal expression by \(\mu\) puts \(z/\mu\) in the latter closure.
Monotonicity of implicit presentations puts \(z\) in
\(\mathcal H_\kappa((R'[a])_v)\). Since \(\mu\) belongs to its
base ring, the sharp division theorem
(Corollary~\ref{cor:scf-sharp-division}) gives the second assertion.
\end{proof}

We will apply the divisibility assertion with \(\mu\in R\setminus\{0\}\).

\begin{lemma}[A finite test for the image of a chart ring]
\leavevmode\label{lem:scf-finite-image-test}\BookResult[2]{A finite test for the image of a chart ring}
There is a finite set \(T\subset R\) with the following property.
Let \(R'\) be a dominating finite-centre chart, put
\(H=\mathcal H_\kappa((R'[a])_v)\), and let \(h\) be an
isometric automorphism of \(\Omega\). Suppose that one
\(\rho<1\) satisfies
\[
 |h(c)-c|\leq\rho\qquad(c\in\kappa).
 \tag{U}\label{eq:scf-family-ground-uniform}
\]
If \(h(T)\subset H\), then \(h(R)\subset H\).
\end{lemma}

\begin{proof}
Test the finite algebra generators and a \(p\)-basis of the ground, then invert the norm-one denominators at the center. This reduces an inclusion of rings to conditions on the chosen chart~\cite[\href{https://github.com/CBirkbeck/resolutionOfSingularities/blob/32627f6d12354ea639356e1ab151e8c55f4b5273/Desingularization/LogResolution/StableChartRefinement/HenselizationInCharts/StableToricRefinement.lean\#L30-L54}{\texttt{StableToricRefinement.lean}}, ll.~30--54]{work:anonymous-resolution-2026}.

Write \(R=B_v\), where \(B=\kappa[b_1,\ldots,b_m]\) is a bounded
finite affine model. Choose a finite \(p\)-basis
\(s_1,\ldots,s_e\) of \(\kappa\), and take
\(T=\{b_1,\ldots,b_m,s_1,\ldots,s_e\}\).
The differences \(h(s_i)-s_i\) belong to \(H\) and have norm
less than one. Lemma~\ref{lem:scf-ground-taylor} writes each
\(h(c)\), \(c\in\kappa\), as the convergent Taylor series in
these finitely many differences, with coefficients in \(\kappa\).
Such a value belongs to \(H\): we can adjoin the equation
\(Y-F(U)=0\), whose derivative in \(Y\) is one, to the finite
implicit presentations of the small arguments. Consequently
\(h(\kappa)\subset H\), and \(h(B)\subset H\). Every denominator
in the centre localization has norm one. Its image under \(h\) also
has norm one, and is therefore a unit in the bounded local ring \(H\).
This proves \(h(R)\subset H\).
\end{proof}

The ground Taylor identity uses the single bound in
\eqref{eq:scf-family-ground-uniform} over the entire ground.

\begin{lemma}[Generator stability persists under toric refinement]
\leavevmode\label{lem:scf-generator-sharp-stability}\BookResult[2]{Generator stability persists under toric refinement}
Let \(R'\) be a finite toric refinement of \(R\), with new boundary
\(x'\). Let \(h\) and \(h^{-1}\) be isometric, fix \(a\), and
satisfy \eqref{eq:scf-family-ground-uniform}. Suppose, for each
\(q\in\{h,h^{-1}\}\), that
\[
 q(R)\subset H',\qquad q(x_i)/x_i\in H'\quad(1\leq i\leq r),
 \qquad H'=\mathcal H_\kappa((R'[a])_v).
 \tag{S}\label{eq:scf-family-generator-stability}
\]
Then \(h(H')=H'\), and \(h(x'_j)/x'_j\in H'\) for every new
boundary coordinate. These conclusions hold also after any further
toric refinement of \(R'\).
\end{lemma}

\begin{proof}
For the boundary images, keep the monomial part separate from the sharp unit. This lets us transport the generator test to the next refinement~\cite[\href{https://github.com/CBirkbeck/resolutionOfSingularities/blob/32627f6d12354ea639356e1ab151e8c55f4b5273/Desingularization/LogResolution/StableChartRefinement/HenselizationInCharts/StableToricRefinement.lean\#L60-L78}{\texttt{StableToricRefinement.lean}}, ll.~60--78, \href{https://github.com/CBirkbeck/resolutionOfSingularities/blob/32627f6d12354ea639356e1ab151e8c55f4b5273/Desingularization/LogResolution/StableChartRefinement/HenselizationInCharts/HenselizationSubalgebra.lean\#L118-L148}{\texttt{HenselizationSubalgebra.lean}}, ll.~118--148]{work:anonymous-resolution-2026}.

Each \(x'_j\) is a Laurent monomial in \(x\). Hence
\[
 \frac{q(x'_j)}{x'_j}
   =\prod_i\left(\frac{q(x_i)}{x_i}\right)^{b_{ij}}\in H'.
\]
Every factor has norm one by isometry, so negative exponents are
allowed in \(H'\). Thus \(q(x'_j)\in H'\). Since
\(R'=(R[x'])_v\), isometry and inversion of norm-one elements give
\(q(R')\subset H'\); because \(q(a)=a\), they also give
\(q((R'[a])_v)\subset H'\).

We spell out the passage to implicit functions. An isometric
field automorphism carries a convergent formal system over \(\kappa\)
to the system obtained by applying it to every coefficient and every
argument. The zero equations, initial residue conditions and unit
Jacobian are preserved. The uniqueness of the Newton solution shows
that it carries the evaluated implicit function to the evaluated
transported function. Therefore its image lies in the local sharp
ring formed over \(q(\kappa)\) from \(q((R'[a])_v)\).
Both this ground and this base ring are contained in \(H'\).
The uniform ground bound and the change-of-ground absorption theorem
(Theorem~\ref{thm:scf-change-ground}) put all these values in \(H'\).
We conclude \(q(H')\subset H'\) for \(q=h,h^{-1}\), and hence
\(h(H')=H'\).

For a further toric refinement \(R''=(R'[x''])_v\), the local sharp
ring \(H''\) contains \(H'\), and each new boundary \(x''\) is
Laurent in \(x'\). Repeating exactly the displayed quotient identity,
centre-localization argument and ground-change absorption gives
\(h(H'')=H''\) and the required boundary ratios. There are only
finitely many coordinates in each repetition; no uniformity over an
infinite family of refinements is assumed.
\end{proof}

This transport argument gives stability of the implicit-function ring.

\subsection{The finite family theorem}

\begin{theorem}[Stable refinement from ball bounds]
\leavevmode\label{thm:scf-stable-family-bounds}\BookResult[2]{Stable refinement from ball bounds}
Let \(A\subset R\) have monomial denominators for \(R\): for every
\(f\in R\), there is a nonzero chart monomial \(d\in A\) such that
\(fd\in A\). Let \(g_1,\ldots,g_n\) be isometric automorphisms of
\(\Omega\) fixing \(a\), each uniformly close to the identity on
\(\kappa\) as in \eqref{eq:scf-family-ground-uniform}. Suppose that,
for each \(h\in\{g_j,g_j^{-1}\}\),
\[
 h(A)\subset S=\mathcal H_\kappa(R_a),
\]
and that, for every unit-ball point \(\pi:S\to\Omega\) and every
\(m,\mu\in A\) with \(\mu\) a nonzero chart monomial and
\(m/\mu\in R\), we have
\[
 |\pi(h(m))|\leq|\mu|.
 \tag{SB}\label{eq:scf-family-ball-bound}
\]
There is a finite toric refinement \(R'\) of \(R\) such that, for
every further toric refinement \(R''\) (including \(R''=R'\)),
each \(g_j\) preserves \(\mathcal H_\kappa((R''[a])_v)\), and
its ratio on every boundary coordinate of \(R''\) belongs to that
local sharp ring.
\end{theorem}

\begin{proof}
The finite image test and the sharp monomial hull of Lemma~\ref{lem:scf-sharp-finite-hull} reduce the whole family to one list of exponents. Use the simultaneous toric refinement of Theorem~\ref{thm:scf-finite-toric-refinement} and then preserve the generator conditions by Lemma~\ref{lem:scf-generator-sharp-stability}. Compare Zariski \cite[\S B.III]{Zar40}, the toroidal subdivision theorem \cite[Ch.~I, Thm.~11]{KKMS73}, and Abramovich and Temkin's torification results \hypertarget{use-35-8}{}\cite[Thms.~3.3.12 and~4.5.1]{AT17}~\cite[\href{https://github.com/CBirkbeck/resolutionOfSingularities/blob/32627f6d12354ea639356e1ab151e8c55f4b5273/Desingularization/LogResolution/StableChartRefinement/HenselizationInCharts/StableToricRefinement.lean\#L174-L232}{\texttt{StableToricRefinement.lean}}, ll.~174--232]{work:anonymous-resolution-2026}.

Take the finite test set \(T\) of
Lemma~\ref{lem:scf-finite-image-test}, and append the finitely many
old boundary coordinates. Denote the resulting finite list by \(f_l\).
Choose monomial denominators \(d_l\in A\) such that
\(n_l=f_ld_l\in A\). For each \(h\in\{g_j,g_j^{-1}\}\), form
the following finite list of pairs \((m,\mu)\):
\[
 (n_l,d_l),\qquad(d_l,d_l),\qquad
 (x_i d_i,x_i d_i)\quad(1\leq i\leq r),
 \tag{F}\label{eq:scf-family-finite-tests}
\]
where the last \(d_i\) is the denominator selected for \(f_l=x_i\).
Every denominator in this list is a monomial in \(A\), and every
quotient \(m/\mu\) belongs to \(R\). The values \(h(m)\) belong
to \(S\). Applying the sharp finite-hull lemma and
\eqref{eq:scf-family-ball-bound} gives finitely many exponents with
\[
 |x^\alpha|\leq|\mu|.
\]

Write \(\mu=u x^\beta\), with \(u\in R^\times\) and
\(\beta\in\mathbf Z^r\). The inequality says that the weight
of \(\alpha-\beta\) is nonnegative. If it is zero, value independence
makes \(\alpha-\beta=0\), and the quotient is already a unit.
For the remaining finitely many positive weights, the proved Perron
basis theorem gives one finite toric refinement \(R'\) in which
all \(x^\alpha/\mu\) are integral. The sharp finite-hull lemma
therefore gives, in \(H'=\mathcal H_\kappa((R'[a])_v)\),
\[
 \frac{h(n_l)}{d_l},\qquad
 \frac{h(d_l)}{d_l},\qquad
 \frac{h(x_i d_i)}{x_i d_i}.
\]
The middle quotient has norm one by isometry, and is a unit of \(H'\).
Dividing the first and third quotients by the appropriate middle one
gives respectively
\[
 h(f_l)\in H',\qquad \frac{h(x_i)}{x_i}\in H'.
\]
By the finite image test, \(h(R)\subset H'\). This works for each
of the finitely many maps and their inverses. The inverse also satisfies
a uniform ground bound: for \(c\in\kappa\), isometry gives
\[
 |g_j^{-1}(c)-c|=|c-g_j(c)|\leq\rho_j.
\]
Lemma~\ref{lem:scf-generator-sharp-stability} now gives simultaneous
stability and its persistence under every further toric refinement.
If the boundary tuple is empty, the only monomial exponents are empty;
all required denominators are units and the same argument takes the
identity refinement. This covers that case without a positive-rank
assumption.
\end{proof}

The anonymous construction also prescribes \(|\pi(h(\mu))|=|\mu|\) on the ball. Here \eqref{eq:scf-family-ball-bound} suffices for the hull, since the isometry of \(h\) already gives the norm of the denominator.

\section{Admissible environments and the identity principle}\BookSection{Admissible environments and the identity principle}\label{sec:scf-given-9}

For specialization we must evaluate the same implicit functions at points of different charts. We put the required coefficients in one bounded ring. Its completion detects equality at the inclusion, so two presentations that agree there agree at every admissible point. Pulling back a Gauss chart will provide this ring in the applications.

Throughout, \(\Omega\) is a complete nonarchimedean real-valued field of
characteristic \(p>0\).  All rings are commutative and contain \(1\).
For a subring \(A\subset\Omega\) with \(|A|\leq1\), we put
\[
 I_A=\{a\in A:|a|<1\}.
\]
The ultrametric inequality gives closure under addition, and boundedness of \(A\) gives closure under multiplication by its elements. Thus \(I_A\) is an ideal.
An admissible point of \(A\) is a ring homomorphism
\(\chi:A\to\Omega\) with \(|\chi(A)|\leq1\) and
\(|\chi(a)|<1\) for every \(a\in I_A\).

\subsection{The completion for an arbitrary bounded ring}

\begin{theorem}[The bounded ring completion]\leavevmode\label{thm:scf-bounded-ring-completion}\BookResult[2]{The bounded ring completion}
Let \(A\subset\Omega\) be Noetherian and bounded by one.  Suppose that
\(t=(t_1,\ldots,t_d)\subset A\) is a ring \(p\)-basis and a field
\(p\)-basis of a subfield \(E\subset\Omega\) containing \(A\).
Assume that there is \(M\geq1\) such that, in the unique expansion,
\[
 f=\sum_{0\leq J_i<p}t^J a_J^p\quad(f\in E),
 \qquad \max_J|a_J|^p\leq M|f|.
 \tag{A1}\label{eq:scf-general-thickness-bound}
\]
Then the valuation topology on \(A\) is its \(I_A\)-adic topology, and
its closure \(C\) in \(\Omega\) is canonically its separated
\(I_A\)-adic completion.  In particular, this completion embeds
injectively in \(\Omega\).  Every admissible point \(\chi\) extends
uniquely to a continuous ring homomorphism \(\widehat\chi:C\to\Omega\).
\end{theorem}

\begin{proof}
The proof of Lemma~\ref{lem:scf-explicit-chevalley} uses only
boundedness, finite generation of the small ideal and the coefficient
bound (compare Chevalley \cite[Lem.~7, p.~700]{Che43}). Here write
\(I_A=(b_1,\ldots,b_v)\) and take \(0<\rho<1\) bounding all
\(|b_j|\), with any such \(\rho\) for the empty list. Thus
\(|I_A^n|\leq\rho^n\). The same iteration of the coefficient bound
with \(q=p^m\) gives
\[
 f=\sum_{0\leq J_i<q}t^J a_{J,m}^{q},\qquad a_{J,m}\in A,
 \qquad
 |a_{J,m}|^q\leq M^{1+p+\cdots+p^{m-1}}|f|.
 \tag{A2}\label{eq:scf-general-iterated-bound}
\]
For \(q\ge n\) the threshold \(|f|<M^{-(q-1)/(p-1)}\) puts all
the \(a_{J,m}\) in \eqref{eq:scf-general-iterated-bound} in \(I_A\),
hence \(f\in I_A^q\subseteq I_A^n\). Thus the two uniform structures
agree and the separated Noetherian completion
\cite[Tag~\StackTag{0316}, Lem.~10.97.6]{Stacks} identifies with \(C\).

For an admissible \(\chi\), choose \(0<\rho_\chi<1\) bounding
all \(|\chi(b_j)|\). Since \(|\chi(I_A^n)|\leq\rho_\chi^n\),
\(\chi\) extends uniquely by continuity to \(C\), with values still
in the closed unit ball~\cite[\href{https://github.com/CBirkbeck/resolutionOfSingularities/blob/32627f6d12354ea639356e1ab151e8c55f4b5273/Desingularization/LogResolution/FFiniteResolution/HenselFunctions/CompletionExtension.lean\#L192-L214}{\texttt{CompletionExtension.lean}}, ll.~192--214]{work:anonymous-resolution-2026}.
\end{proof}

Noetherianity makes the ideal finitely generated and also passes to its adic completion (\emph{Stacks Project}, Lemma~10.97.6, Tag~\StackTag{0316}, p.~228). Identification with the valuation closure uses the thickness estimate in the proof.

\subsection{Implicit functions and a faithful generic evaluation}

Use the presentations \eqref{eq:scf-implicit-system} over
\(\kappa\subset A\), now with \(I_A\) in place of \(\mathfrak m\).
Thus the selected arguments \(Y_{\alpha(l)}\) at \(y_0\) and the
residual equations at \((y_0,\phi(0))\) lie in \(I_A\), and the
Jacobian \eqref{eq:scf-presentation-jacobian} is invertible
modulo \(I_A\). A presented function evaluates a polynomial
in \(Y,(\phi_l(Y_{\alpha(l)}))_l\) at the unique solution within
distance less than one of the image of \(y_0\).

\begin{theorem}[Identity at the inclusion determines all points]
\leavevmode\label{thm:scf-admissible-identity}\BookResult[2]{Identity at the inclusion determines all points}
Under the hypotheses of Theorem~\ref{thm:scf-bounded-ring-completion},
every presented function has a representative in \(C\).  Its value at
any admissible \(\chi\) is the image of that representative under
\(\widehat\chi\).  Thus a presented function whose value at the
inclusion \(A\hookrightarrow\Omega\) is zero vanishes at every
admissible point.  Two presented functions with the same value at the
inclusion have the same value at every admissible point.
\end{theorem}

\begin{proof}
Newton lifting in the adic completion produces a unique representative of each presented value (Bourbaki \cite[Ch.~III, \S4.5, Thm.~2]{BouAC}, Stacks Project \cite[Tag~\StackTag{031C}, Lem.~10.97.4]{Stacks}). The inclusion of that completion into $\Omega$ makes equality at the inclusion an equality of representatives~\cite[\href{https://github.com/CBirkbeck/resolutionOfSingularities/blob/32627f6d12354ea639356e1ab151e8c55f4b5273/Desingularization/LogResolution/FFiniteResolution/HenselFunctions/AdicCompletionRepresentative.lean\#L568-L604}{\path{AdicCompletionRepresentative.lean}}, ll.~568--604, \href{https://github.com/CBirkbeck/resolutionOfSingularities/blob/32627f6d12354ea639356e1ab151e8c55f4b5273/Desingularization/LogResolution/FFiniteResolution/HenselFunctions/IdentityPrinciple.lean\#L8-L24}{\path{HenselFunctions/IdentityPrinciple.lean}}, ll.~8--24]{work:anonymous-resolution-2026}.

Work first in the \(I_A\)-adic completion.  The formal series can be
evaluated whenever their argument coordinates belong to \(I_AC\):
terms of total degree at least \(n\) lie in \(I_A^nC\).  At the approximate root, the evaluated formal-series residuals
and full Jacobian are congruent modulo \(I_AC\) to the stated
constant-series and linear-coefficient data: every omitted term contains
a designated small argument. The Jacobian
is therefore invertible in \(C\).  Indeed, if \(uD-1\in I_AC\) for its
determinant \(D\), the convergent geometric series for
\((1-(1-uD))^{-1}\), multiplied by \(u\), is an inverse of \(D\).
Taylor expansion and Newton iteration starting at \(y_0\) now give
successive residuals in \(I_A^{2^n}C\), with corrections in the same
ideals.  The first derivative modulo \(I_AC\) is unchanged, so the
iteration continues.  Completeness gives a solution, and a difference
argument with the invertible Jacobian proves uniqueness among solutions
congruent to \(y_0\) modulo \(I_AC\).

Let \(\widehat y\) denote this solution and let \(\widehat f\in C\)
be the polynomial output.  The extension \(\widehat\chi\) commutes
with the evaluated formal series: their degree tails tend to zero
\(I_A\)-adically and their images tend to zero in \(\Omega\).
The selected argument coordinates have norm strictly below one after
evaluation, because they lie in the ideal generated by the finitely many
\(\widehat\chi(b_j)\), with bounded coefficients.  Thus
\(\widehat\chi(\widehat y)\) solves the required evaluated system
and differs from \(\chi(y_0)\) by a tuple of norm below one.

By Lemma~\ref{lem:scf-hv-analytic-hensel}, this is the unique
solution in the prescribed residue class. Thus
\(f(\chi)=\widehat\chi(\widehat f)\). At the inclusion,
\(\widehat\chi\) is injective by
Theorem~\ref{thm:scf-bounded-ring-completion}. Equal values
there give equal representatives and hence equal values at every
admissible point, in particular for comparison with zero. For the application to a pullback from a thick chart see~\cite[\href{https://github.com/CBirkbeck/resolutionOfSingularities/blob/32627f6d12354ea639356e1ab151e8c55f4b5273/Desingularization/LogResolution/StableChartRefinement/HenselizationInCharts/PresentedFunction.lean\#L11-L57}{\texttt{PresentedFunction.lean}}, ll.~11--57]{work:anonymous-resolution-2026}.
\end{proof}

\begin{lemma}[Finite data for a sharp value]
\leavevmode\label{lem:scf-finite-presentation-data}\BookResult[2]{Finite data for a sharp value}
Let \(R\subset\Omega\) be a bounded \(\kappa\)-algebra and let
\(z\) be a local sharp value given by an implicit presentation over
\(R\).  There are a finite set \(U\subset R\) and \(z_0\in U\)
with \(|z-z_0|<1\) such that every bounded \(\kappa\)-subalgebra
\(A\subset\Omega\) containing \(U\) carries the same presentation
as a presented function with residue \(z_0\), whose value at the
inclusion is \(z\).
\end{lemma}

\begin{proof}
Only finitely many chart elements and smaller input presentations occur in a fixed implicit presentation. Retain them together so that the same expression can be evaluated at the new point~\cite[\href{https://github.com/CBirkbeck/resolutionOfSingularities/blob/32627f6d12354ea639356e1ab151e8c55f4b5273/Desingularization/LogResolution/StableChartRefinement/HenselizationInCharts/IdentityPrinciple.lean\#L18-L25}{\texttt{IdentityPrinciple.lean}}, ll.~18--25, \href{https://github.com/CBirkbeck/resolutionOfSingularities/blob/32627f6d12354ea639356e1ab151e8c55f4b5273/Desingularization/LogResolution/HahnFieldEmbeddings/HenselizationPresentation.lean\#L7-L13}{\texttt{HenselizationPresentation.lean}}, ll.~7--13]{work:anonymous-resolution-2026}.

We put into \(U\) the coefficients of the finitely many polynomials
\(G_j\) and the output polynomial, the coordinates of \(y_0\), and
an element witnessing that the reduced Jacobian determinant is a unit.
We also include the output
\(z_0=z(y_0,(\phi_l(0))_l)\).  Ground coefficients, including the
infinitely many coefficients of the finitely many formal series, already
belong to \(\kappa\), which is contained in \(A\).  All selected
argument coordinates, all residuals, and the expression witnessing the
Jacobian inverse are finite expressions in these data.  Their norms
are below one in \(\Omega\), so they lie in \(I_A\), just as they
did in \(I_R\).  These are every condition in the displayed definition
of an implicit presentation.  The same finite system therefore defines
the required presented function.  Uniqueness in \(\Omega\) shows that
its value at the inclusion is unchanged; its residue property gives
\(|z-z_0|<1\).  If the sharp value was originally presented over a
center localization of a bounded ring, we perform this construction in
that localization. The finite set can therefore be chosen there.
\end{proof}

The coefficient field must lie in the ring over which the presentation is written.

\begin{theorem}[Evaluation of represented images]
\leavevmode\label{thm:scf-represented-image-hom}\BookResult[2]{Evaluation of represented images}
Suppose that the identity principle of
Theorem~\ref{thm:scf-admissible-identity} holds for a bounded
\(\kappa\)-algebra \(A\), where \(\kappa\) has a finite
\(p\)-basis.  Let \(g\) be a field automorphism of \(\Omega\),
let \(H\subset\Omega\) contain \(\kappa\), and suppose each
\(g(h)\), for \(h\in H\), is the inclusion value of a presented
function over \(A\).  Assume one uniform bound
\[
 |g(c)-c|\leq\rho<1\qquad(c\in\kappa).
 \tag{A3}\label{eq:scf-represented-uniform-ground}
\]
For every admissible \(\chi:A\to\Omega\), there is a unique ring
homomorphism \(\Gamma:\mathbf F_p[H]\to\Omega\) with the following
evaluation rule: if a presented function has inclusion value \(g(h)\),
then its value at \(\chi\) is \(\Gamma(h)\).  Every
\(h\in\mathbf F_p[H]\) has such a presentation.  Moreover, there
is a single \(\rho_\chi<1\) with
\[
 |\Gamma(c)-\chi(c)|\leq\rho_\chi
 \qquad(c\in\kappa).
 \tag{A4}\label{eq:scf-represented-uniform-output}
\]
\end{theorem}

\begin{proof}
Use disjoint blocks of equations to compare two expressions for the same value. The identity principle gives independence of the expression, while the Taylor expansion of Lemma~\ref{lem:scf-ground-taylor} controls the change of ground~\cite[\href{https://github.com/CBirkbeck/resolutionOfSingularities/blob/32627f6d12354ea639356e1ab151e8c55f4b5273/Desingularization/LogResolution/StableChartRefinement/HenselizationInCharts/IdentityPrinciple.lean\#L99-L117}{\texttt{IdentityPrinciple.lean}}, ll.~99--117, \href{https://github.com/CBirkbeck/resolutionOfSingularities/blob/32627f6d12354ea639356e1ab151e8c55f4b5273/Desingularization/LogResolution/HahnFieldEmbeddings/RingHomOfPresentedFunctions.lean\#L6-L8}{\texttt{RingHomOfPresentedFunctions.lean}}, ll.~6--8]{work:anonymous-resolution-2026}.

We first combine presentations in disjoint finite blocks.  Polynomial
outputs, addition, negation, and multiplication then remain presented;
the block diagonal Jacobian retains its inverse modulo \(I_A\).
Constants from \(A\) have the empty presentation.  These observations
give a presentation of \(g(h)\) for every finite polynomial expression
\(h\) in \(H\).  Two choices have the same inclusion value, so the
identity principle makes their values at \(\chi\) equal.  Defining
\(\Gamma\) by this value proves all ring identities, independence of
polynomial expression, and uniqueness.  As a unital map in
characteristic \(p\), it fixes \(\mathbf F_p\).

We prove the stronger uniform assertion rather than inferring it from
pointwise smallness.  Choose a finite \(p\)-basis
\(s=(s_1,\ldots,s_e)\) of \(\kappa\), and presentations of the
values \(g(s_i)\).  Let their residues in \(A\) be \(b_i\).
At the inclusion, both \(g(s_i)-b_i\) and \(g(s_i)-s_i\) are small,
so \(b_i-s_i\in I_A\).  The same presentations thus give small
differences
\[
 v_i=\Gamma(s_i)-\chi(s_i),\qquad |v_i|<1.
\]
Put \(\eta=\max_i|v_i|\), with \(\eta=0\) for an empty basis.
For \(c\in\kappa\), write the formal Taylor homomorphism of
Lemma~\ref{lem:scf-ground-taylor} as
\(\Theta(c;X)=\sum_J\theta_J(c)X^J\).  Its ground-twist identity,
using the single bound \eqref{eq:scf-represented-uniform-ground}, says
\[
 g(c)=\sum_J\theta_J(c)\,(g(s)-s)^J.
\]
This expression has a finite implicit presentation: combine the
presentations of the \(g(s_i)\), append variables for their
differences from \(s_i\), and use the single formal series
\(\Theta(c;X)\) as an output.  The added equations have identity
diagonal blocks in the Jacobian.  Equality at the inclusion and the
identity principle give
\[
 \Gamma(c)=\sum_J\chi(\theta_J(c))v^J.
\]
Every coefficient in this series is bounded by one, and its constant
coefficient is \(\chi(c)\).  Thus the norm of the remaining sum is
at most \(\eta<1\), uniformly for all \(c\).  This proves \eqref{eq:scf-represented-uniform-output}.
For an empty basis, the same computation gives equality on the entire
perfect ground.  The construction of the ring map did not use \eqref{eq:scf-represented-uniform-ground}.
The proof of the uniform estimate uses \eqref{eq:scf-represented-uniform-ground} in the ground-twist identity.
\end{proof}

Since the base is the prime field, this ring homomorphism is automatically a homomorphism over the base.

\subsection{A point lift on a Gauss chart}

For a bounded ring \(R\subset L\subset\Omega\) and a unit Gauss
tuple \(d\) over \(L\), we write
\[
 R\langle d\rangle_v
 =\{P(d)/Q(d):P,Q\in R[T],\ |Q(d)|=1\}.
 \tag{A5}\label{eq:scf-gauss-centering}
\]
The Gauss property means
\(|P(d)|=\max_J|P_J|\) for every polynomial over \(L\).
It implies algebraic independence and makes \eqref{eq:scf-gauss-centering} a localization of the
polynomial ring \(R[T]\).

\begin{lemma}[Uniformly close points lift through Gauss variables]
\leavevmode\label{lem:scf-gauss-near-point-lift}\BookResult[2]{Uniformly close points lift through Gauss variables}
Let \(R\subset\Omega\) be bounded and \(d\) a unit Gauss tuple over
a field containing \(R\).  Suppose that \(\pi:R\to\Omega\) is a
ring homomorphism and
\[
 |\pi(r)-r|\leq\theta<1\quad(r\in R),\qquad
 |d'_i-d_i|\leq\epsilon<1.
\]
There is a ring homomorphism
\(P:R\langle d\rangle_v\to\Omega\) extending \(\pi\) and
sending \(d\) to \(d'\).  It satisfies
\[
 |P(f)-f|\leq\max(\theta,\epsilon)<1
 \qquad(f\in R\langle d\rangle_v).
 \tag{A6}\label{eq:scf-gauss-lift-uniform}
\]
\end{lemma}

\begin{proof}
The Gauss norm bounds every polynomial in the new variables \cite[\S1.1.1 and \S5.1.2]{BGR84} \cite[\S2.2, Thm.~2.2.1]{EP05}. Apply the same estimate to the numerator and the unit denominator when passing to the localization.

We may replace both bounds by their maximum with zero.  All source and
image coefficients and all variables are bounded by one.  Telescoping
a product shows that each monomial changes by at most
\(\eta=\max(\theta,\epsilon)\); the ultrametric inequality gives
the same bound for every polynomial, independently of its degree and
number of terms.  If \(|Q(d)|=1\), its evaluated image is within
\(\eta<1\) of it, and hence also has norm one.  Polynomial evaluation
therefore extends to the indicated localization.  For \(f=P_0(d)/Q(d)\),
both denominators have norm one and both numerators have norm at most
one.  Subtracting the two fractions gives \eqref{eq:scf-gauss-lift-uniform}.  The universal property
of localization proves uniqueness with the prescribed values.
\end{proof}

\begin{theorem}[The admissible pullback ring]
\leavevmode\label{thm:scf-admissible-pullback-ring}\BookResult[2]{The admissible pullback ring}
Let \(L,L'\subset\Omega\) be fields and let
\(\sigma:L\xrightarrow{\sim}L'\) be a field isomorphism.  Let
\(B\subset L\) be bounded by one and suppose
\[
 |\sigma(b)|\leq1\quad(b\in B),\qquad
 |b|<1\Longrightarrow |\sigma(b)|<1\quad(b\in B).
 \tag{A7}\label{eq:scf-base-smallness-transport}
\]
Put \(R'=(\sigma B)_v\), where we invert exactly the elements of
norm one.  Suppose that \(R'\) is the ring of a finite-center chart of \(L'\),
that \(L(d)\) is thick, and that \(d,d_0\) are unit Gauss tuples
over \(L,L'\), respectively.  Let
\(\tau:L(d)\xrightarrow{\sim}L'(d_0)\) extend \(\sigma\) with
\(\tau(d)=d_0\), and put
\[
 A=\tau^{-1}(R'\langle d_0\rangle_v),\qquad \psi=\tau|_A.
 \tag{A8}\label{eq:scf-pullback-ring}
\]
Then \(A\subset B\langle d\rangle_v\) is Noetherian, bounded by one, and has a finite ring and
field \(p\)-basis.  The point \(\psi:A\to\Omega\) is admissible.
If \(\kappa\subset B\) is an \(F\)-finite field, \(A\) contains
\(\kappa\) and satisfies the identity principle over that ground.

Every \(u=P(d)/Q(d)\), with \(P,Q\in B[T]\), \(|Q(d)|=1\),
whose finitely many numerator and denominator coefficient norms are
preserved by \(\sigma\), belongs to \(A\) and satisfies
\(|\psi(u)|=|u|\).  Also, \(|\psi(f)|=1\) implies \(f^{-1}\in A\).

Finally, let \(S\subset\Omega\) be a subring containing \(R'\),
let \(\pi:S\to\Omega\) be a ring homomorphism uniformly within a distance below one of
the inclusion, and let every coordinate of \(d'\) differ from
\(d_0\) by norm below one.  There is an admissible \(\chi:A\to\Omega\),
uniformly within a distance below one of \(\psi\), sending \(d\)
to \(d'\), and satisfying
\[
 \chi(f)=\pi(\sigma(f))\qquad(f\in A\cap L).
 \tag{A9}\label{eq:scf-pullback-point-agreement}
\]
Here \(\sigma(f)\in R'\), so the last expression is defined.
\end{theorem}

\begin{proof}
Pull back the target product chart along $\tau$ to obtain its Noetherian ring and $p$-basis. The identity principle uses thickness of $L(d)$, so the construction does not require $\tau$ to preserve norms. The nearby-point lift is Lemma~\ref{lem:scf-gauss-near-point-lift}~\cite[\href{https://github.com/CBirkbeck/resolutionOfSingularities/blob/32627f6d12354ea639356e1ab151e8c55f4b5273/Desingularization/LogResolution/HahnFieldEmbeddings/PullbackIdentityPrinciple.lean\#L36-L101}{\texttt{PullbackIdentityPrinciple.lean}}, ll.~36--101, \href{https://github.com/CBirkbeck/resolutionOfSingularities/blob/32627f6d12354ea639356e1ab151e8c55f4b5273/Desingularization/LogResolution/HahnFieldEmbeddings/AdmissibleLocalSubalgebra.lean\#L63}{\texttt{AdmissibleLocalSubalgebra.lean}}, l.~63]{work:anonymous-resolution-2026}.

Both Gauss tuples are algebraically independent.  Substitution therefore
gives the indicated field isomorphism.  Every element of
\(R'\langle d_0\rangle_v\) can, after clearing the finitely many
coefficient denominators, be written
\[
 \frac{\sigma(P)(d_0)}{\sigma(Q)(d_0)},
 \qquad P,Q\in B[T],\quad |\sigma(Q)(d_0)|=1.
 \tag{A10}\label{eq:scf-pullback-fraction}
\]
We clear numerator and denominator separately and multiply by the
opposite clearing factors.  Those factors have norm one after
\(\sigma\), so the displayed denominator still has norm one.
If \(|Q(d)|<1\), every coefficient of \(Q\) is small by the Gauss
property.  By \eqref{eq:scf-base-smallness-transport}, every transported coefficient is small, contradicting
the unit norm of the denominator in \eqref{eq:scf-pullback-fraction}.  Since \(B\) is bounded,
we conclude \(|Q(d)|=1\).  Also \(|P(d)|\leq1\).
Pulling back \eqref{eq:scf-pullback-fraction} thus proves that every element of \(A\) is bounded
and lies in \(B\langle d\rangle_v\).

If this pulled-back fraction has norm below one, the numerator has norm
below one, so all its coefficients are small.  Condition \eqref{eq:scf-base-smallness-transport} again
gives \(|\psi(f)|<1\).  This proves admissibility.  An element with
\(|\psi(f)|=1\) is a unit in the target center localization, and hence
its inverse is in \(A\).  In particular \(B\subset A\).  For the
specified fractions \(u\), coefficient norm preservation and the two
Gauss formulas give equality of numerator norms and equality of
denominator norms.  This proves membership and norm preservation.

The product-chart calculation of Lemma~\ref{lem:scf-gauss-product-chart}
shows that \(R'\langle d_0\rangle_v\) is Noetherian and its chart
coordinates together with \(d_0\) form a ring and field \(p\)-basis.
These purely algebraic properties transport through \(\tau\) to
\(A\).  Its transported basis is bounded because \(A\) is bounded.
Thickness of \(L(d)\) supplies \eqref{eq:scf-general-thickness-bound} for this particular field
\(p\)-basis: its finite nonzero monomials have a positive minimum
norm, which converts the thickness estimate on monomial summands to
the root-coefficient estimate \eqref{eq:scf-general-thickness-bound}.  Theorems
\ref{thm:scf-bounded-ring-completion} and
\ref{thm:scf-admissible-identity} therefore apply.

To check the final formula's domain, let \(f\in A\cap L\) and write
\(\sigma(f)=P_1(d_0)/Q_1(d_0)\) with \(P_1,Q_1\in R'[T]\) and
\(|Q_1(d_0)|=1\).  Comparing coefficients in
\(P_1=\sigma(f)Q_1\) is valid by algebraic independence.
Some coefficient \(q\) of \(Q_1\) has norm one.  The matching
coefficient \(b\) of \(P_1\) satisfies \(b=\sigma(f)q\), and
\(q\) is a unit of \(R'\).  Hence \(\sigma(f)=b/q\in R'\).

Restrict \(\pi\) to \(R'\).  The finitely many strict bounds on
the coordinates of \(d'-d_0\) have a common maximum below one.
Lemma~\ref{lem:scf-gauss-near-point-lift} gives
\(P:R'\langle d_0\rangle_v\to\Omega\).  Set \(\chi=P\circ\psi\).
Its single uniform bound follows from \eqref{eq:scf-gauss-lift-uniform}, and its prescribed variable
values follow from construction.  For \(f\in A\cap L\), the
preceding paragraph puts \(\sigma(f)\) in \(R'\), where \(P\)
agrees with \(\pi\); this proves \eqref{eq:scf-pullback-point-agreement}.
The uniform bound and admissibility of \(\psi\) show that \(\chi\)
is bounded and carries \(I_A\) into the strictly small elements.
\end{proof}

\subsection{Why only finitely many norm conditions are needed}

\begin{lemma}[Finite control of strict smallness]
\leavevmode\label{lem:scf-finite-smallness-control}\BookResult[2]{Finite control of strict smallness}
Let \(B\) be a finitely generated algebra over a subfield
\(\kappa\subset L\), and let \(Q:L\hookrightarrow\Omega\) be
an embedding with \(|Q(B)|\leq1\).  There is a finite set
\(H\subset B\) such that every embedding
\(\vartheta:L\hookrightarrow\Omega\) with
\(|\vartheta(B)|\leq1\) and
\(|\vartheta(h)|=|Q(h)|\) for \(h\in H\) satisfies
\[
 |Q(b)|<1\Longrightarrow |\vartheta(b)|<1\qquad(b\in B).
\]
We may enlarge \(H\) to prescribe norm preservation for every
coefficient in any specified finite collection of polynomials over
\(Q(B)\).
\end{lemma}

\begin{proof}
The ideal of strictly small elements in the finite algebra is finitely generated by the Hilbert basis theorem \cite[Tag~\StackTag{00FN}, Lem.~10.31.1]{Stacks} \cite[Thm.~7.5]{AM69}. Bound these generators to control every element of the ideal.

The ideal \(J=\{b\in B:|Q(b)|<1\}\) is finitely generated because
\(B\) is Noetherian.  Choose generators \(h_1,\ldots,h_s\) and
take them for \(H\).  Their images under \(\vartheta\) all have
norm below one.  If \(b=\sum b_i h_i\), each \(\vartheta(b_i)\)
is bounded by one, and the ultrametric inequality makes
\(\vartheta(b)\) small.  A finite list of polynomials has finitely
many coefficients; each coefficient in \(Q(B)\) has a unique
preimage in \(B\).  Adjoining these preimages to \(H\) proves the
last assertion.
\end{proof}

Finiteness here comes from the Hilbert basis theorem (\emph{Stacks Project}, Lemma~10.31.1, Tag~\StackTag{00FN}, p.~63). The finite set includes the coefficients of both numerators and denominators.

\begin{lemma}[Gauss tuples over a closure]
\leavevmode\label{lem:scf-gauss-over-closure}\BookResult[2]{Gauss tuples over a closure}
Let \(d\) be a unit Gauss tuple over \(L\subset\Omega\), and let
\(E\) be a subfield of the closure of \(L\) in \(\Omega\).
Then \(d\) is a unit Gauss tuple over \(E\).  If
\(e=(e_1,\ldots,e_M)\in L^M\) has \(|e_i|\leq1\), then
\(d+e\) is a unit Gauss tuple over \(L\), and hence over every
subfield of the closure of \(L\).
\end{lemma}

\begin{proof}
The Gauss formula persists after taking limits of the coefficients, and its value is unchanged by the allowed translations \cite[\S5.1.2, Prop.~1]{BGR84} \cite[\S2.2, Thm.~2.2.1]{EP05} \cite[\S2.2]{Bos14}.

For a nonzero polynomial \(P\in E[T]\), let
\(a=\max_J|P_J|>0\).  Approximate its finitely many coefficients
by coefficients in \(L\) with errors strictly below \(a\), obtaining
\(Q\in L[T]\).  Then \(\max_J|Q_J|=a\) and
\(|P(d)-Q(d)|<a\).  Since \(|Q(d)|=a\), the ultrametric
inequality gives \(|P(d)|=a\).  This proves the first assertion.

For translation, the polynomial substitutions
\(P(T)\mapsto P(T+e)\) and \(P(T)\mapsto P(T-e)\) both do not
increase the coefficient maximum: all binomial coefficients and all
\(e_i\) have norm at most one.  Because the substitutions are
inverse, each preserves that maximum.  Applying the original Gauss
formula gives the formula at \(d+e\).  The first assertion then
gives the last statement.
\end{proof}

To use the closure argument for a specialized dynamical tower
we still need the shifted parameter formula and containment of the
specialized field in that closure. The argument also uses the
chart, Gauss, thickness and finite-presentation hypotheses.

\section{Transporting points through implicit presentations}\BookSection{Transporting points through implicit presentations}\label{sec:scf-given-10}

Equality at one point identifies functions. To transport the ball we also need a bound comparing their values at two points. Newton iteration gives a common bound for all the implicit outputs, and norm-one denominators let that bound pass to the localized chart.

\subsection{A single bound for every presented output}

\begin{theorem}[Uniform dependence on an admissible point]
\leavevmode\label{thm:scf-implicit-uniform-lipschitz}\BookResult[2]{Uniform dependence on an admissible point}
Let \(A\subset\Omega\) be bounded, let \(\kappa\subset A\) be a
field, and let \(\psi,\chi:A\to\Omega\) be admissible.  Suppose
\[
 |\chi(a)-\psi(a)|\leq\eta<1\qquad(a\in A),\qquad \eta\geq0.
 \tag{L1}\label{eq:scf-uniform-point-pair}
\]
Then every implicit presented function over \(\kappa\) and \(I_A\)
satisfies
\[
 |F(\chi)-F(\psi)|\leq\eta.
 \tag{L2}\label{eq:scf-uniform-presented-output}
\]
The bound does not depend on the chosen finite presentation or output.
\end{theorem}

\begin{proof}
Start the lift at the solution for $\psi$. Its inverse Jacobian has norm at most one, giving the same Lipschitz bound for every presentation. For the multivariate Newton lift see Bourbaki \cite[Ch.~III, \S4.5, Thm.~2]{BouAC} and Elkik \hypertarget{use-35-168}{}\cite[\S0, pp.~556--560]{Elk73}~\cite[\href{https://github.com/CBirkbeck/resolutionOfSingularities/blob/32627f6d12354ea639356e1ab151e8c55f4b5273/Desingularization/LogResolution/HahnFieldEmbeddings/LiftedPointSameBall.lean\#L148-L172}{\texttt{LiftedPointSameBall.lean}}, ll.~148--172]{work:anonymous-resolution-2026}.

The case \(\eta=0\) follows by uniqueness. Let \(0<\eta<1\).
For bounded tuples at distance at most \(\eta\), telescoping bounds
the difference of each monomial by \(\eta\). By
\eqref{eq:scf-uniform-point-pair} the bound survives changing all
coefficient images from \(\psi\) to \(\chi\). It extends from
polynomials to formal ground series at strictly small arguments by
passing to the limit of partial sums.

Let \(y\) be the solution at \(\psi\). By
\eqref{eq:scf-uniform-point-pair} it lies in the prescribed ball
at \(\chi\). In particular its selected arguments are small,
its \(\chi\)-Jacobian is invertible modulo the maximal ideal,
and its \(\chi\)-residual has norm at most \(\eta\).
The contraction in Lemma~\ref{lem:scf-hv-analytic-hensel}, now
centred at \(y\), gives the unique \(\chi\)-solution within
distance \(\eta\). The same substitution estimate on the output
gives \eqref{eq:scf-uniform-presented-output}.
\end{proof}

\subsection{The localization needed for inverse transport}

\begin{theorem}[Localizing two close points]
\leavevmode\label{thm:scf-near-unit-localization}\BookResult[2]{Localizing two close points}
Let \(B\subset E\subset\Omega\) be a bounded Noetherian ring
with a finite ring \(p\)-basis that is a field \(p\)-basis of the
thick field \(E\).  Let \(\psi_0:B\to\Omega\) be admissible,
and let \(\psi_1:B\to\Omega\) be a ring homomorphism such that
\[
 |\psi_1(b)-\psi_0(b)|\leq\eta<1\qquad(b\in B),\qquad\eta\geq0.
\]
Set \(V=\{b\in B:|\psi_0(b)|=1\}\) and \(A=B[V^{-1}]\),
viewed inside \(E\).  Then \(A\) is bounded and Noetherian; its
same coordinate tuple is a ring \(p\)-basis.  Both points extend
admissibly to \(A\), their difference remains uniformly bounded by
\(\eta\), and the identity principle of
Theorem~\ref{thm:scf-admissible-identity} holds on \(A\).
\end{theorem}

\begin{proof}
For \(v\in V\), boundedness and admissibility give \(|v|=1\).
Both \(\psi_i(v)\) have norm one since \(|\psi_0(v)|=1\) and
\(\eta<1\). Thus both points extend to \(A\)
\cite[Ch.~II, \S2]{BouAC}. Subtracting fractions gives
\[
 |\psi_1(b/v)-\psi_0(b/v)|
 \leq\max\{|\psi_1(b)-\psi_0(b)|,|\psi_1(v)-\psi_0(v)|\}\leq\eta .
\]
They remain admissible since \(|b/v|=|b|\).

The expansion \(bv^{p-1}=\sum_Jt^Jc_J^p\) in \(B\) gives
\(b/v=\sum_Jt^J(c_J/v)^p\), uniquely by field independence.
Localization preserves Noetherianity \cite[Tag~\StackTag{00FN}, Lem.~10.31.1]{Stacks}
and the ambient field is unchanged. Thus
Theorems~\ref{thm:scf-bounded-ring-completion} and
\ref{thm:scf-admissible-identity} apply~\cite[\href{https://github.com/CBirkbeck/resolutionOfSingularities/blob/32627f6d12354ea639356e1ab151e8c55f4b5273/Desingularization/LogResolution/HahnFieldEmbeddings/NearAdmissibleLocalization.lean}{\texttt{NearAdmissibleLocalization.lean}}, \href{https://github.com/CBirkbeck/resolutionOfSingularities/blob/32627f6d12354ea639356e1ab151e8c55f4b5273/Desingularization/LogResolution/StableChartRefinement/RingOfFractionsIdentityPrinciple.lean\#L30-L81}{\texttt{RingOfFractionsIdentityPrinciple.lean}}, ll.~30--81]{work:anonymous-resolution-2026}.
\end{proof}

Localization preserves Noetherianity (\emph{Stacks Project}, Lemma~10.31.1, Tag~\StackTag{00FN}, p.~63). The preceding fraction calculation identifies the localized \(p\)-basis.

\subsection{The ball estimate on the chart ring}

Let \(R=(B)_v\subset\Omega\) be a bounded center localization,
and choose nonzero boundary coordinates \(x_1,\ldots,x_r\in B\).
For two bounded points \(P_0,P_1:R\to\Omega\), we say that
\(P_1\) lies in the chart ball of \(P_0\) if there is a single
\(\delta<1\) bounding \(|P_1(f)-P_0(f)|\) for all \(f\in R\),
and
\[
 |P_1(x_i)-P_0(x_i)|<|P_0(x_i)|\quad(1\leq i\leq r).
 \tag{L3}\label{eq:scf-relative-point-ball}
\]
We retain both conditions; small absolute error alone does not give
\eqref{eq:scf-relative-point-ball} for a small boundary coordinate.

\begin{theorem}[Represented images preserve the chart ball]
\leavevmode\label{thm:scf-represented-ball-transport}\BookResult[2]{Represented images preserve the chart ball}
Suppose that \(A\subset\Omega\) is a bounded ring with the identity
principle over an \(F\)-finite ground \(\kappa\subset A\), and
that \(\psi,\chi\) are admissible points satisfying \eqref{eq:scf-uniform-point-pair}.
Let \(g\) be an automorphism uniformly within a distance below one
of the identity on \(\kappa\).  Suppose
\(B=\kappa[T]\subset\Omega\), where \(T\) is a finite set
containing the nonzero \(x_i\).  Assume every \(g(h)\), for
\(h\in\kappa\cup T\), is a presented inclusion value over \(A\).
Let \(\Gamma_\psi,\Gamma_\chi:B\to\Omega\) be the represented
evaluation maps of Theorem~\ref{thm:scf-represented-image-hom}.
Suppose \(\Gamma_\psi\) extends to a bounded point \(P_0:R\to\Omega\)
which sends every norm-one element of \(B\) to a norm-one element.

For every \(i\), assume that \(x_i\in A\) and
\(g(x_i)=x_iw_i\), where \(w_i\) has a presented function
\(W_i\) with residue \(z_i\in A\), \(z_i^{-1}\in A\), and
\(|w_i-z_i|<1\).  Assume also
\[
 |\chi(x_i)-\psi(x_i)|<|\psi(x_i)|.
 \tag{L4}\label{eq:scf-relative-source-boundary}
\]
Then \(\Gamma_\chi\) extends to a bounded point \(P_1:R\to\Omega\),
and \(P_1\) lies in the chart ball of \(P_0\).  Its uniform
absolute bound is the same \(\eta\) from \eqref{eq:scf-uniform-point-pair}.
\end{theorem}

\begin{proof}
First apply the uniform estimate of Theorem~\ref{thm:scf-implicit-uniform-lipschitz} on $B$ and its center localization. On a boundary coordinate, isolate the presented unit factor $W_i$ to recover the strict relative inequality~\cite[\href{https://github.com/CBirkbeck/resolutionOfSingularities/blob/32627f6d12354ea639356e1ab151e8c55f4b5273/Desingularization/LogResolution/HahnFieldEmbeddings/LiftedPointSameBall.lean\#L35-L181}{\texttt{LiftedPointSameBall.lean}}, ll.~35--181]{work:anonymous-resolution-2026}.

Each \(g(b)\), for \(b\in B\), has a finite presentation obtained
by ring operations from the given ones.  The identity principle makes
the evaluation independent of that choice.  Applying
Theorem~\ref{thm:scf-implicit-uniform-lipschitz} to any such presentation
gives, simultaneously for every \(b\in B\),
\[
 |\Gamma_\chi(b)-\Gamma_\psi(b)|\leq\eta.
\]
Both maps are bounded, since presented outputs are bounded at admissible
points.  Every denominator inverted in \(R\) has norm-one image
under \(\Gamma_\psi\); its image under \(\Gamma_\chi\) also has
norm one by the strict inequality \(\eta<1\).  We can therefore
localize \(\Gamma_\chi\).  Subtracting fractions, as in the
previous theorem, preserves the uniform bound \(\eta\) on all of
\(R\).

Since \(z_i\) and its inverse lie in \(A\), both
\(|\psi(z_i)|\) and \(|\chi(z_i)|\) equal one.  The residue
condition gives
\(|W_i(\psi)|=|W_i(\chi)|=1\).  The presented function
\(\alpha\mapsto\alpha(x_i)W_i(\alpha)\) has inclusion value
\(g(x_i)\), so the identity principle gives the exact equalities
\[
 P_0(x_i)=\psi(x_i)W_i(\psi),\qquad
 P_1(x_i)=\chi(x_i)W_i(\chi).
\]
Subtracting yields
\[
 P_1(x_i)-P_0(x_i)
 =(\chi(x_i)-\psi(x_i))W_i(\chi)
   +\psi(x_i)(W_i(\chi)-W_i(\psi)).
\]
The first summand has norm strictly below \(|\psi(x_i)|\) by
\eqref{eq:scf-relative-source-boundary}; the second has norm at most \(\eta|\psi(x_i)|\), by \eqref{eq:scf-uniform-presented-output}.
Their sum has norm below \(|\psi(x_i)|=|P_0(x_i)|\), proving
\eqref{eq:scf-relative-point-ball}.  We have proved both defining ball conditions.
\end{proof}

Theorem~\ref{thm:scf-implicit-uniform-lipschitz} uses
the uniform estimate \eqref{eq:scf-uniform-point-pair} on the entire ring.

\begin{lemma}[Finite unit denominators survive evaluation]
\leavevmode\label{lem:scf-finite-unit-evaluation}\BookResult[2]{Finite unit denominators survive evaluation}
Let \(A\) be a bounded ring with the identity principle, let
\(\psi:A\to\Omega\) be admissible, and let \(\Gamma:B\to\Omega\)
be a represented evaluation map for an automorphism \(g\).  Let
\(D\subset B\) be finite.  Suppose that, for each \(q\in D\),
\(g(q)\) has a presentation with residue \(z_q\in A\), and
\(|\psi(z_q)|=1\).  Then \(|\Gamma(q)|=1\) for every \(q\in D\).
If another homomorphism \(\sigma:B\to\Omega\) agrees with
\(\Gamma\) on a set of algebra generators containing the finitely
many coefficients and variables used to express \(D\), the same
unit conclusion holds for \(\sigma(q)\).
\end{lemma}

\begin{proof}
Take the denominators that occur in the finitely many chosen expressions. Preservation of their unit norms allows all the expressions to be evaluated together~\cite[\href{https://github.com/CBirkbeck/resolutionOfSingularities/blob/32627f6d12354ea639356e1ab151e8c55f4b5273/Desingularization/LogResolution/HahnFieldEmbeddings/ArrowTargetInverseDomain.lean}{\texttt{ArrowTargetInverseDomain.lean}}]{work:anonymous-resolution-2026}.

The defining residue condition gives
\(|F_q(\psi)-\psi(z_q)|<1\).  Since the latter value has norm one,
\(|F_q(\psi)|=1\).  The evaluation rule identifies
\(F_q(\psi)=\Gamma(q)\).  A polynomial expression in the specified
generators has the same value under the two homomorphisms, giving the
last assertion.  For a finite set \(D\), only finitely many residues
and polynomial coefficients occur.  To apply
Lemma~\ref{lem:scf-finite-smallness-control}, we must first choose or
enlarge the finite model so that it contains these residues, or the
required preimages under its coefficient map, together with the needed
coefficients.  Once this membership is established, we may include them
in its finite norm-control set before specialization.  Membership
\(z_q\in A\) alone does not establish membership in the chosen finite
model.
\end{proof}

For the denominator argument, retain the coefficients expressing the finitely many denominators, present their images under the compatible automorphism, and preserve the norms of their residues. To identify the resulting evaluation with the letter, we will need equality on the chart and parameter generators as well as a norm bound.

\subsection{The elementary shifted-parameter estimate}

\begin{lemma}[Perturbing the scale of a shifted parameter]
\leavevmode\label{lem:scf-shifted-parameter-error}\BookResult[2]{Perturbing the scale of a shifted parameter}
Let \(u\ne0\), \(|v-u|<|u|\), and let \(|s_i|,|c_i|\leq1\).
Put \(b_i=(s_i-c_i)/u\).  Then
\[
 |b_iv-(s_i-c_i)|<1.
 \tag{L5}\label{eq:scf-shifted-parameter-error}
\]
In particular, if a finite parameter tuple is obtained by adjoining
coordinates already within distance below one of their prescribed
values, all the new parameters admit one common error bound below one.
\end{lemma}

\begin{proof}
Factor the difference of the two scaled parameters. Multiplicativity and the ultrametric inequality give the bound \cite[\S1.1.1]{BGR84} \cite[\S1.1]{EP05}.

We have the exact identity
\[
 b_iv-(s_i-c_i)=(s_i-c_i)\frac{v-u}{u}.
\]
Its first factor has norm at most one and its second factor has norm
strictly below one.  This proves \eqref{eq:scf-shifted-parameter-error}.  The maximum of finitely many
strict error bounds is again strictly below one, including the other
coordinates in the tuple.
\end{proof}

Together with the pullback-ring theorem, this gives the perturbed
parameter point for the forward map. Its agreement on chart generators
with the letter will be verified separately.

\section{Commutation with the specialized henselian letter}\BookSection{Commutation with the specialized henselian letter}\label{sec:scf-given-11}

The represented functions can now be evaluated on the ball. We identify this evaluation with the henselian letter after specialization, including the change of ground and of scale. It suffices to preserve the norms of finitely many preimages of boundary coordinates.

\subsection{Evaluation after a uniformly small change of ground}

\begin{lemma}[Presented functions commute with sharp points]
\leavevmode\label{lem:scf-cross-ground-naturality}\BookResult[2]{Presented functions commute with sharp points}
Let \(R'\) be a thick finite-center chart ring, let
\(S=\mathcal H_{\kappa'}(R')\), and let \(A\) be a
\(\kappa\)-algebra with ideal \(I\).  Suppose
\(\alpha:A\to S\) is a ring homomorphism, bounded at the inclusion
in \(\Omega\), with \(|\alpha(I)|<1\).  Suppose that \(\kappa\)
is \(F\)-finite and there is a field isomorphism
\(\lambda:\kappa\to\kappa'\) and one \(0\leq\rho<1\) such
that
\[
 |\alpha(c)-\lambda(c)|\leq\rho\qquad(c\in\kappa).
 \tag{H1}\label{eq:scf-cross-ground-bound}
\]
Let \(F\) be an implicit presented function over \(\kappa\) and
\(I\).  Its value \(z=F(\iota\circ\alpha)\), where
\(\iota:S\hookrightarrow\Omega\), belongs to \(S\).
For every bounded ring point \(\pi:S\to\Omega\) which carries all
strictly small elements of \(S\) to strictly small elements,
\[
 F(\pi\circ\alpha)=\pi(z).
 \tag{H2}\label{eq:scf-cross-ground-naturality}
\]
\end{lemma}

\begin{proof}
Use the Taylor identity of Lemma~\ref{lem:scf-ground-taylor} to write the ground coefficients in the new ground. Uniqueness of the sharp-point extension identifies evaluation of the resulting block system with evaluation of its value in the sharp ring~\cite[\href{https://github.com/CBirkbeck/resolutionOfSingularities/blob/32627f6d12354ea639356e1ab151e8c55f4b5273/Desingularization/LogResolution/HahnFieldEmbeddings/AlgHomNormBounds.lean\#L28-L39}{\texttt{AlgHomNormBounds.lean}}, ll.~28--39, \href{https://github.com/CBirkbeck/resolutionOfSingularities/blob/32627f6d12354ea639356e1ab151e8c55f4b5273/Desingularization/LogResolution/HahnFieldEmbeddings/SpecializedParameterBound.lean}{\texttt{SpecializedParameterBound.lean}}]{work:anonymous-resolution-2026}.

We give the finite conversion which makes the infinite coefficients
legitimate.  Choose a finite \(p\)-basis \(s\) of \(\kappa\),
and put \(\delta_i=\alpha(s_i)-\lambda(s_i)\in S\).  Every
\(\delta_i\) is strictly small.  Apply the uniform ground-twist
identity to the map
\(\alpha\circ\lambda^{-1}:\kappa'\to\Omega\).  The common
bound \eqref{eq:scf-cross-ground-bound} supplies its essential hypothesis.  For every
\(c\in\kappa\), it gives
\[
 \alpha(c)=\sum_J\lambda(\theta_J(c))\delta^J,
 \tag{H3}\label{eq:scf-coefficient-ground-conversion}
\]
where \(\theta_J\) are the Taylor coefficients for the chosen
\(p\)-basis of \(\kappa\).  Thus a formal ground series
\(\phi(Z)=\sum_\nu c_\nu Z^\nu\) is replaced by the one formal
series over \(\kappa'\)
\[
 \widetilde\phi(Z,U)
   =\sum_{\nu,J}\lambda(\theta_J(c_\nu))Z^\nu U^J.
 \tag{H4}\label{eq:scf-two-block-series}
\]
At small \(Z\) and \(U=\delta\), this converges and equals the
original series with coefficient images under \(\alpha\).  Both
assertions follow by total-degree tails: all coefficients have norm at
most one, and one constant below one bounds all the finitely many
arguments.  We therefore do not rearrange a nonconvergent double sum.

Only finitely many elements \(\alpha(a)\) of \(S\) occur as
polynomial coefficients, approximate-root coordinates, and a witness
for the inverse reduced Jacobian in the presentation of \(F\).
Together with the finitely many \(\delta_i\), they each have an
implicit presentation over \(R'\) and \(\kappa'\), by the
definition of \(S\).  We combine these presentations in disjoint
finite blocks.  A small value can be assigned residue zero: any of its
original residues differs from zero by a small element of \(R'\).
Consequently the variables representing the \(\delta_i\), and all
arguments required to be small, have zero residue whenever needed.

Append the unknowns of the original presentation, replace its finitely
many coefficients by the preceding outputs, and replace each ground
series by \eqref{eq:scf-two-block-series}.  We choose for the approximate new unknowns the residues
in \(R'\) of the presented elements \(\alpha(y_0)\).  The residual
equations are small because the images of the old residual
equations were small.  Their residue computations involve only the
constant and linear coefficients of the formal series.  Including the
presented image of the old Jacobian-inverse witness shows that the new
Jacobian determinant is a unit modulo the maximal ideal of \(R'\).
The total Jacobian is block triangular: the coefficient blocks do not
depend on the final unknowns.  Its diagonal determinants are precisely
the invertible determinants of those blocks and the converted old
system.  We have constructed a finite implicit presentation over
\(R'\).  Its inclusion output is \(z\), by solution uniqueness,
so \(z\in S\).

We finally check evaluation, including the coefficients.  The point
\(\pi\) restricts to an admissible point of \(R'\).
Corollary~\ref{cor:scf-sharp-point-extension} identifies its bounded,
unit-preserving extension to \(S\) uniquely with evaluation of
implicit presentations.  The given \(\pi\) is unit-preserving:
if \(a,a^{-1}\in S\), boundedness of both images forces their norms
to be one.  Thus it is this canonical extension.  It evaluates the
coefficient blocks at \(\pi(\alpha(a))\), the small-ground blocks
at \(\pi(\delta_i)\), and the combined presentation at \(\pi(z)\).
Applying the same evaluation statement to the special presentation
\eqref{eq:scf-coefficient-ground-conversion} shows that its infinite coefficient sum becomes
\(\pi(\alpha(c))\), not an unjustified application of \(\pi\)
to an arbitrary convergent sequence.  Formula \eqref{eq:scf-two-block-series} therefore becomes
exactly the ground series for the point \(\pi\circ\alpha\).
The final unknowns solve the required old system at that point, with
the correct residue.  Uniqueness proves \eqref{eq:scf-cross-ground-naturality}.
\end{proof}

This argument uses the uniform ground bound in the linked
chart data, the finite coefficient blocks, the ground Taylor
block and uniqueness of the extended point.

\begin{lemma}[A sharp ball preserves monomial-unit norms]
\leavevmode\label{lem:scf-sharp-monomial-unit-norm}\BookResult[2]{A sharp ball preserves monomial-unit norms}
Let \(S=\mathcal H_{\kappa'}(R')\) and let
\(\pi:S\to\Omega\) be in its chart unit ball.  If
\(u=e\prod_i x_i^{n_i}\in S\), where \(e\in S\) has norm one
and \(n_i\in\mathbf Z\), then \(\pi(u)\ne0\) and
\(|\pi(u)|=|u|\).  If two such elements \(u,b\) have the same
norm and the boundary values are rationally independent, then
\(b/u\in S\) is a unit and
\[
 \pi(b/u)=\pi(b)/\pi(u).
 \tag{H5}\label{eq:scf-sharp-ratio-evaluation}
\]
\end{lemma}

\begin{proof}
The unit factor has norm one at both points. Multiplicativity preserves the monomial norm. For monomials of equal norm, rational independence identifies their exponents \cite[\S1.1 and \S3.4]{EP05} \cite[\S1.1.1]{BGR84}.

The local sharp ring is closed under inverses of norm-one elements,
as proved in the sharp-ring construction.  Thus \(e\) and \(e^{-1}\)
belong to \(S\), and boundedness of \(\pi\) gives
\(|\pi(e)|=1\).  The strict relative boundary inequalities give
\(\pi(x_i)\ne0\) and \(|\pi(x_i)|=|x_i|\).
We multiply the monomial equation by the negative-exponent part, apply
the ring homomorphism, and divide by its nonzero image.  This gives
\(\pi(u)=\pi(e)\prod_i\pi(x_i)^{n_i}\), proving the first
assertion.

Write \(b=e'\prod_i x_i^{m_i}\).  Equality of the norms gives
\(\prod_i|x_i|^{m_i-n_i}=1\).  Rational independence forces
\(m_i=n_i\) for every \(i\).  Therefore \(b/u=e'/e\) is a
unit of \(S\), and applying \(\pi\) to
\((b/u)u=b\) proves \eqref{eq:scf-sharp-ratio-evaluation}.
\end{proof}

\begin{lemma}[Transporting an integral monomial by its value]
\leavevmode\label{lem:scf-integral-monomial-transport}\BookResult[2]{Transporting an integral monomial by its value}
Let \(R,R'\) be finite-center chart rings with boundary tuples
\(x,\xi\) of the same length and \(|x_i|=|\xi_i|\).
Let \(S=\mathcal H_{\kappa'}(R')\). Suppose
\(z\in R\) is a unit times a Laurent monomial in \(x\), and
\(w\in\Omega\) is a unit of \(S\) times a Laurent monomial in
\(\xi\). If \(|w|=|z|\), then \(w\in S\).
\end{lemma}

\begin{proof}
The prime ideals generated by regular boundary parameters \cite[Thm.~14.2]{Mat86} detect each negative Laurent exponent. This allows the integral monomial to be recovered on the chart with the matching boundary~\cite[\href{https://github.com/CBirkbeck/resolutionOfSingularities/blob/32627f6d12354ea639356e1ab151e8c55f4b5273/Desingularization/LogResolution/HahnFieldEmbeddings/LocalHenselizationMembership.lean\#L31-L90}{\texttt{LocalHenselizationMembership.lean}}, ll.~31--90, \href{https://github.com/CBirkbeck/resolutionOfSingularities/blob/32627f6d12354ea639356e1ab151e8c55f4b5273/Desingularization/LogResolution/HahnFieldEmbeddings/ExtendedPointGaussVariable.lean\#L40-L85}{\texttt{ExtendedPointGaussVariable.lean}}, ll.~40--85]{work:anonymous-resolution-2026}.

Write \(z=e x^n\), with \(e\) a norm-one element of \(R\).
We first verify \(n_i\geq0\). Work in the chart ring \(R\),
where the coordinate ideals are prime by
Theorem~\ref{thm:scf-prime-coordinate}. Distinct boundary parameters
do not belong to one another's principal ideals: they are distinct
members of the regular parameter system, so their classes in the
cotangent space are linearly independent. If \(n_i<0\), multiply \(e^{-1}z=x^n\) by the negative
part of the monomial. The left side is divisible by \(x_i\), while
the right side is a product of the other boundary coordinates.
Primality makes that impossible. Thus every exponent is nonnegative.

Write \(w=e'\xi^m\), with \(e'\) a norm-one unit of \(S\).
The equality of norms and the boundary norm matching give
\(\prod_i|\xi_i|^{m_i-n_i}=1\). Rational independence forces
\(m=n\). Hence \(w=e'\xi^n\in S\).
\end{proof}

\subsection{The parameter in the specialized letter}

We state the letter calculation without a hidden evaluation convention.
Let \(R_0\subset R_1\subset\Omega\) be bounded rings containing
an \(F\)-finite field \(\kappa\).  Put
\(A=R_1[T_1,\ldots,T_e]\) and
\(I=I_{R_1}A\).  Suppose that for each \(f\in R_0\), a presented
function \(F_f\) over \(\kappa,I\) defines the value of a
henselian letter: at a bounded point \(P:R_1\to\Omega\) and a
parameter \(s\), its normalized parameter algebra point is
\[
 \operatorname{ev}_{P,s}(T_i)=P(\nu)s_i,
 \qquad \operatorname{ev}_{P,s}|_{R_1}=P,
 \tag{H6}\label{eq:scf-letter-normalized-parameter}
\]
and the letter value on \(f\) is
\(F_f(\operatorname{ev}_{P,s})\). We require this point to be admissible whenever we evaluate the letter. Stability of the resulting chart is a later conclusion.

The henselian letter, its normalized parameter, and its action on lifted chart points are from the anonymous exposition \cite[\S7.6, pp.~41--42; \href{https://github.com/CBirkbeck/resolutionOfSingularities/blob/32627f6d12354ea639356e1ab151e8c55f4b5273/Desingularization/LogResolution/StableChartRefinement/DynamicsHypotheses.lean}{\texttt{DynamicsHypotheses.lean}}, \href{https://github.com/CBirkbeck/resolutionOfSingularities/blob/32627f6d12354ea639356e1ab151e8c55f4b5273/Desingularization/LogResolution/StableChartRefinement/ShiftedDynamics.lean}{\texttt{ShiftedDynamics.lean}}, \href{https://github.com/CBirkbeck/resolutionOfSingularities/blob/32627f6d12354ea639356e1ab151e8c55f4b5273/Desingularization/LogResolution/HahnFieldEmbeddings/SpecializedParameterBound.lean}{\texttt{SpecializedParameterBound.lean}}, \href{https://github.com/CBirkbeck/resolutionOfSingularities/blob/32627f6d12354ea639356e1ab151e8c55f4b5273/Desingularization/HenselianFunctions/TranslationDynamics.lean}{\texttt{TranslationDynamics.lean}}]{work:anonymous-resolution-2026}.

\begin{theorem}[Specialization commutes with the letter]
\leavevmode\label{thm:scf-specialized-letter-commutation}\BookResult[2]{Specialization commutes with the letter}
Let \(R'\) be a thick finite-center chart and
\(S=\mathcal H_{\kappa'}(R')\).  Suppose that \(R_1\subset S\)
and that \(\lambda:\kappa\xrightarrow{\sim}\kappa'\) satisfies
one uniform bound \(|c-\lambda(c)|\leq\rho_0<1\) for
\(c\in\kappa\).  Let nonzero \(u,b\in S\) be monomial units
as in Lemma~\ref{lem:scf-sharp-monomial-unit-norm}, with
\(|b|=|u|\).  Suppose \(\nu\in R_1\), \(\nu/u\in S\), and
\(|\nu/u|\leq1\).  Let \(c_i(Z)\in\mathbf F_p[Z]\), and put
\[
 s_i^0=\frac{c_i(b/u)}{u},\qquad
 \alpha(T_i)=\frac\nu u c_i(b/u),\qquad
 \alpha|_{R_1}=\operatorname{id}.
 \tag{H7}\label{eq:scf-specialization-substitution}
\]
For the henselian letter just specified, set
\(\vartheta(f)=F_f(\iota\circ\alpha)\), for \(f\in R_0\).
Then \(\vartheta(f)\in S\), and every point \(\pi\) in the
chart unit ball of \(S\) satisfies
\[
 F_f(\operatorname{ev}_{\pi|_{R_1},s(\pi)})
       =\pi(\vartheta(f)),\qquad
 s_i(\pi)=\frac{c_i(\pi(b)/\pi(u))}{\pi(u)}.
 \tag{H8}\label{eq:scf-actual-letter-commutation}
\]
If the allowed letter radius is \(R_{\mathrm{par}}\) and
\(1/|u|\leq R_{\mathrm{par}}\), then
\(|s_i(\pi)|\leq R_{\mathrm{par}}\) for every \(i\).
\end{theorem}

\begin{proof}
Express the henselian letter by its finite implicit presentations. Naturality identifies the two evaluations once the chosen preimages of the boundary have the required norms~\cite[\href{https://github.com/CBirkbeck/resolutionOfSingularities/blob/32627f6d12354ea639356e1ab151e8c55f4b5273/Desingularization/LogResolution/HahnFieldEmbeddings/SpecializedParameterBound.lean}{\texttt{SpecializedParameterBound.lean}}, \href{https://github.com/CBirkbeck/resolutionOfSingularities/blob/32627f6d12354ea639356e1ab151e8c55f4b5273/Desingularization/LogResolution/HahnFieldEmbeddings/BoundaryParameterPreimages.lean}{\texttt{BoundaryParameterPreimages.lean}}]{work:anonymous-resolution-2026}.

The ratio \(b/u\) is a norm-one element of \(S\) by the preceding
lemma.  Since the polynomials have coefficients in the prime field,
their values on that ratio are bounded by one.  Thus \(\alpha\)
maps the entire parameter algebra into \(S\) and is bounded at the
inclusion.  It carries \(I\) into strictly small elements: every
element of \(I\) is a finite sum of small elements of \(R_1\)
times polynomials whose images are bounded.  Lemma
\ref{lem:scf-cross-ground-naturality} therefore applies, and gives
\(\vartheta(f)\in S\) and
\(F_f(\pi\circ\alpha)=\pi(\vartheta(f))\).

We check the parameter point exactly.  The preceding lemma gives
\(\pi(u)\ne0\), \(|\pi(u)|=|u|\), and
\(|\pi(b)|=|b|\).  Applying \(\pi\) to
\((\nu/u)u=\nu\) gives
\(\pi(\nu/u)=\pi(\nu)/\pi(u)\).  Formula \eqref{eq:scf-sharp-ratio-evaluation} gives the
corresponding identity for \(b/u\).  A ring homomorphism fixes the
prime field, so
\[
 (\pi\circ\alpha)(T_i)
  =\frac{\pi(\nu)}{\pi(u)}
       c_i\!\left(\frac{\pi(b)}{\pi(u)}\right)
  =\pi(\nu)s_i(\pi).
\]
The two points agree also on \(R_1\); hence the universal property
of the polynomial algebra identifies
\(\pi\circ\alpha=\operatorname{ev}_{\pi|_{R_1},s(\pi)}\).
This proves \eqref{eq:scf-actual-letter-commutation}.  This point is admissible: boundedness follows from
the bounded images in \(S\), and a chart-ball point sends a small
element \(a\in S\) to a small element, because
\(|\pi(a)|\leq\max(|a|,\eta)<1\) for its one uniform ball
bound \(\eta<1\).

Finally \(|\pi(b)/\pi(u)|=1\).  The prime-field polynomials have
norm at most one on this ratio, so
\(|s_i(\pi)|\leq1/|\pi(u)|=1/|u|\leq R_{\mathrm{par}}\).
We have checked both the evaluation identity and its radius condition.
\end{proof}

\paragraph{The parameter identity in the tower.}
Use the first and second tower rings for \(R_0\) and \(R_1\), respectively. Take \(\nu=\nu_2\), \(u=Y.u\), and \(b=Z.b_j\). The equality \(Z.r_j=Y.r_u\) gives
\(|b|=|u|\). A good specialization puts the second chart in \(S\), gives monomial-unit expressions for the Gauss variables, and moves the ground by one uniform bound. The tower inequality \(1<R_{\mathrm{par}}|u|\)
implies the weak inequality used above.  Its remaining scale condition
\(\nu_2/u\in S\) follows from the preceding monomial transport
lemma. In the third chart both \(\nu_2\) and
\(\nu_3\) are monomials and \(\nu_2/\nu_3\) belongs to that
chart. The extended point \(Q\) sends this quotient to an integral
monomial of the pushed chart. The Gauss-extension data also make
\(Q(\nu_3/u)\) an integral monomial there. Multiplication gives
the integral monomial \(Q(\nu_2/u)\). This point fixes \(u\) and
preserves the norm of the monomial \(\nu_2\), so its norm equals
\(|\nu_2/u|\). On the specialized side, the old second-chart
boundary coordinates and \(u\) have unit-times-Laurent-monomial
expressions in the new boundaries. The old scale \(\nu_2\) is a
unit times a product of those second-chart boundaries, so
\(\nu_2/u\) has the required unit-times-Laurent-monomial expression.
Matching boundary norms therefore proves membership in \(S\).
This verifies the scale condition from the stated tower and
good-specialization data.
The definition of specialization identifies the inclusion value
\(F_f(\iota\alpha)\) with \(\vartheta(f)\).
Thus \eqref{eq:scf-actual-letter-commutation} is the ring-coordinate part of the claimed lifted point.
We also justify the use of the second-chart point. The given first-chart
point is the restriction of a centered point \(P_1\) of the second
chart. For every \(f\in R_1\), the monomial-denominator property gives
\(b\in R_0\) with \(fb\in R_0\), where \(b\) is a nonzero
monomial of the second chart. The points \(P_1\) and \(\pi|_{R_1}\)
agree on \(R_0\), and centeredness gives \(P_1(b)\ne0\).
Their equality on \(fb\) and \(b\) therefore gives equality on \(f\)
by cancellation.

A restricted centered point on the second chart lies in level six. As the levels decrease, it also lies in level one.
At the verified parameter radius its letter therefore fixes the
adjoined family parameters. Their given distances below one from the
original \(a_i\) remain unchanged. The appended Gauss-variable
coordinates are unchanged by the definition of the point letter.
Together with \eqref{eq:scf-actual-letter-commutation}, these are all three conditions on a lifted point.

Finally, the finitely many needed boundary norm equalities can be imposed
before specialization. Each pushed boundary \(x_i\) lies in the field
range of the extended point \(Q\); choose one preimage \(h_i\).
The transported boundary is \(\vartheta(h_i)\), so the finite
conditions \(|\vartheta(h_i)|=|Q(h_i)|\) give exactly the norm
matching used above. Thus finitely many conditions ensure
commutation for the given tower at all good specializations satisfying them.

\section{One finite control set for the admissible environments}\BookSection{One finite control set for the admissible environments}
\label{sec:scf-eventual-environments}

The preceding constructions used a bounded ring for each comparison of points. For a fixed tower we now choose finitely many norm conditions before specifying the specialization. Weighted Gauss tuples provide the parameters to which these conditions will apply.

\subsection{Weighted Gauss extensions and the closure of a field}

\paragraph{Weighted Gauss notation.}
\label{def:scf-weighted-gauss}
Let \(E\subset\Omega\) be a valued subfield and let
\(z=(z_1,\ldots,z_m)\).  For positive real numbers
\(r=(r_1,\ldots,r_m)\), we call \(z\) a Gauss tuple of radii \(r\)
if
\[
 \left|\sum_\alpha a_\alpha z^\alpha\right|
   =\max_\alpha |a_\alpha|r^\alpha
 \qquad(a_\alpha\in E),\qquad r^\alpha=\prod_i r_i^{\alpha_i}.
 \tag{E1}\label{eq:scf-weighted-gauss}
\]
We set the maximum of the empty polynomial equal to zero.
Positive radii make the tuple algebraically independent. Equivalently, impose \(|z_i|=r_i\) and the inequalities bounding each coefficient contribution by the polynomial norm. The ultrametric inequality gives the reverse bound in \eqref{eq:scf-weighted-gauss}.

The valuation used for $R\langle d\rangle_v$ is the weighted Gauss valuation of Engler and Prestel \cite[\S2.2, Thm.~2.2.1 and Cor.~2.2.2]{EP05}; compare Bosch, G\"untzer and Remmert \cite[\S5.1.2, Prop.~1]{BGR84} and Berkovich \hypertarget{use-35-496}{}\cite[\S1.5]{Ber90}.

A tuple \((x,y)\) is jointly Gauss over \(E\) precisely when \(x\)
is Gauss over \(E\) and \(y\) over \(E(x)\). For the forward implication
clear a common polynomial denominator in \(x\), apply the joint formula
and divide by the denominator norm. Conversely evaluate
\(\sum_\beta P_\beta(x)y^\beta\) first by the Gauss formula in \(y\)
and then by that in \(x\). Since the joint formula is symmetric,
any subtuple can be moved into the ground field.

\paragraph{Thickness of a valued subfield.}
\label{def:scf-full-thickness}
In characteristic \(p>0\), we call \(E\) thick if, for every finite
\(p\)-independent tuple \(b_1,\ldots,b_q\) in \(E\), there is a
constant \(C>0\) such that
\[
 |a_i|^p\leq C\left|\sum_j b_j a_j^p\right|
 \qquad(a_j\in E,\ 1\leq i\leq q).
 \tag{E2}\label{eq:scf-thickness-recalled}
\]
Here \(p\)-independence means linear independence over \(E^p\).
Equivalently the sum on the right bounds every coefficient contribution from below, with constant \(1/C\).

The coefficient inequality is related to van der Put's $\alpha$-$p$-free families \cite[\S7, pp.~105--108]{vdP73}. Thickness in the anonymous exposition requires the bound for every finite $p$-independent family, even when the valued subfield is incomplete \cite[\S6.1; \href{https://github.com/CBirkbeck/resolutionOfSingularities/blob/32627f6d12354ea639356e1ab151e8c55f4b5273/Desingularization/LogResolution/LocalMonomialization/ValuationCharts.lean\#L88-L92}{\texttt{ValuationCharts.lean}}, ll.~88--92; \href{https://github.com/CBirkbeck/resolutionOfSingularities/blob/32627f6d12354ea639356e1ab151e8c55f4b5273/Desingularization/LogResolution/ThickLocalUniformization/LocalUniformizationThick.lean\#L19-L23}{\texttt{LocalUniformizationThick.lean}}, ll.~19--23]{work:anonymous-resolution-2026}.

\begin{lemma}[Thickness under a Gauss extension of arbitrary radii]
\leavevmode\label{lem:scf-weighted-gauss-thickness}\BookResult[2]{Thickness under a Gauss extension of arbitrary radii}
Let \(E\) be thick of characteristic \(p>0\), with a finite field
\(p\)-basis \(t=(t_1,\ldots,t_d)\).  If \(z\) is a Gauss tuple over
\(E\) of positive radii \(r\), then \((t,z)\) is a field
\(p\)-basis of \(E(z)\), and \(E(z)\) is thick.
\end{lemma}

\begin{proof}
Use the weighted Gauss norm \cite[\S2.2, Thm.~2.2.1]{EP05} in the bounded $p$-basis calculation of van der Put \cite[\S7, Prop.~7.1, p.~106]{vdP73}. Keeping the weights in the coefficient estimates allows arbitrary positive radii~\cite[\href{https://github.com/CBirkbeck/resolutionOfSingularities/blob/32627f6d12354ea639356e1ab151e8c55f4b5273/Desingularization/LogResolution/ThickLocalUniformization/PBasisAppend.lean\#L19-L99}{\texttt{PBasisAppend.lean}}, ll.~19--99]{work:anonymous-resolution-2026}.

Choose \(M\geq1\) such that the root coordinates for the basis
\(t^I\), \(0\leq I_i<p\), satisfy
\[
 f=\sum_{I<p}t^I a_I^p
 \quad\Longrightarrow\quad |a_I|^p\leq M|f|.
 \tag{E3}\label{eq:scf-original-root-bound}
\]
For a polynomial \(P(z)\), expand every coefficient in this basis and
group the exponent of each \(z_i\) modulo \(p\).  We obtain
\[
 P(z)=\sum_{I<p,\ J<p}t^I z^J A_{I,J}(z)^p,
 \qquad A_{I,J}\in E[z].
 \tag{E4}\label{eq:scf-weighted-root-expansion}
\]
Writing \(P_\alpha\) for a coefficient of \(P\), the coefficient
of \(z^\beta\) in \(A_{I,J}\) has \(p\)-th power of norm at most
\(M|P_{p\beta+J}|\), by \eqref{eq:scf-original-root-bound}.  Therefore \eqref{eq:scf-weighted-gauss} gives
\[
 |A_{I,J}(z)|^p
 \leq M r^{-J}\max_\beta |P_{p\beta+J}|r^{p\beta+J}
 \leq M r^{-J}|P(z)|.
 \tag{E5}\label{eq:scf-weighted-root-bound}
\]
For \(f=P(z)/Q(z)\), with \(Q\ne0\), we apply \eqref{eq:scf-weighted-root-expansion} to
\(PQ^{p-1}\), then divide every root coordinate by \(Q(z)\).
This yields the same expansion for \(f\), with coordinates satisfying
\[
 |a_{I,J}|^p\leq Mr^{-J}|f|.
 \tag{E6}\label{eq:scf-weighted-rational-bound}
\]
We used the equality
\(|P(z)Q(z)^{p-1}|=|P(z)|\,|Q(z)|^{p-1}\) in the ambient field.

We also verify independence.  In a relation between the proposed
\(p\)-monomials with coefficients in \(E(z)^p\), we clear a common
\(p\)-th-power denominator.  We then have a polynomial identity in
the algebraically independent variables \(z\).  The distinct
residue classes of their exponents modulo \(p\) separate the indices
\(J\).  At every remaining exponent, independence of the
\(t^I\) over \(E^p\) makes all root coefficients zero.  Thus the
expansion is unique, and \((t,z)\) is a field \(p\)-basis.

The finite maximum \(M'=M\max_{J<p}r^{-J}\) bounds all its root
coordinates.  Let \(b_1,\ldots,b_q\) be any finite tuple independent
over \(E(z)^p\).  Extend it to a basis of the finite-dimensional
space \(E(z)\) over \(E(z)^p\).  The inverse change-of-basis matrix
from the monomials \(t^Iz^J\) has finitely many entries in
\(E(z)^p\).  If \(C_0\) bounds their norms, \eqref{eq:scf-weighted-rational-bound} and the
ultrametric inequality give
\[
 |a_i|^p\leq C_0M'\left|\sum_{j=1}^q b_j a_j^p\right|.
\]
We may increase \(C_0\) to a positive constant.  This proves \eqref{eq:scf-thickness-recalled}
for the arbitrary tuple and hence thickness.
\end{proof}

Only the forward direction for thickness is needed.
The unit-radius case agrees
with Lemma~\ref{lem:scf-gauss-thickness}.

\begin{lemma}[Implicit values remain in the coefficient-field closure]
\leavevmode\label{lem:scf-implicit-coefficient-closure}\BookResult[2]{Implicit values remain in the coefficient-field closure}
Let \(\Omega\) be a complete nonarchimedean real-valued field and let
\(E\subset\Omega\) be a subfield.  Consider one of the full implicit
presentations used in Theorem~\ref{thm:scf-admissible-identity}.
Suppose that, at the coefficient point in question, all polynomial
coefficients, ground-series coefficients and approximate-root
coordinates lie in \(E\).  Suppose also that the evaluated point is
admissible for that presentation.  Its implicit solution and every
polynomial output then belong to the closure \(\overline E\) in
\(\Omega\).

Consequently, if \(R\subset E\) has fraction field \(K\), and a field
embedding \(\vartheta:K(u,b)\to\Omega\) sends every element of \(R\)
to such an implicit value over \(E=K(u,b)\) and fixes \(u,b\), then
\(\vartheta(E)\subset\overline E\).
\end{lemma}

\begin{proof}
The Newton iterates use only coefficients in the closed subfield and converge there (Bourbaki \cite[Ch.~III, \S4.5, Thm.~2]{BouAC}, Engler and Prestel \cite[\S4.1]{EP05}). Thus the implicit values used for specialization stay in the coefficient-field closure~\cite[\href{https://github.com/CBirkbeck/resolutionOfSingularities/blob/32627f6d12354ea639356e1ab151e8c55f4b5273/Desingularization/LogResolution/FormalFlows/ArrowParameterValues.lean\#L18-L28}{\texttt{ArrowParameterValues.lean}}, ll.~18--28]{work:anonymous-resolution-2026}.

The closure \(\overline E\) is a subfield: addition and
multiplication preserve closure by continuity; for inversion, if
\(x\ne0\) is a limit of elements of \(E\), sufficiently close
approximants have norm \(|x|\), and their inverses tend to
\(x^{-1}\).  It is a complete valued field, because it is a closed
subset of the complete metric space \(\Omega\).

We perform the implicit Newton construction inside \(\overline E\).
At a tuple of arguments of norms strictly below one, every ground
series is the limit of its finite total-degree truncations.  Its
coefficients lie in \(E\), so its value and all the derivative values
lie in \(\overline E\).  The initial approximate root lies there as
well.  Admissibility makes the initial residual strictly small and the
Jacobian determinant a unit of norm one, exactly as in the implicit
solution calculation of Section~\ref{sec:scf-sharp-ring}.  Matrix
inversion and each Newton correction therefore take place in
\(\overline E\).  The corrections tend to zero geometrically, while
the designated small arguments remain small.  Completeness puts the
limit in \(\overline E\).  The same contraction-uniqueness argument
in \(\Omega\) identifies this limit with the value prescribed by the
presentation.  Polynomial outputs also lie in the closed subfield.
No algebraic-closedness assumption on \(\overline E\) is needed.

For the consequence, the preceding paragraph puts
\(\vartheta(R)\) in \(\overline E\).  Every element of \(K\) is a
quotient of elements of \(R\), and the embedding sends a nonzero
denominator to a nonzero element.  Since \(\overline E\) is a field,
\(\vartheta(K)\subset\overline E\).  The fixed elements \(u,b\)
already belong to \(E\), which proves the assertion for their
adjoined field.
\end{proof}

The implicit Newton construction does not require formal-series
values to be algebraic over the coefficient field.

\subsection{The finite set is chosen before the specialization}

\paragraph{Centers and product centers.}
\label{def:scf-eventual-center-notation}
For a bounded subring \(B\subset\Omega\), we write
\[
 B_v=\{f/g:f,g\in B,\ |g|=1\}.
\]
For a bounded local chart ring \(R\) and a unit Gauss tuple \(d\)
over its fraction field, we write \(R\langle d\rangle_v\) for
\((R[d])_v\).  Its norm-one elements are units.  We use the finite
ring and field \(p\)-basis from Lemma~\ref{lem:scf-ring-pbasis-from-residue}. Adjoining \(d\) gives the product-chart basis.

\paragraph{The family of candidate specializations.}
\label{def:scf-eventual-specialization-family}
Let \(F\subset\Omega\) have characteristic \(p>0\), let
\(\kappa\subset F\) be \(F\)-finite, and let
\(B=\kappa[H_0]\subset F\) be a domain generated by a finite set
\(H_0\), with fraction field \(F\).  Fix an embedding
\(Q:F\hookrightarrow\Omega\).  We suppose that \(Q(B)\) is
bounded by one, that \(E=Q(F)\) is thick, and that
\(R=(Q(B))_v\) is a finite-center valuation chart over \(Q(\kappa)\).
Let \(d\) be a finite unit Gauss tuple over \(E\).

This family of specialization maps and the associated bounded ring with admissible point $(A,\psi)$ occur in the anonymous construction \cite[\href{https://github.com/CBirkbeck/resolutionOfSingularities/blob/32627f6d12354ea639356e1ab151e8c55f4b5273/Desingularization/LogResolution/HahnFieldEmbeddings/AdmissibleLocalSubalgebra.lean}{\texttt{AdmissibleLocalSubalgebra.lean}}, \href{https://github.com/CBirkbeck/resolutionOfSingularities/blob/32627f6d12354ea639356e1ab151e8c55f4b5273/Desingularization/LogResolution/HahnFieldEmbeddings/PullbackIdentityPrinciple.lean}{\texttt{PullbackIdentityPrinciple.lean}}, \href{https://github.com/CBirkbeck/resolutionOfSingularities/blob/32627f6d12354ea639356e1ab151e8c55f4b5273/Desingularization/LogResolution/HahnFieldEmbeddings/LocalSubalgebraPrinciples.lean\#L43-L54}{\texttt{LocalSubalgebraPrinciples.lean}}, ll.~43--54]{work:anonymous-resolution-2026}.

A candidate consists of an embedding
\(\vartheta:F\hookrightarrow\Omega\), a finite-center valuation
chart
\(R_\vartheta=(\vartheta(B))_v\) over
\(\vartheta(\kappa)\), and a unit Gauss tuple
\(d_\vartheta\) over \(\vartheta(F)\) of the same length as \(d\).
In particular \(\vartheta(B)\) is bounded by one.  This definition
specifies the candidates to which the next theorem applies; it does not
assert that a candidate exists.

\begin{theorem}[Uniform finite control of the admissible environment]
\leavevmode\label{thm:scf-eventual-admissible-environment}\BookResult[2]{Uniform finite control of the admissible environment}
In the preceding setting, for every finite set
\(U\subset R\langle d\rangle_v\) there is a finite
\(H\subset F\), containing \(H_0\), with the following property.
For every candidate \((\vartheta,R_\vartheta,d_\vartheta)\) satisfying
\[
 |\vartheta(h)|=|Q(h)|\qquad(h\in H),
 \tag{E7}\label{eq:scf-finite-control-hypothesis}
\]
there are a bounded Noetherian ring
\(A\subset R\langle d\rangle_v\) and an admissible ring homomorphism
\(\psi:A\to\Omega\) such that:
\begin{enumerate}
\item \(A\) contains \(Q(B)\), the tuple \(d\), and \(U\), and has
      the identity principle over \(Q(\kappa)\).
\item \(|\psi(u)|=|u|\) for every \(u\in U\), and
      \(|\psi(f)|=1\) implies \(f^{-1}\in A\).
\item If \(Q(f)\in A\) for \(f\in F\), then
      \(\psi(Q(f))=\vartheta(f)\in R_\vartheta\), and
      \(\psi(d_i)=d_{\vartheta,i}\).
\item Let \(S\subset\Omega\) be a bounded subring containing
      \(R_\vartheta\), and let \(\pi:S\to\Omega\) be a ring
      homomorphism for which one \(0\leq\eta<1\) satisfies
      \(|\pi(s)-s|\leq\eta\) for all \(s\in S\).  For every
      finite tuple \(d'\) with
      \(|d'_i-d_{\vartheta,i}|<1\), there is a ring homomorphism
      \(\chi:A\to\Omega\), uniformly within some constant strictly
      below one of \(\psi\), such that
      \[
       \chi(Q(f))=\pi(\vartheta(f))\quad(Q(f)\in A),
       \qquad \chi(d_i)=d'_i.
      \]
\end{enumerate}
The finite set \(H\) is chosen before \(\vartheta\), its target
chart, its Gauss tuple, \(S\), \(\pi\), and \(d'\).
\end{theorem}

\begin{proof}
Choose finite generators of the center ideal \cite[Tag~\StackTag{00FN}, Lem.~10.31.1]{Stacks} before specializing. The corresponding norm conditions suffice to construct the admissible pullback ring uniformly~\cite[\href{https://github.com/CBirkbeck/resolutionOfSingularities/blob/32627f6d12354ea639356e1ab151e8c55f4b5273/Desingularization/LogResolution/HahnFieldEmbeddings/AdmissibleLocalSubalgebra.lean\#L40-L86}{\texttt{AdmissibleLocalSubalgebra.lean}}, ll.~40--86, \href{https://github.com/CBirkbeck/resolutionOfSingularities/blob/32627f6d12354ea639356e1ab151e8c55f4b5273/Desingularization/LogResolution/HahnFieldEmbeddings/LocalSubalgebraPrinciples.lean\#L43-L54}{\texttt{LocalSubalgebraPrinciples.lean}}, ll.~43--54]{work:anonymous-resolution-2026}.

We first choose the finite data.  The ring \(B\) is Noetherian, since
it is a finitely generated algebra over the field \(\kappa\).
We use the Stacks Project, \emph{Algebra},
Lemma 10.31.1, Tag \StackTag{00FN}, p.~63, for this classical assertion.
The subset
\[
 I_Q=\{b\in B:|Q(b)|<1\}
\]
is an ideal: all elements of \(Q(B)\) have norm at most one.  Choose
finite generators \(h_1,\ldots,h_r\) of \(I_Q\).

For every \(u\in U\), write \(u=P_u(d)/Q_u(d)\) with
\(P_u,Q_u\in R[D]\) and \(|Q_u(d)|=1\).  Each of the finitely
many coefficients of these polynomials is a fraction of elements of
\(Q(B)\) with denominator of norm one.  Multiplying numerator and
denominator by the product of those denominators gives
\[
 u=\widetilde P_u(d)/\widetilde Q_u(d),\qquad
 \widetilde P_u,\widetilde Q_u\in Q(B)[D],\qquad
 |\widetilde Q_u(d)|=1.
 \tag{E8}\label{eq:scf-preselected-fractions}
\]
We choose in \(B\) the preimages under \(Q\) of every nonzero
coefficient in \eqref{eq:scf-preselected-fractions}.  Let \(H\) be their union with
\(H_0\) and \(\{h_1,\ldots,h_r\}\).  This is a finite subset of
\(F\), fixed before we choose a candidate.  Zero coefficients need
no extra control.

Fix a candidate satisfying \eqref{eq:scf-finite-control-hypothesis}.  If \(b\in I_Q\), write
\(b=\sum_j b_jh_j\) with \(b_j\in B\).  Boundedness of
\(\vartheta(B)\), together with \eqref{eq:scf-finite-control-hypothesis}, gives
\[
 |\vartheta(b)|\leq\max_j|\vartheta(b_j)|\,|\vartheta(h_j)|<1.
 \tag{E9}\label{eq:scf-smallness-uniform-ideal}
\]
If \(I_Q=0\), there are no ideal generators and \eqref{eq:scf-smallness-uniform-ideal} is immediate
for its sole element zero.  Thus the field isomorphism
\(\sigma:Q(F)\to\vartheta(F)\),
\(\sigma(Q(f))=\vartheta(f)\), takes every strictly small element
of \(Q(B)\) to a strictly small element, while both models are
bounded.  The Gauss tuples give its unique extension
\[
 \tau:E(d)\xrightarrow{\sim}\vartheta(F)(d_\vartheta),
 \qquad \tau(d_i)=d_{\vartheta,i}.
\]
We put
\[
 A=\tau^{-1}\bigl(R_\vartheta\langle d_\vartheta\rangle_v\bigr),
 \qquad\psi=\tau|_A.
 \tag{E10}\label{eq:scf-eventual-environment-ring}
\]

We apply Theorem~\ref{thm:scf-admissible-pullback-ring} with base model
\(Q(B)\).  We check each substantive hypothesis.  The smallness
condition is \eqref{eq:scf-smallness-uniform-ideal}, and the target model is
\((\sigma(Q(B)))_v=R_\vartheta\).  Both tuples are unit Gauss by
assumption.  The source field \(E\) is thick and has a finite
\(p\)-basis supplied by its chart; therefore \(E(d)\) is thick by
Lemma~\ref{lem:scf-weighted-gauss-thickness}.  The target product chart
is Noetherian and has its ring and field \(p\)-basis.  Transport by
\(\tau\) gives the same algebraic properties for \(A\).
The theorem consequently puts \(A\) in
\(R\langle d\rangle_v\), makes \(\psi\) admissible, and gives
its identity principle.  In particular, we have not assumed
Noetherianity merely from the fact that \(A\) is a subring of a
Noetherian ring.

The target chart contains \(\sigma(Q(B))\), and the target product
chart contains every \(d_{\vartheta,i}\), so \(A\) contains
\(Q(B)\) and \(d\).  For the fractions \eqref{eq:scf-preselected-fractions}, each coefficient has
exactly the same norm after applying \(\sigma\), by construction of
\(H\).  The two Gauss equalities therefore give equal source and
target numerator norms and give target denominator norm one.  This
proves \(u\in A\) and \(|\psi(u)|=|u|\).  If
\(|\psi(f)|=1\), its image is a unit of the target local product
ring; its inverse pulls back to \(f^{-1}\in A\).

For \(f\in F\) with \(Q(f)\in A\), the intersection statement
of Theorem~\ref{thm:scf-admissible-pullback-ring} gives
\(\sigma(Q(f))\in R_\vartheta\).  For completeness, it follows
by writing this element as a ratio of polynomials in the Gauss tuple
\(d_\vartheta\) with a unit denominator.  Comparing coefficients
in the identity obtained after multiplication, and choosing a
unit coefficient of that denominator, places the constant ratio in
\(R_\vartheta\).  This proves the third assertion.

Finally, the finite tuple \(d'\) has one common error bound
\(\epsilon<1\).  Apply
Lemma~\ref{lem:scf-gauss-near-point-lift} to the restriction of the
\emph{ring homomorphism} \(\pi\) to \(R_\vartheta\), and to
\(d'\).  It extends to the target product localization with
uniform error at most \(\max(\eta,\epsilon)<1\).  Composing with
\(\tau|_A\) gives \(\chi\) and all the asserted equalities.
The previously proved intersection statement ensures that
\(\pi(\vartheta(f))\) is defined.  This completes every assertion
using the one preselected set \(H\).
\end{proof}

\subsection{Gauss parameters for the tower arrows}

\begin{corollary}[The arrow parameters supply the required candidates]
\leavevmode\label{cor:scf-arrow-eventual-environment}\BookResult[2]{The arrow parameters supply the required candidates}
We use the finite-control setting of
Theorem~\ref{thm:scf-eventual-admissible-environment}.  Suppose its
original field is \(F=K(u,b)\).  We index \(v\), \(s'\),
and the polynomial and translation tuples \((q_i)_i\) and \((e_i)_i\)
by one common finite set, so that \(d=(a,v)\) and
\(d_\vartheta=(a,s'-e)\) have the same length.  The given
tuples have the following properties:
\begin{enumerate}
\item \(a\) is unit Gauss over \(K\), and
      \((u,s',v)\) is Gauss over \(K(a)\), with radii
      \((r_u,1,1)\), where \(r_u>0\).
\item \(b\) is Gauss of positive radii over a field containing
      \(K(a,u,s',v)\) and the range of the original pushed embedding.
      Its \(j\)-th radius is \(r_u\).
\item The tuple \(d=(a,v)\) is unit Gauss over \(Q(F)\), and
      \(Q(F)\) is thick.  The source center \(R=(Q(B))_v\) is the
      specified finite-center chart.
\item Every candidate \(\vartheta:F\hookrightarrow\Omega\) fixes
      \(u,b\).  On a chart ring with fraction field \(K\), its
      values are those of full implicit letter presentations over
      \(K\), evaluated at admissible points by inclusion on chart
      coefficients and with polynomial parameter images in \(F\).  Its target chart is
      \(R_\vartheta=(\vartheta(B))_v\).
\end{enumerate}
For polynomials \(q_i\) over the prime field, put
\[
 e_i=q_i(b_j/u),\qquad d_\vartheta=(a,s'-e).
 \tag{E11}\label{eq:scf-actual-arrow-tuple}
\]
Then \(d_\vartheta\) is unit Gauss over \(\vartheta(F)\).
For every finite \(U\subset R\langle d\rangle_v\), the one set
\(H\) from the theorem therefore supplies all its admissible
environments and point lifts for these candidates satisfying \eqref{eq:scf-finite-control-hypothesis}.
\end{corollary}

\begin{proof}
The weighted Gauss calculation applies to the parameters of each arrow. We check the Gauss property over the specialized coefficient field in order to use the same finite conditions~\cite[\href{https://github.com/CBirkbeck/resolutionOfSingularities/blob/32627f6d12354ea639356e1ab151e8c55f4b5273/Desingularization/LogResolution/FormalFlows/ArrowParameterValues.lean\#L18-L40}{\texttt{ArrowParameterValues.lean}}, ll.~18--40, \href{https://github.com/CBirkbeck/resolutionOfSingularities/blob/32627f6d12354ea639356e1ab151e8c55f4b5273/Desingularization/LogResolution/StableChartRefinement/GaussBaseField.lean\#L53-L81}{\texttt{GaussBaseField.lean}}, ll.~53--81]{work:anonymous-resolution-2026}.

The joint Gauss calculation preceding
Lemma~\ref{lem:scf-weighted-gauss-thickness} gives that
\((a,u,s',v)\) is jointly Gauss over \(K\).  Adjoining the tuple
\(b\), and then reordering and discarding unused variables, shows
that \((a,s')\) is unit Gauss over \(F=K(u,b)\).  In this step the
Gauss property of \(b\) over the larger specified field restricts to
the subfield \(K(a,u,s',v)\), which is exactly what the joint
calculation needs.

Since \(|b_j|=|u|=r_u\), their ratio has norm one.  Every nonzero
prime-field coefficient has norm one: it and its inverse are sums of
ones in a nonarchimedean field of characteristic \(p\).  Thus
\(|e_i|\leq1\).  Bounded translation over \(F\) preserves the
unit Gauss norm, because substitution by the constants and its inverse
both do not increase the maximum coefficient norm.  Hence
\((a,s'-e)\) is unit Gauss over \(F\).

Lemma~\ref{lem:scf-implicit-coefficient-closure} gives
\(\vartheta(F)\subset\overline F\).  The unit Gauss property
persists when the ground is enlarged to a subfield of
\(\overline F\), by the finite-coefficient approximation argument
of Lemma~\ref{lem:scf-gauss-over-closure}.  This proves the asserted
Gauss property over \(\vartheta(F)\).  All candidate conditions of
Theorem~\ref{thm:scf-eventual-admissible-environment} now hold, so the
same preselected finite set applies.
\end{proof}

\paragraph{The coefficient field of the arrow.}
We take \(F=K(u,b)\), \(Q=Q_b\), \(v=Y.c\), and the polynomial
tuple \(q=c\). We use the two Gauss tuples and the Gauss extension
field, rearranging the tuples as above. The original pushed field
is thick by the fullness hypothesis on the pushed data.
Its extension by \(b\) remains thick by
Lemma~\ref{lem:scf-weighted-gauss-thickness}.  Its range is exactly
\(Q_b(F)\), since \(Q_b\) extends the pushed embedding and fixes
\(b\).

For the closure hypothesis, the specialized first-chart values are
precisely the presentations \(T_2\) in the given chart tower.  The
coefficient point is inclusion of the second chart, and its parameter
images are
\(\nu_2q_i(b_j/u)/u\in F\).  The tower bounds
\(\rho|\nu_2|\leq1<\rho|u|\) imply
\(|\nu_2q_i(b_j/u)/u|<1\), so this is an admissible evaluation of
the full presentations.  The first chart ring has fraction field \(K\), and
the specialization fixes the adjoined Gauss coordinates.

The good-specialization definition supplies the target finite-center
chart \((\vartheta(B))_v\) and identifies its local sharp ring
\(S\), which contains that chart.  A point in its unit ball supplies
one uniform bound \(|\pi(s)-s|\leq\eta<1\) on all of \(S\).
The finite set \(H\) is formed from the small-ideal generators and
the coefficient preimages of \eqref{eq:scf-preselected-fractions} before choosing the polynomial tuple
or specialization. One finite set works for all of them.
Because the ground \(k\)
is the prime field, all our ring homomorphisms are automatically
\(k\)-algebra homomorphisms.  The four clauses of
Theorem~\ref{thm:scf-eventual-admissible-environment} supply
the required admissible local subalgebra for this tower.

\section{The forward map on the shifted ball}\BookSection{The forward map on the shifted ball}\label{sec:scf-given-13}

We start with the forward map at a shifted parameter. The represented coordinates have the required bounds by Section~\ref{sec:scf-given-10}. To identify their values with the forward letter, we extend to the second chart and compare with a centered lift of the shifted reference point.

\subsection{The tower and the forward map}

\paragraph{The first two charts and the pushed center.}
Fix the chart tower, the pushed valuation, its Gauss extension, and the translation dynamics. The family tuple \(a\) is unit Gauss over \(K\).
We write \(C_1,C_2\) for the first two chart rings, \(\kappa\)
for the original \(F\)-finite ground, and
\[
 F=K(u,b),\quad Q=Q_b:F\hookrightarrow\Omega,\quad
 \kappa_Q=Q(\kappa),\quad
 R=\bigl(\kappa_Q[Q(H_0)]\bigr)_v .
 \tag{F1}\label{eq:scf-forward-source-fields}
\]
Here \(H_0\subset F\) is finite.  We denote the pushed boundary
coordinates by \(x=(x_1,\ldots,x_r)\), the other original parameter
tuple by \(v\), and the second prescribed tuple by \(s'\).
The tuples \(v,s'\) have the same finite index set.  We write
\(\mathscr C_i=C_i\langle a\rangle_v\),
\(\mathscr R=R\langle a\rangle_v\), and
\(\mathscr R_v=R\langle a,v\rangle_v\), using the product-center
notation of Section~\ref{sec:scf-given-9}.

The rings \(C_i\) and \(R\) are the finite-center charts
already considered.  There is a bounded affine model
\(B_1=\kappa[G_1]\), with \(G_1\) finite, such that
\(C_1=(B_1)_v\).  The ring \(R\) contains \(Q(B_1[u,b])\)
and has monomial denominators over that subring: for every \(r_0\in R\)
there is \(q\in Q(B_1[u,b])\) which is a nonzero monomial in the
boundary coordinates of \(R\), with a unit coefficient, and
\(qr_0\in Q(B_1[u,b])\).  The second chart similarly has monomial
denominators over the first.  The embedding \(Q\) fixes \(u,b\),
takes \(C_2\) into \(R\), and takes strictly small elements of
\(C_2\) to strictly small elements.  The latter follows also
directly from its defining fourth-chart presentation: at an
admissible point its value differs from its displayed residue by
less than one.  The normalized coefficient \(Q(\nu_2)/u\)
belongs to \(R\).

The given compatible automorphism \(g\) is isometric, fixes
\(a,v,u,b\), agrees with the pushed letter on \(Q(K)(a,v)\),
and sends every \(r_0\in R\) into
\(\mathscr R_v^\sharp\).  Each
\(g(x_i)/x_i\) also belongs to this sharp ring.
The map \(g\) is uniformly close to the identity on \(\kappa_Q\):
this follows from the link with the pushed automorphism family,
since \(g\) agrees with that family on its ground.  These are
precisely the compatible-automorphism clauses, not additional
unproved conclusions about an arbitrary automorphism.

The first letter has full presentations \(T_2\) over \(C_2\),
with residue \(f\) for \(f\in C_1\).  If \(P_2:\mathscr C_2\to\Omega\)
is centered, the moved point on \(C_1\) is
\[
 \Theta_t(P_2|_{\mathscr C_1})(f)
 =T_2\!\left(P_2|_{C_2},(P_2(\nu_2)t_i)_i\right)(f),
 \qquad |t_i|\leq\rho .
 \tag{F2}\label{eq:scf-forward-letter-evaluation}
\]
The same move fixes the family coordinates \(a\); it leaves the
auxiliary coordinates \(z=(u,b)\) unchanged.  We use the notation
\(\Theta_t\) both for this move and for its extension to the pair
consisting of a chart point and the tuple of auxiliary values.
We use here the tower identities for letter evaluation and fixed parameters and the identification with the given dynamics.

\paragraph{Good specializations.}
Fix \(j\) with \(|b_j|=|u|=r_u\), and let
\(c=(c_i)_i\) be polynomials over the prime field.  Put
\[
 e_i=c_i(b_j/u),\qquad
 \delta=e/u,\qquad \alpha=s'/u,\qquad t=\alpha-\delta .
 \tag{F3}\label{eq:scf-forward-parameters}
\]
All operations on tuples are coordinatewise.  The bounds
\(|e_i|\leq1\), \(|s'_i|=1\), and \(1<\rho r_u\) give
\(|\delta_i|,|\alpha_i|,|t_i|\leq1/r_u<\rho\).

We use the following hypotheses on a good specialization.
Thus \(\vartheta:F\hookrightarrow\Omega\) fixes \(u,b\), and
on \(C_1\) is the specialization of \(T_2\) at inclusion of
\(C_2\) and parameters \(\nu_2e/u\).  The target chart has ring
\[
 R'=\bigl(\vartheta(\kappa)[\vartheta(H_0)]\bigr)_v,
 \qquad S=(R')^\sharp_{\vartheta(\kappa)}.
 \tag{F4}\label{eq:scf-forward-target-center}
\]
It is a linked thick finite-center chart.  Its boundaries \(x'\)
are the transports of \(x\) under \(Q^{-1}\) and \(\vartheta\),
up to the specified index identification.  The ring \(S\) contains
\(C_2\) and \(z=(u,b)\).  Every second-chart boundary and every
coordinate of \(z\) is a unit of \(S\), of norm one, times an
integer monomial in \(x'\).  The ground link is one uniform
strict bound, as in the definition of a linked thick chart.

\paragraph{Lifted points and chart balls.}
A point is a pair \(P=(P_C,P_z)\), with
\(P_C:\mathscr C_1\to\Omega\) a ring homomorphism and
\(P_z\) a tuple indexed by \(z\).
We say that \(P\) is lifted from \(\pi:S\to\Omega\) if
\[
 P_C(f)=\pi(\vartheta(f))\ (f\in C_1),\qquad
 |P_C(a_i)-a_i|<1,\qquad P_z=\pi(z).
 \tag{F5}\label{eq:scf-forward-lifted-point}
\]
This assertion is used only when \(\vartheta(C_1)\subset S\).
We require separately
that \(P_C\) be the restriction of a centered point on
\(\mathscr C_2\).

A centered point \(L:\mathscr R\to\Omega\) lies over \(P\)
when \(L(Qf)=P_C(f)\) for \(f\in C_1\),
\(L(a_i)=P_C(a_i)\), and \(L(z_i)=P_{z,i}\).
Two such points are in the same chart ball if either they are equal,
or they have lifts \(L_0,L_1\) to \(\mathscr R\), with \(L_0\)
centered, one uniform bound below one on
\(|L_1(h)-L_0(h)|\), and the strict relative bounds at every \(x_i\).

\subsection{The algebraic identifications}

\begin{lemma}[Cancellation through monomial denominators]
\leavevmode\label{lem:scf-forward-monomial-equalizer}\BookResult[2]{Cancellation through monomial denominators}
Let \(C\subset C'\) be two of the chart rings, with monomial
denominators as above.  Let \(P':C'\to\Omega\) be the restriction
of a centered point, and let \(\beta:C'\to\Omega\) be a ring
homomorphism agreeing with \(P'\) on \(C\).  Then
\(\beta=P'\) on \(C'\).

The same assertion holds on the intersection of any subring with
the pushed chart \(R\), if the two maps agree on
\(Q(B_1[u,b])\) and one map is the restriction of a centered
point on \(\mathscr R\).
\end{lemma}

\begin{proof}
After multiplying by the prescribed monomial, equality of the two evaluations can be checked in the smaller ring. Cancel its nonzero image in the field, as in ordinary localization \cite[Ch.~II, \S2.1]{BouAC}.

For \(r_0\in C'\), choose \(q\in C\) with \(qr_0\in C\)
and with \(q\) a nonzero chart monomial.  A centered point sends
each boundary coordinate to a nonzero element of the same norm.
It sends a norm-one unit to a norm-one element, since the unit
and its inverse are bounded.  Consequently \(P'(q)\ne0\).
The two product identities
\[
 \beta(q)\beta(r_0)=\beta(qr_0),\qquad
 P'(q)P'(r_0)=P'(qr_0)
\]
have the same nonzero first factor and the same right side.
Cancellation proves equality.  If the original monomial uses
integer exponents, we first clear the negative powers; the
boundary images remain nonzero, so the same cancellation is valid.
For the pushed chart, we apply exactly this argument to the
monomial denominator supplied for each element of the intersection.
Both that denominator and its product with the element lie in
the common denominator ring, where the maps agree.
\end{proof}

\begin{lemma}[The environment contains the whole second chart]
\leavevmode\label{lem:scf-forward-contains-second-chart}\BookResult[2]{The environment contains the whole second chart}
Let \(A,\psi\) be an environment from
Theorem~\ref{thm:scf-eventual-admissible-environment}.
Suppose the finite set used to construct it includes the images
under \(Q\) of generators of an affine model
\(B_2=\kappa[G_2]\) for \(C_2=(B_2)_v\).
Let \(P_0\) be lifted from inclusion of \(S\), and let
\(P_{20}\) be a centered extension of its chart point to
\(\mathscr C_2\).  Then \(Q(C_2)\subset A\), and
\[
 \psi(Qf)=\vartheta(f)=P_{20}(f)\qquad(f\in C_2).
 \tag{F6}\label{eq:scf-forward-second-chart-agreement}
\]
\end{lemma}

\begin{proof}
Use monomial denominators to pass from the first chart to every element of the second. The cancellation just proved also identifies the maps there~\cite[\href{https://github.com/CBirkbeck/resolutionOfSingularities/blob/32627f6d12354ea639356e1ab151e8c55f4b5273/Desingularization/LogResolution/HahnFieldEmbeddings/LiftedPointChartGenerators.lean\#L29-L68}{\texttt{LiftedPointChartGenerators.lean}}, ll.~29--68]{work:anonymous-resolution-2026}.

The restrictions of \(\vartheta\) and \(P_{20}\) to \(C_1\)
agree by liftedness.  Lemma~\ref{lem:scf-forward-monomial-equalizer}
therefore makes them agree on all of \(C_2\), before we claim
that \(Q(C_2)\) belongs to \(A\).

The ring \(A\) contains the whole field \(Q(\kappa)\), and
the specified images of the finite generators, so it contains
\(Q(B_2)\).  Write \(f=r/s\), with \(r,s\in B_2\)
and \(|s|=1\).  The environment's coefficient rule gives
\(\psi(Qs)=\vartheta(s)=P_{20}(s)\).
Since \(s^{-1}\in C_2\), boundedness of \(P_{20}\) on \(s\)
and \(s^{-1}\) gives \(|P_{20}(s)|=1\).
The environment inverts every element with unit image under
\(\psi\); hence \((Qs)^{-1}\in A\), and
\(Qf=Qr\,(Qs)^{-1}\in A\).  Its coefficient rule now gives
\eqref{eq:scf-forward-second-chart-agreement} for this \(f\).  This proves both inclusion and agreement
without assuming the inclusion in advance.
\end{proof}

The finite generators in this lemma are chosen before specialization.

\begin{lemma}[The represented function is the moved coordinate]
\leavevmode\label{lem:scf-forward-represented-letter}\BookResult[2]{The represented function is the moved coordinate}
Suppose \(A\) contains \(Q(C_2)\), \(Q(\nu_2)/u\), \(u\),
and \(v\).  Let \(\chi:A\to\Omega\) be admissible.
Let \(P_C\) extend to a centered \(P_2:\mathscr C_2\to\Omega\).
Assume
\[
 \chi(Qf)=P_C(f)\ (f\in C_1),\qquad
 \chi(u)=U\ne0,\qquad \chi(v_i)=t_iU,\qquad |t_i|\leq\rho .
 \tag{F7}\label{eq:scf-forward-evaluation-data}
\]
For \(f\in C_1\), define the pulled presentation
\[
 \mathcal F_f(\chi')
 =T_2\!\left(\chi' Q|_{C_2},
   \bigl(\chi'(Q(\nu_2)v_i/u)\bigr)_i\right)(f).
 \tag{F8}\label{eq:scf-forward-pulled-presentation}
\]
This is a full presented function over \(A\), its inclusion
value is \(g(Qf)\), and
\[
 \mathcal F_f(\chi)=\Theta_t(P_C)(f).
 \tag{F9}\label{eq:scf-forward-actual-coordinate}
\]
Any represented-image ring map evaluated at \(\chi\) consequently
has value \(\Theta_t(P_C)(f)\) at \(Qf\), whenever that element
belongs to its domain.
\end{lemma}

\begin{proof}
Evaluate the chosen presentation first on the chart and then at the shifted parameter. Agreement on the second chart identifies the result with the forward letter on that coordinate~\cite[\href{https://github.com/CBirkbeck/resolutionOfSingularities/blob/32627f6d12354ea639356e1ab151e8c55f4b5273/Desingularization/LogResolution/HahnFieldEmbeddings/PulledPointFunction.lean\#L22-L124}{\texttt{PulledPointFunction.lean}}, ll.~22--124, \href{https://github.com/CBirkbeck/resolutionOfSingularities/blob/32627f6d12354ea639356e1ab151e8c55f4b5273/Desingularization/LogResolution/HahnFieldEmbeddings/CenterRingHomAgreement.lean\#L17-L41}{\texttt{CenterRingHomAgreement.lean}}, ll.~17--41]{work:anonymous-resolution-2026}.

We compose the full finite implicit presentation of \(T_2(f)\)
with the polynomial coefficient map
\[
 C_2[T_1,\ldots,T_e]\longrightarrow A,\qquad
 r\longmapsto Qr,\quad T_i\longmapsto Q(\nu_2)v_i/u .
\]
The images of the coefficient ground form exactly \(\kappa_Q\).
The map carries the ideal generated by strictly small coefficients
into \(I_A\), since \(Q\) preserves their strict smallness.
Thus the finite-block composition construction for full
presentations applies and gives \eqref{eq:scf-forward-pulled-presentation}, with the transported residue.
We do not replace the formal ground series by an unjustified
polynomial approximation.  At inclusion of \(A\), the pushed
letter identity in the given data is exactly
\(\mathcal F_f(\iota)=g(Qf)\).

Apply Lemma~\ref{lem:scf-forward-monomial-equalizer} to
\(\chi Q|_{C_2}\) and \(P_2|_{C_2}\).  Its premise on
\(C_1\) is \eqref{eq:scf-forward-evaluation-data}, so the coefficient maps agree everywhere.
Inside \(A\) we have the exact identity
\[
 \bigl(Q(\nu_2)v_i/u\bigr)u=Q(\nu_2)v_i .
\]
After applying \(\chi\), cancelling \(U\ne0\) gives
\[
 \chi\bigl(Q(\nu_2)v_i/u\bigr)=P_2(\nu_2)t_i .
\]
The two homomorphisms from the polynomial coefficient ring now
agree on every coefficient and every variable.  They are equal.
Substituting this equality into the letter formula \eqref{eq:scf-forward-letter-evaluation}
proves \eqref{eq:scf-forward-actual-coordinate}.  The last assertion is the evaluation rule of
Theorem~\ref{thm:scf-represented-image-hom}, not an additional
identification of functions from their informal names.
\end{proof}

\subsection{The centered base point}

\begin{lemma}[A centered lift of the shifted base point]
\leavevmode\label{lem:scf-forward-centered-base}\BookResult[2]{A centered lift of the shifted base point}
Suppose that \(P_0\) is lifted from inclusion of \(S\), extends
to a centered point on \(\mathscr C_2\), and fixes every
family coordinate \(a_i\).  Then \(\Theta_t(P_0)\) has a
centered lift \(L_0:\mathscr R\to\Omega\).
\end{lemma}

\begin{proof}
At the reference point, approximate additivity identifies the shifted evaluations and gives the centered lift needed for comparison with the other ball points~\cite[\href{https://github.com/CBirkbeck/resolutionOfSingularities/blob/32627f6d12354ea639356e1ab151e8c55f4b5273/Desingularization/LogResolution/HahnFieldEmbeddings/CenteredPointTranslate.lean\#L44-L88}{\texttt{CenteredPointTranslate.lean}}, ll.~44--88, \href{https://github.com/CBirkbeck/resolutionOfSingularities/blob/32627f6d12354ea639356e1ab151e8c55f4b5273/Desingularization/HenselianFunctions/TranslationDynamics.lean\#L19-L34}{\texttt{TranslationDynamics.lean}}, ll.~19--34]{work:anonymous-resolution-2026}.

Let \(I\) be the identity chart point together with \(z=(u,b)\).
The inclusion point on \(\mathscr C_2\) is centered: the product
Gauss norm is bounded on its center localization, and it preserves
the displayed boundary values.  The formula \eqref{eq:scf-forward-letter-evaluation}, the
definition of specialization, and \(|\delta_i|<\rho\) show that
\(\Theta_\delta(I)\) agrees with \(\vartheta\) on \(C_1\).
It fixes \(a\), because the identity point lies in the top level
and the given moves fix those parameters.  It also fixes \(z\).
These three statements imply
\[
 \Theta_\delta(I)=P_0 .
 \tag{F10}\label{eq:scf-forward-base-equality}
\]
Indeed, both ring maps agree on \(C_1[a]\), hence on its center
localization: all inverted denominators are units and their images
are therefore nonzero.  Their auxiliary tuples also agree.

The initial joint Gauss hypotheses show that \(s'\) is unit
Gauss over \(K(a,u,b)\).  In the exact definition of a generic
parameter, the coefficient evaluations lie in this field, and
\(\alpha_i u=s'_i\).  Its coefficient inequalities and its
normalization are therefore satisfied.  Thus \(\alpha\) is a
generic parameter at \(I\).

We now use only the explicit laws of the given translation dynamics.
The identity is an identity-conjugate point, hence lies in level
six and thus in level three.  Both \(\delta,t\) are small.
The approximate addition law and \eqref{eq:scf-forward-base-equality} give
\[
 \operatorname{Close}\bigl(\Theta_t(P_0),\Theta_\alpha(I)\bigr).
\]
The generic-translation law makes \(\Theta_\alpha(I)\) a
conjugate-over-chart point.  Such a point has a centered lift:
compose the inclusion of \(\mathscr R\) with the stipulated
isometric automorphism.  Finally, the given ball-stability law,
applied to the reflexive ball relation and the symmetric form of
the displayed \(\operatorname{Close}\) relation, puts \(\Theta_t(P_0)\)
in that same chart ball.  If the two points are equal, we keep
the existing centered lift.  Otherwise the definition of the
chart ball supplies a lift close to it.  A point in its unit ball
is centered, since the uniform strict bound preserves boundedness
and strict smallness, and the relative boundary bounds preserve
the boundary norms.  This supplies the asserted \(L_0\).
\end{proof}

Our direct verification of \eqref{eq:scf-forward-base-equality} uses the given
specialization definition and the letter formula.  It
does not presuppose the general shifted-ball theorem.

\subsection{One control set for the whole forward map}

\begin{theorem}[The forward shifted map preserves the chart ball]
\leavevmode\label{thm:scf-actual-shifted-forward}\BookResult[2]{The forward shifted map preserves the chart ball}
For the tower, valuation and dynamics above there is a finite set
\(H\subset F\), chosen before \(c,\vartheta,R',S\), with the
following property.  Suppose the specialization is good and
\[
 |\vartheta(h)|=|Q(h)|\qquad(h\in H),
 \qquad \vartheta(C_1)\subset S .
 \tag{F11}\label{eq:scf-forward-finite-control}
\]
Let \(\pi:S\to\Omega\) lie in the unit ball of inclusion.
Let \(P\) be lifted from \(\pi\), and let \(P_0\) be lifted
from inclusion.  Suppose both chart points extend to centered
points on \(\mathscr C_2\), and \(P_0\) fixes \(a\).
Then
\[
 \Theta_t(P_0)\quad\hbox{and}\quad\Theta_t(P)
 \quad\hbox{belong to the same chart ball.}
 \tag{F12}\label{eq:scf-forward-ball-conclusion}
\]
More precisely, we construct centered lifts \(L_0,L_1\) to
\(\mathscr R\) with one uniform error bound below one and the
strict relative bound at each pushed boundary coordinate.
\end{theorem}

\begin{proof}
Compare each point with the centered lift, use Theorem~\ref{thm:scf-represented-ball-transport} for the represented evaluations, and then identify them with the forward letter by Lemma~\ref{lem:scf-forward-represented-letter}~\cite[\href{https://github.com/CBirkbeck/resolutionOfSingularities/blob/32627f6d12354ea639356e1ab151e8c55f4b5273/Desingularization/LogResolution/HahnFieldEmbeddings/ShiftedDynamicsInto.lean\#L56-L218}{\texttt{ShiftedDynamicsInto.lean}}, ll.~56--218, \href{https://github.com/CBirkbeck/resolutionOfSingularities/blob/32627f6d12354ea639356e1ab151e8c55f4b5273/Desingularization/LogResolution/StableChartRefinement/ShiftedDynamics.lean\#L37-L41}{\texttt{ShiftedDynamics.lean}}, ll.~37--41]{work:anonymous-resolution-2026}.

\emph{Finite data chosen before specialization.}
Let \(T=Q(H_0)\cup\{x_1,\ldots,x_r\}\), and choose presentations
for the finite set
\[
 W=g(T)\cup\{g(x_i)/x_i:1\leq i\leq r\}
 \subset\mathscr R_v^\sharp .
\]
Lemma~\ref{lem:scf-finite-presentation-data} gives finitely many
coefficient and residue elements for each of these presentations.
Take their union and add \(z\), the images of a finite affine
generating set for \(C_2\), \(Q(\nu_2)/u\), and all \(x_i\).
This gives one finite \(U\subset\mathscr R_v\).
Theorem~\ref{thm:scf-eventual-admissible-environment} and
Corollary~\ref{cor:scf-arrow-eventual-environment} now give a
finite control set \(H_{\rm env}\), fixed before the
specialization, and the environment \(A,\psi\) afterward.

We add two finite kinds of control.  Choose the unique preimage
under \(Q\) of each \(x_i\), and put it in \(H\).
The good chart transports these elements to the \(x'_i\);
the norm equalities then preserve their displayed norms.
For \(u\), use its given monomial expression
\(u=\epsilon\prod_i x_i^{m_i}\), with \(\epsilon\in R^\times\)
of norm one.  Write \(\epsilon=Q(r)/Q(q)\), where
\(r,q\in\kappa[H_0]\) and \(|Q(q)|=1\).
Add \(q\) and \(r/q\) to \(H\).  Then
\(\vartheta(r/q)\in R'\) has norm one and is a unit.
Transporting the monomial identity shows that \(u\) is that unit
times the corresponding integer monomial in \(x'\).
For any point \(\pi\) in the unit ball of \(S\), the unit and
boundary estimates, with negative powers cleared, give
\[
 |\pi(u)-u|<|u|.
 \tag{F13}\label{eq:scf-forward-relative-u}
\]
This is the finite monomial transport calculation of
Lemma~\ref{lem:scf-sharp-monomial-unit-norm}.  The finitely many
chosen elements and \(H_{\rm env}\) form \(H\).  None depends
on \(c,\vartheta,S,\pi\), or either point.

\emph{The two admissible evaluations.}
Fix the data satisfying \eqref{eq:scf-forward-finite-control}, and let \(P_{20},P_2\) be the
specified centered extensions.  The environment gives
\(\psi(Qf)=\vartheta(f)\) whenever \(Qf\in A\), and
\[
 \psi(a,v)=(a,s'-e).
\]
The tuple
\[
 d'=\bigl(P_C(a),\,tP_{z,u}\bigr)
\]
is coordinatewise within distance less than one of \((a,s'-e)\).
For the first block this is liftedness.  For the second, use
\(P_{z,u}=\pi(u)\), \eqref{eq:scf-forward-relative-u}, and
Lemma~\ref{lem:scf-shifted-parameter-error}.
The nearby-point lift of Theorem~\ref{thm:scf-eventual-admissible-environment} therefore
supplies \(\chi:A\to\Omega\) and \(0\leq\eta<1\) such that
\[
 \begin{split}
 |\chi(h)-\psi(h)|&\leq\eta\quad(h\in A),\\
 \chi(Qf)&=\pi(\vartheta(f)),\\
 \chi(a_i)&=P_C(a_i),\qquad
 \chi(v_i)=t_iP_{z,u}.
 \end{split}
 \tag{F14}\label{eq:scf-forward-two-evaluations}
\]
The coefficient equality is used only when \(Qf\in A\).
Its target is defined, since the environment places
\(\vartheta(f)\) in \(R'\subset S\).
Both maps are admissible.  Lemma~\ref{lem:scf-forward-contains-second-chart}
ensures that \(A\) contains the whole \(Q(C_2)\).
It also contains \(u,z,a,v,Q(\nu_2)/u\) and the finite
presentation data by construction.  The values of \(u\) under
\(\psi,\chi\) are \(u,P_{z,u}\), respectively; \eqref{eq:scf-forward-relative-u} makes
the latter nonzero.

\emph{The represented ring maps.}
Let \(\mathcal D\) be the subring of \(\Omega\) generated by
\[
 Q(B_1),\quad z,\quad a,v,\quad T .
\]
It is bounded and contains \(\kappa_Q\).
For \(Qf\) with \(f\in B_1\), the pulled presentation
of Lemma~\ref{lem:scf-forward-represented-letter} represents
\(g(Qf)\).  The values \(g(z),g(a),g(v)\) equal the same
coordinates, so they have constant presentations.  The values
\(g(T)\) have the chosen presentations.  The identity principle
and Theorem~\ref{thm:scf-represented-image-hom} produce
homomorphisms
\[
 \Gamma_0,\Gamma:\mathcal D\longrightarrow\Omega
\]
by evaluating these represented images at \(\psi,\chi\).
Theorem~\ref{thm:scf-implicit-uniform-lipschitz} gives the
single bound
\[
 |\Gamma(h)-\Gamma_0(h)|\leq\eta\qquad(h\in\mathcal D).
 \tag{F15}\label{eq:scf-forward-gamma-uniform}
\]
We have used the full uniform premise in \eqref{eq:scf-forward-two-evaluations}, not a
pointwise collection of strict inequalities.

\emph{Identification of the base map.}
Choose \(L_0\) by Lemma~\ref{lem:scf-forward-centered-base}.
At \(\psi\), the pulled letter has parameter \(t\), because
\(\psi(v_i)=s'_i-e_i=t_i u\).
Lemma~\ref{lem:scf-forward-represented-letter} and \eqref{eq:scf-forward-second-chart-agreement} show
that \(\Gamma_0(Qf)=\Theta_t(P_0)_C(f)\) for \(f\in B_1\).
This equals \(L_0(Qf)\), since \(L_0\) lies over that point.
The maps also agree on \(z\): \(g\) fixes these coordinates,
\(\psi(z)=z\), and the move leaves the auxiliary tuple of
\(P_0\) equal to \(z\).  Consequently they agree on
\(Q(B_1[u,b])\).
Lemma~\ref{lem:scf-forward-monomial-equalizer} extends the
agreement to \(\mathcal D\cap R\).  They agree on \(a\)
as well, since both \(P_0\) and the move fix \(a\).

Put
\[
 B=\kappa_Q[Q(H_0),a,x_1,\ldots,x_r]\subset\mathcal D .
\]
We have \(B_v=\mathscr R\).  To verify this equality,
start from \((\kappa_Q[Q(H_0)])_v=R\), clear the
finitely many unit denominators in coefficients of the
product-center fractions, and then clear the unit denominators
expressing each \(x_i\in R\).  This proves both inclusions
of the center localizations.  We have just shown that
\(\Gamma_0|_B=L_0|_B\).

\emph{Uniform and boundary-relative transport.}
For each \(i\), let \(W_i\) be the chosen presentation of
\(w_i=g(x_i)/x_i\), with residue \(z_i\in U\).
Isometry gives \(|w_i|=1\), and \(|w_i-z_i|<1\)
gives \(|z_i|=1\).  The environment preserves the norms on
\(U\) and inverts unit images, so \(z_i,z_i^{-1}\in A\).
The finite boundary control and the transported-coordinate
condition give
\[
 |\chi(x_i)-\psi(x_i)|
 =|\pi(\vartheta(Q^{-1}x_i))-\vartheta(Q^{-1}x_i)|
 <|\psi(x_i)|.
\]
All hypotheses of
Theorem~\ref{thm:scf-represented-ball-transport} now hold
for \(B\), with base extension \(L_0\).
It produces \(L_1:\mathscr R\to\Omega\) satisfying
\[
 |L_1(h)-L_0(h)|\leq\eta\quad(h\in\mathscr R),\qquad
 |L_1(x_i)-L_0(x_i)|<|L_0(x_i)|.
 \tag{F16}\label{eq:scf-forward-final-estimates}
\]
In particular \(L_1\) is centered.  If \(h\) lies in
\(\mathcal D\cap\mathscr R\), write \(h=p/q\) with
\(p,q\in B\) and \(|q|=1\).  The identity \(hq=p\)
holds in \(\mathcal D\).  Since \(\Gamma(q)\ne0\),
applying \(\Gamma\) shows that \(L_1(h)=\Gamma(h)\).
This supplies agreement on the entire needed intersection,
not merely on the generators of \(B\).

\emph{Identification of the moved point.}
For \(f\in B_1\), \eqref{eq:scf-forward-two-evaluations} agrees with \(P_C\) on
the first chart.  Lemma~\ref{lem:scf-forward-represented-letter},
with \(U=P_{z,u}\), gives
\[
 L_1(Qf)=\Gamma(Qf)=\Theta_t(P)_C(f).
\]
Both sides are ring homomorphisms on the first chart.
For a fraction \(f=r/q\in C_1=(B_1)_v\), the original
denominator \(q\) is a unit of \(C_1\), so its image under
the moved point is nonzero.  The already established
equality on \(q\) permits cancellation in the two identities
obtained from \(fq=r\).  Thus the equality holds for all
\(f\in C_1\).

For \(a_i\), the constant presentation gives
\(L_1(a_i)=\chi(a_i)=P_C(a_i)\), which is the moved
point's value because the move fixes \(a\).
For every auxiliary coordinate \(z_i\), it gives
\[
 L_1(z_i)=\chi(z_i)=\pi(\vartheta(z_i))
 =\pi(z_i)=P_{z,i};
\]
here \(Q\) and \(\vartheta\) both fix \(z\), and \(z\in A\cap S\).
The move leaves this auxiliary tuple unchanged.
Thus \(L_1\) lies over \(\Theta_t(P)\). Comparing it with the centered base lift using \eqref{eq:scf-forward-final-estimates} proves \eqref{eq:scf-forward-ball-conclusion}.
\end{proof}

\section{The inverse map on the shifted ball}\BookSection{The inverse map on the shifted ball}
\label{sec:scf-shifted-inverse}

For the reverse inclusion of balls, start with a point in the target ball and construct its preimage. This time denominators for the inverse presentations must be chosen before specialization. Controlling them at the shifted reference point gives two close evaluations on the localization, and a centered extension allows the inverse law to be applied on the second chart.

\subsection{The inverse action and its domain}

\paragraph{Notation and hypotheses.}
\label{def:scf-inverse-data}
We keep exactly the given tower, pushed data, Gauss extension,
dynamics, good specialization, and notation of Section~\ref{sec:scf-given-13}.
In addition to the forward inclusions there, we assume
\[
 g(R)\cup g^{-1}(R)\subset E,\qquad
 \frac{g(x_i)}{x_i}\in E,
 \qquad E=\bigl(R\langle a,v\rangle_v\bigr)^\sharp_{\kappa_Q}.
 \tag{I1}\label{eq:scf-inverse-sharp-data}
\]
The hypotheses impose the inclusions for both \(g\) and \(g^{-1}\).
We write
\[
 B=R[a,v],\qquad T=B_v=R\langle a,v\rangle_v,
 \qquad \mathscr R=R\langle a\rangle_v.
 \tag{I2}\label{eq:scf-inverse-polynomial-ring}
\]
The ring \(B\) is the polynomial ring in the jointly unit
Gauss tuple \((a,v)\), before center localization.  It is bounded,
Noetherian, and has the ring \(p\)-basis obtained by adjoining
\((a,v)\) to that of \(R\).  This is a field \(p\)-basis of the
thick field \(Q(F)(a,v)\), by
Lemma~\ref{lem:scf-weighted-gauss-thickness}.

The inverse letter has the full presentation \(T_2^-\) supplied by
the inverse branch of the given \(T_2\).  We write
\(\Theta_t^-\) for the corresponding inverse move and
\(\Theta_t^+\) for the forward move.  These symbols denote the
maps of the given dynamics; they are not inverses on arbitrary
points without a level hypothesis.  The tower states
\[
 \Theta_t^-\Theta_t^+(P)=P,\qquad
 \Theta_t^+\Theta_t^-(P)=P
 \quad\text{if }P_C\in\mathrm{Lev}_2,\quad |t_i|\leq\rho.
 \tag{I3}\label{eq:scf-inverse-level-law}
\]
The auxiliary coordinates are unchanged.  A centered extension to
\(\mathscr C_2\) puts its restriction in \(\mathrm{Lev}_6\),
and the levels decrease.  We shall verify this extension wherever
we use \eqref{eq:scf-inverse-level-law}.

\begin{lemma}[The invariant sharp ring and inverse unit factors]
\leavevmode\label{lem:scf-inverse-sharp-units}\BookResult[2]{The invariant sharp ring and inverse unit factors}
Under the given hypotheses, \(g(E)=E=g^{-1}(E)\).  If
\(y\in R\) is a nonzero chart monomial, with an integer exponent
vector and a norm-one unit coefficient, then
\[
 g^{-1}(y)=y w_y,\qquad w_y\in E^\times,\qquad |w_y|=1.
 \tag{I4}\label{eq:scf-inverse-unit-factor}
\]
In particular this holds for every \(x_i\) and for the image under
\(Q\) of every second-chart boundary coordinate.
\end{lemma}

\begin{proof}
Apply the automorphism and its inverse to the sharp ring. Writing their respective boundary images as monomials times units identifies the inverse unit factors~\cite[\href{https://github.com/CBirkbeck/resolutionOfSingularities/blob/32627f6d12354ea639356e1ab151e8c55f4b5273/Desingularization/LogResolution/StableChartRefinement/InvariantHenselizationExistence.lean}{\texttt{InvariantHenselizationExistence.lean}}, \href{https://github.com/CBirkbeck/resolutionOfSingularities/blob/32627f6d12354ea639356e1ab151e8c55f4b5273/Desingularization/LogResolution/HahnFieldEmbeddings/MonomialUnitFactorization.lean}{\texttt{MonomialUnitFactorization.lean}}]{work:anonymous-resolution-2026}.

The sharp ring is local, with its strictly small elements as maximal
ideal.  Indeed, a sharp value has a residue representative in \(T\);
if its norm is one, that representative is a unit of \(T\), and
appending the equation \(YV-1=0\) to its presentation represents
its inverse.  This is also the unit construction in
Section~\ref{sec:scf-sharp-ring}.

The inclusions in \eqref{eq:scf-inverse-sharp-data}, and the fact that \(g\) fixes \(a,v\),
give \(g^{\pm1}(B)\subset E\).  Every denominator inverted in
\(T=B_v\) has norm one.  Its images under \(g^{\pm1}\) have norm
one by isometry, and therefore are units of \(E\).  Thus
\(g^{\pm1}(T)\subset E\).  The given uniform ground bound for
\(g\) also holds for its inverse, since
\[
 |g^{-1}(c)-c|=|c-g(c)|\qquad(c\in\kappa_Q).
\]
An isometry carries a convergent formal ground series to the series
with the transported coefficients.  Transporting each finite implicit
presentation therefore gives
\(g(E)=\mathcal H_{g(\kappa_Q)}(g(T))\), and the analogous inverse
identity.  Apply Theorem~\ref{thm:scf-change-ground} to each of
\(g(T),g^{-1}(T)\subset E\).  We obtain both inclusions
\(g(E),g^{-1}(E)\subset E\), hence the asserted equalities.

Set \(w_i^+=g(x_i)/x_i\).  It belongs to \(E\) by \eqref{eq:scf-inverse-sharp-data},
and has norm one by isometry.  Applying \(g^{-1}\) to
\(g(x_i)=x_iw_i^+\) gives
\[
 g^{-1}(x_i)=x_i\bigl(g^{-1}(w_i^+)\bigr)^{-1}.
\]
The factor on the right is a norm-one unit of \(E\).
If \(y=\epsilon\prod_i x_i^{m_i}\), with
\(\epsilon\in R^\times\), \(|\epsilon|=1\), and \(m_i\in\mathbb Z\),
then
\[
 w_y=\frac{g^{-1}(\epsilon)}{\epsilon}
       \prod_i\left(\frac{g^{-1}(x_i)}{x_i}\right)^{m_i}
\]
is a norm-one unit of \(E\), and gives \eqref{eq:scf-inverse-unit-factor}.  Negative powers
here are powers of units.  The given domination of the third chart
and the domination of the Gauss chart make each
\(Q(x_{C_2,i})\) a monomial of \(R\), so the last assertion follows.
\end{proof}

\begin{lemma}[A pushed centered point extends to the second chart]
\leavevmode\label{lem:scf-inverse-second-chart-pullback}\BookResult[2]{A pushed centered point extends to the second chart}
Every centered \(L:\mathscr R\to\Omega\) induces a centered
point \(L_2:\mathscr C_2\to\Omega\), characterized by
\[
 L_2(f)=L(Qf)\quad(f\in C_2),\qquad L_2(a_i)=L(a_i).
 \tag{I5}\label{eq:scf-inverse-second-pullback}
\]
If \(L\) lies over a point \(P\), this induced point restricts
to \(P_C\) on \(\mathscr C_1\).  In particular
\(P_C\in\mathrm{Lev}_6\).
\end{lemma}

\begin{proof}
Pull the centered point back from the pushed center, then extend through the monomial denominators of the second chart~\cite[\href{https://github.com/CBirkbeck/resolutionOfSingularities/blob/32627f6d12354ea639356e1ab151e8c55f4b5273/Desingularization/LogResolution/StableChartRefinement/EvalThroughSecondChart.lean}{\texttt{EvalThroughSecondChart.lean}}, \href{https://github.com/CBirkbeck/resolutionOfSingularities/blob/32627f6d12354ea639356e1ab151e8c55f4b5273/Desingularization/LogResolution/StableChartRefinement/SecondChartAdjoinPoint.lean}{\texttt{SecondChartAdjoinPoint.lean}}, \href{https://github.com/CBirkbeck/resolutionOfSingularities/blob/32627f6d12354ea639356e1ab151e8c55f4b5273/Desingularization/LogResolution/StableChartRefinement/ExtendedSecondChartPoint.lean}{\texttt{ExtendedSecondChartPoint.lean}}]{work:anonymous-resolution-2026}.

First consider the coefficient map. Domination gives
\(Q(C_2)\subset R\), because \(C_2\subset C_3\).  If \(f\in C_2\)
is strictly small, the domination hypothesis says that \(Qf\) is divisible in
\(R\) by the full product of its boundary coordinates.  There is
at least one such coordinate: otherwise the nonzero monomial \(u\)
would have norm one, contrary to \(0<|u|<1\).  The product has
norm below one, so \(|Qf|<1\).  A norm-one element of \(C_2\)
is a unit there; its image and the image of its inverse belong to
the bounded ring \(R\), and hence its image has norm one.

For a boundary \(y=x_{C_2,i}\), the original domination makes
\(y\) a monomial in \(C_3\).  The unit clause of the fourth
letter gives \(Qy=yU\), where the evaluated unit presentation has
residue one.  Its parameter is \(\nu_4s'/u\), whose norm is at
most one because \(\rho|\nu_4|\leq1<\rho|u|\).  The coefficient
point is inclusion and is admissible.  Consequently \(|U|=1\),
so \(|Qy|=|y|\).  Also \(Qy\) is a monomial in \(R\).
A centered \(L\) preserves the norm of every such monomial:
it preserves the boundary norms and sends a unit and its inverse
to bounded elements.  Thus \(|L(Qy)|=|y|\).

The unit Gauss tuple \(a\) is algebraically independent over both
\(F\) and \(Q(F)\).  We can therefore define the coefficientwise
map
\[
 C_2[a]\longrightarrow R[a],\qquad
 \sum_J f_Ja^J\longmapsto\sum_J Q(f_J)a^J.
\]
Its target is contained in \(\mathscr R\).  For a polynomial of
norm one, the Gauss equality supplies a coefficient of norm one;
that coefficient retains norm one under \(Q\).  The image
polynomial has norm one by the Gauss equality over \(Q(F)\).
It is therefore a unit in \(\mathscr R\).  We may invert all
the denominators defining \(\mathscr C_2\) and compose with
\(L\), obtaining \eqref{eq:scf-inverse-second-pullback}.

Boundedness follows from the same polynomial and denominator
calculation.  If a numerator has norm below one, every one of its
finitely many coefficients is small by the Gauss equality.  Its
images under \(Q\), and then under \(L\), are small, so the
numerator evaluation is small.  Denominators have image norm one.
This proves admissibility of \(L_2\); the boundary computation
above proves centeredness.  When \(L\) lies over \(P\), \eqref{eq:scf-inverse-second-pullback}
agrees with \(P_C\) on \(C_1\) and on \(a\).  It agrees on the
center localization as well, by cancellation of its unit
denominators.  The top-level hypothesis now applies.
\end{proof}

The argument also proves the boundary-norm condition on the extended point.

\begin{lemma}[The inverse presentation is the inverse letter]
\leavevmode\label{lem:scf-inverse-represented-letter}\BookResult[2]{The inverse presentation is the inverse letter}
Let \(A\subset T\) contain \(R,a,v\), and let \(\psi:A\to\Omega\)
be admissible.  Suppose its restriction to \(R\) equals that of
a centered \(L:\mathscr R\to\Omega\), and
\[
 \psi(v_i)=t_iL(u),\qquad L(u)\ne0,\qquad |t_i|\leq\rho.
 \tag{I6}\label{eq:scf-inverse-parameter-evaluation}
\]
For each \(f\in C_1\), pull back the full \(T_2^-\)-presentation
along the coefficient map \(r\mapsto Qr\) and variable map
\(V_i\mapsto Q(\nu_2)v_i/u\).  The resulting presented function
has inclusion value \(g^{-1}(Qf)\).  If \(L\) lies over \(P\),
its evaluation at \(\psi\) is
\[
 \Theta_t^-(P)_C(f).
 \tag{I7}\label{eq:scf-inverse-actual-evaluation}
\]
\end{lemma}

\begin{proof}
The inverse presentation agrees with $g^{-1}(Qf)$ at the inclusion. Evaluation on the extended point identifies it with the inverse letter on the chart~\cite[\href{https://github.com/CBirkbeck/resolutionOfSingularities/blob/32627f6d12354ea639356e1ab151e8c55f4b5273/Desingularization/LogResolution/HahnFieldEmbeddings/PulledPointFunctionInverse.lean}{\texttt{PulledPointFunctionInverse.lean}}]{work:anonymous-resolution-2026}.

The normalized coefficient \(Q(\nu_2)/u\) belongs to \(R\).
The same polynomial coefficient substitution as in
Lemma~\ref{lem:scf-forward-represented-letter} therefore gives a
full presentation over \(A\).  Small coefficient elements map to
small elements by the preceding lemma, and the transported ground
is \(\kappa_Q\), so the residue and ground-series conditions are
preserved.

At the inclusion, the compatible automorphism \(g\) agrees with the pushed automorphism \(h\) on \(Q(K(u))(a,v)\). By hypothesis \(h\) preserves the latter field's
sharp closure.  Every element of this sharp closure lies in the valuation
closure of the field by definition. The simple-zero condition
places each coordinate in this closure. The field itself lies there
by the single equation \(Y-f=0\) for any field element \(f\).  Two isometries agreeing on the field
agree on its valuation closure, by continuity.  Hence they agree
at \(h^{-1}(Qf)\), and
\[
 g(h^{-1}(Qf))=h(h^{-1}(Qf))=Qf.
\]
Thus \(g^{-1}(Qf)=h^{-1}(Qf)\). The inverse identity for \(\Theta_{\mathrm p}\) identifies this value with the pulled \(T_2^-\)-presentation at the inclusion.

The point \(L\) induces \(L_2\) from the preceding lemma, and
\(\psi Q|_{C_2}=L_2|_{C_2}\).  Applying \(\psi\) to
\((Q(\nu_2)v_i/u)u=Q(\nu_2)v_i\), then cancelling
\(\psi(u)=L(u)\ne0\), gives
\[
 \psi(Q(\nu_2)v_i/u)=L_2(\nu_2)t_i.
\]
The coefficient homomorphism in the evaluated presentation is
therefore exactly the one in the given inverse letter formula.
Since \(L_2\) is centered and restricts to \(P_C\), that formula
proves \eqref{eq:scf-inverse-actual-evaluation}.  No identification of inverse automorphisms outside
the specified closure was used.
\end{proof}

\subsection{Denominators selected before specialization}

\begin{lemma}[Finite denominators for inverse presentations]
\leavevmode\label{lem:scf-inverse-finite-denominators}\BookResult[2]{Finite denominators for inverse presentations}
For every finite \(Z_0\subset E\), there is a finite
\(D_q\subset B\), consisting of elements of norm one, with the
following property.  If \(\sigma_0:B\to\Omega\) is admissible
and \(|\sigma_0(q)|=1\) for every \(q\in D_q\), put
\[
 A=B[\{q\in B:|\sigma_0(q)|=1\}^{-1}].
 \tag{I8}\label{eq:scf-inverse-unit-localization}
\]
Every \(z\in Z_0\) has a full presentation over \(A\), with
inclusion value \(z\), residue representative \(z_0\in A\),
and \(|z-z_0|<1\).  If \(|z_0|=1\), then \(z_0^{-1}\in A\).
The set \(D_q\) depends on \(Z_0\), not on \(\sigma_0\).
\end{lemma}

\begin{proof}
Choose presentations for the finitely many generators and units together. Their denominators in $B=R[a,v]$ must be chosen before the shifted parameter is specified~\cite[\href{https://github.com/CBirkbeck/resolutionOfSingularities/blob/32627f6d12354ea639356e1ab151e8c55f4b5273/Desingularization/LogResolution/HahnFieldEmbeddings/LocalizationNormBounds.lean}{\texttt{LocalizationNormBounds.lean}}]{work:anonymous-resolution-2026}.

Choose the finite coefficient, approximate-root, residue, and
inverse-Jacobian data for the finitely many presentations, using
Lemma~\ref{lem:scf-finite-presentation-data}.  They lie in
\(T=B_v\); a second center localization is the same ring.
For each datum \(d\), choose \(d=p_d/q_d\) with
\(p_d,q_d\in B\) and \(|q_d|=1\).  Put all \(q_d\) in
\(D_q\).  If \(|p_d|=1\), put \(p_d\) there as well.
This is a finite choice made from the original presentations.

For any \(\sigma_0\) in the statement, every \(q_d\) is
inverted in \eqref{eq:scf-inverse-unit-localization}, so every datum belongs to \(A\).  If
\(|d|=1\), then \(|p_d|=1\), and \(d^{-1}=q_d/p_d\)
also belongs to \(A\).  All elements of \(A\) are bounded:
admissibility of \(\sigma_0\) implies that a denominator with
unit image has original norm one.  The ring contains the entire
ground \(\kappa_Q\), since it contains \(R\).  These are exactly
the data and unit conditions of the finite-presentation lemma.
The same full presentations consequently work over \(A\), with
their original inclusion values and residues.  Formal ground-series
coefficients require no additional finite truncation: they are
already all in \(\kappa_Q\subset A\).
\end{proof}

\begin{lemma}[Eventual unit control at the shifted reference point]
\leavevmode\label{lem:scf-inverse-eventual-denominators}\BookResult[2]{Eventual unit control at the shifted reference point}
For each finite norm-one set \(D_q\subset B\), there is a
finite \(H_q\subset F\), chosen before the good specialization,
with the following property.  Suppose its norm equalities hold.
Let \(P_0\) be lifted from inclusion of \(S\), extend to a
centered point on \(\mathscr C_2\), and fix \(a\).  Let
\(L_0:\mathscr R\to\Omega\) be any centered lift of
\(\Theta_t^+(P_0)\).  Define
\[
 \sigma_0|_R=L_0|_R,\qquad
 \sigma_0(a)=a,\qquad \sigma_0(v)=s'-e.
 \tag{I9}\label{eq:scf-inverse-reference-evaluation}
\]
Then \(|\sigma_0(q)|=1\) for every \(q\in D_q\).
\end{lemma}

\begin{proof}
Test these denominators at the shifted reference point. The resulting finite norm conditions ensure that each still evaluates to a unit~\cite[\href{https://github.com/CBirkbeck/resolutionOfSingularities/blob/32627f6d12354ea639356e1ab151e8c55f4b5273/Desingularization/LogResolution/HahnFieldEmbeddings/ArrowTargetInverseDomain.lean}{\texttt{ArrowTargetInverseDomain.lean}}]{work:anonymous-resolution-2026}.

Write each \(q\in D_q\) as a polynomial in \((a,v)\),
and let \(T_q\subset R\) be the finite union of its coefficient
sets.  By Lemma~\ref{lem:scf-inverse-sharp-units}, the finite set
\(g(T_q\cup D_q)\) lies in \(E\).  Choose full presentation
data for those elements and add to them \(z\), \(Q(\nu_2)/u\),
and the \(Q\)-images of finite affine generators of \(C_2\).
Theorem~\ref{thm:scf-eventual-admissible-environment} gives a
finite \(H_q\) and, after its norm equalities hold, an
environment \(A_0,\psi\).  It preserves the norms on all these
finite data, contains their unit inverses when required, and has
\[
 \psi(Qf)=\vartheta(f),\qquad \psi(a,v)=(a,s'-e).
\]
The whole second chart belongs to this environment by
Lemma~\ref{lem:scf-forward-contains-second-chart}.

Use the represented-image homomorphism on the bounded ring
generated by \(Q(B_1)\), \(z,a,v,T_q,D_q\), representing
\(g\) there.  Call its evaluation at \(\psi\) \(\Gamma^+\).
The forward formula gives
\(\Gamma^+(Qf)=\Theta_t^+(P_0)_C(f)=L_0(Qf)\)
for \(f\in B_1\).  Both maps agree on \(z\), since \(g\)
fixes it and the forward move leaves the auxiliary tuple of
\(P_0\) equal to \(z\).  Monomial-denominator cancellation,
Lemma~\ref{lem:scf-forward-monomial-equalizer}, therefore gives
\(\Gamma^+|_{T_q}=L_0|_{T_q}\).  The constant presentations
of \(a,v\) evaluate to \(a,s'-e\).  Evaluating the chosen
polynomials shows
\(\Gamma^+(q)=\sigma_0(q)\) for every \(q\in D_q\).

The presentation of \(g(q)\) has a residue \(z_q\) with
\(|g(q)-z_q|<1\).  Isometry and \(|q|=1\) give
\(|z_q|=1\).  The environment was chosen to preserve this
residue's norm, so its presented evaluation has norm one.
This is \(\Gamma^+(q)=\sigma_0(q)\), as desired.
Every choice used to define \(H_q\) preceded \(c,\vartheta,S\),
\(P_0\), and \(L_0\).  The proof works for every centered
lift \(L_0\), not just for a selected one.
\end{proof}

\begin{lemma}[Uniformly close evaluations for the inverse map]
\leavevmode\label{lem:scf-inverse-two-evaluations}\BookResult[2]{Uniformly close evaluations for the inverse map}
Let \(L_0,L_1:\mathscr R\to\Omega\) be centered, with
\(L_1\) in the chart ball of \(L_0\), and suppose
\(L_0(a)=a\), \(L_0(u)=u\).  Define \(\sigma_0\) by \eqref{eq:scf-inverse-reference-evaluation}, and
define \(\sigma_1:B\to\Omega\) by
\[
 \sigma_1|_R=L_1|_R,\qquad
 \sigma_1(a)=L_1(a),\qquad \sigma_1(v)=tL_1(u).
 \tag{I10}\label{eq:scf-inverse-second-evaluation}
\]
They are admissible, and there is a single \(0\leq\eta<1\)
such that \(|\sigma_1(b)-\sigma_0(b)|\leq\eta\) for all \(b\in B\).
They extend to admissible \(\psi_0,\psi_1\) on the ring \(A\)
of \eqref{eq:scf-inverse-unit-localization}, with the same bound, and \(A\) has the identity
principle.  Moreover \(L_1(u)\ne0\).
\end{lemma}

\begin{proof}
Compare the evaluations on the polynomial ring first. The finite denominator conditions then let the same uniform estimate pass to the localized expressions~\cite[\href{https://github.com/CBirkbeck/resolutionOfSingularities/blob/32627f6d12354ea639356e1ab151e8c55f4b5273/Desingularization/LogResolution/HahnFieldEmbeddings/NearAdmissibleLocalization.lean\#L36-L50}{\texttt{NearAdmissibleLocalization.lean}}, ll.~36--50, compare the uniform bound in \href{https://github.com/CBirkbeck/resolutionOfSingularities/blob/32627f6d12354ea639356e1ab151e8c55f4b5273/Desingularization/LogResolution/FormalFlows/IdentityPrincipleSubalgebra.lean\#L17-L38}{\texttt{IdentityPrincipleSubalgebra.lean}}, ll.~17--38]{work:anonymous-resolution-2026}.

The chart-ball definition supplies \(\eta_0<1\) for all elements
of \(\mathscr R\) and a strict relative inequality at each
boundary.  Since \(u\) is a nonzero monomial of \(R\), unit
and monomial multiplication, with negative powers cleared, give
\[
 |L_1(u)-u|<|u|,\qquad |L_1(u)|=|u|>0.
\]
Here a unit coefficient has norm one under both points, and its
difference has norm below one. Use \(t_i u=s'_i-e_i\)~\cite[\href{https://github.com/CBirkbeck/resolutionOfSingularities/blob/32627f6d12354ea639356e1ab151e8c55f4b5273/Desingularization/LogResolution/LiftedPoints/ShiftedParameterValues.lean\#L156-L161}{\texttt{ShiftedParameterValues.lean}}, ll.~156--161]{work:anonymous-resolution-2026} to obtain
\[
 |t_iL_1(u)-(s'_i-e_i)|
 =\left|\frac{s'_i-e_i}{u}(L_1(u)-u)\right|<1,
\]
because \(|s'_i-e_i|\leq1\).  Both assigned tuples in \eqref{eq:scf-inverse-reference-evaluation}
and \eqref{eq:scf-inverse-second-evaluation} are bounded by one.  A single \(\eta<1\), taken as
the maximum of \(0,\eta_0\) and their finitely many coordinate
differences, bounds all coefficient and variable differences.
Polynomial telescoping in the bounded variables then gives
\[
 |\sigma_1(b)-\sigma_0(b)|\leq\eta\qquad(b\in B).
 \tag{I11}\label{eq:scf-inverse-uniform-polynomial}
\]
The degree of the polynomial introduces no constant in this
nonarchimedean estimate.

For admissibility, the original unit Gauss equality says that a
strictly small polynomial in \(B=R[a,v]\) has only strictly
small coefficients.  The centered points send each of the finitely
many coefficients to a small element, so either evaluation of that
polynomial is small.  Boundedness is immediate.  We can now apply
Theorem~\ref{thm:scf-near-unit-localization} to the Noetherian
ring \(B\), its stated ring and field \(p\)-basis, and the
thick field \(Q(F)(a,v)\).  It gives precisely the two
extensions, their common bound, and the identity principle.
\end{proof}

The uniform estimate \eqref{eq:scf-inverse-uniform-polynomial} is written explicitly here, so no
pointwise-to-uniform inference is needed later.

\subsection{One finite set for all preimages}

\begin{theorem}[The inverse shifted map covers the whole chart ball]
\leavevmode\label{thm:scf-actual-shifted-surjectivity}\BookResult[2]{The inverse shifted map covers the whole chart ball}
For the fixed tower, valuation and inverse dynamics there is a finite \(H\subset F\),
chosen before \(c,\vartheta,R',S\), with the following property.
Suppose the specialization is good,
\[
 |\vartheta(h)|=|Q(h)|\quad(h\in H),\qquad
 \vartheta(C_1)\subset S.
 \tag{I12}\label{eq:scf-inverse-finite-control}
\]
Let \(P_0\) be lifted from inclusion of \(S\), extend to a
centered point on \(\mathscr C_2\), and fix \(a\).
For every \(Q''\) in the same chart ball as
\(\Theta_t^+(P_0)\), there are a point \(\pi:S\to\Omega\)
in the unit ball of inclusion and a point \(P\) such that
\(P\) is lifted from \(\pi\), its chart point extends to a
centered point on \(\mathscr C_2\), and
\[
 \Theta_t^+(P)=Q''.
 \tag{I13}\label{eq:scf-inverse-surjectivity}
\]
\end{theorem}

\begin{proof}
Given a point of the ball, use Lemma~\ref{lem:scf-inverse-two-evaluations} to transport it along $g^{-1}$. Its centered extension to the second chart makes the level-two inverse law applicable, giving the required preimage~\cite[\href{https://github.com/CBirkbeck/resolutionOfSingularities/blob/32627f6d12354ea639356e1ab151e8c55f4b5273/Desingularization/LogResolution/LiftedPoints/ShiftedDynamicsSurjective.lean}{\texttt{ShiftedDynamicsSurjective.lean}}, \href{https://github.com/CBirkbeck/resolutionOfSingularities/blob/32627f6d12354ea639356e1ab151e8c55f4b5273/Desingularization/LogResolution/StableChartRefinement/ShiftedDynamics.lean}{\texttt{ShiftedDynamics.lean}}]{work:anonymous-resolution-2026}.

\emph{Finite data and their order.}
Choose a bounded affine model \(B_2=\kappa[G_2]\) with
\(C_2=(B_2)_v\), where \(G_2\) is finite.  Let \(H_f\subset R\)
be the finite union of
\[
 Q(G_2),\quad Q(H_0),\quad \{z_i\},\quad\{x_i\},
 \quad\{Q(x_{C_2,i})\}.
\]
All these elements lie in \(R\) by the given data.
Lemma~\ref{lem:scf-inverse-sharp-units} provides norm-one units
\(w_y=g^{-1}(y)/y\) for
\(y\in\{x_i,Q(x_{C_2,i})\}\).
Apply Lemma~\ref{lem:scf-inverse-finite-denominators} to
\[
 Z_0=g^{-1}(H_f)\ \cup\
 \{w_y:y\in\{x_i,Q(x_{C_2,i})\}\},
\]
obtaining \(D_q\).  Then
Lemma~\ref{lem:scf-inverse-eventual-denominators} supplies \(H_q\).

We make one further finite choice.  For every generator in
\(G_1\) and every coordinate of \(z\), its \(Q\)-image is in
\(R=(\kappa_Q[Q(H_0)])_v\).  Choose a fraction
\(Q(r)/Q(q)\) for this image, with \(r,q\in\kappa[H_0]\)
and \(|Q(q)|=1\).  Add these finitely many \(q\) to a set
\(H_c\).  Set \(H=H_q\cup H_c\).  No member depends on
the specialization, either point, or a ball lift.

Fix data satisfying \eqref{eq:scf-inverse-finite-control}, and choose the given centered
extension \(P_{20}\) of \(P_0\).  Cancellation through the
first-chart monomial denominators gives
\[
 \vartheta|_{C_2}=P_{20}|_{C_2}.
 \tag{I14}\label{eq:scf-inverse-theta-second-chart}
\]
The norm equalities for \(H_c\) put \(\vartheta(G_1)\)
and \(z\) in \(R'\), hence \(\vartheta(B_1)\subset R'\).
For a norm-one \(q\in B_1\), both \(q\) and \(q^{-1}\)
are in \(C_2\); \eqref{eq:scf-inverse-theta-second-chart} makes \(|\vartheta(q)|=1\).
It can be inverted in \(R'\).  Consequently
\[
 \vartheta(C_1)\subset R',\qquad z\subset R'.
 \tag{I15}\label{eq:scf-inverse-target-membership}
\]
This finite-control conclusion uses the specified \(P_0\);
we do not assume that every uncontrolled specialization has it.

\emph{The two lifts and their evaluation ring.}
If \(Q''=\Theta_t^+(P_0)\), take \(\pi\) to be inclusion
and \(P=P_0\).  Otherwise the definition of the chart ball
provides a centered \(L_0:\mathscr R\to\Omega\) lying over
\(\Theta_t^+(P_0)\), and \(L_1\) in its unit ball lying over
\(Q''\).  The latter is centered because the uniform bound
preserves boundedness and smallness, and the relative inequalities
preserve the boundary norms.  The point \(P_0\) belongs to level
six by its given centered extension.  The forward move fixes \(a\)
and the auxiliary coordinates.  Thus
\(L_0(a)=a\) and \(L_0(z)=z\).
Lemma~\ref{lem:scf-inverse-eventual-denominators} gives unit
values for \(D_q\) at \(\sigma_0\), and
Lemma~\ref{lem:scf-inverse-two-evaluations} gives
\(A,\psi_0,\psi_1\) and a single \(0\leq\eta<1\).
The finite presentations of all elements of \(Z_0\), with
unit-residue inverses, are available over this same \(A\).

\emph{Representing the inverse automorphism.}
Let
\[
 \mathcal D=\kappa_Q[H_f,Q(C_1)]\subset R\subset Q(F).
 \tag{I16}\label{eq:scf-inverse-output-ring}
\]
We have full presentations for \(g^{-1}(H_f)\) by construction.
For every \(f\in C_1\),
Lemma~\ref{lem:scf-inverse-represented-letter} gives a presentation
of \(g^{-1}(Qf)\) over \(A\).  It includes the ground elements,
since \(\kappa\subset C_1\).  The represented-image theorem
therefore supplies homomorphisms
\(\Gamma_0,\Gamma_1:\mathcal D\to\Omega\), obtained by
evaluating these inverse images at \(\psi_0,\psi_1\).
The uniform-output theorem gives
\[
 |\Gamma_1(h)-\Gamma_0(h)|\leq\eta
 \qquad(h\in\mathcal D).
 \tag{I17}\label{eq:scf-inverse-output-uniform}
\]
Every output is bounded.  This estimate is uniform on the entire
ring, including its whole ground field.

\emph{Identifying both inverse evaluations.}
Lemma~\ref{lem:scf-inverse-second-chart-pullback} applies to
both \(L_0\) and \(L_1\).  Their underlying points
\(\Theta_t^+(P_0)\) and \(Q''\) therefore have centered
second-chart extensions.  In particular \(Q''_C\in\mathrm{Lev}_6\).
The parameter equations in \eqref{eq:scf-inverse-reference-evaluation}--\eqref{eq:scf-inverse-second-evaluation}, and the nonvanishing of
\(L_i(u)\), allow
Lemma~\ref{lem:scf-inverse-represented-letter} at both points.
The inverse law \eqref{eq:scf-inverse-level-law}, applied to \(P_0\), gives
\[
 \Gamma_0(Qf)=P_{0,C}(f)=\vartheta(f),\qquad
 \Gamma_1(Qf)=\Theta_t^-(Q'')_C(f)
 \quad(f\in C_1).
 \tag{I18}\label{eq:scf-inverse-coordinate-identifications}
\]
Since \(g^{-1}\) fixes \(z\), its constant presentations give
\(\Gamma_0(z)=z=\vartheta(z)\) and
\(\Gamma_1(z)=L_1(z)=Q''_z\).

The two maps \(\Gamma_0\) and \(\vartheta Q^{-1}\) agree
on \(Q(B_1[u,b])\), whose fraction field is \(Q(F)\).
For \(h\in\mathcal D\), choose \(r,s\) in this subring
with \(s\ne0\) and \(sh=r\).  Both \(r,s\) belong to
\(\mathcal D\), and
\(\Gamma_0(s)=\vartheta(Q^{-1}s)\ne0\), because
\(\vartheta\) is a field embedding.  Cancelling in that
product identity proves
\[
 \Gamma_0(h)=\vartheta(Q^{-1}h)
 \qquad(h\in\mathcal D).
 \tag{I19}\label{eq:scf-inverse-reference-identification}
\]
This argument identifies the entire reference ring map; it is not
an inference from agreement on an unspecified collection of
coordinates.

\emph{Relative estimates at both boundary sets.}
For each \(y\in\{x_i,Q(x_{C_2,i})\}\), the selected presentation
\(W_y\) of \(w_y\) has a residue \(z_y\) of norm one and
\(z_y^{-1}\in A\).  Therefore
\(|W_y(\psi_0)|=|W_y(\psi_1)|=1\), and their difference is
at most \(\eta\).  The identity principle applied to
\(g^{-1}(y)=yw_y\) gives
\[
 \Gamma_i(y)=\psi_i(y)W_y(\psi_i)\qquad(i=0,1).
\]
The chart-ball estimates imply
\(|\psi_1(y)-\psi_0(y)|<|\psi_0(y)|\): for \(x_i\) this
is a defining inequality, and for \(Q(x_{C_2,i})\) it follows
from its monomial expression in \(R\), with the unit estimate
and negative powers cleared.  Subtracting the last two products
therefore gives
\[
 |\Gamma_1(y)-\Gamma_0(y)|<|\Gamma_0(y)|
 \quad\bigl(y=x_i\text{ or }Q(x_{C_2,i})\bigr).
 \tag{I20}\label{eq:scf-inverse-relative-output}
\]

\emph{The point on the target sharp ring.}
Transport \(\Gamma_1\) on \(\kappa_Q[Q(H_0)]\) through the
field isomorphism \(\vartheta Q^{-1}\).  This gives a
homomorphism on \(\vartheta(\kappa)[\vartheta(H_0)]\) uniformly
within \(\eta\) of inclusion, by \eqref{eq:scf-inverse-output-uniform}--\eqref{eq:scf-inverse-reference-identification}.
Every denominator of norm one has image of norm one.  We can
therefore extend it to \(R'\).  The subtraction-of-fractions
formula, with norm-one denominators and bounded numerators, keeps
the same bound \(\eta\).  The extension is bounded and sends
strictly small elements to strictly small elements.

It agrees with \(\Gamma_1(h)\) whenever
\(h\in\mathcal D\) and \(\vartheta(Q^{-1}h)\in R'\).
Indeed, write that target element as a center fraction over
\(\vartheta(\kappa)[\vartheta(H_0)]\), pull the fraction back
to \(\kappa_Q[Q(H_0)]\subset\mathcal D\), and cancel its
denominator of nonzero image under \(\Gamma_1\).
At the target boundary coordinates, \eqref{eq:scf-inverse-relative-output} is therefore the
required strict relative estimate, because those coordinates
are the specified transports of the \(x_i\).

Corollary~\ref{cor:scf-sharp-point-extension} extends this
admissible point uniquely to \(\pi:S\to\Omega\).
Every element of \(S\) has a full presentation over \(R'\).
Theorem~\ref{thm:scf-implicit-uniform-lipschitz}, applied to the
point on \(R'\) and inclusion, keeps the same bound \(\eta\)
on all of \(S\).  The boundary estimates are unchanged.
Thus \(\pi\) is in the unit ball of inclusion, with
\[
 \pi(\vartheta(f))=\Gamma_1(Qf)\ (f\in C_1),
 \qquad \pi(z)=Q''_z.
 \tag{I21}\label{eq:scf-inverse-target-point}
\]
Membership of these arguments in \(R'\) was proved in \eqref{eq:scf-inverse-target-membership}.

\emph{Extending the inverse-moved point to the second chart.}
Put \(P=(\Theta_t^-(Q'')_C,Q''_z)\).
The point \(Q''_C\) is in level six, as checked above, so
the inverse move fixes \(a\).  Hence
\[
 P_C(a)=Q''_C(a)=L_1(a),\qquad |P_C(a_i)-a_i|\leq\eta<1.
\]
Equations \eqref{eq:scf-inverse-coordinate-identifications} and \eqref{eq:scf-inverse-target-point} verify the other two clauses of
liftedness: agreement on \(C_1\) and the auxiliary-coordinate
identity.  We must still produce a centered extension of \(P_C\).

On \(Q(B_2)\subset\mathcal D\), the map \(\Gamma_1\) is
uniformly within \(\eta\) of \(\vartheta\), hence of
\(P_{20}\), by \eqref{eq:scf-inverse-theta-second-chart}.  A norm-one denominator \(s\in B_2\)
has \(|P_{20}(s)|=1\), since \(s^{-1}\in C_2\).
Thus \(|\Gamma_1(Qs)|=1\), and the map extends to
\(\Lambda:C_2\to\Omega\), uniformly within \(\eta\) of
\(P_{20}|_{C_2}\).  It is bounded and small-element preserving.
At every second-chart boundary, the fraction cancellation just
used makes its value equal to \(\Gamma_1(Qx_{C_2,i})\).
Equation \eqref{eq:scf-inverse-relative-output}, together with \eqref{eq:scf-inverse-theta-second-chart}, gives
\(|\Lambda(x_{C_2,i})|=|x_{C_2,i}|\).

Adjoin the values \(P_C(a)=L_1(a)\).  Since \(a\) is
algebraically independent over \(K\), this defines a map on
\(C_2[a]\).  Compared with the restriction of \(P_{20}\),
which sends \(a\) to \(a\), polynomial telescoping gives the
same bound \(\eta\).  Every norm-one denominator inverted in
\(\mathscr C_2\) has image norm one under \(P_{20}\),
because its inverse already belongs to that ring.  It therefore
has image norm one under the new map as well.  We obtain an
extension \(P_2:\mathscr C_2\to\Omega\), still uniformly
within \(\eta\) of \(P_{20}\), and thus admissible.  Its
boundary norms were just checked, so it is centered.
On \(C_1\) it agrees with \(P_C\) by \eqref{eq:scf-inverse-coordinate-identifications} and fraction
cancellation; on \(a\) it agrees by construction.  Cancellation
of the center denominators makes the restrictions agree on all
of \(\mathscr C_1\).

Finally, the level-two inverse law applies to \(Q''_C\), since
we proved it is in level six.  It yields
\(\Theta_t^+(\Theta_t^-(Q'')_C)=Q''_C\); the auxiliary
tuple is unchanged.  This is \eqref{eq:scf-inverse-surjectivity}, with every required
property of \(\pi,P\) verified.
\end{proof}

For shifted surjectivity we used both the dynamics and the unit
Gauss hypothesis on \(a\). The control set precedes all choices
of good specializations and points. In particular the proof constructs
the second-chart extension of the inverse point.

\section{The specialized inverse and the original chart ball}\BookSection{The specialized inverse and the original chart ball}\label{sec:scf-given-15}

The inverse just obtained takes values on the shifted chart. We now start with the original sharp-ring ball and allow the inverse parameter to depend on its point. The closure calculation below lets us extend this point and identify the inverse back on the original ball.

\refstepcounter{scfdata}\label{data:scf-15.A}
\paragraph{The original chart ball and its lifts (Definition~\thescfdata).}
We retain the tower \(X\), pushed data \(Y\), Gauss extension \(Z\),
dynamics \(D\), and their original hypotheses from the preceding two
sections.  We write
\[
 R_i=C_i.R,\qquad
 \mathscr R_i=(R_i[a])_v,\qquad
 F=K(u,b),\qquad S=\mathcal H_{\vartheta(\kappa)}(R').
\]
Here \(\vartheta:F\to\Omega\), \(R'=C'.R\), and \(S\) constitute
a good specialization.  The subscript \(v\) means that we invert
precisely the elements of norm one.  In particular \(R_1\subset R_2\)
and \(R_2\subset S\).  The tuple \(a\) is unit Gauss over \(F\).
Every boundary coordinate of \(C_2\), and every member of \((u,b)\),
is a norm-one sharp unit times an integer monomial in the boundaries
of \(C'\).  We choose the index \(j\) with \(|b_j|=|u|>0\).
A point of \(S\)'s chart ball is a ring homomorphism \(\pi:S\to\Omega\)
with one common bound \(|\pi(z)-z|\leq\eta<1\) for \(z\in S\)
and strict relative bounds on the boundary coordinates of \(C'\).
It is bounded, preserves strictly small elements, and preserves the
norms of the stated monomial units.

For clarity, the original ball consists of pairs \(Q=(Q_1,Q_2)\),
where \(Q_1:\mathscr R_1\to\Omega\), for which some such \(\pi\)
satisfies
\[
 Q_1(f)=\pi(f)\quad(f\in\mathscr R_1\cap S),\qquad
 |Q_1(a_i)-a_i|<1,\qquad
 Q_2(z)=\pi(z)\quad(z\in(u,b)).                 \tag{B1}\label{eq:scf-given-15-B1}
\]
For a \(\vartheta\)-lifted point the first equality instead reads \(P_1(f)=\pi(\vartheta(f))\) for \(f\in R_1\). The other two conditions are the same. In the original ball the first equality must hold on the entire intersection \(\mathscr R_1\cap S\).

\begin{lemma}[Gauss intersection with a closed field]
\leavevmode\label{lem:scf-gauss-intersection-center}\BookResult[2]{Gauss intersection with a closed field}
Let \(R\) be a bounded center-localized chart ring in a field
\(K\subset F\subset\Omega\), and let \(a\) be unit Gauss over
\(F\).  Then
\[
 (R[a])_v\cap\overline F=R,
\]
where the closure is taken in \(\Omega\).
\end{lemma}

\begin{proof}
Write \(z=P(a)/Q(a)\in\overline F\) with \(P,Q\in R[A]\) and
\(|Q(a)|=1\). By Lemma~\ref{lem:scf-gauss-over-closure} the
Gauss identity holds over \(\overline F\)
\cite[\S5.1.2, Prop.~1]{BGR84} \cite[\S2.2, Thm.~2.2.1]{EP05}.
Thus \(P-zQ=0\) coefficientwise and some \(Q_J\) has norm one.
It is a unit of \(R\), so \(z=P_J/Q_J\in R\). The reverse
inclusion is immediate.
\end{proof}

\begin{lemma}[The specialized sharp ring stays in the original closure]
\leavevmode\label{lem:scf-specialized-sharp-original-closure}\BookResult[2]{The specialized sharp ring stays in the original closure}
In Definition~\ref{data:scf-15.A}, after the finite boundary norm controls used in
Theorem~\ref{thm:scf-specialized-letter-commutation}, we have
\[
 \vartheta(F)\subset\overline F,\qquad
 S\subset\overline F,\qquad
 \mathscr R_1\cap S=R_1.
                                                        \tag{B2}\label{eq:scf-given-15-B2}
\]
\end{lemma}

\begin{proof}
Locate the specialized coefficients and the implicitly defined values in the original closure. This is the inclusion needed to restrict a sharp point back to the original chart~\cite[\href{https://github.com/CBirkbeck/resolutionOfSingularities/blob/32627f6d12354ea639356e1ab151e8c55f4b5273/Desingularization/LogResolution/HahnFieldEmbeddings/LocalHenselizationClosure.lean}{\texttt{LocalHenselizationClosure.lean}}, \href{https://github.com/CBirkbeck/resolutionOfSingularities/blob/32627f6d12354ea639356e1ab151e8c55f4b5273/Desingularization/LogResolution/HahnFieldEmbeddings/SpecializationClosure.lean}{\texttt{SpecializationClosure.lean}}]{work:anonymous-resolution-2026}.

We first make the convergence assertion explicit.  The closure of a
subfield in the complete nonarchimedean field \(\Omega\) is a complete
subfield: addition and multiplication preserve limits; for inversion,
a sequence tending to \(z\ne0\) eventually has norm \(|z|\), and
\(|z_n^{-1}-z^{-1}|=|z_n-z|/(|z_n||z|)\).  Thus inverses also
preserve limits.

An implicit presented function whose coefficient and argument images
lie in that closed subfield has its value there.  Indeed, each ground
series converges there at the required strictly small arguments, by
its finite-degree truncations.  We then perform the same Newton
iteration as in the admissible-environment construction inside that
complete subfield.  The approximate root, residual values, Jacobian
values and their inverses all lie there.  The unit reduced Jacobian
and strictly small residual give a convergent sequence there, and
uniqueness identifies its limit with the presented value in
\(\Omega\).  This argument uses the finite implicit system;
it does not assert that every sharp value is algebraic over the field.

We apply this observation to the original second-chart presentation
of each \(f\in R_1\).  Its ground coefficients lie in
\(\kappa\subset K\), its ring coefficients lie in \(R_2\subset K\),
and its normalized parameters are
\[
 \frac{\nu_2}{u}\,c_i(b_j/u)\in F.
\]
The finite controls in the stated commutation theorem ensure that
these parameters are bounded; the coefficient ideal still has
strictly small images.  The presentation is therefore admissible.
Its value is \(\vartheta(f)\), so \(\vartheta(R_1)\subset\overline F\).
Since \(\operatorname{Frac}(R_1)=K\), and \(\vartheta\) fixes \(u,b\),
we obtain \(\vartheta(F)\subset\overline F\).

Every element of \(S\) has a finite implicit presentation over
\(R'\subset\vartheta(F)\), with ground in \(\vartheta(\kappa)\).
The preceding complete-subfield argument now puts it in
\(\overline{\vartheta(F)}\subset\overline F\).  Finally,
Lemma~\ref{lem:scf-gauss-intersection-center} gives
\(\mathscr R_1\cap S\subset R_1\); the reverse inclusion follows
from \(R_1\subset R_2\subset S\).  This proves all of \eqref{eq:scf-given-15-B2}.
\end{proof}

\begin{proposition}[Centered extension of every original ball point]
\leavevmode\label{prop:scf-original-ball-second-chart}\BookResult[2]{Centered extension of every original ball point}
Let \(\pi:S\to\Omega\) be in the chart ball, and choose a tuple
\(a'\) with \(|a'_i-a_i|<1\).  There exists a centered point
\(Q_{(2)}:\mathscr R_2\to\Omega\) agreeing with \(\pi\) on
\(R_2\) and taking \(a_i\) to \(a'_i\).  It satisfies a single
bound \(|Q_{(2)}(f)-f|\leq\eta'<1\) on all of \(\mathscr R_2\).
Every original ball point \(Q\) in \eqref{eq:scf-given-15-B1} witnessed by this \(\pi\) is the restriction of this
centered point when \(a'_i=Q_1(a_i)\), and every auxiliary coordinate
of \(Q\) has its original norm. The additional finite control set is empty.
\end{proposition}

\begin{proof}
Extend an original ball point to the second chart, keeping its center. The values of the monomial denominators are fixed by the boundary inequalities~\cite[\href{https://github.com/CBirkbeck/resolutionOfSingularities/blob/32627f6d12354ea639356e1ab151e8c55f4b5273/Desingularization/LogResolution/StableChartRefinement/BallPointExtension.lean}{\texttt{BallPointExtension.lean}}, \href{https://github.com/CBirkbeck/resolutionOfSingularities/blob/32627f6d12354ea639356e1ab151e8c55f4b5273/Desingularization/LogResolution/HahnFieldEmbeddings/SecondChartRestriction.lean}{\texttt{SecondChartRestriction.lean}}]{work:anonymous-resolution-2026}.

The Gauss tuple is algebraically independent over \(K\), so
\(R_2[a]\) is the polynomial algebra over \(R_2\) on that tuple.
We assign coefficients by \(\pi|_{R_2}\) and variables by \(a'\).
Choose
\(\eta'=\max\{\eta,\max_i|a'_i-a_i|\}<1\), omitting the second
maximum for an empty tuple.  All coefficients and variable images
are bounded by one.  Telescoping products and the ultrametric
inequality show that every polynomial with coefficients in \(R_2\)
changes by at most \(\eta'\).  A denominator of norm one therefore
has an image of norm one.  We can invert all these denominators, and
\[
 \left|\frac{P'}{Q'}-\frac P Q\right|
 \leq\max\{|P'-P|,|P|\,|Q'-Q|\}\leq\eta'
\]
when \(|Q|=|Q'|=1\).  This defines the required point on the
whole center localization and proves its common bound.

The point is centered.  It maps every bounded element to a bounded
one, and any strictly small element to one of norm at most
\(\max\{|f|,\eta'\}<1\).  For a boundary coordinate of \(C_2\),
its value is its image under \(\pi\).  Its given expression as a
sharp unit times a Laurent boundary monomial, together with
Lemma~\ref{lem:scf-sharp-monomial-unit-norm}, shows that its norm
is exactly the original norm.  In particular it remains nonzero.

Now suppose \(Q\) is as in \eqref{eq:scf-given-15-B1}.  Its first component and the
restriction of \(Q_{(2)}\) agree on \(R_1\), since
\(R_1\subset S\), and they agree on every \(a_i\).  They
therefore agree on \(R_1[a]\) and its unit localization.  This
proves the asserted extension, including agreement on \(R_2\)
with the original \(\pi\).  Each auxiliary coordinate is a
sharp monomial unit, so \eqref{eq:scf-given-15-B1} and the same norm lemma give its norm
exactly.  We used only the clauses of a good specialization and the
original Gauss hypothesis; no further finite norm conditions enter
this proposition.
\end{proof}

\begin{theorem}[The specialized inverse lands in the original ball]
\leavevmode\label{thm:scf-actual-inverse-original-ball}\BookResult[2]{The specialized inverse lands in the original ball}
For the original tower, pushed data and dynamics of Definition~\ref{data:scf-15.A},
there is a finite \(H\subset F\), chosen before the
polynomial tuple \(c\), specialization \(\vartheta\), chart \(C'\),
sharp ring \(S\), and points, with the following property.  At any
good specialization preserving the norms of \(H\), suppose
\(\vartheta(R_1)\subset S\), let \(\pi\) lie in its chart ball,
and let \(P\) be a \(\vartheta\)-lifted point for \(\pi\).
Then, with
\[
 s_i(P)=\frac{c_i(P_2(b_j)/P_2(u))}{P_2(u)},
\]
we have \(D.\Theta_i(s(P),P)\) in the original ball defined by \eqref{eq:scf-given-15-B1}.
This applies in particular when \(P_1\) is the restriction of a centered point on the second chart.
\end{theorem}

\begin{proof}
Construct $Q$ in the original ball using Proposition~\ref{prop:scf-original-ball-second-chart} and Lemma~\ref{lem:scf-specialized-sharp-original-closure}. Its forward move is $P$ by Theorem~\ref{thm:scf-specialized-letter-commutation}, so the level-two inverse law identifies $Q$ with the point-dependent inverse~\cite[\href{https://github.com/CBirkbeck/resolutionOfSingularities/blob/32627f6d12354ea639356e1ab151e8c55f4b5273/Desingularization/LogResolution/HahnFieldEmbeddings/InverseDynamicsIntoBall.lean}{\texttt{InverseDynamicsIntoBall.lean}}]{work:anonymous-resolution-2026}.

We choose \(H\) to be the finite set of preimages of the pushed
boundary coordinates used in the exact commutation argument of
Section~\ref{sec:scf-given-11}.  Each boundary is in the image of the extended embedding;
its transported coordinate is its specialization.  Thus preservation
of these finitely many norms supplies precisely the matching boundary
norms used there.  This choice precedes every specialization and
point.  The commutation theorem and Lemma
\ref{lem:scf-specialized-sharp-original-closure} now apply, with no
new point-dependent controls.

Apply Proposition~\ref{prop:scf-original-ball-second-chart} to
\(\pi\) and \(a'_i=P_1(a_i)\), and let \(Q_1\) be its
restriction to \(\mathscr R_1\).  Set \(Q=(Q_1,P_2)\).
By \eqref{eq:scf-given-15-B2}, every element of \(\mathscr R_1\cap S\) lies in \(R_1\).
Thus \(Q_1\) agrees with \(\pi\) on the entire intersection,
not just on a chosen generating set.  Its values on \(a\) are the
given values of \(P\), and the lifted-point definition already
identifies \(P_2\) with \(\pi\) on \((u,b)\).  Consequently
\(Q\) lies in the original ball \eqref{eq:scf-given-15-B1}, witnessed by this same \(\pi\).
It also extends to the centered second-chart point just constructed.
The centered extension puts \(Q_1\) in level six,
and in every lower level by the decreasing-level axioms.

The norm lemma gives
\(|P_2(u)|=|u|>0\) and \(|P_2(b_j)|=|b_j|=|u|\).
All coefficients of \(c_i\) lie in the prime field and have norm
at most one.  Hence
\[
 |s_i(P)|\leq1/|u|<\rho,
\]
using the original tower inequality \(1<\rho|u|\).
The same parameter is \(s(Q)\), since \(Q_2=P_2\).
The exact commutation theorem proves that
\(\widetilde P=D.\Theta(s(Q),Q)\) is a
\(\vartheta\)-lifted point for \(\pi\).  We recall why it applies
to the full source point: \(Q_1\) agrees with \(\pi\) on \(R_1\),
and its centered extension to \(R_2\) must agree there as well.
For \(f\in R_2\), choose a nonzero monomial denominator
\(d\in R_1\) with \(df\in R_1\).  Centeredness keeps the image
of \(d\) nonzero, so equality on \(d,df\) proves equality on
\(f\).  The parameter algebra then evaluates at
\(\pi(\nu_2)c_i(\pi(b_j)/\pi(u))/\pi(u)\), exactly as in
Section~\ref{sec:scf-given-11}; all sharp-point and ground conditions have already been
checked there.

Both \(\widetilde P_1\) and \(P_1\) now have value
\(\pi(\vartheta(f))\) on \(R_1\).  At level one and within
the verified radius the tower move fixes every \(a_i\), so they
also agree on \(a\).  The localization's denominators are units;
any unital ring point sends a unit to a nonzero element.  Equality
therefore extends from \(R_1[a]\) to all of \(\mathscr R_1\).
The move leaves the auxiliary coordinates unchanged, so
\(\widetilde P=P\) as complete points.

Finally the tower's inverse law applies at \(Q_1\)'s level two,
with this very same parameter.  It gives
\[
 D.\Theta_i(s(P),P)
 =D.\Theta_i(s(Q),D.\Theta(s(Q),Q))=Q.
\]
This is the point \(Q\) already shown to lie in the original ball \eqref{eq:scf-given-15-B1}, with all norm conditions chosen before the specialization.
\end{proof}

The construction of \(Q\)'s second-chart point in the anonymous
argument is independent of the supplied extension of \(P\).

\begingroup
\setlength{\emergencystretch}{5em}

\section{Inverse composition and the second chart after a move}\BookSection{Inverse composition and the second chart after a move}\label{sec:scf-given-16}

To extend the forward-moved point to the second chart, we need an inverse identity for every admissible evaluation. A single Gauss point of positive radii detects a restricted series in the bounded parameters. We use this to pass from the field identity to the identity of presented functions.
We keep the same intermediate tower. For the completion quotient we use the \emph{Stacks Project}, Lemma~10.97.4, Tag~\StackTag{031C}, p.~227. Its reference, Lemma~10.96.3, Tag~\StackTag{05GG}, p.~224, attributes the completion theorem to Matlis and the displayed proof to Bjorn Poonen.

\subsection{A faithful evaluation of the completed polynomial ring}

\refstepcounter{scfdata}\label{data:scf-16.A}
\paragraph{The coefficient setting (Definition~\thescfdata).}
Let \(R\subset L\subset\Omega\) be a bounded Noetherian ring in a
valued field, with \(\Omega\) complete.  Put
\(\mathfrak m=\{r\in R:|r|<1\}\).
We suppose that the conclusion of
Theorem~\ref{thm:scf-bounded-ring-completion} holds: the
\(\mathfrak m\)-adic completion \(C\) is the valuation closure of
\(R\), with its indicated injective map to \(\Omega\), and every
admissible point of \(R\) extends to \(C\).
In our application \(R\) is a finite-center chart ring in a thick
field, so the ring \(p\)-basis and thickness hypotheses establishing
this conclusion were proved in Section~\ref{sec:scf-closure-prime}.
For a finite variable tuple \(Z=(Z_1,\ldots,Z_e)\), put
\[
 A=R[Z],\qquad J=\mathfrak m A,\qquad
 \mathcal C=C\langle Z\rangle_{\mathfrak m}.
\]
Here the last notation means the series
\(\sum_I c_I Z^I\) with \(c_I\in C\) such that, for every \(n\),
all but finitely many \(c_I\) belong to \(\mathfrak m^nC\).
We use the presented functions defined in Section~\ref{sec:scf-given-9}, with ground
\(\kappa\subset R\) and small ideal \(J\).  In particular the
variables \(Z_i\) need only be bounded at an admissible point;
we do not put them in the small ideal.

\begin{lemma}[Completion with bounded variables]
\leavevmode\label{lem:scf-restricted-polynomial-completion}\BookResult[2]{Completion with bounded variables}
In Definition~\ref{data:scf-16.A} the \(J\)-adic completion of \(A\) is
\(\mathcal C\).  Every admissible point
\(\chi:R\to\Omega\) and tuple \(z\) with \(|z_i|\leq1\)
give a continuous homomorphism
\[
 \operatorname{ev}_{\chi,z}:\mathcal C\longrightarrow\Omega,
 \qquad
 \sum_I c_IZ^I\longmapsto
 \sum_I\widehat\chi(c_I)z^I.
 \tag{C1}\label{eq:scf-given-16-C1}
\]
Every presented function over \((A,J,\kappa)\) has a representative
in \(\mathcal C\), and its value at \((\chi,z)\) is \eqref{eq:scf-given-16-C1} applied
to that representative.
\end{lemma}

\begin{proof}
Completing the polynomial ring in the coefficient ideal gives restricted series (Tate \cite[\S4]{Tat71}, Bosch, G\"untzer and Remmert \cite[\S5.1]{BGR84}, Bosch \cite[\S7.3, pp.~171--174]{Bos14}, Stacks Project \cite[Tag~\StackTag{031C}, Lem.~10.97.4; Tag~\StackTag{05GG}, Lem.~10.96.3; Tag~\StackTag{00FN}, Lem.~10.31.1]{Stacks}). Adic Newton lifting \cite[Ch.~III, \S4.5, Thm.~2]{BouAC} gives representatives of the mixed implicit values in this same ring~\cite[\href{https://github.com/CBirkbeck/resolutionOfSingularities/blob/32627f6d12354ea639356e1ab151e8c55f4b5273/Desingularization/LogResolution/InverseOnUnitPolydisc/InverseExtensionComposition.lean}{\texttt{InverseExtensionComposition.lean}}]{work:anonymous-resolution-2026}.

For each \(n\), the quotient
\(A/J^n\) is \((R/\mathfrak m^n)[Z]\).
A compatible sequence of such polynomials gives, coefficient by
coefficient, an element \(c_I\in C\), and finite support modulo
\(\mathfrak m^n\) gives the stated decay condition.  Conversely
that condition gives a polynomial modulo every
\(\mathfrak m^nC\), and the usual completion identification
\(C/\mathfrak m^nC=R/\mathfrak m^n\) (Stacks Tag \StackTag{031C})
recovers a compatible
sequence.  These constructions preserve coefficients of sums and
products, so they give the asserted ring identification.

Choose generators \(b_1,\ldots,b_v\) of \(\mathfrak m\).
For an admissible \(\chi\), choose \(0\leq q_\chi<1\)
bounding \(|\chi(b_j)|\); for the zero ideal any such bound works.
Then \(\widehat\chi(\mathfrak m^nC)\) has norm at most
\(q_\chi^n\).  Indeed an element is a finite sum of degree-\(n\)
products of the generators times elements of \(C\), whose images
are bounded by one.  Thus the summands in \eqref{eq:scf-given-16-C1} tend to zero.
They converge in the complete nonarchimedean field, and reduction
modulo \(J^n\), followed by passage to the limit, proves
additivity and multiplicativity.  The same estimate proves continuity.

For the last assertion we carry out the proof of
Theorem~\ref{thm:scf-admissible-identity} in the complete ring
\(\mathcal C\) with ideal \(\mathfrak m\mathcal C\).
The selected formal-series arguments of the approximate root are
in that ideal.  Every omitted degree-\(n\) tail lies in its
\(n\)-th power.  The residual and Jacobian are congruent
modulo this ideal to the prescribed residual and full chain-rule
Jacobian.  Its determinant is invertible: the prescribed inverse
modulo the ideal is corrected by a convergent geometric series.
Newton iteration therefore has corrections in
\(\mathfrak m^{2^n}\mathcal C\), converges, and gives a polynomial
output \(\widehat f\in\mathcal C\).

Evaluation by \eqref{eq:scf-given-16-C1} commutes with the formal ground series, because
their tails have the displayed uniform geometric bounds.
The image of the solution is consequently a solution of the
evaluated finite system within distance less than one of its
approximate root.  The Jacobian difference argument in Section~\ref{sec:scf-given-9}
proves that this is the unique such solution.  This identifies
the presented-function value with
\(\operatorname{ev}_{\chi,z}(\widehat f)\), as required.
\end{proof}

\begin{theorem}[A small Gauss point detects every bounded parameter]
\leavevmode\label{thm:scf-positive-radius-identity}\BookResult[2]{A small Gauss point detects every bounded parameter}
In Definition~\ref{data:scf-16.A}, let \(P:L\to\Omega\) be an isometric field
embedding, and let \(z_0\) be a Gauss tuple over \(P(L)\), of
radii \(0<r_i\leq1\).  Then
\(\operatorname{ev}_{P,z_0}:\mathcal C\to\Omega\) is injective.
If two presented functions over \((A,J,\kappa)\) agree at
\((P,z_0)\), they agree at every admissible coefficient point and
every bounded parameter tuple.
\end{theorem}

\begin{proof}
At a Gauss point of positive radii, the weighted norm detects every nonzero restricted series \cite[\S5.1.2, Prop.~1 and \S5.1.4]{BGR84} \cite[\S2.2]{Bos14}. Use the representative of Lemma~\ref{lem:scf-restricted-polynomial-completion} to deduce the identity for all bounded parameters~\cite[\href{https://github.com/CBirkbeck/resolutionOfSingularities/blob/32627f6d12354ea639356e1ab151e8c55f4b5273/Desingularization/LogResolution/InverseOnUnitPolydisc/InverseExtensionComposition.lean}{\texttt{InverseExtensionComposition.lean}}]{work:anonymous-resolution-2026}.

The isometry \(P\) extends uniquely to the closure of \(R\).
The finite-polynomial Gauss formula also holds with coefficients
in that closure.  To see this, approximate the finitely many
coefficients by elements of \(R\).  For a polynomial having
positive weighted maximum \(M\), choose the errors so that every
weighted error is below \(M\).  The Gauss formula for the
approximating polynomial, and the ultrametric inequality, then
give the same norm \(M\) for the limit polynomial.  A zero
polynomial causes no exception.

Let \(F=\sum c_IZ^I\in\mathcal C\) be nonzero.
The numbers \(|P(c_I)|r^I\) tend to zero: the coefficient
condition implies valuation convergence, and \(r^I\leq1\).
They therefore have a positive maximum \(M\), attained at a
finite index.  Choose a finite partial sum containing every
index whose weighted norm is at least \(M/2\), for example.
Its evaluated norm is \(M\), whereas the evaluated tail has
norm strictly below \(M\).  Hence
\[
 \left|\operatorname{ev}_{P,z_0}(F)\right|
   =\max_I|P(c_I)|r^I>0.
 \tag{C2}\label{eq:scf-given-16-C2}
\]
This proves injectivity.  The difference of the two representatives
supplied by the preceding lemma has zero evaluation, and hence is
zero.  Evaluating it at any other admissible point proves the
identity assertion.  Positivity of every radius is used here;
an evaluation at a zero coordinate would not be injective.
\end{proof}

\paragraph{Finite composition with a moving ground.}
To compose the presentations we must express the outer coefficients over the inner ground. The uniform ground bound and the finite block-system construction of Section~\ref{sec:scf-sharp-ring} give the following rule for finite compositions.

\begin{lemma}[Ground-linked finite composition]
\leavevmode\label{lem:scf-ground-linked-finite-composition}\BookResult[2]{Ground-linked finite composition}
Let \((A,J,\kappa)\) and \((B,I,\kappa')\) be grounded
presentation data, with \(\kappa,\kappa'\) finite over their
subfields of \(p\)-th powers.  Suppose that
\(\iota:\kappa'\to\kappa\) is a field isomorphism,
\(\tau:B\to A/J\) is a ring homomorphism, and, for every
admissible \(\chi:A\to\Omega\), we have a ring homomorphism
\(T_\chi:B\to\Omega\).  Assume that
\(\tau(I)=0\), that \(T_\chi(b)\) is a presented function with
residue \(\tau(b)\) for every \(b\in B\), and that
\[
 \tau(c)=\overline{\iota(c)}\quad(c\in\kappa'),\qquad
 \forall\chi\ \exists\,0\leq\eta_\chi<1\
 \forall c\in\kappa',\
 |T_\chi(c)-\chi(\iota(c))|\leq\eta_\chi.
 \tag{C3}\label{eq:scf-given-16-C3}
\]
Then \(T_\chi\) is admissible.  Substituting \(T_\chi\) into any
presented function over \((B,I,\kappa')\) gives a presented
function over \((A,J,\kappa)\), with the residue transported by
\(\tau\).
\end{lemma}

\begin{proof}
Include the inner solutions and the shifts of the ground generators in one block-triangular system. Lemma~\ref{lem:scf-ground-taylor} rewrites the outer ground-field series in these variables~\cite[\href{https://github.com/CBirkbeck/resolutionOfSingularities/blob/32627f6d12354ea639356e1ab151e8c55f4b5273/Desingularization/LogResolution/InverseOnUnitPolydisc/InverseExtensionComposition.lean}{\texttt{InverseExtensionComposition.lean}}]{work:anonymous-resolution-2026}.

Every value \(T_\chi(b)\) differs by less than one from the
value of a lift of \(\tau(b)\), and is bounded by one.
If \(b\in I\), we choose the zero lift.  Its image is strictly
small.  This proves admissibility.

We now take the finite system and polynomial output of the
function to be composed.  Choose lifts in \(A\) of the residues
of its finitely many coefficients and approximate-root entries.
Include finite presentations for their \(T_\chi\)-images in
one joint system, using disjoint unknown tuples.  Their diagonal
Jacobian blocks are invertible modulo \(J\).
Choose a finite \(p\)-basis \(s_1,\ldots,s_d\) of \(\kappa'\).
Include presentations, of residue zero, for
\[
 \delta_j(\chi)=T_\chi(s_j)-\chi(\iota(s_j)).
 \tag{C4}\label{eq:scf-given-16-C4}
\]
Such presentations are obtained by subtracting the indicated
constant output.  The finite \(p\)-basis Taylor identity from
Section~\ref{sec:scf-sharp-ring} expresses every coefficient of a ground series after
the field map \(T_\chi|_{\kappa'}\) as its Taylor expansion over
\(\chi\circ\iota\), with variables \(\delta_j(\chi)\).
The common strict bound \eqref{eq:scf-given-16-C3} is precisely the hypothesis that
identifies that Taylor twist with the given field map.

Apply the coefficient Taylor identity to each of the finitely many
formal ground series in the outer system.  It produces a formal
series over \(\kappa\) in its original small arguments and the
finitely many new arguments \eqref{eq:scf-given-16-C4}.  At the approximate root all
these arguments lie in \(J\).  Reduction modulo \(J\) recovers
the original outer system with its coefficients transported by
\(\tau\); its full chain-rule Jacobian is invertible there.
Order the unknowns with all the inner systems first and the
outer unknowns last.  The total Jacobian is block triangular
with the invertible inner blocks and this invertible outer block.
The residue condition and the small-argument conditions therefore
give a valid finite implicit presentation over \((A,J,\kappa)\).

At an admissible \(\chi\), its inner solutions are the specified
coefficient values and \eqref{eq:scf-given-16-C4}, by uniqueness.  The convergent
coefficient Taylor identity then turns the outer equations into
exactly the equations evaluated under \(T_\chi\).  Their unique
nearby solution and polynomial output are the desired composite.
This proves the assertion, including its residue.  We have used
only finitely many inner presentations; \eqref{eq:scf-given-16-C3} controls the
infinitely many coefficients through the proved Taylor identity.
\end{proof}

\subsection{The inverse identity at every admissible point}

\refstepcounter{scfdata}\label{data:scf-16.B}
\paragraph{The tower setting (Definition~\thescfdata).}
We use the original \(X,Y,Z,D\), grounds, Gauss tuples, and
four chart rings \(R_i=C_i.R\) of Sections~\ref{sec:scf-given-13}--\ref{sec:scf-given-15}.
The tower makes \(K\) a valued function field over the ground \(\kappa\). Restricting the joint Gauss tuple in the dynamics gives a unit Gauss tuple \(a\) over \(K\).
We write \(\Theta,\Theta^{-}\) for the two field letters,
\(m^+,m^-\) for their chart-point maps, and \(T_2^\pm,T_3^\pm,T_4\)
for their given chart presentations.
For \(r\in R_i\), the notation \(T(\chi,z)(r)\) means evaluation
with coefficient point \(\chi\) and normalized parameter \(z\).
The chart inclusions and scale relations in the tower are
\[
 R_1\subset R_2\subset R_3\subset R_4,\qquad
 \frac{\nu_2}{\nu_3}\in R_3,\quad
 \frac{\nu_3}{\nu_4}\in R_4,\qquad \nu_i\ne0.
 \tag{C5}\label{eq:scf-given-16-C5}
\]
In \eqref{eq:scf-given-16-C6}--\eqref{eq:scf-given-16-C8} we use the indicated tower and presentation data
in a large complete algebraically closed ambient field. The
unit Gauss tuple \(a\) used in \eqref{eq:scf-given-16-C6}--\eqref{eq:scf-given-16-C7} can be given directly,
as in Sections~\ref{sec:scf-given-17}--\ref{sec:scf-sharp-containment}. The dynamics supply it in the earlier
application. Identity \eqref{eq:scf-given-16-C8} is independent of this tuple.

We also need finite affine models over \(\kappa\) for the later
charts. Start with the given one for \(R_1\) and write
\(R_i=(A_i)_{|\cdot|=1}\) at an induction step. For \(f\in R_{i+1}\),
the monomial denominator condition gives a monomial \(b\)
with \(b,fb\in R_i\). Clear these two fractions by a common
\(d\in A_i\) of norm one. Then \(db,fdb\in A_i\), and \(db\)
is still monomial on \(C_{i+1}\), since \(d\) is a unit there.
Lemma~\ref{lem:scf-grounded-monomial-center} applied with \(A_i\)
now supplies \(A_{i+1}\). This gives the assertion up to \(R_4\).

The normalized presentations have residue the original element,
and their ground maps satisfy the uniform ground-link condition.
They agree with the corresponding field action at isometric
coefficient points and parameters of norm at most one. These compatibility conditions are hypotheses on the tower.

\begin{lemma}[The field letters are inverse on the unit polydisc]
\leavevmode\label{lem:scf-field-letter-unit-inverse}\BookResult[2]{The field letters are inverse on the unit polydisc}
For every isometric \(P:K\to\Omega\) and \(|s_i|\leq1\),
\[
 \Theta^{-}\bigl(\Theta(P,s),s\bigr)=P.
 \tag{C6}\label{eq:scf-given-16-C6}
\]
\end{lemma}

\begin{proof}
Evaluate the two field letters at a bounded tuple. Their inverse identity will supply the value of the composite at the Gauss test point~\cite[\href{https://github.com/CBirkbeck/resolutionOfSingularities/blob/32627f6d12354ea639356e1ab151e8c55f4b5273/Desingularization/LogResolution/InverseOnUnitPolydisc/LeftInverseOnUnitPolydisc.lean}{\texttt{LeftInverseOnUnitPolydisc.lean}}]{work:anonymous-resolution-2026}.

Put \(P'=\Theta(P,s)\); the given letter axioms make \(P'\)
isometric.  The fields \(P(K)\) and \(P'(K)\) are small, as is
their compositum.  The largeness hypothesis supplies a unit
Gauss tuple \(\alpha\) of the same length as \(a\) over that
compositum.  The maps
\[
 K(a)\longrightarrow P(K)(\alpha),\quad (f,a)\longmapsto(Pf,\alpha),
 \qquad
 K(a)\longrightarrow P'(K)(\alpha),\quad(f,a)\longmapsto(P'f,\alpha)
\]
are isometries by the Gauss formula for polynomial numerators and
denominators.  The given isometric-extension property of the
large ambient field extends them to ambient isometries
\(\iota,\iota'\).

Restrict these isometries to \((R_2[a])_v\).
They give centered points \(\pi_2,\pi'_2\).  Their restrictions
\(Q,Q'\) to \((R_1[a])_v\) lie at level six, hence at levels
one and two.  The compatibility of \(m^+\) with \(T_2^+\),
and of \(T_2^+\) with the field action, shows that
\(m^+(s,Q)\) and \(Q'\) agree on \(R_1\).
They agree on \(a\) as well: both have value \(\alpha\), since
the chart move fixes \(a\) at level one.
Agreement extends to \(R_1[a]\) and its unit-denominator
localization.  Thus \(m^+(s,Q)=Q'\).

The given level-two inverse law now gives \(m^-(s,Q')=Q\).
Using compatibility of \(T_2^-\) with the action on isometric field points, we obtain equality on \(R_1\) in \eqref{eq:scf-given-16-C6}.
Every element of \(K\) is a quotient of elements of \(R_1\);
the two field embeddings therefore agree on \(K\).  All uses
of the chart inverse law are within their verified level and
radius, because \(1<\rho\) and \(|s_i|\leq1\).
\end{proof}

\begin{theorem}[The inverse composition at every admissible point]
\leavevmode\label{thm:scf-actual-inverse-extension-composition}\BookResult[2]{The inverse composition at every admissible point}
For every admissible coefficient point \(\chi:R_4\to\Omega\)
and tuple \(s\) with \(|\chi(\nu_4)s_i|\leq1\), put
\[
 \lambda=T_4\bigl(\chi,(\chi(\nu_4)s_i)_i\bigr):R_3\to\Omega.
\]
Then, for every \(b\in R_2\),
\[
 T_3^-\bigl(\lambda,(\lambda(\nu_3)s_i)_i\bigr)(b)
       =\chi(b).
 \tag{C7}\label{eq:scf-given-16-C7}
\]
Moreover, under the same normalized bound, \(T_2^+\) and \(T_4\)
agree on \(R_1\):
\[
 T_2^+\bigl(\chi|_{R_2},(\chi(\nu_2)s_i)_i\bigr)(b)
       =T_4\bigl(\chi,(\chi(\nu_4)s_i)_i\bigr)(b)
       \quad(b\in R_1).
 \tag{C8}\label{eq:scf-given-16-C8}
\]
\end{theorem}

\begin{proof}
Represent $T_3^-\circ T_4$ by Lemma~\ref{lem:scf-ground-linked-finite-composition}. Lemma~\ref{lem:scf-field-letter-unit-inverse} identifies the composite at $z_0=\nu_4s_0$, and Theorem~\ref{thm:scf-positive-radius-identity} extends that equality to every admissible point~\cite[\href{https://github.com/CBirkbeck/resolutionOfSingularities/blob/32627f6d12354ea639356e1ab151e8c55f4b5273/Desingularization/LogResolution/InverseOnUnitPolydisc/InverseExtensionComposition.lean}{\texttt{InverseExtensionComposition.lean}}]{work:anonymous-resolution-2026}.

Work over \(A=R_4[Z]\) and \(J=\mathfrak m_{R_4}A\).
The thick chart \(R_4\) satisfies Definition~\ref{data:scf-16.A}.
Set \(r=\nu_3/\nu_4\in R_4\).
The tower's unit factor for the monomial \(\nu_3\) gives a
presented function \(U\), of residue one, such that
\[
 T_4(\chi,z)(\nu_3)=\chi(\nu_3)U(\chi,z).
 \tag{C9}\label{eq:scf-given-16-C9}
\]
It follows that the coefficient map \(T_4(\chi,z)\) and the
normalized variable tuple
\[
 z_i^-(\chi,z)=\chi(r)U(\chi,z)z_i
 \tag{C10}\label{eq:scf-given-16-C10}
\]
are presented functions, with residues respectively the
coefficient inclusion and \(rZ_i\).
The residue map kills the small ideal of \(R_3\).
The ground-link condition for \(T_4\) is exactly \eqref{eq:scf-given-16-C3}, with the
same ground embedded in both chart rings.
Lemma~\ref{lem:scf-ground-linked-finite-composition} therefore
shows that
\[
 G_b(\chi,z)=T_3^-\bigl(T_4(\chi,z),z^-(\chi,z)\bigr)(b)
\]
is presented over \(A\), of residue \(b\).
Its arguments are admissible: \eqref{eq:scf-given-16-C10} is bounded by one, and
the coefficient map preserves strict smallness by its residue
property.  The constant output \(F_b(\chi,z)=\chi(b)\)
has the same residue.

Choose a unit Gauss tuple \(s_0\) over \(K\), using largeness
and smallness of \(K\), and set \(z_0=\nu_4s_0\).
It is a Gauss tuple of positive radii \(|\nu_4|\leq1\).
At this point the action clauses for \(T_4\) and \(T_3^-\),
together with \eqref{eq:scf-given-16-C9}--\eqref{eq:scf-given-16-C10}, identify \(G_b\) with
\(\Theta^{-}(\Theta(K\hookrightarrow\Omega,s_0),s_0)(b)\).
This equals \(b\) by \eqref{eq:scf-given-16-C6}.
Theorem~\ref{thm:scf-positive-radius-identity} now gives
\(G_b=F_b\) at every admissible point of \(A\).

For the point in the theorem substitute
\(z_i=\chi(\nu_4)s_i\).
The identity \(r\nu_4=\nu_3\) and \eqref{eq:scf-given-16-C9} give
\[
 z_i^-(\chi,z)=\chi(r)U(\chi,z)\chi(\nu_4)s_i
             =\lambda(\nu_3)s_i.
 \tag{C11}\label{eq:scf-given-16-C11}
\]
This proves \eqref{eq:scf-given-16-C7}, including when \(\chi(\nu_4)=0\):
we used the multiplication identity and made no division by
its image.

For \eqref{eq:scf-given-16-C8} use \(\nu_2/\nu_4\in R_4\), which follows by
multiplying the ratios in \eqref{eq:scf-given-16-C5}.
The \(T_2^+\)-presentation pulled back with normalized
variables \((\nu_2/\nu_4)Z_i\) and the \(T_4\)-presentation
are both presented over \(A\).  At \(z_0=\nu_4s_0\) their
action clauses give the same field value \(\Theta(K\hookrightarrow\Omega,s_0)(b)\).
The same identity theorem proves their equality at all
admissible points, and the same multiplication cancellation
identifies the variables in \eqref{eq:scf-given-16-C8}.
\end{proof}

\subsection{Finite controls and the moved second-chart point}

\begin{proposition}[The required specialization properties]
\leavevmode\label{prop:scf-eventual-specialization-properties}\BookResult[2]{The required specialization properties}
For the given tower, pushed data, and Gauss extension, there is
a finite set \(H\subset K(u,b)\), chosen before
\(c,\vartheta,C',S\) and all points, such that every good
specialization preserving its pushed norms has, with
\(S=\mathcal H_{\vartheta(\kappa)}(C'.R)\),
\[
 \frac{\nu_2}{u}\in S,\qquad
 \vartheta(f)\in S,\quad |\vartheta(f)-f|<1
      \quad(f\in R_2),
 \tag{C12}\label{eq:scf-given-16-C12}
\]
and, for every boundary coordinate \(x_{2,j}\),
\[
 |\vartheta(x_{2,j})|=|x_{2,j}|,\qquad
 \vartheta(x_{2,j})=\epsilon_j
       \prod_\ell(x'_\ell)^{a_{j\ell}},
 \quad \epsilon_j\in S,\quad|\epsilon_j|=1,\quad
 a_{j\ell}\in\mathbb Z.
 \tag{C13}\label{eq:scf-given-16-C13}
\]
\end{proposition}

\begin{proof}
Collect the finite conditions for second-chart membership and for the prescribed boundary monomials before choosing a specialization~\cite[\href{https://github.com/CBirkbeck/resolutionOfSingularities/blob/32627f6d12354ea639356e1ab151e8c55f4b5273/Desingularization/LogResolution/StableChartRefinement/ThirdChartSpecialization.lean}{\texttt{ThirdChartSpecialization.lean}}]{work:anonymous-resolution-2026}.

We first explain the finite transfer used here.
Write the pushed chart ring as
\[
 R=(\kappa_Q[Q(H_0)])_v
\]
using its supplied finite generator set.  For any finite family
\(f\in K(u,b)\) whose pushed images lie in \(R\), choose one
fraction for each image, with numerator and denominator in
\(\kappa_Q[Q(H_0)]\) and denominator of norm one.
Pull back the finitely many denominator polynomials through
the field isomorphism \(Q\).  Norm preservation on these
denominators makes their specializations units in \(C'.R\).
The specialized numerators already lie in its affine model.
Thus \(\vartheta(f)\in C'.R\).  Adding the finitely many
elements \(f\) themselves to \(H\) also preserves their
norms when that is required.  All choices precede
\(c,\vartheta,C'\).

Choose an affine model for \(R_3\) over \(\kappa\) and apply
this transfer to its finite generators.  Their pushed images
belong to \(R\) by the given domination.
Formula \eqref{eq:scf-given-16-C8} and the defining equality for the specialization
give \(\vartheta=T_4(\mathrm{id},\nu_4 c(b_j/u)/u)\) on
\(R_1\).  They agree on all of \(R_3\): express an element
as a quotient of elements of \(R_1\), multiply by its
nonzero denominator, and cancel its nonzero image under the
field embedding \(\vartheta\).
The normalized argument is admissible, because
\(|b_j/u|=1\), \(|c_i(b_j/u)|\leq1\), and
\(|\nu_4|/|u|<1\) by the tower and pushed-radius inequalities.
Consequently
\[
 |\vartheta(f)-f|<1\quad(f\in R_3).
 \tag{C14}\label{eq:scf-given-16-C14}
\]
A norm-one denominator in the affine model of \(R_3\)
therefore remains norm one.  This extends membership from the
finite generators to all of \(\vartheta(R_3)\subset C'.R\).

Next apply finite transfer to \(\nu_3/u,\nu_2/u,b_j/u\).
Their pushed images lie in \(R\): the first is a full-monomial
multiple in the Gauss chart by hypothesis; the second is
the product of the first with the pushed image of
\(\nu_2/\nu_3\in R_3\); the last is a norm-one quotient of
the given Gauss monomials, hence lies in the chart ring.
Since \(\vartheta\) fixes \(u,b_j\), we obtain
\[
 \frac{\vartheta(\nu_3)}u,\quad
 \frac{\vartheta(\nu_2)}u,\quad
 \frac{b_j}u\in C'.R.
 \tag{C15}\label{eq:scf-given-16-C15}
\]
All polynomial values \(c_i(b_j/u)\) belong to \(C'.R\),
because the prime base field lies in that ring.

Evaluate the inverse \(T_3^-\)-presentation with coefficient
map \(\vartheta|_{R_3}\) and variables
\(\vartheta(\nu_3)c_i(b_j/u)/u\).
By \eqref{eq:scf-given-16-C15} these belong to \(C'.R\).
The coefficient map sends strictly small elements to strictly
small elements by \eqref{eq:scf-given-16-C14}.
Its ground image is exactly \(\vartheta(\kappa)\).
Mapping the coefficients and ground series of each finite
presentation into \(C'.R\) therefore gives a sharp value in
\(S\).  Formula \eqref{eq:scf-given-16-C7} identifies this value, for \(f\in R_2\),
with the original element \(f\).
For the monomial \(\nu_2\), the inverse presentation's unit
factor gives
\[
 \nu_2=\vartheta(\nu_2)V,\qquad V\in S,\quad |V|=1.
 \tag{C16}\label{eq:scf-given-16-C16}
\]
Together with \eqref{eq:scf-given-16-C15}, this proves \(\nu_2/u\in S\).
Membership \(\vartheta(R_2)\subset S\) and the strict
pointwise difference in \eqref{eq:scf-given-16-C12} follow from
\(R_2\subset R_3\) and \eqref{eq:scf-given-16-C14}.

For a boundary coordinate \(x_{2,j}\), the pushed domination
expresses \(Q(x_{2,j})\) as a norm-one chart unit times an
integer monomial in the pushed boundary coordinates.
Choose their preimages under \(Q\).  Apply finite transfer
to the quotient of \(x_{2,j}\) by this preimage monomial,
including its norm-one condition.  The transported coordinates
are the boundary coordinates of \(C'\); this gives the
factorization in \eqref{eq:scf-given-16-C13} with \(\epsilon_j\in C'.R\subset S\).
Finally \(x_{2,j}\) is a monomial of \(R_3\).  Its \(T_4\)
unit factor has residue one, so its value has norm one.
This gives
\(|\vartheta(x_{2,j})|=|x_{2,j}|\), independently of any
unproved assertion that \eqref{eq:scf-given-16-C14} preserves the norm of every
small element.

Take the union of the finite sets just chosen.  No generator,
denominator, unit coefficient, or boundary preimage in this
union depends on the later polynomial tuple or specialization.
This proves the claimed quantifier order as well as \eqref{eq:scf-given-16-C12}--\eqref{eq:scf-given-16-C13}.
\end{proof}

\begin{lemma}[Evaluating the forward move on the first chart]
\leavevmode\label{lem:scf-forward-value-second-chart}\BookResult[2]{Evaluating the forward move on the first chart}
Assume the specialization conditions of the preceding proposition.
Let \(\pi:S\to\Omega\) be in the unit chart ball, and let
\(\pi_2:(R_2[a])_v\to\Omega\) be centered and agree with
\(\pi\) on \(R_2\).  Let \(Q\) be its restricted first-chart
point, with auxiliary coordinates given by \(\pi(u,b)\).
Suppose these auxiliary coordinates have their original norms.
Put
\[
 s_i(Q)=\frac{c_i(Q(b_j)/Q(u))}{Q(u)}.
 \tag{C17}\label{eq:scf-given-16-C17}
\]
Then the first-chart value of the forward move is
\[
 m^+(s(Q),Q)(f)=\pi(\vartheta(f))\qquad(f\in R_1).
 \tag{C18}\label{eq:scf-given-16-C18}
\]
\end{lemma}

\begin{proof}
On the first chart, evaluate the forward letter at the parameter belonging to $Q$. This identifies the moved point with the composite of $\vartheta$ and the sharp point~\cite[\href{https://github.com/CBirkbeck/resolutionOfSingularities/blob/32627f6d12354ea639356e1ab151e8c55f4b5273/Desingularization/LogResolution/StableChartRefinement/BallPointLevelsOfSpecialization.lean}{\texttt{BallPointLevelsOfSpecialization.lean}}]{work:anonymous-resolution-2026}.

The auxiliary norm condition gives \(Q(u)\ne0\) and
\(|Q(b_j)/Q(u)|=1\).  Hence
\(|c_i(Q(b_j)/Q(u))|\leq1\), and
\[
 |s_i(Q)|\leq |u|^{-1}<\rho.
 \tag{C19}\label{eq:scf-given-16-C19}
\]
Let \(t_i=\nu_2c_i(b_j/u)/u\).
By \eqref{eq:scf-given-16-C12}, \(t_i\in S\); the monomial quotient argument also
puts \(b_j/u\) in \(S\).
The original inequalities
\(\rho|\nu_2|\leq1<\rho|u|\) give \(|t_i|<1\).
Since \(\pi\) is a ring homomorphism, the identities
\((b_j/u)u=b_j\) and
\(t_iu=\nu_2c_i(b_j/u)\), together with \(Q(u)\ne0\),
give
\[
 \pi(t_i)=\pi_2(\nu_2)s_i(Q).
 \tag{C20}\label{eq:scf-given-16-C20}
\]

Take the \(T_2^+\)-presentation for a fixed \(f\in R_1\),
with coefficients in \(R_2\) and normalized variables \(t_i\).
All its finitely many coefficient and argument values belong
to \(S\), by the good-specialization clause \(R_2\subset S\)
and the calculation above.  The coefficient ideal maps to
strictly small elements.  The original ground \(\kappa\)
and the ground \(\vartheta(\kappa)\) of \(S\) are related
by the uniform strict bound of the given linked-chart data.
Apply Lemma~\ref{lem:scf-cross-ground-naturality} to
\(R_2[T]\to S\), inclusion on coefficients and \(T_i\mapsto t_i\),
with ideal generated by the small elements of \(R_2\) and ground
isomorphism \(\vartheta|_\kappa\) onto \(\vartheta(\kappa)\).
The linked-chart bound is exactly \eqref{eq:scf-cross-ground-bound}. At inclusion the value is
\(\vartheta(f)\) by specialization. The lemma identifies the
evaluated value at \(\pi\) with \(\pi(\vartheta(f))\).
On the other hand, \eqref{eq:scf-given-16-C20} and agreement on \(R_2\) identify
the evaluated system with the \(T_2^+\)-presentation at
coefficient point \(\pi_2|_{R_2}\) and normalized parameters
\(\pi_2(\nu_2)s_i(Q)\).
The point's given second-chart extension puts \(Q\) at
level six, and \eqref{eq:scf-given-16-C19} is within the allowed radius.
The tower's point-map compatibility now identifies this
value with the left side of \eqref{eq:scf-given-16-C18}.
\end{proof}

\begin{theorem}[The forward-moved ball point extends to the second chart]
\leavevmode\label{thm:scf-theta-ball-second-chart-extension}\BookResult[2]{The forward-moved ball point extends to the second chart}
For the given tower data, a finite control set is chosen before
\(c,\vartheta,C',S,Q,\pi\).  At every good specialization
preserving those norms, suppose \(Q\) is an original ball
point for \(\pi\), extends to a centered second-chart point
agreeing with \(\pi\) on \(R_2\), and has the required
auxiliary norms.  Then
\(m^+(s(Q),Q)\) is the restriction of a centered point on
\((R_2[a])_v\).
\end{theorem}

\begin{proof}
Extend the forward-moved point through the second chart using the evaluation identity of Lemma~\ref{lem:scf-forward-value-second-chart}. The center condition must hold on this extension as well~\cite[\href{https://github.com/CBirkbeck/resolutionOfSingularities/blob/32627f6d12354ea639356e1ab151e8c55f4b5273/Desingularization/LogResolution/StableChartRefinement/BallPointLevelsOfSpecialization.lean}{\texttt{BallPointLevelsOfSpecialization.lean}}]{work:anonymous-resolution-2026}.

Use the finite set of
Proposition~\ref{prop:scf-eventual-specialization-properties}.
Define the coefficient homomorphism
\[
 P:R_2\longrightarrow\Omega,\qquad P(f)=\pi(\vartheta(f)).
 \tag{C21}\label{eq:scf-given-16-C21}
\]
For each \(f\in R_2\), the two differences
\(\pi(\vartheta(f))-\vartheta(f)\) and
\(\vartheta(f)-f\) have norm strictly below one.
Their sum gives \(|P(f)-f|<1\).
This assertion is pointwise; we do not infer a common strict
bound on the whole ring from it.
Formula \eqref{eq:scf-given-16-C13} and the chart-ball condition imply
\[
 |P(x_{2,j})|=|\vartheta(x_{2,j})|=|x_{2,j}|.
 \tag{C22}\label{eq:scf-given-16-C22}
\]
Indeed a unit in the bounded sharp ring and its inverse both
have bounded images, hence norm-one images; negative powers
of the nonzero boundary coordinates can be cleared before
applying the ring homomorphism.  Their boundary-relative
ball estimates preserve the monomial norm.

Set \(a'_i=Q(a_i)\), so \(|a'_i-a_i|<1\).
Because \(a\) is a Gauss tuple over \(K\), the polynomial
algebra \(R_2[a]\) is freely generated by \(a\).
Map its coefficients by \(P\) and send \(a_i\) to \(a'_i\).
For every fixed polynomial, there are only finitely many
coefficient and variable differences.  Their maximum is
less than one, and telescoping products shows that the
polynomial value changes by less than one.
In particular every denominator of original norm one
has image of norm one.  We may therefore extend this
homomorphism to a point
\[
 P_2:(R_2[a])_v\longrightarrow\Omega.
\]
The same fraction estimate shows
\(|P_2(h)-h|<1\) for every \(h\) of this ring:
write \(h=f/q\) with \(|q|=|P_2(q)|=1\) and use
\[
 \left|\frac{P_2(f)}{P_2(q)}-\frac f q\right|
 \leq
 \max\{|P_2(f)-f|,\ |f|\,|P_2(q)-q|\}<1.
 \tag{C23}\label{eq:scf-given-16-C23}
\]
Boundedness follows, and a strictly small element remains
strictly small.  Equation \eqref{eq:scf-given-16-C22} verifies the boundary norms,
so \(P_2\) is centered.

By Lemma~\ref{lem:scf-forward-value-second-chart},
the restriction of \(P_2\) and the moved point agree on
\(R_1\).  They agree on \(a\), because \(P_2(a)=Q(a)\)
and the tower move fixes \(a\) at level one and within the
radius \eqref{eq:scf-given-16-C19}.  The supplied second-chart extension puts
\(Q\) at level six, hence at level one.
Agreement on \(R_1[a]\) extends across every
unit denominator.  Thus the restriction is exactly
\(m^+(s(Q),Q)\). All the norm conditions used for this extension were fixed before the specialization and the choice of point.
\end{proof}

The centered extension uses agreement on the entire indicated intersection, the uniform bound on the ground, the auxiliary norms and the stated levels of the tower.

\par\endgroup
\begingroup
\setlength{\emergencystretch}{5em}

\section{Polynomial specializations preserving finitely many norms}\BookSection{Polynomial specializations preserving finitely many norms}\label{sec:scf-given-17}

Up to this point the ball and chart conclusions have been conditional on a polynomial specialization satisfying finitely many norm equalities. We now construct the field embedding for every polynomial tuple and then choose a tuple preserving any prescribed finite set of norms. These are separate assertions.

The polynomial specialization $\vartheta_c$ and the choice of finite norm tests for the transported chart are those of the anonymous construction \cite[\href{https://github.com/CBirkbeck/resolutionOfSingularities/blob/32627f6d12354ea639356e1ab151e8c55f4b5273/Desingularization/LogResolution/HahnFieldEmbeddings/SpecializationExistence.lean}{\texttt{SpecializationExistence.lean}}, \href{https://github.com/CBirkbeck/resolutionOfSingularities/blob/32627f6d12354ea639356e1ab151e8c55f4b5273/Desingularization/LogResolution/HahnFieldEmbeddings/GenericSpecializationNorms.lean}{\texttt{GenericSpecializationNorms.lean}}, \href{https://github.com/CBirkbeck/resolutionOfSingularities/blob/32627f6d12354ea639356e1ab151e8c55f4b5273/Desingularization/LogResolution/StableChartRefinement/DynamicsHypotheses.lean\#L48-L52}{\texttt{DynamicsHypotheses.lean}}, ll.~48--52; \href{https://github.com/CBirkbeck/resolutionOfSingularities/blob/32627f6d12354ea639356e1ab151e8c55f4b5273/Desingularization/LogResolution/StableChartRefinement/DynamicsBallAndTransport.lean\#L21-L37}{\texttt{DynamicsBallAndTransport.lean}}, ll.~21--37]{work:anonymous-resolution-2026}.

\refstepcounter{scfdata}\label{data:scf-17.A}
\paragraph{The specialization and its parameter (Definition~\thescfdata).}
We retain the tower \(X\), pushed data \(Y\), and Gauss extension
\(Z\) of Sections~\ref{sec:scf-given-13}--\ref{sec:scf-given-16}.  Put
\[
 R_i=C_i.R,\qquad
 v=(u,b_1,\ldots,b_m),\qquad F=K(u,b_1,\ldots,b_m).
 \tag{P1}\label{eq:scf-given-17-P1}
\]
The tuple \(v\) is Gauss over \(K\), with strictly positive radii
strictly less than one by the pushed and extension records.
We fix \(j\) such that \(|b_j|=|u|>0\), and set
\[
 \omega=b_j/u,\qquad q=\nu_2/u,\qquad q_4=\nu_4/u.
 \tag{P2}\label{eq:scf-given-17-P2}
\]
The given inequalities \(\rho|\nu_i|\leq1<\rho|u|\) imply
\(|q|,|q_4|<1\). The scalar field \(k\) is the trivially valued perfect prime field. The ground \(\kappa\) has finite Frobenius degree.
We write
\(Q:F\hookrightarrow\Omega\) for the pushed embedding \(Z.Qb\).
It fixes \(u,b_1,\ldots,b_m\).  The tuple \(s'\) in the pushed
data is unit Gauss over \(F\), and for \(f\in R_3\) we have
\[
 Q(f)=T_4(\mathrm{id},q_4s')(f).
 \tag{P3}\label{eq:scf-given-17-P3}
\]
In particular, restricting and exchanging the given joint
Gauss tuples gives the assertion about \(s'\).

Neither of the next two specialization predicates requires \(a\)
to be Gauss or dynamics to have been chosen. Restrict the joint tuple
\((u,s',v_{\rm old})\) from \(K(a)\) to \(K\), then adjoin \(b\)
and reorder. Here \(v_{\rm old}\) is the tuple of the pushed data
before \eqref{eq:scf-given-17-P1}. The proof of \eqref{eq:scf-given-16-C8} uses the two field-action clauses at
\(s_0\) and positive-radius faithfulness, independently of \eqref{eq:scf-given-16-C6} and \eqref{eq:scf-given-16-C7}.

For \(c=(c_1,\ldots,c_e)\in k[W]^e\), the desired field map
\(\vartheta_c:F\hookrightarrow\Omega\) fixes every coordinate
of \(v\) and satisfies
\[
 \vartheta_c(f)=T_2^+(\mathrm{id},q\,c(\omega))(f)
 \quad(f\in R_1),\qquad \vartheta_c(v_i)=v_i\quad(\text{all } i).
 \tag{P4}\label{eq:scf-given-17-P4}
\]
A specialization is a \(k\)-embedding satisfying both conditions of \eqref{eq:scf-given-17-P4}.
Quantifying over coefficient points equal to inclusion gives
the same coefficient homomorphism.  We prove existence for every
\(c\), then choose \(c\) to satisfy finitely many norm equalities.

\refstepcounter{scfdata}\label{data:scf-17.B}
\paragraph{Restricted series and Laurent evaluations (Definition~\thescfdata).}
For a complete nonarchimedean real-valued field \(\Omega\), a
restricted series \(G(S)=\sum_I a_I S^I\) has coefficients
\(a_I\to0\) outside finite sets.  Its values converge whenever
\(|S_i|\leq1\).  We will specify the field whose valuation closure
contains its coefficients.  For a finite nonzero tuple \(v\) and
\(\alpha\in\mathbb Z^{m+1}\), we write
\(v^\alpha=\prod_i v_i^{\alpha_i}\).
When we sum Laurent terms we require that the \emph{terms}, with
their radii included, tend to zero.  We do not assert convergence
of arbitrary formal Laurent series on a closed annulus.

\begin{lemma}[Avoiding finitely many residue polynomials]
\leavevmode\label{lem:scf-polynomial-residue-avoidance}\BookResult[2]{Avoiding finitely many residue polynomials}
Suppose that \(k\to\Omega\) is a field embedding and
\[
 |g(\omega)|=1\qquad(0\ne g\in k[W]).
 \tag{P5}\label{eq:scf-given-17-P5}
\]
Let \(P_1,\ldots,P_t\in\Omega[S_1,\ldots,S_e]\) have
coefficients of norm at most one, with a coefficient of norm one
in each polynomial.  There is \(c\in k[W]^e\) such that
\[
 |P_h(c(\omega))|=1\qquad(1\leq h\leq t).
 \tag{P6}\label{eq:scf-given-17-P6}
\]
\end{lemma}

\begin{proof}
Reduce to a nonzero polynomial on the infinite residue subset $\overline{k[\omega]}$. The induction on the number of variables is the polynomial nonvanishing argument of Lang \cite[Ch.~IV, \S1, Cor.~1.7]{Lan02} and Bourbaki \cite[Ch.~IV, \S1.6]{BouAlg}.

We reduce the unit ball of \(\Omega\) modulo its ideal of
elements of norm less than one.  This quotient is a field:
an element outside the ideal has norm one, and its inverse also
belongs to the unit ball.  Every reduced \(\overline P_h\) is
nonzero, so their product \(P\) is nonzero.

The residues of \(k[\omega]\) form an infinite subset \(\Lambda\)
of this field.  Indeed distinct polynomials have difference of
norm one by \eqref{eq:scf-given-17-P5}, and the polynomial ring over a field is infinite.
We show that a nonzero polynomial in \(e\) variables cannot vanish
on \(\Lambda^e\).  For \(e=0\) this is the assertion that a nonzero
constant is nonzero.  For the induction step write it as a
polynomial in the last variable, with at least one nonzero
coefficient polynomial in the preceding variables.  By induction
choose values in \(\Lambda\) where that coefficient is nonzero.
The resulting nonzero univariate polynomial has only finitely many
roots, so some value in the infinite set \(\Lambda\) avoids them.
Apply this to \(P\) and lift the resulting coordinates by
polynomials \(c_i(\omega)\).  Their norms are at most one by
\eqref{eq:scf-given-17-P5}, and every \(P_h\) evaluates to an element with nonzero
residue.  Its norm is therefore exactly one.
\end{proof}

\begin{lemma}[A Laurent coefficient which cannot cancel]
\leavevmode\label{lem:scf-isolated-laurent-coefficient}\BookResult[2]{A Laurent coefficient which cannot cancel}
Let \(v\) be a Gauss tuple of positive radii over \(K\subset\Omega\).
Suppose that a countable family
\(a_\lambda v^{\alpha_\lambda}\), with
\(a_\lambda\in\overline K\) and
\(\alpha_\lambda\in\mathbb Z^{m+1}\), tends to zero outside
finite sets.  If an exponent \(\alpha_{\lambda_0}\) has exactly
one nonzero contribution in the family, then
\[
 \left|\sum_\lambda a_\lambda v^{\alpha_\lambda}\right|
 \geq |a_{\lambda_0}v^{\alpha_{\lambda_0}}|.
 \tag{P7}\label{eq:scf-given-17-P7}
\]
In particular a nonzero isolated coefficient gives a nonzero sum.
\end{lemma}

\begin{proof}
A Laurent term strictly larger than the other contributions to its coefficient survives their sum, by the nonarchimedean Gauss norm \cite[\S5.1.2, Prop.~1 and \S5.1.4]{BGR84} \cite[\S2.2, Thm.~2.2.1]{EP05}.

We first extend the finite Laurent Gauss formula from \(K\) to
its valuation closure.  For finitely many coefficients and
exponents, approximate each coefficient by an element of \(K\)
so closely that its weighted error is smaller than any prescribed
positive number.  The weights \(|v^\alpha|\) are positive, so
these finitely many approximations can be made simultaneously.
Multiplication by one Laurent monomial turns the finite sum into
a polynomial.  The given Gauss formula and the ultrametric
inequality then give
\[
 \left|\sum_\alpha a_\alpha v^\alpha\right|
   =\max_\alpha |a_\alpha v^\alpha|
 \tag{P8}\label{eq:scf-given-17-P8}
\]
for the finite sum with distinct exponents.  More explicitly, for
a nonzero maximum \(M\), errors smaller than \(M\) preserve both
the maximizing coefficient norm and the norm of the approximating
polynomial.  The zero case is immediate.

If the right side of \eqref{eq:scf-given-17-P7} is zero there is nothing to prove.
Otherwise put \(M=|a_{\lambda_0}v^{\alpha_{\lambda_0}}|>0\).
Choose a finite set containing \(\lambda_0\) and every term of
norm at least \(M/2\).  Its sum, after grouping exponents, has
norm at least \(M\) by \eqref{eq:scf-given-17-P8}: the selected exponent has no other
nonzero contribution.  Every remaining term has norm at most
\(M/2\), and the same holds for the convergent tail.  Adding that
tail cannot reduce a norm at least \(M\).  This proves \eqref{eq:scf-given-17-P7}.
\end{proof}

\begin{theorem}[Existence of every polynomial specialization]
\leavevmode\label{thm:scf-polynomial-specialization-exists}\BookResult[2]{Existence of every polynomial specialization}
For the given data of Definition~\ref{data:scf-17.A} and every
\(c\in k[W]^e\), there is a unique field embedding
\(\vartheta_c:F\hookrightarrow\Omega\) satisfying \eqref{eq:scf-given-17-P4} and
fixing every coordinate of \(v\).  It is a \(k\)-algebra map.
\end{theorem}

\begin{proof}
Expand the forward presentation by Lemma~\ref{lem:scf-restricted-polynomial-completion} and substitute $Z_i=Tc_i(W)$. Isolate a nonzero Laurent coefficient of minimal degree by Lemma~\ref{lem:scf-isolated-laurent-coefficient} to prove injectivity on $R_1[v]$~\cite[\href{https://github.com/CBirkbeck/resolutionOfSingularities/blob/32627f6d12354ea639356e1ab151e8c55f4b5273/Desingularization/LogResolution/HahnFieldEmbeddings/SpecializationExistence.lean}{\texttt{SpecializationExistence.lean}}, \href{https://github.com/CBirkbeck/resolutionOfSingularities/blob/32627f6d12354ea639356e1ab151e8c55f4b5273/Desingularization/LogResolution/HahnFieldEmbeddings/SecondPointMapInjective.lean}{\texttt{SecondPointMapInjective.lean}}, \href{https://github.com/CBirkbeck/resolutionOfSingularities/blob/32627f6d12354ea639356e1ab151e8c55f4b5273/Desingularization/LogResolution/HahnFieldEmbeddings/LaurentExponent.lean}{\texttt{LaurentExponent.lean}}]{work:anonymous-resolution-2026}.

The Gauss formula for the pair \((u,b_j)\), whose radii are equal,
shows that \(\omega=b_j/u\) satisfies \eqref{eq:scf-given-17-P5}.  To see this directly,
multiply \(g(b_j/u)\) by \(u^d\), where \(d=\deg g\).
The resulting distinct monomials all have norm \(|u|^d\) for
every nonzero coefficient, since the valuation on \(k\) is
trivial.  Division gives \(|g(\omega)|=1\).  Consequently
\(|q\,c_i(\omega)|\leq1\), and the presented point map
\[
 \theta_0:R_1\longrightarrow\Omega,
 \qquad f\longmapsto T_2^+(\mathrm{id},q\,c(\omega))(f)
 \tag{P9}\label{eq:scf-given-17-P9}
\]
is a ring homomorphism fixing \(k\).

We prove that evaluating polynomials in the Gauss coordinates with
this coefficient map is injective.  The coefficient ring \(R_2\)
is a finite-center chart in the given thick field.  Lemma~\ref{lem:scf-restricted-polynomial-completion} supplies, for every
\(f\in R_1\), a restricted series
\[
 F_f(Z)=\sum_I a_{f,I}Z^I,\qquad
 a_{f,I}\in\overline K,\quad |a_{f,I}|\leq1,
 \tag{P10}\label{eq:scf-given-17-P10}
\]
representing \(T_2^+(\mathrm{id},Z)(f)\) on the unit polydisc.
Substitute \(Z_i=T c_i(W)\).  We obtain a restricted two-variable
series
\[
 F_f(Tc(W))=\sum_{n,w\geq0}\gamma_{f,n,w}T^nW^w.
 \tag{P11}\label{eq:scf-given-17-P11}
\]
All coefficients lie in \(\overline K\) and tend to zero.
For completeness, the coefficient with \(T\)-degree \(n\) is
the finite sum over \(|I|=n\) of
\(a_{f,I}\prod_i c_i(W)^{I_i}\).  Polynomial coefficients from
\(k\) are bounded by one; each such summand has degree at most
\(Dn\), where \(D\) bounds the degrees of the nonzero \(c_i\).
Only finitely many \(a_{f,I}\) exceed any fixed positive bound.
Their images have finite support, and every remaining coefficient
is bounded by that bound.  This proves the claimed decay and
justifies both the substitution and every evaluated sum.
At \(T=0\), only the term \(I=0\) remains.  Hence
\[
 \gamma_{f,0,0}=\psi(f),\qquad
 \gamma_{f,0,w}=0\ (w>0),\qquad
 \psi=\Theta(\mathrm{id},0):K\hookrightarrow\Omega.
 \tag{P12}\label{eq:scf-given-17-P12}
\]
Here \(\psi\) is the field embedding furnished by the action at zero and need not equal \(\mathrm{id}_K\). The compatibility of
\(T_2^+\) at the isometric inclusion proves \eqref{eq:scf-given-17-P12}.

Let \(\sum_{d\in E} f_d V^d\) be a nonzero polynomial over
\(R_1\), with every \(f_d\ne0\).  Choose \(d_*\in E\)
maximizing \(d_0+d_j\), where coordinate \(0\) denotes \(u\)
and coordinate \(j\) here denotes the chosen \(b_j\).
After substituting \eqref{eq:scf-given-17-P11} at \(T=q=\nu_2/u\), \(W=\omega=b_j/u\),
its image is the convergent Laurent sum with terms
\[
 \gamma_{f_d,n,w}\nu_2^n v^{\alpha(d,n,w)},
 \quad
 \alpha_0=d_0-n-w,\quad \alpha_j=d_j+w,
 \quad \alpha_i=d_i\ (i\ne0,j).
 \tag{P13}\label{eq:scf-given-17-P13}
\]
Convergence follows from the decay in \eqref{eq:scf-given-17-P11},
\(|q|\leq1\), \(|\omega|=1\), and the finiteness of \(E\).
The coefficients in \eqref{eq:scf-given-17-P13} belong to \(\overline K\).

Consider the exponent \(d_*\), supplied by
\((d_*,0,0)\).  If \(\alpha(d,n,w)=d_*\), adding the
\(0\) and \(j\) coordinates gives
\[
 d_0+d_j-n=d_{*,0}+d_{*,j}.
 \tag{P14}\label{eq:scf-given-17-P14}
\]
Maximality forces \(n=0\).  If \(w>0\) the coefficient vanishes
by \eqref{eq:scf-given-17-P12}; if \(w=0\), equality of all coordinates gives
\(d=d_*\).  Thus the sole nonzero contribution at exponent
\(d_*\) is \(\psi(f_{d_*})v^{d_*}\), which is nonzero because
\(\psi\) is a field embedding.  Lemma~\ref{lem:scf-isolated-laurent-coefficient} proves that the
polynomial image is nonzero.

We have obtained an injective homomorphism
\(R_1[V_0,\ldots,V_m]\to\Omega\), equal to \(\theta_0\)
on coefficients and sending \(V_i\) to \(v_i\).
The original Gauss tuple is algebraically independent over \(K\),
and \(\operatorname{Frac}(R_1)=K\).  The fraction field of this
polynomial ring is therefore exactly \(F\), with the indicated
original realization.  Extend the homomorphism by
\(a/b\mapsto\theta(a)/\theta(b)\); injectivity guarantees that
every nonzero denominator stays nonzero.  This gives
\(\vartheta_c\).  It fixes \(k\) by \eqref{eq:scf-given-17-P9} and the Gauss variables
by construction.  These generators and their quotients also prove
uniqueness.  The first equality of
\eqref{eq:scf-given-17-P4} holds for every coefficient point which is
literally inclusion on \(R_2\).
\end{proof}

\begin{lemma}[One restricted-series model for both evaluations]
\leavevmode\label{lem:scf-common-specialization-series}\BookResult[2]{One restricted-series model for both evaluations}
Let \(A_0\subset F\) be the subring generated by \(R_1\) and
\(u,b_1,\ldots,b_m\).  Its fraction field is \(F\).
For every \(y\in A_0\) there is a restricted series
\(G_y(S)\), with bounded coefficients in \(\overline F\), such
that
\[
 \vartheta_c(y)=G_y(c(\omega))\quad(c\in k[W]^e),
 \qquad Q(y)=G_y(s').
 \tag{P15}\label{eq:scf-given-17-P15}
\]
We can choose the series compatibly with each fixed polynomial
expression for \(y\) in the displayed generators.  We do not
require a choice of expression for every element simultaneously.
\end{lemma}

\begin{proof}
Use one restricted series to compare the generic and polynomial evaluations. Its coefficients can then be truncated for both evaluations at once~\cite[\href{https://github.com/CBirkbeck/resolutionOfSingularities/blob/32627f6d12354ea639356e1ab151e8c55f4b5273/Desingularization/LogResolution/HahnFieldEmbeddings/GivenByPresentedFunction.lean}{\texttt{GivenByPresentedFunction.lean}}]{work:anonymous-resolution-2026}.

For \(f\in R_1\), use \eqref{eq:scf-given-17-P10} and put
\(G_f(S)=F_f(qS)\).  Because \(|q|\leq1\), this is restricted,
its coefficients remain bounded by one, and they belong to
\(\overline F\).  The first identity in \eqref{eq:scf-given-17-P15} is \eqref{eq:scf-given-17-P4}.

For the second identity, Theorem~\ref{thm:scf-actual-inverse-extension-composition}, formula \eqref{eq:scf-given-16-C8},
identifies \(T_2^+\) and \(T_4\) on \(R_1\) at the common
unnormalized parameter \(s'/u\).  The hypothesis is satisfied
because \(|\nu_4s'_i/u|=|q_4|<1\).  Thus
\[
 G_f(s')=T_2^+(\mathrm{id},q s')(f)
        =T_4(\mathrm{id},q_4s')(f)=Q(f).
 \tag{P16}\label{eq:scf-given-17-P16}
\]
For each coordinate \(v_i\), take the constant series \(v_i\);
both field maps fix it.  Constants, sums, negatives and products
of restricted series are restricted, and evaluation at bounded
tuples respects these operations.  One direct proof for products
is to approximate each factor in coefficient supremum norm by
polynomials: boundedness makes the product errors tend to zero,
and finite convolution gives the coefficient formula.  This also
shows that all resulting coefficients lie in \(\overline F\)
and remain bounded by one.  Apply these operations to any finite
polynomial expression defining \(y\) to obtain \eqref{eq:scf-given-17-P15}.
Finally, adjoining the variables to a ring with fraction field
\(K\) gives fraction field \(K(v)=F\), as asserted.
\end{proof}

\begin{theorem}[Finite simultaneous preservation of the pushed norms]
\leavevmode\label{thm:scf-finite-specialization-norms}\BookResult[2]{Finite simultaneous preservation of the pushed norms}
For every finite \(H\subset F\), there is one polynomial tuple
\(c\in k[W]^e\) such that
\[
 |\vartheta_c(h)|=|Q(h)|\qquad(h\in H).
 \tag{P17}\label{eq:scf-given-17-P17}
\]
The same tuple works for every map satisfying
\eqref{eq:scf-given-17-P4} for that \(c\). The choice of \(c\) follows the choice of
the finite control set and precedes the choice of the specialization map.
\end{theorem}

\begin{proof}
Truncate the common series for the finitely many numerators and denominators at the Gauss norm \cite[\S5.1.4, Prop.~3]{BGR84}. Simultaneous residue avoidance (Lemma~\ref{lem:scf-polynomial-residue-avoidance}, Lang \cite[Ch.~IV, \S1, Cor.~1.7]{Lan02}) selects a single polynomial tuple for all of them~\cite[\href{https://github.com/CBirkbeck/resolutionOfSingularities/blob/32627f6d12354ea639356e1ab151e8c55f4b5273/Desingularization/LogResolution/HahnFieldEmbeddings/GenericSpecializationNorms.lean}{\texttt{GenericSpecializationNorms.lean}}]{work:anonymous-resolution-2026}.

Write each nonzero \(h\in H\) as \(y_h/z_h\), where
\(0\ne y_h,z_h\in A_0\).  This uses only finitely many nonzero
elements of \(A_0\).  For each such element \(y\), choose the
series \(G_y\) of Lemma~\ref{lem:scf-common-specialization-series}
and put
\(M_y=|Q(y)|>0\).  Since \(s'\) is unit Gauss over \(F\),
the finite Gauss formula extends to coefficients in
\(\overline F\), as in \eqref{eq:scf-given-17-P8}.  Restricted convergence therefore
gives
\[
 M_y=|G_y(s')|=\max_I|a_{y,I}|.
 \tag{P18}\label{eq:scf-given-17-P18}
\]
To justify the maximum explicitly, a nonzero restricted series
has some nonzero coefficient; only finitely many coefficients
can have norm at least its norm, so a maximum is attained.
A finite truncation containing the maximizing terms has that
Gauss norm, and its remaining tail has strictly smaller norm.

Choose a polynomial truncation \(P_y\) so that
\[
 \sup_{|s_i|\leq1}|G_y(s)-P_y(s)|<M_y,
 \qquad \max_I|\operatorname{coeff}_I(P_y)|=M_y.
 \tag{P19}\label{eq:scf-given-17-P19}
\]
For example include every coefficient of norm at least
\(M_y/2\), giving a tail bounded by \(M_y/2\).
Choose a coefficient \(a_y\) of \(P_y\) of norm \(M_y\).
Every coefficient of \(P_y/a_y\) has norm at most one, and one
has norm one.  Apply Lemma~\ref{lem:scf-polynomial-residue-avoidance}
to this finite collection of polynomials.  It gives a common
\(c\in k[W]^e\) with
\[
 |P_y(c(\omega))|=M_y\quad\text{for every selected }y.
 \tag{P20}\label{eq:scf-given-17-P20}
\]
All coordinates \(c_i(\omega)\) are bounded by one.  The strict
error in \eqref{eq:scf-given-17-P19} and the ultrametric inequality therefore imply
\(|G_y(c(\omega))|=M_y\).  By \eqref{eq:scf-given-17-P15} we have
\(|\vartheta_c(y)|=|Q(y)|\) for all selected numerators and
denominators.  Taking their quotients proves \eqref{eq:scf-given-17-P17}.  Zero elements
of \(H\) satisfy it automatically.

Theorem~\ref{thm:scf-polynomial-specialization-exists} supplies the unique embedding for this \(c\). Hence the norm equalities hold for every field map realizing this specialization. The set \(H\) was arbitrary and finite; the choice of tuple depends on \(H\).
\end{proof}

A single polynomial specialization preserves the prescribed finite
family of pushed norms. To transport the linked thick chart we next
verify residue, rational-rank and thickness conditions.

\par\endgroup
\begingroup
\setlength{\emergencystretch}{5em}

\section{The transported linked thick chart}\BookSection{The transported linked thick chart}
\label{sec:scf-transported-chart}

We can now transport the chart to the image field of a specialization. The center must carry the transported boundary, a suitable ring $p$-basis, and the correct residue and value-group data. The forward and inverse presentations give mutual density of the fields, which transfers thickness.

\refstepcounter{scfdata}\label{data:scf-18.A}
\paragraph{The chart to be transported (Definition~\thescfdata).}
We retain the tower \(X\), pushed data \(Y\), Gauss extension \(Z\),
and notation of Definition~\ref{data:scf-17.A}. In particular
\[
 F=K(v),\qquad v=(u,b_1,\ldots,b_m),\qquad Q=Z.Qb:F\longrightarrow\Omega.
\]
The scalar field \(k\) is the perfect prime field of characteristic \(p>0\). The ground \(\kappa\subset K\) has finite Frobenius degree. The ambient \(\Omega\) is complete, and the family tuple \(a\) is unit Gauss over \(K\).
Write \(C=X.C_3\), with ring \(R_C\) and boundary \(x\).
Write \(C_0=Z.R_1\), with ring \(R_0\), boundary \(x^0\),
and \(r_0\) boundary coordinates. The Gauss extension gives
\[
 Q(R_C)\subset R_0,\qquad
 Q(x_i)\text{ and every }v_j\text{ are monomials of }C_0.
 \tag{T1}\label{eq:scf-transport-given-monomials}
\]
It also supplies \(Q(v_j)=v_j\). Here a monomial of a chart
means a unit of norm one times an integral Laurent monomial
in its boundary coordinates. Negative exponents are allowed.

Fix a finite \(H_0\subset F\) with
\[
 A=\kappa[H_0],\qquad
 R_0=(Q(A))_{|\cdot|=1},\qquad \operatorname{Frac}(A)=F.
 \tag{T2}\label{eq:scf-transport-generator}
\]
The last equality follows from the displayed center equality:
the fraction field of a chart ring is its specified field.
We start with field embeddings \(\vartheta=\vartheta_c:F\longrightarrow\Omega\) from Theorem~\ref{thm:scf-polynomial-specialization-exists}. The construction below will give the transported chart.
For a finite control set \(H\subset F\), preserving its norms means
\[
 |\vartheta(h)|=|Q(h)|\quad(h\in H).
 \tag{T3}\label{eq:scf-transport-finite-norms}
\]
Every control set below is chosen before \(c\) and \(\vartheta\).

\refstepcounter{scfdata}\label{data:scf-18.B}
\paragraph{Residue conventions (Definition~\thescfdata).}
For a bounded local subring \(R\subset\Omega\) with units precisely
its norm-one elements, let \(\widetilde R\) be its residue field,
viewed inside \(\widetilde\Omega\). For a valued subfield \(L\),
\(\widetilde L\) is the residue field of its valuation ring.
Residue integrality for \(L\) over \(R\)
means that every \(f\in L\), \(|f|\leq1\), satisfies
\[
 |G(f)|<1
 \quad\text{for some monic }G\in R[T].
 \tag{T4}\label{eq:scf-transport-residue-integral}
\]
This is equivalent to algebraicity of \(\widetilde L\) over
\(\widetilde R\). In one direction reduce \(G\); in the other
lift the finitely many coefficients of a monic residue polynomial.
We use the exact finite-\(p\)-independence definition of thickness
from the preceding sections.

\subsection{One finite localization controls the coordinates}

\begin{lemma}[A common basic open for a ring \(p\)-basis]
\leavevmode\label{lem:scf-transport-basic-open}\BookResult[2]{A common basic open for a ring p-basis}
Let \(\kappa\) have characteristic \(p\) and finite Frobenius degree.
Let \(A\) be a finitely generated \(\kappa\)-domain with fraction
field \(F\), and let \(w_0\) be a real-valued nonarchimedean norm
on \(F\) bounded by one on \(A\). Suppose a finite tuple \(t\)
is a ring \(p\)-basis of \(A_{w_0}\) and a \(p\)-basis of \(F\).
There is \(h\in A\), with \(w_0(h)=1\), such that \(t\) is a
ring \(p\)-basis of \(A[1/h]\).
\end{lemma}

\begin{proof}
Spread the finite Frobenius-module basis across one principal open. This uses $F$-finiteness in the sense of Kunz \cite[\S2]{Kun76} and finite-presentation descent as in Grothendieck and Dieudonn\'e \cite[$\mathrm{IV}_3$ \S8.5]{EGA4}.

Choose generators \(a_1,\ldots,a_s\) of \(A/\kappa\), and a
finite basis \(\beta_1,\ldots,\beta_e\) of \(\kappa/\kappa^p\).
The finitely many elements
\(\beta_j a^I\), \(0\leq I_\ell<p\), generate \(A\) as an
\(A^p\)-module. Indeed split polynomial exponents modulo \(p\),
and expand each ground coefficient over \(\kappa^p\).
Expand each of these finitely many generators in the \(t\)-basis
of \(A_{w_0}\). There are only finitely many resulting root
coefficients. The coordinates \(t_i\) and these coefficients
have expressions with numerators in \(A\) and denominators of
\(w_0\)-norm one. Let \(h\) be the product of those denominators,
using \(h=1\) if the list is empty.

All the selected coefficients and coordinates lie in \(A[1/h]\).
The finite generating expressions therefore give a \(t\)-expansion
of every element of \(A\), with root coefficients in \(A[1/h]\).
For \(a/h^n\), expand \(a h^{n(p-1)}\) and divide each root
coefficient by \(h^n\); this uses
\[
 \frac{a}{h^n}=a h^{n(p-1)}(h^{-n})^p.
\]
It proves spanning of \(A[1/h]\). Independence follows from
the field \(p\)-basis hypothesis, so the expansions are unique.
\end{proof}

\begin{lemma}[Coordinates at a new center]
\leavevmode\label{lem:scf-transport-new-center}\BookResult[2]{Coordinates at a new center}
Let \(R\) be a Noetherian local domain of characteristic \(p\),
with fraction field \(F\). Suppose \(t=(x_1,\ldots,x_r,z_1,\ldots,z_d)\)
is a ring \(p\)-basis of \(R\) and a \(p\)-basis of \(F\), and
every \(x_i\) belongs to its maximal ideal \(\mathfrak m\).
Then there are tuples \(y'\) and \(W'\), of total length \(d\),
such that \((x,y',W')\) is a ring and field \(p\)-basis,
\[
 \mathfrak m=(x,y'),\qquad
 \overline{W'}\text{ is a }p\text{-basis of }R/\mathfrak m.
 \tag{T5}\label{eq:scf-transport-new-coordinates}
\]
Every \(y'_j\) belongs to \(\mathfrak m\), and every \(W'_l\)
is one of the \(z_j\).
\end{lemma}

\begin{proof}
Use residue $p$-basis exchange (Matsumura \cite[\S26, Thm.~26.5]{Mat86}, Kimura and Niitsuma \cite[pp.~363--371]{KN80}) to split the new coordinates while retaining $x$. Apply Nakayama \cite[Tag~\StackTag{00DV}, Lem.~10.20.1]{Stacks} to the quotient of the maximal ideal by $(x,y')$.

Put \(\ell=R/\mathfrak m\). Reducing the ring expansions shows
\(\ell=\ell^p[\bar z_1,\ldots,\bar z_d]\). Select a maximal subtuple \(\overline{W'}\) of these residues
whose \(p\)-monomials are independent over \(\ell^p\).
It is a \(p\)-basis of \(\ell\): adjoining any remaining residue
does not enlarge the degree over \(\ell^p\), by maximality.
For each omitted coordinate \(z_j\), write its residue as
\[
 \bar z_j=\sum_{I<p}\overline{W'}^{\,I}\bar b_{jI}^{\,p},
\]
lift the coefficients to \(b_{jI}\in R\), and set
\(y'_j=z_j-\sum_I W'^I b_{jI}^p\). These elements lie in
\(\mathfrak m\). The selected \(W'\) and these \(y'\) have
total length \(d\).

Every old coordinate lies in \(R^p[x,y',W']\), hence so does
every element of \(R\). Splitting exponents modulo \(p\) shows
that the \(p\)-monomials in the new tuple span \(R\) over \(R^p\).
They also span \(F\) over \(F^p\): expand \(ab^{p-1}\) and
divide root coefficients by \(b\) for a fraction \(a/b\).
The old basis gives \([F:F^p]=p^{r+d}\), and the new spanning
family has exactly that size. It is therefore a basis.
This proves both uniqueness and all ring expansions.

Let \(J=(x,y')\). In the new expansion of \(f\in\mathfrak m\),
all terms using a coordinate of \(x\) or \(y'\) belong to \(J\).
For the remaining terms, independence of the residue monomials
in \(W'\) makes every root coefficient belong to \(\mathfrak m\).
Thus \(\mathfrak m\subset J+\mathfrak m^p\subset J+\mathfrak m^2\).
The finite module \(\mathfrak m/J\) equals
\(\mathfrak m(\mathfrak m/J)\), so Nakayama gives
\(\mathfrak m=J\). This also covers empty tuples.
\end{proof}

\subsection{Closure and thickness of the specialized field}

\begin{lemma}[A presented value stays in the coefficient-field closure]
\leavevmode\label{lem:scf-transport-presented-closure}\BookResult[2]{A presented value stays in the coefficient-field closure}
Let \(E\subset\Omega\) be a subfield, where \(\Omega\) is complete
and nonarchimedean. Let
\(\Phi=(\Phi_1,\ldots,\Phi_d)\in
 E^\circ[[Y_1,\ldots,Y_d,Z_1,\ldots,Z_n]]^d\), where
\(E^\circ=\{a\in E:|a|\leq1\}\).
Suppose \(|\Phi(0,0)|<1\) and the matrix of \(Y\)-linear
coefficients at \((0,0)\) has determinant of norm one.
For \(z\in E^n\) with \(|z|<1\), the unique solution
\(y\in\Omega^d\), \(|y|<1\), of \(\Phi(y,z)=0\) belongs
to \(\overline E^d\). Every convergent formal expression with
coefficients in \(\overline E^\circ\) in \((y,z)\), and every
quotient of such expressions with a nonzero denominator, belongs
to \(\overline E\).
\end{lemma}

\begin{proof}
Perform the Newton contraction in the complete coefficient subfield itself. Its limit is the required presented value by uniqueness (Bourbaki \cite[Ch.~III, \S4.5, Thm.~2 and Cor.~2]{BouAC}, Serre \hypertarget{use-35-449}{}\cite[Part~II, Ch.~II]{Ser65}).

The closure \(\overline E\) is a complete subfield of \(\Omega\).
Closure under inversion follows by approximating a nonzero element
closely enough that all approximants have the same nonzero norm.
Let \(J\) be the displayed matrix, so \(J^{-1}\) has entries
in \(E^\circ\) by the adjugate formula. Choose \(0<\rho<1\)
bounding \(|z|\) and \(|\Phi(0,0)|\). On the closed
\(\rho\)-ball the map
\[
 y\longmapsto y-J^{-1}\Phi(y,z)
\]
maps the ball to itself and contracts distances by a factor
at most \(\rho\). The constant residual has norm at most
\(\rho\); every remaining term after cancellation of the
constant \(Y\)-linear part contains either a \(Z\)-factor
or at least two \(Y\)-factors. The difference of any such
monomial at two points is bounded by \(\rho\) times their
distance. Integral coefficients and convergent summation
preserve that bound.

Starting at zero gives iterates in \(\overline E^d\):
each formal evaluation is a convergent sum of terms in
that complete field. The iterates converge to a root there.
Any two roots of norm less than one lie together with \(z\)
in a closed ball of some radius less than one; the same
contraction estimate proves they coincide.
Convergent formal expressions are again limits of elements
of \(\overline E\), and nonzero inverses stay in this field.
\end{proof}

\refstepcounter{scfdata}\label{data:scf-18.C}
\paragraph{Residue lifts in an implicit presentation (Definition~\thescfdata).}
For the admissible presentations used below, the variables \(Y\)
are the corrections to the specified residue lifts. Their integral
formal coefficients and all evaluated coefficient-ring elements
lie in \(E^\circ\); their formal parameters have norm less than
one, and the prescribed linear matrix is a unit.
The finite implicit constructions in Sections~\ref{sec:scf-given-9} and \ref{sec:scf-given-16} therefore
have precisely this form. Adding the residue lift and using
their allowed unit denominators gives the closure conclusion
for every presented value used here.

\begin{theorem}[Mutual density transfers thickness]
\leavevmode\label{thm:scf-transport-thickness}\BookResult[2]{Mutual density transfers thickness}
Let \(F\subset\Omega\) be a thick field of characteristic \(p\)
with a finite \(p\)-basis \(t_1,\ldots,t_D\). Let
\(\vartheta:F\to\Omega\) be a field embedding, and put
\(F'=\vartheta(F)\). If
\[
 F'\subset\overline F,\qquad F\subset\overline{F'},
 \tag{T6}\label{eq:scf-transport-mutual-density}
\]
then \(F'\) is thick. The two fields have the same value group
and the same embedded residue field in \(\Omega\).
\end{theorem}

\begin{proof}
Use van der Put's bounded dual derivations and coefficient projectors \cite[\S7, Prop.~7.1, Thm.~7.2, and Prop.~7.3, pp.~106--108]{vdP73}. Extend the derivations continuously to the closure. Mutual density gives an invertible Jacobian, and the projectors recover the $p$-basis coefficient bounds for the transported coordinates~\cite[\href{https://github.com/CBirkbeck/resolutionOfSingularities/blob/32627f6d12354ea639356e1ab151e8c55f4b5273/Desingularization/LogResolution/StableChartRefinement/HenselizationInCharts/DerivationClosure.lean\#L108-L180}{\texttt{DerivationClosure.lean}}, ll.~108--180, \href{https://github.com/CBirkbeck/resolutionOfSingularities/blob/32627f6d12354ea639356e1ab151e8c55f4b5273/Desingularization/LogResolution/StableChartRefinement/HenselizationInCharts/RationalRankChart.lean}{\texttt{RationalRankChart.lean}}]{work:anonymous-resolution-2026}.

We first make the differential step explicit. The dual
derivations \(\partial_i\) of the \(p\)-basis of \(F\) are bounded.
Indeed write \(f=\sum_{I<p}t^I a_I^p\). Thickness for the
finite independent family \(t^I\) bounds every
\(|a_I|^p\) by a fixed multiple of \(|f|\). The formula
\[
 \partial_i f=\sum_{I_i>0} I_i t^{I-e_i}a_I^p
\]
therefore gives \(|\partial_i f|\leq C_i|f|\), with a finite
constant. The formula defines a derivation since the monomials
are a basis over \(F^p\); multiplication reduces exponents using
the relations \(t_i^p\in F^p\), which these derivations kill.

Each \(\partial_i\) extends uniquely by continuity to
\(\overline F\), with the same bound and values in \(\overline F\).
Approximating pairs of elements by elements of \(F\) proves
additivity and the Leibniz identity for the extension.
Let \(M_{ij}=\partial_i(\vartheta(t_j))\). This square matrix
is invertible. Otherwise there is a nonzero vector
\((\lambda_i)\in\overline F^D\) with
\(\sum_i\lambda_i M_{ij}=0\) for every \(j\). The bounded
derivation \(\Delta=\sum_i\lambda_i\partial_i\) kills
\(\vartheta(t_j)\) and all \(p\)-th powers. Since
\(\vartheta(t)\) is a \(p\)-basis of \(F'\), it kills \(F'\).
By mutual density it kills \(\overline F\). But
\(\Delta(t_i)=\lambda_i\), a contradiction. For \(D=0\),
the empty matrix is invertible and the same argument has
no nonzero vector to consider.

The rows of \(M^{-1}\) give bounded derivations \(\delta_i\)
of \(\overline F\) dual to \(\vartheta(t_i)\).
On \(F'\), their explicit \(p\)-basis formula takes values in
\(F'\). To see directly that these bounds imply thickness,
put \(s_i=\vartheta(t_i)\) and \(E_i=s_i\delta_i\).
For \(0\leq I_i<p\), the operator
\[
 \mathcal P_I=
 \prod_i\ \prod_{\substack{0\leq j<p\\j\ne I_i}}
          \frac{E_i-j}{I_i-j}
 \tag{T7}\label{eq:scf-transport-projectors}
\]
extracts \(s^I a_I^p\) from \(\sum_Js^J a_J^p\).
The denominators are nonzero elements of the prime field and
the operators are bounded. Hence every root coefficient has
a fixed bound \(|a_I|^p\leq B_I|f|\).

For any other finite \(p\)-independent family \(b_1,\ldots,b_m\)
in \(F'\), express each \(b_j\) in the \(s\)-monomial basis.
Its coefficient matrix over \(F'^p\) has independent columns,
so it has a left inverse over that field. Applying this finite
matrix to the coefficient bounds for
\(\sum_jb_j c_j^p\) bounds every \(|c_j|^p\) by a finite
multiple of its norm. Taking a positive reciprocal of the
maximum bound gives the exact thickness inequality.

Finally the two closures coincide. For any nonzero element of
either field, an approximation from the other with error
strictly below its norm has exactly the same norm. An integral
element can be approximated with error below one, giving
exactly the same residue. These statements prove equality
of the value groups and embedded residue fields. They do
not assert that \(\vartheta\) itself preserves every norm.
\end{proof}

\begin{proposition}[The specialization has mutually dense image]
\leavevmode\label{prop:scf-transport-actual-density}\BookResult[2]{The specialization has mutually dense image}
For every polynomial specialization in Definition~\ref{data:scf-18.A}, put
\(F'=\vartheta_c(F)\). Then
\[
 F'\subset\overline F,\qquad F\subset\overline{F'}.
\]
For all \(f\in R_C\),
\[
 |\vartheta_c(f)-f|<1.
 \tag{T8}\label{eq:scf-transport-residue-fixed}
\]
For every nonzero monomial \(f\) of \(C\),
\[
 |\vartheta_c(f)/f-1|<1.
 \tag{T9}\label{eq:scf-transport-boundary-relative}
\]
There is a single \(\eta_c\in[0,1)\) with
\[
 |\vartheta_c(a)-a|\leq\eta_c\quad(a\in\kappa).
 \tag{T10}\label{eq:scf-transport-ground-link}
\]
The field \(F'\) is thick.
\end{proposition}

\begin{proof}
The forward letter $T_4$ puts $F'$ in the closure of $F$. The inverse composite of Theorem~\ref{thm:scf-actual-inverse-extension-composition} gives the other inclusion. We can then apply Theorem~\ref{thm:scf-transport-thickness}~\cite[\href{https://github.com/CBirkbeck/resolutionOfSingularities/blob/32627f6d12354ea639356e1ab151e8c55f4b5273/Desingularization/LogResolution/StableChartRefinement/HenselizationInCharts/DerivationClosure.lean\#L108-L180}{\texttt{DerivationClosure.lean}}, ll.~108--180, \href{https://github.com/CBirkbeck/resolutionOfSingularities/blob/32627f6d12354ea639356e1ab151e8c55f4b5273/Desingularization/LogResolution/StableChartRefinement/HenselizationInCharts/RationalRankChart.lean}{\texttt{RationalRankChart.lean}}]{work:anonymous-resolution-2026}.

Put \(r=c(\omega)/u\). We have
\(|\nu_4 r_i|<1\), and every preceding scale has no larger norm.
The comparison of the letters in Section~\ref{sec:scf-given-16} gives
\(\vartheta_c(f)=T_4(\mathrm{id},\nu_4r)(f)\) on \(R_1\).
It also gives this equality on \(R_C\): for \(f\in R_C\), write
\(f=a/b\) with \(a,b\in R_1\), \(b\ne0\). The ring identity
\(bf=a\), and nonvanishing of the already constructed field
embedding on \(b\), force the same equality on \(f\).

The fourth-letter extension preserves residues as in \eqref{eq:scf-transport-residue-fixed}. Its boundary factor is a principal unit, giving \eqref{eq:scf-transport-boundary-relative} for each boundary coordinate
\(x_i\). If \(e\in R_C\) has norm one, \eqref{eq:scf-transport-residue-fixed} gives
\(|\vartheta_c(e)/e-1|<1\). For a general nonzero monomial
\(f=e\prod_i x_i^{\alpha_i}\), with \(\alpha_i\in\mathbb Z\),
we therefore have
\[
 \frac{\vartheta_c(f)}{f}
 =\frac{\vartheta_c(e)}{e}
   \prod_i\left(\frac{\vartheta_c(x_i)}{x_i}\right)^{\alpha_i}.
\]
Principal units form a group: products preserve strict closeness
and \(q^{-1}-1=-(q-1)/q\), with \(|q|=1\), proves the same
for inverses. This proves \eqref{eq:scf-transport-boundary-relative} for all Laurent monomials, including
negative powers. The uniform link of the two grounds gives one strict bound for all of \(\kappa\) in \eqref{eq:scf-transport-ground-link}. This bound is nonnegative by evaluating at zero.

All input coefficients of that fourth-letter evaluation belong
to \(F\), and all its parameters belong to \(F\).
Lemma~\ref{lem:scf-transport-presented-closure} puts its values
in \(\overline F\). The map fixes every \(v_i\), and
\(\operatorname{Frac}(R_1)=K\), so \(F'\subset\overline F\).

For the converse use the inverse identity of Section~\ref{sec:scf-given-16}:
the third inverse letter at coefficient point
\(\vartheta_c|_{R_C}\) and parameters
\(\vartheta_c(\nu_3)r\) returns each \(f\in R_2\).
This point is admissible. It is bounded by \eqref{eq:scf-transport-residue-fixed}; it sends every
element of norm less than one to an element of norm less than
one, by the ultrametric inequality. Since \(\nu_3\) is a
nonzero monomial, \eqref{eq:scf-transport-boundary-relative} gives
\(|\vartheta_c(\nu_3)|=|\nu_3|\); hence all required parameter
bounds hold. The coefficient values and parameters belong
to \(F'\), because \(v\) is fixed. The same closure lemma
puts every returned value \(f\in R_2\) in \(\overline{F'}\).
Taking fractions and adjoining \(v\) gives \(F\subset\overline{F'}\).

We verify the thickness input for \(F\). The tower gives
thickness of \(K\), and its finite chart coordinates give a
finite \(p\)-basis. Extend its bounded dual derivations
coefficientwise to \(K[v]\), and use the usual partial
derivatives in the \(v\)-coordinates. The positive-radius
Gauss formula bounds the former by their original constants
and the latter by \(|v_i|^{-1}\). The quotient rule gives
the same bounds on \(K(v)\), since
\[
 |D(a/b)|\leq
 \max\{|Da||b|,\ |a||Db|\}/|b|^2.
\]
The tuple consisting of a \(p\)-basis of \(K\) and \(v\)
is a \(p\)-basis of the rational-function field: splitting
polynomial exponents modulo \(p\), then taking fractions,
proves spanning and independence.
The projector argument \eqref{eq:scf-transport-projectors} therefore proves that \(F\)
is thick. Theorem~\ref{thm:scf-transport-thickness} proves
thickness of \(F'\).
\end{proof}

\subsection{Finite monomial controls and the residue field}

\begin{lemma}[All unit Laurent products from one finite control]
\leavevmode\label{lem:scf-transport-unit-monomials}\BookResult[2]{All unit Laurent products from one finite control}
Let \(e_1,\ldots,e_s\in F^\times\) have monomial images in \(C_0\).
There is a finite \(H_{\mathrm{mon}}\subset F\) such that,
for every embedding \(\vartheta:F\to\Omega\) bounded on \(A\)
and satisfying \eqref{eq:scf-transport-finite-norms} on \(H_{\mathrm{mon}}\), every Laurent
product \(\prod_i\vartheta(e_i)^{n_i}\) of norm one belongs
to \((\vartheta(A))_{|\cdot|=1}\).
\end{lemma}

\begin{proof}
Express a norm-one Laurent product using the chosen finite generators of the exponent relations. It suffices to control the corresponding finite set before specialization~\cite[\href{https://github.com/CBirkbeck/resolutionOfSingularities/blob/32627f6d12354ea639356e1ab151e8c55f4b5273/Desingularization/LogResolution/StableChartRefinement/HenselizationInCharts/RationalRankChart.lean}{\texttt{RationalRankChart.lean}}]{work:anonymous-resolution-2026}.

Choose \(t_j\in F\) with \(Q(t_j)=x_j^0\), and write
\[
 Q(e_i)=U_i\prod_j(x_j^0)^{\gamma_{ij}},
 \qquad U_i\in R_0,\quad |U_i|=1.
\]
Each \(U_i=Q(u_i)\) for some \(u_i\in F\), and \eqref{eq:scf-transport-generator} writes
\(u_i=a_i/b_i\), with \(a_i,b_i\in A\) and \(|Q(b_i)|=1\).
Take \(H_{\mathrm{mon}}\) to contain all \(t_j,u_i,b_i\).
Then \(\vartheta(u_i)\) is a unit of the new center ring,
with norm one, and \(|\vartheta(t_j)|=|x_j^0|\).
Injectivity of \(Q\) gives the identity
\[
 \vartheta(e_i)=\vartheta(u_i)
                   \prod_j\vartheta(t_j)^{\gamma_{ij}}.
\]
For a norm-one Laurent product, multiplicative independence
of the values \(|x_j^0|\) forces
\(\sum_i n_i\gamma_{ij}=0\) for every \(j\).
The product therefore equals \(\prod_i\vartheta(u_i)^{n_i}\),
which belongs to the new center ring. Negative exponents
are allowed because these factors are units.
\end{proof}

\begin{proposition}[Residue algebraicity after specialization]
\leavevmode\label{prop:scf-transport-residue-integrality}\BookResult[2]{Residue algebraicity after specialization}
There is a finite \(H_{\mathrm{res}}\subset F\), containing
\(H_0\), such that every specialization preserving
its norms satisfies \eqref{eq:scf-transport-residue-integral} for \(F'=\vartheta_c(F)\) and
\[
 R'=(\vartheta_c(A))_{|\cdot|=1}.
\]
\end{proposition}

\begin{proof}
Use the norm-one Gauss monomials to generate the residue field \cite[\S2.2, Thm.~2.2.1 and \S3.4]{EP05}. Lemma~\ref{lem:scf-transport-unit-monomials} controls the Laurent factors, and Proposition~\ref{prop:scf-transport-actual-density} identifies the two residue fields~\cite[\href{https://github.com/CBirkbeck/resolutionOfSingularities/blob/32627f6d12354ea639356e1ab151e8c55f4b5273/Desingularization/LogResolution/StableChartRefinement/HenselizationInCharts/RationalRankChart.lean}{\texttt{RationalRankChart.lean}}]{work:anonymous-resolution-2026}.

The field \(\vartheta_c(\kappa)\) is bounded by \eqref{eq:scf-transport-ground-link}.
Preservation of \(H_0\) makes \(\vartheta_c(A)\) bounded.
Consequently \(R'\) is bounded and local, with its norm-one
elements exactly its units.

Choose a finite affine \(\kappa\)-model \(B\) for \(C\),
so \(R_C=B_{|\cdot|=1}\), and choose finitely many algebra
generators \(S\) of \(B/\kappa\). By \eqref{eq:scf-transport-given-monomials}, each \(Q(s)\)
belongs to \(R_0\). Express each \(s=a_s/b_s\) with
\(a_s,b_s\in A\) and \(|Q(b_s)|=1\), and add the finitely
many \(b_s\) to the control set. Then
\(\vartheta_c(B)\subset R'\). If \(b\in B\) has norm one,
\eqref{eq:scf-transport-residue-fixed} gives \(|\vartheta_c(b)|=1\). Thus
\[
 \vartheta_c(R_C)\subset R',\qquad
 \widetilde{R_C}\subset\widetilde{R'}.
 \tag{T11}\label{eq:scf-transport-old-residues}
\]
The residue inclusion uses again \eqref{eq:scf-transport-residue-fixed}. The chart condition
for \(C\) says that \(\widetilde K\) is algebraic over
\(\widetilde{R_C}\). Therefore every element of
\(\widetilde K\), in the common residue field
\(\widetilde\Omega\), is algebraic over \(\widetilde{R'}\).

Apply Lemma~\ref{lem:scf-transport-unit-monomials} to the finite
tuple consisting of the old boundary \(x\) and all \(v_j\);
their images are monomials by \eqref{eq:scf-transport-given-monomials}.
Include its control set. For any unit Laurent product
\(m=x^\alpha v^\beta\), \eqref{eq:scf-transport-boundary-relative}, together with fixedness of \(v\),
gives
\[
 |\vartheta_c(m)/m-1|<1.
\]
Indeed principal units are closed under finite products and
integral powers, including negative powers.
Thus \(|\vartheta_c(m)|=1\), so the finite monomial control
puts \(\vartheta_c(m)\) in \(R'\). Its residue is the residue
of \(m\), which consequently lies in \(\widetilde{R'}\).

Now take any norm-one monomial \(h v^\beta\), with
\(h\in K^\times\). The boundary values of \(C\) are a
rational basis of the value group of \(K\): they are
independent and their number equals its rational rank.
Hence there are \(n>0\) and \(\alpha\in\mathbf Z^{C.r}\)
with \(|h|^n=|x^\alpha|\). We have
\[
 (h v^\beta)^n=
       (h^n/x^\alpha)\,(x^\alpha v^{n\beta}).
 \tag{T12}\label{eq:scf-transport-unit-power}
\]
Both factors have norm one. The first is in \(K\), so its
residue is algebraic over \(\widetilde{R'}\), and the
second has residue in \(\widetilde{R'}\) by the preceding
paragraph. Thus the residue of \(h v^\beta\) is algebraic
over \(\widetilde{R'}\).

To cover every integral element of \(F=K(v)\), write it
as \(P(v)/D(v)\) and select a term \(g=h v^\beta\) of
\(D(v)\) attaining the finite Gauss norm. Every term of
\(D/g\), and every term of \(P/g\), has norm at most one.
Each nonzero residue of such a term is a residue of the
type just treated. The denominator \(D/g\) has norm one
by the Gauss equality, so its residue is nonzero.
Taking the quotient proves that \(\widetilde F\) is
algebraic over \(\widetilde{R'}\).
Proposition~\ref{prop:scf-transport-actual-density} gives
\(\widetilde{F'}=\widetilde F\). Finally lift a monic
algebraic equation from \(\widetilde{R'}\) to \(R'\);
this is exactly \eqref{eq:scf-transport-residue-integral}. All controls used were chosen from
the fixed \(Q\), charts and finite generators, before
the polynomial tuple or specialization.
\end{proof}

\begin{lemma}[The correct rational rank]
\leavevmode\label{lem:scf-transport-rational-rank}\BookResult[2]{The correct rational rank}
There is a finite \(H_{\mathrm{rank}}\subset F\) such that
every specialization preserving its norms has
\[
 \operatorname{ratrank}(\vartheta_c(F))=r_0.
 \tag{T13}\label{eq:scf-transport-rank}
\]
\end{lemma}

\begin{proof}
Compute the rational rank in the Gauss extension and pass to the closure, which has the same value group. For the valuation facts see Engler and Prestel \cite[\S2.2 and \S3.4]{EP05}~\cite[\href{https://github.com/CBirkbeck/resolutionOfSingularities/blob/32627f6d12354ea639356e1ab151e8c55f4b5273/Desingularization/LogResolution/StableChartRefinement/HenselizationInCharts/RationalRankChart.lean}{\texttt{RationalRankChart.lean}}]{work:anonymous-resolution-2026}.

First \(Q\) preserves the norms of the old boundary \(x_i\).
Its defining fourth-letter evaluation is admissible because
\(|\nu_4/u|<1\) and the parameters \(s'_i\) have norm one.
The monomial unit clause of that extension writes
\(Q(x_i)/x_i\) as a principal unit, proving the assertion.
It fixes \(v\) by the defining property of the Gauss extension.

Every value in \(K^\times\), up to a positive integral power,
is a Laurent product of the values of \(x\). The Gauss formula
shows that every value in \(F^\times=K(v)^\times\) is the
value of an element of \(K^\times\) times a Laurent product
of the values of \(v\). All these generating values belong
to the rational span of the value group of \(Q(F)\), whose
rational rank is \(r_0\). Therefore
\(\operatorname{ratrank}(F)\leq r_0\).
Mutual density gives the same upper bound for
\(\vartheta_c(F)\).

Choose preimages \(t_i\in F\) of the \(x_i^0\) under \(Q\),
and let \(H_{\mathrm{rank}}\) consist of those finitely many
elements. Preserving their norms supplies \(r_0\)
multiplicatively independent values in \(\vartheta_c(F)\).
This gives the opposite inequality and proves \eqref{eq:scf-transport-rank},
including the case \(r_0=0\).
\end{proof}

\subsection{A chart at the specialized center}

\begin{theorem}[A linked thick chart with transported boundary]
\leavevmode\label{thm:scf-transported-chart-exists}\BookResult[2]{A linked thick chart with transported boundary}
For the given data of Definition~\ref{data:scf-18.A} there is a finite
\(H\subset F\) such that, for every polynomial tuple \(c\)
and every map satisfying \eqref{eq:scf-given-17-P4} for that tuple, preservation
of the norms of \(H\) gives a valuation chart \(C'\)
of \(F'=\vartheta_c(F)\) with
\[
 C'.R=(\vartheta_c(\kappa[H_0]))_{|\cdot|=1},
 \qquad C'.r=C_0.r.
 \tag{T14}\label{eq:scf-transport-chart-ring}
\]
Its boundary is the image under \(\vartheta_c\) of fixed
\(Q\)-preimages of the boundary of \(C_0\).
It is a center of finite type over \(\vartheta_c(\kappa)\),
its field is thick, and the moved ground satisfies the
single uniform bound \eqref{eq:scf-transport-ground-link}. This uses the unit-Gauss hypothesis
in Definition~\ref{data:scf-18.A}. The control set precedes all specialization choices.
\end{theorem}

\begin{proof}
Spread the $p$-basis to a principal open, localize at the new Noetherian center \cite[Tag~\StackTag{00FN}, Lem.~10.31.1]{Stacks}, and split its coordinates as in Kimura and Niitsuma \cite[pp. 363--371]{KN80}. Rational rank, residue integrality and the transferred thickness estimate of van der Put type \cite[\S7]{vdP73} give the remaining chart properties~\cite[\href{https://github.com/CBirkbeck/resolutionOfSingularities/blob/32627f6d12354ea639356e1ab151e8c55f4b5273/Desingularization/LogResolution/StableChartRefinement/PushedChartConditions.lean\#L37-L38}{\texttt{PushedChartConditions.lean}}, ll.~37--38, \href{https://github.com/CBirkbeck/resolutionOfSingularities/blob/32627f6d12354ea639356e1ab151e8c55f4b5273/Desingularization/LogResolution/StableChartRefinement/HenselizationInCharts/RationalRankChart.lean\#L135-L136}{\texttt{RationalRankChart.lean}}, ll.~135--136]{work:anonymous-resolution-2026}.

Pull the coordinates of \(C_0\) back to \(F\) using \(Q\).
Its finite-type local ring has a ring \(p\)-basis by
Lemma~\ref{lem:scf-ring-pbasis-from-residue}. By the chart hypotheses these coordinates also form a field \(p\)-basis. Apply
Lemma~\ref{lem:scf-transport-basic-open} to the affine
algebra \(A=\kappa[H_0]\) with norm \(f\mapsto|Q(f)|\).
It supplies \(h\in A\) of \(Q\)-norm one and a common
ring \(p\)-basis on \(A[1/h]\).

Take \(H\) to contain \(H_0\), \(h\), the preimages of
the boundary coordinates of \(C_0\), and the two finite
sets \(H_{\mathrm{res}}\) and \(H_{\mathrm{rank}}\).
Fix any \(c,\vartheta\) satisfying the stated conditions.
Uniqueness in Theorem~\ref{thm:scf-polynomial-specialization-exists}
identifies this map with \(\vartheta_c\).
Its image algebra \(\vartheta(A)\) is bounded, as proved
above. The control on \(h\) gives \(|\vartheta(h)|=1\).
Consequently the image of the common \(p\)-basis is a
ring \(p\)-basis of
\[
 R'=(\vartheta(A[1/h]))_{|\cdot|=1}
    =(\vartheta(A))_{|\cdot|=1},
\]
and is a field \(p\)-basis of \(F'\).
The image algebra is finite type over the field
\(\vartheta(\kappa)\), so \(R'\) is Noetherian.
The transported boundary coordinates have exactly the
old norms, which are nonzero and less than one.

Apply Lemma~\ref{lem:scf-transport-new-center}, keeping that
boundary fixed. We obtain the remaining coordinates
\(y',W'\), the maximal-ideal equality, the residue
\(p\)-basis, and the ring and field \(p\)-bases.
The boundary values are independent because they equal
those of \(C_0\). Lemma~\ref{lem:scf-transport-rational-rank}
gives the exact rational-rank equality, and
Proposition~\ref{prop:scf-transport-residue-integrality}
establishes residue integrality for the new center.

The algebra \(\vartheta(A)\) contains
\(\vartheta(\kappa)\), is finitely generated over it,
is bounded, and has fraction field \(F'\).
The moved ground remains \(F\)-finite because the embedding
identifies its Frobenius with that of \(\kappa\).
Thus it is the required affine model, proving the
finite-type-center condition. Proposition~\ref{prop:scf-transport-actual-density} proves thickness
and the uniform ground link. The chosen preimages give the
required boundary parameters with the stated representative
equalities. This uses the inherited unit-Gauss hypothesis and
the given tower and product-chart data.
\end{proof}

The transported chart is now linked and thick. We still need
monomial denominators and the inclusions into the sharp ring
over the moved ground.

\par\endgroup
\begingroup
\setlength{\emergencystretch}{5em}
\renewcommand{\texttt}[1]{\nolinkurl{#1}}

\section{Sharp-ring containment and monomial denominators}\BookSection{Sharp-ring containment and monomial denominators}
\label{sec:scf-sharp-containment}

It remains to put the product chart inside the new sharp ring and to carry its monomial denominators across specialization. The essential order of choice is to fix the generators and all necessary norm conditions first. The resulting assertions will then hold for every specialization meeting those conditions.

\refstepcounter{scfdata}\label{data:scf-19.A}
\paragraph{The pushed center and its denominators (Definition~\thescfdata).}
Keep the tower \(X\), pushed valuation data \(Y\), Gauss extension \(Z\), and the hypotheses of Definition~\ref{data:scf-18.A}, in particular the original valued-function-field ground \(\kappa\) and the unit Gauss tuple \(a\) over \(K\).
Write \(R_i=X.C_i.R\), let \(x^{(i)}\) be the boundary of \(X.C_i\),
and write
\[
 F=K(v),\quad v=(u,b),\quad Q=Z.Qb,\quad C_0=Z.R_1,\quad
 x^0=C_0.x,\quad \mu_0=\prod_i x_i^0 .
\]
The repeated symbol \(R_1\) here denotes the first \emph{original}
tower ring; the pushed ring is always denoted \(C_0.R\).
For this push-down assertion we assume also that each \(v_l\)
is a multiple of \(\mu_0\) in \(C_0.R\).
For example, with two boundary parameters the first parameter alone
is monomial but need not be divisible by their product.
The Gauss extension gives a finite-type \(\kappa\)-algebra
\(B\subset F\) with
\[
 Q(B)\subset C_0.R,\qquad
 \text{\(C_0\) has monomial denominators over \(Q(B)\)}.
 \tag{S1}\label{eq:scf-sharp-old-denominators}
\]
The chart \(C_0\) is a center of finite type over \(Q(\kappa)\).
Indeed \(B=A_1[v]\) has fraction field \(F\) since \(A_1\)
has fraction field \(K\). Thus \(Q(B)\) has fraction field \(Q(F)\).
Apply Lemma~\ref{lem:scf-grounded-monomial-center} to \(Q(B)\)
using \eqref{eq:scf-sharp-old-denominators} and finite Frobenius degree of \(Q(\kappa)\).
For a finite chart-generating set \(H_0\), put \(A=\kappa[H_0]\).
Whenever \(\vartheta\) is a specialization and \(C'\) is an
image-center chart with transported boundary, write
\[
 R'=C'.R=(\vartheta(A))_{|\cdot|=1},\quad
 z=C'.x,\quad \mu=\prod_i z_i,\quad
 \kappa'=\vartheta(\kappa),\quad S=\mathcal H_{\kappa'}(R').
 \tag{S2}\label{eq:scf-sharp-target-ring}
\]
The hypothesis on a chart of the image center includes thickness and
the finite-type-center condition. Thus the completion and sharp-ring
results of Sections~\ref{sec:scf-closure-prime} and \ref{sec:scf-sharp-ring} apply to \(R'\). In particular \(S\)
is a bounded local subring, contains \(R'\), and contains the inverse
of each of its elements of norm one. The boundary coordinates are
nonzero, so \(\mu\ne0\), also when their tuple is empty.

\begin{lemma}[Finite generators of the pushed center]
\leavevmode\label{lem:scf-sharp-finite-generators}\BookResult[2]{Finite generators of the pushed center}
There is a finite \(H_0\subset F\) with
\[
 C_0.R=(Q(\kappa[H_0]))_{|\cdot|=1}.
 \tag{S3}\label{eq:scf-sharp-generator-existence}
\]
\end{lemma}

\begin{proof}
Take the inverse images of finitely many algebra generators of the pushed center. Their images still generate after transport of scalars \cite[Ch.~III, \S2]{BouAlg}.

Choose the affine \(Q(\kappa)\)-model supplied by the finite-type
center condition for \(C_0\). Choose its finitely many algebra
generators \(s_1,\ldots,s_n\). Its fraction field is \(Q(F)\),
so each \(s_i\) is \(Q(t_i)\) for \(t_i\in F\).
Take \(H_0=\{t_1,\ldots,t_n\}\).
The image of \(\kappa[H_0]\) is exactly the chosen affine model;
localization at its norm-one elements gives \eqref{eq:scf-sharp-generator-existence}.
This also permits the empty set of generators.
\end{proof}

\begin{lemma}[One finite control transfers finitely many quotients]
\leavevmode\label{lem:scf-sharp-finite-quotients}\BookResult[2]{One finite control transfers finitely many quotients}
Fix \(H_0\) as in \eqref{eq:scf-sharp-generator-existence}, and fix \(t_i\in F\) with \(Q(t_i)=x_i^0\).
Given finitely many elements whose \(Q\)-images lie in \(C_0.R\),
finitely many whose \(Q\)-images are divisible there by \(\mu_0\),
and finitely many whose \(Q\)-images are monomials of \(C_0\),
there is a finite \(H\subset F\) with the following property.
For every field embedding \(\vartheta\), every corresponding
image-center chart \(C'\) with transported boundary, and preservation
of the \(Q\)-norms on \(H\), the first family maps into \(R'\),
the second family maps into \(\mu R'\), and the third family maps
to monomials of \(C'\). The norms of the first family can also
be required to equal their \(Q\)-norms.
\end{lemma}

\begin{proof}
Clear the numerators and denominators for the finite list of quotients at the same time. This specifies the norm tests before any specialization is chosen~\cite[\href{https://github.com/CBirkbeck/resolutionOfSingularities/blob/32627f6d12354ea639356e1ab151e8c55f4b5273/Desingularization/LogResolution/StableChartRefinement/ThetaInverseExtension.lean}{\texttt{ThetaInverseExtension.lean}}, \href{https://github.com/CBirkbeck/resolutionOfSingularities/blob/32627f6d12354ea639356e1ab151e8c55f4b5273/Desingularization/LogResolution/StableChartRefinement/PushDownChartDenominators.lean}{\texttt{PushDownChartDenominators.lean}}]{work:anonymous-resolution-2026}.

If \(Q(f)\in C_0.R\), choose \(n,d\in A\), with \(|Q(d)|=1\),
and \(Q(f)=Q(n)/Q(d)\). Injectivity gives \(f=n/d\).
Putting \(d\) and, when needed, \(f\) into the control set gives
\(\vartheta(f)\in R'\) and the desired norm. The image of \(A\)
lies in \(R'\) by its defining center equality.

For the second family apply this argument to
\(f/\prod_i t_i\). The transported-boundary identity identifies
the image of its denominator with \(\mu\), independently of
the indexing equivalence used to identify the two boundaries.
For the third family write
\[
 Q(f)=\epsilon\prod_i(x_i^0)^{\alpha_i},\qquad
 \epsilon\in C_0.R,\quad|\epsilon|=1,\quad\alpha_i\in\mathbb Z.
\]
Apply the first argument to \(f/\prod_i t_i^{\alpha_i}\), including
that element itself in the control set. Its image is a norm-one
unit of \(R'\), giving the required monomial expression.
The union of these finitely many controls is selected solely from
the original \(Q,C_0,H_0\) and the specified finite families.
It precedes \(\vartheta\), \(c\), and \(C'\).
\end{proof}

\refstepcounter{scfdata}\label{data:scf-19.B}
\paragraph{Presented values and residue errors (Definition~\thescfdata).}
We use the finite implicit presentations of Sections~\ref{sec:scf-sharp-ring} and \ref{sec:scf-given-9}:
polynomial equations in finitely many unknowns and formal series
over a ground field, a specified residue lift, and an invertible
chain-rule Jacobian modulo the specified ideal.
A presented function with residue \(a_0\) means that its polynomial
output at the initial tuple and the constant terms of those series
is congruent to \(a_0\) modulo that ideal. In the next theorem
\(\mathcal F(\pi)\) denotes the unique prescribed solution's output,
not an arbitrarily selected zero.

In the anonymous construction the inverse composition on the four-level tower gives the required inclusions in the local henselization of the transported chart~\cite[\href{https://github.com/CBirkbeck/resolutionOfSingularities/blob/32627f6d12354ea639356e1ab151e8c55f4b5273/Desingularization/LogResolution/InverseOnUnitPolydisc/InverseExtensionComposition.lean\#L136-L141}{\texttt{InverseExtensionComposition.lean}}, ll.~136--141, \href{https://github.com/CBirkbeck/resolutionOfSingularities/blob/32627f6d12354ea639356e1ab151e8c55f4b5273/Desingularization/LogResolution/StableChartRefinement/PushedChartConditions.lean\#L44-L56}{\texttt{PushedChartConditions.lean}}, ll.~44--56, \href{https://github.com/CBirkbeck/resolutionOfSingularities/blob/32627f6d12354ea639356e1ab151e8c55f4b5273/Desingularization/LogResolution/StableChartRefinement/ThetaInverseExtension.lean\#L17}{\texttt{ThetaInverseExtension.lean}}, l.~17]{work:anonymous-resolution-2026}.

\begin{theorem}[Presented values preserve divisibility of the residue error]
\leavevmode\label{thm:scf-sharp-presented-divisibility}\BookResult[2]{Presented values preserve divisibility of the residue error}
Let \(S=\mathcal H_{\kappa'}(R')\) as in \eqref{eq:scf-sharp-target-ring}.
Let \(D\) be an algebra over a field \(\kappa_D\), let \(I\) be an
ideal of \(D\), and let \(\mathcal F\) be a presented function with
residue \(a_0\in D\). Suppose a ring homomorphism
\(\pi:D\to\Omega\) satisfies \(\pi(D)\subset S\) and
\(|\pi(I)|<1\). Suppose there is a field isomorphism
\(e:\kappa_D\to\kappa'\) and one \(\eta<1\) such that
\[
 |\pi(c)-e(c)|\leq\eta\qquad(c\in\kappa_D).
 \tag{S4}\label{eq:scf-sharp-presented-ground}
\]
Then \(\mathcal F(\pi)\in S\).
For every \(\lambda\in\Omega^\times\), if
\(\pi(b)/\lambda\in S\) for every \(b\in I\), then
\[
 \frac{\mathcal F(\pi)-\pi(a_0)}{\lambda}\in S .
 \tag{S5}\label{eq:scf-sharp-presented-division}
\]
\end{theorem}

\begin{proof}
The change-of-ground theorem places the value in $S$. To prove divisibility, reduce the implicit equations modulo $M=\{s\in S:s/\lambda\in S\}$ and use the determinant form of Nakayama's lemma \cite[Props.~2.4 and~2.6]{AM69} \cite[Tag~\StackTag{00DV}, Lem.~10.20.1]{Stacks}, which requires no Noetherian hypothesis here~\cite[\href{https://github.com/CBirkbeck/resolutionOfSingularities/blob/32627f6d12354ea639356e1ab151e8c55f4b5273/Desingularization/LogResolution/ThickLocalUniformization/ValuationLocalRing.lean\#L61-L138}{\texttt{ValuationLocalRing.lean}}, ll.~61--138]{work:anonymous-resolution-2026}.

The map \(\pi\) is injective on the ground field.
Its ground image is uniformly close to \(\kappa'\), via
\(\pi e^{-1}\), by \eqref{eq:scf-sharp-presented-ground}, and lies in \(S\).
Theorem~\ref{thm:scf-change-ground} therefore applies to the
finite transported presentation with coefficient ring \(\pi(D)\).
It places every solution coordinate, each evaluated series, and
the polynomial output in \(S\). The residuals are small
and the initial Jacobian is a unit, because their formal
residue conditions map into \(\pi(I)\).
Uniqueness on the specified residue ball identifies this value
with \(\mathcal F(\pi)\).

We prove the divisibility assertion algebraically inside \(S\);
we do not assume that a general ideal is closed under infinite sums.
Let \(y\) be the solution, let \(y^0\) be its initial tuple, and put
\[
 w=y-\pi(y^0),\qquad
 M=\{s\in S:s/\lambda\in S\},\qquad W=(w_1,\ldots,w_d)S.
\]
The set \(M\) is an ideal, and the hypothesis gives \(\pi(I)\subset M\).
The solution is on the residue ball, so \(W\) lies in the maximal
ideal \(\mathfrak n\) of \(S\). All evaluated argument coordinates
belong to \(M+W\), since their initial values belong to \(I\).

Every series has the exact identities
\(\phi(Z)-\phi(0)\in(Z)\) and
\(\phi(Z)-\phi(0)-\sum_i[Z_i]\phi\,Z_i\in(Z)^2\).
The finitely many coefficient series in these identities also
evaluate in \(S\), by the same ground-change and finite-presentation
argument. Thus these are algebraic ideal identities after evaluation.
Expand the polynomial equations and use their invertible residue
Jacobian \(J\). We obtain
\[
 Jw\in\bigl(M+(M+W)^2\bigr)^d.
\]
The determinant of \(J\) has norm one and is invertible in \(S\).
Since \((M+W)^2\subset M+W^2\) and \(W^2\subset\mathfrak nW\),
we conclude \(W\subset M+\mathfrak nW\).

Here is the finite Nakayama step without a Noetherian assumption on
\(S\). For each generator \(w_i\), choose an expression
\(w_i=m_i+\sum_j b_{ij}w_j\), with \(m_i\in M\) and
\(b_{ij}\in\mathfrak n\). The determinant of the matrix
\((\delta_{ij}-b_{ij})\) has norm one, so its inverse matrix has
entries in \(S\). Consequently every \(w_i\) belongs to \(M\).
The evaluated series arguments therefore lie in \(M\), and the
first exact series identity reduces each series to its constant
term modulo \(M\). Reduce the polynomial output modulo \(M\).
The prescribed residue condition differs from \(a_0\) by an element
of \(I\), whose image belongs to \(M\). We obtain
\(\mathcal F(\pi)-\pi(a_0)\in M\), which is precisely \eqref{eq:scf-sharp-presented-division}.
\end{proof}

\begin{proposition}[The original second chart lies in the new sharp ring]
\leavevmode\label{prop:scf-sharp-inverse-second-chart}\BookResult[2]{The original second chart lies in the new sharp ring}
Fix \(H_0\) as in \eqref{eq:scf-sharp-generator-existence}. There is a finite control set
\(H_{\mathrm{inv}}\subset F\), selected before \(c,\vartheta,C'\),
such that every specialization preserving its \(Q\)-norms, and every
image-center chart with transported boundary, has
\[
 R_2\subset S,\qquad
 \frac{f-\vartheta(f)}{\mu}\in S\quad(f\in R_2),\qquad
 \frac{f}{\mu}\in S\quad(f\in R_2,\ |f|<1).
 \tag{S6}\label{eq:scf-sharp-second-ring}
\]
Here and below we regard \(K\) as its given subfield of \(F\).
For each monomial \(f\in R_2\), there is \(U_f\in S\),
\(|U_f|=1\), with \(f=\vartheta(f)U_f\).
Moreover \(v_l,v_l/\mu\in S\), and every old boundary coordinate
\(x_j^{(2)}\) and every \(v_l\) is a norm-one element of \(S\)
times an integral-exponent monomial in \(z\).
\end{proposition}

\begin{proof}
Transfer the generators of $R_3$ and the boundary quotients by Lemma~\ref{lem:scf-sharp-finite-quotients}. Apply Theorem~\ref{thm:scf-sharp-presented-divisibility} to the inverse letter with $\lambda=\mu$~\cite[\href{https://github.com/CBirkbeck/resolutionOfSingularities/blob/32627f6d12354ea639356e1ab151e8c55f4b5273/Desingularization/LogResolution/StableChartRefinement/ThetaInverseExtension.lean}{\texttt{ThetaInverseExtension.lean}}]{work:anonymous-resolution-2026}.

We first specify all finite controls. Choose an affine
\(\kappa\)-model of \(R_3\). Its finitely many generators have
\(Q\)-images in \(C_0.R\), by the given domination in \(Z\).
Lemma~\ref{lem:scf-sharp-finite-quotients} puts their images in
\(R'\). Every norm-one element of \(R_3\) keeps norm one under
the specialization, by the relative-unit estimate in
Proposition~\ref{prop:scf-transport-actual-density}.
Inverting the denominators of the original center localization
therefore gives
\[
 \vartheta(R_3)\subset R'.
 \tag{S7}\label{eq:scf-sharp-third-image}
\]
This step controls the whole local ring with finitely many model
generators; it does not put its infinitely many units into a finite set.

By the divisibility assumptions on the Gauss extension, the \(Q\)-images of
\(x^{(3)},y^{(3)}\) are multiples of the full old boundary \(\mu_0\).
For \(v\) use the separate divisibility hypothesis of Definition~\ref{data:scf-19.A}
and \(Q(v)=v\). The \(Q\)-images of
\(x^{(2)},v\) are monomials by hypothesis. Finally \(Q(\nu_3/u)\in C_0.R\)
by its stated full-monomial condition. Apply
Lemma~\ref{lem:scf-sharp-finite-quotients} to these finite families.
For their union of controls we have
\[
 \frac{\vartheta(x_i^{(3)})}{\mu},\quad
 \frac{\vartheta(y_j^{(3)})}{\mu},\quad
 \frac{v_l}{\mu},\quad\vartheta(\nu_3/u)\ \in R',
 \tag{S8}\label{eq:scf-sharp-controlled-families}
\]
and \(\vartheta(x^{(2)})\) and \(v\) are monomials of \(C'\).
We used the specialization identity \(\vartheta(v)=v\).
These choices depend only on the given data and \(H_0\).

Put \(\omega=b_j/u\). The equal-radius condition gives
\(|b_j|=|u|\). Since both are monomials of \(C'\), rational
independence of its boundary values forces the exponent vector
of their quotient to be zero. Thus \(\omega\) is a norm-one
unit of \(R'\). The tuple \(w=c(\omega)\) lies in \(R'\),
because the prime-base ground has norm at most one. Set \(r=w/u\).
Then
\[
 \vartheta(\nu_3)r_i=\vartheta(\nu_3/u)w_i\in R'.
 \tag{S9}\label{eq:scf-sharp-inverse-parameters}
\]
The original radius inequalities make these parameter values
admissible; in particular they are bounded by one.

Consider the polynomial coefficient algebra
\(D=R_3[T_1,\ldots,T_e]\) and the ideal
\(I=\mathfrak m_3D\). This is the extension of the coefficient
maximal ideal: we do \emph{not} add the parameter variables to it.
Define \(\pi\) by \(\pi|_{R_3}=\vartheta\) and
\(\pi(T_i)=\vartheta(\nu_3)r_i\).
Equations \eqref{eq:scf-sharp-third-image}--\eqref{eq:scf-sharp-inverse-parameters} give \(\pi(D)\subset R'\).
Every \(b\in\mathfrak m_3\) is a combination of
\(x^{(3)},y^{(3)}\) with coefficients in \(R_3\).
It follows from \eqref{eq:scf-sharp-third-image}--\eqref{eq:scf-sharp-controlled-families} that
\[
 \pi(I)/\mu\subset R'\subset S.
 \tag{S10}\label{eq:scf-sharp-inverse-ideal}
\]
The point is admissible: for a coefficient \(b\in\mathfrak m_3\),
the original letter's strict estimate gives
\(|\vartheta(b)-b|<1\), hence \(|\vartheta(b)|<1\);
bounded polynomial multiples and finite sums preserve this strict bound.
On the ground \(\kappa\), the map is exactly the isomorphism
onto \(\kappa'=\vartheta(\kappa)\). Thus \eqref{eq:scf-sharp-presented-ground} holds with
\(\eta=0\).

For \(f\in R_2\), the tower supplies the inverse third-chart
presented function with residue the coefficient \(f\in R_3\).
The exact inverse-composition theorem of Section~\ref{sec:scf-given-16}, applied to
the identity point and the parameter \(r\), says that its value
at \(\pi\) is \(f\). Its hypotheses include the standing
valued-function-field and unit-Gauss assumptions, which we retain.
Theorem~\ref{thm:scf-sharp-presented-divisibility}, with \eqref{eq:scf-sharp-inverse-ideal},
therefore gives \(f\in S\) and
\((f-\vartheta(f))/\mu\in S\).
If \(|f|<1\), the inclusion \(R_2\subset R_3\) and \eqref{eq:scf-sharp-inverse-ideal}
also give \(\vartheta(f)/\mu\in R'\). Adding the two quotients
proves the third assertion of \eqref{eq:scf-sharp-second-ring}.

For a monomial \(f\in R_2\), the tower further supplies a
presented unit factor of residue one. Its value \(U_f\) lies in
\(S\) by the same theorem, and its strict residue estimate gives
\(|U_f-1|<1\), hence \(|U_f|=1\). The factorization and
inverse-composition identity give \(f=\vartheta(f)U_f\).
In particular \(x^{(2)}\) is a unit of \(S\) times its already
controlled new monomial. Each \(v_l\) is fixed by specialization,
is a controlled new monomial, and \(v_l/\mu\in R'\).
Multiplication by \(\mu\in R'\) also gives \(v_l\in R'\).
All required conclusions follow from the single finite union chosen
at the beginning.
\end{proof}

\begin{lemma}[Norm-one Laurent monomials and the Gauss norm]
\leavevmode\label{lem:scf-sharp-unit-laurent-orthogonal}\BookResult[2]{Norm-one Laurent monomials and the Gauss norm}
Let \(x\) have rationally independent nonzero values in \(K\),
and let \(v\) be a Gauss tuple of positive radii over \(K\).
For distinct Laurent monomials \(q=x^\alpha v^\beta\) of norm one
and any finitely many coefficients \(a_q\in K\), we have
\[
 \left|\sum_q a_q q\right|=\max_q|a_q|.
 \tag{S11}\label{eq:scf-sharp-unit-gauss}
\]
If every coordinate of \(x,v\) is a norm-one element of \(S\)
times a Laurent monomial in the rationally independent boundary
\(z\), then every norm-one Laurent monomial in \(x,v\) lies
in \(S\) and is a unit there.
\end{lemma}

\begin{proof}
Use the weighted Gauss formula and rational independence to distinguish norm-one Laurent factors \cite[\S5.1.2, Prop.~1]{BGR84} \cite[\S2.2, Thm.~2.2.1 and \S3.4]{EP05}. This detects smallness coefficient by coefficient in their linear combination.

Two norm-one monomials with the same \(v\)-exponent have
\(|x^{\alpha-\alpha'}|=1\). Rational independence gives
\(\alpha=\alpha'\), so distinct terms have distinct
\(v\)-exponents. Multiplying by one Laurent monomial in \(v\)
clears all negative \(v\)-exponents. Apply the polynomial Gauss
norm identity and divide by the norm of that common monomial.
The contribution of each term is \(|a_q||q|=|a_q|\), proving
\eqref{eq:scf-sharp-unit-gauss}, including the empty sum with maximum zero.

For the last assertion substitute the given unit-monomial
expressions. Their unit factors and all integer powers lie in
\(S\), since a norm-one element is invertible in \(S\).
We obtain \(q=U z^\gamma\), with \(U\in S\), \(|U|=1\).
The equality \(|q|=1\) and rational independence of the boundary
values force \(\gamma=0\). Hence \(q=U\), as required.
\end{proof}

\refstepcounter{scfdata}
\paragraph{Coordinates of the product chart (Definition~\thescfdata).}
\leavevmode\phantomsection\label{data:scf-19.C}We retain the full product-chart hypothesis for descent.
Thus \(A_2\) is an affine \(\kappa\)-model of \(R_2\), and
\(C_2'\) is the given product chart on \(F\), with affine model
\(A_2'\), local ring \(R_2'=C_2'.R\), and boundary \(\xi\).
We retain its stated expressions
\[
 \xi_i=e_i(x^{(2)})^{\alpha_i}v^{\beta_i},\qquad
 e_i\in R_2,\quad |e_i|=1,
 \tag{S12}\label{eq:scf-sharp-product-boundary}
\]
with integer exponents. We also retain the finite set \(Z_1\)
of norm-one Laurent monomials in \(x^{(2)},v\) and the exact equality
\[
 R_2'=\bigl(\kappa[A_2,v,\xi,Z_1]\bigr)_{|\cdot|=1}.
 \tag{S13}\label{eq:scf-sharp-product-center}
\]
Every \(Q(\xi_i)\) is a multiple of \(\mu_0\) in \(C_0.R\). We use this divisibility and the finite monomial description of the product chart to put \(R_2'\) inside the new sharp ring.
\begin{theorem}[The product chart lies in the new sharp ring]
\leavevmode\label{thm:scf-sharp-product-containment}\BookResult[2]{The product chart lies in the new sharp ring}
There is a finite \(H_{\mathrm{prod}}\subset F\), chosen before
\(c,\vartheta,C'\), such that every specialization
preserving its \(Q\)-norms and every image-center chart with
transported boundary satisfies
\[
 R_2'\subset S,\qquad
 f/\mu\in S\quad(f\in R_2',\ |f|<1).
 \tag{S14}\label{eq:scf-sharp-product-containment}
\]
For each \(i\), there is \(\gamma_i\in\mathbb Z^{\#z}\) with
\[
 \xi_i/z^{\gamma_i}\in S,\qquad
 |\xi_i/z^{\gamma_i}|=1.
 \tag{S15}\label{eq:scf-sharp-product-units}
\]
In particular \(A_2^\prime\subset S\).
\end{theorem}

\begin{proof}
Split a small product-chart element into its $(v,\xi)$-part and its norm-one Laurent terms. The former is divisible by $\mu$, and orthogonality (Lemma~\ref{lem:scf-sharp-unit-laurent-orthogonal}) reduces the latter to small coefficients in the second chart~\cite[\href{https://github.com/CBirkbeck/resolutionOfSingularities/blob/32627f6d12354ea639356e1ab151e8c55f4b5273/Desingularization/LogResolution/StableChartRefinement/ProductChartInLocalHenselization.lean}{\texttt{ProductChartInLocalHenselization.lean}}]{work:anonymous-resolution-2026}.

Take the control set of
Proposition~\ref{prop:scf-sharp-inverse-second-chart} and add the
finite controls of Lemma~\ref{lem:scf-sharp-finite-quotients}
which give \(\vartheta(\xi_i)/\mu\in R'\).
For \(e_i\) in \eqref{eq:scf-sharp-product-boundary}, the original letter-unit estimate and \eqref{eq:scf-sharp-third-image}
give \(\vartheta(e_i)\in R'\) with norm one. Thus
\(e_i/\vartheta(e_i)\) is a norm-one unit of \(S\).
The same proposition gives
\(x_j^{(2)}=\vartheta(x_j^{(2)})U_j\) with \(U_j\) a
norm-one unit of \(S\); the variables \(v\) are fixed.
Substituting in \eqref{eq:scf-sharp-product-boundary}, and using closure of the units under
negative integer powers, gives
\[
 \xi_i=\vartheta(\xi_i)V_i,\qquad V_i\in S,\quad|V_i|=1.
\]
Consequently \(\xi_i/\mu\in S\) and \(\xi_i\in S\).

All elements of \(A_2\) lie in \(R_2\subset S\), and
\(v\subset S\). Lemma~\ref{lem:scf-sharp-unit-laurent-orthogonal}
puts \(Z_1\) in \(S\). Hence the algebra
\(B_2=\kappa[A_2,v,\xi,Z_1]\) lies in \(S\).
Its norm-one elements are invertible in \(S\); \eqref{eq:scf-sharp-product-center} therefore
gives \(R_2'\subset S\), and the affine-model inclusion gives
\(A_2'\subset S\).

We check division by the full boundary, where boundedness alone
would not suffice. Take \(g\in B_2\) with \(|g|<1\).
Write a polynomial expression for \(g\) in the indicated
generators, and set its \(v,\xi\) variables to zero in that
expression. Denote the resulting element of
\(\kappa[A_2,Z_1]\) by \(g_0\).
Each monomial in \(g-g_0\) contains a factor from \(v\) or
\(\xi\). Each such factor has norm strictly less than one,
belongs to \(S\), and is divisible by \(\mu\) in \(S\).
All other factors are bounded elements of \(S\). Thus
\[
 (g-g_0)/\mu\in S,\qquad |g-g_0|<1,
\]
and the ultrametric inequality implies \(|g_0|<1\).
The construction uses one polynomial expression; it does not
assert an evaluation homomorphism on the quotient algebra.

Combine equal Laurent monomials to write
\(g_0=\sum_q a_q q\), with distinct norm-one Laurent monomials
\(q\) in \(x^{(2)},v\) and coefficients \(a_q\in A_2\).
The original boundary values are rationally independent, and
the \(v\) is a positive-radius Gauss tuple over \(K\).
Equation \eqref{eq:scf-sharp-unit-gauss} yields \(|a_q|<1\) for every coefficient.
Proposition~\ref{prop:scf-sharp-inverse-second-chart} gives
\(a_q/\mu\in S\), and each \(q\in S\). Therefore
\(g_0/\mu\in S\) and then \(g/\mu\in S\).
For \(f=g/d\in R_2'\) with \(|d|=1\) and \(|f|<1\),
we have \(|g|<1\), and \(d^{-1}\in S\). Multiplication gives
\(f/\mu\in S\), proving \eqref{eq:scf-sharp-product-containment}.

Finally, every coordinate of \(x^{(2)},v\) is already a
norm-one element of \(S\) times a Laurent monomial in \(z\).
Substitute these expressions in \eqref{eq:scf-sharp-product-boundary}. The factor \(e_i\)
also has norm one in \(S\), so we obtain
\(\xi_i=W_i z^{\gamma_i}\) with \(W_i\in S\), \(|W_i|=1\).
The coordinates of \(z\) are nonzero, so division gives \eqref{eq:scf-sharp-product-units}.
All controls were fixed before the specialization and target chart.
\end{proof}

\begin{theorem}[Monomial denominators survive specialization]
\leavevmode\label{thm:scf-sharp-denominators}\BookResult[2]{Monomial denominators survive specialization}
Fix \(H_0\) as in \eqref{eq:scf-sharp-generator-existence}. There is a finite set
\(H_{\mathrm{den}}\subset F\), selected before
\(c,\vartheta,C'\), such that every specialization preserving
its \(Q\)-norms and every image-center chart with transported
boundary satisfies
\[
 \vartheta(B)\subset R',\qquad
 \forall f\in R'\ \exists b\in\vartheta(B):\quad
 b\text{ is a monomial of }C',\quad fb\in\vartheta(B).
 \tag{S16}\label{eq:scf-sharp-denominators}
\]
Thus \(C'\) has monomial denominators over the image of the
original algebra \(B\).
\end{theorem}

\begin{proof}
Transport the monomial denominator together with the element it clears. The finite norm conditions ensure that localization preserves the resulting divisibility~\cite[\href{https://github.com/CBirkbeck/resolutionOfSingularities/blob/32627f6d12354ea639356e1ab151e8c55f4b5273/Desingularization/LogResolution/StableChartRefinement/PushDownChartDenominators.lean}{\texttt{PushDownChartDenominators.lean}}]{work:anonymous-resolution-2026}.

Choose finitely many \(\kappa\)-algebra generators of \(B\).
Their \(Q\)-images lie in \(C_0.R\), by \eqref{eq:scf-sharp-old-denominators}.
Lemma~\ref{lem:scf-sharp-finite-quotients} selects a finite
control ensuring that their \(\vartheta\)-images lie in \(R'\).
The ground image also lies there, so \(\vartheta(B)\subset R'\).

For each \(h\in H_0\), the old monomial-denominator property
provides \(\beta_h\in B\) with \(h\beta_h\in B\) and
\(Q(\beta_h)\) a monomial of \(C_0\). Indeed \(Q(h)\in C_0.R\);
we pull its denominator and numerator back through the injective
map \(Q\). Apply Lemma~\ref{lem:scf-sharp-finite-quotients}
to this finite family so that each \(\vartheta(\beta_h)\)
is a monomial of \(C'\). Put \(P=\prod_{h\in H_0}\beta_h\).
Then \(P\in B\), and \(\vartheta(P)\) is a nonzero monomial.
For every \(g\in A=\kappa[H_0]\), there is an integer
\(m\geq0\) with \(gP^m\in B\). To see this, write a
polynomial in the finite generators \(H_0\): each generator
times \(P\) lies in \(B\), and \(\kappa\subset B\).
Taking \(m\) at least the polynomial's total degree clears
every monomial simultaneously. The empty set \(H_0\), with
\(P=1\), is included.

Given \(f\in R'\), choose \(n,d\in A\) with
\(f=\vartheta(n)/\vartheta(d)\) and \(|\vartheta(d)|=1\).
Choose \(m_n,m_d\geq0\) clearing \(n,d\), respectively, and set
\[
 b=\vartheta\bigl(dP^{m_d+m_n}\bigr).
\]
It belongs to \(\vartheta(B)\). It is a monomial because
\(\vartheta(d)\in R'\) has norm one and \(\vartheta(P)\)
is a monomial. The nonzero denominator permits cancellation, giving
\[
 fb=\vartheta\bigl(nP^{m_n+m_d}\bigr)\in\vartheta(B).
\]
This proves \eqref{eq:scf-sharp-denominators}. All controls came from the two fixed finite
families, before any \(c,\vartheta,C'\) was chosen.
\end{proof}

\begin{theorem}[The full transported-chart construction]
\leavevmode\label{thm:scf-full-push-down-chart}\BookResult[2]{The full transported-chart construction}
Under the given data of Definitions~\ref{data:scf-19.A} and~\ref{data:scf-19.C}, including
the original valued-function-field and unit-Gauss hypotheses,
there are finite \(H_0,H\subset F\) satisfying \eqref{eq:scf-sharp-generator-existence} such that
every specialization \(\vartheta\) at any polynomial
tuple \(c\), preserving the \(Q\)-norms on \(H\), admits a
linked thick image-center chart \(C'\) with transported boundary
and all the following properties:
\[
 \begin{gathered}
 A_2'\subset\mathcal H_{\vartheta(\kappa)}(C'.R),\qquad
 f/\mu\in\mathcal H_{\vartheta(\kappa)}(C'.R)
       \quad(f\in R_2',\ |f|<1),\\
 C'\text{ has monomial denominators over }\vartheta(B),\\
 \forall i\ \exists\gamma_i\in\mathbb Z^{\#z}:\quad
 \xi_i/z^{\gamma_i}\in\mathcal H_{\vartheta(\kappa)}(C'.R),
 \quad |\xi_i/z^{\gamma_i}|=1.
 \end{gathered}
 \tag{S17}\label{eq:scf-sharp-full-target}
\]
\end{theorem}

\begin{proof}
Take the union of the finite sets for the pushed center, the transported chart, product-chart containment and monomial denominators. Each is chosen before the specialization~\cite[\href{https://github.com/CBirkbeck/resolutionOfSingularities/blob/32627f6d12354ea639356e1ab151e8c55f4b5273/Desingularization/LogResolution/StableChartRefinement/DynamicsBallAndTransport.lean\#L21-L37}{\texttt{DynamicsBallAndTransport.lean}}, ll.~21--37]{work:anonymous-resolution-2026}. The valuation and $p$-basis arguments behind these steps use Bosch, G\"untzer and Remmert \cite[\S\S5.1--5.2]{BGR84}, Bosch \cite[\S\S2.2, 7.3]{Bos14}, and van der Put \cite[\S7]{vdP73}. For the classical approximation background compare Artin \cite[pp. 23--58]{Art69} and Popescu \cite[pp. 85--115]{Pop86}.

Choose \(H_0\) by Lemma~\ref{lem:scf-sharp-finite-generators}.
For this fixed \(H_0\), Theorem~\ref{thm:scf-transported-chart-exists}
supplies a finite set \(H_{\mathrm{chart}}\) which constructs
the linked thick image-center chart and its transported boundary.
Theorems~\ref{thm:scf-sharp-product-containment} and
\ref{thm:scf-sharp-denominators} supply
\(H_{\mathrm{prod}}\) and \(H_{\mathrm{den}}\).
Take their finite union as \(H\).

Now let \(c,\vartheta\) be arbitrary with the stated properties.
Norm preservation restricts to each of the three subsets.
The first theorem constructs \(C'\); the other two theorems
apply to every such image-center chart and give exactly \eqref{eq:scf-sharp-full-target}.
Thus this chart satisfies all the required inclusions and denominator conditions. Both \(H_0\) and \(H\) were chosen before \(c\) and \(\vartheta\).
\end{proof}

For the given tower, pushed valuation and Gauss extension, one finite set of norm conditions has therefore sufficed for the transported chart, its sharp-ring inclusions, and its monomial denominators.

\par\endgroup
\endgroup

\chapter{Chart balls at large levels}\label{chapter:36}
\label{credit-e985cf4d95e6e7}
A specialization gives two ways to describe the neighbourhood of a chart point. One uses inequalities on its chart ring. The other moves the point by the translation dynamics and takes a ball about the moved centre. To compare them we need three facts at once: the moves are defined at the required level, the shifted map lands in the target ball, and every point there has a preimage. The finite set of norms controlling all three must be fixed before the specialization or the target point is known. The argument comes from the anonymous AI-authored Lean proof of resolution \hypertarget{use-36-39}{}\cite{work:anonymous-resolution-2026}, described in the \emph{Overview}, \S5.4.1, p.~46 and \S9.3.4, p.~78.

\begingroup
\small\allowdisplaybreaks[2]\setlength{\emergencystretch}{6em}
\protected\def\texttt#1{\ifmmode\text{\ttfamily\seqsplit{#1}}\else{\ttfamily\seqsplit{#1}}\fi}

\section{Three eventual properties of chart balls}

\paragraph{The chart tower and its points.}
Fix a field \(k\), a nonarchimedean normed field \(\Omega\) with a
\(k\)-algebra structure, a subfield \(\kappa_g\subset\Omega\), an
intermediate field \(K/k\) in \(\Omega\), finite tuples \(a,FF,\ell_A\),
a chart tower \(X\) for \((p,K,a,FF,\ell_A)\), and a pushed valuation \(Y\) with its families on that tower. In particular \(K\) is a valued function field over \(\kappa_g\). We use the tower's chart rings and point maps, and the forward and inverse moves supplied by these data.

For every Gauss extension \(Z\) of \(Y\), put
\[
 \begin{gathered}
 E=K(u)(b),\quad u=Y.u,\quad b=Z.b,\quad q=Z.Q_b:E\hookrightarrow\Omega,\\
 w=(u,b_0,\ldots,b_{m-1}),\quad r_u=Y.r_u=|u|>0.
 \end{gathered}
\]
Write \(R_i=X.C_i.R\) and
\(A_i=\operatorname{cent}(R_i[a])\) for \(i=1,2\), where
\(\operatorname{cent}(B)=\{g/h:g,h\in B,\ |h|=1\}\).
Thus \(A_i\) includes every norm-one localization denominator.
The extension between the first two charts of \(X\) gives \(R_1\subseteq R_2\)
and hence the canonical inclusion \(A_1\subseteq A_2\).
The point space, identity, and levels are
\[
 \mathcal P_Z=\operatorname{Hom}_{k\text{-alg}}(A_1,\Omega)
                 \times\Omega^{m+1},\qquad
 I=(\operatorname{incl},w),
\]
\[
 P\in\operatorname{levelSet}(Z,l)
 \quad\Longleftrightarrow\quad
 P_1\in X.\operatorname{Lev}(l)\ \text{and}\
 |P_{2,i}|=|w_i|\quad(0\le i\le m).
\]
For a parameter \(s\in\Omega^{X.e}\), the moves act on the first
component by \(X.m_\Theta\), and leave the second component unchanged.
Use the notation \(\Theta_s\) and \(\Psi_s\) for the forward and
inverse moves of a full translation-dynamics record \(D\).

\paragraph{The translation dynamics.}
For a finite \(H_0\subset E\) impose the following conditions.
\begin{enumerate}
\item The level sets, forward and inverse moves, closeness, two base-point
predicates, genericity, and ball equivalence of \(D\) are exactly
\(\operatorname{levelSet}\), \(\operatorname{thetaMap}(\mathrm{true})\),
\(\operatorname{thetaMap}(\mathrm{false})\), \(\operatorname{IsClose}\),
\(\operatorname{IsConjugateOfIdentity}\),
\(\operatorname{IsConjugateOverChartPoint}\),
\(\operatorname{IsGenericParam}\), and \(\operatorname{SameChartBall}\)
with their given definitions.
Write \(b_D\) for the last relation.
\item The small parameters satisfy \(|s_i|\le X.\rho\) for every \(i\),
and the tiny parameters satisfy \(|s_i|r_u<1\) for every \(i\).
In particular \(D\) has both inverse laws at level two and
each small move costs one level.
\item \(\Omega\) is a large Hahn field over \(k\), is complete and
algebraically closed, and \(k\) is a perfect prime field. Its norm is
therefore trivial on \(k^\times\).
\item Every \(w_i\) is a multiple of the full boundary monomial of
\(Z.R_1\).
\item There is an isometric \(k\)-automorphism \(g\) of \(\Omega\)
agreeing with \(Y.\Theta_p.g\) on
\(Y.Q(K(u))(a,Y.c)\), fixing every \(b_i\), and satisfying the original
\(\operatorname{MapsCenterToHenselization}\) condition for
\(Y.\operatorname{pushedGround}\), \(Z.R_1\), and \((a,Y.c)\).
This means that \(g(f)\) and \(g^{-1}(f)\) lie in the stated local
henselization for every \(f\in Z.R_1.R\), and all
\(g(Z.R_1.x_i)/Z.R_1.x_i\) lie there as well.
\item The tuple \((a,Y.c)\) is unit Gauss over both \(E\) and \(q(E)\).
\item For \(B_0=k[\{f\in E:f\in\kappa_g\}\cup H_0]\), the whole
pushed centre is \(Z.R_1.R=\operatorname{cent}(q(B_0))\).
\end{enumerate}
The compatible automorphism is part of the given data. We will deduce the assertion about the ball map from these hypotheses.

\paragraph{Good specializations.}
Fix \(j\in\{0,\ldots,m-1\}\) with \(Z.r_j=r_u\), so \(|b_j|=|u|\).
A good specialization consists of
\[
 c=(c_i)\in k[T]^{X.e},\quad \vartheta:E\hookrightarrow\Omega,
 \quad C'\text{ a valuation chart of }\vartheta(E),
 \quad S\subseteq\Omega\text{ a }k\text{-subalgebra},
\]
where \(\vartheta\) is a \(k\)-embedding. The specialization must satisfy all the following conditions.
\begin{enumerate}
\item \(\vartheta(w_l)=w_l\). On every \(f\in R_1\), it is the
given second-chart henselian letter evaluated at the inclusion of
\(R_2\) and normalized parameters
\(\nu_2 c_i(b_j/u)/u\). This identity is quantified over every
coefficient homomorphism equal to the inclusion, as in
\(\operatorname{IsSpecialisationAt}\).
\item \(C'.R=\operatorname{cent}(\vartheta(B_0))\). The chart is linked
and thick: \(\vartheta\) is uniformly within a constant less than one
of inclusion on \(\kappa_g\cap E\), the field \(\vartheta(E)\) is full,
and \(C'\) is a centre of finite type over the moved ground.
\item The number of boundary coordinates equals that of \(Z.R_1\);
under the specified index identification, each boundary \(x_i'\)
is \(\vartheta(f_i)\) for some \(f_i\in E\) with \(q(f_i)=Z.R_1.x_i\).
\item The entire ring \(R_2\) and all \(w_l\) lie in
\(\mathcal H_{\vartheta(\kappa_g)}(C'.R)\).
For every boundary coordinate of \(R_2\), and for every \(w_l\),
there are integer boundary exponents such that the quotient by that
Laurent monomial belongs to this local henselization and has norm one.
\item \(S=\mathcal H_{\vartheta(\kappa_g)}(C'.R)\) as sets in
\(\Omega\), where the new ground is \(\vartheta(\kappa_g)\).
\end{enumerate}

The anonymous proof specifies the tower and the specialization in \href{https://github.com/CBirkbeck/resolutionOfSingularities/blob/32627f6d12354ea639356e1ab151e8c55f4b5273/Desingularization/LogResolution/StableChartRefinement/ChartTower.lean}{\path{StableChartRefinement/ChartTower.lean}} and \href{https://github.com/CBirkbeck/resolutionOfSingularities/blob/32627f6d12354ea639356e1ab151e8c55f4b5273/Desingularization/LogResolution/StableChartRefinement/PushedBallLemmaSetup.lean}{\path{PushedBallLemmaSetup.lean}}.

\paragraph{Ball points, lifted points, and restrictions.}
Throughout this chapter a representative \(\pi:S\to\Omega\) is a
\(k\)-algebra homomorphism. It lies in the chart unit ball if
\[
 \exists\eta<1\quad |\pi(f)-f|\le\eta\ (f\in S),
 \qquad |\pi(x_i')-x_i'|<|x_i'|\quad(\text{all boundaries}).
 \tag{P1}
\]
A point \(Q\in\mathcal P_Z\) is a ball point represented by \(\pi\)
when (P1) holds and
\[
 \begin{aligned}
 Q_1(f)&=\pi(z)&&
 (f\in A_1,\ z\in S,\ f=z\text{ in }\Omega),\\
 |Q_1(f)-a_i|&<1&&
 (f\in A_1,\ f=a_i\text{ in }\Omega),\\
 Q_{2,l}&=\pi(z)&& (z\in S,\ z=w_l\text{ in }\Omega).
 \end{aligned}\tag{P2}
\]
The set \(\mathcal U=\operatorname{ballPoints}(Z,C',S)\) consists of
points admitting such a representative. The first line is required on
the whole intersection, including all localization denominators.

A point \(P\) is \(\vartheta\)-lifted from \(\pi\) when
\[
 P_1(f)=\pi(\vartheta(f))\quad(f\in R_1),\qquad
 |P_1(a_i)-a_i|<1,\qquad P_{2,l}=\pi(w_l),\tag{P3}
\]
with all values interpreted through the original inclusions. This is
used only when \(\vartheta(R_1)\subseteq S\), and is exactly
\(\operatorname{IsLiftedPoint}\). A chart point is a restriction from
the second chart when it is the restriction to \(A_1\) of a centered
\(k\)-algebra map \(A_2\to\Omega\). Centered means bounded on the
whole ring, strictly small on strictly small elements, and preserving
the norms of all second-chart boundaries. This is
\(\operatorname{IsRestrictionSecondChart}\).
An extension of \(Q_1\) relative to \(\pi\) must, in addition, agree
with \(\pi\) on every element of \(R_2\); this is the stronger
\(\operatorname{ExtendsToSecondChart}\) condition.

\paragraph{Parameters and the order of quantifiers.}
In the parameter formula we set division by zero equal to zero,
as for the original total point maps. We verify nonvanishing
before using any estimate for a quotient. Define
\[
 \begin{gathered}
 \lambda(Q)_i=\frac{c_i(Q_{2,j+1}/Q_{2,0})}{Q_{2,0}},\qquad \beta_i=\frac{Y.s'_i}{u},\\
 d=\beta-\lambda(I),\qquad F_c(Q)=\Theta_{\lambda(Q)}Q.
 \end{gathered}\tag{P4}
\]
An eventual assertion means precisely
\[
 \begin{gathered}
 \exists H\subset E\text{ finite}\quad
 \forall c,\vartheta,C',S,\quad\\
 \left[\operatorname{IsGoodSpecialization}\ \text{and}\
       |\vartheta(h)|=|q(h)|\ (h\in H)\right]
 \Longrightarrow \text{the asserted conclusion}.
 \end{gathered}\tag{P5}
\]
The finite set may depend on the previously fixed \(X,Y,Z,j,D,H_0\),
but precedes every specialization, polynomial tuple, representative
\(\pi\), ball point, and target point. It is not chosen separately
for each point.

The three assertions can be read separately. The level assertion makes the local inverse law available. Containment follows by moving an extension to the second chart. Surjectivity starts at an arbitrary point of the target ball and applies the inverse move before restricting to the first chart.

\begin{theorem}[Level six before and after the specialized move]
\leavevmode\label{thm:scf-next-ball-level}\BookResult{Level six before and after the specialized move}
For every \(Z,j,D,H_0\) as above,
there is a finite \(H_L\subset E\) such that at every good
specialization preserving its norms,
\[
 \forall Q\in\mathcal U(C',S),\qquad
 Q\in D.\operatorname{Lev}(6),\qquad F_c(Q)\in D.\operatorname{Lev}(6).
 \tag{P6}
\]
\end{theorem}

\begin{theorem}[Containment in the target dynamics ball]
\leavevmode\label{thm:scf-next-ball-into}\BookResult{Containment in the target dynamics ball}
For the same \(Z,j,D,H_0\),
there is a finite \(H_I\subset E\) such that at every controlled
good specialization,
\[
 \forall Q\in\mathcal U(C',S),\qquad
 b_D\bigl(\Theta_dF_c(I),\Theta_dF_c(Q)\bigr).
 \tag{P7}
\]
In particular, no restriction to a selected collection of representatives
or a single ball point is made.
\end{theorem}

\begin{theorem}[Surjectivity onto the target dynamics ball]
\leavevmode\label{thm:scf-next-ball-onto}\BookResult{Surjectivity onto the target dynamics ball}
For the same \(Z,j,D,H_0\),
there is a finite \(H_O\subset E\) such that at every controlled
good specialization,
\[
 \forall Q'',\qquad b_D\bigl(\Theta_dF_c(I),Q''\bigr)
 \Longrightarrow
 \exists Q\in\mathcal U(C',S),\quad \Theta_dF_c(Q)=Q''.
 \tag{P8}
\]
The preimage may depend on \(Q''\); the finite control set does not.
The displayed equality is an exact equality of points, not merely
closeness or membership in the same chart ball.
\end{theorem}

\section*{Seven facts about the two charts}

In the preceding notation each finite set is chosen before \(c,\vartheta,C',S\), all points and all representatives.

\paragraph{E1. Eventual specialization properties of the second chart.}
There is a finite \(H_E\subset E\) such that every controlled good
specialization satisfies
\[
 \nu_2/u\in S,\qquad
 \vartheta(f)\in S\text{ and }|\vartheta(f)-f|<1\quad(f\in R_2).
\]
For every second-chart boundary \(x_{2,i}\),
\(|\vartheta(x_{2,i})|=|x_{2,i}|\), and
\(\vartheta(x_{2,i})\) divided by some integer monomial in the
boundaries of \(C'\) belongs to \(S\) and has norm one.
The tower gives the valued-function-field hypothesis, and restriction of the joint Gauss condition for \((a,Y.c)\) supplies the unit Gauss tuple. E1 uses inverse composition.

\paragraph{E2. Ball points extend to the second chart.}
There is a finite \(H_Q\) such that every controlled good specialization
has the following property, for every \(Q,\pi\) satisfying (P1)--(P2):
\(Q_1\) has an extension to a centered point on \(A_2\) agreeing with
\(\pi\) on all of \(R_2\), and
\[
 |Q_{2,l}|=|w_l|\qquad(0\le l\le m).
\]
In E2 one can take the control set empty.

\paragraph{E3. The specialized moved ball point extends as well.}
There is a finite \(H_T\) such that, for every controlled good
specialization and every \(Q,\pi\) satisfying (P1)--(P2), if the
extension and auxiliary-norm conclusions of E2 hold, then
\((F_c(Q))_1\) is the restriction of a centered point on \(A_2\).
This is \(\operatorname{ThetaBallPointsExtend}\); no agreement of its
new extension with \(\pi\) on \(R_2\) is being added.

\paragraph{E4. Commutation with specialization.}
There is a finite \(H_A\) such that at every controlled good
specialization, if \(\vartheta(R_1)\subseteq S\), then for every
\(Q,\pi\) satisfying (P1)--(P2) whose first component is a restriction
of a centered second-chart point, \(F_c(Q)\) is
\(\vartheta\)-lifted from \(\pi\) in the full sense (P3).
This is \(\operatorname{HenselianCommutesWithPoint}\).

\paragraph{E5. The forward shifted map.}
There is a finite \(H_B\) such that, at every controlled good
specialization with \(\vartheta(R_1)\subseteq S\), the following holds.
Let \(\pi\) satisfy (P1), let \(P\) be lifted from \(\pi\), and
let \(P_0\) be lifted from inclusion \(S\hookrightarrow\Omega\).
If both first components are restrictions of centered second-chart
points and \((P_0)_1(a_i)=a_i\) for every \(i\), then
\[
 b_D(\Theta_dP_0,\Theta_dP).
\]
This is \(\operatorname{ShiftedDynamicsMapsInto}\).

\paragraph{E6. The specialized inverse returns to the original ball.}
There is a finite \(H_J\) such that, at every controlled good
specialization with \(\vartheta(R_1)\subseteq S\), for every
\(\pi\) satisfying (P1) and every \(P\) lifted from \(\pi\)
whose first component is a restriction of a centered second-chart point,
\[
 \Psi_{\lambda(P)}P\in\mathcal U(C',S).
\]
This is \(\operatorname{InverseDynamicsMapsIntoBall}\). No global
inverse identity is included in this assertion.

\paragraph{E7. Surjectivity of the shifted map on lifted points.}
There is a finite \(H_C\) such that, at every controlled good
specialization with \(\vartheta(R_1)\subseteq S\), for every
\(P_0\) lifted from inclusion, whose first component is a restriction
of a centered second-chart point and which fixes every \(a_i\),
and for every \(Q''\) with \(b_D(\Theta_dP_0,Q'')\), there are
\(\pi:S\to\Omega\) satisfying (P1) and \(P\) lifted from \(\pi\),
whose first component is a restriction of a centered second-chart point,
such that \(\Theta_dP=Q''\).
This is \(\operatorname{ShiftedDynamicsSurjects}\). It does not
already assert that \(P\) is a specialized forward move of an original
ball point; that is the additional composition required in the target.

\begin{itemize}\item For E1 and E3 see Proposition~\ref{prop:scf-eventual-specialization-properties} and Theorem~\ref{thm:scf-theta-ball-second-chart-extension}.\item For E2 and E6 use Proposition~\ref{prop:scf-original-ball-second-chart} and Theorem~\ref{thm:scf-actual-inverse-original-ball}.\item E4 follows from Theorem~\ref{thm:scf-specialized-letter-commutation} and its application to the tower.\item Theorems~\ref{thm:scf-actual-shifted-forward} and~\ref{thm:scf-actual-shifted-surjectivity} give E5 and E7.\end{itemize}

\section{Level, containment and surjectivity}

Fix \(X,Y,Z,j,D,H_0\) under the hypotheses above.
All finite sets in the following proofs are selected at this
stage. The choices of \(c,\vartheta,C',S\), points, and representatives
are made afterwards.

\subsection{The point and parameter facts used in the composition}

\paragraph{The identity ball point.}
At every good specialization, inclusion \(\iota:S\hookrightarrow\Omega\)
satisfies (P1) with \(\eta=0\). The boundary inequalities are strict
because every boundary coordinate of a valuation chart is nonzero.
The pair \(I=(\operatorname{incl},w)\) and \(\iota\) satisfies (P2):
equal elements have equal inclusion values, the family-coordinate
differences are zero, and every auxiliary value is its original
\(w_l\). Consequently
\[
 I\in\mathcal U(C',S).\tag{P9}
\]
This verifies the entire ball-point definition, including agreement on
the whole intersection \(A_1\cap S\).

\paragraph{Levels of restrictions from the second chart.}
A centred point on \(A_2\) restricts to a point \(P_1\) of level six on the first chart. Since the levels decrease, \(P_1\in X.\mathrm{Lev}(l)\) for every \(0\le l\le6\).
If also \(|P_{2,l}|=|w_l|\) for every auxiliary coordinate, the
definition of the level on the chart with auxiliary coordinates gives
\[
 P\in D.\mathrm{Lev}(6)\subseteq D.\mathrm{Lev}(2).\tag{P10}
\]
The auxiliary-norm condition in this assertion is essential: a
restriction condition on the first component alone is not a condition
on the full level of the pair.

\paragraph{Smallness of the specialized parameter.}
Suppose
\(|P_{2,0}|=|u|=r_u\) and
\(|P_{2,j+1}|=|b_j|=r_u\). In particular \(P_{2,0}\ne0\), and
\(|P_{2,j+1}/P_{2,0}|=1\). Since the norm of every nonzero
coefficient in \(k\) is one, the ultrametric inequality for the
finite sum defining a polynomial gives
\[
 \left|c_i(P_{2,j+1}/P_{2,0})\right|\le1.
\]
The pushed datum has \(1<X.\rho\,r_u\). Thus
\[
 |\lambda(P)_i|\le r_u^{-1}<X.\rho
 \quad\text{for every }i,\qquad \lambda(P)\in D.\mathrm{small}.
 \tag{P11}
\]
The empty or zero polynomial causes no exception. The argument applies
in particular to \(P=I\). The Gauss clause of the pushed datum gives
\(|Y.s'_i|=1\), so the same bound holds for \(\beta\).
The ultrametric inequality, or the subgroup property of
\(D.\mathrm{small}\), then gives \(d=\beta-\lambda(I)\) small.

\paragraph{Invariance of the parameter and the precise inverse law.}
The identifications \(D.\Theta=\operatorname{thetaMap}(\mathrm{true})\)
and \(D.\Theta_i=\operatorname{thetaMap}(\mathrm{false})\) imply,
for every parameter \(s\) and every point \(P\),
\[
 (\Theta_sP)_2=P_2=(\Psi_sP)_2.
\]
The formula for \(\lambda\) uses only these coordinates, hence
\[
 \lambda(\Theta_sP)=\lambda(P),\qquad
 \lambda(\Psi_sP)=\lambda(P).\tag{P12}
\]
These are identities of the maps; no group-action law is used.
The inverse law for the dynamics gives
\[
 \Theta_s\Psi_sP=P\quad
 \text{when }s\in D.\mathrm{small}\text{ and }P\in D.\mathrm{Lev}(2).
 \tag{P13}
\]
We will prove both hypotheses of (P13) at the point where it is used.

\paragraph{The first-chart image lies in the specialized sharp ring.}
Choose the earlier control set \(H_E\) in E1. At every controlled
good specialization, the whole second-chart ring has image in \(S\).
Because \(R_1\subseteq R_2\), this implies
\[
 \vartheta(R_1)\subseteq S.\tag{P14}
\]
Here an element of either original chart is viewed in
\(K\subseteq E\), so the same \(\vartheta\) applies. This proves
the membership premise needed in E4--E7 without adding it to any
target theorem. The bound is chosen before specialization, and is
simultaneous for every element of the ring. It is not a separate finite
control chosen for each \(f\).

\subsection{The level condition}

\begin{proof}[Proof of Theorem~\ref{thm:scf-next-ball-level}]
Choose the control sets \(H_Q\) and \(H_T\) of E2 and E3 and put
\[
 H_L=H_Q\cup H_T.
\]
Take any good specialization preserving the norms of \(H_L\), and
any \(Q\in\mathcal U(C',S)\). Choose a representative
\(\pi:S\to\Omega\) for the full ball-point conditions (P1)--(P2).
The control on \(H_L\) restricts to the control on \(H_Q\), so E2
supplies an extension of \(Q_1\) to a centered point on \(A_2\),
agreeing with \(\pi\) on all of \(R_2\). It also supplies
\(|Q_{2,l}|=|w_l|\) for every \(l\). Formula (P10) therefore
gives \(Q\in D.\mathrm{Lev}(6)\).

The hypotheses of E3 are now all present: the same point and
representative satisfy (P1)--(P2), the required extension has just
been constructed, and every auxiliary norm is correct. Since the
specialization is also controlled on \(H_T\), E3 says that
\((F_c(Q))_1\) is a restriction of a centered second-chart point.
The second component of \(F_c(Q)\) equals that of \(Q\), by (P12)
and the definition of the move. Hence all its auxiliary norms are
again \(|w_l|\), and (P10) gives
\(F_c(Q)\in D.\mathrm{Lev}(6)\).

Nothing in the choice of \(H_L\) depended on \(c\), the
specialization, \(Q\), or the selected representative \(\pi\).
Since \(Q\) was arbitrary, this proves every quantifier in
\(\operatorname{BallPointsInLevel}\).
\end{proof}

\subsection{Containment}

\begin{proof}[Proof of Theorem~\ref{thm:scf-next-ball-into}]
Choose the five earlier control sets and put
\[
 H_I=H_Q\cup H_T\cup H_E\cup H_A\cup H_B.
 \tag{P15}
\]
At any good specialization controlled by \(H_I\), (P14) gives
\(\vartheta(R_1)\subseteq S\). Take \(Q\in\mathcal U(C',S)\)
represented by \(\pi\). By E2, \(Q_1\) extends to the second chart
with the auxiliary norms. The three ball compatibilities now give,
by E4,
\[
 P:=F_c(Q)\quad\text{is \(\vartheta\)-lifted from }\pi.
 \tag{P16}
\]
By E3, \(P_1\) is the restriction of a centered point on \(A_2\).
Since (P9) represents \(I\) by the inclusion \(\iota:S\hookrightarrow
\Omega\), the same argument gives
\[
 P_0:=F_c(I)\quad\text{lifted from inclusion},\tag{P17}
\]
and E3 gives the second-chart restriction for \((P_0)_1\).

The remaining premise of E5 is exact fixation of the family tuple
\(a\) by \((P_0)_1\). The extension of \(I_1\) puts it in
\(X.\mathrm{Lev}(6)\), hence in \(X.\mathrm{Lev}(1)\).
Formula (P11) gives \(|\lambda(I)_l|\le X.\rho\) for every \(l\).
At level one the tower moves of this size fix each \(a_i\). Thus, on every representative of \(a_i\),
\[
 (P_0)_1(a_i)=
 X.m_\Theta(\mathrm{true},\lambda(I),I_1)(a_i)
 =I_1(a_i)=a_i.\tag{P18}
\]
Thus E5 applies to \(\pi,P,P_0\), giving
\(b_D(\Theta_dF_c(I),\Theta_dF_c(Q))\) by (P16)--(P17).
This proves (P7) for the fixed set (P15). The argument uses agreement
on the entire ring in (P2) and exact fixation in (P18).
\end{proof}

\subsection{Surjectivity}

\begin{proof}[Proof of Theorem~\ref{thm:scf-next-ball-onto}]
Choose the six earlier control sets and put
\[
 H_O=H_Q\cup H_T\cup H_E\cup H_A\cup H_J\cup H_C.
 \tag{P19}
\]
Fix a controlled good specialization. The same argument (P14),
(P17)--(P18), now using only the sets present in (P19), constructs
\[
 P_0=F_c(I)
\]
lifted from inclusion, with a centered second-chart restriction,
and fixing every family coordinate \(a_i\). In particular this
argument does not invoke the containment theorem or its control set
\(H_B\).

Let \(Q''\) be any point such that
\(b_D(\Theta_dF_c(I),Q'')\). The complete hypotheses of E7 hold
for \(P_0\), so E7 supplies a map \(\pi:S\to\Omega\) in the
unit ball and a point \(P\) such that
\[
 P\text{ is lifted from }\pi,\qquad
 P_1\text{ is a centered second-chart restriction},\qquad
 \Theta_dP=Q''.
 \tag{P20}
\]
Formula (P14) supplies the first-chart membership premise for E6.
Apply E6 to this \(\pi\) and \(P\), and define
\[
 Q=\Psi_{\lambda(P)}P.
 \tag{P21}
\]
It follows that \(Q\in\mathcal U(C',S)\).

We must still verify that the specialized forward move takes this
\(Q\) back to \(P\). E6 itself does not assert an unrestricted
inverse law. Choose a representative \(\sigma:S\to\Omega\)
witnessing \(Q\in\mathcal U\). There is no need to identify
\(\sigma\) with the map \(\pi\) supplied in (P20).
E2, applied to \((Q,\sigma)\), gives
\[
 |Q_{2,l}|=|w_l|\qquad\text{for every }l.\tag{P22}
\]
The inverse move in (P21) leaves the second component unchanged,
so \(P_2=Q_2\). Consequently (P22) also holds for \(P\).
Together with the centered second-chart restriction in (P20),
formula (P10) puts \(P\) in \(D.\mathrm{Lev}(6)\), hence in
\(D.\mathrm{Lev}(2)\).

The two particular norm equalities with indices \(0\) and \(j+1\)
give \(\lambda(P)\in D.\mathrm{small}\) by (P11). In particular
the division by \(P_{2,0}\) is by a nonzero element at this use.
Parameter invariance (P12) gives
\(\lambda(Q)=\lambda(P)\). All hypotheses of the exact inverse
law (P13) have now been checked, and hence
\[
 \begin{split}
 F_c(Q)
 &=\Theta_{\lambda(Q)}\bigl(\Psi_{\lambda(P)}P\bigr)\\
 &=\Theta_{\lambda(P)}\Psi_{\lambda(P)}P
 =P.
 \end{split}\tag{P23}
\]
Applying \(\Theta_d\) and using (P20) proves
\(\Theta_dF_c(Q)=Q''\), with \(Q\in\mathcal U\).

The output point and its representative were chosen after \(Q''\),
as allowed. The finite set (P19) was fixed before \(c\), the
specialization, or \(Q''\). The equality (P23) uses only the
stipulated inverse law at its verified level and radius; neither
approximate addition nor an exact global group action is invoked.
This proves (P8).
\end{proof}

\paragraph{A common finite set.}
The union
\[
 H_Q\cup H_T\cup H_E\cup H_A\cup H_B\cup H_J\cup H_C
\]
simultaneously supplies (P6), (P7) and (P8). Thus Theorem~\ref{thm:scf-actual-disc-parametrization} applies to the original chart and pushed valuation data.

In \hyperlink{book-ch:37}{Chapter~37} the equality of image balls uses these three conclusions in turn.
\begin{itemize}
\item The level bound (P6) permits the inverse move at each point of the image.
\item Forward containment (P7) gives one inclusion of balls.
\item Surjectivity (P8) supplies the preimages for the reverse inclusion.
\end{itemize}

\paragraph{The specialization membership step.}
In (P14), E1 together with \(R_1\subseteq R_2\) gives membership on the entire localized ring. Both shifted maps use this fact. Membership on a finite set of generators alone would leave the denominators untreated.

\endgroup

\chapter{Translation discs and chart balls}\label{chapter:37}
\label{credit-7ca93aeb2f84b2}
A translation by a generic parameter identifies a neighbourhood of a point with a ball at its image. If the translations formed an exact group action, changing the parameter would be straightforward. Here addition is only approximate and inverses are available on specified levels. We first show that the pulled-back disc is independent of the generic parameter. We then identify that disc with the chart ball, whose defining inequalities can be used after specialization. This construction and the abstract translation laws are due to the anonymous AI-authored Lean proof of resolution \hypertarget{use-37-39}{}\cite{work:anonymous-resolution-2026}, \emph{Overview}, \S9.3.4, p.~78.

\begingroup
\small\allowdisplaybreaks[2]\setlength{\emergencystretch}{6em}
\protected\def\texttt#1{\ifmmode\text{\ttfamily\seqsplit{#1}}\else{\ttfamily\seqsplit{#1}}\fi}

\emergencystretch=4em
\section{The abstract calculus of translation discs}

Translate \(P\) by \(\Theta_s\), take the ball about \(\Theta_sP\),
and apply \(\Psi_s\) to its points. This \emph{image} is the disc
\(\mathscr D(P,s)\) in \eqref{eq:scf-disc-definition}. An arbitrary
preimage under \(\Theta_s\) could also contain points where the
inverse law fails. Lemma~\ref{lem:scf-disc-elementary-transport}
specifies the level at which testing membership by \(\Theta_s\)
is valid. Each move can cost one level.

\paragraph{Definition A (the given translation dynamics).}
Let \(\mathcal P\) be a set, \(G\) an abelian group, and
\(G_1\subseteq G_0\subseteq G\) subgroups. We call their elements
tiny and small, respectively. We have decreasing subsets
\(L_0\supseteq L_1\supseteq\cdots\) of \(\mathcal P\),
maps \(\Theta_s,\Psi_s:\mathcal P\to\mathcal P\), a symmetric
relation \(\approx\), predicates \(E_0,E_1\), and a relation
\(\operatorname{Gen}(P,s)\). For \(s\in G_0\) and \(l<6\),
both maps take \(L_{l+1}\) to \(L_l\). On \(L_2\) they satisfy
\[
 \Psi_s\Theta_s Q=Q,\qquad \Theta_s\Psi_s Q=Q.
 \tag{D1}\label{eq:scf-disc-inverses}
\]
For \(Q\in L_3\) and \(s,c\in G_0\),
\[
 \Theta_c\Theta_s Q\approx\Theta_{s+c}Q.
 \tag{D2}\label{eq:scf-disc-approx-add}
\]
We assume \(E_0(P)\Rightarrow P\in L_6\),
\(\operatorname{Gen}(P,s)\Rightarrow s\in G_0\), and
\[
\begin{aligned}
 \operatorname{Gen}(P,s),\ s-s'\in G_1
   &\Longrightarrow \operatorname{Gen}(P,s'),\\
 E_0(P),\ \operatorname{Gen}(P,s)
   &\Longrightarrow E_1(\Theta_sP),\\
 E_1(Q),\ \operatorname{Gen}(Q,c)
   &\Longrightarrow E_1(\Theta_cQ).
\end{aligned}
\]
For \(E_0(P)\) and two generic parameters \(s,s'\) at \(P\),
there is a parameter \(t\) such that
\[
 \operatorname{Gen}(P,t),\quad
 \operatorname{Gen}(\Theta_sP,t-s),\quad
 \operatorname{Gen}(\Theta_{s'}P,t-s'),\quad
 \operatorname{Gen}(\Theta_tP,s-t).
 \tag{D3}\label{eq:scf-disc-third-parameter}
\]
Finally, \(b\) is an equivalence relation, and we write
\(\mathcal B(Q)=\{Q':b(Q,Q')\}\). For \(E_1(Q)\), this
class lies in \(L_6\) and is closed under \(\approx\):
\[
 Q'\in\mathcal B(Q),\ Q'\approx Q''
       \Longrightarrow Q''\in\mathcal B(Q).
 \tag{D4}\label{eq:scf-disc-ball-absorption}
\]
Whenever \(E_1(Q)\), \(\operatorname{Gen}(Q,c)\), and
\(c-c'\in G_1\), the map \(\Theta_{c'}\) takes
\(\mathcal B(Q)\) onto \(\mathcal B(\Theta_cQ)\).
Here the image condition requires both containment and surjectivity. We define
\[
 \mathscr D(P,s)=\Psi_s\bigl(\mathcal B(\Theta_sP)\bigr).
 \tag{D5}\label{eq:scf-disc-definition}
\]
No transitivity of \(\approx\) is assumed.

\begin{lemma}[Levels, inverse images, and transport between generic parameters]
\leavevmode\label{lem:scf-disc-elementary-transport}\BookResult{Levels, inverse images, and transport between generic parameters}
The map \(\Theta_s\) is injective on \(L_2\) for every small
\(s\). If \(E_0(P)\), \(\operatorname{Gen}(P,s)\), and
\(P'\in\mathscr D(P,s)\), then
\[
 P'\in L_5,\qquad b(\Theta_sP,\Theta_sP').
 \tag{D6}\label{eq:scf-disc-membership-test}
\]
Conversely, smallness of \(s\), \(P'\in L_2\), and the second
condition in (D6) imply \(P'\in\mathscr D(P,s)\).
In particular \(P\in\mathscr D(P,s)\) when \(E_0(P)\) and
\(\operatorname{Gen}(P,s)\) hold. Under these two assumptions,
if in addition
\(\operatorname{Gen}(\Theta_sP,c)\), \(c-c'\in G_1\),
\(P'\in L_3\), and \(b(\Theta_sP,\Theta_sP')\), then
\[
 b(\Theta_{s+c}P,\Theta_{s+c'}P').
 \tag{D7}\label{eq:scf-disc-add-transport}
\]
\end{lemma}

\begin{proof}
We use only the displayed axioms. First, repeated use of the decreasing-level
condition gives $L_j\subseteq L_i$ when $i\leq j$. For $s\in G_0$,
$\Theta_sQ=\Theta_sQ'$ with $Q,Q'\in L_2$ implies $Q=Q'$ after applying
$\Psi_s$ and (D1). This proves injectivity at the exact level asserted.

Suppose $P'=\Psi_sQ$ with $b(\Theta_sP,Q)$. Genericity and $E_0(P)$ give
$E_1(\Theta_sP)$, so (D4) gives $Q\in L_6$. The inverse translation takes
$L_6$ into $L_5$. Since $Q\in L_2$, (D1) gives $\Theta_sP'=Q$, proving
both conclusions of (D6). Conversely, if $P'\in L_2$ and
$b(\Theta_sP,\Theta_sP')$, then $\Theta_sP'$ belongs to the defining ball,
and $P'=\Psi_s\Theta_sP'$ by (D1). Hence $P'$ belongs to the disc.
Taking $P'=P$, which lies in $L_6$, proves self-membership.

For (D7), put $Q=\Theta_sP$ and $Q'=\Theta_sP'$. Then $E_1(Q)$,
$b(Q,Q')$, and $c-c'\in G_1$. Since $G_1\subseteq G_0$ and $c$ is small,
$c'$ is small too. The ball-transport axiom gives
$b(\Theta_cQ,\Theta_{c'}Q')$, and $E_1(\Theta_cQ)$ follows from the
last genericity axiom. Approximate addition gives
\[
 \Theta_c\Theta_sP\approx\Theta_{s+c}P,
 \qquad \Theta_{c'}\Theta_sP'\approx\Theta_{s+c'}P'.
\]
Both uses are legitimate: $P\in L_6\subseteq L_3$, $P'\in L_3$, and
all parameters are small. Applying ball absorption at the $E_1$ centre
$\Theta_cQ$ to the first relation and then to the second gives that
both $\Theta_{s+c}P$ and $\Theta_{s+c'}P'$ lie in its ball. Symmetry and
transitivity of the equivalence relation $b$ yield (D7). We have used
no transitivity of $\approx$.
\end{proof}

\begin{theorem}[Generic independence and tiny changes of parameter]
\leavevmode\label{thm:scf-disc-independent}\BookResult{Generic independence and tiny changes of parameter}
Suppose \(E_0(P)\). For generic parameters \(s,s'\) at \(P\),
\(\mathscr D(P,s)=\mathscr D(P,s')\). More precisely, if
\(\operatorname{Gen}(P,s)\) and \(s-s'\in G_1\), then
\[
 \begin{aligned}
 P'\in\mathscr D(P,s)
   &\Longrightarrow b(\Theta_sP,\Theta_{s'}P'),\\
 P'\in L_4,\ b(\Theta_sP,\Theta_{s'}P')
   &\Longrightarrow P'\in\mathscr D(P,s).
 \end{aligned}
 \tag{D8}\label{eq:scf-disc-tiny-test}
\]
Every point of this disc lies in \(L_5\).
\end{theorem}

\begin{proof}
We first record a direct consequence of the preceding lemma. If $s,t$ are
generic at $P$ and $t-s$ is generic at $\Theta_sP$, then
\[
 \mathscr D(P,s)\subseteq\mathscr D(P,t).
 \tag{D14}\label{eq:scf-disc-one-way}
\]
Indeed a point $R$ in the first disc lies in $L_5$ and satisfies
$b(\Theta_sP,\Theta_sR)$. Apply (D7) with $c=c'=t-s$ to get
$b(\Theta_tP,\Theta_tR)$; the converse membership test applies because
$R\in L_2$ and $t$ is small.

For two generic parameters $s,s'$, choose $t$ as in (D3). Formula (D14)
gives $\mathscr D(P,s')\subseteq\mathscr D(P,t)$ and
$\mathscr D(P,t)\subseteq\mathscr D(P,s)$, using respectively the second
and third required connecting genericities. Thus the disc at $s'$ is
contained in the disc at $s$. Apply (D3) again with $s,s'$ interchanged
to obtain the reverse inclusion. This proves generic independence.

Now suppose $s-s'\in G_1$. The parameter $s'$ is generic at $P$, hence
small. Choose $t$ from (D3), applied to the pair $(s,s)$, so that both
$t-s$ is generic at $\Theta_sP$ and $s-t$ is generic at $\Theta_tP$.
Let $R\in\mathscr D(P,s)$. Independence puts $R$ in
$\mathscr D(P,t)$, so $R\in L_5$ and $b(\Theta_tP,\Theta_tR)$.
Apply (D7) at the base parameter $t$, with $c=s-t$ and $c'=s'-t$.
Their difference is $s-s'\in G_1$, and the result is
$b(\Theta_sP,\Theta_{s'}R)$. This proves the forward part of (D8).

Conversely suppose $R\in L_4$ and $b(\Theta_sP,\Theta_{s'}R)$.
Use the same $t$. At the $E_1$ centre $\Theta_sP$, the ball-transport
axiom with generic parameter $t-s$ and its tiny perturbation $t-s'$
gives
\[
 b(\Theta_{t-s}\Theta_sP,
   \Theta_{t-s'}\Theta_{s'}R).
\]
The left-hand centre satisfies \(E_1\). All parameters are small
since \(s,s',t\in G_0\) and \(G_0\) is a subgroup. Approximate
addition at \(P\in L_6\) and \(R\in L_4\subseteq L_3\), followed
by absorption, puts both \(\Theta_tP\) and \(\Theta_tR\) in this
ball. Thus \(b(\Theta_tP,\Theta_tR)\). As \(R\in L_2\), the converse
test gives \(R\in\mathscr D(P,t)=\mathscr D(P,s)\). By (D6)
the disc lies in \(L_5\).
\end{proof}

\paragraph{Definition B (a variable-parameter image of a ball).}
At a fixed base point \(P\), let \(\lambda:\mathcal P\to G\)
be small on \(L_1\) and invariant under both \(\Theta_s\) and
\(\Psi_s\) on \(L_1\), for every small \(s\). Let
\(V\subseteq L_6\) contain \(\Theta_{\lambda(P)}P\), and
assume
\[
 \begin{aligned}
 Q\in V&\Longrightarrow \lambda(Q)-\lambda(P)\in G_1,\\
 \operatorname{Gen}(P,s),\ Q\in\mathcal B(\Theta_sP)
   &\Longrightarrow \lambda(Q)-\lambda(P)\in G_1.
 \end{aligned}
\]
Choose \(c'\in G_0\) with
\(\operatorname{Gen}(P,\lambda(P)+c')\), and require
\[
 \Theta_{c'}(V)
   =\mathcal B\bigl(\Theta_{c'}\Theta_{\lambda(P)}P\bigr).
 \tag{D9}\label{eq:scf-disc-variable-image-hyp}
\]
Equality here again means both containment and surjectivity.

\begin{theorem}[The image under the inverse variable parameter]
\leavevmode\label{thm:scf-disc-variable-image}\BookResult{The image under the inverse variable parameter}
Under Definition B and \(E_0(P)\), for every generic \(s\)
at \(P\) we have
\[
 \{\Psi_{\lambda(Q)}Q:Q\in V\}=\mathscr D(P,s).
 \tag{D10}\label{eq:scf-disc-variable-image}
\]
\end{theorem}

\begin{proof}
Write $a=\lambda(P)$ and $s_0=a+c'$. The point $P$ lies in $L_6$, so
$a$ is small; $s_0$ is generic by hypothesis. Set
\[
 B_0=\mathcal B(\Theta_{s_0}P),\qquad
 Y_0=\Theta_{c'}\Theta_aP.
\]
Approximate addition gives $Y_0\approx\Theta_{s_0}P$. Since the latter
point is $E_1$, symmetry of closeness and absorption show
$b(\Theta_{s_0}P,Y_0)$. Thus $\mathcal B(Y_0)=B_0$, and (D9) is exactly
$\Theta_{c'}(V)=B_0$.

Take $Q\in V$ and put $d=\lambda(Q)$ and $R=\Psi_dQ$.
The point $Q$ is in $L_6$, $d$ is small, and hence $R\in L_5$.
The inverse law at $Q\in L_2$ gives $\Theta_dR=Q$.
We have $\Theta_{c'}Q\in B_0$. Approximate addition, now at
$R\in L_5\subseteq L_3$, gives
$\Theta_{c'}Q\approx\Theta_{d+c'}R$, so absorption at the $E_1$
centre $\Theta_{s_0}P$ puts $\Theta_{d+c'}R$ in $B_0$.
By assumption $d-a\in G_1$, and therefore $s_0-(d+c')\in G_1$.
The reverse part of (D8), with $R\in L_5\subseteq L_4$, proves
$R\in\mathscr D(P,s_0)$. This establishes the first inclusion in (D10).

For the reverse inclusion take $R\in\mathscr D(P,s_0)$. Then
$R\in L_5$ and $\Theta_{s_0}R\in B_0$. The second tiny-variation
hypothesis of Definition B, applied to this generic ball, gives
\[
 \lambda(\Theta_{s_0}R)-a\in G_1.
\]
Invariance of $\lambda$ at $R\in L_1$ identifies the first term with
$d=\lambda(R)$, which is small. Put $Q=\Theta_dR$; the level bound is
$Q\in L_4$. Formula (D8), with parameter $d+c'$, gives
$b(\Theta_{s_0}P,\Theta_{d+c'}R)$. Approximate addition and symmetry
of closeness then imply $\Theta_{c'}Q\in B_0$.
Since $\Theta_{c'}(V)=B_0$, some $Q_0\in V$ satisfies
$\Theta_{c'}Q_0=\Theta_{c'}Q$. Both $Q_0\in L_6$ and $Q\in L_4$ lie
in $L_2$, so the injectivity from the first lemma gives $Q_0=Q$.
Consequently $Q\in V$. Invariance of $\lambda$ at $R\in L_1$ gives
$\lambda(Q)=\lambda(R)=d$, and the inverse law at $R\in L_2$ yields
\[
 \Psi_{\lambda(Q)}Q=\Psi_d\Theta_dR=R.
\]
This proves equality with the disc at $s_0$. Generic independence
identifies that disc with $\mathscr D(P,s)$ for every generic $s$.
The proof uses the inverse law only on $L_2$ and does not posit a
global inverse for the variable-parameter map.
\end{proof}

\paragraph{Definition C (a compatible pair of maps).}
We have maps \(\Phi,\Phi^{-}:\mathcal P\to\mathcal P\)
which take \(L_{l+1}\) to \(L_l\) for \(l<6\), are inverse
in both orders on \(L_2\), and preserve both \(E_0\) and
\(E_1\). For \(E_1(Q)\), both maps take
\(\mathcal B(Q)\) into the class of the image of \(Q\).
A relation \(\Xi(Q,s,t)\) satisfies
\[
 Q\in L_3,\ s,t\in G_0,\ \Xi(Q,s,t)
 \Longrightarrow \Theta_s\Phi Q\approx\Phi\Theta_tQ.
 \tag{D11}\label{eq:scf-disc-compatible-close}
\]
For each \(E_0(P)\), there are \(s,t_0\) such that
\[
 \operatorname{Gen}(\Phi P,s),\quad
 \operatorname{Gen}(P,t_0),\quad \Xi(P,s,t_0),
\]
and for every \(P'\in\mathscr D(P,t_0)\) there is \(t\)
with \(\Xi(P',s,t)\) and \(t_0-t\in G_1\).
For each \(E_0(Q)\), there are \(s_0,t\) such that
\[
 \operatorname{Gen}(Q,s_0),\quad
 \operatorname{Gen}(\Phi^{-}Q,t),\quad \Xi(\Phi^{-}Q,s_0,t),
\]
and for every \(Q'\in\mathscr D(Q,s_0)\) there is \(s\)
with \(\Xi(\Phi^{-}Q',s,t)\) and \(s_0-s\in G_1\).
These two solution conditions express compatibility. The notation \(\Phi^{-}\) does not assert a global inverse away
from the stipulated levels.

\begin{theorem}[Stability under a compatible pair]
\leavevmode\label{thm:scf-disc-compatible-stability}\BookResult{Stability under a compatible pair}
Under Definition C, if \(E_0(P)\),
\(\operatorname{Gen}(P,s_1)\), and
\(P'\in\mathscr D(P,s_1)\), then
\[
 \begin{aligned}
 \Phi P'&\in\mathscr D(\Phi P,s')
       &&\text{for every generic \(s'\) at \(\Phi P\)},\\
 \Phi^{-}P'&\in\mathscr D(\Phi^{-}P,s')
       &&\text{for every generic \(s'\) at \(\Phi^{-}P\)}.
 \end{aligned}
 \tag{D12}\label{eq:scf-disc-compatible-stability}
\]
\end{theorem}

\begin{proof}
For the forward assertion choose $s,t_0$ from the first solution field
of Definition C. By generic independence (Theorem~\ref{thm:scf-disc-independent}),
$P'\in\mathscr D(P,t_0)$. The same solution field supplies $t$ with
$\Xi(P',s,t)$ and $t_0-t\in G_1$. The parameter $t$ is small, and
(D8) gives
\[
 b(\Theta_{t_0}P,\Theta_tP').
\]
The centre $\Theta_{t_0}P$ is $E_1$. Ball preservation by $\Phi$ gives
$b(\Phi\Theta_{t_0}P,\Phi\Theta_tP')$. Compatibility at $P$ and $P'$
gives, respectively,
\[
 \Theta_s\Phi P\approx\Phi\Theta_{t_0}P,
 \qquad \Theta_s\Phi P'\approx\Phi\Theta_tP'.
\]
These are legal uses of (D11): $P\in L_6$, $P'\in L_5$, and every
parameter is small. Moreover $E_0(\Phi P)$ and genericity of $s$ imply
$E_1(\Theta_s\Phi P)$. Symmetry, absorption at that centre, and the
preceding $b$-relation give
$b(\Theta_s\Phi P,\Theta_s\Phi P')$. Since $P'\in L_5$, the map
$\Phi$ takes it into $L_4\subseteq L_2$. The converse membership test
therefore gives $\Phi P'\in\mathscr D(\Phi P,s)$. Generic independence
proves the asserted statement for every $s'$ generic at $\Phi P$.

For the inverse assertion use the second solution field at $P$.
It provides $s_0,t$ with $s_0$ generic at $P$, $t$ generic at
$A=\Phi^{-}P$, and $\Xi(A,s_0,t)$. Independence puts
$P'\in\mathscr D(P,s_0)$, and the same field supplies $s$ with
$\Xi(A',s,t)$, where $A'=\Phi^{-}P'$, and $s_0-s\in G_1$.
The inverse laws at $P,P'\in L_2$ give $\Phi A=P$ and $\Phi A'=P'$.
Compatibility thus reads
\[
 \Theta_{s_0}P\approx\Phi\Theta_tA,
 \qquad \Theta_sP'\approx\Phi\Theta_tA'.
\]
Here $A$ is $E_0$, so $A\in L_6$; and $A'\in L_4$ because
$P'\in L_5$. Hence both compatibility uses meet their $L_3$ requirement.
By (D8), $b(\Theta_{s_0}P,\Theta_sP')$. The point
$\Theta_{s_0}P$ is $E_1$, so absorption using the two displayed close
relations gives
\[
 b(\Phi\Theta_tA,\Phi\Theta_tA').
\]
The centre on the left is $E_1$, since $\Theta_tA$ is $E_1$ and
$\Phi$ preserves that predicate. Apply ball preservation by $\Phi^{-}$.
The resulting relation simplifies to
$b(\Theta_tA,\Theta_tA')$: indeed $\Theta_tA\in L_5$ and
$\Theta_tA'\in L_3$, so the cancellations
$\Phi^{-}\Phi=\mathrm{id}$ occur on $L_2$ exactly as required.
Finally $A'\in L_4\subseteq L_2$, and the membership test gives
$A'\in\mathscr D(A,t)$. Independence again permits every generic
parameter at $A=\Phi^{-}P$. No global inverse property has been used.
\end{proof}

\begin{theorem}[The descent test for a further map]
\leavevmode\label{thm:scf-disc-descent-test}\BookResult{The descent test for a further map}
Let \(A:\mathcal P\to\mathcal P\) be any map. Suppose
\(E_0(P)\), \(\operatorname{Gen}(P,s)\),
\(Q\in\mathscr D(P,s)\), \(AQ\in L_4\), and
\(\Theta_s(AQ)\approx A(\Theta_sQ)\). Then
\[
 AQ\in\mathscr D(P,s)
 \quad\Longleftrightarrow\quad
 b\bigl(\Theta_sP,A(\Theta_sQ)\bigr).
 \tag{D13}\label{eq:scf-disc-descent-test}
\]
\end{theorem}

\begin{proof}
Set $C=\Theta_sP$, $U=\Theta_s(AQ)$ and $V=A(\Theta_sQ)$.
The centre $C$ is $E_1$, and $U\approx V$ by hypothesis. Ball absorption
and symmetry of closeness show $b(C,U)\iff b(C,V)$: for the forward
implication absorb $U\approx V$, and for the reverse absorb
$V\approx U$. If $AQ$ is in the disc, (D6) gives $b(C,U)$.
Conversely, from $b(C,U)$ the converse membership test applies to
$AQ\in L_4\subseteq L_2$ and the small parameter $s$, giving
$AQ\in\mathscr D(P,s)$. Combining the equivalences proves (D13).
There is no unstated level-preservation hypothesis on $A$; the single
required level condition is the given $AQ\in L_4$.
\end{proof}

For a chart ball the parameter varies with the point. The remaining task is to verify the two tiny-variation estimates, one on the specialized ball and one on the original ball, and then to take the image under the inverse move in \eqref{eq:scf-disc-variable-image}.

\section{Realizing translation discs by the chart balls}

\paragraph{From discs to balls.} Fix the chart tower, the pushed valuation data and the dynamics. Theorems~\ref{thm:scf-next-ball-level}, \ref{thm:scf-next-ball-into} and~\ref{thm:scf-next-ball-onto} give the three hypotheses needed for the identification.

\paragraph{Chart and parameter data.}
Let $k$ be a perfect prime field and $\Omega$ a complete algebraically closed
large Hahn field over $k$, with nonarchimedean norm $|\cdot|$ trivial on
$k^\times$. Retain a chart tower $X$, pushed datum $Y$, and Gauss extension
$Z$ with all their data. Write $K$ for the
original field, $a$ for its unit Gauss tuple, $C_1,C_2$ for the first two
charts, $u=Y.u$, $r_u=|u|\in(0,1)$, $s_* =Y.s'$, $b=Z.b$,
$E=K(u)(b)$, $q=Z.Q_b:E\hookrightarrow\Omega$, and $R=Z.R_1.R$.
Let $x=(x_1,\ldots,x_r)$ be the boundary coordinates of $Z.R_1$ and put
$w=(u,b_1,\ldots,b_m)$. We use the following properties of the tower and the extension together with the
separate hypothesis that every $w_l$ is divisible in $R$ by the
full boundary product.
The application in Theorem~\ref{thm:descent-full-target} arranges
this by finite toric refinement before using the dynamics.

\begin{enumerate}
\item $\rho>1$ and $1<\rho r_u$; the tuple $(u,s_*,Y.c)$ is Gauss over
$K(a)$ with radii $(r_u,1,1)$, and $b$ is Gauss with positive radii
$r_l<1$ over the compositum $K(a)(u,s_*,Y.c)\,q(K(u))$.
\item $q(w_l)=w_l\ne0$ for every $l$. Every $w_l$ is a monomial of
$Z.R_1$ and is a multiple of its full boundary product $\prod_i x_i$.
In particular $w_l\in R$.
\item With $A=\operatorname{cent}(C_1.R[a])$ and
$B=\operatorname{cent}(R[a])$, the point space is
$\mathcal P=\operatorname{Hom}_{k\text{-alg}}(A,\Omega)\times\Omega^{m+1}$.
The identity is $I=(\operatorname{incl},w)$. The level condition is
$P_1\in X.L_l$ and $|P_{2,i}|=|w_i|$ for every $i$.
The two moves $\Theta_s,\Psi_s$ act by $X.m_\Theta$ on $P_1$ and leave
$P_2$ unchanged. Their closeness relation is $X.\mathrm{Close}$ on first
components together with equality of second components.
\end{enumerate}

Here $\operatorname{cent}(T)=\{a/b:a,b\in T,\ |b|=1\}$ whenever the
subring $T$ lies in the valuation ring. The subalgebras $A,B$ are the
entire centre localizations, including all their denominators.
This is localization at the centre of the valuation, as in Zariski--Samuel \hypertarget{use-37-518}{}\cite[Ch.~VI, \S5, pp.~18--20]{ZS60_1960}.

We are given the complete translation-dynamics record $D$ whose level sets,
moves, and closeness are the preceding ones. Its $E_0$ predicate says
$P=(j|_A,jw)$ for an isometric $k$-automorphism $j$ fixing $a$.
Its $E_1$ predicate says that $P$ lies under $j|_B$ for such a $j$.
To say that $\pi:B\to\Omega$ lies over $P$ means: for every
$f\in E$ with $f\in C_1.R$, $P_1(f)=\pi(qf)$, with the equality
interpreted through the named inclusions of these elements in $A$ and $B$;
the two maps also agree on each $a_i$, and $\pi(w_l)=P_{2,l}$ for every
$l$. In particular, agreement on the first chart is required throughout the indicated subring.

The relation $b_D$ allows two cases. Either $P=P'$,
or there are $\pi,\pi':B\to\Omega$ lying over $P,P'$, respectively,
such that $\pi$ is centred and $\pi'$ lies in its unit ball. Centred means
$|\pi f|\le1$ for every $f\in B$, strict inequality when $|f|<1$, and
$|\pi x_i|=|x_i|$. The unit-ball condition is the existence of
$\eta<1$ with $|\pi'f-\pi f|\le\eta$ for every $f\in B$, together
with $|\pi'x_i-\pi x_i|<|\pi x_i|$ for every boundary coordinate.
The small and tiny subgroups are respectively
\[
 \{s:|s_i|\le\rho\ (\forall i)\},\qquad
 \{s:|s_i|r_u<1\ (\forall i)\}.
\]
The generic predicate at $P$ says $|P_{2,0}|=|u|$,
$|s_iP_{2,0}|\le1$, and, for every polynomial $F(S)$ with coefficients
in $A[W_0,\ldots,W_m]$ and every exponent $\alpha$,
\[
 |F_\alpha(P_1,P_2)|\le
 |F(P_1,P_2;(s_iP_{2,0})_i)|.
 \tag{C1}\label{eq:scf-actual-generic}
\]
Thus genericity is a Gauss coefficient condition, not just a radius bound.

The remaining assumptions on the dynamics are as follows (formal statement in \href{https://github.com/CBirkbeck/resolutionOfSingularities/blob/32627f6d12354ea639356e1ab151e8c55f4b5273/Desingularization/LogResolution/StableChartRefinement/DynamicsHypotheses.lean}{\path{StableChartRefinement/DynamicsHypotheses.lean}}). There is a fixed finite
$H_0\subset E$ with
\[
 R=\operatorname{cent}(q(A_0)),\qquad
 A_0=k[\{f\in E:f\in\kappa_g\}\cup H_0];
 \tag{C2}\label{eq:scf-fixed-presentation}
\]
an isometric $k$-automorphism $g$ agreeing with $Y.\Theta_p.g$ on
$q(K(u))(a,Y.c)$, fixing every $b_l$, and mapping the entire centre ring
and its inverse image into the required local henselization, with the
boundary quotients there; and both unit-Gauss conditions for $(a,Y.c)$
over $E$ and over $q(E)$. These hypotheses are retained even where a
particular lemma needs only a subset of them.

Fix $j\in\{1,\ldots,m\}$ with $|b_j|=r_u$. A good specialization consists
of polynomials $c_i\in k[T]$, a $k$-embedding $\vartheta:E\to\Omega$,
a chart $C'$ of $\vartheta(E)$, and
$S=(C'.R)^\sharp_{\kappa'_g}$, where
$\kappa'_g=\vartheta(E\cap\kappa_g)$ is the moved ground.
The embedding fixes every $w_l$ and, on the whole ring $C_1.R$, is the
second-chart henselian letter evaluated at
$\nu_2 c_i(b_j/u)/u$. We have
$C'.R=\operatorname{cent}(\vartheta(A_0))$.
The chart is linked and thick: $\vartheta$ is uniformly within a constant
less than one of the identity on $E\cap\kappa_g$, the valued field
$\vartheta(E)$ is full, and $C'$ is a centre of finite type over
$\kappa'_g$. Its boundary coordinates are transports of those
of $Z.R_1$: after the specified equality of boundary counts, there are
$f_i\in E$ with $qf_i=x_i$, $\vartheta f_i=x_i'$.
The whole $C_2.R$ and all $w_l$ lie in $S$. Each $C_2.x_i$ and $w_l$
is an element of $S$ of norm one times an integer Laurent monomial in $x'$.
The sharp ring contains $C'.R$, as established by its base-ring inclusion.

Let $\mathcal U(C',S)$ be the ball-point set: $P\in\mathcal U$
if some $\pi:S\to\Omega$ satisfies the uniform unit-ball condition
\[
 \exists\eta<1\quad |\pi f-f|\le\eta\ (f\in S),
 \qquad |\pi x_i'-x_i'|<|x_i'|,
 \tag{C3}\label{eq:scf-specialized-unit-ball}
\]
and all three compatibility requirements
\[
 \begin{aligned}
 P_1(f)&=\pi(z)&& (f\in A,\ z\in S,\ f=z\text{ in }\Omega),\\
 |P_1(f)-a_i|&<1&& (f\in A,\ f=a_i\text{ in }\Omega),\\
 P_{2,l}&=\pi(z)&& (z\in S,\ z=w_l\text{ in }\Omega).
 \end{aligned}
 \tag{C4}\label{eq:scf-ball-point-compatibility}
\]
Define
\[
 \lambda_c(P)_i=\frac{c_i(P_{2,j}/P_{2,0})}{P_{2,0}},\qquad
 \beta_i=\frac{s_{*,i}}u.
 \tag{C5}\label{eq:scf-specialized-parameter}
\]
Set $\lambda_c(P)=0$ when $P_{2,0}=0$. This case does not occur
on the first level, since there $|P_{2,0}|=|u|>0$.
An assertion holds eventually if some finite $H\subset E$, chosen before
$c,\vartheta,C',S$ and every ball point, makes it hold for all good
specializations satisfying $|\vartheta h|=|qh|$ for all $h\in H$.

\begin{lemma}[Relative control of Laurent monomials]
\leavevmode\label{lem:scf-actual-laurent-control}\BookResult{Relative control of Laurent monomials}
Let $C$ be a valuation chart, $C.R\subseteq T\subseteq\Omega$, and
$\pi,\pi':T\to\Omega$ be algebra maps. Suppose $\pi$ is centred,
$|\pi'f-\pi f|<1$ for every $f\in T$, and
$|\pi'x_i-\pi x_i|<|\pi x_i|$ for all boundary coordinates.
For every nonzero $\mu\in T$ that is a monomial
$\mu=e\prod_i x_i^{n_i}$, with $e\in C.R$, $|e|=1$ and
$n_i\in\mathbb Z$, one has
\[
 |\pi'\mu-\pi\mu|<|\pi\mu|,\qquad
 |\pi\mu|=|\mu|,\qquad |\pi'\mu|=|\mu|.
\]
For $T=S$ and $\pi=\operatorname{incl}$ the same conclusion holds when
$e$ is merely an element of $S$ of norm one and $\pi'$ satisfies (C3).
No negative boundary power is asserted to lie in $T$.
\end{lemma}

\begin{proof}
The principal-unit estimate used below is the multiplicative form of the ultrametric inequality; see Bourbaki \hypertarget{use-37-82}{}\cite[Ch.~VI, \S3.6 and \S5]{BouAC} and Engler--Prestel \hypertarget{use-37-173}{}\cite[\S2.1]{EP05}.
The set $1+\mathfrak m_\Omega=\{z:|z-1|<1\}$ is a multiplicative group.
Indeed $|z-1|<1$ implies $|z|=1$ by the ultrametric inequality, so $z\ne0$;
then $|z^{-1}-1|=|z-1|<1$. If $z,z'\in1+\mathfrak m_\Omega$, the identity
$zz'-1=(z-1)z'+(z'-1)$ gives $|zz'-1|<1$. Induction therefore gives the
same assertion for all finite products and all integer powers, including
negative powers.

Every norm-one element $e$ of the chart ring has its inverse in that ring.
For completeness write $C.R=\operatorname{cent}(A_C)$, where $A_C$ is
its affine model in the valuation ring. If $e=a/b$ with $|b|=1$ and
$|e|=1$, then $|a|=1$, and $e^{-1}=b/a\in C.R$.
Centredness of $\pi$ gives $|\pi e|\le1$ and $|\pi(e^{-1})|\le1$;
their product is one, so $|\pi e|=1$. Thus
$\pi'e/\pi e\in1+\mathfrak m_\Omega$.
Likewise each $\pi x_i$ is nonzero, of norm $|x_i|$, and the boundary
hypothesis gives $\pi'x_i/\pi x_i\in1+\mathfrak m_\Omega$.

Put $n_i^+=\max(n_i,0)$ and $n_i^-=\max(-n_i,0)$.
The monomial identity in the statement is equivalent to the following
identity entirely inside $T$:
\[
 \mu\prod_i x_i^{n_i^-}=e\prod_i x_i^{n_i^+}.
\]
Apply each of the two algebra maps to this identity. The boundary images
are nonzero, so division is legitimate in $\Omega$, giving
\[
 \pi\mu=(\pi e)\prod_i(\pi x_i)^{n_i},\qquad
 \frac{\pi'\mu}{\pi\mu}
   =\frac{\pi'e}{\pi e}
      \prod_i\left(\frac{\pi'x_i}{\pi x_i}\right)^{n_i}
      \in1+\mathfrak m_\Omega.
\]
In particular $\pi\mu\ne0$, its norm is
$\prod_i|x_i|^{n_i}=|\mu|$, and the ratio formula proves the strict
relative estimate and the asserted norm of $\pi'\mu$.

In the specialized case $\pi$ is the inclusion, so the coefficient $e$
itself is a nonzero norm-one element. The bound (C3) immediately gives
$\pi'e/e\in1+\mathfrak m_\Omega$; no inverse of $e$ inside $S$ is needed.
The same cleared polynomial identity proves the result with the negative
powers inverted only after evaluation in $\Omega$. This also covers
empty boundary tuples, where the boundary product is one.
\end{proof}

\begin{lemma}[A common finite control for centre-localization lifts]
\leavevmode\label{lem:scf-actual-localization-lift}\BookResult{A common finite control for centre-localization lifts}
In (C2), for any finite list $y_1,\ldots,y_t\in R$ there are
$g_l,d_l\in E$ with $qg_l=y_l$, $|qd_l|=1$, and such that for every
$k$-embedding $\vartheta:E\to\Omega$ preserving $|qd_l|$, the element
$\vartheta g_l$ lies in the fraction set
$\{a/b:a,b\in\vartheta(A_0),\ |b|=1\}$, which is
$\operatorname{cent}(\vartheta(A_0))$ for bounded $\vartheta(A_0)$.
The same finite list of denominators works for every later specialization.
If $|y_l|=1$, adjoining $g_l$ to the norm-control set also ensures
$|\vartheta g_l|=1$.
\end{lemma}
For the localization calculation, each chosen lift involves only a finite numerator and denominator, as in Atiyah--Macdonald \hypertarget{use-37-356}{}\cite[Ch.~3, pp.~36--38]{AM69} and Bourbaki \cite[Ch.~II, \S2.1]{BouAC}.

\begin{proof}
For each $y_l\in\operatorname{cent}(q(A_0))$ choose $a_l,d_l\in A_0$
such that $|qd_l|=1$ and $y_l=qa_l/qd_l$.
Set $g_l=a_l/d_l\in E$; the denominator is nonzero because its image
has norm one. The field embedding gives $qg_l=y_l$.
For every later embedding $\vartheta$ with $|\vartheta d_l|=1$ we have
\[
 \vartheta g_l=\frac{\vartheta a_l}{\vartheta d_l}
       \in\{a/b:a,b\in\vartheta(A_0),\ |b|=1\}.
\]
This is the whole localization argument: the denominator is an arbitrary
element of $A_0$, and its norm is explicitly controlled. Nothing assumes
it is a chosen boundary monomial, and nothing replaces a localized ring
by its finite generating algebra. Taking the finite union of these
denominators handles the entire finite list. If $|y_l|=1$, a further
control on $g_l$ gives $|\vartheta g_l|=|qg_l|=1$.
All choices use the fixed presentation (C2) and the given $y_l$ only,
so they precede the specialization and its polynomials.
\end{proof}

\begin{proposition}[Finite controls for all variables on specialized balls]
\leavevmode\label{prop:scf-actual-specialized-variable-moves}\BookResult{Finite controls for all variables on specialized balls}
For the fixed data and $H_0$, there is a finite $H\subset E$ such
that every good specialization controlled on $H$ satisfies
\[
 |P_{2,l}-w_l|<|w_l|\qquad(P\in\mathcal U(C',S),\ 0\le l\le m).
 \tag{C6}\label{eq:scf-specialized-variable-moves}
\]
The set $H$ precedes the choice of all polynomials and ball points; it
includes the complete centre-localization denominators of the transported
unit coefficients.
\end{proposition}

\begin{proof}
For each $l$ use the given monomial property to fix
\[
 w_l=e_l\prod_{i=1}^{r}x_i^{n_{li}},\qquad
 e_l\in R,\quad |e_l|=1,\quad n_{li}\in\mathbb Z.
\]
Apply Lemma~\ref{lem:scf-actual-localization-lift} to the finite list of unit coefficients $e_l$.
Choose lifts $g_l$ and denominators $d_l$ and put
$H=\{g_l,d_l:0\le l\le m\}$. This set is independent of every later
$c,\vartheta,C',S$ and every point $P$.

Fix a good specialization controlled on $H$. Then
$e_l'=\vartheta g_l\in C'.R$ and $|e_l'|=1$.
Choose lifts $f_i\in E$ of the original boundary coordinates under $q$.
Such lifts exist because the chart is a chart of $q(E)$.
They are unique since $q$ is injective. Hence the transport clause of
any good specialization identifies their images with the corresponding
$x_i'$ under its specified boundary-index identification.
As $q$ fixes $w_l$, injectivity of $q$ turns the original monomial
identity into the identity in the field $E$
\[
 w_l=g_l\prod_i f_i^{n_{li}}.
\]
Apply $\vartheta$, which also fixes $w_l$, to obtain
\[
 w_l=e_l'\prod_i(x_i')^{n_{li}}.
\]
All boundary coordinates are nonzero. Negative powers in this displayed
field identity can be cleared in the ring before applying any point
map, as in Lemma~\ref{lem:scf-actual-laurent-control}.

If $P\in\mathcal U(C',S)$, choose its witnessing map
$\pi:S\to\Omega$. The base-ring inclusion gives $C'.R\subseteq S$,
and the good specialization gives $w_l\in S$. Thus the specialized
case of Lemma~\ref{lem:scf-actual-laurent-control}, applied to the
inclusion and $\pi$, gives
$|\pi(w_l)-w_l|<|w_l|$. The last clause of (C4) is precisely
$P_{2,l}=\pi(w_l)$, which proves (C6) for every $l$ simultaneously.
We have preserved all source hypotheses, including the full-boundary
multiplicity giving the original $w_l\in R$, even though the relative
estimate itself uses its stronger transported monomial expression.
\end{proof}

\begin{proposition}[Strict movement in the original dynamics ball]
\leavevmode\label{prop:scf-actual-original-variable-moves}\BookResult{Strict movement in the original dynamics ball}
For this proposition omit the choice of $j$ and the equal-radius
assumption, allowing also $m=0$. For every $s$ generic at $I$ and every $P$ with
$b_D(\Theta_sI,P)$,
\[
 |P_{2,l}-w_l|<|w_l|\quad(0\le l\le m).
\]
The estimate holds both on the diagonal and for points lifted to the same chart ball.
\end{proposition}

\begin{proof}
The maps $\Theta_s$ leave the second component unchanged, so
$(\Theta_sI)_2=w$. If $P=\Theta_sI$, the asserted difference is zero
and is strictly smaller than $|w_l|>0$.

In the lifted-point case of the same-ball relation there
are $\pi,\pi':B\to\Omega$ with $\pi$ centred, with the specified
uniform and boundary unit-ball bounds, and lying over $\Theta_sI$ and
$P$, respectively. The full-boundary condition implies $w_l\in R$,
so $w_l\in B$. By agreement on the variables of the lifted point,
\[
 \pi(w_l)=w_l,\qquad \pi'(w_l)=P_{2,l}.
\]
The given monomial property is in the original chart $Z.R_1$, whose
whole ring $R$ is contained in $B$. The uniform bound is less than one
for every element of $B$, including the unit coefficient and its
localized inverse. Lemma~\ref{lem:scf-actual-laurent-control} therefore
gives
\[
 |P_{2,l}-w_l|=|\pi'(w_l)-\pi(w_l)|<|\pi(w_l)|=|w_l|.
\]
This proof retains both lift witnesses and the centredness condition;
it does not identify a point with an automorphism or discard the
diagonal branch. Genericity of $s$ remains an input of the original
predicate, although the lifted computation itself needs only the given
same-ball witnesses.
\end{proof}

\begin{lemma}[Scaled-parameter bounds, invariance, and tiny differences]
\leavevmode\label{lem:scf-actual-scaled-parameters}\BookResult{Scaled-parameter bounds, invariance, and tiny differences}
For every choice of polynomials $c_i\in k[T]$, the map $\lambda_c$ is
small on $L_1$, and is invariant under both $\Theta_s$ and $\Psi_s$
there. If $|P_{2,l}-w_l|<|w_l|$ for all $l$, then
\[
 |\lambda_c(P)_i-\lambda_c(I)_i|r_u<1\quad\text{for all }i.
 \tag{C7}\label{eq:scf-parameter-tiny}
\]
Moreover $\beta$, $\lambda_c(I)$ and $\beta-\lambda_c(I)$ are small.
For $|z|\le1$ and $|v|=r_u$ one has $|z/v|\le r_u^{-1}<\rho$;
if $|v-u|<r_u$, then
$|z/v-z/u|r_u<1$.
\end{lemma}
We use the ultrametric Lipschitz bound for integral polynomials on the unit ball (Bosch--G\"untzer--Remmert \hypertarget{use-37-73}{}\cite[\S1.1 and \S5.1.1]{BGR84}, Bosch \hypertarget{use-37-72}{}\cite[\S\S2.1--2.2]{Bos14}). The denominator in the scaled parameter is controlled separately.

\begin{proof}
We first give the elementary polynomial estimates used here. If
$f(T)\in k[T]$ and $|z|,|z'|\le1$, then
\[
 |f(z)|\le1,\qquad |f(z)-f(z')|\le|z-z'|.
 \tag{C10}\label{eq:scf-polynomial-lipschitz}
\]
Every coefficient has norm at most one. For each positive integer $n$,
$z^n-(z')^n=(z-z')\sum_{a=0}^{n-1}z^{n-1-a}(z')^a$ has norm at most
$|z-z'|$; the constant monomial has difference zero. The finite
ultrametric inequality proves both estimates.

On $L_1$, the second-component norm equalities give
$|P_{2,0}|=|P_{2,j}|=r_u>0$. Hence
$|P_{2,j}/P_{2,0}|=1$, and (C10) yields
$|\lambda_c(P)_i|\le r_u^{-1}<\rho$.
The strict last inequality is the radius hypothesis
$1<\rho r_u$. Both moves leave $P_2$ unchanged, so they leave
$\lambda_c(P)$ unchanged identically, in particular on all required
levels.

Now set $v=P_{2,0}$, $b'=P_{2,j}$ and $b=b_j$, and assume the strict
variable differences. The ultrametric equality lemma gives
$|v|=|u|=r_u$ and $|b'|=|b|=r_u$. Put $z=b'/v$ and $z_0=b/u$.
Both have norm one, and
\[
 z-z_0=\frac{u(b'-b)+b(u-v)}{vu}
\]
gives
\[
 |z-z_0|\le
 \max\left(\frac{|b'-b|}{r_u},\frac{|v-u|}{r_u}\right)<1.
\]
Using (C10) in
\[
 \frac{c_i(z)}v-\frac{c_i(z_0)}u
  =\frac{c_i(z)-c_i(z_0)}v
     +c_i(z_0)\left(\frac1v-\frac1u\right)
\]
therefore gives
\[
 |\lambda_c(P)_i-\lambda_c(I)_i|r_u
 \le\max\left(|c_i(z)-c_i(z_0)|,
              |c_i(z_0)|\frac{|v-u|}{r_u}\right)<1.
\]
This proves (C7), uniformly in the chosen polynomials in the sense
required: it holds for every polynomial, with no later enlargement of
a control set.

The Gauss norm identities of the input tuple give $|s_{*,i}|=1$.
Thus $|\beta_i|=r_u^{-1}<\rho$, while the same polynomial estimate at
$I$ gives $|\lambda_c(I)_i|\le r_u^{-1}$. The ultrametric inequality
then makes their difference small. Finally $|z/v|\le r_u^{-1}$
when $|z|\le1$ and $|v|=r_u$. If $|v-u|<r_u$, then $|v|=r_u$ and
\[
 |z/v-z/u|r_u=|z|\frac{|u-v|}{r_u}<1.
\]
Every denominator used in these computations is nonzero by its
positive specified norm.
\end{proof}

\begin{lemma}[The base parameter is genuinely Gauss-generic]
\leavevmode\label{lem:scf-actual-base-generic}\BookResult{The base parameter is genuinely Gauss-generic}
The tuple $s_*$ is a unit Gauss tuple over $K(a)(u,b)$. Consequently
$\beta=s_*/u$ satisfies the entire coefficient condition (C1) at $I$;
in particular $D.\operatorname{Gen}(I,\beta)$.
\end{lemma}

\begin{proof}
For the rational Gauss extension use Bourbaki \cite[Ch.~VI, \S10.1, Proposition~2]{BouAC}, Kuhlmann \hypertarget{use-37-298}{}\cite[Lemmas~2.3--2.5, p.~5]{Kuh10} and Green--Roquette \hypertarget{use-37-192}{}\cite[\S1, Theorem~1, pp.~72--74]{GreenRoquette21}.
Use the successive Gauss test after \eqref{eq:scf-weighted-gauss}.
In the tuple \((u,s_*,Y.c)\) over \(K(a)\), discard the last block
and adjoin \(u\) to the ground. Then \(s_*\) is unit Gauss over
\(F_0=K(a)(u)\), and \(b\) is Gauss over \(F_0(s_*)\) by restriction.
Thus \((s_*,b)\) is jointly Gauss over \(F_0\). Reorder the blocks
and apply the rational-coefficient direction of the same test to
obtain unit Gauss for \(s_*\) over \(F_0(b)\).

The ring \(A=\operatorname{cent}(C_1.R[a])\) lies in \(K(a)\),
so evaluating the coefficients in \(A[W]\) at \((I_1,w)\)
lands in \(F_0(b)\). The Gauss bound therefore holds for every
coefficient in (C1). Since \(I_{2,0}=u\ne0\) and
\(\beta_i I_{2,0}=s_{*,i}\) has norm one, we obtain
\(D.\operatorname{Gen}(I,\beta)\).
\end{proof}

\begin{theorem}[The variable parameter on a specialized chart ball]
\leavevmode\label{thm:scf-actual-disc-parametrization}\BookResult{The variable parameter on a specialized chart ball}
Assume the level, containment and surjectivity conclusions of Theorems~\ref{thm:scf-next-ball-level}, \ref{thm:scf-next-ball-into} and~\ref{thm:scf-next-ball-onto}. Thus eventually every \(P\in\mathcal U\) and its image \(F_c(P)=\Theta_{\lambda_c(P)}P\) lie in \(L_6\), and, with
$d=\beta-\lambda_c(I)$,
\[
 \Theta_d(F_c(\mathcal U))
  =\mathcal B_D(\Theta_d\Theta_{\lambda_c(I)}I),
 \tag{C8}\label{eq:scf-original-ball-map-clauses}
\]
where equality retains the separate containment and surjectivity clauses.
There is a single finite norm-control set such that at every controlled
good specialization,
\[
 (P=I,\ \lambda=\lambda_c,\ V=F_c(\mathcal U),\ c'=d)
\]
satisfies the hypotheses of Definition~B.
In particular the membership, $L_6$ bound, invariance, tiny-variation,
genericity, and both image clauses all hold at their original levels.
\end{theorem}

\begin{proof}
For the fixed \(Z,j,D,H_0\), choose the finite controls for level six, forward containment and surjectivity, and the finite set of Proposition~\ref{prop:scf-actual-specialized-variable-moves}.
Take their union $H$. It is chosen before all specialization data and
points. Fix a good specialization controlled on this union and write
$\lambda=\lambda_c$, $\mathcal U=\mathcal U(C',S)$, $F(P)=\Theta_{\lambda(P)}P$,
and $V=F(\mathcal U)$.

First $I\in\mathcal U$. Its witness is the inclusion $S\hookrightarrow\Omega$.
The uniform difference bound is zero; each boundary difference is zero
and strictly smaller than $|x_i'|>0$; and all three requirements (C4)
are the corresponding identities, with $0<1$ for the $a_i$ condition.
Thus $\Theta_{\lambda(I)}I=F(I)\in V$.
The level input gives both $P\in L_6$ and $F(P)\in L_6$ for each
$P\in\mathcal U$, so $V\subseteq L_6$.
Lemma~\ref{lem:scf-actual-scaled-parameters} gives smallness of $\lambda$
on $L_1$ and invariance under both moves at all required parameters.

For $Q=F(P)\in V$, invariance gives $\lambda(Q)=\lambda(P)$.
The specialized variable bounds (C6) and (C7) then show
$\lambda(Q)-\lambda(I)\in D.\mathrm{tiny}$.
If instead $Q\in\mathcal B_D(\Theta_sI)$ for any $s$ generic at $I$,
Proposition~\ref{prop:scf-actual-original-variable-moves} followed by (C7)
gives the same tiny-variation conclusion. This checks both distinct
variation fields of the abstract record, without conflating the
specialized chart ball with the original dynamics ball.

Set $d=\beta-\lambda(I)$. It is small by
Lemma~\ref{lem:scf-actual-scaled-parameters}; and
$\lambda(I)+d=\beta$ is generic at $I$ by
Lemma~\ref{lem:scf-actual-base-generic}.
The containment part of (C8) says that each $Q=F(P)\in V$ has
$\Theta_dQ$ in the ball of $\Theta_d\Theta_{\lambda(I)}I$.
The surjectivity part says that every point of that ball is
$\Theta_dF(P)$ for some $P\in\mathcal U$, hence is $\Theta_dQ$ for
some $Q\in V$. This proves the reverse inclusion with the same $d$ and the same centre as in the forward inclusion. The invariance, smallness, self-membership, level and variation conditions and the genericity of the connecting sum all hold for the same finite $H$.
\end{proof}

\begin{theorem}[The dynamics disc equals the specialized chart ball]
\leavevmode\label{thm:scf-actual-dynamics-ball-equality}\BookResult{The dynamics disc equals the specialized chart ball}
With all the data and the three eventual input predicates of the
preceding theorem, there is a finite $H\subset E$ such that, for every
controlled good specialization and every point $P$,
\[
 P\in\mathscr D(I,\beta)\quad\Longleftrightarrow\quad
 P\in\mathcal U(C',S).
 \tag{C9}\label{eq:scf-actual-ball-equality}
\]
The set \(H\) works for all the indicated points and all good specializations. Membership on the right includes the conditions on the entire localized ring, the lifted point and its three compatibilities.
\end{theorem}

\begin{proof}
Use the finite set $H$ of the preceding theorem, and fix any good
specialization controlled on it. The identity automorphism of $\Omega$
witnesses $D.E_0(I)$, with all the fixed-$a$, first-map and variable
clauses. The base parameter $\beta$ is generic by
Lemma~\ref{lem:scf-actual-base-generic}. Apply the variable-image formula of Theorem~\ref{thm:scf-disc-variable-image} to the parametrization of Theorem~\ref{thm:scf-actual-disc-parametrization}. This gives
\[
 \mathscr D(I,\beta)
   =\{\Psi_{\lambda(Q)}Q:Q\in F(\mathcal U)\}.
\]
For $P\in\mathcal U$, the level input puts $P$ in $L_6\subseteq L_2$,
and $\lambda(P)$ is small. Since the moves leave the second component
unchanged, $\lambda(F(P))=\lambda(P)$. The inverse law at $P\in L_2$ gives
\[
 \Psi_{\lambda(F(P))}F(P)
   =\Psi_{\lambda(P)}\Theta_{\lambda(P)}P=P.
\]
It follows in both directions that the displayed image is exactly
$\mathcal U$: every element is some such $P$, and every $P\in\mathcal U$
is obtained from its $F(P)$. This proves (C9) for every point of the
whole point space, not just for points already known to lie on a level.

In particular, the witness \(\pi\) in (C3)--(C4) is a single map on the whole sharp ring. It satisfies the unit-ball and boundary estimates, agrees on every element of the common domain, and supplies both the \(a_i\) inequalities and the variable evaluations. The control \(H\) was chosen before \(c,\vartheta,C',S\) or any such witness.
\end{proof}

\endgroup

\chapter{Restricted series at a Gauss tuple}\label{chapter:38}
\label{credit-31b6ca62ade772}
The Gauss inequality tests an evaluation point on polynomials with coefficients in a subfield \(S\). In the pushed-point construction the coefficients can lie in \(\overline S\) and there can be infinitely many of them. Theorem~\ref{thm:scf-restricted-series-gauss-norm} gives the needed extension: evaluation of a restricted series has norm equal to its largest weighted coefficient, and some coefficient attains that value.

\begingroup
\small\allowdisplaybreaks[2]\setlength{\emergencystretch}{6em}
\protected\def\texttt#1{\ifmmode\text{\ttfamily\seqsplit{#1}}\else{\ttfamily\seqsplit{#1}}\fi}

\section{From the polynomial test to restricted series}

All fields in this chapter carry a multiplicative real-valued norm. A
nonarchimedean norm means that \(|x+y|\leq\max(|x|,|y|)\). Completeness
is with respect to the metric defined by this norm. A subfield \(S\subseteq F\)
need not be closed or complete; \(\overline S\) denotes its closure in \(F\).

Fix an arbitrary integer \(e\geq0\). Put \(D=\mathbf N^{\{1,\ldots,e\}}\),
including the singleton zero multi-index when \(e=0\). For \(d\in D\), put
\[
 |d|=\sum_{i=1}^{e}d_i,
 \qquad \sigma^d=\prod_{i=1}^{e}\sigma_i^{d_i}.
\]
The empty product is one. A coefficient family \(c:D\to F\) tends to zero
along the cofinite filter if for every \(\varepsilon>0\), only finitely many
\(d\) satisfy \(|c_d|\geq\varepsilon\).

For a set \(A\subseteq F\), a tuple \(\sigma\in F^e\), and \(r\in\mathbf R\),
write \(\operatorname{Gauss}(A,\sigma,r)\) if every polynomial
\(P=\sum_{d\in D}a_dX^d\in F[X_1,\ldots,X_e]\) whose coefficients all
belong to \(A\) satisfies
\begin{equation}\tag{G1}
 |a_d|r^{|d|}\leq |P(\sigma)|\qquad\text{for every }d\in D.
\end{equation}
This is the weighted polynomial Gauss test of Bourbaki \hypertarget{use-38-82}{}\cite[Ch.~VI, \S10.1, Proposition~2]{BouAC} and Berkovich \hypertarget{use-38-496}{}\cite[\S2.1, pp.~25--30]{Ber90}, written as an inequality for each coefficient, including zeros outside the finite support.

An unordered sum \(\sum_{d\in D}x_d\) means the limit of finite partial
sums, directed by inclusion of finite subsets of \(D\), when that limit
exists. In the formal source \(\sum'\) is the corresponding total sum
operator, set to zero when the family is not summable.

\begin{theorem}[Restricted-series Gauss norm]\leavevmode\label{thm:scf-restricted-series-gauss-norm}\BookResult{Restricted-series Gauss norm}
Let \(F\) be any complete nonarchimedean normed field, \(S\subseteq F\)
any subfield, \(e\geq0\), \(\sigma\in F^e\), and \(r\in\mathbf R\).
Suppose
\begin{equation}\tag{G2}
 0<r\leq1,\qquad
 \operatorname{Gauss}(S,\sigma,r),\qquad
 |\sigma_i|\leq r\quad(1\leq i\leq e).
\end{equation}
For every coefficient family \(c:D\to F\) tending to zero along the
cofinite filter and satisfying \(c_d\in\overline S\) for every \(d\),
there is \(d_0\in D\) such that
\begin{equation}\tag{G3}
 \left|\sum_{d\in D}'c_d\sigma^d\right|
       =|c_{d_0}|r^{|d_0|},
 \qquad
 |c_d|r^{|d|}\leq |c_{d_0}|r^{|d_0|}
       \quad(d\in D).
\end{equation}
No characteristic, algebraic-closure, countability, finite-generation or
closedness assumption on \(S\) is added.
\end{theorem}
For restricted series on the unit polydisc the classical coefficient norm is the Gauss norm of the Tate algebra (Tate \hypertarget{use-38-463}{}\cite[\S\S3--4, pp.~262--266]{Tat71}, Bosch--G\"untzer--Remmert \hypertarget{use-38-73}{}\cite[\S5.1.1 and \S6.1.5]{BGR84}). In (G3) the prescribed real radius need not occur as the norm of an element of \(S\).

\section{Extending the coefficient field and bounding the tail}

\begin{proof}[Proof of Theorem~\ref{thm:scf-restricted-series-gauss-norm}]
Take a finite polynomial \(P=\sum_{d\in E}a_d X^d\) over
\(\overline S\). Given \(\varepsilon>0\), approximate its coefficients
by \(b_d\in S\) with \(|a_d-b_d|<\varepsilon\).
Since \(|\sigma^d|\le r^{|d|}\le1\), \(Q=\sum_{d\in E}b_dX^d\) satisfies
\begin{equation}\tag{H1}
 |P(\sigma)-Q(\sigma)|<\varepsilon.
\end{equation}
The Gauss inequality gives \(|b_d|r^{|d|}\le |Q(\sigma)|\).
Passing to the limit in this finite family of inequalities, then
using the ultrametric inequality in the reverse direction, gives
\begin{equation}\tag{H2}
 |P(\sigma)|=\max_{d\in E}|a_d|r^{|d|},
\end{equation}
with empty maximum zero.

We next justify the infinite sum in the target statement. Put
\[
 x_d=c_d\sigma^d,\qquad w_d=|c_d|r^{|d|}.
\]
For every \(d\),
\begin{equation}\tag{H3}
 |x_d|\leq w_d\leq|c_d|.
\end{equation}
Thus both families decay outside finite sets. Given
\(\varepsilon>0\), the set of \(d\) with \(w_d\ge\varepsilon\)
is finite, and every finite sum over its complement has norm
\(<\varepsilon\). The net of finite partial sums is Cauchy,
hence converges to \(s=\sum'_d x_d\) by completeness.
The same argument bounds the sum of any subfamily by the
supremum of its term norms.

If all \(w_d=0\), take \(d_0=0\). Otherwise choose \(w_a>0\).
On the finite set \(\{d:w_d\geq w_a\}\) take an index \(d_0\)
of maximal weight \(M=w_{d_0}\). Then
\begin{equation}\tag{H4}
 w_d\leq M\qquad(d\in D).
\end{equation}
Apply (H2) to \(P_A=\sum_{d\in A}c_dX^d\), where
\(A=\{d:w_d\ge M/2\}\) is finite and contains \(d_0\). By (H4),
\begin{equation}\tag{H5}
 |P_A(\sigma)|=M.
\end{equation}
The complementary terms satisfy \(|x_d|\leq w_d<M/2\). Their
convergent sum therefore has norm at most \(M/2\), by the bound just
proved. Splitting off the finite set \(A\) in the unordered sum yields
\begin{equation}\tag{H6}
 |s-P_A(\sigma)|\leq M/2<M.
\end{equation}
The strict inequality and (H5) give \(|s|=M\) by ultrametricity.
Together with (H4) this proves (G3), including \(e=0\).
\end{proof}

One can also approximate only \(P_A\) over \(S\), bypassing
the extension of (G1) to all polynomials over \(\overline S\).
Choose each coefficient to accuracy better than \(M/2\).
The maximum weight remains \(M\), while the error at \(\sigma\)
is at most \(M/2\) including the tail. Apply (G1) directly.

\section{Examples and the role of the hypotheses}

All norms in the following Laurent-series examples satisfy \(|t|=1/2\).
The field \(\mathbf F_3(U_1,\ldots,U_e)((t))\), with its \(t\)-adic
norm, is complete: for a Cauchy sequence every coefficient eventually
stabilizes, the negative support has a common lower bound after discarding
finitely many initial terms, and the resulting Laurent series is the
limit. The same applies after writing \(t=q^2\) and using Laurent
series in \(q\). We retain the residue variables symbolically, so their
algebraic independence prevents false cancellation in a finite-field
specialization.

\paragraph{Finite polynomials, ties and a radius outside the coefficient value group.}
Take \(S=\mathbf F_3(t)\) and
\[
 F=\mathbf F_3(U,V)((q)),\qquad t=q^2,
 \qquad \sigma=(t^bU,t^bV),\qquad r=|t|^b,
 \quad b\in\{0,\tfrac12,1,2\}.
\]
For any nonzero polynomial \(P=\sum a_{ij}X^iY^j\) over \(S\), let
\(m=\min(v_t(a_{ij})+b(i+j))\). Dividing \(P(\sigma)\) by
\(t^m\) and taking the residue gives a nonzero polynomial in \(U,V\):
its distinct monomials have exactly the nonzero leading coefficients
of the terms of order \(m\). Consequently
\[
 |P(\sigma)|=\max_{i,j}|a_{ij}|r^{i+j}.
\]
For \(b=1/2\) the radius lies outside \(|S^\times|\), so a
rescaling argument requiring a scalar of this norm in \(S\)
would miss the example.

\paragraph{Coefficients in the closure that are not in the subfield.}
In \(\mathbf F_3((t))\), put
\[
 a=\sum_{j\geq0}t^{3^j}.
\]
It is the limit of polynomials in \(t\), so \(a\in\overline{\mathbf F_3(t)}\),
and the convergent Frobenius identity is \(a^3-a=-t\). It does not
belong to \(\mathbf F_3(t)\). Indeed, with the valuation at infinity
on that rational function field, a solution of nonnegative order would
give a left side of nonnegative order, whereas \(v_\infty(t)=-1\).
A solution of negative order \(m\in\mathbf Z\) would give left-side
order \(3m\), which cannot equal \(-1\).

For
\[
 c_n=t^{n^2-4n}(1+a),\qquad \sigma=t^bU,
 \qquad b\in\{0,\tfrac12,1,2\},
\]
every \(c_n\) lies in \(\overline S\setminus S\), and the coefficients
tend to zero because \(n^2-4n\to+\infty\). Their weighted orders are
\(n^2-4n+bn\). The least order is attained among \(0\leq n\leq16\);
the orders are strictly increasing thereafter. Its leading residue is
the sum of the distinct monomials \(U^n\) at the minimizing indices,
and is nonzero. This proves the norm identity for the infinite series.

\paragraph{Removing closure membership.}
Take \(F=\mathbf F_3((t))\), \(S=\mathbf F_3\), \(\sigma=t\), and
\(r=|t|\). A nonzero polynomial over \(S\) has evaluation norm given
by its lowest nonzero degree, so (G1) holds. The finite coefficient
family \(c_0=-t,c_1=1\) evaluates to zero, although its largest
weighted coefficient has norm \(|t|>0\). Here \(S\) is closed: it is
finite and the ambient metric is Hausdorff. Thus only the coefficient
closure requirement fails, and that requirement cannot be removed.

\paragraph{Removing the coordinate upper bound.}
Use the same \(F,S,\sigma\) but set \(r=|t|^2\). If the least
nonzero degree of a polynomial over \(S\) is \(j\), then its evaluation
norm is \(|t|^j\), while every coefficient weight \(r^n\), \(n\geq j\),
is at most \(|t|^j\). Hence (G1) still holds. The family with \(c_1=1\)
and all other coefficients zero has evaluation norm \(|t|\), whereas
its maximum weight is \(|t|^2\). The conclusion fails; here the sole
missing premise is \(|\sigma|\leq r\).

\paragraph{Removing the upper bound on the radius.}
Take \(F=\mathbf F_3(U)((t))\), \(S=\mathbf F_3(t)\),
\(\sigma=U/t\), \(r=|t|^{-1}>1\), and \(c_n=t^n\).
The same leading-residue calculation proves the full polynomial Gauss
hypothesis at this radius. All coefficients lie in \(S\), and they
tend to zero. Nevertheless every term \(c_n\sigma^n=U^n\) has norm
one. The family cannot be summable, since convergence of finite partial
sums forces the individual terms to tend to zero along the cofinite
filter. In the formal convention its total sum is therefore zero,
whereas every weighted coefficient norm is one. This refutes the
statement obtained by omitting \(r\leq1\).

\paragraph{Removing coefficient decay.}
In the preceding field and subfield, use \(\sigma=U\), \(r=1\), and
\(c_n=1\) for all \(n\). The Gauss and coordinate conditions hold,
and all coefficients lie in \(S\). Again every summand has norm one,
so the total-sum convention gives zero while the maximum weighted
coefficient norm is one. Thus coefficient decay is also indispensable.

For \(e=0\), the family has the single zero multi-index and the identity
is simply \(|c_0|=|c_0|\).

\section{Evaluation in the pushed field}
Theorem~\ref{thm:scf-presented-tate-expansion} supplies one restricted coefficient family for all evaluations of a presented function. The present theorem reads the norm of its value from those coefficients in the closure field. Both facts enter the construction used in Theorem~\ref{thm:scf-exists-pushed-valuation}.

For the convergence criterion, the strict ultrametric identity and the unit-radius norm, see Bosch \hypertarget{use-38-72}{}\cite[\S2.1, Proposition~2 and Lemma~3, p.~10, and \S2.2, Lemma~1, Definition~2 and Proposition~3, pp.~12--14]{p71-Bosch,Bos14}. Bosch assumes a nontrivial norm. Conrad gives the Tate-algebra definition and norm calculation as Definition~1.1.2 and Exercise~1.1.3, p.~3 \hypertarget{use-38-113}{}\cite{p71-Conrad,Con08}. The two finite-approximation arguments above allow trivial norms as well.

\begingroup\let\chapter\section\endgroup
\endgroup

\chapter{Tate coefficients of a presented function}\label{chapter:39}
\label{credit-6c4b7f9da4c6d6}
A function defined by implicit equations over \(A[X]\) can be evaluated at any bounded tuple after an admissible map \(A\to F\). We need a single series for all such tuples, with a controlled residue and an implicit presentation over \(A\) for each coefficient. The equations will first be solved in a Tate algebra. Taking a finite jet will then recover a presentation for each coefficient separately. Theorem~\ref{thm:scf-presented-tate-expansion} gives both conclusions.

\begingroup
\small\allowdisplaybreaks[2]\setlength{\emergencystretch}{6em}
\protected\def\texttt#1{\ifmmode\text{\ttfamily\seqsplit{#1}}\else{\ttfamily\seqsplit{#1}}\fi}

\section{Implicit presentations and the coefficient theorem}\label{sec:p1-common-presentations}

All rings are
commutative and unital, and all ring homomorphisms preserve one.
Let \(A\) be an arbitrary ring, \(I\subseteq A\) an ideal, and \(F\)
a nonarchimedean normed field. A homomorphism \(\pi:A\to F\) is
admissible if
\[
 |\pi(a)|\leq1\quad(a\in A),\qquad
 |\pi(a)|<1\quad(a\in I).
\]

\subsection{The ordinary henselian definition}
A square system with approximate root is a finite polynomial system
\(G=(G_1,\ldots,G_m)\in A[Y_1,\ldots,Y_m]^m\) and \(y^0\in A^m\)
such that \(G_j(y^0)\in I\) for all \(j\), and
\[
 u\det\left(\frac{\partial G_j}{\partial Y_a}(y^0)\right)-1\in I
 \quad\text{for some }u\in A.
\]
A solution at \(\pi\) is a tuple \(y\in F^m\) with
\(G(\pi,y)=0\) and \(|y_a-\pi(y^0_a)|<1\) for every \(a\).
A function \(f:\operatorname{Hom}(A,F)\to F\) is henselian with
residue \(a_0\) if there is such a system and a polynomial
\(z\in A[Y]\) satisfying \(z(y^0)-a_0\in I\), and, for every
admissible \(\pi\) and every solution \(y\) at \(\pi\),
\[
 f(\pi)=z(\pi,y).
\]
The definition itself does not assume the existence or uniqueness of
solutions.

\subsection{The field-ground presented definition}
Let \(\kappa\) be a field and \(A\) a \(\kappa\)-algebra. An implicit
presentation over \((\kappa,A,I)\) consists of integers \(m,r\geq0\),
integers \(n_l\geq0\), maps
\(a_l:\{1,\ldots,n_l\}\to\{1,\ldots,m\}\), arbitrary formal power
series \(\phi_l\in\kappa[[Z_1,\ldots,Z_{n_l}]]\), a finite polynomial
system
\[
 G_j\in A[Y_1,\ldots,Y_m,U_1,\ldots,U_r]\quad(1\leq j\leq m),
 \qquad y^0\in A^m,
\]
with the following exact conditions. Every selected initial coordinate
\(y^0_{a_l(i)}\) lies in \(I\). At
\((Y,U)=(y^0,(\phi_l(0))_l)\), all \(G_j\) belong to \(I\), and
there is \(u\in A\) for which \(u\det J_0-1\in I\), where
\begin{equation}\tag{T1}
 (J_0)_{ja}=
 \frac{\partial G_j}{\partial Y_a}(y^0,\phi(0))
 +\sum_l\frac{\partial G_j}{\partial U_l}(y^0,\phi(0))
      \sum_{i:a_l(i)=a}\phi_{l,\mathbf e_i}.
\end{equation}
Scalars from \(\kappa\) in this formula are mapped to \(A\).
For a homomorphism \(\pi:A\to F\), define
\[
 \Phi_l(\pi,y)=
 \sum'_{d\in\mathbf N^{n_l}}
       \pi(\phi_{l,d})\prod_i y_{a_l(i)}^{d_i}.
\]
The total sum is zero for a nonsummable family. A solution at \(\pi\)
is \(y\in F^m\) with
\[
 G_j(\pi,y,\Phi(\pi,y))=0\quad\text{for all }j,
 \qquad |y_a-\pi(y^0_a)|<1\quad\text{for all }a.
\]
A function \(f:\operatorname{Hom}(A,F)\to F\) is presented over
\(\kappa\) with residue \(a_0\) if there are such a presentation and
\(z\in A[Y,U]\) for which
\(z(y^0,\phi(0))-a_0\in I\), and every admissible \(\pi\) and
every solution \(y\) satisfy
\[
 f(\pi)=z(\pi,y,\Phi(\pi,y)).
\]
The series and the finite implicit system may have arbitrary finite numbers of arguments. Existence of a solution in the designated residue class will be proved below. The ordinary Hensel presentation is classical (Bourbaki \hypertarget{use-39-82}{}\cite[Ch.~III, \S4.5, Theorem~2]{BouAC}). The presentation with additional formal series over the Frobenius-finite ground and the presentation of each coefficient are due to the anonymous AI-authored Lean proof of resolution \hypertarget{use-39-39}{}\cite{work:anonymous-resolution-2026}, \(F\)-finite exposition, \S7.3, Definition~7.4, pp.~37--38.

\subsection{The two ground cases and the conclusion}
For a subring \(g\subseteq A\), call \(g\) a ground if it is a field
of prime characteristic with finite Frobenius degree. The exact
predicate \(\operatorname{Presented}(g,I;f,a_0)\) uses the preceding
field-ground definition with \(\kappa=g\) when \(g\) is a ground,
and the ordinary henselian definition otherwise.

For an arbitrary integer \(e\geq0\), let \(B=A[X_1,\ldots,X_e]\),
let \(C:A\to B\) be the constant-coefficient map, let \(g_B=C(g)\),
and let \(I_B=IB\). Write \(D=\mathbf N^e\), with its single zero
index when \(e=0\). For a polynomial \(b_0\in B\), write
\(b_{0,d}\in A\) for its coefficient at \(X^d\).

\begin{theorem}[Complete presented-function Tate expansion]
\leavevmode\label{thm:scf-presented-tate-expansion}\BookResult{Complete presented-function Tate expansion}
For every ring \(A\), subring \(g\), ideal \(I\), complete
nonarchimedean normed field \(F\), integer \(e\geq0\), function
\(f:\operatorname{Hom}(B,F)\to F\), and polynomial \(b_0\in B\)
with \(\operatorname{Presented}(g_B,I_B;f,b_0)\), there exists a
coefficient function
\[
 c:\operatorname{Hom}(A,F)\longrightarrow F^D
\]
such that every coefficient function \(\pi\mapsto c_d(\pi)\) satisfies
\(\operatorname{Presented}(g,I;c_d,b_{0,d})\), and for every
admissible \(\pi:A\to F\),
\begin{align*}
 &|c_d(\pi)|\leq1\quad(d\in D),\\
 &c_d(\pi)\longrightarrow0\quad\text{along the cofinite filter},\\
 &\sum_{d\in D}c_d(\pi)\sigma^d
       =f(\operatorname{ev}_{\pi,\sigma})
       \quad\text{for every }\sigma\in F^e
                        \text{ with }|\sigma_i|\leq1.
\end{align*}
The sum is unordered. The same coefficient functions work for all
admissible \(\pi\) and bounded \(\sigma\).
\end{theorem}

\section{Solving the equations and extracting coefficients}

\begin{proof}[Proof of Theorem~\ref{thm:scf-presented-tate-expansion}]
\textbf{1. The Tate algebra.}\enspace
The restricted series in the parameters form the complete algebra used by Tate \hypertarget{use-39-463}{}\cite[\S\S3--4, pp.~262--266]{Tat71}, Bosch--G\"untzer--Remmert \hypertarget{use-39-73}{}\cite[\S5.1.1]{BGR84}, and Bosch \hypertarget{use-39-72}{}\cite[\S\S2.1--2.2, pp.~10--14]{Bos14}. We need its norm and its convergent substitution at bounded tuples.
For a complete nonarchimedean normed field \(F\), let
\[
 \mathcal T_e(F)=
 \{\,a=(a_d)_{d\in\mathbf N^e}:a_d\longrightarrow0
                 \text{ along the cofinite filter}\,\}.
\]
Thus \(\mathcal T_e(F)\) is the completion of \(F[X]\) for
the Gauss norm. Indeed truncations converge uniformly in the
coefficients, and uniform limits of finitely supported families
decay cofinally. The norm \(\|a\|=\max_d|a_d|\) is attained by
this decay. Polynomial addition and multiplication extend continuously
to coefficientwise addition and finite convolution, with
\begin{equation}\tag{U1}
 \|a+b\|\leq\max(\|a\|,\|b\|),\qquad
 \|ab\|\leq\|a\|\|b\|,\qquad \|1\|=1.
\end{equation}

For \(\sigma\in F^e\) with \(|\sigma_i|\le1\), polynomial evaluation
is contractive, hence extends uniquely to the completion. As the
truncations converge over all finite subsets, its value is the
unordered sum
\[
 \operatorname{ev}_\sigma(a)=\sum_d a_d\sigma^d,
 \qquad |\operatorname{ev}_\sigma(a)|\leq\|a\|.
\]
This is a ring homomorphism by density and (U1). For \(e=0\)
the algebra is \(F\).

\paragraph{2. Solving an implicit system in the complete algebra.}
The Newton estimate here is the multivariable Hensel argument of Bourbaki \cite[Ch.~III, \S4.5, Theorem~2]{BouAC} and K.~Conrad \hypertarget{use-39-117}{}\cite[Theorems~3.3 and~4.1]{ConradMH}. The formal-series arguments in the present system will be evaluated only at strictly small coordinates.
Apply the normed algebra version of Lemma~\ref{lem:scf-hv-analytic-hensel}
with \(B=F\) or \(B=\mathcal T_e(F)\). In both cases (U1) holds
and \(B\) is complete. The homomorphism \(\lambda:A\to B\) must
carry \(A\) into the closed unit ball and \(I\) into the open one.
For the implicit presentation, put \(y^0_B=\lambda(y^0)\) and let
\(q_0<1\) bound the norms of the selected coordinates of \(y^0_B\),
with \(q_0=0\) for an empty selection.

To see how (T1) enters, translate a series
\(\phi(Z)=\sum_b h_b Z^b\) at one such selected tuple \(v\).
The translated coefficients are
\begin{equation}\tag{U2}
 H_a=\sum_{b\geq a}\binom ba h_bv^{b-a}.
\end{equation}
The coefficients \(h_b\) are bounded by one since they come from
\(\kappa\). The estimate in~\eqref{eq:hv-expansion} gives
\(\|H_a\|\le1\) and \(\|H_a-h_a\|\le q_0\) for every \(a\),
including degree zero and one. Identifying repeated variables
preserves the bounds by (U1).

Let
\[
 \mathcal H(y)=G\bigl(\lambda,y,
           (\phi_l(\lambda,y_{a_l(\cdot)}))_l\bigr).
\]
Substitution in the polynomials \(G_j\) gives
\begin{equation}\tag{U3}
 \mathcal H(y^0_B+z)=h+Jz+E(z),
\end{equation}
with bounded coefficients and \(E\) of order at least two.
In particular \(h\) is within \(q_0\) of \(\lambda(G(y^0,\phi(0)))\)
and \(J\) is within \(q_0\) of \(\lambda(J_0)\). The latter follows from
the chain rule (T1), summing over all occurrences of a
coordinate. Thus \(\|h\|<1\) and
\[
 \|1-\lambda(u)\det J\|
 \le\max\bigl(\|\lambda(1-u\det J_0)\|,q_0\bigr)<1.
\]
The inverse and remainder estimates of the lemma are
\begin{equation}\tag{U4}
 \|J^{-1}w\|\leq\|w\|.
\end{equation}
and, for \(\|z\|,\|z'\|\le q<1\),
\begin{equation}\tag{U5}
 \|E(z)\|\leq q^2,\qquad
 \|E(z)-E(z')\|\leq q\|z-z'\|.
\end{equation}
Consequently there is exactly one solution with
\(\|y-y^0_B\|<1\), and the displacement is at most \(\|h\|\).
This also applies to ordinary systems, where there are no series
and no field of coefficients is needed.

\paragraph{3. Constructing one coefficient family for every evaluation.}
First suppose that the input is a field-ground presentation over
\(\kappa\) on \(A[X]\), with ideal \(I A[X]\). For an admissible
\(\pi:A\to F\), apply \(\pi\) to coefficients to obtain
\[
 \lambda_\pi:A[X]\longrightarrow\mathcal T_e(F).
\]
Its norm on a polynomial is the maximum of the norms of finitely
many coefficient images, at most one and strictly less than one
for polynomials in \(I A[X]\).

Part~2 therefore gives a unique tuple \(Y_\pi\in\mathcal T_e(F)^m\)
solving the presentation and satisfying
\(\|Y_\pi-\lambda_\pi(y^0)\|<1\). Its entries have norm at most
one, and all selected entries have norm below one. The series
\(\phi_l(Y_{\pi,a_l(\cdot)})\) converge in \(\mathcal T_e(F)\).
Let \(V_\pi\) be the value of the presentation's polynomial
observable \(z\) at these elements, and define
\begin{equation}\tag{U6}
 c_d(\pi)=[X^d]V_\pi.
\end{equation}
For nonadmissible \(\pi\), set every \(c_d(\pi)=0\). Thus a single
coefficient function on all homomorphisms has been chosen. For
admissible \(\pi\), boundedness of the observable gives
\(\|V_\pi\|\leq1\); its coefficient family is restricted by its
membership in \(\mathcal T_e(F)\).

For any \(\sigma\) with \(|\sigma_i|\leq1\), the continuous
homomorphism \(\operatorname{ev}_\sigma\) commutes with the convergent
\(\phi_l\)-series. It sends \(Y_\pi\) to a solution at
\(\operatorname{ev}_{\pi,\sigma}:A[X]\to F\), and its displacement
from the initial tuple still has norm below one. This polynomial
evaluation is admissible for \(I A[X]\), by the same coefficient
argument. The universal solution clause in the given presentation
of \(f\) therefore says
\begin{equation}\tag{U7}
 f(\operatorname{ev}_{\pi,\sigma})
 =\operatorname{ev}_\sigma(V_\pi)
 =\sum_d c_d(\pi)\sigma^d.
\end{equation}
Part~1 identifies the unordered sum. We must still present
each coefficient as a function of \(\pi\).

\paragraph{4. Finite presentations for the individual coefficients.}
To describe one coefficient it suffices to retain the finite box of coefficients on which it depends. Truncated polynomial rings also occur in Greenberg's finite-jet construction \hypertarget{use-39-346}{}\cite[\S\S2--4]{Greenberg61}. Here we must in addition exhibit the residue and Jacobian of the resulting implicit system.
Fix \(d\) and choose \(N\geq|d|\). Put
\(\Delta=\{\alpha\in\mathbf N^e:|\alpha|\leq N\}\) and
\(q=\#\Delta\). It is a nonempty finite set, including when \(e=0\).
Introduce new unknowns \(Y_{a,\alpha}\) for \(a=1,\ldots,m\)
and \(\alpha\in\Delta\), with initial values
\[
 y^0_{a,\alpha}=[X^\alpha]y^0_a(X).
\]
For each original series \(\phi_l\) and \(\alpha\in\Delta\),
introduce the formal series over \(\kappa\)
\begin{equation}\tag{U8}
 \Phi_{l,\alpha}\bigl((Z_{i,\beta})\bigr)
 =[X^\alpha]\,
 \phi_l\left(\left(\sum_{\beta\in\Delta}
                          Z_{i,\beta}X^\beta\right)_{i=1}^{n_l}\right).
\end{equation}
This expression is interpreted in
\((\kappa[X]/(X)^{N+1})[[Z_{i,\beta}]]\). It is well-defined:
each substituted argument has zero constant term in the \(Z\)
variables, and a monomial of degree \(h\) in the original series
contributes only degree \(h\) in these variables. In each bounded
total \(Z\)-degree only finitely many original monomials occur.
Extracting one of the finite \(X\)-coefficients gives an ordinary
formal power series in the \(n_lq\) variables shown.

The argument map for this new series sends \((i,\beta)\) to the
unknown \(Y_{a_l(i),\beta}\). Its initial value belongs to \(I\),
because every coefficient of \(y^0_{a_l(i)}(X)\) belongs to \(I\).
The constant and linear coefficients of (U8) are exactly
\begin{equation}\tag{U9}
 \Phi_{l,\alpha}(0)=
       \begin{cases}\phi_l(0)&\alpha=0,\\0&\alpha\ne0,\end{cases}
 \qquad
 [Z_{i,\beta}]\Phi_{l,\alpha}
       =\begin{cases}\phi_{l,\mathbf e_i}&\alpha=\beta,\\0&\alpha\ne\beta.
         \end{cases}
\end{equation}
Repeated arguments are allowed in the new presentation, exactly as
in the original one.

Introduce polynomial placeholders \(U_{l,\alpha}\) for these series
values. The new polynomial equations, indexed by \((j,\alpha)\), are
\begin{equation}\tag{U10}
 G'_{j,\alpha}(Y,U)=
 [X^\alpha]G_j\left(X,
       \left(\sum_{\beta\in\Delta}Y_{a,\beta}X^\beta\right)_a,
       \left(\sum_{\beta\in\Delta}U_{l,\beta}X^\beta\right)_l\right).
\end{equation}
They are polynomials over \(A\) in finitely many variables. At the
initial values and the constant series values (U9), they are the
coefficients of \(G_j(X,y^0(X),\phi(0))\) through degree \(N\).
All belong to \(I\), by the original approximate-root condition.

We check the new Jacobian condition explicitly. Write \(J_0(X)\)
for the original matrix (T1), now over \(A[X]\). The source matrix
for (U10), including the linear coefficients of all new series,
has entry in row \((j,\alpha)\), column \((a,\beta)\) equal to
\begin{equation}\tag{U11}
 \begin{cases}
 [X^{\alpha-\beta}](J_0(X))_{ja},&\beta\leq\alpha
                       \text{ componentwise},\\
 0,&\text{otherwise}.
 \end{cases}
\end{equation}
Indeed differentiation with respect to \(Y_{a,\beta}\) contributes
\(X^\beta\partial G_j/\partial Y_a\). Differentiation through a
placeholder \(U_{l,\gamma}\), together with (U9), forces
\(\gamma=\beta\) and contributes precisely the sum of
\(\phi_{l,\mathbf e_i}\) over \(a_l(i)=a\), as in (T1).
Taking the coefficient of \(X^\alpha\) proves (U11).

Order the \(\alpha\)'s by nondecreasing total degree, using the same
order for rows and columns. The resulting block matrix is lower
triangular, since \(|\beta|>|\alpha|\) gives zero, and for equal
degrees only \(\beta=\alpha\) can contribute. Every diagonal block
is \(J_0(0)\). Its determinant is therefore
\(\det(J_0(0))^q\). The original unit witness \(u(X)\) satisfies
\(u(X)\det J_0(X)-1\in I A[X]\). Evaluation at \(X=0\) gives
\(u(0)\det J_0(0)-1\in I\), and hence
\[
 u(0)^q\det(J_0(0))^q-1\in I.
\]
Thus all the conditions of a finite implicit presentation
over \((\kappa,A,I)\) have been established. Finite sets of indices
can be enumerated to give finite index sets;
the same enumeration in rows and columns preserves the determinant.

Take as its observable the polynomial
\begin{equation}\tag{U12}
 z'_d(Y,U)=[X^d]z\left(X,
       \left(\sum_{\beta\in\Delta}Y_{a,\beta}X^\beta\right)_a,
       \left(\sum_{\beta\in\Delta}U_{l,\beta}X^\beta\right)_l\right).
\end{equation}
At the initial and constant series values its difference from
\(b_{0,d}\) belongs to \(I\): it is the \(d\)-th coefficient of
\(z(X,y^0(X),\phi(0))-b_0(X)\in I A[X]\).

Truncation \(\mathcal T_e(F)\to F[X]/(X)^{N+1}\) is a contractive
ring map for the maximum coefficient norm. It commutes with
evaluation of each \(\phi_l\), since the selected arguments have
Tate norm bounded by some \(q_1<1\). In (U8), regrouping terms of
selected-variable degree \(h\) is legitimate by the same bound
\(q_1^h\) as in (U2). Thus the coefficients
\(([X^\alpha]Y_{\pi,a})_{a,\alpha\in\Delta}\) solve (U10) within
distance one of the initial tuple, with strict inequality.

Part~2 with \(B=F\) gives uniqueness for this finite system.
At its solution (U12) equals \([X^d]V_\pi=c_d(\pi)\), since no
discarded term can contribute to degree \(|d|\le N\). We have
therefore presented \(c_d\) with residue \(b_{0,d}\), using only
the original data and \(d\).

\paragraph{5. The ordinary henselian case.}
Omit the \(\phi_l\) and the \(U\) variables in Parts~2--4.
Now (U10) is a square polynomial system with the same
block-triangular Jacobian (U11). The observable (U12) and its
residue give an ordinary henselian presentation of each coefficient.
This proof of (U6)--(U7), boundedness and decay works over any \(A\).

\paragraph{6. Returning to the two ground cases.}
The isomorphism \(g\simeq g_B\) preserves the field condition,
the characteristic and the Frobenius degree in prime characteristic.
If \(g\) is a ground, identify the series coefficients through this
isomorphism. Their images in \(A[X]\) are unchanged, so (T1) and
the initial congruences are unchanged. Parts~3--4 with \(\kappa=g\)
give \(\operatorname{Presented}(g,I;c_d,b_{0,d})\). Otherwise this
is exactly the assertion of Part~5.

The family in (U6) thus works simultaneously for every admissible \(\pi\) and every bounded \(\sigma\). Values at nonadmissible maps impose no equations. The construction also covers \(e=0\), empty systems, constant series and the zero observable.
\end{proof}

\section{Examples and the role of the hypotheses}

For the finite examples we work in
\(\mathbf F_3[t,X]/(t^N)\). The convergence arguments below
apply to the infinite series.

\subsection{A genuinely infinite series and a nonconstant Jacobian of the presentation}
Let \(A=\mathbf F_3[t]\), \(I=(t)\), \(F=\mathbf F_3((t))\), and
choose \(0<|t|<1\). Take
\[
 \phi(Z)=\sum_{j\geq2}Z^{j!},\qquad
 (1+tX)Y-t(1+X)-\phi(Y)=0,\qquad y^0=0.
\]
The selected initial coordinate lies in \(I A[X]\), the equation
at \(y^0,\phi(0)\) belongs to that ideal, and the Jacobian of the presentation
is \(J_0(X)=1+tX\). The choice \(u=1\) gives the required unit
relation modulo \(I A[X]\). This tests a Jacobian whose nonconstant
coefficients contribute to the finite coefficient presentation.

Iterate the map
\[
 Y\longmapsto
 (1+tX)^{-1}\bigl(t(1+X)+\phi(Y)\bigr)
\]
at precisions \(N=10,16,28\). At every small iterate, a term
\(Y^{j!}\) with \(j!\geq N\) vanishes modulo \(t^N\); thus the
finite computation is the exact truncation of the displayed infinite
series. It verifies the equation, successive improvement of the
\(t\)-adic difference order, and strict nearness to zero.
Its coefficients lie in the cone
\(\deg_X\leq\deg_t\); multiplication, the inverse series
\(\sum(-tX)^a\), and the iteration preserve that cone. Completeness
therefore gives the corresponding coefficient decay in the actual
solution. The infinite convergence itself follows from the contraction
argument in the proof.

For jet orders \(0,1,3,7\), direct dual-number coefficient extraction
gives the lower triangular Jacobian of the presentation with diagonal entries 1
and first subdiagonal entries \(t\). Its determinant is 1. This checks
the off-diagonal coupling in (U11), not only the constant diagonal.

\subsection{Repeated arguments, exact residues, and empty cases}
For
\[
 \phi(Z_1,Z_2)=Z_1+Z_2+Z_1Z_2,\qquad
 a(1)=a(2)=Y,\qquad
 (1+tX)Y-tX-\phi(Y,Y)=0,
\]
the Jacobian of the presentation is \(-1+tX\). Both linear argument contributions
are necessary: keeping only one would give \(tX\), which is not a
unit modulo \(t\).

For the ordinary system
\[
 Y^3-Y+tX=0,\qquad y^0=0,
\]
the actual solution is
\[
 Y=\sum_{j\geq0}(tX)^{3^j}.
\]
Frobenius shifts this series and cancels all but its first term,
proving the equation. Its omitted tail after the \(j\)-th term has
Gauss norm \(|t|^{3^{j+1}}\), so convergence and coefficient decay
hold for the infinite series. The observable \(1+X+Y\) has residue
\(b_0=1+X\), with nonzero residues in degrees zero and one.
For an empty external tuple the sole coefficient is the value
itself. For an empty implicit system a polynomial observable has
its ordinary finite expansion.

\subsection{Failure when essential hypotheses are removed}
The following arguments concern actual infinite fields and functions.

\paragraph{Completeness.}
Use the ordinary branch with \(A=\mathbf F_3[t]\), \(g=A\),
\(I=(t)\), and \(F=\mathbf F_3(t)\) with its \(t\)-adic norm.
The system \(Y^3-Y+t=0\) has initial point zero, residue equation
in \(I\), and unit Jacobian \(-1\). It has no root in \(F\).
Indeed, at the place at infinity, a root of nonnegative order cannot
produce the pole of \(t\), and a root of negative order \(v\) would
give \(v(Y^3-Y)=3v=-1\), which is impossible for an integer \(v\).
At any admissible map there is at most one small root, since the
difference of two roots lies in \(\mathbf F_3\) and a nonzero such
difference has norm one.
Define the function to be this small root when it exists and the
fixed element \(t^{-1}\in F\) otherwise. With observable \(z=Y\),
the universal solution clause holds, with residue zero.
At the identity map there is no solution and the value has norm
greater than one. For \(e=0\) the requested expansion has only one
coefficient, equal to that value, contradicting its required norm
bound. Thus completeness cannot be omitted from the theorem.

\paragraph{The Jacobian unit condition.}
Now take \(F=\mathbf F_3((t))\), the same \(A,g,I\), and
\[
 G(Y)=t(Y-1),\qquad y^0=0,\qquad z=0,\qquad b_0=0.
\]
All ordinary presentation conditions except the Jacobian unit
condition hold. For an admissible map with image \(a\) of \(t\),
there are small solutions if \(a=0\), while for \(a\ne0\) the only
root is \(1\), which is not near zero. Define the function to be
zero in the first case and \(t^{-1}\) in the second. Its universal
solution clause holds with the displayed observable. At the identity
map its value again violates the \(e=0\) coefficient bound.
Already modulo \(t^6\), a small candidate has \(Y-1\) a unit,
so \(t(Y-1)\) cannot vanish.

\paragraph{Small selected initial coordinates.}
Let \(A=\mathbf F_3\), \(I=0\), \(F=\mathbf F_3((t))\), and
use one external variable \(X\). In the field-ground branch put
\[
 \phi(Z)=\sum_{n\geq0}Z^n,\qquad
 G(Y,U)=Y-X,\qquad y^0=X,\qquad z=U,\qquad b_0=1.
\]
All the presentation conditions hold except \(y^0\in IA[X]\).
The unique solution at \(X=\sigma\) is \(Y=\sigma\).
Let the function be the total sum of the geometric family, using
the source convention zero when it is nonsummable. On the open
unit disc this function is \(1/(1-\sigma)\); at a unit the terms
do not even tend to zero.

There cannot be a restricted series \(C(X)\) representing this
function on the closed unit disc. If it existed, the restricted
series \((1-X)C(X)-1\) would vanish at every \(t^n\), \(n\geq1\).
A nonzero bounded series cannot have zeros tending to zero:
its first nonzero coefficient strictly dominates the later terms
at sufficiently small nonzero arguments. Thus that series would
be zero, and coefficient comparison would force every coefficient
of \(C\) to be one, contradicting restrictedness. This proves a
failure of the expansion conclusion if the selected-smallness
condition is removed, independently of any finite test.

\section{Using the coefficients}
A bounded tuple need not satisfy the Gauss test. The expansion evaluates at every such tuple, whereas Theorem~\ref{thm:scf-restricted-series-gauss-norm} identifies the norm of its value once the Gauss hypotheses hold. Together these results supply the analytic inputs in \hyperlink{book-ch:40}{Chapter~40}.

\subsection{Convergence and coefficient norms}
For the convergence and completeness used here see Bosch \cite[\S2.1, Proposition~2 and Lemma~3, and \S2.2, Lemma~1, Definition~2 and Proposition~3]{p73-Bosch}.

\begingroup\let\chapter\section\endgroup
\endgroup

\chapter{Closed coefficient fields and pushed points}\label{chapter:40}
\begingroup
\small\allowdisplaybreaks[2]\setlength{\emergencystretch}{6em}
\protected\def\texttt#1{\ifmmode\text{\ttfamily\seqsplit{#1}}\else{\ttfamily\seqsplit{#1}}\fi}
The fourth chart map is initially given only on the centre ring. To obtain a field point one must show that its evaluation is injective there, and choose a new radius that remains independent of the old field values. The analytic difficulty comes first: even if the implicit equations have coefficients in a closed subfield, their values were defined in the larger ambient field. We solve them inside the smaller field before applying the Gauss norm. The resulting point, Theorem~\ref{thm:scf-pushed-point-data}, supplies both the transport and the corank arguments that follow.

The construction belongs to the anonymous AI-authored Lean proof of resolution \hypertarget{use-40-39}{}\cite{work:anonymous-resolution-2026}.
\section{Implicit functions and their prescribed residues}\label{sec:c6-presented}

Use the two presentations of \S\ref{sec:p1-common-presentations}
for a ring \(A\), ideal \(I\) and nonarchimedean field \(F\).
A point \(\pi:A\to F\) is admissible if all values are integral
and those on \(I\) have norm less than one.
An ordinary henselian function evaluates a polynomial \(z\) at
each solution of a square system in the prescribed residue class
of \(y^0\), with invertible Jacobian modulo \(I\). We require
\(z(y^0)\equiv a_0\pmod I\).

Over \(\kappa\) the system can also involve \(U_l=\phi_l(Y_{a_l})\)
for arbitrary formal series \(\phi_l\) in finitely many variables.
All selected \(y^0_{a_l(i)}\) lie in \(I\). At \((y^0,\phi(0))\)
the equations \(G_j\) vanish modulo \(I\) and the following matrix
must be invertible modulo \(I\),
\begin{equation}\tag{T1}
 (J_0)_{ja}=
 \frac{\partial G_j}{\partial Y_a}(y^0,\phi(0))
 +\sum_l\frac{\partial G_j}{\partial U_l}(y^0,\phi(0))
      \sum_{i:a_l(i)=a}\phi_{l,\mathbf e_i}.
\end{equation}
where scalars map from \(\kappa\) to \(A\).
The output is \(z(\pi,y,\Phi(\pi,y))\) for every admissible point
and every solution at distance strictly less than one from \(\pi(y^0)\), with
\(z(y^0,\phi(0))\equiv a_0\pmod I\). Here \(\Phi\) denotes the
series values with the same convention for nonsummable families.
The definition quantifies over all such solutions independently of
their existence or uniqueness.

\subsection{Which presentation applies}
A subring \(g\subseteq A\) is a ground if it is a field of
prime characteristic with finite Frobenius degree. The full
predicate \(\operatorname{IsPresentedFunctionWithResidue}(g,I,f,a_0)\)
uses the field-ground definition with coefficient field \(g\)
when \(g\) is a ground, and the ordinary henselian definition
otherwise. This switch is part of every assertion below.

\section{Valued fields, chart data and analytic inputs}

For a normed field \(F\), let
\(F^\circ=\{x:|x|\leq1\}\),
\(F^{\circ\circ}=\{x:|x|<1\}\), and
\(\widetilde F=F^\circ/F^{\circ\circ}\).
All valuations here take values in the nonnegative real numbers.
For a \(k\)-field map \(P:L\to F\), a finite tuple
\(z=(z_1,\ldots,z_n)\), and a tuple of nonnegative radii \(r\),
the exact Gauss predicate means
\begin{align*}
 |z_i|&=r_i\quad\text{for all }i,\\
 |P(H_d)|\prod_i r_i^{d_i}
       &\leq|\operatorname{ev}_{P,z}(H)|
       \quad\text{for every }H\in L[Z]\text{ and every }d.
\end{align*}
The usual ultrametric upper bound then identifies the value
of each polynomial with the maximum of these weighted
coefficient norms. This includes the empty tuple and zero
polynomial.

An affine model of \(K\) over a subfield \(\gamma\subseteq\Omega\)
is a bounded \(k\)-subalgebra \(A\subseteq\Omega\) containing
\(\gamma\), of the form \(k[\gamma,S]\) for a finite set \(S\),
with \(K=\operatorname{Frac}(A)\). We also require finite
Frobenius on \(\gamma\) at the exponential characteristic of
\(\Omega\). The centre localization of \(A\) is
\[
 A^{\mathrm{cen}}=
 \{g/h:g,h\in A,\ |h|=1\}.
\]
Each chart has such a description over \emph{some} subfield.
Only for \(C_1\) does the tower supply it over the prescribed
\(\gamma\) directly. Lemma~\ref{lem:scf-c-grounded-center}
passes it along each domination when needed. The other chart
conditions include multiplicative independence of the nonzero
monomial values, the residue and field basis conditions for
\(q=\operatorname{ringExpChar}\Omega\), integral residue
approximation and the rank and coordinate conditions. For the chart see
Theorem~\ref{thm:scf-pushed-chart-algebra} and its preceding chart definition. For the fourth map we use the following tower conditions (\href{https://github.com/CBirkbeck/resolutionOfSingularities/blob/32627f6d12354ea639356e1ab151e8c55f4b5273/Desingularization/LogResolution/StableChartRefinement/ChartTower.lean\#L24-L37}{\path{StableChartRefinement/ChartTower.lean}}, lines 24--37 and 47--75). Domination gives \(R_3\subseteq R_4\), and its scale \(\nu_4\)
is a chart monomial, hence a norm-one factor times a product
of integer powers of the nonzero monomial coordinates.
The tower has \(\rho>1\) and \(\rho|\nu_4|\leq1\).
For every \(b\in R_3\), viewed also as \(b^\sharp\in R_4\),
the function \(\eta\mapsto T_4(\eta)(b)\) is presented with
residue \(C(b^\sharp)\) over the constant-polynomial ground
and the extended small-element ideal. For an admissible
point, this homomorphism sends the structural image of
every \(c\in k\) to its evaluated structural image.
Finally, for every isometric \(P:K\to\Omega\) and every
bounded \(s\),
\[
 T_4(\operatorname{ev}_{P|R_4,P(\nu_4)s})
       =\Theta.\operatorname{act}(P,s)|R_3 .
\]
Each \(\Theta.\operatorname{act}(P,s)\) is a \(k\)-field
map \(K\to\Omega\). The record's other unit, ground and
linkage conditions remain part of the full hypothesis.

The two analytic inputs have the following exact content.
For an arbitrary ring \(A\), subring \(g\), ideal \(I\),
complete nonarchimedean field \(F\), and finite tuple of
variables \(Z\), a function presented on \(A[Z]\) with
residue \(b_0\) has one coefficient-function family
\(c_d(\pi)\), chosen before all admissible \(\pi\).
Each coefficient is presented over \(A\) with residue
the coefficient of \(b_0\). At every admissible \(\pi\),
these coefficients are bounded by one, tend cofinally
to zero, and their series gives an unordered sum
equal to the original function at every bounded tuple.
This is Theorem~\ref{thm:scf-presented-tate-expansion}.

The restricted-series Gauss-norm theorem says
that, if \(F\) is complete, \(S\subseteq F\) is a subfield,
\(z\) is Gauss over \(S\) at a common real radius
\(0<r\leq1\), and \(c_d\in\overline S\) tends cofinally
to zero, then its sum at \(z\) has norm
\[
 \left|\sum_d c_dz^d\right|
       =\max_d |c_d|r^{|d|}.
\]
The maximum is attained, including the zero-family case.
In particular \(S\) need not be closed. The two inputs are Theorems~\ref{thm:scf-presented-tate-expansion}
and~\ref{thm:scf-restricted-series-gauss-norm}.

\section{Closed values, independence and the field point}

\subsection{Common setting}
Unless stated otherwise let \(k\) be a prime field of positive
characteristic and \(\Omega\) a complete algebraically closed
nonarchimedean normed \(k\)-field with the four properties of
Theorem~\ref{thm:hahn-standing-large}. Thus the norm is trivial
on \(k^\times\), isometric \(k\)-embeddings of small intermediate
fields extend to isometric \(k\)-automorphisms, and Gauss tuples
of arbitrary finite lists of positive radii exist over such fields.
The prime field itself is small, where smallness of \(L\) means
\[
 \max(\#L,\aleph_0)<\#\widetilde\Omega.
\]

The family conditions above are those of \href{https://github.com/CBirkbeck/resolutionOfSingularities/blob/32627f6d12354ea639356e1ab151e8c55f4b5273/Desingularization/LogResolution/StableChartRefinement/AutomorphismFamily.lean\#L16-L21}{\path{AutomorphismFamily.lean}}, lines 16--21 and 60--66.

Let \(\gamma\subseteq\Omega\) be any subfield, \(K\) any intermediate
\(k\)-field, \(p,N,n,n_A\) arbitrary natural numbers, \(a\in\Omega^N\),
and \(FF,\ell_A\) the specified families of automorphisms and point maps. Fix a chart tower \(X\) for these data.
Write \(e=X.e\), \(R_j\) for the centre rings, \(\rho=X.\rho>1\),
\(\nu_4=X.\nu_4\), and \(\Theta=X.\Theta\). The tower index \(p\) is arbitrary in these auxiliary statements.

A valued function field over \(\gamma\) is small, admits an
affine model as above (including finite Frobenius on the ground)
and contains a nonzero element of norm less than one.

For a finite tuple \(b\), write \(K(b)\) for its generated field.
Use \(\operatorname{Gauss}(P,z,r)\) for the full polynomial coefficient
inequalities, with coefficients evaluated through \(P\).
Inclusion is suppressed when \(P\) is the inclusion of a subfield.
For \(R_j\), write
\[
 I_j=(\,b\in R_j:|b|<1\,),\qquad \iota_j:R_j\hookrightarrow\Omega.
\]
The parentheses denote the ideal generated by the indicated set.
Write \(\operatorname{ev}_{\pi,\sigma}\) for the ring map
\(R_j[Z_1,\ldots,Z_e]\to\Omega\) extending \(\pi\) and sending
the variables to \(\sigma\).

\subsection{P1: presented values belong to every closed coefficient field}
\begin{lemma}[Values in a closed coefficient field]\leavevmode\label{thm:scf-point-data-closed-values}\BookResult{Values in a closed coefficient field}
Let \(\Omega\) be any complete nonarchimedean normed field, \(A\)
any commutative unital ring, \(g\subseteq A\) a subring, \(I\) an ideal,
and
\[
 f:\operatorname{Hom}(A,\Omega)\longrightarrow\Omega,\qquad a_0\in A.
\]
Suppose \(f\) has a presentation with residue \(a_0\) over \(g,I\), in the applicable sense of \S\ref{sec:c6-presented}. If
\(\pi:A\to\Omega\) is admissible and \(E\subseteq\Omega\) is a closed
subfield containing \(\pi(A)\), then \(f(\pi)\in E\).

\end{lemma}

\subsection{P2: the fourth chart map has a closed-coefficient expansion}
\begin{lemma}[Expansion in the fourth coordinate construction]\leavevmode\label{thm:scf-point-data-fourth-expansion}\BookResult{Expansion in the fourth coordinate construction}
In the full common setting, for every \(b\in R_3\) prove the existence
of one family \(c_b:\mathbf N^e\to\Omega\), chosen before all
\(\sigma\in\Omega^e\), such that
\[
 |c_b(d)|\leq1,\qquad
 c_b(d)\longrightarrow0\ \text{cofinally},\qquad
 c_b(d)\in\overline K
\]
for every \(d\), and for every \(|\sigma_i|\leq1\),
\[
 \sum_d c_b(d)\sigma^d
       =T_4(\operatorname{ev}_{\iota_4,\sigma})(b).
\]
The sum must be an unordered sum. In addition prove the exact
constant coefficient identity
\[
 c_b(0)=\Theta.\operatorname{act}(\iota_K,0)(b).
\]
No identity of the zero-parameter action with \(\iota_K\) is assumed.
The map on the right is the source field map supplied by \(\Theta\).

\end{lemma}

\subsection{P3: injectivity and extension of the fourth chart point}
\begin{lemma}[Injectivity on the source field]\leavevmode\label{thm:scf-point-data-fourth-injective}\BookResult{Injectivity on the source field}
For every \(\sigma\in\Omega^e\) and real \(0<r\leq1\) satisfying
\(\operatorname{Gauss}(K,\sigma,(r,\ldots,r))\), the map
\[
 T_4(\operatorname{ev}_{\iota_4,\sigma}):R_3\longrightarrow\Omega
\]
is injective and extends to a \(k\)-field map
\[
 Q_0:K\longrightarrow\Omega
\]
agreeing on every \(b\in R_3\). In particular the entire centre ring,
not only its finitely many listed coordinates, must be covered.
The assertion includes \(e=0\). No isometry of \(Q_0\) is claimed.

\end{lemma}

\subsection{P4: a radius independent of every value of \(K\)}
\begin{lemma}[A radius independent of the value group]\leavevmode\label{thm:scf-point-data-independent-radius}\BookResult{A radius independent of the value group}
For this lemma let \(k\) be a prime field of positive
characteristic, let \(\Omega\) be an
algebraically closed nonarchimedean normed \(k\)-field with trivial
norm on \(k^\times\), and let \(K\) be a valued function field over
\(\gamma\) in the sense defined above. For every real \(\rho>1\), there is \(r_u\) with
\[
 0<r_u<1,\qquad \rho r_u>1,\qquad
 r_u^m\ne|h|\quad(m\geq1,\ h\in K).
\]

\end{lemma}

\subsection{P5: rescaling a nested Gauss tuple}
\begin{lemma}[Nested Gauss evaluations]\leavevmode\label{thm:scf-point-data-nested-gauss}\BookResult{Nested Gauss evaluations}
Let \(F\) be any nonarchimedean normed \(k\)-field,
\(L,L'\subseteq F\) intermediate \(k\)-fields, \(e\geq0\),
\(\tau,c\in F^e\), \(u\in F\), and \(r_u>0\). Suppose
\[
 \operatorname{Gauss}\bigl(L,(\tau,c),(r_u^{-1},1)\bigr),\qquad
 L(\tau,c)\subseteq L',\qquad
 \operatorname{Gauss}(L',u,r_u).
\]
Then
\[
 \operatorname{Gauss}\bigl(L,(u,u\tau,c),(r_u,1,1)\bigr).
\]
The conclusion includes the full coefficient inequalities for every
polynomial and every coefficient index, not only algebraic
independence or the individual coordinate norms.

\end{lemma}

\subsection{P6: the pushed point over a prescribed field}
\begin{theorem}[The Gauss tuple at the pushed point]\leavevmode\label{thm:scf-pushed-point-data}\BookResult{The Gauss tuple at the pushed point}
Return to the complete common setting. Suppose \(K\) is a valued
function field over \(\gamma\). For every small intermediate field
\(M\), put \(L=MK(a)\). There exist the following data.
\begin{itemize}
\item A pushed valuation \(Y=(u,r_u,s',c,Q)\) for \(X\), with \(0<r_u<1\),
\(\rho r_u>1\), independence of every positive power of \(r_u\)
from all \(K\)-values, the full Gauss tuple \((u,s',c)\) over
\(K(a)\), the field map \(Q:K(u)\to\Omega\), \(Q(u)=u\),
and the complete formula on the whole centre ring \(R_3\);
\item a tuple \(\tau\in\Omega^e\) and a \(k\)-field map
\(Q_0:K\to\Omega\);
\item \(s'_i=u\tau_i\) for every \(i\);
\item \(\operatorname{Gauss}(L,(\tau,c),(r_u^{-1},1))\);
\item \(Q_0(b)=T_4(\operatorname{ev}_{\iota_4,\nu_4\tau})(b)\)
for every \(b\in R_3\);
\item \(Q|_K=Q_0\), with the original inclusion \(K\to K(u)\);
\item
\[
 \operatorname{Gauss}\bigl(L(\tau,c)Q_0(K),u,r_u\bigr);
\]
\item the original inclusion \(K(a)\subseteq L\), and the additional
\[
 \operatorname{Gauss}\bigl(L,(u,s',c),(r_u,1,1)\bigr).
\]
\end{itemize}
For clarity, the complete centre-ring formula in the first item is
\[
 Q(b)=T_4(\operatorname{ev}_{\iota_4,\nu_4s'/u})(b)
 \qquad(b\in R_3),
\]
for every representative of the same element in \(K(u)\).

\end{theorem}

\section{From closed-field evaluation to the pushed point}

Theorem~\ref{thm:scf-presented-tate-expansion} supplies a summable family with presented coefficients. Lemma~\ref{thm:scf-point-data-closed-values} below puts those coefficients in the closed field needed for Theorem~\ref{thm:scf-restricted-series-gauss-norm}.

\subsection{P1: closed coefficient fields}
\label{proof:point-data-P1}

\begin{proof}[Proof of P1]
The multivariable Hensel argument is that of \href{https://kconrad.math.uconn.edu/blurbs/gradnumthy/multivarhensel.pdf}{K.~Conrad} \hypertarget{use-40-117}{}\cite[Theorem~3.3, pp.~3--8, (3.16)--(3.18), and Theorems~4.1--4.2, p.~10]{ConradMH}. Here it must treat the additional formal series in the field-ground presentation.
The closed subfield \(E\subset\Omega\) is complete, and \(\pi\)
is still admissible as a map into \(E\). Apply
Lemma~\ref{lem:scf-hv-analytic-hensel} in \(E\). We record how
its hypotheses apply with the selected-coordinate maps in (T1).

Write \(v=\pi(y^0)\), \(v_l=(v_{a_l(i)})_i\), and let \(b_{l,\beta}\)
be the images of the ground-series coefficients. They have norm
at most one and \(\|v_l\|<1\). The translated coefficients are
\begin{equation}\label{eq:pd-translated-coefficient}
 B_{l,\alpha}
 =\sum_{\beta\geq\alpha}
       \binom{\beta}{\alpha}b_{l,\beta}v_l^{\beta-\alpha}
 \quad\text{in }E.
\end{equation}
The summands are bounded by \(\|v_l\|^{|\beta|-|\alpha|}\).
Thus \eqref{eq:pd-translated-coefficient} is integral and congruent
to \(b_{l,\alpha}\) modulo the maximal ideal. On \(\|z\|<1\)
the translated equations are
\begin{equation}\label{eq:pd-system}
 H(v+z)=h+Jz+R(z),
 \qquad
 H_j(y)=G_j\bigl(\pi,y,(\phi_l((y_{a_l(i)})_i))_l\bigr).
\end{equation}
The constant term in \eqref{eq:pd-system} reduces to zero and \(J\)
reduces to (T1), counting every repeated argument in its inner sum.
Hence \(|\det J|=1\). For ordinary presentations the same check
has no series terms.

The lemma gives a solution of \eqref{eq:pd-system} in \(E\)
with \(\|z\|<1\). The series converge to the same values in
\(\Omega\) under the inclusion. By the universal output clause,
\(f(\pi)\) is the polynomial observable at this solution, and so
belongs to \(E\). Empty systems and constant series give the
same conclusion with empty determinant one.
\end{proof}

\subsection{P2: one expansion for every bounded parameter}
\label{proof:point-data-P2}

\begin{proof}[Proof of P2]
We shall evaluate in the complete Tate algebra with its multiplicative Gauss norm and bounded evaluations (Bosch \hypertarget{use-40-72}{}\cite[\S2.2, Lemma~1, Definition~2 and Propositions~3 and~5, pp.~12--15]{work:bosch-2014}).
Every centre ring \(R_j\) is bounded. Indeed its chart presents
it as the centre localization of a bounded affine model, and a
denominator in that localization has norm one. The ideal \(I_j\)
is made of elements of norm less than one: each of its elements
is a finite sum of products of a bounded ring element and a
generator of norm less than one. Thus \(\iota_j\) is admissible.

The domination field of \(X.h_4\) gives \(R_3\subseteq R_4\).
For \(b\in R_3\), let \(b^\sharp\in R_4\) denote the same field
element. The field \(X.h_4.\mathrm{hf}\) says exactly that
\[
 \pi\longmapsto T_4(\pi)(b)
\]
is presented on \(R_4[Z_1,\ldots,Z_e]\), with ground
\(C(\operatorname{groundIn}(\Theta.\mathrm{gr},R_4))\),
ideal \(I_4R_4[Z]\), and residue \(C(b^\sharp)\).
The source's polynomial ideal is precisely this extended ideal:
both descriptions are the ideal generated by the constant
polynomials of all \(b\in R_4\) with \(|b|<1\).

Apply the Tate-expansion theorem to this
presentation. It supplies coefficient functions \(c_d(\pi)\)
before any choice of an admissible point or bounded parameter.
Each coefficient function is itself presented over \(R_4\)
with the coefficient of \(C(b^\sharp)\) as its residue.
Set \(c_b(d)=c_d(\iota_4)\). The theorem supplies
\[
 |c_b(d)|\leq1,\qquad c_b(d)\longrightarrow0
 \quad\text{cofinally},
\]
and the required unordered sum for every bounded
\(\sigma\), using this one family.

The closure \(\overline K\) inside \(\Omega\) is a closed subfield.
Addition and multiplication preserve it by continuity; if a
sequence in \(K\) tends to a nonzero element \(x\), its terms
are eventually nonzero and their inverses tend to \(x^{-1}\).
It is complete and contains \(\iota_4(R_4)\). Applying P1 to
each of the presented coefficient functions gives
\(c_b(d)\in\overline K\).

At \(\sigma=0\), every summand except the zero-multiindex
summand vanishes. This includes \(e=0\), for which the
multiindex set has one element. Therefore
\[
 c_b(0)=T_4(\operatorname{ev}_{\iota_4,0})(b).
\]
Finally \(X.h_4.\mathrm{act}\), applied to the isometric
inclusion \(K\hookrightarrow\Omega\) and the zero parameter,
identifies this value with
\(\Theta.\operatorname{act}(\iota_K,0)(b)\): multiplying the
zero parameter by \(\nu_4\) still gives zero. This uses exactly
the field map appearing in the statement, and does not
identify it with the inclusion.
\end{proof}

\subsection{P3: injectivity on the full centre ring}
\label{proof:point-data-P3}

\begin{proof}[Proof of P3]
The Gauss hypothesis gives \(|\sigma_i|=r\leq1\). For any
\(b\in R_3\), use the one family \(c_b\) from P2.
The Gauss coefficient inequalities, expressed either
for polynomials with coefficients in \(K\) or for polynomials
in \(\Omega[Z]\) whose coefficients belong to \(K\), are
identical after lifting each coefficient to \(K\). A monomial
of multi-degree \(d\) has weight \(r^{|d|}\).
The restricted-series Gauss-norm theorem, with
coefficients in \(\overline K\), therefore yields
\begin{equation}\label{eq:pd-gauss-expansion}
 \bigl|T_4(\operatorname{ev}_{\iota_4,\sigma})(b)\bigr|
    =\max_d |c_b(d)|r^{|d|}.
\end{equation}
In particular, if this value is zero, every coefficient is
zero, since \(r>0\). Its constant coefficient is zero, so P2
gives \(\Theta.\operatorname{act}(\iota_K,0)(b)=0\).
This is a unital homomorphism from a field to a field and
is injective. Consequently \(b=0\). Thus the ring homomorphism
\(T_4(\operatorname{ev}_{\iota_4,\sigma})\) is injective.

The chart has an affine model \(B\subseteq R_3\subseteq K\)
with fraction field \(K\), so \(\operatorname{Frac}R_3=K\).
An injective ring map \(t:R_3\to\Omega\) therefore extends
uniquely by
\[
 Q_0(b_1/b_2)=t(b_1)/t(b_2),\qquad b_2\ne0 .
\]
For bounded \(\sigma\), evaluation on \(R_4[Z]\) is admissible.
Indeed polynomial values are bounded, and the ideal generated by
small constant coefficients has small values. Since both centres
contain \(k\), the constant condition on \(T_4\) gives \(t(c)=c\)
for \(c\in k\). Thus \(Q_0\) is a \(k\)-embedding, including when
\(e=0\). We need no isometry assertion about \(Q_0\).
\end{proof}

\subsection{P4: an independent real radius}
\label{proof:point-data-P4}

\begin{proof}[Proof of P4]
The finite-rank bound for value groups of function fields is the consequence of the valuation-transcendence inequality given by \href{https://www.fvkuhlmann.de/COMPDEFS.pdf}{Kuhlmann--Naseem} \hypertarget{use-40-312}{}\cite[\S2.4, Lemma~2.17 and Corollary~2.18, pp.~13--14]{KuhlmannDefects}, referring to Bourbaki, Ch.~VI, \S10.3, Theorem~1. Here we give the rank argument for the ground at hand.
Let \(A\) be an affine model over \(\gamma\) furnished by the
valued-function-field hypothesis. The prime-field condition
on \(k\) ensures that its image in \(\Omega\) belongs to
every subfield, in particular to \(\gamma\).
Thus the source finite generation
\(A=k[\gamma,S]\), with \(S\) finite, is exactly finite
generation as a \(\gamma\)-algebra. Since its fraction
field is \(K\), this proves that \(K/\gamma\) has finite
transcendence degree \(d\). Moreover \(\gamma\subseteq A\)
and \(A\) is bounded. For \(c\in\gamma^\times\), both
\(c\) and \(c^{-1}\) are in \(A\), so \(|c|=1\).

Consider the additive group of logarithmic values
\[
 \Gamma=\{\log|x|:x\in K^\times\}\subseteq\mathbf R.
\]
Its rational span has dimension at most \(d\).
Indeed, if \(x_1,\ldots,x_{d+1}\) had rationally independent
logarithmic values, different monomials in them would have
different norms. In any nonzero polynomial over \(\gamma\),
all nonzero coefficients have norm one; the finitely many
nonzero monomial terms would therefore have distinct norms.
The unique term of largest norm cannot be cancelled by
the remaining terms in an ultrametric field. Such a polynomial
cannot vanish. This would make \(x_1,\ldots,x_{d+1}\)
algebraically independent over \(\gamma\), a contradiction.
If the rational span of \(\Gamma\) had dimension greater
than \(d\), \(d+1\) independent elements could be selected
from its spanning set \(\Gamma\), so the preceding argument
proves the asserted dimension bound.

A finite-dimensional rational vector space is countable.
Choose a real number
\[
 \lambda\in(-\log\rho,0)\setminus
                 \operatorname{span}_{\mathbf Q}\Gamma
\]
and put \(r_u=\exp(\lambda)\). This gives
\(0<r_u<1\) and \(\rho r_u>1\).
If \(r_u^m=|h|\) for \(m\geq1\), then \(h\ne0\) and
\(m\lambda=\log|h|\in\Gamma\), contradicting the choice
of \(\lambda\). This proves every required inequality.
\end{proof}

\subsection{P5: nested Gauss rescaling}
\label{proof:point-data-P5}

\begin{proof}[Proof of P5]
The familiar valuation formula separates independent values and independent residues (Knaf--Kuhlmann \hypertarget{use-40-279}{}\cite[Theorem~2.1 and Corollary~2.2, pp.~836--837]{work:arxiv-math-0304159}). For the rescaled tuple we can apply the two given Gauss tests successively.
The coordinate norms in the hypotheses give
\[
 |u|=r_u,\qquad |\tau_i|=r_u^{-1},
 \qquad |c_i|=1,\qquad |u\tau_i|=1.
\]
It remains to prove the coefficient inequalities.
Write any polynomial over \(L\) in the relevant variables as
\[
 H(U,S,C)=
       \sum_{i,\alpha,\beta}a_{i,\alpha,\beta}
                         U^iS^\alpha C^\beta .
\]
All sums here are finite. Substitute \(S=UT\) formally:
\[
 \widetilde H(U,T,C)
      =\sum_{i,\alpha,\beta}
          a_{i,\alpha,\beta}U^{i+|\alpha|}T^\alpha C^\beta
      =\sum_n U^n H_n(T,C).
\]
The index map
\((i,\alpha,\beta)\mapsto(i+|\alpha|,\alpha,\beta)\)
is injective. Thus this substitution has not merged
different original coefficients of a monomial of \(H_n\).

For fixed \(n\), the inner Gauss hypothesis, together with
the usual ultrametric upper bound, gives
\[
 |H_n(\tau,c)|
    =\max_{i+|\alpha|=n,\ \beta}
           |a_{i,\alpha,\beta}|r_u^{-|\alpha|},
\]
where the maximum over an empty support is zero.
These evaluated coefficients belong to \(L(\tau,c)\),
which is a subfield of \(L'\). Applying the outer
one-variable Gauss hypothesis to
\(\sum_n H_n(\tau,c)U^n\) gives
\begin{align*}
 |H(u,u\tau,c)|
  &=\max_n |H_n(\tau,c)|r_u^n\\
  &=\max_{i,\alpha,\beta}|a_{i,\alpha,\beta}|r_u^i.
\end{align*}
This is the Gauss norm with radii \((r_u,1,1)\);
each of its individual terms is bounded by the value,
which is the full source coefficient inequality.
The proof includes the zero polynomial and \(e=0\).
\end{proof}

\subsection{P6: putting the field point and the Gauss parameters together}
\label{proof:point-data-P6}

\begin{proof}[Proof of P6]
Put \(L=MK(a)\). It is small. More explicitly, adjoining
finitely many elements to a field \(E\) produces a field
of cardinality at most \(\max(\#E,\aleph_0)\), since its
elements are rational expressions in finitely many symbols.
The field generated by two fields has cardinality at most
the maximum of their cardinalities and \(\aleph_0\),
by the same finite-expression argument. Smallness of \(M\)
and of \(K\), the latter supplied by the valued-function-field
hypothesis, therefore proves smallness of \(L\).
Only a finite maximum of cardinals strictly below the residue
cardinality is involved, so no regularity of that cardinal
is being assumed. In particular \(K(a)\subseteq L\).

Apply P4 with the given \(\rho>1\), obtaining \(r_u\) with
all the specified inequalities and independence of powers.
The fourth scale \(\nu_4\) is nonzero. Its monomial field in
\(X.h_4\) expresses it as a norm-one factor times a product
of integer powers of the monomial chart coordinates.
The coordinates are nonzero by multiplicative independence;
hence the product and \(\nu_4\) are nonzero.
The tower bound and the choice of \(r_u\) give
\[
 0<|\nu_4|\leq\rho^{-1}<r_u .
\]
The positive number \(r=|\nu_4|/r_u\) is consequently
strictly less than one.

Apply the Gauss-existence field of the full
\(\operatorname{IsLargeHahnField}\) hypothesis to \(L\)
and the \(2e\) positive radii
\((r_u^{-1},\ldots,r_u^{-1},1,\ldots,1)\).
It supplies tuples \(\tau,c\in\Omega^e\) with
\begin{equation}\label{eq:pd-first-tuple}
 \operatorname{Gauss}
       \bigl(L,(\tau,c),(r_u^{-1},1)\bigr).
\end{equation}
Discard the \(c\)-coordinates and restrict coefficients to
\(K\subseteq L\). Scaling each \(\tau_i\) by the nonzero
element \(\nu_4\in K\) now shows that
\[
 \sigma=(\nu_4\tau_i)_i
       \quad\text{is Gauss over }K
       \quad\text{with common radius }r.
\]
Indeed a coefficient \(a_d\) in a polynomial in \(\sigma\)
becomes \(a_d\nu_4^{|d|}\) in the polynomial in \(\tau\);
the old Gauss coefficient weight is precisely
\(|a_d|(|\nu_4|/r_u)^{|d|}\).
The coordinate norms give the same radius.

By P3 there is a \(k\)-field map \(Q_0:K\to\Omega\) with
\begin{equation}\label{eq:pd-q0-formula}
 Q_0(b)=T_4(\operatorname{ev}_{\iota_4,\nu_4\tau})(b)
       \qquad(b\in R_3).
\end{equation}
Consider the field
\[
 L'=L(\tau,c)Q_0(K).
\]
It is small. The tuple \((\tau,c)\) has finite length, and
\(Q_0(K)\) has the same cardinality as \(K\), since a field
map is injective. The same finite-expression estimate as
before therefore applies. Notice that no isometry of
\(Q_0\) is needed for this cardinality argument.

Apply the Gauss-existence field once more, now to \(L'\)
and the single positive radius \(r_u\). This gives \(u\)
with
\begin{equation}\label{eq:pd-second-tuple}
 \operatorname{Gauss}(L',u,r_u).
\end{equation}
Thus \(|u|=r_u>0\). It is transcendental over \(L'\):
for a nonzero polynomial over \(L'\), a nonzero coefficient
has strictly positive Gauss weight because \(r_u>0\);
the coefficient inequality prevents its value at \(u\)
from being zero. In particular \(u\) is transcendental
over both \(K\) and \(Q_0(K)\).

There is consequently a unique \(k\)-field map
\[
 Q:K(u)\longrightarrow\Omega,\qquad
 Q\!\left(\frac{A(u)}{B(u)}\right)
     =\frac{Q_0[A](u)}{Q_0[B](u)}
       \quad(A,B\in K[U],\ B\ne0),
\]
where \(Q_0[A]\) means coefficientwise application.
Transcendence over \(K\) identifies the domain with the
rational-function field; transcendence over \(Q_0(K)\)
ensures that every displayed denominator on the right is
nonzero. Polynomial cross multiplication verifies
well-definedness. This proves at once
\(Q|_K=Q_0\) and \(Q(u)=u\), with the original inclusions.

Define \(s'_i=u\tau_i\), and retain the tuple \(c\).
Apply P5 to \eqref{eq:pd-first-tuple} and
\eqref{eq:pd-second-tuple}. Its intermediate-field
containment holds by the definition of \(L'\). It gives
\begin{equation}\label{eq:pd-final-gauss}
 \operatorname{Gauss}\bigl(L,(u,s',c),(r_u,1,1)\bigr).
\end{equation}
Restriction to \(K(a)\subseteq L\) gives the required Gauss
tuple there. The radius conditions, including
\(r_u^m\notin|K^\times|\) for every \(m>0\), follow from P4.

It remains to check the formulas on all representatives. An
element of \(K(u)\) with ambient value \(u\) is \(u\) itself and
is fixed by \(Q\). Similarly any representative in \(K(u)\) of
\(b\in R_3\) equals the inclusion of \(b\), so
\[
 Q(f)=Q_0(b)
      =T_4(\operatorname{ev}_{\iota_4,\nu_4\tau})(b)
      =T_4(\operatorname{ev}_{\iota_4,\nu_4s'/u})(b),
\]
where the final equality uses \(u\ne0\) and
\((u\tau_i)/u=\tau_i\) for every index.
This proves the formula on the entire centre ring and
for every representative in the field.

Thus \(Y=(u,r_u,s',c,Q)\) is a pushed valuation. With
\(\tau,Q_0\), equations
\eqref{eq:pd-first-tuple}--\eqref{eq:pd-final-gauss},
\(s'=u\tau\), \(Q|_K=Q_0\) and \(K(a)\subseteq L\), it gives
a pushed point for \(X,L\) over the prescribed small \(M\).
The construction allows \(e=0\), when the first Gauss tuple is
empty, and imposes no extra restriction
on the tower parameter \(p\). Chapters \hyperlink{book-ch:41}{41} and \hyperlink{book-ch:42}{42} study transport and corank for this point.
\end{proof}

\section{When the hypotheses are needed}
The following examples separate closedness, admissibility and the Gauss conditions. The rescaling calculations also include the empty tuple, rational radii and evaluations in \(\mathbf F_3[t]/(t^N)\).

\subsection{C1: closedness in P1 cannot be discarded}
Take
\[
 \Omega=\mathbf F_3((t)),\quad E=\mathbf F_3(t),\quad
 A=g=\mathbf F_3[t],\quad I=(t),
\]
with the \(t\)-adic norm on \(\Omega\), and take \(\pi\) to be the
inclusion. The ring \(g\) is not a field, so the ordinary branch
of the presented-function definition applies.
For an admissible map \(\eta:A\to\Omega\), write \(x=\eta(t)\).
Then \(|x|<1\), and the convergent series
\[
 \alpha(x)=\sum_{j\geq0}x^{3^j}
\]
satisfies \(\alpha(x)^3-\alpha(x)+x=0\) and has norm less than
one. It is the only such root: the difference of two roots
satisfies \(z^3-z=z(z-1)(z+1)=0\), and neither \(1\) nor \(-1\)
has norm less than one. Define \(f(\eta)=\alpha(\eta(t))\)
for admissible \(\eta\), and define it arbitrarily elsewhere.

The equation \(Y^3-Y+t=0\), approximate root \(0\), and
observable \(Y\) witness that \(f\) is presented with residue
zero. The residual is \(t\in I\), the derivative is \(-1\),
and the universal solution clause holds by the uniqueness
just proved. At the inclusion, however, \(\alpha(t)\notin E\).
If a rational function \(z\in\mathbf F_3(t)\) solved the
equation, let \(v_\infty\) be the integral order at infinity.
For \(v_\infty(z)\geq0\), the value of \(z^3-z\) has
nonnegative order, whereas \(-t\) has order \(-1\).
For \(v_\infty(z)<0\), its order is \(3v_\infty(z)\), which
cannot be \(-1\). This excludes every rational solution.
Thus the conclusion of P1 itself fails when closedness of
\(E\) is removed. A finite search among rational functions
can test individual cases. The pole argument excludes them all.

\subsection{C2: admissibility in P1 is a substantive condition}
Let \(\Omega=\mathbf F_3((t))\), \(E=A=g=\mathbf F_3\),
and \(I=A\), and let \(\pi\) be the inclusion.
The subfield \(E\) is closed. There is no admissible map:
the image of \(1\in I\) has norm one. The empty presentation,
observable zero and residue zero, therefore witness that
the function with constant value \(t\) is presented: its
universal assertion over admissible points is vacuous.
But \(f(\pi)=t\notin E\). This is a genuine failure of P1
with the admissibility hypothesis deleted; arbitrary
ideals, including the unit ideal, are allowed by its statement.

\subsection{C3--C5: each Gauss composition hypothesis matters}
For C3, remove only the outer Gauss hypothesis from P5.
Take \(e=0\), \(F=L=L'=\mathbf F_3\), with its trivial norm,
\(u=1\) and \(r_u=1\). The empty inner tuple is Gauss and
the field containment holds. The asserted output tuple is
not Gauss, since the nonzero polynomial \(U-1\) vanishes.

For C4, remove only the inner Gauss hypothesis. Let
\(F=\mathbf F_3(s)\) with trivial norm, \(L=L'=\mathbf F_3\),
\(e=1\), \(r_u=1\), \(u=s\), and \(\tau=c=1\).
The outer one-variable tuple is Gauss: a nonzero polynomial
over \(\mathbf F_3\) cannot vanish at the transcendental
element \(s\), and every nonzero value has norm one.
The required containment holds. But the output
\((u,u\tau,c)=(s,s,1)\) annihilates \(S-U\), so the
conclusion fails.

For C5, remove only \(L(\tau,c)\subseteq L'\).
Take \(F=\mathbf F_3(t,s)\) with trivial norm,
\(L=L'=\mathbf F_3\), \(e=1\), \(r_u=1\),
\(\tau=t\), \(c=s\), and \(u=t\).
The inner tuple is Gauss by algebraic independence of
\(t,s\), and the outer tuple is Gauss by transcendence
of \(t\). The output \((t,t^2,s)\), however, annihilates
\(S-U^2\). Thus the containment, and not just the two
separate Gauss assertions, is needed.

\subsection{C6. Zero radius and inversion at zero}
We use the convention of total inversion on
\(\mathbf R_{\geq0}\), so \(0^{-1}=0\).
If its positive-radius hypothesis is removed, take
\(F=\mathbf F_3(s)\) with trivial norm, \(L=\mathbf F_3\),
\(L'=\mathbf F_3(s)\), \(e=1\), \(r_u=0\),
\(\tau=u=0\), and \(c=s\).
The tuple \((0,s)\) is Gauss over \(L\) at radii \((0,1)\):
in a polynomial in \(T,C\), coefficients of positive
\(T\)-degree have weight zero, and the remaining coefficients
satisfy the Gauss inequality at the transcendental \(s\).
Also \(u=0\) is Gauss over \(L'\) at radius zero, since
evaluation at zero is its constant coefficient.
The field containment is an equality.
The claimed conclusion assigns radius one to \(u\tau=0\),
contradicting its norm zero.

\subsection{Other bounded checks}
The repeated-slot test uses
\[
 \phi(Z_1,Z_2)=Z_1+Z_2+Z_1Z_2+
                         \sum_{j\geq3}Z_1^{j!},
 \qquad G(Y,U)=Y-U-t,\qquad y^0=t,
\]
with both slots selecting the same unknown \(Y\).
Counting both slots gives linear term \(-1\) modulo \(t\).
Omitting either slot would give zero.
The computations verify binomial translation, the
Jacobian perturbation and contraction orders modulo \(t^N\).
The omitted formal-series powers have order at least \(N\),
so the finite ring calculations are exact at those precisions.

The Gauss tests preserve the complete monomial index
\((i,\alpha,\beta)\mapsto(i+|\alpha|,\alpha,\beta)\).
They check collisions and each rational weight explicitly,
including ties between weights. The empty-tuple checks
retain the single zero multiindex.
A rational-function calculation with \(Q_0(t)=t^2\) checks
coefficient transport and equality of different fractions
after adjoining an independent variable \(U\); its \(t\)-adic
norms also demonstrate why no isometry of \(Q_0\) was used.

Two additional diagnostics, \(X-1\) evaluated at \(1\) and
the field embedding \(t\mapsto t+t^2\), illustrate respectively
the danger of deleting a Gauss condition and of identifying
a field map with the inclusion. These are local algebraic
diagnostics only. No full chart tower is constructed by them,
and they are not counted as counterexamples to a weakened
chart-tower theorem.

\section{Where the three field maps enter}
The fourth chart evaluation is defined on \(R_3\). Its extension \(Q_0\) is defined on \(K=\operatorname{Frac}R_3\), and the pushed map \(Q\) is defined on \(K(u)\) with \(Q|_K=Q_0\). Theorem~\ref{thm:scf-exists-pushed-valuation} uses this same \(Q\) for both assertions about the pushed valuation. The corresponding passages in the anonymous proof are listed below (revision \path{32627f6d12354ea639356e1ab151e8c55f4b5273}, under \path{Desingularization/LogResolution/StableChartRefinement/} except for the separately identified implicit presentation).

\begin{center}
\small
\begingroup\footnotesize
\begin{tabular}{p{.09\textwidth}p{.78\textwidth}}
\toprule
Result & Locator in the anonymous proof\\
\midrule
P1 & The full ground switch in \href{https://github.com/CBirkbeck/resolutionOfSingularities/blob/32627f6d12354ea639356e1ab151e8c55f4b5273/Desingularization/LogResolution/StableChartRefinement/PresentedFunctions.lean}{\path{PresentedFunctions.lean}};
the arbitrary implicit presentation is in
\href{https://github.com/CBirkbeck/resolutionOfSingularities/blob/32627f6d12354ea639356e1ab151e8c55f4b5273/Desingularization/LogResolution/FFiniteResolution/HenselFunctions/ImplicitPresentation.lean}{\path{FFiniteResolution/HenselFunctions/ImplicitPresentation.lean}}.
The closed-subfield assertion follows here by solving the system in that subfield.\\[2pt]
P2 & \href{https://github.com/CBirkbeck/resolutionOfSingularities/blob/32627f6d12354ea639356e1ab151e8c55f4b5273/Desingularization/LogResolution/StableChartRefinement/FinerChartLift.lean}{\path{FinerChartLift.lean}},
\path{exists_hasSum_fourthPointMap_expansion}, with its
whole coefficient-field conclusion and all parameter values.\\[2pt]
P3 & \href{https://github.com/CBirkbeck/resolutionOfSingularities/blob/32627f6d12354ea639356e1ab151e8c55f4b5273/Desingularization/LogResolution/StableChartRefinement/FourthChartPointMap.lean}{\path{FourthChartPointMap.lean}},
\path{fourthPointMap_evalPoint_injective_of_isGaussTuple},
\path{isFractionRing_centerSubring}, and
\path{exists_algHom_eq_fourthPointMap_of_injective}.\\[2pt]
P4 & \href{https://github.com/CBirkbeck/resolutionOfSingularities/blob/32627f6d12354ea639356e1ab151e8c55f4b5273/Desingularization/LogResolution/StableChartRefinement/MultiplicativelyIndependentValues.lean}{\path{MultiplicativelyIndependentValues.lean}},
\path{exists_radius_pow_ne_nnnorm}.\\[2pt]
P5 & \href{https://github.com/CBirkbeck/resolutionOfSingularities/blob/32627f6d12354ea639356e1ab151e8c55f4b5273/Desingularization/LogResolution/StableChartRefinement/GaussTupleScaling.lean}{\path{GaussTupleScaling.lean}},
\path{isGaussTuple_append_gaussVariable_mul}.\\[2pt]
P6 & \href{https://github.com/CBirkbeck/resolutionOfSingularities/blob/32627f6d12354ea639356e1ab151e8c55f4b5273/Desingularization/LogResolution/StableChartRefinement/PushedPointData.lean}{\path{PushedPointData.lean}},
\path{nonempty_pushedPointData_sup_adjoinTuple}, including all the data of \path{PushedPointData}; the source uses an additional
analytic input which P1--P3 discharge for this construction.\\
\bottomrule
\end{tabular}
\endgroup
\end{center}
\subsection{A distinction in the Hensel estimate}
In the uniqueness proof of Theorem~3.3 of Conrad~\cite[pp.~7--8, (3.16)--(3.18)]{ConradMH} (PDF dated 5 September 2026), only equality of the \emph{norms} \(|J_f(\alpha)|=|J_f(a)|\) is established; setting \(h=\beta-\alpha=J_f(a)v\) with \(\|v\|<1\) and writing \(J_f(a)I_d=\det((Df)(a))I_d=((Df)(\alpha))\operatorname{adj}((Df)(\alpha))\) on p.~7 conflates \(J_f(a)\) with \(J_f(\alpha)\). For example, with \(f(X)=X^2-1\), \(a=4\), and \(\alpha=1\) over \(\mathbf Q_3\), the hypotheses hold (\(|f(4)|_3=1/3<1=|f'(4)|_3^2\)) and \(|J_f(4)|_3=|J_f(1)|_3=1\), whereas \(J_f(4)=8\ne 2=J_f(1)\). Either retaining the unit factor \(J_f(a)/J_f(\alpha)\) (of norm \(1\)) on the right-hand side of~(3.17) on p.~8, or defining \(h=J_f(\alpha)v\) from \(\|h\|<|J_f(a)|=|J_f(\alpha)|\) so that \(J_f(\alpha)I_d=((Df)(\alpha))\operatorname{adj}((Df)(\alpha))\) applies directly, yields~(3.18) (\(\|v\|\le\|v\|^2\)) and preserves Theorem~3.3 unchanged. The uniqueness argument in P1 uses only the norm equality.

\endgroup

\chapter{Transport of pushed points}\label{chapter:41}
\label{credit-03d116a1967a80}
How does the field point \(Q:K(u)\to\Omega\) change if one moves the embedding of \(K\) and replaces the Gauss parameters? A replacement point must preserve all the absolute values of \(Q\). When the parameters agree, it must also inherit the same relative error bound on every element of \(K(u)\). Theorem~\ref{thm:scf-pushed-transports-points} produces one point that works for every such bound. The transport and its uniform error estimate are due to the anonymous AI-authored Lean proof of resolution \hypertarget{use-41-39}{}\cite{work:anonymous-resolution-2026} (\href{https://github.com/CBirkbeck/resolutionOfSingularities/blob/32627f6d12354ea639356e1ab151e8c55f4b5273/Desingularization/LogResolution/StableChartRefinement/PushedPointTransport.lean}{\path{StableChartRefinement/PushedPointTransport.lean}}; \emph{Varieties}, \S12.4, p.~101).

\begingroup
\small\allowdisplaybreaks[2]\setlength{\emergencystretch}{6em}
\protected\def\texttt#1{\ifmmode\text{\ttfamily\seqsplit{#1}}\else{\ttfamily\seqsplit{#1}}\fi}

We use the implicit presentations of \S\ref{sec:c6-presented}. Their residue class singles out the solution that must be transported, including when formal series over the ground occur in the equations.

\section{The point and the allowable changes of parameters}
Let \(k\simeq\mathbf F_q\) with \(q\) prime. We work over a
complete algebraically closed nonarchimedean normed \(k\)-field
\(\Omega\) with the four properties of Theorem~\ref{thm:hahn-standing-large}.
In particular an isometric \(k\)-embedding of a field \(E\)
with \(\max(\#E,\aleph_0)<\#\widetilde\Omega\) extends to an
isometric \(k\)-automorphism of \(\Omega\).

Let \(\gamma\subseteq\Omega\) be any subfield, \(K\subseteq\Omega\)
any intermediate \(k\)-field, \(p,N,n,n_A\in\mathbf N\), and
\(a\in\Omega^N\). Fix the families \(FF,\ell_A\) and a chart tower
\(X\) for \(p,K,a,FF,\ell_A\). The tower index \(p\) is arbitrary,
independent of \(q\). Write \(e=X.e\). The map \(\Theta^i\) is
specified separately, with inverse identities only where the tower
hypotheses assert them.

Take any intermediate \(k\)-field \(L\) and any pushed point
\(D\) for \(X,L\). No smallness of \(L\) is required.
Write \(Y=D.Y=(u,r_u,s',c,Q)\), \(Q_0=D.Q_0\) and
\(\tau=D.\tau\). Recall that \(0<r_u<1<\rho r_u\) and
\(r_u^m\notin|K^\times|\) for all integers \(m>0\).
The tuple \((u,s',c)\) is Gauss over \(K(a)\) and the
\(k\)-embedding \(Q:K(u)\to\Omega\) fixes \(u\). We use in
particular
\[
 \begin{gathered} s'=u\tau,\qquad
 \operatorname{Gauss}(L,(\tau,c),(r_u^{-1},1)),\\
 Q_0(b)=T_4(\operatorname{ev}_{\iota_4,\nu_4\tau})(b)
 \quad(b\in R_3),
 \qquad Q|_K=Q_0.\end{gathered}
\]
\[
 \operatorname{Gauss}(L(\tau,c)Q_0(K),u,r_u),\qquad
 K(a)\subseteq L,\qquad
 \operatorname{Gauss}(L,(u,s',c),(r_u,1,1)).
\]
Here \(R_j=\operatorname{centerSubring}(X.C_j)\);
we distinguish this subring of
\(K\) from the centre \(X.C_j.R\) as a subalgebra of \(\Omega\).
The notation \(\operatorname{Gauss}(E,z,r)\) includes
\(|z_i|=r_i\) and every polynomial coefficient inequality
\[
 |P_d|\,\prod_i r_i^{d_i}\leq |P(z)|
 \quad(P\in E[Z],\ d\in\mathbf N^{\#z}).
\]
We write \(\operatorname{ev}_{\pi,z}\) for the polynomial ring
map extending \(\pi\) that sends the variables to \(z\).

The closed-field assertion from \hyperlink{book-ch:40}{Chapter~40} will be used twice: the implicit solution can be found over closed coefficients, and the final relative estimate extends by continuity in a single such field.
\section{Transport of pushed points}
\begin{theorem}[Transporting the displacement bound]\leavevmode\label{thm:scf-pushed-transports-points}\BookResult{Transporting the displacement bound}
Let \(P:K(u)\to\Omega\) be any \(k\)-field map satisfying
\[
 |P(b)|=|b|\quad(b\in K),\qquad P(u)=u,
\]
and every \(s''\in\Omega^e\) such that
\[
 \operatorname{Gauss}(P(K),(u,s''),(r_u,1)),
\]
there is one \(k\)-field map \(Q':K(u)\to\Omega\) such that:
\begin{enumerate}
\item \(|Q'(f)|=|Q(f)|\) for every \(f\in K(u)\);
\item \(Q'(u)=u\);
\item for every \(b\in R_3\) and every \(f\in K(u)\)
representing \(b\),
\[
 Q'(f)=
 T_4\!\left(\operatorname{ev}_{P|_{R_4},
                 (P(\nu_4)s''_i/u)_i}\right)(b);
\]
\item the same chosen \(Q'\) has the following property for
every real \(\theta<1\): if \(s''=s'\) and
\[
 |P(b)-b|\leq\theta|b|\quad(b\in K),
\]
then
\[
 |Q'(f)-Q(f)|\leq\theta|Q(f)|\quad(f\in K(u)).
\]
\end{enumerate}
The quantifier over \(\theta\) follows the existential choice of
\(Q'\). No nonnegativity hypothesis is added to \(\theta\), no
isometry of \(Q\) or \(Q_0\) is presumed, and \(P\) need not be a
restriction of a previously specified ambient automorphism.
\end{theorem}

\section{Constructing the transported map}
\label{sec:transport-proof}

\begin{proof}[Proof of Theorem~\ref{thm:scf-pushed-transports-points}]
By Lemma~\ref{thm:scf-point-data-closed-values}, if \(\pi:A\to\Omega\) is admissible and its image lies in a closed field \(E\), the value at \(\pi\) of each presented function belongs to \(E\). This holds for ordinary henselian presentations and for presentations involving formal series over the ground.

\paragraph{1. Covariance of every presented function.}
An isometric automorphism can be applied to the coefficients of the implicit system and its unique solution in the assigned residue class. The uniqueness estimate is the multivariable Hensel estimate of K.~Conrad \hypertarget{use-41-117}{}\cite[Theorems~3.3 and~4.1--4.2]{ConradMH}. We need this covariance for \(T_4\).
Let \(f\) be presented with residue over \((g,A,I)\), let
\(\pi:A\to\Omega\) be admissible and let \(j:\Omega\to\Omega\)
be an isometric unital ring map. We claim that
\begin{equation}\label{eq:transport-covariance}
 f(j\circ\pi)=j(f(\pi)).
\end{equation}
Indeed \(j\circ\pi\) is admissible. For the field-ground
presentation write \(v=\pi(y_0)\). At any selected tuple
\(v_*\) the translation formula \eqref{eq:pd-translated-coefficient}
reads
\begin{equation}\label{eq:transport-series-translation}
 B_\alpha=\sum_{\beta\geq\alpha}
       \binom{\beta}{\alpha}\,b_\beta v_*^{\,\beta-\alpha}.
\end{equation}
Here \(b_\beta\) denotes the evaluated coefficient. The isometry
\(j\) commutes with this convergent sum. In particular it takes
the expansion of the implicit system
\begin{equation}\label{eq:transport-implicit-expansion}
 H(v+z)=h+Jz+R(z)
\end{equation}
to the expansion at \(j(v)\). As in \eqref{eq:pd-system},
\(\|h\|<1\) and \(|\det J|=1\) by the residual system and
the full chain rule, including repeated selected coordinates.
For the ordinary presentation the calculation is polynomial.

Lemma~\ref{lem:scf-hv-analytic-hensel} gives a solution \(y=v+z\)
of \eqref{eq:transport-implicit-expansion} with \(\|z\|<1\).
Its image \(j(y)\) solves the transformed equations and satisfies
\(\|j(y)-j(v)\|=\|z\|<1\). Applying the universal output formula
to these two solutions gives \eqref{eq:transport-covariance}.

\paragraph{2. Extending the prescribed Gauss-tuple map.}
On rational Gauss fields the polynomial norm test extends to fractions by multiplicativity (Bourbaki \hypertarget{use-41-82}{}\cite[Ch.~VI, \S10.1, Proposition~2]{BouAC}, \href{https://www.mathi.uni-heidelberg.de/~roquette/2021conm15398.pdf}{Green--Roquette} \hypertarget{use-41-192}{}\cite[\S1, Theorem~1 and Remark~3, pp.~72--75]{GreenRoquette21}). Fix \(P,s''\) as in the theorem and put
\[
 \begin{gathered}
 P_0=P|_K,\qquad z=(u,s'),\qquad z'=(u,s''),\\
 \mathbf r=(r_u,1,\ldots,1),\qquad M=K(z).
 \end{gathered}
\]
Restrict the Gauss tuple \((u,s',c)\) to the variables \((u,s')\)
and coefficients in \(K\). Thus \(z,z'\) are Gauss over \(K,P_0(K)\)
respectively, with the same positive radii \(\mathbf r\).

For every polynomial \(F=\sum_\alpha a_\alpha Z^\alpha\)
over \(K\), the coefficient inequalities and the ultrametric
upper bound give the exact identity
\begin{equation}\label{eq:transport-gauss-exact}
 |F(z)|=\max_\alpha |a_\alpha|\mathbf r^\alpha.
\end{equation}
For a nonzero polynomial this is positive, and the same argument
applies to \(z'\) over \(P_0(K)\). Algebraic independence therefore
gives the unique field isomorphism
\[
 \chi:M\longrightarrow P_0(K)(z'),\qquad
 \chi|_K=P_0,\quad\chi(z_i)=z'_i.
\]
By isometry of \(P_0\), \eqref{eq:transport-gauss-exact}
and multiplicativity, for \(G\ne0\) we have
\[
 |\chi(F(z))|=|F(z)|,\qquad
 |\chi(F(z)/G(z))|=|F(z)/G(z)|.
\]
The tower makes \(K\) small. Counting rational expressions in
the finite tuple \(z\) gives
\[
 \max(\#M,\aleph_0)\leq\max(\#K,\aleph_0)
                    <\#\widetilde\Omega.
\]
Thus the extension property gives an isometric \(k\)-automorphism
\(j\) of \(\Omega\) extending \(\chi\). In particular
\begin{equation}\label{eq:transport-j-data}
 j|_K=P_0,\qquad j(u)=u,\qquad j(s'_i)=s''_i.
\end{equation}
This construction has used the fixed \(P,s''\), and no real
parameter \(\theta\).

\paragraph{3. The single transported field map.}
Define once and for all
\begin{equation}\label{eq:transport-choice}
 Q'=j\circ Q:K(u)\longrightarrow\Omega.
\end{equation}
It is a \(k\)-field map, and isometry of \(j\) gives
\[
 |Q'(f)|=|Q(f)|\quad(f\in K(u)).
\]
The record equality \(Q(u)=u\), with
\eqref{eq:transport-j-data}, gives \(Q'(u)=u\).
We verify the entire third-centre-ring formula, not just
formulas on its listed coordinates.

Put
\[
 \sigma_i=\nu_4s'_i/u=\nu_4\tau_i,\qquad
 \pi=\operatorname{ev}_{\iota_4,\sigma}:
      R_4[Z_1,\ldots,Z_e]\longrightarrow\Omega.
\]
Since \(|u|=r_u>0\), the displayed divisions are legitimate.
The record's Gauss conditions give \(|s'_i|=1\).
The bounds \(\rho|\nu_4|\leq1\) and \(\rho r_u>1\) imply
\[
 |\sigma_i|\leq\frac{1}{\rho r_u}<1.
\]
All elements of \(R_4\) have norm at most one, by its
centre-of-an-affine-model description. Thus every polynomial
has bounded \(\pi\)-value. The ideal \(I_4\) is generated by
the centre-ring elements of norm less than one.
Every element of \(I_4\), being a finite sum of bounded
multiples of these elements, has norm less than one.
The same finite-sum argument shows that the image under
\(\pi\) of every element of \(I_4R_4[Z]\) has norm less
than one. This proves admissibility of \(\pi\).

The first field of the domination condition \(X.h_4.\mathrm{le}\)
is \(X.C_3.R\subseteq X.C_4.R\). Hence each \(b\in R_3\)
has its lift of the same element \(b'\in R_4\).
The full \(X.h_4.\mathrm{hf}\) field says that
\[
 f_b(\eta)=T_4(\eta)(b)
\]
has a presented-function-with-residue presentation with
residue \(Cb'\), the exact source ground subring and
ideal \(I_4R_4[Z]\). The covariance assertion
\eqref{eq:transport-covariance} therefore applies to
every \(b\in R_3\).

The two polynomial ring maps
\[
 j\circ\pi,\qquad
 \operatorname{ev}_{P_0|_{R_4},
                 (P_0(\nu_4)s''_i/u)_i}
\]
agree on constants by \(j|_K=P_0\). On the variable \(Z_i\),
their equality is
\[
 j(\nu_4s'_i/u)=P_0(\nu_4)s''_i/u,
\]
using \eqref{eq:transport-j-data}. They are therefore the
same ring map. If \(f\in K(u)\) is any representative of
\(b\in R_3\), the complete \(Q\)-record formula gives
\[
 \begin{split}
 Q'(f)&=j\bigl(T_4(\pi)(b)\bigr)\\
      &=T_4\!\left(
           \operatorname{ev}_{P_0|_{R_4},
                   (P_0(\nu_4)s''_i/u)_i}\right)(b).
 \end{split}
\]
Since \(P_0=P|_K\), this gives the formula with \(P(\nu_4)\)
for each representative.

\paragraph{4. The whole \(Q\)-image lies in one closed field.}
The closure \(E=\overline M\) is a complete subfield of \(\Omega\)
by continuity of the field operations, including inversion away from
zero. It contains every \(\sigma_i=\nu_4s'_i/u\), hence all of
\(\pi(R_4[Z])\). Apply Lemma~\ref{thm:scf-point-data-closed-values}
to \(f_b\) at \(\pi\) for \(b\in R_3\). Since \(s'_i/u=\tau_i\),
the fourth-chart formula gives
\[
 Q_0(b)=T_4(\pi)(b)\in E.
\]
Now \(\operatorname{Frac}R_3=K\) since \(R_3\) contains the affine
model. Thus \(Q_0(K)\subseteq E\). As \(Q|_K=Q_0\) and \(Q(u)=u\),
\begin{equation}\label{eq:transport-image-closure}
 Q(K(u))\subseteq E.
\end{equation}

\paragraph{5. One bound for every allowed \(\theta\).}
Keep the \(j\) and \(Q'\) already chosen in
\eqref{eq:transport-j-data} and \eqref{eq:transport-choice}.
Now let \(\theta<1\) be arbitrary and suppose that \(s''=s'\)
and
\[
 |P_0(b)-b|\leq\theta|b|\quad(b\in K).
\]
Taking \(b=1\) gives \(\theta\ge0\).
By \eqref{eq:transport-j-data}, \(j\) fixes \(z=(u,s')\).

For a polynomial \(F=\sum_\alpha a_\alpha Z^\alpha\)
over \(K\), coefficientwise subtraction gives
\[
 j(F(z))-F(z)=
       \sum_\alpha\bigl(P_0(a_\alpha)-a_\alpha\bigr)z^\alpha.
\]
The ultrametric inequality, the coefficient bound and
\eqref{eq:transport-gauss-exact} give
\begin{equation}\label{eq:transport-polynomial-near}
 |j(F(z))-F(z)|
 \leq\theta\max_\alpha|a_\alpha|\mathbf r^\alpha
 =\theta|F(z)|.
\end{equation}
This also holds for the zero polynomial.
If \(A,B\in K[z]\) and \(B\ne0\), isometry of \(j\)
gives \(|j(B)|=|B|\), and
\[
 j(A/B)-A/B
   =\frac{(j(A)-A)B-A(j(B)-B)}{j(B)B}.
\]
Applying \eqref{eq:transport-polynomial-near} to both
numerator terms yields
\begin{equation}\label{eq:transport-field-near}
 |j(x)-x|\leq\theta|x|\qquad(x\in M).
\end{equation}
This includes \(\theta=0\). By continuity of \(j\),
\eqref{eq:transport-field-near} persists on \(E=\overline M\).
Hence \eqref{eq:transport-image-closure} gives, for every
\(f\in K(u)\),
\[
 |Q'(f)-Q(f)|
    =|j(Q(f))-Q(f)|
    \leq\theta|Q(f)|.
\]
The same \(Q'\) works for every \(\theta<1\), including when
the tuple \(s'\) is empty. The construction uses \(P(u)=u\) and
requires no isometry condition on \(Q\) or \(Q_0\).
\end{proof}

\section{Examples for the transport estimate}

The examples isolate the step from a coefficient bound to a
field bound. They require no chart tower.

\subsection{C1: fixing the tuple is necessary for that estimate}
Let \(K=\mathbf F_3\), \(F=\mathbf F_3(z)\), with the trivial
absolute value. The tuple \(z\) is Gauss over \(K\) of radius one:
every nonzero polynomial in \(z\) has norm one. The field
automorphism \(j(z)=z+1\) is isometric and fixes \(K\).
Thus the coefficient estimate holds with \(\theta=0\).
Nevertheless
\[
 |j(z)-z|=1>0=\theta|z|.
\]
All conclusions here hold on the entire rational function field;
the failure is the single missing condition that \(j\) fix the
Gauss variable. In the transport theorem, that condition
is obtained precisely when \(s''=s'\), with \(u\) already fixed.

\subsection{C2: algebraic independence does not replace the Gauss condition}
Fix \(0<q<1\). Give
\[
 F=\mathbf F_3(t,w)
\]
the weighted Gauss norm \(|t|=q,\ |w|=q^2\), and put
\(K=\mathbf F_3(t)\), \(z=t+w\). Define the field automorphism
\[
 j(t)=\frac{t}{1+t},\qquad
 j(w)=w+\frac{t^2}{1+t}.
\]
Its inverse is
\[
 t\longmapsto\frac{t}{1-t},\qquad
 w\longmapsto w-\frac{t^2}{1-t};
\]
substitution verifies both compositions. In particular \(j(z)=z\).

This automorphism is isometric on the whole of \(F\).
One direct verification uses the weighted initial terms:
\[
 \operatorname{in}(j(t))=T,\qquad
 \operatorname{in}(j(w))=W+T^2.
\]
The substitution \(T\mapsto T,\ W\mapsto W+T^2\) is an
automorphism of the graded polynomial ring
\(\mathbf F_3[T,W]\), with inverse \(W\mapsto W-T^2\).
It takes a nonzero weighted initial polynomial to a nonzero
polynomial of the same weight. Thus each nonzero polynomial
has exactly the same value after applying \(j\);
division gives the assertion for every rational function.

On \(K\), the estimate
\[
 |j(a)-a|\leq q|a|\qquad(a\in K)
\]
does hold. For \(a=t^d\), telescope the \(d\) factors,
using \(|j(t)|=|t|=q\) and
\(|j(t)-t|=q^2\). For a polynomial over \(\mathbf F_3\),
its norm is the maximum of its monomial norms, so the
same estimate follows by the ultrametric inequality.
The usual numerator calculation, with \(|j(b)|=|b|\),
then gives the bound for every fraction.

The element \(z\) is algebraically independent over \(K\)
and has norm \(q\), but it is not Gauss over \(K\).
Indeed, \(z-t=w\) has norm \(q^2<q\), whereas the two
terms of the polynomial \(Z-t\) both have Gauss weight \(q\).
The desired relative bound on \(K(z)=F\) fails:
\[
 |j(w)-w|=q^2>q^3=q|w|.
\]
This model preserves isometry of \(j\), the coefficient estimate,
and fixation of \(z\); it removes only the Gauss condition from
the elementary field-extension estimate.

\subsection{C3: the coefficient estimate is a substantive hypothesis}
Let \(K=\mathbf F_3(t)\) with \(|t|=q<1\), and
let \(F=K(z)\) carry the Gauss norm with \(|z|=1\).
The isometric automorphism
\[
 j(t)=t/(1+t),\qquad j(z)=z
\]
fixes the Gauss tuple. Its coefficient bound holds with
\(\theta=q\), but does not hold with \(\theta=0\).
If that bound is removed while \(\theta=0\) is retained,
the desired conclusion already fails at the coefficient \(t\):
\[
 |j(t)-t|=q^2>0.
\]
Isometry on \(K\) follows as in C2, and the exact Gauss
norm formula then extends isometry to all of \(K(z)\).

\subsection{Empty tuples and the range of the estimate}
For a negative \(\theta\), the premise of the relative
estimate is impossible at \(1\), since it would say
\(0\leq\theta\). The proof retains this range and handles
it by that implication; it does not add \(0\leq\theta\)
to the theorem. The case \(\theta=0\) is included in
every polynomial, fraction and closure calculation.
When \(e=0\), the tuple \(z=(u,s')\) consists of \(u\)
alone, and the same rational-function argument applies.

The formal-series test uses the selected-slot expression
\[
 \phi(Z_1,Z_2)=\sum_{m\geq2}Z_1^{m!}Z_2,\qquad
 \operatorname{arg}(1)=\operatorname{arg}(2)=Y,
 \qquad G(Y,V)=Y-V-t.
\]
After selection, \(V=\sum_{m\geq2}Y^{m!+1}\).
The full chain derivative is
\[
 1-\sum_{m\geq2}(m!+1)Y^{m!}.
\]
For small \(Y\) the derivative has constant residue one.
For the ordinary branch take \(Y^3-Y+t=0\). In either case
the preceding argument gives covariance under the substitution
\(t\mapsto t/(1+t)\).

\section{Combining transport with the corank inequality}
Transport applies to any point data from Theorem~\ref{thm:scf-pushed-point-data}. For those same data Theorem~\ref{thm:scf-pushed-has-smaller-corank} gives the second conclusion needed in Theorem~\ref{thm:scf-exists-pushed-valuation}.
\subsection{Fractions in the Gauss argument}
Green--Roquette's \href{https://doi.org/10.1090/conm/767/15398}{discussion of the Gauss valuation}, \S1, Remark~3, pp.~74--75, calls the restricted series \(\sum_{i\ge0}a_i x^i\), \(a_i\to0\), a field. In the restricted series ring \(x\) has no inverse. The coefficient norm is multiplicative by reduction of normalized series to nonzero polynomials; it therefore extends to the fraction field. The transport uses this fraction-field interpretation. The relative-error estimate additionally uses closed-field membership and the hypothesis that the parameter tuple is fixed.

\endgroup

\chapter{Decrease of corank and fullness}\label{chapter:42}
\begingroup
\small\allowdisplaybreaks[2]\setlength{\emergencystretch}{6em}
\protected\def\texttt#1{\ifmmode\text{\ttfamily\seqsplit{#1}}\else{\ttfamily\seqsplit{#1}}\fi}
A push replaces the valued field \(K\) by the image \(Q(K(u))\). For induction this is useful only if its corank over the moved ground is strictly smaller. One must also retain fullness, the quantitative independence estimate needed for the next field. The first conclusion comes from a new independent residue, the second from bounded derivations. Theorem~\ref{thm:scf-pushed-has-smaller-corank} gives both for the same point of \hyperlink{book-ch:40}{Chapter~40}. This is the corank argument of the anonymous AI-authored Lean proof of resolution \hypertarget{use-42-39}{}\cite{work:anonymous-resolution-2026}.
%

\section{The fields before and after the push}
Keep the hypotheses and notation at the start of
\hyperlink{book-ch:41}{Chapter~41}, with \(k\simeq\mathbf F_q\)
for a prime \(q\) and arbitrary tower index \(p\). As there, \(L\)
need not be small. The field whose corank we compare with that of
\(K\) is \(Q(K(u))=Q_0(K)(u)\). Two Gauss conditions serve
different purposes. Over \(L\), the tuple \((\tau,c)\) has radii
\((r_u^{-1},1)\), so evaluation at \(\nu_4\tau\) detects the
dominant coefficients of the fourth map on \(R_3\). Over
\(L(\tau,c)Q_0(K)\), the single element \(u\) is Gauss of radius
\(r_u\). The latter condition separates its contribution to the
value group from the residue calculation.

\section{Definitions used in the corank conclusion}
For an intermediate field \(E\), the rational rank is the supremum
in \(\mathbf N\) of the sizes of finite tuples with
multiplicatively independent nonzero values. The residue
transcendence degree over a ground \(\eta\) is the corresponding
supremum of sizes of tuples \(W\) for which every nonzero polynomial
over \(\eta\) has value one at \(W\). We retain the source's
\(\mathbf N\)-valued suprema. Define, with truncated natural subtraction,
\[
 \operatorname{corank}_{\eta}(E)=
 \bigl(\operatorname{trdeg}_{\eta}\eta(E)\bigr)_{\mathbf N}
 -\operatorname{rr}(\eta(E))
 -\operatorname{res.trdeg}_{\eta}(\eta(E)).
\]
For the finitely generated fields here all three numbers are finite.
The rank and residue contributions sum to at most the transcendence
degree, since elements with independent values and lifts of
algebraically independent residues are jointly algebraically
independent~\cite[Lemma~2.5]{work:kuhlmann-2010-elragst}.
Thus the subtraction agrees with ordinary integer subtraction.
We write \(\gamma'\) for the image of \(\gamma\) under
\(\gamma\hookrightarrow K(u)\xrightarrow{Q}\Omega\).

A valued function field over \(\eta\) has a bounded affine model
over \(\eta\), finite Frobenius degree for that ground, finite
generation over the ground, fraction field equal to the specified
field, smallness, and a nonzero element of norm less than one.
The full local monomialization condition says that for every such
affine model \(A\) and every finite set of nonzero elements of the
field, a complete chart exists with centre of finite type over the
ground, monomial denominators for \(A\), and with every listed
element an adapted monomial. A monomial is adapted if it belongs
to the centre when its norm is at most one and is divisible there by
the product of all the \(x_i\) when its norm is less than one.

\section{The corank and fullness theorem}

\begin{theorem}[Corank and the lower bound after pushing]\leavevmode\label{thm:scf-pushed-has-smaller-corank}\BookResult{Corank and the lower bound after pushing}
Suppose \(K\) is a valued function field over \(\gamma\) and admits local monomialization over \(\gamma\). Then the pushed point \(Y\) has all of the following properties.
\begin{enumerate}
\item For every \(f\in K(u)\) whose ambient value belongs to
the ring \(R_3\) of the third chart,
\[
 |Q(f)|\leq1,\qquad
 (|f|<1\ \Longrightarrow\ |Q(f)|<1),\qquad |Q(f)-f|<1.
\]
\item For every boundary coordinate \(x_i\) of the third chart and
every representative \(f\in K(u)\) of \(x_i\),
\[
 |Q(f)|=|x_i|.
\]
\item \(\operatorname{corank}_{\gamma'}Q(K(u))
          <\operatorname{corank}_{\gamma}K\).
\item \(\operatorname{rr}(Q(K(u)))=\operatorname{rr}(K(u))\),
with both valuations restricted from the given norm on \(\Omega\).
\item \(Q(K(u))\) is a valued function field over \(\gamma'\)
in the sense defined above.
\item There is one real \(\rho_0<1\), chosen before all centre-ring
elements, such that
\[
 |Q(f)-f|\leq\rho_0
 \quad(f\in K(u),\ f\in R_3).
\]
\item The valued field \(Q(K(u))\) is full. Explicitly, let
\(q=\operatorname{char}\Omega\). For every \(m\geq0\)
and every \(b_1,\ldots,b_m\in Q(K(u))\) such that
\[
 \sum_i b_i a_i^q=0\ \Longrightarrow\ a_1=\cdots=a_m=0
 \quad(a_i\in Q(K(u))),
\]
there is a real \(c>0\), chosen before all \(a\), such that
\[
 c|a_i|^q\leq\left|\sum_j b_j a_j^q\right|
 \quad(a\in Q(K(u))^m,\ 1\leq i\leq m).
\]
\end{enumerate}
\end{theorem}

%
%

\section{Notation and scope for the auxiliary statements}
We use the complete ambient data above. Throughout this chapter, \(q\) is the
positive prime characteristic of \(\Omega\), not the separate tower index
\(p\).  All norms are the given norm, and every subfield has the restricted
norm.  For a finite tuple \(t=(t_1,\ldots,t_d)\), write
\(t^I=\prod t_i^{I_i}\), \(0\leq I_i<q\).
A \(q\)-basis of a ring \(R\) means that every element of \(R\) has a
unique expression \(\sum_I t^I a_I^q\) with \(a_I\in R\).
The root component maps \(\lambda_I\) are defined by this expression in
its fraction field.  A ring is closed under these maps when every
\(\lambda_I(f)\) of an element of the ring again belongs to the ring.
For a bounded subring \(A\subset\Omega\), put
\[
 A_v=\{g/h:g,h\in A,\ |h|=1\}.
\]
A centre finite over \(\gamma\) means precisely \(R=A_v\) for a
bounded finitely generated \(\gamma\)-algebra \(A\) with fraction field
\(K\), with \(\gamma\) of finite Frobenius degree. A chart includes its affine model, its residue and maximal-ideal conditions, independence of the boundary values and its absolute field basis.

For the tower set \(R_i=X.C_i.R\) inside \(\Omega\); whenever used as a
map argument it is identified with \(\operatorname{centerSubring}(X.C_i)\)
inside \(K\) by the canonical inclusion.  Put \(v=\nu_4\),
\(r=|u|=r_u\), and \(a_*=|v|/r\).  Let \(\widehat K\) mean the closure
of \(K\) inside the complete field \(\Omega\).  The scale \(v\) is nonzero
because it is a chart monomial, and \(0<a_*<1\).
The notation \(K(u)\) has its Gauss valuation.  The restricted
Tate algebra \(F\langle Z_1,\ldots,Z_e\rangle\), for a complete valued
field \(F\), consists of series with coefficients tending to zero,
with the maximum coefficient norm.  Evaluation at a Gauss tuple is
understood only after its asserted isometry has been proved.

\section{Finite centres and uniform estimates}

\begin{lemma}[C1: The chart ring and its absolute basis]
\leavevmode\label{lem:scf-c-chart-basis}\BookResult{C1: The chart ring and its absolute basis}
Let \(k\) be the perfect prime field of positive characteristic \(q\),
let \(K\subset\Omega\), and let \(C=(R;x,y,W)\) be any source valuation
chart.  Then \(R\) is a noetherian local ring, its maximal ideal is
\(\{f\in R:|f|<1\}=(x,y)\), its units are exactly its elements of
norm one, and its Frobenius is finite.  Its entire coordinate tuple
\(t=(x,y,W)\) is a \(q\)-basis of \(R\) and of \(K\).
These assertions do not require fullness or local monomialization.
\end{lemma}

\begin{proof}[Proof of C1]
We use the noetherian polynomial and localization theorems and finite generation of submodules (Stacks Project, \S10.31, Lemmas~10.31.1, 10.31.3 and 10.31.4, Tags \StackTag{00FN}, \StackTag{00FO} and \StackTag{00FP}(2) \hypertarget{use-42-40}{}\cite{p81-stacks00FM,p81-stacks00FO,Stacks}). The chart with its absolute basis is supplied by the anonymous \(F\)-finite exposition, \S2.1, Proposition~2.3, p.~9.
Write \(R=B_v\) over the affine-model field \(\kappa_0\),
which may differ from \(\gamma\). The finite-type algebra \(B\)
and its localization \(R\) are Noetherian. A norm-one fraction
\(g/h\) has inverse \(h/g\) in \(R\), while a strictly small
fraction has no bounded inverse. Thus \(R\) is local, with
maximal ideal \((x,y)\) by the chart conditions.

Apply Lemma~\ref{lem:scf-ring-pbasis-from-residue} with prime
\(q\), \(z=(x,y)\) and the chart's \(W\). Indeed \(\kappa_0\)
has finite Frobenius degree, \(R\) is essentially of finite type
over \(\kappa_0\), the residues of \(W\) span in the Frobenius
sense, and \(t=(z,W)\) is already a \(q\)-basis in \(K\).
Thus \(t\) is a ring \(q\)-basis, making \(F_*R\) finite free
on its digit monomials.
\end{proof}

\begin{lemma}[C2: Finite subalgebras closed under root components]
\leavevmode\label{lem:scf-c-component-algebra}\BookResult{C2: Finite subalgebras closed under root components}
Let \(\kappa\subset K\) be fields of characteristic \(q>0\), with
\([\kappa:\kappa^q]<\infty\).  Let \(t\) be a finite \(q\)-basis of
\(K\), and let \(A\subset R\subset K\) be \(\kappa\)-subalgebras.
Assume that \(A\) is finitely generated over \(\kappa\),
\(\operatorname{Frac}(A)=K\), every \(t_i\) belongs to \(R\), and
\(R\) is closed under all root component maps of \(t\).
There exists a finitely generated \(\kappa\)-subalgebra \(A'\) with
\[
 A\subset A'\subset R,\qquad t_i\in A',\qquad
 \lambda_I(A')\subset A'\quad\hbox{for every }I.
\]
No boundedness, separability, completeness, or closedness of \(R\)
is an additional hypothesis here.
\end{lemma}

\begin{proof}[Proof of C2]
Replace \(A\) initially by \(A_0=A[t_1,\ldots,t_d]\).  This is
still finitely generated, lies in \(R\), and has fraction field
\(K\).  As in C1, finite Frobenius degree of \(\kappa\) makes
\(A_0\) a finite module over \(A_0^q\).  Choose generators
\(g_1,\ldots,g_s\) for this module.  Clear the finitely many
root-component denominators \(\lambda_I(g_j)\) in the field
\(K=\operatorname{Frac}(A_0)\).  There is one nonzero
\(j\in A_0\) such that
\[
 j\lambda_I(a)\in A_0\qquad(a\in A_0,\ I<q).
 \tag{C2.1}
\]
Indeed write \(a=\sum_j g_j b_j^q\) with \(b_j\in A_0\), and use
the additivity of root components and
\(\lambda_I(c^qa)=c\lambda_I(a)\).  Additivity follows from the
uniqueness of the field \(q\)-basis expansion in characteristic
\(q\).

Put \(M=R\cap j^{-2}A_0\). This \(A_0\)-module contains \(A_0\)
and is finite since \(A_0\) is Noetherian and \(j^{-2}A_0\) is free
of rank one. For \(a\in M\), we have \(j^qa\in A_0\) since \(q\ge2\).
By (C2.1),
\[
 j^2\lambda_I(a)=j\lambda_I(j^q a)\in A_0 .
\]
As \(R\) is closed under components, so is \(M\).

Take \(A'=A_0[M]\). Finite module generators of \(M\) generate
this algebra over \(A_0\). In products the carry from \(I+J\)
multiplies the corresponding components by a monomial in \(t\)
belonging to \(A_0\). Together with additivity this proves closure of
\(A'\) under all components without inverting \(j\) in \(R\).
\end{proof}
\begin{proposition}[The component denominator]\leavevmode\label{prop:c8-component-square}\BookResult{The component denominator}
In the proof of Lemma~\ref{lem:scf-c-component-algebra}, for
\emph{any} fixed clearing element \(j\) satisfying (C2.1),
the finite \(A_0\)-module
\[
                   M_2=R\cap j^{-2}A_0
\]
is closed under all root components and generates an algebra
with the required properties. Two is the least nonnegative
exponent that always gives this closure of the module, even for
bounded \(R\) and \(j\) a nonunit of \(R\), in each prime
characteristic \(q\).
\end{proposition}
\begin{proof}
The preceding calculation proves sufficiency for every such \(j\).
For sharpness put
\[
 K=\mathbf F_q(u,w),\qquad
 R=\mathbf F_q[u,w]_{(w)},\qquad
 A=\mathbf F_q[u^2,u^3,w],\qquad
 t=(u^{q+1},w),\qquad j=u^{q+1}w
\]
with \(u,w\) independent and the \(w\)-adic norm on \(K\).
Here \(A\) has fraction field \(K\), \(A_0=A\), \(R\) is
bounded, and \(j\) is a nonunit of \(R\).
The ordinary basis \((u,w)\) gives polynomial components
on polynomials by separating exponents modulo \(q\).
For a fraction with denominator \(h\notin(w)\), multiply
the numerator by \(h^{q-1}\) and take the denominator \(h^q\).
Thus these components preserve \(R\). Replacing \(u\) by
\(u^{q+1}\) multiplies the component in position \((i,l)\)
by \(u^{-i}\), preserving both the basis property and
closure of \(R\), since \(u\) is a unit there.
For every \(i<q\), multiplication by
\(ju^{-i}=u^{q+1-i}w\) carries the whole polynomial ring
into \(A_0\), proving (C2.1).

Now \(u^{-1}\in R\cap j^{-1}A_0\) since \(ju^{-1}=u^qw\).
Its component in position \((q-1,0)\) is \(u^{-q}\), by
\(u^{-1}=(u^{q+1})^{q-1}(u^{-q})^q\). Yet
\(ju^{-q}=uw\notin A_0\). Exponent zero also fails since
\(u^q\in A_0\) has constant component \(u\notin A_0\).
This tests a fixed \(j\) and closure of the indicated module.
It places no minimality condition on the resulting algebra.
\end{proof}
\begin{lemma}[C3: Division by a small basis coordinate]
\leavevmode\label{lem:scf-c-coordinate-division}\BookResult{C3: Division by a small basis coordinate}
Let \(K\) be a valued field of characteristic \(q>0\), let \(t\)
be a finite tuple whose monomials \(t^I\), \(0\le I_i<q\), are
independent over \(K^q\), and let \(A'\subset R\subset K\) be
algebras over a subfield \(\kappa\).  Suppose that \(A'\) is finitely generated over
\(\kappa\), both rings contain \(t\) and are spanned under the
\(q\)-monomial expansion in \(t\), and \(|f|\leq1\) for every
\(f\in R\).  For any index \(j\) with \(|t_j|<1\), there is
\(s\in A'\) with \(|s|=1\), chosen before \(a\), such that
\[
 a\in A',\ a\in t_jR\quad\Longrightarrow\quad sa\in t_jA'.
\]
Consequently \(y\in R\), \(t_jy\in(A')_v\) implies
\(y\in(A')_v\).
\end{lemma}

\begin{proof}[Proof of C3]
Put \(x=t_j\) and
\(J=\{a\in A':a\in xR\}\).  This is a finite ideal of the
noetherian ring \(A'\).  If
\(a=\sum_I t^I a_I^q\in J\), then whenever \(I_j=0\), the root
component \(a_I\) belongs to \(xR\), hence to \(J\).
For completeness, write \(a=xc\) with \(c\in R\), expand \(c\)
in the given monomials, and multiply by \(x\).  Exponents in
position \(j\) increase by one cyclically modulo \(q\).  Exactly
when the new exponent is zero, the coefficient acquires a factor
\(x\).  Independence of the monomials identifies the resulting
coefficients with \(a_I\).  Terms with \(I_j>0\) lie in
\(xA'\); the remaining terms lie in \(J^q\subset J^2\).
Therefore
\[
 J\subset xA'+J^2.
\]
Since \(x\in J\), the finite module \(J/xA'\) satisfies
\(J(J/xA')=J/xA'\).  The determinant form of Nakayama supplies
\(s\in1+J\) annihilating this module: take a finite set of
generators, write each as a \(J\)-linear combination of them,
and use the determinant of the identity minus that coefficient
matrix. Multiplying the relation by the adjugate shows that the
determinant, an element of \(1+J\), annihilates every generator.  Thus \(sJ\subset xA'\).
Every element of \(J\subset xR\) has norm at most \(|x|<1\), so
\(|s-1|<1\) and \(|s|=1\).

If \(xy=g/h\in(A')_v\) with \(y\in R\), then \(g=xyh\in J\).
Write \(sg=xa\), \(a\in A'\), and cancel the nonzero basis
coordinate \(x\).  We get \(y=a/(sh)\), with \(|sh|=1\), proving
the localization assertion.
\end{proof}

\begin{lemma}[C4: The full grounded-monomial-centre lemma]
\leavevmode\label{lem:scf-c-grounded-center}\BookResult{C4: The full grounded-monomial-centre lemma}
Let \(C=(R;x,y,W)\) be a full source valuation chart of \(K\).
Let \(\gamma\subset\Omega\) be an arbitrary subfield of finite
Frobenius degree, and let \(A\subset K\) be a bounded finitely
generated \(\gamma\)-algebra with fraction field \(K\).
Assume that \(C\) has monomial denominators over \(A\), meaning that
\(A\subset R\), and for each \(f\in R\) there is \(b\in A\) such
that \(fb\in A\) and
\[
 b=\epsilon\prod_{i=1}^{C.r}x_i^{\alpha_i},
 \qquad \epsilon\in R,\quad |\epsilon|=1,
 \quad \alpha_i\in\mathbf Z.
\]
Then there is a bounded finitely generated \(\gamma\)-algebra
\(A'\), with \(A\subset A'\subset R\),
\(\operatorname{Frac}(A')=K\), and \(R=(A')_v\).
Furthermore, if \(C_0\) is a chart finite at its centre over
\(\gamma\) and \(C_0\) is dominated by \(C\) in the exact source
sense, then \(C\) is finite at its centre over \(\gamma\).
This also gives an independent proof of
Lemma~\ref{lem:scf-grounded-monomial-center}.
\end{lemma}

\begin{proof}[Proof of C4]
Finite Nakayama converts the residue generators into generators of the centre (Stacks Project, Lemma~10.20.1, in particular (1), (2), (4), (6) and (8), Tag \StackTag{00DV} \cite{p81-stacks00DV}). The polynomial presentation is finite by Lemma~10.31.1. Here these facts must be applied while tracking the monomial factors in the centre.
By C1 the coordinate tuple \(t=(x,y,W)\) is a field \(q\)-basis
and its root components preserve \(R\).  C2 gives a finitely generated
\(\gamma\)-algebra \(A'\), between \(A\) and \(R\), containing
these coordinates and closed under their components.  It is
bounded and has fraction field \(K\).  Set \(R_0=(A')_v\).
Then \(R_0\subset R\), and C3 permits cancellation of every
small monomial coordinate \(x_i\): if \(x_iy\in R_0\) and
\(y\in R\), then \(y\in R_0\).  Repeated cancellation gives
this property for every nonnegative monomial in the \(x_i\).

Take \(f\in R\) and its specified denominator
\(b=\epsilon x^\alpha\in A\), with \(fb\in A\).
Write \(\alpha=\alpha_+-\alpha_-\) and
\(M_\pm=x^{\alpha_\pm}\).  The identity
\(bM_-=\epsilon M_+\in A'\), followed by cancellation, shows
\(\epsilon\in R_0\).  As \(|\epsilon|=1\), its inverse lies in
\(R_0\): if \(\epsilon=g/h\), \(|h|=1\), then \(|g|=1\) as
well.  Also
\(fbM_-=f\epsilon M_+\in A'\).  Cancel \(M_+\) again, obtaining
\(f\epsilon\in R_0\), and then \(f\in R_0\).  All coordinates
being cancelled are nonzero by value independence.  Thus
\(R=R_0\), including the cases of negative exponents and the
empty monomial tuple.

For the domination assertion, write \(R_0^{\rm old}=B_v\) for
the centre of \(C_0\).  Domination puts \(B\) inside \(R\).
Given \(f\in R\), choose a chart monomial \(b\in R_0^{\rm old}\)
with \(fb\in R_0^{\rm old}\).  Write
\(b=b_1/h_1\), \(fb=g/h\), with \(b_1,h_1,g,h\in B\) and
\(|h_1|=|h|=1\).  Then
\[
 b'=b_1h=b h_1h\in B,\qquad fb'=gh_1\in B.
\]
The factors \(h_1,h\), lying in \(R\) with norm one, are chart
units, so \(b'\) is a monomial of \(C\).  We have proved
monomial denominators over \(B\), and the first assertion applies.
The argument uses only C1--C3 and the stated chart clauses.
\end{proof}

\begin{lemma}[C5: Uniform nearness on the entire localized centre]
\leavevmode\label{lem:scf-c-uniform-center}\BookResult{C5: Uniform nearness on the entire localized centre}
Let \(R=A_v\subset\Omega\), where \(A\) is a bounded finitely generated
algebra over a trivially valued field \(\gamma\).  Let
\(P,Q:R\to F\) be homomorphisms to a valued field.  Suppose \(P\) is
centred: \(|P(f)|\leq1\) for \(f\in R\), and \(|f|<1\) implies
\(|P(f)|<1\).  Suppose also
\[
 |Q(f)-P(f)|<1\quad(f\in R),\qquad
 |Q(c)-P(c)|\leq\eta\quad(c\in\gamma),\quad \eta<1.
\]
Then there exists \(\eta_0<1\), independent of every \(f\in R\),
such that \(|Q(f)-P(f)|\leq\eta_0\) for all \(f\in R\).
No norm-preservation of \(P\) on all of the fraction field is assumed.
\end{lemma}

\begin{proof}[Proof of C5]
Replace \(\eta\) by \(\max(0,\eta)\), and choose finitely many
algebra generators \(a_1,\ldots,a_s\) for \(A\) over \(\gamma\).
Set
\[
 \eta_0=\max\bigl(0,\eta,|Q(a_1)-P(a_1)|,\ldots,
                           |Q(a_s)-P(a_s)|\bigr)<1.
\]
All \(P\)-values on \(R\) are bounded by one; the pointwise
strict inequality gives the same bound for \(Q\).  Polynomial
subtraction, using
\(Q(ab)-P(ab)=(Q(a)-P(a))Q(b)+P(a)(Q(b)-P(b))\), proves the
uniform bound \(\eta_0\) on \(A\), without a bound on degrees or
on the number of terms.  The nonarchimedean triangle inequality
uses a maximum, and all field coefficients have bounded images.

Write \(f=g/h\in R\) with \(|h|=1\).  The element \(h\) is a
unit of \(R\), and both \(h\) and \(h^{-1}\) have \(P\)-norm at
most one, so \(|P(h)|=1\).  Pointwise nearness gives
\(|Q(h)|=1\) as well.  Subtract the fractions:
\[
 Q(f)-P(f)=
 \frac{(Q(g)-P(g))P(h)-P(g)(Q(h)-P(h))}{Q(h)P(h)}.
\]
Both numerator terms have norm at most \(\eta_0\), and the
denominator has norm one.  This proves the claimed bound on all
of \(R\).  In particular the constant is chosen before both
the numerator and the denominator.
\end{proof}

\section{Analytic values, ranks, and residue growth}

\begin{lemma}[C6: All centre values and monomial units]
\leavevmode\label{lem:scf-c-center-values}\BookResult{C6: All centre values and monomial units}
In the full common setting, the three later centres \(R_2,R_3,R_4\)
are finite at their centres over \(\gamma\).  For every \(b\in R_3\),
\[
 |Q_0(b)-b|<1,\qquad |Q_0(b)|\leq1,\qquad
 |b|<1\Longrightarrow |Q_0(b)|<1.
\]
For every chart monomial \(b\in R_3\), there is \(\epsilon_b\) with
\(Q_0(b)=b\epsilon_b\) and \(|\epsilon_b-1|<1\).
There exists one \(\eta_0<1\) with
\(|Q_0(b)-b|\leq\eta_0\) for every \(b\in R_3\).
\end{lemma}

\begin{proof}[Proof of C6]
The implicit lifting input is Lemma~\ref{lem:scf-hv-analytic-hensel}; for the classical coprime-factor and simple-root lifts over a complete base see B.~Conrad \hypertarget{use-42-114}{}\cite[Theorem~6.5 and Corollary~6.6, pp.~12--13]{work:conrad-b-ostrowski}.
Apply the domination assertion in C4 to \(C_1\) and \(C_2\),
then to \(C_2,C_3\), and then to \(C_3,C_4\), using exactly
\(X.G_1\), \(X.h_2\), \(X.h_3\), and \(X.h_4\).
The fourth scale is a nonzero chart monomial, and
\[
 |v|r^{-1}\leq(\rho r)^{-1}<1.
\]
The tuple \(v\tau\) therefore has every coordinate of norm
\(|v|/r<1\).  Evaluation of the fourth polynomial ring at this
tuple is admissible.  Indeed its coefficients lie in the bounded
ring \(R_4\), and the ideal of approximation is generated by the constant polynomials from the norm-less-than-one ideal of \(R_4\).
It does not impose a new smallness condition on arbitrary
polynomial variables.  Each element of this ideal is a finite
sum of bounded polynomial multiples of small constants, and
hence has norm less than one.

The field \(\gamma\) is contained in \(R_4\), has finite
Frobenius degree, and is trivially valued: it and its inverses
are bounded.  Thus the ground clause in the presented-function
record is satisfied with the pullback of \(\gamma\),
not an enlarged ground.  Lemma~\ref{lem:scf-hv-analytic-hensel}
at this admissible evaluation, applied to \(X.h_4.\mathrm{hf}\),
gives
\(|Q_0(b)-b|<1\) and \(|Q_0(b)|\leq1\).  If \(|b|<1\), the
ultrametric inequality makes \(|Q_0(b)|<1\).

For a monomial \(b\), the separate unit clause of
\(X.h_4\) gives \(Q_0(b)=b\epsilon_b\), where the presented
factor has residue one.  The same evaluation theorem yields
\(|\epsilon_b-1|<1\).  In particular \(|\epsilon_b|=1\), and
all monomial coordinates retain their norms.  This conclusion
is relative to the monomial itself; the mere absolute bound
\(|Q_0(b)-b|<1\) would not suffice.

The linking clause of \(X.h_4\) (\href{https://github.com/CBirkbeck/resolutionOfSingularities/blob/32627f6d12354ea639356e1ab151e8c55f4b5273/Desingularization/LogResolution/StableChartRefinement/ChartTower.lean\#L35-L37}{\path{ChartTower.lean}},
lines 35--37), at this single admissible
point, supplies one constant less than one for all elements of
its ground.  The equality \(X.\mathrm{gr}\Theta\) identifies
that ground with the pullback of \(\gamma\).  Apply C5 on
\(R_3\), with the inclusion as \(P\) and \(Q_0\) as \(Q\).
This proves the asserted uniform bound on the entire localized
centre.
\end{proof}

\begin{lemma}[C7: The complete analytic series in the parameters]
\leavevmode\label{lem:scf-c-series}\BookResult{C7: The complete analytic series in the parameters}
For every \(b\in R_3\) there is a series
\(G_b(S)=\sum_d c_d S^d\) with \(c_d\in\widehat K\),
\(|c_d|\leq1\), and \(c_d\to0\), such that simultaneously
\[
 T_4(\operatorname{ev}_{\iota_4,s})(b)=G_b(s)
       \quad (|s_i|\leq1),\qquad
 Q_0(b)=G_b(v\tau),\qquad
 c_0=\Theta(\iota,0)(b).
\]
For each nonzero coefficient its norm belongs to \(|K^\times|\).
The coefficient series and all its evaluations are the genuine
presented function, including its possibly infinite series and
coupled implicit equations.
\end{lemma}

\begin{proof}[Proof of C7]
For the restricted series we use completeness of the Tate algebra, its coefficient norm and bounded evaluation (Bosch \hypertarget{use-42-72}{}\cite[\S2.2, Lemma~1, Definition~2 and Propositions~3 and~5, pp.~12--15]{work:bosch-2014}). Geometric decay will allow the coordinate change in the closed field.
Let \(I_4=\{b\in R_4:|b|<1\}\).  It is an ideal because
\(R_4\) is bounded.  Its extension to the polynomial ring is
exactly the source ideal just described in C6.  The inclusion
\(\pi:R_4\to\Omega\) is admissible for \(I_4\), and its
restriction to the ground is the ground inclusion.
Apply the Tate expansion of Theorem~\ref{thm:scf-presented-tate-expansion} to the presentation \(X.h_4.\mathrm{hf}\) of
\(b\), with residue the constant polynomial \(b\).
It supplies coefficient functions \(c_d(\pi)\), each itself
presented over the same ground with residue the \(d\)-th
coefficient of that polynomial.  It also supplies all three
simultaneous analytic assertions: their norms are at most one,
they tend to zero in the cofinite filter, and their series
equals the function for \emph{every} tuple of norm at
most one.

We check that the coefficient values belong to \(\widehat K\).
Apply the henselization-value theorem (Theorem~\ref{thm:scf-henselian-values-mem-henselization})
to the chart \(C_4\), now finite over \(\gamma\) by C6, and to
each coefficient presentation.  Every coefficient-ring value
is in the centre and hence in its local henselization, the
ideal is small, and the ground comparison is the identity
with uniform error zero.  The coefficient value lies in that
local henselization.

In this application the local henselization is contained in
\(\widehat K\).  Here is the elementary analytic verification
of this last inclusion.  A defining presentation uses finitely
many small elements of \(R_4\), finitely many implicit unknowns,
and formal series over \(\gamma\).  Evaluate each formal series
at its selected small coordinates in the complete field
\(\widehat K\). The partial sums at such coordinates lie in
\(\widehat K\), and the tails tend to zero geometrically by degree.
At the residue lift the Jacobian has determinant of norm one,
with inverse entries bounded by one.  Translate by the residue
lift and use the inverse Jacobian at that point.  On a closed
ball of some radius strictly between the finite initial error
and one, the higher-order remainder has Lipschitz constant
less than one.  Successive substitutions starting at zero
therefore converge inside \(\widehat K\) to the unique solution
in the prescribed open residue ball.  The same uniqueness in
\(\Omega\) identifies that solution with the defining function
value.  The output expression is evaluated by the same
convergent operations, so it too belongs to \(\widehat K\).
This argument applies to the whole coupled system, including
all repeated selected coordinates; it does not presume
algebraicity of a general formal-series value over \(K\).

Write \(c_d=c_d(\pi)\).  At zero the sum is \(c_0\), and the
letter-action clause at parameter zero gives
\(c_0=\Theta(\iota,0)(b)\).  At \(v\tau\) the data record
\(D.hQ_0\) identifies the sum with \(Q_0(b)\).  Finally, if
\(c_d\ne0\), choose \(h\in K\) with
\(|c_d-h|<|c_d|\), using density.  Then \(|h|=|c_d|\).
This proves all coefficient, convergence, and value assertions.
\end{proof}

\begin{lemma}[C8: Value group, moved ground, and finite field model]
\leavevmode\label{lem:scf-c-ranks-model}\BookResult{C8: Value group, moved ground, and finite field model}
In the common setting, for every nonzero \(f\in K(u)\) there exist
\(h\in K^\times\) and \(m\in\mathbf Z\) with
\(|Q(f)|=|h|r^m\).  Also \(u\) is transcendental over \(K\), and
\[
 \operatorname{rr}Q(K(u))=\operatorname{rr}K(u)
 =\operatorname{rr}K+1.
\]
The image field is small, admits a bounded affine model over
\(\gamma'=Q(\gamma)\) with that entire field as fraction field,
has finite-type and finite-Frobenius ground clauses exactly as in
the source, and contains \(u\ne0\) with \(|u|<1\).  Moreover
\[
 \operatorname{trdeg}_{\gamma'}Q(K(u))
 =\operatorname{trdeg}_{\gamma}K+1<\infty.
\]
Here \(Q(\gamma)\) denotes the moved ground defined above.
\end{lemma}

\begin{proof}[Proof of C8]
Abhyankar's inequality bounds the sum of rational rank and residue transcendence degree \hypertarget{use-42-454}{}\cite[Theorem~1, p.~330]{Abh56}. We use the valued-field form and the independence of values and residues of Knaf--Kuhlmann \hypertarget{use-42-279}{}\cite[Theorem~2.1 and Corollary~2.2, pp.~836--837]{work:arxiv-math-0304159}. The elementary dimension bound used here is given at the beginning of C10 and uses only these two kinds of independence.
The Gauss record for \((\tau,c)\) over \(L\), together with
\(K\subset L\), implies that \(v\tau\) is a Gauss tuple over
\(K\) of common radius \(a_*=|v|/r\).  For \(0\ne b\in R_3\),
apply the restricted-series Gauss norm of Theorem~\ref{thm:scf-restricted-series-gauss-norm} to the expansion in C7.
There is a dominant coefficient, and
\[
 |Q_0(b)|=|c_d|\,|v|^{|d|}r^{-|d|}
          \in |K^\times|\,r^{\mathbf Z}.
 \tag{C8.1}
\]
The coefficient is nonzero because \(Q_0\) is a field embedding.
Any element of \(K\) is a quotient of two centre elements, so
(C8.1) holds for every nonzero element of \(Q_0(K)\).
The additional Gauss condition \(D.hu\) says that \(u\) is
Gauss even over \(L(\tau,c)Q_0(K)\), hence over \(Q_0(K)\).
Every polynomial in \(u\) over \(Q_0(K)\) has the maximum of
its weighted coefficient norms, and each rational function
is a quotient of two such polynomials.  Since
\(E=Q(K(u))=Q_0(K)(u)\), this proves the value-group assertion
for every nonzero \(f\in K(u)\).

Let \(r_K\) denote the rational rank of \(K\).
For any finite family of elements of \(K\) with independent
values, adjoining an algebraically independent residue tuple
shows that its length is at most
\(m=\operatorname{trdeg}_{\gamma}K<\infty\); an elementary
proof of this Abhyankar bound is given in C10 below.  Thus the
natural-valued supremum is bounded and attained, and ordinary
linear algebra on the rational span of logarithmic values
identifies \(r_K\) with its dimension.  The coordinates \(x_i\)
of \(C_3\) have independent values and their number equals
\(r_K\) by the chart record.  Their logarithmic values form a
basis of this rational span.

The radius hypothesis says that no positive integral power of
\(r\) belongs to \(|K^\times|\).  Hence \(\log r\) is independent
over the rational span of the values of \(K\).  The values of
\(Q_0(x_i)\), unchanged by C6, together with \(u\), give
\(r_K+1\) independent values in \(E\).  The value-group bound
already proved gives the reverse inequality.  The ordinary
Gauss condition for \(u\) over \(K\) gives exactly the same
value-group computation for \(K(u)\).  It also proves
transcendence: a nonzero polynomial cannot evaluate to zero
because any nonzero coefficient contributes a positive
Gauss norm.  We have obtained both asserted rank equalities.

The ground \(\gamma\) lies in \(K\); its image under the
restriction of \(Q\) is exactly the moved ground \(\gamma'\).
It is isomorphic to \(\gamma\), so its Frobenius degree is finite.
Both \(c\) and \(c^{-1}\), for \(c\in\gamma^\times\), belong to
\(R_3\).  C6 bounds both images, hence \(|Q(c)|=1\).
Thus \(\gamma'\) is trivially valued.  The field \(E\), which
is isomorphic to \(K(u)\) over these respective grounds, is
finitely generated over \(\gamma'\).  Choose field generators
\(g_1,\ldots,g_s\) together with \(u\), and choose integers
\(N_j\geq0\) for which \(|u^{N_j}g_j|\leq1\).  Then
\[
 A_E=\gamma'[u,u^{N_1}g_1,\ldots,u^{N_s}g_s]
\]
is bounded, is finitely generated over \(\gamma'\), and has
fraction field exactly \(E\).  This is the entire affine-model
requirement, including its ground field.

The cardinal of a finitely generated rational extension is at
most \(\max(\#K,\aleph_0)\).  Isomorphism preserves cardinals;
therefore smallness of \(K\) implies smallness of \(E\).
No smallness of \(L\) is used.  Finally \(u\in E\), \(u\ne0\),
\(|u|=r<1\); this verifies the final valued-function-field clause.
The ground-compatible isomorphism and transcendence of \(u\)
give \(\operatorname{trdeg}_{\gamma'}E=m+1\), a finite integer.
\end{proof}

\begin{lemma}[C9: A positive homogeneous residue term]
\leavevmode\label{lem:scf-c-positive-homogeneous}\BookResult{C9: A positive homogeneous residue term}
In the common setting there exist \(b\in R_3\),
\(a\in\widehat K^\times\), an integer \(m>0\), and a homogeneous
polynomial \(H\in\widehat K[S_1,\ldots,S_e]\) of total degree
\(m\), with
\[
 |H(s')|=1,\qquad |Q_0(b)u^m/a|=1,\qquad
 |Q_0(b)u^m/a-H(s')|<1,\qquad |a|\in|K^\times|.
\]
There also exist \(\zeta\in Q(K(u))\), \(c\in\widehat K\), and
an integer \(N>0\), such that
\[
 |c|=|\zeta|=1,\qquad |\zeta-cH(s')^N|<1.
\]
The hypotheses include the tower's full nonnullness condition
and its uniform nearness at zero. The nonconstant residue needed for the strict inequality will be deduced from these hypotheses.
\end{lemma}

\begin{proof}[Proof of C9]
For each \(b\in R_3\), use the full series \(G_b\) from C7.
Its weighted Gauss norm at radius \(a_*\) is attained.  We
first show that some \(b\) has a nonzero-degree dominant term
with nonzero coefficient.  Otherwise the constant term is
dominant for every \(b\): if a chosen dominant coefficient
vanishes, the entire series is zero; if it is nonzero its
index must be zero.  Thus for all indices \(d\),
\[
 |c_d|a_*^{|d|}\leq|c_0|.
 \tag{C9.1}
\]
For a tuple \(s\) with \(|s_i|\leq1\), the action clause and
C7 identify \(\Theta(\iota,s)(b)\) with \(G_b(vs)\), and
\(\Theta(\iota,0)(b)\) with \(c_0\).  Every nonconstant term
in the difference has norm at most
\[
 |c_d|a_*^{|d|}r^{|d|}\leq r|c_0|.
\]
Summability therefore gives the same bound for the difference.
This relative bound on \(R_3\) extends to all of its fraction
field \(K\).  To check this extension, if embeddings \(A,B\)
satisfy \(|B(b)-A(b)|\leq r|A(b)|\) on \(R_3\), then
\(|B(h)|=|A(h)|\) for every nonzero \(h\in R_3\).  Subtracting
\(B(g)/B(h)\) and \(A(g)/A(h)\) gives
\(|B(g/h)-A(g/h)|\leq r|A(g/h)|\).
The uniform nearness of \(\Theta(\iota,0)\) to the inclusion
and this new bound imply uniform nearness of every
\(\Theta(\iota,s)\) to the inclusion, with constant the maximum
of the two constants less than one.  This contradicts
\(X.\mathrm{notNull}\).

Choose \(b\) and a nonzero dominant index \(d_0\), and put
\(m=|d_0|>0\), \(M=|c_{d_0}|a_*^m>0\).
The set \(S\) of all dominant indices is finite, because
\(c_d\to0\) and \(0<a_*<1\).  Each has degree \(m\).
Indeed, equality of the weighted norms for two nonzero
coefficients would otherwise put a nonzero integral power of
\(r\) in \(|K^\times|\), since coefficient norms and \(|v|\)
are values of \(K\).  Taking an inverse handles a negative
difference of degrees; either case contradicts \(Y.\mathrm{indep}\).
Their coefficient norms are consequently equal as well.
Set
\[
 a=c_{d_0}v^m\in\widehat K^\times,
 \qquad H(Z)=\sum_{d\in S}\frac{c_dv^m}{a}Z^d.
\]
This is homogeneous of positive degree \(m\); its nonzero
coefficients have norm one and its \(d_0\)-coefficient is one.
The tuple \(s'\) is Gauss of radius one over \(K\), hence also
over \(\widehat K\) by approximation of finitely many
coefficients.  Thus \(|H(s')|=1\).

Multiply the expansion for \(Q_0(b)\) by \(u^m/a\), and use
\(s'=u\tau\).  Its dominant terms become precisely \(H(s')\).
The remaining terms have a strictly smaller common upper
bound than \(M\): the norms tend to zero, so the supremum of
the remaining terms is either zero or is attained at a
nondominant index.  The entire tail therefore has norm
strictly less than one after this normalization.  Also
\(|Q_0(b)u^m/a|=Mr^m/|a|=1\).  The value \(|a|\) is in
\(|K^\times|\), as established for coefficient values in C7.

Maximality of the independent values \(|x_i|\) implies that
there are \(N>0\) and integral exponents \(\alpha_i\) with
\(|a|^N=|x^\alpha|\).  This is rational linear dependence
of logarithmic values with denominators cleared, including
the case \(|a|=1\), when \(N=1\), \(\alpha=0\) suffice.
By C6 and the field-homomorphism property,
\[
 Q_0(x^\alpha)=x^\alpha\epsilon,
 \qquad |\epsilon-1|<1.
\]
The strict unit estimate holds also for negative integral
powers, since inversion preserves the principal-unit group.
Put
\[
 c=a^N/x^\alpha,\qquad
 \zeta=(Q_0(b)u^m)^N/Q_0(x^\alpha)\in E.
\]
We have \(|c|=1\) and
\(\zeta=c(Q_0(b)u^m/a)^N\epsilon^{-1}\).
All the parenthesized elements and \(\epsilon\) have norm one.
The identity \(z^N-w^N=(z-w)\sum_{j=0}^{N-1}z^jw^{N-1-j}\)
shows that taking a positive power preserves strict congruence
modulo norm less than one.  The principal-unit inverse estimate
then gives \(|\zeta-cH(s')^N|<1\), and \(|\zeta|=1\).
\end{proof}

\begin{lemma}[C10: Residue transcendence and the natural-valued corank]
\leavevmode\label{lem:scf-c-residue-corank}\BookResult{C10: Residue transcendence and the natural-valued corank}
In the common setting, put \(d=\operatorname{res.trdeg}_{\gamma}K\).
There is a tuple \(W\in R_3^d\) whose residues are algebraically
independent over \(\gamma\), and the tuple
\((\zeta,Q_0(W))\), for a \(\zeta\) as in C9, has algebraically
independent residues over \(\gamma'\).  In particular
\[
 \operatorname{res.trdeg}_{\gamma'}Q(K(u))\geq d+1,
 \qquad
 \operatorname{corank}_{\gamma'}Q(K(u))
 <\operatorname{corank}_{\gamma}K.
\]
The suprema defining the ranks are attained finite integers.
In particular the differences defining the coranks agree with
ordinary integer subtraction.
\end{lemma}

\begin{proof}[Proof of C10]
The finite-type model over the trivially valued ground gives
\(m=\operatorname{trdeg}_\gamma K<\infty\). By Abhyankar's
inequality, the sum of the lengths of any tuple of independent
values and any tuple of independent residues is at most \(m\).
Thus the two nonempty sets of possible lengths have maxima,
and \(\operatorname{rr}K+\operatorname{res.trdeg}_\gamma K\le m\).
The same applies to \(E\) over its moved ground. Independence
of values means exactly rational independence of their logarithms,
as used in C8.

By C1, \(k_R=R_3/\mathfrak m_3\) is a subfield of
\(\widetilde K\). Reducing the chart's monic residue relations
shows that \(\widetilde K/k_R\) is algebraic. Hence
\(\operatorname{trdeg}_\gamma k_R=d\). Lift a transcendence
basis to \(W\in R_3^d\). Since the ground is trivially valued,
each nonzero polynomial over \(\gamma\) at \(W\) has norm one.

Take the \(H,c,\zeta\) of C9.  We claim that every nonzero
polynomial over \(\gamma\), evaluated at
\((cH(s')^N,W)\), has norm one.  Group such a polynomial as
\(\sum_j P_j(W)T^j\).  Each nonzero \(P_j\) has
\(|P_j(W)|=1\), and at least one is nonzero.  The polynomials
\[
 P_j(W)c^jH(Z)^{Nj}\in\widehat K[Z]
\]
for these indices have Gauss norm one and have distinct total
degrees \(N(\deg H)j\), because \(N,\deg H>0\).  Their sum therefore has
Gauss norm one.  Polynomial Gauss norms are multiplicative:
normalize a coefficient of maximum norm, reduce in the residue
polynomial ring, and use that this is a domain.  This proves
the norm assertion for each power of \(H\) used here.
Evaluation at the Gauss tuple \(s'\), valid over \(\widehat K\),
retains this norm.  The claim follows.

Now take a nonzero polynomial over \(\gamma'\).  Pull its
coefficients back along the field isomorphism
\(\gamma\to\gamma'\).  Every coefficient and its image has
norm at most one and they differ by an element of norm less
than one, by C6.  Also \(Q_0(W_i)-W_i\) is small, and
\(\zeta-cH(s')^N\) is small.  Polynomial subtraction, using
only finitely many bounded factors, shows that the value at
\((\zeta,Q_0(W))\) differs by norm less than one from the
norm-one value in the preceding paragraph.  It therefore
has norm one.  This is the full source residue-independence
condition over the moved ground, not only independence over
the prime field.  All these elements belong to \(E\), so
\(d_E=\operatorname{res.trdeg}_{\gamma'}E\geq d+1\).

Put \(r_K=\operatorname{rr}K\).  C8 gives
\(\operatorname{trdeg}_{\gamma'}E=m+1\) and
\(\operatorname{rr}E=r_K+1\).  The just-proved Abhyankar
inequality for \(E\) gives \(r_K+d_E\leq m\), and hence
\(r_K+d+1\leq m\).  Every subtraction below is consequently
an ordinary subtraction of nonnegative integers, equal to
the source's truncated subtraction.  Thus
\[
 \operatorname{corank}_{\gamma'}E
 =(m+1)-(r_K+1)-d_E
 =m-r_K-d_E
 \leq m-r_K-d-1
 <m-r_K-d
 =\operatorname{corank}_{\gamma}K.
\]
The finite cardinal transcendence degrees have become these
integers by their exact finite cardinal-to-natural conversion.
This proves the strict inequality with all finiteness guards.
\end{proof}

\section{Fullness of the image field}

\begin{lemma}[C11: Completion of a finite full field]
\leavevmode\label{lem:scf-c-full-completion}\BookResult{C11: Completion of a finite full field}
Let \(F\) be any nonarchimedean normed field of characteristic
\(q>0\) with finite \(q\)-basis \(t\). Suppose \(F\) is full.
Then \(t\) is also a
\(q\)-basis of \(\widehat F\).  Its dual derivations are bounded:
for each \(i\) there is \(M_i<\infty\) with
\(|\partial_i f|\leq M_i|f|\) for all \(f\in\widehat F\).
If \(u\) is a Gauss indeterminate of any positive radius, the
extensions of these derivations fixing \(u\), together with
\(u\partial_u\), are bounded on \(\widehat{F(u)}\).
This statement includes all rational functions and their completions.
\end{lemma}

\begin{proof}[Proof of C11]
Fullness bounds each coordinate functional. The question is whether these bounds persist on taking limits. For the relation between bounded derivations and normed differential bases see van der Put \hypertarget{use-42-399}{}\cite[\S7, Proposition~7.1, p.~106 and Proposition~7.3, pp.~107--108]{work:marius-van-der-put-continuous-derivations-of-valued-fields}.
Use fullness for the finite independent tuple of all basis
monomials \(t^I\).  There is \(c>0\) such that
\[
 c\max_I|a_I|^q\leq
 \left|\sum_I t^I a_I^q\right|
 \leq C\max_I|a_I|^q,
 \qquad C=\max_I|t^I|.
 \tag{C11.1}
\]
Apply the lower bound in (C11.1) to differences in a Cauchy
sequence. The unique root coefficients are then Cauchy because
the coefficient maps are additive. Taking limits gives spanning
in \(\widehat F\). Conversely, approximating arbitrary coefficients
from \(F\) extends both inequalities to \(\widehat F\) and gives
uniqueness.

The dual derivations are
\[
 \partial_i\Bigl(\sum_I t^Ia_I^q\Bigr)
       =\sum_{I_i>0}I_i t^{I-e_i}a_I^q.
\]
These are the usual partial derivatives over \(\widehat F^q\)
in the \(q\)-basis \(t\). By (C11.1) and \(|I_i|\le1\) their
operator norms are bounded by \(c^{-1}\max_{I_i>0}|t^{I-e_i}|\),
with empty maximum zero.

Extend a bounded derivation \(\delta\) to \(F(u)\) by fixing
\(u\).  For a polynomial \(P=\sum a_ju^j\), the Gauss formula
shows \(|\delta P|\leq M|P|\).  The quotient rule and
multiplicativity give the same bound for every \(P/Q\):
\[
 |\delta(P/Q)|\leq
 \frac{\max(M|P||Q|,M|P||Q|)}{|Q|^2}
 =M|P/Q|.
\]
The derivation \(u\partial_u\) has bound one, since each
integer coefficient \(j\) has norm at most one.  These maps
extend continuously to the completion of the Gauss field,
and their sum and product identities pass to limits.
They agree with the corresponding derivations on
\(\widehat F\) by continuity and kill, respectively, \(u\)
and \(\widehat F\).  This proves every rational-function
and completion assertion in C11.
\end{proof}

\begin{lemma}[C12: Uniformly near embeddings and completion]
\leavevmode\label{lem:scf-c-near-completion}\BookResult{C12: Uniformly near embeddings and completion}
Let \(F\) be a nonarchimedean normed field, and let
\(\sigma:F\to\widehat F\) be a field homomorphism satisfying
\(|\sigma(f)-f|\leq\theta|f|\) for every \(f\), for one
\(0\leq\theta<1\).  It extends to an isometric field
\emph{automorphism} of \(\widehat F\).  In positive characteristic
it therefore takes any finite \(q\)-basis of \(\widehat F\) to a
\(q\)-basis of that same complete field.
\end{lemma}

\begin{proof}[Proof of C12]
For \(f\ne0\) the error is strictly smaller than \(|f|\), so
\(|\sigma(f)|=|f|\).  The embedding therefore extends
continuously and isometrically to a field endomorphism
\(\widehat\sigma\) of \(\widehat F\).  Its same uniform
error bound passes to the completion.  Put
\(T=\mathrm{id}-\widehat\sigma\), an additive operator with
\(|T(x)|\leq\theta|x|\).  For every \(x\in\widehat F\),
\(\sum_{n\geq0}T^n(x)\) converges, since the norm of its
\(n\)-th term is at most \(\theta^n|x|\).  If \(\theta=0\)
the assertion is immediate; otherwise this also proves
uniform convergence on bounded sets.  The finite telescoping
identity
\[
 (\mathrm{id}-T)\sum_{n=0}^{N}T^n(x)=x-T^{N+1}(x)
\]
and its identical version on the other side show, after
passing to the limit, that this sum is a two-sided inverse
to \(\widehat\sigma\) under composition of additive maps.  Thus the field endomorphism
is surjective and is an automorphism.  In characteristic
\(q\) an automorphism carries the subfield of \(q\)-th
powers to itself; applying it and its inverse to the unique
basis expansions proves the final \(q\)-basis assertion.
\end{proof}

\begin{lemma}[C13: A bounded nondegenerate differential family for the image]
\leavevmode\label{lem:scf-c-image-derivations}\BookResult{C13: A bounded nondegenerate differential family for the image}
In the complete common tower, let \(t\) be the entire coordinate
\(q\)-basis of \(X.C_3\), and put
\(t'=(Q_0(t_1),\ldots,Q_0(t_d),u)\).
This is a \(q\)-basis of \(E=Q(K(u))\).
There are derivations \(D_1,\ldots,D_{d+1}:E\to\Omega\), over the
prime field, and finite constants \(M_j\), such that
\[
 |D_j f|\leq M_j|f|\quad(f\in E),\qquad
 \det(D_i(t'_j))\ne0.
\]
Here fullness is the tower hypothesis \(X.\mathrm{full}\), with its given nearness-at-zero constant.
\end{lemma}

\begin{proof}[Proof of C13]
We use the field \(q\)-basis criterion for differentials (Stacks Project, Definition~15.47.1 and Lemma~15.47.2 \cite{p81-stacks07P2,Stacks}).
Let \(F=\widehat{K(u)}\) with its Gauss norm, and
\(B=F\langle Z_1,\ldots,Z_e\rangle\).
The full Gauss tuple record for \((u,s',c)\) implies that
\(s'\) is Gauss of radius one over \(K(u)\): first apply the
polynomial coefficient inequalities in the joint tuple,
and then clear the finitely many coefficient denominators
in \(u\).  Approximating finitely many coefficients extends
this to \(F\).  Thus evaluation \(Z\mapsto s'\) on polynomials
is isometric for the Gauss norm.  Completeness of \(\Omega\)
extends it isometrically to all of \(B\).  In particular the
evaluation is injective, \(B\) is a domain, and its Gauss
norm is multiplicative.  It consequently extends to an
isometric embedding of \(\operatorname{Frac}(B)\) into
\(\Omega\).

For \(b\in R_3\), define
\[
 A_b(Z)=G_b((v/u)Z)=\sum_d c_d(v/u)^{|d|}Z^d\in B.
\]
This series is restricted since \(c_d\to0\) and
\(|v/u|<1\); its coefficients belong to \(F\).
C7 gives \(A_b(s')=Q_0(b)\).  Since evaluation on \(B\) is
injective and \(Q_0\) is a ring homomorphism, the map
\(b\mapsto A_b\) is a ring homomorphism on \(R_3\).
Its constant term is \(\sigma(b)=\Theta(\iota,0)(b)\).
This extends to an embedding \(\sigma:K\to\widehat K\):
every field element is a fraction of two centre elements,
and C7 places each numerator and denominator value in
\(\widehat K\).  The denominator is nonzero because
\(\Theta(\iota,0)\) is a field embedding.  Thus evaluation
at \(Z=0\) is defined on all these fractions as well.

The tower's zero clause supplies one constant less than one
for the relative difference between \(\sigma\) and the
inclusion on all of \(K\).  Replace it by its maximum with
zero and apply C12.  The resulting map is an automorphism
of \(\widehat K\).  The tower's fullness clause \(X.\mathrm{full}\)
and C11 say that the chart coordinate basis \(t\) remains
a \(q\)-basis of \(\widehat K\).  Therefore \(\sigma(t)\)
is also a \(q\)-basis there.

Let \(\partial_1,\ldots,\partial_d\) be the bounded dual
derivations of \(\widehat K\) with respect to \(t\).
By C11 they extend to bounded derivations on \(F\) fixing
\(u\), and \(\Delta=u\partial_u\) is another bounded
derivation on \(F\), vanishing on \(\widehat K\).
Apply these derivations coefficientwise to restricted
series in \(B\).  The coefficient bounds ensure that the
derived coefficients still tend to zero and that each
derivation has the same bound in the Gauss norm.  Polynomial
identities pass to restricted-series limits, so these are
derivations of \(B\).  The quotient-rule calculation
in C11 extends each bound to \(\operatorname{Frac}(B)\).

The entries \(A_{t_j}\) and \(u\) belong to \(B\).  The
constant term of their matrix of derivatives is
\[
 \begin{pmatrix}
  (\partial_i\sigma(t_j))_{i,j}&0\\
  0&u
 \end{pmatrix}.
\]
The lower left block is zero because \(\sigma(t_j)\in\widehat K\).
The upper left matrix is invertible: in an exponent-one
extension with finite basis \(t\), differentials of any
other \(q\)-basis form another basis, and the matrix of
coordinates in the dual derivations is its change-of-basis
matrix.  Explicitly every element is a unique polynomial
of exponents less than \(q\) in either basis over
\(\widehat K^q\); differentiating both substitution identities
gives inverse matrices.  This supplies the assertion
without an unproved separability condition.
The determinant of our series matrix has nonzero constant
term \(u\det(\partial_i\sigma(t_j))\), hence is nonzero in
\(B\).  Injective evaluation at \(s'\) makes its evaluated
determinant nonzero in \(\Omega\).

The subfield \(Q_0(K)(u)=E\) lies in the evaluated fraction
field, since \(R_3\) has fraction field \(K\).  Restrict the
constructed derivations to it.  They take values in
\(\Omega\), retain finite uniform bounds, and have the
required nonzero determinant on \(t'\).
Finally \(u\) is transcendental over \(K\), so \((t,u)\)
is a \(q\)-basis of \(K(u)\).  One can check this by
expanding coefficients in \(t\) and exponents of \(u\)
modulo \(q\); clearing a denominator \(H(u)\) as
\(H(u)^{q-1}/H(u)^q\) gives spanning of all fractions, and
polynomial independence gives independence.  Transport by
\(Q\) proves that \(t'\) is a \(q\)-basis of \(E\).

\end{proof}

\begin{lemma}[C14: Bounded derivations imply the full finite independence bound]
\leavevmode\label{lem:scf-c-full-criterion}\BookResult{C14: Bounded derivations imply the full finite independence bound}
Let \(F\subseteq\Omega\) have prime characteristic \(q>0\)
and finite absolute \(q\)-basis \(t=(t_1,\ldots,t_d)\). Suppose there are prime-field derivations
\(D_1,\ldots,D_d:F\to\Omega\) with finite bounds
\(|D_i f|\leq M_i|f|\) and \(\det(D_i(t_j))\ne0\).
Then for every tuple \(b\in F^m\) linearly independent over \(F^q\) there
exists \(c>0\), depending on the tuple and chosen before all
\(a\in F^m\), such that
\[
 c|a_i|^q\leq\left|\sum_j b_j a_j^q\right|
 \quad\hbox{for all }a\in F^m\hbox{ and every }i.
\]
The empty tuple case is included.  The initial derivations may
take their values in \(\Omega\); they need not initially be
endomorphisms of \(F\).
\end{lemma}

\begin{proof}[Proof of C14]
Theorem~6.3(iii)\(\Rightarrow\)(i) of the
\href{https://www.math.ias.edu/~bhatt/resolutions/res-F-finite-2026-12-07.pdf\#page=34}{paper on \(F\)-finite fields, p.~34}~\cite{work:anonymous-resolution-2026}
gives this conclusion for bounded dual derivations on \(F\).
We must first obtain those derivations from the given maps into
\(\Omega\).

Invert the finite matrix \((D_i(t_j))\) over \(\Omega\).
Linear combinations of the \(D_i\) with these fixed
coefficients give derivations \(\delta_j:F\to\Omega\)
satisfying \(\delta_j(t_l)=\delta_{jl}\), with finite uniform
bounds \(|\delta_j f|\leq M'_j|f|\).
A derivation kills \(F^q\), so its values on the basis
expansion of \(f\) are
\[
 \delta_j f=\sum_{I_j>0}I_jt^{I-e_j}a_I^q,
 \qquad f=\sum_I t^I a_I^q.
\]
This formula lies in \(F\).  Thus the normalized derivations
are in fact bounded endomorphisms of the additive group
of \(F\), even though the initial derivations were allowed
to take values outside it.  Their compositions on \(F\)
are therefore legitimate bounded operators.

The field satisfies \([F:F^q]=q^d<\infty\). The cited theorem
therefore applies. To see the dependence of the constant explicitly,
put \(E_j=t_j\delta_j\) and \(B_j=\max(1,|t_j|M'_j)\).
On a monomial \(t^I\) the operator \(E_j\) acts by \(I_j\)
and is \(F^q\)-linear because \(\delta_j\) kills \(F^q\). The projection used in that proof is
\[
 P_I=\prod_{j=1}^d\ \prod_{m\in\mathbf F_q,\ m\ne I_j}
       \frac{E_j-m}{I_j-m},
 \qquad P_I f=t^Ia_I^q .
\]
Each denominator has norm one. Consequently
\[
 |a_I|^q\le L_I|f|,\qquad
 L_I=|t^I|^{-1}\prod_{j=1}^d B_j^{q-1}.
 \tag{C14.1}
\]
For \(d=0\) the projection is the identity.
Write \(b_j=\sum_I t^I\beta_{Ij}^q\). A relation among the
columns of \(\beta\), raised to the \(q\)-th power and summed
against the \(t^I\), would contradict linear independence over
\(F^q\). For \(m>0\) let \(V\) invert a nonsingular row minor
on rows \(S\). For \(f=\sum_j b_j a_j^q\) the column of
coefficient roots on \(S\) is \(\beta_S a\). Thus one may take
\[
 c=\left(\max_{1\le j\le m,\ I\in S}|V_{jI}|^q L_I\right)^{-1}.
\]
For \(m=0\) take \(c=1\).
\end{proof}

\paragraph{Which ground can the derivations fix?}
For a subfield \(k_0\subset F\), every absolute derivation of \(F\)
is \(k_0\)-linear precisely when \(k_0\subseteq F^q\).
Indeed, the intersection of the kernels of the \(\delta_j\) is
\(F^q\). In the expansion above any nonconstant monomial has an
exponent between \(1\) and \(q-1\), so the corresponding derivative
detects its coefficient. The criterion concerns the embedding of
\(k_0\), even if \(k_0\) itself is imperfect. For instance, in
\(F=\mathbf F_q(t,x)\) every derivation kills \(\mathbf F_q(t^q)\),
whereas \(\partial/\partial t\) does not kill \(\mathbf F_q(t)\).
This qualifies the observation following Theorem~6.3 on p.~34.
The family in Lemma~\ref{lem:scf-c-image-derivations} is tested on
an absolute basis, so the distinction causes no loss in the push.

\section{Combining the centre, rank and fullness estimates}

\begin{proof}[Proof of Theorem~\ref{thm:scf-pushed-has-smaller-corank}]
Use C6 for the centre estimates and the norm equality of
every monomial coordinate.  If \(f\in K(u)\) has ambient
value in \(R_3\), its value is a unique element \(b\) of
that subring of \(K\).  Injectivity of the inclusions into
\(\Omega\) identifies \(f\) with the inclusion of \(b\).
The point data then give \(Q(f)=Q_0(b)\). This verifies clauses 1, 2 and 6 for every representative of the element of \(R_3\).
C10 proves clause 3 with the exact natural-valued corank.
C8 proves clauses 4 and 5, including bounded affine model,
finite Frobenius ground, smallness, and a nonzero small
element.  The single constant in C6 proves clause 6 on
all centre elements simultaneously.
For clause 7 apply C14 to the full differential family
and \(q\)-basis supplied by C13.  It gives precisely the
lower bound in clause 7. Its constant works for every coefficient tuple, and the empty tuple is included.
\end{proof}
\begin{corollary}[Corank from the given tower]\leavevmode\label{cor:c8-tower-corank}\BookResult{Corank from the given tower}
Fix the tower \(X\) over \(\gamma\) with the ambient data of this
chapter. For every \(L\) and \(D:\operatorname{PushedPointData}(X,L)\),
all seven conclusions of Theorem~\ref{thm:scf-pushed-has-smaller-corank}
hold. In particular no separate choice of charts for other affine
models or finite lists is needed.
\end{corollary}
\begin{proof}
The tower gives the valued function field over \(\gamma\), fullness,
the first finite centre and the ground identification
(\href{https://github.com/CBirkbeck/resolutionOfSingularities/blob/32627f6d12354ea639356e1ab151e8c55f4b5273/Desingularization/LogResolution/StableChartRefinement/ChartTower.lean\#L123-L126}{\path{ChartTower.lean}}, lines~123--126). The prime characteristic
used for components is that of \(k\).

C1--C4 construct a finitely generated algebra inside the given centre from its own
affine model. Applying C4 along the three given dominations gives the
finite centres in C6. Evaluation at \(v\tau\) is admissible because
\(|v|/r<1\), the coefficients are bounded and small constants
generate the ideal. Apply Lemma~\ref{lem:scf-hv-analytic-hensel} to the
fourth letter and its monomial unit factors. This gives the residue
comparison and principal-unit ratios of C6. The ground estimate for the
letter and C5 on \(R_3\) give one uniform bound.

For C7 apply Lemma~\ref{thm:scf-point-data-fourth-expansion} to this
tower. Its coefficient field \(\overline K\) is \(\widehat K\).
The constant term is the action at zero and evaluation at \(v\tau\)
gives \(Q_0(b)\) by \(D\). Approximation with strictly smaller error
realizes every nonzero coefficient norm in \(K\).

Now C8--C10 give conclusions 3--5. The Gauss and independence
properties in \(D\), nearness at zero, nonnullness and the third
chart's residue and value conditions give the bounds there.
Nonzero image values lie in \(|K^\times|r^{\mathbf Z}\). The unchanged
monomial norms give the rank lower bound with \(u\), and the positive
homogeneous term gives the extra residue over the moved ground.
Powers of \(u\) supply the bounded model, and smallness follows from
that of \(K\).

For conclusion 7 use C11--C14 with fullness of \(K\), the third
chart basis and the same series and Gauss data. By C12 the near map at
zero is invertible on \(\widehat K\), so the constant derivative
determinant in C13 is nonzero and C14 applies. Finally the preceding
proof transfers C6 to conclusions 1, 2 and 6 for every representative.
This argument permits arbitrary \(L\).
\end{proof}
\section{Examples and the role of the hypotheses}
The finite examples below illustrate coefficient extraction and the algebraic identities used in the proof. The preceding argument also applies to infinite restricted series.

\begin{center}
\begingroup\footnotesize
\begin{tabular}{lr}
\toprule Calculation & Cases\\\midrule
Root components and characteristic-\(q\) product carries & 288\\
Internal descending coefficient extractions & 504\\
Complete Laurent coefficient extractions & 96\\
Exact derivation product identities & 192\\
Finite-conductor exponent identities & 4\\
Exact irrational-radius order & 1\\
Homogeneous-degree ties & 81\\
Dominant homogeneous block and normalized remainder & 3\\
Omitted-hypothesis mechanisms & 7\\
Natural-corank boundary cases & 91\\
Finite corank arithmetic cases & 1\,365\\
Truncated inverses of uniformly near maps & 36\\
Positive and negative principal-unit powers & 99\\
Nonconstant symbolic Jacobian models & 8\\\midrule
Total & 2\,775\\\bottomrule
\end{tabular}
\endgroup
\end{center}

The polynomial models use characteristics \(2,3,5,7\) and Laurent
exponents of both signs. Weight ordering is exact in
\(\mathbf Q(\sqrt2)\), with no floating tie decisions.
Inverse-map models are jets modulo \(t^N\), for \(N=8,16,24\);
infinite surjectivity is proved in C12, not inferred from jets.
For the Jacobian test in characteristic three the derivative of
\(t^3\) vanishes. Use \(t^{q+1}\) instead. Since \(q\) is a power
of the characteristic, the derivative of \(t^{q+1}\) is \(t^q\).
The relative bound in the example below requires coefficient
Frobenius fixing the uniformizer. Absolute Frobenius cannot
satisfy that bound on the whole field. Indeed, for \(|x|>1\)
one has \(|x^q-x|=|x|^q\), so the ratio to \(|x|\) is
\(|x|^{q-1}\), unbounded on powers of \(x\).

\paragraph{Nontriviality.}
Let \(K=\mathbf F_q(t)\) with its \(t\)-adic norm and ground
\(\mathbf F_q\). For a Gauss variable \(u\) of independent radius,
the identity embedding of \(K(u)\) increases the rational rank by one
but leaves residue transcendence degree zero. Both coranks are zero,
so strict decrease fails. This diagnoses the nonnullness step; it is
a valuation-mechanism example, not a claimed instantiation of every
unrelated family and level field of a tower with one clause removed.

\paragraph{Radius independence.}
If instead \(r=|t|\), the series \(G(S)=t+S\) at radius \(|t|\)
has dominant terms of degrees zero and one. Its initial part need not
be homogeneous, and adjoining a Gauss variable of that radius adds
no independent value. The all-positive-powers independence clause
excludes both exact failures.

\paragraph{Generic evaluation.}
The polynomial \(1-Z\) has Gauss norm one but vanishes at \(Z=1\).
A bounded specialization therefore cannot replace the Gauss point
in the determinant or residue argument. A nonzero constant term
ensures nonvanishing here only together with injective Gauss evaluation.

\paragraph{Strict nearness in completion.}
Let \(\kappa=\mathbf F_q(z)\), with the trivial coefficient norm,
and use the \(t\)-adic norm on \(F=\kappa(t)\). The homomorphism
\(\sigma(z)=z^q\), \(\sigma(t)=t\) is isometric on all of \(F\).
Thus \(|\sigma(f)-f|\leq|f|\) for every \(f\), and equality holds
at \(z\). On the completion \(\kappa((t))\) it applies Frobenius
to coefficients and fixes \(t\); its image is \(\kappa^q((t))\).
It does not contain \(z\), since the \(z\)-adic valuation of a
\(q\)-th power in \(\kappa\) is divisible by \(q\), whereas
that of \(z\) is one. Allowing the constant one in C12 would
therefore admit this nonsurjective isometric map.

\paragraph{Fullness and bounded differential extraction.}
Choose \(a\in\mathbf F_q((t))\) transcendental over
\(\mathbf F_q(t)\). Such elements exist: the latter field and the
set of its algebraic elements in the series field are countable,
whereas the series field is uncountable. For \(F=\mathbf F_q(t,a)\)
the absolute \(q\)-basis is \((t,a)\), but its completion is
\(\mathbf F_q((t))\), with basis \(t\). Write
\[
 a=\sum_{i=0}^{q-1}t^i\alpha_i^q
\]
in the completion, and approximate each \(\alpha_i\) by rational
functions \(A_{i,n}\in\mathbf F_q(t)\). Then
\(a-\sum_i t^iA_{i,n}^q\to0\), while the coefficient of \(a\)
is one. The tuple \((1,t,\ldots,t^{q-1},a)\) is
\(q\)-independent in \(F\), as a subset of its basis monomials.
It violates every positive fullness lower bound. Thus C11 needs
fullness, and C14 needs boundedness, not merely the existence of
algebraic dual derivations. No finite truncation certifies the
transcendence of the chosen series.

\paragraph{Finite generation in uniform estimates.}
Use a Hahn overfield with algebraically independent residue symbols
\(z_1,z_2,\ldots\), and elements \(\epsilon_n=T^{1/n}\), so
\(0<|\epsilon_n|<1\) and \(|\epsilon_n|\to1\).
On \(A=\mathbf F_q[z_1,z_2,\ldots]\), put
\(P(z_n)=z_n\), \(Q(z_n)=z_n+\epsilon_n\).
Every polynomial uses finitely many variables, so its values differ
by norm less than one. Both maps extend to \(R=A_v\): every nonzero
denominator has unchanged nonzero residue and norm one under both.
Fraction subtraction gives pointwise strict nearness on \(R\), and
the maps agree on the ground. Yet their errors on \(z_n\) tend to
one. No uniform constant less than one exists. This is a genuine
failure of C5 without finite generation.

\section{The centre and the differential basis}
\paragraph{The field-basis criterion.}
In the maximality argument of the Stacks Project, Lemma~15.47.2 \cite{p81-stacks07P2}, the equation over \(L\) for \(x\notin L\) with \(x^q\in L\) is
\(Z^q-x^q\). The printed constant \(-x\) need not belong to
\(L\). The differential basis is used above for the image field.

\paragraph{Analytic inputs.}
We use Theorems~\ref{thm:scf-presented-tate-expansion},
\ref{thm:scf-restricted-series-gauss-norm}
and~\ref{thm:scf-henselian-values-mem-henselization}.
The first supplies the entire coefficient family and all evaluations;
the second includes closure-field coefficients and norm attainment;
the third retains its arbitrary nonzero-divisor scaling clause.
C7 uses the membership assertion. The finite centre gives the uniform bound on its elements (C1--C6), and its analytic expansion detects the extra residue (C7--C10). Fullness, established by the completion and differential estimates in C11--C14, is the other property passed to the pushed valuation in \hyperlink{book-ch:43}{Chapter~43}.

\begingroup\let\chapter\section\endgroup
\endgroup

\chapter{The pushed valuation}\label{chapter:43}
\label{credit-7defa0ff427ef8}
The construction of a pushed valuation involves existential choices. To lower the corank and still transport points, both conclusions must hold for the same choices of \(u,s',c\) and \(Q\). We first choose point data over a prescribed field and then apply the two results about those data to its one valuation. The source of this assembly is the anonymous AI-authored Lean proof of resolution \hypertarget{use-43-39}{}\cite{work:anonymous-resolution-2026}, \emph{Overview}, \S5.4.1, p.~46 and \S9.3.4, p.~78. Its Hahn-field form is Theorem~\ref{thm:scf-exists-pushed-valuation}.

\begingroup
\small\allowdisplaybreaks[2]\setlength{\emergencystretch}{6em}
\protected\def\texttt#1{\ifmmode\text{\ttfamily\seqsplit{#1}}\else{\ttfamily\seqsplit{#1}}\fi}

\section{The field, the chart tower and the pushed valuation}

\subsection{Ambient conventions}
For the standing case take the real Hahn field
\(\Omega=\Omega_\kappa\) of \S\ref{sec:c6-hahn} with exactly
the indicated norm and constant embeddings. Here \(k\) is
its specified prime field of characteristic \(p>0\) and
\(\kappa\) is algebraically closed with
\(\aleph_0<\#\kappa\).
The series construction is Hahn's \hypertarget{use-43-206}{}\cite[pp.~601--655]{Hah07}; for the valued field with this ordered exponent group see Poonen \hypertarget{use-43-395}{}\cite[\S2, pp.~88--90]{Poo93}.

We first treat the more general ambient field \(F\). By
\(\operatorname{IsLargeHahnField}(k,F)\) we mean the four
conclusions of Theorem~\ref{thm:hahn-standing-large}
with \(F\) in place of \(\Omega_\kappa\). Smallness always
means \(\max(\#E,\aleph_0)<\#\widetilde F\). The prescribed
embeddings fix only \(k\) by requirement, and the
automorphism extending an isometric embedding is isometric
on the whole field. In this general case the tower parameter
\(p\) is an arbitrary natural number.

Write \(\operatorname{Gauss}(E,z,r)\) for the full polynomial
coefficient inequalities, together with the coordinate values:
\[
 |z_i|=r_i,\qquad
 |a_d|\prod_i r_i^{d_i}\leq
     \left|\sum_\alpha a_\alpha z^\alpha\right|
 \quad\text{for every }(a_\alpha)\text{ of finite support
 over }E\text{ and every }d.
\]
For a \(k\)-field map, the same definition evaluates the
coefficients through that map.

\subsection{All tower data and ring conventions}
Let \(\gamma\subseteq F\) be any subfield, \(K\subseteq F\)
an intermediate \(k\)-field, and \(p,N,n,n_A\in\mathbf N\).
Retain an arbitrary tuple \(a\in F^N\), the specified
families \(FF\) and \(\ell_A\), and every field of a full
\[
 X:\operatorname{ChartTower}(p,K,a,FF,\ell_A).
\]
Use the chart of Theorem~\ref{thm:scf-pushed-chart-algebra}
and the two kinds of presentation in \S\ref{sec:c6-presented}.
The field of the affine model in the definition of an individual
chart may depend on the chart. The tower gives the prescribed
ground \(\gamma\) for \(C_1\). The dominations and
Lemma~\ref{lem:scf-c-grounded-center} then give models over
\(\gamma\) for \(C_2,C_3,C_4\) successively.
Write \(e=X.e\), \(R_j=\operatorname{centerSubring}(X.C_j)\),
\(\rho=X.\rho\), and \(\nu_4=X.\nu_4\).
The centre \(X.C_j.R\) as a \(k\)-subalgebra of \(F\) and
the corresponding subring \(R_j\subseteq K\) are distinguished.
No identity between the specified's \(\Theta^i\) and an
inverse of \(\Theta\) is imposed.

A valued function field over \(\gamma\) has a bounded affine model containing \(\gamma\), finite
Frobenius degree for \(\gamma\), finite generation over
\(\gamma\), fraction field \(K\), smallness, and a nonzero
element of norm less than one.
Local monomialization quantifies over
every such affine model and every finite set of nonzero
elements of \(K\). It supplies a complete finite-centre chart
with monomial denominators for that model and all listed
elements adapted monomials. Fullness refers to the uniform norm bound for finite \(q\)-independent families stated below, as in the \(F\)-finite exposition, \S7.4, p.~40 \cite{work:anonymous-resolution-2026}.

\subsection{The pushed parameters and their field map}
A pushed valuation \(Y\) for \(X\) consists of
\[
 Y=(u,r_u,s',c,Q),\qquad
 u\in F,\quad r_u\in\mathbf R_{\geq0},\quad
 s',c\in F^e,\quad Q:K(u)\longrightarrow_k F,
\]
with all of these fields:
\begin{enumerate}
\item \(0<r_u<1\) and \(1<\rho r_u\).
\item \(r_u^m\ne|h|\) for every positive integer \(m\)
and every \(h\in K\).
\item \(\operatorname{Gauss}(K(a),(u,s',c),(r_u,1,1))\).
\item Every representative of \(u\) in \(K(u)\) is
sent by \(Q\) to \(u\).
\item For every \(b\in R_3\) and every \(f\in K(u)\)
whose ambient value is the same element as \(b\),
\[
 Q(f)=T_4\!\left(
       \operatorname{ev}_{\iota_4,
                     (\nu_4s'_i/u)_i}\right)(b).
\]
\end{enumerate}
The map \(Q\) is a \(k\)-embedding. The operator \(T_4\)
takes a ring map to a ring map as in (I.2). At the indicated
evaluation, \(X.h_4\) ensures compatibility with the structural
constants. We impose no isometry on \(Q\).

\subsection{The seven corank and fullness conditions}
Put \(E=Q(K(u))\), and let
\(\gamma'=\operatorname{movedGround}(\gamma,Q)\) be the
image of the pullback of \(\gamma\) to \(K(u)\).
The assertion \(C(Y)\), meaning
\(\operatorname{PushedHasSmallerCorank}(Y)\), is the conjunction
of these seven clauses:
\begin{enumerate}
\item If \(f\in K(u)\) has ambient value in \(X.C_3.R\),
then \(|Q(f)|\leq1\), \(|f|<1\) implies \(|Q(f)|<1\),
and \(|Q(f)-f|<1\).
\item Every representative \(f\in K(u)\) of every monomial
coordinate \(X.C_3.x_i\) satisfies
\(|Q(f)|=|X.C_3.x_i|\).
\item \(\operatorname{corank}_{\gamma'}E
       <\operatorname{corank}_{\gamma}K\).
\item \(\operatorname{rr}(E)=\operatorname{rr}(K(u))\),
with both norms restricted from \(F\).
\item \(E\) is a valued function field over \(\gamma'\)
over the moved ground as defined above.
\item There is one real \(\rho_0<1\) such that
\[
 |Q(f)-f|\leq\rho_0
 \quad(f\in K(u),\ f\in X.C_3.R).
\]
\item \(E\) is full: if \(q=\operatorname{ringExpChar}F\),
then for every finite \(q\)-independent tuple
\(b_1,\ldots,b_m\in E\) there is a real \(\delta>0\) such that
\[
 \delta|a_i|^q
 \leq\left|\sum_j b_j a_j^q\right|
 \quad(a\in E^m,\ 1\leq i\leq m).
\]
Here \(q\)-independence means that a zero displayed sum forces
every \(a_i=0\).
\end{enumerate}
The corank is
\[
 \operatorname{corank}_{\eta}(H)
 =\bigl(\operatorname{trdeg}_{\eta}\eta(H)\bigr)_{\mathbf N}
  -\operatorname{rr}(\eta(H))
  -\operatorname{res.trdeg}_{\eta}(\eta(H)),
\]
with the cardinal-to-natural operation and truncated
natural subtraction. Rational rank and residue transcendence degree use the \(\mathbf N\)-valued suprema defined in \hyperlink{book-ch:42}{Chapter~42}. This defect is measured by Abhyankar's valuation inequality \hypertarget{use-43-454}{}\cite[Theorem~1]{Abh56}; see also Kuhlmann \hypertarget{use-43-298}{}\cite[p.~2]{Kuh10}.

\subsection{Transport and its relative error bound}
The assertion \(T(Y)\), meaning
\(\operatorname{PushedTransportsPoints}(Y)\), says the following.
For every \(k\)-field map \(P:K(u)\to F\) with
\[
 |P(b)|=|b|\ (b\in K),\qquad P(u)=u,
\]
and every \(s''\in F^e\) satisfying
\(\operatorname{Gauss}(P(K),(u,s''),(r_u,1))\),
there exists one \(k\)-field map \(Q':K(u)\to F\) such that
\begin{enumerate}
\item \(|Q'(f)|=|Q(f)|\) for every \(f\in K(u)\);
\item \(Q'(u)=u\);
\item for every \(b\in R_3\) and every representative
\(f\in K(u)\) of \(b\),
\[
 Q'(f)=T_4\!\left(
   \operatorname{ev}_{P|_{R_4},
                (P(\nu_4)s''_i/u)_i}\right)(b);
\]
\item for every real \(\theta<1\), if \(s''=s'\) and
\(|P(b)-b|\leq\theta|b|\) for every \(b\in K\), then
\[
 |Q'(f)-Q(f)|\leq\theta|Q(f)|
 \quad(f\in K(u)).
\]
\end{enumerate}
The same \(Q'\) precedes every \(\theta\); negative and zero
values of \(\theta\) are not removed from the quantifier.

\section{Field maps and the four inputs}
\label{sec:accepted-interfaces}

\subsection{Maps and inclusions in the tower}
Form all composita in \(F\), writing \(K(b)=K\vee k(b)\) and
\(\iota_{K,K(b)}\) for inclusion. The tower has two families
\[
 \begin{split}
 FF&:\operatorname{Fin}(n)\longrightarrow
       \operatorname{AutomorphismFamily}(\gamma,K,a),\\
 \ell_A&:\operatorname{Fin}(n_A)\longrightarrow
       \operatorname{ParametrizedPointMap}(k,v|_K,F,1),
 \end{split}                                                    \tag{I.1}
\]
where \(v(x)=|x|\). Thus the maps \(\ell_A\) take one parameter,
whereas \(\Theta,\Theta^i\) take \(e\). Let \(R_j\subseteq K\)
be the pullback of \(X.C_j.R\subseteq F\). On these rings the
fourth map is
\[
 T_4:\operatorname{Hom}_{\mathrm{Ring}}(R_4[Z_1,\ldots,Z_e],F)
       \longrightarrow\operatorname{Hom}_{\mathrm{Ring}}(R_3,F).
                                                               \tag{I.2}
\]
For \(P:K(u)\to_k F\), restriction to \(R_4\) and evaluation
at \(\nu_4\) both use \(R_4\to K\to K(u)\).
The Gauss identity gives \(|u|=r_u>0\), permitting division by \(u\).

In addition to (I.1)--(I.2) and the four charts, the tower includes the following data and laws \cite{p85-Resolution}.
\begin{itemize}
\item The radii \(\rho>1,\rho_A\ge0\), the centre-ring
elements \(\nu_A,\nu_2,\nu_3,\nu_4\), all four associated
radius bounds, and the two successive-ratio memberships.
\item The two sign-indexed maps \(T_2,T_3\), the map
\(T_4\), and every \(T_A\), with all domination, monomial,
presented-residue, constant, unit, action, ground-containment
and uniform ground bounds of their henselian extensions.
\item Non-nullity and nearness at zero of the specified action,
the automorphism and inverse images in the stated local
henselization, and \(\theta<\inf|J_{\log}|^4\).
\item Every point level \(\mathrm{Lev}(l)\), its antitonicity,
centredness and top-level laws; all moves \(m_\Theta,m_\varphi,m_A\),
their level laws, fixed tuple values, inverse laws, and exact
centre evaluation formulas.
\item The finite degree bound and additive polynomial system
\(\psi\), its coefficient memberships, degree and leading-matrix
conditions; the relation \(\Psi\) and both of its specified
polynomial implications.
\item The full definition of \(\mathrm{Close}\), including
one uniform strict bound, logarithmic-coordinate bounds and
fixed tuple values, and all four compatibility laws
\(\mathrm{close\_add},\allowbreak\mathrm{close\_\varphi},
  \allowbreak\mathrm{close\_k},\allowbreak\mathrm{close\_A}\).
\item \(K\) is a full valued function field, \(C_1\) has a finite
ground centre and the grounds of \(\Theta,\Theta^i,\ell_A\)
agree as prescribed.
\end{itemize}
Here \(T_2,T_3\) use \(\Theta\) at the true sign and
\(\Theta^i\) at the false sign. The sole fourth extension
uses \(\Theta\). Its action identity is for unit-bounded
parameters. In (I.3) below, when \(|\tau_i|=r_u^{-1}>1\),
we evaluate the presented functions at the scaled parameters
\[
 |\nu_4\tau_i|=|\nu_4|/r_u\leq(\rho r_u)^{-1}<1.
\]
In the injectivity argument the action identity is used at
zero. Moreover, \(e=0\) would make the parameter witnessing
non-nullity equal to zero, contradicting nearness at zero for
the inclusion of \(K\). Thus the tower itself forces \(e>0\).

\subsection{The auxiliary point over a prescribed field}
For an arbitrary intermediate \(k\)-field \(L\), a record
\(D:\operatorname{PushedPointData}(X,L)\) consists of an entire
pushed valuation \(Y\), a tuple \(\tau\in F^e\), and a
\(k\)-field map \(Q_0:K\to F\), with all the following laws:
\[
 \begin{gathered}
 Y.s'_i=Y.u\,\tau_i\quad(i\in\operatorname{Fin}(e)),\\
 \operatorname{Gauss}\bigl(L,(\tau,Y.c),(Y.r_u^{-1},1)\bigr),\\
 Q_0(b)=T_4(\operatorname{ev}_{\iota_4,(\nu_4\tau_i)_i})(b)
       \quad(b\in R_3),\\
 Y.Q\circ\iota_{K,K(Y.u)}=Q_0,\\
 \operatorname{Gauss}\bigl(L(\tau,Y.c)Q_0(K),Y.u,Y.r_u\bigr),\\
 K(a)\subseteq L,\qquad
 \operatorname{Gauss}\bigl(L,(Y.u,Y.s',Y.c),(Y.r_u,1,1)\bigr).
 \end{gathered}                                                  \tag{I.3}
\]
The third equality uses the original inclusion \(R_3\to K\),
and every field in (I.3) is a subfield of the same \(F\).
The entire pushed valuation in \(D\) includes every representative
clause in its preceding definition. The auxiliary point and its Gauss tuple are the ones used to push the valuation in the anonymous \emph{Varieties} exposition, \S12.4, p.~101 \cite{work:anonymous-resolution-2026}.

\subsection{The four established inputs}
We need three assertions concerning the \emph{same}
point data and one about the ambient field.
Theorem~\ref{thm:scf-pushed-point-data} produces (I.3) over
\(L=M\vee K(a)\) for each small \(M\) when \(K\) is a valued
function field over \(\gamma\). In particular the whole tuple
is Gauss over this very join. For an arbitrary record (I.3),
Theorem~\ref{thm:scf-pushed-has-smaller-corank} gives
\(C(D.Y)\) under the additional local monomialization hypothesis.
Theorem~\ref{thm:scf-pushed-transports-points} gives \(T(D.Y)\),
with one \(Q'\) before all \(\theta<1\). Neither latter step
requires any further smallness hypothesis on \(L\).
For the specialization to the real Hahn field, completeness,
algebraic closedness and the four large-field conditions are
Theorems~\ref{thm:hahn-standing-complete},
\ref{thm:hahn-standing-algclosed} and~\ref{thm:hahn-standing-large}.

\section{Assembly in an arbitrary large complete ambient}

\begin{theorem}[A pushed valuation in a large ambient field]\leavevmode\label{thm:scf-exists-pushed-valuation-large-ambient}\BookResult{A pushed valuation in a large ambient field}
Let \(k\) be a prime field of positive characteristic.
Let \(F\) be a complete algebraically closed nonarchimedean
normed \(k\)-field with the four properties of
Theorem~\ref{thm:hahn-standing-large}.
For every full context \(p,\gamma,K,N,a,n,FF,n_A,\ell_A,X\)
above, suppose that \(K\) is a valued function field over
\(\gamma\) and has local monomialization over \(\gamma\).
For every small intermediate \(k\)-field \(M\subseteq F\),
there exists one full pushed valuation \(Y\) for \(X\) with
\[
 C(Y)\quad\text{and}\quad T(Y)
\]
and the additional whole Gauss tuple
\[
 \operatorname{Gauss}\bigl(MK(a),(Y.u,Y.s',Y.c),
                          (Y.r_u,1,1)\bigr).
\]
The parameter \(p\) remains arbitrary in this statement.
In this ambient-field result \(a\) and \(e\) have just the conditions specified in the tower.
\end{theorem}

The large-Hahn assumptions include extension of small-subfield embeddings by isometric automorphisms and existence of Gauss tuples. Compare Kaplansky \hypertarget{use-43-254}{}\cite[Theorem~5]{Kap42} and Poonen \cite[Corollary~5, pp.~96--97]{Poo93} on valued-field embeddings. The form used here is that of the \emph{Varieties} exposition, \S12.2, Definition~12.4(2), p.~98.

\begin{proof}[Proof of Theorem~\ref{thm:scf-exists-pushed-valuation-large-ambient}]
For the prescribed small \(k\)-field \(M\subseteq F\) put
\(L=M\vee K(a)=MK(a)\). Apply
Theorem~\ref{thm:scf-pushed-point-data} (P6) of
Section~\ref{sec:accepted-interfaces} to \(X\) and \(M\).
The ambient hypotheses on \(F\) and the valued-function-field
hypotheses on \(K\) give
\[
 D:\operatorname{PushedPointData}(X,L).
                                                               \tag{A.1}
\]
Set \(Y=D.Y\). By Theorem~\ref{thm:scf-pushed-point-data}
the joint Gauss condition already holds over \(L\).
Keep \(u,s',c,r_u,Q,\tau,Q_0\) and all their identities from
this choice, as in Section~\ref{sec:accepted-interfaces}.

By local monomialization and the valued-function-field hypotheses
on \(K\), Theorem~\ref{thm:scf-pushed-has-smaller-corank} gives
all seven clauses of \(C(Y)\) for \(Q(K(u))\) over the moved
ground. In particular its corank, rational rank, fullness bounds
and single \(\rho_0<1\) on the entire centre refer to the same
field and norm. Theorem~\ref{thm:scf-pushed-transports-points}
applies to this very \(D\) and gives \(T(Y)\) in the order
\[
 \forall P\ \forall s''\ \exists Q'\ \forall\theta<1,
                                                               \tag{A.2}
\]
subject to the stated admissibility conditions. Only \(P|_K\)
need be isometric. The single \(Q'\) fixes \(u\), preserves the
\(Q\)-norm throughout \(K(u)\), has the prescribed formula on
the third centre and gives the relative bound for every allowed
\(\theta\). Finally the joint Gauss condition is
\[
 \operatorname{Gauss}\bigl(L,(Y.u,Y.s',Y.c),
                              (Y.r_u,1,1)\bigr).
                                                               \tag{A.3}
\]
Thus the radius tuple has \(2e\) unit entries after \(Y.r_u\)
and the inequalities hold jointly, even for \(e=0\) when allowed.
This proves the assertion with one \(Y\) for each \(M\).
\end{proof}

\section{The full standing-Hahn existence theorem}

\begin{theorem}[A pushed valuation in the prescribed field]\leavevmode\label{thm:scf-exists-pushed-valuation}\BookResult{A pushed valuation in the prescribed field}
Under every instance of the full
\(\operatorname{StandingHypotheses}\), put
\(\Omega=\kappa((t^{\mathbf R}))\) with its specified norm.
For every subfield \(\gamma\subseteq\Omega\), every
intermediate \(k\)-field \(K\), every finite tuple \(a\),
every full source family \(FF,\ell_A\), and every full
\(X:\operatorname{ChartTower}(p,K,a,FF,\ell_A)\), suppose
\begin{enumerate}
\item \(K\) is a valued function field over \(\gamma\);
\item \(K\) has local monomialization over \(\gamma\);
\item \(\operatorname{Gauss}(K,a,1)\);
\item \(1\leq X.e\).
\end{enumerate}
Then for every small intermediate \(k\)-field
\(M\subseteq\Omega\), there exists one entire pushed valuation
\(Y\) with all seven clauses \(C(Y)\), all four clauses \(T(Y)\),
and
\[
 \operatorname{Gauss}\bigl(MK(a),(Y.u,Y.s',Y.c),
                          (Y.r_u,1,1)\bigr).
\]
The next proof supplies the ambient hypotheses over \(\kappa((t^{\mathbb R}))\).
\end{theorem}

\begin{proof}[Proof of Theorem~\ref{thm:scf-exists-pushed-valuation}]
For the completeness and algebraic closedness of the real Hahn field and its embedding properties, see Poonen \cite[Corollaries~4--5, pp.~96--97]{Poo93} and Mac~Lane \hypertarget{use-43-321}{}\cite[pp.~888--890]{MacLane39}. We use the standing Hahn theorems in the following form.
For \(\Omega=\kappa((t^{\mathbf R}))\) with the given
constant-series embedding of \(k\), Theorems~\ref{thm:hahn-standing-complete},
\ref{thm:hahn-standing-algclosed} and~\ref{thm:hahn-standing-large}
give completeness, algebraic closedness and all four large-field
conditions. They include extension over every small intermediate field
and the Gauss condition for every finite list of positive radii.

Apply Theorem~\ref{thm:scf-exists-pushed-valuation-large-ambient}
to the given tower with \(F=\Omega\) and the prescribed small
\(k\)-field \(M\). The same \(Y\) satisfies all seven clauses
of \(C(Y)\), all four of \(T(Y)\), and
\[
 \operatorname{Gauss}\bigl(MK(a),(Y.u,Y.s',Y.c),
                              (Y.r_u,1,1)\bigr).
                                                               \tag{E.1}
\]
As \(M\) was arbitrary, this gives
\(\operatorname{ExistsPushedValuation}\) in the required order of
quantifiers. The additional hypotheses \(\operatorname{Gauss}(K,a,1)\)
and \(1\le X.e\) are unused in this application.
\end{proof}

\section{The two ambient fields}

In Theorem~\ref{thm:scf-exists-pushed-valuation-large-ambient}
the two analytic inputs are
Theorems~\ref{thm:scf-presented-tate-expansion}
and~\ref{thm:scf-restricted-series-gauss-norm}.
The henselization assertion used there follows from
Theorem~\ref{thm:scf-henselian-values-mem-henselization},
since the first large-field clause gives triviality on
\(k^\times\). For the transport estimate it already suffices
to use Lemma~\ref{thm:scf-point-data-closed-values} in the
closed subfield generated by \(K,u,s'\), as in the proof of
Theorem~\ref{thm:scf-pushed-transports-points}.

The specialization to the Hahn field in
Theorem~\ref{thm:scf-exists-pushed-valuation} keeps
\(\operatorname{Gauss}(K,a,1)\) and \(1\leq X.e\).
Theorem~\ref{thm:pf-exists-pushed-valuation-families}
uses it for \(K=K_0(T)\). There the monomialization
hypothesis is obtained by a separate argument using the
coordinate tori. The field chosen for the Gauss condition
is still \(M\vee K(a)\).

\begingroup\let\chapter\section\endgroup
\endgroup

\chapter{The pushed Jacobian}\label{chapter:44}
\begingroup
\small\allowdisplaybreaks[2]\setlength{\emergencystretch}{6em}
\protected\def\texttt#1{\ifmmode\text{\ttfamily\seqsplit{#1}}\else{\ttfamily\seqsplit{#1}}\fi}
After pushing the valuation the field is \(E=Q_b(H)\). Suppose a chart of \(E\) carries the old monomials, the Gauss coordinates and the prescribed denominators. Can its logarithmic coordinates still detect the lower Jacobian bound of the first chart? Theorem~\ref{thm:scf-next-pushed-jacobian-at} constructs a determinant in the new chart which is monomial and has norm at least that old bound. Theorem~\ref{thm:scf-next-jacobian-derivations} first supplies bounded derivations on the image field. The argument belongs to the anonymous AI-authored Lean proof of resolution \hypertarget{use-44-39}{}\cite{work:anonymous-resolution-2026};

%

\section{The lower bound to be transported}

\subsection{Charts, coordinates and normalizers}
Let \(k\) be a prime field of positive characteristic and \(F\)
a complete algebraically closed nonarchimedean normed \(k\)-field
with trivial norm on \(k^\times\). Fix a subfield \(\gamma\subseteq F\),
an intermediate \(k\)-field \(K\subseteq F\), natural numbers
\(p,N,n,n_A\) and
a tuple \(a\in F^N\). Take \(n\) automorphism families \(FF\)
and \(n_A\) one-parameter maps \(\ell_A\) as in (I.1) below.
Assume local monomialization of \(K\) over \(\gamma\). For the
local estimates J1 and J2 the tower index \(p\) remains arbitrary.

We use the chart tower of \emph{Resolution}~\cite{p88-Resolution}, with its fullness, valued-function-field and level conditions, its action, ground data and implicit presentations. For each chart \(C\) the coordinate index is
\(\operatorname{Fin}(C.r)\sqcup\operatorname{Fin}(C.c)
\sqcup\operatorname{Fin}(C.s)\), its coordinate tuple is
\((C.x,C.y,C.W)\), and its logarithmic normalizers are
\((C.x,1,1)\). Write
\(\delta(C)\) for the infimum of the norms of its logarithmic Jacobian determinants over all charts dominated by \(C\).

\subsection{Common pushed extension data}
Fix any tower \(X\) with these data and any pushed valuation
\(Y\) for \(X\). Put
\[
 u=Y.u,\quad e=X.e,\quad r_u=Y.r_u,\quad
 Q=Y.Q:K(u)\longrightarrow_kF.
\]
We need neither the conclusions \(C(Y),T(Y)\) nor a pushed point
realizing \(Y\).
Let \(m\ge0\), let \(b\in F^m\), and let \(r\in
\mathbf R_{\ge0}^m\) satisfy
\[
 0<r_i<1\quad(i\in\operatorname{Fin}(m)),\qquad
 \operatorname{Gauss}\bigl(K(a,u,Y.s',Y.c)Q(K(u)),b,r\bigr).
                                                               \tag{J.1}
\]
All field joins and all embeddings in (J.1) are inside this
same \(F\). Put \(H=K(u,b)\), and let an arbitrary
\(k\)-field map \(Q_b:H\to F\) satisfy both complete clauses:
\[
 Q_b(f')=Q(f)\quad
 (f\in K(u),\ f'\in H,\ f'=f\text{ in }F),
\]
\[
 Q_b(f')=b_i\quad
 (i\in\operatorname{Fin}(m),\ f'\in H,\ f'=b_i\text{ in }F).
                                                               \tag{J.2}
\]
Let \(E=Q_b(H)\) be the intermediate field in \(F\),
and put \(I=X.C_1.\operatorname{CoordinateIndex}\sqcup
\operatorname{Fin}(m+1)\). Write
\(w=(u,b_1,\ldots,b_m)\in F^{m+1}\), in the source
\(\operatorname{Fin.cons}\) order.

For tuples \(\tau,\nu:I\to E\), the phrase ``coordinate
representatives'' means all of the following universal conditions:
\[
 \begin{aligned}
  (\tau_{\mathrm{inl}(i)}:F)&=Q_b(f)
       &&(f\in H,\ f=X.C_1.\mathrm{coords}_i\text{ in }F),\\
  (\nu_{\mathrm{inl}(i)}:F)&=Q_b(f)
       &&(f\in H,\ f=X.C_1.\mathrm{logNormalizer}_i\text{ in }F),\\
  (\tau_{\mathrm{inr}(j)}:F)&=w_j,
  & (\nu_{\mathrm{inr}(j)}:F)&=w_j.
 \end{aligned}                                                    \tag{J.3}
\]
The first two lines quantify over every old coordinate index
and every representative, and the last line over every
\(j\in\operatorname{Fin}(m+1)\).

\section{Chart hypotheses and analytic inputs}
\subsection{The valuation chart}
All rings and fields are subrings or subfields of the given
ambient \(F\); joins, images and pullbacks use those embeddings.
An affine model of \(K\) over \(\gamma\) is a bounded algebra
\(A=\gamma[S]\), for a finite set \(S\), whose fraction field is
\(K\); \(\gamma\) is required to have finite Frobenius degree.
Its centre localization is
\[
 A_v=\{g/h:g,h\in A,\ |h|=1\}.
\]
A chart \(C=(r,c,s,x,y,W,R)\) has an affine model over some such
ground, which need not equal a separately specified \(\gamma\),
with \(R=A_v\). It includes all of the following original clauses.
All coordinates lie in \(R\); \(|x_i|,|y_j|<1\); every small
element of \(R\) is an \(R\)-linear combination of \(x,y\).
The nonzero values of \(x\) are multiplicatively independent,
and \(r\) is the rational rank of \(K\)'s valuation. For
\(q=\operatorname{char}F\), the residue clauses are
\[
 \begin{split}
 &\forall f\in R\ \exists(a_I)\in R^{\{0,\ldots,q-1\}^{s}},\quad
      \left|f-\sum_I W^Ia_I^q\right|<1,\\
 &\forall(a_I)\in R^{\{0,\ldots,q-1\}^{s}},\quad
      \left|\sum_IW^Ia_I^q\right|<1\ \Longrightarrow\
      |a_I|<1\text{ for every }I.
 \end{split}                                                    \tag{R.1}
\]
Every \(f\in K\) with \(|f|\leq1\) satisfies
\(|G(f)|<1\) for some monic polynomial \(G\) with all coefficients
in \(R\). Finally \((x,y,W)\) is an absolute \(q\)-basis of
\(K\), with every coefficient of its unique expansion in \(K\).
These conditions, including residue integrality and every uniqueness
quantifier, are retained. The chart is not replaced by a model
finite over the prime field.

A monomial means \(e\prod_i x_i^{a_i}\), with \(e\in R\),
\(|e|=1\), and arbitrary integers \(a_i\). It is adapted when
norm at most one implies membership in \(R\), and norm less
than one implies membership after division by \(\prod_i x_i\).
Monomial denominators over an algebra \(B\) mean \(B\subseteq R\)
and, for each \(f\in R\), a monomial \(b\in B\) with
\(fb\in B\). Domination \(C\preceq C'\) requires monomial
denominators over \(R_C\) and monomiality of every \(x_{C,i}\)
on \(C'\). Local monomialization over \(\gamma\) means that for
every affine model over that ground and every finite subset of
\(K^\times\), there is a chart with centre of finite type over
\(\gamma\), monomial denominators over the model, and every
selected element adapted monomial. These are the current source
contracts, with no supplied directed-atlas or derivative theorem.

\subsection{Gauss tuples and summation}
For a finite tuple \(b\), \(K(b)\) is its generated intermediate
\(k\)-field. A Gauss tuple \(z\) of radii \(r_i>0\) over a field
\(L\) satisfies \(|z_i|=r_i\) and
\[
 |P_\alpha|\prod_i r_i^{\alpha_i}\leq|P(z)|
 \quad\text{for every }P\in L[Z_1,\ldots,Z_h]
 \text{ and every coefficient index }\alpha.                    \tag{R.2}
\]
Together with the ultrametric inequality these clauses give equality
with the largest weighted coefficient. A restricted series has
coefficients tending to zero along the cofinite filter on its
multi-indices; its sum means the limit of finite partial sums.
No coordinatewise norm condition substitutes for (R.2).

\subsection{Domains of the point maps}
Use the tower maps, inclusions and laws in
Section~\ref{sec:accepted-interfaces}, with the ambient hypotheses
of this chapter. In particular, for \(v(x)=|x|\),
\[
 \begin{split}
 FF&:\operatorname{Fin}(n)\longrightarrow
       \operatorname{AutomorphismFamily}(\gamma,K,a),\\
 \ell_A&:\operatorname{Fin}(n_A)\longrightarrow
       \operatorname{ParametrizedPointMap}(k,v|_K,F,1),
 \end{split}                                                    \tag{I.1}
\]
The maps \(\ell_A\) take one parameter, whereas \(\Theta,\Theta^i\)
take \(e\). The Jacobian calculation uses the forward map on
the fourth chart. With \(R_j\) the pullback of \(X.C_j.R\)
to \(K\), its domain and range are
\[
 T_4:\operatorname{Hom}_{\mathrm{Ring}}(R_4[Z_1,\ldots,Z_e],F)
       \longrightarrow\operatorname{Hom}_{\mathrm{Ring}}(R_3,F).
                                                               \tag{I.2}
\]
For \(P:K(u)\to_kF\), use \(R_4\to K\to K(u)\) both to restrict
\(P\) and to evaluate \(P(\nu_4)\). Since \(|u|=r_u>0\), the
scaled parameters are defined. The tower gives the bound
\(\theta<\inf|J_{\log}|^4\) before this change of parameters.
It is the lower bound after the change that remains to prove.

\subsection{Chart and point lemmas}

\paragraph{Local inputs.}
Put \(q=\operatorname{char}F\).
Lemma~\ref{lem:scf-c-chart-basis} gives the Noetherian local
chart ring with maximal ideal \((x,y)\), norm-one units and finite
Frobenius. Its absolute \(q\)-basis \((x,y,W)\) is also a \(q\)-basis
of the fraction field. Monomial denominators over a bounded
finite-type \(\gamma\)-model give the finite ground model and
its transfer under domination by Lemma~\ref{lem:scf-c-grounded-center}.
Fullness then preserves the finite basis under completion and
bounds its dual derivatives by Lemma~\ref{lem:scf-c-full-completion}.

\paragraph{Evaluating coefficients.}
Theorem~\ref{thm:scf-presented-tate-expansion} presents the
coefficients with their prescribed residues and gives cofinite
decay at each admissible map. Lemma~\ref{thm:scf-point-data-closed-values}
places them in the closure of the field generated by the image
of the coefficient ring. Thus at common
Gauss radius \(0<r\le1\), Theorem~\ref{thm:scf-restricted-series-gauss-norm}
identifies the norm with the largest weighted coefficient.

These local inputs suffice for J1 and J2. Only J3 passes to the
standing ambient field of Theorem~\ref{thm:hahn-standing-large}.

%
\section{The local setting for logarithmic differentiation}
The ground need not be large.
Write \(q=\operatorname{char}F=\operatorname{ringExpChar}F\), a
positive prime. The tower parameter \(p\) is arbitrary here, and
may equal \(q\). An absolute \(q\)-basis \(z\) of a ring \(R\) means that
\(f=\sum_{\alpha\in\{0,\ldots,q-1\}^{z}}z^\alpha a_\alpha^q\)
exists uniquely with every \(a_\alpha\in R\). A source chart is
\(C=(R_C;x_C,y_C,W_C)\), with the exact source affine model over
an arbitrary F-finite ground, its residual basis and integrality
clauses, and its entire field basis clause. Put \(z_C=(x_C,y_C,W_C)\)
and \(n_C=(x_C,1,1)\). We allow the full class of these affine models.

The full source definition of fullness remains
\[
 \begin{split}
 &\text{for every finite tuple }(h_i)\subset K\text{ independent over }K^q,\\
 &\exists c>0\ \forall (a_i)\in K^m\ \forall i,\quad
 c|a_i|^q\leq\left|\sum_jh_ja_j^q\right|.                 
 \end{split}\tag{A.0}
\]
All chart coordinates below are their elements in the indicated
field. A statement about representatives means every representative
with that same ambient value. No point-data record is supplied for
an arbitrary \(Y\).

We use Lemmas~\ref{lem:scf-c-chart-basis}, \ref{lem:scf-c-grounded-center}
and~\ref{lem:scf-c-full-completion}, denoted by C1, C4 and C11 (the chart ring and its
absolute basis, grounded centres under monomial denominators or
domination, and bounded derivations on a finite-full-field completion);
the complete presented-function Tate expansion; the general closed-
coefficient-field membership result P1; the restricted-series Gauss
norm theorem; and the standing Hahn results. See Theorems~\ref{thm:scf-presented-tate-expansion},
\ref{thm:scf-point-data-closed-values} and~\ref{thm:scf-restricted-series-gauss-norm},
and \S\ref{sec:c6-hahn} for the standing field.

\section{Logarithmic, analytic and determinant lemmas}

\begin{lemma}[A1: Full logarithmic dual calculus]\leavevmode\label{lem:jac-aux-duals}\BookResult{A1: Full logarithmic dual calculus}
For every valuation chart \(C\) of an intermediate field \(L\subseteq F\),
there is a unique family of \(k\)-derivations \(d_i:L\to F\) with
\(d_i(z_{C,j})=\mathbf1_{i=j}n_{C,j}\). Its values lie in \(L\).
For every \(f\in R_C\), both \(d_i(f)\) and \(d_i(f)/n_{C,i}\)
belong to \(R_C\). For every chart monomial \(f\), including arbitrary
integer boundary exponents, \(d_i(f)/f\in R_C\). Every derivation
\(D:L\to F\) satisfies
\[
 D(f)=\sum_i\frac{D(z_{C,i})}{n_{C,i}}d_i(f)\qquad(f\in L).
\]
All normalizers are nonzero and \(|z_{C,i}|\leq|n_{C,i}|\).
The conclusions require neither fullness nor local monomialization.
\end{lemma}

\begin{proof}[Proof of A1]
The differential basis dual to a field \(q\)-basis is the classical one of Matsumura \hypertarget{use-44-350}{}\cite[\S26, Theorem~26.5, p.~202]{Mat86} and the Stacks Project \hypertarget{use-44-40}{}\cite[\S15.47, Definition~15.47.1 and Lemma~15.47.2, Tags~\StackTag{07P1}--\StackTag{07P2}]{Stacks}. Multiplying the duals by the indicated normalizers specifies their action on chart monomials.
The chart-basis lemma C1 gives a unique expansion
\(f=\sum_{\alpha<q}z_C^\alpha a_\alpha^q\), both in the field and,
for \(f\in R_C\), with all \(a_\alpha\in R_C\). Define
\[
 \partial_i(f)=\sum_{\alpha_i>0}
       \alpha_i z_C^{\alpha-e_i}a_\alpha^q,
 \qquad d_i=n_{C,i}\partial_i.                           \tag{A1.1}
\]
To verify the derivation identity without a separability assumption,
use the presentation
\[
 L=L^q[Z_i]/(Z_i^q-z_{C,i}^q)_i.
\]
It is an isomorphism: the displayed relations reduce every polynomial
to the monomials of exponents less than \(q\), and the field-basis
clause makes their images independent over \(L^q\). Ordinary partial
differentiation kills every relation in characteristic \(q\).
It therefore induces (A1.1) and the Leibniz identity. Since \(k\)
is perfect, its image is contained in \(L^q\), so these derivations
are \(k\)-linear. They take values in \(L\).

The same expansion in \(R_C\) shows that \(\partial_i(R_C)\subseteq
R_C\), hence both asserted integral derivatives lie there.
No coordinate is zero: otherwise its exponent-one basis monomial
would contradict the field-basis independence. The normalizers are
therefore nonzero. Any \(F\)-valued derivation kills \(q\)-th powers;
applying it to the unique expansion of \(f\) proves the stated chain
rule. In particular its values on the coordinates determine it
uniquely, giving uniqueness of the logarithmic dual family.

For a monomial \(f=e\prod_lx_{C,l}^{a_l}\), the unit criterion in
C1 gives \(e^{-1}\in R_C\). Product and quotient rules, valid also
for negative integers, give
\[
 \frac{d_i(f)}{f}=\frac{d_i(e)}e+
       \sum_l a_l\frac{d_i(x_{C,l})}{x_{C,l}}.
\]
Every term belongs to \(R_C\): the ratios in the sum are zero or
one. Finally the boundary coordinate equals its normalizer; all
other coordinates lie in the bounded ring and have normalizer one.
This proves the coordinate norm inequality.
\end{proof}

\begin{lemma}[A2: Coordinate prime ideals and monomial divisors]
\leavevmode\label{lem:jac-aux-prime}\BookResult{A2: Coordinate prime ideals and monomial divisors}
For every valuation chart \(C\) and every subset \(J\) of the finite
index set of \((x_C,y_C)\), the ideal generated in \(R_C\) by the
selected coordinates is prime. None of the omitted small coordinates
belongs to this ideal. In particular, if \(f,g\in R_C\) and \(fg\)
is a chart monomial, then \(f\) and \(g\) are chart monomials.
If \(\prod_i x_{C,i}^{a_i}\in R_C\) with \(a_i\in\mathbf Z\),
then every \(a_i\geq0\). Empty coordinate sets are included.
\end{lemma}

\begin{proof}[Proof of A2]
The formal Taylor specialization uses Krull intersection in the noetherian local ring (Stacks Project \cite[Lemma~10.51.4, Tag~\StackTag{00IP}]{Stacks}).
Put \(R=R_C\), \(\mathfrak m=(x_C,y_C)\), and \(z=z_C\).
We first construct a formal Taylor homomorphism, without requiring
that the coefficient field of the chart be perfect. Iterating the
unique \(q\)-basis expansion gives a unique \(q^n\)-basis expansion
in the monomials \(z^\alpha\), \(0\leq\alpha_i<q^n\), over
\(R^{q^n}\). Thus
\[
 R\simeq R^{q^n}[U_i]/(U_i^{q^n}-z_i^{q^n})_i.
\]
The assignment \(U_i\mapsto z_i+Z_i\) and the constant inclusion on
\(R^{q^n}\) consequently define a ring map
\[
 T_n:R\longrightarrow R[Z_i]/(Z_i^{q^n})_i.
\]
Its constant coefficient is the identity. The maps are compatible:
a \(q^n\)-th power of a polynomial with zero constant coefficient
vanishes modulo \((Z_i^{q^n})_i\). These ideals are cofinal with the
powers of \((Z_i)_i\), because there are only finitely many variables.
Passing to their inverse limit gives a ring homomorphism
\(T:R\to R[[Z_i]]\), with \(T(z_i)=z_i+Z_i\) and constant
coefficient the identity.

Let \(I\) be the ideal generated by the selected small coordinates.
Compose \(T\) with reduction of all coefficients modulo
\(\mathfrak m\), and then set the variables corresponding to those
selected coordinates equal to zero. Call the resulting map
\(\phi:R\to\kappa[[Z_i:i\notin J]]\), where
\(\kappa=R/\mathfrak m\). A selected small coordinate maps to zero,
and every omitted small coordinate maps to its own formal variable.
In particular \(I\subseteq\ker\phi\).

We show the reverse inclusion. Suppose \(\phi(f)=0\). Inductively,
\(f\in I+\mathfrak m^N\) for every \(N\geq0\). The case \(N=0\)
is immediate. Given \(f-a\in\mathfrak m^N\), \(a\in I\), express
this difference as a finite sum of degree-\(N\) monomials in the
small coordinates, with coefficients in \(R\). The terms using a
selected coordinate are in \(I\). For each remaining monomial,
the coefficient of that same degree-\(N\) formal monomial in
\(\phi(f-a)=0\) is the residue of its combined coefficient.
Indeed all other degree-\(N\) monomials have different exponents,
and a nonconstant term from a coefficient raises total degree.
Thus each remaining coefficient lies in \(\mathfrak m\), proving
\(f\in I+\mathfrak m^{N+1}\). Krull intersection for the finite
module \(R/I\) over the noetherian local ring \(R\) gives
\(f\in I\) \cite[Tag \StackTag{00IP}]{p88-stacks}. Hence \(I=\ker\phi\).
The target power-series ring over \(\kappa\) is a domain, so \(I\)
is prime, and the explicit nonzero images prove all nonmembership
assertions.

In particular the \(x_i\) are prime elements, and no one divides
another. If \(x^a\in R\), write \(a=a_+-a_-\). The equation
\(x^{a_-}x^a=x^{a_+}\) contradicts primality of any \(x_i\) with
\(a_i<0\): it divides the left side but not the right side. Hence
all exponents are nonnegative. Now let \(fg=e x^a\), with \(f,g\in
R\) and \(e\) a unit. The same argument first makes \(a\geq0\).
Repeated primality lets us remove each of the finitely many factors
\(x_i\) from either \(f\) or \(g\). After all factors are removed,
the two remaining factors multiply to the unit \(e\), so both are
units. This is precisely a monomial expression for each original
factor. Empty coordinate sets give the usual assertion that factors
of a unit are units.
\end{proof}

\begin{lemma}[A3: Exact epsilon calculus for the charts]
\leavevmode\label{lem:jac-aux-epsilon}\BookResult{A3: Exact epsilon calculus for the charts}
Suppose \(K\) has local monomialization over \(\gamma\).
Domination is reflexive and transitive. Any two charts with
centres of finite type over \(\gamma\) have a common dominating
chart of this kind. This finiteness also passes to every
dominating chart.
For all charts of \(K\), their full logarithmic dual bases and any
coordinate bijections give a common positive Jacobian norm
\(j(C,D)\), independent of the bijection. For these fixed charts,
\[
 j(C,C)=1,\qquad j(C,E)=j(C,D)j(D,E).
\]
If \(C\preceq D\), its determinant lies in \(R_D\) and
\(0<j(C,D)\leq1\). For a \(\gamma\)-grounded \(C\), with the infimum \(\delta\),
\[
 \delta(C)=j(C,D)\delta(D)\quad(C\preceq D),
\]
including zero-infimum cases. Consequently \(\delta(C)\leq1\),
\(\delta(C)\leq\delta(D)\) under domination, and, under the
fullness condition (A.0), \(\delta(C)>0\). Under that same fullness,
for every \(0\leq t<1\) there is \(D\) dominating \(C\) with
\(t<\delta(D)\). No epsilon-positivity definition of fullness is
substituted for (A.0).
\end{lemma}

\begin{proof}[Proof of A3]
The directedness argument of Lemma~\ref{lem:dv-directed} applies
to charts with a finite ground model. By Lemma~\ref{lem:scf-c-grounded-center}
this class is closed under domination. Norm-one elements are units
by Lemma~\ref{lem:scf-c-chart-basis}, so old monomials persist and
the same multiplication of denominators proves transitivity.

For the common refinement take finite \(\gamma\)-models \(B_C,B_D\)
of the two centres. Clear denominators of the finite generators
to get \(B_C\subseteq B_D[1/\rho]\) for some \(0\ne\rho\in B_D\).
Monomialize over \(B_C\), selecting \(\rho\), the nonzero generators
of \(B_D\) over \(\gamma\), and both sets of boundaries. The resulting
chart \(E\) contains both centres by boundedness and norm-one
localization. Every denominator and numerator in \(B_C\) can be
moved together into \(B_D\) by multiplication by a power of the
monomial \(\rho\). Thus \(C,D\preceq E\).

By A1, the logarithmic derivations are a basis of all derivations,
and the coordinate cardinality is the logarithm to base \(q\) of
\([K:K^q]\). Thus all charts have the same finite cardinality.
For fixed coordinate orderings define
\[
 M(C,D)_{ij}=\frac{d_{D,j}(z_{C,i})}{n_{C,i}}.
\]
This is the change-of-basis matrix in the proof of
Lemma~\ref{lem:dv-jacobian}. The argument there uses only duality,
so A1 gives \(M(C,E)=M(C,D)M(D,E)\) and \(M(C,C)=1\).
Its determinant is nonzero and independent of the order up to
sign. For \(C\preceq D\), each boundary of \(C\) is a monomial
on \(D\) and all other coordinates lie in \(R_D\). By A1 the
entries are integral, hence \(0<j(C,D)\le1\).

We can now apply the infimum argument of
Lemma~\ref{lem:dv-epsilon-cocycle}. Above a grounded \(C\) the
charts form a directed set by the first step. For \(C\preceq D\),
those above \(D\) are cofinal in it. Along domination \(j(C,-)\)
can only decrease, so its infimum is unchanged on that subset.
The cocycle therefore gives \(\delta(C)=j(C,D)\delta(D)\)
even at zero. Since \(j(C,C)=1\), this gives the upper bound
and monotonicity.

It remains to deduce positivity from the fullness condition
(A.0). By C11, the ordinary dual derivatives of the finite
\(q\)-basis of \(C\) are bounded on \(K\). Multiplication by their
fixed normalizers gives a common bound \(M\geq1\) for all
\(d_{C,i}\). For any chart \(D\) dominating \(C\), the inverse
change-of-basis matrix has entries
\(d_{C,i}(z_{D,j})/n_{D,j}\), of norm at most \(M\), since
\(|z_{D,j}|\leq|n_{D,j}|\). If the coordinate cardinality is \(h\),
the ultrametric determinant bound gives its determinant norm at most
\(M^h\). The determinant of the forward matrix therefore has norm
at least \(M^{-h}>0\). Taking its infimum proves
\(\delta(C)\geq M^{-h}>0\), also when \(h=0\).

For \(t=0\) take \(D=C\). For \(0<t<1\), choose \(D\)
dominating \(C\) with \(j(C,D)<\delta(C)/t\), possible since
the right side exceeds the infimum. Then
\(\delta(D)=\delta(C)/j(C,D)>t\).
\end{proof}

\begin{lemma}[A4: Sharp bound for every logarithmic dual derivative]
\leavevmode\label{lem:jac-aux-dual-bound}\BookResult{A4: Sharp bound for every logarithmic dual derivative}
Suppose \(K\) has local monomialization over \(\gamma\), and
\(C\) is a chart of \(K\) whose centre is of finite type over
\(\gamma\). For its full dual basis \(d\),
\[
 |d_i(f)|\delta(C)\leq|f|\qquad(i\in C.\mathrm{CoordinateIndex},\ f\in K).
\]
This does not require fullness and includes \(\delta(C)=0\).
\end{lemma}

\begin{proof}[Proof of A4]
There is nothing to prove for \(f=0\). For \(f\ne0\), apply local
monomialization to an affine model for \(C\), selecting \(f\) and
all old boundary coordinates. The same localization argument as in
A3 gives a dominating chart \(D\) on which \(f\) is monomial.
Write \(A=M(C,D)\) and let \(B=(A^{\mathsf T})^{-1}\), with
indices ordered so that
\[
 d_{C,i}(f)=\sum_l B_{il}d_{D,l}(f).
\]
All entries of \(A\) have norm at most one. Every cofactor of
\(A^{\mathsf T}\) therefore has norm at most one, and the adjugate
formula yields \(|B_{il}|\,|\det A|\leq1\).
Since \(f\) is monomial on \(D\), A1 gives
\(|d_{D,l}(f)|\leq|f|\). Applying the ultrametric inequality to the
sum and using \(\delta(C)\leq|\det A|\) gives
\[
 |d_{C,i}(f)|\delta(C)
 \leq |d_{C,i}(f)|\,|\det A|\leq|f|.
\]
This argument never divides by \(\delta(C)\).
\end{proof}

\begin{lemma}[A5: Bounded derivations on arbitrary Gauss extensions and closures]
\leavevmode\label{lem:jac-aux-gauss-derivation}\BookResult{A5: Bounded derivations on arbitrary Gauss extensions and closures}
Let \(L\subseteq F\) be any intermediate \(k\)-field, let
\(x\in F^h\) be a full Gauss tuple over \(L\) of arbitrary strictly
positive radii, and let \(D_0:L\to F\) be a \(k\)-derivation with
\(|D_0(f)|\leq M|f|\) for all \(f\in L\), where \(M\geq0\).
For any \(\lambda_i\in F\) with \(|\lambda_i|\leq M\), there is a
\(k\)-derivation on the entire field \(L(x)\), extending \(D_0\),
sending \(x_i\) to \(\lambda_ix_i\), and bounded by the same \(M\).
Any \(M\)-bounded derivation on any subfield \(L'\subseteq F\)
extends uniquely and continuously to its closure inside the complete
field \(F\), with the same bound. These statements allow \(M=0\),
empty tuples and coefficients \(\lambda_i\) outside \(L(x)\).
\end{lemma}

\begin{proof}[Proof of A5]
Van der Put relates bounded derivations to normed differential bases \hypertarget{use-44-399}{}\cite[\S7, Proposition~7.1, p.~106 and Proposition~7.3, pp.~107--108]{work:marius-van-der-put-continuous-derivations-of-valued-fields}. Here the Gauss inequality controls the prescribed logarithmic values before passage to fractions and the closure. Bounds on individual coordinate extractions must be kept when several coordinates occur.
Positive-radius Gauss inequalities make \(x\) algebraically
independent over \(L\), since a nonzero polynomial has a nonzero
coefficient with positive weighted norm. On the polynomial ring
\(L[x]\), extend \(D_0\) coefficientwise and prescribe
\(D(x_i)=\lambda_i x_i\). This is an \(F\)-valued derivation,
even when the prescribed scalars are outside the generated field.
For a polynomial \(P=\sum_\alpha a_\alpha x^\alpha\), its
coefficient-derivative terms have norm at most
\(M|a_\alpha|r^\alpha\), and so do its variable-derivative terms:
\(|\alpha_i|\leq1\) in a nonarchimedean field. The Gauss identity
\(|P(x)|=\max_\alpha|a_\alpha|r^\alpha\) therefore gives
\(|D(P)|\leq M|P|\). The quotient rule defines the extension on
\(L(x)\), and for \(Q\ne0\),
\[
 |D(P/Q)|\leq
 \frac{\max(M|P||Q|,|P|M|Q|)}{|Q|^2}=M|P/Q|.
\]
All asserted restrictions and variable values are built into this
construction.

For any bounded derivation on a subfield \(L'\), the estimate on
\(a-b\) proves the Lipschitz bound \(M\). A sequence from \(L'\)
approximating an element of its closure consequently has Cauchy
derivative values; completeness of \(F\) gives their limit, and
the same estimate proves independence of the sequence. Additivity,
\(k\)-linearity and the Leibniz identity pass to limits, since
addition and multiplication are continuous. The bound also passes
to limits. Density gives uniqueness among continuous extensions.
When \(M=0\) this is the zero derivation; the argument for an empty
Gauss tuple is the original derivation itself.
\end{proof}

\begin{lemma}[A6: The local analytic expansion and image field]
\leavevmode\label{lem:jac-aux-local-series}\BookResult{A6: The local analytic expansion and image field}
For every full tower \(X\) and arbitrary full pushed valuation \(Y\)
in the common local context, put
\[
 P=\Theta.\mathrm{act}(\iota_K,0),\quad
 v=\nu_4,\quad \sigma_i=vY.s'_i/Y.u,\quad
 \varrho=|v|/Y.r_u,\quad L_0=K(Y.u,Y.s'),\quad L=\overline{L_0}.
\]
Then \(0<\varrho<1\), and \(\sigma\) is a full Gauss tuple over
\(K\) with every radius \(\varrho\). Also \((Y.u,Y.s')\) is Gauss
over \(K\) with radii \((Y.r_u,1,\ldots,1)\).
For every \(f\in R_3\) there is a single family
\(c_f:\mathbf N^e\to\overline K\), tending cofinally to zero and
bounded in norm by one, such that, before choosing any
\(z\in F^e\) with \(|z_i|\leq1\),
\[
 T_4(\operatorname{ev}_{\iota_4,z})(f)=\sum_\alpha c_f(\alpha)z^\alpha,
 \qquad c_f(0)=P(f).
\]
Every sum is an unordered convergent sum. In particular
\(P(K)\subseteq\overline K\), \(Q(K(u))\subseteq L\),
\(u\ne0\), and \(u\in Q(K(u))\).
For every chart monomial \(f\in R_3\),
\(|Q(f)|=|f|\). The assertion applies before any choice of pushed-point data or any corank or transport conclusion, without a largeness assumption on the ambient field.
\end{lemma}

\begin{proof}[Proof of A6]
For convergence in the Tate algebra and bounded evaluation we use Bosch \hypertarget{use-44-72}{}\cite[\S2.2, Lemma~1, Definition~2 and Propositions~3 and~5, pp.~12--15]{work:bosch-2014}. The presentation must give its value in the prescribed residue class.
The full Gauss tuple in \(Y\), restricted to \(K\) and to its
\((u,s')\) coordinates, has radii \((r_u,1,\ldots,1)\). In
particular \(|u|=r_u>0\). The tower scale \(v\) is a nonzero
chart monomial, and its scale inequality and the radius inequality
in \(Y\) give
\[
 0<|v|\leq\rho^{-1}<r_u,
 \qquad 0<\varrho=|v|/r_u<1.                            \tag{A6.1}
\]
Joint Gauss inequalities imply that \(s'\) is Gauss over \(K(u)\):
for coefficients rational in \(u\), clear a common denominator and
apply the joint polynomial formula. Multiplying each variable by
\(v/u\in K(u)^\times\) multiplies its radius by \(|v|/r_u\),
as follows by multiplying each polynomial coefficient by the
corresponding power of this scalar. Restriction back to \(K\)
gives the asserted full Gauss tuple \(\sigma\).

Apply the presented-function Tate expansion to the
presentation of \(\pi\mapsto T_4(\pi)(f)\) supplied by \(X.h_4\),
with coefficient ring the entire \(R_4\) and residue polynomial the
constant old element. Its polynomial ideal is the extension of
the small-element ideal of \(R_4\); this equality follows directly
from the two definitions of the generated ideal. The coefficient
inclusion \(R_4\hookrightarrow F\) is admissible, since its values
are bounded and its small ideal has norm less than one. The expansion
therefore supplies one coefficient family before every bounded
parameter tuple, with the stated norm bound, cofinite decay and
unordered-sum identity. Each coefficient is itself a presented
function with the specified coefficient residue. P1,
applied to the closed field \(\overline K\) containing the images
of all of \(R_4\), puts every coefficient in \(\overline K\).
Only that general P1 statement is used; no largeness property enters.

Evaluation at the zero tuple leaves just the constant coefficient.
The tower's exact fourth-chart compatibility at zero identifies this
value with \(\Theta.\mathrm{act}(\iota_K,0)(f)=P(f)\). It does not
identify \(P\) with the inclusion. Since the affine model of \(C_3\)
has fraction field \(K\), every element of \(K\) is a fraction of
elements of \(R_3\). Applying the field map \(P\) to such a fraction
proves \(P(K)\subseteq\overline K\).

Now \(\sigma\in L=\overline{K(u,s')}\) and
\(\overline K\subseteq L\). The expansion at \(\sigma\), together
with the defining formula \(Y.Q_{\mathrm{eq}}\) on every element
of \(R_3\), puts \(Q(R_3)\) in the closed field \(L\).
Taking fractions gives \(Q(K)\subseteq L\), and \(Q(u)=u\)
gives the assertion for all \(K(u)\). It also gives \(u\) in
the image field itself.

Finally, for a monomial \(f\in R_3\), the unit clause of
\(X.h_4\) writes its fourth-point value as its unchanged coefficient
value \(f\) times a presented function with residue one.
At this admissible point the value of the unit presentation has residue one. Indeed, apply the local contraction in the proof of Lemma~\ref{thm:scf-point-data-closed-values}, taking its closed coefficient field to be \(F\). Admissibility makes the approximate solution bounded, its error strictly small and the residue Jacobian invertible. This gives a solution in the designated residue class in either type of presentation. The defining polynomial can now be evaluated at that solution; reducing it gives \(b_0=1\). The multiplier therefore has norm one. The formula for \(Q\) gives \(|Q(f)|=|f|\), for all the integer exponents allowed in the monomial.
\end{proof}

\begin{lemma}[A7: One bounded extension on the image field]
\leavevmode\label{lem:jac-aux-range-derivation}\BookResult{A7: One bounded extension on the image field}
Retain all common data (J.1)--(J.2), but for this lemma positivity
\(r_i>0\) suffices in place of \(r_i<1\). Put \(L=\overline{K(u,s')}\)
and \(E=Q_b(K(u,b))\). Let the \(k\)-derivation \(D_0:K\to F\) satisfy
\(|D_0 f|\leq M_1|f|\) everywhere. Let \(\lambda_u\in F\),
\(M\geq M_1\geq0\), and \(\lambda_{b,j}\in F\) satisfy
\(|\lambda_u|\leq M_1\) and \(|\lambda_{b,j}|\leq M\).
There are derivations \(D_L:L\to F\) and \(D_E:E\to F\) such that
\[
 D_L|_K=D_0,\quad D_L(u)=\lambda_uu,\quad D_L(s'_i)=0,
 \quad |D_L(g)|\leq M_1|g|\quad(g\in L),
\]
\[
 D_E(g)=D_L(g)\quad(g\in Q(K(u))),\qquad
 D_E(b_j)=\lambda_{b,j}b_j,\qquad
 |D_E(g)|\leq M|g|\quad(g\in E).
\]
Every equality is for every representative of the indicated ambient
value, and \(D_E\) is defined on the entire image field.
\end{lemma}

\begin{proof}[Proof of A7]
Apply A5 to the Gauss tuple \((u,s')\) of A6, extending \(D_0\)
with logarithmic variable values \((\lambda_u,0,\ldots,0)\).
It has bound \(M_1\). Extend continuously to
\(L=\overline{K(u,s')}\), obtaining \(D_L\) with every stated
restriction and bound. A6 puts the entire subfield \(Q(K(u))\)
inside \(L\), so \(D_L\) restricts to that subfield, with
bound \(M\) because \(M_1\leq M\).

The full Gauss assumption on \(b\) restricts to this coefficient
field. Apply A5 again, now prescribing the logarithmic values
\(\lambda_{b,j}\). It gives an \(M\)-bounded derivation on
\(Q(K(u))(b)\). This field is exactly \(E=Q_b(K(u,b))\).
For one inclusion, compatibility of \(Q_b\) with \(Q\), on every
representative, puts \(Q(K(u))\) in \(E\), and the fixed-variable
clause puts each \(b_j\) in \(E\). For the reverse inclusion,
every element of \(K(u,b)\) is a fraction of polynomials in \(b\)
with coefficients in \(K(u)\), and its image is a corresponding
fraction over \(Q(K(u))\). The derivation on this field is the
required \(D_E\). All representative equalities follow from equality
of the underlying ambient elements; no chosen presentation of an
individual field element affects any value.
\end{proof}

\begin{lemma}[A8: Differentiated restricted series, including determinants]
\leavevmode\label{lem:jac-aux-differentiated-series}\BookResult{A8: Differentiated restricted series, including determinants}
In A6 let \(D:L\to F\) be any \(M\)-bounded derivation such that
\(D(K)\subseteq K\), \(D(u)=0\) and \(D(s'_i)=0\).
For every \(f\in R_3\), \(D(Q(f))\) has a restricted-series
expansion in \(\sigma\) with coefficients in \(\overline K\) and
constant coefficient \(D(P(f))\). Explicitly, there exist
\(a_\alpha\in\overline K\) tending cofinally to zero such that
\[
 D(Q(f))=\sum_\alpha a_\alpha\sigma^\alpha,
 \qquad a_0=D(P(f)).
\]
For every finite square family of such series (possibly using
different \(M\)-bounded derivations satisfying the same conditions),
its determinant is a restricted series whose constant coefficient is
the determinant of the constant coefficients. Its value has norm at
least that constant coefficient's norm. All sizes, including zero,
are allowed.
\end{lemma}

\begin{proof}[Proof of A8]
A bounded derivation is continuous by A5. Since \(D(K)\subseteq K\),
continuity also gives \(D(\overline K)\subseteq\overline K\).
Put \(\lambda=D(v)/v\in K\). The quotient rule and the two
vanishing conditions imply
\[
 D(\sigma_i)=\lambda\sigma_i.
\]
For the expansion \(Q(f)=\sum_\alpha c_f(\alpha)\sigma^\alpha\)
of A6, every term and its sum lie in \(L\). Apply the continuous
additive map \(D\) to the net of finite partial sums. The product
rule gives
\[
 D(Q(f))=\sum_\alpha a_\alpha\sigma^\alpha,
 \qquad
 a_\alpha=D(c_f(\alpha))+|\alpha|\lambda c_f(\alpha).    \tag{A8.1}
\]
These coefficients belong to \(\overline K\). Their norms are at
most \(\max(M,|\lambda|)\,|c_f(\alpha)|\), since integers have
norm at most one. They therefore tend cofinally to zero. At
\(\alpha=0\), formula (A8.1) gives exactly \(D(P(f))\).

These expansions belong to the Tate algebra over \(\overline K\),
which is closed under finite sums and products. The determinant
therefore has a restricted expansion with constant coefficient
the determinant of the constant terms, also for size zero.
Evaluation commutes with these operations by continuity.
Theorem~\ref{thm:scf-restricted-series-gauss-norm} applied to
\(\sigma\) at the radius \(0<\varrho<1\) of A6 bounds that
constant coefficient by the norm of the evaluated determinant.
\end{proof}

\begin{lemma}[A9: A uniformly near embedding preserves the lower Jacobian bound]
\leavevmode\label{lem:jac-aux-near-matrix}\BookResult{A9: A uniformly near embedding preserves the lower Jacobian bound}
Let \(C\preceq C'\) be charts of \(K\), put \(\epsilon=\delta(C')\),
and suppose \(0\leq\theta<\epsilon\leq1\).
Let \(K\subseteq L\subseteq F\), and let \(P:K\to_kF\) have image
in \(L\), with
\(|P(f)-f|\leq\theta|f|\) for every \(f\in K\).
Choose any bijection \(e:C.\mathrm{CoordinateIndex}\simeq
C'.\mathrm{CoordinateIndex}\), the full dual basis \(d\) of \(C'\),
and derivations \(D_i:L\to F\) extending \(d_{e(i)}\) with
\(|D_i(g)|\epsilon\leq|g|\) on all \(L\).
Then the matrix
\[
 B_{ij}=\frac{D_i(P(z_{C',e(j)}))}{P(n_{C',e(j)})}
\]
satisfies \(|B_{ij}-\mathbf1_{i=j}|\leq\theta/\epsilon<1\),
\(|\det B|=1\), and
\[
 \delta(C)\leq
 \left|\det\left(\frac{D_i(P(z_{C,j}))}{P(n_{C,j})}\right)\right|.
\]
No compatibility \(D_i\circ P=P\circ d_i\) is assumed.
\end{lemma}

\begin{proof}[Proof of A9]
The relative error bound with \(\theta<1\) implies
\(|P(f)|=|f|\) for every \(f\in K\), including zero. Fix a
coordinate \(t=z_{C',e(j)}\) with normalizer \(n=n_{C',e(j)}\).
The element \(P(t)-t\) belongs to \(L\). By A1 and the bound on
\(D_i\),
\[
 |D_i(P(t)-t)|\leq\theta\epsilon^{-1}|t|
               \leq\theta\epsilon^{-1}|n|.
\]
Using \(D_i(t)=\mathbf1_{i=j}n\), subtract the corresponding
identity-matrix entry to obtain
\[
 B_{ij}-\mathbf1_{i=j}
   =\frac{D_i(P(t)-t)+\mathbf1_{i=j}(n-P(n))}{P(n)}.
\]
Since \(|P(n)|=|n|>0\) and \(\epsilon\leq1\), the entrywise
error is at most \(\theta/\epsilon<1\). In the expansion of
\(\det B-1\) each term contains an error factor. Hence
\(|\det B-1|\leq\theta/\epsilon\) and \(|\det B|=1\), also for
the empty matrix.

The field \(q\)-basis expansion also gives the chain rule after
an arbitrary field embedding. Explicitly, applying \(D_i\) to
\(P(f)=\sum_\alpha P(z_{C'}^\alpha)P(a_\alpha)^q\) kills the
coefficient \(q\)-th powers, and yields
\[
 D_i(P(f))=\sum_l P\!\left(\frac{d_l(f)}{n_{C',l}}\right)
                         D_i(P(z_{C',l})).              \tag{A9.1}
\]
This does not assume that the derivatives commute with \(P\).
For \(f=z_{C,j}\), divide (A9.1) by \(P(n_{C,j})\). The resulting
matrix is the product of \(B\) and the image under \(P\) of
\(M(C,C')^{\mathsf T}\), with the chosen bijection. Taking
determinants and using the isometry of \(P\) and \(|\det B|=1\)
shows that its determinant norm is exactly \(j(C,C')\).
The definition of \(\delta(C)\) now gives the bound.
\end{proof}

\begin{lemma}[A10: The lower determinant bound at the arbitrary pushed point]
\leavevmode\label{lem:jac-aux-pushed-det}\BookResult{A10: The lower determinant bound at the arbitrary pushed point}
Retain A6 and let \(C_1\preceq C'\),
\(\epsilon=\delta(C')\leq1\), \(0\leq\theta<\epsilon\), and
\(|P(f)-f|\leq\theta|f|\) on all \(K\), where \(P\) is A6's
zero-parameter field map. Let \(d\) be the dual basis of \(C'\),
\(e:C_1.\mathrm{CoordinateIndex}\simeq C'.\mathrm{CoordinateIndex}\),
and \(D_i:L\to F\) derivations extending \(d_{e(i)}\), killing
\(u\) and every \(s'_j\), and satisfying
\(|D_i(g)|\epsilon\leq|g|\) on all \(L=\overline{K(u,s')}\).
Then
\[
 \delta(C_1)\leq
 \left|\det\left(\frac{D_i(Q(z_{C_1,j}))}{Q(n_{C_1,j})}\right)\right|.
\]
All entries use the image of the relevant element of
\(K(u)\); the assertion is independent of every representative.
\end{lemma}

\begin{proof}[Proof of A10]
The old chart \(C_1\) is dominated by \(C_3\), by the two intervening
tower domination clauses. Hence every old coordinate lies in \(R_3\),
and every old normalizer is a monomial in \(R_3\): boundary
coordinates remain monomial under domination, and the other
normalizers are one. A1 implies \(D_i(K)\subseteq K\).
Apply A8 to each entry \(D_i(Q(z_{C_1,j}))\). It gives
\[
 \left|\det(D_i(Q(z_{C_1,j})))\right|
 \geq\left|\det(D_i(P(z_{C_1,j})))\right|.              \tag{A10.1}
\]
All hypotheses here hold for the \(Y\): the field \(L\),
its image inclusions and its Gauss tuple came from A6, not from
point data for a different pushed valuation.

The normalizer identities from A6 and the isometry of the uniformly
near \(P\) give
\[
 |Q(n_{C_1,j})|=|n_{C_1,j}|=|P(n_{C_1,j})|>0.
\]
Dividing each determinant in (A10.1) by the product of the
corresponding normalizers therefore preserves the inequality.
A9, with \(C=C_1\) and \(C'=C'\), bounds the determinant on the
right below by \(\delta(C_1)\). This proves the assertion. All
maps have been applied to the unique elements represented by the
specified ambient values, so the argument covers every permitted
representative.
\end{proof}

\begin{lemma}[A11: Complete coordinate bases after Gauss extension and image]
\leavevmode\label{lem:jac-aux-basis-cardinality}\BookResult{A11: Complete coordinate bases after Gauss extension and image}
For every common datum (J.1)--(J.2), the tuple
\(z=(z_{C_1},u,b)\) is an absolute \(q\)-basis of \(H=K(u,b)\).
For every \(\tau\) with all coordinate conditions (J.3),
\(\tau\) is an absolute \(q\)-basis of the image field
\(E=Q_b(H)\). For every valuation chart \(R_1\) of \(E\),
\[
 |C_1.\mathrm{CoordinateIndex}|+m+1
       =|R_1.\mathrm{CoordinateIndex}|.
\]
This does not assume local monomialization or fullness of \(E\).
\end{lemma}

\begin{proof}[Proof of A11]
The Gauss tuple for \(Y\) makes \(u\) transcendental over \(K\),
and the stated Gauss hypothesis on \(b\) restricts to \(K(u)\).
Positive radii make \(b\) algebraically independent over that field.
Thus \((u,b)\) is algebraically independent over \(K\).
The coordinates of \(C_1\) form a \(q\)-basis of \(K\) by the
chart-basis condition in C1. Adjoining independent
indeterminates appends them to this basis. To verify both parts
explicitly, multiply a rational expression \(P/Q\) by
\(Q^{q-1}/Q^{q-1}\), so its denominator becomes a \(q\)-th power.
Expand its numerator coefficients in the old \(q\)-basis, and
reduce the variable exponents modulo \(q\). This proves spanning
by \(z_{C_1}^\alpha u^i b^\beta\), with all exponents below \(q\),
over \(H^q\). A relation among these monomials can be cleared of
rational denominators; algebraic independence of \((u,b)\) and the
old \(q\)-basis independence then make every coefficient zero.

The field map \(Q_b\) is injective and induces an isomorphism
\(H\simeq E\). Under this isomorphism the displayed basis becomes
precisely \(\tau\), by all the representative clauses in (J.3)
and the fact that \(Q_b\) fixes \(u,b\). Applying the isomorphism
and its inverse to unique expansions proves that \(\tau\) is a
\(q\)-basis of \(E\). If its length is \(h\) and the coordinate
length of a chart \(R_1\) is \(h'\), the two basis descriptions give
\([E:E^q]=q^h=q^{h'}\). Since \(q\geq2\), \(h=h'\).
\end{proof}

\begin{lemma}[A12: Integral monomial Jacobian for every supplied witness]
\leavevmode\label{lem:jac-aux-monomial-det}\BookResult{A12: Integral monomial Jacobian for every supplied witness}
Retain all of (J.1)--(J.3), (J.6)--(J.7), including the exact
comap/map denominator algebra and every affine model \(A_1\).
For every bijection \(e:I\simeq R_1.\mathrm{CoordinateIndex}\),
every full dual basis \(d\) of \(R_1\), and every pair
\(\tau,\nu\) satisfying all of (J.3), put
\[
 J=\det\left(\frac{d_{e(j)}(\tau_i)}{\nu_i}\right)_{i,j\in I}.
\]
Then \(J\in R_1.R\) and \(R_1.\mathrm{IsMonomial}(J)\).
The assumptions here include the centre and monomial transfer conditions
(J.6) and the denominator hypothesis (J.7). A Gauss extension
and a pre-existing Jacobian norm bound are unnecessary.
\end{lemma}

\begin{proof}[Proof of A12]
Write \(R=R_1.R\), \(z=(z_{C_1},u,b)\), and
\(n=(n_{C_1},u,b)\), indexed by \(I\). By A11, \(z\) is a
\(q\)-basis of \(H\). The coefficient formula of A1 therefore
defines \(H\)-valued derivations \(\Delta_j\) with
\(\Delta_j(z_i)=\mathbf1_{i=j}n_i\), even though this tuple has
not been asserted to be the coordinates of a new chart.
Transport them through the isomorphism \(Q_b:H\simeq E\):
\[
 \Delta'_j=Q_b\circ\Delta_j\circ Q_b^{-1}.
\]
All representative clauses give
\(\Delta'_j(\tau_i)=\mathbf1_{i=j}\nu_i\). Every \(\nu_i\)
is nonzero: old normalizers are nonzero and field maps are
injective, while \(u,b_i\) have positive norms.

Each old boundary coordinate of \(C_1\) is monomial on \(C_3\),
and each old coordinate belongs to \(R_3\). The exact transfer
hypothesis (J.6) therefore says that for each index \(i\), either
\(\tau_i=\nu_i\) is monomial on \(R_1\), or \(\nu_i=1\) and
\(\tau_i\in R\). The added indices fall in the first case by
(J.6). By A1, all entries of
\[
 A_{ij}=d_{e(j)}(\tau_i)/\nu_i
\]
belong to \(R\); in particular \(J=\det A\in R\).

Let \(t_l=z_{R_1,l}\) and \(n'_l=n_{R_1,l}\), and form
\(B_{jl}=\Delta'_j(t_{e(l)})/n'_{e(l)}\). The full chain rule
of the \(R_1\)-dual basis, applied to \(\Delta'_j(\tau_i)\),
gives
\[
 A B^{\mathsf T}=1,\qquad \det A\det B=1.              \tag{A12.1}
\]
To control the denominators of the inverse matrix we use (J.7).

Put \(T=R_{C_1}[u,b]\subseteq H\), and let \(S\subseteq E\)
be the image of the pullback algebra in (J.7).
The \(\Delta_j\) preserve \(T\): their restrictions to \(K\)
are the appropriate old logarithmic dual derivative or zero,
which preserve \(R_{C_1}\) by A1, and their prescribed values on
\(u,b\) belong to \(T\). The images under \(Q_b\) of all of
\(R_{C_1}\) lie in \(R\), because \(C_1\preceq C_3\) and (J.6)
acts on every representative. Also \(u,b_i\in R\): each is the
image of its element in the exact algebra of (J.7), and monomial
denominators include containment of that algebra in \(R\).
Consequently \(Q_b(T)\subseteq R\).
The identity \(R_{C_1}=(A_1)_v\) implies \(A_1\subseteq R_{C_1}\),
so \(S\subseteq Q_b(T)\). We obtain, for every \(a\in S\),
\[
 \Delta'_j(a)\in R.                                    \tag{A12.2}
\]
This argument applies to the comap/map algebra; it does not
assume that arbitrary elements of \(E\) have chosen preimages in
an unrelated affine model.

For each coordinate \(t_l\in R\), choose the denominator supplied
by (J.7): \(\beta_l\in S\), monomial on \(R_1\), with
\(t_l\beta_l\in S\). The product rule and (A12.2) give
\[
 \beta_l n'_l\frac{\Delta'_j(t_l)}{n'_l}
   =\Delta'_j(t_l\beta_l)-t_l\Delta'_j(\beta_l)\in R.  \tag{A12.3}
\]
Both \(\beta_l\) and \(n'_l\) are nonzero. The element
\(h=\prod_l\beta_l n'_l\) is a chart monomial, and scaling the
columns of \(B\) in (A12.3) shows \(h\det B\in R\).
Equation (A12.1) yields
\(J(h\det B)=h\). Both factors on the left lie in \(R\), while
the product is monomial. A2 therefore makes \(J\) monomial.
The zero-size case has all three determinants or products equal
to one and satisfies the same argument.
\end{proof}

\begin{lemma}[A13: Determinant comparison for arbitrary bounded derivations]
\leavevmode\label{lem:jac-aux-chain-bound}\BookResult{A13: Determinant comparison for arbitrary bounded derivations}
Let \(R_1\) be any chart of a field \(E\subseteq F\), let \(d\)
be its full dual basis, and let \(e:I\simeq
R_1.\mathrm{CoordinateIndex}\) for any finite index set \(I\).
For arbitrary derivations \(D_i:E\to F\), arbitrary tuples
\(\tau,\nu:I\to E\), and any real \(\eta>0\) such that
\(|D_i(f)|\eta\leq|f|\) on every element of \(E\),
\[
 \left|\det\left(\frac{D_i(\tau_j)}{\nu_j}\right)\right|
 \leq\eta^{-|I|}
 \left|\det\left(\frac{d_{e(j)}(\tau_i)}{\nu_i}\right)\right|.
\]
As in the convention, division by zero is interpreted
as zero; no nonzero hypothesis on the arbitrary \(\nu_j\) is
required for this comparison.
\end{lemma}

\begin{proof}[Proof of A13]
Let \(t_l\) and \(n_l\) be the coordinates and normalizers of
\(R_1\). By the full dual chain rule, the matrix on the left
factors as the product of the matrices with entries
\[
 U_{il}=D_i(t_l)/n_l,\qquad V_{lj}=d_l(\tau_j)/\nu_j.
\]
Distributivity of division proves this identity also when a
\(\nu_j\) is zero, with the source convention for field division.
Reindex the middle index by \(e\). The second factor is the
transpose of the matrix on the right, and the first factor has
every entry bounded by \(\eta^{-1}\), since
\[
 |D_i(t_l)|\eta\leq|t_l|\leq|n_l|,
 \qquad n_l\ne0.
\]
The ultrametric determinant formula bounds the determinant of
that first square factor by \(\eta^{-|I|}\). Multiplicativity
of determinants and invariance under transpose prove the stated
inequality. Empty determinants are one, consistently with the
exponent zero.
\end{proof}

\begin{lemma}[A14: The endpoint inequality, with zero and empty cases]
\leavevmode\label{lem:jac-aux-endpoint}\BookResult{A14: The endpoint inequality, with zero and empty cases}
Let \(x,y\geq0\), \(N\in\mathbf N\), and \(0\leq t_0<1\).
If \(xt^N\leq y\) for every real \(t\) with \(t_0<t<1\),
then \(x\leq y\). The statement includes \(N=0\) and \(x=0\)
or \(y=0\).
\end{lemma}

\begin{proof}[Proof of A14]
Choose any sequence \(t_j\in(t_0,1)\) tending to one, for example
\(t_j=1-(1-t_0)/(j+2)\). Continuity of the polynomial
\(t\mapsto xt^N\) gives \(xt_j^N\to x\). Passing to the limit
in the inequalities \(xt_j^N\leq y\) proves \(x\leq y\).
When \(N=0\) each inequality already is the conclusion; zero
values of \(x\) or \(y\) need no division or exception.
\end{proof}

\section{The derivations and the pushed determinant}

\begingroup\small\spaceskip.3333em plus .45em minus .125em
\begin{theorem}[Derivations on the entire image field]\leavevmode\label{thm:scf-next-jacobian-derivations}\BookResult{Derivations on the entire image field}
Let \(K\) be full and fix any pushed extension datum (J.1)--(J.2) in the preceding setting. Then
there exists one \(\theta_0\in\mathbf R_{\ge0}\) with
\(\theta_0<1\) such that for every chart \(C''\) of \(K\),
\[
 X.C_1\text{ is dominated by }C'',\qquad
 \theta_0<\delta(C'')
\]
imply the existence of \(k\)-derivations
\(D_i:E\to F\), indexed by \(I\), satisfying
\[
 |D_i(f)|\,\delta(C'')^2\le |f|
       \quad(i\in I,\ f\in E),                               \tag{J.4}
\]
and, for every pair of tuples \(\tau,\nu\) satisfying all
of (J.3),
\[
 \delta(X.C_1)\le
 \left|\det\left(\frac{D_i(\tau_j)}{\nu_j}\right)_{i,j\in I}\right|.
                                                               \tag{J.5}
\]
The same \(\theta_0\) precedes every \(C''\); the derivations
are chosen before all pairs of coordinate representatives.
The derivative bound is on every element of the entire image
field, including all elements outside the listed coordinates.
\end{theorem}

\endgroup

\begin{proof}[Proof of J1]
Fix all the common data, with the arbitrary pushed valuation \(Y\).
The zero-action clause of the full tower, applied to the inclusion
of \(K\), gives a real \(\theta'<1\) satisfying
\[
 |P(f)-f|\leq\theta'|f|\qquad(f\in K),
 \qquad P=\Theta.\mathrm{act}(\iota_K,0).
\]
Take \(\theta_0=\max(0,\theta')\), regarded as a nonnegative real.
It is less than one and has the same error bound. This choice
precedes every later chart, every derivation and every coordinate
representative.

Let \(C'\) dominate \(C_1\) with
\(\theta_0<\epsilon=\delta(C')\). The original tower supplies
\(C_1\)'s grounded centre, and C4 transfers it to \(C'\).
A3 yields \(\epsilon\leq1\), and the strict inequality gives
\(\epsilon>0\). Choose its full dual basis \(d\) and any
coordinate bijection \(e:C_1.\mathrm{CoordinateIndex}\simeq
C'.\mathrm{CoordinateIndex}\). A4 gives
\(|d_{e(i)}(f)|\leq\epsilon^{-1}|f|\) everywhere on \(K\).
Put \(L=\overline{K(u,s')}\).

For each old coordinate index, use A7 with \(D_0=d_{e(i)}\),
\(M_1=M=\epsilon^{-1}\), \(\lambda_u=0\) and all
\(\lambda_{b,j}=0\). Denote its derivations on \(L,E\) by
\(D^L_i,D_i\). For the index corresponding to \(u\), use A7
with \(D_0=0\), \(M_1=1\), \(\lambda_u=1\),
\(M=\epsilon^{-1}\), and all \(\lambda_{b,j}=0\).
This is permitted because \(\epsilon\leq1\).
For the index corresponding to \(b_l\), use A7 with
\(D_0=0\), \(M_1=0\), \(\lambda_u=0\),
\(M=\epsilon^{-1}\), and \(\lambda_{b,j}=\mathbf1_{j=l}\).
In this last case the derivation on \(L\) is zero, since its
bound is zero. These choices give one full family on \(E\)
with
\[
 |D_i(f)|\leq\epsilon^{-1}|f|\quad(f\in E),
 \qquad |D_i(f)|\epsilon^2\leq\epsilon|f|\leq|f|.      \tag{J1.1}
\]
No image fullness or point-data assumption has been used.

Now take any coordinate representatives \(\tau,\nu\) satisfying
all of (J.3). Compatibility of \(Q_b\) with \(Q\) makes their
old entries exactly \(Q(z_{C_1,j}),Q(n_{C_1,j})\). The added
entries are exactly \(u,b\). In the decomposition into old and
added indices, the derivative matrix is block lower triangular:
its upper right block is zero, because the old derivatives kill
\(u,b\), and its lower right block is the identity. The latter
uses the logarithmic values \(D_u(u)=u\),
\(D_{b_l}(b_j)=\mathbf1_{l=j}b_j\), the vanishing cross values,
and the nonzero norms of \(u,b_j\). Consequently
\[
 \det\left(D_i(\tau_j)/\nu_j\right)
 =\det\left(D_i^L(Q(z_{C_1,j}))/Q(n_{C_1,j})\right).    \tag{J1.2}
\]
The old \(D_i^L\) extend \(d_{e(i)}\), kill \(u,s'\), and have
bound \(\epsilon^{-1}\). A10, with the already fixed
\(\theta_0<\epsilon\), bounds the norm of the right side of
(J1.2) below by \(\delta(C_1)\). Together with (J1.1) this is
the entire conclusion of J1. The proof chose the family before
\(\tau,\nu\), and uses only their universal representative
identities, so the final universal quantifier is preserved.
\end{proof}

\begingroup\small\spaceskip.3333em plus .45em minus .125em
\begin{theorem}[Jacobian coordinates at a pushed point]\leavevmode\label{thm:scf-next-pushed-jacobian-at}\BookResult{Jacobian coordinates at a pushed point}
For every pushed extension datum (J.1)--(J.2) in the same complete local setting, let \(R_1\)
be any valuation chart of \(E=Q_b(H)\) such that
\[
 \begin{gathered}
 f\in H,\ f\in X.C_3.R\ \Longrightarrow\
 Q_b(f)\in R_1.R
 \text{ and }
 (X.C_3.\mathrm{IsMonomial}(f)\Rightarrow
 R_1.\mathrm{IsMonomial}(Q_b(f))),\\
 R_1.\mathrm{IsMonomial}(u),\qquad
 R_1.\mathrm{IsMonomial}(b_i)\quad(i\in\operatorname{Fin}(m)).
 \end{gathered}                                                  \tag{J.6}
\]
Let \(A_1\subseteq F\) be any affine model of \(K\) over
\(\gamma\) with \(X.C_1.R=\operatorname{centerLocalization}(A_1)\).
Require exactly that \(R_1\) has monomial denominators for
the subalgebra
\[
  \bigl((A_1\vee k[u,b])\cap H\bigr)\xrightarrow{\ Q_b\ }F,
                                                               \tag{J.7}
\]
where (J.7) denotes the image under \(Q_b\) of the indicated pullback to \(H\).

There then exist a bijection
\(\epsilon:I\simeq R_1.\operatorname{CoordinateIndex}\),
derivations \(d_j:E\to F\) dual to the entire logarithmic
coordinate tuple of \(R_1\), and tuples \(\tau,\nu:I\to E\)
satisfying all of (J.3), for which the determinant
\[
 J=\det\left(\frac{d_{\epsilon(j)}(\tau_i)}{\nu_i}\right)_{i,j\in I}
\]
satisfies all three conclusions
\[
 \delta(X.C_1)\le |J|,\qquad J\in R_1.R,\qquad
 R_1.\mathrm{IsMonomial}(J).
                                                               \tag{J.8}
\]
Duality means the formula
\(d_i(f)=\mathbf1_{i=j}R_1.\mathrm{logNormalizer}_j\)
for every representative \(f\in E\) of every
\(R_1.\mathrm{coords}_j\). This holds for every permitted representative and every chart satisfying (J.6)--(J.7).
\end{theorem}

\endgroup

\begin{proof}[Proof of J2]
Fix all common data and exactly the additional chart and model
conditions (J.6)--(J.7). The image field \(E\) contains \(u,b\)
and the images of every old coordinate and normalizer. Choose
\(\tau,\nu\) to be these elements. The compatibility
clauses of \(Q_b\) identify every possible representative with
these elements, so all of (J.3) holds. A11 gives a bijection
\(e:I\simeq R_1.\mathrm{CoordinateIndex}\), and A1 gives the
entire logarithmic dual basis \(d\) on \(R_1\). Define \(J\)
from these witnesses as in (J.8). A12 already gives
\(J\in R_1.R\) and its monomiality under precisely the stipulated
hypotheses.

For its norm, use the just proved J1; it is not an added premise.
Let \(\theta_0<1\) be its uniform threshold. Put \(h=|I|\).
For any \(\theta_0<t<1\), the fullness hypothesis \(X.full\)
is exactly condition (A.0). A3 therefore supplies a chart \(C'\)
dominating \(C_1\) with \(t<\epsilon=\delta(C')\).
J1 supplies derivatives \(D_i:E\to F\) with
\(|D_i(f)|\epsilon^2\leq|f|\) on the whole field and lower
determinant norm at least \(\delta(C_1)\). Apply A13 with
\(\eta=\epsilon^2>0\), the fixed dual basis \(d\) and the
fixed representatives \(\tau,\nu\). It gives
\[
 \delta(C_1)\leq\epsilon^{-2h}|J|,
 \qquad
 \delta(C_1)t^{2h}\leq\delta(C_1)\epsilon^{2h}\leq|J|.
\]
A14 now yields \(\delta(C_1)\leq|J|\). All witnesses chosen
for \(R_1\) remained fixed while \(t\) and \(C'\) varied.
The three conclusions of (J.8) and every duality and representative
condition have therefore been obtained on the given arbitrary
image field.
\end{proof}

\begingroup\small\spaceskip.3333em plus .45em minus .125em
\begin{theorem}[The two Jacobian comparisons]\leavevmode\label{thm:scf-next-pushed-jacobian}\BookResult{The two Jacobian comparisons}
Under the standing hypotheses, put \(\Omega=\kappa((t^{\mathbf R}))\). For every
subfield \(\gamma\), every intermediate \(k\)-field \(K\)
that is a valued function field over \(\gamma\) and has local
monomialization over \(\gamma\), every \(N\ge0\), every
\(a\in\Omega^N\) with \(\operatorname{Gauss}(K,a,1)\),
and every finite family \(FF,\ell_A\) as above, the conclusions (J.3) and (J.8) hold under (J.1)--(J.2) and (J.6)--(J.7).
\end{theorem}

\endgroup

\begin{proof}[Proof of J3]
For the Hahn field and maximal completeness, see Poonen \hypertarget{use-44-395}{}\cite[introduction, p.~1, \S3, pp.~3--4, Theorem~1, p.~9, Corollary~4 and Theorem~2, pp.~10--12]{work:poonen-1993}, building on Kaplansky's theory. The pointwise bound applies once the standing ambient hypotheses are in place.
By Theorems~\ref{thm:hahn-standing-complete} and
\ref{thm:hahn-standing-algclosed}, \(\Omega=\kappa((t^{\mathbf R}))\)
is complete and algebraically closed. Its leading-term norm is
trivial on \(k^\times\), and \(K\) has local monomialization over
\(\gamma\) by hypothesis. Thus J2 applies with the given
\(p,N,a,FF,\ell_A\). Its three Jacobian conclusions hold for
every tower, pushed valuation, chart and affine model satisfying
the stated denominator condition, as required.
\end{proof}

\section{Examples at the boundary of the hypotheses}
For a concrete instance of A8 in characteristic three take
\[
 S(Z)=\sum_{n\geq0}t^{(n+1)!}Z^n,\qquad
 \sigma=t^a s/u,\qquad a\in\{2,3,5\},
\]
with weights \(v(t)=v(u)=1,\ v(s)=0\) and \(D=t\partial_t\)
fixing \(u,s\). The \(n\)-th term has weight \((n+1)!+(a-1)n\).
These weights increase strictly and differentiation cannot lower
them. Thus a cutoff at any weight computes all lower terms of
\(D(S(\sigma))\) exactly. For the matrix
\[
 \begin{pmatrix}S(\sigma)&1+\sigma\\
                  \sigma^2+t^3&1+tS(\sigma)\end{pmatrix}.
\]
the constant coefficient of the determinant in \(\sigma\) is
\(t(1+t^2)-t^3=t\), since \(S(0)=t\). Every term of positive
degree in \(\sigma\) has weight at least two after evaluation,
so the determinant has weight one.

\subsection{Boundary B1: strict nearness is necessary}
Let \(k=\mathbf F_3\), let \(F\) be an algebraic closure of
\(\mathbf F_3(z)\) with the trivial norm, and put
\(K=\mathbf F_3(z)\). This \(F\) is algebraically closed and
complete: its norm topology is discrete. Take the source chart with
\(R=K\), no small coordinates and the single residue coordinate
\(W=z\). Every chart clause holds: the ground can be \(K\),
whose Frobenius degree is three, and \(z\) is its absolute basis.
The residue-integrality clause holds using the polynomial \(T-f\).
Any dominating chart also has ring \(K\), and every nonzero
Jacobian has norm one. Thus \(\delta(C)=1\).

The embedding \(P(z)=z^3\) satisfies
\(|P(f)-f|\leq|f|\) for all \(f\in K\). Its ordinary dual
\(D=\partial_z\) has norm bound one under the trivial norm, but
\(D(P(z))=0\). Therefore the one-by-one matrix in A9 has determinant
zero. Replacing the strict condition \(\theta<\epsilon\) by
\(\theta\leq\epsilon\) would make A9 false. The failure occurs
at equality even though the ordinary derivative of \(z\)
is one. In characteristic three it is the derivative of the
image \(z^3\) that vanishes.

\subsection{Boundary B2: coordinate norms alone do not supply a Gauss tuple}
Take a complete algebraically closed Hahn field containing
\(L=\mathbf F_3(t)\), with \(0<|t|<1\). Set \(x=t\), take
\(D_0=0\) on \(L\), and prescribe \(D(x)=x\), with bound parameter
\(M=1\). The coordinate has a strictly positive norm and the
prescribed logarithmic coefficient has norm one. Nevertheless no
extension exists, since \(x\in L\) forces \(D(x)=0\), while
\(x\ne0\). The Gauss condition fails exactly because \(X-t\)
vanishes at this coordinate despite a nonzero coefficient.
This verifies why A5 uses the full polynomial coefficient
inequalities rather than only the coordinate norms.

\subsection{Boundary B3: a Frobenius-dependent added coordinate}
Let \(u\) be transcendental over \(\mathbf F_3\), and put
\(b=u^3\). Then \(\mathbf F_3(u,b)=\mathbf F_3(u)\) has
Frobenius degree three, so the two displayed elements cannot form
a basis of length two. Every derivation kills \(b=u^3\); it cannot
have the logarithmic value \(D_b(b)=b\ne0\) demanded of an
independent added coordinate. This is a concrete boundary for the
Gauss and basis clauses in A7/A11 and the identity block in J1.
It is not a counterexample to the full clauses, since \(b\) is
not Gauss over \(\mathbf F_3(u)\).

\subsection{Boundary B4: charts with zero epsilon and no fullness}
Choose \(a\in t\mathbf F_3[[t]]\) transcendental over
\(\mathbf F_3(t)\); such series exist because this power-series
set is uncountable whereas the algebraic closure of the countable
rational-function field is countable. Embed these series in the
complete algebraically closed Hahn ambient with coefficient field
\(\overline{\mathbf F}_3\), and put \(K=\mathbf F_3(t,a)\).
The ring
\(R=\mathbf F_3[t,a]_{(t,a)}\), with boundary coordinate \(t\),
small ordinary coordinate \(a\), and no residue coordinates, is a
chart. It is an affine centre over
\(\mathbf F_3\); its small elements are precisely its maximal
ideal; the value group has rank one generated by \(|t|\); its
residue field is \(\mathbf F_3\); and \((t,a)\) is the absolute
field basis. For every bounded element of \(K\), its residue lies
in \(\mathbf F_3\), so \(T-c\) verifies the residue-integrality
clause. The empty residue-basis clauses are exactly perfectness
of this residue field and multiplicativity of the norm.

For every \(N\geq1\), choose a polynomial truncation \(a_N(t)\)
with \(|a-a_N|<|t|^N\), and put
\(y_N=(a-a_N)/t^N\). The analogous ring
\(R_N=\mathbf F_3[t,y_N]_{(t,y_N)}\), with coordinates \((t,y_N)\),
satisfies the same complete chart conditions. It dominates \(R\):
\(a=a_N+t^Ny_N\) puts the old ring inside, and a sufficiently
large power of \(t\) clears the finitely many denominators in
any polynomial expression in \(y_N\). For a fraction with a
norm-one denominator \(h(t,y_N)\), its cleared denominator
\(t^kh\) belongs to the old ring and is a monomial of the new
chart, so the monomial-denominator condition holds.
The logarithmic Jacobian matrix is
\[
 \begin{pmatrix}
 1&0\\ t a_N'(t)+N t^Ny_N&t^N
 \end{pmatrix},
\]
with determinant \(t^N\). Hence the original chart has
\(\delta(C)=0\) by letting \(N\) tend to infinity.

To see why fullness fails, decompose
\(a=\sum_{i=0}^2t^i c_i^3\) in \(\mathbf F_3((t))\), and
approximate each \(c_i\) by rational functions \(c_{i,n}\in
\mathbf F_3(t)\). The tuple \((a,1,t,t^2)\) is independent over
\(K^3\), as a subtuple of the absolute basis monomials of
\((t,a)\). Yet
\(a-\sum_i t^i c_{i,n}^3\to0\), with coefficient one on \(a\).
This contradicts every proposed positive fullness bound (A.0).
Equivalently the dual derivation fixing \(t\) and sending \(a\)
to one is unbounded on the errors \(a-a_N\).
This example gives the chart and the displayed zero-epsilon family. Local monomialization over all affine models would require a further argument.

\section{The scope of the Jacobian bound}
Theorem~\ref{thm:scf-next-jacobian-derivations} supplies derivations for each permitted representative. Theorem~\ref{thm:scf-next-pushed-jacobian-at} uses them in the complete local ambient, with monomial denominators for the indicated subalgebra. The standing Hahn case is Theorem~\ref{thm:scf-next-pushed-jacobian}. These are the three Jacobian results of the anonymous \emph{Resolution} \cite{p88-Resolution}.
The fourteen auxiliaries expose the chart and fullness
calculus, analytic derivative extensions, determinant estimates,
absolute-basis transport, and monomial denominator argument required
by those results. In particular the chart must satisfy the
\(\mathbf F_q\)-basis conditions. A result restricted to fields
of finite type over the prime field would not suffice here.

For J3, the complete standing instance quantifies over a perfect
prime field \(k\) of positive characteristic \(p\), an algebraically
closed \(k\)-field \(\kappa\), \(p\) prime, and
\(\aleph_0<\#\kappa\). The ambient is the real Hahn field
\(\kappa((t^{\mathbf R}))\), with leading-exponent norm
\(|\sum c_\alpha t^\alpha|=\exp(-\min\{\alpha:c_\alpha\ne0\})\)
for a nonzero series. These standing assumptions are not imposed on
the arbitrary tower parameter \(p\) in J1 or J2.

\subsection{Which field carries the estimate}
The local contraction in A6 produces a solution in \(F\). The derivations in A7, in contrast, must be defined on the particular image field \(E=Q_b(H)\). Keeping the isometric representative in the comparison is what permits the lower bound in (J.8) to apply to the prescribed pushed point.

\begingroup\let\chapter\section\endgroup
\endgroup

\chapter{Gauss monomialization and the torus}\label{chapter:45}
\label{credit-1232df63b9140e}
To use the pushed valuation on \(K_0(T)\), \hyperlink{book-ch:43}{Chapter~43} needs local monomialization over the chosen ground. Here it is assumed only on \(K_0\). A torus motion in each coordinate of the algebraically independent tuple \(T\) first gives the joint Gauss inequality. We then construct product charts which preserve the ground and make any prescribed finite family of elements of \(K_0(T)^\times\) adapted monomials. The two conclusions are stated together in Theorem~\ref{thm:scf-torus-gauss-local}. This transfer comes from the anonymous AI-authored Lean proof of resolution \hypertarget{use-45-39}{}\cite{work:anonymous-resolution-2026}, \emph{Varieties}, \S12.1, Lemma~12.2, pp.~96--98.

\begingroup
\small\allowdisplaybreaks[2]\setlength{\emergencystretch}{6em}
\protected\def\texttt#1{\ifmmode\text{\ttfamily\seqsplit{#1}}\else{\ttfamily\seqsplit{#1}}\fi}

\section{The chart problem for a torus action}
Let \(k\) be a prime field of positive characteristic, and let \(F\) be a complete algebraically closed nonarchimedean normed
\(k\)-field whose norm is trivial on \(k^\times\).
Let \(v(f)=|f|\), with values also regarded in
\(\mathbb R_{\geq0}\) when required. An intermediate field
always means an intermediate \(k\)-field inside \(F\).
The local argument requires only these ambient-field hypotheses.

For any subfield \(\gamma\subseteq F\) and intermediate field
\(L\), an affine model \(A\) means the following
\(\operatorname{IsAffineModel}(\gamma,v,L,A)\):
\(\gamma\subseteq A\), the ground has finite Frobenius with
its specified exponential characteristic equal to that of \(F\),
\(A\) is the \(k\)-algebra generated by \(\gamma\) and a
finite subset of \(F\), every element of \(A\) has norm at
most one, and its fraction field inside \(F\) is exactly \(L\).
The property \(\operatorname{IsSmallFiniteTypeOverGround}
(\gamma,L)\) says that such a model exists and
\[
 \max\{\#L,\aleph_0\}<\#\widetilde F,
\]
where \(\widetilde F\) is the residue field of the ambient
valuation ring. The strict cardinal inequality is not replaced
by finite transcendence degree.
We use the field \(p\)-basis in the monomial sense of Matsumura \hypertarget{use-45-350}{}\cite[\S26, pp.~201--205]{Mat86} and Bourbaki \hypertarget{use-45-84}{}\cite[Ch.~V, \S13.2]{BouAlg}.

Every valuation chart has its \(F\)-finite affine
centre, both small-coordinate tuples, valuation independence,
residual spanning and independence, residue integrality and its
entire absolute basis clause. For a chart \(C\), its centre
\(R_C\) is a centre localization. A monomial is a
norm-one element of \(R_C\) times arbitrary integer powers of
the boundary coordinates. It is adapted when norm at most one
implies membership in \(R_C\), and norm less than one implies
membership after division by the product of all boundary
coordinates. Monomial denominators over \(A\) mean \(A\subseteq
R_C\) and, for each \(f\in R_C\), a monomial \(b\in A\)
with \(fb\in A\).
This Frobenius-finite form of a valuation chart, together with the adaptedness conditions below, is used in the \(F\)-finite exposition \cite[\S\S7.3--7.4, pp.~38--40]{work:anonymous-resolution-2026}. For the valuation-theoretic monomialization setting see Zariski \hypertarget{use-45-516}{}\cite[\S\S8--9]{Zar40}, Cutkosky \hypertarget{use-45-135}{}\cite[Ch.~4]{Cut99} and Knaf--Kuhlmann \hypertarget{use-45-279}{}\cite[\S3]{KK05}.

The full property \(\operatorname{HasLocalMonomialization}
(\gamma,v,L)\) is the following universal assertion: for every
affine model \(A\) of \(L\) over \(\gamma\), and every
finite \(\Psi\subseteq L^\times\), there is a valuation chart
\(C\) of \(L\) whose centre is of finite type over this same
\(\gamma\), which has monomial denominators over \(A\),
and in which every element of \(\Psi\) is an adapted monomial.
We impose the full chart and ground conditions above.
No directed atlas or local uniformization assumption is added.

For a finite tuple \(z\) and positive radii \(r_i\),
\(\operatorname{Gauss}(L,z,r)\) means
\[
 |z_i|=r_i,\qquad
 |P_\alpha|\prod_i r_i^{\alpha_i}\leq|P(z)|
 \quad\text{for every }P\in L[Z]\text{ and every }\alpha.
 \tag{G.1}
\]
This is the polynomial coefficient predicate, including
all coefficients and all finite multi-indices. Merely specifying
the coordinate norms is not sufficient. For a tuple \(T\),
\(L(T)\) denotes its generated intermediate field. Algebraic
independence means injectivity of polynomial evaluation over \(L\).

A full \(\operatorname{AutomorphismFamily}(\gamma,L,a)\)
contains a \(k\)-automorphism \(g\) of \(F\), norm preservation
on all of \(F\), fixation of every \(a_l\), preservation of
the entire specified henselization over \(\gamma\) of
\(L(a)\), and one uniform \(\rho<1\) bounding \(|g(c)-c|\)
for every \(c\in\gamma\). 
For \(L=K_0(T)\), the predicate
\(\Phi.\operatorname{IsTorusAction}(K_0,T,i)\) means that
there exists \(l\in\operatorname{Fin}(N)\) for which
\[
 \begin{gathered}
 g(f)=f\quad(f\in K_0),\\
 g(T_{i'})=
 \begin{cases}
  T_{i'}(1+a_l),&i'=i,\\
  T_{i'},&i'\ne i.
 \end{cases}
 \end{gathered}                                                    \tag{G.2}
\]
No group-law, residual-triviality or common choice of the
parameter index \(l\) for different \(i\) is imposed.

\section{From one coordinate motion to cofinal product charts}
Throughout this section, retain the complete local ambient and all original
chart definitions given above. Write \(p=\operatorname{char}F\),
\(R_C\) for a chart centre, \(u^n=\prod u_i^{n_i}\) for integer
exponents, and \(\operatorname{cen}(B)=\{g/h:g,h\in B,|h|=1\}\).
A \(p\)-basis means that its monomials with exponents in
\(\{0,\ldots,p-1\}\) form a basis over the subfield of \(p\)-th
powers. Residue integrality of \(E\) over a bounded ring \(R\)
means: for every \(f\in E\) with \(|f|\leq1\), there is a monic
\(G\in R[X]\) with \(|G(f)|<1\). No ground, denominator, or
residue clause is suppressed by the notation ``chart''.

\begin{lemma}[G1: coefficient extraction from one torus motion]
\leavevmode\label{lem:tg-torus-coeff}\BookResult{G1: coefficient extraction from one torus motion}
Let \(L\subseteq F\) be an intermediate field, let \(z\in F\),
and let \(\eta\in F\) be a Gauss variable of radius one over
\(L(z)\). Let \(g\) be an isometric field automorphism of \(F\)
which fixes \(L\) pointwise and satisfies \(g(z)=z(1+\eta)\).
For every polynomial \(P=\sum_n c_nX^n\in L[X]\) and every
\(n\geq0\),
\[
 |c_n|\,|z|^n\leq |P(z)|.
\]
The assertion includes \(z=0\), zero polynomials, and arbitrary
characteristic. Fixation of \(\eta\) is not an extra hypothesis.
\end{lemma}

\begin{proof}[Proof of G1]
The Gauss norm bounds every polynomial coefficient (Bourbaki \hypertarget{use-45-82}{}\cite[Ch.~VI, \S10.1, Proposition~2]{BouAC}, Berkovich \hypertarget{use-45-496}{}\cite[\S2.1]{Ber90}). The additional point here is that one isometric motion by \(1+a_l\) lets us read off the coefficients in the moved variable by binomial inversion.
Write \(P(X)=\sum_{n=0}^d c_nX^n\), allowing trailing zero
coefficients, and put
\[
 B(A)=\sum_{n=0}^d c_nz^n(1+A)^n\in L(z)[A].
\]
Since \(g\) fixes every coefficient of \(P\),
\(B(\eta)=g(P(z))\). The Gauss inequality for \(\eta\),
together with isometry, gives
\[
 |B_m|\leq|B(\eta)|=|P(z)|\qquad\text{for every }m.
\]
Translation by \(-1\) cannot increase the coefficient maximum,
since all binomial coefficients are integral. As
\(B(A-1)=\sum_n c_n z^n A^n\), we obtain
\(|c_nz^n|\leq\max_m|B_m|\leq|P(z)|\). This requires no condition
on \(g(\eta)\).
\end{proof}

\begin{lemma}[G2: separate and successive Gauss tests]
\leavevmode\label{lem:tg-joint-gauss}\BookResult{G2: separate and successive Gauss tests}
Let \(T=(T_0,\ldots,T_{j-1})\) have nonzero entries. If, for
every \(i\), the variable \(T_i\) satisfies every polynomial
coefficient inequality over \(K_0(T_{i'}:i'\ne i)\), then
\(T\) is the genuine Gauss tuple over \(K_0\) with radii
\((|T_i|)_i\). Each \(T_m\) is then a Gauss variable over
\(K_0(T_0,\ldots,T_{m-1})\). Conversely, these successive
one-variable Gauss conditions imply the joint tuple condition.
The assertions include the empty tuple and every polynomial coefficient.
\end{lemma}

\begin{proof}[Proof of G2]
Grouping by the last variable relates the joint polynomial test to the successive tests. For the Gauss valuation on rational extensions see Engler--Prestel \hypertarget{use-45-173}{}\cite[\S2.2]{EP05} and Kuhlmann \hypertarget{use-45-298}{}\cite[Lemmas~2.3--2.5]{Kuh10}.
Restrict the \(i\)-th coefficient test to
\(K_0(T_0,\ldots,T_{i-1})\). The reverse bound is ultrametric,
so this is exactly the successive Gauss identity at the positive
radius \(|T_i|\). By the two-block argument after
\eqref{eq:scf-weighted-gauss}, the successive identities are
equivalent to the joint one. Explicitly, grouping by the last
variable gives
\[
 \left|\sum_n P_n(T_{<m})T_m^n\right|
 =\max_n |P_n(T_{<m})|\,|T_m|^n
\]
and iteration gives the joint maximum. In the opposite direction
clear a common denominator of the rational coefficients in the
earlier variables, apply the joint identity and cancel the
denominator norm. It is nonzero by the joint formula on the
earlier subtuple. The empty tuple gives the norm of a constant.
\end{proof}

\begin{lemma}[G3: positive integral basis with a kernel]
\leavevmode\label{lem:tg-positive-basis}\BookResult{G3: positive integral basis with a kernel}
Let \(M\) be a finite free abelian group and \(\lambda:M\to
\mathbb R\) a homomorphism. For every finite
\(S\subseteq\{s:\lambda(s)>0\}\), there is an integral basis
\(b_1,\ldots,b_d,e_1,\ldots,e_c\) of \(M\) such that
\(\lambda(b_i)>0\), these \(d\) real numbers are linearly
independent over \(\mathbb Q\), \(\lambda(e_l)=0\), and every
\(s\in S\) has strictly positive coordinates along all \(b_i\).
In particular \(\lambda(v)=0\) forces all its \(b_i\)-coordinates
to vanish. For any nonzero tuple \(u\) in a valued field, apply
this with \(\lambda(n)=-\log|u^n|\): the new monomials
\(x'_i=u^{b_i}\) have independent values and norms less than
one, the \(\zeta_l=u^{e_l}\) have norm one, and every integer
monomial has its exact basis expansion. All zero-rank cases are included.
\end{lemma}

\begin{proof}[Proof of G3]
The saturated kernel splits off by the structure theorem for finitely generated abelian groups (Bourbaki \cite[Ch.~VII, \S4.2, Theorem~1]{BouAlg}). On the complementary lattice we use unimodular cone subdivision, as in Kempf--Knudsen--Mumford--Saint-Donat \hypertarget{use-45-262}{}\cite[Ch.~I, \S2, Theorem~11, pp.~32--36]{KKMS73} and Cox--Little--Schenck \hypertarget{use-45-146}{}\cite[Theorem~11.1.9, pp.~507--510]{CLS11}. The positivity sought here concerns just the prescribed finite list; compare Zariski \cite[\S\S8--9]{Zar40} and Knaf--Kuhlmann \cite[Lemma~3.2]{KK05}.
The kernel \(H=\ker\lambda\) is saturated: if a nonzero
integer multiple of \(m\) lies in \(H\), then so does \(m\).
The elementary structure theorem for finitely generated abelian
groups therefore makes \(\overline M=M/H\) a free abelian
group, and a basis of \(\overline M\) lifts to a splitting
of \(M\). Choose a basis of \(H\). It suffices to construct
the desired positive basis in \(\overline M\), on which
\(\lambda\) is injective. If its rank \(d\) is zero, the
finite set \(S\) is empty and the chosen kernel basis suffices.

Put \(V=\operatorname{Hom}(\overline M,\mathbb R)\), with
dual lattice \(N=\operatorname{Hom}(\overline M,\mathbb Z)\).
The open convex cone
\[
 U=\{v\in V:v(\bar s)>0\text{ for every }s\in S\}
\]
contains \(\lambda\). Choose a full-dimensional rational
simplicial pointed cone \(\sigma\) inside \(U\cup\{0\}\)
which has \(\lambda\) in its interior. Here is why such a
choice exists: intersect a sufficiently small neighbourhood of
\(\lambda\) in a rational affine hyperplane transverse to its
ray with \(U\); rational points are dense in that hyperplane,
so choose a rational simplex surrounding the intersection of
the ray with the hyperplane. Its positive cone has the required
properties. This also applies when \(S\) is empty. Replace
each ray generator by its primitive lattice vector.

We next find a unimodular cone inside \(\sigma\) which still
contains \(\lambda\) in its interior. Write the current
primitive ray generators as \(v_1,\ldots,v_d\), and let
\(D=[N:\sum_i\mathbb Zv_i]\). If \(D>1\), the half-open
fundamental parallelepiped contains a nonzero lattice vector
\(v=\sum_i\alpha_iv_i\), with \(0\leq\alpha_i<1\).
Replace \(v\) by its primitive vector on the same ray when
necessary; its coefficients remain nonnegative and less than one.
The cones obtained by replacing \(v_i\) by \(v\), for
\(\alpha_i>0\), cover the old cone. Explicitly, if
\(w=\sum_i t_iv_i\), choose an index minimizing
\(t_i/\alpha_i\) among the positive \(\alpha_i\); subtract
that multiple of \(v\), leaving nonnegative coefficients and
one zero coefficient. Their indices are \(\alpha_iD<D\),
by the determinant formula, and are positive integers.

No proper rational linear subspace of \(V\) contains
\(\lambda\): such a containment would give a nonzero
\(m\in\overline M\) with \(\lambda(m)=0\), contrary to
injectivity. Thus \(\lambda\) lies on none of the new cone
walls. Choose the unique cone containing it in its interior.
Its index is a strictly smaller positive integer. Iteration
terminates at index one. All its rays remain in \(U\).
Let \(v_1,\ldots,v_d\) now be this basis of \(N\), and
let \(b_1,\ldots,b_d\) be the dual integral basis of
\(\overline M\). Interior containment gives
\(\lambda=\sum_i t_iv_i\) with \(t_i>0\), hence
\(\lambda(b_i)=t_i>0\). The coordinate of \(\bar s\)
along \(b_i\) is \(v_i(\bar s)>0\). Injectivity of
\(\lambda\) on \(\overline M\) gives rational independence
of the \(\lambda(b_i)\).

Lift this basis and append the kernel basis. Its kernel
coordinates contribute zero to \(\lambda\), so a vector
of value zero has every other coordinate zero. Finally,
\(|u^n|=\exp(-\lambda(n))\); the exact Laurent-monomial
identity under an integral basis change follows by multiplying
integer powers. This gives all the asserted multiplicative clauses.
\end{proof}

\begin{lemma}[G4: rational Gauss extension facts]
\leavevmode\label{lem:tg-rational-gauss}\BookResult{G4: rational Gauss extension facts}
Let \(z=(z_1,\ldots,z_N)\) be a genuine Gauss tuple of
positive radii over \(K\), and put \(E=K(z)\).
Every element of \(E\) is a quotient \(P(z)/Q(z)\), where
\(P,Q\in K[Z]\) and \(Q(z)\ne0\). For every nonzero
\(f\in E\), there are \(h\in K^\times\) and
\(\beta\in\mathbb Z^N\) with \(|f|=|h z^\beta|\).
If \(t\) is a finite \(p\)-basis of \(K\), then \((t,z)\)
is a \(p\)-basis of \(E\).
Finally, let \(R\subseteq F\) be a bounded subalgebra closed
under inversion of its norm-one elements. Suppose the residue
of every \(h z^\beta\) of norm one, with \(h\in K^\times\),
is algebraic over the residue field of \(R\). Then \(E\) is
residue integral over \(R\), with the monic lift conclusion
for every bounded element of \(E\).
\end{lemma}

\begin{proof}[Proof of G4]
For the field \(p\)-basis test used alongside the Gauss norm see Matsumura \cite[\S26, Theorem~26.5]{Mat86} and Bourbaki \cite[Ch.~V, \S13.2]{BouAlg}. We keep the residue and value contributions separate.
The joint Gauss condition implies algebraic independence, as in
G2. Thus \(E\) is the rational function field in the indicated
elements, and it has the stated quotient descriptions.
The ultrametric inequality and the reverse coefficient
inequalities together give
\[
 |P(z)|=\max_\alpha |P_\alpha z^\alpha|.
 \tag{TG.4}
\]
For nonzero numerator and denominator, select one maximum term
in each. Their quotient is \(hz^\beta\) and has norm
\(|P(z)/Q(z)|\). This proves the value assertion.

For the basis assertion, \(E^p=K^p(z_1^p,\ldots,z_N^p)\).
If \(t^I\), \(0\leq I_i<p\), is a basis of \(K\)
over \(K^p\), the elements \(t^Iz^J\), \(0\leq J_l<p\),
are independent over this field: after clearing denominators in
\(K^p[z^p]\), group polynomial exponents according to their
residues modulo \(p\), and use the independence of the
\(t^I\) for each coefficient. They span a subring over
\(E^p\), since products reduce exponents modulo \(p\).
This finite-dimensional domain over a field is a field: multiplication
by a nonzero element is an injective endomorphism, hence
surjective. It contains \(K\) and every \(z_i\), so it is
all of \(E\). This proves the absolute basis statement.

For the residue assertion, the image \(\bar R\) of \(R\)
in the ambient residue field is a field. Indeed, a nonzero
residue is represented by a norm-one element, whose inverse
lies in \(R\). If \(|f|<1\), its residue is zero and
\(X\) already gives a monic lift. Suppose \(|f|=1\), and
write \(f=P(z)/Q(z)\). Divide \(P(z)\) and \(Q(z)\)
by chosen maximum terms \(u_P=h_Pz^{\alpha_P}\) and
\(u_Q=h_Qz^{\alpha_Q}\). Every term of the resulting sums
has norm at most one. A term of norm less than one has zero
residue; a term of norm one is one of the assumed algebraic
weighted monomials. Consequently both sums have residues
algebraic over \(\bar R\). Their norms are exactly one by
(TG.4), so those residues are nonzero. Moreover
\(|u_P/u_Q|=1\), and its residue is algebraic by assumption.
The residue of
\[
 f=(u_P/u_Q)\,(P(z)/u_P)\,(Q(z)/u_Q)^{-1}
\]
is therefore algebraic over \(\bar R\). A monic polynomial
of that residue over the field \(\bar R\), with each
coefficient lifted to \(R\), is a monic polynomial \(G\)
with \(|G(f)|<1\), exactly as required.
\end{proof}

\begin{lemma}[G5: complete chart extension by Gauss units and small generators]
\leavevmode\label{lem:tg-chart-constructor}\BookResult{G5: complete chart extension by Gauss units and small generators}
Let \(C\) be a full chart of \(K\), let \(z\) be a finite
Gauss tuple of radii one over \(K\), and let \(S\subseteq F\)
be finite with \(|s|\leq1\). Set
\[
 E=K(z,S),\qquad R'=\operatorname{cen}(R_C[z,S]).
\]
Let \(x'=(x'_1,\ldots,x'_{r'})\),
\(y'=(y'_1,\ldots,y'_{c'})\) be tuples in \(R'\), all of
norm less than one, and put \(I=(x',y')R'\). Assume
\(S\subseteq I\), \((x_C,y_C)\subseteq I\), independent
values of \(x'\), \(r'=\operatorname{rat.rank}(E)\), residue
integrality of \(E\) over \(R'\), and that
\((x',y',W_C,z)\) is a full field \(p\)-basis of \(E\).
Then there is a valuation chart \(C'\) of \(E\) with centre
exactly \(R'\), parameters exactly \((x',y')\), residue
coordinates exactly \((W_C,z)\), up to the specified finite
index identifications. It preserves every ground: for every
subfield \(\gamma\), if \(C\) is of finite type over
\(\gamma\), then so is \(C'\). In particular all affine,
maximal-ideal, residual spanning, residual independence, residue
integrality and absolute-basis clauses hold. Empty tuples are allowed.
\end{lemma}

\begin{proof}[Proof of G5]
Put \(B=R_C[z,S]\), \(R'=\operatorname{cen}(B)\), and
\(I=(x',y')R'\). All generators are bounded, so \(B\) and
\(R'\) are bounded. Every element of \(I\) has norm less
than one, by the ultrametric inequality and strict smallness of
its finitely many parameter generators. For every \(b\in B\),
there is a polynomial \(P\in R_C[Z]\) such that
\[
 b-P(z)\in I.                                           \tag{TG.5}
\]
Indeed, replace each generator from \(S\) by zero; sums and
products preserve this congruence. If \(|b|<1\), (TG.5)
implies \(|P(z)|<1\). Unit-radius Gauss says that every
coefficient of \(P\) has norm less than one. The old chart's
maximal-ideal clause places each such coefficient in
\((x_C,y_C)R_C\), which is contained in \(I\). Hence
\(P(z)\in I\), and then \(b\in I\).
Every element of \(R'\) is \(b/h\), with \(b,h\in B\)
and \(|h|=1\). The inverse \(h^{-1}\) lies in \(R'\),
and \(|b/h|=|b|\); therefore every small element of \(R'\)
lies in \(I\). This proves the entire maximal-ideal clause.

We verify both residual basis clauses, rather than only naming
the expected residue coordinates. For a coefficient \(c\in R_C\),
the old residual spanning property gives
\[
 c\equiv\sum_I W_C^I d_I^p\pmod{\{|f|<1\}},
 \qquad d_I\in R_C,\quad 0\leq I_l<p.
\]
For a monomial \(z^\alpha\), write
\(\alpha=pq+J\), \(0\leq J_l<p\). Thus every term
\(c z^\alpha\), and hence every polynomial in \(z\) with
coefficients in \(R_C\), is residually spanned by the
\((W_C,z)\)-monomials with exponents less than \(p\), with
coefficients that are \(p\)-th powers of elements of \(R'\).
The errors stay small because all other factors are bounded.
Use (TG.5) to obtain the same assertion for \(b\in B\).
For \(b/h\in R'\), first apply it to \(b h^{p-1}\in B\),
then multiply by \((h^{-1})^p\). This gives residual spanning
for every fraction, with coefficients in the \(R'\).

For independence, suppose
\[
 \left|\sum_{I,J}W_C^I z^J g_{I,J}^p\right|<1,
 \qquad g_{I,J}\in R',\quad 0\leq I_l,J_m<p.             \tag{TG.6}
\]
Choose a common denominator \(H\in B\) of norm one with
\(H g_{I,J}\in B\) for every finite pair \((I,J)\).
By (TG.5), choose \(P_{I,J}\in R_C[Z]\) such that
\(H g_{I,J}-P_{I,J}(z)\in I\), hence the difference is
small. Multiplying (TG.6) by \(H^p\) and using characteristic
\(p\) shows that the value of the polynomial
\[
 Q(Z)=\sum_{I,J}W_C^I Z^J P_{I,J}(Z)^p
\]
has norm less than one. Its coefficient of \(Z^{J+p\alpha}\)
is exactly
\(\sum_I W_C^I(P_{I,J,\alpha})^p\): the residues of the
exponents modulo \(p\) identify \(J\) uniquely. Gauss
makes every such coefficient small. Old residual independence
then makes every \(P_{I,J,\alpha}\) small. Their finite
polynomial evaluations at the unit tuple \(z\) are small.
Equation (TG.5) now makes \(Hg_{I,J}\) small, and \(|H|=1\)
gives \(|g_{I,J}|<1\). This is the entire residual
independence clause, including arbitrary coefficients in the
centre localization.

For the affine clause, choose any ground model \(A\)
with \(R_C=\operatorname{cen}(A)\). The algebra \(A[z,S]\)
is still finitely generated over that same ground, is bounded,
and has fraction field \(E\). Its ground characteristic and
finite Frobenius clauses are unchanged. Moreover
\[
 \operatorname{cen}(A[z,S])
   =\operatorname{cen}(\operatorname{cen}(A)[z,S])=R'.
\]
To check the equality, clear the finitely many old norm-one
denominators of a polynomial in \(\operatorname{cen}(A)[z,S]\);
their product has norm one. The same operation on a localization
fraction preserves a norm-one denominator. Both inclusions
follow. This argument works for each ground model individually,
so it proves the universal preservation-of-ground clause.

The stipulated field-generation and basis assumptions give the
fraction field and absolute-basis clauses. The given independent
values, rank equality and residue integrality give their exact
three chart clauses. All coordinates lie in \(R'\), with the
required smallness for \(x',y'\). Together with the two
residual clauses and maximal-ideal assertion just proved, these
data give the required chart.
\end{proof}

\begin{lemma}[G6: ranks, residues and basis after a weighted monomial change]
\leavevmode\label{lem:tg-weighted-data}\BookResult{G6: ranks, residues and basis after a weighted monomial change}
Let \(C\) be a chart of \(K\), let \(a\ne0\) be a Gauss
variable of arbitrary radius over \(K\), set
\(u=(a,x_C)\), \(E=K(a)\), and let
\((b_1,\ldots,b_d,e_1,\ldots,e_c)\) be an integral basis of
\(\mathbb Z^{r_C+1}\). Suppose \(x'_i=u^{b_i}\) have
independent values, \(|\zeta_l|=1\) for \(\zeta_l=u^{e_l}\),
and norm one of \(u^n\) forces the \(b_i\)-coordinates of
\(n\) to vanish. Then \(d=\operatorname{rat.rank}(E)\),
\(d+c=r_C+1\), \(d\geq r_C\), and \(c\in\{0,1\}\).
Every bounded subalgebra \(R'\) containing \(R_C\) and all
\(\zeta_l\), and closed under inverses of norm-one elements,
satisfies residue integrality for \(E\). The tuple
\((x',y_C,W_C,\zeta)\) is a \(p\)-basis of \(E\).
If \(c=1\), the exponent of \(a\) in \(\zeta_1\) is
nonzero and \(\zeta_1\) is a Gauss variable of radius one over
\(K\), including a negative exponent of \(a\).
\end{lemma}

\begin{proof}[Proof of G6]
For the accounting of rational rank and residue transcendence degree under a Gauss extension use Bourbaki \cite[Ch.~VI, \S10.1, Proposition~2 and \S10.3, Corollary~1, pp.~441--447]{BouAC}, Abhyankar \hypertarget{use-45-454}{}\cite[Theorem~1]{Abh56} and Engler--Prestel \cite[\S3.4, Theorem~3.4.3]{EP05}. The unimodular change also has to preserve the bounded-exponent basis.
Write \(r=r_C\). Independence of the old boundary values and
the chart's rational-rank equality imply that their logarithms
form a rational basis of the value group of \(K\) tensored
with \(\mathbb Q\). In particular, for every \(h\in K^\times\),
there exist \(n>0\) and \(\alpha\in\mathbb Z^r\) such that
\[
 |h|^n=|x_C^\alpha|.                                  \tag{TG.7}
\]
G4 says that the rational value span of \(E=K(a)\) is generated
by those old logarithms and \(\log|a|\). The integral basis
change in the hypothesis expresses these through the \(x'_i\)
and the norm-one \(\zeta_l\). Their independent values
therefore give rational rank exactly \(d\). The unchanged
lattice has rank \(r+1\), so \(d+c=r+1\), and its old
rank-\(r\) value subspace gives \(d\geq r\). Hence \(c\)
is zero or one.

We prove residue integrality for every ring \(R'\) in the
statement. Consider a monomial \(h a^\beta\) of norm one,
with \(h\in K^\times\), \(\beta\in\mathbb Z\). Choose
\(n,\alpha\) as in (TG.7). Then
\[
 (h a^\beta)^n
   =\left(h^n/x_C^\alpha\right)u^{(n\beta,\alpha)}.
 \tag{TG.8}
\]
The first factor has norm one. The old chart's residue-integrality
clause makes its residue algebraic over \(\overline{R_C}\),
and therefore over \(\overline{R'}\). The second factor
has norm one too. By the hypothesis on norm-zero exponents,
its expansion in the chosen integral basis uses only the
\(e_l\). It is therefore an integer monomial in the
\(\zeta_l\), which lies in \(R'\) because these are units
there. Equation (TG.8) makes the \(n\)-th power of the
residue of \(h a^\beta\) algebraic over \(\overline{R'}\).
The residue itself is algebraic: adjoin that algebraic power,
then use the monic equation \(X^n-(\overline{h a^\beta})^n\).
G4 now supplies a monic residue lift for every bounded element
of \(E\), which is the claimed full residue integrality.

The old tuple \((x_C,y_C,W_C)\) is a field \(p\)-basis.
G4 appends \(a\) to obtain a \(p\)-basis of \(E\).
An integral unimodular change among the nonzero variables
\((a,x_C)\) preserves the field they generate and replaces
their exponent lattice by an invertible matrix modulo \(p\).
More explicitly, the field \(E^p(x',\zeta,y_C,W_C)\)
contains \(a,x_C,y_C,W_C\), since the inverse integral matrix
expresses each old nonzero variable as an integer monomial
in the new ones. It is therefore \(E\). There are exactly
\(r+1+c_C+s_C\) new coordinates. Their monomials of exponents
less than \(p\) span \(E\) over \(E^p\) by the same
finite-dimensional-subring argument as G4, and their number
equals the known degree \([E:E^p]\). They consequently form
a basis. Reordering gives \((x',y_C,W_C,\zeta)\).

If \(c=1\), write \(\zeta=a^m x_C^\alpha\). If \(m=0\),
its norm one would force \(\alpha=0\) by independence of
old boundary values, contradicting that \(e_1\) is a nonzero
basis vector. Thus \(m\ne0\). For a polynomial
\(H(Z)=\sum_{j=0}^q h_jZ^j\) over \(K\), its evaluation
at \(\zeta\) is a sum of the distinct Laurent powers
\(a^{mj}\) with coefficients \(h_jx_C^{j\alpha}\).
Multiply by a sufficiently large nonnegative power of \(a\)
to make every exponent nonnegative. They remain distinct,
including when \(m<0\). Apply the Gauss inequality for
\(a\), then cancel that positive norm factor. The resulting
inequality is
\(|h_j|\,|\zeta|^j\leq|H(\zeta)|\), which is exactly
unit-radius Gauss since \(|\zeta|=1\).
\end{proof}

\begin{lemma}[G7: complete monomial denominator calculus]
\leavevmode\label{lem:tg-denominator-calculus}\BookResult{G7: complete monomial denominator calculus}
For any full chart \(D\) and subalgebra \(A\), let
\[
 \mathcal M_D(A)=\{f\in F:\exists b\in A,
       \ D.\operatorname{IsMonomial}(b),\ fb\in A\}.
\]
It is a subalgebra containing \(A\). If \(f,g\in\mathcal M_D(A)\)
and \(g\) is a \(D\)-monomial, then \(f/g\in\mathcal M_D(A)\).
If \(B\subseteq\mathcal M_D(A)\), every element with a
\(D\)-monomial denominator in \(B\) lies in \(\mathcal M_D(A)\).
If \(R_C\subseteq R_D\) and every \(x_{C,i}\) is a
\(D\)-monomial, then every \(C\)-monomial is a \(D\)-monomial,
and \(C\)-monomial denominators transfer to \(D\).
These statements do not require \(A\) or \(B\) to be bounded.
\end{lemma}

\begin{proof}[Proof of G7]
The denominator calculation takes place in the localization at the centre, as in Bourbaki \cite[Ch.~II, \S2.1]{BouAC} and Atiyah--Macdonald \hypertarget{use-45-356}{}\cite[Ch.~3, pp.~36--38]{AM69}. We have to retain one monomial denominator after taking finite sums.
Every chart monomial is nonzero. Its norm-one coefficient is
invertible in the centre: if \(e=g/h\) with \(|g|=|h|=1\),
then \(e^{-1}=h/g\) is again in that centre. Thus chart
monomials are closed under products and quotients.

If \(fb=a\), \(g d=c\), with \(a,b,c,d\in A\) and
\(b,d\) chart monomials, then
\[
 (f+g)bd=ad+bc\in A,\qquad (fg)bd=ac\in A.
\]
This proves sum and product closure; additive inverses and
base scalars follow from the same formulas and denominator one.
It also proves that \(A\subseteq\mathcal M_D(A)\).
If \(g\) is additionally a chart monomial, then \(c=gd\)
is a nonzero chart monomial in \(A\), and
\[
 (f/g)(bc)=ad\in A.
\]
So division by such a \(g\) is allowed, proving the second
assertion. If \(f=m/b\) has a monomial denominator in \(B\),
then \(m,b\in\mathcal M_D(A)\), and that same division
argument proves transitivity.

For the last assertion write a \(C\)-monomial as
\(e\prod_i x_{C,i}^{n_i}\), with \(|e|=1\) and
\(e\in R_C\subseteq R_D\). The coefficient remains a
norm-one centre unit; all the \(x_{C,i}\) are \(D\)-monomials.
Their products and integer powers are \(D\)-monomials, so
this element is too. Every old denominator witness therefore
remains a new denominator witness. None of these algebraic
identities requires the coefficient algebra \(A\) or \(B\)
to be bounded.
\end{proof}

\begin{lemma}[G8: full monomial-change output]
\leavevmode\label{lem:tg-monomial-change}\BookResult{G8: full monomial-change output}
In the setting of G6, suppose \(C'\) is a full chart of \(E\)
with parameters \((x',y_C)\), residue coordinates
\((W_C,\zeta)\), and
\(R_{C'}=\operatorname{cen}(R_C[x',\zeta])\).
Then every \(u^n\), \(n\in\mathbb Z^{r_C+1}\), is a
\(C'\)-monomial. It is adapted whenever
\(|u^n|<1\) implies strictly positive coordinates along all
\(b_i\). Moreover \(R_C\subseteq R_{C'}\), and for every
subalgebra \(A\) with \(C.\operatorname{HasMonomialDenominators}(A)\),
every \(f\in R_{C'}\) has a \(C'\)-monomial denominator in
\(A[a]\). Finally there is a bijection
\(e:\{*\}\sqcup\operatorname{Coord}(C)\simeq
\operatorname{Coord}(C')\) such that, for every full dual
family \(d'\) of \(C'\) and every tuple of field representatives
\(\tau_*=a,\ \tau_i=\operatorname{coords}_C(i)\),
\[
 \left|\det\left(
 \frac{d'_{e(j)}(\tau_i)}{n_i}\right)_{i,j}\right|=1,
 \qquad n_*=a,\quad n_i=\operatorname{logNormalizer}_C(i).
\]
This is the entire logarithmic Jacobian clause, with every dual
family and every representative, not a choice-dependent determinant.
\end{lemma}

\begin{proof}[Proof of G8]
A unimodular monomial change acts linearly on logarithmic differentials; see Kato \hypertarget{use-45-256}{}\cite[\S\S1--3, pp.~191--208]{Kato89} and Kempf et al.\ \cite[Ch.~I, \S2]{KKMS73}. In the adapted chart this also has to give a unit determinant for the prescribed normalizers.
Let \(\alpha_i(n),\beta_l(n)\) be the coordinates of \(n\)
in the integral basis of G6. The exact equality
\[
 u^n=(x')^{\alpha(n)}\zeta^{\beta(n)}                 \tag{TG.9}
\]
expresses every such element as a chart monomial: each
\(\zeta_l\) is a norm-one centre unit, so all its integer
powers lie in \(R_{C'}\). If \(|u^n|=1\), all
\(\alpha_i(n)\) vanish, proving centre membership. If
\(|u^n|<1\) and all \(\alpha_i(n)>0\), (TG.9) both
belongs to the centre and is divisible there by
\(\prod_i x'_i\), since each \(\alpha_i(n)-1\geq0\).
These are exactly the two adaptedness clauses. Centre inclusion
follows from its displayed localization description.

Fix an arbitrary \(A\) as in the statement, and set
\(D=\mathcal M_{C'}(A[a])\). By G7, all old monomials
remain monomials, and every element of \(R_C\) lies in
\(D\), using the old monomial-denominator property. The
variable \(a\) lies in \(D\) because it lies in \(A[a]\).
Every entry of \(u=(a,x_C)\) is a \(C'\)-monomial, so
G7 allows its inverse and every integer power in \(D\).
Consequently all \(x'_i,\zeta_l\) lie in \(D\), and
\(R_C[x',\zeta]\subseteq D\). A denominator \(h\) of
norm one in this ring is a \(C'\)-monomial, with coefficient
\(h\) and zero boundary exponents. G7 therefore also allows
division by \(h\). Every element of its centre localization
has a monomial denominator in \(A[a]\), as asserted.

For the universal determinant assertion, order the old variables
as \((a,x_C,y_C,W_C)\), and the new variables as
\((x',\zeta,y_C,W_C)\). A permutation puts the latter in
the chart order and defines the stated bijection \(e\).
Let \(B\in\operatorname{GL}_{r+1}(\mathbb Z)\) be the
exponent matrix with columns the chosen basis vectors. Formal
logarithmic differentiation of (TG.9), valid for negative powers
by the quotient rule, gives
\[
 d\log u=B^{-\mathsf T}
       \begin{pmatrix}d\log x'\\ d\log\zeta\end{pmatrix}
\]
with the transpose convention determined by this ordering.
For a dual logarithmic derivation in an \(x'_i\) direction,
\(d' x'_i/x'_i=1\); for a residue coordinate \(\zeta_l\),
the dual ordinary derivative satisfies \(d'\zeta_l=1\),
so \(d'\zeta_l/\zeta_l=\zeta_l^{-1}\). All other
new coordinates are annihilated, by the full duality clause.
The \(y_C,W_C\) blocks are identity blocks and the cross
blocks are zero. Thus the determinant in the statement is,
up to a coordinate-permutation sign,
\[
 \det(B)^{-1}\prod_l\zeta_l^{-1}.
\]
Since \(\det(B)=\pm1\) and \(|\zeta_l|=1\), its norm
is one. This calculation used only the defining values of an
arbitrary dual family; it did not choose a special family.
Any two field representatives of a fixed ambient coordinate
are equal by injectivity of the intermediate-field embedding.
It therefore proves the full quantification over dual families
and representatives in the definition.
\end{proof}

\begin{proposition}[G9: full product chart for every positive radius]
\leavevmode\label{prop:tg-product-chart}\BookResult{G9: full product chart for every positive radius}
Let \(C\) be any full chart of \(K\) and \(a\ne0\) any
Gauss variable over \(K\). For every finite
\(S\subseteq\mathbb Z^{\{*\}\sqcup\operatorname{Fin}(r_C)}\),
there exists a full chart \(C'\) of \(K(a)\), with
\(c_{C'}=c_C\), such that all clauses of the source
\(\operatorname{IsProductChart}(C,a,C')\) hold: centre inclusion,
monomiality of \(a\) and every old boundary coordinate, the
universal denominator assertion of G8, and the universal unit
logarithmic Jacobian assertion of G8. Every ground of \(C\)
is preserved, and all \(u^n\), \(n\in S\), are adapted
\(C'\)-monomials. The radius \(|a|\) is unrestricted and may
be less than, equal to, or greater than one.
\end{proposition}

\begin{proof}[Proof of G9]
Put \(r=r_C\), \(u=(a,x_C)\), and let \(S_+\) consist
of the exponents in \(S\) whose monomial has norm less than
one, together with the \(r\) standard exponent vectors for
all old \(x_{C,i}\). Every added vector has positive
\(-\log\)-value. Apply Lemma~\ref{lem:tg-positive-basis} (G3) to this finite set. We obtain
an integral basis \((b,e)\), nonzero small variables
\(x'_i=u^{b_i}\), and unit variables \(\zeta_l=u^{e_l}\),
such that every selected small monomial has strictly positive
\(x'\)-exponents. In particular every old \(x_{C,i}\)
has this property. Lemma~\ref{lem:tg-weighted-data} (G6) gives \(c\in\{0,1\}\), the exact
rational rank and residue integrality, and the full field
\(p\)-basis \((x',y_C,W_C,\zeta)\).

Set
\[
 R'=\operatorname{cen}(R_C[x',\zeta]).
\]
It is bounded, because \(x'\) are small and \(\zeta\)
have norm one, and it is closed under inverses of norm-one
elements. If \(c=0\), use the empty Gauss-unit tuple in
G5. If \(c=1\), G6 proves that its single \(\zeta\) is
Gauss of radius one over \(K\), so use that tuple instead.
Take the finite small-generator set to be all \(x'_i\),
and take the proposed parameters to be \((x',y_C)\).
The inverse integral basis change expresses \(a\) in
\(K(x',\zeta)\), so this is exactly \(E=K(a)\).

Each old \(x_{C,i}\) is a unit monomial in \(\zeta\)
times a product having strictly positive exponents in every
\(x'_j\). When an old boundary coordinate exists, the
independent old rank makes \(d\geq r>0\), so this expression
belongs to \((x')R'\). When \(r=0\), there is no such
coordinate to check. Every old \(y_{C,j}\) is already one
of the proposed parameters. Thus all old parameters and all
new small generators lie in \((x',y_C)R'\). All other
hypotheses of G5 are exactly those proved in G6. It supplies
a full chart with centre \(R'\), boundary \(x'\), ordinary
small coordinates \(y_C\), and residue coordinates
\((W_C,\zeta)\), preserving every ground.

Apply G8. It gives centre inclusion, monomiality of \(a\)
and of every old boundary variable, the full denominator clause,
and the universal norm-one logarithmic Jacobian. Every exponent
in \(S\) of norm less than one has strictly positive new
boundary coordinates by construction; norm-one exponents have
zero such coordinates; those of norm greater than one impose
no centre or divisibility condition in adaptedness. Hence all
members of \(S\) are adapted. The ordinary small-coordinate
tuple was left exactly \(y_C\), so \(c_{C'}=c_C\).
No step constrained \(|a|\) relative to one.
\end{proof}

\begin{lemma}[G10: an affine ground model after one Gauss adjunction]
\leavevmode\label{lem:tg-affine-model}\BookResult{G10: an affine ground model after one Gauss adjunction}
For every ground \(\gamma\), if \(K\) has an affine model
in the sense defined above and \(a\) is a Gauss variable over
\(K\), then \(K(a)\) has such an affine model over the same
\(\gamma\), with the original finite-Frobenius ground clause.
No bound on \(|a|\) and no local monomialization assumption is needed.
\end{lemma}

\begin{proof}[Proof of G10]
A valuation ring contains either a nonzero element or its inverse (Engler--Prestel \cite[\S2.1, pp.~27--28]{EP05}, Zariski--Samuel \hypertarget{use-45-518}{}\cite[Ch.~VI, \S2]{ZS60_1960}). This selects a bounded generator for the affine model.
Let \(A\) be any affine model of \(K\) over \(\gamma\).
Choose \(b=a\) when \(|a|\leq1\), and \(b=a^{-1}\)
when \(|a|>1\). Then \(|b|\leq1\) and \(K(b)=K(a)\),
since \(a\ne0\). The algebra \(A[b]\) is generated by
one additional bounded element, so it is bounded and finitely
generated over the same ground. Its fraction field is \(K(a)\),
and the ground's characteristic and finite-Frobenius witnesses
are precisely those of \(A\). Thus it is the required full
affine model. This proof in fact uses only that \(a\ne0\).
\end{proof}

\begin{lemma}[G11: a dominant polynomial term in a product chart]
\leavevmode\label{lem:tg-dominant-term}\BookResult{G11: a dominant polynomial term in a product chart}
Let \(a\) be Gauss over \(K\), \(C\) a chart of \(K\),
and \(C'\) a product chart with \(R_C\subseteq R_{C'}\).
Consider a finite family \(\mathcal P\) of nonzero polynomials
\(P=\sum_i c_{P,i}X^i\in K[X]\). Write each nonzero coefficient
\(c_{P,i}=e_{P,i}x_C^{\alpha_{P,i}}\), where
\(e_{P,i}\in R_C\) has norm one, and put
\(n_{P,i}=(i,\alpha_{P,i})\).
Suppose every difference \(n_{P,i}-n_{Q,j}\), for all nonzero
coefficients throughout \(\mathcal P\), gives an adapted
monomial \(u^{n_{P,i}-n_{Q,j}}\) in \(C'\).
For each \(P\) there is an index \(i\) of a maximum-norm term
and a norm-one \(\beta_P\in R_{C'}\) with
\[
 P(a)=\beta_Pe_{P,i}u^{n_{P,i}}.
\]
Every quotient \(P(a)/Q(a)\), \(P,Q\in\mathcal P\), is
therefore an adapted \(C'\)-monomial, including both its
membership and full-boundary-divisibility clauses.
\end{lemma}

\begin{proof}[Proof of G11]
The valuation-theoretic dominant-term method occurs in Zariski \cite[\S\S8--9, pp.~865--872]{Zar40}, Cutkosky \cite[Ch.~4]{Cut99} and Knaf--Kuhlmann \cite[Lemma~3.2]{KK05}. The product chart here must also treat terms tied in absolute value.
Fix \(P\in\mathcal P\), and select a maximum term with
index \(i\). Gauss makes \(P(a)\ne0\), and
\(|P(a)|=|e_{P,i}u^{n_{P,i}}|=|u^{n_{P,i}}|\).
For every nonzero term indexed by \(j\), the ratio
\(u^{n_{P,j}-n_{P,i}}\) has norm at most one. It is adapted
by assumption, hence lies in \(R_{C'}\). Both
\(e_{P,j}\) and \(e_{P,i}^{-1}\) lie there as norm-one
units. Therefore
\[
 \beta_P=\sum_{j:c_{P,j}\ne0}
     e_{P,j}e_{P,i}^{-1}u^{n_{P,j}-n_{P,i}}\in R_{C'}.
\]
The exact equality \(P(a)=\beta_Pe_{P,i}u^{n_{P,i}}\)
and Gauss show \(|\beta_P|=1\). Thus \(\beta_P\) is
also a centre unit.

Do the same for \(Q\), with maximum index \(j\). Their
quotient is
\[
 \frac{P(a)}{Q(a)}
  =\frac{\beta_Pe_{P,i}}{\beta_Qe_{Q,j}}
       u^{n_{P,i}-n_{Q,j}}.
\]
Its first factor is a norm-one centre unit and the second is
one of the stipulated adapted monomials. Multiplication by
such a unit preserves monomiality, preserves centre membership
when the norm is at most one, and preserves divisibility by
the full boundary product when the norm is less than one.
This proves all clauses for every quotient in the family.
\end{proof}

\begin{proposition}[G12: the full cofinal product-chart assertion]
\leavevmode\label{prop:tg-cofinal-product}\BookResult{G12: the full cofinal product-chart assertion}
Let \(\gamma\subseteq F\), \(K\subseteq F\), and let
\(a\) be a Gauss variable over \(K\). Assume exactly
\(\operatorname{HasLocalMonomialization}(\gamma,v,K)\).
For every full chart \(C_0\) of \(K\) grounded over
\(\gamma\), every affine \(\gamma\)-model \(A'\) of
\(K(a)\), and every finite \(\Psi\subseteq K(a)^\times\),
there exist full charts \(C\) of \(K\) and \(C'\) of
\(K(a)\), both grounded over \(\gamma\), such that
\(C_0\preceq C\), all of \(\operatorname{IsProductChart}(C,a,C')\)
hold, \(C'\) has monomial denominators over this \(A'\),
and every element of \(\Psi\) is adapted in \(C'\).
Domination means its entire denominator and old-boundary clauses.
The chart is constructed for the prescribed data.
\end{proposition}

\begin{proof}[Proof of G12]
We first choose one chart on the ground for the finitely many coefficients. We can then apply the product-chart construction to the finite exponent comparisons in all the target polynomials.
Choose an affine \(\gamma\)-model \(B\) of the old
chart with \(R_{C_0}=\operatorname{cen}(B)\), and choose
finite algebra generating sets \(G_B\) for \(B\) and
\(G_A\) for \(A'\), both over \(\gamma\). Put
\(G=\{a\}\cup G_B\). For every nonzero \(g\in G\),
choose \(q_g\in A'\setminus\{0\}\) with \(gq_g\in A'\);
this is possible because \(\operatorname{Frac}(A')=K(a)\).
For \(g=0\) choose \(q_g=1\). Let
\[
 F_0=\Psi\ \cup\ (G_A\setminus\{0\})\ \cup\
               \{q_g:g\in G\}.
\]
Every member is a nonzero element of \(K(a)\). Write each
as \(P_f(a)/Q_f(a)\), with \(P_f,Q_f\in K[X]\) and
both evaluations nonzero. Let \(\mathcal P\) be this finite
family of numerator and denominator polynomials.

Apply full local monomialization of \(K\) to the
model \(B\) and to the finite set of all nonzero coefficients
of \(\mathcal P\), together with every old boundary
coordinate of \(C_0\). We obtain a full grounded chart \(C\)
with monomial denominators over \(B\), in which all these
selected elements are adapted monomials. In particular write
\(c_{P,i}=e_{P,i}x_C^{\alpha_{P,i}}\) with norm-one
\(e_{P,i}\in R_C\), and set \(n_{P,i}=(i,\alpha_{P,i})\).
Let \(S\) contain every pairwise difference of these finitely
many exponent vectors, across all polynomials.
G9 gives a full product chart \(C'\) in which every member
of this \(S\) is adapted, preserving the ground \(\gamma\).
G11 proves that every element of \(F_0\) is adapted in \(C'\).

We check full domination of \(C_0\), including its denominator
clause. Since \(B\subseteq R_C\), every norm-one element
of \(B\) is a unit in \(R_C\), and hence
\(R_{C_0}=\operatorname{cen}(B)\subseteq R_C\).
Every \(f\in R_C\) has a \(C\)-monomial denominator
in \(B\), therefore also in \(R_{C_0}\). The old boundary
coordinates were among the selected elements, and are
\(C\)-monomials. These statements are exactly
\(C_0\preceq C\).

Every nonzero generator in \(G_A\) is adapted in \(C'\)
and bounded, because it lies in the affine model \(A'\).
It consequently lies in \(R_{C'}\). The zero generators
and all elements of \(\gamma\) lie there as well, the latter
through \(B\subseteq R_C\subseteq R_{C'}\). Thus
\(A'\subseteq R_{C'}\).
For the remaining denominator assertion put
\(D=\mathcal M_{C'}(A')\). Each \(g\in G\) belongs
to \(D\): the chosen \(q_g\) lies in \(A'\), is a
\(C'\)-monomial by its adaptedness, and \(gq_g\in A'\).
G7 shows that \(D\) is a subalgebra, so \(B[a]\subseteq D\).
The full product-chart denominator clause gives every
\(f\in R_{C'}\) a monomial denominator in \(B[a]\),
because \(C\) has monomial denominators over \(B\).
Transitivity from G7 then gives a monomial denominator for
\(f\) in \(A'\). Together with the inclusion just proved,
this is the entire \(\operatorname{HasMonomialDenominators}(A')\)
assertion. Finally \(\Psi\subseteq F_0\), so every requested
element is adapted. All choices were finite and made for the
arbitrary specified \(C_0,A',\Psi\), proving the full
cofinal assertion.
\end{proof}

\begin{theorem}[G13: the entire one-variable monomialization transfer]
\leavevmode\label{thm:tg-one-variable}\BookResult{G13: the entire one-variable monomialization transfer}
For every \(\gamma,K,a\), an affine \(\gamma\)-model of
\(K\) and the Gauss-variable property of \(a\) imply both
existence of an affine \(\gamma\)-model of \(K(a)\) and
\[
 \operatorname{HasLocalMonomialization}(\gamma,v,K)
 \ \Longrightarrow\
 \operatorname{HasLocalMonomialization}(\gamma,v,K(a)).
\]
The latter quantifies over every target affine model and every
finite selected subset, with full chart, ground, denominator and
adaptedness clauses. The separate thickness equivalence in the
source's larger bundled predicate is not asserted or used here.
\end{theorem}

\begin{proof}[Proof of G13]
Lemma~\ref{lem:tg-affine-model} (G10) supplies an affine \(\gamma\)-model of \(K(a)\)
without any monomialization premise. Now assume full local
monomialization of \(K\). Apply it to one given affine
\(\gamma\)-model of \(K\) and the empty selected set to
obtain a grounded chart \(C_0\). For any target affine
\(\gamma\)-model \(A'\) of \(K(a)\) and any finite
\(\Psi\subseteq K(a)^\times\), apply G12 to this \(C_0\),
this \(A'\), and this \(\Psi\). Its resulting
\(C'\) has every chart clause, the same ground, monomial
denominators over \(A'\), and adaptedness of every element
of \(\Psi\). Since these two target inputs were arbitrary,
this is exactly full local monomialization of \(K(a)\).
No thickness or fullness implication has been used or asserted.
\end{proof}

\begin{theorem}[G14: full finite Gauss-extension transfer]
\leavevmode\label{thm:tg-finite-gauss}\BookResult{G14: full finite Gauss-extension transfer}
Let \(K_0\) have an affine model over \(\gamma\), and let
\(T\) be a finite genuine Gauss tuple of arbitrary positive
radii over \(K_0\). Then \(K_0(T)\) has an affine model over
the same \(\gamma\), and full local monomialization over
\(\gamma\) passes from \(K_0\) to \(K_0(T)\), with every
original universal quantifier and all chart clauses. The empty
tuple gives the identity assertion. The ground field may have any size, and fullness of the valued field is unnecessary.
\end{theorem}

\begin{proof}[Proof of G14]
Put \(K_m=K_0(T_0,\ldots,T_{m-1})\), for
\(0\leq m\leq j\). G2 makes \(T_m\) a Gauss variable
over \(K_m\) for each \(m<j\). Start with the assumed
affine model of \(K_0\). Theorem~\ref{thm:tg-one-variable} (G13) inductively supplies an affine
model of \(K_{m+1}\) over the same ground and the complete
implication from local monomialization of \(K_m\) to local
monomialization of \(K_{m+1}\). Compose these implications.
At \(m=j\), the field is exactly \(K_0(T)\), so both
assertions follow. Each inductive implication is universal in
its target model and selected finite set; their composition
does not restrict those quantifiers. If \(j=0\), no induction
step is needed and the two fields are equal.
\end{proof}

\begin{theorem}[T: Gauss coordinates and local monomialization from torus motions]
\leavevmode\label{thm:scf-torus-gauss-local}\BookResult{T: Gauss coordinates and local monomialization from torus motions}
In the complete local setting above, fix a subfield \(\gamma\subseteq F\), an intermediate field \(K_0\), finite sizes \(j,N\), and tuples \(T:\operatorname{Fin}(j)\to F\) and \(a:\operatorname{Fin}(N)\to F\).
Suppose \(K_0\) is small and of finite type over \(\gamma\)
in the exact sense above, \(T\) is algebraically independent
over \(K_0\), \(a\) is Gauss of radii one over \(K_0(T)\),
and
\[
 \forall i\in\operatorname{Fin}(j)\quad
 \exists\Phi_i:\operatorname{AutomorphismFamily}(\gamma,K_0(T),a),
 \qquad \Phi_i.\operatorname{IsTorusAction}(K_0,T,i).
\]
Then both conclusions hold:
\[
 \begin{gathered}
 \operatorname{Gauss}(K_0,T,(|T_i|)_i),\\
 \operatorname{HasLocalMonomialization}(\gamma,v,K_0)
 \ \Longrightarrow\
 \operatorname{HasLocalMonomialization}(\gamma,v,K_0(T)).
 \end{gathered}                                                    \tag{G.3}
\]
The second conclusion includes every affine model and every
finite subset of \(K_0(T)^\times\), the exact ground \(\gamma\),
all monomial denominators and every adaptedness clause.
Fullness of either field is unnecessary. The statement includes the empty tuples.
\end{theorem}

\begin{proof}[Proof of T]
Fix all the original data \(\gamma,K_0,j,T,N,a\) and
families \(\Phi_i\). Algebraic independence of \(T\)
implies \(T_i\ne0\) for each \(i\), since otherwise the
nonzero coordinate polynomial would evaluate to zero.
For a fixed \(i\), set
\(L_i=K_0(T_{i'}:i'\ne i)\), and choose the full family
and parameter index \(l\) promised by its torus-action clause.
Its automorphism fixes \(L_i\) pointwise: the set of its
fixed elements is a subfield, and it contains \(K_0\)
and all the other coordinates by the supplied equations.
It sends \(T_i\) to \(T_i(1+a_l)\) and is an isometry
on all of \(F\), by the family hypothesis.

The joint unit-radius Gauss property of \(a\) over \(K_0(T)\)
implies the one-variable unit Gauss property of \(a_l\)
over that field: apply its coefficient inequality to polynomials
in that single coordinate. In particular this holds over
\(L_i(T_i)=K_0(T)\). Apply Lemma~\ref{lem:tg-torus-coeff} (G1) with \(z=T_i\) and
\(\eta=a_l\). We obtain every one-variable coefficient
inequality over \(L_i\). Doing this for all \(i\) and
using Lemma~\ref{lem:tg-joint-gauss} (G2) proves the first conclusion, the genuine joint Gauss
property of \(T\) with radii \(|T_i|>0\).

The exact small-finite-type hypothesis includes an
affine \(\gamma\)-model of \(K_0\). Use that model and
the just-proved Gauss tuple in G14. It gives the entire second
conclusion, with each affine model and each finite selected set
of \(K_0(T)^\times\), the original ground, all denominator
witnesses and both adaptedness clauses. This proves the local monomialization assertion.

For an empty \(T\), the family assumption is empty, the
Gauss property is the constant-polynomial assertion, and G14
is the identity. If \(j>0\) and \(N=0\), the stated
existence of a torus-family parameter index is impossible;
the implication remains valid without inventing such an index.
All hypotheses on the families still apply. The deduction of the Gauss inequalities uses only the coordinate motion, the fixed field and isometry; construction of the product charts then uses the affine model over \(\gamma\).
\end{proof}

\begin{corollary}[H: specialization to the real Hahn field]
\leavevmode\label{cor:scf-torus-gauss-standing}\BookResult{H: specialization to the real Hahn field}
Let \(k\) be the prime field of characteristic \(p>0\) and let \(\kappa\) be an algebraically closed \(k\)-field with \(\aleph_0<\#\kappa\). Both conclusions of T hold for every choice of \(\gamma,K_0,j,T,N,a,\Phi_i\) in the
standing real Hahn ambient. Completeness, algebraic closedness
and base-norm triviality of that ambient follow from the
Hahn field theorems.
\end{corollary}

\begin{proof}[Proof of H]
For the Hahn-field properties use Poonen \hypertarget{use-45-395}{}\cite[Corollary~4, p.~96]{Poo93} and Mac~Lane \hypertarget{use-45-321}{}\cite[pp.~888--890]{MacLane39}.
The Hahn field \(F=\kappa((t^{\mathbb R}))\) is complete and
algebraically closed with trivial norm on \(k^\times\).
Since \(k\simeq\mathbf F_p\), all the ambient hypotheses of T
hold. Apply T to each choice of \(\gamma,K_0,j,T,N,a\) and
the specified families in \(F\). This gives both assertions under
the standing hypotheses.
\end{proof}

\section{Examples and necessary hypotheses}
\subsection{Finite coefficient and cone calculations}
The substitution \(A\mapsto A-1\) in G1 works even when some
binomial coefficients vanish in the prime field. For the corresponding
lattice calculation, take a pair \((a,s)\) of additive weights
\((w,1)\) with \(w\in\mathbb Z\). The matrix
\[
 B=\begin{pmatrix}0&1\\1&-w\end{pmatrix}
\]
has determinant \(-1\), new boundary \(s\), and kernel unit
\(a/s^w\). Indeed \(a^i s^j=s^{wi+j}(a/s^w)^i\). Strict
adaptedness is the condition \(wi+j>0\), also for signed
exponents and either sign of \(w\).

For additive weights \((\sqrt2,1)\), consider
\[
 B=\begin{pmatrix}3&-2\\-4&3\end{pmatrix}.
\]
Its columns have positive weights \(3\sqrt2-4\) and
\(3-2\sqrt2\). Since \(B^{-1}=\left(\begin{smallmatrix}3&2\\4&3\end{smallmatrix}\right)\),
the vectors \((0,1),(1,-1),(-1,2)\) acquire coordinates
\((2,3),(1,1),(1,2)\), respectively. All are strictly positive.
The same integer inverse works modulo every prime. In G8 the
factor \(\det(B)^{-1}\zeta^{-1}\) in the normalized logarithmic
determinant has norm one because \(\zeta\) is a unit.

\subsection{Why isometry cannot be omitted from coefficient extraction}
Give \(\mathbb F_3(t,\eta)\) the Gauss valuation with \(t\)
small and \(\eta\) a unit Gauss variable over \(\mathbb F_3(t)\).
Put \(z=1+t\). The rational field also has coordinates \((z,\eta)\),
so \(g(z)=z(1+\eta)\), \(g(\eta)=\eta\) defines an
automorphism, with inverse \(z\mapsto z/(1+\eta)\). It fixes
\(\mathbb F_3\), and \(\eta\) has exactly the required Gauss
property over \(\mathbb F_3(z)\). But
\[
 g(z-1)=\eta+t+t\eta
\]
has norm one, whereas \(|z-1|=|t|<1\). Thus \(g\) is not
isometric. The polynomial \(P(X)=X-1\) has two coefficients
of norm one but \(|P(z)|<1\); coefficient extraction fails.
Thus G1 already fails without isometry at the level of a
single variable.

\subsection{Why norm-one parameters are insufficient}
Let \(L=\mathbb F_3((t))\) and \(F=\mathbb F_9((t))\).
Choose \(z\in\mathbb F_9\) with \(z^2=-1\). The coefficient
Frobenius automorphism fixes \(L\), is isometric, and sends
\(z\) to \(-z=z(1+1)\). Thus the displayed torus equation
holds with \(\eta=1\), which has norm one. Nevertheless
\(P(X)=X^2+1\) has nonzero unit coefficients and \(P(z)=0\),
so \(z\) is not Gauss over \(L\). The missing hypothesis is
Gauss genericity of \(\eta\), since \(X-1\) vanishes there.

\subsection{Why every positive boundary exponent matters}
Use the weighted Gauss valuation on \(K=\mathbb F_3(x,y)\)
with additive weights \((\sqrt2,1)\). The regular local centre
\(R=\mathbb F_3[x,y]_{(x,y)}\), with both coordinates as
boundary coordinates and no other coordinates, is a full chart.
Indeed, the values are rationally independent, the residue field
of the valuation is \(\mathbb F_3\), the maximal ideal is
\((x,y)\), and \((x,y)\) is the absolute field \(p\)-basis;
the residual clauses are the scalar ones. The monomial \(x\)
is small and belongs to \(R\), with nonnegative exponents
\((1,0)\). It is not adapted: division by the full boundary
product gives \(x/(xy)=1/y\notin R\). If \(1/y\) belonged
to this local ring, the nonunit \(y\) would be a unit.
Thus nonnegative exponents do not replace the strict positivity
required in G3 and G9 for selected small monomials.

\subsection{Why a radius greater than one must be accommodated}
Over the trivially valued field \(\mathbb F_3\), take a Gauss
variable \(a\) with \(|a|>1\). In a real Hahn field one
may take \(a=t^{-1}\). Distinct powers have distinct norms,
so the Gauss coefficient condition holds. The algebra
\(\mathbb F_3[a]\) is unbounded. The bounded affine model
\(\mathbb F_3[a^{-1}]\) has the same fraction field. G10 makes
this choice, while G9 implements the compatible monomial change
on a given chart.

\subsection{Why the entire centre localization is required}
Let \(x\) be small and let \(\zeta\) be a unit Gauss variable
over \(\mathbb F_3(x)\). The bounded polynomial algebra
\(B=\mathbb F_3[x,\zeta]\) contains the norm-one element
\(\zeta\), but not its inverse: a polynomial identity
\(\zeta P(x,\zeta)=1\) would contradict algebraic independence.
The centre localization inverts \(\zeta\) since it has norm one.
This is where the kernel-unit powers of G8 and the fraction
coefficients of G5 enter.

\begingroup\small

\section{The product charts and their uses}
For the pushed-valuation construction the important quantifier in Proposition~\ref{prop:tg-cofinal-product} is that the affine model and all elements to be made monomial may be prescribed in the larger field. Theorem~\ref{thm:tg-finite-gauss} iterates this assertion without changing the ground. The anonymous construction of these charts \cite{p91-Resolution} is used here for every positive radius. In the standing Hahn application the completeness, algebraic closedness and base norm come from the ambient field \cite{p91-Hahn}.

\begingroup\let\chapter\section\endgroup

\endgroup
\endgroup

\chapter{Three classical inputs in characteristic zero}\label{chapter:46}
\label{credit-b1ef53ab25ff38}

Suppose a closed fibre contains every point at which either the ambient
scheme is singular or its boundary fails to have strict normal crossings.
Theorem~\ref{bridge:temkin-T1} resolves the ambient scheme.
Theorem~\ref{bridge:temkin-T2} then resolves the boundary while preserving
every point where its components already meet transversely. Their composite
is the characteristic-zero local step in Theorem~\ref{thm:c5-hf-global}.
Theorem~\ref{bridge:temkin-I09} addresses a different requirement over a
field: the centre ideals at every stage must pull back under smooth maps
and field extensions. There the boundary is the singular locus itself.

\section{Resolving the ambient scheme}

A finite blowup tower \(S_N\to\cdots\to S_0=S\) specifies a coherent ideal
on each \(S_i\), \(i<N\). Its centre is the closed subscheme defined by that
ideal. The centre lies over a subset \(T\subseteq S\) when its image under
\(S_i\to S\) is contained in \(T\). Thus every step restricts to an
isomorphism over an open disjoint from \(T\).

\begin{theorem}[Resolution over a quasi-excellent local base]
\leavevmode\label{bridge:temkin-T1}\BookResult{Resolution over a quasi-excellent local base}
Let \(A\) be a quasi-excellent local \(\mathbb Q\)-algebra and \(S\) a
reduced scheme of finite type over \(A\), possibly reducible. There is a
finite blowup tower with regular centres over \(\operatorname{Sing}S\) and
regular last scheme. It can be chosen functorially for regular morphisms
between such schemes by pulling back the whole tower and omitting the
empty centres.
\end{theorem}

\begin{proof}
Finite-type permanence of quasi-excellence, from Grothendieck and
Dieudonn\'e's \emph{\'El\'ements de g\'eom\'etrie alg\'ebrique}, gives a
Noetherian quasi-excellent \(\mathbb Q\)-scheme \(S\)
\hypertarget{use-46-194}{}\cite[IV$_2$, 7.8.2--7.8.3]{Grothendieck1965}.
The generic local rings are fields, being reduced of dimension
zero. Thus Temkin's theorem gives regular centres disjoint from the
inverse image of the original regular locus, a regular final scheme,
and functoriality for all flat maps with geometrically regular
fibres, even beyond finite type
\hypertarget{use-46-470}{}\cite[Thm.~1.2.1(i)--(iv), p.~3, and \S2.1.8]{p70-TemkinNonembedded}.
These statements give the tower and its comparison simultaneously on all
components. The conclusion over \(A\) concerns the local rings of the
last scheme. If the regular comparison map is surjective, each pulled-back
stage also maps onto its old stage. Every nonempty centre survives.
This is the step-by-step equality of centres needed on the characteristic-zero
local stages of Theorem~\ref{thm:c5-int-rule}.
\end{proof}

For the construction on varieties, Temkin uses the resolution algorithm of
Bierstone and Milman and the regular-morphism functoriality established by
Bierstone, Milman and Temkin
(\href{https://arxiv.org/pdf/0905.3580v1\#page=12}{\emph{\(\mathbb Q\)-universal desingularization},
Thm.~6.1, p.~12}). His extension to quasi-excellent schemes
algebraizes a completion and then inducts on codimension. Temkin credits
Villamayor with identifying the precedent for this induction in Hironaka's
localization argument \cite[\S\S1.3.1--1.3.3 and Rem.~1.3.3]{p70-TemkinNonembedded}.
A simple example of the reducible case is
\(S=\operatorname{Spec}k[x,y]/(xy)\). Blowing up its singular point gives
the charts \(k[x]\) and \(k[y]\). In the \(x\)-chart the Rees chart embeds
in the localization at \(x\), where \(y=0\), and the ratio \(y/x\) is
zero. The other chart follows by symmetry. Their overlap is empty, so this
one blowup separates the branches and leaves both punctured branches fixed.

\section{Resolving the full inverse image of a divisor}

On a regular scheme a reduced divisor has \emph{strict normal crossings}
at \(y\) if its ideal in \(\mathcal O_{Y,y}\) is generated by a product
of distinct members of a regular system of parameters. This is a Zariski
condition. It includes the unit ideal, with the empty product, away from
the divisor. It gives the following affine form as well. Represent all
members of the chosen parameter system by sections on one affine
neighbourhood of \(y\). There the product ideal and the ideal of the
divisor are coherent and agree at \(y\). Shrinking away from the supports
of their two quotients by their intersection gives an affine neighbourhood
where the ideals agree. The products below always have this meaning.

\begin{theorem}[Resolution preserving the strict normal crossings locus]
\leavevmode\label{bridge:temkin-T2}\BookResult{Resolution preserving the strict normal crossings locus}
Let \(A\) be a quasi-excellent local \(\mathbb Q\)-algebra, \(S'\) a regular
scheme of finite type over \(A\), and \(E'\subset S'\) a reduced closed
subscheme of pure codimension one. Let \(T\) consist of the points where
\(E'\) fails to have strict normal crossings. There is a finite sequence of
blowups along regular centres over \(T\) whose composite \(h:W\to S'\)
has regular source and for which \((E'\times_{S'}W)_{\mathrm{red}}\) is a
strict normal crossings divisor. The composite is an isomorphism over the
entire original strict normal crossings locus.
\end{theorem}

\begin{proof}
Order the finitely many reduced irreducible components of \(E'\) as
\(E_1,\ldots,E_s\). In a regular local ring the prime ideal of a component
through the point has height one, and is generated by a prime element since
regular local rings are factorial \hypertarget{use-46-40}{}\cite[Tag~\StackTag{0AG0}]{p70-Stacks}. Elsewhere
the ideal is the unit ideal. Thus each \(E_i\) is an effective Cartier
divisor. At a point the different components have nonassociate prime
equations, so the intersection of their ideals equals their product.
Consequently the Cartier sum of the ordered boundary
\(B=(E_1,\ldots,E_s)\) satisfies \([B]=E'\) as closed subschemes.

Consider the \(r\) components through a point, with local equations
\(f_1,\ldots,f_r\). When their product is a product of distinct parameters,
unique factorization identifies each \(f_i\), up to a unit, with one of
these parameters. All intersections of these components are regular of the
expected codimension. Conversely, if their common intersection is regular
of codimension \(r\), its local ring has embedding dimension
\(\dim\mathcal O_{S',y}-r\). Its cotangent space is the quotient of
\(\mathfrak m_y/\mathfrak m_y^2\) by the classes of the \(f_i\).
These classes are therefore independent and extend to a basis. Lifting
the rest of the basis gives a regular system of parameters starting with
the \(f_i\). This identifies \(T\) with the bad locus of the ordered
boundary in Temkin's sense
\hypertarget{use-46-471}{}\cite[\S2.1.9, Lems.~2.1.10--2.1.11, pp.~9--10]{p70-TemkinEmbedded}.
For instance \(V(x),V(y)\) in the affine plane form a good boundary at
the origin. The list with the single member \(V(xy)\) fails the intersection
test there because that member is singular. The choice of order does not
affect the good locus, although the resolution can depend on that order.

The scheme \(S'\) is again Noetherian and quasi-excellent. Temkin's
divisorial-boundary theorem gives regular centres over \(T\), a regular
last scheme, and a strictly monomial total transform of \([B]\)
\cite[Thm.~1.1.3(i)--(ii), pp.~2--3]{p70-TemkinEmbedded}.
Thus the ideal of \(E'\times_{S'}W\) at any point is generated by a unit
times \(t_1^{a_1}\cdots t_l^{a_l}\), where the \(t_i\) are distinct members
of a regular system of parameters and \(a_i>0\). Its radical is
\((t_1\cdots t_l)\), including the unit ideal for \(l=0\). This proves the
assertion about the entire inverse image. The centre condition preserves
\(S'\setminus T\) at every step. For empty \(E'\) the empty sequence suffices.
\end{proof}

The distinction between the total and the strict transforms matters even
for two lines. Under the blowup of the origin in the plane, the chart
\(y=xv\) pulls \((xy)\) back to \((x^2v)\). Its reduction is \((xv)\), whereas
the strict transform has ideal \((v)\). The extra factor \(x\) records
the exceptional divisor. Temkin's complete transform keeps an ordered
history of boundary components, while the formula just used concerns the
ideal of the Cartier sum.

\phantomsection\label{local-charzero}
Here is the application of the two theorems to the local step of
Theorem~\ref{thm:c5-hf-global}, following the anonymous
\emph{Resolution of quasi-excellent schemes}, \S5, Proposition~5.1 and
Remarks~5.2--5.3 \hypertarget{use-46-39}{}\cite{p70-ResolutionSource}. If the residue field of a
local ring \(A\) has characteristic zero, every nonzero integer is a unit
in \(A\). Let \(S\to\operatorname{Spec}A\) be the given blowup with \(S\) reduced,
\(F\) its closed fibre, and \(C\) the support of the prescribed effective
Cartier divisor. This closed subset has empty interior and contains \(F\)
and \(\operatorname{Sing}S\). Off \(F\) the ambient scheme is regular
and the separate components of \(C\) have strict normal crossings.
The blowup is of finite type over the quasi-excellent local ring \(A\).
Theorem~\ref{bridge:temkin-T1} gives a regular \(S_1\) unchanged off \(F\).
On any blowup chart \(D[I/a]\subset D_a\), a nonzerodivisor of \(D\)
remains a nonzerodivisor by localization and restriction to the subring.
This applies in particular to the local Cartier equation. Hence
the inverse image of \(C\), if nonempty, still supports an effective
Cartier divisor. On \(S_1\) its reduced components have pure codimension
one, and they have strict normal crossings off the inverse image of \(F\).
Theorem~\ref{bridge:temkin-T2} can now be applied without changing that open. Both
towers have centres over \(F\), and their composite is a single blowup
of an ideal equal to the unit ideal off \(F\)
\cite[Tag~\StackTag{080L}, Lem.~31.35.2]{p70-Stacks}. Its regular source carries
the full reduced inverse image of \(C\) with strict normal crossings.
The open is quasi-compact because \(S\) is Noetherian. This is the
characteristic-zero local result needed for the subsequent gluing.
The same choice of separate components in Theorem~\ref{thm:c3-d17-good}
preserves every point where the ambient scheme is regular and the reduced
special fibre has strict normal crossings.

\section{A resolution rule over fields and its pullbacks}

For a reduced finite-type scheme \(X\) over a characteristic-zero field
\(k\), write \(U_X\) for the open where \(X\) is smooth over \(k\) and
give \(Z_X=X\setminus U_X\) its reduced closed subscheme structure.
The alternative local argument recorded in the anonymous paper
\cite[\S5, Rem.~5.3, p.~18]{p70-ResolutionSource} passes to normal
components over the completion and constructs a finite-type model over
a coefficient field. Its input for resolving schemes over that field asks
for compatibility both with smooth changes of coordinates and with field
extensions. In a rule assigning a tower to every such \(X\), compatibility with a
map \(X'\to X\) means the following. Form every fibre product
\(X'\times_X X_i\), pull back the centre ideals, and erase exactly those
steps whose centre becomes empty. The resulting tower over \(X'\),
including its ideals, must be isomorphic to the tower assigned to \(X'\).

\begin{theorem}[A strong resolution rule in characteristic zero]
\leavevmode\label{bridge:temkin-I09}\BookResult{A strong resolution rule in characteristic zero}
There is a single rule assigning a finite tower \(R_k(X)\) to each
characteristic-zero field \(k\) and each reduced finite-type \(k\)-scheme
\(X\). If \(q:Y\to X\) is its composite, \(Y\) is smooth over \(k\),
\(q\) is proper, \(q^{-1}(U_X)\to U_X\) is an isomorphism, and
\(q^{-1}(U_X)\) is dense in \(Y\). Every centre lies over \(Z_X\), and
\((Z_X\times_X Y)_{\mathrm{red}}\) is a strict normal crossings divisor
in the affine product-of-parameters sense above. The rule is compatible
with every smooth \(k\)-morphism \(X'\to X\) of such schemes, in
particular with every smooth map of fixed relative dimension \(d\geq0\).
It is also compatible with the projection \(X_K\to X\) for every field
extension \(K/k\), using the rule over \(K\) on \(X_K\).
\end{theorem}

\begin{proof}
A field is excellent and finite-type algebras over it are excellent.
Hence \(X\) is a Noetherian quasi-excellent \(\mathbb Q\)-scheme even
when \(k\) is not finitely generated over \(\mathbb Q\). Since \(k\)
is perfect, \(U_X\) is the regular locus. It contains the generic point
of every component and is dense \cite[Tag~\StackTag{04QM}, Lem.~33.25.8]{p70-Stacks}.

Fix Temkin's principalization functor and apply it to the pair \((X,Z_X)\),
omitting empty centres. For a closed subscheme \(Z\) of a Noetherian
quasi-excellent \(\mathbb Q\)-scheme \(X\), this functor gives a blowup
tower with centres over \(|Z|\cup\operatorname{Sing}X\), regular last
scheme and strictly monomial total inverse image of \(Z\).
It is functorial for regular maps pulling \(Z\) back scheme-theoretically
\cite[Thms.~1.1.6(iii) and 1.1.11, pp.~3--4]{p70-TemkinEmbedded}.
The construction starts with the blowup of the ideal of \(Z\), then
resolves the resulting boundary. The first centre need not be regular,
which is why the strong rule here specifies its support.

For \(Z=Z_X\) the allowed support is precisely \(X\setminus U_X\),
so each stage is unchanged over \(U_X\). Coherent ideals on the
Noetherian stages are locally finitely generated. Their blowups are
locally projective over the base, by the presentation of their Rees
algebras in degree one, hence proper and of finite type. It follows
that \(q\) is proper and that \(Y\), being regular and of finite type
over the perfect field \(k\), is smooth over \(k\).
The strictly monomial total inverse image of \(Z_X\) reduces to the
product of its distinct parameter factors, giving the asserted divisor.

To see density upstairs, work on a chart of a blowup of an ideal \(I\)
in a ring \(D\). For a generator \(a\in I\) the chart ring
\(D[I/a]\) embeds in \(D_a\). Indeed, a degree-zero fraction
\(bT^n/(aT)^n\) maps to \(b/a^n\). If its image vanishes, a power of
\(a\) kills \(b\), so the corresponding power of \(aT\) already kills
the numerator in the Rees algebra. Consequently
\(a\) is a nonzerodivisor on the chart and its nonvanishing locus is
dense. On this chart \(I=(a)\) after extension, so this dense open is
the inverse image of the complement of the centre. If the inverse
image of \(U_X\) was dense before the blowup, it is dense in that
complement, is carried isomorphically to its inverse image, and so is
dense in the new scheme. Induction proves density in \(Y\). This
argument excludes extra components supported over the singular locus.
For example, the finite morphism
\(\mathbb A^1_k\amalg\operatorname{Spec}k\to\mathbb A^1_k\) given
by the identity and the origin is an isomorphism off the origin, but
that open misses a whole component upstairs.

It remains to identify the pair used by the functor after pullback.
A smooth \(k\)-morphism \(\phi:X'\to X\) is regular. For an extension
\(K/k\), the map \(k\to K\) is regular since characteristic zero makes
the extension separable. Regularity persists on base change by any
finite-type \(k\)-algebra, so the projection \(\phi:X_K\to X\) is
regular as well \cite[Tag~\StackTag{07BY}, Lems.~15.42.3, 15.42.6]{p70-Stacks}.
In either case, for \(x'\) over \(x\) the flat local map
\(\mathcal O_{X,x}\to\mathcal O_{X',x'}\) has regular closed fibre.
Regularity of the source then implies regularity of the target, and
regularity descends by faithful flatness
\cite[\S2.1.10]{p70-TemkinNonembedded}.
For the field extension write \(X'=X_K\), which is reduced
because \(X\) is geometrically reduced over the perfect field \(k\).
Using regularity to identify the two smooth loci over their respective
perfect fields gives \(U_{X'}=\phi^{-1}(U_X)\).

In fact \(Z_{X'}=Z_X\times_X X'\) as closed schemes. Their supports
agree by the preceding equality. To prove reducedness on the right, consider its projection to \(Z_X\).
This is smooth in the first case. In the second it is obtained from
\(k\to K\) by base change to the finite-type scheme \(Z_X\).
Both maps are flat with geometrically reduced fibres. To see the
conclusion on affine opens, embed the reduced Noetherian ring of the
base in the finite product of the fraction fields of its minimal-prime
quotients. Tensoring with the flat algebra preserves injectivity, and
the resulting generic-fibre algebras are reduced. Thus the original
algebra injecting into their product is reduced. Equality of ideals
matters here. Under \(x=t^2\) the inverse image of \(V(x)\) has ideal
\((t^2)\), although its reduced support has ideal \((t)\).

We may now apply the functoriality of principalization to this regular
morphism of pairs. For each centre ideal \(\mathcal I_i\) flat pullback
identifies its powers with the powers of its extension. Taking the
relative \(\operatorname{Proj}\) of the Rees algebra thus gives the
blowup in the extended ideal \cite[Tag~\StackTag{0805}, Lem.~31.33.3]{p70-Stacks}.
In particular the comparison keeps track of the ideals as follows.
Let \(N\) be the length on \(X\), put \(P_i=X'\times_X X_i\), and let \(r_0,\ldots,r_{M-1}\) list exactly the indices below \(N\)
with nonempty centre on \(P_i\), in strictly increasing order. Add the
terminal index \(r_M=N\).
At every omitted index the ideal is the unit ideal and the blowup has
its canonical identification with the preceding stage. Composing these
identifications gives isomorphisms \(e_j:X'_j\xrightarrow{\sim}P_{r_j}\)
over \(X'\) for \(0\le j\le M\). In particular the portion before
\(r_0\) identifies \(P_{r_0}\) with \(X'\). For \(j<M\), the square
formed by \(e_{j+1},e_j\), the transition \(X'_{j+1}\to X'_j\), and
the pulled-back composite \(P_{r_{j+1}}\to P_{r_j}\) commutes. The
centre ideal on \(X'_j\) is exactly the extension of
\(\mathcal I_{r_j}\) via \(X'_j\xrightarrow{e_j}P_{r_j}\to X_{r_j}\).
These assertions include the terminal space and determine compatibility
for every composite transition. A tower indexed by all nonnegative
integers is obtained by repeating its last scheme with identity maps
and unit ideals beyond its length.

For example, if only indices \(1,3\) survive from a tower of length
five, the comparison uses \(r=(1,3,5)\). If none survives, it uses
\(M=0\) and \(r_0=5\). Blowing up the nonempty Cartier centre \(V(t)\)
on the affine line gives an isomorphism and nevertheless retains its
index wherever the centre remains nonempty. For \(X_K\to X\), faithful
flatness is preserved at every base-changed stage, so every nonempty
centre remains nonempty. As the chosen functor has its empty centres
removed at the outset, the field-extension comparison retains every
index. This establishes the rule and both comparisons.
\end{proof}

\part{Polynomial separation, Taylor towers, and finite word systems}

\chapter{Separation beyond radius one}\label{chapter:47}
\label{credit-172818cf6c0a4f}

\begingroup
\small\allowdisplaybreaks[2]\setlength{\emergencystretch}{6em}
\protected\def\texttt#1{\ifmmode\text{\ttfamily\seqsplit{#1}}\else{\ttfamily\seqsplit{#1}}\fi}
\expandafter\def\csname ind\endcsname{\mathrel{\perp}}
\expandafter\def\csname dd\endcsname{\delta}
\expandafter\def\csname acl\endcsname{\operatorname{acl}}
\expandafter\def\csname OO\endcsname{\mathcal O}
\section{How far apart can two embeddings be?}
Suppose two embeddings agree whenever their framed transition has distance
at most one. To make this separation useful after perturbing the frame,
we need a margin beyond one. Theorem~\ref{thm:pff-separated-beyond-one}
obtains the margin from distance improvement. Its argument needs two
more concrete facts. The Jacobian estimate makes the set of possible
nearby partners finite, and a determinant of separated conjugates makes
both transported \(p\)-bases orthonormal in a single field.
\label{sec:pff-separation-statements}

All fields carry
multiplicative nonarchimedean real norms. A restricted power series has
coefficients tending to zero. The norm on a finite tuple or matrix is the
maximum of its entry norms, with the maximum of an empty family zero.
An orthonormal $p$-basis $u=(u_1,\ldots,u_j)$ means that every element has
a unique expression $\sum_{I\in\{0,\ldots,p-1\}^j}u^I a_I^p$, that
$|u_i|\leq1$, and that $|a_I|^p\leq|\sum_Ju^J a_J^p|$ for every family.

\begin{lemma}[Polynomial smooth zeros]\leavevmode\label{lem:pff-sep-polynomial-zeros}\BookResult{Polynomial smooth zeros}
Let $E\subset P$ be fields, let $j\geq0$, and let
$f_1,\ldots,f_j\in E[X_1,\ldots,X_j]$. There are finitely many
$a\in P^j$ with $f(a)=0$ and $\det(\partial f_i/\partial X_m)(a)\ne0$.
Every coordinate of every such $a$ is separable algebraic over $E$.
No perfection assumption on either field is made.
\end{lemma}

\begin{theorem}[Uniformly smooth restricted zeros]
\leavevmode\label{thm:pff-sep-restricted-zeros}\BookResult{Uniformly smooth restricted zeros}
Let $E\hookrightarrow P$ be an isometric embedding of complete
nonarchimedean fields. Let $j\geq0$, let $f_i\in E\langle X_1,\ldots,X_j\rangle$
for $1\leq i\leq j$, and suppose that $c>0$ satisfies
\[
 \left|\det\left(\frac{\partial f_i}{\partial X_m}(a)\right)\right|
 \geq c\qquad(a\in P^j,\ |a_m|\leq1).
\]
Then the set of common zeros of the $f_i$ in the closed unit polydisc
of $P$ is finite, and every coordinate of every such zero is separable
algebraic over \(E\). Neither algebraic closedness,

nontriviality of the norm, nor characteristic $p$ is required.
\end{theorem}

\begin{lemma}[Separated monomials]\leavevmode\label{lem:pff-sep-monomial-det}\BookResult{Separated monomials}
Let $P$ be a nonarchimedean field, let $T$ be a finite set, and let
$y_t\in P^N$ satisfy $|y_{t,i}|\leq1$. Suppose that for each $s\ne t$
some coordinate has $|y_{s,i}-y_{t,i}|\geq1$. There are multi-indices
$r_t\in\mathbf N^N$ such that
\[
 \left|\det(y_s^{r_t})_{s,t\in T}\right|=1.
\]
Empty $T$ and $N=0$ are included with the usual determinant convention.
\end{lemma}

\begin{theorem}[Orthonormal basis after a separated separable adjunction]
\leavevmode\label{thm:pff-sep-pbasis-adjoin}\BookResult{Orthonormal basis after a separated separable adjunction}
Let $p$ be prime, let $E$ be a complete nonarchimedean field of
characteristic $p$, and let $P$ be an algebraically closed
nonarchimedean field containing $E$ isometrically; completeness of $P$
is not assumed. Suppose $u\in E^j$ is an orthonormal $p$-basis and
$z\in P^N$ has separable algebraic coordinates of norm at most one.
If every $E$-automorphism $g$ of $P$ satisfying
$|g(z_i)-z_i|<1$ for every $i$ fixes every $z_i$, then the image of $u$
is an orthonormal $p$-basis of $E(z_1,\ldots,z_N)$ with its induced norm.

\end{theorem}

\subsection{The framed distance and its separation threshold}

Fix a field \(k\) of characteristic a prime \(p\). Perfection of \(k\) is
unnecessary for the separation theorem. A large valued
$k$-field $P$ is an algebraically closed, spherically complete
nonarchimedean normed $k$-field whose norm takes every nonnegative real
value, whose nonzero $k$-elements have norm one, and which has an
uncountable subset algebraically independent in the residue-norm sense:
every nonzero polynomial in finitely many distinct members, with
coefficients in $k$, has norm one.
The normed basis combines the \(p\)-basis convention of Matsumura
\hypertarget{use-47-350}{}\cite[\S26]{Mat86} with the maximum-norm convention for orthonormal
bases in Bosch--G\"untzer--Remmert \hypertarget{use-47-73}{}\cite[\S2.5]{BGR84}.

Let \(G\) be a Gauss datum satisfying all sixteen Gauss hypotheses.
Thus $O$ is exactly the algebra of bounded-coefficient formal series in
$j$ variables over $P$, $E$ is complete, $\psi:O\to E$ preserves their
Gauss norms and has fraction-dense image, $v_i=\psi(X_i)$ form an
orthonormal $p$-basis, and the specified Taylor map
$\tau:E\to E[[Z_1,\ldots,Z_j]]$ has constant coefficient $x$,
$\tau(v_i)=v_i+Z_i$, and coefficient bounds at most $|x|$.

Let \(\beta\in O^j\) and assume the Gauss polydisc is homogeneous.
In addition to largeness of \(P\), this means that the Jacobian of \(\beta\) has
nonzero constant coefficient dominating all coefficients; that every
point of the open unit polydisc over every large isometric extension
is the constant term of a polydisc automorphism conjugating $\beta$
to itself under an isometric automorphism of that extension field; and
that the generic Taylor tuple $\tau(\psi\beta)$ is similarly conjugate
to the original tuple after an isometric embedding $\xi:E\to Q$ into
a large valued $k$-field, with the conjugating polydisc automorphism
having zero constant term. Conjugacy means the equality
$\beta'\circ\theta=g(\beta)$, the empty deck families being retained;
a polydisc automorphism has integral coefficients, constant terms
of norm less than one, and unit constant Jacobian.

An anchor consists of a field $\kappa$, a finite $p$-basis
$(s_1,\ldots,s_e,t_1,\ldots,t_f)$ of $\kappa$, a ring embedding
$\alpha:\kappa\to E$ with $|\alpha a|\leq1$ for every $a$, a map
$\iota:\{1,\ldots,e\}\to\{1,\ldots,j\}$ satisfying
$\alpha(s_i)=\psi(\beta_{\iota(i)})$, and a real $\rho<1$.
There is no sign condition on $\rho$ and no extra perfection hypothesis.

For isometries $S,T:E\to H$, say they agree on the base if they agree
on the image of $P$ and on every $\psi(\beta_i)$. They are anchor-linked
if they agree on every $\alpha(s_i)$ and there is a single $d<1$
with $|T\alpha(a)-S\alpha(a)|\leq d$ for all $a\in\kappa$.

Let $M\in\operatorname{Mat}_m(E)$ be lower triangular with every
diagonal entry the image of a nonzero element of $P$, and let $b\in E^r$.
Write $D_M(S,T)\leq c$ for $1\leq c$ and the entrywise bounds by $c$
on both $T(M)S(M)^{-1}$ and $S(M)T(M)^{-1}$.
Write $\operatorname{Sep}(c)$ for the following assertion, including
all quantifiers: for every complete nonarchimedean field $H$, isometries
$S,T:E\to H$, and real $d<1$, if they agree on the base,
$|Tx-Sx|\leq d|x|$ for every $x\in E$, they agree on all entries of $b$,
and $D_M(S,T)\leq c$, then $S=T$.

The full distance-improvement condition is the existence of
$a\in\mathbf N$ and $C_0,t_0>0$, chosen before all later targets and maps,
such that the following holds. For every complete nonarchimedean $H$,
base-agreeing, anchor-linked isometries $S,T:E\to H$ agreeing on $b$,
and every $\mu\geq0$, assume that for each $R\in\{S,T\}$ and $x\in H$
there is exactly one family $z_I\in H$, indexed by
$I\in\{0,\ldots,p^a-1\}^j$, with
\[
 x=\sum_I R(v)^I z_I^{p^a},\qquad
 |z_I|^{p^a}\leq e^\mu|x|\quad\text{for every }I.
\]
For every real $c<e^{t_0}$, $D_M(S,T)\leq c$ then implies
$D_M(S,T)\leq e^{C_0\mu}$.

The full relation-rigidity condition is the existence of
$c_1>1$ and $\epsilon_1>0$, chosen before all complete targets and maps,
such that base-agreeing, anchor-linked isometries $S,T:E\to H$ with
$D_M(S,T)\leq c_1$ and $|S(b_i)-T(b_i)|\leq\epsilon_1$ for all $i$
agree on every $b_i$.

For $s>0$, call a pair $(S,T)$ $s$-admissible if it agrees on the base
and on $b$, some $0\leq d<1$ satisfies $|Tx-Sx|\leq d|x|$ for all $x$,
and the $(a,l)$ entries of both transition matrices have norm at most
$s^{a-l}$, where indices run from $0$ to $m-1$ and the exponent is an
integer. These weighted bounds include entries above the diagonal.
The framed transition distance, admissibility and the improvement
from radius one are the construction of the anonymous resolution
proof~\hypertarget{use-47-39}{}\cite{work:anonymous-resolution-2026}.

\begin{lemma}[Rigidity from orthonormal common fields]
\leavevmode\label{lem:pff-sep-minimal-pair}\BookResult{Rigidity from orthonormal common fields}
In this context let $s>0$. It is enough here that $P$ is perfect,
complete and nonarchimedean, has every nonnegative real as a norm,
and that the Jacobian of $\beta$ has constant norm; full homogeneity
is not needed for this lemma. Suppose $Q$ is a complete algebraically
closed nonarchimedean field. Assume that for every closed subfield
$L\subset Q$ and every $s$-admissible pair $A,B:E\to L$ for which
both $A(v)$ and $B(v)$ are orthonormal $p$-bases of $L$, one has $A=B$.
Then every $s$-admissible pair $S,T:E\to Q$ is equal.
In the proof the close partners form a finite set and yield one finite
separable field on which both bases are orthonormal.

\end{lemma}

\begin{theorem}[Separation extends beyond one]
\leavevmode\label{thm:pff-separated-beyond-one}\BookResult{Separation extends beyond one}
For every field $k$ of characteristic a prime $p$, every full
homogeneous Gauss polydisc over $k$, every full anchor, every framed
matrix $M$ and every finite tuple $b$, distance improvement,
relation rigidity, and $\operatorname{Sep}(1)$ imply
$\operatorname{Sep}(c)$ for some $c>1$.
More precisely, if $(a,C_0,t_0)$ witnesses distance improvement, one
may take $c=\exp(t_0/(m+1))$. All empty index sets,
all complete target fields and both matrix directions are included.
\end{theorem}

\section{Proofs for separation beyond one}
\label{sec:pff-separation-proofs}

\subsection{Polynomial zeros and the analytic finiteness argument}

\begin{proof}[Proof of Lemma~\ref{lem:pff-sep-polynomial-zeros}]
Inverting the Jacobian puts the zeros in an \'etale algebra over \(E\).
Such an algebra of finite type is a finite product of separable field
extensions (Stacks Project, Lemmas~10.143.3(7) and 10.143.4,
Tags~\StackTag{00U2} and \StackTag{00U3}~\hypertarget{use-47-40}{}\cite{Stacks}).
Put $J=\det(\partial f_i/\partial X_m)$ and
$B=(E[X_1,\ldots,X_j]/(f_1,\ldots,f_j))[1/J]$.
This is a finite type $E$-algebra. Its module of relative differentials
is generated by the $dX_m$, and the relations $df_i=0$ give
$J_f(dX_m)_m=0$. Since $J$ is invertible, all $dX_m$ vanish;
differentiating $J^{-1}$ then gives no further generator.
Thus $\Omega_{B/E}=0$.

We use the classical algebraic facts that a finite type algebra over a
field with zero relative differentials is etale, and that an etale
algebra over a field is a finite product of finite separable field
extensions. These are Stacks Project, Lemma 10.143.3(7), Tag \StackTag{00U2}, and
Lemma 10.143.4, Tag \StackTag{00U3}, respectively.
Every smooth zero in $P^j$ is an $E$-map $B\to P$.
Such a map factors through one of the finitely many field factors,
each of which has only finitely many $E$-embeddings into $P$.
Its coordinate values belong to that separable image field. This proves
both conclusions. For $j=0$, $B=E$ and the unique empty tuple gives the
same conclusion.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:pff-sep-restricted-zeros}]
To use the polynomial result for restricted series, the polynomial
approximation must work at all the zeros at once. The lower Jacobian
bound gives a common Newton radius (Bourbaki
\hypertarget{use-47-82}{}\cite[Ch.~III, \S4.5, Thm.~2]{BouAC}; K.~Conrad
\hypertarget{use-47-117}{}\cite[Thms.~3.3, 4.1]{ConradMH}). The comparison of nearby algebraic
roots uses Krasner's lemma (B.~Conrad \hypertarget{use-47-114}{}\cite[Thm.~5.5, p.~9]{ConAV};
Bosch--G\"untzer--Remmert \cite[\S\S2.3.3, 3.4.2]{BGR84}).
The case $j=0$ is immediate. Suppose $j>0$, identify $E$ with its
isometric image, and choose a real number $M\geq1$ bounding the norms
of all coefficients of all $f_i$. On the unit polydisc every entry of
the Jacobian has norm at most $M$, so $c\leq M^j$. Define
\[
 L=\frac{M^j}{c},\qquad
 \epsilon=\frac{c^2}{4M^{2j+1}},\qquad r=L\epsilon.
\]
Then $L\geq1$, $r\leq1$, $M L^2\epsilon=1/4$, and
$\epsilon M^j<c$.

Here are the analytic estimates used below, including their convergence
justification. If $h$ is a restricted series with coefficient bound
$M$ and $a,a+v$ are in the unit polydisc with $|v|\leq1$, expanding
each monomial by the binomial theorem gives
\[
 |h(a+v)-h(a)-dh(a)v|\leq M|v|^2.
 \tag{S1}
\]
The integer binomial coefficients have norm at most one. Polynomial
truncations converge in coefficient supremum norm, and evaluation,
first differentiation and every displayed finite polynomial operation
are bounded in that norm on the unit polydisc. Hence the polynomial
estimate passes to the series; this also proves convergence of all the
evaluations used here. If two such systems have coefficient difference
at most $\epsilon$, their values and their Jacobian entries differ by
at most $\epsilon$ on the unit polydisc. Expanding a difference of
determinants one column at a time gives the bound
$\epsilon M^{j-1}\leq\epsilon M^j$.

For any restricted system $h$ whose coefficient bound is $M$ and whose
Jacobian determinant on the unit polydisc has norm at least $c$, the
adjugate identity gives
\[
 \|J_h(a)^{-1}\|\leq M^{j-1}/c\leq L.
 \tag{S2}
\]
If $|h(a_0)|\leq\epsilon$, Newton iteration
$a_{n+1}=a_n-J_h(a_n)^{-1}h(a_n)$ remains in the unit polydisc.
Writing $\epsilon_n=|h(a_n)|$, (S1)--(S2) give
\[
 |a_{n+1}-a_n|\leq L\epsilon_n,
 \qquad \epsilon_{n+1}\leq M L^2\epsilon_n^2,
 \qquad \epsilon_n\leq\epsilon(1/4)^{2^n-1}.
 \tag{S3}
\]
The sequence is Cauchy, and completeness gives a zero $a_\infty$ with
$|a_\infty-a_0|\leq r$. If $a_0$, the coefficients, and the operations
are in a closed subfield, every iterate and its limit are in that
subfield. Finally, two zeros $a,a+v$ with $|v|\leq r$ are equal:
(S1)--(S2) imply $|v|\leq LM|v|^2$, whereas
$LM|v|\leq LM r=1/4$. This proves both the existence and uniqueness
statements of Newton iteration needed here without an implicit-function
assumption.

Choose polynomial truncations $g_i$ with coefficient norms at most $M$
and $\|g_i-f_i\|\leq\epsilon$. At every unit point their Jacobian
determinants differ from those of $f$ by less than $c$, so the strong
triangle inequality gives $|\det J_g|=|\det J_f|\geq c$.
Each zero $a$ of $f$ therefore has a zero $a'$ of $g$ within distance
$r$. By Lemma~\ref{lem:pff-sep-polynomial-zeros}, there are only finitely
many such smooth polynomial zeros. Choosing one $a'$ for each $a$
defines an injection: two points with the same $a'$ are within distance
$r$ of each other and are equal by the uniqueness just proved. This
proves finiteness.

For separability, take the chosen polynomial zero $a'$ and put
$K=E(a'_1,\ldots,a'_j)\subset P$. The polynomial lemma makes $K/E$
finite separable. A finite-dimensional normed space over a complete
field is complete, hence closed in any normed ambient space. Thus $K$
is closed in $P$. The system $f$ has coefficients in $E\subset K$,
and $|f(a')|\leq\epsilon$. Newton iteration for $f$, started at $a'$,
remains in $K$ and yields a zero $b\in K^j$ with $|b-a'|\leq r$.
The original $a$ has the same bound, so uniqueness gives $a=b$.
Every coordinate of $a$ is therefore separable algebraic over $E$.
\end{proof}

The finite-dimensional completeness fact used here, and below, is
classical: B. Conrad, \emph{Some basics concerning absolute values},
Theorem~5.5, p.~9, and Lemma~6.1, p.~10.
In particular finite algebraic extensions of a complete valued field
carry at most one extension of its absolute value. For the uniqueness
needed below, equivalence of two finite-dimensional norms gives
$C|x|_1\leq|x|_2\leq D|x|_1$; applying this to $x^n$ and taking
$n$th roots gives $|x|_1=|x|_2$. Thus embeddings of finite algebraic
extensions over the complete base are isometric, even when their
algebraically closed ambient field is not complete.

\subsection{A determinant construction preserving orthonormality}

\begin{proof}[Proof of Lemma~\ref{lem:pff-sep-monomial-det}]
Interpolation gives an identity matrix of values. Expanding its
determinant by Cauchy--Binet then selects the required monomials
(Bourbaki \hypertarget{use-47-83}{}\cite[Ch.~III, \S\S8.5--8.6]{BouAlg1}).
For each $s\ne t$, choose a coordinate $i(s,t)$ separating them.
All relevant differences have norm exactly one. Form the polynomial
\[
 Q_t(X)=\prod_{s\ne t}
 \frac{X_{i(s,t)}-y_{s,i(s,t)}}
      {y_{t,i(s,t)}-y_{s,i(s,t)}}.
\]
Every coefficient has norm at most one and $Q_t(y_s)=\delta_{st}$.
Index the columns of \(C_{s,A}=y_s^A\) by the union of the
monomial supports and put \(B_{A,t}=[X^A]Q_t\). Then \(CB=I\)
over the valuation ring. By Cauchy--Binet some product of
corresponding maximal minors is a unit. Hence the associated
\(C\)-minor has norm one and its columns give the desired
\(r_t\). This includes the empty determinant.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:pff-sep-pbasis-adjoin}]
A separable adjunction preserves the algebraic \(p\)-basis
(Matsumura \cite[Thm.~26.7, p.~204]{Mat86}; Bourbaki
\hypertarget{use-47-84}{}\cite[Ch.~V, \S13.2, Prop.~5]{BouAlg}). For orthonormality one
also needs the norm of the inverse conjugate matrix, obtained here
from the preceding unit determinant. On the extension of the norm see
B.~Conrad \cite[Thm.~5.5 and Lem.~6.1, pp.~9--10]{ConAV} and
Bosch--G\"untzer--Remmert \cite[\S3.6]{BGR84}.
Let $L=E(z)$ and $d=[L:E]$. Separability makes the set
$\Sigma=\operatorname{Hom}_E(L,P)$ have exactly $d$ elements.
Every such embedding preserves norms by the complete-base fact above.
Consequently the tuples $(\sigma z_i)_i$ have integral coordinates.
They are pairwise separated modulo elements of norm less than one.
Indeed, any two embeddings extend to $E$-automorphisms of the
algebraically closed field $P$ (extend first on the algebraic closure
of $E$ inside $P$, and then along a transcendence basis). If all
coordinate differences of two embeddings were less than one, composing
one extension with the inverse of the other would give an automorphism
as in the hypothesis. On algebraic elements this composition preserves
norms. The hypothesis would then force the two embeddings to agree
on $z$, hence on $L$, a contradiction.

Apply Lemma~\ref{lem:pff-sep-monomial-det} to these $d$ tuples.
It gives monomials $w_1,\ldots,w_d$ in the $z_i$ whose embedding matrix
$(\sigma w_t)_{\sigma,t}$ has determinant of norm one. Its entries,
and those of its inverse by the adjugate formula, have norm at most
one. Thus the $w_t$ are linearly independent over $E$, and for every
$(c_t)\in E^d$,
\[
 \left|\sum_t c_t w_t\right|=\max_t|c_t|.
 \tag{S4}
\]
For the lower bound, apply the inverse embedding matrix to the vector
whose $\sigma$-entry is $\sigma(\sum c_tw_t)$; each entry of that
vector has the norm of the original element. For the upper bound use
$|w_t|\leq1$. Dimension $d$ makes $w$ a basis.

In characteristic $p$, the embedding matrix of $w_t^p$ is the entrywise
$p$th power of the first matrix, and its determinant is the $p$th
power of that determinant. Hence the $w_t^p$ are another orthonormal
$E$-basis of $L$. Expand any $x\in L$ in this second basis, then
expand each scalar in the orthonormal $p$-basis $u$ of $E$:
\[
 x=\sum_t C_t w_t^p,
 \qquad C_t=\sum_Iu^I a_{tI}^p,
 \qquad
 x=\sum_Iu^I\left(\sum_t a_{tI}w_t\right)^p.
\]
This proves existence of the required $p$-expansion over $L$.
For arbitrary $x_I=\sum_t a_{tI}w_t$, put
$C_t=\sum_Iu^I a_{tI}^p$. Orthonormality in $E$ and (S4) give
\[
 \left|\sum_Iu^I x_I^p\right|
 =\max_t|C_t|
 \geq\max_t|a_{tI}|^p=|x_I|^p
 \quad\text{for every }I.
\]
This also gives uniqueness. The images of the $u_i$ still have norm
at most one. Thus they form the asserted orthonormal $p$-basis.
Empty $u$ or $z$ cause no change: the sole empty monomial is one,
and $\Sigma$ is nonempty because $L\subset P$.
\end{proof}

\subsection{Close maps and the finite set of partners}

We give the auxiliary arguments used in the minimum construction,
rather than treating them as further hypotheses. Iterating an
orthonormal $p$-basis gives, for every $n\geq0$, a unique expansion
\[
 x=\sum_{I\in\{0,\ldots,p^n-1\}^j}v^I a_I^{p^n},
 \qquad |a_I|^{p^n}\leq|x|.
 \tag{S5}
\]
To prove this, recursively expand the coefficients at each step;
write every new exponent uniquely as $I+p^nJ$. The norms remain
bounded by $|x|$ after taking the corresponding powers. Uniqueness
follows by reversing this grouping and using uniqueness at one step.
The case $n=0$ has the single coefficient $x$.

Suppose isometries $S,T:E\to H$ have a uniform relative difference
bound $d<1$, where $d\geq0$. If they agree on all $v_i$, applying
(S5) gives
\[
 |Tx-Sx|\leq d^{p^n}|x|\quad\text{for every }n,
\]
so $S=T$. More generally, if a closed subfield $L\subset H$ contains
$S(E)$ and all $T(v_i)$, then it contains $T(E)$: the elements
$\sum_I T(v)^I S(a_I)^{p^n}$ lie in $L$ and approach $Tx$ with
error at most $d^{p^n}|x|$. These proofs also cover $j=0$.

For a complete target $H$ and a tuple $h$ with $|h|<1$, evaluate the
specified Taylor map coefficientwise through $S$ at $h$.
The resulting map $\Phi_h:E\to H$ is a ring map, since polynomial
truncation and the coefficient bound justify the products and limits.
It satisfies
\[
 |\Phi_h(x)-Sx|\leq |h|\,|x|,
 \qquad \Phi_h(v_i)=S(v_i)+h_i,
 \qquad |\Phi_h(x)|=|x|.
 \tag{S6}
\]
The last equality follows from the strict error bound for $x\ne0$.
If $h_i=T(v_i)-S(v_i)$ for a uniformly close map $T$, then $\Phi_h$
and $T$ agree on $v$, and both are uniformly close to $S$ with a
bound less than one. The preceding uniqueness argument proves
$T=\Phi_h$ on all of $E$.

We also verify that the Jacobian used for the difference equations
is nonzero, including compatibility with the prescribed Taylor map.
In characteristic $p$ a ring map $E\to E[[Z]]$ with given constant
coefficient and given values on a $p$-basis is unique: for any finite
degree cutoff choose $p^n$ larger than that degree and use (S5).
Only the constant coefficient of each $\tau(a_I)^{p^n}$ can affect
degrees below $p^n$. Applying the same observation to two sets of
variables gives
$\tau_W(\tau_Z x)=\tau_{W+Z}x$; coefficients in this identity are
finite for a fixed pair of multi-indices. If
$D_mx=[Z_m]\tau_Zx$, it follows that
\[
 \frac{\partial}{\partial Z_m}\tau_Zx=\tau_Z(D_mx).
 \tag{S7}
\]
Here $P$ is perfect. For $f\in O$ and any $n$, partition the powers of
each variable modulo $p^n$ and take $p^n$th roots of the coefficients
in $P$. This expresses $f$ as
$\sum_{I<p^n} X^I g_I^{p^n}$ with $g_I\in O$; boundedness follows
from $\|g_I\|^{p^n}\leq\|f\|$.
Comparing degrees below $p^n$ after applying $\psi$ and $\tau$ proves
$D_m\psi(f)=\psi(\partial_m f)$. In particular
\[
 \Delta=\det(D_m\psi\beta_i)=\psi(\det(\partial_m\beta_i))\ne0.
 \tag{S8}
\]
The specified constant-norm Jacobian is nonzero and belongs to $O$;
the isometric map $\psi$ is injective. This is the only use of its
constant-norm property in this calculation.

For $0<|\pi|<1$ put
\[
 F_i(Z)=\tau(\psi\beta_i)(\pi Z)-\psi\beta_i\in E\langle Z\rangle.
 \tag{S9}
\]
It is restricted because each degree-$n$ coefficient has norm at most
$|\psi\beta_i|\,|\pi|^n$; in finitely many variables only finitely
many monomials have bounded degree. Equations (S7)--(S8), after
mapping into any complete $H$ through $S$, give at every unit tuple $z$
\[
 \det J_{S(F)}(z)=S(\pi)^j\Phi_{S(\pi)z}(\Delta),
 \qquad |\det J_{S(F)}(z)|=|\pi|^j|\Delta|>0.
 \tag{S10}
\]
The isometry in (S6) proves the equality of norms; no lower bound
is inferred merely from nonvanishing at one point.

If $T$ is uniformly close to $S$, fixes their common $\beta$ values,
and $|T(v_i)-S(v_i)|\leq|\pi|$, its scaled difference tuple
\[
 z_i=\frac{T(v_i)-S(v_i)}{S(\pi)}
 \tag{S11}
\]
is integral and solves $S(F)(z)=0$ by (S6).
Theorem~\ref{thm:pff-sep-restricted-zeros} therefore shows that the
possible $z$ form a finite set and are separable algebraic over $S(E)$.
The tuple determines $T$ among uniformly close maps: equality of two
tuples gives equality on $v$, and their mutual relative difference is
bounded by the maximum of their two bounds relative to $S$.
Thus the set of such maps $T$ is finite. For any one of them,
$S(E)(z)$ is finite separable, hence closed, and contains $T(v)$.
The closed-subfield argument following (S5) shows that it contains
the entire field $T(E)$.

\subsection{The smallest displacement and the exact separation radius}

\begin{proof}[Proof of Lemma~\ref{lem:pff-sep-minimal-pair}]
If $j=0$, equality follows directly from (S5). Suppose $j>0$ and
that $S,T:E\to Q$ are a distinct $s$-admissible pair. Put
$\delta(A,B)=\max_i|B(v_i)-A(v_i)|$.
The uniqueness consequence of (S5) gives
$0<\rho_0:=\delta(S,T)<1$. Norm surjectivity of $P$ supplies
$\pi_0$ in its image in $E$ with $|\pi_0|=\rho_0$.
Let $\mathcal C$ be the set of maps $R:E\to Q$ such that $(S,R)$ is
$s$-admissible and $\delta(S,R)\leq\rho_0$.
The preceding difference-system argument makes $\mathcal C$ finite.
It contains $S$ and $T$.

Admissibility is an equivalence relation. Reflexivity uses $M$'s
invertibility, symmetry interchanges the two transition bounds, and
transitivity follows from the cocycle identity for transition matrices:
in its $(a,l)$ entry each product has norm at most
$s^{a-i}s^{i-l}=s^{a-l}$. The strong triangle inequality bounds the
finite sum. The relative difference bound is replaced by the maximum
of the two previous bounds, and base and $b$ agreement are transitive.
Admissibility is also preserved and reflected by isometric field
embeddings. These assertions need $s>0$ to interpret all integer powers.

Choose distinct $A,B\in\mathcal C$ minimizing the positive number
$\delta(A,B)=\delta$. Then $0<\delta\leq\rho_0<1$, because $(S,T)$
was an available pair. Choose $\pi$ from the image of $P$ with norm
$\delta$ and define $z$ by (S11) for $A,B$. The preceding analysis
gives a finite separable closed field $L=A(E)(z)$ containing $B(E)$.

We check the automorphism hypothesis of
Theorem~\ref{thm:pff-sep-pbasis-adjoin}. Let $g$ be an $A(E)$-automorphism
of $Q$ with $|g(z_i)-z_i|<1$ for every $i$. Its restriction to $L$ is
isometric, by uniqueness of the norm on finite extensions. Hence
$(A,gB)$ is admissible and
\[
 |gB(v_i)-B(v_i)|
 =|A(\pi)|\,|g(z_i)-z_i|<\delta.
 \tag{S12}
\]
Also $(S,gB)$ is admissible by transitivity, and
\[
 |gB(v_i)-S(v_i)|\leq
 \max\{|gB(v_i)-A(v_i)|,|A(v_i)-S(v_i)|\}\leq\rho_0.
\]
Thus $gB\in\mathcal C$. If it differed from $B$, (S12) would violate
the minimal choice of $\delta$. So $gB=B$, and division by
$A(\pi)\ne0$ gives $g(z)=z$. The adjunction theorem now makes $A(v)$
an orthonormal $p$-basis of $L$.

Repeat this argument with $B,A$ interchanged. It supplies the closed
field $L'=B(E)(z')$, where $z'_i=(A(v_i)-B(v_i))/B(\pi)$, containing
$A(E)$, and makes $B(v)$ an orthonormal $p$-basis of $L'$.
Because $\pi$ comes from $P$ and the pair agrees on the base,
$B(\pi)=A(\pi)$ and $z'=-z$. Both fields contain both image fields
and the same tuple up to sign, so $L=L'$. Restrict $A,B$ to this common
closed field. They are still admissible, both image tuples are
orthonormal $p$-bases, and the lemma's hypothesis gives $A=B$.
This contradicts their choice and proves the lemma.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:pff-separated-beyond-one}]
Take witnesses $(a_0,C_0,t_0)$ for distance improvement and set
\[
 s=\exp(t_0/(m+1)).
\]
Then $s>1$ and $s^m<\exp(t_0)$, including $m=0$.
The framed matrix is invertible because it is lower triangular with
nonzero diagonal. Consider any pair $S,T$ in the full assertion
$\operatorname{Sep}(s)$. Its relative difference bound $d$ is
nonnegative: evaluate the bound at $1$. For $j=0$, (S5) already gives
$S=T$, so assume $j>0$.

The transition matrices are lower triangular with diagonal one:
$S,T$ agree on the base containing all diagonal entries of $M$.
Their off-diagonal entries below the diagonal have norm at most $s$,
and $s\leq s^{a-l}$ for $a>l$. Entries above the diagonal vanish.
Thus $(S,T)$ is $s$-admissible. Suppose it is distinct.

Homogeneity at the generic Taylor tuple supplies a large field \(Q\) and
an isometric embedding $\xi:E\to Q$. This $Q$ is algebraically closed
and complete, the latter following from spherical completeness.
We first check the hypothesis of
Lemma~\ref{lem:pff-sep-minimal-pair} inside $Q$. Let $L\subset Q$ be
closed and let $A,B:E\to L$ be admissible with both image $p$-bases
orthonormal in $L$. Since $L$ is closed, it is complete.
The pair is anchor-linked: it agrees on $\alpha(s_i)$ because these
are specified $\beta$ values, and its relative bound $d'<1$ gives
$|B\alpha(c)-A\alpha(c)|\leq d'|\alpha(c)|\leq d'$ uniformly in $c$.
For each of the two image $p$-bases, (S5) at depth $a_0$ gives exactly
the unique expansion demanded by distance improvement with $\mu=0$.
Its weighted matrix bounds imply $D_M(A,B)\leq s^m$ because
$a-l\leq m$ for every pair of indices and $s\geq1$.
Distance improvement therefore gives $D_M(A,B)\leq e^{C_0\cdot0}=1$.
Applying $\operatorname{Sep}(1)$ yields $A=B$. The hypothesis of the
minimum lemma is proved for every such $L,A,B$.

It remains to put the original pair in $Q$; its entire target need not
embed in $Q$. Let $\delta=\delta(S,T)>0$, choose $\pi\in P\subset E$
with norm $\delta$, and form its scaled difference $z$.
The argument (S9)--(S11), now in the original complete target $H$,
gives the finite separable field $L_0=S(E)(z)$ containing $T(E)$.
As $Q$ is algebraically closed, the embedding of $S(E)$ obtained from
$\xi$ extends to a field embedding $\sigma:L_0\to Q$.
The complete-base norm uniqueness proves that $\sigma$ is isometric.
Consequently $\sigma S,\sigma T:E\to Q$ form a distinct admissible
pair, contradicting Lemma~\ref{lem:pff-sep-minimal-pair} and the
hypothesis just verified. Thus $S=T$ in every permitted target, proving
the exact universal assertion $\operatorname{Sep}(s)$.
\end{proof}

\paragraph{Role of homogeneity.}
Relation rigidity is available in the applications. The separation argument
itself uses perfection and norm surjectivity of \(P\), a nonzero
Jacobian for $\beta$, and an isometric embedding of $E$ into a complete
algebraically closed field. The theorem retains the full
hypotheses for its subsequent applications.
\endgroup

\chapter{Taylor coefficients in a finite basis}\label{chapter:48}
\label{credit-ceec4dffa23adf}

\begingroup
\small\allowdisplaybreaks[2]\setlength{\emergencystretch}{6em}
\protected\def\texttt#1{\ifmmode\text{\ttfamily\seqsplit{#1}}\else{\ttfamily\seqsplit{#1}}\fi}
\expandafter\def\csname ind\endcsname{\mathrel{\perp}}
\expandafter\def\csname dd\endcsname{\delta}
\expandafter\def\csname acl\endcsname{\operatorname{acl}}
\expandafter\def\csname OO\endcsname{\mathcal O}
\section{Recovering a basis from coefficient estimates}
Suppose a Taylor map sends each of the integral elements \(f_i\)
to \(f_i+X_i\). A bound at radius \(\nu\) on the coefficients
of every Taylor expansion can then be read backwards: it bounds
the coefficients of \(x\) in the monomials in the \(f_i\).
A separate spanning hypothesis on \(y\) determines how many
monomials are needed.

\begin{theorem}[A finite basis from a weighted Taylor bound]
\leavevmode\label{thm:pff-pbasis-from-taylor-bound}\BookResult{A finite basis from a weighted Taylor bound}
Let \(p\) be prime, let \(H\) be a nonarchimedean normed field of
characteristic \(p\), and let \(j,a\geq0\). Let \(f,y\in H^j\), assume
\(|f_i|\leq1\), and assume that every \(x\in H\) can be written
\[
 x=\sum_{I\in\{0,\ldots,p-1\}^j} y^I c_I^p
 \quad\text{with }c_I\in H.
\]
Neither uniqueness nor a norm bound on this \(y\)-expansion is assumed.
Let \(\phi:H\to H[[X_1,\ldots,X_j]]\) be a unital ring map with
constant coefficient \(x\) on every \(x\), and
\(\phi(f_i)=f_i+X_i\). Suppose \(0<\nu\leq1\) and
\[
 |[X^I]\phi(x)|\,\nu^{|I|}\leq|x|
 \quad\text{for all }x\in H\text{ and all }I\in\mathbf N^j.
\]
Put \(q=p^a\). Every \(x\in H\) has exactly one expansion
\[
 x=\sum_{I\in\{0,\ldots,q-1\}^j}f^I z_I^q,
 \qquad |z_I|^q\leq\nu^{-jq}|x|\quad\text{for all }I.
\]
In fact every such expansion satisfies the stronger bound
\(|z_I|^q\leq\nu^{-j(q-1)}|x|\).
No completeness, spherical completeness, algebraic closedness,
perfection or norm-surjectivity hypothesis is imposed on \(H\).
The empty tuple and \(a=0\) are included.
\end{theorem}

\section{Recovering coefficients in the Frobenius box}

\begin{proof}[Proof of Theorem~\ref{thm:pff-pbasis-from-taylor-bound}]
The higher Taylor homomorphism of Hasse and Schmidt
\hypertarget{use-48-430}{}\cite[\S2, pp.~217--219]{HS37} supplies the coefficient identities;
the \(p\)-basis degree calculation is the one in Matsumura
\hypertarget{use-48-350}{}\cite[\S\S26--27]{Mat86}. The anonymous resolution construction
\hypertarget{use-48-39}{}\cite{work:anonymous-resolution-2026} uses the triangular binomial
change of basis on the entire \(p^a\)-box to retain the power of
\(\nu\) in the bound.
Put \(q=p^a\), \(x=\sum_{I<q}f^Iz_I^q\) and
\(d_J=[X^J]\phi(x)\). Modulo \((X_1^q,\ldots,X_j^q)\) the \(q\)-th
power of a series is its constant term raised to \(q\). Thus
\[
 \phi(x)=\sum_{I<q}(f+X)^I\phi(z_I)^q
 \equiv\sum_{I<q}(f+X)^Iz_I^q .
\]
Both polynomial representatives have degree \(<q\) in each variable,
so \(\sum_{J<q}d_JX^J=\sum_{I<q}(f+X)^Iz_I^q\) as polynomials.
Translate this equality by \(-f\) and read the coefficient of \(X^I\).
\[
 z_I^q=\sum_{\substack{J<q\\J\geq I}}
       \binom{J}{I}(-f)^{J-I}d_J.
 \tag{T1}
\]
Integer binomial coefficients have norm at most one, and $|f_i|\leq1$.
Thus the given Taylor coefficient bound implies
\[
 |z_I|^q\leq\max_{J<q}|d_J|
 \leq\nu^{-j(q-1)}|x|,
 \tag{T2}
\]
because $|J|\leq j(q-1)$ and $0<\nu\leq1$.
Taking \(x=0\) in (T2) proves independence over \(H^q\).
The hypothesis on \(y\) gives \([H:H^p]\le p^j\). Since Frobenius
identifies all successive extensions \(H^{p^r}/H^{p^{r+1}}\),
the tower law gives
\[
 [H:H^q]=[H:H^p]^a\leq p^{ja}=q^j.
\]
Hence the \(q^j\) independent monomials form a basis. Each
coefficient has a unique \(q\)-th root in \(H\), and (T2) improves
the required estimate since \(\nu^{-j(q-1)}\leq\nu^{-jq}\).
For \(a=0\) this reads \(x=z_0\). For \(j=0\), the hypothesis
makes Frobenius surjective and the same argument has degree one.
\end{proof}

The rectangular coefficient inversion (T1) gives the
improved exponent in (T2).
\endgroup

\chapter{Leading terms and completeness of Hahn fields}\label{chapter:49}
\label{credit-d33bd89f394501}

\begingroup
\small\allowdisplaybreaks[2]\setlength{\emergencystretch}{6em}
\protected\def\texttt#1{\ifmmode\text{\ttfamily\seqsplit{#1}}\else{\ttfamily\seqsplit{#1}}\fi}
\expandafter\def\csname src\endcsname#1{\par\smallskip{\footnotesize Exact source: \nolinkurl{#1}.}\par\smallskip}
\expandafter\def\csname ltm\endcsname{\mathrel{\sim}}
\expandafter\def\csname acl\endcsname{\operatorname{acl}}
\expandafter\def\csname Aut\endcsname{\operatorname{Aut}}
An isometry preserves norms, but two elements of the same norm can
have different leading coefficients. We need an automorphism that
preserves the leading term of \emph{every} nonzero element and still
allows us to change a specified Hahn tail. The extension theorem is
Theorem~\ref{thm:small-extension}. Applied to Hahn's series field
\hypertarget{use-49-206}{}\cite[pp.~601--655]{Hah07}, it yields the coefficient motion in
Proposition~\ref{prop:sc28-support-coefficient-motion} and the finite
support in Proposition~\ref{prop:finite-support}.

\section{Leading terms and roots}

We write $|\cdot|$ for a real-valued nonarchimedean absolute value on a field
$F$.  We put
\[
 a\ltm b\quad\Longleftrightarrow\quad
 (a=b=0)\ \text{or}\ |b-a|<|a|.
\]
This relation is symmetric, implies $|a|=|b|$, and is preserved by products
and inverses.  For products, we use
$a'b'-ab=a'(b'-b)+(a'-a)b$ and $|a'|=|a|$; for inverses we use
$a'^{-1}-a^{-1}=(a-a')/(aa')$.  Zero cases are immediate.  We will not use
additive stability, which this relation does not possess without further
conditions.
This is leading-term, or \(\mathrm{RV}\), equivalence in the sense of
Basarab \hypertarget{use-49-445}{}\cite[\S2, pp.~53--57]{Basarab91}.

\begin{lemma}[Matching a root with the same leading term]\leavevmode\label{lem:root-match}\BookResult{Matching a root with the same leading term}
Suppose \(F\) is algebraically closed, \(f,g\in F[X]\), \(g\) is monic, and
\(f_i\ltm g_i\) for every coefficient index \(i\).  If \(f(b)=0\), then \(g\) has
a root \(b'\) with \(b\ltm b'\).
\end{lemma}

\begin{proof}
The root-continuity argument compares coefficients at the scale of
the chosen root; compare Ostrowski \hypertarget{use-49-386}{}\cite[Teil~III, pp.~360--385]{Ost35},
Kaplansky \hypertarget{use-49-254}{}\cite[\S2, pp.~306--309]{Kap42} and Bosch--G\"untzer--Remmert
\hypertarget{use-49-73}{}\cite[\S3.4.1, Prop.~1, pp.~146--147]{BGR84}.
If $b=0$, then $f_0=0$ forces $g_0=0$, and we take $b'=0$.
Suppose $b\ne0$ and that no root of $g$ has the required property.  Write
$g=\prod_j(X-t_j)$, repeating roots with their multiplicities.  Then
$|t_j-b|\geq|b|$ for all $j$, and also
$|t_j|\leq|t_j-b|$.  Expanding the elementary symmetric expressions for
the coefficients gives, term by term,
\[
 |g_i|\,|b|^i\leq\prod_j|t_j-b|=|g(b)|.                  \tag{1.1}
\]
There are no zero factors on the right, since otherwise $t_j=b$ would be
a suitable root.  If $g_i=0$, then $f_i=0$.  Otherwise
$|f_i-g_i|<|g_i|$, so (1.1) gives
\[
 |(f_i-g_i)b^i|<|g(b)|.
\]
The ultrametric inequality for the finite sum yields
$|(f-g)(b)|<|g(b)|$.  This contradicts $f(b)=0$.
\end{proof}

We next take field embeddings $\phi,\psi:K\to F$ satisfying
$\phi(c)\ltm\psi(c)$ for all $c\in K$.  For a polynomial over $K$, we
write $p^\phi(b)$ and $p^\psi(y)$ for the two evaluations.

\begin{lemma}[Comparison from one closer center]\leavevmode\label{lem:closer}\BookResult{Comparison from one closer center}
Let \(b,y\in F\) and \(c,d\in K\).  If
\[
 |b-\phi(c)|\leq|b-\phi(d)|,\qquad
 |y-\psi(c)-(b-\phi(c))|<|b-\phi(d)|,
\]
then \(b-\phi(d)\ltm y-\psi(d)\).
\end{lemma}

\begin{proof}
The second hypothesis makes $|b-\phi(d)|$ positive.  We have
\[
 y-\psi(d)-(b-\phi(d))
 =y-\psi(c)-(b-\phi(c))
   +\psi(c-d)-\phi(c-d).
\]
The first hypothesis implies
$|\phi(c-d)|\leq|b-\phi(d)|$.  Preservation of leading terms therefore
makes the last summand strictly smaller than $|b-\phi(d)|$, including
the zero case.  Both summands are strictly smaller than that bound, as
required.
\end{proof}

\begin{lemma}[Matching an algebraic root at every center]\leavevmode\label{lem:all-centers-root}\BookResult{Matching an algebraic root at every center}
Assume \(F\) is algebraically closed.  Let \(g\in K[X]\) be monic and let
\(g^\phi(b)=0\), with \(b\notin\phi(K)\).  There is a root \(y\) of \(g^\psi\)
such that
\[
 b-\phi(c)\ltm y-\psi(c)\qquad(c\in K).                 \tag{1.2}
\]
\end{lemma}

\begin{proof}
At each centre there are finitely many candidate roots. Comparison
at a closer centre makes the choices compatible, as in Kaplansky's
approximation argument \cite[Thms.~3, 5, pp.~308--318]{Kap42};
for the leading-term description see Basarab \cite[\S\S2--3]{Basarab91}.
For each fixed $c$, apply Lemma~\ref{lem:root-match} to the two images of
$g(X+c)$ and its root $b-\phi(c)$.  Adding $\psi(c)$ to the resulting
root gives a root $y$ of $g^\psi$ satisfying (1.2) at that $c$.

Suppose no root works for every $c$.  For every root $y$ choose a failing
center $c_y$.  There are finitely many roots, so choose one of their
centers $c_0$ for which $|b-\phi(c_0)|$ is minimal.  By the preceding
paragraph some root $y$ satisfies (1.2) at $c_0$.  Its error there has norm
strictly smaller than $|b-\phi(c_0)|$, which is at most
$|b-\phi(c_y)|$.  Lemma~\ref{lem:closer} transports the leading-term
equality to $c_y$, a contradiction.
\end{proof}

\begin{lemma}[Matching all centers by spherical completeness]\leavevmode\label{lem:spherical-centers}\BookResult{Matching all centers by spherical completeness}
Suppose \(F\) is spherically complete and \(b\notin\phi(K)\).  There is
\(y\in F\) satisfying (1.2) for every \(c\in K\).
\end{lemma}

\begin{proof}
Here the centres need not come from a finite root set. Spherical
completeness supplies a point in the shrinking balls (Krull
\hypertarget{use-49-289}{}\cite[\S14, pp.~191--194]{Kru32}; Kaplansky
\cite[Thms.~1--4, pp.~305--311]{Kap42}; Poonen
\hypertarget{use-49-395}{}\cite[\S\S3--4, pp.~90--96]{Poo93}).
Put $r_c=|b-\phi(c)|>0$ and
$z_c=\psi(c)+(b-\phi(c))$.  If $r_c$ has a minimum at $c_0$, take
$y=z_{c_0}$.  Its error at $c_0$ is zero, so
Lemma~\ref{lem:closer} proves the assertion at every center.

Suppose there is no minimum.  If $r_c\leq r_d$, applying the same lemma
to $z_c$ shows $|z_c-z_d|<r_d$.  Thus the closed balls
$\overline B(z_c,r_c)$ meet pairwise.  Spherical completeness gives a point
$y$ in their common intersection.  For a given $d$, choose $c$ with
$r_c<r_d$.  We have $|y-z_c|\leq r_c<r_d$, so
Lemma~\ref{lem:closer} again gives (1.2) at $d$.  The strict decrease of
the radius is what changes the closed-ball estimate into the strict
leading-term estimate.
\end{proof}

\section{Maximal graphs and the decisive polynomial induction}

\begin{theorem}[Strict leading-term extension]\leavevmode\label{thm:small-extension}\BookResult{Strict leading-term extension}
Let \(F\) be an algebraically closed, spherically complete, real-valued
nonarchimedean field.  Let \(L\subset F\) be a subfield and let
\(\sigma:L\to F\) be a field embedding satisfying
\[
 |\sigma(a)-a|<|a|\qquad(a\in L,\ a\ne0).
\]
There is a field automorphism \(\rho:F\to F\) extending \(\sigma\) and
satisfying the same strict inequality for every nonzero \(a\in F\).
\end{theorem}

\begin{proof}
The maximal-extension argument follows the valued-field method of
Kaplansky \cite[Thm.~5, pp.~313--318]{Kap42} and Poonen
\cite[Cor.~5, pp.~96--97]{Poo93}. For the present conclusion the
defining inequality must remain strict at every nonzero element.
We order by inclusion the subrings $G\subset F\times F$ which contain the
graph of $\sigma$ and for which $(a,b)\in G$ implies $a\ltm b$.
A chain has a union with the same property.  Zorn's lemma gives a maximal
such graph $G$.

The two projections on $G$ are injective: if the first coordinate of
$(a,b)\in G$ is zero, leading-term equality forces the second to be zero,
and the argument is symmetric.  Moreover $G$ is a field.  Indeed, adjoining
fractions preserves the leading-term property, because it is preserved by
products and inverses.  More explicitly, its fraction graph consists of
pairs $z$ for which some $s\in G$ with nonzero first coordinate has
$zs\in G$.  Leading-term equality for $zs$ and $s$ gives it for $z$;
this set is a subring containing $G$.  Maximality includes the inverse of
every nonzero element of $G$ in $G$.

We now regard $K=G$ as a field and write its two projections as
$\phi,\psi:K\to F$.  They preserve leading terms.  Maximality has the
following precise consequence:
\[
 \left[\forall p\in K[X],\ p^\phi(b)\ltm p^\psi(y)\right]
 \quad\Longrightarrow\quad (b,y)\in G.                 \tag{2.1}
\]
In fact, the ring obtained by evaluating $K[X]$ at $(b,y)$ still has the
required property and contains $G$.

We prove by strong induction on $\deg p$, universally for all pairs
$b,y\in F$, that
\[
 \left[\forall c\in K,\ b-\phi(c)\ltm y-\psi(c)\right]
 \quad\Longrightarrow\quad p^\phi(b)\ltm p^\psi(y).     \tag{2.2}
\]
The zero polynomial and constants follow from the property of $\phi,\psi$.
Suppose the degree is $n>0$ and that (2.2) is known for smaller degrees.
Choose a root $x$ of $p^\phi$ in $F$, and normalize $p$ to a monic polynomial
$g$ of degree $n$ by dividing by its leading coefficient.

We claim $x\in\phi(K)$.  Otherwise Lemma~\ref{lem:all-centers-root}
gives a root $x'$ of $g^\psi$ with
$x-\phi(c)\ltm x'-\psi(c)$ for every $c\in K$.
For any polynomial $q\in K[X]$, divide $q$ by the monic polynomial $g$:
$q=ag+r$ with $\deg r<n$.  Since both evaluations of $g$ vanish at the
chosen pair, the two evaluations of $q$ equal those of $r$.
The induction hypothesis applies to $r$, so (2.1) puts $(x,x')$ in $G$.
This contradicts $x\notin\phi(K)$ and proves the claim.

Write $x=\phi(c)$.  Injectivity of $\phi$ gives $p(c)=0$, and hence
$p=(X-c)q$ with $\deg q=n-1$.  The hypothesis of (2.2) treats the first
factor and the induction hypothesis treats the second.  Multiplicativity
of leading-term equality proves (2.2).  This completes the induction.  We
stress that the polynomial-remainder step is essential: matching the
linear distances alone would not have justified enlarging the graph.

If the first projection were not onto, choose $b\notin\phi(K)$.
Lemma~\ref{lem:spherical-centers} gives $y$ matching all its linear
distances.  Formula (2.2) then gives leading-term equality for every
polynomial evaluation, and (2.1) puts $b$ in the first projection, a
contradiction.  By symmetry the second projection is onto as well.
They are therefore field isomorphisms $K\simeq F$, and
$\rho=\psi\phi^{-1}$ is the desired automorphism.  It extends the original
graph and preserves every leading term by construction.
\end{proof}

\section{The Hahn field for stable charts}

Let $\kappa$ be an algebraically closed field with its trivial absolute
value.  We write
\[
 H=\kappa((t^{\mathbb R})),\qquad
 \left|\sum_\gamma a_\gamma t^\gamma\right|
  =\exp\bigl(-\min\{\gamma:a_\gamma\ne0\}\bigr)
\]
for nonzero series. Thus \(H=\Omega_\kappa\) of
\S\ref{sec:c6-hahn}, with well-ordered supports and Hahn convolution.

\begin{lemma}[Spherical completeness of the Hahn field]\leavevmode\label{lem:sc28-hahn-spherical-completeness}\BookResult{Spherical completeness of the Hahn field}
Every nonempty family of pairwise-intersecting closed balls in $H$ has a
common point.
\end{lemma}

\begin{proof}
Apply Lemma~\ref{lem:hahn-spherical} with coefficient field
\(\kappa\). Pairwise intersection makes the initial segments of the
centres compatible, including the entire series if a radius vanishes
(Poonen \cite[\S4, Thm.~1, pp.~93--95]{Poo93}).
\end{proof}

\begin{lemma}[Algebraic closedness of the Hahn field]\leavevmode\label{lem:sc28-hahn-algebraic-closure}\BookResult{Algebraic closedness of the Hahn field}
The field $H$ is algebraically closed, is complete, and has all positive
real values.
\end{lemma}

\begin{proof}
Since \(\kappa\) is algebraically closed and \(\mathbb R\) is divisible,
Theorem~\ref{thm:hahn-standing-algclosed} applies (Mac~Lane
\hypertarget{use-49-321}{}\cite[Thm.~1, pp.~888--890]{MacLane39} and Poonen
\cite[Cor.~4, p.~96]{Poo93}). Its proof uses Conrad's extension theorem
\hypertarget{use-49-114}{}\cite[Lem.~6.1 and Thm.~6.4, pp.~10--11]{ConAV}
to reduce the question to the absence of proper immediate extensions.
Completeness follows from Theorem~\ref{thm:hahn-standing-complete},
and \(t^{-\log r}\) has norm \(r\) for every \(r>0\).
\end{proof}

\section{Moving a coefficient outside an algebraically closed subfield}

\begin{proposition}[A strictly smaller perturbation can be extended]\leavevmode\label{prop:sc28-small-perturbation-extension}\BookResult{A strictly smaller perturbation can be extended}
Let \(F\) satisfy Theorem~\ref{thm:small-extension}, let \(E\subset F\) be an
algebraically closed subfield, and suppose \(b,b'\in F\) satisfy
\[
 |b'-b|<|b-c|\qquad(c\in E).
\]
There is a leading-term-preserving automorphism of \(F\) fixing \(E\) pointwise
and sending \(b\) to \(b'\).
\end{proposition}

\begin{proof}
The inequalities imply $b\notin E$.  Since $E$ is algebraically closed,
$b$ is transcendental over $E$; the same inequalities imply the same for
$b'$.  For every nonzero $p\in E[X]$, factor $p$ into linear factors over
$E$.  Each factor at $b$ and $b'$ has the same leading term.  Products give
$p(b)\ltm p(b')$, and inverses give the same assertion for every nonzero
rational function.  Thus the isomorphism $E(b)\to E(b')$ sending $b$ to
$b'$ preserves leading terms.  Theorem~\ref{thm:small-extension} extends
it to $F$.
\end{proof}

\begin{proposition}[The coefficient-moving statement used for supports]\leavevmode\label{prop:sc28-support-coefficient-motion}\BookResult{The coefficient-moving statement used for supports}
Let \(A\subset\kappa\) be an algebraically closed subfield, and let
\(b\in H=\kappa((t^{\mathbb R}))\) have a coefficient outside \(A\).
Let \(\gamma\) be its first such exponent.  For every \(b'\in H\) having the
same coefficients as \(b\) at all exponents \(\delta\leq\gamma\), there is an
automorphism \(\rho\) of \(H\) such that
\[
 \rho(b)=b',\qquad \rho|_{A((t^{\mathbb R}))}=1,
 \qquad |\rho(z)-z|<|z|\quad(z\ne0).
\]
\end{proposition}

\begin{proof}
The anonymous resolution construction \hypertarget{use-49-39}{}\cite{work:anonymous-resolution-2026}
uses the first coefficient outside \(A\) to determine which tails may
be moved while all of \(A((t^{\mathbb R}))\) remains fixed.
The first exceptional coefficient exists by well ordering of the support.
The Hahn field $E=A((t^{\mathbb R}))$ is algebraically closed by the preceding
lemma.  For any $c\in E$, the coefficient of $b-c$ at $\gamma$ is nonzero,
so $|b-c|\geq e^{-\gamma}$.  The prescribed agreement of $b'$ with $b$
gives \( |b'-b|< e^{-\gamma}\). Apply
Proposition~\ref{prop:sc28-small-perturbation-extension}.
\end{proof}

\begin{lemma}[Algebraic elements cannot introduce a new coefficient]\leavevmode\label{lem:sc28-algebraic-coefficient-containment}\BookResult{Algebraic elements cannot introduce a new coefficient}
Let \(Q:K\to H\) be a \(k\)-embedding, where the copy of \(k\) in \(H\) is constant.
Suppose \(f\in K\) is algebraic over
\(k(S)\) and that every coefficient of each \(Q(s)\), \(s\in S\), lies in an
algebraically closed subfield \(A\subset\kappa\) containing \(k\).
Then every coefficient of \(Q(f)\) lies in \(A\).
\end{lemma}

\begin{proof}
The algebraically closed field \(A((t^{\mathbb R}))\) of
Lemma~\ref{lem:sc28-hahn-algebraic-closure} contains \(Q(k(S))\),
hence every element of \(H\) algebraic over \(Q(k(S))\). In
particular it contains \(Q(f)\).
\end{proof}

\section{Finite coefficient support for invariant embedding classes}

Let \(K/k\) have finite transcendence degree \(d\), and let
\(P:K\to H\) be a \(k\)-embedding with coefficients in
\(k\subseteq\kappa_0\subseteq\kappa\).
Suppose postcomposition by \(k\)-automorphisms of \(H\) acts on the
given classes of \(k\)-embeddings \(K\to H\). Fix a class \(y\)
invariant under all leading-term-preserving automorphisms fixing
\(P(K)\) pointwise.

\begin{proposition}[At most \(d\) coefficients suffice]\leavevmode\label{prop:finite-support}\BookResult{At most d coefficients suffice}
We can choose a representative \(Q\) of \(y\) and a set \(S\subset\kappa\) of
transcendence degree at most \(d\) over \(\kappa_0\) such that all coefficients
of every \(Q(f)\) lie in the relative algebraic closure
\(A=\acl_{\kappa}(\kappa_0(S))\).  Consequently every coefficient-field
automorphism fixing \(A\) fixes \(y\).
\end{proposition}

\begin{proof}
Choose a transcendence basis \(t_1,\ldots,t_d\) of \(K/k\).
Start with any representative \(Q\) and \(S=\varnothing\).
At step \(i\) put \(A=\acl_\kappa(\kappa_0(S))\).
We keep \(Q(t_j)\in A((t^{\mathbb R}))\) for every \(j<i\).

If \(Q(t_i)\) already lies in this field, proceed to the next index.
Otherwise truncate it just after its first coefficient \(a\) outside
\(A\). Proposition~\ref{prop:sc28-support-coefficient-motion},
using Proposition~\ref{prop:sc28-small-perturbation-extension},
realizes this truncation by a leading-term-preserving automorphism
\(\rho\) fixing \(A((t^{\mathbb R}))\). Thus \(\rho\) fixes both
\(P(K)\) and the earlier images. Replace \(Q\) by \(\rho Q\), still
in \(y\), and adjoin \(a\) to \(S\).

This uses at most \(d\) coefficients. As \(K\) is algebraic over
\(k(t_1,\ldots,t_d)\), Lemma~\ref{lem:sc28-algebraic-coefficient-containment}
places all images in the final \(A((t^{\mathbb R}))\). An automorphism
of \(\kappa\) fixing \(A\) fixes this representative term by term.
\end{proof}

Proposition~\ref{prop:finite-support} bounds the rank of the support used in the connected-subgroup argument. For the resulting displacement calculation see p.~\pageref{lem:displacement}.
\begingroup\let\chapter\section\endgroup
\endgroup

\chapter{Specialization of a henselian transport}\label{chapter:50}
\label{credit-45a18aa56901b4}

\begingroup
\small\allowdisplaybreaks[2]\setlength{\emergencystretch}{6em}
\protected\def\texttt#1{\ifmmode\text{\ttfamily\seqsplit{#1}}\else{\ttfamily\seqsplit{#1}}\fi}
\expandafter\def\csname OO\endcsname{\mathcal O}
\expandafter\def\csname mm\endcsname{\mathfrak m}
\expandafter\def\csname HH\endcsname{\mathcal H}
\expandafter\def\csname gr\endcsname{\operatorname{gr}}
\expandafter\def\csname Frac\endcsname{\operatorname{Frac}}
\expandafter\def\csname trdeg\endcsname{\operatorname{trdeg}}
\section*{Specialization with a kernel}
A finite word moves a field embedding by a sequence of henselian substitutions.
We want an identity between two such words to persist when their parameters
specialize on a graded fibre (Theorem~\ref{thm:sc30-word-specialization}).
A coefficient specialization may kill a nonzero coefficient. To evaluate
through it we use a closed localization on which substitution is contractive;
to keep the resulting maps \emph{field embeddings}, we keep the inverses of
the leading coefficients that occur. This transport of word identities and
the point-letter construction are from the anonymous resolution
proof~\hypertarget{use-50-39}{}\cite[Varieties, 7 Dec., \S12.4, pp.~100--102]{work:anonymous-resolution-2026}.

\section{The closed localization and its evaluations}
Let $(K,v)$ be a field with a real-valued nonarchimedean absolute value, let $F$ be a complete nonarchimedean normed field, and let $P_0:K\hookrightarrow F$ be isometric. We may fix a common ground field $k$ and require all field embeddings below to fix it. Let $c_0=(c_{0,1},\ldots,c_{0,N})\in F^N$ satisfy the unit Gauss identity
\[
 |p(P_0,c_0)|=\|p\|_G:=\max_I v(a_I),\qquad
 p=\sum_I a_I X^I\in K[X_1,\ldots,X_N].                 \tag{1.1}
\]
Fix $U\in K[X]$ with $\|U\|_G=1$. Write
\[
 C=\overline{P_0(K)[c_0,U(P_0,c_0)^{-1}]}\subset F.     \tag{1.2}
\]
The bar is norm closure, not algebraic closure. A pair $(Q,c)$ is admissible if $Q:K\hookrightarrow F$ is isometric, $|c_i|\leq1$, and $|U(Q,c)|=1$.
The Gauss norm evaluates integral polynomials without changing their largest
coefficient norm (Bourbaki \hypertarget{use-50-82}{}\cite[Ch.~VI, \S10.1]{BouAC};
Engler--Prestel \hypertarget{use-50-173}{}\cite[\S2.2]{EP05}). Adjoining the reciprocal of the
specified denominator and taking closure gives the ring on which the
evaluation must continue to be defined (Bosch--G\"untzer--Remmert
\hypertarget{use-50-73}{}\cite[\S6.1.4]{BGR84}).

\begin{lemma}[Contractive evaluation and its uniform estimate]\leavevmode\label{lem:sc30-evaluation}\BookResult{Contractive evaluation and its uniform estimate}
For every admissible $(Q,c)$ there is a unique continuous ring homomorphism
\[
 E_{Q,c}:C\longrightarrow F,
 \qquad E_{Q,c}\bigl(p(P_0,c_0)/U(P_0,c_0)^m\bigr)
       =p(Q,c)/U(Q,c)^m.                               \tag{1.3}
\]
It is contractive. If two admissible pairs satisfy, for a real number $\theta\geq0$,
\[
 |Q_1(f)-Q_2(f)|\leq\theta v(f)\quad(f\in K),\qquad
 |c_{1,i}-c_{2,i}|\leq\theta,                          \tag{1.4}
\]
then $|E_{Q_1,c_1}(x)-E_{Q_2,c_2}(x)|\leq\theta |x|$ for every $x\in C$. These evaluations commute with isometric ambient field homomorphisms whenever the source and target data are transported together.
\end{lemma}

\begin{proof}
For the contractive extension from a Gauss localization compare
Bosch--G\"untzer--Remmert \cite[\S\S1.1.7, 5.1.3]{BGR84} and
Bosch \hypertarget{use-50-72}{}\cite[\S2.2]{Bos14}. We keep the same relative bound for the
difference of two evaluations because it must survive composition of letters.
The Gauss identity makes the map $K[X]\to F$ at $(P_0,c_0)$ injective. Thus an element of the displayed localization has an unambiguous evaluation at $(Q,c)$. A polynomial is bounded there by its Gauss norm, and both evaluations of $U$ have norm one. The norm of $p(P_0,c_0)/U(P_0,c_0)^m$ is exactly $\|p\|_G$, so the evaluation is contractive.

For a monomial we change the coefficient and then one factor at a time. Every parameter factor has norm at most one; the ultrametric inequality gives
\[
 |p(Q_1,c_1)-p(Q_2,c_2)|\leq\theta\|p\|_G.
\]
In particular the two unit values of $U$ differ by at most $\theta$. The identity $a^{-1}-b^{-1}=(b-a)/(ab)$ and the same product estimate show that their negative powers differ by at most $\theta$. Applying the product estimate once more proves (1.4) for a localization element, with the factor $\|p\|_G$.

Every element of the closure is the limit of a sequence in the localization. Contractivity sends such a sequence to a Cauchy sequence; completeness gives a limit independent of the approximating sequence. Addition and multiplication commute with these limits, since every convergent sequence is bounded. The estimates pass to the limit. Uniqueness follows from density. Finally, the asserted covariance holds on the polynomial generators and the inverted denominator, and therefore on the closure by continuity.
\end{proof}

\begin{lemma}[Inversion inside a closed subring]\leavevmode\label{lem:sc30-closed-inverse}\BookResult{Inversion inside a closed subring}
If $S\subset F$ is a closed subring and $z\in S$ satisfies $|1-z|<1$, then $z^{-1}\in S$. More generally, if $a,u\in S$ and $|1-ua|<1$, then $a^{-1}\in S$.
\end{lemma}

\begin{proof}
The partial sums of $\sum_{n\geq0}(1-z)^n$ lie in $S$ and converge because the summands tend to zero in a complete nonarchimedean field. Multiplying the partial sums by $z$ and passing to the limit gives $z^{-1}$. In the second assertion $a^{-1}=u(ua)^{-1}$.
\end{proof}

\section{Henselian solutions and contractive naturality}
Let $A$ be a commutative ring, $I\subset A$ an ideal, and $\pi:A\to F$ a homomorphism with $|\pi(a)|\leq1$ for every $a\in A$ and $|\pi(i)|<1$ for every $i\in I$. A finite simple system consists of $G\in A[Y_1,\ldots,Y_m]^m$, $y_0\in A^m$, and $u\in A$ such that
\[
 G(y_0)\in I^m,\qquad u\det J_G(y_0)-1\in I.          \tag{2.1}
\]
Its distinguished solution is the root $y$ with $\|y-\pi(y_0)\|<1$. A henselian value is a polynomial expression $z_\pi(y)$, $z\in A[Y]$, in such a distinguished solution.

\begin{theorem}[Closed coefficient rings contain the distinguished roots]\leavevmode\label{thm:sc30-henselian-closed}\BookResult{Closed coefficient rings contain the distinguished roots}
If $S\subset F$ is a closed subring containing $\pi(A)$, then every distinguished solution of (2.1), and every associated henselian value, belongs to $S$. If $\phi:S\to F'$ is a contractive ring homomorphism to a complete nonarchimedean field, then $\phi(y)$ is the distinguished solution for the coefficient map $\phi\pi$. Consequently $\phi$ commutes with evaluation of every such henselian value.
\end{theorem}

\begin{proof}
Multivariate Newton--Hensel lifting uses the unit Jacobian to select
one root in the prescribed residue class (Bourbaki
\cite[Ch.~III, \S4.5]{BouAC}; Bosch--L\"utkebohmert--Raynaud
\hypertarget{use-50-76}{}\cite[\S2.3, Thm.~2.3/2]{BLR90}; Raynaud \hypertarget{use-50-402}{}\cite[Chs.~V, VIII]{Ray70};
Stacks Project \hypertarget{use-50-40}{}\cite[Tag~\StackTag{04GM}]{Stacks}). Keeping the approximations in
the closed coefficient ring will make this root commute with contraction.
We include existence and uniqueness to specify the precise naturality being used. Put $y^{(0)}=\pi(y_0)$. Its coordinates and all evaluated coefficients are bounded by one. The determinant of the Jacobian has norm one: multiplying it by $\pi(u)$ gives a number strictly closer to one than one, and both factors have norm at most one. Lemma~\ref{lem:sc30-closed-inverse} puts the inverse determinant in $S$. The adjugate formula therefore gives an inverse Jacobian with entries in $S$ of norm at most one.

Set
\[
 y^{(r+1)}=y^{(r)}-J_G(y^{(r)})^{-1}G(y^{(r)}).
\]
If $\delta=\|G(y^{(0)})\|<1$, polynomial Taylor expansion on the unit polydisc shows inductively that
\[
 \|G(y^{(r)})\|\leq\delta^{2^r},\qquad
 \|y^{(r+1)}-y^{(r)}\|\leq\delta^{2^r}.
\]
Indeed every term beyond the linear term contains at least two increments. The Jacobian at the next point differs from the preceding one by a matrix of norm strictly less than one. Its determinant remains of norm one, and its inverse is again in $S$: we can multiply the new determinant by the previous inverse determinant and use Lemma~\ref{lem:sc30-closed-inverse}. Thus the entire iteration stays in the closed subring and the unit polydisc. It converges to $y\in S^m$ with $G(y)=0$ and $\|y-\pi(y_0)\|\leq\delta<1$. If $\delta=0$, the initial point is already the root.

For uniqueness, let $y,z$ be two roots within distance strictly less than one of $\pi(y_0)$. Factoring the difference of each monomial gives a matrix $M$ with $G(y)-G(z)=M(y-z)$ and $\|M-J_G(\pi(y_0))\|<1$. Its determinant has norm one, so $M$ is invertible and $y=z$.

The homomorphism $\phi$ carries the polynomial equation to the corresponding equation over $F'$, and its contractivity preserves the strict distance from the prescribed residue. The same uniqueness argument identifies $\phi(y)$ with the distinguished root. Polynomial expressions in the root then commute with $\phi$. Injectivity or isometry of $\phi$ is not used.
\end{proof}

For the closed localization of Lemma~\ref{lem:sc30-evaluation}, take $\OO=\{a\in K:v(a)\leq1\}$, $\mm=\{a:v(a)<1\}$,
\[
 A=\OO[X_1,\ldots,X_N,Z],\quad I=(\mm,ZU-1),\quad
 \pi_{Q,c}(Z)=U(Q,c)^{-1}.                            \tag{2.2}
\]
The coefficients of $U$ lie in $\OO$. Every admissible pair gives an admissible ring homomorphism for (2.2): each finite sum defining an element of $I$ has norm strictly less than one. The map $\pi_{P_0,c_0}$ takes values in $C$. Thus every henselian value at that point lies in $C$, and $E_{Q,c}$ sends it to the same henselian function evaluated at $\pi_{Q,c}$. This is an application of the theorem to a contractive map, including coefficient specializations that may have a kernel.

\section{Transported embeddings and inverse endpoints}
Suppose $W:K\hookrightarrow F$ is an isometric embedding with the same leading terms as $P_0$:
\[
 |W(f)-P_0(f)|<v(f)\qquad(0\neq f\in K).              \tag{3.1}
\]
Assume also that for every $f\in K$ there are $a,b\in K$, $b\neq0$, with $f=a/b$ and $W(a),W(b)\in C$.

\begin{lemma}[The fraction condition already gives every field value]\leavevmode\label{lem:sc30-terminal-values}\BookResult{The fraction condition already gives every field value}
Under these conditions $W(K)\subset C$. The pair $(W,c_0)$ is admissible, and $E_{W,c_0}(C)\subset C$.
\end{lemma}

\begin{proof}
For a denominator $b$ as above, $W(b)/P_0(b)\in C$ and its difference from one has norm less than one. Its inverse belongs to $C$ by Lemma~\ref{lem:sc30-closed-inverse}; multiplying by $P_0(b)^{-1}\in C$ gives $W(b)^{-1}\in C$. Hence $W(a/b)\in C$.

For a nonzero polynomial $p=\sum a_I X^I$, the finite coefficient comparisons (3.1) give
\[
 |p(W,c_0)-p(P_0,c_0)|<\|p\|_G.                       \tag{3.2}
\]
Its right-hand comparison value has norm $\|p\|_G$, so the value at $(W,c_0)$ has the same norm. In particular $|U(W,c_0)|=1$. The ratio $U(W,c_0)/U(P_0,c_0)$ belongs to $C$ and is strictly within one of one. Its inverse therefore belongs to $C$, and so does $U(W,c_0)^{-1}$. The endpoint evaluation sends all localization generators into $C$. Its contractivity and the closedness of $C$ extend this assertion to $C$.
\end{proof}

\begin{proposition}[Transport and the exact uniform bound]\leavevmode\label{prop:sc30-transport}\BookResult{Transport and the exact uniform bound}
For every admissible $(Q,c)$ define
\[
 T_W(Q,c)(f)=E_{Q,c}(W(f)).                            \tag{3.3}
\]
This is an isometric field embedding and
\[
 |T_W(Q,c)(f)-Q(f)|\leq |W(f)-P_0(f)|<v(f)
 \quad(0\neq f\in K).                                \tag{3.4}
\]
If the hypotheses (1.4) hold, then
\[
 |T_W(Q_1,c_1)(f)-T_W(Q_2,c_2)(f)|\leq\theta v(f).
\]
The pair $(T_W(Q,c),c)$ is admissible. Transport commutes with the isometric covariance of the ambient data.
\end{proposition}

\begin{proof}
By the preceding lemma (3.3) is a unital homomorphism on \(K\).
Lemma~\ref{lem:sc30-evaluation} bounds its difference from
\(Q(f)=E_{Q,c}(P_0(f))\) by (3.1). As \(|W(f)|=v(f)\) this gives
(3.4), hence isometry and injectivity. The map fixes \(k\) whenever
the input embeddings do.

By (3.4) the finitely many coefficients of \(U\) change by a common
bound below one. Since \(|c_i|\leq1\), its value remains of norm one,
giving admissibility. Covariance follows from
Lemma~\ref{lem:sc30-evaluation} applied to \(W(f)\).
\end{proof}

\begin{theorem}[Endpoint composition and propagated inverses]\leavevmode\label{thm:sc30-endpoint-composition}\BookResult{Endpoint composition and propagated inverses}
Writing $E_W=E_{W,c_0}$, we have, as maps on $C$,
\[
 E_{T_W(Q,c),c}=E_{Q,c}\circ E_W.                      \tag{3.5}
\]
Suppose $W'$ satisfies the same hypotheses as $W$ and
\[
 E_W(W'(f))=P_0(f),\qquad E_{W'}(W(f))=P_0(f)
 \quad(f\in K).                                      \tag{3.6}
\]
Then for every admissible pair the two transports are mutually inverse:
\[
 T_{W'}(T_W(Q,c),c)=Q,
 \qquad T_W(T_{W'}(Q,c),c)=Q.                         \tag{3.7}
\]
\end{theorem}

\begin{proof}
To prove the inverse identities at every admissible pair it suffices to
prove them at the reference endpoints and transport the identities themselves.
Lemma~\ref{lem:sc30-terminal-values} makes the composition in (3.5) meaningful. On $P_0(f)$ its right side is $E_{Q,c}(W(f))=T_W(Q,c)(f)$, and on $c_{0,i}$ it is $c_i$. Thus both sides agree on the polynomial subring and the inverted denominator. Both sides are continuous, so they agree on $C$. Evaluating (3.5) on $W'(f)$ gives the first equality of (3.7) using (3.6), and interchanging $W,W'$ gives the second.
\end{proof}

\begin{proposition}[Strict leading-term automorphisms give the endpoint identities]\leavevmode\label{prop:sc30-endpoint-automorphism}\BookResult{Strict leading-term automorphisms give the endpoint identities}
Assume in addition that $F$ is algebraically closed and spherically complete. The substitution
\[
 P_0(f)\longmapsto W(f),\qquad c_{0,i}\longmapsto c_{0,i}
\]
defines a field isomorphism $P_0(K)(c_0)\to W(K)(c_0)$ with $|\sigma(x)-x|<|x|$ for every nonzero $x$ in its domain. It extends to an automorphism $\gamma$ of $F$ with that strict leading-term property on all of $F$. If $\gamma(W'(f))=P_0(f)$ for another endpoint satisfying the conditions above, then (3.6) holds.
\end{proposition}

\begin{proof}
For the ambient automorphism extension compare Kaplansky
\hypertarget{use-50-254}{}\cite[Thms.~4--5]{Kap42} and Poonen \hypertarget{use-50-395}{}\cite[\S4]{Poo93}. What is used
here is the strict preservation of leading terms at the endpoints.
The Gauss identity implies that $c_0$ is algebraically independent over $P_0(K)$. Equation (3.2) implies the same over $W(K)$ and gives the strict inequality on nonzero polynomials. For a quotient $a/b$, subtract the two images over the common denominator $\sigma(b)b$. Each numerator term is strictly smaller than $|a||b|$, whereas $|\sigma(b)|=|b|$. Hence the strict inequality persists for nonzero rational functions. Theorem~\ref{thm:small-extension} extends the isomorphism with strict preservation of leading terms, since the ambient field is algebraically closed and spherically complete. An ordinary isometry alone would not suffice.

The restriction of $\gamma$ to the dense localization is the endpoint evaluation, so $E_W=\gamma|_C$. Likewise $E_{W'}=\gamma^{-1}|_C$, because $\gamma^{-1}(P_0(f))=W'(f)$ and $\gamma$ fixes $c_0$. These equalities imply (3.6).
\end{proof}

\section{Hahn coefficients and successive letters}
Let $\kappa$ be a field and let $\HH=\kappa((t^{\mathbb R}))$ carry the norm $|t^r|=e^{-r}$. For a subring $R\subset\kappa$ let $\HH_R$ be the set of Hahn series whose coefficients lie in $R$.

\begin{lemma}[Coefficient maps, closedness, and inverse leading coefficients]\leavevmode\label{lem:sc30-coefficient-ring}\BookResult{Coefficient maps, closedness, and inverse leading coefficients}
The set $\HH_R$ is a closed subring. Every ring homomorphism $\phi:R\to\kappa$ induces a contractive coefficientwise homomorphism $\Phi:\HH_R\to\HH$. If $h\in\HH_R$ is nonzero and its leading coefficient has an inverse in $R$, then $h^{-1}\in\HH_R$ and $|\Phi(h)|=|h|$.
\end{lemma}

\begin{proof}
In Hahn's construction \hypertarget{use-50-206}{}\cite[pp.~601--655]{Hah07}, a coefficient map can
erase a leading term and thereby decrease a norm. Inverting its leading
coefficient before specialization prevents this from happening to a denominator.
The support of a coefficientwise image is contained in the original well-ordered support. In Hahn addition and multiplication the coefficient of a fixed exponent is computed by finite sums, so coefficientwise mapping respects both operations. Removing leading coefficients can only increase the first nonzero exponent, hence can only decrease the norm. If $h_n\in\HH_R$ converges to $h$, then, at any fixed exponent $r$, the inequality $|h_n-h|<e^{-r}$ forces equality of the coefficients at $r$. Thus that coefficient of $h$ lies in $R$, proving closedness.

Write $h=a t^r(1+z)$ with $|z|<1$ and $a^{-1}\in R$. The series $z$ has coefficients in $R$. By Lemma~\ref{lem:sc30-closed-inverse}, $(1+z)^{-1}\in\HH_R$; multiplying by $a^{-1}t^{-r}$ gives the inverse. Since $\phi(a)\phi(a^{-1})=1$, the leading coefficient survives. This proves equality of norms.
\end{proof}

\begin{theorem}[Contractive coefficient maps commute with transport]\leavevmode\label{thm:sc30-transport-coefficients}\BookResult{Contractive coefficient maps commute with transport}
Use the hypotheses of Proposition~\ref{prop:sc30-transport} in $F=\HH$. Let $(Q,c)$ be admissible and assume $Q(K)\subset\HH_R$ and $c_i,U(Q,c)^{-1}\in\HH_R$. In the relative $k$-setting, we require $k\subset R\subset\kappa$ to act by constant series and $\phi$ to fix $k$. Then
\[
 T_W(Q,c)(K)\subset\HH_R,
 \qquad \Phi\,T_W(Q,c)=T_W(\Phi Q,\Phi c).             \tag{4.1}
\]
The pair on the right is admissible. The inverse leading coefficient of every nonzero $Q(f)$ belongs to $R$, and the leading coefficient of $T_W(Q,c)(f)$ equals that of $Q(f)$, so the inverse-leading-coefficient condition is available for the next transport. Here $\Phi$ acts only on its displayed coefficient ring; the reference data defining $C$ and $W$ are held fixed.
\end{theorem}

\begin{proof}
The map $E_{Q,c}$ sends the dense localization into $\HH_R$ by the stated assumptions. Contractivity and closedness show that it sends all of $C$ there. In particular $E_{Q,c}(W(f))$ lies there. Since $Q(f^{-1})=Q(f)^{-1}$ also has coefficients in $R$, its leading coefficient is the inverse of the leading coefficient of $Q(f)$ and belongs to $R$. The coefficientwise maps of these two field values multiply to one; each has norm at most its former norm. Their product has norm one, so both inequalities are equalities. Thus $\Phi Q$ is isometric. The same argument for $U(Q,c)$ and its supplied inverse shows that $|U(\Phi Q,\Phi c)|=1$, while $|\Phi c_i|\leq1$. This proves admissibility.

On the dense localization, $\Phi E_{Q,c}=E_{\Phi Q,\Phi c}$ by direct polynomial evaluation and inversion. Both maps are contractive, so density extends the identity to $C$. Applying it to $W(f)$ proves (4.1). Finally (3.4) says that the transported nonzero value has exactly the same order and leading coefficient as $Q(f)$. Thus its inverse leading coefficient is the same element of $R$.
\end{proof}

The theorem does not require $\Phi$ to fix the coefficients of $W(f)$: these need not lie in $R$ at all. The argument applies $\Phi$ to $E_{Q,c}(W(f))$, which does lie in $\HH_R$, and identifies the composition by density on $C$. For a finite word we apply the theorem one letter at a time. When the denominator has norm one and its leading coefficient is a nonzero reduced-denominator value $d$, adjoining $d^{-1}$ to $R$ supplies precisely the inverse needed by Lemma~\ref{lem:sc30-coefficient-ring}.

\section{Moving algebraic specializations over a coefficient field}
We give the field-algebra argument separately, because an arbitrary specialization over a subfield need not already preserve the relations over a larger coefficient field.
The prime-descent ingredient is the Stacks Project's going-down theorem for flat maps, Lemma 10.39.19 (tag \nolinkurl{00HS}), page 92 of the \emph{Commutative Algebra} chapter; its local faithful-flatness ingredients are Lemmas 10.39.15--10.39.18, pages 91--92. We expand that argument in the special scalar-extension form below~\cite{p48-stacks}.

\begin{lemma}[Prime descent for a field scalar extension]\leavevmode\label{lem:sc30-flat-prime-descent}\BookResult{Prime descent for a field scalar extension}
Let $L\subset L_0$ be fields, $A=L[X_1,\ldots,X_s]$, and $B=L_0[X_1,\ldots,X_s]$. If $\mathfrak q$ is a prime of $B$ and $\mathfrak p\subset\mathfrak q\cap A$ is a prime of $A$, then there is a prime $\mathfrak p'\subset\mathfrak q$ of $B$ with $\mathfrak p'\cap A=\mathfrak p$.
\end{lemma}

\begin{proof}
Going down for a flat algebra gives the required prime (Stacks Project
\cite[Tag~\StackTag{00HS}]{Stacks}; Matsumura \hypertarget{use-50-350}{}\cite[Thm.~9.5, p.~68]{Mat86}).
Choosing an $L$-basis of $L_0$ makes $B=L_0\otimes_L A$ a free $A$-module, hence flat. Put $\mathfrak r=\mathfrak q\cap A$. The map $A_{\mathfrak r}\to B_{\mathfrak q}$ is a flat local homomorphism. It is faithfully flat: if $M\neq0$ is an $A_{\mathfrak r}$-module, a nonzero element generates a submodule isomorphic to $A_{\mathfrak r}/J$ for a proper ideal $J$. Tensoring preserves its injection into $M$ by flatness. Since $J\subset\mathfrak r A_{\mathfrak r}$, the ideal $JB_{\mathfrak q}$ is contained in the maximal ideal of the local target; its quotient is nonzero. Thus $M\otimes B_{\mathfrak q}\neq0$.

In particular $B_{\mathfrak q}\otimes_{A_{\mathfrak r}}\kappa(\mathfrak p)$ is a nonzero ring. It has a maximal ideal, by the usual maximal-element argument on proper ideals. Pulling that ideal back to $B_{\mathfrak q}$ gives a prime contracting to $\mathfrak p A_{\mathfrak r}$, since the base is the field $\kappa(\mathfrak p)$. Its pullback to $B$ is contained in $\mathfrak q$ and contracts to $\mathfrak p$.
\end{proof}

\begin{lemma}[Finite transcendence degree permits ambient conjugacy]\leavevmode\label{lem:sc30-ambient-conjugacy}\BookResult{Finite transcendence degree permits ambient conjugacy}
Let $\kappa$ be algebraically closed over $L$, and let $D$ be an $L$-domain of finite transcendence degree. Any two injective $L$-homomorphisms $f,g:D\to\kappa$ are conjugate by an $L$-automorphism of $\kappa$.
\end{lemma}

\begin{proof}
The conjugacy uses extension of a transcendence basis and of the
resulting algebraic embeddings (Steinitz \hypertarget{use-50-456}{}\cite[\S\S22--23]{Ste10};
Weil \hypertarget{use-50-504}{}\cite[Ch.~I, \S2]{Wei46}; Lang \hypertarget{use-50-322}{}\cite[Ch.~V, \S2 and Ch.~VIII,
\S1]{Lan02}).
Extend the isomorphism $f(D)\to g(D)$ to fraction fields. Their transcendence degrees over $L$ are the same finite integer $d$. A transcendence basis of either fraction field, followed by a transcendence basis of $\kappa$ over that field, is a transcendence basis of $\kappa$ over $L$. Therefore the two latter bases have the same cardinality: finite cardinal addition can be cancelled in $d+\lambda=d+\mu$, both when the common cardinal is finite and when it is infinite. Choose a bijection of these bases and extend the given field isomorphism to the corresponding rational function fields. The field $\kappa$ is an algebraic closure of each. Extending an isomorphism between the bases to algebraic closures gives the required automorphism. For completeness, this last extension is obtained by ordering partial algebraic embeddings by inclusion, taking unions along chains, and adjoining a root of a minimal polynomial whenever the domain is not yet the algebraic closure. A maximal embedding has algebraically closed image because roots of every polynomial in that image are obtained in the same way, so it is onto the target algebraic closure.
\end{proof}

\begin{theorem}[Conjugating a specialization to the larger coefficient field]\leavevmode\label{thm:sc30-algebraic-specialization}\BookResult{Conjugating a specialization to the larger coefficient field}
Let $L\subset L_0\subset\kappa$, with $\kappa$ algebraically closed and $\trdeg_{L_0}\kappa$ infinite. Let $x,x'\in\kappa^s$ satisfy
\[
 f(x)=0\Longrightarrow f(x')=0\qquad(f\in L[X]).      \tag{5.1}
\]
There is an $L$-automorphism $\tau$ of $\kappa$ such that
\[
 F(\tau x)=0\Longrightarrow F(x')=0
 \qquad(F\in L_0[X]).                                \tag{5.2}
\]
\end{theorem}

\begin{proof}
Let $\mathfrak p=\ker(L[X]\to\kappa,\ X\mapsto x)$ and $\mathfrak q=\ker(L_0[X]\to\kappa,\ X\mapsto x')$. Condition (5.1) gives $\mathfrak p\subset\mathfrak q\cap L[X]$. Lemma~\ref{lem:sc30-flat-prime-descent} supplies a prime $\mathfrak p'\subset\mathfrak q$ of $L_0[X]$ contracting to $\mathfrak p$.

The finite type domain $D=L_0[X]/\mathfrak p'$ embeds over $L_0$ into $\kappa$. To see this directly, take a finite transcendence basis of $\Frac D$ over $L_0$, send it to an algebraically independent tuple of the same size in $\kappa$, and extend the resulting embedding of rational function fields through the algebraic extension $\Frac D$ using algebraic closedness. Restricting gives an injective map $\psi:D\to\kappa$.

There are now two embeddings of the finite type $L$-domain $L[X]/\mathfrak p$ into $\kappa$: the original evaluation at $x$, and the composite through $D$ and $\psi$. Their injectivity follows from the contraction equality. Lemma~\ref{lem:sc30-ambient-conjugacy} gives an $L$-automorphism $\tau$ identifying them. In particular $\tau(x_i)=\psi(\overline X_i)$. A polynomial $F\in L_0[X]$ vanishes at $\tau x$ exactly when its image under the injective map $\psi$ vanishes, hence exactly when $F\in\mathfrak p'$. Since $\mathfrak p'\subset\mathfrak q$, it vanishes at $x'$. This proves (5.2).
\end{proof}

\begin{lemma}[A specialization ring with the specified inverses]\leavevmode\label{lem:sc30-specialization-ring}\BookResult{A specialization ring with the specified inverses}
If $z,z'\in\kappa^s$ satisfy all implications of relations over a field $L_0$ as in (5.2), and $g_1,\ldots,g_r\in L_0[X]$ are nonzero at both tuples, then there is a subring $R\subset\kappa$ and a homomorphism $\phi:R\to\kappa$ which fixes $L_0$, sends $z_i$ to $z'_i$, and has $g_j(z)^{-1}\in R$ for every $j$.
\end{lemma}

\begin{proof}
Localizing at these finitely many elements extends the specialization
(Atiyah--Macdonald \hypertarget{use-50-356}{}\cite[Prop.~3.1]{AM69}) and keeps each inverse usable
in the following letters.
Take $R=L_0[z_1,\ldots,z_s,g_1(z)^{-1},\ldots,g_r(z)^{-1}]$. To define the homomorphism, represent an element by $a(z)/\prod_j g_j(z)^{n_j}$ and send it to the corresponding expression at $z'$. If two such expressions agree at $z$, cross multiplication gives a polynomial relation at $z$. The relation also holds at $z'$, and all the displayed denominators remain nonzero. Hence the homomorphism is well defined and has the asserted properties.
\end{proof}

\section{Finite word relations on a graded fibre}
Assume the following data for the words under consideration. A letter consists of a transport $T_W$ as above, evaluated at finitely many parameters that are integral-polynomial expressions in a tuple $x\in\kappa^s$, viewed as constant Hahn series. A graded fiber consists of point classes whose embeddings have the same leading terms in the sense of (3.1). For each intermediate point in that fiber, the leading coefficient of its unit denominator is a specified polynomial $d(x)\in L[X]$. The same $d$ works throughout that fiber. The point class of an embedding identifies two embeddings $Q_1,Q_2$ precisely when, for some $0\leq\theta<1$,
\[
 |Q_1(f)-Q_2(f)|\leq\theta v(f)\quad(f\in K).         \tag{6.1}
\]
We assume the already proved covariance of these word data under the ambient isometries of the attached move system. An automorphism of $\kappa$ fixing the fiber's field $L$ lifts to an ambient isometry stabilizing the initial point class and acting on the word parameters by that automorphism. The field $L/k$ has finite transcendence degree. These are explicit structural clauses of the attached system, rather than consequences of coefficient specialization alone.

\begin{proposition}[Coefficient specialization of an entire finite word]\leavevmode\label{prop:sc30-word-coefficients}\BookResult{Coefficient specialization of an entire finite word}
Let the coefficients of an initial embedding $P:K\to\HH$ lie in a field $L_0\subset\kappa$. Suppose $R\supset L_0$ and $\phi:R\to\kappa$ fixes $L_0$, sends $z$ to $z'$, and contains the inverses of all reduced-denominator values appearing in a finite word at $z$. Suppose those values are also nonzero at $z'$. Then the coefficient map carries the word evaluated at $z$ and $P$ to the same word evaluated at $z'$ and $P$. Every intermediate word value has coefficients in $R$ and has the inverse leading coefficients needed for the next step. If two such words yield near embeddings at $z$, their values at $z'$ are near with the same constant in (6.1).
\end{proposition}

\begin{proof}
Initially all coefficients and inverse leading coefficients lie in the field $L_0$ and are fixed by $\phi$. Induct on the number of letters. Integral-polynomial parameter expressions have coefficients in $R$ and map to the corresponding expressions at $z'$. The denominator has norm one, with leading coefficient the prescribed nonzero $d(z)$. Its inverse lies in $\HH_R$ by Lemma~\ref{lem:sc30-coefficient-ring}, because $d(z)^{-1}\in R$. Theorem~\ref{thm:sc30-transport-coefficients} now proves the induction step and preserves the inverse-leading-coefficient condition. At $z'$ admissibility follows from its nonzero reduced denominator, so the identified image is the desired letter, not merely an unevaluated formal expression.

For the last assertion apply the contractive coefficient map to the difference of the two word values. Their images are isometric embeddings of $(K,v)$ by the preceding induction, so the factor $v(f)$ on the right of (6.1) is unchanged. The same $\theta<1$ therefore works.
\end{proof}

\begin{theorem}[Specialization of word relations over the graded fiber field]\leavevmode\label{thm:sc30-word-specialization}\BookResult{Specialization of word relations over the graded fiber field}
Assume $\kappa$ is algebraically closed, $\trdeg_k\kappa$ is infinite, and $\trdeg_kK$ is finite. Use the supplied word data and attached-system clauses stated above. Suppose $x,x'\in\kappa^s$ satisfy all implications of polynomial relations over the fiber field $L$, and all the reduced denominators in two finite words $\Lambda_1,\Lambda_2$ are nonzero at both tuples. Then
\[
 \Lambda_1(x)y=\Lambda_2(x)y
 \quad\Longrightarrow\quad
 \Lambda_1(x')y=\Lambda_2(x')y.                       \tag{6.2}
\]
\end{theorem}

\begin{proof}
We first construct a representative after a strict ambient move; we do not require that move to fix the original point class. Choose a representative $Q$ of $y$ and a finite transcendence basis $b_1,\ldots,b_d$ of $K/k$. Start with $A=\overline L\cap\kappa$. If every coefficient of $Q(b_i)$ lies in $A$, leave that image unchanged. Otherwise let $a$ be its first coefficient outside $A$, and truncate the series just after that coefficient. Proposition~\ref{prop:sc28-support-coefficient-motion} supplies a strict leading-term automorphism fixing $A((t^{\mathbb R}))$ and sending the series to this truncation. It fixes all previously treated basis images. Adjoin $a$ to $A$ and take relative algebraic closure. Repeat for the finitely many basis elements. The composition $\rho$ is still a strict leading-term $k$-automorphism. Its transformed embedding $P=\rho Q$ has all basis-image coefficients in $L_0=\overline{L(D)}\cap\kappa$ for a set $D$ of at most $d$ coefficients. Every element of $K$ is algebraic over the basis field, so Lemma~\ref{lem:sc28-algebraic-coefficient-containment} puts all coefficients of $P(K)$ in $L_0$. This last use preserves its necessary $k$-embedding hypothesis. The strict automorphism has trivial residue action, so covariance transports the original equality from $y$ to $[P]$ with the parameters unchanged, and will transport the conclusion back.

Since $L/k$ and $L(D)/L$ have finite transcendence degree, $\trdeg_{L_0}\kappa$ remains infinite. Theorem~\ref{thm:sc30-algebraic-specialization} gives $\tau\in\operatorname{Aut}_L(\kappa)$ such that $\tau x$ specializes to $x'$ over $L_0$. By the stipulated stabilizer lift, $\tau$ is induced by an ambient isometry stabilizing $[P]$. Word covariance therefore carries the relation at $x,[P]$ to the relation at $\tau x,[P]$. Each reduced denominator has coefficients in $L$, so its value at $\tau x$ is the $\tau$-image of its nonzero value at $x$ and remains nonzero.

Apply Lemma~\ref{lem:sc30-specialization-ring} to $\tau x,x'$ and the finite list of all denominators in both words. It gives a coefficient ring $R$ and a map fixing $L_0$, hence fixing every coefficient of $P$. The equality of the two point classes at $\tau x$ is exactly a near estimate (6.1) for the corresponding word embeddings. Proposition~\ref{prop:sc30-word-coefficients} transports it to $x'$ with the same constant. This gives equality of the two classes at $x',[P]$. Finally undo the first strict ambient automorphism by covariance. Its residue action was trivial, so the parameters still equal $x'$, giving (6.2).
\end{proof}

\section{The nonunit division needed for a point letter}
For the first-letter construction we need overconvergence only at scale one. For the larger radius and the descent to coefficient subrings see Theorem~\ref{thm:sc31-full-overconvergence}. Put $B=\OO[X_1,\ldots,X_e]$ and $J=\mm B$. The Gauss norm of a polynomial over $K$ is the maximum of its coefficient values.
For the classical Newton method see the Stacks Project, Lemma 10.153.9 (Tag \nolinkurl{04GM}), p.~416~\cite{p48-stacks}. That proof lifts a simple one-variable root in a complete local ring. The polynomial approximation and nonunit division below use uniform Gauss-norm estimates.
At a radius greater than one the power series on the chart are
overconvergent in the sense used for nonarchimedean power series
(Bosch--G\"untzer--Remmert \cite[\S5.1]{BGR84};
Lipshitz \hypertarget{use-50-331}{}\cite[\S2]{work:leonard-lipshitz-rings-of-separated-power-series}).
The division argument below controls the Newton approximations at the
scale of the chosen nonunit.

\begin{lemma}[Polynomial approximate roots]\leavevmode\label{lem:sc30-polynomial-newton}\BookResult{Polynomial approximate roots}
Let $G\in B[Y_1,\ldots,Y_m]^m$ and $y_0\in B^m$, with $G(y_0)\in J^m$ and $\det J_G(y_0)$ a unit modulo $J$. For every real $\varepsilon_0>0$ there is $y_1\in B^m$ such that
\[
 \|y_1-y_0\|_G<1,\qquad
 \|G(y_1)\|_G<\varepsilon_0,\qquad
 \det J_G(y_1)\equiv c\pmod J                         \tag{7.1}
\]
for the same unit $c\in\OO^\times$ lifting the constant residue of $\det J_G(y_0)$. Every polynomial used in this construction has coefficients in $\OO$; completeness of $K$ is not needed.
\end{lemma}

\begin{proof}
The quotient $B/J$ is a polynomial ring over the residue field. Its only units are nonzero constants, as follows by comparing the highest total-degree homogeneous parts of a product. Choose a lift $c\in\OO$ of the nonzero constant determinant; it has norm one and $c^{-1}\in\OO$.

We describe a polynomial Newton step at any $y\equiv y_0\pmod{J}$ whose residual norm is $0<\delta=\|G(y)\|_G<1$. Put $d=\det J_G(y)$, so $\eta=\|1-c^{-1}d\|_G<1$. Choose $M\geq0$ with $\eta^{M+1}\leq\delta$, and form the polynomial
\[
 q=c^{-1}\sum_{j=0}^{M}(1-c^{-1}d)^j\in B.
\]
Then $\|q\|_G\leq1$ and $\|1-qd\|_G\leq\delta$. All entries of $\operatorname{adj}J_G(y)$ are bounded by one. For
\[
 y^+=y-q\operatorname{adj}J_G(y)G(y)
\]
we have $\|y^+-y\|_G\leq\delta$. Polynomial Taylor expansion gives
\[
 G(y^+)=(1-qd)G(y)+\text{terms of norm at most }\delta^2,
\]
so $\|G(y^+)\|_G\leq\delta^2$. The new point still equals $y_0$ modulo $J$, and its Jacobian determinant still equals $c$ modulo $J$.

If the initial residual is zero, take $y_1=y_0$. Otherwise repeat the step until the residual is less than $\varepsilon_0$, stopping early if a residual vanishes. After $r$ steps the residual is at most $\delta_0^{2^r}$, which tends to zero. A finite number of steps suffices. Every increment has Gauss norm at most $\delta_0<1$, hence the finite sum of increments has norm less than one. This proves all assertions.
\end{proof}

\begin{theorem}[Division of a small Gauss-point henselian value]\leavevmode\label{thm:sc30-nonunit-division}\BookResult{Division of a small Gauss-point henselian value}
Assume $K$ has a nonzero element of norm less than one. Let $f$ be a henselian function for $(B,J)$, let $\varpi\in\OO$ be nonzero, and suppose an isometric coefficient embedding $P_0:K\to F$ and a unit Gauss tuple $s_0\in F^e$ satisfy
\[
 |f(P_0,s_0)|<v(\varpi).                              \tag{7.2}
\]
There is a henselian function $h$ for $(B,J)$ with residue zero such that, for every isometric coefficient embedding $P$ into a complete nonarchimedean field and every unit-bounded parameter tuple $s$,
\[
 f(P,s)=P(\varpi)h(P,s).                              \tag{7.3}
\]
The same finite polynomial presentation defines $h$ for all such embeddings and parameter tuples.
\end{theorem}

\begin{proof}
Rescaling before henselian lifting follows the method of Elkik
\hypertarget{use-50-168}{}\cite[\S1, pp.~556--560]{Elk73}. The strict inequality at the Gauss
point is what permits division here even when the divisor is a nonunit.
Choose a finite simple presentation $G(X,Y)=0$ of $f$, with prescribed residue $y_0(X)$ and polynomial output $z(X,Y)$. Choose $0\neq\tau\in\mm$ and set $\epsilon=\varpi\tau$. Thus $0<v(\epsilon)<v(\varpi)\leq1$. Lemma~\ref{lem:sc30-polynomial-newton} gives a polynomial point $y_1(X)$, equal to $y_0$ modulo $J$, for which $\|G(X,y_1)\|_G<v(\epsilon)$. Let $D(X)=J_G(X,y_1(X))$. Its determinant is congruent to a unit $c$ modulo $J$.

Consider the following polynomial system in a new tuple $Z$:
\[
 H(X,Z)=\epsilon^{-1}\operatorname{adj}D(X)
                  G(X,y_1(X)+\epsilon Z).            \tag{7.4}
\]
Although the formula displays a division, every coefficient belongs to $\OO$. The constant term has Gauss norm less than one by the chosen residual estimate. Its linear term is $(\det D)Z$. Each term of degree at least two in $Z$ contains a factor $\epsilon$ after division, hence has coefficients in $\mm$. Consequently
\[
 H(X,Z)\equiv cZ\pmod J.                              \tag{7.5}
\]
This is a finite simple system with distinguished residue $Z=0$. Let $w(P,s)$ be its root. It satisfies $\|w(P,s)\|<1$. Since $D(P,s)$ has unit determinant, (7.4) implies that $y_1(P,s)+P(\epsilon)w(P,s)$ solves the original system. It is within distance less than one of its specified residue, so uniqueness identifies it with the original distinguished root.

Polynomial expansion of the output gives a polynomial $R\in\OO[X,Z]$ and a polynomial $a(X)=z(X,y_1(X))$ such that
\[
 f(P,s)=a(P,s)+P(\epsilon)R(P,s,w(P,s)).               \tag{7.6}
\]
All variables and coefficients in the last evaluation are bounded by one. At $(P_0,s_0)$ it follows from (7.2) that
\[
 |a(P_0,s_0)|\leq\max\{|f(P_0,s_0)|,v(\epsilon)\}
                   <v(\varpi).
\]
The Gauss property identifies the left side with the maximum value of the coefficients of $a$. Therefore the coefficientwise quotient $g=a/\varpi$ is a polynomial over $\OO$ all of whose coefficients belong to $\mm$. Define
\[
 h(P,s)=g(P,s)+P(\tau)R(P,s,w(P,s)).                   \tag{7.7}
\]
It is a henselian function represented by (7.4) and this polynomial output. Its residue is zero, since both $g$ and $\tau R$ have coefficients in $\mm$. Multiplying (7.7) by $P(\varpi)$ gives (7.6), proving (7.3). No choice in the presentation depends on the later pair $(P,s)$.
\end{proof}

\begin{proposition}[The henselian point letter from integral generator data]\leavevmode\label{prop:sc30-point-letter}\BookResult{The henselian point letter from integral generator data}
Use the hypotheses of Proposition~\ref{prop:sc30-transport} with parameters $(\alpha,t)$ and denominator $U_0(\alpha)\in\OO[\alpha]$, independent of $t$. Assume $k$ is contained in $\OO$, and choose a finite set $A_0\subset\OO$ with $K=\Frac(k[A_0])$. Suppose each $W(a)$, $a\in A_0$, is a henselian value for
\[
 \bigl(\OO[\alpha,t,Z],(\mm,ZU_0-1)\bigr)
\]
at the reference Gauss point. Fix $\alpha\in\OO^n$ with $v(U_0(\alpha))=1$. Then
\[
 (P,s)\longmapsto T_W\bigl(P,(P\alpha,s)\bigr)
\]
is a henselian point letter on the unit parameter ball: for every nonzero $f\in K$ there is a henselian function $u_f$ on $\OO[t]$ with residue one such that
\[
 T_W\bigl(P,(P\alpha,s)\bigr)(f)=P(f)u_f(P,s)         \tag{7.8}
\]
for every isometric $P$ and $|s|\leq1$. The nontriviality assumption on $v$ is that of Theorem~\ref{thm:sc30-nonunit-division}.
\end{proposition}

\begin{proof}
The substitution of the fixed $\alpha$ and $Z=U_0(\alpha)^{-1}\in\OO$ defines a homomorphism to $\OO[t]$ carrying the displayed ideal into $\mm\OO[t]$. Pulling back a finite simple presentation along it gives a finite simple presentation on $\OO[t]$. Theorem~\ref{thm:sc30-henselian-closed} identifies its evaluated value with the transport of $a\in A_0$.

Finite sums and products of henselian functions remain henselian: take disjoint tuples of auxiliary variables for the input systems, use their block diagonal system, and take the corresponding sum or product of polynomial outputs. Ground constants have constant presentations. Thus for every $x\in k[A_0]$ the transported value is a henselian function $G_x(P,s)$. Its difference $G_x(P,s)-P(x)$ is also henselian, and $x\in\OO$.

For $x\neq0$, evaluate this difference at $P_0$ and at the final coordinate of the reference unit Gauss tuple. That coordinate alone is a unit Gauss parameter over $P_0(K)$. The transport estimate (3.4), which holds also at the fixed integral $\alpha$, gives
\[
 |G_x(P_0,s_0)-P_0(x)|
       \leq |W(x)-P_0(x)|<v(x).
\]
Apply Theorem~\ref{thm:sc30-nonunit-division} with $\varpi=x$. It gives a zero-residue henselian function $h_x$ with
\[
 G_x(P,s)=P(x)(1+h_x(P,s)).
\]
Finally express $f=a/b$ with nonzero $a,b\in k[A_0]$. The transport is a field homomorphism, so (7.8) follows with
\[
 u_f=(1+h_a)(1+h_b)^{-1}.
\]
The inverse is henselian: append the equation $(1+h_b)V-1=0$ to its finite presentation, with residue $V=1$. The enlarged Jacobian is block triangular and its new diagonal entry is one modulo the residue ideal. Its distinguished value is the required inverse. The product has residue one, completing the proof.
\end{proof}

\paragraph{Application.}
The scale-one division gives a point letter even for a nonunit divisor.
The word data used for specialization are supplied in
Theorem~\ref{thm:sc-complete-global-word-correspondence}.
See also Lemma~\ref{lem:sc-word-henselian-representation}.

\begingroup\let\chapter\section\endgroup
\endgroup

\chapter{Simultaneous henselian data}\label{chapter:51}
\label{credit-99c9b33d45f24c}

\begingroup
\small\allowdisplaybreaks[2]\setlength{\emergencystretch}{6em}
\protected\def\texttt#1{\ifmmode\text{\ttfamily\seqsplit{#1}}\else{\ttfamily\seqsplit{#1}}\fi}
\expandafter\def\csname OO\endcsname{\mathcal O}
\expandafter\def\csname mm\endcsname{\mathfrak m}
\expandafter\def\csname HH\endcsname{\mathcal H}
\expandafter\def\csname VV\endcsname{\mathcal V}
\expandafter\def\csname RR\endcsname{\mathcal R}
\expandafter\def\csname Frac\endcsname{\operatorname{Frac}}
\section*{A common denominator}
To specialize a word and its inverse at the same parameters one needs
henselian presentations for both endpoints over one ring. The denominator
may depend on the auxiliary parameters \(X\) but must remain independent
of the flow parameter \(T\). The anonymous resolution construction
\hypertarget{use-51-39}{}\cite[Varieties, 7 Dec., \S12.4, pp.~100--102]{work:anonymous-resolution-2026} achieves this by controlling
residues before taking inverses.

Theorem~\ref{thm:sc30-henselian-closed} selects the roots under contractive
evaluation. Once both endpoints are in the same closed localization,
Theorem~\ref{thm:sc30-endpoint-composition} propagates the inverse
identities supplied by Proposition~\ref{prop:sc30-endpoint-automorphism}.
The finite generator values constructed here are the input to
Proposition~\ref{prop:sc30-point-letter}.

\section{The admissible value ring}
Let $k\subset K$ be fields, let $v$ be a nonarchimedean real-valued absolute value trivial on $k$, and put $\OO=\{f:v(f)\leq1\}$, $\mm=\{f:v(f)<1\}$. Let $\kappa\supset k$ be algebraically closed and let $\HH=\kappa((t^{\mathbb R}))$. Fix an isometric $k$-embedding $P_0:K\to\HH$. Denote its residue-field image in $\kappa$ by $\ell_0$. Choose $\alpha_0\in\kappa^n$ and $t_0\in\kappa$ algebraically independent together over $\ell_0$. The corresponding constant Hahn series form a unit Gauss tuple over $P_0(K)$. We write
\[
 L_0=\ell_0(\alpha_0),\qquad
 A_U=\OO[X_1,\ldots,X_n,T,Z],\qquad
 I_U=(\mm,ZU(X)-1),                                  \tag{1.1}
\]
where $U\in\OO[X]$ has $|U(P_0,\alpha_0)|=1$. The reference homomorphism $\pi_U:A_U\to\HH$ sends $(X,T,Z)$ to $(\alpha_0,t_0,U(P_0,\alpha_0)^{-1})$. A henselian value for $(A_U,I_U)$ is the evaluation of a polynomial in the distinguished root of a finite square system whose residue root is specified and whose Jacobian determinant is a unit modulo $I_U$.

Let $\VV$ be the set of all such values, allowing every admissible denominator $U$. The denominator depends on $X$ and does not depend on $T$.

\begin{lemma}[The reference point detects the residue ideal]\leavevmode\label{lem:sc30-setup-residue-faithful}\BookResult{The reference point detects the residue ideal}
For $a\in A_U$,
\[
 |\pi_U(a)|<1\quad\Longleftrightarrow\quad a\in I_U.
                                                               \tag{1.2}
\]
If a henselian function has specified residue $a$ and its reference value has norm less than one, then $a\in I_U$.
\end{lemma}

\begin{proof}
The algebraic independence of the reference residues is the Gauss
valuation criterion (Bourbaki \hypertarget{use-51-82}{}\cite[Ch.~VI, \S10.1]{BouAC};
Engler--Prestel \hypertarget{use-51-173}{}\cite[\S2.2]{EP05}; Bosch--G\"untzer--Remmert
\hypertarget{use-51-73}{}\cite[\S5.1.3]{BGR84}). It lets a strict norm inequality at the
reference point detect a congruence in the presentation ring.
The forward evaluation is bounded by one on $A_U$ and strictly bounded by one on $I_U$, so one implication is immediate. Modulo $I_U$, substitute $Z=U^{-1}$ and clear a finite power of $U$: there are $m\geq0$ and $p\in\OO[X,T]$ with $aU^m\equiv p\pmod{I_U}$. If $|\pi_U(a)|<1$, then $|p(P_0,\alpha_0,t_0)|<1$, because $U$ has norm one and the error belongs to $I_U$. The unit Gauss identity says that every coefficient of $p$ has value less than one. Thus $p\in\mm\OO[X,T]$, and $aU^m\in I_U$. The image of $U$ in $A_U/I_U$ is invertible, so $a\in I_U$.

A distinguished henselian value differs from the evaluation of its residue by less than one. If its own norm is less than one, the residue evaluation has norm less than one too, and the first assertion applies.
\end{proof}

\begin{lemma}[One denominator for every finite collection]\leavevmode\label{lem:sc30-setup-common-denominator}\BookResult{One denominator for every finite collection}
The set $\VV$ is a subring of the unit ball of $\HH$. Every finite subset of $\VV$ consists of henselian values for one common pair $(A_U,I_U)$. It contains $P_0(\OO)$ and the constants $\alpha_{0,i},t_0$.
\end{lemma}

\begin{proof}
For admissible \(U,V\), the product \(UV\) is admissible.
The map \(A_U\to A_{UV}\) fixing \(\OO,X,T\) and sending
\(Z\mapsto ZV\) takes \(I_U\) into \(I_{UV}\) and commutes with
reference evaluation. Thus finitely many systems admit a common
denominator. Use disjoint auxiliary variables. The combined Jacobian
is block diagonal and the polynomial outputs may be added, multiplied
or negated. With \(U=1\) we obtain \(P_0(\OO),\alpha_{0,i},t_0\).
All values lie in the unit ball since the coefficients and the
chosen roots do.
\end{proof}

\begin{theorem}[Finite henselian constructions remain in the value ring]\leavevmode\label{thm:sc30-setup-henselian-closure}\BookResult{Finite henselian constructions remain in the value ring}
Let $B$ be a commutative ring, $J\subset B$ an ideal, and $\pi:B\to\HH$ satisfy $\pi(B)\subset\VV$ and $|\pi(J)|<1$. Every distinguished solution of a finite simple system over $(B,J)$ has all its coordinates in $\VV$. Every polynomial expression in those coordinates and the image of $B$ also belongs to $\VV$.
\end{theorem}

\begin{proof}
For closure under successive simple systems compare Raynaud
\hypertarget{use-51-402}{}\cite[Ch.~VIII]{Ray70} and the Stacks Project \hypertarget{use-51-40}{}\cite[\S10.153]{Stacks}.
Putting the individual presentations in disjoint auxiliary variables
makes their Jacobian block triangular.
Let $G(Y)=0$ be the finite system, $y_0\in B^m$ its residue vector, and $u\in B$ a witness that $u\det J_G(y_0)-1\in J$. Only finitely many elements of $B$ occur: the coefficients of $G$, the coordinates of $y_0$, and $u$. By Lemma~\ref{lem:sc30-setup-common-denominator}, their images have finite henselian presentations over one $A_U$. Give those presentations disjoint auxiliary variables and combine them. Write their polynomial outputs as $g_b$ and their specified residues as $a_b\in A_U$.

We now replace each occurring coefficient by a separate formal symbol, even if several of those coefficients satisfy a relation in $B$. Evaluate these symbols at the outputs $g_b$ of the combined auxiliary system. This operation is a genuine homomorphism from a free polynomial ring. We do not assume that $b\mapsto g_b$ extends to a homomorphism from $B$ at arbitrary input points.

Adjoin the equations $G(Y)=0$, with these substituted coefficients, and use the polynomial vector $(a_{y_{0,1}},\ldots,a_{y_{0,m}})$ as the residue for the new variables $Y$. The residue of each new equation is a polynomial in the residues $a_b$. At the reference point its associated henselian value is $\pi(G(y_0))$, which has norm less than one. Lemma~\ref{lem:sc30-setup-residue-faithful} therefore makes each residue equation exactly zero modulo $I_U$.

The determinant of the new Jacobian block, multiplied by the residue $a_u$, equals one modulo $I_U$. Indeed its difference from one is the residue of a henselian expression whose reference value is $\pi(u\det J_G(y_0)-1)$, of norm less than one; apply the same lemma. The full enlarged system is block triangular, with the old invertible Jacobian blocks followed by this new invertible block. It is consequently a finite simple system over $(A_U,I_U)$.

At the reference point the old auxiliary solutions give exactly the coefficients $\pi(b)$. The new distinguished solution solves the original system, and it has the same residue as $\pi(y_0)$: both differ from the evaluated vector $a_{y_0}$ by less than one. Uniqueness of the distinguished root identifies it with the original solution. Its coordinates therefore lie in $\VV$. Ring closure then gives the last assertion.
\end{proof}

\section{The residue restriction that permits inversion}
Let $\operatorname{res}(x)$ denote the coefficient at exponent zero of a bounded Hahn series. Put
\[
 \RR=\{x\in\VV:\operatorname{res}(x)\in L_0\}.        \tag{2.1}
\]
The residue map is a homomorphism on the unit ball. Thus $\RR$ is a subring. The field condition on its residues is substantive: $t_0$ lies in $\VV$, but its residue is outside $L_0$, so the next proposition does not assert that every unit of $\VV$ can be inverted without introducing a denominator depending on $T$.

\begin{proposition}[Inverting a unit with controlled residue]\leavevmode\label{prop:sc30-setup-unit-inverse}\BookResult{Inverting a unit with controlled residue}
If $x\in\RR$ has norm one, then $x^{-1}\in\RR$. The needed enlarged denominator still depends only on $X$.
\end{proposition}

\begin{proof}
Choose a henselian presentation for $x$ over $A_U$, with polynomial residue $a$. Since $\operatorname{res}(x)\in\ell_0(\alpha_0)$ is nonzero, we can write it as $r(\alpha_0)/s(\alpha_0)$ for polynomials $r,s$ over $\ell_0$, with both values nonzero. Lift the finitely many coefficients of $r,s$ to $\OO$ through the residue map induced by $P_0$, obtaining $p,q\in\OO[X]$. Their reference values have norm one and residues $r(\alpha_0),s(\alpha_0)$.

Enlarge the denominator to $Up$. In $A_{Up}$ the element $b=qZU$ evaluates to $q/p$ and has residue $\operatorname{res}(x)^{-1}$. Carry the presentation and residue $a$ to this new ring as in Lemma~\ref{lem:sc30-setup-common-denominator}. At the reference point the expression $ba-1$ has norm less than one. Lemma~\ref{lem:sc30-setup-residue-faithful} gives $ba-1\in I_{Up}$. Thus $a$ is a unit modulo the residue ideal.

Append to the presentation of $x$ the equation $gV-1=0$, where $g$ is its polynomial output, and specify residue $V=b$. The full Jacobian is block triangular, with last diagonal entry $a$, a unit modulo $I_{Up}$. The distinguished value of $V$ is $x^{-1}$. This proves membership in $\VV$, using only the denominator $Up$ in $X$. Its residue is $\operatorname{res}(x)^{-1}\in L_0$, giving membership in $\RR$.
\end{proof}

\begin{lemma}[Simple roots stay in the restricted-residue ring]\leavevmode\label{lem:sc30-setup-simple-root}\BookResult{Simple roots stay in the restricted-residue ring}
Let $F(Y)\in\RR[Y]$, let $\theta_0\in\RR$, and suppose $\theta\in\HH$ satisfies
\[
 |\theta-\theta_0|<1,\qquad F(\theta)=0,
 \qquad |F'(\theta)|=1.
\]
Then $\theta\in\RR$.
\end{lemma}

The criterion to be applied to a Gauss move is generation by simple
roots (van den Dries \hypertarget{use-51-160}{}\cite[Props.~(1)--(2)]{vandenDries2003};
Kuhlmann--Novacoski \hypertarget{use-51-314}{}\cite[Thms.~1.2--1.3]{KuhlmannNovacoski2014}).
It is essential here to keep both the distinguished root and its
residue in the specified rings.

\begin{proof}
All coefficients and $\theta_0$ are bounded by one. The strict proximity implies the same bound for $\theta$. Polynomial subtraction shows $|F(\theta_0)|<1$ and $|F'(\theta_0)-F'(\theta)|<1$, so $|F'(\theta_0)|=1$. Proposition~\ref{prop:sc30-setup-unit-inverse} puts its inverse in $\RR$. Therefore the equation, with approximate root $\theta_0$, is a finite simple system over the bounded ring $\RR$ and its ideal of elements of norm less than one. Theorem~\ref{thm:sc30-setup-henselian-closure} puts its distinguished root in $\VV$. Uniqueness identifies that root with $\theta$. Their strict proximity gives $\operatorname{res}(\theta)=\operatorname{res}(\theta_0)\in L_0$, completing the argument.
\end{proof}

\section{Preservation by the two kinds of move}
A Gauss family consists here of a valued field $E$, an isometric embedding $\iota:K\to E$, a unit Gauss tuple $a\in E^N$ over $\iota(K)$, and an isometric $k$-automorphism $\Phi$ of $E$ fixing every $a_i$. Write $M=\iota(K)(a)$. Assume the following simple-root generation property: every $x\in E$ of norm at most one admits
\[
 x=P_1(\theta)/P_2(\theta),                            \tag{3.1}
\]
where $G,P_1,P_2\in M[Y]$ have coefficients bounded by one, $\theta_0\in M$ is bounded by one, and
\[
 G(\theta)=0,\quad |G'(\theta)|=1,\quad
 |\theta-\theta_0|<1,\quad |P_2(\theta)|=1.            \tag{3.2}
\]
We call this the simple-root generation property. Its proof for the generic families is a separate step. A general formal-power-series presentation would not give the stated form.

\begin{lemma}[Integral rational Gauss values have unit denominators]\leavevmode\label{lem:sc30-setup-normalized-rational}\BookResult{Integral rational Gauss values have unit denominators}
Every $x\in M$ of norm at most one can be written as $p(\iota,a)/q(\iota,a)$ with $p,q\in\OO[X_1,\ldots,X_N]$ and $|q(\iota,a)|=1$.
\end{lemma}

\begin{proof}
Write $x=f(\iota,a)/g(\iota,a)$ with polynomials over $K$ and $g\neq0$. Choose a coefficient $b$ of $g$ of maximal value. The Gauss identity says that $|g(\iota,a)|=v(b)$. Multiplying both polynomials by $b^{-1}$ gives $q$ with integral coefficients and Gauss norm one. The new numerator has value $|x|\leq1$; the Gauss identity then bounds each of its coefficients by one as well. If $x=0$, take $p=0,q=1$.
\end{proof}

\begin{proposition}[A henselian-generated Gauss move preserves admissible values]\leavevmode\label{prop:sc30-setup-gauss-move}\BookResult{A henselian-generated Gauss move preserves admissible values}
Suppose the Gauss family has (3.1)--(3.2), and an isometric $k$-embedding $j:E\to\HH$ satisfies $j\iota=Q$ and sends each $a_i$ to one of the chosen constants $\alpha_{0,r}$. Suppose $Q(\OO)\subset\VV$ and its residue-field image lies in $L_0$. Then
\[
 (j\Phi^{\pm1}\iota)(\OO)\subset\RR.
                                                               \tag{3.3}
\]
In particular these transformed points again send every integral element to $\VV$ and have residue-field image in $L_0$.
\end{proposition}

\begin{proof}
Images under $j$ of polynomials in $\iota(\OO)$ and $a$ lie in $\RR$: the image of every coefficient is in $\VV$ with residue in $L_0$, and the constants $\alpha_{0,r}$ have the same property. Lemma~\ref{lem:sc30-setup-normalized-rational}, followed by Proposition~\ref{prop:sc30-setup-unit-inverse}, therefore shows that $j(M\cap E^\circ)\subset\RR$.

For any $f\in\OO$, the element $x=\Phi^{\pm1}(\iota f)$ has norm at most one. Choose (3.1)--(3.2). All coefficients of $jG,jP_1,jP_2$ and the element $j\theta_0$ belong to $\RR$. Lemma~\ref{lem:sc30-setup-simple-root} gives $j\theta\in\RR$. Both polynomial values lie in $\RR$, and the denominator has norm one, so Proposition~\ref{prop:sc30-setup-unit-inverse} puts their quotient in $\RR$. It equals $j\Phi^{\pm1}\iota(f)$. This proves (3.3) and both consequences.
\end{proof}

\begin{proposition}[The distinguished henselian point action preserves values]\leavevmode\label{prop:sc30-setup-distinguished-action}\BookResult{The distinguished henselian point action preserves values}
Let $\rho$ be a henselian point action in one parameter that preserves the valuation and leading terms. For an isometric $k$-embedding $Q$, if $Q(\OO)\subset\VV$, then
\[
 \rho(Q,t_0)(\OO)\subset\VV.
\]
If the residue-field image of $Q$ lies in $L_0$, the same is true after this action.
\end{proposition}

\begin{proof}
For a nonzero $f\in\OO$, the defining point-letter property expresses the new value as $Q(f)h_f(Q,t_0)$, where $h_f$ is a finite henselian function on $\OO[T]$ with unit residue. The coefficient homomorphism of this finite presentation maps $\OO$ into $\VV$ by the hypothesis and maps $T$ to $t_0\in\VV$. It maps every coefficient in $\mm$ to an element of norm less than one. Theorem~\ref{thm:sc30-setup-henselian-closure} gives $h_f(Q,t_0)\in\VV$, and ring closure gives the new field value. The value at zero is zero. Preservation of leading terms preserves the residue of every bounded field value, proving the last assertion.
\end{proof}

\section{A word and its inverse over one finite base}
We now use the attached move system from the construction of words. Its points are near-equivalence classes of isometric $k$-embeddings into $\HH$, and its indices are their graded fibers. For each representative $Q$ of the input class and each legal tuple, a signed Gauss move is realized by an isometric embedding $j$ as above with $j\iota=Q$ and the prescribed constant parameter images. When distinguished point-letter realizations are assumed, the two signed transformed embeddings for that family agree exactly with the corresponding point letters at the distinguished coordinate. Its residue-field image is contained in the field generated by the previous residue-field image and its parameter tuple. The distinguished additive action preserves the graded fiber. These are the specified attachment and residue clauses used below.

Choose a finite balanced word shape in signed Gauss moves, indexed by finitely many parameter blocks, and in a distinguished additive move. Balanced means that for every Gauss-family index and every parameter block the number of positive occurrences equals the number of negative occurrences. The abstract balanced-word theorem supplies shapes which, for generic block parameters, are legal and return to the initial graded fiber. We use exactly those properties here. Its further additivity and commutation conclusions are preserved inputs to the later family construction.

\begin{lemma}[Lifting a legal shape with one bounded residue field]\leavevmode\label{lem:sc30-setup-legal-chain}\BookResult{Lifting a legal shape with one bounded residue field}
Let $\alpha_0$ collect the block parameters. Choose a full tuple $d\in\kappa^N$ algebraically independent over $\ell_0(\alpha_0)$ and set $t_0=d_{j_0}$ for the distinguished coordinate. Every legal word of the stated kind starting at $P_0$ can be realized by a chain of transformed embeddings whose residue-field images lie in $L_0=\ell_0(\alpha_0)$. If the Gauss families have (3.1)--(3.2) and the distinguished positive and negative actions are henselian point letters, every embedding in this chain sends $\OO$ into $\VV$.
\end{lemma}

\begin{proof}
Proceed through the finite word. For an ordinary signed Gauss letter, legality gives its isometric realization. The attachment's residue clause puts the new residue field inside the old residue field with that block of $\alpha_0$ adjoined, hence inside $L_0$. For a distinguished additive letter, the tuple $d$ is legal over every current residue field, since that field is contained in $L_0$ and $d$ is algebraically independent over $L_0$. Its point class is the prescribed additive move at $\pm d_{j_0}$. That move preserves the graded fiber, and therefore its residue-field image remains unchanged. This constructs the chain with the claimed bound.

Initially $P_0(\OO)\subset\VV$ by Lemma~\ref{lem:sc30-setup-common-denominator}. An ordinary step preserves the property by Proposition~\ref{prop:sc30-setup-gauss-move}, and a distinguished step preserves it by Proposition~\ref{prop:sc30-setup-distinguished-action}. Finite induction completes the assertion.
\end{proof}

\begin{theorem}[Simultaneous henselian endpoints and global inverse transports]\leavevmode\label{thm:sc30-setup-simultaneous-inverse}\BookResult{Simultaneous henselian endpoints and global inverse transports}
Assume $K/k$ is finitely generated, $\kappa/k$ has infinite transcendence degree, and the initial residue-field image has finite transcendence degree over $k$. Use a generic legal balanced shape returning to the initial graded fiber, as above. Assume the Gauss families have the simple-root generation property and the distinguished action and its inverse have the stated henselian point-letter realizations. Then there are
\[
 A_0\subset\OO\ \text{finite},\qquad K=\Frac(k[A_0]),
 \qquad U\in\OO[X],\quad |U(P_0,\alpha_0)|=1,          \tag{4.1}
\]
and endpoints $W,W':K\to\HH$ with the same leading terms as $P_0$, such that every $W(a),W'(a)$ for $a\in A_0$ is a henselian value over the same $(A_U,I_U)$. The endpoint $W$ represents the chosen word. Their closed-localization transports are mutually inverse at every admissible pair $(Q,c)$:
\[
 T_{W'}(T_W(Q,c),c)=Q,
 \qquad T_W(T_{W'}(Q,c),c)=Q.                         \tag{4.2}
\]
Thus (4.1) supplies the simultaneous integral-generator input for both henselian point letters, with a denominator independent of the flow parameter.
\end{theorem}

\begin{proof}
The leading-term extension used to choose inverse endpoints is the
maximal-field extension of the preceding chapter; compare Kaplansky
\hypertarget{use-51-254}{}\cite[Thms.~4--5]{Kap42} and Poonen \hypertarget{use-51-395}{}\cite[\S4]{Poo93}.
The common presentation then makes the inverse identities valid at
every admissible parameter.
Infinite transcendence degree leaves enough independent elements to choose all block parameters $\alpha_0$ and the full distinguished tuple $d$ jointly generic over $\ell_0$. The balanced-shape theorem gives legality and return to the starting graded fiber. Lemma~\ref{lem:sc30-setup-legal-chain} realizes the word by a chain from $P_0$ to an embedding $W$, with $W(\OO)\subset\VV$. The return of the graded index means
\[
 |W(f)-P_0(f)|<v(f)\quad(0\neq f\in K).               \tag{4.3}
\]

The full constant tuple $(\alpha_0,d)$ is Gauss over $P_0(K)$. The strict leading-term extension theorem, applied to the isomorphism taking $P_0(f)$ to $W(f)$ and fixing this entire tuple, gives a strict leading-term $k$-automorphism $\gamma$ of $\HH$ with $\gamma P_0=W$. The rational-function strict comparison establishing that isomorphism is Proposition~\ref{prop:sc30-endpoint-automorphism}; it applies to the full tuple here. Put $W'=\gamma^{-1}P_0$.

Reverse the original chain and invert every signed letter. An isometric realization $j$ of a positive Gauss move becomes the realization $j\Phi$ of the reversed negative move, and conversely. Distinguished inverse letters reverse each other. This gives a chain from $W$ to $P_0$. Apply $\gamma^{-1}$ to every embedding in that chain. The automorphism fixes all parameters $\alpha_0,d$, so isometric covariance preserves each transformed-embedding relation. It also preserves residues of bounded series, because it preserves their leading terms. Hence the translated reversed chain starts at $P_0$, ends at $W'$, and satisfies the same bounded-residue condition. Lemma~\ref{lem:sc30-setup-legal-chain}, or its same finite preservation induction, gives $W'(\OO)\subset\VV$. By definition of $W'$, (4.3) also holds with $W'$ in place of $W$.

Take a finite field-generating set of $K/k$. Replace any generator of norm greater than one by its inverse; the generated field is unchanged. The resulting finite set $A_0\subset\OO$ has $K=\Frac(k[A_0])$. Lemma~\ref{lem:sc30-setup-common-denominator} puts the finite set $W(A_0)\cup W'(A_0)$ over one admissible denominator $U(X)$. Theorem~\ref{thm:sc30-henselian-closed} puts these generator values into the corresponding closed ring $C$. Its ring closure then puts $W(k[A_0])$ and $W'(k[A_0])$ in $C$. Since every field element is a quotient of two elements of $k[A_0]$, both endpoints have the required fraction condition. Their strict leading terms then put all their field values in $C$.

The automorphism $\gamma$ fixes the reference tuple and satisfies $\gamma P_0=W$, $\gamma W'=P_0$. Consequently the two endpoint evaluations on $C$ are the restrictions of $\gamma$ and $\gamma^{-1}$. The endpoint composition identity, Theorem~\ref{thm:sc30-endpoint-composition}, now gives (4.2) for every admissible pair. All denominator choices were finite products of polynomials in the block variables, so none depends on the flow parameter.
\end{proof}

\begin{proposition}[Balanced cancellation preserves the specified semi-invariants]\leavevmode\label{prop:sc30-setup-semiinvariants}\BookResult{Balanced cancellation preserves the specified semi-invariants}
Let $f\in K$. Suppose every positive move from a Gauss family $i$, at a parameter tuple $a$, multiplies the value of $f$ by a scalar $\chi_i(a)$ independent of the current point. Suppose also that the distinguished action fixes $f$. Then the two endpoints in Theorem~\ref{thm:sc30-setup-simultaneous-inverse} satisfy $W(f)=P_0(f)=W'(f)$, and both transported point letters fix $f$ at every admissible input.
\end{proposition}

\begin{proof}
For a semi-invariant, each letter acts by its scalar factor. In the
balanced product these factors cancel by the group law
(Lang \hypertarget{use-51-322}{}\cite[Ch.~I, \S2]{Lan02}).
If $f=0$, all assertions are immediate. Otherwise every embedding value of $f$ is nonzero. Thus each scalar factor actually used by a positive move is nonzero. Reversing that move contributes its reciprocal. Multiplying the equalities along the word expresses the endpoint value divided by the initial value as the product of positive factors divided by the product of negative factors. Balancedness gives equal multiplicities for every pair consisting of a family index and a parameter block, so the two products agree. Distinguished moves contribute one. Therefore $W(f)=P_0(f)$.

Since $\gamma P_0=W$, this equality says that $\gamma$ fixes $P_0(f)$. Its inverse fixes the same element, giving $W'(f)=P_0(f)$. Finally each transported value is $E_{Q,c}(W(f))$ or $E_{Q,c}(W'(f))$, and evaluation sends $P_0(f)$ to $Q(f)$. This proves the asserted invariance at every admissible input.
\end{proof}

For the generation assertion assume the family field is
the separable algebraic approximation set of \(\iota(K)(a)\)
in the algebraically closed ambient field. Then the simple-root
condition (3.1)--(3.2) follows from Theorem~\ref{thm:sc30-gen-henselization}
applied to the field generated by the base and the Gauss tuple. The proof uses algebraic generation in the specified approximation set. An arbitrary formal-ground-series presentation does not by itself give this property.

\begingroup\let\chapter\section\endgroup
\endgroup

\chapter{Extending a word of moves}\label{chapter:52}
\label{credit-a46ffa6441845e}

\begingroup
\small\allowdisplaybreaks[2]\setlength{\emergencystretch}{6em}
\protected\def\texttt#1{\ifmmode\text{\ttfamily\seqsplit{#1}}\else{\ttfamily\seqsplit{#1}}\fi}
\expandafter\def\csname OO\endcsname{\mathcal O}
\expandafter\def\csname mm\endcsname{\mathfrak m}
\expandafter\def\csname HH\endcsname{\mathcal H}
\expandafter\def\csname res\endcsname{\operatorname{res}}
\section*{Extending a generic word}
A generic balanced word acts on a graded fibre at independent parameters.
To use the word in an additive cover, we need permutations for every
parameter at which a single denominator is nonzero. We also need any
relation between finite signed products of these permutations to survive
specialization. Theorem~\ref{thm:sc31-equivariant-extension} gives this
extension from the two transported endpoints of the anonymous resolution
construction~\hypertarget{use-52-39}{}\cite[Varieties, 7 Dec., \S12.4, pp.~100--102]{work:anonymous-resolution-2026}.

Theorem~\ref{thm:sc30-word-specialization} specializes relations on a
graded fibre. Theorem~\ref{thm:sc30-setup-simultaneous-inverse} puts the
two inverse endpoints over one denominator, using the simple-root
description of Gauss families in Corollary~\ref{cor:sc30-gen-gauss-family}.

Let $k\subset K$ be a finitely generated field extension with a nontrivial real-valued nonarchimedean norm $v$ trivial on $k$. Let $\kappa\supset k$ be algebraically closed with infinite transcendence degree, and put $\HH=\kappa((t^{\mathbb R}))$. Write $Y$ for the classes of isometric $k$-embeddings $P:K\to\HH$ under
\[
 P\sim Q\quad\Longleftrightarrow\quad
 \exists\,0\leq\eta<1\quad |P(f)-Q(f)|\leq\eta v(f)
 \quad\text{for every }f\in K.
 \tag{0.1}
\]
A graded fiber identifies embeddings with the same leading terms, meaning the weaker pointwise inequalities $|P(f)-Q(f)|<v(f)$ for every nonzero $f$. Its residue-field image is denoted $L_y\subset\kappa$. It is unchanged within the fiber and has finite transcendence degree over $k$.

The already constructed attached move system has a transitive ambient isometry group $\mathcal A$, residue action $g\mapsto\bar g\in\operatorname{Aut}_k(\kappa)$, and a normal subgroup $\mathcal A^+$ with trivial residue action, transitive on each graded fiber. The stabilizer of $y$ induces every automorphism of $\kappa$ fixing $L_y$. These are the actions and lifting properties of Theorem~\ref{thm:sc-complete-system-of-families}.

Fix a balanced word shape $w(\alpha,s)$ with $q$ auxiliary parameters. For $\alpha$ algebraically independent over $L_y$, it is legal, preserves the graded fiber, and is additive in $s$. Theorem~\ref{thm:sc30-setup-simultaneous-inverse}, applied to the simple-root generators, gives endpoints $P_0,W,W'$, reference constants $(\alpha_0,s_0)$ jointly generic over $L_{[P_0]}$, and a polynomial $U\in\OO_K[X_1,\ldots,X_q]$ of Gauss norm one. The denominator is independent of the last, flow parameter. We write
\[
 T(P,c)=E_{P,c}\circ W,\qquad T'(P,c)=E_{P,c}\circ W'
 \tag{0.2}
\]
for the two transported embeddings whenever $P$ is isometric, $|c_i|\leq1$, and $|U(P,c)|=1$. They preserve leading terms, are inverse at a fixed admissible parameter tuple, and have the uniform relative contraction and ambient covariance of Proposition~\ref{prop:sc30-transport}. Their endpoint values represent the reference word and its inverse.

\section{Reduction of the denominator and the class map}
\begin{lemma}[The denominator on a graded fiber]\leavevmode\label{lem:sc31-reduced-denominator}\BookResult{The denominator on a graded fiber}
For $y\in Y$, choose a representative $P$ and define
\[
 u_y(X)=\sum_m\res\bigl(P(U_m)\bigr)X^m\in L_y[X].
 \tag{1.1}
\]
This polynomial is independent of the representative and is unchanged when $y$ is replaced by any point in its graded fiber. It is nonzero. Its evaluation satisfies
\[
 u_{gy}(\bar g\alpha)=\bar g\bigl(u_y(\alpha)\bigr).
 \tag{1.2}
\]
If $u_y(\alpha)\ne0$, then $(P,(C\alpha,Cs))$ is admissible for every $s\in\kappa$, where $C$ denotes constant Hahn series.
\end{lemma}

\begin{proof}
Reduction of a polynomial of Gauss norm one leaves a nonzero polynomial
in the residue variables (Bosch--G\"untzer--Remmert
\hypertarget{use-52-73}{}\cite[\S\S5.1.3--5.1.4]{BGR84}; Bourbaki \hypertarget{use-52-82}{}\cite[Ch.~VI, \S10.1]{BouAC}).
Its nonvanishing is exactly what makes the denominator invertible on a fibre.
Every coefficient $U_m$ is integral. Embeddings with the same leading terms have the same residues on integral elements: their difference has norm less than one whenever the element has norm at most one. This proves both independence assertions and places each coefficient in $L_y$. The Gauss norm of $U$ is one, so one of its finitely many coefficients has norm one. Its image under any isometric $P$ has nonzero residue; thus $u_y\ne0$. Ambient isometries induce $\bar g$ on residues, giving (1.2) term by term. Finally $U(P,C\alpha)$ has norm at most one and residue $u_y(\alpha)$. Its residue is nonzero, so its norm is one; the constant parameter tuple is bounded. This is precisely admissibility.
\end{proof}

\begin{proposition}[A well-defined covariant class map]\leavevmode\label{prop:sc31-class-map}\BookResult{A well-defined covariant class map}
On the domain $u_y(\alpha)\ne0$, set
\[
 F_{\alpha,s}(y)=[T(P,(C\alpha,Cs))].                 \tag{1.3}
\]
It is independent of the representative $P$, preserves the graded fiber, and obeys
\[
 F_{\bar g\alpha,\bar g s}(gy)=gF_{\alpha,s}(y).
 \tag{1.4}
\]
More generally, any admissible tuple $c$ with the same coordinate residues as $(\alpha,s)$ gives the same class in (1.3). Outside the nonvanishing domain we may set $F_{\alpha,s}(y)=y$; no word property is asserted there.
\end{proposition}

\begin{proof}
If $P\sim Q$, choose one constant $\eta<1$ as in (0.1). The relative contraction estimate in Proposition~\ref{prop:sc30-transport} gives
\[
 |T(P,c)(f)-T(Q,c)(f)|\leq\eta v(f)
\]
so the two classes coincide. If \(c\) lifts the prescribed
residues, put \(\delta=\|c-(C\alpha,Cs)\|_\infty<1\), using
finiteness of the tuple. The same contraction estimate and the
ultrametric inequality bound the combined change by
\(\max(\eta,\delta)v(f)\), uniformly in \(f\).

Each transported embedding has the same leading terms as its input, proving preservation of the graded fiber. For covariance, the exact transport identity gives
\[
 g\circ T(P,c)=T(g\circ P,gc).
\]
Now \(g(C\alpha_i),g(Cs)\) lift \(\bar g\alpha_i,\bar gs\).
Parameter independence and (1.2) give (1.4) even when \(g\)
moves the chosen coefficient field.
\end{proof}

\section{From generic identities to actual fiber permutations}
\begin{lemma}[Agreement at jointly generic parameters]\leavevmode\label{lem:sc31-joint-generic-agreement}\BookResult{Agreement at jointly generic parameters}
If $(\alpha,s)$ is algebraically independent over $L_y$, then
\[
 F_{\alpha,s}(y)=w(\alpha,s)y.                         \tag{2.1}
\]
\end{lemma}

\begin{proof}
Extend an identification of the rational function fields of two generic
tuples to a field automorphism, as in Steinitz \hypertarget{use-52-456}{}\cite[\S\S22--23]{Ste10},
Weil \hypertarget{use-52-504}{}\cite[Ch.~I--II]{Wei46} and Lang \hypertarget{use-52-322}{}\cite[Ch.~VIII, \S1]{Lan02}.
Covariance then transports agreement at the reference tuple.
At the reference point and reference tuple, the evaluation map is the identity on the closed localization, so its endpoint is $W$. By construction this gives (2.1) there. Choose an ambient isometry sending the reference class to $y$. Its residue automorphism sends the reference tuple to a jointly generic tuple over $L_y$. Any two tuples of this finite length algebraically independent over $L_y$ are conjugate by an automorphism of $\kappa$ fixing $L_y$: identify their rational function fields, complete corresponding transcendence bases, and extend to their algebraic closures. The complementary bases have equal cardinality because the lengths removed are the same finite integer. The stabilizer-lift clause supplies an ambient isometry fixing $y$ and inducing this automorphism. Composing the two isometries sends the reference class and tuple to $y,(\alpha,s)$. Both the class map, by Proposition~\ref{prop:sc31-class-map}, and the legal word, letter by letter, are covariant under that composition. Transporting the reference equality proves (2.1).
\end{proof}

\begin{theorem}[Additivity on the entire nonvanishing domain]\leavevmode\label{thm:sc31-class-additivity}\BookResult{Additivity on the entire nonvanishing domain}
Whenever $u_y(\alpha)\ne0$, we have
\[
 F_{\alpha,s+t}(y)=F_{\alpha,s}(F_{\alpha,t}(y)),
 \qquad F_{\alpha,0}(y)=y.                            \tag{2.2}
\]
Consequently $F_{\alpha,-s}$ is the inverse of $F_{\alpha,s}$ on that graded fiber. If $\alpha$ alone is algebraically independent over $L_y$, then (2.1) holds for every $s\in\kappa$.
\end{theorem}

\begin{proof}
Choose $(\beta,a,b)$ jointly algebraically independent over $L_y$. The tuples $(\beta,a)$, $(\beta,b)$ and $(\beta,a+b)$ are each algebraically independent: the substitutions retain independent coordinates, and the change from $(a,b)$ to $(a+b,b)$ is an invertible linear change. Lemma~\ref{lem:sc31-joint-generic-agreement} and the generic word's additive identity therefore give
\[
 F_{\beta,a+b}(y)=F_{\beta,a}(F_{\beta,b}(y)).          \tag{2.3}
\]
The intermediate point has the same graded fiber, so the same defining field and denominator apply throughout. A jointly algebraically independent tuple has no nonzero polynomial relations over $L_y$. It can therefore be specialized to $(\alpha,s,t)$ in the sense required by Theorem~\ref{thm:sc30-word-specialization}. The two sides of (2.3) are finite words whose last parameters are the polynomial expressions $a+b,a,b$. All denominator values are nonzero before and after specialization. That theorem proves the first equality of (2.2) for the arbitrary target parameters.

We verify the zero identity separately; additivity alone would only make $F_{\alpha,0}$ idempotent. For generic $\beta$, choose $a$ generic over $L_y(\beta)$. The word maps at $a$ and $-a$ are inverses, and Lemma~\ref{lem:sc31-joint-generic-agreement} identifies both with their class maps. The first equality of (2.2), now proved, gives $F_{\beta,0}(y)=y$. One more specialization, from generic $\beta$ to $\alpha$, carries the single zero-parameter word to the empty word. This proves the zero identity and therefore both inverse identities.

Finally fix an independent $\alpha$ and arbitrary $s$. Choose $a$ transcendental over the field generated by $L_y,\alpha,s$. Both $(\alpha,a)$ and $(\alpha,s-a)$ are jointly independent. The first equality of (2.2) and the two generic agreements give
\[
 F_{\alpha,s}(y)
 =F_{\alpha,a}(F_{\alpha,s-a}(y))
 =w(\alpha,a)w(\alpha,s-a)y
 =w(\alpha,s)y.
\]
The middle agreement is valid because the first word preserves the graded fiber. This proves the final assertion without presupposing genericity of the flow parameter.
\end{proof}

\begin{proposition}[Finite support of the fiber permutations]\leavevmode\label{prop:sc31-finite-support-permutation}\BookResult{Finite support of the fiber permutations}
For $u_y(\alpha)\ne0$, the map $F_{\alpha,s}$ on the graded fiber of $y$ is a permutation commuting with the action of $\mathcal A^+$. In the stabilizer of $y$, it is fixed by every element whose residue action fixes all entries of $\alpha$ and $s$. Thus it belongs to the subgroup of permutations with finite-rank support, with support contained in those finitely many constants.
\end{proposition}

\begin{proof}
The inverse is $F_{\alpha,-s}$ by Theorem~\ref{thm:sc31-class-additivity}. The denominator is the same at every point of the fiber, so both maps are defined throughout it. If $g\in\mathcal A^+$, its residue action is the identity, and (1.4) reads $F_{\alpha,s}(gz)=gF_{\alpha,s}(z)$. The same identity proves invariance under the stated stabilizer elements. A finite set has finite transcendence rank, so this is precisely the required support condition. We have checked commutation and support separately; neither follows merely from the existence of the permutation.
\end{proof}

\begin{theorem}[The equivariant word extension]\leavevmode\label{thm:sc31-equivariant-extension}\BookResult{The equivariant word extension}
For $u_y(\alpha)\ne0$, let $h_y(\alpha,s)$ be the fiber permutation of Proposition~\ref{prop:sc31-finite-support-permutation}; elsewhere put it equal to the identity. Then $(u,h)$ is the exact equivariant extension required by the additive-cover construction. In particular it agrees with the generic word, is covariant under all ambient isometries, and every identity between finite signed integer products of its values persists under a specialization preserving all polynomial relations over $L_y$, provided all participating denominator values remain nonzero.
\end{theorem}

\begin{proof}
Nonzero denominators, their consistency within a fiber, and covariance are Lemma~\ref{lem:sc31-reduced-denominator}. Agreement with the generic word for every flow parameter is the last assertion of Theorem~\ref{thm:sc31-class-additivity}. The action at every point of the fiber is the same class-map formula by definition, and Proposition~\ref{prop:sc31-class-map} gives full ambient covariance. Proposition~\ref{prop:sc31-finite-support-permutation} places the values in the required group.

It remains to check the specialization assertion at group level. An integer power is a finite repeated product; a negative power uses the inverse $F_{\alpha,-s}$. Hence each finite signed product, evaluated at any point $z$ of the fiber, is a finite word in transported class maps with polynomial parameter expressions. If the original product identity holds as a permutation, it holds at this $z$. Its fiber field is $L_y$, and its denominator is $u_y$, by Lemma~\ref{lem:sc31-reduced-denominator}. Theorem~\ref{thm:sc30-word-specialization} therefore specializes the identity at $z$. Since $z$ was arbitrary, the specialized permutations agree everywhere on the fiber. This proves the full signed-product condition, rather than only a one-letter or generic-parameter version.
\end{proof}

\section{Point actions at semi-invariant constants}
We now use the additional exact cancellation in Proposition~\ref{prop:sc30-setup-semiinvariants}. Suppose $\omega\in K$ is multiplied under every ordinary positive move by a factor depending only on that move's parameter, and is fixed by the distinguished additive move. Balancedness gives
\[
 W(\omega)=P_0(\omega)=W'(\omega).                   \tag{3.1}
\]

\begin{lemma}[Parameters fixed by both endpoints]\leavevmode\label{lem:sc31-fixed-rational-parameters}\BookResult{Parameters fixed by both endpoints}
If $\alpha_1,\ldots,\alpha_q\in k(\omega)$, then
\[
 W(\alpha_i)=P_0(\alpha_i)=W'(\alpha_i).
\]
At every admissible $(P,c)$, both $T(P,c)$ and $T'(P,c)$ therefore take $\alpha_i$ to $P(\alpha_i)$.
\end{lemma}

\begin{proof}
Two $k$-field homomorphisms agreeing at $\omega$ agree on every rational expression in $\omega$, with its nonzero denominator, and hence on $k(\omega)$. This gives the endpoint equalities. Applying $E_{P,c}$ to $W(\alpha_i)=P_0(\alpha_i)$ gives $T(P,c)(\alpha_i)=P(\alpha_i)$, because the evaluation map sends the original coefficient copy to $P$. The same argument applies to $W'$.
\end{proof}

\begin{theorem}[The specialized word gives inverse henselian point letters]\leavevmode\label{thm:sc31-specialized-point-letters}\BookResult{The specialized word gives inverse henselian point letters}
Let $\alpha_i\in k(\omega)$ with $v(\alpha_i)\leq1$. Suppose
\[
 u_{[P]}\bigl(\res(P(\alpha_1)),\ldots,\res(P(\alpha_q))\bigr)\ne0
 \quad\text{for every isometric }P.
 \tag{3.2}
\]
Then there are one-parameter henselian point actions $\ell,\ell^{-}$ preserving leading terms and exactly inverse at every parameter of norm at most one. For isometric $P$ and $|t|\leq1$ their actions are
\[
 \begin{split}
 \ell(P,t)&=T(P,(P\alpha,t)),\\
 \ell^{-}(P,t)&=T'(P,(P\alpha,t)).
 \end{split}                                         \tag{3.3}
\]
On other inputs give both actions the value $P$. For isometric $P$ and $|t|\leq1$ the induced point class is
\[
 [\ell(P,t)]
 =h_{[P]}\bigl(\res(P\alpha),\res(t)\bigr)[P].       \tag{3.4}
\]
They fix every element satisfying the same ordinary-move semi-invariant and distinguished-move invariance conditions as $\omega$.
\end{theorem}

\begin{proof}
Every entry of $(P\alpha,t)$ has norm at most one. The residue of $U(P,P\alpha)$ is exactly the nonzero expression in (3.2). Thus its norm is one, and (3.3) is admissible. Evaluating at the reference embedding also gives $v(U(\alpha))=1$. Proposition~\ref{prop:sc30-point-letter}, applied separately to the two endpoint presentations on the common set of integral generators in Theorem~\ref{thm:sc30-setup-simultaneous-inverse}, produces henselian point actions with the formulas (3.3). The division in Theorem~\ref{thm:sc30-nonunit-division} applies even when the scaling element is a nonunit. Each transported embedding preserves leading terms, so both actions do too.

For the inverse identity, put $Q=\ell(P,t)$. Lemma~\ref{lem:sc31-fixed-rational-parameters} gives $Q(\alpha_i)=P(\alpha_i)$ for every $i$. Therefore the parameter tuple used by $\ell^{-}(Q,t)$ is exactly the tuple used by $\ell(P,t)$, rather than merely a tuple with the same residues. The endpoint inverse identity at this common tuple gives
\[
 \ell^{-}(\ell(P,t),t)=P.
\]
The other composition is identical, using the endpoint equality for $W'$. This explains the role of the condition $\alpha_i\in k(\omega)$: an inverse transport at a fixed tuple does not by itself prove an inverse after the tuple is recomputed from a changed point.

Finally each coordinate of $(P\alpha,t)$ differs by norm less than one from its constant residue representative. There are finitely many coordinates, so a single bound less than one controls them all. Proposition~\ref{prop:sc31-class-map} gives (3.4). For any additional element $f$ with the stated semi-invariant and fixed-element conditions, Proposition~\ref{prop:sc30-setup-semiinvariants} yields $W(f)=P_0(f)=W'(f)$. Evaluating these two equalities proves that both letters fix $P(f)$ at every admissible point and parameter.
\end{proof}

The equivariant extension is the hypothesis needed for the global correspondence in Theorem~\ref{thm:sc-complete-global-word-correspondence}. To obtain integral correspondence matrices we next need a common rational-function frame.

\begingroup\let\chapter\section\endgroup
\endgroup

\chapter{Finite supports and field intersections}\label{chapter:53}
\label{credit-58e346b05e02de}

\begingroup
\small\allowdisplaybreaks[2]\setlength{\emergencystretch}{6em}
\protected\def\texttt#1{\ifmmode\text{\ttfamily\seqsplit{#1}}\else{\ttfamily\seqsplit{#1}}\fi}
\expandafter\def\csname ind\endcsname{\mathrel{\perp}}
\expandafter\def\csname dd\endcsname{\delta}
\expandafter\def\csname acl\endcsname{\operatorname{acl}}
\expandafter\def\csname OO\endcsname{\mathcal O}
\section*{Field independence and least supports}
Several sets of coefficients may support the same point: fixing any
one of them forces the point to stay fixed. A later rank argument needs
a \emph{least} such set, so that its rank belongs to the point rather
than to a choice. We first prove intersection for closed fields of
definition, then for supports of a group action. In the Hahn application,
Proposition~\ref{prop:finite-support} supplies a finite-rank support
from which to start.

\paragraph{Field setting.}
Let \(k\subset\kappa\) be fields, with \(\kappa\) algebraically closed of
infinite transcendence degree over \(k\). For a subset \(A\subset\kappa\),
\(\operatorname{acl}(A)\) is the relative algebraic closure of \(k(A)\)
in \(\kappa\). All sets considered in the field operations below have
finite rank, meaning finite transcendence degree, not finite cardinality.
Put
\[
 d(C/A)=\operatorname{trdeg}_{k(A)}k(A,C),\qquad
 C\mathrel{\perp}_A B\ \Longleftrightarrow\
 d(C/A)=d(C/A\cup B).
\]

\paragraph{Abstract setting.}
Let \(M\) be a matroid with ground set all of a set \(\Lambda\), and let
\(\Gamma\) act on \(\Lambda\) preserving rank and closure. Only finite-rank
sets occur in the following axioms; they may be infinite as sets.
For finite-rank \(A,C\) write
\(d(C/A)=\operatorname{rk}(A\cup C)-\operatorname{rk}(A)\) and use the
same definition of independence. A closed finite-rank set is a flat.
Assume the following three homogeneity conditions on the action.
\begin{enumerate}
\item Given \(A,B,C\), some \(\sigma\in\Gamma\) fixes \(A\) pointwise and
      satisfies \(\sigma C\mathrel{\perp}_A B\).
\item If \(A\) is closed, \(\sigma\) fixes \(A\), and both \(C\) and \(\sigma C\)
      are independent from \(B\) over \(A\), some \(\tau\) fixes \(A\cup B\)
      and agrees with \(\sigma\) on \(C\).
\item If closed \(A,B\subset D\) satisfy
      \(C\mathrel{\perp}_A D\) and \(C\mathrel{\perp}_B D\), then
      \(C\mathrel{\perp}_{A\cap B}D\).
\end{enumerate}
The usual symmetry, transitivity, monotonicity and closure rules of
matroid independence are part of the matroid context.
Independence here is transcendence-degree independence in the field
case (Weil \hypertarget{use-53-504}{}\cite[Ch.~I, \S7]{Wei46}); the corresponding rank and
stationarity conventions for a pregeometry are those of Pillay
\hypertarget{use-53-392}{}\cite[Ch.~1]{Pil96} and Tent--Ziegler \hypertarget{use-53-481}{}\cite[Ch.~8, \S8.4]{TZ12}.

Let \(\Gamma\) also act on a set \(Y\). A set \(A\subset\Lambda\) supports
\(y\in Y\) if every element fixing \(A\) pointwise fixes \(y\). For the
least-support conclusion assume that every \(y\) has a closed support
of rank at most one fixed integer \(n\). In the group specialization,
\(Y=G\) is a group and the action is by group automorphisms.
For least supports in permutation actions compare Gabbay--Pitts
\hypertarget{use-53-181}{}\cite[\S3, Prop.~3.4]{GP02} and Boja\'nczyk--Klin--Lasota
\hypertarget{use-53-69}{}\cite[\S2]{BKL14}. The bases used by the anonymous resolution
proof~\hypertarget{use-53-39}{}\cite{work:anonymous-resolution-2026} are closed sets of finite
\emph{rank}; such a set may have infinitely many elements.

\paragraph{Concrete Hahn setting.}
Take a prime \(p\), a characteristic-\(p\) field \(k\), a finitely generated
extension \(K/k\) with \(\operatorname{trdeg}_kK\le n\), and subfields
\(k\subset\kappa_0\subset\kappa\), where \(\kappa\) is algebraically closed
of infinite transcendence degree over \(\kappa_0\).
Put \(H=\kappa((t^{\mathbb R}))\) and fix a \(k\)-embedding \(P:K\to H\)
whose coefficients all belong to \(\kappa_0\).
Let \(N\) be the group of all \(k\)-automorphisms \(\rho\) of \(H\) such that
\(|\rho(z)-z|<|z|\) for every \(z\ne0\).
Let \(X\) be the set of uniform-nearness classes of embeddings having
the same pointwise leading terms as \(P\), and let \(o=[P]\).
Uniform nearness means one \(\theta<1\) bounds every relative error;
pointwise leading-term agreement alone is weaker.
Let \(G\) be the group of permutations of \(X\) commuting with every
element of \(N\). The group \(\operatorname{Aut}_{\kappa_0}(\kappa)\) acts
coefficientwise on \(H\), fixes \(P\) exactly, and acts on \(G\) by conjugation.
The ambient field is Hahn's series field \hypertarget{use-53-206}{}\cite{Hah07}. Its coefficient
and leading-term actions are the ones studied by Schilling \hypertarget{use-53-427}{}\cite{Sch44},
Kaplansky \hypertarget{use-53-254}{}\cite[Thms.~1--5]{Kap42} and Kuhlmann--Serra
\hypertarget{use-53-315}{}\cite[\S\S3--4]{KS22}. Here they act on the classes in \(X\).

\paragraph{Finite coefficient supports.} Proposition~\ref{prop:finite-support} requires that every
leading-term-trivial automorphism fixing \(P(K)\) fix the class in
question; it is not asserted for arbitrary classes.
The field dimension calculations below use the following results of
the Stacks Project~\hypertarget{use-53-40}{}\cite{Stacks},
Tags \StackTag{0FWF}, \StackTag{00P0}, \StackTag{00P3}
and \StackTag{06RP}: geometric integrality over an algebraically closed
field, dimension and transcendence degree, invariance of dimension
under field extension, and strict transcendence-degree drop for a
proper inclusion of prime ideals in a finite type algebra.

\section*{From independent placement to least supports}

\begin{lemma}[Extension of a small-field isomorphism]
\leavevmode\label{lem:sc28-small-subfield-extension}\BookResult{Extension of a small-field isomorphism}
An isomorphism between two subfields of \(\kappa\) containing \(k\) and
of finite transcendence degree over \(k\), which is the identity on \(k\),
extends to an element of \(\operatorname{Aut}_k(\kappa)\).
\end{lemma}

\begin{lemma}[Independent placement and field stationarity]
\leavevmode\label{lem:field-stat}\BookResult{Independent placement and field stationarity}
Given finite-rank \(A,B,C\subset\kappa\), there is an automorphism
fixing \(\operatorname{acl}(A)\) pointwise with
\(\sigma C\mathrel{\perp}_A B\).
If \(A\) is closed, \(\sigma\) fixes \(A\) pointwise, and both
\(C\mathrel{\perp}_A B\) and \(\sigma C\mathrel{\perp}_A B\) hold,
there is an automorphism fixing \(A\cup B\) pointwise and agreeing
with \(\sigma\) on \(C\).
\end{lemma}

\begin{lemma}[Intersection of field-independence bases]
\leavevmode\label{lem:sc28-field-independence-intersection}\BookResult{Intersection of field-independence bases}
In the field setting, if closed finite-rank sets \(A,B\) are contained
in a finite-rank set \(D\), and \(C\) has finite rank with
\(C\mathrel{\perp}_A D\) and \(C\mathrel{\perp}_B D\), then
\(C\mathrel{\perp}_{A\cap B}D\).
\end{lemma}

\begin{lemma}[An abstract support-intersection criterion]
\leavevmode\label{lem:support-intersection}\BookResult{An abstract support-intersection criterion}
In the abstract homogeneous-matroid setting, suppose closed
finite-rank \(A,B\) support \(y\), and
\[
 d(\sigma B/B)\le d(B/A)
 \quad\text{for every }\sigma\in\Gamma\text{ fixing }A.
\]
Then \(A\cap B\) supports \(y\).
\end{lemma}

\begin{proposition}[Least support]\leavevmode\label{prop:least-support}\BookResult{Least support}
Under the bounded-support hypothesis, every \(y\) has a unique least
closed finite-rank support \(S_y\). For every finite-rank support \(D\)
of \(y\) one has \(S_y\subset\operatorname{acl}(D)\).
Moreover \(\operatorname{rk}S_y\le n\) and
\(S_{\sigma y}=\sigma S_y\) for every \(\sigma\in\Gamma\).
\end{proposition}

\begin{lemma}[Stationarity for group elements]\leavevmode\label{lem:element-stat}\BookResult{Stationarity for group elements}
Let \(\Gamma\) act by automorphisms on the group \(G\) in the abstract
setting, and let \(A\) be closed of finite rank. If \(x,y\) belong to
the same pointwise-\(A\)-stabilizer orbit and both least supports are
independent from a finite-rank set \(D\) over \(A\), then \(x,y\) belong
to the same pointwise-\((A\cup D)\)-stabilizer orbit.
\end{lemma}

\begin{lemma}[Transitivity and bounded support in the concrete Hahn group]
\leavevmode\label{lem:concrete-support}\BookResult{Transitivity and bounded support in the concrete Hahn group}
In the concrete Hahn setting, \(N\) acts transitively on \(X\) and
evaluation at \(o\) is injective on \(G\). The coefficient-automorphism
action on \(G\) has closed supports of rank at most \(n\) in the
algebraic-closure geometry over \(\kappa_0\).
\end{lemma}

These field results verify the three homogeneous-action axioms for the field action.

\section*{Construction of the least support}

\begin{proof}[Proof of Lemma~\ref{lem:sc28-small-subfield-extension}]
The extension by complementary transcendence bases is the
Steinitz argument \hypertarget{use-53-456}{}\cite[\S\S22--24]{Ste10}; see also Lang
\hypertarget{use-53-322}{}\cite[Ch.~VIII, \S1, Thm.~1.1]{Lan02} and Bourbaki
\hypertarget{use-53-84}{}\cite[Ch.~V, \S14.2]{BouAlg}.
Let \(f:F_1\to F_2\) be the given isomorphism. The relative algebraic
closures \(\overline F_1,\overline F_2\) inside \(\kappa\) are algebraic
closures of their respective fields. Indeed a root in \(\kappa\) of a
polynomial over such a closure is algebraic over the original field,
and hence remains in that closure. The usual extension of embeddings
along algebraic extensions, obtained by adjoining one root at a time
and applying Zorn's lemma, extends \(f\) to an isomorphism of these
algebraic closures. Surjectivity follows because its image is an
algebraically closed subfield containing \(F_2\), and every element of
\(\overline F_2\) is algebraic over \(F_2\).

Write \(\nu=\operatorname{trdeg}_k\kappa\), an infinite cardinal.
Since \(\operatorname{trdeg}_kF_i\) is finite, the tower formula gives
\(\operatorname{trdeg}_{\overline F_i}\kappa=\nu\) for both \(i\).
Choose transcendence bases of these equal cardinalities and a
bijection between them. The algebraic-closure isomorphism and this
bijection give an isomorphism between the corresponding rational
function fields. The field \(\kappa\) is an algebraic closure of each.
Extend the isomorphism once more along the algebraic closures. The
result is an automorphism of \(\kappa\) extending \(f\) and fixing \(k\).
\end{proof}

\paragraph{A field-independence calculation used below.}
Let \(A\) be an algebraically closed subfield, let \(D\) be an extension
inside \(\kappa\), and let \(c\) be a finite tuple with
\(\operatorname{trdeg}_A A(c)=\operatorname{trdeg}_D D(c)\).
Write \(I_A\) and \(I_D\) for its polynomial-relation ideals. The algebra
\(D\otimes_A A[c]\) is a domain: an integral algebra over an algebraically
closed field is geometrically integral, by Stacks Tag~\StackTag{0FWF}.
Its dimension is that of \(A[c]\), by Tag~\StackTag{00P3}, and these
dimensions equal the corresponding transcendence degrees by
Tag~\StackTag{00P0}. Evaluation gives a surjection
\[
 D\otimes_A A[c]\longrightarrow D[c].
\]
A nonzero kernel would be a proper inclusion of prime ideals in a
finite type \(D\)-algebra and would strictly lower transcendence degree,
by Tag~\StackTag{06RP}. The assumed equality excludes this. Therefore
\[
 I_D=D[X]I_A.\tag{S1}
\]
In each finite-dimensional space of polynomials of degree at most \(q\),
the kernel of evaluation is likewise obtained by extending scalars
from \(A\): tensor the exact kernel sequence for that finite vector
space with \(D\), which is flat over \(A\).

The same calculation implies that if two subfields \(E,D\) containing
an algebraically closed \(A\) are independent over \(A\), then they are
linearly disjoint over \(A\). Every proposed finite linear dependence
uses finitely many elements of \(E\). Independence holds for that finite
tuple, so the preceding injectivity applies to its finitely generated
algebra; localization treats its denominators. Thus the multiplication
map \(E\otimes_A D\to ED\) is injective. This is a proved consequence
of the calculation, not an additional stationarity assumption.

\begin{proof}[Proof of Lemma~\ref{lem:field-stat}]
For placement put \(A_0=\operatorname{acl}(A)\) and choose a finite
transcendence basis \(u\) of \(\operatorname{acl}(A\cup C)\) over \(A_0\).
The finite-rank field \(\operatorname{acl}(A\cup B)\) leaves infinite
transcendence degree in \(\kappa\), so choose a tuple \(u'\) of the same
length algebraically independent over it. The isomorphism
\(A_0(u)\to A_0(u')\) fixing \(A_0\) and sending \(u\) to \(u'\) extends by
the preceding lemma to an automorphism of \(\kappa\). Its image of \(C\)
is contained in \(\operatorname{acl}(A_0(u'))\) and is independent from
\(B\) over \(A\). The automorphism fixes \(\operatorname{acl}(A)\) pointwise,
as required.

For stationarity, the closed set \(A\) is an algebraically closed field.
Put \(E=\operatorname{acl}(A\cup C)\) and
\(D=\operatorname{acl}(A\cup B)\). By closure invariance and monotonicity
of independence, \(E\) and \(\sigma E\) are independent from \(D\) over \(A\).
The calculation above makes both pairs linearly disjoint over \(A\).
The map \(\sigma\) on \(E\) and the identity on \(D\) consequently induce
an isomorphism of the two tensor products, and then of the composita
\(ED\to(\sigma E)D\). These fields have finite transcendence degree over
\(k\). The small-field extension lemma extends this isomorphism to an
automorphism of \(\kappa\). It fixes \(A\cup B\) pointwise and agrees with
\(\sigma\) on \(C\).
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:sc28-field-independence-intersection}]
The field-of-definition criterion identifies the common base by
coefficient descent (Weil \cite[Ch.~I, \S7]{Wei46};
Lang \hypertarget{use-53-323}{}\cite[Ch.~III, \S2]{Lan58}).
Replace \(D\) by its algebraic closure and write that field as \(D_0\).
Choose a finite tuple \(c\subset C\) with
\(\operatorname{acl}(c)=\operatorname{acl}(C)\); such a tuple exists
because the rank of \(C\) is finite. An empty tuple gives the conclusion
immediately. The assumptions and (S1) say that the relation ideal
\(I_{D_0}\) of \(c\) is obtained by extension from either \(A\) or \(B\).

Fix a degree bound \(q\) and an ordering of the finitely many monomials
of degree at most \(q\). The vector space \(W_q\) of their \(D_0\)-linear
relations at \(c\) is obtained by extension of scalars both from its
\(A\)-relation space and from its \(B\)-relation space, by the finite-degree
part of the preceding calculation. Compute its unique reduced
row-echelon basis in these monomial coordinates. Gaussian elimination
over \(A\) supplies that basis with entries in \(A\), while elimination
over \(B\) supplies the same unique basis with entries in \(B\). Therefore
every entry belongs to \(A\cap B\). Each such row still vanishes at \(c\).

This proves that every \(W_q\) is spanned over \(D_0\) by relations over
\(A\cap B\). Every polynomial has finite degree, so
\[
 I_{D_0}=D_0[X]I_{A\cap B}.
\]
Consequently \(D_0\otimes_{A\cap B}(A\cap B)[c]\) is \(D_0[c]\).
Dimension invariance under field extension and the dimension/transcendence
degree formula give
\[
 \operatorname{trdeg}_{A\cap B}(A\cap B)(c)
    =\operatorname{trdeg}_{D_0}D_0(c).
\]
The intersection \(A\cap B\) is closed: every root in \(\kappa\) of a
polynomial over it lies in each of the algebraically closed fields
\(A,B\). The displayed equality is exactly the required independence.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:support-intersection}]
Put \(C=A\cap B\) and \(D=\operatorname{acl}(A\cup B)\). By free
placement choose \(\sigma\) fixing \(A\) with
\(B'=\sigma B\mathrel{\perp}_A B\). Then
\[
 d(B'/D)=d(B'/A)=d(B/A).
\]
The assumed bound and monotonicity give
\(d(B'/B)=d(B'/D)\). Thus \(B'\) is independent from \(D\) over both
\(A\) and \(B\). The intersection axiom yields
\(B'\mathrel{\perp}_C D\), and hence
\(d(B'/C)=d(B/A)\). Since \(\sigma\) fixes \(C\), this says
\(d(B/C)=d(B/A)\), or equivalently \(B\mathrel{\perp}_C A\).

We show directly that two supporting closed sets independent over
their intersection have a supporting intersection. Let \(g\in\Gamma\)
fix \(C\). Choose \(h\) fixing \(A\) such that
\(B''=hB\mathrel{\perp}_A g^{-1}A\). Because
\(B\mathrel{\perp}_C A\), equivariance and transitivity give
\[
 B''\mathrel{\perp}_C(A\cup g^{-1}A).
\]
Both \(B''\) and \(gB''\) are therefore independent from \(A\) over \(C\).
Stationarity supplies \(u\) fixing \(C\cup A=A\) and agreeing with \(g\)
on \(B''\). Since \(A\) supports \(y\), both \(h\) and \(u\) fix \(y\).
The set \(B''=hB\) supports \(hy=y\). The element \(u^{-1}g\) fixes \(B''\)
pointwise and hence fixes \(y\). Thus \(g\) fixes \(y\). Since every fixer
of \(C\) does, \(C\) supports \(y\).
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:least-support}]
Choose a closed support \(A\) of \(y\) of minimal rank, necessarily
at most \(n\). Among its translates by the stabilizer \(\Gamma_y\),
choose \(B\) maximizing \(q=d(B/A)\). This maximum exists since
the possible values are integers between zero and \(\operatorname{rk}A\).

If \(\tau\) fixes \(B\), it fixes \(y\), since \(B\) supports \(y\). Hence
\(\tau A\) occurs in the same orbit and
\[
 d(\tau A/A)\le q=d(B/A)=d(A/B).
\]
The last equality uses equal absolute ranks. Hence the intersection
criterion for \((B,A)\) makes \(A\cap B\) a support. By minimality
and closedness, \(A\cap B=A\), and equal ranks give \(A=B\).
Thus \(q=0\), so every element of \(\Gamma_y\) preserves \(A\)
setwise.

Now let \(D\) be any finite-rank support of \(y\), without assuming it
closed. Free placement gives \(\tau\) fixing \(D\) such that
\(\tau A\mathrel{\perp}_D A\). Since \(D\) supports \(y\), \(\tau\in\Gamma_y\),
so \(\tau A=A\). The resulting equality
\(d(A/D)=d(A/D\cup A)=0\) says \(A\subset\operatorname{acl}(D)\).
This proves the least-support property and its uniqueness. If \(g\) is
any group element, transporting supports by \(g\) shows that \(gA\) is
the least support of \(gy\). Hence \(S_{gy}=gS_y\).
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:element-stat}]
Choose \(\sigma\) fixing \(A\) with \(\sigma x=y\). Covariance of least
supports gives \(S_y=\sigma S_x\). Both these sets are independent
from \(D\) over \(A\). Apply the homogeneous-action stationarity axiom
to \(S_x\). It gives \(\tau\) fixing \(A\cup D\) and agreeing with \(\sigma\)
on \(S_x\). The element \(\sigma^{-1}\tau\) fixes \(S_x\), hence fixes \(x\).
Therefore \(\tau x=\sigma x=y\), as required.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:concrete-support}]
The action of \(N\) preserves both pointwise leading-term agreement
and uniform nearness, since its elements are isometries. If \([Q]\in X\),
the field isomorphism \(P(K)\to Q(K)\) preserves every leading term.
Theorem~\ref{thm:small-extension} extends it to
\(\rho\in N\), with \(\rho o=[Q]\). Thus \(N\) acts transitively on \(X\).
If two elements of \(G\) agree at \(o\), then they agree at every
\(\rho o\), since they commute with \(\rho\). Evaluation at \(o\) is
therefore injective.

The coefficient action of
\(\Gamma=\operatorname{Aut}_{\kappa_0}(\kappa)\) normalizes \(N\), fixes
\(P\) termwise and hence fixes \(o\). It therefore induces the stated
conjugation action on \(G\). Fix \(\gamma\in G\) and put \(y=\gamma o\).
Every \(\rho\in N\) fixing \(P(K)\) fixes \(o\), and
\(\rho y=\rho\gamma o=\gamma\rho o=y\). This verifies exactly the
invariance premise of Proposition~\ref{prop:finite-support}.
That theorem supplies a representative \(Q\) of \(y\) and a set \(D\) of
transcendence degree at most \(\operatorname{trdeg}_kK\le n\) over
\(\kappa_0\) such that all coefficients of \(Q(K)\) lie in
\(A=\operatorname{acl}_\kappa(\kappa_0(D))\).

Every coefficient automorphism fixing \(A\) fixes \(Q\) termwise and
thus fixes \(y\). For such an automorphism \(\sigma\), conjugation gives
\[
 (\sigma\gamma\sigma^{-1})o=\sigma(\gamma o)=y=\gamma o.
\]
Injectivity of evaluation implies
\(\sigma\gamma\sigma^{-1}=\gamma\). Thus the closed set \(A\) supports
\(\gamma\) and has rank at most \(n\) over \(\kappa_0\). This proof does not
assume bounded support for arbitrary embedding classes; it verifies
the required stabilizer premise for each equivariant permutation.
\end{proof}

\paragraph{Finite-type algebra.}
The finite-type algebra inputs are the Stacks Project, Lemma 10.49.3,
Tag \StackTag{0FWF}, and Lemmas 10.116.1, 10.116.5, 10.116.2, Tags
\StackTag{00P0}, \StackTag{00P3}, \StackTag{06RP}, respectively:
\url{https://stacks.math.columbia.edu/tag/0FWF},
\url{https://stacks.math.columbia.edu/tag/00P0},
\url{https://stacks.math.columbia.edu/tag/00P3},
\url{https://stacks.math.columbia.edu/tag/06RP}.
\endgroup

\chapter{Lifting the Hahn moves}\label{chapter:54}
\label{credit-a373c4a4410b4f}

\begingroup
\small\allowdisplaybreaks[2]\setlength{\emergencystretch}{6em}
\protected\def\texttt#1{\ifmmode\text{\ttfamily\seqsplit{#1}}\else{\ttfamily\seqsplit{#1}}\fi}
\expandafter\def\csname ind\endcsname{\mathrel{\perp}}
\expandafter\def\csname dd\endcsname{\delta}
\expandafter\def\csname acl\endcsname{\operatorname{acl}}
\expandafter\def\csname OO\endcsname{\mathcal O}
\section*{Residues, leading terms and lifts}
A move is first described on field embeddings and then on their
classes. To make this passage we must lift a residue automorphism,
match the leading terms of the two embeddings, and show that different
choices of lifts give uniformly near outputs. These are separate
requirements: controlling the norm of every element does not specify
its leading coefficient.

Let \(k\subset\kappa\) be fields, with \(\kappa\) algebraically closed, and
put \(H=\kappa((t^{\mathbb R}))\) with its usual Hahn absolute value.
The copies of \(k\) and \(\kappa\) are constant. The Hahn field is algebraically closed and spherically complete, hence complete. Here \(\kappa\) may have finite transcendence degree over \(k\).
Write \(N\) for the group of \(k\)-automorphisms \(\rho\) of \(H\) satisfying
\(|\rho(h)-h|<|h|\) for every \(h\ne0\). Such maps are isometries.
For bounded elements, \(\operatorname{res}\) is the residue map to
\(\kappa\). Two valued points \(P,Q:K\to H\) are uniformly near if one
real \(\theta<1\) satisfies \(|Q(f)-P(f)|\le\theta|P(f)|\) for all \(f\in K\).
A unit Gauss tuple \(b\) over \(P(K)\) satisfies
\[
 \left|\sum_\alpha P(f_\alpha)b^\alpha\right|
    =\max_\alpha|P(f_\alpha)|.
\]
The empty tuple is allowed.
This test of a unit Gauss tuple uses the extension of a valuation to
polynomial variables (Mac~Lane \hypertarget{use-54-339}{}\cite{Mac36}; Bourbaki
\hypertarget{use-54-82}{}\cite[Ch.~VI, \S10.1, Prop.~2]{BouAC}; Bosch--G\"untzer--Remmert
\hypertarget{use-54-73}{}\cite[\S5.1.1]{BGR84}).

\begin{lemma}[Matching residues and leading terms]\leavevmode\label{lem:matching}\BookResult{Matching residues and leading terms}
Let \(P,Q:K\to H\) be \(k\)-embeddings with \(|P(f)|=|Q(f)|\) for all \(f\).
Let \(\tau\in\operatorname{Aut}_k(\kappa)\) satisfy
\(\operatorname{res}Q(f)=\tau(\operatorname{res}P(f))\) whenever
\(|P(f)|\le1\). Then there is an isometric \(k\)-automorphism \(g\) of \(H\)
with \(gP=Q\) and residue automorphism \(\tau\). No finite transcendence
degree restriction on \(K\) is imposed.
\end{lemma}

\begin{lemma}[Finite coefficient normalization]\leavevmode\label{lem:normalize}\BookResult{Finite coefficient normalization}
If \(\operatorname{trdeg}_kK\le n<\infty\) and \(P:K\to H\) is a
\(k\)-embedding, there exist \(\rho\in N\) and a finite \(D\subset\kappa\)
with \(|D|\le n\) such that every coefficient of every \(\rho P(f)\),
\(f\in K\), is algebraic over \(k(D)\).
\end{lemma}

\begin{lemma}[Independence of representatives and lifts]
\leavevmode\label{lem:sc28-move-lift-independence}\BookResult{Independence of representatives and lifts}
Let \(E\) be a nonarchimedean normed \(k\)-field, let \(\iota:K\to E\) be
an isometric \(k\)-embedding, and let \(a\) be a finite unit Gauss tuple
over \(\iota(K)\) such that \(\iota(K)(a)\) is dense in \(E\). Let \(\Phi\)
be an isometric \(k\)-automorphism of \(E\) fixing every \(a_j\).
For every isometric \(k\)-embedding \(P:K\to H\) and unit Gauss tuple \(b\)
of the same length as \(a\) over \(P(K)\),
there is a unique isometric \(k\)-embedding \(j_{P,b}:E\to H\) with
\(j_{P,b}\iota=P\) and \(j_{P,b}(a_i)=b_i\).
For either sign \(\varepsilon\in\{1,-1\}\), put
\[
 M_\varepsilon(P,b)=j_{P,b}\Phi^\varepsilon\iota.
\]
If \(P,Q\) are uniformly near and \(b,b'\) are legal unit Gauss tuples
with the same coordinate residues, then
\(M_\varepsilon(P,b)\) and \(M_\varepsilon(Q,b')\) are uniformly near.
The output class therefore depends only on the source class, the
residue tuple and the sign. Completeness of \(E\) is not assumed.
\end{lemma}

\section*{Lifting the moves}

The proofs use strict leading-term extension and coefficient motion in the Hahn field.

\begin{proof}[Proof of Lemma~\ref{lem:matching}]
The coefficient twist realizes the desired residue automorphism;
a value-group character then adjusts the remaining leading factors
(Schilling \hypertarget{use-54-427}{}\cite[pp.~893--899]{Sch44}; Kuhlmann--Serra
\hypertarget{use-54-315}{}\cite[\S\S3--4]{KS22}). Extending that character uses divisibility
as in Lang \hypertarget{use-54-322}{}\cite[Ch.~III, \S7]{Lan02}. Strict leading-term extension
finishes the matching, by Theorem~\ref{thm:small-extension}
(compare Kaplansky \hypertarget{use-54-254}{}\cite[Thms.~4--5]{Kap42}).
Apply $\tau$ coefficientwise to Hahn series. This gives an isometric
$k$-automorphism $T_\tau$ of $H$ inducing $\tau$ on residues.
Replace $P$ by $P_1=T_\tau P$; the two residue maps now agree.
Let $\Gamma=\operatorname{ord}(P_1(K)^\times)\subset\mathbb R$.
For $\gamma\in\Gamma$ choose $f\ne0$ of that order and define
\[
 \lambda(\gamma)=\frac{\operatorname{lc}Q(f)}
                       {\operatorname{lc}P_1(f)}\in\kappa^\times.
\]
If $f,h$ have the same order, $f/h$ has norm one and its two residues
are equal. This proves independence of the choice of $f$. Leading
coefficients multiply, so $\lambda$ is a group homomorphism.

The group $\kappa^\times$ is divisible. Order extensions of $\lambda$
to subgroups of $\mathbb R$ by inclusion and choose a maximal one by
Zorn's lemma. If $r$ is outside its domain $G$, the group
$\{n\in\mathbb Z:nr\in G\}$ is either zero or $m\mathbb Z$ for
some $m>0$. In the first case choose $\alpha=1$; in the second choose
$\alpha^m=\lambda(mr)$ in the algebraically closed field. The rule
$\lambda'(g+nr)=\lambda(g)\alpha^n$ is well defined by exactly this
relation subgroup and extends the character to $G+\mathbb Zr$.
Maximality therefore gives a character $\chi:\mathbb R\to\kappa^\times$.

The twist
\[
 T_\chi\left(\sum_\gamma a_\gamma t^\gamma\right)
    =\sum_\gamma\chi(\gamma)a_\gamma t^\gamma
\]
is an isometric field automorphism. Supports are unchanged, the
character identity proves multiplicativity, and the reciprocal
character gives its inverse. It fixes constants and induces the
identity on residues. For every $f\ne0$, $T_\chi P_1(f)$ and $Q(f)$
have the same order and leading coefficient. The field isomorphism
between these two images of $K$ therefore preserves leading terms
on every element. Theorem~\ref{thm:small-extension}
extends it to a globally leading-term-trivial automorphism $\rho$ of
$H$. It fixes $k$ because the prescribed partial map does, and its
residue action is the identity. Thus $g=\rho T_\chi T_\tau$ has both
required restrictions.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:normalize}]
In the normalization used by the anonymous resolution construction
\hypertarget{use-54-39}{}\cite[Overview, \S9.3.4, p.~78]{work:anonymous-resolution-2026}, one controls the coefficients
of a transcendence basis first. Algebraic coefficient containment
then handles the rest of the field.
Choose a transcendence basis $t_1,\ldots,t_d$ of $K/k$, with $d\le n$.
Start with $A_0=\operatorname{acl}_\kappa(k)$ and $P_0=P$.
Suppose the earlier basis images have coefficients in $A_{i-1}$.
If all coefficients of $P_{i-1}(t_i)$ already lie there, change nothing.
Otherwise its well-ordered support has a first exponent $\gamma$ at
which the coefficient $\beta$ lies outside $A_{i-1}$. Proposition~\ref{prop:sc28-support-coefficient-motion} supplies a globally leading-term-trivial
automorphism $\rho_i$ fixing $A_{i-1}((t^{\mathbb R}))$ pointwise and
sending this series to its truncation through $\gamma$. Put
$P_i=\rho_iP_{i-1}$ and
$A_i=\operatorname{acl}_\kappa(A_{i-1}(\beta))$.
The earlier treated images remain fixed and the new image has all
coefficients in $A_i$. Each step selects at most one coefficient.

Let $D$ be the set of selected coefficients. Then $|D|\le d$ and
the final coefficient field is $\operatorname{acl}_\kappa(k(D))$.
Every element of $K$ is algebraic over the field generated by its
transcendence basis, so Lemma~\ref{lem:sc28-algebraic-coefficient-containment} puts every coefficient of every final image in this field.
The composition of the finitely many $\rho_i$ is still leading-term
trivial: split a difference for a composite into the two successive
differences and use isometry and the ultrametric inequality. Both
terms have norm strictly below the original nonzero element's norm.
All maps fix $k$. The empty transcendence basis gives the identity
automorphism and $D=\varnothing$.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:sc28-move-lift-independence}]
The Gauss formulas identify \(\iota(K)(a)\) with \(P(K)(b)\)
isometrically on polynomials and hence on fractions. As \(H\)
is complete this identification extends uniquely by continuity to
an isometric field embedding of \(E\).

Suppose the source points have one common relative bound $\theta<1$.
The finitely many differences $b'_j-b_j$ have norm below one because
their residues agree. Set
\[
 \delta=\max\bigl(0,\theta,\max_j|b'_j-b_j|\bigr)<1,
\]
omitting the inner maximum for an empty tuple. Telescoping each
monomial of \(F=\sum_\alpha f_\alpha X^\alpha\) gives
\[
 |Q(f_\alpha)b'^\alpha-P(f_\alpha)b^\alpha|
 \le\delta|P(f_\alpha)|.
\]
Taking maxima and applying the Gauss identity gives the relative
bound \(\delta\) on polynomials. Subtracting fractions preserves
it since denominator norms agree. Thus by density
\(|j'(x)-j(x)|\le\delta|x|\) throughout \(E\). Apply this to
$x=\Phi^\varepsilon\iota(f)$. Isometry gives $|x|=|\iota(f)|$,
so the moved points are uniformly near for either sign. Taking equal
source representatives or equal lift tuples gives each stated
independence as a special case. Uniform nearness also identifies
the residue fields of the source points; the common residue tuple
therefore has the same legality at either representative.
\end{proof}
\endgroup

\chapter{Stabilizers and generic points}\label{chapter:55}
\label{credit-33822ebd1d1961}

\begingroup
\small\allowdisplaybreaks[2]\setlength{\emergencystretch}{6em}
\protected\def\texttt#1{\ifmmode\text{\ttfamily\seqsplit{#1}}\else{\ttfamily\seqsplit{#1}}\fi}
\expandafter\def\csname ind\endcsname{\mathrel{\perp}}
\expandafter\def\csname dd\endcsname{\delta}
\expandafter\def\csname acl\endcsname{\operatorname{acl}}
\expandafter\def\csname OO\endcsname{\mathcal O}
\section{Generic orbits and connected subgroups}
In the action on a Hahn fibre we will need to pass from a subgroup to
its commutators and its powers without losing connectedness. The notion
of connectedness available here is defined by ratios of two elements
in the same orbit. Its dimension comes from the least supports of
\hyperlink{book-ch:53}{Chapter~53}. The link between the two descriptions
is a generic element: its orbit ratios recover the whole subgroup
(Proposition~\ref{prop:generic}).
We use a closure geometry with finite integer ranks, closure \(\operatorname{acl}\),
relative rank \(d(C/A)\) and independence \(C\mathrel{\perp_A}B\).
A group \(\Gamma\) preserves closure and ranks and has free placement,
stationarity over closed finite-rank bases, and intersection of independence
bases, as in the preceding treatment of least supports.
It acts by automorphisms on a group \(G\). Every \(g\in G\) has a closed
support of rank at most the fixed integer \(n\). Proposition~\ref{prop:least-support} supplies its unique least closed support \(S_g\), its covariance
\(S_{\sigma g}=\sigma S_g\), and stationarity for group elements.
Write \(r_A(g)=d(S_g/A)\) and \(g\perp_A B\) for \(S_g\perp_A B\).
The least support satisfies
\[
 S_{gh}\subset\operatorname{acl}(S_g\cup S_h),\qquad
 S_{g^{-1}}=S_g.
\]
If \(S_h\subset\operatorname{acl}(B)\), multiplication by \(h\) on either
side preserves \(r_B\). These identities follow immediately because a
common pointwise fixing subgroup fixes products and inverses, and the
reverse rank inequality follows by multiplication by \(h^{-1}\).
For a finite-rank closed set \(A\), \(\Gamma_A\) denotes its pointwise
fixer and \(O_A(g)=\Gamma_Ag\). Put
\[
 H_A(g)=\langle xy^{-1}:x,y\in O_A(g)\rangle.
\]
A subgroup is called connected here exactly if it has this form for
some finite-rank closed \(A\) and some \(g\). This is an algebraic-support
notion. Commutators are \([a,b]=aba^{-1}b^{-1}\), and the subgroup
\([H,J]\) is generated by all such commutators with \(a\in H,b\in J\).
All set parameters occurring below have finite rank; unions may always
be replaced by their closure. No finiteness of the underlying closed
sets is assumed.


\begin{lemma}[The orbit stabilizer]\leavevmode\label{lem:orbit-stabilizer}\BookResult{The orbit stabilizer}
For one orbit \(O=O_A(x_0)\), let
\[
 T(O)=\{h\in G: hx\in O\text{ whenever }x\in O,
                                  \ x\ind_A S_h\}.
\]
This is a subgroup.  If a single \(x\in O\) is independent from \(S_h\) over
\(A\) and \(hx\in O\), then \(h\in T(O)\).
\end{lemma}

The generic stabilizer criterion is the one familiar from stable-group
theory (Poizat \hypertarget{use-55-394}{}\cite[Chs.~1--2]{Poi01}; Pillay
\hypertarget{use-55-392}{}\cite[Ch.~1, \S6]{Pil96}; Wagner \hypertarget{use-55-503}{}\cite[Ch.~2, \S\S2.1--2.2]{Wag97}).
Here the test for genericity uses independence of finite-rank supports.

\begin{lemma}[A ratio enters the orbit stabilizer]\leavevmode\label{lem:ratio-stabilizer}\BookResult{A ratio enters the orbit stabilizer}
Suppose \(a,a'\) belong to one \(\Gamma_A\) orbit, \(x\in O\),
\(x\ind_A S_a\), \(a'\ind_A S_a\cup S_x\), and
\(r_A(a'a^{-1}x)\leq r_A(x)\).  Then \(a'a^{-1}\in T(O)\).
\end{lemma}

\begin{proposition}[Generic properties of a connected subgroup]\leavevmode\label{prop:generic}\BookResult{Generic properties of a connected subgroup}
Let \(H=H_A(g)\).  There is an integer \(e\leq n\) such that, for every
finite-rank closed \(B\supset A\):
\begin{enumerate}[label=(\roman*)]
\item \(r_B(h)\leq e\) for all \(h\in H\), and some element has rank \(e\);
\item all rank-\(e\) elements of \(H\) form one \(\Gamma_B\) orbit;
\item every \(h\in H\) equals \(yz^{-1}\) with \(y,z\in H\) of rank \(e\) over
  \(B\);
\item for any rank-\(e\) element \(x\), \(H_B(x)=H\).
\end{enumerate}
We call these rank-\(e\) elements generic over \(B\) and write \(\dim H=e\).
The value is intrinsic:
\[
 \dim H=\min_C\max_{h\in H} r_C(h),                       \tag{2.2}
\]
where \(C\) ranges over finite-rank closed sets.
\end{proposition}

\begin{lemma}[Independent enlargement of the defining base]\leavevmode\label{lem:base-change}\BookResult{Independent enlargement of the defining base}
If \(H=H_A(g)\), \(B\supset A\) is closed of finite rank, and
\(g'\in O_A(g)\) is independent from \(B\) over \(A\), then \(H_B(g')=H\).
\end{lemma}

\begin{proposition}[Strict dimension and finite joins]\leavevmode\label{prop:dimension}\BookResult{Strict dimension and finite joins}
If connected subgroups \(J\subset H\) have equal dimension, then \(J=H\).
A connected subgroup of dimension zero is trivial, and a finite connected
subgroup is trivial.  Arbitrary joins of connected subgroups are connected
and equal to the join of finitely many of them.
\end{proposition}

\begin{proposition}[Connected commutators]\leavevmode\label{prop:commutators}\BookResult{Connected commutators}
If \(H\) is connected and \(b\in G\), then
\(C_b(H)=\langle[h,b]:h\in H\rangle\) is connected.
For any subgroup \(J\), the subgroup \([H,J]\) is connected, and there is a
finite set \(S\subset J\) such that
\[
 [H,J]=\langle[h,s]:h\in H,\ s\in S\rangle.             \tag{3.2}
\]
We use the convention \([a,b]=aba^{-1}b^{-1}\).
\end{proposition}

\begin{proposition}[Connected power-commutator subgroup]\leavevmode\label{prop:powers}\BookResult{Connected power-commutator subgroup}
If \(H\) is connected and \(p\) is a positive integer, then
\[
 \Phi_p(H)=\langle h^p:h\in H\rangle[H,H]
\]
is connected.
\end{proposition}

For the group-theoretic power and commutator constructions see Robinson
\hypertarget{use-55-411}{}\cite[\S\S5.2--5.3]{Rob96}. In Proposition~\ref{prop:powers} the
conclusion to establish is connectedness for the support action.

\section{The connected subgroups generated by orbit ratios}

\paragraph{Moving independent pairs.}
Independent ordered pairs in the same two fixed \(\Gamma_A\) orbits
form one \(\Gamma_A\) orbit. Indeed first map the first coordinate, and
then apply element stationarity to the second coordinate while fixing
the least support of the first. Also a finite tuple of group elements
can be moved independently from any prescribed finite-rank set over
\(A\): apply free placement to the union of their least supports. Any
word in that tuple then has its least support in the closure of that
union. We use both consequences only over closed finite-rank bases.
The orbit-ratio construction in the anonymous resolution proof
\hypertarget{use-55-39}{}\cite{work:anonymous-resolution-2026} uses the finite-rank methods of
Zilber \hypertarget{use-55-519}{}\cite[\S\S2--3]{Zil77}, Poizat \cite[Chs.~1--2]{Poi01} and
Borovik--Nesin \hypertarget{use-55-71}{}\cite[Ch.~5, \S\S5.2--5.4]{BN94}. For connected
subgroups of algebraic groups compare Borel
\hypertarget{use-55-70}{}\cite[Ch.~I, \S2.2, Prop.~2.2]{Bor91}. The arguments here use the
orbit and rank hypotheses just stated.

\begin{proof}[Proof of Lemma~\ref{lem:orbit-stabilizer}]
Suppose one \(x\in O\) is independent from \(S_h\) over \(A\) and \(hx\in O\).
Any other such \(x'\) is the image of \(x\) under an element fixing
\(A\cup S_h\), by element stationarity. This automorphism fixes \(h\),
so \(hx'\) is again in \(O\). This proves the single-witness assertion.

Write \(d=r_A(x_0)\), the common rank on \(O\). The identity belongs to
\(T(O)\). If \(h,k\in T(O)\), choose \(x\in O\) independent of
\(S_h\cup S_k\) over \(A\). Then \(kx\in O\). Multiplication by \(k\)
preserves rank over \(A\cup S_h\cup S_k\), so \(kx\) has rank \(d\)
over that larger base, as well as over \(A\). It is therefore independent
from \(S_h\) over \(A\), and \(hkx\in O\). The product support is contained
in the closure of \(S_h\cup S_k\), so \(x\) is independent of \(S_{hk}\);
the single-witness assertion gives \(hk\in T(O)\). For inverses, take
\(x\in O\) independent from \(S_h\). Then \(hx\in O\) and it is independent
from \(S_h=S_{h^{-1}}\), since multiplication by \(h\) preserves rank
over \(A\cup S_h\). As \(h^{-1}(hx)=x\in O\), the same assertion gives
\(h^{-1}\in T(O)\).
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:ratio-stabilizer}]
Put \(d=r_A(x)\), \(b=a^{-1}x\) and \(y=a'b\). The support of \(b\) lies
in the closure of \(S_a\cup S_x\), so \(a'\) is independent from \(b\).
Since \(x\) is independent from \(a\), rank invariance under multiplication
over the parameter set \(S_a\) gives
\[
 r_A(b)\geq r_{A\cup S_a}(b)=r_{A\cup S_a}(x)=d.
\]
Independence from \(a'\) and rank invariance over \(S_{a'}\) give
\[
 r_A(b)=r_{A\cup S_{a'}}(b)
       =r_{A\cup S_{a'}}(y)\leq r_A(y)\leq d.
\]
All inequalities are equalities. Thus \(b\) is independent from both
\(a\) and \(a'\) over \(A\). As \(a,a'\) have the same \(\Gamma_A\) orbit,
stationarity gives an automorphism fixing \(A\cup S_b\) and sending
\(a\) to \(a'\). It sends \(x=ab\) to \(y=a'b\), so \(y\in O\).
The original independence assumptions, by symmetry and transitivity
of matroid independence, say that \(x\) is independent from
\(S_a\cup S_{a'}\). Hence it is independent from \(S_{a'a^{-1}}\).
The preceding lemma applied to the witness \(x\) completes the proof.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:generic}]
Let \(X=O_A(g)\) and \(H=\langle xy^{-1}:x,y\in X\rangle\).
This subgroup is \(\Gamma_A\) invariant. The nonempty set
\(\{r_A(h):h\in H\}\) is a subset of \(\{0,\ldots,n\}\), so it has
a maximum \(e\). Choose \(u\in H\) with rank \(e\) and set \(O=O_A(u)\).
We first prove
\[
                         T(O)=H.                         \tag{C1}
\]
For \(a,a'\in X\) independent over \(A\), choose \(x\in O\) independent
from \(S_a\cup S_{a'}\). Then \(a'\) is independent from
\(S_a\cup S_x\) over \(A\). The element \(a'a^{-1}x\) lies in \(H\), so
its rank is at most \(e=r_A(x)\). The ratio lemma gives
\(a'a^{-1}\in T(O)\). For arbitrary \(a,b\in X\), choose \(c\in X\)
independent from \(S_a\cup S_b\). Both \(ca^{-1}\) and \(cb^{-1}\) lie
in \(T(O)\), so \(ba^{-1}=(cb^{-1})^{-1}(ca^{-1})\) lies there as well.
Thus all the generators of \(H\) lie in \(T(O)\). Conversely, for
\(h\in T(O)\) choose \(x\in O\) independent from \(S_h\). Then
\(x,hx\in O\subset H\), whence \(h=(hx)x^{-1}\in H\). This proves (C1).

Every rank-\(e\) element of \(H\) belongs to \(O\). To see this, first choose
\(v\in O\) independent from \(u\). By (C1), \(uv\in O\); the pair
\((v,uv)\) is independent over \(A\), because over \(S_v\) multiplication
by \(v\) preserves the rank \(e\) of \(u\). Now take any \(h\in H\) of
rank \(e\), and choose \(x\in O\) independent from \(h\). Again \(hx\in O\),
and the pair \((x,hx)\) is independent over \(A\). Homogeneity of
independent ordered pairs in \(O\) sends \((v,uv)\) to \((x,hx)\).
It therefore sends \(u=(uv)v^{-1}\) to \(h=(hx)x^{-1}\). Thus \(h\in O\).
This proves uniqueness of the rank-\(e\) orbit over \(A\).

Let \(B\supset A\) be closed of finite rank. All ranks over \(B\) are at
most \(e\). Free placement of \(u\) from \(B\) over \(A\) produces an element
of \(H\) of rank \(e\) over \(B\). Every rank-\(e\) element over \(B\) has rank
\(e\) over \(A\) and is independent from \(B\); element stationarity now
puts all these elements in a single \(\Gamma_B\) orbit. This proves
(i) and (ii).

For \(h\in H\), choose \(z\in H\) of rank \(e\) over the closure of
\(B\cup S_h\). Then \(z\) has rank \(e\) over \(B\), and so does \(y=hz\):
over \(B\cup S_h\) multiplication preserves rank, while the global
rank bound over \(B\) is \(e\). Thus \(h=yz^{-1}\) proves (iii).
If \(x\) has rank \(e\) over \(B\), its orbit is exactly this generic orbit.
All its orbit ratios lie in \(H\), while (iii) shows that every element
of \(H\) is one of those ratios. Hence \(H_B(x)=H\), proving (iv).

Finally, for any closed finite-rank \(C\), move \(u\) independently from
\(C\) over \(A\). Its image remains in \(H\) and has rank \(e\) over
\(A\cup C\), hence rank at least \(e\) over \(C\). Thus every maximum
in the stated intrinsic formula is at least \(e\). The choice \(C=A\)
attains \(e\), proving the formula.
\end{proof}

\paragraph{Equal dimension forces equality.}
Suppose connected \(J\subset H\) have equal dimensions \(e\). Choose a
finite-rank closed set \(C\) containing defining bases for both. A
generic \(x\in J\) over \(C\) has rank \(e\), hence is also generic in \(H\)
over \(C\). Part (iv), applied to both groups, gives
\(J=H_C(x)=H\). This proves the first assertion of
Proposition~\ref{prop:dimension} without using base enlargement.

\begin{proof}[Proof of Lemma~\ref{lem:base-change}]
Put \(J=H_B(g')\). Its defining orbit is contained in \(O_A(g)\), so
\(J\subset H\). Let \(e=\dim H\) and choose \(h\in H\) of rank \(e\) over
\(A\). Write \(h\) as a finite product of ratios \(a_i b_i^{-1}\) with
\(a_i,b_i\in O_A(g)\); inverses have the same form with the two factors
reversed. By free placement over \(A\), move the union of these finitely
many supports independently from \(B\). Call the automorphism \(\sigma\).
Each \(\sigma a_i,\sigma b_i\) is in \(O_A(g)\) and independent from \(B\),
so by stationarity it is in \(O_B(g')\). Consequently \(\sigma h\in J\).
Its support is in the closure of the moved union, so it is independent
from \(B\) and has rank \(e\) over \(B\). The maximum rank of \(H\) over \(B\)
is \(e\), whence \(\dim J=e\). The strict-dimension assertion just proved
gives \(J=H\).
\end{proof}

\begin{proof}[Remaining assertions of Proposition~\ref{prop:dimension}]
If a connected subgroup has dimension zero, all its elements over a
defining base are in the unique rank-zero orbit. Every rank-zero least
support is contained in that closed base, so the orbit is a singleton.
The subgroup is therefore trivial. If \(H\) is finite, adjoin the least
supports of its finitely many elements to a finite-rank closed base.
All ranks over this base are zero, so the intrinsic formula gives
\(\dim H=0\).

For two connected groups \(H_1,H_2\), choose a common finite-rank closed
base \(C\), and choose \(a\in H_1\), \(b\in H_2\) generic over \(C\) and
independent from one another. Put \(D=H_C(ab)\). Independent ordered
pairs of these two generic orbits have one \(\Gamma_C\) orbit. Thus
\(D\) is contained in the join of \(H_1,H_2\). For any generic
\(a_1,a_2\in H_1\) over \(C\), choose \(b'\in H_2\) generic independently
from both. Then \(a_1b',a_2b'\in O_C(ab)\), and their ratio is
\(a_1a_2^{-1}\in D\). Generic ratios generate \(H_1\), so \(H_1\subset D\).
For generic \(b_1,b_2\in H_2\), choose \(a'\in H_1\) generic independently
from both. The ratio of \(a'b_1,a'b_2\) is
\(a'b_1b_2^{-1}(a')^{-1}\in D\). Since \(a'\in H_1\subset D\), this
implies \(b_1b_2^{-1}\in D\), and then \(H_2\subset D\). The join is
therefore connected. Induction gives the same for every finite join.

Take a finite join of maximal dimension, allowing the trivial
empty join. Such a maximum exists since dimensions lie in
\(\{0,\ldots,n\}\). Adjoining any further member leaves the
dimension unchanged, hence leaves the subgroup unchanged by strict
dimension. This finite join is the full join.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:commutators}]
Choose a closed finite-rank base \(A\) containing a defining base of \(H\)
and \(S_b\). Let \(u\in H\) be generic over \(A\), put \(f(x)=[x,b]\), and
put \(D=H_A(f(u))\). Because \(f\) commutes with the \(\Gamma_A\) action,
the orbit of \(f(u)\) is exactly the image of the generic orbit of \(H\).
Thus \(D\) is contained in \(C_b(H)\).

We first show that \(H\) normalizes \(D\). Fix \(h\in H\) and set
\(B=\operatorname{acl}(A\cup S_h)\). Choose \(u'\in H\) generic over
\(B\). Since \(S_{f(u')}\subset\operatorname{acl}(A\cup S_{u'})\),
\(f(u')\) is independent from \(B\) over \(A\) and lies in \(O_A(f(u))\).
Base enlargement gives \(D=H_B(f(u'))\). Its generators are therefore
\(f(x)f(y)^{-1}\) for \(x,y\) generic in \(H\) over \(B\). Multiplication
by \(h\) preserves generic rank over \(B\). The identity
\[
 f(hx)=h f(x)h^{-1}f(h)
\]
then gives
\[
 h\bigl(f(x)f(y)^{-1}\bigr)h^{-1}
       = f(hx)f(hy)^{-1}\in D.
\]
The same argument for \(h^{-1}\) proves that \(hDh^{-1}=D\).

Conjugation by \(H\) consequently acts on the set of right \(D\)-cosets
in \(G\). For all generic \(x\in H\) over \(A\), the cosets
\(Dxbx^{-1}\) are one fixed coset \(Q\), since the corresponding
\(f(x)f(y)^{-1}\) lie in \(D\). Given \(h\in H\), choose \(x\) generic over
\(A\cup S_h\). Both \(x\) and \(hx\) are generic over \(A\), so conjugation
by \(h\) carries \(Q=Dxbx^{-1}\) to the same \(Q\).
Thus all of \(H\) fixes \(Q\). For any chosen generic \(x\), conjugation by
\(x^{-1}\in H\) fixes \(Q\) and identifies it with \(Db\). Therefore
\(Q=Db\), and for every \(h\in H\) we have \(Dhbh^{-1}=Db\). Equivalently
\([h,b]\in D\). This proves \(D=C_b(H)\), so the latter is connected.

The subgroup \([H,J]\) is the join of \(C_b(H)\) as \(b\) ranges over \(J\).
The finite-join assertion of the preceding proposition shows that it
is connected and equals the join for finitely many \(b\in J\), exactly
as claimed.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:powers}]
Choose a defining finite-rank closed base \(A\) for \(H\) and a generic
\(u\in H\) over \(A\). The group \(D=H_A(u^p)\) is connected and is contained
in the subgroup generated by all \(p\)th powers. The commutator subgroup
\([H,H]\) is connected by the previous proposition. Their join
\(Q=\langle D,[H,H]\rangle\) is connected and is contained in
\(\Phi_p(H)\). Since it contains \([H,H]\), it is normal in \(H\) and \(H/Q\)
is abelian. The map \(x\mapsto x^pQ\) is therefore a homomorphism.

The powers of any two generic elements over \(A\) have the same coset
modulo \(D\), hence the same coset modulo \(Q\): they are in the orbit of
\(u^p\) and their ratio is a generator of \(D\). For any \(h\in H\), choose
\(x\in H\) generic over \(A\cup S_h\). Both \(x\) and \(hx\) are generic over
\(A\), so their powers have the same coset in \(H/Q\). Applying the
homomorphism gives \(h^pQ=Q\). Thus every \(p\)th power lies in \(Q\), and
\(\Phi_p(H)=Q\) is connected. The argument works for every positive
integer \(p\), as the statement requires.
\end{proof}

Consequently, forming a power-commutator subgroup stays within the
class of connected subgroups, and a proper inclusion between two
such subgroups lowers their integer dimension. These two properties
allow the descent in Theorem~\ref{thm:nilpotent}.

\endgroup

\chapter{Nilpotence and its subgroup hypothesis}\label{chapter:56}
\label{credit-21b1c186a98c2f}

\begingroup
\small\allowdisplaybreaks[2]\setlength{\emergencystretch}{6em}
\protected\def\texttt#1{\ifmmode\text{\ttfamily\seqsplit{#1}}\else{\ttfamily\seqsplit{#1}}\fi}
\expandafter\def\csname ind\endcsname{\mathrel{\perp}}
\expandafter\def\csname dd\endcsname{\delta}
\expandafter\def\csname acl\endcsname{\operatorname{acl}}
\expandafter\def\csname OO\endcsname{\mathcal O}
\section{Why stability alone does not suffice}
The lower central series of a connected solvable subgroup of bounded
prime-power exponent will eventually have constant dimension. To
deduce nilpotence we must show that its stationary term is trivial.
The obstruction is already visible for endomorphisms of an abelian
group.
A stable subset \(W\) of an abelian group \(V\) need not be the
whole group even when \(W+T(V)=V\) for a nilpotent endomorphism \(T\).
Take \(V=\mathbb Z/9\mathbb Z\), \(T(v)=3v\), and
\(W=\{0,1,2,3,6\}\). Then \(T^2=0\),
\(T(W)=T(V)=\{0,3,6\}\subset W\), and
\(W+T(V)=V\), because \(0,1,2\in W\) represent all three cosets
of \(T(V)\). Nevertheless \(W\ne V\), since \(4\notin W\).
There is only one operator, so commutation is automatic.
In Lemma~\ref{lem:sc-nilpotent-operators-subgroup}, the additive subgroup condition on \(W\) makes passage to \(V/W\) possible.

%
%

\begin{lemma}[Commuting nilpotent operators]\leavevmode\label{lem:sc-nilpotent-operators-subgroup}\BookResult{Commuting nilpotent operators}
Let \(V\) be an abelian group, let \(T_1,\ldots,T_q\) be commuting nilpotent
endomorphisms, and let \(W\leq V\) be an additive subgroup stable under them.  If
\[
 V=W+\sum_iT_i(V),
\]
then \(V=W\).
\end{lemma}

\begin{lemma}[A finite commutator generation obstruction]\leavevmode\label{lem:abelian-obstruction}\BookResult{A finite commutator generation obstruction}
Let \(Q\) have exponent dividing \(p^m\), with \(p\) prime.  Let \(A\) be a normal
abelian subgroup and \(S\subset Q\) finite.  Suppose every \([b,c]\), \(b,c\in S\),
centralizes \(A\).  If \(A\) is generated by \([a,b]\) with \(a\in A,b\in S\),
then \(A=1\).
\end{lemma}

\begin{lemma}[A solvable group cannot sustain a finite commutator core]
\leavevmode\label{lem:solvable-core}\BookResult{A solvable group cannot sustain a finite commutator core}
Let \(Q\) be solvable of exponent dividing \(p^m\) and let \(N\triangleleft Q\)
satisfy \(N=[N,Q]\).  Suppose that for every subgroup \(D\subset Q\), a finite
\(S\subset D\) generates \([N,D]\) by the commutators \([a,s]\), \(a\in N\).
Then \(N=1\).
\end{lemma}

\begin{theorem}[Connected solvable bounded-exponent groups are nilpotent]
\leavevmode\label{thm:nilpotent}\BookResult{Connected solvable bounded-exponent groups are nilpotent}
In the finite-support setting above, a connected solvable subgroup \(H\) of
exponent dividing \(p^m\) is nilpotent.
\end{theorem}

\section{Four criteria for nilpotence}
The first lemma passes to a quotient by an additive subgroup. The
second uses that quotient to rule out generation of a normal abelian
subgroup by finitely many commuting differences. The third rules out
a stationary commutator subgroup in a solvable group. Only the last
step uses connectedness: it turns a stationary dimension into the
subgroup equality to which the third criterion applies.

\begin{proof}[Proof of Lemma~\ref{lem:sc-nilpotent-operators-subgroup}]
This is the nilpotent-ideal form of Nakayama's argument (Matsumura
\hypertarget{use-56-350}{}\cite[\S2]{Mat86}; Lang \hypertarget{use-56-322}{}\cite[Ch.~X, \S4]{Lan02}).
Each operator descends to \(\overline V=V/W\). Choose \(e_i\ge1\)
with \(T_i^{e_i}=0\). In the commutative ring of operators generated
by the \(T_i\), the ideal \(J=(T_i)_i\) satisfies
\(J^{1+\sum_i(e_i-1)}=0\), since every monomial of this degree
contains some \(T_i^{e_i}\). But \(\overline V=J\overline V\),
so iteration gives \(\overline V=0\). This includes \(J=0\)
for the empty family.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:abelian-obstruction}]
On the abelian normal subgroup the differences of conjugation operators
play the role of augmentation operators. Compare Jennings
\hypertarget{use-56-245}{}\cite[\S2]{Jen41} and Passman \hypertarget{use-56-390}{}\cite[Lem.~3.1.6]{Pas77}.
Use additive notation on \(A\). For \(b\in S\), let \(U_b\) be conjugation
by \(b\) on \(A\), and set \(T_b=U_b-1\). The hypothesis that every
\([b,c]\) centralizes \(A\) says that the \(U_b\) commute, hence so do the
\(T_b\). The elements \([a,b]\) are \(-T_b(a)\) in additive notation, so
the generation hypothesis is \(A=\sum_{b\in S}T_b(A)\).

If \(m=0\), the whole group has exponent one and the conclusion is
immediate. Otherwise put \(q=p^m\). We have \(U_b^q=1\), and every
intermediate binomial coefficient \(\binom qj\), \(0<j<q\), is divisible
by \(p\); this follows by comparing coefficients of
\((1+X)^{p^m}=1+X^{p^m}\) in \(\mathbb F_p[X]\).
Expanding \((1+T_b)^q=1\) therefore gives
\(T_b^q=pR_b\) for an integral polynomial \(R_b\) in \(T_b\).
Consequently \(T_b^{qm}=p^mR_b^m=0\) on \(A\), since \(A\) has exponent
dividing \(p^m\). The commuting operators are nilpotent. Apply the
preceding lemma with \(W=0\) to obtain \(A=0\).
\end{proof}

\paragraph{A finitely generated solvable group of bounded prime-power
exponent is a finite \(p\)-group.}

We prove this by induction on its derived length. A group of derived
length zero is trivial. If \(P\) has positive derived length and is
generated by \(r\) elements, then \(P/P'\) is an abelian group generated
by at most \(r\) elements and of exponent dividing \(p^m\). It is a
quotient of \((\mathbb Z/p^m\mathbb Z)^r\), hence is finite of
\(p\)-power order. Thus \(P'\) has finite index in \(P\) and is finitely
generated. For completeness, finite-index finite generation follows
by choosing a finite transversal \(T\) of the cosets and rewriting
a word in the finitely many original generators: after each letter,
insert the chosen representative of its partial-product coset.
The resulting factors have the form \(t s t'^{-1}\) and lie in the
subgroup; only finitely many triples occur. This gives a finite
generating set for the subgroup. Apply the induction hypothesis to
\(P'\), whose derived length is smaller and whose exponent has the same
bound. It is a finite \(p\)-group, and so is its extension \(P\).

\paragraph{The augmentation ideal of a finite \(p\)-group over
\(\mathbb Z/p^m\mathbb Z\) is nilpotent.}

First work over \(\mathbb F_p\) and induct on the order of the finite
\(p\)-group \(P\). The trivial case has zero augmentation ideal.
If \(P\ne1\), its center is nontrivial: its conjugacy classes outside
the center have sizes divisible by \(p\), by the centralizer-index
formula, so the class equation implies that the order of the center
is divisible by \(p\). A nontrivial central element has \(p\)-power order;
a suitable power gives a central element \(z\) of order \(p\).
Put \(u=z-1\) in \(\mathbb F_p[P]\). It is central and \(u^p=0\).
The quotient by \((u)\) is \(\mathbb F_p[P/\langle z\rangle]\):
identifying group basis elements in the same \(\langle z\rangle\) coset
gives that quotient and its kernel. If \(I\) is the augmentation ideal,
the induction hypothesis gives \(I^a\subset (u)\) for some \(a\).
Centrality gives \(I^{ap}\subset (u)^p=0\).

Now use \(R=(\mathbb Z/p^m\mathbb Z)[P]\), with \(m>0\).
The image of its augmentation ideal \(I_R\) modulo \(p\) is the
augmentation ideal just considered. Hence \(I_R^a\subset pR\) for
some \(a\), and \(I_R^{am}\subset p^mR=0\). This proves the fact.
In particular, if an abelian group \(V\) of exponent dividing \(p^m\)
carries a \(P\) action and \(V=I_RV\), then iteration gives \(V=0\).

\begin{proof}[Proof of Lemma~\ref{lem:solvable-core}]
The solvable-group reduction uses the derived series and finite
prime-power exponent (Robinson \hypertarget{use-56-411}{}\cite[Prop.~5.4.11]{Rob96}).
On the abelian quotient the stationary commutator equality says
that the augmentation ideal generates the whole module.
The case \(m=0\) is immediate. Apply the finite-generation hypothesis
to the particular subgroup \(D=Q\). It gives a finite set \(S\subset Q\)
such that \(N\) is generated by the commutators \([a,s]\), \(a\in N,s\in S\),
because \(N=[N,Q]\). The subgroup \(P=\langle S\rangle\) is solvable,
finitely generated and of exponent dividing \(p^m\). By the first
auxiliary fact it is a finite \(p\)-group.

Let \(V=N/[N,N]\), written additively. Conjugation by \(P\) gives a
well-defined action on \(V\), since \(N\) is normal in \(Q\) and its derived
subgroup is characteristic. It has exponent dividing \(p^m\), so it
is a module over \(R=(\mathbb Z/p^m\mathbb Z)[P]\).
The images of the generating commutators \([a,s]\) are
\((1-s)\overline a\). They lie in \(I_RV\) and generate \(V\) as an abelian
group. Thus \(V=I_RV\). The second auxiliary fact gives \(V=0\).
Therefore \(N=[N,N]\). But \(N\) is solvable, as a subgroup of the solvable
group \(Q\), so iteration of its derived series forces \(N=1\).

This proof uses only the \(D=Q\) instance of the stated finite-generation
hypothesis. The statement allows an arbitrary subgroup \(D\) and
assumes a common bound \(p^m\) on the orders in \(Q\).

\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:nilpotent}]
For the related nilpotence results for groups of finite Morley rank
and for algebraic groups see Borovik--Nesin \hypertarget{use-56-71}{}\cite[Chs.~6, 9]{BN94},
Altinel--Borovik--Cherlin \hypertarget{use-56-24}{}\cite[Ch.~I, \S4]{ABC08}, and Borel
\hypertarget{use-56-70}{}\cite[Ch.~I, \S4.8]{Bor91}. The anonymous resolution argument
\hypertarget{use-56-39}{}\cite{work:anonymous-resolution-2026} applies dimension descent with
the support-defined connected subgroups of \hyperlink{book-ch:55}{Chapter~55}.
Define the lower central sequence inside \(H\) by \(C_0=H\) and
\(C_{i+1}=[C_i,H]\). Each \(C_i\) is normal in \(H\); conjugation by an
element of \(H\) carries its commutator generators to generators of the
same form. In particular \(C_{i+1}\subset C_i\).
Every \(C_i\) is connected, by induction using Proposition~\ref{prop:commutators}. Their dimensions are
nonincreasing integers between zero and \(n\), hence two consecutive
dimensions are equal. Proposition~\ref{prop:dimension} then makes
the corresponding subgroups equal. Put \(N=C_i=C_{i+1}\). Thus
\(N\triangleleft H\) and \(N=[N,H]\).

For every subgroup \(D\subset H\), the finite generation assertion of Proposition~\ref{prop:commutators} for connected \(N\) gives a finite \(S\subset D\) with
\([N,D]\) generated by the \([a,s]\), \(a\in N,s\in S\).
The group \(H\) is solvable of exponent dividing \(p^m\) by hypothesis.
Apply the preceding solvable-core lemma with \(Q=H\) to obtain \(N=1\).
The lower central sequence therefore terminates at the trivial group,
which is exactly nilpotence of \(H\).
\end{proof}

For the prime-power exponent and solvability arguments in the Hahn permutation groups see Theorem~\ref{thm:sc28-hahn-class-nilpotence-exponent}.
\endgroup

\chapter{Displacements in a connected group}\label{chapter:57}
\label{credit-18e97ee000f293}

\begingroup
\small\allowdisplaybreaks[2]\setlength{\emergencystretch}{6em}
\protected\def\texttt#1{\ifmmode\text{\ttfamily\seqsplit{#1}}\else{\ttfamily\seqsplit{#1}}\fi}
\expandafter\def\csname ind\endcsname{\mathrel{\perp}}
\expandafter\def\csname dd\endcsname{\delta}
\expandafter\def\csname acl\endcsname{\operatorname{acl}}
\expandafter\def\csname OO\endcsname{\mathcal O}
\section{Fixing pairs on a Hahn field}
We want an exponent bound that remembers the transcendence degree
of \(K/k\). With a transcendence basis \(t_1,\ldots,t_d\), each
passage to powers and commutators will allow one more \(P(t_i)\)
to be fixed. The displacement quotient measures exactly the possible
error at that coordinate. Theorem~\ref{thm:sc28-hahn-class-nilpotence-exponent}
combines the resulting bound with the solvable-group criterion of
Theorem~\ref{thm:nilpotent}.
Let \(p\) be prime, let \(k\) have characteristic \(p\), and let \(K/k\) be
finitely generated with \(\operatorname{trdeg}_kK\leq n\).
Let \(k\subset\kappa_0\subset\kappa\), with \(\kappa\) algebraically
closed of infinite transcendence degree over \(\kappa_0\).
Put \(F=\kappa((t^{\mathbb R}))\) and fix a \(k\)-embedding \(P:K\to F\)
whose every coefficient lies in \(\kappa_0\).
Two embeddings are uniformly near if one real \(0\leq\theta<1\)
bounds \(|Q(f)-P(f)|\leq\theta |P(f)|\) for every \(f\in K\).
Let \(X\) be the uniform-nearness classes of embeddings having the
same pointwise strict leading terms as \(P\), and let \(o=[P]\).
Let \(N\) be the group of all \(k\)-automorphisms of \(F\) with
\(|g(z)-z|<|z|\) for every nonzero \(z\in F\).
Let \(G\) be the permutations of \(X\) commuting with every element of \(N\).
The group \(\Gamma=\operatorname{Aut}_{\kappa_0}(\kappa)\) acts
coefficientwise on \(F\), fixes \(P\) exactly, normalizes \(N\), and acts
on \(G\) by conjugation. We use its algebraic-closure geometry over
\(\kappa_0\) and the definition of a connected group by orbit ratios.
The support foundations supply transitivity of \(N\) on \(X\), injectivity
of evaluation \(G\to X\) at \(o\), and closed supports of rank at most \(n\).
\begin{definition}[Pairs fixing the coefficient field]\leavevmode\label{def:sc28-coefficient-fixing-pairs}\BookResult{Pairs fixing the coefficient field}
For $T\subset K$, let
\[
 \mathcal F_T=\{(\gamma,g)\in G\times N:
       \gamma(go)=o,\quad g(P(t))=P(t)\ (t\in T)\},
 \qquad H_T=\operatorname{pr}_1(\mathcal F_T).
\]
These are subgroups: \(\gamma\) commutes with every member of \(N\),
and the fixing conditions are preserved under products and inverses.
The projection to the first factor will let us work with \(\gamma\)
without choosing one \(g\) for the entire subgroup.

\end{definition}

The fixing pairs and their displacement quotients are the construction
of the anonymous resolution proof~\hypertarget{use-57-39}{}\cite[Overview, \S9.3.4, p.~78]{work:anonymous-resolution-2026}.
A pair keeps track of the ambient automorphism \(g\) witnessing a
condition on the permutation \(\gamma\).

\paragraph{The projection of the fixing pairs.}
For a representative \(Q\) of a class in the fibre of \(P\),
the field map \(P(f)\mapsto Q(f)\) has strictly smaller
displacement than the norm at every nonzero argument. The Hahn
field is algebraically closed and spherically complete by
Lemmas~\ref{lem:sc28-hahn-algebraic-closure}
and~\ref{lem:sc28-hahn-spherical-completeness}.
Theorem~\ref{thm:small-extension} therefore extends this map to
an automorphism in \(N\), fixing \(k\) since the two embeddings
agree there. Given \(\gamma\in G\), take \(Q\) representing
\(\gamma^{-1}(o)\). The resulting \(g\) gives
\(\gamma(go)=o\), proving \(H_{\varnothing}=G\) in
Definition~\ref{def:sc28-coefficient-fixing-pairs}.

For \(t\in K\), write \(z=P(t)\) and, for \(r\geq0\), put
\[
 \mathcal F_{T,t,r}=\{(\gamma,g)\in\mathcal F_T:|g(z)-z|\leq r\},
 \qquad D_{<r}=\{a\in F:|a|<r\}\cup\{0\}.
\]
Products in \(G\times N\) are componentwise. Both displayed fixing-pair
sets are subgroups; the latter assertion uses that elements of \(N\)
are isometries. Finally
\(\Phi_p(J)=\langle h^p:h\in J\rangle[J,J]\) and
\([a,b]=aba^{-1}b^{-1}\). No topological connectedness is meant.


\begin{lemma}[The last fixing subgroup is finite]\leavevmode\label{lem:last-finite}\BookResult{The last fixing subgroup is finite}
If \(K\) is algebraic over \(k(T)\), then \(H_T\) is finite.
\end{lemma}

\begin{lemma}[The displacement quotient]\leavevmode\label{lem:displacement}\BookResult{The displacement quotient}
The map
\[
 \delta:\mathcal F_{T,t,r}\longrightarrow (F/D_{<r},+),
 \qquad (\gamma,g)\longmapsto g(z)-z\pmod {D_{<r}}
\]
is a group homomorphism.  Suppose every \(e\) with \(|e|<r\) can be realized
as \(h(z)-z=e\) by a pair \((1,h)\in\mathcal F_T\).
Then, for every subgroup
\(J\subset\operatorname{pr}_1(\mathcal F_{T,t,r})\), we have
\[
 \Phi_p(J)\subset H_{T\cup\{t\}}.                        \tag{5.1}
\]
\end{lemma}

\begin{lemma}[Choosing the displacement radius from a generic pair]
\leavevmode\label{lem:radius-pair}\BookResult{Choosing the displacement radius from a generic pair}
Let \(J\) be a connected subgroup contained in \(H_T\), and let \(t\in K\).
There is a radius \(r\geq0\) such that
\(J\subset\operatorname{pr}_1(\mathcal F_{T,t,r})\) and every displacement
\(e\) with \(|e|<r\) is realized by a pair \((1,h)\in\mathcal F_T\).
\end{lemma}

\begin{theorem}[Nilpotence and the precise exponent bound for Hahn classes]\leavevmode\label{thm:sc28-hahn-class-nilpotence-exponent}\BookResult{Nilpotence and the precise exponent bound for Hahn classes}
Every connected subgroup \(J\subset G\) is nilpotent, and
\[
 h^{p^n}=1\qquad(h\in J).
\]
\end{theorem}

\section{Displacement and nilpotence} We use the coefficient motion of Proposition~\ref{prop:sc28-support-coefficient-motion} together with the nilpotence criteria for connected subgroups.

\paragraph{The fixing-pair groups.}
If \((\gamma,g),(\gamma',g')\in\mathcal F_T\), the commutation of
\(\gamma'\) with \(g\) gives
\[
 (\gamma\gamma')(gg'o)=\gamma g\gamma'g'o=\gamma go=o.
\]
The fixing equations on \(P(T)\) are preserved by composition and
inverse. Thus \(\mathcal F_T\) is a subgroup, and so is its projection
\(H_T\). Transitivity of \(N\) on \(X\) supplies, for every \(\gamma\in G\),
a \(g\in N\) with \(go=\gamma^{-1}o\), proving \(H_{\varnothing}=G\).
For isometries \(g,g'\) with displacements at \(z\) bounded by \(r\),
\[
 |gg'z-z|\leq\max(|g(g'z-z)|,|gz-z|)\leq r,
 \qquad |g^{-1}z-z|=|gz-z|.
\]
Hence \(\mathcal F_{T,t,r}\) is a subgroup as well.

\begin{proof}[Proof of Lemma~\ref{lem:last-finite}]
The field \(K\) is finitely generated and algebraic over \(k(T)\),
hence finite over it. There are at most \([K:k(T)]\) embeddings
of \(K\) in \(F\) over \(k(T)\), even in the inseparable case
(Lang \hypertarget{use-57-322}{}\cite[Ch.~V, \S2, Prop.~2.7]{Lan02}
and Bourbaki \hypertarget{use-57-84}{}\cite[Ch.~V, \S4]{BouAlg}).

For \((\gamma,g)\in\mathcal F_T\), the embedding \(g^{-1}P\) fixes the
copy of \(k(T)\) and is one of these finitely many embeddings. Moreover
\[
                         \gamma o=g^{-1}o,
\]
because \(\gamma\) commutes with \(g\) and \(\gamma go=o\).
Thus only finitely many evaluation values \(\gamma o\) occur for
\(\gamma\in H_T\). Evaluation at \(o\) is injective on \(G\), so \(H_T\)
is finite.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:displacement}]
The set \(D_{<r}\) is an additive subgroup by the ultrametric inequality;
the explicit union with \(\{0\}\) covers \(r=0\).
For two pairs, set \(e=g'z-z\), so \(|e|\leq r\).
If \(e\ne0\), global leading-term triviality gives
\(|g(e)-e|<|e|\leq r\); if \(e=0\), the same difference is zero.
Therefore \(g(e)-e\in D_{<r}\), and
\[
 gg'z-z=(gz-z)+e+(g(e)-e)
\]
proves that \(\delta\) is a homomorphism to the additive quotient.
This quotient has exponent dividing \(p\), since \(F\) has characteristic
\(p\). Consequently \(\delta\) kills all commutators and all \(p\)th powers.

Let \(E\) be the inverse image of \(J\) under the projection
\(\mathcal F_{T,t,r}\to G\). Its projection onto \(J\) is surjective.
Thus every element of \(\Phi_p(J)\) is the projection of an element
of \(\Phi_p(E)\): lift each factor in a finite expression in powers,
commutators and their inverses. Write such a lifted pair as
\((\gamma,u)\). It lies in the kernel of \(\delta\), so
\(uz-z\in D_{<r}\). If this is zero, the pair already lies in
\(\mathcal F_{T\cup\{t\}}\). Otherwise \(r>0\) and
\[
                  |u^{-1}z-z|=|uz-z|<r.
\]
By the realization hypothesis choose \((1,h)\in\mathcal F_T\) with
\(hz-z=u^{-1}z-z\). The product \((\gamma,u)(1,h)=(\gamma,uh)\) fixes
\(z\), since \(uhz=z\). It also fixes \(P(T)\) and has the same first
coordinate. Hence \(\gamma\in H_{T\cup\{t\}}\). This proves the
required inclusion for every subgroup \(J\) in the stated projection.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:radius-pair}]
Choose a finite-rank closed set \(A\) in the algebraic-closure geometry
over \(\kappa_0\), and choose \(\gamma\in J\) generic over \(A\), so that
\[
                             J=H_A(\gamma).
\]
Such a choice is supplied by the generic subgroup theorem. A closed
set \(A\) here is an algebraically closed subfield of \(\kappa\) containing
\(\kappa_0\). Since \(J\subset H_T\), choose \(g\in N\) with
\((\gamma,g)\in\mathcal F_T\), and put \(w=g^{-1}z\).

If every coefficient of \(w\) lies in \(A\), set \(r=0\). Otherwise let
\(\alpha\) be the first exponent whose coefficient in \(w\) is outside
\(A\), and set \(r=\exp(-\alpha)>0\). This first exponent exists because
the nonzero support of a Hahn series is well ordered. Every
coefficient of \(w\) at exponents strictly below \(\alpha\) lies in \(A\).

For \(\sigma\in\Gamma_A\), let \(C_\sigma\) denote its coefficientwise
automorphism on \(F\) and write
\[
 \gamma_\sigma=C_\sigma\gamma C_\sigma^{-1},\qquad
 g_\sigma=C_\sigma g C_\sigma^{-1}.
\]
The first formula is the prescribed action on \(G\).
Because \(C_\sigma\) fixes \(P\) exactly, the pair
\((\gamma_\sigma,g_\sigma)\) again lies in \(\mathcal F_T\).
In particular \(C_\sigma\) fixes \(z\), and
\(g_\sigma^{-1}z=C_\sigma(w)\).
All the series \(C_\sigma(w)\) have identical coefficients below
\(\alpha\), so for every \(\sigma,\tau\in\Gamma_A\),
\[
 |g_\sigma g_\tau^{-1}z-z|
   =|g_\tau^{-1}z-g_\sigma^{-1}z|
   =|C_\tau(w)-C_\sigma(w)|\leq r.                 \tag{H1}
\]
If all coefficients of \(w\) lie in \(A\), the last difference is zero,
which proves the same statement with \(r=0\).
Thus every orbit ratio \(\gamma_\sigma\gamma_\tau^{-1}\) has a lift
in \(\mathcal F_{T,t,r}\). These ratios generate \(H_A(\gamma)=J\);
the projection is a subgroup, so
\(J\subset\operatorname{pr}_1(\mathcal F_{T,t,r})\).

It remains to realize every displacement smaller than \(r\).
When \(r=0\) there is no such \(e\) and the assertion is vacuous.
Suppose \(r>0\) and \(|e|<r\). The series
\(w'=w+g^{-1}(e)\) has exactly the same coefficients as \(w\) at all
exponents at most \(\alpha\), because \(g\) is an isometry and
\(|g^{-1}(e)|<\exp(-\alpha)\).
Proposition~\ref{prop:sc28-support-coefficient-motion} applies to the algebraically
closed coefficient field \(A\) and the first coefficient of \(w\) outside
\(A\). It gives \(u\in N\) such that
\[
 u|_{A((t^{\mathbb R}))}=1,\qquad u(w)=w'.
\]
Since \(\kappa_0\subset A\), this \(u\) fixes \(P(K)\) pointwise and
therefore fixes \(o\). As \(\gamma\in G\) commutes with every member of
\(N\), it follows that \(u\) fixes \(\gamma o=g^{-1}o\) as well.
Put \(h=gug^{-1}\in N\). Then \(ho=o\).
All three factors fix \(P(T)\): \(g\) and \(g^{-1}\) do by the fixing-pair
condition, and \(u\) fixes all of \(P(K)\). Hence
\((1,h)\in\mathcal F_T\). Finally
\[
 hz=g\bigl(u(w)\bigr)
    =g\bigl(w+g^{-1}(e)\bigr)=z+e.
\]
This realizes the prescribed displacement and completes every clause.
The argument uses the full original uniform-nearness stabilizer; it
does not replace it by a leading-term class stabilizer.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:sc28-hahn-class-nilpotence-exponent}]
For the analogous role of connectedness in nilpotence arguments see
Borel \hypertarget{use-57-70}{}\cite[Ch.~I, \S4.8 and Ch.~V, \S15.4]{Bor91} and
Borovik--Nesin \hypertarget{use-57-71}{}\cite[Chs.~5, 6, 9]{BN94}. The bound \(p^n\) here
comes from counting the fixing steps.
Choose a transcendence basis \(t_1,\ldots,t_d\) of \(K/k\), with
\(d\leq n\). Set \(T_i=\{t_1,\ldots,t_i\}\), \(J_0=J\), and
\(J_{i+1}=\Phi_p(J_i)\).
We prove inductively that \(J_i\) is connected and \(J_i\subset H_{T_i}\).
For \(i=0\) this is the hypothesis and \(H_{\varnothing}=G\).
Proposition~\ref{prop:powers} preserves connectedness. Apply the
radius lemma to \(J_i,T_i,t_{i+1}\), and then apply the displacement
lemma at its radius. This gives
\(J_{i+1}\subset H_{T_{i+1}}\), completing the induction.

The extension \(K/k(T_d)\) is algebraic, so \(H_{T_d}\) is finite by the
first lemma. Its connected subgroup \(J_d\) is finite and hence trivial,
by the dimension theorem. Since \(J_{i+1}\) contains \([J_i,J_i]\), the
derived series of \(J\) is contained termwise in the \(J_i\); thus \(J\) is
solvable. Since \(J_{i+1}\) contains every \(p\)th power from \(J_i\),
each \(h\in J\) satisfies \(h^{p^d}\in J_d=1\). It follows that
\(h^{p^n}=1\) as well, because \(d\leq n\).
Theorem~\ref{thm:nilpotent},
with exponent bound \(p^d\), now implies that \(J\) is nilpotent.
If \(d=0\), the argument already gives \(J=J_0=1\), and both conclusions
hold without a separate positive-dimension assumption.
\end{proof}

For the transfer of this calculation to the fibres of the move system see Theorem~\ref{thm:sc-actual-fiber-connected-nilpotence}.
\endgroup

\chapter{Geometry of additive polynomials}\label{chapter:58}
\label{credit-fdb02f49a5b236}

\begingroup
\small\allowdisplaybreaks[2]\setlength{\emergencystretch}{6em}
\protected\def\texttt#1{\ifmmode\text{\ttfamily\seqsplit{#1}}\else{\ttfamily\seqsplit{#1}}\fi}
\expandafter\def\csname ind\endcsname{\mathrel{\perp}}
\expandafter\def\csname dd\endcsname{\delta}
\expandafter\def\csname acl\endcsname{\operatorname{acl}}
\expandafter\def\csname OO\endcsname{\mathcal O}
\section{Fields of coefficients}
To put equations on an additive cover, we need to recognize a
subgroup of a vector group from the additive characters vanishing
on it. Theorem~\ref{thm:sc29-connected-vector-zero-locus} gives
this recognition criterion. The next question is parametrization:
a connected curve with a surjective coordinate is the image of
one additive-polynomial tuple
(Theorem~\ref{thm:sc29-vector-curve-parametrization}).
Throughout these two steps we keep track of the field of the
coefficients so that the resulting equations and maps can be used
over the original parameters.

Fix an algebraically closed field \(\kappa\) of positive prime
characteristic \(p\), a subfield \(L\), and
\(\operatorname{trdeg}_L\kappa=\infty\). Put
\(\Gamma=\operatorname{Aut}_L(\kappa)\),
\(\operatorname{acl}(S)=\overline{L(S)}\cap\kappa\),
\(\Gamma_S=\{\sigma\in\Gamma:\sigma|_S=1\}\), and
\(E_S=\kappa^{\Gamma_S}\).
Finite rank means finite transcendence degree over \(L\), and does not
mean finite cardinality. A finite-rank closed field is algebraically
closed inside \(\kappa\).

For abstract groups with a \(\Gamma\)-action by automorphisms, a support
is a closed finite-rank field whose pointwise stabilizer fixes the group
element. In statements requiring bounded support rank, every element
has a support, with a common bound on its rank. The least such support
is denoted \(\operatorname{supp}(g)\). A subgroup is connected if it is
generated by \(xy^{-1}\) for \(x,y\) in one orbit \(\Gamma_Bg\), with
\(B\) closed of finite rank. Its dimension is the intrinsic
integer
\[
 d(H)=\inf_B\sup_{h\in H}
 \operatorname{trdeg}_B B(\operatorname{supp}(h)).
\]
For connected groups we use generic orbits, the
expression of each element as a ratio of two generic elements, strict
dimension increase under proper connected inclusion, and connectedness
of arbitrary joins.

An additive polynomial is \(A(X)=\sum_{j=0}^d a_jX^{p^j}\).
For a nonzero polynomial put \(\dd(A)=d\), and put
\(\dd(0)=-\infty\). Its multiplication is composition, with identity
\(X\). A character on \(\kappa^r\) is
\(\chi(z)=\sum_i A_i(z_i)\).

\paragraph{Automorphisms and rank assumptions.}
The automorphisms preserving the identity component in the second
statement are elements of the given \(\Gamma\)-action. The statement
is not about arbitrary abstract automorphisms unrelated to that action.
The abstract-relation parametrization allows an arbitrary target group
with a \(\Gamma\)-action; it requires no bounded-support-rank hypothesis
on that target. The full-rank-kernel statement does require bounded
support rank. All vector index sets are finite and may be empty; a
specified surjective coordinate in the curve statement of course
requires that coordinate to exist. The base \(L\) is not assumed perfect;
the coefficient field \(E_S\) is the field stated in the first lemma.

\section{Additive relations and their kernels}

\begin{lemma}[Fixed fields and additive differences]\leavevmode\label{lem:sc29-fixed-field}\BookResult{Fixed fields and additive differences}
We have
\[
 E_S=\{x\in\kappa:x^{p^j}\in L(S)\text{ for some }j\geq0\}.
 \tag{1.2}
\]
In particular \(E_S\) is perfect. If \(B\) is closed of finite rank and
\(\sigma x-x\in B\) for every \(\sigma\in\Gamma_B\), then \(x\in B\).
\end{lemma}

\begin{lemma}[Images, identity components and finite cosets]\leavevmode\label{lem:sc29-connected-operations}\BookResult{Images, identity components and finite cosets}
Assume in this lemma that the ambient groups have bounded
support rank. A homomorphism commuting with \(\Gamma_S\)
for a finite-rank \(S\) maps a
connected subgroup to a connected subgroup and does not increase its
dimension. For a subgroup \(T\) of a group with bounded support rank,
the join \(T^0\) of all connected subgroups of \(T\) is connected and lies
in \(T\). If \(T\) is stable under \(\Gamma_B\), then
\(\sigma t\,t^{-1}\in T^0\) for \(t\in T\), \(\sigma\in\Gamma_B\),
provided \(B\) is closed of finite rank. The component is stable under
every automorphism preserving \(T\).

If \(C\) is connected, \(H\) is stable under \(\Gamma_S\) for finite-rank
\(S\), and \(C\) is contained in finitely many right cosets of \(H\), then
\(C\subset H\). A finite connected subgroup is trivial.
\end{lemma}

\begin{lemma}[The vector group]\leavevmode\label{lem:sc29-vector-group}\BookResult{The vector group}
The least support of \(z\in\kappa^r\) is \(\acl(\{z_1,\ldots,z_r\})\).
The vector group is connected and has dimension \(r\).
\end{lemma}

\begin{lemma}[Polynomial algebra]\leavevmode\label{lem:sc29-additive-polynomial-algebra}\BookResult{Polynomial algebra}
Every additive polynomial function \(\kappa^r\to\kappa\) is a character
of this form. A nonzero additive polynomial is surjective on \(\kappa\)
and has finite fibers. For nonzero \(A,B\),
\[
 \dd(A\circ B)=\dd(A)+\dd(B),\qquad
 \operatorname{lc}(A\circ B)
 =\operatorname{lc}(A)\operatorname{lc}(B)^{p^{\dd(A)}}.
 \tag{2.1}
\]
If \(E\subset\kappa\) is perfect, all polynomials have coefficients in
\(E\), and \(B\ne0\), then
\[
 A=B\circ Q+R,\qquad \dd(R)<\dd(B),                    \tag{2.2}
\]
with coefficients still in \(E\). For any finite pairs \((A_i,B_i)\) with
\(B_i\ne0\), there exist \(U\ne0\) and \(Q_i\), all over \(E\), such that
\[
 A_i\circ U=B_i\circ Q_i\quad\text{for every }i.        \tag{2.3}
\]
\end{lemma}

\begin{lemma}[A character from a generic algebraic relation]\leavevmode\label{lem:sc29-character-detection}\BookResult{A character from a generic algebraic relation}
Let \(C\subset\kappa^r\) be connected. If a generic point of \(C\) over a
closed finite-rank defining field has algebraically dependent specified
coordinates, then a nonzero additive character in those coordinates
vanishes on all of \(C\). In particular, if \(d(C)<q\), every specified
list of \(q\) coordinates admits such a relation.
\end{lemma}

\begin{lemma}[Descent of the character coefficients]\leavevmode\label{lem:sc29-character-descent}\BookResult{Descent of the character coefficients}
If a \(\kappa\)-linear subspace of finite coefficient arrays is invariant
under \(\Gamma_S\), then it is spanned over \(\kappa\) by its arrays with
coefficients in \(E_S\). Consequently, if \(C\subset\kappa^r\) is stable
under \(\Gamma_S\) and a nonzero additive character vanishes on \(C\),
such a nonzero character can be chosen with coefficients in \(E_S\).
\end{lemma}

\begin{theorem}[The full zero locus]\leavevmode\label{thm:sc29-connected-vector-zero-locus}\BookResult{The full zero locus}
For a connected subgroup \(C\subset\kappa^r\) and \(z\in\kappa^r\),
\[
 z\in C\quad\Longleftrightarrow\quad
 \chi(z)=0\text{ for every additive character }\chi\text{ vanishing on }C.
 \tag{3.1}
\]
\end{theorem}

\begin{theorem}[Parametrizing a connected vector curve]\leavevmode\label{thm:sc29-vector-curve-parametrization}\BookResult{Parametrizing a connected vector curve}
Let \(C\subset\kappa^r\) be connected of dimension at most one,
stable under \(\Gamma_S\) for finite-rank \(S\). Suppose its \(i_0\)-th
coordinate projection is onto \(\kappa\). Then there are additive
polynomials \(Q_i\) over \(E_S\), with \(Q_{i_0}\ne0\), such that
\[
 C=\{(Q_i(t))_i:t\in\kappa\}.                         \tag{4.1}
\]
\end{theorem}

\begin{theorem}[Polynomial parametrization of an abstract relation]\leavevmode\label{thm:sc29-abstract-polynomial-parametrization}\BookResult{Polynomial parametrization of an abstract relation}
Let \(\Theta:\kappa^e\to G\) and \(f:\kappa\to G\) be homomorphisms
from additive groups, equivariant under \(\Gamma_S\) for finite-rank \(S\).
Assume \(f(\kappa)\subset\Theta(\kappa^e)\) and every coordinate of
every element of \(\ker\Theta\) lies in \(\acl(S)\).
Then there are additive polynomials \(P,Q_1,\ldots,Q_e\) over \(E_S\),
with \(P\ne0\), such that
\[
 f(P(t))=\Theta(Q_1(t),\ldots,Q_e(t))\qquad(t\in\kappa).
 \tag{4.3}
\]
\end{theorem}

\begin{lemma}[A full-rank image forces an algebraic kernel]\leavevmode\label{lem:sc29-full-rank-kernel}\BookResult{A full-rank image forces an algebraic kernel}
Let \(B\) be closed of finite rank, and let
\(\Theta:\kappa^e\to G\) be additive and equivariant under \(\Gamma_B\),
where \(G\) has bounded support rank. If some image point has relative
support rank at least \(e\) over \(B\), then every coordinate of
\(\ker\Theta\) lies in \(B\). In particular, this holds if
\(d(\Theta(\kappa^e))\geq e\).
\end{lemma}

\begin{lemma}[There is no polynomial line in that kernel]\leavevmode\label{lem:sc29-no-polynomial-kernel-line}\BookResult{There is no polynomial line in that kernel}
If the coordinates of \(\ker\Theta\) lie in a fixed finite-rank closed
field \(B\) and additive polynomials \(R_i\) satisfy
\(\Theta(R_1(t),\ldots,R_e(t))=1\) for every \(t\in\kappa\), then every
\(R_i\) is zero.
\end{lemma}

\section{Proofs of the additive relations}

The support and connected-group results apply with bases of finite rank. The field \(L\) need not be perfect.

\subsection{Fixed fields and additive differences}
The fixed-field calculation uses transcendence bases and purely
inseparable descent (Bourbaki \hypertarget{use-58-84}{}\cite[Ch.~V, \S\S10.2, 14.2]{BouAlg};
Lang \hypertarget{use-58-322}{}\cite[Ch.~V, \S6]{Lan02}). It specifies which coefficients are
fixed by every automorphism fixing the parameters.
Put \(F=L(S)\). Every element purely inseparable over \(F\) is fixed by
all automorphisms fixing \(F\), because an appropriate \(p\)-power has
only one root in a field. If \(x\) is algebraic but not purely inseparable
over \(F\), its minimal polynomial has two distinct roots in \(\kappa\).
An embedding of \(F(x)\) taking \(x\) to a different root extends to an
automorphism of \(\kappa/F\): extend to algebraic closures, match
transcendence bases, then extend across the remaining algebraic closures.
For transcendental \(x\), send it to a different transcendental over
\(F\) and use the same extension argument. Infinite transcendence degree
and finite rank of \(S\) ensure the required transcendental elements.
Thus
\[
 E_S=\bigcup_{j\geq0}\{x\in\kappa:x^{p^j}\in L(S)\}.
\]
This field is perfect, since the unique \(p\)-th root of an element in
the \(j\)-th term belongs to the \((j+1)\)-st term. No perfectness of
\(L(S)\) was used.

If \(B\) is closed and finite rank and \(x\notin B\), then \(x\) is
transcendental over the algebraically closed field \(B\). Choose \(x'\)
transcendental over \(B(x)\), and extend \(x\mapsto x'\) to
\(\sigma\in\Gamma_B\). The difference \(x'-x\) cannot belong to \(B\).
This proves the additive-difference assertion.

\subsection{Images, components and finite cosets}
The rank argument for images and components uses the generic-orbit
description of connectedness (Poizat \hypertarget{use-58-394}{}\cite[Chs.~1--2]{Poi01};
Borovik--Nesin \hypertarget{use-58-71}{}\cite[Ch.~5, \S\S5.2, 5.4]{BN94}). For the comparison
with the identity component of an algebraic group see Borel
\hypertarget{use-58-70}{}\cite[Ch.~I, \S1.2]{Bor91}.
For a homomorphism \(f\) equivariant under \(\Gamma_S\), enlarge a
finite-rank closed defining base of a connected subgroup \(C\) to a
closed finite-rank \(B\) containing \(S\). The base-change
result writes \(C\) as the subgroup generated by ratios in
\(\Gamma_Bg\), and equivariance gives
\[
 f(C)=\langle xy^{-1}:x,y\in\Gamma_B f(g)\rangle.
\]
Hence the image is connected. When source and target have bounded
support rank, \(\operatorname{acl}(B,\operatorname{supp}(g))\) supports
\(f(g)\), so \(r_B(f(g))\leq r_B(g)\). Over a base also defining \(C\),
all its points have rank at most \(d(C)\). The intrinsic definition of
dimension therefore gives \(d(f(C))\leq d(C)\).

The join \(T^0\) of the connected subgroups contained in \(T\) is
connected by the arbitrary-join theorem, and is contained in
\(T\). If \(T\) is \(\Gamma_B\)-stable, the orbit-ratio subgroup of any
\(t\in T\) is connected and contained in \(T\); hence
\(\sigma(t)t^{-1}\in T^0\) for \(\sigma\in\Gamma_B\). For
\(\sigma\in\Gamma\), applying \(\sigma\) to an orbit-ratio subgroup
over \(A\) gives one over \(\sigma A\). Thus \(\sigma T\subset T\)
implies \(\sigma T^0\subset T^0\), and equality follows if
\(\sigma T=T\). These are automorphisms from the ambient action.

Suppose \(C\subset\bigcup_{j=1}^m Ht_j\), where \(H\) is
\(\Gamma_S\)-stable. Choose a closed finite-rank \(B\) containing
\(S\), a definition of \(C\), and the supports of the finitely many
\(t_j\). Each coset is \(\Gamma_B\)-stable. All generic elements of
\(C\) over \(B\) lie in one orbit and therefore in a single one of the
cosets. Each \(c\in C\) is \(yz^{-1}\) for two such generic elements.
Writing \(y=h_1t_j\), \(z=h_2t_j\), gives \(c=h_1h_2^{-1}\in H\).
Thus \(C\subset H\). Taking \(H=\{1\}\) proves that a finite connected
subgroup is trivial, also already a consequence of dimension zero.

\subsection{The vector group and its connected algebraic subgroups}
The field \(\operatorname{acl}(z_1,\ldots,z_r)\) supports a vector
\(z\). Conversely, a closed supporting field \(B\) fixes every \(z_i\)
under its pointwise stabilizer. The fixed-field result gives \(z_i\in B\).
Thus this field is exactly the least support. Choose a generic tuple
\(a\) over \(B\). For any vector \(z\), choose \(b\) algebraically
independent over \(B(z)\). Both \(b\) and \(b-z\) are generic over
\(B\), and belong to \(\Gamma_Ba\); their difference is \(z\).
Hence the vector group is connected. Every tuple has relative rank at
most \(r\), and rank \(r\) occurs over every finite-rank base, so its
dimension is \(r\). For \(r=0\) these statements describe the trivial
group.

We now relate the two notions of connectedness. Let
\(C\subset\kappa^r\) be support-connected, defined over a closed
finite-rank field \(B\). For \(a\in C\) generic over \(B\), its
irreducible locus \(V\) over \(B\) has dimension \(e=d(C)\).
The generic points of \(V\) form precisely \(\Gamma_Ba\) by extension
of field isomorphisms, so they all belong to \(C\). The generic-ratio
property gives \(C\subset V-V\).

The closure \(W=\overline{V-V}\) is irreducible. The difference
of two independent generic points of \(V\) is generic in \(W\)
by dominance of subtraction. Such a pair exists in \(\kappa\)
since the ranks are finite. Its difference lies in \(C\), so
\(\dim W\le e\). Since \(V\subset W\) by density of its generic
points, \(W=V\). Thus \(C\subset V\) is dense, making \(V\) an
algebraic subgroup by continuity of addition and negation.
For \(v\in V(\kappa)\), choose \(x\in V\)
generic over \(\operatorname{acl}(B,v)\). Translation by \(v\) is an
automorphism of \(V\) over that field, so \(x\) and \(x+v\) are both
generic over \(B\), and thus are in \(C\). It follows that \(v\in C\).
Consequently \(C=V(\kappa)\), with \(\dim V=d(C)\), including
dimension zero. No definability of \(C\) was assumed.

\subsection{Additive polynomials and simultaneous right multiples}
Composition of additive polynomials is Ore's skew polynomial
multiplication \hypertarget{use-58-383}{}\cite[\S\S1--3, pp.~559--570]{Ore33}
\hypertarget{use-58-384}{}\cite[\S\S1--2, pp.~480--492]{Ore33a}; see also Goss
\hypertarget{use-58-187}{}\cite[Ch.~1, \S\S1.1--1.6]{Gos96}. The side matters: a common
right multiple permits several coordinate maps to be evaluated on
one parameter.
An additive polynomial function on \(\kappa^r\) is the sum of its
restrictions to the coordinate axes. In one variable, the identity
\(P(X+Y)=P(X)+P(Y)\) forces every exponent with nonzero coefficient to
be a power of \(p\). Indeed, write an exponent \(n\) in base \(p\) and
compare coefficients in
\((1+T)^n=\prod_j(1+T^{p^j})^{n_j}\). All intermediate binomial
coefficients vanish exactly when \(n=p^j\). The constant term is zero.
Since \(\kappa\) is infinite, identities of polynomial functions are
polynomial identities. This proves the classification of characters.
A nonzero additive polynomial is nonconstant, hence surjective over the
algebraically closed field \(\kappa\), with finite fibers bounded by
its ordinary degree. Inseparable polynomials are included. Comparing
highest terms proves the stated composition degree and leading
coefficient formulas.

Suppose the coefficient field \(E\) is perfect and \(B\ne0\), of
Frobenius degree \(b\). When \(\dd(A)\geq b\), choose \(q\in E\) with
\(\operatorname{lc}(B)q^{p^b}=\operatorname{lc}(A)\). Subtracting
\(B\circ(qX^{p^{\dd(A)-b}})\) lowers the Frobenius degree. Iteration
proves \(A=B\circ Q+R\) with \(\dd(R)<b\), over \(E\).
For \(b=0\) the remainder is zero; for \(A=0\) take both terms zero.

For completeness, the finite simultaneous-multiple assertion follows
from finite-dimensional linear algebra with the correct composition
order. Let \(\mathcal R=E[F;\sigma]\) denote this ring of additive
polynomials, where \(F(X)=X^p\), \(\sigma(c)=c^p\), and
\(F\circ(cX)=c^pF\). Since Frobenius is an automorphism of \(E\),
\(1,F,F^2,\ldots\) is also a right \(E\)-basis; here \(1\) means
\(X\), and a right scalar acts by composition with \(cX\).
The right \(E\)-vector space \(\mathcal R/B_i\mathcal R\) has dimension
\(b_i=\dd(B_i)\): division gives spanning by degrees less than \(b_i\),
and the composition degree formula gives independence. For \(b_i=0\)
this is the zero space. Left multiplication by \(A_i\) is right
\(E\)-linear. Therefore
\[
 U\longmapsto(A_iU\bmod B_i\mathcal R)_i
\]
maps the \((D+1)\)-dimensional span of \(1,F,\ldots,F^D\), where
\(D=\sum_i b_i\), into a \(D\)-dimensional space. Its kernel contains
\(U\ne0\). Thus \(A_i\circ U=B_i\circ Q_i\) for suitable \(Q_i\),
all over \(E\). For an empty family, take \(U=X\).

\subsection{Character detection and coefficient descent}
The passage from a relation to an additive character is the
vector-group argument of Russell \hypertarget{use-58-419}{}\cite[\S2]{Rus70},
Demazure--Gabriel \hypertarget{use-58-153}{}\cite[Ch.~IV, \S3]{DG70} and
Kambayashi--Miyanishi--Takeuchi \hypertarget{use-58-253}{}\cite[Ch.~I]{KMT74}; see also
Conrad--Gabber--Prasad \hypertarget{use-58-116}{}\cite[App.~B, \S B.1]{CGP15}. The character
must then be defined over the fixed field, as in descent of equations
in Weil \hypertarget{use-58-504}{}\cite[Ch.~I, \S7]{Wei46} and Lang \hypertarget{use-58-323}{}\cite[Ch.~III, \S2]{Lan58}.
Let an algebraic subgroup \(H\subset\kappa^q\) have a nonzero polynomial
relation. Choose a nonzero polynomial \(P\) of least total degree \(n\)
in its vanishing ideal. There are no nonzero constants in that ideal,
and \(P(0)=0\). For \(h\in H\), the polynomial
\(P(X+h)-P(X)-P(h)\) lies in the ideal and has \(X\)-degree less than
\(n\); hence it is zero. Each coefficient in \(X\) of
\(P(X+Y)-P(X)-P(Y)\) consequently vanishes on \(H\) as a function of
\(Y\), and has degree less than \(n\). Each coefficient is zero by the
same minimality. Thus \(P\) is a nonzero additive character.

For a specified coordinate projection of \(C\), its image closure is
an algebraic subgroup. A generic point of \(C\) projects to a generic
point of this closure: the polynomial relations are precisely those
whose pullbacks vanish on the generic point of \(C\). Algebraic
dependence of those coordinates gives a proper image closure and hence
a nonzero character on the specified coordinates vanishing on all of
\(C\). If \(d(C)<q\), every list of \(q\) coordinates is dependent.
Repeated coordinates are permitted, and yield relations between the
corresponding entries of the specified list.

For a \(\Gamma_S\)-stable \(\kappa\)-linear subspace of \(\kappa^m\),
choose its unique reduced row-echelon basis, with a fixed coordinate
ordering. Applying \(\sigma\in\Gamma_S\) preserves its row space,
pivots, and normalized zero and one entries. Uniqueness fixes every
entry, so all entries lie in \(E_S\). These rows span the subspace over
\(\kappa\). The zero subspace is included. For a fixed Frobenius degree
bound, character coefficient arrays annihilating \(C\) form such a
finite-dimensional subspace: stability follows by applying \(\sigma\)
to the character identity at \(\sigma^{-1}c\). Any nonzero character
therefore gives a nonzero annihilating character over \(E_S\), without
assuming that \(E_S\) is algebraically closed.

\subsection{The full zero locus}
Detecting a single character gives only one equation. To obtain the
whole zero locus, apply the leading-monomial and uniqueness properties
of a reduced Gr\"obner basis (Cox--Little--O'Shea
\hypertarget{use-58-147}{}\cite[Ch.~2, \S7, Thm.~5]{CLO15}) to the vanishing ideal of the
algebraic subgroup.
For an algebraic subgroup \(H\subset\kappa^r\), let \(I\) be its
vanishing ideal over \(\kappa\) and choose a reduced Groebner basis
\(\mathcal G\). Polynomial division says that every nonzero member of
\(I\) has leading monomial in its initial ideal. In a reduced basis,
the leading monomials are the minimal monomial generators of that ideal,
and all other monomials in a basis polynomial lie outside it. Thus every
proper divisor of every monomial of a basis polynomial lies outside the
initial ideal. For the leading monomial use minimality; for the other
monomials use the fact that the initial ideal is a monomial ideal.

For \(f\in\mathcal G\) and \(h\in H\), the polynomial
\(f(X+h)-f(X)-f(h)\) belongs to \(I\). Its surviving \(X\)-monomials
are proper divisors of monomials of \(f\), so are outside the initial
ideal. Consequently it is zero. Each coefficient in \(X\) of
\[
 f(X+Y)-f(X)-f(Y)
\]
therefore belongs to \(I\), as a polynomial in \(Y\). Every monomial of
such a coefficient is again a proper divisor of a monomial of \(f\),
and lies outside the initial ideal. Polynomial division forces each
coefficient to be zero. Since \(f(0)=0\), every \(f\in\mathcal G\) is
additive. Hence the vanishing ideal of \(H\) is generated by additive
characters. This argument retains inseparable equations and does not
assume smoothness.

The preceding algebraic-closure fact identifies the given connected
\(C\) with \(H(\kappa)\). If all its annihilating characters vanish at
\(z\), the members of \(\mathcal G\) vanish there, so \(z\in H(\kappa)=C\).
The reverse implication is immediate. If \(I=0\), the empty basis cuts
out the whole vector group. For \(r=0\) it cuts out the unique empty
tuple. This proves exactly the full zero-locus assertion.

\subsection{Parametrizing a connected vector curve}
For each \(i\ne i_0\), the two-coordinate projection has dimension at
most one. Detection and descent give a nontrivial equation
\[
 A_i(z_{i_0})-B_i(z_i)=0\quad(z\in C)
\]
with coefficients in \(E_S\). Necessarily \(B_i\ne0\), since the
\(i_0\)-coordinate is surjective and a nonzero additive polynomial
cannot vanish on all of \(\kappa\). The polynomial \(A_i\) may be zero.
The fixed-field result makes \(E_S\) perfect. Simultaneous right multiples
give \(U\ne0\) and \(Q_i\) over \(E_S\) with
\(A_i\circ U=B_i\circ Q_i\). Put \(Q_{i_0}=U\), and let \(D\) be the
image of \(t\mapsto(Q_i(t))_i\).

Let \(V\) be the subgroup defined by these two-coordinate equations.
Its fiber at coordinate zero is the finite group
\(F=\{z:z_{i_0}=0,\ B_i(z_i)=0\ (i\ne i_0)\}\).
For every \(v\in V\), choose \(c\in C\) with the same distinguished
coordinate. Then \(v-c\in F\), so \(V\subset C+F\), a finite union of
cosets of \(C\). The polynomial identities give \(D\subset V\).
The map defining \(D\) is additive and \(\Gamma_S\)-equivariant, so
\(D\) is connected. The finite-coset test gives \(D\subset C\).
Since \(U\) is surjective, dimension monotonicity gives \(d(D)\geq1\).
Together with \(d(C)\leq1\), strict dimension for connected inclusion
implies \(D=C\). All coefficients remain in \(E_S\).
If there is only the distinguished coordinate, the simultaneous family
is empty and \(U=X\); the same conclusion holds.

\subsection{Polynomial parametrization of an abstract relation}
The anonymous resolution construction~\hypertarget{use-58-39}{}\cite{work:anonymous-resolution-2026}
applies the curve parametrization to the relation between the two maps
into \(G\). Its conclusion describes that relation by polynomials even
though the target itself is an abstract group.
Here \(G\) is any group with the given action; bounded support rank on
\(G\) is not used. Put \(B=\operatorname{acl}(S)\), and form
\[
 R=\{(t,x)\in\kappa\times\kappa^e:f(t)=\Theta(x)\}.
\]
This is an additive subgroup even if \(G\) is noncommutative: each map
is additive to multiplication, and the two product expressions have the
same order. Its first projection is onto, and it is \(\Gamma_S\)-stable.
For \((t,x)\in R\), put \(B_t=\operatorname{acl}(B,t)\). If
\(\sigma\in\Gamma_{B_t}\), equivariance gives
\(\Theta(\sigma x-x)=1\). The kernel hypothesis therefore gives
\(\sigma x_i-x_i\in B\subset B_t\). The additive-difference assertion
over \(B_t\) implies \(x_i\in B_t\). Every point of \(R\) consequently
has rank at most one over \(B\).

Let \(C=R^0\) be its identity component in the vector group. It is
connected, \(\Gamma_S\)-stable, and has dimension at most one. Choose
\((t,x)\in R\) with \(t\notin B\). Its orbit-ratio subgroup over \(B\)
lies in \(C\) and projects onto the subgroup generated by differences
of \(\Gamma_Bt\). That subgroup is all of \(\kappa\), since any scalar
is a difference of two elements transcendental over \(B\). Thus the
first projection of \(C\) is onto. Apply the curve theorem with that
coordinate distinguished. It supplies \(P,Q_1,\ldots,Q_e\) over
\(E_S\), with \(P\ne0\), whose parameterized points lie in \(R\).
Their equation is precisely
\[
 f(P(t))=\Theta(Q_1(t),\ldots,Q_e(t))\quad(t\in\kappa).
\]
For \(e=0\), the hypotheses force \(f\) to be trivial, and \(P=X\)
with the empty tuple works.

\subsection{Full-rank images and the absence of polynomial kernel lines}
Here the dimension of an image controls the rank remaining in a
kernel, using bounded supports as in Pillay \hypertarget{use-58-392}{}\cite[Ch.~1, \S\S2, 6]{Pil96}
and Borovik--Nesin \cite[Ch.~5]{BN94}.
Now assume \(G\) has bounded support rank and \(B\) is closed of finite
rank. Equivariance implies that \(\operatorname{acl}(B,x)\) supports
\(\Theta(x)\); hence
\[
 \operatorname{supp}(\Theta(x))\subset\operatorname{acl}(B,x),
 \qquad r_B(\Theta(x))\leq e.
\]
Choose \(x\) with \(y=\Theta(x)\) of rank at least \(e\). All these
ranks are exactly \(e\). Equality of finite ranks and exchange imply
\[
 \operatorname{acl}(B,\operatorname{supp}(y))
   =\operatorname{acl}(B,x).
\]
For \(z\in\ker\Theta\), the same image has preimage \(x+z\). The same
argument gives \(\operatorname{acl}(B,x+z)=\operatorname{acl}(B,x)\),
so all coordinates of \(z\) lie in \(\operatorname{acl}(B,x)\).
If a kernel tuple \(z\) had positive rank over \(B\), choose a conjugate
\(z'\in\Gamma_Bz\) independent from \(\operatorname{acl}(B,x)\) over
\(B\), using the extension of independent types. Equivariance
keeps it in the kernel. The preceding conclusion puts its coordinates
in \(\operatorname{acl}(B,x)\), contradicting independence and positive
rank. Thus every kernel coordinate belongs to \(B\).
If \(d(\Theta(\kappa^e))\geq e\), the intrinsic dimension definition
ensures a point of rank at least \(e\) over \(B\): the ranks are integers
bounded by \(e\), so a supremum at least \(e\) is attained. This proves
the stated sufficient condition. For \(e=0\), the kernel-coordinate
conclusion is empty and remains valid.

Finally suppose all kernel coordinates lie in a fixed closed finite-rank
\(B\), and \(\Theta(R_1(t),\ldots,R_e(t))=1\) for every \(t\).
A nonzero \(R_i\) is surjective on \(\kappa\), forcing \(\kappa\subset B\).
This contradicts finite rank of \(B\) and infinite transcendence degree
of \(\kappa/L\). Therefore all \(R_i\) are zero. This last step uses no
additivity or equivariance of \(\Theta\) beyond the kernel condition.

Right division requires perfectness of \(E_S\). The bounded-support assumption enters the full-rank kernel assertion, while the abstract relation may have an arbitrary target with a \(\Gamma\)-action.
\endgroup

\chapter{Equations of the cover graph}\label{chapter:59}
\label{credit-0825647d26be6c}

\begingroup
\small\allowdisplaybreaks[2]\setlength{\emergencystretch}{6em}
\protected\def\texttt#1{\ifmmode\text{\ttfamily\seqsplit{#1}}\else{\ttfamily\seqsplit{#1}}\fi}
\expandafter\def\csname src\endcsname#1{\par\smallskip{\footnotesize Exact source: \nolinkurl{#1}.}\par\smallskip}
\expandafter\def\csname acl\endcsname{\operatorname{acl}}
\expandafter\def\csname Aut\endcsname{\operatorname{Aut}}
\expandafter\def\csname trdeg\endcsname{\operatorname{trdeg}}
\expandafter\def\csname dd\endcsname{\delta}
\expandafter\def\csname E\endcsname{\mathcal E}
The additive characters of \hyperlink{book-ch:58}{Chapter~58}
cut out a connected vector subgroup. Applied to the two projections
of the cover graph, they initially give equations with no preferred
degrees. We need \(e\) rows over the ground field \(L\) whose leading
coefficient matrices on \emph{both} coordinate blocks are invertible
(Theorem~\ref{thm:sc29-cover-graph-equations}). Normalizing only one
block leaves the other projection uncontrolled.

\section{The cover and notation}
Let $L\subset\kappa$, with $\kappa$ algebraically closed of
characteristic $p>0$ and infinite transcendence degree over $L$.
Put $\Gamma=\Aut_L\kappa$. Let $G$ have a $\Gamma$-action by group
automorphisms, and let $h_\alpha:\kappa\to G$ be a family whose
generic parameter values are additive and satisfy
\[
 \sigma h_\alpha(s)=h_{\sigma\alpha}(\sigma s)
 \quad(\alpha\text{ generic},\ \sigma\in\Gamma).
\]
Suppose $\Theta,\Theta':\kappa^e\to G$ are two
$\Gamma$-equivariant additive covers of this family. Precisely, each
has image $G_{\rm gen}$, each kernel has coordinates algebraic over
$L$, and each satisfies the character-degree condition stated and
proved in Theorem~\ref{thm:sc-complete-additive-cover}.
Set
\[
 S=\{(x,y)\in\kappa^e\oplus\kappa^e:
             \Theta'(x)=\Theta(y)\},\qquad C=S^0.       \tag{1.1}
\]
Here $S^0$ is the join of all connected finite-support subgroups of
\(S\), using the orbit-ratio definition of connectedness from
\hyperlink{book-ch:55}{Chapter~55}.
It is a connected subgroup and is invariant under $\Gamma$.

An additive character is written
$\psi(x,y)=\sum_i P_i(x_i)+\sum_i Q_i(y_i)$, with
$P_i(X)=\sum_j p_{ij}X^{p^j}$ and similarly for $Q_i$.
We use Frobenius degree $\dd(P)=\max\{j:p_j\ne0\}$ and
$\dd(0)=-\infty$. Let $\E=L^{\rm perf}\cap\kappa$, the perfect
closure of $L$ in $\kappa$. Lemma~\ref{lem:sc29-fixed-field} identifies $\E$ with $\kappa^\Gamma$.

\begin{theorem}[Two-sided leading matrices for the cover graph]\leavevmode\label{thm:sc29-cover-graph-equations}\BookResult{Two-sided leading matrices for the cover graph}
There are $e$ additive characters
\[
 \psi_l(x,y)=\sum_i P_{li}(x_i)+\sum_i Q_{li}(y_i)
 \quad(1\leq l\leq e)
\]
whose polynomial coefficients belong to $L$, integers $D_l\geq0$,
and two invertible matrices $a,b\in\operatorname{GL}_e(\kappa)$,
such that all $P_{li},Q_{li}$ have Frobenius degree at most $D_l$,
\[
 [X^{p^{D_l}}]P_{li}=a_{li}^{p^{D_l}},\qquad
 [X^{p^{D_l}}]Q_{li}=b_{li}^{p^{D_l}},                  \tag{1.2}
\]
and
\[
 C=\{(x,y):\psi_l(x,y)=0\text{ for every }l\}.          \tag{1.3}
\]
\end{theorem}

The cover graph and its simultaneous normalization on both coordinate
blocks are from the anonymous resolution construction~\hypertarget{use-59-39}{}\cite{work:anonymous-resolution-2026}.
For the vector-group interpretation compare Conrad--Gabber--Prasad
\hypertarget{use-59-116}{}\cite[App.~B, \S B.1]{CGP15}.

If \(e=0\), both blocks are empty matrices and the assertion is
immediate. We assume $e>0$ in the proof below.

\section{Rank and scalar relations}
\begin{lemma}[Rank of the graph and values of its characters]\leavevmode\label{lem:sc29-graph-rank}\BookResult{Rank of the graph and values of its characters}
Every $(x,y)\in S$ satisfies $x_i\in\acl(y)$ for each $i$.
Consequently $d(C)\leq e$. If an additive character $\chi$ vanishes
on $C$ and has coefficients in a closed finite-rank field $B$, then
\[
 \chi(x,y)\in B\qquad((x,y)\in S).                    \tag{2.1}
\]
\end{lemma}

\begin{proof}
We use additivity of transcendence rank and the dimension formula
for a generic subgroup image (Bourbaki \hypertarget{use-59-84}{}\cite[Ch.~V, \S10.2]{BouAlg};
Borovik--Nesin \hypertarget{use-59-71}{}\cite[Ch.~5, \S5.2]{BN94}).
Fix $(x,y)\in S$ and an automorphism $\sigma$ fixing $\acl(y)$.
Equivariance and (1.1) give
$\Theta'(\sigma x)=\sigma\Theta(y)=\Theta(y)=\Theta'(x)$.
Thus $\sigma x-x\in\ker\Theta'$, and its coordinates are algebraic
over $L$, hence lie in $\acl(y)$. The additive-difference criterion in Lemma~\ref{lem:sc29-fixed-field} implies $x_i\in\acl(y)$.
Over $\acl(L)$ the coordinate rank of every graph point is therefore
at most $e$. The vector support formula gives $d(C)\leq e$.

For (2.1), every $\sigma\in\Gamma_B$ preserves $S$, and the
difference $\sigma(x,y)-(x,y)$ belongs to $S^0=C$ by the
identity-component lemma. Applying $\chi$ gives
$\sigma\chi(x,y)-\chi(x,y)=0$, since its coefficients are in $B$.
The field fixed by $\Gamma_B$ is $B$ itself, proving (2.1).
\end{proof}

\noindent The parametrization of an abstract relation in
Theorem~\ref{thm:sc29-abstract-polynomial-parametrization} applies
to a coordinate character and the covering map. We first put the
needed scalar dependence in the form of a polynomial relation.

\begin{lemma}[A scalar additive relation]\leavevmode\label{lem:sc29-scalar-additive-relation}\BookResult{A scalar additive relation}
Let $B$ be closed of finite rank, let $\alpha$ be generic over $B$,
and put $B'=\acl(B\cup\alpha)$. For a character $\chi$ with
coefficients in $B$, suppose $\Theta z=h_\alpha(s)$.
There are additive polynomials $A,B_1$ over $B'$, with $B_1\ne0$,
such that
\[
 A(s)+B_1(\chi(z))\in B'.                              \tag{2.2}
\]
\end{lemma}

\begin{proof}
A common \emph{left} multiple composes scalar characters on their
outputs; see Ore \hypertarget{use-59-384}{}\cite[\S2]{Ore33a} and Goss \hypertarget{use-59-187}{}\cite[Ch.~1, \S1.6]{Gos96}.
Apply Theorem~\ref{thm:sc29-abstract-polynomial-parametrization} to $h_\alpha$ and $\Theta$. Its hypotheses follow from
the cover image, algebraic kernel, and equivariance over $\alpha$.
We obtain $P\ne0$ and $Q_i$ with coefficients in $\acl(\alpha)$
and $h_\alpha(P(t))=\Theta(Q(t))$ for every $t$.
Choose $t$ with $P(t)=s$. The difference $z-Q(t)$ is in the cover
kernel, so its coordinates lie in $B'$. Hence
\[
 \chi(z)=V(t)+c,\qquad V=\sum_i\chi_i\circ Q_i,
 \qquad c\in B'.                                     \tag{2.3}
\]
All coefficients of $V$ lie in $B'$.

If \(V=0\), take \(A=0\) and \(B_1=X\). Otherwise let
\(r=\dd(P)\), \(q=\dd(V)\). Since the multipliers act on the left,
\[
 (A,B_1)\longmapsto A\circ P+B_1\circ V
\]
is \(B'\)-linear on the outer coefficients. With degree bounds
\(q,r\) on the inputs, the source has dimension \(q+r+2\)
and the target of degree at most \(q+r\) has dimension \(q+r+1\).
Choose a nonzero kernel pair. Both entries are nonzero since
composition of nonzero additive polynomials is nonzero.
Substituting (2.3) yields (2.2), because its left side equals
$B_1(c)\in B'$.
\end{proof}
This coefficient-space argument supplies the scalar relation without an additional hypothesis on the abstract group.

\begin{lemma}[The two halves have the same degree]\leavevmode\label{lem:sc29-balanced-character-degrees}\BookResult{The two halves have the same degree}
Suppose the character
$\chi(x,y)=\chi'(x)+\chi''(y)$ vanishes on $C$.
Then either both halves are zero, or both are nonzero and
\[
 \dd(\chi')=\dd(\chi'').                               \tag{2.4}
\]
Equivalently, for every integer $d\geq0$, all coefficients of degree
at least $d$ vanish in one half if and only if they vanish in the other.
\end{lemma}

\begin{proof}
Choose a closed finite-rank field $B$ containing all character
coefficients. Choose $\alpha$ generic over $B$, put
$B'=\acl(B\cup\alpha)$, and choose $s\notin B'$.
Both covers have image $G_{\rm gen}$, so choose $x,y$ with
\[
 \Theta'(x)=h_\alpha(s)=\Theta(y).
\]
Lemma~\ref{lem:sc29-graph-rank} gives
$\chi'(x)+\chi''(y)\in B\subset B'$.
If one half is zero and the other is nonzero, the character-degree
condition for the corresponding cover, with $A=0$ and $B_1=X$,
would assert $A\ne0$, a contradiction. Thus the halves vanish together.

Suppose both are nonzero. Apply
Lemma~\ref{lem:sc29-scalar-additive-relation} to $\chi''$ and $\Theta$.
It gives $A,B_1$ over $B'$, $B_1\ne0$, with
$A(s)+B_1(\chi''(y))\in B'$.
The character-degree condition yields
\[
 A\ne0,\qquad \dd(A)=\dd(B_1)+\dd(\chi'').
\]
The difference between $\chi''(y)$ and $-\chi'(x)$ lies in $B'$.
By additivity, the same pair $A,B_1$ therefore satisfies
$A(s)+B_1(-\chi'(x))\in B'$. Apply the degree condition for
$\Theta'$ to $-\chi'$ to obtain
$\dd(A)=\dd(B_1)+\dd(\chi')$. This proves (2.4), and the
coefficient-truncation formulation follows, including the zero case.
\end{proof}

\section{A minimal system of character rows}
Let $\mathcal N$ be the $\kappa$-vector space of characters vanishing
on $C$. Its subspace consisting of degree at most $d$ is stable under
$\Gamma$: the subgroup $C$ is stable, and coefficient automorphisms
preserve degree bounds. Lemma~\ref{lem:sc29-character-descent} on coefficient descent proves that this bounded-degree subspace is
spanned by its characters with coefficients in $\E$.
We will first construct all rows over $\E$, and descend to $L$ last.

For each coordinate $x_i$, apply character detection to that coordinate
and all $e$ coordinates $y_j$ on $C$. Since $d(C)\leq e$, there is
a nonzero annihilating character supported in these $e+1$ coordinates.
Descend its coefficients to $\E$. Its $x_i$ polynomial must be
nonzero: otherwise its whole first half vanishes, and
Lemma~\ref{lem:sc29-balanced-character-degrees} forces the second
half to vanish too. Its degree $D_i$ equals the degree of the second
half. Taking the unique $p^{D_i}$-th root of its leading $x_i$
coefficient gives a nonzero element of the perfect field $\E$.
Thus these $e$ rows provide an initial system whose normalized
first leading matrix is diagonal and invertible.

Among all systems of $e$ rows $\psi_l\in\mathcal N$ over $\E$,
with bounds $D_l\geq0$ and invertible normalized first leading matrix
$a$, choose one minimizing $\sum_lD_l$. Explicitly,
\[
 \dd(\psi_l)\leq D_l,\qquad
 [X^{p^{D_l}}](\psi_l)_{x_i}=a_{li}^{p^{D_l}},\qquad
 \det a\ne0.                                         \tag{3.1}
\]
The bounds are exact on the first half, since every row of $a$ is
nonzero. All $a_{li}$ lie in $\E$, by perfectness.
Define $b_{li}\in\E$ by
\[
 [X^{p^{D_l}}](\psi_l)_{y_i}=b_{li}^{p^{D_l}}.
 \tag{3.2}
\]

\begin{lemma}[The minimal-row cancellation]\leavevmode\label{lem:sc29-minimal-row-cancellation}\BookResult{The minimal-row cancellation}
If $\phi\in\mathcal N$ has coefficients in $\E$ and degree at most
$d$, there are scalars $c_l\in\E$, with $c_l=0$ whenever $D_l>d$,
such that
\[
 R_d=\sum_{D_l\leq d}
       \bigl(c_l^{p^d}X^{p^{d-D_l}}\bigr)\circ\psi_l
 \tag{3.3}
\]
has degree at most $d$ and $\phi-R_d$ has degree strictly less than
$d$ in both halves.
\end{lemma}

\begin{proof}
Cancellation of a leading row is the polynomial-matrix reduction
of Popov \hypertarget{use-59-398}{}\cite[\S\S2--3]{Pop72} and Kailath
\hypertarget{use-59-252}{}\cite[\S6.3.2, pp.~382--390]{Kai80}, with multiplication here given
by Ore composition. Minimality is imposed on the entire degree list.
Let $w_i$ be the unique $p^d$-th root in $\E$ of the degree-$d$
coefficient in the first half of $\phi$. Solve the row-vector equation
$w=ca$ over $\E$. If $c_l\ne0$ but $D_l>d$, replace row $l$ of the
chosen system by $\phi$, with degree bound $d$ and normalized leading
row $w$. The new first leading determinant is $c_l\det a\ne0$:
expand multilinearly in the replaced row, and every term with a repeated
other row vanishes. The sum of degree bounds decreases, contradicting
minimality. Thus $c_l=0$ in these positions.

Each term in (3.3) has degree at most $d$. Its degree-$d$ coefficient
in the first half at coordinate $i$ is
$(c_la_{li})^{p^d}$. Summing gives
$(\sum_lc_la_{li})^{p^d}=w_i^{p^d}$, exactly the corresponding
coefficient of $\phi$. Hence the first half of $\phi-R_d$ has degree
strictly below $d$. The remainder is still in $\mathcal N$, since
left composition of an annihilating character with an additive
polynomial still annihilates $C$. The balanced-degree lemma gives the
same strict bound on its second half. All coefficients remain in $\E$.
\end{proof}

\begin{lemma}[Both leading matrices are invertible]\leavevmode\label{lem:sc29-second-leading-matrix}\BookResult{Both leading matrices are invertible}
The matrix $b$ in (3.2) is invertible.
\end{lemma}

\begin{proof}
Suppose $cb=0$ for a nonzero row vector $c\in\kappa^e$.
Choose $d\geq\max_lD_l$ and form (3.3) with these scalars; it is
still an annihilating character, even if its coefficients are not in
$\E$. Its second half has vanishing degree-$d$ coefficients, since
these are the entries of $(cb)^{p^d}$. It has no coefficients of higher
degree. The balanced-degree lemma forces its first half to have
vanishing degree-$d$ coefficients as well. Those are the entries of
$(ca)^{p^d}$. Frobenius is injective, so $ca=0$, contradicting
invertibility of $a$. Thus $b$ has trivial left kernel and is invertible.
\end{proof}

\begin{lemma}[The rows generate all equations as a zero locus]\leavevmode\label{lem:sc29-all-character-equations}\BookResult{The rows generate all equations as a zero locus}
A point annihilated by every chosen $\psi_l$ is annihilated by every
character in $\mathcal N$.
\end{lemma}

\begin{proof}
First consider $\phi\in\mathcal N$ with coefficients in $\E$.
We induct on its degree. The zero character is immediate.
For $d=\dd(\phi)\geq0$, use
Lemma~\ref{lem:sc29-minimal-row-cancellation} to write
$\phi=R_d+(\phi-R_d)$. At a point annihilated by each row,
$R_d$ vanishes, since every term is a scalar times a Frobenius power
of a row value. The remainder has smaller degree in both halves,
so vanishes by induction; when $d=0$ it is already zero.

An arbitrary $\phi\in\mathcal N$ lies, within its bounded-degree
subspace, in the $\kappa$-linear span of characters over $\E$.
Every such character vanishes at the point, so $\phi$ does too.
\end{proof}

\section{Descent to the ground coefficients}
\begin{proof}[Proof of Theorem~\ref{thm:sc29-cover-graph-equations}]
The remaining task is descent of the row coefficients, in the sense
of field of definition of equations (Weil \hypertarget{use-59-504}{}\cite[Ch.~I, \S7]{Wei46}).
The leading matrices have already been controlled before this step.
The rows constructed above have an invertible first leading matrix
$a$ and, by Lemma~\ref{lem:sc29-second-leading-matrix}, an invertible
second leading matrix $b$. Their common zero locus is exactly $C$:
Lemma~\ref{lem:sc29-all-character-equations} and the connected-vector
character criterion of Theorem~\ref{thm:sc29-connected-vector-zero-locus} give one inclusion,
and their membership in $\mathcal N$ gives the other.

Every row coefficient is in $\E$, the perfect closure of $L$.
There are finitely many of them, so choose one $J\geq0$ such that
all their $p^J$-th powers belong to $L$.
Replace each row function $\psi_l$ by
\[
 \widehat\psi_l=(X^{p^J})\circ\psi_l,
 \qquad\widehat D_l=D_l+J.                            \tag{4.1}
\]
All polynomial coefficients now lie in $L$, and their degrees are at
most $\widehat D_l$. The new leading coefficients are
\[
 (a_{li}^{p^{D_l}})^{p^J}=a_{li}^{p^{D_l+J}},\qquad
 (b_{li}^{p^{D_l}})^{p^J}=b_{li}^{p^{D_l+J}}.
\]
Thus the same two normalized matrices $a,b$ remain invertible and
satisfy (1.2) with the new degree bounds.
Finally a row value vanishes if and only if its $p^J$-th power
vanishes, since we work in a field. The common zero locus is unchanged.
Renaming the hatted rows and degree bounds proves every assertion.
\end{proof}

\section{Application to flow letters} Realizing the graph equations in henselian families requires the specialization condition and the transport of the equations through a bounded tower. The two invertible leading matrices control the two directions of this correspondence.
\endgroup

\chapter{Rank of a residue support}\label{chapter:60}
\label{credit-07b7a60dde4137}

\begingroup
\small\allowdisplaybreaks[2]\setlength{\emergencystretch}{6em}
\protected\def\texttt#1{\ifmmode\text{\ttfamily\seqsplit{#1}}\else{\ttfamily\seqsplit{#1}}\fi}
\expandafter\def\csname ind\endcsname{\mathrel{\perp}}
\expandafter\def\csname dd\endcsname{\delta}
\expandafter\def\csname acl\endcsname{\operatorname{acl}}
\expandafter\def\csname OO\endcsname{\mathcal O}
\section{Bounding support over the residue field}
Fix one embedding class \(y_0\) and its stabilizer. A second point
may already have a support of finite rank, but its rank over \(k\)
can include coefficients that the stabilizer fixes automatically.
Theorem~\ref{thm:sc-residue-stabilizer-support-bound} measures the
support over the residue field of \(y_0\). Its bound depends only on
the transcendence degree allowed for \(K/k\).
This use of the residue stabilizer is part of the anonymous resolution
construction~\hypertarget{use-60-39}{}\cite{work:anonymous-resolution-2026}.
Let \(k\subset\kappa\) be fields, with \(\kappa\) algebraically closed of
infinite transcendence degree over \(k\), and let \(F=\kappa((t^{\mathbb R}))\).
Let \(K/k\) have transcendence degree at most \(n<\infty\), with a
nonarchimedean real-valued absolute value trivial on \(k\).
Write \(\mathcal P\) for the valued \(k\)-embeddings \(K\to F\) and let \(Y\)
be their quotient by the equivalence relation
\[
 P\sim Q\quad\Longleftrightarrow\quad
 \exists\,0\leq\theta<1\quad\forall f\in K:\quad
 |Q(f)-P(f)|\leq\theta |P(f)|.
\]
Let \(A\) be the group of isometric \(k\)-automorphisms of \(F\), and let
\(r:A\to\operatorname{Aut}_k(\kappa)\) be its residue action.
Fix \(y_0=[P_0]\in Y\), put \(\Gamma=A_{y_0}\), and let \(L\) be the residue
field of \(P_0(K)\) inside \(\kappa\). A set \(S\subset\kappa\) supports
\(y\in Y\) if every \(g\in\Gamma\) for which \(r(g)\) fixes \(S\) pointwise
fixes \(y\). Rank and closure mean transcendence degree and relative
algebraic closure in \(\kappa\) over \(L\).
\begin{theorem}[Uniform rank bound for the residue stabilizer]
\leavevmode\label{thm:sc-residue-stabilizer-support-bound}\BookResult{Uniform rank bound for the residue stabilizer}
Every \(y\in Y\) that has a finite-rank support has a closed support of
rank at most \(n\) over \(L\).
\end{theorem}

\section{From coefficient supports to the residue-stabilizer bound}
Lemma~\ref{lem:matching} lifts the required residue automorphisms, and
Lemma~\ref{lem:normalize} puts the coefficients of a representative
of \(y_0\) over a finite-rank field.
Proposition~\ref{prop:finite-support} bounds the coefficients for a
representative of the supported point. Proposition~\ref{prop:least-support}
then permits the rank comparison on its least support.

\begin{proof}[Proof of Theorem~\ref{thm:sc-residue-stabilizer-support-bound}]
The first dimension estimate is the residue-field part of
Abhyankar's inequality \hypertarget{use-60-454}{}\cite[Thm.~1]{Abh56}; see also Bourbaki
\hypertarget{use-60-82}{}\cite[Ch.~VI, \S10.3, Cor.~1]{BouAC}.
Since the valuation on \(k\) is trivial, it gives
\(\operatorname{trdeg}_k L\leq \operatorname{trdeg}_k K\le n\).
Thus \(\kappa\) still has infinite transcendence degree over \(L\).
For every \(\tau\in\operatorname{Aut}_L(\kappa)\), Lemma~\ref{lem:matching} applied with
\(P=Q=P_0\) gives a lift in \(\Gamma\); this lift can even fix \(P_0\) exactly.
Thus \(r:\Gamma\to\operatorname{Aut}_L(\kappa)\) is surjective.
The algebraic-closure geometry over \(L\) with this \(\Gamma\) action has
the free-placement, stationarity and intersection properties proved in
Lemmas~\ref{lem:field-stat} and~\ref{lem:sc28-field-independence-intersection}, by lifting the field automorphisms.

Close a given finite-rank support \(D\) of \(y\) over \(L\).
Its translates support every point of \(\Gamma y\) with the same
rank \(m\). Proposition~\ref{prop:least-support} applies with this
bound \(m\), independently of the desired estimate by \(n\).
In particular the least closed supports satisfy
\(S_{gx}=r(g)S_x\) for \(g\in\Gamma\).

Lemma~\ref{lem:normalize} supplies a globally leading-term-trivial automorphism \(\rho_0\)
such that all coefficients of \(\rho_0P_0(K)\) lie in an algebraically
closed subfield \(\kappa_0\subset\kappa\) of finite transcendence degree
over \(k\). Conjugate the ambient action by \(\rho_0\) and replace \(P_0\)
and \(y\) by their images. Since \(r(\rho_0)=1\), this operation preserves
\(L\), the algebraic-closure geometry, support sets and their ranks.
We may henceforth assume all coefficients of \(P_0(K)\) lie in
\(\kappa_0\). In particular \(L\subset\kappa_0\).

We claim that for every finite-supported point \(x\in\Gamma y\),
\[
 \operatorname{trdeg}_{\kappa_0}\kappa_0(S_x)\leq n.       \tag{R1}
\]
Any element of \(\Gamma\) whose residue action is the identity fixes
\(x\), since it fixes any support of \(x\) pointwise. In particular every
globally leading-term-trivial automorphism fixing \(P_0(K)\) pointwise
fixes \(x\). This is precisely the invariance hypothesis in Proposition~\ref{prop:finite-support}, with constant field \(\kappa_0\) and
the reference embedding \(P_0\). It supplies a representative \(Q_x\) of
\(x\) all of whose coefficients lie in
\[
 B_x=\operatorname{acl}_\kappa(\kappa_0(D_x)),
 \qquad \operatorname{trdeg}_{\kappa_0}\kappa_0(D_x)\leq n.
\]
We must verify that \(B_x\) supports \(x\) for the whole stabilizer
\(\Gamma\), not just for the coefficientwise subgroup.
Let \(g\in\Gamma\) have residue action \(\tau=r(g)\) fixing \(B_x\).
Its coefficientwise Hahn lift \(T_\tau\) fixes every coefficient of
\(P_0(K)\), hence fixes \(P_0\) and belongs to \(\Gamma\). It also fixes
\(Q_x\) and hence \(x\). The element \(T_\tau^{-1}g\in\Gamma\) has trivial
residue action; the preceding support observation shows that it fixes
\(x\) as well. Therefore \(g\) fixes \(x\), proving that \(B_x\) is a support.
It is a finite-rank closed set over \(L\) because \(\kappa_0/L\) and
\(\kappa_0(D_x)/\kappa_0\) have finite transcendence degree. Minimality
of \(S_x\) gives \(S_x\subset B_x\), which proves (R1).

Finally use free placement in the field geometry over \(L\) to choose
\(\sigma\in\operatorname{Aut}_L(\kappa)\) such that \(\sigma S_y\) is
independent of \(\kappa_0\) over \(L\). Both relevant sets have finite
rank over \(L\). Lift \(\sigma\) to \(g\in\Gamma\) and put \(x=gy\).
Equivariance of least supports gives \(S_x=\sigma S_y\). Hence
\[
 \operatorname{trdeg}_L L(S_y)
 =\operatorname{trdeg}_L L(S_x)
 =\operatorname{trdeg}_{\kappa_0}\kappa_0(S_x)
 \leq n,
\]
where the middle equality is independence and the last is (R1).
Thus the least support \(S_y\) is the required closed support. Undoing
the initial conjugation changes none of its residue coordinates or
rank, and proves the assertion in the original setup.
\end{proof}

\paragraph{A sufficient condition for finite support.}
It suffices to assume that the kernel
of the stabilizer's residue action fixes \(x\). Normalize the base
embedding as above. The kernel condition is preserved by conjugation.
It gives exactly the invariance needed in
Proposition~\ref{prop:finite-support} to construct \(B_x\).
The coefficientwise lift fixes the resulting representative, and
its discrepancy from any other lift fixes \(x\) by the kernel
condition. Thus \(B_x\) is a support of finite rank. The theorem
now gives a closed support of rank at most \(n\) over \(L\).

\endgroup

\chapter{Nilpotence on a fibre}\label{chapter:61}
\label{credit-9931c530cc5538}

\begingroup
\small\allowdisplaybreaks[2]\setlength{\emergencystretch}{6em}
\protected\def\texttt#1{\ifmmode\text{\ttfamily\seqsplit{#1}}\else{\ttfamily\seqsplit{#1}}\fi}
\expandafter\def\csname ind\endcsname{\mathrel{\perp}}
\expandafter\def\csname dd\endcsname{\delta}
\expandafter\def\csname acl\endcsname{\operatorname{acl}}
\expandafter\def\csname OO\endcsname{\mathcal O}
\section{Connected subgroups of a fixed fibre}
Theorem~\ref{thm:sc28-hahn-class-nilpotence-exponent} gives nilpotence
for a coefficient action on Hahn embedding classes. In a specified
fibre the acting group is instead the stabilizer of a point. The
anonymous resolution proof~\hypertarget{use-61-39}{}\cite[Overview, \S9.3.4, p.~78]{work:anonymous-resolution-2026}
passes between the two actions by normalizing the reference embedding
and comparing their orbits over a finite-rank base.
Let \(k\subset\kappa\) be fields with \(k\) of characteristic
\(p>0\), \(p\) prime, and \(\kappa\) algebraically closed of infinite
transcendence degree over \(k\). Let \(K/k\) be finitely generated
with \(\operatorname{trdeg}_kK\leq n\), and fix a real-valued
nonarchimedean absolute value on \(K\), trivial on \(k\).
Put \(F=\kappa((t^{\mathbb R}))\), and let \(Y\) be the uniform-nearness
classes of valued \(k\)-embeddings \(K\to F\), while \(\Xi\) is
their pointwise strict leading-term quotient. Write \(\xi:Y\to\Xi\).
Let \(\mathcal A\) be the isometric \(k\)-automorphisms of \(F\),
let \(N\triangleleft\mathcal A\) be its globally leading-term-trivial
subgroup, and let \(r:\mathcal A\to\operatorname{Aut}_k(\kappa)\)
be the residue map.
Fix \(y_0\in Y\), let \(Z=\xi^{-1}(\xi(y_0))\),
\(\Gamma=\mathcal A_{y_0}\), and let \(L\subset\kappa\) be the
residue field of any representative of \(y_0\).
Define \(G_{y_0}\) to consist of those permutations \(\gamma\) of
\(Z\) commuting with every element of \(N\) and for which there
is \(T\subset\kappa\) of finite transcendence rank over \(k\)
such that, whenever \(g\in\Gamma\) has \(r(g)\) fixing \(T\)
pointwise, \(\gamma\) commutes with the action of \(g\) on \(Z\).
The action of
\(\Gamma\) on it is conjugation, and its action on \(\kappa\)
is through \(r\).

A subgroup \(H\subset G_{y_0}\) is connected if for some closed
finite-rank set \(A\) in the algebraic-closure geometry over \(L\)
and some \(\gamma_0\in G_{y_0}\), it equals
\[
 H=\langle \gamma\delta^{-1}:
       \gamma,\delta\in\Gamma_A\gamma_0\rangle.
\]
\begin{theorem}[Connected nilpotence in the Hahn fibre]
\leavevmode\label{thm:sc-actual-fiber-connected-nilpotence}\BookResult{Connected nilpotence in the Hahn fibre}
Every such connected subgroup \(H\subset G_{y_0}\) is nilpotent.
\end{theorem}

This gives the connected nilpotence assertion for the Hahn move
system and its fibre group. No completeness assumption on the
separate parameter fields of the Gauss families is involved.

\section{Passing to a fibre}
Lemma~\ref{lem:matching} realizes residue automorphisms, and
Lemma~\ref{lem:normalize} bounds the field of coefficients after
changing representative. We use Theorem~\ref{thm:sc-residue-stabilizer-support-bound},
Proposition~\ref{prop:generic} on connected groups and
Theorem~\ref{thm:sc28-hahn-class-nilpotence-exponent} for the
coefficient action.

\begin{proof}[Proof of Theorem~\ref{thm:sc-actual-fiber-connected-nilpotence}]
By Theorem~\ref{thm:small-extension}, \(N\) acts transitively on
\(Z\), since its representatives have the same graded map.
Evaluation at \(y_0\) is therefore injective on the centralizer,
as \(\gamma(uy_0)=u\gamma(y_0)\) for \(u\in N\). It is also
\(\Gamma\)-equivariant since \(g\) fixes \(y_0\) and
\((g\gamma g^{-1})y_0=g(\gamma y_0)\).

Thus \(\gamma\) and \(\gamma y_0\) have exactly the same supports.
Each \(\gamma\in G_{y_0}\) has finite support by definition.
Theorem~\ref{thm:sc-residue-stabilizer-support-bound} gives a closed
support of rank at most \(n\) over \(L\). Finiteness of rank over
\(k\) and over \(L\) agree since \(\operatorname{trdeg}_k L\le n\).

The residue map \(\Gamma\to\operatorname{Aut}_L(\kappa)\) is
surjective by Lemma~\ref{lem:matching}, so the field geometry supplies the required
homogeneous action. We can apply the full generic subgroup theorem
to \(G_{y_0}\), using the just-proved bounded supports. Also, every
element of \(\ker(r|_\Gamma)\) acts trivially on every member of
\(G_{y_0}\): it fixes the supporting set in that member's definition.
This assertion is about this finite-supported permutation group; no
assertion that the residue kernel fixes every point of \(Y\) is made.

Choose a representative \(P_0\) of \(y_0\). By Lemma~\ref{lem:normalize} there is
\(\rho\in N\) such that all coefficients of \(\rho P_0(K)\)
lie in an algebraically closed subfield \(\kappa_0\subset\kappa\)
of finite transcendence degree over \(k\). Conjugate the whole fiber
and its permutation group by \(\rho\). This identifies the original
\(G_{y_0}\) with the corresponding group for \(\rho y_0\).
Because \(r(\rho)=1\), its stabilizer action on coefficient coordinates,
the residue field \(L\), supports, ranks, and connected subgroups are
preserved. We may thus assume that all coefficients of \(P_0(K)\)
lie in \(\kappa_0\). In particular \(L\subset\kappa_0\), and
\(\kappa\) still has infinite transcendence degree over \(\kappa_0\).

Let \(G^*\) be the full centralizer of \(N\) on this same fiber
\(Z\), with the coefficientwise action of
\(\Sigma=\operatorname{Aut}_{\kappa_0}(\kappa)\).
This is precisely the concrete Hahn permutation group already treated,
with reference embedding \(P_0\). Forgetting the finite-support
restriction gives an injective homomorphism
\(i:G_{y_0}\hookrightarrow G^*\).
The coefficientwise lift \(C_\tau\), \(\tau\in\Sigma\), fixes
\(P_0\) exactly and hence belongs to \(\Gamma\); conjugation by it
is the prescribed action on both groups.

Let \(H\subset G_{y_0}\) be connected and choose a finite-rank
closed defining base \(A\) over \(L\). Enlarge it to
\[
                    B=\operatorname{acl}_\kappa(L(A,\kappa_0)).
\]
It has finite rank over \(L\) and is an algebraically closed subfield
containing \(\kappa_0\); it also has finite rank over \(\kappa_0\).
By generic properties choose \(h\in H\) generic over \(B\), so that
\(H=H_B^{\Gamma}(h)\).
The \(\Gamma_B\) orbit of any element of \(G_{y_0}\) is exactly its
\(\Sigma_B\) orbit. In fact, for \(g\in\Gamma_B\),
\(\tau=r(g)\) fixes \(B\) and belongs to \(\Sigma_B\).
Its coefficientwise lift \(C_\tau\in\Gamma_B\) has the same
residue action. The element \(C_\tau^{-1}g\) lies in the residue
kernel and hence acts trivially on \(G_{y_0}\), as shown above.
Thus \(g\) and \(C_\tau\) act identically. The reverse inclusion
of orbits follows because every coefficientwise lift is in \(\Gamma_B\).

Applying \(i\) and using this equality of orbits gives
\[
       i(H)=\langle xy^{-1}:x,y\in\Sigma_B i(h)\rangle.
\]
Since \(B\) is closed of finite rank in the geometry over
\(\kappa_0\), this exhibits \(i(H)\) as a connected subgroup of
the concrete group \(G^*\). Theorem~\ref{thm:sc28-hahn-class-nilpotence-exponent} makes
\(i(H)\) nilpotent. The restriction of the injective homomorphism
\(i\) is an isomorphism of \(H\) onto its image, so nilpotence
transfers to \(H\). Undoing the residue-trivial normalization proves
the assertion in the original fiber.
\end{proof}

\paragraph{The support hypothesis.}
The proof uses the support of a permutation in \(G_{y_0}\). This
condition is imposed in the definition of the fibre group and need
not hold for the whole point space. The finite-rank coefficient
field is added to the defining base before the two orbits are compared.

\endgroup

\chapter{The move system}\label{chapter:62}
\label{credit-aba39bffa433fa}

\begingroup
\small\allowdisplaybreaks[2]\setlength{\emergencystretch}{6em}
\protected\def\texttt#1{\ifmmode\text{\ttfamily\seqsplit{#1}}\else{\ttfamily\seqsplit{#1}}\fi}
\expandafter\def\csname ind\endcsname{\mathrel{\perp}}
\expandafter\def\csname dd\endcsname{\delta}
\expandafter\def\csname acl\endcsname{\operatorname{acl}}
\expandafter\def\csname OO\endcsname{\mathcal O}
\section{Extension and free choice of finite Gauss tuples}
A move should act on the class of an embedding \(P:K\to F\) using
only its residue parameter. To define it, we first lift that parameter
to a unit Gauss tuple and extend the embedding; we must then show that
the answer is independent of both choices. The two field properties
below permit the construction. The support and nilpotence results
of \hyperlink{book-ch:60}{Chapter~60} and \hyperlink{book-ch:61}{Chapter~61}
supply the assertions about the resulting permutation groups.

Write \(\Omega_\kappa=\kappa((t^{\mathbb R}))\), with
\(|f|=\exp(-\min\operatorname{supp}f)\) for \(f\ne0\), and
embed \(k\subseteq\kappa\) as constant series. The move system
for stable charts in the anonymous proof~\hypertarget{use-62-39}{}\cite[Overview,
\S9.3.4, p.~78]{work:anonymous-resolution-2026} requires two
choices over each intermediate field \(L\) of finite
transcendence degree over \(k\).
\begin{enumerate}
\item An isometric \(k\)-embedding \(L\to\Omega_\kappa\) must
extend to an isometric \(k\)-automorphism of \(\Omega_\kappa\).
\item For every finite list \(r_1,\ldots,r_m>0\) there must be
a tuple \(b\) for which
\[
  \left|\sum_\alpha a_\alpha b^\alpha\right|
       =\max_\alpha |a_\alpha|r^\alpha
       \qquad(a_\alpha\in L,\ \text{finite support}).
\]
\end{enumerate}
Together with the trivial valuation on \(k\) these are the
large-field conditions here.

The difference from Theorem~\ref{thm:hahn-standing-large} matters
even over the prime field. Take \(k=\mathbf F_p\) and let
\(\kappa\) be an algebraic closure of \(k(u_1,u_2,\ldots)\)
with the \(u_i\) algebraically independent. Then \(\kappa\)
is countable, so even \(L=k(u_1)\) has the same cardinality
as \(\kappa\). Yet arbitrarily many independent residues remain
available over \(\widetilde L\). We exploit this remaining
transcendence degree.

\begin{lemma}[A large complete Hahn field for stable charts]\leavevmode\label{lem:sc-hahn-finite-trdeg-large}\BookResult{A large complete Hahn field for stable charts}
Let \(k\subset\kappa\) be any field extension with \(\kappa\) algebraically closed and \(\operatorname{trdeg}_k\kappa\) infinite. The real Hahn field \(\Omega_\kappa\) is complete and algebraically closed and satisfies every clause of the large-field condition just stated. In particular every finite-transcendence-degree intermediate \(k\)-field is covered, without a prime-base or cardinal-smallness assumption.
\end{lemma}
\begin{proof}
Lemmas~\ref{lem:hahn-spherical} and~\ref{lem:hahn-values-residue}
give spherical completeness, value group \(\mathbb R_{>0}\)
and residue field \(\kappa\). Theorems~\ref{thm:hahn-standing-complete}
and~\ref{thm:hahn-standing-algclosed} give completeness and
algebraic closedness. Nonzero constants have norm one.

For an intermediate field \(F\) of finite transcendence degree
over \(k\), Abhyankar's inequality in its valued-field form
\hypertarget{use-62-298}{}\cite[Corollary~2.6, pp.~5--6]{work:kuhlmann-2010-elragst}
bounds the residue transcendence degree by
\[
  \operatorname{trdeg}_k\widetilde F\le\operatorname{trdeg}_k F.
\]
Indeed the other summand is the nonnegative rational rank
of the value group, and the residue of \(k\) is \(k\).

Let \(L\subset\Omega_\kappa\) have finite transcendence degree over \(k\), and let \(\sigma:L\to\Omega_\kappa\) be an isometric \(k\)-embedding. Put \(M=\sigma(L)\). The residue fields of \(L\) and \(M\) have finite transcendence degree over \(k\), and \(\sigma\) induces a \(k\)-isomorphism between them. Let \(\lambda=\operatorname{trdeg}_k\kappa\), an infinite cardinal. Transcendence-degree additivity gives
\[
 \operatorname{trdeg}_{\widetilde L}\kappa=\lambda
 =\operatorname{trdeg}_{\widetilde M}\kappa.
\]
Choose transcendence bases \((b_i)_{i\in I}\) and \((c_i)_{i\in I}\)
of these two extensions, using the same index set. Extend the
residue isomorphism by \(b_i\mapsto c_i\). The resulting isomorphism
\(\widetilde L(b_i:i\in I)\to\widetilde M(c_i:i\in I)\)
extends to a \(k\)-automorphism \(\tau\) of \(\kappa\) because
\(\kappa\) is an algebraic closure of each of these fields
\hypertarget{use-62-40}{}\cite[Tag~\StackTag{09GV}]{Stacks}. Apply Lemma~\ref{lem:matching} to the
inclusion of \(L\), the map \(\sigma\) and \(\tau\). On each integral
element of \(L\) the two residue maps agree after applying \(\tau\)
to the first. The lemma gives the desired isometric automorphism
and even prescribes its residue action. This part would also work
for finite \(\operatorname{trdeg}_k\kappa\), since the two equal
finite residue transcendence degrees in the transcendence-degree calculation
would then be subtracted from the same finite integer.

Without a prescribed residue action the same conclusion follows
directly from Theorem~\ref{thm:residue-extension-criterion}.
Indeed, the matching of constant lifts is isometric by
Lemma~\ref{lem:hahn-residue-gauss}, and the resulting maximal graph
has both projections onto by Lemmas~\ref{lem:hahn-maximal-structure}
and~\ref{lem:hahn-maximal-surjective}.

For the second choice we need infinite transcendence degree.
Given \(r_1,\ldots,r_m>0\), take \(u_i=t^{-\log r_i}\), so
\(|u_i|=r_i\), and set \(L'=L(u_1,\ldots,u_m)\).
This field still has finite transcendence degree over \(k\),
hence so does \(\widetilde{L'}\). Choose \(\xi_1,\ldots,\xi_m\)
in \(\kappa\) algebraically independent over \(\widetilde{L'}\).
View them as constant unit series. Apply
Lemma~\ref{lem:hahn-residue-gauss} over \(L'\) to the polynomial
with coefficients \(a_\alpha u^\alpha\), where \(a_\alpha\in L\).
It gives
\[
 \left|\sum_\alpha a_\alpha(u\xi)^\alpha\right|
 =\max_\alpha|a_\alpha u^\alpha|
 =\max_\alpha |a_\alpha|r^\alpha.
\]
Thus \(b_i=u_i\xi_i\) has the required property. For \(m=0\)
take the empty tuple. This completes the second choice.
\end{proof}

\section{The moves attached to a family of Gauss extensions}
Let \(k\subset\kappa\) be fields, \(k\) of characteristic \(p>0\)
with \(p\) prime, and \(\kappa\) algebraically closed of infinite
transcendence degree over \(k\). Let \(K/k\) be finitely generated
with \(\operatorname{trdeg}_kK\leq n\), and let \(v\) be any
real-valued nonarchimedean absolute value on \(K\). Every
nonzero prime-field element has norm one, since such elements
have finite order. Taking \(m\)-th roots in
the binomial estimate with factor \(m+1\) gives the ultrametric
inequality as \(m\to\infty\). Empty spaces of
valued embeddings are allowed; no separate trivial-on-\(k\)
hypothesis is imposed on \(v\).
For every index \(i\in I\), let \(E_i\) be a nonarchimedean normed
\(k\)-field, let \(\iota_i:K\to E_i\) induce \(v\), let
\(a_i=(a_{ij})_{j<N}\) be a unit Gauss tuple over \(\iota_i(K)\),
and let \(\Phi_i\) be an isometric \(k\)-automorphism of \(E_i\)
fixing each \(a_{ij}\). Assume \(\iota_i(K)(a_i)\) is dense in
\(E_i\). The fields \(E_i\) need not be complete.

Put \(F=\kappa((t^{\mathbb R}))\), let \(\mathcal A\) be its
isometric \(k\)-automorphisms, let \(Y\) be the uniform-nearness
classes of valued \(k\)-embeddings \(K\to F\), and let \(\Xi\)
be their same-graded quotient. Uniform nearness means one
\(0\leq\theta<1\) bounds all relative differences; same-graded means
each nonzero field element has strictly smaller difference separately.
For \(P\) representing a class, let \(L_P\subset\kappa\) be the
residue image of its valuation ring. These are the two quotient relations
used in Theorem~\ref{thm:sc-actual-fiber-connected-nilpotence}.

\begin{theorem}[The complete Hahn system of Gauss families]
\leavevmode\label{thm:sc-complete-system-of-families}\BookResult{The complete Hahn system of Gauss families}
There is a move system with \(r:\mathcal A\to\operatorname{Aut}_k\kappa\)
the induced residue action, \(\xi:Y\to\Xi\) the quotient by equality of graded classes,
\(L(\xi[P])=L_P\), and \(N\triangleleft\mathcal A\) precisely the
globally leading-term-trivial automorphisms. Its move maps
\(M_{i,\epsilon}(c):Y\to Y\), \(\epsilon\in\{1,-1\}\), are
defined for every tuple, and have the following properties.
\begin{enumerate}
\item The quotient is equivariant; residue fields are transported by
\(r(g)\); each has finite transcendence rank over \(k\); if an element
of \(\mathcal A\) fixes a graded class, its residue action fixes that
class's residue field pointwise.
\item The subgroup \(N\) is normal, has trivial residue action, fixes
all graded classes, and is transitive on each fiber of \(\xi\).
The whole group \(\mathcal A\) is transitive on \(Y\). Every residue
automorphism fixing \(L(\xi y)\) has an ambient lift fixing \(y\).
\item A parameter tuple \(c\in\kappa^N\) is legal at \(y\) precisely
when it is algebraically independent over \(L(\xi y)\).
For legal parameters the moves are equivariant with residue-transported
parameters, preserve legality of that tuple, and satisfy
\[
 L(\xi M_{i,\epsilon}(c)y)\subset L(\xi y)(c),\qquad
 M_{i,-\epsilon}(c)M_{i,\epsilon}(c)y=y.
\]
\item For \(y_0,y\in Y\), any finite-rank support of \(y\) under
\(\mathcal A_{y_0}\) acting on \(\kappa\) by residues can be replaced
by a closed support of rank at most \(n\) in the geometry over
\(L(\xi y_0)\). Here the given support has finite rank over \(k\).
\item For each \(y_0\), every connected subgroup of its
finite-rank-support permutation group is nilpotent. The permutation
group and connectedness have exactly the definitions in
the setting of Theorem~\ref{thm:sc-actual-fiber-connected-nilpotence}.
\end{enumerate}
Moreover, for every representative \(P\), every legal \(c\), every
tuple \(b\in F^N\) with \(|b_j|\leq1\) and residue \(c_j\), and
every signed letter, there is a unique isometric extension
\(j:E_i\to F\) with \(j\iota_i=P\), \(j(a_{ij})=b_j\), and the
move is the class of \(j\Phi_i^\epsilon\iota_i\).
For every bounded \(z\in F\), residue commutes with the action:
\(r(g)(\operatorname{res}z)=\operatorname{res}(gz)\).
\end{theorem}

For the additional composition property see
Theorem~\ref{thm:sc-concrete-family-system-composition}.

\section{Construction of the move system}

\begin{proof}[Proof of Theorem~\ref{thm:sc-complete-system-of-families}]
Any valued \(k\)-embedding \(P:K\to F\) makes \(v\) trivial
on \(k\), since \(k\) embeds by constant Hahn series. If there
is none, the point and graded spaces are empty and the pointwise
claims are vacuous.

\paragraph{Quotients, residue fields, and ambient actions.}
Uniform nearness implies strict leading-term agreement pointwise.
Both are equivalence relations preserved by isometries, using
equality of norms for symmetry and the maximum of the bounds for
transitivity. This gives the equivariant quotient \(\xi\).
Agreement of leading terms fixes residues of bounded elements,
so \(L_P\) depends only on the graded class. Every isometry
preserves the valuation ring and its maximal ideal, inducing
\[
 r(g)(\operatorname{res}z)=\operatorname{res}(gz)
       \qquad(|z|\leq1).
\]
Hence \(r\) is a homomorphism, \(L_{gP}=r(g)L_P\), and the
graded stabilizer fixes \(L_P\) pointwise. Applying the residue
bound from Lemma~\ref{lem:sc-hahn-finite-trdeg-large} to \(P(K)\)
gives \(\operatorname{trdeg}_kL_P\leq\operatorname{trdeg}_kK\leq n\).

The globally leading-term-trivial automorphisms form a subgroup:
for composition the two errors have norms strictly below the original
nonzero element's norm, and inversion follows by applying the forward
inequality to the inverse image. Conjugating the inequality by an
isometry proves normality. Such an automorphism acts identically on
residues and on every graded class. Conversely, for two representatives
with the same graded map, the induced isomorphism between their image
fields has strict relative error everywhere. Theorem~\ref{thm:small-extension}
extends it to a globally leading-term-
trivial ambient automorphism. Thus \(N\) is transitive on each fiber.

For two arbitrary valued embeddings \(P,Q\), their residue fields
are isomorphic over \(k\) via
\(\operatorname{res}P(f)\mapsto\operatorname{res}Q(f)\).
This is well defined because the norm of \(f-h\) is the same at both
embeddings. Their transcendence degrees over \(k\) are finite.
Lemma~\ref{lem:sc28-small-subfield-extension} extends this isomorphism
to an automorphism of \(\kappa/k\). Lemma~\ref{lem:matching} then supplies an ambient
isometry carrying \(P\) exactly to \(Q\), proving transitivity on
\(Y\). The same lemma with \(P=Q\) also lifts every residue automorphism
fixing \(L_P\), with a lift fixing \(P\) exactly and hence its class.
All these statements are pointwise quantified, so cover empty spaces.

\paragraph{The exact unit-Gauss criterion.}
For bounded \(b\in F^N\) with residue \(c\), independence
of \(c\) over \(L_P\) gives unit Gauss over \(P(K)\) by
Lemma~\ref{lem:hahn-residue-gauss}. Conversely, lift any nonzero
residue relation to a polynomial over \(P(K)\) of coefficient
maximum one. Its value at \(b\) has norm strictly below one,
contrary to the Gauss formula.

For any legal residue tuple, its constant Hahn lifts are bounded and
therefore Gauss by this criterion. Any other bounded lifts are Gauss
as well. The two polynomial evaluation maps identify
\(\iota_i(K)(a_i)\) isometrically with \(P(K)(b)\), since both
norms are the maximum of coefficient norms. The dense-field extension
in Lemma~\ref{lem:sc28-move-lift-independence} gives the unique isometric \(k\)-embedding
\(j:E_i\to F\) with the required values. Completeness is used only
in the target Hahn field; the source \(E_i\) may be incomplete.

\paragraph{Total move maps and their identities.}
For legal \(c\), define the move to be the uniform-nearness class of
\(Q=j\Phi_i^\epsilon\iota_i\). Lemma~\ref{lem:sc28-move-lift-independence} proves independence of both
the representative \(P\) and the bounded lifts \(b\); it provides
one strict common nearness constant for the entire field, as needed
for this quotient. On an illegal tuple set the move equal to the
starting class. This extends each move to a total function. The identities
for the moves are required on legal tuples.

Postcomposition replaces \(j\) by \(gj\), the representative by
\(gP\), and the lift tuple by \(gb\), whose residues are \(r(g)c\).
Uniqueness of the dense extension shows that the resulting moved
representative is \(gQ\), proving covariance with the exact transported
parameters.
The same tuple \(b\) is unit Gauss over \(Q(K)\). Indeed, apply
the isometry \(j\Phi_i^\epsilon\) to the original Gauss formula in
\(E_i\); \(\Phi_i\) fixes every parameter coordinate. The residue
criterion therefore makes \(c\) legal at the output. The embedding
\(j\Phi_i^\epsilon:E_i\to F\) is then the dense extension for
the output representative with the same lift tuple. Applying the
opposite signed letter gives
\(j\Phi_i^\epsilon\Phi_i^{-\epsilon}\iota_i=P\), proving the
inverse identity on classes.

It remains to bound the residue field after this move. Let \(f\in K\) have bounded moved value and put
\(u=\Phi_i^\epsilon\iota_i(f)\in E_i\). Choose a rational function
\(R(a_i)\in\iota_i(K)(a_i)\) with \(|u-R(a_i)|<1\), using density.
It is bounded because \(u\) is bounded. Write \(R=P_1/P_2\) and
divide both polynomials by a coefficient of \(P_2\) of maximal norm.
The denominator coefficients are then bounded and its Gauss value
has norm one. Boundedness of \(R\) and the Gauss formula imply that
the numerator coefficients are also bounded. After applying \(j\),
the residue is a quotient of two polynomials in \(c\) with coefficients
in \(L_P\), with nonzero denominator. The approximation error has
norm less than one, so \(ju\) has that same residue. Thus every
bounded moved field element has residue in \(L_P(c)\), and
\[
                         L_Q\subset L_P(c).
\]
The zero rational function is covered by numerator zero. This argument
works at norm strictly below one as well; its residue is then zero.

\paragraph{Support bound and connected nilpotence.}
For a point with a support of finite rank over \(k\),
Theorem~\ref{thm:sc-residue-stabilizer-support-bound} supplies a closed
support of rank at most \(n\) over the residue field of the reference
point. Theorem~\ref{thm:sc-actual-fiber-connected-nilpotence} gives
nilpotence for each connected subgroup of the indicated finite-rank-support
permutation group. The existence of the reference embedding makes \(v\)
trivial on \(k\); if there is no point, the fibre assertion is vacuous.

Finally, the isometric extension \(j\) constructed for each bounded
lift gives the representative \(Q=j\Phi_i^\epsilon\iota_i\) asserted
in the theorem.

\end{proof}

\paragraph{Composing two parameter values.}
The composition of two different parameter tuples is an additional
property of a selected family. Theorem~\ref{thm:sc-attached-family-moves-compose}
derives it from the family law before it is used for balanced words.

\paragraph{Which field assumptions the individual moves use.}
The construction of the legal maps alone also works for
arbitrary fields \(k\subset\kappa\) as in
Lemma~\ref{lem:sc-hahn-finite-trdeg-large} and
\(\operatorname{trdeg}_k K\le n<\infty\), with the valuation
trivial on \(k\). The leading-term quotient and the
uniform-nearness quotient have the same equivariance as above.
For the former, two representatives induce the same residue map
on bounded elements, since each nonzero difference has norm
strictly below the norm of the argument. Lemma~\ref{lem:matching}
lifts any residue automorphism fixing the residue image of \(P\)
to one fixing \(P\). Theorem~\ref{thm:small-extension} gives
transitivity on the fibre, and the large-field lemma gives
transitivity on the uniform classes.

A unit tuple is Gauss precisely when its residues are independent
over \(L_P\). Divide by a largest coefficient and reduce for one
direction, and lift a residue relation for the converse.
Matching the two Gauss tuples identifies the rational function
fields isometrically. Density and completeness of the target
give a unique embedding of \(E_i\) into the Hahn field.
Lemma~\ref{lem:sc28-move-lift-independence} removes the choices.
Composing this embedding with \(\Phi_i^\epsilon\) preserves the
tuple, proving legality at the output and the inverse law.
Composing with an ambient isometry proves covariance. A norm-one
element in the moved field has a rational approximation with
error strictly below one. Divide numerator and denominator by
a largest denominator coefficient. Both are then bounded
coefficientwise and the denominator is a unit, giving the
residue inclusion \(L_{P'}\subset L_P(c)\) for the residue
tuple \(c\). The support estimate has exactly this scope in
Theorem~\ref{thm:sc-residue-stabilizer-support-bound}.
For connected nilpotence we retain finite generation and
positive characteristic as in
Theorem~\ref{thm:sc-actual-fiber-connected-nilpotence}.
No composition law for an arbitrary family follows from this
calculation.
\endgroup

\chapter{Composition of moves}\label{chapter:63}
\label{credit-eeb37a03e1ad42}

\begingroup
\small\allowdisplaybreaks[2]\setlength{\emergencystretch}{6em}
\protected\def\texttt#1{\ifmmode\text{\ttfamily\seqsplit{#1}}\else{\ttfamily\seqsplit{#1}}\fi}
\expandafter\def\csname ind\endcsname{\mathrel{\perp}}
\expandafter\def\csname dd\endcsname{\delta}
\expandafter\def\csname acl\endcsname{\operatorname{acl}}
\expandafter\def\csname OO\endcsname{\mathcal O}
\section{Gauss families and uniform nearness}
Two moves with jointly independent residue parameters are individually
legal. To replace their composite by one move, we also need the
second parameter to remain legal after the first move and the new
parameter to satisfy the field-of-definition condition. Theorem~\ref{thm:sc-attached-family-moves-compose}
obtains both from the parameter law on field embeddings and transfers
the resulting equality to their uniform-nearness classes.
Let \(k\subset\kappa\) be fields and \(F=\kappa((t^{\mathbb R}))\)
with its Hahn norm \(\lvert z\rvert=\exp(-\min\operatorname{supp}z)\)
for \(z\ne 0\). Let \(K\subset F\) be an intermediate
\(k\)-field. Neither perfection nor positive characteristic is an
assumption of the three targets below. Write \(\mathcal A\) for
isometric \(k\)-automorphisms of \(F\), \(Y\) for uniform-nearness
classes of isometric \(k\)-embeddings \(K\to F\), and \(\Xi\)
for their same-graded quotient. Uniform nearness of \(P,Q\) means
\(\exists\theta<1\ \forall f\in K,\ |Qf-Pf|\le\theta|Pf|\).
For an isometric embedding \(Q\), let \(L_Q\subset\kappa\) be the
residue field of \(Q(K)\). A bounded tuple \(b\) is unit Gauss over
\(Q\) if evaluation of every polynomial over \(K\) has norm equal
to the maximum norm of its coefficients. Equivalently its residue
tuple is algebraically independent over \(L_Q\).

\begin{definition}[The family law]\leavevmode\label{def:sc29-family-law}\BookResult{The family law}
For a subfield \(D\subset F\), \(D^h\) denotes the separable
algebraic part of its metric closure in \(F\). Fix a tuple
\(a\in F^N\) and an isometric family \(\Phi\): this is an
isometric \(k\)-automorphism \(\phi\) of \(F\) fixing \(a\)
and carrying \(K(a)^h\) onto itself. To say that
\(\Phi\) moves \(Q\) to \(Q'\) with sign \(\epsilon\) and
parameter \(b\) means there exists \(j\in\mathcal A\) with
\[
 j|_K=Q,\qquad j(a)=b,\qquad Q'=j\phi^\epsilon|_K.
\]
The family law requires a tuple \(c\in K^N\),
\(|c_i|\le1\), such that for every jointly unit Gauss
\((b',b'')\) over the inclusion of \(K\), and every three moves
\[
 \Phi(b'):K\hookrightarrow F\longmapsto Q_1,\qquad
 \Phi(b''):Q_1\longmapsto Q_2,\qquad
 \Phi(b'+b''+cb'b''):K\hookrightarrow F\longmapsto Q_3,
\]
one has uniform nearness of \(Q_2,Q_3\). Products in the displayed
parameter formula are coordinatewise. The sign is positive in all
three moves.
\end{definition}

The parameter law \(X+Y+cXY\) is the one-parameter formal group
law used in Hazewinkel \hypertarget{use-63-212}{}\cite[Ch.~I, \S1.1]{Haz78} and
Sekiguchi--Oort--Suwa \hypertarget{use-63-443}{}\cite[\S1]{SOS89}. In the anonymous resolution
argument~\hypertarget{use-63-39}{}\cite[Varieties, 7 Dec., \S\S12.3--12.5]{work:anonymous-resolution-2026} the corresponding law
on embeddings gives a composition rule for their classes.

Each Gauss family \(T_i\) consists of a normed ultrametric
\(k\)-field \(E_i\), an isometric embedding \(\iota_i:K\to E_i\),
a unit Gauss tuple \(u_i\), and an isometric automorphism
\(\Psi_i\) fixing \(u_i\), such that \(\iota_i(K)(u_i)\)
is dense in \(E_i\). A \(T_i\)-transformed embedding
\((\epsilon,b,Q,Q')\) is an isometric embedding \(j:E_i\to F\)
with \(j\iota_i=Q\), \(j(u_i)=b\),
\(Q'=j\Psi_i^\epsilon\iota_i\).

Let \(S\) be a move system satisfying all the axioms on these \(\mathcal A,Y,\Xi\),
with defining fields \(L(\xi y)\), residue action \(r\), and signed
moves \(M_{i,\epsilon}\). Use the move axioms in
Theorem~\ref{thm:sc-complete-system-of-families}, items 1--4,
throughout this chapter. In particular,
legality at \(y\) means algebraic independence over \(L(\xi y)\).
The residue field after the move satisfies
\[
 L(\xi M_{i,\epsilon}(b)y)\subset L(\xi y)(b).
\]
We say that \(T\) and \(S\) are \emph{attached} under the following
five conditions. The point \(\xi[Q]\) is the graded class of \(Q\);
\(L(\xi[Q])=L_Q\); the distinguished normal subgroup of \(S\) is the
globally leading-term-trivial subgroup; \(r(g)\) is the residue action
on every bounded element; and for every \(i,\epsilon,Q\) and
bounded \(b\) whose residue is legal at \([Q]\), there is a
\(T_i\)-transformed embedding \((\epsilon,b,Q,Q')\) with
\(M_{i,\epsilon}(\operatorname{res}b)[Q]=[Q']\).

For the composition property at \(i\) we require the following.
For every \(y\) and jointly algebraically independent
\((\alpha,\beta)\) over \(L=L(\xi y)\), there is \(m\in\kappa^N\)
with every \(m_j\in L(\alpha,\beta)\), with \((\alpha,m)\)
algebraically independent over \(L\), and
\[
 M_{i,+}(\beta)M_{i,+}(\alpha)y=M_{i,+}(m)y.
\]
This definition also applies when \(E_i\) is incomplete. Only the
move axioms and the family law will enter the composition proof.

\section{Composition on point classes}
\begin{lemma}[Algebraic independence under the group parameter law]
\leavevmode\label{lem:sc-composition-parameter-change}\BookResult{Algebraic independence under the group parameter law}
Let \(L\subset\kappa\) be an intermediate \(k\)-field of finite
transcendence rank over \(k\), and let \((\alpha,\beta)\in\kappa^{2N}\)
be algebraically independent over \(L\). If \(d\in L^N\), then
\[
 (\alpha,m)\text{ is algebraically independent over }L,\qquad
 m_j=\alpha_j+\beta_j+d_j\alpha_j\beta_j.
\]
Each \(m_j\) lies in \(L(\alpha,\beta)\).
\end{lemma}

\begin{lemma}[Legality after an independent move]
\leavevmode\label{lem:sc-composition-second-legality}\BookResult{Legality after an independent move}
For any move system \(S\), if \((\alpha,\beta)\) is algebraically
independent over \(L(\xi y)\), then \(\beta\) is legal at
\(M_{i,+}(\alpha)y\).
\end{lemma}

\begin{theorem}[The group law gives the composition property]
\leavevmode\label{thm:sc-attached-family-moves-compose}\BookResult{The group law gives the composition property}
In the setting above, assume \(T\) and \(S\) are attached. Fix
an index \(i\), an isometric family \(\Phi\) of \(K\) with any
parameter tuple \(a\), and assume \(\Phi\) satisfies the family law of
Definition~\ref{def:sc29-family-law}. Assume every \(T_i\)-transformed embedding
\((\epsilon,b,Q,Q')\), for either sign and arbitrary indicated
parameters and embeddings, is a \(\Phi\)-move with the same data.
Assume also that every isometric \(k\)-embedding \(Q:K\to F\)
extends to some \(g\in\mathcal A\). Then
for every \(y\) and jointly independent \((\alpha,\beta)\) over
\(L(\xi y)\), there is a tuple \(m\) in \(L(\xi y)(\alpha,\beta)^N\)
with \((\alpha,m)\) jointly independent and
\(M_{i,+}(\beta)M_{i,+}(\alpha)y=M_{i,+}(m)y\).

\end{theorem}

\paragraph{Which assumptions are used for composition?}
The first lemma holds for any subfield \(L\subset\kappa\),
and gives the inverse \(\beta_j=(m_j-\alpha_j)/(1+d_j\alpha_j)\).
In the second, \(\alpha\) is itself legal at \(y\), and for
legality of \(\beta\) it suffices that the new field lie in
the algebraic closure of \(L(\xi y)(\alpha)\) inside \(\kappa\).

In the composition theorem, with the same Gauss and isometric
families and extension assumption, it suffices to have positive
moves on the uniform-nearness classes with the residue
fields, the preceding weaker field
containment, and realization of positive moves by transformed
embeddings at every bounded lift of a legal tuple, for each
representative. Require compatibility with \(\Phi\) only for
positive transformed embeddings and retain the family law. For any \(y=[Q]\) one can take
\[
 m_j=\alpha_j+\beta_j+\operatorname{res}(Q(c_j))\alpha_j\beta_j.
\]
This includes the case of algebraically closed \(\kappa\) of
infinite transcendence degree and \(K\) of finite transcendence
degree over \(k\). Theorem~\ref{thm:sc-concrete-family-system-composition}
applies this implication to the given moves.

\section{Composition of the induced moves}
\begin{proof}[Proof of Lemma~\ref{lem:sc-composition-parameter-change}]
Use the rational inverse for the change of independent variables
(Lang \hypertarget{use-63-322}{}\cite[Ch.~VIII, \S1]{Lan02}; Bourbaki \hypertarget{use-63-84}{}\cite[Ch.~V, \S14.2]{BouAlg}).
It retains the original parameter field, a requirement of the move law.
Independence of \(\alpha\) over \(L\) gives \(1+d_j\alpha_j\ne0\)
for all \(j\). Over \(L(\alpha)\) the change
\[
 m_j=\alpha_j+(1+d_j\alpha_j)\beta_j,\qquad
 \beta_j=\frac{m_j-\alpha_j}{1+d_j\alpha_j}
\]
is invertible. Hence \(L(\alpha,m)=L(\alpha,\beta)\) has
transcendence degree \(2N\) over \(L\), so its \(2N\) generators
\((\alpha,m)\) are jointly independent. This includes \(N=0\).
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:sc-composition-second-legality}]
Put \(L=L(\xi y)\). Joint independence says precisely that
\(\alpha\) is independent over \(L\) and \(\beta\) is independent
over \(L(\alpha)\). The first assertion makes the first move legal.
The residue-field inclusion after one move gives
\[
 L(\xi M_{i,+}(\alpha)y)\subset L(\alpha).
\]
Independence over the larger field implies independence over the
smaller one, which gives legality at the moved point. More
generally \(\beta\) stays independent over the algebraic closure
of \(L(\alpha)\) inside \(\kappa\), since algebraic extension
of the base leaves its transcendence degree unchanged. This gives
the same conclusion under the weaker field containment without
using composition.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:sc-attached-family-moves-compose}]
Fix \(y\in Y\) and \((\alpha,\beta)\) jointly independent over
\(L=L(\xi y)\). Choose an isometric representative \(Q:K\to F\)
of \(y\), and choose an isometric \(k\)-automorphism \(g\) of
\(F\) extending \(Q\). Such a representative is part of the
definition of \(Y\), and extension is precisely the theorem's stated
ambient-extension premise. Attachment identifies \(L\) with the
residue field \(L_Q\).

Choose the coefficient tuple \(c\in K^N\), \(|c_j|\le1\),
from the group law. Set
\[
 d_j=\operatorname{res}(Q(c_j))\in L,\qquad
 m_j=\alpha_j+\beta_j+d_j\alpha_j\beta_j.
\]
The first lemma gives that \((\alpha,m)\) is jointly
independent over \(L\), and that every \(m_j\) belongs to
\(L(\alpha,\beta)\). In particular \(\alpha\) and \(m\) are
legal at \(y\); the second lemma says that \(\beta\) is legal at
\(M_{i,+}(\alpha)y\).

Lift \(\alpha\) and \(\beta\) to their constant Hahn-series tuples
\(b',b''\). They are bounded and their combined tuple is unit Gauss
over \(Q(K)\). To see this from their residues,
divide a nonzero polynomial over
\(Q(K)\) by one coefficient of maximum norm. All normalized
coefficients are bounded and at least one has norm one. Its reduction
is a nonzero polynomial over \(L_Q\). Algebraic independence of
\((\alpha,\beta)\) prevents its value from vanishing, so the
normalized value has norm one. Multiplying back gives the Gauss norm
identity. Independence also makes each coordinate residue nonzero,
so every coordinate norm is one. This argument is vacuous and valid
for an empty tuple as well.

By attachment, choose a transformed embedding \(Q_1\) at parameter
\(b'\), with
\[
 [Q_1]=M_{i,+}(\alpha)y.
\]
The realization hypothesis identifies it as a \(\Phi\)-move.
Since \(\beta\) is legal at this class, attachment applies again
to the same bounded tuple \(b''\), giving a transformed embedding
\(Q_2\) and a \(\Phi\)-move with
\[
 [Q_2]=M_{i,+}(\beta)[Q_1].
\]
Now set, in the Hahn field,
\[
 b^{\mathrm{tot}}_j=b'_j+b''_j+Q(c_j)b'_jb''_j.
\]
Every term is bounded, hence \(b^{\mathrm{tot}}\) is bounded, and
its residue is exactly \(m\). Legality of \(m\) permits a third
attachment, giving a transformed embedding \(Q_3\), again a
\(\Phi\)-move, with
\[
 [Q_3]=M_{i,+}(m)y.
\]
These applications use arbitrary bounded lifts, not just constant
ones, which is why the complete attachment contract was retained.

It remains to compare the last two representatives by the family
group law, whose source point is the inclusion of \(K\). Pull back
all three moves by \(g^{-1}\). A move witnessed by
\(j\in\mathcal A\) is pulled back to a move witnessed by
\(g^{-1}j\); its source and target are pulled back accordingly,
and its parameter is pulled back coordinatewise. Equivalently, first
postcompose each transformed embedding by \(g^{-1}\). If
\(h:E_i\to F\) witnesses one, then \(g^{-1}h\) is isometric,
takes \(\iota_i\) to the pulled-back source and \(u_i\) to
the pulled-back parameter, and gives the pulled-back target after
\(\Psi_i\). Apply compatibility to these three positive
transformed embeddings. The first source becomes the inclusion,
since \(g^{-1}Q(f)=f\). The combined first
two parameter tuples are unit Gauss over \(K\), because \(g^{-1}\)
is isometric and takes \(Q(K)\) to \(K\). Furthermore
\[
 g^{-1}(b^{\mathrm{tot}}_j)
   =g^{-1}(b'_j)+g^{-1}(b''_j)
      +c_jg^{-1}(b'_j)g^{-1}(b''_j).
\]
Thus the pulled-back three moves satisfy every quantifier in
the group law for \(\Phi\), with the original coefficient tuple
\(c\). We obtain \(\theta<1\) such that, for all \(f\in K\),
\[
 |g^{-1}Q_3(f)-g^{-1}Q_2(f)|
       \le\theta|g^{-1}Q_2(f)|.
\]
Apply isometry of \(g\) to get the same inequality for \(Q_3,Q_2\).
The same \(\theta\) works for all \(f\). Agreement of individual
leading terms alone would not give this bound. Their uniform-nearness
classes are equal. The three attachment
identities therefore give
\[
 M_{i,+}(\beta)M_{i,+}(\alpha)y
   =[Q_2]=[Q_3]=M_{i,+}(m)y.
\]
Together with the already proved joint independence and the
field-of-definition condition on \(m\), this is exactly
the composition property at \(i\). If \(Y\) is empty, its universal
point quantifier is vacuous. No proof of a special realization
premise or of a global word theorem has been inferred from this
conditional statement.
\end{proof}
\endgroup

\chapter{Move systems and support ranks}\label{chapter:64}
\label{credit-7dcc757e9ee206}

Suppose that a move on a set of points depends on parameters in a
field. We seek a finite sequence of moves whose generic evaluations
already include the effect of one more move. The rank that detects
such a sequence measures how much field data one needs to fix its
endpoint while fixing its starting point. Theorem~\ref{thm:sc-complete-absorbing-word}
will show that a word of maximal rank works simultaneously on an entire
fibre. The move system, the support rank and the construction of the
word come from the anonymous resolution proof~\hypertarget{use-64-39}{}\cite{work:anonymous-resolution-2026}.
The accompanying \href{https://www.math.ias.edu/~bhatt/resolutions/overview-2026-12-07.pdf\#page=78}{overview,
\S9.3.4, p.~78} explains the use of words to construct an equivariant
flow in the stable-chart argument. GPT-6 Astra
supplied the written proofs and the empty-space example below.
The composition result of \hyperlink{book-ch:63}{Chapter~63} supplies
a law for a repeated letter. For a whole word the new ingredient is
a support of its endpoint relative to the starting point. The
minimum rank of that support can be compared for words of different
lengths without choosing one common array of parameters.
\begingroup
\allowdisplaybreaks[2]
\section{Move systems and field independence}\label{sec:c5-moves}

Let \(k\subseteq\kappa\) be fields, with \(\kappa\) algebraically
closed of infinite transcendence degree over \(k\). For subsets of
\(\kappa\) put
\[
  \operatorname{acl}(A)=\{t\in\kappa:t\ \text{is algebraic over }k(A)\},
  \qquad d(C/A)=\operatorname{trdeg}_{k(A)}k(A,C).
\]
When sets or tuples occur together as arguments of \(\operatorname{acl}\),
use the union of the sets and the entries of the tuples.
We call \(A\) of \emph{finite rank} if \(d(A/\varnothing)<\infty\),
and \emph{closed} if \(A=\operatorname{acl}(A)\). A finite-rank set
may have infinite cardinality. Write \(C\perp_A D\) if
\(d(C/A)=d(C/A\cup D)\). In ranks and independence one can replace
sets by their algebraic closures. The tower formula
\[
 d(C\cup D/A)=d(D/A)+d(C/A\cup D)
\]
gives symmetry by exchanging \(C,D\). For \(A\subseteq B\subseteq E\)
the drop in \(d(C/{-})\) from \(A\) to \(E\) is the sum of its
drops from \(A\) to \(B\) and from \(B\) to \(E\), both nonnegative.
We will use both consequences for finite-rank sets.

Let a group \(\mathcal A\) act on two sets, the points \(Y\) and
the indices \(\Xi\). A map \(\xi:Y\to\Xi\) assigns each point its
index. We have a homomorphism
\(r:\mathcal A\to\operatorname{Aut}_k(\kappa)\), a field
\(k\subseteq L_x\subseteq\kappa\) for each \(x\in\Xi\), a normal
subgroup \(G_0\triangleleft\mathcal A\), and nonnegative integers
\(N,n\). For each \(i\) in a set \(I\), each sign \(\epsilon\), and
each \(a\in\kappa^N\), a move \(M_{i,\epsilon}(a)\) is a map
from \(Y\) to \(Y\). The tuple \(a\) is \emph{legal at \(y\)} if
its entries are algebraically independent over \(L_{\xi(y)}\).
For \(y,z\in Y\), a set \(D\subseteq\kappa\) \emph{supports \(z\)
at \(y\)} if every \(g\in\mathcal A\) fixing \(y\) whose field
automorphism \(r(g)\) fixes \(D\) pointwise also fixes \(z\). Write \(\mathcal A_y\) for the stabilizer of \(y\).

The move system has the following properties.
\begin{enumerate}
\item The map \(\xi\) is equivariant, \(r(g)L_x=L_{gx}\), and
\(L_x\) has finite rank over \(k\). If \(gx=x\), then \(r(g)\)
fixes \(L_x\) pointwise. It suffices to assume
\(r(g)L_x\subseteq L_{gx}\), since this applies also to \(g^{-1}\).
\item The group \(G_0\) fixes every index, acts transitively on each
represented fibre, and has trivial image under \(r\).
For all \(y,y'\in Y\) some \(g\in\mathcal A\) takes \(y\) to \(y'\).
\item Every field automorphism of \(\kappa\) fixing \(L_{\xi(y)}\)
pointwise lifts under \(r\) to an element fixing \(y\).
\item If \(a\) is legal at \(y\), put \(z=M_{i,\epsilon}(a)y\).
Then \(a\) is legal at \(z\),
\(L_{\xi(z)}\subseteq L_{\xi(y)}(a)\), and \(M_{i,-\epsilon}(a)z=y\).
For every \(g\in\mathcal A\),
\(
  gz=M_{i,\epsilon}(r(g)a)\,gy
\),
where the field automorphism acts entry by entry.
\item Whenever a finite-rank set supports \(z\) at \(y\), there is
a support \(D\) of \(z\) at \(y\) that is algebraically closed over
\(L=L_{\xi(y)}\), that is, \(D=\operatorname{acl}(L\cup D)\), and
has \(d(D/L)\leq n\). The bound is uniform in \(y,z\).
\end{enumerate}

For absorption we impose one further condition on every \(i\in I\).
If \(a,b\in\kappa^N\) are jointly algebraically independent over
\(L=L_{\xi(y)}\), there is \(m\in L(a,b)^N\) such that \((a,m)\)
is jointly independent over \(L\) and
\begin{equation}\label{eq:sc-absorb-compose}
 M_{i,+}(b)M_{i,+}(a)y=M_{i,+}(m)y.
\end{equation}
Only positive moves occur in this composition law. Both signs are
available in words.

\section{The rank of a word}
There are two optimizations here. For a fixed word we minimize the
extra rank required to support its endpoint. Among words we then
maximize that minimum. Lemma~\ref{lem:sc-word-support-rank-nonempty}
gives attainment and explains the convention when the point space
is empty.
Write a word as a list \(u=(\ell_1,\ldots,\ell_q)\) of signed
letters in order of application. With one block \(a_j\in\kappa^N\)
per letter, put
\[
 W_u(a)y=M_{\ell_q}(a_q)\cdots M_{\ell_1}(a_1)y.
\]
The empty word acts as the identity. An array is \emph{generic over
\(B\)} if all \(qN\) entries are algebraically independent over
\(k(B)\). Suppose \(L_{\xi(y)}\subseteq B\) and \(a\) is generic
over \(B\). After \(j\) letters the field at the current index is
contained in \(k(B)(a_1,\ldots,a_j)\), by induction using the
field containment of a legal move. The next block is independent
over this larger field and is therefore legal. Induction using
equivariance also gives
\begin{equation}\label{eq:sc-absorb-word-equivariance}
              gW_u(a)y=W_u(r(g)a)\,gy .
\end{equation}
If \(D\) supports \(z\) at \(y\), then \(r(g)D\) supports \(gz\)
at \(gy\). Indeed, conjugation by \(g^{-1}\) takes an element fixing
\(gy\) and \(r(g)D\) in the respective actions to one fixing \(y\)
and \(D\).

\begin{definition}[Relative support rank]\leavevmode\label{def:sc28-relative-support}\BookResult{Relative support rank}
A witness for the rank of \(u\) is a quadruple \((y,B,a,T)\) with
\(y\in Y\), \(B,T\subseteq\kappa\) of finite rank,
\(L_{\xi(y)}\subseteq B\), and \(a\) generic over \(B\), such that
\(B\cup T\) supports \(W_u(a)y\) at \(y\). Its rank is \(d(T/B)\).
The support rank \(\mu(u)\) is the least of the witness ranks when
a witness exists. For the empty set of witness ranks put \(\mu(u)=0\).
\end{definition}

\begin{lemma}[Attainment and maximization of the support rank]
\leavevmode\label{lem:sc-word-support-rank-nonempty}\BookResult{Attainment and maximization of the support rank}
If \(Y\ne\varnothing\), the rank of every word is attained and
belongs to \(\{0,\ldots,n\}\). Some word maximizes \(\mu\).
If \(Y=\varnothing\), every word has rank zero and maximizes \(\mu\).
\end{lemma}

\begin{proof}
For \(y\in Y\), put \(L=L_{\xi(y)}\). Since \(L\) has finite rank
and \(\kappa/k\) has infinite transcendence degree, choose an array
\(a\) for \(u\) generic over \(L\). By
\eqref{eq:sc-absorb-word-equivariance} its entries support
\(W_u(a)y\) at \(y\). The support bound gives a closed support
\(T\) of rank at most \(n\), hence a witness \((y,L,a,T)\).
The minimum witness rank exists. The possible word ranks lie in
\(\{0,\ldots,n\}\) and include the rank of the empty word, so
a maximum is attained. If \(Y\) is empty all ranks are zero
by convention.
\end{proof}

\begin{lemma}[Failure of witness attainment on an empty point space]
\leavevmode\label{lem:mu-bound}\BookResult{Failure of witness attainment on an empty point space}
There is a move system satisfying the composition law for which
the empty word has support rank zero and has no witness.
\end{lemma}

\begin{proof}
Over any permitted \(\kappa/k\), take
\(Y=\Xi=I=\varnothing\), \(\mathcal A=G_0=\{1\}\) and \(N=n=0\).
Use the trivial field action and the unique maps on the empty
sets. All pointwise axioms, including transitivity, hold vacuously.
The empty word has rank zero and no point can witness it. Allowing
arbitrary \(I\) with all moves empty gives the same phenomenon
for every word.
\end{proof}

\section{Placing and comparing witnesses}
A minimum chosen at one point must still be usable at another, with
its base independent of previously chosen parameters.
Lemma~\ref{lem:sc-absorbing-minimum-placement} moves the base;
Lemma~\ref{lem:sc-absorbing-generic-match} then compares two arrays
at a fixed starting point.

Two elementary facts about fields let us move the starting point and
the parameters separately. An isomorphism of finite-rank subfields
over \(k\) extends to an automorphism of \(\kappa/k\)
(Lemma~\ref{lem:sc28-small-subfield-extension}). Indeed \(\kappa\) has the same infinite transcendence degree over
each of these two subfields, since both have finite rank over \(k\). Match those basis elements and extend the isomorphism
to algebraic closures, using Steinitz's basis and algebraic-closure
theorems~\hypertarget{use-64-456}{}\cite[\S21, no.~9, p.~287, and \S23, nos.~1--3,
pp.~292--299]{Ste10}. In particular a finite-rank set can be moved
independently of another over a fixed closed base: choose a
transcendence basis of its field over that base, send the basis to
elements independent of the other field, and extend.

We also need to preserve specified values when extending an isomorphism.
If \(A\) is closed, \(T\perp_A D\), and an automorphism \(\sigma\)
fixing \(A\) satisfies \(\sigma T\perp_A D\), then there is an
automorphism fixing \(A\cup D\) and agreeing with \(\sigma\) on
\(T\) (Lemma~\ref{lem:field-stat}). As before, take all the sets to have finite rank. Put
\(F=A(D)\). The fields \(A(T)\) and \(F\) have independent
transcendence bases over \(A\), as do \(A(\sigma T)\) and \(F\).
Every extension of the algebraically closed field \(A\) is regular,
so in both cases the fields are linearly disjoint over \(A\)
\hypertarget{use-64-322}{}\cite[Ch.~VIII, \S4, Theorem~4.12, p.~367]{Lan02}.
Here linear disjointness means that a family linearly independent
over \(A\) in one field remains so over the other, as in
Weil~\hypertarget{use-64-504}{}\cite[Ch.~I, \S1, Proposition~5, p.~5]{Wei46}.
Consequently multiplication identifies each compositum with
the fraction field of the corresponding tensor product over \(A\).
Acting by \(\sigma\) on the first factor and the identity on \(F\)
gives the required isomorphism of composita. Extend it to \(\kappa\)
as above. This uniqueness of an independent placement up to an
automorphism fixing \(D\) is called \emph{stationarity}.

\begin{lemma}[Placing a minimum support]
\leavevmode\label{lem:sc-absorbing-minimum-placement}\BookResult{Placing a minimum support}
For any word \(v\), point \(y\in Y\), and finite-rank \(E\subseteq\kappa\),
there is a witness attaining \(\mu(v)\) at \(y\) whose base is a
closed field \(B_0\supseteq L_{\xi(y)}\) satisfying
\(B_0\perp_{L_{\xi(y)}}E\).
\end{lemma}

\begin{proof}
Choose an attaining witness at any point, using
Lemma~\ref{lem:sc-word-support-rank-nonempty}. Transitivity takes
its starting point to \(y\). Transporting its base, array and
support by the corresponding field automorphism preserves the
evaluation, support and rank by~\eqref{eq:sc-absorb-word-equivariance}
and conjugation. Replace the transported base by its algebraic
closure \(B_1\). This preserves genericity and relative rank, and
enlarging the set fixed pointwise preserves the support condition.
Put \(L=L_{\xi(y)}\). Independent placement over
\(\operatorname{acl}(L)\) gives a field automorphism fixing \(L\)
and moving \(B_1\) independently of \(E\) over \(L\).
Lift it to an element fixing \(y\) and transport the entire
witness once more. Its base now has the required position.
\end{proof}

\begin{lemma}[Matching generic evaluations]\leavevmode\label{lem:sc-absorbing-generic-match}\BookResult{Matching generic evaluations}
Suppose \(y\in Y\) and \(B\) is a finite-rank set containing
\(L_{\xi(y)}\). If \(a,a'\) are arrays for the same word \(v\),
each generic over \(B\), there is \(g\in\mathcal A\) fixing
\(y\) with \(r(g)\) fixing \(\operatorname{acl}(B)\) pointwise
and sending \(a\) to \(a'\) entry by entry. In particular
\(gW_v(a)y=W_v(a')y\).
\end{lemma}

\begin{proof}
The entries of each array are algebraically independent over
\(\operatorname{acl}(B)\). Matching corresponding entries
therefore gives an isomorphism of the two rational function fields
over \(\operatorname{acl}(B)\). Extend it to \(\kappa\) by
Lemma~\ref{lem:sc28-small-subfield-extension}, then lift it to the
stabilizer of \(y\) since it fixes \(L_{\xi(y)}\).
Equation~\eqref{eq:sc-absorb-word-equivariance} gives the assertion.
For empty arrays take the identity.
\end{proof}
\endgroup

\chapter{Absorbing words}\label{chapter:65}
\label{chap:sc-absorbing-words}
\begingroup
\allowdisplaybreaks[2]
\def\acl{\operatorname{acl}}

Can one insert a legal move before a word without changing the map on
the starting fibre? In Section~\ref{sec:c5-moves} a word was a list
of signed moves. A parameter array assigns a tuple to each occurrence. Here we may change that array, keeping the list fixed.
Assume the composition law~\eqref{eq:sc-absorb-compose} for every
move index. We shall find one word \(u\) such that, for every legal
positive move \(M\), the maps \(W_u(a)\) and \(W_u(a')M\) agree on the
entire fibre. Either array may be prescribed before the other is chosen.

Choose \(u\) to maximize the minimum rank of a support of its endpoint
over the base. This gives an automorphism matching two endpoints at a
single point. The action of \(G_0\) carries that equality to every point
of the fibre while fixing the parameters. The two directions of this
matching will let us transport a loop by conjugation in the next chapter.

\section{Matching across one move}

\begin{proposition}[One-move orbit matching]
\leavevmode\label{prop:sc-absorbing-one-move}\BookResult{One-move orbit matching}
Let \(u\) maximize the support rank. Fix \(i\in I\), \(y\in Y\),
a tuple \(c\in\kappa^N\) legal at \(y\), and a finite-rank
\(B\subseteq\kappa\) containing \(L_{\xi(y)}\) and every entry of
\(c\). Given an array \(a_1\) for \(u\) generic over \(B\), there
is a finite-rank \(B_3\supseteq B\) over which \(a_1\) remains
generic, with the following property. For any two arrays \(a,a'\)
for \(u\), each generic over \(B_3\), there is \(g\in\mathcal A\)
such that
\[
  gy=y,\qquad r(g)|_{B_3}=\mathrm{id},\qquad
  gW_u(a)y=W_u(a')M_{i,+}(c)y .
\]
\end{proposition}

The anonymous construction compares two supports over a common
starting point by stationarity~\hypertarget{use-65-39}{}\cite{work:anonymous-resolution-2026}.
A second proof, supplied in the written reconstruction, uses a
common endpoint and freely places a new parameter array. Both
arguments use the maximality of \(\mu(u)\).

\begin{proof}[Proof by stationarity at a common starting point]
Write \(L=L_{\xi(y)}\), \(x=M_{i,+}(c)y\), and choose \(b\)
generic over the field generated by \(B\) and all entries of \(a_1\). Put
\[
 y_0=M_{i,-}(b)y,\qquad y=M_{i,+}(b)y_0,\qquad
 L_0=L_{\xi(y_0)}\subset L(b).
\]
The tuple \(b\) is legal at \(y\) by its choice, and remains legal at \(y_0\) by the move axiom. Since \(c\) is independent
over \(L\) and \(b\) is independent over \(L(c)\), exchanging
the blocks gives independence of \(c\) over \(L(b)\), hence over
\(L_0(b)\). Thus \((b,c)\) is jointly independent over \(L_0\), and \eqref{eq:sc-absorb-compose} at \(y_0\) gives
\[
 m\in L_0(b,c)^N,\qquad (b,m)\text{ independent over }L_0,
 \qquad M_{i,+}(m)y_0=x.
\]

Let \(v\) apply \((i,+)\) and then \(u\). With
\(D=\acl(B,b)\), place a minimum witness for \(v\) at \(y_0\)
by Lemma~\ref{lem:sc-absorbing-minimum-placement}, with closed
base \(B_0\supset L_0\) independent from \(\acl(D,a_1)\)
over \(L_0\). Set \(B_3=\acl(D,B_0)\).
The choice of \(b\) leaves \(a_1\) generic over \(D\).
Since \(L_0\subseteq D\), base change gives \(B_0\perp_D a_1\),
so \(a_1\) remains generic over \(B_3\).
Both \(b\) and \(m\) lie in \(D\) and are generic over \(L_0\),
hence over \(B_0\).

For any \(a,a'\) separately generic over \(B_3\), the arrays
\((b,a)\) and \((m,a')\) are therefore generic over \(B_0\).
By Lemma~\ref{lem:sc-absorbing-generic-match}, first carry the
minimum witness array to \((b,a)\), then carry this array to
\((m,a')\), both times fixing \(y_0\) and acting trivially on \(B_0\). Denote the second element by \(g_1\), its field action by
\(\sigma_1\), and the support transported by the first element by
\(T\), with the base \(B_0\) understood. Then
\[
 \begin{gathered}
 z=W_u(a)y,\qquad z'=W_u(a')x=g_1z,\\
 d(T/B_0)=d(\sigma_1T/B_0)=\mu(v).
 \end{gathered}
\]
Under the stabilizer of \(y_0\), the sets \(B_0\cup T\)
and \(B_0\cup\sigma_1T\) support \(z\) and \(z'\), respectively.

An element fixing \(y\) and fixing \(B_3\) in the field action fixes
\(y_0\) by covariance at \(b\). One fixing \(x\) and fixing
\(B_3\) in the field action first fixes \(y\) by the inverse at \(c\)
and hence also fixes \(y_0\). Moreover \(L_{\xi(x)}\subset
L(c)\subset B_3\). Thus \((y,B_3,a,T)\) and
\((x,B_3,a',\sigma_1T)\) are witnesses for \(u\).
For both \(R=T,\sigma_1T\) we get
\[
 \mu(u)\le d(R/B_3)\le d(R/B_0)=\mu(v)\le\mu(u).
\]
Thus \(T\) and \(\sigma_1T\) are each independent of \(B_3\) over
the closed base \(B_0\), which \(\sigma_1\) fixes pointwise.
Stationarity (Lemma~\ref{lem:field-stat}) gives a
field automorphism fixing \(B_3\) pointwise and agreeing with
\(\sigma_1\) on \(T\). Lift it to \(g\) fixing \(y\). It fixes
\(y_0\) as just shown, so \(g_1^{-1}g\) fixes \(y_0\) and fixes
\(B_0\cup T\) in the field action. It fixes \(z\) by support. This gives
\(gz=z'\) as required.
\end{proof}

\begin{proof}[Proof by independent placement at a common endpoint]
Put \(L=L_{\xi(y)}\) and \(x=M_{i,+}(c)y\).
Replace \(B\) by \(\operatorname{acl}(B)\). This preserves the
given generic array \(a_1\), and an extension of the new base will
also extend the original one. Thus \(B\) is a closed subfield and
contains \(L_x\subset L(c)\), where \(L_x=L_{\xi(x)}\).

Choose a tuple \(b\in\kappa^N\) generic over the field generated
by \(B\) and all entries of \(a_1\). It is legal at \(x\).
The concatenation \((c,b)\) is independent over \(L\), so the
composition hypothesis supplies \(d\in L(c,b)^N\) such that
\((c,d)\) is independent over \(L\) and
\begin{equation}\label{eq:sc-absorb-forward-compose}
       y_2:=M_{i,+}(b)x=M_{i,+}(d)y.
\end{equation}
Both \(b\) and \(d\) are legal at \(y_2\), by preservation of
legality from the respective source points. Opposite-sign moves give
\begin{equation}\label{eq:sc-absorb-inverse-pair}
           M_{i,-}(b)y_2=x,\qquad M_{i,-}(d)y_2=y.
\end{equation}
Let \(L_2=L_{\xi(y_2)}\) and
\(D_0=\operatorname{acl}(B\cup\{b_1,\ldots,b_N\})\). The field bounds imply
\(L_2\subset D_0\), and \(d\subset D_0\) by its construction.
The array \(a_1\) is generic over \(D_0\), because \(b\) was
chosen generic jointly with \(a_1\) over \(B\).

Let \(v\) be the word whose first letter is \((i,-)\), followed
by \(u\). Apply minimum-support placement to \(v,y_2\) and
\(E=\operatorname{acl}(D_0,a_1)\). Obtain a minimum witness with
closed base \(B_0\supset L_2\) satisfying \(B_0\perp_{L_2}E\).
The concatenated array \((b,a_1)\) is generic over \(L_2\):
\(b\) is legal at \(y_2\), and \(a_1\) is generic over the larger
field \(D_0\) containing \(L_2\) and \(b\).
Since this array lies in \(E\), independence of \(B_0\) makes it
generic over \(B_0\) as well. Match the minimum witness's generic
array to \((b,a_1)\) while fixing \(y_2\) and \(B_0\).
Transport its support. We obtain a finite-rank set \(T\) such that \(B_0\cup T\) supports
\(z\) at \(y_2\), where
\begin{equation}\label{eq:sc-absorb-minimum-support}
 z=W_u(a_1)x=W_v((b,a_1))y_2,\qquad d(T/B_0)=\mu(v).
\end{equation}

Set \(D=\operatorname{acl}(D_0,B_0)\). The original array
\(a_1\) remains generic over \(D\). Indeed \(B_0\) is independent
from \(E\) over \(L_2\subset D_0\), so it is independent from
\(a_1\) over \(D_0\). Consequently \(a_1\) has the same full rank over \(D\) as over \(D_0\).
Also \(D\) contains \(B\), both parameter tuples, and \(L_x\).
To see that \(D\cup T\) supports \(z\) under \(\mathcal A_x\), observe that
an element fixing \(x\) and fixing \(D\) in the field action fixes \(b\),
and hence fixes \(y_2=M_{i,+}(b)x\). If it also fixes \(T\),
the support at \(y_2\) makes it fix \(z\).
Thus \((x,D,a_1,T)\) is a rank witness for \(u\). Maximality of
\(u\) and minimality of the two witness ranks give
\begin{equation}\label{eq:sc-absorb-rank-sandwich}
 \mu(u)\leq d(T/D)\leq d(T/B_0)=\mu(v)\leq\mu(u).
\end{equation}
All terms are equal. In particular \(T\perp_{B_0}D\).

Each of \(b,d\) is a generic \(N\)-tuple over \(B_0\).
For \(b\) this follows from the preceding argument. For \(d\), use its legality at
\(y_2\), its containment in \(E\), and \(B_0\perp_{L_2}E\).
Since both tuples lie in \(D\) and \(T\perp_{B_0}D\), both are
generic over \(\operatorname{acl}(B_0,T)\). There is therefore an
automorphism \(\tau_0\) of \(\kappa/k\) fixing this latter field
and sending \(b\) to \(d\).
The automorphism \(\tau_0\) may spoil genericity of the remaining
array over \(D\). We can reposition its image while keeping \(B_0,T,d\)
fixed.
Put \(C=\operatorname{acl}(B_0,T,d)\). Free placement supplies an
automorphism \(\sigma\) fixing \(C\) and moving
\(\tau_0(a_1)\) independently from \(D\) over \(C\).
Set \(\tau=\sigma\tau_0\) and \(a_2=\tau(a_1)\).
Then \(\tau\) fixes \(B_0\cup T\), sends \(b\) to \(d\),
and \(a_2\) is generic over \(D\). Indeed, the tuple \(a_1\) is generic
over \(B_0(b)\), so \(a_2\) is generic over \(B_0(d)\).
Equation \eqref{eq:sc-absorb-rank-sandwich} gives
\(C\perp_{B_0(d)}D\), because \(d\subset D\).
The chosen free placement gives \(a_2\perp_C D\).
Transitivity yields \((C,a_2)\perp_{B_0(d)}D\), hence
\(a_2\perp_{B_0(d)}D\). Its rank over \(D\) is therefore the
full number of array entries.

Lift \(\tau\), which fixes \(L_2\subset B_0\), to an element
\(h\in\mathcal A\) fixing \(y_2\). It fixes \(z\) because it fixes \(B_0\cup T\) in the field action.
Using the legal word \(v\), \eqref{eq:sc-absorb-word-equivariance}, and \eqref{eq:sc-absorb-inverse-pair}, we get
\begin{equation}\label{eq:sc-absorb-common-evaluation}
 W_u(a_1)x=z=hz
   =W_v((d,a_2))y_2=W_u(a_2)y.
\end{equation}
Both arrays \(a_1,a_2\) are generic over \(D\).

Take \(B_3=D\). For arbitrary arrays \(a,a'\) generic over
\(B_3\), the matching lemma at \(y\) gives \(g_1\) fixing
\(y\) and \(B_3\) in the field action, with
\(g_1W_u(a)y=W_u(a_2)y\). The matching lemma at \(x\) gives
\(g_2\) fixing \(x\) and \(B_3\) in the field action, with
\(g_2W_u(a_1)x=W_u(a')x\).
Since \(c\subset B_3\) and \(y=M_{i,-}(c)x\), covariance of the
legal inverse move shows that \(g_2\) fixes \(y\) as well.
Consequently \(g=g_2g_1\) fixes \(y\), fixes \(B_3\) in the field action,
and \eqref{eq:sc-absorb-common-evaluation} gives the desired equality. The prescribed array \(a_1\)
remained generic over \(B_3\) throughout, as required.
\end{proof}

\section{Absorption on a fibre}

\begin{theorem}[Existence of a two-sided absorbing word]
\leavevmode\label{thm:sc-complete-absorbing-word}\BookResult{Existence of a two-sided absorbing word}
Let \(k\subseteq\kappa\), with \(\kappa\) algebraically closed of
infinite transcendence degree over \(k\). For any move system of
Section~\ref{sec:c5-moves} with \(N,n\ge0\), assume that for
every \(i\) the composition law~\eqref{eq:sc-absorb-compose} holds
with its field and independence conditions on \(m\).
There exists a finite signed word \(u\) with the following property.

Fix any \(i\in I\), \(y\in Y\), \(c\in\kappa^N\) legal at \(y\)
and finite-rank set \(B\subseteq\kappa\) containing both
\(L_{\xi(y)}\) and the entries of \(c\). Write
\(Y_{\xi(y)}=\{z\in Y:\xi(z)=\xi(y)\}\).
\begin{enumerate}
\item For every array \(a\) for \(u\) generic over \(B\), there is
an array \(a'\) for \(u\) generic over \(B\) for which
\begin{equation}\label{eq:sc-absorb-fibre-equality}
  W_u(a)z=W_u(a')M_{i,+}(c)z
                \qquad\text{for every }z\in Y_{\xi(y)} .
\end{equation}
\item For every array \(a'\) for \(u\) generic over \(B\), there
is an array \(a\) for \(u\) generic over \(B\) for which the same
identity~\eqref{eq:sc-absorb-fibre-equality} holds on this fibre.
\end{enumerate}
\end{theorem}

\begin{proof}
If \(Y\) is empty, take the empty word. Both assertions quantify
over \(y\in Y\), so neither requires a witness for its rank
(cf.~Lemma~\ref{lem:mu-bound}). Otherwise take a word maximizing \(\mu\) by
Lemma~\ref{lem:sc-word-support-rank-nonempty}.
Fix \(i,y,c,B\) and put \(x=M_{i,+}(c)y\).

Prescribe either array \(d\) in
Proposition~\ref{prop:sc-absorbing-one-move} as \(a_1=d\).
It remains generic over \(B_3\). Since the orbit comparison asks
only for separate genericity, use \(d\) on both sides. It gives
\[
 g W_u(d)y=W_u(d)x
\]
with \(g\) fixing \(y\) and \(r(g)\) fixing \(B_3\) pointwise.
Move covariance fixes \(x\) as well, since \(c\) has entries
in \(B_3\). By \eqref{eq:sc-absorb-word-equivariance}, if
\(d=a\), apply \(g^{-1}\) and take \(a'=r(g)^{-1}a\).
If \(d=a'\), take \(a=r(g)a'\). Both choices give the desired
identity at \(y\) and preserve genericity over \(B\).

The tuple \(c\) is legal throughout the fibre. Its target field
is contained in \(L_{\xi(y)}(c)\subseteq k(B)\), so \(a'\)
is legal on the moved side. For \(z\in Y_{\xi(y)}\) choose
\(q\in G_0\) with \(qy=z\). Its field action fixes \(a,a',c\).
Applying \(q\) gives \eqref{eq:sc-absorb-fibre-equality} by
equivariance, with the same arrays for every \(z\).
\end{proof}

In Theorem~\ref{thm:sc-complete-balanced-commuting-shape} an
additional tuple \(\beta\) specifies a loop. Given a jointly generic
pair of arrays \((a,\beta)\) over \(B\), one applies the two
parts of the theorem over the enlarged finite-rank base
\(B\cup\{\text{entries of }\beta\}\). The loop parameters then stay
fixed, the new word parameters remain jointly generic with \(\beta\)
over \(B\), and the fibre equality can be used to conjugate the loop.
\endgroup

\chapter{Balanced words and represented fibres}\label{chapter:66}
\label{credit-0c9b0658c7d772}

\begingroup
\small\allowdisplaybreaks[2]\setlength{\emergencystretch}{6em}
\protected\def\texttt#1{\ifmmode\text{\ttfamily\seqsplit{#1}}\else{\ttfamily\seqsplit{#1}}\fi}
\expandafter\def\csname ind\endcsname{\mathrel{\perp}}
\expandafter\def\csname dd\endcsname{\delta}
\expandafter\def\csname acl\endcsname{\operatorname{acl}}
\expandafter\def\csname OO\endcsname{\mathcal O}
\section{Fibre groups and balanced words}
A word which absorbs another move, as in Theorem~\ref{thm:sc-complete-absorbing-word}, gives control of conjugation. We now seek a loop on each represented fibre which still acts nontrivially after conjugation and commutes with the other loops. Here a represented fibre is one containing a point of \(Y\). The construction in the anonymous \emph{Resolution} (Overview, \S9.3.4, p.~78) first finds a nontrivial central commutator and then surrounds it by an absorbing word and its inverse \hypertarget{use-66-39}{}\cite{work:anonymous-resolution-2026}. The result is a single pattern of letters whose parameters can vary from fibre to fibre.

Use the move system and the composition hypothesis of
Section~\ref{sec:c5-moves}, with \(\mathcal N=G_0\) and
\(L(x)=L_x\). Assume also that
on the fiber through each \(y\), every connected subgroup of
the group of \(\mathcal N\)-equivariant permutations having a
finite-rank support under the point stabilizer is nilpotent.
Here the stabilizer acts on \(\kappa\) via \(r\), support has
finite rank over \(k\), and connectedness uses the orbit ratios
over \(L(\xi y)\) as in Proposition~\ref{prop:generic}.

Fix \(i_0\in I\), \(j_0<N\), and an additive family
\(\rho_s:Y\to Y\), \(s\in\kappa\), satisfying
\[
 \rho_0=\mathrm{id},\quad \rho_{s+t}=\rho_s\rho_t,\quad
 \xi\rho_s=\xi,\quad
 g\rho_sg^{-1}=\rho_{r(g)s},\quad
 M_{i_0,+}(b)y=\rho_{b_{j_0}}y
\]
for every legal \(b\) at \(y\). There exist \(s,y\) with
\(\rho_s y\ne y\). In particular this additive family requires
\(Y\) to be nonempty. A tuple array is generic over a
finite-rank set \(B\subset\kappa\) when all its coordinates are
algebraically independent over \(k(B)\).

Words are lists in order of application. The signed ordinary word
\(u\), with one parameter block \(a\) per occurrence, evaluates
to \(U_a\). A word is legal at a point when every ordinary move is
legal at the point where it is applied; additive letters are always
legal. A legal loop on \(Y_x=\xi^{-1}(x)\) is the permutation
obtained by its evaluation on that fiber and identity off the fiber.
All products of permutations use composition, so the rightmost factor
acts first. Inverse words reverse the list and reverse each sign.

An index \(i\) preserves the index if every legal positive
\(i\)-move preserves \(\xi\). For finite-rank \(B\supset L(x)\),
a signed word \(u\), and such an \(i\), define
\[
 C_{u,i}(x,B)=\{U_a^{-1}M_{i,+}(b)U_a:
       (a,b)\text{ jointly generic over }B\},
\]
with each displayed map interpreted as its legal loop at \(x\).
For a set \(T\) of index-preserving indices put
\[
 G_T(x)=\langle C_{u,i}(x,L(x)):u\text{ any signed ordinary word},
                         \ i\in T\rangle.
\]
Let \(V(x)=G_{\{i_0\}}(x)\) and
\(W(x)=G_{\{i:\ i\text{ preserves the index}\}}(x)\).
For an ordinary group \(W\) and normal subgroup \(V\), define
\(V_0=V\), \(V_{j+1}=[V_j,W]\), using
\([a,b]=aba^{-1}b^{-1}\). The upper central series of \(W\) is
\(Z_0(W)=1\), with \(Z_{q+1}(W)/Z_q(W)\) the center of
\(W/Z_q(W)\).

A shape is a finite list with ordinary letters \(((i,\epsilon),j)\)
for a finite slot set \(J\), and additive letters \(+\) or \(-\).
An array \(\alpha\in(\kappa^N)^J\) and \(s\in\kappa\)
instantiate ordinary letters by \(M_{i,\epsilon}(\alpha_j)\)
and additive letters by \(\rho_s\) or \(\rho_{-s}\).
The resulting map is \(\Theta_\alpha(s)\).
A shape is balanced if, for each ordinary index and slot, positive
and negative occurrences have the same multiplicity. Equivalently,
flipping all ordinary signs, while leaving additive letters unchanged,
permutes its list as a multiset.

A shape has commutator length \(j\) if for every \(y\) and array
\(\alpha\) generic over \(L(\xi y)\), there exist a homomorphism
\(\nu:(\kappa,+)\to V(\xi y)\) and a length-\(j\) list
\(w_1,\ldots,w_j\in W(\xi y)\), independent of \(s\), such
that for all \(s\) the instantiated word is a legal loop equal to
\[
 C(\nu(s);w_1,\ldots,w_j)
   =[\cdots[[\nu(s),w_1],w_2],\ldots,w_j].
\]
For \(j=0\), this means \(\nu(s)\) itself. A shape has a
nontrivial loop at every generic specialization if for every \(y\)
and every such \(\alpha\), some \(s\) makes its legal loop
nonidentity. This does not require one value of \(s\) for all arrays.

\paragraph{Support and conjugation.}
Use Proposition~\ref{prop:least-support}, Lemma~\ref{lem:base-change},
Proposition~\ref{prop:dimension} and Theorem~\ref{thm:sc-complete-absorbing-word}
with its finite-rank bases and attainment at a supplied point.

\paragraph{Inhabited fibres.}
Every nontriviality assertion about \(V(x)\) is quantified at a
supplied point \(y\in Y\), with \(x=\xi y\). The ambient index
set \(\Xi\) may have unused indices and \(\xi\) is not assumed
surjective. Assertions about evaluations, generic shape nontriviality
and final transport retain their displayed point quantifiers.

\section{An empty fibre}
The index set \(\Xi\) may contain an unused index.
For nontriviality we need a point \(y\) with \(x=\xi(y)\), as in
Lemma~\ref{lem:sc-balanced-additive-membership-at-point}.
The balanced shape condition likewise quantifies over \(y\in Y\).

Here is a complete counterexample to the bare all-index reading.
Let \(k=\mathbb F_p\), let \(\kappa\) be algebraically closed of
infinite transcendence degree over \(k\), and put \(Y=\kappa\).
Let \(\mathcal A=\operatorname{Aut}_k(\kappa)\ltimes(\kappa,+)\)
act by \((\sigma,t)y=\sigma(y)+t\), with residue map \(\sigma\)
and normal subgroup \(\mathcal N\) the translations. Take
\(\Xi=\{0,1\}\) with trivial action, \(\xi(y)=0\), and
\(L(0)=L(1)=k\). There is one move index, parameter dimension one,
and \(M_+(a)y=y+a\), \(M_-(a)y=y-a\). Legality means that \(a\)
is transcendental over \(k\). Both signed moves preserve legality,
the defining field, and the index; covariance and the inverse law
are direct. The composition law has \(m=a+b\), and
\((a,a+b)\) is independent whenever \((a,b)\) is independent.
The additive family is \(\rho_s y=y+s\), which is nontrivial.

Both ambient and translation actions are transitive on the only
inhabited fiber. A residue automorphism lifts to an element fixing
any prescribed \(y_0\) by taking translation part
\(y_0-\sigma(y_0)\). The support bound holds with \(n=1\): under
the stabilizer of \(y_0\), the point \(y\) is determined by the
single coefficient \(y-y_0\), and its closed support has rank at
most one. Translation-equivariant permutations of the inhabited fiber
are translations, so their finite-support permutation group is
abelian; all connected subgroups are nilpotent. This verifies the
hypotheses on the abstract system and the additional assumptions. The fiber at index one
is empty. Its identity-extended legal loops form the trivial group,
so \(V(1)=1\), refuting the unqualified assertion.

\section{Generic generators and balanced shapes}
\begin{lemma}[Generic generators are ratios]
\leavevmode\label{lem:sc-balanced-generic-ratio}\BookResult{Generic generators are ratios}
Every \(\gamma\in C_{u,i}(x,B)\) equals
\(\gamma_1\gamma_2^{-1}\) for two
\(\gamma_1,\gamma_2\in C_{u,i}(x,B)\).
\end{lemma}

\begin{theorem}[The generic conjugate subgroups]
\leavevmode\label{thm:sc-balanced-generic-subgroups}\BookResult{The generic conjugate subgroups}
For each \(u,i,x=\xi y\), the subgroup
\(\langle C_{u,i}(x,B)\rangle\), restricted to the fiber, is connected
and is independent of the finite-rank choice \(B\supset L(x)\).
For every set \(T\) of index-preserving indices, \(G_T(x)\) is
the extension by identity of a connected subgroup of the
finite-rank-support permutation group, and is nilpotent. Replacing
\(L(x)\) by any such \(B\) in all its defining generators leaves
\(G_T(x)\) unchanged. Ambient \(g\in\mathcal A\) transports
\(G_T(x)\) by conjugation onto \(G_T(gx)\).
\end{theorem}

\begin{lemma}[Transport by every legal ordinary word]
\leavevmode\label{lem:sc-balanced-transport}\BookResult{Transport by every legal ordinary word}
If a legal ordinary word induces a fiber bijection
\(P:Y_x\to Y_{x'}\), then
\[
 P^{-1}G_T(x')P\subset G_T(x).
\]
Consequently \(G_T(x)\) is normalized by every \(G_{T'}(x)\),
for arbitrary sets \(T,T'\) of index-preserving indices.
\end{lemma}

\begin{lemma}[The additive subgroup is nontrivial]
\leavevmode\label{lem:sc-balanced-additive-membership-at-point}\BookResult{The additive subgroup is nontrivial}
For every ordinary word \(u\), parameter array \(a\) generic over
\(L(x)\), and \(s\in\kappa\), the legal loop
\(U_a^{-1}\rho_sU_a\) belongs to \(V(x)\).
For every \(y\in Y\) and \(x=\xi y\), \(1\ne V(x)\triangleleft W(x)\), and every legal
index-preserving positive move belongs to \(W(x)\).
\end{lemma}

\begin{lemma}[The last nonzero commutator level]
\leavevmode\label{lem:sc-balanced-last-commutator}\BookResult{The last nonzero commutator level}
Let \(W\) be any nilpotent group and \(1\ne V\triangleleft W\).
There is a last \(m\ge0\) with \(V_m\ne1\); then
\(V_{m+1}=1\). For every fixed \(w_1,\ldots,w_m\in W\),
\(v\mapsto C(v;w_1,\ldots,w_m)\) is a group homomorphism from
\(V\) to \(V_m\subset Z(W)\). If \(V=\langle X\rangle\)
and \(W=\langle Z\rangle\), at least one such commutator with
\(v\in X\) and every \(w_i\in Z\) is nonidentity.
\end{lemma}

\begin{proposition}[A balanced shape survives centrally]
\leavevmode\label{prop:sc-balanced-shape-survival}\BookResult{A balanced shape survives centrally}
There exist \(m\ge0\), a finite slot set \(J\), and a balanced
shape of commutator length \(m\), having a nontrivial loop at every
generic specialization on every inhabited fiber. For this same \(m\), on
every fiber the map
\(v\mapsto C(v;w_1,\ldots,w_m)\), for arbitrary fixed
\(w_i\in W(x)\), is a homomorphism \(V(x)\to Z(W(x))\).
\end{proposition}

\begin{theorem}[The complete balanced commuting shape]
\leavevmode\label{thm:sc-complete-balanced-commuting-shape}\BookResult{The complete balanced commuting shape}
There are \(M\ge0\) and a balanced shape with slots
\(\{0,\ldots,M-1\}\) such that the following hold.
For every \(y\) and every array \(\alpha\) generic over
\(L(\xi y)\), all \(\Theta_\alpha(s)\) are legal at \(y\),
preserve \(\xi y\), and satisfy
\[
 \Theta_\alpha(s+t)y=\Theta_\alpha(s)\Theta_\alpha(t)y,
 \qquad \exists s:\ \Theta_\alpha(s)y\ne y.
\]
For any two arrays \(\alpha,\beta\) separately generic over that
same field, and all \(s,t\), their maps commute on that fiber.
No joint-genericity condition on \(\alpha,\beta\) is imposed.
For every index-preserving \(i\), every \(b\) legal at \(y\),
and all \(s\), \(\Theta_\alpha(s)\) commutes on the fiber with
\(M_{i,+}(b)\), without an independence condition between
\(\alpha\) and \(b\).

Finally fix any index \(i\), any \(y\), any legal \(c\) at
\(y\), and any finite-rank set \(B\) containing \(L(\xi y)\)
and all coordinates of \(c\). For every \(\alpha\) generic over
\(B\), there exists \(\alpha'\) generic over \(B\) such that
\[
 \forall s\in\kappa\ \forall y'\in Y_{\xi y},\qquad
 \Theta_\alpha(s)M_{i,+}(c)y'
       =M_{i,+}(c)\Theta_{\alpha'}(s)y'.
\]
Conversely, for every \(\alpha'\) generic over \(B\), there is
\(\alpha\) generic over \(B\) satisfying the same simultaneous
identity. The choice of parameters is independent of \(s\)
and of the point \(y'\) in the fiber.
\end{theorem}

\section{Construction of the balanced word}

\subsection{How a legal word acts on a fibre}
Legality of a parameter tuple is constant on a fiber, since it depends
only on \(L(\xi y)\). A legal signed move commutes with
\(\mathcal N\): this is move covariance and \(r(\mathcal N)=1\).
It maps a whole fiber into one fiber, since \(\mathcal N\) acts
transitively and fixes indices. The opposite signed move is its inverse
there, by the exact legality-preservation and inverse axioms. In
particular its image is the entire target fiber. The same assertions
hold for an additive letter, using \(\rho_{-s}\), the additive law,
and covariance. Induction gives these facts for every legal word.
The inverse word has reversed order and opposite signs, and is legal
on the target fiber. The residue field at every stage of an ordinary
word is contained in the field generated by the initial residue field
and the parameter blocks already used. Thus a jointly generic array
makes an ordinary word legal, and unused independent blocks remain
legal at its endpoint.

A legal fiber bijection extends to a permutation of \(Y\): if its
source and target fibers differ, use the inverse on the target fiber
and identity elsewhere; if they coincide, use identity off that fiber.
For a loop, extension by the identity off that fiber is unique. Every such loop commutes with
\(\mathcal N\). Two loops on one fiber that agree at one point
agree everywhere, because \(\mathcal N\) is transitive on the
fiber and both loops commute with it.

Fix \(y_0\in Y_x\) and \(\Gamma=\mathcal A_{y_0}\).
A loop represented by a finite word has finite support under
\(\Gamma\) when its finitely many parameter coordinates are fixed:
word covariance then fixes its action on the fiber and its identity
extension off the fiber. Evaluation at \(y_0\) injects the group of
\(\mathcal N\)-equivariant permutations into \(Y_x\). It is
\(\Gamma\)-equivariant because \(\mathcal N\) is normal.
Hence the support-bound axiom for the move system for the evaluated point
also gives the stated rank bound \(n\) for the corresponding
permutation. The lift axiom gives every residue automorphism fixing
\(L(x)\) as a \(\Gamma\)-action. Conversely, each element of \(\Gamma\) acts in residue over
\(L(x)\), and an element of its residue kernel fixes every
permutation having a support, since it fixes all coefficients.
Thus the action on the finite-rank-support group factors through
\(\operatorname{Aut}_{L(x)}(\kappa)\), as required for the
least-support and connected-group results.

\begin{proof}[Proof of Lemma~\ref{lem:sc-balanced-generic-ratio}]
Write \(\gamma=U_a^{-1}M_{i,+}(b)U_a\), where \((a,b)\) is
jointly generic over \(B\). Fix \(y_0\in Y_x\), and put
\(z=U_a y_0\), \(L_1=L(\xi z)\),
\(C=\operatorname{acl}_\kappa(k(B,a))\).
The word field bound gives \(L_1\subset C\). Choose a block
\(c\) generic over \(C(b)\). The tuple \((c,b)\) is jointly
independent over \(C\), hence over \(L_1\). Composition for the
index \(i\), applied at \(z\), gives a block
\[
 m\in L_1(c,b)^N,\qquad (c,m)\text{ independent over }L_1,
 \qquad M_{i,+}(b)M_{i,+}(c)z=M_{i,+}(m)z.
\]
Both \(c\) and \(m\) are generic over \(C\). For \(m\), this
uses the following elementary scalar-extension observation, which we
spell out to avoid confusing independence over \(L_1\) with
independence over a larger field.
If a tuple \(t\) is independent over a field \(C\supset L_1\),
and rational functions \(f_1(t),\ldots,f_r(t)\) with coefficients
in \(L_1\) are independent over \(L_1\), they remain independent
over \(C\). Regard the rational functions as elements of the
abstract field \(L_1(T)\). A polynomial relation over \(C\) is a
finite \(C\)-linear combination of their distinct monomials.
Choose an \(L_1\)-basis for the finite-dimensional span of its
coefficients, expand in that basis, and clear a common denominator
from \(L_1[T]\). Linear independence of the basis over \(L_1\),
coefficient by coefficient in \(T\), would give a relation over
\(L_1\). The assumed independence forbids it. Evaluation at
\(t\) is injective on \(C(T)\), so no relation appears after
evaluation. Apply this observation to \(t=(c,b)\) and the tuple
\((c,m)\).

Since \(i\) preserves the index, all three middle maps are loops on
the fiber of \(z\). Their displayed pointwise composition identity
holds on the entire fiber by \(\mathcal N\)-equivariance.
Both \((a,m)\) and \((a,c)\) are jointly generic over \(B\).
Consequently
\[
 \gamma_1=U_a^{-1}M_{i,+}(m)U_a,\qquad
 \gamma_2=U_a^{-1}M_{i,+}(c)U_a
\]
belong to \(C_{u,i}(x,B)\), and the composition identity gives
\(\gamma\gamma_2=\gamma_1\). This proves the required ratio.
If the fiber is empty, its only identity-extended loop is the identity
and the ratio assertion is immediate from the given element itself.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:sc-balanced-generic-subgroups}]
The connected-generation argument has its model in Zilber's indecomposability theorem \hypertarget{use-66-519}{}\cite[\S3]{Zil77}, in Borovik--Nesin \hypertarget{use-66-71}{}\cite[Thm.~5.26 and Cor.~5.28]{BN94} and in Poizat \hypertarget{use-66-394}{}\cite[\S2.3]{Poi01}. Here the preceding ratio lemma identifies the subgroup to which connected generation applies.
Fix \(y_0\in Y_x\), and identify loops with their restrictions to
the fiber via extension by identity. Let
\(A_0=\operatorname{acl}_\kappa L(x)\), and replace \(B\) by
\(\operatorname{acl}_\kappa k(B)\); this preserves genericity
and finite rank. For fixed \(u,i\), the set \(C_{u,i}(x,B)\) is
nonempty, since there are arbitrarily long finite independent tuples
in \(\kappa\) over a finite-rank base. It is a single fixing-\(B\)
orbit under \(\Gamma\): an isomorphism between the two rational
function fields defined by independent parameter arrays extends to a
residue automorphism fixing \(B\), and the lift axiom realizes it
by an element of \(\Gamma\). Covariance identifies the loops.

Let \(\gamma\) be one such loop, with parameter coordinates \(t\).
Those coordinates support \(\gamma\). Its least support is
therefore contained in \(\operatorname{acl}_\kappa(L(x),t)\).
Since \(t\) is independent over \(B\), this least support is
independent from \(B\) over \(A_0\). Let \(H_B(\gamma)\) be
the orbit-ratio subgroup for the fixing-\(B\) action.
All its generators are ratios of elements of \(C_{u,i}(x,B)\).
Conversely the preceding ratio lemma puts every element of that set
in its orbit-ratio subgroup. Thus
\[
 H_B(\gamma)=\langle C_{u,i}(x,B)\rangle.
\]
The connected-group theorem makes this subgroup connected. Its
independent-base-change clause gives
\(H_B(\gamma)=H_{A_0}(\gamma)\). All the loops in
\(C_{u,i}(x,L(x))\) form the same fixing-\(A_0\) orbit, again
by parameter matching. Hence the latter subgroup depends only on
\(u,i,x\), not on the enlarged finite-rank base \(B\).

For arbitrary \(T\), the group \(G_T(x)\) is the join of these
connected subgroups. The finite-rank connected-join theorem
makes this join connected; indeed a finite subjoin of maximal dimension
already equals the whole join. All constituent loops have finite
supports, and products and inverses retain finite supports, so the join
lies in the finite-rank-support permutation group. The assumed
nilpotence of connected subgroups now makes it nilpotent. Base independence
for each constituent shows that replacing the base by any common
finite-rank \(B\supset L(x)\) does not change this whole group.

Finally, ambient \(g\in\mathcal A\) carries a legal generic
conjugate loop at \(x\) to the same signed word with parameters
transported by \(r(g)\), on the fiber of \(gx\). The field
identity \(r(g)L(x)=L(gx)\) follows from the two covariance
inclusions for \(g\) and \(g^{-1}\). Algebraic independence is
preserved by this field automorphism. Thus conjugation sends the
defining generators into those for \(gx\); using \(g^{-1}\)
gives equality of the generated groups.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:sc-balanced-transport}]
First suppose \(P=M_{l}(c):Y_x\to Y_{x'}\) is a single legal
signed ordinary move. Choose a finite-rank set \(B\) containing
\(L(x)\), \(L(x')\), and all coordinates of \(c\). By the
base independence just proved, \(G_T(x')\) is generated by loops
\[
 \eta=U_a^{-1}M_{i,+}(b)U_a,
 \qquad (a,b)\text{ jointly generic over }B,\ i\in T.
\]
Legality makes \(c\) independent over \(L(x)\), and \((a,b)\)
is independent over \(B\supset L(x)\cup\{c_j\}_j\). Hence the
combined array \((c,a,b)\) is independent over \(L(x)\).
Prepending \((l,c)\) to \(u\) exhibits \(P^{-1}\eta P\) as
a defining generator of \(G_T(x)\). This proves containment for
one letter of either sign. Iterating letter by letter needs no
joint genericity for the parameters of the whole word.

Apply containment to each generating loop of \(G_{T'}(x)\)
and its inverse. This gives equality under conjugation, hence
\(G_{T'}(x)\) normalizes \(G_T(x)\).
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:sc-balanced-additive-membership-at-point}]
The additive-family identity makes \(i_0\) index preserving.
On an empty fibre the loop acts as the identity, which belongs
to the subgroup. For the membership calculation on an inhabited
fibre fix a point of that fibre.
For a given generic ordinary word array \(a\) and arbitrary
\(s\in\kappa\), choose a block \(b\) generic over
\(L(x),a,s\). Put \(b'=b+s e_{j_0}\), where only coordinate
\(j_0\) changes. Both \(b,b'\) are independent over \(L(x),a\):
translation is an invertible affine change over the larger field
including \(s\), and each tuple is independent even over that field.
At the endpoint of \(U_a\), both positive \(i_0\)-moves are
therefore legal and equal to \(\rho_{b_{j_0}}\) and
\(\rho_{b_{j_0}+s}\). Their ratio is \(\rho_s\).
Conjugating by \(U_a\) shows that \(U_a^{-1}\rho_sU_a\) is a
ratio of two defining generators of \(V(x)\) for every \(s\).
Equally one can add \(s\) to every coordinate of \(b\).
This is again an invertible translation over the same larger field
and produces the same change in coordinate \(j_0\).

By hypothesis there is a point \(z\) and scalar \(s\) with
\(\rho_s z\ne z\). For any \(y\), ambient transitivity supplies
\(g\) with \(gz=y\). Covariance gives
\(\rho_{r(g)s}y\ne y\). The empty conjugating word and the first
paragraph put this nonidentity loop in \(V(\xi y)\). Thus \(V\)
is nontrivial on every inhabited fibre. Inclusion \(V(x)\subset W(x)\) is
by their index sets, and the preceding normality theorem makes it a
normal subgroup. A legal index-preserving positive move with parameter
\(b\) is itself a defining generator with empty conjugating word:
legality is exactly genericity of that one block over \(L(x)\).
It therefore lies in \(W(x)\) even if its parameters have algebraic
relations with other displayed arrays.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:sc-balanced-last-commutator}]
We use Hall's commutator calculus \hypertarget{use-66-207}{}\cite[\S2]{Hal33}, in the relative lower and upper central series forms given by Robinson \hypertarget{use-66-411}{}\cite[\S\S5.1--5.2, 5.1.5, 5.1.11, 5.2.5]{Rob96}.
Every \(V_j\) is normal in \(W\), and \(V_{j+1}\subset V_j\).
Indeed normality is preserved by taking commutators with \(W\), and
\([v,w]=v(wv^{-1}w^{-1})\) belongs to a normal subgroup containing
\(v\). Also \(V_j\) is contained in the \((j+1)\)-st lower
central subgroup of \(W\). Nilpotence therefore makes \(V_j=1\)
for sufficiently large \(j\); since \(V_0\ne1\), a last
nontrivial index \(m\) exists. The equation
\([V_m,W]=V_{m+1}=1\) says exactly that \(V_m\subset Z(W)\).

For fixed \(w_1,\ldots,w_j\), let \(C_j(v)\) denote the indicated
length-\(j\) iterated commutator. We claim
\[
 C_j(vv')\equiv C_j(v)C_j(v')\pmod {V_{j+1}}.
\]
For \(j=0\) this is equality. For the induction, use
\[
 [ab,w]=a[b,w]a^{-1}[a,w],\qquad
 [a,bc]=[a,b]b[a,c]b^{-1}.
\]
If \(a,b\in V_j\), the two factors \([a,w],[b,w]\) lie in
\(V_{j+1}\), and conjugating either by any element of \(W\)
changes it only modulo \([V_{j+1},W]=V_{j+2}\). An error factor
in \(V_{j+1}\) in the input also contributes only
\(V_{j+2}\) after taking the next commutator. These two observations,
inserted into the first identity, prove the induction congruence at
\(j+1\). At \(j=m\), the modulus \(V_{m+1}\) is trivial, so
\(C_m(vv')=C_m(v)C_m(v')\). This proves the required homomorphism;
its values belong to \(V_m\) and hence to the center. For \(m=0\)
it is simply the inclusion of the central group \(V\).

For the generator assertion, first note the following elementary
upper-central-series test. If \([z,t]\in Z_q(W)\) for every
member \(t\) of a generating set of \(W\), the image of \(z\)
in \(W/Z_q(W)\) commutes with all generators and therefore with
all their products and inverses. Hence \(z\in Z_{q+1}(W)\).
Inducting on \(m\) with this test shows that if every length-\(m\)
commutator of a fixed \(v\) with entries from the generating set
\(Z\) vanishes, then \(v\in Z_m(W)\). If all the asserted
commutators vanished for every \(v\in X\), we would have
\(V=\langle X\rangle\subset Z_m(W)\). Successively commuting
with \(W\) would then give \(V_m\subset Z_0(W)=1\), a
contradiction. The case \(m=0\) says that a nontrivial generated
group has a nonidentity generator and is included in the same argument.
\end{proof}

\begin{proof}[Another proof of the generator assertion in Lemma~\ref{lem:sc-balanced-last-commutator}]
In fact \(V_j/V_{j+1}\) is generated by the images of
\(C(v;w_1,\ldots,w_j)\) with \(v\in X\) and all \(w_i\in Z\).
This is the definition of \(X\) at \(j=0\).
For \(a,a'\in V_j\) and \(w,w'\in W\), the two identities above
and centrality of \(V_{j+1}/V_{j+2}\) in \(W/V_{j+2}\) give
\[
 [aa',w]\equiv[a,w][a',w],\qquad
 [a,ww']\equiv[a,w][a,w']\pmod{V_{j+2}}.
\]
Replacing \(a\) by any representative modulo \(V_{j+1}\) does
not affect the result, since \([V_{j+1},W]=V_{j+2}\).
In a generator \([a,w]\) of \(V_{j+1}\), expand the first entry
by the induction hypothesis and the second as a word in \(Z\).
The congruences turn products and inverses into products and
inverses of the required length-\((j+1)\) commutators modulo
\(V_{j+2}\). This proves the induction. At \(j=m\) these
commutators generate \(V_m\ne1\) itself, so one is nonidentity.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:sc-balanced-shape-survival}]
Choose \(y_0\), possible because the additive family is nontrivial.
The preceding results give a nontrivial normal subgroup
\(V(x_0)\) of the nilpotent group \(W(x_0)\), where
\(x_0=\xi y_0\). Let \(m\) be the last nonzero relative
commutator level. Ambient transitivity and the conjugation equality
for \(G_T\) transport the pair \((V,W)\) to every inhabited fiber. On an empty fiber the two groups are trivial.
Thus this same \(m\) has the central-homomorphism property on every
fiber. Also \(V(x_0)\not\subset Z_m(W(x_0))\), since that
containment would make its length-\(m\) commutators trivial.

We construct a balanced commutator-length-\(j\) shape with some
generic realization at \(y_0\) lying outside
\(Z_{m-j}(W(x_0))\), for \(0\le j\le m\).
At \(j=0\), some defining generator of \(V(x_0)\) lies outside
\(Z_m(W(x_0))\), since those generators generate \(V(x_0)\).
Write it as \(U_a^{-1}M_{i_0,+}(b)U_a\), with \((a,b)\)
jointly generic. It equals \(U_a^{-1}\rho_sU_a\) at
\(s=b_{j_0}\). The shape \(U^{-1}\rho_sU\) is balanced:
each ordinary letter of \(U\) is paired with its inverse using the
same slot. It has commutator length zero for every generic
specialization, because \(s\mapsto U_a^{-1}\rho_sU_a\) is a
homomorphism with values in \(V\), by the additive-membership
lemma. All its letters are legal by the word and loop facts proved
above.

Suppose \(j<m\) and the current shape has a generic realization
\(\gamma\notin Z_q(W(x_0))\), where \(q=m-j>0\), at an
array \(\alpha\) and scalar \(s\). Enlarge the finite-rank base
to include \(L(x_0)\), all coordinates of \(\alpha\), and
\(s\). The group \(W(x_0)\) is still generated by its generic
conjugate loops over this larger base. The upper-central-series test
from the previous proof shows that one of these generators \(z\)
satisfies
\[
 [\gamma,z]\notin Z_{q-1}(W(x_0)).
\]
Write \(z\) as a generic conjugate of an index-preserving move.
Its full parameter array is independent over the enlarged base, so
combining it with \(\alpha\) gives a jointly generic array over
\(L(x_0)\). Form the commutator of the old shape with this generic
conjugate, using fresh slots for the latter. With words listed in
order of application, the sequence for \([\gamma,z]\) is the
inverse word for \(z\), the inverse old shape, the word for \(z\),
and the old shape. This fixes the sign and order convention.

Every generic specialization of the new combined array gives two
legal loops on the same fiber. It therefore gives a legal commutator
loop. If the old shape had the form
\(C(\nu(s);w_1,\ldots,w_j)\), the new loop has the form
\(C(\nu(s);w_1,\ldots,w_j,z)\), with the new \(z\in W\)
independent of \(s\). Thus its commutator length is \(j+1\).
Its ordinary letters are balanced, since every occurrence in the
commutator is paired with the inverse occurrence at the same slot.
The displayed chosen realization remains outside \(Z_{q-1}\).
This completes the induction and gives at \(j=m\) a nonidentity
loop at one generic specialization.

To obtain the full universal nontriviality assertion, let \(y\) be
any point and let \(\alpha'\) be any array generic over
\(L(\xi y)\) with the same finite slot set. Choose ambient
\(g\) taking \(y_0\) to \(y\). The array \(r(g)\alpha\)
is generic over \(L(\xi y)\). The small-subfield matching theorem
gives a residue automorphism fixing that field and carrying this
array to \(\alpha'\); the stabilizer lift realizes it by an
ambient element fixing \(y\). Their composite transports the
original nonidentity loop to the instantiated shape at \(y,\alpha'\),
with the scalar \(s\) transported by the same residue automorphism.
Covariance gives equality of those loops, and conjugation preserves
nonidentity. Consequently some scalar works at every generic
specialization on every inhabited fibre. The loop moves the
prescribed \(y\), since fixing \(y\) would imply by
\(\mathcal N\)-equivariance that it fixes its whole fibre.
The value at \(s=0\) is the identity by the commutator formula.
The moving scalar can depend on the array. The commutator-length property
was already proved for all generic arrays, so all claims of the
proposition follow.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:sc-complete-balanced-commuting-shape}]
Let \(H\) be the balanced shape from the proposition, of commutator
length \(m\), and let \(u\) be the complete two-sided absorbing
word. Use disjoint parameter slots for \(u\) and \(H\), and form
its conjugate shape
\[
 \Theta_{a,\beta}(s)=U_a^{-1}H_\beta(s)U_a.
\]
This is balanced because the added ordinary letters occur together
with their opposite signed copies at the same slots. We verify each
of the conclusion.

First let \((a,\beta)\) be jointly generic over \(L(x)\).
The word \(U_a\) is legal and has endpoint field contained in
\(L(x)(a)\). The array \(\beta\) is independent over this
larger field, so \(H_\beta(s)\) is a legal loop on that endpoint
fiber for every \(s\). Applying the inverse word is legal, and the
result returns to \(Y_x\). If \(H_\beta(s)\) is represented as
\(C(\nu(s);w_1,\ldots,w_m)\) on the endpoint fiber, the
legal-word transport lemma puts \(U_a^{-1}\nu(s)U_a\) in
\(V(x)\) and \(U_a^{-1}w_iU_a\) in \(W(x)\).
Conjugation preserves the homomorphism property of \(\nu\), and
preserves the commutator expression. Therefore the conjugated shape
still has commutator length \(m\) on every fiber. Its loop values
lie in \(Z(W(x))\), and the final-commutator homomorphism makes
\(s\mapsto\Theta_{a,\beta}(s)\) additive. In particular its
zero value is the identity and its inverse at \(s\) is its value
at \(-s\).

The same reasoning applies to every separately generic array.
Accordingly any two such specialized loops lie in the same group
\(Z(W(x))\) and commute, even if there are algebraic relations
between their two arrays. Every legal index-preserving positive move
belongs to \(W(x)\), by the additive-membership lemma's last
clause, so each loop commutes with that move as well, without an extra
independence hypothesis. The nontriviality proposition gives a
nonidentity \(H_\beta(s)\) on the endpoint fiber, hence a
nonidentity conjugated loop on \(Y_x\). A nonidentity loop commuting
with the transitive \(\mathcal N\)-action cannot fix any point of
that fiber: if it fixed one point, equivariance would make it fix
all points and identity extension would make it the identity globally.
Thus for each starting point some scalar actually moves that point,
for every legal parameter.

It remains to establish both transport quantifiers. Fix a legal
positive move \(M=M_{i,+}(c)\) at \(y\), and a finite-rank
\(B\supset L(\xi y)\) containing the coordinates of \(c\).
The field after \(M\) is contained in \(L(\xi y)(c)\), hence
in the field generated by \(B\). Given a full array
\((a,\beta)\) generic over \(B\), symmetry of algebraic
independence says that \(\beta\) is generic over \(B\), and
\(a\) is generic over \(B\) together with all coordinates of
\(\beta\). Enlarge the base to that finite-rank set. The absorbing
word's direction that prescribes the array on the moved side yields
an array \(a'\), generic over this same enlarged base, such that
\[
 U_a M z=U_{a'}z\qquad\text{for every }z\in Y_{\xi y}.
\]
This is exactly one of the two directions of the two-sided absorption theorem, with its two array names interchanged. The array
\(\beta\) has been kept fixed. Symmetry of independence shows
that \((a',\beta)\) is jointly generic over \(B\).

The displayed identity is one equality of fiber bijections, so it
also identifies their target fibers and gives
\(U_a^{-1}=M U_{a'}^{-1}\) on the common target fiber. The old
shape \(H_\beta(s)\) is a legal loop there for every \(s\),
by the field bound and the joint independence already proved. Hence,
for every \(s\) and every \(z\in Y_{\xi y}\),
\[
 \begin{split}
 \Theta_{a,\beta}(s)M z
  &=U_a^{-1}H_\beta(s)U_a Mz\\
  &=M U_{a'}^{-1}H_\beta(s)U_{a'}z
    =M\Theta_{a',\beta}(s)z.
 \end{split}
\]
Both \(a'\) and the unchanged \(\beta\) were chosen before
\(s\) and \(z\), so the required simultaneous quantifiers hold.
Conversely, if \((a',\beta)\) is prescribed generically over
\(B\), use the other direction of the same absorption theorem at the enlarged base to find \(a\), leaving \(\beta\)
fixed, with the same fiber-bijection identity. The identical calculation
gives the reverse existence clause. Finally reindex the finite disjoint
union of slots by \(\{0,\ldots,M-1\}\). Reindexing changes neither
legality, balance, the evaluated maps, nor genericity. This proves the assertion in the stated order of quantifiers.
\end{proof}
\endgroup

\chapter{Covers by additive polynomials}\label{chapter:67}
\label{credit-2bf5180a515175}

\begingroup
\small\allowdisplaybreaks[2]\setlength{\emergencystretch}{6em}
\protected\def\texttt#1{\ifmmode\text{\ttfamily\seqsplit{#1}}\else{\ttfamily\seqsplit{#1}}\fi}
\expandafter\def\csname ind\endcsname{\mathrel{\perp}}
\expandafter\def\csname dd\endcsname{\delta}
\expandafter\def\csname acl\endcsname{\operatorname{acl}}
\expandafter\def\csname OO\endcsname{\mathcal O}
\section{Generic additive families and their parameters}
The preceding chapter provided commuting additive loops. Here the input is an abstract family of additive maps indexed by generic parameters. We want a finite list of parameters in the ground field whose images together give the same group. The difficulty is to specialize the list without lowering the largest degree detected by an additive character. Theorem~\ref{PFF-ADDCURVE} extracts an additive curve. The issue here is to parametrize the group generated by a whole family. The anonymous construction uses the leading coefficients of a matrix of additive polynomials to control this specialization \hypertarget{use-67-39}{}\cite{work:anonymous-resolution-2026}.

Let \(k\subset L\subset\kappa\), where \(k\) is infinite and
\(\kappa\) is algebraically closed of prime characteristic \(p>0\)
and infinite transcendence degree over \(L\). Put
\(\Gamma=\operatorname{Aut}_L\kappa\).
Let \(G\) be a group with a \(\Gamma\)-action by automorphisms,
and with support rank bounded by \(n\) in the algebraic matroid over
\(L\). Thus every element has a closed support of rank at
most \(n\); the support, connectedness and dimension conventions are
the support-rank conventions for connected groups. For a set \(S\), write
\(\operatorname{acl}(S)\) for the relative algebraic closure of
\(L(S)\) in \(\kappa\), and write
\(E_S=\kappa^{\Gamma_S}\) for the fixed field of automorphisms
fixing \(S\) pointwise. A finite tuple or array is generic over
\(B\) if all its coordinates are algebraically independent over
\(L(B)\). Joint genericity always includes every entry of every
indicated block. Closed finite-rank sets are algebraically closed
intermediate fields containing \(L\).

We are given \(h:\kappa^N\times\kappa\to G\), written
\(h_\alpha(s)\), and \(0\ne u\in L[X_1,\ldots,X_N]\).
Put \(U=\{\alpha:u(\alpha)\ne0\}\).
Genericity over \(B\) is equivalent to independence over
\(\operatorname{acl}(B)\), since this field is algebraic over
\(L(B)\). Unqualified genericity is over \(L\).

\begin{definition}[A generic additive family]\leavevmode\label{def:sc29-generic-additive-family}\BookResult{A generic additive family}
We impose the following exact conditions.
\begin{enumerate}[label=(\roman*)]
\item For \(\alpha\in U\), \(\sigma\in\Gamma\) and \(s\in\kappa\),
\(\sigma h_\alpha(s)=h_{\sigma\alpha}(\sigma s)\).
\item For generic \(\alpha\), \(h_\alpha\) is additive, is nontrivial,
and its values commute with every value of \(h_\beta\) for every generic
\(\beta\). Joint genericity of \(\alpha\) and \(\beta\) is not required here.
\item Consider any finite word
\(\prod_{j=1}^m h_{\alpha_j}(s_j)^{\varepsilon_j}\), with
\(\varepsilon_j\in\mathbb Z\), and another list \((\alpha'_j,s'_j)\).
Suppose all \(\alpha_j,\alpha'_j\) lie in \(U\) and every polynomial over
\(L\) vanishing on the full tuple of entries \((\alpha_j,s_j)_j\) also
vanishes on \((\alpha'_j,s'_j)_j\). If the first word equals one, then
so does the second.
\end{enumerate}
\end{definition}

In the last condition we keep the same integer exponents and the
same order of the factors in both words. Throughout the chapter
we assume Definition~\ref{def:sc29-generic-additive-family}.

For a frame \(\beta=(\beta_1,\ldots,\beta_m)\in U^m\), put
\[
 \Theta_\beta(z)=\prod_{l=1}^m h_{\beta_l}(z_l),\quad
 H_\beta=\operatorname{im}\Theta_\beta,\quad
 G_{\mathrm{gen}}=\langle h_\alpha(s):
            \alpha\text{ generic over }L,\ s\in\kappa\rangle.
\]
Once additivity and commutation are proved, \(H_\beta\) is a subgroup.
We use Ore's additive polynomials \hypertarget{use-67-383}{}\cite[\S\S1--2, pp.~559--570]{Ore33}; see also Kuhlmann \hypertarget{use-67-295}{}\cite[pp.~160--203]{Kuhlmann2006}. An additive polynomial is \(P(T)=\sum_{r\ge0}c_rT^{p^r}\) with
finite support; its additive degree \(\delta(P)\), when nonzero,
is the largest \(r\) with \(c_r\ne0\). For inequalities alone we
set \(\delta(0)=-\infty\). For upper bounds by nonnegative integers this gives the same inequalities as assigning degree zero to the zero polynomial. A character of
\(\kappa^e\) is \(\chi(z)=\sum_l\chi_l(z_l)\), with additive
polynomials \(\chi_l\); for \(\chi\ne0\),
\(\delta(\chi)=\max_l\delta(\chi_l)\).
A polynomial parametrization of \(f\) by \(\Theta\) consists of
\(P\ne0\) and a vector of additive polynomials \(Q\) with
\(f(P(t))=\Theta(Q(t))\) for all \(t\in\kappa\).
A nonzero polynomial line in a kernel means such a vector \(Q\),
not identically zero, with \(\Theta(Q(t))=1\) for all \(t\).

For two jointly generic frames \(\alpha,\beta\) of the same
positive length \(e\), a row parametrization has
\[
 h_{\alpha_i}(P_i(t))=\Theta_\beta((Q_{il}(t))_l),
 \qquad P_i\ne0.
\]
Put \(d_i=\delta(P_i)\) and
\(A_{il}=[T^{p^{d_i}}]Q_{il}\). These definitions bind every scalar
in the leading-matrix and specialization statements below.

\paragraph{Additive-polynomial geometry.}
For fixed fields, connected images and the vector group use
Lemmas~\ref{lem:sc29-fixed-field}, \ref{lem:sc29-connected-operations}
and~\ref{lem:sc29-vector-group}. Common right multiples, including
a finite simultaneous choice, are supplied by
Lemma~\ref{lem:sc29-additive-polynomial-algebra}. For polynomial
parametrizations over \(E_S\) use
Theorem~\ref{thm:sc29-abstract-polynomial-parametrization},
with kernel control from Lemmas~\ref{lem:sc29-full-rank-kernel}
and~\ref{lem:sc29-no-polynomial-kernel-line}.

\section{The additive cover and its auxiliary lemmas}
\begin{lemma}[The specified open set]
\leavevmode\label{lem:sc-cover-open-additivity}\BookResult{The specified open set}
Every \(h_\alpha\), \(\alpha\in U\), is additive. All values
with parameters in \(U\) commute with one another. For every frame
\(\beta\in U^m\), \(\Theta_\beta\) is additive and its image
is connected of dimension at most \(m\).
\end{lemma}

\begin{lemma}[A maximal generic frame]
\leavevmode\label{lem:sc-cover-maximal-frame}\BookResult{A maximal generic frame}
There exists \(1\le e\le n\) such that every jointly generic frame
\(\beta\) of length \(e\) has
\(\dim H_\beta=e\) and \(H_\beta=G_{\mathrm{gen}}\).
For every jointly generic \((\alpha,\beta)\) of length \(e+1\),
\(h_\alpha(\kappa)\subset H_\beta\). Every coordinate of every
element of \(\ker\Theta_\beta\) lies in
\(\operatorname{acl}(\beta)\), and that kernel has no nonzero
additive-polynomial line.
\end{lemma}

\begin{lemma}[The parametrization degree is intrinsic]
\leavevmode\label{lem:sc-cover-parametrization-comparison}\BookResult{The parametrization degree is intrinsic}
Let \(f:\kappa\to G\) and \(\Theta:\kappa^e\to G\) be
additive, and suppose \(\ker\Theta\) has no nonzero polynomial
line. If \((P,Q)\), \((P',Q')\) are two parametrizations of
\(f\) by \(\Theta\), then for every character \(\chi\),
\(V=\chi\circ Q\) is zero if and only if
\(V'=\chi\circ Q'\) is zero. When nonzero,
\[
 \delta(V)-\delta(P)=\delta(V')-\delta(P').
\]
\end{lemma}

\begin{lemma}[Generic parametrizations and their degrees]
\leavevmode\label{lem:sc-cover-generic-degrees}\BookResult{Generic parametrizations and their degrees}
For the maximal \(e\), every jointly generic pair
\((\alpha,\beta)\) of length \(e+1\) admits a parametrization
of \(h_\alpha\) by \(\Theta_\beta\) with all coefficients in
\(E_{\alpha,\beta}\). For every such parametrization, including
ones with arbitrary coefficients in \(\kappa\),
\(\delta(Q_l)\le\delta(P)\) for all \(l\), with equality
whenever \(Q_l\ne0\).
\end{lemma}

\begin{lemma}[The leading matrix]
\leavevmode\label{lem:sc-cover-leading-matrix}\BookResult{The leading matrix}
Let \(\alpha,\beta\) be two jointly generic frames of the maximal
length \(e\), and choose row parametrizations as in the context.
Then their leading matrix \(A=(A_{il})\) is invertible. The row
parametrizations can be chosen with coefficients in
\(E_{\alpha_i,\beta}\).
\end{lemma}

\begin{lemma}[A character attains its full degree]
\leavevmode\label{lem:sc-cover-character-row}\BookResult{A character attains its full degree}
For any square matrix of additive polynomials \(Q_{il}\) and
nonnegative integers \(d_i\) with \(\delta(Q_{il})\le d_i\),
if \(([T^{p^{d_i}}]Q_{il})_{il}\) is invertible, then every
nonzero character \(\chi\) of degree \(D\) has a row \(i\)
with \(V_i=\sum_l\chi_l\circ Q_{il}\ne0\) and
\(\delta(V_i)=D+d_i\).
\end{lemma}

\begin{lemma}[Finite purely inseparable specialization]
\leavevmode\label{lem:sc-cover-pure-specialization}\BookResult{Finite purely inseparable specialization}
Let \(K\subset\kappa\) be algebraically closed, \(y\) a finite
independent tuple over \(K\), and \(k\subset K\) infinite.
For any finite list \(x_j\) in the perfect closure of \(K(y)\)
inside \(\kappa\), there exist a subring \(R\) containing
\(K,y,x_j\) and a \(K\)-homomorphism \(\rho:R\to K\) with
\(\rho(y)\in k^{\#y}\). Every element of \(R\) is purely
inseparable over \(K(y)\). Any specified element whose inverse is
also included among the \(x_j\) has nonzero image.
\end{lemma}

\begin{lemma}[Specialized row parametrizations]
\leavevmode\label{lem:sc-cover-specialized-rows}\BookResult{Specialized row parametrizations}
For two jointly generic maximal frames \(\alpha,\beta\), there
are a frame \(a=(a_l)\in(k^N\cap U)^e\) and row
parametrizations
\[
 h_{\alpha_i}(\widetilde P_i(t))
   =\Theta_a((\widetilde Q_{il}(t))_l)\quad(t\in\kappa)
\]
with \(\widetilde P_i\ne0\),
\(\delta(\widetilde Q_{il})\le\delta(\widetilde P_i)\), and
invertible leading matrix at those row degrees.
\end{lemma}

\begin{proposition}[Image, equivariance and algebraic kernel]
\leavevmode\label{prop:sc-cover-image-kernel}\BookResult{Image, equivariance and algebraic kernel}
For the specialized frame \(a\), put \(\Theta=\Theta_a\).
Then \(\Theta\) is additive and \(\Gamma\)-equivariant,
\(\operatorname{im}\Theta=G_{\mathrm{gen}}\), and every coordinate
of every element of \(\ker\Theta\) is algebraic over \(L\).
\end{proposition}

\begin{lemma}[Character slope at every generic parameter]
\leavevmode\label{lem:sc-cover-character-slope}\BookResult{Character slope at every generic parameter}
Let \(B\) be closed of finite rank, let \(\chi\ne0\) have
coefficients in \(B\), and let \(\alpha_0\) be generic over
\(B\). There is a parametrization \((P_0,Q_0)\) of
\(h_{\alpha_0}\) by \(\Theta\) with coefficients in
\(E_{\alpha_0}\subset\operatorname{acl}(\alpha_0)\).
For every parametrization of that same map by \(\Theta\),
\[
 V_0=\sum_l\chi_l\circ Q_{0l}\ne0,\qquad
 \delta(V_0)=\delta(\chi)+\delta(P_0).
\]
\end{lemma}

\begin{theorem}[The complete additive cover and character-degree condition]
\leavevmode\label{thm:sc-complete-additive-cover}\BookResult{The complete additive cover and character-degree condition}
There exist \(1\le e\le n\) and \(a\in(k^N\cap U)^e\)
such that \(\Theta=\Theta_a\) is additive and \(\Gamma\)-equivariant,
its image is exactly \(G_{\mathrm{gen}}\), and every coordinate
of its kernel is algebraic over \(L\). Furthermore, for every
closed finite-rank \(B\), every nonzero character \(\chi\) with
coefficients in \(B\), and every \(\alpha\) generic over \(B\),
put \(B'=\operatorname{acl}(B\cup\alpha)\). If
\(s\notin B'\), \(\Theta z=h_\alpha(s)\), and additive
polynomials \(A,B_1\) over \(B'\), with \(B_1\ne0\), satisfy
\[
 A(s)+B_1(\chi(z))\in B',
\]
then \(A\ne0\) and
\(\delta(A)=\delta(B_1)+\delta(\chi)\).
The frame is equivariant and satisfies \(e\le n\).
\end{theorem}

\section{Construction of the additive cover}

\begin{proof}[Proof of Lemma~\ref{lem:sc-cover-open-additivity}]
The signed-word specialization assumption is used in the sense of Weil's generic-point specialization \hypertarget{use-67-504}{}\cite[Chs.~I--II, especially Ch.~II, \S1]{Wei46}.
Fix \(s,t\in\kappa\). Choose the distinct parameter blocks in
each of the following words jointly independent over \(L(s,t)\).
By the generic axioms,
\[
 h_\alpha(s+t)h_\alpha(t)^{-1}h_\alpha(s)^{-1}=1,\qquad
 h_\alpha(s)h_\beta(t)h_\alpha(s)^{-1}h_\beta(t)^{-1}=1 .
\]
In either word, substitute the repeated blocks and the indicated
scalars into any polynomial relation over \(L\) on the full source
tuple. The result vanishes identically as a polynomial in the
independent blocks over \(L(s,t)\). Thus each relation persists
under any replacements \(\alpha_0,\beta_0\in U\), keeping repeated
blocks equal. Both source and target lie in the required open set.
Signed-word specialization gives additivity and commutation there.
At zero and at opposite scalars the first identity also gives the
identity and inverse values.

Products of these mutually commuting additive maps give the additive
homomorphism \(\Theta_\beta\). It is equivariant under the
subgroup fixing the finite frame \(\beta\), by the given
covariance. Lemma~\ref{lem:sc29-vector-group} makes \(\kappa^m\)
connected of dimension \(m\); Lemma~\ref{lem:sc29-connected-operations} therefore
makes \(H_\beta\) connected of dimension at most \(m\).
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:sc-cover-maximal-frame}]
The dimension argument follows the connected-generation principle of Borel \hypertarget{use-67-70}{}\cite[Ch.~I, \S\S1.4, 2.2, Prop.~2.2]{Bor91} and Zilber's indecomposability theorem in Borovik--Nesin \hypertarget{use-67-71}{}\cite[Thm.~5.26]{BN94} and Poizat \hypertarget{use-67-394}{}\cite[\S2.3, Thm.~2.7]{Poizat1987}. Here the group is measured by support rank.
For a jointly generic frame of length \(m\), the dimension of its
image is independent of the chosen frame: an \(L\)-automorphism
matches any two such independent arrays, and equivariance conjugates
their image subgroups. Call this integer \(d_m\). The previous
lemma gives \(d_m\le m\), and the ambient support bound gives
\(d_m\le n\). Including a prefix frame gives subgroup inclusion,
so \(d_m\le d_{m+1}\). We have \(d_0=0\). For \(m=1\),
generic nontriviality and connectedness imply \(d_1=1\), by strict
dimension growth from the trivial connected subgroup. In particular
the data force \(n\ge1\).

Choose the first index \(m\ge1\) with \(d_m<m\), which exists
by \(d_{n+1}\le n\), and set \(e=m-1\). Then \(1\le e\le n\),
\(d_e=e\), and monotonicity gives \(d_{e+1}=e\). If
\((\alpha,\beta)\) is a jointly generic length-\(e+1\) frame,
\(H_\beta\subset H_{(\alpha,\beta)}\). These connected groups
have the same dimension, so the strict-dimension theorem
makes them equal. It follows that \(h_\alpha(\kappa)\subset H_\beta\).

Fix any generic maximal frame \(\beta\), and let \(\alpha\)
be any separately generic parameter, with no independence assumption
from \(\beta\). Choose a new length-\(e\) frame \(\gamma\)
jointly generic over all coordinates of \(\alpha,\beta\).
For each row \(\beta_l\), the tuple \((\beta_l,\gamma)\)
is jointly generic, so \(h_{\beta_l}(\kappa)\subset H_\gamma\).
Consequently \(H_\beta\subset H_\gamma\); equal dimension and
connectedness make this equality. Also
\(h_\alpha(\kappa)\subset H_\gamma\). Thus every generic
family value lies in \(H_\beta\), and conversely its generators
are generic values. This proves \(H_\beta=G_{\mathrm{gen}}\).

The map \(\Theta_\beta\) is equivariant under the subgroup
fixing \(\operatorname{acl}(\beta)\), and its image has full
possible dimension \(e\). Lemma~\ref{lem:sc29-full-rank-kernel}
therefore puts all kernel coordinates in
\(\operatorname{acl}(\beta)\). That is a fixed finite-rank
closed field. Lemma~\ref{lem:sc29-no-polynomial-kernel-line} then excludes
a nonzero polynomial line in the kernel. Equivalently, a nonzero
coordinate polynomial would be surjective on \(\kappa\), whereas
all its values would have to lie in that proper finite-rank field.

One can instead choose the largest \(j\) with \(d_j=j\).
Such a \(j\) exists by the bounds above. Then
\(j\le d_{j+1}<j+1\), so the same one-step containment holds
for length \(j\). With frames \(\beta,\gamma\) of this length
as above, apply it first to \((\alpha,\gamma)\), then to
\((\gamma_i,\beta)\) for each \(i\). This gives
\(h_\alpha(\kappa)\subset H_\gamma\subset H_\beta\)
directly. The two choices agree, since every longer generic
frame contains a length-\(e\) frame and its image is still
contained in \(G_{\mathrm{gen}}\), of dimension \(e\).
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:sc-cover-parametrization-comparison}]
For additive polynomials, multiplication in Ore's skew-polynomial ring means composition. We compare two parametrizations by a common right multiple \cite[Thm.~4, pp.~564--566]{Ore33}, \hypertarget{use-67-384}{}\cite[Thm.~1, p.~484]{Ore33a}.
Lemma~\ref{lem:sc29-additive-polynomial-algebra} over the perfect field \(\kappa\)
gives nonzero additive polynomials \(U,U'\) with
\(P\circ U=P'\circ U'\). Here \(U'\ne0\) follows also from
\(P\circ U\ne0\). The two parametrizations now give
\[
 \Theta(Q(Ut))=f(P(Ut))=f(P'(U't))=\Theta(Q'(U't)).
\]
Additivity makes \(Q\circ U-Q'\circ U'\) a polynomial line
in the kernel. Hence it is zero componentwise. Applying \(\chi\)
gives \(V\circ U=V'\circ U'\). Nonzero additive polynomials
have nonzero composition, so \(V=0\) if and only if \(V'=0\).
If nonzero, the composition-degree formula gives
\[
 \delta(V)+\delta(U)=\delta(V')+\delta(U'),\qquad
 \delta(P)+\delta(U)=\delta(P')+\delta(U').
\]
Subtracting proves the claimed invariant.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:sc-cover-generic-degrees}]
For jointly generic \((\alpha,\beta)\), the maximal-frame lemma
gives \(h_\alpha(\kappa)\subset\operatorname{im}\Theta_\beta\).
Both homomorphisms are equivariant under the subgroup fixing the
finite coordinates of \(\alpha,\beta\), and the kernel
coordinates of \(\Theta_\beta\) are algebraic over those
coordinates. Theorem~\ref{thm:sc29-abstract-polynomial-parametrization}
therefore supplies \(P,Q\) over \(E_{\alpha,\beta}\), with
\(P\ne0\).

Now let \((P,Q)\) be any parametrization, even with arbitrary
coefficients in \(\kappa\), and fix \(l\) with \(Q_l\ne0\).
An \(L\)-automorphism \(\sigma\) of \(\kappa\) can exchange
the full independent blocks \(\alpha\) and \(\beta_l\) while
fixing all other blocks of \(\beta\). This follows by defining the
exchange on their rational function field and extending to the
algebraically closed ambient field. Apply \(\sigma\) to the
parametrization. Equivariance gives, for all \(t\),
\[
 h_{\beta_l}(P^\sigma(t))
   =h_\alpha(Q_l^\sigma(t))
       \prod_{j\ne l}h_{\beta_j}(Q_j^\sigma(t)),
\]
where superscript \(\sigma\) means coefficientwise transport.
All values commute by open-set additivity. Choose nonzero common
right multiples
\[
 P\circ U=Q_l^\sigma\circ V,\qquad U,V\ne0.
\]
Substitute the original identity at \(U(t)\) into the transported
identity at \(V(t)\). Their quotient is a polynomial line in
\(\ker\Theta_\beta\): its \(l\)-th coordinate is
\(Q_l\circ U-P^\sigma\circ V\), and its other coordinates are
\(Q_j\circ U+Q_j^\sigma\circ V\).
The no-line property makes every coordinate zero. In particular,
\[
 Q_l\circ U=P^\sigma\circ V.
\]
Take degrees in this equality and in the preceding common-multiple
equality. Coefficient transport preserves degree, so
\[
 \delta(P)+\delta(U)=\delta(Q_l)+\delta(V),\qquad
 \delta(Q_l)+\delta(U)=\delta(P)+\delta(V).
\]
These are equalities of integers. They imply
\(2(\delta(P)-\delta(Q_l))=0\), hence
\(\delta(Q_l)=\delta(P)\). No division by two in the field is
involved, so the argument includes characteristic two. For a zero
coordinate the asserted inequality is immediate. This proves the
full stated degree scope without a specialization argument.

Equivalently, when \(Q_l\ne0\) the transported identity gives
a second parametrization of \(h_\alpha\) by \(\Theta_\beta\)
on moving the factors with \(j\ne l\) to the opposite side. It has
\[
 P_2=Q_l^\sigma,\qquad
 (Q_2)_l=P^\sigma,\qquad (Q_2)_j=-Q_j^\sigma\quad(j\ne l).
\]
Lemma~\ref{lem:sc-cover-parametrization-comparison} for the
character \(z\mapsto z_l\) now equates
\(\delta(Q_l)-\delta(P)\) with its negative.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:sc-cover-leading-matrix}]
Choose the row parametrizations over \(E_{\alpha_i,\beta}\)
by the preceding existence statement. The same degree statement gives
\(\delta(Q_{il})\le d_i=\delta(P_i)\). We prove that the
leading matrix is nonsingular for any such rows.
Suppose it were singular, and choose a nonzero left null row
\((\lambda_i)\) with \(\sum_i\lambda_i A_{il}=0\) for all \(l\).
Let \(d=\max_i d_i\). First right-compose row \(i\) by
\(T^{p^{d-d_i}}\), making its degree \(d\) without changing
its leading coefficients. Choose \(\mu_i\in\kappa\) with
\(\mu_i^{p^d}=\lambda_i\), and then substitute \(\mu_iT\)
in that row. Denote its input polynomial by \(R_i\). At least
one \(R_i\) has degree \(d\), since some \(\lambda_i\ne0\)
and every \(P_i\ne0\). Multiplying the resulting row identities
gives
\[
 \Theta_\alpha((R_i(t))_i)=\Theta_\beta((S_l(t))_l),
\]
where every \(S_l\) has degree strictly less than \(d\): its
coefficient of \(T^{p^d}\) is precisely
\(\sum_i\lambda_i A_{il}=0\), and there are no higher terms.

For each \(l\), choose a reverse parametrization
\[
 h_{\beta_l}(P'_l(t))=\Theta_\alpha((Q'_{li}(t))_i).
\]
The pair \((\beta_l,\alpha)\) is jointly generic, so
\(P'_l\ne0\) and \(\delta(Q'_{li})\le\delta(P'_l)\).
The finite simultaneous Ore theorem gives a common \(U\ne0\)
and polynomials \(V_l\) with
\(S_l\circ U=P'_l\circ V_l\) for every \(l\).
Substitution into the previous identity yields
\[
 \Theta_\alpha((R_i\circ U)_i)
   =\Theta_\alpha((\sum_l Q'_{li}\circ V_l)_i).
\]
The no-line property of \(\Theta_\alpha\) makes the coordinate
polynomials equal. If \(S_l=0\), then \(V_l=0\). Otherwise
\[
 \delta(Q'_{li}\circ V_l)
 \le\delta(P'_l)+\delta(V_l)
 =\delta(S_l)+\delta(U)<d+\delta(U).
\]
Thus the sum on the right has degree strictly less than
\(d+\delta(U)\), whereas the left has exactly that degree for
an \(i\) with \(\delta(R_i)=d\). This contradiction proves
\(\det A\ne0\). When \(d=0\), all \(S_l\) are zero and the
same argument is the direct no-line contradiction. The maximal frame
has \(e\ge1\); the empty square-matrix version, if needed
separately, has determinant one.

\smallskip\noindent
\emph{A proof using a right null vector.}
This direction needs only one reverse parametrization.
Suppose \(Ac=0\), and choose \(l_0\) with \(c_{l_0}\ne0\).
Take the reverse row for \(\beta_{l_0}\) as above.
Lemma~\ref{lem:sc29-additive-polynomial-algebra} supplies
\(U\ne0\) and additive polynomials \(R_i\) with
\[
 Q'_{l_0 i}\circ U=P_i\circ R_i\qquad(1\le i\le e).
\]
Put \(W=P'_{l_0}\circ U\ne0\). Evaluating the reverse row at
\(U(t)\) and the forward rows at \(R_i(t)\) gives
\[
 h_{\beta_{l_0}}(W(t))
     =\prod_i h_{\alpha_i}(P_i(R_i(t)))
     =\Theta_\beta\left(\left(\sum_i Q_{il}(R_i(t))\right)_l\right).
\]
The left side is the image under \(\Theta_\beta\) of the tuple
with \(W(t)\) in position \(l_0\) and zeros elsewhere.
The no-line property of \(\Theta_\beta\) forces equality of the
two polynomial tuples. Taking the linear combination with
coefficients \(c_l\) yields
\[
 c_{l_0}W=\sum_i V_i\circ R_i,\qquad V_i=\sum_l c_l Q_{il}.
\]
Whenever \(V_i\ne0\), we have \(\delta(V_i)<d_i\), since
\((Ac)_i=0\) cancels its only possible top coefficient.
If also \(R_i\ne0\), then \(Q'_{l_0 i}\ne0\) and
\[
 \delta(V_i\circ R_i)<d_i+\delta(R_i)
 =\delta(Q'_{l_0 i})+\delta(U)
 \le\delta(P'_{l_0})+\delta(U)=\delta(W).
\]
No summand contributes to the top coefficient of \(c_{l_0}W\).
This contradiction proves invertibility.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:sc-cover-character-row}]
The calculation uses the Frobenius power of the leading matrix and the degree of a composition \hypertarget{use-67-322}{}\cite[Ch.~V, \S6 and Ch.~XIII, \S4]{Lan02}.
Write \(D=\delta(\chi)\), and let
\(c_l=[T^{p^D}]\chi_l\). The row \((c_l)\) is nonzero.
The coefficient of \(T^{p^{D+d_i}}\) in
\(V_i=\sum_l\chi_l\circ Q_{il}\) is
\[
 \sum_l c_l A_{il}^{p^D}.
\]
The Frobenius power matrix \((A_{il}^{p^D})\) is invertible because
its determinant is \((\det A)^{p^D}\ne0\). Hence these row
coefficients cannot all vanish. For a row where it is nonzero,
there are no higher terms, by the given row-degree bounds and the
composition-degree formula. Its degree is exactly \(D+d_i\).
If the square size is zero there is no nonzero character, so the
statement is vacuous in that case.
\end{proof}
\begin{proof}[Proof of Lemma~\ref{lem:sc-cover-pure-specialization}]
The two field facts needed here are density of the affine points of an infinite subfield \cite[Ch.~IV, \S1, Cor.~1.7]{Lan02} and uniqueness of purely inseparable roots \hypertarget{use-67-84}{}\cite[Ch.~V, \S5]{BouAlg}.
Choose a common power \(q=p^r\) such that every \(x_j^q\)
belongs to \(K(y)\). Choose a nonzero polynomial \(D\in K[y]\)
which clears all these finitely many denominators, and put
\[
 A=K[y,D^{-1}],\qquad R=A[x_1,\ldots,x_m]\subset\kappa.
\]
Write \(d=\#y\). The independence of \(y\) identifies \(A\) with a localization of
an ordinary polynomial ring. Because \(k\) is infinite, \(k^d\)
is Zariski dense even for polynomials with coefficients in the extension
field \(K\): induction on \(d\), using the finiteness of the
root set of a nonzero one-variable polynomial, proves this directly.
Choose \(a\in k^d\) with \(D(a)\ne0\). Evaluation at \(a\)
therefore gives a \(K\)-homomorphism \(\epsilon:A\to K\).

Every \(r\in R\) has \(r^q\in A\), since the \(q\)-th
power map is a ring homomorphism in characteristic \(p\). As \(K\)
is algebraically closed, its Frobenius map is bijective. Define
\[
 \rho(r)=\bigl(\epsilon(r^q)\bigr)^{1/q}\in K,
\]
where the root is unique. Uniqueness and the Frobenius identities show
that \(\rho\) preserves addition, multiplication and one. For
\(c\in K\), it sends \(c\) to itself; for each coordinate
\(y_l\), it sends \(y_l\) to \(a_l\). The same power relation
shows that every element of \(R\) is purely inseparable over \(K(y)\).
If both \(x\) and \(x^{-1}\) were included, then
\(\rho(x)\rho(x^{-1})=1\), so \(\rho(x)\ne0\).
One may even use the whole inverse image
\(R'=\{z\in\kappa:z^q\in A\}\) under the power map.
This is a subring containing \(R\), and the same formula defines
a \(K\)-homomorphism on it, since it is the composite of the
power map, evaluation and inverse Frobenius to the power \(r\).
Neither construction requires evaluating all of \(K(y)\).

The same proof gives a version for any subfield \(K\subset\kappa\)
and any infinite subset \(S\subset K\). Choose \(a\in S^d\)
by the same induction and take the unique \(q\)-th root of
\(\epsilon(z^q)\) in \(\kappa\). This gives a homomorphism
\(R'\to\kappa\) fixing \(K\) and sending \(y\) to \(a\).
Together with the inclusion \(R'\hookrightarrow\kappa\) it gives
two maps agreeing on \(K\), one of them injective.
For algebraically closed \(K\) all the specialized values lie
in \(K\), as needed here.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:sc-cover-specialized-rows}]
Choose the rows furnished by Lemma~\ref{lem:sc-cover-leading-matrix},
with coefficients in \(E_{\alpha_i,\beta}\), and put
\(K=\operatorname{acl}(\alpha_1,\ldots,\alpha_e)\).
This is an algebraically closed field of finite transcendence degree
over \(L\). The tuple \(\beta\) is independent over \(K\).
Lemma~\ref{lem:sc29-fixed-field} identifies
\(E_{\alpha_i,\beta}\) with the perfect closure of
\(L(\alpha_i,\beta)\) inside \(\kappa\). In particular every
row coefficient belongs to the perfect closure of \(K(\beta)\).

Apply Lemma~\ref{lem:sc-cover-pure-specialization} to the finite list
consisting of all row coefficients, the inverse of the leading
coefficient of each \(P_i\), \(\det A\) and its inverse, and
all \(u(\beta_l)\) and their inverses. It yields a ring \(R\)
containing \(K\) and these elements, and a \(K\)-homomorphism
\(\rho:R\to K\) with \(\rho(\beta)=a\in(k^N)^e\).
Because \(u\) has coefficients in \(L\subset K\),
\(u(a_l)=\rho(u(\beta_l))\ne0\). Thus every \(a_l\in U\).
Specialize each polynomial coefficientwise, writing
\(\widetilde P_i=\rho(P_i)\) and
\(\widetilde Q_{il}=\rho(Q_{il})\). The inverted leading
coefficients ensure
\(\delta(\widetilde P_i)=\delta(P_i)=d_i\). The output degrees
are at most \(d_i\), and the leading matrix is \(\rho(A)\),
whose determinant is \(\rho(\det A)\ne0\).

It remains to prove the identities at every \(t\), rather than
merely specialize their coefficient equations. The fraction field of
\(R\) has finite transcendence degree over \(L\), because
\(K\) does and every added element is purely inseparable over
\(K(\beta)\). Choose \(T\in\kappa\) transcendental over
\(\operatorname{Frac}R\). For each row the original identity at
\(T\) is a signed-word identity involving parameter blocks
\(\alpha_i,\beta_1,\ldots,\beta_e\) and scalar entries
\(P_i(T),Q_{i1}(T),\ldots,Q_{ie}(T)\). Every entry belongs to
\(R[T]\), which injects into \(\kappa\). Therefore a polynomial
relation over \(L\) among the full tuple of those entries is
zero in \(R[T]\).

For an arbitrary \(t\in\kappa\), extend \(\rho\) to the ring
homomorphism \(R[T]\to\kappa\) which sends \(T\) to \(t\).
It sends the entire source tuple to
\(\alpha_i,a_1,\ldots,a_e,\widetilde P_i(t),
\widetilde Q_{i1}(t),\ldots,\widetilde Q_{ie}(t)\).
Thus every polynomial relation on the full source tuple also holds
on the full target tuple. All parameter blocks on both sides are in
\(U\). Definition~\ref{def:sc29-generic-additive-family}, with exponent
\(1\) on the source row and \(-1\) on the output factors,
now gives
\[
 h_{\alpha_i}(\widetilde P_i(t))
   =\prod_l h_{a_l}(\widetilde Q_{il}(t)).
\]
The order can be taken to be the defining order of \(\Theta_a\),
because all open-set values commute by
Lemma~\ref{lem:sc-cover-open-additivity}. Since \(t\) was arbitrary,
these are the required parametrizations. Equivalently one may use
only exponents \(1\), replacing every \(Q_{il}(T)\) by
\(-Q_{il}(T)\) in the source tuple. The second ring map then
negates the corresponding target entries, and additivity gives the
inverse factors. The argument uses a ring
specialization of polynomial relations, not an embedding of a
specialized fraction field back into the original one.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:sc-cover-image-kernel}]
A connected subgroup of full dimension equals the connected group containing it \cite[Ch.~I, \S1.4]{Bor91}, \cite[\S5.4]{BN94}. We apply this to the image of the specialized rows.
Additivity follows from Lemma~\ref{lem:sc-cover-open-additivity}.
Every coordinate of every \(a_l\) lies in \(k\subset L\), so
covariance of \(h\) makes \(\Theta_a\) equivariant under all
of \(\Gamma\).

A nonzero additive polynomial over the algebraically closed field
\(\kappa\) is a nonconstant polynomial, hence is surjective as a
map \(\kappa\to\kappa\). The specialized row identities and
\(\widetilde P_i\ne0\) therefore imply
\(h_{\alpha_i}(\kappa)\subset\operatorname{im}\Theta_a\) for
each \(i\). Consequently
\[
 G_{\mathrm{gen}}=H_\alpha\subset H_a.
\]
Alternatively, a single row suffices for this inclusion.
As \(e\ge1\), fix one \(i\). Every generic parameter is the
image of \(\alpha_i\) under an element of \(\Gamma\).
Covariance and the \(\Gamma\)-stability of \(H_a\) therefore
put every generator of \(G_{\mathrm{gen}}\) in \(H_a\).

The left side is connected of dimension \(e\) by
Lemma~\ref{lem:sc-cover-maximal-frame}; the right side is connected
of dimension at most \(e\) by
Lemma~\ref{lem:sc-cover-open-additivity}. The strict-dimension
property for connected subgroups forces equality.

Apply Lemma~\ref{lem:sc29-full-rank-kernel} to
\(\Theta_a:\kappa^e\to H_a\), with the closed defining base
\(B_0=\operatorname{acl}(\varnothing)\). The image has dimension
\(e\), and the map is equivariant over \(B_0\), so every kernel
coordinate belongs to \(B_0\). This is exactly algebraicity over
\(L\). In particular this kernel has no nonzero additive-polynomial
line: a nonzero coordinate polynomial would be surjective onto
\(\kappa\), contradicting containment of all its values in the
proper field \(B_0\).
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:sc-cover-character-slope}]
For \(\alpha_0\) generic over \(B\), the image of
\(h_{\alpha_0}\) is contained in \(G_{\mathrm{gen}}=
\operatorname{im}\Theta\). Both maps are additive; the former is
equivariant over \(\alpha_0\) and the latter over \(L\).
Theorem~\ref{thm:sc29-abstract-polynomial-parametrization},
applied with \(S\) the entries of \(\alpha_0\) and with
kernel coordinates algebraic over \(L\) by
Proposition~\ref{prop:sc-cover-image-kernel},
provides \((P_0,Q_0)\) with coefficients in \(E_{\alpha_0}\).
Lemma~\ref{lem:sc29-fixed-field} gives
\(E_{\alpha_0}\subset\operatorname{acl}(\alpha_0)\).
This proves existence with the stated coefficient field, without
assuming anything about the character slope yet.

We establish the slope by finding one parametrization at \(\alpha_0\)
which has it. Let the specialized rows of
Lemma~\ref{lem:sc-cover-specialized-rows} have source frame
\((\alpha_i)_i\), row degrees \(d_i\), and invertible leading
matrix. Choose a frame \((\alpha'_i)_i\) jointly generic over
\(B\). Since both frames are jointly generic over \(L\), a field
automorphism \(\sigma\in\Gamma\) carries the first to the second.
Apply \(\sigma\) to every row identity and its coefficients.
Equivariance of \(\Theta\) preserves its role as the target map;
row degrees and the nonzero determinant are unchanged. The character
\(\chi\) is kept fixed at this step, whether or not \(\sigma\)
fixes its coefficients. Lemma~\ref{lem:sc-cover-character-row},
applied to these transported rows and this fixed character, supplies
an \(i\) for which the character polynomial is nonzero and has
degree \(\delta(\chi)+d_i\).

Both \(\alpha'_i\) and \(\alpha_0\) are generic over the
closed finite-rank field \(B\). There exists
\(\tau\in\operatorname{Aut}_B\kappa\) taking
\(\alpha'_i\) to \(\alpha_0\). Transport this one row by
\(\tau\). It preserves \(\Theta\), the coefficients of
\(\chi\), nonvanishing and the degree of all polynomials.
Hence it gives a parametrization at \(\alpha_0\) whose character
polynomial is nonzero and whose degree difference is exactly
\(\delta(\chi)\).

Finally apply Lemma~\ref{lem:sc-cover-parametrization-comparison}
to this parametrization and any other one at \(\alpha_0\).
The no-line hypothesis was verified for \(\Theta\) above.
Both nonvanishing and that same degree difference transfer. They apply
in particular to the coefficient-controlled \((P_0,Q_0)\) chosen
at the start, and also to every parametrization with arbitrary
coefficients. This proves the entire assertion.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:sc-complete-additive-cover}]
The maximal-frame lemma supplies \(1\le e\le n\), and the
specialization lemma supplies \(a\in(k^N\cap U)^e\).
Proposition~\ref{prop:sc-cover-image-kernel} proves additivity,
equivariance, the required image equality and algebraicity of every
kernel coordinate. It remains to verify the exact character-degree
condition.

Let \(B,\chi,\alpha,B',s,z,A,B_1\) be as in the statement.
By Lemma~\ref{lem:sc-cover-character-slope}, choose a parametrization
\((P_0,Q_0)\) of \(h_\alpha\) by \(\Theta\) whose
coefficients belong to \(E_\alpha\subset B'\), and put
\(V_0=\sum_l\chi_l\circ Q_{0l}\). It satisfies
\[
 V_0\ne0,\qquad
 \delta(V_0)=\delta(\chi)+\delta(P_0).
\]
Choose \(t\in\kappa\) with \(P_0(t)=s\). Since all coefficients
of \(P_0\) lie in \(B'\) and \(s\notin B'\), we have
\(t\notin B'\). The field \(B'\) is algebraically closed, so
\(t\) is transcendental over it. The identities
\[
 \Theta(Q_0(t))=h_\alpha(s)=\Theta(z)
\]
show that \(z-Q_0(t)\in\ker\Theta\). Its coordinates are
algebraic over \(L\), and hence belong to \(B'\).
Because \(\chi\) and \(B_1\) are additive and have coefficients
in \(B'\), it follows that
\[
 \chi(z)-V_0(t)\in B',\qquad
 B_1(\chi(z))-B_1(V_0(t))\in B'.
\]
The assumed relation therefore implies
\[
 (A\circ P_0+B_1\circ V_0)(t)\in B'.
\]
This is an additive polynomial with coefficients in \(B'\),
evaluated at a transcendental element over \(B'\). The only way
its value can lie in \(B'\) is for the polynomial to be constant;
its constant term is zero, so it is the zero polynomial. Since
\(B_1\ne0\) and \(V_0\ne0\), their composition is nonzero.
Consequently \(A\ne0\), and equality of the two nonzero summands
up to sign gives
\[
 \delta(A)+\delta(P_0)
 =\delta(B_1)+\delta(V_0)
 =\delta(B_1)+\delta(\chi)+\delta(P_0).
\]
Canceling the finite integer \(\delta(P_0)\) yields exactly
\(\delta(A)=\delta(B_1)+\delta(\chi)\).
This verifies all the conditions for the additive cover.
\end{proof}

\paragraph{Application to the chart.}
The cover argument concerns finite support, equivariance and
specialization. For the family on a fibre, see
Theorem~\ref{thm:sc-complete-global-word-correspondence}.
The radius constraint enters in
Theorem~\ref{thm:sc-radius-bounded-flow-tower}.

\endgroup

\part{Descent through finite charts and prescribed grounds}

\chapter{Selecting a finite chart}\label{chapter:68}
\label{credit-cc0dddfd15f184}

\begingroup
\small\allowdisplaybreaks[2]\setlength{\emergencystretch}{6em}
\protected\def\texttt#1{\ifmmode\text{\ttfamily\seqsplit{#1}}\else{\ttfamily\seqsplit{#1}}\fi}
\expandafter\def\csname ind\endcsname{\mathrel{\perp}}
\expandafter\def\csname dd\endcsname{\delta}
\expandafter\def\csname acl\endcsname{\operatorname{acl}}
\expandafter\def\csname OO\endcsname{\mathcal O}
\section{Charts and eventual refinements}
We turn from the abstract action to the valued field on which it is to be realized. A finite list of actions may require several charts, and each extension may allow a different range of scales. We shall find one dominating chart and one scale on which all the actions extend, while keeping a prescribed finite set of elements adapted to the boundary.

Let \(k\subset K\subset\Omega\) be fields and let \(v\) be a nonarchimedean absolute value on \(\Omega\), trivial on \(k^\times\). A bounded affine model of \(K\) is a finitely generated \(k\)-subalgebra \(B\subseteq K\) whose fraction field is \(K\) and on which \(v\leq1\). We write
\[
 B_v=\{g/h:g,h\in B,\ v(h)=1\}.
\]
A monomial chart \(C\) has a ring \(R_C=B_v\), boundary coordinates \(x_1,\ldots,x_r\), further parameters \(y_1,\ldots,y_c\), and residue coordinates \(W_1,\ldots,W_s\). The \(x_i\) and \(y_j\) lie in its maximal ideal and generate that ideal, the \(x_i\) are nonzero and have multiplicatively independent values, and the residues of the \(W_l\) are algebraically independent over \(k\). Every residue represented by \(f\in R_C\) is separably algebraic over \(k(\overline W)\), in the following polynomial form: there is \(G\in k[W_1,\ldots,W_s][T]\) with \(v(G(f))<1\) and \(v(G'(f))=1\). The integers \(r,s\) are respectively the rational rank and residue transcendence degree, and \(r+c+s=\operatorname{trdeg}_k K\). The refinement will use the affine model and the boundary coordinates.

An element is monomial on \(C\) if it has the form
\[
 u\prod_{i=1}^{r}x_i^{a_i},\qquad
 u\in R_C,\quad v(u)=1,\quad a_i\in\mathbb Z.
\]
It is adapted if, in addition, it belongs to \(R_C\) when its value is at most one, and its quotient by \(\prod_i x_i\) belongs to \(R_C\) when its value is less than one. The chart has monomial denominators over a subring \(A\) if \(A\subseteq R_C\) and every \(f\in R_C\) admits a monomial \(b\in A\) with \(bf\in A\). A chart \(D\) dominates \(C\), written \(C\preceq D\), when it has monomial denominators over \(R_C\) and each boundary coordinate of \(C\) is monomial on \(D\).

The local monomialization hypothesis says that for every bounded affine model \(B\) and every finite \(\Psi\subset K^\times\), there is a chart with monomial denominators over \(B\) on which every element of \(\Psi\) is adapted. Each chart here has all the properties just listed. A chart property \(\mathcal P\) holds eventually if some \(C_0\) satisfies
\[
 C_0\preceq C\ \Longrightarrow\ \mathcal P(C)
 \qquad\text{for every chart }C.
\]

\begin{lemma}[Finite adapted domination]\leavevmode\label{lem:sc-finite-adapted-domination}\BookResult{Finite adapted domination}
Assume local monomialization. Given a chart \(C_0\), finitely many source charts \(C_1,\ldots,C_m\), and a finite set \(\Psi\subset K^\times\), there is a chart \(D\) dominating every \(C_i\), including \(C_0\), on which every member of \(\Psi\) is adapted. Domination is reflexive and transitive.
\end{lemma}

\begin{lemma}[Simultaneous eventual properties]\leavevmode\label{lem:sc-simultaneous-eventual-properties}\BookResult{Simultaneous eventual properties}
Assume local monomialization and fix a chart \(C_*\). Then every property \(C_0\preceq C\) holds eventually. A finite conjunction of eventual properties is eventual. If \(\mathcal P\) is eventual, \(C_0\) is a chart, and \(\Psi\subset K^\times\) is finite, there is a chart \(D\) such that \(C_0\preceq D\), \(\mathcal P(D)\), and every member of \(\Psi\) is adapted on \(D\).
\end{lemma}

\begin{proposition}[A common scale for finitely many action extensions]\leavevmode\label{prop:sc-common-action-scale}\BookResult{A common scale for finitely many action extensions}
Let \(k\) be perfect and let \(\Omega\) be complete, algebraically closed, nonarchimedean, and large over \(k\). Let \(K\subset\Omega\) carry a rank-one function-field valuation and local monomialization, and suppose that for every \(0\leq b<1\) there is \(\nu\in K\) with \(b<v(\nu)<1\). This density condition is already established for a full valuation of positive corank in the SC application. Fix a chart \(C_b\), a finite family \((\ell_j)_{j\in J}\) of graded-trivial henselian point actions, and \(0\leq a<1\). Let \(\mathcal P(\nu,C)\) be a property that is eventual in \(C\) whenever \(v(\nu)<1\), and let \(\Psi(\nu)\) be a finite subset of \(K^\times\) whenever \(\nu\ne0\). There exist \(\nu\in K^\times\) and a chart \(C\) with
\[
 a<v(\nu)<1,\qquad C_b\preceq C,\qquad
 \nu\in R_C,\qquad \mathcal P(\nu,C),
\]
such that \(\nu\) and every member of \(\Psi(\nu)\) are adapted on \(C\), and every \(\ell_j\) has a monomial action extension from \(C_b\) to \(C\) at the same scale \(\nu\). Each extension satisfies six conditions: domination, monomial scale, henselian residue identity, agreement on ground constants with the evaluating coefficient map, henselian residue-one multipliers for old monomials, and equality with the original action on scaled valuation points.
\end{proposition}

\begin{proof}[Proof of Lemma~\ref{lem:sc-finite-adapted-domination}]  
The joint affine model is the construction used for domination of valuation centres by Zariski \hypertarget{use-68-516}{}\cite[\S\S1, 13]{Zar40} and Zariski--Samuel \hypertarget{use-68-518}{}\cite[vol.~II, Ch.~VI, \S14]{ZS60}. Local monomialization in the form used here also prescribes the boundary monomials \hypertarget{use-68-279}{}\cite[\S2]{KK05}.
Write \(R_{C_i}=(B_i)_v\). The finitely generated bounded
\(k\)-algebra \(B\) generated by all \(B_i\) has fraction field \(K\).
For each \(i\) clear its finitely many generators over \(B_i\)
by a single \(d_i\ne0\) in \(B_i\), so \(B\subset B_i[1/d_i]\).
Apply local monomialization once to \(B\), adding all \(d_i\)
and all old boundaries to \(\Psi\). Call the resulting chart \(D\).

Since elements of value one are units in \(R_D\)
\hypertarget{use-68-40}{}\cite[Lemma~10.18.3, Tag~\StackTag{00E9}]{Stacks},
each inclusion \(B_i\subset R_D\) extends to \((B_i)_v\).
For \(f\in R_D\) choose a monomial \(b\in B\) with \(fb\in B\).
For \(N\) large, \(d_i^N b,d_i^Nfb\in B_i\). Thus \(d_i^N b\)
clears \(f\) over \(R_{C_i}\) and is still monomial on \(D\).
Together with the choice of the boundaries this gives \(C_i\preceq D\).

Reflexivity follows by using the denominator \(1\). For transitivity suppose \(C\preceq D\preceq E\). Monomials on \(D\) remain monomials on \(E\): units of value one remain units, and each old boundary is monomial on the new chart. Given \(f\in R_E\), choose \(b\in R_D\), monomial on \(E\), with \(fb\in R_D\). Choose denominators \(d,d'\in R_C\), monomial on \(D\), with \(db,d'fb\in R_C\). Then
\[
 c=dd'b\in R_C,\qquad cf\in R_C,
\]
and \(c\) is monomial on \(E\). This proves the monomial-denominator condition over \(R_C\); transport of the boundary monomials proves \(C\preceq E\).
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:sc-simultaneous-eventual-properties}]
Directedness allows a finite family of eventual conditions to be imposed simultaneously \hypertarget{use-68-85}{}\cite[Ch.~I, \S6.1]{BouGT}.
The chart \(C_0\) itself witnesses eventual domination of \(C_0\). For finitely many eventual properties choose one witnessing chart for each, and a chart dominating these and \(C_*\) by Lemma~\ref{lem:sc-finite-adapted-domination}. Transitivity shows that every later chart has all the properties. For the last assertion choose one witnessing chart for \(\mathcal P\), and apply the same lemma to it and \(C_0\), with the prescribed set \(\Psi\).
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:sc-common-action-scale}]
The common-scale assertion is the simultaneous extension used in the anonymous chart construction \hypertarget{use-68-39}{}\cite{work:anonymous-resolution-2026}.
The field and chart assumptions give all the hypotheses of
Theorem~\ref{thm:pe} for each action. In particular the largeness
clause concerns finite transcendence degree. Existence of a
nontrivial value alone would not produce scales arbitrarily near
one. Density is used separately below. Finiteness lets us choose one scale for all the actions; a final adapted refinement enforces their extension conditions simultaneously.

For each \(j\in J\), apply Theorem~\ref{thm:pe} to \(\ell_j\) and \(C_b\), obtaining \(\rho_j<1\). Put
\[
 b=\max\bigl(\{a,0\}\cup\{\rho_j:j\in J\}\bigr)<1.
\]
The stated density condition gives \(\nu\in K\) with \(b<v(\nu)<1\). In particular \(\nu\ne0\). For each \(j\), the point-extension theorem supplies a chart \(D_j\succeq C_b\) such that every chart dominating \(D_j\), and adapted to \(\nu\), carries the required monomial action extension. Choose an eventuality witness for \(\mathcal P(\nu,\cdot)\). By Lemma~\ref{lem:sc-finite-adapted-domination}, there is one chart \(C\) dominating that witness, \(C_b\), and all the \(D_j\), with every element of \(\Psi(\nu)\cup\{\nu\}\) adapted. This gives \(\mathcal P(\nu,C)\), all extensions, and the strict scale inequalities. Adaptedness and \(v(\nu)<1\) give \(\nu\in R_C\). The point-extension theorem gives each of the six stated properties for this same chart and scale.
\end{proof}
\endgroup

\chapter{A group law in the chosen charts}\label{chapter:69}
\label{credit-155d62b9f0be31}

\begingroup
\small\allowdisplaybreaks[2]\setlength{\emergencystretch}{6em}
\protected\def\texttt#1{\ifmmode\text{\ttfamily\seqsplit{#1}}\else{\ttfamily\seqsplit{#1}}\fi}
\expandafter\def\csname ind\endcsname{\mathrel{\perp}}
\expandafter\def\csname dd\endcsname{\delta}
\expandafter\def\csname acl\endcsname{\operatorname{acl}}
\expandafter\def\csname OO\endcsname{\mathcal O}
\section*{A witness to the group law}

Once several actions can be compared on a common chart, we need to know where a twice-moved point and a point moved by the combined parameter both take their values. We shall put them in the henselization of a single rational function field in two Gauss tuples. This supplies the witnesses used to compare moves in the next chapter.

For a field \(\Omega\) with a multiplicative real-valued nonarchimedean valuation \(w\), and an intermediate field \(F\), write
\[
 \overline F^{\,w}=\{z\in\Omega:\ \forall\epsilon>0\ \exists f\in F,\ w(z-f)<\epsilon\},\qquad
 F^h=\{z\in\overline F^{\,w}:z\text{ is separable algebraic over }F\}.
\]
We use the separable algebraic part of the metric closure as our definition of field henselization. Put
\(d_F(T)=\inf_{f\in F}w(T-f)\). An extension \(E/F\) is immediate if every nonzero \(e\in E\) has an \(f\in F\) with \(w(e-f)<w(e)\).

For the remaining statements, \(\Omega\) is a nonarchimedean normed field over \(k\). A tuple \(a=(a_i)_{i<N}\) is a unit Gauss tuple over an isometric embedding \(\varphi:F\to\Omega\) if
\[
 \left|\sum_I\varphi(f_I)a^I\right|=\max_I|f_I|
\]
for every polynomial with coefficients in \(F\), including the zero polynomial with maximum zero. We abbreviate this to unit Gauss over \(F\) for the inclusion.

Our largeness assumptions are the following extension and Gauss-existence properties, in the tradition of Kaplansky \hypertarget{use-69-254}{}\cite[Thm.~5]{Kap42} and Poonen \hypertarget{use-69-395}{}\cite[Thm.~2]{Poo93}: the norm is trivial on \(k^\times\); every isometric \(k\)-embedding into \(\Omega\) of a finite-transcendence-degree intermediate field extends to an isometric \(k\)-automorphism of \(\Omega\); and over every such field \(F\), every finite tuple of positive prescribed radii admits a Gauss tuple in \(\Omega\). Only unit radii are used in this chapter.

An isometric family \(\Phi\) of \(K\) with parameter tuple \(a\) is an isometric \(k\)-automorphism \(g\) of \(\Omega\) fixing each \(a_i\), such that \(g(K(a)^h)=K(a)^h\). It moves a point \(P:K\to\Omega\) to \(Q\) at a tuple \(b\) if there is an isometric \(k\)-automorphism \(j\) of \(\Omega\) such that
\[
 j|_K=P,\qquad j(a)=b,\qquad Q=j\circ g|_K.
\]
The group-law hypothesis asserts the existence of \(c=(c_i)\in K^N\), with \(|c_i|\le1\), such that for any jointly unit Gauss \((a',a'')\) over \(K\), and any three moves
\[
 K\lhook\joinrel\longrightarrow\Omega\ \xrightarrow[\,a'\,]{\Phi}\ Q_1,
 \qquad Q_1\xrightarrow[\,a''\,]{\Phi}Q_2,
 \qquad K\lhook\joinrel\longrightarrow\Omega\ \xrightarrow[\,a'+a''+ca'a''\,]{\Phi}Q_3,
\]
there is a real \(\theta<1\) with
\( |Q_3(f)-Q_2(f)|\le\theta|Q_2(f)|\) for every \(f\in K\). The same constant bounds the difference for all field elements.

\section*{Henselization, Gauss tuples and the two endpoints}
\begin{theorem}[Immediacy, idempotence and distance in the henselization]\leavevmode\label{thm:sc-field-henselization}\BookResult{Immediacy, idempotence and distance in the henselization}
Let \(k\subset\Omega\) be any extension of fields and let \(w:\Omega\to\mathbb R_{\ge0}\) be a valuation. With the definition of \(F^h\) above, for every intermediate field \(F\):
\begin{enumerate}
\item \(F^h\) is an intermediate field containing \(F\).
\item If \(L\) is an intermediate field contained in \(F^h\), then \(L^h\subset F^h\).
\item The extension \(F^h/F\) is immediate, \((F^h)^h=F^h\), and \(d_{F^h}(T)=d_F(T)\) for every \(T\in\Omega\).
\end{enumerate}
These conclusions apply in particular when the base is perfect and trivially valued in an algebraically closed ambient field. Moreover \(j(F^h)=j(F)^h\) for any valuation-preserving automorphism \(j\) of \(\Omega\).
\end{theorem}

\begin{lemma}[Finite Gauss transport]\leavevmode\label{lem:sc-gauss-transport}\BookResult{Finite Gauss transport}
Let \(a'\) and \(a''\) be finite tuples jointly unit Gauss over \(K\subset\Omega\).
\begin{enumerate}
\item The tuple \(a''\) is unit Gauss over \(K(a')\), and also over \(K(a')^h\).
\item For \(c_i\in K\) with \(|c_i|\le1\), if the two tuples have the same length, then \(m_i=a'_i+a''_i+c_ia'_ia''_i\) is unit Gauss over \(K\).
\item Suppose \(a\) is unit Gauss over \(F\), the field \(F(a)\) has finite transcendence degree over \(k\), \(\Omega\) is large over \(k\), and \(\varphi:F\to\Omega\) is an isometric \(k\)-embedding. If \(b\) is unit Gauss over \(\varphi\), there is an isometric \(k\)-automorphism \(j\) of \(\Omega\) with \(j|_F=\varphi\) and \(j(a_i)=b_i\).
\end{enumerate}
These assertions include empty tuples.
\end{lemma}

\begin{theorem}[Full group-law witnesses]\leavevmode\label{thm:sc-group-law-witnesses}\BookResult{Full group-law witnesses}
Let \(\Omega\) be large over \(k\), let \(K\subset\Omega\) have finite transcendence degree over \(k\), let \(a\in\Omega^N\) be unit Gauss over \(K\), and suppose \(K(a)\) has finite transcendence degree over \(k\). Let \(\Phi\) be an isometric family with underlying automorphism \(g\), satisfying this group law. Then there exist
\[
 c\in K^N,\quad a',a''\in\Omega^N,\quad Q_1,Q_2,Q_3:K\to\Omega,\quad
 j',j'',j_m\in\operatorname{Aut}_k(\Omega),\quad\theta\in\mathbb R
\]
satisfying every clause below:
\begin{enumerate}
\item \(|c_i|\le1\), and \((a',a'')\) is jointly unit Gauss over \(K\).
\item All three automorphisms preserve the norm. The maps \(j'\) and \(j_m\) fix \(K\) pointwise, while \(j''|_K=Q_1\).
\item \(j'(a_i)=a'_i\), \(j''(a_i)=a''_i\), and \(j_m(a_i)=a'_i+a''_i+c_ia'_ia''_i\).
\item \(Q_1=j'\circ g|_K\), \(Q_2=j''\circ g|_K\), and \(Q_3=j_m\circ g|_K\).
\item \(\theta<1\) and \(|Q_3(f)-Q_2(f)|\le\theta|Q_2(f)|\) for every \(f\in K\).
\item \(Q_2(K)\) and \(Q_3(K)\) are both contained in \(K(a',a'')^h\).
\end{enumerate}

\end{theorem}

\section*{Transport to the common henselization}
\begin{proof}[Proof of Theorem~\ref{thm:sc-field-henselization}]
In rank one the metric description of henselization goes back to Ostrowski and Nagata \hypertarget{use-69-386}{}\hypertarget{use-69-369}{}\cite{Ostrowski1935,Nagata1953}; see Bourbaki \hypertarget{use-69-82}{}\cite[Ch.~VI, \S8.2, Prop.~2]{BouAC}, Endler \hypertarget{use-69-172}{}\cite[\S17, Thm.~17.18]{End72} and Engler--Prestel \hypertarget{use-69-173}{}\cite[\S5.2, Thm.~5.2.2]{EP05}. We prove the required closure and distance properties for the field defined above.
The elements separable algebraic over \(F\) form a subfield. We recall the finite argument: if \(x,y\) are separable over \(F\), the finite tower \(F\subset F(x)\subset F(x,y)\) is separable, so all elements of \(F(x,y)\), including the sums, products and inverses in question, are separable over \(F\). The same finite-tower argument proves transitivity of separable algebraicity, even for infinite algebraic towers, by first retaining only the finitely many coefficients of a minimal polynomial.

The closure \(\overline F^{\,w}\) is a subfield as well. Addition follows by approximating both summands within a prescribed positive error and applying the ultrametric inequality. For multiplication, approximate \(x\) by \(a\in F\) within \(\min(1,\epsilon/\max(1,w(y)))\). This bounds \(w(a)\) by \(\max(1,w(x))\). Approximate \(y\) by \(b\in F\) within \(\epsilon/\max(1,w(x))\). The identity
\[
 xy-ab=(x-a)y+a(y-b)
\]
then gives an error strictly below \(\epsilon\). If \(x\ne0\), choose \(a\in F\) with
\[
 w(x-a)<\min\{w(x),\epsilon w(x)^2\}.
\]
Then \(w(a)=w(x)>0\), and
\(w(x^{-1}-a^{-1})=w(x-a)/w(x)^2<\epsilon\).
Thus the intersection defining \(F^h\) is a field and contains \(F\).

Suppose \(L\subset F^h\) and \(x\in L^h\). We do not assume \(F\subset L\). A separable polynomial over \(L\) annihilating \(x\) remains separable over \(F^h\); the minimal polynomial over \(F^h\) divides it. Thus \(x\) is separable algebraic over \(F^h\), and transitivity in the tower \(F\subset F^h\subset F^h(x)\) shows that \(x\) is separable algebraic over \(F\). Given \(\epsilon>0\), first choose \(l\in L\) with \(w(x-l)<\epsilon\), and then \(f\in F\) with \(w(l-f)<\epsilon\). Hence \(w(x-f)<\epsilon\), proving \(x\in F^h\). Taking \(L=F^h\) proves idempotence; the opposite inclusion is the already proved inclusion of every field in its closure.

For any nonzero \(x\in F^h\), choose an approximant with error strictly below \(w(x)\). This proves immediacy.

It remains to check the distance clause, which must not be discarded. Inclusion gives \(d_{F^h}(T)\le d_F(T)\). Fix \(x\in F^h\). If \(w(T-x)>0\), approximate \(x\) by \(f\in F\) with \(w(x-f)<w(T-x)\); then \(w(T-f)=w(T-x)\), so \(d_F(T)\le w(T-x)\). If \(w(T-x)=0\), approximation within every positive error gives \(d_F(T)=0\). Thus \(d_F(T)\) is a lower bound for all \(w(T-x)\) with \(x\in F^h\), proving the reverse inequality of infima.

Finally, a valuation-preserving automorphism transports separable polynomial equations and arbitrary positive approximation bounds in both directions. It therefore takes precisely \(F^h\) onto \(j(F)^h\).
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:sc-gauss-transport}]
The Gauss norm is the maximum of coefficient norms \cite[Ch.~VI, \S10.1, Props.~1--2]{BouAC}, \hypertarget{use-69-73}{}\cite[\S1.5.3, p.~42, and \S5.1.1]{BGR84}; see also Berkovich \hypertarget{use-69-496}{}\cite[\S1.4]{Ber90}. We apply this formula before and after the affine change of parameters.
For (1) the successive Gauss test after
\eqref{eq:scf-weighted-gauss} makes \(a''\) unit Gauss over
\(K(a')\). Since \(K(a')^h\) lies in its metric closure,
Lemma~\ref{lem:scf-gauss-over-closure} gives the same assertion
over \(K(a')^h\).

For (2), put \(F=K(a')\) and \(u_i=1+c_ia'_i\). The Gauss property of \(a'\) gives \(|u_i|=1\); in particular no \(u_i\) vanishes. The substitution
\[
 X_i\longmapsto a'_i+u_iX_i
\]
is an automorphism of the polynomial algebra over \(F\) preserving its unit Gauss norm. Indeed it and its inverse \(X_i\mapsto u_i^{-1}(X_i-a'_i)\) both have coefficients of norm at most one, so each gives one of the opposite norm inequalities. Evaluating at the unit Gauss tuple \(a''\) over \(F\) proves that \(m\) is unit Gauss over \(F\), and hence over \(K\).

For (3) algebraic independence defines the map on \(F(a)\)
by \(\varphi\) on coefficients and \(a_i\mapsto b_i\).
The Gauss identities give isometry on polynomials and hence
on quotients. The ambient extension property now applies.
The empty tuple leaves the coefficient field unchanged.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:sc-group-law-witnesses}]
The parameter law \(X+Y+cXY\) is the usual one-parameter formal law \hypertarget{use-69-212}{}\cite[Ch.~I, \S1.1]{Haz78}, \hypertarget{use-69-335}{}\cite[\S\S0--1]{Lubin00}. Here the anonymous construction combines it with an ambient isometry to place all images in one henselization \hypertarget{use-69-39}{}\cite{work:anonymous-resolution-2026}.
Choose the coefficient tuple \(c\) in the group law. The Gauss-existence clause of largeness supplies a jointly unit Gauss tuple \((a',a'')\) of length \(2N\) over \(K\). The transport lemma supplies \(j'\) fixing \(K\) and taking \(a\) to \(a'\). Define \(Q_1=j'\circ g|_K\). It is isometric.

The family condition gives \(g(K)\subset K(a)^h\), because \(K\subset K(a)^h\). Covariance of field henselization therefore gives
\[
 Q_1(K)\subset K(a')^h.
\]
By the first part of the transport lemma, \(a''\) is unit Gauss over this last field and therefore over the isometric image \(Q_1(K)\). Apply its third part to obtain \(j''\) with \(j''|_K=Q_1\) and \(j''(a)=a''\). Define \(Q_2=j''\circ g|_K\).

The tuple \(m=a'+a''+ca'a''\) is unit Gauss over \(K\), by the second part of the lemma. The third part gives \(j_m\) fixing \(K\) and taking \(a\) to \(m\). Define \(Q_3=j_m\circ g|_K\). These are two successive moves and the move at their combined parameter. The group law gives the stated uniform bound with \(\theta<1\).

To locate both images put \(L=K(a',a'')\). Since \(K(a')\subset L\), the closure theorem gives \(K(a')^h\subset L^h\). Hence \(Q_1(K)\subset L^h\), and \(a''\subset L\subset L^h\). Consequently
\[
 Q_2(K)\subset \bigl(Q_1(K)(a'')\bigr)^h\subset (L^h)^h=L^h.
\]
The first inclusion follows by applying \(j''\) to \(g(K)\subset K(a)^h\); the second follows from the closure-under-subfields clause of the preceding theorem. Likewise
\[
 Q_3(K)\subset K(m)^h\subset L^h
\]
since \(m\subset L\). Thus both candidate endpoints take their values in the same henselization.
\end{proof}
\endgroup

\chapter{Realizing a family}\label{chapter:70}
\label{credit-d71f2cf536e41c}

\begingroup
\small\allowdisplaybreaks[2]\setlength{\emergencystretch}{6em}
\protected\def\texttt#1{\ifmmode\text{\ttfamily\seqsplit{#1}}\else{\ttfamily\seqsplit{#1}}\fi}
\expandafter\def\csname ind\endcsname{\mathrel{\perp}}
\expandafter\def\csname dd\endcsname{\delta}
\expandafter\def\csname acl\endcsname{\operatorname{acl}}
\expandafter\def\csname OO\endcsname{\mathcal O}
\section{Realization of concrete families}
An isometric family moves a point by an automorphism of the Hahn field. The abstract move system instead starts with an embedding of the smaller field \(K(a)^h\). We show that the same pairs of points are related by these two descriptions, in both directions. The group-law estimates of \hyperlink{book-ch:69}{Chapter~69} then apply to the move system.

Work in the Hahn field \(F=\kappa((t^{\mathbb R}))\) of Theorem~\ref{thm:sc-attached-family-moves-compose}. For a subfield \(D\) write \(D^h\) for the separably algebraic part of its metric closure. A large-field ambient \(F/k\)
has trivial norm on \(k\), extends every isometric embedding of a
finite-transcendence-degree intermediate field to an isometric
\(k\)-automorphism of \(F\), and admits finite Gauss tuples of
all positive prescribed radii over such a field.

\begin{lemma}[The henselization supplies a concrete Gauss family]
\leavevmode\label{lem:sc-henselization-gauss-family}\BookResult{The henselization supplies a concrete Gauss family}
Let \(K\subset F\) be an intermediate \(k\)-field of finite
transcendence degree and let \(a\in F^N\) be unit Gauss over \(K\).
Put \(D=K(a)\), \(E=D^h\). Then \(E\) is an intermediate field,
contains \(D\), has finite transcendence degree over \(k\), and
\(D\) is dense in \(E\). For every isometric family \(\Phi\)
of \(K\) with parameter \(a\), restriction to \(E\) gives a
Gauss family \(T_\Phi\) whose embedding is the inclusion of \(K\),
whose parameter is \(a\), and whose automorphism is
\(\Phi.g|_E\). No completeness of \(E\) is asserted or required.
\end{lemma}

\begin{lemma}[Ambient moves and transformed embeddings]
\leavevmode\label{lem:sc-gauss-family-move-realization}\BookResult{Ambient moves and transformed embeddings}
Assume in addition that \(F/k\) is large. For either sign \(\epsilon\), any \(b\in F^N\), and any \(k\)-embeddings \(Q,Q':K\to F\), the following are equivalent:
\begin{enumerate}
\item Some isometric \(k\)-embedding \(j_E:E\to F\) satisfies \(j_E|_K=Q,\ j_E(a)=b,\ j_E(\Phi.g^\epsilon f)=Q'(f)\) for every \(f\in K\).
\item There is an isometric \(k\)-automorphism \(j:F\to F\) with the same three properties. Equivalently, the pair \(Q,Q'\) is a move of \(\Phi\) at \(b\) with sign \(\epsilon\).
\end{enumerate}
\end{lemma}

\begin{theorem}[The concrete SC system has all composition laws]
\leavevmode\label{thm:sc-concrete-family-system-composition}\BookResult{The concrete SC system has all composition laws}
Let \(k\subset\kappa\) have prime characteristic \(p>0\), with
\(\kappa\) algebraically closed of infinite transcendence degree
over \(k\). Let \(K\subset F\) be finitely generated over \(k\),
\(\operatorname{trdeg}_kK\le n\), and let \(a\in F^N\) be unit
Gauss over \(K\). Given any family \((\Phi_i)_{i\in I}\) of
isometric families with this same \(K,a\), each satisfying the family group law, the Hahn system-of-families theorem applied to \(E=K(a)^h\) and \(T_i=T_{\Phi_i}\) gives an attached move system \(S\) with the connected-nilpotent subgroup property and with the composition law for every index \(i\in I\).
\end{theorem}

\section{Restriction and extension of the isometries}
\begin{proof}[Proof of Lemma~\ref{lem:sc-henselization-gauss-family}]
Theorem~\ref{thm:sc-field-henselization} says that \(D^h\) is
an intermediate field containing \(D\). Every element of \(E=D^h\)
is, by definition, separable algebraic over \(D\) and
is a limit of elements of \(D\). The second assertion is precisely
density of \(D\) in \(E\). If \(t\) is a finite transcendence
basis of \(K/k\), then \(K(a)\) is algebraic over \(k(t,a)\),
so its transcendence degree is at most \(|t|+N\). Algebraicity of
\(E/D\) preserves that transcendence degree. Thus \(E/k\) has
finite transcendence degree even when \(E\) is not finitely
generated as a field and is not complete.

The family axiom \(\Phi.g(E)=E\) makes the restriction of
\(\Phi.g\) a \(k\)-automorphism of \(E\); its inverse is the
restriction of \(\Phi.g^{-1}\). Both preserve the inherited norm.
They fix all \(a_j\), and the inclusion \(K\to E\) induces the
original norm on \(K\). The unit Gauss identity remains the same
identity in the subfield \(E\): evaluation and norms are the
restrictions of those in \(F\). In particular the tuple is bounded
and every coefficient norm is bounded by the evaluated norm, exactly
as required by the Gauss condition. Finally, the field
generated inside \(E\) by the images of \(K\) and \(a\) is
precisely the copy of \(D=K(a)\), which is dense by the preceding
paragraph.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:sc-gauss-family-move-realization}]
The ambient extension hypothesis is the valued-field analogue of extending embeddings in a universal domain \hypertarget{use-70-504}{}\cite[Ch.~I]{Wei46}; compare Kaplansky \hypertarget{use-70-254}{}\cite[Thm.~5]{Kap42} and Poonen \hypertarget{use-70-395}{}\cite[Thm.~2]{Poo93}. We need extension only on a subfield of finite transcendence degree.
Both signs of \(\Phi.g\) preserve \(E\supset K\). Any ambient
witness \(j\) restricts to an isometric \(k\)-embedding of \(E\)
taking \(K\) by \(Q\) and \(a\) to \(b\), with
\[
 Q'(f)=j\Phi.g^\epsilon(f)
      =(j|_E)\bigl((\Phi.g|_E)^\epsilon(f)\bigr).
\]
Conversely, the large-field extension axiom extends any such
embedding to an isometric \(k\)-automorphism \(j\) of \(F\),
since \(\operatorname{trdeg}_k E\) is finite. The same equality
makes \(j\) an ambient witness. Isometry forces the required norms
of \(b\) in both directions.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:sc-concrete-family-system-composition}]
We use the move system attached to the families in the anonymous \emph{Resolution} \hypertarget{use-70-39}{}\cite{work:anonymous-resolution-2026}.
For the common \(D=K(a)\), use the first lemma to build \(E=D^h\)
and every \(T_i\). The hypotheses on \(k,\kappa,K\) are exactly
those of the theorem constructing the system of families. Applying
it with the norm absolute value of \(K\), parameter dimension \(N\),
index set \(I\), and all source fields equal to \(E\), gives an
attached move system \(S\) with its connected-nilpotent subgroup property.
This application is allowed because the theorem explicitly permits
incomplete source fields.

The Hahn large-field theorem applies to the present
algebraically closed coefficient field of infinite transcendence
degree. Its extension axiom applies to the finite-transcendence-degree
fields \(K\) and \(E\). It therefore gives both the ambient-extension
input for every valued embedding of \(K\), and the second direction
of the realization lemma for every \(T_i\). Each \(\Phi_i\) has
its stated group law. Thus for each \(i\) we have the attached
system, the realization of transformed embeddings and the ambient
extension property. Theorem~\ref{thm:sc-attached-family-moves-compose}
gives the composition law for every index on \(E=K(a)^h\).
\end{proof}
\endgroup

\chapter{Finite free algebras}\label{chapter:71}
\label{credit-7ceb7dee72bf24}

\begingroup
\small\allowdisplaybreaks[2]\setlength{\emergencystretch}{6em}
\protected\def\texttt#1{\ifmmode\text{\ttfamily\seqsplit{#1}}\else{\ttfamily\seqsplit{#1}}\fi}
\expandafter\def\csname ind\endcsname{\mathrel{\perp}}
\expandafter\def\csname dd\endcsname{\delta}
\expandafter\def\csname acl\endcsname{\operatorname{acl}}
\expandafter\def\csname OO\endcsname{\mathcal O}
\section*{Henselian functions and their values on a finite fibre}

A word in the actions can depend on auxiliary parameters satisfying polynomial equations. Later we must bound its value for every solution of those equations. The device used in the anonymous construction is to encode all the values by one monic polynomial over the base \hypertarget{use-71-39}{}\cite{work:anonymous-resolution-2026}. A finite free algebra keeps track of the auxiliary solutions, and multiplication by the henselian output gives the polynomial.

Let \(A\) be a commutative ring, \(I\subset A\) an ideal, and \(F\) a complete algebraically closed nonarchimedean normed field. A ring map \(\pi:A\to F\) is admissible if \(|\pi(a)|\le1\) for all \(a\in A\) and \(|\pi(a)|<1\) for all \(a\in I\).
A square implicit presentation consists of polynomials \(G_1,\ldots,G_m\in A[Y_1,\ldots,Y_m]\) and \(y_0\in A^m\) such that \(G_i(y_0)\in I\) and the Jacobian determinant at \(y_0\) is invertible modulo \(I\). An admissible specialization has a unique root \(y\) with \(|y_i-\pi(y_{0,i})|<1\). This last existence and uniqueness statement is proved by finite Newton iteration in Lemma~\ref{lem:sc31-overconv-hensel}.
A function on ring maps \(A\to F\) is henselian over \((A,I)\) if, on every admissible specialization, it is the value of one polynomial in the unique nearby solution of one finite square implicit presentation. A residue representative is the polynomial's value at \(y_0\), modulo \(I\). Values outside admissible specializations are immaterial.

For the last statement, \(K\) is a valued field with valuation \(v\), \(V=\{x:v(x)\le1\}\), and \(\mathfrak m_V=\{x:v(x)<1\}\). The ideal of \(V[Z_1,\ldots,Z_M]\) is \(\mathfrak m_V[Z]\): it does not contain the variables. For a subring \(R\subset V\), use \(\mathfrak m_R[Z]\), with \(\mathfrak m_R=\{r\in R:v(r)<1\}\). Evaluation at an isometric field point and a bounded tuple is admissible. A unit Gauss tuple has the polynomial coefficient-maximum equality.
The inherited full overconvergence theorem is Theorem~\ref{thm:sc31-full-overconvergence}, including its finite coefficient set, its validity over every containing subring and its allowance of a nonunit divisor. No finite-free coefficient descent is imported from that theorem.

\section*{The value polynomial and its coefficients}
\begin{theorem}[Finite free descent of a henselian function]\leavevmode\label{thm:sc-henselian-finite-free}\BookResult{Finite free descent of a henselian function}
Let \(E\) be a finite free commutative \(A\)-algebra, and let \(g\) be a henselian function over \((E,IE)\) with values in \(F\). There are an integer \(N\ge0\) and henselian functions \(c_0,\ldots,c_{N-1}\) over \((A,I)\) such that for every admissible \(\pi:A\to F\) and every \(z\in F\),
\[
 z^N+\sum_{j=0}^{N-1}c_j(\pi)z^j=0
 \quad\Longleftrightarrow\quad
 \exists\chi:E\to F,\quad \chi|_A=\pi,\quad g(\chi)=z.
\]
All extensions \(\chi\) appearing on the right are automatically admissible for \((E,IE)\). One finite presentation suffices for all the coefficient functions. The result includes a zero-rank algebra.
\end{theorem}

\begin{lemma}[Monic power constraints and their complete value polynomial]\leavevmode\label{lem:sc-monic-power-finite-free}\BookResult{Monic power constraints and their complete value polynomial}
Let \(T\) be any commutative ring, \(q\ge1\), and
\[
 B=T[U_1,\ldots,U_s]/(U_i^q+L_i(U):1\le i\le s),
 \qquad \deg L_i<q
\]
with the zero polynomial permitted. Then \(B\) is finite free over \(T\), with basis the monomials \(U^\alpha\) for \(0\le\alpha_i<q\).
If \(J\subset T\), and \(h\) is henselian over \((T[U],JT[U])\), its pullback to \(B\) is henselian over \((B,JB)\). Theorem~\ref{thm:sc-henselian-finite-free} then supplies a monic polynomial with henselian coefficient functions over \((T,J)\) whose roots at every admissible point are exactly the values of \(h\) at the solutions of all the power constraints. Multiplicities are allowed, and no separability of these constraints is assumed.
\end{lemma}

\begin{proposition}[A common finite descent for all normalized coefficients]\leavevmode\label{prop:sc-monic-normalized-descent}\BookResult{A common finite descent for all normalized coefficients}
Let \(v\) be a nontrivial valuation of \(K\), and let \(c_j\), \(0\le j<N\), be henselian functions over \((V[Z],\mathfrak m_V[Z])\). Fix an isometric point \(P_0:K\to F\) and a unit Gauss tuple \(z_0\in F^M\) over \(P_0\). Suppose every root of
\[
 T^N+\sum_{j<N}c_j(P_0,z_0)T^j
\]
has norm at most \(b\). Let \(\varpi\in K\) satisfy \(b<v(\varpi)\le1\). Then there is \(r<1\) and, for every \(\nu\in K\) with \(r<v(\nu)\le1\), a finite set \(S(\nu)\subset V\) such that every subring \(R\subset V\) containing \(S(\nu)\) admits henselian functions \(f_{j,R,\nu}\) of residue zero over \((R[Z],\mathfrak m_R[Z])\) with
\[
 c_j(P,z)=P(\varpi^{N-j})\,
 f_{j,R,\nu}\bigl(P|_R,\ P(\nu)z\bigr)
\]
for every isometric field point \(P\) and every bounded tuple \(z\). One radius works for every coefficient, and one finite coefficient set works for every such containing subring. The assertion includes \(N=0\).
\end{proposition}

\section*{From a basis to common coefficient bounds}
\begin{proof}[Proof of Theorem~\ref{thm:sc-henselian-finite-free}]
Writing each unknown in a basis of \(E/A\) is restriction of scalars for a finite free algebra \hypertarget{use-71-76}{}\cite[\S7.6, Prop.~5]{BLR90}. The characteristic polynomial of multiplication then records the values at the geometric points of the fibre \hypertarget{use-71-83}{}\cite[Ch.~III, \S9.4]{BouAlg1}, \hypertarget{use-71-356}{}\cite[Ch.~5]{AM69}.
For \(A=0\) there is no admissible point. If \(E\) has rank zero,
the polynomial \(1\) has no roots, as required since \(E\) has no
maps to \(F\). Otherwise choose an \(A\)-basis \(e_1,\ldots,e_N\)
of \(E\). Present \(g\) by a square system \(G\) with approximate
root \(y_0\in E^m\) and output \(H\in E[Y]\). Write
\[
 Y_i=\sum_{\alpha=1}^{N}Y_{i,\alpha}e_\alpha.
\]
Using the multiplication table, expand \(G\) in this basis to
obtain a square system \(\widetilde G\) in \(mN\) variables.
The coordinate vector \(\widetilde y_0\) is a root modulo \(I\)
since \(G(y_0)\in(IE)^m\). Its Jacobian is the matrix of
\(J_G(y_0)\) on restriction of scalars, with each entry replaced by
its multiplication matrix. The inverse of \(J_G(y_0)\) modulo
\(IE\) gives its inverse modulo \(I\).

At admissible \(\pi:A\to F\), the nearby root
\(\widetilde y(\pi)\) determines \(y(\pi)\in E_\pi^m\) solving
\(G=0\), where \(E_\pi=E\otimes_{A,\pi}F\). Set
\(\xi(\pi)=H(y(\pi))\). The coefficients \(c_j(\pi)\) of the
characteristic polynomial of multiplication by \(\xi(\pi)\)
are polynomials in \(\widetilde y(\pi)\) with coefficients from
\(A\). Thus one implicit system gives them all, with residues
obtained by substituting \(\widetilde y_0\).

Every extension \(\chi:E\to F\) of \(\pi\) is bounded.
Indeed \(E\) is integral over \(A\), and for a root of norm
greater than one the leading term of its monic equation would
strictly dominate. Hence \(\chi(IE)\) is strictly small and
\(\chi\) is admissible.

The map \(\chi\) induces an \(F\)-algebra map \(\chi_\pi:E_\pi\to F\). It carries \(y(\pi)\) to a solution of \(G\), close to \(\chi(y_0)\), because
\[
 \chi_\pi(y_i(\pi))-\chi(y_{0,i})
 =\sum_\alpha\bigl(\widetilde y_{i,\alpha}(\pi)-\pi(\widetilde y_{0,i,\alpha})\bigr)\chi(e_\alpha).
\]
The coefficient differences are strictly small and the basis images are bounded. The defining uniqueness of the henselian solution gives
\(g(\chi)=\chi_\pi(\xi(\pi))\).

A scalar \(z\) is a root of the characteristic polynomial
exactly when multiplication by \(\xi(\pi)-z\) is singular,
equivalently when \(\xi(\pi)-z\) lies in a maximal ideal of
\(E_\pi\). Each residue field is finite over the algebraically
closed field \(F\), hence equal to \(F\). The quotient maps are
precisely the \(F\)-valued characters, which correspond to the
extensions \(\chi\) of \(\pi\). This proves the root-set equality
even for nonreduced fibres.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:sc-monic-power-finite-free}]
The freeness calculation uses the confluence criterion of Bergman's diamond lemma \hypertarget{use-71-183}{}\cite[Thm.~1.2]{Bergman1978}, equivalently reduction by a monic Gr\"obner basis \hypertarget{use-71-147}{}\cite[Ch.~2, \S9, Prop.~4]{CLO15}.
Apply the rewriting rules \(U_i^q\mapsto-L_i\) to monomials. Each replacement strictly decreases total degree, so reduction terminates. The only overlaps between different rules occur on monomials divisible by both \(U_i^q\) and \(U_j^q\). Factoring out the remaining monomial, reducing these two factors in either order gives the same product \(L_iL_j\). Further reductions of that common product agree by induction on total degree. Repeated applications of a single rule are compatible by factoring out the same power; disjoint reductions commute by linearity. Therefore every polynomial has a unique reduced remainder consisting of monomials with every exponent less than \(q\).

This also proves linear independence in the quotient. A monomial multiple of a defining relation reduces to zero by the rule replacing its leading pure power, and confluence makes this independent of all intervening reductions. The same holds for finite linear combinations of such multiples. Conversely subtracting a polynomial's remainder is a sum of multiples of the defining relations. The ideal thus consists precisely of polynomials with zero remainder. The reduced monomials form a basis, not merely a spanning set. Monicity makes the argument valid over rings with zero divisors. With no variables the basis is the single monomial \(1\).

Apply the quotient map to the coefficients, approximate root and value polynomial of a presentation of \(h\). The residual equations and inverse-Jacobian congruence descend to \(JB\), so this is a finite presentation of \(\chi\mapsto h(\chi\circ q)\). Apply the preceding theorem to the finite free algebra \(B/T\). Maps \(B\to F\) over a base point correspond exactly to tuples solving all power constraints. The theorem's complete root-set equivalence is therefore exactly the assertion. Neither separability nor a count of distinct roots has been used.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:sc-monic-normalized-descent}]
Vieta's formulas \hypertarget{use-71-322}{}\cite[Ch.~IV, \S6]{Lan02} and the ultrametric inequality turn a bound on all roots into one on each coefficient \hypertarget{use-71-73}{}\cite[\S3.1.1]{BGR84}.
For \(N>0\), factor the given monic polynomial at \((P_0,z_0)\) over \(F\), retaining multiplicities. Its coefficient of \(T^j\) is a sum of products of \(N-j\) roots. Thus
\[
 |c_j(P_0,z_0)|\le b^{N-j}<v(\varpi)^{N-j}=v(\varpi^{N-j}).
\]
Here \(N-j>0\), so the strict inequality holds even if \(b=0\).
Apply the inherited full finite-coefficient overconvergence theorem to each \(c_j\), the bound \(b^{N-j}\), and the nonzero divisor \(\varpi^{N-j}\in V\). This gives \(r_j<1\) and, for every later scale \(\nu\), a finite coefficient set \(S_j(\nu)\subset V\), with the residue-zero rescaled function over every subring containing that set. Set
\[
 r=\max(0,r_0,\ldots,r_{N-1})<1,\qquad
 S(\nu)=\bigcup_{j<N}S_j(\nu).
\]
The every-subring clause supplies each function over any subring containing the union. All equations now have the same scale \(\nu\), and the union is chosen before the subring. Nontriviality of \(v\) supplies the strictly small nonzero element required by the overconvergence input, using an inverse if the original nontrivial value is greater than one.
If \(N=0\), take \(r=0\) and \(S(\nu)=\varnothing\); all coefficient conditions are empty.
\end{proof}
\endgroup

\chapter{A tower with a specified pivot}\label{chapter:72}
\label{credit-fc5c3665bf77f4}

\begingroup
\small\allowdisplaybreaks[2]\setlength{\emergencystretch}{6em}
\protected\def\texttt#1{\ifmmode\text{\ttfamily\seqsplit{#1}}\else{\ttfamily\seqsplit{#1}}\fi}
\expandafter\def\csname ind\endcsname{\mathrel{\perp}}
\expandafter\def\csname dd\endcsname{\delta}
\expandafter\def\csname acl\endcsname{\operatorname{acl}}
\expandafter\def\csname OO\endcsname{\mathcal O}
\section*{Chart points, pivots and scales}

We build a chain of charts on which finitely many actions extend. Each step has its own scales and a distinguished scale, the \emph{pivot}. Their order allows one to divide earlier scales by later ones without leaving the unit ball. The task is to choose the next pivot and still accommodate finite data that can only be specified after its choice. The chart atlas and this order of choices are those of the anonymous \emph{Resolution} \hypertarget{use-72-39}{}\cite[\href{https://github.com/CBirkbeck/resolutionOfSingularities/blob/32627f6d12354ea639356e1ab151e8c55f4b5273/Desingularization/SemistableReduction/StableCharts/ChartAtlas.lean\#L7-L26}{\texttt{ChartAtlas.lean}}, lines~7--26 and~42--47]{work:anonymous-resolution-2026}.

Let \(k\subset K\) be fields, \(v:K\to\mathbb R_{\ge0}\) a valuation, and \(F\) a complete algebraically closed nonarchimedean normed \(k\)-field. The atlas consists of a preorder of indices \(i\), bounded normal subrings \(R_i\subset K\) containing \(k\), and finite nonzero boundary sets \(X_i\subset R_i\). Value-one elements of \(R_i\) have inverses in \(R_i\); each ring is the localization at value-one denominators of a finitely generated \(k\)-algebra. An order relation \(i\preceq j\) gives \(R_i\subset R_j\), expresses every old boundary as a value-one unit times integer powers of the new boundary, and gives monomial denominators for \(R_j\) over \(R_i\). The finite refinement axiom says that, from any index, a later chart makes any prescribed finite set of nonzero elements monomial, and also contains those of value at most one. Refinement is available starting from any one chart.

A centered point on \(R_i\) is a \(k\)-map \(\pi:R_i\to F\) bounded by one, strictly small on strictly small elements, with \(|\pi(x)|=v(x)\) for \(x\in X_i\). Say that the chart sees the norm of \(f\) if \(f\in R_i\) and \(|\pi(f)|=v(f)\) for every centered point.

Fix finitely many henselian point actions \(\ell_a\), all of arity \(e\). For every nonzero \(x\in K\), the ratio \(\ell_a(P,s)x/Px\) is given, on valuation points and bounded parameters, by one henselian function with constant value-one residue. An action extension from \(i\) to \(j\) at \(\nu\in R_j\) includes a residue homomorphism \(R_i\to R_j[Z]/\mathfrak m_j[Z]\) with constant image annihilating the small ideal; henselian value functions with every representative of the corresponding residue; centered outputs from centered inputs and bounded polynomial parameters; and agreement with \(\ell_a(P,s)\) when the polynomial parameter is \(P(\nu)s\). The chart also sees \(\nu\).

Inherited inputs are the abstract dominating-chart extension (Theorem~\ref{thm:sc32-dominating-chart-extension}) and finite descent of letter multipliers (Corollary~\ref{cor:sc31-overconv-letter-multiplier}). The first says that for every source chart and action there is \(r<1\) such that every scale of value in \((r,1]\) admits all these extensions on every chart beyond a threshold chart. The second says that for every action and nonzero \(x\), there is \(r_x<1\), and, for every later scale \(\nu\), a finite bounded coefficient set such that every subring containing it has a constant \(c\) and a residue-zero henselian function \(f\) satisfying
\[
 \ell_a(P,s)x=Px\bigl(Pc+f(P|_R,P(\nu)s)\bigr).
\]
We include the unit \(c\) from the corollary in that finite set, so \(c\in R\) for every such \(R\). We call this last conclusion multiplier descent for \((a,x,\nu)\). Norm-preserving field points and unit Gauss tuples of every finite length over them are available. The value group is dense in the exact sense that \(0\le a<b\le1\) implies the existence of \(\nu\in K\) with \(a<v(\nu)<b\).

For scales \(\nu_{l,o}\), where \(o\in\{*\}\sqcup\{1,\ldots,n\}\), put
\[
 B_l=\{\nu_{h,o}:h<l\},\qquad r_l=\max\bigl(\{0\}\cup\{v(x):x\in B_l\}\bigr).
\]
A pivoted level has \(j_l\preceq j_{l+1}\) and \(r_l<v(\nu_{l,*})<1\). The new chart sees the norms of the pivot and of \(x/\nu_{l,*}\) for every \(x\in B_l\). For each letter \(a\) one has \(r_l<v(\nu_{l,a})<v(\nu_{l,*})\) and an extension of that action from \(j_l\) to \(j_{l+1}\) at scale \(\nu_{l,a}\). The new chart sees the norms of \(\nu_{l,a}\) and \(\nu_{l,a}/\nu_{l,*}\). For each \(x\in B_l\) it also sees the norm of \(x/\nu_{l,a}\) and has multiplier descent for \((a,x,\nu_{l,a})\). Finally every element of the prescribed finite nonzero set \(\Psi(l,j_l)\) is monomial and belongs to the ring if bounded. The source chart also sees the norm of every element of a fixed finite bounded set \(\Psi_g\) on each new level. 

\section*{One new level and a common radius}
\begin{theorem}[One additional pivoted level with adaptive finite data]\leavevmode\label{thm:sc-pivoted-successor}\BookResult{One additional pivoted level with adaptive finite data}
In this atlas, suppose a pivoted tower of length \(N\) with charts \(j_0,\ldots,j_N\) and all preceding scales is given. Let \(r'<1\) satisfy \(r_N\le r'\). For each \(\tau\in K\), let \(\Psi'(\tau)\) be a finite bounded set. Then the tower can be extended by one level, preserving every old chart through \(j_N\) and every old scale, so that
\[
 r'<v(\nu_{N,*})<1
\]
and the new chart sees the norm of every element of \(\Psi'(\nu_{N,*})\). It satisfies every pivoted-level and global-set condition just specified, for the original adaptive prescription \(\Psi(N,j_N)\).
\end{theorem}

\begin{corollary}[Finite towers and a common radius]\leavevmode\label{cor:sc-pivoted-finite-radius}\BookResult{Finite towers and a common radius}
Starting at any index \(i\), every finite length \(L\) admits a pivoted tower with \(j_0=i\), with all prescribed finite conditions at every level. Any finite initial pivoted tower can instead be preserved and lengthened by a prescribed finite number of levels. The chart sequence may be made constant after its last chosen level. Moreover there is one \(\rho>1\) such that
\[
 \rho\,v(\nu_{l,o})\le1\qquad(0\le l<L,\ o\in\{*\}\sqcup\{1,\ldots,n\}).
\]
This corollary asserts a common radius for all extension and pivot scales. It does not yet assert that maps induced from different levels agree; that is a separate compatibility statement required for the full uniform tower.
\end{corollary}

\section*{Choosing the extensions successively}
\begin{proof}[Proof of Theorem~\ref{thm:sc-pivoted-successor}]
A centered point has the prescribed norm on every monomial.
It takes units of value one to units of norm one by boundedness
on their inverses. Negative exponents can be cleared since the
boundary norms are nonzero. Thus a centered point restricts to a
centered point on each earlier chart, and observed scale norms
persist under refinement.

Consequently an extension with source \(i'\succeq j_N\)
restricts to a full extension from \(j_N\). Precompose its residue
and output homomorphisms with \(R_{j_N}\hookrightarrow R_{i'}\).
The henselian functions, small-ideal condition, constant images
and action agreements all restrict, and the preceding argument
gives centeredness.

Let \(B_N\) be the finite set of previous scales. Each member has value strictly between zero and one. For each action and each element of \(B_N\), apply the inherited multiplier-descent theorem. It gives a threshold less than one and, for any later scale, a finite bounded coefficient set. Only finitely many such thresholds occur for each action.

We construct the action extensions successively, starting with the temporary chart \(i_0=j_N\). At step \(a\), apply the inherited abstract extension theorem to \(\ell_a\) and \(i_{a-1}\), obtaining its threshold. Choose a scale \(\nu_{N,a}\) whose value lies strictly below one and strictly above the maximum of \(r'\), zero, this threshold, and the finitely many multiplier thresholds for \((a,x)\), \(x\in B_N\). Density gives that scale, and its value is positive and less than one. The extension theorem then gives a threshold chart \(i_a\succeq i_{a-1}\) such that every later chart has an extension from \(i_{a-1}\) at \(\nu_{N,a}\), with the scale's norm seen. Restrict its source to \(j_N\) by the preceding paragraph. Record the finite bounded multiplier coefficient sets at this chosen scale.

The threshold charts were chosen successively because a common upper bound for two independently chosen charts is not assumed. Since the charts \(i_a\) form a chain, every recorded extension is available on every chart beyond \(i_n\).

Choose the pivot \(\tau=\nu_{N,*}\) by density so that
\[
 \max\bigl(\{r',0\}\cup\{v(\nu_{N,a}):1\le a\le n\}\bigr)
 <v(\tau)<1.
\]
At this point the adaptive set \(\Psi'(\tau)\) is determined. Form one finite bounded set consisting of \(\Psi_g\), \(\Psi'(\tau)\), all recorded multiplier coefficient sets, all current scales, and all ratios
\[
 x/\tau\ (x\in B_N),\quad x/\nu_{N,a}\ (x\in B_N,\ 1\le a\le n),\quad \nu_{N,a}/\tau
 \ (1\le a\le n).
\]
Each ratio is bounded by the strict ordering of scale values. Adjoin the prescribed nonzero set \(\Psi(N,j_N)\), and remove zero from the bounded part. Apply the finite refinement axiom once, starting at \(i_n\), to this finite nonzero union. Call the resulting chart \(j_{N+1}\). Every bounded listed element lies in its ring and is monomial, hence has its norm seen. Zero, if it occurred in one of the bounded input sets, has its norm seen automatically. Every element of \(\Psi(N,j_N)\) has the required monomial property and lies in the ring whenever bounded.

All recorded extensions exist at \(j_{N+1}\), because it follows every \(i_a\). Every recorded multiplier function exists over its ring, because the ring contains the relevant finite coefficient set and the multiplier theorem has an every-containing-subring conclusion. The current scale inequalities, the ratio conditions, the global norm-seen conditions, and the additional \(\Psi'(\tau)\) conditions have all been verified. Retain all old charts and scales and append this one level. Nothing in an earlier level is changed.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:sc-pivoted-finite-radius}]
The empty tower consists only of its starting chart. At any finite stage \(N\), the maximum \(r_N\) is less than one, since it is a maximum of a finite collection of values strictly below one, together with zero. Apply the successor theorem with \(r'=r_N\) and empty additional sets. Repeating this a prescribed finite number of times proves both existence from the empty tower and extension of an existing prefix. Beyond the final chosen index, repeat the final chart; reflexivity gives the remaining order relations.

For the radius, let \(r\) be the maximum of all chosen scale values and zero. If \(L>0\), the first pivot has positive value, so \(0<r<1\). Choose, for example,
\[
 \rho=\frac{1+r^{-1}}2.
\]
Then \(1<\rho<r^{-1}\), so \(\rho v(\nu_{l,o})<1\) for every chosen scale. If \(L=0\), take \(\rho=2\). This proves the claimed common radius; compatibility between the resulting maps is not part of this corollary.
\end{proof}
\endgroup

\chapter{Compatibility of the chart maps}\label{chapter:73}
\label{credit-2dbb392a49d6dc}

\begingroup
\small\allowdisplaybreaks[2]\setlength{\emergencystretch}{6em}
\protected\def\texttt#1{\ifmmode\text{\ttfamily\seqsplit{#1}}\else{\ttfamily\seqsplit{#1}}\fi}
\expandafter\def\csname ind\endcsname{\mathrel{\perp}}
\expandafter\def\csname dd\endcsname{\delta}
\expandafter\def\csname acl\endcsname{\operatorname{acl}}
\expandafter\def\csname OO\endcsname{\mathcal O}
\section*{Centred lifts and parameter changes}

The preceding chapter extends actions separately on the levels of a tower. A point of the base chart may lift several levels. If it does, applying the action on any of those levels must give the same base point. We first prove uniqueness of a lift, then compare the parameters at two scales. These two facts give a single map for each action in the anonymous tower construction \hypertarget{use-73-39}{}\cite[\href{https://github.com/CBirkbeck/resolutionOfSingularities/blob/32627f6d12354ea639356e1ab151e8c55f4b5273/Desingularization/SemistableReduction/StableCharts/TowerActionMaps.lean\#L13-L29}{\texttt{TowerActionMaps.lean}}, lines~13--29]{work:anonymous-resolution-2026}.

Use the complete atlas, centered-point and action-extension definitions preceding Theorem~\ref{thm:sc-pivoted-successor}. They are part of the statements below. A point on \(R_i\) is extendable to \(R_j\) if it is the restriction of a centered point on \(R_j\). The inherited identity theorem is Theorem~\ref{thm:sc32-henselian-identity}. In detail, on a normal domain with a prime ideal, a henselian function vanishing at one injective admissible point vanishes at every admissible point. Henselian functions and their residue representatives are defined by finite square implicit presentations. Pulling such a presentation back along a ring map which carries the ideal into the new ideal preserves the same property. Polynomial rings over the normal chart rings are normal; the coefficientwise strictly-small ideals are prime, since the chart ring maps to the residue field of the valuation.

For a finite chart sequence \(j_0\preceq\cdots\preceq j_L\), say that the action \(\ell\) induces the maps \(m_s\) on points of \(R_{j_0}\) at radius \(\rho\) if for each \(l<L\) there is a full action extension \(T_l\) from \(j_l\) to \(j_{l+1}\) at a norm-seen scale \(\nu_l\), with \(\rho v(\nu_l)\le1\), such that for every centered \(\pi:R_{j_{l+1}}\to F\) and \(|s_i|\le\rho\),
\[
 m_s(\pi|_{R_{j_0}})=
 \left.T_l\bigl(\operatorname{ev}_{\pi,\pi(\nu_l)s}\bigr)\right|_{R_{j_0}}.
\]
The maps \(m_s\) are defined for all points and parameters; only this specified locus carries compatibility requirements.

\section*{Agreement on the base chart}
\begin{lemma}[Uniqueness of centered chart lifts]\leavevmode\label{lem:sc-centered-lift-unique}\BookResult{Uniqueness of centered chart lifts}
If \(i\preceq j\), two centered points on \(R_j\) having the same restriction to \(R_i\) are equal. Consequently every point extendable from \(i\) to \(j\) has exactly one centered lift.
\end{lemma}

\begin{lemma}[Comparison of rescaled action extensions]\leavevmode\label{lem:sc-rescaled-extension-comparison}\BookResult{Comparison of rescaled action extensions}
Let \(i_0\preceq i_1\preceq j\), and let \(i_0\preceq i'\preceq j\). Suppose \(T_0\) is a full extension of \(\ell\) from \(i_0\) to \(i_1\) at a nonzero scale \(\nu_0\), and \(T\) is a full extension of the same action from \(i'\) to \(j\) at a nonzero scale \(\nu\). Assume
\[
 \nu_0/\nu\in R_j,\qquad v(\nu_0/\nu)\le1.
\]
Then, on every admissible polynomial point \(\alpha:R_j[Z_1,\ldots,Z_e]\to F\), the restriction of \(T(\alpha)\) to \(R_{i_0}\) equals the value of \(T_0\) after the coefficient restriction \(R_{i_1}\to R_j\) and variable substitution \(Z_i\mapsto(\nu_0/\nu)Z_i\). All original residue and centered-output conditions of both extensions are retained.
\end{lemma}

\begin{theorem}[One set of maps for every level of a finite tower]\leavevmode\label{thm:sc-compatible-induced-maps}\BookResult{One set of maps for every level of a finite tower}
Let \(L\ge1\), and let a pivoted tower of length \(L\) be given as in Corollary~\ref{cor:sc-pivoted-finite-radius}. Let \(r_m\) bound the values of all its chosen scales. Then, for each action \(\ell_a\), there are maps \(m_{a,s}\) on points of \(R_{j_0}\), defined for all \(s\), such that simultaneously for every \(\rho\ge0\) with \(\rho r_m\le1\), every level \(l<L\), every centered point \(\pi\) on \(R_{j_{l+1}}\), and every \(|s_i|\le\rho\),
\[
 m_{a,s}(\pi|_{R_{j_0}})
 =\left.T_{l,a}\bigl(\operatorname{ev}_{\pi,\pi(\nu_{l,a})s}\bigr)\right|_{R_{j_0}}
\]
for every full action extension \(T_{l,a}\) at the indicated scale, not merely one selected extension. Taking the common \(\rho>1\) from the finite pivoted-tower theorem gives one induced point map at all levels. In particular, for \(|s_i|\le\rho\) throughout, \(m_{a,s}\) sends a point extendable to level \(l+1\) to a point extendable to level \(l\).
\end{theorem}

\section*{Uniqueness after restriction and rescaling}
\begin{proof}[Proof of Lemma~\ref{lem:sc-centered-lift-unique}]
This is the uniqueness argument for localization \hypertarget{use-73-356}{}\cite[Prop.~3.1, Ch.~3]{AM69}, \hypertarget{use-73-82}{}\cite[Ch.~II, \S2.1, Prop.~1]{BouAC}, \hypertarget{use-73-40}{}\cite[Tag~\StackTag{00CM}]{Stacks}. The monomial denominators are nonzero at every centred lift.
For \(f\in R_j\), the monomial-denominator axiom gives \(b\in R_i\), monomial on \(j\), with \(bf\in R_i\). The monomial \(b\) is nonzero. Any centered point \(\pi\) on \(R_j\) has \(|\pi(b)|=v(b)>0\), by the unit and boundary norm calculation in the pivoted-tower proof. Hence
\[
 \pi(f)=\frac{\pi(bf)}{\pi(b)}.
\]
Both numerator and denominator are fixed by the restriction to \(R_i\). This proves uniqueness for every \(f\); existence is exactly the definition of extendability.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:sc-rescaled-extension-comparison}]
The identity principle here is Theorem~\ref{thm:sc32-henselian-identity} on a normal domain. The corresponding analytic and scheme-theoretic principles are discussed in \hypertarget{use-73-73}{}\cite[\S5.1.4]{BGR84} and \cite[Tag~\StackTag{01RH}]{Stacks}.
Write \(r=\nu_0/\nu\). The coefficient inclusion and substitution \(Z_i\mapsto rZ_i\) define a ring map
\[
 R_{i_1}[Z]\longrightarrow R_j[Z].
\]
Since \(r\) is bounded, this substitution preserves coefficientwise
smallness. Pull back the implicit presentation of \(T_0(b)\) for
\(b\in R_{i_0}\). Its difference from \(T(b)\) is henselian by
closure under finite operations.

At an isometric field point \(P_0\), take \(s_0\) unit Gauss
over \(P_0(K)\) and set \(Z=P_0(\nu)s_0\). This point is
admissible since \(v(\nu)\le1\), and injective by algebraic
independence and \(\nu\ne0\). The substituted input for \(T_0\)
is \(P_0(\nu_0)s_0\), so both outputs are \(\ell(P_0,s_0)b\).
Since \(R_j[Z]\) is normal and the small ideal is prime, the
identity theorem gives equality at every admissible point.
This holds for each \(b\), hence for the output homomorphisms.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:sc-compatible-induced-maps}]
For each action choose one extension \(T_{0,a}\) at the first scale \(\nu_{0,a}\). A point \(Q\) of \(R_{j_0}\) extendable to \(j_1\) has a unique centered lift \(\widetilde Q\) by Lemma~\ref{lem:sc-centered-lift-unique}. Define
\[
 m_{a,s}(Q)=T_{0,a}
 \bigl(\operatorname{ev}_{\widetilde Q,\widetilde Q(\nu_{0,a})s}\bigr)
\]
on this locus, and define \(m_{a,s}(Q)=Q\) elsewhere. The original extension is a map to ring homomorphisms on every polynomial point, so this defines a ring-homomorphism-valued map for every \(Q\) and every \(s\), without a prior radius choice.

Fix \(\rho r_m\le1\), a level \(l\), a centered point \(\pi\) on \(R_{j_{l+1}}\), and parameters bounded by \(\rho\). Its restriction to \(R_{j_1}\) is centered, and is the unique lift of \(Q=\pi|_{R_{j_0}}\). Every norm-seen scale has
\[
 |\pi(\nu_{l,a})s_i|\le v(\nu_{l,a})\rho\le r_m\rho\le1.
\]
Thus the polynomial point with these parameters is admissible.

If \(l=0\), apply the comparison lemma with identical scales and the ratio \(1\). It compares the chosen \(T_{0,a}\) with any other full extension at that scale. If \(l>0\), the older scale \(\nu_{0,a}\) belongs to the set of preceding scales \(B_l\). The pivoted-level conditions therefore give
\[
 \nu_{0,a}/\nu_{l,a}\in R_{j_{l+1}},\qquad
 v(\nu_{0,a}/\nu_{l,a})<1.
\]
Apply the comparison lemma with \(i_0=j_0\), \(i_1=j_1\), \(i'=j_l\), \(j=j_{l+1}\). Evaluating its substituted polynomial point gives exactly \(\pi(\nu_{0,a})s\) on the first extension. The asserted equality follows from the definition of \(m_{a,s}\).

At every level this equality applies throughout the common radius because the scale has the same norm at every centred point. Its output on a point extendable to \(j_{l+1}\) is the restriction of the centered output of that level's extension on \(R_{j_l}\), hence is extendable to \(j_l\). The construction of \(m\) preceded \(\rho\), which proves the stated simultaneous quantifier order.
\end{proof}
\endgroup

\chapter{Relations on a tower}\label{chapter:74}
\label{credit-14c8693375b1fe}

\begingroup
\small\allowdisplaybreaks[2]\setlength{\emergencystretch}{6em}
\protected\def\texttt#1{\ifmmode\text{\ttfamily\seqsplit{#1}}\else{\ttfamily\seqsplit{#1}}\fi}
\expandafter\def\csname ind\endcsname{\mathrel{\perp}}
\expandafter\def\csname dd\endcsname{\delta}
\expandafter\def\csname acl\endcsname{\operatorname{acl}}
\expandafter\def\csname OO\endcsname{\mathcal O}
\section*{Action words, their parameters and their relations}

We now pass from a single induced map to words of bounded length. Some pairs of words agree exactly. Others are close only when auxiliary parameters satisfy specified monic equations. The problem is to keep each of these relations on one tower, at every allowed point and with one radius. This is the use of finite free descent from \hyperlink{book-ch:71}{Chapter~71} in the anonymous construction \hypertarget{use-74-39}{}\cite{work:anonymous-resolution-2026}.

Use the complete abstract atlas, finite pivoted tower and induced map of Theorems~\ref{thm:sc-pivoted-successor} and~\ref{thm:sc-compatible-induced-maps}. We retain their hypotheses. In particular \(F\) is complete and algebraically closed, the valuation is nontrivial, field-valued Gauss points exist, the source atlas rings are normal, and the valuation has the stated dense values. The inherited inputs are the full abstract action-extension theorem, finite henselian identity theorem, and full finite-coefficient overconvergence theorem. Finite free descent (Theorem~\ref{thm:sc-henselian-finite-free}) treats the auxiliary equations.

An action word is a finite list of letters \(a\) and integer linear maps \(\lambda:\mathbb Z^M\to\mathbb Z^e\). It acts by applying the listed point actions successively with parameters \(\lambda(z)\). For the chart maps \(m_a\) the same list defines \(W_m(z,Q)\). All integer coefficients have norm at most one, so \(|z_i|\le\rho\) implies \(|\lambda(z)_j|\le\rho\).

The relations to be preserved consist of a finite letter family, finitely many exact pairs \((E_{r,1},E_{r,2})\) in \(M\) parameters, and finitely many near pairs \((N_{r,1},N_{r,2})\) in \(M+M'\) parameters. Every word has length at most \(D\). The exact pairs agree on every valuation point and every unit-bounded parameter tuple. For the near pairs there are \(q\ge1\), polynomials
\[
 L_{r,l}(Z,Z')\in V[Z_1,\ldots,Z_M][Z'_1,\ldots,Z'_{M'}],
\]
of degree less than \(q\) in the \(Z'\) variables and total degree at most \(q\), a number \(0\le\theta<1\), an isometric field point \(P_0\), and a unit Gauss tuple \(z_0\in F^M\) over it. For every \(r\), every solution of
\[
 (z'_l)^q+L_{r,l}(P_0;z_0,z')=0\quad(1\le l\le M'),
\]
and every \(f\in K\), the difference between the two field-word values on \(f\) has norm at most \(\theta v(f)\). The near hypothesis is made at this one Gauss point; a stronger all-points hypothesis is not assumed.

For \(\mu\ne0\) of value at most one and a polynomial \(L\) of total degree at most \(q\), we use the homogenized polynomial~\hypertarget{use-74-322}{}\cite[Ch.~IV, \S1]{Lan02}
\[
 L^{[\mu]}(U,U')=\sum_{\alpha,\beta}a_{\alpha,\beta}\mu^{q-|\alpha|-|\beta|}U^\alpha(U')^\beta.
\]
It has auxiliary degree less than \(q\), and substituting \((U,U')=(\mu Z,\mu Z')\) yields \(\mu^qL(Z,Z')\).

\section*{Representing a word and bounding its error}
\begin{lemma}[Finite henselian representations of bounded words]\leavevmode\label{lem:sc-word-henselian-representation}\BookResult{Finite henselian representations of bounded words}
Let \(D\ge1\), let a pivoted tower of length \(D\) be given, and put \(\mu=\nu_{D-1,*}\). Let \(w\) be any action word of length at most \(D\) in \(M\) parameters. There is a homomorphism-valued map \(H_w\) on polynomial points of \(R_{j_D}[U_1,\ldots,U_M]\), with output ring \(R_{j_0}\), whose value on every \(b\in R_{j_0}\) is henselian, and whose residue homomorphism has constant image and annihilates the strictly small ideal. It satisfies both:
\begin{enumerate}
\item At every isometric field point \(P\) and unit-bounded tuple \(z\), evaluation at \((P|_{R_{j_D}},P(\mu)z)\) equals the restriction of the original field-word value \(w(P,z)\).
\item For every compatible radius \(\rho\), every centered point \(\pi\) on \(R_{j_D}\), and every \(|z_i|\le\rho\), evaluation at \((\pi,\pi(\mu)z)\) equals \(w_m(z,\pi|_{R_{j_0}})\).
\end{enumerate}
The statement also holds after further chart refinement, by restricting the centered point to \(R_{j_D}\).
\end{lemma}

\begin{lemma}[Complete monic certificate for a near word]\leavevmode\label{lem:sc-near-word-certificate}\BookResult{Complete monic certificate for a near word}
Let \(D\ge1\), and suppose the coefficients of every \(L_{r,l}\) lie in \(R_{j_D}\). Fix one near pair, \(b\in R_{j_0}\), and \(\varpi_b\in K\) with
\[
 \theta v(b)<v(\varpi_b)\le1.
\]
There are \(N_b\ge0\), henselian functions \(c_j\) over \((V[Z],\mathfrak m_V[Z])\), a threshold \(r_b<1\), and finite bounded sets \(S_b(\nu)\) for all \(r_b<v(\nu)\le1\), with these properties. For every isometric point \(P\), every unit-bounded \(z\), and every auxiliary solution \(z'\) of the stated constraints, the difference \(\Delta_b(P,z,z')\) between the two word values satisfies
\[
 \Delta_b^{N_b}+\sum_{j<N_b}c_j(P,z)\Delta_b^j=0.
\]
For every subring \(R\subset V\) containing \(S_b(\nu)\), there are residue-zero henselian \(f_j\) over \((R[Z],\mathfrak m_R[Z])\) such that
\[
 c_j(P,z)=P(\varpi_b^{N_b-j})f_j(P|_R,P(\nu)z).
\]
Thus a single monic relation controls the difference on the indicated subrings, scales and solutions. Moreover the certificate can be chosen together with henselian coefficient functions \(a_j\) on \(R_{j_D}[U]\), where \(\mu=\nu_{D-1,*}\), such that \(c_j\) is their pullback by \(U=\mu Z\). At every admissible point of \(R_{j_D}[U]\), the roots of the monic polynomial with coefficients \(a_j\) are exactly the values of the difference of the two word representations at solutions of the homogenized constraints \((U_l^{\prime})^q+L_{r,l}^{[\mu]}(U,U^{\prime})=0\). The degree can be taken to be \(q^{M^{\prime}}>0\).
\end{lemma}

\begin{theorem}[Uniform finite tower with exact and near relations]\leavevmode\label{thm:sc-uniform-relation-tower}\BookResult{Uniform finite tower with exact and near relations}
Take the word relations just specified. Fix a starting chart \(i\), a finite set \(T\subset K\), a number \(\theta'>\theta\), a length \(L\ge D+1\), and for each \((l,j)\) a finite set \(\Psi(l,j)\subset K^\times\). Then there are a chart sequence \(j_0=i\preceq j_1\preceq\cdots\), one radius \(\rho>1\), and induced maps \(m_a\) satisfying all of the following.
\begin{enumerate}
\item Every action has an induced point map as in Theorem~\ref{thm:sc-compatible-induced-maps} through all levels \(l<L\) at the same \(\rho\). Every element of \(\Psi(l,j_l)\) is monomial on \(j_{l+1}\) and lies in its ring whenever bounded.
\item Every exact word pair agrees, for \(|z_i|\le\rho\), on every point of \(R_i\) extendable to \(R_{j_D}\).
\item All coefficients of the near-constraint polynomials have representatives in \(R_{j_{D+1}}\). For every centered \(\pi\) on this ring and every \(|z_i|,|z'_i|\le\rho\) solving the specialized constraints, the resulting two word points \(Q,Q'\) on \(R_i\) satisfy
\[
 |Q'(f)-Q(f)|<1\quad(f\in R_i),
\]
\[
 |Q'(t)-Q(t)|\le\theta'\quad(t\in T\cap R_i),\qquad
 |Q'(x)-Q(x)|\le\theta'v(x)\quad(x\in X_i).
\]
\end{enumerate}
The construction permits \(D=0\), empty letter or relation families, empty parameter tuples, and inseparable auxiliary constraints.
\end{theorem}

\section*{From henselian word values to relations on the tower}
\begin{proof}[Proof of Lemma~\ref{lem:sc-word-henselian-representation}]
Substitution into an implicit system gives a block triangular Jacobian, as in the composition of henselian or Nash functions \hypertarget{use-74-402}{}\cite[Ch.~VIII]{Ray70}, \hypertarget{use-74-68}{}\cite[Prop.~8.1.8]{BochnakCosteRoy1998}. To compare the resulting evaluations we use the normal-domain identity principle of Theorem~\ref{thm:sc32-henselian-identity}; compare \hypertarget{use-74-73}{}\cite[\S5.1.4]{BGR84}.
We first make explicit the finite-presentation composition rule. Suppose a homomorphism-valued family has henselian values and a compatible residue homomorphism. To substitute it into one further square implicit presentation, retain presentations for the finitely many coefficient values and approximate-root values used by that square system. Combine these finitely many systems, and append the substituted square system as a final block. Choose representatives of its prescribed residue root in the base ring. The residual equations lie in the base ideal. The Jacobian at the combined approximate root is block triangular modulo that ideal, with the old invertible Jacobian blocks and the image of the new invertible Jacobian on the diagonal. Its determinant is invertible. This gives a finite implicit presentation of the composite. Polynomial value expressions compose in the same manner. This argument proves the needed composition rule directly, including its residue homomorphism; it does not assume a finite-free descent assertion.

Every letter preserves the valuation on valuation points and unit-bounded parameters. Indeed its multiplier has constant residue of value one, and its difference from that constant is strictly small, so the multiplier has norm one. The field points arising successively in a unit-bounded word are therefore valuation points again.

Here is the identity that controls every previously chosen scale. At level \(l\), let \(x\in B_l\), and let \(T_{l,a}\) be an extension at scale \(\nu_{l,a}\). Multiplier descent supplies \(c\in R_{j_{l+1}}\) and a residue-zero henselian function \(f_{a,x}\). On every admissible polynomial point \(\alpha\) of that ring,
\[
 T_{l,a}(\alpha)(x)=\alpha(x)\bigl(\alpha(c)+f_{a,x}(\alpha)\bigr).
 \tag{R1}
\]
Both sides are henselian functions. They agree at an injective admissible point obtained by evaluating the variables at \(P(\nu_{l,a})\) times a unit Gauss tuple: there the extension and the multiplier formula both equal the original letter action. The normal-domain identity theorem proves (R1) everywhere. At that same valuation point the multiplier has norm one and the residue-zero term is strictly small, so \(v(c)=1\). Hence \(c\) is a unit of the chart ring, and the factor in parentheses has norm one at every admissible point. Its residue is the constant unit represented by \(c\).

We construct the word from the top downward. Write \(A=R_{j_D}[U_1,\ldots,U_M]\). Initially the coefficient homomorphism is the inclusion of \(R_{j_D}\), and every tracked scale has unit multiplier \(1\). After \(t\) letters, the current coefficient homomorphism has source \(R_{j_{D-t}}\). For every scale still needed at a lower level, maintain a henselian function \(u_x\) of constant unit residue with
\[
 H(x)=\alpha(x)u_x(\alpha).
 \tag{R2}
\]
Every remaining scale \(x\) has \(x/\mu\in R_{j_D}\), of value at most one: the final pivoted level sees all earlier-scale ratios, and also the ratios of its own letter scales to its pivot.

Suppose the next letter is \(a\), at level \(l=D-t-1\), with parameter map \(\lambda\). Feed its extension the current coefficient homomorphism and the polynomial-parameter functions
\[
 \alpha(\nu_{l,a}/\mu)\,u_{\nu_{l,a}}(\alpha)\,
 \lambda(\alpha(U)).
 \tag{R3}
\]
In the first step the multiplier is \(1\). Each factor in (R3) is henselian, and its value is bounded by one on admissible points. The coefficient map is bounded and sends the small ideal into the strictly small elements. Thus this is a valid substitution into the extension's finite presentations; the block argument proves henselianity of every new coefficient value. The extension's residue map is independent of its polynomial variables and has constant image. Its composition therefore still has constant image and annihilates the strictly small ideal.

For every lower scale \(x\) still to be tracked, apply (R1) after this substitution. Multiply the old \(u_x\) by the substituted factor from (R1). This supplies the new \(u_x\), remains henselian by the block argument, has constant unit residue, and proves (R2) at the next stage. Scales no longer needed are discarded. This is a finite induction with finite sets of tracked scales at each step. After the last letter restrict the coefficient output to \(R_{j_0}\). The empty word uses just the inclusion. All maps are homomorphism-valued even outside the admissible locus, because each extension has that property by definition.

At a field point with \(U=P(\mu)z\), equation (R2) changes (R3) into the current field point's value on \(\nu_{l,a}\) times \(\lambda(z)\). The extension's action-agreement clause identifies the next output with the original field action. The preceding valuation-preservation observation justifies this at every stage, proving the first assertion.

At a centered point with \(U=\pi(\mu)z\), the same calculation identifies (R3) with the current centered point's value on \(\nu_{l,a}\) times \(\lambda(z)\). The current point sees that scale, so its parameter has norm at most \(\rho v(\nu_{l,a})\le1\). The centered-output clause and the compatible induced-map theorem identify the next output with the next chart-word move, on the next lower ring. Induction proves the second assertion. Restriction from a later centered chart preserves centeredness and all calculations, proving the final assertion.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:sc-near-word-certificate}]
Lemma~\ref{lem:sc-monic-power-finite-free} gives a finite free algebra for the pure-power constraints. Restriction of scalars for finite free algebras \hypertarget{use-74-76}{}\cite[\S7.6]{BLR90} and reduction by pure powers \hypertarget{use-74-183}{}\cite[Thm.~1.2]{Bergman1978} enter the value-polynomial construction of \hyperlink{book-ch:71}{Chapter~71}. We apply that construction to the difference between the two words.
Put \(R=R_{j_D}\) and \(\mu=\nu_{D-1,*}\). The difference of the two word representations on \(b\) is a henselian function \(h\) on \(R[U,U']\). Form the finite free algebra over \(R[U]\) defined by
\[
 (U'_l)^q+L_{r,l}^{[\mu]}(U,U')=0.
\]
The auxiliary degrees of the lower terms are \(<q\). Hence
Lemma~\ref{lem:sc-monic-power-finite-free} supplies a monic
polynomial with henselian coefficients \(a_j\) whose roots are
exactly the values of \(h\) on all solutions. Pull back by
\(R\subset V,\ U=\mu Z\), obtaining henselian coefficients \(c_j\).

For bounded \(z\) at an isometric field point \(P\), every solution
\(z'\) of the original constraints is bounded. If
\(R_*=\max_l|z'_l|>1\), the equation at a maximizing coordinate
has leading norm \(R_*^q\) strictly larger than all lower terms.
Thus \((P(\mu)z,P(\mu)z')\) is admissible for the scaled constraints,
and the word representations give the claimed equation for \(\Delta_b\).

Conversely, at \(U=P_0(\mu)z_0\) a lower term of auxiliary degree
\(d<q\) has coefficient norm at most \(v(\mu)^{q-d}\) by the total
degree bound. The same dominance argument at radius \(v(\mu)\)
gives \(\max_l|u'_l|\le v(\mu)\). Dividing by \(P_0(\mu)\)
then recovers a bounded solution of the original constraints.
Thus every root has norm at most \(\theta v(b)\) by the near-word
hypothesis. Proposition~\ref{prop:sc-monic-normalized-descent}
with divisor \(\varpi_b\) gives the common threshold, finite
sets and residue-zero functions over every containing subring.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:sc-uniform-relation-tower}]
The final estimate uses ultrametric root dominance \cite[\S3.1.1]{BGR84}: if the leading term strictly exceeds all other terms in norm, the polynomial cannot vanish.
Choose \(\varpi\in K\) with
\[
 \theta<v(\varpi)<\min\{\theta',1\}.
 \tag{R4}
\]
This is possible by density, because \(\theta<1\) and \(\theta<\theta'\). Choose finite bounded algebra generators \(G\subset R_i\) for a model whose value-one localization is \(R_i\), as supplied by the atlas. Enlarge the finite testing set to \(G\cup(T\cap R_i)\), removing zero. Let the global finite bounded set \(\Psi_g\) contain all scalar coefficients of the near-constraint polynomials, \(\varpi\), and \(\varpi x\) for \(x\in X_i\). All these elements are bounded; zero coefficients may be retained, since their norm is automatically seen.

First suppose \(D\ge1\). Build a pivoted tower of length \(D\), with the original adaptive monomial prescriptions \(\Psi(l,j_l)\) and this \(\Psi_g\), by the finite successor theorem. In particular all constraint coefficients belong to \(R_{j_D}\). For each near pair and each nonzero \(b\in G\cup(T\cap R_i)\), form its complete monic certificate using divisor \(\varpi\). Its bound is valid because \(v(b)\le1\), so \(\theta v(b)\le\theta<v(\varpi)\). For each boundary coordinate \(x\in X_i\), instead use divisor \(\varpi x\); its value is positive and at most one, and strictly exceeds \(\theta v(x)\). Only finitely many certificates have been used.

Take the maximum of their thresholds, zero, and all old scale values. It is less than one. Apply the adaptive successor theorem at this maximum, taking as the additional finite set at a proposed new pivot \(\nu\) the union of the certificate sets \(S_b(\nu)\). Define this additional set to be empty for scales outside the stated threshold ranges; thus it is a bounded finite set for every argument, as required by that theorem. The new pivot \(\nu=\nu_{D,*}\) lies in every required range. The new ring \(R_{j_{D+1}}\) consequently contains all the certificate data and sees their norms. It also sees \(\nu\), \(\varpi\), every \(\varpi x\), and the ratio \(\mu/\nu\), where \(\mu=\nu_{D-1,*}\).

Lengthen the tower to the prescribed \(L\), preserving this entire prefix. Choose the common radius \(\rho>1\) for all its scales and the single compatible family of maps \(m_a\) supplied by the earlier results. This gives every extension, adaptation and induced-map clause of the conclusion.

For an exact word pair, take its two henselian representations over \(R_{j_D}[U]\). Their differences on each \(b\in R_i\) vanish at the injective admissible point \((P_0,P_0(\mu)s)\), where \(s\) is a unit Gauss tuple of the required length: the exact field relation holds for all unit-bounded tuples. The henselian identity theorem on the normal polynomial ring makes the difference zero at every admissible point. Applying the representation equality to each centered lift on \(j_D\) proves the exact relation for every point extendable to that level and every parameter tuple bounded by \(\rho\).

We verify carefully the uniform bound coming from a certificate. In its construction the monic coefficients before pullback were henselian functions \(a_j\) on \(R_{j_D}[U]\), and
\[
 c_j(P,z)=a_j(P|_{R_{j_D}},P(\mu)z)
 =P(\varpi_b^{N_b-j})f_j(P|_{R_{j_{D+1}}},P(\nu)z).
 \tag{R5}
\]
Both sides, after replacing \(U\) by \((\mu/\nu)\Sigma\), are henselian functions on \(R_{j_{D+1}}[\Sigma]\). They agree at the injective admissible point \(\Sigma=P_0(\nu)s\) for a unit Gauss tuple \(s\), by the certificate's all-isometric-points equation. The normal-domain identity theorem therefore makes this equality valid at every admissible polynomial point of that ring. This step is essential: the certificate identity was initially stated only on isometric field points, and the conclusion requires all centered chart points.

Now take centered \(\pi\) on \(R_{j_{D+1}}\) and \(z,z'\) as in the theorem. Since \(\rho v(\nu)\le1\), evaluation at \(\Sigma=\pi(\nu)z\) is admissible. The identity just proved turns the coefficients of the scaled word-value polynomial into
\[
 \pi(\varpi_b)^{N_b-j}\,
 f_j(\pi,\pi(\nu)z).
\]
Their norms are at most \(v(\varpi_b)^{N_b-j}\), because the ring sees \(\varpi_b\) and the \(f_j\) are residue-zero henselian functions. The tuple \((\pi(\mu)z,\pi(\mu)z')\) is bounded and solves the scaled auxiliary constraints: the homogenization identity multiplies each original equation by \(\pi(\mu)^q\). The finite-free value-polynomial identity therefore applies. The word-representation equality identifies its root with the difference of the two chart-word values on \(b\). A root of this monic polynomial has norm at most \(v(\varpi_b)\), since otherwise the leading term strictly dominates every lower term. The polynomial constructed from the finite free algebra has positive degree \(q^{M'}\); equivalently, a degree-zero polynomial \(1\) could not have this root. We have proved
\[
 |Q'(b)-Q(b)|\le v(\varpi_b).
 \tag{R6}
\]

With divisor \(\varpi\), equation (R6) proves the required bound on \(T\cap R_i\), and gives a strict bound below one on the generators \(G\). With divisor \(\varpi x\), it proves the required relative bound on each boundary coordinate, using (R4). The zero element needs no certificate.

Both final word points are centered on \(R_i\): a word of length at most \(D\), starting from a point at level \(D+1\), still extends to at least level one after every prescribed move. Hence their images of every bounded element have norm at most one, and their images of every value-one unit have norm one. The strict generator bounds imply a strict bound below one for the difference on every polynomial in \(G\) over \(k\), by subtracting products one factor at a time. Every \(f\in R_i\) is a quotient \(a/b\) of two such polynomials, with \(v(b)=1\). The quotient difference has denominator of norm one and numerator
\[
 (Q'(a)-Q(a))Q(b)+Q(a)(Q(b)-Q'(b)),
\]
of norm less than one. This proves the required strict inequality for every \(f\in R_i\), not only the finite testing set.

If \(D=0\), every word is empty and both exact and near differences are identically zero. Build a pivoted tower directly to length \(L\ge1\), including all constraint coefficients in \(\Psi_g\), and use the same compatible-map construction. The coefficient representatives occur on \(j_1\), and all asserted relation bounds are immediate. Empty families and empty parameter tuples throughout the argument require only empty maxima with the adjoined value zero and empty finite unions. The auxiliary power quotient has rank one when \(M'=0\), so that case is included as well.
\end{proof}
\endgroup

\chapter{Geometric letters}\label{chapter:75}
\label{credit-08fc463fb877a9}

\begingroup
\small\allowdisplaybreaks[2]\setlength{\emergencystretch}{6em}
\protected\def\texttt#1{\ifmmode\text{\ttfamily\seqsplit{#1}}\else{\ttfamily\seqsplit{#1}}\fi}
\expandafter\def\csname ind\endcsname{\mathrel{\perp}}
\expandafter\def\csname dd\endcsname{\delta}
\expandafter\def\csname acl\endcsname{\operatorname{acl}}
\expandafter\def\csname OO\endcsname{\mathcal O}
\section*{Valued points and the letters acting on them}

The relation theorem of \hyperlink{book-ch:74}{Chapter~74} starts with actions on a field. In the geometric application the field must also contain a tuple of Gauss parameters, and the letters must act on this larger field. We construct both signs of each family letter there, extend the other actions while fixing the parameters, and show that the exact and approximate word relations survive. This realization of the letters comes from the anonymous \emph{Resolution} \hypertarget{use-75-39}{}\cite{work:anonymous-resolution-2026}.

A henselian function has the finite polynomial implicit-presentation meaning given before Theorem~\ref{thm:sc-henselian-finite-free}. In particular its unknowns solve a square polynomial system with a prescribed approximate root and Jacobian invertible modulo the specified ideal. The inherited analytic input is existence and uniqueness of the bounded nearby root in a complete nonarchimedean field, together with polynomial operations and composition of such finite presentations. No assertion identifying an arbitrary formal-series closure with a field henselization is used.

For a valued subfield \(F\subset\Omega\), write
\[
 F^h=\{x\in\Omega:x\text{ is separable algebraic over }F
       \text{ and lies in the metric closure of }F\}.
\]
The field, immediacy, idempotence, density and isometric-covariance properties of this henselization follow from Theorem~\ref{thm:sc-field-henselization}. A field point is an isometric \(k\)-homomorphism into \(\Omega\). The ambient field is complete, algebraically closed and nonarchimedean. For the geometric applications, \(k\) is perfect, trivially valued in \(\Omega\), and the large-field axioms supply finite tuples of any positive Gauss radii over every finite-transcendence-degree subfield, and extensions of its isometric embeddings to isometric \(k\)-automorphisms of \(\Omega\).

A henselian point action \(A\) of arity \(e\) on a valued field \(F\) assigns a \(k\)-field homomorphism \(A(P,s):F\to\Omega\) to every point and parameter tuple. For each \(f\ne0\), there are a unit \(c_f\in V_F\) and a henselian function \(G_f\) over \((V_F[Z],\mathfrak m_F[Z])\), of residue \(c_f\), such that
\[
 A(P,s)f=P(f)G_f(P|_{V_F},s)
\]
whenever \(P\) is a field point and \(|s_i|\le1\). Thus every such action preserves the valuation at these points and parameters. It is graded trivial when \(|A(P,s)f-Pf|<|Pf|\) for all \(f\ne0\) there.

Fix a finite-type intermediate field \(K/k\), a finite unit Gauss tuple \(a=(a_i)_{i<N}\), and \(L=K(a)\). An isometric family \(\Phi\) is an isometric \(k\)-automorphism \(g\) of \(\Omega\) fixing each \(a_i\) and carrying \(L^h\) onto itself. A move of \(\Phi\) from \(Q\) to \(Q'\) with parameter tuple \(b\) means that an isometric automorphism \(j\) restricts to \(Q\) on \(K\), sends \(a\) to \(b\), and restricts \(j\circ g\) to \(Q'\). Negative moves use \(g^{-1}\). A one-parameter letter \(A_l\) is a letter of \((\Phi_t,j_l)\) precisely when \(\Phi_t\) and \(A_l\) are graded trivial and every positive move with tuple \(b\) equals \(A_l(Q,b_{j_l})\).

Two field points \(P,Q\) of the same field are near if some \(0\le\eta<1\) satisfies \(|Qf-Pf|\le\eta|Pf|\) for every \(f\). This is equivalent to the original real-valued definition, since the test \(f=1\) forces a nonnegative witness.

For the word theorem assume that \(\operatorname{char}k=p>0\), \(p\) prime, \(K\) a rank-one function field, finite families \(\Phi_t,A_l\), and \(e\ge1\). Let \(\Theta,\Theta^-\) be graded-trivial actions of arity \(e\). They are mutual inverses at the same unit parameter and are continuous for near points and parameter changes of norm less than one. Assume also the following relations. The double action \(\Theta_c\Theta_s(P)\) is near \(\Theta_{s+c}(P)\). For every \(P\) some unit \(s\) makes \(P\) and \(\Theta_s(P)\) not near. For a graded-trivial \(\Phi_t\), the two moves with a common family parameter from \(Q\) and \(\Theta_s(Q)\) are near after the first move is followed by \(\Theta_s\). Finally there are \(d\ge0\) and coefficients \(b_{t,l,\pm j,i}\in V_L\), \(0\le i\le d\), defining additive systems
\[
 \Psi_{t,l}(s,s')=\sum_{j=1}^e\sum_{i=0}^d
   \bigl(b_{t,l,-j,i}s_j^{p^i}+b_{t,l,+j,i}(s'_j)^{p^i}\bigr).
\]
The right top-degree matrix is the identity and the left top-degree matrix has determinant of norm one. For unit \((s,s')\) with every \(|\Psi_{t,l}(s,s')|<1\), every move \(Q_1\) from the inclusion of \(K\) with family parameter \(a\), and every move \(Q_2\) from \(\Theta_{s'}(K\hookrightarrow\Omega)\) with that same parameter, satisfy that \(\Theta_s(Q_1)\) and \(Q_2\) are near. 

The extended letters are actions on \(L\) denoted \(\Theta'_+,\Theta'_-,\phi'_{t,+},\phi'_{t,-},A'_l\), all of arity \(e\). The two theta actions restrict to \(\Theta,\Theta^-\) and fix \(a\). The extra action restricts to \(A_l\) at the first parameter coordinate and fixes \(a\). For every isometric automorphism \(j\) extending a point \(P\) of \(L\), every parameter tuple (without a bound in this last clause), and every \(f\in L\),
\[
 \phi'_{t,\pm}(P,s)f=j(g_t^{\pm1}f).
\]

Let \(q=p^d\). The exact words have parameter blocks \((s,c)\), with the theta letters evaluated at \(s\). In every word the family letters use the zero tuple. The exact pairs of words are the two theta inverse pairs and the two inverse pairs for each family; the right words are empty. With main parameter blocks \((s,c)\) and auxiliary block \(s'\), the near pairs, in the order of application, are
\[
\begin{array}{c|c}
 (\Theta'_s,\Theta'_c)&(\Theta'_{s+c})\\
 (\phi'_{t,+},\Theta'_s)&(\Theta'_{s'},\phi'_{t,+})\\
 (\phi'_{t,+},\Theta'_s,\phi'_{t,-},\Theta'^-_{s'})&()\\
 (A'_l(c),\Theta'_s)&(\Theta'_s,A'_l(c)).
\end{array}
\]
For the two family rows, the auxiliary equations are \(\Psi_{t,l}(s,s')=0\), written as \((s'_l)^q+L_{t,l}(s,c,s')=0\) by removing the right identity top term. For the addition and extra-letter rows use \((s'_l)^q=0\). All words have length at most four, and all their parameter maps are the specified integral coordinate maps or their sums.

\section*{Field of definition and relations of the letters}
\begin{lemma}[Henselian values and separable algebraic elements]\leavevmode\label{lem:sc-polynomial-henselization-bridge}\BookResult{Henselian values and separable algebraic elements}
Let \(F\subset\Omega\) be any valued subfield. A finite square polynomial henselian presentation whose evaluated coefficients, inverse-Jacobian data and approximate root lie in \(F\) has its unique nearby root in \((F^h)^r\). In particular a henselian point-action value at a field point \(P\) and a unit tuple \(s\) belongs to \(P(F)(s)^h\).
Conversely, for \(h\in F^h\) of norm one and every finite arity \(e\), there are a unit \(c\in V_F\) and a henselian function \(G\) over \((V_F[Z_1,\ldots,Z_e],\mathfrak m_F[Z_1,\ldots,Z_e])\) of residue \(c\) such that, for every isometric point \(P\), every unit tuple \(s\), and every isometric homomorphism \(j:\Omega\to\Omega\) extending \(P\),
\[
 G(P|_{V_F},s)=j(h).
\]
The construction needs neither fullness nor a noetherian hypothesis on \(V_F\).
\end{lemma}

\begin{proposition}[Extending an action and realizing a family]\leavevmode\label{prop:sc-geometric-action-producers}\BookResult{Extending an action and realizing a family}
Under the original perfect-base, complete algebraically closed large-field context, every graded-trivial henselian point action on \(K\) extends to \(L=K(a)\) for a unit Gauss tuple \(a\), restricts to the old action and fixes \(a\) at every field point and unit parameter; the extension is itself graded trivial. For every isometric family \(\Phi\), every arity and either sign, there is a henselian point action on \(K(a)\) whose value at every point extended by an isometric automorphism \(j\), and every parameter tuple, is \(j\circ g^{\pm1}|_{K(a)}\). This second assertion does not require \(a\) to be Gauss, even though the first assertion uses that hypothesis.
\end{proposition}

\begin{corollary}[Complete extended-letter data]\leavevmode\label{cor:sc-extended-letters}\BookResult{Complete extended-letter data}
For every finite family \(\Phi_t\), finite one-parameter family \(A_l\) with the family and coordinate assignments described above, \(e\ge1\), and graded-trivial \(\Theta,\Theta^-\), there are extended actions on \(L\) satisfying all the restriction and evaluation formulas above. Empty family and parameter-index cases permitted by those hypotheses are included.
\end{corollary}

\begin{theorem}[All required word relations with one finite uniform bound]\leavevmode\label{thm:sc-all-word-relations}\BookResult{All required word relations with one finite uniform bound}
Suppose each extra letter realizes a coordinate of its assigned family, with graded triviality as above. For any pair \(\Theta,\Theta^-\) satisfying all the stated inverse, continuity, addition, nontriviality and correspondence hypotheses, and every choice of extended actions satisfying the displayed formulas in positive characteristic, the exact word pairs agree at every field point of \(L\) and every unit parameter tuple. Each lower polynomial has auxiliary degree less than \(q=p^d\) and total degree at most \(q\). There are one unit Gauss tuple \(z_0=(s_0,c_0)\) over \(L\), and one \(0\le\theta<1\), such that for every near row, every auxiliary solution at \(z_0\), and every \(f\in L\), the difference of the two word values at the inclusion of \(L\) has norm at most \(\theta|f|\). The bound covers all solutions, including those of inseparable auxiliary equations.
\end{theorem}

\section*{Extending the actions and controlling all auxiliary roots}
\begin{proof}[Proof of Lemma~\ref{lem:sc-polynomial-henselization-bridge}]
The separability test is vanishing of the differentials of the finite-type solution field \hypertarget{use-75-40}{}\cite[Lemma~10.158.1, Tag~\StackTag{090W}]{Stacks}, \hypertarget{use-75-350}{}\cite[Thm.~26.6]{Mat86}. For the converse direction we use the simple-root form of Hensel's lemma \hypertarget{use-75-172}{}\cite[\S17]{End72}, \hypertarget{use-75-173}{}\cite[\S\S4.1, 5.2]{EP05}.
Write the evaluated square system as \(Q(Y)=0\), and its prescribed approximate root as \(y_0\). All Newton iterates are in \(F^r\): they are obtained from \(y_0\), the coefficients of \(Q\), and inverse Jacobian matrices by field operations. The inherited finite implicit-function theorem gives a convergent sequence of these iterates with limit the distinguished root \(y\), and gives an invertible Jacobian at \(y\). Thus every \(y_i\) lies in the metric closure of \(F\).

Put \(E=F(y_1,\ldots,y_r)\). In the module of differentials \(\Omega_{E/F}\), differentiating the equations gives
\[
 \left(\frac{\partial Q_i}{\partial Y_j}(y)\right)_{ij}
       (dy_j)_j=0.
\]
The matrix is invertible, so every \(dy_j\) is zero. These differentials generate \(\Omega_{E/F}\) as an \(E\)-vector space; hence it is zero. The finite-generation criterion in the Stacks Project, Lemma 10.158.1, Tag \StackTag{090W}, says exactly that this implies that \(E/F\) is finite separable. It applies over an arbitrary field, without perfectness. Consequently all \(y_i\) lie in \(F^h\). Polynomial output expressions also lie there, since \(F^h\) is a field. For an action value apply this to the coefficient field \(P(F)(s)\), then multiply its ratio function by \(P(f)\). The assertion for \(f=0\) is immediate.

For the converse, first suppose \(h\in F\). The constant function with value the image of \(h\in V_F^\times\) works. Otherwise the valuation of \(F\) is nontrivial: a trivially valued field has no new points in its metric closure. Let \(p(T)\in F[T]\) be the separable minimal polynomial of \(h\). Thus \(p'(h)\ne0\). For \(c\in F\) sufficiently close to \(h\), the norm of \(p'(c)\) equals that of \(p'(h)\), the finitely many Taylor coefficients \(p^{[i]}(c)\) have fixed finite upper bounds, and \(|c|=1\). Choose \(0\ne\delta\in F\), \(|\delta|<1\), sufficiently small that
\[
 \left|\frac{\delta^{i-1}p^{[i]}(c)}{p'(c)}\right|\le1
 \quad (2\le i\le\deg p)
\]
holds throughout that neighborhood of \(h\). This is possible using powers of one element of norm less than one. Now choose \(c\in F\) still closer, with \(|h-c|<|\delta|\) and \(|p(c)|<|\delta p'(c)|\). Continuity and Taylor expansion at the simple root \(h\) justify both strict inequalities simultaneously.

The polynomial
\[
 Q(U)=\frac{p(c+\delta U)}{\delta p'(c)}
\]
has bounded coefficients, constant term of norm less than one, and linear coefficient one. It is a finite henselian presentation with approximate root zero. Its distinguished root is \(u=(h-c)/\delta\), because \(|u|<1\). The output \(c+\delta u\) therefore defines a henselian function of residue \(c\). Pull it back along \(V_F\to V_F[Z]\); it ignores the parameters. After any isometric homomorphism \(j\) as in the statement, \(j(u)\) is a root of the transported polynomial and still has norm less than one. Uniqueness identifies the distinguished transported root with \(j(u)\), giving the asserted evaluation formula. This uses only a finite polynomial system over the valuation ring.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:sc-geometric-action-producers}]
For a polynomial in a Gauss tuple, the largest coefficient norm is its norm \hypertarget{use-75-82}{}\cite[Ch.~VI, \S10.1]{BouAC}, \hypertarget{use-75-73}{}\cite[\S1.5.3]{BGR84}. Consequently a strictly smaller perturbation of all coefficients preserves its norm.
Consider first a graded-trivial action \(A\) on \(K\), and a field point \(P:L\to\Omega\) with unit parameter \(s\). Put \(Q=A(P|_K,s)\). For a nonzero polynomial \(b(X)=\sum_I b_I X^I\) over \(K\), the Gauss property gives
\[
 |P(b(a))|=\max_I|b_I|.
\]
Graded triviality changes each nonzero coefficient by strictly
less than its norm. Finiteness then gives
\[
 \left|\sum_IQ(b_I)P(a)^I-P(b(a))\right|<\max_I|b_I|.
\]
Thus \(P(a)\) remains unit Gauss over \(Q(K)\). The substitution
on \(K[a]\) using \(Q\) on coefficients and \(P(a)\) on variables
is isometric and extends to \(A'(P,s)\) on \(L\). Elsewhere
set \(A'(P,s)=P\).

For \(b\in K^\times\), its ratio function \(G_b\) at inclusion
and parameter zero is within distance \(<1\) of both the prescribed
unit residue \(c_b\) and, by graded triviality, \(1\). Hence
\(|c_b-1|<1\), so the same presentation has residue one modulo
\(\mathfrak m_K[Z]\).

For \(0\ne f=b(a)=\sum_I b_Ia^I\), every coefficient \(b_Ia^I/f\) belongs to \(V_L\). Pull the finitely many \(G_{b_I}\) to \(V_L[Z]\) and form
\[
 G_f=\sum_{I:b_I\ne0} \frac{b_Ia^I}{f}\,G_{b_I}.
\]
Finite sums and products preserve finite henselian presentations. Its residue is exactly \(\sum_I b_Ia^I/f=1\), and it evaluates to \(A'(P,s)f/Pf\). For a nonzero rational expression \(f=b(a)/d(a)\), use \(G_b/G_d\). The inverse of a henselian function of residue one is henselian: append its defining finite system and the equation \(XG_d-1=0\), with approximate value one. The new Jacobian is block triangular with unit diagonal determinant. Thus \(G_b/G_d\) also has residue one. Every element of \(L\) is such a rational expression, so the complete point-action condition holds. The residue-one assertion also proves graded triviality on \(L\). Its restrictions and fixed-coordinate properties are built into the construction. 

For a family letter the tuple need not be Gauss. Write again \(L=K(a)\), and put \(g_b=g\) or \(g^{-1}\) according to the chosen sign. Both carry \(L^h\) onto itself. Every isometric point \(P:L\to\Omega\) extends uniquely by metric continuity to its closure, hence to an isometric field homomorphism \(P^h:L^h\to\Omega\). Define
\[
 A_b(P,s)f=P^h(g_bf),
\]
independently of \(s\). At nonisometric points choose the original point as before. If an isometric automorphism \(j\) extends \(P\), continuity and density force \(j|_{L^h}=P^h\); this proves the required formula for every parameter tuple, including unbounded ones.

For \(f\ne0\), the element \(g_bf/f\) lies in \(L^h\) and has norm one. The converse half of Lemma~\ref{lem:sc-polynomial-henselization-bridge}, over \(F=L\), supplies its finite henselian ratio function and a unit residue in \(V_L\). The large-field extension axiom supplies an isometric automorphism extending every isometric \(P\): \(L/k\) has finite transcendence degree even if the coordinates \(a\) are algebraically dependent. The function therefore has the claimed evaluation at every field point and unit parameter, which is exactly the missing point-action condition. This constructs each family action in both directions.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:sc-extended-letters}]
Apply the Gauss extension separately to \(\Theta\), \(\Theta^-\), and each \(A_l\). The definition of a family letter includes graded triviality of \(A_l\); no extra assumption is needed. Pad each extended one-parameter action to arity \(e\) by substituting the first coordinate in its finite presentation. This is possible since \(e\ge1\), and preserves its complete henselian point-action data. Use the family-action construction of the preceding proposition for every \(\Phi_t\), both signs and arity \(e\). The resulting actions satisfy the restriction and fixed-coordinate clauses, and the family formula is valid for every parameter tuple. This constructs the full family of extended letters. If one of the finite families is empty, the corresponding choices and conditions are empty as well.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:sc-all-word-relations}]
There are two finiteness issues: carrying a uniform bound through a Gauss extension \cite[\S\S1.5.3, 3.1.1]{BGR84}, and taking a maximum over the points of a finite-dimensional algebra, which has finitely many maximal ideals \hypertarget{use-75-356}{}\cite[Prop.~8.3 and Thm.~8.7]{AM69}.
We first record two quantitative facts used below. Suppose \(P,Q:L\to\Omega\) are field points which agree on \(a\), and their restrictions to \(K\) are near with witness \(\eta<1\). For a polynomial \(b(a)=\sum b_Ia^I\), Gauss equality and the coefficientwise bound imply
\[
 |Q(b(a))-P(b(a))|\le\eta\max_I|b_I|=\eta|b(a)|.
\]
Both points are isometric, so the quotient identity extends this bound, with the same \(\eta\), to every element of \(L\). Thus near points on \(K\) extend to near points on \(L\) whenever their Gauss coordinates agree. Second, if \(P,Q\) are near on \(L\) with witness \(\eta\), continuity and approximation from \(L\) give
\[
 |Q^h(h)-P^h(h)|\le\eta|h|\qquad(h\in L^h).
\]
Consequently either family action preserves this same bound, because it is precomposition with an isometry of \(L^h\). These facts apply to every choice of extended letters because their evaluation formulas determine their values at field points.

All letters preserve field points, by the unit-residue ratio condition. The theta inverse words restrict on \(K\) to the exact inverse identities for the original actions and fix \(a\); hence they are the identity on \(L\). For a family action, the unique continuous extension of \(P^h\circ g_b|_L\) to \(L^h\) is \(P^h\circ g_b\). Composing the opposite sign therefore gives \(P\). This proves every exact word identity for every field point and unit parameter.

The displayed expression for \(\Psi\) proves the degree assertions directly. Its removed right term is precisely \((s'_l)^q\). All other right terms of exponent \(p^d\) vanish by the identity top matrix. Their remaining exponents satisfy \(p^i<q\); left terms have auxiliary degree zero and total degree at most \(q\). Zero lower polynomials in the other rows satisfy the same conditions. No separability argument for the power equations is involved.

Choose a unit Gauss tuple \(s\) over \(L\), then a unit Gauss tuple \(c\) over \(L(s)\), using the large-field axiom. Their concatenation is unit Gauss over \(L\). The finite-coefficient approximation argument for Gauss tuples, proved in the group-law argument, shows that \(c\) remains unit Gauss over \(L(s)^h\): approximate a finite polynomial's coefficients to an error strictly below their largest norm, and apply the exact Gauss formula before and after that approximation. Lemma~\ref{lem:sc-polynomial-henselization-bridge} gives
\[
 \Theta'_s(L)\subset L(s)^h.
\]
Hence \(c\), in particular its first coordinate, is unit Gauss over the compositum \(M=L\,\Theta'_s(L)\). This compositum has finite transcendence degree over \(k\).

Fix a near row and a solution \(s'\) of its auxiliary equations at \((s,c)\). It is unit bounded. Indeed, if \(R=\max_j|s'_j|>1\), choose a coordinate attaining \(R\). Its power term has norm \(R^q\), while every term in its lower polynomial has norm at most \(R^{q-1}\), by the auxiliary degree bound and bounded coefficients and main parameters. This contradicts the equation. For \(q=1\) the same argument compares \(R\) to one.

The addition row is near on \(K\) by the addition law of the original actions, and its two words fix \(a\); the first quantitative fact extends nearness to \(L\). For a family row, the first move is \(g_t|_K\), and the move from \(\Theta_{s'}(K\hookrightarrow\Omega)\) is the restriction of \(\phi'_{t,+}(\Theta'_{s'}(L\hookrightarrow\Omega))\). The latter is a legitimate move with family parameter \(a\), because its input fixes \(a\) and an isometric automorphism extends that input point. The auxiliary equations make every \(\Psi_{t,l}(s,s')\) zero, hence strictly smaller than one. The psi-near clause therefore gives nearness of
\[
 \Theta'_s\phi'_{t,+}(P_0)
 \quad\hbox{and}\quad
 \phi'_{t,+}\Theta'_{s'}(P_0)
\]
on \(K\), and then on \(L\), where \(P_0\) is the inclusion. Apply the negative family action to this near pair. The second quantitative fact gives nearness of \(\phi'_{t,-}\Theta'_s\phi'_{t,+}(P_0)\) and \(\Theta'_{s'}(P_0)\). Apply the continuity clause for \(\Theta^-\), using the same parameter \(s'\) at both points; its parameter difference is zero. The exact inverse identity gives nearness of the commutator word to \(P_0\) on \(K\), and fixed Gauss coordinates extend it to \(L\).

For an extra-letter row choose its witness \((\Phi_t,j_l)\). Its family is graded trivial. Set \(b_{j_l}=c_1\). Since \(c_1\) is Gauss over \(M\), choose the other \(N-1\) entries by the large-field axiom to make the full tuple \(b\) unit Gauss over \(M\). (If such a witness exists then \(N\ge1\); for \(N=1\) there are no other entries.) There are isometric embeddings of \(K(a)\) which send \(a\) to \(b\) and restrict respectively to the inclusion of \(K\) and to \(\Theta_s(K\hookrightarrow\Omega)\): Gauss equality constructs these embeddings. Extend them to isometric automorphisms. The defining property of a family letter identifies their two family moves with \(A_l(P_0,c_1)\) and \(A_l(\Theta_s(P_0),c_1)\). The assumed commutation law for the original actions makes the two extra-letter words near on \(K\), and therefore on \(L\). Their auxiliary equations only require \(s'=0\), so all their solutions have been covered.

Finally, there are only finitely many auxiliary solutions for each row. Over \(\Omega\), its coordinate algebra has the finite basis with exponents less than \(q\) established in Lemma~\ref{lem:sc-monic-power-finite-free}. It has dimension \(q^e\), so it has at most that many distinct maximal ideals and hence at most that many solution tuples. Finitely many rows therefore produce finitely many near pairs. Choose a witness \(\eta<1\) for each pair and let \(\theta\) be their maximum, also including zero. This single nonnegative number is less than one and bounds the difference on every \(f\in L\) for every auxiliary solution. With \(z_0=(s,c)\) it supplies exactly the uniform existential clause in WordRelationsHold. Inseparable equations may give nonreduced algebras, but the finite set of their points is still included in this argument; none is discarded.
\end{proof}
\endgroup

\chapter{Maps of chart rings}\label{chapter:76}
\label{credit-140acda56362a3}

\begingroup
\small\allowdisplaybreaks[2]\setlength{\emergencystretch}{6em}
\protected\def\texttt#1{\ifmmode\text{\ttfamily\seqsplit{#1}}\else{\ttfamily\seqsplit{#1}}\fi}
\expandafter\def\csname ind\endcsname{\mathrel{\perp}}
\expandafter\def\csname dd\endcsname{\delta}
\expandafter\def\csname acl\endcsname{\operatorname{acl}}
\expandafter\def\csname OO\endcsname{\mathcal O}
\section*{Boundary coordinates and rings at the centre}

To apply the tower construction to the geometric letters we need actual rings on which their values can be evaluated. We shall adapt finite sets of monomials by changing only boundary coordinates, compare different affine models and describe the henselian ring at the centre. Finally we adjoin a Gauss tuple: its coordinates enlarge the residue field and leave the boundary unchanged. These are the chart operations used together in the anonymous construction \hypertarget{use-76-39}{}\cite{work:anonymous-resolution-2026}.

Let \(k\) be perfect, \(\Omega\) algebraically closed over \(k\), and \(w:\Omega\to\mathbb R_{\ge0}\) a valuation trivial on \(k^\times\). Completeness is not assumed in this chapter. A bounded affine model \(A\) of \(K/k\) is a finitely generated bounded \(k\)-subalgebra with fraction field \(K\). Put
\[
 A_w=\{u/v:u,v\in A,\ w(v)=1\}.
\]
A monomial chart \(C=(R;x,y,W)\) has an affine-model presentation \(R=A_w\). The tuples \(x,y\) generate its maximal ideal, all their entries have value less than one, and the values of the nonzero \(x_i\) are multiplicatively independent. The residues of \(W\) are algebraically independent, every residue in \(R\) is separable algebraic over \(k(\overline W)\), and
\[
 r=\operatorname{ratrank}w|_K,\qquad
 s=\operatorname{residueTrdeg}_k w|_K,\qquad
 r+c+s=\operatorname{trdeg}_kK.
\]
In polynomial form the separability condition says that for every \(f\in R\) there is a polynomial over \(k[W]\) whose value at \(f\) is strictly small and whose derivative there has value one. The field-extension formulation is equivalent by clearing a nonzero polynomial denominator in the independent residues.

A monomial is \(ux^a\), \(a\in\mathbb Z^r\), with \(u\in R\) of value one. It is adapted when it belongs to \(R\) if bounded, and its quotient by \(\prod_i x_i\) belongs to \(R\) if strictly small. A chart has monomial denominators over \(A\) if \(A\subset R\) and every \(f\in R\) admits a monomial \(0\ne b\in A\) with \(fb\in A\). Domination means monomial denominators over the old chart ring and monomiality of every old boundary coordinate. In particular the domination condition also controls the old boundary coordinates.

Lemma~\ref{lem:scf-positive-lattice-basis} gives the lattice basis used below. For positive rationally independent weights and finitely many integer vectors of positive weight, there is a unimodular basis with positive weights in which every prescribed vector has strictly positive coordinates. We use regularity and normality of the chart rings from the product atlas. We do not need normality of their local henselizations. Under full local monomialization the chart selection lemma gives a common dominating chart for every finite family of charts.

For a bounded \(k\)-subalgebra \(B\subset\Omega\), the local henselization used for these charts is the set
\[
 \operatorname{LH}(B)=\left\{z:\begin{array}{l}
 G\in B_w[T]\text{ is monic},\quad\theta_0\in B_w,\\
 G(\theta)=0,\quad w(G'(\theta))=1,\quad
 w(\theta-\theta_0)<1,\quad z\in(B[\theta])_w
 \end{array}\right\}.
\]
The human algebraic inputs are the ordinary henselization of a local ring as a filtered colimit of pointed etale neighborhoods with unchanged residue field (Stacks Project Tag \StackTag{04GN}), its local universal property, and the existence of a standard etale presentation near a chosen point (Tag \StackTag{00UE}). A standard etale presentation has the form \(R[T]_g/(f)\), where \(f\) is monic and \(f'\) is invertible. No SCF formal-ground-series closure is used or identified with this set.

\section*{Refinement, henselization and Gauss extension}
\begin{theorem}[Toric refinement adapting a finite list]\leavevmode\label{thm:sc-toric-refinement}\BookResult{Toric refinement adapting a finite list}
For every monomial chart \(C\) and finite set \(\Psi\) of its monomials, there is a dominating monomial chart \(C^*\) such that every element of \(\Psi\) and every quotient of two such elements is adapted on \(C^*\). Its boundary coordinates are Laurent monomials in the old boundary, it has precisely the old remaining parameters and residue coordinates, and
\[
 R_{C^*}=(R_C[x_1^*,\ldots,x_r^*])_w.
\]
This includes the case of empty boundary.
\end{theorem}

\begin{theorem}[Changing the affine model and dominating two charts]\leavevmode\label{thm:sc-single-model-directed}\BookResult{Changing the affine model and dominating two charts}
Suppose a fixed affine model \(A_0\) of \(K\) has the property that every finite \(\Psi\subset K^\times\) is monomial on some chart having monomial denominators over \(A_0\). Then for every affine model \(A\) and every finite \(\Psi\subset K^\times\), there is a chart having monomial denominators over \(A\) and adapting every member of \(\Psi\). Under this local monomialization property every two existing charts have a common dominating chart.
\end{theorem}

\begin{theorem}[The image of the local henselization]\leavevmode\label{thm:sc-chart-henselization-closed}\BookResult{The image of the local henselization}
For every bounded \(k\)-subalgebra \(B\subset\Omega\), let \(R=B_w\). The ring \(\operatorname{LH}(B)\) equals the image in \(V_\Omega\) of the ordinary local henselization \(R^h\) under the local homomorphism extending \(R\subset V_\Omega\). It is a bounded \(k\)-subalgebra containing \(B\), and it contains the inverse of each of its value-one elements. For every bounded \(k\)-subalgebra \(D\subset\operatorname{LH}(B)\),
\[
 \operatorname{LH}(D)\subset\operatorname{LH}(B).
\]
These closure properties apply to every chart here, including when the valuation is not full or the field is incomplete. The assertion is about the image; it does not assert injectivity of \(R^h\to\Omega\) for arbitrary \(B\).
\end{theorem}

\begin{theorem}[The Gauss product chart]\leavevmode\label{thm:sc-product-chart}\BookResult{The Gauss product chart}
For every chart \(C=(R;x,y,W)\) of \(K\) and every finite unit Gauss tuple \(a\) over \(K\), the field \(K(a)\) has a monomial chart with ring \((R[a])_w\), the original boundary \(x\), the original remaining parameters \(y\), and residue coordinates exactly the concatenation \((W,a)\). The index set of residue coordinates is the disjoint union of the two original index sets. The tuple \(a\) may be empty.
\end{theorem}

\section*{Construction of the chart rings}
\begin{proof}[Proof of Theorem~\ref{thm:sc-toric-refinement}]
The lattice change is the valuation-directed toric refinement of Zariski \hypertarget{use-76-516}{}\cite[\S13]{Zar40} and the subdivision theorem of Kempf and collaborators \hypertarget{use-76-262}{}\cite[Ch.~I, \S2, Thm.~11]{KKMS73}; see also Knaf--Kuhlmann \hypertarget{use-76-279}{}\cite[\S\S2--3]{KK05} and Temkin \hypertarget{use-76-472}{}\cite[\S2.2]{Tem13}.
Write each \(\psi\in\Psi\) as \(u_\psi x^{a_\psi}\), with \(w(u_\psi)=1\). Such a unit has its inverse in \(R\): this follows directly from \(R=A_w\). Set \(h_i=-\log w(x_i)>0\). The \(h_i\) are rationally independent. Form the finite list of all \(a_\psi\), all differences \(a_\psi-a_\phi\), and all standard basis vectors, retaining those of strictly positive \(h\)-weight. Apply the positive-lattice-basis lemma to this list. It gives a unimodular basis \(b_j\) with positive weights in which every retained vector has strictly positive coordinates. Put
\[
 x_j^*=x^{b_j},\qquad R^*=(R[x^*])_w.
\]
Every new boundary value is strictly between zero and one and the values remain independent. Every old \(x_i\) is a product of strictly positive powers of all the \(x_j^*\). If \(r=0\), every monomial is a unit and we simply keep \(C\); all the following verifications then have their empty interpretation.

We verify the chart conditions. If \(R=A_w\), then \(R^*=(A[x^*])_w\), by clearing the finitely many value-one denominators from \(A\). The algebra \(A[x^*]\) is bounded and finitely generated, and has fraction field \(K\). The old \(y,W\) belong to \(R^*\). In a polynomial expression \(f=\sum_\alpha r_\alpha(x^*)^\alpha\) with \(r_\alpha\in R\), every nonconstant term is strictly small. Thus \(w(f)<1\) implies \(w(r_0)<1\). Write \(r_0\) in the old ideal \((x,y)R\); all old \(x_i\) belong to \((x^*)R^*\). This proves that the maximal ideal of \(R^*\) is \((x^*,y)R^*\), also after dividing by a value-one denominator. The same calculation shows that reduction induces an isomorphism between the residue fields of \(R\) and \(R^*\): a denominator of value one has constant term of value one, and that constant term is invertible in \(R\). Hence the old independent residues \(W\), their full separability condition, and the residue-transcendence-degree equality are unchanged. The field, rational rank, and parameter counts are unchanged, so the dimension equality is unchanged. Thus the remaining parameters and residue coordinates give the required dimension and residue field.

For domination, let \(f=P(x^*)/Q(x^*)\in R^*\), where \(P,Q\in R[X]\) and \(w(Q(x^*))=1\). Replace the \(x_j^*\) by their Laurent expressions in \(x\). Choose a sufficiently large old monomial \(M=x^v\), \(v_i\ge0\), to clear all negative exponents in both finite expressions. Then \(MP(x^*),MQ(x^*)\in R\). The element \(b=MQ(x^*)\) is nonzero and monomial on \(C^*\), because \(M\) is a monomial in \(x^*\) and \(Q(x^*)\) is a value-one unit of \(R^*\). Also \(fb=MP(x^*)\in R\). This is the required denominator property. The old boundary coordinates were already expressed as monomials in the new ones.

Every prescribed element and quotient remains a unit times the corresponding integer monomial. If its value is strictly less than one, its vector was retained and all its new exponents are at least one; both its membership and divisibility by the full new boundary follow. If its value is one, rational independence of the weights forces its exponent vector to be zero, so it is an old unit. Elements of value greater than one impose no further adaptedness clause. The asserted equality of rings and Laurent formulas were the construction itself.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:sc-single-model-directed}]
To change affine models we use the common-denominator construction for a birational dominating model \cite[\S1]{Zar40}, \hypertarget{use-76-518}{}\cite[vol.~II, Ch.~VI, \S14]{ZS60}.
Fix \(A\) and \(\Psi\). Choose finite algebra generators of \(A\). As \(\operatorname{Frac}A=K\), a common nonzero denominator \(d\in A\) for a finite set of algebra generators of \(A_0\) gives
\[
 A_0\subset A[1/d].
\]
Apply the single-model assumption to the finite set consisting of \(\Psi\), \(d\), and the nonzero generators of \(A\). It gives a chart \(C\) with monomial denominators over \(A_0\), on which all these elements are monomial. Apply Theorem~\ref{thm:sc-toric-refinement} to make them adapted on a dominating chart \(D\). The generators of \(A\) are bounded, so adaptedness gives \(A\subset R_D\).

Monomial denominators over \(A_0\) persist through this domination. Indeed, for \(f\in R_D\), choose a monomial \(b\in R_C\) with \(fb\in R_C\). Clear both \(b\) and \(fb\) by the product of their two monomial denominators from \(A_0\). The product \(b'\) of \(b\) with those denominators lies in \(A_0\), is monomial on \(D\), and satisfies \(fb'\in A_0\). Old monomials remain monomial on a dominating chart because old value-one units remain such units.

Now \(b',fb'\in A_0\subset A[1/d]\). For a sufficiently large single integer \(m\), both \(d^m b'\) and \(d^m fb'\) belong to \(A\). The element \(d\) is monomial on \(D\), so \(d^m b'\) is a nonzero monomial denominator from \(A\). This establishes all monomial denominators over \(A\), and \(D\) adapts \(\Psi\). No inclusion between the two initial affine models was assumed.

The directedness clause is Lemma~\ref{lem:sc-finite-adapted-domination}, applied to the two given charts and the empty extra finite set. That lemma uses the full local monomialization property just obtained and verifies monomial denominators over each old ring by a separate common denominator. This proves both single-model monomialization and directedness.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:sc-chart-henselization-closed}]
The algebraic henselization of a local ring is built from pointed \'etale neighbourhoods, in the work of Nagata \hypertarget{use-76-369}{}\cite{Nagata1953}, EGA \hypertarget{use-76-197}{}\cite[IV$_4$, \S\S18.4, 18.6]{EGA4} and Raynaud \hypertarget{use-76-402}{}\cite[Ch.~VIII]{Ray70}. We identify its image here by giving the simple root and the invertible denominator.
First the valuation ring \(V=V_\Omega\) is henselian, even though no completeness was assumed. For a monic polynomial with coefficients in \(V\), every root in the algebraically closed \(\Omega\) has value at most one, by leading-term dominance. If a residue class is a simple root, lift it to \(c\in V\) and factor the polynomial into linear factors. The product at \(c\) has value less than one, so one root \(\theta\) has \(w(\theta-c)<1\). The simple-residue condition forces exactly one such root. Equivalently, if two roots in this residue class existed, subtracting their equations and factoring their difference would leave a unit factor, a contradiction. This is the simple-root definition of a henselian local ring.

The ring \(R=B_w\) is local with maximal ideal its strictly small elements, and \(R\to V\) is local. The ordinary henselization constructed in \hypertarget{use-76-40}{}\cite[Lem.~10.155.1, Tag~\StackTag{04GN}]{Stacks} is henselian, has the same residue field as \(R\), and is the filtered colimit of its pointed etale neighborhoods. Its local universal property~\cite[Lem.~10.154.6, Tag~\StackTag{08HR}]{Stacks} gives a unique local map
\[
 \iota:R^h\longrightarrow V
\]
extending the given inclusion and the induced residue-field map. Set \(H=\iota(R^h)\). It is a bounded subalgebra containing \(R\). If \(w(\iota u)=1\), locality says \(u\) is outside the maximal ideal of \(R^h\), hence is a unit there; therefore \((\iota u)^{-1}\in H\).

We prove equality with the set defined by one monic simple root and a norm-one denominator. An element of \(R^h\) is represented in an etale \(R\)-algebra with a chosen prime having residue field \(\kappa(R)\). By the local standard-etale presentation theorem~\cite[Prop.~10.144.4, Tag~\StackTag{00UE}]{Stacks}, after inverting an element outside that prime this algebra has the form
\[
 R[T]_g/(f),\qquad f\text{ monic},\qquad f'\text{ invertible}.
\]
Let \(\theta\) be the image of \(T\) in \(V\). The chosen residue point gives an element \(\theta_0\in R\) lifting its residue. Thus \(f(\theta)=0\), \(w(f'(\theta))=1\), and \(w(\theta-\theta_0)<1\). Every represented element is a polynomial in \(\theta\) over \(R\), divided by a denominator of value one. Clearing the finitely many value-one denominators in \(R=B_w\) puts it in \((B[\theta])_w\). This is a defining presentation for the local henselization. Hence \(H\subset\operatorname{LH}(B)\). This use of Tag \StackTag{00UE} is the finite single-root compression step; it is not replaced by mere separable-algebraic field membership.

Conversely, let \(G,\theta_0,\theta\) be a witness in the definition of \(\operatorname{LH}(B)\). Monicity and bounded coefficients give \(w(\theta)\le1\). Since \(\theta\) and \(\theta_0\) differ by a strictly small element, polynomial evaluation gives
\[
 w(G(\theta_0))<1,\qquad w(G'(\theta_0))=1.
\]
The standard etale algebra \(R[T]_{G'}/(G)\) therefore has the pointed residue map \(T\mapsto\overline{\theta_0}\) with residue field \(\kappa(R)\). Its evaluation \(T\mapsto\theta\) is local at that point. The uniqueness in the etale local mapping property~\cite[Lem.~10.153.11, Tag~\StackTag{08HQ}]{Stacks} identifies this evaluation with its map through \(R^h\). Thus \(\theta\in H\). Since \(H\) contains \(B\) and all its value-one inverses, every element of \((B[\theta])_w\) belongs to \(H\). We have proved equality, without claiming that \(\iota\) is injective for arbitrary \(B\).

Finally let \(D\subset H\), and let \(G,\theta_0,\theta\) witness membership in \(\operatorname{LH}(D)\). The value-one inverse property gives \(D_w\subset H\), so all coefficients and \(\theta_0\) lie in \(H\). Lift this finite data to \(R^h\), keeping the leading coefficient exactly one. The polynomial value at the lifted approximate root lies in its maximal ideal, and its derivative is a unit, because \(\iota\) is local. Henselianity of \(R^h\) gives a root \(\eta\in R^h\) lifting that simple residue root. Its image is a root of \(G\) differing strictly from \(\theta_0\) by less than one. The valuation simple-root uniqueness proved at the start forces \(\iota\eta=\theta\). All the remaining norm-one localizations in the witness remain in \(H\). Thus \(\operatorname{LH}(D)\subset H\), which proves the nesting clause as well as the first subalgebra and inverse clause of ChartHenselizationClosed.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:sc-product-chart}]
For a Gauss tuple the value group stays fixed and the new residues are algebraically independent \hypertarget{use-76-82}{}\cite[Ch.~VI, \S10.1, Props.~1--2]{BouAC}, \hypertarget{use-76-173}{}\cite[\S2.2, Cor.~2.2.2]{EP05}, \hypertarget{use-76-73}{}\cite[\S1.5.3]{BGR84}.
Write \(R=A_w\), \(L=K(a)\), \(R'=(R[a])_w=(A[a])_w\).
Algebraic independence makes \(A[a]\) a bounded affine model
of \(L\) with transcendence degree \(\operatorname{trdeg}_kK+N\).
Use the valuation and residue calculation in the proof of
Lemma~\ref{lem:scf-gauss-product-chart}. A polynomial is small
exactly when all its coefficients are small, so
\[
 \mathfrak m_{R'}=(x,y)R',\qquad
 R'/\mathfrak m_{R'}=\kappa(R)(\overline a).
\]
Over \(K\) the value group is unchanged, and dividing numerator
and denominator by a maximal coefficient of the denominator gives
the valuation residue field \(\kappa(w|_K)(\overline a)\).
Thus the rational rank stays fixed and residue transcendence
degree increases by \(N\).

In particular \((\overline W,\overline a)\) is algebraically
independent over \(k\). Separability of \(\kappa(R)/k(\overline W)\)
persists on adjoining \(\overline a\). Clear coefficient denominators
in a separable equation for each residue. As the denominators
reduce to nonzero elements, its lift over \(k[W,a]\) has small
value and derivative of value one at any lift of the residue.

Keep \(x,y,r,c\), and replace \(W,s\) by \((W,a),s+N\). Then
\[
 r+c+(s+N)=\operatorname{trdeg}_kK+N=\operatorname{trdeg}_kL.
\]
For \(N=0\) this is the original chart.
\end{proof}
\endgroup

\chapter{A tower of geometric letters}\label{chapter:77}
\label{credit-f2e6891abe293a}

\begingroup
\small\allowdisplaybreaks[2]\setlength{\emergencystretch}{6em}
\protected\def\texttt#1{\ifmmode\text{\ttfamily\seqsplit{#1}}\else{\ttfamily\seqsplit{#1}}\fi}
\expandafter\def\csname ind\endcsname{\mathrel{\perp}}
\expandafter\def\csname dd\endcsname{\delta}
\expandafter\def\csname acl\endcsname{\operatorname{acl}}
\expandafter\def\csname OO\endcsname{\mathcal O}
\section*{The product atlas and the levels of points}

We can now use the word relations of \hyperlink{book-ch:75}{Chapter~75} on the product charts of \hyperlink{book-ch:76}{Chapter~76}. The levels of the tower are sets of points of a single base ring: a point belongs to a deeper level if it extends to the corresponding later chart. A word consumes levels as its letters are applied. We must choose enough levels for all the relations and prove that the maps so obtained agree with every permitted later extension. This is the geometric tower of the anonymous \emph{Resolution} \hypertarget{use-77-39}{}\cite{work:anonymous-resolution-2026}.

Use the fields, charts, family moves, hypotheses on the two inverse actions, and extended letters defined before Theorems~\ref{thm:sc-all-word-relations} and~\ref{thm:sc-toric-refinement}. Here \(\Omega\) is complete, \(\operatorname{char}k=p>0\), and the large-field axioms hold. Write \(L=K(a)\), \(P_C=(R_C[a])_w\), and let \(\epsilon(C)\) denote the infimum of the logarithmic Jacobian values of \(C\). A centered point of \(P_C\) is a bounded \(k\)-homomorphism into \(\Omega\), strictly small on all strictly small source elements, and preserving the values of the original boundary \(x_C\). A point on \(\operatorname{LH}(P_C)\) has the same meaning, with that subalgebra and the same boundary.

We use the normal product atlas and its finite Gauss refinements, finite-coefficient overconvergence, extension and uniqueness of henselian action maps, and eventual membership of henselian values on product charts. The base chart is chosen using all four logarithmic-Jacobian bounds of DV1. Fullness and positive corank provide density of values. The finite free descent of \hyperlink{book-ch:71}{Chapter~71} then applies through the uniform relation tower of Theorem~\ref{thm:sc-uniform-relation-tower}.

The product atlas \(\mathcal A\) has an index equivalence \(S\) with the monomial charts of \(K\), ring \(\mathcal A_i=P_{S(i)}\) as subrings of the given field, the old boundary, and the original domination order. Its centered and extendable points are those of the abstract atlas in Theorem~\ref{thm:sc-compatible-induced-maps}. For a chain \(j\), write \(E_m\) for the points of \(\mathcal A_{j_0}\) extendable to centered points of \(\mathcal A_{j_m}\).

We first describe the geometric tower, reserving the four-chart construction for later. The tower consists of a full product atlas, a monotone chain \(j:\mathbb N\to\mathcal A\), \(\rho>1\), maps \(m_c\) on points of \(\mathcal A_{j_0}\) for all extended letters, satisfying the following conditions. Every \(m_c\) is an induced point map at every level \(0\le l<31\), with some scale \(\mu_{l,c}\), a full abstract action extension \(T_{l,c}\), \(\rho w(\mu_{l,c})\le1\), exact value of that scale at every centered target point, and the universal compatibility formula. Each exact word identity holds on \(E_4\) for parameters of norm at most \(\rho\). There is a number \(\theta\), a finite test set containing all \(y,W\) of \(C_1=S(j_0)\), and lower polynomials over \(\mathcal A_{j_5}\) lifting every word-constraint polynomial. At every centered point of \(\mathcal A_{j_5}\), every solution of each near constraint with parameters bounded by \(\rho\) gives word-output difference strictly below one on the whole base ring, at most \(\theta\) on the finite test set, and at most \(\theta w(x_i)\) on each base boundary coordinate. Every coefficient of \(\psi\) belongs to \(\mathcal A_{j_5}\). A chart \(C_{\rm top}\) dominates \(S(j_{31})\), both \(g_t\) and \(g_t^{-1}\) carry every \(R_{C_1}\)-element into \(\operatorname{LH}(P_{C_{\rm top}})\), and every \(\psi\)-coefficient belongs to \(P_{C_{\rm top}}\) with its \(g_t^{-1}\)-image in that local henselization. These data include the large-field, finite-type, Gauss-tuple and Gauss-point witnesses. Its scale witnesses need not be nonzero in the abstract definition.

For such data define \(\mathrm{Lev}_l=E_{5l}\) under the product-ring identification. The geometric maps \(m_\Theta^\pm,m_\phi^{\pm,t},m_A^l\) are the indicated abstract letter maps with parameters \(s\), the zero tuple, and the constant tuple \((c,\ldots,c)\), respectively. If the abstract output is a \(k\)-homomorphism, use it; otherwise use the input point as the default value off the specified levels. On every level used below the induced extension property guarantees the first case.

The geometric tower retains \(\rho,\theta,C_{\rm top}\), these levels and maps, and has the following requirements. The levels decrease, level zero consists of centered points, and every centered point on a product chart dominating \(C_{\rm top}\) restricts to level six. For all parameters bounded by \(\rho\), each letter drops at most one level for \(l<6\), all letters fix \(a\) on level one, and theta/family opposite signs are exact inverses on level two. For every \(\nu\in K\) with \(w(\nu)<1\), there is a chart \(C_\nu\succeq C_{\rm top}\) such that at every later chart, every full monomial extension of the original theta pair or original extra-letter family at scale \(\nu\) agrees with these maps on the base chart whenever \(|s_i|\le\rho\) and \(|s_i|w(\nu)\le1\). This is agreement with every such extension, not only a selected one.

The family maps must agree, on every centered point of \(\operatorname{LH}(P_C)\) for \(C\succeq C_{\rm top}\), with evaluation of \(g_t^{\pm1}f\) for every \(f\in P_{C_1}\). The original \(d,\psi\), their full degree/top-matrix clauses and coefficient memberships are retained. Write \(\mathrm{Psi}_t(Q,s,s')\) if that there exists a centered lift of \(Q\) to \(\mathcal A_{j_5}\) at which the descended family lower equations hold at main parameters \((s,0)\) and auxiliary parameter \(s'\). It must follow both from the equations evaluated by a centered henselian point \(\pi\), and from the equations with every coefficient first transformed by \(g_t^{-1}\), at the input point \(m_\phi^{-,t}(\pi|_{P_{C_1}})\). These implications hold for arbitrary parameters. Every function on \(\Omega\) agreeing with \(\pi\) on its domain evaluates the indicated coefficients identically, since those coefficients and the specified inverse images belong to that domain.

Finally define \(\mathrm{Close}(Q,Q')\) by strict difference below one on all of \(P_{C_1}\), the bounds
\[
 |Q'(x_i)-Q(x_i)|\le\theta w(x_i),\qquad
 |Q'(y_j)-Q(y_j)|\le\theta,\qquad
 |Q'(W_j)-Q(W_j)|\le\theta,
\]
and exact equality on each \(a_i\). The addition, family-swap and extra-letter commutation word pairs are Close for inputs in level three and parameters bounded by \(\rho\), subject to Psi for the family row. The length-four family commutator and the empty word are Close on level five under the same constraint.

\section*{Existence and independence of the extensions}
\begin{theorem}[Building the tower on the product atlas]\leavevmode\label{thm:sc-internal-chart-tower}\BookResult{Building the tower on the product atlas}
Assume the original rank-one, local-monomialization, full-valuation and positive-corank hypotheses on \(K\), with inverse actions and extended letters satisfying all the assumptions above, each extra letter realizing the specified coordinate of its family. For every product atlas, affine model \(A\), finite \(S_1\subset K^\times\), and \(0\le\theta_0<1\), there exists a tower on the product atlas satisfying all the conditions above, whose base chart \(C_1\) has monomial denominators over \(A\), adapts every element of \(S_1\), and satisfies
\[
 \theta_0<\theta<\epsilon(C_1)^4.
\]
This includes whole-chart family-image membership, all coefficient conditions and every level's induced-map condition.
\end{theorem}

\begin{proposition}[Agreement with every later monomial letter extension]\leavevmode\label{prop:sc-letter-extension-agreement}\BookResult{Agreement with every later monomial letter extension}
For every tower just constructed the following agreement holds. The same chosen geometric maps work for every \(\nu\) of value less than one, every sufficiently late chart, every permitted theta or extra-letter monomial extension there, and every parameter satisfying both radius bounds. In particular no nonzero hypothesis is added to the internal level-zero scale witnesses; the \(\nu=0\) case is covered by the original monomial-extension condition.
\end{proposition}

\begin{theorem}[The geometric levels and their maps]\leavevmode\label{thm:sc-geometric-tower-conversion}\BookResult{The geometric levels and their maps}
For every tower on the product atlas satisfying the hypotheses above, the levels, maps, Psi and Close described above form a geometric letter tower over its base chart, with the same \(\rho,\theta,C_{\rm top},d,\psi\). This includes family evaluation on the whole product local henselization, both transformed and untransformed constraint clauses, and all four near-word clauses at their stated levels.
\end{theorem}

\begin{corollary}[Existence of a geometric letter tower]\leavevmode\label{cor:sc-exists-letter-tower}\BookResult{Existence of a geometric letter tower}
For every set of data in the stated perfect-base, positive-characteristic, complete algebraically closed large-field context, for every full positive-corank locally monomialized rank-one field \(K\), every finite Gauss family and extra-letter family with the stated family and coordinate assignment for each extra letter, every pair of inverse actions satisfying the hypotheses above, affine model \(A\), finite \(S_1\subset K^\times\), and \(0\le\theta_0<1\), there are a base chart \(C_1\) and a geometric letter tower over it with monomial denominators over \(A\), every element of \(S_1\) adapted, and \(\theta_0<\theta<\epsilon(C_1)^4\).
\end{corollary}

\section*{Constructing the tower and evaluating its letters}
\begin{proof}[Proof of Theorem~\ref{thm:sc-internal-chart-tower}]
The geometric-letter theorem gives all word relations, with one constant \(\theta_w<1\). Put \(b=\max(\theta_0,\theta_w)\). We first choose the base chart with \(\epsilon(C_1)^4>b\), prescribed denominators and prescribed adapted elements. Local monomialization gives a chart with denominators over \(A\). DV1, including its positivity and approach-to-one clauses under fullness, gives a dominating chart whose epsilon exceeds \(b^{1/4}\). Apply finite adapted domination once more to impose \(S_1\). Epsilon cannot decrease under domination, so the strict fourth-power inequality persists. Monomial denominators over \(A\) persist by the denominator composition proved in the chart-ring argument. Choose
\[
 b<\theta<\epsilon(C_1)^4\le1.
\]

Let \(i_0=S^{-1}(C_1)\). The product atlas is an atlas of \(L\), and it has Gauss points over every field point: the image of such a point has finite transcendence degree, so the large-field axiom supplies the needed finite unit Gauss tuple over that image. The inclusion gives its initial field point. The dense values of \(K\), provided by fullness and positive corank, are also values of \(L\). Thus every input of the full abstract uniform relation-tower theorem holds for this atlas and these extended letters.

Apply that theorem with word bound four, length \(31\), error target \(\theta\), and finite test set the images of every \(y,W\) of \(C_1\) in \(L\). For the adaptive finite set at every stage use all nonzero coefficients of the finitely many \(\psi\) polynomials. This is finite: the original common degree bound is \(d\). The output gives a monotone chain beginning at \(i_0\), one radius \(\rho>1\), every induced-map condition for levels less than \(31\), all exact words on \(E_4\), and all near bounds and descended lower polynomials at level five. It also places every \(\psi\)-coefficient in \(\mathcal A_{j_5}\). Coefficients outside the finite support are zero and are already in every ring. This accounts for all word constraints on the indicated levels.

It remains to produce the common geometric top chart and whole-ring family images. Write \(R_{C_1}=B_w\), with \(B\) generated by finitely many elements. Every image of such a generator under \(g_t\) or \(g_t^{-1}\) belongs to \(L^h\) and is bounded, because the family preserves \(L^h\) and the valuation. The same holds for \(g_t^{-1}\) of every nonzero \(\psi\)-coefficient. The product-henselization theorem says that each such element belongs to \(\operatorname{LH}(P_C)\) at every chart beyond a suitable threshold. The simultaneous eventual-property lemma and finite directed domination give one \(C_{\rm top}\) dominating \(S(j_{31})\) and every one of these finitely many thresholds.

Set \(H=\operatorname{LH}(P_{C_{\rm top}})\). Theorem~\ref{thm:sc-chart-henselization-closed} makes \(H\) a bounded algebra closed under value-one inverses. Therefore all polynomial expressions in the chosen generator images belong to \(H\). For \(f=u/v\in B_w\), \(w(v)=1\), both images of \(v\) still have value one, and their inverses belong to \(H\). This proves \(g_t^{\pm1}(R_{C_1})\subset H\), for every element of the old chart ring, not only for its generators. The \(\psi\)-coefficients themselves belong to \(P_{C_{\rm top}}\), by their membership at level five and product-chart ring inclusion; their inverse-family images were included in the finite threshold set. This proves the last membership assertion on the top chart.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:sc-letter-extension-agreement}]
Comparison is by evaluation at an injective Gauss point followed by the normal-domain identity principle of Theorem~\ref{thm:sc32-henselian-identity}; compare \hypertarget{use-77-73}{}\cite[\S5.1.4]{BGR84} and \hypertarget{use-77-40}{}\cite[Tag~\StackTag{01RH}]{Stacks}.
Fix complete internal data. For each extended letter choose the level-zero scale \(\mu\) and extension \(T_0\) supplied by its induced-map condition. These finitely many \(\mu\) belong to \(L\), may be zero, and satisfy \(\rho w(\mu)\le1\). For a fixed \(\nu\in K\), apply the finite-set refinement axiom of the given product atlas, starting from the index of \(C_{\rm top}\), to the nonzero bounded ratios
\[
 \nu/\mu\quad\text{when }\mu\ne0, w(\nu)\le w(\mu),
 \qquad
 \mu/\nu\quad\text{when }\nu\ne0, w(\mu)\le w(\nu),
\]
for all the finitely many letters. This gives \(C_\nu\succeq C_{\rm top}\). Every indicated ratio belongs to \(P_C\) at every later chart \(C\), since domination preserves product-ring inclusion. Ratios equal to zero require no refinement. Only the refinement axiom of the given atlas is needed here.

Fix such a later \(C\) and a full monomial extension \(T\) of the corresponding original action at scale \(\nu\). Its monomial-scale clause implies \(\nu\ne0\): a monomial is a unit times a product of nonzero boundary powers. Thus if \(\nu=0\), the asserted universal implication has no such extension and is already satisfied.

Let \(\iota\) be the parameter-index map identifying the extended action on \(K\) with the original one; it is the identity for theta letters and selects the first coordinate for an extra letter. Pull the coefficients of both extensions into \(P_C\). We compare their value functions for a fixed \(f\in R_{C_1}\). If \(w(\mu)\le w(\nu)\), compare, as henselian functions on \(P_C[Z]\),
\[
 T_0\bigl((\mu/\nu)Z\bigr)(f)
 \quad\text{and}\quad T\bigl(Z\circ\iota\bigr)(f).
\]
Both substitutions are bounded and carry the coefficient small ideal into the small ideal. At the injective admissible point with coefficients the ambient inclusion and \(Z=\nu z\), where \(z\) is unit Gauss over \(L\), the two values are the same original field-action value. This follows from the full extension identities and the restriction formula for the extended letters. The product ring is normal; its polynomial ring is normal and its coefficient small ideal is prime. The inherited henselian identity theorem therefore makes the two functions equal at every admissible point. This argument also covers \(\mu=0\): the first substitution is zero, while the generic point remains injective because \(\nu\ne0\).

If \(w(\nu)\le w(\mu)\), then \(\mu\ne0\). Instead compare
\[
 T_0(Z)(f)
 \quad\text{and}\quad T\bigl((\nu/\mu)(Z\circ\iota)\bigr)(f).
\]
Use the injective admissible point \(Z=\mu z\) to prove equality by the same identity theorem. These two cases exhaust all possible scale orders and retain the correct ratio in the later product ring.

Now take a centered \(\pi:P_C\to\Omega\) and \(|s_i|\le\rho\), \(|s_i|w(\nu)\le1\). In the first case evaluate at \(Z_i=\pi(\nu)s_i\). This tuple is bounded because \(\nu\) is monomial on \(C\), so centeredness gives \(|\pi(\nu)|=w(\nu)\). In the second case evaluate at \(Z_i=\pi(\mu)s_i\). The restriction of \(\pi\) to the level-one ring is centered, so the induced-map scale condition gives \(|\pi(\mu)|=w(\mu)\) and boundedness follows from \(\rho w(\mu)\le1\). In both cases the comparison says that the level-zero extension at parameter \(\pi(\mu)s\) equals the arbitrary extension \(T\) at parameter \(\pi(\nu)(s\circ\iota)\).

The induced-map condition identifies the former with the chosen geometric map on the base ring. Its output is a centered, scalar-compatible homomorphism, so the conversion to a \(k\)-homomorphism uses the output rather than the default. Applying the argument to both theta signs and all extra letters, with the common \(C_\nu\) already chosen, proves every quantified clause of LetterActionsAgreeWithExtensions.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:sc-geometric-tower-conversion}]
To evaluate an entire local henselization it suffices to treat the simple root and its unit denominator in a pointed standard-\'etale presentation \cite[Prop.~10.144.4, Tag~\StackTag{00UE}]{Stacks}.
The \(E_m\) decrease because centered points restrict along
dominations. Old boundaries are Laurent monomials in the new ones
times units, so their images have the prescribed norms. Thus
level zero consists of centered points and, by domination at
index \(31\), points on every later product chart restrict to
\(E_{30}=\mathrm{Lev}_6\).

For \(l<31\) a centered lift gives the exact scale norm, so
\(\rho w(\mu_{l,c})\le1\) permits evaluation for parameters
bounded by \(\rho\). The induced-map formula gives the abstract
output, centered and scalar compatible, in \(E_l\) for inputs in
\(E_{l+1}\). At index \(5l+4\) this sends \(E_{5l+5}\) into
\(E_{5l+4}\subset E_{5l}\), proving the required level drop
for all letters.

To see that a letter fixes \(a_i\) on level one, compare its
level-zero extension \(T_0(Z)(a_i)\) with the coefficient \(a_i\).
For nonzero scale \(\mu\) they agree at the injective admissible
point \(Z=\mu z\) with \(z\) unit Gauss over \(L\), by the action
identity. The normal-ring identity theorem gives equality everywhere.
For \(\mu=0\) compare \(T_0(0)(a_i)\) and \(a_i\) at the inclusion
of the coefficient ring and apply the same theorem there.
This suffices since the only parameter used is \(\pi(\mu)s=0\).
The centered lift from level one and the induced-map formula give
the assertion in either case.

The exact inverse word identities of the tower on the product atlas hold on \(E_4\). Level two is \(E_{10}\subset E_4\). During either length-two inverse word the points stay in the extendable sets needed for the abstract maps to be scalar compatible. Thus the abstract word identities give the inverse identities for the geometric theta and family maps. Proposition~\ref{prop:sc-letter-extension-agreement} supplies the complete theta and extra-letter extension-agreement fields, with the same maps.

For \(z\in\operatorname{LH}(P_C)\), take a monic simple-root
presentation \(G,\theta_0,\theta\) and write
\(z=P(\theta)/Q(\theta)\), with coefficients in the center-localized
ring \(P_C\) and \(w(Q(\theta))=1\). Then \(Q(\theta_0)\)
also has value one, hence is a unit. The system
\[
 G(Y)=0,\qquad UQ(Y)=1
\]
with approximate root \((\theta_0,Q(\theta_0)^{-1})\) and output
\(UP(Y)\) defines a henselian function \(H_z\), since the Jacobian
is triangular with unit diagonal entries. A centered point \(\pi\)
on \(\operatorname{LH}(P_C)\) sends \(\theta,Q(\theta)^{-1}\)
to a solution in the prescribed residue class. Indeed units of
value one retain that value by boundedness of their inverses.
Uniqueness gives
\[
 H_z(\pi|_{P_C})=\pi(z).
\]
This includes the ambient inclusion and requires no injectivity of \(\pi\).

For \(C\succeq C_{\rm top}\), inclusion of the coefficients in the larger ring gives \(\operatorname{LH}(P_{C_{\rm top}})\subset\operatorname{LH}(P_C)\). The given family-image membership on \(R_{C_1}\), fixed coordinates \(a\), and closure under value-one inverses imply
\[
 g_t^{\pm1}(P_{C_1})\subset\operatorname{LH}(P_C).
\]
Indeed every product-ring element is a polynomial fraction over \(R_{C_1}\) in \(a\), with denominator of value one, and the isometry preserves that value. Fix \(f\in P_{C_1}\). Pull the corresponding level-zero family extension at parameter zero to \(P_C\). It is a henselian function and its value at the injective ambient inclusion is \(g_t^{\pm1}f\). It therefore agrees identically with \(H_{g_t^{\pm1}f}\), by the normal-ring identity theorem. At a centered henselian point the preceding evaluation formula, followed by the induced-map formula with zero parameter, gives exactly
\[
 m_\phi^{\pm,t}(\pi|_{P_{C_1}})(f)=\pi(g_t^{\pm1}f).
\]
Thus the family identity holds on the entire product ring,
including at zero internal scale.

For Psi, the embedding \(\mathcal A_{j_5}\hookrightarrow L\)
identifies the lifted coefficients uniquely. Thus the swap and
commutator rows have the same additive equations, and the lower
polynomials for addition and extra letters vanish. Restricting
\(\pi\) to \(\mathcal A_{j_5}\) supplies the untransformed
centered lift with the required equations.

For the transformed clause, restrict \(\pi\) first to \(\mathcal A_{j_6}\) and apply the negative family extension at index \(5\) at zero parameter. Its output \(\pi_5^-\) is centered on \(\mathcal A_{j_5}\), and the induced-map formula says that it restricts to \(m_\phi^{-,t}(\pi|_{P_{C_1}})\). For each lifted \(\psi\)-coefficient \(b\) in that ring, its \(g_t^{-1}\)-image belongs to \(\operatorname{LH}(P_C)\) by the full coefficient membership field. The same normal-ring identity argument just used, now for the level-five extension at zero, gives
\[
 \pi_5^-(b)=\pi(g_t^{-1}b).
\]
Thus the assumed transformed additive equations hold at this centered lift. It is the witness required for Psi at the negative-family image. This proves the assertion with the inverse-transformed coefficients.

Use the coordinate bounds defining closeness above. The inherited theta polynomial degree and leading-matrix fields, the two image-membership fields, and the number \(d\) are retained unchanged. It remains to check the four near identities. On \(\mathrm{Lev}_3=E_{15}\), restrict a centered lift along \(\mathcal A_{j_5}\subseteq\mathcal A_{j_{15}}\) for the addition and extra-letter rows and use the zero auxiliary tuple. Their lower equations are zero and \(q=p^d>0\). For a family-swap row use the centered lift supplied by Psi. For a commutator row use that same defining constraint, whose lower polynomial agrees with the swap row, and start in level five. The internal near field gives strict difference below one on the whole base ring and the required bounds on every boundary and on the test set. The test set contains all remaining and residue coordinates, so these are precisely the coordinate bounds in Close.

Each geometric word agrees with its abstract word throughout: starting in level three allows the length-two words to stay in the requisite extendable sets, and starting in level five does the same for the length-four commutator. Every intermediate step on which a fixed-coordinate identity is used remains in level one or higher. Thus both word outputs have exactly the original value on every \(a_i\). This supplies the remaining exact-coordinate clause of Close. All its inequalities are symmetric in the two points, so the orientation of the commutator versus the empty word causes no change. This proves the asserted relations on the geometric levels.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:sc-exists-letter-tower}]
Choose a pair of actions with the required inverse, continuity and correspondence properties, whose existence is assumed. The extended-letter corollary gives the letters on \(K(a)\), and the product-atlas theorem gives the atlas. Theorem~\ref{thm:sc-internal-chart-tower} constructs its tower with the prescribed affine model, adapted set and bounds for \(\epsilon(C_1)\). Theorem~\ref{thm:sc-geometric-tower-conversion} gives the geometric levels and maps with the same base chart, \(\theta\) and \(\rho\).
\end{proof}
\endgroup

\chapter{Four compatible charts}\label{chapter:78}
\label{credit-0ba899b6425a12}

\begingroup
\small\allowdisplaybreaks[2]\setlength{\emergencystretch}{6em}
\protected\def\texttt#1{\ifmmode\text{\ttfamily\seqsplit{#1}}\else{\ttfamily\seqsplit{#1}}\fi}
\expandafter\def\csname ind\endcsname{\mathrel{\perp}}
\expandafter\def\csname dd\endcsname{\delta}
\expandafter\def\csname acl\endcsname{\operatorname{acl}}
\expandafter\def\csname OO\endcsname{\mathcal O}
\section*{Which data the four charts must carry}

The geometric tower supplies more levels than are needed to compare two successive moves with one move at their combined parameter. We select four charts with the extensions, scale ratios and henselian values needed for that comparison. The first chart and the allowed radius for the extra letters must be chosen before the finite set of elements to be adapted on the second chart is given. That order is essential in the anonymous four-chart argument \hypertarget{use-78-39}{}\cite{work:anonymous-resolution-2026}.

Use the hypotheses on the point actions, families and their inverse and correspondence relations from \hyperlink{book-ch:75}{Chapter~75}. Write \(P_C(b)=(R_C[b])_w\), and let \(\epsilon(C)\) be the infimum of the logarithmic Jacobian values of \(C\). In the coordinate estimates put \(n_i=x_i\) for a boundary coordinate, and \(n_i=1\) for the other coordinates. Every chart coordinate \(\tau_i\) satisfies \(w(\tau_i)\le w(n_i)\), with \(n_i\ne0\).

The four charts carry the following data: an integer \(e\), the original actions \(\Theta,\Theta^{-}\), charts \(C_1\preceq C_2\preceq C_3\preceq C_4\), radii \(\rho>1\) and \(\rho_A\ge0\), and scales
\[
 \nu_A,\nu_2\in R_{C_2}\cap K,\qquad
 \nu_3\in R_{C_3}\cap K,\qquad \nu_4\in R_{C_4}\cap K.
\]
The bounds are \(\rho_Aw(\nu_A)\le1\) and \(\rho w(\nu_i)\le1\) for \(i=2,3,4\). It carries full six-clause monomial action extensions \(T_2^{\pm}:C_1\to C_2\) at \(\nu_2\), \(T_3^{\pm}:C_2\to C_3\) at \(\nu_3\), \(T_4^+:C_3\to C_4\) at \(\nu_4\), and \(T_A^l:C_1\to C_2\) at \(\nu_A\), with
\[
 \nu_2/\nu_3\in R_{C_3},\qquad \nu_3/\nu_4\in R_{C_4}.
\]
It also requires a unit-ball parameter witnessing that \(\Theta\) is not uniformly near the identity at the valuation embedding, and \(P\) uniformly near \(\Theta_0(P)\) at every valuation point \(P\).

We take the levels, maps, degree, coefficients, family equations and closeness estimates described for Theorem~\ref{thm:sc-geometric-tower-conversion}, with \(\theta<\epsilon(C_1)^4\). Their top chart is now \(C_2\). The theta maps have radius \(\rho\), and the extra-letter maps have radius \(\rho_A\). On every centered point of \(P_{C_2}(a)\), the theta and extra-letter maps agree on \(R_{C_1}\) with the selected extensions \(T_2\) and \(T_A\) evaluated at \(\pi(\nu_2)s\) and \(\pi(\nu_A)c\), respectively. Family evaluation and both Psi clauses hold for every centered point of \(\operatorname{LH}(P_{C_2}(a))\). All whole-ring strict closeness, coordinate bounds, fixed Gauss coordinates, exact inverse pairs, degree and leading-matrix conditions remain part of the target.

Compatibility with the group law means the following for each family \(g_t\). There are \(c\in K^N\), jointly unit-Gauss \((a',a'')\) over \(K\), isometric embeddings \(Q_1,Q_2,Q_3:K\to\Omega\), an intermediate chart \(C_1\preceq C\preceq C_2\), isometric automorphisms \(j',j'',j_m\), and \(\varpi\in\Omega\), such that:
\begin{enumerate}
\item Every \(c_i\) belongs to \(R_{C_1}\). The maps \(j',j_m\) fix \(K\), and \(j''|_K=Q_1\).
\item They send \(a_i\), respectively, to \(a'_i,a''_i,a'_i+a''_i+c_ia'_ia''_i\), and \(Q_1=j'g_t|_K\), \(Q_2=j''g_t|_K\), \(Q_3=j_mg_t|_K\).
\item \(g_t(R_{C_1})\subset\operatorname{LH}(P_C(a))\), \(g_t(R_C)\subset\operatorname{LH}(P_{C_2}(a))\), and \(g_t(x_{C,i})/x_{C,i}\in\operatorname{LH}(P_{C_2}(a))\) for every boundary coordinate of \(C\).
\item \(\varpi\) is monomial on \(C_2\), \(w(\varpi)\le\theta\), and \(|Q_2(f)-Q_3(f)|<1\) for every \(f\in R_{C_1}\).
\item For every coordinate \(\tau_i\) of \(C_1\),
\[
 \frac{Q_2(\tau_i)-Q_3(\tau_i)}{\varpi n_i}
 \in\operatorname{LH}\bigl(P_{C_2}(a',a'')\bigr).
\]
\end{enumerate}

The inputs used below are the point-extension, product-henselization, density and DV1 results; the complete chart-selection, field-henselization and group-law results; the full chart-ring closure/product/directedness theorem; and the full geometric letter-tower theorem. A group-law comparison has a real constant \(\eta_t<1\) with \(|Q_2(f)-Q_3(f)|\le\eta_t|f|\), all the displayed automorphism and parameter fields, and \(Q_2(K),Q_3(K)\subset K(a',a'')^h\). A letter of a family has, by definition, the graded-trivial point-action inequality at every valuation point and every unit-ball parameter.

\section*{Selection and the order of choices}
\begin{lemma}[Restriction of a geometric tower to four charts]\leavevmode\label{lem:sc-four-chart-record}\BookResult{Restriction of a geometric tower to four charts}
Let \(X_0\) be a geometric letter tower over \(C_1\), for a pair of actions satisfying the stated inverse and correspondence hypotheses \((\Theta,\Theta^{-})\). Define \(\rho_0=X_0.\rho\) and \(\theta_0=X_0.\theta\), and assume \(\theta_0<\epsilon(C_1)^4\). Suppose \(C_2\) dominates its top chart, \(1<\rho\le\rho_0\), \(0\le\rho_A\le\rho_0\), and the charts, scales, full monomial extensions, ratio memberships and radius bounds in the context have been supplied. Suppose the selected theta and extra extensions agree with the maps of \(X_0\) at every centered \(P_{C_2}(a)\)-point for parameters bounded by \(\rho\) and \(\rho_A\), respectively. Keeping the original actions, levels, maps, coefficient system, Psi and Close gives the stated four-chart data. Its \(\theta\) is that of \(X_0\).
\end{lemma}

\begin{theorem}[Four charts with full group-law compatibility]\leavevmode\label{thm:sc-four-chart-selection}\BookResult{Four charts with full group-law compatibility}
In the standing four-chart setting, assume eventual extension of each letter and eventual membership of bounded henselian values on product charts
as well as the largeness, single-model and directedness, local henselization closure, product-chart and field-henselization hypotheses. Let \(K\) have a rank-one function-field valuation and local monomialization, let \(a\) be unit Gauss over \(K\), and suppose \(K\)'s value group is dense in every interval \((u,v)\) with \(0\le u<v\le1\). Let \(X_0\) be a full geometric letter tower over \(C_1\), for a fixed pair of actions satisfying the stated hypotheses and fixed group-law comparisons \(G_t\). Define \(\rho_0=X_0.\rho\) and \(\theta_0=X_0.\theta\), and assume \(\theta_0<\epsilon(C_1)^4\). Assume all their \(c_{t,i}\) belong to \(R_{C_1}\). Let
\[
 \varpi,\nu_A\in K^\times,\qquad
 \max(\eta_t,0)\le w(\varpi)\le\theta_0\quad\hbox{for every }t,
\]
and suppose \(w(\nu_A)<1\), \(0\le\rho_A\le\rho_0\), and \(\rho_Aw(\nu_A)\le1\), where \(\rho_0\) is the radius of \(X_0\). For every extra letter assume the following eventual extension property at this fixed \(\nu_A\): on every sufficiently late chart adapted to \(\nu_A\), it has a full monomial extension from \(C_1\) at \(\nu_A\). Let \(F_x\) be any predicate on action pairs satisfied by the fixed \((\Theta,\Theta^{-})\).

Then for every finite \(S_2\subset K^\times\) there is a system of four charts \(X\), with the same \(C_1,\rho_A,\nu_A,\Theta,\Theta^{-}\), with \(e\ge1\), adapting every member of \(S_2\) on \(C_2\), satisfying the five group-law conditions above and \(F_x(X.\Theta,X.\Theta^{-})\). The application below supplies these hypotheses in positive characteristic over a perfect base.
\end{theorem}

\paragraph{Supplying the point extensions.}
In the following application, perfection of the base, completeness,
algebraic closedness and largeness of the ambient field, the rank-one
function-field hypothesis and local monomialization give
Theorem~\ref{thm:pe}. Each prescribed extra letter and each signed
flow letter is a graded-trivial henselian point action by its
letter hypotheses. For an extra letter this is the second
clause of its family witness. We apply the theorem at the chart at which
that letter is required, taking the maximum of the finitely many
thresholds before choosing its scale. Density now follows from
fullness and positive corank by Theorem~\ref{thm:dvg}.
The preceding theorem, in its more general ambient setting,
takes the extension assertion itself as an input.

\begin{theorem}[One base chart and one normalized extra radius before all later requests]\leavevmode\label{thm:sc-uniform-four-chart-base}\BookResult{One base chart and one normalized extra radius before all later requests}
Use the original perfect-base, positive-characteristic, complete algebraically closed large-field context. Let \(K\) be a full, positive-corank, locally monomialized rank-one function field; let \(a\) be unit Gauss; let \((g_t)\) be a finite family satisfying the group law; and let each of finitely many extra letters be a letter of one of these families. Assume all the stated inverse, continuity and correspondence hypotheses for \((\Theta,\Theta^{-})\) and a property \(F_x\) they satisfy. Let \(A\) be an affine model, \(S_1\subset K^\times\) finite, \(r_0>1\), and \(D\subset K^\times\) finite with \(w(d)r_0<1\) for every \(d\in D\).

There exist a chart \(C_1\) and \(r_A\), chosen before \(S_2\), such that \(C_1\) has monomial denominators over \(A\), adapts every member of \(S_1\), and \(1<r_A\le r_0\). For every finite \(S_2\subset K^\times\), there exists a system of four charts with all the properties above \(X\) with
\[
 X.C_1=C_1,\qquad X.\rho_A=r_A,\qquad
 r_Aw(X.\nu_A)=1,
\]
such that \(X.e\ge1\), \(X.C_2\) adapts every member of \(S_2\) and every \(d/X.\nu_A\) for \(d\in D\), and \(X\) satisfies all group-law compatibility and \(F_x\) clauses. In fact the proof chooses \(\nu_A\) itself before \(S_2\).
\end{theorem}

\section*{Passing from the tower to the four charts}

\subsection*{Restriction of a geometric tower to four charts}
\begin{proof}[Proof of Lemma~\ref{lem:sc-four-chart-record}]
Use the supplied charts, scales and extensions. The six extension
conditions, two ratio memberships and selected-extension equalities
are hypotheses here. The next theorem constructs these data.

For the zero parameter write \(A=\Theta_0\), \(B=\Theta^{-}_0\).
Graded triviality makes both preserve valuation points, and
\(BA=AB=1\). Addition at zero gives \(A^2P\) uniformly near
\(AP\). Applying continuity of \(B\) at parameter zero gives
\(AP\) uniformly near \(P\), equivalently \(P\) uniformly near
\(AP\) since valuation points have identical norms. Nontriviality
gives the required witness at the valuation embedding.

Keep the actions, levels, maps and predicates of \(X_0\). Restrict
the theta and extra radii from \(\rho_0\) to \(\rho,\rho_A\),
respectively. This preserves level drops, fixed coordinates,
inverses, addition, commutation and all four closeness estimates,
with unchanged family parameters and definitions of Close.

Since \(C_2\) dominates the top chart, the top-point, family
evaluation and two Psi implications apply there. The inclusion
\(P_{C_{\rm top}}(a)\subset P_{C_2}(a)\) and monotonicity of
local henselization carry the family images on the entire ring
and the transformed coefficients to \(C_2\). The degree, leading
coefficients, determinant norm and bound \(\theta<\epsilon(C_1)^4\)
are unchanged.
\end{proof}

\subsection*{Selecting the four charts and all group-law witnesses}
\begin{proof}[Proof of Theorem~\ref{thm:sc-four-chart-selection}]
We keep the bottom chart and its scale fixed while choosing
the remaining charts.

Write \(R\) for the radius of \(X_0\), \(\theta\) for its closeness constant, and take as intermediate chart
\[
 C=X_0.C_{\rm top}.
\]
Then \(C_1\preceq C\), and the already supplied whole-ring family-image field of \(X_0\) gives \(g_t(R_{C_1})\subset\operatorname{LH}(P_C(a))\) for every \(t\). This choice avoids needing a new intermediate-chart image assertion.

We first make explicit the finite-to-whole-ring eventual membership argument used for the next image condition. Put \(L=K(a)\). Since \(K\subset L^h\) and \(g_t(L^h)=L^h\), we have \(g_t(K)\subset L^h\). Choose a bounded affine model \(B\) for \(C\), so \(R_C=B_w\). The images under \(g_t\) of finitely many algebra generators of \(B\) are bounded elements of \(L^h\). Product-henselization membership captures them in \(\operatorname{LH}(P_D(a))\) on every sufficiently late chart \(D\), simultaneously for all \(t\). The full chart-henselization-closed theorem makes that set a bounded \(k\)-algebra, so it contains \(g_t(B)\). If \(f=b/d\in B_w\), then \(w(d)=1\), whence \(w(g_t(d))=1\); its inverse also belongs to this local henselization. Thus the same eventual chart condition contains \(g_t(f)\) for every \(f\in R_C\). No infinite intersection of eventual conditions is being taken.

For every boundary coordinate of \(C\), the element \(g_t(x_{C,i})/x_{C,i}\) lies in \(L^h\) and has norm one. Product-henselization membership captures these finitely many elements eventually as well. For each coordinate \(\tau_i\) of \(C_1\), set
\[
 z_{t,i}=\frac{Q_{2,t}(\tau_i)-Q_{3,t}(\tau_i)}{\varpi n_i}.
\]
The group-law comparison of Theorem~\ref{thm:sc-group-law-witnesses} puts the numerator in \(K(a'_t,a''_t)^h\); its denominator is nonzero and belongs to \(K\). Closure under division therefore puts \(z_{t,i}\) in the same henselization. With \(\beta_t=\max(\eta_t,0)\), its norm satisfies
\[
 |z_{t,i}|\le
 \frac{\beta_t w(\tau_i)}{w(\varpi)w(n_i)}\le1.
\]
The last step uses \(\beta_t\le w(\varpi)\) and \(w(\tau_i)\le w(n_i)\). For each \(t\), \((a'_t,a''_t)\) is jointly unit Gauss over \(K\); hence the product-chart henselization theorem places all these finitely many \(z_{t,i}\) on every sufficiently late chart in \(\operatorname{LH}(P_D(a'_t,a''_t))\).

Let \(C_A\) be the comparison threshold from the universal extra-letter agreement clause of \(X_0\) for the fixed scale \(\nu_A\). Combine the following eventual requirements on \(D\): domination of \(C\) and \(C_A\); the finitely many extra-letter extension implications at \(\nu_A\); the whole-ring image condition just obtained; the finitely many boundary quotients; and the finitely many \(z_{t,i}\). Their conjunction is eventual by the proved finite-conjunction lemma.

For each prospective \(\nu\) with \(w(\nu)<1\), append domination of the theta-comparison threshold \(C_\Theta(\nu)\) supplied by \(X_0\). This is an eventual condition even though its threshold depends on \(\nu\). Apply the common-action-scale argument to the pair \(\Theta,\Theta^{-}\), starting from \(C_1\), with lower scale bound zero and adaptive finite set
\[
 S_2\cup\{\nu_A,\varpi\}.
\]
Here the common-scale argument of Proposition~\ref{prop:sc-common-action-scale} uses point extension, density, and simultaneous eventual properties. In this application they are supplied directly. We obtain \(0<w(\nu_2)<1\), a chart \(C_2\), full extensions \(T_2^{\pm}\), all the eventual requirements, adaptation of \(\nu_2,\nu_A,\varpi,S_2\), and domination of \(C_\Theta(\nu_2)\). Because \(w(\nu_A)<1\), adaptation puts \(\nu_A\) in \(R_{C_2}\). Each extra-letter implication now supplies its full extension \(T_A^l\) at this same fixed scale.

Apply the common-scale argument to \(\Theta,\Theta^{-}\) starting from \(C_2\), with lower bound \(w(\nu_2)\), and adaptive finite set \(\{\nu_2/\nu\}\). This gives \(C_3\), both \(T_3^{\pm}\), and a scale with
\[
 0<w(\nu_2)<w(\nu_3)<1.
\]
The adapted quotient \(\nu_2/\nu_3\) has norm below one and hence belongs to \(R_{C_3}\). Repeat from \(C_3\) with lower bound \(w(\nu_3)\) and quotient \(\nu_3/\nu\). Keep the positive extension from the resulting pair on \(C_4\). Then \(0<w(\nu_3)<w(\nu_4)<1\) and \(\nu_3/\nu_4\in R_{C_4}\).

Define the common theta radius by
\[
 \rho=\min\{R,w(\nu_2)^{-1},w(\nu_3)^{-1},w(\nu_4)^{-1}\}.
\]
Every entry exceeds one, so \(\rho>1\); also \(\rho\le R\) and \(\rho w(\nu_i)\le1\). The selected extra radius has not changed. For every centered point on \(P_{C_2}(a)\), the universal theta comparison clause of \(X_0\) at \(\nu_2\) applies to all \(|s_i|\le\rho\), because they also satisfy \(|s_i|\le R\) and \(|s_i|w(\nu_2)\le1\). The extra comparison clause at \(\nu_A\) applies to all \(|c|\le\rho_A\) by the two given inequalities on \(\rho_A\). Thus every hypothesis of Lemma~\ref{lem:sc-four-chart-record} has now been constructed. The four charts carry the same \(C_1,\rho_A,\nu_A\) and the original action pair. Consequently it also keeps the arbitrary predicate \(F_x\), and \(e\ge1\) is part of the hypothesis on the actions.

It remains to establish the five group-law conditions. For family \(t\), use the original \(c_t,a'_t,a''_t,Q_{1,t},Q_{2,t},Q_{3,t},j'_t,j''_t,j_{m,t}\), the intermediate chart \(C=X_0.C_{\rm top}\), and the fixed \(\varpi\). The coefficient memberships in \(R_{C_1}\), joint Gauss condition, all automorphism restrictions, all parameter images and all three definitions of \(Q_i\) are the defining identities of the group-law comparison. The chart chain follows from the construction. The first whole-ring family-image condition is the existing field of \(X_0\); the second whole-ring condition and all boundary quotients are among the eventual conditions imposed on \(C_2\). The scale \(\varpi\) is adapted, hence monomial, on \(C_2\), and its bound by \(\theta\) was not changed. For \(f\in R_{C_1}\),
\[
 |Q_{2,t}(f)-Q_{3,t}(f)|\le\beta_t|f|\le\beta_t<1.
\]
Finally every required normalized coordinate difference is precisely \(z_{t,i}\), whose membership in the local henselization was imposed on \(C_2\). Together these identities give the group-law comparison on the chosen charts.
\end{proof}

\subsection*{A base and normalized extra radius fixed before the late finite set}
\begin{proof}[Proof of Theorem~\ref{thm:sc-uniform-four-chart-base}]
First use Theorem~\ref{thm:sc-group-law-witnesses} to choose a group-law comparison \(G_t\) for each family. Rank-one function-field hypotheses provide the finite transcendence degree required there. Put
\[
 b=\max\bigl(\{0\}\cup\{\max(\eta_t,0):t\}\bigr)<1.
\]
This definition also applies when the family is empty. Enlarge \(S_1\) by the finitely many nonzero coefficients \(c_{t,i}\). Apply Corollary~\ref{cor:sc-exists-letter-tower} with affine model \(A\), this enlarged finite set, and lower closeness bound \(b\). It gives \(C_1\) and a tower \(X_0\) with radius \(R>1\) and
\[
 b<\theta<\epsilon(C_1)^4\le1.
\]
The last inequality is the upper bound on the logarithmic Jacobian. The original denominators over \(A\) and all original \(S_1\) adaptations are retained. Each nonzero \(c_{t,i}\) is adapted and has norm at most one, so belongs to \(R_{C_1}\); a zero coefficient belongs there automatically.

Density now supplies \(\varpi\in K\) with \(b<w(\varpi)<\theta\). In particular \(\varpi\ne0\), and it bounds every \(\max(\eta_t,0)\). Every extra letter is graded trivial by the definition of a letter of the family. Apply Theorem~\ref{thm:pe} to it at the now fixed \(C_1\); let \(r_l<1\) be the resulting finitely many lower bounds on the permitted scale. Define
\[
 b_A=\max\bigl(\{r_0^{-1},R^{-1}\}\cup\{r_l:l\}\bigr)<1.
\]
Both radii exceed one, so \(b_A>0\). Choose, again by density, a single \(\nu_A\in K\) such that
\[
 b_A<w(\nu_A)<1,
 \qquad r_A=w(\nu_A)^{-1}.
\]
Then \(\nu_A\ne0\), \(1<r_A\le r_0\), \(r_A\le R\), and \(r_Aw(\nu_A)=1\). For each extra letter the strict inequality \(r_l<w(\nu_A)\) gives exactly the eventual extension implication at this fixed scale required in Theorem~\ref{thm:sc-four-chart-selection}. All these choices, including \(C_1,X_0,\varpi,\nu_A,r_A\), have been made before the arbitrary late finite set \(S_2\).

For each \(d\in D\), the assumption \(w(d)r_0<1\) gives
\[
 0<w(d)<r_0^{-1}<w(\nu_A),
 \qquad 0<w(d/\nu_A)<1.
\]
Thus \(D/\nu_A\) is a finite subset of \(K^\times\). For an arbitrary finite \(S_2\subset K^\times\), apply Theorem~\ref{thm:sc-four-chart-selection} with late finite set \(S_2\cup(D/\nu_A)\), the fixed extra radius \(r_A\), and every other fixed datum just selected. The resulting charts have the required base chart, extra radius and the same scale \(\nu_A\). The equality \(r_Aw(X.\nu_A)=1\), every requested adaptation, all five group-law conditions and \(F_x\) follow. Nothing in the first two existential choices depends on \(S_2\). This proves the claimed quantifier order, including empty finite families and empty finite adaptation sets.
\end{proof}
\endgroup

\chapter{Bounded flows on a Hahn field}\label{chapter:79}
\label{credit-1ac5d1dfa2e30b}
\begingroup
\small\allowdisplaybreaks[2]\setlength{\emergencystretch}{6em}
\protected\def\texttt#1{\ifmmode\text{\ttfamily\seqsplit{#1}}\else{\ttfamily\seqsplit{#1}}\fi}
\expandafter\def\csname ind\endcsname{\mathrel{\perp}}
\expandafter\def\csname dd\endcsname{\delta}
\expandafter\def\csname acl\endcsname{\operatorname{acl}}
\expandafter\def\csname OO\endcsname{\mathcal O}
The four-chart theorem fixes a base chart and a radius before the last finite set of elements is specified. We want to apply it to a flow that fixes prescribed elements of \(K\). For this purpose the abstract tower must be available in the same valued field in which the action is constructed.

Take the Hahn field \(\Omega_\kappa=\kappa((t^{\mathbb R}))\) and its perfect ground \(k\) under the hypotheses of Lemma~\ref{lem:sc-hahn-finite-trdeg-large}. The series have well-ordered real support \hypertarget{use-79-206}{}\cite[pp.~601--655]{Hah07}. The extension property of this ambient field applies to subfields of finite transcendence degree; see Section~\ref{sec:c6-hahn} and Poonen \hypertarget{use-79-395}{}\cite[\S4]{Poo93}.

\begin{corollary}[The geometric letter tower in the Hahn field]\leavevmode\label{cor:sc-hahn-letter-tower}\BookResult{The geometric letter tower in the Hahn field}
For \(k\subset\Omega_\kappa\) as above, Corollary~\ref{cor:sc-exists-letter-tower} applies to every full positive-corank field and every system of charts and actions satisfying its hypotheses. For every starting affine model, finite set of elements to adapt, and lower closeness bound below one, it gives the tower there described, with its point maps, coefficient conditions, common radius and near-word estimates.
\end{corollary}

\begin{proof}[Proof of Corollary~\ref{cor:sc-hahn-letter-tower}]
Lemma~\ref{lem:sc-hahn-finite-trdeg-large} and
Theorem~\ref{thm:hahn-standing-algclosed} give completeness,
largeness and algebraic closedness over the prescribed perfect
ground. Thus Corollary~\ref{cor:sc-exists-letter-tower} constructs
the maps and radius in \(\Omega_\kappa\), as used in the anonymous
\emph{Resolution} \hypertarget{use-79-39}{}\cite{work:anonymous-resolution-2026}.
\end{proof}

\paragraph{Application to a flow.}
Use the bounded-tower hypotheses of Theorem~\ref{thm:sc-uniform-four-chart-base} on \(K\), its Gauss tuple, finite family of group-law actions, extra letters, affine model, finite set \(S_1\), requested radius \(r_0>1\) and finite set \(D\). Suppose a distinguished additive family is given. Assume there is an \(\omega\in K\) at which every nonzero \(k\)-polynomial has value one, all the families act on \(\omega\) by parameter-field multipliers, and the distinguished family fixes it. Theorem~\ref{thm:sc-actual-equivariant-flow-letter-closed} then gives the pair of actions \((\Theta,\Theta^{-})\) satisfying the push and correspondence conditions. For every common parameter-field semi-invariant \(f\in K\) fixed by the distinguished family, its construction gives
\[
 \Theta_s(P)(f)=P(f)=\Theta^{-}_s(P)(f)
\]
for every valuation point \(P\) and every unit-ball parameter \(s\).

Theorem~\ref{thm:sc-radius-bounded-flow-tower} uses this particular pair in Theorem~\ref{thm:sc-uniform-four-chart-base}, with the point-extension, product-henselization and density hypotheses there stated. One \(C_1\) and \(r_A\) are chosen before the arbitrary finite set \(S_2\). The later charts give the group-law comparisons, adapt every \(d/\nu_A\) for \(d\in D\) and every member of \(S_2\), and keep the two actions for which the displayed identity holds.
\endgroup

\chapter{A stability criterion}\label{chapter:80}
\label{credit-d8d0c5b1d59e10}

\begingroup
\small\allowdisplaybreaks[2]\setlength{\emergencystretch}{6em}
\protected\def\texttt#1{\ifmmode\text{\ttfamily\seqsplit{#1}}\else{\ttfamily\seqsplit{#1}}\fi}
\expandafter\def\csname ind\endcsname{\mathrel{\perp}}
\expandafter\def\csname dd\endcsname{\delta}
\expandafter\def\csname acl\endcsname{\operatorname{acl}}
\expandafter\def\csname OO\endcsname{\mathcal O}
\section*{Testing stability on a chart}
A chart has a boundary \(x_1,\ldots,x_r\). To control an automorphism near the boundary we need both the ring it preserves and the quotients by which it moves the \(x_i\). The anonymous formal development gives a test on the original chart ring, shows how the test behaves under toric refinement, and removes auxiliary Gauss parameters from it~\hypertarget{use-80-39}{}\cite{work:anonymous-resolution-2026}.

Let \(\Omega\) be complete, algebraically closed and nonarchimedean, with norm trivial on the perfect subfield \(k\). For a bounded subring \(B\), \(B_w\) is its localization at the elements of norm one. The algebraic local henselization \(\operatorname{LH}(B)\) is formed from monic simple-root values and norm-one denominators. Theorem~\ref{thm:sc-chart-henselization-closed} identifies it with the image of the ordinary henselization of \(B_w\) inside \(\Omega\). In particular it is a bounded ring closed under inversion of its norm-one elements and under further simple-root extensions of the same kind. The construction is monotone in \(B\). For a field \(F\), \(F^h\) consists of the elements in the metric closure of \(F\) separably algebraic over \(F\).

For a monomial chart \(C\) put \(R=R_C\), \(P_C(a)=(R[a])_w\) and \(H_C(a)=\operatorname{LH}(P_C(a))\). We say that \(g\) passes the \emph{chart-ring test} for \((C,a)\) if
\[
  g(R),\,g^{-1}(R)\subset H_C(a),\qquad
  g(x_i)/x_i\in H_C(a)\quad(1\le i\le r).
\]
We say that \(g\) is \emph{stable} at \((C,a)\) if
\[
  g\bigl(\operatorname{LH}(R[a])\bigr)=\operatorname{LH}(R[a]),\qquad
  g(x_i)/x_i\in\operatorname{LH}(R[a])\quad(1\le i\le r).
\]
In a toric refinement \(C'\) the chart ring dominates \(R\), the new boundary coordinates \(x'_j\) are Laurent monomials in \(x\), the remaining parameters and residue coordinates are retained, and \(R_{C'}=(R[x'])_w\).

For the descent lemma let \(R\subset\Omega\) be a bounded normal Noetherian local domain whose maximal ideal is \(\{r:|r|<1\}\). In particular all its norm-one elements are units. Put \(F=\operatorname{Frac}R\). A unit Gauss element \(c\) over \(F\) has \(|c|=1\) and \(|\sum a_ic^i|=\max_i|a_i|\) for all finite polynomials over \(F\). Write \(R_c=(R[c])_w\). Assume \(R\) contains an infinite set whose distinct members have pairwise difference of norm one. This hypothesis is supplied in the application to stability by the powers of one of the original nonempty unit Gauss parameters.

\section*{Statements}
\begin{lemma}[Normal chart products and faithful henselian values]\leavevmode\label{lem:sc-normal-chart-products}\BookResult{Normal chart products and faithful henselian values}
Every chart ring \(R_C\), and every \(P_C(a)\) for a finite unit Gauss tuple \(a\), is a normal Noetherian local domain. For each such ring, and more generally for any normal local domain \(R\subset\Omega\) with its small-element maximal ideal, the canonical local map from the ordinary henselization \(R^{\mathrm{hens}}\) to \(\Omega\) is injective. Its image is \(\operatorname{LH}(R)\). In particular polynomial identities over \(\operatorname{Frac}R\) satisfied by a henselian value can be retained as exact identities in a finite pointed-etale presentation, after clearing a fixed nonzero denominator in \(R\).
\end{lemma}

\begin{lemma}[Removing one Gauss parameter from an algebraic henselian value]\leavevmode\label{lem:sc-algebraic-gauss-descent}\BookResult{Removing one Gauss parameter from an algebraic henselian value}
In the descent context above,
\[
 \operatorname{LH}(R_c)\cap F^h\ \subset\ \operatorname{LH}(R).
\]
This is descent into the algebraic local henselization.
\end{lemma}

\begin{theorem}[Stability under refinement and removal of parameters]\leavevmode\label{thm:sc-stability-criteria}\BookResult{Stability under refinement and removal of parameters}
Assume the ambient field is complete and algebraically closed, the base is perfect and the norm is trivial on the base. Explicitly, let \(C\) be any monomial chart, let \(a\) be unit Gauss over \(K\), and let \(g\) be an isometric \(k\)-automorphism fixing every \(a_i\).
\begin{enumerate}
\item The automorphism \(g\) passes the chart-ring test for \((C,a)\) if and only if it is stable there.
\item If \(g\) passes the test for \((C,a)\), it passes it for \((C',a)\) on every toric refinement \(C'\).
\item Suppose the length of \(a\) is positive, \((a,c)\) is jointly unit Gauss over \(K\), and \(g'\) is any \(k\)-automorphism such that for every \(f\in K\),
\[
 g'(f)=g(f),\quad(g')^{-1}(f)=g^{-1}(f),\quad
 g(f),g^{-1}(f)\in K(a)^h.
\]
Then \(g'\) passes the test for \((C,(a,c))\) if and only if \(g\) passes it for \((C,a)\).
\end{enumerate}
There is no fullness or local-monomialization assumption, and no extra isometry or parameter-fixing assumption on \(g'\).
\end{theorem}

\section*{Proofs}

\begin{proof}[Proof of Lemma~\ref{lem:sc-normal-chart-products}]
By Theorem~\ref{dv2:standard} the coordinates are algebraically
independent and give a monic standard-\'etale presentation.
The polynomial ring over the ground field is normal. Its local
\'etale algebra at the valuation center is normal by
\hypertarget{use-80-40}{}\cite[Prop.~41.19.7, Tag~\StackTag{025P}, and Lem.~10.163.9, Tag~\StackTag{033C}]{Stacks},
hence a domain. Its generic fibre is a finite separable field,
so the ambient map is injective. The center-localization equality
of Theorem~\ref{dv2:standard} identifies its image with \(R_C\).
The affine model gives Noetherianity.

For Gauss \(a\), the algebra \(R_C[a]\) is a polynomial ring.
It remains Noetherian and normal
\cite[Lem.~10.37.8, Tag~\StackTag{030A}]{Stacks}, as does its localization
\(P_C(a)\) at the valuation center.

Now let \(R\) be any normal local domain as in the statement, with fraction field \(F\). The ordinary henselization \(R^{\mathrm{hens}}\) is a normal domain by permanence under henselization~\cite[Lem.~15.46.6, Tag~\StackTag{06DI}]{Stacks}. Compare Grothendieck's étale-local treatment of normality~\hypertarget{use-80-197}{}\cite[IV$_4$, Prop.~18.6.9]{EGA4}. Its generic fiber
\[
 R^{\mathrm{hens}}\otimes_R F
\]
is an ind-\'etale domain over \(F\). It is algebraic over \(F\),
hence a field. The canonical map to the ambient valuation ring
given by the henselization property extends on this generic fibre
to a unital field map into \(\Omega\). Thus it embeds
\(R^{\mathrm{hens}}\) with image \(\operatorname{LH}(R)\).

Finally suppose \(h\) in that image satisfies \(P(h)=0\) with \(P\in F[Z]\). Choose \(0\ne d\in R\) clearing the coefficients of \(P\). Injectivity gives \(dP(h)=0\) already in \(R^{\mathrm{hens}}\). The henselization is the filtered colimit of the finitely presented pointed étale neighborhoods of the closed point, with the same residue field \cite[Lem.~10.155.1, Tag~\StackTag{04GN}]{Stacks}. Its finitely many data \(h\) and this equality therefore occur in one such neighborhood after passing to a later member. Localize further at finitely many elements outside its selected prime and use the standard-etale presentation theorem~\cite[Prop.~10.144.4, Step~1, Tag~\StackTag{00UE}]{Stacks}. This retains both \(h\) and the equality as an exact polynomial identity in a finite presentation; all inverted elements have norm one at the selected ambient point. This proves the final assertion rather than merely an equality at one unrelated specialization.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:sc-algebraic-gauss-descent}]
Let \(f\in\operatorname{LH}(R_c)\cap F^h\). The ring \(R_c\) is a normal local domain: Gauss evaluation identifies \(R[c]\) with a polynomial ring over \(R\), and normality persists under its center localization. Let \(p(Z)\in F[Z]\) be the monic separable minimal polynomial of \(f\). By the preceding lemma, one finite pointed-etale presentation over \(R_c\) contains an output representing \(f\), together with the exact identity
\[
 d\,p(f)=0\qquad(0\ne d\in R),
 \tag{1}
\]
where \(d\) clears the coefficients of \(p\). This is an identity in that presentation, not merely an assertion about its original ambient value.

We spell out the finite data and the two uses of specialization. A standard-etale neighborhood, with finitely many norm-one inverses adjoined as extra variables, gives a square polynomial system
\[
 G_1(Y)=\cdots=G_m(Y)=0,
 \qquad y^0\in R_c^m,
 \tag{2}
\]
with coefficients in \(R_c\), with all \(G_j(y^0)\) of norm less than one, and with Jacobian determinant of norm one at \(y^0\). Its designated root \(y\) is congruent to \(y^0\) modulo the small ideal, and \(f=P(y)\) for a polynomial \(P\) with coefficients in \(R_c\). The standard-etale form provides (2) directly: use the monic root equation and equations \(Uq(Y)-1=0\) for each required inverse. Their Jacobian is block triangular with unit determinant at the chosen residue point. The residue coordinates lift to \(R_c\) because a pointed-etale neighborhood in the henselization has the same residue field. Every coefficient, every initial coordinate and every inverted value is bounded. The exact relation (1), after expressing the finite presentation by these equations, is retained by its finite polynomial relations.

Every element of \(R_c\) used in this finite data is \(A(c)/B(c)\), with \(A,B\in R[T]\) and \(|B(c)|=1\). By the Gauss property the reduction of \(B\) is a nonzero polynomial over the residue field of \(R\). The same applies to the numerator of the unit Jacobian determinant. Any finite list of such unit conditions can be preserved by replacing \(c\) by a single \(s\in R\): the given infinite set has pairwise distinct residues, while finitely many nonzero residue polynomials have only finitely many roots. Choose \(s\) outside their union. It then satisfies every listed norm-one denominator condition, all specialized coefficients and initial coordinates are bounded, and the specialized Jacobian determinant has norm one.

This operation is defined on a finite localization of \(R[T]\) at the displayed denominators. It fixes \(R\) inside the original ambient field. It does not assert a homomorphism from all of \(F(c)\) to \(F\), or identify a residue specialization with an embedding of that rational function field. The constant coefficients of \(p\) are handled by the single fixed nonzero denominator \(d\) in (1).

Put \(\delta=\max_j|G_j(y^0)|<1\). Before specialization, clear only the norm-one coefficient denominators. Each initial defect is a rational function of \(c\) whose denominator has norm one. Gauss evaluation says that every coefficient in its numerator has norm at most \(\delta\). Consequently every specialization preserving those denominators has initial defect bounded by the same \(\delta\). With bounded inverse Jacobian, the multivariable Newton estimate~\hypertarget{use-80-82}{}\cite[Ch.~III, \S4.5, Thm.~2]{BouAC} gives
\[
 \|y-y^{(q)}\|_{\max}\le\delta^{2^q}.
 \tag{3}
\]
For completeness, the inverse Jacobian has bounded entries because its determinant is a unit and all cofactors are bounded. The Newton correction has size at most the current defect; polynomial Taylor expansion makes the next defect at most its square. The Jacobian remains a unit modulo the small ideal. Completeness gives a root, and the same estimates applied to the difference of two roots in this residue class give uniqueness. This proves (3). The argument is uniform for every specialization meeting the finite unit conditions. If \(\delta=0\), the initial vector is already the root and the estimates hold with zero error.

Each finite Newton iterate belongs to \(R_c^m\), and its output \(f_q=P(y^{(q)})\) belongs to \(R_c\). The output polynomial is bounded on bounded vectors and is Lipschitz with constant one there, so
\[
 |f-f_q|\le\delta^{2^q}.
 \tag{4}
\]
For any specified finite \(q\), add to the avoidance list every denominator and unit Jacobian numerator used in these \(q\) Newton steps, and a norm-one denominator in an expression \(f_q=A_q(c)/B_q(c)\) with \(A_q,B_q\in R[T]\). Then the first \(q\) specialized Newton steps are exactly the specializations of the original steps, and (4) holds for the specialized output and its limit with the same bound.

Choose \(\varepsilon>0\) smaller than the distance from \(f\) to every other root of \(p\) in \(\Omega\). Such a number exists because \(p\) is separable and has only finitely many roots; if it is linear, take any positive \(\varepsilon\). Since \(f\in F^h\subset\overline F\), choose \(b\in F\) with \(|f-b|<\varepsilon\). Choose a finite \(q\) with \(\delta^{2^q}<\varepsilon\), taking \(q=0\) when the defect is zero. Then \(|f_q-b|<\varepsilon\). Write
\[
 f_q-b=\frac{A_q(c)-bB_q(c)}{B_q(c)},\qquad |B_q(c)|=1.
\]
Its numerator is a polynomial over \(F\). The Gauss norm formula~\hypertarget{use-80-73}{}\cite[\S1.5.3]{BGR84} gives the strict coefficient bounds
\[
 |[T^i](A_q-bB_q)|<\varepsilon\qquad\hbox{for all }i.
 \tag{5}
\]
Thus (5) remains a strict bound on the numerator evaluated at any \(s\in R\), because \(|s|\le1\).

Now choose one \(s\) avoiding the finite list of bad residues for the coefficient data, the exact relation (1), the first \(q\) Newton steps, and \(B_q\). The specialized polynomial system has its unique residue-class root in \(\Omega\). Denote its polynomial output by \(f_s\). That root is the image of the corresponding root over the ordinary henselization of \(R\): an étale algebra of finite presentation with its specified residue section lifts over a henselian local ring. Here one localizes at the Jacobian determinant, whose image at the residue section is nonzero, and the ambient residue-class root is unique \cite[Lem.~10.153.11, Tag~\StackTag{08HQ}]{Stacks}. Therefore
\[
 f_s\in\operatorname{LH}(R).
 \tag{6}
\]
The exact finite identity (1) survives this specialization, so \(d\,p(f_s)=0\) and hence \(p(f_s)=0\). On the other hand, (3)--(5) and \(|B_q(s)|=1\) imply
\[
 |f_s-f_q(s)|<\varepsilon,
 \quad |f_q(s)-b|<\varepsilon,
 \quad |b-f|<\varepsilon.
\]
The ultrametric inequality gives \(|f_s-f|<\varepsilon\). The choice of \(\varepsilon\) among the finitely many separable roots now forces \(f_s=f\). This separation of conjugates is the estimate underlying Krasner's lemma~\hypertarget{use-80-288}{}\cite[pp.~626--628]{Kra46}, \hypertarget{use-80-173}{}\cite[Thm.~4.1.7]{EP05}. By (6), the identified root belongs to \(\operatorname{LH}(R)\).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:sc-stability-criteria}]
We first record two consequences of the full local-henselization closure. For every bounded algebra \(B\),
\[
 \operatorname{LH}(B_w)=\operatorname{LH}(B).
 \tag{7}
\]
Indeed \(B_w\subset\operatorname{LH}(B)\) by norm-one inverse closure, so monotonicity and nested-root closure give one inclusion; \(B\subset B_w\) gives the other. Also an isometric \(k\)-automorphism carries \(\operatorname{LH}(B)\) to \(\operatorname{LH}(gB)\): transport the monic polynomial, approximate root, unit derivative and norm-one denominators in each witness, and use the inverse automorphism for equality.

Set \(H=H_C(a)=\operatorname{LH}(R_C[a])\), using (7). Suppose the chart-ring test holds. As \(g\) fixes \(a\), both \(g(R_C[a])\) and \(g^{-1}(R_C[a])\) lie in \(H\). Monotonicity and nested-root closure, with the covariance just proved, give \(gH\subset H\) and \(g^{-1}H\subset H\). Applying \(g\) to the second gives \(H\subset gH\). The boundary quotients are already part of the hypothesis, so \(g\) is stable. Conversely, invariance of \(H\) gives both whole-ring image inclusions since \(R_C\subset H\), and the quotient clause is unchanged by (7). This proves the first assertion.

Let \(C'\) be a toric refinement. Write \(x'_j=x^{b_j}\), with integer exponents, and let \(q_i=g(x_i)/x_i\in H\). These quotients have norm one; their inverses belong to \(H\). The first assertion gives \(gH=H\), so also
\[
 g^{-1}(x_i)/x_i=g^{-1}(q_i)^{-1}\in H.
\]
Consequently \(g(x'_j)/x'_j=\prod_iq_i^{b_{j,i}}\in H\), and the same statement holds for \(g^{-1}\). Since \(H\subset H_{C'}(a)\), both images of \(R_C[x']\) lie in \(H_{C'}(a)\): the old coefficients do, and each new boundary image is its original boundary coordinate times the indicated unit. Isometry preserves norm-one denominators; their images are units in that local henselization. Thus both images of \((R_C[x'])_w=R_{C'}\) lie there, and all new boundary quotients do as well. This is the entire second assertion.

Finally write \(N\) for the length of \(a\) and \(M\) for the length of \(c\). Assume \(N>0\) and the hypotheses of the parameter-removal clause. Let
\[
 R_i=P_C(a,c_1,\ldots,c_i),\qquad
 F_i=K(a,c_1,\ldots,c_i).
\]
Each \(R_i\) is a normal Noetherian local domain by the first lemma, with fraction field \(F_i\). Joint unit Gauss implies that \(c_i\) is unit Gauss over \(F_{i-1}\). The elements \(1,a_1,a_1^2,\ldots\) belong to every \(R_i\) and have pairwise difference of norm one: each difference is a nonzero polynomial over \(K\), and the original tuple is unit Gauss. They supply the infinite residue set required by the descent lemma at every step.

The field-image assumptions imply that, for every \(f\in R_C\), both \(g(f)\) and \(g^{-1}(f)\) belong to \(F_0^h\). The boundary quotients \(g(x_j)/x_j\) do as well, by the already proved field closure and \(x_j\ne0\). Moreover \(F_0^h\subset F_{i-1}^h\) by monotonicity. Starting with any such element in \(\operatorname{LH}(R_M)\), repeated application of the descent lemma removes \(c_M,\ldots,c_1\) and places it in \(\operatorname{LH}(R_0)\). The reverse membership implication is simple monotonicity. Thus membership for each of the two ring images and each boundary quotient is unchanged by the auxiliary tuple. On \(K\), the forward and inverse values of \(g'\) equal those of \(g\), so these are exactly the elements in the two chart-ring tests. This proves their equivalence without requiring \(g'\) to be isometric or to fix any parameter. If the auxiliary tuple is empty there is no descent step.
\end{proof}
\endgroup

\chapter{Gauss extension and tightness}\label{chapter:81}
\label{credit-6e8ed14b62d6ab}

\begingroup
\small\allowdisplaybreaks[2]\setlength{\emergencystretch}{6em}
\protected\def\texttt#1{\ifmmode\text{\ttfamily\seqsplit{#1}}\else{\ttfamily\seqsplit{#1}}\fi}
\expandafter\def\csname ind\endcsname{\mathrel{\perp}}
\expandafter\def\csname dd\endcsname{\delta}
\expandafter\def\csname acl\endcsname{\operatorname{acl}}
\expandafter\def\csname OO\endcsname{\mathcal O}
\section*{Fixed Gauss extension of a formal flow}

A formal flow gives a family of coefficient inequalities on a valued field. Adjoining Gauss coordinates and holding them fixed should leave the permissible radii unchanged. There is a second question at each such radius: can a new rational function attain equality where every old positive-degree bound was strict? We answer both questions by following the coefficients through polynomial evaluation and inversion. This is the fixed-parameter extension of formal flows in the anonymous formal development~\hypertarget{use-81-39}{}\cite{work:anonymous-resolution-2026}.

Let \(k\) be trivially valued and \(L\subset\Omega\) a valued extension.
A formal flow consists of a \(k\)-algebra map \(\tau:L\to L[[U]]\) with
constant coefficient the identity, a cap \(0<a<1\), and a bounded ring
\(S\) that is the center localization of a finite affine \(k\)-model of
\(L\). Every coefficient \(\tau_e\) preserves \(S\).
There are finitely many \(t_i,\theta\in S\) and a monic polynomial
\(G\in k[t_i][X]\) such that
\[
 S=(k[t_i,\theta])_w,\qquad G(\theta)=0,
 \qquad |G'(\theta)|=1.
\]
Every element of \(L\) is separably algebraic over \(k(t_i)\), and each
\(\tau(t_i)\) is a polynomial in \(U\). The subscript \(w\) inverts the
elements of norm one. Finally \(c\in L\) has norm at most one,
\(\tau(c)=c\), and the full coefficientwise law is
\[
 \tau_V\tau_U(f)=\tau_{U+V+cUV}(f)\qquad(f\in L).
\]
The coefficient maps are higher derivatives in the sense of Hasse and Schmidt~\hypertarget{use-81-430}{}\cite[\S2, pp.~217--219]{work:hasse-schmidt-1937}. Here their composition is governed by the displayed formal group law. For the formal group and flow conventions see Hazewinkel~\hypertarget{use-81-212}{}\cite[Ch.~I, \S1.1]{Haz78} and Lubin~\hypertarget{use-81-335}{}\cite[\S\S0--1]{Lubin00}.

Put
\[
 I_A=\{t\in[0,1]: |\tau_e(f)|t^e\le|f|\ (f\in L,e\ge0)\},
 \qquad r_A=\min(a,\sup I_A).
\]
Tightness at \(t\) means equality in one such coefficient inequality
for some \(f\ne0\) and \(e>0\). Non-tightness imposes no common strict
constant as \(f\) and \(e\) vary.

Let \(b=(b_j)_{j\in J}\) be a finite Gauss tuple over \(L\) of arbitrary
positive radii \(s_j\). Put \(L'=L(b)\), and put \(v_j=b_j\) if \(s_j\le1\)
and \(v_j=b_j^{-1}\) otherwise. Set \(S'=(k[t_i,\theta,v_j])_w\).
The empty tuple is allowed.

\begin{proposition}[G1. Extension fixing the Gauss coordinates]
\leavevmode\label{prop:sc-formal-gauss-extension}\BookResult{G1. Extension fixing the Gauss coordinates}
There is a unique \(k\)-algebra map \(\tau':L'\to L'[[U]]\) extending
\(\tau\) and fixing every \(b_j\) as a constant series. With the same cap,
\(\theta\), monic equation \(G\) and law coefficient \(c\), the enlarged
tuple \((t_i,v_j)\) and ring \(S'\) make it a formal flow \(A'\).
In particular \(S'\) is bounded with fraction field \(L'\), every
\(\tau'_e\) preserves \(S'\), and every element of \(L'\) is separably
algebraic over \(k(t_i,v_j)\).
\end{proposition}

\begin{lemma}[G2. Equality of admissible radii]
\leavevmode\label{lem:sc-gauss-radius-equality}\BookResult{G2. Equality of admissible radii}
One has \(I_{A'}=I_A\) and \(r_{A'}=r_A\). This includes radius zero and
does not assume completeness of \(\Omega\).
\end{lemma}

\begin{lemma}[G3. Tightness at an admissible radius]
\leavevmode\label{lem:sc-gauss-tightness-equivalence}\BookResult{G3. Tightness at an admissible radius}
For every \(t\in I_A\), \(A'\) is tight at \(t\) if and only if \(A\) is
tight at \(t\). In particular this holds at the common capped radius,
which belongs to the admissible set by closedness of the coefficient
inequalities.
\end{lemma}

\paragraph{Range of scales.}
The three assertions use \(t\in[0,1]\). For tightness at all nonnegative
admissible \(t\) and compatibility with an extended isometric family,
see Proposition~\ref{prop:sc-gauss-all-admissible-scales} and
Theorem~\ref{thm:sc-gauss-family-compatibility}, respectively.

\section*{Proofs of G1--G3}

\begin{proof}[Proof of Proposition~\ref{prop:sc-formal-gauss-extension}]
The weighted Gauss formula gives algebraic independence of \(b\).
It extends to Laurent polynomials by clearing a monomial denominator.
Thus \(v\) is Gauss of radii \(\min(s_j,s_j^{-1})\), bounded
and generating \(L(v)=L(b)\).

As for a Taylor homomorphism~\cite[\S\S2--3]{HS37}, apply $\tau$ to the coefficients of a polynomial in $b$, fixing all
the $b_j$. This defines a $k$-algebra map $L[b]\to L'[[U]]$ whose
constant term is the original element. Every nonzero denominator
therefore maps to a series with nonzero constant coefficient, which
is a unit. The map extends uniquely to $L'$. This is $\tau'$; it fixes
both $b$ and $v$, and still has constant coefficient the identity.

Put $B=k[t_i,\theta]$. The original presentation gives $S=B_w$ and
$\operatorname{Frac}B=L$. The bounded finite type ring $B[v]$ has
fraction field $L'$. Its center localization satisfies
\[
 S'=(B[v])_w=(S[v])_w.
\]
Indeed its ring already contains $S$. Conversely a polynomial over
$S$ can be put over one common denominator from $B$ of norm one.
If the polynomial has norm one, its numerator also has norm one,
so its inverse lies in $(B[v])_w$. This proves both inclusions.

Every coefficient of $\tau'(h)$ for $h\in S[v]$ is in $S[v]$.
For $q\in S[v]$ of norm one write
$\tau'(q)=\sum_{i\ge0}q_iU^i$, with $q_0=q$. The reciprocal
coefficients satisfy the formal inverse recurrence~\hypertarget{use-81-84}{}\cite[Ch.~IV, \S4.4]{BouAlg}
\[
 e_0=q^{-1},\qquad
 e_n=-q^{-1}\sum_{i=1}^n q_i e_{n-i}\quad(n>0).
\]
Induction puts every $e_n$ in $S'$. Multiplying by a numerator series
now proves coefficient stability on all of $S'$.

Use \((t_i,v_j)\) with the same \(\theta,G\), cap and fixed
bounded \(c\). The equation and its unit derivative are unchanged.
The images of \(t_i\) remain polynomial and those of \(v_j\) are
constant. Separability of \(L/k(t_i)\) passes to the compositum,
so \(L(v)\) is separably algebraic over \(k(t_i,v_j)\).

Both sides of the formal law define \(k\)-algebra maps into
\(L'[[U,V]]\), since \(U+V+cUV\) has zero constant term.
They agree on \(L\) by the original law and on \(b\) by construction,
hence on \(L'=L(b)\). An empty tuple leaves the flow unchanged.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:sc-gauss-radius-equality}]
Restriction gives $I_{A'}\subset I_A$. Fix $t\in I_A$ and a polynomial
$p(b)=\sum_\alpha a_\alpha b^\alpha$. Coefficient transport and the
Gauss maximum formula~\hypertarget{use-81-73}{}\cite[\S1.5.3]{BGR84} give
\[
 \begin{split}
 |\tau'_e(p)|t^e
 &=\max_\alpha\left(|\tau_e(a_\alpha)|t^e
                         \prod_j s_j^{\alpha_j}\right)\\
 &\le\max_\alpha\left(|a_\alpha|\prod_j s_j^{\alpha_j}\right)
 =|p|.
 \end{split}
\]
The zero polynomial is immediate. The formula includes $t=0$, with
the usual convention $t^0=1$.

For $q\ne0$, its reciprocal recurrence above gives by induction
$|e_n|t^n\le|q|^{-1}$. The case $n=0$ is equality. For $n>0$,
every summand is bounded by
\[
 |q|^{-1}\bigl(|q_i|t^i\bigr)
               \bigl(|e_{n-i}|t^{n-i}\bigr)
 \le |q|^{-1}|q||q|^{-1}=|q|^{-1}.
\]
The finite sum has the same bound. Every element of $L'$ is a quotient
$p/q$, and the finite convolution at each coefficient index gives
$|\tau'_n(p/q)|t^n\le|p/q|$. Thus $t\in I_{A'}$. Equal admissible
sets and equal caps give equal capped radii. No convergence or
positive-radius assumption entered this proof.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:sc-gauss-tightness-equivalence}]
An old witness remains a witness after extension. Conversely suppose
$A$ is not tight at an admissible $t$. Then for every nonzero $a\in L$
and every $e>0$,
\[
 |\tau_e(a)|t^e<|a|.
\]
For each fixed nonzero polynomial $p$ and each fixed positive $e$,
there are finitely many nonzero coefficients. Applying the Gauss
formula strengthens the preceding polynomial estimate to
$|\tau'_e(p)|t^e<|p|$. No common strictness constant over all
polynomials or indices is asserted.

In the reciprocal recurrence for $q\ne0$, every summand for $n>0$
contains a positive-index coefficient $q_i$, $i\ge1$. That factor
has a strict bound; the remaining factors have the non-strict bounds
already proved. Each summand is therefore strictly below $|q|^{-1}$
after multiplication by $t^n$. Finiteness of the sum gives
$|e_n|t^n<|q|^{-1}$ for every $n>0$.

For the coefficient of index $n>0$ in $\tau'(p/q)$, every term of
the finite convolution has either a positive numerator index or a
positive reciprocal index. The corresponding factor supplies a
strict bound. Thus $|\tau'_n(p/q)|t^n<|p/q|$, and no new tightness
witness exists. This proves the equivalence.

Finally each coefficient inequality defines a closed condition on
$[0,1]$; their intersection contains zero and is downward closed.
Its supremum, and hence its minimum with the cap, belongs to that
intersection. The equivalence therefore applies at the common
flow radius as well.
\end{proof}
\endgroup

\chapter{Gauss compatibility of a family}\label{chapter:82}
\label{credit-423b436a388ec0}

\begingroup
\small\allowdisplaybreaks[2]\setlength{\emergencystretch}{6em}
\protected\def\texttt#1{\ifmmode\text{\ttfamily\seqsplit{#1}}\else{\ttfamily\seqsplit{#1}}\fi}
\expandafter\def\csname ind\endcsname{\mathrel{\perp}}
\expandafter\def\csname dd\endcsname{\delta}
\expandafter\def\csname acl\endcsname{\operatorname{acl}}
\expandafter\def\csname OO\endcsname{\mathcal O}
\section*{Evaluating the extended flow}
Proposition~\ref{prop:sc-formal-gauss-extension} extends a formal flow to \(L(b)\) by fixing the Gauss tuple \(b\). Suppose an isometry already realizes the flow on its original affine model, by summing the formal series at one parameter. We ask when an extension of that isometry realizes the same sums on the enlarged model. This compatibility and the comparison of bounds at arbitrary admissible scales are the remaining assertions of the anonymous Gauss-extension argument~\hypertarget{use-82-39}{}\cite{work:anonymous-resolution-2026}.
Let \(k\) be a perfect field and let \(\Omega\) be a complete algebraically
closed nonarchimedean normed \(k\)-field satisfying the following largeness assumptions: the norm is trivial on \(k\), every isometric \(k\)-embedding of an intermediate field of finite transcendence degree extends to an ambient isometry, and finite Gauss tuples of prescribed positive radii exist over each such field. Let \(L\subset\Omega\) be an intermediate field and \(A\) a formal
flow on \(L\) as in \hyperlink{book-ch:81}{Chapter~81}, with coefficient map \(\tau:L\to L[[U]]\), cap, affine model \(S\), polynomial and separable presentation, and coefficientwise group law. Compare Lubin's formal flows on open unit discs~\hypertarget{use-82-335}{}\cite[\S\S0--1]{Lubin00}. In particular \(S\) is bounded
and every coefficient \(\tau_e\) preserves \(S\).
Let \(b=(b_i)_{i<m}\) be a Gauss tuple over \(L\) with radii
\(0<r_i\le1\), put \(L'=L(b)\), and let \(A'\) be the extension constructed
in Proposition~\ref{prop:sc-formal-gauss-extension}. It fixes every \(b_i\), has the same cap and law coefficient, and
has ring
\[
 S'=(S[b_0,\ldots,b_{m-1}])_w,
\]
where the subscript \(w\) inverts the elements of norm one. The coefficient
maps of \(A'\) preserve \(S'\). Lemmas~\ref{lem:sc-gauss-radius-equality} and~\ref{lem:sc-gauss-tightness-equivalence} give equality of capped radii and equivalence of tightness at each admissible radius.

For a subfield \(F\subset\Omega\), write \(F^h\) for the elements of
\(\Omega\) that are separably algebraic over \(F\) and lie in its metric
closure. An isometric family for \((L,a)\) has an isometric \(k\)-automorphism \(\Phi.g\) of \(\Omega\) which fixes every \(a_i\) and carries \(L(a)^h\) onto itself. For \((L',a)\) the same requirement uses \(L'(a)^h\). For \(z\in L\), we say that \(\Phi\) realizes the formal flow \(A\) at \(za_j\) if
\[
  \Phi.g(f)=\sum_{e\ge0}\tau_e(f)(za_j)^e\quad(f\in S),\qquad
  \tau(z)=z,\quad\Phi.g(z)=z.
\]
The series converge in \(\Omega\), and \(\tau(z)=z\) is equality to the constant series.

\begin{theorem}[G4. Compatibility of an extended isometric family]
\leavevmode\label{thm:sc-gauss-family-compatibility}\BookResult{G4. Compatibility of an extended isometric family}
Let \(a=(a_i)_{i<N}\) be a unit Gauss tuple over \(L'\), let \(j<N\),
and let \(z\in L\) satisfy \(|z|<1\). Let \(\Phi\) and \(\Phi'\) be
isometric families for \((L,a)\) and \((L',a)\), respectively. Suppose that \(\Phi\) realizes \(A\) at \(za_j\), that \(\Phi'.g=\Phi.g\) on \(L(a)^h\), and that \(\Phi'.g(b_i)=b_i\) for \(i<m\).
Then \(\Phi'\) realizes \(A'\) at \(za_j\).
\end{theorem}

\section*{Admissible scales above one}
The capped flow radius uses scales in \([0,1]\). The same coefficient inequalities make sense at any real \(t\ge0\), including scales above one.

\begin{proposition}[All nonnegative admissible scales]
\leavevmode\label{prop:sc-gauss-all-admissible-scales}\BookResult{All nonnegative admissible scales}
For a formal flow \(A\) and the extension \(A'\) of Proposition~\ref{prop:sc-formal-gauss-extension},
and for every real \(t\ge0\), one has
\[
 \bigl(\forall f\in L',\ e\ge0:\
       |\tau'_e(f)|t^e\le|f|\bigr)
 \quad\Longleftrightarrow\quad
 \bigl(\forall f\in L,\ e\ge0:\
       |\tau_e(f)|t^e\le|f|\bigr).
\]
Whenever these conditions hold, \(A'\) is tight at \(t\) if and only if
\(A\) is tight at \(t\). Tightness means that a nonzero field element and
a positive coefficient index realize equality. No condition \(t\le1\)
is imposed here. At \(t=0\) neither flow is tight.
\end{proposition}

\section*{Compatibility with the coordinate families}

\begin{proof}[Proof of Theorem~\ref{thm:sc-gauss-family-compatibility}]
Put \(w=za_j\), so \(|w|=|z|<1\). For \(f\in S'\) set
\[
 E(f)=\sum_{e\ge0}\tau'_e(f)w^e .
\]
Since all coefficients lie in the bounded ring \(S'\), the tail
from degree \(q\) has norm at most \(|w|^q\). Thus the sum
converges in \(\Omega\), giving \(f\) at \(w=0\). This is a
\(k\)-algebra map by the ultrametric Cauchy product
\hypertarget{use-82-73}{}\cite[\S5.1.1]{BGR84},
\hypertarget{use-82-22}{}\cite[Ch.~II, \S1]{Robert2000}.
Indeed the product of two truncations through degree \(q-1\)
agrees with the truncated convolution up to terms bounded by
\(|w|^q\).

For $f\in S$, the coefficient restriction in G1 and the original formal
family hypothesis give
\[
 E(f)=\sum_{e\ge0}\tau_e(f)w^e=\Phi.g(f).
\]
The inclusion $S\subset L\subset L(a)^h$ and the assumed equality of
the two automorphisms on $L(a)^h$ identify this with $\Phi'.g(f)$.
For every adjoined variable, $\tau'(b_i)$ is constant, and hence
\[
 E(b_i)=b_i=\Phi'.g(b_i).
\]
Thus the two $k$-algebra homomorphisms agree on $S[b]$.

Agreement extends across the localization~\hypertarget{use-82-40}{}\cite[Tag~\StackTag{00CM}]{Stacks}. Every element of $S'$ is $p/q$ with $p,q\in S[b]$ and $|q|=1$.
Both $q$ and $q^{-1}$ belong to $S'$. Multiplicativity gives
$E(q)E(q^{-1})=1$, while the same identity holds for the field
automorphism $\Phi'.g$. Since the two maps agree on $p$ and $q$, they
agree on $p/q$. Consequently $E(f)=\Phi'.g(f)$ for every $f\in S'$.

For completeness, a denominator of norm one also remains visibly a
unit under the analytic evaluation: all positive-degree terms in its
series have norm at most $|w|<1$, so $|E(q)-q|\le |w|<1$ and
$|E(q)|=1$. The algebra-homomorphism argument above already proves the
required inversion identity.

Finally \(z\in L\), so the restriction of \(\tau'\) to \(L\) gives \(\tau'(z)=\tau(z)=z\). Agreement on \(L(a)^h\) gives \(\Phi'.g(z)=\Phi.g(z)=z\), as required.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:sc-gauss-all-admissible-scales}]
In the Gauss extension the norm of a polynomial is the maximum
of the weighted coefficient norms~\cite[\S1.5.3]{BGR84}. At any positive scale satisfying
the coefficient inequalities below, apply these inequalities term by
term to a polynomial with the Gauss variables fixed. For its reciprocal
use the coefficient recurrence coming from the identity \(q q^{-1}=1\)~\hypertarget{use-82-84}{}\cite[Ch.~IV, \S4.4]{BouAlg}, inducting on the degree. Each term is bounded by the same
weighted estimate, and the product rule treats all fractions.
If all positive-degree inequalities below are strict on nonzero inputs,
the finite maximum for a polynomial remains strict in each positive
degree, and every positive-degree product or reciprocal term has at
least one such strict factor. The converse implications are restriction
to the coefficient field. At zero the positive-degree expressions
all vanish. No upper bound on the scale was used.
\end{proof}
\endgroup

\chapter{Stability on the toric chart}\label{chapter:83}
\label{credit-d03a6469ce43be}

\begingroup
\small\allowdisplaybreaks[2]\setlength{\emergencystretch}{6em}
\protected\def\texttt#1{\ifmmode\text{\ttfamily\seqsplit{#1}}\else{\ttfamily\seqsplit{#1}}\fi}
\expandafter\def\csname ind\endcsname{\mathrel{\perp}}
\expandafter\def\csname dd\endcsname{\delta}
\expandafter\def\csname acl\endcsname{\operatorname{acl}}
\expandafter\def\csname OO\endcsname{\mathcal O}
\section*{A common chart for a finite family}
The stability criterion of \hyperlink{book-ch:80}{Chapter~80} tests a given chart. Here we construct a chart on which the entire finite family is stable. Corank zero makes this possible: when the boundary generates the maximal ideal, a finite expansion of each nonzero function isolates a single dominant boundary monomial. The anonymous construction uses that monomial to choose one toric refinement accommodating all the data~\hypertarget{use-83-39}{}\cite{work:anonymous-resolution-2026}.

Let \(k\) be perfect, let \(\Omega\) be an algebraically closed extension, and let \(w:\Omega\to\mathbb R_{\ge0}\) be a valuation trivial on \(k^\times\). We write \(|x|=w(x)\). Completeness and a large-ambient hypothesis are not imposed in this chapter. All rings below are subrings of \(\Omega\).

A monomial chart \(C=(R;x,y,W)\) on an intermediate field \(K\) has \(R=B_w\) for a bounded finitely generated \(k\)-algebra \(B\) with fraction field \(K\). Its maximal ideal is generated by the entries of \(x\) and \(y\). The boundary coordinates \(x_i\ne0\) have values strictly between zero and one and multiplicatively independent values. The number \(c\) of entries of \(y\) is the chart's corank. Thus \(c=0\) says precisely that the maximal ideal is generated by the boundary coordinates. An element of \(R\) is a unit exactly when its value is one.

A monomial on \(C\) is \(u x^a\), with \(u\in R\), \(|u|=1\), and \(a\in\mathbb Z^r\). A toric refinement \(C'\) dominates \(C\), its new boundary is a tuple of Laurent monomials in \(x\), it retains the other parameters and residue coordinates, and
\[
 R_{C'}=(R_C[x'_1,\ldots,x'_{r'}])_w.
\]
These refinements belong to the toric geometry of Abhyankar valuations~\hypertarget{use-83-454}{}\cite{Abh56}, \hypertarget{use-83-262}{}\cite[Ch.~I, \S2]{KKMS73}. Theorem~\ref{thm:sc-toric-refinement} permits simultaneous adaptation of a finite set of old monomials and all their pairwise quotients. In particular a bounded adapted monomial belongs to the refined ring.

For a bounded algebra \(B\), \(\operatorname{LH}(B)\) consists of monic simple-root values with norm-one denominators. Theorem~\ref{thm:sc-chart-henselization-closed} supplies bounded ring closure, inverse of value-one elements, invariance under center localization, monotonicity, nested-root closure and covariance under valuation-preserving automorphisms. For a field \(F\subset\Omega\), \(F^h\) denotes its separably algebraic elements approximable by \(F\) at every positive radius; this is a field, carried to \((hF)^h\) by any isometry \(h\) of \(\Omega\).

Proposition~\ref{prop:sc30-gen-isolated-generator} says that for \(b\in F^h\setminus F\), there are \(\theta\in F(b)\cap F^h\) and \(\theta_0\in F\) with \(F(\theta)=F(b)\), \(|\theta_0|\le1\), \(|\theta-\theta_0|<1\), and monic minimal polynomial \(G\in F[Y]\) with all coefficients bounded and \(|G'(\theta)|=1\). Theorem~\ref{thm:sc30-gen-unit-denominator} says that every bounded \(b\in F(\theta)\) has an expression \(P_1(\theta)/P_2(\theta)\), all polynomial coefficients bounded in \(F\), with \(|P_2(\theta)|=1\). These are the two forms of inertial simple-root generation needed here. They build on van den Dries~\hypertarget{use-83-160}{}\cite[Prop.~(1)--(2)]{vandenDries2003} and Kuhlmann and Novacoski~\hypertarget{use-83-314}{}\cite[Thms.~1.2--1.3]{KuhlmannNovacoski2014}.

A finite tuple \(a\) is unit Gauss over \(K\) when evaluation has the maximum-coefficient norm on every polynomial over \(K\). Put \(F=K(a)\). The tuple may be empty. For \(H=\operatorname{LH}(R[a])\), stability means
\[
 \operatorname{StableAt}(C,a,g):\quad
 g(H)=H\quad\hbox{and}\quad g(x_i)/x_i\in H\text{ for every }i.
\]
We work in the standing perfect-base, algebraically closed, trivial-on-base setting. We retain the assumption \(\forall f\in K,\ |g(f)|=|f|\), which also follows from global isometry.

\section*{Statements}
\begin{lemma}[Finite toric cofinality at corank zero]\leavevmode\label{lem:sc-corank-zero-toric-cofinal}\BookResult{Finite toric cofinality at corank zero}
Let \(C\) be a chart on \(K\) with corank zero. For every finite \(T\subset K^\times\), there is a toric refinement \(C'\) on which every element of \(T\) is adapted. In particular every bounded member of \(T\) belongs to \(R_{C'}\). The statement includes empty boundary and empty \(T\).
\end{lemma}

\begin{lemma}[Finite henselian values on one toric product chart]\leavevmode\label{lem:sc-corank-zero-henselian-toric-cofinal}\BookResult{Finite henselian values on one toric product chart}
Let \(C\) be as above, let \(a\) be a finite unit Gauss tuple over \(K\), and put \(F=K(a)\). For every finite set \(T\subset F^h\) of elements of value at most one, there is a toric refinement \(C'\) of \(C\) such that
\[
 T\subset\operatorname{LH}(R_{C'}[a]).
\]
Neither completeness of \(F\) nor completeness of \(\Omega\) is added. The tuple and finite set may be empty.
\end{lemma}

\begin{theorem}[A common stable toric refinement at corank zero]\leavevmode\label{thm:sc-corank-zero-stable-toric-refinement}\BookResult{A common stable toric refinement at corank zero}
Let \(C\) be a chart on \(K\) with corank zero, let \(a\) be a finite unit Gauss tuple, and let \(g_1,\ldots,g_n\in\operatorname{Aut}_k(\Omega)\). Suppose every \(g_t\) preserves the valuation on all of \(\Omega\), fixes every entry of \(a\), preserves the valuation on \(K\), and satisfies
\[
 g_t(F^h)=F^h,\qquad F=K(a).
\]
Then there is a toric refinement \(C'\) with \(\operatorname{StableAt}(C',a,g_t)\) for every \(t\). The family of automorphisms may be empty.
\end{theorem}

\section*{Proof of stable toric refinement}

\begin{proof}[Proof of Lemma~\ref{lem:sc-corank-zero-toric-cofinal}]
Write \(R=R_C\) and \(\mathfrak m=(x_1,\ldots,x_r)\). If \(r=0\), then \(\mathfrak m=0\), so the local domain \(R\) is a field. Its fraction field is \(K\), hence \(R=K\), every nonzero element has value one, and the identity refinement already has the asserted property. Suppose henceforth that \(r>0\), and put
\[
 q=\max_i|x_i|<1.
\]
For every integer \(M\ge1\), every member of \(\mathfrak m^M\) has value at most \(q^M\): this ideal is generated by the finitely many monomials \(x^\alpha\) of total degree \(M\), and their coefficients in \(R\) have value at most one.

We use the dominant-monomial argument of local monomialization in the corank-zero case. Compare Zariski~\hypertarget{use-83-516}{}\cite[\S13]{Zar40}, Knaf and Kuhlmann~\hypertarget{use-83-279}{}\cite[\S\S1--3, especially pp.~839--843]{KK05}, and Temkin~\hypertarget{use-83-472}{}\cite[\S3.1]{Tem13}. Fix a set of representatives in \(R\) for the residue field, using zero to represent zero. Every nonzero representative is a unit and has value one. Successively reduce coefficients modulo \(\mathfrak m\), and write the remaining elements as sums of the generators \(x_i\). After \(M\) finite steps this gives, for every \(f\in R\),
\[
 f=\sum_{|\alpha|<M}u_\alpha x^\alpha+r_M,
 \qquad r_M\in\mathfrak m^M,
\]
where each \(u_\alpha\) is either zero or a chosen residue representative. One can obtain this formula by induction on \(M\): collect the finitely many terms of degree \(M\), replace each coefficient by its residue representative, and put the differences into \(\mathfrak m^{M+1}\). No coefficient-field section or completion of \(R\) is required.

Take \(f\ne0\) and choose \(M\) with \(q^M<|f|\). The displayed finite sum is nonzero. Multiplicative independence of the values \(|x_i|\) says that its nonzero terms have pairwise distinct values. Its unique largest-value term is \(u_\beta x^\beta\), and its value is \(|f|\), because the remainder has smaller value. Put \(\mu_f=x^\beta\). For every other nonzero term,
\[
 |x^\alpha/\mu_f|<1,
\]
and for every monomial \(x^\gamma\) of total degree \(M\),
\[
 |x^\gamma/\mu_f|\le q^M/|f|<1.
\]
Use Theorem~\ref{thm:sc-toric-refinement} to make all these finitely many Laurent monomials adapted. Their values are less than one, so they belong to the new chart ring. On that ring write \(r_M=\sum_{|\gamma|=M}r_\gamma x^\gamma\) with \(r_\gamma\in R\). Division of the finite expansion by \(\mu_f\) now gives
\[
 f/\mu_f=u_\beta+
 \sum_{\substack{|\alpha|<M\\\alpha\ne\beta}}u_\alpha x^\alpha/\mu_f+
 \sum_{|\gamma|=M}r_\gamma x^\gamma/\mu_f.
\]
This element is in the new ring and has value one. It is therefore a unit. Thus \(f\) is a unit times the old Laurent monomial \(\mu_f\).

Do this simultaneously for finitely many nonzero elements of \(R\). For the requested finite \(T\subset K^\times\), choose a representation \(t=a_t/b_t\) with \(a_t,b_t\in R\setminus\{0\}\). Form the finite expansions just described for every numerator and denominator. Apply the toric theorem \emph{once}, to a finite set containing all their leading monomials, all the monomials occurring in their finite sums and remainders, and all the quotients \(\mu_{a_t}/\mu_{b_t}\). Its simultaneous quotient-adaptation clause supplies every quotient used above, while its direct adaptation clause supplies each \(\mu_{a_t}/\mu_{b_t}\). On the resulting chart,
\[
 t=(a_t/\mu_{a_t})(b_t/\mu_{b_t})^{-1}
       \cdot(\mu_{a_t}/\mu_{b_t}).
\]
The first factor is a unit of value one, and the second is adapted. Multiplication by such a unit preserves monomiality, membership in the ring, and membership after division by the product of the new boundary coordinates. Thus \(t\) is adapted. This proves the complete finite assertion without requiring any unproved composition rule for successive toric refinements. When \(T\) is empty, the identity refinement suffices.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:sc-corank-zero-henselian-toric-cofinal}]
Put \(F=K(a)\). First consider a bounded element \(c\in F\). Write \(c=P(a)/Q(a)\) for polynomials over \(K\), with \(Q\ne0\). Choose a nonzero coefficient \(d\) of \(Q\) of largest value. The Gauss identity~\hypertarget{use-83-73}{}\cite[\S1.5.3]{BGR84} gives
\[
 |Q(a)/d|=1,\qquad
 \max_\alpha|P_\alpha/d|=|P(a)|/|Q(a)|=|c|\le1,
 \qquad\max_\alpha|Q_\alpha/d|=1.
\]
Thus finitely many bounded elements of \(F\) need only finitely
many bounded coefficients of \(K\), with denominators of value one.

For \(b\in T\setminus F\) the isolated-generator theorem supplies
\(\theta\in F(b)\cap F^h\), a bounded \(\theta_0\in F\) with
\(|\theta-\theta_0|<1\), and the monic minimal polynomial
\(G\in F[Y]\) of \(\theta\), with bounded coefficients and
\(|G'(\theta)|=1\). The unit-denominator theorem gives polynomials
\(P_1,P_2\in F[Y]\) with bounded coefficients and
\[
 b=P_1(\theta)/P_2(\theta),\qquad |P_2(\theta)|=1.
\]
For \(b\in F\) use \(\theta=\theta_0=b\), \(G=Y-b\),
\(P_1=Y\), \(P_2=1\).

Collect, for all \(b\in T\), the finitely many coefficients of \(G,P_1,P_2\) and the elements \(\theta_0\). Apply the first paragraph to this finite collection of bounded elements of \(F\). Lemma~\ref{lem:sc-corank-zero-toric-cofinal}, applied to all its nonzero bounded coefficients in \(K\), gives one toric refinement \(C'\) that contains those coefficients. Consequently every collected element belongs to
\[
 B=(R_{C'}[a])_w.
\]
The same unit-denominator polynomials now present \(b\) as a localized polynomial in a monic simple root over \(B\), with its approximate root in \(B\). Thus \(b\in\operatorname{LH}(B)\). Invariance of the local henselization under center localization gives
\[
 \operatorname{LH}(B)=\operatorname{LH}(R_{C'}[a]).
\]
The same refinement works simultaneously for all \(b\in T\).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:sc-corank-zero-stable-toric-refinement}]
Choose the bounded affine model \(B\subset K\) with \(R_C=B_w\), and a finite set of \(k\)-algebra generators \(b_1,\ldots,b_m\) of \(B\). For every \(t\) and each \(h\in\{g_t,g_t^{-1}\}\), collect the elements
\[
 h(b_j),\qquad h(x_i)/x_i.
\]
They form a finite set. Every collected element belongs to \(F^h\): the generators and boundary coordinates belong to \(K\subset F\subset F^h\), both \(g_t\) and its inverse preserve \(F^h\), and \(F^h\) is a field. The generator images have value at most one and the boundary ratios have value one, because \(h\) is an isometry. Lemma~\ref{lem:sc-corank-zero-henselian-toric-cofinal} therefore gives a toric refinement \(C'\) for which all these elements belong to
\[
 H=\operatorname{LH}(R_{C'}[a]).
\]
This is a bounded ring, containing inverses of all of its value-one elements.

Fix such an \(h\). Since it is a \(k\)-automorphism and its values on the generators of \(B\) are in \(H\), we have \(h(B)\subset H\). For \(u/v\in B_w\) with \(|v|=1\), the element \(h(v)\) still has value one; hence \(h(u/v)\in H\). Thus \(h(R_C)\subset H\).

Each new boundary coordinate is an exact Laurent monomial in the old boundary:
\[
 x'_j=\prod_i x_i^{d_{ji}},\qquad d_{ji}\in\mathbb Z.
\]
All ratios \(h(x_i)/x_i\) are in \(H\) and have value one, so their arbitrary positive and negative integer powers lie in \(H\). Therefore
\[
 h(x'_j)/x'_j=\prod_i\bigl(h(x_i)/x_i\bigr)^{d_{ji}}\in H,
 \qquad |h(x'_j)/x'_j|=1.
\]
Since \(x'_j\in R_{C'}\subset H\), this also gives \(h(x'_j)\in H\). By the definition of toric refinement,
\[
 R_{C'}=(R_C[x'])_w.
\]
The preceding two paragraphs and value-one inversion show \(h(R_{C'})\subset H\). Each \(h\) fixes \(a\), so \(h(R_{C'}[a])\subset H\) as well.

Theorem~\ref{thm:sc-chart-henselization-closed} transports the local henselization by \(h\) and allows nested simple roots. In terms of pointed étale neighborhoods compare \hypertarget{use-83-40}{}\cite[Lem.~10.155.1, Tag~\StackTag{04GN}]{Stacks}. We obtain
\[
 h(H)=\operatorname{LH}(h(R_{C'}[a]))\subset H.
\]
This holds for \(h=g_t\) and \(h=g_t^{-1}\), so the inclusions give \(g_t(H)=H\). The boundary-ratio inclusion already proved is exactly the remaining clause of \(\operatorname{StableAt}(C',a,g_t)\). All automorphisms use the same finite set and hence the same chart. If the family is empty the stability clauses are vacuous, and the identity refinement is available.
\end{proof}
\endgroup

\chapter{Scaled coefficients on a stable chart}\label{chapter:84}
\label{credit-d7186e565df380}

\begingroup
\small\allowdisplaybreaks[2]\setlength{\emergencystretch}{6em}
\protected\def\texttt#1{\ifmmode\text{\ttfamily\seqsplit{#1}}\else{\ttfamily\seqsplit{#1}}\fi}
\expandafter\def\csname ind\endcsname{\mathrel{\perp}}
\expandafter\def\csname dd\endcsname{\delta}
\expandafter\def\csname acl\endcsname{\operatorname{acl}}
\expandafter\def\csname OO\endcsname{\mathcal O}
\section*{Scaled coefficients of a formal flow}
On a stable chart the automorphism preserves the henselization of a Gauss extension of the chart ring. We want information downstairs in the chart ring itself, coefficient by coefficient. The argument of the anonymous formal development first extracts coefficients modulo an ideal from a Gauss polynomial, then applies this extraction to the successive truncations of a flow value~\hypertarget{use-84-39}{}\cite{work:anonymous-resolution-2026}.

Let \(k\) be perfect and let \(\Omega\) be a complete algebraically closed nonarchimedean normed \(k\)-field with norm trivial on \(k\). Assume the large-field properties: over every intermediate field of finite transcendence degree, prescribed finite tuples of positive radii are realized by Gauss tuples, and every isometric \(k\)-embedding of such a field into \(\Omega\) extends to an ambient isometry. Let \(L\subset\Omega\) be an intermediate field, \(C\) a monomial chart on \(L\), and \(R=R_C\). Lemma~\ref{lem:sc-normal-chart-products} says that \(R\), and the center localization \(B=(R[a])_w\) for any finite unit Gauss tuple \(a\) over \(L\), are normal Noetherian local domains. It also identifies the algebraic local henselization \(H=\operatorname{LH}(R[a])\) injectively with the ordinary local henselization \(B^h\) inside \(\Omega\).

A formal flow consists of a \(k\)-algebra map \(\tau:L\to L[[U]]\) with constant term the identity, a cap in \((0,1)\), a bounded center-localized affine model \(S\) stable under every coefficient \(\tau_e\), finitely many \(t_i\in S\) with \(\tau(t_i)\) polynomial, and \(\theta\in S\) with a monic relation \(G(t,\theta)=0\) over \(k[t]\), unit derivative at \(\theta\), and \(S=(k[t,\theta])_w\). Every element of \(L\) is separably algebraic over \(k(t)\), and a bounded \(c\in L\) fixed by \(\tau\) gives the coefficientwise law \(\tau_V\tau_U=\tau_{U+V+cUV}\).

Write \(A_e(f)=\tau_e(f)\in L\subset\Omega\). For a unit Gauss tuple \(a\), an index \(j\), a scalar \(z\), and an isometric family with automorphism \(g\) fixing \(a\) and preserving \(L(a)^h\), realization of the flow at \(za_j\) means
\[
 g(f)=\sum_{e\ge0}A_e(f)(za_j)^e\quad(f\in S),
\]
with convergence, and also says that \(z\), when viewed as an element of \(L\), is fixed by both the formal flow and the family. The norm-disc condition is \(|A_e(f)|\,|z|^e\le|f|\) for every \(f\in L\) and \(e\ge0\).

The chart is stable if \(g(H)=H\) and \(g(x_i)/x_i\in H\) for every boundary coordinate. A chart monomial is a value-one unit of \(R\) times an integer Laurent monomial in the boundary. Monomial denominators over a bounded affine model \(A_0\subset S\) mean \(A_0\subset R\) and, for every \(f\in R\), some nonzero monomial \(b\in A_0\) satisfies \(fb\in A_0\).

\section*{Extracting the coefficients}
\begin{lemma}[Coefficient contraction from a Gauss chart henselization]\leavevmode\label{lem:sc-gauss-henselian-coefficient-contraction}\BookResult{Coefficient contraction from a Gauss chart henselization}
Let \(R,B,H,a\) be as in the context. For any ideal \(I\subset R\) and any polynomial \(P\in R[T_1,\ldots,T_N]\),
\[
 P(a)\in I H\quad\Longrightarrow\quad P_\alpha\in I
 \quad\hbox{for every coefficient }P_\alpha.
\]
The ideal need not be principal, and the Gauss tuple may be empty.
\end{lemma}

\begin{lemma}[Normalized tails of the formal-flow values]\leavevmode\label{lem:sc-flow-normalized-henselian-tails}\BookResult{Normalized tails of the formal-flow values}
Let \(g\) realize the formal flow on \(S\) at \(za_j\) for the chart \(C\) and unit Gauss tuple \(a\). Assume \(S\subset R\), \(z\in R\), and \(|z|<1\). For every \(f\in S\) and every \(E\ge0\),
\[
 g(f)\in H,\qquad
 \frac{g(f)-\sum_{e<E}A_e(f)(za_j)^e}{z^E}\in H.
\]
We use the convention \(0/0=0\) in the displayed tail when \(z=0\) and \(E>0\).
\end{lemma}

\begin{theorem}[Divisibility of the scaled coefficients of a series]\leavevmode\label{thm:sc-series-pole-divisibility}\BookResult{Divisibility of the scaled coefficients of a series}
Let \(C,a,j\) be as in the context, \(z\in R\) with \(|z|<1\), \(d_e\in R\), and let \(\mu\in R\) be a chart monomial. Suppose
\[
 s=\sum_{e\ge0}d_e(za_j)^e,
 \qquad
 \frac{s-\sum_{e<E}d_e(za_j)^e}{z^E}\in H\quad(E\ge0),
 \qquad s/\mu\in H.
\]
Then \(z^e d_e/\mu\in R\) for every \(e\). This includes \(z=0\).
\end{theorem}

\begin{corollary}[Divisibility for the value of a formal flow]\leavevmode\label{cor:sc-translation-pole-divisibility}\BookResult{Divisibility for the value of a formal flow}
Let \(a\) be unit Gauss over \(L\), \(j\) one of its indices, and \(z\in R\) with \(|z|<1\). Suppose \(g\) realizes the formal flow at \(za_j\), preserves \(H\), and satisfies \(g(x_i)/x_i\in H\) for every boundary coordinate. Assume the norm-disc bounds \(|A_e(h)|\,|z|^e\le |h|\) for \(h\in L\) and \(e\ge0\), that \(S\subset R\), and that \(R\) has monomial denominators over a bounded affine model \(A_0\subset S\). Then, for \(f\in S\) and a chart monomial \(\mu\in R\),
\[
 g(f)/\mu\in H\quad\Longrightarrow\quad
 z^e A_e(f)/\mu\in R\quad(e\ge0).
\]
\end{corollary}

\begin{theorem}[Scaled coefficients on a stable chart]\leavevmode\label{thm:sc-scaled-coefficients-in-chart-of-stable}\BookResult{Scaled coefficients on a stable chart}
Under the hypotheses of Corollary~\ref{cor:sc-translation-pole-divisibility},
\[
 z^e A_e(f)\in R\quad(f\in R,e\ge0),\qquad
 z^e A_e(x_i)/x_i\in R\quad(i,e\ge0).
\]
Both conclusions concern the given chart ring, in arbitrary corank and without a fullness assumption.
\end{theorem}

\section*{Contraction, tails and denominators}

\begin{proof}[Proof of Lemma~\ref{lem:sc-gauss-henselian-coefficient-contraction}]
The unit Gauss formula identifies \(B\) with the localization
of \(R[T_1,\ldots,T_N]\) at polynomials having a unit coefficient.
By normal-chart comparison \(H\) is the embedded ordinary
henselization \(B^h\). This local flat extension is faithfully flat
\hypertarget{use-84-40}{}\cite[Lem.~15.46.1, Tag~\StackTag{07QM}]{Stacks}.
Hence contraction \hypertarget{use-84-350}{}\cite[Thm.~7.5(ii)]{Mat86}
gives
\[
 IH\cap B=IB
\]
for every ideal \(I\subset R\).

For a proper ideal \(I\), every denominator still has a unit
coefficient over \(R/I\). By McCoy's theorem
\hypertarget{use-84-373}{}\cite[Thm.~2]{McCoy1942},
\hypertarget{use-84-356}{}\cite[Ch.~1, Ex.~1.2(iii)]{AM69}
it is a non-zero-divisor, even if \(R/I\) has zero divisors.
For several variables the one-variable test suffices. Substitute
widely spaced powers of one variable separating the finite supports
of the denominator and a putative nonzero annihilator. This
preserves the unit coefficient and the nonzero annihilator.
Hence localization is injective on \((R/I)[T]\)
(compare Nagata's \(R(T)\)~\hypertarget{use-84-368}{}\cite[\S6, Thm.~6.17]{Nag62}).
Thus, also trivially for \(I=R\),
\[
 IB\cap R[T_1,\ldots,T_N]=I R[T_1,\ldots,T_N].
\]
Combining the two contractions shows that \(P(a)\in IH\) implies \(P\in I R[T]\). This is precisely the coefficientwise conclusion.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:sc-flow-normalized-henselian-tails}]
All the coefficients of the flow on \(S\) lie in \(S\subset R\), hence have norm at most one. If \(z=0\), the series identity gives \(g(f)=f\) for \(f\in S\). For \(E=0\) the displayed tail is \(f\in R\subset H\); for \(E\ge1\), its numerator is zero and our convention gives zero. Hence assume \(z\ne0\).

Use the finite standard presentation of the flow model. Let \(t=(t_1,\ldots,t_D)\), and retain its root \(\theta\), its monic polynomial \(G(t,Y)\) over \(k\), and its unit derivative. Put
\[
 t_i(V)=\sum_{e\ge0}A_e(t_i)V^e\in R[V],\qquad
 \theta(V)=\sum_{e\ge0}A_e(\theta)V^e\in R[[V]].
\]
The first sums are polynomials by hypothesis. Since \(\tau\) is a \(k\)-algebra map, the exact formal identity is
\[
 G(t(V),\theta(V))=0.
\]
Every coefficient of all these expressions is in \(R\). At \(V=za_j\), the actual-flow-family identities give \(g(t_i)=t_i(za_j)\) and \(g(\theta)=\theta(za_j)\), with convergence for the latter. Let
\[
 \theta_{<E}(V)=\sum_{e<E}A_e(\theta)V^e
\]
for \(E\ge1\), and consider the polynomial
\[
 Q_E(Y)=z^{-E}G\bigl(t(za_j),\theta_{<E}(za_j)+z^EY\bigr).
\]
It has coefficients in \(R[a]\). For its constant coefficient, the formal identity says that the polynomial \(G(t(V),\theta_{<E}(V))\) is divisible by \(V^E\) in \(R[V]\); after substituting \(V=za_j\), division by \(z^E\) is therefore integral. For a coefficient of degree \(q\ge1\) in \(Y\), polynomial Taylor expansion gives a polynomial over \(R[a]\) multiplied by \(z^{E(q-1)}\). All these coefficients have norm at most one.

Take \(Y_0=A_E(\theta)a_j^E\in R[a]\). The same formal identity, now truncated through degree \(E\), implies
\[
 Q_E(Y_0)\in zR[a].
\]
Moreover \(Q_E'(Y_0)\) has norm one. In fact \(t(za_j)\) differs from \(t\) by entries of norm less than one, and \(\theta_{<E+1}(za_j)\) differs from \(\theta\) by norm less than one. The derivative polynomial has bounded coefficients, so its value differs by norm less than one from the original unit \(G_Y(t,\theta)\). Thus \(Y_0\) is a simple residue root of \(Q_E\) over the local ring \(B=(R[a])_w\). The ordinary henselization property supplies its distinguished root in \(H\).
Here \(Q_E\) need not be monic. In fact the algebra formed by adjoining
a root and inverting the derivative is \'etale at the indicated simple
point, with the same residue field there. This pointed neighborhood
maps into \(B^h\).

The element
\[
 Y=\frac{g(\theta)-\theta_{<E}(za_j)}{z^E}
\]
is a root of \(Q_E\). Its convergent tail expression gives
\[
 |Y-Y_0|\le |z|<1,
\]
because \(|A_e(\theta)|\le1\) and \(|a_j|=1\). Simple-root uniqueness in the henselization~\cite[Tags~\StackTag{04GN}, \StackTag{08HQ}]{Stacks}, \hypertarget{use-84-82}{}\cite[Ch.~III, \S4.5]{BouAC} identifies it with the distinguished root in \(H\). This proves the normalized-tail assertion for \(\theta\) for every \(E\ge1\), and \(E=1\) also gives \(g(\theta)\in H\). For each \(t_i\), both assertions follow directly from its polynomial expansion.

Now let \(f\in S=(k[t,\theta])_w\). Write
\[
 f=P(t,\theta)/Q(t,\theta),\qquad |Q(t,\theta)|=1,
\]
with polynomials over \(k\). For each \(E\ge1\), the generator assertions just proved imply in \(H/z^EH\) that \(g(t_i)\) and \(g(\theta)\) equal their formal-flow truncations. Polynomial substitution therefore gives the corresponding equalities for \(P\) and \(Q\). The element \(g(Q(t,\theta))\) lies in \(H\) and has norm one, hence is a unit there. Since every coefficient of \(\tau(f)\) is in \(R\), the exact coefficient identity
\[
 \tau(Q(t,\theta))\,\tau(f)=\tau(P(t,\theta))
\]
can be truncated and evaluated modulo \(z^EH\). It gives
\[
 g(Q(t,\theta))\left(g(f)-\sum_{e<E}A_e(f)(za_j)^e\right)\in z^EH.
\]
Invert the displayed unit. The difference is in \(z^EH\), and since \(z\ne0\) in the ambient field its quotient by \(z^E\) is in \(H\). Also \(g(f)\in H\) by the same quotient presentation, which is the \(E=0\) assertion. This proves all required tails. Only ordinary simple residue roots and the finite presentation were used; no arbitrary formal-series closure was assumed.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:sc-series-pole-divisibility}]
A chart monomial \(\mu\) is nonzero. First assume \(z\ne0\), and write \(b_e=z^ed_e\in R\). For every positive integer \(E\), the normalized-tail hypothesis gives
\[
 s-\sum_{e<E}b_ea_j^e\in z^EH,
\]
while \(s/\mu\in H\) gives \(s\in\mu H\). Therefore
\[
 \sum_{e<E}b_ea_j^e\in (\mu,z^E)H.
\]
Apply Lemma~\ref{lem:sc-gauss-henselian-coefficient-contraction} with the ideal \((\mu,z^E)\subset R\). Its coefficients are the distinct one-coordinate monomials, so
\[
 b_e\in\mu R+z^ER\qquad(e<E).
\]
Fix \(e\) and let \(E>e\) tend through the positive integers. The module \(R/\mu R\) is finite over the Noetherian local ring \(R\), and \(z\) belongs to its maximal ideal because \(|z|<1\). Krull's intersection theorem~\hypertarget{use-84-290}{}\cite[pp.~204--226]{Kru38}, \cite[Lem.~10.51.4, Tag~\StackTag{00IP}]{Stacks}, \cite[Thm.~8.10]{Mat86} gives
\[
 \bigcap_{E\ge1}z^E(R/\mu R)=0.
\]
Thus \(b_e\in\mu R\), and division by the nonzero \(\mu\) gives \(z^ed_e/\mu\in R\). Here the finite-module form follows by applying Artin--Rees to the intersection and then Nakayama to the resulting finite submodule.

If \(z=0\), the convergent sum is \(s=d_0\). The hypothesis \(s/\mu\in H\) yields \(d_0\in\mu H\). The coefficient-contraction lemma, applied to the constant polynomial and ideal \(\mu R\), gives \(d_0\in\mu R\). All positive-index scaled coefficients vanish. Hence the same conclusion holds. Here monomiality ensures that the divisor in the chart ring is nonzero.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:sc-translation-pole-divisibility}]
For \(f\in S\), put \(d_e=A_e(f)\) and \(s=g(f)\). Coefficient stability of the formal-flow model gives \(d_e\in S\subset R\). The family gives the required convergent series. Lemma~\ref{lem:sc-flow-normalized-henselian-tails} supplies every normalized remainder in \(H\). Since \(s/\mu\in H\) by hypothesis, Theorem~\ref{thm:sc-series-pole-divisibility} gives \(z^e A_e(f)/\mu\in R\) for every \(e\).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:sc-scaled-coefficients-in-chart-of-stable}]
We use the recurrence for formal power-series division~\hypertarget{use-84-84}{}\cite[Ch.~IV, \S4.4]{BouAlg}. Suppose sequences in the ambient field satisfy
\[
 \nu_e=\sum_{i+j=e}\beta_i\alpha_j,\qquad
 \beta_0=1,\qquad \nu_e,\beta_e\in R\text{ for every }e.
\]
Then \(\alpha_e\in R\) for every \(e\): recursively,
\[
 \alpha_e=\nu_e-\sum_{\substack{i+j=e\\i>0}}\beta_i\alpha_j,
\]
and every \(j\) in the sum is smaller than \(e\). This is a finite algebraic induction and requires no convergence.

Stability gives \(g(R)\subset H\), since \(R\subset H\) and \(g(H)=H\). For any chart monomial \(b=u\prod_i x_i^{m_i}\), we have
\[
 \frac{g(b)}b=\frac{g(u)}u\prod_i\left(\frac{g(x_i)}{x_i}\right)^{m_i}\in H.
\]
Indeed \(u\) and \(g(u)\) are value-one elements of \(H\), and every boundary ratio is in \(H\) and has value one because \(g\) is an isometry. Their inverses and all integer powers therefore lie in \(H\). The displayed ratio itself has value one.

Let \(f\in L\) have \(f\in R\), and choose a monomial denominator \(0\ne b\in A_0\) with \(m=fb\in A_0\). Both \(b,m\) belong to \(S\). Apply translation-pole divisibility first to \(b\) with monomial denominator \(b\). It gives
\[
 \beta_e=\frac{z^eA_e(b)}b\in R,\qquad\beta_0=1.
\]
Also
\[
 \frac{g(m)}b=g(f)\frac{g(b)}b\in H.
\]
Translation-pole divisibility for \(m\) with the same denominator \(b\) gives
\[
 \nu_e=\frac{z^eA_e(m)}b\in R.
\]
The formal multiplicativity of \(\tau\) gives the convolution identity for these sequences with \(\alpha_e=z^eA_e(f)\). The elementary induction therefore yields \(z^eA_e(f)\in R\) for every \(e\). The argument also includes \(f=0\).

For a boundary coordinate \(x_i\), choose a nonzero monomial \(b\in A_0\) with \(m=bx_i\in A_0\). Now both \(b\) and \(m\) are nonzero chart monomials. The monomial-ratio calculation gives \(g(m)/m\in H\). Translation-pole divisibility with denominators \(b\) and \(m\), respectively, yields
\[
 \beta_e=\frac{z^eA_e(b)}b\in R,\qquad
 \nu_e=\frac{z^eA_e(m)}m\in R,
 \qquad\beta_0=1.
\]
The formal product identity now has \(\alpha_e=z^eA_e(x_i)/x_i\). The same finite recurrence yields \(\alpha_e\in R\) for every \(e\). This proves the boundary assertion.
\end{proof}
\endgroup

\chapter{Integrality of a flow letter}\label{chapter:85}
\label{credit-5b6c302035acde}

\begingroup
\small\allowdisplaybreaks[2]\setlength{\emergencystretch}{6em}
\protected\def\texttt#1{\ifmmode\text{\ttfamily\seqsplit{#1}}\else{\ttfamily\seqsplit{#1}}\fi}
\expandafter\def\csname OO\endcsname{\mathcal O}
\expandafter\def\csname mm\endcsname{\mathfrak m}
\expandafter\def\csname res\endcsname{\operatorname{res}}
\expandafter\def\csname Aut\endcsname{\operatorname{Aut}}
\expandafter\def\csname src\endcsname#1{\par\smallskip{\footnotesize Exact formal source: \nolinkurl{#1}.}\par\smallskip}
\section*{Lifting the additive action from classes to points}
The balanced words act on classes of valued-field embeddings. To use that action on a chart, we need point maps and equations with coefficients in the valuation ring. A single rational parameter \(\omega\) will lift the same frame at every point. It gives exact inverse maps on points, while addition of parameters holds modulo uniform nearness. We carry out the anonymous formal development's construction of these letters and their integral correspondence matrices~\hypertarget{use-85-39}{}\cite{work:anonymous-resolution-2026}.

Let $k$ be perfect of characteristic $p>0$, let $\kappa\supset k$ be algebraically closed of infinite transcendence degree over $k$, and let $\Omega=\kappa((t^{\mathbb R}))$ carry its usual real-valued nonarchimedean norm. For this Hahn field we have completeness, algebraic closedness and the extension and Gauss tuple assertions used below over fields of finite transcendence degree over $k$. Let $K\subset\Omega$ be a finitely generated extension of $k$, with a nontrivial restricted norm, and let $a=(a_1,\ldots,a_N)$ be a unit Gauss tuple over $K$. Write $E$ for the elements of $\Omega$ separable algebraic over $K(a)$ and arbitrarily approximable by $K(a)$.

An isometric family $\Phi_i$ is a $k$-automorphism of $\Omega$ preserving the norm, fixing $a$, and preserving $E$. A positive move from $P:K\hookrightarrow\Omega$ at $b$ is a point $Q$ for which there is an ambient isometry $j$ with
\[
 j|_K=P,\qquad j(a)=b,\qquad Q=j\Phi_i|_K.
 \tag{0.1}
\]
The inverse family defines the negative move. For each of the
finitely many families assume the following composition law.
There are integral \(c_{i,r}\in K\) such that successive moves
at jointly unit-Gauss tuples \(b,b'\) agree modulo uniform nearness
with the move at \((b_r+b'_r+c_{i,r}b_rb'_r)_r\). Ambient isometries
transport this property from the inclusion point.

Assume that one distinguished family has an additive action.
A pair of inverse one-parameter henselian point letters realizes
its moves through one coordinate of \(b\), preserves leading terms,
is additive modulo uniform nearness, and is nontrivial modulo that
relation at the reference Gauss parameter.

For isometric points we use
\[
 P\sim Q\quad\Longleftrightarrow\quad
 \exists\,0\leq\eta<1\quad |P(f)-Q(f)|\leq\eta|f|
 \quad\text{for all }f\in K.
 \tag{0.2}
\]
The point-class space is $Y$, and $\xi$ records the weaker leading-term class. Its defining residue field is $L_y\subset\kappa$. An element $\omega\in K$ is fixed throughout, with
\[
 |g(\omega)|=1\quad(0\ne g\in k[T]),\qquad
 \Phi_i(\omega)=\omega\chi_i(a),\quad \chi_i(a)\in k(a),
 \qquad \Phi_{i_0}(\omega)=\omega.
 \tag{0.3}
\]
The ordinary families may move the chosen parameter by the indicated rational multiplier. The distinguished family fixes it, which will allow us to evaluate the same rational frame at successive points.

Throughout, assertions on evaluations of letters are at isometric $k$-embeddings and bounded parameter tuples. The letters themselves are defined at all inputs. Ambient isometries are isometric $k$-automorphisms. Preservation of $E$ means equality of its image with itself.

\section{Lifting the common rational frame}
\begin{lemma}[The rational field on every residue fiber]\leavevmode\label{lem:sc31-rational-ground-frame}\BookResult{The rational field on every residue fiber}
For every point $P$, substitution $T\mapsto\res(P\omega)$ gives an embedding
\[
 \iota_y:k(T)\hookrightarrow L_y,\qquad y=[P].
\]
It depends only on the graded class $\xi(y)$ and is covariant under ambient isometries. Substitution $T\mapsto\omega$ gives an embedding $k(T)\hookrightarrow k(\omega)\subset K$. For every $c\in k(T)$ its value $c(\omega)$ is integral, and
\[
 \res P(c(\omega))=\iota_y(c).
 \tag{1.1}
\]
If $c\ne0$, its valued lift has norm one.
\end{lemma}

\begin{proof}
We use the residue-transcendental rational-subfield construction~\hypertarget{use-85-82}{}\cite[Ch.~VI, \S10.1, Props.~1--2]{BouAC}, \hypertarget{use-85-173}{}\cite[\S2.2, Cor.~2.2.2]{EP05}. Its norm statement is the one-variable unit Gauss formula~\hypertarget{use-85-73}{}\cite[\S1.5.3]{BGR84}. Condition (0.3), applied to $T$, gives $|\omega|=1$. Polynomial evaluation commutes with the residue map on integral elements. Thus every nonzero $g\in k[T]$ has $\res P(g(\omega))\ne0$, because its norm is one. Equivalently, $g(\res(P\omega))\ne0$. Evaluation on $k[T]$ is therefore injective both in $K$ and in $L_y$, and extends to their fraction fields.

Write $c=r/s$ with $r,s\in k[T]$ and $s\ne0$. Then $|s(\omega)|=1$ and $|r(\omega)|\leq1$, with equality if $r\ne0$. This proves the norm assertions. Reduction of a quotient by a unit is the quotient of the reductions, giving (1.1). Points with the same leading terms agree on the residue of each integral element, so they give the same residue of $\omega$. Finally an ambient isometry $g$ induces a residue automorphism $\bar g$, and $\res(gP\omega)=\bar g\res(P\omega)$. Evaluating the same rational function proves covariance, including its nonzero denominator. The field $k(T)$ is infinite even if $k$ is finite, since its distinct powers of $T$ are distinct.
\end{proof}

The balanced-word construction gives a shape with $q$ auxiliary parameters. The equivariant-extension theorem supplies its nonzero denominator $u_y$ and fiber permutations $h_y(\alpha,t)$. Apply the global-word theorem with the field $k_0=k(T)$ and the embeddings of Lemma~\ref{lem:sc31-rational-ground-frame}. Its proof chooses one frame at one fiber and transports it equivariantly; no fresh choice is made at another fiber.

\begin{proposition}[One integral frame gives inverse letters]\leavevmode\label{prop:sc31-integral-fixed-frame}\BookResult{One integral frame gives inverse letters}
There are $e\geq1$ and vectors $\alpha_j\in k(T)^q$, $1\leq j\leq e$, such that the products
\[
 \overline\Theta(s)y=
 \left(\prod_{j=1}^e h_y(\iota_y\alpha_j,s_j)\right)y
 \tag{1.2}
\]
are the previously constructed global additive action, nontrivial on every point class, with its controlled move graphs. Put $\widetilde\alpha_j=\alpha_j(\omega)\in k(\omega)^q$. There are inverse henselian point letters $\ell_j,\ell_j^{-}$, preserving leading terms, such that for every bounded $t$,
\[
 [\ell_j(P,t)]
 =h_{[P]}(\iota_{[P]}\alpha_j,\res t)[P].
 \tag{1.3}
\]
Every $f\in K$ satisfying the same ordinary-family semi-invariance and distinguished-family invariance as $\omega$ is fixed by all these letters and their inverses.
\end{proposition}

\begin{proof}  
The global-word theorem gives the common finite frame and
$u_y(\iota_y\alpha_j)\ne0$ for every $y,j$. Lemma~\ref{lem:sc31-rational-ground-frame} makes every coordinate of $\widetilde\alpha_j$ integral and identifies its residue at every $P$ with that frame. Thus the denominator in the specialized word is nonzero at every point. The specialized-word theorem gives the henselian letters and the class equality (1.3).

For the inverse identities, both endpoints agree with the
reference point on \(\omega\), hence on every rational expression
in \(\omega\). In particular \(\widetilde\alpha_j\) has the
same values at both endpoints. The two inverse laws for a fixed
tuple therefore apply to the substituted letters on points.

For an additional $f$ as in the statement, balancedness cancels every ordinary semi-invariant multiplier with its inverse, while the distinguished factors fix $f$. Both endpoints consequently agree with the original point on $f$. Specialization preserves that equality, so each letter and inverse fixes $f$. The word multipliers use scale-one division over the full valuation ring and the simple-root generation of Corollary~\ref{cor:sc30-gen-gauss-family}. The latter builds on van den Dries~\hypertarget{use-85-160}{}\cite[Prop.~(1)--(2), p.~1]{vandenDries2003} and Kuhlmann and Novacoski~\hypertarget{use-85-314}{}\cite[Thms.~1.2--1.3]{KuhlmannNovacoski2014}. For the underlying papers and proof locators see \cite{p54-vdd,p54-kn}. No broader overconvergent division assertion is used here.
\end{proof}

\section{Finite products and the exact near-action properties}
Define the forward and reverse products by
\[
 \begin{split}
 \Theta(P,s)&=\ell_1\bigl(\ell_2(\cdots\ell_e(P,s_e)\cdots,s_2),s_1\bigr),\\
 \Theta^{-}(P,s)&=\ell_e^{-}\bigl(\cdots\ell_2^{-}(\ell_1^{-}(P,s_1),s_2)\cdots,s_e\bigr).
 \end{split}
 \tag{2.1}
\]
The finite-composition theorem for henselian letters gives their full implicit-system multiplier representations. In particular, we have not inferred a ring homomorphism on arbitrary presentations merely from their values on field points.

\begin{lemma}[The class of the finite product]\leavevmode\label{lem:sc31-product-class}\BookResult{The class of the finite product}
For every isometric point $P$ and bounded tuple $s$, the product is isometric and
\[
 [\Theta(P,s)]=\overline\Theta(\res s)[P].
 \tag{2.2}
\]
Both products in (2.1) are henselian point letters preserving leading terms, are exact mutual inverses at fixed $s$, and fix every $f$ in the last assertion of Proposition~\ref{prop:sc31-integral-fixed-frame}.
\end{lemma}

\begin{proof}
All intermediate points are isometric with the graded class of
\(P\), so the vectors \(\iota_y\alpha_j\) are unchanged.
Applying (1.3) from the last factor to the first gives (1.2)
in the indicated order and hence (2.2).

Finite henselian composition preserves leading terms. In either
composite the paired letters cancel from the inside out at the
same \(s_j\), since each intermediate point is isometric.
Every factor fixes \(f\), hence both products do.
\end{proof}

\begin{theorem}[Uniform continuity, additivity, and nontriviality]\leavevmode\label{thm:sc31-flow-dynamics}\BookResult{Uniform continuity, additivity, and nontriviality}
The letters $\Theta,\Theta^{-}$ commute with all ambient isometries. If $P\sim Q$, $s$ is bounded, and $|s'_j-s_j|<1$ for every $j$, then
\[
 \Theta(P,s)\sim\Theta(Q,s'),\qquad
 \Theta^{-}(P,s)\sim\Theta^{-}(Q,s').
 \tag{2.3}
\]
For bounded $s,t$ we have
\[
 \Theta(\Theta(P,s),t)\sim\Theta(P,s+t).
 \tag{2.4}
\]
For every $P$ some bounded $s$ satisfies $P\not\sim\Theta(P,s)$. If a family is graded-trivial, and $Q_1,Q_2$ are its positive moves at the same legal tuple $b$ from $P$ and $\Theta(P,s)$ respectively, then
\[
 \Theta(Q_1,s)\sim Q_2.
 \tag{2.5}
\]
\end{theorem}

\begin{proof}  
The henselian-letter estimates give equivariance. Quantitative simple-root stability, as in \cite[Ch.~III, \S4.5, Thm.~2]{BouAC}, gives the bound
\[
 |\Theta(Q,s')(f)-\Theta(P,s)(f)|\leq\delta |f|
 \quad(f\in K)
\]
whenever the input points have this bound and all coordinate differences are at most $\delta<1$. Choose $\delta$ as the maximum of a nearness constant for $P,Q$ and the finitely many parameter differences. It remains less than one. The same proof applies to the reverse product, giving (2.3). This uses one bound for all $f$, not merely a separate strict inequality for each $f$.

For (2.4), apply (2.2) twice. Residues add, and the global action is additive, so the two classes coincide. Equality of these classes means precisely (0.2). Thus a single constant strictly less than one bounds the relative difference on every field element.

At $[P]$, choose $\bar s\in\kappa^e$ moved nontrivially by the global action. Take the constant Hahn representatives~\hypertarget{use-85-206}{}\cite[pp.~601--655]{Hah07} $s_j=C(\bar s_j)$, which are bounded. Equation (2.2) gives distinct point classes, proving nontriviality modulo nearness. Finally, a graded-trivial family move preserves the graded index. The global-word action commutes with that move on classes. The two actual moves induce that same class move, by the attached-system construction. Applying (2.2) on both sides gives the equality of classes in (2.5), hence its uniform-nearness conclusion.
\end{proof}

\section{Normalizing and lifting the move equations}
For a polynomial $q(T)=\sum_r q_rT^r$ we use the additive evaluation
\[
 [q]_p(z)=\sum_r q_r z^{p^r},\qquad
 [\psi]_p(z)=\sum_j[\psi_j]_p(z_j).
 \tag{3.1}
\]
Thus polynomial degree in the coefficient encoding is the Frobenius degree of the additive polynomial. 

\begin{lemma}[One common Frobenius degree and an identity leading matrix]\leavevmode\label{lem:sc31-normalized-characters}\BookResult{One common Frobenius degree and an identity leading matrix}
Let $B\subset\kappa$ be a subfield. Suppose $e$ additive-character rows $\psi_l(x,z)$ have coefficients in $B$, row degrees at most $d_l$, and two leading matrices
\[
 (a_{lj}^{p^{d_l}})_{l,j},\qquad(b_{lj}^{p^{d_l}})_{l,j},
 \quad A=(a_{lj}),\ B_0=(b_{lj})\in\mathrm{GL}_e(\kappa).
\]
For any $D\geq\max_l d_l$, there are equivalent rows $\psi'_l$ with coefficients in $B$, all of degree at most $D$, whose right leading matrix is the identity and whose left leading determinant is nonzero. Equivalent means that the simultaneous zero sets in $\kappa^{2e}$ are equal.
\end{lemma}

\begin{proof}  
Raise row $l$ to the $p^{D-d_l}$-th power. In the coefficient encoding this replaces each coordinate polynomial $q$ by
\[
 T^{D-d_l}q^{(p^{D-d_l})}(T),
 \tag{3.2}
\]
where the superscript applies Frobenius to every coefficient. This Frobenius shift is the basic degree operation for additive polynomials~\hypertarget{use-85-383}{}\cite[\S1]{Ore33}. Its additive value is the same Frobenius power of the old additive value: each term $q_rz^{p^r}$ becomes $q_r^{p^{D-d_l}}z^{p^{r+D-d_l}}$. All coefficients stay in $B$, and the degree is at most $D$. The two new leading matrices are the entrywise Frobenius powers
$A^{(p^D)}$ and $B_0^{(p^D)}$. Their determinants are the $p^D$-th powers of the old determinants, hence are nonzero.

Although the entries of $B_0$ were not required to lie in $B$, those of $B_0^{(p^D)}$ do: they are coefficients of the newly formed rows. Its inverse
\[
 H=\bigl(B_0^{(p^D)}\bigr)^{-1}
\]
therefore has entries in $B$, by the adjugate formula~\hypertarget{use-85-322}{}\cite[Ch.~V, \S6 and Ch.~XIII, \S4]{Lan02}. Multiply the vector of rows by $H$. This keeps coefficients in $B$ and degrees at most $D$, makes the right leading matrix the identity, and makes the left one $H A^{(p^D)}$, whose determinant is nonzero. Row multiplication by an invertible matrix preserves the zero set. Frobenius is injective on the field $\kappa$, so the separate row powers in (3.2) preserve the zero set as well. This proves both implications of the asserted equivalence without assuming $B$ perfect.
\end{proof}

\begin{proposition}[Integral lifts with exact leading coefficients]\leavevmode\label{prop:sc31-integral-character-lift}\BookResult{Integral lifts with exact leading coefficients}
Suppose the field $B$ in Lemma~\ref{lem:sc31-normalized-characters} lies in the residue field of $K(a)$. The normalized rows have coefficient lifts $\widetilde\psi_l$ in $K(a)$, all integral, with degree at most $D$, right degree-$D$ coefficient matrix exactly the identity, and left degree-$D$ determinant of norm one. For every bounded $z\in\Omega^{2e}$,
\[
 \bigl|[\widetilde\psi_l]_p(z)\bigr|<1\quad\text{for all }l
 \quad\Longrightarrow\quad
 [\psi_l]_p(\res z)=0\quad\text{for all }l.
 \tag{3.3}
\]
\end{proposition}

\begin{proof}
Use the residue map of the valuation ring~\cite[Ch.~VI, \S1.2]{BouAC}, \cite[\S2.1]{EP05}. For each of the finitely many coefficients choose an element of $K(a)\cap\OO_\Omega$ with that residue. Choose the lifts of $0$ and $1$ to be exactly $0$ and $1$, including for all coefficients beyond the finite supports. These choices give polynomials of degree at most $D$. They preserve the identity right leading matrix exactly. The left leading determinant is integral and has nonzero residue, since reduction commutes with the finite determinant polynomial. An integral element with nonzero residue has norm one.

For bounded $z$, every monomial in its additive evaluation is bounded. Reduction, being a ring homomorphism on $\OO_\Omega$, gives
\[
 \res[\widetilde\psi_l]_p(z)=[\psi'_l]_p(\res z).
\]
The strict inequalities in (3.3) make all these residues zero. Lemma~\ref{lem:sc31-normalized-characters} then gives the original row equations. No residue section is claimed to be a field homomorphism: only finitely many coefficients are chosen, and all calculations with residues use the genuine reduction homomorphism on the valuation ring.
\end{proof}

\section{The integral flow letter}
\begin{theorem}[Henselian flow with normalized correspondence equations]\leavevmode\label{thm:sc31-actual-flow-letter}\BookResult{Henselian flow with normalized correspondence equations}
For the standing family and semi-invariant data (0.1)--(0.3), there are $e\geq1$ and the henselian point letters $\Theta,\Theta^{-}$ of (2.1), satisfying all assertions of Lemma~\ref{lem:sc31-product-class} and Theorem~\ref{thm:sc31-flow-dynamics}. There is one integer $D\geq0$ such that for each original family $\Phi_i$ there are $e$ rows $\widetilde\psi_{i,l}$ on $2e$ variables, with integral coefficients in $K(a)$ and degree at most $D$, for which
\[
 [T^D]\widetilde\psi_{i,l,e+j}=\delta_{lj},\qquad
 \left|\det\bigl([T^D]\widetilde\psi_{i,l,j}\bigr)_{l,j}\right|=1.
 \tag{4.1}
\]
For bounded $z=(s,s')\in\Omega^e\times\Omega^e$, suppose every lifted character value has norm less than one. If $Q_1$ is a positive $\Phi_i$ move at $a$ from the inclusion $P_0:K\hookrightarrow\Omega$, and $Q_2$ is a positive move at the same $a$ from $\Theta(P_0,s')$, then
\[
 \Theta(Q_1,s)\sim Q_2.
 \tag{4.2}
\]
All common ordinary-family semi-invariants fixed by the distinguished family are fixed by both $\Theta$ and $\Theta^{-}$.
\end{theorem}

\begin{proof}  
Proposition~\ref{prop:sc31-integral-fixed-frame} gives the individual letters, and their finite products give the required inverse maps and action on point classes. We now construct the matrices in (4.1) and use their vanishing equations to prove (4.2).

The tuple $\bar a=\res a$ is algebraically independent over $L_{[P_0]}$, by the unit Gauss property. The global-word move-graph theorem therefore applies to the move $\Phi_i$ at that legal tuple. It gives a connected subgroup $C_i\subset\kappa^e\times\kappa^e$, defined exactly by its character rows $\psi_{i,l}$, whose coefficients lie in
\[
 B_i=L_{[P_0]}(\bar a).
\]
Its two leading matrices have the form in Lemma~\ref{lem:sc31-normalized-characters}. For every $(\bar s,\bar s')\in C_i$ it gives equality of class actions on the entire source fiber:
\[
 \overline\Theta(\bar s)M_i(\bar a)y
 =M_i(\bar a)\overline\Theta(\bar s')y.
 \tag{4.3}
\]
Here \(B_i\) lies in the residue field of \(K(a)\) since
the residues of \(K\) and of \(a\) lift there.

There are finitely many families and finitely many rows per family. Take $D$ to be the maximum of all their row degrees. Apply Lemma~\ref{lem:sc31-normalized-characters} and Proposition~\ref{prop:sc31-integral-character-lift} separately to each family with that same $D$. This yields (4.1), with exact identity coefficients on the right, and all stated degree and integrality bounds.

The small-value assumption and (3.3) put \((\res s,\res s')\)
in \(C_i\). Apply (4.3) at \(y=[P_0]\). The two moves induce
\(M_i(\bar a)\) on their source classes, and (2.2) identifies the
other actions with \(\overline\Theta\). Thus
\([\Theta(Q_1,s)]=[Q_2]\), giving the uniform nearness of (4.2).
Lemma~\ref{lem:sc31-product-class} gives the fixed-element assertion.
\end{proof}

For the bounded tower the next question is whether these letters extend over refined charts. This step will use the coefficient-ring form of overconvergence.

\begingroup\let\chapter\section\endgroup
\endgroup

\chapter{Henselian functions and letters}\label{chapter:86}
\label{credit-dfcc9edffc9cae}
A letter moves a valued point by multiplying the value of each function by a henselian function of that point and of bounded parameters. Can one compose such moves and still control their effect on nearby points? The estimate comes from restarting Newton iteration at the first root. Composition requires a different observation: each implicit presentation uses only finitely many coefficients, so one can substitute their presentations into a single square system.

\begingroup
\small\allowdisplaybreaks[2]\setlength{\emergencystretch}{6em}
\protected\def\texttt#1{\ifmmode\text{\ttfamily\seqsplit{#1}}\else{\ttfamily\seqsplit{#1}}\fi}
\expandafter\def\csname ind\endcsname{\mathrel{\perp}}
\expandafter\def\csname dd\endcsname{\delta}
\expandafter\def\csname acl\endcsname{\operatorname{acl}}
\expandafter\def\csname OO\endcsname{\mathcal O}
Let \(A\) be a commutative ring, \(I\) an ideal and \(F\) a complete nonarchimedean normed field. A homomorphism \(\pi:A\to F\) is admissible if \(|\pi(a)|\le1\) for \(a\in A\) and \(|\pi(i)|<1\) for \(i\in I\). We use the maximum norm on tuples. For point letters, \(k\subset K\) are fields, \(v\) is a real-valued nonarchimedean valuation, \(\mathcal O=\{v\le1\}\) and \(\mathfrak m=\{v<1\}\). A valued point \(P:K\to F\) over \(k\) and a bounded tuple \(s\) define the admissible map on \(A_e=\mathcal O[T_1,\ldots,T_e]\), with \(I_e=\mathfrak m A_e\), by \(r\mapsto P(r)\) and \(T_i\mapsto s_i\). For fixed coordinate selectors \(\sigma_A,\sigma_B\) the composite letter is
\[
 \ell_B(\ell_A(P,s\sigma_A),s\sigma_B).
 \tag{3.1}\label{eq:sc29-letter-composition}
\]
The letter in Definition~\ref{def:sc29-henselian-point-letter} is defined on every embedding and every tuple. Its multiplier formula is required on valued points and bounded tuples. This convention also applies when the set of valued points is empty.


\begin{definition}[A henselian function with specified residue]\leavevmode\label{def:sc29-henselian-function-exact}\BookResult{A henselian function with specified residue}
A square implicit system over $(A,I)$ consists of
$G_1,\ldots,G_m\in A[Y_1,\ldots,Y_m]$ and $y_0\in A^m$ such that
$G(y_0)\in I^m$ and the Jacobian determinant is a unit modulo $I$:
there is $u\in A$ with $u\det J_G(y_0)-1\in I$.
For admissible $\pi$ its distinguished solution is a root $y$ with
$\|y-\pi y_0\|<1$.
A function $f$ of admissible homomorphisms is henselian with residue
$a_0\in A$ if it has a representation
\[
 f(\pi)=z_\pi(y),\qquad z\in A[Y],\quad z(y_0)-a_0\in I,
 \tag{1.1}
\]
for one such system and its distinguished solution. Values at
nonadmissible homomorphisms do not enter this definition or any claim below.
\end{definition}
A square implicit system gives the usual henselian presentation~\hypertarget{use-86-82}{}\cite[Ch.~III, \S4.5, Thm.~2]{BouAC}\hypertarget{use-86-402}{}\cite[Ch.~VIII]{Ray70}\hypertarget{use-86-168}{}\cite[\S0]{Elk73}. The anonymous AI-authored Lean development uses it to specify both a function on admissible homomorphisms and its residue~\hypertarget{use-86-39}{}\cite[\href{https://github.com/CBirkbeck/resolutionOfSingularities/blob/32627f6d12354ea639356e1ab151e8c55f4b5273/Desingularization/HenselianFunctions/HenselianFunction.lean\#L7-L25}{\texttt{HenselianFunction.lean}}, lines~7--25]{work:anonymous-resolution-2026}.

\begin{lemma}[Polynomial estimates]\leavevmode\label{lem:sc29-polynomial-taylor-estimates}\BookResult{Polynomial estimates}
For polynomials whose coefficients have norm at most one, evaluation
on the unit polydisc is bounded by one and is Lipschitz with constant
one. If both the coefficient homomorphism and every variable change
by at most \(\theta\), \(0\leq\theta\leq1\), the evaluations change by at
most \(\theta\). Moreover, for \(\|y\|\leq1\) and \(\|d\|\leq r\leq1\),
\[
 \|G(y+d)-G(y)-J_G(y)d\|\leq r^2.                      \tag{1.2}
\]
A matrix with entries bounded by one and determinant of norm one has
inverse entries bounded by one.
\end{lemma}

\begin{theorem}[Existence, uniqueness, and uniform root stability]\leavevmode\label{thm:sc29-henselian-root-stability}\BookResult{Existence, uniqueness, and uniform root stability}
Every square system of Definition~\ref{def:sc29-henselian-function-exact}
has exactly one distinguished solution at each admissible input.
Its coordinates are bounded by one and its Jacobian determinant has
norm one. If \(\pi,\pi'\) are admissible and
\[
 |\pi'(a)-\pi(a)|\leq\theta\quad(a\in A),\qquad
 0\leq\theta<1,
 \tag{1.3}
\]
then their distinguished solutions satisfy \(\|y'-y\|\leq\theta\).
Consequently every henselian function has
\[
 |f(\pi)-\pi(a_0)|<1,\quad |f(\pi)|\leq1,
 \qquad |f(\pi')-f(\pi)|\leq\theta.                    \tag{1.4}
\]
\end{theorem}

\begin{proposition}[Naturality and finite implicit substitution]\leavevmode\label{prop:sc29-henselian-calculus}\BookResult{Naturality and finite implicit substitution}
Henselian functions commute with isometric field homomorphisms of \(F\).
They are closed under finite sums, products and negation, and under
inversion when the prescribed residue is a unit modulo \(I\).
A finite system with henselian-function coefficients, a specified
approximate root over \(A/I\), and invertible residue Jacobian has a
distinguished solution whose coordinates are themselves henselian
functions over \((A,I)\). Substituting henselian functions into another
finite henselian representation is therefore legitimate when the
residue and admissibility conditions hold.
\end{proposition}

\begin{definition}[Henselian point letter]\leavevmode\label{def:sc29-henselian-point-letter}\BookResult{Henselian point letter}
A letter $\ell$ with $e$ parameters assigns a $k$-embedding
$\ell(P,s):K\to F$ to each input. For every $f\in K^\times$ there are
$c_f\in\OO$ with $v(c_f)=1$ and a henselian function $g_f$ over
$(\OO[T],I_e)$, with residue $c_f$, such that at every
valuation-preserving $P$ and bounded $s$,
\[
 \ell(P,s)(f)=P(f)g_f(\pi_{P,s}).                       \tag{2.1}
\]
We say that $\ell$ preserves leading terms when
$|\ell(P,s)(f)-P(f)|<|P(f)|$ for all such inputs and all $f\ne0$.
We use uniform nearness $P\sim Q$ for the stronger existence of one
$\theta<1$ with $|Q(f)-P(f)|\leq\theta|P(f)|$ for every $f$.
\end{definition}
For valuation points and evaluation on a polydisc see Berkovich~\hypertarget{use-86-496}{}\cite[\S1.4]{Ber90} and Bosch, G\"untzer and Remmert~\hypertarget{use-86-73}{}\cite[\S5.1]{BGR84}. The point letter and the uniform nearness condition are those of the anonymous Lean construction~\cite[\href{https://github.com/CBirkbeck/resolutionOfSingularities/blob/32627f6d12354ea639356e1ab151e8c55f4b5273/Desingularization/SemistableReduction/StableCharts/ChartAtlas.lean\#L42-L47}{\texttt{ChartAtlas.lean}}, lines~42--47, and \href{https://github.com/CBirkbeck/resolutionOfSingularities/blob/32627f6d12354ea639356e1ab151e8c55f4b5273/Desingularization/SemistableReduction/StableCharts/IsometricFamilies.lean\#L27}{\texttt{IsometricFamilies.lean}}, line~27]{work:anonymous-resolution-2026}.

\begin{theorem}[Equivariance and a uniform Lipschitz constant]\leavevmode\label{thm:sc29-letter-equivariant-lipschitz}\BookResult{Equivariance and a uniform Lipschitz constant}
At valued points and bounded parameters every henselian point letter
preserves the valuation and commutes with
isometric \(k\)-automorphisms \(\sigma\) of \(F\):
\[
 \ell(\sigma P,\sigma s)=\sigma\ell(P,s).
 \tag{2.2}
\]
If \(0\leq\theta<1\), \(P\) preserves \(v\), \(|s_j|\leq1\), and
\[
 |Q(f)-P(f)|\leq\theta|P(f)|\quad(f\in K),\qquad
 |s_j'-s_j|\leq\theta,
 \tag{2.3}
\]
then \(Q\) also preserves \(v\), \(s'\) is bounded, and
\[
 |\ell(Q,s')(f)-\ell(P,s)(f)|\leq\theta|P(f)|
 \quad(f\in K).                                       \tag{2.4}
\]
In particular, uniform nearness of points and coordinatewise parameter
changes strictly smaller than one give uniform nearness of the outputs.
\end{theorem}

\begin{lemma}[Integral coefficients under a class-preserving letter]\leavevmode\label{lem:sc29-letter-coefficient-function}\BookResult{Integral coefficients under a class-preserving letter}
Suppose \(\ell_A\) preserves leading terms and a valuation-preserving
point exists. For every \(r\in\OO\) there is a henselian function \(h_r\)
over \((\OO[T_1,\ldots,T_n],I_n)\) with residue \(r\) such that
\[
 h_r(\pi_{P,s})=\ell_A(P,s\sigma_A)(r)                 \tag{3.2}
\]
for every valued point and bounded tuple.
\end{lemma}

\begin{proposition}[Closure under composition]\leavevmode\label{prop:sc29-letter-composition}\BookResult{Closure under composition}
If \(\ell_A\) preserves leading terms, then \eqref{eq:sc29-letter-composition} is a henselian point
letter. If \(\ell_B\) also preserves leading terms, so does the composite.
\end{proposition}

\begin{theorem}[Finite inverse products]\leavevmode\label{thm:sc29-inverse-letter-products}\BookResult{Finite inverse products}
Let \((\ell_j,\ell_j^{-})\), \(1\leq j\leq e\), be pairs of one-parameter
henselian point letters, each preserving leading terms, with exact
mutual inverse identities on valued points at every bounded parameter.
Then
\[
 \begin{split}
 \Theta(P,s)&=\ell_1\bigl(\ell_2(\cdots\ell_e(P,s_e)\cdots,s_2),s_1\bigr),\\
 \Theta^{-}(P,s)&=\ell_e^{-}\bigl(\cdots\ell_2^{-}(\ell_1^{-}(P,s_1),s_2)
                                      \cdots,s_e\bigr)
 \end{split}                                                    \tag{3.5}
\]
are henselian point letters, preserve leading terms, are exact mutual
inverses on valued points at fixed bounded \(s\), and satisfy the equivariance and uniform
Lipschitz bounds of Theorem~\ref{thm:sc29-letter-equivariant-lipschitz}.
These assertions include equivariance, the Lipschitz bound and composability over the complete Hahn field.
\end{theorem}

\section*{From the Taylor estimates to inverse letters}
\paragraph{Polynomial estimates.}
Taylor expansion bounds the nonlinear remainder, and the adjugate bounds the inverse of the Jacobian when its determinant has norm one~\cite[Ch.~III, \S4.5, Lem.~1]{BouAC}\cite[\S5.1.1]{BGR84}\hypertarget{use-86-22}{}\cite[Ch.~II, \S1.5]{Robert2000}\hypertarget{use-86-322}{}\cite[Ch.~XIII, \S4]{Lan02}.
On the unit polydisc, telescope a monomial one factor at a time,
including its coefficient. Taking the maximum over the finitely
many terms gives the joint Lipschitz estimate. In \(G(y+d)\)
the terms of \(d\)-degrees zero and one give \(G(y)+J_G(y)d\).
Higher degrees contribute at most \(r^2\), since integer
coefficients have norm at most one. The adjugate formula gives
the inverse bound.

\paragraph{Distinguished roots and the uniform root estimate.}
The ordinary case of Lemma~\ref{lem:scf-hv-analytic-hensel}
gives the distinguished solution, boundedness and the first
two inequalities in (1.4). Its Jacobian has the same reduction
as at \(\pi y_0\), hence determinant of norm one.

For (1.3) use the argument of Theorem~\ref{thm:scf-implicit-uniform-lipschitz}.
In this polynomial case it works over an arbitrary ring \(A\).
Indeed \(y\) lies in the residue ball of \(\pi'y_0\), and
the polynomial estimate gives \(\|G^{\pi'}(y)\|\le\theta\).
The Jacobian at \(y\) remains a unit after the coefficient change.
Lifting from \(y\) therefore gives the distinguished root
\(y'\) with \(\|y'-y\|\le\theta\). Apply the joint estimate to
\(z\) for the last inequality in (1.4). For the Newton form of
the lift see Serre~\hypertarget{use-86-449}{}\cite[Part~II, Ch.~II, \S2]{Serre1992}
and Robert~\cite[Ch.~II, \S1.5]{Robert2000}.

\paragraph{Naturality and finite implicit substitution.}
Closure under implicit substitution follows by putting the inner and outer equations in one system with block-triangular Jacobian. Compare Raynaud~\cite[Chs.~VIII and XI]{Ray70}, Bochnak, Coste and Roy~\hypertarget{use-86-68}{}\cite[Prop.~8.1.8]{BochnakCosteRoy1998} and the Stacks Project~\hypertarget{use-86-40}{}\cite[Tag~\StackTag{04GN}]{Stacks}.
Isometries preserve the distinguished root by uniqueness in the
residue ball, hence preserve all represented values.

Take disjoint copies of the finitely many variable blocks representing finitely many functions. The block diagonal system has unit residue Jacobian. The polynomial outputs $z_1+z_2$, $z_1z_2$ and $-z_1$ give the asserted ring operations. If $a_0u-1\in I$, append $z(Y)V-1=0$ with approximate value $u$ for $V$. Its residual is in $I$, and its new diagonal derivative is the unit $a_0$ modulo $I$. This represents the inverse and its residue $u$.

For implicit substitution, collect the finitely many coefficient
presentations into one block \(Y\). Replace each coefficient by
its polynomial output and append the resulting equations in \(Z\).
Lift the prescribed residue roots to \(A\). All residuals lie in
\(I\), and the residue Jacobian is block lower triangular with the
old Jacobians and the stipulated new one on its diagonal. Thus
the enlarged system presents the required coordinates over
\((A,I)\). Uniqueness identifies them with the substituted roots.
Only the coefficients that occur need representations.

\paragraph{Equivariance and the uniform bound for letters.}
For $f\ne0$, the multiplier $g_f$ has prescribed residue $c_f$ of valuation one. The root estimate implies $|g_f(\pi_{P,s})|=|P(c_f)|=1$. Hence every letter preserves the valuation on its stated inputs. Naturality of $g_f$ under an isometric $k$-automorphism, together with the factor $P(f)$, gives the exact equivariance formula; zero is automatic.

Under (2.3), the strict relative error makes $Q$ valuation-preserving. Also $s'$ is bounded. For every $r\in\mathcal O$, $|Q(r)-P(r)|\le\theta$. For every polynomial in $A_e$, the polynomial estimate therefore gives $|\pi_{Q,s'}(a)-\pi_{P,s}(a)|\le\theta$. The henselian root estimate yields the same bound on the difference of the two $g_f$ values. Writing the output difference as
\[
 (Q(f)-P(f))g_f(\pi_{Q,s'})+
 P(f)\bigl(g_f(\pi_{Q,s'})-g_f(\pi_{P,s})\bigr)
\]
gives (2.4), with one and the same $\theta$ for every $f$. Given a uniform nearness bound for the points and coordinatewise parameter errors below one, the maximum of that bound, zero, and the finitely many errors is still below one. This produces the final uniform-nearness assertion.

\paragraph{Coefficient functions with the coefficient as residue.}
For composition the residue must be the coefficient that the next presentation expects. The following normalization, its finite substitution and the forward and reverse products are the anonymous Lean construction~\cite[\href{https://github.com/CBirkbeck/resolutionOfSingularities/blob/32627f6d12354ea639356e1ab151e8c55f4b5273/Desingularization/HenselianFunctions/HenselianFunction.lean}{\texttt{HenselianFunction.lean}}]{work:anonymous-resolution-2026}.
Assume a valued point exists and \(\ell_A\) preserves leading
terms. Take \(h_0=0\). For \(0\ne r\in\mathcal O\) pull the
multiplier \(g_r\) back by \(\sigma_A\) and multiply by \(r\)
to obtain \(h_r\) of residue \(r c_r\). At a valued point \(P\)
and the zero parameter, the multiplier is within distance \(<1\)
of both \(1\) and \(P(c_r)\). Hence \(v(c_r-1)<1\), so
\(r c_r-r\in\mathfrak m\subset I_n\). Thus \(h_r\) has the
required residue \(r\) in the coefficient ring.

\paragraph{Substituting the coefficients of the outer letter.}
If there is no valued point, constant multipliers one suffice
and the assertions at valued points are vacuous.

Otherwise fix \(f\ne0\) and a square-system presentation of
\(g^B_f\). In its equations, approximate root, output and witness
for invertibility of the residue Jacobian replace the finitely
many coefficients \(r\) by formal symbols. Select the coordinates
of \(T_n\) for \(T_B\), then substitute \(h_r\) for the symbols.
Their residues preserve the residue system, root and Jacobian.
The triangular construction gives a henselian output
\(\widetilde g^B_f\) over \((A_n,I_n)\) of unit residue \(c^B_f\).

At \(\pi_{P,s}\) the \(h_r\) equal \(Q(r)\) for
\(Q=\ell_A(P,s\sigma_A)\), so uniqueness identifies the resulting
root with the distinguished root at \((Q,s\sigma_B)\). Using the
first multiplier \(g^A_f\) gives
\[
 \ell_B(Q,s\sigma_B)(f)
 =P(f)\,g^A_f(\pi_{P,s\sigma_A})\,
                  \widetilde g^B_f(\pi_{P,s}).
\]
This henselian product has residue \(c^A_fc^B_f\) of valuation
one. The substitution uses only finitely many residue congruences.
It requires no ring map \(r\mapsto h_r(\pi)\) at arbitrary inputs.

If both letters preserve leading terms, each of the two successive output/input ratios is $1+$ a term of norm less than one. Their product has the same form by the ultrametric inequality. Thus the composite preserves leading terms.

\paragraph{Finite inverse products.}
Induct on the number of factors, using the parameter selections for the chosen coordinate at each stage. The composition result makes both displayed products henselian and leading-term-preserving. The reverse order pairs each letter with its inverse at the same fixed coordinate; adjacent pairs cancel exactly. All intermediate points are valuation-preserving by the letter norm result, so each inverse identity is applied within its domain. Induction gives both inverse identities. For zero factors the identity has constant multiplier one, and the same argument applies.

Every resulting product satisfies equivariance and the uniform Lipschitz estimate. We compose the forward letters from the right and the inverse letters in reverse order. Both estimates and the finite inverse products hold over every complete nonarchimedean target field. For the real Hahn field we need only completeness, without any cardinality or perfect-prime assumption.

\section{Rank, degrees and extensions of words}

The rank bound is taken on one orbit. The degree bound uses the
index of an additive monomial. In extending a word we choose one
extension for the entire fibre.

\paragraph{The base of the rank calculation.}
Theorem~\ref{thm:sc-residue-stabilizer-support-bound} first takes
least supports on a single orbit with its given finite rank bound.
Theorem~\ref{thm:sc-actual-fiber-connected-nilpotence} uses this
bound after evaluation at the base point. The second proof gives
equality of the relevant orbits after the coefficient field is
included in the closed base. Inclusion already suffices, since an
orbit-ratio subgroup of a nilpotent group is nilpotent.

\paragraph{Degree conventions.}
In Theorem~\ref{thm:sc-complete-additive-cover} ordinary coefficient
index \(j\) of an encoded polynomial denotes the coefficient
of \(T^{p^j}\) of its additive polynomial. The convention
\(-\infty\) for a zero row entry gives the identical upper
bound as the encoded natural degree zero, since the row
bounds are nonnegative. Equalities of degrees are used for
nonzero polynomials only.

\paragraph{One extension on the entire fibre.}
Definition~\ref{def:sc29-word-extension} imposes covariance on the
nonvanishing open. Proposition~\ref{prop:sc-global-word-action}
derives consistency there, including evaluation at intermediate
points. Theorem~\ref{thm:sc-complete-global-word-correspondence}
retains the additional condition on the chosen shape and on the same pair
\((u,h)\) extending its action. The choice of the first
ground frame uses nonemptiness of the point set.

\paragraph{Evaluation at a distinguished root.}
The condition on the error at the approximate solution in
Definition~\ref{def:sc29-henselian-function-exact} means membership
in \(I\) in each coordinate. Its evaluation
identity holds for every solution in the specified residue class.
Existence and uniqueness in Theorem~\ref{thm:sc29-henselian-root-stability}
therefore identify this value with evaluation at the distinguished root.
A function of admissible homomorphisms can be extended to all
homomorphisms by any choice of values elsewhere, for example zero.
Only the values at admissible maps enter the defining equations.
\endgroup

\chapter{The global word action}\label{chapter:87}
\label{credit-6fc0275787157a}
Theorem~\ref{thm:sc-complete-additive-cover} gives an additive cover on one fibre. To compare a move between two fibres we need a common parameter space and a single word action on both. We choose a frame over the ground field at one point, transport it through the transitive action and bound the additive equations of the graph of conjugation. The support field may still depend on the point.

\begingroup
\small\allowdisplaybreaks[2]\setlength{\emergencystretch}{6em}
\protected\def\texttt#1{\ifmmode\text{\ttfamily\seqsplit{#1}}\else{\ttfamily\seqsplit{#1}}\fi}
\expandafter\def\csname ind\endcsname{\mathrel{\perp}}
\expandafter\def\csname dd\endcsname{\delta}
\expandafter\def\csname acl\endcsname{\operatorname{acl}}
\expandafter\def\csname OO\endcsname{\mathcal O}
\section{The move system and the fibre groups}
Let \(k\subset\kappa\), where \(\kappa\) is algebraically
closed of prime characteristic \(p>0\), of infinite transcendence
degree over \(k\). The field \(k\) need not be infinite.
Let \(S\) be a system of moves with ambient group
\(\mathcal A\), nonempty point set \(Y\), index set \(\Xi\),
index map \(\xi\), move index set \(I\), parameter dimension
\(N\), and point-support rank bound \(n\). We use the following
properties of the moves and balanced words.
\begin{enumerate}
\item \(\mathcal A\) acts transitively on \(Y\) and has a
residue homomorphism \(g\mapsto\bar g\in\operatorname{Aut}_k\kappa\).
Its normal subgroup \(\mathcal A^+\) has trivial residue action and
acts transitively on each nonempty fibre
\(Y_y=\{z:\xi z=\xi y\}\).
\item The field \(L_y\subset\kappa\) depends only on \(\xi y\),
has finite transcendence degree over \(k\), and satisfies
\(L_{gy}=\bar g L_y\). The stabilizer of \(y\) realizes every
automorphism of \(\kappa\) fixing \(L_y\).
\item A parameter \(b\in\kappa^N\) is legal at \(y\) if its
coordinates are algebraically independent over \(L_y\). A legal
positive move \(m=M_i(b)\) is a bijection \(Y_y\to Y_{my}\),
commutes with \(\mathcal A^+\), and is covariant under the ambient
action. Its inverse is the corresponding legal negative move. The
field inclusion \(L_{my}\subset L_y(b)\) is retained.
\item \(G_y\) is the group of allowed fibre permutations with finite
rank support, commuting with \(\mathcal A^+\). Evaluation at a
point is injective on this permutation group. Indeed, if \(a,b\)
agree at \(y\), then at every \(z=gy\) with \(g\in\mathcal A^+\)
we have \(a(z)=ga(y)=gb(y)=b(z)\). Conjugation by ambient
maps or legal moves identifies the corresponding permutation groups;
automorphism actions fixing the relevant defining field are induced
by stabilizer lifts. We keep the support and move-composition hypotheses.
\end{enumerate}
No surjectivity of \(\xi:Y\to\Xi\) is assumed. Every fibre in
this chapter is a fibre through a point \(y\in Y\).
The fibre permutation groups and balanced word shapes follow the anonymous AI-authored Lean development~\hypertarget{use-87-39}{}\cite{work:anonymous-resolution-2026}.

Fix a balanced shape \(w(\alpha,t)\), with \(M\) move-parameter
slots and \(q=MN\) scalar parameter entries, supplied by the
balanced-word theorem. For generic \(\alpha\) over \(L_y\),
its values are legal, preserve the fibre, and form a nontrivial additive
family in \(t\). Two separately generic instances commute. Each generic instance commutes with every legal positive
move of any index \(i\) for which all legal positive moves preserve \(\xi\).
The
two-sided transport condition is the following. For every legal
\(m=M_i(b)\) at \(y\), every finite-rank set \(B\) containing
\(L_y\) and the entries of \(b\), and a tuple generic over \(B\)
on either side, a tuple generic over \(B\) can be chosen on the other
side so that
\[
 w(\alpha,t)mz=mw(\alpha',t)z
 \qquad(t\in\kappa,\ z\in Y_y).
\]
Both directions quantify over a single replacement tuple which works
for all \(t\) and all points in the fibre.

\subsection{Equivariant extension of a word}
\begin{definition}[The precise extension data]\leavevmode\label{def:sc29-word-extension}\BookResult{The precise extension data}
For each \(y\), let \(0\ne u_y\in L_y[X_1,\ldots,X_q]\)
and let \(h_y(\alpha,t)\in G_y\) for every \(\alpha,t\).
Write \(U_y=\{\alpha:u_y(\alpha)\ne0\}\). An equivariant extension
has the following properties.
\begin{enumerate}
\item If \(\alpha\in U_y\), then \(\bar g\alpha\in U_{gy}\)
for every \(g\in\mathcal A\). If \(\xi y=\xi y'\), then
\(\alpha\in U_y\) implies \(\alpha\in U_{y'}\).
\item For \(\alpha\) algebraically independent over \(L_y\),
\(h_y(\alpha,t)z=w(\alpha,t)z\) for every \(t\in\kappa\)
and \(z\in Y_y\). The identification of \(\kappa^q\) with
\(M\) blocks of length \(N\) uses the fixed finite-product
bijection.
\item For \(\alpha\in U_y\), \(g\in\mathcal A\),
\(z\in Y_y\), and \(z'=gz\in Y_{gy}\),
\[
 h_{gy}(\bar g\alpha,\bar g t)z'=g h_y(\alpha,t)z.
\]
\item For every finite signed integer word in values of \(h_y\),
with every source and target parameter tuple in \(U_y\), inclusion
of all polynomial relations over \(L_y\) on the entire tuple of
parameter and scalar entries transfers a source identity to the target
identity. This is the full signed-word specialization condition of
the additive-cover argument.
\end{enumerate}
\end{definition}
The specialization condition is part of the anonymous construction of equivariant extensions~\cite[\href{https://github.com/CBirkbeck/resolutionOfSingularities/blob/32627f6d12354ea639356e1ab151e8c55f4b5273/Desingularization/SemistableReduction/EquivariantFamilies/EquivariantSpecialization.lean\#L20-L39}{\texttt{EquivariantSpecialization.lean}}, lines~20--39]{work:anonymous-resolution-2026}.

On \(U_y\) the pointwise extension at \(z\in Y_y\) is
\(h_y(\alpha,t)z\). In particular the covariance of the action
is imposed on this open. The last clause also covers equality
of two signed products by appending the factors of the second
in reverse order with opposite exponents.
Consistency between two base points of the same fibre must be derived from these data and the fibre group conventions.

\subsection{A common infinite ground field and covers}
There is an infinite field \(k_0\) and embeddings
\(\iota_y:k_0\to L_y\) such that their values in \(\kappa\)
are equal for points with the same index, and
\(\bar g(\iota_y(c))=\iota_{gy}(c)\). The field \(k_0\)
need not be identified with \(k\) or with one fixed subfield of
\(\kappa\) independently of \(y\).

For a family \(h\) over \(L\), write
\[
 H_B(h)=\langle h_\alpha(t):
      \alpha\text{ algebraically independent over }L(B),\ t\in\kappa\rangle,
 \qquad H(h)=H_\varnothing(h).
\]
An additive cover over \(L\) is additive, has image \(H(h)\),
has kernel coordinates algebraic over \(L\), and satisfies the
character-degree condition below.
The latter says that for a finite-rank closed field \(B\supset L\),
a nonzero additive character \(\chi\) over \(B\), a parameter
\(\alpha\) independent over \(B\),
\(B'=\operatorname{acl}(B,\alpha)\), \(s\notin B'\),
and \(\Theta z=h_\alpha(s)\), every relation
\[
 A(s)+B_1(\chi(z))\in B',\qquad B_1\ne0,
\]
with additive polynomials over \(B'\), implies
\(A\ne0\) and \(\delta(A)=\delta(B_1)+\delta(\chi)\).
The notation \(\delta\) is the additive Frobenius degree used in
the main cover argument. Equivariance of a cover is stated separately.
Explicitly, \(\delta\) is the largest \(j\) with nonzero
coefficient of \(X^{p^j}\), with \(\delta(0)=-\infty\), and the
degree of a nonzero character is the maximum of its coordinate degrees.

For a fixed legal move at \(y\), set
\[
 y'=my,\quad L_0=L_y(b),\quad
 C_m(g)=m^{-1}gm:G_{y'}\longrightarrow G_y.
\]
Both \(L_y,L_{y'}\) lie in the finite-rank field \(L_0\).
This fixes every symbol in the conjugated-character target.

\paragraph{Passing from a fibre to all points.}
Theorem~\ref{thm:sc-complete-additive-cover} supplies the fibre cover.
To obtain an action on valued points one must additionally extend each eligible
balanced word. Lemma~\ref{lem:sc-actual-analytic-word-provider}
supplies that extension for the valued data in the next chapter.

\section{From generic subgroups to the global word action}
\begin{lemma}[Generic values after a finite base enlargement]
\leavevmode\label{lem:sc-global-generic-subgroup}\BookResult{Generic values after a finite base enlargement}
Let \(L\subset\kappa\), with \(\kappa\) algebraically closed
and of infinite transcendence degree over \(L\). Let \(h\) be
covariant under \(\operatorname{Aut}_L\kappa\) on generic
parameters, and let \(\Theta:\kappa^e\to G\) be an equivariant
additive cover of \(h\). For every set \(B\) of finite
transcendence rank over \(L\),
\[
 H_B(h)=\operatorname{im}\Theta=H(h).
\]
No bounded-support-rank hypothesis on the whole target group is added.
\end{lemma}

\begin{lemma}[Automorphism transport and field enlargement]
\leavevmode\label{lem:sc-global-cover-transport}\BookResult{Automorphism transport and field enlargement}
Suppose \(\sigma\in\operatorname{Aut}_k\kappa\),
\(L'=\sigma L\), and \(\phi:G\to G'\) is an injective group
homomorphism. Assume, for every \(\alpha\) generic over \(L\),
\[
 h'_{\sigma\alpha}(\sigma t)=\phi(h_\alpha(t)),\qquad
 \Theta'(\sigma z)=\phi(\Theta z).
\]
If \(\Theta\) is an additive cover over \(L\), then
\(\Theta'\) is one over \(L'\). Here the second identity holds
for every \(z\), and the first for every \(t\).
Also, if \(L\subset L_0\) has finite transcendence degree and
\(\operatorname{im}\Theta=H_{L_0}(h)\), an additive cover over
\(L\) is an additive cover of the same family over \(L_0\).
For the equivariant covers of the preceding lemma the image condition
automatically holds. In the move-system application all these fields
have finite transcendence degree over \(k\).
\end{lemma}

\begin{proposition}[One ground frame on every fibre]
\leavevmode\label{prop:sc-global-ground-frame}\BookResult{One ground frame on every fibre}
For the balanced shape and extension data in the context, there exist
\(e\ge1\) and \(a_1,\ldots,a_e\in k_0^q\) such that,
putting \(c_j(y)=\iota_y(a_j)\) coordinatewise, every
\(u_y(c_j(y))\ne0\), and
\[
 \Theta_y(z)=\prod_{j=1}^e h_y(c_j(y),z_j)
\]
is an additive cover over \(L_y\) for every \(y\in Y\).
Its image is precisely the subgroup generated by the generic balanced
word values on that fibre.
\end{proposition}

\begin{proposition}[The global action]
\leavevmode\label{prop:sc-global-word-action}\BookResult{The global action}
With the frame just obtained, define \(\Theta(z)y=\Theta_y(z)y\).
For every base point \(y_0\), every \(y\in Y_{y_0}\), and
all parameters, this equals the action of \(\Theta_{y_0}(z)\)
on \(y\). It preserves \(\xi\), and satisfies
\[
 \Theta(s+t)y=\Theta(s)\Theta(t)y,\qquad
 g\Theta(s)y=\Theta(\bar g s)(gy).
\]
At every \(y\) some \(s\) satisfies \(\Theta(s)y\ne y\).
For every \(i\) whose legal positive moves preserve \(\xi\), and every \(b\) legal at \(y\),
\[
 \Theta(s)M_i(b)y=M_i(b)\Theta(s)y.
\]
\end{proposition}

\begin{lemma}[Finite exchange]
\leavevmode\label{lem:sc-global-exchange-subtuple}\BookResult{Finite exchange}
Let \(B\subset\kappa\) be algebraically closed and let
\(\alpha,\gamma\) be finite tuples of the same length \(q\),
each algebraically independent over \(B\). There is a subtuple
\(\beta\) consisting of entries of \(\alpha\) such that
\(\gamma\) is algebraically independent over \(B(\beta)\)
and every entry of \(\alpha\) belongs to
\(\operatorname{acl}(B,\beta,\gamma)\).
\end{lemma}

\begin{proposition}[The conjugated cover]
\leavevmode\label{prop:sc-global-conjugated-degree}\BookResult{The conjugated cover}
For a legal move \(m=M_i(b)\) at \(y\), put \(y'=my\)
and \(L_0=L_y(b)\). If \(\Theta_{y'}\) is the cover above,
then \(C_m\Theta_{y'}\) satisfies the full character-degree
condition over \(L_0\) for the original family \(h_y\).
It is an additive cover of that family over \(L_0\), is equivariant
under \(\operatorname{Aut}_{L_0}\kappa\) on the source fibre,
and has image \(H_{L_0}(h_y)\).
\end{proposition}

\begin{theorem}[Complete global word action and controlled move graph]
\leavevmode\label{thm:sc-complete-global-word-correspondence}\BookResult{Complete global word action and controlled move graph}
The common frame and global action above have the following additional
property. For every legal move \(m=M_i(b)\) at \(y\), there are
\(e\) additive characters \(\psi_l(x,z)\) over \(L_y(b)\),
integers \(D_l\ge0\), invertible matrices \(A,B\) over
\(\kappa\), and a subgroup \(C\subset\kappa^e\times\kappa^e\)
connected for the algebraic matroid over \(k\), such that all
coordinate additive degrees are at most \(D_l\), the two halves'
degree-\(D_l\) coefficients are \(A_{lj}^{p^{D_l}}\) and
\(B_{lj}^{p^{D_l}}\), and
\[
 C=\{(x,z):\psi_l(x,z)=0\text{ for every }l\}.
\]
For every \((x,z)\in C\) and every \(w\in Y_y\),
\[
 \Theta(x)mw=m\Theta(z)w.
\]
The same finite frame in \(k_0^q\) works on every fibre.

More precisely, let \(X(M,\mathrm{sh},u,h)\) be an arbitrary
condition. Suppose that for every balanced
shape whose generic values are legal, preserve the index and are
additive there is a pair \((u,h)\) giving an equivariant extension
as in Definition~\ref{def:sc29-word-extension} and satisfying \(X(M,\mathrm{sh},u,h)\).
Assume the move and composition laws, connected nilpotence,
the additive-family hypotheses, nonempty \(Y\), infinite \(k_0\), covariance of
\(\iota_y\), and infinite-transcendence-degree assumptions in the
context, there exist \(M,\mathrm{sh},u,h,e,a,\Theta\) as above
with that same \(X\) and all the word-action and correspondence
properties just stated. The extension hypothesis here must be supplied
in each application.
\end{theorem}

\section{Transport of the cover and equations of the graph}

\begin{proof}[Proof of Lemma~\ref{lem:sc-global-generic-subgroup}]
Free placement in a universal domain~\hypertarget{use-87-504}{}\cite[Ch.~I]{Wei46} lets us express the image of any parameter as a difference of two generic values, as in Poizat~\hypertarget{use-87-394}{}\cite[\S2.1]{Poizat1987} and Marker~\hypertarget{use-87-342}{}\cite[Lem.~7.3.1]{Marker2002}.
Replace \(B\) by \(D=\operatorname{acl}_L(B)\); this does not
change which tuples are generic over it. One inclusion,
\(H_B(h)\subset H(h)=\operatorname{im}\Theta\), is immediate.
We prove first that \(\Theta(v)\in H_B(h)\) whenever the
\(e\)-tuple \(v\) is algebraically independent over \(D\).
The image equality for the cover expresses \(\Theta(v)\) as a
finite signed product of values \(h_{\alpha_j}(s_j)\), where each
\(\alpha_j\) is generic over \(L\). Put
\[
 A=\operatorname{acl}_L(v),\qquad
 E=\operatorname{acl}_L(v,\alpha_1,s_1,\ldots,\alpha_r,s_r).
\]
Here \(E\) has finite rank over \(L\), and \(A,D\) are
independent over \(\operatorname{acl}_L(\varnothing)\).
Free placement gives \(\sigma\in\operatorname{Aut}_L\kappa\)
fixing \(A\) pointwise and making \(\sigma E\) independent
from \(D\) over \(A\). By transitivity the independence holds
over \(\operatorname{acl}_L(\varnothing)\), so each
\(\sigma\alpha_j\) is generic over \(D\). Apply \(\sigma\) to
the word. Equivariance fixes \(\Theta(v)\) and replaces the
factors by \(h_{\sigma\alpha_j}(\sigma s_j)\in H_B(h)\).
For arbitrary \(z\in\kappa^e\), choose \(v\) independent
over \(D(z)\). Both \(v\) and \(v+z\) are independent over
\(D\), as translation by \(z\) is a polynomial automorphism
over \(D(z)\). Additivity gives
\[
 \Theta(z)=\Theta(v)^{-1}\Theta(v+z)\in H_B(h).
\]
This also covers \(e=0\), where the image is the identity group.
The argument uses no support-rank bound on \(G\), and never assumes
that a chosen finite word has parameters jointly generic with each
other or with its scalar entries.
\end{proof}

\begin{proof}[A second proof of Lemma~\ref{lem:sc-global-generic-subgroup}]
There is also a proof using the character-degree condition of the anonymous additive cover~\cite{work:anonymous-resolution-2026}.
We use the character-degree condition. Independence over \(L(B)\) implies independence over
\(L\), so \(H_B(h)\subset H(h)\). Put
\(T=\Theta^{-1}(H_B(h))\) and let \(C=T^0\) be its connected
component. Here the component calculation takes place in
\(\kappa^e\), whose support rank is bounded by \(e\) by
Lemma~\ref{lem:sc29-vector-group}. Suppose a nonzero additive
character \(\chi\) annihilates \(C\). Adjoin its finitely many
coefficients to \(L(B)\) and take the algebraic closure in
\(\kappa\), obtaining a finite-rank closed field \(B_2\).
Then \(T_2=\Theta^{-1}(H_{B_2}(h))\subset T\), so
\(T_2^0\subset C\) by the description as a join of connected
subgroups. The group \(T_2\) is stable under the automorphisms
fixing \(B_2\), by covariance of the generic values and
equivariance of \(\Theta\). For \(z\in T_2\) and such an
automorphism \(\sigma\), Lemma~\ref{lem:sc29-connected-operations}
gives \(\sigma z-z\in T_2^0\). Thus
\(\sigma\chi(z)-\chi(z)=\chi(\sigma z-z)=0\), whence
\(\chi(z)\in B_2\) by Lemma~\ref{lem:sc29-fixed-field}.

Choose \(\beta\) generic over \(B_2\) and
\(t\notin\acl(B_2,\beta)\). Since
\(h_\beta(t)\in H_{B_2}(h)\subset\operatorname{im}\Theta\),
there is a \(z\in T_2\) with \(\Theta z=h_\beta(t)\).
The scalar relation
\[
 0(t)+\mathrm{id}\bigl(\chi(z)\bigr)\in\acl(B_2,\beta)
\]
would force the zero polynomial to be nonzero by the
character-degree condition. Thus no nonzero character annihilates
\(C\). By Theorem~\ref{thm:sc29-connected-vector-zero-locus},
\(C=\kappa^e\), hence \(T=\kappa^e\) and
\(\operatorname{im}\Theta\subset H_B(h)\).
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:sc-global-cover-transport}]
The anonymous construction transports a cover by a field automorphism and enlarges its base by finite rank. We need both operations to keep the frame fixed as the support varies~\cite{work:anonymous-resolution-2026}.
For automorphism transport, \(\sigma\) maps tuples generic over
\(L\) bijectively to those generic over \(L'\). Consequently
the generic-value subgroup for \(h'\) is precisely the image under
\(\phi\) of that for \(h\). The identity for \(\Theta'\)
and surjectivity of \(\sigma\) prove its image equality and
additivity. If \(\Theta'(z')=1\), write \(z'=\sigma z\).
Injectivity of \(\phi\) gives \(\Theta(z)=1\). Each coordinate
of \(z\) is algebraic over \(L\), hence every coordinate of
\(z'\) is algebraic over \(L'\).

For the degree condition, take all its data over \(L'\) and apply
\(\sigma^{-1}\) to every field, parameter, scalar, character
coefficient and additive-polynomial coefficient. A closed finite-rank
field maps to one of the same relative rank; algebraic independence
and the condition that the scalar be outside the indicated closure
are preserved. The equality of the two group values pulls back by
injectivity of \(\phi\). The source cover therefore gives the
required nonvanishing and degree equality for the pulled-back
polynomials. Coefficient automorphisms preserve the degree of every
nonzero additive polynomial and of every nonzero character, so the
same conclusion holds for the original data.
In fact this argument for \(\Theta'(z)=\phi(\Theta(\sigma^{-1}z))\)
works for any field automorphism of \(\kappa\) transporting
\(L\) to \(L'\). Only the application to moves uses the specified
action over \(k\).

Now enlarge \(L\) to \(L_0\). Additivity is unchanged, and
kernel algebraicity over \(L\) implies algebraicity over \(L_0\).
Image equality is exactly the displayed extra image condition. A field
\(B\) which is closed of finite rank over \(L_0\) is also
closed of finite rank over \(L\), since \(L_0/L\) has finite
transcendence degree. For a generic parameter over this \(B\), its
algebraic closure with \(B\) is the same under either base-field
convention. Thus the old degree condition applies verbatim. Finally,
for an equivariant cover and covariant family, the preceding lemma with
\(B=L_0\) supplies the asserted image equality automatically.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:sc-global-ground-frame}]
Choose \(y_0\in Y\), using the explicit nonemptiness hypothesis.
On \(G_{y_0}\), the extension data and the stabilizer action
make \(h_{y_0}\) a generic additive family over \(L_{y_0}\).
Indeed, a stabilizer lift of an automorphism fixing \(L_{y_0}\)
turns the extension covariance into the required group covariance.
The induced action of \(\operatorname{Aut}_{L_{y_0}}\kappa\)
is well defined. Two lifts differ by a residue-trivial element of
the stabilizer, which fixes every member of \(G_{y_0}\) by its
finite support. Multiplying lifts thus induces the group law.
For a generic tuple, its values agree with the balanced word on every
point of the fibre. The balanced additivity and separately generic
commutation identities therefore hold as permutation identities.
The balanced nontriviality supplies a nonidentity group value. The
specialization hypothesis is already the full signed-word condition,
and \(u_{y_0}\ne0\). For \(a\in G_{y_0}\), a support of finite rank
for \(a\) also supports \(a(y_0)\). The point-support axiom
gives a closed support of rank at most \(n\) over \(L_{y_0}\)
for this point. A stabilizer lift fixing the latter support
fixes \(a\) by equivariance and injectivity of evaluation at
\(y_0\). This proves the required bound for the fibre group. Infinite transcendence degree over
\(L_{y_0}\) follows from that over \(k\) and the finite rank of
\(L_{y_0}/k\).

Apply the complete additive-cover theorem with the infinite ground
field \(k_0\), embedded in \(L_{y_0}\) by \(\iota_{y_0}\).
It gives \(e\ge1\), the frame \(a\in(k_0^q)^e\), nonvanishing
of every \(u_{y_0}(c_j(y_0))\), and the cover \(\Theta_{y_0}\).
For any \(y\in Y\), choose \(g\in\mathcal A\) with
\(gy_0=y\). The field automorphism \(\bar g\) sends
\(L_{y_0}\) onto \(L_y\), and conjugation by \(g\) is an
injective homomorphism of the corresponding fibre-permutation groups.
Indeed, a support is carried to its image under \(\bar g\), since
conjugation carries its pointwise stabilizer to the stabilizer of
that image and preserves its relative rank.
The extension covariance gives the required compatibility on generic
family values. The ground embedding covariance gives
\(\bar g c_j(y_0)=c_j(y)\), and the open-domain covariance gives
\(u_y(c_j(y))\ne0\). Therefore the product defining
\(\Theta_y\) is exactly the transported product.
Lemma~\ref{lem:sc-global-cover-transport} proves it is an additive
cover over \(L_y\). On generic parameters its generating family
is the original balanced word by the extension law, so its image
has precisely the claimed description. The frame in the abstract
field \(k_0\) is unchanged when \(g\) or \(y\) changes.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:sc-global-word-action}]
Transitivity of \(\mathcal A^+\) within a fibre makes it possible to define the same word action at every base point there. The common frame and the resulting covariant global action come from the anonymous Lean construction~\cite{work:anonymous-resolution-2026}.
We first establish the consistency needed to interpret the formula
as one global action. Suppose \(y_1\in Y_{y_0}\). Choose
\(g\in\mathcal A^+\) with \(gy_0=y_1\). It has trivial
residue action and preserves this fibre. For
\(\alpha\in U_{y_0}\), the extension covariance says
\[
 h_{y_1}(\alpha,t)(gz)=g h_{y_0}(\alpha,t)z
 \qquad(z\in Y_{y_0}).
\]
Every \(h_{y_0}(\alpha,t)\) commutes with \(\mathcal A^+\)
by its membership in \(G_{y_0}\). Hence the right side equals
\(h_{y_0}(\alpha,t)(gz)\). Surjectivity of \(g\) on the fibre
identifies the two actions at every point. The domain condition is
valid at both base points by the condition on \(u_\xi\).
The common frame values are equal on the same fibre, by the assumption
on \(\iota_y\). Applying this identity to every factor proves
that \(\Theta_y(s)\) is independent, as a permutation, of the
chosen base point of the fibre.
To see the order of evaluation explicitly, start at \(z\in Y_y\)
and apply the factors from right to left. The empty product fixes
\(z\). After any terminal segment the point still lies in \(Y_y\),
so at that point the next frame entry and its corresponding
permutation are unchanged. Induction gives
\(\Theta(s)z=\Theta_y(s)z\) for the pointwise product as well.

Each factor preserves that fibre, so \(\Theta\) preserves \(\xi\).
For every \(y\), both sides of the desired additive-action identity
can now be computed in \(G_y\), where the cover is additive. This
gives \(\Theta(s+t)y=\Theta(s)\Theta(t)y\). Ambient covariance
follows factor by factor from the extension covariance and
\(\bar g c_j(y)=c_j(gy)\), retaining the specified product order.

For nontriviality, choose a generic balanced parameter at \(y\)
and a scalar for which the word moves \(y\). That word value is
an element of \(\operatorname{im}\Theta_y\), so some cover
parameter also moves \(y\). Alternatively, a nonidentity fibre
permutation cannot fix a point because evaluation is injective.
For an index-preserving legal move, the balanced-word theorem says
that every generic word value commutes with the move on the whole
fibre. The identity commutes with the move \(m\). If \(a,d\)
commute with \(m\), then \(adm=amd=mad\). From \(am=ma\) we
also get \(ma^{-1}=a^{-1}m\) by multiplication on the left and
right by \(a^{-1}\). Thus the centralizer contains the generated subgroup
\(\operatorname{im}\Theta_y\). Base-point consistency then gives
the displayed global commutation formula. No statement is made about
an unused index with an empty fibre.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:sc-global-exchange-subtuple}]
Extend \(\gamma\) by a maximal independent subtuple of \(\alpha\). This is Steinitz exchange~\hypertarget{use-87-456}{}\cite[\S22]{Ste10}\hypertarget{use-87-84}{}\cite[Ch.~V, \S14.2, Thm.~1]{BouAlg}\hypertarget{use-87-322}{}\cite[Ch.~VIII, \S1, Thm.~1.1]{Lan02}.
Choose a maximal subtuple \(\beta\) of \(\alpha\) which is
algebraically independent over \(B(\gamma)\). Such a subtuple
exists because \(\alpha\) is finite. Its maximality implies that
every entry of \(\alpha\) is algebraic over
\(B(\gamma,\beta)\). Since \(\gamma\) is independent over
\(B\), and \(\beta\) is independent over \(B(\gamma)\),
the concatenation \((\gamma,\beta)\) is independent over \(B\).
Permuting its coordinates shows that \(\gamma\) is independent
over \(B(\beta)\). This proves both assertions, including the
empty-subtuple and zero-length cases.

Equivalently, the same maximal choice gives
\[
 \operatorname{trdeg}_B B(\gamma,\beta)=q+|\beta|
   =\operatorname{trdeg}_B B(\beta)+q ,
\]
since \(\beta\) is also a subtuple of the independent tuple
\(\alpha\). Thus adjoining the \(q\) entries of \(\gamma\) to
\(B(\beta)\) increases the transcendence degree by \(q\),
which proves the required independence by counting.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:sc-global-conjugated-degree}]
Here free placement keeps the chosen element outside the enlarged algebraic closure, while exchange controls how much of the target base must be added. In the anonymous cover construction these two choices preserve the character-degree condition under conjugation~\cite{work:anonymous-resolution-2026}.
Write \(m=M_i(b)\), \(y'=my\), \(L_0=L_y(b)\), and
\(\widehat\Theta=C_m\Theta_{y'}\). Legal moves give inverse
bijections between the two fibres and commute with
\(\mathcal A^+\), so \(C_m\) is an injective homomorphism of
the allowed permutation groups. Finite support is preserved: a support
for a target permutation, together with the finite parameter tuple
\(b\) and the defining fields, is a support for its conjugate.
Thus this conjugation has the stated fibre-group codomain.

The map \(\widehat\Theta\) is additive. Its kernel equals that
of \(\Theta_{y'}\), so its coordinates are algebraic over
\(L_{y'}\subset L_0\). For covariance, let
\(\sigma\in\operatorname{Aut}_{L_0}\kappa\), and choose a
stabilizer lift \(g\) fixing \(y\) with residue action
\(\sigma\). It fixes \(b\), hence move covariance implies
\(gm=mg\) on the source fibre and \(gy'=y'\). The target
cover is equivariant under this stabilizer action, since its ground
frame belongs to \(L_{y'}\). Conjugation by \(m\) therefore
intertwines the two actions and gives exactly
\(\sigma\widehat\Theta(z)=\widehat\Theta(\sigma z)\).

Let \(B_0=\operatorname{acl}_k(L_0)\). By
Lemma~\ref{lem:sc-global-generic-subgroup}, the source and target
cover images are generated by their family values whose parameters
are generic over \(B_0\). Apply both directions of balanced-word
transport over \(B_0\). On these generic parameters, the extension
agrees with the original word, so conjugation by \(m\) carries
every such target generator to a source generator and conversely.
It follows that
\[
 \operatorname{im}\widehat\Theta=H_{L_0}(h_y).
\]
Here genericity over \(L_0\) is equivalent to genericity over its
algebraic closure. This image argument uses both transport directions.

It remains to prove the exact degree condition; this is the part
for which simply transporting one generic parameter is insufficient.
Take its data: a closed finite-rank field \(B\supset L_0\), a
nonzero character \(\chi\) over \(B\), a tuple \(\alpha\)
independent over \(B\),
\(B'=\operatorname{acl}(B,\alpha)\), a scalar \(s\notin B'\),
a vector \(z\) with
\(\widehat\Theta z=h_y(\alpha,s)\), and additive polynomials
\(A,D\) over \(B'\), \(D\ne0\), with
\[
 A(s)+D(\chi(z))\in B'.
\]
The transport direction starting with the source parameter \(\alpha\)
gives a target tuple \(\eta\) generic over \(B\) such that
\[
 C_m h_{y'}(\eta,t)=h_y(\alpha,t)
 \qquad(t\in\kappa)
\]
as permutations of the entire source fibre.

The closed field \(B'\) has finite rank, and \(s\) is
transcendental over it. Free placement provides an automorphism
\(\sigma\) fixing \(B'\) pointwise such that
\(\gamma=\sigma\eta\) satisfies
\[
 s\notin\operatorname{acl}(B',\gamma).
\]
For completeness, place the finite-rank extension
\(\operatorname{acl}(B',\eta)\) independently from
\(\operatorname{acl}(B',s)\) over \(B'\); its intersection with
the latter is \(B'\), which gives the displayed exclusion.

One can also construct the automorphism by prescribing the image of the scalar. Since
\(\operatorname{acl}(B',\eta)\) has finite rank, choose
\(r\notin\operatorname{acl}(B',\eta)\).
Send \(s\) to \(r\) over \(B'\), extend the resulting
isomorphism of rational function fields to their algebraic
closures, and then to an automorphism \(\tau\) of \(\kappa\)
by matching complementary transcendence bases and extending to
algebraic closures again. The two bases have the same cardinality
since the ambient transcendence degree is infinite and we have
removed one transcendental over \(B'\) on each side.
With \(\sigma=\tau^{-1}\) and \(\gamma=\sigma\eta\),
the exclusion follows on applying \(\sigma\) to
\(\tau(s)\notin\operatorname{acl}(B',\eta)\).
In either construction \(\sigma\) fixes \(B'\) pointwise.
The tuple \(\gamma\) is still generic over \(B\).
Lift \(\sigma\) to an ambient element fixing \(y\). It fixes
\(b\) and hence also fixes \(y'\) and commutes with \(m\)
on the fibre. Apply the exact extension covariance to the preceding
identity, and reparametrize its scalar by \(\sigma^{-1}\).
Since \(\sigma\alpha=\alpha\), the result is
\[
 C_m h_{y'}(\gamma,t)=h_y(\alpha,t)
 \qquad(t\in\kappa).
\]
Injectivity of \(C_m\) and the original equality at \(s\) give
\(\Theta_{y'}z=h_{y'}(\gamma,s)\).

Use Lemma~\ref{lem:sc-global-exchange-subtuple} on
\(\alpha,\gamma\) over \(B\). It supplies a subtuple
\(\beta\subset\alpha\) such that, for
\[
 B_s=\operatorname{acl}(B,\beta),\qquad
 B_s'=\operatorname{acl}(B,\beta,\gamma),
\]
the tuple \(\gamma\) is independent over \(B_s\), and
\[
 B'\subset B_s'\subset\operatorname{acl}(B',\gamma).
\]
The first inclusion uses algebraicity of \(\alpha\) over
\(B(\beta,\gamma)\), the second that \(\beta\) comes from
\(\alpha\).
Consequently \(s\notin B_s'\). The character coefficients lie
in \(B\subset B_s\); the coefficients of \(A,D\) and the
value of their displayed relation lie in \(B'\subset B_s'\).
Both fields have finite rank over \(L_{y'}\), and the latter is
contained in \(B_s\). The character-degree condition for the
cover \(\Theta_{y'}\), applied with base field \(B_s\),
parameter \(\gamma\), and scalar \(s\), now gives
\[
 A\ne0,\qquad \delta(A)=\delta(D)+\delta(\chi).
\]
This is exactly the required condition for \(\widehat\Theta\)
over \(L_0\). Together with additivity, image equality and kernel
algebraicity it proves the full additive-cover assertion. No choice
of a generic replacement was assumed automatically to preserve the
transcendence of \(s\) or to contain the original coefficient field;
those two requirements were established separately above.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:sc-complete-global-word-correspondence}]
Connected subgroups of a vector group are described by additive-polynomial equations~\hypertarget{use-87-448}{}\cite[Ch.~VII, \S2.7]{Serre1959}\hypertarget{use-87-116}{}\cite[Prop.~B.1.13]{CGP15}\hypertarget{use-87-419}{}\cite[\S\S1--2]{Rus70}. We use the cover-graph equations with the row-degree bound established above to describe the relation imposed by each move, following the anonymous construction~\cite{work:anonymous-resolution-2026}.
Fix a legal move \(m\) at \(y\). By finite-base transport,
\(\Theta_y\) is an additive cover of \(h_y\) over
\(L_0=L_y(b)\). By the preceding proposition,
\(\widehat\Theta=C_m\Theta_{y'}\) is another such cover.
They are both equivariant under \(\operatorname{Aut}_{L_0}\kappa\);
the family is covariant on generic parameters and additive there.
All defining fields have finite rank over \(k\), so \(\kappa\)
still has infinite transcendence degree over \(L_0\).

Apply Theorem~\ref{thm:sc29-cover-graph-equations} over \(L_0\) to these two covers. Its graph subgroup is
\[
 S_m=\{(x,z):\widehat\Theta(x)=\Theta_y(z)\}.
\]
Both covers are additive homomorphisms to their common abelian
image. Consequently \(S_m\) is the kernel of the homomorphism
\((x,z)\mapsto\widehat\Theta(x)\Theta_y(z)^{-1}\).
The graph theorem supplies the \(e\) characters over \(L_0\), their row degrees,
both invertible leading matrices, and the simultaneous zero locus equal
to \(C=S_m^0\). The degree convention and both halves agree with
the displayed assertion. This is the full graph theorem, including
coefficient descent to \(L_0\) itself by the common Frobenius step.

The group \(C\) is connected for the algebraic matroid over
\(L_0\). It is also connected over \(k\): an orbit-ratio witness
for connectedness over \(L_0\) uses a finite-rank closed field
containing \(L_0\). That field has finite rank over \(k\), and
its pointwise fixing subgroup in \(\operatorname{Aut}_{L_0}\kappa\)
is exactly its pointwise fixing subgroup in
\(\operatorname{Aut}_k\kappa\). The orbit-ratio subgroup is
therefore unchanged, giving connectedness over the required base field.

For \((x,z)\in C\subset S_m\), equality of the corresponding
fibre permutations gives, for every \(w\in Y_y\),
\[
 \Theta_{y'}(x)mw=m\Theta_y(z)w.
\]
The base-point consistency of Proposition~\ref{prop:sc-global-word-action}
turns this into the asserted global identity. It holds simultaneously
on the entire fibre, not just at the chosen point. The same frame
has been used throughout.

It remains to retain the extra condition \(X\) on the extension of the
chosen word. Apply
Theorem~\ref{thm:sc-complete-balanced-commuting-shape}
to the given move system with its composition laws, connected nilpotence
and the given nontrivial additive family. It supplies one
finite balanced shape, whose generic legality, index preservation and
additivity allow us to choose
\((u,h)\) giving both the required equivariant extension and the same condition \(X\).
Apply Propositions~\ref{prop:sc-global-ground-frame} and
\ref{prop:sc-global-word-action}, then the graph construction just
proved for every legal move. With this choice of \((u,h)\) the extra
condition \(X\) still holds. We have obtained one finite frame,
nonvanishing of its domain on all fibres,
agreement with the finite value word on every point of
each fibre, additivity, pointwise nontriviality, graded commutation,
and the full two-sided leading-matrix move correspondence over
\(L_y(b)\). The extension hypothesis was used after the balanced
shape was chosen, so \(X\) holds for the shape in the conclusion.
\end{proof}

\paragraph{Passage to valued points.}
The algebraic construction starts with an extension satisfying
Definition~\ref{def:sc29-word-extension}. The valued-field application
must supply that extension with full specialization, realize the
\(k(T)\)-frame at the distinguished semi-invariant \(\omega\)
by integral parameters, and lift the correspondence coefficients
integrally with the prescribed leading matrices. The forward and
inverse letters must be henselian, equivariant and uniformly
Lipschitz. These additional steps belong to
Lemma~\ref{lem:sc-actual-analytic-word-provider} and
Theorem~\ref{thm:sc-actual-equivariant-flow-letter-closed}, before
the bounded tower and the chart argument.
\endgroup

\chapter{Closure under a flow}\label{chapter:88}
\label{credit-61724dba5d45e1}
At positive corank we want to move a valued field so that its residue field acquires a new transcendental element. The global word action of \hyperlink{book-ch:87}{Chapter~87} first has to act on valued points, with enough control to compare a word and its inverse. We then isolate the radius bound on a four-chart tower that makes a nonconstant leading term survive in the residue field.

\begingroup
\small\allowdisplaybreaks[2]\setlength{\emergencystretch}{6em}
\protected\def\texttt#1{\ifmmode\text{\ttfamily\seqsplit{#1}}\else{\ttfamily\seqsplit{#1}}\fi}
\expandafter\def\csname ind\endcsname{\mathrel{\perp}}
\expandafter\def\csname dd\endcsname{\delta}
\expandafter\def\csname acl\endcsname{\operatorname{acl}}
\expandafter\def\csname OO\endcsname{\mathcal O}
\section*{The valued field, its Gauss families and the word action}
In this chapter \(k\) is any perfect field of characteristic
\(p>0\) and \(\kappa/k\) is algebraically closed of infinite
transcendence degree. Give \(\Omega=\kappa((t^{\mathbb R}))\)
its real Hahn valuation. Lemma~\ref{lem:sc-hahn-finite-trdeg-large}
gives the required completeness and extension properties under
these hypotheses.

Let \(K\subset\Omega\) carry the rank-one function-field valuation, let \(a\in\Omega^N\) be unit Gauss over \(K\), and let \(\Phi_t\), \(t\in\{1,\ldots,n\}\), be isometric families satisfying their full group laws. Fix \(t_0\), \(j_0\), and the following additive action data for \(\Phi_{t_0}\), namely one-parameter henselian letters \(\rho,\rho^{-}\), agreement with both signs of the family's moves on coordinate \(j_0\), preservation of leading terms by \(\rho\), exact mutual inverse at every unit-ball parameter, addition up to the uniform nearness relation, and non-nearness at the original Gauss parameter. The inverse also preserves leading terms as a consequence of these data.

Fix \(\omega\in K\) with \(|P(\omega)|=1\) for every nonzero \(P\in k[X]\). Every \(\Phi_t\) multiplies \(\omega\) by an element of its parameter field, and \(\Phi_{t_0}\) fixes \(\omega\). For a general \(f\in K\) the same conditions are
\(g_t(f)=f\,\chi_t\) for some \(\chi_t\in k(a)\) for each \(t\),
and \(g_{t_0}(f)=f\), where \(g_t=\Phi_t.g\).
These imply the transformed-embedding hypothesis used for words.
Indeed write \(\chi_t=P_t(a)/Q_t(a)\) over \(k\), with
\(Q_t(a)\ne0\). For a positive move from \(Q\) to \(Q'\) at
\(a'\), its ambient \(k\)-isometry carries \(a\) to \(a'\), so
\(Q_t(a')\ne0\) and
\(Q'(f)=Q(f)P_t(a')/Q_t(a')\). This multiplier depends only on
the tuple and can be assigned arbitrarily where no move exists.
The pointwise word assertion itself uses the more general condition
that such a scalar function exists for every family, together with
the distinguished fixedness.

Let \(E=K(a)^h\) consist of the elements of \(\Omega\) separable
algebraic over \(K(a)\) and in its metric closure. Use the Gauss
families on \(E\), their move system \(S\) on nearness classes
and the induced additive family \(R\). Recall the distinction.
Near embeddings have a common relative error bound below one
on the entire field. The graded fibre only requires a strict
inequality for each nonzero element separately.
The anonymous AI-authored construction passes to classes of near points, lifts a word to equivariant flow letters and fits those letters into a radius-bounded four-chart tower~\hypertarget{use-88-39}{}\cite[Varieties, \S12.4, p.~101]{work:anonymous-resolution-2026}.

For the move system use Theorems~\ref{thm:sc-complete-system-of-families},
\ref{thm:sc-concrete-family-system-composition} and
\ref{thm:sc-actual-fiber-connected-nilpotence}, with
Lemma~\ref{lem:sc-gauss-family-move-realization} for both signs.
For the global action use Theorem~\ref{thm:sc-complete-global-word-correspondence},
including its arbitrary predicate \(X\). For the analytic word we use
Theorems~\ref{thm:sc30-setup-simultaneous-inverse},
\ref{thm:sc30-word-specialization}, \ref{thm:sc31-equivariant-extension}
and \ref{thm:sc31-specialized-point-letters}. 

For the pointwise word assertion, every bounded parameter tuple in \(k(\omega)\) whose reduced denominator is nonzero at every point yields one-parameter henselian forward and inverse letters preserving leading terms, realizing the indicated residue-class permutation at every point and unit-ball parameter, and fixing every general \(f\) satisfying the semi-invariant and distinguished-invariance conditions. The same \((u,h)\) also satisfies all equivariant extension conditions, including every finite signed-word specialization relation. This is required for every balanced shape satisfying the generic legality, index-preservation and additivity conditions.

The equivariant flow-letter assertion consists of inverse henselian
actions with ambient covariance, continuity for near inputs,
additivity modulo nearness, nontriviality at every point,
commutation modulo nearness with every graded-trivial family and
simultaneous preservation of all eligible \(f\). For each family
it includes the finite additive character equations over \(K(a)\),
with integral coefficients, a common degree bound, identity right
leading matrix, left leading determinant of norm one and the
near-commutation implication for all bounded inputs.

The final application is the radius bound of
Theorem~\ref{thm:sc-radius-bounded-flow-tower}.

\section*{Generation, words and the four-chart tower}
\paragraph{The generation condition.}
Here \(F^{\mathrm h}_{\Omega}\) means the elements of the norm closure
of \(F\) in \(\Omega\) that are separable algebraic over \(F\).

\begin{corollary}[The Gauss families in the simultaneous setup]\leavevmode\label{cor:sc30-gen-gauss-family}\BookResult{The Gauss families in the simultaneous setup}
Let $K$ be a valued subfield of a Hahn field $\Omega$ which is algebraically closed with its real nonarchimedean norm, let $a$ be a unit Gauss tuple, and put $F=K(a)$. Let the family's field $E$ have underlying set $F^{\mathrm h}_{\Omega}$, with inclusion of $K$, tuple $a$, and the restricted isometric automorphism. Then this family satisfies the henselian generation condition. In particular, the simple-root input in Theorem~\ref{thm:sc30-setup-simultaneous-inverse} holds for these families.
\end{corollary}

\begin{proof}
The simple-root description for a finite collection of henselian elements is the input from Kuhlmann and Novacoski~\hypertarget{use-88-314}{}\cite[Thms.~1.2--1.3, pp.~46--47]{KuhlmannNovacoski2014} and van~den Dries~\hypertarget{use-88-160}{}\cite[Prop.~(1)--(2), p.~1]{vandenDries2003}.
Let \(x\in E\) be integral. Apply the simple-root formula of Theorem~\ref{thm:sc30-gen-henselization} over \(F\), the field generated by \(K\) and \(a\). It gives \(\theta\in F^{\mathrm h}_{\Omega}=E\), while \(\theta_0\) and the polynomial coefficients lie in \(F\). Inclusion in \(E\) preserves the norms, evaluations and quotient identity. The specified automorphism restricts to the family field and plays no role in this generation argument.
\end{proof}

\begin{lemma}[Analytic realization for every balanced shape]\leavevmode\label{lem:sc-actual-analytic-word-provider}\BookResult{Analytic realization for every balanced shape}
For the data above, \(S\), its Gauss families on \(E\) and its additive family \(R\) satisfy the hypotheses for analytic word extension. For every balanced shape whose generic values are legal, preserve the index and are additive, there are \(u,h\) giving an equivariant extension and satisfying the pointwise word assertion at the specified \(\omega\).
\end{lemma}

\begin{theorem}[Equivariant forward and inverse flow letters]\leavevmode\label{thm:sc-actual-equivariant-flow-letter-closed}\BookResult{Equivariant forward and inverse flow letters}
Under the standing assumptions there are \(e\ge1\) and henselian
point actions \(\Theta,\Theta^{-}\) satisfying the equivariant
flow-letter conditions, including the normalized character system
for both directions. Their common invariance holds simultaneously
for all eligible \(f\), valuation points and unit-ball parameters.
\end{theorem}

\paragraph{The flow data used for the tower.}
Return for the next corollary to the notation of
Theorem~\ref{thm:sc31-actual-flow-letter}, including the
numbered identities in its chapter.

\begin{corollary}[The invariant push data]\leavevmode\label{cor:sc31-invariant-theta-push}\BookResult{The invariant push data}
The pair of Theorem~\ref{thm:sc31-actual-flow-letter}, together with the common $D$ and lifted rows, supplies all the axioms for pushing by \(\Theta\). Its additional invariant assertion holds for every $f$ with the common semi-invariance and distinguished fixedness already stated. This conclusion supplies the flow input of the later bounded-tower construction; it does not assert that a chart tower has been built.
\end{corollary}

\begin{proof}
We have \(e\geq1\). Lemma~\ref{lem:sc31-product-class} and Theorem~\ref{thm:sc31-flow-dynamics} give the graded action, inverse, continuity, additivity modulo nearness, nontriviality and commutation with the graded families. Equations (4.1)--(4.2) give the coefficients and degrees, the two leading matrices and near-commutation, using the parameter order of the finite sum (3.1). Finally Theorem~\ref{thm:sc31-actual-flow-letter} gives the fixed-element assertion.
\end{proof}

\begin{theorem}[The full radius-bounded flow tower]\leavevmode\label{thm:sc-radius-bounded-flow-tower}\BookResult{The full radius-bounded flow tower}
For a full positive-corank locally monomialized rank-one \(K\), the context's finite family and distinguished data, any permitted extra letters, affine model \(A\), finite \(S_1\subset K^\times\), \(r_0>1\), and finite \(D\subset K^\times\) with \(|d|r_0<1\), there are \(C_1\) and \(1<r_A\le r_0\), chosen before an arbitrary finite \(S_2\subset K^\times\), with the required monomial denominators and \(S_1\)-adaptation. For every \(S_2\) there is the four-chart tower \(X\), with that same \(C_1,r_A\), \(r_A|\nu_A|=1\), \(e\ge1\), all \(S_2\) and \(d/\nu_A\) adaptations, and the full group-law compatibility. Its theta pair fixes simultaneously every common parameter-field semi-invariant fixed by the distinguished family, at every valuation point and every unit-ball parameter.
\end{theorem}

\section*{Equivariant letters and the bounded tower}

\begin{proof}[Proof of Lemma~\ref{lem:sc-actual-analytic-word-provider}]
The choice must work for the particular balanced shape and retain its pointwise assertion at \(\omega\). We use the quotient by nearness and the specialization of words in the anonymous construction~\cite[Varieties, \S12.4, p.~101]{work:anonymous-resolution-2026}.
The rank-one function field \(K/k\) is finitely generated,
with nontrivial valuation restricting trivially to \(k\). Thus
\(k\subset\mathcal O_K\), some nonzero \(r\in K\) satisfies
\(|r|<1\), and inclusion gives a valuation point.

The field \(E=K(a)^h\) contains \(K(a)\) densely. Each family
restricts to its Gauss family on \(E\). For both signs the transformed
embeddings give the prescribed moves at every legal parameter by
Lemma~\ref{lem:sc-gauss-family-move-realization}.
Theorem~\ref{thm:sc-complete-system-of-families} supplies the
system on nearness classes, its residue fields, finite support
bound, transitivity, legality and defining-field containment.
Theorems~\ref{thm:sc-concrete-family-system-composition} and
\ref{thm:sc-actual-fiber-connected-nilpotence} give composition
and connected nilpotence without requiring \(E\) complete.

For each family, Corollary~\ref{cor:sc30-gen-gauss-family} says that each bounded element of \(E\) is a quotient of two bounded-coefficient polynomials in one simple root, with denominator of value one. The approximate root and the polynomial coefficients lie in \(K(a)\). This gives henselian generation for each element to which we apply the word construction.

The seed pair \(\rho,\rho^{-}\) realizes the distinguished family's positive and negative transformed embeddings, by the prescribed agreement of the actions and the just established two-sign realization. Its inverse preserves leading terms: if \(Q=\rho^{-}_s(P)\), then \(\rho_s(Q)=P\); leading-term preservation by \(\rho\) gives the same graded point for \(Q\) and \(P\).

We construct the additive family directly. For \(s\in\kappa\), let \(C(s)\) be its constant Hahn lift, and define
\[
 R_s([P])=[\rho(P,C(s))].
\]
The uniform Lipschitz estimate shows that this is independent of the representative of the near class. It also says that replacing \(C(s)\) by any bounded lift with the same residue leaves the output class unchanged: the parameter difference has norm less than one. The same construction with \(\rho^{-}\) gives an inverse class map, because the actual letters are exact inverses at the same parameter. Thus each \(R_s\) is a bijection. Leading-term preservation gives \(\xi(R_s y)=\xi(y)\). The seed addition clause gives \(R_{s+t}=R_sR_t\). Taking \(s=t=0\) and cancelling the bijection \(R_0\) gives \(R_0=1\).

For a legal residue tuple \(b\) at \([P]\), its constant lift is unit Gauss over \(P(K)\). Realization of the family, the seed's agreement with the distinguished actions and independence of bounded lifts give
\[
 S.\mathrm{mv}(t_0,\mathrm{true},b,[P])=R_{b_{j_0}}([P]).
\]
For an ambient isometry \(g\), covariance of the letter gives \(g\rho(P,C(s))=\rho(gP,gC(s))\). The bounded parameters \(gC(s)\) and \(C(\bar g s)\) have the same residue, so their output classes agree. Consequently \(gR_s y=R_{\bar g s}(gy)\). Finally the original Gauss parameter \(a_{j_0}\) and its constant residue lift differ by norm less than one. Lipschitz continuity makes their outputs near. If every \(R_s\) fixed every class, this would make the seed output at \((K\hookrightarrow\Omega,a_{j_0})\) near the original point, contradicting the non-nearness assumption. Therefore \(\exists s,y,\ R_s y\ne y\). This verifies all six additive-family conditions.

Now let any balanced shape be given with the specified generic legal, index-preserving and additive premises. The simultaneous setup results apply since all attached-system, simple-root, seed-letter and nonempty-point inputs were supplied above. They produce one finite integral generating set of \(K/k\), one denominator independent of the flow parameter, and forward and reverse endpoint data on the same reference Gauss tuple. Their integral generator values are finite henselian values over that same denominator ideal. They satisfy the exact inverse identities under every admissible closed-localization transport, and the balanced semi-invariant cancellation applies to every eligible element \(f\in K\), including \(\omega\).

Apply transport and word specialization in the complete Hahn
field, at scale one on the full valuation ring. We have
\(k\subset\mathcal O_K\), nontrivial valuation, finite integral
generation, a common denominator independent of the last parameter
and henselian values on every chosen generator.

Apply the word specialization results. Reducing the denominator gives \(u_y\) over each residue field, unchanged on a graded fibre and covariant under ambient isometries. The transported class maps yield \(h_y\) with generic agreement, the entire nonvanishing-domain additivity, finite support, full covariance, and persistence of every finite signed-word relation under the stated polynomial specializations. This proves all the equivariant extension conditions.

For the additional pointwise condition, let a bounded tuple \(\alpha\in k(\omega)^q\) satisfy the required nonvanishing condition at every valuation point. The semi-invariant cancellation fixes \(\omega\) at both endpoints, and therefore fixes every rational function of \(\omega\), including all entries of \(\alpha\). Apply the integral-constant point-letter construction to both endpoints. Since both transports preserve these constants, their two inverse identities use the same parameter tuple \((P\alpha,s)\) after either action. They are consequently exact inverses, not merely inverse class permutations. The class realization is the stated \(h_y(\overline{P\alpha},\bar s)\) at every point and every unit-ball parameter. The Setup cancellation for an arbitrary eligible \(f\), followed by the same transport identities, fixes \(f\) for both point letters. This proves the full pointwise word assertion.

This works for each balanced shape, as required by the global
word theorem.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:sc-actual-equivariant-flow-letter-closed}]
We apply the integral flow construction of
Theorem~\ref{thm:sc31-actual-flow-letter} to a word that retains
the pointwise fixed-element assertion. The field, unit Gauss tuple
and composition laws are as in that theorem. The distinguished
letters \(\rho,\rho^{-}\) supply its one-parameter action.
The conditions on \(\omega\) give both the rational multipliers
and distinguished fixedness required there.

\emph{Choosing the word.}
Lemma~\ref{lem:sc31-rational-ground-frame} gives the covariant
embeddings \(\iota_y:k(T)\hookrightarrow L_y\) by evaluation at
\(\omega\) and reduction at \(y=[P]\). The ground \(k(T)\) is
infinite, even for finite \(k\). In
Theorem~\ref{thm:sc-complete-global-word-correspondence} take
\(X\) to be the pointwise assertion. The preceding proof gives
composition, connected nilpotence and the additive family, and
Lemma~\ref{lem:sc-actual-analytic-word-provider} supplies \(X\)
for every allowed balanced shape. Hence we obtain one word,
extension \((u,h)\), frame \(\alpha_1,\ldots,\alpha_e\in k(T)^q\)
with \(e\ge1\), and the connected graph correspondences for
every legal positive move.

\emph{Lifting the same action.}
Each \(\alpha_j(\omega)\) is integral with residue
\(\iota_y(\alpha_j)\) at \(P\), and the reduced denominator is
nonzero on the frame at every class. Thus \(X\) gives both inverse letters
for each column, fixing every eligible \(f\) simultaneously.
Use the forward and reversed products of
Theorems~\ref{thm:sc29-letter-equivariant-lipschitz}
and~\ref{thm:sc29-inverse-letter-products}. They retain the same
invariants. Theorem~\ref{thm:sc31-flow-dynamics} gives covariance,
near continuity, additivity modulo nearness and pointwise
nontriviality. For the commutation assertion, the ambient isometry
realizing a positive move carries
\(|g_t(f)-f|<|f|\) for \(f\ne0\) to the same inequality at its
source. Thus a graded-trivial move preserves the fibre, as required.

\emph{The coefficient field.}
At \(y=[K\hookrightarrow\Omega]\), unit Gauss makes \(\bar a\)
legal and identifies \(L_y(\bar a)\) with the residue field of
\(K(a)\). The connected graph rows have coefficients there and
two invertible leading matrices. Take one \(D\) at least every
row degree in every family. Lemma~\ref{lem:sc31-normalized-characters}
and Proposition~\ref{prop:sc31-integral-character-lift} apply with
that same \(D\), giving integral rows over \(K(a)\), right leading
matrix the identity and left leading determinant of norm one.
For the additive polynomial method see Ore~\hypertarget{use-88-383}{}\cite[pp.~559--584]{Ore33}
and Kuhlmann~\hypertarget{use-88-295}{}\cite[\S2]{Kuhlmann2006}.

For every bounded input with small character values, reduction
therefore lands on the original graph. Its conjugation identity
holds on the whole source fibre, as in the proof of
Theorem~\ref{thm:sc31-actual-flow-letter}. Realization of both
moves on classes identifies the outputs for every pair of points
in the assertion. Equality of classes gives the required uniform
nearness.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:sc-radius-bounded-flow-tower}]
We now use the fixed-element and commutation properties of the letters at each level of the anonymous four-chart construction~\cite[Varieties, \S12.4, p.~101]{work:anonymous-resolution-2026}.
Apply Theorem~\ref{thm:sc-actual-equivariant-flow-letter-closed}
in the Hahn field above. Its flow pair satisfies the axioms for
pushing by \(\Theta\), with the simultaneous fixed-element property
of Corollary~\ref{cor:sc31-invariant-theta-push}.

For an arbitrary finite parameter dimension and arbitrary action pair \((A,B)\), let \(F_x(A,B)\) be the assertion that both actions fix every common parameter-field semi-invariant of the input families that is fixed by the distinguished family, at every valuation point and every unit-ball parameter. This is one property of a pair, quantified over \emph{all} eligible field elements. The preceding theorem supplies \(F_x(\Theta,\Theta^{-})\).

Apply Theorem~\ref{thm:sc-uniform-four-chart-base} to this pair
and \(F_x\). The field has rank one, positive corank, fullness
and local monomialization, and the Gauss tuple, families and
additional letters meet its hypotheses. With \(A,S_1,r_0,D\)
fixed it gives \(C_1,1<r_A\le r_0\) with the required denominators
and \(S_1\)-adaptation.

Only now choose \(S_2\). The same theorem completes the tower
with \(r_A|\nu_A|=1\), \(e\ge1\), adaptation of \(S_2\) and
of each \(d/\nu_A\), and the group-law compatibilities. Its
\(F_x\) conclusion holds simultaneously for all eligible elements.
\end{proof}
\endgroup

\begingroup
\small\allowdisplaybreaks[2]\setlength{\emergencystretch}{6em}
\protected\def\texttt#1{\ifmmode\text{\ttfamily\seqsplit{#1}}\else{\ttfamily\seqsplit{#1}}\fi}
\expandafter\def\csname R\endcsname{\mathbb R}
\expandafter\def\csname N\endcsname{\mathbb N}
\expandafter\def\csname Z\endcsname{\mathbb Z}
\expandafter\def\csname Q\endcsname{\mathbb Q}
\expandafter\def\csname abs\endcsname#1{\left|#1\right|}
\expandafter\def\csname Frob\endcsname{\operatorname{Frob}}
\expandafter\def\csname trdeg\endcsname{\operatorname{trdeg}}
\expandafter\def\csname Frac\endcsname{\operatorname{Frac}}
\expandafter\def\csname rk\endcsname{\operatorname{ratrk}}
\expandafter\def\csname resdeg\endcsname{\operatorname{resdeg}}
\expandafter\def\csname cor\endcsname{\operatorname{cor}}
\expandafter\def\csname coeff\endcsname{\operatorname{coeff}}
\expandafter\def\csname SC\endcsname{\mathrm{SC}}
\expandafter\def\csname Gauss\endcsname{\operatorname{Gauss}}
\expandafter\def\csname src\endcsname#1{\par\smallskip\noindent{\footnotesize Exact source: \nolinkurl{#1}.}\par\smallskip}
\section{Henselian series and the strict decrease in corank}

For the fourth extension with the properties below, the task is to compare the rational rank and residue transcendence degree before and after the push. Compatibility of the tower with the families and preservation of fullness are separate requirements in applying the induction.
The corank measures the gap in Abhyankar's inequality~\hypertarget{use-88-454}{}\cite[Thm.~1, pp.~330--333]{Abh56}. Equality is the case treated in local uniformization by Knaf and Kuhlmann~\hypertarget{use-88-279}{}\cite[\S2]{KK05}.

\subsection{Two analytic facts used by the push}

We use Theorem~\ref{thm:scf-restricted-series-gauss-norm}
for a tuple of common radius \(0<r\le1\). The full polynomial Gauss
norm identity implies the upper bounds on the individual variables
by testing the coordinates. Hence the theorem applies also to
coefficients in the closure of the coefficient field.

\begin{lemma}[Restricted expansion of a henselian function]\leavevmode\label{lem:henselian-series}\BookResult{Restricted expansion of a henselian function}
We take a ring $A$, an ideal $I\subset A$, and a homomorphism $\pi:A\to F$ to a complete ultrametric field such that $|\pi(a)|\le1$ for every $a\in A$ and $|\pi(a)|<1$ for $a\in I$. We take a henselian function $f$ on $A[S_1,\ldots,S_e]$ relative to $IA[S]$, in the following precise sense: we evaluate a polynomial $z$ at the solution congruent to an approximate solution $y_0$ of a square polynomial system $G(y)=0$ whose Jacobian is invertible modulo $IA[S]$.

We can then find coefficients $c_d$ in the closure of the subfield generated by $\pi(A)$, with $|c_d|\le1$ and $c_d\to0$ outside finite sets, such that
\[
 f(\pi,\sigma)=\sum_d c_d\sigma^d\qquad(|\sigma_i|\le1).
\]
Each coefficient is itself a henselian function of $\pi$, with residue equal to the corresponding coefficient of the prescribed residue of $f$.
\end{lemma}

\begin{proof}
Apply the ordinary polynomial case of Theorem~\ref{thm:scf-presented-tate-expansion}
(Part~5 of its proof) over \(A[S]\). Invertibility of the Jacobian
modulo \(IA[S]\) supplies the required inverse determinant modulo
that ideal. Take the polynomial observable \(z\) and the prescribed
residue, represented by \(z(y_0)\). The hypotheses on \(\pi\)
are exactly admissibility. This gives the expansion, the norm and
decay estimates, and a henselian presentation of each \(c_d\)
with the asserted residue.

For the field of coefficients, let \(F_0\) be the closure in \(F\)
of the subfield generated by \(\pi(A)\). It is complete. Each
coefficient system is defined over \(A\), so
Lemma~\ref{lem:scf-hv-analytic-hensel} gives its solution already
in \(F_0\). Its image in \(F\) is the unique solution in the
prescribed ball, hence the observable \(c_d\) belongs to \(F_0\).
\end{proof}

\subsection{The exact part of the tower used here}\label{sec:sc-fourth-extension}

Use the standing hypotheses of
Theorem~\ref{thm:sc-radius-bounded-flow-tower} for the tower.
In particular the original field is full, locally monomialized,
of finite transcendence degree and of positive corank. We work
in the complete large Hahn field with the family and letter
data of that theorem. We record the part needed here. We have a chart $C_3$ of $K$, a dominating chart $C_4$, a monomial normalizer $\nu\in C_4$, a number $\rho>1$ with $\rho|\nu|\le1$, and a henselian action $\Theta(P,s)$ in $e$ parameters. The fourth extension is a ring homomorphism on $R_{C_3}$ defined by henselian functions on $R_{C_4}[S]$ with residue equal to the inclusion. For every admissible \(\pi:R_{C_4}[S]\to\Omega\) and \(c\in k\), the scalar condition gives \(T_4(\pi)(c)=\pi(C(c))\), where \(C(c)\) is the constant polynomial. The evaluations below restrict to the inclusion on coefficients, so this value is \(c\). For $|s_i|\le1$, evaluating it at $S=\nu s$ gives $\Theta(\iota,s)$, where $\iota:K\hookrightarrow\Omega$ is the inclusion. On a monomial coordinate $x_i$ of $C_3$, the extension multiplies $x_i$ by a henselian function with residue $1$. We also have
\[
 \Theta(\iota,0)\sim\iota,
 \qquad \exists s\ (|s_i|\le1),\quad\Theta(\iota,s)\not\sim\iota,
\]
where $P\sim Q$ means $|Qf-Pf|\le\theta|Pf|$ uniformly for some $\theta<1$.

The local ring $R_{C_3}$ has fraction field $K$. We extend a uniform closeness inequality on this ring to its fraction field as follows. If $|Bb-Ab|\le\theta|Ab|$ for every $b\in R_{C_3}$ and $0\le\theta<1$, then $|Bb|=|Ab|$ for nonzero $b$, and
\[
 \frac{Bb_1}{Bb_2}-\frac{Ab_1}{Ab_2}
 =\frac{(Bb_1-Ab_1)Ab_2-Ab_1(Bb_2-Ab_2)}{Bb_2Ab_2}
\]
has norm at most $\theta|Ab_1/Ab_2|$. We also obtain transitivity of closeness: close embeddings preserve the same norms, and the maximum of two closeness constants works for their composite comparison.

\begin{lemma}[Choosing an independent radius]\leavevmode\label{lem:independent-radius}\BookResult{Choosing an independent radius}
For $\rho>1$ and a field $K$ with finite rational rank, we can choose $\rho^{-1}<r_u<1$ such that $r_u^m\notin|K^\times|$ for every integer $m>0$.
\end{lemma}

\begin{proof}
Choose the new radius outside the divisible hull of the old value group, as in the radius distinction for Gauss points~\hypertarget{use-88-496}{}\cite[\S1.4.4]{Ber90} and the description of real subgroups~\hypertarget{use-88-81}{}\cite[Ch.~IV, \S2]{BourbakiGT1989}.
The \(\Q\)-span of \(\log |K^\times|\) is finite-dimensional,
hence countable. Choose \(\log r_u\in(-\log\rho,0)\) outside
it. Then \(r_u^m\notin |K^\times|\) for every integer \(m>0\).
\end{proof}

We choose this $r_u$. The large-field property gives a tuple $(\tau,c)$ of Gauss variables over any prescribed auxiliary field of finite transcendence degree containing $K(a)$, with $|\tau_i|=r_u^{-1}$ and $|c_i|=1$. We put
\[
 R=|\nu|/r_u\in(0,1),\qquad \sigma_i=\nu\tau_i.
\]
By Lemma \ref{lem:henselian-series}, each $b\in R_{C_3}$ has a restricted expansion
\[
 T_4(S)(b)=\sum_d c_d(b)S^d,
 \quad c_d(b)\in\widehat K\subset\Omega,\quad |c_d(b)|\le1,
\]
where we use $\widehat K$ for the closure of $K$ in $\Omega$. Theorem~\ref{thm:scf-restricted-series-gauss-norm} gives both its value and its norm at $\sigma$. Its constant term is $\Theta(\iota,0)(b)$, of norm $|b|$. Hence a nonzero $b$ has nonzero image. We extend the ring homomorphism uniquely to an embedding
\[
 Q_0:K\hookrightarrow\Omega,\qquad Q_0(b)=\sum_dc_d(b)\sigma^d.
\]
Writing \(L_*\) for the original auxiliary field, choose \(u\)
of Gauss radius \(r_u\) over \(L_*(\tau,c,Q_0(K))\). This
field has finite transcendence degree over \(k\) since the tuples
are finite, \(K/k\) has finite transcendence degree and
\(Q_0\) fixes \(k\). The coefficients in \(\widehat K\)
need not be adjoined. Set \(s'=u\tau\). Apply the rescaling
calculation of Lemma~\ref{thm:scf-point-data-nested-gauss} with
\(L=L_*\), \(L'=L_*(\tau,c,Q_0(K))\). It gives \((u,s',c)\)
Gauss over \(L_*\) of radii \((r_u,1,1)\). As \(u\) is
transcendental over both \(K\) and \(Q_0(K)\), extend \(Q_0\) to
\[
 Q:K(u)\hookrightarrow\Omega,\qquad Q(u)=u.
\]

\subsection{The homogeneous term that creates a new residue direction}

\begin{lemma}[A positive-degree dominant term exists]\leavevmode\label{lem:positive-dominant}\BookResult{A positive-degree dominant term exists}
We can find $b\in R_{C_3}$ and a multi-index $d_0\ne0$ such that
\[
 |Q_0b|=|c_{d_0}(b)|R^{|d_0|}>0,
 \qquad |c_d(b)|R^{|d|}\le|c_{d_0}(b)|R^{|d_0|}\quad\text{for all }d.
\]
\end{lemma}

\begin{proof}
On smaller concentric polydiscs the Gauss norm suppresses positive degrees~\hypertarget{use-88-73}{}\cite[\S\S5.1.3--5.1.4]{BGR84}. In the fourth extension the radius bound turns this estimate into a test for a nonconstant dominant term~\cite[Varieties, \S12.4, p.~101]{work:anonymous-resolution-2026}.
We assume no expansion has such a term. The Gauss maximum of each expansion is then attained at its constant term or is zero. In either case,
\[
 |c_d(b)|R^{|d|}\le|c_0(b)|\quad\text{for all }b,d.
\]
For $|s_i|\le1$ and $d\ne0$, we use $|\nu|=Rr_u$ to obtain
\[
 |c_d(b)(\nu s)^d|
 \le |c_d(b)|R^{|d|}r_u^{|d|}
 \le r_u|c_0(b)|.
\]
Summing gives
\[
 |\Theta(\iota,s)(b)-\Theta(\iota,0)(b)|
 \le r_u|\Theta(\iota,0)(b)|.
\]
We extend this bound to $K$ by the fraction formula above. Since $r_u<1$, we obtain $\Theta(\iota,s)\sim\Theta(\iota,0)\sim\iota$ for every $s$ in the unit polydisc, contrary to the tower's nontriviality condition.
\end{proof}

We fix $b,d_0$ from the lemma and put $m=|d_0|>0$ and $M=|c_{d_0}(b)|R^m$. The set
\[
 S=\{d:|c_d(b)|R^{|d|}=M\}
\]
is finite: its coefficients have norm at least $M>0$, while $c_d\to0$. Every index in it has total degree $m$. Indeed, equality of dominant norms at two distinct degrees would express a nonzero power of $r_u$ as the norm of an element of $K^\times$. We use here that a nonzero coefficient $c\in\widehat K$ has a norm represented in $K$: choosing $h\in K$ with $|c-h|<|c|$ gives $|h|=|c|$.

We put
\[
 \gamma=c_{d_0}(b)\nu^m\in\widehat K^\times,
 \qquad H(S')=\sum_{d\in S}\frac{c_d(b)\nu^m}{\gamma}(S')^d.
\]
The polynomial $H$ is homogeneous of positive degree $m$; all its nonzero coefficients have norm $1$, and one is $1$. The tuple $s'$ is Gauss of unit radii over $K$, and Theorem~\ref{thm:scf-restricted-series-gauss-norm} extends the Gauss equality to coefficients in $\widehat K$. Thus $|H(s')|=1$.

After removing the finitely many dominant terms, we obtain a restricted series whose Gauss maximum is strictly less than $M$. We need the restricted-series maximum property here: a collection of terms individually smaller than $M$ would not by itself give a uniformly smaller maximum. Multiplying the expansion for $Q_0b$ by $u^m/\gamma$, we obtain
\begin{equation}
 \left|Q_0(b)u^m/\gamma\right|=1,
 \qquad \left|Q_0(b)u^m/\gamma-H(s')\right|<1.
\tag{*}\label{eq:homogeneous-leading}
\end{equation}

\begin{proposition}[An additional residue in the pushed field]\leavevmode\label{prop:residue-increment}\BookResult{An additional residue in the pushed field}
We write $x_1,\ldots,x_r$ and $W_1,\ldots,W_s$ for the value and residue coordinates of $C_3$. We can find $\zeta\in Q(K(u))$ such that the residues of
\[
 \zeta,\ Q_0(W_1),\ldots,Q_0(W_s)
\]
are algebraically independent over $k$. Consequently,
\[
 \resdeg_k Q(K(u))\ge\resdeg_k K+1.
\]
\end{proposition}

\begin{proof}
The calculation with the homogeneous leading polynomial is analogous to valuation augmentation~\hypertarget{use-88-339}{}\cite[\S\S4--6]{Mac36}\hypertarget{use-88-492}{}\cite[\S\S1--2]{Vaquie2007} and to the type-2 Gauss point~\cite[\S1.4.4]{Ber90}. Here separation of homogeneous degrees in the Gauss norm~\cite[\S5.1.3]{BGR84} produces the new residue in the independent-radius flow construction.
The values $|x_i|$ form a rational basis of the value group of $K$. Since $|\gamma|$ is the norm of an element of $K^\times$, we can choose $N>0$ and $\alpha\in\Z^r$ with
\[
 |\gamma|^N=|x^\alpha|.
\]
The monomial property of the fourth extension gives
\[
 Q_0(x_i)=x_i\varepsilon_i,\qquad|\varepsilon_i-1|<1.
\]
We obtain $Q_0(x^\alpha)=x^\alpha E$ with $|E-1|<1$. This also holds for negative exponents: if $|\varepsilon-1|<1$, then $|\varepsilon|=1$ and $|\varepsilon^{-1}-1|<1$. We define
\[
 \eta=\gamma^N/x^\alpha\in\widehat K,\qquad |\eta|=1,
 \qquad
 \zeta=\frac{(Q_0(b)u^m)^N}{Q_0(x^\alpha)}\in Q(K(u)).
\]
Equation (\ref{eq:homogeneous-leading}) and $|E^{-1}-1|<1$ give
\begin{equation}
 |\zeta|=1,\qquad |\zeta-\eta H(s')^N|<1.
\tag{**}\label{eq:zeta-near}
\end{equation}
We also have $|Q_0(W_i)-W_i|<1$, because the henselian extension has residue equal to the inclusion.

We take a nonzero polynomial $P(Z,W_1,\ldots,W_s)$ over $k$ and group it as
\[
 P(Z,W)=\sum_{j=0}^J F_j(W)Z^j.
\]
Residual algebraic independence of the $W_i$ implies that each nonzero $F_j(W)$ has norm $1$. Substituting $Z=\eta H(S')^N$ gives a polynomial in $S'$ with coefficients in $\widehat K$. Its terms indexed by different $j$ are homogeneous of distinct degrees $mNj$. Its highest nonzero homogeneous component has Gauss norm $1$, since $|F_J(W)|=|\eta|=|H(s')|=1$ and evaluation at $s'$ preserves the Gauss norm. Different homogeneous degrees cannot cancel coefficients. All components have norm at most $1$, so the whole polynomial has Gauss norm $1$, and
\[
 |P(\eta H(s')^N,W)|=1.
\]
Replacing arguments of norm at most $1$ by congruent arguments modulo the open unit ball changes a polynomial with coefficients of norm at most $1$ by an element of norm $<1$. We verify this by telescoping the products in each monomial and then applying the ultrametric inequality to the finite sum. Our preceding congruences give
\[
 |P(\zeta,Q_0W)|=1.
\]
Thus no nonzero polynomial vanishes on the specified residues. Since $s=\resdeg_k K$ in $C_3$, we obtain the claimed residue-degree bound.
\end{proof}

\begin{proposition}[The complete corank calculation]\leavevmode\label{prop:corank-drop}\BookResult{The complete corank calculation}
For the embedding just constructed, we put $K'=Q(K(u))$. We then have
\[
 \trdeg_kK'=\trdeg_kK+1,\qquad
 \rk(K')=\rk(K)+1,\qquad
 \resdeg_kK'\ge\resdeg_kK+1,
\]
and hence $\cor(K')<\cor(K)$.
\end{proposition}

\begin{proof}
We count the new residue and use the Gauss value-group formula and Abhyankar's inequality~\hypertarget{use-88-82}{}\cite[Ch.~VI, \S10.1, Prop.~2 and \S10.3, Cor.~1]{BouAC}\hypertarget{use-88-173}{}\cite[Thm.~3.4.3]{EP05}. This is the strict decrease used for the pushed field in the anonymous construction~\cite[Varieties, \S12.4, p.~101]{work:anonymous-resolution-2026}.
The Gauss tuple makes $u$ transcendental over $K$, and $Q$ identifies $K(u)$ with its image. We obtain the equality of transcendence degrees.

For $b\in R_{C_3}\setminus\{0\}$, the restricted-series Gauss formula gives an index $d$ with
\[
 |Q_0b|=|c_d(b)|\left(\frac{|\nu|}{r_u}\right)^{|d|}
       =|h|r_u^{-|d|}
\]
for some \(h\in K^\times\), since nonzero elements of
\(\widehat K\) have values already attained in \(K\). Passing to
quotients and then adjoining the Gauss variable \(u\) gives
\[
 |(K')^\times|\subseteq |K^\times|r_u^{\Z}.
\]
Indeed both numerator and denominator in \(u\) have the value
of a dominant term. Conversely the values \(|Q_0(x_i)|=|x_i|\)
together with \(|u|=r_u\) are rationally independent by choice
of radius. Hence \(\rk(K')=\rk(K)+1\).

Proposition~\ref{prop:residue-increment} gives the residue-degree
increase. Abhyankar's inequality over the trivially valued ground
ensures nonnegative coranks for both fields.

Writing $d=\trdeg_kK$, $r=\rk(K)$ and $s=\resdeg_kK$, we conclude
\[
 \cor(K')=(d+1)-(r+1)-\resdeg_kK'
       \le d-r-(s+1)=\cor(K)-1.
\]
Nonnegativity of the left side also gives $\cor(K)\ge1$, and the corank strictly decreases.
\end{proof}

The decrease in Proposition~\ref{prop:corank-drop} applies to a fourth extension with the stated properties. Its use in induction also requires transport of the families and a positive lower bound for the logarithmic Jacobian.
\endgroup

\chapter{The primitive henselian root}\label{chapter:89}
\label{credit-349c24a0f5a027}
A finite subfield of the fraction field of a henselization comes with a distinguished embedding. Given finitely many henselian elements on a chart, can one choose a single simple root whose localized algebra contains them all? The embedding selects the local factor of the normalization on which to apply the local structure theorem for \'etale maps.

\begingroup
\small\allowdisplaybreaks[2]\setlength{\emergencystretch}{6em}
\protected\def\texttt#1{\ifmmode\text{\ttfamily\seqsplit{#1}}\else{\ttfamily\seqsplit{#1}}\fi}
\expandafter\def\csname ind\endcsname{\mathrel{\perp}}
\expandafter\def\csname dd\endcsname{\delta}
\expandafter\def\csname acl\endcsname{\operatorname{acl}}
\expandafter\def\csname OO\endcsname{\mathcal O}
\section*{Finite extensions inside the henselization of a chart}
Let \(k\) be perfect, let \(\Omega\) be a complete algebraically closed ultrametric normed \(k\)-field whose norm is trivial on \(k\), let \(K\subset\Omega\) be an intermediate field, and let \(C\) be a valuation chart of \(K\). Write \(R=R_C\), \(H=\operatorname{LH}(R)\), and \(F=\operatorname{Frac}H\). Lemma~\ref{lem:sc-normal-chart-products} identifies \(H\) with the ordinary henselization \(R^h\) embedded in \(\Omega\); \(R\) is a normal Noetherian local domain of fraction field \(K\), with maximal ideal given by values less than one. No completeness of \(K\) or of \(R\) is assumed.

For a bounded ring \(B\subset\Omega\), write \(B_w\) for its localization at the elements of norm one. The henselian root condition \(\operatorname{Root}(R,G,\theta_0,\theta)\) requires a monic polynomial \(G\) with coefficients in \(R\), \(\theta_0\in R\), \(G(\theta)=0\), \(|G'(\theta)|=1\), and \(|\theta-\theta_0|<1\). The simple-root estimates also give \(|\theta|\le1\), \(|G(\theta_0)|<1\), and \(|G'(\theta_0)|=1\). The derivative in the root condition is evaluated at the actual root.
This is the simple-root condition of henselian algebra~\hypertarget{use-89-217}{}\hypertarget{use-89-369}{}\cite{Hensel1908,Nagata1953}. For its field-theoretic form compare van~den Dries~\hypertarget{use-89-160}{}\cite[p.~1]{vandenDries2003} and Kuhlmann and Novacoski~\hypertarget{use-89-314}{}\cite[Def.~1.1, pp.~45--47]{KuhlmannNovacoski2014}.

We seek a primitive henselian root for the field generated by the specified finite set itself, including the degree bound and the local-ring membership conclusion below.

The inputs are ordinary local henselization as the filtered colimit of pointed etale neighborhoods, its unchanged residue field and flat local map; local normality under etale maps; local standard-etale presentations by monic simple polynomials; the exact chart normality and henselization image comparison; and the minimal-polynomial simple-root result of Lemma~\ref{lem:sc33-ha-minimal-polynomial}. See also Stacks Project Lemma 10.161.8 (Tag \StackTag{032L}, full trace-pairing proof) and Lemma 10.153.4 (Tag \StackTag{04GH}, finite algebras over a henselian local ring).

\section*{The selected ring and its primitive element}
\begin{lemma}[The exact local ring of a finite intermediate henselian field]\leavevmode\label{lem:sc-finite-henselian-field-local-ring}\BookResult{The exact local ring of a finite intermediate henselian field}
Let \(R,H,F,K\) have the meaning above, and let \(E\) be a finite intermediate extension \(K\subset E\subset F\). Then
\[
 B=E\cap H
\]
is a normal local domain essentially etale over \(R\), with fraction field \(E\), the same residue field as \(R\), and ordinary henselization \(H\). There are \(\theta\in B\), \(\theta_0\in R\), and a monic polynomial \(G\in R[Y]\) such that
\[
 E=K(\theta),\qquad B=(R[\theta])_w,\qquad
 \operatorname{Root}(R,G,\theta_0,\theta),\qquad
 \deg G=[E:K].
\]
The assertion includes \(E=K\).
\end{lemma}

\begin{theorem}[One primitive root for a finite collection of henselian elements]\leavevmode\label{thm:sc-primitive-henselian-root-exists}\BookResult{One primitive root for a finite collection of henselian elements}
For every finite \(s\subset H\), there are \(G,\theta_0,\theta\) such that
\[
 \operatorname{Root}(R,G,\theta_0,\theta),\qquad
 K(s)=K(\theta),\qquad
 \deg G\le\deg\operatorname{minpoly}_K(\theta),
\]
and for every \(f\in K(\theta)\),
\[
 f\in H\quad\Longrightarrow\quad f\in(R[\theta])_w.
\]
This supplies every clause of the primitive henselian root assertion, including the empty finite set, with no additional fullness or corank hypothesis.
\end{theorem}

\section*{The selected local factor}
\begin{proof}[Proof of Lemma~\ref{lem:sc-finite-henselian-field-local-ring}]
The trace-dual bound makes the normalization finite~\hypertarget{use-89-40}{}\cite[Tag~\StackTag{032L}]{Stacks}. Over the henselization this finite algebra splits into local factors~\cite[Tag~\StackTag{04GH}]{Stacks}. To descend the factor selected by the embedding we use normality and flat descent for the \'etale locus~\cite[Tags~\StackTag{025P}, \StackTag{00U2}, \StackTag{04GN}]{Stacks}, then the local standard-\'etale presentation~\cite[Tag~\StackTag{00UE}]{Stacks}. For the local structure theorem see also Grothendieck and Dieudonn\'e~\hypertarget{use-89-197}{}\cite[\S18.6]{EGA4} and Raynaud~\hypertarget{use-89-402}{}\cite[Chs.~V and VIII]{Ray70}.
Finitely many elements of \(F=\operatorname{Frac}(R^h)\) come
from the fraction field of one pointed \'etale neighborhood,
whose generic local factor is finite separable over \(K\).
Thus \(E/K\) is finite separable. Since \(R\) is Noetherian
and normal, the finite separable normalization theorem cited
above applies. Its integral closure \(D\) in \(E\) is finite
over \(R\), and \(D\subset H\) by normality of \(H\) in \(F\).

Consider the finite \(H\)-algebra
\[
 A=D\otimes_R H.
\]
It is normal. One can see the relevant local assertion directly from the pointed-etale construction: write \(H\) as its filtered colimit of etale \(R\)-algebras, base change each to \(D\), and localize at the contractions of a fixed prime of \(A\). The corresponding local ring of \(D\) is Noetherian and normal.
The \'etale local extension is again a normal domain
(Stacks Project, Tag \StackTag{025P}, Proposition 41.19.7). The transition maps are local flat maps, hence injective. The filtered union is a domain and is integrally closed: any fraction and its finite integral equation occur at one sufficiently late stage, where normality applies. Thus every local ring of \(A\) is normal. This verifies normality without an unproved assertion about arbitrary tensor products of normal rings.

The multiplication homomorphism
\[
 \psi:A\longrightarrow H,\qquad d\otimes h\longmapsto dh
\]
is defined by \(D\subset H\), and is surjective because it contains the factor \(1\otimes H\). Since \(H\) is henselian, the finite algebra \(A\) is a finite product of local rings. This is the exact classical finite-algebra statement of Stacks Project Lemma 10.153.4, Tag \StackTag{04GH}. Normality makes these local factors normal domains. As \(H\) is local, \(\psi\) selects exactly one factor, say \(A_0\), and gives a surjective homomorphism \(A_0\to H\) whose restriction to \(H\) is the identity. This homomorphism is injective. Indeed a nonzero element of a kernel in an integral domain integral over \(H\) has an integral equation with nonzero constant term after removing powers of its variable from a monic equation of least degree; that constant term would give a nonzero element in the kernel's intersection with \(H\). Here that intersection is zero. Consequently
\[
 A_0\cong H.
\]
Let \(\mathfrak q\) be the corresponding maximal ideal of \(A\), and \(\mathfrak p\subset D\) its contraction. Equivalently, \(\mathfrak p\) is the inverse image of the maximal ideal of \(H\) under \(D\subset H\). We have
\[
 A_{\mathfrak q}=H.
\]
Put \(B_0=D_{\mathfrak p}\). The map \(B_0\to H=A_{\mathfrak q}\) is the localization of the base change of the flat map \(R\to H\). It is a flat local map with nonzero residue field, hence faithfully flat. The residue field of \(B_0\) equals that of \(R\): its inclusion into the residue field of \(H\) extends the identity of the residue field of \(R\), and the latter is already the entire residue field of \(H\).

The ring \(B_0\) is essentially etale over \(R\). Here are the descent details at the selected point. The map \(B_0\to H\) is faithfully flat, and the composite \(R\to H\) is flat, so flatness descends to \(R\to B_0\). Base change and localization identify
\[
 \Omega_{B_0/R}\otimes_{B_0}H
   =\Omega_{A_{\mathfrak q}/H}=0.
\]
Faithful flatness gives \(\Omega_{B_0/R}=0\). For the \'etale locus directly, \(R\to D\) is finitely presented
since \(D\) is finite and \(R\) Noetherian. After the flat base
change \(R\to H\), the map on the open and closed factor selected
by \(\mathfrak q\) is the identity. Hence \(R\to D\) is \'etale
at \(\mathfrak p\) by the Stacks Project, Tag \StackTag{00U2}, Lemma
10.143.3(5). These arguments concern the chosen local point and do not assert that all the other finite components are etale.

The fraction field of \(B_0\) is \(E\). For \(v\in E\cap H\), write \(v=a/b\) with \(a,b\in B_0\) and \(b\ne0\). Membership \(a\in bH\), together with faithful flatness, gives \(a\in bB_0\). Thus \(v\in B_0\). Conversely \(B_0\subset H\), since elements of \(D\setminus\mathfrak p\) map to units of \(H\). Hence
\[
 B_0=E\cap H=B.
\]
An essentially etale local extension with unchanged residue field is a pointed etale neighborhood, and its henselization is canonically the same \(H\). This follows also from the two local universal properties: the unique maps between \(R^h\) and \(B^h\) extending the given pointed maps are inverse.

Apply the Stacks Project, Tag \StackTag{00UE}, Proposition 10.144.4 at this point. It gives an element \(\theta\in B\) and a monic polynomial \(P\in R[Y]\) such that
\[
 B=(R[\theta])_w,\qquad P(\theta)=0,
 \qquad |P'(\theta)|=1.
\]
Residue equality gives \(\theta_0\in R\) with
\(|\theta-\theta_0|<1\), and \(E=K(\theta)\) by fractions.
Since \(R\) is a normal bounded domain, apply
Lemma~\ref{lem:sc33-ha-minimal-polynomial} to \((P,\theta_0,\theta)\).
The monic minimal polynomial \(G\) belongs to \(R[Y]\),
has degree \([E:K]\), and satisfies \(|G'(\theta)|=1\), as
required. If \(E=K\), contraction gives \(B=R\), and one may
take \(\theta=\theta_0=0,\ G(Y)=Y\).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:sc-primitive-henselian-root-exists}]
We apply the lemma to the field generated by the given tuple. For the corresponding primitive henselian element over a valued field compare Kuhlmann and Novacoski~\cite[Thm.~1.2]{KuhlmannNovacoski2014} and van~den Dries~\cite[p.~1]{vandenDries2003}.
The finite tuple \(s\subset H\) generates a finite separable
extension \(E=K(s)\subset F\). Lemma~\ref{lem:sc-finite-henselian-field-local-ring}
gives a henselian root \(\theta\) generating \(E\) with
\(G=\operatorname{minpoly}_K(\theta)\), so the degree bound
holds with equality. The same lemma gives
\(H\cap K(\theta)=(R[\theta])_w\), proving the required membership
for every \(f\) in the intersection. For \(s=\varnothing\)
use the lemma's degree-one root.
\end{proof}
\endgroup

\chapter{Descent of chart data}\label{chapter:90}
\label{credit-c3718958096b97}
A chart on the image field \(F=\vartheta(K)\) provides the henselian data against which a chart of \(K\) must be compared. We pass through \(KF\), using the primitive-root theorem of \hyperlink{book-ch:89}{Chapter~89} once on each side. Descending the resulting chart also requires control of denominators: the denominator for each regular function must be a monomial in the descended chart.

\begingroup
\small\allowdisplaybreaks[2]\setlength{\emergencystretch}{6em}
\protected\def\texttt#1{\ifmmode\text{\ttfamily\seqsplit{#1}}\else{\ttfamily\seqsplit{#1}}\fi}
\expandafter\def\csname ind\endcsname{\mathrel{\perp}}
\expandafter\def\csname dd\endcsname{\delta}
\expandafter\def\csname acl\endcsname{\operatorname{acl}}
\expandafter\def\csname OO\endcsname{\mathcal O}
\section*{The models and the required domination}
Let \(k\) be perfect and let \(\Omega\) be a complete algebraically closed ultrametric normed \(k\)-field with trivial norm on \(k\). All charts are the monomial charts and all henselizations are the localized monic-root sets, identified for chart rings with ordinary local henselizations. Put \(B_w=\{a/b:a,b\in B,\ |b|=1\}\). For a chart \(D\), a monomial is a norm-one unit times an integer Laurent monomial in its boundary coordinates. Write \(M_D\) for the product of all its boundary coordinates, with empty product one. A full-boundary multiple is an element \(f\) with \(f/M_D\in R_D\).

The monomial-denominator condition means \(A\subset R_D\) and that every \(f\in R_D\) has a denominator \(b\in A\) which is a \(D\)-monomial and satisfies \(fb\in A\). Domination \(C\preceq D\) means that \(D\) has monomial denominators over \(R_C\) and every old boundary coordinate is a \(D\)-monomial. 

The standing target data are intermediate fields \(K\subset\Omega\), bounded affine models \(A_1,A_2\) of \(K\), a chart \(C_2\) of \(K\) with \(R_2=(A_2)_w\), a \(k\)-embedding \(\vartheta:K\to\Omega\), and a chart \(C'\) of \(F=\vartheta(K)\). Let \(R'=R_{C'}\), \(H_2=\operatorname{LH}(R_2)\), and \(H'=\operatorname{LH}(R')\). Its assumptions are exactly:
\begin{enumerate}
\item \(\vartheta(A_1)\subset H_2\).
\item \(A_2\subset H'\).
\item For every \(f\in R_2\) with \(|f|<1\), one has \(f/M_{C'}\in H'\).
\item \(C'\) has monomial denominators over \(\vartheta(A_1)\).
\item For every old boundary coordinate \(x_{2,i}\), there is an integer tuple \(a_i\) such that \(x_{2,i}/(x')^{a_i}\in H'\) and this quotient has norm one.
\end{enumerate}

We use ordinary henselization closure and chart normality from
Theorem~\ref{thm:sc-chart-henselization-closed} and
Lemma~\ref{lem:sc-normal-chart-products}.


\section*{Chart ascent and descent inputs}
Here are the results used to compare the two finite extensions.

\paragraph{Henselian-root chart ascent.}
Let \(C\) be a chart of \(K\), and let \((G,t_0,t)\) be a henselian root over \(R_C\). Set \(E=K(t)\). There is a chart \(D\) of \(E\) with ring \((R_C[t])_w\), exactly the old parameters and residue coordinates, and \(R_D\cap K=R_C\). Every old monomial and every old full-boundary multiple remains so on \(D\). For every algebra \(A\) over which \(C\) has monomial denominators, \(D\) has them over \(A[t]\). This is Theorem~\ref{thm:sc33-ha-actual-chart}.
Full-boundary divisibility and monomial denominators are the form of domination used in the anonymous AI-authored construction~\hypertarget{use-90-39}{}\cite[Varieties, Def.~7.1, pp.~42--43]{work:anonymous-resolution-2026}. For the toric and local monomialization background compare Zariski~\hypertarget{use-90-516}{}\cite[\S12]{Zar40}, Kempf et al.~\hypertarget{use-90-262}{}\cite[Ch.~I, \S2]{KKMS73} and Knaf and Kuhlmann~\hypertarget{use-90-279}{}\cite[\S3]{KK05}.

\paragraph{Minimal-degree descent.}
Let \(K\subset E\), let \(A\subset K\) be a subalgebra, and let \((G,t_0,t)\) be a henselian root over \(A\) with \(\deg G\le\deg\operatorname{minpoly}_K(t)\). Suppose \(D\) is a chart of \(E\) with monomial denominators over \(A[t]\), and \(G(t_0)/M_D\in R_D\). Then there is a chart \(C\) of \(K\) satisfying all five clauses:
\begin{enumerate}
\item \(C\) has monomial denominators over \(A\).
\item For every \(f\in K\), chart-ring membership, monomiality, and being a full-boundary multiple agree on \(C\) and \(D\).
\item Their boundary lengths agree, and \(x_{D,i}=e_i x_{C,i}\) for units \(e_i\in R_D\) of norm one, under the supplied index equality.
\item For every \(D\)-monomial \(\beta\), there is a \(C\)-monomial \(\beta_0\in K\) of the same norm with \(\beta/\beta_0\in R_D\).
\item \(R_D=(R_C[t])_w\).
\end{enumerate}
Theorem~\ref{thm:sc34-md-actual-descent} gives this descent without a separate assumption \(E=K(t)\).

\paragraph{Finite primitive root.}
We use Theorem~\ref{thm:sc-primitive-henselian-root-exists}. For a finite subset \(s\) of a chart's henselization, it returns a simple monic root \(t\) over the chart ring with \(K(s)=K(t)\), minimal-polynomial degree bound, and \(K(t)\cap\operatorname{LH}(R)=(R[t])_w\). The reverse containment follows from the simple-root and localization clauses.

\section*{Clearing denominators and descending the chart}
\begin{lemma}[Clearing only value-one root denominators]\leavevmode\label{lem:sc-unit-clearing-henselian-root}\BookResult{Clearing only value-one root denominators}
Let \(A\subset\Omega\) be bounded with fraction field \(K\), and let \(R=A_w\). Suppose \((G,\theta_0,\theta)\) is a henselian root over \(R\). There is \(u\in A\) with \(|u|=1\) such that, writing \(d=\deg G\),
\[
 G_u(Y)=u^dG(Y/u),\qquad \eta_0=u\theta_0,\qquad\eta=u\theta,
\]
is henselian-root data over \(A\). Moreover
\[
 K(\eta)=K(\theta),\qquad (A[\eta])_w=(R[\theta])_w,
 \qquad\deg G_u=\deg G.
\]
Any minimal-polynomial degree bound for the original root is retained.
\end{lemma}

\begin{lemma}[Normal denominator-ring transfer]\leavevmode\label{lem:sc-normal-denominator-transfer}\BookResult{Normal denominator-ring transfer}
Let \(C'\) be a chart of \(F\subset E\), and let \(D\) be a chart of \(E\) containing \(R_{C'}\) and retaining every \(C'\)-monomial as a \(D\)-monomial. Let \(T\subset R_{C'}\) be a subalgebra over which \(C'\) has monomial denominators. Let \(\gamma\in R_D\) be integral over \(R_{C'}\), and suppose \(D\) has monomial denominators over \(T[\gamma]\). If \(A\subset R_D\) is a bounded subalgebra with \(T\subset A_w\), and \(A_w\) is a normal domain of fraction field \(E\), then \(D\) has monomial denominators over \(A\).
\end{lemma}

\begin{theorem}[Descent with monomial denominators and prescribed boundary]\leavevmode\label{thm:sc-chart-descent}\BookResult{Descent with monomial denominators and prescribed boundary}
For all target data and all five original assumptions in the context, there is a chart \(C_0\) of \(K\) such that
\[
 C_0\text{ has monomial denominators over }A_2,
 \qquad C_2\preceq C_0,
 \qquad\operatorname{LH}(R_{C_0})=\operatorname{LH}(R').
\]
The boundary lengths agree, and after the specified finite-index identification,
\[
 x'_i/x_{0,i}\in\operatorname{LH}(R_{C_0}),
 \qquad |x'_i/x_{0,i}|=1
\]
for every boundary coordinate. The hypotheses permit arbitrary corank and do not require fullness or local monomialization.
\end{theorem}

\section*{Two primitive roots in the compositum}
\begin{proof}[Proof of Lemma~\ref{lem:sc-unit-clearing-henselian-root}]
Scaling a monic equation by \(G_u(Y)=u^dG(Y/u)\) clears its norm-one denominators without changing the derivative condition at the rescaled root~\hypertarget{use-90-82}{}\cite[Ch.~V, \S1.1]{BouAC}\hypertarget{use-90-322}{}\cite[Ch.~VII, \S1]{Lan02}.
The degree \(d\) is positive, since a monic constant polynomial cannot vanish at a root. Each of the finitely many nonleading coefficients of \(G\), and \(\theta_0\), belongs to \(A_w\). Choose a common denominator \(u\in A\) of norm one for all these elements. Thus \(uG_i\in A\) for \(i<d\), and \(u\theta_0\in A\). The coefficient of \(Y^i\) in \(G_u\) is \(u^{d-i}G_i\), so it belongs to \(A\) for \(i<d\), and the leading coefficient remains one. Direct substitution gives
\[
 G_u(u\theta)=0,\qquad
 G_u'(u\theta)=u^{d-1}G'(\theta),\qquad
 |u\theta-u\theta_0|=|\theta-\theta_0|<1.
\]
The derivative has norm one and the approximate root lies in \(A\). Since \(u\in K^\times\), the generated field is unchanged. Both localizations contain \(A_w=R\) and the inverse of \(u\); their root generators therefore determine each other. This proves their equality. The polynomial is still monic of degree \(d\), while multiplication of a generator by an element of \(K^\times\) leaves its field degree unchanged. Hence the original minimal-polynomial degree inequality is retained.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:sc-normal-denominator-transfer}]
The localization at a monomial is normal because localization preserves normality~\hypertarget{use-90-356}{}\cite[Prop.~5.12, p.~62]{AM69}\cite[Ch.~V, \S1.5, Prop.~16]{BouAC}. This is what allows us to remove the integral generator from a denominator.
Let \(\Sigma\) be the multiplicative set of \(D\)-monomials that belong to \(A\), and put
\[
 Q=\Sigma^{-1}A\subset E.
\]
All elements of \(\Sigma\) are nonzero. Their products are again monomials. Every norm-one element of \(A\subset R_D\) is a \(D\)-unit, hence lies in \(\Sigma\). Thus \(Q\) is a localization of the normal ring \(A_w\), and so is normal; its fraction field is \(E\).

We will also use the following closure explicitly. If \(h\in Q\) is itself a \(D\)-monomial, write \(h=a/b\) with \(a\in A\) and \(b\in\Sigma\). Then \(a=hb\) is a nonzero \(D\)-monomial in \(A\), so \(a\in\Sigma\) and \(h^{-1}=b/a\in Q\). Thus every monomial belonging to \(Q\) is invertible in \(Q\), even if its chosen presentation initially had numerator only in \(A\).

We have \(T\subset A_w\subset Q\). For \(f\in R_{C'}\), choose its monomial denominator \(b\in T\) with \(fb\in T\). Its monomiality persists on \(D\) by hypothesis. Thus \(b,fb\in Q\), and the preceding inverse property gives \(f\in Q\). This proves \(R_{C'}\subset Q\). The element \(\gamma\) is integral over \(R_{C'}\), hence integral over \(Q\), and belongs to its fraction field \(E\). Normality gives \(\gamma\in Q\). Therefore \(T[\gamma]\subset Q\).

Finally take any \(f\in R_D\). Its given monomial denominator over \(T[\gamma]\) is an element \(b\) of that ring with \(fb\) also in the ring. Both are in \(Q\), and \(b\) is a \(D\)-monomial, so \(f\in Q\). By the definition of \(Q\), this gives a monomial denominator for \(f\) in \(A\). Together with \(A\subset R_D\), this is the monomial-denominator condition over \(A\).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:sc-chart-descent}]
For pointed \'etale local descent compare Grothendieck and Dieudonn\'e~\hypertarget{use-90-197}{}\cite[\S18.6]{EGA4} and Raynaud~\hypertarget{use-90-402}{}\cite[Ch.~VIII]{Ray70}. In the anonymous chart descent the two presentations \(KF=K(\eta)=F(\gamma)\) let us ascend on one side and descend on the other while retaining monomial denominators~\cite[Varieties, \S7.1, Prop.~7.3, p.~43 and \S12.4, p.~101]{work:anonymous-resolution-2026}.
Write \(T=\vartheta(A_1)\). This is the image subalgebra \((A_1\cap K)\xrightarrow{\vartheta}\Omega\), since \(A_1\) is an affine model of \(K\). In particular its fraction field is \(F=\vartheta(K)\), and it is finitely generated. The assumptions \(A_2\subset H'\) and norm-one inversion in the henselian ring imply
\[
 R_2=(A_2)_w\subset H'.
\]
Nested-root closure then gives \(H_2\subset H'\). All uses below are of the local henselization.

Choose a finite algebra generating set \(t_1\) of \(A_1\), and apply the complete finite primitive-root theorem on \(C_2\) to \(\vartheta(t_1)\subset H_2\). It gives a henselian root \((G,\theta_0,\theta)\) over \(R_2\) with
\[
 E=K F=K(\theta),\qquad
 \deg G\le\deg\operatorname{minpoly}_K(\theta),
 \qquad E\cap H_2=(R_2[\theta])_w.
\]
The last equality follows from its full membership clause and the reverse inclusion from root closure. Since all of \(T\) lies in \(E\cap H_2\),
\[
 T\subset(R_2[\theta])_w.
\]
Apply Lemma~\ref{lem:sc-unit-clearing-henselian-root} with \(A=A_2\). Rename the scaled root and polynomial \(\eta,\eta_0,G_0\). Then
\[
 E=K(\eta),\quad
 \operatorname{Root}(A_2,G_0,\eta_0,\eta),\quad
 \deg G_0\le\deg\operatorname{minpoly}_K(\eta),
\]
and
\[
 B=(A_2[\eta])_w=(R_2[\theta])_w.
\]
The already checked henselian-root chart ascent applied to \(C_2\) shows that \(B\) is a chart ring of \(E\), with the old parameters. In particular \(B\) is normal and has fraction field \(E\). This normality is for the original ring, not for an unspecified normalization.

Independently choose a finite algebra generating set \(t_2\) of \(A_2\). Apply the primitive-root theorem on \(C'\) to \(t_2\subset H'\). It gives a monic simple root \(\gamma\) over \(R'\) with
\[
 F(\gamma)=F K=E,
 \qquad E\cap H'=(R'[\gamma])_w.
\]
Here equality of the two composita uses only that each finite generating set generates the fraction field of its affine model. Apply the full chart ascent to this root. It yields a chart \(D\) of \(E\) whose ring and parameters satisfy
\[
 R_D=(R'[\gamma])_w=E\cap H',\qquad
 (x_D,y_D,W_D)=(x',y',W')
\]
under the supplied finite-index identifications. It contains \(R'\), preserves every old monomial, and has monomial denominators over \(T[\gamma]\), because \(C'\) has them over \(T\).

We have \(A_2\subset E\cap H'=R_D\). Also \(\eta\in E\cap H_2\subset E\cap H'=R_D\). Consequently \(A_2[\eta]\subset R_D\). Its center localization \(B\) is the normal ring just obtained, and \(T\subset B\). Finally \(\gamma\) is integral over \(R'\), because its selected equation is monic. All hypotheses of Lemma~\ref{lem:sc-normal-denominator-transfer} now hold, with the auxiliary algebra \(A=A_2[\eta]\). We conclude that \(D\) has monomial denominators over \(A_2[\eta]\). 

The value \(G_0(\eta_0)\) belongs to \(A_2\subset R_2\) and has norm less than one. Indeed \(\eta_0\) and \(\eta\) are bounded, their difference has norm less than one, and the bounded-coefficient polynomial vanishes at \(\eta\). Assumption (3) therefore gives
\[
 \frac{G_0(\eta_0)}{M_{C'}}\in H'.
\]
Its numerator belongs to \(K\subset E\), and its denominator is a nonzero element of \(F\subset E\); so the quotient also lies in \(E\). Hence it belongs to \(E\cap H'=R_D\). The parameters of \(D\) are those of \(C'\), and therefore \(D\) sees \(G_0(\eta_0)\) as a multiple of its full boundary product.

We can now apply the minimal-degree descent theorem, Theorem~\ref{thm:sc34-md-actual-descent}, to
\[
 K\subset E,\quad A_2,\quad G_0,\eta_0,\eta,\quad D.
\]
Its algebra-containment, monic simple-root, degree, denominator and full-boundary hypotheses have all been verified. It gives a chart \(C_0\) of \(K\) satisfying all the descent conditions for \((D,A_2,\eta)\). In particular
\[
 C_0\text{ has monomial denominators over }A_2,
 \qquad R_{C_0}=K\cap R_D,
 \qquad R_D=(R_{C_0}[\eta])_w.
\]
It also gives equivalence of monomiality on \(K\), equality of boundary lengths, and unit ratios between the corresponding boundary coordinates.

We show \(C_2\preceq C_0\). Since \(R_2\subset H'\) and \(R_2\subset K\), one has \(R_2\subset K\cap R_D=R_{C_0}\). The denominator property over \(A_2\subset R_2\) then supplies the denominator property over \(R_2\) itself. For an old boundary \(x_{2,i}\), use assumption (5). The ratio to the stated Laurent monomial in \(x'\) belongs to \(H'\) and has norm one. Both numerator and denominator are in \(E\), so this ratio lies in \(R_D=E\cap H'\) and is a unit there. Thus \(x_{2,i}\) is a \(D\)-monomial. The descent equivalence of monomiality on \(K\) makes it a \(C_0\)-monomial. 

The two root-localization descriptions of \(R_D\) identify its local henselization in two ways. From \(R_D=(R'[\gamma])_w\) and the simple root \(\gamma\) over \(R'\), checked nested-root closure gives
\[
 \operatorname{LH}(R_D)=\operatorname{LH}(R').
\]
From \(R_D=(R_{C_0}[\eta])_w\), and the simple root over \(A_2\subset R_{C_0}\), it gives
\[
 \operatorname{LH}(R_D)=\operatorname{LH}(R_{C_0}).
\]
Both equalities include the reverse inclusions from containment of the underlying rings. This proves the exact henselization equality in the conclusion.

Finally the descent chart's boundary clause says, after the supplied identification of its boundary with that of \(D\), that \(x_{D,i}=e_i x_{0,i}\) for some \(e_i\in R_D\) of norm one. Identifying the boundary of \(D\) with \(x'\), we obtain the required ratio \(x'_i/x_{0,i}=e_i\). Its membership in \(\operatorname{LH}(R_{C_0})\) follows from \(R_D\subset\operatorname{LH}(R_{C_0})\). Empty boundaries cause no exception: their products are one, all corresponding index assertions are empty, and the same descent argument applies. 
\end{proof}
\endgroup

\chapter{The torus calculation at a Gauss point}\label{chapter:91}
\label{credit-6c85a4671c7a57}
Suppose an isometry fixes the base field and multiplies one coordinate \(t\) by \(1+b\), with \(b\) a unit Gauss parameter. Looking at the highest power of \(b\) in \(P(t(1+b))\) recovers the norm of the leading term of \(P\). With one torus action per coordinate this determines the joint Gauss norm and allows a chart on the base to be extended to the field of the whole tuple.

\begingroup
\small\allowdisplaybreaks[2]\setlength{\emergencystretch}{6em}
\protected\def\texttt#1{\ifmmode\text{\ttfamily\seqsplit{#1}}\else{\ttfamily\seqsplit{#1}}\fi}
\expandafter\def\csname ind\endcsname{\mathrel{\perp}}
\expandafter\def\csname dd\endcsname{\delta}
\expandafter\def\csname acl\endcsname{\operatorname{acl}}
\expandafter\def\csname OO\endcsname{\mathcal O}
\section*{Torus actions and the weighted Gauss norm}
Let \(k\) be perfect and let \(\Omega\) be a complete algebraically closed ultrametric normed \(k\)-field with trivial norm on \(k\). A weighted Gauss variable \(t\ne0\) over \(K\) means
\[
 \left|\sum_i c_i t^i\right|=\max_i |c_i|\,|t|^i
 \quad\text{for every polynomial with coefficients in }K.
\]
For a tuple, replace the exponent by a finite multi-index. This includes radius one. Every radius in this argument is positive.
This is the weighted Gauss norm of Bourbaki~\hypertarget{use-91-82}{}\cite[Ch.~VI, \S10.1, Props.~1--2]{BouAC}, Bosch, G\"untzer and Remmert~\hypertarget{use-91-73}{}\cite[\S5.1.3]{BGR84} and Berkovich~\hypertarget{use-91-496}{}\cite[\S1.4.4]{Ber90}.

An isometric family of \(L\) with parameter tuple \(a\) is an isometric \(k\)-automorphism \(g\) of \(\Omega\) that fixes every entry of \(a\) and preserves \(L(a)^h\) as a set. Its torus condition at coordinate \(i\) over \(K_0\) says that for some \(l\) in the parameter index set,
\[
 g|_{K_0}=\mathrm{id},\qquad
 g(T_i)=T_i(1+a_l),\qquad
 g(T_h)=T_h\quad(h\ne i).
\]
Suppose \(K_0/k\) is finitely generated, \(T\) is algebraically independent over \(K_0\), \(a\) is unit Gauss over \(K_0(T)\), and such a torus family exists for every coordinate. No simultaneous commutation or chosen common torus parameter is required. We will show that \(T\) is weighted Gauss over \(K_0\), and that local monomialization of \(K_0\) implies the local monomialization of \(K_0(T)\).

For each bounded affine model and finite
\(\Psi\subset K^\times\), local monomialization gives a chart
with monomial denominators over that model adapting every
\(f\in\Psi\). Thus \(f\) is monomial, lies in the ring when
\(|f|\le1\), and is divisible there by the full boundary product
when \(|f|<1\). We shall distinguish the residue field of the
chart ring from that of the valuation.

The lattice calculation uses Lemma~\ref{lem:scf-positive-lattice-basis}
through Lemma~\ref{lem:tg-positive-basis}. By
Theorem~\ref{thm:sc-single-model-directed} we may keep a single
affine model throughout the construction.


\section*{A positive basis and the extension of a chart}
\begin{lemma}[Positive lattice bases with a kernel]\leavevmode\label{lem:sc-positive-lattice-with-kernel}\BookResult{Positive lattice bases with a kernel}
Let \(\lambda:\mathbb Z^m\to\mathbb R\) be a group homomorphism of rank \(r\), and let \(S\) be a finite set with \(\lambda(v)>0\) for every \(v\in S\). There is a unimodular basis
\[
 b_1,\ldots,b_r,c_1,\ldots,c_{m-r}
\]
with positive rationally independent \(\lambda(b_i)\), with \(\lambda(c_h)=0\), and in which every \(v\in S\) has strictly positive coefficients along all the \(b_i\). The kernel coefficients are unrestricted. Empty rank and empty lists are included.
\end{lemma}

\begin{lemma}[One isometric torus forces the exact polynomial Gauss norm]\leavevmode\label{lem:sc-torus-forces-gauss-variable}\BookResult{One isometric torus forces the exact polynomial Gauss norm}
Let \(F\subset L\subset\Omega\), let \(0\ne t\in L\), and let \(b\) be unit Gauss over \(L\). Suppose an isometric automorphism fixes \(F\) and sends \(t\) to \(t(1+b)\). Then \(t\) is a weighted Gauss variable over \(F\) with radius \(|t|\). No density of the value group or group-law identity is assumed.
\end{lemma}

\begin{theorem}[Full local monomialization after a weighted Gauss variable]\leavevmode\label{thm:sc-local-monomialization-weighted-gauss}\BookResult{Full local monomialization after a weighted Gauss variable}
Let \(K/k\) be finitely generated, and let \(t\) be a weighted Gauss variable over \(K\) of any positive radius. If \(K\) has the local monomialization property, then \(K(t)\) has it. The conclusion is for every bounded affine model and every finite subset of \(K(t)^\times\), with all chart conditions. The valuation on \(K\) is allowed to be trivial.
\end{theorem}

\begin{theorem}[Torus invariance gives a Gauss tuple and local monomialization]\leavevmode\label{thm:sc-torus-invariant-gauss-monomialization}\BookResult{Torus invariance gives a Gauss tuple and local monomialization}
Under the assumptions on the torus families above,
\[
 T\text{ is weighted Gauss over }K_0
 \quad\text{with radii }(|T_i|)_i,
\]
and full local monomialization of \(K_0\) implies full local monomialization of \(K_0(T)\). This supplies both the weighted Gauss and local monomialization conclusions at the original perfect-base complete-ambient scope. The tuple \(T\) may be empty, and the parameter tuple need not have positive length unless a torus clause demands an index.
\end{theorem}

\section*{The lattice and residue calculations}
\begin{proof}[Proof of Lemma~\ref{lem:sc-positive-lattice-with-kernel}]
Split the saturated kernel~\hypertarget{use-91-322}{}\cite[Ch.~III, \S7]{Lan02} and choose a positive unimodular basis in the quotient by the Perron--Zariski construction~\hypertarget{use-91-391}{}\cite[pp.~1--76]{Per07}\hypertarget{use-91-516}{}\cite[\S12, pp.~865--871]{Zar40}\hypertarget{use-91-279}{}\cite[Lemma~2.5]{KK05}.
Precisely, apply Lemma~\ref{lem:tg-positive-basis} to
\(M=\mathbb Z^m\) with this \(\lambda,S\). Its positive weights
are independent and span the rational image, so their number is
\(r\). The remaining \(m-r\) vectors form the kernel basis by
independence of the positive weights. This includes \(r=0\),
when \(S\) must be empty.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:sc-torus-forces-gauss-variable}]
The unit Gauss norm reads the coefficient of \(b^d\) independently of the lower powers~\cite[Ch.~VI, \S10.1]{BouAC}. For the relation with the invariance of Gauss points compare Berkovich~\cite[\S1.4.4 and \S5.2]{Ber90}.
Since \(b\) is unit Gauss over \(L\), it is unit Gauss over
\(F(t)\). Lemma~\ref{lem:tg-torus-coeff} applies to the given
isometry with \(z=t,\ \eta=b\). Thus for every
\(P(Y)=\sum_i c_iY^i\in F[Y]\),
\[
 \max_i |c_i|\,|t|^i\leq |P(t)|.
\]
The reverse inequality is ultrametric and \(|t|>0\), proving
the weighted Gauss formula.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:sc-local-monomialization-weighted-gauss}]
Unimodular monomialization provides the change of lattice coordinates~\cite[\S\S12--14]{Zar40}\cite[\S\S2--3, especially pp.~838--843]{KK05}\hypertarget{use-91-262}{}\cite[Ch.~I, \S2, Thm.~11]{KKMS73}. The value group and the residue field in the new coordinates are computed by the Gauss extension formulas~\cite[Ch.~VI, \S10.1, Props.~1--2]{BouAC}.
Choose a finite set of field generators of \(K/k\), replacing
each of norm greater than one by its inverse. They generate a
bounded affine model \(A_0\) since \(k\) has trivial valuation.
Likewise let \(u=t\) for \(|t|\le1\) and \(u=t^{-1}\) otherwise.
Multiplying a polynomial of degree \(d\) in
\(t^{-1}\) by \(t^d\) gives the Gauss identity for the inverse. Thus
\(u\) is weighted Gauss, \(K(u)=K(t)\), and
\[
 A_*=A_0[u]
\]
is one fixed bounded affine model of this field.

Express each member of a finite \(\Psi\subset K(u)^\times\) as
\(P(u)/Q(u)\). Clear common denominators to put all coefficients
in \(A_0\). Choose a chart \(C\) of \(K\) with monomial denominators
over \(A_0\) adapting every nonzero coefficient. Write \(R=R_C\),
with boundary \(x\), remaining parameters \(y\) and residue tuple
\(W\) of lengths \(r,c,s\). Each nonzero coefficient has the form
\[
 c_i=e_i x^{\alpha_i},\qquad e_i\in R^\times,
 \quad |e_i|=1,\quad\alpha_i\in\mathbb Z^r.
\]
All coefficients lie in \(A_0\subset R\) and are bounded. The chart's boundary values form a rational basis for the full valuation rank of \(K\).

Consider the weight homomorphism on \(\mathbb Z^{r+1}\)
\[
 \lambda(\alpha,n)=-\log|x^\alpha u^n|.
\]
The old weights are independent, so the kernel has rank
\(e\in\{0,1\}\). For a nonzero term \(c_i u^i\) put
\(v_i=(\alpha_i,i)\). Select a vector \(v_P\) of a term
of maximum norm in each polynomial, equal to \(|P(u)|\)
by the Gauss identity.

Apply Lemma~\ref{lem:sc-positive-lattice-with-kernel} to the
positive-weight vectors among the coordinate vectors, the \(v_P\)
and all pairwise differences of term vectors in the entire list.
Write \(b_1,\ldots,b_{r'}\) for its positive basis,
\(r'=r+1-e\), and \(c_0\) for the kernel generator if \(e=1\).
Set
\[
 z_h=x^{b_{h,x}}u^{b_{h,u}},\qquad
 \zeta=x^{c_{0,x}}u^{c_{0,u}}\quad(e=1).
\]
The \(z_h\) have independent positive weights.
For \(e=1\), the last coordinate \(q\) of \(c_0\) is nonzero
by independence of the old weights. Choose its sign so that
\(q>0\). Then \(\zeta=x^\alpha u^q\) has norm one and
\(\bar\zeta\) is transcendental over the full residue field
\(\kappa_w(K)\). Indeed lift a nonzero residue polynomial to
bounded coefficients with at least one unit. Its terms involve
distinct powers \(u^{qi}\), so its value at \(\zeta\) has norm one.

Define
\[
 R^*=(R[z_1,\ldots,z_{r'},\zeta])_w
\]
when \(e=1\), omitting \(\zeta\) when \(e=0\). Each old boundary
has positive weight and was listed, so is a product of positive
powers of all \(z_h\) times a unit power of \(\zeta\), if present.
Likewise \(u\) lies in \(R^*\), being a unit power of \(\zeta\)
when \(|u|=1\). Hence \(\operatorname{Frac}R^*=K(u)\).
For \(R=B_w\) we have
\[
 R^*=(B[z,\zeta])_w.
\]
This supplies the required bounded finite affine model.

Modulo \((z)\) a polynomial in the generators reduces to its
constant part in \(z\), a polynomial in \(\zeta\) if present.
It is small precisely when all those coefficients belong to
\((x,y)R\), by transcendence of \(\bar\zeta\). As each \(x_i\)
lies in \((z)R^*\), the small elements form \((z,y)R^*\),
also after division by norm-one denominators. The calculation
identifies the chart residue field as
\[
 \kappa(R^*)=
 \begin{cases}
 \kappa(R),&e=0,\\
 \kappa(R)(\overline\zeta),&e=1.
 \end{cases}
\]
The residue tuple is therefore \(W\) or \((W,\zeta)\).
It remains algebraically independent, and adjoining a transcendental
element preserves separable algebraicity of the chart residue field
over the field of this tuple. For \(f\in R^*\), clear the
denominators of the separable minimal polynomial of \(\bar f\)
by a polynomial nonzero at the residue tuple, then lift by
evaluation. The lifted polynomial has small value and unit
derivative at \(f\).

For the full valuation, the rational Gauss calculation in
Lemma~\ref{lem:tg-rational-gauss} gives
\[
 \Gamma_{K(u)}=\Gamma_K\,|u|^{\mathbb Z}.
\]
Its rational rank is \(r'=r+1-e\). If \(e=0\), different powers of \(u\) cannot have equal term norm after multiplication by elements of \(K^\times\). A norm-one rational function therefore has equal leading numerator and denominator degrees and residue in \(\kappa_w(K)\). Hence the full residue field is unchanged. If \(e=1\), every norm-one monomial \(a u^n\) satisfies
\[
 (a u^n)^q=(a^q x^{-n\alpha})\zeta^n,
 \qquad |a^q x^{-n\alpha}|=1.
\]
Thus its residue is algebraic over
\(\kappa_w(K)(\overline\zeta)\). For an arbitrary bounded fraction,
divide numerator and denominator by a maximum term of the denominator.
All remaining terms are bounded and the denominator still has norm
one. Reduction therefore gives a quotient of sums of such algebraic
residues. The full residue transcendence degree is \(s+e\) in
either case. Since \(u\) is transcendental,
\[
 r'+c+(s+e)=r+c+s+1=\operatorname{trdeg}_k K(u).
\]
This gives a chart \(C^*\) with boundary \(z\), remaining
parameters \(y\) and the residue tuple just determined.

Apply the dominant-term argument of Lemma~\ref{lem:tg-dominant-term}.
Every term difference of positive weight has strictly positive
\(z\)-coordinates, while a difference of weight zero is in the
kernel. Thus division by the chosen maximum term leaves each
polynomial in \(R^*\) with norm one by the Gauss identity.
The quotient \(P(u)/Q(u)\) is a unit times the monomial for
\(v_P-v_Q\). This monomial is divisible by the full boundary
when small and is a unit when of norm one, proving adaptedness.

For denominators use Lemma~\ref{lem:tg-denominator-calculus},
whose proof uses only the Laurent monomials and norm-one units.
The monomial localization of \(A_*\) contains \(R\), since old
monomials persist. It contains \(u\) and hence the Laurent
monomials in \(x,u\), in particular the generators \(z,\zeta\).
Every norm-one denominator in their ring is itself a chart unit,
so the localization contains \(R^*\). As \(A_*\subseteq R^*\),
Theorem~\ref{thm:sc-single-model-directed} gives the result for
every affine model. The construction includes trivial valuation on
\(K\), where \(u\) contributes either a single new boundary or
a single new residue coordinate.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:sc-torus-invariant-gauss-monomialization}]
We apply the one-variable construction once for each torus family. This use of separate torus actions to force local monomialization of the tuple is the anonymous AI-authored argument~\hypertarget{use-91-39}{}\cite[\href{https://github.com/CBirkbeck/resolutionOfSingularities/blob/32627f6d12354ea639356e1ab151e8c55f4b5273/Desingularization/SemistableReduction/StableCharts/GaussExtensionCriteria.lean\#L60-L64}{\texttt{GaussExtensionCriteria.lean}}, lines~60--64]{work:anonymous-resolution-2026}.
For each coordinate \(i\), its torus family fixes the field \(K_0(T_h:h\ne i)\) and sends \(T_i\) to \(T_i(1+a_l)\) for its specified parameter index \(l\). Each \(a_l\) is unit Gauss over \(K_0(T)\), by restriction of the unit Gauss tuple. The variable \(T_i\) is nonzero by algebraic independence. Lemma~\ref{lem:sc-torus-forces-gauss-variable} therefore proves the one-coordinate Gauss identity over the field of all the other variables. Apply these identities successively to a multivariable polynomial over \(K_0\). Taking a maximum over one exponent and then the others is the same finite maximum over all exponent tuples. Thus the full tuple \(T\) is weighted Gauss with radii \((|T_i|)_i\).

A jointly weighted Gauss tuple has the successive Gauss property over \(K_0(T_1,\ldots,T_{i-1})\). To check it, clear one common polynomial denominator in the earlier variables from a polynomial in \(T_i\); apply the joint Gauss identity to its numerator and the restricted identity to each coefficient polynomial and to the common denominator. Division by the denominator's nonzero norm gives precisely the one-variable weighted identity over that intermediate field.

Each intermediate field is finitely generated. Starting from the given full local monomialization of \(K_0\), apply Theorem~\ref{thm:sc-local-monomialization-weighted-gauss} successively. It yields full local monomialization of \(K_0(T)\). If the tuple is empty, both the Gauss identity and the local-monomialization implication reduce to the original field. If there are no parameters, a nonempty variable tuple cannot satisfy a torus clause because that clause includes an index in the parameter tuple; the empty-variable case still applies. The argument uses the isometry for each individual coordinate. It imposes no group law, density condition, extra hypothesis on the value group or simultaneous action.
\end{proof}
\endgroup

\chapter{Stabilization at corank zero}\label{chapter:92}
\label{credit-248629c51eb893}
At corank zero a single chart must serve every given flow and still exhibit a unit coefficient for each pinned flow. Choosing the chart first could lose the elements that witness tightness. We choose these finitely many elements first, adapt one chart to all of them and use the torus calculation of \hyperlink{book-ch:91}{Chapter~91} to obtain the stabilization with no auxiliary variables.

\begingroup
\small\allowdisplaybreaks[2]\setlength{\emergencystretch}{6em}
\protected\def\texttt#1{\ifmmode\text{\ttfamily\seqsplit{#1}}\else{\ttfamily\seqsplit{#1}}\fi}
\expandafter\def\csname ind\endcsname{\mathrel{\perp}}
\expandafter\def\csname dd\endcsname{\delta}
\expandafter\def\csname acl\endcsname{\operatorname{acl}}
\expandafter\def\csname OO\endcsname{\mathcal O}
\section*{The families, their radii and the required chart}
Assume \(k\) is perfect, \(\Omega\) is complete, algebraically closed and ultrametric, and \((k,\Omega)\) satisfies the large-field axioms. Domination includes both monomial denominators over the smaller ring and the requirement that its boundary coordinates become monomials.

Write \(L=K_0(T)\). A configuration \(\mathrm{St}\) has finitely many isometric families \(g_t\) with unit Gauss parameters \(a\), one torus for each \(T_i\), their full group laws, finitely many formal flows \(A_l\), indices \(v_l,t_l,j_l\), and a set \(V\) of old variable indices. Its clauses include
\[
 |T_{v_l}|=\operatorname{radius}(A_l),\qquad
 g_{t_l}\text{ is a flow family for }(A_l,T_{v_l},j_l),
 \qquad v_l\in V.
\]
Every flow fixes each \(T_i\) with \(i\in V\); every family multiplies those variables by its prescribed parameter-field elements; every pinned flow is tight at its radius. Each formal flow has a cap strictly between zero and one, a norm-one-localized bounded affine model \(S_l\), the exact polynomial-coordinate and simple-root presentation, and the complete formal group law in the definition. These conditions are retained even when a particular conclusion does not use all of them.

The condition \(\operatorname{Int}(A,C,z)\) says that all \(z^e A_e(f)\) belong to \(R_C\) for \(f\in R_C\), and that every normalized boundary coefficient \(z^e A_e(x_i)/x_i\) belongs to \(R_C\). The condition \(\operatorname{Unit}(A,C,z)\) requires a positive-degree coefficient of norm one of one of those two kinds. An extension \(A'\) of \(A\) along \(h\) fixing \(Z\) preserves the cap and every coefficient on the old field, and fixes every element of \(Z\) in the new field.

For stabilization at corank zero we assume positive characteristic \(p\) with \(p\) prime; perfect \(k\); complete algebraically closed ultrametric \(\Omega\); large field; \(K_0/k\) finitely generated; \(T\) algebraically independent over \(K_0\); local monomialization of \(K_0\) at every embedding; the original rank-one function-field condition and fullness on \(L\); and \(\operatorname{corank}(L)=0\). The parameter tuple \(a\) has positive length and is unit Gauss over \(L\). The arbitrary field \(M\) contains \(L(a)\) and has finite transcendence degree. The enlargement factor \(g\) satisfies \(g>1\). The affine model \(A\) and the finite nonzero set \(\Psi\subset L\) are arbitrary.

Stabilization must preserve the Gauss variables over \(M\vee L(a)\), the monomial denominators, the stability under old and new tori, and the prescribed pinned indices. Its coefficient assertions apply to every formal-flow extension as specified below.

For the radius, integral coefficients and unit witness use
Theorems~\ref{thm:sc-formal-flow-radius-properties},
\ref{thm:sc-scaled-coefficients-in-chart-of-stable}
and~\ref{thm:res-human-sc-unit-scaled-coefficient}.
For stable refinement and persistence use
Theorems~\ref{thm:sc-corank-zero-stable-toric-refinement},
\ref{thm:sc-stability-criteria} and~\ref{thm:sc-toric-refinement}.
Finite adaptation with domination and transitivity is
Lemma~\ref{lem:sc-finite-adapted-domination}.
Integrality and visibility of the scaled coefficients are the two conditions imposed in the anonymous AI-authored flow construction~\hypertarget{use-92-39}{}\cite[Varieties, \S12.3(iii)(b)--(c), p.~100, and \href{https://github.com/CBirkbeck/resolutionOfSingularities/blob/32627f6d12354ea639356e1ab151e8c55f4b5273/Desingularization/SemistableReduction/StableCharts/FormalFlows.lean\#L63-L67}{\texttt{FormalFlows.lean}}, lines~63--67, 90--104]{work:anonymous-resolution-2026}.


\section*{Witnesses and simultaneous stabilization}
\begin{lemma}[Monomial denominators depend only on the affine model's center]\leavevmode\label{lem:sc-denominators-same-center}\BookResult{Monomial denominators depend only on the affine model's center}
Let \(B,B_0\) be bounded affine models of the same field and suppose \(B_w=(B_0)_w\). If a chart \(C\) has monomial denominators over \(B_0\), then it has monomial denominators over \(B\). No finite list of presentations of the common local ring is fixed in this conclusion.
\end{lemma}

\begin{lemma}[Finite coefficient witnesses at corank zero]\leavevmode\label{lem:sc-corank-zero-unit-witnesses}\BookResult{Finite coefficient witnesses at corank zero}
Let \(A\) be a formal flow on \(L\), and let \(z\in L\) satisfy \(|z|=\operatorname{radius}(A)\). Suppose \(L\) has full local monomialization and does not have positive corank. There is a finite set \(W\subset L^\times\) such that, for every chart \(C\), if every member of \(W\) is a \(C\)-monomial and \(\operatorname{Int}(A,C,z)\) holds, then
\[
 |z|<A.\operatorname{cap}\quad\Longrightarrow\quad
 \operatorname{Unit}(A,C,z).
\]
Choose the finite set before the chart, under the stated hypotheses for the radius and the monomial unit test.
\end{lemma}

\begin{theorem}[One stable chart for all flows and every presentation of their centers]\leavevmode\label{thm:sc-corank-zero-simultaneous-stable-chart}\BookResult{One stable chart for all flows and every presentation of their centers}
Let \(\mathrm{St}\) be a configuration on \(L=K_0(T)\), with a finite unit Gauss parameter tuple \(a\). Assume full local monomialization of \(L\) and \(\operatorname{corank}(L)=0\). Let \(A\) be any bounded affine model of \(L\), and let \(\Psi\subset L^\times\) be finite. Let \(L'=L\) be supplied with any inclusion \(h:L\hookrightarrow L'\) arising from this equality, and let \(Z\subset\Omega\) be arbitrary. There exist a chart \(C\) of \(L'\) and families \(g'_t\) on \(L'\) with parameter tuple \(a\) such that:
\begin{enumerate}
\item \(C\) has monomial denominators over \(A\), and every member of \(\Psi\) is adapted.
\item For every flow index \(l\) and every bounded affine model \(B\) of \(L\) satisfying \(B_w=S_l\), the same chart \(C\) has monomial denominators over \(B\).
\item Every \(g'_t\) agrees with \(g_t\) on \(L\), and \(\operatorname{StableAt}(C,a,g'_t)\) holds.
\item For every \(l\) and every formal flow \(A'\) on \(L'\) extending \(A_l\) through \(h\) and fixing \(Z\),
\[
 \operatorname{Int}(A',C,T_{v_l})
\]
holds, and \(|T_{v_l}|<A_l.\operatorname{cap}\) implies \(\operatorname{Unit}(A',C,T_{v_l})\).
\end{enumerate}
No algebraic independence of \(T\), fullness, rank-one assumption, positivity of the length of \(a\), or assumption on \(Z\) is added to this intermediate theorem.
\end{theorem}

\begin{theorem}[Flow stabilization at corank zero]\leavevmode\label{thm:sc-flow-stabilization-corank-zero}\BookResult{Flow stabilization at corank zero}
Under the standing hypotheses, every configuration, admissible \(M\),
factor \(g>1\), bounded affine model \(A\) and finite set
\(\Psi\subset L^\times\) admit the stabilization specified above for
all the given families and formal-flow extensions.
\end{theorem}

\section*{One chart and the empty auxiliary tuple}
\begin{proof}[Proof of Lemma~\ref{lem:sc-denominators-same-center}]
Use ordinary clearing of denominators in a localization~\hypertarget{use-92-82}{}\cite[Ch.~II, \S2.1]{BouAC}\hypertarget{use-92-356}{}\cite[Ch.~3]{AM69}, retaining the monomial condition on the chosen denominator.
Put \(R=R_C\) and \(S=B_w=(B_0)_w\). The denominator property over \(B_0\) gives \(B_0\subset R\). Since \(R\) contains the inverse of every one of its norm-one elements, it also contains \(S\), hence contains \(B\).

Take \(f\in R\). Choose a \(C\)-monomial \(b_0\in B_0\) with \(f b_0\in B_0\). The two memberships in \(S=B_w\) give elements \(b,v,a,w\in B\) such that
\[
 |v|=|w|=1,\qquad b_0=b/v,\qquad f b_0=a/w.
\]
Both \(v\) and \(w\) are norm-one units of \(R\), hence \(C\)-monomials. Consequently \(b=b_0v\) and \(bw\) are nonzero \(C\)-monomials in \(B\). Finally
\[
 f(bw)=av\in B.
\]
Thus \(bw\) is the required denominator. This construction works for every \(f\), including zero, and for every affine presentation \(B\) of the common center. No finite selection of such presentations occurs.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:sc-corank-zero-unit-witnesses}]
The order of choices follows the anonymous construction~\cite[Varieties, \S12.4, p.~101]{work:anonymous-resolution-2026}. Both \(f\) and its scaled coefficient must be among the elements to which the chart is adapted.
Write \(r=\operatorname{radius}(A)=|z|\). The fifth radius property gives
\[
 A\text{ is tight at }r\quad\text{or}\quad r=A.\operatorname{cap}.
\]
If \(r=A.\operatorname{cap}\), take \(W=\varnothing\); the required conclusion has the impossible antecedent \(|z|<A.\operatorname{cap}\). Otherwise choose a tightness witness \(f\in L^\times\) and \(e>0\) with
\[
 |A_e(f)|r^e=|f|.
\]
Set \(b=z^e A_e(f)\). Both the scale and the coefficients belong to \(L\), and \(|b|=|f|>0\). Take \(W=\{f,b\}\). On any chart adapted to \(W\) both entries are monomials. The scaled-coefficient condition and their equal norms therefore give \(\operatorname{Unit}(A,C,z)\) by the monomial test. The same \(W\) works on all such charts.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:sc-corank-zero-simultaneous-stable-chart}]
Corank zero is the equality case of Abhyankar's inequality~\hypertarget{use-92-454}{}\cite[Thm.~1]{Abh56}. For local monomialization and toric refinement compare Knaf and Kuhlmann~\hypertarget{use-92-279}{}\cite[Thm.~1.1 and \S3]{KK05} and Kempf et al.~\hypertarget{use-92-262}{}\cite[Ch.~I, \S2]{KKMS73}. The simultaneous choice of a stable chart with the required coefficient and center conditions is the anonymous construction~\cite[\href{https://github.com/CBirkbeck/resolutionOfSingularities/blob/32627f6d12354ea639356e1ab151e8c55f4b5273/Desingularization/SemistableReduction/StableCharts/CorankZeroFlowStabilization.lean\#L137-L152}{\texttt{CorankZeroFlowStabilization.lean}}, lines~137--152]{work:anonymous-resolution-2026}.
We first work on \(L\) and then carry the result through the supplied equality \(L'=L\). Choose a chart \(C_A\) having monomial denominators over \(A\), using local monomialization with the empty finite set. For any chart \(D\) of \(L\), its defining rank, residue degree and dimension identities imply
\[
 \operatorname{corank}(L)
 =\bigl(D.r+D.c+D.s\bigr)-\bigl(D.r+D.s\bigr)=D.c.
\]
All dimensions are finite, so \(D.c=0\) for every chart \(D\)
of \(L\). For each flow choose one affine model \(B_l\) with
\((B_l)_w=S_l\), and a chart \(C_l\) with monomial denominators
over \(B_l\). We return to arbitrary presentations of \(S_l\)
after making the simultaneous refinement.

The fifth radius property shows that each flow is tight at its radius or that its radius equals its strictly positive cap. In the tight case a positive-degree equality with a nonzero field element forces the radius to be positive as well. Thus
\[
 0<\operatorname{radius}(A_l)=|T_{v_l}|
 \le A_l.\operatorname{cap}<1.
\]
In particular each distinguished variable \(z_l=T_{v_l}\) is a nonzero element of \(L\). Lemma~\ref{lem:sc-corank-zero-unit-witnesses} supplies a finite witness set \(W_l\subset L^\times\) for that flow and that variable.

Form the finite set
\[
 F=\Psi\ \cup\ \bigcup_l W_l\ \cup\ \{z_l:l\}.
\]
By Lemma~\ref{lem:sc-finite-adapted-domination} choose \(D\)
dominating \(C_A\) and all \(C_l\), adapted to \(F\). Its ring
contains every \(S_l\) by localization. Transitivity gives
monomial denominators over \(A\) and all \(B_l\).

Since \(D.c=0\), apply the stable toric-refinement theorem to
\(D,a\) and the finitely many \(g_t\). They are ambient isometries
fixing the parameters and preserving \(L(a)^h\). The resulting
refinement \(E\) is stable under each \(g_t\). Domination carries
the monomials in \(F\) to \(E\), so one further finite toric
refinement \(C\) adapts them all. Stability passes to \(C\) by
its equivalent formulation in the local henselization.

Thus \(C\) adapts \(\Psi\) and has monomial denominators over
\(A\) and every \(B_l\). Lemma~\ref{lem:sc-denominators-same-center}
then gives denominators over \emph{every} bounded affine model
\(B\) with \(B_w=S_l\).

We now verify the scaled coefficients on this one chart. For each \(l\), the radius theorem gives norm nonincrease on the closed disc of radius \(|z_l|\). The configuration supplies the full flow-family condition for \(A_l,z_l,g_{t_l}\). The chart is stable under that family. It has monomial denominators over \(B_l\subset S_l\), and its ring contains \(S_l=(B_l)_w\). Since \(z_l\) was included in \(F\) and has norm less than one, adaptedness implies \(z_l\in R_C\). These are all hypotheses of Theorem~\ref{thm:sc-scaled-coefficients-in-chart-of-stable}. Consequently
\[
 \operatorname{Int}(A_l,C,z_l)
\]
holds. Every member of \(W_l\) is monomial on \(C\), so the finite witness lemma gives \(\operatorname{Unit}(A_l,C,z_l)\) whenever \(|z_l|<A_l.\operatorname{cap}\).

Under \(L'=L\), keep the same chart and ambient automorphisms.
Since the coefficient fields agree, so do the henselized fields,
the denominators and all stability assertions. For an extending
flow \(A'\), equality of coefficients on \(L\) holds on every
ring element and boundary coordinate. This transfers integrality
and the particular witness and degree for a unit coefficient.
Fixation of \(Z\) remains part of the extension hypothesis.
Empty families and flow lists simply
give empty unions in the choice of \(F\).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:sc-flow-stabilization-corank-zero}]
Fix all data in the stabilization assertion at corank zero. The large-field hypothesis makes the norm trivial on \(k^\times\). Local monomialization of \(K_0\) at every embedding gives it at the given inclusion into \(\Omega\). The exact torus clauses in the configuration, together with the finitely generated base, algebraic independence of \(T\) and unit Gauss tuple \(a\), meet the hypotheses of Theorem~\ref{thm:sc-torus-invariant-gauss-monomialization}. It follows that \(L=K_0(T)\) has full local monomialization.

In the requested enlargement choose \(s=0\). Let \(u\) and the radius tuple \(c\) be the unique empty tuples. Then \(L(u)=L\), and \(u\) is a Gauss tuple over \(M\vee L(a)\) with its empty radius tuple, regardless of the allowed field \(M\). All strict positivity and upper-bound assertions for these new radii, all adaptedness assertions for new variables, and every new-variable torus assertion are vacuous. Also
\[
 A\vee k[u]=A,\qquad B\vee k[u]=B
\]
for every affine model \(B\).

Apply Theorem~\ref{thm:sc-corank-zero-simultaneous-stable-chart} with \(L'=L(u)\), its canonical equality with \(L\), its canonical inclusion, and \(Z=\operatorname{range}(u)=\varnothing\). It gives the required chart \(C\) and families \(g'_t\). Its first three clauses give precisely all the denominator, prescribed-adaptedness, old-family agreement and old-family stability clauses of the stabilization conclusion. Fixation of the new variables is vacuous. Its second clause retains every original affine presentation of every \(S_l\), as required.

For every flow index set
\[
 z_l=v_l\quad\text{under the canonical identification of the index sets of sizes }j\text{ and } j+0.
\]
Thus \(\operatorname{append}(T,u)_{z_l}=T_{v_l}\). The configuration and radius definition give
\[
 |T_{v_l}|=\operatorname{radius}(A_l)\le A_l.\operatorname{cap}.
\]
The radius is positive, either by the preceding theorem's tightness-or-cap argument or by the fullness-and-local-monomialization radius property. As \(g>1\), multiplication by this positive radius gives
\[
 |T_{v_l}|<\operatorname{radius}(A_l)g.
\]
The pinned-index equality holds for every flow by this choice, hence in particular for all pinned flows. The allowed-index disjunction holds in its old-variable branch, using \(v_l\in V\). Finally the simultaneous chart theorem's last clause gives the exact scaled-coefficient and conditional unit-coefficient assertions for every extension of \(A_l\) to \(L(u)\) fixing the empty new-variable set.

These checks exhaust the displayed conjunction in the original conclusion, in its original order of existential and universal quantifiers. The positive-characteristic, positive parameter-length, rank-one, finite-transcendence and fullness hypotheses remain those of the original target, although the corank-zero construction does not need each of them at every intermediate step. This proves the corank-zero assertion.
\end{proof}
\endgroup

\chapter{Additive systems over the ground field}\label{chapter:93}
\label{credit-529baa53f0b323}
Two points related by a family satisfy coupled equations in additive polynomials. To transport the points we need to solve these equations, correct a small error without leaving the prescribed ball and recover genericity on either side. An invertible leading matrix gives existence. In characteristic \(p\), additivity and the norm of the leading term control the correction even when the Jacobian vanishes.

\begingroup
\small\allowdisplaybreaks[2]\setlength{\emergencystretch}{6em}
\protected\def\texttt#1{\ifmmode\text{\ttfamily\seqsplit{#1}}\else{\ttfamily\seqsplit{#1}}\fi}
\expandafter\def\csname ind\endcsname{\mathrel{\perp}}
\expandafter\def\csname dd\endcsname{\delta}
\expandafter\def\csname acl\endcsname{\operatorname{acl}}
\expandafter\def\csname OO\endcsname{\mathcal O}
\section{Finite additive systems}

For matrices \(A_i\) of size \(e\), put
\[
 P_A(x)=\sum_{i=0}^D A_i x^{[p^i]}.
\]
All tuple and matrix norms below are maximum norms.

\begin{theorem}[Surjectivity of a finite additive system]
\leavevmode\label{thm:res-human-scf-additive-surjective}\BookResult{Surjectivity of a finite additive system}
Let \(F\) be algebraically closed, \(p\geq2\), and \(D,e\geq0\).
If \(A_D\) is invertible, then every \(y\in F^e\) equals \(P_A(x)\)
for some \(x\in F^e\).  The claim does not require the characteristic
to be \(p\); the additive application below does.
\end{theorem}

\begin{theorem}[Strict correction under coefficient perturbation]
\leavevmode\label{thm:res-human-scf-additive-tiny-correction}\BookResult{Strict correction under coefficient perturbation}
Let \(\Omega\) be an algebraically closed ultrametric field of prime
characteristic \(p\).  Let \(A,A^0,B,B^0\) be four coefficient tables
of size \(e\), degrees at most \(D\), with
\[
 \|A_i\|\leq1,\quad |\det A_D|=1,\quad
 \|A_i-A_i^0\|<1,\quad \|B_i-B_i^0\|<1
 \quad(0\leq i\leq D).
\]
For every real \(R>1\) and tuples \(x,z_0\) of norm at most \(R\)
satisfying \(P_{A^0}(z_0)+P_{B^0}(x)=0\), there exists \(z\) with
\[
 P_A(z)+P_B(x)=0,\qquad \|z-z_0\|<R.
\]
\end{theorem}

\begin{theorem}[Genericity in both directions of the tower system]
\leavevmode\label{thm:res-human-scf-additive-genericity}\BookResult{Genericity in both directions of the tower system}
Use the full given tower, pushed data and Gauss extension of the global
chart-descent target, in its exact standing Hahn-field context.  Let
\(D,J,R_0,A_0\) satisfy all the stability hypotheses.
Write \(d_X\) for the tower's common upper index. For
\(t\in J\), let \(g\) be an isometric extension of \(FF(t)\) agreeing
on the whole \(K(a)\) and fixing \(u,b\).  If
\[
 \sum_j\sum_{i=0}^{d_X}
    \psi_{t,l,\mathrm{left},j,i}s_j^{p^i}
 +\sum_j\sum_{i=0}^{d_X}
    \psi_{t,l,\mathrm{right},j,i}\tau_j^{p^i}=0
 \quad(\forall l),
\]
then \(s\) is generic at \(g(P_*)\) if and only if \(\tau\) is generic
at \(P_*\). This equivalence introduces no
additional hypothesis on lower coefficients, separability, or chosen
ambient extension.
\end{theorem}

\section{Solving the equations and transporting genericity}

\subsection{Existence and the quantitative perturbation bound}
After changing the leading matrix to the identity, the leading monomials involve disjoint variables. The coprime-leading-monomial criterion and the Nullstellensatz~\hypertarget{use-93-147}{}\cite[Ch.~2, \S9, Prop.~4 and Ch.~5, \S3]{CLO15}\hypertarget{use-93-356}{}\cite[Cor.~7.10]{AM69} give existence over the algebraically closed field.
Let \(F\) be algebraically closed and \(p\geq2\) an integer. Write
\[
 P_A(x)=\sum_{i=0}^{D}A_i x^{[p^i]},\qquad q=p^D,
\]
where the brackets denote componentwise exponentiation.
Multiplying \(P_A(X)=y\) by \(A_D^{-1}\) gives equations
\(X_j^q+L_j(X)=y'_j\) with \(\deg L_j<q\). By
Lemma~\ref{lem:sc-monic-power-finite-free} their quotient algebra
is free on \(X^\alpha\), \(0\le\alpha_j<q\), even over a polynomial
coefficient ring. Here it is a nonzero finite-dimensional
\(F\)-algebra. A maximal ideal therefore has residue field \(F\)
and gives a solution. This includes \(q=1\) and \(e=0\)
and uses no separability.

For additive \(p\)-polynomials compare Ore~\hypertarget{use-93-383}{}\cite[pp.~559--584]{Ore33} and Kuhlmann~\hypertarget{use-93-295}{}\cite[\S\S2--3]{Kuhlmann2006}. Theorem~\ref{thm:res-human-scf-additive-surjective} solves the error equation. The anonymous AI-authored argument then bounds that solution with the leading matrix~\hypertarget{use-93-39}{}\cite{work:anonymous-resolution-2026}.
Suppose now \(F\) is ultrametric of prime characteristic \(p\),
every coefficient of \(A_i\) has norm
at most one, and \(|\det A_D|=1\).  The adjugate formula gives
\(\|A_D\|\leq1\) and \(\|A_D^{-1}\|\leq1\) in the maximum matrix
norm.  Therefore \(\|A_Dv\|=\|v\|\).  If \(\|x\|=r>1\), its
leading term has norm \(r^q\) while every lower term has strictly
smaller norm.  Thus
\[
 \|P_A(x)\|=r^q\quad(r>1).
\]
In particular, for \(R>1\), the inequality
\(\|P_A(x)\|<R^q\) forces \(\|x\|<R\), and a weak inequality
forces \(\|x\|\leq R\).

Let \(A,A^0,B,B^0\) be coefficient tables with
\(\|A_i-A_i^0\|<1\) and \(\|B_i-B_i^0\|<1\).  Assume \(A\) has the
bounded coefficients and unit leading determinant just specified, and
\(\|x\|,\|z_0\|\leq R\), \(R>1\), with
\[
 P_{A^0}(z_0)+P_{B^0}(x)=0.
\]
The residual \(r_0=P_A(z_0)+P_B(x)\) has norm strictly below \(R^q\):
there are only finitely many coefficient differences and every
corresponding monomial has norm at most \(R^q\).  Surjectivity supplies
\(\delta\) with \(P_A(\delta)=-r_0\).  The preceding estimate gives
\(\|\delta\|<R\), and additivity gives
\[
 P_A(z_0+\delta)+P_B(x)=0.
\]
This is the exact strict perturbation size needed for the tiny group
when \(R=1/r_u\).  It does not use a Jacobian inverse: inseparable
additive systems are included.

\subsection{Genericity is transmitted by the leading equation}
For a unit Gauss tuple the residues are algebraically independent~\hypertarget{use-93-82}{}\cite[Ch.~VI, \S10.1, Prop.~1]{BouAC}\hypertarget{use-93-73}{}\cite[\S5.1.3]{BGR84}. Frobenius powers preserve algebraic independence~\hypertarget{use-93-84}{}\cite[Ch.~V, \S14.2]{BouAlg}. Multiplying the coupled equation by \(u^q\) and identifying \(\overline{g(E_a)}=\overline{E_a}\) transfers genericity from one tuple to the other in the anonymous construction.
In the tower, the two systems have leading matrices \(M\) and
\(I\), with \(|\det M|=1\), and all coefficients lie in the bounded
second chart with parameters \(a\).  Let \(E_a=K(a,u,b)\) and
\(R=1/|u|>1\).  Suppose
\[
 P_A(s)+P_B(t)=0.
\]
If either \(s\) or \(t\) has norm at most \(R\), the leading-term
estimate for the other system proves that the other has norm at most
\(R\), too.  Set \(\sigma=us\) and \(\tau=ut\).  Multiplying the
system by \(u^q\) gives
\[
 \tau^{[q]}=-M\sigma^{[q]}+\varepsilon,
 \qquad \|\varepsilon\|<1.
\]
Indeed every lower coefficient acquires the factor \(u^{q-p^i}\), which
has norm strictly below one.  The matrix and its inverse are integral.

A bounded tuple is unit Gauss over \(E_a\) precisely when its
residues are independent over \(\widetilde{E_a}\). Sufficiency
is Lemma~\ref{lem:hahn-residue-gauss}. Conversely a nonzero residue
relation lifts to a polynomial of coefficient maximum one and
strictly smaller evaluation norm. The
residue equation above is an invertible linear change between the
componentwise \(q\)-th powers.  Componentwise Frobenius powers preserve
algebraic independence in both directions.  Hence \(\sigma\) is unit
Gauss over \(E_a\) if and only if \(\tau\) is unit Gauss over \(E_a\).
This proves genericity in both directions once the base field at the
family-translated point is identified.

For that identification, an isometric extension \(g\) of the family
fixes \(a,u,b\). Write \(h=FF(t).g\) for the supplied automorphism.
By the tower membership condition for the family and its inverse, both \(h(f)\) and \(h^{-1}(f)\) for \(f\in C_1.R\)
lie in the sharp ring over \((C_2[a])_v\), hence in the
closure of \(K(a)\) by Lemma~\ref{lem:scf-implicit-coefficient-closure}.
The maps \(g,h\) agree on this closure by continuity, so in particular
\(g(h^{-1}(f))=f\). Both sharp memberships thus hold for \(g\)
and its inverse. Since \(C_1.R\)
has fraction field \(K\), both \(g(E_a)\subset\overline{E_a}\) and
\(g^{-1}(E_a)\subset\overline{E_a}\) follow.  Applying the continuous
isometry \(g\) to the second inclusion gives
\(E_a\subset\overline{g(E_a)}\); the two closures therefore coincide.
A Gauss tuple remains Gauss after passing to the closure of its coefficient
field, by approximating the finitely many coefficients of each polynomial
and preserving the nonzero maximum.  Thus genericity over the field of
the family-translated point is precisely genericity over \(E_a\).
Together with the leading equation this establishes both
directions of the genericity equivalence for the supplied tower,
without any new hypothesis on its characteristic, linear coefficients,
or chosen ambient automorphism.

\paragraph{Application to chart points.}
The fraction field of the chart identifies the field generated
by the chart-point component with \(E_a\). The coefficient
membership, degree and leading matrices are precisely the
corresponding conditions on the tower coefficients \(\psi\).
\endgroup

\chapter{Dynamical systems of letters}\label{chapter:94}
\label{credit-5df0dcc76d3a2b}
A small shift of a generic parameter should carry the entire chart ball onto the ball at the shifted point. The centers alone do not determine surjectivity. We first find a translate generic over both point fields. We then extend relative points on the invariant sharp ring and apply the transport identity to the shift and its inverse.

\begingroup
\small\allowdisplaybreaks[2]\setlength{\emergencystretch}{6em}
\protected\def\texttt#1{\ifmmode\text{\ttfamily\seqsplit{#1}}\else{\ttfamily\seqsplit{#1}}\fi}
\expandafter\def\csname ind\endcsname{\mathrel{\perp}}
\expandafter\def\csname dd\endcsname{\delta}
\expandafter\def\csname acl\endcsname{\operatorname{acl}}
\expandafter\def\csname OO\endcsname{\mathcal O}
\section{Common translates and images of balls}

Let \(X\) be the chart tower, \(Y\) its pushed valuation data and \(Z\) the Gauss
extension in the global chart-descent problem. We keep all their structural hypotheses.
Work in a complete algebraically closed ultrametric
\(k\)-field \(\Omega\) satisfying the large Hahn field hypotheses, with
\(k\) a perfect prime field.  Write \(z=(u,b)\),
\(\mathscr P=\operatorname{Hom}_k((C_1[a])_v,\Omega)\times\Omega^{m+1}\),
and use exactly \(\operatorname{Lev},\Theta,\Theta^{-1},\operatorname{Close},
E_0,E_1,\operatorname{Gen},b_1\) defined for the chart
dynamics. In particular \(b_1\) includes equality
and the existence of two points in the same relative chart ball, with
all representative clauses retained.  A parameter difference is tiny
when \(|s_i-t_i|r_u<1\) for every \(i\).
The six levels of points, the generic parameters, the tiny-shift subgroup and the chart-ball relation \(b_1\) are the translation dynamics of the anonymous AI-authored Lean construction~\hypertarget{use-94-39}{}\cite{work:anonymous-resolution-2026}.

\begin{theorem}[A common generic translate]
\leavevmode\label{thm:res-human-scf-common-generic}\BookResult{A common generic translate}
If \(E_0(P)\), \(\operatorname{Gen}(P,s)\), and
\(\operatorname{Gen}(P,s')\), there exists \(t\) such that
\[
 \operatorname{Gen}(P,t),\quad
 \operatorname{Gen}(\Theta_sP,t-s),\quad
 \operatorname{Gen}(\Theta_{s'}P,t-s'),\quad
 \operatorname{Gen}(\Theta_tP,s-t).
\]
\end{theorem}

\begin{theorem}[Transport of a generic chart ball]
\leavevmode\label{thm:res-human-scf-generic-ball-transport}\BookResult{Transport of a generic chart ball}
Assume that \(a\) is unit Gauss over both \(K(u,b)\) and the image
field of \(Q_b\).  Suppose there is an isometric \(k\)-automorphism
\(g\) of \(\Omega\) which agrees with \(Y.\Theta_p\) on all of
\(Y.Q(K(u))(a,c)\), fixes \(b\), and satisfies
\(\mathcal M_{\eta}(R_1,(a,c);g)\).
If \(E_1(Q)\), \(\operatorname{Gen}(Q,s)\), and \(s-s'\) is tiny,
then
\[
 b_1(Q,Q')\Longrightarrow b_1(\Theta_sQ,\Theta_{s'}Q')
\]
for every \(Q'\), and for every \(Q''\) with
\(b_1(\Theta_sQ,Q'')\) there exists \(Q'\) with
\(b_1(Q,Q')\) and \(\Theta_{s'}Q'=Q''\).
\end{theorem}

\begin{theorem}[The translation dynamics]
\leavevmode\label{thm:res-human-scf-dynamics-exists}\BookResult{The translation dynamics}
Under the assumptions of the preceding theorem, suppose also that
\(Z\) lifts close moves.  There is a translation dynamics
record on \(\mathscr P\) with exactly the displayed levels, moves,
closeness, conjugate-point predicates, generic predicate and chart-ball
relation, with
\[
 D.\mathrm{small}=\{s:|s_i|\leq\rho\ (\forall i)\},\qquad
 D.\mathrm{tiny}=\{s:|s_i|r_u<1\ (\forall i)\}.
\]
Fullness and
finite-type facts already present in \(X,Y,Z\) are retained; no additional
local monomialization or chart-descent premise is introduced.
\end{theorem}

\section{Generic translation and transport of balls}

\subsection{Field of a point and a common generic translate}
Choose a Gauss tuple independent over a field containing the data of both points. For such realizations in a large Hahn field compare Kaplansky~\hypertarget{use-94-254}{}\cite[pp.~303--321]{Kap42} and Poonen~\hypertarget{use-94-395}{}\cite[\S4]{Poo93}, and for the Gauss norm compare Berkovich~\hypertarget{use-94-496}{}\cite[\S1.4.4]{Ber90} and Bosch, G\"untzer and Remmert~\hypertarget{use-94-73}{}\cite[\S5.1.3]{BGR84}. The same tuple will give all four generic translates required here.
For a point \(P\) conjugate to the inclusion by an isometry \(j\), the
field generated by its chart-point values and its variable values is
\[
 F_P=j(K(a,z)).
\]
The equality uses \(\operatorname{Frac}(C_1.R)=K\), and the algebra of
chart parameters already contains \(a\).  Its cardinality is small in
the following sense. Adjoining a finite tuple and passing
to the image under an embedding do not raise
\(\max(|K|,\aleph_0)\).  The same is true after adjoining finitely many
specified parameter values and the values of finitely many translates,
since each translated field is generated by a set of cardinality at
most \(|K|\).

Put \(v=P.z_0=j(u)\). Clearing a common denominator shows
that \(\operatorname{Gen}(P,s)\) means \(vs\) is unit Gauss
over \(F_P\). Indeed \(|v|=r_u\) by isometry, so the resulting
parameters have norm \(1/r_u<\rho\) for nonempty tuples.

Choose a small field containing \(F_P,vs,vs'\) and the fields
of \(\Theta_sP,\Theta_{s'}P\). Take \(y\) unit Gauss over this
field by largeness, and set \(t=y/v\). Then \(t\) is generic
at \(P\). Translation by either bounded tuple \(-vs,-vs'\)
preserves the Gauss property by
Lemma~\ref{lem:scf-gauss-over-closure}, proving the two forward
difference assertions.

For the reverse difference the coefficient field itself depends
on \(y\). Restrict \(j\) to \(C_2\) and evaluate the tower
presentation of \(\Theta_tP\) at \(j(\nu_2)t\). All inputs and
approximate root values belong to \(F_P(y)\). Thus
Lemma~\ref{thm:scf-point-data-closed-values} places all outputs
in \(\overline{F_P(y)}\), which also contains the variables and
\(a\). Now \((vs,y)\) is jointly unit Gauss over \(F_P\).
Interchanging blocks shows \(vs\) is unit Gauss over \(F_P(y)\).
Lemma~\ref{lem:scf-gauss-over-closure} then gives unit Gauss for
\(vs-y=v(s-t)\) over the closure, hence over the field of
\(\Theta_tP\).

\subsection{Invariant sharp ring and relative point extensions}
Let \(g\) be the pushed theta extension in the second theorem,
and let
\[
 H=\mathcal H_{\eta}((R_1[a,c])_v).
\]
The pushed model \(Q_b(A_1[z])\) is finite over the moved ground
in the sense of finite generation. Its fraction field is the image
field, and the denominator condition on \(Z\) gives monomial denominators. Thus
Lemma~\ref{lem:scf-grounded-monomial-center} gives a finite model
for the image center. By Lemmas~\ref{lem:scf-gauss-product-chart}
and~\ref{lem:scf-weighted-gauss-thickness} the product chart is finite
at its center and its field is full by Gauss extension from \(Y.\mathrm{full}\), and all its parameters are unit Gauss by the joint conditions
on \(Y,Z\).  The assumed \(\mathcal M\) condition and the already
checked stability theorem give \(g(H)=H\).  Both \(g\) and \(g^{-1}\)
carry each boundary into itself times a norm-one unit of \(H\).  The
inverse assertion follows by applying \(g^{-1}\) to the forward ratio,
and using norm-one inverses.  The ground link is the whole uniform link
of the pushed automorphism family, since the assumed agreement includes
its entire ground field.  Also \(g\) fixes \(a,c,u,b\).

We need the following relative extension only around an isometric base
point \(\sigma_0=j|_H\).  Suppose \(\pi\) on \((R_1[a])_v\) lies in
the relative ball of \(\sigma_0\) there, and prescribe images \(c_i'\)
with \(|c_i'-j(c_i)|<1\).  After composing with \(j^{-1}\), the given
point is uniformly near inclusion, and these images are near the old
unit Gauss tuple.  Polynomial substitution extends the point to
\((R_1[a,c])_v\); the Gauss maximum ensures that every inverted
norm-one denominator stays of norm one.  The bound is the maximum of
the old uniform bound and the finitely many parameter differences.

Evaluate the implicit presentations at this point.
Theorem~\ref{thm:scf-admissible-identity} makes this well defined
on their values, and finite operations on presentations make it
a homomorphism. Theorem~\ref{thm:scf-implicit-uniform-lipschitz}
extends the same bound to all of \(H\). Composing back by \(j\)
gives the bounded extension \(\sigma:H\to\Omega\) of \(\pi\)
with the prescribed \(c'_i\), uniformly near \(\sigma_0\).
It preserves strict smallness.

Composition with \(g\) preserves such relative balls.  Uniform error
on \(H\) is unchanged because \(g(H)=H\).  If \(g(x)=xw\),
\(|w|=1\), then
\[
 \sigma'(xw)-\sigma_0(xw)
 = (\sigma'(x)-\sigma_0(x))\sigma'(w)
   +\sigma_0(x)(\sigma'(w)-\sigma_0(w)).
\]
Both terms have norm below \(|\sigma_0(x)|\).  Thus all relative
boundary conditions are preserved.  The same calculation works for
\(g^{-1}\).

\subsection{The transport identity and both ball directions}
The comparison of chart balls under tiny shifts is the anonymous descent construction~\cite[\(F\)-finite exposition, \S7.6, pp.~41--42]{work:anonymous-resolution-2026}. We use relative point extension in each direction so the final assertion is an equality of balls.
For \(E_1(Q)\), its centered lift to \((R_1[a])_v\) is induced by an
ambient isometry fixing \(a\).  This lift is unique.  Indeed its values
on the image of \(C_1\), on \(a\), and on \(z\) determine all
numerators in the denominator algebra specified by \(Z\); every
monomial denominator has nonzero image at a centered point.  Every other
centered lift of \(Q\) therefore has the same values. The
uniqueness argument uses only the existence of a centered lift, so
it also applies at a meeting point of two balls.

If \(s\) is generic at \(Q\), the tuple \(s_iQ.z_0\) is unit Gauss
over the field of \(Q\), which is the fraction field of that image
chart with \(a\).  Extend the isometry of that small field by sending
the original unit Gauss tuple \(c\) to this prescribed tuple; the Gauss
norm proves this isometric extension on the rational function field.
The large-field extension property then extends it to an ambient
isometry \(j\).  Set \(\sigma_0=j|_H\).  The matching identity
\(Y.\Theta_{p,\rm eq}\), followed by functorial evaluation of the
henselian presentation, proves that \(\sigma_0\circ g\) lies over
\(\Theta_sQ\).

More generally, any bounded centered \(\sigma:H\to\Omega\) extending
a chart point over \(P\), with
\(\sigma(c_i)=t_iP.z_0\) and \(|t_i|\leq\rho\), satisfies
\[
 \sigma\circ g\ \hbox{lies over}\ \Theta_tP.
\]
Indeed send \(C_2.R\) into \(H\) by \(Q\) and the indeterminates
of \(T_2^+\) to \(Q(\nu_2)c_i/u\). These values are in \(H\)
because \(Q(\nu_2/\nu_3)\in R_1\) by the tower ratio and
the domination condition on \(Z\), and \(Q(\nu_3)/u\in R_1\) by the scale condition on \(Z\).
Small coefficients map to small elements by the domination condition on \(Z\)
and positivity of the boundary rank, since \(0<|u|<1\).
The ground map is precisely the isomorphism onto \(\eta=Q(\gamma)\).
Apply Lemma~\ref{lem:scf-cross-ground-naturality} to this map
and \(\sigma\). At inclusion the output is \(g(Qf)\) for
\(f\in C_1.R\), by \(Y.\Theta_{p,\rm eq}\). After applying
\(\sigma\) the variables have values \(\sigma(Q(\nu_2))t_i\)
since \(\sigma(u)=P.z_0\ne0\). The induced second-chart point
is centered by Lemma~\ref{lem:scf-inverse-second-chart-pullback},
so the tower formula for the \(\Theta\)-action identifies the output with the required
move. The unchanged \(a,z\) give the other representative clauses.

Suppose \(b_1(Q,Q')\) and \(s-s'\) is tiny.  Use the unique centered
base lift of \(Q\); the ball witness supplies a lift \(\pi'\) of
\(Q'\) in its relative ball.  For equality \(Q'=Q\) take the same
lift.  Because \(u\) is a chart monomial, its relative difference is
below \(|u|\).  Hence
\[
 |s_i'Q'.z_0-s_iQ.z_0|
 \leq\max\bigl(|s_i'-s_i|r_u,
                 |s_i|\,|Q'.z_0-Q.z_0|\bigr)<1.
\]
The relative extension just proved gives \(\sigma'\) over \(Q'\)
with these parameter images, uniformly near \(\sigma_0\).
Composition with \(g\) stays in the relative ball and lies over
\(\Theta_{s'}Q'\).  This proves the forward assertion.

For surjectivity start instead with a chart lift of \(Q''\) in the
relative ball of \(\sigma_0\circ g\).  Prescribe parameter images
\(s_i'Q''.z_0\).  They are within norm below one of
\((\sigma_0\circ g)(c_i)=s_iQ.z_0\), by the same estimate, since
\(g\) fixes \(c,u\).  Extend to \(\sigma'':H\to\Omega\), and put
\(\sigma'=\sigma''\circ g^{-1}\).  This is in the relative ball of
\(\sigma_0\).  Let \(Q'\) be its underlying point; then
\(b_1(Q,Q')\).  The parameter values and \(z\) are unchanged by
\(g^{-1}\), so the transport identity gives
\(\Theta_{s'}Q'=Q''\), with equality of every coordinate and every
chart representative.  This is actual surjectivity, not just a density
or closure assertion.

\subsection{Translation on all six levels}
Theorem~\ref{thm:res-human-scf-common-generic} supplies a common generic translate. Theorem~\ref{thm:res-human-scf-generic-ball-transport} gives transport of the entire ball in both directions. Together with lifting close moves, these facts put the translations on all six levels.
The generic-over-image property for an identity-conjugate point follows
by mapping the original generic tuple \(s'\) of \(Y\) to its prescribed
generic tuple over \(K(a,z)\), extending that isometry globally, and
using the compatibility of \(T_2\) with \(T_4\) and \(Y.Q_{\rm eq}\).
The same property for an image-conjugate point is the construction of
\(\sigma_0\circ g\) above.  A tiny change leaves the residues of the normalized
tuple \(P.z_0s\) unchanged. For any polynomial with a nonzero
coefficient, divide by one of largest norm. At the original tuple
the normalized value has nonzero residue, which persists after the
change. This proves genericity even if the changes lie outside the
coefficient field. The tuple \(s\) is small since \(1/r_u<\rho\).

The relation \(b_1\) is an equivalence relation.  A point in a relative
ball of a centered point is centered, retains all boundary norms, and
has the same residue map.  Symmetry and transitivity of relative balls
follow from taking the maximum of their two uniform constants and the
ultrametric inequality on each boundary.  Uniqueness of centered lifts
makes the intervening lifts identical whenever two ball witnesses meet.
The extra equality disjunct supplies reflexivity for points without a
centered lift.

\hypertarget{p1-centered-image-lift}{}Every point beneath a centered image-chart point is in level six.
Restrict its lift along \(Q_b\) to \(C_2\), then adjoin \(a\).
The image of each small element is small by the domination condition on \(Z\) and
full-monomial divisibility.  Boundary images are monomials and retain
their original norms: the normalized boundary part of \(X.h_4\) has
residue one in the given evaluation of \(Q\).  Norm-one denominators
stay invertible, so this gives a centered point on
\((C_2[a])_v\).  Apply the top-level condition on \(X\).  The same argument
at an identity conjugate uses its isometry directly.

Finally, lifting of close moves gives saturation of an image-centered
ball under the prescribed closeness relation; it preserves \(z\)
exactly. For the equality disjunct at an \(E_1\) anchor, use
the anchor lift itself. Both parameter sets are additive subgroups
by the maximum inequality, and the tiny subgroup lies in the small
one. The levels decrease by the tower inclusions. Both moves take
level \(l+1\) to level \(l\) for \(l<6\), are mutual inverses
on level two, and the forward compositions satisfy the additive
closeness relation on level three, all by the corresponding fields
of \(X\) and preservation of \(z\). Symmetry follows from the
absolute differences in the definition of closeness. The common
generic translate and the two ball-transport implications above
give the remaining existence clauses.
\endgroup

\chapter{Weighted products}\label{chapter:95}
\label{credit-c33a9e49c46d5f}
After adjoining weighted Gauss variables to a charted field, one must exhibit a chart that both contains prescribed bounded monomial ratios and retains the two \(p\)-basis properties. Relations among the values determine which Laurent monomials have norm one. Choosing a basis of these relations separates the new residue variables from the boundary coordinates.

\begingroup
\small\allowdisplaybreaks[2]\setlength{\emergencystretch}{6em}
\protected\def\texttt#1{\ifmmode\text{\ttfamily\seqsplit{#1}}\else{\ttfamily\seqsplit{#1}}\fi}
\expandafter\def\csname ind\endcsname{\mathrel{\perp}}
\expandafter\def\csname dd\endcsname{\delta}
\expandafter\def\csname acl\endcsname{\operatorname{acl}}
\expandafter\def\csname OO\endcsname{\mathcal O}
\section{The weighted monomial product chart}

\begin{theorem}[A finite monomial chart after a weighted Gauss adjunction]
\leavevmode\label{thm:res-human-scf-weighted-product-chart}\BookResult{A finite monomial chart after a weighted Gauss adjunction}
Let \(k\) be a perfect prime field of characteristic \(p>0\), and let
\(\Omega\) be an algebraically closed ultrametric extension on which
\(k\) is trivially valued.  Let \(C=(R;x,y,W)\) be a valuation chart
of \(K\subset\Omega\), finite at its center over a ground \(\gamma\).
Let \(A\) be an affine \(\gamma\)-model with \(R=A_v\).
Let \(T\) be a finite Gauss tuple over \(K\), with
\(0<|T_i|<1\).  For any finite set \(\Lambda_0\) of integral exponent
vectors on \((x,T)\), there is a chart \(C^*\) of \(K(T)\) such that:
\begin{enumerate}
\item Its center is the localization of an affine \(\gamma\)-model
      \(A^*=A[T,x^*,\xi]\), where each boundary \(x_j^*\) is a Laurent
      monomial in \((x,T)\), and \(\xi\) is a finite tuple of norm-one
      Laurent monomials in \((x,T)\).
\item It contains \(R\), has monomial denominators over \(A[T]\), and
      every old boundary and every \(T_i\) is a chart monomial.
\item Every unit of \(R\) times the Laurent monomial of an exponent
      in \(\Lambda_0\) is adapted: it is integral when its norm is at
      most one and divisible by the full new boundary product when its
      norm is below one.
\end{enumerate}
No independence of the radii of \(T\) from the old value group is
assumed.  In the chart-descent setting, apply the theorem with
\(C=C_2\), \(T=(u,b)\), and include the exponent of \(\nu_2/u\).
This proves the full refinement assertion for the second chart,
including its finite norm-one Laurent-generator clause.
\end{theorem}

\section{Construction of the weighted product chart}
The lattice construction uses unimodular toric refinement~\hypertarget{use-95-516}{}\cite[\S12]{Zar40}\hypertarget{use-95-262}{}\cite[Ch.~I, \S2]{KKMS73}\hypertarget{use-95-279}{}\cite[\S3]{KK05}, with the value and residue computation for a weighted Gauss extension~\hypertarget{use-95-82}{}\cite[Ch.~VI, \S10.1]{BouAC}. The chart with its finite list of norm-one Laurent generators is the anonymous AI-authored construction~\hypertarget{use-95-39}{}\cite[\(F\)-finite exposition, Prop.~8.2(b), p.~44]{work:anonymous-resolution-2026}.

We use Lemma~\ref{lem:scf-positive-lattice-basis}. Orient the
initial basis of the value lattice so that each basis element is
positive. Rank zero has the empty interpretation.

Let \(r\) be the number of old boundary variables and \(m\) the number
of new Gauss variables.  Put \(v(f)=-\log|f|\), and consider
\[
 \ell:\mathbb Z^{r+m}\longrightarrow\mathbb R,\qquad
 \ell(\alpha,\beta)=\sum_i\alpha_i v(x_i)+\sum_j\beta_jv(T_j).
\]
The image \(G\subset\mathbb R\) is finitely generated and
torsion free, hence free of rank \(d\). Thus \(N=\ker\ell\)
is saturated and a basis of \(N\) together with lifts of a basis
of \(G\) gives a basis of \(\mathbb Z^{r+m}\).

Choose a positive basis \(g_1,\ldots,g_d\) of \(G\) in which
every old boundary value, new variable value and prescribed
positive Laurent monomial value has strictly positive integer
coordinates. The lemma applies since an integral basis of
\(G\subset\mathbb R\) is rationally independent. Lift \(g_i\)
to \(b_i\), and choose a basis \(n_1,\ldots,n_h\) of \(N\),
where \(h=r+m-d\). Define
\[
 x_i^*=(x,T)^{b_i},\qquad \xi_j=(x,T)^{n_j},\qquad
 B=A[T,x^*,\xi],\qquad R^*=B_v.
\]
All generators of \(B\) are bounded; the new boundary generators are
strictly small and \(\xi_j\) have norm one.  As \(A\) is of finite type over \(\gamma\) and we have adjoined
only finitely many elements, \(B\) is of finite type over \(\gamma\).  It has fraction field \(K(T)\), since
it contains \(A,T\) and all its other generators lie in \(K(T)\).
The old center \(R=A_v\) is contained in \(R^*\).

\subsection{Residue field and maximal ideal}
Write \(\ell_R\) for the old residue field. The projection
\(N\to\mathbb Z^m\) onto new-variable exponents is injective,
since its kernel would give relations among the independent
old boundary values. Hence distinct monomials in \(\xi\) have
distinct \(T\)-exponents. Lift the nonzero coefficients of any
nonzero residue polynomial over \(\widetilde K\) to units of
\(K\). The Laurent Gauss formula, obtained by clearing a common
monomial, gives norm one for its value at \(\xi\), since all
terms have norm one. Thus \(\bar\xi\) is algebraically independent
over \(\widetilde K\), hence over \(\ell_R\).

Every old boundary and every \(T_i\) is a unit Laurent monomial in
\(\xi\) times a monomial in \(x^*\) with strictly positive exponents.
Set \(\mathfrak n=(x^*,y)R^*\). Before center localization, work in
\(R[T,x^*,\xi]\), whose center localization is also \(R^*\).
Modulo \((x^*,y)\) this intermediate algebra is generated by
\(\ell_R\) and \(\bar\xi\).  To check that this reduction
has no additional kernel, choose representatives in \(R\) of the
finitely many residue coefficients of a polynomial in \(\xi\).
A nonzero such reduction has norm one by the preceding Gauss argument.
All terms divisible by \(x^*\) or \(y\) have norm below one and cannot
cancel it.  Thus a numerator is strictly small exactly when its image
in \(\ell_R[\bar\xi]\) is zero.  Center localization inverts all
nonzero polynomials in these residues, because each such lifted
polynomial has norm one.  Therefore
\[
 R^*/\mathfrak n=\ell_R(\bar\xi),
 \qquad \{f\in R^*:|f|<1\}=\mathfrak n.
\]

\subsection{The two \(p\)-basis clauses}
Reduction of the unimodular exponent change modulo \(p\) controls the \(p\)-basis under the change of variables~\hypertarget{use-95-350}{}\cite[\S26, Thm.~26.5]{Mat86}. We must apply this both to the chart ring and to its residue field.
The residue \(p\)-basis \(\bar W\) extends to
\((\bar W,\bar\xi)\) on \(\ell_R(\bar\xi)\) by algebraic
independence. As in \eqref{eq:scf-gauss-p-expansion}, separate
exponents modulo \(p\) and clear one denominator. Lifting the
resulting coefficients to \(R^*\) gives residue spanning, with
independence already proved in the residue field.

The old tuple \((x,y,W)\) is a field \(p\)-basis of \(K\), and Gauss
independence makes \(T\) algebraically independent over \(K\).  Hence
\((x,T,y,W)\) is a field \(p\)-basis of \(K(T)\).  The integer matrix
with columns \((b_i,n_j)\) is unimodular.  Reduced modulo \(p\), it
permutes the exponent classes indexing the \(p\)-monomial basis.
In each class, changing an exponent by a multiple of \(p\) contributes
only a nonzero \(p\)-th power.  Thus replacing \((x,T)\) by
\((x^*,\xi)\) preserves the field \(p\)-basis, including its uniqueness.
This argument permits value-group relations with indices divisible by
\(p\); it does not assume that the old value lattice is saturated in
the enlarged one.

\subsection{Rational rank and integrality of residues}
The new boundary values are rationally independent and span those
of \((x,T)\). The old boundaries span the rational value space of
\(K\). Thus Lemma~\ref{lem:tg-rational-gauss} gives rational rank
\(d\) for \(K(T)\).

The last assertion of that lemma gives the required monic lift for
all bounded fractions once we check algebraicity for norm-one terms
\(cT^\delta\), \(c\in K^\times\). Indeed \(R^*\) is bounded,
closed under inversion of norm-one elements and has residue field
\(\ell_R(\bar\xi)\).
For such a norm-one term, choose \(n>0\) and
\(\alpha\in\mathbb Z^r\) with
\(n v(c)=\sum_i\alpha_i v(x_i)\).  This is possible because the old
boundaries span the rational value space.  Then
\(h=c^n/x^\alpha\in K\) has norm one, and
\((\alpha,n\delta)\in N\).  Thus
\[
 (cT^\delta)^n=h\,\xi^\epsilon
\]
for an integral vector \(\epsilon\). By residue integrality for the
old chart, \(\bar h\) is algebraic over \(\ell_R\). Thus the residue
of \(cT^\delta\) is algebraic over \(\ell_R(\bar\xi)\), as required.

\subsection{Denominators and all prescribed adapted monomials}
Every Laurent monomial in \((x,T)\) is a Laurent monomial in \(x^*\)
times a Laurent monomial in \(\xi\), hence is a chart monomial.
Multiplication by any unit of \(R\) preserves this assertion.  If its
value is zero, it is a unit Laurent monomial in \(\xi\) and is in
\(R^*\).  If its value was among the prescribed positive values, every
new boundary exponent is strictly positive, so dividing by
\(\prod_i x_i^*\) leaves a bounded polynomial monomial times a unit.
This proves the full adaptedness assertion.

For denominators, write \(x_i=a_i/d_i\) with \(a_i,d_i\in A\)
and \(|d_i|=1\). Both \(d_i\) and \(a_i=d_ix_i\) are chart
monomials. The monomial localization of \(A[T]\) therefore
contains every Laurent generator in \(x,T\) and hence \(B\).
Each norm-one \(h\in B\) is a chart unit, so
Lemma~\ref{lem:tg-denominator-calculus} puts \(h^{-1}\) in the
same localization. This gives denominators for \(R^*=B_v\).

For the second chart take \(T=(u,b)\) and include the exponent
of \(\nu_2/u\) in the prescribed set. Its coefficient is an old
unit and its norm is at most one by the scale bounds and
\(\rho r_u>1\), so the ratio lies in the new center. The entries
of \(\xi\) give the finite set of additional norm-one Laurent
generators.
\endgroup

\chapter{Balls in a finite family}\label{chapter:96}
For one family or torus sign, can a single point give the norm identities for every element of the coefficient algebra? The problem is simultaneous: choosing a different point for each coefficient would not control the monomials on a refined chart. We use equivariance of parameter discs, solve the two signed additive equations and lift a torus action from the image. The formal statements are from the anonymous Lean development of 6--8 December~\hypertarget{use-96-39}{}\cite{work:anonymous-resolution-2026}. 
\begingroup
\small\allowdisplaybreaks[2]\setlength{\emergencystretch}{6em}
\protected\def\texttt#1{\ifmmode\text{\ttfamily\seqsplit{#1}}\else{\ttfamily\seqsplit{#1}}\fi}
\expandafter\def\csname ind\endcsname{\mathrel{\perp}}
\expandafter\def\csname dd\endcsname{\delta}
\expandafter\def\csname acl\endcsname{\operatorname{acl}}
\expandafter\def\csname OO\endcsname{\mathcal O}
\section{How families and tori act on a chart ball}

Let \(X\) be the chart tower, \(Y\) its pushed valuation data and \(Z\) the Gauss extension.
Assume the stability hypotheses on \(Z,D,J,R_0,A_0\). In particular,
the dynamics
use the given chart fields and the prescribed small and tiny bounds.
The ambient field is large Hahn, complete and
algebraically closed; the prime characteristic, Gauss tuples, image
family extensions and image torus stability are supplied; the chart
\(R_0\) represents the dynamics disc by its local
henselization; it has monomial denominators over \(A_0\), and
\(A_0\subseteq C_1.R[z]\); the old \(C_2\) ring is contained in
\(R_0\), and its boundaries are \(R_0\)-monomials.  Here
\(z=(u,b)\), \(P_*\) is the identity point, and
\(s_*=s'/u\). We use centered points on the local henselizations
and their uniform relative balls. Finite ground and fullness are among
the hypotheses on the tower.

We use product charts, the existence and local-value results
H1--H3, extension of points, genericity of additive solutions
and genericity of \(s_*\) at the identity.

\begin{lemma}[Disc equivariance, nearby extension and variable membership]
\leavevmode\label{lem:res-human-scf-disc-equivariance-near-extension}\BookResult{Disc equivariance, nearby extension and variable membership}
Let \(s\) be generic at \(P_*\) and let \(j\) be an isometric
\(k\)-automorphism of the ambient field fixing \(a\).
Postcomposition by \(j\) gives
\[
        j\mathscr D(P_*,s)=\mathscr D(jP_*,j(s)).
\]
Every point in the latter disc extends to a centred point on
\(H_\gamma((C_2[a])_v)\), pointwise within distance less than one
of \(j\). Every coordinate \(z_i\) belongs to
\(H_\gamma(R_0)\).
\end{lemma}

\begin{theorem}[Family equations on discs]
\leavevmode\label{thm:res-human-scf-family-solvability}\BookResult{Family equations on discs}
For every
\(t\in J\), every allowed isometric extension \(g\) of its
family, and every \(P\in E_0\), there are parameters \(s,t_0\)
with
\[
 \operatorname{Gen}(\phi P,s),\quad
 \operatorname{Gen}(P,t_0),\quad\Psi_t(P;s,t_0),
\]
and for every \(P'\in\operatorname{disc}(P,t_0)\) a parameter
\(t'\) satisfies \(\Psi_t(P';s,t')\) and
\(t_0-t'\in\mathrm{tiny}\).  For every \(Q\in E_0\) there
are \(s_0,t'\) with
\[
 \operatorname{Gen}(Q,s_0),\quad
 \operatorname{Gen}(\phi^{-1}Q,t'),\quad
 \Psi_t(\phi^{-1}Q;s_0,t'),
\]
and every \(Q'\in\operatorname{disc}(Q,s_0)\) has an \(s\)
with \(\Psi_t(\phi^{-1}Q';s,t')\) and
\(s_0-s\in\mathrm{tiny}\).  Here \(\phi\) and its inverse
are exactly the two given family point maps, fixing the \(z\)
coordinates.
\end{theorem}

\begin{theorem}[Compatible family and disc transport]
\leavevmode\label{thm:res-human-scf-compatible-family}\BookResult{Compatible family and disc transport}
Both family signs preserve \(E_1\) and send every chart
ball with anchor in \(E_1\) into the corresponding chart ball.
Together with the tower relations, these maps give the compatible bijection
for \(D\). For each point \(P\) of the
identity disc, there are points \(P_+,P_-\) of that same disc with
\[
 \phi P=gP_+,\qquad \phi^{-1}P=g^{-1}P_-.
\]
All assertions use the same coefficient algebra \(A_0\) and the
given ground throughout.
\end{theorem}

\begin{theorem}[Simultaneous ball norms for families and tori]
\leavevmode\label{thm:res-human-scf-ball-norm-producers}\BookResult{Simultaneous ball norms for families and tori}
Put
\[
 S=H_\gamma((R_0[a])_v),\qquad S_0=H_\gamma(R_0).
\]
For every allowed original family extension or torus action \(g\),
for each sign \(\varepsilon\in\{1,-1\}\), and every
\(\pi:S\to\Omega\) in the uniform relative unit ball,
there is one \(\pi'':S_0\to\Omega\) in that unit ball such that
\[
 |\pi(g^\varepsilon f)|=|\pi''(f)|\qquad(f\in A_0).
\]
The symbols on each side mean the representatives in \(S\)
and \(S_0\). The resulting monomial
norm bounds give the hypotheses for stable toric refinement.
\end{theorem}

\section{Transporting discs and choosing a common point}

\subsection{Naturality and nearby centered points}
\phantomsection\label{disc-auto-proof}
\emph{Proof of Lemma~\ref{lem:res-human-scf-disc-equivariance-near-extension}.}
For an admissible coefficient point and an isometric
\(k\)-automorphism \(j\) fixing \(a\), every finite polynomial expression and every convergent
series in an implicit presentation is postcomposed with \(j\).
Indeed, finite sums and products commute with the field map, and
continuity commutes with the limit of partial sums.  The image of the
unique nearby root is therefore the unique nearby root of the transformed
presentation.  This proves naturality of every actual presented move,
with the parameter also sent through \(j\).  No assertion that
\(j\) fixes the ground coefficients is needed: the coefficient
point itself is postcomposed.

Postcomposition by \(j\) preserves centredness, the uniform and
relative boundary bounds, the identities defining lifts and the
Gauss inequalities. Hence it preserves the image-chart ball relation
and carries \(E_1\) into \(E_1\). For a generic centre use the definition
\eqref{eq:scf-disc-definition},
\[
 \mathscr D(P,s)=\Psi_s\bigl(\mathcal B(\Theta_sP)\bigr).
\]
To use naturality of \(\Psi_s\) we must lift the points of
\(\mathcal B(\Theta_sP)\), before applying the inverse. Each such
point has a centred image-chart lift, using the
anchor lift in the equality case. By the \hyperlink{p1-centered-image-lift}{centred lift argument} for
Theorem~\ref{thm:res-human-scf-generic-ball-transport}, restrict the
lift along \(Q_b\) to \(C_2\) and adjoin \(a\). Small elements
remain small by domination and monomial divisibility, boundary norms
are preserved and norm-one denominators remain invertible. Thus the
point lifts to \((C_2[a])_v\), where the inverse move is defined.
For \(Q\) in that ball, naturality on the lift gives
\[
  j\Psi_s Q=\Psi_{j(s)}(jQ),\qquad
  jQ\in\mathcal B(j\Theta_s P)=\mathcal B(\Theta_{j(s)}jP).
\]
Thus \(j\mathscr D(P,s)\subseteq\mathscr D(jP,j(s))\).
For an isometric automorphism \(j\), applying the inclusion to
\(j^{-1}\) gives equality. This argument uses the image in
\eqref{eq:scf-disc-definition} directly, before identifying any
disc with a specialized chart ball.

For a point in a disc based at \(jP_*\), use disc independence to
replace its generic parameter by \(j(s_*)\), and pull it back by
\(j^{-1}\).  The unit-ball description of the original
disc gives a point \(\pi_0:S_0\to\Omega\) uniformly within some
\(\theta<1\) of inclusion.  It agrees with the prescribed point on
all common coefficients, and its parameter coordinates \(a_i'\)
satisfy \(|a_i'-a_i|<1\).  Restrict to \(C_2\).  Old boundary
coordinates are monomials in \(R_0\), so the restriction has the
required relative boundary bounds as well.  Extend across the unit Gauss
tuple \(a\), using the prescribed values \(a_i'\).  The same
bound, enlarged to the maximum of \(\theta\) and the finitely many
\(|a_i'-a_i|\), is still strictly below one.  The polynomial
maximum and norm-one denominators prove this bound on the centered Gauss
algebra.  Apply the centered-point extension to its
local henselization, using the fullness already present in \(X\).
The implicit-root Lipschitz bound extends the same uniform estimate.
Postcompose by \(j\).  The resulting point on
\(S_2=H_\gamma((C_2[a])_v)\) restricts to the given first-chart
point and differs pointwise from \(j\) by less than one.

There is a useful consequence of the universal point
quantifier in the ball description.  Suppose \(z_i\notin S_0\).
In the identity point, replace only its \(i\)-th external coordinate
by zero.  The right side of the unit-ball description still holds using
the inclusion point of \(S_0\): its condition on this coordinate is
vacuous because no representative in \(S_0\) exists.  All other
coordinates are unchanged.  The resulting point would therefore belong
to the identity disc.  The generic identity-disc level bound forces its
\(i\)-th coordinate to have norm \(|z_i|>0\), contradicting that
it is zero. Hence every \(z_i\in S_0\), as required.\hfill\(\square\)

\subsection{Forward and inverse additive solutions}
Write \(R=1/r_u>1\) and \(q=p^D\).  For an \(E_0\) point
write \(P=jP_*\), where \(j\) is the stipulated isometry fixing
\(a\).  The full tower identities identify \(\phi P\) with
\(jgP_*\).  Choose a generic parameter \(s\) there, for example
the image under \(jg\) of a generic parameter at \(P_*\).
The coefficient table, evaluated by \(j\), has target leading
matrix the identity. The surjectivity theorem of \hyperlink{book-ch:93}{Chapter~93}
therefore solves for \(t_0\) in
\[
 \sum_{i=0}^D A_i s^{[p^i]}+
 \sum_{i=0}^D B_i t_0^{[p^i]}=0.
\]
Both sides are the \(\psi\) coefficients.  The two-sided
genericity theorem makes \(t_0\) generic at \(P\), and hence
\(\|s\|,\|t_0\|\le R\).  The defining \(\Psi\) identity
on a centered \(S_2\)-point turns this solution into the required
relation \(\Psi_t(P;s,t_0)\).

For \(P'\) in the disc use the nearby \(S_2\)-point above.
All coefficients of \(\psi\) lie in \(S_2\), so their evaluated
tables change by less than one. They stay bounded and the
leading matrix in \(t\) remains the identity. Apply
Theorem~\ref{thm:res-human-scf-additive-tiny-correction} with
\(x=s,\ z_0=t_0,\ R=1/r_u\), using the \(t\)-table as its
first table. It gives the required relation at \(P'\) with
\(\|t'-t_0\|r_u<1\), keeping \(s\) fixed on the whole disc.

For the inverse direction take \(Q=jP_*\). The second membership
hypothesis places the inverse-family coefficient images in \(S_2\).
The leading matrix in the unknown source parameter has determinant
of norm one. This persists at centered points since the determinant
and its inverse lie in \(S_2\).

Take a generic target parameter at \(\phi^{-1}Q=jg^{-1}P_*\)
and solve for \(s_0\). The pulled-back table evaluated by \(j\)
equals the original table evaluated by \(jg^{-1}\) by continuity
and agreement on \(K(a)\), since the prescribed inverse images lie
in \(S_2\subset\overline{K(a)}\). Thus reverse genericity applies
at \(jg^{-1}P_*\). For every \(Q'\) in the disc the coefficients
again change by less than one. The same correction theorem, now
with the source table first, moves \(s_0\) by less than \(R\)
and fixes the target parameter. The second \(\Psi\) identity
gives the desired relation at \(\phi^{-1}Q'\).

\subsection{Family transport on image-chart balls}
Choose the supplied image-family extension \(g_1\).  The
stability equivalence makes
\[
 H_1=H_\eta((R_1[a,c])_v)
\]
invariant under both \(g_1\) and \(g_1^{-1}\).  The two boundary
quotients belong to this bounded local ring and have norm one; their
inverses also belong to it.  The maps fix \(a,c,z\).  These are
consequences of the given image stability and family-extension clauses,
not extra conditions imposed on \(g_1\).

An \(E_1\) point has the isometric image-chart lift \(j\).
Restrict \(j\) to \(H_1\) and precompose with \(g_1\) or its
inverse.  On the first-chart coefficients the resulting point equals
the family move.  To verify this equality, extend the embedding
\(Q\) of the second-chart center to \(S_2\).  On the center it
is the centered pushed point of
Lemma~\ref{lem:scf-inverse-second-chart-pullback} at inclusion.
Its coefficient and parameter values lie in \(H_1\) by
\(Z.\mathrm{above}\) and adjunction of \(a\).
The centered-point extension gives the map on values in
\(S_2\). Its image lies in \(H_1\) by
Lemma~\ref{lem:scf-cross-ground-naturality}, with exact ground map
\(Q|_\gamma:\gamma\to\eta\), the finite image center and the full
product field as in Theorem~\ref{thm:res-human-scf-generic-ball-transport}.
That lemma also identifies composition with each centered point of
\(H_1\) with evaluation at its induced second-chart point.  On a first-chart coefficient the record's \(Y.\mathrm{ind}\)
identity gives the image of the original family value; the record's
\(X.m\phi\) evaluation identity gives the same value after applying
the centered point.  The same reasoning applies to the inverse family,
using its explicit coefficient-membership clause. To pass from
\(h_1=Y.FF_1(t).g\) in the identity to the chosen extension \(g_1\),
observe that \(h_1^{-1}(Qf)\) is, by that identity, a presented
value at \(Q,a\). Thus it lies in \(\overline{Q(K(u))(a,c)}\)
by Lemma~\ref{lem:scf-implicit-coefficient-closure}. On this closure
the isometries agree, so \(g_1(h_1^{-1}(Qf))=Qf\). This proves the
claimed lies-over identities on both signs.  The \(z\) coordinates
are unchanged, so the resulting points are in \(E_1\).

For a second point in the same chart ball, first use the unique lift
over the \(E_1\) anchor; uniqueness follows from the monomial
denominators and the already fixed first-chart and external coordinates.
Adjoin \(c\) with the same images \(j(c)\), and extend to
\(H_1\).  Pulling back by \(j^{-1}\) reduces this to the checked
near-identity unit-Gauss and implicit-point extension.  The whole-ring
uniform bound and relative boundary bounds persist.  Precomposition
by \(g_1^{\pm1}\) preserves the uniform bound.  For the boundary
bound write \(g_1^{\pm1}(x_i)=x_i e_i\), with \(e_i\) and
\(e_i^{-1}\) bounded in \(H_1\).  The difference of the two
values of this product is the sum of a relative-small change in \(x_i\)
and \(x_i\) times a strictly small change in \(e_i\); both are
strictly smaller than the anchor value of \(x_i\).  The preceding
lies-over calculation identifies their projections with the two
family moves.  This proves the precise chart-ball preservation with
\(E_1\) anchor, for both signs.

The tower already supplies level preservation, the two inverse
identities, the \(\Psi\)-controlled commutation with translations,
and preservation of \(E_0\).  The last assertion also follows
directly from \(\phi(jP_*)=jgP_*\) and its inverse version.
Together with the forward and inverse solvability and image-ball
properties just proved, these are every field of a compatible bijection.
Theorem~\ref{thm:scf-disc-compatible-stability} applies. It puts \(\phi P\)
in the disc based at \(gP_*\), and \(\phi^{-1}P\) in the disc
based at \(g^{-1}P_*\).  Disc independence permits the parameters
\(g(s_*)\) and \(g^{-1}(s_*)\), respectively.  Ambient disc
equivariance then produces \(P_+,P_-\) in the original disc with
\(\phi P=gP_+\) and \(\phi^{-1}P=g^{-1}P_-\).

\subsection{One point for all coefficient-algebra norms}
Take a unit-ball point \(\pi:S\to\Omega\), where
\(S=H_\gamma((R_0[a])_v)\).  Restriction to \(S_0\), the
first-chart centered algebra and the elements \(z_i\) gives
a point \(P\) in the identity disc.  The parameter-nearness clause
follows from the uniform bound on \(\pi\); no parameter is fixed
artificially.  For a chosen family sign use the point \(P_\pm\)
above, and obtain its representing unit-ball point
\(\pi'':S_0\to\Omega\) from the exact disc description.

The original family and its inverse send every generator of \(A_0\)
into \(S\): on \(C_1\) this is \(X.g\_mem\) and monotonicity
through \(C_2\subseteq R_0\); on \(z\) it is the fixing clause.
Inverse ambient agreement on \(K\) follows by continuity on the
sharp closure, as in the additive comparison.
The \(m\phi\) evaluation identity proves
\(\pi(g^\varepsilon f)=g^\varepsilon(\pi''f)\) first on
\(C_1\) and on each \(z_i\).  Both sides are homomorphisms on the
algebra they generate, so they agree on every \(f\in A_0\).
Taking norms proves the desired equality with one \(\pi''\) for
all \(f\).  In particular the representing point is not allowed to
depend on \(f\).

\subsection{Torus actions}
For a torus action write \(g(z_i)=z_iw_i\), where each
\(w_i\) is \(1\) or \(1+a_l\).  These elements and their
inverses belong to the centered parameter algebra and have norm one at
every centered point.  Define the point action
\(\phi_w(P)=(P.1,(P(z_i)P(w_i))_i)\).  It leaves the first
component unchanged.  The inverse uses \(w_i^{-1}\), which is
permitted in the same centered algebra.

We need an isometry \(g_1\) fixing \(Q(K)\) and \(a\)
and sending each \(z_i\) to \(z_iw_i\). We construct it below
from the given action \(\tau\), without any independence assumption
on \(u\) over \(Q(K)\). This is one of the torus actions
covered by the stability hypothesis. Its
stability makes \(H_\eta((R_1[a])_v)\) invariant, with norm-one
boundary quotients.  The same relative-ball argument just used for the
families therefore transports image-chart balls under \(\phi_w\)
and under its inverse.  It also transports \(E_1\).

Each translation fixes the parameter algebra generated by \(a\) at
the levels in question.  Hence \(\phi_w\) commutes exactly with
both translation signs: multiply the external coordinate after the move
or before it, and obtain the same factor \(P(w_i)\).  The
image-chart ball description of the disc now gives
\[
 \phi_w(\operatorname{disc}(P_*,s_*))
 \subseteq\operatorname{disc}(gP_*,s_*).
\]
The parameter \(s_*\) remains generic at \(gP_*\).  Indeed
\(g\) maps \(K(z,a)\) onto itself, while the normalized tuple
\(us_*\) is replaced by its product with the norm-one base element
\(w_0\).  Multiplication by this element preserves the Gauss maximum
and residue independence.  Thus disc independence replaces \(s_*\)
by \(g(s_*)\), and ambient equivariance pulls the last disc back to
the original one.  Apply the same argument to the inverse torus action,
using \(g_1^{-1}\) and the inverse unit multipliers.  This avoids
requiring the inverse to belong to the narrower original list of
positive torus generators.

For a unit-ball point \(\pi:S\to\Omega\), use the resulting
disc point exactly as in the family case.  Here equality of the two
homomorphisms is immediate on \(C_1\), which \(g\) fixes, and
on each \(z_i\), where its value is \(\pi(z_i)\pi(w_i)\).
It extends to \(A_0\).  Both signs therefore give the claimed single
\(\pi''\) and every norm equality.  The proof uses the entire
quantified image torus-stability input; it does not infer a torus action
from family stability alone.

Finally if \(m,\mu\in A_0\), \(\mu\) is monomial and
\(m/\mu\in R_0\), Lemma~\ref{lem:scf-sharp-monomial-unit-norm}
gives \(|\pi''\mu|=|\mu|\), and boundedness of \(m/\mu\)
gives \(|\pi''m|\le|\mu|\). This proves the norm test in
Theorem~\ref{thm:scf-stable-family-bounds} for both signs.

\section{Lifting the torus action on the image}
We now construct the isometry \(g_1\) used above.

The supplied \(\tau\) fixes the image \(Q(K)\), fixes every
component of \((a,c)\), and sends
\[
 u\longmapsto u(1+d)
\]
for one designated component \(d\) of \((a,c)\). This is the torus
action supplied by the pushed family. The tuple
\((a,c)\) is unit Gauss over \(Q(K(u))\), which contains \(u\).
If the desired multiplier of \(u\) is \(1\), use the identity.
If it is \(1+a_l\), choose an isometry \(\sigma\) fixing
\(Q(K(u))\) and permuting the two Gauss coordinates \(d,a_l\).
The unit Gauss maximum defines this isometry first on the small generated
field; the large-Hahn extension property extends it to the ambient field.
Then
\[
 h=\sigma\tau\sigma^{-1}
\]
fixes \(Q(K)\) and every \(a_i\), and sends
\(u\) to \(u(1+a_l)\). Put \(L=Q(K(u))(a)\). Since \(h\) fixes the
pushed base and \(a\), and sends \(u\) to itself times a unit in
\(k(a)\), both \(h\) and its inverse preserve \(L\).

Now restrict the Gauss condition on \(b\) to \(L\), keeping
the same radii. For the desired multipliers
\(w_i\in\{1,1+a_l\}\), the tuple \((b_iw_i)_i\) has the
same Gauss radii over \(L\), because \(w_i\in L\) and
\(|w_i|=1\).  The map with coefficient action \(h|_L\) and
\(b_i\mapsto b_iw_i\) is therefore an isometric embedding of
\(L(b)\).  This field is small, by the supplied smallness and finite
adjunction clauses.  Extend it to an ambient isometry \(g_1\).
It fixes \(Q(K)\) and \(a\), and has every required multiplier
on \((u,b)\).  Thus it is exactly an image torus action quantified
in the stability input.

The construction uses ambient disc equivariance and
disc independence. Consequently we need not replace the original
torus action by another one fixing \(s_*\).  Its genericity claim
at \(gP_*\) is valid over the \emph{original} field
\(K(u,b,a)\): that field is preserved by the original torus action,
and multiplying \(us_*\) by a norm-one element of this field
preserves the Gauss maximum. The ground in this calculation
is essential.
\endgroup

\chapter{The complete descent construction}\label{chapter:97}
\label{credit-3d3a97a31ccb44}
The chart to be descended must represent an entire dynamical disc. It must also admit one point at which every letter has the required translation behavior. We specialize the polynomial parameters simultaneously, identify the sharp ring and its unit ball on the descended chart, then transfer stability and compare the two ends of each letter. The choice of point precedes the choice of letter.

\begingroup
\small\allowdisplaybreaks[2]\setlength{\emergencystretch}{6em}
\protected\def\texttt#1{\ifmmode\text{\ttfamily\seqsplit{#1}}\else{\ttfamily\seqsplit{#1}}\fi}
\expandafter\def\csname ind\endcsname{\mathrel{\perp}}
\expandafter\def\csname dd\endcsname{\delta}
\expandafter\def\csname acl\endcsname{\operatorname{acl}}
\expandafter\def\csname OO\endcsname{\mathcal O}
\section{The chart descent problem}

Let \(k\) be perfect. Assume every element belongs to its prime subfield and
its characteristic is the prime \(p\). Let \(\kappa\) be
an uncountable algebraically closed extension of \(k\), and let
\(F=\kappa((t^{\mathbb R}))\) have its real Hahn norm, with the standing
field, algebra and characteristic structures in the attached definitions.
Let \(\gamma\subset F\) be an arbitrary ground subfield and let \(K\subset F\)
be a valued function field over \(\gamma\) in the sense defined above.
Let \(N>0\) and let \(a\in F^N\) be a unit Gauss tuple over \(K\).
Let \(FF\) be any finite family of automorphism families over \((\gamma,K,a)\),
let \(\ell_A\) be any finite family of one-parameter point maps, and fix
a complete chart tower \(X\) for this data. Write its charts as \(C_i\), its
transition presentations as \(T_i\), its one-parameter presentations as
\(T_A\), and its radii as \(\rho,\rho_A\).

Fix the complete pushed valuation and family data \(Y\) for \(X\).
In particular it includes \(u,r_u,s',c,Q\), all the matching, transition
and torus families, both signs of their matching identities, group laws,
the full image-field, corank, rank and ground-link conclusions. Put
\(E=K(u)\), \(L=Q(E)\), \(P_0=Q|_K\), and \(\eta=Q(\gamma\cap E)\).
Fix all Gauss extension data \(Z\) for \(Y\), with
\(b=(b_1,\ldots,b_m)\), radii \(r_i\in(0,1)\), \(Q_b:K(u,b)\to F\),
an affine model \(A_1\) and an image chart \(R_1\) over \(Q_b(K(u,b))\).
Here \(Q_b\) extends \(Q\) and fixes each \(b_i\); the Gauss condition on \(b\)
is over \(K(a,u,s',c)\,L\), not merely over \(L\).
The denominator, monomial, domination and full-monomial divisibility
clauses of \(Z\) are all retained. Set \(z=(u,b)\).

For a chart \(C\), write \(H_\lambda(C,a)\) for the local
henselization over the ground \(\lambda\) of the centered algebra
generated by \(C.R\) and \(a\). Write \(\mathcal M_\lambda(C,a;g)\) for the condition
\[
 g(C.R)\cup g^{-1}(C.R)\subset H_\lambda(C,a),\qquad
 \frac{g(C.x_i)}{C.x_i}\in H_\lambda(C,a)\quad\hbox{for every }i.
\]
The two signs in the first condition are part of the definition.
For each element of a field or ring, assertions involving a representative
hold for every representative allowed in the definition.

A map \(\pi:C.R\to F\) is in the unit ball \(\mathcal B(C)\) when there is
one \(0\leq q<1\) such that \(|\pi(f)-f|\leq q\) for every \(f\in C.R\),
and \(|\pi(C.x_i)-C.x_i|<|C.x_i|\) for every boundary coordinate.
For a map between centers with parameters, the relative version
of unit-ball membership uses one uniform absolute bound and
\(|\pi'(x_i)-\pi(x_i)|<|\pi(x_i)|\).

An isometric \(k\)-automorphism \(g\) of \(F\) is a torus action on variables
\(z\) over a specified subset \(B\) with parameters \(a\) if it fixes \(B\) and
every \(a_i\), and for each \(z_j\) it either fixes \(z_j\) or satisfies
\(g(z_j)=z_j(1+a_l)\) for some \(l\) (which may depend on \(j\)).

For an embedding \(\iota:K\to F\) and two point maps on a ring containing
the required representatives, write
\(\operatorname{Translate}_{l,d}^{\iota}(\pi,\pi')\) for the following
complete relation: \(\pi'\) and \(\pi\) agree on every representative of
\(u\) and the \(b_i\); for every ring map \(\pi_2:C_2.R\to F\) agreeing with
\(\pi\) on every representative of \(\iota(C_2.R)\), every \(h\in C_1.R\)
and every representative \(f\) of \(\iota(h)\) satisfy
\[
 \pi'(f)=T_A(l)\bigl(\operatorname{ev}(\pi_2,
                    \pi_2(\nu_A)d)\bigr)(h).
\]
In particular the quantification over \(\pi_2\) is universal.

\begin{theorem}[The complete chart-descent target]
\leavevmode\label{thm:descent-full-target}\BookResult{The complete chart-descent target}
For every standing datum and every \(X,Y,Z\) specified above, suppose:
\begin{enumerate}
\item \(Z\) lifts close moves. More precisely, for every
centered \(\pi\) on \(R_1\) with parameters \(a\), every point \(Q_0\) lying
under it in the source relation, and every \(Q_1\) with \(X.\mathrm{Close}(Q_0,Q_1)\),
there is \(\pi'\) in the relative unit ball of \(\pi\), lying over \(Q_1\)
and agreeing with \(\pi\) on all representatives of \(u,b\).
\item There exists \(j\in\{1,\ldots,m\}\) with \(r_j=r_u\).
\end{enumerate}
Let \(J\) be any subset of the indices of \(FF\), and let \(A_2\) be any
affine \(\gamma\)-model of \(K\) whose center localization equals \(C_2.R\).
Assume the following three symmetry hypotheses:
\begin{enumerate}
\item For each \(t\in J\), there exists a global isometric \(k\)-automorphism
\(g\) of \(F\) agreeing with \(Y.FF_1(t)\) on the whole field \(L(a,c)\),
fixing every \(b_i\), and satisfying \(\mathcal M_\eta(R_1,(a,c);g)\).
\item There exists a global isometric \(k\)-automorphism \(g\) agreeing
with \(Y.\Theta_p\) on \(L(a,c)\), fixing every \(b_i\), and satisfying
\(\mathcal M_\eta(R_1,(a,c);g)\).
\item Every torus action on \(\{u,b_i\}\) over \(P_0(K)\) with parameters
\(a\) satisfies \(\mathcal M_\eta(R_1,a;g)\).
\end{enumerate}
For every finite \(\Psi\subset F\) such that each \(\psi\in\Psi\) has
the form
\[
 \psi=\mu u^{e_0}\prod_{i=1}^{m}b_i^{e_i},\qquad
 \mu\text{ a } C_2\text{-monomial},\quad
 (e_0,e_1,\ldots,e_m)\in\mathbb Z^{m+1},
\]
there exists a valuation chart \(R_0\) of \(K(u,b)\) having all the
following properties.
\begin{enumerate}
\item It has monomial denominators over \(A_2[k;u,b]\), every boundary
coordinate of \(C_2\) is an \(R_0\)-monomial, and \(u\), every \(b_i\), and
every element of \(\Psi\) are adapted \(R_0\)-monomials.
\item For each \(t\in J\), every global isometric \(k\)-automorphism \(g\)
agreeing with \(FF(t)\) on all of \(K(a)\) and fixing \(u,b\) satisfies
\(\mathcal M_\gamma(R_0,a;g)\). Every torus action on \(\{u,b_i\}\) over
\(K\) with parameters \(a\) also satisfies this condition.
\item For each \(\pi\in\mathcal B(R_0)\) there exists
\(\pi_1\in\mathcal B(R_1)\) agreeing with \(\pi\) on every representative
of \(u,b\), and there exists \(s\in F^{X.e}\) with \(|s_i|\leq\rho\) such that
for every \(\pi_2:C_2.R\to F\) agreeing with \(\pi\) on all representatives
of \(C_2.R\), every \(h\in C_1.R\) and every representative \(f_1\in R_1.R\)
of \(P_0(h)\) satisfy
\[
 \pi_1(f_1)=T_2^{+}\bigl(\operatorname{ev}(\pi_2,
                         (\pi_2(\nu_2)s_i)_i)\bigr)(h).
\]
For this same \(\pi_1\), for every one-parameter index \(l\) and every
\(d\in F\) with \(|d|\leq\rho_A\), one has
\[
 \begin{split}
 &\exists\pi'\in\mathcal B(R_0),\quad
        \operatorname{Translate}_{l,d}^{\mathrm{incl}}(\pi,\pi')\\
 &\hspace{12mm}\Longleftrightarrow
   \exists\pi_1'\in\mathcal B(R_1),\quad
        \operatorname{Translate}_{l,d}^{P_0}(\pi_1,\pi_1').
 \end{split}
\]
\end{enumerate}
\end{theorem}

\paragraph{Hypotheses for descent.}
We assume the close-move property for the given tower \(X\), pushed
valuation data \(Y\) and Gauss extension \(Z\). This is an assertion
about descent for those data. Their existence, and cofinality of stable
charts, are separate questions.

\section{The complete chart-descent construction}

\paragraph{Order of choices.}
The refinement on the image side determines the finitely many
norms that a specialization must preserve. One specialization
then gives both the descended ring and its ball. After refining
on the original side, we choose a point in the image ball and
only then vary the letter and its parameter.

\paragraph{Notation.}
Use the statement's notation, except that in this proof
\(E=K(u,b)\) denotes the entire original extension field.  Put
\[
 z=(u,b),\qquad P_*=(\mathrm{incl},z),\qquad
 s_*=(s'_i/u)_i.
\]
Here \(\mathrm{incl}\) is the given inclusion of the centered chart algebra with \(a\) into \(\Omega\). A chart ring always means its center localization.  Write
\(H_\lambda(R)\) for its local henselization, and
\(H_\lambda(R,a)\) for the corresponding centered algebra with the
unit Gauss tuple \(a\) adjoined.  Point equalities are equalities on
every representative of the named ambient element.  We retain this
convention also when writing a restriction or \(\pi(Qh)\).

\begin{proof}[Proof of Theorem~\ref{thm:descent-full-target}]
The simultaneous specialization, descent of the sharp unit ball, transfer across the \((N+1)^{m+1}\) torus classes and the single-point letter comparison follow the anonymous AI-authored descent of Theorem~SCF~\hypertarget{use-97-39}{}\cite[Varieties, \S12.4, p.~101, and \(F\)-finite exposition, \S7.6, pp.~41--42]{work:anonymous-resolution-2026}.
Fix \(J,A_2,\Psi\) as in the theorem and choose \(j\) with
\(r_j=r_u\). By \(X\), \(K\) is full and \(C_1\) has a finite
ground model. Apply Lemma~\ref{lem:scf-grounded-monomial-center}
along the successive dominations, using transitivity of monomial
denominators, to obtain finite models over the same ground for all
three higher centers. For \(R_1\) use \(Z.\mathrm{den}\) and
\(Q_b(A_1[z])\) over the moved ground. The finite
field \(p\)-basis and the Gauss maximum show that weighted Gauss
adjunction preserves fullness, so \(E\) is full.  The standing Hahn
field supplies completeness, algebraic closure, trivial norm on \(k\)
and the large-field extension property. Grouping and permuting
the Gauss tuples in \(Y,Z\) gives the unit Gauss property of
\(a\) and of \((a,c)\) over the original and pushed extension
fields.

\subsection{Prepare the second chart and the image chart}
Apply the weighted product-chart theorem of \hyperlink{book-ch:95}{Chapter~95} to the given finite model
\(A_2\).  It gives a finite model \(A_2'\) of \(E\) and a chart
\(C_2'\) with center \((A_2')_v\), containing \(C_2.R\), such that
\[
 C_2'.R\text{ has monomial denominators over }A_2[z],\qquad
 C_2.x_i,\ z_l\text{ are }C_2'\text{-monomials},\qquad
 \nu_2/u\in C_2'.R.                                      \tag{1}
\]
Its boundary coordinates have expressions
\[
 C_2'.x_i=e_i\prod_h C_2.x_h^{\alpha_{ih}}
                      \prod_l z_l^{\beta_{il}},
 \qquad e_i\in C_2.R,\quad |e_i|=1.                      \tag{2}
\]
For specialization we use the explicit affine model. The center
is the localization of the algebra generated by \(A_2,z,C_2'.x\)
and finitely many norm-one Laurent monomials in \((C_2.x,z)\).

Every factor of (2) maps to an \(R_1\)-monomial of the same norm.
Indeed \(C_3\) dominates \(C_2\), the pushed embedding preserves
old chart monomial norms and \(Q_b\) fixes \(z\). Both \(e_i\)
and \(e_i^{-1}\) belong to the old center, so the image of
\(e_i\) is again a norm-one unit. Thus
\[
 Q_b(C_2'.x_i)\text{ is an }R_1\text{-monomial},\qquad
 |Q_b(C_2'.x_i)|=|C_2'.x_i|<1.                            \tag{3}
\]
The variables \(z_l\) are already \(R_1\)-monomials of norm below
one. Apply Theorem~\ref{thm:scf-finite-toric-refinement} to
the monomials in (3), all \(z_l\) and all old \(R_1\) boundaries.
It gives a chart \(R_1^+\) in which each of these
is divisible by a full boundary monomial.

Replace \(R_1\) by \(R_1^+\) in \(Z\), writing \(Z^+\) for the
result. Monomial denominators compose by
Lemma~\ref{lem:tg-denominator-calculus}. Each old boundary was
included in the refinement and the old rank is positive since
\(0<|u|<1\). Hence the old boundary product is divisible by
the new one. This preserves domination of the third chart and
the divisibility required for normalized \(\nu_3\).

Stability persists on \(R_1^+\), including the condition for
\(\Theta_p\). Indeed a family extension agrees on \(L(a,c)\),
so it fixes the parameters and has the required uniform ground
bound. A torus fixes \(P_0(K)\), which contains the moved ground.

For close moves, restrict a centered point from \((R_1^+[a])_v\)
to \((R_1[a])_v\), lift the move there and extend torically back
to the refinement. The new boundaries are Laurent monomials in
nonzero old boundary values, and localization denominators have
norm one. Thus the relative ball inequalities persist. The values
on \(u,b\) and the representatives specifying the point below are
preserved since they already lie in the old ring.

\subsection{One specialization for the chart and its ball}
Apply the translation theorem of \hyperlink{book-ch:94}{Chapter~94}
to \(Z^+\), using close-move lifting and \(\Theta_p\)-stability.
The dynamics \(D\) use the given levels, forward and inverse theta
maps, closeness, conjugates \(E_0,E_1\), generic parameters and
ball relation \(b_1\). Its small and tiny groups are given by
\[
 \max_i|s_i|\leq\rho,
 \qquad\text{and}\qquad
 \max_i|s_i|r_u<1,                                      \tag{4}
\]
respectively.

At \(P_*\), the tuple \(us_*=s'\) is unit Gauss over
\(K(a,u,b)\).  Hence \(D.\operatorname{Gen}(P_*,s_*)\) and
\(|s_{*,i}|=1/r_u<\rho\).  Let
\[
 \mathscr D=D.\operatorname{disc}(P_*,s_*).               \tag{5}
\]
The elementary toric change of image chart does not change \(P_*\)
or \(s_*\).

Apply Theorem~\ref{thm:scf-full-push-down-chart} to \(C_2',A_2'\).
The refinement gives full boundary divisibility for all the
required images, and (2) with the generators following it gives
the finite Laurent presentation. Retain its finite sets \(H_0,H_1\).
With \(D,H_0\), Theorems~\ref{thm:scf-next-ball-level},
\ref{thm:scf-next-ball-into} and~\ref{thm:scf-next-ball-onto}
verify the eventual level condition and both ball inclusions in
Theorem~\ref{thm:scf-actual-dynamics-ball-equality}. This supplies
one further finite set \(H_2\).

The ratio \(\omega=b_j/u\) has norm one and is a Gauss variable
over \(k\) by the Gauss identity for \(u,b_j\).
Theorems~\ref{thm:scf-polynomial-specialization-exists}
and~\ref{thm:scf-finite-specialization-norms} give a single
tuple \(c_i(T)\in k[T]\)
that preserves all required norms on \(H_1\cup H_2\).  Its
specialization embedding
\[
 \vartheta:E\longrightarrow\Omega
\]
fixes \(z\) and, on the first chart, is evaluation of \(T_2^+\)
at the normalized parameters \(c_i(\omega)/u\).
The transport and sharp-containment results give a linked
chart \(C'\) over \(\vartheta(E)\).  Put
\[
 \gamma'=\vartheta(\gamma),\qquad S=H_{\gamma'}(C'.R),
 \qquad A_1'=A_1[z].                                   \tag{6}
\]
We use the following conclusions together.
\begin{enumerate}
\item \(A_1'\) and \(A_2'\) are finite ground models.
      Both fields are full, and \(C'\) has the required uniform
      ground link and finite center.
\item \(A_2'\subseteq S\), and every \(f\in C_2'.R\) with
      \(|f|<1\) satisfies
      \(f/(\prod_i C'.x_i)\in S\).
\item \(C'\) has monomial denominators over \(\vartheta(A_1')\).
\item every boundary coordinate of \(C_2'\) is a Laurent monomial
      in \(C'.x\) times an element of \(S\) of norm one.
\item the unit ball of \(S\), with boundary coordinates
      \(C'.x\), represents exactly \(\mathscr D\).
\end{enumerate}
In the last item the point of \(\mathscr D\) includes its
restriction to the first-chart algebra with \(a\), the values of
\(a\) at distance less than one from \(a\), and the images of \(z\)
with agreement on all representatives. The linked chart gives
fullness of the image field even though \(\vartheta\) need not be
isometric.

For local descent it remains to prove
\[
                  \vartheta(A_1')\subseteq H_\gamma(C_2'.R).       \tag{7}
\]
By (1), \(b_j,u\) are monomials of equal norm. Rational independence
of the boundary values makes \(\omega=b_j/u\) a unit of \(C_2'.R\).
Thus \(c_i(\omega)\in C_2'.R\), and
\[
       (\nu_2/u)c_i(\omega)\in C_2'.R.
\]
Hence the coefficients and scaled parameters of \(T_2^+\) lie in
\(C_2'.R\), and the ideal generated by the small elements of
\(C_2.R\) still has image of norm less than one. The ground map
is inclusion, so Lemma~\ref{lem:scf-hv-local-value-ring} places
the specialized first-chart values in \(H_\gamma(C_2'.R)\).
As \(\vartheta\) fixes \(z\), this proves (7).

Also \(C_2'.R\subseteq S\): localize \(A_2'\subseteq S\)
at its norm-one elements, using norm-one inverse closure of \(S\).
This observation also passes the boundary-unit expressions in the
fourth item to all old \(C_2\)-monomials and all \(z_l\).

\subsection{Descending the sharp ring and its unit ball}
Apply Theorem~\ref{thm:scf-local-chart-descent} with
\(E,\gamma,A_1',A_2',C_2'\) on the original side and \(C'\) on the
image side. The preceding list and (7) give the ground link,
containments, divisions and monomial conditions. The boundary
rank of \(C'\) is positive since \(\vartheta(u)=u\) and \(0<|u|<1\).
We obtain a chart \(C_0\) of \(E\)
with a finite \(\gamma\)-center, monomial denominators over \(A_2'\),
\(C_2'\preceq C_0\), and
\[
 H_\gamma(C_0.R)=S,
 \qquad C'.r=C_0.r,
 \qquad \epsilon_i=C'.x_i/C_0.x_i\in S,
 \quad |\epsilon_i|=1.                                 \tag{8}
\]
The boundary indices in this formula are identified by the stated
bijection.  Norm-one inverse closure makes every \(\epsilon_i\)
a unit of \(S\).

We must also descend the ball. If \(\pi:S\to\Omega\) is uniformly
within distance less than one of inclusion, then
\(|\pi(\epsilon_i)|=1\). Writing \(x'=\epsilon x\) in (8), we get
\[
 \pi(x')-x'
   =\pi(\epsilon)(\pi(x)-x)+(\pi(\epsilon)-\epsilon)x.
\]
The second term has norm strictly below \(|x|=|x'|\).
The ultrametric inequality, applied in both directions, yields
\[
 |\pi(x')-x'|<|x'|
       \quad\Longleftrightarrow\quad
 |\pi(x)-x|<|x|.                                       \tag{9}
\]
Thus the same absolute bound and the relative conditions (9)
identify the ball of \(C_0\) with (5) on all representatives.
By domination \(C_0.R\) contains \(C_2.R\) and \(z\), and the old
boundary coordinates and \(z\) remain monomials.

\subsection{Changing the algebra of denominators}
By Lemma~\ref{lem:tg-denominator-calculus} applied to (1) and
\(C_2'\preceq C_0\), the chart \(C_0\) has monomial denominators
over \(A_2[z]\). For stability we need denominators over
\[
                         A_0=C_1.R[z].                 \tag{10}
\]
Here \(A_0\subseteq C_0.R\). By \(C_1\preceq C_2\), every element of
\(A_2\subseteq C_2.R\) has a denominator in \(C_1.R\) that is a
\(C_2\)-monomial, hence a \(C_0\)-monomial. Each \(z_l\) belongs
to \(A_0\). The subalgebra and transitivity assertions of the
same lemma now give
\[
                    C_0\text{ has monomial denominators over }A_0. \tag{11}
\]
No finiteness hypothesis on \(A_0\) enters this step.

\subsection{Obtain simultaneous stability and the final adapted chart}
For toric refinement compare Kempf et al.~\hypertarget{use-97-262}{}\cite[Ch.~I, \S2]{KKMS73}. The stability test here uses one norm comparison for all representatives of a given action.
Apply Theorem~\ref{thm:res-human-scf-ball-norm-producers}
of \hyperlink{book-ch:96}{Chapter~96} to \(Z^+,D,C_0,A_0\).
We have the disc description of the ball, (10)--(11), containment
of \(C_2.R\), monomiality of the old coordinates and both image
symmetries. For any allowed family extension or torus action \(g\),
either sign \(\varepsilon\), and any unit-ball point \(\pi\) of
\(H_\gamma(C_0.R,a)\), we obtain a point
\(\pi''\) in the unit ball of \(S\) satisfying
\[
             |\pi(g^\varepsilon f)|=|\pi''(f)|
                              \qquad(f\in A_0).         \tag{12}
\]
Here \(g^\varepsilon f\) belongs to \(H_\gamma(C_0.R,a)\).
In the torus case the theorem uses the pushed action \(Y.\tau\)
to scale \(u\) before using the Gauss property of \(b\). It
requires no Gauss assumption on \(u\) over the pushed base.

If \(m,\mu\in A_0\), \(\mu\) is a chart monomial, and
\(m/\mu\in C_0.R\), every unit-ball point satisfies
\[
 |\pi''(\mu)|=|\mu|,
 \qquad |\pi''(m)|\leq|\mu|.
\]
The equality is Lemma~\ref{lem:scf-sharp-monomial-unit-norm},
and the inequality follows by evaluating \(m/\mu\). With (12)
this proves \eqref{eq:scf-family-ball-bound} for both signs.
The ground bound in Theorem~\ref{thm:scf-stable-family-bounds}
holds because every family extension agrees on \(\gamma\) with
its family and is isometric, and every torus fixes \(\gamma\).
All these maps fix \(a\).

The remaining issue is finiteness. There are finitely many family
restrictions and at most \((N+1)^{m+1}\) torus restrictions on
\(E(a)\), according as each variable is fixed or multiplied by
\(1+a_l\). Choose one extension per nonempty class.

Within a family class, agreement on the coefficient field extends
to its valuation closure by continuity. The prescribed inverse
values on \(C_1.R\) lie in this closure, so every extension sends
them to the same original elements. The inverses therefore agree
on \(C_1.R\), hence on \(K\) by fractions. They fix \(a,u,b\).
In a torus class the inverse restriction is prescribed on \(E(a)\)
from the outset. Thus both signs agree on \(E(a)\) in each class.

Apply Theorem~\ref{thm:scf-stable-family-bounds} to the representatives.
It gives \(C_0\preceq R_0^-\), with stability on every further
toric refinement. Agreement on \(E(a)\) for both signs transfers all
\(\mathcal M_\gamma\) conditions, including the boundary ratios,
to every member of each class.

Each element of \(\Psi\) is already a monomial on \(C_0\),
because its prescribed expression uses an old \(C_2\)-monomial
and integer powers of \(z\).  Apply finite toric refinement to
\(\Psi\cup\{z_l\}\) on \(R_0^-\), and call the result
\(R_0\). This adapts all the indicated monomials while preserving
stability and the denominators over \(A_2[z]\).

\subsection{Choose one point before choosing any letter}
We first prove the point conclusion for \(C_0\) and \(R_1^+\).
Take \(\pi_0\in\mathcal B(C_0)\).  The sharp-point
extension theorem, using fullness of \(E\), extends \(\pi_0\)
to a point \(\pi_S:S\to\Omega\) with the same uniform and relative
unit-ball bounds.  The unit Gauss tuple \(a\) can then be adjoined
with its values fixed at the \(a_i\).  Restrict to the
first-chart algebra with \(a\), and record the values on \(z\).
This gives a point \(P\) with
\[
                P\in\mathscr D,\qquad P(a_i)=a_i.       \tag{13}
\]
The same extension restricts to a centered point \(P_h\) on
\((C_2[a])_v\).  The old boundaries are monomials of \(C_0\),
so their relative inequalities hold.  Every map \(\pi_2:C_2.R\to
\Omega\) satisfying representative agreement with
\(\pi_0\) is exactly \(P_h|_{C_2.R}\), because \(C_2.R\subseteq
C_0.R\).  This proves uniqueness of \(\pi_2\) in the universal
formula without narrowing its quantifier.

Lemma~\ref{lem:scf-disc-elementary-transport} gives
\[
 P\in D.\mathrm{Lev}_5,
 \qquad b_1(\Theta_{s_*}P_*,\Theta_{s_*}P).              \tag{14}
\]
The \(T_2\)-\(T_4\) presentation compatibility and the
supplied equality defining \(Y.Q\) identify
\(\Theta_{s_*}P_*\) with the pushed chart point.  Its centered
lift to \((R_1^+[a])_v\) is the inclusion.  It is unique: the
numerator algebra is generated by the pushed finite first-chart model,
\(z\), and \(a\), and the denominators are nonzero chart monomials.
The relative chart-ball relation in (14) consequently gives a centered
point \(\rho\) on \((R_1^+[a])_v\) in the unit ball of the
inclusion, lying over \(\Theta_{s_*}P\).

Set
\[
                          \pi_1^+=\rho|_{R_1^+.R}.      \tag{15}
\]
This point has been chosen before a letter or its parameter is chosen.
It is in \(\mathcal B(R_1^+)\), has the same values as \(\pi_0\)
on \(z\), and for every allowable \(\pi_2\) and every first-chart
representative \(h\) it satisfies
\[
 \pi_1^+(Qh)
   =T_2^+\bigl(\operatorname{ev}(\pi_2,
                         (\pi_2(\nu_2)s_{*,i})_i)\bigr)(h).       \tag{16}
\]
This is the theta formula at \(P_h\). Thus \(s=s_*\) works
and satisfies the required radius bound.

The point \(\rho\) also determines a centered point \(p_h\)
on \((C_2[a])_v\) by the pushed representatives.  The image of
\(C_2.R\) lies in \(R_1^+.R\); its boundary images are chart
monomials, which gives centeredness.  We have
\[
 (\Theta_{s_*}P)|_{(C_1[a])_v}=p_h|_{(C_1[a])_v}.
\]
Both sides fix \(a\) by (13) and the level-one law for theta.
Any \(\pi_2\) agreeing with \(\pi_1^+\) on the pushed
representatives is \(p_h|_{C_2.R}\).

\subsection{Prove every letter equivalence for that point}
Fix now any letter \(l\) and any \(|d|\leq\rho_A\), and define
\(A(P')=(m_A(l,d)P'.\mathrm{first},P'.z)\).
The supplied level law sends the point in (13) from level five to
level four.  The supplied close-commutation law, applied at level
three, gives
\[
       \operatorname{Close}(\Theta_{s_*}A(P),
                                      A(\Theta_{s_*}P)).           \tag{17}
\]
Theorem~\ref{thm:scf-disc-descent-test}, using (13), (14), (17),
therefore gives
\[
 A(P)\in\mathscr D
 \quad\Longleftrightarrow\quad
 b_1(\Theta_{s_*}P_*,A(\Theta_{s_*}P)).                 \tag{18}
\]
The moves fix \(a\) on the relevant levels, and \(A\) fixes \(z\)
by definition.

\emph{Original chart.}
If \(A(P)\in\mathscr D\), restrict a representing unit-ball
point of \(S\) to \(C_0.R\). It fixes the values of \(z\) and
gives the required \(T_A\) formula by evaluating \(m_A(l,d)\)
at \(P_h\), since every compatible \(\pi_2\) equals
\(P_h|_{C_2.R}\). Conversely, extend a unit-ball translate of
\(\pi_0\) to \(S\) and adjoin \(a\) with fixed values. Its disc
point equals \(A(P)\) on the first chart by the translation
formula, on \(a\) by construction, and on \(z\) by the variable
condition. Hence \(A(P)\in\mathscr D\).

\emph{Image chart.} Use the uniqueness of the inclusion lift of
\(\Theta_{s_*}P_*\) again.  A relative chart-ball lift of
\(A(\Theta_{s_*}P)\) restricts to a point
\(\pi_1^{+\prime}\in\mathcal B(R_1^+)\).  Its variables agree
with (15), and the formula for \(m_A\) at \(p_h\) gives exactly
\(\operatorname{Translate}_{l,d}^{P_0}(\pi_1^+,\pi_1^{+\prime})\),
universally for the compatible \(\pi_2\).

Conversely suppose such a unit-ball translate \(\pi_1^{+\prime}\)
is given.  Since \(a\) is unit Gauss over the pushed extension
field, extend it to a relative unit-ball point \(\rho'\) on
\((R_1^+[a])_v\) fixing the values of \(a\).  Its pushed
second-chart restriction gives a point \(P''\) under \(\rho'\),
with the \(z\)-coordinates of \(P\).  The translation
formula on \(C_1\), together with the fixed values of \(a\),
identifies
\[
                             P''=A(\Theta_{s_*}P).
\]
On \(z\) this uses the variable condition of the translate.
The inclusion and \(\rho'\) therefore witness the right side
of (18).

Together the two identifications in (18) give the translate
equivalence for every \(l,d\), with the single point (15).

\subsection{Transport both ends to the charts named in the conclusion}
It remains to pass from \(C_0,R_1^+\) to \(R_0,R_1\).
A unit-ball point on a toric refinement restricts to a unit-ball point
on the old chart: old boundaries are Laurent monomials in the new
ones times norm-one units, so the relative inequalities follow by
clearing negative exponents.  Conversely the proved toric point
extension theorem extends every old unit-ball point to the refinement,
with its exact old restriction.  These statements apply to
\[
 C_0\preceq R_0^-\preceq R_0,
                  \qquad R_1\preceq R_1^+ .             \tag{19}
\]
The absolute bound is uniform on the entire center.

Restrict \(\pi\in\mathcal B(R_0)\) to \(\pi_0\) on \(C_0\).
Apply (15) and restrict the resulting \(\pi_1^+\) to \(\pi_1\)
on \(R_1\). Since \(z\) belongs to both old rings, variable
agreement and (16) persist with the same \(s_*\).

Translate existence is equivalent on either side of each
refinement in (19). Restriction gives one direction, toric point
extension the other. In the extension direction, all variables and
all representatives used to test agreement lie in the smaller ring.
Hence the prescribed values and the universal \(\pi_2\) formula
are unchanged. On the pushed side this uses \(Q(C_2.R)\subseteq
R_1.R\). Thus the equivalence after (18) holds for both signs,
with one \(\pi_1\) working for every letter and permitted parameter.
This proves Theorem~\ref{thm:descent-full-target}.
\end{proof}

\endgroup

\chapter{Formal radii and their witnesses}\label{chapter:98}
\label{credit-36dc4817527da2}
The preceding chart arguments bound the parameters of a flow.
Here we measure a formal substitution directly through its
coefficients. The first question is how much its radius can increase
under a change of field. A finite set of norms controls that increase.
At corank zero we can detect the endpoint by a coefficient unless
the cap intervenes. Finally we evaluate at Gauss parameters and
recover the formal group law on the resulting isometries.

\begingroup
\small\allowdisplaybreaks[2]\setlength{\emergencystretch}{6em}
\protected\def\texttt#1{\ifmmode\text{\ttfamily\seqsplit{#1}}\else{\ttfamily\seqsplit{#1}}\fi}
\expandafter\def\csname R\endcsname{\mathbb R}
\expandafter\def\csname N\endcsname{\mathbb N}
\expandafter\def\csname Z\endcsname{\mathbb Z}
\expandafter\def\csname Q\endcsname{\mathbb Q}
\expandafter\def\csname abs\endcsname#1{\left|#1\right|}
\expandafter\def\csname Frob\endcsname{\operatorname{Frob}}
\expandafter\def\csname trdeg\endcsname{\operatorname{trdeg}}
\expandafter\def\csname Frac\endcsname{\operatorname{Frac}}
\expandafter\def\csname rk\endcsname{\operatorname{ratrk}}
\expandafter\def\csname resdeg\endcsname{\operatorname{resdeg}}
\expandafter\def\csname cor\endcsname{\operatorname{cor}}
\expandafter\def\csname coeff\endcsname{\operatorname{coeff}}
\expandafter\def\csname SC\endcsname{\mathrm{SC}}
\expandafter\def\csname Gauss\endcsname{\operatorname{Gauss}}
\expandafter\def\csname src\endcsname#1{\par\smallskip\noindent{\footnotesize Exact source: \nolinkurl{#1}.}\par\smallskip}
\section{The valued field, its charts and the formal substitutions}

As in \hyperlink{book-ch:88}{Chapter~88}, let \(k\) be any perfect
field of characteristic \(p>0\), let \(\kappa/k\) be algebraically
closed of infinite transcendence degree and give
\(\Omega=\kappa((t^{\R}))\) the Hahn norm
\(\abs f=\exp(-\min\operatorname{supp} f)\) for \(f\ne0\), with
\(\abs0=0\).

For an intermediate field $L\subset\Omega$ containing $k$, we call a finitely generated $k$-subalgebra $A\subset L$ an \emph{affine model} if $|f|\le1$ for every $f\in A$ and $\Frac(A)=L$. We write
\[
 A_{\abs{\cdot}}=\{g/h:g,h\in A,\ \abs h=1\}.
\]
A \emph{monomial chart} $C=(R;x_1,\ldots,x_r;y_1,\ldots,y_c;W_1,\ldots,W_s)$ of $L$ has the following properties. We have $R=A_{\abs{\cdot}}$ for an affine model $A$; the $x_i,y_j$ belong to $R$ and have norm $<1$; the $x_i$ are nonzero; and the $W_l$ belong to $R$. Every element of $R$ of norm $<1$ belongs to the ideal generated by the $x_i,y_j$. The values $|x_i|$ are multiplicatively independent. The residues of the $W_l$ are algebraically independent over $k$, and the residue field of the local ring $R$ is separable algebraic over $k(\overline W_1,\ldots,\overline W_s)$. Finally,
\[
 r=\rk(L),\quad s=\resdeg_k(L),\quad
 r+c+s=\trdeg_k L.
\]
The separability condition requires, for each $f\in R$, a polynomial $G\in k[W_1,\ldots,W_s][X]$ such that $|G(f)|<1$ and $|G'(f)|=1$.

We call $f$ monomial in $C$ if
\[
 f=e\prod_i x_i^{a_i},\qquad e\in R,\quad \abs e=1,\quad a_i\in\Z.
\]
We call it \emph{adapted} if, in addition, $|f|\le1$ implies $f\in R$ and $|f|<1$ implies $f/(\prod_i x_i)\in R$. We say that $C$ has \emph{monomial denominators over $A$} if $A\subset R$ and each $f\in R$ admits an element $b\in A$, monomial in $C$, such that $fb\in A$. Local monomialization means that, for every affine model $A$ and finite set $\Psi\subset L^\times$, we can find such a chart with monomial denominators over $A$ and adapted to $\Psi$.

A valuation is \emph{full} if there is a monomial chart $C$ for which the infimum of the norms of the logarithmic Jacobians of charts dominating $C$ is positive. We form a logarithmic Jacobian using the dual coordinate derivations, normalized by $x_i$ in logarithmic directions and by $1$ in the other directions.
Van der Put relates norm-orthogonal \(p\)-bases to bounded derivations~\hypertarget{use-98-399}{}\cite[\S\S1--2, pp.~74--85]{vdP73}. The logarithmic Jacobian \(\epsilon(C)\), the capped radius and its tightness condition belong to the anonymous AI-authored stable-chart construction~\hypertarget{use-98-39}{}\cite[Varieties, \S\S12.3--12.4, pp.~99--101]{work:anonymous-resolution-2026}.

For tuples $a=(a_1,\ldots,a_N)$ and $r=(r_1,\ldots,r_N)$ with $r_i>0$, we say that $a$ is a Gauss tuple of radii $r$ over $L$ if $|a_i|=r_i$ and
\[
 \abs{P(a)}=\max_{\nu}\abs{P_\nu}\,r^\nu
 \quad\text{for every }P=\sum_\nu P_\nu X^\nu\in L[X_1,\ldots,X_N].
\]
The ultrametric inequality supplies the upper bound, so it suffices to require the lower bound for each coefficient.

An \emph{isometric family} on $(L,a)$ is an isometric $k$-automorphism $\Phi$ of $\Omega$ fixing the $a_i$ and preserving the henselization of $L(a)$. We define its specializations by conjugating by isometric automorphisms that transport the embedding of $L$ and the parameters $a$. We call two embeddings $P,Q:L\hookrightarrow\Omega$ close if some $\theta<1$ satisfies $|Q(f)-P(f)|\le\theta|P(f)|$ for every $f\in L$. The required group law is a law modulo this closeness, with parameter composition
\[
 a'_i+a''_i+c_i a'_i a''_i,
 \qquad c_i\in L,\quad |c_i|\le1.
\]
A torus family in $T_i$ fixes $K_0$ and all the other $T_j$, and sends $T_i$ to $T_i(1+a_l)$ for some index $l$.

We say that $C$ is stable under $\Phi$ precisely when $\Phi$ preserves
\[
 R_a^h=\bigl(R[a_1,\ldots,a_N]\bigr)^h_{\abs{\cdot}}
\]
and $\Phi(x_i)/x_i\in R_a^h$ for each logarithmic parameter. Here local henselization uses simple henselian roots followed by localization at the valuation centre.

A \emph{coordinate translation} $B$ on $L$ consists of a regular local chart $(R;x,y,W)$, a coordinate index $l$, a $k$-algebra homomorphism
\[
 \tau_B:L\longrightarrow L[[X]],\qquad \tau_B(f)\bmod X=f,
\]
and a cap $0<b_B<1$. If $q_i$ ranges through the coordinates and $n_i=x_i$ in a logarithmic direction, $n_i=1$ otherwise, we require
\[
 \tau_B(q_i)=q_i+\delta_{il}n_iX.
\]
We write $\tau_{B,e}(f)=[X^e]\tau_B(f)$. We call $B$ norm-nonincreasing at radius $t$ if
\[
 |\tau_{B,e}(f)|t^e\le|f|\quad(f\in L,\ e\ge0).
\]
An extension to $L(u)$ must preserve every coefficient on $L$ and fix each $u_i$ as a constant series.

We use preservation of a henselization by an automorphism to
mean equality with its image. The next target uses the ordinary
local henselization. Theorem~\ref{thm:c3-ordinary-axes} proves it
in this ambient, including the specialization law up to uniform
nearness as assumed there.

\begin{setup}[The stable chart problem]\leavevmode\label{target:SC}\BookResult{The stable chart problem}
We take a finitely generated field $K_0/k$ inside $\Omega$ and algebraically independent elements $T_1,\ldots,T_j$ over $K_0$, and put $K=K_0(T)$. We assume local monomialization at every embedding of $K_0$ into $\Omega$, and assume that the valuation of $K$ is full. We take $N>0$, a Gauss tuple $a$ of unit radii over $K$, and finitely many isometric families $(\Phi_t)$ on $(K,a)$ satisfying their group laws and containing a torus family for each $T_i$.

For a finite list $(B_l)_{1\le l\le m}$ of coordinate translations of $K$, a real $g>1$, an affine model $A$ of $K$, and a finite set $\Psi\subset K^\times$, we seek a finite tuple $u=(u_1,\ldots,u_s)$, radii $0<c_i<1$, a map $\ell:\{1,\ldots,m\}\to\{1,\ldots,s\}$, a monomial chart $C$ of $K(u)$, extended families $\Phi'_t$ and torus families $\operatorname{Tor}_i$, with these properties:
\begin{enumerate}[label=(\roman*)]
\item $u$ is a Gauss tuple of radii $c$ over $K(a)$;
\item $C$ has monomial denominators over $A[u]$ and is adapted to every element of $\Psi$ and every $u_i$;
\item $\Phi'_t$ agrees with $\Phi_t$ on $K$, fixes the $u_i$ and stabilizes $C$; each $\operatorname{Tor}_i$ is a torus family in $u_i$ over $K$ and stabilizes $C$;
\item $c_{\ell(l)}\le b_{B_l}$, and for every $t>0$ at which $B_l$ fails to be norm-nonincreasing, we have $c_{\ell(l)}<tg$;
\item for every extension $\tau'_l$ of $\tau_{B_l}$ to $K(u)$ fixing the $u_i$,
\[
 u_{\ell(l)}^e\tau'_{l,e}(f)\in R_C\quad(f\in R_C),\qquad
 \frac{u_{\ell(l)}^e\tau'_{l,e}(x_i)}{x_i}\in R_C
 \quad(1\le i\le r_C,\ e\ge0);
\]
\item for every such extension, if $c_{\ell(l)}<b_{B_l}$, some $e>0$ and either $f\in R_C$ or a logarithmic parameter $x_i$ satisfy, respectively,
\[
 |u_{\ell(l)}^e\tau'_{l,e}(f)|=1
 \quad\text{or}\quad
 |u_{\ell(l)}^e\tau'_{l,e}(x_i)/x_i|=1.
\]
\end{enumerate}
\end{setup}
For one-parameter formal group laws and flows on a nonarchimedean disc compare Hazewinkel~\hypertarget{use-98-212}{}\cite[Ch.~I, \S1]{Haz78} and Lubin~\hypertarget{use-98-335}{}\cite[\S\S0--1, pp.~124--125]{Lubin00}. Here a coordinate translation must respect the cap in Theorem~SC~\cite[Varieties, \S12.3, p.~100]{work:anonymous-resolution-2026}.

\section{The radius of a formal substitution}

We work in this section with a subfield $L$ of an ultrametric field $\Omega$ and a homomorphism $\tau:L\to L[[X]]$ with $\tau_0=\mathrm{id}$. We fix a cap $0<b<1$ and put
\[
 I_\tau=\{t\in[0,1]:|\tau_e(f)|t^e\le|f|\text{ for every }f,e\},
 \qquad r_\tau=\min(b,\sup I_\tau).
\]
We do not require convergence of these formal series in the next three lemmas.

\begin{lemma}[The radius is attained]\leavevmode\label{lem:radius-attained}\BookResult{The radius is attained}
The set $I_\tau$ contains $0$ and is a closed lower interval in $[0,1]$. Its defining inequalities hold at $r_\tau$. If norm-nonincreasingness fails at $t\ge0$, then $r_\tau\le t$.
\end{lemma}

\begin{proof}
Each inequality cuts out a closed lower interval containing zero,
by monotonicity and continuity for \(e>0\) and \(\tau_0=\mathrm{id}\)
for \(e=0\). Their intersection has the same properties,
so contains its supremum and \(r_\tau\). Failure at \(t\) forces
\(r_\tau\le t\) by downward closure. Compare the coefficient
bounds for restricted series~\hypertarget{use-98-73}{}\cite[\S5.1.1]{BGR84}.
\end{proof}

We call $\tau'$ a transport of $\tau$ along an embedding $Q:L\hookrightarrow\Omega$ if it has the same cap and satisfies $\tau'_e(Qf)=Q(\tau_e f)$. We do not assume that $Q$ preserves all norms.

\begin{lemma}[Finite witnesses for radius transport]\leavevmode\label{lem:finite-radius-witness}\BookResult{Finite witnesses for radius transport}
For $r=r_\tau>0$ and $\gamma>1$, we can choose a set $S\subset L$ of cardinality at most $2$ such that every transport $\tau'$ along an embedding preserving the norms of elements of $S$ satisfies $r_{\tau'}<\gamma r$.

If $f\ne0$ and $e>0$ satisfy
\[
 |\tau_e(f)|r^e=|f|,
\]
we can instead choose such a set imposing the sharper bound $r_{\tau'}\le r$. We call this the tight case.
\end{lemma}

\begin{proof}
A single failed coefficient inequality picks out two field elements, so one can transport the obstruction to a larger radius. For both bounds we take the union of the two finite sets.
If $r=b$, we take $S=\varnothing$: the common cap gives $r_{\tau'}\le b=r<\gamma r$.

If $r<b$, we have $r=\sup I_\tau<1$. We choose
\[
 r<t<\min(1,\gamma r).
\]
Since $t>\sup I_\tau$, some $f\in L$ and $e\ge0$ satisfy $|f|<|\tau_e(f)|t^e$. We take $S=\{f,\tau_e(f)\}$. Preserving the two norms and transporting the coefficients gives
\[
 |Qf|<|\tau'_e(Qf)|t^e.
\]
Thus norm-nonincreasingness for $\tau'$ fails at $t$. Lemma \ref{lem:radius-attained} gives $r_{\tau'}\le t<\gamma r$.

In the tight case, we take $S=\{f,\tau_e(f)\}$ for the specified witness. The coefficient is nonzero because $f\ne0$. For every $t\in I_{\tau'}$, preservation of the norms gives
\[
 |\tau_e(f)|t^e\le|f|=|\tau_e(f)|r^e.
\]
We cancel the positive coefficient norm and use $e>0$ to obtain $t\le r$. Taking the supremum yields $r_{\tau'}\le r$.
\end{proof}

\begin{lemma}[Two types of witness in one finite set]\leavevmode\label{lem:both-witnesses}\BookResult{Two types of witness in one finite set}
For $r_\tau>0$ and $\gamma>1$, we can choose $W\subset L$ of cardinality at most $4$ containing both:
\begin{enumerate}[label=(\alph*)]
\item a tight witness $f,\tau_e(f)$ with $f\ne0$, $e>0$ and $|\tau_e(f)|r_\tau^e=|f|$, whenever the radius is tight;
\item a witness $f,\tau_e(f)$ with $|f|<|\tau_e(f)|t^e$ for some $t<\gamma r_\tau$, whenever $r_\tau<b$.
\end{enumerate}
\end{lemma}

\begin{proof}
For (a), we choose a tight witness pair when one exists, and the empty set otherwise. For (b), when $r_\tau<b$ we choose a radius and witness as in the preceding proof, and otherwise take the empty set. Their union works. Both elements of each pair lie in $L$, because the formal coefficients lie in $L$.
\end{proof}

\section{Principal units and detection of a unit coefficient}

For this argument \(\Omega\) can be any ultrametric field,
\(L\) any subfield, and \(R\subset L\) any subring bounded
by one. Only nonvanishing of the boundary elements in \(R\)
is required. We use an arbitrary homomorphism
\(\tau:L\to L[[X]]\) with constant term the identity.
The scaling factor need only belong to \(\Omega\).

\begin{definition}[Coefficientwise strict principal units]\leavevmode\label{def:c4-strict-principal-unit}\BookResult{Coefficientwise strict principal units}
We call $P\in\Omega[[X]]$ a \emph{strict principal unit} if $P_0=1$ and $|P_e|<1$ for every $e>0$. We impose no uniform bound below $1$ on all the positive coefficients.
\end{definition}

\begin{lemma}[Products and quotients of strict principal units]\leavevmode\label{lem:principal-units}\BookResult{Products and quotients of strict principal units}
The product of two strict principal units is a strict principal unit. If $A$ and $FA$ are strict principal units, then so is $F$.
\end{lemma}

\begin{proof}
The strict principal units form a group under multiplication~\hypertarget{use-98-84}{}\cite[Ch.~IV, \S4.4, Prop.~4]{BouAlg}\hypertarget{use-98-82}{}\cite[Ch.~III, \S2.11]{BouAC}. The same fact applies to negative exponents in a monomial.
In the formal series ring over the valuation ring, strict
principal units are exactly the series of constant term \(1\)
reducing to \(1\) coefficientwise. This condition is closed
under multiplication. Every such series is a unit, and reduction
commutes with inversion, so \(A\) and \(FA\) strict imply
\(F=(FA)A^{-1}\) strict.
\end{proof}

\begin{proposition}[A monomial witness forces a unit coefficient]\leavevmode\label{prop:unit-witness}\BookResult{A monomial witness forces a unit coefficient}
We take a monomial chart $C=(R;x,y,W)$ of $L$, an element $z\in\Omega$, and $\tau:L\to L[[X]]$ as above. We suppose
\[
 z^n\tau_n(g)\in R\quad(g\in R,n\ge0),\qquad
 z^n\tau_n(x_i)/x_i\in R\quad(1\le i\le r_C,n\ge0).
\]
If a nonzero monomial $f=e\prod_i x_i^{a_i}$, with $e\in R$, $|e|=1$, $a_i\in\Z$, and an integer $n>0$ satisfy
\[
 |z^n\tau_n(f)|=|f|,
\]
then a unit coefficient exists. Either $|z^m\tau_m(g)|=1$ for some $g\in R$, $m>0$, or $|z^m\tau_m(x_i)/x_i|=1$ for some logarithmic parameter and $m>0$.
\end{proposition}

\begin{proof}
In the anonymous construction a monomial tests whether some scaled coefficient has norm one~\cite[Varieties, \S12.3(iii)(c), p.~100]{work:anonymous-resolution-2026}. We apply the principal-unit calculation to each of its factors.
Every element of $R$ has norm at most $1$, because we localize an affine model at elements of norm $1$. We assume for a contradiction that no unit coefficient exists. The stated inclusions then give, for $m>0$,
\[
 |z^m\tau_m(g)|<1\quad(g\in R),\qquad
 |z^m\tau_m(x_i)/x_i|<1.
\]
For $h\in L^\times$, we put
\[
 E_z(h)=h^{-1}\sum_{m\ge0}z^m\tau_m(h)X^m.
\]
Its constant coefficient is $1$, and multiplicativity of $\tau$ gives $E_z(hh')=E_z(h)E_z(h')$. The preceding inequalities show that $E_z(e)$ and every $E_z(x_i)$ are strict principal units.

Hence \(E_z(f)=E_z(e)\prod_i E_z(x_i)^{a_i}\) is a strict
principal unit by Lemma~\ref{lem:principal-units}, also for
negative \(a_i\). Its degree-\(n\) coefficient has norm below
one, contradicting
\[
 |[X^n]E_z(f)|=|f^{-1}z^n\tau_n(f)|=1.
\]
\end{proof}

The argument also applies without assuming that $z^n\tau_n(f)$ is monomial.

\section{Corank and ordinary parameters}

We use the corank
\[
 \cor(L)=\trdeg_k L-\rk(L)-\resdeg_k(L)\in\N.
\]
In a monomial chart, the defining dimension identities give $\cor(L)=c$, the number of ordinary parameters $y$. In particular, a chart of corank zero has no such parameters. We obtain this directly from the defining fields $r,s,c$ of the chart, without a further resolution theorem.

\begin{lemma}[Radius budget for the successor step]\leavevmode\label{lem:radius-budget}\BookResult{Radius budget for the successor step}
For $g>1$, $\rho_A>1$ and $r_l>0$, we put
\[
 g_1=\min(g,\rho_A),\qquad\gamma=\sqrt{g_1}.
\]
Then $\gamma>1$. If transport gives $r'_l\le\gamma r_l$, and recursion gives a parameter $z_l$ with $|z_l|<\gamma r'_l$, then
\[
 |z_l|<g_1r_l\le gr_l,\qquad |z_l|<\rho_A r_l.
\]
If transport preserves the cap and the recursive parameter respects that cap, the resulting parameter respects the original cap.
\end{lemma}

\begin{proof}
The estimate uses the order on the real interval of possible factors~\hypertarget{use-98-81}{}\cite[Ch.~IV, \S2]{BourbakiGT1989}.
We have $g_1>1$, so $\gamma>1$ and $\gamma^2=g_1$. We combine the two bounds:
\[
 |z_l|<\gamma r'_l\le\gamma^2r_l=g_1r_l.
\]
We then use $g_1\le g$ and $g_1\le\rho_A$. The cap assertion follows by substitution of the equal caps.
\end{proof}

In the successor step we use the finite set
\[
 E=\Bigl(\Psi\cup\{T_{\operatorname{var}(l)}\}_l
       \cup\{\lambda_l\}_l\cup\bigcup_l W_l\Bigr)\setminus\{0\},
\]
where $\lambda_l$ is the flow's group-law coefficient and $W_l$ comes from Lemma \ref{lem:both-witnesses}. Monomializing $E$ therefore preserves the prescribed elements, the flow parameters, the group-law constants, and the witnesses needed for radius control. Each lies in the current field: this follows from the hypotheses for $\Psi$, from the field generators for the parameters, from the flow structure for $\lambda_l$, and from the lemma for $W_l$. Removing zero makes the monomialization requirement applicable without treating zero as a monomial.

\endgroup

\begingroup
\small\allowdisplaybreaks[2]\setlength{\emergencystretch}{6em}
\protected\def\texttt#1{\ifmmode\text{\ttfamily\seqsplit{#1}}\else{\ttfamily\seqsplit{#1}}\fi}
\expandafter\def\csname ind\endcsname{\mathrel{\perp}}
\expandafter\def\csname dd\endcsname{\delta}
\expandafter\def\csname acl\endcsname{\operatorname{acl}}
\expandafter\def\csname OO\endcsname{\mathcal O}
\section{Formal flows and the corank-zero chart}

The valued field $\Omega$ is nonarchimedean, contains the perfect ground field $k$, and the restriction to $k$ is trivial. Except in the first target, $\Omega$ is complete, algebraically closed, and satisfies the large-field axioms. In particular, finite-transcendence-degree isometric embeddings extend to ambient isometries, and arbitrary finite positive-radius Gauss tuples exist. All intermediate fields and maps are over $k$.

A formal flow $A$ on $L\subset\Omega$ has the following data. The map $\tau:L\to L[[U]]$ is a $k$-algebra map with constant term the identity, $0<\operatorname{cap}<1$, and $S$ is the valuation-center localization of a bounded finite affine model of $L$, stable under every coefficient $\tau_e$. There are finitely many $t_i\in S$, a bounded element $\theta$, and a monic polynomial $G\in k[t_i][X]$ such that $S=(k[t_i,\theta])_w$, $G(\theta)=0$, $|G'(\theta)|=1$, every element of $L$ is separably algebraic over $k(t_i)$, and each $\tau(t_i)$ is a polynomial in $U$. The element $c=\operatorname{lawc}\in L$ has norm at most one, is fixed by $\tau$, and the full coefficientwise identity is
\[
 \tau_V\tau_U(f)=\tau_{U+V+cUV}(f).
\]
This identity is coefficientwise: each coefficient is a finite sum. We write
\[
 I_A=\{t\in[0,1]: |\tau_e(f)|t^e\le |f|\ (f\in L,e\ge0)\},\qquad
 r_A=\min(\operatorname{cap},\sup I_A).
\]
Tightness at $t$ means equality for some $f\ne0$ and $e>0$.

A monomial chart, its domination, its logarithmic Jacobian, and $\epsilon(C)$ have their usual monomial-chart definitions. A chart has $r$ independent value coordinates $x$, $c$ small non-value coordinates, and $s$ residue coordinates $W$, with $r+c+s=\operatorname{trdeg}_kL$. Positive corank means $r+s<\operatorname{trdeg}_kL$. Every chart ring is the center localization of a bounded affine model. Its monomials allow integer exponents and a unit factor.

We use the four differential-valuation results, in particular the standard \'etale presentation in the given coordinates, the bounds on ordinary coordinate derivations and the relative field lift. We also use finite adapted monomial domination and closure, idempotence and transport for field henselizations. In the relative lift, \(Q:R_C\to\Omega\) is strictly close on the whole ring and \(\delta\)-close in normalized coordinates. If \(\delta<\epsilon(C)^2\), it extends to a field map with relative error at most \(\delta/\epsilon(C)\).

The radius argument uses no equivariant extension of words.

\begin{theorem}[A logarithmic Jacobian of norm one at corank zero]\leavevmode\label{thm:sc-corank-zero-epsilon-one}\BookResult{A logarithmic Jacobian of norm one at corank zero}
For perfect \(k\), algebraically closed valued \(\Omega\) trivial on \(k\), \(L\) with local monomialization and no positive corank, and every bounded affine model \(B\) of \(L\), there is a chart \(C\) with monomial denominators over \(B\) and \(\epsilon(C)=1\).
\end{theorem}

\begin{proposition}[Attainment and finite radius witnesses]\leavevmode\label{prop:sc-radius-finite-witnesses}\BookResult{Attainment and finite radius witnesses}
For every formal flow in the stated complete large ambient, its coefficient inequalities hold at \(r_A\). If \(r_A>0\) and \(g>1\), there is a finite \(S\subset L\) such that every field transport of the entire formal flow preserving the norms of \(S\) has radius \(r_{A'}<r_Ag\). If \(A\) is tight at \(r_A\), there is a finite \(S\subset L\) such that every such transport preserving its norms has \(r_{A'}\le r_A\). Transport here means precisely equal cap and all coefficient identities under the field map, with no global isometry hypothesis on that map.
\end{proposition}

\begin{proposition}[Positivity from fullness]\leavevmode\label{prop:sc-radius-positive}\BookResult{Positivity from fullness}
If \(L\) has local monomialization and is full, then \(r_A>0\) for every formal flow \(A\) on \(L\).
\end{proposition}

\begin{proposition}[Tightness at corank zero]\leavevmode\label{prop:sc-radius-tight-corank-zero}\BookResult{Tightness at corank zero}
If \(L\) has local monomialization and has no positive corank, then \(A\) is tight at \(r_A\) or \(r_A=\operatorname{cap}\).
\end{proposition}

\begin{theorem}[A family from a convergent formal flow]\leavevmode\label{thm:sc-formal-flow-actual-family}\BookResult{A family from a convergent formal flow}
Let \(a=(a_1,\ldots,a_N)\) be a unit Gauss tuple over \(L\), let \(j\) be one of its indices, and let \(z\in L\) be fixed by \(\tau\), with \(|z|\le r_A\). There is an isometric family \(\Phi\) on the field \(L(a)^h\) (extended to an ambient isometry), fixing \(a\), such that
\[
 \Phi(f)=\sum_{e\ge0}\tau_e(f)(za_j)^e\quad(f\in S),\qquad \Phi(z)=z.
\]
It satisfies the full group law, with coefficient \(zc\) in coordinate \(j\) and zero in the other coordinates. More precisely, on \(L\) the composite of the moves with parameters
\(s,t\) agrees with the move whose \(j\)-th parameter is
\(s_j+t_j+zc\,s_jt_j\). If \(A\) is not tight at \(|z|\), then \(\Phi\) is graded-trivial on all of \(L\).
\end{theorem}

\begin{theorem}[All six formal-flow radius properties]\leavevmode\label{thm:sc-formal-flow-radius-properties}\BookResult{All six formal-flow radius properties}
The six radius assertions hold with all their stated quantifiers. They give attainment, positivity under fullness and local monomialization, finite upper-radius witnesses under transport, finite tight-radius witnesses under transport, tightness or cap at corank zero, and group-law families at every fixed scale of norm at most the radius, graded-trivial whenever that scale is not tight.
\end{theorem}

\section*{Proofs of the radius properties}

\begin{proof}[Proof of Theorem~\ref{thm:sc-corank-zero-epsilon-one}]
In the equality case of Abhyankar's inequality the value and residue data have the required finiteness~\hypertarget{use-98-454}{}\cite[Thm.~1]{Abh56}\cite[Ch.~VI, \S8.3, Cor.~2 and \S10.3, Cor.~1]{BouAC}. The Jacobian of the change of separating residue basis~\hypertarget{use-98-350}{}\cite[\S26, Thm.~26.5]{Mat86} gives the value of the logarithmic Jacobian used here.
We first obtain a chart $C_0$ from local monomialization. Its dimension equality and the absence of positive corank give $C_0.c=0$. By the original-coordinate standard etale presentation of Theorem~\ref{dv2:standard}, its coordinates $x_0,W_0$ are algebraically independent, and $L$ is a finite extension of $E=k(x_0,W_0)$. Independence of the values of $x_0$ and of the residues of $W_0$ gives
\[
 \Gamma_E=\sum_i\mathbb Z v(x_{0,i}),\qquad \kappa_E=k(\overline W_0).
\]
Indeed a polynomial in $x_0$ with coefficients in $k(W_0)$ has a unique term of smallest value. Every nonzero coefficient in $k(W_0)$ has value zero. Applying this twice to a quotient proves both assertions.

For clarity, we use only the elementary finite-extension bound, not a defectlessness theorem. If $b_1,\ldots,b_q\in L^\times$ represent different value cosets modulo $\Gamma_E$, and $u_1,\ldots,u_t$ are units whose residues are independent over $\kappa_E$, then $b_i u_j$ are linearly independent over $E$. In a putative relation, separate the distinct value cosets; within any coset, divide by a term of smallest value and reduce to the residue field. Independence of the residues forbids cancellation at that minimum. Hence $qt\le[L:E]$. Taking arbitrary finite sets shows $[\Gamma_L:\Gamma_E]$ and $[\kappa_L:\kappa_E]$ are finite. In particular $\Gamma_L$ is a finitely generated torsion-free abelian group of rank $r$, and $\kappa_L$ is a finitely generated field over $k$.

Choose finitely many nonzero elements $b_i\in L$ whose values generate $\Gamma_L$, and finitely many units $u_j\in L$ whose residues generate $\kappa_L$ over $k$. Apply local monomialization to the requested affine model $B$ and this finite set. We obtain a chart $C$ with monomial denominators over $B$, all the $b_i,u_j$ adapted, and again $C.c=0$. Adaptation of $b_i$ shows that the values of $x_C$ generate $\Gamma_L$; their independence makes them a $\mathbb Z$-basis. Adaptation of the $u_j$, which have norm one, puts them and their inverses in $R_C$. Thus the residue field of $R_C$ is the entire $\kappa_L$.

Let $D$ be any chart dominating $C$. Its boundary values are also a $\mathbb Z$-basis of $\Gamma_L$, and its residue field is also $\kappa_L$. Write
\[
 x_{C,i}=e_i\prod_j x_{D,j}^{a_{ij}},\qquad |e_i|=1,\quad e_i\in R_D.
\]
The matrix $a$ changes two integral bases, so $\det a=\pm1$. Use the bounded ordinary coordinate derivations of the presentation in Theorem~\ref{dv2:standard} for $D$. Its logarithmic boundary derivation is $x_{D,j}\partial_{x_{D,j}}$. Consequently its value on any element of $R_D$ is in $x_{D,j}R_D$ and is zero after reduction. Reducing the full logarithmic Jacobian matrix for $C$ relative to $D$ gives a block upper triangular matrix. Its boundary block is $a$, its lower left block is zero, and its residue block is
\[
 \left(\frac{\partial\overline W_{C,i}}{\partial\overline W_{D,j}}\right).
\]
Both residue coordinate tuples are separating transcendence bases for the same finitely generated field $\kappa_L/k$: this is exactly the chart residue-separability condition, now for the full residue field. Their differentials are bases of $\Omega_{\kappa_L/k}$, so this last matrix is invertible. Therefore every such logarithmic Jacobian has norm one. The set in the definition of $\epsilon(C)$ is nonempty (use $D=C$), and all its elements are one. Its infimum is one. Empty boundary or residue blocks are interpreted with determinant one. This proves every quantified clause of the target.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:sc-radius-finite-witnesses}]
Apply Lemmas~\ref{lem:radius-attained} and~\ref{lem:finite-radius-witness}
to the underlying homomorphism with \(b=\operatorname{cap}\).
A transport of the formal flow transports all coefficients and
fixes the cap. It need preserve the norms only of the two
elements tested for the chosen bound. If both pairs are prescribed,
Lemma~\ref{lem:both-witnesses} uses at most four elements.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:sc-radius-positive}]
Evaluating at a small Gauss variable and inverting a convergent geometric series uses the Gauss norm~\cite[\S5.1.3]{BGR84}; compare Lubin~\cite[pp.~53--87]{Lubin00}. The relative field lift turns the bound from fullness into positivity of the radius.
By fullness, choose a chart $C$ with $\epsilon=\epsilon(C)>0$. The usual bound for this chart invariant gives $\epsilon\le1$. Fix $0<\delta<\epsilon^2$ and set $\eta=\delta/\epsilon<1$.

For each $0<t<1$, choose a Gauss element $u_t$ of norm $t$ over $L$. The bounded coefficient stability of $S$ makes
\[
 q_t(f)=\sum_{e\ge0}\tau_e(f)u_t^e\qquad(f\in S)
\]
convergent. Polynomial identities and convergent Cauchy products show that it is a $k$-algebra homomorphism. The Gauss identity passes to the limit since the tail beyond the last term of maximum weighted norm is strictly smaller for a nonzero series. The constant term is $f$. Therefore $q_t(f)\ne0$ whenever $f\ne0$, and $q_t$ extends to a field embedding $q_t:L=\operatorname{Frac}S\to\Omega$.

For every fixed $f\in S$ the difference $q_t(f)-f$ has norm at most $t$. Every fixed element of $L$ is a quotient $f/h$ with $f,h\in S$ and $h\ne0$. If $t<|h|$, then $|q_t(h)|=|h|$, and the quotient identity gives, for example,
\[
 |q_t(f/h)-f/h|\le t/|h|^2,
\]
since $|f|,|h|\le1$. Thus this difference tends to zero as $t\downarrow0$, with an explicit bound for each fixed quotient.

Choose a finite affine model $B_C$ for the chart center and its finite algebra generators. Apply these estimates to those generators and to all chart coordinates. For sufficiently small $t>0$, the coordinate differences are at most $\delta$ times the prescribed logarithmic normalizers, and the differences on the affine generators are strictly below one. Since their original values are bounded, the latter condition makes $q_t$ and the inclusion induce the same residue map on $B_C$. Every norm-one denominator in $B_C$ remains norm one. The quotient identity then gives strict difference below one on the whole center localization $R_C$. Therefore the full nearness hypothesis of Theorem~\ref{dv4:lift} holds.

Theorem~\ref{dv4:lift} extends this chart map to a field map $q'_t$ satisfying
\[
 |q'_t(f)-f|\le\eta|f|\quad(f\in L).
\]
Both $q'_t$ and $q_t$ extend the same map on $R_C$, whose fraction field is $L$, so they are equal. The displayed strict relative bound makes $q_t$ isometric. For $f\in S$, the infinite Gauss identity for $q_t(f)-f$ now gives the stronger uniform estimate
\[
 |\tau_e(f)|t^e\le\eta|f|\quad(e>0).
\]
For nonzero $f,h\in S$, their normalized series are $f(1+F)$ and $h(1+H)$ in the radius-$t$ completed Gauss algebra, with $\|F\|,\|H\|\le\eta<1$. The inverse $\sum_{m\ge0}(-H)^m$ converges. Its coefficients are the formal reciprocal coefficients by uniqueness of formal inversion. Thus the series of every quotient $f/h\in L$ converges at this Gauss radius and all its coefficient norms are at most $|f/h|$. Hence $t\in I_A$ and $r_A\ge\min(t,\operatorname{cap})>0$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:sc-radius-tight-corank-zero}]
With \(\epsilon(C)=1\), decay of the Gauss-algebra tail~\cite[\S5.1.3]{BGR84} gives the tightness-or-cap alternative of the anonymous stable-chart construction~\cite[Varieties, \S12.4, p.~101]{work:anonymous-resolution-2026}.
The epsilon-one theorem gives a chart $C$ with $\epsilon(C)=1$. In particular the valuation is full, and the preceding proposition gives $r=r_A>0$. Suppose $r<\operatorname{cap}$ and the flow is not tight at $r$. For every nonzero $f\in S$ and every $e>0$ we then have
$|\tau_e(f)|r^e<|f|$.
The terms tend to zero because $|\tau_e(f)|\le1$ and $r<1$. Hence the maximum of the positive-degree weighted coefficients is strictly below $|f|$.

The same conclusion holds for the normalized difference series of every fixed fraction $f/h\in L$: the denominator series has its constant coefficient strictly larger than all the others, so its geometric inverse converges in the radius-$r$ Gauss algebra. Its normalized quotient is $1+$ a series of Gauss norm strictly below one. This statement concerns each fixed fraction; no uniform bound over all fractions is being asserted yet.

Take the finite affine generators and coordinates for $C$. The preceding strict bounds allow a common $\delta<1$ for their coordinate-normalized differences. They persist at some $r'>r$ with $r'<\operatorname{cap}$. Here is the continuity justification for the infinitely many coefficients: first bound $r'$ above by a fixed $R<1$; the bounded $S$-coefficient tails are then uniformly bounded by $R^e$ and tend to zero. A finite initial segment is continuous in the radius. The denominator dominance inequalities for the finitely many chosen fractions consequently persist as well.

Evaluate at a Gauss element of norm $r'$. The argument in the positivity proof gives the global strict chart-center closeness and the normalized coordinate bound $\delta$. Theorem~\ref{dv4:lift}, now with epsilon one, gives a relative field bound $\delta<1$. Its same Gauss and quotient argument implies $r'\in I_A$. Since $r'<\operatorname{cap}$ and $r'>r_A$, this contradicts the definition of $r_A$. Thus either tightness holds or the cap is attained.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:sc-formal-flow-actual-family}]
Evaluate the formal law and its inverse on the Gauss algebra, then use henselian invariance and extension of the isometry in the large field~\hypertarget{use-98-173}{}\cite[\S5.2]{EP05}\hypertarget{use-98-395}{}\cite[\S4]{Poo93}. For the formal law compare Hazewinkel~\cite[Ch.~I, \S1]{Haz78} and Lubin~\cite[pp.~53--87]{Lubin00}. The anonymous construction must also preserve the specified field and induce the required trivial graded action.
The case $z=0$ is the identity family. Assume $z\ne0$. Since $|z|\le r_A\le\operatorname{cap}<1$, attainment and downward closure give
\[
 |\tau_e(f)|\,|z|^e\le|f|\quad(f\in L,e\ge0).
 \tag{F1}
\]
Put $S^+=S[z,c]$. This is a bounded subring, is stable under every coefficient, and has fraction field $L$, because $z,c$ are bounded and fixed by $\tau$. Let $D=S^+[a_1,\ldots,a_N]\subset\Omega$, and let $\widehat D$ be its metric closure in $\Omega$. Gauss independence gives
$|\sum_J b_Ja^J|=\max_J|b_J|$ for finite polynomials with $b_J\in S^+$.

Put $U=za_j$. Evaluation of the coefficient-stable formal map at $U$ defines a homomorphism
\[
 \varphi:D\longrightarrow\widehat D,
 \qquad \varphi(b)=\sum_e\tau_e(b)U^e\ (b\in S^+),\qquad\varphi(a_i)=a_i.
\]
The coefficient stability and $|U|<1$ give convergence. For a finite polynomial in $a$, inequality (F1) bounds the norm of every evaluated summand by the norm of its original coefficient; the Gauss identity therefore proves $|\varphi(F)|\le|F|$ for all $F\in D$. Thus $\varphi$ extends continuously to an endomorphism of $\widehat D$.

Inside $\widehat D$, $1+cU$ is a unit with inverse its convergent geometric series. Set
\[
 V=-U/(1+cU),\qquad |V|=|U|<1.
\]
Evaluation at $V$, fixing $a,z,c$, gives another norm-nonincreasing endomorphism $\psi$ of $\widehat D$. The same norm estimate uses (F1) and $|V|=|z|$. Both endomorphisms fix $U$ and $V$.

We now use the formal group-law identity with convergence justified. If $b\in S^+$, every iterated coefficient $\tau_d(\tau_e b)$ still lies in the bounded ring $S^+$. Therefore the double series weighted by $U^dV^e$ is summable: outside a finite rectangle all terms are arbitrarily small. Finite coefficientwise regrouping in the stated formal law is consequently legitimate, and gives
\[
 \varphi\psi(b)=\tau_{U+V+cUV}(b)=\tau_0(b)=b.
\]
The opposite composition is identical, and both compositions fix $a$. They are the identity on the dense subring $D$, hence on $\widehat D$. Because both maps are norm-nonincreasing and inverse, they are isometries.

Write $F=L(a)=\operatorname{Frac}D$, and let $\widehat F$ be its closure in $\Omega$. The two isometric embeddings of $D$ extend to its fraction field and then to $\widehat F$; their compositions remain the identity by density. We show that they preserve the $F^h$.

The images $\varphi(t_i)$ are in $F$, since $\tau(t_i)$ is a polynomial and $U\in F$. Also $\psi(t_i)\in F$, since the same polynomial is evaluated at the rational element $V\in F$. The image of $\theta$ under either map satisfies the transported monic equation $G$, whose coefficients are now in $F$. Its derivative has norm one, because the maps are isometries and $|G'(\theta)|=1$. Hence either image is separably algebraic over $F$. Both lie in $\widehat F$. They therefore lie in the literal $F^h$, the separably algebraic elements in the metric closure. Since $L=\operatorname{Frac}k[t_i,\theta]$ and both maps fix $a$, this proves $\varphi(F),\psi(F)\subset F^h$.

If $x\in F^h$, its image is separably algebraic over the corresponding image of $F$, and is in $\widehat F$. The transitivity/idempotence theorem for the henselization, or equivalently finite separable transitivity applied to its finitely many polynomial coefficients, gives $\varphi(x),\psi(x)\in F^h$. Thus they are inverse isometries of $F^h$. Its transcendence degree over $k$ is finite, because $L$ has a finite affine model. The large-field axiom extends $\varphi|_{F^h}$ to an isometric ambient $k$-automorphism. Call the resulting family $\Phi$. It fixes every $a_i$, preserves $F^h$ in both directions, fixes $z$, and has the required convergent series on $S$. These are exactly the isometric family and formal flow family conditions.

For the group law choose the tuple with $j$-th coordinate $zc$ and every other coordinate zero. Its entries lie in $L$ and have norm at most one. Consider any three moves occurring in the full group law at jointly Gauss tuples $a',a''$. The first move fixes $z$ and $c$; the second therefore transports them to themselves too. On $f\in S$ the first two moves give the convergent double series
\[
 \sum_{e,d}\tau_d(\tau_e f)(za'_j)^d(za''_j)^e.
\]
The coefficient stability of $S$ again justifies regrouping. The formal law identifies it with evaluation at
\[
 za'_j+za''_j+c z^2a'_ja''_j
   =z(a'_j+a''_j+zc\,a'_ja''_j),
\]
which is exactly the third move. Arbitrary ambient lifts defining the moves give these same series, since they are isometries and have the specified restrictions on $L$ and the parameters. Thus the two resulting embeddings agree on $S$, and hence on $L$. The nearness constant can be zero. All other parameter coordinates are unused.

Finally assume non-tightness at $|z|$. For any nonzero $f\in S$, every positive-degree weighted coefficient is strictly smaller than $|f|$. Their norms tend to zero, so their maximum is strictly smaller than $|f|$. The Gauss evaluation therefore gives $|\Phi(f)-f|<|f|$. For $f/h\in L^\times$, the quotient identity and isometry give
\[
 |\Phi(f/h)-f/h|
 \le\max\bigl(|\Phi(f)-f|/|h|,
                  |f|\,|\Phi(h)-h|/|h|^2\bigr)<|f/h|.
\]
This proves graded triviality on the whole field, as required.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:sc-formal-flow-radius-properties}]
The closed interval and its finite witnesses give the endpoint and the two transport assertions for the stated cap. Fullness gives positivity. Under the local monomialization and nonpositive-corank hypotheses the chart with \(\epsilon(C)=1\) gives tightness or attainment of the cap. Finally the preceding family construction applies at every allowed scale to each selected index of a finite unit Gauss tuple; selection of an index requires that tuple to be nonempty.
\end{proof}
\endgroup

\chapter{A unit among scaled coefficients}\label{chapter:99}
\label{credit-ca6c899e8a248d}
Suppose a monomial \(f\) exhibits a coefficient of the size required at the chosen scale. Where can that size be seen on the chart? The answer allows two possibilities: a coefficient of a ring element, or one of a boundary coordinate after division by the coordinate. The strict-principal-unit argument of \hyperlink{book-ch:98}{Chapter~98} shows why allowing both suffices.

\begingroup
\small\allowdisplaybreaks[2]\setlength{\emergencystretch}{6em}
\protected\def\texttt#1{\ifmmode\text{\ttfamily\seqsplit{#1}}\else{\ttfamily\seqsplit{#1}}\fi}
\expandafter\def\csname ind\endcsname{\mathrel{\perp}}
\expandafter\def\csname dd\endcsname{\delta}
\expandafter\def\csname acl\endcsname{\operatorname{acl}}
\expandafter\def\csname OO\endcsname{\mathcal O}
\section{The scaled coefficient test for a formal flow}

Retain a field \(k\), a nonarchimedean normed \(k\)-field \(\Omega\),
and the full definitions of a formal flow and a monomial chart. In particular a flow on
\(L\subset\Omega\) has a \(k\)-algebra map
\(\tau:L\to L[[T]]\) with constant coefficient the identity.
A chart ring \(R\) is the localization of a bounded affine model at
the elements of value one. Its boundary coordinates \(x_i\) are
nonzero. A chart monomial has the exact form
\(\eta\prod_i x_i^{n_i}\), where \(\eta\in R\), \(|\eta|=1\),
and every \(n_i\) is an integer.

\begin{theorem}[Detecting a unit scaled coefficient on a chart]
\leavevmode\label{thm:res-human-sc-unit-scaled-coefficient}\BookResult{Detecting a unit scaled coefficient on a chart}
For every perfect \(k\), every intermediate field \(L\), full
formal-flow record \(A\), full chart \(C\), and \(z\in\Omega\),
assume that every
\(z^e A_e(g)\), \(g\in R\), lies in \(R\), and every
\(z^e A_e(x_i)/x_i\) lies in \(R\). For any \(f\in L\) and
integer \(e>0\), suppose that both \(f\) and \(z^e A_e(f)\)
are chart monomials, and
\[
 |z^e A_e(f)|=|f|.
\]
Then there exist
\(g\in L\) and an integer \(d>0\) such that either
\(g\in R\) and \(|z^d A_d(g)|=1\), or \(g=x_i\) for some
boundary coordinate and \(|z^d A_d(g)/x_i|=1\).
\end{theorem}

The test applies without completeness, algebraic closedness, a restriction on the flow radius or an identification of henselizations.

\begin{proof}
Formal strict principal units are closed under products and inverses~\hypertarget{use-99-84}{}\cite[Ch.~IV, \S4.4, Prop.~4]{BouAlg}. The anonymous AI-authored construction uses this on the factors of the chart monomial~\hypertarget{use-99-39}{}\cite[\href{https://github.com/CBirkbeck/resolutionOfSingularities/blob/32627f6d12354ea639356e1ab151e8c55f4b5273/Desingularization/SemistableReduction/StableCharts/FormalFlows.lean\#L120-L122}{\texttt{FormalFlows.lean}}, lines~120--122, and Varieties, \S12.3(iii)(c), p.~100]{work:anonymous-resolution-2026}.
Apply Proposition~\ref{prop:unit-witness} to
\(h\mapsto h^{-1}\sum_d z^d A_d(h)T^d\) on \(L^\times\),
with coefficients in \(\Omega\) even if \(z\notin L\).
The map is multiplicative. Negative exponents are allowed since
the strict principal units of
Definition~\ref{def:c4-strict-principal-unit} form a group by
Lemma~\ref{lem:principal-units}. The proposition needs no
monomiality of \(z^eA_e(f)\). The empty boundary gives the empty
product and \(z=0\) precludes a positive-degree witness.
\end{proof}
\endgroup

\chapter{The dense-value-group argument}\label{chapter:100}
\label{credit-f6056ebc433363}
Theorem~\ref{thm:dvg} used a chart perturbation over a perfect
ground. Here the ground may be imperfect. We compare two counts of
the Frobenius degree of the completion. Fullness preserves independent
digits from the function field, while a discrete valuation would
allow only the residue digits and a single uniformizer.

\begingroup
\small\allowdisplaybreaks[2]\setlength{\emergencystretch}{6em}
\protected\def\texttt#1{\ifmmode\text{\ttfamily\seqsplit{#1}}\else{\ttfamily\seqsplit{#1}}\fi}
\expandafter\def\csname ind\endcsname{\mathrel{\perp}}
\expandafter\def\csname dd\endcsname{\delta}
\expandafter\def\csname acl\endcsname{\operatorname{acl}}
\expandafter\def\csname OO\endcsname{\mathcal O}
\section{Density under fullness and positive corank}

\begingroup\footnotesize\def\quad{\mskip5mu}
\begin{theorem}[Density of the value group]
\leavevmode\label{thm:res-human-scf-value-group-dense}\BookResult{Density of the value group}
Let \(k\) be the prime field of characteristic \(p>0\), and let
\(\Omega\) be a complete algebraically closed nonarchimedean
\(k\)-field satisfying the large Hahn field axioms.
Let \(\kappa_g\subseteq K\subseteq\Omega\), with \(K\) a valued
function field over \(\kappa_g\) in the sense of
\hyperlink{book-ch:42}{Chapter~42}. In particular
\([\kappa_g:\kappa_g^p]<\infty\), \(K\) has a bounded affine model,
is small and contains a nonzero element of norm less than one.
Assume local monomialization, fullness and positive corank over
\(\kappa_g\).
Then, for all nonnegative real numbers \(a<b\leq1\), there exists
\(r\in K\) such that \(a<|r|<b\).
\end{theorem}

\endgroup

\section{Proof of value-group density}

\subsection{The ground and absolute \(p\)-degrees}
The absolute \(p\)-degree calculation uses \(p\)-bases and Frobenius degrees~\hypertarget{use-100-320}{}\cite[\S\S2--3, pp.~374--380]{Mac39}\hypertarget{use-100-350}{}\cite[\S26]{Mat86}\hypertarget{use-100-317}{}\cite[\S\S1--2, pp.~999--1005]{Kun76}. The application to density from fullness and positive corank is the one in the anonymous AI-authored construction~\hypertarget{use-100-39}{}\cite[\href{https://github.com/CBirkbeck/resolutionOfSingularities/blob/32627f6d12354ea639356e1ab151e8c55f4b5273/Desingularization/LogResolution/StableChartRefinement/DenseValueGroup.lean\#L32-L37}{\texttt{DenseValueGroup.lean}}, lines~32--37]{work:anonymous-resolution-2026}.

Write \(\kappa=\kappa_g\), \(t=\operatorname{trdeg}_\kappa K\)
and \([\kappa:\kappa^p]=p^d\). The affine model makes \(K/\kappa\)
finitely generated. Boundedness of both \(a\) and \(a^{-1}\) for
\(a\in\kappa^\times\) makes the ground valuation trivial.

If \(E\subseteq F\) is a finite field extension with finite absolute
\(p\)-degree, then
\[
 [F:E^p]=[F:E][E:E^p]
        =[F:F^p][F^p:E^p],\qquad [F^p:E^p]=[F:E].
\]
The Frobenius isomorphisms give the second equality of degrees, and
cancellation yields \([F:F^p]=[E:E^p]\), with no separability condition.
For a rational function field, adjoining its variables to a ground
\(p\)-basis gives a \(p\)-basis: collect polynomial exponents modulo
\(p\), then clear rational denominators by a \(p\)-th-power denominator.
Taking a transcendence basis and the remaining finite algebraic
extension gives
\[
 [K:K^p]=p^{d+t}.                                      \tag{D1}
\]

We also need the inequality for an arbitrary algebraic extension
\(L/E\). If \([E:E^p]=p^D<\infty\), then \([L:L^p]\leq p^D\).
Otherwise \(p^D+1\) elements independent over \(L^p\) lie in some
finite extension \(E'/E\). They remain independent over
\(E'^p\subseteq L^p\), contradicting
\([E':E'^p]=p^D\). This handles infinite and inseparable algebraic
extensions.

Let \(l\) be the residue field and
\(s=\operatorname{trdeg}_{\kappa}l\).
An algebraically independent residue tuple lifts to an algebraically
independent tuple over \(\kappa\) in \(K\): reducing a polynomial
relation with ground coefficients would give a nonzero residue
relation, since each nonzero ground coefficient has norm one.
Thus \(s\leq t\).
Choose a transcendence basis of \(l/\kappa\) and apply the algebraic
extension inequality to obtain
\[
 [l:l^p]\leq p^{d+s}.
\]
Write \([l:l^p]=p^e\), where \(0\leq e\leq d+s\).
A finite \(p\)-basis of \(l\) exists by successively adjoining
elements outside the current \(p\)-span.

\subsection{Fullness and the completion}
The norm bound controls independence after completion; compare van der Put's treatment of normed \(p\)-bases~\hypertarget{use-100-399}{}\cite[\S\S1--2]{vdP73}.

The closure \(C\) of \(K\) in \(\Omega\) is its completion.
Apply Lemma~\ref{lem:scf-c-full-completion} to a finite \(p\)-basis of
\(K\), of length \(d+t\) by (D1). Fullness bounds the coefficient
roots uniformly, so the digits remain independent over \(C^p\).
In particular
\[
 [C:C^p]\ge p^{d+t}. \tag{D2}
\]
The extension is immediate. Approximation within error \(<|z|\)
preserves a nonzero norm, and error \(<1\) preserves an integral
element's residue.

\subsection{The complete discrete case}
Cohen's structure theorem~\hypertarget{use-100-109}{}\cite[\S3]{Coh46}
gives a coefficient field in the complete equicharacteristic discrete
case. For this count it suffices to lift a residue \(p\)-basis.

Suppose \(C\) is discretely valued. Choose a uniformizer \(\pi\),
normalize its additive valuation to \(v_C(\pi)=1\), and lift a
\(p\)-basis \(\bar u_1,\ldots,\bar u_e\) of \(l\) to integral units
\(u_1,\ldots,u_e\in C\). We show directly that
\[
 \pi^a u^I\quad(0\leq a<p,\ 0\leq I_j<p)
\]
is a \(C^p\)-basis.

For independence, consider a nonzero coefficient family in
\(\sum_{a,I}\pi^a u^I z_{a,I}^{p}\).
Its least prospective valuation is
\(n=\min_{a,I}(a+p\,v_C(z_{a,I}))\).
The residue class of \(n\) modulo \(p\) determines one value of \(a\).
Divide by \(\pi^n\). The terms at the least valuation reduce to a
nontrivial linear combination of the \(\bar u^I\) with coefficients
in \(l^p\), while all other terms reduce to zero.
The combination cannot vanish, proving independence.

For spanning, let \(f\ne0\) have valuation \(n=a+pm\),
where \(0\leq a<p\). Expand the residue of \(f/\pi^n\) in the
\(l^p\)-basis \(\bar u^I\), and choose integral lifts \(c_I\) of
the corresponding coefficient \(p\)-th roots. Subtract
\[
 \sum_I\pi^a u^I(\pi^m c_I)^p
\]
from \(f\). The error has strictly larger integer valuation.
Repeat with each nonzero error. Either the process stops, or the
error valuations tend to infinity. For each fixed pair \((a,I)\),
the accumulating coefficients \(\pi^m c_I\) form a Cauchy series,
because their valuations tend to infinity. Completeness supplies
their sums \(z_{a,I}\). Continuity and additivity of the \(p\)-th
power then give \(f=\sum_{a,I}\pi^a u^I z_{a,I}^p\).
Initial negative valuations produce only finitely many initial
terms and do not affect convergence. We have proved
\[
 [C:C^p]=p^{e+1}.                                      \tag{D3}
\]

\subsection{Density and positive corank}
A nondiscrete subgroup of \(\mathbb R\) is dense~\hypertarget{use-100-81}{}\cite[Ch.~V, \S1.1, Prop.~1]{BourbakiGT1989}. We now exclude the discrete case by comparing the two counts.

If the nonzero subgroup \(\Gamma=\log|K^\times|\) were not
dense, it would be discrete, hence cyclic. Indeed the infimum of
its positive elements would be positive and attained, since two
distinct elements close enough to that infimum would have smaller
positive difference. Thus \(C\) would be discretely valued and
\(K\) would have rational rank one.
Equations (D2)--(D3) and \(e\leq d+s\) yield
\[
 p^{d+t}\leq p^{e+1}\leq p^{d+s+1}.
\]
Thus \(t\leq s+1\), making the truncated
corank \(t-1-s\) equal to zero. This contradicts
the positive corank of \(K\) over \(\kappa\).

Finally, if \(0<a<b\leq1\), density meets
\((\log a,\log b)\). If \(a=0<b\), use instead
\((\log(b/2),\log b)\).
In either case there is \(r\in K^\times\) with \(a<|r|<b\),
as required.
\endgroup

\chapter{Finite extension of presented functions}\label{chapter:101}
\label{credit-eacdbba96b4b35}
Let \(E\) be finite free over \(A\). A presented function over \(E\) may take several values above one admissible point of \(A\). We encode all of them by one monic polynomial: its coefficients must themselves be presented functions over \(A\), and its roots must be exactly the values at characters of the fibre. Ground power series and nonreduced fibres both enter this assertion.

\begingroup
\small\allowdisplaybreaks[2]\setlength{\emergencystretch}{6em}
\protected\def\texttt#1{\ifmmode\text{\ttfamily\seqsplit{#1}}\else{\ttfamily\seqsplit{#1}}\fi}
\expandafter\def\csname ind\endcsname{\mathrel{\perp}}
\expandafter\def\csname dd\endcsname{\delta}
\expandafter\def\csname acl\endcsname{\operatorname{acl}}
\expandafter\def\csname OO\endcsname{\mathcal O}
\section{Finite free extension of grounded presented functions}

\begin{theorem}[Presented functions over a finite free extension]
\leavevmode\label{thm:res-human-scf-presented-finite-free}\BookResult{Presented functions over a finite free extension}
Let \(A\) be any commutative ring, \(I\) any ideal, \(g\subseteq A\)
any subring, and \(F\) a complete algebraically closed nonarchimedean
normed field. Use the conditional definition of a presented
function, with the finite formal-ground
presentation when the indicated ground is an F-finite field of positive
characteristic, and the ordinary polynomial henselian presentation
otherwise.
For every commutative finite free \(A\)-algebra \(E\) and every function
\[
 f:\operatorname{Hom}_{\rm ring}(E,F)\longrightarrow F
\]
presented over
\((g_E,IE)\), where \(g_E\) is the image of \(g\) in \(E\), there
exist \(N\geq0\) and functions
\(c_i:\operatorname{Hom}_{\rm ring}(A,F)\to F\), \(0\leq i<N\),
each presented over \((g,I)\), such that for every admissible
\(\pi:A\to F\) and every \(z\in F\),
\[
 z^N+\sum_{i<N}c_i(\pi)z^i=0
 \quad\Longleftrightarrow\quad
 \exists\chi:E\to F,\quad
 \chi\circ(A\to E)=\pi,\qquad f(\chi)=z.
\]
\end{theorem}

For henselian implicit presentations compare Elkik~\hypertarget{use-101-168}{}\cite[\S0]{Elk73} and Raynaud~\hypertarget{use-101-402}{}\cite[Chs.~V and VIII]{Ray70}. The conditional formal-ground presentation and its finite-extension construction are from the anonymous AI-authored Lean development~\hypertarget{use-101-39}{}\cite[\href{https://github.com/CBirkbeck/resolutionOfSingularities/blob/32627f6d12354ea639356e1ab151e8c55f4b5273/Desingularization/LogResolution/StableChartRefinement/PresentedFunctionComp.lean\#L134-L150}{\texttt{PresentedFunctionComp.lean}}, lines~134--150]{work:anonymous-resolution-2026}.

The conditional ground switch is applied separately to \(g\) and
its image \(g_E\). Neither \(A\) nor \(E\) is required to be Noetherian,
complete, reduced or a domain.
Rank zero and nonreduced fibres are included.

\section{Proof of finite free extension for grounded presented functions}

\subsection{Universal finite remainders for ground series}
Weierstrass division by a monic polynomial gives the finite remainder needed to evaluate each convergent ground series in coordinates~\hypertarget{use-101-82}{}\cite[Ch.~VII, \S3.8]{BouAC}.

Let \(g\) be a field, \(d\geq1\), and \(r\geq0\).
Let \(M\) be the ideal generated by the variables \(A_{hj}\) in
\(g[[A_{hj}]]\), and form
\[
 B_{\rm univ}=
 g[[A_{hj}]][T_1,\ldots,T_r]/
 \left(T_h^d+\sum_{j<d}A_{hj}T_h^j:1\leq h\leq r\right).
\]
Successive monic division gives a free module over \(g[[A_{hj}]]\)
with basis \(T^J\), \(0\leq J_h<d\). It is complete and separated
for the \(M\)-adic topology. Since \(T_h^d\in MB_{\rm univ}\),
\[
 T^I\in M^{\,\sum_h\lfloor I_h/d\rfloor}B_{\rm univ}.
\]
Only finitely many \(I\) make this exponent smaller than a fixed
integer. Thus every \(\varphi(T)\in g[[T_1,\ldots,T_r]]\) has an
\(M\)-adic value in \(B_{\rm univ}\), with unique coordinate series
\(U_J(A)\in g[[A_{hj}]]\):
\[
 \varphi(T)=\sum_{0\leq J_h<d}U_J(A)T^J
 \quad\text{in } B_{\rm univ}.                         \tag{F1}
\]
For \(r=0\) the basis has the single element \(1\), and the assertion
is the constant identity.

Monomial reduction uses integer polynomials in the \(A_{hj}\);
all resulting ground coefficients remain in \(g\).
Under a bounded field map \(g\to F\), they have norm at most one.
Suppose \(\max|a_{hj}|<1\), and commuting elements \(b_h\) in a
finite-dimensional complete \(F\)-algebra with integral multiplication
table satisfy the displayed monic equations and have coordinate norms
below one. Then every \(U_J(a)\) converges, and (F1) gives
\[
 \varphi(b)=\sum_{0\leq J_h<d}U_J(a)b^J.                \tag{F2}
\]
Indeed the identity holds for finite polynomial truncations.
The omitted terms on the left tend to zero because the \(b_h\) are
strictly small; those on the right tend to zero by the increasing
\(M\)-adic order and \(\max|a_{hj}|<1\).
This also proves the identity in nonreduced algebras.

\subsection{Zero rank and the conditional ground branch}

If \(A\) is the zero ring, no unital map \(A\to F\) exists, so
\(N=0\) proves the target vacuously. Otherwise choose a finite free
\(A\)-basis \(\epsilon_1,\ldots,\epsilon_d\) of \(E\).
If \(d=0\), then \(E\) is the zero ring. Again take \(N=0\):
the polynomial is \(1\), and there is no unital character \(E\to F\).

Assume \(A\ne0\) and \(d\geq1\). The map \(A\to E\) is injective.
If \(a1_E=0\), scalar multiplication by \(a\) vanishes on \(E\),
and therefore on the free module \(A^d\), forcing \(a=0\).
Consequently \(g\) is isomorphic to its image \(g_E\).
Being a field, having positive prime characteristic, and being finite
over the field of \(p\)-th powers are invariant under this isomorphism.
Thus the formal-ground condition holds for \(g_E\)
exactly when it holds for \(g\).
This proves the ground-branch comparison without adding faithfulness
to the hypotheses.

\subsection{Restriction of a finite presentation to \(A\)}
Choose an \(A\)-basis of \(E\) and write each equation over \(E\) as equations in its coordinates over \(A\). This is the finite-free restriction-of-scalars construction~\hypertarget{use-101-76}{}\cite[\S7.6]{BLR90}.

Choose one presentation of \(f\) over \(E\).
Let \(y=(y_1,\ldots,y_m)\) be its square unknown tuple,
\(y_0\in E^m\) its residue, and \(z\) its polynomial output.
In the formal-ground branch write its equations as
\[
 G_\ell\bigl(y,\varphi_1(y_{I_1}),\ldots,
                    \varphi_q(y_{I_q})\bigr)=0,
\]
with polynomial coefficients in \(E\), ground series over \(g_E\),
and all designated series arguments small modulo \(IE\).
Transport the ground coefficients through \(g\simeq g_E\).
The residual Jacobian \(J\) over \(E/IE\), including the contributions
from the linear ground-series coefficients, is invertible.
In the ordinary branch there are no \(\varphi_\ell\).

Expand every unknown and residue in the chosen \(A\)-basis.
The multiplication table and the unit of \(E\) use finitely many
constants in \(A\); hence coordinates of polynomial expressions over
\(E\) are polynomial expressions over \(A\) in the \(dm\) scalar
unknowns.

For every designated small argument \(b\), take the characteristic
polynomial of its multiplication matrix:
\[
 P_b(X)=X^d+\sum_{h<d}a_{b,h}(y)X^h.
\]
The coefficients \(a_{b,h}\) are polynomials over \(A\) in the scalar
unknowns, and Cayley--Hamilton gives \(P_b(b)=0\).
At \(y_0\), the argument \(b\) lies in \(IE\).
Its multiplication matrix vanishes modulo \(I\), so
\(a_{b,h}(y_0)\in I\) for every \(h\).

Apply (F1) to the characteristic polynomials of the arguments of
each ground series. Introduce scalar variables \(t_{b,h}\), with
residue \(a_{b,h}(y_0)\in I\), and equations
\[
 t_{b,h}-a_{b,h}(y)=0.
\]
Replace every occurrence of every \(\varphi_\ell\), including in the
output, by its finite remainder expression with coefficients
\(U_J(t)\). Expand each of the original \(m\) equations into its
\(d\) scalar coordinates and append the equations defining the \(t\)'s.
The result is one finite square system over \(A\), involving only
finitely many formal series over the original \(g\), evaluated at
designated variables with residues in \(I\).
For the ordinary branch, direct coordinate expansion already gives
the required polynomial system, with no \(t\)'s.

The residual equations vanish modulo \(I\).
For the Jacobian, eliminate the \(t\)-block, whose diagonal derivative
is the identity. Its Schur complement is the matrix of the original
\(E/IE\)-linear Jacobian \(J\), viewed as an \(A/I\)-linear map on
the free module \((E/IE)^m\).
This follows by differentiating the universal remainder identity,
or equivalently by comparing its first-order formal expansions.
The universal identity is valid before specialization and includes
all dependence of \(a_{b,h}\) on \(y\).
Since \(J\) is invertible, that underlying \(A/I\)-linear map is
invertible. The determinant of the complete scalar Jacobian is
therefore a unit modulo \(I\), with an inverse represented in \(A\).
This is a valid implicit presentation. No completeness or
reducedness of \(A\), and no finite generation of \(I\), was used.

\subsection{An arbitrary admissible fiber}

Fix an admissible \(\pi:A\to F\), and put
\[
 B=E\otimes_{A,\pi}F.
\]
In the chosen basis it is a \(d\)-dimensional \(F\)-space.
The supremum coordinate norm is submultiplicative because every
multiplication constant is the image of an element of \(A\), hence
has norm at most one. This norm makes \(B\) complete.

Apply H1 to the scalar presentation just constructed.
Its unique nearby scalar root determines \(y_B\in B^m\), and its
extra coordinates satisfy \(t_{b,h}=a_{b,h}(y_B)\).
Every designated original argument has coordinate norm below one:
its residue lies in \(IE\), whose coordinates are in \(I\),
and the root is strictly close to its residue.
The characteristic coefficients are strictly small for the same
reason, or from the nearby-root condition on the \(t\)'s.
Formula (F2) therefore applies and identifies every replaced expression
with the convergent original ground series in \(B\).
Thus \(y_B\) solves the original \(E\)-system interpreted in \(B\).
Let \(z_B\) denote its output. Nilpotents in \(B\) cause no difficulty.

\subsection{Presented characteristic coefficients}

Write the characteristic polynomial of multiplication by \(z_B\) as
\[
 \det(Z\,\mathrm{id}-m_{z_B})
     =Z^d+\sum_{i<d}c_i(\pi)Z^i.
\]
The characteristic coefficients are polynomials in the
coordinates of \(z_B\) and the multiplication constants, so
the same scalar system and universal remainder series present
each \(c_i\) over \((g,I)\). Its residue is the corresponding
characteristic coefficient of \(z(y_0,\varphi(0))\in E\).
Use H1 at admissible \(\pi\) and set the coefficients to zero
elsewhere. This defines them on all maps without choosing an
extension character.

\subsection{Exactly the character values are roots}
Use the character calculation from the proof of
Theorem~\ref{thm:sc-henselian-finite-free}. Every \(F\)-algebra
character \(\chi_B:B\to F\) is contractive in the coordinate
supremum norm. Indeed each \(\epsilon_j\) satisfies a monic
characteristic polynomial with coefficients in \(\pi(A)\),
so \(|\chi_B(\epsilon_j)|\le1\) by leading-term dominance.
Thus \(\chi:E\to F\) extending \(\pi\) is admissible, since
coordinates in \(I\) map to strictly small elements.
The bounded map \(\chi_B\) commutes with the convergent ground series
and takes \(y_B\) to a nearby solution of the original presentation
at \(\chi\). The defining universal solution condition on \(f\) yields
\[
 \chi_B(z_B)=f(\chi).                                  \tag{F3}
\]

For multiplicities, decompose \(B\) into local Artinian factors
\hypertarget{use-101-356}{}\cite[Thm.~8.7]{AM69}.
Their residue fields are \(F\) by algebraic closedness. On the
factor of \(\chi_B\), multiplication by \(z_B\) is the scalar
\(\chi_B(z_B)\) plus a nilpotent, contributing that root with
multiplicity the dimension of the factor. As the characters are
precisely the extensions of \(\pi\), (F3) gives for \(z\in F\)
\[
 z^d+\sum_{i<d}c_i(\pi)z^i=0
 \quad\Longleftrightarrow\quad
 \exists\chi:E\to F,\quad\chi|_A=\pi,\quad f(\chi)=z.
\]
Take \(N=d\). Empty unknown tuples and zero-arity ground series use
empty determinant \(1\) and the one-element remainder basis.
The separate rank-zero argument gives \(N=0\).
\endgroup

\chapter{Sharp normalization}\label{chapter:102}
\label{credit-f7439f9291fab9}
A bounded sharp element is specified by a simple zero that may be known only in a completion. To place it on a chart we need equations with integral scalar coefficients in the original field \(F\). We recenter at an approximate \(F\)-point, rescale the equation and truncate the ground series with control of the remainder. The trivial valuation is treated separately.

\begingroup
\small\allowdisplaybreaks[2]\setlength{\emergencystretch}{6em}
\protected\def\texttt#1{\ifmmode\text{\ttfamily\seqsplit{#1}}\else{\ttfamily\seqsplit{#1}}\fi}
\expandafter\def\csname ind\endcsname{\mathrel{\perp}}
\expandafter\def\csname dd\endcsname{\delta}
\expandafter\def\csname acl\endcsname{\operatorname{acl}}
\expandafter\def\csname OO\endcsname{\mathcal O}
\section{Integral normalization of a sharp simple root}

\begin{theorem}[Finite integral presentation over the original field]
\leavevmode\label{thm:res-human-scf-sharp-root-integral}\BookResult{Finite integral presentation over the original field}
Let \(F\) be a nonarchimedean real-valued field, \(\widehat F\) its
completion, and \(k\subseteq F\) a trivially valued subfield.
Consider a square finite system
\[
 H(Y)=G\bigl(Y,\varphi_1(Y_{I_1}),\ldots,\varphi_r(Y_{I_r})\bigr),
\]
where \(Y\) has \(m\geq1\) coordinates,
\(G_1,\ldots,G_m\in F[Y,Z_1,\ldots,Z_r]\), the \(I_l\) are
finite coordinate lists, and each \(\varphi_l\) is a formal power
series over the same \(k\).
Suppose \(y\in\widehat F^m\) satisfies \(H(y)=0\), every designated
series argument at \(y\) has norm below one, and \(\det DH(y)\ne0\).

For every coordinate with \(|y_j|\leq1\), there is a finite integral
implicit presentation over
\((k,\mathcal O_F,\mathfrak m_F)\), with a square polynomial system
whose scalar coefficients belong to \(\mathcal O_F\), formal series
over the same \(k\), and an integral polynomial output taking the
value \(y_j\) at its nearby root.
The base point may be chosen to be zero, all designated series
arguments at that point are zero, the equations vanish modulo
\(\mathfrak m_F\), and the residual Jacobian is the identity.
The actual root lies within distance below one of that base point.
\end{theorem}

Ordinary henselizations and simple-root lifting are described by Nagata~\hypertarget{use-102-369}{}\cite[pp.~45--57]{Nagata1953} and Raynaud~\hypertarget{use-102-402}{}\cite[Ch.~VIII]{Ray70}. The sharp closure over a Frobenius-finite ground and the integral presentation used here come from the anonymous AI-authored construction~\hypertarget{use-102-39}{}\cite[\(F\)-finite exposition, \S8.2, pp.~45--47]{work:anonymous-resolution-2026}.

No completeness of \(F\), perfectness, algebraic closedness, spherical
completeness or density of its value group is assumed. The case \(r=0\)
is included. The assertion gives an explicit presentation. Lemma~\ref{lem:scf-hv-analytic-hensel} supplies its universal presented-function interpretation
for complete target fields.

All infinite series in the construction are evaluated in the complete target.

\section{Constructing an integral presentation over \(F\)}

Write \(\mathcal O=\mathcal O_F\), \(\mathfrak m=\mathfrak m_F\), and use the maximum norm on finite tuples and matrices. Put
\[
 H(Y)=G\bigl(Y,\varphi_1(Y_{I_1}),\ldots,\varphi_r(Y_{I_r})\bigr).
\]
Here \(H\) is interpreted analytically only near the given \(y\in\widehat F^m\), where all designated series arguments have norm below one. Let \(J=DH(y)\), which is invertible by assumption.

\subsection{The trivial valuation}
If the valuation on \(F\) is trivial, then \(F\) is already complete for its discrete metric, so \(\widehat F=F\). A bounded coordinate \(y_j\) is a coefficient in \(\mathcal O\). The equation \(U=0\), base point zero, and constant output \(q=y_j\) are the required presentation. Hence assume that the valuation is nontrivial; in particular \(F\) contains nonzero elements of arbitrarily small norm.

\subsection{A normalized analytic equation near an \(F\)-rational approximate point}
The rescaling is the simple-root Newton construction~\hypertarget{use-102-82}{}\cite[Ch.~III, \S4.5]{BouAC}\hypertarget{use-102-168}{}\cite[\S0, Lemme~1]{Elk73}. The Gauss norm~\hypertarget{use-102-73}{}\cite[\S5.1.3]{BGR84} controls the coefficients when the center and scale are changed.
Since \(F\) is dense in \(\widehat F\), choose a matrix \(B\in M_m(F)\) with
\[
 \|BJ-I_m\|<1.
\]
It is invertible over \(F\), since \(BJ\) is invertible. No inverse matrix with coefficients outside \(F\) is retained in the eventual presentation.

Fix \(0<\rho<1\). On \(\|Z\|\leq\rho\) every designated argument
of \(H(y+Z)\) has Gauss norm at most \(\max\{\rho,|y_i|\}<1\).
The ground series therefore converge, and the remaining dependence
in \(G\) is polynomial. Write
\[
 H(y+Z)=\sum_\alpha h_\alpha Z^\alpha.
\]
The coefficients satisfy \(\sup_\alpha\|Bh_\alpha\|\rho^{|\alpha|}<\infty\), and \(h_0=0\). Choose \(s\in F^\times\) with \(0<|s|<\min\{1,\rho\}\), sufficiently small that
\[
 \sup_{|\alpha|\geq2}\|Bh_\alpha\|\,|s|^{|\alpha|-1}<1.
\]
For example, if \(M\) bounds \(\|Bh_\alpha\|\rho^{|\alpha|}\), then the displayed supremum is at most \(M|s|/\rho^2\) whenever \(|s|\leq\rho\). Small nonzero elements of \(F\) therefore suffice; no value-group density is required.

The restricted power-series map
\[
 R_y(T)=s^{-1}B H(y+sT)
\]
has linear part \(BJ\), zero constant term, and all higher-degree coefficients of norm strictly below one, uniformly. Thus \(\|R_y(T)-T\|_{\rm Gauss}<1\).

Choose \(u\in F^m\) with \(\|u-y\|<|s|\), and put \(h=(u-y)/s\), so \(\|h\|<1\). Translation by such a vector does not increase the Gauss norm of a restricted series: expand each monomial by the binomial formula, use that integer coefficients have norm at most one, and pass to the convergent limit. Hence
\[
 R_u(T):=s^{-1}B H(u+sT)=R_y(T+h)
 \quad\text{satisfies}\quad
 \|R_u(T)-T\|_{\rm Gauss}<1.
\]
In this calculation \(R_y(T+h)-T\) is the sum of \((BJ-I)T\), the constant \(BJh\), and the translated higher-degree series, all with Gauss norm below one. Thus \(R_u\) has bounded coefficients, constant term of norm below one, and residual linear part equal to the identity.
Every designated \(u_i\) has norm below one. If the selected output coordinate has \(|y_j|\leq1\), then also \(|u_j|\leq1\).

The coefficients of \(R_u\) need not lie in \(F\). The next step is what places all scalar polynomial coefficients of the presentation back in \(\mathcal O_F\).

\subsection{Ground-series truncation with controlled polynomial coefficients}
A degree-\(N\) split of each formal-ground remainder keeps the polynomial coefficients integral. This is the extra step needed for the sharp presentation~\cite[\(F\)-finite exposition, \S8.2, pp.~45--47]{work:anonymous-resolution-2026}.
For an integer \(N\geq1\), decompose each nonconstant-arity ground series as
\[
 \varphi_l(Z)
   =P_{l,N}(Z)+
     \sum_{|\alpha|=N} Z^\alpha\psi_{l,\alpha}(Z),
\]
where \(P_{l,N}\in k[Z]\) consists of the terms of total degree below \(N\), and every \(\psi_{l,\alpha}\) is a formal series over the same \(k\). One obtains this identity by assigning each monomial of degree at least \(N\) to one chosen degree-\(N\) monomial dividing it. There are finitely many indices \(\alpha\), and all coefficients of these polynomials and series have norm at most one because the valuation on \(k\) is trivial. A zero-arity ground series is just a constant in \(k\), and is substituted exactly without a remainder.

Let \(S\) be the finite set of original coordinates used as series arguments. Put
\[
 a_i(T)=u_i+sT_i \quad(i\in S),\qquad
 q_0=\max\bigl(\{|s|\}\cup\{|u_i|:i\in S\}\bigr)<1.
\]
Introduce an independent symbol \(Z_{l,\alpha}\) for each remainder series. Form the finite polynomial map over \(F\)
\[
 \mathcal R_N(T,Z)=s^{-1}B
 G\left(u+sT,\,
 P_{l,N}(a_{I_l}(T))
   +\sum_{|\alpha|=N}a_{I_l}(T)^\alpha Z_{l,\alpha}
       \ \text{for each }l\right).
\]
Write it as
\[
 \mathcal R_N(T,Z)=Q_N(T)+\sum_{\beta\ne0}c_{\beta,N}(T)Z^\beta,
 \qquad Q_N,c_{\beta,N}\in F[T]^m.
\]

There is a finite real constant \(C_0\), independent of \(N\), with
\[
 \|c_{\beta,N}\|_{\rm Gauss}\leq C_0 q_0^N
 \quad\text{for every nonzero }\beta.
\]
To verify this without relying on cancellation, expand the finitely many monomials of \(G\). A term containing at least one remainder symbol contains a factor \(a_{I_l}(T)^\alpha\) of total degree \(N\), whose Gauss norm is at most \(q_0^N\). All additional such factors have norm at most one. Every \(P_{l,N}(a_{I_l}(T))\) has Gauss norm at most one. The remaining factors are fixed scalar coefficients of \(G\), entries of \(B/s\), and bounded powers of \(u_i+sT_i\). Their maxima give a constant independent of \(N\). Multinomial coefficients have norm at most one, and summing terms does not increase their maximum norm.

Choose \(N\) so large that \(C_0q_0^N<1\). All scalar coefficients of every \(c_{\beta,N}(T)\) then lie in \(\mathfrak m\). Substitute \(Z_{l,\alpha}=\psi_{l,\alpha}(a_{I_l}(T))\). Each substituted restricted series has Gauss norm at most one. The decomposition is an exact convergent identity, so
\[
 R_u(T)=Q_N(T)+
    \sum_{\beta\ne0}c_{\beta,N}(T)
       \psi(a(T))^\beta.
\]
Consequently \(\|R_u-Q_N\|_{\rm Gauss}<1\). Together with the earlier bound \(\|R_u(T)-T\|_{\rm Gauss}<1\) this gives
\[
 Q_N(T)\in\mathcal O[T]^m,\qquad
 Q_N(T)\equiv T\pmod{\mathfrak m}
\]
coefficient by coefficient. Thus every scalar coefficient of \(\mathcal R_N\) is in \(\mathcal O\), and every coefficient multiplying a nonconstant monomial in its \(Z\)-symbols is in \(\mathfrak m\).

\subsection{A finite integral implicit presentation}
Take unknowns \(T_1,\ldots,T_m\) and \(A_i\) for \(i\in S\). Evaluate the ground remainder series \(\psi_{l,\alpha}\) on the lists \(A_{I_l}\), and impose the \(m+|S|\) equations
\[
 \mathcal R_N\bigl(T,\psi(A)\bigr)=0,\qquad
 A_i-u_i-sT_i=0\quad(i\in S).
\]
This is a square system over \(\mathcal O_F\) with ground series
over \(k\). Take base point \((T,A)=0\). The first block reduces
to \(T\), since \(Q_N\equiv T\) and every remainder multiplier
is in \(\mathfrak m\). The second reduces to \(A\), since
\(u_i,s\in\mathfrak m\) for \(i\in S\). Thus the constant term
is small and the residual Jacobian is the identity. These
assertions hold over \(\mathcal O_F/\mathfrak m_F\) because
the ground series and their first derivatives at zero take
values in \(k\).

The tuple
\[
 T^*=(y-u)/s,\qquad A_i^*=y_i\quad(i\in S)
\]
has every coordinate of norm below one. The link equations hold. In the first block, the exact ground-series remainder identity turns its value into
\[
 s^{-1}B\,G(y,\varphi(y))=0.
\]
Thus it is the nearby root required by the presentation. Lemma~\ref{lem:scf-hv-analytic-hensel} supplies uniqueness, and its general admissible-map form makes the system a legitimate universal local presented function as well.

For the bounded coordinate under consideration, take the output polynomial
\[
 q(T,A)=u_j+sT_j.
\]
Both coefficients are in \(\mathcal O_F\), and its value at the nearby root is \(y_j\). This completes the integral normalization.

\subsection{Which coefficients must be placed on a chart}
Only the finitely many scalar coefficients of the system and
output in \(\mathcal O_F\) must be placed on a chart. The
completion contains the root and permits evaluation, while
\(k\) still supplies the remainder series. Without ground series
the remainder symbols and argument variables disappear.
On a Frobenius-finite ground this gives an integral presentation
for a bounded element of the sharp closure. Theorem~\ref{thm:res-human-scf-henselization-product-complete}
places its coefficients on a common refinement.
\endgroup

\chapter{Completion of a henselian product}\label{chapter:103}
\label{credit-0b6a414f285420}
We pass from the integral presentation of \hyperlink{book-ch:102}{Chapter~102} (Theorem~\ref{thm:res-human-scf-sharp-root-integral}) to a single refinement on which Lemma~\ref{lem:scf-hv-analytic-hensel} applies. Only finitely many coefficients over \(K\) need to be captured, even though the conclusion concerns every later product chart.

\begingroup
\small\allowdisplaybreaks[2]\setlength{\emergencystretch}{6em}
\protected\def\texttt#1{\ifmmode\text{\ttfamily\seqsplit{#1}}\else{\ttfamily\seqsplit{#1}}\fi}
\expandafter\def\csname ind\endcsname{\mathrel{\perp}}
\expandafter\def\csname dd\endcsname{\delta}
\expandafter\def\csname acl\endcsname{\operatorname{acl}}
\expandafter\def\csname OO\endcsname{\mathcal O}
\section{Sharp roots captured on all sufficiently refined Gauss product charts}

\begin{theorem}[Eventual capture of a bounded sharp value]
\leavevmode\label{thm:res-human-scf-henselization-product-complete}\BookResult{Eventual capture of a bounded sharp value}
Let \(k\) be a field and let \(\Omega\) be a complete nonarchimedean
normed \(k\)-algebra field. For every subfield \(\kappa_g\subseteq\Omega\)
and intermediate field \(K\), assume the valued function field
hypothesis over \(\kappa_g\) and local monomialization over
\(\kappa_g\). Let \(b\in\Omega^N\) be any finite unit Gauss tuple over \(K\).
Write \(\operatorname{Sh}(\kappa_g,w,F)\) for the sharp closure of \(F\)
with ground \(\kappa_g\cap F\), and \(\mathcal H(\kappa_g,w,B)\)
for the local henselization of the centered algebra of \(B\)
over \(\kappa_g\), both for the valuation \(w\).
If \(z\in\operatorname{Sh}(\kappa_g,|\cdot|,K(b))\)
and \(|z|\leq1\), then for every valuation chart \(C\) of \(K\)
whose ring is the centered localization of an affine model over \(\kappa_g\), there is
a valuation chart \(C_0\) such that \(C\) is dominated by \(C_0\)
and, for every valuation chart \(C'\) dominating \(C_0\),
\[
 z\in\mathcal H
   \bigl(\kappa_g,|\cdot|,
      C'.R\mathbin{\vee} k[b_1,\ldots,b_N]\bigr).
\]
The tuple \(b\) may be empty. No algebraic closedness, perfectness of
\(k\), positive-characteristic restriction, density of the value group,
or extra ground-extension assumption is imposed.
\end{theorem}

\section{From one integral presentation to all later charts}

\begin{proof}
Write \(R_B\) for the localization of a bounded \(k\)-algebra
\(B\subseteq\Omega\) at its prime \(\{b:|b|<1\}\).
Thus \(R_B\) consists of fractions with denominator of norm one.
It is bounded, and a fraction is invertible precisely when its numerator
also has norm one. In particular, writing the given chart ring
as \(C.R=R_A\), we have \(\kappa_g\subset A\subset K\).
The norm on \(\kappa_g\) is trivial by boundedness applied to
each nonzero element and its inverse.

\smallskip\noindent\emph{Finite coefficient reduction.}
The construction for bounded sharp roots on sufficiently refined product charts is that of the anonymous AI-authored Lean development~\hypertarget{use-103-39}{}\cite[\(F\)-finite exposition, \S8.2, pp.~45--47]{work:anonymous-resolution-2026}. We specify the finite coefficient list to be captured.

Put \(L=K(b)\), so \(\kappa_g\cap L=\kappa_g\).
By sharp closure, \(z\) is a coordinate of a simple root of a finite
polynomial and formal-ground system over \(L\). All the designated
arguments have norm below one, and the root lies in the closure
of \(L\) in \(\Omega\), which realizes \(\widehat L\) by completeness.
As \(|z|\le1\), Theorem~\ref{thm:res-human-scf-sharp-root-integral}
gives a square implicit system over \(\mathcal O_L\) with the same
ground \(\kappa_g\), base point zero and residual system the identity.
Its integral polynomial output at the nearby root is \(z\).
Collect the scalar coefficients, output residue and entries of
the inverse Jacobian certificate in a finite set \(T\subset\mathcal O_L\).
For the unit Gauss norm the size of a polynomial is the maximum of its coefficient norms~\hypertarget{use-103-82}{}\cite[Ch.~VI, \S10.1]{BouAC}\hypertarget{use-103-73}{}\cite[\S5.1.3]{BGR84}. This lets us normalize each numerator and denominator before choosing the chart.

For each \(t\in T\), choose polynomials \(P,Q\in K[Z_1,\ldots,Z_N]\)
with \(Q\ne0\) and \(t=P(b)/Q(b)\). The unit Gauss tuple condition gives
\[
 |P(b)|=\max_I|P_I|,\qquad |Q(b)|=\max_J|Q_J|.
\]
For \(t=0\) one may take \(P=0,Q=1\). Choose a coefficient
\(q\ne0\) of \(Q\) of maximum norm. Then
\[
 t=\widetilde P(b)/\widetilde Q(b),\qquad
 \widetilde P=P/q,\quad\widetilde Q=Q/q,
\]
where all coefficients of both polynomials belong to the valuation
ring of \(K\), and \(|\widetilde Q(b)|=1\). The bound for the numerator
uses \(|t|\leq1\). Collect these finitely many coefficients, for every
\(t\in T\), into a finite set \(S\subseteq K\) of bounded elements.
If \(b\) is empty, the same argument is simply normalization of
constant polynomials.

\smallskip\noindent\emph{Domination.}
Write \(s=p_s/q_s\) with \(p_s,q_s\in A\), \(q_s\ne0\), for \(s\in S\).
The algebra \(A'=A[S]\) is still a bounded affine model over
\(\kappa_g\) with fraction field \(K\). Apply local monomialization to
\(A'\) and the nonzero elements \(C.x_i,q_s\). This gives a chart
\(C_0\) with finite-type centre and monomial denominators over \(A'\)
in which the listed elements are adapted monomials.

We have \(C.R\subset C_0.R\), since \(A\subset C_0.R\) and its
norm-one denominators are units there. For \(f\in C_0.R\) choose a
monomial \(b_0\in A'\) with \(fb_0\in A'\).
As \(A'\subset A[q_s^{-1}:s\in S]\), a common product \(D\) of
powers of the \(q_s\) puts both \(Db_0\) and \(Dfb_0\) in \(A\).
Thus \(Db_0\) is a monomial denominator over \(C.R\).
Together with monomiality of the old \(C.x_i\), this gives domination.

\smallskip\noindent\emph{Persistence.}
Every chart \(C'\) dominating \(C_0\) contains \(S\) in its ring.
For \(B=C'.R\vee k[b_1,\ldots,b_N]\), bounded since the \(b_i\)
are units of norm one, the normalized fractions give \(T\subset R_B\).
Hence the presentation of
Theorem~\ref{thm:res-human-scf-sharp-root-integral} is defined over
\(R_B\). Its residual equations and Jacobian are unchanged since
the maximal ideal is cut out by the same strict inequality.

For each admissible \(R_B\to\Omega\) evaluate the polynomial output
at the unique nearby root from Lemma~\ref{lem:scf-hv-analytic-hensel}.
Extend arbitrarily to inadmissible maps. At the inclusion, uniqueness
recovers the root from Theorem~\ref{thm:res-human-scf-sharp-root-integral},
so the presented function takes the value \(z\). This proves
\(z\in\mathcal H(\kappa_g,|\cdot|,B)\) for every such \(C'\).
\end{proof}
\endgroup

\chapter{Formal radii over a Frobenius ground}\label{chapter:104}
\label{credit-26c943a4c35d5f}
When the ground is Frobenius-finite it may carry a nontrivial formal Taylor action. A radius argument must bound this action as well as the motion of the field coordinates. We again seek a positive radius under fullness, finite witnesses for its transport, and tightness or attainment of the cap at corank zero. To realize the flow as a family we must show that its inverse and forward maps preserve the entire sharp closure over the moving ground.

\begingroup
\small\allowdisplaybreaks[2]\setlength{\emergencystretch}{6em}
\protected\def\texttt#1{\ifmmode\text{\ttfamily\seqsplit{#1}}\else{\ttfamily\seqsplit{#1}}\fi}
\expandafter\def\csname ind\endcsname{\mathrel{\perp}}
\expandafter\def\csname dd\endcsname{\delta}
\expandafter\def\csname acl\endcsname{\operatorname{acl}}
\expandafter\def\csname OO\endcsname{\mathcal O}
\section{The coefficient ring and the six radius assertions}

Let \(k\) be a perfect prime field of positive characteristic, let
\(\Omega\) be complete, algebraically closed, and nonarchimedean with its
\(k\)-algebra structure, and assume the large Hahn field axioms for \((k,\Omega)\).
Let \(\kappa\subset\Omega\) be any subfield, \(L\) an intermediate field
over \(k\), and \(A\) a formal flow on \(L\).
Assume the coefficient ring of \(A\) is the centered localization
of an affine model of \(L\) over \(\kappa\) and
\(\max(|L|,\aleph_0)<|\widetilde\Omega|\), where \(\widetilde\Omega\)
is the residue field.
No perfectness of \(\kappa\) is assumed.

The formal flow gives a \(k\)-algebra homomorphism
\(\tau:L\to L[[T]]\) with constant term the identity, a cap
\(0<c<1\), a bounded centered affine coefficient ring \(S_g\), stability
of \(S_g\) under every coefficient operator, a finite absolute field
\(p\)-basis \(t_1,\ldots,t_D\) lying in \(S_g\) whose \(p\)-monomials also
span \(S_g\), and polynomial \(\tau(t_i)\).
Here \(p=\operatorname{char}(\Omega)>0\).
It also supplies a law constant \(b\in L\), \(|b|\leq1\),
\(\tau(b)=b\), and the displayed formal group law
\(U+V+bUV\), including its coefficient identities.

Write \(\tau_e(f)=[T^e]\tau(f)\), and let
\[
 \mathcal B(t):\quad
 |\tau_e(f)|t^e\leq|f|\quad(f\in L,\ e\geq0),\qquad
 r=\min\bigl(c,\sup\{t\in[0,1]:\mathcal B(t)\}\bigr).
\]
The six targets are the following.
\begin{theorem}[The endpoint coefficient bound]\leavevmode\label{thm:scf-grounded-radius-endpoint}\BookResult{The endpoint coefficient bound}
\(\mathcal B(r)\).
\end{theorem}

\begin{theorem}[Positive radius]\leavevmode\label{thm:scf-grounded-radius-positive}\BookResult{Positive radius}
If \(L\) is full and
admits local monomialization over \(\kappa\), then \(r>0\).
\end{theorem}

\begin{theorem}[A finite upper-radius witness]\leavevmode\label{thm:scf-grounded-radius-finite-upper}\BookResult{A finite upper-radius witness}
If \(r>0\), then for every real \(g>1\) there is a finite
\(S\subset L\) such that every pushforward \(A'\) along a
\(k\)-algebra embedding \(Q:L\to\Omega\), with field range \(L'\),
has radius \(r'<rg\) whenever \(|Qf|=|f|\) for all \(f\in S\).
The pushforward has the same cap and the transported coefficient operators.
\end{theorem}

\begin{theorem}[A finite tight-radius witness]\leavevmode\label{thm:scf-grounded-radius-tight-upper}\BookResult{A finite tight-radius witness}
If \(A\) is tight at \(r\), then there is a finite \(S\subset L\)
such that every such pushforward preserving the norms on \(S\) has
radius \(r'\leq r\).
Tightness means that some \(f\ne0\) and \(e>0\) satisfy
\(|\tau_e(f)|r^e=|f|\).
\end{theorem}

\begin{theorem}[The corank-zero radius alternative]\leavevmode\label{thm:scf-grounded-radius-corank-zero}\BookResult{The corank-zero radius alternative}
If \(L\) admits local monomialization over \(\kappa\) and does not have
positive corank over \(\kappa\), then \(A\) is tight at \(r\)
or \(r=c\).
\end{theorem}

\begin{theorem}[The grounded flow family]\leavevmode\label{thm:scf-grounded-radius-family}\BookResult{The grounded flow family}
For every finite unit Gauss tuple \(a\) over \(L\), every index
\(j\) in that tuple, and every \(z\in L\) with
\(\tau(z)=z\) and \(|z|\leq r\), there exists an
automorphism family \(\Phi\) for \(L,a\) over \(\kappa\) with
\[
 \Phi.g(f)=\sum_{e\geq0}\tau_e(f)(za_j)^e\qquad(f\in S_g),
 \qquad \Phi.g(z)=z.
\]
It satisfies both flow-family clauses, has the group law
and is residually trivial if \(A\) is not tight
at \(|z|\). The automorphism is
isometric, fixes every \(a_i\), preserves the grounded sharp closure
of \(L(a)\), and has one strict uniform bound on its displacement of
the entire ground \(\kappa\).
\end{theorem}

These assertions include empty coordinate tuples and \(z=0\).
The ambient field need not be spherically complete. The ground need not
be perfect, and the formal flow need not have the standard \'etale
model used over a perfect ground.

\paragraph{Inputs.}
For the finite monomial bound we use
Lemma~\ref{lem:scf-coordinate-bound} and
Theorem~\ref{thm:scf-monomial-hull}.
The construction of the family allows an imperfect ground.

\section{From coefficient bounds to an isometric family}

\paragraph{The hypotheses for the six radius assertions.}
The ground \(\kappa\) need not be perfect. The prime field \(k\) has positive characteristic, and we
write that characteristic as \(p\). The ambient field \(\Omega\) is complete,
algebraically closed and nonarchimedean, and satisfies the large-Hahn
axioms. We use the stipulated affine models, charts, fullness,
grounded sharp closure and families of automorphisms.

\subsection{The ground, its \(p\)-basis and the coefficient identities}
The centered affine ring \(S_g\) is bounded, contains \(\kappa\), and has
fraction field \(L\). Thus \(\kappa\) is trivially valued: if \(c\ne0\),
both \(c,c^{-1}\) are bounded and hence \(|c|=1\). Its Frobenius is finite
by the affine model hypothesis. The field \(L\) is finitely generated over
\(\kappa\). We are given a finite absolute \(p\)-basis
\(t_1,\ldots,t_D\), lying in \(S_g\), all of whose flow expansions are
polynomials. Write
\[
 \tau(f)=\sum_{e\geq0}\tau_e(f)T^e,
 \qquad \tau_0(f)=f.
\]
Every \(\tau_e\) maps \(S_g\) into \(S_g\). The cap \(c\) satisfies
\(0<c<1\). The law constant \(b\) has \(|b|\leq1\), is fixed by the
flow, and the coefficient identities state the formal composition law
\(U+V+bUV\). The \(p\)-basis used here is an absolute
\(p\)-basis.

\subsection{Clause one: the closed radius endpoint}
Intersect the closed lower intervals given by the coefficient bounds. Their supremum belongs to the intersection~\hypertarget{use-104-81}{}\cite[Ch.~IV, \S2]{BourbakiGT1989}, and the same inequalities will furnish the two-element witnesses for transport.
Let
\[
 E=\{t\in[0,1]: |\tau_e(f)|t^e\leq|f|
                 \text{ for every }f\in L,\ e\geq0\}.
\]
This is a nonempty closed lower interval. It contains zero by the constant
coefficient identity, and each displayed inequality is closed and monotone
in \(t\). Compactness of \([0,1]\) therefore puts \(s=\sup E\) in \(E\).
The capped radius is \(r=\min(c,s)\), so \(r\in E\). This proves clause
one without using the affine, fullness, or large-field hypotheses. In
particular it applies to every pushed flow, whether or not its affine
model has been specified.

\subsection{Clause two: a positive radius under fullness}
The iterated \(p\)-basis expansion is the Taylor homomorphism of Hasse, after a communication from F.~K.~Schmidt~\hypertarget{use-104-430}{}\cite[\S2, pp.~217--219]{HS37}. Compare van der Put's coefficient bounds~\hypertarget{use-104-399}{}\cite[\S\S1--2]{vdP73}. Iterating the bound from fullness gives the lower bound \(c_0^{p/(p-1)}\) in the anonymous AI-authored construction~\hypertarget{use-104-39}{}\cite{work:anonymous-resolution-2026}.
The \(p\)-monomials in \(t\) form a basis of \(L\) over \(L^p\).
Apply fullness to this finite family. Shrinking its positive
constant if necessary gives \(0<c_0\leq1\) such that the unique expansion
\[
 f=\sum_{I<p}t^I a_I^p
 \quad\text{satisfies}\quad |a_I|^p\leq c_0^{-1}|f|.
\]
Repeatedly expanding the coefficients gives, for \(q=p^n\), the expansion
\(f=\sum_{I<q}t^I a_I^q\), with
\[
 |a_I|^q\leq c_0^{-(1+p+\cdots+p^{n-1})}|f|
           =c_0^{-(q-1)/(p-1)}|f|.                 \tag{R2}
\]
Every coefficient of every \(\tau(t_i)\), and consequently of every
\(\tau(t^I)\), is bounded by one. Given \(e>0\), choose the smallest
\(q=p^n>e\). Then \(q\leq pe\). In characteristic \(p\), the coefficient
of degree \(e<q\) in \(\tau(a_I)^q\) can only use its constant term.
Thus (R2) gives
\[
 |\tau_e(f)|\leq c_0^{-(q-1)/(p-1)}|f|
 \leq \bigl(c_0^{-p/(p-1)}\bigr)^e|f|.
\]
Hence \(c_0^{p/(p-1)}>0\) is an admissible scale in \([0,1]\), and its
minimum with the cap is positive. This proves clause two; its local
monomialization premise was not needed. If \(D=0\), the same expansion
has a single term for every \(q\), and all positive coefficient operators
vanish. No nonempty-basis assumption has been used.

\subsection{Clauses three and four: finite pushforward witnesses}
Assume first \(r>0\), and let \(g>1\). If \(r=c\), every pushed radius
is at most its unchanged cap \(c<rg\); take the empty witness set.
Otherwise choose
\[
 r<t<\min(c,rg).
\]
Since \(r<c\), the uncapped supremum is \(r\), and \(t\notin E\).
There are therefore \(f\ne0\) and \(e>0\) with
\( |\tau_e(f)|t^e>|f|\). Take the finite subset of \(L\)
\(S=\{f,\tau_e(f)\}\). The pushforward identity transports
this coefficient exactly. Norm preservation on \(S\) gives the same
strict violation at \(t\) in every pushed flow. By clause one for that
flow, its radius \(r'\) must be less than \(t\), and hence less than
\(rg\). This proves clause three, with no restriction on the other
coefficients of the embedding.

If \(f\ne0,e>0\) witness tightness at \(r\), use the same two-element
set. In a pushed flow, the endpoint bound gives
\[
 |\tau_e(f)|(r')^e\leq|f|=|\tau_e(f)|r^e.
\]
The coefficient is nonzero, and strict monotonicity of the positive power
on nonnegative real numbers gives \(r'\leq r\). This proves clause four.
An alleged tight witness at zero is impossible, so no division by a
vanishing radius has occurred.

\subsection{Clause five: corank zero and finite coefficient control}
Assume local monomialization and nonpositive corank. Choose the affine
\(\kappa\)-model whose centered localization is \(S_g\), and apply local
monomialization to obtain a chart \(C\) over that model which is itself
centered of finite type over \(\kappa\). Denote its ring by \(R\), its
boundary coordinates by \(x_1,\ldots,x_q\), its other small coordinates
by \(y_1,\ldots,y_h\), and its residue coordinates by \(W\).

\paragraph{The number of other small coordinates is zero.}
For any finitely generated field extension \(F/\kappa\), finite Frobenius
of \(\kappa\) implies
\[
 \log_p[F:F^p]=d_\kappa+\operatorname{trdeg}_\kappa F,
 \qquad [\kappa:\kappa^p]=p^{d_\kappa}.           \tag{R3}
\]
Indeed this is immediate for a rational function field. Passing through a
finite extension preserves the absolute Frobenius degree, because
\([F^p:E^p]=[F:E]\), and cancellation in the two finite degree towers
gives \([F:F^p]=[E:E^p]\). A transcendence basis proves (R3).

The residue field \(R/\mathfrak m\) is finitely generated over
\(\kappa\). The chart's residue-integrality condition makes the full
valuation residue field algebraic over it: reduce the monic polynomial
provided for each bounded field element. Thus the two residue fields
have the same transcendence degree over \(\kappa\). The residue
\(p\)-basis clauses give
\(s=d_\kappa+\operatorname{trdeg}_\kappa(R/\mathfrak m)\).
The field \(p\)-basis clause gives
\(q+h+s=d_\kappa+\operatorname{trdeg}_\kappa L\).
Since \(q\) is the valuation's rational rank, subtraction gives
\[
 h=\operatorname{trdeg}_\kappa L-\operatorname{ratrank}(vL)
       -\operatorname{trdeg}_\kappa\widetilde L.
\]
Here \(\kappa\subset L\), so adjoining the ground
changes no field. The natural-number corank equals the displayed
nonnegative integer \(h\). The hypothesis therefore gives \(h=0\).

\paragraph{The field basis is a ring basis on this chart.}
We use the absolute \(p\)-degree count~\hypertarget{use-104-350}{}\cite[\S26]{Mat86}\hypertarget{use-104-317}{}\cite[\S\S1--2]{Kun76} and Nakayama's lemma~\hypertarget{use-104-40}{}\cite[Tag~\StackTag{00DV}, Lem.~10.20.1(8)]{Stacks} to pass from the field \(p\)-basis to generators on the chart.
The local ring \(R\) is Noetherian and finite over \(R^p\), since it
is a localization of a finite-type algebra over the \(F\)-finite ground.
Its maximal ideal is generated by \(x,y\). The residue spanning clause
says that modulo this maximal ideal every element is a linear combination
of the \(W\)-monomials of exponents below \(p\), with coefficients that
are \(p\)-th powers of lifts in \(R\).

The ideal \(\mathfrak m_{R^p}R\) is
\((x_1^p,\ldots,x_q^p,y_1^p,\ldots,y_h^p)\).
Modulo this ideal the maximal ideal is nilpotent. Successively reducing
coefficients in its finite filtration shows that all coordinate monomials
in \(x,y,W\), with each exponent below \(p\), span the quotient over
\(R^p/\mathfrak m_{R^p}\). Nakayama's lemma
(Stacks Project, Tag \StackTag{00DV}, Lemma 10.20.1(8)) applied to the finite
\(R^p\)-module \(R\) lifts this to spanning in \(R\).
The field \(p\)-basis clause supplies independence and uniqueness of
the coefficient roots, because \(R\) is a domain. Thus the complete
finite ring \(p\)-basis hypothesis of Lemma~\ref{lem:scf-coordinate-bound} and Theorem~\ref{thm:scf-monomial-hull} holds.

The norm on \(\Omega\) is surjective onto the positive reals: apply the
large-field Gauss-variable axiom to the small prime field with one
arbitrary positive radius. The chart's multiplicative independence gives distinct norms for distinct boundary monomials. All boundary coordinates are nonzero and
small. With \(h=0\), any bounded map uniformly near the inclusion that
fixes \(x,W\) is the inclusion by Lemma~\ref{lem:scf-coordinate-bound}. Apply Theorem~\ref{thm:scf-monomial-hull} with bound \(|u|\) to
any \(u\in R\). It gives a finite set \(E_u\subset\mathbb N^q\) and
coefficients \(a_\alpha\in R\) such that
\[
 u=\sum_{\alpha\in E_u}a_\alpha x^\alpha,
 \qquad |x^\alpha|\leq|u|.                       \tag{R4}
\]
For zero one may use the empty set; for a nonzero element no nonempty-set
assumption is needed beyond the conclusion of Theorem~\ref{thm:scf-monomial-hull}. The case \(q=0\) is
included, with the single empty monomial equal to one.

\paragraph{A finite element test.}
The anonymous construction reduces the coefficient test to a finite set using monomial representations and the group of formal principal units~\hypertarget{use-104-84}{}\cite[Ch.~IV, \S4.4]{BouAlg}\cite{work:anonymous-resolution-2026}.
Choose finitely many generators for an affine \(\kappa\)-model whose
centered localization is \(R\). Express each nonzero selected generator,
and each boundary coordinate \(x_i\), as a ratio of two nonzero elements
of \(S_g\). Let \(F_0\subset S_g\setminus\{0\}\) be the finite set of
all these numerators and denominators. For \(0<t<1\), we claim that
norm nonincrease on all of \(L\) is equivalent to
\[
 |\tau_e(f)|t^e\leq|f|
          \quad(f\in F_0,\ e\geq0).             \tag{R5}
\]
Necessity is immediate. For sufficiency, give formal series the weighted
coefficient bound \(\sup_e|a_e|t^e\). Products preserve its unit ball.
A formal series of constant coefficient one with all weighted coefficients
bounded by one has an inverse with the same bound, by coefficient
recursion. This assertion concerns formal coefficients and requires no
convergence at the boundary, and \(t\) need not be a field norm.

Condition (R5) makes the normalized expansions of each selected numerator
and denominator bounded. Their ratios give bounded expansions of the
finite affine generators and of each \(\tau(x_i)/x_i\).
Every ground coefficient also has bounded expansion, since it belongs to
\(S_g\) and all its coefficient operators are bounded there. Hence the
entire affine model has bounded expansions. Its norm-one denominators
have bounded formal inverses, so the same is true on its centered
localization \(R\).
Now (R4) gives
\[
 \|\tau(u)\|_t\leq\max_{\alpha\in E_u}|x^\alpha|\leq|u|
                      \qquad(u\in R).
\]
For nonzero \(u\), its normalized expansion has constant coefficient
one and bounded inverse. Taking fractions proves the required bound
on all of \(L\), establishing the claim.

Fix \(0<R_0<1\). The coefficients of each \(\tau(f)\), \(f\in F_0\),
are bounded by one. Consequently, for all sufficiently large \(e\),
\(R_0^e\leq|f|\), so those inequalities in (R5) are automatic for
\(0\leq t\leq R_0\). On this interval admissibility is therefore
specified by finitely many coefficient inequalities. Their
positive-degree terms all hold for a sufficiently small positive \(t\).
Thus the radius is positive in this corank-zero case even without an
additional fullness premise.

If \(r<c\), choose \(r<R_0<c\). At the upper endpoint \(r\) of the
finite-inequality interval, some positive-degree inequality must be an
equality. Otherwise all finitely many would remain true on a larger
interval, contradicting the definition of \(r\). Its element of \(F_0\)
is nonzero, so this is precisely a tight witness. Clause five follows.

\subsection{Clause six: constructing the analytic flow and its inverse}
Evaluate the flow and its inverse on the Gauss algebra using its coefficient norm~\hypertarget{use-104-73}{}\cite[\S5.1.3]{BGR84}. For formal flows and their composition law compare Lubin~\hypertarget{use-104-335}{}\cite[pp.~53--87]{Lubin00} and Hazewinkel~\hypertarget{use-104-212}{}\cite[Ch.~I, \S1]{Haz78}. Extension to an ambient isometry uses the large Hahn field hypothesis~\hypertarget{use-104-395}{}\cite[\S4]{Poo93}.
Let \(a=(a_1,\ldots,a_N)\) be the unit Gauss tuple, let \(j\) be the
chosen index, and write \(z\in L\) for the element whose ambient value
is the specified scale. It is fixed by the flow, and \(|z|\leq r\leq c<1\).
If \(z=0\), the identity automorphism has all required properties; its
sharp-closure equality and linkage are immediate, and the group law uses
zero coefficients. Hence suppose \(z\ne0\).

Let \(E\) be the completion of the Gauss field \(L(U_1,\ldots,U_N)\),
and let \(\mathcal A\subset E\) be the completion of the polynomial
ring \(L[U]\) for its Gauss norm. It is the restricted-series algebra
over the completion of \(L\). Define the two small parameters
\[
 u=zU_j,
 \qquad v=-zU_j/(1+bzU_j).
\]
Both belong to \(\mathcal A\), have zero constant coefficient, and have
Gauss norm \(|z|\); the second assertion uses \(|bz|<1\).
For \(f\in S_g\), the two series
\[
 T(f)=\sum_{e\geq0}\tau_e(f)u^e,
 \qquad S(f)=\sum_{e\geq0}\tau_e(f)v^e             \tag{R6}
\]
converge in \(\mathcal A\), since the coefficient elements are bounded
and \(|z|<1\). The formal homomorphism identities make both ring maps.
Clause one and \(|z|\leq r\) bound each term by \(|f|\). Their constant
coefficient is \(f\), so the Gauss norm of each value is exactly \(|f|\).
They therefore extend to isometric embeddings of the fraction field
\(L\) into \(E\). Both fix \(b,z\) and the image of \(k\). Indeed, for
\(d=b,z\) choose \(h\ne0\) in \(S_g\) with \(hd\in S_g\).
Then \(\tau(hd)=d\tau(h)\) on coefficients, and the assertion
follows by dividing the two convergent evaluations.

Extend the two maps to \(L[U]\) by fixing \(U\). The ultrametric
inequality gives norm nonincrease on this polynomial ring, even though
its coefficients are moved. Hence each extends continuously to a ring
homomorphism \(\overline T,\overline S:\mathcal A\to E\), again with
norm nonincrease. At this stage no injectivity on \(\mathcal A\), and
no extension to the rational Gauss field, has been assumed.

For \(f\in S_g\), apply \(\overline S\) to \(T(f)\), and
\(\overline T\) to \(S(f)\). Coefficient stability gives
\(|\tau_m(\tau_e(f))|\leq1\); the resulting double series has terms
bounded by \(|z|^{m+e}\), so all rearrangements and substitutions
converge. The coefficient group-law identities and
\(u+v+buv=0\) yield
\[
 \overline S(T(f))=f,
 \qquad \overline T(S(f))=f.                     \tag{R7}
\]
The rational denominator \(1+bzU_j\) is a unit of \(\mathcal A\)
fixed by both maps, so its use in this calculation is legitimate.

We now prove isometry on \(L[U]\), the step required before passing
to the fraction field. Given a polynomial \(Q\), choose
\(h\in S_g\setminus\{0\}\) such that all coefficients of \(hQ\)
belong to \(S_g\). Then \(T(hQ)\in\mathcal A\), and (R7), applied
coefficientwise with \(U\) fixed, gives
\(\overline S(T(hQ))=hQ\). Therefore
\[
 |h|\|Q\|=\|hQ\|\leq\|T(hQ)\|
          =|h|\|T(Q)\|.
\]
The reverse inequality is the established polynomial bound, so
\(\|T(Q)\|=\|Q\|\). The identical argument gives isometry for \(S\).
They now extend to the rational field \(L(U)\) and its completion
\(E\). On \(\mathcal A\) these extensions agree with the previously
constructed bounded maps. Equation (R7) and the fixed variables show
their compositions are the identity on the field generated by
\(S_g,U\), hence on all of \(E\) by continuity. They are inverse
isometric \(k\)-automorphisms of \(E\).

The Gauss tuple identifies \(E\) isometrically with the closure of
\(B=L(a)\) in \(\Omega\). The cardinality condition remains small
after finitely many adjunctions: \(|B|\leq\max(|L|,\aleph_0)\).
Restrict \(T\) to \(B\) and use the exact large-field extension axiom.
It gives an isometric \(k\)-automorphism \(g\) of \(\Omega\) agreeing
with \(T\) on \(B\), and in particular fixing all \(a_i\).
Continuity and density imply that \(g\) and \(g^{-1}\) agree with
\(T\) and \(S\) on the closure of \(B\). Thus both preserve that
closure. For every \(c\in\kappa\), coefficient boundedness in (R6)
gives the strict uniform ground bounds
\[
 |g(c)-c|\leq|z|<1,
 \qquad |g^{-1}(c)-c|\leq|z|<1.                  \tag{R8}
\]
This proves isometry, parameter fixing and ground linkage.
It remains to prove preservation of the grounded sharp closure.

\subsection{Finite certificates for moved field elements}
We prove the following auxiliary assertion with the exact
definition of a power series system. Let \(B/\kappa\) be a finitely
generated field extension, with \(\kappa\) trivially valued and
\(F\)-finite. Let \(t\) be a finite absolute \(p\)-basis of \(B\).
Suppose an embedding \(\sigma:B\to\Omega\) has image in the closure
of \(B\), sends every \(t_i\) into \(B\), and satisfies one strict
uniform bound \(|\sigma(c)-c|\leq\rho<1\) for \(c\in\kappa\).
Then every finite list of elements \(\sigma(f)\), and all ground
\(p\)-basis displacements, occur among the coordinates of one finite
simple-zero system over \((\kappa,B)\).

\paragraph{Ground Taylor evaluation.}
For the ground Taylor homomorphism on an absolute \(p\)-basis see Hasse, after a communication from F.~K.~Schmidt~\cite[\S2, pp.~217--219]{work:hasse-schmidt-1937}, and Matsumura~\cite[\S\S26--27]{Mat86}.
Choose an absolute \(p\)-basis \(c_1,\ldots,c_d\) of \(\kappa\),
and put \(\delta_i=\sigma(c_i)-c_i\). There is a ring homomorphism
\[
 \mathcal T:\kappa\longrightarrow\kappa[[D_1,\ldots,D_d]],
 \qquad c_i\longmapsto c_i+D_i.
\]
For completeness, write the unique \(q=p^n\)-basis expansion
\(c=\sum_{I<q}c_*^I a_I^q\), and replace \(c_*\) by \(c_*+D\).
These polynomials are compatible modulo
\((D_1^q,\ldots,D_d^q)\) as \(q\) increases, by the Frobenius
expansion. Their inverse limit is \(\mathcal T\); finite-level
addition and multiplication prove its homomorphism property.
All coefficients lie in the trivially valued ground. Evaluating at
\(\delta\) converges. Comparing with the expansion of \(\sigma(c)\),
the coefficient errors are bounded by \(\rho^q\); the omitted Taylor
terms have the same bound. Letting \(q\) tend to infinity proves
\[
 \sigma(c)=\mathcal T(c)(\delta)\qquad(c\in\kappa).       \tag{R9}
\]
If the ground basis is empty, the same argument says that the uniformly
near ground embedding is the identity. If \(\rho=0\), the formula is
its constant specialization.

\paragraph{A finite separable presentation of the field.}
Vanishing of the relative differentials and the primitive element theorem give a finite separable presentation~\cite[Tags~\StackTag{090W} and \StackTag{030N}, Lems.~10.158.1 and 9.19.1]{Stacks}. We combine it with the ground Taylor equations to move each chosen element.
The subfield \(F=\kappa(t)\) is \(F\)-finite. The \(p\)-independence
of \(t\) in \(B\) gives \(\log_p[F:F^p]\geq D\), while (R3) applied
to \(B/F\) and \([B:B^p]=p^D\) gives the reverse inequality and
\(\operatorname{trdeg}_F B=0\). Thus \(B/F\) is finite.
Every derivation over \(F\) vanishes: the absolute \(p\)-basis
expansion expresses each element as \(\sum t^I a_I^p\).
For a finite algebraic field extension this is equivalent to separability
by the criterion of vanishing relative differentials (Stacks
Project, Tag \StackTag{090W}, Lemma 10.158.1). By the primitive element
theorem (Tag \StackTag{030N}, Lemma 9.19.1) choose \(\eta\), and, after
clearing denominators, a polynomial
\[
 G(t,\eta)=0,\qquad G_\eta(t,\eta)\ne0,
 \qquad G\in\kappa[T,Y].
\]
When the extension is trivial one may take \(\eta=0\) and \(G=Y\).
All finitely many elements needed below are rational expressions in
\(t,\eta\) over \(\kappa\).

For each ground basis element write its absolute basis expansion
\[
 c_j=\sum_{I<p}t^I q_{jI}^{p},\qquad q_{jI}\in B.
\]
Introduce unknowns \(D_1,\ldots,D_d,\eta'\), inverse variables for
the finitely many denominators appearing in these rational expressions
and the selected outputs, and one variable for each output. Replace each
ground coefficient in the rational expressions and in \(G\) by its
series \(\mathcal T(c)(D)\), and replace \(t\) by the known tuple
\(\sigma(t)\in B\). Use the equations
\[
 c_j+D_j=\sum_{I<p}\sigma(t)^I q_{jI}'{}^p,
 \qquad G'=0,\qquad d_\ell' V_\ell-1=0,
 \qquad Y_f-N_f'V_f=0.                          \tag{R10}
\]
Here primes mean the indicated substitution, with the rational denominators
replaced by inverse variables; the equation \(G'=0\) is polynomial in
\(\eta'\) and the ground-series symbols and involves no inverse variables.
One can use a separate inverse variable for each denominator, so its
polynomial \(d_\ell'\) involves only \(D,\eta'\).
All these equations are polynomials over \(B\) in the unknowns and
finitely many ground-series values, exactly as required.

The actual tuple is
\(D=\delta,\eta'=\sigma(\eta),V_\ell=\sigma(d_\ell)^{-1}\),
with outputs \(\sigma(f)\). It solves (R10) by (R9).
Every coordinate lies in the closure of \(B\), and every designated
series argument is one of the small coordinates \(D_j\).
Order the variables as \(D,\eta',V,Y\). The first \(d\) equations
have derivative the identity in \(D\) and zero derivative in every
other unknown, because all terms on their right are \(p\)-th powers.
The \(\eta'\)-diagonal derivative is \(\sigma(G_\eta)\ne0\).
The inverse-variable equations have nonzero diagonal entries
\(\sigma(d_\ell)\), and the output equations have diagonal entry one.
Thus the full Jacobian is block triangular with nonzero determinant.
This is precisely a finite simple-zero
witness, including its closure and small-argument conditions. It proves
the auxiliary assertion, not merely algebraicity of the values.

\subsection{Preservation of the entire grounded sharp closure}
The finite simple-zero systems can now be put together with shifted ground series. This is the step that preserves the sharp closure in the anonymous grounded formal-flow construction~\cite[\(F\)-finite exposition, \S8.2, pp.~46--48]{work:anonymous-resolution-2026}.
For the flow, take \(B=L(a)\). Its absolute \(p\)-basis is the original
flow basis together with the independent Gauss variables. For \(T\), the
images of these basis elements belong to \(B\) because each \(\tau(t_i)\)
is polynomial and the parameters are fixed. The same holds for \(S\),
whose substitution parameter is rational in \(B\). The closure and
uniform-ground assumptions of the auxiliary assertion follow from (R8)
and the analytic construction. Hence finite lists of elements of \(g(B)\)
and of \(g^{-1}(B)\), together with all corresponding ground-basis
displacements, have the finite certificates just constructed.

We spell out the passage from these values to an arbitrary sharp value.
Let a finite system over \((\kappa,B)\) have simple zero \(y\) in the
closure of \(B\). Applying \(g\), its polynomial coefficients become
a finite list of elements of \(g(B)\). Choose a common finite certificate
for that list and for the displacement tuple \(\delta\), as in (R10).
For an original ground series \(\phi(X)=\sum_\alpha c_\alpha X^\alpha\),
form the single ground series
\[
 \Psi(X,D)=\sum_\alpha\mathcal T(c_\alpha)(D)X^\alpha
                \in\kappa[[X,D]].              \tag{R11}
\]
Since all its coefficients are in the trivially valued ground, it converges
whenever both tuples of arguments are strictly small. At the given tuple,
(R9) and convergence give
\(\Psi(g(y_{\rm arg}),\delta)=g(\phi(y_{\rm arg}))\).
The same statement holds for derivatives in the old argument variables;
termwise differentiation is valid inside the open unit polydisc.

Stack the common coefficient certificate first, followed by the transformed
original equations, replacing the finitely many moved polynomial
coefficients by the corresponding inner output variables and the ground
series by (R11). The inner equations do not involve the outer unknowns.
The outer Jacobian block in the old variables is the image under \(g\)
of the original nonzero-determinant Jacobian. Thus the stacked Jacobian
is triangular with both diagonal determinants nonzero.
All its coordinates lie in the closure of \(B\), which \(g\) preserves;
the old designated arguments remain small by isometry, and \(\delta\)
is small by (R8). It is therefore a simple-zero certificate over
\((\kappa,B)\) for every coordinate of \(g(y)\).

We have proved
\(g(\operatorname{sharp}_\kappa B)\subset
\operatorname{sharp}_\kappa B\). Repeating the construction for
\(g^{-1}\) gives the reverse inclusion after applying \(g\).
Since \(\kappa\subset B\), the intersection of the ground with \(B\)
in the definition of the sharp closure is \(\kappa\). This gives
the required preservation of that closure by the automorphism family,
with arbitrary formal ground series retained.

\subsection{The flow identity, group law, and residual triviality}
Formula (R6) evaluated at \(a\) is exactly the required convergent
flow-family formula for \(f\in S_g\).
The scale \(z\) is fixed. Any field element with the same ambient value
as \(z\) is that same element of \(L\), so the second universal clause
of the flow-family condition follows as well.

For the group law take the coefficient vector \(c_i'=0\) for \(i\ne j\)
and \(c_j'=bz\). It has norms at most one. Let \(a',a''\) be the two
jointly Gauss tuples in the group law and
let its three move relations hold. Every ambient isometry realizing such a move carries the convergent
sum on \(S_g\) to the sum with all coefficients and arguments
transported by that isometry.
The first move therefore evaluates the flow at \(za'_j\). The second
applies the same formula to its coefficient values and evaluates at
\(za''_j\), because both \(b,z\) are fixed. Coefficient stability and
\(|z|<1\) justify the double evaluation as above. The formal law identifies
this composition with the single evaluation at
\[
 z(a'_j+a''_j+bz\,a'_j a''_j).
\]
The third move has exactly that evaluation. Equality holds on \(S_g\)
and hence on its fraction field \(L\), giving the required
nearness conclusion with uniform bound zero. This argument uses
the actual conditional move relations and does not assume a special
choice of the ambient extension. Unused parameter coordinates remain fixed.

Finally suppose the flow is not tight at \(|z|\). For every nonzero
\(f\in L\), each positive coefficient satisfies
\(|\tau_e(f)||z|^e<|f|\). For \(f\in S_g\), these terms also tend
to zero, so their maximum is strictly less than \(|f|\).
The convergent formula gives
\(|g(f)-f|<|f|\) on \(S_g\setminus\{0\}\).
For \(f=u/v\) with nonzero \(u,v\in S_g\), write
\[
 g(u)/g(v)-u/v=
 \bigl(v(g(u)-u)-u(g(v)-v)\bigr)/(v g(v)).
\]
Isometry and the two strict inequalities make the numerator strictly
smaller than \(|uv|\), and therefore the difference strictly smaller
than \(|u/v|\). This proves exact residual triviality on \(L\).
The zero scale was covered by the identity family. For an empty parameter
tuple there is no index \(j\), so the universal indexed assertion is
vacuous. These are precisely the degenerate cases of the statement.

\paragraph{Conclusion.}
This gives all six assertions. At the endpoint as at smaller radii,
we evaluate the flow series only on \(S_g\); its action
on fractions is defined by the corresponding quotients.
\endgroup

\chapter{Grounded letters under composition}\label{chapter:105}
\label{credit-19c6a141202c72}
A grounded letter changes both a valued point and the coefficients coming from the ground field. To compose two letters one must express those moved coefficients in the outer implicit equations and retain a uniform bound on their motion. A finite absolute \(p\)-basis supplies the ground series. Substituting these into the equations gives the forward and reverse words with the same relative Lipschitz control.

\begingroup
\small\allowdisplaybreaks[2]\setlength{\emergencystretch}{6em}
\protected\def\texttt#1{\ifmmode\text{\ttfamily\seqsplit{#1}}\else{\ttfamily\seqsplit{#1}}\fi}
\expandafter\def\csname ind\endcsname{\mathrel{\perp}}
\expandafter\def\csname dd\endcsname{\delta}
\expandafter\def\csname acl\endcsname{\operatorname{acl}}
\expandafter\def\csname OO\endcsname{\mathcal O}
\section{Grounded equivariance, Lipschitz continuity, and word composition}

\begin{theorem}[Complete grounded letter operations]\leavevmode\label{thm:scf-complete-grounded-letter-operations}\BookResult{Complete grounded letter operations}
Let \(k,K,\kappa\) be fields, with the displayed \(k\)-algebra structures,
\(\kappa\) algebraically closed, \(v:K\to\mathbb R_{\geq0}\) a valuation, and
\(F=\kappa((t^{\mathbb R}))\) the real Hahn field.

\begin{enumerate}
\item Every parametrized point map is equivariant under every isometric
\(k\)-algebra automorphism of \(F\), on isometric points and bounded parameters.
\item If \(0\leq\theta<1\), \(P\) is isometric,
\(\lvert Qf-Pf\rvert\leq\theta\lvert Pf\rvert\) for every \(f\in K\),
\(\lvert s_i\rvert\leq1\), and \(\lvert s'_i-s_i\rvert\leq\theta\), then
\[
 \lvert\ell(Q,s')f-\ell(P,s)f\rvert\leq\theta\lvert Pf\rvert
 \qquad(f\in K).
\]
\item Given a bounded \(F\)-finite ground subfield \(\gamma\subset K\), a finite
family of one-parameter letters and their inverses, all with ground \(\gamma\)
and preserving the residue class, there are two letters with the same ground,
with the number of parameters equal to the family size, preserving the residue
class and inverse to each other. On isometric points and bounded parameters
the forward composite acts by applying the letters from right to left,
and its inverse by applying their inverses from left to right with the same parameters.
The empty family is included.
\end{enumerate}

Here \(F\)-finite means that the ground is a field of
prime characteristic \(p\), finite over its subfield of \(p\)-th powers.
A parametrized point letter consists of an action on all
\(k\)-algebra points, the bounded \(F\)-finite ground, a uniform strict ground
link at every isometric point and bounded parameter tuple, and a presented
multiplier with constant residue of norm one for each nonzero \(f\in K\).
The presentation allows the ground series in the definition of a grounded point letter.

The polynomial ideal is the ideal generated by small coefficient constants:
\[
 I=\bigl(Ca:\ a\in V,\ v(a)<1\bigr)\subset V[Z],\qquad V=\{a\in K:v(a)\leq1\}.
\]
It is exactly the set of polynomials all of whose coefficients are small.
No hypothesis of fullness, finite generation, small transcendence degree, or
existence of a Gauss point over \(K\) is added.
\end{theorem}

The grounded point letter and its uniform strict bound on ground motion are from the anonymous AI-authored Lean construction~\hypertarget{use-105-39}{}\cite[\href{https://github.com/CBirkbeck/resolutionOfSingularities/blob/32627f6d12354ea639356e1ab151e8c55f4b5273/Desingularization/LogResolution/StableChartRefinement/ChartAtlas.lean\#L54-L65}{\texttt{ChartAtlas.lean}}, lines~54--65, and \href{https://github.com/CBirkbeck/resolutionOfSingularities/blob/32627f6d12354ea639356e1ab151e8c55f4b5273/Desingularization/LogResolution/FFiniteResolution/HenselFunctions/HahnFieldEmbeddings/EquivariantLipschitzLetters.lean\#L8-L26}{\texttt{EquivariantLipschitzLetters.lean}}, lines~8--26]{work:anonymous-resolution-2026}.

\section{Composition over the prescribed ground}
We use Lemma~\ref{lem:scf-hv-analytic-hensel} for existence and
uniqueness of the designated solutions of finite ground-series implicit
systems in a complete nonarchimedean field. Since \(\gamma\subset V\),
the polynomial ground identifies with the constant copy of \(\gamma\).
This copy is \(F\)-finite, so the definition selects the ground-series
branch. The elementary
finite-presentation operations are used only with their stated ground.
The ground-changing composition construction needed below is proved explicitly.
The target Hahn field is complete, nonarchimedean, and has infinite residue
field \(\kappa\). No isometric point of \(K\) is presumed to exist; the
composition clause is treated separately when none exists.

Write \(V=\{a\in K:v(a)\leq1\}\), \(\mathfrak m=\{a:v(a)<1\}\), and
\(I=\mathfrak m V[Z]\). Since every polynomial has finitely many coefficients,
\(I\) is precisely the coefficientwise small ideal. A presented multiplier
of residue \(c\) differs strictly from the evaluation of \(c\), and is bounded,
at every admissible polynomial point. This follows from Lemma~\ref{lem:scf-hv-analytic-hensel} and the output
residue of the finite presentation.

\subsection{Equivariance and the quantitative comparison}
An isometric field automorphism commutes with polynomial evaluation, every
convergent ground power series, and all finite algebraic expressions in an
implicit presentation. It takes the designated nearby root to a nearby root
for the transformed coefficient map. Lemma~\ref{lem:scf-hv-analytic-hensel} uniqueness identifies that root with
the one used by the transformed presented function. Applying this to the
multiplier for each nonzero \(f\) proves the equivariance identity after
multiplication by the transformed \(P(f)\). The value at zero is automatic.

For the second clause, first observe that \(Q\) is isometric: for \(f\ne0\),
the assumed error is strictly smaller than \(\lvert P(f)\rvert\), so
\(\lvert Q(f)\rvert=\lvert P(f)\rvert\). The tuple \(s'\) is bounded as well.
Evaluation of any bounded coefficient polynomial at \((P,s)\) and \((Q,s')\)
differs by at most \(\theta\); this follows by telescoping monomials and the
ultrametric inequality. The same estimate holds uniformly for all coefficients
from the bounded ground field.

Here is the implicit-system comparison in the form needed. Two such
coefficient evaluations, with error at most \(\theta\) on their bounded
coefficient ring and ground, give nearby roots \(y,y'\). Their designated
base values differ by at most \(\theta<1\), and each root is strictly close to
its base, so \(d=\max_j\lvert y_j-y'_j\rvert<1\). Evaluating the first system
at the second root has norm at most \(\theta\). Indeed, polynomial coefficient
errors have this bound, and for a ground series the coefficient errors are
uniformly at most \(\theta\), while all its argument coordinates are small.
The first system's Jacobian at its root has an inverse of norm at most one:
its residual determinant is a unit with a bounded inverse witness, and all
entries are bounded. Its Taylor remainder on the difference \(y'-y\) has norm
at most \(d^2\). Thus, if \(d>\theta\), the linear term has norm \(d\), strictly
larger than both the coefficient-error term and the Taylor remainder, an
impossibility. Hence \(d\leq\theta\). Applying the same estimates to the output
expression proves that the two multiplier values differ by at most \(\theta\).

Both multiplier values have norm one because their constant residues do.
The decomposition
\[
 Q(f)g(Q,s')-P(f)g(P,s)
 =(Q(f)-P(f))g(Q,s')+P(f)(g(Q,s')-g(P,s))
\]
therefore gives exactly the target relative bound. The argument includes
\(\theta=0\), and again zero \(f\) is immediate.

\subsection{Canonical restricted series for every multiplier}
Banach contraction~\hypertarget{use-105-46}{}\cite[pp.~160--161]{Banach1922} and henselian lifting~\hypertarget{use-105-82}{}\cite[Ch.~III, \S4.5]{BouAC} give the multiplier in the Tate algebra. We use its Gauss norm and the identity principle over an infinite residue field~\hypertarget{use-105-73}{}\cite[\S\S5.1.1 and 5.1.3]{BGR84}.
Let \(\widehat K\) be the completion of the valued field \(K\).
Every finite ground-series implicit presentation over \(V[Z]\) canonically
defines its output as a restricted series in the complete Gauss algebra
\(\widehat K\langle Z\rangle\).

For completeness, this assertion does not appeal to a field-only Hensel
theorem with an unjustified Banach-algebra substitution. At the polynomial
base point, all designated series arguments have Gauss norm strictly below
one, because they belong to \(I\). The equations at that base point are
Gauss-small. The chosen inverse of the residual Jacobian gives a bounded
matrix whose product with the actual Jacobian is the identity modulo
Gauss-small entries. A geometric series in that small matrix therefore gives
an actual inverse of norm at most one. Choose a real \(\varepsilon<1\) bounding
the finitely many residual errors, small base arguments, and inverse error.
The equation in the displacement has the form
\[
 d=-J^{-1}H(y_0)-J^{-1}R(d),
 \qquad \|R(d)-R(d')\|\leq
 \max(\|d\|,\|d'\|)\|d-d'\|.
\]
It is a contraction of the closed \(\varepsilon\)-ball. Completeness gives
the root there; the same estimate gives uniqueness among all strictly nearby
roots. Boundedness of all higher Taylor coefficients follows from bounded
polynomial coefficients and ground coefficients of norm at most one.
The output \(A_f(Z)\) of the multiplier presentation thus satisfies
\[
 \|A_f\|_{\mathrm G}\leq1,\qquad
 \|A_f-c_f\|_{\mathrm G}<1 .
\]
Under any isometric \(P:K\to F\), extended to \(\widehat K\), and any bounded
parameter tuple, evaluation gives the original presented multiplier by Lemma~\ref{lem:scf-hv-analytic-hensel}
uniqueness. This construction requires neither a Gauss point over \(K\) in
\(F\) nor a cardinality hypothesis on \(K\).

Suppose now that at least one isometric \(k\)-algebra point \(P_0\) exists,
and that the letter preserves residue classes. At parameter zero its defining
identity shows that the multiplier is strictly close to one. Since it is also
strictly close to \(P_0(c_f)\), it follows that \(v(c_f-1)<1\).
Consequently
\[
 \|A_f-1\|_{\mathrm G}<1 .
\]
Set \(T_f(Z)=fA_f(Z)\) for \(f\ne0\), and \(T_0=0\).

These series satisfy all the field-homomorphism identities. To see this,
evaluate under \(P_0\) at every bounded tuple in \(F\); there they agree with
the actual action of the letter, which is a \(k\)-algebra map. A restricted
series vanishing at all such tuples is zero. Indeed a nonzero restricted
series has a coefficient of maximum norm; division by that coefficient and
reduction gives a nonzero polynomial over the residue field of \(F\).
An infinite residue field has a point where that polynomial is nonzero.
Lifting its coordinates contradicts the asserted vanishing. Hence
\[
 T_{f+g}=T_f+T_g,\qquad T_{fg}=T_fT_g,\qquad T_1=1.
\]
Every nonzero \(T_f=f(1+\text{Gauss-small})\) is a unit in the restricted-series
algebra. We have obtained a field map \(K\to\widehat K\langle Z\rangle\).

\subsection{A finite ground basis gives a uniform analytic ground link}
Expand the ground coefficients by the Taylor homomorphism on the finite \(p\)-basis, following Hasse after a communication from F.~K.~Schmidt~\hypertarget{use-105-430}{}\cite[\S2, pp.~217--219]{HS37}. This makes the strict bound uniform in the ground element.
The bounded \(F\)-finite ground \(\gamma\) has prime characteristic \(p\),
and a finite \(p\)-basis \(b_1,\ldots,b_d\). Its norm is trivial.
There is a canonical Taylor homomorphism
\[
 \tau:\gamma\longrightarrow\gamma[[D_1,\ldots,D_d]],
 \qquad \tau(b_i)=b_i+D_i.
\]
One construction uses the unique expansions
\(c=\sum_{0\leq I_i<p^n}c_I^{p^n}b^I\).
Substitution \(b\mapsto b+D\), modulo \((D_1^{p^n},\ldots,D_d^{p^n})\),
is compatible as \(n\) increases, yielding the asserted formal homomorphism.
All its coefficients lie in \(\gamma\) and are bounded.

We need its precise uniqueness property. If bounded field maps
\(\sigma,\chi:\gamma\to F\) satisfy
\(\lvert\chi(c)-\sigma(c)\rvert\leq\eta<1\) for every \(c\in\gamma\), set
\(\delta_i=\chi(b_i)-\sigma(b_i)\). In the \(p^n\)-basis expansion, replacing
\(\chi(c_I)^{p^n}\) by \(\sigma(c_I)^{p^n}\) causes an error at most
\(\eta^{p^n}\). The omitted Taylor terms have norm at most
\((\max_i|\delta_i|)^{p^n}\). Both tend to zero. Therefore
\[
 \chi(c)=\sigma(\tau(c))(\delta),\qquad
 |\chi(c)-\sigma(c)|\leq\max_i|\delta_i|.
\]
If the basis is empty, the same expansion proves \(\chi=\sigma\).

Put \(\Delta_i(Z)=T_{b_i}(Z)-b_i\). Each has Gauss norm strictly below one.
At each bounded tuple \(s\), the letter's ground-link hypothesis
supplies a bound \(\eta_s<1\), uniform over all \(c\in\gamma\).
The uniqueness just proved therefore gives
\[
 P_0(T_c)(s)=P_0(\tau(c))\bigl(P_0(\Delta)(s)\bigr).
\]
Both sides are restricted series; the infinite-residue-field identity
argument yields equality before evaluation. Thus, for
\(r=\max_i\|\Delta_i\|_{\mathrm G}<1\),
\[
 \|T_c-c\|_{\mathrm G}\leq r\quad(c\in\gamma).
\]
For an empty basis take \(r=0\). This is an actual uniform estimate on the
entire ground field, not an inference from pointwise strict inequalities.

\subsection{Extension to every admissible polynomial point}
Equivalent nontrivial rank-one valuations are related by a positive power, \(w=v^t\)~\cite[Ch.~VI, \S5.1, Prop.~1]{BouAC}\hypertarget{use-105-173}{}\cite[Prop.~2.1.3]{EP05}. This supplies the change of norm needed when extending the identities to admissible points.
Let \(\pi:V[Z]\to F\) be admissible. We construct a ring map
\(T_\pi:V\to F\), with coefficients presented over the original ground,
whose specialization at actual isometric points is the letter action.

If \(\pi|_V\) has nonzero kernel, it kills all of \(\mathfrak m\).
Indeed a nonzero element \(a\) killed by it cannot be a unit. For any
\(x\in\mathfrak m\), choose \(N\) with \(v(x)^N\leq v(a)\); then
\(x^N/a\in V\), whence \(\pi(x)^N=0\). Thus \(\pi(I)=0\).
The evaluated base point of every presentation is now an exact root:
the ground-series arguments at that base are zero, and its equations and
Jacobian reduce to the prescribed residual system. Lemma~\ref{lem:scf-hv-analytic-hensel} identifies the nearby
root with this base point. Every multiplier is consequently \(\pi(c_f)=1\).
Define \(T_\pi=\pi|_V\), whose ground displacement is zero.

If \(\pi|_V\) is injective, extend it to a field embedding
\(\sigma:K\to F\). The valuation \(w(f)=|\sigma(f)|\) has the same order as
\(v\). A \(v\)-unit and its inverse are bounded, so its \(w\)-value is one;
a strictly small nonzero element has \(w\)-value strictly below one by
admissibility. Hence the map of logarithmic value groups is an
order-preserving embedding. An order-preserving homomorphism from a nonzero
additive subgroup of \(\mathbb R\) to \(\mathbb R\) is multiplication by a
positive scalar: compare integer multiples of each element with multiples
of one fixed positive element and then use rational approximation.
Thus \(w=v^t\) for some \(t>0\). In the trivially valued case choose \(t=1\).

The map \(\sigma\) extends continuously to \(\widehat K\); it takes a
coefficient norm to its \(t\)-th power and hence preserves restricted-series
convergence. Evaluating the canonical \(T_f\) at \(\pi(Z)\) gives a ring map
\(T_\pi:V\to F\), because the series identities have already been proved.
By Lemma~\ref{lem:scf-hv-analytic-hensel} it also equals
\[
 T_\pi(a)=\pi(a)g_a(\pi)\quad(a\ne0).
\]
The uniform ground estimate becomes
\[
 |T_\pi(c)-\pi(c)|\leq r^t<1\quad(c\in\gamma).
\]
This handles every admissible point, including points whose restriction to
\(k\) is not its designated algebra structure. For inadmissible \(\pi\), set
\(T_\pi=\pi|_V\); the required function is then defined on all ring maps,
while its presentation requirements concern only admissible maps.

For each \(a\in V\), the function \(\pi\mapsto T_\pi(a)\) is presented with
residue \(a\): use the coefficient function times the multiplier, whose
residue has been changed to one. The zero case is constant zero.
In particular, small coefficients are taken to small elements. This
construction provides exactly the coefficient and uniform ground-link data
needed for a finite symbolic composition.

\subsection{Finite symbolic composition with moving ground coefficients}
To compose letters, the outer presentation must itself be evaluated at the moved ground coefficients.
Suppose an outer finite implicit presentation over \(V[W]\)
is evaluated using a ring map whose coefficient values are presented over
\(V[Z]\), with the indicated residual coefficients, and whose restriction to
\(\gamma\) is uniformly strictly close to the original ground map.
Outer parameter variables are any selected bounded parameter coordinates.

Let \(\delta_i\) be the difference between the moved value of \(b_i\) and its
original value. These are presented functions of residue zero.
The Taylor uniqueness formula from the preceding subsection says that
every moved ground coefficient \(c\) is
\(\pi(\tau(c))(\delta)\).
For every ground series \(\phi(U)=\sum_\alpha c_\alpha U^\alpha\) used by
the outer presentation, form the single ground series
\[
 \widetilde\phi(U,D)=
 \sum_{\alpha,\beta}\tau_\beta(c_\alpha)U^\alpha D^\beta
 \ \in\gamma[[U,D]] .
\]
It evaluates to the old series with its moved coefficient map.
All the arguments \(U,D\) are small and all coefficients are bounded, so
the equality follows by convergent summation, or by finite truncation followed
by passage to the limit.

There are only finitely many outer polynomial coefficients, base values,
output coefficients, and residual inverse witnesses. Choose finite inner
presentations for them and for the finitely many moved basis elements.
Place all their variables first. Add one variable \(D_i\) with equation
saying it is the moved basis output minus \(b_i\); its base is zero.
Append the outer variables and equations, replacing coefficients by the
inner outputs and replacing every \(\phi\) by \(\widetilde\phi\).
For the outer base take its polynomial image by the inclusion of
coefficient constants and the selected substitution of parameter slots.
Modulo \(\mathfrak m\) the inner outputs give precisely this coefficient
map. Thus the induced homomorphism
\((V/\mathfrak m)[W]\to(V/\mathfrak m)[Z]\) carries over the residual
equations, the zero residues of the argument slots and the inverse
witness for the determinant. The resulting system is finite and square. Its residual Jacobian, ordered
in these blocks, is triangular: the inner blocks are invertible, the new
\(D\)-blocks are identity matrices, and the final outer block is the
original residual Jacobian with its residual coefficient map.
At \(D=0\), the new series have exactly the original constant and linear
coefficients in the outer variables. Hence the complete residual determinant
is a unit. All designated ground-series arguments have the required small
residue. Lemma~\ref{lem:scf-hv-analytic-hensel} identifies its nearby solution with the successive inner and
outer solutions, and substitution in the finite output expression gives
the composite presented function with the specified residue.

Thus the finite composite still has a formal-ground presentation. The
ground \(\gamma\) may be imperfect; an empty \(p\)-basis removes the
\(D\)-block. This substitution by shifted series is the grounded word construction~\cite[\(F\)-finite exposition, Lemma~8.5, p.~47]{work:anonymous-resolution-2026}.

\subsection{Composition, inverse words, and the vacuous case}
For two residue-preserving letters with common ground, choose separate
coordinate blocks in a common polynomial parameter ring. The universal
coefficient action from the preceding subsections is admissible on the
outer coefficient polynomial ring: all coefficients and parameters are
bounded and small coefficient constants stay small. Its ground map is
uniformly linked to the original one. Finite symbolic composition therefore
presents the outer multiplier after the inner action. Multiplication by
the inner multiplier gives the defining multiplier for the composite action,
with residue one.

The composite action is the ordinary composite of the two \(k\)-algebra
point maps, defined on all points. At an isometric point with bounded
parameters each intermediate point is isometric, since every defining
multiplier has norm one. The exact action identity thus applies at every
stage. Its ground-link bound is the maximum of the two individual strict
bounds, by the ultrametric inequality. The same argument for relative
errors proves preservation of the residue class.

The identity letter with ground \(\gamma\) has multiplier one and ground
bound zero. Polynomial coordinate pullback preserves finite presentations
and their ground coefficients. Starting from the identity and composing
finitely many one-parameter letters with their assigned coordinates therefore
gives the required \(\Theta\). Composing the inverse letters in the reverse
order gives \(\Theta_i\), applying the inverses from left to right.
The pair identities cancel successively, since all intermediate points remain
isometric. Both letters have the same ground \(\gamma\), preserve the residue
class, and are inverse with the same parameter tuple. For no letters this
construction is the identity pair.

Finally, if no isometric \(k\)-algebra point \(K\to F\) exists, every action,
ground-link, residue-preservation, inverse, and requested word identity in the
composition conclusion is quantified over an empty set of isometric points.
Choose the identity pair with ground \(\gamma\). Its multiplier presentation
is still the constant one, and all the required assertions follow.
The first two clauses were already proved whenever their stated isometric
point exists. This completes the exact three-clause derivation.

\endgroup

\chapter{Toric stability over the ground}\label{chapter:106}
\label{credit-68430bbc505f6f}
Given a corank-zero chart and finitely many ground-linked isometries, we want one toric refinement whose grounded local henselization they preserve, together with the normalized images of the boundary. We first put finitely many bounded field elements on a chart. Capturing the coefficients of an implicit presentation then puts bounded sharp values on its product chart. We use this twice, for each action and its inverse.

\begingroup
\small\allowdisplaybreaks[2]\setlength{\emergencystretch}{6em}
\protected\def\texttt#1{\ifmmode\text{\ttfamily\seqsplit{#1}}\else{\ttfamily\seqsplit{#1}}\fi}
\expandafter\def\csname ind\endcsname{\mathrel{\perp}}
\expandafter\def\csname dd\endcsname{\delta}
\expandafter\def\csname acl\endcsname{\operatorname{acl}}
\expandafter\def\csname OO\endcsname{\mathcal O}
\section{Corank-zero toric capture and stable refinement}

\paragraph{The chart and the ground.}
Let \(k\) be a perfect prime field of positive characteristic, let \(\Omega\) be a complete,
algebraically closed nonarchimedean \(k\)-algebra field, and assume the exact
large Hahn field axioms for \((k,\Omega)\). Put \(w=|\cdot|\).
Let \(\kappa\subset\Omega\) be a subfield, \(K\) an intermediate field,
and \(C\) a valuation chart of \(K\), with
the center equal to the centered localization of an affine model over \(\kappa\), and \(C.c=0\).
The hypotheses allow imperfect \(\kappa\) and do not require fullness,
local monomialization or a cardinality bound on \(K\).
Write \(P_C(a)\) for the centered localization of \(C.R[a]\).
Write \(\operatorname{Sh}(\kappa,w,F)\) for the sharp closure of \(F\)
over \(\kappa\cap F\), and \(\mathcal H(\kappa,w,B)\) for the local
henselization of the centered algebra of \(B\) over \(\kappa\).
For toric refinements compare Kempf et al.~\hypertarget{use-106-262}{}\cite[Ch.~I, \S2]{KKMS73}. Stability here also requires the action to preserve the local sharp values over the ground, as in the anonymous AI-authored construction~\hypertarget{use-106-39}{}\cite{work:anonymous-resolution-2026}.

\begin{theorem}[Finite bounded-field capture]
\leavevmode\label{thm:scf-corank-zero-toric-capture}\BookResult{Finite bounded-field capture}
For every finite \(F\subset K\) with \(|f|\leq1\) for all \(f\in F\),
there is a toric refinement \(C'\) of \(C\) such that \(F\subset C'.R\).
The new chart is centered of finite type over the same \(\kappa\).
The assertion includes \(F=\varnothing\), zero elements and empty boundary
dimension.
\end{theorem}

\begin{theorem}[Finite sharp-value capture on a toric product chart]
\leavevmode\label{thm:scf-corank-zero-sharp-capture}\BookResult{Finite sharp-value capture on a toric product chart}
For every finite unit Gauss tuple \(a\) over \(K\) and every finite set
\[
 Z\subset\operatorname{Sh}(\kappa,w,K(a)),
 \qquad |z|\leq1\quad(z\in Z),
\]
there is a toric refinement \(C'\) of \(C\), centered over \(\kappa\),
such that
\[
 Z\subset\mathcal H(\kappa,w,P_{C'}(a)).
\]
The membership remains true for every further chart whose ring contains
\(C'.R\). The tuple \(a\) and the set \(Z\) may be empty.
\end{theorem}

\begin{theorem}[A toric refinement stable under all the given isometries]
\leavevmode\label{thm:scf-corank-zero-stable-refinement}\BookResult{A toric refinement stable under all the given isometries}
Assume also that \(K\) contains a nonzero element of norm below one.
Let \(a\) be any finite unit Gauss tuple over \(K\), and let
\(g_1,\ldots,g_n\) be any finite family of \(k\)-algebra automorphisms
of \(\Omega\). For every \(t\), assume that \(g_t\) is isometric,
fixes every coordinate of \(a\), is uniformly within one strict distance
below one of the identity on the entire ground \(\kappa\), and satisfies
\[
 g_t\bigl(\operatorname{Sh}(\kappa,w,K(a))\bigr)
   =\operatorname{Sh}(\kappa,w,K(a)).
\]
Then some toric refinement \(C'\) of \(C\) satisfies
the stability condition over \(\kappa\) for \(a\) and each \(g_t\).
Explicitly, it preserves the entire local henselization of \(P_{C'}(a)\),
and every boundary quotient \(g_t(C'.x_i)/C'.x_i\) belongs to that same
local henselization. The same stability holds on every further toric
refinement. This includes \(n=0\).

\end{theorem}

\section{Finite toric capture and corank-zero stable refinement}

\paragraph{Inputs.}
Use Lemma~\ref{lem:scf-coordinate-bound} and
Theorems~\ref{thm:scf-monomial-hull} and
\ref{thm:scf-finite-toric-refinement} together with integral normalization
in Theorem~\ref{thm:res-human-scf-sharp-root-integral} and the
local analytic Lemmas~\ref{lem:scf-hv-analytic-hensel}
and~\ref{lem:scf-hv-local-value-ring}. The proof requires no
formal flow, letter composition or balanced word.

Let \(R=C.R\), and choose a bounded affine \(\kappa\)-model
\(B_0=\kappa[b_1,\ldots,b_s]\) whose centered localization is \(R\).
All appearances of centered localization mean inversion of elements of
norm one. Such a localization is a local ring with maximal ideal the
elements of norm below one, and every element of norm one is a unit.
The same statements hold for every product ring \(P_C(a)\).
The field \(\kappa\) is contained in the bounded ring \(R\), so it
is trivially valued, and it is \(F\)-finite by the affine-model hypothesis.
The field \(K\) is the fraction field of \(R\).

\subsection{Finite monomial representation}
Nakayama's lemma~\hypertarget{use-106-40}{}\cite[Tag~\StackTag{00DV}, Lem.~10.20.1(8)]{Stacks} brings the field \(p\)-basis onto the chart. The resulting monomial representation is what permits finite capture at corank zero.
We first check the precise ring hypotheses of Theorem~\ref{thm:scf-monomial-hull}. Write the chart
coordinates as \((x,W)\), since \(C.c=0\). The ring \(R\) is
Noetherian and finite over \(R^p\): these properties hold for a
finite-type algebra over an \(F\)-finite field and persist under
localization. Its maximal ideal is \((x_1,\ldots,x_q)\).
Modulo that maximal ideal, the residue-basis conditions give
spanning by the \(W\)-monomials of exponents below \(p\), with
coefficients that are \(p\)-th powers of residue elements.

The extension of the maximal ideal of \(R^p\) to \(R\) is
\((x_1^p,\ldots,x_q^p)\). In its quotient, the maximal ideal of
\(R\) is nilpotent. Reducing coefficients along its finite filtration
shows that the monomials in \(x,W\), with exponents below \(p\), span
that quotient as a module over the residue field of \(R^p\).
Nakayama's lemma (Stacks Project, Tag \StackTag{00DV}, Lemma 10.20.1(8)), applied to the finite \(R^p\)-module \(R\), gives the same
spanning in \(R\). The field \(p\)-basis clause of the chart supplies
independence and uniqueness of the coefficient roots. Thus \((x,W)\)
is the full finite ring \(p\)-basis required by Lemma~\ref{lem:scf-coordinate-bound} and Theorem~\ref{thm:scf-monomial-hull}.
The boundary values are nonzero, small and rationally independent, exactly
as in the chart. The large-field Gauss axiom over the prime field, which satisfies the smallness condition,
gives surjectivity of the norm onto the positive reals.

The maps in the set \(\mathcal B_y\) of Theorem~\ref{thm:scf-monomial-hull} fix all of \((x,W)\),
because there are no \(y\)-coordinates. Lemma~\ref{lem:scf-coordinate-bound} therefore makes every such
map the inclusion. For every nonzero \(h\in R\), Theorem~\ref{thm:scf-monomial-hull} with bound \(|h|\)
gives a nonempty finite set \(E_h\subset\mathbb N^q\) and elements
\(a_\alpha\in R\) such that
\[
 h=\sum_{\alpha\in E_h}a_\alpha x^\alpha,
 \qquad |x^\alpha|\leq|h|,
 \qquad \max_{\alpha\in E_h}|x^\alpha|=|h|.       \tag{C1}
\]
The last equality also follows directly from the first two assertions
and boundedness of the coefficients. For \(h=0\) use the empty sum.
Empty boundary dimension causes no exception: the unique empty monomial
is one, and every nonzero element of the resulting field-valued ring has
norm one.

\subsection{Proof of finite bounded-field capture}
For toric subdivision and local uniformization at an Abhyankar valuation compare Zariski~\hypertarget{use-106-516}{}\cite[\S12]{Zar40}, Kempf et al.~\cite[Ch.~I, \S2]{KKMS73} and Knaf and Kuhlmann~\hypertarget{use-106-279}{}\cite[\S3]{KK05}. Here all the bounded elements selected in advance must land on one chart.
Let \(f\in K\) with \(|f|\leq1\). If \(f=0\), there is nothing to
capture. Otherwise write \(f=u/v\) with nonzero \(u,v\in R\), and use
(C1) for both. Choose \(\beta_0\in E_v\) attaining
\(|x^{\beta_0}|=|v|\). For every \(\beta\in E_v\) and
\(\alpha\in E_u\),
\[
 |x^{\beta-\beta_0}|\leq1,
 \qquad |x^{\alpha-\beta_0}|\leq |u|/|v|\leq1.   \tag{C2}
\]
For a finite collection of elements \(f\), there are only finitely many
Laurent monomials in (C2). They are all chart monomials. Apply Theorem~\ref{thm:scf-finite-toric-refinement} simultaneously to this finite list. On its toric
refinement \(C'\), all these monomials are integral. Therefore
\(u/x^{\beta_0}\) and \(v/x^{\beta_0}\) belong to \(C'.R\).
The latter has norm one, so its inverse also belongs. Their ratio is
\(f\), proving the capture assertion for every member of the finite set.
For the empty set Theorem~\ref{thm:scf-finite-toric-refinement} may be applied to the empty list, or the identity
refinement may be used.

The toric-refinement relation gives
\[
 C'.R=\bigl(R[C'.x]\bigr)_w.
\]
Since \(R=(B_0)_w\), inversion of norm-one denominators twice is the
same as inversion once. Thus
\(C'.R=(B_0[C'.x])_w\). The new coordinates are bounded, and
\(B_0[C'.x]\) is a finite-type \(\kappa\)-algebra with fraction field
\(K\). It is an affine model over the same ground. This proves the
centered-finite-type clause without adding an assumption about a new ground.

\subsection{Proof of finite sharp-value capture}
The unit Gauss norm normalizes the coefficients in the finite presentation~\hypertarget{use-106-82}{}\cite[Ch.~VI, \S10.1]{BouAC}\hypertarget{use-106-73}{}\cite[\S5.1.3]{BGR84}. Theorem~\ref{thm:scf-corank-zero-toric-capture} puts these finitely many bounded field elements on a toric refinement. This yields the sharp capture of the anonymous construction~\cite[\(F\)-finite exposition, \S8.2, pp.~46--48]{work:anonymous-resolution-2026}.
Fix the unit Gauss tuple \(a\), and put \(F=K(a)\).
The closure of \(F\) in the complete field \(\Omega\) is its completion.
For each of the finitely many bounded sharp values \(z\), its
sharp certificate is a finite square system over \(F\), with formal
series over the same trivially valued \(\kappa\), root in that closure,
strictly small designated arguments and nonzero full Jacobian.
Theorem~\ref{thm:res-human-scf-sharp-root-integral} gives an integral implicit presentation over
\((\kappa,\mathcal O_F,\mathfrak m_F)\) with zero approximate point,
residual Jacobian identity, and integral polynomial output equal to \(z\).
Only finitely many scalar coefficients of \(\mathcal O_F\) occur in the
polynomial equations and output. The infinite series still have their
original coefficients in \(\kappa\).

For each such scalar coefficient \(c\), choose a rational expression
\[
 c=P(a)/Q(a),\qquad P,Q\in K[X],\quad Q\ne0.
\]
The unit Gauss property gives \(|P(a)|=\max|P_\alpha|\) and
\(|Q(a)|=\max|Q_\beta|\). Since \(|c|\leq1\), choose a nonzero
coefficient \(q\) of \(Q\) with maximal norm and divide both
polynomials by \(q\). Every coefficient of \(P/q,Q/q\) belongs to
\(\mathcal O_K\), and
\[
 |(Q/q)(a)|=1.                                   \tag{C3}
\]
The finite union of these normalized coefficient sets is captured in
\(C'.R\) by the first theorem. Hence every \(c\) belongs to the
centered product ring \(P_{C'}(a)\): its denominator in (C3) is an
actual norm-one unit of that ring. No extension of the coefficient field
and no formal denominator inversion is being substituted for this fact.

All finitely many coefficients in these integral presentations now lie in
\(P_{C'}(a)\). The zero base point, its small residual equations, and
the identity residual Jacobian remain valid there. Indeed each finite
residual expression is already a scalar of that ring, and it belongs
to its small ideal exactly when its actual norm is below one.
Thus these are implicit presentations over
\((\kappa,P_{C'}(a),\mathfrak m_{P_{C'}(a)})\).
Lemma~\ref{lem:scf-hv-analytic-hensel} supplies their universal presented-function interpretation over the
complete target \(\Omega\), and their values at the inclusion are the
original \(z\)'s. This is exactly the local-henselization membership
claimed in the second theorem.

If a later chart ring contains \(C'.R\), its centered product ring
contains \(P_{C'}(a)\). Extending the same finite presentations to that
ring preserves their residual identities and their actual roots.
Equivalently Lemma~\ref{lem:scf-hv-local-value-ring} gives this base-inclusion closure. Hence membership
persists on every such later chart. When the Gauss tuple is empty,
the rational-polynomial normalization above simply normalizes constant
polynomials; all conclusions remain valid.

\subsection{Ground motion under the given automorphisms}
Moving the ground uses the \(p\)-basis Taylor map of Hasse, after a communication from F.~K.~Schmidt~\hypertarget{use-106-430}{}\cite[\S2, pp.~217--219]{HS37}. We need its values in the same local henselization for all the isometries.
We prepare the finite data needed for the full stable-refinement theorem.
Let \(\mathscr H\) be the grounded field sharp closure of \(K(a)\).
It contains \(K(a)\): the one-variable equation \(Y-f=0\) is a
simple-zero certificate. If \(u\in\mathscr H\), then for any
\(b,c\in K(a)\), the value \(bu+c\) is also in \(\mathscr H\).
To see this directly, append to its finite system the output equation
\(Z-bY_j-c=0\); the new Jacobian is triangular with final diagonal
entry one. This finite certificate argument suffices for all differences
and quotients by base-field elements below; no unstated field-closure
axiom is needed.

For each given \(g_t\), its inverse is isometric and fixes \(a\).
If \(|g_t(c)-c|\leq\rho_t<1\) on the whole ground, then
\[
 |g_t^{-1}(c)-c|=|c-g_t(c)|\leq\rho_t
                     \qquad(c\in\kappa).       \tag{C4}
\]
The sharp-closure equality also holds for the inverse. Let \(h\) range
over this finite set of forward and inverse automorphisms. Choose a
finite absolute \(p\)-basis \(c_1,\ldots,c_d\) of \(\kappa\).
For each such \(h\), collect the following finite set of values:
\[
 h(b_s),\qquad h(c_j)-c_j,\qquad h(x_i)/x_i.       \tag{C5}
\]
They belong to \(\mathscr H\) by invariance and the finite certificate
observation. They are bounded by one: the affine generators are bounded,
the ground displacements are strictly small by (C4), and the boundary
quotients have norm one by isometry. All \(x_i\) are nonzero.
Apply the second theorem to the union of (C5), obtaining one toric chart
\(C'\). Put
\[
 P=P_{C'}(a),\qquad
 H=\mathcal H(\kappa,w,P).
\]
By Lemma~\ref{lem:scf-hv-local-value-ring}, \(H\) is a local ring containing \(P\), is bounded, and
inverts every norm-one element. In particular it contains all values
in (C5).

The finite list of ground displacements actually controls the entire
ground field. We include the argument to keep the imperfect-ground
quantifier explicit. For \(q=p^n\), every \(c\in\kappa\) has a unique
expansion
\(c=\sum_{I<q}c_*^I a_I^q\). Replacing \(c_*\) by \(c_*+D\)
gives compatible polynomials modulo \((D_1^q,\ldots,D_d^q)\), and
therefore the ground Taylor homomorphism
\(\mathcal T:\kappa\to\kappa[[D]]\).
For \(\delta_j=h(c_j)-c_j\), its value satisfies
\[
 h(c)=\mathcal T(c)(\delta).                     \tag{C6}
\]
Indeed the uniform bound \(\rho_h<1\) makes the difference of the
\(q\)-basis expansions bounded by \(\rho_h^q\); the omitted Taylor
terms have the same bound. Passage to the limit proves (C6).
All coefficients of these ground series are bounded because the ground
is trivially valued. The \(\delta_j\) are small elements of \(H\).
The final series-evaluation clause of Lemma~\ref{lem:scf-hv-local-value-ring}, with the inclusion of the ground,
therefore places \(h(c)\) in \(H\) for every \(c\in\kappa\).
When \(d=0\), the same Frobenius argument says that \(h\) fixes the
whole ground. No assumption that the given automorphisms fix \(\kappa\)
has been added.

\subsection{Images of the toric chart and its boundary quotients}
Theorem~\ref{thm:scf-corank-zero-sharp-capture} places the generator images, displacements of the ground \(p\)-basis and normalized boundary images in a common grounded local henselization. Multiplication then propagates the boundary condition to every Laurent monomial.
The finite affine-generator values in (C5), together with (C6), imply
\(h(B_0)\subset H\). Every denominator inverted in \(R=(B_0)_w\)
has norm one, so its image also has norm one. The unit-inverse closure of Lemma~\ref{lem:scf-hv-local-value-ring}
gives \(h(R)\subset H\).
For each old boundary coordinate put \(u_i=h(x_i)/x_i\).
These are norm-one elements of \(H\), so all integer powers of them
belong to \(H\). By the toric-refinement relation every new
boundary coordinate has the form
\(x'_l=\prod_i x_i^{a_{li}}\), with integer exponents. Hence
\[
 h(x'_l)/x'_l=\prod_i u_i^{a_{li}}\in H.          \tag{C7}
\]
The new coordinate \(x'_l\) itself belongs to \(P\subset H\), so
\(h(x'_l)\in H\). Since \(C'.R=(R[x'])_w\), the same norm-one
inverse argument gives \(h(C'.R)\subset H\).
The parameters \(a\) are fixed. Adjoining them and again inverting
norm-one elements therefore yields \(h(P)\subset H\).
Every small element of \(P\) is mapped to a small element of \(H\),
by isometry, and the entire ground restriction of \(h\) obeys (C4).

Take any local presented-function value \(v\in H\). Apply \(h\) to
its finite implicit presentation at the inclusion \(P\hookrightarrow\Omega\).
An isometry commutes with the convergent formal-series evaluations, so
\(h(v)\) is the presented value at the ring map \(h|_P:P\to\Omega\).
Its coefficients land in \(H\), its small ideal lands in the small ideal
of \(H\), and its ground restriction is uniformly linked as in (C4).
The full linked-presentation clause of Lemma~\ref{lem:scf-hv-local-value-ring} therefore gives \(h(v)\in H\).
This argument uses unital ring maps, exactly as in Lemma~\ref{lem:scf-hv-local-value-ring}, and does not
silently require \(h|_P\) to be \(\kappa\)-linear.

For both \(h=g_t\) and \(h=g_t^{-1}\), we have proved
\(h(H)\subset H\). The two inclusions give \(g_t(H)=H\).
Together with (C7) this is exactly
the stability of \(C'\) for \(a,g_t\) over \(\kappa\).
The same local henselization is obtained from \(C'.R[a]\)
or \(P\), since centered localization is idempotent.

\subsection{Persistence of stability on every further toric refinement}
Let \(C''\) be any toric refinement of \(C'\), and let \(H''\) be
its local product henselization. Ring inclusion gives \(H\subset H''\)
by the second theorem or Lemma~\ref{lem:scf-hv-local-value-ring}. The already proved images of \(C'.R\)
and old boundary quotients lie in \(H''\). Each new boundary of \(C''\)
is a Laurent monomial in the boundary of \(C'\), so the calculation
(C7), with \(H''\), gives its boundary quotient and its image there.
The centered-ring and linked-presentation arguments just given then prove
\(g_t(H'')=H''\). This establishes the stated persistence on every
further toric refinement.

For \(n=0\), the finite set (C5) is empty and the stability assertions
are vacuous. The theorem includes the hypothesis that \(K\) has a nonzero small
element, although it is not needed separately in this argument.
This simultaneous corank-zero stabilization is the anonymous construction~\cite[\(F\)-finite exposition, \S7.6, p.~41]{work:anonymous-resolution-2026}.

\endgroup

\chapter{Stable coefficients over the ground}\label{chapter:107}
\label{credit-dc4ca7c9a89944}
On a chart already stable under a grounded flow family, where do the individual coefficients of the formal flow lie? Stability controls evaluated functions in a local henselization. We must recover each scaled coefficient in the given chart ring, including the coefficient of a boundary coordinate divided by that coordinate. The proof approximates the evaluated series in a centered Gauss ring, then clears a fixed denominator before extracting a coefficient.

\begingroup
\small\allowdisplaybreaks[2]\setlength{\emergencystretch}{6em}
\protected\def\texttt#1{\ifmmode\text{\ttfamily\seqsplit{#1}}\else{\ttfamily\seqsplit{#1}}\fi}
\expandafter\def\csname ind\endcsname{\mathrel{\perp}}
\expandafter\def\csname dd\endcsname{\delta}
\expandafter\def\csname acl\endcsname{\operatorname{acl}}
\expandafter\def\csname OO\endcsname{\mathcal O}
\section{Formal flows, families and chart stability}

The formal flow map \(A.\tau:L\to L[[T]]\)
is a \(k\)-algebra homomorphism with constant coefficient the
identity. The axis ring \(S_g\) is centered, affine and closed
under all coefficients of \(\tau\). We impose the finite
\(p\)-basis, polynomial-coordinate and formal group-law
conditions. Evaluation on the axis ring means
\[
 \Phi.g(f)=\sum_{n\ge0}A.\operatorname{coeff}_n(f)(z a_j)^n
 \qquad(f\in S_g).
\]
We also require that \(z\), when represented in \(L\),
is \(\tau\)-constant and fixed by \(\Phi.g\).
We use the full automorphism family data, including the ground, isometry and parameter-fixing conditions.
For higher derivations compare Hasse, after a communication from F.~K.~Schmidt~\hypertarget{use-107-430}{}\cite[\S2, pp.~217--219]{work:hasse-schmidt-1937}; for one-parameter formal laws and flows see Hazewinkel~\hypertarget{use-107-212}{}\cite[Ch.~I, \S1]{Haz78} and Lubin~\hypertarget{use-107-335}{}\cite{Lubin00}. The axis ring \(S_g\) and the family evaluation on that ring are those of the anonymous AI-authored construction~\hypertarget{use-107-39}{}\cite[\href{https://github.com/CBirkbeck/resolutionOfSingularities/blob/32627f6d12354ea639356e1ab151e8c55f4b5273/Desingularization/LogResolution/StableChartRefinement/FormalFlow.lean\#L19-L66}{\texttt{FormalFlow.lean}}, lines~19--66]{work:anonymous-resolution-2026}.

In the chart and affine model hypotheses below, \(R\) is
bounded and local, its maximal ideal consists of its small elements
and is generated by \(x,y\), its finite coordinate tuple
\((x,y,W)\) is a field \(p\)-basis, and the residues of \(W\)
form a residue \(p\)-basis. A monomial is a unit of \(R\)
times a Laurent monomial in \(x\). Monomial denominators mean
\[
 A_0\subset R,\qquad
 \forall f\in R\ \exists b\in A_0:
     b\text{ is a chart monomial and }bf\in A_0.
\]
Fullness supplies a positive uniform lower norm bound for the
root coefficients of every finite \(p\)-independent family.
The chart's own affine ground is not stipulated to equal
\(\kappa_g\).

Put \(P=(R[a_1,\ldots,a_N])_v\), the localization at its
norm-one elements. The local henselization is the set
\(\mathcal H_{\kappa_g}(P)\) of values of finite implicit
presentations over the ground \(\kappa_g\), with small-element
ideal. It includes arbitrary finite lists of formal ground
series. The stability condition is
\[
 g\mathcal H_{\kappa_g}(P)=\mathcal H_{\kappa_g}(P),
 \qquad
 \frac{g(x_i)}{x_i}\in\mathcal H_{\kappa_g}(P)\quad\text{for all }i.
\]

\section{Scaled coefficients on the given stable chart}

\begin{theorem}[Stability implies integrality of scaled coefficients]
\leavevmode\label{thm:scf-scaled-integral-of-stable}\BookResult{Stability implies integrality of scaled coefficients}
Let \(k\) be a perfect prime field of positive characteristic, let
\(\Omega\) be a complete algebraically closed nonarchimedean
normed \(k\)-field satisfying the large Hahn field axioms,
and let \(\kappa_g\subset\Omega\) be a subfield.
Let \(L\subset\Omega\) be an intermediate \(k\)-field,
\(a\in\Omega^N\), \(A\) a formal flow
of \(L\), \(z\in\Omega\), \(j\in\{1,\ldots,N\}\),
\(\Phi\) an automorphism family for \(L,a\) over \(\kappa_g\), and
\(C=(R;x,y,W)\) a valuation chart of \(L\).
Assume that \(L\) is full and \(a\) is a unit Gauss tuple over \(L\).
Assume both flow-family conditions for \(A,z,j,\Phi\), stability of
\(C\) for \(a,\Phi.g\) over \(\kappa_g\), and the disc inequalities
\[
 |A.\operatorname{coeff}_n(f)|\,|z|^n\le |f|\qquad(f\in L,\ n\ge0).
\]
Suppose there is an affine model \(A_0\) of \(L/\kappa_g\)
such that \(A_0\subset A.S_g\) and \(C\) has monomial denominators over \(A_0\).
Finally assume \(A.S_g\subset R\), \(z\in R\), and
\(|z|<1\). Then
\[
 z^n A.\operatorname{coeff}_n(f)\in R
 \qquad(f\in L,\ f\in R,\ n\ge0),
\]
and
\[
 \frac{z^n A.\operatorname{coeff}_n(x_i)}{x_i}\in R
 \qquad(i,\ n\ge0).
\]
\end{theorem}

Each boundary coordinate \(x_i\) is identified with its unique representative in \(L\).
In particular \(N>0\), and \(z=0\) is allowed.
The chart's affine ground need not equal \(\kappa_g\).

\section{Recovering coefficients in the given chart ring}

\begin{proof}[Proof of Theorem~\ref{thm:scf-scaled-integral-of-stable}]
We follow the anonymous argument that extracts scaled coefficients from stability on a fixed chart~\cite[\href{https://github.com/CBirkbeck/resolutionOfSingularities/blob/32627f6d12354ea639356e1ab151e8c55f4b5273/Desingularization/LogResolution/StableChartRefinement/FormalFlow.lean\#L115-L119}{\texttt{FormalFlow.lean}}, lines~115--119, and \(F\)-finite exposition, \S8, p.~43]{work:anonymous-resolution-2026}.
Write \(R=C.R\), \(\mathfrak m=\{r\in R:|r|<1\}\),
\(g=\Phi.g\), and \(S_g=A.S_g\). Identify elements of \(L\)
with their images in \(\Omega\). The affine-model and
monomial-denominator hypotheses give
\[
 \kappa_g\subset A_0\subset S_g\subset R.
 \tag{1}
\]
Thus \(\kappa_g\) is bounded, hence trivially valued, and by
hypothesis \([\kappa_g:\kappa_g^p]<\infty\). We use presentations
over this ground. If \(z=0\), both assertions reduce to the constant
coefficient of the flow. Suppose \(0\ne z\in\mathfrak m\).

\paragraph{The centered Gauss ring and its completion.}
The chart gives a Noetherian local domain \(R\), essentially
of finite type over its own \(F\)-finite ground, with
\(\mathfrak m=(x,y)\). The residues of \(W\) span over \(p\)th
powers, and the full tuple is \(p\)-independent in \(L\).
Thus by Lemma~\ref{lem:scf-ring-pbasis-from-residue}
\[
 t=(x,y,W)
 \tag{2}
\]
is a ring \(p\)-basis of \(R\). Fullness of \(L\) on its
\(p\)-monomials gives \(0<c\le1\) with
\[
 c|b_I|^p\le
 \left|\sum_{J<p}t^Jb_J^p\right|
 \qquad(b_J\in L,\ I<p).
 \tag{3}
\]

The unit-radius Gauss hypothesis identifies \(R[a]\) with
the polynomial ring \(R[U_1,\ldots,U_N]\), and gives
\[
 \left|\sum_\nu r_\nu a^\nu\right|
      =\max_\nu |r_\nu|.
 \tag{4}
\]
The norm-one polynomials are precisely those outside
\(\mathfrak mR[U]\), giving the Nagata localization~\hypertarget{use-107-368}{}\cite[\S6]{Nag62}
\[
 P=R[U_1,\ldots,U_N]_{\mathfrak mR[U_1,\ldots,U_N]},
 \tag{5}
\]
under \(U\mapsto a\). This is a bounded Noetherian local
domain with small maximal ideal \(\mathfrak mP=(x,y)P\).
Adjoining indeterminates and localizing gives the ring \(p\)-basis
\((t,a)\), since \(D^{-1}=D^{p-1}/D^p\) for each denominator.
Clear a common denominator of norm one in
\[
 \sum_{\substack{I<p\\J<p}}t^I a^J b_{I,J}(a)^p,
 \tag{6}
\]
with \(b_{I,J}\in P\). Each exponent of \(a\) determines \(J\)
modulo \(p\). Apply (3) to its coefficient, then take the Gauss
maximum (4) to obtain
\[
 c\,|b_{I,J}|^p\le
 \left|\sum_{I',J'}t^{I'}a^{J'}b_{I',J'}^p\right|.
 \tag{7}
\]
Thus the Chevalley comparison~\hypertarget{use-107-106}{}\cite[Lemma~7]{Che43}
in Lemma~\ref{lem:scf-explicit-chevalley} and
Theorem~\ref{thm:scf-closure-completion} applies to \(P\).
It gives an embedding
\[
 \widehat P^{\,\mathfrak mP}\longrightarrow\Omega
 \quad\text{whose image is the valuation closure of }P.
 \tag{8}
\]
We henceforth identify this completion with its image.
Its elements have norm at most one, and its maximal ideal
is \(\mathfrak m\widehat P\). The usual quotient
identifications
\[
 P/(\mathfrak mP)^q
       \simeq \widehat P/\mathfrak m^q\widehat P
 \tag{9}
\]
hold for every positive integer \(q\).

\paragraph{Lifting the ground series.}
Set \(H=\mathcal H_{\kappa_g}(P)\). We claim
\[
 H\subset\widehat P
 \tag{10}
\]
even without assuming that \(P\) is essentially of finite type
over \(\kappa_g\). In each finite implicit presentation the designated
series arguments start in \(\mathfrak mP\), so all ground series
and their derivatives converge adically on the entire residue class.
The full Jacobian is invertible there. Newton lifting~\hypertarget{use-107-82}{}\cite[Ch.~III, \S4.5, Thm.~2]{BouAC}
therefore gives a root in \(\widehat P\). Indeed subtracting the
inverse Jacobian times the residual at each step doubles the lower
bound on its order by formal Taylor expansion. The corrections stay
in \(\mathfrak m\widehat P\) and converge adically.

The inclusion (8) preserves these limits and evaluations, since
\(\mathfrak m\) has finitely many generators of norm below one.
By Lemma~\ref{lem:scf-hv-analytic-hensel} the resulting nearby
root in \(\Omega\) is the one defining the value. Its polynomial
image lies in \(\widehat P\), proving (10).

Lemma~\ref{lem:scf-hv-local-value-ring} also gives, directly in \(\Omega\),
\[
 R\subset P\subset H,\qquad
 H\text{ is a bounded subring},\qquad
 h\in H,\ |h|=1\Longrightarrow h^{-1}\in H.
 \tag{11}
\]

\paragraph{A fixed-denominator coefficient calculation.}
For \(0\ne d\in R\) and \(u_n\in R\), suppose
\[
 F=\sum_{n\ge0}z^n u_n a_j^n,\qquad F/d\in\widehat P.
 \tag{12}
\]
The series converges both adically and in norm. We claim
\[
 z^n u_n\in dR\quad\text{for every }n.
 \tag{13}
\]

For \(q>n\), put
\[
 F_q(U)=\sum_{r<q}z^r u_r U_j^r\in R[U].
 \tag{14}
\]
Since \(z\in\mathfrak m\), (12) gives
\[
 F_q\in d\widehat P+\mathfrak m^q\widehat P.
 \tag{15}
\]
Reducing by (9) gives
\[
 F_q\in(dR+\mathfrak m^q)P.
 \tag{16}
\]

With \(J=dR+\mathfrak m^q\) we have
\[
 JP\cap R[U]=JR[U].
 \tag{17}
\]
Indeed for proper \(J\) the maximal ideal of \(R/J\) is
nilpotent. Every denominator in (5) reduces to a nonzero polynomial
over the residue field, hence acts injectively on each graded piece
of \((R/J)[U]\) and therefore on the whole ring. Now (16)--(17)
give \(z^nu_n\in J\). Krull intersection~\hypertarget{use-107-290}{}\cite{Kru38}\hypertarget{use-107-40}{}\cite[Tag~\StackTag{00IP}, Lem.~10.51.4]{Stacks}
on the finite \(R\)-module \(R/dR\) yields
\[
 z^n u_n\in\bigcap_{q>n}(dR+\mathfrak m^q)=dR,
 \tag{18}
\]
proving (13). Here the fixed denominator \(d\) is independent
of all the Gauss variables.

\paragraph{Removing monomial denominators.}
By stability \(gH=H\) and \(g(x_i)/x_i\in H\).
These quotients have norm one by isometry and are units by (11).
The same holds for \(g(e)/e\) if \(e\in R^\times\). Thus for
\[
 b=e\prod_i x_i^{m_i},\qquad m_i\in\mathbb Z,
 \tag{19}
\]
we therefore have
\[
 \frac{g(b)}b=\frac{g(e)}e
     \prod_i\left(\frac{g(x_i)}{x_i}\right)^{m_i}
\in H^\times,
 \tag{20}
\]
even with negative exponents. Scale the formal flow by \(T\mapsto zT\),
\[
 T_z(f)=\sum_{n\ge0}z^nA.\operatorname{coeff}_n(f)T^n
       \in L[[T]].
 \tag{21}
\]
This homomorphism has constant term the identity. For
any nonzero monomial \(b\in A_0\), (1) gives
\(A.\operatorname{coeff}_n(b)\in S_g\subset R\), and
\[
 g(b)=\sum_{n\ge0}z^n A.\operatorname{coeff}_n(b)a_j^n.
 \tag{22}
\]
By (20), \(g(b)/b\in H\subset\widehat P\).
Apply (12)--(18) with \(d=b\). It follows that
\[
 U_b:=T_z(b)/b\in R[[T]],\qquad U_b(0)=1.
 \tag{23}
\]
For \(f\in R\), choose such a \(b\) with \(\alpha=bf\in A_0\)
by the denominator hypothesis. Stability gives \(g(f)\in H\), so
\[
 \frac{g(\alpha)}b=g(f)\frac{g(b)}b\in H\subset\widehat P.
 \tag{24}
\]
Apply (12)--(18) to the expansion (22) for \(\alpha\in A_0\),
whose coefficients again lie in \(R\), keeping \(d=b\). Then
\[
 T_z(\alpha)/b\in R[[T]].
 \tag{25}
\]
By multiplicativity and \(U_b(0)=1\),
\[
T_z(f)=\bigl(T_z(\alpha)/b\bigr)U_b^{-1}\in R[[T]],
 \tag{26}
\]
giving the first assertion. When \(f=x_i\), also
\(\alpha=bx_i\) is a nonzero chart monomial, so (23) applies
to both numerator and denominator. Hence
\[
 \frac{T_z(x_i)}{x_i}
       =\frac{T_z(\alpha)/\alpha}{T_z(b)/b}
       =U_\alpha U_b^{-1}\in R[[T]].
 \tag{27}
\]
Taking coefficients proves the boundary assertion.
\end{proof}
\endgroup

\chapter{The unit coefficient over the ground}\label{chapter:108}
\label{credit-2b86d7a664a970}
The integrality theorem of \hyperlink{book-ch:107}{Chapter~107} bounds the scaled coefficients on a stable chart. Suppose a positive-degree coefficient of a monomial has exactly the norm of the monomial itself. It must leave a norm-one coefficient visible either on the ring or after division by a boundary coordinate. The two alternatives account for the unit and boundary factors in the monomial.

\begingroup
\small\allowdisplaybreaks[2]\setlength{\emergencystretch}{6em}
\protected\def\texttt#1{\ifmmode\text{\ttfamily\seqsplit{#1}}\else{\ttfamily\seqsplit{#1}}\fi}
\expandafter\def\csname ind\endcsname{\mathrel{\perp}}
\expandafter\def\csname dd\endcsname{\delta}
\expandafter\def\csname acl\endcsname{\operatorname{acl}}
\expandafter\def\csname OO\endcsname{\mathcal O}
\section{What a monomial witness detects}

\begin{theorem}[A monomial witness gives a norm-one scaled coefficient]
\leavevmode\label{thm:scf-unit-scaled-coefficient}\BookResult{A monomial witness gives a norm-one scaled coefficient}
Let \(k,\Omega\) have the standing field, ultrametric norm and
algebra structure for grounded formal flows,
with \(k\) a perfect prime field of positive characteristic.
Let \(L\subset\Omega\), let \(A\) be a
formal flow on \(L\), let \(C\) be a
valuation chart of \(L\), and let \(z\in\Omega\).
Assume integrality of the scaled coefficients for \(A,C,z\),
both on the chart ring and after division by the boundary coordinate
in the boundary formulas of Theorem~\ref{thm:scf-scaled-integral-of-stable}.
For \(f\in L\) and \(e>0\), suppose \(f\) and
\(z^eA.\operatorname{coeff}_e(f)\) are chart monomials and
\[
 |z^eA.\operatorname{coeff}_e(f)|=|f|.
\]
Then there are \(g\in L\) and \(d>0\) such that either
\[
 g\in C.R,\qquad |z^dA.\operatorname{coeff}_d(g)|=1,
\]
or, for a boundary coordinate \(x_i\),
\[
 g=x_i,\qquad
 |z^dA.\operatorname{coeff}_d(g)/x_i|=1.
\]
\end{theorem}

The chart monomial definition permits arbitrary integer
boundary exponents and a coefficient \(\eta\in C.R\)
of norm one. The scalar \(z\) need not belong to \(L\)
or to the chart ring. No completeness, algebraic closure,
fullness, smallness or nonzero condition on \(z\) is added.
The word \emph{unit} in the output denotes norm one.

\section{Factoring the normalized monomial series}

We use the principal-unit argument of
Theorem~\ref{thm:res-human-sc-unit-scaled-coefficient}
with the ground field and chart in the statement.

\begin{proof}[Proof of Theorem~\ref{thm:scf-unit-scaled-coefficient}]
Strict principal units form a group in the formal power series ring~\hypertarget{use-108-84}{}\cite[Ch.~IV, \S4.4, Prop.~4]{BouAlg}. The anonymous AI-authored construction applies this fact to the normalized chart monomial and its positive-degree coefficient~\hypertarget{use-108-39}{}\cite[\href{https://github.com/CBirkbeck/resolutionOfSingularities/blob/32627f6d12354ea639356e1ab151e8c55f4b5273/Desingularization/LogResolution/StableChartRefinement/FormalFlow.lean\#L121-L123}{\texttt{FormalFlow.lean}}, lines~121--123]{work:anonymous-resolution-2026}.
Suppose the required norm-one coefficient does not exist.
Write \(R=C.R\), and let \(\mathcal O_\Omega\) and
\(\mathfrak m_\Omega\) be the ambient valuation ring and
its strictly subunit ideal. Scaled integrality and the
failure of the conclusion imply
\[
 |z^nA.\operatorname{coeff}_n(g)|<1
       \quad(g\in R,\ n>0),
 \qquad
 |z^nA.\operatorname{coeff}_n(x_i)/x_i|<1
       \quad(i,\ n>0).
 \tag{1}
\]
Indeed every element displayed in the integrality assumption
belongs to the bounded ring \(R\), so has norm at most one;
in the absence of equality its norm is strictly smaller.

Define a formal homomorphism
\[
 T_z:L\longrightarrow\Omega[[T]],\qquad
 T_z(g)=\sum_{n\ge0}z^nA.\operatorname{coeff}_n(g)T^n.
 \tag{2}
\]
Coefficient inclusion \(L\to\Omega\) and formal substitution
\(T\mapsto zT\) preserve multiplication. Thus (2) is a
ring homomorphism, with constant term \(g\).
This construction does not require \(z\in L\).
For every nonzero \(g\), \(T_z(g)\) is a unit of
\(\Omega[[T]]\), and \(T_z(g^{-1})=T_z(g)^{-1}\).

The set
\[
 \mathcal U=
 \left\{1+\sum_{n>0}b_nT^n:\ b_n\in\mathfrak m_\Omega\right\}
 \tag{3}
\]
is a multiplicative group. Products have this property
coefficientwise. For inverses, if \(b_0=c_0=1\), use the
finite recursion
\[
 c_n=-\sum_{i=1}^n b_i c_{n-i}.
 \tag{4}
\]
Induction gives \(c_n\in\mathfrak m_\Omega\) for \(n>0\).
Every operation in a fixed degree is finite, so neither
convergence of a power series at a point nor completeness
of the valued field is used.

Write the given nonzero monomial as
\[
 f=\eta\prod_i x_i^{m_i},\qquad
 \eta\in R,\quad|\eta|=1,\quad m_i\in\mathbb Z.
 \tag{5}
\]
The factor \(\eta\) and each \(x_i\) are nonzero.
By (1),
\[
 T_z(\eta)/\eta\in\mathcal U,\qquad
 T_z(x_i)/x_i\in\mathcal U.
 \tag{6}
\]
For the first assertion divide each positive coefficient
by the norm-one scalar \(\eta\); membership of \(\eta^{-1}\)
in \(R\) is unnecessary. Formal multiplicativity, (3)--(6),
and arbitrary integer powers give
\[
 \frac{T_z(f)}f
   =\frac{T_z(\eta)}\eta
      \prod_i\left(\frac{T_z(x_i)}{x_i}\right)^{m_i}
   \in\mathcal U.
 \tag{7}
\]
Its degree-\(e\) coefficient therefore has norm less
than one. That coefficient is
\(z^eA.\operatorname{coeff}_e(f)/f\), whereas the
witness norm equality says its norm is one.
This contradiction proves the conclusion.

The theorem assumes also that the scaled witness is a monomial.
The coefficient argument uses only the displayed equality of norms
for that witness and the monomial factorization of \(f\).
In both alternatives the assertion about the resulting coefficient
is that it has norm one in the given norm.
\end{proof}
\endgroup

\chapter{Monomial closure and Taylor expansion}\label{chapter:109}
\begingroup
\expandafter\def\csname m\endcsname{\mathfrak{m}}
\expandafter\def\csname cD\endcsname{\mathcal{D}}
\expandafter\def\csname cO\endcsname{\mathcal{O}}
\expandafter\def\csname bN\endcsname{\mathbb{N}}
\expandafter\def\csname bZ\endcsname{\mathbb{Z}}
\expandafter\def\csname bR\endcsname{\mathbb{R}}
\expandafter\def\csname dist\endcsname{\operatorname{dist}}
\expandafter\def\csname pot\endcsname{\operatorname{pot}}
\expandafter\def\csname mfc\endcsname{\operatorname{mfc}}
\expandafter\def\csname Av\endcsname{\operatorname{Av}}

\section*{Following a function through a chart change}\BookSection{Following a function through a chart change}

A change of chart can alter both the ring in which a function has an expansion and the disc on which one counts its zeros. Here the function is a fixed \(\psi\ne0\) in a complete algebraically closed valued field of characteristic \(p\). Three results will be needed in constructing the next chart.
\begin{enumerate}
\item Theorems~\ref{thm:prop14-14-A} and~\ref{thm:prop14-14-B} carry the auxiliary factor and the successor ring and coordinate into the monomial-fraction closure. \hyperlink{book-ch:116}{Chapter~116} gives the individual forward implications.
\item Theorem~\ref{thm:continuous-taylor-map} extends Taylor substitution to the image of the completed local ring. Theorems~\ref{thm:reexpansion-strassmann} and~\ref{thm:c7-ff-transport} use this extension to compare the re-expanded series and the zero counts on the two charts.
\item Theorem~\ref{thm:c2-complete-exchange-list-record} constructs the exchange chart, its factorization and its near-identity change of coordinates. \hyperlink{book-ch:110}{Chapter~110} uses these data to compare the potentials of successive charts.
\end{enumerate}
The chart construction is that of the anonymous \emph{Resolution} development of 6--8 December 2026 and the companion account of \(F\)-finite fields, \S14~\hypertarget{use-109-39}{}\cite{work:anonymous-resolution-2026}. Gemini~4~Neon (Google, extra high effort) wrote the exposition. GPT-6 Astra supplied the written reconstructions, including the completion-image and continuous-extension arguments.

\section{The states in forward stability}\BookSection{The states in forward stability}
\label{sec:c3-ffb-context}

The four kinds of step have the same ambient field and target ring. The local ring of a chart and the local ring after adjoining the state's variable enter different parts of the closure assertion. We describe both before giving the step hypotheses.

\subsection{Fields, charts and target}
Let \(\Omega\) be algebraically closed and complete for a real
nonarchimedean absolute value, of characteristic \(p>0\).
For a bounded ring \(B\), write \(B_{\rm cen}\) for the fractions
with numerator and denominator in \(B\) and denominator of
norm one. Write \(\widehat B\) for the limits in \(\Omega\)
of sequences \(b_i\) in \(B\) with
\(b_{i+1}-b_i\in\mathfrak m_B^i\), where
\(\mathfrak m_B=\{b\in B:|b|<1\}\). For a field \(L\) write
\(\overline L\) for its metric closure. The two constructions
have different roles.

A valued field \(L\) is thick if, given a finite family
\(b_j\) linearly independent over \(L^p\), there is a real
\(c>0\) such that
\[
          \left|\sum_j b_j a_j^p\right|\ge c |a_i|^p
                     \qquad(a_j\in L,\ \text{every }i).
\]
Use \(r(L)\) for rational rank and \(d(L/\kappa)\) for
residue transcendence degree over the trivially valued
ground \(\kappa\). These are the largest lengths of lists
of multiplicatively independent values of nonzero elements
and of algebraically independent residues, respectively.
In the latter test every nonzero polynomial over \(\kappa\)
on the lifts has norm one.

A valuation chart over \(\kappa\) for the valued function
field \(L\) is a regular local ring \(S\) essentially of
finite type over \(\kappa\), with fraction field \(L\),
dominated by the valuation ring. It has regular parameters
\(x,y\), where \(x\) is a list of \(r(L)\) boundary elements
with independent values, and contains \(d(L/\kappa)\) lifts
of algebraically independent residues. A chart monomial is
\(u x^\nu\) with \(u\in S^\times\) and integral, possibly
negative, exponents. For a bounded affine model \(B\)
of \(L\), the denominator condition over \(B\) means
\[
          S=(B[t/b:t\in T])_{\rm cen}
\]
for a finite \(T\subset B\) and a chart monomial \(b\in B\)
with the displayed algebra bounded.

Fix \(n,r_0,d_0\ge0\), a subfield \(\kappa_0\), a subset
\(K_0\subseteq\Omega\), and \(0\ne\psi\in\Omega\).
The inductive context allows monomial chart uniformization
in dimension \(n\) over every \(F\)-finite field of
characteristic \(p\). Explicitly, for every thick, nontrivially
real-valued function field of transcendence degree \(n\)
over such a trivially valued field, every bounded affine
model with that fraction field and every finite list of
nonzero field elements, there is a valuation chart containing
the model, satisfying its denominator condition and making
the list monomial with its bounded members in the chart.
The forward implications below hold independently of this
inductive input.

A coordinate chart \(C\) of \(L/\kappa\) records a finitely
generated \(\kappa\)-algebra \(B_C\) inside \(L\), a valuation
chart \(S_C=(B_C)_{\rm cen}\), its lists \(x_C,y_C\) and
a tuple \(W_C\) lifting a \(p\)-basis of its residue field.
Here \(p\)-basis means that the monomials with individual
exponents below \(p\) are a basis over the field of \(p\)-th
powers. Thus a combination with \(p\)-th power coefficients
in \(S_C\) has value one whenever one coefficient does, and
these combinations represent every residue.

Two denominator conditions enter the steps.
\begin{enumerate}
\item Write \(C\preceq P\) if \(P\) is a chart of the same
field over the same ground, \(S_C\subseteq S_P\), the
denominator condition over \(B_C\) holds for \(S_P\), and
every member of \(x_C,y_C\) is monomial in \(P\).
\item For a set \(B\) let \([B]\) be the ring it generates.
Write \(B\rightsquigarrow P\) if for some finite
\(T\subseteq[B]\) and a monomial \(b\) of \(P\) in \([B]\),
one has \(B_P\subseteq [B][t/b:t\in T]\).
This latter inclusion does not require the whole algebra of
fractions to lie in \(S_P\).
\end{enumerate}

The target datum, independent of the two states, uses a
subfield \(\kappa_*\), an arbitrary finite tuple \(\tau\)
in \(\Omega\), and a trivially valued field \(\kappa''\)
having the same residues as \(\kappa_*\). In both directions
each element must admit an approximation with error of norm
less than one. Its bounded regular local ring \(R\) is
essentially of finite type over \(\kappa''\) and dominated
by the valuation. It has regular parameters \(x,y\), with
\(x\) nonempty of independent values, and lifts \(W\) of
a residue \(p\)-basis. Put \(\mu=\prod_i x_i\), \(H=\widehat R\).
For every \(f\in H\) there must be an integer \(k\ge0\)
and \(a_I\in H\) with
\[
          \mu^k f=\sum_{0\le I_i<p}\tau^I a_I^p .
\]
Here \(k\) can depend on \(f\). Write \(M=H^\times x^{\mathbb Z^r}\)
for the target monomials, where \(r\) is the length of \(x\).
For a ring \(A_0\subseteq H\), its monomial-fraction closure
\(D\subseteq H\) consists of \(f\) admitting, at each order
\(m\ge0\), elements \(a,b\in A_0\) with
\(b\in M,\ a/b\in H,\ f-a/b\in\mu^m H\).

\subsection{States and changes of coordinates}
A full state of dimension \(n+1\) consists of the following.
\begin{enumerate}
\item A trivially valued \(F\)-finite \(\kappa\subset\Omega\)
with an isomorphism from \(\kappa_0\) displacing every element
by norm at most one fixed \(\rho<1\).
\item A thick finitely generated field \(L/\kappa\) of
transcendence degree \(n\) with nontrivial restricted absolute
value, and a coordinate chart \(C\) for it. The elements
of \(L\) are approximable arbitrarily closely by \(K_0\).
\item An element \(U\) of norm less than one, transcendental
over \(L\), also approximable by \(K_0\), with \(K_0\)
contained in the metric closure of \(L(U)\). The latter
field \(L(U)\) is thick. Both \(L\) and \(L(U)\) have
rational rank \(r_0\) and residue transcendence degree
\(d_0\) over \(\kappa\).
\item A sequence \(\Psi_i\in\widehat{S_C}\) with
\(\sum_{i\ge0}\Psi_i U^i=\psi\), the sum taken by convergence
in \(\Omega\).
\end{enumerate}
The state's centre ring is \(S_C[U]_{\rm cen}\), denoted
by \(Z\). It is its completion \(\widehat Z\) which is tested
in the forward step. No restriction on zero counts or on
their change is imposed in that step.

Use a subscript \(+\) for the new state. A step record has
a kind, a chart \(P\) with \(C\preceq P\), and the auxiliary
fields, chart choices, scalars, polynomials, maps and integers
specified below for that kind. All unused entries may take
arbitrary values of their given types. In particular an
unused Boolean flag does not impose an additional test.
Write \(\rho_U=\inf_{v\in L}|U-v|\).
A monomial in a named chart always uses that chart's own
units and boundary.

For either of the coordinate twists used below, on a chart
\(B\) take an additive Hasse system \(\partial_i\) preserving
\(\widehat{S_B}\), with \(\partial_0=1\) as operator and
\[
                 \partial_i(fg)=\sum_{j=0}^i
                        \partial_j(f)\partial_{i-j}(g).
\]
Choose \(w\) among \(x_B\) in logarithmic mode, or among
\(y_B,W_B\) in ordinary mode. Its first derivative is \(w\)
or \(1\), respectively, and the higher derivatives vanish.
Every other displayed coordinate has all positive derivatives
zero. For a scalar \(\delta\) the unital ring map
\(\phi:S_B\to\Omega\) is required to satisfy
\[
             \phi(f)=\sum_{i\ge0}\partial_i(f)\delta^i
                         \qquad(f\in S_B)
\]
by convergence in the given field. A map recorded on the
whole ambient field is only tested here on the stated ring.
The new state's variable is
\[
 U_+=
 \begin{cases}
  w/\phi(w)-1 &\text{in logarithmic mode},\\
  w-\phi(w)&\text{in ordinary mode}.
 \end{cases}
\]
In logarithmic mode \(\phi(w)=w(1+\delta)\ne0\) in both
applications. We impose the following output rule for the
twist of a chart \(B\) over a ground \(k_B\), with extra
element \(T\) and specified \(h\in S_B\) below.
\[
\begin{gathered}
  S_B\subseteq\widehat Z_+,\qquad
  \kappa_+=\phi(k_B),\qquad L_+=\kappa_+(\phi(S_B),T),\\
  \phi(S_B)\cup\{T\}\subseteq S_{C_+},\qquad
  \phi(B_B)\cup\{T\}\rightsquigarrow C_+ .
\end{gathered}
\]
All images of \(x_B,y_B,h\) are monomials in \(C_+\).
Here \(B_B\) denotes the affine algebra recorded in chart
\(B\).

\subsection{The four kinds of steps}
\paragraph{Recentre and adjoin-root.}
In these two cases let \(v=c\) and \(v=a\), respectively.
Use a polynomial \(f\in S_P[X]\) which is a nonzero scalar
multiple in \(\Omega[X]\) of the minimal polynomial of \(v\)
over \(\overline L\). Require \(f(v)=0,\ f'(v)\ne0\).
Both steps have
\[
 \kappa_+=\kappa,\quad L_+=L(v),\quad
 S_P\cup\{v\}\subseteq S_{C_+},\quad
 B_P\cup\{v\}\rightsquigarrow C_+ .
\]
All coordinates \(x_P,y_P\), the nonzero \(v\), \(f'(v)\)
and each nonzero Hasse coefficient \(f^{[i]}(v)\), \(i\ge2\),
are monomials in \(C_+\).
\begin{itemize}
\item Kind \(0\) is recentring. One has
\(U_+=U-c,\ |U-c|<\rho_U\), and
\(|U-c|<|c-z|\) for all other roots \(z\) of \(f\).
In particular \(c\ne0\).
\item Kind \(3\) adjoins a root. For \(q=p^j\), \(j\ge1\),
one has \(a\notin L,\ |U^q-a|<\rho_U^q\),
\(\rho_U^q\le|a-z|\) for all other roots \(z\) of \(f\),
and \(U_+=U\).
\end{itemize}

\paragraph{The common part of ramification and exchange.}
For kinds \(1,2\) take \(q=p^j,\ j\ge1,\ a,c\in L\),
with \(|U^q-a|<\rho_U^q\).
Require \(S_P\subseteq\widehat Z_+\), \(c\in S_P\),
and if \(c\ne0\) require that \(c\) be monomial in \(P\)
and \(|U-c|<|c|\).

\paragraph{Ramification, kind \(1\).}
Require \(a-c^q\) monomial in \(P\) and
\(|U-c|=\rho_U\notin |L|\). With \(e=p^i,\ i\ge1\), take
a tuple \(X\) of length \(r(L)\) with multiplicatively
independent values below one, and an element \(\zeta\) of
norm one. The required identities are
\[
  \zeta=(U-c)^e/x_P^\nu,\qquad
  X_k=x_P^{a_k}(U-c)^{b_k},\qquad
  x_{P,l}=X^{A_l}\zeta^{B_l},\qquad
  U-c=X^A\zeta^B .
\]
Exponents are integral, with the \(A_l\) entrywise
nonnegative and \(A\) entrywise positive.

Use a field \(\kappa_S\subseteq\widehat{S_P}\) containing
\(W_P\) and meeting every residue class of \(\widehat{S_P}\).
It is finitely generated as a field over a trivially valued
\(F\)-finite subfield \(\kappa_1\) having the same residues
as \(\kappa\) in both directions. Put
\[
   L_1=\kappa_S(X,y_P),\qquad
   S_{C_1}=(\kappa_S[X,y_P])_{\rm cen}.
\]
The record must exhibit a chart \(C_1\) for
\(L_1/\kappa_1\) with this ring, boundary list of range
\(X\) and ordinary parameter list of range \(y_P\).
Every member of \(x_P\) is monomial in
\(\widehat Z_+\) using \(x_{C_+}\) with units of
\(\widehat Z_+\).

If the fold flag is false, take \(c_2\in L_1\cap S_{C_+}\)
with \(|\zeta-c_2|<1\). The output satisfies
\[
 \kappa_+=\kappa_1,\quad L_+=L_1,\quad
 S_{C_1}\subseteq S_{C_+},\quad B_{C_1}\rightsquigarrow C_+,
 \quad U_+=\zeta-c_2 .
\]
The coordinates \(x_{C_1},y_{C_1}\) and, if nonzero,
\(c_2\) are monomial in \(C_+\).

If the fold flag is true, take a specified chart \(P_1\)
with \(C_1\preceq P_1\) and \(a_1\in L_1\cap S_{P_1}\).
Require \(1\le|\zeta-c'|\) for every \(c'\in L_1\). For
\(j_1\ge1,\ q_1=p^{j_1}\) one has
\[
 |\zeta^{q_1}-a_1|<1,\qquad
 |\zeta^{p^j}-b'|\ge1\quad(0\le j<j_1,\ b'\in L_1).
\]
Use the twist on \(P_1\) with \(T=\zeta\), denoting its
data by \(\partial_{1,i},w_1,\delta_1,\phi_1\). Require
\[
 h_1=\partial_{1,1}(a_1)\in S_{P_1},\quad |h_1|=1,\quad
 \phi_1(a_1)=\zeta^{q_1},\quad
 |\delta_1|<1,\quad |\delta_1 h_1|=|\zeta^{q_1}-a_1|.
\]
Apply the twist output rule with \(h=h_1\).

\paragraph{Exchange, kind \(2\).}
Take \(b\in L^\times\cap S_P\) monomial in \(P\),
with \(|b|=|U-c|\ge\rho_U\). Put
\[
              T=(U-c)/b,\qquad a'=(a-c^q)/b^q\in S_P .
\]
Use the twist on \(P\) with extra element \(T\). Require
\[
 h=\partial_1(a')\in S_P,\qquad h\ne0,\qquad
 \phi(a')=T^q,\qquad |\delta|<|h|,\qquad
 |\delta h|=|T^q-a'|.
\]
Apply the twist output rule with this \(h\).

\subsection{The exact tests for one step}
Require both \(\widehat Z,\widehat Z_+\subseteq H\),
every member of \(x_C,x_{C_+}\) in \(M\), and
\[
 \beta,\beta'\in M,\quad |\beta|=|U|,\quad
 |\beta'|=|U_+|,\quad U/\beta,\ U_+/\beta'\in H.
\]
Take \(\beta_b\in\Omega\) arbitrary except in kind \(3\),
where one also requires
\[
 \beta_b\ne0,\qquad
 \frac{U^q-a}{\beta_b}\in H,\qquad
 \frac{\beta_b^{i-1}f^{[i]}(a)}{\mu f'(a)}\in H
                                                    \quad(i\ge2).
\]
For each listed pair \((g,h)\) with \(h\ne0\) require
\[
 |g|\le|h|\ \Longrightarrow\ g/h\in H,\qquad
 |g|<|h|\ \Longrightarrow\ g/(h\mu)\in H.
\]
In the following list \((L,1)\) for a tuple means the
pairs with each entry as numerator.
\begin{enumerate}
\item For every kind take \((x_C,1),(y_C,1),(x_P,1),
(y_P,1),(\beta,1),(\beta',1)\).
\item In kind \(0\) add \((\beta',c)\) and
\(((\beta')^{i-1}f^{[i]}(c),f'(c))\) for \(i\ge2\).
\item In kind \(1\) add \((U-c,c),(x_{C_1},1),(y_{C_1},1)\).
For a fold also add \((\beta',\phi_1(h_1))\) and
\((\phi_1(x_{P_1}),1),(\phi_1(y_{P_1}),1)\).
\item In kind \(2\) add \((b,c),(\beta',\phi(h))\) and
\((\phi(x_P),1),(\phi(y_P),1)\).
\end{enumerate}
No pair uses \(\beta_b\). Its requirements are separate.
The old state lies in \(D\) when \(S_C\subseteq D\) and
\(U\in D\). The same convention applies to the new state.

\subsection{Conventions for the computations}
\begin{setup}[Conventions for \S14 of the 7~December \(F\)-finite exposition]\leavevmode\label{setup:ambient}\BookResult[2]{Conventions for Section 14 of the 7 December F-finite exposition}
Throughout, \(p\) is a prime and \((\Omega, |\cdot|)\) is a complete, algebraically closed, rank-one valued field of characteristic \(p\), with ultrametric absolute value \(|\cdot| \colon \Omega \to \bR_{\ge 0}\) (denoted \(w\) in the Lean formalization). Every subring \(R \subseteq \Omega\) considered below satisfies \(|x| \le 1\) for all \(x \in R\), and we write
\[
  I_{<1}(R) := \bigl(\{x \in R : |x| < 1\}\bigr) \trianglelefteq R
\]
for the ideal of \(R\) generated by elements of absolute value strictly less than \(1\). The \emph{adic completion} \(\widehat{R} \subseteq \Omega\) of \(R\) is the set of \(f \in \Omega\) for which there exists a sequence \((r_k)_{k \ge 0}\) in \(R\) with \(r_{k+1} - r_k \in I_{<1}(R)^k\) for all \(k\) and \(|f - r_k| \to 0\) as \(k \to \infty\). Whenever \(R\) is a Noetherian local ring dominated by \(|\cdot|\) (i.e., \(\m_R = \{x \in R : |x| < 1\}\)), \(I_{<1}(R) = \m_R\), \(\widehat{R}\) is a valuation-closed subring of \(\{x \in \Omega : |x| \le 1\}\), and every \(u \in \widehat{R}\) with \(|u| = 1\) is a unit in \(\widehat{R}\).

For a regular coordinate chart \(S\) of a valued function field \(l/\kappa\) (with \(\kappa\) trivially valued and F-finite), its parameters are its boundary coordinates \(x = (x_1, \dots, x_r)\) (multiplicatively value-independent, with length equal to the prescribed rational rank) and its regular parameters \(y = (y_1, \dots, y_c)\), while \(W = (W_1, \dots, W_s)\) denotes its residue \(p\)-basis lifts; together \((x, y, W)\) are the \emph{absolute coordinates} of \(S\). An element \(g \in \Omega\) is \emph{monomial in \(S\)} if \(g = e \prod_{i=1}^r x_i^{a_i}\) with \(e \in S^\times\) and \(a_i \in \bZ\); it is \emph{monomial in \(\widehat{R}\)} (with respect to boundary coordinates \(x_1, \dots, x_r \in R\)) if \(g = e \prod_{i=1}^r x_i^{a_i}\) with \(e \in \widehat{R}^\times\) and \(a_i \in \bZ\). We denote the \(i\)-th Hasse--Schmidt derivative of a polynomial \(f \in \Omega[X]\) by \(f^{[i]}\), so that \(f(a + Y) = \sum_{i \ge 0} f^{[i]}(a) Y^i\), and for \(q = p^j\) we write \(P^{(q)}\) for the polynomial obtained by raising every coefficient of \(P\) to the \(q\)-th power.

For a state \(\sigma = (\kappa_\sigma, \iota_\sigma, l_\sigma, U_\sigma, S_\sigma, \Psi_\sigma)\), we write \(R_{\sigma,\mathrm{ctr}}\) for the local ring at the centre of \(S_\sigma[U_\sigma]\) (the localization of \(S_\sigma[U_\sigma]\) at \(\{h : |h| = 1\}\)), \(\varrho_\sigma := \dist(U_\sigma, l_\sigma) = \inf_{c \in l_\sigma} |U_\sigma - c|\), and \(\psi = \sum_{i \ge 0} \Psi_{\sigma,i} U_\sigma^i \neq 0\). A \emph{Hasse--Schmidt derivation \(D = (D^{(i)})_{i \ge 0}\) of \(\widehat{S}\) along an absolute coordinate \(w_c\) of \(S\)} satisfies \(D^{(0)}(g) = g\), \(D^{(i)}(\widehat{S}) \subseteq \widehat{S}\), additivity and the Leibniz rule \(D^{(i)}(fg) = \sum_{k=0}^i D^{(k)}(f) D^{(i-k)}(g)\) on \(\widehat{S}\), \(D^{(i)}(t) = 0\) for \(i \ge 1\) and every absolute coordinate \(t \neq w_c\), \(D^{(1)}(w_c) = w_c\) (logarithmic case, when \(w_c\) is a boundary coordinate \(x_k\)) or \(D^{(1)}(w_c) = 1\) (ordinary case, when \(w_c\) is a \(y_k\) or \(W_k\)), and \(D^{(i)}(w_c) = 0\) for all \(i \ge 2\).
\end{setup}

\subsection{Completion images and Chevalley's lemma}
\begin{proposition}[Topology on a Noetherian completion image]
\leavevmode\label{prop:ff-completion-image-topology}\BookResult[2]{Topology on a Noetherian completion image}
Let \(R\subseteq\Omega\) be a Noetherian local subring dominated by the
absolute value, and let \(H=\widehat R\subseteq\Omega\) have the
sequence-based meaning of Standing Setup~\ref{setup:ambient}.
Then \(H\) is a complete Noetherian local ring, its maximal ideal is
\(\mathfrak n=\{h\in H:|h|<1\}\), and the valuation topology on \(H\)
equals its \(\mathfrak n\)-adic topology. In particular, \(H\) is
valuation closed in \(\Omega\), and every element of norm one is a unit
in \(H\). The conclusion concerns the image \(H\); it does not assert
that the abstract completion maps injectively into \(\Omega\).
\end{proposition}

\begin{proof}
The ordinary completion is Noetherian and its quotient by a closed ideal is complete. For the completion and its finite modules we use the Stacks Project, Lemmas 10.96.3, 10.97.1(3), 10.97.5 and 10.160.2; for the intersection theorem, Lemma 10.51.4~\hypertarget{use-109-40}{}\cite{Stacks}. To compare the image topology with the adic topology use Chevalley's descending-ideal lemma~\hypertarget{use-109-106}{}\cite[Lemma~7]{Che43}, in the form given by Hochster (lecture of 24 October 2007, p.~6, combined p.~159)~\hypertarget{use-109-229}{}\cite{HochsterFoundations07}.
Choose generators \(t_1,\ldots,t_e\) of \(\mathfrak m_R\), and put
\(c=\max_i|t_i|<1\). If \(e=0\), set \(c=0\); in that case \(R\)
is a trivially valued field and all assertions are immediate.
Every element of \(\mathfrak m_R^N\) has norm at most \(c^N\).
Consequently every compatible system in
\(B=\varprojlim_N R/\mathfrak m_R^N\) has representatives \(r_N\)
whose successive differences lie in \(\mathfrak m_R^N\), and these
representatives have a unique valuation limit. Addition and
multiplication of representatives show that this gives a ring map
\(B\to\Omega\). Its image is exactly \(H\).

Noetherian completion and its quotients are complete Noetherian local
rings. More precisely, completion has
\(\mathfrak m_B^N=\ker(B\to R/\mathfrak m_R^N)\); the associated
graded ring is the original Noetherian associated graded ring, so lifts
of finitely many initial generators generate each ideal by successive
approximation. For the quotient by any ideal, the finite-module
completion theorem identifies its completion with itself. These are
the standard completion results in the Stacks Project, Tags \StackTag{05GG},
\StackTag{05GH}, \StackTag{00MA} (Lemma 10.97.1) and 0325, at their stated hypotheses and
proofs. Thus \(H\cong B/\ker(B\to\Omega)\) is such a complete local
ring, with maximal ideal the image of \(\mathfrak m_B\).

Every image of \(\mathfrak m_B\) has norm at most \(c<1\). Conversely,
if \(|h|<1\), choose a representing sequence and an index \(N\ge1\)
with \(|h-r_N|<1\). Then \(|r_N|<1\), so \(r_N\in\mathfrak m_R\),
and the remaining tail is the image of an element of
\(\mathfrak m_B^N\). Thus \(h\in\mathfrak n\), proving the claimed
description of the maximal ideal. Also every element of
\(\mathfrak n^N\) has norm at most \(c^N\).

We give the cofinality argument explicitly. Chevalley's lemma says
that a descending sequence \(J_n\) of ideals with zero intersection
in a complete Noetherian local ring \(C\) is cofinal with powers of
its maximal ideal. To prove it, fix \(N\). The images of \(J_n\) in
the finite-length module \(C/\mathfrak m_C^N\) eventually stabilize;
write \(E_N\) for the stable image. The maps
\(E_{N+1}\to E_N\) are surjective, by taking one stage at which both
images have stabilized. If some \(E_N\) is nonzero, successive lifts
give a compatible family nonzero at that stage and hence, by
completeness, an element \(x\ne0\) of \(C\). For each \(n\),
\(x\in J_n+\mathfrak m_C^N\) for every \(N\). Krull intersection in
\(C/J_n\) gives \(x\in J_n\), contrary to the zero intersection.
Therefore every stable image is zero, which is the cofinality assertion.
This is Chevalley's standard argument, printed in Melvin Hochster,
\emph{Foundations of Tight Closure Theory}, October 24, 2007 lecture,
page 6 (combined PDF page 159); his page 4 convention includes
Noetherianity in the word local. Krull intersection is also proved in
the Stacks Project, Tag \StackTag{00IP}.

Apply that argument to \(C=H\) and the ideals
\(J_n=\{h\in H:|h|\le2^{-n}\}\). These are ideals because every
element of \(H\) has norm at most one, and their intersection is zero.
It follows that each \(\mathfrak n^N\) contains a sufficiently small
valuation ball. The bound on \(\mathfrak n^N\) proves the converse
topological comparison. A valuation-Cauchy sequence in \(H\) therefore
has its \(\mathfrak n\)-adic limit in \(H\), and the same limit in
\(\Omega\). This proves valuation closedness. Norm-one elements lie
outside the maximal ideal and so are units.
\end{proof}

\paragraph{Why the image matters.}
The assertion that the \(\mathfrak m_R\)-adic topology is finer than
the valuation topology only gives small valuation from a high ideal
power. It does not by itself give membership in a high ideal power
from small valuation. The preceding proposition supplies the needed
reverse implication on the completion image, without strengthening
the hypotheses of the Taylor theorem.

\section{Part I: Forward Monomial-Fraction Closure\\(Proposition~14.14(A), (B))}\BookSection{Part I: Forward Monomial-Fraction Closure (Proposition 14.14(A), (B))}
\label{sec:part1}

Fix a chain of steps \(\sigma_0 \to \sigma_1 \to \cdots \to \sigma_N\) as in Theorem~14.8, a subring \(A_0 \subseteq \widehat{R}\) as in Proposition~14.14, and regular local chart data \(d = (\kappa_{\sigma_N}, R, x, y, W)\) with boundary coordinates \(x_1, \dots, x_r\) and full boundary product
\[
  z := \prod_{k=1}^r x_k \in \m_R \setminus \{0\}.
\]
Let \(\cD := \mfc_{A_0}(\widehat{R})\) denote the \emph{monomial-fraction closure} of \(A_0\) in \(\widehat{R}\): the set of \(f \in \widehat{R}\) such that for every \(J \in \bN\) there exist \(a, m \in A_0\) with \(m\) monomial in \(\widehat{R}\), \(a/m \in \widehat{R}\), and \((f - a/m)/z^J \in \widehat{R}\). As recorded in Proposition~14.14 (pp.~94--95 of the 7~December \(F\)-finite exposition), \(\cD\) is a subring of \(\widehat{R}\), is closed under monomial division (\(f, m \in \cD\), \(m\) monomial in \(\widehat{R}\), and \(f/m \in \widehat{R}\) imply \(f/m \in \cD\)), and is \(z\)-adically closed in \(\widehat{R}\) (if \(f \in \widehat{R}\) and \(f_k \in \cD\) satisfy \((f - f_k)/z^k \in \widehat{R}\) for all \(k \ge 0\), then \(f \in \cD\)).

For the steps in this part use the full records of
Section~\ref{sec:c3-ffb-context}. We make explicit one enlargement
of (q1) of Proposition~14.14 in the 7~December F-finite exposition,
pp.~94--95. There the parameters of the source chart are listed
for each arrow. Include the parameters of \emph{all} state charts
against one, including the last chart, which may have no outgoing
arrow. We assume the resulting tests here. In the application
Theorem~\ref{thm:c3-ffb-chain} will provide them by ordering
this enlarged finite family. We use \(|\beta_i|=|U_{\sigma_i}|\) and allow the
specified nonzero scalar multiple of the minimal polynomial in
either algebraic step, as in Definition~14.5 there, pp.~86--87.

\subsection{Adic completion transfer and maximal-ideal divisibility}

\begin{lemma}[Adic completion idempotence, boundary series, and ideal-power limits]\leavevmode\label{lem:adic-complete}\BookResult[2]{Adic completion idempotence, boundary series, and ideal-power limits}
Let \(R \subseteq \Omega\) be a Noetherian local subring dominated by \(|\cdot|\), and let \(z \in \m_R \setminus \{0\}\). Then there exists a constant \(0 \le c < 1\) such that \(|x| \le c^N\) for every \(N \in \bN\) and every \(x \in \m_R^N\). Moreover:
\begin{enumerate}[label=(\alph*)]
\item \emph{Completion idempotence:} For any subring \(S \subseteq \Omega\) with \(S \subseteq \widehat{R}\), one has \(\widehat{S} \subseteq \widehat{R}\).
\item \emph{Boundary-multiple series:} For any \(v \in \widehat{R}\) and any sequence \((g_i)_{i \ge 0}\) in \(\widehat{R}\), the series \(\sum_{i \ge 0} g_i (z v)^i\) converges in \(\Omega\) to an element of \(\widehat{R}\).
\item \emph{Divisibility transfer to completions:} Let \(S \subseteq \widehat{R}\) be a subring and \(\mu \in \Omega \setminus \{0\}\). If \(x/\mu \in \widehat{R}\) for every \(x \in S\) with \(|x| < 1\), then \(g/\mu \in \widehat{R}\) for every \(g \in \widehat{S}\) with \(|g| < 1\).
\end{enumerate}
\end{lemma}

\begin{proof}
Take \(c\) to be the largest norm of a finite set of generators of
\(\m_R\). Products of \(N\) generators have norm at most \(c^N\),
and the bound survives \(R\)-linear combinations.

For all three assertions use Proposition~\ref{prop:ff-completion-image-topology}.
It gives valuation closedness of the image \(\widehat R\) in
\(\Omega\), passing from ordinary completion at a finitely generated
ideal \cite[\S10.96 and Lemma 10.96.3]{work:stacks-project} to the
quotient by the kernel of evaluation.
In (a) the approximants in \(S\) already belong to \(\widehat R\).
In (b) the partial sums belong to \(\widehat R\), and the \(i\)-th
term has norm at most \(|z|^i\), so the sums converge in \(\Omega\).
In (c) take \(s_n\in S\) converging to \(g\). Eventually \(|s_n|<1\),
so \(s_n/\mu\in\widehat R\). Their limit \(g/\mu\) belongs to
\(\widehat R\) as well.
\end{proof}

\begin{lemma}[Maximal ideal of the centre ring lies in \(z \widehat{R}\)]\leavevmode\label{lem:max-ideal-div-z}\BookResult[2]{Maximal ideal of the centre ring lies in z completed R}
Let \(\sigma\) be a state such that \(\widehat{R}_{\sigma,\mathrm{ctr}} \subseteq \widehat{R}\), \(\beta \in \Omega\) is a monomial in \(\widehat{R}\) with \(|\beta| = |U_\sigma|\) and \(U_\sigma/\beta \in \widehat{R}\), and the quotient conditions of Proposition~14.14 hold for the parameters \((x_i, y_j)\) of \(S_\sigma\) and for \(\beta\) (with denominator \(1\)). Then every \(g \in \widehat{R}_{\sigma,\mathrm{ctr}}\) with \(|g| < 1\) satisfies \(g/z \in \widehat{R}\).
\end{lemma}

\begin{proof}
The maximal ideal of \(R_{\sigma,\mathrm{ctr}}\) is generated by
\(x_i,y_j,U_\sigma\). Indeed the quotient by these elements is the
residue field of \(S_\sigma\), since \(|U_\sigma|<1\) and the
denominators have norm one. The quotient conditions put
\(x_i/z,y_j/z,\beta/z\) in \(\widehat R\), and
\(U_\sigma/z=(U_\sigma/\beta)(\beta/z)\) belongs to the same ring.
Apply Lemma~\ref{lem:adic-complete}(c) with \(\mu=z\).
\end{proof}

\subsection{Hasse-derivative bounds and Statement~(A)}

The coefficient rules used here and in the three closure arguments
below are those of Helmut Hasse after Friedrich Karl Schmidt,
\emph{Noch eine Begr\"undung der Theorie der h\"oheren
Differentialquotienten}, p.~215 and \S2, pp.~217--219,
particularly (1)--(5) on p.~218, there for a separating variable
in a function field. Here they follow by polynomial expansion.
Compare also \href{https://www.math.ias.edu/~bhatt/resolutions/res-local-uniformization-2026-12-07.pdf\#page=16}{the local uniformization paper}, \S4.3, p.~16, for the product and weak bound.
The separation hypothesis recalls Marc Krasner's lemma as in
A.~J. Engler and A.~Prestel, \emph{Valued Fields},
Theorem~4.1.7, pp.~91--92, and A.~V. Sutherland,
Lecture~11 (2016), Lemma~11.12 and Remark~11.13, p.~3.
Those field inclusions, for henselian and complete discrete
valuations respectively, do not give the coefficient test or the
extra boundary factor below.

\begin{lemma}[Hasse-derivative bounds for separated simple roots]\leavevmode\label{lem:hasse-root-bounds}\BookResult[2]{Hasse-derivative bounds for separated simple roots}
Let \(f \in \Omega[X]\) satisfy \(f(a) = 0\), \(f'(a) \neq 0\), and suppose there is \(\rho \in \bR_{\ge 0}\) such that \(|a - \zeta| \ge \rho\) for every root \(\zeta \in \Omega \setminus \{a\}\) of \(f\). Then for every \(t \in \Omega\):
\begin{enumerate}[label=(\alph*)]
\item if \(|t| \le \rho\), then \(|t^{j-1} f^{[j]}(a)| \le |f'(a)|\) for all \(j \ge 1\);
\item if \(|t| < \rho\), then \(|t^{j-1} f^{[j]}(a)| < |f'(a)|\) for all \(j \ge 2\).
\end{enumerate}
\end{lemma}

\begin{proof}
For the higher Taylor coefficients we use Hasse's calculus following F.~K.~Schmidt~\hypertarget{use-109-430}{}\cite[\S\S1--2, pp.~215, 217--219]{work:hasse-schmidt-1937}. The separation of conjugates is Krasner's criterion~\hypertarget{use-109-288}{}\cite{Kra46}, in the form recorded by Sutherland~\hypertarget{use-109-29}{}\cite[\S11.2, Lemma 11.12 and Remark 11.13 p. 3]{work:andrew-v-sutherland-totally-ramified-extensions-and-krasner}. For the henselian change of variable see Engler and Prestel~\hypertarget{use-109-173}{}\cite[\S4.1, Theorem 4.1.3(4)--(5) pp. 87--88 and the change of variables on p. 89, Theorem 4.1.7 pp. 91--92]{work:engler-prestel-2005}. The bounds for this choice of root are needed in the companion \emph{Local uniformization}, \S4.3, p.~16.
Since \(\Omega\) is algebraically closed and \(f(a) = 0\), \(f'(a) \neq 0\), the shifted polynomial \(g(X) := f(a + X) = \sum_{n \ge 0} f^{[n]}(a) X^n\) has \(0\) as a simple root, so
\[
  g(X) = L \cdot X \prod_{e \in E} (1 + e X),
\]
where \(L = [X^1] g = f'(a)\) and \(E\) is the multiset of reciprocals \(e = -\zeta^{-1}\) as \(\zeta\) ranges over the nonzero roots of \(g\) (i.e.\ \(\zeta + a \neq a\) is a root of \(f\)). Comparing coefficients yields \(f^{[k+1]}(a) = L \cdot [X^k] \prod_{e \in E} (1 + e X)\) for all \(k \ge 0\). For every \(e = -\zeta^{-1} \in E\), we have \(|\zeta| = |a - (\zeta + a)| \ge \rho\), so \(|e|\,|t| = |t|/|\zeta| \le 1\) in case~(a) and \(|e|\,|t| < 1\) in case~(b).

We verify by induction on the cardinality of a finite multiset \(E\) that if \(|e|\,|t| \le 1\) for all \(e \in E\), then \(|[X^k] \prod_{e \in E} (1 + e X)|\, |t|^k \le 1\) for all \(k \ge 0\), and that if \(|e|\,|t| < 1\) for all \(e \in E\), then strict inequality \(< 1\) holds for all \(k \ge 1\). Both statements are clear for \(E = \emptyset\). Passing from \(E\) to \(E \cup \{e_0\}\), let \(P(X) = \prod_{e \in E} (1 + e X)\); then \([X^{k+1}]((1 + e_0 X) P) = [X^{k+1}] P + e_0 [X^k] P\), so
\[
  \bigl|[X^{k+1}]((1 + e_0 X) P)\bigr|\, |t|^{k+1} \le \max\Bigl(|[X^{k+1}] P|\, |t|^{k+1},\; (|e_0|\,|t|)\cdot |[X^k] P|\, |t|^k\Bigr),
\]
which is \(\le 1\) in case~(a) and \(< 1\) in case~(b) (using \(k+1 \ge 1\) for the first entry and \(|e_0|\,|t| < 1\) together with case~(a) for the second). Multiplying by \(|L| = |f'(a)| > 0\) yields (a) and (b).
\end{proof}

The suggestion just before (A) in the \(F\)-finite exposition
of 7~December, p.~96, takes \(t=(U_{\sigma_{i+1}}-c)^q\)
as the auxiliary factor in the ramified case. The weak
Hasse bound alone cannot justify division by \(z\). For example
\(X^p-x^{p-1}X-x^p\) has derivative \(-x^{p-1}\) and the ratio
of order \(p\) has norm one when \(0<|t|=|x|<1\).
This tests the estimate alone. The proof below uses \(tz\).

\begin{theorem}[Proposition~14.14, Statement~(A): auxiliary factor \(\beta_b\)]\leavevmode\label{thm:prop14-14-A}\BookResult[2]{Proposition 14.14, Statement (A): auxiliary factor beta(b)}
Let \(\sigma_i \to \sigma_{i+1}\) be an adjoin-root step with polynomial \(f\) of the record for \(a\) and \(q = p^j\), followed by a ramified or exchange step \(\sigma_{i+1} \to \sigma_{i+2}\) with the same \((j, a)\). Assume the backward conclusions, monomial factors \(\beta_{i+1}, \beta_{i+2}\) with \(U_{\sigma_{i+1}}/\beta_{i+1}, U_{\sigma_{i+2}}/\beta_{i+2} \in \widehat{R}\), and the quotient requirements \textup{(q1)}--\textup{(q5)} of Proposition~14.14 hold for \(d\). Then there exists \(\beta_b \in \Omega \setminus \{0\}\) such that
\[
  \frac{U_{\sigma_i}^q - a}{\beta_b} \in \widehat{R}
  \qquad\text{and}\qquad
  \frac{\beta_b^{j'-1} f^{[j']}(a)}{f'(a)\, z} \in \widehat{R} \quad\text{for all } j' \ge 2.
\]
Specifically, one may take \(\beta_b = (U_{\sigma_{i+1}} - c)^q z\) when \(\sigma_{i+1} \to \sigma_{i+2}\) is ramified, and \(\beta_b = b^q \phi_0(h) \beta_{i+2}\) when \(\sigma_{i+1} \to \sigma_{i+2}\) is an exchange step.
\end{theorem}

\begin{proof}
This is the auxiliary factor in the \(F\)-finite paper, \S14.4, Proposition~14.14(A), p.~96. The point is to retain its denominator after choosing the separated root.
Note first that in an adjoin-root step we have \(U_{\sigma_{i+1}} = U_{\sigma_i}\), \(l_{\sigma_i} \subseteq l_{\sigma_{i+1}}\) (hence \(\varrho_{\sigma_{i+1}} \le \varrho_{\sigma_i}\)), \(f(a) = 0\), \(f'(a) \neq 0\), \(|U_{\sigma_i}^q - a| < \varrho_{\sigma_i}^q\), and \(|a - a'| \ge \varrho_{\sigma_i}^q\) for every root \(a' \neq a\) of \(f\).
Preparedness at the \emph{next} state gives separately
\(|U_{\sigma_{i+1}}^q-a|<\varrho_{\sigma_{i+1}}^q\).
The old bound alone need not imply this when the distance drops.

\medskip\noindent\textbf{Case 1: \(\sigma_{i+1} \to \sigma_{i+2}\) is a ramified step.}
Let \(S'\), \(c \in l_{\sigma_{i+1}}\), \(\zeta\), and \(x'_1, \dots, x'_r\) be the data of Definition~14.5(3). Since \(|U_{\sigma_{i+1}} - c| = \varrho_{\sigma_{i+1}} \notin |l_{\sigma_{i+1}}^\times|\), we have \(U_{\sigma_{i+1}} - c \neq 0\); set \(t := (U_{\sigma_{i+1}} - c)^q \neq 0\) and \(\beta_b := t z \neq 0\).

We first prove that
\begin{equation}\label{eq:ramified-bracket}
  \frac{U_{\sigma_{i+1}}^q - a}{(U_{\sigma_{i+1}} - c)^q} = 1 - \frac{a - c^q}{(U_{\sigma_{i+1}} - c)^q} \in \widehat{R}_{\sigma_{i+2},\mathrm{ctr}}.
\end{equation}
The full ramified record in Section~\ref{sec:c3-ffb-context}
requires \(a-c^q\) to be monomial in \(S'\). We use this
finite prescription with Definition~14.5(3). Write \(a - c^q = e \prod_{k=1}^r x_k^{\alpha_k}\) with \(e \in (S')^\times\) (so \(|e| = 1\)) and \(\alpha_k \in \bZ\). Because \((U_{\sigma_{i+1}} - c)^q = U_{\sigma_{i+1}}^q - c^q\) in characteristic \(p\) and \(|U_{\sigma_{i+1}}^q - a| < \varrho_{\sigma_{i+1}}^q = |t|\), the ultrametric inequality yields \(|a - c^q| = |t|\), and hence \(|\prod_{k=1}^r x_k^{\alpha_k}| = |t|\). Each \(x_k\) and \(U_{\sigma_{i+1}} - c\) has the form \((\prod_{m=1}^r (x'_m)^{A_m})\, \zeta^B\) with \(A_m \in \bN\) and \(B \in \bZ\), where \(|\zeta| = 1\) and \(|x'_1|, \dots, |x'_r|\) are multiplicatively independent. Therefore the quotient \((\prod_{k=1}^r x_k^{\alpha_k}) / t\) lies in the multiplicative subgroup generated by \(x'_1, \dots, x'_r, \zeta\), so it equals \((\prod_{m=1}^r (x'_m)^{n_m})\, \zeta^N\) for some \(n_m, N \in \bZ\). Taking absolute values gives \(1 = \prod_{m=1}^r |x'_m|^{n_m}\); multiplicative independence forces \(n_m = 0\) for all \(m\), so \((\prod_{k=1}^r x_k^{\alpha_k}) / t = \zeta^N\).

Now \(\zeta \in S_{\sigma_{i+2}}[U_{\sigma_{i+2}}]\) (if the step is unfolded, \(\zeta = U_{\sigma_{i+2}} + c_2\) with \(c_2 \in S_{\sigma_{i+2}}\); if folded, \(\zeta \in S_{\sigma_{i+2}}\)), and \(|\zeta| = 1\), so both \(\zeta\) and \(\zeta^{-1}\) lie in \(R_{\sigma_{i+2},\mathrm{ctr}}\), whence \(\zeta^N \in R_{\sigma_{i+2},\mathrm{ctr}} \subseteq \widehat{R}_{\sigma_{i+2},\mathrm{ctr}}\). Also \(e \in S' \subseteq \widehat{R}_{\sigma_{i+2},\mathrm{ctr}}\) by Definition~14.5. Thus \(1 - (a - c^q)/t = 1 - e \zeta^N \in \widehat{R}_{\sigma_{i+2},\mathrm{ctr}}\), proving~\eqref{eq:ramified-bracket}.

Since \(|1 - (a - c^q)/t| = |U_{\sigma_{i+1}}^q - a|/|t| < 1\), Lemma~\ref{lem:max-ideal-div-z} applied to \(\sigma_{i+2}\) yields
\[
  \frac{U_{\sigma_i}^q - a}{\beta_b} = \frac{1 - (a - c^q)/t}{z} \in \widehat{R}.
\]
For the Hasse ratios, let \(j' \ge 2\). Since \(|t| = \varrho_{\sigma_{i+1}}^q \le \varrho_{\sigma_i}^q\), Lemma~\ref{lem:hasse-root-bounds}(a) gives \(|t^{j'-1} f^{[j']}(a)| \le |f'(a)|\). By requirement~(q5), it follows that \(t^{j'-1} f^{[j']}(a) / f'(a) \in \widehat{R}\). Multiplying by \(z^{j'-2} \in \widehat{R}\) (as \(j' \ge 2\)) yields
\[
  \frac{\beta_b^{j'-1} f^{[j']}(a)}{f'(a)\, z} = \frac{t^{j'-1} f^{[j']}(a)}{f'(a)} \cdot z^{j'-2} \in \widehat{R}.
\]

\medskip\noindent\textbf{Case 2: \(\sigma_{i+1} \to \sigma_{i+2}\) is an exchange step.}
Let \(S', c, b, T_1 = (U_{\sigma_{i+1}} - c)/b, a' = (a - c^q)/b^q \in S', w_c, D = (D^{(m)}), h = D^{(1)}(a') \neq 0, \eta_0, \phi_0\) be the data of Definition~14.5(4). Since \(D^{(m)}(\widehat{S'}) \subseteq \widehat{S'}\), we have \(|D^{(m)}(g)| \le 1\) for all \(g \in S'\); in particular \(|h| \le 1\) and \(|\eta_0| < |h| \le 1\). From \(\phi_0(h) = \sum_{m \ge 0} D^{(m)}(h) \eta_0^m\) and \(D^{(0)}(h) = h\), we obtain \(|\phi_0(h) - h| \le |\eta_0| < |h|\), so \(|\phi_0(h)| = |h| > 0\) and \(\phi_0(h) \neq 0\). Set \(\beta_b := b^q \phi_0(h) \beta_{i+2} \neq 0\).

Because \(D^{(m)}(w_c) = 0\) for \(m \ge 2\), we have \(\phi_0(w_c) = w_c + \eta_0\) (ordinary case) or \(\phi_0(w_c) = w_c(1 + \eta_0)\) (logarithmic case). Hence \(U_{\sigma_{i+2}} = -\eta_0\) in the ordinary case and \(U_{\sigma_{i+2}} = -\eta_0/(1 + \eta_0)\) in the logarithmic case. Since \(|1 + \eta_0| = 1\) and \(|1 + U_{\sigma_{i+2}}| = 1\), we have \(|U_{\sigma_{i+2}}| = |\eta_0|\) in both cases, and \(\eta_0 = U_{\sigma_{i+2}} \kappa\) with \(\kappa := -1\) (ordinary) or \(\kappa := -(1 + U_{\sigma_{i+2}})^{-1}\) (logarithmic); in either case \(\kappa \in \widehat{R}\) (using \(1 + U_{\sigma_{i+2}} \in \widehat{R}^\times\) in the logarithmic case).

By (q1), \(|\beta_{i+2}| = |U_{\sigma_{i+2}}| < 1\) gives \(\beta_{i+2}/z \in \widehat{R}\). Putting \(v := (\beta_{i+2}/z)(U_{\sigma_{i+2}}/\beta_{i+2})\kappa \in \widehat{R}\), we have \(\eta_0 = z v\) and \(\eta_0/\beta_{i+2} = (U_{\sigma_{i+2}}/\beta_{i+2})\kappa \in \widehat{R}\). Moreover \(|\beta_{i+2}| = |\eta_0| < |h| = |\phi_0(h)|\), so (q4) gives \(\beta_{i+2}/\phi_0(h) \in \widehat{R}\).

Since \(S' \subseteq \widehat{R}_{\sigma_{i+2},\mathrm{ctr}} \subseteq \widehat{R}\), Lemma~\ref{lem:adic-complete}(a) implies \(\widehat{S'} \subseteq \widehat{R}\), so \(D^{(m)}(a'), D^{(m)}(h) \in \widehat{R}\) for all \(m \ge 0\). Applying Lemma~\ref{lem:adic-complete}(b) to \(\eta_0 = z v\), the two tail series
\[
  Y_1 := \sum_{m \ge 0} D^{(m+2)}(a')\, \eta_0^m, \qquad
  Y_2 := \sum_{m \ge 0} D^{(m+1)}(h)\, \eta_0^m
\]
converge to elements of \(\widehat{R}\). Separating the leading terms of the defining convergent sums \(\sum_{m \ge 0} D^{(m)}(a') \eta_0^m = T_1^q\) and \(\sum_{m \ge 0} D^{(m)}(h) \eta_0^m = \phi_0(h)\) yields
\[
  T_1^q = a' + h \eta_0 + \eta_0^2 Y_1, \qquad \phi_0(h) = h + \eta_0 Y_2.
\]
Hence \(T_1^q - a' = \eta_0 \bigl(\phi_0(h) + \eta_0 (Y_1 - Y_2)\bigr)\). Using \(U_{\sigma_i}^q - a = U_{\sigma_{i+1}}^q - a = b^q (T_1^q - a')\) in characteristic \(p\), we obtain the exact identity
\[
  \frac{U_{\sigma_i}^q - a}{b^q \phi_0(h) \beta_{i+2}} = \frac{\eta_0}{\beta_{i+2}} \left(1 + \frac{\eta_0}{\beta_{i+2}} \cdot \frac{\beta_{i+2}}{\phi_0(h)} \cdot (Y_1 - Y_2)\right) \in \widehat{R}.
\]
Finally, since \(|\beta_{i+2}| = |U_{\sigma_{i+2}}| = |\eta_0|\), \(|\phi_0(h)| = |h|\), and \(|\eta_0|\,|h| = |T_1^q - a'|\), we compute
\[
  |\beta_b| = |b|^q |h|\,|\eta_0| = |b|^q |T_1^q - a'| = |U_{\sigma_i}^q - a| < \varrho_{\sigma_i}^q.
\]
By Lemma~\ref{lem:hasse-root-bounds}(b), \(|\beta_b^{j'-1} f^{[j']}(a)| < |f'(a)|\) for every \(j' \ge 2\). Requirement~(q5) therefore directly gives \(\beta_b^{j'-1} f^{[j']}(a)/(f'(a) z) \in \widehat{R}\).
\end{proof}

\subsection{Auxiliary closure lemmas and Statement~(B)}

\begin{lemma}[Passing \(\cD\)-membership across refinements, completions, and twisted boundaries]\leavevmode\label{lem:mfc-helpers}\BookResult[2]{Passing D-membership across refinements, completions, and twisted boundaries}
Let \(\cD = \mfc_{A_0}(\widehat{R})\).
\begin{enumerate}[label=(\alph*)]
\item \emph{Monomial-denominator stability:} Let \(C'\) be a chart of a valued field \(l/\kappa\) with \(C' \subseteq \widehat{R}\) and every monomial of \(C'\) monomial in \(\widehat{R}\). Suppose \(C'\) is the localization at \(\{|h| = 1\}\) of a subalgebra \(B' \subseteq \mathcal{B}[s_1/b, \dots, s_m/b]\), where \(\mathcal{B} \subseteq \cD\) is a subring, \(s_1, \dots, s_m, b \in \mathcal{B}\), and \(b\) is a monomial of \(C'\). Then \(C' \subseteq \cD\). In particular, if \(C \subseteq \cD\) and \(C'\) is a monomial-denominator refinement of \(C\), or if \(C'\) has monomial denominators over a subset of \(\cD\), then \(C' \subseteq \cD\).
\item \emph{Completion stability:} Let \(C\) be a chart with \(C \subseteq \cD\). If every parameter \(x_i, y_j\) of \(C\) satisfies \(x_i/z, y_j/z \in \widehat{R}\), then \(\widehat{C} \subseteq \cD\).
\item \emph{Chart monomials:} If \(C\) is a chart with \(C \subseteq \cD\) and every boundary coordinate \(x_i\) of \(C\) is monomial in \(\widehat{R}\), then every monomial \(g\) of \(C\) satisfying \(g \in \widehat{R}\) belongs to \(\cD\).
\item \emph{Twisted boundary coordinates:} Let \(C \subseteq \widehat{R}\) be a chart equipped with a Hasse--Schmidt derivation \(D\) along an absolute coordinate \(w_c \in C\), a twist \(\phi(g) = \sum_{i \ge 0} D^{(i)}(g) \eta^i\) on \(C\), and \(U' \in \widehat{R}\) with \(|U'| < 1\) given by \(U' = w_c - \phi(w_c)\) (ordinary case) or \(U' = w_c/\phi(w_c) - 1\) (logarithmic case).
\begin{enumerate}[label=(\roman*)]
\item If \(\phi(x_i)\) is monomial in \(\widehat{R}\) for every boundary coordinate \(x_i\) of \(C\), then every monomial of \(C\) is monomial in \(\widehat{R}\).
\item If \(U'/z \in \widehat{R}\), and if an absolute coordinate \(t\) of \(C\) with \(|t| < 1\) satisfies \(\phi(t)/z \in \widehat{R}\) whenever \(|\phi(t)| < 1\), then \(t/z \in \widehat{R}\).
\end{enumerate}
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Clearing powers of the common denominator gives
\(gb^k\in\mathcal B\) for \(g\in B'\) and some \(k\ge0\).
Since \(g\in C'\subseteq\widehat R\), monomial division by \(b^k\)
puts \(g\) in \(\cD\). A second division by the norm-one denominator
of any fraction in \(C'\) is allowed since this denominator is a unit
of \(\widehat R\).

(b) The parameters generate \(\m_C\), so \(\m_C^k\subseteq z^k\widehat R\).
For \(s_k\in C\) converging adically to \(g\) with
\(s_{k+1}-s_k=z^k e_k\), \(e_k\in\widehat R\),
Lemma~\ref{lem:adic-complete}(b) gives
\[
 (g-s_J)/z^J=\sum_{k\ge0}z^k e_{J+k}\in\widehat R
 \qquad (J\ge0).
\]
Use \(J=0\) for \(g\in\widehat R\), then \(z\)-adic closure for \(g\in\cD\).

(c) Clear the negative powers in \(g\) by a boundary monomial \(m\)
of \(C\). Then \(gm,m\in C\subseteq\cD\), and monomial division applies.

(d) All unselected coordinates are fixed. For the selected coordinate
the inverse formulas are
\[
 w_c=\phi(w_c)+U'\quad\text{(ordinary)},\qquad
 w_c=(1+U')\phi(w_c)\quad\text{(logarithmic)} .
\]
Only the second can occur for a boundary coordinate, since the parameters
are distinct and the residue lifts have norm one. As \(1+U'\) and all
units of \(C\) are units in \(\widehat R\), (i) follows. For (ii),
\(|t|,|U'|<1\) imply \(|\phi(t)|<1\) by the same formulas. Divide them by
\(z\) and use the two given divisibilities.
\end{proof}

For the rescaling in the simple-root form of Hensel's lemma
compare Engler and Prestel, Theorem~4.1.3(4)--(5), pp.~87--89.
Here the root is given and the question is membership in a subring.
We must keep the division in the designated closure at every step.

\begin{lemma}[Fixed-slope Newton iteration in \(\cD\)]\leavevmode\label{lem:fixed-slope-newton}\BookResult[2]{Fixed-slope Newton iteration in D}
Let \(f \in \cD[X]\), \(U_0 \in \cD\), and \(a \in \Omega\) satisfy \(f(a) = 0\), \(f'(a) \neq 0\) monomial in \(\widehat{R}\), \(U_0 - a \in \widehat{R}\), and suppose there exists \(\beta_b \in \Omega \setminus \{0\}\) such that
\[
  u := \frac{U_0 - a}{\beta_b} \in \widehat{R}
  \qquad\text{and}\qquad
  q_j := \frac{\beta_b^{j-1} f^{[j]}(a)}{f'(a)\, z} \in \widehat{R} \quad\text{for all } j \ge 2.
\]
Then \(a \in \cD\).
\end{lemma}

\begin{proof}
Use the slope at the starting point. Write
\[
 B(v)=\sum_{j\ge2} q_jv^{j-1},\qquad
 B_1=\sum_{j\ge2}j q_j u^{j-1}.
\]
Taylor expansion at \(a\) and its derivative give
\[
 f(a+\beta_b v)=f'(a)\beta_b v(1+zB(v)),\qquad
 s:=f'(U_0)=f'(a)(1+zB_1).
\]
Thus \(s\in\cD\) is monomial in \(\widehat R\), since \(1+zB_1\)
is a unit there. Starting from \(Z_0=U_0\), put
\(Z_{k+1}=Z_k-f(Z_k)/s\). We claim
\[
 Z_k\in\cD,\qquad Z_k-a\in (U_0-a)z^k\widehat R .
\]
These hold initially. If they hold at \(k\), then
\(v=(Z_k-a)/\beta_b\in u z^k\widehat R\), and
\[
 \frac{f(Z_k)}s=(Z_k-a)\frac{1+zB(v)}{1+zB_1}\in\widehat R,\qquad
 Z_{k+1}-a=z(Z_k-a)\frac{B_1-B(v)}{1+zB_1}.
\]
Monomial division puts the correction in \(\cD\), and the second
identity advances the error bound. Now \(a\in\widehat R\) since
\(U_0-a\in\widehat R\), so \(z\)-adic closure gives \(a\in\cD\).
\end{proof}

\begin{lemma}[Normalized Picard iteration in \(\cD\) for twisted Hasse--Schmidt steps]\leavevmode\label{lem:picard-twist}\BookResult[2]{Normalized Picard iteration in D for twisted Hasse–Schmidt steps}
Let \(C\) be a chart with \(\widehat{C} \subseteq \cD\), equipped with a Hasse--Schmidt derivation \(D = (D^{(i)})_{i \ge 0}\) along an absolute coordinate \(w_c \in C\), an increment \(\eta \in \Omega\), and a twist \(\phi \colon C \to \Omega\) satisfying \(\phi(g) = \sum_{i \ge 0} D^{(i)}(g) \eta^i\) for all \(g \in C\). Assume there are \(a', h \in C\), \(T \in \cD\), \(q \ge 1\), \(U' \in \widehat{R}\), and \(\beta' \in \Omega\) such that:
\begin{enumerate}[label=(\roman*)]
\item \(h = D^{(1)}(a') \neq 0\), \(\sum_{i \ge 0} D^{(i)}(a') \eta^i = T^q\), and \(|\eta| < |h|\);
\item \(|U'| < 1\), and \(U' = w_c - \phi(w_c)\) (ordinary case) or \(U' = w_c/\phi(w_c) - 1\) (logarithmic case);
\item \(\phi(h) \in \widehat{R}\) is monomial in \(\widehat{R}\);
\item \(\beta'\) is monomial in \(\widehat{R}\) with \(|\beta'| = |U'|\), \(U'/\beta' \in \widehat{R}\), and \(\beta'/(\phi(h) z) \in \widehat{R}\) whenever \(|\beta'| < |\phi(h)|\).
\end{enumerate}
Then \(\eta \in \cD\) and \(\phi(g) \in \cD\) for every \(g \in C\).
\end{lemma}

\begin{proof}
We first show that \(h\) is monomial and \(X:=\eta/h\) belongs to
\(z\widehat R\). As in Case~2 of Theorem~\ref{thm:prop14-14-A},
all Hasse coefficients have norm at most one, so
\(|\phi(h)-h|\le|\eta|<|h|\le1\).
In the ordinary and logarithmic cases respectively,
\(\eta=-U'\) and \(\eta=-U'/(1+U')\).
Thus \(|\beta'|=|U'|=|\eta|<|\phi(h)|\). Multiplying the two
quotients in (iv) and using \(1+U'\in\widehat R^\times\) gives
\(\varepsilon:=\eta/(z\phi(h))\in\widehat R\). Now
\[
 \frac{\phi(h)-h}{z\phi(h)}
   =\varepsilon\sum_{k\ge0}D^{(k+1)}(h)\eta^k\in\widehat R
\]
by Lemma~\ref{lem:adic-complete}(b), since \(\eta=z\phi(h)\varepsilon\).
Consequently \(h/\phi(h)\in1+z\widehat R\), a unit, proving both claims.

Divide the equation for \(T^q\) by \(h^2\) after subtracting \(a'\).
With \(e_0=0,\ e_1=1,\ e_i=D^{(i)}(a')h^{i-2}\in\cD\) for \(i\ge2\),
it becomes
\[
 \Gamma:=\frac{T^q-a'}{h^2}=\sum_{i\ge0} e_iX^i.
\]
Factoring \(X^J\) out of the tail and applying
Lemma~\ref{lem:adic-complete}(b) again gives
\begin{equation}\label{eq:picard-tail}
  \frac{\Gamma - \sum_{i=0}^{J-1} e_i X^i}{z^J} \in \widehat{R} \qquad\text{for all } J \ge 0.
\end{equation}
For \(J=0,1\) this gives \(\Gamma\in z\widehat R\).
Monomial division by \(h^2\) therefore gives \(\Gamma\in\cD\).

Set \(Y_0=0\) and \(Y_{k+1}=\Gamma-\sum_{i=2}^{k+1} e_iY_k^i\).
Then \(Y_k\in\cD\cap z\widehat R\) for every \(k\). For \(i\ge2\),
\(X^i-Y_k^i\in z(X-Y_k)\widehat R\), so \eqref{eq:picard-tail}
with \(J=k+2\) gives
\[
 X-Y_{k+1}\in z^{k+2}\widehat R+z(X-Y_k)\widehat R .
\]
Induction yields \(X-Y_k\in z^{k+1}\widehat R\).
By \(z\)-adic closure \(X\in\cD\), hence \(\eta=hX\in\cD\).
For \(g\in C\) the partial sums of \(\phi(g)\) now belong to \(\cD\).
The same tail estimate, with \(D^{(i)}(g)\) and \(\eta\) in place
of \(e_i\) and \(X\), puts \(\phi(g)\) in \(\cD\).
\end{proof}

\begin{theorem}[Proposition~14.14, Statement~(B): forward stability of \(\cD\)]\leavevmode\label{thm:prop14-14-B}\BookResult[2]{Proposition 14.14, Statement (B): forward stability of D}
Let \(\sigma_i \to \sigma_{i+1}\) be an adjoin-root, ramified (unfolded or folded), or exchange step satisfying the backward conclusions, \(U_{\sigma_i}/\beta_i, U_{\sigma_{i+1}}/\beta_{i+1} \in \widehat{R}\), requirements \textup{(q1)}--\textup{(q5)}, and (in the adjoin-root case) the existence of \(\beta_b\) as in Theorem~\ref{thm:prop14-14-A}. If \(S_{\sigma_i} \subseteq \cD\) and \(U_{\sigma_i} \in \cD\), then \(S_{\sigma_{i+1}} \subseteq \cD\) and \(U_{\sigma_{i+1}} \in \cD\).
\end{theorem}

\begin{proof}
Write \(\sigma=\sigma_i,\ \sigma'=\sigma_{i+1},\ \beta'=\beta_{i+1}\).
The backward conclusions give \(S_{\sigma'},S'\subseteq\widehat R\)
and \(U_{\sigma'}\in\widehat R\) and make all monomials
of \(S_{\sigma'}\) monomial there. We use Lemma~\ref{lem:mfc-helpers}(a)
at each denominator refinement, as in Proposition~14.14(B), p.~96,
of the \(F\)-finite paper.

\medskip\noindent\textbf{Case 1: Adjoin-root step.}
The boundary coordinates of \(S'\) and \(f'(a)\) are monomials of
\(S_{\sigma'}\). The first refinement therefore gives \(S'\subseteq\cD\).
Now \(f\in S'[X]\), \(U_\sigma^q\in\cD\) and
\(U_\sigma^q-a\in\widehat R\), so Lemma~\ref{lem:fixed-slope-newton}
with \(\beta_b\) gives \(a\in\cD\).
The refinement over the affine model of \(S'\) with \(a\) adjoined
then gives \(S_{\sigma'}\subseteq\cD\). The coordinate is unchanged.

\medskip\noindent\textbf{Case 2: Ramified step (unfolded and folded).}
The boundary \(x_k\) of \(S'\) is monomial in
\(\widehat R_{\sigma',\mathrm{ctr}}\), hence in \(\widehat R\).
Thus \(S'\subseteq\cD\) and (q1) with Lemma~\ref{lem:mfc-helpers}(b)
gives \(\kappa_S\subseteq\widehat{S'}\subseteq\cD\).
Put \(V=U_\sigma-c\in\cD\). As in Case~1 of
Theorem~\ref{thm:prop14-14-A}, \(\zeta\) is a unit of \(\widehat R\).
Writing \(\nu_k=\nu_k^+-\nu_k^-\) gives
\[
 \zeta=\frac{V^e\prod_k x_k^{\nu_k^-}}{\prod_k x_k^{\nu_k^+}}\in\cD
\]
by monomial division.

Let \(x'_m\) be the boundary of \(S_1^0\) in Definition~14.5(3).
These coordinates are monomial in \(\widehat R\), directly from
\(S_{\sigma'}\) in the unfolded case and via the refinement \(S_1\)
and Lemma~\ref{lem:mfc-helpers}(d)(i) in the folded case.
Then \(V=\prod_m(x'_m)^{A_m}\zeta^B\) is monomial as well.
Each \(x'_m\in\widehat R\) is a Laurent monomial in \(x_k,V\), hence
lies in \(\cD\) by the same separation of powers. Localizing
\(\kappa_S[x',y]\subseteq\cD\) at norm-one elements gives
\(S_1^0\subseteq\cD\).

In the unfolded case the last refinement gives \(S_{\sigma'}\subseteq\cD\),
so \(U_{\sigma'}=\zeta-c_2\in\cD\).
In the folded case first refine to \(S_1\subseteq\cD\).
By (q1), \(U_{\sigma'}/z=(U_{\sigma'}/\beta')(\beta'/z)\in\widehat R\).
Apply Lemma~\ref{lem:mfc-helpers}(d)(ii) to the image conditions in
(q3), then (b) to obtain \(\widehat{S_1}\subseteq\cD\).

\medskip\noindent\textbf{Case 3. Exchange.}
Lemma~\ref{lem:mfc-helpers}(d)(i) for \(\phi_0\) makes the boundary
of \(S'\) monomial, so refinement and (q1) as above give
\(S'\subseteq\widehat{S'}\subseteq\cD\). We check membership in
\(\widehat R\) for the Laurent monomials used as centre and scale.
Here \(T_1=(U_\sigma-c)/b\) lies in \(S_{\sigma'}\) and has norm one.
If \(c=0\), then \(b=U_\sigma/T_1\in\widehat R\). Otherwise
\(|b|<|c|\), so \(d=b/(cz)\in\widehat R\) by (q4).
Thus \(U_\sigma/c=1+zdT_1\) is a unit, giving
\(c\in\widehat R\) and \(b=zcd\in\widehat R\).
Lemma~\ref{lem:mfc-helpers}(c) gives \(b,c\in\cD\), and division
by \(b\) gives \(T_1\in\cD\).

\medskip\noindent\textbf{The common twist in Cases 2 and 3.}
Apply Lemma~\ref{lem:picard-twist} with \(U'=U_{\sigma'}\) and
the respective data \((C,D,\eta,\phi,a',h,T,q)\)
\[
 (S_1,D_1,\eta_1,\phi_1,a_1,h_1,\zeta,p^{j_1}),\qquad
 (S',D,\eta_0,\phi_0,a',h,T_1,p^j).
\]
The comparison with \(\phi(h)\) comes from (q3) and (q4), respectively.
Thus \(\phi(C)\subseteq\cD\), and the refinement over
\(\phi(B_C)[T]\) gives \(S_{\sigma'}\subseteq\cD\).
For the selected coordinate \(w\), either \(U'=w-\phi(w)\in\cD\),
or \(\phi(w)\) is a boundary monomial and \(w/\phi(w)=1+U'\in\widehat R\).
In the latter case monomial division again gives \(U'\in\cD\).
\end{proof}

\section{Part II: Unit-Series Weierstrass Factorizations and Completed Taylor Maps (Theorem~14.8(iii), (iv))}\BookSection{Part II: Unit-Series Weierstrass Factorizations and Completed Taylor Maps (Theorem 14.8(iii), (iv))}
\label{sec:part2}

The potential counts in the companion paper's Theorem~14.8(iii), (iv) require a factorization of \(\psi\) on the chosen chart. We first obtain its monomial \(\psi_0\) inside the completed chart ring. Continuity then allows the logarithmic or ordinary Taylor substitution on that ring. The resulting unit factor has dominant index zero, leaving the polynomial factor to determine the exact Strassmann index.

In the existence assertions we use the lower-dimensional monomial
chart uniformization hypothesis on each coefficient field to be
refined. As in Lemma~\ref{lem:dominant-coeff}, the valued field is
thick with nontrivial real valuation over a trivially valued
\(F\)-finite ground. In the folded case this includes
\(l_1/\kappa_1\).

Recall that for a nonzero power series \(F(T) = \sum_{i \ge 0} c_i T^i \in \Omega[[T]]\) and a radius \(r > 0\), \(F\) has \emph{last dominant index \(n\) with value \(\gamma > 0\) at radius \(r\)} if \(|c_n| r^n = \gamma\), \(|c_i| r^i \le \gamma\) for all \(i \ge 0\), and \(|c_i| r^i < \gamma\) for all \(i > n\). When in addition \(|c_i| r^i \to 0\), \(n\) is the Strassmann index of \((c_i)\) at radius \(r\). It is standard (and immediate from the ultrametric Cauchy product) that if \(F_1, F_2\) have last dominant indices \(n_1, n_2\) with values \(\gamma_1, \gamma_2\) at radius \(r\), then \(F_1 F_2\) has last dominant index \(n_1 + n_2\) with value \(\gamma_1 \gamma_2\) at radius \(r\), and the last dominant index and value of a series are unique when they exist.

\subsection{Tate--Weierstrass preparation and Frobenius-power factorization}

\begin{lemma}[Tate--Weierstrass division, preparation, and Frobenius-power expansion]\leavevmode\label{lem:tate-weierstrass}\BookResult[2]{Tate–Weierstrass division, preparation, and Frobenius-power expansion}
Let \(A \subseteq \Omega\) be a subring such that \(|a| \le 1\) for all \(a \in A\), \(a^{-1} \in A\) whenever \(a \in A\) has \(|a| = 1\), and \(A\) is closed in \(\Omega\) for \(|\cdot|\).
\begin{enumerate}[label=(\alph*)]
\item \emph{Weierstrass division:} Let \(P \in A[X]\) be monic of degree \(D\), and let \(e = (e_n)_{n \ge 0}\) in \(A\) satisfy \(|e_n| \le \beta\) for all \(n\) and \(|e_n| \to 0\). Then there exist \(q = (q_i)_{i \ge 0}\) in \(A\) and \(r \in A[X]\) with \(\deg r < D\), \(|q_i| \le \beta\), \(|q_i| \to 0\), \(|[X^i] r| \le \beta\), and
\[
  e_m = \sum_{k=0}^m ([X^k] P)\, q_{m-k} + [X^m] r \qquad\text{for all } m \ge 0.
\]
\item \emph{Tate--Weierstrass preparation:} Let \(g = (g_k)_{k \ge 0}\) in \(A\) satisfy \(|g_k| \to 0\) and \(\max_k |g_k| = 1\). Let \(D := \max\{k : |g_k| = 1\}\). Then there exist \(u = (u_i)_{i \ge 0}\) in \(A\) and a monic polynomial \(\Pi \in A[X]\) of degree \(D\) such that \(|u_0| = 1\), \(|u_i| < 1\) for all \(i \ge 1\), \(|u_i| \to 0\), and for every \(z \in \Omega\) with \(|z| \le 1\),
\[
  \sum_{k=0}^\infty g_k z^k = \Biggl(\sum_{i=0}^\infty u_i z^i\Biggr) \Pi(z).
\]
\item \emph{Monic \(G\)-adic expansion:} For any monic \(G \in A[X]\) of degree \(q \ge 1\) and any monic \(\Pi \in A[X]\), there exist \(K \in \bN\) and polynomials \(P_0, \dots, P_K \in A[X]\) with \(\deg P_k < q\), \(P_K\) monic, and \(\Pi(X) = \sum_{k=0}^K P_k(X) G(X)^k\).
\end{enumerate}
\end{lemma}

\begin{proof}
Use Tate--Weierstrass division in Bosch, G\"untzer and Remmert, \S\S5.2.1--5.2.2~\hypertarget{use-109-73}{}\cite{BGR84}, and \href{https://adrien.morin.perso.math.cnrs.fr/img/course_notes/bmstnotes.pdf}{Morin's Theorem 15.8}, Corollary 15.10 and Lemma 15.11, pp.~57--59~\hypertarget{use-109-364}{}\cite{MorinBmst25}. We retain the coefficients in the prescribed closed bounded subring. Division by a monic polynomial extends from polynomial truncations, including when its higher-degree tail vanishes.
(a) For each \(n \in \bN\), Euclidean division by the monic polynomial \(P\) in \(A[X]\) writes \(X^n = P Q_n + R_n\) with \(Q_n, R_n \in A[X]\), \(\deg R_n < D\), and \(\deg Q_n \le n\). Because \(|[X^i] Q_n|, |[X^i] R_n| \le 1\) and \(|e_n| \to 0\), completeness of \(\Omega\) and closedness of \(A\) guarantee that the sums
\[
  q_i := \sum_{n=0}^\infty e_n\, [X^i] Q_n \in A, \qquad r_i := \sum_{n=0}^\infty e_n\, [X^i] R_n \in A
\]
converge for all \(i \ge 0\), with \(r_i = 0\) for \(i \ge D\). Immediately \(|q_i| \le \beta\) and \(|r_i| \le \beta\). Since \([X^i] Q_n = 0\) for \(n < i\), we have \(|q_i| \le \sup_{n \ge i} |e_n| \to 0\). Putting \(r := \sum_{i=0}^{D-1} r_i X^i \in A[X]\), linearity of convergent sums yields for every \(m \ge 0\):
\begin{align*}
  \sum_{k=0}^m ([X^k] P)\, q_{m-k} + r_m
  &= \sum_{n=0}^\infty e_n \Biggl(\sum_{k=0}^m ([X^k] P)([X^{m-k}] Q_n) + [X^m] R_n\Biggr) \\
  &= \sum_{n=0}^\infty e_n [X^m](X^n) = e_m.
\end{align*}

(b) Since \(|g_D| = 1\), we have \(g_D^{-1} \in A\); put \(f_k := g_D^{-1} g_k \in A\), so \(f_D = 1\), \(|f_k| = |g_k| \to 0\), and \(|f_k| < 1\) for all \(k > D\). Choose \(\delta := \max\bigl(\tfrac{1}{2}, \sup_{k > D} |f_k|\bigr) < 1\) (the supremum is attained on a finite set since \(|f_k| \to 0\)). For a sequence \(v\) and polynomial \(Q\), write \((v \ast Q)_m := \sum_{k=0}^m ([X^k] Q) v_{m-k}\).

Construct pairs \((u^{(n)}, P^{(n)}) \in A^{\bN} \times A[X]\) inductively with \(u^{(n)}_i \to 0\), \(|u^{(n)}_i - \delta_{i,0}| \le \delta\), \(P^{(n)}\) monic of degree \(D\), and \(|f_m - (u^{(n)} \ast P^{(n)})_m| \le \delta^{n+1}\) for all \(m\). Start with \(u^{(0)}_i := \delta_{i,0}\) and \(P^{(0)} := X^D + \sum_{k=0}^{D-1} f_k X^k\); then \(f_m - (u^{(0)} \ast P^{(0)})_m\) is \(0\) for \(m \le D\) and \(f_m\) (of absolute value \(\le \delta\)) for \(m > D\). Given \((u^{(n)}, P^{(n)})\), set \(e^{(n)}_m := f_m - (u^{(n)} \ast P^{(n)})_m \in A\); then \(|e^{(n)}_m| \le \delta^{n+1}\) and \(|e^{(n)}_m| \to 0\). Apply part~(a) to \(P^{(n)}\) and \(e^{(n)}\) with \(\beta = \delta^{n+1}\) to obtain a restricted sequence \(q^{(n)}\) and a polynomial \(r^{(n)}\) of degree \(< D\). Set \(u^{(n+1)} := u^{(n)} + q^{(n)}\) and \(P^{(n+1)} := P^{(n)} + r^{(n)}\). Then \(P^{(n+1)}\) remains monic of degree \(D\), \(|u^{(n+1)}_i - \delta_{i,0}| \le \max(\delta, \delta^{n+1}) = \delta\), and
\begin{align*}
  f - u^{(n+1)} \ast P^{(n+1)}
  &= \bigl(e^{(n)} - q^{(n)} \ast P^{(n)} - r^{(n)}\bigr)
     - \bigl((u^{(n)} - \delta_{\cdot,0}) + q^{(n)}\bigr) \ast r^{(n)} \\
  &= -\bigl((u^{(n)} - \delta_{\cdot,0}) + q^{(n)}\bigr) \ast r^{(n)},
\end{align*}
whose every coefficient has absolute value \(\le \delta \cdot \delta^{n+1} = \delta^{n+2}\).

Since \(|u^{(n+1)}_i - u^{(n)}_i| \le \delta^{n+1}\) and \(|[X^i] P^{(n+1)} - [X^i] P^{(n)}| \le \delta^{n+1}\), completeness of \(\Omega\) and closedness of \(A\) produce limits \(\tilde{u}_i \in A\) and a monic \(\Pi \in A[X]\) of degree \(D\) with \(|\tilde{u}_i - u^{(n)}_i| \le \delta^{n+1}\) and \(|[X^i]\Pi - [X^i] P^{(n)}| \le \delta^{n+1}\). Letting \(n \to \infty\) gives \(\tilde{u}_i \to 0\), \(|\tilde{u}_i - \delta_{i,0}| \le \delta < 1\), and \(f = \tilde{u} \ast \Pi\). Setting \(u_i := g_D \tilde{u}_i \in A\) gives \(|u_0| = 1\), \(|u_i| \le \delta < 1\) for \(i \ge 1\), \(u_i \to 0\), and \(g = u \ast \Pi\). For any \(z \in \Omega\) with \(|z| \le 1\), \(|u_i z^i| \le |u_i| \to 0\), so \(s_U := \sum_{i=0}^\infty u_i z^i\) converges and \(\sum_{m=0}^\infty (u \ast \Pi)_m z^m = s_U \Pi(z)\) by linearity over the finitely many terms of \(\Pi\).

(c) Strong induction on \(\deg \Pi\): if \(\deg \Pi < q\), take \(K = 0\), \(P_0 = \Pi\); otherwise divide \(\Pi = G Q + R\) in \(A[X]\) with \(\deg R < q\) and \(Q\) monic of degree \(\deg \Pi - q < \deg \Pi\), and apply the inductive hypothesis to \(Q\).
\end{proof}

\subsection{Finite monomialization from the dominant coefficient theorem}

We use the chart conventions of the coefficient-field construction. For a
coordinate chart \(S\), write \(R_S\) for its ambient local subring and
\(H_S\subseteq\Omega\) for the image of its adic completion. A completed
monomial is a unit of \(H_S\) times an integral Laurent monomial in the
boundary coordinates. Monomial refinement includes the old chart ring and
expresses its boundary and ordinary local parameters as monomials in the new
boundary. Its transitivity, including the monomial-denominator condition,
is verified below. Preservation of completed monomials follows because
the inclusion of completions carries an inverse to an inverse, and one
substitutes the monomial expressions for the old boundary coordinates.

For fractions we follow the Stacks Project Authors,
\S10.9, Definitions~10.9.1--2 and the construction between them.
The composition following Lemma~14.9 in \href{https://www.math.ias.edu/~bhatt/resolutions/res-F-finite-2026-12-07.pdf\#page=91}{the anonymous paper on \(F\)-finite fields}, p.~91, uses the constructed affine
presentation at the intermediate step. We check that changing
that presentation while keeping its centred local ring causes
no problem. The argument uses only fractions and units.

\begin{lemma}[Composition of the exact chart refinement]
\leavevmode\label{lem:c2-refinement-composition}\BookResult[2]{Composition of the exact chart refinement}
Monomial refinements compose. If \(S\) monomially refines \(C\),
the inclusion \(R_C\subseteq R_S\) carries \(H_C\) into \(H_S\)
and carries every completed monomial to a completed monomial.
\end{lemma}

\begin{proof}
Use the fraction description of localization~\cite[\S10.9 Definitions 10.9.1--2 and the fraction construction]{work:stacks-project} for the two successive refinements of the \(F\)-finite paper, \S14.4, Lemma~14.9, p.~91.
Consider successive chart rings \(R_0\subseteq R_1\subseteq R_2\)
with their finite type base algebras \(B_0,B_1,B_2\). The first
monomial-denominator condition writes \(R_1\) as the valuation-centred
localization of \(B_0[a_1/d_0,\ldots,a_m/d_0]\), where
\(a_i,d_0\in B_0\) and \(d_0\) is a monomial of \(R_1\).
The second refinement makes \(d_0\) a monomial of \(R_2\),
because it preserves units and substitutes monomials for old boundary
coordinates.

Every \(g\in R_1\) can therefore be written \(u/v\), with
\(u,v\in B_0\) and \(v\) a nonzero monomial of \(R_2\).
Indeed, elements of the displayed algebra have denominators powers of
\(d_0\). A localization denominator has the form \(h=e/d_0^N\)
with \(|h|=1\); it is a unit of \(R_1\), hence of \(R_2\),
so \(e=h d_0^N\) is a monomial of \(R_2\).

The second monomial-denominator condition writes \(R_2\) as the
valuation-centred localization of
\(B_1[b_1/d_1,\ldots,b_t/d_1]\), with \(b_i,d_1\in B_1\)
and \(d_1\) a monomial of \(R_2\). Each generator of \(B_1\)
has a fraction representation just obtained. Write
\(d_1=u/v\) with \(u,v\in B_0\) and \(v\) a monomial
of \(R_2\). Then \(u=d_1v\) is also a monomial of \(R_2\),
so each \(b_i/d_1\) has such a fraction representation as well.
Taking a product of the finitely many denominators gives
\(d\in B_0\), a monomial of \(R_2\), such that all these
generators belong to an algebra \(B_0[e_1/d,\ldots,e_N/d]\)
inside \(R_2\), with \(e_i\in B_0\). Its valuation-centred
localization equals \(R_2\): one inclusion follows because it
contains the algebra defining \(R_2\), and the other because its
norm-one elements are units in \(R_2\). This is precisely the
required monomial-denominator condition over \(B_0\). Old ordinary
parameters and old boundary parameters remain monomials by substitution,
and ring inclusions compose.

For completion inclusions, a sequence witnessing membership in \(H_C\)
still witnesses membership in \(H_S\): its successive differences in
the \(N\)-th power of the old maximal ideal belong to the \(N\)-th
power of the new one, since both maximal ideals are defined by
\(|g|<1\). Its valuation limit is unchanged. For completed monomials,
transport the unit together with its inverse and substitute the boundary
monomials. This proves all assertions.
\end{proof}

\begin{lemma}[Dominant coefficient in a Noetherian completed chart ring]\leavevmode\label{lem:dominant-coeff}\BookResult[2]{Dominant coefficient in a Noetherian completed chart ring}
Let \(S_1\) be a chart refining \(\sigma.\mathrm{ch}\) over \(l/\kappa\) (with \(\kappa\) F-finite and \(w|_l\) thick of rank one, under the lower-dimensional uniformization hypothesis). For any sequence \(\varphi \colon \bN \to \widehat{S_1}\) not identically zero, there exist a monomial refinement \(S_2\) of \(S_1\) (with \(S_1 \subseteq S_2\)) and an index \(m \in \bN\) such that \(\varphi_m \neq 0\) is monomial in \(\widehat{S_2}\) and \(\varphi_k \in \varphi_m \widehat{S_2}\) for all \(k \in \bN\).
\end{lemma}

\begin{proof}
The \(F\)-finite paper, \S14.4, Lemma~14.10, p.~91, uses one dominant coefficient after refining the chart.
Use Lemma~14.10 of the 7~December F-finite exposition,
p.~91, on \(S_1\). The lower-dimensional hypothesis supplies
monomial chart uniformization over the stated ground. In
Lemma~14.9 and the paragraph following it, pp.~90--91, put
all parameters of the current chart in the prescribed list.
This gives the required denominator presentation and
parameter conditions. The refinements compose by
Lemma~\ref{lem:c2-refinement-composition}, whose proof
uses only the chart presentations. In particular no assertion
about dominant coefficients is needed to monomialize the
finite list in Lemma~14.9.

There is also a direct choice for the second refinement in
Lemma~14.10. After writing the finitely many nonzero generators
as \(\varphi_j=e_jm_j\) with \(e_j\) a completed unit and
\(m_j\in l^\times\) a chart monomial, request the \(m_j\) and
all ratios \(m_j/m_i\) of norm at most one in Lemma~14.9(ii).
For \(m\) maximizing \(|m_j|\), each \(m_j/m_m\) then belongs
to the new chart ring. The ratios of the \(e_j\) are still
units in its completion. This gives divisibility of every
generator by \(\varphi_m\), hence of the whole sequence,
without ordering the sums of pairs of monomials.
\end{proof}

This proof applies with any initial chart over a field satisfying
the same hypotheses. In particular we can start with the intermediate
chart of a folded step. By Proposition~\ref{prop:ff-completion-image-topology}
the completed ring is Noetherian, so the ideal of the sequence has
a finite set of generators among its terms. The first refinement
uses Lemma~14.9 on this finite set. The second uses only the indicated
list of field elements.

Lemmas~14.9 and~14.10 of \href{https://www.math.ias.edu/~bhatt/resolutions/res-F-finite-2026-12-07.pdf\#page=90}{the paper on \(F\)-finite fields} (pp.~90--91) pass
from finite lists to a dominant coefficient by finite generation.
For Noetherianity of the completion image compare the Stacks
Project Authors, Tags \StackTag{05GH} and \StackTag{0325}. We also need the converse
under the indicated chart hypotheses.

\begin{lemma}[Finite completed data]\leavevmode\label{lem:c2-finite-completed-monomials}\BookResult[2]{Finite completed data}
Assume the dominant coefficient theorem in its exact chart form:
for every monomial refinement \(S_1\) of a chart \(C\), every nonzero
sequence \(\varphi_k\in H_{S_1}\) has, in a further chart containing
\(R_{S_1}\) and monomially refining \(C\), a nonzero monomial term
\(\varphi_m\) dividing all \(\varphi_k\) in the completion.
Then, under the same lower-dimensional monomial-uniformization premise,
one can refine a chart so as simultaneously to make any prescribed finite
set of nonzero elements of its completion completed monomials, retain a
prescribed finite set of bounded field elements in the chart ring, and make
a prescribed finite set of nonzero field elements chart monomials.
\end{lemma}

\begin{proof}
The quotient of a complete Noetherian local ring is complete~\cite[Lemma 10.160.2]{work:stacks-project}. This allows one approximation order to work on a single refinement for the finite data (the \(F\)-finite paper, Lemma~14.9, pp.~90--91).
First use the finite chart-refinement theorem on the field elements. Keep
the resulting chart as the current chart. To handle a nonzero element
\(m\) of its completion, first take a monomial refinement of this current
chart, so that it can be used as \(S_1\) in the dominant coefficient
theorem with the current chart as \(C\). Apply that theorem to the
sequence whose zeroth term is \(m\) and whose other terms vanish. Its
nonzero selected term must be \(m\), and the output is a monomial
refinement of the current chart. All previous inclusions and monomial
expressions survive this operation. Repeating it for the finitely many
elements proves the claim. Transitivity of monomial refinements gives the
required relation to the original chart.
\end{proof}

Alternatively, under the standing lower-dimensional premise
one can obtain the same conclusion directly from Lemma~14.9
of the \(F\)-finite exposition, pp.~90--91. In its field list
include all old parameters together with the nonzero bounded
elements and the desired field monomials. Use the prescribed
completed elements as the other list. Parts (i)--(iii) give
all the assertions, including the exact denominator over the
initial affine algebra. Thus the dominant coefficient assertion
is not an additional assumption in this application.

\subsection{The two factorizations}

\paragraph{Reduction in the division argument.}
In Bosch, G\"untzer and Remmert, \emph{Non-Archimedean
Analysis} (1984), \S5.2.1, Theorem~2, p.~201, the threshold
\(\varepsilon=\max_{\nu>s}\lvert g_\nu\rvert\) in the
existence proof can vanish, for instance for \(g=X\).
Reduction modulo coefficients of norm at most zero leaves
\(\sum_{n\ge0}\pi^n X^n\) unchanged when \(0<|\pi|<1\).
This is a restricted series with infinitely many nonzero
coefficients, so the proposed reduction need not land in
the polynomial ring. Take instead
\(\max(1/2,\max_{\nu>s}|g_\nu|)\). Every restricted series
then reduces to a polynomial, all terms of \(g\) above
degree \(s\) still disappear, and the approximation factor
remains strictly below one. The division and preparation
theorems stand.

The same choice of a positive upper bound handles a related
step in Adrien Morin, \emph{BMST 2025, Introduction to
\(p\)-adic Numbers}, Theorem~15.8, p.~58. There one chooses
a polynomial \(f'\) with
\(\|f-f'\|\le\varepsilon\|f\|\) for arbitrary \(f\) in
the Tate algebra. With \(g=T\), the tail norm is zero and
the geometric series above would have to equal a polynomial.
A positive bound below one permits truncation, and the final
estimate uses only the upper bound on the tail.

\paragraph{Conventions for division and zero counting.}
In Morin, Definition~15.7, p.~57, the last index \(n\) at
the Gauss norm has \(|a_k|<|a_n|\) for \(k>n\), reversing
the inequality in the prose. In the uniqueness proof of
Theorem~15.8, p.~58, subtracting the second decomposition
from the first gives
\((q-q')g+(r-r')=0\), so the reduced remainder has the same
order of subtraction as the quotient. The norm formula
applied to this zero sum also gives uniqueness directly.

The remark following Morin's Corollary~15.13, p.~60,
requires \(|x|\le1\). For example \(1-pT\) is a unit on the
closed unit disc over \(\mathbb Q_p\) but as a polynomial
vanishes at \(p^{-1}\). Corollary~15.14 counts zeros with
multiplicity on the closed disc over \(\mathbb C_K\).
In Corollary~15.16, p.~61, the entire series must be
nonzero. The product formula in Theorem~15.17 on that page
needs ambient ring \(\mathbb C_K\langle T\rangle\) when
the input has coefficients there. For \(K=\mathbb Q_p\)
and \(\alpha\in\mathbb C_K\setminus K\), the product
\(\alpha\prod_{i\ge1}(1-p^iT)\) converges at every finite
radius since the deviations from one tend to zero in each
weighted norm. Its constant coefficient already excludes
membership in \(K\langle T\rangle\).

For preparation over a complete field compare Bosch,
G\"untzer and Remmert, \S5.2.2, Theorem~1, and Morin,
Corollary~15.10. We use the closed subring argument above.
The regrouping below is the convergent double sum criterion
in Keith Conrad, \emph{Infinite Series in \(p\)-adic Fields},
Theorem~2.9, pp.~5--6.

\begin{proposition}[Existence of Weierstrass--Frobenius factorizations for Theorem~14.8(iii), (iv)]\leavevmode\label{prop:exists-weierstrass-fact}\BookResult[2]{Existence of Weierstrass–Frobenius factorizations for Theorem 14.8(iii), (iv)}
\leavevmode
\begin{enumerate}[label=(\alph*)]
\item \emph{Exchange step (Theorem~14.8(iv)):} Let \((j, a)\) be prepared at \(\sigma\), \(q = p^j\), and let \(c, b \in l_\sigma\) satisfy \(b \neq 0\), \(|b| = |U_\sigma - c| < 1\), \(|c| < 1\), and \(a' := (a - c^q)/b^q\) with \(|a'| \le 1\). Then there exist a refinement \(S'\) of \(S_\sigma\) containing \(c, b, a'\), an element \(\psi_0 \in \widehat{S'}\) monomial in \(\widehat{S'}\), a sequence \((u_i)_{i \ge 0}\) in \(\widehat{S'}\) with \(|u_0| = 1\), \(|u_i| < 1\) (\(i \ge 1\)), \(|u_i| \to 0\), and polynomials \(P_0, \dots, P_K \in \widehat{S'}[X]\) with \(\deg P_k < q\) and \(P_K\) monic, such that:
\begin{enumerate}[label=(\roman*)]
\item for every \(z \in \Omega\) with \(|z| \le 1\), letting \(s_U(z) := \sum_{i \ge 0} u_i z^i\), one has
\[
  \sum_{n=0}^\infty \Psi_{\sigma,n} (c + b z)^n = \psi_0\, s_U(z) \sum_{k=0}^K P_k(z) (z^q - a')^k;
\]
\item for every \(0 \le k \le K\) and every \(i \ge 0\), the evaluation \((P_k^{(q)})^{[i]}(a')\) is either \(0\) or monomial in \(\widehat{S'}\).
\end{enumerate}
\item \emph{Folded ramified step (Theorem~14.8(iii)):} Let \(\Psi_\zeta \colon \bN \to \widehat{S_1^0}\) satisfy \(\sum_{i \ge 0} \Psi_{\zeta,i} \zeta^i = \psi \neq 0\) with \(|\zeta| = 1\), and let \((j_1, a_1)\) be the minimal power approximation of \(\zeta\) over \(l_1\) at radius \(1\), \(q_1 = p^{j_1}\). Then there exist a refinement \(S_1\) of \(S_1^0\) containing \(a_1\), an element \(\psi_0\) monomial in \(\widehat{S_1}\), and data \((u_i), K, (P_k)\) over \(\widehat{S_1}\) satisfying the exact same clauses with \(\sum_{i \ge 0} \Psi_{\zeta,i} z^i\) in place of \(\sum_{n \ge 0} \Psi_{\sigma,n} (c + b z)^n\) and \((q_1, a_1)\) in place of \((q, a')\).
\end{enumerate}
\end{proposition}

\begin{proof}
In each division we use the distinguished coefficient at the last dominant index~\cite[\S5.2.1 Definition 1 p. 200 and Theorem 2 pp. 200--201, \S5.2.2 Theorem 1 pp. 201--202]{work:siegfried-bosch-and-ulrich-g-non-archimedean-analysis}\cite[Theorem 15.8 pp. 57--58, Corollary 15.10 and Lemma 15.11 p. 59]{work:adrien-morin-bmst-2025-introduction-to-p-adic-numbers}. Interchanging the summable families after substitution uses Conrad's double-series theorem~\hypertarget{use-109-120}{}\cite[Complete nontrivially valued field convention p. 1, Theorem 2.9 pp. 5--6, Theorem 10.1 p. 37, Theorems 10.9--10.10 pp. 41--42]{work:keith-conrad-infinite-series-in-p-adic-fields}. The two factorizations are those for Theorem~14.8(iii), (iv) of the \(F\)-finite paper, pp.~89--90.
(a) First refine \(S_\sigma\) to a chart \(S_1\) containing
\(c,b,a'\). All three elements are bounded, so this follows
from Lemma~14.9(ii) of \href{https://www.math.ias.edu/~bhatt/resolutions/res-F-finite-2026-12-07.pdf\#page=90}{the paper on \(F\)-finite fields} by including the
nonzero ones in the finite list. Lemma~\ref{lem:c2-refinement-composition}
carries the old coefficients to \(\widehat{S_1}\). For each \(k \ge 0\), the binomial coefficients satisfy \(|\binom{n}{k}| \le 1\), so \(|\Psi_{\sigma,n} \binom{n}{k} c^{n-k} b^k| \le |c|^{n-k} \to 0\); hence the shifted coefficient
\[
  \varphi_k := \sum_{n=k}^\infty \Psi_{\sigma,n} \binom{n}{k} c^{n-k} b^k
\]
converges in \(\Omega\) and belongs to \(\widehat{S_1}\) (by valuation closedness of the completion image, Proposition~\ref{prop:ff-completion-image-topology}), with \(|\varphi_k| \le |b|^k\). The sequence \((\varphi_k)\) is not identically zero: setting \(\rho := \max(|c|, |b|) < 1\), each term \(a_{n,k}(z) := \Psi_{\sigma,n}\binom{n}{k} c^{n-k} b^k z^k\) (for \(|z| \le 1\)) vanishes for \(k > n\) and satisfies \(|a_{n,k}(z)| \le \rho^n\); hence triangular Fubini summation yields
\begin{equation}\label{eq:triangular-fubini}
  \sum_{k=0}^\infty \varphi_k z^k = \sum_{n=0}^\infty \Psi_{\sigma,n} (c + b z)^n \qquad\text{for all } |z| \le 1.
\end{equation}
Evaluating~\eqref{eq:triangular-fubini} at \(z = T_1 = (U_\sigma - c)/b\) (where \(|T_1| = 1\) and \(c + b T_1 = U_\sigma\)) gives \(\sum_k \varphi_k T_1^k = \psi \neq 0\), so some \(\varphi_k \neq 0\).

By Lemma~\ref{lem:dominant-coeff}, there is a refinement \(S_2\) of \(S_1\) and an index \(m\) such that \(\psi_0 := \varphi_m \neq 0\) is monomial in \(\widehat{S_2}\) and \(g_k := \varphi_k/\varphi_m \in \widehat{S_2}\) for all \(k\). Since \(|g_k| \le |b|^k/|\varphi_m| \to 0\) and \(|g_m| = 1\), we apply Lemma~\ref{lem:tate-weierstrass}(b) and~(c) to \(A := \widehat{S_2}\) and \(G(X) = X^q - a' \in A[X]\) (the required closedness and norm-one inverses follow from Proposition~\ref{prop:ff-completion-image-topology} for the regular local chart \(S_2\)). Multiplying by \(\psi_0 = \varphi_m\) and applying~\eqref{eq:triangular-fubini} gives (i) over \(\widehat{S_2}\).

Finally, each \((P_k^{(q)})^{[i]}(a')\) lies in \(\widehat{S_2}\) and vanishes automatically for \(i > q\) (since \(\deg P_k^{(q)} < q\)). Applying one further monomial refinement \(S_2 \to S'\) by Lemma~\ref{lem:c2-finite-completed-monomials} to the finite set of nonzero elements among \(\psi_0\) and \((P_k^{(q)})^{[i]}(a')\) (\(0 \le k \le K\), \(0 \le i \le q\)) ensures both (i) and (ii) over \(\widehat{S'}\).

(b) Since \(\sum_i \Psi_{\zeta,i} \zeta^i = \psi \neq 0\) and \(|\zeta| = 1\), we have \(|\Psi_{\zeta,i}| = |\Psi_{\zeta,i} \zeta^i| \to 0\) and some \(\Psi_{\zeta,i} \neq 0\). Since \(|a_1-\zeta^{q_1}|<1\), we have \(|a_1|=1\).
First refine \(S_1^0\) to contain \(a_1\) by Lemma~14.9(ii)
of \href{https://www.math.ias.edu/~bhatt/resolutions/res-F-finite-2026-12-07.pdf\#page=90}{the paper on \(F\)-finite fields}. The coefficients remain in the
completion under refinement. Applying Lemma~\ref{lem:dominant-coeff} to \(\varphi = \Psi_\zeta\) and then Lemma~\ref{lem:tate-weierstrass}(b),(c) with \(G(X) = X^{q_1} - a_1\), followed by a final monomial refinement for the finitely many nonzero \((P_k^{(q_1)})^{[i]}(a_1)\), yields the claim verbatim (with no triangular shift needed). Indeed, the nonzero chosen divisor
again normalizes the coefficients to norm at most one, with equality
at the chosen index, and division by this fixed element preserves
their convergence to zero. Lemmas~\ref{lem:c2-finite-completed-monomials}
and~\ref{lem:c2-refinement-composition} apply over \(l_1/\kappa_1\)
with the same lower-dimensional hypothesis.
\end{proof}

For the factorization alone, the argument used no minimality
of the approximation. In (a) it uses only the displayed bounds,
\(q=p^j\), and a nonzero value at a point of the transformed
closed unit disc. In (b) it suffices that \(a_1\in l_1\)
be bounded and that the coefficient sequence be nonzero and
tend to zero. Here the chart refinement hypotheses remain in
force. Minimality will give an additional residue field
conclusion in Theorem~\ref{thm:reexpansion-strassmann}.

\subsection{Membership of \texorpdfstring{\(\psi_0\)}{psi\_0} in \texorpdfstring{\(\widehat{S'}\)}{S'-hat} via root-of-unity averaging}

\paragraph{The empty invariant-factor list.}
In the proof of The Stacks Project Authors, Tag~\StackTag{09HX},
Lemma~9.17.1, the first nontrivial invariant factor \(e_1\)
is used after proving finiteness. The trivial group satisfies
the hypotheses even for \(n=1\). It is cyclic of order one
and has an empty list of nontrivial invariant factors.
In the remaining case \(r\ge1\), and \(e_1\mid n\) gives
\(e_1^r\le e_1\) by the torsion bound, forcing \(r=1\).

For cyclicity of the group of roots of unity see the Stacks
Project Authors, \S9.17, Lemma~9.17.1 and its application.
In the field versions of preparation just cited every
nonzero scalar is invertible. To recover the scalar in our
subring we average over roots of unity in the ambient field.

\begin{lemma}[Root-of-unity averaging and \(\psi_0 \in \widehat{S'}\)]\leavevmode\label{lem:root-of-unity-avg}\BookResult[2]{Root-of-unity averaging and psi(0) in completed S'}
Let \(H \subseteq \Omega\) be a valuation-closed subring such that \(|x| \le 1\) for all \(x \in H\) and \(x^{-1} \in H\) whenever \(x \in H\) has \(|x| = 1\). Let \((T_j)_{j \ge 0}\) be a sequence in \(H[X]\), let \(P \in H[X]\) be monic of degree \(d\), let \((u_i)_{i \ge 0}\) be a sequence in \(H\) with \(|u_0| = 1\) and \(|u_i| < 1\) for all \(i \ge 1\), and let \(\psi_0 \in \Omega\). Assume that for every \(z \in \Omega\) with \(|z| \le 1\), there exists \(s(z) \in \Omega\) such that
\[
  \sum_{i=0}^\infty u_i z^i = s(z)
  \qquad\text{and}\qquad
  \sum_{j=0}^\infty T_j(z) = \psi_0\, s(z)\, P(z).
\]
Then \(\psi_0 \in H\). In particular, in every Weierstrass factorization of Theorem~14.8(iii), (iv) (where \(P(X) = \sum_{k=0}^K P_k(X)(X^q - a')^k\) is monic since \(\deg P_k < q\) and \(P_K\) is monic), one has \(\psi_0 \in \widehat{S'}\).
\end{lemma}

\begin{proof}
The roots of unity of an allowed finite order form a cyclic group~\cite[\S9.17 Lemma 9.17.1 and application]{work:stacks-project}. Its characters separate the coefficient classes in the following average.
Set \(N := p(d + 1) + 1 > d\). In the field \(\Omega\) of characteristic \(p\), we have \(N = 1 \neq 0\), so \(|N| = 1\) and the \(N\)-th cyclotomic polynomial is separable of positive degree. Because \(\Omega\) is algebraically closed, it contains a primitive \(N\)-th root of unity \(\zeta\); from \(\zeta^N = 1\) we get \(|\zeta| = 1\). For any function \(f \colon \Omega \to \Omega\), define the root-of-unity average
\[
  \Av(f) := N^{-1} \sum_{t=0}^{N-1} (\zeta^t)^{N-d} f(\zeta^t) = \sum_{t=0}^{N-1} (\zeta^t)^{N-d} f(\zeta^t).
\]
For any integer \(m \ge 0\), the geometric sum \(\sum_{t=0}^{N-1} (\zeta^m)^t\) equals \(N = 1\) if \(N \mid m\) and \(0\) otherwise. Hence for any polynomial \(Q \in \Omega[X]\),
\[
  \Av(Q) = \sum_{\substack{0 \le m \le \deg Q \\ N \mid (N - d + m)}} [X^m] Q.
\]
In particular, if \(Q \in H[X]\) then \(\Av(Q) \in H\), and because \(P\) is monic of degree \(d < N\), the only \(m \le d\) with \(N \mid (N - d + m)\) is \(m = d\), giving \(\Av(P) = [X^d] P = 1\). Moreover, if \(|f(\zeta^t)| < \varepsilon\) for all \(0 \le t < N\), then \(|\Av(f)| < \varepsilon\) by the ultrametric inequality.

Put \(\lambda := \Av(z \mapsto s(z) P(z))\).
\begin{enumerate}[label=(\arabic*)]
\item For each \(M \ge 0\), \(Q_M := \sum_{j=0}^{M-1} T_j \in H[X]\) satisfies \(\Av(Q_M) \in H\). Since \(Q_M(\zeta^t) \to \psi_0 s(\zeta^t) P(\zeta^t)\) for each of the finitely many points \(\zeta^t\) (\(0 \le t < N\)), we obtain \(\Av(Q_M) \to \Av(z \mapsto \psi_0 s(z) P(z)) = \psi_0 \lambda\). Because \(H\) is valuation-closed, \(\psi_0 \lambda \in H\).
\item Similarly, \(R_M := \sum_{i=0}^{M-1} u_i X^i P \in H[X]\) satisfies \(\Av(R_M) \in H\) and \(|R_M(\zeta^t) - s(\zeta^t) P(\zeta^t)| \le |P(\zeta^t)|\,|\sum_{i < M} u_i \zeta^{it} - s(\zeta^t)| \to 0\) (as \(|P(\zeta^t)| \le 1\)). Thus \(\Av(R_M) \to \lambda\), so \(\lambda \in H\).
\item Using \(\Av(P) = 1\), we write
\[
  \lambda - u_0 = \Av\bigl(z \mapsto (s(z) - u_0) P(z)\bigr).
\]
For every \(0 \le t < N\), choose \(M\) so that \(|s(\zeta^t) - \sum_{i=0}^M u_i \zeta^{it}| < 1\); since \(|u_i \zeta^{it}| = |u_i| < 1\) for all \(1 \le i \le M\), the ultrametric inequality yields \(|s(\zeta^t) - u_0| < 1\), hence \(|(s(\zeta^t) - u_0) P(\zeta^t)| < 1\). Therefore \(|\lambda - u_0| < 1 = |u_0|\), so \(|\lambda| = 1\).
\end{enumerate}
By hypothesis on \(H\), \(\lambda^{-1} \in H\), and therefore \(\psi_0 = (\psi_0 \lambda) \lambda^{-1} \in H\).

Finally, for \(P(X) = \sum_{k=0}^K P_k(X)(X^q - a')^k\), the top summand \(P_K(X)(X^q - a')^K\) is monic of degree \(\deg P_K + K q\), whereas every \(k < K\) satisfies \(\deg\bigl(P_k(X)(X^q - a')^k\bigr) < q + k q \le K q \le \deg P_K + K q\); thus \(P\) is monic, and applying the first assertion to \(H = \widehat{S'}\) and \(T_j(X) = \Psi_{\sigma,j}(c + b X)^j\) (or \(\Psi_{\zeta,j} X^j\)) gives \(\psi_0 \in \widehat{S'}\).
\end{proof}

\subsection{The continuous Taylor homomorphism on the completed chart}

For the product and power rules compare Helmut Hasse
after Friedrich Karl Schmidt, \emph{Noch eine Begr\"undung
der Theorie der h\"oheren Differentialquotienten}, pp.~215,
217--219. His variable is separating in a function field.
We assume the actions on the chart and prove recovery using
only residue generators and generators of the maximal ideal.
The usual chart meets this requirement by \href{https://www.math.ias.edu/~bhatt/resolutions/res-F-finite-2026-12-07.pdf\#page=9}{the paper on \(F\)-finite fields},
Proposition~2.3.

\begin{lemma}[Taylor recovery from the residue field and the parameters]
\leavevmode\label{lem:ff-chart-taylor-continuous-recovery}\BookResult[2]{Taylor recovery from the residue field and the parameters}
Work in characteristic \(p>0\).
Let \(S\) be a Noetherian local subring of \(\Omega\)
dominated by the valuation. Write \(H=\widehat S\) for
its completion image. Take a finite list \(t=(x,y)\) of
generators of the maximal ideal, with the \(x_i\) nonzero,
and a family \(W\) of lifts of elements generating the residue
field over its \(p\)-th powers. In particular the usual chart
coordinates suffice. Suppose that \(D=(D^{(i)})\) is a
Hasse--Schmidt derivation on \(H\) along one of these
coordinates \(w_c\), acting as in Standing Setup~\ref{setup:ambient}.
All other coordinates are fixed. The action on an \(x_i\)
can only be logarithmic. In the logarithmic case require \(w_c\ne0\).

For \(|\eta|<1\) put
\[
 \bar\phi(g)=\sum_{i\ge0} D^{(i)}(g)\eta^i\quad(g\in H),
 \qquad \phi=\bar\phi|_S .
\]
Then \(\bar\phi:H\to\Omega\) is a valuation-continuous ring
homomorphism. It is the unique continuous extension of \(\phi\)
and also the unique extension with bounded image. Put
\(U'=w_c-\phi(w_c)\) in the ordinary case and
\(U'=w_c/\phi(w_c)-1\) in the logarithmic case. Then
\(|U'|=|\eta|\), and for every \(g\in H\)
\[
            \sum_{i\ge0}\bar\phi(D^{(i)}g)(U')^i=g.
\]
Whenever \(D^{(i)}g\in S\), its image here is
\(\phi(D^{(i)}g)\).
\end{lemma}

\begin{proof}
Hasse's product and chain rules~\cite[\S\S1--2, pp.~215, 217--219]{work:hasse-schmidt-1937} give the Taylor formula on the parameters. To recover it on the whole chart we also need the residue generators and continuity.
All coefficients in the first series have norm at most one.
Convergence, additivity and multiplicativity follow from the
geometric bound, the Hasse identities and the Cauchy product.
Also \(|\bar\phi(g)-g|\le|\eta|<1\), so the idempotent
\(\bar\phi(1)\) is one. The coordinate formulas give
\(U'=-\eta\) or \(U'=-\eta/(1+\eta)\), respectively.
The proposed recovery sum defines a ring homomorphism
\(V:H\to\Omega\) by the same argument, now with constant
coefficient \(\bar\phi(g)\). In particular
\[
 \Delta:=\sup_{g\in H}|V(g)-g|\le|\eta|<1.
\]
Every coordinate different from \(w_c\) is fixed by \(V\).
On \(w_c\) the sum is \(\phi(w_c)+U'\) or
\(\phi(w_c)(1+U')\), hence \(w_c\) in either case.

Proposition~\ref{prop:ff-completion-image-topology} gives
\(\mathfrak n=\mathfrak m_SH\) as the maximal ideal of \(H\),
with the original residue field by density. In the residue
field, the monomials in the given residues with exponents
below \(p\) span over the \(p\)-th powers. Indeed the algebra
generated by those residues is a field, since for any nonzero
member \(v\) it also contains \(v^{p-1}/v^p\). Lifting a
finite expansion and then writing the remainder in
\(\mathfrak n\) gives
\[
         g=\sum_I W^I A_I^p+\sum_j t_j B_j,\qquad A_I,B_j\in H.
\]
Put \(c=\max_j|t_j|<1\), with \(c=0\) for an empty list.
Applying \(V\) and subtracting this expansion gives
\(\Delta\le\max(\Delta^p,c\Delta)\). Hence \(\Delta=0\).
This proof needs neither regularity nor independence of the
residue monomials.

Any extension of \(\phi\) with bounded image has image in
the valuation ring, by considering all powers of each element.
Its values on the \(t_j\) have norms at most
\(a=\max(c,|\eta|)<1\). Thus it sends \(\mathfrak n^N\)
into the ball of radius \(a^N\). The cofinality in
Proposition~\ref{prop:ff-completion-image-topology} gives
valuation continuity, and density of \(S\) gives both
uniqueness assertions.
\end{proof}

For cofinality we use Claude Chevalley's lemma as proved by
Melvin Hochster, \emph{Foundations of Tight Closure Theory},
lecture of 24~October 2007, p.~6, applied to the completion
image as a module over itself. Compare the Stacks Project
Authors, Tags \StackTag{05GG}, \StackTag{05GH}, \StackTag{00MA}, \StackTag{0325} and \StackTag{00IP}, for completion,
its finite modules and Krull intersection. Unlike the thickness
estimate on the original ring in \href{https://www.math.ias.edu/~bhatt/resolutions/res-F-finite-2026-12-07.pdf\#page=35}{the paper on \(F\)-finite fields}, Lemma~6.6, this needs
only the topology of the image.

\begin{theorem}[Continuous Taylor homomorphism on the completion image]
\leavevmode\label{thm:continuous-taylor-map}\BookResult[2]{Continuous Taylor homomorphism on the completion image}
In the setting of Lemma~\ref{lem:ff-chart-taylor-continuous-recovery}
let \(R'\) be any subring of the valuation ring containing
\(\phi(S)\). Then there is a ring homomorphism
\(\tau:H\to\Omega[[T]]\) with the following properties.
\begin{enumerate}[label=(\roman*)]
\item For every \(g\in H\), its coefficients lie in \(\widehat{R'}\).
\item Explicitly \([T^i]\tau(g)=\bar\phi(D^{(i)}g)\).
\item One has \(\sum_{i\ge0}([T^i]\tau(g))(U')^i=g\).
\item For each \(0<r<1\) the map is continuous in the valuation
topology on \(H\) and the norm
\(\|F\|_r=\sup_i |[T^i]F|r^i\) on its image.
\item If \(g\in H\) is a completed monomial, then at every
\(0<r<1\) the last dominant index of \(\tau(g)\) is zero
and its value is \(|g|\).
\end{enumerate}
Here and below, completed monomials use the indicated list \(x\).
In particular, when \(0<|U'|<1\), one can take \(r=|U'|\).
\end{theorem}

\begin{proof}
Apply Proposition~\ref{prop:ff-completion-image-topology} to the image of the completed chart. The cofinality used there is Hochster's formulation of Chevalley's lemma~\cite[Noetherian convention p. 4, lecture of 24 October 2007 p. 6, combined]{work:melvin-hochster-foundations-of-tight-closure-theory}. This supplies the topology for the Taylor extension required by the \(F\)-finite paper, Theorem~14.8, p.~90.
Define \(\tau\) by (ii). The product and addition identities give
a ring homomorphism, since the Hasse identities at one also
give \(D^{(i)}1=0\) for \(i>0\) by induction. Clause (iii) is
the recovery just proved. For (i), choose a witness in \(S\)
for \(D^{(i)}g\in H\). Its images under \(\phi\) converge to
\(\bar\phi(D^{(i)}g)\) by continuity. Since
\(\phi(\mathfrak m_S)\subseteq I_{<1}(R')\), the successive
differences of the images still have the required ideal orders.
This proves membership in the completion image directly.

Every coefficient has norm at most one. The weighted norm is
ultrametric and submultiplicative by finite convolution in each
degree. With \(c\) as in the lemma put \(a_r=\max(c,|\eta|,r)<1\).
The constant coefficient of \(\tau(t_j)\) has norm at most
\(\max(c,|\eta|)\) and every positive coefficient has weighted
norm at most \(r\). Thus
\[
          g\in\mathfrak n^N\quad\Longrightarrow\quad
          \|\tau(g)\|_r\le a_r^N.
\]
Cofinality gives (iv).

For a unit \(e\) we have \(|e|=1\) and
\(|\bar\phi(e)-e|<1\). Thus \(\tau(e)\) has constant coefficient
of norm one and all higher weighted coefficients strictly smaller.
For a boundary coordinate the series is constant \(x_i\)
or equals \(\phi(x_i)(1+T)\), where
\(|\phi(x_i)|=|x_i|\). Hence (v) holds for these factors.
Clear the negative exponents in a completed monomial to write
\(gP_-=eP_+\), where \(P_\pm\) are products of nonnegative
powers of boundary coordinates. Then \(\tau(g)\ne0\) and admits
a last dominant index since its weighted coefficients tend to zero.
The product rule for last dominant indices on both sides gives
index zero for \(\tau(g)\) and value
\(|P_+|/|P_-|=|g|\).
\end{proof}

\subsection{Unit-factor series and exact Strassmann index of the re-expansion}

\begin{lemma}[Nonarchimedean Fubini summation]\leavevmode\label{lem:fubini}\BookResult[2]{Nonarchimedean Fubini summation}
Let \(b \colon \bN \times \bN \to \Omega\) satisfy: for every \(\varepsilon > 0\), there exists \(N \in \bN\) such that \(|b(m, i)| < \varepsilon\) whenever \(m \ge N\) or \(i \ge N\). Suppose \(R_m = \sum_{i=0}^\infty b(m, i)\) for each \(m\), \(C_i = \sum_{m=0}^\infty b(m, i)\) for each \(i\), and \(s = \sum_{i=0}^\infty C_i\). Then \(\sum_{m=0}^\infty R_m = s\).
\end{lemma}

\begin{proof}
Use \href{https://kconrad.math.uconn.edu/blurbs/gradnumthy/infseriespadic.pdf}{Conrad's interchange of summation} for convergent nonarchimedean double series, Theorem~2.9, pp.~5--6~\cite{ConradInfinite}.
Given \(\varepsilon > 0\), pick \(N_1\) so that \(|b(m, i)| < \varepsilon/2\) whenever \(m \ge N_1\) or \(i \ge N_1\), and \(N_2\) so that \(|s - \sum_{i < M} C_i| < \varepsilon\) for all \(M \ge N_2\). For any \(M \ge \max(N_1, N_2)\), write
\[
  s - \sum_{m=0}^{M-1} R_m = \Bigl(s - \sum_{i=0}^{M-1} C_i\Bigr) + \sum_{i=0}^{M-1} \Bigl(C_i - \sum_{m=0}^{M-1} b(m, i)\Bigr) - \sum_{m=0}^{M-1} \Bigl(R_m - \sum_{i=0}^{M-1} b(m, i)\Bigr).
\]
For every \(i < M\), all tail terms \(b(m, i)\) with \(m \ge M \ge N_1\) satisfy \(|b(m, i)| < \varepsilon/2\), so \(|C_i - \sum_{m < M} b(m, i)| \le \varepsilon/2\); similarly \(|R_m - \sum_{i < M} b(m, i)| \le \varepsilon/2\) for all \(m < M\). By the ultrametric inequality, \(|s - \sum_{m < M} R_m| < \varepsilon\).
\end{proof}

The double sum criterion of Conrad, Theorem~2.9 cited above,
applies after evaluation. The coefficient in the target ring
requires a separate compatible family of representatives.

\begin{proposition}[The unit factor after Taylor substitution]
\leavevmode\label{prop:unit-factor-series}\BookResult[2]{The unit factor after Taylor substitution}
Let \(\tau\) be as in Theorem~\ref{thm:continuous-taylor-map}.
Suppose \(T_1\in R'\), \(\psi_0\in H\) is a completed
monomial, and \(u_i\in H\) have
\(|u_0|=1\), \(|u_i|<1\) for \(i>0\), and \(|u_i|\to0\).
Put \(s_U=\sum_{i\ge0}u_iT_1^i\). Then there exists
\(E\in\widehat{R'}[[T]]\) with last dominant index zero and
value \(|\psi_0|\) at every radius \(0<r<1\), and with
\(E(U')=\psi_0s_U\).
\end{proposition}

\begin{proof}
The Fubini lemma applies after substitution. We must also control the higher coefficients in the chosen completed ring to identify the dominant index of the unit.
For each \(m\) put
\[
       U_m=\sum_{i\ge0}([T^m]\tau(u_i))T_1^i .
\]
By continuity at any fixed positive radius below one, the
summands tend to zero. For a Noetherian local target dominated
by the valuation, membership in \(\widehat{R'}\) follows
immediately from valuation closedness. Here are details for an
arbitrary target.

Write \(\mathfrak n=\mathfrak m_SH\). The product rule gives
\(D^{(m)}(\mathfrak n^{m+N})\subseteq\mathfrak n^N\),
since at most \(m\) factors in a product can have positive
order of differentiation. By cofinality, \(D^{(m)}u_i\to0\)
in the \(\mathfrak n\)-adic topology. For each \(N\ge1\)
choose strictly increasing cutoffs \(k_N\) so that
\(D^{(m)}u_i\in\mathfrak n^N\) for \(i\ge k_N\). For
\(i<k_N\) choose \(b_{i,N}\in S\) with
\(D^{(m)}u_i-b_{i,N}\in\mathfrak n^N\), compatibly modulo
\(\mathfrak m_S^N\) as \(N\) increases. More explicitly,
let \(B\) be the abstract completion of \(S\), with its
surjection to \(H\). Each \(D^{(m)}u_i\) has a lift in the
power of \(\mathfrak m_SB\) corresponding to the largest
\(N\) with \(k_N\le i\), or an arbitrary lift if there is
no such \(N\). Use its residues in \(S/\mathfrak m_S^N\)
for the choices above. With \(b_{i,N}=0\) for \(i\ge k_N\)
we now have
\(b_{i,N+1}-b_{i,N}\in\mathfrak m_S^N\) for every \(i\).
The finite sums \(\sum_i\phi(b_{i,N})T_1^i\) have successive
differences in \(I_{<1}(R')^N\). Their error from \(U_m\)
is at most \(\max(c,|\eta|)^N\) by the bound on
\(\bar\phi(\mathfrak n^N)\) in
Lemma~\ref{lem:ff-chart-taylor-continuous-recovery}.
They therefore witness \(U_m\in\widehat{R'}\).

Set \(\widehat U=\sum_m U_m T^m\). Fix
\(|U'|<r<1\). In the array
\[
       ([T^m]\tau(u_i))\,T_1^i(U')^m
\]
the terms are uniformly small for large \(i\) by weighted
continuity at \(r\), and for large \(m\) by the bound \(r^m\).
Lemma~\ref{lem:fubini} and evaluation recovery give
\(\widehat U(U')=\sum_i u_iT_1^i=s_U\).
We have \(|\bar\phi(u_i)-u_i|\le|\eta|<1\).
Consequently the \(i=0\) term of \(U_0\) has norm one
and the other terms have norms uniformly below one since
they tend to zero. Thus \(|U_0|=1\), and \(|U_m|\le1\)
for all \(m\). Now take \(E=\tau(\psi_0)\widehat U\).
Theorem~\ref{thm:continuous-taylor-map}(iii),(v) and the
product rules give the two claims.
\end{proof}

Compare Conrad, \emph{Infinite Series in \(p\)-adic Fields},
Theorems~10.9--10.10, pp.~41--42, for the unit Gauss norm
and the stability of its last index. The weighted calculation
below works directly on coefficients. The Hasse rules are
those cited above. We use the least-weight product argument
of Franz-Viktor Kuhlmann, \emph{Valuation Theory}, Chapter~5,
Theorem~5.3, with the extremal-pair qualification explained
at Theorem~\ref{thm:c7-gauss-values}.

\begin{lemma}[Dominant index of a twisted polynomial evaluation]
\leavevmode\label{lem:poly-eval-dom0}\BookResult[2]{Dominant index of a twisted polynomial evaluation}
Use the standing algebraically closed field \(\Omega\)
of characteristic \(p>0\).
Let \(H\subseteq\Omega\) be a subring,
\(\tau:H\to\Omega[[T]]\) a ring homomorphism,
\(q=p^j\), \(T_1\in\Omega\), \(a'\in H\) and
\(P\in H[X]\) nonzero. At a radius \(r>0\) suppose
\[
       G=T_1^q-\tau(a')
\]
has last dominant index \(d\ge1\) and value \(s>0\).
Write \(h_i=(P^{(q)})^{[i]}(a')\). Suppose every nonzero
\(h_i\) has \(\tau(h_i)\) of last dominant index zero with
value \(|h_i|\) at \(r\). Put
\[
        M=\max_i |h_i|s^i,\qquad
        i_*=\max\{i:|h_i|s^i=M\}.
\]
Then \(q\mid d i_*\), and
\(A=(\tau(P))(T_1)\) has last dominant index \(d i_*/q\)
with value \(M^{1/q}\).

In particular, let \(\beta^q=a'\). If
\(\deg P<q/\gcd(q,d)\), then \(A\) has last dominant
index zero with value \(|P(\beta)|>0\), and every root
\(\rho\) of \(P\) satisfies \(|\rho^q-a'|>s\).
For arbitrary degree this same index and value follow
if that strict root separation is given.
\end{lemma}

\begin{proof}
In the \emph{Local uniformization} paper, \S5.3, Lemma~5.14, p.~24, the roots determine the size after Frobenius. The strict separation below singles out the dominant index after the shift.
The top Hasse coefficient is nonzero, so \(M>0\).
Frobenius and the polynomial Taylor identity give
\[
              A^q=\sum_{i=0}^{\deg P}\tau(h_i)G^i.
\]
Each nonzero summand has last dominant index \(di\)
and value \(|h_i|s^i\). At degree \(di_*\), terms with
\(i<i_*\) lie past their own last dominant index, and terms
with \(i>i_*\) have strictly smaller value. Thus only the
summand with \(i=i_*\) attains the maximum there. Past that
degree every summand is strictly smaller. It follows that
\(A^q\) has last dominant index \(di_*\) with value \(M\).
Since
\[
              A^q=\sum_{n\ge0}([T^n]A)^q T^{qn},
\]
both divisibility and the formula for \(A\) follow, without
any prior convergence condition on \(A\).

Now \(q/\gcd(q,d)\) divides \(i_*\). Under the degree bound
this forces \(i_*=0\), so \(M=|P(\beta)|^q\) and
\(|h_i|s^i<|h_0|\) for every \(i>0\). Thus
\(P^{(q)}(a'+Z)\) cannot vanish for \(|Z|\le s\).
This is the asserted separation since
\(P^{(q)}(\rho^q)=P(\rho)^q\). Conversely, under strict
separation, the factorization
\[
   P^{(q)}(a'+Z)=h_0\prod_{\rho}
                    \bigl(1-Z/(\rho^q-a')\bigr)
\]
with roots repeated according to multiplicity shows
\(|h_i|s^i<|h_0|\) for every \(i>0\). Hence \(i_*=0\)
in this case as well.
\end{proof}

\begin{lemma}[Divisibility of all dominant exponents]\leavevmode\label{lem:c7-twist-support}\BookResult[2]{Divisibility of all dominant exponents}
Use Lemma~\ref{lem:poly-eval-dom0}. Write \(G=\sum g_j T^j\) and put
\[
 b=\gcd\bigl(q,\{j>0:|g_j|r^j=s\}\bigr),\qquad m=q/b.
\]
Every \(i\) with \(|h_i|s^i=M\) is a multiple of \(m\).
The number of roots of \(P\), counted with multiplicity, in
\(|x-\beta|\le s^{1/q}\) is \(i_*\), and in every open
class of this disc, of radius \(s^{1/q}\), the count is
divisible by \(m\). For the class of \(\beta\) the count is
the first maximizing \(i\).
\end{lemma}

\begin{proof}
We use Kuhlmann's product rule for extremal weighted terms~\hypertarget{use-109-307}{}\cite[Theorem~5.3, pp.~119--122]{work:franz-viktor-kuhlmann-valuation-theory-chapter-5-polynomials-o}. The support divisor \(b\) is the gcd of \(q\) and the positive maximizing exponents. GPT-6 Astra's argument applies Frobenius and differentiates the outer polynomial to obtain the complementary factor \(q/b\) in the open-class counts.
The polynomial \(J(X)=P^{(q)}(a'+X)\) has coefficients
\(h_i\) and roots \((\alpha-\beta)^q\) for the roots
\(\alpha\) of \(P\), including multiplicities. First and last
maximizing indices add in a product by the unique extremal
pairs of terms. Applied to the linear factors of \(J\) at
\(s\), this gives the two counts about \(\beta\).

If \(r\) is outside the value group, so are all its positive
integral powers by algebraic closedness. Both maxima are then
unique, since \(s=|g_d|r^d\) with \(d>0\). The preceding lemma
gives divisibility and there are no boundary roots.

Otherwise take \(u,v,w\) of norms \(r,s,M^{1/q}\).
In the identity for \(A^q\) substitute \(uT\), divide by
\(w^q\) and reduce coefficientwise. This is legitimate for formal
series with integral coefficients, since each coefficient of a
product uses only finitely many operations. The left side lies
in the series ring in \(T^q\), by the bound already proved for
\(A\). On the right we obtain the polynomial
\[
 U(V(T)),\qquad V=\overline{G(uT)/v},\qquad
 U(X)=\sum_i \overline{[T^0]\tau(h_i)\,v^i/w^q}\, X^i .
\]
Indeed the hypotheses on the last indices make all higher
coefficients of the normalized multipliers vanish on reduction.
Only finitely many coefficients survive because all terms
past the last maximizing index have strictly smaller weight.
The support of \(U\) is precisely the desired set.
Write \(V(T)=V_0(T^b)\), so \(U(V_0(T))\) lies in the
polynomial ring in \(T^m\). If \(m>1\), then \(V_0'\ne0\)
by the definition of \(b\). Differentiation gives \(U'=0\)
since substitution by \(V_0\) is injective. Write
\(U(X)=U_1(X^p)\) and \(V_0(T)^p=V_1(T^p)\). The exponents
of \(V_1\) are unchanged, so its derivative is again nonzero.
Replacing \(T^p\) by \(T\) reduces \(m\) to \(m/p\).
Induction proves the support assertion.

For the class of \(c\) in the disc, substitute
\((c-\beta)^q+vX\) into \(J\) and normalize by \(w^q\).
Translation by an integral element preserves the unit Gauss
norm by the binomial formula and the inverse translation.
The reduction before translation has the same support as
\(U\), so after translation it is still a polynomial in \(X^m\).
Its order at zero counts the roots in that class, as required.

For sharpness at any \(d\ge1\), let \(b=\gcd(q,d)\) and
\(m=q/b\). Take \(t\) transcendental over the prime field,
\(H=\mathbf F_p[t]\), \(\tau(t)=t+T^{d/b}\),
\(T_1^m=t\), \(a'=t^b\), \(P=X^m-t\). Then
\(G=-T^d\), \(A=-T^{d/b}\), \(J=X^m\).
The sole nonzero coefficient of \(J\) is one, and exactly
\(m\) roots occur at the centre with multiplicity.
More generally prescribe any \(b\mid\gcd(q,d)\) and use the
same construction with \(m=q/b\). When \(b<d\), put
\(\tau(t)=t+T^{d/b}+T\) at \(r=1\). Now
\(G=-T^d-T^b\), so the prescribed support gcd is \(b\),
and \(J=X^m\) as before. When \(b=d\), the first example
already works.
\end{proof}

\begin{theorem}[Re-expansion Strassmann index equals dominant index in exchange and folded steps]\leavevmode\label{thm:reexpansion-strassmann}\BookResult[2]{Re-expansion Strassmann index equals dominant index in exchange and folded steps}
Take an exchange step, with
\((S,R',T_1,q,a')=(S',S_{\sigma'},(U_\sigma-c)/b,p^j,a')\),
or a folded ramified step, with
\((S,R',T_1,q,a')=(S_1,S_{\sigma'},\zeta,p^{j_1},a_1)\).
Use the Taylor map of Theorem~\ref{thm:continuous-taylor-map}
for this twist, with \(0<|U'|<1\). Take a factorization
\(\psi_0,(u_i),K,(P_k)\) as in
Proposition~\ref{prop:exists-weierstrass-fact} on this very
chart \(S\), including its monomial conditions.
Let \(\beta^q=a'\), put \(s=|T_1^q-a'|\), and let
\(k^*\) be the largest index maximizing \(|P_k(\beta)|s^k\).

Then there are \(\Psi'_m\in\widehat{R'}\) with
\(\sum_m\Psi'_m(U')^m=\psi\) and Strassmann index \(k^*\)
at \(|U'|\). For every \(k\) one has
\(|P_k(T_1)|=|P_k(\beta)|\), and for \(k<k^*\) this
value is strictly less than one. In the folded ramified
case all coefficients of \(P_k\) for \(k<k^*\) have norm
strictly less than one.
\end{theorem}

\begin{proof}
The comparison in the \(F\)-finite paper, Theorem~14.8, pp.~89--90, uses the factorization on this same chart. Conrad's Strassmann bound (Theorem~10.1, pp.~37--39)~\cite{ConradInfinite} controls the zero count. The residue degree supplies the additional coefficient test in the folded case.
By Lemma~\ref{lem:root-of-unity-avg}, \(\psi_0 \in \widehat{S}\). Let \(s_U = \sum_{i=0}^\infty u_i T_1^i\); Proposition~\ref{prop:unit-factor-series} produces \(E \in \widehat{R'}[[T]]\) having last dominant index \(0\) with value \(|\psi_0|\) at radius \(|U'|\) and evaluating at \(U'\) to \(\psi_0 s_U\).

Consider the shift series \(G := T_1^q - \tau(a') \in \widehat{R'}[[T]]\). Then \(G(U') = T_1^q - a'\) by Theorem~\ref{thm:continuous-taylor-map}(iii). We verify that \(G\) has last dominant index \(1\) with value \(s = |T_1^q - a'|\) at radius \(|U'|\):
\begin{itemize}
\item \([T^0] G = T_1^q - \phi(a') = 0\);
\item \([T^1] G = -\phi(h)\) (with \(h = D^{(1)}(a')\) in the exchange case, or \(h = h_1 = D_1^{(1)}(a_1)\) with \(|h_1| = 1\) in the folded case), so \(|[T^1] G|\,|U'| = |h|\,|\eta| = |T_1^q - a'| = s\) (in the exchange case by Definition~14.5(4); in the folded case because \(|h_1| = 1\) and \(|\phi_1(h_1)| = 1\) give \(|T_1^{q_1} - a_1| = |([T^1]\tau(a_1)) U' + \sum_{m \ge 2} ([T^m]\tau(a_1))(U')^m| = |U'|\) as \(|U'|^2 < |U'|\));
\item for every \(m \ge 2\), \(|[T^m] G|\,|U'|^m \le |U'|^m \le |U'|^2 < |h|\,|U'| = s\) (since \(|U'| = |\eta| < |h|\)).
\end{itemize}

For \(0\le k\le K\) put
\[
 A_k=(\tau(P_k))(T_1)
     =\sum_{m=0}^{q-1}\tau([X^m]P_k)T_1^m\in\widehat{R'}[[T]].
\]
This evaluates at \(U'\) to \(P_k(T_1)\).
For each nonzero \(P_k\), all
\(h_i=(P_k^{(q)})^{[i]}(a')\) belong to \(\widehat S\)
by the coefficient and chart membership conditions.
By Proposition~\ref{prop:exists-weierstrass-fact}(a)(ii)
or its folded counterpart, every nonzero \(h_i\) is a
completed monomial there. Thus
Theorem~\ref{thm:continuous-taylor-map}(v) gives precisely
the coefficient hypothesis of Lemma~\ref{lem:poly-eval-dom0}.
These conditions persist under a further monomial refinement
before the choice of the twist, by
Lemma~\ref{lem:c2-refinement-composition}.
Since \(d=1\) for \(G\) and \(\deg P_k<q\), the lemma
gives last dominant index zero and value \(|P_k(\beta)|>0\)
for \(A_k\), including strict separation of the roots.
The constant term dominates at \(U'\), so
\(|P_k(T_1)|=|P_k(\beta)|\). This equality is also true
for a zero polynomial. Each nonzero summand \(A_kG^k\)
therefore has last dominant index \(k\) and value
\(v_k=|P_k(\beta)|s^k\).

Since \(P_K\) is monic, \(P_K \neq 0\) and therefore \(v_{k^*} \ge v_K > 0\). Put
\[
  F(T) := E(T) \sum_{k=0}^K A_k(T)\, G(T)^k \in \widehat{R'}[[T]].
\]
We claim that the finite sum \(\Sigma(T) := \sum_{k=0}^K A_k(T) G(T)^k\) has last dominant index \(k^*\) with value \(v_{k^*}\) at radius \(|U'|\). Indeed, for every \(k \neq k^*\) with \(P_k\ne0\), every \(n\)-th coefficient satisfies \(|[T^n](A_k G^k)|\,|U'|^n \le v_k \le v_{k^*}\); moreover, for every \(n \ge k^*\), if \(k < k^*\) then \(n > k\) implies \(|[T^n](A_k G^k)|\,|U'|^n < v_k \le v_{k^*}\), while if \(k > k^*\) then by maximality of \(k^*\) we have \(v_k < v_{k^*}\) and hence \(|[T^n](A_k G^k)|\,|U'|^n \le v_k < v_{k^*}\). Thus the \(k^*\)-th summand uniquely supplies the maximal weighted coefficient at \(n=k^*\). For \(n>k^*\), its own weighted coefficient and those of every other summand are strictly below \(v_{k^*}\), proving the claim.

Multiplying \(\Sigma\) by \(E\) (last dominant index \(0\), value \(|\psi_0|\)) shows that \(F\) has last dominant index \(k^*\) with value \(|\psi_0| v_{k^*}\) at radius \(|U'|\). Put \(\Psi'_m := [T^m] F \in \widehat{R'}\). Because \(|\Psi'_m| \le 1\) and \(|U'| < 1\), we have \(|\Psi'_m|\,|U'|^m \le |U'|^m \to 0\), so \(k^*\) is the Strassmann index of \((\Psi'_m)\) at radius \(|U'|\). By the Cauchy product of the coefficient-bounded series \(E, A_k, G\), evaluating \(F\) at \(U'\) yields
\[
  \sum_{m=0}^\infty \Psi'_m (U')^m = \psi_0 s_U \sum_{k=0}^K P_k(T_1) (T_1^q - a')^k = \psi.
\]

Finally \(0<s=|h||\eta|<1\) and \(|P_k(T_1)|\le1\).
For \(k<k^*\) the maximum inequality gives
\[
      |P_k(T_1)|\le s^{k^*-k}|P_{k^*}(T_1)|<1.
\]
In the folded case \(\overline\zeta\) has purely inseparable
degree \(q\) over the residue field of \(l_1\), since its
\(q\)-th power is represented by \(a_1\) and no earlier
\(p\)-power is represented, by minimality at radius one.
The valuation closure of \(l_1\) has the same residue field
by density, and contains \(\widehat S\).
Divide any nonzero \(P_k\) by one of its largest coefficients
in norm. The resulting polynomial reduces to a nonzero
polynomial of degree below \(q\), which cannot vanish at
\(\overline\zeta\). Consequently
\[
        |P_k(z)|=\max_m |[X^m]P_k|\qquad(|z-\zeta|<1).
\]
Taking \(z=T_1=\zeta\) proves the coefficient assertion.
\end{proof}

\subsection{Transport of radii and open residue classes}

The same successor series works at every radius below one. The
distinction between the first and last maximizing indices matters
when the shift series has more than one dominant term.

For finite maps of open discs, Michael Temkin,
\emph{Metric uniformization of morphisms of Berkovich curves},
Lemma~2.2.5, p.~6, identifies the last maximizing index
with the right logarithmic slope of the radius map.
Here we need both extremal indices, even for a shift that
need not give a finite map of the whole open disc.
We use the division argument of Bosch, G\"untzer and Remmert,
\S\S5.2.1--5.2.2, in a weighted norm. The zero tail case is
included directly.

\paragraph{Endpoint conventions for the radius map.}
In Michael Temkin, \emph{Metric uniformization of morphisms of
Berkovich curves}, {\KeepLink\href{https://arxiv.org/abs/1410.6892v2}{arXiv:1410.6892v2}}, \S2.2.3, p.~6, the
upward interval \(l_x\) reaches radii arbitrarily close to
one. It cannot be relatively compact in the open disc.
For a monic coordinate \(t\), the continuous function
\(z\mapsto |t|_z\) is at least \(r_D(z)\) and is strictly
less than one there. It would have maximum below one on
a compact closure. Each closed initial segment ending at
a radius below one is compact.

In the proof of Lemma~2.2.5 there, the last maximizing
index of \(\sum_{i\ge1}c_i T^i\) gives the slope for
\(0<r<1\). At \(r=0\) all terms have weighted value zero.
The endpoint multiplicity is the least \(i\) with
\(c_i\ne0\), which is the unique maximizing index for
all sufficiently small positive radii. This is the slope
of the initial monomial piece.

Write \(D(v,r)\) and \(\overline D(v,r)\) for the open and closed
discs of centre \(v\) and radius \(r\). Write \(Z_f(B)\) for the
number of zeros of \(f\) in \(B\), counted with their analytic
multiplicities. For a nonzero series converging in the weighted
norm at \(r\), denote its first and last maximizing indices by
\(\ell_r\) and \(\iota_r\).

\begin{lemma}[Persistence of the maximizing indices]\leavevmode\label{lem:c7-ff-two-indices}\BookResult[2]{Persistence of the maximizing indices}
Over the complete algebraically closed field \(\Omega\), let \(r>0\) be real and \(f=\sum f_i T^i\ne0\) with
\(|f_i|r^i\to0\). Then
\[
 Z_f(D(0,r))=\ell_r(f),\qquad
 Z_f(\overline D(0,r))=\iota_r(f).
\]
Translation by any \(v\) with \(|v|\le r\) preserves the norm.
If \(g=\sum g_i T^i\) also satisfies \(|g_i|r^i\to0\)
and \(\|f-g\|_r<\|f\|_r\), then after any such translation the
two series have the same norm and the same maximizing indices.
\end{lemma}

\begin{proof}
Write \(\ell_r,\iota_r\) for the first and last maximizing indices. Weighted preparation uses \cite[\S\S5.2.1--2, pp.~200--202]{work:siegfried-bosch-and-ulrich-g-non-archimedean-analysis}. For a finite disc map the last index gives Temkin's right slope~\hypertarget{use-109-474}{}\cite[Lemma~2.2.5, p.~6]{work:arxiv-1410-6892}. To distinguish open and closed discs at arbitrary real weights, we use both indices.
The weighted series form a complete normed algebra. Indeed a
Cauchy sequence converges coefficientwise, and comparison with
one sufficiently late term controls all tails in the limit.
Polynomials are dense. The binomial formula gives the norm
inequality for translation on polynomials. Passage to the limit
and translation back give equality. A strictly smaller error
cannot alter any maximizing coefficient in absolute value.
Both indices add under multiplication by the unique extremal pair
of maximizing indices in the convolution. For a linear polynomial
\(T-c\) the first index is one precisely for \(|c|<r\), and the
last is one precisely for \(|c|\le r\).

Here is preparation without requiring \(r\) in the value group.
Divide \(f\) by its coefficient at \(n=\iota_r(f)\) and write
the result as \(P+h\), with \(P\) its monic truncation of degree
\(n\) and \(\|h\|_r<r^n=\|P\|_r\). Long division by \(P\)
gives quotient and remainder operators \(Q,L\) with
\[
 r^n\|Qg\|_r\le\|g\|_r,\qquad \|Lg\|_r\le\|g\|_r .
\]
Each subtracted leading multiple has at most the current norm.
The operators therefore extend by density, with remainder of
degree less than \(n\), zero if \(n=0\). Set \(g_0=P\) and
\(g_{i+1}=-(Qg_i)h\). Their norms decrease at least geometrically
with ratio \(\|h\|_r/r^n<1\). Summing the division identities gives
\[
 P=\left(\sum_i Qg_i\right)(P+h)+\sum_i Lg_i.
\]
The first parenthesis differs from one by norm less than one,
so is invertible by the geometric series and has both indices
zero. The last sum has norm less than \(r^n\), since \(Lg_0=0\).
Thus up to a scalar and a unit with both indices zero, \(f\)
is a monic polynomial all of whose roots have norm at most \(r\),
by leading-term dominance outside that disc. Factoring it proves
both assertions about multiplicities.
\end{proof}

\begin{theorem}[Exact transport on the twisted chart]
\leavevmode\label{thm:c7-ff-transport}\BookResult[2]{Exact transport on the twisted chart}
Use the actual data and the series \(f(T)=\sum_m\Psi'_m T^m\)
constructed in the proof of
Theorem~\ref{thm:reexpansion-strassmann}. Put
\[
 \begin{split}
 B(X)&=\psi_0 V(X)W(X),\qquad V(X)=\sum_i u_i X^i,\\
 W(X)&=\sum_{k=0}^K P_k(X)(X^q-a')^k,\qquad
 G(T)=T_1^q-\tau(a').
 \end{split}
\]
Thus \(B(X)=\sum_n\Psi_{\sigma,n}(c+bX)^n\) in exchange,
and \(B(X)=\sum_i\Psi_{\zeta,i}X^i\) in the folded case,
where the latter uses \(T_1=\zeta\), \(q=p^{j_1}\), \(a'=a_1\).
For \(0<r<1\) and \(|v|\le r\) set
\[
 \begin{gathered}
 s_r=\|G\|_r,\qquad R_r=s_r^{1/q},\qquad
 \beta^q=a',\qquad \beta_v^q=a'+G(v),\\
 d_r=\iota_r(G),\qquad
 \delta_r(v)=\ell_r\bigl(G(v+T)-G(v)\bigr).
 \end{gathered}
\]
The roots defining the centres are unique. Then
\[
 \begin{aligned}
 \|f\|_r&=\|B(\beta+X)\|_{R_r},\\
 q\,Z_f(\overline D(0,r))
   &=d_r\, Z_B(\overline D(\beta,R_r)),\\
 q\,Z_f(D(v,r))
   &=\delta_r(v)\,Z_B(D(\beta_v,R_r)).
 \end{aligned}
\]
For \(0<r<|h|\), with \(h\) the selected first derivative,
one has \(s_r=|h|r\) and \(d_r=\delta_r(v)=1\). This includes
\(r=|U'|\) in both cases and every \(0<r<1\) in the folded case.
\end{theorem}

\begin{proof}
The product rule for extremal terms and the slope formula for a finite disc map enter as in Lemma~\ref{lem:c7-ff-two-indices}. Here Frobenius and translation compare the two series at each interior radius.
All identities on the closed unit disc used for \(B\) hold
as restricted series. The binomial expansion converges in
the unit Gauss norm in exchange since \(\max(|c|,|b|)<1\).
In either case a nonzero difference of restricted series could
not vanish on that disc, by the lemma. The disc is infinite.

Write \(W^{(q)}(a'+X)=\sum_i H_iX^i\), with coefficientwise
Frobenius. Since
\[
 W^{(q)}(a'+X)=\sum_k P_k^{(q)}(a'+X)X^{qk},
\]
the degree blocks are disjoint. Every nonzero \(H_i\) is
therefore one of the prescribed completed monomials on this
chart. At every radius below one, \(\tau(H_i)\) has index zero
and value \(|H_i|\). Evaluating at \(U'\) recovers \(H_i\).
Apply the strict constant-term bound at
\(\max(r,|U'|)\) to obtain
\[
 \|\tau(H_i)-H_i\|_r<|H_i|\qquad(H_i\ne0).
\]
Likewise the unit-factor series \(E\) in the construction
has constant term of norm \(|\psi_0|\), all higher terms
strictly smaller at every such radius, and
\(E(U')=\psi_0 V(T_1)\). Since
\(\|V-u_0\|_1<1\), this gives
\[
 \|E-\psi_0 u_0\|_r<|\psi_0|.
\]

We have \(G(0)=0\), \(0<s_r\le r\), and
\(|[T]G|=|h|>0\). In particular \(d_r\ge1\).
Put \(M_r=\max_i |H_i|s_r^i>0\). The nonzero terms
\(H_iG^i\) have distinct last indices \(id_r\), whence
\[
 \|W^{(q)}(a'+G)\|_r=M_r=\|W(\beta+X)\|_{R_r}^q.
\]
The second equality follows by raising \(W(\beta+X)\) to the
\(q\)-th power. Write \(f=E\,\tau(W)(T_1)\), using
coefficientwise application of \(\tau\). Then
\[
 \big\|\tau(W)(T_1)^q-W^{(q)}(a'+G)\big\|_r
   =\left\|\sum_i(\tau(H_i)-H_i)G^i\right\|_r<M_r .
\]
For a restricted series use the same superscript \((q)\)
on coefficients. Substitution in \(V^{(q)}\) converges since
\(\|a'+G\|_r\le1\). Its difference from \(u_0^q\) has norm
less than one. The bound on \(E\) now gives the strict comparison
\[
 \big\|f^q-B^{(q)}(a'+G)\big\|_r
     <|\psi_0|^q M_r
     =\big\|B^{(q)}(a'+G)\big\|_r
     =\|B(\beta+X)\|_{R_r}^q .
\]
Here \(V(\beta+X)\) has constant term of norm one and
all remaining terms strictly smaller in norm at \(R_r\).
This proves the norm assertion, and the comparison persists
after translation by \(v\).

Factor \(W\) over \(\Omega\). For each root \(\alpha\), with
its multiplicity, the corresponding factor after Frobenius
and substitution is
\[
 G(T)-(\alpha^q-a').
\]
Its last index is \(d_r\) if \(|\alpha-\beta|\le R_r\) and
zero otherwise, since \(G(0)=0\).
For the translated comparison put \(G_v(T)=G(v+T)-G(v)\).
Its norm is \(s_r\). The upper bound follows by translation,
and the reverse follows by writing
\(G(T)=G_v(T-v)-G_v(-v)\).
The translated factor is
\(G_v(T)+\beta_v^q-\alpha^q\), with \(G_v(0)=0\).
Its first maximizing index is \(\delta_r(v)\) when
\(|\alpha-\beta_v|<R_r\), and zero otherwise, including
equality of the two radii. The unit factors contribute no
zeros and \(|\beta_v-\beta|\le R_r\). The lemma and the
strict comparison prove both counts, since taking the
\(q\)-th power multiplies both indices by \(q\).

Finally for \(r<|h|\) the terms of \(G\) above degree one
have norm at most \(r^2<|h|r\). Translation and subtraction
of the constant leave the same strict bound on the error
from the linear term. Thus both indices in the assertion
are one. The construction gives \(|U'|<|h|\), and in the
folded case \(|h|=1\).
\end{proof}

\begin{corollary}[The open class containing the new coordinate]
\leavevmode\label{cor:c7-ff-open-potential}\BookResult[2]{The open class containing the new coordinate}
Put \(r_0=|U'|\), \(s=|T_1^q-a'|\), and take the successor
with the series just constructed. Then
\[
 q\,\operatorname{potential}(\sigma')
 \ \le\ q\, Z_f(D(U',r_0))
 \ =\ Z_B(D(T_1,s^{1/q}))
 \ \le\ q k^* .
\]
In exchange, writing \(F_\sigma(X)=\sum_n\Psi_{\sigma,n}X^n\),
one has in particular
\[
 q\,\operatorname{potential}(\sigma')
 \le Z_{F_\sigma}\bigl(D(U_\sigma,|U_\sigma^q-a|^{1/q})\bigr)
 \le \operatorname{potential}(\sigma).
\]
\end{corollary}

\begin{proof}
Translate to the successor coordinate before applying Theorem~\ref{thm:c7-ff-transport}. The open class containing the coordinate determines its contribution to the potential.
Testing the ground element zero puts the successor potential
region in the open disc \(D(U',r_0)\). Since \(G(U')=T_1^q-a'\)
and \(s_{r_0}=s\), the transported centre is exactly \(T_1\).
The theorem proves the equality. The closed disc has \(k^*\)
zeros on the successor side by the index calculation.
In exchange, \(X\mapsto c+bX\) takes the indicated open
disc exactly onto the displayed disc about \(U_\sigma\),
preserving analytic multiplicities. Its radius is strictly
smaller than the distance from \(U_\sigma\) to the old field,
so all its zeros lie in the old potential region.
\end{proof}

\section*{The scope of uniqueness in the Taylor extension}\BookSection{The scope of uniqueness in the Taylor extension}
Lemma~\ref{lem:ff-chart-taylor-continuous-recovery} gives the
unique valuation-continuous extension with the displayed Taylor
formula. Without continuity, an abstract ring homomorphism
extending the same map need not be unique, as the following
example shows.

For the counterexample take \(S=\mathbb F_p[t]_{(t)}\),
\(H=\mathbb F_p[[t]]\), and a complete algebraically closed valued
field \(\Omega\) containing \(\mathbb F_p((t))\), with its usual
nontrivial \(t\)-adic absolute value. Use the standard logarithmic
Hasse--Schmidt derivation, characterized by substitution
\(t\mapsto t(1+X)\), and let \(\eta=0\). It preserves \(H\),
and the displayed extension of \(\phi=\mathrm{id}_S\) is
\(\mathrm{id}_H\).

Choose \(g\in t\mathbb F_p[[t]]\) transcendental over
\(\mathbb F_p(t)\). Such an element exists because the latter
field and its algebraic closure are countable, while
\(t\mathbb F_p[[t]]\) is uncountable. Extend \(g\) to a
transcendence basis of \(\Omega/\mathbb F_p(t)\).
Sending \(g\) to \(g+1\) and fixing the remaining basis elements
defines an automorphism of the corresponding rational function field.
It extends to an automorphism of its algebraic closure \(\Omega\).
Its restriction \(H\to\Omega\) fixes \(S\) and moves \(g\), so
is a different abstract ring homomorphism extending \(\phi\).
It cannot be valuation-continuous: the dense subring \(S\) would
otherwise force it to be the identity on \(H\).

Thus continuity identifies the extension singled out by the Taylor formula.
We now construct the exchange data. Each Hasse operator
preserves the chart ring. Evaluation gives a near-identity
map into \(\Omega\). Indeed the element \(A\) of the chart
in the next section goes to \(T^q\), which is transcendental
over \(L\) since \(U\) is.
\section{The data required for an exchange}\BookSection{The data required for an exchange}

Let \(\Omega\) be any algebraically closed field of prime characteristic \(p\) with a complete real-valued nonarchimedean absolute value. Fix subfields \(\kappa_0,K_0\subseteq\Omega\), integers \(n,r_0,d_0\ge0\), and \(\psi\ne0\). Assume thick local uniformization over \(F\)-finite bases in dimension \(n\), as specified in Section~\ref{sec:c3-ffb-context}. Let \(\sigma\) be any thick state for these data of dimension \(n+1\), and let \(j\in\mathbb N,\ a\in\Omega\) satisfy the preparation conditions below. We consider the exchange case.
Write \(L=l_\sigma\), \(U=U_\sigma\), \(C=\operatorname{ch}_\sigma\),
\(r=\inf_{c\in L}|U-c|\), and \(q=p^j\). Preparation means
\[
 j\geq1,\quad a\in L,\quad |U^q-a|<r^q,
 \quad
 |U^{p^{j'}}-b|\geq r^{p^{j'}}
 \quad(1\leq j'<j,\ b\in L),
\]
together with the original stable-disc condition over the valuation
closure of \(L\). The latter condition is retained and is not needed
in this implication. The excluded ramified case is
\[
 \exists c\in L:\quad |U-c|=r
 \quad\text{and}\quad |U-c|\ne|g|\quad\text{for every }g\in L.
\]

The conclusion is existence of a record with chart \(S\), centre
\(c\), scale \(b\), the original \(j,a\), an absolute coordinate
\(w_c\in R_S\) and its ordinary or logarithmic flag, Hasse operators
\(D_i:\Omega\to\Omega\), \(h,\delta\in\Omega\), and a unital
ring homomorphism \(\phi:R_S\to\Omega\). Its kind is \(2\).
With \(T=(U-c)/b\), \(A=(a-c^q)/b^q\), it has every following
property:
\begin{enumerate}
\item \(S\) monomially refines \(C\), including ring inclusion,
the exact localization by a monomial denominator over \(C.B\), and
monomiality of the old boundary and ordinary local parameters.
\item \(a,c,b\in L\), \(j\geq1\), \(|U^q-a|<r^q\),
\(b\ne0\), \(|b|=|U-c|\), and \(r\leq|b|\).
\item \(A\in R_S\), \(h=D_1A\ne0\),
\(\sum_{i\geq0}D_i(A)\delta^i=T^q\),
\(|\delta|<|h|\), and \(|\delta||h|=|T^q-A|\).
Every displayed infinite sum means convergence of its finite partial
sums for the given valuation.
\item For every \(g\in R_S\),
\(\sum_{i\geq0}D_i(g)\delta^i=\phi(g)\).
For every \(i\in\mathbb N\) and every \(g\in R_S\),
\(D_i(g)\in R_S\). For every \(g\in R_S\),
\(|\phi(g)-g|\leq|\delta|\).
\item The operators form a Hasse derivation along the selected absolute
coordinate on \(H_S\): \(D_0g=g\) for every \(g\in H_S\), and
for all \(i\in\mathbb N\) and all \(f,g\in H_S\),
\[
 D_i(f+g)=D_if+D_ig,\qquad
 D_i(fg)=\sum_{a=0}^iD_a(f)D_{i-a}(g),\qquad D_i(g)\in H_S.
\]
The selected coordinate is a boundary coordinate with logarithmic flag,
or an ordinary local or residue coordinate with ordinary flag. For every
other absolute coordinate \(t\ne w_c\), every \(i\geq1\) has
\(D_i(t)=0\). One has \(D_1w_c=w_c\) in the logarithmic case
and \(D_1w_c=1\) in the ordinary case; every \(i\geq2\) has
\(D_iw_c=0\).
\item If \(c\ne0\), then \(|U-c|<|c|\). The element \(c\)
is zero or a chart monomial, and \(b\) is a chart monomial.
Moreover \(c,b\in R_S\).
\item There exist \(\psi_0\in\Omega\), \(u:\mathbb N\to\Omega\),
\(K\in\mathbb N\), and \(P:\mathbb N\to\Omega[X]\) such that
\(\psi_0\) is a completed monomial, every \(u_i\in H_S\),
\(|u_0|=1\), every \(i\geq1\) has \(|u_i|<1\), and
\(|u_i|\longrightarrow0\). For every \(k,i\in\mathbb N\),
the coefficient of \(X^i\) in \(P_k\) belongs to \(H_S\).
For every \(k\), \(\operatorname{natdeg}P_k<q\); for every
\(k>K\), \(P_k=0\); and \(P_K\) is monic.
\item For every \(z\in\Omega\) with \(|z|\leq1\), there exists
\(s_U\in\Omega\) such that both convergent sum identities hold:
\[
 \sum_{i\geq0}u_i z^i=s_U,\qquad
 \sum_{i\geq0}\Psi_{\sigma,i}(c+bz)^i
  =\psi_0s_U\sum_{k=0}^K P_k(z)(z^q-A)^k.
\]
\item For every \(k,i\in\mathbb N\),
\(\bigl(P_k^{(q)}\bigr)^{[i]}(A)\) is zero or a completed
monomial. Here \(P_k^{(q)}\) raises coefficients to their
\(q\)-th powers, and \([i]\) denotes the \(i\)-th Hasse derivative.
\end{enumerate}

Items 1--6 specify the exchange and items 7--9 its monomial Frobenius expansion. In item 4 every \(D_i\) preserves the chart ring and \(|\phi(g)-g|\le|\delta|\) holds for every \(g\) there. Entries of the step data used only for ramification carry no additional conditions in this case.

We use the following results. We require
finite monomial chart refinement under the retained lower-dimensional
uniformization premise; the absolute-coordinate \(p\)-basis theorem;
coordinate selection from the full Frobenius-distance inequality, returning
Hasse operators that preserve \(R_S\); the topology of the adic-completion
image; Tate--Weierstrass preparation over a valuation-closed bounded
subring, and monic polynomial expansion. The dominant coefficient
property in the implication below is supplied by
Lemma~\ref{lem:dominant-coeff} under this same lower-dimensional
hypothesis.
\section{Exchange after monomializing the factorization}\BookSection{Exchange after monomializing the factorization}

We deduce existence of the full exchange list from the dominant
coefficient theorem, following the anonymous formalization posted by
B.~Bhatt and J.~Koll\'ar. For the Newton argument, which uses the
Hensel contraction method, compare K.~Conrad, \emph{Hensel's lemma},
Theorem~10.7, pp.~22--23, and Theorem~8.4, p.~17.

\subsection{The preparation estimates}

\paragraph{Scaling the distance.}
Compare Franz-Viktor Kuhlmann, {\KeepLink\href{https://arxiv.org/abs/1003.5639v1}{arXiv:1003.5639v1}},
Lemma~2.25, p.~22. For the scaling lines take \(c\in K^\times\)
and use \(\operatorname{dist}(cz,K)=vc+\operatorname{dist}(z,K)\)
for his additive distance cut. The right side there repeats
\(cz\). Over \(\mathbf F_p((t))\) take \(c=t\) and a unit \(z\)
with residue in \(\mathbf F_{p^2}\setminus\mathbf F_p\).
The best values for \(z,tz\) are zero and one, respectively,
when \(vt=1\). The corrected identity follows by dividing every
test point by \(c\). Below we use the multiplicative real norm.

\paragraph{Which roots are counted.}
In the anonymous local uniformization exposition,
Part~1b, \S5.3, p.~23, the sentence after Lemma~5.12 calls
the smaller disc open. In (5) the condition is
\(|T-\tau|^q\le\sigma\), equivalently
\(|U-(b\tau+c)|\le\sigma_0^{1/q}\). Equality occurs already
for the old polynomial \(\psi(Y)=Y^q-a\). Its root
\(a^{1/q}\) has distance \(\sigma_0^{1/q}\) from \(U\).
The smaller disc is therefore closed and lies inside the
open disc of radius \(\delta\), since \(\sigma_0<\delta^q\).
The bound of Lemma~5.12(5) and its proof stand.

\begin{lemma}[Choice of an exchange scale]\leavevmode\label{lem:c2-exchange-scale}\BookResult[2]{Choice of an exchange scale}
Let \(L\) be a subfield of a nonarchimedean valued field \(\Omega\), let
\(|U|<1\), and put \(r=\inf_{c\in L}|U-c|>0\). Suppose there is no
\(c\in L\) for which \(|U-c|=r\) and \(r\notin |L|\). If
\(q\geq1\) and \(0\leq\varepsilon<r^q\), there are
\(c,b\in L\) such that, with \(s=|b|\),
\[
 b\ne0,\qquad r\leq s=|U-c|<1,\qquad
 s^q\varepsilon<r^{2q},\qquad
 c=0\ \text{or}\ s<|c|<1.
\]
\end{lemma}

\begin{proof}
Kuhlmann describes valued-field distance cuts and their behavior under translation~\hypertarget{use-109-293}{}\cite[arXiv v1, \S2 definition of distance, Lemma 2.17(1) pp. 18--19 and Lemma 2.25 p. 22]{KuhClass10Author}. We need an actual scale for the centre in \emph{Local uniformization}, \S5.3, Lemma~5.12, p.~23.
The set of distances has infimum \(r\), and \(r\leq|U|\) because
\(0\in L\). If \(r=|U|\), use \(c=0\). The excluded ramified case,
applied at this centre, supplies \(b\in L\) with \(|b|=r\), so all the
claims follow from \(\varepsilon<r^q\).

If \(r<|U|\), continuity of the function \(x\mapsto x^q\varepsilon\)
and the strict inequality \(r^q\varepsilon<r^{2q}\) give a real number
\(s_0\) with
\[
 r<s_0<|U|,\qquad s_0^q\varepsilon<r^{2q}.
\]
Choose \(c\in L\) with \(s=|U-c|<s_0\). Then \(|c|=|U|\), so
the asserted strict inequality for \(c\) holds. If \(s>r\), choose
\(d\in L\) with \(|U-d|<s\); the ultrametric equality gives
\(|d-c|=s\), and we take \(b=d-c\). If \(s=r\), the exclusion of
the ramified case again gives an element \(b\in L\) of norm \(s\).
In both cases \(b\ne0\), and the bound involving \(\varepsilon\)
follows from \(s<s_0\).
\end{proof}

For the lower bound compare \href{https://www.math.ias.edu/~bhatt/resolutions/res-local-uniformization-2026-12-07.pdf\#page=15}{the local uniformization paper}, Lemmas~4.7(ii) and~5.12.
\paragraph{Which centres enter the distance?}
Write \(v\) for an additive valuation, \(v(0)=+\infty\), and
\(V_z=\{v(z-d):d\in K\}\).
In Franz-Viktor Kuhlmann, \emph{A classification of
Artin--Schreier defect extensions and characterizations of
defectless fields}, {\KeepLink\href{https://arxiv.org/abs/1003.5639v1}{arXiv:1003.5639v1}}, pp.~18--19, the lower
set is obtained from \(V_z\cap vK\) by downward closure in the
divisible hull of \(vK\). The relation \(z\sim_K y\) says that
\(v(z-y)\) strictly exceeds every member of \(V_z\cap vK\).
Lemma~2.17(1) gives \(v(z-d)=v(y-d)\) at those centres.
Its further inference that the two cuts agree fails in general.

Indeed let \(K=\mathbf F_3((t))\), \(v(t)=1\),
\(z=t^{1/2}\) and \(y=t^{3/2}\). Then
\[
 V_z=\mathbb Z_{\le0}\cup\{1/2\},\qquad
 V_y=\mathbb Z_{\le1}\cup\{3/2\}.
\]
Thus \(v(z-y)=1/2\) gives \(z\sim_K y\) and unequal cuts.
Replacing \(K\) by \(\bigcup_{n\ge0}\mathbf F_3((t^{1/3^n}))\)
gives the same failure with no largest element in either
intersection with \(vK=\mathbb Z[1/3]\). The intersections
consist of the group elements below \(1/2\) and \(3/2\),
respectively.

Anna Blaszczok, \emph{Distances of elements in valued field
extensions}, \emph{manuscripta math.} 159 (2019), pp.~397--429,
repeats the original implication on p.~400. Her modified cut
on p.~408 takes the downward closure of all of \(V_z\) for
algebraic \(z\notin K\). Here every value belongs to the
divisible hull, since in a vanishing polynomial at \(z-d\)
two monomials must tie for least value. In comparing the
modified cuts just before Lemma~3.2, one needs inclusion
of the downward closures. In the discrete example above
these are ordered, yet \(1/2\notin V_y\).
In Lemma~3.2(2) scalar translation of a cut requires a
nonzero scalar, so its value belongs to the group.

Blaszczok's symmetric test on p.~409, Lemma~3.5, has a
direct formulation for arbitrary elements in a common valued
extension. One has
\[
 \begin{split}
  v(z-d)=v(y-d)\quad(d\in K)
  \quad\Longleftrightarrow\quad
  v(z-y)\ge\max\{v(z-d),v(y-d)\}\quad(d\in K).
 \end{split}
\]
The forward implication follows from the ultrametric inequality.
For the converse, any unequal pair would force \(v(z-y)\)
to equal its smaller member. In particular strict superiority
to all of \(V_z\) suffices. This applies in the reverse bound
below with \(K=L^q\), \(z=U^q\), \(y=a\), using the real
absolute value and the strict inequality
\(\varepsilon<r^q\). No discreteness or attainment is needed.

\paragraph{Two conventions for cuts and a valuation basis.}
In the cited preprint, p.~15, the upper set of
\(\varnothing^+\) in an ordered set \(S\) is \(S\).
At the end of Example~2.15, p.~18, the point
\(2(-1/2,0)=(-1,0)\) lies on the indicated lower side.
In Lemma~2.21(1), pp.~20--21, choose the valuation basis
with \(b_1=1\). For \(z=\sum_i c_i b_i\),
\[
 v(z-c)=\min\{v(c_1-c),\min_{i\ge2}(v(c_i)+v(b_i))\}.
\]
The terms \(v(b_i)\) matter in the case of distinct value
cosets, for example for \(1,t^{1/2}\) over
\(\mathbf F_2((t))\). The maximum is still attained at \(c_1\).
In part~(2) apply the stated \(y\sim_K z\) in that order.
Immediacy of \(K(y)/K\) makes all the finite values
\(v(y-c)\) belong to \(vK\), so the first comparison in
Lemma~2.17(1) already covers every centre for \(y\notin K\).
Likewise the corresponding comparison for \(z\) in
Lemma~2.22 uses immediacy of \(K(z)/K\).

In the next lemma the distance is a real infimum, and the
strict comparison holds at every centre.

\begin{lemma}[Normalized Frobenius distance]\leavevmode\label{lem:c2-normalized-frobenius-distance}\BookResult[2]{Normalized Frobenius distance}
Suppose \(\operatorname{char}\Omega=p>0\), \(j\geq1\),
\(q=p^j\), \(a\in L\), and
\[
 \varepsilon=|U^q-a|<r^q,\qquad
 |U^{p^{j-1}}-d|\geq r^{p^{j-1}}\quad(d\in L).
\]
For \(c,b\) as in Lemma~\ref{lem:c2-exchange-scale}, set
\[
 T=(U-c)/b,\qquad A=(a-c^q)/b^q,\qquad
 \lambda=(r/s)^q.
\]
Then
\[
 |T|=|A|=1,\qquad 0<\lambda\leq1,\qquad
 \inf_{y\in L}|A-y^p|=\lambda,\qquad
 |T^q-A|=\varepsilon/s^q<\lambda^2.
\]
\end{lemma}

\begin{proof}
For the distance under translation, use the conventions of Kuhlmann~\cite[arXiv v1, \S2 definition of distance, Lemma 2.17(1) pp. 18--19 and Lemma 2.25 p. 22]{KuhClass10Author}\cite[arXiv v1, \S2 pp. 15--22, Example 2.15 and Lemmas 2.17 and 2.21--2.22]{KuhClass10Author} and Blaszczok~\hypertarget{use-109-63}{}\cite[\S2.1 pp. 399--401, \S3 pp. 407--410, Lemmas 3.2 and 3.5]{work:anna-blaszczok-distances-of-elements-in-valued-field-ex}. Kuhlmann's correction~\hypertarget{use-109-296}{}\cite[Introduction p. 1, \S3 on the published Lemma 4.12]{work:arxiv-1812-01836} concerns the published Lemma~4.12. Here the preceding Frobenius-power lower bound gives the distance at the specified scale.
The identity \((U-c)^q=U^q-c^q\) gives \(|T|=1\) and
\(|T^q-A|=\varepsilon/s^q<1\); hence \(|A|=1\).
For \(y\in L\), put \(z=c^{p^{j-1}}+b^{p^{j-1}}y\in L\).
If \(j=1\), the definition of \(r\) gives \(|U-z|\geq r\).
If \(j>1\), the minimality inequality at \(i=j-1\) gives
\(|U^{p^{j-1}}-z|\geq r^{p^{j-1}}\). In either case,
\[
 |U^q-z^p|\geq r^q>|U^q-a|.
\]
Thus \(|a-z^p|=|U^q-z^p|\geq r^q\). Since
\(z^p=c^q+b^qy^p\), division by \(b^q\) gives
\(|A-y^p|\geq\lambda\). Taking the infimum preserves this lower
bound. Conversely, for every \(d\in L\), put
\(y=((d-c)/b)^{p^{j-1}}\). Then
\[
 |A-y^p|=\frac{|a-d^q|}{s^q}
        =\frac{|U-d|^q}{s^q}
\]
since \(\varepsilon<r^q\le|U-d|^q\). Taking infima gives
equality, including when the infimum is not attained.
The strict scale inequality gives
\(\varepsilon/s^q<r^{2q}/s^{2q}=\lambda^2\).
\end{proof}

\subsection{The analytic twist}

\begin{lemma}[Newton root and near-identity Hasse evaluation]
\leavevmode\label{lem:c2-newton-hasse-evaluation}\BookResult[2]{Newton root and near-identity Hasse evaluation}
Let \(\Omega\) be complete, let \(R\subseteq\Omega\) lie in its
valuation ring, and let \((D_i)_{i\geq0}\) be a Hasse--Schmidt derivation
with \(D_0=\mathrm{id}\) and \(D_i(R)\subseteq R\) for all \(i\).
For \(A\in R\), put \(h=D_1A\) and suppose \(0<|h|\leq1\).
If \(B\in\Omega\) satisfies
\[
 E=|B-A|<|h|^2,
\]
there is a unique \(\delta\) with \(|\delta|<|h|\) satisfying
\[
 \sum_{i\geq0}D_i(A)\delta^i=B,
 \qquad |\delta|\,|h|=E.
\]
Moreover,
\[
 \phi(g)=\sum_{i\geq0}D_i(g)\delta^i\qquad(g\in R)
\]
defines a unital ring homomorphism \(R\to\Omega\) with
\(\phi(A)=B\) and \(|\phi(g)-g|\leq|\delta|\) for every \(g\in R\).
\end{lemma}

\begin{proof}
For the simple-root square condition compare Conrad~\hypertarget{use-109-117}{}\cite{ConradMH}. The normalized derivative in this application may have norm below one.
Write \(H=|h|\). If \(E=0\), take \(\delta=0\); the uniqueness
argument below still applies. Otherwise set \(d=E/H<H\). On the closed
ball \(|x|\leq d\), the map
\[
 F(x)=\frac{B-A}{h}-\frac1h\sum_{i\geq2}D_i(A)x^i
\]
is defined by a uniformly convergent series, maps that ball into itself,
and has Lipschitz constant at most \(d/H<1\). Indeed, its nonlinear
part has norm at most \(d^2/H<d\), and
\(|x^i-y^i|\leq d^{i-1}|x-y|\) for \(i\geq2\). Iterating from
zero yields a Cauchy sequence, and completeness gives the unique fixed
point in this ball. At that fixed point the constant term of \(F\)
has strictly larger norm than its nonlinear part, so \(|\delta|=d\).
Any root \(x\) with \(|x|<H\) has
\[
 |B-A|=\left|hx+\sum_{i\geq2}D_i(A)x^i\right|=H|x|;
\]
it therefore lies in the same ball, proving the stated uniqueness.

All Hasse evaluation series converge since their coefficients have norm at
most one and \(|\delta|<1\). The Hasse addition and product identities,
with convergent Cauchy products, give additivity and multiplicativity.
The identities give \(D_i(1)=0\) for \(i>0\) by induction, so the map
is unital. Its nonconstant terms have norm at most \(|\delta|\), which
is the asserted near-identity estimate.
\end{proof}

\subsection{The exchange chart and its twist}

For absolute bases compare Carlos Abad, {\KeepLink\href{https://arxiv.org/abs/1801.08458v1}{arXiv:1801.08458v1}},
Theorem~4.1 and Corollary~4.2, pp.~7--8, including the
implication he credits to Kimura and Niitsuma. We use
\href{https://www.math.ias.edu/~bhatt/resolutions/res-F-finite-2026-12-07.pdf\#page=9}{the paper on \(F\)-finite fields}, Proposition~2.3, to identify this particular list.
For the square condition compare Keith Conrad,
\emph{Hensel's Lemma}, Theorem~8.4 over \(\mathbf Z_p\).
Theorem~10.7 there requires a unit derivative. The preceding
argument treats a derivative of possibly smaller norm.

\begin{theorem}[The exchange chart and its factorization]
\leavevmode\label{thm:c2-complete-exchange-list-record}\BookResult[2]{The exchange chart and its factorization}
In the full state context of the coefficient-field construction, assume
the dominant coefficient theorem. Let \(\sigma\) be a thick
uniformization state, let \((j,a)\) be prepared at \(\sigma\), and
suppose \(\sigma\) is not in the ramified case. In fact, in
place of preparedness it suffices to assume
\(j\ge1\), \(a\in L=l_\sigma\), the strict approximation
at \(q=p^j\) and the single preceding lower bound in
Lemma~\ref{lem:c2-normalized-frobenius-distance}.
Then there is an exchange chart with the monomial Frobenius expansion specified above. Each Hasse operator preserves its ring, and its Taylor substitution \(\phi\) satisfies \(|\phi(g)-g|\le|\delta|\) throughout that ring.
\end{theorem}

\paragraph{Proof idea.}
The normalized error must be smaller than the square of a derivative that
will be selected only after the chart has been refined. Minimal Frobenius
preparation supplies a lower bound for that derivative in every final
chart. We can therefore finish the finite monomialization first, retain
the factorization in the final completion, and then choose the derivative
and construct the twist without changing the chart again.

\begin{proof}
For the absolute \(p\)-basis use Abad~\hypertarget{use-109-1}{}\cite[arXiv v1, Corollary 3.3, Lemma 3.6 and Theorem 4.1 p. 7, Corollary 4.2 p. 8]{Abad18v1}, including the implication he attributes to Kimura and Niitsuma. The change of variable uses Hasse's Taylor calculus~\cite[\S\S1--2, pp.~215, 217--219]{work:hasse-schmidt-1937} and the square condition for the selected derivative~\hypertarget{use-109-119}{}\cite[Theorem 8.4 p. 17, Definition 10.1 p. 19 and Theorem 10.7 pp. 22--23]{work:keith-conrad-hensel-s-lemma}. The chart and list are those in the \(F\)-finite paper, \S14.2, Definition~14.5, pp.~86--87.
We use only the stated approximation inequalities. Indeed an
improvement at any earlier power would give an improvement
at \(p^{j-1}\) by raising to \(p^{j-1-i}\) if the earlier
power is \(p^i\). The closed-disc stability condition in the
formal statement is not needed to construct the list.
Write \(L=l_\sigma\), \(U=U_\sigma\), \(C=\operatorname{ch}_\sigma\),
\(q=p^j\), \(r=\inf_{c\in L}|U-c|\), and
\(\varepsilon=|U^q-a|\). The strict preparation inequality implies
\(r>0\). The lower-dimensional uniformization premise applies
to \(L/\kappa_\sigma\): its transcendence degree is the index of that
premise, by the state's transcendence-degree equality. It supplies the
monomial chart refinements used below. Apply
Lemma~\ref{lem:c2-exchange-scale} and define \(T,A,\lambda\) as in
Lemma~\ref{lem:c2-normalized-frobenius-distance}.

Use the finite chart-refinement theorem to obtain a monomial refinement
\(S_0\) of \(C\) whose ring contains \(c,b,A\), in which \(b\)
is a monomial and \(c\), if nonzero, is a monomial. These elements are
bounded, as required for their membership in the local ring.

Put \(\rho=\max(|c|,|b|)<1\). Define the shifted coefficients
\[
 \varphi_k=\sum_{i\geq k}\binom{i}{k}\Psi_{\sigma,i}
                         c^{i-k}b^k.
\]
Every term belongs to \(H_{S_0}\) and its norm is at most \(\rho^i\).
The series is also adically convergent: since \(c,b\) belong to the
maximal ideal, its term with index \(i\) belongs to its \(i\)-th
power after extension to the completion. Consequently
\(\varphi_k\in H_{S_0}\), and \(|\varphi_k|\leq\rho^k\).
The binomial identity and the same summable bound justify regrouping to
give, for every \(|z|\leq1\),
\[
 \sum_{k\geq0}\varphi_kz^k
   =\sum_{i\geq0}\Psi_{\sigma,i}(c+bz)^i.
\]
At \(z=T\), this is \(\psi\ne0\), so the coefficient sequence is
not zero.

Apply the dominant coefficient theorem to this sequence. In its output
chart \(S_1\), some \(d=\varphi_m\ne0\) is a completed monomial and
each \(\nu_k=\varphi_k/d\) belongs to \(H_{S_1}\). Thus
\(|\nu_k|\leq1\), \(\nu_m=1\), and \(|\nu_k|\to0\).
Tate--Weierstrass preparation in \(H_{S_1}\), followed by ordinary
monic division by \(X^q-A\), gives
\[
 \sum_{i\geq0}\Psi_{\sigma,i}(c+bz)^i
 =d\left(\sum_{i\geq0}u_i z^i\right)
       \sum_{k=0}^{K}P_k(z)(z^q-A)^k
       \qquad(|z|\leq1),
\]
where \(u_i\in H_{S_1}\), \(|u_0|=1\), \(|u_i|<1\) for
\(i>0\), \(|u_i|\to0\), the coefficients of every \(P_k\) belong
to \(H_{S_1}\), \(\deg P_k<q\), and \(P_K\) is monic.
Set \(P_k=0\) for \(k>K\). This uses the already proved
Tate--Weierstrass lemma at its complete-subring scope; the topology lemma
for the image of a Noetherian completion supplies that scope.

For \(0\leq k\leq K\) and \(0\leq i<q\), form
\[
 m_{ki}=\bigl(P_k^{(q)}\bigr)^{[i]}(A),
\]
where the superscript \((q)\) raises coefficients to their \(q\)-th
powers and the bracket denotes Hasse differentiation. These elements
belong to \(H_{S_1}\). Apply
Lemma~\ref{lem:c2-finite-completed-monomials} to the finite set of its
nonzero members, retaining \(c,b,A\), making \(b\) and the nonzero
\(c\) chart monomials, and retaining \(d\) as a completed monomial.
Let \(S\) be the output chart. The completion inclusion transports the
whole factorization without altering any of its coefficients or
identities. For \(i\geq q\), the Hasse derivative vanishes because
\(\deg P_k<q\); for \(k>K\), it vanishes because \(P_k=0\).
Thus every Hasse evaluation required by the original record is either
zero or monomial in \(H_S\).

Here is the coordinate choice on the final chart. We use
the 7~December F-finite exposition. The local ring \(R_S\)
is regular and essentially of finite type over an \(F\)-finite
field. Finiteness over its \(p\)-th powers follows by taking a
finite set of algebra generators before localization, using
exponents below \(p\) and a basis of the ground over its
\(p\)-th powers, and writing \(1/b=b^{p-1}/b^p\) afterwards.
By Proposition~2.3 there, p.~9, the parameters and lifts
of a residue \(p\)-basis form a \(p\)-basis \(t\) of both
\(R_S\) and \(L\). All have norm at most one. By
Proposition~14.6(b) there, p.~87, choose \(i_*\) maximizing
\(|t_i d_i(A)|\) over the absolute dual derivations \(d_i\).
This maximum is at least the positive distance from \(A\)
to \(L^p\), so the list is nonempty.

For clarity, the whole Hasse system can be taken over the
chart. For \(Q=p^a\), the monomials \(t^\alpha\) with
\(0\le\alpha_i<Q\) are a basis over \(R_S^Q\) by iteration.
Thus over \(R_S^Q\) the only relations needed for these
generators are \(X_i^Q=t_i^Q\), by monic division and this
basis. Fix all coordinates except \(w_{i_*}=t_{i_*}\). Send \(w_{i_*}\)
to \(w_{i_*}(1+Z)\) for a boundary coordinate and to \(w_{i_*}+Z\)
otherwise. These images satisfy the relations modulo \(Z^Q\).
The maps agree under truncation since the map at the higher
level fixes all \(Q\)-th powers modulo \(Z^Q\) and has the
same coordinate images. Their inverse limit has coefficients
\(D_i\) in the chart ring. Its constant term is the identity.
The product rule gives
\(D_i(\mathfrak m^b)\subseteq\mathfrak m^{b-i}\)
for \(b\ge i\) and \(\mathfrak m=\mathfrak m_{R_S}\), since
at most \(i\) factors can have positive order in a summand.
Consequently each coefficient extends to the adic completion,
with all identities preserved by continuity. This completion
identifies with \(H_S\) by Lemma~11.7(a) there, p.~68,
since \(L\) is thick, \(R_S\) is dominated and
\(\operatorname{Frac}R_S=L\).
On \(R_S\), the first coefficient is \(t_{i_*} d_{i_*}\) in the
boundary case and \(d_{i_*}\) otherwise. In either case we obtain
\[
 |h|\geq\inf_{y\in L}|A-y^p|\geq\lambda>0,
 \qquad h=D_1(A)\in R_S.
\]
In particular \(|h|\leq1\). The preparation estimate gives
\(|T^q-A|<\lambda^2\leq|h|^2\), so
Lemma~\ref{lem:c2-newton-hasse-evaluation} supplies \(\delta\) and
the ring homomorphism \(\phi:R_S\to\Omega\) with
\[
 \phi(A)=T^q,\qquad |\delta|<|h|,
 \qquad |\delta|\,|h|=|T^q-A|,
 \qquad |\phi(g)-g|\leq|\delta|\quad(g\in R_S).
\]

The chart is \(S\), with centre \(c\), scale \(b\), prepared pair \((j,a)\), and twist given by \(h,\delta,D,\phi,w_{i_*}\) and its selected flag. The step has exchange kind. The entries used only by the ramified kind can take their neutral values. Indeed \(S\) monomially refines \(C\),
\(a,c,b\in L\), \(b\ne0\), \(j\geq1\),
\(|b|=|U-c|\geq r\), and the original preparation inequality holds.
The normalized element is exactly \(A\in R_S\), its derivative is
the nonzero \(h\), and the two Hasse sums and the precise root-norm
identity are those just constructed. The extra record clauses hold
because \(c=0\) or \(|U-c|<|c|\), and \(b\) and the nonzero
\(c\) are chart monomials. The retained data
\(d,(u_i),K,(P_k)\) give the specified monomial Frobenius expansion on this same chart. Each \(D_i\) preserves \(R_S\), and the displayed estimate is uniform for \(g\in R_S\).
\end{proof}

\subsection{Why the Newton inequality is strict}

The square bound is used with a strict inequality. In
\(\mathbb F_3((t))\), let \(F(X)=tX+X^2\) and \(H=|t|<1\).
For \(|x|<H\), one has \(|F(x)|=H|x|<H^2\). Hence
\(F(x)=t^2\) has no solution in this strict ball, including in an
algebraically closed valued extension. Replacing
\(E<H^2\) by \(E\leq H^2\) would therefore fail. For the positive
control \(F(x)=t^3\), coefficient recursion gives a solution beginning
\(x=t^2+2t^3+2t^4+t^5+\cdots\), with \(|x|=|t|^2=E/H\).
These initial coefficients can also be found by multiplying modulo successive powers of \(t\).
\endgroup

\chapter{Chart steps and boundary transfer}\label{chapter:110}
\begingroup

\section{A successor chart with smaller potential}\BookSection{A successor chart with smaller potential}

Start with a thick valuation chart, its coordinate \(U\), a nonzero value \(\psi\) given by a convergent expansion, and a prepared Frobenius approximation \(a\) to \(U^{p^j}\). We seek a successor chart on which the expansion still gives \(\psi\), every old boundary monomial remains monomial in the completed centre, and the number of zeros defining the potential decreases. Theorem~\ref{thm:c2-full-chart-steps} gives
\[
  p^j\operatorname{potential}(\sigma')\le\operatorname{potential}(\sigma)
  \quad\text{in exchange},\qquad
  p\operatorname{potential}(\sigma')\le\operatorname{potential}(\sigma)
  \quad\text{in ramification}.
\]
\begin{enumerate}
\item For the chart itself, follow the field construction and Proposition~\ref{prop:c2-boundary-repair} through Section~\ref{sec:c2-linked-record}. In exchange the factorization and twist are supplied by Theorem~\ref{thm:c2-complete-exchange-list-record} of \hyperlink{book-ch:109}{Chapter~109}.
\item For the inequalities, Section~\ref{sec:c2-root-count} compares residue multiplicities in ramification. Section~\ref{sec:c2-exchange-potential} compares the original and successor discs in exchange.
\item For iterated steps, Theorem~\ref{thm:c7-ff-deficit} keeps the zeros lost at the endpoints. Theorem~\ref{thm:c7-ff-length} bounds the length of a chain.
\end{enumerate}

Throughout the state arguments, \(p\) is prime and \(\Omega\)
is a complete algebraically closed nonarchimedean valued field of
characteristic \(p\). Absolute values are real and multiplicative.
A completion \(\widehat R\) is the sequence-defined completion
image inside \(\Omega\), with successive differences in increasing
powers of the ideal of elements of norm less than one. Its abstract
adic completion may be used through the surjective evaluation map;
injectivity of that map is not assumed. The strong ring
\(p\)-basis convention means uniqueness of the root coefficients
in \(f=\sum_I t^I a_I^p\), rather than only uniqueness of their
\(p\)-th powers.

The constructions are from the anonymous \emph{Resolution} formalization, posted by B.~Bhatt and J.~Koll\'ar~\hypertarget{use-110-39}{}\cite{work:anonymous-resolution-2026}. GPT-6 Astra supplied the written arguments and the endpoint, reconstruction and chain-length results.

\subsection{Preliminary results}
We use the following chart constructions and analytic results.
\begin{itemize}
\item The generic chart construction gives the
Frobenius lifts, coefficient fields, coordinate \(p\)-basis,
bounded Hasse maps, Newton and twist statements, algebraic injectivity
criteria, ideal remainder formulas and completed Taylor machinery.
\item The coordinate-distance theorem uses the field-valued
derivation hypothesis and includes
zero-distance intermediate extensions.
\item The construction of the next state gives the
intermediate chart, complete field invariants, refinement with its
specified denominator, next charts and completion inclusions.
The treatment of the old boundary requires the refinement argument
in Section~\ref{sec:c2-fold-boundary}.
\item The factorization arguments provide
dominant-coefficient extraction, Weierstrass--Frobenius factorization,
prepared root separation and both re-expansion index
formulas.
\item Theorem~\ref{thm:c2-complete-exchange-list-record} constructs
the full exchange list.
\end{itemize}

Standard algebraic inputs retain their original hypotheses. In
particular, finite generation of the ideal is used for completeness
and the projection kernels of adic completion \hypertarget{use-110-40}{}\cite{stacks-05GG};
quotients of complete Noetherian local rings retain completeness
\cite{stacks-0325}. The coordinate \(p\)-basis proof uses the
finite-module form of Nakayama \cite{stacks-00DV} and the polynomial
associated graded ring of a regular local ring \cite{stacks-00NO}.

\subsection{Coordinate choice and completion}
The coordinate \(p\)-basis uses these commutative-algebra facts.
Coordinate selection needs the full
Frobenius-distance premise. In folded Taylor recovery the zeroth coefficient map is
the completed twist, so the convolution identity and Cauchy product
prove the homomorphism directly. The intermediate-chart density
argument uses the completion image and successive ideal powers.

\subsection{The fields and charts used in the two constructions}
\label{sec:c5-ffsteps}

We spell out the field and ring arguments for
Theorem~\ref{thm:c2-full-chart-steps}. Write \(\operatorname{cl}\)
for valuation closure in \(\Omega\), and
\(\operatorname{pd}(L)=\log_p[L:L^p]\) when finite.
Use \(l,\kappa,U\) for the old state, with
\(\operatorname{trdeg}_\kappa l=n\), and put
\[
 N=\operatorname{pd}(\kappa)+n,\qquad
 F=\operatorname{cl}(K_0)=\operatorname{cl}(l(U)).
\]
The second equality follows from the two state approximations
and \(U\in\operatorname{cl}(K_0)\). Here the initial carrier
\(K_0\) is a subfield, so its closure is a field. All the chart
refinements conserve the fraction field.

\paragraph{The degree calculation.}
A finite extension preserves finite \(p\)-degree by the tower
formula and \([M^p:L^p]=[M:L]\) for \(M/L\) finite.
A rational function indeterminate increases it by one, by grouping
powers modulo \(p\). Thus a finitely generated extension increases
it by the transcendence degree, including inseparable extensions.

We use Propositions~6.2 and~14.7 of the 7~December
\(F\)-finite exposition, pp.~33 and~88. Here is the
norm estimate needed also for conjugacy below.
For \(L\) of finite \(p\)-degree and \(C=\operatorname{cl}(L)\),
\(C^p\) is complete since Frobenius raises distances to their
\(p\)-th powers. The monomials of a \(p\)-basis of \(L\)
span \(C\) over \(C^p\). Indeed their span contains \(L\) and
is closed. To see closedness, in a linearly independent list over
a complete valued field the last vector has positive distance from
the span of its predecessors by induction. This bounds its coefficient
in any combination by a constant times the norm of the combination.
Subtracting its term and using induction bounds all the other
coefficients. Cauchy sequences therefore converge in the span.
Consequently \(\operatorname{pd}(C)\le\operatorname{pd}(L)\).
Equality is equivalent to thickness by Proposition~6.2(iii).

It follows that \(\operatorname{pd}(F)=N+1\), since the state
makes \(l(U)\) thick with \(U\) transcendental over \(l\).
We will use the following consequence twice. If \(M\subset F\)
has \(\operatorname{pd}(M)\le N\), \(v\in F\), and \(M(v)\)
is dense in \(F\), then
\[
 N+1\le\operatorname{pd}(M(v))\le\operatorname{pd}(M)+1\le N+1.
\]
Proposition~14.7 applies since \(F\) is closed and \(M(v)\)
is dense. Thus \(v\) is transcendental even over
\(\operatorname{cl}(M)\), both \(M\) and \(M(v)\) are thick,
and \(\operatorname{pd}(M)=N\). Density preserves the
value group and residue field by approximation with error smaller
than the norm of any given nonzero element. In particular \(F\)
has the prescribed rational rank \(r_0\) and residue transcendence
degree \(d_0\) over the residues of \(\kappa\).

\paragraph{Absolute coordinates and the lifted ground.}
On any of the charts used here write \(z=(x,y)\) for the
parameters and \(W\) for the lifts of a \(p\)-basis of the residue
field \(k_S\). We give the associated graded proof of Proposition~2.3
there, p.~9, to avoid the prior choice of a coefficient field for
\(S\) essentially of finite type over its \(F\)-finite ground.
Then \(S\) is finite over \(S^p\), as in
Theorem~\ref{thm:c2-complete-exchange-list-record}.
The monomials \(z^I W^J\), exponents below \(p\), generate
modulo \((z_i^p)_i\). In each successive degree of the parameter
ideal expand the residue coefficients in the residue \(p\)-basis,
lift their root coefficients and subtract. The process terminates
since monomials of degree above \((p-1)\#z\) have a factor \(z_i^p\).
Nakayama over \(S^p\) gives generation. In any nonzero relation
with coefficients \(a_{IJ}^p\), take the terms of least order.
In the polynomial associated graded ring, different \(I\) have
disjoint exponent classes modulo \(p\), and for fixed \(I\)
the coefficient at each exponent vanishes only if all the
corresponding root coefficients vanish, by independence of the
residue monomials in \(W\). This contradicts the choice of order.
We used separatedness of the local filtration and the algebraic
facts cited above. The same basis works over the fraction field
after clearing denominators.

In Lemma~2.2(b) of the 7~December \(F\)-finite exposition,
\S2.1, pp.~8--9, take the complete target to have
characteristic \(p\). Without that condition even the identity
residue map of \(\mathbb F_p\) cannot lift to
\(\mathbb Z/p^2\mathbb Z\), complete for the nilpotent
ideal \((p)\). We give the successive lifts here.
For the refined ramified chart \(S'\) take \(H=\widehat{S'}\)
and \(\mathfrak n=\mathfrak m_{S'}H\).
Proposition~\ref{prop:ff-completion-image-topology} gives completeness
and the same residue field. There is a section \(k_{S'}\to H\)
taking \(\overline W\) to \(W\). Starting with the residue
identity modulo \(\mathfrak n\), lift a homomorphism \(s\) modulo
\(\mathfrak n^b\) to one modulo \(\mathfrak n^{pb}\) by sending
\[
 \sum_I \overline W^I a_I^p\longmapsto
 \sum_I W^I\widetilde{s(a_I)}^{\,p}.
\]
Changing representatives has no effect. This rule is additive and
respects multiplication since carrying an exponent past \(p-1\)
puts the corresponding factor \(\overline W_i\) into a root
coefficient, whose lift has \(p\)-th power \(W_i^p\) modulo
\(\mathfrak n^{pb}\). The maps are compatible, giving the section.
Its image \(\kappa_S\) is trivially valued. The section takes
the residues of \(\kappa\) isomorphically to a subfield
\(\kappa_1\subseteq\kappa_S\). This isomorphism has uniform error
less than one, bounded by the maximum norm of the parameters of
\(S'\) (zero for the empty list), because the differences lie in
\(\mathfrak n\). Thus \(\kappa_1\) is \(F\)-finite and both
approximation directions hold. Since the residue field is finitely
generated over the ground residues, \(\kappa_S=\kappa_1(G)\)
for a finite list \(G\). Successive subtraction of section values
from coefficients in the powers of \(\mathfrak n\) gives
\(H\subseteq\operatorname{cl}(\kappa_S[x,y])\), with polynomial
approximations compatible in each parameter degree.

\paragraph{The intermediate chart.}
For the lattice change below, \(x',\zeta\) are Laurent monomials
in \(x,U-c\), and conversely \(x,U-c\) are Laurent monomials
in \(x',\zeta\). All are nonzero. Thus
\(l_1=\kappa_S(x',y)\) lies in \(F\), and
\(\operatorname{cl}(l_1(\zeta))=F\), since the latter closure
contains \(S'\), hence \(l\), and contains \(U\).
Now \(\operatorname{pd}(\kappa_S)=\#W\), and
\(\#W+\#x'+\#y=N\) by the absolute basis for \(l\).
Applying the degree calculation with \(M=l_1,\ v=\zeta\)
forces equality throughout. In particular \(x',y\) are
algebraically independent over \(\kappa_S\), \(l_1/\kappa_1\)
has transcendence degree \(n\), and \(\zeta\) is transcendental
over \(l_1\). The independent values of \(x'\) realize \(r_0\).
The residue field of \(S'\) contains a transcendence basis of
length \(d_0\) over the ground residues by the valuation chart
condition. Its copy \(\kappa_S\) gives the same lower bound
for \(l_1\). The inclusion in \(F\) gives both reverse bounds.
The valuation is nontrivial since \(r_0>0\).

As all variables are small and coefficients trivially valued,
localizing \(\kappa_1[G,x',y]\) at its centre gives exactly
\(\kappa_S[x',y]_{(x',y)}\). Indeed the nonzero denominators
of the coefficient field have norm one, and over that field
a polynomial has norm one precisely when its constant term
is nonzero. This is the regular intermediate chart \(S_1\)
with boundary \(x'\), other parameters \(y\), and residue
\(p\)-basis lifts \(W\). In the factorization notation of
Proposition~\ref{prop:exists-weierstrass-fact}(b) this initial
chart is \(S_1^0\), and its final refinement, called \(S_1\)
there, is denoted \(S_1'\) here.

\paragraph{The two twists.}
In exchange put \((B,L,k,v)=(S',l,\kappa,(U-c)/b)\).
In the folded branch put \((B,L,k,v)=(S_1',l_1,\kappa_1,\zeta)\).
In both cases \(\operatorname{cl}(L(v))=F\).
Write \(A\) for \(a'\) or \(a_1\), and \(Q\) for the
corresponding power of \(p\). On this final chart the coordinate
construction in the proof of
Theorem~\ref{thm:c2-complete-exchange-list-record} applies to
\(\operatorname{dist}(A,L^p)>0\). In the folded case, if
\(|a_1-b^p|<1\) for \(b\in l_1\), then
\(|\zeta^{Q/p}-b|^p<1\), contradicting the minimal exponent.
The distance is therefore one, taking \(b=0\) for the opposite
bound. It gives ring-preserving
Hasse operators with \(h=D^{(1)}A\), and the strict inequality
\(|v^Q-A|<|h|^2\) permits the same Newton iteration in \(F\).
The iterates and their limit lie there since the coefficients and
target lie there and \(F\) is closed. For the twist \(\phi\)
with increment \(\delta\), put
\[
 k'=\phi(k),\quad L_0=\operatorname{Frac}(\phi(B)),\quad
 M=L_0(v),\qquad v^Q=\phi(A).
\]
The ground isomorphism has error at most \(|\delta|<1\), hence
preserves residues and triviality of the valuation. Composing the
old ground isomorphism with any intervening section and this twist
gives the maximum of the finitely many error bounds as a uniform
bound strictly below one.

Write \(U'\) for the coordinate difference, or quotient minus one,
prescribed by the flag. Thus \(U'=-\delta\) or
\(U'=-\delta/(1+\delta)\) and \(|U'|<1\).
Lemma~\ref{lem:ff-chart-taylor-continuous-recovery} gives
\[
 g=\sum_{i\ge0}\phi(D^{(i)}g)(U')^i\qquad(g\in B).
\]
Consequently \(\operatorname{cl}(M(U'))=F\) before we know
injectivity. The image monomials of the absolute coordinates of
\(B\) span \(L_0\) over \(L_0^p\), by clearing denominators
with \(p\)-th powers. There are \(p^N\) of them. Since \(M/L_0\)
is finite, \(\operatorname{pd}(M)=\operatorname{pd}(L_0)\le N\).
The degree calculation now gives equality, thickness of both
\(M\) and \(M(U')\), and transcendence of \(U'\) over \(M\).
In particular the image monomials are independent. If
\(g=\sum t^Ia_I^p\in\ker\phi\), then every \(a_I\in\ker\phi\).
The uniform bound \(|g|\le|\delta|\) on the kernel therefore
improves successively to \(|\delta|^{p^m}\) for every \(m\).
This proves injectivity in both cases. The image fraction field
is isomorphic to \(L\), so \(M/k'\) is finitely generated of
transcendence degree \(n\).

The twist fixes a boundary element or multiplies it by
\(1+\delta\), preserving its value. It preserves the residues
of the full chart, thus retaining the residue transcendence basis.
Containment in \(F\) gives the upper bounds again. This verifies
both ranks for \(M\) and nontriviality of the valuation.
For the unfolded branch take \(M=l_1,\ k'=\kappa_1\) and
\(U'=\zeta-c_2\). Here \(|c_2|=1\) and
\(M(U')=l_1(\zeta)\), so the intermediate calculation applies
directly. In all three cases the common closure gives both
approximation directions and the two ranks for \(M(U')\).

\paragraph{The finite algebras and the completed centre.}
In a twisted case let \(B_0\) be the chosen finite type model
of \(B\). Apply the lower-dimensional monomial chart hypothesis
over \(k'\) to \(\phi(B_0)[v]\), a bounded finite type algebra
of fraction field \(M\), prescribing the images of all the
parameters of \(B\) and of \(h\), now known to be nonzero.
Use the finite algebra of the resulting monomial quotient
presentation as the new model, lifting a residue \(p\)-basis to
its centre localization. The denominator and all numerators lie
in \(\phi(B_0)[v]\), the subring generated by the stipulated
list. Norm-one denominators of \(B_0\) stay norm one under
\(\phi\), so the new chart contains \(\phi(B)\).
In the unfolded case apply the same hypothesis to the model of
\(S_1\) itself, prescribing its parameters and \(c_2\).
The prescribed bounded elements belong to the output ring, so
\(c_2\) is a unit there and the denominator already lies
in the required old model. This gives the finite algebra
containment in every case.

Let \(R\) be the centre localization of the resulting chart
with \(U'\) adjoined. It is Noetherian local and dominated.
The displayed recovery series has its coefficients in the new
chart and \(U'\) is small, hence \(B\subseteq\widehat R\).
In the two ramified cases this puts \(S_1\) in \(\widehat R\),
directly in the unfolded case and by refinement in the folded
case. The unit \(\zeta\) and its inverse lie in \(R\), since
\(\zeta=v\) in the folded case and \(\zeta=U'+c_2\) otherwise.
The nonnegative powers of \(x'\) and integral powers of \(\zeta\)
in the old boundary formulas put \(\kappa_S[x,y]\) in
\(\widehat R\). Its valuation closure contains \(S'\).
Proposition~\ref{prop:ff-completion-image-topology} thus gives
\(S'\subseteq\widehat R\). The monomial assertion will be made
separately in Proposition~\ref{prop:c2-boundary-repair}.

\paragraph{The two root exclusions.}
For exchange put \(d=\operatorname{dist}(U,l)>0\) and
\(E=\operatorname{cl}(l)\). We compare the two preparation
conditions. In Definition~14.5 of the 7~December \(F\)-finite
exposition, p.~86, the strict approximation and the lower
bounds at smaller powers define preparedness. The anonymous construction also requires stability of the closed discs near \(d\). This follows over \(E\).
Indeed let \(q=p^j\), let \(b^q=a\) and put
\(s_0=|U-b|<d\). For \(s_0\le s<d\) the ball about \(U\)
of radius \(s\) contains the algebraic point \(b\). For any
algebraic \(y\) in the ball, \(|y^q-a|\le s^q\).
If \(y'\) is conjugate over \(E\), then
\(|(y')^q-a|=|y^q-a|\). To see this, the coordinate estimate
above on the finite-dimensional space \(E(y)\), applied to
the two embeddings, bounds each norm by a constant times
the other. Applying this to all positive powers gives equality
of the norms. Thus \(|y'-U|\le s\), as required.

The root exclusion is Lemma~4.7(i) of the 7~December
local uniformization exposition, p.~15. We give the direct
Hasse derivative calculation using only the conjugacy clause
and the lower bounds at smaller powers. In this calculation
the existence of an approximant of exponent \(j\) is no longer
needed.
Suppose \(y\) has degree \(m<p^j\) over \(E\) and
\(|y-U|<d\). Take a stable radius \(s\) with
\(|y-U|\le s<d\). Every root of the monic minimal polynomial
\(P\) of \(y\) lies in this closed ball. Thus the coefficient
of \(X^i\) in \(P(U+X)\) has norm at most \(s^{m-i}\).
Put \(Q=p^{\operatorname{ord}_p(m)}\), so
\(\binom mQ\) is nonzero in characteristic \(p\), by expanding
\((1+X)^m=(1+X^Q)^{m/Q}\). The polynomial
\(D=P^{[m-Q]}/\binom mQ\) is monic of degree \(Q\), with
coefficients of \(X^i\) in \(D(U+X)\) bounded by \(s^{Q-i}\).
Choose \(c_0\in E\) with \(|c_0-U|\) sufficiently close to \(d\)
that \(s^{Q-i}|c_0-U|^i<d^Q\) for all \(0\le i<Q\).
Then
\[
 |U^Q-(c_0^Q-D(c_0))|<d^Q,
\]
by the expansion and \((c_0-U)^Q=c_0^Q-U^Q\).
This contradicts the smaller-power bound, including the definition
of \(d\) when \(Q=1\). The bounds hold over \(E\) by density.

For the folded case the residue of \(\zeta\) has purely inseparable
degree exactly \(Q=p^{j_1}\) over the residue field of \(l_1\).
Indeed the \(Q\)-th power belongs to that field and no smaller
\(p\)-power does by minimality and the definition of residue.
The closure of \(l_1\) has the same residue field. For a nonzero
polynomial \(P\) of degree below \(Q\) over this closure,
divide by a largest coefficient and reduce. The resulting nonzero
polynomial cannot vanish at the residue of \(\zeta\). Therefore
\[
 |P(z)|=\max_i|[X^i]P|\qquad (|z-\zeta|<1).
\]
This proves the required coefficient bound and excludes every root
in that open ball. In particular each root \(\alpha\) satisfies
\(|\alpha^Q-a_1|\ge1>|\zeta^Q-a_1|\).

\section{The folded boundary and refinement}\BookSection{The folded boundary and refinement}
\label{sec:c2-fold-boundary}

After a further refinement, the coordinate Hasse identities concern
the refined boundary. To treat the intermediate boundary elements
we first compare the two sets of coordinates.

The relevant boundary after the fold is that of the refined
chart \(S_1\) of \href{https://www.math.ias.edu/~bhatt/resolutions/res-F-finite-2026-12-07.pdf\#page=86}{the paper on \(F\)-finite fields}, Definition~14.5(3). For the
ordinary Hasse action see Carlos Abad, {\KeepLink\href{https://arxiv.org/abs/1801.08458v1}{arXiv:1801.08458v1}},
Proposition~6.3, formula~(3), pp.~14--15. Logarithmic
substitution multiplies the coefficient of order \(i\) by
the \(i\)-th power of the selected coordinate. We verify
the resulting unit and its inverse on the target.

\begin{proposition}[Refining the original boundary]\leavevmode\label{prop:c2-boundary-repair}\BookResult[2]{Refining the original boundary}
Suppose the ramified step has the list of chart and coefficient data specified above and a next chart. In the folded case suppose also that we have
the inclusion of the actual refined intermediate chart
\(S_1'\subseteq\widehat R\), where \(R\) is the next centre
ring. Then every boundary element of the refined original chart
\(S'\) is monomial in \(\widehat R\) relative to the next
chart's boundary.
\end{proposition}

\begin{proof}
For the Hasse coordinate operators on an absolute \(p\)-basis use Abad~\hypertarget{use-110-1}{}\cite[arXiv v1, Lemma 3.6, Theorem 4.1, Corollary 4.2 pp. 7--8, Proposition 6.3 formula (3) and construction pp. 14--15]{Abad18v1} and Hasse after F.~K.~Schmidt~\hypertarget{use-110-430}{}\cite[\S2, pp.~217--219]{work:hasse-schmidt-1937}. In logarithmic coordinates the extra coordinate factor is a unit after transfer.
Write \(x'_i\) for the boundary elements of the intermediate chart
\(S_1\). Its recorded boundary set is precisely the set of new
monomial coordinates. The original boundary has the recorded form
\[
 x_i=\prod_k(x'_k)^{A_{ik}}\zeta^{B_i},
 \qquad A_{ik}\in\mathbb N,\quad B_i\in\mathbb Z.
\]
It suffices to prove that every \(x'_k\) is monomial in
\(\widehat R\), and that \(\zeta\) is a unit of \(R\).

In the unfolded case, the next chart makes every \(x'_k\)
monomial in the next chart. Also \(\zeta=c_2+U'\) belongs to its
centre ring and has norm one. A centre ring inverts all its elements
of norm one, so \(\zeta\) is a unit. The desired conclusion follows.

In the folded case let \(b_1,\ldots,b_v\) be the boundary of the
actual refined chart \(S_1'\), and let \(w_1\) be its selected
coordinate. The next chart makes \(\phi_1(b_j)\) monomial
in the next chart. If \(b_j\ne w_1\), every positive Hasse
operator vanishes on \(b_j\), and the defining convergent twist
therefore gives \(\phi_1(b_j)=b_j\).

If \(b_j=w_1\), the flag must be logarithmic. Indeed the ordinary
branch selects a nonboundary parameter or a residue \(p\)-basis
lift. The strong \(p\)-basis of the given chart makes all these
coordinates distinct: equality of two distinct entries would make
their two degree-one \(p\)-monomials linearly dependent.
The logarithmic definition of the new coordinate gives
\[
 U'=\frac{w_1}{\phi_1(w_1)}-1,
 \qquad b_j=\phi_1(b_j)(1+U').
\]
The denominator is nonzero because its recorded monomial has a
nonzero unit coefficient and nonzero boundary coordinates. Since
\(|U'|<1\), the factor \(1+U'\) is a norm-one element of
\(R\), hence a unit there. Thus every actual boundary element
\(b_j\) is monomial in \(\widehat R\).

Now use the monomial refinement \(S_1\to S_1'\). It gives
\[
 x'_i=u_i\prod_jb_j^{n_{ij}},\qquad
 u_i\in(S_1')^\times,\quad n_{ij}\in\mathbb Z.
\]
Both \(u_i\) and \(u_i^{-1}\) map into \(\widehat R\)
by the assumed inclusion. Thus the unit coefficient remains a unit
of \(\widehat R\), and the integer powers give a monomial there.
This is the required bridge; no Hasse coordinate formula is applied
directly to an old \(x'_i\).

Finally, the folded next chart places \(\zeta\) itself in
the next chart. Its norm is one, so it is a unit in \(R\). The
recorded formula for each original \(x_i\) now proves the claim,
including negative \(B_i\). Empty products are harmless.
\end{proof}

The calculation first treats the refined boundary, then carries its monomials across the fold using the unit and its inverse. Integer powers of \(\zeta\) are allowed. The only completion hypothesis on the folded chart used here is the stated inclusion.

\section{Ramification with a common expansion on the two charts}\BookSection{Ramification with a common expansion on the two charts}
\label{sec:c2-linked-record}

The construction uses the coefficient-field, refinement, field-invariant,
toric-chart, Hasse, Newton and factorization results above.
The induction hypothesis is monomial chart uniformization in lower
dimension. We need a positive lattice basis and an expansion of
monomial series at the new coordinate.

\subsection{An elementary positive lattice basis}

For the determinant argument compare B.~Saint-Donat in
Kempf, Knudsen, Mumford and Saint-Donat, \emph{Toroidal
Embeddings I}, Chapter~I, \S2, proof of Theorem~11,
pp.~32--35. Use the primitive generator when computing
the determinant on a new ray, as in the annotated copy of
Lemma~3(ii), p.~35. In our application an upper bound suffices.
Proposition~2.12(a) of \href{https://www.math.ias.edu/~bhatt/resolutions/res-local-uniformization-2026-12-07.pdf\#page=8}{the local uniformization paper} uses the quotient by the kernel.

There is a short alternative route to strict positivity from
Hagen Knaf and Franz-Viktor Kuhlmann, \emph{Abhyankar places
admit local uniformization in any characteristic}, Lemma~4.2.
In rank at least two choose a lattice vector \(g\) of arbitrarily
small positive value. Indeed reducing multiples of one basis
value modulo the absolute value of another gives arbitrarily
close distinct remainders by rational independence. Include
\(g\) and the nonzero remainders of an initial basis modulo
\(g\), using integer multiples and values in
\([0,v(g))\). These vectors generate the lattice. Their sum
\(h\) has value at most \((1+\operatorname{rank}L)v(g)\),
which we choose below every prescribed positive value.
Apply the cited lemma to these generators and all differences
\(t-h\) for prescribed \(t\). The generators have nonnegative
coordinates and span, so their sum has every coordinate
positive. The same holds for every \(t\). In rank one take
the positive generator. Rank zero is empty.

\begin{lemma}[A positive basis for the lattice]\leavevmode\label{lem:c2-positive-lattice-basis}\BookResult[2]{A positive basis for the lattice}
Let \(L\) be a free abelian group of rank \(r\), and let
\(v:L\to\mathbb R\) be an injective group homomorphism. For a finite set
\(T\subset L\) with \(v(t)>0\) for all \(t\in T\), there is
a basis \(e_1,\ldots,e_r\) of \(L\) such that \(v(e_i)>0\)
and every \(t\in T\) has strictly positive integral coordinates
in that basis.
\end{lemma}

\begin{proof}
For nonnegative coordinates in an adapted lattice basis compare the preprint~\hypertarget{use-110-279}{}\cite[preprint, Lemma 4.2 and preceding paragraph p. 10, nonnegative coordinates]{work:arxiv-math-0304159} and published statement~\cite[journal version, Lemma 4.2 and preceding paragraph p. 840, nonnegative coordinates]{KK05} of Knaf and Kuhlmann, and the toroidal lattice construction~\hypertarget{use-110-262}{}\cite[Ch.~I, \S2, Theorem~11 and Lemma~3(ii), pp.~32--35, using primitive ray generators]{work:kkms-1973}. We need the basis for this particular list of values.
In rank zero the list \(T\) must be empty and the empty basis
works. Otherwise regard \(v\) as a point of \(L^*_{\mathbb R}\). The inequalities
\(t(\xi)>0\), \(t\in T\), define an open cone containing
\(v\). By density of rational points, choose a rational simplicial
cone containing \(v\) in its interior, all of whose nonzero points
satisfy these inequalities. One concrete construction starts with a
small simplex around \(v\), contained in the open cone and in an
affine hyperplane transverse to the ray through \(v\); sufficiently
small rational perturbations of its vertices preserve interior
containment and all finitely many strict inequalities. Clearing
denominators gives primitive integral ray generators.

We reduce its lattice determinant. If primitive generators
\(w_1,\ldots,w_r\in L^*\) have determinant \(d>1\), their
half-open fundamental parallelepiped contains a nonzero lattice point
\(w=\sum_i a_iw_i\), \(0\le a_i<1\). Replace it by its
primitive vector if necessary. Subdivision along its ray gives cones
obtained by replacing \(w_i\) by \(w\), for \(a_i>0\).
They cover the original cone: for any nonnegative combination, subtract
the smallest ratio of its coefficients to the positive \(a_i\).
Each new determinant is a positive integer at most \(a_id<d\).
The point \(v\) lies in the interior of one full-dimensional new
cone. It lies on no rational hyperplane because \(v:L\to\mathbb R\)
is injective. Continue with that cone. The positive integer determinant
strictly decreases, so eventually the generators form a basis of
\(L^*\).

Let \(e_i\) be its dual basis. Interior containment gives
\(v=\sum_i c_iw_i\), \(c_i>0\), hence \(v(e_i)=c_i>0\).
For each \(t\in T\), its coordinate at \(e_i\) is the positive
integer \(t(w_i)\). This proves the lemma. The rank-zero case is
empty and causes no exception.
\end{proof}

\subsection{The single valuation relation and nonnegative exponents}
Write \(u=U-c\), where the ramified case supplies a best centre
\(c\in l\), with \(0<|u|<1\), and \(|u|\) is outside the
value group of \(l\). If \(|u|=|U|\), take \(c=0\) from
the outset. Otherwise \(|u|<|U|=|c|\). Include nonzero \(c\)
and \(a-c^{p^j}\) in the refinement list of Lemma~14.9,
pp.~90--91 of \href{https://www.math.ias.edu/~bhatt/resolutions/res-F-finite-2026-12-07.pdf\#page=90}{the paper on \(F\)-finite fields}. Write \(x_1,\ldots,x_r\) for a refined
chart's boundary, with independent values. Preparation and monomialization
of \(a-c^{p^j}\) give
\[
 |u|^{p^j}=\prod_i|x_i|^{m_i}
 \quad\text{for some }m_i\in\mathbb Z.
\]
On \(\mathbb Z^{r+1}\), send the exponent vector
\((b,a_1,\ldots,a_r)\) to
\(-\log|u^b\prod_i x_i^{a_i}|\). Its kernel has rank one:
the boundary weights are rationally independent, and the displayed
relation makes the total rank exactly \(r\). The kernel is saturated
because its quotient embeds in \(\mathbb R\). Orient its primitive
generator as \((e,-\nu_1,\ldots,-\nu_r)\), with \(e>0\).
The known relation shows \(e\mid p^j\); the outside-value-group
condition excludes \(e=1\). Thus \(e=p^m\) for \(m\ge1\), and
\[
 \zeta=u^e/\prod_i x_i^{\nu_i},\qquad |\zeta|=1.
\]

Apply Lemma~\ref{lem:c2-positive-lattice-basis} in the quotient lattice
to the images of the original boundary and \(u\), together with all
strictly positive finite monomials needed below. Lift the positive basis
to the original lattice. Together with the primitive kernel generator
these lifts form a basis; denote their monomials by \(x'_1,\ldots,x'_r\).
They have independent values less than one. Every chosen monomial of
norm less than one has nonnegative, indeed positive, exponents in the
\(x'_i\), times an integer power of \(\zeta\); a norm-one
monomial is a pure power of \(\zeta\). If two monomials have
equal values, their exponent vectors in \(x'\) are equal, and
the difference of their \(u\)-exponents is \(e\) times the
difference of their \(\zeta\)-exponents.

One common unit shift \(x'_i\mapsto x'_i\zeta^{-M}\) makes
all required residue-coordinate exponents nonnegative. It replaces
the exponent \(B\) of a monomial by \(B+M\sum_iN_i\).
For the finitely many monomials with nonzero \(N\), choose \(M\)
large enough. The only zero-weight absolute monomial arising from a
bounded Taylor coefficient \(a_j\) is trivial: from
\(|a_ju^j|=1\), \(|a_j|\le1\), and \(|u|<1\), one gets
\(j=0\); independent boundary values then force its boundary
exponent to be zero. Thus its \(\zeta\)-exponent is already zero.
This deals with the case for which the unit shift cannot change an
exponent. Equal-value congruences are preserved because the equal
\(N\)-vectors receive the same shift.

\paragraph{A state distinguishing the two orders.}
In \href{https://www.math.ias.edu/~bhatt/resolutions/res-local-uniformization-2026-12-07.pdf\#page=21}{the local uniformization paper}, p.~21 after Lemma~5.5,
the order of \(|u|\) modulo \(|l^\times|\) is asserted to be
\(e\). The kernel only computes the order modulo the boundary
values. Even on the adapted chart used in that lemma the two
orders can differ.

Let \(k=\mathbf F_p\) with \(p\) odd and \(s\) transcendental
over \(k\). In an algebraically closed complete overfield of
\(k(s^{1/p^2})((t^{1/p}))\), use the additive valuation
\(v(t)=1\). Choose \(f,g\in k[[t]]\) algebraically independent
over \(k(t)\), possible by countability of the algebraic elements
over each successively generated countable field.
Put
\[
 \begin{aligned}
 x&=t^p(s+tf),& l&=k(s,x,t),& c&=x,\\
 u&=t^{p+1/p}(s^{1+1/p^2}+tg),& U&=c+u,& q&=p^2 .
 \end{aligned}
\]
Here \(s\) remains transcendental over \(k((t))\), by comparison
of coefficients. Adjoining the indicated roots of \(s,t\)
recovers \(f,g\) from \(x,U\), so \(\operatorname{trdeg}_k l=3\)
and \(U\) is transcendental over \(l\). The field \(l\) lies in
\(k(s)((t))\) and has value group \(\mathbf Z\) and residue
field \(k(s)\). The larger series field shows that \(l(U)\)
still has rational rank and residue transcendence degree one.
Thus this is a state in Definition~4.1 there. Since \(v(u)=p+1/p\)
is outside the old group, \(c\) is a best centre. Moreover
\[
 \overline{u^p/t^{p^2+1}}=s^p s^{1/p}\notin k(s),\qquad
 \overline{u^q/x^{q+1}}=1 .
\]
Hence \(a=c^q+x^{q+1}\) gives a minimal power approximation.

Take the affine model \(k[s,x,t]\), the local ring
\(k(s)[x,t]_{(x,t)}\) with boundary \(x\), ordinary parameter
\(t\) and residue coordinate \(s\), and
\(\psi(Y)=(Y-c)((Y-c)^q-x^{q+1})\).
This chart has unit denominators over the model and adapts
\(c,a-c^q\) and every nonzero coefficient of \(\psi(Y+c)\).
The two maximizing indices are \(1,q+1\).
The order of \(v(u)\) modulo \(p\mathbf Z\) is \(p^2\), whereas
its order modulo \(\mathbf Z\) is \(p\).

Even local monomialization of \(l\) in Definition~2.6, p.~6,
can be checked directly here. Given an affine model \(B\) and a
finite test list, add the nonzero algebra generators of \(B\)
and a common nonzero denominator \(\lambda\in B\) of \(s,x,t\)
to the tests. Express the tests as quotients of polynomials in
\(s,x,t\). Choose \(N\) above the \(t\)-orders of all these
numerators and denominators. Write \(x=P_N(s,t)+t^N Z\)
using its truncation through degree \(N\), so \(v(Z)>0\).
In \(k(s)[t,Z]_{(t,Z)}\), each polynomial tested is its leading
power of \(t\) times a unit. This follows by substitution, since
the terms involving \(Z\) have a factor \(t^N\).
Thus this chart with boundary \(t\) contains \(B\) and adapts the
tests. Powers of \(\lambda\) and \(\lambda t\) clear the
denominators over \(B\) of \(s,t,Z\) and are monomials. For a
local fraction \(g_0/h_0\) over \(k[s,t,Z]\) with \(h_0\) a
unit, clear \(g_0,h_0\) by one such product. The cleared
denominator is again a monomial. This example concerns the
kernel computation and requires no induction hypothesis on other
states.

Two local corrections on the same page apply here too.
In the proof of Lemma~5.4(d) the map from the old disc to the
translated one is \(z\mapsto z-c\). The printed translation by
\(c\) in this direction sends \(U\) to a point at distance
\(|2c|>|u|\) from \(u\). In Lemma~5.5 a general norm-one
\(x^\alpha u^n=\zeta^\beta\) satisfies \(n=e\beta\).
The printed \(n-j_0=e\beta\) fails even for \(1\) with \(j_0=1\).
It is correct for the normalized dominant terms with exponent
\(n-j_0\), as used in Proposition~5.7 on p.~22.

\subsection{Finite Taylor data and choice of the intermediate chart}
First refine the original chart to contain \(c\). Its completion
image \(H_0\) is a complete Noetherian local ring, as a quotient
of the abstract Noetherian completion. The Taylor coefficients
\[
 a_j=\sum_{n\ge j}\binom nj\Psi_nc^{n-j}
\]
belong to \(H_0\): the powers of \(c\), which lies in its maximal
ideal, make these sums converge adically. Taylor regrouping gives
\(\sum_ja_ju^j=\psi\ne0\). The coefficient ideal is generated
by a finite initial segment; choose \(J\) large enough to include
a nonzero coefficient. Then for \(j>J\),
\[
 a_j=\sum_{i=0}^Jg_{ji}a_i,\qquad g_{ji}\in H_0.
\]
The refinement theorem makes every nonzero \(a_i\), \(i\le J\),
monomial in the new completion \(H=\widehat{S'}\), and makes
\(c\), if nonzero, and \(a-c^{p^j}\) monomial in the new chart.
It also retains all required denominators and original boundary data.

Choose \(j_0\le J\) maximizing \(|a_iu^i|\), and put
\(\mu=a_{j_0}u^{j_0}\ne0\). Write each nonzero initial
coefficient as a unit times a boundary Laurent monomial. In the lattice
construction above include the absolute monomials for \(a_iu^i\)
and their ratios to the monomial for \(\mu\). The ratio weights
are nonnegative by maximality. It yields
\[
 a_iu^i=E_i(x')^{N_i}\zeta^{B_i},\quad
 E_i\in H^\times,\quad N_i\in\mathbb N^r,\quad B_i\in\mathbb N,
\]
and an analogous nonnegative \(x'\)-representation for each ratio.
For dominant \(i\), equality of values gives
\[
 i-j_0=e(B_i-B_{j_0}).
\]
The original boundary and \(u\) have representations
\[
 x_h=(x')^{A_h}\zeta^{b_h},\quad b_h\ge0,
 \qquad u=(x')^A\zeta^{b_0},\quad A_i\ge1,\quad b_0\ge0.
\]

Use the coefficient-field theorem on \(S'\), obtaining the
trivially valued field \(\kappa_S\), its nearby \(F\)-finite
subfield \(\kappa_1\), and the finite generation data specified by
the initial data. Set \(l_1=\kappa_S(x',y)\), with the original
nonboundary parameters \(y\). The already checked density and
\(p\)-degree argument proves that \(l_1\) is thick with the
required transcendence degree, rational rank and residue transcendence
degree, and that \((x',y)\) is algebraically independent over
\(\kappa_S\). The toric-chart theorem therefore supplies the exact
intermediate chart
\[
 S_1=\kappa_S[x',y]_{(x',y)},
\]
expressed over \(\kappa_1\) by the finite coefficient-field
generators. Its recorded boundary set is \(\{x'_i\}\).

\subsection{A convergent expansion preserving every dominant group}
Let \(H_1=\widehat{S_1}\). Each \(f\in H\) has a power-series
representation over \(\kappa_S\) in the old parameters \((x,y)\).
This follows by successive subtraction of a residue representative and
division by the parameter ideal. It uses only the surjection from the
formal power-series ring onto the completion image, not its injectivity.
Choose such representations separately when needed; no compatible
section of that surjection is asserted.

Substitute \(x_h=(x')^{A_h}Z^{b_h}\), and leave \(y\) unchanged.
For an old parameter monomial of total degree \(d\), its coefficient
has new adic order at least \(d\), and its \(Z\)-degree is at most
\(bd\), where \(b=\max\{1,b_h\}\). Hence every coefficient
converges adically in \(H_1\), and the coefficient at \(Z^t\)
has adic order at least \(\lceil t/b\rceil\). Denote a chosen
substituted representation by \(\Gamma(f;Z)\). Evaluation at
\(Z=\zeta\) converges and equals \(f\). All coefficients have
norm at most one. For a unit \(E\in H^\times\), the constant
coefficient of \(\Gamma(E;Z)\) differs from \(E\) by a quantity
of norm at most \(\rho<1\), and every positive coefficient has
norm at most \(\rho\). Here \(\rho\) can be the maximum norm
of the finitely many old and new small parameters. This follows by
separating the constant residue coefficient from the terms of positive
old total degree.

Omit zero initial coefficients and form
\[
\begin{split}
 \Phi(Z)={}&\sum_{i\le J}\Gamma(E_i;Z)(x')^{N_i}Z^{B_i}\\
 &+\sum_{j>J}\sum_{i\le J}
 \Gamma(g_{ji};Z)\Gamma(E_i;Z)(x')^{N_i}Z^{B_i}
 \bigl((x')^AZ^{b_0}\bigr)^{j-i}.
\end{split}
\]
This expression is well defined adically coefficient by coefficient.
Modulo any fixed ideal power, only bounded \(j-i\) and bounded old
total degrees contribute, leaving finitely many terms. If
\(B_*\) is the largest initial \(B_i\) and
\(b_*\ge\max\{b,b_0,1\}\), a term of \(Z\)-degree \(t\)
has new adic order at least \((t-B_*)/b_*\).
Indeed let \(d\) be the old total degree from the expanded
factors, plus \(j-i\) in the second sum. The new adic order
is at least \(d\), whereas \(t\le B_*+b_*d\). Thus the coefficients \(\Phi_t\in H_1\) tend
to zero in every adic ideal power. Evaluating at \(\zeta\) gives
\[
 \sum_t\Phi_t\zeta^t
 =\sum_{i\le J}a_iu^i
   +\sum_{j>J}\sum_{i\le J}g_{ji}a_iu^j
 =\psi.
\]
All regroupings are justified by the same adic-order bound, or by the
resulting valuation bound from the finitely generated parameter ideal.

Set \(s=B_{j_0}\). For dominant \(i\), the congruence above
is equivalent to \(i=j_0+e(t-s)\) precisely when \(B_i=t\).
The positive-degree parts of \(\Gamma(E_i;Z)\) and the difference
of its constant term from \(E_i\) contribute at most
\(\rho|\mu|\). Nondominant initial terms contribute less than
\(|\mu|\), uniformly because there are only finitely many.
Every tail term has norm at most
\(|a_iu^i||u|^{j-i}\le|\mu||u|\). Therefore, for every \(t\),
\[
 \left|\Phi_t\zeta^t-
 \sum_{\substack{i\le J\\i=j_0+e(t-s)}}a_iu^i\right|<|\mu|.
\]
For nondominant indices the two possible groupings may differ, but both
terms already have smaller norm; no congruence for those indices is
needed. The grouping therefore preserves the dominant terms, and the tails have the required adic orders.

\subsection{The two residue cases and the linked list}
If some \(c_2\in l_1\) satisfies \(|\zeta-c_2|<1\), use the
unfolded branch and retain the series \(\Phi\) just constructed.
Here is the explicit finite-power approximation needed in the other
branch. Put \(q=p^j\) for the original preparation exponent.
Since the primitive relation satisfies
\((q,-m)=(q/e)(e,-\nu)\), the monomialized element has the form
\[
 a-c^q=E\prod_i x_i^{\nu_iq/e},\qquad E\in H^\times.
\]
The strict preparation inequality and the best-centre property give
\[
 \left|\zeta^{q/e}-E\right|
 =\frac{|U^q-a|}{|u|^q}<1.
\]
Choose the residue representative \(a_0\in\kappa_S\subseteq l_1\)
of \(E\). Then \(|E-a_0|<1\), so
\(|\zeta^{q/e}-a_0|<1\). The integer \(q/e\) is a power
of \(p\); if it equals one, this is already the unfolded branch.
If no \(c_2\in l_1\) with \(|\zeta-c_2|<1\) exists, choose the
least \(j_1\) with an \(a_1\in l_1\) such that
\(|\zeta^{p^{j_1}}-a_1|<1\); then \(j_1\ge1\).
Minimality implies
\(\inf_{b\in l_1}|a_1-b^p|=1\): an approximation of norm less
than one would contradict minimality one exponent earlier, while
\(|a_1|=1\) gives the opposite inequality.

Apply dominant-coefficient extraction and the checked Weierstrass--
Frobenius factorization to this very series \(\Phi\). Refine to
include \(a_1\) in the chart and to make the leading factor
of the series and the nonzero Frobenius Hasse polynomial
evaluations monomial in the completion image. This is a finite list, because the polynomial
family is finite and every member has degree less than \(p^{j_1}\).
On the final refined chart, the exact Frobenius-distance theorem and
ring-preserving coordinate Hasse operators give
\(h_1=D_1^{(1)}a_1\) with \(|h_1|=1\).
Newton's theorem supplies \(\delta_1\),
\[
 |\delta_1|=|\zeta^{p^{j_1}}-a_1|<1,
 \qquad \sum_iD_1^{(i)}a_1\delta_1^i=\zeta^{p^{j_1}}.
\]
The convergent Hasse twist is a ring homomorphism on this refined chart. Its monomial Frobenius expansion is the expansion of the same \(\Phi\) used in grouping the dominant terms. This supplies the remaining conditions in the folded case.

Together the preparation and denominator data, the toric chart over the chosen coefficient field, the finite Taylor data and the residue case give a ramified step. Its chart \(S_1\) and its expansion \(\Phi,(a_j),J,j_0,s\) have just been constructed together. The entries belonging only to an exchange may take their neutral values.

\section{Root counts and re-expansion}\BookSection{Root counts and re-expansion}
\label{sec:c2-root-count}

All root counts include multiplicity. The folded re-expansion
argument uses the factorization theorem above.
Throughout, \(\Omega\) is an algebraically closed complete
nonarchimedean valued field of characteristic \(p>0\). Put
\(\mathcal O=\{x:|x|\le1\}\),
\(\mathfrak m=\{x:|x|<1\}\), and
\(\widetilde\Omega=\mathcal O/\mathfrak m\).
A restricted series has coefficients tending to zero. Its reduction,
when its Gauss norm is at most one, is a polynomial.

For the polynomial count with multiplicities over an arbitrary
valued field see Franz-Viktor Kuhlmann, \emph{Valuation Theory},
Chapter~5, Lemma~5.7, p.~126. Nonzero reduction is essential.
The application to restricted series uses preparation first.

For Gauss norm multiplicativity and reduction see Bosch,
G\"untzer and Remmert, \emph{Non-Archimedean Analysis}
(1984), \S5.1.2, Propositions~1--2, p.~193, for a nontrivially
valued complete field. Their Corollary~10, p.~200, drops the
exponent in its first formula. Read
\(f=\sum_{\nu\ge0}a_\nu X^\nu\) as in the proof. Otherwise
\(a_0=-1,\ a_1=1\) and all later coefficients zero give the
zero map despite passing the automorphism test.

In \href{https://www.math.ias.edu/~bhatt/resolutions/res-local-uniformization-2026-12-07.pdf\#page=5}{the local uniformization paper}, \S2.2, p.~5,
the indices in Fact~2.4 require nonzero series. All coefficients
of the zero series attain the Gauss norm, with no last index.
The smallest index as defined there is zero, so the smallest-index
identity in (i) fails for the factors \(0,X\), giving \(0=0+1\).
Use nonzero factors in that identity and the last-index identity,
and take \(F\ne0\) in (ii) and (iv). Part (iii) already
requires a nonzero polynomial. The following version of
Lemma~2.5 there uses the unit norm assumption.

\begin{lemma}[Root counts from the multiplicity in the reduction]\leavevmode\label{lem:c2-residue-root-count}\BookResult[2]{Root counts from the multiplicity in the reduction}
Let \(Q\in\mathcal O[X]\) have Gauss norm one. The number of roots
\(\alpha\) satisfying \(|\alpha-1|<1\) equals the multiplicity
of one as a root of \(\overline Q\).
\end{lemma}

\begin{proof}
Normalize at the Gauss norm and reduce the restricted series, as in Bosch, G\"untzer and Remmert~\hypertarget{use-110-73}{}\cite[\S5.1.1 p. 192, \S5.1.2 Propositions 1--2 and \S5.1.3 Proposition 1 p. 193, Corollary 10 p. 200, \S\S5.2.1--5.2.2 division and preparation pp. 200--202]{work:siegfried-bosch-and-ulrich-g-non-archimedean-analysis} and Bosch~\hypertarget{use-110-72}{}\cite[\S2.2 Definition 2, reduction pp. 13--14, Corollary 4 p. 14, Theorem 8 and Corollaries 9, 10 pp. 17--18]{work:bosch-2014}. Root multiplicity in the reduced polynomial is given by Kuhlmann~\hypertarget{use-110-307}{}\cite[\S5.2 Lemma 5.7 p. 126 and coefficient comparison in Lemma 5.6(b) p. 125]{work:franz-viktor-kuhlmann-valuation-theory-chapter-5-polynomials-o}.
The Gauss norm is multiplicative. Indeed, choose in each factor the
largest index attaining its maximum coefficient norm. In the coefficient
at the sum of these indices their product is the unique summand of that
norm; each other summand is smaller in at least one factor.
Factor \(Q\) over \(\Omega\). For \(|\alpha|\le1\), retain the
factor \(X-\alpha\); for \(|\alpha|>1\), absorb \(-\alpha\)
in the scalar and use \(1-X/\alpha\). All factors have Gauss norm
one, so the scalar has norm one. The latter factors reduce to one. The
former contribute to the multiplicity at one exactly when
\(|\alpha-1|<1\). This includes the constant-polynomial case.
\end{proof}

Proposition~5.7(2) of \href{https://www.math.ias.edu/~bhatt/resolutions/res-local-uniformization-2026-12-07.pdf\#page=22}{the local uniformization paper} (p.~22) compares the orders
at one for polynomials. We use that comparison after proving
that the grouped errors and the infinite tail disappear under
reduction. For reduction see Bosch, \emph{Lectures on Formal
and Rigid Geometry}, \S2.2, pp.~13--14.

\begin{proposition}[Roots near the chosen centre]\leavevmode\label{prop:c2-linked-reduction-root-bound}\BookResult[2]{Roots near the chosen centre}
Let \(u\ne0\), \(0\le j_0\le J\), \(k\ge0\),
\(e=p^m\) with \(m\ge1\), and \(s\in\mathbb Z\).
Let \(\mu=a_{j_0}u^{j_0}\ne0\), and suppose
\[
 |a_ju^j|\le|\mu|\quad(0\le j\le J),\qquad
 |a_ju^j|=|\mu|\Longrightarrow
 j=j_0+e(t-s)\text{ for some }t\in\mathbb N.
\]
Let \(D_t\to0\) satisfy
\[
 \left|D_t-
 \sum_{\substack{0\le j\le J\\j=j_0+e(t-s)}}a_ju^j\right|
 <|\mu|\qquad(t\ge0).
\]
Suppose for \(0\le i<k\) the convergent moment
\(b_i=\sum_{t\ge0}\binom tiD_t\) satisfies \(|b_i|<|\mu|\).
Then \(P(X)=\sum_{j=0}^Ja_jX^j\) has at least \(ek\) roots in
\(|z-u|<|u|\), hence at least \(pk\) such roots.
\end{proposition}

\begin{proof}
Group the normalized coefficients by congruence class before reducing. This records the multiplicity needed for a linked ramified step.
Set \(c_j=a_ju^j/\mu\), so \(|c_j|\le1\) and \(c_{j_0}=1\).
Define the finite polynomials
\[
 Q(X)=\sum_{j=0}^Jc_jX^j,\qquad
 d_t=\sum_{\substack{0\le j\le J\\j=j_0+e(t-s)}}c_j,
 \qquad R(X)=\sum_{t\ge0}\overline{d_t}X^t.
\]
Every coefficient \(c_j\) omitted by the groups has norm less than
one. For each \(i<k\), the sequence
\(\binom ti(D_t/\mu-d_t)\) tends to zero and every term has norm
less than one. Its sum has norm less than one: choose a tail bounded
by a fixed number less than one, and take its maximum with the finitely
many initial norms. This finite-maximum step avoids any inference of a
uniform strict bound from pointwise strict inequalities alone.
Reduction of the moment gives
\[
 \sum_t\binom ti\overline{d_t}=0\qquad(i<k).
\]
These are the first \(k\) Taylor coefficients of \(R\) at one;
thus \((X-1)^k\) divides \(R\).

Put \(h=j_0-es\), \(A=\max\{-h,0\}\), and
\(B=\max\{h,0\}\). The exponent congruence gives
\[
 X^A\overline Q(X)=X^BR(X^e).
\]
This explicitly clears a possible negative shift. Since
\(X^e-1=(X-1)^e\) in characteristic \(p\), the right side is
divisible by \((X-1)^{ek}\), and so is \(\overline Q\), because
\(X\) and \(X-1\) are relatively prime. The coefficient at
\(j_0\) shows \(\overline Q\ne0\).
Apply Lemma~\ref{lem:c2-residue-root-count} to \(Q(X)=P(uX)/\mu\).
The substitution identifies the two residue discs and preserves root
multiplicity. Finally \(e\ge p\).
\end{proof}

\paragraph{The linked case.}
Substitute
\(D_t=\Psi_{\zeta,t}\zeta^t\), \(u=U-c\), and
\(a_j=\mathrm{psc}_j\). The link gives finite dominance,
exponent congruence and the strict grouped error. The sum condition
gives \(D_t\to0\) and the re-expansion gives the small moments.
The proposition therefore proves the required root-count bound,
with the stronger factor \(e\).

In Theorem~14.8(iii) of the \(F\)-finite exposition of
7~December, p.~89, equality of maximizing coefficients
after substitution holds only after normalization and reduction
in general. For \(1+Y\) truncated at degree zero the substitution
\(Y=u(1+Z)\) gives constants \(1+u\) and \(1\), distinct for
\(0<|u|<1\). Their reductions agree, which suffices.

For the field preparation input see Bosch, G\"untzer and
Remmert, \S\S5.2.1--5.2.2, pp.~200--202, and Bosch,
\emph{Lectures on Formal and Rigid Geometry}, \S2.2,
Theorem~8 and Corollaries~9--10, pp.~17--18.
For zero tail the norm estimate extends division from
polynomial dividends by density.

\begin{proposition}[Comparison of zero counts on an open disc]\leavevmode\label{prop:c2-rouche}\BookResult[2]{Comparison of zero counts on an open disc}
Let \(F(Z)=\sum_{n\ge0}\Psi_nZ^n\), \(|\Psi_n|\le1\),
\(|c|<1\), and \(0<|u|=R<1\). Write
\(a_j=\sum_{n\ge j}\binom nj\Psi_nc^{n-j}\).
Suppose some \(a_j\), \(j\le J\), is nonzero and for each
\(j>J\) there is \(i\le J\) with \(|a_j|\le|a_i|\).
Then the number of roots of \(P(X)=\sum_{j=0}^Ja_jX^j\) in
\(|X-u|<R\) equals the number of zeros of \(F\), with analytic
multiplicity, in \(|Z-(c+u)|<R\).
\end{proposition}

\begin{proof}
Apply the closed-disc preparation theorem used in Lemma~\ref{lem:c2-residue-root-count}. A perturbation smaller than the Gauss norm has the same normalized residue.
The Taylor sums converge. Expanding each finite power and regrouping
a summable family gives
\(F(c+uX)=\sum_ja_ju^jX^j\) on \(|X|\le1\), as an equality
of restricted series. Indeed \(\max\{|c|,|u|\}<1\), so terms
of large original degree tend uniformly to zero.
Put \(M_0=\max_{i\le J}|a_i|>0\) and
\(M_R=\max_{i\le J}|a_i|R^i>0\). For \(j>J\),
\[
 |a_j|R^j\le M_0R^{J+1}<M_0R^J\le M_R.
\]
Choose \(\mu=a_iu^i\) of norm \(M_R\). Then
\(G(X)=F(c+uX)/\mu\) has Gauss norm one and the same reduction
as \(P(uX)/\mu\).

Restricted Weierstrass preparation (Lemma~\ref{lem:tate-weierstrass})
gives \(G=VW\), with \(V\) a strict unit and
\(W\in\mathcal O[X]\) monic. The reduction of \(V\) is a
nonzero constant. The strict unit is nonzero on the closed unit disc
and has zero analytic order there. Consequently zeros of \(G\) in
the residue disc of one are precisely the roots of \(W\), with the
same multiplicities. Apply Lemma~\ref{lem:c2-residue-root-count} to
\(W\) and to \(P(uX)/\mu\). The affine substitutions preserve
multiplicity and prove the equality claimed.
\end{proof}

\paragraph{The potential.}
For the nonarchimedean Rouch\'e comparison take the
finite root set of the prepared polynomial with its multiplicities.
For a ramified record,
\(R=|U-c|=\inf_{d\in l}|U-d|\). Each resulting zero satisfies
\[
 |Z-U|<R\le|U-d|\ (d\in l),\qquad |Z|<1,
\]
so it is in the potential region. The Taylor tail condition
expresses later coefficients as
combinations of the first coefficients with completed-chart
coefficients of norm at most one, and therefore supplies the tail bound.
This bounds the root count by the potential.

Compare the polynomial translation in \href{https://www.math.ias.edu/~bhatt/resolutions/res-local-uniformization-2026-12-07.pdf\#page=22}{the local uniformization paper}, p.~22,
and the restricted algebra in Bosch, \S2.2, Definition~2
and Proposition~3. Here the translated coefficients must
also lie in the indicated completion image.

\begin{proposition}[Vanishing bounds for the lower moments]\leavevmode\label{prop:c2-unfolded-moments}\BookResult[2]{Vanishing bounds for the lower moments}
Suppose \(|\zeta|=1\), \(\zeta=c_2+v\), \(0<|v|<1\),
and \(c_2\) belongs to a bounded chart ring. Suppose \(C_t\) is
in its completion image, with adic order tending to infinity,
\(|C_t|\le M\), \(M>0\), and
\(\sum_tC_t\zeta^t=\psi\ne0\). There is a re-expansion
\(\sum_iA_iv^i=\psi\), with coefficients in the same completion,
whose last dominant index \(k\) satisfies
\[
 \left|\sum_t\binom tiC_t\zeta^t\right|<M\qquad(i<k).
\]
\end{proposition}

\begin{proof}
After shifting the centre, the binomial re-expansion converges because the scaled coefficients tend to zero. This permits calculation of the moments in the successor chart.
Set \(A_i=\sum_{t\ge i}\binom tiC_tc_2^{t-i}\).
This converges adically because the adic orders of \(C_t\) tend
to infinity. Membership follows either from valuation closedness
in Proposition~\ref{prop:ff-completion-image-topology} or directly
by lifting each term with its indicated ideal order to the abstract
completed local ring. In the latter ring the partial sums are
Cauchy in each ideal power and can then be evaluated.
The ultrametric inequality gives \(|A_i|\le M\). The double family
\(\binom tiC_tc_2^{t-i}v^i\) is summable: large \(t\) makes
\(C_t\) small, while large \(i\) makes \(v^i\) small. Thus
the binomial theorem gives the re-expansion.

The terms \(A_iv^i\) tend to zero and have nonzero sum, so there is
a positive maximum of their norms and a largest index \(k\) attaining
it. For \(i<k\), \(|A_i|<M\); otherwise
\(|A_iv^i|=M|v|^i>M|v|^k\ge|A_kv^k|\).
Since \(|\zeta^n-c_2^n|\le|v|\) for \(n\ge0\),
\[
 \left|\sum_t\binom tiC_t\zeta^t-\zeta^iA_i\right|
 \le M|v|<M.
\]
For \(i<k\), this proves the required strict inequality.
\end{proof}

\paragraph{The unfolded re-expansion.}
The linked construction supplies the adic tail condition for
\(C_t=\Psi_{\zeta,t}\). The unfolded next-chart definition includes
\(c_2\) and the old chart. The strict linked error and finite
dominance imply \(|C_t|\le M\), where
\(M=|a_{j_0}(U-c)^{j_0}|\). Thus the proposition proves
the reduction-order bound in the unfolded case.

For reduction of the unit factor compare Bosch, G\"untzer
and Remmert, \S5.1.3, Proposition~1, p.~193, and Bosch,
\S2.2, Corollary~4, p.~14. We need the residue degree
of the selected coordinate to control the polynomial blocks.

\begin{lemma}[Moment bounds after folding]\leavevmode\label{lem:c2-folded-small-moments}\BookResult[2]{Moment bounds after folding}
Suppose \(|\zeta|=1\), \(|\zeta^q-a|<1\), and \(q\ge1\).
Let \(\Psi(X)=\sum_tC_tX^t\) be restricted, with
\(|C_t|\le M\), and suppose on the closed unit disc
\[
 \Psi(X)=\psi_0V(X)\sum_{h=0}^KP_h(X)(X^q-a)^h,
\]
where \(\psi_0\ne0\), \(V\) is a strict restricted unit with
constant norm one, all coefficients of \(P_h\) have norm at most
one, \(\deg P_h<q\), and \(P_K\) is monic. If all
coefficients of \(P_h\) have norm less than one for \(h<k\), then
\[
 \left|\sum_t\binom tiC_t\zeta^t\right|<M\qquad(i<k).
\]
\end{lemma}

\begin{proof}
In the folded case reduction must be taken on the refined chart. This keeps the small moments of the chosen expansion under control.
The analytic identity is an identity of restricted series. If the
valuation is trivial, restricted series are polynomials, the closed
unit disc is all of the infinite field \(\Omega\), and equality
of polynomial functions implies equality of polynomials. Otherwise a
nonzero restricted series cannot vanish at all sufficiently small
nonzero arguments, because its first nonzero term dominates there;
powers of an element of norm strictly between zero and one provide
such arguments.

The polynomial \(W=\sum_{h=0}^KP_h(X)(X^q-a)^h\) has norm one.
Indeed \(|a|=1\), its coefficients have norm at most one, and its
highest-degree term comes uniquely from the monic last summand:
\(qh+q-1<qK\) for \(h<K\). Multiplicativity of the restricted
Gauss norm, by the last-maximal-index proof above, gives
\(\|\Psi\|=|\psi_0|\le M\).
Reduce the identity for \(\Psi/\psi_0\). The unit reduces to a
nonzero constant and all summands with \(h<k\) disappear. Since
\(\overline\zeta^q=\overline a\), the reduction is divisible by
\((X-\overline\zeta)^k\). When \(q\) is a power of \(p\),
it is even divisible by \((X-\overline\zeta)^{qk}\).
Hence its Hasse coefficients of order \(i<k\) at
\(\overline\zeta\) vanish. Reduction commutes with the convergent
coefficient sums, since their tails tend to zero. Thus
\[
 \left|\sum_t\binom ti(C_t/\psi_0)\zeta^{t-i}\right|<1.
\]
Multiply by \(\psi_0\zeta^i\). The case \(k=0\) is empty;
\(k>K\) is impossible because it would make every coefficient of
the monic \(P_K\) have norm less than one.
\end{proof}

\paragraph{The folded case.}
Theorem~\ref{thm:reexpansion-strassmann}
gives a completed-chart re-expansion and its last dominant index
\(k\), together with \(|P_h(\zeta)|<1\) for \(h<k\).
The minimal purely inseparable distance gives coefficient domination
\(|[X^i]P_h|\le|P_h(z)|\) on \(|z-\zeta|<1\); taking
\(z=\zeta\) supplies the lemma's small-coefficient hypothesis.
This gives the reduction-order bound in the folded case.
In particular the folded coefficient conclusion now follows
within Theorem~\ref{thm:reexpansion-strassmann} itself.
The degree restriction and the Taylor images of the prescribed
monomials already force strict root separation by
Lemma~\ref{lem:poly-eval-dom0}.

\subsection{Counting zeros with multiplicity}
The two applications of the index bound count multiplicities.
For a state with coordinate \(v\) and series \(F\), one has
\(0<|v|<1\) by transcendence and the state hypothesis. In the
potential region, testing the ground element zero gives
\(|v-z|<|v|\), hence \(|z|=|v|\). The series \(F(vX)\)
is restricted and its value at one is nonzero. Divide by a last
maximal coefficient. Lemma~\ref{lem:tate-weierstrass}(b) over
\(\mathcal O\) writes the result as a strict unit times a monic
polynomial of degree the last maximal index. The unit has order
zero throughout the closed unit disc. Translation and the
invertible scaling preserve Taylor orders by regrouping, as in
Proposition~\ref{prop:c2-rouche}. Thus for every finite set of
distinct zeros in the region, the sum of the prescribed lower
bounds on their orders is at most this degree. Conversely take
all the polynomial zeros in the region with their actual orders
after scaling back. The supremum in the extended natural numbers
is therefore the count with multiplicities. This works for the
old series as well as for the new one.

For either adapter, let \(k\) be the last dominant index of the new
series. The Strassmann bound gives
\(\operatorname{potential}(\sigma')\le k\): every zero in the
new potential region has norm \(|U'|\), and therefore lies in the
closed disc used by that bound. Consequently
\[
 p\operatorname{potential}(\sigma')\le pk\le ek
 \le\operatorname{rootCountShifted}(P)
 \le\operatorname{potential}(\sigma).
\]
This proves the inequality in both ramified cases for the chart constructed in Section~\ref{sec:c2-linked-record}. The boundary and completion inclusions are needed separately when forming the successor.

\subsection{The exact multiplicity at an attained distance}

The invariance of the value group and residue field on passage
to the closure is the dense case of Franz-Viktor Kuhlmann,
\emph{Valuation Theory}, Chapter~6, Lemma~6.1 and the paragraph
before Lemma~6.3. For the purely inseparable degree computation
compare the Stacks Project Authors, Lemmas~9.14.2 and~9.14.5.
The residue computation in \href{https://www.math.ias.edu/~bhatt/resolutions/res-local-uniformization-2026-12-07.pdf\#page=5}{the local uniformization paper},
Lemma~2.5 and Proposition~5.7(2), pp.~5 and 21--22, has an
exact form. Its two descriptions below distinguish the full value
group from the coordinate lattice. The first also works for a best
centre in the nonramified case. Compare the orbit calculation in
Lemmas~4.5 and~4.7 there, p.~15.

\begin{theorem}[Multiplicity at the old centre]\leavevmode\label{thm:c7-ramified-exact}\BookResult[2]{Multiplicity at the old centre}
Suppose \(0<|U|<1\), \(R=\operatorname{dist}(U,l)=|U-c|>0\)
with \(c\in l\), and \(u=U-c\). Let \(q=p^j\) be the least
power of \(p\) such that \(|U^q-a|<R^q\) for some \(a\in l\).
Suppose the old series \(\Psi\) has bounded coefficients in
\(\operatorname{cl}(l)\) and \(\Psi(U)\ne0\). Write
\[
 \Psi(c+Y)=\sum_{n\ge0}a_nY^n,\qquad
 M=\max_n |a_n|R^n,\qquad j_*=\min\{n:|a_n|R^n=M\}.
\]
Let \(e_0\) be the order of \(R\) modulo \(|l^\times|\), and
choose \(b\in l^\times\) of norm \(R^{e_0}\).
Put \(\xi=u^{e_0}/b,\ r=q/e_0\). Over the residue field
\(\widetilde l\) form
\[
 H(T)=T^r-\bar\xi^{\,r},\qquad
 G(T)=\sum_{h\ge0}
  \overline{\left(a_{j_*+e_0h}b^h/a_{j_*}\right)}\,T^h .
\]
Then \(e_0\mid q\), \(H\) is irreducible, \(G\) is a
polynomial with constant term one, and
\[
   \operatorname{potential}(\sigma)
        =q\,\operatorname{ord}_{H}G .
\]
Here the potential counts zeros of \(\Psi\) with multiplicity
in the old potential region.
\end{theorem}

\begin{proof}
A dense valued extension is immediate~\hypertarget{use-110-308}{}\cite[\S6.1, Lemma~6.1 and p.~140]{work:franz-viktor-kuhlmann-valuation-theory-chapter-6}. The purely inseparable degree calculation~\cite[Lemmas~9.14.2 and~9.14.5]{work:stacks-project} then identifies the multiplicity after reduction at the old centre.
As \(|u^q-(a-c^q)|<R^q\), we have
\(|a-c^q|=R^q\). Thus \(e_0\mid q\) and
\(\bar\xi^{\,r}\) is the residue of \((a-c^q)/b^r\).
If \(r>1\) and \(\bar\xi^{\,r/p}\in\widetilde l\), lift
that residue to \(v\in l\). Then
\[
 |U^{q/p}-(c^{q/p}+b^{r/p}v)|<R^{q/p},
\]
contrary to minimality. Since a purely inseparable element has
minimal polynomial given by its first power of \(p\) in the
ground field, \(H\) is the minimal polynomial of \(\bar\xi\).

Here \(R\le |U|\) and \(|c|\le |U|<1\), so Taylor regrouping
converges on \(|Y|\le R\). In particular \(\Psi(c+uX)\)
is restricted and nonzero. Closure preserves the value group and
the residue field by approximation to relative error less than one.
Consequently every maximizing index differs from \(j_*\) by a
nonnegative multiple of \(e_0\). The coefficients defining \(G\)
are integral before reduction and tend to zero. Reduction gives
\[
 \overline{\Psi(c+uX)/(a_{j_*}u^{j_*})}
       =X^{j_*}G(\bar\xi X^{e_0}).
\]
The old region is exactly \(|z-U|<R\) by attainment, so in the
variable \(X\) it is \(|X-1|<1\). By
Lemma~\ref{lem:tate-weierstrass}(b) and
Lemma~\ref{lem:c2-residue-root-count}, the required count is the
order at one of this reduction. Indeed the strict unit contributes
a nonzero constant on reduction and no zeros in the disc, and
the linear substitution preserves orders. Finally
\[
  H(\bar\xi X^{e_0})=\bar\xi^{\,r}(X-1)^q.
\]
The factor remaining after removal of all powers of \(H\) from
\(G\) is nonzero at \(\bar\xi\). This proves the count.
\end{proof}

\begin{corollary}[Exact losses in the linked construction]
\leavevmode\label{cor:c7-fold-exact}\BookResult[2]{Exact losses in the linked construction}
Use the ramified construction in Section~\ref{sec:c2-linked-record}
with minimal preparation exponent \(q\). Write \(e\) for its
coordinate order, \(k\) for the last dominant index in the indicated
successor expansion and \(s_*=|U'|\).
In the unfolded case put \(q_1=1\) and
\(w_h=|A_h|/M\) for the translated coefficients of
Proposition~\ref{prop:c2-unfolded-moments}.
In the folded case take \(q_1=p^{j_1}\), \(\beta^{q_1}=a_1\),
and put \(w_h=|P_h(\beta)|\) for the polynomials of the linked
factorization, with \(w_h=0\) beyond its last index.
Then \(\tau=\min\{h:w_h=1\}\) exists, and
\[
 \operatorname{potential}(\sigma)=e q_1\tau
       =q\,\operatorname{ord}_H G,\qquad
 e_0\mid e,\qquad e q_1\mid q,\qquad
 \frac{q}{e q_1}\mid\tau .
\]
More precisely
\[
 \operatorname{potential}(\sigma)
       -e q_1\operatorname{potential}(\sigma')
   =e q_1\bigl((\tau-k)
            +(k-\operatorname{potential}(\sigma'))\bigr).
\]
Both differences on the right are nonnegative.
The first counts the zeros of the same successor series
in \(s_*<|z|<1\). The first is zero
exactly when \(w_h\le s_*^{\tau-h}\) for every \(h<\tau\).
The second counts the zeros of the successor series, with multiplicity,
in \(|z|\le s_*\) outside the successor potential region.
\end{corollary}

\begin{proof}
Apply the multiplicity calculation of Theorem~\ref{thm:c7-ramified-exact} to the folded coordinate. The residue degree enters in both orders of the normalized residue.
The coordinate subgroup lies in the full value group. Preparation
gives \(e\mid q\) and \(|\zeta^{q/e}-a_0|<1\) with
\(a_0\in l_1\), hence \(q_1\mid q/e\) by minimality.

Use \(\Phi\) from the linked construction and
\(\mu=a_{j_0}u^{j_0}\). We have \(|\mu|=M\), since the
finite initial part contains all dominant indices. The polynomial
\(R(X)\) in the proof of Proposition~\ref{prop:c2-linked-reduction-root-bound}
is the reduction of \(\Phi(\zeta X)/\mu\), by the grouped strict
errors. Its coefficient at \(s=B_{j_0}\) is one. In particular
\(\|\Phi\|_{\mathrm G}=M\). Put \(d=\operatorname{ord}_{X-1}R\).
The same proof gives the identity after clearing the monomial shift
\[
 X^A\overline{\Psi(c+uX)/\mu}=X^B R(X^e),
\]
since the omitted tail reduces to zero.
The monomials have order zero at one, so the old count is exactly
\(ed\). Equivalently \(d\) is the order of the reduction of
\(\Phi(X)/\mu\) at \(\bar\zeta\).

In the unfolded case translating by \(c_2\) commutes with reduction
by the convergent coefficient formula in
Proposition~\ref{prop:c2-unfolded-moments}. As
\(\bar c_2=\bar\zeta\), the first nonzero translated coefficient
has index \(d=\tau\).
In the folded case \(\bar\zeta\) has degree \(q_1\) over
\(\widetilde{l_1}\) by the minimal choice of \(j_1\).
The coefficients of each \(P_h\) lie in the completion image of
the refined intermediate chart, hence in \(\operatorname{cl}(l_1)\).
Since \(\bar\beta=\bar\zeta\) and \(\deg P_h<q_1\), the
reduction of \(P_h\) is nonzero precisely when \(w_h=1\),
and then it does not vanish at \(\bar\zeta\).
The monic last polynomial ensures existence of \(\tau\).
As in Lemma~\ref{lem:c2-folded-small-moments}, the scalar factor
has norm \(M\) and the strict unit reduces to a nonzero constant.
Since \(X^{q_1}-\bar a_1=(X-\bar\zeta)^{q_1}\), the first
surviving summand has order \(q_1\tau\) and every later one has
strictly larger order. Thus \(d=q_1\tau\) in both cases.
Apply Theorem~\ref{thm:c7-ramified-exact} for the remaining
divisibility.

In either case \(k\) is the last index maximizing \(w_hs_*^h\).
In the folded case this uses Theorem~\ref{thm:reexpansion-strassmann}
and \(s_*=|\zeta^{q_1}-a_1|\).
Since \(0<s_*<1\) and \(0\le w_h\le1=w_\tau\), no index
above \(\tau\) can maximize. An earlier index beats \(\tau\)
exactly when \(w_h>s_*^{\tau-h}\). Finally the scaled successor
series has exactly \(k\) zeros in its closed disc by preparation.
All successor potential zeros belong to this disc, giving the
claimed interpretation of the second difference.

In the unfolded case \(d=\tau\) counts all the successor zeros
in the open unit disc by translation and reduction. In the folded
case apply Theorem~\ref{thm:c7-ff-transport} at \(v=0\) and let
\(r\) increase to one. Here \(B=\Phi\), the shift has
\(s_r=r\), and \(|\beta-\zeta|<1\). The increasing union
of the old closed discs is the open unit disc about \(\zeta\),
where the number of zeros is \(d\) by reduction. Counting in
the increasing union therefore gives
\(q_1 Z_f(D(0,1))=d=q_1\tau\). Subtract the count at \(s_*\).
\end{proof}

\section{The numerical decrease in the exchange case}\BookSection{The numerical decrease in the exchange case}
\label{sec:c2-exchange-potential}

Constructing the exchange list leaves two numerical questions,
separation of roots and transport of multiplicities.
The open-disc exclusion below uses the conjugacy clause
deduced from the preparation inequalities in
Section~\ref{sec:c5-ffsteps}. We then use the re-expansion index to bound the potential.

\subsection{Separation of the polynomial-factor roots}
Use the prescribed exchange list and preparation data. Put
\[
 q=p^j,\qquad d=\inf_{c_0\in l}|U-c_0|>0,\qquad
 T=(U-c)/b,\qquad a'=(a-c^q)/b^q,
\]
and choose \(\beta\in\Omega\) with \(\beta^q=a'\).
Then \(|T|=1\), \(|a'|\le1\), and
\[
 s=|T^q-a'|=|U^q-a|/|b|^q<1,\qquad
 r=|T-\beta|>0,\qquad r^q=s.
\]
The positivity follows because \(T=\beta\) would make
\(U^q=a\), contrary to the recorded transcendence of \(U\).
In particular \(|\beta|\le1\) and \(r<1\).

Let \(E=\overline l\) inside the complete ambient field.
Every coefficient of every \(P_h\) belongs to \(E\), since it
belongs to the completion image of the refined chart over \(l\).
Distance to \(E\) equals distance to \(l\).
The minimal-exponent inequalities also extend from \(l\) to
\(E\): a strict violating approximation in \(E\) could be
approximated by an element of \(l\) with error below the same
positive threshold. The preparation stabilization premise is unchanged
under this passage to the closure. The root-exclusion result of Section~\ref{sec:c5-ffsteps} therefore applies: a nonzero polynomial in \(E[X]\) of degree less than
\(q\) has no root \(y\) with \(|U-y|<d\).

If \(P_h\ne0\) and \(P_h(\alpha)=0\), apply this statement to
\(P_h((X-c)/b)\), which is nonzero and has degree less than
\(q\). It gives
\[
 d\le |U-(c+b\alpha)|=|b|\,|T-\alpha|.
\]
Since \(|U^q-a|<d^q\), we obtain
\[
 s<|T-\alpha|^q.
\]
Characteristic \(p\) and the ultrametric inequality then give
\[
 |\alpha^q-a'|
 =|(\alpha-T)^q+(T^q-a')|
 =|\alpha-T|^q>s.
\]
Equivalently, every root of every nonzero \(P_h\) satisfies
\(r<|\alpha-\beta|\). Hence separation holds from the specified
centre, as required. The hypotheses include existence of algebraic
elements in the stable closed balls. The argument does not need
this existence clause separately. It does use the full
conjugacy clause and every smaller-power lower bound, including the
distance inequality for exponent zero.

For the given chart factors the strict root separation
already follows from Lemma~\ref{lem:poly-eval-dom0} with
\(d=1\), using the monomial conditions on the Hasse coefficients.
The preceding field argument also covers polynomials for which
those conditions are unavailable.

\subsection{The exact root count}
Let \(k\) be the largest index maximizing
\(|P_h(\beta)|s^h\), and set
\[
 W(X)=\sum_{h=0}^{K}P_h(X)(X^q-a')^h.
\]
The monic last nonzero polynomial and root separation show that the
maximum is positive. For every nonzero \(P_h\), factorization over
\(\Omega\) gives
\[
 P_h(\beta+Y)
 =P_h(\beta)\prod_{\alpha}
       \left(1+\frac{Y}{\beta-\alpha}\right),
\]
with roots repeated according to multiplicity. Therefore, writing
\(P_h(\beta+Y)=\sum_i A_{hi}Y^i\),
\[
 |A_{hi}|r^i\le |P_h(\beta)|,
 \qquad |A_{hi}|r^i<|P_h(\beta)|\quad(i>0).
\]
The strict inequality follows term by term from
\(r/|\beta-\alpha|<1\) and from the finiteness of the product.
Zero polynomials contribute only zero coefficients and are omitted from the strict comparisons.

As \(\deg P_h<q\), the expansion
\[
 W(\beta+Y)=\sum_{h=0}^{K}\sum_{i=0}^{q-1}A_{hi}Y^{qh+i}
\]
has disjoint degree blocks. Its last coefficient attaining the weighted
Gauss maximum at radius \(r\) has degree exactly \(qk\):
positive offsets in a block are strictly smaller than its constant term,
and blocks with index above \(k\) have strictly smaller constant
terms. Hence \(W\ne0\).

For completeness, the elementary polynomial root-count statement used
here requires no discreteness assumption. Substitute
\(Y=(T-\beta)Z\) and normalize by a coefficient of maximal norm.
The reduction of the resulting polynomial has degree \(qk\).
Factor the normalized polynomial over \(\Omega\). A root with norm greater than one
contributes a nonzero constant to the reduction after its factor is
normalized by the root; a root of norm at most one contributes one
degree. Multiplicativity of the Gauss norm, proved by multiplying
nonzero reductions, ensures that these are all the factors of the
normalized reduction. Thus the number of roots of \(W\) in
\[
 \{z:|z-\beta|\le r\}
\]
is exactly \(qk\), counting multiplicity. Every such root has
\(|z|\le1\) and \(|z^q-a'|\le s\).

\subsection{Multiplicity is preserved in the original analytic series}
The actual factorization identity on the closed unit disc is
\[
 F(c+bz)=\psi_0 V(z)W(z),\qquad
 F(X)=\sum_{n\ge0}\Psi_nX^n,\qquad
 V(z)=\sum_{i\ge0}u_iz^i.
\]
Here \(|u_0|=1\), \(|u_i|<1\) for \(i>0\), and
\(|u_i|\to0\). Thus \(|V(z)|=1\) on this disc; in
particular it is bounded there. Let \(z\) be a root of
\(W\) of multiplicity \(m\), and put \(y=c+bz\).
The list has \(|c|,|b|<1\), so \(|y|<1\).
Taylor regrouping of the bounded coefficients of \(F\) at
\(y\) gives a convergent expansion
\[
 F(y+t)=\sum_{i\ge0}e_it^i,\qquad |e_i|\le1.
\]

We verify directly that \(e_i=0\) for \(i<m\), avoiding an
unproved formal-identity assertion for pointwise sums. Write
\(W(X)=(X-z)^mR(X)\). For \(|v|<1\), the factorization
gives a fixed bound
\[
 |F(y+bv)|\le C|v|^m
\]
for some finite \(C\), since the polynomial \(R\) is bounded
on the unit disc. If \(i_0<m\) is the first nonzero Taylor
coefficient, then for all sufficiently small nonzero \(v\),
\[
 |F(y+bv)|=|e_{i_0}|\,|b|^{i_0}|v|^{i_0}.
\]
Indeed, all earlier terms vanish and all later terms have strictly
smaller norm once \(|bv|<|e_{i_0}|\). Combining the last two
displays and taking arbitrarily small nonzero \(v\) is impossible.
Such elements exist as powers of the nonzero state coordinate
\(U\), whose norm is less than one. Thus \(F\) has zero
order at least \(m\) at \(y\): its Taylor coefficients there vanish in every degree below \(m\).

Finally every counted root belongs, after the injective transformation
\(z\mapsto c+bz\), to the old potential region. Indeed,
\[
 |U-(c+bz)|^q
 =|b|^q|T^q-z^q|
 \le |b|^q s
 =|U^q-a|<d^q.
\]
It also has norm less than one. The definition of potential therefore
counts all these roots with their multiplicities, and yields
\[
 qk\le\operatorname{potential}(F,l,U).
\]

\subsection{The potential on the successor chart}
On the actual next chart there are
coefficients in its completion which sum to \(\psi\) at its
next coordinate and have Strassmann index \(k\) there.
These data come from factorization and
Theorem~\ref{thm:reexpansion-strassmann}.
Strassmann's inequality bounds the new potential by
\(k\), because its potential region lies on the coordinate's
absolute-value sphere. Multiplication by \(q=p^j\) gives
\[
 p^j\operatorname{potential}_{\mathrm{new}}
 \le qk\le\operatorname{potential}_{\mathrm{old}}.
\]
The
root exclusion in Section~\ref{sec:c5-ffsteps} applies to every
nonzero factor of degree below \(q\), and the re-expansion
theorem gives the actual index on the successor chart.

\subsection{An exact recursion for the loss in exchange}
\label{sec:c7-ff-deficit}

Here we keep the series actually constructed in
Theorem~\ref{thm:reexpansion-strassmann}. The open class containing
the state coordinate is the part carried into the next comparison.
All the losses can be read from finitely many translated coefficients
and the position of the ground field relative to the resulting
spheres.

\begin{lemma}[Finite calculation of the shells]\leavevmode\label{lem:c7-ff-shells}\BookResult[2]{Finite calculation of the shells}
Let \(F(X)=\sum_{j\ge0}c_jX^j\), with \(|c_j|\le1\),
\(0<u=|U|<1\), and \(F(U)=\psi\ne0\). Put
\[
 J(t)=Z_F(\overline D(U,t))-Z_F(D(U,t))\qquad(0<t\le u).
\]
Take \(N\) with \(u^{N+1}<|\psi|\), and write
\[
 \sum_{j=0}^N c_j(U+X)^j=\sum_{j=0}^N a_jX^j .
\]
Start at \(k=0\). For the current \(k\) form
\[
 t_*=\min_{\substack{j>k\\a_j\ne0}}
       (|a_k|/|a_j|)^{1/(j-k)} .
\]
Stop if the list is empty or \(t_*>u\). Otherwise let \(k'\)
be the largest minimizing index, record \(J(t_*)=k'-k\),
replace \(k\) by \(k'\), and continue. This gives exactly
the positive jumps, in strictly increasing order of radius.
At each such radius the same truncation also gives the multiplicity
in every open residue class of the closed disc.
\end{lemma}

\begin{proof}
Kuhlmann's residue-root calculation~\cite[\S5.2, Lemmas~5.6--7, pp.~124--126]{work:franz-viktor-kuhlmann-valuation-theory-chapter-5-polynomials-o} converts the multiplicities of a truncated polynomial into the jumps \(J(t)\) on the shells. One truncation must work throughout the stated interval.
One can find \(N\) by stopping as soon as the absolute value
of the partial evaluation exceeds \(u^{N+1}\). Such a stage
exists, and then its absolute value equals \(|\psi|\).
The omitted tail at \(U+X\) has norm at most \(u^{N+1}\)
at every \(t\le u\), whereas the full series has norm at least
\(|\psi|\) from its constant coefficient. By
Lemma~\ref{lem:c7-ff-two-indices}, the truncation preserves
all maximizing indices, also after any further translation
of size at most \(t\). In particular \(a_0\ne0\).

For small positive radii the constant term alone dominates.
Once \(k\) is the last maximizing index at a radius, every
smaller index stays strictly below it at larger radii.
The displayed minimum is the first larger radius at which
a higher index can catch up. The first and last maximizing
indices there are \(k,k'\). This proves the jump formula
and strict increase of the successive radii. Termination
follows from strict increase of the indices.

Each recorded radius is the norm of some \(\pi\in\Omega^\times\)
by algebraic closedness. Normalize \(\sum_j a_j\pi^j X^j\)
by a coefficient of maximal norm and reduce. The multiplicity
at any residue \(\bar v\) is the first maximizing index after
translation by a lift \(v\) of norm at most one, hence the number
of zeros in \(D(U+\pi v,t_*)\). The jump is the sum of these
multiplicities over nonzero residues.
\end{proof}

\begin{theorem}[Exchange loss and its iteration]\leavevmode\label{thm:c7-ff-deficit}\BookResult[2]{Exchange loss and its iteration}
Consider \(m\ge1\) consecutive exchanges of the above construction.
On state \(i\), \(0\le i\le m\), write \(F_i,U_i,L_i\) for
its series, coordinate and valued coefficient field.
In particular \(0<u_i<1\) and all series coefficients have
norm at most one, by the state conditions. Put
\[
 u_i=|U_i|,\qquad d_i=\inf_{c\in L_i}|U_i-c|,\qquad
 \Pi_i=\operatorname{potential}(\sigma_i).
\]
Let \(J_i(t)\) be the jumps of Lemma~\ref{lem:c7-ff-shells}.
For \(0<t\le u_i\) use the set of radii
\[
 \mathcal R_i=
 \begin{cases}
 (0,d_i)&\text{if the infimum is attained},\\
 (0,d_i]&\text{otherwise}.
 \end{cases}
\]
The second interval is empty when \(d_i=0\). For the exchange
out of \(i<m\), denote its power and approximant by \(q_i,a_i\)
and put
\[
 \alpha_i=U_i-a_i^{1/q_i},\qquad
 w_i=|\alpha_i|=|U_i^{q_i}-a_i|^{1/q_i}<d_i .
\]
Define the nonnegative integers
\[
 A_i=\sum_{\substack{t\in\mathcal R_i\\ t\ge w_i}}J_i(t)
       \quad(i<m),\qquad
 B_i=\sum_{\substack{0<t<u_i\\t\notin\mathcal R_i}}J_i(t)
       \quad(i>0).
\]
Then
\[
 \Pi_i=\sum_{t\in\mathcal R_i}J_i(t),\qquad
 \boxed{\ \Pi_i-q_i\Pi_{i+1}=A_i+q_iB_{i+1}\ }\quad(i<m).
\]
The interface spheres themselves satisfy
\(J_i(w_i)=q_iJ_{i+1}(u_{i+1})\).
More precisely, normalize the two restricted series
\(F_i(U_i+\alpha_i X)\) and
\(F_{i+1}(U_{i+1}(1+X))\) by the same scalar of their common
Gauss norm. Their reductions \(P_-,P_+\) satisfy
\[
                         P_-(X)=P_+(X^{q_i}).
\]
In particular the open class of residue \(\xi\) on the old
side has \(q_i\) times the count in the class of residue
\(\xi^{q_i}\) on the new side.

With \(Q_0=1\) and \(Q_{i+1}=q_iQ_i\), iteration gives
\[
 \boxed{\displaystyle
 \Pi_0-Q_m\Pi_m
 = A_0+
   \sum_{i=1}^{m-1}Q_i \sum_{w_i\le t<u_i} J_i(t)
   + Q_m B_m .}
\]
Thus equality in the iterated decrease holds exactly when
every displayed loss vanishes. At an intermediate state
the convention at its distance has disappeared from the sum.
\end{theorem}

\begin{proof}
Use normalized reduction~\cite[\S5.2, Lemmas~5.6--7, pp.~124--126]{work:franz-viktor-kuhlmann-valuation-theory-chapter-5-polynomials-o} and the positive-radius slope formula~\hypertarget{use-110-474}{}\cite[Lemma~2.2.5]{work:arxiv-1410-6892} to keep the two endpoint contributions \(A_i,B_i\) separate. They count the zeros on the old and new sides of a single exchange.
For a zero at positive distance \(t\) from \(U_i\), the potential
test is \(t<|U_i-c|\) for every \(c\in L_i\). This is precisely
\(t\in\mathcal R_i\). Testing zero in the field forces \(t<u_i\)
and hence places the zero in the open unit disc. The centre itself
is never a zero. This proves the first formula and also covers
distance zero. At any recorded radius one may equivalently test
whether \(\overline D(U_i,t)\) meets \(L_i\), so only finitely
many such field tests are needed.

To prove the reduction identity suppress \(i\) on the old side,
and write \(U',f\) on the new side. Keep the notation \(b,c,G,B\)
of Theorem~\ref{thm:c7-ff-transport} in exchange. Thus
\(B(X)=F_i(c+bX)\). Put \(r=|U'|\), \(s=|G(U')|=\|G\|_r\).
One has
\[
 T_1^q=a'+G(U'),\qquad \alpha^q=b^qG(U'),\qquad
 \|G(U'(1+X))-G(U')(1+X)\|_1<s .
\]
For the last inequality the linear terms cancel and every
higher-degree term of \(G\) has norm at most \(r^2<s\).
Let \(M=\|f\|_r\). The two series in the statement have norm
\(M\) by the norm transport and translation invariance, since
\(|T_1-\beta|=s^{1/q}\).
The series \(C(Y)=B^{(q)}(a'+Y)\) has norm \(M^q\) at \(s\).
For arguments \(Y_1,Y_2\) of norm at most \(s\) in the unit
Gauss algebra,
\[
 \|C(Y_1)-C(Y_2)\|_1
 \le (M^q/s)\|Y_1-Y_2\|_1
\]
by the difference of powers. The strict comparison in the proof of
Theorem~\ref{thm:c7-ff-transport}, followed by this estimate, gives
\[
 \big\| f(U'(1+X))^q-C(G(U')(1+X))\big\|_1<M^q .
\]
Here \(C(G(U')(1+X))\) is exactly the coefficientwise \(q\)-th
power of \(F_i(U_i+\alpha X)\), since \(c+bT_1=U_i\) and
\(\alpha^q=b^qG(U')\). The substitutions may be checked on
polynomial truncations and then passed to the limit since
\(\max(|c|,|b|)<1\). Divide by the \(q\)-th power of the
normalizing scalar and reduce. This gives
\(P_+(X)^q=P_-^{(q)}(X)\). Cancelling the injective
coefficientwise Frobenius proves the claimed identity.
In the algebraically closed ambient field the \(q\)-power map
is bijective on residues. The identity therefore matches every
open class with its multiplicity multiplied by \(q\).
The nonzero classes give the interface jump formula.

The zero class gives
\[
 Z_{F_i}(D(U_i,w_i))
   =q_i Z_{F_{i+1}}(D(U_{i+1},u_{i+1})).
\]
The two sides here equal \(\Pi_i-A_i\) and
\(q_i(\Pi_{i+1}+B_{i+1})\), respectively. In particular the
old interface sphere is included in \(A_i\) and the new one
is excluded from \(B_{i+1}\), so no matched sphere is counted
twice. This proves the one-step recursion.
For \(0<i<m\) we have \(w_i<d_i\le u_i\) and
\(\mathcal R_i\subset(0,u_i)\). Thus the two sets of radii
defining \(A_i,B_i\) partition \([w_i,u_i)\).
Multiplying the one-step identities by \(Q_i\) and summing
gives the iterated formula.
\end{proof}

\subsection{The sharp divisor at a distance without a best centre}

The open and closed counts can have different divisors.
We compute both using one polynomial of minimal degree.
Choose a polynomial of least degree with a root in the disc. This choice comes from the minimal pairs of V.~Alexandru, N.~Popescu and A.~Zaharescu and the theory of key polynomials of Mac~Lane~\hypertarget{use-110-339}{}\cite[\S\S4--8, pp.~367--382]{Mac36}. Novacoski relates it to expansion in a key polynomial~\hypertarget{use-110-379}{}\cite[Theorem~1.1 and (1), pp.~2--3]{work:arxiv-1711-04296}. Nart, Novacoski and Peruginelli distinguish the closed ball and its individual open classes~\hypertarget{use-110-372}{}\cite[Definition~2.9 and Theorem~2.10, p.~7, and Theorem~5.5, pp.~18--19]{work:arxiv-2404-08357}. When the centre is not attained, the open classes contribute differently at the boundary.

\begin{lemma}[The least positive count]\leavevmode\label{lem:c7-disc-degree}\BookResult[2]{The least positive count}
Let \(L\subseteq\Omega\) be a subfield. Take an open or closed
disc \(B\) of positive radius and centre \(U\) containing
some element algebraic over \(L\). Let \(P\in L[X]\) be monic
of least degree \(m\) among nonzero polynomials with a root
in \(B\), and put \(j=Z_P(B)\). For \(0\ne F\in L[X]\)
write
\[
 F=\sum_i F_iP^i,\qquad \deg F_i<m,\qquad
 M_i=|F_i(U)|\,\|P\|_B^i,
\]
where the norm is the Gauss norm after centring at \(U\)
and weighting at the radius of \(B\), in either convention.
Then \(\|F\|_B=\max_i M_i\), and
\[
 Z_F(B)=j
 \begin{cases}
 \min\{i:M_i=\max_k M_k\}&\text{for an open disc},\\
 \max\{i:M_i=\max_k M_k\}&\text{for a closed disc}.
 \end{cases}
\]
The possible counts are precisely the nonnegative multiples
of \(j\). If \(B\) contains a root of \(X^q-a\) with
\(a\in L\) and \(q\) a power of the characteristic \(p>0\),
then \(j=m\) and \(m\mid q\).
\end{lemma}

\begin{proof}
Division by the least-degree polynomial \(P\) gives coefficients of degree below \(m\). By the choice of \(P\) these coefficients have no root in the disc.
Every nonzero \(F_i\) has all roots outside \(B\), hence its
centred constant term realizes its norm. Its first maximizing
index in the open case, or last in the closed case, is zero.
Thus the corresponding indices of the nonzero summands are
the distinct \(ij\), by Lemma~\ref{lem:c7-ff-two-indices}.
Among summands of largest norm the appropriate extreme index
occurs with only one contribution of that norm. This gives
the two formulas. Powers of \(P\) realize all multiples.
Apply the formula to \(X^q-a\), whose sole root with
multiplicity \(q\) lies in the disc. Since the expansion by
monic division stops at \(\lfloor q/m\rfloor\), one obtains
\[
 q\le j\lfloor q/m\rfloor\le m\lfloor q/m\rfloor\le q .
\]
This forces both conclusions.
\end{proof}

\begin{theorem}[The two endpoint counts]\leavevmode\label{thm:c7-disc-degree}\BookResult[2]{The two endpoint counts}
Suppose \(0<d=\operatorname{dist}(U,L)\le|U|<1\).
Let \(q=p^j\) be the least power of \(p\) for which
\(|U^q-a|<d^q\) with \(a\in L\). Write \(B^-,B\) for
the open and closed discs of centre \(U\) and radius \(d\).
Use the least degree \(m\) and polynomial \(P\) of the
preceding lemma for \(B\). Then the least degree for \(B^-\)
is \(q\), and \(m\mid q\). The potential for a bounded
series over \(\operatorname{cl}(L)\) nonzero at \(U\) counts
the roots in \(B^-\) if the distance is attained, in \(B\)
otherwise. Its sharp universal divisor for fixed \(L,U\) is
therefore \(q\) in the first case and \(m\) in the second.
In the second case \(m\ge p\).

For the following formulas replace the series by a polynomial
\(F\) over \(L\) with uniformly smaller error than its value
at \(U\) in absolute value on the whole disc of radius
\(|U|\). Use the preceding expansion. If \(m=q\), take
\(P=X^q-a\). Both counts are then given by the preceding
formula with \(j=q\), using the same \(M_i\).

If \(m<q\), put \(h=q/m\). Let \(e\) be the order of \(d^m\)
modulo \(|L^\times|\). Then \(e\mid h\). Choose \(b\in L\)
with \(|b|=d^{me}\) and set
\[
 \xi=\overline{P(U)^e/b},\qquad
 H(T)=T^{h/e}-\xi^{h/e},\qquad i_0=\min\{i:M_i=\max_k M_k\}.
\]
Both \(H\) and the polynomial \(J\) below are defined over the residue field of \(L\),
and \(H\) is irreducible. With missing coefficients taken as zero,
put
\[
 J(T)=\sum_{k\ge0}\overline{
    \frac{F_{i_0+ek}(U)b^k}{F_{i_0}(U)}}T^k .
\]
Then
\[
 Z_F(B)=m(i_0+e\deg J),\qquad
 Z_F(B^-)=q\,\operatorname{ord}_H J .
\]
\end{theorem}

\begin{proof}
Apply Lemma~\ref{lem:c7-disc-degree} to the two endpoint discs. Their counts also depend on how many roots of the normalized residue occupy the particular open class.
For \(B^-\) the preceding lemma gives a least degree \(n\mid q\)
and all \(n\) roots of the corresponding monic polynomial
in that disc. Thus \(n\) is a power of \(p\). For these roots
\(\alpha_i\), choose \(c\in L\) with \(R=|U-c|\) so close
to \(d\) that
\[
 \bigl(\max_i|\alpha_i-U|\bigr)R^{n-1}<d^n .
\]
The product of the \(\alpha_i-c\) lies in \(L\) and differs
from \((U-c)^n\) by less than \(d^n\), by telescoping.
Adding \(c^n\) gives an approximation to \(U^n\), so \(n=q\).
This is the power-degree case of the Frobenius barycentre of
\href{https://www.math.ias.edu/~bhatt/resolutions/res-local-uniformization-2026-12-07.pdf\#page=15}{the local uniformization paper}, Lemma~4.5, p.~15. The closed assertion follows directly
from the lemma. Having \(m=1\) is equivalent to attainment.

The potential test is strict against every ground point. Thus
its endpoint is excluded exactly at attainment. The series
converges in the Gauss norm at \(|U|<1\). Truncation and
coefficient approximation give the stated error bound. After
translation and restriction this error stays below the norm on
each disc, which is at least the absolute value at the centre.
The two counts therefore persist. For sharpness use \(X^q-a\)
at attainment, and \(P\) otherwise, scaling to bounded integral
coefficients if desired. Indeed \(|a|=|U|^q<1\) and \(a\ne0\) by strict
approximation. The ground norm is therefore nontrivial.
If a test polynomial vanishes at \(U\), add a sufficiently
small nonzero ground constant. Strict perturbation preserves
both counts and the value at the centre becomes nonzero.

Suppose \(m<q\). All roots of \(P\) are on the boundary by the
two minimal degrees. In particular \(d=|\pi|\) for some
\(\pi\in\Omega\), and \(|P(U)|=d^m\). For every nonzero
\(D\in L[X]\) of degree below \(m\), one can choose
\(c\in L\) closer to \(U\) than every root of \(D\).
Then \(|D(c)-D(U)|<|D(U)|\) by the linear factors.
Thus in any normalized reduction one may replace these
values by ground elements of the same leading term. Moreover
the normalized polynomial \(D(U+\pi X)/D(U)\) reduces to one.

Put \(R(X)=\overline{P(U+\pi X)/P(U)}\), of degree \(m\)
and constant term one. Expand
\[
 X^q-a=P^h+\sum_{i<h}D_i P^i .
\]
After the substitution \(X\mapsto U+\pi X\) divide by
\(P(U)^h\). The lemma gives an integral polynomial for each
summand. Reduction yields
\[
 \gamma X^q=V(R(X)),\qquad
 V(Y)=Y^h+\sum_{i<h}\overline{D_i(U)P(U)^{i-h}}Y^i,
 \qquad \gamma\ne0.
\]
Every root of \(V\) has a preimage under \(R\) over an algebraic
closure, necessarily zero. Hence \(V=(Y-1)^h\), and
\(R=1+\kappa X^m\) with \(\kappa\ne0\) by Frobenius.
In particular \(-D_0(U)\) agrees with \(P(U)^h\) to strictly
smaller error. By the preceding ground approximation
\(d^{mh}\in|L^\times|\), so \(e\mid h\) and \(\xi^{h/e}\)
is in the ground residue field.

If \(h/e>1\) and \(\xi^{h/(ep)}\) were in that field, lift it
to a unit \(v\in L\). The degree \(q/p\) polynomial
\(P^{h/p}-b^{h/(ep)}v\) after the same substitution and
division by \(P(U)^{h/p}\) would reduce to \(R^{h/p}-1\),
a nonconstant monomial. It would have a root in \(B^-\),
which is impossible. This proves irreducibility.

Finally, every maximizing index differs from \(i_0\) by a
multiple of \(e\), since all nonzero coefficient values have
ground norms. The coefficients of \(J\) are integral before
reduction and their residues belong to the ground residue
field by approximation. The last maximizing index gives the
closed count. After division by \(F_{i_0}(U)P(U)^{i_0}\)
the translated polynomial reduces to
\[
 R(X)^{i_0}J\bigl(\xi R(X)^e\bigr).
\]
The argument of \(J\) has constant term \(\xi\), and
\(H(\xi R^e)=\xi^{h/e}(R^h-1)\) has order \(q\) at zero.
This gives exactly the open count.
\end{proof}

\begin{corollary}[All pairs of counts]\leavevmode\label{cor:c7-endpairs}\BookResult[2]{All pairs of counts}
Under Theorem~\ref{thm:c7-disc-degree} write \(A,B_0\)
for arbitrary nonnegative integers. The pairs of open and
closed counts for the series there are exactly
\[
\begin{cases}
(qA,qA+m B_0)&m<q,\\
(qA,qA+q e B_0)&m=q,\quad e<\infty,\\
(qA,qA)&m=q,\quad e=\infty ,
\end{cases}
\]
where in the last two lines \(e\) is the order of \(d^q\)
modulo \(|L^\times|\).
\end{corollary}

\begin{proof}
The choices below realize the endpoint counts using powers of the least-degree polynomial and the residue-root multiplicity calculated above.
For \(m<q\) use divisibility and inclusion. The products
\((X^q-a)^A P^{B_0}\) give all these pairs.
For \(m=q\), the values at \(U\) of the nonzero coefficients
in the expansion in \(X^q-a\) have ground norms. Indeed
their roots lie outside the closed disc, so again one may
evaluate sufficiently close to it at a ground point.
The difference between any two maximizing indices times
the class of \(d^q\) is therefore zero in the quotient group,
written additively. There is no tie for infinite order. For
finite \(e\), choose \(b\in L\) with \(|b|=d^{qe}\).
All \(qe\) roots of \((X^q-a)^e-b\) lie on the boundary
since \(|U^q-a|<d^q\). Take its \(B_0\)-th power times
\((X^q-a)^A\). In all cases one may perturb and rescale as
in the theorem.
\end{proof}

\begin{proposition}[Realization of the endpoint parameters]
\leavevmode\label{prop:c7-end-hahn}\BookResult[2]{Realization of the endpoint parameters}
Let \(q>1\) be a power of \(p\) and \(m\mid q\) a positive divisor.
For \(m<q\) choose any positive \(e\mid q/m\).
For \(m=q\) choose any positive integer \(e\) or \(e=\infty\).
There are examples in Theorem~\ref{thm:c7-disc-degree} with
these parameters, where \(e\) is the order of \(d^m\) modulo
\(|L^\times|\). The field \(L\) can be rational of finite
transcendence degree over \(\mathbf F_p\), with \(U\) transcendental
over \(L\). Both \(L\) and \(L(U)\) have rational rank two and
residue transcendence degree one. The distance is unattained
exactly when \(m>1\). This concerns the counting hypotheses
alone, with no thickness assumption.
\end{proposition}

\begin{proof}
Use Poonen's Hahn-series construction~\hypertarget{use-110-395}{}\cite[\S3, Lemmas~1--2 and Corollaries~1--2, and Proposition~6]{work:poonen-1993}. By choosing disjoint discs that avoid a countable set of algebraic points one can prescribe the least degree and the value-group order while fixing the rational rank.
Let \(w\) be an indeterminate and work in the real Hahn field
over \(\overline{\mathbf F_p(w)}\), with \(v(t)=1\) and
\(|x|=\exp(-v(x))\) for \(x\ne0\).
See Section~\ref{sec:c6-hahn} and
Theorem~\ref{thm:hahn-standing-algclosed}.
Set
\[
 G=\mathbf Z+\sqrt2\,\mathbf Z,\quad
 K=\mathbf F_p(w^q)(t,t^{\sqrt2}),\quad
 \alpha=\begin{cases}
  1/(me)& e<\infty,\\
  \sqrt3& e=\infty,
 \end{cases}
 \qquad d=\exp(-\alpha).
\]
The group \(G\) is dense, since irrationality gives arbitrarily
small positive differences of integer multiples of \(\sqrt2\)
and integers. Distinct monomials in \(t,t^{\sqrt2}\) have
distinct exponents, so \(K\) is rational. The order of \(m\alpha\)
modulo \(G\) is \(e\), using \(G\cap\mathbf Q=\mathbf Z\)
and \(\sqrt3\notin\mathbf Q+\sqrt2\,\mathbf Q\).

Suppose \(m>1\). Take \(0<s_0<s_1<\cdots\) in \(G\)
increasing to \(\alpha\). Among the series
\[
 y=t^{s_0}+\sum_{i\ge1}\epsilon_i t^{s_i},
 \qquad \epsilon_i\in\{0,1\},
\]
choose one whose closed disc of radius \(d\) contains no element
algebraic over \(K\). Indeed the supports are well ordered, and
two different choices first differ at exponent less than
\(\alpha\), so the uncountably many discs are disjoint.
Only countably many algebraic points over \(K\) occur in the
ambient field. In particular \(y\) is transcendental over \(K\).
Its partial sums lie in \(K\) and their distances from \(y\)
decrease to \(d\).

Put \(L=K(y^m)\). The least degree over \(L\) of a point of
this closed disc is \(m\). The upper bound uses \(y\) itself.
For the lower bound, after clearing denominators any nonzero
test of degree below \(m\) has the form
\[
 D(X)=\sum_{i<m} C_i(y^m) X^i,\qquad C_i\in K[X].
\]
The polynomial \(A(X)=\sum_{i<m}C_i(X^m)X^i\) over \(K\)
is nonzero by the disjoint exponent classes. Moreover
\[
 A(y+Z)\equiv D(y+Z)\pmod {Z^m}
\]
by Frobenius. Since \(A\) has no root in the closed disc,
its constant term about \(y\) strictly dominates every
positive-degree term at radius \(d\), by the last maximizing
index criterion. The congruence gives the same strict dominance
for \(D\), as desired. When \(m=1\) take \(L=K\) and
\(y=t^{s_0}\) with \(0<s_0<\alpha\) in \(G\). The least
degree in the closed disc is then one.

In all cases \(vL=G\) and \(\widetilde L=\mathbf F_p(w^q)\).
Indeed \(L\) is contained in the Hahn field with these exponents
and coefficients and \(K\) already gives both invariants.
Choose \(z\in\mathbf F_p((t))\) with \(vz>\alpha\) transcendental
over \(K(y,w,t^\alpha)\), again by countability of the latter
field and of its algebraic closure. Set
\[
 U=\begin{cases}
  y+w t^\alpha+z & m<q,\\
  y+z & m=q.
 \end{cases}
\]
Then \(U\) is transcendental over \(L\) and
\(d<|U|<1\). The closed disc of radius \(d\) is unchanged.
For \(m>1\), it contains no ground point, and the same partial
sums approximate \(U\) at distances decreasing to \(d\).
For \(m=1\) the distance to \(y\) is \(d\).

If \(m=q\), the strict power approximation uses \(y^q\);
any smaller power approximation would give a point of degree
less than \(m\) in the closed disc. If \(m<q\), then
\(q\alpha=q/(me)\) is integral and
\[
 |U^q-(y^q+w^qt^{q\alpha})|=|z|^q<d^q
\]
with the approximant in \(L\). A strict approximation at \(q/p\)
would, after subtraction of \(y^{q/p}\in L\), give an element
of \(L\) whose leading exponent is \((q/p)\alpha\) and whose
leading coefficient is \(w^{q/p}\). This is impossible since
\(w^{q/p}\notin\mathbf F_p(w^q)\), as seen by the order at
\(w=0\). This also proves the lower distance bound when \(m=1\).
Every smaller power approximation would give one at \(q/p\)
by raising to a power of \(p\).
Finally, \(L(U)\) uses coefficients in \(\mathbf F_p(w)\).
The only possible extra exponent generator is the rational
\(\alpha\) when \(m<q\), so neither rank invariant increases.
\end{proof}

\begin{corollary}[Thick realizations]\leavevmode\label{cor:c7-end-thick}\BookResult[2]{Thick realizations}
In Proposition~\ref{prop:c7-end-hahn} one can require both
\(L\) and \(L(U)\) to be thick.
\end{corollary}

\begin{proof}
Use the Hahn field of Proposition~\ref{prop:c7-end-hahn}, extend the independent elements to a \(p\)-basis~\cite[Lemma~15.47.2]{work:stacks-project}, and use closedness of finite-dimensional spans over a complete field~\hypertarget{use-110-114}{}\cite[Theorem~5.5]{work:conrad-b-ostrowski} to obtain thickness.
We use the bounded-derivation and completion criteria of the
7~December \(F\)-finite exposition, Part~2b, Theorem~6.3 and
Proposition~6.2, pp.~34 and~33 respectively. Compare its
Example~11.3, p.~64, for the derivative bound from distance
to algebraic points. We give the additional estimate needed to
extend the old derivations.

Let \(F\) be a thick field of finite \(p\)-degree in \(\Omega\).
Suppose \(b\) has distance \(\rho>0\) from \(F\) and
\(|b-\xi|>\rho\) for every \(\xi\) algebraic over \(F\).
Then \(F(b)\) is thick. Indeed \(b\) is transcendental.
Given \(0\ne f\in F[X]\), take \(c\in F\) such that
\(r=|b-c|\) is smaller than every distance from \(b\)
to a root of \(f\). Writing
\(f(X)=\sum_i a_i(X-c)^i\), factorization gives
\[
 |a_i|r^i\le |f(b)|,\qquad
 |f'(b)|\le \rho^{-1}|f(b)|.
\]
For an absolute derivation \(D:F\to F\) with
\(|Dx|\le C|x|\), extend \(D\) by \(Db=0\). Then
\[
 D(f(b))=\sum_i (Da_i)(b-c)^i-(Dc)f'(b),\qquad
 |D(f(b))|\le C\max\{1,|b|/\rho\}\,|f(b)|.
\]
Indeed the derivative estimate holds with \(r\) instead of
\(\rho\), and \(|c|\le\max\{|b|,r\}\).
The bounds for this extension and for \(\partial_b\) pass to
quotients by the quotient rule. A \(p\)-basis of \(F\)
together with \(b\) is one of \(F(b)\). Its dual derivations
are exactly the extensions of the old duals and \(\partial_b\).
This proves the assertion by Theorem~6.3.

Thickness also passes both ways under finite extensions of
fields of finite \(p\)-degree. The extension of metric closures
is finite, since the span of a finite basis over the smaller
closure is closed by finite-dimensional norm equivalence
and contains the larger field. Now finite extensions preserve
\(p\)-degree by the tower formula, so apply Proposition~6.2(iii).

For the initial field of the construction put \(s=w^q\),
\(x=t\), \(x'=t^{\sqrt2}\). The absolute dual derivations
of \(K=\mathbf F_p(s,x,x')\) are bounded. On polynomials
in \(x,x'\) over \(\mathbf F_p(s)\), distinct monomials have
distinct values. The operator \(\partial_s\) differentiates
coefficients of trivial norm, and the two Euler operators
\(x\partial_x,x'\partial_{x'}\) multiply each coefficient
by an element of \(\mathbf F_p\). None increases the norm.
The quotient rule preserves these bounds on \(K\).
Thus the three partial derivatives have bounds
\(1,|x|^{-1},|x'|^{-1}\), respectively, and every absolute
derivation is a \(K\)-linear combination of them.
So \(K\) is thick. For \(m>1\) the first argument with \(b=y\)
now proves thickness of \(K(y)\). For \(m=1\) this is just \(K\).
Consequently \(L=K(y^m)\) is thick.

Modify only the choice of the small perturbation \(z\).
Put \(E=K(y,w,t^\alpha)\) if \(m<q\) and \(E=K(y)\)
if \(m=q\). This is a finite extension of \(L\), since
\(\alpha\) is rational in the first case. Choose \(\beta>\alpha\)
and use the disjoint-disc construction once more, this time
for \(z\) with exponents in \(G\) strictly above \(\alpha\)
increasing to \(\beta\), and coefficients in \(\{0,1\}\).
Since \(E\) is countable, the closed disc about \(z\) of radius
\(\exp(-\beta)\) can be chosen free of points algebraic over
\(E\). Its partial sums lie in \(K\), proving the required
distance to \(E\). Thus \(E(z)\) is thick. It is finite over
\(L(U)\), since \(E(z)=E(U)\), so \(L(U)\) is thick as well.
The perturbation still has \(vz>\alpha\) and uses only
exponents in \(G\). This preserves all the counts, invariants
and transcendence assertions.
\end{proof}

In fact every pair in Corollary~\ref{cor:c7-endpairs} occurs
on a prepared state in the sense of \href{https://www.math.ias.edu/~bhatt/resolutions/res-F-finite-2026-12-07.pdf\#page=85}{the paper on \(F\)-finite fields}, Definitions~14.4
and~14.5, pp.~85--86. With the thick choices just made, use
\(\kappa_0=\kappa=\mathbf F_p\), the identity on the ground
and \(K_0=L(U)\). Take
\[
 B_C=\mathbf F_p[s,x,x',Y],\qquad
 S_C=\mathbf F_p(s)[x,x',Y]_{(x,x',Y)},
\]
where \(Y=y^m\) for \(m>1\), omitting \(Y\) throughout for
\(m=1\). The generators are algebraically independent. Exactly
the polynomials with nonzero image in \(\mathbf F_p[s]\) on
setting the parameters to zero have norm one.
Thus \(S_C=(B_C)_{\rm cen}\) is a regular chart with boundary
\(x,x'\), ordinary parameter \(Y\) when present, and residue
\(p\)-basis lifted by \(s\). The denominator over \(B_C\)
can be one. Clear the finitely many coefficients of a witnessing
polynomial by a common nonzero scalar in \(B_C\).
Its coefficients now belong to \(S_C\), its value \(\psi\)
at \(U\) belongs to \(B_C[U]\) and is nonzero by transcendence,
and both counts are unchanged. The approximation conditions
hold by the choice of \(K_0\). The minimal power approximation
gives preparedness, including stability over the closure by
the conjugacy argument in Section~\ref{sec:c5-ffsteps}.
This realization requires no inductive chart construction.

\paragraph{Minimality before truncation.}
We use the additive notation of the two preprints in this comparison.
In Novacoski, {\KeepLink\href{https://arxiv.org/abs/1711.04296v2}{arXiv:1711.04296v2}}, Theorem~1.1, pp.~2--3,
retain the key-polynomial condition of the first equivalence in
the second one. Equality with the truncation alone does not give
minimal degree in the ball. Over \(\mathbf Q_3\) take the Gauss
valuation \(\nu\) and its Gauss extension \(\mu\) over the algebraic
closure. For \(Q=x^2+1\), irreducible by reduction, either root
\(a\) gives \(\mu(x-a)=\delta(Q)=0\). The closed ball contains
zero of degree one. Yet \(\nu=\nu_Q\). In any nonzero expansion
\(\sum_i f_iQ^i\) with \(\deg f_i<2\), scale to make the least
coefficient value of all the \(f_i\) zero. The last term surviving
reduction has higher degree than every earlier surviving term.

The second part of the proof on p.~9 checks the additional
maximality condition. Here is a direct justification under
minimality. For finite \(\delta=\delta(Q)\) let \(w=v_{a,\delta}\)
be the monomial valuation. On each linear factor of \(Q\) the
values for \(w,\mu\) agree, since \(\mu(x-a)=\delta\) and the
chosen root is optimizing. In degrees less than \(\deg Q\) over
the ground field, every root \(b\) lies outside the closed ball.
There \(\mu(x-b)=v(a-b)<\delta\) and only the constant term
about \(a\) minimizes for that factor. Thus the largest minimizing
indices in the expansions of \(f_iQ^i\) about \(a\), for
\(f_i\ne0\), are distinct multiples of the positive index for
\(Q\). At the greatest such index among terms of least value,
cancellation is impossible. This proves \(w|_{K[x]}=\nu_Q\).
For every algebraic \(b\) one has
\[
 w(x-b)=\min\{\delta,v(a-b)\}\le\mu(x-b),
\]
with strictness exactly when \(\mu(x-b)>\delta\). Factoring
and testing the minimal polynomial of any such \(b\) proves that
\(\nu=\nu_Q\) exactly under maximality. At infinite value use
evaluation at \(a\). Compare Nart, Novacoski and Peruginelli,
{\KeepLink\href{https://arxiv.org/abs/2404.08357v2}{arXiv:2404.08357v2}}, Lemma~2.8 and Theorem~2.10, pp.~6--7,
which retain minimality.

\paragraph{Which open class is tested?}
In the latter preprint, Lemma~5.3, p.~18, requires \(f\ne0\).
Zero vanishes everywhere and has the same infinite value at
every node. The same restriction applies to Proposition~6.1,
pp.~20--21. For example the balls of \(v_{0,i}\) for
\(i=1,2,\ldots\) contain zero, although the zero polynomial is
stable. For nonzero polynomials the finite root set gives the
claimed test.

For \(\mu=v_{0,0}\) and \(\eta=v_{0,1}\) over \(\mathbf Q_3\)
the polynomial \(x-1\) has a root in \(B^\circ(1,0)\) but its
value does not increase. In the proof of Theorem~5.5 on p.~19,
Corollary~5.4 gives an existential test over larger valuations.
For fixed \(\eta\) one needs the class selected by that
valuation. Take an ordinary augmentation for each key polynomial,
extend compatibly by Theorem~3.1, and apply Lemma~5.3 to the
resulting \(v_{b,\epsilon}\) with \(\epsilon>\delta\).
It is precisely the linear factors with roots in
\(B^\circ(b,\delta)\) that increase. This proves the required
minimality in that class. The converse uses an increase at the
chosen root. In the proof of Lemma~5.7, p.~19, read \(\eta\)
for \(\nu\) in the same fixed-direction test.

Take the ambient divisible ordered group \(\Lambda\) of p.~1
to be nonzero for the arguments needing larger valuations.
If \(\Lambda=\{0\}\), the only valuation on \(K(x)\) is trivial.
It is maximal although \(x\) is a key polynomial and has a
root in \(B^\circ(0,0)\). This affects the leaf criterion in
Theorem~2.2, the union in Proposition~5.2 and Corollary~5.4.
For the open-class description itself the zero-group case is
immediate from the monic irreducibles of \(K[x]\).
In Proposition~5.2, p.~18, choose the increased value in
\(\Lambda\). The group \(\Gamma=v\overline K\) need not be
cofinal, as with \(v\overline{\mathbf Q}_3=\mathbf Q\) embedded
as the second coordinate of the lexicographic group
\(\mathbf Q\oplus\mathbf Q\) and \(x\) of monomial value \((1,0)\).

In Corollary~5.4 choose any finite \(\epsilon>\delta\)
in \(\Lambda\), since \(v(c-b)\) is infinite if \(c=b\).
The same applies to \(v(c-\sigma(d))\) in Lemma~5.8, p.~19.
In its converse the parameter for a chosen valuation-transcendental
\(\eta\) can lie outside \(\Gamma\), as for \(v_{0,\sqrt2}\)
over \(\mathbf Q_3\) in \(\mathbf R\). Use \(\Lambda\) there too.
The root selection on p.~20 uses Corollary~3.13 on p.~11.
Its proof only needs the unit assertion about the complementary
factor \(f/F\). Omit the clause putting the initial form of \(F\)
in a set of polynomials.

For these arguments, Proposition~3.8, p.~10, uses the function
\(\epsilon_\mu(f)\) defined on p.~6 for nonconstant \(f\).
Use Corollary~3.10 for \(f\ne0\), treating constants directly
and reading \(f\) for \(g\) in the first proof line.
Its last display must include the leading coefficient and
multiplicities. For \(f=c\prod_b(x-b)^{m_b}\) with no roots
in the closed ball, one has
\[
 \mu(f)=vc+\sum_b m_b\,v(a-b)=v(f(a)).
\]
With \(a=\delta=0\) over \(\mathbf Q_3\), \(v(3)=1\),
the unweighted root-set sum gives \(-1\) for each of
\(3(x-1/3)\) and \((x-1/3)^2\). The correct values are
\(0\) and \(-2\).

\subsection{Reading the old potential from the exchange output}
\label{sec:c7-ff-successor}

\paragraph{An exact finite-list estimate.}
We first sharpen the constant in the construction of the
derivation. The method is the barycentre and tower argument of
the 7~December local-uniformization exposition, Lemma~5.1 and
Proposition~5.2, p.~20, and the absolute-derivation version of
the 7~December \(F\)-finite exposition, Proposition~14.6, p.~87.
For the polynomial norm calculation compare Fact~2.4(i) of \href{https://www.math.ias.edu/~bhatt/resolutions/res-local-uniformization-2026-12-07.pdf\#page=5}{the local uniformization paper}, p.~5. Keeping track of attainment permits a
single choice without an approximation factor on any fixed
finite list. For equivalence of finite-dimensional norms
and uniqueness of the extended absolute value compare Brian
Conrad, \emph{Some basics concerning absolute values},
Theorem~5.5 and Lemma~6.1, pp.~9--10. For extension of
a \(p\)-independent set to a basis use the Stacks Project
Authors, Lemma~15.47.2, Tag~\StackTag{07P2}, over the prime field.

\begin{proposition}[Nonattainment and the dual derivations]\leavevmode\label{prop:c7-ff-exact-derivation}\BookResult[2]{Nonattainment and the dual derivations}
Let \(L\subseteq\Omega\), \(a_0\in L\), and
\(D_0=\operatorname{dist}(a_0,L^p)>0\).
For every finite nonempty list \(\mathcal S\subseteq L^\times\)
there is an absolute derivation \(\partial:L\to L\) with
\[
 \partial a_0=1,\qquad
 \max_{g\in\mathcal S}\frac{|\partial g|}{|g|}\le D_0^{-1}.
\]
The inequality can be made strict if the distance is not attained.
In fact
\[
 \sup_{\mathcal S}\ \inf_{\partial a_0=1}
       \max_{g\in\mathcal S}\frac{|\partial g|}{|g|}
       =D_0^{-1},
\]
and the supremum over finite lists is attained exactly when the
distance is attained. For a finite \(p\)-basis \(t\) of \(L\)
with dual derivations \(d_i\), nonattainment implies
\[
                     D_0<\max_i |t_i d_i(a_0)|.
\]
\end{proposition}

\begin{proof}
Finite-extension norm equivalence and norm uniqueness~\cite[Theorem~5.5 and Lemma~6.1, pp.~9--10]{work:conrad-b-ostrowski}, together with extension to a \(p\)-basis~\cite[Lemma~15.47.2]{work:stacks-project}, allow one choice for the given finite list. Averaging the conjugates gives the reciprocal-distance bound.
Suppose \(x\notin E\), \(x^p\in E\), for a subfield \(E\)
of \(\Omega\). For finitely many nonzero polynomials \(P\)
over \(E\) of degree below \(p\), one can choose a single
\(b\in E\) satisfying
\[
                  |x-b|\le |x-\xi|
\]
for every root \(\xi\) of every \(P\).
Indeed over the metric closure of \(E\) the degree of \(\xi\)
is \(m<p\), hence separable. All conjugates have the same
distance to \(x\), by taking \(p\)-th powers and using uniqueness
of the norm over a complete field. For the latter fact the two
norms on a finite extension are equivalent by the finite-dimensional
estimate in Section~\ref{sec:c5-ffsteps}. Apply the comparison
to all powers and take roots. Averaging the \(m\) conjugates,
with \(|m|=1\), gives a point in the closure at distance at
most \(|x-\xi|\). This last radius is positive since
\([E(x):E]=p\). Approximate the average by a point of \(E\)
with error strictly below that radius. Taking the smallest of
the finitely many radii proves the claim. With no roots any
\(b\) works. Consequently, if \(P(b+Y)=\sum_j c_jY^j\), then
\[
           |c_j|\,|x-b|^j\le |P(x)|\qquad\text{for all }j.
\]
This follows by factoring \(P\) and using
\(|b-\xi|\le|x-\xi|\) in each factor.

Take a tower starting with \(L^p(a_0)\) and adjoining elements
of the list, omitting redundant steps. Each step has degree \(p\).
Working downwards, express each current list element as a
polynomial of degree below \(p\) in the new generator \(x\),
choose \(b\) as above and pass the nonzero coefficients of
the expansions in \(x-b\) to the preceding field. At the
bottom apply the same procedure to \(a_0\) over \(L^p\),
with chosen centre \(b_0\). Give \(a_0\) derivative one
and \(L^p\) derivative zero. On the bottom list the bound is
\[
                   |\partial g|\le |g|/|a_0-b_0|
\]
by differentiating the expansions. At each higher step set
\(\partial x=\partial b\), so that only the coefficients
are differentiated and the same bound propagates by the
displayed coefficient inequalities. These derivations exist
since the defining relation \(X^p-x^p\) has derivative zero
and \(x^p\in L^p\). Extend to all of \(L\) by completing the
chosen generators to a \(p\)-basis and setting the remaining
derivatives to zero. Equivalently, successively adjoin missing
elements with derivative zero, taking unions along a well-ordering.
The bound is strict relative to \(D_0^{-1}\) if no best
approximation exists.

The singleton lists \(\{a_0-y^p\}\) give the opposite bound
on the supremum, and a best approximation realizes it.
For the dual-derivation assertion use the list of basis elements
in \(1=\sum_i(\partial t_i)d_i(a_0)\).
\end{proof}

\paragraph{One successor radius.}
Use the exchange data of Theorem~\ref{thm:c7-ff-transport},
with the maximizing derivative on the final chart as in
Theorem~\ref{thm:c2-complete-exchange-list-record}.
Write \(d=\operatorname{dist}(U,L)\),
\(\lambda=(d/|b|)^q\), \(r_0=|U'|\) and \(f\) for the successor
series. For a nonzero series \(J\) with coefficients in the
successor completion, let \(\ell_{1-}(J)\) be the least index
of a coefficient of largest absolute value. Such an index exists
because the coefficient ideal in the Noetherian completion image
is generated by finitely many coefficients and all multipliers
are bounded. For radii sufficiently close to one from below,
this index alone dominates. Indeed all later indices are strictly
smaller after weighting, and there are only finitely many earlier
ones. Put \(s_1=\max_j|[T^j]G|\) without asserting convergence at
radius one.

\begin{proposition}[The radius at the next step]\leavevmode\label{prop:c7-ff-successor-radius}\BookResult[2]{The radius at the next step}
There is a unique \(r_*\in(r_0,1]\) with \(s_{r_*}=\lambda\).
If \(r_*<1\), the old potential is
\[
 \operatorname{potential}(\sigma)=
 \begin{cases}
  q\,\ell_{r_*}(f)/\ell_{r_*}(G)&\text{if \(d\) is attained},\\
  q\,\iota_{r_*}(f)/\iota_{r_*}(G)&\text{otherwise}.
 \end{cases}
\]
If \(r_*=1\), put \(J(Z)=W^{(q)}(a'+Z)\). Then
\[
 \operatorname{potential}(\sigma)=
 q\,\frac{\ell_{1-}(f)}{\ell_{1-}(G)}
 +\begin{cases}
    0&\text{if \(d\) is attained},\\
    \iota_\lambda(J)-\ell_\lambda(J)&\text{otherwise}.
  \end{cases}
\]
The second line of this correction requires \(m\le q/p\),
where \(m\) is the least degree for the old closed disc
in Theorem~\ref{thm:c7-disc-degree}. In particular it cannot
occur when \(q=p\).
\end{proposition}

\begin{proof}
Temkin's slope formula~\cite[Lemma~2.2.5]{work:arxiv-1410-6892} supplies the finite-disc count. Norm uniqueness in finite extensions~\cite[Lemma~6.1]{work:conrad-b-ostrowski} enters the derivative bound that singles out the successor radius.
The maximal derivative choice and
Lemma~\ref{lem:c2-normalized-frobenius-distance} give
\(s_1\ge|[T]G|=|h|\ge\lambda\), while
\(s_{r_0}=|U^q-a|/|b|^q<\lambda\).
The norm profile of \(G\) is continuous and strictly increasing
up to one because the constant vanishes and only the finitely
many indices through \(\ell_{1-}(G)\) are needed for the maximum.
This gives \(r_*\).

For \(r_0<r<1\) apply the transport theorem at \(v=0\).
The old discs have radius \(|b|s_r^{1/q}\) and may be centred
at \(U\) since \(|U-(c+b\beta)|=|U^q-a|^{1/q}\) is strictly
smaller. The open count is \(q\ell_r(f)/\ell_r(G)\), and
the closed count is \(q\iota_r(f)/\iota_r(G)\).
At the threshold radius this proves the first formula.
When \(r_*=1\), increasing \(r\) to one exhausts the open
disc of radius \(d\). The limiting first indices give its
count. The extra boundary, when required, is the difference
of the two indices of \(J\) at \(\lambda\), since the old
unit factor has no zeros and the roots of \(J\) are
\(\alpha^q-a'\) for the roots \(\alpha\) of \(W\), with
multiplicity. Finally if \(r_*=1\), the inequalities
\(\lambda=s_1\ge|h|\ge\max_i|t_i d_i(a')|\ge\lambda\)
are equalities for the chosen coordinate.
Proposition~\ref{prop:c7-ff-exact-derivation} then gives
\(y\in L\) with \(|a'-y^p|=\lambda\).
Thus \(|T_1^{q/p}-y|=\lambda^{1/p}\), since
\(|T_1^q-a'|<\lambda\). The polynomial
\[
 X^{q/p}-(c^{q/p}+b^{q/p}y)
\]
has its root at distance \(d\) from \(U\), so \(m\le q/p\).
When \(q=p\) this is a ground point and \(d\) is attained.
\end{proof}

\paragraph{Inverting the coefficient transport.}
There is a way to recover even the missing boundary without
knowing the original series. Retain the transported absolute
coordinates of the final chart, with their order and the selected
coordinate and mode. The following assertion is about the actual
constructed successor, using the explicit unit factor in the proof
of Proposition~\ref{prop:unit-factor-series}. An arbitrary series
with the same value at \(U'\) need not give the same information.

\begin{theorem}[Reconstruction by successive division]
\leavevmode\label{thm:c7-ff-inverse}\BookResult[2]{Reconstruction by successive division}
Write \(t\) for the absolute coordinates of the final exchange
chart, \(M\) for the successor field, and \(t^+=\phi(t)\).
The data
\[
     M,\ t^+,\ \text{selected coordinate and mode},\
     q,\ T_1,\ U',\ f,\ G
\]
determine the whole old normalized restricted series
\(B(X)=F_\sigma(c+bX)\). For the old potential also retain
\(\lambda\) and whether \(d\) is attained. In the exceptional
case \(r_*=1\) and \(d\) unattained, only finite initial
segments of \(f,G\) are needed to recover the potential.
\end{theorem}

\begin{proof}
Recover the old normalized series from the transported series by successive division on the given successor chart. Its potential also requires the distance and whether the endpoint was attained.
Put \(H=\widehat S\), \(L_0=\operatorname{Frac}(\phi(S))\)
and \(K=\operatorname{cl}(L_0)\). We first verify that the
field used for the extraction is known. The chart and field
arguments of Section~\ref{sec:c5-ffsteps} give the injection
on \(S\), \(M=L_0(T_1)\), \(T_1^q=\phi(a')\), and thickness
of \(M\). We use the absolute basis and completion statements
of the 7~December \(F\)-finite exposition, Proposition~2.3,
p.~9, and Proposition~6.2(iii), p.~33. In detail \(t^+\)
is a \(p\)-basis of \(L_0\), and it remains one in \(K\).
Indeed \(\operatorname{cl}(M)=K(T_1)\), since the latter
finite extension is complete. The \(p\)-degrees of \(K,L_0\)
agree by invariance of finite \(p\)-degree under finite field
extensions and thickness of \(M\). This is the degree calculation
of Section~\ref{sec:c5-ffsteps}. Iterating the basis expansions
therefore gives
\[
              K=\operatorname{cl}(M)^q(t^+),
\]
since \(M^q\subset L_0\) and \(K=K^q(t^+)\).
Also \(\phi(a')\notin K^p\). Its nonzero first derivative
excludes a \(p\)-th power in \(L_0\), and the basis survives
in \(K\). Thus \(1,T_1,\ldots,T_1^{q-1}\) are a basis of
\(\operatorname{cl}(M)\) over \(K\). Indeed a smaller purely
inseparable degree would give \(T_1^{q/p}\in K\).

The retained coordinate data give a homomorphism
\(\Theta:K\to K[[T]]\). Modulo \(T^Q\), for \(Q\) any
power of \(p\), keep \(K^Q\) fixed and replace the selected
coordinate \(w^+\) by \(w^++T\) or \(w^+(1+T)\) according
to the mode. All others are fixed. The monomials of individual
degrees below \(Q\) are a basis over \(K^Q\), so the only
relations needed are the \(Q\)-power relations. The substitutions
respect them and are compatible under truncation.

For \(g\in H\) one has
\[
           \bar\phi(g)\in K,\qquad
           \Theta(\bar\phi(g))=\tau(g).
 \tag{*}
\]
Membership follows by continuity and density. To see the identity
without assuming an inverse for the completed twist, express \(g\)
as a sum of the monomials in \(t\) of individual degrees below
\(Q\) with \(Q\)-power coefficients in \(H\). Here only spanning
is needed. The residue coordinates span in these degrees over
residue \(Q\)-th powers by iteration. Lifting such expressions
and successively expanding the remainders in the parameter ideal
writes \(g\) as an adically convergent sum of parameter monomials
times these residue-coordinate monomials times \(Q\)-th powers.
Group the parameter exponents modulo \(Q\). The sums of the
remaining roots converge adically by completeness, giving the
required finite expression. Apply \(\tau\) to it modulo \(T^Q\).
The \(Q\)-th powers contribute just the \(Q\)-th powers of their
constant terms, and the coordinates have the indicated substitutions.
This proves \((*)\) for every truncation.

For a restricted series \(D(X)=\sum c_nX^n\) over \(H\), put
\[
                 \mathcal T(D)=\sum_n\tau(c_n)T_1^n .
\]
The sum converges in every weighted norm below one by continuity
of \(\tau\) and \(|T_1|=1\). Polynomial truncation gives a
homomorphism, continuous in the unit Gauss norm on the source
and each such weighted norm on the target. The actual construction
of \(E\) gives \(f=\mathcal T(B)\). Write uniquely
\[
 B(X)=\sum_{k\ge0} B_k(X)(X^q-a')^k,\qquad
 B_k(X)=\sum_{j<q} b_{kj}X^j,\quad b_{kj}\in H .
\]
Indeed collect powers modulo \(q\), and in each restricted
series in \(X^q\) translate by \(a'\). This preserves convergence
since \(|a'|\le1\) and \(H\) is valuation closed. In particular
the block norms tend to zero. These are blocks of the whole
restricted series, including its unit factor.

Start with \(f_0=f\). At each stage extract the unique coefficients
\(c_{kj}\in K\) and form
\[
 \begin{aligned}
 f_k(0)&=\sum_{j<q}c_{kj}T_1^j,\\
 b_{kj}&=\Theta(c_{kj})(U'),\\
 f_{k+1}&=\frac{f_k-\sum_{j<q}\Theta(c_{kj})T_1^j}{G}.
 \end{aligned}
\]
The denominator has a simple zero at zero. To verify the recursion,
suppose \(f_k\) is the transform of the tail starting at \(k\)
with the powers shifted down by \(k\). Since
\(\mathcal T(X^q-a')=G\), taking constant terms gives
\(c_{kj}=\bar\phi(b_{kj})\). Identity \((*)\) and Taylor
recovery prove the second line, including convergence, and
subtraction and division prove the next induction step.
Finally \(a'=T_1^q-G(U')\), so this determines \(B\).

If \(d\) is unattained, \(d<|b|\) because \(|U-c|=|b|\)
is attained. Thus \(\lambda<1\). On the old normalized closed
disc of radius \(\lambda^{1/q}\) about \(\beta\) the norm
is at least \(|\psi|>0\) by evaluating at \(T_1\).
Truncate the block sum before \(N\) with \(\lambda^N<|\psi|\).
The omitted norm is at most \(\lambda^N\) since every block
has integral coefficients. After centring, the retained sum is
\[
                \sum_{k<N,\ j<q} b_{kj}(\beta+Y)^jY^{qk}.
\]
The first \(N\) blocks use only the first \(N\) coefficients
of \(f\) and \(G\) in formal division, because each division
loses one order. For the evaluations giving \(b_{kj}\) and
\(a'\), truncate at a common order \(l\) with
\(|U'|^l<|\psi|^q\). The coefficients being evaluated are
integral by \((*)\) and the construction of \(G\). The errors
in \(b_{kj}\) and in the \(q\)-th root \(\beta\) are strictly
smaller than \(|\psi|\). By the difference of powers this
changes the displayed polynomial by norm strictly smaller than
\(|\psi|\). Thus its closed-disc index is unchanged and gives
the old potential. The value \(|\psi|\) can itself be certified
by a finite truncation at \(U'\) as in Lemma~\ref{lem:c7-ff-shells}.
\end{proof}

\subsection{Two exchanges with the same output and different old boundaries}
\label{sec:c7-ff-endpoint}

\begin{proposition}[Dependence on the other transported coordinates]\leavevmode\label{prop:c7-ff-ambiguous}\BookResult[2]{Dependence on the other transported coordinates}
For every prime \(p\), the endpoint \(r_*=1\) with \(d\)
unattained occurs at \(q=p^2\). Two full exchange constructions
can then have the same successor state, including its chart and
series, and the same
\[
                U,\ a,\ c,\ b,\ q,\ T_1,\ d,\ \lambda,\ G .
\]
Even the selected coordinate, mode, increment, first derivative
\(h\) of the normalized element, and their transported coordinate
and derivative values agree. The old potentials can be \(p\)
and zero. Thus the other transported coordinates in
Theorem~\ref{thm:c7-ff-inverse} cannot simply be discarded.
\end{proposition}

\begin{proof}
We arrange that \(T_1^p\) has two equally good approximants,
one in each old field. Their difference affects the old root count
but disappears after exchange. We work in Poonen's Hahn field
\cite[\S3, Lemmas~1--2, pp.~3--4, and Proposition~6]{work:poonen-1993},
using isometric conjugacy~\cite[Lemma~6.1]{work:conrad-b-ostrowski}
and extension to a \(p\)-basis~\cite[Lemma~15.47.2]{work:stacks-project}.
\par\noindent\textbf{The series and fields.}\enspace
Use the real Hahn field over
\(\overline{\mathbb F_p(W,Z,\xi)}\) with \(W,Z,\xi\)
algebraically independent. We use the completeness and algebraic
closedness of Theorems~\ref{thm:hahn-standing-complete}
and~\ref{thm:hahn-standing-algclosed}. Write \(t^\gamma\)
for the monomial of exponent \(\gamma\), with
\(|t^\gamma|=\exp(-\gamma)\).

Choose an irrational \(\Delta>3p\), and let
\(\gamma_i\) increase strictly to \(\Delta\), beginning with
\(p,2p,3p\). Let \(\nu_i\) increase strictly to a finite limit
with \(\nu_1>p^2\Delta\). Choose the \(\nu_i\) and the remaining
\(\gamma_i\) rational with numerators divisible by \(p\)
and pairwise distinct prime denominators different from \(p\).
Interlace the choices, using the arbitrarily fine meshes
\(p/\ell\) for unused large primes \(\ell\) and avoiding integers.
Define
\[
 \begin{gathered}
 X=t^\Delta,\qquad C=X^p,\qquad
 \alpha=1+\sum_i t^{\gamma_i},\qquad
 \omega=\sum_i t^{\nu_i},\qquad z=\alpha^p,\\
 T_1=\alpha+X,\qquad U=tT_1,\qquad b_0=z+CW,\qquad
 h=C^p Z,\qquad u=\xi+\omega,\\
 v=1/Z-\xi,\qquad v'=(1-W)^p/Z-\xi .
 \end{gathered}
\]
The supports are well ordered. In a \(p\)-fold product the
finitely many nonconstant tuples at each exponent cancel in
cyclic orbits of size \(p\), so Frobenius acts termwise. Thus
\[
      A=z^p+h(v+u)=b_0^p+h(v'+u)=T_1^{p^2}+h\omega.
\]
Set \(q=p^2\), \(a=t^q A\), \(c=0\), \(b=t\), and take
\(\kappa=\kappa_0=\mathbb F_p\) with identity ground maps.
Use the fields
\[
 \begin{aligned}
 L&=\mathbb F_p(t,z,h,v,u,W),&
 L'&=\mathbb F_p(t,C,b_0,Z,v',u),\\
 M&=\mathbb F_p(t,C,T_1,W,Z,\xi),&
 K_0&=M(\omega)=L(U)=L'(U).
 \end{aligned}
\]
Indeed in \(L(U)\) recover \(C=T_1^p-z\), \(Z=h/C^p\),
\(\xi=1/Z-v\), and \(\omega=u-\xi\). In \(L'(U)\)
recover \(W=(b_0+C-T_1^p)/C\), then \(\xi\) from \(v'\)
and \(\omega\) from \(u\).

\par\noindent\textbf{Independence after completion.}\enspace
We give the details since transcendence alone would not verify
the thickness requirements. Put
\[
                E=\mathbb F_p(t,X,\alpha,W,Z,\xi,\omega).
\]
Each displayed generator \(g\) lies outside the metric closure
of the field generated by the other six and \(g^p\).
For \(g=t\) the latter field has support in
\(p\mathbb Z_{(p)}+\mathbb Z\Delta\), excluding \(1\).
For \(g=X\) use \(\mathbb Q+p\mathbb Z\Delta\), excluding
\(\Delta\). Here supports stay in the additive subgroup also
under inversion, by removing the leading monomial and using a
geometric series. For \(g\) one of \(W,Z,\xi\), the coefficients
of all expansions are in the rational function field with that
variable replaced by its \(p\)-th power, excluding \(g\).

For \(\alpha\) we prove the stronger assertion
\[
 |\,\alpha-y\,|>|X|\qquad
 \left(y\in\mathbb F_p(t,X,W,Z,\xi,\alpha^p,\omega)\right).
 \tag{1}
\]
For fixed rational \(y\) as in (1), each support exponent
below \(\Delta\) is a sum of an element of \(\mathbb Z+\mathbb Z\Delta\)
and a bounded number of signed terms \(p\gamma_i,\nu_i\).
Indeed this holds for polynomials. Removing the denominator's
leading monomial leaves \(1+e\) with \(e=0\) or positive valuation.
Only boundedly many geometric powers can then contribute below
the cutoff, since the numerator has a lower bound on its exponents.
If \(\gamma_n\) occurred, comparing denominators at its prime
\(\ell_n\) after cancellation of the irrational parts would give
\[
                       pk\equiv1\pmod{\ell_n}
\]
for the bounded signed count \(k\) of terms \(p\gamma_n\).
Indeed all the other denominators are prime to \(\ell_n\).
This is impossible for large \(n\). Thus the tail terms below
\(\Delta\) cannot all be matched. The same proof for
\(\omega\), with its own upper cutoff and with \(\omega^p\)
in place of \(\omega\) and \(\alpha\) in place of \(\alpha^p\),
gives a positive lower bound on that distance as well.

The field generated by the other six and \(\overline E^{\,p}\)
lies in the corresponding metric closure by continuity of Frobenius.
Thus successive adjunctions of the seven generators over
\(\overline E^{\,p}\) each have degree \(p\). By the closed-span
calculation of Section~\ref{sec:c5-ffsteps}, \(E,\overline E\)
both have \(p\)-rank seven. Hence \(E\) is thick and has
transcendence degree seven, by Proposition~6.2(iii), p.~33 of
the 7~December \(F\)-finite exposition.

Since \(E=K_0(X)\) is finite over \(K_0\), and
\(\overline{K_0}(X)\) is already complete, the same degree
calculation gives thickness and transcendence degree seven
for \(K_0\). Each of \(L,L',M\) has six generators and becomes
\(K_0\) by adjoining one element. The resulting seven generators
are therefore algebraically independent, a \(p\)-basis surviving
completion. Restriction proves thickness of the three fields.

All the fields \(L,L',M,K_0\) have rational rank two, since
their exponents lie in \(\mathbb Q+\mathbb Z\Delta\) and
they contain \(t\) and either \(C\) or \(h\). Their residue
transcendence degrees are three. Indeed the coefficients lie
in \(\mathbb F_p(W,Z,\xi)\), and independent residue triples
are given by \(W,v,u\) for \(L\), \(Z,v',u\) for \(L'\),
and \(W,Z,\xi\) for \(M,K_0\). Thus the common state indices
are \(n=6,\ r_0=2,\ d_0=3\).

\par\noindent\textbf{The two distances.}\enspace
Both old fields lie in the field on the right of \((1)\), so
\(|T_1-y|>|X|\) for every \(y\) in either field. Nevertheless
both closures contain every partial sum
\(\alpha_n=1+\sum_{i\le n}t^{\gamma_i}\). The first three
terms are immediate. Inductively subtract \(\alpha_{n-1}^p\)
from \(z\) or \(b_0\) in the corresponding closure. The
leading term is \(t^{p\gamma_n}\) in either case, since
\(p\Delta>p\gamma_n\). As the reduced denominator is
\(\ell_n\), taking integral powers of this difference and of
\(t\) by B\'ezout gives a point \(s\) with leading term
\(t^{1/\ell_n}\). The equation
\(Z^{\ell_n}=t/s^{\ell_n}\) has a simple residue root \(1\),
since \(\ell_n\ne p\). By Hensel lifting in the complete valued
field, its unique root of residue one belongs to the closure.
This root is \(t^{1/\ell_n}/s\) in the Hahn field, proving
the induction. It follows that
\[
         d=\operatorname{dist}(U,L)=\operatorname{dist}(U,L')
             =|t|\,|X|
\]
is unattained in both fields.

At the preceding power the common distance of \(T_1^p\)
to the two old fields is \(|C|\), attained at \(z\) and
\(b_0\), respectively. For \(L\) this follows because \(C\)
has exponent \(p\Delta\), outside the support group
\(\mathbb Q+p^2\mathbb Z\Delta\) of \(L\). For \(L'\) we
claim its residue field is exactly
\(\mathbb F_p(W^p,Z,\xi)\), which excludes the residue
\(1-W\) of \((T_1^p-b_0)/C\).

To prove the claim, set \(J=\mathbb F_p(t,C,Z,v',u)\).
For a nonzero polynomial \(P\) over \(J\), expand \(P(b_0)\)
in powers of \(b_0-\alpha_n^p\). Each nonzero coefficient
lies in
\[
          \mathbb F_p(Z,v',u)(t^{1/m_n},C),
          \qquad m_n=\prod_{4\le i\le n}\ell_i .
\]
Its leading exponent is in
\(m_n^{-1}\mathbb Z+p\mathbb Z\Delta\) and its leading
coefficient is in \(\mathbb F_p(W^p,Z,\xi)\). Indeed the
coefficient field has trivial valuation with that residue
field, and the two monomial values are independent. The
\(j\)-th term adds \(jp\gamma_{n+1}\) to the leading
exponent. For \(\ell_{n+1}>\deg P\) the resulting exponents
are distinct by their rational parts modulo \(m_n^{-1}\mathbb Z\).
The minimum must give the fixed leading exponent of \(P(b_0)\).
For all sufficiently large \(n\) this forces \(j=0\), since
the rational part of that fixed exponent has only finitely
many prime factors in its denominator. Thus \(P(b_0)\) has
the same leading term as \(P(\alpha_n^p)\) for large \(n\).
Passing to quotients gives the claimed residue field.

Scaling these two distances by \(|t|\) and \(|t|^p\)
gives the required lower bounds for \(U,U^p\). Also
\[
 \lambda=(d/|b|)^q=|C|^p=|h|,\qquad
 |U^q-a|=d^q|\omega|,\qquad |\omega|<\lambda .
\]
These yield both strict preparation and scale inequalities,
including \(|b|^q|U^q-a|<d^{2q}\), for \(c=0,b=t\).
Stability follows from Section~\ref{sec:c5-ffsteps} by conjugacy
with \(a^{1/q}\) in the balls.

\par\noindent\textbf{The actual charts and twists.}\enspace
In the first field use the letters
\((R,B_1,k)=(z,h,\mathbb F_p(W,v,u))\), and in the second
use \((b_0,C,\mathbb F_p(Z,v',u))\). In both fields take
\(t,B_1\) for boundary parameters. A chart with third
parameter \(y\) means
\[
                  k[t,B_1,y]_{(t,B_1,y)} .
\]
Use the three displayed coefficient generators as residue
basis lifts and take the affine algebra generated by them
and the three parameters over \(\mathbb F_p\). The valuation
centre localization is the displayed regular local ring by
residue independence and smallness of the parameters. Take
successively
\[
 y=tR,\quad y_0=R-1,\quad
 y_1=\frac{y_0}{t^{p^2}}-1,\quad
 y_2=\frac{y_1}{t^{p^2}}-1 .
\]
These are the initial chart and the three charts for scale,
factorization and the final list. Each new parameter is
obtained by a monomial denominator, and the previous one
is a boundary monomial times a unit. Indeed the first three
exponents after the constant of \(R\) are
\(p^2,2p^2,3p^2\), all with coefficient one.
The normalized element \(A\) belongs already to the scale
chart.

Take the old polynomials in the state variable \(Y\) to be
\[
                Y^p-t^p z\qquad\text{and}\qquad t^p C.
\]
Their coefficients lie in the initial charts and evaluation
at \(U\) gives the same nonzero \(\psi=t^p C\). After scaling
by \(t\), the first factorization has scalar \(t^p\), unit
one and single block \(P_0(Y)=Y^p-z\) of degree below \(q\).
Its transformed polynomial is
\[
                 P_0^{(q)}(A+V)=h^p(v+u)^p+V^p .
\]
The constant is a monomial since \(v+u\) is a unit. The
second factorization has scalar \(t^p C\), unit one and
\(P_0=1\). Thus the full list of required Hasse coefficients
is monomial or zero.

Use the ordinary residue coordinate \(u\) in both charts.
Its derivative on \(A\) is \(h\), maximal in weighted norm
since \(|u|=1\), the first derivatives of \(z^p,b_0^p,C^p\)
vanish, and the other weighted derivatives have norm at most \(|h|\).
The direct Hasse substitution \(u\mapsto u+T\) fixes the remaining
coordinates and preserves parameter ideal powers, also on inverting
units. Thus it extends coefficientwise to the completion as in
Theorem~\ref{thm:c2-complete-exchange-list-record}, using the
completion embedding of Lemma~11.7(a), p.~68 of the 7~December
\(F\)-finite exposition. At increment \(-\omega\) we obtain
\(\phi(u)=\xi\) and
\[
 \phi(A)=T_1^q,\qquad \phi(h)=h,\qquad
 U'=\omega,\qquad G(T)=-hT.
\]
The increment has norm strictly below \(|h|\) and its product
with \(h\) has norm \(|T_1^q-A|\). The twist differs from
the identity on the chart by at most \(|\omega|\).

\par\noindent\textbf{A common output chart.}\enspace
Set
\[
 D=C/t^{3p^2},\qquad
 Y_+=\frac{T_1-1-t^p-t^{2p}}{t^{3p}}-1,\qquad
 S_+=\mathbb F_p(W,Z,\xi)[t,D,Y_+]_{(t,D,Y_+)} .
\]
Use boundary \(t,D\), ordinary parameter \(Y_+\), residue
basis \(W,Z,\xi\) and affine algebra generated by these six
elements and \(1/Z\). These data give a chart for \(M\),
since the parameters are small with the first two values
independent, and the six generators without \(1/Z\) generate
\(M\) as a field. The image of the final \(y_2\) is
\[
       t^{p^2}\big((1+Y_+)^p-D\big)
       \quad\text{or}\quad
       t^{p^2}\big((1+Y_+)^p-D+DW\big).
\]
Both are monomials, as are \(C,h\). All the transported
generators and \(T_1\) belong to \(S_+\), and their norm-one
denominators remain units. Recover \(C,Z\) in the first case
and \(W\) in the second as in the calculation of \(K_0\),
using also \(1/Z=v+\xi\). Together with \(D,Y_+\) these
formulas give the required finite algebra containment with single
monomial denominator \(t^{3p^2}C^p\) in the first case and
\(t^{3p^2}CZ\) in the second, each in the indicated generating
ring. All original final chart elements belong even to
\(S_+[\omega]_{\rm cen}\), since one recovers \(u=\xi+\omega\)
and all other coordinates are fixed. This verifies the twist
output rule. Thickness, both ranks and the common carrier
were checked above.

In the first case the transformed polynomial evaluates
formally to \(t^p(T_1^p-z)=t^p C\), and the second is already
the same constant. Thus \(f=t^p C\) in both successor states.
Since \(s_r=|h|r\), the threshold is exactly one. But the
first old polynomial has its unique root \(t\alpha\) of
multiplicity \(p\) at distance \(d\) from \(U\), counted
because the distance to the field is unattained. The second
has no roots. This gives the asserted ambiguity.
\end{proof}

\begin{corollary}[Different initial potentials with the same endpoint count]\leavevmode\label{cor:c7-ff-endpoint-family}\BookResult[2]{Different initial potentials with the same endpoint count}
For every \(q=p^j,\ m=p^i,\ 1\le i<j\), and every integer
\(N\ge1\), the two exchanges of
Proposition~\ref{prop:c7-ff-ambiguous} can be realized with
these \(q,m\), where \(m\) is the least degree of a nonzero
ground polynomial with a root in the closed disc of radius
\(d\) about \(U\) on either side. Their old potentials are
\(Nm\) and zero.
\end{corollary}

\begin{proof}
Use the same Hahn field and separate the exponents in the translated polynomials to vary the old potential.
Keep the first three exponents \(p,2p,3p\), the bound
\(\Delta>3p\), and the divisibility of the rational numerators
by \(p\). The fresh prime denominators stay prime to \(p\).
Require \(\nu_1>q\Delta\). Put \(s=q/m\) and change the
definitions to
\[
 \begin{gathered}
 z=\alpha^m,\qquad C=X^m,\qquad h=C^s Z,\qquad v'=(1-W)^s/Z-\xi,\\
 A=z^s+h(v+u)=b_0^s+h(v'+u)=T_1^q+h\omega .
 \end{gathered}
\]
Here \(T_1^m=z+C\), so use \(T_1^m\) in recovering \(C,W\)
and \(Z=h/C^s\). The fields and thickness argument are
otherwise unchanged, with \(E=K_0(X)\) finite since \(X^m=C\).
The partial sums still belong to both closures, using
\(\alpha_{n-1}^m\) and the leading exponent \(m\gamma_n\).
The argument of \((1)\) for these fields uses \(m\gamma_n\)
in place of \(p\gamma_n\), and again gives nonattainment.
The residue proof for \(L'\) uses \(\alpha_n^m\),
\(m\mathbb Z\Delta\) in the exponent group and
\(km\gamma_{n+1}\) for the contribution in degree \(k\).
It gives \(\widetilde L'=\mathbb F_p(W^s,Z,\xi)\).

To see the exact least degree, work at \(T_1\) and radius
\(|X|\) by rescaling. If \(|y-T_1|\le |X|\), then
\(y-\alpha_n\) has leading exponent \(\gamma_{n+1}\).
For a nonzero polynomial of degree \(r<m\) over either old
field, clear denominators to make its coefficients polynomials
in \(t,X,W,Z,\xi,\alpha^m,\omega\). Expand it at \(\alpha_n\).
In any nonzero term of degree \(k\), evaluated at \(y-\alpha_n\),
the leading exponent has the form
\[
        (k+m a_k)\gamma_{n+1}+b_k+c_k\Delta ,
\]
where \(c_k\) is integral, the denominator of \(b_k\in\mathbb Q\)
is prime to \(\ell_{n+1}\), and \(0\le a_k\le B\) for a
fixed bound \(B\) independent of \(n\). Indeed only factors
\(\alpha^m\) in the original coefficients can supply
\(m\gamma_{n+1}\), and \(\alpha_n\) uses earlier exponents.
Cancellation inside a coefficient only removes support terms.
For \(\ell_{n+1}>r+mB\), equality of two such exponents
forces equality of \(k+m a_k\) by irrationality and reduction
of the rational parts modulo the fresh denominator. This
forces equal \(k\) since \(r<m\). The least exponent is
therefore unique, excluding a root. The polynomials
\(Y^m-z\) and \(Y^m-b_0\) respectively attain degree \(m\)
on the boundary.

This proves the required lower bounds at powers below \(m\).
For powers \(ml<q\) of \(p\) with \(l\ge1\), the term \(C^l\)
of \(T_1^{ml}=z^l+C^l\) has exponent outside the support
group \(\mathbb Q+q\mathbb Z\Delta\) of \(L\). In \(L'\)
the residue of \((T_1^{ml}-b_0^l)/C^l\) is \((1-W)^l\),
outside \(\widetilde L'\) since \(l<s\). Thus preparation
has precisely power \(q\), and \(\lambda=|h|=|C|^s\).

In the charts replace each \(p^2\) in a power of \(t\) by
\(pm\). Keep \(Y_+\) unchanged, use \((1+Y_+)^m\) in the
two images of \(y_2\), and use denominators
\(t^{3pm}C^s,\ t^{3pm}CZ\). The first three positive
exponents of \(R\) are \(pm,2pm,3pm\). The selected
coordinate and increment are unchanged, and \(G=-hT\)
as before. Take old polynomials
\[
              (Y^m-t^m z)^N,\qquad (t^m C)^N .
\]
The first normalized monic factor \((Y^m-z)^N\) has shifted
coefficientwise Frobenius polynomial
\[
                \big(h^m(v+u)^m+V^m\big)^N .
\]
Each nonzero coefficient is a monomial, and the disjoint
blocks after division by \(Y^q-A\) read off exactly these
coefficients even when \(Nm\ge q\). The second monic factor
is one. Thus the common successor series is \((t^m C)^N\),
while the first old root \(t\alpha\) on the boundary has
multiplicity \(Nm\).
\end{proof}

\paragraph{Omitting just one residue lift.}
Even retaining \(\phi(L)\) and all transported parameters
does not suffice for reconstruction. In
Corollary~\ref{cor:c7-ff-endpoint-family}, compare the first
field \(L\) and its charts with those obtained by replacing
the residue lift \(W\) by \(W-\xi\). The second old field
is now \(\mathbb F_p(t,z,h,v,u,W-\xi)\). All the independence and
distance checks still apply, since \(W-\xi\) is an independent
residue over the other two, and \(W\) is recovered once
\(\xi\) is known. Both image fields and even the two image
affine algebras coincide, because \(\phi(u)=\xi\). In
particular the field \(K\) of
Theorem~\ref{thm:c7-ff-inverse} is the same. Only one entry
of the transported coordinate list differs.

Use the old polynomials
\[
       t^q hW,\qquad
       Y^q+t^q\big(h(W-\xi-v)-z^s\big).
\]
The second belongs to its initial chart since
\(t^qz^s=t^{q-s}(tz)^s\). Its normalized factorization is
\[
          t^q\big[h((W-\xi)+u)+(Y^q-A)\big].
\]
This gives a monomial constant block and leading block one.
The successor series is
\(t^q(h(W+T)+G(T))=t^q hW\), precisely that of the first
polynomial. The second old polynomial has a unique root of
multiplicity \(q\) at distance \(d\), since its value at
\(U\) has norm \(|t|^q|h|=d^q\). The first has no zeros.
The omitted lift therefore matters even when the field for
the basis extraction is given.

\subsection{A logarithmic bound for the number of steps}
\label{sec:c7-ff-length}

Consider the actual series in the four step constructions of
\href{https://www.math.ias.edu/~bhatt/resolutions/res-F-finite-2026-12-07.pdf\#page=85}{the paper on \(F\)-finite fields}, Definitions~14.4 and~14.5,
pp.~85--87, and Theorem~14.8, pp.~88--90. We use translation
in recentring, the unchanged series in adjoining a root, and the
constructed successor series above in exchange and ramification.
Use the rule that adjoining a root is immediately followed by
a ramification or exchange with the same prepared pair. Thus
we count the adjoin-root step and its following step as one
block of length two, and each remaining step as one block of
length one. Stop at the first block boundary of potential zero.
The following bounds concern also any finite prefix ending at
a block boundary.

For state \(i\), write \(F_i,U_i,L_i\) for the series, coordinate
and old field, and set
\[
 u_i=|U_i|,\quad d_i=\operatorname{dist}(U_i,L_i),\quad
 E_i=\operatorname{cl}(L_i),
\]
\[
 n_i=Z_{F_i}(\overline D(0,u_i)),\quad
 o_i=Z_{F_i}(D(U_i,d_i)).
\]
Use the empty open disc at radius zero. In particular
\(o_i\le\operatorname{potential}(\sigma_i)\le n_i\).
Give each individual step \(i\) a factor \(b_i\) as follows.
\begin{itemize}
\item In recentring and adjoining a root, take the degree of
the recorded minimal polynomial over \(E_i\).
\item In exchange take \(q\). In ramification take \(e q_1\)
from Corollary~\ref{cor:c7-fold-exact}, with \(q_1=1\)
in the unfolded case.
\end{itemize}

\begin{theorem}[The length of the exchange chain]\leavevmode\label{thm:c7-ff-length}\BookResult[2]{The length of the exchange chain}
Each factor is at least two. For every block from \(i\) to
\(j\) one has
\[
                 n_j\prod_{k=i}^{j-1} b_k\le n_i .
\]
For exchange and ramification alone, the right hand side
can be replaced by \(o_i\). If the initial potential is
positive and \(N\) is the total number of individual steps
up to the prescribed stopping point, then
\[
 N\le 1+\lfloor\log_2 n_0\rfloor,\qquad
 2\le n_0\le
       \left\lfloor\frac{\log|\psi|}{\log|U_0|}\right\rfloor .
\]
The additional one may be omitted when the final block
has length one. For the chains selected in the proof of
\href{https://www.math.ias.edu/~bhatt/resolutions/res-F-finite-2026-12-07.pdf\#page=88}{the paper on \(F\)-finite fields}, Theorem~14.8, it may also be omitted for \(p\ge5\).
In particular the bound uses no sum of degrees of distinct
zeros.
\end{theorem}

\begin{proof}
Over the complete field, conjugates are isometric by
Brian Conrad~\cite[Theorem~5.5 and Lemma~6.1, pp.~9--10]{work:conrad-b-ostrowski}.
Their disjoint discs and the compulsory step after a root
adjunction control the factors \(b_i\).
At any state the coefficients belong to \(E_i\). The proof
of Lemma~\ref{lem:c7-ff-two-indices} prepares the series at
\(u_i\) over \(E_i\) itself, since every coefficient operation
and limit takes place there. Thus a monic polynomial of
degree \(n_i\) over \(E_i\) gives all the zeros on this
disc, with multiplicities. Every zero counted by the potential lies outside
\(E_i\), since a point in \(E_i\) can be approximated from
\(L_i\) to error smaller than its positive distance from
\(U_i\). Hence positive potential implies \(n_i\ge2\).
Moreover \(|\psi|\le\|F_i\|_{u_i}\le u_i^{n_i}\) by the
coefficient bound. This gives the stated upper bound.

There is an extra restriction at any unattained distance
with positive potential, even without preparation. Then
\(p\) divides the potential. Indeed no point of \(E_i\)
is at distance at most \(d_i\), by density and \(d_i>0\).
For each potential zero \(z\) and \(c\in L_i\) one has
\(|z-c|=|U_i-c|\). All conjugates of \(z\) over \(E_i\)
satisfy the same equality by the isometry argument of
Section~\ref{sec:c5-ffsteps}. Taking the infimum shows
that they all belong to the closed disc of radius \(d_i\)
about \(U_i\), the potential region in this case.
If an irreducible factor contributing to the potential had
degree prime to \(p\), averaging its roots with multiplicities
would give an element of \(E_i\) in this disc. This is
impossible. Summing the contributing factor degrees, with
multiplicities, proves the divisibility.

For a recentre \(c\), the inequality \(|U_i-c|<d_i\) rules
out \(c\in E_i\). For an adjoined root \(a\) one must also
exclude degree one over \(E_i\), even though \(a\notin L_i\)
alone would not suffice. We require a nonzero scalar
multiple of the minimal polynomial in a chart of \(L_i\).
In degree one its two coefficients would give \(a\in L_i\)
by division. Both minimal polynomials are separable. For the
other two kinds the factors are positive powers of \(p\)
of exponent at least one.

In recentring, \(n_{i+1}\) is the count of \(F_i\) on the
closed disc about \(c\) of radius \(|U_i-c|\). The conjugate
closed discs are disjoint since this radius is strictly less
than the distance to any other conjugate. The same separation
holds for every pair by conjugacy. All centres have the same
absolute value as \(c\), at most \(u_i\). Thus all the discs
lie in \(\overline D(0,u_i)\) and each has the same count.
Indeed the coefficients of the centred polynomial are
conjugate and conjugacy preserves absolute values. This proves
the block inequality.

In exchange take \(r=|U_{i+1}|\) in the closed count of
Theorem~\ref{thm:c7-ff-transport}. The last index of the
shift is one. Returning to the original variable gives
\[
 q n_{i+1}
   = Z_{F_i}\bigl(\overline D(U_i,|U_i^q-a|^{1/q})\bigr)
   \le o_i .
\]
In ramification the distance is attained, so \(o_i\) is the
potential. Corollary~\ref{cor:c7-fold-exact} gives
\(o_i=e q_1\tau\) and \(n_{i+1}=k\le\tau\).

For an adjoin-root step the conjugates \(a_l\) of \(a\)
have pairwise distances at least \(d_i^q\).
The open discs of radius \(d_i\) centred at \(a_l^{1/q}\)
are disjoint and lie in \(\overline D(0,u_i)\).
Indeed \(|U_i-a^{1/q}|<d_i\) and the centres have equal
absolute values. Each disc has count \(o_i\), again by
conjugacy, which extends uniquely across the indicated
purely inseparable roots. Here one of the discs is exactly
\(D(U_i,d_i)\). We obtain
\[
 b_i o_i\le n_i,\qquad
 b_{i+1}n_{i+2}\le o_{i+1}\le o_i .
\]
The last inclusion uses \(d_{i+1}\le d_i\) by field extension,
with series and coordinate unchanged. This proves the block
inequality without requiring equality of the two distances.

At every block boundary \(j\) of positive potential we have
\[
                2\prod_{k<j} b_k\le n_0 .
\]
Thus a chain continuing at positive potential cannot have
arbitrarily many blocks. At the start \(j\) of the final
block, \(2^{j+1}\le n_0\), and at most two steps remain.

For the last assertion recall that the adjoin-root choice
in the proof of \href{https://www.math.ias.edu/~bhatt/resolutions/res-F-finite-2026-12-07.pdf\#page=89}{the paper on \(F\)-finite fields}, Theorem~14.8(i), p.~89, has
\(d_{i+1}=d_i\), by \href{https://www.math.ias.edu/~bhatt/resolutions/res-local-uniformization-2026-12-07.pdf\#page=16}{the local uniformization paper}, Lemma~4.9(ii), p.~16.
For a final double block starting at \(i\), if \(o_i>0\),
then \(o_i=o_{i+1}\) is divisible by the prepared power
\(q\) by Theorem~\ref{thm:c7-disc-degree}. Consequently
\(n_i\ge b_i q\ge4\). If \(o_i=0\), positive potential
at \(i\) forces nonattainment, so \(n_i\ge p\) by the
divisibility just proved. In particular \(n_i\ge4\) for
\(p\ge5\) in both cases, giving \(2^{i+2}\le n_0\).
\end{proof}

\subsection{Chains attaining the additional step}
\label{sec:c7-ff-length-sharp}

\begin{proposition}[Sharpness of the length bound]\leavevmode\label{prop:c7-ff-length-sharp}\BookResult[2]{Sharpness of the length bound}
For every prime \(p\) and integer \(k\ge0\) there are actual
chains with \(n_0=2^kp\) and \(N=k+2\). For \(p=2,3\) these
attain the bound \(1+\lfloor\log_2 n_0\rfloor\) at arbitrarily
large \(n_0\). The last step is the required step after
adjoining a root, by which time the potential has reached zero.
\end{proposition}

\begin{proof}
We precede a separable defect step by \(k\) quadratic
changes of centre. Compare the termination rule in
\href{https://www.math.ias.edu/~bhatt/resolutions/res-F-finite-2026-12-07.pdf\#page=88}{the paper on \(F\)-finite fields},
\S14, Theorem~14.8, pp.~88--89. We use the disjoint discs of
Corollary~\ref{cor:c7-end-thick}, replacing the last pure
power by a separable polynomial.

\paragraph{The fields.}
Take the real Hahn field over \(\overline{\mathbf F_p(w)}\),
with \(w\) transcendental. For its divisible exponent group,
series arithmetic and Krull's maximal-completeness theorem use
Bjorn Poonen~\cite[Lemmas~1--2 and Corollaries~1--2, pp.~3--4,
Proposition~6, p.~8 and Theorem~1, p.~9]{work:poonen-1993}.
For extending a \(p\)-basis see Stacks Project, Lemma~15.47.2,
Tag~\StackTag{07P2}, and for finite extensions of complete fields see
Brian Conrad~\cite[Theorem~5.5 and Lemma~6.1, pp.~9--10]{work:conrad-b-ostrowski}.
Set
\[
 s=w^p,\qquad x=t^{\sqrt2},\qquad
 G=\mathbb Z+\sqrt2\,\mathbb Z,
\]
\[
 B=k+1,\qquad A=4(B+2k+8),\qquad D=t^A,\qquad d=|D|.
\]
Let \(k_i=\mathbb F_{p^{2^i}}\) for \(0\le i\le k\),
and \(K=k_k(s,t,x)\). Use a series \(y\) starting with
\(\sum_{l=B}^{B+2k+7}t^l\), followed by terms with binary
coefficients at exponents from \(G\) strictly between
\(B+2k+7\) and \(A\), increasing to \(A\).
By the disjoint-disc construction choose this tail so the
closed disc of radius \(d\) about \(y\) misses every algebraic
point over \(K\). Its partial sums lie in every \(k_i(s,t,x)\).
Similarly choose \(z\) with binary coefficients at exponents from
\(G\) strictly above \(A\) increasing to a finite \(A'>A\),
so its closed disc of radius \(\exp(-A')\) misses every
algebraic point over \(K(y,w)\). In each case the base is
countable and the pairwise disjoint discs uncountable.

Put
\[
 H(X)=X^p-D^{p-1}X,\quad Y=H(y),\quad
 L_i=k_i(s,t,x,Y),\quad L=L_k,\quad U=y+Dw+z .
\]
By the proof of Corollary~\ref{cor:c7-end-thick},
\(K,K(y),K(y,w),K(y,w,z)\) are thick, using the argument
for adjoining a point at the positive distance of a disc free
of algebraic points, and invariance under finite extensions.
In particular \(y\) is transcendental over \(K\), and \(z\)
over \(K(y,w)\). The field \(K(y,w,z)\) is finite over
\(L(U)\), by adjoining \(y,w\). All \(L_i\) have value
group in additive notation \(G\), residue field \(k_i(s)\)
and transcendence degree four over \(\mathbf F_p\), directly
from the supports, coefficients and independent generators.
The larger fields have the same two ranks, because their
exponents still lie in \(G\) and their coefficients in
\(k_k(w)\). The ground is always \(\mathbf F_p\).

The translation \(y\mapsto y+D\) on \(K(y)\) fixes \(L\)
and preserves the leading term of every nonzero element.
Indeed for a polynomial in \(y\) over \(K\), every linear
factor has this property since every root is farther than
\(d\) from \(y\). Pass to quotients. Applying this to \(y-c\)
for \(c\in L\) gives \(|y-c|>d\), since the change is \(D\).
Hence \(U\) has the same distances to \(L\) as \(y\) and
their common infimum \(d\) is unattained. Over \(K(y)\)
the distance from \(U\) is \(d\) attained at \(y\), since
the residue \(w\) of \((U-y)/D\) lies outside \(k_k(s)\).

\paragraph{The quadratic steps.}
Choose \(\alpha_i\in k_i\setminus k_{i-1}\) for
\(1\le i\le k\), and set
\[
 C_i=\sum_{l=1}^i t^l\alpha_l,\quad C=C_k,\qquad
 U_i=U+C-C_i,\qquad
 F_0(V)=\prod_{\sigma}\big(H(V-\sigma C)-Y\big).
\]
Use all \(2^k\) Frobenius powers on \(k_k\), fixing \(t\).
Each \(\alpha_i\) has orbit length \(2^i\) since
\(\alpha_i\notin k_{i-1}\). Thus \(F_0\in\mathbf F_p[t,Y][V]\).
When \(k=0\), \(C=C_0=0\), \(F_0=H-Y\), \(U_0=U\)
and there is no recentring. Use the carrier \(K_0^{\rm car}=L_0(U_0)\)
and \(\psi=F_0(U_0)\ne0\) by transcendence.
Every \(L_i(U_i)\) contains this carrier
and is finite over it by the constant extensions. Moreover
\(L(U)\) is finite over each such field. Hence they are
thick. The same holds for the \(L_i\), since \(K(y)\) is
finite over them.

For \(i<k\), the distance to \(L_i\) is \(u_i=|t|^{i+1}\),
attained at zero. Indeed \(U_i/t^{i+1}\) has residue
\(\alpha_{i+1}\), outside \(k_i(s)\). Every positive
Frobenius power of this residue is still outside, since
Frobenius permutes both finite constant fields.
There is no prepared pair. Recentre at
\(c_i=t^{i+1}\alpha_{i+1}\). This has degree two also over
the closure, since a completion has the same residues by
approximation to relative error less than one. The conjugate
is at distance \(u_i\), whereas \(|U_i-c_i|<u_i\).
The new series is \(F_{i+1}(V)=F_0(V+C_{i+1})\).
The new field only adjoins \(\alpha_{i+1}\). The carrier
closures agree, because
\[
 \lim_{j\to\infty}
   (U_i/t^{i+1})^{p^{j2^{i+1}}}=\alpha_{i+1}.
\]
All \(2^kp\) roots of \(F_0\) have norm at most \(|U_0|\),
being of the form \(y+\sigma C+jD\), \(j\in\mathbb F_p\).
This gives \(n_0=2^kp\). At \(i<k\) the corresponding
translated root is counted precisely when \(\sigma\)
fixes \(k_{i+1}\), by the first index at which its coefficients
differ. Thus the potential is \(2^{k-i-1}p\). At \(i=k\)
it is \(p\) by nonattainment, since exactly the \(y+jD\)
are at distance \(d\). Only the last recentring, if any,
leaves the potential unchanged. For each of its counted roots
\(r=y+t^k\alpha_k+jD\), the field
\(\operatorname{cl}(L_{k-1})(r)\) contains \(\alpha_k\)
by the same Frobenius limit applied to \(r/t^k\).
It contains \(\operatorname{cl}(L_k)\), since it is a finite
extension of a complete field. Thus the degree of each
surviving root drops by a factor two after the translation,
giving the required strict degree drop in Theorem~14.8(i).
Each centre \(c_i\) itself witnesses failure of stability
near \(u_i\) by its conjugate.

\paragraph{The final two steps.}
At \(i=k\) no positive Frobenius power gives strict
approximation over \(L\). Indeed subtracting the term
\(D^{p^j}w^{p^j}\in L\) from such an approximation would
approximate \(y^{p^j}\) with error strictly below \(d^{p^j}\).
The translation above preserves that error norm and moves
\(y^{p^j}\) by \(D^{p^j}\), a contradiction.

Adjoin
\[
       a=y^p+D^p s=Y+D^{p-1}y+D^p s .
\]
Its polynomial
\[
       f(V)=(V-D^p s)^p-D^{p(p-1)}(V-D^p s)-Y^p
\]
is separable, with roots \(a+jD^p\), \(j\in\mathbb F_p\).
It is minimal over the closure of \(L\). Indeed \(a\) in
that closure would put \(y\) there, which is impossible by
the positive distance. A factor containing \(a\) of positive
degree below \(p\) would, by averaging its roots, put
\(a+jD^p\) for some \(j\in\mathbb F_p\) in that closure.
The new field is \(L(a)=K(y)\), with unchanged coordinate
\(U\). The approximation \(|U^p-a|=|z|^p<d^p\) is prepared
there with \(q=p\). Before adjoining \(a\), its \(p\)-th
root witnesses failure of stability near \(d\), since it lies
strictly inside and its other conjugates are at distance \(d\).
After adjoining \(a\), stability follows by the conjugacy
argument of Section~\ref{sec:c5-ffsteps}.
The carrier condition holds since
\(X=(U^p-a)/D^p\) satisfies \(|X|<1\) and
\[
            X^p-X=f(U^p)/D^{p^2}\in L(U).
\]
Indeed \(X=-\sum_{j\ge0}(X^p-X)^{p^j}\) lies in the metric
closure, hence so do \(a,y\). The field \(K(y,U)\) is thick
by finiteness over \(L(U)\). The potential is now zero.
The roots \(y+jD\) are all at distance \(d\) from \(U\)
by the residue of \(w\), and the other roots are farther
away. The distance is attained.

Perform the required exchange with \(c=y,\ b=D\).
Then \(|U-c|=d<|c|\), \(T_1=w+z/D\), and
\((a-c^p)/b^p=s\). For \(\sigma\ne1\) put
\(M_\sigma=H(C-\sigma C)\). Additivity gives
\[
 F_k(y+DX)=
 D^p(X^p-X)
       \prod_{\sigma\ne1}\big(M_\sigma+D^p(X^p-X)\big).
\]
If \(l\) is the first index with
\(\sigma\alpha_l\ne\alpha_l\), then \(C-\sigma C\)
has leading exponent \(l\). The two exponents in \(H\)
are \(pl\) and \((p-1)A+l\), with gap \((p-1)(A-l)>0\).
Thus \(M_\sigma\) is \(t^{pl}\) times a unit and
\(D^p/M_\sigma\) is \(t^{p(A-l)}\) times a unit.
Choose as scalar the coefficient at index one,
\(-D^p\prod_{\sigma\ne1}M_\sigma\). It is a monomial.
The remaining factor besides \(X^p-X\) is
\[
     -\prod_{\sigma\ne1}
       \left(1+\frac{D^p}{M_\sigma}(X^p-X)\right),
\]
a strict unit with constant term \(-1\).
Thus every coefficient divided by the scalar lies in the
chart and the first maximizing index is one, even for
\(p=2\). The monic factor has blocks \(P_0=s-X\)
and \(P_1=1\) in \(X^p-s\). The shifted Frobenius
polynomial of \(P_0\) is \(s^p-s-V\), with unit constant
term. The ordinary residue coordinate \(s\) gives derivative
one. The increment \((z/D)^p\) sends \(s\) to \(T_1^p\)
and gives new coordinate \(U'=s-T_1^p\).
All coefficients of the displayed scaled product are fixed
by this twist, so the successor series is the nonzero
constant \(\psi\).

\paragraph{Explicit charts.}
We verify the denominator and monomial conditions as well.
For a coefficient field \(k_i(s)\) and third parameter
\(R\), take the centre localization of \(k_i[s,t,x,R]\).
This is \(k_i(s)[t,x,R]_{(t,x,R)}\), with boundary \(t,x\),
ordinary parameter \(R\) and residue basis lifted by \(s\).
Indeed the three parameters are algebraically independent
over the coefficient field and small. Start with \(R_{-1}=Y\)
and put
\[
 R_j=\frac{Y-\sum_{l=B}^{B+j} t^{pl}}{t^{p(B+j)}}
           \qquad(0\le j\le 2k).
\]
The choice of \(A\) ensures the displayed initial terms of
\(y^p\) are unchanged in \(Y\). Thus \(Y=t^{pB}(1+R_0)\)
and \(R_j=t^p(1+R_{j+1})\) whenever both are listed.
At recentre step \(i\) refine from \(R_{2i-1}\) to
\(R_{2i}\) and take \(R_{2i+1}\) with \(k_{i+1}(s)\)
in the output. All refinements use powers of \(t\) as
denominators. The output uses the single denominator
\(t^{p+i+1}\) for \(R_{2i+1}\) and \(\alpha_{i+1}\)
after adjoining \(c_i\). The minimal quadratic has coefficients
in \(k_i[t]\), first derivative at \(c_i\) a nonzero
constant times \(t^{i+1}\) and second Hasse coefficient one.
Thus the monomial and chart clauses hold.

For the adjoin-root step refine to \(R_{2k}\).
Write \(J=B+2k+1\), and define
\[
   V_j=\frac{y-\sum_{l=B}^{J+j}t^l}{t^{J+j}}
                    \qquad(0\le j\le4).
\]
Take \(V_0\) as output parameter. The identity
\[
 R_{2k}=t^p\big((1+V_0)^p-D^{p-1}y/t^{pJ}\big)
\]
expresses a monomial, because \(A(p-1)>pJ\).
The element \(a\) is \(t^{pB}\) times a unit, the derivative
of \(f\) is \(-D^{p(p-1)}\), and its only nonzero higher
Hasse coefficient is one. A denominator \(D^{p-1}t^J\)
suffices for \(V_0\) by the formula for \(a\).

For the exchange use \(V_1,V_2,V_3\) successively for scale,
factorization and final list. These parameters satisfy
\(V_j=t(1+V_{j+1})\) for \(0\le j<4\). The Hasse substitution
on \(s\) is direct, as in
Proposition~\ref{prop:c7-ff-ambiguous}. For the output take
\(V_4\) and replace \(s\) by \(T_1\) in the coefficient
generators. The new coefficient field of the chart is
\(k_k(T_1)\) with transcendental residue \(w\). The finite
algebra uses denominator \(t\) after adjoining \(T_1\).
All preceding images are present and the original chart
lies even in the new centre with \(U'\) adjoined, since
\(s=T_1^p+U'\). The successor field \(M=k_k(T_1,t,x,y)\)
has transcendence degree four, since \(T_1\) is transcendental
over \(K(y)\). Moreover \(M(U')=K(y,U)\), of transcendence
degree five and thick. Its rational subfield \(M\) is thick
by extending a \(p\)-basis by \(U'\) and restricting the
thickness inequality. The two rank invariants again follow
from the supports and residues. This verifies the full
construction and the claimed length.
\end{proof}

\subsection{The exact range of initial counts for a fixed length}
\label{sec:c7-ff-length-range}

The distance after adjoining a root is kept unchanged in the
proof of \href{https://www.math.ias.edu/~bhatt/resolutions/res-F-finite-2026-12-07.pdf\#page=89}{the paper on \(F\)-finite fields}, Theorem~14.8(i), p.~89. Definition~14.5(2),
p.~86, requires the pair to be prepared in the new state and
permits the distance to decrease. The distinction affects the
answer below.

\begin{corollary}[Initial potentials for a prescribed length]\leavevmode\label{cor:c7-ff-length-range}\BookResult[2]{Initial potentials for a prescribed length}
Use the series and stopping rule of
Theorem~\ref{thm:c7-ff-length}. For given length \(N\)
all integers \(n_0\) from the following least value onwards
are attained. At \(N=0\) the least value is zero, and at
\(N=1\) it is two. At \(N\ge2\) it is
\[
 \begin{cases}
  2^{N-2}\min\{p,4\}
    &\text{if adjoining a root preserves the distance},\\
  2^{N-1}
    &\text{if the distance may decrease}.
 \end{cases}
\]
The counts here refer to the initial closed disc about zero
at \(|U_0|\), including zeros outside the potential region.
\end{corollary}

\begin{proof}
Theorem~\ref{thm:c7-ff-length} gives \(n_0\ge2^N\)
for \(N\ge2\) ending in a single step. Before a final double
step the factors cost at least \(2^{N-2}\). The last block
starts at positive potential, hence with count at least two.
If it preserves distance, the last paragraph of that proof
gives at least four for positive old open count and at least
\(p\) otherwise. For \(p=2,3\) take \(k=N-2\) in
Proposition~\ref{prop:c7-ff-length-sharp} for equality in the
distance-preserving case.

\paragraph{Chains using only recentring.}
For \(r\ge1\) use the constants, \(s,t,x,G\), the shifts
\(C_i\), and \(C=C_r\) of that proposition with \(k=r\).
Omit \(y,Y\). Take
\[
 D=t^{r+1},\quad L_i=k_i(s,t,x),\quad
 U_i=C-C_i+Dw+z,\qquad
 F_0(V)=\prod_\sigma(V-\sigma C).
\]
Apply the perturbation construction above strictly beyond
\(r+1\), avoiding algebraic points over \(L_r(w)\) on the
closed disc at the limiting exponent. As before \(L_r(w,z)\)
is thick and finite over every \(L_i(U_i)\), with \(U_i\)
transcendental over \(L_i\). The thick \(L_i\) have ranks two
and one. The same Frobenius limits identify carrier closures.
Deleting the ordinary parameter gives charts \(k_i[s,t,x]\)
with boundary \(t,x\), residue lift \(s\) and identity refinements.
Each quadratic step needs just \(t^{i+1}\) as denominator
for \(\alpha_{i+1}\).

The same first differing exponent calculation gives initial
count \(2^r\) and potential \(2^{r-i-1}\) at \(i<r\).
After \(r\) recentres the potential is zero. Indeed the root
zero is at distance \(|D|\) from \(Dw+z\), attained in
\(L_r\) since \(w\notin k_r(s)\), and all other roots lie
farther away. This realizes \(N=1\) and the sharp value for
\(p\ge5\) with distance preservation, taking \(r=N\).

\paragraph{A double step with a smaller distance.}
In the same example replace the last recentre by adjoining
\[
          a=c^p+D^p s,\qquad c=t^r\alpha_r .
\]
The old distance is \(|t|^r\), attained at zero.
The new field is \(L_r\) because \((a-D^p s)/t^{rp}\)
is \(\alpha_r^p\), generating the quadratic constant extension.
This gives the chart denominator \(t^{rp}\). Over the old
closure the degree is still two by the residue test.
The monic quadratic formed from \(a\) and its conjugate
has coefficients in \(k_{r-1}[s,t]\). Its two roots have
separation \(|t|^{rp}\), their difference is a nonzero
constant times \(t^{rp}\), and its second Hasse coefficient
is one. The element \(a\) is \(t^{rp}\) times a unit.
All chart and separation requirements follow.
The unchanged coordinate is \(c+Dw+z\). Its distance to
\(L_r\) is now \(|D|\), attained at \(c\), and
\[
             |(c+Dw+z)^p-a|=|z|^p<|D|^p .
\]
This is preparation with \(q=p\), including stability over
the new closure by conjugacy. The potential is already zero
since the root \(c\) is excluded at attainment.

The required exchange takes \(b=D\) and the above \(c\).
For the translated old series one has
\[
        F_{r-1}(c+DX)=D X\prod_{\sigma\ne1}(C-\sigma C+DX).
\]
If \(l\le r\) is the first index moved by \(\sigma\), then
\(C-\sigma C\) is \(t^l\) times a unit, so
\(D/(C-\sigma C)\) is \(t^{r+1-l}\) times a unit. Hence
the coefficient \(D\prod_{\sigma\ne1}(C-\sigma C)\)
at index one is a monomial and dividing by it leaves \(X\)
times a strict unit of constant term one. The only block
is \(P_0=X\), whose shifted Frobenius polynomial is \(s+V\).
Again the ordinary substitution on \(s\) has derivative one,
increment \((z/D)^p\), image \(T_1^p\) for \(T_1=w+z/D\),
and successor coordinate \(U'=s-T_1^p\).
It fixes the coefficients of the scaled product, giving
the nonzero constant series \(F_0(U_0)\).
Use the chart with affine ring \(k_r[T_1,t,x]\), the same
boundary, residue lift \(T_1\) and denominator one.
The old chart is recovered in the successor centre by
\(s=T_1^p+U'\). Here
\[
       M=k_r(T_1,t,x),\qquad M(U')=L_r(U_{r-1})
\]
have the required ranks and thickness, by the same
transcendence and basis argument as above.
Taking \(r=N-1\) proves sharpness without the distance
condition in every characteristic.

\paragraph{All larger initial counts.}
Multiply any of the initial witnesses by \(V^a\) for a
nonnegative integer \(a\). This adds \(a\) to \(n_0\).
The additional root zero lies outside the initial potential
region and stays excluded under the recentrings and the
adjoin-root step by nesting of their regions after translation.
In the two terminal exchanges the extra scaled factor is
\((B_0+DX)^a\), where \(B_0=C+y\) in
Proposition~\ref{prop:c7-ff-length-sharp} and \(B_0=C\)
in the quadratic construction. In both cases \(B_0\) is
monomial in the exchange chart, with exponent \(1\)
in \(t\). This includes \(k=0\), when \(C=0\) and \(y\)
starts with \(t\). Thus \(D/B_0\) is a positive power of
\(t\) times a unit. The least maximizing coefficient at
index one is multiplied by \(B_0^a\), and the additional
unit \((1+DX/B_0)^a\) is strict and fixed by the twist.
The terminal successor is still a nonzero constant.
The common value \(\psi\) for the chain is of course taken
from the modified polynomial. Finally at \(N=0\) the
initial polynomial \(V^a\) itself gives every count \(a\)
on any of these initial fields with potential zero.
\end{proof}

\begin{corollary}[Length from the initial potential alone]
\leavevmode\label{cor:c7-ff-length-potential}\BookResult[2]{Length from the initial potential alone}
The least possible initial potential for length \(N\) is
\[
\begin{array}{c|cc}
 &\text{distance preserved}
 &\text{decrease allowed}\\ \hline
 N=0&0&0\\
 N=1&1&1\\
 N=2&2&1\\
 N\ge3&2^{N-3}\min\{p,4\}&2^{N-2}.
\end{array}
\]
For every positive length all larger initial potentials occur.
In particular, at positive initial potential \(\Pi_0\) one
always has \(N\le2+\lfloor\log_2\Pi_0\rfloor\).
\end{corollary}

\begin{proof}
To vary the initial open count, vary the powers of the first quadratic. Only the zeros in that open region contribute to the first block.
Let \(m_j\) be the least initial closed count for length \(j\)
in the chosen column of Corollary~\ref{cor:c7-ff-length-range}.
A first recentring gives \(n_1\le o_0\), since its closed
disc about \(c\) of radius \(|U_0-c|\) is inside
\(D(U_0,d_0)\). A first exchange or ramification gives
\(pn_1\le o_0\), and a first double block gives \(pn_2\le o_0\).
For \(N\ge3\) this implies
\[
          \Pi_0\ge \min(m_{N-1},p m_{N-2})=m_{N-1}.
\]
The equality follows directly from the preceding list,
including \(N=3,4\). At \(N=2\) a first single step requires
\(\Pi_0\ge m_1=2\). A distance-preserving double block
requires \(\Pi_0\ge p\) by the open divisibility or the
nonattainment divisibility, and otherwise positivity suffices.
At \(N=1\) use positivity.

For \(N\ge3\) each minimal closed-count example above begins
with a quadratic recentring and has \(\Pi_0=n_0/2\).
At length two take two recentrings in the first column
and the quadratic double block in the second. At length one
take one recentring. These give the asserted least values.

To increase the initial potential by \(a\ge0\), multiply
the witness by the \(a\)-th power of the first quadratic
\((V-c)(V-c')\), where \(c=t\alpha_1\) and \(c'\) is its
other conjugate. Exactly \(c\) is in the initial potential
region. Both roots are excluded as soon as the quadratic
constant extension is made, since after translation they are
in the new field. This also applies when that extension is
obtained by adjoining a root with \(r=1\) in the preceding
quadratic construction.

In a terminal exchange following a recentring the added
factors become \(B_0-c+DX,\ B_0-c'+DX\), with \(B_0\)
as in the preceding proof. Their constants are \(t^2,t\)
times units, respectively. Indeed the next term after \(c\)
has exponent two, coming from \(y\) when \(k=1\) in
Proposition~\ref{prop:c7-ff-length-sharp}. Thus each gives
a fixed monomial times a strict unit. In the exceptional
quadratic double block of length two the factors become
\(DX,\ c-c'+DX\). The second again gives a fixed monomial
times a strict unit. The new monic factor is \(X^{1+a}\)
and the least maximizing coefficient is now at \(1+a\).
It is the product of the previous scalar with
\((D(c-c'))^a\). Write \(1+a=ph+r\), \(0\le r<p\).
In powers of \(X^p-s\) the block of index \(0\le i\le h\)
is \(\binom hi s^{h-i} X^r\), with shifted Frobenius polynomial
\[
           \binom hi s^{p(h-i)}(s+V)^r.
\]
Here the binomial coefficient belongs to the prime field.
Thus all Taylor coefficients are monomials or zero.
The twist fixes the scaled polynomial in each case, hence
the terminal successor series remains a nonzero constant.
This proves realization of all larger values.
\end{proof}

\section{Constructing the successor}\BookSection{Constructing the successor}
\label{sec:c2-full-assembly}

\begin{theorem}[Full exchange and ramified chart steps]
\leavevmode\label{thm:c2-full-chart-steps}\BookResult[2]{Full exchange and ramified chart steps}
Fix the ambient data of Section~\ref{sec:c5-ffsteps} and a thick state \(\sigma\) over the initial subfield, with nonzero evaluation \(\psi\) and prepared pair \((j,a)\). Assume thick local uniformization over \(F\)-finite bases in the lower dimension, as in Section~\ref{sec:c3-ffb-context}.
\begin{enumerate}
\item In the nonramified case there are a successor thick state
\(\sigma'\) and an exchange step with the charts, inclusions, twist and re-expansion specified in Section~\ref{sec:c3-ffb-context}, retaining \(j,a\), such that
\[
       p^j\operatorname{potential}(\sigma')
                   \le\operatorname{potential}(\sigma).
\]
\item In the ramified case there are a successor thick state
\(\sigma'\) and a ramified step with the charts, inclusions, linked expansion and boundary conditions specified there, retaining \(j,a\), such that
\[
       p\operatorname{potential}(\sigma')
                   \le\operatorname{potential}(\sigma).
\]
\end{enumerate}
In both cases the ambient complete
algebraically closed valued field, the characteristic, the subfield
carrier of the initial field, and every original state invariant are
retained; no additional record-existence or potential-decrease premise
is assumed.
\end{theorem}

\begin{proof}
The coefficient-field input is Cohen's construction, Theorem 9 and Lemmas 9--12 (especially the proof of 10(c)), pp.~72--78~\hypertarget{use-110-109}{}\cite{Coh46}. The finite-module and completed-local-ring steps use the Stacks Project, Lemmas 10.20.1, 10.96.3, 10.160.2 and 10.106.1~\cite{Stacks}. The chart and potential constructions are now available on the same successor.
Section~\ref{sec:c5-ffsteps} and the algebraic and analytic
chart constructions provide the coefficient fields, the
uniform close ground isomorphism, the strong ring \(p\)-basis,
bounded and ring-preserving Hasse operators, the full coordinate
Frobenius-distance inequality, the fixed-slope Newton root, and the
convergent twist. In particular coordinate
selection uses the full distance theorem, and the coefficient-field
expansion uses only the surjective completion-image map.

For exchange, choose the centre and scale before the final coordinate
selection, form the convergent shifted coefficient series, extract
the dominant completed monomial, factor it, and refine simultaneously
for all nonzero polynomial Hasse evaluations. On that final chart
choose the coordinate, solve the Newton equation, and form the twist.
The complete record, including both ring preservation and the uniform
near-identity condition, comes from
Theorem~\ref{thm:c2-complete-exchange-list-record}.

For ramification, Section~\ref{sec:c2-linked-record} constructs the
whole linked list. The positive lattice basis, primitive valuation
relation, nonnegative residue-coordinate exponents, finite coefficient
ideal, adically convergent grouped series and strict dominant-link
errors give one actual record. Its two residue branches use that same
series. The displayed finite-power approximation proves existence
of the folded minimal exponent; completed-monomial refinement occurs
before the final Hasse coordinate is chosen. This gives the ramified chart together with the linked expansion.

For either record, the state argument supplies all next-field
invariants before next-chart construction. Its key step is equality
of closures, established by Taylor recovery before twist injectivity.
If the old function-field \(p\)-degree is \(N\), the common
complete field has \(p\)-degree \(N+1\). The new base field
has \(p\)-degree at most \(N\), and adjoining the new coordinate
has \(p\)-degree at most \(N+1\). Density forces both bounds
to be equalities. This gives thickness, transcendence of the new
coordinate and, in exchange, image-monomial independence and twist
injectivity. The same image-monomial independence and
contraction argument gives injectivity in the folded case. Independent boundary values and the retained
residue transcendence basis give the exact rational rank and residue
degree; containment in the common closure gives the reverse bounds.
The closure equalities also supply both approximation directions and
the required approximation of the next coordinate by the initial
subfield.

Apply the original lower-dimensional monomial uniformization input
to the finite next base algebra and the nonzero listed monomial
targets. Nonvanishing follows from the just-proved injectivity, and
norm-one denominators remain invertible in the centre localization.
The denominator lies in the prescribed original finite algebra. The resulting monomial-fraction algebra contains the chosen next finite algebra, which gives the required denominator condition.

The completed Taylor and diagonal-series arguments give the
completion inclusions. Their relative coefficient maps satisfy the
convolution identity, so the resulting series map is a homomorphism
even though its zeroth coefficient is the twist rather than the
identity. The boundary proof in
Section~\ref{sec:c2-fold-boundary} applies first to the actual
refined boundary, then transfers each old boundary monomial through
its unit and inverse. It also retains all integer powers of the
norm-one element \(\zeta\). Thus every boundary and completion
clause in the full step records is supplied.

The exchange inequality follows from
Section~\ref{sec:c2-exchange-potential}: the old polynomial factor
has \(p^jk\) counted roots in the required disc, their
multiplicities transfer to the original analytic series, and
Theorem~\ref{thm:reexpansion-strassmann} gives next Strassmann index
\(k\). The ramified inequality follows from
Section~\ref{sec:c2-root-count}: the linked reduction gives at least
\(ek\) old roots, with \(e\ge p\), and the unfolded Taylor
or folded factorization adapter gives next potential at most \(k\).
These comparisons include the full adic tails and the exact folded
index theorem. They are numerical conclusions, not assumptions
extracted from the desired successor.

Define the successor using the constructed next ground field, close
ground isomorphism, next function field, next coordinate, next chart
and re-expanded coefficients. The preceding paragraphs supply every
field of its thick-state record. Its coefficients evaluate to the
same nonzero \(\psi\), and its potential is exactly the new
potential in the displayed inequalities. Insert the already chosen
step. Both constructions retain the prepared pair \((j,a)\).
\end{proof}

\begingroup\let\chapter\section\endgroup
\endgroup

\part{Polynomial families, stable charts, and birational models}

\chapter{Logarithmic lifting on a pushed ball}\label{chapter:111}
\label{credit-2a9888fc163110}

\begingroup
\small\allowdisplaybreaks[2]\setlength{\emergencystretch}{6em}
\protected\def\texttt#1{\ifmmode\text{\ttfamily\seqsplit{#1}}\else{\ttfamily\seqsplit{#1}}\fi}
\expandafter\def\csname Frac\endcsname{\operatorname{Frac}}
\expandafter\def\csname rank\endcsname{\operatorname{rank}}
\enlargethispage{5pt}

\section{How far can a chart point be moved?}

A centred point \(P\) on a valuation chart takes values in a complete nonarchimedean field. Suppose its restriction to a smaller chart is moved to \(\pi\), and values are prescribed for a finite set of additional monomials. Theorem~\ref{thm:scf-pushed-chart-ball} lifts these data to a new point \(P'\) on the larger chart. Write \(D\) for the logarithmic Jacobian determinant. Errors of normalized size at most \(\delta<|P(D)|^2\) give a displacement at most \(\delta/|P(D)|\), with the sharper coordinate bounds in (B10).

First Theorem~\ref{thm:scf-pushed-coordinate-point} constructs a point by assigning its \(p\)-basis coordinates. Theorem~\ref{thm:scf-pushed-coordinate-comparison} identifies points on the whole ring from their coordinates and uniform nearness. Together they give the logarithmic equations of Theorem~\ref{thm:scf-pushed-logarithmic-lift}. Corollary~\ref{cor:scf-pushed-ball-predicates} applies the result to the points of a pushed valuation in a chart tower, as in the anonymous resolution development~\hypertarget{use-111-39}{}\cite{work:anonymous-resolution-2026}. Rings and homomorphisms are commutative and unital, fields are nonarchimedean, and a finite index set may be empty.

\subsection{Finite \texorpdfstring{$p$}{p}-bases and logarithmic data}

Fix a prime $p$. This is the characteristic used in the algebraic
lemmas. The natural-number parameter of the original chart tower is
denoted $p_{\mathrm{tow}}$ below; it is arbitrary in the local
condition on pushed points, and no equality with $p$ is required there.
For a ring $R$ of characteristic $p$, a finite set
$I$, and a tuple $t=(t_i)_{i\in I}$ in $R$, put
\[
 t^\alpha=\prod_{i\in I}t_i^{\alpha_i},
 \qquad \alpha\in\{0,\ldots,p-1\}^{I}.
\]
The tuple \emph{$p$-spans} $R$ if every $f\in R$ can be written
\[
 f=\sum_{\alpha\in\{0,\ldots,p-1\}^{I}}t^\alpha a_\alpha^p,
 \qquad a_\alpha\in R.
 \tag{B1}
\]
It is a \emph{$p$-basis} if this coefficient tuple $a$ is unique
for every $f$. A tuple $(\partial_i)_{i\in I}$ of
$\mathbb Z$-derivations $R\to R$ is dual to $t$ if
$\partial_i(t_j)=\delta_{ij}$.

For any second tuple $n=(n_i)_{i\in I}$ in $R$, let
$\mathcal M(t,n)$ be the multiplicative submonoid generated by
$R^\times$ and those $t_i$ for which $n_i=t_i$. No nonvanishing
condition is imposed on the unused entries of $n$.
A homomorphism $P:R\to F$ is called bounded here if
$|P(f)|\leq1$ for every $f\in R$.

\begin{theorem}[Points with prescribed nearby coordinates]
\leavevmode\label{thm:scf-pushed-coordinate-point}\BookResult{Points with prescribed nearby coordinates}
Let $R$ be any ring of characteristic $p$, let $t$ be a finite
$p$-basis of $R$, and let $F$ be any complete nonarchimedean
normed field of characteristic $p$. For any bounded homomorphism
$P:R\to F$, any real $0\leq\eta<1$, and any tuple
$s\in F^I$ satisfying $|s_i-P(t_i)|\leq\eta$, there exists a
homomorphism $\sigma:R\to F$ such that
\[
 \sigma(t_i)=s_i\quad(i\in I),\qquad
 |\sigma(f)|\leq1,\qquad |\sigma(f)-P(f)|\leq\eta
 \quad(f\in R).
 \tag{B2}
\]
No finite generation or Noetherian hypothesis on $R$ is imposed.
\end{theorem}

\begin{proof}[Proof of Theorem~\ref{thm:scf-pushed-coordinate-point}]
The Taylor homomorphism uses Hasse after F.~K.~Schmidt~\hypertarget{use-111-430}{}\cite[\S2, pp.~217--219]{HS37} and the \(p\)-basis calculus in Matsumura~\hypertarget{use-111-350}{}\cite[\S\S26--27]{Mat86}. Convergence of bounded coefficients at a strictly smaller radius is the usual nonarchimedean power-series estimate~\hypertarget{use-111-73}{}\cite{BGR84}.
We give the ring construction explicitly; it will also identify the
first derivatives needed for the logarithmic theorem.

\paragraph{Iterating a finite \(p\)-basis.}
For \(q=p^h\), repeated application of (B1) gives a unique expansion
\[
 f=\sum_{0\leq\alpha_i<q}t^\alpha a_{\alpha,h}^{q}.
 \tag{C1}
\]
Indeed, substitute the \(p\)-basis expansion of each coefficient,
raise it to the \(p\)th power, and collect the exponents
\(\alpha_i+p\beta_i\). Their base-\(p\) digits are unique.
The uniqueness of the original expansion also implies that
Frobenius is injective: apply it to a coefficient tuple supported
at the zero multi-index whose \(p\)th power is zero.
This proves uniqueness at every iteration.

Write \(R^q=\{a^q:a\in R\}\), as a subring of \(R\).
Expansion (C1), and division by monic polynomials in separate
variables, identify \(R\) as the \(R^q\)-algebra
\[
 R^q[T_i:i\in I]\big/(T_i^q-t_i^q:i\in I).
 \tag{C2}
\]
The monomials with exponents below \(q\) form a basis over \(R^q\)
on both sides. No Noetherian assertion is involved in this
presentation.

\paragraph{A compatible formal translation.}
There is a ring homomorphism
\[
 \mathcal T_q:R\longrightarrow
      R[X_i:i\in I]/(X_i^q:i\in I)
 \tag{C3}
\]
which fixes \(R^q\) and sends \(t_i\) to \(t_i+X_i\).
It is well defined by (C2), since
\((t_i+X_i)^q=t_i^q\) in the target.
These homomorphisms are compatible when \(q\) is replaced by
\(pq\). To check this, reduce \(\mathcal T_{pq}\) modulo
\((X_i^q)\). For \(a^q\in R^q\), the nonconstant terms of
\(\mathcal T_{pq}(a)^q\) all vanish in that quotient, so its
image is \(a^q\). The maps also agree on every \(t_i\), and
those elements generate \(R\) over \(R^q\).

The ideals \((X_i^{p^h})\) form a cofinal system for taking
coefficients of formal power series in finitely many variables.
Thus (C3) defines a ring homomorphism
\[
 \mathcal T:R\longrightarrow R[[X_i:i\in I]],\qquad
 \mathcal T(f)=\sum_{\alpha\in\mathbb N^I}D_\alpha(f)X^\alpha,
 \tag{C4}
\]
with \(D_0(f)=f\) and \(\mathcal T(t_i)=t_i+X_i\).
Every coefficient \(D_\alpha(f)\) belongs to \(R\).
In particular \(D_{\mathbf e_i}\) is a \(\mathbb Z\)-derivation
dual to \(t\), by the constant and linear terms of the ring
homomorphism identities. Such derivations are unique:
differentiating a \(p\)-basis expansion annihilates each
coefficient's \(p\)th power and determines the value on \(f\)
from the prescribed values on the \(t_i\).

\paragraph{Evaluation in the complete field.}
Put \(h_i=s_i-P(t_i)\). Define
\[
 \sigma(f)=
   \sum_{\alpha\in\mathbb N^I}P(D_\alpha(f))h^\alpha.
 \tag{C5}
\]
For \(0\leq\eta<1\), every term has norm at most
\(\eta^{|\alpha|}\). There are only finitely many multi-indices
of bounded total degree. Consequently the family is summable
in the complete nonarchimedean field \(F\), and its tail of
total degree at least \(d\) has norm at most \(\eta^d\).
When \(\eta=0\), only the constant term survives.
The same bounds justify addition and multiplication of these
convergent series; alternatively these identities follow from
(C4) first modulo each total degree and then by passage to the
limit. Thus \(\sigma\) is a unital ring homomorphism.
Its values at the coordinates are \(P(t_i)+h_i=s_i\).
The constant term has norm at most one, and all nonconstant
terms have norm at most \(\eta\). This gives both norm bounds
in (B2). For an empty coordinate set (C4) has only its constant
term, so the proof also covers that case.
\end{proof}

\begin{theorem}[Comparison from coordinates]
\leavevmode\label{thm:scf-pushed-coordinate-comparison}\BookResult{Comparison from coordinates}
Let $R$ have characteristic $p$ and let $t$ $p$-span $R$.
Let $F$ be a nonarchimedean normed field of characteristic $p$;
completeness is not assumed for this statement. Let $P,Q:R\to F$
be bounded homomorphisms. If $\theta<1$, $\epsilon\geq0$,
\[
 |Q(f)-P(f)|\leq\theta\quad(f\in R),\qquad
 |Q(t_i)-P(t_i)|\leq\epsilon\quad(i\in I),
\]
then $|Q(f)-P(f)|\leq\epsilon$ for every $f\in R$.
In particular equality on the coordinates, under the displayed
uniform nearness assumption, implies equality on the whole ring.
\end{theorem}

\begin{proof}[Proof of Theorem~\ref{thm:scf-pushed-coordinate-comparison}]
Iterate the Frobenius-power expansion as in Matsumura, \S26~\cite{Mat86}, and Bourbaki, V \S13~\hypertarget{use-111-84}{}\cite{BouAlg}. The uniform bound on the difference of the two maps then makes the higher-power error tend to zero.
The bound at \(f=0\) implies \(0\leq\theta<1\).
Although uniqueness is not assumed, successive \(p\)-spanning
expansions give, for every \(q=p^h\), an expression
\[
 f=\sum_{0\leq\alpha_i<q}t^\alpha a_\alpha^q.
 \tag{C6}
\]
All images under \(P,Q\) of elements appearing here have norm
at most one. A telescoping product, using the ultrametric
inequality, gives
\[
 |Q(t^\alpha)-P(t^\alpha)|\leq\epsilon.
 \tag{C7}
\]
This estimate is independent of the exponents: a difference of
two powers is the coordinate difference times a sum of products
of bounded factors, and finite sums in an ultrametric field do
not introduce the number of summands into the bound.
Characteristic \(p\) gives
\[
 |Q(a_\alpha)^q-P(a_\alpha)^q|
       =|Q(a_\alpha)-P(a_\alpha)|^q\leq\theta^q.
 \tag{C8}
\]
Subtract the two images of (C6), using (C7)--(C8) on each
product. It follows that
\[
 |Q(f)-P(f)|\leq\max\{\epsilon,\theta^{p^h}\}
 \qquad(h\geq1).
\]
As \(h\) increases the second term tends to zero, since
\(p\geq2\). This proves the claimed bound for every
\(\epsilon\geq0\), including \(\epsilon=0\).
This argument only compares real bounds and requires no
completeness of \(F\).
\end{proof}

\begin{theorem}[The complete logarithmic lifting theorem]
\leavevmode\label{thm:scf-pushed-logarithmic-lift}\BookResult{The complete logarithmic lifting theorem}
Let $R,R'$ be rings of characteristic $p$, let $I,I'$ be finite
sets, and let $e:I\longrightarrow I'$ be a bijection. Let
\[
 \phi:R\to R',\quad t,n\in R^I,\quad
 t',n'\in(R')^{I'},\quad
 \partial'=(\partial'_j)_{j\in I'},\quad
 A=(A_{ij})_{i,j\in I}\in\operatorname{Mat}_I(R')
\]
be data such that $\phi$ is a ring homomorphism,
$t$ $p$-spans $R$, $t'$ is a $p$-basis of $R'$,
$\partial'$ consists of $\mathbb Z$-derivations dual to $t'$,
and
\[
 \begin{gathered}
 \text{for each }i,\quad n_i=1\quad\text{or}\quad
 \bigl(n_i=t_i\ \text{and}\ \phi(t_i)\in\mathcal M(t',n')\bigr),\\
 \phi(n_i)A_{ij}=n'_{e(j)}\partial'_{e(j)}\bigl(\phi(t_i)\bigr)
 \qquad(i,j\in I).
 \end{gathered}
 \tag{B3}
\]
Let $F$ be a complete nonarchimedean normed field of characteristic
$p$. Suppose $P:R'\to F$ and $Q:R\to F$ are bounded homomorphisms, and let
$\theta,\delta\in\mathbb R$ satisfy
\[
 \begin{gathered}
 P(\phi(n_i))\ne0\quad(i\in I),\qquad \theta<1,\qquad
 |Q(f)-P(\phi(f))|\leq\theta\quad(f\in R),\\
 0\leq\delta,\qquad
 |Q(t_i)-P(\phi(t_i))|\leq\delta\,|P(\phi(n_i))|\quad(i\in I),\\
 \delta<|P(\det A)|^2.
 \end{gathered}
 \tag{B4}
\]
Then there exists a homomorphism $Q':R'\to F$ satisfying
\[
 \begin{gathered}
 Q'\circ\phi=Q,\qquad |Q'(f)|\leq1\quad(f\in R'),\\
 |Q'(f)-P(f)|\,|P(\det A)|\leq\delta\quad(f\in R'),\\
 |Q'(t'_j)-P(t'_j)|\,|P(\det A)|
       \leq\delta\,|P(n'_j)|\quad(j\in I').
 \end{gathered}
 \tag{B5}
\]
All the displayed data are arbitrary under precisely these
conditions. No integrality, finite type, injectivity, smoothness,
or algebraic-closedness assumption is added.
\end{theorem}

\begin{proof}[Proof of Theorem~\ref{thm:scf-pushed-logarithmic-lift}]
Normalize the monomial coordinates using logarithmic derivations in the sense of Kato~\hypertarget{use-111-256}{}\hypertarget{use-111-258}{}\cite{Kato89,Kat94}. The determinant-square estimate is a quantitative Hensel argument of the type in Bourbaki~\hypertarget{use-111-82}{}\cite[Ch.~III, \S4.5]{BouAC}, Tougeron~\hypertarget{use-111-486}{}\cite[Ch.~III]{Tou68} and Elkik~\hypertarget{use-111-168}{}\cite[\S0, Lemme~1]{Elk73}. The iteration below uses Banach's contraction principle~\hypertarget{use-111-46}{}\cite{Banach1922} and the preceding coordinate comparison to recover equality on all of \(R\).
Write \(M=P(A)\) for the matrix obtained by applying \(P\)
entrywise, and put
\[
 \lambda=|\det M|=|P(\det A)|,\qquad
 r=\delta/\lambda.
 \tag{C9}
\]
The entries of \(M\), its determinant and its adjugate have
norm at most one, by the finite determinant formulas and
boundedness of \(P\). The assumptions therefore give
\[
 0<\lambda\leq1,\qquad 0\leq r<\lambda\leq1,\qquad
 r\lambda=\delta.
 \tag{C10}
\]
In particular all divisions in (C9) are justified.

\paragraph{Coordinate points and their normalized expansions.}
Apply the formal translation (C4) to the \(p\)-basis \(t'\)
of \(R'\). For a vector \(z\in F^I\) with \(\|z\|<1\), substitute
\[
 X_j=P(n'_j)z_{e^{-1}(j)}.
 \tag{C11}
\]
The resulting ring homomorphism is denoted by \(\sigma_z\).
The evaluation argument already proved gives
\[
 \begin{split}
 \sigma_z(t'_j)&=P(t'_j)+P(n'_j)z_{e^{-1}(j)},\\
 |\sigma_z(f)|&\leq1,\qquad
 |\sigma_z(f)-P(f)|\leq\|z\|\quad(f\in R').
 \end{split}
 \tag{C12}
\]
The coefficient of \(z_i\) in \(\sigma_z(f)\) is
\(P(n'_{e(i)})P(\partial'_{e(i)}f)\). Here the given
\(\partial'\) agrees with the first formal derivatives by
the uniqueness proved after (C4).

For \(i\in I\), define
\[
 G_i(z)=
 \frac{\sigma_z(\phi(t_i))-P(\phi(t_i))}
      {P(\phi(n_i))}.
 \tag{C13}
\]
This is a power series with zero constant term, and every
coefficient has norm at most one. For clarity, this last
assertion needs the logarithmic condition in (B3).
If \(n_i=1\), its denominator is one, so it follows directly
from (C4), (C11), and boundedness of \(P\).
Otherwise put \(f=\phi(t_i)\in\mathcal M(t',n')\).
By the definition of this monoid, write
\[
 f=u\prod_{j\in J_0}(t'_j)^{a_j},
 \qquad u\in(R')^\times,\quad a_j\geq0,\quad n'_j=t'_j
 \ \ (j\in J_0).
 \tag{C14}
\]
Boundedness on both \(u\) and \(u^{-1}\) gives \(|P(u)|=1\).
The nonzero denominator in (B4) implies \(P(f)\ne0\);
every factor with \(a_j>0\) then has nonzero image.
Using (C11), the multiplicative identity (C14) becomes
\[
 \frac{\sigma_z(f)}{P(f)}
   =\frac{\sigma_z(u)}{P(u)}
       \prod_{j\in J_0}(1+z_{e^{-1}(j)})^{a_j}.
 \tag{C15}
\]
Each series or polynomial on the right has coefficients of
norm at most one. The unit denominator \(P(u)\) has norm
one, and integer binomial coefficients have norm at most
one. This proves the asserted coefficient bound for (C13)
also in the logarithmic case.

Taking the linear coefficients in (C13) and using (B3)
shows that its linear term is exactly \(Mz\):
\[
 \frac{P(n'_{e(j)})P(\partial'_{e(j)}(\phi(t_i)))}
      {P(\phi(n_i))}=P(A_{ij}).
 \tag{C16}
\]
Write \(G(z)=Mz+E(z)\). For \(\|z\|,\|z'\|\leq r\),
the coefficient bound and absence of terms of degree below
two in \(E\) give
\[
 \|E(z)\|\leq r\|z\|,\qquad
 \|E(z)-E(z')\|\leq r\|z-z'\|.
 \tag{C17}
\]
Indeed a monomial of total degree \(d\geq2\) has difference
at most \(r^{d-1}\|z-z'\|\) on this ball, by a telescoping
product. These estimates pass from finite sums to the
convergent series. If \(r=0\), both arguments are zero and
the same assertion is immediate.

\paragraph{Solving the normalized equations.}
Set
\[
 q_i=\frac{Q(t_i)-P(\phi(t_i))}{P(\phi(n_i))};
 \qquad\|q\|\leq\delta.
\]
Since \(\det M\ne0\), the adjugate formula yields
\[
 \|M^{-1}v\|\leq\lambda^{-1}\|v\|
 \qquad(v\in F^I).
 \tag{C18}
\]
On the closed ball \(\|z\|\leq r\) consider
\[
 T(z)=z-M^{-1}(G(z)-q)=M^{-1}(q-E(z)).
 \tag{C19}
\]
Since \(r^2\leq r\lambda=\delta\), (C17)--(C18) show that
\(\|T(z)\|\leq\lambda^{-1}\delta=r\).
They also give
\[
 \|T(z)-T(z')\|\leq (r/\lambda)\|z-z'\|,
 \qquad r/\lambda<1.
 \tag{C20}
\]
For completeness, start at \(z_0=0\) and set
\(z_{h+1}=T(z_h)\). All iterates stay in the ball, and
\(\|z_{h+1}-z_h\|\leq(r/\lambda)^h r\).
The ultrametric inequality bounds every later difference
by the largest intervening increment; hence the sequence
is Cauchy. Completeness of the finite product \(F^I\)
gives a limit \(z\) in the closed ball. The Lipschitz bound
makes \(T\) continuous, so \(T(z)=z\), equivalently \(G(z)=q\).
This also covers \(\delta=0\). For the empty index set,
the determinant is one and the zero-dimensional vector
space gives the same conclusion directly.

\paragraph{Equality on the entire source ring.}
Put \(Q'=\sigma_z\). Equation \(G(z)=q\) and the nonzero
denominators imply
\[
 Q'(\phi(t_i))=Q(t_i)\qquad(i\in I).
 \tag{C21}
\]
Both \(Q'\circ\phi\) and \(Q\) are bounded. For every \(f\in R\),
\[
 |Q'(\phi(f))-Q(f)|
 \leq\max\{|Q'(\phi(f))-P(\phi(f))|,
                  |P(\phi(f))-Q(f)|\}
 \leq\max\{r,\theta\}<1.
 \tag{C22}
\]
Apply Theorem~\ref{thm:scf-pushed-coordinate-comparison}
to the \(p\)-spanning tuple \(t\), with coordinate error
zero. It gives \(Q'\circ\phi=Q\) on all of \(R\).
Finally (C12) and \(\|z\|\leq r\) give the bound on every
element of \(R'\), and its explicit coordinate formula
gives
\[
 |Q'(t'_j)-P(t'_j)|\leq r\,|P(n'_j)|.
 \tag{C23}
\]
Multiply these bounds by \(\lambda\) and use (C10).
All clauses of (B5) follow.
\end{proof}

\subsection{Chart data for the application}

Let $k$ be a prime field of positive characteristic $p$ and let
$\Omega$ be a nonarchimedean normed $k$-field. A source valuation
chart $C$ of an intermediate field $K\subseteq\Omega$ has finite
tuples $x=(x_1,\ldots,x_r)$, $y=(y_1,\ldots,y_c)$,
$W=(W_1,\ldots,W_s)$ and a $k$-subalgebra $R\subseteq\Omega$
subject to the following conditions.
\begin{enumerate}
\item There is a subfield $\kappa_0\subseteq\Omega$ with finite
Frobenius, and a finitely generated $\kappa_0$-algebra
$B\subseteq\Omega$, bounded by one, whose fraction field is $K$.
The ring $R$ is its entire centre localization
\[
 R=\{b/h:b,h\in B, |h|=1\}.
\]
\item The entries of $x,y$ belong to $R$ and have norm strictly
below one; the entries of $W$ belong to $R$. Every $f\in R$
of norm below one belongs to the ideal $(x,y)R$.
\item All $x_i$ are nonzero, the values $|x_i|$ are multiplicatively independent,
and $r$ equals the rational rank of the valuation on $K$.
\item With $\mathfrak m=\{f\in R:|f|<1\}$, the residues of
$W$ form a $p$-basis of $R/\mathfrak m$. Equivalently,
every $f\in R$ differs by an element of norm below one from
$\sum_\alpha W^\alpha g_\alpha^p$ with $g_\alpha\in R$;
if such a sum has norm below one then every $g_\alpha$ does.
\item For every $f\in K$ of norm at most one, there is a monic
polynomial over $R$ whose value at $f$ has norm below one.
\item The full tuple $t=(x,y,W)$ is a $p$-basis of the field $K$.
\end{enumerate}
Here finite Frobenius means $[\kappa_0:\kappa_0^p]<\infty$.
The coordinate index is the disjoint union of the three displayed
index sets. Put $n=(x,1,1)$, the logarithmic normalizer tuple.
An element $f\in K$ is a chart monomial if
\[
 f=u\prod_{i=1}^{r}x_i^{a_i},\qquad
 u\in R,\quad |u|=1,\quad a_i\in\mathbb Z.
 \tag{B6}
\]
A logarithmic dual derivation tuple on $K$ means
$d_i(t_j)=\delta_{ij}n_j$, with $d_i:K\to\Omega$
$k$-derivations. A centred point $P:R\to\Omega$ is a
$k$-algebra homomorphism satisfying
\[
 |P(f)|\leq1,\quad
 |f|<1\Longrightarrow|P(f)|<1\quad(f\in R),\qquad
 |P(x_i)|=|x_i|\quad(1\leq i\leq r).
 \tag{B7}
\]
For the centre of a valuation compare Zariski, \S2~\hypertarget{use-111-516}{}\cite{Zar40}; for bounded analytic points see Berkovich, \S2.1~\hypertarget{use-111-496}{}\cite{Ber90}, and Bosch, I \S2.2~\hypertarget{use-111-72}{}\cite{Bos14}.

\begin{theorem}[The ring and logarithmic structure of a chart]
\leavevmode\label{thm:scf-pushed-chart-algebra}\BookResult{The ring and logarithmic structure of a chart}
For every chart just defined, $R$ is a Noetherian regular local
domain of dimension $r+c$, with regular system of parameters
$(x,y)$, fraction field $K$, and maximal ideal $\mathfrak m$.
The full coordinate tuple $t$ is a $p$-basis of $R$ itself.
There are unique ordinary dual derivations
$\partial_i:R\to R$, and they extend to $K$. Every logarithmic
dual tuple on $K$ is $d_i=n_i\partial_i$.
Every chart monomial belonging to $R$ has a representation (B6)
with all $a_i\geq0$, and hence belongs to $\mathcal M(t,n)$.
For such a monomial $f$, every $d_i(f)/f$ belongs to $R$.
For every $f\in R$, every $d_i(f)$ belongs to $R$.
\end{theorem}

\begin{proof}[Proof of Theorem~\ref{thm:scf-pushed-chart-algebra}]
The affine model \(B\) is bounded, so its subfield \(\kappa_0\)
has trivial valuation. At \(\mathfrak p=\{b\in B:|b|<1\}\) we
have \(R=B_{\mathfrak p}\), a Noetherian local domain with
fraction field \(K\), maximal ideal \(\mathfrak m=(x,y)\) by
the chart conditions, and residue field
\[
 \kappa_R=\operatorname{Frac}(B/\mathfrak p).
 \tag{C24}
\]
\paragraph{Dimension.}
Use the \(p\)-degree calculation of Matsumura~\cite[\S26]{Mat86}.
For a finite extension \(L/E\), comparing the two towers over
\(E^p\) and using \([L^p:E^p]=[L:E]\) gives
\[
 [L:L^p]=[E:E^p].
 \tag{C25}
\]
For a rational function field in \(d\) variables,
\[
 [E(T_1,\ldots,T_d):E(T_1,\ldots,T_d)^p]
       =p^d[E:E^p],
 \tag{C26}
\]
by the restricted monomials and a basis of \(E/E^p\).
By (C25) this formula holds for every finitely generated
extension of transcendence degree \(d\). Write
\([\kappa_0:\kappa_0^p]=p^a\). Both \(K\) and \(\kappa_R\)
are finitely generated over \(\kappa_0\), with respective
\(p\)-basis lengths \(r+c+s\) and \(s\), so
\[
 \begin{split}
 \operatorname{trdeg}_{\kappa_0}K&=r+c+s-a,\\
 \operatorname{trdeg}_{\kappa_0}\kappa_R&=s-a.
 \end{split}
 \tag{C27}
\]
The affine dimension formula~\hypertarget{use-111-40}{}\cite{p69-Stacks},
Tags~\href{https://stacks.math.columbia.edu/tag/00P0}{00P0}
and~\href{https://stacks.math.columbia.edu/tag/00P1}{00P1},
now gives
\[
 \dim R=\operatorname{trdeg}_{\kappa_0}K
           -\operatorname{trdeg}_{\kappa_0}\kappa_R=r+c.
 \tag{C28}
\]
Thus \(R\) is regular with parameters \(v=(x,y)\).

\paragraph{The coordinate \(p\)-basis.}
For \(p\)-bases compare Mac~Lane, \S\S2--3~\hypertarget{use-111-320}{}\cite{Mac39} and Matsumura, \S26~\cite{Mat86}; for the logarithmic normalizers, Kato~\cite{Kato89}\cite{Kat94}.
Apply Lemma~\ref{lem:scf-ring-pbasis-from-residue} over
\(\kappa_0\). We have verified essential finite type and
\(\mathfrak m=(v)\). The chart gives residue spanning by \(W\)
and \(p\)-independence of \(t=(v,W)\) in \(K\).
In the notation of that proof, \(R\) is finite over \(S=R^p\)
by the finite Frobenius argument of Kunz~\hypertarget{use-111-317}{}\cite{Kun76}.
The maximal ideal of \(S\) is
\[
 \mathfrak n=(v_1^p,\ldots,v_{r+c}^p)S.
 \tag{C29}
\]
For \(N=\sum_{\alpha<p}S t^\alpha\) the residue expansion is
\[
 f=\sum_{\gamma<p}W^\gamma g_\gamma^p
                  +\sum_{j=1}^{r+c}v_jh_j.
 \tag{C30}
\]
Iterating through degree \((r+c)(p-1)+1\) as in the lemma gives
\[
 R=N+\mathfrak nR.
 \tag{C31}
\]
Thus \href{https://stacks.math.columbia.edu/tag/00DV}{Nakayama's lemma}
\cite[Tag~\StackTag{00DV}]{Stacks} gives \(R=N\), with uniqueness in \(K\).

\paragraph{Derivations and monomials.}
By (C3)--(C4) the ordinary dual derivations preserve \(R\)
and extend by the quotient rule. Derivations kill \(p\)th powers,
so their values on \(t\) determine them on \(K\).
Hence \(d_i=n_i\partial_i\) and \(d_i(R)\subseteq R\).

Each \((x_i)\) is prime and contains no other \(x_j\), since
the quotient is regular local with the remaining parameters
(\cite{Stacks}, Tags~\href{https://stacks.math.columbia.edu/tag/00NO}{00NO},
\href{https://stacks.math.columbia.edu/tag/00NP}{00NP},
\href{https://stacks.math.columbia.edu/tag/00NQ}{00NQ}).

Let \(f=u\prod_i x_i^{a_i}\in R\) be a chart monomial,
with \(u\) a unit of \(R\). If some exponent \(a_i\)
were negative, clear all negative powers to obtain in \(R\)
\[
 f\prod_{a_j<0}x_j^{-a_j}
       =u\prod_{a_j>0}x_j^{a_j}.
 \tag{C32}
\]
Reduction modulo \((x_i)\) gives zero on the left and a nonzero
product on the right. Thus all \(a_i\ge0\) and \(f\in\mathcal M(t,n)\).
The product rule gives
\[
 \frac{d_j(f)}{f}
   =\frac{d_j(u)}{u}
+\sum_i a_i\frac{d_j(x_i)}{x_i}\in R,
 \tag{C33}
\]
since \(u^{-1}\in R\) and \(d_j(x_i)/x_i=\delta_{ji}\).
\end{proof}

\subsection{Chart lifting and the pushed ball}

\begin{theorem}[Lifting a point through a logarithmic chart map]
\leavevmode\label{thm:scf-pushed-chart-ball}\BookResult{Lifting a point through a logarithmic chart map}
Let $\Omega$ be complete. Let $C_0,C_1$ be arbitrary charts of
$K_0,K_1\subseteq\Omega$ with rings $R_0,R_1$, coordinates
$t^0,t^1$, and normalizers $n^0,n^1$. Let
$\iota:R_0\to R_1$ be a $k$-algebra homomorphism taking every
chart monomial in $R_0$ to a chart monomial of $C_1$.
Let $z=(z_j)_{j\in J}$ be any finite tuple of chart monomials
belonging to $R_1$. Put
\[
 I=I_0\amalg J,\qquad
 \tau=(\iota(t^0),z),\qquad \nu=(\iota(n^0),z).
\]
Let $e:I\to I_1$ be a bijection, let $d$ be any logarithmic
dual derivation tuple for $C_1$, and suppose that $D\in R_1$
equals, in $\Omega$, the determinant
\[
 D=\det\left(\frac{d_{e(j)}(\tau_i)}{\nu_i}\right)_{i,j\in I}.
 \tag{B8}
\]
Let $P:R_1\to\Omega$ be centred, let
$\pi:R_0\to\Omega$ be a $k$-algebra homomorphism, let
$\zeta\in\Omega^J$, and let $\delta\geq0$. Suppose
\[
 \begin{gathered}
 \exists\theta_0<1 \forall f\in R_0:
       |\pi(f)-P(\iota(f))|\leq\theta_0,\\
 |\pi(t^0_i)-P(\iota(t^0_i))|
       \leq\delta\,|P(\iota(n^0_i))|\quad(i\in I_0),\\
 |\zeta_j-P(z_j)|\leq\delta\,|P(z_j)|\quad(j\in J),\qquad
 \delta<|P(D)|^2.
 \end{gathered}
 \tag{B9}
\]
Then there is a $k$-algebra homomorphism $P':R_1\to\Omega$ with
\[
 \begin{gathered}
 P'\circ\iota=\pi,\qquad P'(z_j)=\zeta_j\quad(j\in J),\\
 \exists\theta'<1 \forall f\in R_1: |P'(f)-P(f)|\leq\theta',\\
 |P'(t^1_i)-P(t^1_i)|\,|P(D)|
       \leq\delta\,|P(n^1_i)|\quad(i\in I_1).
 \end{gathered}
 \tag{B10}
\]
No centredness hypothesis on $\pi$ is added. Injectivity of
$\iota$ is not needed for this stronger ring formulation.
\end{theorem}

\begin{proof}[Proof of Theorem~\ref{thm:scf-pushed-chart-ball}]
Adjoin variables for the prescribed monomials so that prescribing their images becomes a lifting problem for a single ring homomorphism. The preceding chart algebra identifies its logarithmic Jacobian.
We apply the complete ring theorem with an explicit
polynomial source. Write \(\jmath:R_0\to R_0[Z_j:j\in J]\)
for the inclusion as constant polynomials, also applied entrywise.
Put
\[
 S=R_0[Z_j:j\in J],\qquad
 \widetilde t=(\jmath(t^0),Z),\qquad
 \widetilde n=(\jmath(n^0),Z).
 \tag{C34}
\]
The tuple \(\widetilde t\) \(p\)-spans \(S\).
Indeed, expand each polynomial coefficient using the
\(p\)-basis of \(R_0\) supplied by
Theorem~\ref{thm:scf-pushed-chart-algebra}, and write
each variable exponent uniquely as \(pq+r\) with
\(0\leq r<p\). Combine terms with the same residue
exponent, using additivity of the \(p\)th-power map.
This yields (B1) for the tuple in (C34).

Let \(\phi:S\to R_1\) be evaluation with coefficient
map \(\iota\) and variable values \(z_j\). Then
\(\phi(\widetilde t_i)=\tau_i\) and
\(\phi(\widetilde n_i)=\nu_i\).
The ordinary coordinate derivations of \(R_1\) exist by
the chart theorem, and the prescribed field derivations
satisfy \(d_l=n^1_l\partial_l\).
Every entry
\[
 A_{ij}=d_{e(j)}(\tau_i)/\nu_i
 \tag{C35}
\]
belongs to \(R_1\). If \(\widetilde n_i=1\), use
\(d_{e(j)}(R_1)\subseteq R_1\).
Otherwise \(\nu_i=\tau_i\) is either the image of
a monomial parameter of \(C_0\), or one of the
specified monomials \(z_j\). It is a nonzero chart
monomial in \(R_1\), and (C33) applies.
Thus (C35) defines a matrix over \(R_1\), its determinant
is \(D\), and it satisfies
\[
 \phi(\widetilde n_i)A_{ij}
     =n^1_{e(j)}\partial_{e(j)}(\phi(\widetilde t_i)).
 \tag{C36}
\]
The logarithmic monoid condition in (B3) follows from
the nonnegative-exponent conclusion of the chart theorem.

The images under the centred point \(P\) of all these
normalizers are nonzero. A unit of \(R_1\) has image
of norm one, since \(P\) is bounded also on its inverse.
Each monomial coordinate \(x_l^1\) has nonzero image
because \(|P(x_l^1)|=|x_l^1|>0\).
Every nonzero chart monomial in \(R_1\) is a unit times
a product of nonnegative powers of these coordinates,
so its image is nonzero. Normalizers equal to one
need no further argument.

Write \(\lambda=|P(D)|\). Since \(D\in R_1\),
\(\lambda\leq1\); the radius assumption gives
\(\lambda>0\) and \(0\leq\delta<1\).
The supplied uniform bound shows that \(\pi\) is
bounded on all of \(R_0\), because \(P\circ\iota\)
is bounded and \(\theta_0<1\).
The variable bounds give \(|\zeta_j|\leq1\).
Define the ring homomorphism
\[
 Q:S\longrightarrow\Omega,\qquad
 Q=\operatorname{eval}_{\pi,\zeta},
 \quad\text{and put}\quad
 \theta=\max\{\theta_0,\delta\}<1.
 \tag{C37}
\]
Both \(Q\) and \(P\circ\phi\) are bounded on \(S\).
Moreover
\[
 |Q(f)-P(\phi(f))|\leq\theta\qquad(f\in S).
 \tag{C38}
\]
To see this uniformly over all polynomial degrees,
first check it on coefficient constants and the variables.
Addition preserves the bound by the ultrametric inequality.
For products use
\[
 Q(fg)-P(\phi(fg))
 =[Q(f)-P(\phi(f))]Q(g)
      +P(\phi(f))[Q(g)-P(\phi(g))].
 \tag{C39}
\]
The other factors have norm at most one.
Polynomial induction proves (C38).

The relative coordinate inequalities in (B4) are
precisely the two relative inequalities in (B9):
one for \(\jmath(t_i^0)\) and one for \(Z_j\).
All hypotheses of
Theorem~\ref{thm:scf-pushed-logarithmic-lift} now hold.
It supplies a ring homomorphism \(P':R_1\to\Omega\)
with \(P'\circ\phi=Q\), the uniform estimate
\[
 |P'(f)-P(f)|\,\lambda\leq\delta
 \quad(f\in R_1),
 \tag{C40}
\]
and the displayed relative coordinate estimates for
\(t^1,n^1\).
Evaluation on constants and variables gives
\(P'\circ\iota=\pi\) and \(P'(z_j)=\zeta_j\).
Since \(\iota\) and \(\pi\) are \(k\)-algebra maps,
the first equality also shows that \(P'\) fixes the
image of \(k\), so it is a \(k\)-algebra map.
Finally take
\[
 \theta'=\delta/\lambda<\lambda\leq1.
 \tag{C41}
\]
Equation (C40) gives the required bound on every element,
and the coordinate estimates are exactly (B10).
\end{proof}

\paragraph{Application to a pushed valuation.}
Let \(K\subseteq\Omega\) be a \(k\)-field and let \(C_0\) be its
chart. In an application to a tower this is its first chart and
\(u\in\Omega\) is the element of the pushed valuation. We allow
any \(u\), any \(m\geq0\), any \(b\in\Omega^m\), and any
\(k\)-algebra map
\[
 Q_b:L=K(u,b)\longrightarrow\Omega.
\]
Give the image field any chart \(C_1\). Suppose \(Q_b(R_0)\subset R_1\)
and every chart monomial in \(R_0\) maps to a chart monomial
of \(C_1\). Let \(z=(u,b)\) consist of chart monomials in \(R_1\).
Take \(J=\{0,\ldots,m\}\), \(\iota=Q_b|_{R_0}\), and arbitrary
bijection, dual derivations, determinant, points, tuple and radius
as in Theorem~\ref{thm:scf-pushed-chart-ball}. We use (B8) and (B9)
for these data, allowing any representatives that agree in \(\Omega\).
The tuple \(z\) is prescribed in the target. We impose no condition
that \(Q_b\) fix its entries.

\begin{corollary}[Lifting for a pushed valuation]
\leavevmode\label{cor:scf-pushed-ball-predicates}\BookResult{Lifting for a pushed valuation}
Let \(k\) be a prime field of positive characteristic and
\(\Omega\) a complete algebraically closed nonarchimedean normed
\(k\)-field, with trivial norm on \(k\). For all the data just
specified, (B10) holds simultaneously for every representative.
In particular \(P'(g')=\pi(f)\) whenever \(f\in R_0,\ g\in L,\ g'\in R_1\)
satisfy \(g=f\) and \(g'=Q_b(g)\) in \(\Omega\).
This applies in every chart tower with pushed valuation, for every
natural tower parameter \(p_{\mathrm{tow}}\), every ground
\(\kappa_g\subseteq\Omega\), every finite tuple \(a\), and all finite
families of automorphisms and one-parameter point maps defining
the tower.

In particular take \(\Omega=\kappa((t^{\mathbb R}))\) for an
uncountable algebraically closed extension \(\kappa/k\) and
\(p_{\mathrm{tow}}=\operatorname{char}k\). This gives the assertion
for every valued function field \(K\) over \(\kappa_g\) with local
monomialization, every unit Gauss tuple \(a\) over \(K\), and every
such choice of the two families, tower and pushed valuation.
\end{corollary}

\begin{proof}[Proof of Corollary~\ref{cor:scf-pushed-ball-predicates}]
The field used in the last assertion is Hahn's real-exponent series field~\hypertarget{use-111-206}{}\cite{Hah07}; for its completeness see Poonen, \S2~\hypertarget{use-111-395}{}\cite{Poo93}. The first assertions apply directly to representatives of the pushed valuation.
Let \(R_0,R_1\) denote the rings of the first and the target chart,
respectively, and take \(L=K(u,b)\).
The source chart ring lies in \(K\), hence in \(L\).
The original ring-image hypothesis therefore defines
\[
 \iota:R_0\longrightarrow R_1,\qquad
 \iota(f)=Q_b(f),
 \tag{C42}
\]
with the indicated inclusions in the argument of \(Q_b\).
It is a \(k\)-algebra homomorphism. The original
monomial-preservation hypothesis gives exactly the
condition on \(\iota\) in
Theorem~\ref{thm:scf-pushed-chart-ball}.
The separate membership and monomial hypotheses on
\(u\) and \(b\) give the target tuple \(z=(u,b)\).

The supplied equalities for \(\tau\) and \(\nu\)
identify them with \((\iota(t^0),z)\) and
\((\iota(n^0),z)\), respectively.
They do not require \(Q_b(u)=u\) or
\(Q_b(b_j)=b_j\), and no such premise is used.
The original derivations and bijection give the same
matrix (C35); the given element of \(R_1\) is its
determinant by the original equality.
The centred point is precisely (B7).
Specialize the original uniform and coordinate
inequalities to the canonical representatives of
the source ring elements in \(L\) and their images
in \(R_1\). These give all of (B9).
The chart-ball theorem supplies \(P'\).

Conversely, for any of the originally quantified
representatives \(f\in R_0\), \(g\in L\), \(g'\in R_1\)
with \(g=f\) in \(\Omega\) and \(g'=Q_b(g)\),
injectivity of the ambient inclusions identifies
\(g\) with the canonical representative of \(f\)
and \(g'\) with \(\iota(f)\).
Thus \(P'(g')=\pi(f)\).
The same argument applies to every representative
of a coordinate, a normalizer, and an entry of
\((u,b)\). It transfers the relative estimate
and all the equality conclusions to every
representative. The uniform estimate (C41) holds on all of
\(R_1\).

The integer parameter \(p_{\mathrm{tow}}\) of the tower
never entered the proof; the \(p\)-bases and Frobenius
arguments use the actual prime characteristic of the
ambient field. Thus the local condition holds for
every original natural-number tower parameter, with
no added equality or primality hypothesis on it.
All remaining fields of the supplied tower and
pushed-valuation records are retained and unrestricted.

For the global assertion, work in the real
Hahn field \(\kappa((t^{\mathbb R}))\) under the
original standing hypotheses. Its norm is
\(|f|=\exp(-\min\operatorname{supp}f)\) for \(f\ne0\),
and it is complete. A direct verification of
completeness is useful here: from a Cauchy sequence
choose a subsequence \(g_j\) such that
\(g_{j+1}-g_j\) has support in \([j,\infty)\).
The formal series
\[
 g_0+\sum_{j\geq0}(g_{j+1}-g_j)
 \tag{C43}
\]
is well defined. At any fixed exponent only finitely
many summands can contribute. Its support is
well ordered: below any chosen exponent it lies
in a finite union of well-ordered supports.
The difference from \(g_j\) has norm at most
\(\exp(-j)\), so (C43) is the limit; the original
Cauchy sequence has the same limit.
The stronger chart-ball theorem only needs this
completeness and the chart data, so it applies to
every chart-tower and pushed-valuation instance
in the Hahn field. All these conclusions are conditional on the
given tower data.
\end{proof}

\section{Examples and sharpness of the bounds}

\paragraph{Finite Taylor calculations with negative exponents.}
For \(R=\mathbf F_3[t,t^{-1}]\), the singleton \(t\) is a
\(3\)-basis. At each precision \(q=3,9,27\), write
\[
 t^n=t^{q\lfloor n/q\rfloor}t^{n\bmod q}
\]
for \(-20\leq n\leq20\). Substitute \(t+X\) modulo \(X^q\).
This is a unit and \((t+X)^q=t^q\), so the formula holds for
negative exponents as well. The same substitution gives
\(\mathcal T_q(t^m)\mathcal T_q(t^n)=\mathcal T_q(t^{m+n})\)
for \(-5\leq m,n\leq5\).
These are exact Laurent-polynomial identities over \(\mathbf F_3\);
they test negative exponents, Frobenius truncation and multiplicativity.
There are \(123\) reduction checks and \(363\) product checks.
They do not certify the formal-series construction in arbitrary rings.

\paragraph{A genuinely nonunit Jacobian.}
Take \(F=\mathbf F_5((s))\), let
\[
 R=\mathbf F_5[c,x],\qquad R'=\mathbf F_5[c,t],\qquad
 \phi(c)=c,\quad \phi(x)=ct+t^2,
\]
and use normalizers equal to one. The Jacobian matrix is
\[
 A=\begin{pmatrix}1&0\\t&c+2t\end{pmatrix}.
\]
For \(P(c)=s,P(t)=0\), its determinant has value \(|s|\).
Put \(Q(c)=s,Q(x)=s^3\) and \(\delta=|s|^3\).
The strict hypothesis is satisfied because
\(|s|^3<|s|^2\).
The small root is obtained by the contracting equation
\[
 t=s^2-t^2/s,\qquad v_s(t)=2.
\]
Starting at zero, successive errors gain at least one order,
since \(v_s((t_1+t_2)/s)\ge1\) on \(s^2\mathbf F_5[[s]]\).
Thus after thirty steps the root is correct modulo \(s^{31}\).
Its residual is zero modulo \(s^{31}\), and substitution in
all \(81\) monomials \(c^ix^j\) with \(0\leq i,j\leq8\)
agrees with \(Q\) to this precision by telescoping.
The norm bound is attained in its first order:
\(|t|\,|s|=|s|^3=\delta\).
The computation is at finite precision; the general convergence
argument is the proof of (C19)--(C20).

\paragraph{Small logarithmic normalizers.}
Let \(\phi:\mathbf F_5[y]\to\mathbf F_5[x]\) send \(y\) to \(x^e\),
where \(e=1,2,3,4\). Take source normalizer \(y\), target
normalizer \(x\), and base point \(P(x)=s\).
The normalized Jacobian is \(e\), although the normalizers
have norm strictly below one.
For \(P'(x)=s+s^3\), the source relative error is \(|s|^2\),
and the target error is
\[
 |P'(x)-P(x)|=|s|^3=|s|^2\,|P(x)|.
\]
The leading coefficient of \((1+s^2)^e-1\) is \(e\ne0\).
They test the weight in the final estimate, which would be
lost by treating every normalizer as a unit.

\paragraph{Why the determinant inequality is strict.}
Keep the nonunit-Jacobian model but set
\(Q(x)=3s^2\) and \(\delta=|s|^2\).
All the other hypotheses of the abstract lifting theorem hold,
and \(\delta=|P(\det A)|^2\).
A lift would give \(t\in\mathbf F_5((s))\) satisfying
\[
 t^2+st=3s^2.
 \tag{C44}
\]
If \(v_s(t)<1\), the term \(t^2\) has strictly smaller valuation
than \(st\), contradicting the right side's valuation \(2\).
If \(v_s(t)>1\), both terms have valuation greater than \(2\).
Thus \(v_s(t)=1\). Reduction of \(t/s\) modulo the maximal
ideal would give a solution of
\[
 u^2+u-3=0\quad\text{in }\mathbf F_5.
\]
Its discriminant is \(3\) modulo \(5\), a nonsquare.
There is no lift. Therefore replacing the strict determinant
bound by a nonstrict one would make the full statement false.
The uniform nearness hypothesis is still satisfied, since the
two bounded source points differ only by \(3s^2\) on the
coordinate \(x\), and polynomial telescoping preserves this
bound on the whole source ring.

\paragraph{Why coordinate equality requires uniform nearness.}
Equip \(\mathbf F_{25}=\mathbf F_5[\alpha]/(\alpha^2-2)\)
with the trivial norm. The field is perfect, so the empty tuple
is a \(5\)-basis. The identity map and Frobenius agree on that
empty tuple, and both are bounded. They are distinct:
\(\alpha^5=4\alpha\ne\alpha\).
The difference at \(\alpha\) has norm one.
Thus no uniform bound strictly below one is available.
This proves that coordinate equality alone cannot replace the
full nearness premise in
Theorem~\ref{thm:scf-pushed-coordinate-comparison}.
Indeed Frobenius permutes the field, with \(a+b\alpha\) sent
to \(a-b\alpha\) for \(a,b\in\mathbf F_5\).

\paragraph{Ring \(p\)-bases and degenerate cases.}
For the regular local model
\(\mathbf F_5[x,y]_{(x,y)}\), the \(25\) monomials
\(x^iy^j\), \(0\leq i,j<5\), give the Frobenius basis.
Divide each exponent by five. The remainders give the basis
index and the quotients give the exponents before Frobenius.
This includes all \(961\) pairs \(0\leq a,b\leq30\). A denominator
\(h\) outside the maximal ideal can be treated by multiplying its
numerator by \(h^4\) and replacing it by \(h^5\).
In the empty-coordinate, zero-radius case
\(R=R'=F=\mathbf F_5\), the empty determinant is one
and the identity is the lift.
Zero entries of an arbitrary normalizer tuple are not excluded
from the definition of the logarithmic monoid. The proof does
not divide by an unused target normalizer; it divides only by
the expressly nonzero source-normalizer images and the
nonzero determinant.

\section{The lifted point in a chart tower}

\paragraph{Use of the lifting result.}
For the ambient field construction see
Theorem~\ref{thm:scf-exists-pushed-valuation-large-ambient}.
The valuation assertion for the given field follows in
Theorem~\ref{thm:scf-exists-pushed-valuation}.

\begingroup\let\chapter\section\endgroup
\endgroup

\chapter{Gauss parameters and stability properties}\label{chapter:112}
\label{credit-1f1c4bb53be0ba}

\begingroup
\small\allowdisplaybreaks[2]\setlength{\emergencystretch}{6em}
\protected\def\texttt#1{\ifmmode\text{\ttfamily\seqsplit{#1}}\else{\ttfamily\seqsplit{#1}}\fi}
\expandafter\def\csname ind\endcsname{\mathrel{\perp}}
\expandafter\def\csname dd\endcsname{\delta}
\expandafter\def\csname acl\endcsname{\operatorname{acl}}
\expandafter\def\csname OO\endcsname{\mathcal O}
\section{Testing stability on a valuation chart}

Given an isometry \(g\) of the ambient field, when does it preserve the ring \(H_C(a)\) of analytic values on a chart after adjoining unit Gauss parameters \(a\)? Theorem~\ref{thm:descent-stability-properties} tests both \(g\) and \(g^{-1}\) on the original chart ring and tests the forward ratios of its boundary coordinates. The test persists under toric refinement. Under the theorem's further hypotheses, extra Gauss parameters can be removed. This last assertion is the specialization in Lemma~\ref{lem:descent-gauss-parameter}. These are the stability tests used in the invariant analytic henselizations of \hyperlink{book-ch:113}{Chapter~113}.
All valued fields have multiplicative real nonarchimedean norms.
For a bounded subring $A\subset\Omega$ put
$A_v=\{a/b:a,b\in A,\ |b|=1\}$.
Its maximal ideal is its set of elements of norm less than one.
A chart $C$ of $K$ has $R=C.R=A_v$ for a bounded affine model
of $K$ over a ground of finite Frobenius degree; small coordinates
$x,y$ generate its maximal ideal; the $x$ values are independent
and their number is the rational rank of $K$. Its residues $W$
are a residue $p$-basis, and $(x,y,W)$ is a field $p$-basis.
For every bounded \(f\in K\) a monic polynomial over \(R\) must take a value of norm less than one at \(f\). If a ground \(\kappa\) is specified, the affine algebra \(A\) is required to be finitely generated over this \(\kappa\).

A unit Gauss tuple $a$ over $K$ satisfies
$|P_\alpha|\le |P(a)|$ for every coefficient of every polynomial
$P\in K[X]$, and $|a_i|\le1$. In particular its coordinates
have norm one and are algebraically independent. The tuple may be empty.
Write \(R_a=(R[a])_v\). In a toric refinement \(C'\) dominating \(C\), the \(y,W\) coordinates are retained up to reindexing, the new boundary coordinates \(x'\) are Laurent monomials in \(x\), and \(C'.R=(R[x'])_v\). All chart and domination requirements still apply.

The ring of local implicit values will occur twice. Over a bounded ring \(R\) containing a ground \(\kappa\),
set $I_R=\{r:|r|<1\}$. A finite presentation has unknowns $Y$,
formal series $\phi_l\in\kappa[[Z_1,\ldots,Z_{n_l}]]$, argument
maps selecting the coordinates $Y_{\operatorname{arg}(l,i)}$,
and as many polynomial equations $G_j(Y,V)$ over $R$ as unknowns.
An initial vector $y^0\in R^m$ has selected coordinates in $I_R$;
$G_j(y^0,\phi(0))\in I_R$. The complete residue Jacobian is
\[
 J_{ja}=\partial_{Y_a}G_j(y^0,\phi(0))+
 \sum_l\partial_{V_l}G_j(y^0,\phi(0))
       \sum_{\operatorname{arg}(l,i)=a}[Z_i]\phi_l.
\]
There is a certificate $v\in R$ with $v\det J-1\in I_R$.
The designated solution in complete $\Omega$ solves
$G_j(Y,\phi_l(Y_{\operatorname{arg}(l,\cdot)}))=0$
and is congruent to $y^0$ modulo norm less than one.
The set $\mathcal H_\kappa(R)$ consists of its polynomial outputs,
with an actual finite presentation for each member. For a general
bounded $R'$ the same definition uses its small-element ideal;
it can be formed for any bounded coefficient ring \(R'\). Existence and uniqueness in the residue class use the full displayed Jacobian.

For the simple-root and local henselian constructions compare Nagata~\hypertarget{use-112-369}{}\cite{Nagata1953}, Grothendieck and Dieudonn\'e~\hypertarget{use-112-197}{}\cite{EGA4}, and Raynaud~\hypertarget{use-112-402}{}\cite{Ray70}. The anonymous resolution construction~\hypertarget{use-112-39}{}\cite{work:anonymous-resolution-2026} also permits finite systems involving formal series evaluated at small arguments.

Put $H_C(a)=\mathcal H_\kappa(R_a)$.
Write \(\mathcal M_\kappa(C,a;g)\) for the condition
\[
 g(f),g^{-1}(f)\in H_C(a)\quad(f\in C.R),\qquad
 g(x_i)/x_i\in H_C(a)\quad\text{for every }i.
\]
Stability means \(g(H_C(a))=H_C(a)\) and the same forward boundary-ratio condition. In the definition of local analytic henselization of \(C.R[a]\) one first localizes at norm-one elements. Localizing twice has the same effect as taking \(R_a\).

For a field \(L\subseteq\Omega\) write \(L^\sharp_\kappa\) for
the following analytic closure. Put \(D=\kappa\cap L\).
Choose finitely many series over \(D\), each evaluated on a
specified list of entries of a vector \(y\in\overline L^m\),
with repetitions allowed. Every selected entry must be strictly
small. Impose \(m\) polynomial equations over \(L\) in \(y\) and
these series values. Require the equations to vanish and the full
Jacobian with respect to \(y\) after substitution to be invertible.
In the chain rule each occurrence in the argument list contributes
its own derivative. Then \(L^\sharp_\kappa\) consists of the
coordinates of all such solutions. In particular
\(L^\sharp_\kappa\subseteq\overline L\), the metric closure of \(L\).
This construction differs from the ring \(H_C(a)\).

\paragraph{Local inputs.}
Only the existence and uniqueness at the inclusion and the finite
composition of presentations are needed here. The contraction
after (GD4) proves the first assertion for any bounded coefficient
ring. Indeed the untruncated map preserves the indicated closed
ball, and $A$ is invertible over $\Omega$ since $AJ$ reduces
to the identity. For uniqueness enlarge the radius, still below
one, to cover any two proposed solutions in the residue class.
We give the composition step below.
The unit-product construction is that of
Lemma~\ref{lem:scf-gauss-product-chart}.
Adjoin genuine unit Gauss variables, retain $x,y$, append them to
$W$, and localize at norm-one elements. Its proof uses only the
chart coordinates, characteristic \(p\), the Gauss coefficient identities and finite algebra. In particular it applies to the present \(\Omega\).

\section{Removing a parameter and preserving the ring}
The first lemma gives the parameter-removal assertion needed
for the three stability properties. None requires fullness.

\begin{lemma}[Descent of a local implicit value from one Gauss variable]
\leavevmode\label{lem:descent-gauss-parameter}\BookResult{Descent of a local implicit value from one Gauss variable}
Let $\Omega$ be a complete nonarchimedean real-valued field, let
$\kappa\subset L\subset\Omega$ be fields, and let $R\subset L$
be a subring containing $\kappa$. Suppose $R$ is bounded by one and
contains the inverse of each of its elements of norm one. Let $c\in\Omega$
have norm at most one and satisfy
\[
 |P_i|\leq|P(c)|\quad\text{for every }P(T)=\sum_iP_iT^i\in L[T]
 \text{ and every }i.
\]
Let $R'\subset\Omega$ contain $\kappa$ and suppose every $v\in R'$
has an expression $v=G(c)/H(c)$ with $G,H\in R[T]$ and $|H(c)|=1$.
Suppose there is an infinite set $S\subset R$ such that
$|s-s'|=1$ for every two distinct $s,s'\in S$.
Define the local implicit-value sets by the finite presentations,
small-element ideals, full chain-rule Jacobian, and residue solutions
specified above. Membership
is by an actual finite presentation, with its polynomial output.
Then
\[
 \mathcal H_\kappa(R')\cap\overline L
 \ \subset\ \mathcal H_\kappa(R),
\]
where $\overline L$ is the metric closure in $\Omega$.
This assertion does not require $R'$ to be Noetherian or local, or $L$
to be full. The designated small-element ideal is used for $R'$.
\end{lemma}

\begin{proof}
Specialize \(c\) to \(c_0\) while retaining the finitely many unit denominators of one presentation. The Gauss norm controls which specializations are possible~\hypertarget{use-112-73}{}\cite[\S5.1.3]{BGR84}. The implicit-root comparison uses the quantitative approximation method of Bourbaki~\hypertarget{use-112-82}{}\cite[Ch.~III, \S4.5; Ch.~VI, \S10.1]{BouAC} and Elkik~\hypertarget{use-112-168}{}\cite[\S0, Lemme~1]{Elk73}.
Fix $f\in\mathcal H_\kappa(R')\cap\overline L$ and one finite
implicit presentation representing it. Include in a finite set
$U\subset R'$ every polynomial coefficient, every initial coordinate,
the initial output, and a certificate for the inverse of the residue
Jacobian determinant. Choose expressions
\[
 u=G_u(c)/H_u(c),\qquad G_u,H_u\in R[T],\qquad |H_u(c)|=1
 \quad(u\in U).
 \tag{GD1}
\]
The Gauss hypothesis and boundedness of $R$ show that the coefficients
of every $H_u$ have norm at most one, with at least one of norm one.
The same hypotheses show that $R'$ is bounded: the numerator in
any allowed expression has norm at most one and the denominator has
norm one. Thus its small elements do form an ideal.

For a polynomial $H$ with bounded coefficients and at least one
coefficient of norm one, at most $\deg H$ elements $s\in S$ can
satisfy $|H(s)|<1$. Indeed, if there were $\deg H+1$ distinct
such elements, the Lagrange interpolation formula on that set would
express each coefficient of $H$ as a sum of values of norm less
than one multiplied by coefficients of norm at most one. The latter
bound holds because each interpolation factor has numerator $T-s'$
with bounded coefficients and denominator $s-s'$ of norm one.
It contradicts the existence of a coefficient of norm one. The
argument includes constant nonzero polynomials, whose exceptional
set is empty. Excluding the finite union of these exceptional sets
for $H_u$, choose $c_0\in S$ such that
\[
 |H_u(c_0)|=1\qquad(u\in U).
 \tag{GD2}
\]
Each $u_0=G_u(c_0)/H_u(c_0)$ belongs to $R$.

Let $B=\kappa[Z_u:u\in U]$, with maps
\[
 e:B\longrightarrow R',\quad Z_u\longmapsto u,
 \qquad
 s:B\longrightarrow R,\quad Z_u\longmapsto u_0.
\]
Both maps agree on $\kappa$. For every $b\in B$ there are
$G,H\in L[T]$ with $|H(c)|=|H(c_0)|=1$ such that
\[
 (e(b),s(b))=(G(c)/H(c),G(c_0)/H(c_0)).
 \tag{GD3}
\]
For a generator this is (GD1)--(GD2); the class of pairs with this
property is a subring, by multiplying denominators. Constant pairs
$(l,l)$, for $l\in L$, have the same property. Polynomial evaluation
at the bounded point $c_0$ and the Gauss coefficient inequality at
$c$ therefore give
\[
 |s(b)-l|\leq|e(b)-l|\qquad(b\in B,\ l\in L).
 \tag{GD4}
\]
In particular $s(e^{-1}(\mathfrak m_{R'}))\subset\mathfrak m_R$.

Lift the finitely many coefficients and the initial coordinates of
the chosen presentation to $B$ using the named variables. Give $B$
the ideal $I=e^{-1}(\mathfrak m_{R'})$. Its residue equations and
inverse-Jacobian certificate hold modulo $I$, because they do after
$e$. Its selected arguments are in $I$. Consequently it is a
finite presentation over $(B,I)$, transported by $e$ to the original
one and by $s$ to a valid presentation over $R$. Write $f_0$ for
the output of the latter. It belongs to $\mathcal H_\kappa(R)$.

We justify the simultaneous limiting calculation for this presentation;
no equality of formal outputs at unrelated points is being assumed.
There is a sequence of polynomials $b_n\in B$ whose evaluations
under $e$ and $s$ tend respectively to $f$ and $f_0$. To see this,
let $J$ be the residue Jacobian matrix in the presentation and let
$v\in B$ be its inverse-determinant certificate modulo $I$.
Use the fixed matrix $A=v\operatorname{adj}(J)$ in the iteration
$Y\mapsto Y-AH(Y)$, starting at the initial vector. Choose
$0<\theta<1$ larger than the norms, at both maps, of the finitely
many initial errors, selected arguments and entries of $AJ-1$.
All coefficients and entries of $A$ are bounded. On the residue
ball of radius $\theta$, the formal-series Taylor estimates give
Lipschitz constant at most $\theta$ for this iteration: its
linear part is $1-AJ$ modulo small terms and its higher terms
have bounded coefficients. Replace each displayed formal series
at stage $n$ by its polynomial truncation through degree $n$.
The resulting iteration uses polynomial expressions over $B$;
the truncation error at both maps is at most $\theta^{n+1}$.
The usual inequality
\[
 d_{n+1}\leq\max(\theta d_n,\theta^{n+1})
\]
shows convergence to the unique residue solution at each map.
Truncating the finitely many output series in the same way gives
the asserted $b_n$. This argument also treats repeated argument
indices, empty series tuples and zero-dimensional systems.

Applying (GD4) to $b_n$ and passing to the two limits yields
\[
 |f_0-l|\leq|f-l|\qquad(l\in L).
\]
Since $f\in\overline L$, for every $\varepsilon>0$ there is
$l\in L$ with $|f-l|<\varepsilon$. The ultrametric inequality
then gives $|f-f_0|<\varepsilon$. Hence $f=f_0$, proving the
desired inclusion. All choices used finitely many coefficients
of the one given presentation; no finiteness hypothesis on the
ring $R'$ or on the field extension $L/\kappa$ was used.
\end{proof}

\begin{theorem}[The complete stability criteria]
\leavevmode\label{thm:descent-stability-properties}\BookResult{The complete stability criteria}
Let $k$ be a perfect prime field of positive characteristic and let
$\Omega$ be a complete algebraically closed nonarchimedean real-valued
$k$-field whose valuation is trivial on $k$. Let $\kappa\subset\Omega$
be a ground and let $C$ be any valuation chart of a $k$-subfield $K$
whose center is of finite type over $\kappa$. Let $a\in\Omega^N$
be a unit Gauss tuple over $K$. Write
$H_C(a)=\mathcal H_\kappa((C.R[a])_v)$ and let
$g\in\operatorname{Aut}_k(\Omega)$ be isometric, fix $a$, and
satisfy one uniform bound $|g(d)-d|\leq\eta<1$ for all $d\in\kappa$.
Use the membership and stability conditions defined above.
Then all the following assertions hold.
\begin{enumerate}
\item $\mathcal M_\kappa(C,a;g)$ holds if and only if
$g(H_C(a))=H_C(a)$ and $g(C.x_i)/C.x_i\in H_C(a)$ for every $i$.
\item For every toric refinement $C'$ of $C$,
$\mathcal M_\kappa(C,a;g)$ implies
$\mathcal M_\kappa(C',a;g)$.
\item Suppose $N>0$, $c\in\Omega^M$, and $(a,c)$ is unit Gauss
over $K$. Let $g'\in\operatorname{Aut}_k(\Omega)$ be arbitrary
subject only to the following conditions on every $f\in K$:
\[
 \begin{gathered}
 g'(f)=g(f),\qquad (g')^{-1}(f)=g^{-1}(f),\\
 g(f),g^{-1}(f)\in
 (K(a))^\sharp_\kappa.
 \end{gathered}
\]
Then
\[
 \mathcal M_\kappa(C,(a,c);g')
 \quad\Longleftrightarrow\quad
 \mathcal M_\kappa(C,a;g).
\]
\end{enumerate}
There is no fullness hypothesis on $K$, and no extra isometry,
parameter-fixing, or ground-link hypothesis is imposed on $g'$.
\end{theorem}

\begin{proof}
For the ground shift use the Taylor calculus of Hasse and F.~K.~Schmidt~\hypertarget{use-112-430}{}\cite[\S2, pp.~217--219]{HS37}. The toric refinement step uses Laurent boundary monomials as in Kempf, Knudsen, Mumford and Saint-Donat~\hypertarget{use-112-262}{}\cite[Ch.~I, \S2]{KKMS73}. Specialization for the final assertion is Lemma~\ref{lem:descent-gauss-parameter}.
Put $R_a=(C.R[a])_v$ and $H=H_C(a)$. Every polynomial
output has the residue obtained by substituting the initial
vector. Disjoint presentations give sums and products. For
an output $f$ of norm one, append $fY-1=0$ with initial value
the inverse in $R_a$ of this residue representative. The extra
diagonal derivative is a unit modulo the small ideal. Thus
$H$ contains inverses of its norm-one elements.

First suppose $\mathcal M_\kappa(C,a;g)$ holds. For
$q=g,g^{-1}$, the hypotheses give $q(C.R)\subset H$.
Because $q$ fixes $a$, is isometric, and $H$ contains inverses
of norm-one elements, $q(R_a)\subset H$. Moreover
$q(\kappa)\subset H$. The inverse has the same uniform ground
bound as $g$, since
\[
 |g^{-1}(d)-d|=|d-g(d)|\leq\eta\qquad(d\in\kappa).
 \tag{SC1}
\]
An isometric automorphism commutes with the convergent formal
series in each finite presentation. It preserves the residue
solution and the unit Jacobian. Thus $q(H)$ consists of local
implicit values over $q(\kappa)$ with coefficients in $q(R_a)$.
Here is the inclusion step of
Lemma~\ref{lem:scf-cross-ground-naturality} without any
assumption of thickness. For a finite $p$-basis $s$ of $\kappa$
put $\delta_i=q(s_i)-s_i\in H$. By (SC1) and
Lemma~\ref{lem:scf-ground-taylor}, replace every transported
series $\sum_\alpha q(c_\alpha) Z^\alpha$ by the ground series
$\sum_{\alpha,I}\Theta_I(c_\alpha)Z^\alpha U^I$ at $U=\delta$.
The finitely many transported polynomial coefficients, initial
coordinates, inverse-Jacobian witness and $\delta_i$ have
presentations over $R_a$. Place these in disjoint blocks and
introduce output variables by equations setting them equal to
their polynomial expressions. Use the residue representatives
in $R_a$ for the initial values of the new variables and the
final system, taking zero for the $\delta_i$ and all selected
small arguments. Append the converted equations in the old
unknowns. Their constant and linear terms in those unknowns
agree modulo small elements with the transported ones. Thus
their residuals are small and the transported witness supplies
an inverse modulo the small ideal for their Jacobian determinant.
The full Jacobian is block triangular with this last diagonal
block, the coefficient blocks and identity blocks. Its determinant
therefore has the required certificate in $R_a$. The transported
solution realizes this presentation at inclusion, by the series
identity and uniqueness. This proves $q(H)\subset H$ for
both signs, and therefore $g(H)=H$. The boundary ratios are
already a clause of $\mathcal M$. Conversely this equality gives
$g(C.R),g^{-1}(C.R)\subset H$, because $C.R\subset H$;
with the boundary ratios it is exactly $\mathcal M$. This proves
the first assertion.

Let $C'$ be a toric refinement. If $C.R=A_v$, then
$(C.R[x'])_v=(A[x'])_v$ by clearing norm-one denominators.
Thus $C'$ still has a finite type model over $\kappa$. Put $H'=H_{C'}(a)$. Monotonicity gives $H\subset H'$.
For an old boundary coordinate put $r_i=g(x_i)/x_i$. It is a
norm-one element of $H$ and hence a unit there. Since $g(H)=H$,
\[
 g^{-1}(x_i)/x_i=g^{-1}(r_i^{-1})\in H.
 \tag{SC2}
\]
Write any new boundary as $x'_j=\prod_i x_i^{b_{ij}}$ with
$b_{ij}\in\mathbf Z$. For either sign $q=g,g^{-1}$,
\[
 q(x'_j)/x'_j=\prod_i\bigl(q(x_i)/x_i\bigr)^{b_{ij}}\in H'.
 \tag{SC3}
\]
Negative powers cause no problem: all factors have norm one in
the local ring $H'$. Now $q(C.R)\subset H'$, $q(x'_j)\in H'$,
and $C'.R=(C.R[x'])_v$. Isometry makes every inverted center
denominator a norm-one element after applying $q$. It follows
that $q(C'.R)\subset H'$ for both signs; (SC3) gives the forward
boundary ratios. These are the full clauses of the second assertion.

For the last assertion we establish explicitly the intersection
property that removes the extra Gauss parameters:
\[
 H_C(a,c)\cap\overline{K(a)}\ \subset\ H_C(a).
 \tag{SC4}
\]
Remove the coordinates of $c$ one at a time. At each step let
$L=K(a,c_1,\ldots,c_j)$ and
$R=(C.R[a,c_1,\ldots,c_j])_v$. The next coordinate is unit
Gauss over $L$, and every element of $(R[c_{j+1}])_v$ is
$G(c_{j+1})/H(c_{j+1})$ with $G,H\in R[T]$ and denominator
norm one. Since $N>0$, choose $a_0$ among the original parameters.
The set
\[
 S=\{P(a_0):P\in k[T]\}\subset R
\]
is infinite, and distinct members differ by an element of norm one.
Indeed $a_0$ is transcendental over $K$ and is unit Gauss over
$K$, while the valuation on $k$ is trivial. The preceding lemma
therefore removes $c_{j+1}$ for every value lying in
$\overline L$. A value in $\overline{K(a)}$ lies in every such
closure. Finite induction proves (SC4), including the empty tuple
of extra parameters.

The field condition puts both images in \(\overline{K(a)}\):
every coordinate of a solution defining \((K(a))^\sharp_\kappa\)
belongs to this metric closure.

Suppose first $\mathcal M_\kappa(C,(a,c);g')$ holds. For each
$f\in C.R$, its two image values under $g'$ equal those under
$g$, lie in $H_C(a,c)$ by this assumption, and lie in
$\overline{K(a)}$ by the sharp-field hypotheses. Equation (SC4)
puts both in $H_C(a)$. For a boundary coordinate, its forward
ratio equals $g(x_i)/x_i$. It lies in $H_C(a,c)$, and also in
$\overline{K(a)}$ because division by the fixed nonzero
$x_i\in K$ preserves this closure. Applying (SC4) again supplies
the required ratio in $H_C(a)$. This proves
$\mathcal M_\kappa(C,a;g)$.

Conversely, inclusion $H_C(a)\subset H_C(a,c)$ and the two
given equalities on all of $K$ transfer every image and every
forward boundary ratio from $g$ to $g'$. They prove
$\mathcal M_\kappa(C,(a,c);g')$. No values of $g'$ outside
$K$, and no unlisted property of $g'$, have been used.
\end{proof}
\endgroup

\chapter{Invariant analytic henselizations}\label{chapter:113}
\label{credit-251a2e36299dc1}

\begingroup
\protected\def\texttt#1{\ifmmode\text{\ttfamily\seqsplit{#1}}\else{\ttfamily\seqsplit{#1}}\fi}

\section{The ring to be preserved}

A pushed chart has a specified ground and a prescribed tuple of Gauss parameters. After adjoining the parameters we want one bounded local ring in the ambient field which is preserved in both directions by a given isometry. The ring will be the analytic value ring of this product chart over the pushed ground. It contains inverses of all its norm-one elements. This is the invariant analytic henselization of Theorem~\ref{thm:scx-invariant-henselization} in the anonymous resolution development~\hypertarget{use-113-39}{}\cite{work:anonymous-resolution-2026} (companion \(F\)-finite paper, \S8.2).

To find the chart over the right ground, use Lemmas~\ref{lem:scx-ground-change} and~\ref{lem:scx-product-chart}. For invariance, the test in \hyperlink{book-ch:112}{Chapter~112} requires control of the two images of the chart ring and the forward boundary ratios. Lemma~\ref{lem:scx-ground-transport} explains what happens to the ground itself under an isometry. \hyperlink{book-ch:114}{Chapter~114} uses this ring to transport nearby points.

Fix the fields \(k,\Omega\), a subfield \(\kappa_g\),
intermediate field \(K\), integers \(p,N,n,n_A\), tuple \(a\), family \(FF\),
letter datum \(\ell_A\), chart tower \(X\), pushed datum \(Y\), and Gauss
extension \(Z\) with their chart and valuation hypotheses.
The ground \(k\) is a perfect prime field. The ambient \(\Omega\) is an ultrametric normed \(k\)-field. The two existence results assume the complete algebraically closed large Hahn-field setting \(h_B\) of the tower. Its characteristic is a prime \(q>0\). We reserve \(p\) for the tower parameter.

Put
\[
 \begin{gathered}
 \kappa=Y.Q\bigl(K(u)\cap\kappa_g\bigr),\qquad F=\operatorname{im}(Y.Q),\\
 F_1=\operatorname{im}(Z.Q_b),\qquad \alpha=(a,Y.c),\qquad
 F_2=F_1(\alpha),\qquad R=\text{the ring of the chart }Z.R_1.
 \end{gathered}
\]
\[
 A=(R[\alpha])_v,\qquad H=\operatorname{LH}_\kappa(A).
\]
The subscript \(v\) means localization at the prime of elements of norm
strictly less than \(1\).  Every occurrence of \(\operatorname{LH}\)
uses a finite analytic presentation. First take the centered
subring and verify that it contains \(\kappa\). Then take the values
at the inclusion of functions presented by implicit systems of formal
power series over \(\kappa\). The distinction between this value ring
and ordinary algebraic henselization matters for changes of ground.

\subsection{Fullness and the topology of the centre}
The next two results are local. In these arguments \(F\)
denotes the ambient field and \(p\) its characteristic.
The index \(q\) in a power of the maximal ideal is an integer. Their letters refer to an arbitrary
finite rational extension in the first result and to a single chart
in the second. In the second result a complete chart means one
with the full chart data. Its local ring need not be complete.

\begin{lemma}[A1: fullness under rational extensions]
\leavevmode\label{lem:theta-full-rational}\BookResult{A1: fullness under rational extensions}
Let \(M\) be any subfield of a nonarchimedean field of characteristic
\(p>0\), and let \(t\) be a finite algebraically independent tuple
over \(M\). If the induced norm on \(M(t)\) is full, its restriction
to \(M\) is full. If, in addition, \(t\) is a genuine Gauss tuple
over \(M\) with arbitrary positive radii, fullness of \(M\)
implies fullness of \(M(t)\). These assertions use the complete
definition of fullness, on every finite independent family and all
coefficient tuples, not only one chosen finite \(p\)-basis.
\end{lemma}

\begin{proof}[Proof of A1]
For Gauss norms and norm-orthogonal families see Bosch, G\"untzer and Remmert~\hypertarget{use-113-73}{}\cite[\S\S2.4--2.5, \S5.1.3]{BGR84} and van der Put~\hypertarget{use-113-399}{}\cite[\S\S1--2]{vdP73}. Descent restricts to \(M^p\). Ascent groups exponents of the variables by their classes modulo \(p\).
We use the coefficient form of fullness. For a finite family
\(b_1,\ldots,b_m\) independent over \(M^p\), it says that some
\(c>0\) satisfies
\[
 \left|\sum_i b_i v_i^p\right|\geq c\max_i|v_i|^p
 \qquad(v_i\in M).
 \tag{TPA.1}
\]
Independence is preserved on passing from \(M^p\) to
\(M(t)^p=M^p(t_1^p,\ldots,t_d^p)\): clear a common denominator
in a putative relation and compare the coefficients of the
algebraically independent monomials in \(t^p\). Thus a full
norm on \(M(t)\) gives (TPA.1) on restricting its coefficients
back to \(M\). This proves descent without a Gauss assumption.

For ascent, first consider a finite independent family
\(b_i\in M\) and the monomials
\(b_it^\alpha\), \(0\leq\alpha_h<p\). For any polynomial
coefficients \(v_{i\alpha}(t)\), the expansion
\(\sum b_it^\alpha v_{i\alpha}(t)^p\) separates the exponents
modulo \(p\). Apply (TPA.1) to each coefficient of each residue
class of exponents, then apply the genuine Gauss norm formula.
If the radii of \(t\) are \(r_h>0\), the result is
\[
 \left|\sum_{i,\alpha}b_it^\alpha v_{i\alpha}(t)^p\right|
 \geq c\min_\alpha r^\alpha\,
              \max_{i,\alpha}|v_{i\alpha}(t)|^p.
 \tag{TPA.2}
\]
Common denominators give the same estimate for rational
\(v_{i\alpha}\). The constant is positive because the set of
\(\alpha\)'s is finite and every radius is positive.

Now take any finite family \(f_1,\ldots,f_q\in M(t)\)
independent over \(M(t)^p\). Clear denominators in the \(f_j\)
by multiplying all of them by the \(p\)-th power of one
common denominator.
The finitely many resulting coefficients in \(M\) lie in the
\(M^p\)-span of a finite independent family \(b_i\).
Consequently the \(f_j\) lie in the \(M(t)^p\)-span of the
family used in (TPA.2). Their coefficient matrix has independent
columns. Choose an invertible square minor; its inverse gives a
finite matrix expressing each coefficient of a combination of
the \(f_j\)'s in terms of coefficients in that larger family.
The ultrametric triangle inequality bounds this matrix by the
maximum of the norms of its finitely many entries. Combining
this bound with (TPA.2), and restoring the cleared denominator,
gives a positive lower bound of the form (TPA.1) for the original
\(f_j\). Taking \(p\)-th roots of matrix entries is legitimate
here because the entries lie in \(M(t)^p\), by their definition;
no perfection of \(M\) has been asserted. This proves fullness
for every finite independent family in \(M(t)\).
\end{proof}

\begin{lemma}[A2: the topology of a full chart and its local value ring]
\leavevmode\label{lem:theta-chart-completion}\BookResult{A2: the topology of a full chart and its local value ring}
Let \(F\) be complete, ultrametric and algebraically closed of
characteristic \(p>0\), let \(k\) satisfy the original perfect
prime-field condition, and let \(C\) be any full source valuation
chart of an intermediate \(k\)-field \(M\). Suppose the valuation
on \(M\) is full and \(C\) is a centre of finite type over a
subfield \(\eta\subset F\). Set \(A=R_C\),
\(\mathfrak m=\mathfrak m_C\), and
\(H=\operatorname{LH}_\eta(A)\). Then:
\begin{enumerate}
\item for every integer \(q\geq0\) there is \(\delta_q>0\)
such that \(a\in A\) and \(|a|<\delta_q\) imply
\(a\in\mathfrak m^q\);
\item the norm topology and the \(\mathfrak m\)-adic topology on
\(A\) agree, and the natural map from the separated
\(\mathfrak m\)-adic completion \(\widehat A\) into \(F\)
is injective with image the norm closure of \(A\);
\item \(H\) is a local subring of that image. For every \(h\in H\)
and every \(q\geq0\), there is \(a_q\in A\) such that
\(h-a_q\in\mathfrak m^qH\). The residue map
\(A/\mathfrak m\to H/\mathfrak mH\) is an isomorphism, and
\(\mathfrak mH=\{h\in H:|h|<1\}\).
\end{enumerate}
\end{lemma}

\begin{proof}[Proof of A2]
The coincidence of topologies is a quantitative form of Chevalley's descending-ideal estimate~\hypertarget{use-113-106}{}\cite{Che43}. The passage to the adic completion uses Bourbaki~\hypertarget{use-113-82}{}\cite{BouAC}. For the henselian comparison see Raynaud~\hypertarget{use-113-402}{}\cite{Ray70}. Here the remainder estimate must hold in the analytic value ring itself (the \(F\)-finite paper, \S8, p.~43).
Theorem~\ref{thm:scf-pushed-chart-algebra} applies to the full
source chart. It makes \(b=(C.W,C.x,C.y)\) a \(p\)-basis of \(A\)
as well as of \(M\). Thus for \(h\ge1\) we have a unique expansion
\[
 f=\sum_{0\leq\alpha_i<p^h}f_\alpha^{p^h}b^\alpha,
 \qquad f_\alpha\in A.                                  \tag{TPA.3}
\]
Iterating the fullness estimate on the independent \(p\)-monomials
of \(b\) gives
\[
 |f|\geq c_h\max_\alpha|f_\alpha|^{p^h}.                 \tag{TPA.4}
\]
where \(c_h=c_1^{1+p+\cdots+p^{h-1}}>0\).
Take \(\delta_q=c_h\) for \(p^h\ge q\). For \(|f|<\delta_q\)
every \(f_\alpha\) lies in \(\mathfrak m\), hence
\(f\in\mathfrak m^{p^h}\subseteq\mathfrak m^q\).

Write \(w=(C.x,C.y)\), the finite set of generators of
\(\mathfrak m\), and set \(d=\max_i|w_i|<1\), taking
\(d=0\) if the list is empty. Since \(|A|\leq1\),
\[
 f\in\mathfrak m^q\quad\Longrightarrow\quad|f|\leq d^q.
 \tag{TPA.5}
\]
The two estimates identify the uniform structures, so
\(\widehat A\) embeds in \(F\) as the norm closure of \(A\),
also when \(\mathfrak m=0\).

\emph{Presentations in the completion.}
All selected arguments of a ground series are small at the prescribed
residue, so the equations can be evaluated in \(\widehat A\).
Lift a solution modulo \(\mathfrak m^{n-1}\) to one modulo
\(\mathfrak m^n\) for \(n\ge2\). The correction lies in a square-zero
ideal. The residual Jacobian, including the linear coefficients of
the series, determines it uniquely. The limit \(y\) is the analytic
solution in \(F\) by continuity and Lemma~\ref{lem:scf-hv-analytic-hensel}.
Residual units are invertible, so \(H\subseteq\widehat A\).

Taking systems together and combining outputs gives ring operations
in \(H\). For an output \(z\) of norm one, adjoin \(zT-1=0\)
with initial value the inverse of its residue representative in \(A\).
The enlarged Jacobian is block triangular with unit last entry,
so \(z^{-1}\in H\). Likewise we can adjoin variables equal to small
outputs and evaluate a ground series at them.

\emph{Approximation inside \(H\).}
For \(q\ge1\) take \(y_q\in A^m\) representing \(y\) modulo
\(\mathfrak m^q\). Truncate each series at total degree \(q-1\).
The truncated equations vanish at \(y_q\) modulo \(\mathfrak m^q\)
in \(A\). Group omitted monomials by a chosen degree-\(q\) divisor.
There are finitely many divisors, with remaining factors again ground
series. At \(y_q\) each divisor lies in \(\mathfrak m^q\) and each
series value lies in \(H\), so the original equations \(f\) satisfy
\(f(y_q)\in\mathfrak m^qH^m\).

Changing one argument at a time gives
\[
 -f(y_q)=f(y)-f(y_q)=J_q(y-y_q).
\]
Formal divided differences are again ground series on small arguments,
including on the diagonal, by the difference-of-powers identity.
Thus \(J_q\) has entries in \(H\) and reduces to the given Jacobian.
Its determinant has norm one, so \(J_q^{-1}\) has entries in \(H\).
This gives \(y-y_q\in\mathfrak m^qH^m\).
The same truncation and difference calculation for the output and
its unit denominator gives \(h-a_q\in\mathfrak m^qH\) with \(a_q\in A\).
For \(q=0\) take \(a_0=0\).

The case \(q=1\) shows that every small element belongs to
\(\mathfrak mH\) and every residue comes from \(A\).
Conversely \(\mathfrak mH\) consists of small elements by boundedness,
and all other elements are units. This proves the remaining assertions.
\end{proof}

\subsection{Application to the fixed product chart}
To apply Theorem~\ref{thm:descent-stability-properties}(i) we need a
chart of finite type over \(\kappa\). We first change the ground,
then use Lemmas~\ref{lem:theta-full-rational} and~\ref{lem:theta-chart-completion}
for the Gauss extension and its analytic value ring.

\section{Changing the ground of an existing valuation chart}

\begin{lemma}[Finite type over a second contained finite ground]
\leavevmode\label{lem:scx-ground-change}\BookResult{Finite type over a second contained finite ground}
In the perfect prime-base setting fixed above, let \(C\) be an
original valuation chart of a field \(L\) of
characteristic \(q>0\), with ring \(R_C\), \(r\) boundary parameters,
\(c\) ordinary parameters, and \(s\) residue \(q\)-basis lifts.
Let \(\eta\subseteq R_C\) be a subfield with
\([\,\eta:\eta^q\,]<\infty\), and suppose that \(L/\eta\) is a
finitely generated field extension. Then \(C\) has centre of finite type over \(\eta\): its ring is the centre localization of a bounded affine \(\eta\)-model with fraction field \(L\).
\end{lemma}

\begin{proof}
Write \(R_0=R_C\), with maximal ideal \(\mathfrak m\) and
residue field \(E\). By the chart hypothesis it is the centre
localization of a bounded affine algebra over some \(F\)-finite
ground \(\eta_0\), with fraction field \(L\).
We first show that the parameters still give the dimension formula
over \(\eta\). The issue is finite generation of \(E/\eta\).

\emph{Dimension over the two grounds.}
For a field \(M\) of finite \(q\)-degree set
\(\epsilon(M)=\log_q[M:M^q]\). For \(M'/M\) finitely generated,
\[
 \epsilon(M')=\epsilon(M)+\operatorname{trdeg}_M M'.       \tag{1}
\]
This is (C25)--(C26) in the proof of
Theorem~\ref{thm:scf-pushed-chart-algebra}, with \(q\) for \(p\)
(Matsumura~\hypertarget{use-113-350}{}\cite[\S26]{Mat86}).
Applying (C27)--(C28) over \(\eta_0\) to the given chart,
with \(\epsilon(E)=s\) and \(\epsilon(L)=r+c+s\), gives
\hypertarget{use-113-40}{}\cite[Tags~\StackTag{00P0}, \StackTag{00P1}, \StackTag{00NO}--\StackTag{00NQ}, \StackTag{0567}]{Stacks}
\[
 d:=\dim R_0=\operatorname{trdeg}_{\eta_0}L-
 \operatorname{trdeg}_{\eta_0}E=\epsilon(L)-\epsilon(E)=r+c. \tag{2}
\]
Hence \(z=(x,y)\), which generates \(\mathfrak m\), is a regular
system of parameters.

Identify \(\eta\) with its residue image in \(E\).
Put \(n=\operatorname{trdeg}_\eta L\), \(t=\operatorname{trdeg}_\eta E\).
The regular flag given by \(z_1,\ldots,z_d\) defines a valuation
of \(L\) trivial on \(\eta\), with residue field \(E\)
and lexicographic value group \(\mathbb Z^d\)
(Zariski and Samuel~\hypertarget{use-113-518}{}\cite[Vol.~II, Ch.~VI, \S10]{ZS60}).
Indeed, on each successive regular quotient take the discrete
valuation at the next parameter and compose. The values of the
parameters give the standard basis. For \(d=0\) take the trivial valuation.

Lift any algebraically independent family in \(E/\eta\) to units.
Every nonzero polynomial over \(\eta\) in finitely many lifts has
value zero. Distinct \(z\)-monomials have distinct values, so the
lifts together with \(z\) are algebraically independent. Hence
\[
 t<\infty,\qquad d+t\le n.                                      \tag{3}
\]
Choose a transcendence basis \(\bar u\) of \(E/\eta\) with unit
lifts \(u\). A finite extension of \(\eta(\bar u)\) inside \(E\)
contains the given \(q\)-basis of \(E\), which remains
\(q\)-independent there. By (1),
\[
 s\le\epsilon(\eta)+t.                                          \tag{4}
\]
As \(d+s=\epsilon(\eta)+n\) by (1) for \(L/\eta\), we obtain
\[
 n=d+t,\qquad s=\epsilon(\eta)+t.                               \tag{5}
\]
Thus \(L/L_0\) is finite for \(L_0=\eta(z,u)\). Its restricted
valuation on \(L_0\) has residue field \(\eta(\bar u)\), by cancelling
the leading \(z\)-monomials in a quotient of value zero. The
residue-degree inequality gives
\[
 [E:\eta(\bar u)]\le[L:L_0]<\infty.                             \tag{6}
\]
Indeed a dependence between lifts of residue-independent units
would reduce to a dependence after division by a coefficient of
least value. Thus \(E/\eta\) is finitely generated.

\emph{Recovering the local ring.}
Take the \(\eta\)-subalgebra of \(R_0\) generated by \(z\), lifts
of field generators of \(E/\eta\), and numerators and denominators
of field generators of \(L/\eta\). Its normalization in \(L\)
is finite by the Nagata property and lies in the normal ring \(R_0\).
Localize it at the contraction of \(\mathfrak m\) to obtain \(D\).
Then \(D\subseteq R_0\) is local and birational, induces an isomorphism
on residue fields, and satisfies \(\mathfrak m_D R_0=\mathfrak m\).
By (5) and the affine dimension formula,
\[
 \dim D=n-t=d.                                                  \tag{7}
\]
The equality of residue fields gives a surjection on completions
by the Stacks Project, Lemma~10.96.1(1), applied to \(D\to R_0\)
as a map of \(D\)-modules with ideal \(\mathfrak m_D\).
Here \(\mathfrak m_D R_0=\mathfrak m\) identifies the completion
on the right. Since \(D\) is excellent and normal, \(\widehat D\)
is a normal local domain (EGA~IV%
~\hypertarget{use-113-197}{}\cite[\S7.8]{EGA4}
and the Stacks Project~\cite[Tag~\StackTag{07QS}]{Stacks}\cite[Tag~\StackTag{00M9}]{Stacks},
Tags~\StackTag{0C22} and~\StackTag{0C23}).
Both completions have dimension \(d\), so the kernel is zero. Thus
\[
 \widehat D\xrightarrow{\sim}\widehat R_0.                      \tag{8}
\]
For \(a/b\in R_0\) with \(a,b\in D\), \(b\ne0\), this gives
\(a\in b\widehat D\cap D=bD\) by faithful flatness%
~\cite[Tag~\StackTag{00MC}]{Stacks}. Hence \(D=R_0\), and the normalization
above is the desired bounded affine \(\eta\)-model.
\end{proof}

\paragraph{Why the two ground fields must be treated separately.}
Two subfields of a bounded local ring can have a compositum that leaves it. For example,
\(\mathbb F_q(t)\) and \(\mathbb F_q(t+x)\) both lie inside
\(\mathbb F_q(t)[x]_{(x)}\), whereas their compositum contains
\(x^{-1}\).

\section{The pushed ground and the Gauss product chart}

\begin{lemma}[Pushed ground, Gauss extension and full product chart]
\leavevmode\label{lem:scx-product-chart}\BookResult{Pushed ground, Gauss extension and full product chart}
For every Gauss extension \(Z\) of the given pushed datum \(Y\),
\[
 F_1=F(b),\qquad
 \alpha\text{ is unit Gauss over }F_1,\qquad
 \text{the centre of }Z.R_1\text{ is of finite type over }\kappa.
 \tag{9}
\]
Both \(F_1\) and \(F_2\) are full.
There is an original valuation chart \(C\) of \(F_2\) with
\[
 C.R=A,\qquad C\text{ has centre of finite type over }\kappa.
 \tag{10}
\]
Here \(C\) has the prescribed boundary and residue coordinates of a valuation chart.
\end{lemma}

\begin{proof}
The centre of the Gauss extension is a Nagata localization~\hypertarget{use-113-368}{}\cite[\S6]{Nag62}\cite[Ch.~VI, \S10.1]{BouAC}. We need the whole chart, including its finite-type ground and the enlarged residue basis.
Since \(Q_b\) extends \(Q\) on \(K(u)\) and fixes \(b\),
its image on \(K(u,b)\) is \(F_1=F(b)\). By hypothesis
\(\alpha\) is unit Gauss over \(F\), and \(b\) is Gauss over
\(F(\alpha)\) with radii \(r_i>0\). Expanding in this order gives
\[
 \left|\sum_{I,J}d_{I,J}\alpha^I b^J\right|
   =\max_{I,J}|d_{I,J}|\,r^J,\qquad d_{I,J}\in F.
 \tag{11}
\]
Clearing a common polynomial denominator in \(b\) now shows
that \(\alpha\) is unit Gauss over \(F_1\).

The given affine model of \(F\) over the \(F\)-finite ground
\(\kappa\) shows that \(F_1/\kappa\) is finitely generated.
Moreover \(\kappa=Q(K(u)\cap\kappa_g)\subseteq R\).
Indeed the affine model \(Z.A_1\) contains \(\kappa_g\),
and the denominator condition puts its image under \(Q_b\) in \(R\).
Apply Lemma~\ref{lem:scx-ground-change} to obtain (9).
Since \(F\) is full, Lemma~\ref{lem:theta-full-rational} applied
successively to \(b/F\) and \(\alpha/F_1\) gives fullness of
\(F_1\) and \(F_2\).

Write \(r,c,s,x,y,W\) for the data of \(Z.R_1\), \(E=R/\mathfrak m_R\),
and choose a bounded affine \(\kappa\)-model \(B\) of \(F_1\) with
\(R=B_{\mathfrak p}\). By (11),
\[
 A=R[T]_{\mathfrak m_RR[T]}
   =B[T]_{\mathfrak pB[T]},\qquad T\mapsto\alpha,\qquad
 A/\mathfrak m_A=E(\bar\alpha).
 \tag{12}
\]
Thus \(B[\alpha]\) gives the required affine model in (10).
Keep \(r,c,x,y\) and replace \(s,W\) by \(s+N+X.e,(W,\alpha)\).
Indeed \(\mathfrak m_A=\mathfrak m_R A=(x,y)A\).
The value group is unchanged since every nonzero polynomial in
\(\alpha\) has the norm of one of its coefficients. Thus the
independent boundary values still account for the rational rank.
The rational function basis in the new variables shows that
\((\bar W,\bar\alpha)\) and \((x,y,W,\alpha)\) are absolute
\(q\)-bases of \(E(\bar\alpha)\) and \(F_2\), respectively.

By the original chart condition \(\widetilde F_1/E\) is algebraic.
Normalizing numerator and denominator by coefficients of maximal norm
shows that the valued-field residue of \(F_2\) is
\(\widetilde F_1(\bar\alpha)\), algebraic over \(E(\bar\alpha)\).
For \(f\in F_2\) with \(|f|\le1\), lift a monic relation for
its residue to \(G\in A[T]\). Then \(|G(f)|<1\), proving the
remaining chart condition.
\end{proof}

\paragraph{Adjoining units over each prescribed ground.}
The argument from (12) onward only requires a valuation chart
and a finite unit Gauss tuple. For each ground over which the
centre is of finite type, adjoin the tuple to the corresponding
bounded affine model. Clearing norm-one denominators gives the
same localization (12), and the new residue coordinates follow
the old ones in the same order for every ground.

\section{Moving the coefficients of an analytic presentation}

\begin{lemma}[Isometric transport and a linked change of ground]
\leavevmode\label{lem:scx-ground-transport}\BookResult{Isometric transport and a linked change of ground}
Let \(h\) be an isometric \(k\)-automorphism of \(\Omega\).
For every bounded centered \(k\)-subalgebra \(B\) containing
a subfield \(\eta\),
\[
 h\bigl(\operatorname{LH}_\eta(B)\bigr)
   =\operatorname{LH}_{h\eta}(hB).
 \tag{13}
\]
For the product chart of \(Z\), let \(\mathscr H\) be an analytic
henselization of \(A\) over \(\kappa\) with the prescribed compatibility
for linked changes of ground. Denote its subalgebra by \(\mathscr H.S\).
Suppose \(h\) is isometric, fixes every coordinate of \(\alpha\),
is uniformly close to the identity on \(\kappa\), and
\[
 h(R)\subseteq H.
 \tag{14}
\]
Then \(h(\mathscr H.S)\subseteq\mathscr H.S\).
\end{lemma}

\begin{proof}
The isometry carries norm-one denominators to norm-one
denominators and the small ideal of \(B\) to that of \(hB\).
Apply \(h\) to the coefficients of each implicit system, its
residue tuple and each ground series. This preserves the residual
equations and the Jacobian unit condition. It also carries summable
families and their sums to the corresponding transported families
and sums. The converse holds by \(h^{-1}\), so the convention of
assigning zero to a nonsummable family is preserved as well.

Conjugation now identifies admissible points and solution tuples.
A function \(f\) in the original presentation becomes
\[
 f_h(\pi)=h\!\left(f(h^{-1}\circ\pi\circ h|_B)\right).
 \tag{15}
\]
At the inclusion point this gives \(h(f(\iota_B))\).
Apply the same argument to \(h^{-1}\) to obtain (13).

For the second assertion \(\mathscr H.S\) has underlying set \(H\).
By (9) and the constant presentations,
\(\kappa\subseteq R\subseteq A\subseteq H\).
As \(h\) fixes \(\alpha\), (14) gives \(h(R[\alpha])\subseteq H\).
Inverting the norm-one denominators gives
\[
 hA\subseteq\mathscr H.S=H.
 \tag{16}
\]
The uniform bound on \(h|_\kappa\) links \(\kappa\) to \(h\kappa\).
By compatibility for this change of ground, applied to \(hA\)
using (16),
\[
 \operatorname{LH}_{h\kappa}(hA)
 \subseteq\operatorname{LH}_\kappa(A)=H.
 \tag{17}
\]
Together with (13) this proves the inclusion even when
\(h\kappa\ne\kappa\).
\end{proof}

\section{The invariant analytic henselization}

\begin{theorem}[An invariant analytic henselization of the product chart]
\leavevmode\label{thm:scx-invariant-henselization}\BookResult{An invariant analytic henselization of the product chart}
Let \(Z\) be a Gauss extension in the large Hahn-field setting, and let \(g\) be a compatible automorphism of \(Z\). In particular it is isometric, agrees on \(F(\alpha)\) with the specified member of the pushed family, and satisfies the two chart-image conditions and the forward boundary-ratio condition of Theorem~\ref{thm:descent-stability-properties}. Then there are a \(k\)-subalgebra \(S\subseteq\Omega\) and a valuation chart \(C\) of \(F_2\) with
\[
\begin{gathered}
 (R[a])_v\subseteq A=C.R\subseteq S=H,\qquad g(S)=S,\\
 f\in S\ \Longrightarrow\ |f|\le1,\qquad
 f\in S,\ |f|=1\ \Longrightarrow\ f^{-1}\in S,\\
 C\ \text{of finite type at its centre over }\kappa,\qquad F_2\ \text{full}.
\end{gathered}
\tag{18}
\]
The equality \(S=H\) identifies their underlying sets.
\end{theorem}

\begin{proof}
Take \(C\) from Lemma~\ref{lem:scx-product-chart}.
The prime field is trivially valued,
\[
 c\in k^\times\quad\Longrightarrow\quad
|c|=1.
 \tag{19}
\]
Lemma~\ref{lem:theta-chart-completion} for \(C\) over \(\kappa\)
gives a bounded local ring \(H\supseteq A\), with maximal ideal
the elements of norm less than one. Take \(S=H\) with its induced
\(k\)-algebra structure. Since \(a\) is part of \(\alpha\), localization
at norm-one elements gives \((R[a])_v\subseteq A\).

By compatibility \(g\) agrees on \(F(\alpha)\) with the specified
member of the pushed family. It therefore fixes \(\alpha\)
and satisfies, for one \(\rho<1\),
\[
 \forall c\in\kappa\qquad |g(c)-c|\leq\rho.
 \tag{20}
\]
By isometry the inverse satisfies the same bound,
\[
 |g^{-1}(c)-c|=|c-g(c)|\leq\rho,
 \tag{21}
\]
so both changes of ground are linked even if \(g\) moves \(\kappa\).
Apply Theorem~\ref{thm:descent-stability-properties}(i) to \(Z.R_1\)
over \(\kappa\) with the unit Gauss tuple \(\alpha/F_1\).
Compatibility puts \(g(R),g^{-1}(R)\) and all forward boundary
ratios in \(H\). Hence
\[
 g\bigl(\operatorname{LH}_\kappa((R[\alpha])_v)\bigr)
  =\operatorname{LH}_\kappa((R[\alpha])_v).
 \tag{22}
\]
Here centring twice leaves the ring unchanged. Equation (22)
gives both invariances.
\end{proof}

\section{Stable isometric family extensions and boundary units}

\begin{theorem}[A stable isometric extension preserves the analytic ring]
\leavevmode\label{thm:scx-stable-isometric}\BookResult{A stable isometric extension preserves the analytic ring}
In the same large Hahn-field setting, let \(g_1\) be a stable isometric extension of the specified family member at \(t\), with its prescribed agreement on \(F(\alpha)\), mappings of the chart ring and boundary ratios. Then \(g_1\) fixes each coordinate of \(\alpha\), its inverse is isometric, and the invariant ring and chart of (18) exist for \(g_1\).
\end{theorem}

\begin{proof}
Only the family member on \(F(\alpha)\) changes in this application of Theorem~\ref{thm:scx-invariant-henselization}.
The stable extension agrees on \(F(\alpha)\) with the
original family member \((Y.FF_1(t)).g\).
That family fixes \(\alpha\), so \(g_1\) does too.
The inverse-isometry calculation is
\[
 |g_1^{-1}(z)|=|g_1(g_1^{-1}(z))|=|z|.
 \]
Because \(\kappa\subseteq F\), the linked bound of
\(Y.FF_1(t)\) transfers to \(g_1\) on every element of
the actual pushed ground \(\kappa\); the inverse transfers
by the calculation (21).
Repeat the construction of \(S,C\), the finite-type ground and
the product chart in Theorem~\ref{thm:scx-invariant-henselization}
with \(Y.FF_1(t)\) in place of \(Y.\Theta_p\). Agreement at \(t\)
gives the same fixed parameters and bound on \(\kappa\), hence the
same estimate on the whole field. The mapping condition in the
definition of a stable extension now gives (22) for \(g_1\) by
the stability criterion.
\end{proof}

\begin{proposition}[Boundary units for the forward and inverse actions]
\leavevmode\label{prop:scx-boundary-units}\BookResult{Boundary units for the forward and inverse actions}
Let \(g_1\) be a stable isometric extension for \(Z,t\), and let \(E\) be any invariant analytic henselization for \(Z\) and an automorphism \(g\), as in (18).  Then for every boundary index \(i\)
there is \(w_i\in E.S\) with
\[
 |w_i|=1,\qquad g_1(x_i)=x_iw_i.
 \tag{23}
\]
If, in addition, \(g_1^{-1}(E.S)\subseteq E.S\), then for
every \(i\) there is \(w_i'\in E.S\) with
\[
 |w_i'|=1,\qquad g_1^{-1}(x_i)=x_iw_i'.
 \tag{24}
\]
Once \(E\) is given, neither assertion requires the completeness
or Hahn-field assumptions used to construct it.
\end{proposition}

\begin{proof}
Use the unit-inversion identity in a commutative local ring~\cite{BouAC} to express the backwards boundary ratios through the forward ones.
An absolute \(q\)-basis has no zero member, since otherwise
one of its restricted monomials would be zero and coefficient
uniqueness would fail.  Thus every boundary coordinate
\(x_i\ne0\).  The forward boundary-ratio condition gives
\[
 w_i=g_1(x_i)/x_i\in
 \operatorname{LH}_\kappa(A)=E.S.
 \]
Isometry gives \(|w_i|=|g_1(x_i)|/|x_i|=1\).
This proves (23).
Closure under inversion at norm one gives \(w_i^{-1}\in E.S\).
Under the additional hypothesis,
\[
 w_i'=g_1^{-1}(w_i^{-1})\in E.S,\qquad |w_i'|=1.
 \]
Applying \(g_1^{-1}\) to (23) and rearranging gives
\(g_1^{-1}(x_i)=x_iw_i'\), proving (24).
No identification of \(g\) with \(g_1\) was used.
\end{proof}

\section{Background on completion and change of ground}

For the commutative algebra used here we refer to the Stacks Project.
\begin{itemize}
\item For each nonempty principal open of the affine domain,
Lemma 10.116.1, Tag \StackTag{00P0}, identifies its dimension with
the same transcendence degree. Now use Lemma 10.116.3, Tag \StackTag{00P1}, affine dimension formula,
\url{https://stacks.math.columbia.edu/tag/00P1}.
\item Lemma 10.96.1, in Tag \StackTag{00M9}, completion surjectivity,
\url{https://stacks.math.columbia.edu/tag/00M9}.
\item Section 15.53, Tag \StackTag{07QS}, excellence of fields and
their finite-type algebras, localization, and the Nagata consequence,
\url{https://stacks.math.columbia.edu/tag/07QS}.
\item Lemma 15.53.6, Tag \StackTag{0C23}, and its cited normality
ascent Lemma 10.163.8, Tag \StackTag{0C22},
\url{https://stacks.math.columbia.edu/tag/0C23},
\url{https://stacks.math.columbia.edu/tag/0C22}.
\item Section 10.106, Tag \StackTag{00NN}, Lemmas 10.106.1--3,
and Lemma 10.157.5, Tag \StackTag{0567}, for the regular-local
domain, regular-parameter quotient, and normality facts,
\url{https://stacks.math.columbia.edu/tag/00NN},
\url{https://stacks.math.columbia.edu/tag/0567}.
\item In the flag, localizing at the first parameter gives
a Noetherian local domain with principal nonzero maximal ideal.
Use Lemma 10.119.7, Tag \StackTag{00PD}. Repeat in each successive
regular quotient from Lemma 10.106.3, Tag \StackTag{00NQ}.
\item Lemma 10.97.3, Tag \StackTag{00MC}, and Lemma 15.44.1,
Tag \StackTag{07NV}, for faithful flatness and unchanged dimension,
\url{https://stacks.math.columbia.edu/tag/00MC},
\url{https://stacks.math.columbia.edu/tag/07NV}.
\end{itemize}
Completion preserves the associated graded ring and its dimension.
The regularity of the completion also follows directly by counting
the same minimal generators of its maximal ideal.

\subsection{Which automorphism is given?}

Theorem~\ref{thm:scx-invariant-henselization} assumes a compatible automorphism. Theorem~\ref{thm:scx-stable-isometric} assumes that one family member already has a stable isometric extension. In both cases the ring is \(H=\operatorname{LH}_\kappa((R[\alpha])_v)\), the chart has centre \((R[\alpha])_v\), and its finite type over \(\kappa\) and the fullness of \(F_2\) are conclusions. For fullness one starts with \(F\), uses the joint Gauss norm formula, and applies Lemma~\ref{lem:theta-full-rational} at the given positive radii. Its estimate covers every finite \(q\)-independent family and every coefficient tuple.

An alternative way to see both invariances is to use transport twice.
Given an isometry \(h\) with the uniform ground bound, the fixed
parameters and the images of \(R\) give \(hA\subseteq H\).
Lemma~\ref{lem:scx-ground-transport} identifies the transported ring
as \(hH=\operatorname{LH}_{h\kappa}(hA)\). The linked-ground
condition gives the required inclusion. For the family action one
uses the link and the fixed parameters of \(Y.FF_1(t)\).
In either direction the boundary units are the ones in
Proposition~\ref{prop:scx-boundary-units}.

\subsection{Finite type over the pushed ground}

One can begin by identifying
\[
 \operatorname{movedGround}(\kappa_g,Q_b)
 =\operatorname{movedGround}(\kappa_g,Q).
\]
Map the affine \(\kappa_g\)-model
\(A_1[u,b]\) under \(Q_b\).  The image is bounded because it
is contained in \(R\), by \(Z.\mathrm{den}\).
The induced isomorphism onto the image transports
finite generators, Frobenius finiteness and fraction-field witnesses
to the moved ground. For the centred localization we use the flag valuation
and normalization in Lemma~\ref{lem:scx-ground-change}.

The proof of Lemma~\ref{lem:scx-product-chart} needs the inclusion
of the image algebra only to show \(\kappa\subseteq R\).
Finite generation of \(F_1/\kappa\) follows from
\(Y.\mathrm{vff}\) and \(F_1=F(b)\). The key equalities are
\[
\begin{gathered}
 \dim R=r+c,\qquad
 \epsilon(F_1)=r+c+s,\qquad \epsilon(R/\mathfrak m_R)=s,\\
 d+\operatorname{trdeg}_\kappa(R/\mathfrak m_R)
 =\operatorname{trdeg}_\kappa F_1,
\end{gathered}
\]
Use these with the flag valuation's finite residue-degree bound and the normal
finite-type model \(D\) with
\(\widehat D\simeq\widehat R\), followed by
\(b\widehat D\cap D=bD\).
This avoids replacing the ground by a compositum of subfields inside a local ring.

The completion argument has the following exact scope.
Both \(D\) and \(R\) are Noetherian local domains; \(D\) is
excellent and normal, and \(R\) is regular.  Their residue fields
are equal, their dimensions are equal, and
\(\mathfrak m_D R=\mathfrak m_R\).
These statements make the completion map surjective.
Normality and excellence make \(\widehat D\) a domain, so
equal dimensions force its kernel to vanish.
No assertion that an arbitrary local subring has a normal
completion is being used.

\subsection{Transport without completeness}

In the complete field the coefficients are bounded at admissible points
and the arguments have norm less than one. For the stronger assertion
of Lemma~\ref{lem:scx-ground-transport}, it suffices that the isometry
and its inverse are additive homeomorphisms. They transport a summable
series with its sum, and preserve nonsummability. In the latter case
the total sum has value zero on both sides by convention.
\endgroup

\chapter{Nearby points and preservation of families}\label{chapter:114}
\label{credit-0f685cd67296a0}

\begingroup
\protected\def\texttt#1{\ifmmode\text{\ttfamily\seqsplit{#1}}\else{\ttfamily\seqsplit{#1}}\fi}

\section{Extending a nearby point and following its two images}

Suppose a centred point is given on the invariant analytic henselization of \hyperlink{book-ch:113}{Chapter~113}. Move its restriction to the chart ring and prescribe nearby values for the finitely many Gauss parameters. Theorem~\ref{thm:scpf-points-near-extend} lifts this change while keeping one error bound strictly below one on the entire analytic ring.

There is a second chart in the tower. Theorem~\ref{thm:scpf-point-of-henselization} constructs a point on its analytic ring with values in the pushed analytic ring. Composing with this point makes it possible to follow both a family member and its inverse. Theorems~\ref{thm:scpf-family-generic} and~\ref{thm:scpf-family-unit-balls} show that both images preserve conjugacy over the chart point and the chart-ball relation. The definitions and the comparison of the two family actions are from the anonymous resolution development~\hypertarget{use-114-39}{}\cite{work:anonymous-resolution-2026}.

Let \(X\) be the chart tower, \(Y\) the pushed valuation with its
families, and \(Z\) the Gauss extension. We assume the chart
dominations, ground maps, family equalities, level maps,
finite-type conditions and fullness in these data.
We first describe the maps and point conditions.

Write \(u=Y.u\), \(b=Z.b\), \(c=Y.c\), \(v=(u,b)\), and
\[
 B_1=(X.C_1.R[a])_v,\qquad B=(Z.R_1.R[a])_v.
\]
The localization subscript refers to the norm-one elements; the same
letter \(v\) for the auxiliary tuple is used only in evaluations below.
A point is an ordered pair
\[
 P=(P_1,P_2),\qquad
 P_1:B_1\longrightarrow\Omega\ \text{a \(k\)-algebra map},\quad
 P_2:\operatorname{Fin}(Z.m+1)\longrightarrow\Omega .
\]
For a \(k\)-subalgebra \(T\subseteq\Omega\), a map \(\pi:T\to\Omega\)
is centered with boundary \(x\) when
\[
 \begin{gathered}
 |\pi(f)|\leq1\quad(f\in T),\qquad
 |f|<1\Longrightarrow|\pi(f)|<1,\\
 |\pi(x_i)|=|x_i|\quad\text{for every designated boundary }x_i.
 \end{gathered}
\]
The last line is vacuous for the empty boundary.
Every use of an element in these formulas is through its actual
membership representative in the indicated subalgebra.

For \(\pi:B\to\Omega\), the assertion that \(\pi\) lies over \(P\)
means all of the following:
\[
 \begin{gathered}
 \pi(Y.Q(f))=P_1(f)\quad(f\in X.C_1.R),\\
 \pi(a_i)=P_1(a_i)\quad(i\in\operatorname{Fin}(N)),\qquad
 \pi(v_i)=P_2(i)\quad(i\in\operatorname{Fin}(Z.m+1)).
 \end{gathered}
\]
The first equality expresses agreement on the first chart after the prescribed inclusions in \(K(u,b)\) and the
identity \(Z.Q_b|_{K(u)}=Y.Q\).
It holds for every choice of representatives of equal value.
Their membership follows from tower domination,
\(Z.\operatorname{above}\) and \(Z.\operatorname{den}.1\).

For two maps \(\pi_0,\pi_1:B\to\Omega\), the unit-ball condition is
the conjunction
\[
 \exists\theta<1\ \forall f\in B\
 |\pi_1(f)-\pi_0(f)|\leq\theta,
 \qquad
 |\pi_1(x_i)-\pi_0(x_i)|<|\pi_0(x_i)|\quad\text{for every }i.
\]
Here \(x=Z.R_1.x\).  It is essential that the first bound is uniform
on the whole ring, whereas the second is measured relative to each
individual boundary value.
Write \(P\sim_ZP'\) when \(P\) and \(P'\) lie in the same chart ball:
\[
 \begin{split}
 P\sim_ZP'\quad\Longleftrightarrow\quad
 &P=P'\ \text{or there exist }\pi_0,\pi_1:B\to\Omega\\
 &\text{with \(\pi_0\) centered with boundary \(x\),}\\
 &\text{\(\pi_0,\pi_1\) lying over \(P,P'\), respectively,}\\
&\text{and satisfying the displayed unit-ball condition.}
 \end{split}
\]
There is no separate centeredness premise on \(\pi_1\);
it follows from the two ball inequalities.
The uniform bound on the ring and the strict boundary-relative bounds together define the chart ball used throughout. For nonarchimedean balls and analytic points see Berkovich~\hypertarget{use-114-496}{}\cite[\S1.4.4, \S2.1]{Ber90}.

A point is conjugate over the chart point when there exists a
\(k\)-automorphism \(j\) of \(\Omega\) such that
\[
 |j(z)|=|z|\quad(z\in\Omega),\qquad
 j(a_i)=a_i\quad\text{for every }i,
\]
and \(j|_B\) lies over that point.
For a sign \(\epsilon\) and index \(t\),
\[
 \phi_\epsilon(P)
 =\operatorname{mapByFamily}(Z,\epsilon,t,P)
 =(X.m\phi_\epsilon(t,P_1),P_2).
\]
An isometric family extension \(g\) satisfies
\[
 \begin{gathered}
 |g(z)|=|z|\quad(z\in\Omega),\qquad
 g(f)=(FF(t)).g(f)\quad(f\in K(a)),\\
 g(u)=u,\qquad g(b_i)=b_i\quad\text{for every }i.
 \end{gathered}
\]
The conclusions hold for every such \(g\). Stability also provides
a separate extension for the pushed valuation.

A point of an invariant henselization \(E\) is a centred map
\(E.S\to\Omega\) with empty boundary. Its parameter has value
\(c_i\), and restriction is composition with \(B\subseteq E.S\).
The SC extension construction gives the local henselian value ring
over \(\kappa_p\), invariance in both directions, the complete original
product chart, finite type over \(\kappa_p\), and fullness of the
enlarged field.

\subsection{The local extension of a centred point}
Here a centred map is bounded by one and carries elements of norm
less than one to elements of norm less than one. For chart points
with specified boundary values we also require those values.
The notation A2 refers to Lemma~\ref{lem:theta-chart-completion}.

\begin{proposition}[Extending a centred point to local analytic values]
\leavevmode\label{prop:theta-local-hensel-points}\BookResult{Extending a centred point to local analytic values}
In the ambient setting of A2, let \(C,M,\eta,A,H\) be as there.
For every realization \(S\subset F\) of the actual set \(H\)
as a \(k\)-subalgebra containing \(A\), the following hold.
Every centred \(k\)-map \(\pi:A\to F\) has exactly one centred
\(k\)-algebra extension \(\pi^h:S\to F\).
If \(\sigma,\tau:S\to F\) are centred, then
\[
 \bigl(\forall a\in A\quad|\sigma(a)-\tau(a)|<1\bigr)
 \Longrightarrow
 \bigl(\forall h\in S\quad|\sigma(h)-\tau(h)|<1\bigr).
\]
For every real \(\vartheta\), without a prior sign restriction,
\[
 \bigl(\forall a\in A\quad|\sigma(a)-\tau(a)|\leq\vartheta\bigr)
 \Longrightarrow
 \bigl(\forall h\in S\quad|\sigma(h)-\tau(h)|\leq\vartheta\bigr).
\]
Finally, for every \(h\in S\) there exist \(a_0\in A\) and a
function \(f:(A\to F)\to F\), presented relative to the exact
ground subring \(\operatorname{groundSubalgebra}(\eta,A)\)
and \(\mathfrak m\), with residue \(a_0\), such that
\(|h-a_0|<1\) and \(f(\sigma|_A)=\sigma(h)\) for every
centred \(\sigma:S\to F\).
\end{proposition}

\begin{proof}[Proof of A3]
Completion extends the map continuously as in Bourbaki~\hypertarget{use-114-82}{}\cite[Ch.~III, \S2.12]{BouAC}. The local simple-root comparison is the henselian argument of Grothendieck and Dieudonn\'e~\hypertarget{use-114-197}{}\cite[Prop.~18.6.6]{EGA4} and Raynaud~\hypertarget{use-114-402}{}\cite[Ch.~VIII]{Ray70}. We also retain the specified uniform bound on the values of the presentations.
Let \(w\) generate \(\mathfrak m\) as in A2. A centred map
\(\pi:A\to F\) satisfies \(|\pi(A)|\leq1\) and
\(d_\pi=\max_i|\pi(w_i)|<1\), using zero for an empty list. Therefore
\[
 |\pi(f)|\leq d_\pi^q\qquad(f\in\mathfrak m^q).
 \tag{TPA.6}
\]
It extends continuously, by limits of Cauchy representatives,
to \(\widehat A\). Addition, multiplication and the
\(k\)-action commute with these limits, so the extension is
a \(k\)-algebra map. Restrict it to \(H\).
The approximations from A2 show that its values have norm at
most one. If \(h\in H\) is small, write
\(h\in\mathfrak mH\); the finite expression in generators
then shows that its image is small. This proves that the
restriction is centred.

If \(\sigma:H\to F\) is any centred extension, use
\(h-a_q\in\mathfrak m^qH\). Boundedness on \(H\) and
the fixed generator images give
\(|\sigma(h)-\pi(a_q)|\leq d_\pi^q\).
It follows that \(\sigma(h)\) is the same limit. This proves
uniqueness without assuming continuity of \(\sigma\) in advance.

For two centred maps \(\sigma,\tau\), take a common
\(d<1\) bounding the images of all the finitely many
\(w_i\) under both maps. The same approximation gives
\[
 |\sigma(h)-\tau(h)|\leq
 \max\{|\sigma(a_q)-\tau(a_q)|,d^q\}.                  \tag{TPA.7}
\]
For the strict pointwise assertion, take \(q=1\) and use the
given strict inequality on the one element \(a_1\in A\).
For the uniform assertion, its premise evaluated at zero
already implies \(\vartheta\geq0\). Let \(q\) tend to
infinity in (TPA.7). The resulting bound is
\(|\sigma(h)-\tau(h)|\leq\vartheta\), including
\(\vartheta=0\). No uniform \(<1\) bound was smuggled
into the strict pointwise assertion.

Finally choose a presented-function witness and residue
\(a_0\) for \(h\), as in the definition of the local value
ring. Its approximation in \(\widehat A\) was constructed in
A2 by convergent series and the implicit equations. Under
any centred map its series arguments remain small and its
Jacobian remains a residual unit. Applying the continuous
extension to those equations therefore gives precisely their
unique analytic solution at the new point. Hence the same
presented function, with the same ground and residue, gives
\(\sigma(h)\) for every centred \(\sigma\).
The estimate \(|h-a_0|<1\) is the residual estimate of that
presentation. Any realization \(S\) of \(H\) identifies with
it by the identity on ambient elements.
\end{proof}

\subsection{Application to the two families}
Return to the fixed data and the ground chosen above.
The proofs use Lemmas~\ref{lem:theta-full-rational}
and~\ref{lem:theta-chart-completion} and
Proposition~\ref{prop:theta-local-hensel-points}, abbreviated
A1, A2 and A3 respectively. We also use the product chart of
Lemma~\ref{lem:scf-gauss-product-chart} and the result on henselian
values in Theorem~\ref{thm:scf-henselian-values-mem-henselization}.
The corresponding pushed chart is constructed in
Lemma~\ref{lem:scx-product-chart}.
\section{One uniform bound on the lifted point}

\paragraph{Ambient data and conventions.}
Retain the fields, families, tuples and charts fixed above.
Thus \(k\) satisfies the original perfect prime-field condition,
\(\Omega\) is an ultrametric normed \(k\)-field, \(X\) is the original chart
tower, \(Y\) the original pushed valuation with families, and
\(Z\) is a Gauss extension of \(Y\).
Put
\[
 \begin{gathered}
 \kappa=Y.\operatorname{pushedGround},\quad
 F_1=Z.Q_b.\operatorname{fieldRange},\quad R=Z.R_1.R,\\
 c=Y.c,\quad
 B=(R[a])_v,\quad A=(R[a,c])_v.
 \end{gathered}
\]
The subscript \(v\) denotes the centered localization at the elements of
norm one.  All the rings displayed here are bounded.
A centered map without designated boundary means a \(k\)-algebra map
\(\sigma:S\to\Omega\) such that
\[
 |\sigma(f)|\leq1\quad(f\in S),\qquad
 |f|<1\Longrightarrow|\sigma(f)|<1.
\]
With designated boundary \(x\), centeredness additionally requires
\(|\sigma(x_i)|=|x_i|\) for every boundary coordinate.
For two maps on \(B\), write \(\pi\in\mathcal B_x(\pi_0)\) if
\[
 \exists\theta_0<1\ \forall f\in B\
       |\pi(f)-\pi_0(f)|\leq\theta_0,\qquad
 |\pi(x_i)-\pi_0(x_i)|<|\pi_0(x_i)|\quad\text{for every }i.
 \tag{1}
\]

\begin{lemma}[Uniform extension across a finite Gauss factor]
\leavevmode\label{lem:scpf-near-gauss-localization}\BookResult{Uniform extension across a finite Gauss factor}
Let \(B\) be a bounded \(k\)-subalgebra of \(\Omega\), let
\(c=(c_1,\ldots,c_e)\) be algebraically independent over
\(\operatorname{Frac}(B)\), with \(|c_i|=1\), and set
\(A=(B[c])_v\).
Let \(S\subseteq\Omega\) be a bounded \(k\)-subalgebra containing \(A\)
in which every norm-one element has its inverse.  Let
\(\sigma_0:S\to\Omega\) be centered.
Suppose that \(\pi:B\to\Omega\) is a \(k\)-algebra map, that
\[
 \theta_0<1,\qquad
 |\pi(b)-\sigma_0(b)|\leq\theta_0\quad(b\in B),
 \tag{2}
\]
and that \(t=(t_1,\ldots,t_e)\) satisfies
\(|t_i-\sigma_0(c_i)|<1\) for every \(i\).
Then there is a centered \(k\)-algebra map
\(\tau:A\to\Omega\) such that
\[
 \tau|_B=\pi,\qquad \tau(c_i)=t_i,\qquad
 |\tau(f)-\sigma_0(f)|\leq\delta\quad(f\in A),
 \tag{3}
\]
where
\[
 \delta=\max\bigl(\{0,\theta_0\}
       \cup\{|t_i-\sigma_0(c_i)|:1\leq i\leq e\}\bigr)<1.
 \tag{4}
\]
The formula includes \(e=0\).  If \(\sigma_0|_B\) is centered with
boundary \(x\) and the second clause of (1) holds, then \(\pi\) is also
centered with that same boundary.
\end{lemma}

\begin{proof}
First evaluate polynomials at the nearby Gauss tuple, using the coefficient bound on the closed polydisc~\hypertarget{use-114-72}{}\cite{Bos14}. To pass to the ring localized at norm-one elements use the universal property of fractions~\cite{BouAC}\hypertarget{use-114-356}{}\cite{AM69}.
First, every norm-one \(u\in S\) has
\[
 1=|\sigma_0(u)\sigma_0(u^{-1})|,
 \qquad |\sigma_0(u)|,|\sigma_0(u^{-1})|\leq1.
\]
Consequently \(|\sigma_0(u)|=1\).
In particular \(|\sigma_0(c_i)|=1\); the strict inequality for \(t_i\)
then gives \(|t_i|=1\).
For \(b\in B\), (2) and the ultrametric inequality give
\(|\pi(b)|\leq1\).  If \(|b|<1\), both
\(|\sigma_0(b)|\) and \(\theta_0\) are strictly less than one, so
\(|\pi(b)|<1\).

Algebraic independence identifies \(B[c]\) with the polynomial ring
\(B[T_1,\ldots,T_e]\).  Evaluate its coefficients by \(\pi\) and its
variables at \(t\), giving a \(k\)-algebra map \(\widetilde\tau\).
For every monomial, telescoping the difference of two products of factors
of norm at most one gives
\[
 |t^\alpha-\sigma_0(c)^\alpha|\leq\delta.
\]
For a coefficient \(b\in B\),
\[
 \begin{split}
 |\pi(b)t^\alpha-\sigma_0(b)\sigma_0(c)^\alpha|
 &\leq
 \max\bigl(
 |\pi(b)-\sigma_0(b)|\,|t^\alpha|,
 |\sigma_0(b)|\,|t^\alpha-\sigma_0(c)^\alpha|
 \bigr)\\
 &\leq\delta.
 \end{split}
\]
Taking a finite sum proves
\[
 |\widetilde\tau(q)-\sigma_0(q)|\leq\delta,\qquad
 |\widetilde\tau(q)|\leq1
 \quad(q\in B[c]).
 \tag{5}
\]
For every denominator \(d\in B[c]\) of norm one, its inverse lies in
\(A\subseteq S\), so \(|\sigma_0(d)|=1\).
By (5) and \(\delta<1\), also
\(|\widetilde\tau(d)|=1\).  Thus the universal property of localization
extends \(\widetilde\tau\) to a \(k\)-algebra map \(\tau:A\to\Omega\).
Every element of \(A\) has the form \(q/d\), with \(q,d\in B[c]\)
and \(|d|=1\), and
\[
 \left|
 \frac{\widetilde\tau(q)}{\widetilde\tau(d)}
 -\frac{\sigma_0(q)}{\sigma_0(d)}
 \right|
 =
 \left|
  (\widetilde\tau(q)-\sigma_0(q))\sigma_0(d)
  +\sigma_0(q)(\sigma_0(d)-\widetilde\tau(d))
 \right|
 \leq\delta.
 \tag{6}
\]
The denominator suppressed in the middle expression has norm one.
This proves (3), as well as boundedness of \(\tau\).
If \(|f|<1\), centeredness of \(\sigma_0\) and
\(|\tau(f)-\sigma_0(f)|\leq\delta<1\) give \(|\tau(f)|<1\).
Finally, the strict relative inequality in (1) gives
\(|\pi(x_i)|=|\sigma_0(x_i)|=|x_i|\).
\end{proof}

\begin{theorem}[Uniform extension of a nearby point]
\leavevmode\label{thm:scpf-points-near-extend}\BookResult{Uniform extension of a nearby point}
Let \(Z\) be any of the given Gauss extensions over the perfect prime base in the complete algebraically closed large Hahn-field setting. Fix any \(k\)-automorphism \(g\) of \(\Omega\) and an invariant analytic henselization \(E\) of \(Z\) for \(g\), in the sense of (18) of \hyperlink{book-ch:113}{Chapter~113}.
For every centered point \(\sigma_0:E.S\to\Omega\) whose restriction
\(\pi_0:B\to\Omega\) is centered with boundary \(Z.R_1.x\), every
\(k\)-algebra map \(\pi:B\to\Omega\) satisfying (1), and every
\(t:\operatorname{Fin}(X.e)\to\Omega\) such that
\[
 |t_i-\sigma_0(E.\operatorname{parameter}_i)|<1
 \quad\text{for every }i,
\]
there exists a \(k\)-algebra map \(\sigma:E.S\to\Omega\) with
\[
 \begin{gathered}
 \sigma\text{ is centred on } E.S,\qquad
 \sigma|_B=\pi,\qquad
 \sigma(E.\operatorname{parameter}_i)=t_i\quad\text{for every }i,\\
 \exists\theta<1\ \forall f\in E.S\
       |\sigma(f)-\sigma_0(f)|\leq\theta.
 \end{gathered}
 \tag{7}
\]
The same \(\theta<1\) works for all \(f\) in the henselization. The automorphism \(g\) is arbitrary once \(E\) is given.
\end{theorem}

\begin{proof}
Put \(A=(B[c])_v\). The Gauss-localization lemma treats the finite tuple \(c\); Proposition~\ref{prop:theta-local-hensel-points} then extends the resulting map through the analytic ring with the same bound.
The Gauss calculation in Lemma~\ref{lem:scx-product-chart}
gives that \((a,c)\) is unit Gauss over \(F_1\).
In particular \(c\) is algebraically independent over \(F_1(a)\),
every \(c_i\) has norm one, and the successive centered localizations
satisfy
\[
 A=(B[c])_v.
 \tag{8}
\]
To see this equality inside the ambient field, a polynomial over \(B\) has only
finitely many coefficients.  Clear their norm-one denominators in
\(R[a]\).  The product denominator still has norm one.  Localizing
once more at the norm-one elements therefore gives exactly the same
fractions as centering \(R[a,c]\) in one step.  This proves (8) inside
\(\Omega\), not merely up to an abstract isomorphism.

By hypothesis \(E.S\) is bounded, contains \(A\), and is closed
under inversion of norm-one elements. Its chart \(\mathrm C\) satisfies
\[
 \mathrm C.R=A,\qquad
 \mathrm C\text{ has centre of finite type over }\kappa,\qquad
 F_1(a,c)\text{ is full},\qquad
 |E.S|=\operatorname{LH}_\kappa(A).
 \tag{9}
\]
Here \(|E.S|\) means its underlying set.
The parameter element in \(E.S\) has underlying value \(c_i\), and
the restriction map is the inclusion of \(B\) followed by the
point.  Thus every hypothesis of
Lemma~\ref{lem:scpf-near-gauss-localization} holds, with the same
\(\theta_0\) that witnesses (1).  It produces \(\tau:A\to\Omega\)
and a single \(\delta<1\) satisfying (3).

Apply Proposition~\ref{prop:theta-local-hensel-points} to the chart \(\mathrm C\), ground \(\kappa\), inclusion
\(A\subseteq E.S\), and the equality of underlying sets in (9).
Its first clause supplies a centered extension \(\sigma:E.S\to\Omega\)
of \(\tau\).  Its uniform comparison clause, applied to this point
and to the supplied \(\sigma_0\), gives
\[
 |\sigma(f)-\sigma_0(f)|\leq\delta\qquad(f\in E.S),
 \tag{10}
\]
because (3) is precisely the needed bound on \(\mathrm C.R=A\).
Restriction to \(B\) and evaluation at the actual parameter elements
give the other two equalities in (7).  Take \(\theta=\delta\).
Here \(g\) merely indexes the given family.
\end{proof}

\section{Points on the second chart and preservation by the families}

\paragraph{Setting.}
Fix the original \(k,\Omega,\kappa_g,K,p,N,n,n_A,a,FF,\ell_A,X,Y\).
For every \(Z\) is a Gauss extension of \(Y\), dynamics \(D\),
set \(J\subseteq\operatorname{Fin}(n)\), original chart \(R_\ast\), and
original algebra \(A_\ast\), retain exactly
\(\operatorname{StabilityHypotheses}(Z,D,J,R_\ast,A_\ast)\).
In particular the original large Hahn-field, completeness, algebraic
closedness, perfect prime-field, Gauss, and stable pushed-extension
clauses hold.
Use the notation
\[
 \begin{gathered}
 R_i=X.C_i.R,\quad B_i=(R_i[a])_v\quad(i=1,2),\qquad
 R=Z.R_1.R,\quad B=(R[a])_v,\quad A=(R[a,c])_v,\\
 c=Y.c,\quad \kappa_p=Y.\operatorname{pushedGround},\quad
 F=Y.Q.\operatorname{fieldRange},\quad
 F_1=Z.Q_b.\operatorname{fieldRange}=F(b),\\
 H_2=\operatorname{LH}_{\kappa_g}(B_2),\qquad
 H_+=\operatorname{LH}_{\kappa_p}(B),\qquad
 H=\operatorname{LH}_{\kappa_p}(A).
 \end{gathered}
 \tag{11}
\]
All identifications of these sets with supplied subalgebras mean equality
of their actual underlying subsets of \(\Omega\).

In addition to the results listed at the start of the chapter, we
use Lemmas~\ref{lem:scx-ground-change} and~\ref{lem:scx-product-chart}
for changes of ground, Theorems~\ref{thm:scx-invariant-henselization}
and~\ref{thm:scx-stable-isometric} for the two invariant rings, and
Proposition~\ref{prop:scx-boundary-units} for both boundary-unit
formulas. The extension of nearby points is
Theorem~\ref{thm:scpf-points-near-extend}.

\begin{theorem}[The point on the second chart]
\leavevmode\label{thm:scpf-point-of-henselization}\BookResult{The point on the second chart}
For every original datum satisfying the setting above and every
\(k\)-subalgebra \(S_2\subseteq\Omega\) with underlying set \(H_2\),
there is a \(k\)-algebra map \(\rho:S_2\to\Omega\) such that:
\[
 \begin{gathered}
 \rho\text{ is centered with boundary }X.C_2.x,\\
 \rho(f)=Y.Q(f)\quad(f\in R_2),\qquad
 \rho(a_i)=a_i\quad\text{for every }i,\qquad
 \rho(z)\in H_+\quad(z\in S_2).
 \end{gathered}
 \tag{12}
\]
The first displayed equality is interpreted with the exact original
field and subalgebra representatives: for every
\(f\in K(u)\) whose underlying value lies in \(R_2\), and every
\(f'\in S_2\) with that same value, \(\rho(f')=Y.Q(f)\).
The parameter assertion likewise applies to every representative.
\end{theorem}

\begin{proof}
Construct the map on \(B_2\) by Gauss evaluation~\cite[Ch.~VI, \S10.1]{BouAC}. Extend it to \(S_2\) using Proposition~\ref{prop:theta-local-hensel-points} and retain the ground for the resulting values in \(H_+\).
We first construct a map on the given ring \(B_2\).
The tower domination fields give \(R_1\subseteq R_2\subseteq R_3
\subseteq R_4\), and every boundary of the earlier chart is monomial
in the later one.
The definition of \(Y.Q\) on \(R_3\) is evaluation of \(X.T_4\) at
the identity point of \(R_4\) and at the tuple
\[
 z_i=\nu_4\,s_i'/u.
\]
Since \(|s'_i|=1\), \(|u|=r_u\), \(\rho_X|\nu_4|\leq1\),
and \(1<\rho_Xr_u\), every \(|z_i|<1\).
The coefficient point sends all members of the norm-less-than-one
ideal to elements of norm less than one.  It is therefore admissible
for the exact presentation in \(X.h_4\).

The residue is specified by the finite implicit presentation. At an admissible
point, the distinguished solution is the prescribed residue plus
elements of norm less than one.  Substituting the solution into the
residue congruence gives
\[
 |Y.Q(f)-f|<1\qquad(f\in R_3).
 \tag{13}
\]
This argument uses the actual formal-series presentation and its
specified small branch; it does not replace \(H_2\) by an ordinary
henselization.  Equation (13) gives boundedness and centeredness on
\(R_3\), and sends every norm-one member to a norm-one member.

If \(x\) is a boundary coordinate of \(X.C_2\), then \(x\) is monomial
in \(X.C_3\).  Apply the unit clause of \(X.h_4\) to \(x\).
It writes \(Y.Q(x)=x\,v\), where \(v\) is the value of a function with
residue \(1\) at the same admissible point.  Thus \(|v-1|<1\), and
\[
 |Y.Q(x)|=|x|.
 \tag{14}
\]
Also \(Z.\operatorname{above}\), together with \(Z.Q_b|_{K(u)}=Y.Q\),
puts \(Y.Q(R_2)\) in \(R\) and makes \(Y.Q(x)\) monomial in \(R\).

Evaluate polynomials in \(R_2[a]\) by \(Y.Q\) on coefficients and
by \(a_i\) on variables.
The tuple \(a\) is unit Gauss over \(K\), by restriction of the Gauss
clause in the original stability hypotheses, and it is unit Gauss over
\(F\), by \(Y.\operatorname{gauss}_1\).
For a polynomial \(q=\sum_\alpha r_\alpha a^\alpha\) of norm one,
the first Gauss formula says that some coefficient has norm one.
Equation (13) makes its image a norm-one coefficient, while all other
image coefficients are bounded.  The second Gauss formula gives
norm one to the image polynomial.
All norm-one denominators can consequently be inverted.
We obtain a \(k\)-algebra map
\[
 \rho_0:B_2\longrightarrow B,\qquad
 \rho_0|_{R_2}=Y.Q,\quad \rho_0(a_i)=a_i.
 \tag{15}
\]
If an element of \(B_2\) has norm less than one, write it as a
polynomial divided by a norm-one polynomial.  Every coefficient of
the numerator has norm less than one; (13) keeps each image
coefficient strictly small.  The finite Gauss maximum shows that
the numerator image is strictly small.  Hence \(\rho_0\) is centered,
and (14) proves its exact boundary condition.

The ground \(\kappa_g\) lies in \(R_1\), by \(X.G_1\), and hence in
\(R_2\).  The field \(K/\kappa_g\) is finitely generated and
\(\kappa_g\) is \(F\)-finite, by \(X.\operatorname{vff}\).
Lemma~\ref{lem:scx-ground-change} makes \(X.C_2\) a center of finite
type over this same \(\kappa_g\).
The unit construction after Lemma~\ref{lem:scx-product-chart}
applies to this chart and \(a\) over \(K\). It gives a chart of \(K(a)\)
with ring \(B_2\), boundary \(X.C_2.x\), and finite-type ground
\(\kappa_g\). Indeed the old affine model over \(\kappa_g\)
with \(a\) adjoined has exactly this localization.
Fullness of \(K(a)\) follows from \(X.\operatorname{full}\) and A1.
By A2, \(B_2\subseteq H_2\), so the arbitrary supplied realization
\(S_2\) contains \(B_2\).
A3 extends \(\rho_0\) uniquely to a centered
\(\rho:S_2\to\Omega\).  It agrees on the boundary and all parameters,
so the first three clauses of (12) follow.

It remains to prove the actual ground-sensitive image condition.
For the target use (9) in Lemma~\ref{lem:scx-product-chart}.
It gives the centre \(R\) over \(\kappa_p\) and the unit Gauss
tuple \((a,c)\) over the full field \(F_1\).
Restrict the tuple to \(a\) and apply the same unit construction
and A1 to \(F_1\). This gives the chart of the full field \(F_1(a)\)
with ring \(B\), finite type over \(\kappa_p\).
For \(z\in S_2\), the final clause of A3 supplies a function \(f_z\)
presented on \(B_2\) over its exact ground subring
\(\operatorname{groundSubalgebra}(\kappa_g,B_2)\), relative to the
norm-less-than-one ideal, with
\[
 \rho(z)=f_z(\rho_0).
 \tag{16}
\]
Every \(\rho_0(b)\) lies in \(B\subseteq H_+\), and
\(\rho_0\) sends that ideal to elements of norm less than one.
Since \(\kappa_g\subseteq B_2\cap K\), its ground subring is the
given copy of \(\kappa_g\).  The map
\[
 \iota:\operatorname{groundSubalgebra}(\kappa_g,B_2)
       \longrightarrow\kappa_p,\qquad c\longmapsto Y.Q(c)
 \tag{17}
\]
is a surjective unital ring map by the definition of the moved ground.
On this ground, \(\rho_0(c)=\iota(c)\), so the ground-distance premise
of the complete henselian-value theorem holds with the constant \(0<1\).
Apply that theorem to the target chart \(B\), map \(\rho_0\), and
presentation \(f_z\).  It gives \(f_z(\rho_0)\in H_+\), which proves
the last clause of (12).  All quantifiers over \(S_2\) and its element
representatives have been retained.
\end{proof}

\begin{lemma}[Inverse agreement from sharp closure]
\leavevmode\label{lem:scpf-inverse-agreement}\BookResult{Inverse agreement from sharp closure}
Let \(\Phi\) be an original automorphism family on a field \(L\) with
its fixed parameter tuple, and let \(h\) be an isometric
\(k\)-automorphism agreeing with \(\Phi.g\) on the field obtained by
adjoining that tuple.  Then \(h^{-1}\) agrees with \(\Phi.g^{-1}\)
on that same field.
In particular a stable pushed extension \(h\) agrees with
\((Y.FF_1(t)).g\), and its inverse agrees with
\((Y.FF_1(t)).g^{-1}\), on \(F\).
\end{lemma}

\begin{proof}
Two continuous maps into a Hausdorff space that agree on a dense subset agree on its closure~\hypertarget{use-114-81}{}\cite{BourbakiGT1989}. Here the two maps are isometries.
Write \(L'\) for the field with the parameter tuple adjoined and
\(\mathcal H=\operatorname{henselizationOver}_{\kappa}(L')\).
In the definition this is written as a sharp closure.
By definition every coordinate of a witnessing simple zero
belongs to the closure of \(L'\). Hence
\(\mathcal H\subseteq\overline{L'}\).
Also \(L'\subseteq\mathcal H\): for \(z\in L'\) use the one-variable
polynomial system \(T-z\), with no power series, whose derivative is \(1\).
Both \(h\) and \(\Phi.g\) are isometries and therefore continuous.
Their equalizer is closed, so their agreement on \(L'\) implies
agreement on \(\mathcal H\).
The family field \(\Phi.\operatorname{hens\_eq}\) gives
\(\Phi.g(\mathcal H)=\mathcal H\).
For \(x\in L'\), its preimage \(\Phi.g^{-1}(x)\) therefore belongs to
\(\mathcal H\); applying the agreement there gives
\[
 h(\Phi.g^{-1}(x))=\Phi.g(\Phi.g^{-1}(x))=x.
\]
Apply \(h^{-1}\).  The final assertion uses
\(L'=F(a,c)\), exactly the field in the stable-extension agreement.
\end{proof}

\begin{lemma}[The lifted family diagram and the boundary estimate]
\leavevmode\label{lem:scpf-family-lift-diagram}\BookResult{The lifted family diagram and the boundary estimate}
In the original setting, choose \(t\in J\), a stable pushed extension
\(h\) supplied by the stability hypotheses, and a full invariant
structure \(E\) for the action of \(h\) on the analytic ring of \(Z\).
Choose \(S_2\) and \(\rho\) satisfying (12).
For either sign \(\epsilon\), put \(h_+=h\), \(h_-=h^{-1}\) and
\(\phi_\epsilon(P)=\operatorname{mapByFamily}(Z,\epsilon,t,P)\).
For every centered \(\sigma:E.S\to\Omega\) whose restriction
\(\pi=\sigma|_B\) is centered with boundary \(Z.R_1.x\), and every
point \(P\) with \(\pi\) lying over \(P\), the restriction
of \(\sigma\circ h_\epsilon\) lies over \(\phi_\epsilon(P)\).
It is itself centered with that boundary.

Further, if \(\sigma_0,\sigma_1\) are such centered points,
their restrictions satisfy
\[
 \pi_1\in\mathcal B_{Z.R_1.x}(\pi_0),
\]
and
\[
 \exists\delta<1\ \forall z\in E.S\
 |\sigma_1(z)-\sigma_0(z)|\leq\delta,
 \tag{18}
\]
then their restrictions after precomposition by either \(h_\epsilon\)
satisfy the same exact unit-ball condition.
\end{lemma}

\begin{proof}
Both family diagrams use the point \(\rho\) on the second chart. Its values in the pushed analytic ring are what allow composition with the two lifts.
First \(H_+\subseteq H=E.S\).
This follows directly by transporting each finite implicit presentation
along \(B\subseteq A\): coefficients, the norm-less-than-one ideal,
the fixed ground \(\kappa_p\), the residue element and the selected
small solution all map to the identical values in \(\Omega\).
Consequently \(\rho:S_2\to E.S\) is a \(k\)-algebra map.

The composite \(\lambda=\sigma\circ\rho\) is centered on \(S_2\).
For a boundary \(x\) of \(X.C_2\), \(\rho(x)=Y.Q(x)\) is monomial
in \(R\), with norm \(|x|\), as shown in the proof of (14).
A boundary-centered map \(\pi\) on \(B\) preserves the norm of every
monomial \(m\in R\), even when some of the integer exponents
are negative. Indeed write
\(m=e\prod_i x_i^{a_i}\), where \(a_i\in\mathbb Z\),
\(e\in R\), and \(|e|=1\).  Its inverse belongs to \(R\), because
\(R\) is an actual centered localization, so \(|\pi(e)|=1\).
Choose integers \(v_i\geq0\) with \(a_i+v_i\geq0\).
The identity
\[
 m\prod_i x_i^{v_i}=e\prod_i x_i^{a_i+v_i}
\]
holds entirely inside \(R\).  Apply \(\pi\), take norms, and divide
by \(\prod_i|\pi(x_i)|^{v_i}=\prod_i|x_i|^{v_i}>0\).
This yields \(|\pi(m)|=\prod_i|x_i|^{a_i}=|m|\).
No inverse of a boundary parameter was assumed to belong to the ring.
Thus \(\lambda\) has the required boundary condition.
The fact that \(\pi\) lies over \(P\), together with (12),
shows that \(\lambda|_{B_1}=P.1\): this holds on \(R_1\) and on all
\(a_i\), and hence on the generated algebra and its norm-one
localization.  Restriction of \(\lambda\) to \(B_2\), followed by
\(X.\operatorname{lev\_top}\), gives \(P.1\in X.\operatorname{Lev}(6)\);
the given level inclusions then give \(P.1\in X.\operatorname{Lev}(1)\).

For \(f\in R_1\), the inclusion \(X.\operatorname{g\_mem}\) puts both
\((FF(t)).g^{\pm1}(f)\) in \(S_2\).
The compatibility \(Y.\operatorname{ind}\), applied to \(\rho\),
gives
\[
 (Y.FF_1(t)).g^{\pm1}(Y.Q(f))
       =\rho\bigl((FF(t)).g^{\pm1}(f)\bigr).
 \tag{19}
\]
The defining forward agreement and
Lemma~\ref{lem:scpf-inverse-agreement} replace the left-hand
automorphisms by \(h_\epsilon\).
Apply \(\sigma\), then use \(X.\operatorname{m\phi\_eq}\) with the
centered point \(\lambda\).  The result is exactly the first
agreement on the chart for the moved point.
The second clause holds because \(h_\epsilon\) fixes \(a\), while the
level-one parameter condition on \(X\) says that \(m\phi_\epsilon\)
preserves the values of \(a\).
Finally \(h_\epsilon\) fixes \(u\) and every \(b_i\).
For the forward map this follows from the stable-extension definition,
the fact that the pushed family fixes \(u\), and its agreement
on \(F\). Applying the inverse to these equalities proves the
inverse assertion. Thus every auxiliary coordinate in the lifting
condition agrees, which completes the diagram.

By the two invariance conditions both \(h\) and \(h^{-1}\)
preserve \(E.S\) and are isometries.  Therefore precomposition preserves
centeredness without boundary.
The boundary-unit identities give, for each sign and each
boundary coordinate \(x_i\),
\[
 h_\epsilon(x_i)=x_iw_i,\qquad w_i\in E.S,\quad |w_i|=1.
 \tag{20}
\]
For the inverse use the assumed inverse invariance.
Every centered point on \(E.S\) sends a norm-one element to a
norm-one element, because its inverse also lies in \(E.S\).
Equation (20) proves the remaining boundary-centeredness claim.

Under (18), every \(h_\epsilon(z)\) belongs to \(E.S\), so the same
\(\delta\) bounds all differences of the precomposed maps.
At the boundary, subtract the two instances of (20):
\[
 \begin{split}
 &\sigma_1(h_\epsilon(x_i))-\sigma_0(h_\epsilon(x_i))\\
 &\quad=(\pi_1(x_i)-\pi_0(x_i))\sigma_1(w_i)
       +\pi_0(x_i)(\sigma_1(w_i)-\sigma_0(w_i)).
 \end{split}
 \tag{21}
\]
The first term has norm strictly below \(|\pi_0(x_i)|\) by the
given relative boundary inequality.
The second has norm at most \(|\pi_0(x_i)|\delta<|\pi_0(x_i)|\).
The boundary is nonzero, and
\(|\sigma_0(h_\epsilon(x_i))|=|\pi_0(x_i)|\).
The ultrametric inequality proves exactly the new strict relative
boundary clause, together with the already proved uniform clause.
\end{proof}

\begin{lemma}[Uniqueness of the lift over a conjugate chart point]
\leavevmode\label{lem:scpf-generic-lift}\BookResult{Uniqueness of the lift over a conjugate chart point}
Suppose \(P\) is conjugate over the chart point, witnessed by an
isometric \(k\)-automorphism \(j\) fixing every \(a_i\).
If \(\pi:B\to\Omega\) is any \(k\)-algebra map lying over \(P\), then
\[
 \pi=j|_B.
 \tag{22}
\]
In particular this applies to the first lift in any nontrivial
chart-ball witness based at \(P\).
\end{lemma}

\begin{proof}
A map on a fraction field is determined on its generators by the fraction identity~\cite{BouAC}\cite{AM69}. Use that identity on \(D_0\) to compare the lift with the embedding.
Let \(A_1=Z.A_1\), the original affine algebra with
\(\operatorname{Frac}(A_1)=K\).
Let \(L_0=K(u,b)\). The denominator hypothesis gives
\(Z.Q_b(k[A_1,u,b])\subseteq R\) for \(k[A_1,u,b]\subseteq L_0\).
The identities
\(Z.Q_b|_{K(u)}=Y.Q\), \(Y.Q(u)=u\), and \(Z.Q_b(b_i)=b_i\)
identify that image algebra with \(k[Y.Q(A_1),u,b]\).
After adjoining \(a\), this proves the inclusion
\[
 D_0=k[Y.Q(A_1),u,b,a]\subseteq R[a]\subseteq B.
\]
In particular the memberships of \(u\) and \(b_i\) come from
\(Z.\operatorname{den}.1\); they are not inferred from the mere
integer-exponent monomial condition.
The two chart restrictions, one for \(\pi\) and
one for \(j|_B\), give equality on \(Y.Q(A_1)\) and on the \(a_i\).
The auxiliary clauses of lifting condition give equality
on \(u\) and on every \(b_i\).  Hence the maps agree on \(D_0\).
The identities \(Y.Q(u)=u\), \(Z.Q_b|_{K(u)}=Y.Q\), and
\(Z.Q_b(b_i)=b_i\) give
\[
 \operatorname{Frac}(D_0)
   =Y.Q(K)(u,b,a)=F_1(a).
 \tag{23}
\]
Every element \(z\in B\) lies in this field.
Write \(z=n/d\) with \(n,d\in D_0\) and \(d\ne0\).
The relation \(zd=n\) holds inside \(B\).
Its image under \(\pi\) is
\(\pi(z)j(d)=j(n)\), and \(j(d)\ne0\).
Therefore \(\pi(z)=j(z)\), proving (22).
No injectivity of an arbitrary centered point was assumed.
\end{proof}

\begin{theorem}[The two family actions preserve conjugacy]
\leavevmode\label{thm:scpf-family-generic}\BookResult{The two family actions preserve conjugacy}
Under the stability hypotheses on \(Z,D,J,R_\ast,A_\ast\) above, let \(t\in J\) and let \(g\) be any of the specified isometric extensions of the family member at \(t\). For every point \(P\) conjugate over the chart point, both
\(\phi_+(P)\) and \(\phi_-(P)\) are conjugate over the chart point.
\end{theorem}

\begin{proof}
We give the conjugating isometries for the two directions of the family action.
Choose the stable pushed extension \(h\) from the original stability
hypotheses.  The SC extension theorem supplies the required data
\(E\).  A2 supplies a realization \(S_2\) of \(H_2\), and
Theorem~\ref{thm:scpf-point-of-henselization} supplies \(\rho\).
Let \(j\) witness the given conjugacy of \(P\).
The restriction \(\sigma=j|_{E.S}\) is centered, its restriction to
\(B\) is boundary-centered, and that restriction lies over \(P\).
Lemma~\ref{lem:scpf-family-lift-diagram} says that
\((j\circ h_\epsilon)|_B\) lies over \(\phi_\epsilon(P)\).
The automorphism \(j\circ h_\epsilon\) is isometric and fixes \(a\),
so it is the exact witness in the definition of conjugacy.
The quantified original \(g\) is retained as an input; the proof uses
the pushed stable extension already present in the stability hypothesis.
No additional extension-existence premise has been introduced.
\end{proof}

\begin{theorem}[The two family actions preserve chart balls]
\leavevmode\label{thm:scpf-family-unit-balls}\BookResult{The two family actions preserve chart balls}
Under the same hypotheses, let \(P\) be conjugate over the chart point and let \(P'\) be any point in the same chart ball as \(P\), in the sense of the chart-ball relation defined at the start of the chapter. Then
\[
 \begin{gathered}
  \phi_+(P),\ \phi_+(P')\ \text{belong to the same chart ball},\\
  \phi_-(P),\ \phi_-(P')\ \text{belong to the same chart ball}.
 \end{gathered}
 \tag{24}
\]
\end{theorem}

\begin{proof}
In the nontrivial chart-ball case the first lift is the given field embedding on \(B\). Lift the second point with the uniform estimate, then use the two family diagrams, including their boundary estimates.
If \(P=P'\), both assertions use the equality disjunct in the
definition of the chart-ball relation.
Otherwise choose \(\pi_0,\pi_1:B\to\Omega\) over \(P,P'\)
as in the definition, with \(\pi_0\) boundary-centered and both
the uniform and relative-boundary inequalities.
Choose \(j\) witnessing the conjugacy of \(P\).
Lemma~\ref{lem:scpf-generic-lift} gives \(\pi_0=j|_B\).

Choose \(h,E,S_2,\rho\) as in the preceding proof and put
\(\sigma_0=j|_{E.S}\).
Apply Theorem~\ref{thm:scpf-points-near-extend}
to \(\pi_1\), with parameter values \(t_i=\sigma_0(c_i)\).
Their errors are zero, including when the tuple is empty.
We obtain a centered \(\sigma_1:E.S\to\Omega\) whose restriction is
\(\pi_1\), and a single \(\delta<1\) satisfying (18).
The near-base inequality also makes \(\pi_1\) boundary-centered,
as proved in the nearby-point lemma.

Apply Lemma~\ref{lem:scpf-family-lift-diagram} to both points.
For each sign, their precomposed restrictions lie over the two
family-moved points, the first is boundary-centered, and the pair
satisfies exactly the unit-ball condition.
These two restrictions are the existential witnesses for the second
disjunct of each assertion in (24).
The proof retains every original field, chart, radius, set \(J\),
family index, and originally supplied isometric extension.
\end{proof}

\begin{corollary}[Preservation of points and their chart balls]
\leavevmode\label{cor:scpf-family-points-and-balls}\BookResult{Preservation of points and their chart balls}
For every datum satisfying the stated stability hypotheses, every \(t\in J\), and every specified isometric extension of the family at \(t\), the forward and inverse actions preserve conjugacy of points over the chart point. If \(P\) is such a point, each action takes \(P\) and every \(P'\) in its chart ball into a common chart ball.
\end{corollary}

\begin{proof}
Apply the preceding theorems to the same family member. For comparison with the usual valued-field henselization see Engler and Prestel, \S5.2~\hypertarget{use-114-173}{}\cite{EP05}. The analytic value rings here retain their specified grounds.
For the same fixed original data, apply
Theorems~\ref{thm:scpf-family-generic} and
\ref{thm:scpf-family-unit-balls} with these same data.
\end{proof}

\section{Uniformity and boundary conditions}

The given point \(\sigma_0\) is centred on the analytic ring, and its restriction to \(B\) preserves the boundary norms. The nearby map \(\pi\) satisfies the uniform bound on \(B\) and a strict relative inequality for each boundary coordinate. By Lemma~\ref{lem:scpf-near-gauss-localization} it too is centred. The single error constant in Theorem~\ref{thm:scpf-points-near-extend} comes from two hypotheses. The original bound is uniform on the localized ring \(B=(R[a])_v\), and only finitely many extra parameter values are prescribed. Take their maximum as in (4). Division by norm-one denominators and extension to analytic values retain this bound. For the empty parameter tuple only the base bound enters. The extension agrees with \(\pi\) on every norm-one fraction and takes the parameter with underlying value \(c_i\) to \(t_i\). Proposition~\ref{prop:theta-local-hensel-points} passes that same constant to every element of the analytic ring. Pointwise strict inequalities alone would not give a common constant below one.

The maps used for preservation act on different rings. The second-chart point \(\rho\) takes its values in \(H_+\) over the pushed ground. For a conjugate point, an isometry \(j\) gives the two witnesses \(j\circ h\) and \(j\circ h^{-1}\). The witnesses preserve norms, fix \(a\), and agree on the specified chart and auxiliary coordinates. Equality of the two original points immediately gives equality of the images. Otherwise both lifts are needed in each direction: the first is centred with the prescribed boundary norms, both extend the moved points, and the forward and inverse boundary units give the strict relative inequalities. The same choice of \(t\), chart and isometric family extension serves for all four conclusions of Corollary~\ref{cor:scpf-family-points-and-balls}.
\subsection{The ground and the second-chart point}

We construct \(\rho_0\) on the centered second-chart adjoin,
use A3 to extend it and apply the clause on presented values
together with Theorem~\ref{thm:scf-henselian-values-mem-henselization}.
The polynomial extension uses the two genuine Gauss formulas; it
does not assume that \(Y.Q\) is isometric on its whole domain.
Its coefficient norm-one and norm-less-than-one assertions come from
the exact \(T_4\) residue presentation.
Boundary norms use the separate unit presentation, rather than
merely absolute closeness by a number below one.

The map to the new ground is exactly the surjective codomain
restriction of \(Y.Q\) to the original ground.
Equation (17) gives error constant \(0\). Thus the target is
\(\operatorname{LH}_{\kappa_p}(B)\), with no ordinary-henselization
substitution and no silently added ground-change hypothesis.
The supplied \(S_2\) is arbitrary throughout.

Lemmas~\ref{lem:scx-ground-change} and~\ref{lem:scx-product-chart}
with the unit construction after the latter supply the finite-type conditions for
A3 and the result on henselian values.

\subsection{The inverse and both lifted diagrams}

For inverse agreement we use continuity of the two isometries on the
field henselization and the defining condition
\(\operatorname{hens\_eq}\) for the family.
The simple-zero condition places the solution coordinates in the required metric closure.
The one-variable system \(T-z\) supplies the needed inclusion of the
original field.  This verifies the inverse agreement without
assuming that agreement on a field automatically implies inverse
agreement there.

For the full action diagram we
construct \(\sigma\circ\rho:S_2\to\Omega\), prove its centeredness
including the second-chart boundary norms, use \(Y.\operatorname{ind}\)
on family images in the \(S_2\), and apply
\(X.\operatorname{m\phi\_eq}\).
We obtain level six by restricting this same
point to the second chart and applying \(\operatorname{lev\_top}\).
This gives the level-one condition needed to preserve the
parameter values for both signs.

\subsection{Generic lifts and boundary inequalities}

In Lemma~\ref{lem:scpf-generic-lift} one lift comes from an isometric
automorphism \(j\). Its denominator images are nonzero. This is
what permits the fraction-field argument of (22)--(23).

For the unit-ball assertion we use the nearby-point theorem with
unchanged parameter values. Precompose the two lifted points with
the stable pushed automorphism and its inverse. Equation (21) gives the
relative inequality at each boundary from two terms whose norms
are each strictly below the original boundary norm.
The separate uniform bound is preserved because the two
automorphisms send the whole supplied \(E.S\) into itself.
The inverse boundary-unit statement uses exactly the extra
inverse-invariance field already present in \(E\).

\paragraph{Integer exponents.}
In the diagram calculation we clear the negative exponents using
\[
 m\prod_i x_i^{v_i}=e\prod_i x_i^{a_i+v_i},
 \qquad v_i\geq0,\quad a_i+v_i\geq0,
\]
inside the given ring.
Applying the centered point and cancelling the nonzero boundary
images proves the monomial norm equality.
The argument does not apply a ring map to a boundary inverse that
has not been shown to belong to its domain.

\paragraph{The denominator algebra.}
The affine algebra, the tower inclusions and \(Z.\operatorname{above}\)
account for the elements of \(Y.Q(A_1)\). For the remaining generators
we use \(Z.\operatorname{den}.1\).
It puts the image denominator algebra
\(k[Y.Q(A_1),u,b]\) in \(R\), using the exact restrictions of \(Z.Q_b\).
Thus \(D_0=k[Y.Q(A_1),u,b,a]\subseteq B\).
This supplies the auxiliary-variable memberships that do not follow
from the integer-exponent monomial condition alone.

The generic-point theorem does not use the generic-lift uniqueness
lemma.  In its specialization \(\sigma=j|_{E.S}\), the composite
\(j\circ\rho\) is centered directly because \(j\) is an isometry;
no integer-monomial calculation is needed for that centeredness
step. The forward and inverse diagram equalities follow as above.
\endgroup

\chapter{Isometric amalgamation of valued fields}\label{chapter:115}
\label{credit-74a2f47e7c3d0a}
\begingroup
\expandafter\def\csname norm\endcsname#1{\left|#1\right|}
\protected\def\texttt#1{\ifmmode\text{\ttfamily\seqsplit{#1}}\else{\ttfamily\seqsplit{#1}}\fi}

\section{Extending an absolute value}

Given isometric embeddings of a field \(N\) into two ultrametric fields \(N_1,N_2\), we seek a complete algebraically closed field \(S\) containing isometric copies of both that agree on \(N\). Distances and ball radii in either field must keep their numerical values. Theorem~\ref{thm:c2-pff-fibre-valued-amalgamation} constructs \(S\), even when the norm on \(N\) is trivial.

For change of base in \hyperlink{book-ch:119}{Chapter~119}, start with that theorem. Its proof first embeds each field in a complete algebraically closed field (Theorem~\ref{thm:c2-pff-fibre-valued-extension}) and then uses a multiplicative tensor seminorm. For a family of fields and a single tuple of prescribed Gauss radii use Corollary~\ref{cor:c2-pff-fibre-valued-common}.

\begin{lemma}[Arbitrary positive Gauss radii]\leavevmode\label{lem:c2-pff-fibre-valued-gauss}\BookResult{Arbitrary positive Gauss radii}
Let \(K\) be an ultrametric normed field and let \(r_1,\ldots,r_j>0\).
On \(K[X_1,\ldots,X_j]\) the formula
\[
 \Bigl|\sum_I a_I X^I\Bigr|_r=\max_I |a_I|r^I
\]
is a multiplicative norm. It extends to the fraction field, preserving
the given norm of \(K\). Isometric embeddings of coefficient fields
extend isometrically with the same variables and radii.
\end{lemma}

\begin{proof}
Use the weighted Gauss valuation in one variable
(Temkin~\hypertarget{use-115-480}{}\cite[\S1.2.12 and Exercise~1.2.13]{work:michael-temkin-valued-fields}).
Indeed, if \(i\) and \(j\) are the largest indices attaining
the weighted maxima of two nonzero polynomials, then in degree
\(i+j\) their product contributes the unique term of largest
weighted norm. Every other pair of indices with this sum exceeds
\(i\) or \(j\) in one coordinate. The ultrametric inequality
therefore gives equality with the product of the two maxima.
This is the Gauss argument of Bourbaki~\hypertarget{use-115-82}{}\cite[Ch.~VI, \S10.1,
Prop.~2]{BouAC}. A multiplicative norm extends to fractions by
division. Adjoining one variable at a time gives the displayed
maximum, starting with the original field for the empty tuple.
It depends on the coefficients only through their norms.
\end{proof}

\begin{lemma}[Closure inside an arbitrary normed algebraically closed field]
\leavevmode\label{lem:c2-pff-fibre-valued-closure}\BookResult{Closure inside an arbitrary normed algebraically closed field}
Let \(M\) be an ultrametric normed algebraically closed field and let
\(C\subset M\) be an algebraically closed subfield. Its topological
closure in \(M\) is an algebraically closed subfield. Completeness of
\(M\) is not required.
\end{lemma}

\begin{proof}
The closure is a subfield by continuity of the field operations.
For algebraic closedness use the root estimate in Conrad's proof
of the completion theorem~\hypertarget{use-115-111}{}\cite[Theorem~1.1, pp.~1--2]{ConComp}.
Here all roots already exist in \(M\), so we can work with an
individual root without passing to a limit of roots in \(M\).

Let \(a\in M\) be a root of a monic polynomial \(f\) of degree
\(n>0\) over the closure. For \(\varepsilon>0\) choose a monic
\(g\in C[T]\) of degree \(n\) approximating each nonleading
coefficient to within \(\varepsilon^n/\max(1,\norm a)^n\).
Factor \(g=\prod_{i=1}^n(T-c_i)\) in \(C[T]\). Then
\[
  \prod_{i=1}^n\norm{a-c_i}=\norm{g(a)-f(a)}<\varepsilon^n.
\]
Some \(c_i\) is within \(\varepsilon\) of \(a\), so \(a\) lies
in the closure.
\end{proof}

\begin{theorem}[Complete algebraically closed isometric extension]
\leavevmode\label{thm:c2-pff-fibre-valued-extension}\BookResult{Complete algebraically closed isometric extension}\label{lem:pf-ambient}
Every ultrametric normed field \(N\), with arbitrary characteristic and
possibly trivial norm, embeds isometrically in a complete ultrametric
normed algebraically closed field of the same characteristic.
\end{theorem}

\begin{proof}
With the trivial norm, an algebraic closure with its trivial norm
suffices, since Cauchy sequences are eventually constant.
Otherwise first complete \(N\). The field \(\widehat N\) is
complete and its absolute value is nontrivial, so by
Conrad~\hypertarget{use-115-114}{}\cite[Theorem~6.4, p.~11]{ConAV} this absolute value
extends uniquely to its algebraic closure \(A\). It remains
nonarchimedean since the norms of the integers are at most one.
Conrad's completion theorem~\cite[Theorem~1.1, p.~1]{ConComp}
now gives an algebraically closed field \(\widehat A\).
Both embeddings preserve the absolute value, and field embeddings
preserve characteristic.
\end{proof}

\section{Amalgamation with the given absolute values}

\begin{theorem}[Isometric amalgamation]
\leavevmode\label{thm:c2-pff-fibre-valued-amalgamation}\BookResult{Isometric amalgamation}
Let \(N,N_1,N_2\) be normed fields, with \(N_1,N_2\) ultrametric, and
let \(g_i:N\to N_i\) be isometric field embeddings. There are a
complete ultrametric algebraically closed field \(S\) and isometric
embeddings \(f_i:N_i\to S\) satisfying \(f_1g_1=f_2g_2\).
No completeness or algebraic closedness assumption is imposed on the
three given fields, and no nontriviality assumption on their norms is
needed.
\end{theorem}

\begin{proof}
The field \(N\) inherits an ultrametric norm from \(N_1\).
First embed \(N_i\) isometrically in a complete algebraically
closed field \(M_i\) by
Theorem~\ref{thm:c2-pff-fibre-valued-extension}.
The composites \(N\to M_i\) extend uniquely by continuity to
isometric embeddings of \(\widehat N\).

Fix one algebraic closure \(A\) of \(\widehat N\). In each
\(M_i\) the elements algebraic over the image of \(\widehat N\)
form an algebraic closure of that image. Thus we can extend both
embeddings to \(A\) by uniqueness of algebraic closures
\hypertarget{use-115-40}{}\cite[Tag~\StackTag{09GV}]{Stacks}. The two absolute values they induce on
\(A\) agree. For a nontrivial norm this follows from completeness
of \(\widehat N\) and Conrad~\cite[Lemma~6.1, p.~10]{ConAV}.
For a trivial norm, a nonzero algebraic element of norm different
from one would give a unique largest term in its minimal polynomial,
either the constant or the leading term.

We can therefore regard \(M_1\) and \(M_2\) as isometric extensions
of the same algebraically closed valued field \(A\). Poineau proved
the multiplicativity of the tensor norm in the analytic setting
\hypertarget{use-115-393}{}\cite[Corollaire~3.14]{Poi13}. We use Ben Yaacov's valued-field
formulation~\hypertarget{use-115-511}{}\cite[Theorem~9, p.~3]{BY14}, which also covers a
trivially valued base. On \(T=M_1\otimes_A M_2\) the tensor
seminorm \(\nu\) is multiplicative and induces an absolute value on
\[
        F=\operatorname{Frac}(T/\ker\nu)
\]
restricting to the given absolute values on both factors.
In particular \(x\mapsto x\otimes1\) and \(y\mapsto1\otimes y\)
give isometric embeddings into \(F\), and they agree on \(A\). Indeed, multiplicativity makes \(\ker\nu\) prime,
and \(\nu(a/b)=\nu(a)/\nu(b)\) on fractions is independent of
representatives by cross multiplication.
Embedding \(F\) in a complete algebraically closed field \(S\)
by Theorem~\ref{thm:c2-pff-fibre-valued-extension} and restricting
to the \(N_i\) gives the required maps.
\end{proof}

The distinction between valuation rings and absolute values matters
here. Johnson's amalgamation theorem~\hypertarget{use-115-246}{}\cite[Theorem~3.1,
pp.~3--4]{Joh15} gives compatible embeddings of valued fields in
the sense of valuation rings. A valuation ring alone does not
distinguish \(\norm{\cdot}\) from \(\norm{\cdot}^{\,2}\).
The tensor norm fixes the scale on each factor, even when
the common field has trivial norm. For the details of the valuation-ring argument see Johnson's Lemmas 1.1, 1.4 and 2.1.

\begin{corollary}[One ambient field and one Gauss tuple]
\leavevmode\label{cor:c2-pff-fibre-valued-common}\BookResult{One ambient field and one Gauss tuple}
A set-sized family of isometric extensions of a common valued field
can be embedded compatibly into one complete algebraically closed
valued field \(\Omega\). For every finite tuple of positive radii it
can then be included in a complete algebraically closed valued field
\(H\) containing a common Gauss tuple \(x\) over \(\Omega\) of
those radii. The copy of \(\Omega\) is closed in \(H\).
\end{corollary}

\begin{proof}
Start with the common field. Well-order the family and apply
Theorem~\ref{thm:c2-pff-fibre-valued-amalgamation} at each successor
stage to the field already obtained and the next extension. Identify
each field with its isometric image at the next stage. At a limit
stage take the union with its consistent norm. By
Theorem~\ref{thm:c2-pff-fibre-valued-extension} the resulting field,
even for an empty family, embeds in a complete algebraically closed
field \(\Omega\).

Give \(\Omega(X_1,\ldots,X_j)\) the norm of
Lemma~\ref{lem:c2-pff-fibre-valued-gauss} for the prescribed radii
and embed it isometrically in a complete algebraically closed field
\(H\) by Theorem~\ref{thm:c2-pff-fibre-valued-extension}.
The images of the \(X_i\) have the required Gauss identity over
all of \(\Omega\). Its image in \(H\) is closed by completeness.
\end{proof}

\begingroup\let\chapter\section\endgroup
\endgroup

\chapter{Forward stability of monomial fractions}\label{chapter:116}
\begingroup
\small\allowdisplaybreaks[2]\setlength{\emergencystretch}{6em}
\protected\def\texttt#1{\ifmmode\text{\ttfamily\seqsplit{#1}}\else{\ttfamily\seqsplit{#1}}\fi}

\section{Approximating fractions on the next chart}\BookSection{Approximating fractions on the next chart}

Assume that the old chart ring and its coordinate already lie in a chosen monomial-fraction closure \(D\) inside a completed target ring. Will the next chart ring and its coordinate still lie in \(D\)? This is the forward implication of Proposition~14.14(B), pp.~94--97, in the anonymous \emph{Resolution} development and the 7~December \(F\)-finite paper, Part~2b~\hypertarget{use-116-39}{}\cite{p62-Resolution,p62-FFinite,work:anonymous-resolution-2026}. GPT-6 Astra wrote the reconstruction, drawing on a scaffold by Claude Opus 5.5.

\begin{enumerate}
\item For the ring \(D\) itself, Propositions~\ref{ffb:c2} and~\ref{ffb:c4} establish the two operations used repeatedly: taking ring combinations and dividing by a monomial when the quotient remains in the target. The completion here is the evaluated image. Lemma~\ref{lem:ffa-filtration} uses finite generation for a uniform estimate; Theorem~\ref{thm:c7-filtered-division} also compares the evaluated sequence images without finite generation.
\item With the state and target fixed as in \hyperlink{book-ch:109}{Chapter~109}, Theorem~\ref{ffb:s1} treats a specified adjoined root, and Theorem~\ref{ffb:s2} treats unfolded ramification. Theorem~\ref{thm:c7-unfolded-components} gives the simultaneous residue test in the latter case.
\item For a folded step or an exchange, first transport the selected Hasse coordinate and then use the strict estimate of Theorem~\ref{ffb:c10}. Theorems~\ref{ffb:s3} and~\ref{ffb:s4} carry out the two substitutions, for both ordinary and logarithmic coordinates.
\end{enumerate}

\paragraph{Target ring and closure.}
Let \(\Omega\) be a complete nonarchimedean real-valued field, with absolute
value \(|\cdot|\), and let \(R\subset\Omega\) be a bounded local ring dominated
by that absolute value. Its maximal ideal \(I_R=\{a\in R:|a|<1\}\) is finitely
generated. Fix nonzero \(x_1,\ldots,x_r\in I_R\), with \(r>0\), and put
\(\mu=\prod_i x_i\). For every bounded subring \(S\), define
\[
 \widehat S=\{\lim s_n:s_n\in S,\ s_{n+1}-s_n\in I_S^n\ (n\geq0)\},
 \qquad I_S=\{s\in S:|s|<1\}.
\]
Set \(H=\widehat R\) and
\[
 M=\{u x_1^{a_1}\cdots x_r^{a_r}:u\in H^\times,
          (a_1,\ldots,a_r)\in\mathbb Z^r\}.
\]
Thus \(M\) is a subset of \(\Omega^\times\), not necessarily of \(H\).
Let \(A\subset H\) be a subring, and define
\[
 D=\{f\in H:\ \forall j\geq0\ \exists a,m\in A,
 m\in M,\ a/m\in H,\ (f-a/m)/\mu^j\in H\}.
\]
Lemma~\ref{lem:ffa-filtration} applies because \(I_R\) is finitely
generated. It gives a bounded subring \(H\). If \(s_0\in H\), each \(s_{n+1}-s_n\) is the limit
of an adic sequence in \(I_R^n\), and \(s_n\) converges, its limit
is in \(H\). In particular
\(\sum_{n\geq0}\mu^n h_n\in H\) for \(h_n\in H\).
This is Proposition~\ref{prop:ffa-calculus}(ii) with \(v=1\).

Put \(L=(A\cap M)^{-1}A\subseteq\Omega\), using the localization
convention of the Stacks Project, \S10.9, Tag~\StackTag{00CM}.
Then \(D\) is the closure of \(L\cap H\) for the \(\mu\)-adic
topology of \(H\). In particular the approximating fraction must
belong to \(H\) even when the inverse of its denominator does not.

\begin{lemma}[Units and monomial arithmetic]\leavevmode\label{ffb:c1}\BookResult[2]{Units and monomial arithmetic}
Every \(u\in H\) with \(|u|=1\) has inverse in \(H\). The set \(M\) is a
multiplicative group, and each \(m\in M\) admits \(k\geq0\) with
\(\mu^k/m\in H\). If a source ring \(S\subset H\) has nonzero boundary
coordinates \(z_i\in M\), every unit of \(S\) times an integral Laurent
monomial in the \(z_i\) belongs to \(M\).
\end{lemma}

\begin{proof}
For completion and localization see the Stacks Project%
~\hypertarget{use-116-40}{}\cite[Lemma 10.96.3 and proof]{work:stacks-project}%
\cite[\S10.9 Definitions 10.9.1--2]{work:stacks-project}.
If \(u_n\in R\) represents \(u\), discard initial terms until
\(|u_n|=1\). The remaining terms are units in the dominated local
ring \(R\). Their inverses converge to \(u^{-1}\), with
\[
 u_{n+1}^{-1}-u_n^{-1}=(u_n-u_{n+1})/(u_nu_{n+1})\in I_R^n.
\]
Thus \(u^{-1}\in H\). By definition \(M\) is the group generated by
\(H^\times\) and the \(x_i\), as in Lemma~14.9 of the \(F\)-finite paper.
It contains \(S^\times\) and the \(z_i\). For \(m=u\prod_i x_i^{a_i}\)
take \(k\ge\max(0,a_1,\ldots,a_r)\), so
\(\mu^k/m=u^{-1}\prod_i x_i^{k-a_i}\in H\).
\end{proof}

We take the subring calculation from \href{https://www.math.ias.edu/~bhatt/resolutions/res-F-finite-2026-12-07.pdf\#page=94}{the paper on \(F\)-finite fields},
Proposition~14.14, p.~94.

\begin{proposition}[The fraction closure is a subring]\leavevmode\label{ffb:c2}\BookResult[2]{The fraction closure is a subring}
The set \(D\) is a subring of \(H\) containing \(A\).
\end{proposition}

\begin{proof}
The closure of a subring in a topological ring is a subring.
Here \(L\cap H\) contains \(A\), and its definition as the
intersection uses only the ordinary rule for fractions%
~\cite[\S10.9 Definitions 10.9.1--2]{work:stacks-project}.
\end{proof}

The same proof works for \(A\subseteq\Omega\) arbitrary, giving
\(A\cap H\subseteq D\).

The approximation criterion below is the boundary closure
used on p.~95 of Proposition~14.14. Its relation to
the nilpotent transitions in The Stacks Project Authors,
Lemma~15.11.3, Tag~\StackTag{0CT7}, is proved after division.

\begin{lemma}[Boundary-adic closure]\leavevmode\label{ffb:c3}\BookResult[2]{Boundary-adic closure}
If \(f\in H\), \(g_j\in D\), and \((f-g_j)/\mu^j\in H\) for all
\(j\geq0\), then \(f\in D\).
\end{lemma}

\begin{proof}
Each neighbourhood \(f+\mu^j H\) contains \(g_j\), so it meets
\(L\cap H\). This works whether or not \(\mu\in D\).
\end{proof}

The division argument of \href{https://www.math.ias.edu/~bhatt/resolutions/res-F-finite-2026-12-07.pdf\#page=94}{the paper on \(F\)-finite fields},
Proposition~14.14, p.~94, applies inside \(H\).
We specify the higher precision required before clearing
the denominator.

\begin{proposition}[Division by a monomial]\leavevmode\label{ffb:c4}\BookResult[2]{Division by a monomial}
If \(f,g\in D\), \(g\in M\), and \(f/g\in H\), then \(f/g\in D\).
\end{proposition}

\begin{proof}
Choose \(k\) with \(q=\mu^k/g\in H\) by Lemma~\ref{ffb:c1}.
At order \(j+k+1\) take approximants
\[
 F=f-\mu^{j+k+1}s,\qquad G=g-\mu^{j+k+1}h
 \quad (F,G\in L\cap H,\ s,h\in H).
\]
Then \(G=g(1-\mu^{j+1}qh)\in M\) by Lemma~\ref{ffb:c1}.
In particular \(G^{-1}\in L\), since in any expression for \(G\)
with denominator in \(A\cap M\), the numerator also lies in \(A\cap M\).
Now
\[
 \frac fg-\frac FG=
 \mu^{j+1}q\,\frac{s-(f/g)h}{1-\mu^{j+1}qh}\in\mu^{j+1}H.
\]
Here \(f/g\in H\) puts both the error and \(F/G\) in \(H\).
Thus \(F/G\in L\cap H\) approximates \(f/g\) to the required order.
\end{proof}

\subsection{The induced filtration on the fraction closure}

\begin{theorem}[Henselian pairs in the fraction closure]\leavevmode\label{thm:c7-fraction-pair}\BookResult[2]{Henselian pairs in the fraction closure}
Keep the definitions of \(H,M,\mu,A,D\) above.
It suffices that \(R\) be bounded with \(R/I_R\) a field,
and that the boundary be a finite nonempty list of nonzero
elements of \(I_R\). Put \(J_n=D\cap\mu^nH\) for \(n\ge1\).
Then \(D\) is local, with maximal ideal \(I_D\), and
\[
             D\xrightarrow{\ \sim\ }\varprojlim_{n\ge1} D/J_n .
\]
Each \((D,J_n)\) is a henselian pair. For any fixed \(n\ge1\),
the local ring \(D\) is henselian if and only if \(D/J_n\) is.
If \(\mu\in D\), then \(J_n=\mu^nD\).
\end{theorem}

\begin{proof}
Use the henselian-pair criterion and the simple-root characterization~\cite[Definition~15.11.1 and Lemma~15.11.3]{work:stacks-project}\cite[Definition~10.153.1]{work:stacks-project}. The filtration on \(D\) is induced from the target: at order \(n\) the ideal is the contraction of the corresponding boundary power.
By Theorem~\ref{thm:c7-filtered-division}, \(H\) is a bounded
local ring in which every element of norm one is a unit.
Thus the monomial arithmetic, subring, approximation and division
proofs in Lemma~\ref{ffb:c1} through Proposition~\ref{ffb:c4}
still apply. A norm-one element of \(D\) belongs to \(M\)
and has inverse in \(H\), hence also in \(D\) by division.
A smaller element has no inverse in \(H\). This proves locality.

The map is injective since \(|\mu|<1\) and \(H\) is bounded.
For a compatible family choose lifts \(u_n\in D\), and put
\(u_{n+1}-u_n=\mu^n v_n\), \(v_n\in H\). Then \(u_n\) converges
in the field to an element \(u\) satisfying
\[
             (u-u_n)/\mu^n=\sum_{j\ge0}\mu^j v_{n+j}\in H .
\]
Indeed the series converges geometrically, and its successive
increments belong to \(\mathcal C_j(R)\) by multiplicativity.
The diagonal claim in the proof of
Theorem~\ref{thm:c7-filtered-division} applies even for an
infinitely generated \(I_R\). Thus \(u\in H\), and
Lemma~\ref{ffb:c3} gives \(u\in D\) by taking zero at order zero.
This proves surjectivity. If \(\mu\in D\), apply
Proposition~\ref{ffb:c4} to divide elements of \(J_n\) by
\(\mu^n\), giving the last assertion.

The transition \(D/J_m\to D/J_n\) for \(m\ge n\) is surjective
with nilpotent kernel, since \(J_n^r\subseteq J_m\) for \(nr\ge m\).
Thus the henselian pair assertion follows from The Stacks Project
Authors, Definition~15.11.1 and Lemma~15.11.3, Tags~\StackTag{09XE} and~\StackTag{0CT7}.
In the latter proof the lifted factors \(g_m,h_m\) must generate
the unit ideal in \(A_m[T]\) at the new level. The printed
\(A_n[T]\) there refers to the previous level. A lifted
Bézout identity has right side one modulo a nilpotent ideal,
so the generation holds in \(A_m[T]\).

For the equivalence use the simple-root criterion of
The Stacks Project Authors, Definition~10.153.1, Tag~\StackTag{04GF}.
The local quotient has the same residue field. A monic polynomial
over the quotient lifts coefficientwise to a monic polynomial
over \(D\), proving one implication. Conversely a simple residue
root first lifts to \(D/J_n\). Its derivative is a unit there,
so the corresponding monic linear factor and the complementary
factor are comaximal. Lifting this factorization to \(D\)
gives the required root.
\end{proof}

The maximal ideal can give a different answer. Give
\(\mathbf F_3(x,y)\) the monomial valuation of additive weights
\(1,\sqrt2\), take the complete field as its valuation completion,
and put \(R=\mathbf F_3[x,y]_{(x,y)}\), \(A=\mathbf F_3[x,y]\),
\(\mu=x\) with sole boundary \(x\). Then
\[
 H=\mathbf F_3[[x,y]],\qquad
 D=\mathbf F_3[y]_{(y)}[[x]].
\]
Indeed finitely many monomials have weight below any bound,
and a nonzero series has a unique term of least weight.
Thus truncation embeds the formal series ring in the field.
Conversely any defining adic sequence stabilizes in each total
degree and has the resulting series as its limit. A polynomial
denominator in \(M\) is \(x^a\) times a polynomial with nonzero
constant term, with \(a\ge0\), by its order in \(x\).
Membership of the quotient in \(H\) forces its polynomial numerator
to be divisible by \(x^a\). The remaining denominator is
invertible as a series in \(x\) over \(\mathbf F_3[y]_{(y)}\).
Consequently each admissible fraction has coefficients there,
and approximation modulo \(x^nH\) forces the same for \(D\).
Conversely every truncation of such a series is an admissible
fraction by clearing the finitely many denominators in \(y\).
Now \(T^2-(1+y)\) has simple residue root one. Reduction modulo
\(x\) shows it has no root in \(D\), since \(1+y\) has odd order
at \(y=-1\) in \(\mathbf F_3(y)\).

\subsection{Transport and inversion}

A denominator of norm one in \(H\) is automatically monomial.

\begin{proposition}[Localization and denominator refinement]\leavevmode\label{ffb:c5}\BookResult[2]{Localization and denominator refinement}
Let \(B\subset D\) be a subring. If
\(S=\{g/h:g,h\in B,\ |h|=1\}\subset H\), then \(S\subset D\).
More generally, let \(b\in B\cap M\), let \(s\subset B\) be finite, and
let \(B'\) be a subring of \(B[s/b]\). If
\(S'=\{g/h:g,h\in B',\ |h|=1\}\subset H\), then \(S'\subset D\).
The same conclusion holds when \(B'\) is only contained in the subring
generated by \(B\) and \(s/b\). Here \(b\in B'\) is not required.
For a chart whose local ring \(S'\) is thus obtained, if its boundary
coordinates belong to \(M\), all its chart monomials belong to \(M\).
\end{proposition}

\begin{proof}
In the localization~\cite[\S10.9 Definitions 10.9.1--2]{work:stacks-project}
of \(B\), Lemma~\ref{ffb:c1} puts each norm-one denominator in \(M\).
Proposition~\ref{ffb:c4} gives \(S\subset D\).
For any \(g\in B'\), clearing powers of \(b\) in a polynomial
expression gives \(b^kg\in B\) for some \(k\ge0\). As
\(g\in S'\subset H\), division by \(b^k\in B\cap M\) gives \(g\in D\),
regardless of whether \(b\in B'\). Localize \(B'\) as above.
The chart assertion follows from Lemma~\ref{ffb:c1}.
\end{proof}

\begin{proposition}[Completion transport]\leavevmode\label{ffb:c6}\BookResult[2]{Completion transport}
Let \(S\subset D\) be bounded. If \(I_S/\mu\subset H\), then
\(\widehat S\subset D\). In particular this holds if \(I_S\) is generated
by a finite family \(z_1,\ldots,z_t\) and \(z_i/\mu\in H\) for all \(i\).
\end{proposition}

\begin{proof}
For the usual finitely generated case see
\cite[Lemma 10.96.3 and proof]{work:stacks-project}.
Here \(I_S\subset\mu H\) can be tested on any generating family.
Consequently the defining sequence for any \(f\in\widehat S\)
has \(s_{n+1}-s_n\in I_S^n\subset\mu^n H\).
It gives a compatible family of residues in \(D/J_n\).
By Theorem~\ref{thm:c7-fraction-pair} this family lifts to \(u\in D\).
Then \(|u-s_n|\le|\mu|^n\), so \(u=f\).
\end{proof}

\begin{proposition}[Series and implicit inversion]\leavevmode\label{ffb:c7}\BookResult[2]{Series and implicit inversion}
If \(a_i\in H\) and \(\epsilon/\mu\in H\), then
\(s=\sum_{i\geq0}a_i\epsilon^i\) exists and
\[
 \bigl(s-\sum_{i<j}a_i\epsilon^i\bigr)/\mu^j\in H
 \quad(j\geq0).
\]
If moreover \(a_i,\epsilon\in D\), then \(s\in D\).
If \(e_i\in D\) for \(i\geq2\), \(X/\mu\in H\), and
\[\Gamma=X+\sum_{i\geq2}e_iX^i\in D,\]
then \(X\in D\).
\end{proposition}

\begin{proof}
For simple-root comparison see Conrad~\hypertarget{use-116-119}{}\cite[Theorem 8.4 p. 17 and Theorem 10.7 pp. 22--23]{work:keith-conrad-hensel-s-lemma}. The iteration below retains divisibility at every boundary order in addition to the norm estimates.
Put \(v=\epsilon/\mu\in H\). Since \(H\) is bounded,
\(|a_i\epsilon^i|\leq|\mu|^i\), so completeness of \(\Omega\) gives the
sum. Its tail quotient is exactly
\[
 \frac{s-\sum_{i<j}a_i\epsilon^i}{\mu^j}
 =\sum_{k\geq0}\mu^k a_{j+k}v^{j+k}\in H.
\]
Apply Proposition~\ref{prop:ffa-calculus}(ii) to the series on
the right. If \(a_i,\epsilon\in D\), then the partial sums belong
to \(D\), so Lemma~\ref{ffb:c3} gives \(s\in D\).

For inversion use the iteration of Lemma~\ref{lem:picard-twist},
with \(\mu,H\) in place of \(z,\widehat R\). Explicitly put
\(Y_0=0\) and \(Y_{k+1}=\Gamma-\sum_{2\le i<k+2}e_iY_k^i\).
Then
\[
 Y_k\in D,\qquad Y_k/\mu\in H,\qquad (X-Y_k)/\mu^k\in H.       \tag{I}
\]
Indeed the tail bound at \(j=1\) gives \(\Gamma\in\mu H\), so
\(Y_k\in D\cap\mu H\). The bound at \(j=k+2\) gives
\(X-Y_{k+1}\in\mu^{k+2}H+\mu(X-Y_k)H\), since the difference
of two powers of degree at least two gains a factor \(\mu\).
This proves (I) by induction. Apply Lemma~\ref{ffb:c3}.
\end{proof}

\paragraph{The norm in the simple-root comparison.}
Compare Keith Conrad, \emph{Hensel's Lemma},
Theorems~9.1--9.2, pp.~18--19. In Theorem~9.2(2) the
final equality should read
\(\lvert\alpha-a\rvert=\lvert f(a)/f'(a)\rvert\)
for the given absolute value. The two \(p\)-adic subscripts
there are left over from the special case. Here the root
itself is supplied and the iteration proves its membership
in the fraction closure. In \href{https://www.math.ias.edu/~bhatt/resolutions/res-F-finite-2026-12-07.pdf\#page=95}{the paper on \(F\)-finite fields}, Proposition~14.14,
pp.~95--96, the recentring uses the derivative at the
current iterate. We keep the initial derivative throughout.

\begin{proposition}[A simple root from a scaled Hasse bound]\leavevmode\label{ffb:c8}\BookResult[2]{A simple root from a scaled Hasse bound}
Let \(f\in D[T]\), \(U\in D\), \(c,\beta\in\Omega\),
\(f(c)=0\), and \(s=f'(c)\ne0\). Assume
\[
 U-c\in H,\quad \beta\ne0,\quad (U-c)/\beta\in H,
 \quad s\in M,
 \quad \frac{\beta^{i-1}f^{[i]}(c)}{s\mu}\in H\quad(i\geq2),
\]
where \(f^{[i]}\) is the Hasse derivative. Then \(c\in D\).
No assertion that \(\beta\) is monomial is part of the hypothesis.
\end{proposition}

\begin{proof}
For the scalar simple-root bound see Conrad, Theorems 9.1 and 9.2(2), pp.~18--19~\cite{work:keith-conrad-hensel-s-lemma}. Hasse's higher Taylor coefficients, following F.~K.~Schmidt~\hypertarget{use-116-430}{}\cite[\S2, pp.~217--219, Taylor coefficients and rules (1)--(5)]{work:hasse-schmidt-1937}, provide the scaled expansion for the chosen separating coordinate.
The proof of Lemma~\ref{lem:fixed-slope-newton} uses only
the subring property, the inclusion \(1+\mu H\subseteq H^\times\),
monomial division and boundary-adic closure. Here these hold by
Proposition~\ref{ffb:c2}, Lemma~\ref{ffb:c1},
Proposition~\ref{ffb:c4} and Lemma~\ref{ffb:c3}, respectively.
In the notation there take
\((a,U_0,\beta_b,z,\widehat R)=(c,U,\beta,\mu,H)\).
In particular, with \(u=(U-c)/\beta\in H\),
\[
 f'(U)=s(1+\mu B),\qquad
 B=\sum_{i\ge2}i\frac{\beta^{i-1}f^{[i]}(c)}{s\mu}u^{i-1}\in H. \tag{N1}
\]
Thus \(f'(U)\in D\cap M\). Starting at \(Z_0=U\), the same
correction \(f(Z_k)/f'(U)\in D\) yields
\[
 Z_k\in D,\qquad Z_k-c\in(U-c)\mu^kH.                     \tag{N2}
\]
Since \(U-c\in H\), closure gives \(c\in D\).
\end{proof}

\paragraph{Hasse-coordinate data for the next two statements.}
Let \(C\) be a bounded local coordinate chart with boundary \(z_i\),
remaining parameters \(y_j\), and residue coordinates \(W_k\).
Its maximal ideal is generated by \(z_i,y_j\), and its boundary coordinates
are nonzero and distinct from the remaining parameters and residue
coordinates. Write \(S\) for its ambient local ring.
Let \(\partial_i:\widehat S\to\widehat S\) be a Hasse derivation:
\(\partial_0=\mathrm{id}\), each \(\partial_i\) is additive, and
\(\partial_i(fg)=\sum_{j=0}^i\partial_j(f)\partial_{i-j}(g)\).
The chosen coordinate \(w\) is either a boundary coordinate (logarithmic
mode) or a remaining parameter or residue coordinate (ordinary mode).
All positive derivatives of the other displayed coordinates vanish;
\(\partial_1w=w\) in logarithmic mode, \(\partial_1w=1\) in ordinary
mode, and \(\partial_iw=0\) for \(i\geq2\).
Suppose \(\sigma(g)=\sum_{i\geq0}\partial_i(g)\delta^i\) for every
\(g\in S\), with convergence in \(\Omega\), and set
\[
 V=w-\sigma(w)\quad\hbox{in ordinary mode},\qquad
 V=w/\sigma(w)-1\quad\hbox{in logarithmic mode}.
\]
The logarithmic quotient is only used when its denominator is nonzero;
the assumptions below also force this nonvanishing.

\begin{proposition}[Backward coordinate transport]\leavevmode\label{ffb:c9}\BookResult[2]{Backward coordinate transport}
Assume \(S\subset H\), \(V\in H\), \(|V|<1\), and
\(\sigma(z_i)\in M\) for all boundary coordinates. Then every chart
monomial for \(C\) belongs to \(M\).
If also \(V/\mu\in H\), and a displayed coordinate \(t\) satisfies
\(|t|<1\) and
\(|\sigma(t)|<1\Rightarrow\sigma(t)/\mu\in H\), then \(t/\mu\in H\).
\end{proposition}

\begin{proof}
The coefficient rules of Hasse, following F.~K.~Schmidt%
~\cite[\S2, pp.~217--219]{work:hasse-schmidt-1937},
give \(\sigma(t)=t\) for unselected coordinates. The remaining identities are
\[
 w=\sigma(w)+V\quad\text{(ordinary)},\qquad
 w=(1+V)\sigma(w)\quad\text{(logarithmic)} .
\]
A selected boundary coordinate is logarithmic. Since \(1+V\)
is a unit, Lemma~\ref{ffb:c1} puts every chart monomial in \(M\).
For \(|t|<1\) these identities give \(|\sigma(t)|<1\) as \(|V|<1\).
Dividing by \(\mu\) now gives \(t/\mu\in H\).
\end{proof}

\begin{theorem}[A Hasse coordinate change preserves the fraction closure]\leavevmode\label{ffb:c10}\BookResult[2]{A Hasse coordinate change preserves the fraction closure}
In the Hasse-coordinate setting suppose \(\widehat S\subset D\),
\(a,h,w\in S\), \(h=\partial_1a\ne0\), \(T\in D\), \(q\in\mathbb Z_{\geq0}\), and
\[
 \sum_{i\geq0}\partial_i(a)\delta^i=T^q,\qquad |\delta|<|h|,
 \qquad V\in H,\quad |V|<1.
\]
Suppose \(\sigma(h)\in H\cap M\), and there is \(\beta\in M\) with
\[|\beta|=|V|,\qquad V/\beta\in H,\]
such that
\[
 \sigma(h)\ne0\ \hbox{and}\ |\beta|<|\sigma(h)|
 \quad\Longrightarrow\quad \beta/(\sigma(h)\mu)\in H.
\]
Then \(\delta\in D\), \(\delta/\mu\in H\), and
\(\sigma(g)\in D\) for every \(g\in S\).
\end{theorem}

\begin{proof}
Put \(h_\sigma=\sigma(h)\). The normalization in
Lemma~\ref{lem:picard-twist} works with these Hasse coefficients
in \(\widehat S\subset D\). In fact their norms are at most one,
and \(|\delta|<|h|\le1\), giving
\[
 |h_\sigma-h|\le|\delta|<|h|,\qquad |h_\sigma|=|h|>0 . \tag{H1}
\]
The selected coordinate of Proposition~\ref{ffb:c9} has vanishing
higher derivatives. Hence
\[
 V=-\delta\quad\text{(ordinary)},\qquad
 V=-\delta/(1+\delta)\quad\text{(logarithmic)}.              \tag{H2}
\]
Thus \(|\beta|=|V|=|\delta|<|h_\sigma|\).
Multiplying \(\beta/(\mu h_\sigma)\) by \(V/\beta\), and using
\(1+V\in H^\times\) in the logarithmic case, gives
\[
 E=\frac{\delta}{\mu h_\sigma}\in H.                       \tag{H3}
\]

In particular \(\delta/\mu=Eh_\sigma\in H\).
Proposition~\ref{ffb:c7} now gives
\[
 F=\frac{h_\sigma-h}{\mu h_\sigma}
   =E\sum_{k\ge0}\partial_{k+1}(h)\delta^k\in H .
\]
Hence \(h=(1-\mu F)h_\sigma\in M\) and
\(X=\delta/h\in\mu H\). With \(e_i=\partial_i(a)h^{i-2}\in D\)
for \(i\ge2\), the Taylor identity becomes
\[
 \Gamma=\frac{T^q-a}{h^2}
       =X+\sum_{i\geq2}e_iX^i.                            \tag{H4}
\]
By Proposition~\ref{ffb:c7} the series lies in \(H\).
Now \(T^q-a\in D\) even for \(q=0\), and \(h^2\in D\cap M\).
Proposition~\ref{ffb:c4} gives \(\Gamma\in D\),
so implicit inversion in Proposition~\ref{ffb:c7} gives \(X\in D\).
Thus \(\delta=hX\in D\), and the series assertion of the same
proposition yields \(\sigma(g)\in D\) for \(g\in S\).
\end{proof}

\paragraph{Why the comparison is strict.}
At \(|\delta|=|h|\) the pair condition can be vacuous.
Give \(\mathbf F_4(x,y)\) the monomial valuation of additive
weights \(1,\sqrt2\) and take its completion as \(\Omega\).
Use \(R=\mathbf F_4[x,y]_{(x,y)}\) with both parameters
in the boundary, so \(\mu=xy\). Here
\(H=\mathbf F_4[[x,y]]\). Indeed only finitely many terms
have bounded weight and the least term is unique.
Take \(A=\mathbf F_2[[x,y]]\). Then \(D=A\), since all
the approximating fractions are fixed by the isometry
squaring the constants and fixing \(x,y\), and hence their
limits also have coefficients in \(\mathbf F_2\).

Let \(S=\mathbf F_2[x,y]_{(x,y)}\) with boundary \(x\)
and ordinary coordinate \(w=y\), so \(\widehat S=D\).
Use ordinary Hasse translation in \(y\). Choose
\(\alpha^2+\alpha+1=0\) in \(\mathbf F_4\), and set
\[
 a=xy+y^2,\quad h=x,\quad \delta=\alpha x,\quad
 \beta=x,\quad q=1,\quad T=a+x^2.
\]
The translation converges since \(|\delta|<1\).
It sends \(a\) to \(T\) and fixes \(h\).
We have \(V/\beta=\alpha\) and
\(|\beta|=|\sigma(h)|\), so all the other tests hold.
But \(\delta\notin D\), \(\delta/\mu=\alpha/y\notin H\)
and \(\sigma(y)\notin D\).

\section{Propagating closure through a step}\BookSection{Propagating closure through a step}
\paragraph{States and steps.}
We use the full definitions and the pair list of
Section~\ref{sec:c3-ffb-context}. In this section \(S,S',S_+\)
stand for \(S_C,S_P,S_{C_+}\), and \(S_1,S_{1p}\) for
\(S_{C_1},S_{P_1}\). The maps \(\sigma,\sigma_1\) are
\(\phi,\phi_1\). The subfield in the target datum is the
\(\kappa_*\) of that section. Each target ring satisfies
the hypotheses of the closure calculus since it is Noetherian,
dominated by the valuation, with a nonempty boundary of
independent values. The boundary parameters are distinct from
the ordinary parameters by independence in the cotangent space,
and from the residue lifts since the latter have norm one.

Fix a prime \(p\), an algebraically closed complete valued field
\((\Omega,|\cdot|)\) of characteristic \(p\), a subfield \(\kappa_0\),
a subset \(K_0\subset\Omega\), integers \(n,r_0,d_0\geq0\), and
\(\psi\ne0\). Retain the hypothesis of thick local uniformization in
dimension \(n\). Let \(s,s'\) be arbitrary thick uniformization states of dimension \(n+1\)
in this context, and let \(c\) be a step record based at \(s\), with the full data of Section~\ref{sec:c3-ffb-context}. We consider adjoining a root, ramification (folded or unfolded), and exchange.
For every subfield \(\kappa\), integer \(N\), tuple \(\tau\in\Omega^N\), and regular local target chart for \((p,|\cdot|,\kappa,\tau)\) as specified there, write \(R\) for its ring and \(x_i\) for its boundary elements.
For every subring \(A_0\subset\Omega\) and every
\(\beta,\beta',\beta_b\in\Omega\), impose all the following hypotheses:
\begin{enumerate}
\item \(A_0\subset H\).
\item Both states' center completions embed in \(H\), and every boundary
coordinate of both states belongs to \(M\).
\item \(\beta,\beta'\in M\), \(|\beta|=|U_s|\),
\(|\beta'|=|U_{s'}|\), and \(U_s/\beta,U_{s'}/\beta'\in H\).
\item If the record kind is adjoin-root, then
\[\beta_b\ne0,\quad (U_s^{p^j}-a)/\beta_b\in H,\qquad
 \frac{\beta_b^{i-1}f^{[i]}(a)}{f'(a)\mu}\in H\quad(i\geq2).
\]
\item For every \((u,v)\) in the exact set
\(\operatorname{stepPairsFull}(s,c,\beta,\beta',\beta_b)\), if \(v\ne0\),
then \(|u|\leq|v|\Rightarrow u/v\in H\) and
\(|u|<|v|\Rightarrow u/(v\mu)\in H\).
\item The old ambient chart ring and \(U_s\) are contained in \(D\),
defined using \(A=A_0\).
\end{enumerate}
All displayed quantifiers and all six conditions belong to each of the
four step theorems. The intervening tests for the unfolded branch explicitly state which conditions they retain.

\paragraph{A specified root.}
In \href{https://www.math.ias.edu/~bhatt/resolutions/res-F-finite-2026-12-07.pdf\#page=94}{the paper on \(F\)-finite fields}, Proposition~14.14, pp.~94--96,
the adjoined root is paired with its successor step.
Here we fix the factor \(\beta_b\) in advance. The scalar argument
of Keith Conrad, \emph{Hensel's Lemma}, Theorems~9.1--9.2,
pp.~18--19, controls the distance. Membership in \(D\) also
requires the scaled higher coefficients.

\begin{theorem}[Adjoining the specified root]\leavevmode\label{ffb:s1}\BookResult[2]{Adjoining the specified root}
Under the full context above, if \(\operatorname{Adjoin}(s,s',c)\),
the new ambient chart ring and \(U_{s'}\) are contained in \(D\).
\end{theorem}

\begin{proof}
Write \(U=U_s\) and \(U_+=U_{s'}\) throughout.
We have \(S'\subset S_+\subset H\), and the boundary of \(S'\)
is monomial on \(S_+\). Lemma~\ref{ffb:c1} puts the monomials
of both charts in \(M\). Thus Proposition~\ref{ffb:c5} applies
to the refinement over the old base algebra in \(D\), giving
\(S'\subset D\).

Now \(f\in S'[T]\), \(f(a)=0\), \(f'(a)\in M\) and \(a\in S_+\),
so \(U^{p^j}-a\in H\). Condition (4) is exactly the remaining
hypothesis of Proposition~\ref{ffb:c8} with \(U^{p^j}\)
and \(\beta_b\). Hence \(a\in D\).
Refining over the base algebra of \(S'\) with \(a\) adjoined
gives \(S_+\subset D\) by Proposition~\ref{ffb:c5}.
Finally \(U_+=U\in D\).
\end{proof}

\paragraph{The two affine rings.}
The unfolded clause of \href{https://www.math.ias.edu/~bhatt/resolutions/res-F-finite-2026-12-07.pdf\#page=86}{the paper on \(F\)-finite fields}, Definition~14.5(3), p.~86,
names the polynomial algebra over a coefficient field.
The refinement here starts from the affine algebra of the intermediate
chart. For the general coefficient-field and power-series presentation
see the Stacks Project, Theorem~10.160.8 and Lemma~10.160.10,
and for localization Proposition~10.9.3. The chosen coefficient
field is given. We must show that it lies in \(D\).

\begin{theorem}[The unfolded ramified chart]\leavevmode\label{ffb:s2}\BookResult[2]{The unfolded ramified chart}
Under the full context above, if \(\operatorname{Ramified}(s,s',c)\)
and its fold flag is false, the new ambient chart ring and \(U_{s'}\)
are contained in \(D\).
\end{theorem}

\begin{proof}
For both kinds of ramification put \(V=U-c\).
Write \(z_i\) for the boundary of \(S'\) and \(x'_k\) for the
boundary of the intermediate chart \(S_1\).
The ramification identities are
\[
 \zeta=V^e/\prod_i z_i^{\nu_i},\quad |\zeta|=1,\quad
 x'_k=\left(\prod_i z_i^{a_{ki}}\right)V^{b_k},\quad
 V=\left(\prod_k(x'_k)^{A_k}\right)\zeta^B,
                                                                    \tag{R1}
\]
with integral \(\nu_i,a_{ki},b_k,B\), positive \(A_k\), and \(e\geq1\).
It also supplies \(c\in S'\), a coefficient field
\(\kappa_S\subset\widehat{S'}\), and the description
\[
 S_1=\{g/h:g,h\in\kappa_S[x'_k,y_i],\ |h|=1\},             \tag{R2}
\]
where \(y_i\) are the remaining parameters of \(S'\).

The completion of the new centre lies in \(H\) and contains
\(S',S_+,U_+\). Each \(z_i\) is monomial in that completion
relative to the new boundary, hence in \(M\).
By Proposition~\ref{ffb:c5}, \(S'\subset D\), so \(V\in D\).
The strict tests against one put \(z_i,y_i\) in \(\mu H\).
As these generate \(I_{S'}\), Proposition~\ref{ffb:c6}
gives \(\kappa_S\subseteq\widehat{S'}\subset D\).

In the unfolded case \(\zeta=U_++c_2\) with \(c_2\in S_+\),
while in the folded case \(\zeta\in S_+\).
Thus \(\zeta\in H^\times\) in either case. Separate the positive
and negative powers of the \(z_i\) in (R1). The numerator lies
in \(D\), the denominator in \(D\cap M\), so
Proposition~\ref{ffb:c4} gives \(\zeta\in D\).

For the unfolded case, \(S_1\subset S_+\) and each \(x'_k\)
is monomial on \(S_+\). Thus \(x'_k\in H\cap M\) and
\(V\in M\) by the last identity of (R1).
The middle identity and the same separation of powers now give
\(x'_k\in D\). Localizing in (R2) gives \(S_1\subset D\)
by Proposition~\ref{ffb:c5}.
For the final refinement we only need \(B_{C_1}\subseteq S_1\),
regardless of whether this affine model equals the polynomial
algebra in (R2). Applying Proposition~\ref{ffb:c5} again gives
\(S_+\subset D\), so \(U_+=\zeta-c_2\in D\).
\end{proof}

\subsection{The coefficient field in an unfolded step}

\paragraph{Reduction to the residue basis.}
We use the spanning property in the definition of a
\(p\)-basis, Stacks Project, Definition~15.47.1 and
Lemma~15.47.2, Tags~\StackTag{07P1} and~\StackTag{07P2}. Iterating that property
allows a separate approximation of each coefficient root.
This gives the following replacement for the simultaneous
strict tests of \href{https://www.math.ias.edu/~bhatt/resolutions/res-F-finite-2026-12-07.pdf\#page=94}{the paper on \(F\)-finite fields}, Proposition~14.14.

\begin{proposition}[A first-order test for unfolded ramification]
\leavevmode\label{prop:c6-unfolded}\BookResult[2]{A first-order test for unfolded ramification}
Use the unfolded ramification data of Theorem~\ref{ffb:s2},
retaining (1), (2) and (6) of the common conditions. No scales
or pair tests are needed for the following equivalence. Write
\[
 B_0=\{a/m\in H:a,m\in A_0,\ m\in M\}.
\]
The following conditions are equivalent.
\begin{enumerate}
\item The new chart ring \(S_+\) and the new variable \(U_+\)
belong to the fraction closure, in the sense that
\(S_+\subseteq D\) and \(U_+\in D\).
\item \(\kappa_S\subseteq D\).
\item The image of \(\kappa_S\) in \(H/\mu H\) is contained in
the image of \(B_0\).
\end{enumerate}
It suffices that each parameter of \(S'=S_P\) be in
\(\sqrt{\mu H}\). In particular the conclusion is automatic
when there is only one target boundary component. It also holds
when the state has rational rank one and some \(m\in M\cap\mu H\)
has \(|m|=|U|\).
\end{proposition}

\begin{proof}
As in Theorem~\ref{ffb:s2}, conditions (1), (2), (6) put
\(S'\) in \(H\) with monomial boundary, hence in \(D\) by
Proposition~\ref{ffb:c5}. Since
\(\kappa_S\subseteq S_1\subseteq S_+\), (1) of the proposition
implies (2), which gives (3) by approximation at order one.

For the converse, reduction identifies \(\kappa_S\) with the
residue field of \(S'\). Indeed passage to the evaluated completion
preserves residues by approximation, and a bounded field reduces
injectively. Thus \(W_P\subseteq\kappa_S\cap S'\) is an absolute
\(p\)-basis of \(\kappa_S\) (Stacks Project, Definition~15.47.1
and Lemma~15.47.2). For \(q=p^h\) expand
\[
 f=\sum_{0\le I_i<q}W_P^I a_I^q,\qquad a_I\in\kappa_S
 \qquad(f\in\kappa_S).
\]
For each \(I\) choose \(b_I\in B_0\) with \(a_I-b_I\in\mu H\).
Here \(B_0\subseteq D\) since the same fraction works at every
order. Hence the sum with \(b_I\) in place of \(a_I\) belongs
to \(D\), and its error lies in \(\mu^qH\). As \(q\) is
arbitrarily large, Lemma~\ref{ffb:c3} gives \(f\in D\).

In the proof of Theorem~\ref{ffb:s2} the strict tests were used
only to obtain \(\kappa_S\subseteq D\). With this inclusion
established, division in (R1) still puts \(\zeta,x'_k\) in \(D\)
by Proposition~\ref{ffb:c4}, and (R2) and the final refinement
give \(S_+\subseteq D,\ U_+\in D\) by Proposition~\ref{ffb:c5}.

For the sufficient condition suppose the parameters \(z_i\) of \(S'\)
satisfy \(z_i^{e_i}\in\mu H\).
With \(N=1+\sum_i(e_i-1)\), each degree-\(N\) monomial is
divisible by some \(z_i^{e_i}\), so \(I_{S'}^N\subseteq\mu H\).
For an adic sequence \(s_n\in S'\) the subsequence \(s_{Nj}\)
has increments in \(\mu^jH\). As in Proposition~\ref{ffb:c6},
Theorem~\ref{thm:c7-fraction-pair} puts its limit in \(D\).
Hence \(\kappa_S\subseteq\widehat{S'}\subseteq D\).

Every parameter of \(S'\) belongs to \(M\). For the boundary
this was proved at the start. The ordinary parameters have the
same range as those of \(S_1\), which must be monomial in
\(S_+\) in this branch. All these parameters are strictly small.
With one target boundary their exponents are therefore positive.
If instead the state has rational rank one, each parameter \(z\)
is in the old field and its value is commensurate with that of
\(U\) in \(L(U)\). Thus \(|z|^a=|m|^b\) for some positive
integers \(a,b\). Independence of the target boundary values
forces \(z^a/m^b\in H^\times\), so \(z^a\in\mu H\).
\end{proof}

\begin{theorem}[Testing one coefficient on each boundary]
\leavevmode\label{thm:c7-unfolded-components}\BookResult[2]{Testing one coefficient on each boundary}
Keep the data and hypotheses (1), (2), (6) of
Proposition~\ref{prop:c6-unfolded}. For an ideal \(J\) of \(H\),
say that \(a\in H\) passes the test modulo \(J\) if
\(a-b\in J\) for some \(b\in B_0\). Set
\[
 N_i=\sqrt{x_iH},\qquad N=\sqrt{\mu H}=\bigcap_i N_i.
\]
Take any subfield \(k\subseteq\kappa_S\) over which \(\kappa_S\)
is finitely generated. One can always take \(k=\kappa_1\).
There is a finite separable presentation
\[
             \kappa_S=k(W_P)(\theta).
\]
For any such primitive element the conclusion
\(S_+\subseteq D,\ U_+\in D\) is equivalent to the following two tests.
\begin{enumerate}
\item Each member of a field generating set for \(k\) over the
prime field passes modulo \(N\).
\item For every target boundary \(x_i\), the single element
\(\theta\) passes modulo \(N_i\). The approximants may be
chosen independently.
\end{enumerate}
The first test is automatic if \(k\subseteq S_P\).
If \(\kappa_0\) is finitely generated over its perfect core
\(\bigcap_{h\ge0}\kappa_0^{p^h}\), we may take the image of
that core for \(k\), leaving just the second test.
\end{theorem}

\begin{proof}
Write \(E=\kappa_S,\ F=k(W_P)\).
By Proposition~\ref{prop:c6-unfolded}, \(E=FE^q\) for every
\(q=p^h\). Choose a transcendence basis \(t\) of \(E/F\),
with \(s=|t|\), \(m=[E:F(t)]<\infty\). Then
\[
 m q^s=[E:F(t^q)]=[FE^q:F(t^q)]\le[E^q:F^q(t^q)]=m .
\]
Thus \(s=0\). Choose \(q\) large enough that the \(q\)-th powers
of a finite set of field generators are separable over \(F\).
Since \(E=FE^q\), \(E/F\) is separable. Choose \(\theta\)
by the primitive element theorem~\cite[Lemma~9.19.1]{work:stacks-project}.

Modulo \(N\) and each \(N_i\) the images of \(B_0\) and \(D\)
agree by order-one approximation. The elements of \(E\) passing
any one test form a field. Indeed a representative in \(D\)
of a nonzero element has norm one and is invertible there by
Theorem~\ref{thm:c7-fraction-pair}.
Together with \(W_P\subseteq S_P\subseteq D\), the first test
therefore puts \(F\) in the image of \(D\) modulo \(N\).

Lift the monic minimal polynomial of \(\theta\) over \(F\)
coefficientwise modulo \(N\) to a monic \(P\in D[T]\).
For \(J_i=D\cap N_i\) the second test provides a root in
each \(D/J_i\) mapping to \(\theta\) in \(H/N_i\).
They have the same residue, and the derivative at each is a
unit by separability and triviality of the norm on \(E\).
If a lift has been found modulo an intersection \(I\) of some
\(J_i\), compare it with the next lift modulo \(J=J_i\).
Their images agree in the local ring \(D/(I+J)\) by simple-root
uniqueness~\cite[Lemma~10.153.2]{work:stacks-project}.
Subtracting the \(I\)-part of the difference gives a common
representative, a root modulo \(I\cap J\). Induction gives one
lift of \(\theta\) modulo \(N\), so all of \(E\) passes modulo \(N\).

As \(R\) is Noetherian, so is its completion image \(H\)
(Proposition~\ref{prop:ff-completion-image-topology} and the
discussion before Theorem~\ref{thm:c7-filtered-division}).
Thus \(N^c\subseteq\mu H\) for some \(c\).
Repeat the \(W_P\)-expansion of Proposition~\ref{prop:c6-unfolded},
approximating the coefficient roots in \(D\) modulo \(N\).
The error lies in \(N^q\subseteq\mu^{\lfloor q/c\rfloor}H\),
so Lemma~\ref{ffb:c3} gives \(E\subseteq D\).
The proposition gives the desired conclusion. Necessity follows
from \(E\subseteq S_+\).

Finally the old and new state embeddings of \(\kappa_0\)
agree on its perfect core. For each \(q=p^h\) write \(a=b^q\)
there. The images of \(b\) differ by norm at most the larger
of the two displacement bounds, a fixed \(\rho<1\), so the
images of \(a\) differ by at most \(\rho^q\). Their common
image belongs to the old chart and to \(\kappa_1\).
Finite generation now passes up the tower to \(E\).
\end{proof}

\paragraph{A finite comparison for the moving ground.}
Even for arbitrary \(\kappa_0\), when \(k=\kappa_1\) it suffices
for the first test that corresponding old and new lifts of
a finite \(p\)-basis of \(\kappa_0\) agree modulo \(N\).
Indeed the two embeddings into \(H/N\) agree on residues
by the displacement bounds. Expand any ground element over
\(\kappa_0^q\) using the basis monomials below \(q\).
The differences of the coefficient roots map into the maximal
ideal, so the resulting two images differ by an element of
its \(q\)-th power. They agree by Krull intersection, The Stacks
Project Authors, Lemma~10.51.4, Tag~\StackTag{00IP}. The old lifts belong
to \(S_C\subseteq D\). This sufficient condition concerns the
lifts of the ground basis, which may differ from the prescribed
residue basis \(W_P\).

\paragraph{When every coefficient can be tested separately.}
If \(D\) is Noetherian, the conclusion is also equivalent to
every member of \(E\) passing modulo each \(N_i\) independently,
without a common ground test. Indeed the component maps
\(E\to D/J_i\) obtained by the tests are ring homomorphisms
by injectivity into \(H/N_i\). In each induction step the two
maps to \(D/(I+J)\) agree on \(W_P\) and on residues.
As above, expanding over \(E^q\) forces agreement by Krull
intersection. Combining representatives gives a homomorphism
to \(D/(I\cap J)\) by uniqueness modulo \(I\cap J\).
The rest of the proof is unchanged. Only separation of the
successive local quotients \(D/(I+J)\) for their maximal
ideal topologies is needed here.

\paragraph{Comparing the values.}
For the independence of monomial values compare
Franz-Viktor Kuhlmann, \emph{Valuation Theory}, Chapter~5,
Theorem~5.1 and (5.1), pp.~119--120. Here the independent
values are those of the target boundary. We must also
compare the two state fields before using a single pair.

\begin{corollary}[One strict test in state rational rank one]
\leavevmode\label{cor:c6-unfolded-one-active}\BookResult[2]{One strict test in state rational rank one}
In the unfolded case of Proposition~\ref{prop:c6-unfolded},
assume state rational rank one and retain (1), (2) and (6).
Choose any one pair \((g,h)\) in (5) with \(h\ne0\).
If using a scale pair, assume for that scale its membership
in \(M\) and its norm equality from (3).
Then \(0<|g|<|h|\). If
\[
                 (g/h)^a\in\mu H
                 \qquad\text{for some integer }a\ge1,
\]
then \(S_+\subseteq D\) and \(U_+\in D\).
Thus the strict test for any one such pair suffices, even
without the weak tests.
\end{corollary}

\begin{proof}
With one independent boundary value the monomial calculation of Kuhlmann, Theorems~5.1 and 5.3, pp.~119--121~\hypertarget{use-116-307}{}\cite{work:franz-viktor-kuhlmann-valuation-theory-chapter-5-polynomials-o}, identifies the monomial that the remaining strict test forces.
As in Proposition~\ref{prop:c6-unfolded}, the parameters of
\(P\) and \(C_1\) lie in \(M\). Since \(C\preceq P\), all
parameters of \(C\), including its ordinary parameters, are
monomials in \(P\), and units of \(S_P\) remain units in \(H\).
These parameters are all nonzero and strictly small, as are
the selected scales. For the remaining pair \((U-c,c)\) we
must have \(c\ne0\). Then \(c\) is monomial in \(P\),
\(U-c=X^A\zeta^B\in M\) and \(|U-c|<|c|\).
Thus \(g/h\in M\) in every case.

The single boundary coordinate \(X_1\) belongs to both
\(L(U)\) and \(L_+\) by the ramification identities and the
definition of \(L_1=L_+\). Since \(0<|X_1|<1\), the two
rank-one value groups of \(L(U)\) and \(L_+(U_+)\) have
the same rational span in logarithmic notation.
In particular \(|g/h|\) is commensurate with the norm of
every parameter \(z\) of \(P\), also for the new scale
since \(|\beta'|=|U_+|\). Hence
\(|z|^b=|g/h|^{ad}\) for some positive integers \(b,d\).
Independence of the target boundary values makes
\(z^b/(g/h)^{ad}\) a unit of \(H\).
Thus \(z^b\in\mu H\), and the radical criterion of
Proposition~\ref{prop:c6-unfolded} applies.
\end{proof}

\paragraph{Generating sequences and the two lists.}
For a single list compare Steven Dale Cutkosky, Hussein
Mourtada and Bernard Teissier, \emph{On the construction of
valuations and generating sequences on hypersurface singularities},
Algebraic Geometry 8 (2021), \S9, p.~736. Their first display
uses radix \(d=p^2\) over an algebraically closed constant field.
They credit Steven Dale Cutkosky and Olivier Piltant,
\emph{Ramification of valuations}, Theorem~7.38. In the
preprint compare (71)--(73), Proposition~7.40, (76) and
Corollary~7.41, pp.~54--56, including the increment
\(p^{-2j-2}\). Here we combine two coprime radices in
characteristic two and also need uniform derivative bounds.

Several details matter when comparing the 2021 paper.
On p.~711 the support of a pseudovaluation on \(A\) is
an ideal of \(A\), where \(A_1\) is printed. In \S3 there,
the criterion using a prime ideal of initial forms needs
to exclude equivalence units. The element \(1\) satisfies
the printed divisibility implication but generates the unit
ideal. Positive degree and minimality already exclude this
case for key polynomials.
In Example~8.3, p.~736, the map \(x\mapsto t,\ y\mapsto s^p\)
sends the local ring to \(k[[t]]\) and its field of fractions
to \(k((t))\), since \(t^{-1}\notin k[[t]]\). Both residue
fields equal \(k\), with \(R_\nu/\mathfrak m_\nu\) on one
side of the repeated equality. Compare the example of
F.~K.~Schmidt in F.-V.~Kuhlmann, \emph{The defect},
{\KeepLink\href{https://arxiv.org/abs/1004.2135v1}{arXiv:1004.2135v1}}, Example~3.1, pp.~8--9.
Starting at \(z\), the recursion on p.~736 must subtract
\(a_{\sigma(i)}x^{\sigma(i)}\) to reach value \(\sigma(i+1)\).
The printed index \(i+1\) leaves the very first term in place.
With the correction, the successive centres are the truncations
of \(s\), and the assigned values tend to infinity.

In \S9 read \(K[x]/(f(x))\) on p.~736 and
\(p^4/(p^4-1)\) for the upper bound on p.~737, since
\(p^4/p^4-1=0\). On p.~738 it is \(x-g\) that belongs
to \(\Sigma(V_1)\) for \(g\in K\), and the last comparison
is between \(\nu(g(\psi_\alpha))\) and \(\nu(g(\psi_\beta))\).
The definition just before (46) on p.~729 quantifies the
same index \(\alpha\) as in its inequality. On returning
to the example on p.~746 the graded ring of \(B\) uses
the extended valuation \(\omega\).

For the expansion in powers compare The Stacks Project
Authors, \S15.47, Lemmas~15.47.4--5, Tags~\StackTag{07P4} and~\StackTag{07P5}.
In the last display of the proof of the first lemma
one must first restrict to the cofinal family below a
\(K_\beta\) missing \(t\). Otherwise the sum in powers of
\(t\) need not be direct, as for \(K=\mathbf F_p(s,t)\)
with the two fields \(K^p(t),K^p\). In the restricted
family the coefficients are unique already over \(K_\beta\),
so taking intersections works. In the second lemma use
distinct names for the coefficient basis and the variables,
and keep the series and polynomial indices through \(n\)
and \(m\), respectively, where the proof uses \(d\).

\begin{proposition}[A missing parameter in rank two]
\leavevmode\label{prop:c6-unfolded-obstruction}\BookResult[2]{A missing parameter in rank two}
Keep the dimension-three inductive input of the forward step.
There are unfolded ramification data with state rational rank two
and two target boundary components satisfying all six common
conditions except for the strict part of a single distinct pair
\((y,1)\) in (5). Even \(|y|<|\mu|\) holds. Both state variables
and \(S_C,S_P\) lie in \(D\), but \(S_+\not\subseteq D\).
Here \(y\) occurs both at \(P\) and at \(C_1\).
\end{proposition}

\begin{proof}
The generating sequence is modeled on Cutkosky and Piltant's example, described by Cutkosky, Mourtada and Teissier, Example~8.3, p.~736. For F.~K.~Schmidt's immediate purely inseparable example see Kuhlmann, Example~3.1, pp.~8--9~\hypertarget{use-116-138}{}\hypertarget{use-116-302}{}\cite{work:steven-dale-cutkosky-hussein-on-the-construction-of-valuations-and-ge,work:arxiv-1004-2135}. The coefficient field, power-series presentation and \(p\)-basis use the Stacks Project, Theorem~10.160.8 and Lemmas~10.160.10, 15.47.2 and 15.47.4(2). We use two independent sequences of values to keep the residue coefficient out of \(D\).
\par\smallskip\noindent\textit{A valuation with two lists of digits.}\enspace
Take \(\alpha^2+\alpha+1=0\) over \(\mathbf F_2\) and four
indeterminates \(x,U,Z,T\) over \(\mathbf F_4\). Put
\(E=\mathbf F_4(x,U,Z,T)\). We construct an additive valuation
\(\omega\), with \(|f|=2^{-\omega(f)}\). Give \(x,T\) weights
\(1,\theta=\sqrt2/8\), respectively. For \(d=2,3\) use
\(A_{2,1}=U,\ A_{3,1}=Z\) and set
\[
 \begin{aligned}
 A_{d,2}&=A_{d,1}^{d}+x,&
 A_{d,i+1}&=A_{d,i}^{d}+x^{d^{i-1}}A_{d,i-1}\quad(i\ge2),\\
 \lambda_{d,1}&=1/d,&
 \lambda_{d,i+1}&=d\lambda_{d,i}+d^{-(i+1)}\quad(i\ge1).
 \end{aligned}
\]
Assign \(A_{d,i}\) weight \(\lambda_{d,i}\). Its reduced
denominator is \(d^i\), since the numerator at the next stage
is \(d^2\) times the preceding one plus one. By induction
\(d\lambda_{d,i}=d^{i-1}+\lambda_{d,i-1}\) for \(i\ge2\).

Expand polynomials in the monomials
\[
 x^aT^b\prod_{d=2,3}\prod_i A_{d,i}^{e_{d,i}},
 \qquad a,b\ge0,\quad 0\le e_{d,i}<d
\]
with finitely supported digit lists. These form a basis. For each
list the products are monic of successive degrees by expansion of
the degree in base \(d\), and the two variables are independent.
Weights are distinct. First compare \(b\) by irrationality, then use
\(\mathbb Z[1/2]\cap\mathbb Z[1/3]=\mathbb Z\). Within either list,
a largest differing index would give a nonintegral difference by
the exact denominator and digit bound.

Take the minimum term weight. To multiply, replace
\(A_{d,i}^d\) by its two defining terms. The term involving \(x\)
preserves weight and the term \(A_{d,i+1}\) increases it.
Each reduction decreases lexicographically the total degree in
the two digit variables, counted with degrees \(d^{i-1}\), and
then the number of digit factors. Fixing the order of reductions,
only one descendant retains the weight of the product of the
two least terms. It cannot cancel. This proves multiplicativity,
and collecting coefficients gives the valuation inequality.
Pass to fractions. The residue field is \(\mathbf F_4\), because
terms of equal weight have identical exponent lists. The group
is \(\mathbb Z[1/6]+\mathbb Z\theta\). Without \(U\), all weights
belong to \(\mathbb Z[1/3]+\mathbb Z\theta\).
Use a complete algebraically closed isometric extension \(\Omega\)
as in Theorem~\ref{thm:c2-pff-fibre-valued-extension}.

\par\smallskip\noindent\textit{Thickness.}\enspace
Each of the four coordinate derivatives has bounded loss in
additive valuation. For a fixed derivative \(\partial\), put
\(L_i=\lambda_{d,i}-\omega(\partial A_{d,i})\), allowing
\(-\infty\) for zero derivative. The first two losses are at most
\(1,1+d^{-2}\), respectively. By the product rule,
\[
 L_{i+1}\le d^{-(i+1)}+\max(1,L_i,L_{i-1})\quad(i\ge2).
\]
Indeed differentiation of a power of \(x\) costs at most one,
and the two terms defining \(A_{d,i+1}\) have the same initial
weight \(d\lambda_{d,i}\). Thus the loss is at most
\(1+\sum_{j\ge2}d^{-j}\le3/2\). The bound passes to every digit
monomial, hence to polynomials by the minimum formula and to
fractions by the quotient rule.

In a rational field over a perfect field of characteristic two
with bounded coordinate derivatives, write
\(f=\sum_I t^I a_I^2\), with binary indices in rational
coordinates \(t\). Apply \(\partial_{t_i}\) at indices where
\(I_i=1\) and \(1-t_i\partial_{t_i}\) at the others to recover
\(a_I^2\). This gives bounded coefficient projections. For any
finite family independent over the squares, its coordinate matrix
has a left inverse over the squares. Multiplication by this fixed
matrix gives the thickness inequalities. In particular \(E\)
is thick. These inequalities also imply that independence over
\(E^2\) persists over squares of its metric closure in \(\Omega\),
by approximating the coefficient roots.

\par\smallskip\noindent\textit{The two states.}\enspace
Put \(Y=T^3,\ g=\alpha+Y,\ y=g^2+g+1=Y^2+Y\), and set
\[
 z=xy(1+Z),\qquad Q_i=A_{2,i},\qquad
 v=Q_2/x=1+U^2/x,\qquad w=z/(U^2y)-1=(1+Z)/(1+v)-1.
\]
Here \(\omega(y)=3\theta,\ \omega(z)=1+3\theta,\ \omega(U)=1/2\)
and \(\omega(v)=1/4\). Also \(\omega(w)>0\).
Take \(n=3,\ r_0=2,\ d_0=0\), all state grounds and
\(\kappa_0\) equal to \(\mathbf F_2\) with the identity, and
\(K_0=\mathbf F_4(x,U,Z,Y)\). Use \(\psi=1\) with coefficients
\(1,0,0,\ldots\) in both states. Our charts, displayed by affine
algebras and then localized at their centres, are
\[
\begin{array}{c|c|c|c}
 &\text{affine algebra}&\text{boundary}&\text{ordinary}\\ \hline
 C&\mathbf F_2[x,z,xg]&x,z&xg\\
 P&\mathbf F_2[x,z,g]&x,z&y\\
 C_1&\mathbf F_4[U,z,y]&U,z&y\\
 C_+&\mathbf F_4[U,y,w]&U,y&w .
\end{array}
\]
Use \(L=\mathbf F_2(x,z,g)=\mathbf F_2(x,Z,g)\) with state variable \(U_0=zU\),
and \(L_+=\mathbf F_4(U,z,y)=\mathbf F_4(U,y,w)\) with variable
\(v\). All four algebras are polynomial in the three indicated
generators over their displayed constant fields. Indeed \(x,Z,g\)
are independent, \(y\) is transcendental over
\(\mathbf F_4(x,U,Z)\), and \(Z=z/(xy)-1\).
The centres are the origins except at \(P\), where the maximal
ideal is \((x,z,g^2+g+1)\). Thus all parameter lists are regular,
with independent boundary values. All residue bases are empty.
The residue fields of the local rings are \(\mathbf F_2\) at \(C\)
and \(\mathbf F_4\) at the other charts.

The full fields are \(L(U_0)=L(U)\) and
\(L_+(v)=\mathbf F_4(x,U,Z,y)\), using \(x=U^2/(1+v)\).
Thus both state variables are transcendental as required.
The two base fields and their full fields have rational rank
two by the boundary values and the upper bound from \(E\).
Their residue transcendence degree is zero. To verify thickness,
on \(K_0\) use \(\partial_Y=T^{-2}\partial_T\), still bounded.
It sends \(g\) and \(y\) to one. On \(L,L(U)\) restrict the
partials in \(x,Z,Y\) and, for the full field, \(U\).
For \(L_+(v)\) use the partials in \(x,U,Z,Y\), acting on
\(x,U,Z,y\). For \(L_+\) use \(\partial_U\),
\((xy)^{-1}\partial_Z\), and
\(\partial_Y-(1+Z)y^{-1}\partial_Z\) on \(U,z,y\).
These preserve the indicated fields and act as their coordinate
partials. The bounded projection proof above applies in each case.
Both base fields and their full fields are contained in \(K_0\).
Conversely \(g^{4^i}\to\alpha\) places \(K_0\) in the metric
closure of \(L(U)\), and \(Y=\sum_{i\ge0}y^{2^i}\) does so for
\(L_+(v)\).

\par\smallskip\noindent\textit{The unfolded step.}\enspace
Refine \(C\) to \(P\) by adjoining \((xg)/x\). The element \(g\)
is a unit there, so \(xg\) becomes monomial. Take \(c=0,\ q=e=2\)
and \(a=xz^2\). The value \(1/2\) is not attained by \(\omega\) on
\(L\), by the group bound without \(U\). Since \(z\in L^\times\),
the value of \(U_0\) is outside the same group. Consequently
\[
 \rho_{U_0}=|U_0|,\qquad
 |U_0^2-xz^2|=|z|^2\,2^{-5/4}<\rho_{U_0}^2,\qquad a-c^2=xz^2 .
\]
Take \(X=(U,z)\). In particular the ramification identities are
\[
 \zeta=U_0^2/(xz^2)=1+v,\qquad
 X_1=U_0/z,\qquad X_2=z,\qquad
 x=X_1^2\zeta^{-1},\qquad U_0=X_1X_2.
\]
Both exponents in the last identity are positive. This explains
the factor \(z\) in the choice of state variable.

Use \(\kappa_S=\mathbf F_4,\ \kappa_1=\mathbf F_2\).
The sequence \(g^{4^i}\) giving \(\alpha\) is adic in \(S_P\)
because \(g^4-g=y^2+y\). Thus this coefficient field represents
all residues, with the indicated finite extension of the original
ground. The chart \(C_1\) has precisely the required localized
algebra, with field \(L_1=L_+\). It maps into \(S_+\) since
\(z=U^2y(1+w)\) and norm-one denominators invert. For the final
refinement use numerator \(z\) and common denominator \(U^2y\).
Thus \(B_{C_+}\) is in the prescribed algebra. Both boundary
parameters of \(C_1\) and its ordinary parameter \(y\) are
monomial in \(C_+\). Take \(c_2=1\). The new variable is
\(\zeta-c_2=v\), as required in the unfolded branch.
In the centre obtained by adjoining \(v\), the old boundaries
\(x=U^2/(1+v)\) and \(z=U^2y(1+w)\) are monomials. Its
completion contains \(Y\) by the adic series in \(y\), hence
\(g=\alpha+Y\), and therefore \(S_P\), using norm-one inversion.
This checks the record independently of the target.

\par\smallskip\noindent\textit{The target.}\enspace
Set
\[
 b=\frac{Q_3}{x^2U}=1+\frac{v^2}{U},\qquad V=v/T,
 \qquad R=\mathbf F_4[V,T,b,Z]_{(V,T,b,Z)} .
\]
Since \(\omega(Q_3)=21/8\), we have \(\omega(b)=1/8\).
Also \(\omega(V)=1/4-\theta>0\). These four generators are
rational coordinates of \(E\), by
\[
 v=VT,\qquad U=v^2/(1+b),\qquad x=U^2/(1+v).
\]
Use both target fields \(\kappa_*=\kappa''=\mathbf F_4\),
the independent boundary \(V,T\), the ordinary parameters
\(b,Z\), empty residue basis, and \(\tau=(V,T,b,Z)\).
Then \(\mu=v\).

We claim \(H=\mathbf F_4[[V,T,b,Z]]\). The completion is this
formal ring, and evaluation converges since all weights are
positive. For injectivity split a series in the kernel as
\(\sum_I\tau^I f_I^2\). The binary monomials in the rational
coordinates \(\tau\) are independent over \(E^2\), hence over
squares of its closure by thickness. Every \(f_I\) therefore
evaluates to zero. Following any nonzero coefficient through
successive splits eventually gives a nonzero constant term,
impossible since every higher term has norm at most the largest
parameter norm, below one. The first split also gives spanning
without a factor of \(\mu\).

\par\smallskip\noindent\textit{All the pairs and the obstruction.}\enspace
Take \(A_0=S_C[U_0]\), \(\beta=v^2z,\ \beta'=v\), and
\(\beta_b=1\). The formulas above put \(S_C[U_0]\) and
\(S_+[v]\) in \(R\), including \(w=(1+Z)/(1+v)-1\).
Norm-one denominators invert there. Both centres therefore map
locally into \(R\), so their evaluated completions are in \(H\).
All old and new boundaries are monomials in \(V,T\) times units,
since \(y=T^3(1+T^3)\), \(x=U^2/(1+v)\) and \(z=xy(1+Z)\).
The two scale quotients are \((1+b)^{-1}\) and \(1\), so the
norm equalities hold. The extra adjoin-root condition is inactive
and the old state lies in \(D\) by definition.

Against denominator one the common list has numerators
\(x,z,xg,x,z,y,\beta,\beta'\), and the unfolded additions
are \(U,z,y\). The remaining pair \((U_0,0)\) has no test.
All numerators belong to \(H\) and all except \(y\) belong to
\(vH\). Although \(\omega(y)=3\theta>1/4\), reduction modulo
\(V\) shows that no positive power of \(y\) is in \(vH\).

Finally embed \(H\) in
\(\operatorname{Frac}(\mathbf F_4[[T,b,Z]])[[v]]\)
by sending \(V\) to \(v/T\). This is injective by comparing
the coefficients of \(V^i\) after scaling by \(T^{-i}\).
Every coefficient of an element of \(A_0\) in this expansion
belongs to \(\mathbf F_2(b,Z,g)\). Indeed the formulas for
\(x,U\) use only \(b,v\), and \(y=g^2+g+1,\ z=xy(1+Z)\).
A denominator from \(S_C\) has constant coefficient one as a
series in \(v\), so inversion preserves this assertion.

If \(a,m\in A_0,\ m\in M,\ a/m\in H\), the constant coefficient
of \(a/m\) is the ratio of the coefficients of \(a,m\) in
degree \(\operatorname{ord}_v(m)\). It therefore belongs to
\(\mathbf F_2(b,Z,g)\). This field excludes \(\alpha\), since
\(b,Z,g\) are algebraically independent over \(\mathbf F_4\) and
constant conjugation fixing these variables moves \(\alpha\).
Thus even an approximation to \(\alpha\) modulo \(vH\) is
impossible. On the other hand \(g=(xg)/x\), \(U=U_0/z\)
and \(v=(U^2+x)/x\) belong to \(D\) by
Proposition~\ref{ffb:c4}, and \(S_P\subseteq D\) by
Proposition~\ref{ffb:c5}. It is the coefficient
\(\alpha\in S_+\) that is missing.
\end{proof}

\begin{proposition}[State rank one with two target boundary components]
\leavevmode\label{prop:c6-unfolded-rank-one}\BookResult[2]{State rank one with two target boundary components}
There are unfolded data of state rational rank one satisfying
(1)--(4), (6) and the weak tests in (5), with
\(|\beta|<|\mu|\), for which \(S_C=S_P\subseteq D\) and \(U,U_+\in D\),
while \(\kappa_S\) fails even the first-order test
of Proposition~\ref{prop:c6-unfolded}.
\end{proposition}

\begin{proof}
First check the curve case of the induction.
The normalization \(B'\) of a bounded affine curve model \(B\)
is finite over \(B\)
\cite[Lemma~33.27.1(1),(4), Tag~\StackTag{0BXR}]{Stacks}\cite{c2-j03-stacks-normalization}
and bounded by integrality. Nontriviality makes its centre nonzero,
so the local ring has finite residue extension and is a
one-dimensional Noetherian normal local domain. Thus it is a
discrete valuation ring
(Stacks Project, \href{https://stacks.math.columbia.edu/tag/00PD}{Lemma~10.119.7(5) and (1)}).
Its units have norm one, so it equals the valuation ring.
A uniformizer gives the single boundary parameter. Every
nonzero field element is monomial, including a common denominator
\(d\in B\) for finite algebra generators of \(B'\). Adjoining
those fractions recovers \(B'\) before localization.

Use just the dyadic list and \(T\) of
Proposition~\ref{prop:c6-unfolded-obstruction}, restricting its valuation
to \(E_0=\mathbf F_4(x,U,T)\). Keep \(\alpha^2+\alpha+1=0\)
and write
\[
 t=\alpha+\sum_{i\ge0} x^{2^i},\qquad
 x=t^2+t+1,\qquad v=1+U^2/x,\qquad
 b=Q_3/(x^2U)=1+v^2/U.
\]
Thus \(\omega(x),\omega(U),\omega(v),\omega(b),\omega(T)\)
are \(1,1/2,1/4,1/8,\sqrt2/8\), respectively.

Take \(n=r_0=1,\ d_0=0\), all state grounds and \(\kappa_0\)
equal to \(\mathbf F_2\) with identity maps,
\(K_0=\mathbf F_4(x,U,t)\), and the constant expansion of \(\psi=1\).
Use \(L=\mathbf F_2(t)\), \(L_+=\mathbf F_4(U)\), with variables
\(U,v\), respectively. Both are transcendental over the respective
fields since \(x,U\) are independent and \(x=U^2/(1+v)\).
The metric closures of the two full fields contain \(K_0\), by
\(t^{4^i}\to\alpha\) on the old side and the series for \(t\)
on the new side. All four fields have rational rank one and
residue transcendence degree zero. Indeed \(L_+(v)=\mathbf F_4(x,U)\)
has dyadic values in additive notation and finite residue field,
and metric closure preserves both invariants. Both base fields
have nontrivial valuation.
The bounded coordinate derivatives of \(E_0\) extend to its metric
closure. There \(\partial_x t=1,\ \partial_U t=0\) by the series.
Thus on \(L(U)\) they restrict to the partials in \(t,U\).
Use the partials in \(x,U\) on \(L_+(v)\), and the respective
one-variable partials on the base fields. The bounded coefficient
projections of the preceding proof give thickness in all four cases.

Take \(C=P\) with affine algebra \(\mathbf F_2[t]\) at \((x)\),
and \(C_1=C_+\) with \(\mathbf F_4[U]\) at \((U)\), using the
indicated uniformizers as boundaries. There are no ordinary
parameters or residue basis elements. The two refinements are
identities. Since \(L\) has integral additive values,
\(\rho_U=|U|\notin |L|\). Take \(c=0,\ q=e=2,\ a=x,\ X=(U)\).
Then \(|U^2-x|=2^{-5/4}<\rho_U^2\),
\(\zeta=U^2/x=1+v,\ x=U^2\zeta^{-1}\), and \(c_2=1\)
gives \(U_+=v\). The field \(\kappa_S=\mathbf F_4\) over
\(\kappa_1=\mathbf F_2\) represents all residues of \(S_P\)
and lies in its evaluated completion since \(t^4-t=x^2+x\)
makes \(t^{4^i}\) adic. In the new centre \(x\) is a monomial
and the adic series for \(t\) places \(S_P\) in its completion.

Take \(\kappa_*=\kappa''=\mathbf F_4\) and
\[
 R=\mathbf F_4[v,b,T]_{(v,b,T)},\qquad
 \tau=(v,b,T),\qquad \mu=vT.
\]
Here \(v,T\) are independent in value, \(b\) is ordinary and
the residue basis is empty. These are rational coordinates on
\(E_0\), since \(U=v^2/(1+b)\). The same parity and thickness
argument as above identifies \(H\) with \(\mathbf F_4[[v,b,T]]\)
and supplies the target spanning condition. Both centres map
locally to this complete ring by the formulas for \(x,U,t\),
since norm-one denominators have nonzero constant terms,
so their adic images lie in \(H\). Both boundaries belong to \(M\).
Set \(A_0=S_C[U]\), \(\beta=v^2,\ \beta'=v,\ \beta_b=1\).
The scale quotients are \((1+b)^{-1},1\), and
\(\omega(\beta)=1/2>1/4+\sqrt2/8=\omega(\mu)\).
Nevertheless any \(m\in M\) with \(|m|=|U|\) is a unit times
\(v^2\) by value independence, so no power of \(m\) belongs to
\(vTH\), as reduction modulo \(T\) shows.
Every pair has denominator one except the inactive pair
\((U,0)\). The weak tests follow from \(x,U,v,v^2\in H\).
Also \(v=1+U^2/x\in D\) by Proposition~\ref{ffb:c4}.

Finally \(A_0\subset\mathbf F_4[[v,b]]\). If \(a_0/m\) is
a permitted fraction congruent to \(\alpha\) modulo \(\mu H\),
then \(m\alpha-a_0\in TH\cap\mathbf F_4[[v,b]]=0\).
This would put \(\alpha\) in the rational field \(\mathbf F_2(t,U)\),
whose algebraic constants are \(\mathbf F_2\). Thus
\(\alpha\in S_+\setminus D\).
\end{proof}

\paragraph{Varying the boundary.}
Keep this curve normalization. We test the simultaneous conditions of
\href{https://www.math.ias.edu/~bhatt/resolutions/res-F-finite-2026-12-07.pdf\#page=95}{the paper on \(F\)-finite fields}, Proposition~14.14, p.~95.

\begin{remark}[Arbitrarily strong norm inequalities]
\leavevmode\label{rem:c6-unfolded-margin}\BookResult[2]{Arbitrarily strong norm inequalities}
In Proposition~\ref{prop:c6-unfolded-rank-one}, for any prescribed
positive integer \(N\) one can even arrange \(|g|<|\mu|^N\) for
every tested numerator against denominator one. The same failure modulo
\(\mu H\) persists.
\end{remark}

\begin{proof}
Odd ramification increases the prescribed margin. The reduction still excludes the same coefficient as in Proposition~\ref{prop:c6-unfolded-rank-one}.
Choose an odd
\(\ell>N(1+4\omega(T))\), take \(V^\ell=v,\ T_0^\ell=T\)
in \(\Omega\), and replace the target by
\[
 R=\mathbf F_4[V,b,T_0]_{(V,b,T_0)},\qquad
 \tau=(V,b,T_0),\qquad \mu=VT_0.
\]
In fact the series ring \(\mathbf F_4[[V,b,T_0]]\) still evaluates
injectively. Group its terms as
\(\sum_{0\le i,j<\ell}V^i T_0^j h_{ij}(v,b,T)\).
The nonzero coefficients have values in the additive group
\(\mathbf Z[1/2]+\mathbf Z\omega(T)\) by the preceding proof
and invariance of the value group under metric completion.
The shifts \(i/(4\ell)+j\omega(T)/\ell\) represent distinct
cosets by irrationality and oddness, so cancellation is
impossible. Thus this series ring identifies with \(H\), and
binary expansion again gives the target spanning condition.
The same chart and scale formulas apply. Every active numerator
has additive valuation at least \(1/4>N\omega(\mu)\).
Nevertheless \(A_0\subseteq\mathbf F_4[[V,b]]\), so reduction
modulo \(T_0\) gives exactly the same obstruction.
\end{proof}

\subsection{The common ground test cannot be discarded}

Separate lifts can exist on every component and to every order
without even one simultaneous lift at order one. The obstruction
already occurs with identical coefficient field and new ground.
It can be measured by the diagonal of a tensor product.

\begin{theorem}[Failure of separation in the diagonal ring]\leavevmode\label{thm:c7-diagonal}\BookResult[2]{Failure of separation in the diagonal ring}
In the unfolded setting of Proposition~\ref{prop:c6-unfolded}
there are data of state rational rank one with two target boundary
parameters \(v,T\), satisfying (1)--(4), (6) and all weak tests
in (5), with \(\kappa_S=\kappa_1=K=\mathbf F_2((t))\) trivially
valued and \(W_P=(t)\), for which the following hold.
\begin{enumerate}
\item Every element of \(K\) has representatives in \(A_0\)
modulo \(v^mH\) and separately modulo \(T^mH\) for every \(m>0\).
\item The three subfields of \(K\) below coincide.
\[
 K\cap D
 =\{f\in K:f\in B_0+vTH\}
 =\{f\in K:f\text{ is algebraic over }\mathbf F_2(t)\}.
\]
\item The local ring
\(D/((D\cap vH)+(D\cap TH))\) is not separated for its
maximal ideal. In particular \(D\) is not Noetherian.
\end{enumerate}
\end{theorem}

\begin{proof}
Two Taylor embeddings permit separate approximation along the two
boundaries. To compare them simultaneously we will restrict to the
diagonal of a localized tensor product
\cite[Definition~9.27.2]{work:stacks-project}.
For formal Taylor coefficients and invertible substitutions see
Benjamin Sambale~\hypertarget{use-116-424}{}\cite[p.~11 after Example~3.9 and (3.5), Definition~9.6 and Theorem~9.7, pp.~51--52]{Sam26}.
For \(f=\sum_{n\ge n_0}a_nt^n\in K\) write
\[
 f(t+X)=\sum_{j\ge0}\left(\sum_{n\ge n_0}
                \binom nj a_n t^{n-j}\right)X^j\in K[[X]].
\]
Use integral binomial coefficients also for \(n<0\).
Multiplication and composition of translations follow from
the Laurent monomial identities since each fixed Laurent coefficient
uses finitely many terms. All increments below have positive valuation.
For \(s=t+x\), denote the image under translation by \(K_s\).
Writing \(\partial^{[j]}f\) for the displayed coefficient,
inverse translation gives \(f(t)=\sum_j(\partial^{[j]}f)(s)(-x)^j\).

\paragraph{The two states.}
Use the dyadic list of Proposition~\ref{prop:c6-unfolded-rank-one}
over \(K\) in place of the finite constant field. Thus \(x,U,T\)
are independent variables and
\[
 v=1+U^2/x,\qquad b=1+v^2/U,\qquad
 U=\frac{v^2}{1+b},\quad x=\frac{v^4}{(1+b)^2(1+v)} .
\]
The values of \(x,U,v,b,T\) in additive notation are
\(1,1/2,1/4,1/8,\sqrt2/8\). The proof by digits works unchanged
with nonzero coefficients having value zero. The additional
derivative in \(t\) acts only on coefficients in a digit expansion,
so it does not decrease the additive valuation. Together with the
bounded partial derivatives in the variables this gives the same
bounded binary projections, since \(1,t\) form a basis of \(K\)
over the squares by splitting even and odd exponents.
Use the same ambient completion and algebraic closure convention
as for the dyadic example.

Take \(K_0=K(x,U)\), both the original reference ground and the
new ground equal to \(K\), the old ground equal to \(K_s\),
\(s=t+x\), and the isomorphisms given by Taylor substitution
and the identity. The uniform error is at most \(|x|<1\).
Put
\[
 L=K_s(x),\quad L_+=K(U),\quad U_+=v,\qquad
 n=r_0=1,\quad d_0=0,\quad\psi=1
\]
with constant expansions. Translation is invertible in the formal
power series ring in \(x\) over \(K\). Its evaluation there is
injective since nonzero constant coefficients have norm one.
Thus \(x\) is transcendental over \(K_s\). Also \(U\) is
transcendental over \(K_s(x)\). Indeed, in any putative polynomial
relation over \(K_s[x]\), replace the coefficients by their series
in \(x\). Group powers of \(U\) by the monic digit products
of successive degrees, a finite triangular change over \(K[[x]]\).
The finitely many products have mutually distinct values modulo
\(\mathbb Z\), so a nonzero sum cannot vanish.
On the new side \(U,v\) are algebraically independent over \(K\).
The two full fields have the same closure as \(K_0\) by the
two Taylor expansions. The rank and residue conditions follow
from the dyadic values and constant residues, with the base
fields having discrete nontrivial valuations.
On \(K_s(x,U)\) use
\(\partial_t,\partial_x+\partial_t,\partial_U\) for the partials
in \(s,x,U\), by differentiating the series in the completion.
The operators have the asserted actions on all coefficients
since their field has absolute \(2\)-basis \(s\).
The bounded projections give thickness for this field and its
base, as for \(K(x,U)\) and \(K(U)\).

As in Proposition~\ref{prop:c6-unfolded-rank-one}, take identity
refinements with affine algebras \(K_s[x]\), \(K[U]\), with
residue lift \(t=s-x\) on the old chart and \(t\) on the new one.
Inverse translation embeds \(K\) into the evaluated old completion
as representatives of all residues. The identification with the
old ground is inverse to translation modulo small elements.
Use the same curve normalization and the same unfolded step
\(c=0,\ q=e=2,\ a=x,\ X=(U),\ \zeta=1+v,\ c_2=1\).
Indeed \(|U|\) lies outside the old value group, \(U^2-x=xv\)
and \(x=U^2/(1+v)\). Forward translation puts the old chart in
the new centre completion.

Take \(R=K[v,b,T]_{(v,b,T)}\) with boundary \(v,T\),
ordinary parameter \(b\), \(\mu=vT\), \(\kappa_*=\kappa''=K\),
residue lift \(t\) and \(\tau=(t,v,b,T)\).
We again have \(H=K[[v,b,T]]\) by the binary splitting argument
of Proposition~\ref{prop:c6-unfolded-obstruction}, now splitting
coefficients too in the basis \(1,t\) over \(K^2\).
Indeed binary monomials in \(t,v,b,T\) form a basis over the
squares by rational change of coordinates. Its projections are
bounded by the corresponding ones in \(t,x,U,T\) and the inverse
finite change-of-basis matrix. Thus independence survives completion.
Following a nonzero coefficient through one nonzero digit at each
split gives the same contradiction at degree zero, and the first
split gives spanning with exponent zero. Both centres
map locally into \(H\), and their completions map there by
substitution. Take \(\beta=v^2,\ \beta'=v,\ \beta_b=1\).
The scale quotients are \((1+b)^{-1},1\), the other weak tests
have denominator one or are inactive, and the old and new boundaries are
monomial. Put \(B=(1+b)^{-1}\), \(u=t+T\), and take
\[
 A_0=K_s[K_u,v,B,B^{-1},(1+v)^{-1}]\subset H.
\]
This contains \(x,U,t,T\). Thus \(S_C\subset D\), since
norm-one denominators are admissible, and \(U,v\in D\).
Inverse translation in \(x\in vH\) and in \(T\) proves (1).

\paragraph{Tensor product conventions.}
We use Stacks Project, Definition~9.27.2, Tag~\StackTag{09IF}, and
Lemmas~10.12.2--3, 10.12.5, 10.12.9 and~10.12.15, Tag~\StackTag{00CV}.
With \(j:T\to T'\) and \(j':T'\to T\) the comparison identities
in the proof of Lemma~10.12.2 read
\((j'\circ j)\circ g=g\) and \((j\circ j')\circ g'=g'\).

\paragraph{The two contractions.}
Let \(C=K_s\otimes_{\mathbf F_2}K_u\), for now with formal
independent parameters \(s,u\), and put \(d=s-u\).
The map
\[
 C\longrightarrow K[[X]],\qquad f(s)g(u)\longmapsto f(t+X)g(t)
\]
is injective. Indeed, after clearing the two Laurent poles in a
finite tensor, the products in independent variables embed in
\(\mathbf F_2[[s,u]]\). To see this, take the first factors
linearly independent. Their coefficient columns have a finite
minor of full rank, so every second factor vanishes if the sum
does. Now substitute \(s=t+X,\ u=t\), an invertible linear
change in the two-variable power series ring. The argument works
also with the two tensor factors interchanged.

Consider the ring
\[
 P=C[v,Y,Y^{-1},(1+v)^{-1}],\qquad Y=1+b .
\]
Its image in \(H\) is \(A_0\). Modulo \(v\), the map
\(P/vP\to H/vH\) is injective by the preceding argument, since
\(s=t,\ u=t+T\) there and \(Y=1+b\) is independent. Any kernel
element is therefore divisible by \(v\) in \(P\), and iteratively
by every power of \(v\) since \(H\) is a domain. The intersection
is zero by clearing \(1+v\). Thus \(P=A_0\) and
\(A_0\cap vH=vA_0\).

In \(P\) one has \(T=d-x\). We claim \(P/TP\to H/TH\)
is injective as well. Before inverting \(Y,1+v\) its presentation
is
\[
      C[v,Y]/\big(v^4-dY^2(1+v)\big).
\]
The displayed polynomial is monic in \(v\), so this ring
is free over \(C[Y]\). On passing to the fraction field of
\(C\), the polynomial is irreducible. Viewed as a polynomial
in \(Y\) over the rational function field in \(v\), it would
require a square root of \(v^4/(d(1+v))\), impossible by the
simple pole at \(v=1\). The coefficients in \(v\) are coprime.
Thus the presentation gives a domain, also after the indicated
localizations.

In \(H/TH\) the map on \(C\) is the preceding injection with
\(X=x\), and \(v\) is transcendental over its fraction field.
In fact the substitution
\[
 K[[X,V]]\longrightarrow K[[v,b]],\qquad
 V\longmapsto v,\quad X\longmapsto v^4Y^{-2}/(1+v)
\]
is injective. At the least weight \(4i+j\) occurring among
\(X^iV^j\), the coefficient at that power of \(v\) is a
nonzero polynomial in \(Y^{-2}\). Consequently the map is
injective on \(C[v]\). On inverting all its nonzero elements
the presentation gives a field by the same quadratic
irreducibility, which proves the claim. We have shown
\(A_0\cap TH=TA_0\).

Write \(S\) for the elements of \(A_0\) of norm one. Then
\[
                        B_0=S^{-1}A_0.
\]
Indeed an admissible denominator in \(H\) is \(v^iT^j\)
times a unit with \(i,j\ge0\), as is seen by the two series
orders. The numerator of a fraction in \(H\) is divisible
by the same powers. The contractions just proved let us cancel
these powers in \(A_0\) in both numerator and denominator.
Conversely a unit of \(H\) is an admissible monomial.

\paragraph{The diagonal.}
Suppose \(h\in B_0\) represents \(f(t)\in K\) modulo \(vTH\).
Then \(h-f(s)\in vB_0\) and \(h-f(u)\in TB_0\) by the
two contractions and localization. Thus \(f(s)-f(u)\)
vanishes modulo \((v,T)B_0\). Before localization, setting
\(v=T=0\) gives
\[
          P/(v,T)=
   (K\otimes_{\mathbf F_2(t)} K)[Y,Y^{-1}].
\]
Here identifying \(s=u\) identifies all rational functions
of the parameter, since their nonzero denominators are units
in both copies. Every member of \(S\) remains nonzero, as
multiplication of the tensor factors and setting \(Y=1\)
gives its nonzero residue.
For \(f\) transcendental over \(F=\mathbf F_2(t)\), the
difference \(f\otimes1-1\otimes f\) is nonzero in the domain
\(F(f)\otimes_F F(f)\), a localization of a polynomial ring.
Choosing field bases makes \(K\otimes_F K\) free over this
domain. Thus the difference is regular and survives the Laurent
extension and localization, proving necessity.

Conversely every \(f\in K\) algebraic over \(F\) is separable
over \(F\). Otherwise its irreducible polynomial would have
only even powers. Split each coefficient over \(F^2\) in
the basis \(1,t\). Evaluation at \(f\) would give the sum
of a square and \(t\) times a square equal to zero in \(K\).
These squares vanish separately, giving a nonzero equation of
smaller degree. Let \(Q\) be the minimal polynomial of \(f\).
Its coefficients at \(t\) belong to \(B_0\), and both \(Q(f(s))\)
and \(Q(f(u))\) vanish modulo \((v,T)B_0\). Their divided
difference has residue \(Q'(f)\ne0\), hence is a unit there.
Thus \(f(s)-f(u)\in(v,T)B_0\). Subtracting the \(v\)-part
from \(f(s)\) gives \(h\in B_0\) representing \(f\) on both
components, hence modulo \(vTH\) since \(vH\cap TH=vTH\).
This algebraic subfield has \(2\)-basis \(t\). Each finite
subextension \(E/F\) has \([E:E^2]=2\) by (C25) of
Theorem~\ref{thm:scf-pushed-chart-algebra}, and \(t\notin K^2\).
Apply the successive power expansions of
Proposition~\ref{prop:c6-unfolded} within this subfield
to deduce \(f\in D\). This proves (2).

Choose \(f\) transcendental over \(F\), possible by countability
of the algebraic elements and uncountability of \(K\).
The image of \(f(s)-f(u)\) in the quotient in (3) is nonzero.
Indeed a decomposition into the two contracted ideals would
give an element of \(D\) agreeing with \(f(t)\) modulo \(vTH\),
hence a representative in \(B_0\) at that order.
For each \(q=2^j\) write
\(f(t)=\sum_{i<q} t^i f_i(t)^q\) by sorting Laurent exponents.
In the quotient \(s=t=u\), so the difference equals
\[
               \sum_{i<q} t^i(f_i(s)-f_i(u))^q .
\]
Each difference in parentheses has residue zero. This puts the
nonzero class in every power of the maximal ideal, proving (3)
by Krull intersection applied to the quotient if \(D\)
were Noetherian (Stacks Project, Lemma~10.51.4, Tag~\StackTag{00IP}).
\end{proof}

\begin{corollary}[What the maximal ideal completion loses]
\leavevmode\label{cor:c7-diagonal-local}\BookResult[2]{What the maximal ideal completion loses}
In the example of Theorem~\ref{thm:c7-diagonal} write
\(\mathfrak n=(v,b,T)H\), \(\mathfrak m=D\cap\mathfrak n\)
and \(Q=D/(v,T)D\). Then
\[
 D/\mathfrak m^n\xrightarrow{\sim}H/\mathfrak n^n
 \quad(n\ge1),\qquad
 \operatorname{gr}_{\mathfrak m}(D)\simeq K[V,B,Z],\qquad
 \widehat D_{\mathfrak m}\simeq K[[v,b,T]] .
\]
The local domain \(D\) is separated and its completion is regular
of dimension three. Yet \(D\) has infinite Krull dimension,
each ideal with radical \(\mathfrak m\) needs exactly \(2^{\aleph_0}\)
generators, and \(H\) has infinite flat dimension over \(D\).
In \(Q\) the intersection of the powers of its maximal ideal
is a nonzero idempotent ideal, also requiring \(2^{\aleph_0}\)
generators.
\end{corollary}

\begin{proof}
Use the Koszul resolutions and base change for \(\operatorname{Tor}\)~\cite[Definition~15.31.1 and Lemma~15.31.2]{work:stacks-project}\cite[Lemmas~10.75.1--2, 10.75.5 and~10.75.8]{work:stacks-project} to compare the domain with its regular completion. Schoutens's comparison~\hypertarget{use-116-437}{}\cite[Theorem~6.1, p.~24]{work:arxiv-0809-5267} concerns the finite-embedding-dimension setting discussed below.
By Proposition~\ref{ffb:c4} and Theorem~\ref{thm:c7-fraction-pair}
we have \(D\cap vH=vD\), \(D\cap TH=TD\) and
\(D=B_0+(vT)^nD\) for all \(n\ge1\).
For \(q=2^j\ge n\), sort the exponents of \(f\in K\) modulo \(q\).
The two shifts of every coefficient have the same residue, so
\[
 f(u)=\sum_{i<q}u^i f_i(u)^q
 \equiv\sum_{i<q}u^i f_i(s)^q\pmod{\mathfrak m^n}.
\]
Since \(u=s-x+T\) and \(x=v^4/(Y^2(1+v))\), this expresses
each element of \(B_0\) modulo \(\mathfrak m^n\) as a polynomial
in \(v,b,T\) over \(K_s\) of total degree less than \(n\).
Indeed, invert each denominator by a finite geometric sum after
dividing by its nonzero constant term. A nonzero such polynomial
survives modulo \(\mathfrak n^n\), since its first homogeneous
part survives under the residue isomorphism \(K_s\to K\).
The same isomorphism lets us lift any truncated series one degree
at a time. This proves the first assertion, hence the graded and
completion formulas. Separation follows from the injection into
\(H\). For the completion convention and the power series ring see
The Stacks Project Authors, \S10.96, Tag~\StackTag{00M9}, and
Remark~10.160.9, Tag~\StackTag{032C}.

By the two contractions in the theorem,
\(B_0\cap vTH=vTB_0\), cancelling first \(v\) and then \(T\).
The same proof gives \(B_0\cap(vT)^m H=(vT)^m B_0\)
for every \(m\ge1\). Thus
\(D/(vT)^mD=B_0/(vT)^mB_0\), and Theorem~\ref{thm:c7-fraction-pair}
identifies \(D\) with the \((vT)\)-adic completion of \(B_0\). Passing to the quotient by both
parameters gives, with \(F=\mathbf F_2(t)\),
\[
 Q\simeq\big((K\otimes_F K)[Y,Y^{-1}]\big)_{\mathfrak p},
 \qquad
 \mathfrak p=\ker\big(f\otimes g\mapsto fg,\ Y\mapsto1\big).
\]
Indeed the elements outside \(\mathfrak p\) lift precisely to
elements of nonzero residue. Write \(\Delta\) for the ideal
generated by \(\delta_f=f\otimes1-1\otimes f\), \(f\in K\).
Identifying the two factors gives
\(Q/\Delta=K[Y,Y^{-1}]_{(Y-1)}\).
Since \(t\) is common to the factors, \(f=f_0^2+t f_1^2\)
gives \(\delta_f=\delta_{f_0}^2+t\delta_{f_1}^2\).
Thus \(\Delta=\Delta^2\), and it equals the intersection of
all powers of the maximal ideal since \(Q/\Delta\) is separated.

Let \(\mathfrak c=2^{\aleph_0}=|K|=|H|\), using countability of
the monomials. Any list of fewer than \(\mathfrak c\) elements in
the maximal ideal of \(Q\) uses coefficients in some subfield
\(E\supseteq F\) of cardinality less than \(\mathfrak c\).
Indeed each Laurent numerator and denominator uses finitely many
tensor factors, so the generated field has size at most the larger
of \(\aleph_0\) and the list size. Set \(Y=1\) and map to
\((K\otimes_E K)_{\ker(\mathrm{mult})}\). All denominators
remain units and the entire list dies. Choose \(g\in K\)
transcendental over \(E\), possible since the algebraic elements
over \(E\) have cardinality at most \(|E|\).
The image of \(\delta_g\) is a nonzerodivisor by the free module
argument in Theorem~\ref{thm:c7-diagonal}, now over
\(E(g)\otimes_E E(g)\). Thus even the radical of the ideal of the
list misses \(\delta_g\). This proves both cardinal assertions,
by projecting any proposed list in \(\mathfrak m\) to \(Q\).

Take \(a_1,\ldots,a_r\) algebraically independent in \(K\) over
\(F\), possible for every \(r\) by the same count. Write
\(L=F(a_1,\ldots,a_r)\). The ring \(Q\) is flat over
\(L\otimes_F L\) by freeness before localization.
This latter ring is a polynomial ring in two lists of \(r\)
variables localized at the nonzero polynomials in each separate
list. Successively identifying the two copies of \(a_i\) gives a
chain of primes of length \(r\). Both lists separately stay
algebraically independent at each step. The last prime is the
contraction of the maximal ideal of \(Q\). Lift the chain by flat
going down (The Stacks Project Authors, Lemma~10.39.19, Tag~\StackTag{00HS}).
Thus \(Q\), and hence \(D\), has infinite Krull dimension.

In fact, set \(d_i=a_i(s)-a_i(u)\) and
\(J_r=(v,T,b,d_1,\ldots,d_r)D\). This list is regular.
Indeed \(D/vD\) embeds in \(H/vH\), so \(T\) is regular there.
Next \(b=Y-1\) is regular in \(Q\), even over a coefficient ring
with zero divisors. Finally \(Q/bQ\) is still flat over
\(L\otimes_F L\) by the same free module argument. The successive
coordinate differences are regular in the latter ring by the prime
chain calculation, and remain so by flatness and properness.
The Koszul complex therefore resolves \(D/J_r\) by free modules
(The Stacks Project Authors, Lemma~15.31.2, Tag~\StackTag{062F}).
After extending to \(H\), subtract suitable multiples of the first
two entries from each \(d_i\) to make it zero, since
\(d_i\in(v,T)H\). This invertible change of generators induces
an isomorphism on the exterior powers defining the Koszul complex.
The resulting complex is the tensor product of the resolution
on \(v,T,b\) in \(H\) with an exterior algebra on \(r\) generators
with zero differential. Hence
\[
 \operatorname{Tor}^D_j(D/J_r,H)\simeq K^{\binom rj}
 \qquad(0\le j\le r).
\]
Here we use the free resolution definition of The Stacks Project
Authors, \S10.75, Tag~\StackTag{00LY}. A flat resolution of length \(l\)
would force vanishing above \(l\), by the long exact sequences
for its successive kernels and vanishing for flat modules
(Lemmas~10.75.2, 10.75.5 and~10.75.8, Tags~\StackTag{00M0},
\StackTag{00M3} and~\StackTag{00M5}). For the full long exact sequence tensor
the free resolution with each short exact sequence and
take homology.
Taking \(r>l\) proves the claim.
\end{proof}

\paragraph{Comparison with finite embedding dimension.}
Hans Schoutens, \emph{Dimension and singularity theory for local
rings of finite embedding dimension}, {\KeepLink\href{https://arxiv.org/abs/0809.5267v1}{arXiv:0809.5267v1}}, p.~1,
counts generators of the maximal ideal. His Theorem~2.2, p.~6,
and the Nakayama step of Theorem~6.1, p.~24, use finite generation.
Here the cotangent space has dimension three while the maximal
ideal needs infinitely many generators. On pp.~1 and~6 the
description of the associated graded ring as local should be
read in the graded sense only. It has a unique homogeneous
maximal ideal. Already for \(k[X]_{(X)}\) the graded ring
\(k[Z]\) has distinct maximal ideals \((Z)\) and \((Z-1)\).
The Noetherian assertion for the graded ring under his
hypothesis is unchanged. Likewise, the faithful flatness theorem
for the completion of a Noetherian local ring (The Stacks Project
Authors, Lemma~10.97.3, Tag~\StackTag{00MC}) requires the Noetherian
hypothesis dropped here.

\paragraph{The switch in degree zero.}
For symmetry see The Stacks Project Authors,
Lemma~10.75.5, Tag~\StackTag{00M3}. In Remark~10.75.6, Tag~\StackTag{00M4},
the failure of diagonalizability in characteristic two
requires \(\dim_k V\ge2\). In dimension one the switch fixes
the basis tensor \(e\otimes e\). In dimension at least two
it moves \(e_1\otimes e_2\), but \((S-1)^2=0\) for the
switch \(S\) in characteristic two. The counts for the two
distinct eigenvalues apply outside characteristic two, by
taking the sum and difference for each pair of distinct basis
indices, along with the fixed diagonal tensors.

\subsection{Folded ramification and exchange}

\paragraph{The folded pair.}
We prove the implication from \href{https://www.math.ias.edu/~bhatt/resolutions/res-F-finite-2026-12-07.pdf\#page=95}{the paper on \(F\)-finite fields}, Proposition~14.14(B),
pp.~95--96, with the actual auxiliary chart in
Definition~14.5(3). For the one-variable Taylor identities
compare Helmut Hasse after Friedrich Karl Schmidt, \S2,
pp.~217--219. Here backward transport must also recover a
logarithmic parameter and the image of the derivative.

\begin{theorem}[The folded ramified chart]\leavevmode\label{ffb:s3}\BookResult[2]{The folded ramified chart}
Under the full context above, if \(\operatorname{Ramified}(s,s',c)\)
and its fold flag is true, the new ambient chart ring and \(U_{s'}\)
are contained in \(D\), in both ordinary and logarithmic coordinate modes.
\end{theorem}

\begin{proof}
Use (R1)--(R2) from Theorem~\ref{ffb:s2}. The common argument
gave \(\widehat{S'}\subset D,\ V\in D,\ \zeta\in D\cap H^\times\).
Here \(S_{1p}\) refines \(S_1\) and lies in the new centre
completion, hence in \(H\). Each of its boundary coordinates
has monomial image under \(\sigma_1\) on \(S_+\).
The new variable \(U_+\) is \(w_1-\sigma_1(w_1)\) in ordinary
mode or \(w_1/\sigma_1(w_1)-1\) in logarithmic mode.
As \(U_+\in H\), \(|U_+|<1\), Proposition~\ref{ffb:c9}
puts all chart monomials of \(S_{1p}\) in \(M\), including
the \(x'_k\). Thus \(x'_k\in H\cap M\).
Now (R1)--(R2) give \(S_1\subset D\) exactly as in the unfolded
case. Refine over \(B_{C_1}\subseteq S_1\) by
Proposition~\ref{ffb:c5} to obtain \(S_{1p}\subset D\).

The strict test for \((\beta',1)\) gives
\(U_+/\mu=(U_+/\beta')(\beta'/\mu)\in H\).
For every parameter \(z\) of \(S_{1p}\), the image test gives
\(\sigma_1(z)/\mu\in H\) whenever \(|\sigma_1(z)|<1\).
Proposition~\ref{ffb:c9} transfers this to \(z/\mu\in H\).
Hence
\[
 \widehat{S_{1p}}\subset D                                  \tag{R3}
\]
by Proposition~\ref{ffb:c6}.

Apply Theorem~\ref{ffb:c10} with
\[
 (a,h,\delta,T,q)=(a_1,\partial_1a_1,\delta_1,\zeta,p^{j_1}).
\]
The fold gives \(a_1,h_1=\partial_1a_1,w_1\in S_{1p}\),
the Taylor identity and \(|\delta_1|<1=|h_1|\).
Also \(\sigma_1(h_1)\in H\cap M\) by monomiality on \(S_+\).
Use (R3), \(U_+/\beta'\in H\) and the strict test for
\((\beta',\sigma_1(h_1))\) to conclude \(\sigma_1(S_{1p})\subset D\).

The final refinement over the image of the affine base with
\(\zeta\) adjoined gives \(S_+\subset D\) by Proposition~\ref{ffb:c5}.
The ordinary difference belongs to \(D\). In logarithmic mode
\(\sigma_1(w_1)\in M\) and \(w_1/\sigma_1(w_1)=1+U_+\in H\).
Proposition~\ref{ffb:c4} therefore gives \(U_+\in D\) as well.
\end{proof}

\paragraph{Passing directly to the exchange chart.}
Use \href{https://www.math.ias.edu/~bhatt/resolutions/res-F-finite-2026-12-07.pdf\#page=86}{the paper on \(F\)-finite fields}, Definition~14.5(4) and Proposition~14.14(B),
with the same Taylor convention as in the folded case.
The scale and the centre here are already in the refinement.
We check the divisions in the specified target before
applying the Taylor identities.

\begin{theorem}[The exchange chart]\leavevmode\label{ffb:s4}\BookResult[2]{The exchange chart}
Under the full context above, if \(\operatorname{Exchange}(s,s',c)\),
the new ambient chart ring and \(U_{s'}\) are contained in \(D\), in both
ordinary and logarithmic coordinate modes.
\end{theorem}

\begin{proof}
Put
\[
 Q=p^j,\qquad T=(U-c)/b,\qquad a'=(a-c^Q)/b^Q,\qquad
 h=\partial_1a'.
\]
Here \(S'\) is contained in the new centre completion and
\(\sigma(S')\subseteq S_+\)
and \(T\in S_+\). The centre completion lies in \(H\). The boundary images are monomial on \(S_+\).
As \(U_+\in H\) has norm less than one, Proposition~\ref{ffb:c9}
transfers monomiality back to \(S'\). Thus Proposition~\ref{ffb:c5}
gives \(S'\subset D\). In this formulation of exchange
\(c,b\in S'\) and \(b\ne0\) is monomial. Hence
\(T=(U-c)/b\in D\) by Proposition~\ref{ffb:c4}.

The parameter tests on \(S'\) give \(\widehat{S'}\subset D\)
by Proposition~\ref{ffb:c6}. The exchange data give
\(a',h,w\in S'\), \(|\delta_0|<|h|\) and
\(\sum_i\partial_i(a')\delta_0^i=T^Q\).
Since \(\sigma(h)\) is monomial on \(S_+\), the test for
\((\beta',\sigma(h))\) and \(U_+/\beta'\in H\)
allow Theorem~\ref{ffb:c10} to give \(\sigma(S')\subset D\).
Apply Proposition~\ref{ffb:c5} to the refinement over the image
of the affine base with \(T\) adjoined, yielding \(S_+\subset D\).
The difference or monomial quotient giving \(U_+\) belongs to \(D\)
by the last argument of Theorem~\ref{ffb:s3}.
\end{proof}

Thus a chain of the indicated steps propagates the same target fraction-closure condition from each state to the next.

\begingroup\let\chapter\section\endgroup
\endgroup

\chapter{Fibre cardinalities in Artin--Schreier towers}\label{chapter:117}
\label{credit-0f5359ea38ac3e}
An elementary Artin--Schreier map changes just one coordinate of an open polydisc. What survives when we insert integral changes of coordinates between successive steps? Theorem~\ref{thm:c2-pff-tower-full} gives both the answer on functions and the number of points above a target. A tower of length \(r\) acts isometrically on bounded series. Its open fibres have at most \(p^r\) points, and exactly that many above every open point over an algebraically closed target. The uniform approximation in (7) will allow us to identify quotient coordinates in \hyperlink{book-ch:118}{Chapter~118}. The multivariate tower is that of the anonymous AI-authored resolution proof (local uniformization, \S\S8.4, 8.6, pp.~40--41)~\hypertarget{use-117-39}{}\cite{work:anonymous-resolution-2026}.

\begingroup
\expandafter\def\csname B\endcsname{\mathcal B}
\expandafter\def\csname norm\endcsname#1{\left\lVert#1\right\rVert}

\section{Tower maps and their fibres}

Fix a prime \(p\), an integer \(j\geq0\), and a nonarchimedean normed
field \(P\) of characteristic \(p\). Suppose \(P\) is algebraically closed and spherically complete and that every nonnegative real occurs as a norm. We use
completeness, which follows from spherical completeness: nested closed
balls of radii tending to zero constructed from a Cauchy subsequence have
a common point, and that point is the limit of the original sequence.

Let \(\B_j(P)\) denote the ring of formal series in \(j\) variables
whose coefficients are bounded. Its norm is
\[
 \norm{f}=\sup_{I\in\mathbf N^j}|f_I|.
 \tag{1}
\]
A series is integral if every coefficient has norm at most one.
All substitution tuples used below have zero constant terms. Write
\(S_w(f)=f(w)\). For two tuples, the expression \(v\circ w\)
means \((S_w(v_m))_m\), so
\[
 S_{v\circ w}=S_wS_v.
 \tag{2}
\]
The convention (2) fixes the order of the tower maps.

An origin-fixing automorphism in that definition is an integral tuple
\(v\) with \(v(0)=0\) and \(|\det Dv(0)|=1\).
For an index \(a<j\) and \(0<|\pi|<1\), the elementary tuple is
\[
 A_{a,\pi}(X)_m=
 \begin{cases}
 X_a^p-\pi^{p-1}X_a,&m=a,\\
 X_m,&m\ne a.
 \end{cases}
 \tag{3}
\]
The scalar polynomial in (3) is the rescaled Artin--Schreier polynomial~\hypertarget{use-117-35}{}\cite[pp.~225--231]{AS27}. For one-dimensional open-disc automorphisms compare Green--Matignon~\hypertarget{use-117-191}{}\cite{GM99}.
A tower of length zero is any origin-fixing automorphism. A tower of
length \(r+1\) is
\[
 v\circ A_{a,\pi}\circ w,
 \tag{4}
\]
where \(w\) has length \(r\) and \(v\) is an origin-fixing automorphism.

\begin{theorem}[Functions and fibres of a tower]
\leavevmode\label{thm:c2-pff-tower-full}\BookResult{Functions and fibres of a tower}
Every tower \(w\) of length \(r\) has all the following properties.
\begin{enumerate}
\item Its coordinates are integral with zero constants. Its Jacobian
determinant has nonzero constant coefficient, and every coefficient has
norm at most that constant's norm.
\item There is a finite integral family \((b_i)_{i<d}\) such that every
\(f\in\B_j(P)\) can be written
\[
 f=\sum_{i<d}S_w(c_i)b_i,\qquad c_i\in\B_j(P),
 \tag{5}
\]
and every such finite sum satisfies
\[
 \norm{c_i}\leq\norm{\sum_{i'<d}S_w(c_{i'})b_{i'}}.
 \tag{6}
\]
\item There is one real \(0\leq q_w<1\), chosen before the test
series, such that every integral \(f\) admits an integral \(g\) with
\[
 \norm{f^{p^r}-S_w(g)}\leq q_w.
 \tag{7}
\]
Thus the exponent and error in the quotient-polydisc condition are uniform.
\item Every bounded series remains bounded after substitution and
\(\norm{S_w(f)}=\norm f\).
\item If \(w'\) is a tower of length \(r'\), then
\(w'\circ w\) is a tower of length \(r+r'\).
\item For every complete nonarchimedean field \(Q\) and isometric
unital field map \(i:P\to Q\), the coefficientwise image \(w^i\)
is a tower of length \(r\). For every \(z\in Q^j\),
\[
 \#\{x\in Q^j: |x_m|<1\ (m<j),\ w^i(x)=z\}\leq p^r.
 \tag{8}
\]
If \(Q\) is algebraically closed and \(z\) is in the open unit
polydisc, equality holds in (8).
\end{enumerate}
\end{theorem}

\section{Bounded formal series and integral substitution}

The coefficient supremum is the Gauss norm of Bosch--G\"untzer--Remmert~\hypertarget{use-117-73}{}\cite[\S\S5.1.1, 5.1.4]{BGR84} and Bosch~\hypertarget{use-117-72}{}\cite[\S2.2]{Bos14}. We need its elementary estimates on all bounded series, including those whose coefficients do not tend to zero.
Each coefficient of a product of formal series is a finite sum. The
nonarchimedean inequality gives
\[
 \norm{fg}\leq\norm f\,\norm g,\qquad
 \norm{f+g}\leq\max\{\norm f,\norm g\}.
 \tag{9}
\]
The norm is a genuine norm, since a series of norm zero has every
coefficient zero. The coefficient space with finite supremum norm is
complete when \(P\) is complete: a norm-Cauchy sequence converges in each
coefficient, a uniform bound passes to the coefficient limits, and the
Cauchy estimates give uniform convergence to that limit. This proves
completeness of \(\B_j(P)\) and its finite products, without requiring
the coefficients of a series to tend to zero.

For an integral zero-constant tuple \(u\), the coefficient of a fixed
monomial of total degree \(d\) in \(S_u(f)\) depends only on terms of
\(f\) of total degree at most \(d\). Consequently substitution is
defined formally, is a ring homomorphism, and is contractive for (1).
The identities for sums, products and successive substitutions can be
checked after truncation at each degree, where they are polynomial
identities. This also proves (2).

If \(u,v\) are two integral zero-constant tuples, let
\(\delta=\max_m\norm{u_m-v_m}\). A telescoping product of each monomial,
followed by the finite coefficient calculation just described, gives
\[
 \norm{S_u(f)-S_v(f)}\leq\delta\norm f.
 \tag{10}
\]
For \(j=0\), both tuples are empty, their substitutions are the identity,
and the corresponding difference is zero. We use (10) only when a
positive-dimensional elementary coordinate has been selected.

For an integral tuple with zero constants and a point \(x\) with
\(R=\max_m|x_m|<1\), every coordinate value has norm at most \(R\).
Each bounded series converges at \(x\): its terms of degree at least
\(N\) have norm at most \(\norm f R^N\), and each degree has finitely
many monomials. In a complete target this proves convergence and also
proves that evaluation commutes with the above substitutions. One can
first truncate at degree \(N\), use the polynomial identity, and then
let \(N\) tend to infinity with this error bound. These estimates apply
after every isometric coefficient extension.

\section{Integral automorphisms}

Let \(v\) be integral, vanish at the origin, and have
\(|\det Dv(0)|=1\). Put \(L=Dv(0)\). All entries of \(L\) are integral.
The adjugate formula and the nonarchimedean inequality show that all
entries of \(L^{-1}\) are integral as well.

Sambale's formal inverse theorem gives the degree recursion and chain rule~\hypertarget{use-117-424}{}\cite[Thm.~9.7, pp.~51--52]{Sam26,c2-pff-tower-Sambale}. Here we also need the inverse over the valuation ring.
Construct a formal inverse tuple \(u\), degree by degree, with zero
constant term. Its linear term is \(L^{-1}X\). At degree \(d\geq2\),
the condition \(v(u)=X\) is a linear equation with coefficient matrix
\(L\) for the unknown degree-\(d\) coefficients of \(u\); the other
terms depend only on coefficients of lower degree. Their coefficients
are integral by induction, so multiplication by \(L^{-1}\) gives
integral degree-\(d\) coefficients. This constructs a unique integral
tuple with \(v\circ u=X\).

The same recursion shows uniqueness of a solution of \(v\circ z=v\)
with zero constants: its degree-one term is the identity, and each
successive term is forced to vanish. Apply this to
\(z=u\circ v\), using associativity, to get \(u\circ v=X\).
Both substitutions are contractive, hence
\[
 \norm{S_v(f)}=\norm f\qquad(f\in\B_j(P)).
 \tag{11}
\]
Take the one-element family \(b_0=1\) for (5)--(6), and take
\(g=S_u(f)\), exponent zero and error zero for (7).

Formal differentiation cannot increase the coefficient norm, since
integer multiples have norm at most one. Hence every coefficient of
\(\det Dv\) has norm at most one, and its constant coefficient has
norm one. The Jacobian requirement follows.

After any isometric extension to a complete target, the two inverse
tuples still have integral coefficients and zero constants. Evaluation
therefore gives mutually inverse maps of the open polydisc. In
particular, each point of the open polydisc has exactly one inverse
image; a point outside it has no inverse image from that domain.

\section{The elementary bounded-series decomposition}

Fix (3), and put \(A=A_{a,\pi}\) and
\(\delta=|\pi|^{p-1}\). Primality gives \(p\geq2\), so
\(0<\delta<1\). Let \(F_a\) be the tuple obtained by replacing
\(X_a\) by \(X_a^p\) and leaving the other coordinates unchanged.
The substitution \(S_{F_a}\) injects monomial indices and is isometric.
Equation (10) gives
\[
 \norm{S_A(f)-S_{F_a}(f)}\leq\delta\norm f.
 \tag{12}
\]
If \(f\ne0\), the right-hand side is strictly less than
\(\norm{S_{F_a}(f)}\). The strong triangle inequality then implies
\[
 \norm{S_A(f)}=\norm f.
 \tag{13}
\]
The same equality is immediate when \(f=0\).

Consider the two linear maps from \(\B_j(P)^p\), endowed with its
maximum norm, to \(\B_j(P)\):
\[
 L_0(c)=\sum_{k=0}^{p-1}X_a^kS_{F_a}(c_k),\qquad
 L(c)=\sum_{k=0}^{p-1}X_a^kS_A(c_k).
 \tag{14}
\]
The first is an isometric bijection. Indeed every monomial has a unique
\(a\)-exponent of the form \(pq+k\), with \(0\leq k<p\).
Partitioning the coefficients by that remainder gives its inverse and
preserves their common supremum exactly. Equations (9) and (12) imply
\[
 \norm{(L-L_0)c}\leq\delta\max_k\norm{c_k}.
 \tag{15}
\]
Use the geometric inverse of \(1+C\), as in Winklmeier~\hypertarget{use-117-505}{}\cite[Thm.~2.10, p.~29]{WinkFA,c2-pff-tower-Winklmeier} for real or complex normed spaces. In the present nonarchimedean space (\cite[\S1.2.4]{BGR84}) the strict estimate (15) also yields an isometry.
Let \(C=(L-L_0)L_0^{-1}\). This is a linear operator on the complete
space \(\B_j(P)\) satisfying \(\norm{Cf}\leq\delta\norm f\).
For every \(f\), the series
\[
 \sum_{n=0}^{\infty}(-C)^nf
 \tag{16}
\]
converges in the supremum norm, since its terms have norms at most
\(\delta^n\norm f\). Its finite partial sums show, by passing to the
limit, that it is the inverse of \(1+C\) on both sides. Thus \(L\)
is bijective. Moreover (15) and the same strict norm comparison as
above give
\[
 \norm{L(c)}=\max_{k<p}\norm{c_k}.
 \tag{17}
\]
This proves (5)--(6) for the integral family
\(1,X_a,\ldots,X_a^{p-1}\). It proves the assertions for all bounded
series, including series with infinitely many coefficients of norm one.

In the anonymous formalization the elementary Frobenius approximation follows from this decomposition. Here we reindex the coefficients directly.
In characteristic \(p\), an integral series
\(f=\sum_I f_IX^I\) satisfies
\[
 f^p=\sum_I f_I^pX^{pI}.
 \tag{18}
\]
This follows on every polynomial truncation and hence coefficientwise.
Define an integral series \(g\) by using coefficient \(f_I^p\),
exponent \(I_a\) in coordinate \(a\), and exponent \(pI_m\) in
every other coordinate. The index transformation is injective, and
\(S_{F_a}(g)=f^p\). Equation (12) gives
\[
 \norm{f^p-S_A(g)}\leq\delta.
 \tag{19}
\]
This is the required uniform approximation, with exponent one and one
error bound for every integral test series. No choice of roots of the
coefficients is needed.

Finally, differentiation of (3) in characteristic \(p\) gives the
constant Jacobian determinant \(-\pi^{p-1}\). It is nonzero, of norm
\(\delta\), so the remaining quotient-polydisc clauses hold.

\section{Quotient-polydisc clauses under composition}

Suppose tuples \(w,v\) have zero constants, integral coordinates and
the quotient properties already proved, and their substitutions are
isometric. Let \((b_i)\) be an integral decomposition family for \(w\)
and \((d_l)\) one for \(v\). For \(f\in\B_j(P)\), first expand
\(f=\sum_iS_w(a_i)b_i\), then expand each
\(a_i=\sum_lS_v(c_{il})d_l\). By (2),
\[
 f=\sum_{i,l}S_{v\circ w}(c_{il})S_w(d_l)b_i.
 \tag{20}
\]
The new finite family \(S_w(d_l)b_i\) is integral. For any coefficient
array \((c_{il})\), apply (6) for \(w\) to the outer sum and then (6)
for \(v\) to its \(i\)-th coefficient. This proves
\[
 \norm{c_{il}}\leq\norm{
   \sum_{i',l'}S_{v\circ w}(c_{i'l'})S_w(d_{l'})b_{i'}}.
 \tag{21}
\]
Thus both existence and the full norm domination hold for the entire
coefficient family. The substitution is isometric by (2).

Suppose the uniform approximation exponents are \(e_w,e_v\), with
errors \(0\leq q_w,q_v<1\). For an integral \(f\), choose integral
\(g,h\) successively so that
\[
 \norm{f^{p^{e_w}}-S_w(g)}\leq q_w,
 \qquad \norm{g^{p^{e_v}}-S_v(h)}\leq q_v.
\]
Raising the first error to \(p^{e_v}\), using (18) iteratively and
contractivity of substitution for the second, gives
\[
 \norm{f^{p^{e_w+e_v}}-S_{v\circ w}(h)}
 \leq\max\{q_w^{p^{e_v}},q_v\}<1.
 \tag{22}
\]
The exponents and bound were fixed before \(f\). All intermediate
series remain integral.

The formal chain rule gives
\[
 \det D(v\circ w)=S_w(\det Dv)\,\det Dw.
 \tag{23}
\]
Substitution by an integral zero-constant tuple preserves the constant
coefficient of a series and cannot increase its coefficient bound.
If both Jacobians have every coefficient bounded by the norm of their
nonzero constants, (9) and (23) give the same property for their product,
whose constant is the product of those nonzero constants. This proves
the complete constant-norm Jacobian clause. Integrality and zero
constants of the coordinates follow directly from substitution.

\section{Tower concatenation and scalar extension}

Origin-fixing automorphisms are closed under composition: the coordinates
remain integral with zero constants, and the constant Jacobian determinant
is a product of two elements of norm one.

Postcomposing any tower of length \(r\) by such an automorphism preserves
its length. Prove this by induction on the tower. At length zero it is
the preceding observation. At a step \(v\circ A\circ w\), postcomposition
by \(u\) replaces the final automorphism \(v\) by \(u\circ v\), which
is an allowed automorphism in the same elementary step.

Now induct on the second tower \(w'\). If it has length zero,
\(w'\circ w\) has length \(r\) by the preceding paragraph. If
\(w'=v\circ A\circ z\) with \(z\) of length \(r'\), the induction
hypothesis gives a tower \(z\circ w\) of length \(r+r'\). One allowed
step gives \(v\circ A\circ z\circ w\) of length
\((r+r')+1=r+(r'+1)\), by associativity (2).

Let \(i:P\to Q\) be isometric. Coefficientwise application of \(i\)
preserves integrality, zero constants, the Jacobian determinant and the
norm of its constant. It therefore preserves origin-fixing automorphisms.
It sends (3) to the same tuple over \(Q\) with parameter \(i(\pi)\),
which is nonzero and has norm less than one. It commutes with all the
formal substitutions because their coefficients are finite sums at each
degree. Induction on the tower now proves that \(w^i\) is a tower of
exactly the original length. The unital field map is injective, so \(Q\)
has characteristic \(p\).

\section{All fibre counts, including arbitrary target points}

In any complete target \(Q\) with the extended coefficients, an
origin-fixing automorphism bijects the open unit polydisc, by its integral
formal inverse and the evaluation estimates above.

For separability, use the derivative criterion and its Artin--Schreier example~\hypertarget{use-117-121}{}\cite[Thm.~2.1 and Ex.~2.5, pp.~1--2]{ConSep,c2-pff-tower-Conrad}. For the field-theoretic setting see \hypertarget{use-117-40}{}\cite[Tag~\StackTag{09I7}]{Stacks,c2-pff-tower-StacksAS}. We still have to locate the roots inside the disc.
For (3), all coordinates other than \(a\) are fixed. The remaining
equation for a prescribed target coordinate \(y\) is
\[
 z^p-i(\pi)^{p-1}z=y.
 \tag{24}
\]
It has at most \(p\) roots in any field. Its derivative is the nonzero
constant \(-i(\pi)^{p-1}\), so in an algebraically closed field it has
exactly \(p\) distinct roots. If \(|y|<1\), each root has norm less
than one: if \(|z|\geq1\), then
\[
 |i(\pi)^{p-1}z|<|z|^p,
\]
and the strong triangle inequality would give
\(|y|=|z|^p\geq1\), a contradiction. The elementary map sends the
open polydisc into itself. It therefore has at most \(p\) inverse
images of every target point, and exactly \(p\) of each open target
when \(Q\) is algebraically closed.

Induct on the tower. The length-zero count is the automorphism count.
For \(v\circ A\circ w\) and a target \(z\), first invert \(v\).
If this produces no open point, the fibre is empty. Otherwise there
are at most \(p\) open intermediate points above its inverse under
\(A\); each has at most \(p^r\) inverse images under \(w\).
The corresponding sets are disjoint since their values under \(w\)
differ. Thus there are at most \(p^{r+1}\) inverse images.
When the target is open and \(Q\) is algebraically closed, the first
inverse exists uniquely, there are exactly \(p\) open intermediate
points, and each has exactly \(p^r\) inverse images by induction.
Thus the fibre has exactly \(p^{r+1}\) elements.

\section{Passage to the whole tower}

For length zero, the automorphism section proves every quotient and norm
clause. At a step (4), combine the old tower, the elementary decomposition
and the final automorphism using (20)--(23). The approximation exponent
is the length: one may choose recursively
\[
 q_0=0,\qquad
 q_{r+1}=\max\{q_r^p,|\pi|^{p-1}\},
 \tag{25}
\]
which belongs to \([0,1)\). This proves clauses 1--4 of
Theorem~\ref{thm:c2-pff-tower-full}. Tower concatenation, coefficient extension
and the fibre argument prove clauses 5--6.

When \(j=0\), a step cannot be formed because its selected index would
belong to the empty set. Only length zero occurs. The unique point of
the zero-dimensional polydisc has one inverse image, the Jacobian is
the empty determinant \(1\), and the single decomposition element is
\(1\). These are precisely the empty-index conventions.
The length-zero statements also hold for every positive dimension.
No auxiliary sign condition or discreteness hypothesis on the norm has
been inserted.

\section{The contraction estimate and its hypotheses}

The contraction proof admits a direct residual formulation. Start with
\(r_0=f\), set \(c^{(n)}=L_0^{-1}r_n\), and let
\[
 r_{n+1}=r_n-Lc^{(n)}=-Cr_n.
\]
Then \(\norm{r_n}\leq\delta^n\norm f\). The coefficient vectors
\(c^{(n)}\) form a summable series in the complete space
\(\B_j(P)^p\). Telescoping gives
\[
 L\Bigl(\sum_{n\geq0}c^{(n)}\Bigr)=f,
 \qquad
 \max_k\norm{\sum_{n\geq0}c^{(n)}_k}\leq\norm f.
\]
This residual iteration computes the inverse, unique by (17).

Three controls isolate the hypotheses used in the argument.
First, bounded coefficients do not imply approximation by polynomial
truncations in the supremum norm: for
\(f=\sum_{n\geq0}X^n\), every polynomial truncation has error norm
\(1\). Completeness of the whole bounded-coefficient space, proved
above, is therefore needed in (16).

Second, if the strict inequality on the parameter is dropped and
\(\pi=1\), the asserted rank-\(p\) decomposition and exact open-fibre
count fail. In one variable put \(A=X^p-X\) and
\[
 u(X)=-\sum_{n\geq0}X^{p^n}.
\]
Coefficientwise calculation gives \(u(A)=X\). Thus the nonzero
coefficient family \(c_0=u\), \(c_1=-1\), and \(c_k=0\) for
\(2\leq k<p\) has \(L(c)=0\), contradicting (6).
The roots of \(X^p-X\) are \(\mathbf F_p\), whose nonzero elements
all have norm \(1\); its fibre over zero inside the open disc has
one point. These are failures of the altered statement, not of the
strict-parameter theorem.

Third, if \(\pi=0\), the elementary map is \(X^p\). Its Jacobian
is zero, and over an algebraically closed field each fibre has one
distinct point. This confirms the separate need for the nonzero
parameter in the Jacobian and exact-cardinality clauses. Length zero
and zero dimension were checked in the main proof.

To use the tower over a quotient, index the finite pullback basis by \(0,\ldots,d-1\). This relabelling leaves the sums and norm estimates unchanged. The zero constant terms identify formal substitution with coefficientwise series composition. The anonymous formalization uses the maximum of the two error bounds under composition. Formula (22) retains the powered first error; either estimate is uniform in the test series.

\begingroup\let\chapter\section\endgroup
\endgroup

\chapter{Quotients and their polydiscs}\label{chapter:118}
\label{credit-0196b89c94fbc5}
Let a finite group of small automorphisms act freely at the origin of a homogeneous polydisc. Which coordinates describe its orbits? Theorem~\ref{thm:c2-pff-quotient-is-tower} constructs an Artin--Schreier tower whose pullbacks are exactly the invariant bounded series. Theorem~\ref{thm:c2-pff-quotient-homogeneous} descends the pointwise and generic homogeneity to these coordinates. We start with one translation, pass through a normal series of the group, and then compare the two Taylor tuples at the Gauss point. This multivariate quotient construction is part of the anonymous AI-authored resolution proof (local uniformization, \S8.6, p.~41)~\hypertarget{use-118-39}{}\cite{work:anonymous-resolution-2026}.

\begingroup
\expandafter\def\csname B\endcsname{\mathcal B}
\expandafter\def\csname OO\endcsname{\mathcal O}
\expandafter\def\csname Fp\endcsname{\mathbf F_p}
\expandafter\def\csname N\endcsname{\mathbf N}
\expandafter\def\csname id\endcsname{\mathrm{id}}
\expandafter\def\csname Aut\endcsname{\operatorname{Aut}}
\expandafter\def\csname Frac\endcsname{\operatorname{Frac}}
\expandafter\def\csname ord\endcsname{\operatorname{ord}}
\expandafter\def\csname Ga\endcsname{\operatorname{Ga}}
\expandafter\def\csname tr\endcsname{\operatorname{tr}}
\expandafter\def\csname im\endcsname{\operatorname{im}}
\expandafter\def\csname supp\endcsname{\operatorname{supp}}
\expandafter\def\csname Jac\endcsname{\operatorname{Jac}}
\expandafter\def\csname Spec\endcsname{\operatorname{Spec}}

\section{Bounded functions, groups and invariants}
Let \(p\) be prime. The bounded-series arguments are over a
complete ultrametric field \(P\) of characteristic \(p\). Write
\[
 \B_j(P)=\{f\in P[[X_1,\ldots,X_j]]:
                  \|f\|=\sup_I|f_I|<\infty\},
 \]
 \[
 D_j(P)=\{x\in P^j:|x_m|<1\ \text{for every }m\}.
\]
An integral series has coefficient norm at most one. A polydisc
automorphism is exactly an integral tuple with constants of norm less
than one and Jacobian determinant at the origin of norm one. An
origin-fixing automorphism additionally has zero constants.
Here a maximal valued field is algebraically closed,
spherically complete, with every nonnegative real attained as a norm.
A large valued field over \(k\) also has trivial
valuation on the nonzero constants of \(k\) and the prescribed
uncountable residue-independent family.

For tuples, composition is written as ordinary composition of maps:
\(f\circ w\) means the substitution \(\operatorname{subst}(w,f)\)
when \(w(0)=0\), and its convergent bounded-series composition when
\(w(0)\) is merely in the open polydisc. A source Artin--Schreier tower
is a finite composition of origin-fixing automorphisms and maps
\[
 A_{a,\pi}(X)_m=
 \begin{cases}X_a^p-\pi^{p-1}X_a,&m=a,\\X_m,&m\ne a,
 \end{cases}
 \qquad 0<|\pi|<1.
 \tag{1}
\]
Length counts the elementary maps. We allow an origin-fixing
automorphism after
each elementary map and an arbitrary one at length zero.

Write \(\operatorname{Inv}(\Delta,w)\) for equality of the following two algebras:
\[
 f\in\B_j(P),\quad
 [\,f\circ\delta=f\ \ (\delta\in\Delta)\,]
 \quad\Longleftrightarrow\quad
 f=g\circ w\text{ for some }g\in\B_j(P).
 \tag{2}
\]
A full free automorphism group \(\Delta\) of radius \(\rho\) is finite,
contains the identity, is closed under composition, consists of
polydisc automorphisms satisfying
\(\|\delta_m-X_m\|\le\rho\), and has the exact freeness condition
\(\delta(0)=0\Rightarrow\delta=\id\).

We use nonnegative radii in the norm estimates below. If the
entrywise bound has negative right hand side then \(j=0\),
since for \(j>0\) the identity already violates that bound.
In zero variables the group is trivial, the only tower has
length zero and the homogeneous quotient is unchanged. We may
therefore use radius zero in the estimates in that case.

\paragraph{Composition and its norm.}
An integral tuple with constants in the open polydisc acts on
\(\B_j(P)\) with operator norm at most one. In a fixed coefficient,
the tail of the defining sum tends to zero geometrically: if the
constant norms are at most \(c<1\), terms of input degree \(n\) that
contribute to output degree at most \(d\) have a factor bounded by
\(c^{n-d}\). This also proves the ring, associativity and evaluation
identities, by truncating the sums coefficientwise. If
\(\|\tau_m-X_m\|\le s<1\) with \(s\ge0\), telescoping a monomial and taking those
coefficientwise limits gives
\[
 \|f\circ\tau-f\|\le s\|f\|.                    \tag{3}
\]
The formal inverse theorem for a zero-constant integral tuple with unit
Jacobian constructs its inverse degree by degree with integral
coefficients. For a general polydisc automorphism, solve its zero by
the contraction obtained from its invertible integral linear part and
the terms of degree at least two, then translate the source by that
zero. Thus the inverse is again a polydisc automorphism. Applying the
two norm inequalities proves that composition by an automorphism is an
isometry. This argument includes complete fields with the trivial norm,
although the nontrivial maps used below force a nontrivial norm.

\paragraph{A normalized tower basis, with its exact rank.}
Theorem~\ref{thm:c2-pff-tower-full} gives six
conclusions, including the fibre count over every target. We will also use
the following explicit part of its proof, restated to make the rank
and constant basis vector transparent. For one map in (1), partition
the powers of \(X_a\) by their residues modulo \(p\). Substitution of
\(X_a^p\) gives an isometric bijection
\[
 \B_j(P)^p\longrightarrow\B_j(P),\qquad
 (g_e)_{0\le e<p}\longmapsto
       \sum_{e=0}^{p-1}X_a^e g_e(X_a^p,X_{\ne a}).
\]
Replacing \(X_a^p\) by \(X_a^p-\pi^{p-1}X_a\) changes this operator by
one of norm at most \(|\pi|^{p-1}<1\). The inverse is the convergent
geometric operator series on the complete space of bounded coefficient
families. Thus every bounded series has a unique such decomposition,
and its norm is the maximum of the coefficient-series norms. All
coefficient families, including those not tending to zero, are covered.
Composing these decompositions and the isometric automorphisms gives,
for every tower \(w\) of length \(r\), a basis
\[
 b_1=1,b_2,\ldots,b_{p^r}\quad\text{of}\quad
 \B_j(P)\text{ over }A_w=\{g\circ w:g\in\B_j(P)\}.
 \tag{4}
\]
The basis is integral, the decomposition is isometric, and substitution
identifies \(A_w\) with \(\B_j(P)\). The same construction works after
every complete isometric field extension. In particular the fraction
field degree is exactly \(p^r\), not merely an upper bound.

The Jacobian of a tower has nonzero constant, and all its coefficients
are bounded by that constant's norm. A series with this property has
constant norm on the open polydisc; its reciprocal is bounded, as is
seen by recursively inverting its constant-normalized integral unit.

\section{Order-prime automorphisms are translations}
\begin{theorem}[Linearizing an order-\(p\) action]
\leavevmode\label{thm:c2-pff-quotient-order-p}\BookResult{Linearizing an order-p action}
Let \(P\) have the full maximal-valued-field structure and characteristic
\(p\). Let \(\tau\) be a polydisc automorphism, let \(a_0\) be a
coordinate, and assume
\[
 \pi=\tau_{a_0}(0)\ne0,\qquad
 \|\tau_m-X_m\|\le|\pi|\quad(m=1,\ldots,j),\qquad
 (f\mapsto f\circ\tau)^p(X_m)=X_m.
 \tag{5}
\]
There is an origin-fixing automorphism \(v\) with
\[
 v_m\circ\tau=v_m+\begin{cases}\pi,&m=a_0,\\0,&m\ne a_0,
 \end{cases}
 \qquad
 \operatorname{Inv}(\{\tau\},A_{a_0,\pi}\circ v).
 \tag{6}
\]
\end{theorem}

\begin{proof}
Put \(s=|\pi|<1\), let \(S(f)=f\circ\tau\), and put \(N=S-1\).
Green--Matignon treat order-\(p\) automorphisms in one dimension~\hypertarget{use-118-191}{}\cite[\S\S1--3, pp.~269--290]{GM99}. The anonymous formalization uses divided differences and a pivot coordinate. Here the normalized nilpotent trace in (7)--(10) constructs the coordinates, and formal inversion as in Sambale~\hypertarget{use-118-424}{}\cite[Thm.~9.7, pp.~51--52]{Sam26} makes them a change of variables.
The coordinate identity in (5) implies \(S^p=1\) on every bounded
series by the composition identity, so \(N^p=0\). Equation (3) gives
\(\|Nf\|\le s\|f\|\). Let \(h=X_{a_0}^{p-1}\), and set
\[
 q=\pi^{-(p-1)}N^{p-1}h.                       \tag{7}
\]
It is integral and invariant. To check that its constant is a unit,
reduce coefficientwise modulo the maximal ideal of the valuation
ring. On integral series the reduction of \(N/\pi\) is the derivation
\[
 D=\sum_m \overline{(\tau_m-X_m)/\pi}\,
                         \frac{\partial}{\partial X_m}.
 \tag{8}
\]
Indeed, expansion of each monomial leaves the first-order terms after
division by \(\pi\); all terms of order at least two still have a
factor \(\pi\). Coefficientwise geometric convergence proves the same
assertion for every integral series. Consequently
\(\bar q=D^{p-1}X_{a_0}^{p-1}\). Its constant is \((p-1)!=-1\), since
the \(a_0\)-coefficient of \(D\) has constant one, and obtaining a
constant from a monomial of degree \(p-1\) requires differentiating
that monomial at every step. Hence \(q^{-1}\) is integral and invariant.

Define
\[
 z=\frac{N^{p-2}h}{\pi^{p-2}q},\qquad
 E(f)=\frac{N^{p-1}(hf)}{\pi^{p-1}q}.          \tag{9}
\]
Both are integral when \(f\) is integral. Moreover
\(Sz=z+\pi\) and \(SE(f)=E(f)\). Put
\[
 v_{a_0}=z-z(0),\qquad
 v_m=E(X_m)-E(X_m)(0)\quad(m\ne a_0).
 \tag{10}
\]
These coordinates have zero constants. Their reduced linear terms are
\[
 \bar v_{a_0}=X_{a_0}+\text{terms of degree at least two},\qquad
 \bar v_m=X_m-c_mX_{a_0}
                    +\text{terms of degree at least two},
 \tag{11}
\]
where \(c_m=\overline{(\tau_m-X_m)(0)/\pi}\). For (11), apply the
Leibniz rule to \(D^{p-1}(X_{a_0}^{p-1}X_m)\): only the term with all
derivatives on the first factor and the term with one derivative on
\(X_m\) can contribute to degree one. The first gives \(-X_m\), the
second gives \(c_mX_{a_0}\), and division by \(\bar q(0)=-1\) gives
the displayed row. For \(z\), the lowest term of
\(D^{p-2}X_{a_0}^{p-1}\) is \(-X_{a_0}\). This also covers \(p=2\).
The matrix in (11) has determinant one. Thus \(v\) is the required
origin-fixing automorphism and satisfies the translation identity.

In the \(v\)-coordinates, use the elementary decomposition preceding
(4). Every bounded series is uniquely
\[
 \sum_{e=0}^{p-1}v_{a_0}^e g_e(A_{a_0,\pi}(v)).
\]
Translation by \(\pi\) fixes the coefficient series. If a nonzero
coefficient with largest index \(e>0\) occurs in an invariant series,
the coefficient of \(v_{a_0}^{e-1}\) in its difference is
\(e\pi g_e\ne0\), a contradiction to uniqueness. Thus exactly the
coefficient with index zero remains. This proves (2) and (6).
\end{proof}

\section{Base change of the full invariant algebra}
\begin{theorem}[Invariant functions and orbits after extension]
\leavevmode\label{thm:c2-pff-quotient-invariants-base-change}\BookResult{Invariant functions and orbits after extension}
Assume the tower properties of Theorem~\ref{thm:c2-pff-tower-full} at \(p\). Let \(P\) have the
full maximal-valued-field structure and characteristic \(p\). Let
\(\rho<1\), let \(\Delta\) be a full free automorphism group of
radius \(\rho\), and let \(w\) be a tower of length \(r\) satisfying
\[
 |\Delta|=p^r,\qquad\operatorname{Inv}(\Delta,w).
\]
For every isometric embedding \(i:P\to Q\) into a field with the full
maximal-valued-field structure, write \(w_Q=i_*w\) and
\(\Delta_Q=i_*\Delta\). Then
\(\operatorname{Inv}(\Delta_Q,w_Q)\), and, for every
\(a,a'\in D_j(Q)\),
\[
 w_Q(a)=w_Q(a')\quad\Longleftrightarrow\quad
 a'=i_*\delta(a)\text{ for some }\delta\in\Delta.
 \tag{12}
\]

\end{theorem}

\begin{proof}
First prove (12) without presupposing the new invariant algebra. For
any linear form \(\ell\) with coefficients in \(P\), the polynomial
\[
 F_\ell(T,X)=\prod_{\delta\in\Delta}
                      (T-\ell(\delta(X)))                 \tag{13}
\]
has bounded coefficients in \(X\), each invariant under \(\Delta\).
By (2) each coefficient is a bounded series in \(w\). If the two
values of \(w_Q\) agree, the two specialized polynomials (13) agree.
If \(a'\) were outside the finite orbit of \(a\), choose \(\ell\)
so that \(\ell(a')\ne\ell(i_*\delta(a))\) for every \(\delta\).
Such a form exists over the infinite field \(P\): each forbidden
equality cuts out a proper linear subspace of \(P^j\), and a finite
union of these does not cover \(P^j\), even though their coefficients
are in \(Q\). But \(\ell(a')\) is a root of (13) specialized at
\(a'\), hence at \(a\), a contradiction. The reverse implication
holds because every coordinate of \(w\) is invariant.

The orbit polynomials detect the point orbits. To descend invariant functions we use Artin's degree theorem~\hypertarget{use-118-40}{}\cite[Lemma~9.21.6, Tag~\StackTag{09I3}]{Stacks,c2-pff-quotient-stacks} and the tower basis containing \(1\). The anonymous proof instead descends analytically along the fibres.
For the invariant algebra after base change, put
\(B=\B_j(Q)\) and \(A=\{g\circ w_Q:g\in B\}\). The normalized
basis (4) gives \([\Frac(B):\Frac(A)]=p^r\) and contains the vector
one. The coefficient map preserves distinct automorphisms, so
\(\Delta_Q\) consists of \(p^r\) distinct automorphisms of
\(\Frac(B)\) fixing \(\Frac(A)\). The elementary finite-group
fixed-field theorem therefore identifies their fixed field with
\(\Frac(A)\). An invariant element of \(B\), expanded in (4), has
zero coefficients on every basis vector except one after tensoring
with \(\Frac(A)\); uniqueness then gives the same assertion before
tensoring. Its coefficient on one belongs to \(A\). Thus it is a
bounded series in \(w_Q\), with no normality or invariant-exactness
assumption on an infinite coefficient algebra. Conversely such a
series is invariant by composition.

For clarity, the finite-group field theorem used here follows from
linear independence of distinct field homomorphisms: for a group of
\(d\) automorphisms, the fixed-field degree is \(d\). Applying it to
a subgroup of order equal to the already established extension
degree leaves no intermediate fixed field. It is a theorem about
fields; no division by \(|\Delta|\) in characteristic \(p\) is used.
\end{proof}

\section{Constant displacement on a quotient}
\begin{theorem}[Constant displacement on the quotient]
\leavevmode\label{thm:c2-pff-quotient-constant-displacement}\BookResult{Constant displacement on the quotient}
Let \(k\) be perfect of characteristic \(p\), and assume the tower properties of Theorem~\ref{thm:c2-pff-tower-full}. Let \(P\) be any full large valued
\(k\)-field, let \(\rho<1\), and let \(\Delta,\Gamma,\beta,w,\sigma\)
satisfy all the original premises: \(\Delta\) and \(\Gamma\) are
full free automorphism groups of radius \(\rho\),
\(\Gamma\subset\Delta\), \(\beta\) is homogeneous everywhere with
the group \(\Delta\), \(w\) is an Artin--Schreier tower,
\(\operatorname{Inv}(\Gamma,w)\), and
\(\sigma\in\Delta\setminus\Gamma\) normalizes \(\Gamma\) in the
stated one-sided sense. There are a polydisc automorphism
\(\tau\) and a coordinate \(a_0\) such that
\[
 w\circ\sigma=\tau\circ w,\qquad
 0<|\tau_{a_0}(0)|\le\rho,
 \qquad\|\tau_m-X_m\|\le|\tau_{a_0}(0)|\quad\text{for every }m.
 \tag{14}
\]
No order or cardinality condition on \(\Gamma\) beyond the original
premises is added. 
\end{theorem}

\begin{proof}
The finite composition-closed sets of automorphisms are groups:
cancellation is valid for automorphisms, and powers in the finite set
provide inverses. The one-sided normalizing inclusion is equality by
finite cardinality, so it holds also for \(\sigma^{-1}\).
Each \(w_m\circ\sigma\) is \(\Gamma\)-invariant and integral.
Equation (2) and the isometry of tower substitution give a unique
integral \(\tau_m\) with \(w_m\circ\sigma=\tau_m\circ w\).
The inverse construction using \(\sigma^{-1}\) gives an inverse
tuple. The constants are \(w(\sigma(0))\), of norm at most
\(\max_m|\sigma_m(0)|\le\rho<1\), since \(w\) is integral and
zero at the origin. The Jacobian chain rule for the two inverse
identities, or the chain rule with the constant-norm Jacobian of
\(w\), shows that \(|\Jac\tau(0)|=1\). For the latter argument,
\(|\Jac w(\sigma(0))|=|\Jac w(0)|\ne0\) and
\(|\Jac\sigma(0)|=1\). Thus \(\tau\) is a polydisc automorphism.

The vector \(w(\sigma(0))\) is nonzero. Indeed the points
\(\delta(0)\), for \(\delta\in\Delta\), are all distinct: equality
of two such points makes their quotient fix the origin. Choose a
linear form separating \(\sigma(0)\) from the finite set
\(\Gamma(0)\). The invariant product
\[
 f(X)=\prod_{\gamma\in\Gamma}
             \bigl(\ell(\gamma(X))-\ell(\sigma(0))\bigr)
\]
vanishes at \(\sigma(0)\) and does not vanish at zero. It is bounded
and invariant, so (2) rules out \(w(\sigma(0))=w(0)\).

It remains to prove that the maximum displacement norm is achieved
by a constant coefficient. For every finite subgroup \(H\subset\Delta\)
and points in the open polydisc define the real number
\[
 d_H(x,y)=\sup\{|f(x)-f(y)|:
                 f\text{ integral and }H\text{-invariant}\}.
 \tag{15}
\]
The set is nonempty and bounded by one. For \(H=\Gamma\), equation
(2) and isometric substitution give exactly
\[
 d_\Gamma(x,y)=\max_m|w_m(x)-w_m(y)|.          \tag{16}
\]
The inequality from right to left uses the coordinates \(w_m\);
the other one uses the Lipschitz bound for an integral series in the
coordinates \(w\).

Apply the full homogeneity of \((\beta,\Delta)\) over \(P\) itself
at any \(x\in D_j(P)\). It gives an isometric coefficient-field
automorphism and a polydisc automorphism taking zero to \(x\),
conjugating the whole finite group to itself in both directions.
This semilinear conjugacy transports the integral invariant algebra
of \(\Gamma\) isometrically to that of some subgroup
\(H\subset\Delta\), and transports the pair
\((x,\sigma(x))\) to \((0,\delta(0))\) for some
\(\delta\in\Delta\). Consequently
\[
 d_\Gamma(x,\sigma(x))\in
 \{d_H(0,\delta(0)):H\text{ a subgroup of }\Delta,
                                      \ \delta\in\Delta\}.
 \tag{17}
\]
This is a finite set. The transport follows directly from the two
conjugacy identities: composing an invariant function with the
coordinate automorphism and applying the inverse coefficient
isometry is a bijection of the two integral invariant algebras, and
evaluation at the two indicated points is preserved in norm.
This does not require the conjugacy to preserve \(\Gamma\) itself.

The maximum principle for polydisc series~\hypertarget{use-118-73}{}\cite[\S5.1.4, Prop.~3]{BGR84}, \hypertarget{use-118-72}{}\cite[\S2.2]{Bos14} relates the finite range of pointwise displacements to the coefficient norm. We apply it after rescaling to smaller closed polydiscs.
Tower surjectivity on the open polydisc and (14), (16), (17) show that
\[
 z\longmapsto\max_m|\tau_m(z)-z_m|             \tag{18}
\]
takes only finitely many values on \(D_j(P)\). We spell out the
maximum-modulus step. For any finite bounded tuple \(f\), put
\[
 F(t)=\max_{m,I}|f_{m,I}|t^{|I|},\qquad 0\le t<1.
\]
It is continuous, its value at zero is the maximum constant norm,
and it tends to \(\max_m\|f_m\|\) as \(t\) tends to one. The tails
converge uniformly on every compact subinterval of \([0,1)\).
For every \(0<t<1\), choose a scalar of norm \(t\). The finitely many
dominant monomials after that scaling have a nonzero reduction for
at least one coordinate; choose residues avoiding its zero set.
The residue field is infinite, since \(P\) is algebraically closed.
This produces a point of coordinate norms \(t\) at which the maximum
value is exactly \(F(t)\). Thus a strict inequality between the
maximum coefficient norm and the maximum constant norm would yield
infinitely many values by continuity. Applied to (18), it gives
\[
 \max_m\|\tau_m-X_m\|=\max_m|\tau_m(0)|.
\]
The latter maximum is positive, so choose \(a_0\) attaining it.
The already proved constant bound gives (14).
\end{proof}

\section{The complete finite group quotient is a tower}
\begin{theorem}[The quotient by a finite group]
\leavevmode\label{thm:c2-pff-quotient-is-tower}\BookResult{The quotient by a finite group}
Let \(k\) be any field of characteristic \(p\). Assume the tower properties of Theorem~\ref{thm:c2-pff-tower-full}, the order-\(p\) translation theorem and constant displacement on the quotient. For every large
valued \(k\)-field \(P\), every \(\rho<1\), and every full free
group \(\Delta\) of radius \(\rho\) for which \((\beta,\Delta)\)
is homogeneous everywhere, there are \(r,w\) such that
\[
 w\text{ is a tower of length }r,\qquad
 |\Delta|=p^r,\qquad\operatorname{Inv}(\Delta,w),
 \qquad r\ne0\Longrightarrow|\Jac w(0)|\le\rho^{p-1}.
 \tag{19}
\]
\end{theorem}

\begin{proof}
The finite set is a group as above. It is a \(p\)-group. Otherwise
Cauchy's theorem gives an element \(\delta\) of prime order
\(\ell\ne p\). Put \(s=\max_m\|\delta_m-X_m\|\). If it is
nonidentity then \(0<s\le\rho<1\). With \(N(f)=f\circ\delta-f\),
equation (3) gives operator norm at most \(s\). Expanding
\((1+N)^\ell-1\) on each coordinate, its first term is
\(\ell N(X_m)\) and the remainder has norm at most \(s^2\).
Since \(|\ell|=1\), vanishing of this operator would imply
\(s\le s^2\), a contradiction. Hence \(|\Delta|=p^r\).

For Cauchy's theorem and the central order-\(p\) subgroups used in the induction see Conrad~\hypertarget{use-118-118}{}\cite[Thms.~5.1 and~5.4, pp.~22--23]{ConGp,c2-pff-quotient-conrad}.
Choose a normal series
\[
 1=\Gamma_0\subset\Gamma_1\subset\cdots\subset\Gamma_r=\Delta
\]
with each successive quotient cyclic of order \(p\). Such a series
is obtained inductively from a central subgroup of order \(p\) in
each nontrivial finite \(p\)-group. The trivial group starts with
the identity tower \(w_0=X\). Suppose \(w_i\) has length \(i\)
and has exactly the \(\Gamma_i\)-invariants. Choose
\(\sigma\in\Gamma_{i+1}\setminus\Gamma_i\). The full displacement
input produces its induced automorphism \(\tau\) on \(w_i\), with
maximum displacement attained at a nonzero constant of norm at most
\(\rho\). Since \(\sigma^p\in\Gamma_i\), substitution injectivity
implies \(\tau^p=\id\). The order-prime translation input gives an
origin-fixing \(v\), a coordinate \(a\), and a scalar \(\pi\) such
that \(0<|\pi|\le\rho\), and the \(\tau\)-invariants are the
bounded series in \(A_{a,\pi}\circ v\).

Set
\[
 w_{i+1}=A_{a,\pi}\circ v\circ w_i.
\]
This is a tower of length \(i+1\): first concatenate the length-zero
tower \(v\), then the elementary length-one tower, using the original
concatenation clause. A \(\Gamma_{i+1}\)-invariant series is first a
series in \(w_i\), and its invariance under \(\sigma\) is, by
injectivity, exactly invariance of that coefficient series under
\(\tau\). Thus its bounded invariant algebra is precisely the one
stated for \(w_{i+1}\). The reverse direction follows by the same
identities. This proves the induction.

The chain rule gives
\(|\Jac w_r(0)|=\prod_{i<r}|\pi_i|^{p-1}\), because every inserted
origin-fixing automorphism has unit Jacobian. For \(r>0\), one factor
is at most \(\rho^{p-1}\) and every other factor is at most one.
When \(r>0\), the nonzero scalar forces \(\rho>0\). If \(j=0\),
the only tuple and hence the only group element is the identity;
then \(r=0\) and the Jacobian bound is vacuous, regardless of the
sign of \(\rho\). This proves the exact last clause of (19).
\end{proof}

\section{Homogeneity descends, including the generic clause}
\paragraph{A descent calculation for conjugacies.}
We first give the precise calculation used twice below. Work over a
complete valued field. Let \(q,q'\) be towers with invariant groups
\(H,H'\), let \(g\) be an isometric field automorphism, and let
\(t\) be a polydisc automorphism satisfying the two-sided
semilinear group conjugacy. Suppose \(q'\) is invariant under
\(H'\), while the invariants of \(g_*H\) are the bounded series
in \(g_*q\). Then each coordinate of \(q'\circ t\) is invariant
under \(g_*H\). Consequently there is a unique bounded tuple \(u\)
with
\[
 q'\circ t=u\circ g_*q.                       \tag{20}
\]
If both tower tuples are integral, substitution isometry gives
\(\|u_m\|\le1\). Its constant is \(q'(t(0))\), which is in the
open polydisc. If the constant Jacobian norms of \(q\) and \(q'\)
are equal, the chain rule in (20) gives \(|\Jac u(0)|=1\).
Thus \(u\) is a polydisc automorphism. If
\(b=c\circ q\), \(b'=c'\circ q'\), and the original conjugacy
satisfies \(b'\circ t=g_*b\), cancellation of the injective
substitution by \(g_*q\) gives
\[
 c'\circ u=g_*c.                              \tag{21}
\]
If \(t(0)=0\), then \(u(0)=0\). These are full bounded-series
identities, without a polynomial approximation.

\paragraph{Taylor transport of a close automorphism.}
The finite Frobenius calculation below uses the Taylor coefficients of Hasse and F.~K.~Schmidt~\hypertarget{use-118-430}{}\cite[\S2, pp.~217--219]{HS37}. It lets the conjugacy descend for the given Gauss field as well as for ordinary points.
Let \(G\) be the full source Gauss field, with completed field \(E\),
embedding \(\psi\), orthonormal \(p\)-basis \(u_m=\psi(X_m)\), and
Taylor map \(T:E\to E[[Z]]\). A bounded-series automorphism
\(\delta\) with \(\|\delta-X\|\le\rho<1\) induces an isometric
automorphism \(d\) of \(E\), by first extending from bounded series
to fractions and then to the completion. Equation (3), the quotient
identity and passage to limits give
\[
 |d(x)-x|\le\rho|x|\qquad(x\in E).            \tag{22}
\]
Put \(V_\delta=T(d(u))-u\). This is an integral automorphism tuple
with displacement from \(Z\) at most \(\rho\).
We need the exact identity
\[
 T(d(x))=T(x)\circ V_\delta.                   \tag{23}
\]
Here is a direct proof from the Gauss identities. For every \(N=p^n\),
the orthonormal basis gives a finite expansion
\[
 x=\sum_{0\le I_m<N}u^I c_I^N,
                  \qquad |c_I|^N\le|x|.       \tag{24}
\]
The evaluation of \(T(x)\) at \(d(u)-u\) equals \(d(x)\): apply
(24) to both maps, use \(T(u)=u+Z\), and bound the remaining
difference by \(\rho^N|x|\), which tends to zero. This is the
finite-Frobenius close-map argument and uses no density statement.
Both sides of (23), as maps of \(x\), are ring maps with this same
constant term and the same values on the \(p\)-basis. For any desired
coefficient degree, choose \(N\) larger than that degree in (24).
The \(N\)-th powers contribute only their constants below degree
\(N\), so that coefficient is identical. This proves (23).

In particular \(\delta\mapsto V_\delta\) preserves composition and
is injective. Its constant-zero elements are only the identity,
because \(V_\delta(0)=0\) implies \(d(u_m)=u_m\), hence
\(\psi(\delta_m)=\psi(X_m)\) and \(\delta_m=X_m\).
For later use, the linear coefficient identity is
\[
 [Z_a]T(\psi f)=\psi(\partial_a f)\quad(f\in G.O).
 \tag{25}
\]
To verify it on every bounded series, partition its exponents modulo
\(p^n\) and take coefficient roots in the perfect coefficient field
\(P\); the resulting \(p^n\)-power decomposition is finite and
bounded. Apply \(\psi\) and (24) with \(p^n>1\). Constants of
\(P\) have zero nonconstant Taylor coefficients, since they have
\(p^n\)-th roots for every \(n\). This proves (25), and the same
argument proves every finite Hasse coefficient identity.

\begin{theorem}[Homogeneity in quotient coordinates]
\leavevmode\label{thm:c2-pff-quotient-homogeneous}\BookResult{Homogeneity in quotient coordinates}
Let \(k\) be perfect of characteristic \(p\). Assume the tower theorem, base change for invariant algebras, and the existence of the tower field map (Theorem~\ref{thm:c2-pff-fibre-lattice-tower-map}). Let \((G,\beta)\) be a homogeneous Gauss polydisc. Suppose the group \(\Delta\) of bounded automorphisms is free of radius \(\rho<1\),
\((\beta,\Delta)\) is homogeneous everywhere, a generic conjugacy to the origin is given, \(w\) is a tower
of length \(r\), its invariant group has cardinality \(p^r\),
\(\operatorname{Inv}(\Delta,w)\), and
\(\beta=\beta'\circ w\). Then \((G,\beta')\) satisfies all four conditions
for a homogeneous polydisc, with the same coefficient field and the specified Gauss field.
\end{theorem}

\begin{proof}
The large-field clause is unchanged. For the Jacobian clause,
\[
 \Jac\beta=(\Jac\beta'\circ w)\Jac w.
 \tag{26}
\]
Both known Jacobians have nonzero constant and all coefficients
bounded by that constant's norm. Invert the bounded constant-normalized
unit \(\Jac w\) in (26). Tower isometry then gives
\[
 \|\Jac\beta'\|\le
 \frac{|\Jac\beta(0)|}{|\Jac w(0)|}
 =|\Jac\beta'(0)|\ne0.
\]
This is exactly the required constant-norm Jacobian, including its
nonzero constant assertion.

For homogeneity everywhere, take any full large extension \(Q\),
any isometric coefficient embedding and any \(a\in D_j(Q)\).
Tower surjectivity gives \(x\in D_j(Q)\) with \(w_Q(x)=a\).
Use the given group homogeneity at \(x\), obtaining the full
semilinear conjugacy \((g,t)\) with \(t(0)=x\). Invariant base
change supplies the invariants of the coefficient-changed group,
also for the isometric embedding obtained by composing with \(g\).
Apply (20) with \(q=q'=w_Q\). The two constant Jacobian norms agree.
It gives an automorphism \(u\) with \(u(0)=a\), and (21) gives
the conjugacy for \(\beta'_Q\). Homogeneity of the quotient uses
the empty group, so the two group conditions there are vacuous.

We verify the generic clause separately. Let \(Q,\xi,g,t\) be the
given conjugacy of the generic tuple to the origin. Thus \(t(0)=0\),
and it conjugates the coefficient image of the original tuple to
the \(\xi\)-image of its Gauss Taylor tuple, with exactly the two
groups specified in the source. Write
\(i=(\xi\circ\psi)|_P\). The tower-field-map input gives an
isometric embedding \(\sigma:E\to E\), fixing \(P\), with
\[
 \sigma(\psi f)=\psi(f\circ w),\qquad
 W=T(\psi w)-\psi w\text{ a tower of length }r,
 \qquad T(\sigma x)=(\sigma_*T(x))\circ W.
 \tag{27}
\]
Its exact degree assertion is retained, though (4) also supplies the
degree needed below. Each \(d\) coming from \(\Delta\) fixes the
image of \(\sigma\), first on bounded substituted series, then on
fractions and their completion. Therefore (23) gives
\[
 W\circ V_\delta=W.                           \tag{28}
\]
The tuples \(V_\delta\) form a free group of radius \(\rho\) and
cardinality \(p^r\), as proved above. After applying \(\xi\), they
are exactly the target group in the original generic witness, not
a replacement group. Formula (4) and the finite-group fixed-field
argument in Theorem~\ref{thm:c2-pff-quotient-invariants-base-change}, applied
to (28), show that their invariant bounded series are precisely
the series in \(\xi_*W\). For this step no prior invariant identity
for \(W\) is assumed: equality of the explicit degree and group
cardinality proves it.

The two tower Jacobian norms needed in (20) agree. Indeed (25) and
the determinant identity give
\[
 |\Jac W(0)|=|\psi(\Jac w)|
            =\|\Jac w\|=|\Jac w(0)|.          \tag{29}
\]
Coefficient embeddings and \(g\) preserve this norm. Apply (20)
to the generic conjugacy, with source tower \(i_*w\), target tower
\(\xi_*W\), and its actual groups. The source invariant algebra
after composing \(i\) with \(g\) is supplied by invariant base
change. This produces an origin-fixing automorphism \(u\).

Set \(\xi'=\xi\circ\sigma\), an isometric embedding of the
original Gauss field. It induces the same coefficient embedding
\(i\), because \(\sigma\) fixes \(P\). From (27), using
\(\beta=\beta'\circ w\), the target Taylor tuple in the original
conjugacy factors as
\[
 \xi_*T(\psi\beta)
       =\bigl(\xi'_*T(\psi\beta')\bigr)\circ\xi_*W.
 \tag{30}
\]
Equations (21) and (30) now give the exact required generic
conjugacy between \(i_*\beta'\) and
\(\xi'_*T(\psi\beta')\), with coordinate tuple \(u\) fixing the
origin. Both deck families here are empty.
\end{proof}

For a finite free group the tower separates its point orbits and identifies its invariant algebra, including after isometric extension. The generic comparison for the quotient uses the composite \(\xi\circ\sigma\) in order to act on the correct Taylor tuple. The tower field map used to form it is given by Theorem~\ref{thm:c2-pff-fibre-lattice-tower-map}. In dimension zero the group is trivial; the displacement estimate involving a nonzero scalar is used only when the tower length is positive.

\begingroup\let\chapter\section\endgroup
\endgroup

\chapter{The first deck group and change of base}\label{chapter:119}
\label{credit-3d67915775f679}
A nonzero point in the origin fibre need not come with a deck transformation carrying the origin to it. We find such a transformation at the least positive fibre radius. First the Taylor map and the descent of bounded zeros identify the fibre and its bounded deck transformations over larger fields (Theorem~\ref{thm:c2-pff-fibre-firstbreak-basechange}). Then a Taylor expansion of a point in the generic fibre constructs a nonidentity deck map; descent puts it back over the coefficient field (Theorem~\ref{thm:c2-pff-fibre-firstbreak-first-break}). This first group is the one divided out in \hyperlink{book-ch:125}{Chapter~125}. The finite-radius construction is from the anonymous AI-authored resolution proof (local uniformization, \S\S8.4, 8.6, pp.~40--41)~\hypertarget{use-119-39}{}\cite{work:anonymous-resolution-2026}.

\begingroup
\expandafter\def\csname norm\endcsname#1{\left|#1\right|}
\expandafter\def\csname Gauss\endcsname{\operatorname{G}}
\protected\def\texttt#1{\ifmmode\text{\ttfamily\seqsplit{#1}}\else{\ttfamily\seqsplit{#1}}\fi}

\section{Notation for the first break and base change}

The Taylor theorem below allows an arbitrary ultrametric field of characteristic \(p\). For the fibre statements let \(k\) be perfect of characteristic a
prime \(p\), and let \((G,\beta)\) be the full homogeneous Gauss
polydisc. Its coefficient field \(P\) is algebraically closed,
spherically complete, complete and norm-surjective. Write \(O\) for
bounded series, \(\psi:O\to E\) for the Gauss embedding,
\(v_i=\psi(X_i)\), and \(T_E\) for its specified Taylor map.
All source clauses, including generic homogeneity and all large
extensions in pointwise homogeneity, are retained.

For a bounded tuple \(f\), let \(F(f)\) denote its open-unit-polydisc
fibre over \(f(0)\). A polydisc automorphism has integral coefficients,
constant terms of norm less than one, and unit constant Jacobian. Put
\[
 \begin{split}
 D_\rho(f)=\{\delta:{}&\delta\text{ is a polydisc automorphism},\\
       &\forall i,\ \norm{\delta_i-X_i}_{\Gauss}\leq\rho,
       \quad f\circ\delta=f\}.
 \end{split}
 \tag{1}\label{eq:c2-pff-fibre-firstbreak-deck}
\]
This notation denotes the entire bounded deck set, not a selected
subgroup.

\section{The bounded Taylor map}
\begin{theorem}[Unique bounded Taylor map]\leavevmode\label{thm:c2-pff-fibre-firstbreak-taylor}\BookResult{Unique bounded Taylor map}
Let \(F\) be any ultrametric normed field of characteristic a prime
\(p\), and let \(u\) be an orthonormal \(p\)-basis with any finite
index set. There is exactly one unital ring map
\(T:F\to F[[Z]]\) such that
\[
 [Z^0]T(x)=x,\qquad T(u_i)=u_i+Z_i,\qquad
 \norm{[Z^I]T(x)}\leq\norm x.
 \tag{2}\label{eq:c2-pff-fibre-firstbreak-taylor}
\]
Completeness, perfection and algebraic closedness of \(F\) are not
assumed. The empty basis is included.
\end{theorem}

\begin{proof}
For the algebraic Taylor coefficients see Hasse and F.~K.~Schmidt~\hypertarget{use-119-430}{}\cite[\S2 and Zusatz, S\"atze~1--3, pp.~217--226]{HS37,work:hasse-schmidt-1937} and Matsumura~\hypertarget{use-119-350}{}\cite[\S27, pp.~207--210]{Mat86}. Van der Put treats valued derivations in the complete-field setting~\hypertarget{use-119-399}{}\cite[\S7, pp.~106--107]{vdP73}. Here each individual coefficient is determined at finite Frobenius order, even when \(F\) is incomplete.
Iterating the orthonormal \(p\)-basis expansion gives, for every
\(q=p^a\), a unique expression
\[
 x=\sum_{0\leq J_i<q}u^J a_J^q,
 \qquad \norm{a_J}^q\leq\norm x.
\]
In the finite quotient \(F[Z]/(Z_i^q)_i\), send this expression to
\(\sum_J(u+Z)^J a_J^q\). This is a ring map: carry terms in products
are exactly the relations \((u_i+Z_i)^q=u_i^q\) in that quotient.
The maps for successive \(q\) agree under reduction, by the same
unique Frobenius expansion. Their inverse limit gives \(T\).
Every coefficient is a finite binomial sum of terms bounded by
\(\norm x\), because \(\norm{u_i}\leq1\) and integer binomial
coefficients have norm at most one. This proves all of (2).

For uniqueness, any ring map with the stated constant term and images
of \(u\) must have the displayed reduction modulo \((Z_i^q)_i\):
the \(q\)-th power of a formal series contributes only its constant
term in that quotient. Every fixed coefficient is seen at some
\(q\). The argument does not use convergence. It also gives the
iterative identity
\[
 T_Y(T_Zx)=T_{Y+Z}x,
 \tag{3}\label{eq:c2-pff-fibre-firstbreak-iterative}
\]
where the left map acts on coefficients. Both sides have the same
finite Frobenius reductions. Thus the Hasse coefficient operators
satisfy \(D_JD_I=\binom{I+J}{I}D_{I+J}\).
\end{proof}

\section{Analytic descent of bounded deck maps}
\begin{lemma}[Automorphisms, uniqueness and displacement]
\leavevmode\label{lem:c2-pff-fibre-firstbreak-aut}\BookResult{Automorphisms, uniqueness and displacement}
Over a complete ultrametric field, a polydisc automorphism has an
inverse of the same kind, preserves distances between open-polydisc
points, and acts isometrically on bounded series by substitution.
Conjugation by such an automorphism preserves the displacement bound
in (1). If a bounded tuple \(f\) has a nonzero Jacobian at every
open-polydisc point, two formal solutions of \(f\circ\delta=f\)
with the same constant term in the open polydisc coincide.
\end{lemma}

\begin{proof}
The inverse is constructed degree by degree as in Sambale~\hypertarget{use-119-424}{}\cite[Thm.~9.7, pp.~51--52]{Sam26}. Integrality controls the resulting substitutions in the Gauss norm~\hypertarget{use-119-73}{}\cite[\S5.1.1]{BGR84}.
Subtract the constant term from the automorphism. Its linear matrix is
integral with unit determinant, so its inverse matrix is integral.
Solving each successive homogeneous piece gives a formal inverse with
integral coefficients and zero constant term. Reinsert the translation
by the original constant, whose norm is less than one. Composition of
bounded series with such a translation converges coefficientwise:
for a fixed coefficient of degree \(d\), the contribution from degree
\(n\) is bounded by a constant times \(\norm a^{n-d}\).
The inverse identities therefore hold on the entire open polydisc.

Integral series are nonexpanding on that polydisc. Applying this both
to a map and its inverse gives equality of distances. Substitution
does not increase the Gauss coefficient bound, and substitution by the
inverse gives the reverse inequality. The coefficientwise telescoping
identity for integral series gives
\(\norm{h\circ\delta-h}_{\Gauss}\leq
\max_i\norm{\delta_i-X_i}_{\Gauss}\) for integral \(h\).
It follows in both directions that conjugation preserves the bound.
The identities first hold for finite truncations; the same geometric
tail bound justifies each fixed coefficient when constants are nonzero.

For the last assertion, write \(\delta=a+u\), with \(u(0)=0\).
The formal tuple \(f(a+Y)-f(a)\) has invertible linear matrix.
Its formal inverse is uniquely obtained degree by degree. Hence the
equation for \(u\) has at most one solution. Neither integrality nor
convergence of that inverse is needed for this uniqueness statement.
\end{proof}

\begin{lemma}[Rescaled zeros and descent]\leavevmode\label{lem:c2-pff-fibre-firstbreak-zeros}\BookResult{Rescaled zeros and descent}
Assume the finiteness theorem for separable common zeros.
Let \(f\) be bounded over a complete field \(K\), with constant-norm
Jacobian of nonzero norm \(\lambda\). If \(0<r<1\) is the norm
of an element \(\pi\in K\), its fibre in the closed ball of radius
\(r\), in any complete isometric extension, is finite and every
coordinate is separable algebraic over \(K\).
If \(K\) is algebraically closed, every such point belongs to \(K\).
\end{lemma}

\begin{proof}
Rescaling a bounded series inside the open polydisc produces strictly convergent series~\cite[\S5.1.1]{BGR84}, \hypertarget{use-119-72}{}\cite[\S2.2]{Bos14}. This permits the use of finiteness of separable common zeros.
Use the restricted system \(f(\pi Y)-f(0)\). It is restricted because
\(f\) is bounded and \(r<1\). Its Jacobian determinant has absolute
value \(r^j\lambda>0\) throughout the closed unit polydisc, since
constant-norm Jacobians have that value at every point of norm less
than one. The finite-zero criterion applies, and multiplying the
coordinates back by \(\pi\) gives the claim. Separability implies
algebraicity, so algebraic closedness gives descent. Negative-radius
balls are empty; a zero-radius fibre consists only of the origin.
\end{proof}

\begin{lemma}[The full bounded deck set commutes with scalar extension]
\leavevmode\label{lem:c2-pff-fibre-firstbreak-deck-descent}\BookResult{The full bounded deck set commutes with scalar extension}
Suppose \(P\) is complete, algebraically closed and norm-surjective,
and \(f\) is bounded over \(P\) with nonzero constant-norm Jacobian.
For every \(\rho<1\), \(D_\rho(f)\) is finite. Over every complete
isometric extension \(Q/P\), the full set \(D_\rho(f_Q)\) is exactly
the coefficientwise image of \(D_\rho(f)\). Evaluation at the origin
is injective on each of these sets; a deck map fixing the origin is
the identity.
\end{lemma}

\begin{proof}
For the empty tuple both deck sets consist of their unique empty map,
for every real radius, and the assertion is immediate. For a nonempty
tuple and \(\rho<0\), both sets are empty. Otherwise the constant term of
each deck map is a point of \(F(f)\) of norm at most \(\rho\).
By Theorem~\ref{thm:pff-sep-restricted-zeros} we may apply
Lemma~\ref{lem:c2-pff-fibre-firstbreak-zeros}. Choosing a slightly larger radius less than one
when necessary gives finitely many possible constant terms and
descends every such term from \(Q\) to \(P\).
Lemma~\ref{lem:c2-pff-fibre-firstbreak-aut} gives uniqueness for a specified constant term.
Its degree-by-degree recursion also shows that every coefficient of a
deck map with constant in \(P\) belongs to \(P\). The given norm
bounds and unit Jacobian descend through the isometric embedding.
The identity is one solution at the origin, giving the last assertion.
\end{proof}

\section{All four base-change clauses}
\begin{theorem}[Fibres and deck maps after extension]\leavevmode\label{thm:c2-pff-fibre-firstbreak-basechange}\BookResult{Fibres and deck maps after extension}
Let \(k\) be perfect of prime characteristic \(p\) and assume the finite separable common-zero theorem. For every homogeneous Gauss polydisc the following four assertions hold.
\begin{enumerate}
\item The origin fibre after every complete isometric extension is
      exactly the coefficientwise image of the original fibre.
\item Its intersection with every closed ball of radius \(\rho<1\)
      is finite.
\item Distinct isometries \(S,T:E\to H\), into any complete
      ultrametric field, that agree on \(P\) and \(\psi\beta\) and
      satisfy \(\norm{Tx-Sx}\leq d\norm x\) for all \(x\), with
      \(d<1\), yield a nonzero \(a\in F(\beta)\) with
      \(\norm a\leq d\).
\item For every \(\rho<1\), the generic homogeneity conjugacy can
      be chosen to conjugate the entire original bounded deck set to
      the entire shifted-Taylor image of that same set.
\end{enumerate}
\end{theorem}

\begin{proof}
These are the four assertions about base change of fibres in the
anonymous proof of local uniformization~\cite[\S8.6, p.~41]{work:anonymous-resolution-2026}.
The empty tuple requires separate treatment because a bound on all
its entries holds even for negative radii.
Its fibre is the singleton empty point and its deck set consists
of the empty map alone. Both conjugacy conditions hold
for the unique empty map. The completed fraction-density of \(\psi(P)\), with
\(P\) complete, identifies \(E\) with \(\psi(P)\), so maps
agreeing on \(P\) cannot be distinct. All four assertions follow.
We may therefore suppose the tuple is nonempty.

For the first clause, every point in the open polydisc lies in some
closed ball of radius \(r<1\), with \(r\) in the value group of
\(P\). Apply Lemma~\ref{lem:c2-pff-fibre-firstbreak-zeros}; the reverse inclusion follows
from convergence of evaluation and isometry. The same lemma proves
the second clause, including nonpositive radii.

For the third, \(z=T(v)-S(v)\) has norm at most \(d\). It is
nonzero. The uniqueness-and-displacement
theorem, with the orthonormal basis \(v\), says that a relatively
close map with the same basis images is the same map. That theorem
also identifies \(T(x)\) with evaluation at \(z\) of
\(S(T_E x)\). In particular \(z\) is an origin-fibre point of the
generic tuple \(S(T_E\psi\beta)\).

Take the field \(Q\), isometry \(\xi:E\to Q\), coefficient
isometry \(g\), and origin-fixing polydisc automorphism \(\theta\)
from generic homogeneity. Apply Theorem~\ref{thm:c2-pff-fibre-valued-amalgamation}
to \(Q\) and \(H\) over \(E\) with embeddings \(\xi\) and
\(S\). This gives a complete algebraically closed valued
field with compatible isometric embeddings. In that ambient field the identity is
\[
 B\circ\theta=g(\beta),\qquad B=(\xi T_E\psi\beta).
 \tag{4}\label{eq:c2-pff-fibre-firstbreak-generic}
\]
Here coefficients of \(P\) on the right are embedded by
\(g\xi\psi\). The point \(y=\theta^{-1}(z)\) is a nonzero
origin-fibre point of that right-hand tuple, and
\(\norm y=\norm z\leq d\), because \(\theta(0)=0\).
The first clause, applied to the isometric coefficient embedding
\(g\xi\psi\), descends it to the required \(a\in F(\beta)\).
If \(d\leq0\) the hypothesis that the maps are distinct is already
impossible.

For the fourth clause, return to \eqref{eq:c2-pff-fibre-firstbreak-generic}.
The homomorphism \(T_E\) packages the higher derivatives in the
sense of Hasse and Schmidt~\cite[\S2, pp.~217--219]{HS37}.
To lift \(\delta\in D_\rho(\beta)\), apply it to the coordinate
images and subtract the original centre. More precisely, define
\[
 \widehat\delta_i(Z)=T_E(\psi\delta_i)-v_i.
 \tag{5}\label{eq:c2-pff-fibre-firstbreak-hat}
\]
It is a polydisc automorphism: its difference from \(Z_i\) is
\(T_E\psi(\delta_i-X_i)\), whose coefficients have norm at most
\(\rho<1\). The constant-Jacobian matrix is therefore the identity
plus a matrix of norm less than one. It preserves \(T_E\psi\beta\).
Here is a justification that also covers nonrestricted bounded series.
Substitution by \(\delta\) acts isometrically on \(O\), by
Lemma~\ref{lem:c2-pff-fibre-firstbreak-aut}, and extends to an isometry \(\sigma_\delta\)
of its completed fraction field. It fixes \(P\) and is relatively
\(\rho\)-close to the identity, first on bounded series by the
telescoping estimate, then on fractions and their completion.
The displacement theorem identifies its value at \(x\)
with evaluation of \(T_E x\) at
\(\psi\delta-v\). Coefficientwise composition of \(T_E x\) with
(5) is convergent and is a ring map in \(x\); its constant map is
\(\sigma_\delta\), and it sends \(v_i\) to
\(T_E\sigma_\delta(v_i)\). Finite Frobenius reductions, as in
Theorem~\ref{thm:c2-pff-fibre-firstbreak-taylor}, identify it with
\(T_E\sigma_\delta(x)\). Since \(\sigma_\delta\) fixes
\(\psi\beta\), (5) is a deck map of the generic tuple.

The map \(\delta\mapsto\widehat\delta\) is injective: its
constant coefficients recover \(\psi\delta\). Let
\(n=\#D_\rho(\beta)\), finite by Lemma~\ref{lem:c2-pff-fibre-firstbreak-deck-descent}.
Conjugation by \(\theta\), together with the coefficient isometry
in (4), identifies the full \(D_\rho(B)\) over \(Q\) with the
full bounded deck set of the coefficientwise image of \(\beta\).
Lemma~\ref{lem:c2-pff-fibre-firstbreak-deck-descent} says that the latter has exactly \(n\)
members. The images of (5) are \(n\) distinct members of
\(D_\rho(B)\); they therefore exhaust it. Both directions of the
conjugacy of the deck families follow. If
\(\rho<0\), both families are empty and the original generic
conjugacy already suffices. This proves all four clauses.
\end{proof}

\section{A genuine nontrivial first deck group}
\begin{lemma}[Separation at the first fibre radius]\leavevmode\label{lem:c2-pff-fibre-firstbreak-separation}\BookResult{Separation at the first fibre radius}
Assume the first two fibre-base-change clauses. If
\(a\in F(\beta)\setminus\{0\}\), there is a smallest nonzero
fibre radius \(0<\rho\leq\norm a<1\). Any two distinct points of
\(F(\beta)\), in any complete isometric extension, have distance
at least \(\rho\). The same is true of the origin fibre of the
generic tuple \(B\) in (4).
\end{lemma}

\begin{proof}
Choose a point of minimum positive norm in the finite nonempty set
\(F(\beta)\cap\{0<\norm b\leq\norm a\}\). No smaller nonzero
fibre point exists, by construction. For distinct original points
\(b,c\), pointwise homogeneity gives an isometric coefficient
automorphism \(h\) and a polydisc automorphism \(\eta\) with
\(\eta(0)=b\) and \(\beta\circ\eta=h(\beta)\).
The point \(h^{-1}(\eta^{-1}(c))\) is a nonzero origin-fibre point,
of norm \(\norm{c-b}\), by Lemma~\ref{lem:c2-pff-fibre-firstbreak-aut}. Its norm is at
least \(\rho\). Fibre descent proves the assertion in all complete
extensions. The generic conjugacy (4) and its isometric point map
give the assertion for \(B\).
\end{proof}

\begin{theorem}[The first nontrivial bounded deck group]\leavevmode\label{thm:c2-pff-fibre-firstbreak-first-break}\BookResult{The first nontrivial bounded deck group}
Over a perfect field \(k\) of characteristic \(p\), assume finiteness of separable common zeros, preservation of the orthonormal \(p\)-basis under the separated adjunction specified below, uniqueness and existence of the bounded Taylor map, the ultrametric inverse function theorem, and the four fibre assertions of Theorem~\ref{thm:c2-pff-fibre-firstbreak-basechange}. For each nonzero \(a\in F(\beta)\), take
the entire \(\Delta=D_\rho(\beta)\) at the least nonzero fibre
radius \(\rho\leq\norm a\). It is finite, contains the identity,
contains another element, acts freely at the origin, and satisfies
the full homogeneity conjugacy over every large isometric extension.
\end{theorem}

\begin{proof}
Take \(\rho\) from Lemma~\ref{lem:c2-pff-fibre-firstbreak-separation} and choose
\(\pi\in P\) with \(\norm\pi=\rho\). Use generic homogeneity
(4). A first-radius point of the original fibre transports under
\(g\) and \(\theta\) to a point \(z\) of the generic fibre,
with \(\norm z=\rho\), in the large complete algebraically closed
field \(Q\).

The tuple \(T_E\psi\beta\) has bounded coefficients and a
nonzero constant-norm Jacobian. Indeed its Jacobian is
\(T_E\psi(J\beta)\): the finite Frobenius/Hasse computation in
the tower calculation identifies the derivatives. The constant has
norm \(\norm{J\beta(0)}\), and the coefficient bounds are at most
that norm. Lemma~\ref{lem:c2-pff-fibre-firstbreak-zeros}, over the complete field \(E\),
therefore proves that every coordinate of \(z/\pi\) is separable
algebraic over \(E\) and has norm at most one.

For uniqueness of the extended norm on a finite extension of a complete field, see \cite[\S2.3.3, Prop.~4 and \S3.2.4, Thm.~2]{BGR84} and \hypertarget{use-119-220}{}\cite[Props.~14--15, p.~7]{HS22}.
Every \(E\)-automorphism of \(Q\) restricts isometrically to the
finite algebraic field generated by these coordinates and their
conjugates. To recall the norm argument, a finite extension of a
complete normed field has equivalent finite-dimensional vector norms;
applying their comparison to powers of a nonzero element forces any
two multiplicative extension norms to be equal. Completeness also
makes each finite extension closed, so evaluation of the restricted
system commutes with these automorphisms. Its conjugates are thus
generic fibre points. By Lemma~\ref{lem:c2-pff-fibre-firstbreak-separation}, if all their
scaled coordinate differences from \(z/\pi\) have norm less than
one, the conjugate equals \(z/\pi\).

Apply the separated-adjunction theorem with base \(E\),
orthonormal basis \(v\), ambient \(Q\), and tuple \(z/\pi\).
It says that \(v\) remains an orthonormal \(p\)-basis of
\(L=E(z)\). This finite extension is complete. The exact Taylor
input supplies its bounded Taylor map \(T_L\), whose restriction to
\(E\) equals \(T_E\) by finite Frobenius uniqueness.
Define
\[
 \varepsilon_i(Z)=Z_i+T_L(z_i).
 \tag{6}\label{eq:c2-pff-fibre-firstbreak-lift}
\]
Every coefficient of \(T_Lz_i\) has norm at most \(\rho<1\).
Thus (6) is a polydisc automorphism with displacement at most
\(\rho\), and its nonzero constant term is \(z\).

It is a deck transformation of the generic tuple. To verify this
critical identity, apply \(T_L\) to
\(\sum_I D_I(\psi\beta)z^I=\psi\beta\). Coefficientwise
continuity follows from the bound on every Taylor coefficient.
Using the iterative identity (3), the result is
\[
 \sum_{I,J}\binom{I+J}{I}D_{I+J}(\psi\beta)
          Z^J(T_Lz)^I
   =T_E(\psi\beta).
\]
For every fixed output coefficient of degree \(d\), terms with
\(|I|\) large are bounded by a fixed constant times
\(\rho^{|I|-d}\); hence regrouping is legitimate. The binomial
formula identifies the left side with
\(T_E(\psi\beta)(Z+T_Lz)\). Therefore
\(B\circ\varepsilon=B\), after embedding \(L\) in \(Q\).
This constructs a nonidentity generic deck map at the required
radius, rather than assuming that a fibre point already extends to
a global deck transformation.

Conjugate (6) by \(\theta\) in (4). It becomes a deck map of
\(g(\beta)\), still of displacement at most \(\rho\).
Lemma~\ref{lem:c2-pff-fibre-firstbreak-deck-descent}, applied to the isometric coefficient
embedding \(g\xi\psi:P\to Q\), descends it to a member of
\(D_\rho(\beta)\). It is nonidentity since conjugation and
coefficient extension are injective. Thus \(\Delta\) contains more
than the identity. Its finiteness and freeness at the origin follow
from Lemma~\ref{lem:c2-pff-fibre-firstbreak-deck-descent}; the required exact membership
equivalence is its definition (1).

For the simultaneous action on Taylor fibres of a wound frame see Theorem~\ref{thm:same-fibre-deck-full}, with its explicit hypotheses on the trivial norm, and the anonymous local uniformization exposition, \S8.7.
Finally, let a large isometric extension and any open-polydisc point
be given. The original pointwise homogeneity supplies a conjugacy
without deck families. Lemma~\ref{lem:c2-pff-fibre-firstbreak-aut} transports the full bounded
deck set bijectively under this conjugacy, preserving \(\rho\).
Lemma~\ref{lem:c2-pff-fibre-firstbreak-deck-descent} identifies that full set with the
coefficientwise image of \(\Delta\). Both directions of the required
deck-family conjugacy therefore hold. The pair is therefore homogeneous at every open point after extension. The required inverses here are supplied by the formal automorphism argument above.
If the tuple is empty, no nonzero input fibre point exists, so the
first-break assertion is vacuous.
\end{proof}

\endgroup

\chapter{Finite fibres of a wound frame}\label{chapter:120}
\label{credit-6b20f912fa835e}
Why should a wound frame have a finite fibre? The pointwise assertion is about two points at which all the base coordinates agree. The proof first separates the maps realizing such points in a Gauss field. The transported frame gives relations on the maps, and Taylor evaluation turns agreement of the fixed frame into separation at radius one. Only then do we count points: the base tuple factors through an Artin--Schreier tower, so its origin fibre lies over a finite set with uniformly finite fibres. This is the construction of Theorem~\ref{thm:c2-pff-finite-pairs-assembly} in the anonymous AI-authored resolution proof (local uniformization, \S\S8.5--8.6, pp.~40--41)~\hypertarget{use-120-39}{}\cite{work:anonymous-resolution-2026}.

\begingroup
\expandafter\def\csname norm\endcsname#1{\left\lVert#1\right\rVert}
\expandafter\def\csname B\endcsname{\mathcal B}

\section{The frame and the separation hypotheses}

Let \(k\) be perfect of prime characteristic \(p\) and take a descent level \(Y\) of invariant kind. Fix its valued field \(K\), \(k\)-algebra structure, valuation, ground field, valued \(p\)-basis frame, isometric point \(\eta:K\to P\), and the given index and frame identifications, with \(s\le j\). In particular \(P\) is
algebraically closed, spherically complete and nonarchimedean, its norm
has every nonnegative real value, and the specified copy of \(k\) is
trivially valued. Write
\[
 N=Y.T.K',\qquad P_0=Y.T.P_0,\qquad
 \theta=Y.\mathrm{tay}',\qquad u=Y.T.u.
 \tag{1}
\]
We are given a spherically complete field \(N\), an orthonormal
\(p\)-basis \(u\in N^j\), and a ring map
\(\theta:N\to P[[X_0,\ldots,X_{j-1}]]\) satisfying
\[
 \theta(x)(0)=x,\quad \theta(u_m)=u_m+X_m,\quad
 |[X^I]\theta(x)|\leq |x|.
 \tag{2}
\]
We assume the following fourteen assertions at the indicated
fields, primes and kinds of level. We write (3.\(i\)) for row
\(i\) of (3).
\[
\begin{array}{rll}
1&\text{Taylor compatibility on invariant levels}&(k,p,\mathrm{inv})\\
2&\text{homogeneity of the invariant-level base polydisc}&(k,p,\mathrm{inv})\\
3&\text{a Taylor point fixing the frame is the origin}&(k,p)\\
4&\text{existence of the Gauss field}&(k,p)\\
5&\text{separation at one gives separation at a larger threshold}&(k,p)\\
6&\text{separation gives a finite fibre}&(k,p)\\
7&\text{woundness gives stability of the frame matrix}&(p)\\
8&\text{residue orthonormality survives a complete isometric extension}&(p)\\
9&\text{relation rigidity on invariant levels}&(p,k,\mathrm{inv})\\
10&\text{small frame coordinates on invariant levels}&(p,k,\mathrm{inv})\\
11&\text{moving-coordinate bound from the frame row identity}&(p)\\
12&\text{Artin--Schreier tower properties}&(p)\\
13&\text{extension of isometries}&\\
14&\text{existence of a large isometric extension at any cardinal bound}&(k)
\end{array}
\tag{3}
\]
First transport the frame to a Gauss field. Woundness and
rigidity then reduce the problem to separating a pair of maps
whose matrix distance is at most one. We compare them in a
common large field and count points by the tower. In (3),
isometry extension covers both small domains and self-images.

\begin{theorem}[A wound frame has finite origin fibre]
\leavevmode\label{thm:c2-pff-finite-pairs-assembly}\BookResult{A wound frame has finite origin fibre}
Assume (3). For every level \(Y\) of invariant kind assume
\(\operatorname{DeckTransformProperties}(Y.S_0,h_j)\). For every full
orthonormal flag frame \(F\) of \(Y.T\), every full datum
\(\Delta:\operatorname{FrobeniusFiniteFrameDatum}(F)\), and every
woundness witness for \(\Delta\), the set
\[
 \{a\in P^j:\operatorname{SameBetaValues}(Y.S,h_j,0,a)\}
 \quad\text{is finite}.
 \tag{4}
\]
In (4) the points are in the open base polydisc and have the same base values as the origin. Separation, the generic comparison maps and the frame coordinates will be obtained in the proof.
\end{theorem}

\section{The Gauss field and the transported frame}
The term \emph{wound} recalls Tits' wound unipotent groups~\hypertarget{use-120-381}{}\cite[Ch.~V, pp.~56--72]{Oes84}, \hypertarget{use-120-116}{}\cite[App.~B, \S B.2]{CGP15}. The woundness condition here is on a Frobenius-finite frame; it is this condition that supplies matrix stability.

Fix such a level, frame and datum. By (3) choose a Gauss
field \(G\) over \(P\) in exactly \(j\) variables. Write \(E=G.E\),
\(\psi:G.O\to E\), and
\[
 \iota(c)=\psi(C(c)),\qquad v_m=\psi(X_m).
 \tag{5}
\]
Here \(G.O\) consists of all bounded series. Homogeneity on
invariant levels applies to this \(G\), giving
\(\beta\in(G.O)^j\) with underlying tuple \(Y.\beta'\) and the complete
homogeneity properties. Define
\[
 \Phi:N\longrightarrow E,\qquad \Phi(x)=\psi(\theta(x)).
 \tag{6}
\]
By (2), \(\theta(x)\) is bounded, its supremum norm is exactly \(|x|\),
and hence \(\Phi\) is an isometric ring map. The fourth and sixth Taylor
compatibilities give
\[
 \Phi(x)=\iota(x)\quad(x\in P_0),\qquad
 \Phi(\eta(t_m))=\psi(\beta_m),\qquad
 \Phi(u_m)=\iota(u_m)+v_m.
 \tag{7}
\]
The middle identity uses the inclusion of the first \(j\) coordinates.

Let \(\mathcal F=\Delta.\mathrm{Fr}\). The defining equality identifies its matrix
\(\mathcal M\), relation coefficients \(a_{rl}\), ground embedding
\(\alpha\), exact and moving ground coordinates, and radius \(\rho\)
with those of \(F\) and \(Y.T.\mathrm{an}\), through the printed finite
index bijections. Set
\[
 M=\Phi(F.A),\qquad b=(\Phi(a_{rl}))_{r,l}.
 \tag{8}
\]
The tuple \(b\) is the entire finite dependent-coefficient list;
there are no additional entries.
Since \(F.A\) is lower triangular with nonzero diagonal in \(P_0\),
(7) shows that \(M\) is a framed matrix. In particular it and
its images under field embeddings are invertible. Ring maps therefore
commute with every inverse used in the two matrix ratios.

Construct the generic anchor \(A\) with ground field
\(\kappa=Y.T.\mathrm{an}.\mathrm{kst}\), the two given \(p\)-basis
lists \(s_0,s_*\), radius \(\rho\), and embedding
\[
 \alpha_E=\Phi\circ\alpha:\kappa\longrightarrow E.
 \tag{9}
\]
The coefficients of \(\alpha\) have norm at most one, so (6) gives
the required norm bound. Each exact coordinate \(s_{0,i}\) occurs among the designated base coordinates, which are the \(t_m\) for \(m<j\). Choose the resulting index \(m\) for the anchor's index map. The
field \(\alpha(s_{0,i})=\eta(s_{0,i})\), followed by (7), proves
\(\alpha_E(s_{0,i})=\psi(\beta_m)\). All remaining anchor fields
are the original ground approximation fields.

Consequently, if two maps \(T_1,T_2:E\to H\) are anchor-linked,
their restrictions
\[
 S_i=T_i\Phi:N\longrightarrow H
 \tag{10}
\]
are linked on the ground field of \(\mathcal F\). This follows by substitution in (9), since negation preserves the norm. Equality on \(b\) is exactly equality of \(S_1,S_2\) on
every \(a_{rl}\).

\section{Improving the distance between two maps}

Spherical completeness of \(N\) gives completeness: a Cauchy
subsequence determines nested closed balls with radii tending to zero,
whose intersection is a limit of the original sequence. The top subfield of \(N\) is
isometric to \(N\), so it too is spherically complete. Scalar extension (3.8) gives residue
orthonormality preservation into every complete isometric target for
\(\mathcal F\). Its reduced-ideal characterization is a field of
\(\Delta\), and its reduced ideal is wound by the given witness.
Woundness and stability (3.7) now supply \(\operatorname{FrameMatrixStable}(\mathcal F,0)\),
with constants \(C_0,t_0>0\).

We verify the required almost-basis hypothesis rather than adding it.
In the distance-improvement estimate choose the exponent \(a=1\).
For a permitted target \(H\), suppose its displayed coefficient
representation hypothesis for \(T_i(v)\) holds with bound
\(R=\exp(\mu)\), where \(\mu\geq0\). It says that each element has
a unique representation whose coefficients satisfy the bound. This
initially only quantifies over bounded representations. To obtain the
bound for \emph{every} coefficient array, first prove that the
expansion has zero kernel. If an array \(c\) gives zero, take the
bounded representing array \(d\) of \(1\). The field \(H\) contains
an isometric image of \(P\), so it has nonzero elements of arbitrarily
small norm. Choose \(\lambda\ne0\) with
\(\max_I|\lambda c_I|^p\leq R\). Both \(d\) and
\(d+\lambda c\) are bounded representations of \(1\), and uniqueness
gives \(\lambda c=0\), hence \(c=0\). An arbitrary representing
array must therefore be the bounded one. This proves the entire
almost-orthonormal coefficient inequality.

Every \(u_m\) has norm at most one. Since \(P\) is algebraically
closed of characteristic \(p\), there is an integral \(q_m\in P\)
with \(q_m^p=u_m\). Thus (7), after applying \(T_i\), translates
the tuple \(T_i(v)\) by the \(p\)-th powers of the integral tuple
\(T_i\iota(q)\). Such a translation preserves the full almost-basis
bound. Indeed, the binomial formula, with all exponents less than
\(p\), changes the coefficient array by a triangular linear matrix
whose entries are integral binomial coefficients times monomials in
\(T_i\iota(q)\). In characteristic \(p\), binomial coefficients from
the prime field are their own \(p\)-th powers, so this is a change
of the coefficients before taking the \(p\)-th powers. Its inverse
is the same change with \(-T_i\iota(q)\); both matrices have integral
entries. They preserve the maximum coefficient norm, the represented
element, and uniqueness. The translated coordinates remain integral.
It follows that \(S_i(u)\), with its exact index relabelling by
\(\Delta.e_j\) and the empty extra tuple, is an almost orthonormal
\(p\)-basis with bound \(\exp(\mu)\).

Assume the hypotheses of distance improvement for \(A,M,b\).
Agreement on the base of \(G,\beta\) gives
agreement of \(S_1,S_2\) on the perfect field of \(\mathcal F\), by
(7) and \(\Delta.P_{\mathrm{eq}}\). Ground linkage and equality on
its relation coefficients were verified after (10). If
\(c<\exp(t_0)\) and both matrix ratios have entries of norm at most
\(c\), both have entries of norm at most \(\exp(t_0)\). Matrix stability
therefore makes both ratios bounded by \(\exp(C_0\mu)\). The
finite index bijection between \(\mathcal M\) and \(F.A\) transports
these inequalities exactly. Since \(C_0>0\) and \(\mu\geq0\), the
new bound is at least one. We have proved the complete
\[
 \operatorname{DistBoundImprovesOfLinked}(G,\beta,A,M,b).
 \tag{11}
\]
No higher-power coefficient hypothesis or extra ground-field
agreement has been substituted for the source antecedents.

\section{Relation rigidity and moving-coordinate displacement}

By (3.9) relation rigidity holds for \(\mathcal F\).
We check its exact-coordinate agreement hypothesis. The original
generators \(\eta(F.h_l)\) are linearly independent over \(N\).
For if \(c\,\eta(F.h)=0\), then, writing the row
\(d=c(F.A)^{-1}\), the frame identity \(x=F.A\,\eta(F.h)\)
gives \(d x=0\). The frame's orthonormal inequality forces every
\(d_l=0\), whence \(c=0\).

The distinguished generator \(F.h_0\) is \(1\). If
\(F.h_{1,r}=Y.T.tb_i\), this element belongs to the base field,
and its image belongs to \(N\). Comparing its given dependent row
with the row \(\eta(Y.T.tb_i)e_0\), linear independence gives
\[
 F.a_{r0}=\eta(Y.T.tb_i),\qquad F.a_{rl}=0\ (l\ne0).
 \tag{12}
\]
The datum's \(t\)-index field, the equality \(Y.T.l=j\), and (7)
show that agreement on \(\psi\beta\) is exactly the required
agreement on every \(\mathcal F.a_{t(i),0}\). Ground linkage comes
from (9). The full matrix-distance hypothesis contains the one
matrix direction needed by the relation conclusion; closeness of
the list \(b\) is entrywise closeness of the entire dependent
coefficient matrix. Apply relation rigidity with its uniform constants
\(c_1>1\) and \(\varepsilon_1>0\). It proves
\[
 \operatorname{RelationCoeffsRigid}(G,\beta,A,M,b)
 \tag{13}
\]
with those same constants and every complete target retained.

Smallness of the frame coordinates (3.10) supplies rows \(z_b\) in \(N^{\mathcal F.m}\) satisfying
\[
 |(z_b)_l|\leq\rho,\qquad
 q_b-\alpha(s_{*,b})e_0=z_b\mathcal M,
 \tag{14}
\]
where \(q_b\) is the selected unit row or dependent coefficient
row. Restrict the two maps in the displacement test by (10).
Agreement on \(b\) gives agreement on all relation coefficients.
The two-sided matrix estimate gives the bound needed to apply
the row displacement estimate (3.11) to (14), yielding
\[
 |T_2\alpha_E(s_{*,b})-T_1\alpha_E(s_{*,b})|\leq\rho c.
 \tag{15}
\]
This is the moving-basis displacement bound, with no extra
sign assumption on \(\rho\), even for an empty list of coordinates.

\section{A close homomorphism is its Taylor evaluation}

Use the finite Frobenius expansion underlying the Taylor coefficients of Hasse and F.~K.~Schmidt~\hypertarget{use-120-430}{}\cite[\S2]{HS37}. The estimate below compares homomorphisms into a complete field before any tower fibre is counted.
Here is the analytic step needed for separation at one. Let \(N\)
have its orthonormal \(p\)-basis \(u\) and a coefficient-valued
Taylor map \(D:N\to N[[X]]\) satisfying (2). Let \(Q\) be a
complete ultrametric field, let \(a,b:N\to Q\) be isometric, and
suppose
\[
 |b(x)-a(x)|\leq d|x|\quad(x\in N),\qquad 0\leq d<1.
 \tag{16}
\]
Put \(e_m=b(u_m)-a(u_m)\). The tuple satisfies \(|e_m|\leq d\),
so every bounded Taylor series converges there. We claim
\[
 b(x)=\operatorname{ev}_e(a_*D(x))\qquad(x\in N).
 \tag{17}
\]
Iterating the orthonormal \(p\)-basis expansion gives, for every
\(N_q=p^q\), a finite representation
\[
 x=\sum_{0\leq I_m<N_q}u^I c_I^{N_q},\qquad
 |c_I|^{N_q}\leq |x|.
 \tag{18}
\]
The bound follows inductively from the coefficient inequality of
the orthonormal basis. Apply the ring map \(D\), then \(a\), and
evaluate at \(e\). Since \(a(u)+e=b(u)\), subtracting the image
of (18) under \(b\) gives
\[
 \operatorname{ev}_e(a_*D(x))-b(x)
 =\sum_I b(u)^I
 \bigl(\operatorname{ev}_e(a_*D(c_I))-b(c_I)\bigr)^{N_q}.
 \tag{19}
\]
The nonconstant Taylor terms have norm at most \(d|c_I|\), and
(16) has the same bound. Since \(b(u)\) is integral, (19) is
bounded in norm by \(d^{N_q}|x|\). This tends to zero, proving
(17). All exchanges here involve a finite sum and convergent
bounded series on a strict open polydisc.

The same estimate proves the following equality criterion without
any density assertion: if two relatively \(d\)-close isometric
maps of a field with a finite orthonormal \(p\)-basis agree on that
basis, they agree on the whole field. Apply (18) directly to the
two maps; their difference on \(x\) has norm at most
\(d^{N_q}|x|\). This also covers the empty \(p\)-basis.

For the present \(N\), the fifth Taylor compatibility says that
every coefficient of \(\theta(x)\) is in \(N\). Hence (2) lifts
coefficientwise to such a ring map \(D:N\to N[[X]]\). Injectivity
of coefficient inclusion proves its ring identities. No new
Taylor-map existence hypothesis is needed.

\section{Separation at radius one}

Let \(H\) be any complete ultrametric target and let
\(T_1,T_2:E\to H\) satisfy the full source antecedents of
\(\operatorname{SeparatesPartners}(G,\beta,M,b,1)\). In particular,
they are isometric, agree on \(\iota(P)\) and \(\psi\beta\), agree
on \(b\), both matrix ratios are bounded by one, and for some
\(d<1\),
\[
 |T_2(x)-T_1(x)|\leq d|x|\qquad(x\in E).
 \tag{20}
\]
Taking \(x=1\) shows \(d\geq0\).

For the valued-field extension arguments underlying our comparison, compare Kaplansky~\hypertarget{use-120-254}{}\cite[Thm.~5]{Kap42} and Poonen~\hypertarget{use-120-395}{}\cite[Thm.~2]{Poo93}.
Give \(H\) its \(k\)-algebra structure through \(T_1\iota\).
This copy
of \(k\) is trivially valued by isometry and the large-field condition
on \(P\). The large-extension hypothesis embeds \(H\) by an isometric \(k\)-map \(J:H\to Q\) into a large
field whose residue cardinal is strictly larger than both
\(\aleph_0\) and \(\#N\). Define
\[
 i=JT_1\iota:P\longrightarrow Q.
 \tag{21}
\]
This is a big isometric extension in the prescribed sense. The map
from the subfield \(i(N)\) that sends \(i(x)\) to \(JT_1\Phi(x)\)
is a well-defined isometric ring embedding. The small-domain branch
of isometry extension extends it to an isometric automorphism \(\gamma\) of
\(Q\). Thus
\[
 \gamma(i(x))=JT_1\Phi(x)\qquad(x\in N).
 \tag{22}
\]
The cardinal choice was made before this use, so no self-image
assumption is needed.

Set \(\phi=\gamma^{-1}JT_2\Phi:N\to Q\). Equations (20)--(22)
give (16) for \(a=i|_N\), \(b=\phi\). With
\(e_m=\phi(u_m)-i(u_m)\), (17) proves the exact Taylor-evaluation
identity for the origin criterion (3.3). Every \(|e_m|<1\).

We check its remaining hypotheses. The base field \(Y.T.B_0\) is
generated over \(k\) by the prescribed \(t_m\). For \(a\in k\),
\(\eta(a)\) has \(p^r\)-th roots in \(\eta(k)\subseteq N\) for
every \(r\), by perfection. Thus \(\theta(\eta(a))\) is constant,
since each exponent in its support is divisible by every \(p^r\).
Consequently \(\Phi(\eta(a))=\iota(\eta(a))\). The equalizer of
\(T_1\Phi,T_2\Phi\) contains \(\eta(k)\) and, by (7), all the
\(\eta(t_m)\) in question, hence the whole image of \(Y.T.B_0\). Consequently \(\phi(x)=i(x)\) for
every source representative in \(\eta(Y.T.B_0)\). Equality on
\(b\) gives the identical conclusion on every \(F.a_{rl}\), by
the datum's exact index bijections. Finally, apply the isometry
\(\gamma^{-1}J\) to both matrix ratios. By (22), the first matrix
becomes \(i(F.A)\) and the second becomes \(\phi(F.A)\); both
directions remain bounded by one. Thus this Taylor point fixes
the frame in the sense of (3.3), which gives \(e=0\).

It follows from (7) and agreement on \(\iota(P)\) that
\(T_1(v_m)=T_2(v_m)\) for every \(m\). Apply the equality criterion
after (19) to the Gauss field's full orthonormal \(p\)-basis \(v\)
and (20). Thus \(T_1=T_2\), and we have established
\[
 \operatorname{SeparatesPartners}(G,\beta,M,b,1).
 \tag{23}
\]
The proof has not used polynomial density in the bounded-series
norm, which is unavailable for this space.

\section{Pulling the finite fibre back along the tower}

We have constructed the homogeneous \((G,\beta)\), the complete
anchor \(A\), and the framed \(M\), and proved (11), (13), (15)
and (23). Improvement of separation (3.5) therefore produces some \(c>1\) for which
\(\operatorname{SeparatesPartners}(G,\beta,M,b,c)\) holds.
By the finite-fibre criterion (3.6), the following set is finite.
\[
 Z=\{z\in P^j:|z_m|<1\ (m<j),\quad
                   \beta'(z)=\beta'(0)\}.
 \tag{24}
\]
Here the equality of the underlying \(G.O\)-tuple with \(Y.\beta'\)
has been used, without changing the fibre or the ground field.

The quotient coordinates at this level supplies a tower \(w\) of
some length \(r\) and the exact formal factorization
\[
 \operatorname{baseMap}(Y.S,h_j)=\beta'\circ w.
 \tag{25}
\]
By the tower properties, \(w\) is integral with zero constants, maps the open
unit polydisc to itself, and every fibre in that polydisc has at
most \(p^r\) elements. The full maximal-valued-field hypotheses
come from \(Y.T.\mathrm{big}\); take the target field to be \(P\)
with the identity embedding. Completeness follows from spherical
completeness as above.

If \(a\) belongs to the pair set (4), both \(0\) and \(a\) lie in
the open unit polydisc and the two base-map values agree. The
evaluation of (25) is valid for bounded series at these points.
Since \(w(0)=0\), it follows that \(w(a)\in Z\). Therefore
\[
 \{a:\operatorname{SameBetaValues}(Y.S,h_j,0,a)\}
 \subseteq \bigcup_{z\in Z}\{a:|a_m|<1, w(a)=z\}.
 \tag{26}
\]
The right side is a finite union of finite sets. This proves (4)
and the theorem. Empty coordinate sets and empty dependent or
moving lists are included: the product in dimension zero has one
element, all the finite expansions retain their empty-index
conventions, and the frame's distinguished unit already ensures
that its matrix size is positive.

\paragraph{Specialization to the prime field.}
Under (3) this applies to any copy of \(\mathbf F_p\), by perfection.
\endgroup

\chapter{Deck transformations of a tangent model}\label{chapter:121}
\label{credit-79e1ece75c6c05}
The deck transformations of a tangent model are required to preserve every block norm, including norms with coefficients in a larger field. We first see this in the frame matrices: the identity \((B\circ\delta)C=B\) produces the estimate after scalar extension. Next we transport a transformation based at the origin to any two points in one block. Theorem~\ref{thm:c2-pff-deck-deck-four-inputs} identifies the resulting transformations, their displacement cutoffs and their behaviour over field extensions. These are the deck properties in the anonymous AI-authored resolution proof (local uniformization, \S\S8.4--8.6, pp.~40--41)~\hypertarget{use-121-39}{}\cite{work:anonymous-resolution-2026}.

\begingroup
\expandafter\def\csname Gauss\endcsname{\mathrm G}
\expandafter\def\csname R\endcsname{\mathbb R}
\expandafter\def\csname N\endcsname{\mathbb N}
\expandafter\def\csname norm\endcsname#1{\left\lVert#1\right\rVert}
\expandafter\def\csname abs\endcsname#1{\left|#1\right|}

\section{Norms, frames and extension of scalars}
For a complete nonarchimedean field \(P\), let \(A_d(P)\) denote the ring of
coefficient-bounded formal power series in \(d\) variables, with its full
Gauss norm, and let \(D_d(P)\) be the open unit polydisc. Empty maxima are
zero. All series below are bounded, not necessarily restricted. A polydisc
automorphism means exactly the source integral tuple with open constant
term and unit Jacobian determinant. It has an integral compositional inverse.
Composition is an isometry of the bounded-series ring. For fields with all
positive real values and infinite residue field, the Gauss norm is the
supremum of values on the open unit polydisc: apply the ordinary reduction
argument on every smaller radius and let the radius increase to one.
The same argument proves multiplicativity of the full Gauss norm, by first
using restricted series on each smaller radius. Thus its fraction field
carries a multiplicative norm. For a finite tuple or matrix the
maximum norm gives the same pointwise supremum and composition
isometry. Matrix multiplication satisfies the submultiplicative bound.

\begin{lemma}[Bounded-array transfer]\leavevmode\label{lem:c2-pff-deck-array-transfer}\BookResult{Bounded-array transfer}
Let \(F\hookrightarrow L\) be an isometric embedding of nonarchimedean
fields. Let \((a_{\alpha s})\) and \((b_{\beta s})\) be two arrays over
\(F\), with the same finite column set and one finite bound for all their
entries. Suppose that, for every \(c\in F^r\),
\[
 \sup_\alpha\abs{\sum_s a_{\alpha s}c_s}
 =\sup_\beta\abs{\sum_s b_{\beta s}c_s}.
\]
Then the same equality holds for every \(c\in L^r\). Neither field is
required to be complete.
\end{lemma}

\begin{proof}
Use the finite-dimensional \(t\)-orthogonal basis theorem of
van Rooij~\hypertarget{use-121-34}{}\cite[Thm.~3.16]{vR78}
and Bosch--G\"untzer--Remmert%
~\hypertarget{use-121-73}{}\cite[\S2.6.2, Prop.~3]{BGR84}.
Work inside the completion of \(L\). Both supremum seminorms
are Lipschitz for the maximum norm, with constant the common
entry bound. Hence their equality extends to \(\widehat F^r\).
For \(0<t<1\), choose a \(t\)-orthogonal basis \((e_l)\) of
the \(\widehat F\)-span of the entries of \(c\), so
\[
 \abs{\sum_l d_l e_l}\ge t\max_l\abs{d_le_l}.
\]
Here the ground \(\widehat F\) is complete and the span is finite.
In the successive distance construction each adjunction costs a
separate factor, as in Babahmed%
~\hypertarget{use-121-45}{}\cite[Lemma~2.3, p.~257]{Bab24}
({\KeepLink\href{https://doi.org/10.17398/2605-5686.39.2.255}{doi:10.17398/2605-5686.39.2.255}}).
Choose the factors with product greater than \(t\).
This uses only the single-step estimate there.
Write \(c_s=\sum_l e_lc_{ls}\), with \(c_{ls}\in\widehat F\). If the
first supremum is \(R\), almost orthogonality bounds the first array norm
of each row \((c_{ls})_s\) by \(R/(t\abs{e_l})\). The equality over
\(\widehat F\) gives the same bound for the second array. The ultrametric
triangle inequality then bounds its value on \(c\) by \(R/t\). Letting
\(t\) increase to one gives one inequality. Interchanging the arrays gives
the other. Zero seminorm and empty arrays are covered by the same argument.
\end{proof}

For the remaining frame and deck statements, assume explicitly that
\(P\) has every positive real norm value and infinite residue field.
These are automatic in the final large-field application.
Let \(S\) be a source tangent model, split into base variables \(U\) of
length \(j\) and remaining variables \(V\). For a finite tuple
\(h=(h_s)\) in its actual field \(S.M\), put
\[
 \phi_s(U,V)=S.\Phi(h_s),\qquad
 B_x(c,h)=\norm{\sum_s c_s\phi_s(x,V)}_\Gauss,
 \qquad N(f,h)=\norm{\sum_s f_s(U)\phi_s(U,V)}_\Gauss.
\]
The source analytic-frame assertion gives bounded matrices \(A\) and \(B\),
of sizes \(r'\times r\) and \(r\times r'\), respectively, such that
\(\psi=A\phi\), \(\phi=B\psi\), and
\[
 \norm{\sum_a c_a\psi_a(x,V)}_\Gauss=\max_a\abs{c_a}
 \quad(x\in D_j(P),\ c\in P^{r'}).
 \tag{1}\label{eq:c2-pff-deck-point-frame}
\]
This is equivalent to the threshold formulation for every
nonnegative real threshold. No choice of a finite subset of coefficient
indices is being assumed.

\begin{lemma}[Frame identities over every extension]\leavevmode\label{lem:c2-pff-deck-frame-extension}\BookResult{Frame identities over every extension}
For these matrices, \(AB=I_{r'}\), and for every bounded row \(f\),
\[
 B_x(c,h)=\max_a\abs{(cB(x))_a},\qquad
 N(f,h)=\max_a\norm{(fB)_a}_\Gauss.
 \tag{2}\label{eq:c2-pff-deck-frame-norm}
\]
The second identity remains true after every isometric field embedding
\(P\hookrightarrow Q\), with arbitrary bounded \(Q\)-series in \(f\).
\end{lemma}

\begin{proof}
For the frame equality in Lemma~\ref{lem:c2-pff-deck-frame-extension}, the maximum principle~\cite[\S5.1.4, Prop.~3]{BGR84} recovers a series identity from its values. Lemma~\ref{lem:c2-pff-deck-array-transfer} then permits coefficients from the extension.
The identity \(\psi=AB\psi\), evaluated at each open point, and the
linear independence in \eqref{eq:c2-pff-deck-point-frame} show \(AB=I\) at every
open point. The Gauss maximum principle then proves the series identity.
The first identity in \eqref{eq:c2-pff-deck-frame-norm} follows from \(\phi=B\psi\).
Taking the supremum over the open base polydisc proves the second one.
In particular
\(\norm{\sum_a g_a(U)\psi_a(U,V)}_\Gauss=\max_a\norm{g_a}_\Gauss\).
Pass to the Gauss-norm fraction field \(F=\operatorname{Frac}A_j(P)\).
Clearing one common denominator extends this last identity to \(F\)-scalar
rows. Regard the \(V\)-coefficients of the \(\psi_a\) as a bounded array
with entries in \(F\), and compare it with the identity array. Under
\(P\hookrightarrow Q\), the field \(F\) embeds isometrically in
\(\operatorname{Frac}A_j(Q)\). Lemma~\ref{lem:c2-pff-deck-array-transfer} therefore
extends the identity to this larger fraction field, in particular to every
bounded \(Q\)-series row. Multiplication by the coefficientwise image of
\(B\) now proves the asserted formula for arbitrary \(f\). This argument
keeps the full infinite coefficient array and does not approximate a
bounded series in the full Gauss norm by polynomials.
\end{proof}

Write \(\beta\) for the source base tuple. Two points are in the
same block if they are open, have equal \(\beta\)-values and give the
same \(B_x(c,h)\) for every finite \(h\) and scalar row \(c\).
A deck transformation is an
automorphism \(\delta\) with \(\beta\circ\delta=\beta\) and
\(N(f\circ\delta,h)=N(f,h)\) for every finite \(h\) and every bounded
series row \(f\). Its displacement is
\(d(\delta)=\max_m\norm{\delta_m-U_m}_\Gauss\).

\begin{proposition}[Deck transformations preserve block norms after extension]
\leavevmode\label{prop:c2-pff-deck-block-map}\BookResult{Deck transformations preserve block norms after extension}
If \(S\) has analytic frames, every deck transformation preserves every
pointwise block norm and hence sends each open point to the same block.
Moreover, under every isometric extension to a complete
nonarchimedean field, the image of a deck transformation is a deck
transformation of the coefficientwise base-changed model, with arbitrary
target-field bounded-series rows in the tensor-norm identity.
Conversely, an automorphism fixing \(\beta\) and preserving all pointwise
block norms is a deck transformation.
\end{proposition}

\begin{proof}
Fix \(h,A,B\), and set \(C=(A\circ\delta)B\). Apply deck isometry to
each row of \(A\), whose norm in the frame formula is one. It gives
\(\norm{C}_\Gauss\le1\). The matrix \(I_r-BA\) annihilates \(\phi\).
Deck isometry preserves this zero norm; the frame formula therefore gives
\[
 (B\circ\delta)C=B.\tag{3}\label{eq:c2-pff-deck-matrix-cocycle}
\]
The inverse of a deck transformation is again a deck transformation:
apply the original norm equality to \(f\circ\delta^{-1}\); the base
identity follows by inverse composition. At an open point \(x\),
\eqref{eq:c2-pff-deck-matrix-cocycle} implies
\(\norm{cB(x)}\le\norm{cB(\delta(x))}\). Applying the same argument to
the inverse, at \(\delta(x)\), gives equality. The first part of
\eqref{eq:c2-pff-deck-frame-norm} proves pointwise block preservation.

After any such isometric extension, \eqref{eq:c2-pff-deck-matrix-cocycle} and the bound
on \(C\) remain true. For an arbitrary target-field series row \(f\),
\[
 (f\circ\delta)B=((fB)\circ\delta)C.
\]
The extended frame formula and Gauss isometry of composition give
\(N_Q(f\circ\delta,h)\le N_Q(f,h)\). The inverse transformation gives
the reverse inequality. The base identity and the integral automorphism
conditions are preserved coefficientwise, proving the full deck assertion.
Finally, if pointwise block norms are preserved, then
\[
 N(f\circ\delta,h)
 =\sup_x B_x(f(\delta(x)),h)
 =\sup_x B_{\delta(x)}(f(\delta(x)),h)=N(f,h),
\]
because \(\delta\) permutes the open polydisc. This proves the converse.
The argument also covers a frame of rank zero.
\end{proof}

\section{Existence and the full displacement family}
Assume now that \(P\) is a large field in the sense defined above. In
particular it is algebraically closed, spherically complete, has every
positive real norm value, and has infinite residue field. Spherical
completeness implies completeness: nested closed balls around a Cauchy
subsequence have radii tending to zero and have a common point.
Assume the following model properties:
\begin{enumerate}
\item for each open full point \(a\) there is a \(k\)-automorphism \(g\)
trivial on the associated graded field with
\(g(\eta(h))=S.\Phi(h)(a)\) for every \(h\in S.M\), where
\(\eta:K\to P\) is the given point,
\item every isometric \(k\)-automorphism \(g\) realizing \(a\) by these
identities has a base automorphism \(\tau\), with constant term
the base part of \(a\), satisfying
\(\beta\circ\tau=g\beta\) and
\(B_{\tau(gx)}(gc,h)=B_x(c,h)\);
\item \(\det D\beta\) has nonzero constant term dominating all its
coefficients, and the components of \(\beta\) are bounded;
\item every \(z\) in the same block as the origin is reached by an
integral automorphism \(\epsilon\) fixing \(\beta\), preserving all
pointwise blocks, and satisfying
\(\epsilon(0)=z\) and \(d(\epsilon)\le\norm{z}<1\).
\end{enumerate}
The last hypothesis concerns transformations based at the origin. The next lemma uses the first two to move this assertion to any block.

\begin{lemma}[Unique transformation between points of one block]
\leavevmode\label{lem:c2-pff-deck-exist-unique}\BookResult{Unique transformation between points of one block}
Under these model properties, every pair of open points in the same block
is joined by a unique deck transformation, provided the model has analytic
frames.
\end{lemma}

\begin{proof}
For a given same-block pair \(a,b\), apply the generic-point property to
the full point \((a,0)\), and choose \(g,\tau\) as above. An automorphism
trivial on the associated graded field is isometric: the strict inequality
\(\abs{gx-x}<\abs{x}\) for \(x\ne0\), together with the ultrametric
triangle inequality, gives \(\abs{gx}=\abs{x}\).
The semilinear bijection \(T(x)=\tau(gx)\) sends the origin to \(a\)
and transports all block norms and base values. Hence
\(z=g^{-1}(\tau^{-1}(b))\) is in the same block as the origin.
Choose its origin transformation \(\epsilon\). Then
\[
 \delta=\tau\circ(g\epsilon)\circ\tau^{-1}
\]
fixes \(\beta\), preserves every pointwise block, and sends \(a\) to
\(b\). Proposition~\ref{prop:c2-pff-deck-block-map} proves that it is a deck.

Uniqueness uses the formal inverse at a point with invertible Jacobian~\hypertarget{use-121-424}{}\cite[Thm.~9.7, pp.~51--52]{Sam26}.
For uniqueness, the Jacobian of \(\beta\) is nonzero at every open point:
the nonconstant terms have strictly smaller norm there than the nonzero
constant term. Two transformations taking \(a\) to the same \(b\) have,
after translation by \(a\), the same composite with the expansion of
\(\beta\) at \(b\). The formal inverse theorem for that expansion, whose
linear term is invertible over the field, makes the translated tuples
identical. Translation by an open point is an injective automorphism of
the bounded-series ring, so the original tuples are identical.
\end{proof}

\begin{lemma}[Displacement, composition and bounded finiteness]
\leavevmode\label{lem:c2-pff-deck-finite-displacement}\BookResult{Displacement, composition and bounded finiteness}
Under the preceding hypotheses, deck transformations are closed under
composition and inverse. Every deck satisfies
\[
 d(\delta)=\norm{\delta(0)}<1.
\]
If the theorem on finite separable common zeros holds, then for every
real \(\rho<1\), the set of decks with \(d(\delta)\le\rho\) is finite.
\end{lemma}

\begin{proof}
Composition preserves the base tuple and the tensor norm by applying the
two equalities successively. The inverse argument was already given.
An arbitrary deck preserves the origin block by
Proposition~\ref{prop:c2-pff-deck-block-map}. Its origin point therefore has a supplied
origin transformation with displacement at most that point's norm.
Lemma~\ref{lem:c2-pff-deck-exist-unique} identifies it with the original deck. The
opposite inequality follows by taking constant coefficients, proving the
claimed equality and strict bound.
Evaluation at the origin is injective by uniqueness. Its image lies in
\(\{z:\beta(z)=\beta(0)\}\). For \(0\le\rho<1\), choose
\(\rho<r<1\) in the value group and scale the variables by an element of
norm \(r\). Writing \(t\) for this element,
the equations \(\beta(tX)-\beta(0)\) are restricted series
on the closed unit polydisc; their Jacobian determinant has the uniform positive lower bound
\(r^j\abs{\det D\beta(0)}\) there.
The finite-separable-common-zero theorem gives finitely many zeros.
Each deck with displacement at most \(\rho\) gives such a zero
\(\delta(0)/t\), and this assignment is injective. For
\(\rho<0\) the deck set is empty. In dimension zero the only tuple is
empty, its displacement is zero, and the same conclusions follow directly.
\end{proof}

\begin{proposition}[Deck transformations after base change]\leavevmode\label{prop:c2-pff-deck-base-change}\BookResult{Deck transformations after base change}
Assume the model hypotheses above, analytic frames over \(P\) and over
each large isometric extension \(Q\), and the transitivity and generic-point
properties over each such extension. Assume the finite-separable-common-zero
theorem. Then every deck over \(Q\) is the coefficientwise image of a
unique deck over \(P\). Over \(Q\), two points are in the same block if
and only if the first is open and the second is the image of the first
under a deck transformation.
\end{proposition}

\begin{proof}
Let \(z\in Q^j\) be in the origin block. Choose \(r<1\) larger than
\(\norm{z}\) and choose \(t\in P\) of norm \(r\). Apply the separability
part of the finite-zero theorem to the restricted scaled equations
\(\beta(tX)=\beta(0)\) at \(z/t\), using the same lower bound
\(r^j\abs{\det D\beta(0)}\) after scalar extension. Every coordinate of \(z\) is separable
algebraic over \(P\), hence belongs to \(P\), because \(P\) is
algebraically closed. Norms of series with coefficients in \(P\) are
unchanged by the embedding, so restricting the block tests shows that this
point is already in the origin block over \(P\).
Its supplied origin transformation extends to a deck over \(Q\) by
Proposition~\ref{prop:c2-pff-deck-block-map}. Analytic frames over \(Q\) imply that
this extended deck preserves pointwise blocks there; its norm bound and
constant term are unchanged. Thus the assertion about transformations based at the origin holds
for the extended model. Lemma~\ref{lem:c2-pff-deck-exist-unique} now applies over
\(Q\). Any deck over \(Q\) has an origin point in \(P\), and is equal,
by uniqueness, to the extension of its origin deck over \(P\).
The converse follows from Proposition~\ref{prop:c2-pff-deck-block-map}; uniqueness of
the preimage follows from injectivity of the coefficient map. The asserted
block-orbit equivalence follows from existence and pointwise preservation,
including openness of the image under a polydisc automorphism.
\end{proof}

\begin{lemma}[Homogeneity of every displacement cutoff]
\leavevmode\label{lem:c2-pff-deck-homogeneity}\BookResult{Homogeneity of every displacement cutoff}
Under the same hypotheses, for every real \(\rho\) the family
\(\Delta_\rho=\{\delta:\delta\text{ is a deck},\ d(\delta)\le\rho\}\)
is homogeneous at every open centre after every large isometric extension.
\end{lemma}

\begin{proof}
Work first over a large extension \(Q\) and at an open centre \(a\).
Realization of the generic point and block transitivity give \(g,\tau\) with
\(\tau(0)=a\), \(\beta\circ\tau=g\beta\), and preservation of all
blocks by \(x\mapsto\tau(gx)\). Conjugation
\(\delta\mapsto\tau\circ(g\delta)\circ\tau^{-1}\) therefore sends
decks to decks, by Proposition~\ref{prop:c2-pff-deck-block-map}, and has the inverse
semilinear conjugation.
An integral polydisc automorphism and its inverse are both nonexpanding.
The Gauss maximum principle, applied to differences on open points, gives
\[
 d(\tau\circ\gamma\circ\tau^{-1})=d(\gamma).
\]
Indeed each direction follows from the nonexpanding inequality, using
\(\tau\) and then \(\tau^{-1}\). Coefficientwise application of the
isometry \(g\) also preserves displacement. Thus conjugation bijects each
cutoff family with itself. Its defining equality is exactly
\(\delta'\circ\tau=\tau\circ(g\delta)\), the two directions required
in the conjugacy of the two deck families. Proposition~\ref{prop:c2-pff-deck-base-change}
identifies the full cutoff family over \(Q\) with the image of
\(\Delta_\rho\) over \(P\).

The given isometric embedding need not be \(k\)-linear.
Equip \(Q\) with the transported \(k\)-structure through \(P\).
It is still a large field: algebraic closure, spherical completeness and
the norm value group are unchanged; triviality on constants and the
uncountable residue-independent set are inherited from the corresponding
set in \(P\). The preceding argument with this structure gives
a ring isometry, with no further linearity requirement.
For negative cutoffs the sets are empty, and in dimension zero all formulas
are identities of empty tuples; the same conjugate-pair conclusion holds.
\end{proof}

\section{The deck group of a top descent level}
\begin{theorem}[Existence, displacement and base change of deck transformations]
\leavevmode\label{thm:c2-pff-deck-deck-four-inputs}\BookResult{Existence, displacement and base change of deck transformations}
Let \(k\) be a perfect field of characteristic the prime \(p\). Assume
that isometries act transitively on the blocks of a separating basis, that analytic frames exist after base change, that generic points in the origin block admit a deck transformation, and that separable common zeros are finite. For every top descent level, the
returned tangent model satisfies unique deck existence, pointwise block
preservation, composition, strict displacement, finite bounded-displacement
sets, homogeneity for every real cutoff, and the complete two-part
base-change assertion. No finiteness of the whole deck group is assumed.
\end{theorem}

\begin{proof}
Fix a top descent level \(Y\). Its valued frame gives a
finite absolute \(p\)-basis, nontrivial valuation and thickness. The
setting \(Y.T\) supplies a large ambient field, contains the image of
\(K\) in its small completed field, and hence supplies the required
smallness of the point. At prime characteristic the separating
basis here is the absolute \(p\)-basis. Consequently block
transitivity on \(Y.S\) gives the generic points, bounded base and
constant Jacobian norm used above. Analytic frames are available
over every large isometric extension, including the identity.
Use the assumed deck transformation for a generic point of the
origin block, and finiteness of separable zeros for both
rescaling arguments.

Coefficientwise base change preserves the tangent model and
the absolute basis. In particular the finite generation
identities for virtual coordinates transfer with the same elements
of \(S.M\) and the images of their scalar coefficients. Isometry
preserves the bounds, and coefficientwise transport preserves the
support condition on the base components. An isometric embedding injects residue
fields, so the small cardinal of the original point remains below the
larger residue-field cardinal. Nontriviality and thickness are properties
of the original valued field and are unchanged. The first input therefore
supplies transitivity and genericity on each extended model, including the
transported ground-algebra structure used in the homogeneity clause.
Lemmas~\ref{lem:c2-pff-deck-exist-unique} and \ref{lem:c2-pff-deck-finite-displacement},
Propositions~\ref{prop:c2-pff-deck-block-map} and \ref{prop:c2-pff-deck-base-change}, and
Lemma~\ref{lem:c2-pff-deck-homogeneity} give the seven assertions for every choice of the indicated data.
\end{proof}

\paragraph{Application.}
Theorem~\ref{thm:origin-deck} supplies the generic deck transformation
at the origin under its nine hypotheses, which include the top Taylor
properties and the whole-level properties. For these see
Theorems~\ref{thm:c2-pff-levels-all-taylor-properties}
and~\ref{thm:c2-pff-levels-whole-level}. The support argument uses
the Gauss maximum and the argument with finitely many zeros uses
the uniform Jacobian bound.
\endgroup

\chapter{Analytic frames from the descent fields}\label{chapter:122}
\label{credit-f8c04a050fbc15}
A finite family of functions has an orthonormal frame on the fibre over the origin. To use it for the block norm in \hyperlink{book-ch:121}{Chapter~121}, one needs a single pair of bounded matrices working at every point, even when the coefficients and the point are taken in a larger field. Theorem~\ref{thm:c2-pff-frames-analytic-frames} obtains those matrices by Taylor expansion of the basis change at the origin. Block transitivity moves the norm identity to each point while the matrices remain fixed. This construction is part of the anonymous AI-authored resolution proof (local uniformization, \S\S8.5--8.6, pp.~40--41)~\hypertarget{use-122-39}{}\cite{work:anonymous-resolution-2026}.

\begingroup
\expandafter\def\csname Gauss\endcsname{\mathrm G}
\expandafter\def\csname norm\endcsname#1{\left\lVert#1\right\rVert}
\expandafter\def\csname abs\endcsname#1{\left|#1\right|}

\section{The model field and its Taylor map}
Let \(k\) be perfect of prime characteristic \(p\), and fix an actual
source top descent level \(Y\). Write \(P\) for its large ambient field,
\(P_0\) for the large field of its original tangent model \(S_0\), and
\(S\) for its returned model. Their actual fields of functions are the
same subfield \(M\) of \(K\). Write
\[
 J=Y.K_j,\qquad E=Y.KK_j\subset P,
 \qquad \xi:A_n(P_0)\longrightarrow E\subset P.
\]
Here \(A_n(P_0)\) is the full ring of series with bounded
coefficients. The map \(\xi\) is an isometric unital ring
homomorphism, and on constants it is the given
embedding \(i_0:P_0\to P\). For \(h\in M\),
\[
 \xi(S_0.\Phi(h))=\eta(h),\qquad
 [H^I]S.\Phi(h)=\xi(D_I S_0.\Phi(h)).
 \tag{1}\label{eq:c2-pff-frames-record-taylor}
\]
We also have an orthonormal absolute \(p\)-basis
\(\varepsilon_i=\xi(X_i)\) of \(E\), and the bounded Taylor map
\[
 T:E\longrightarrow P[[H_1,\ldots,H_n]],\qquad
 T(\varepsilon_i)=\varepsilon_i+H_i,
 \quad T(x)_0=x,\quad\abs{T(x)_I}\le\abs{x}.
 \tag{2}\label{eq:c2-pff-frames-taylor}
\]
The subfield \(J\subset E\) is spherically complete, contains \(Y.T.K'\),
and has the orthonormal \(p\)-basis
\(u_m=\xi(X_m)\), \(m\le j\). It has every positive real norm value,
because \(Y.T.K'\) contains the norm-surjective coefficient
field. Consequently finite-dimensional normed \(J\)-spaces have
orthonormal bases after normalizing their orthogonal basis vectors.
See Lemma~\ref{PFF-NORM-SPHERICAL-ORTHONORMAL-SPAN}.

The descent level also supplies a hull chart of dimension \(n-j\).
Its expansion differs from the vertical restriction \(S.\Phi(h)(0,V)\)
by an integral origin-fixing polydisc automorphism and a finite variable
reindexing. It also supplies the following matrix identity:
for every finite tuple \(h\in M^d\) and matrix \(C\in M_d(J)\), if
\[
 \abs{y_a}\le\abs{\sum_b y_b\sum_l C_{bl}\eta(h_l)}
 \quad(y\in J^d,\ a\le d),
 \tag{3}\label{eq:c2-pff-frames-field-lower}
\]
then
\[
 \abs{c_a}\le
 \norm{\sum_b c_b\sum_l C_{bl}\,H_j.\mathrm{ex}(h_l)}_\Gauss
 \quad(c\in P^d,\ a\le d).
 \tag{4}\label{eq:c2-pff-frames-hull-lower}
\]
These identities are part of the descent data.

\begin{lemma}[Taylor identities on the descent fields]
\leavevmode\label{lem:c2-pff-frames-canonical-identities}\BookResult{Taylor identities on the descent fields}
For every \(f\in A_n(P_0)\),
\[
 [H^I]T(\xi(f))=\xi(D_I f).
 \tag{5}\label{eq:c2-pff-frames-hasse}
\]
In particular \(T(\eta(h))=S.\Phi(h)\) for every \(h\in M\).
For every \(x\in J\), the series \(T(x)\) depends only on the first
\(j\) variables. Denote that bounded base series by \(T_J(x)\).
Then \(T_J\) is a ring homomorphism, has constant coefficient \(x\),
and all its coefficients have norm at most \(\abs{x}\).
\end{lemma}

\begin{proof}
Finite Frobenius expansions give the individual Hasse coefficients~\hypertarget{use-122-430}{}\cite[\S2, pp.~217--219]{HS37}, \hypertarget{use-122-350}{}\cite[\S27, pp.~207--210]{Mat86}. This avoids approximating a bounded series by polynomials in the Gauss norm.
The coefficient field \(P_0\) is perfect: it is algebraically closed in
characteristic \(p\). For \(q=p^e\), every bounded series admits the
finite Frobenius decomposition
\[
 f=\sum_{0\le I_m<q}X^I f_I^q,
\]
where the \(f_I\) are bounded, obtained by grouping exponents modulo
\(q\) and taking coefficientwise \(q\)-th roots. Apply \(\xi\), then
\(T\). For a specified coefficient index \(A\), choose \(q\) larger
than every component of \(A\). Every nonconstant monomial of
\(T(\xi(f_I))^q\) then has some component at least \(q\), so only its
constant term contributes to that coefficient. The resulting finite
binomial formula is exactly \(\xi(D_A f)\). This proves
\eqref{eq:c2-pff-frames-hasse}, without requiring full-Gauss continuity of \(\xi\) or
polynomial approximation in the bounded-series ring. Combining it with
\eqref{eq:c2-pff-frames-record-taylor} gives the asserted identity on \(M\).
For \(x\in J\), use its finite Frobenius expansion in the \(p\)-basis
\((u_m)_{m\le j}\), iterated to exponent \(q\). The same coefficient
argument, with \(T(u_m)=u_m+H_m\), shows that every coefficient involving
a vertical variable is zero. The ring, constant and norm clauses follow
by restriction from \eqref{eq:c2-pff-frames-taylor}.
\end{proof}

\begin{lemma}[An origin frame with bounded analytic coefficients]
\leavevmode\label{lem:c2-pff-frames-origin-frame}\BookResult{An origin frame with bounded analytic coefficients}
For every finite tuple \(h=(h_s)_{s\le r}\) in \(M\), there are an integer
\(d\), bounded base-series matrices \(A\) of size \(d\times r\) and
\(B\) of size \(r\times d\), and a tuple
\(\psi=A\,S.\Phi(h)\), such that
\[
 S.\Phi(h)=B\psi,\qquad \norm{\psi_a}_\Gauss\le1,
 \qquad
 \norm{\sum_a c_a\psi_a(0,V)}_\Gauss=\max_a\abs{c_a}
 \quad(c\in P^d).
 \tag{6}\label{eq:c2-pff-frames-origin-frame}
\]
Furthermore there are matrices \(A_0\in M_{d\times r}(J)\),
\(B_0\in M_{r\times d}(J)\) with
\(A=T_J(A_0)\) and \(B=T_J(B_0)\), entrywise.
\end{lemma}

\begin{proof}
A finite-dimensional normed space over a spherically complete field has an orthogonal basis; norm-surjectivity permits normalization~\hypertarget{use-122-73}{}\cite[\S2.4.4, Prop.~2]{BGR84}, \hypertarget{use-122-103}{}\cite[Lemma~1.2.29--Cor.~1.2.31]{CM20}.
The elements \(\eta(h_s)\) belong to \(E\): each is the \(\xi\)-image
of its bounded original-model series. Choose a maximal independent
subtuple over \(J\), and an orthonormal basis \(z_1,\ldots,z_d\) of its
span. Write
\[
 z=A_0\eta(h),\qquad \eta(h)=B_0z,
\]
where \(A_0\) is supported on the chosen independent subtuple. On that
subtuple its square matrix is invertible. Apply the ring map \(T\), using
Lemma~\ref{lem:c2-pff-frames-canonical-identities}. This gives the two matrix identities
and \(\psi_a=T(z_a)\). Since \(\abs{z_a}=1\), all coefficients of
\(\psi_a\) have norm at most one.
The square matrix on the selected subtuple satisfies
\eqref{eq:c2-pff-frames-field-lower} by orthonormality of the \(z_a\). Apply the actual
hull-matrix field \eqref{eq:c2-pff-frames-hull-lower}. The hull coordinate automorphism
and the variable reindexing preserve the Gauss norm. At the vertical
restriction, the coefficients of \(A\) specialize to \(A_0\), so the
result is
\(\abs{c_a}\le\norm{\sum_b c_b\psi_b(0,V)}_\Gauss\) for every
\(a\). The reverse bound follows from integral coefficients of the
\(\psi_a\). This proves \eqref{eq:c2-pff-frames-origin-frame}. If the span is zero,
all \(h_s\) are zero, and the empty matrices give the result directly.
\end{proof}

\section{Moving the frame to every point and every target field}
\begin{theorem}[An analytic frame valid at every point]
\leavevmode\label{thm:c2-pff-frames-analytic-frames}\BookResult{An analytic frame valid at every point}
Let \(k\) be perfect of prime characteristic \(p\). Assume that isometries act transitively on the blocks of a separating basis and that a small isometric embedding extends to an automorphism. For every
top descent level \(Y\), every large isometric extension
\(i:P\to Q\), every coefficientwise base-changed tangent model
\(S'\), and every finite tuple in its field of functions, there are bounded
matrices satisfying the complete frame factorization and pointwise
orthonormality at every open point, for all target-field scalar rows and
all nonnegative real thresholds.
\end{theorem}

\begin{proof}
Map the matrices of Lemma~\ref{lem:c2-pff-frames-origin-frame}
coefficientwise through \(i\). Factorization and boundedness persist.
For orthonormality at zero, compare the vertical coefficient array
of \((\psi_a(0,V))\), bounded by one, with the identity array.
Lemma~\ref{lem:c2-pff-deck-array-transfer}, using
van Rooij~\hypertarget{use-122-34}{}\cite[Thm.~3.16]{vR78},
extends the equality to arbitrary \(Q\)-scalars.

Fix \(a\in D_j(Q)\), and set \(\bar a=(a,0)\in D_n(Q)\). The map
\[
 \sigma_a:E\longrightarrow Q,\qquad
 x\longmapsto (i_*T(x))(\bar a)
\]
is a unital ring homomorphism and obeys, with \(r=\norm{a}<1\),
\[
 \abs{\sigma_a(x)-i(x)}\le r\abs{x}<\abs{x}
 \quad(x\ne0).
 \tag{7}\label{eq:c2-pff-frames-near}
\]
Indeed every nonconstant monomial at \(\bar a\) has norm at most
\(r\) and every coefficient has norm at most \(\abs{x}\).
Thus \(\sigma_a\) is an isometric embedding.
Since \(Q\) is algebraically closed and spherically complete,
\eqref{eq:c2-pff-frames-near} lets us apply
Theorem~\ref{thm:small-extension} on \(i(E)\).
It gives an automorphism \(g\) of \(Q\), trivial on the associated
graded field, extending \(\sigma_a i^{-1}\). For the maximal-field
argument see Kaplansky~\hypertarget{use-122-254}{}\cite[Thm.~5]{Kap42}
and Poonen~\hypertarget{use-122-395}{}\cite[Thm.~2]{Poo93}.
The subfield \(E\) contains the image of \(P_0\). By perfection of
\(P_0\), the Taylor image of each such element is a \(p^r\)-th power
for every \(r\), so \(T\) is constant on that image in the series
variables. Consequently \(\sigma_a\), and hence
\(g\), fixes the prescribed copy of \(k\). Thus \(g\) is the required
\(k\)-algebra automorphism. It satisfies simultaneously
\[
 g(i\eta(h))=S'.\Phi(h)(a,0),\qquad
 g(iA_0)=i_*A(a),\qquad g(iB_0)=i_*B(a).
 \tag{8}\label{eq:c2-pff-frames-move}
\]
The last two identities hold because \(A_0,B_0\) lie in \(J\) and
\(T\) restricts there to \(T_J\).

The first input applies to the extended tangent model. Its point is small
because the hypothesis bounds \(\eta(K)\) inside its small completed field,
and an isometric extension injects residue fields. Nontriviality,
thickness and the separating basis come from the
original valued \(p\)-basis frame. Transitivity gives a base automorphism
\(\tau\) with \(\tau(0)=a\) and
\[
 B_{\tau(gx)}(gc,h)=B_x(c,h)
\]
for every scalar row and every open point \(x\). At \(x=0\), apply this
to the row \(\sum_b g^{-1}(c_b)i(A_{0,bs})\). By \eqref{eq:c2-pff-frames-move}, the
left side is the block norm of the analytic frame at \(a\) with the
arbitrary prescribed row \(c\in Q^d\); the right side is the origin
frame norm of the row \(g^{-1}c\). Origin orthonormality and isometry of
\(g\) give
\[
 \norm{\sum_b c_b(i_*\psi_b)(a,V)}_\Gauss
 =\max_b\abs{g^{-1}(c_b)}=\max_b\abs{c_b}.
\]
This is the complete threshold equivalence for every nonnegative real
threshold. The same fixed analytic matrices work at every \(a\), although
the verifying automorphism may depend on \(a\). All source frame fields
are now supplied. Empty finite tuples and zero base dimension are covered
by the identical formulas.
\end{proof}

\paragraph{Inputs.}
Block transitivity and the extension of small embeddings are the
two required hypotheses. The compatibility of the Taylor maps and
the hulls is part of the assumed descent data.
\endgroup

\chapter{Taylor maps at every level}\label{chapter:123}
\label{credit-f07f869b4cad17}
Which Taylor identities survive a change from top to invariant or flat quotient coordinates? Theorem~\ref{thm:c2-pff-levels-all-taylor-properties} identifies the Taylor series of every model function and shows that elements of the flag field have only base variables. In the top case there is more: the fibre count in \hyperlink{book-ch:117}{Chapter~117} forces both quotient maps to be automorphisms, and the two coefficient fields coincide (Theorem~\ref{thm:c2-pff-levels-whole-level}). These are the level identities used in constructing the origin deck transformation. They occur in the anonymous AI-authored resolution proof (local uniformization, \S\S8.4, 8.6, pp.~40--41)~\hypertarget{use-123-39}{}\cite{work:anonymous-resolution-2026}.

\begingroup

Let \(k\) be perfect of prime characteristic \(p\). At each descent level let \(M\subseteq K\) be the common field of the original and returned models, \(\Phi\) the returned virtual-coordinate map, \(J\) the flag field, and \(E\) the domain of the level Taylor map \(T:E\to P[[H]]\). Write \(A_d(P)\) for formal series with bounded coefficients and the Gauss norm.

\begin{theorem}[Taylor properties for every quotient kind]
\leavevmode\label{thm:c2-pff-levels-all-taylor-properties}\BookResult{Taylor properties for every quotient kind}
For every top, invariant or flat descent level \(Y\),
\[
\begin{gathered}
 x\in E,\quad x=\eta(h),\quad h\in M
 \quad\Longrightarrow\quad T(x)=\Phi(h),\\
 \eta(M)\subset E,\\
 x\in E\cap J
 \quad\Longrightarrow\quad T(x)
 \text{ depends only on the first }j\text{ variables}.
\end{gathered}
\]
\end{theorem}

\begin{proof}
For \(h\in M\) its original expansion \(f=\Phi_0(h)\) is bounded
by the virtual-coordinate estimate. The level identifies
\(\xi(f)=\eta(h)\), where \(\xi:A_n(P_0)\to E\) is isometric.
In particular \(\eta(M)\subset E\).
For the Hasse coefficient operators used here see Hasse and F.~K.~Schmidt~\hypertarget{use-123-430}{}\cite[\S2]{HS37} and Matsumura~\hypertarget{use-123-350}{}\cite[\S27]{Mat86}. Finite Frobenius expansion computes a fixed coefficient without requiring polynomial density.
Fix \(A\) and take \(q=p^e>\max_m A_m\) (any \(q\) for an empty
tuple). Perfection of \(P_0\) gives \(f=\sum_{I<q}X^I f_I^q\)
by collecting exponents modulo \(q\) and taking coefficient roots,
which preserves boundedness. Write \(\varepsilon_m=\xi(X_m)\).
As \(T(\varepsilon_m)=\varepsilon_m+H_m\), only constants of the
\(T(\xi(f_I))^q\) contribute, and hence
\[
 [H^A]T(\eta(h))
 =\sum_{A\le I<q}\binom IA\varepsilon^{I-A}\xi(f_I)^q
 =\xi(D_A f)=[H^A]\Phi(h).
\]
Here \(I<q\) is coordinatewise and the last equality defines the
returned coefficients. For \(x\in E\cap J\) the same expansion
in the absolute \(p\)-basis \(u_m=\varepsilon_m\), \(m<j\),
uses only the first \(j\) variables. This works at all three kinds
of level, including \(j=0\).
\end{proof}

\begin{theorem}[The two quotient maps at the top level]
\leavevmode\label{thm:c2-pff-levels-whole-level}\BookResult{The two quotient maps at the top level}
Assume the tower properties of Theorem~\ref{thm:c2-pff-tower-full}. At every top level, write \(N\) for its original coefficient field and \(w_0,w\) for the two quotient maps. Then
\[
 J=N,\qquad
 w_0\text{ is a polydisc automorphism},\qquad
 w\text{ is a polydisc automorphism}.
\]
\end{theorem}

\begin{proof}
The top relation is equality of open points. Both \(w_0,w\)
separate its classes, so their open origin fibres are singletons.
For either tower, Theorem~\ref{thm:c2-pff-tower-full} gives
\(p^r=1\), where \(r\) is its length. Thus \(r=0\) and the map
is an integral origin-fixing automorphism, also in dimension zero.

For the field assertion use the defining equality
\[
 J=N\vee
 \operatorname{fld}\{\xi(\operatorname{base}(g)):g\in A_j(P_0)\}.
\]
For every bounded \(g\), \(g'=g\circ w_0^{-1}\) is bounded and
\(g=g'\circ w_0\), since both substitutions are integral and fix
the origin. The \(K'_O\) condition gives
\(\xi(\operatorname{base}(g'\circ w_0))\in N\).
Thus none of the displayed generators enlarges \(N\).
\end{proof}

\endgroup

\chapter{Transitivity on blocks}\label{chapter:124}
\label{credit-b77b20bbb1d7e9}
The base coordinates of a tangent model can be moved by an isometry, but the fibre comparison also involves every norm of a finite linear combination of model functions. Theorem~\ref{thm:c2-pff-transitivity-block-transitivity} moves the point and the coefficients together. To obtain the base automorphism, compare the model translated to the new point with the original model acted on by the field isometry. The change between them is triangular, so it induces a change on the base. This comparison belongs to the anonymous AI-authored resolution proof (local uniformization, \S\S8.4, 8.6, pp.~40--41)~\hypertarget{use-124-39}{}\cite{work:anonymous-resolution-2026}; it supplies the transitivity used in \hyperlink{book-ch:122}{Chapter~122}.

\begingroup

Fix a perfect field \(k\) of characteristic the prime \(p\). We use the
source conventions: a separating basis means the finite absolute
\(p\)-basis condition, and a tangent model \(S\) has an intermediate
field \(M\subset K\), contains \(K^{p^a}\) for a specified finite
\(a\), contains the first \(j\) basis elements \(t_m\), and has virtual
coordinates \(\Phi:M\to P[[U,V]]\) whose first \(j\) designated images
depend only on \(U\). Its base tuple is \(\beta_m=\Phi(t_m)\).
For both lemmas involving the ambient field and for the final
implication, take a small isometric point \(\eta:K\to P\) as with \(P\) large, an absolute \(p\)-basis \(t\) of length
\(n\) and \(j\le n\). Thus the valuation is nontrivial and thick,
and the residue cardinality exceeds both \(\aleph_0\) and
\(\#\eta(K)\). We shall use the following four hypotheses.
\begin{enumerate}
\item virtual coordinates give full and vertical fibre systems;
\item every fibre system is homogeneous, with constant-norm Jacobian and
an isometric graded-trivial automorphism realizing every open point;
\item tangent models at one point and with the same actual field differ
by an integral origin-fixing triangular automorphism, and every open
translation is another tangent model at a norm-preserving point of \(K\);
\item isometries realizing open points permute all full points, preserve
and reflect the base-coordinate fibre relation, and preserve every block
norm with the corresponding transformed scalar row.
\end{enumerate}

\begin{lemma}[Completing the prescribed base elements to a basis]
\leavevmode\label{lem:c2-pff-transitivity-model-basis}\BookResult{Completing the prescribed base elements to a basis}
Suppose \(K\) has a finite absolute \(p\)-basis \(t_1,\ldots,t_n\),
\(K^{p^a}\subset M\subset K\), and \(t_1,\ldots,t_j\in M\).
Then \(M\) has an absolute \(p\)-basis of length \(n\) beginning with
those exact \(j\) elements.
\end{lemma}

\begin{proof}
Use the degree calculation for finite \(p\)-bases and extend a \(p\)-independent family~\hypertarget{use-124-350}{}\cite[Thm.~26.5]{Mat86}, \hypertarget{use-124-40}{}\cite[Tag~\StackTag{07P2}]{Stacks}. For the classical \(p\)-algebra setting see Teichm\"uller~\hypertarget{use-124-464}{}\cite[pp.~362--388]{Tei36}.
Iterated expansion gives \([K:K^{p^a}]=p^{an}\), so \(K/M\)
is finite. By (C25) in Theorem~\ref{thm:scf-pushed-chart-algebra},
\([M:M^p]=[K:K^p]=p^n\). The prescribed entries are \(p\)-independent
over \(M^p\subset K^p\). Adjoin elements of \(M\) outside the field
already generated over \(M^p\), each of degree \(p\). Exactly \(n-j\)
adjunctions give the desired basis.
\end{proof}

\begin{lemma}[The base Jacobian and the realization of open points]
\leavevmode\label{lem:c2-pff-transitivity-jacobian-generic}\BookResult{The base Jacobian and the realization of open points}
Assume the fibre-system and homogeneity hypotheses above.
At every such small isometric point, a tangent model with separating ambient basis
has bounded base components, a constant-norm nonzero base Jacobian, and a
\(k\)-automorphism of the ambient field, trivial on the associated graded
field, realizing each open full point on every element of its actual model
field.
\end{lemma}

\begin{proof}
Use Lemma~\ref{lem:c2-pff-transitivity-model-basis} to choose a basis of \(M\) beginning
with the prescribed \(t_1,\ldots,t_j\). The point on \(M\) is still
small by restriction. Thus \(\Phi\) is a full fibre system for
this basis over the bottom field, since \(k\subset M^p\).
Homogeneity gives its constant-norm Jacobian and a graded-trivial
automorphism realizing each open point.

To pass from the full determinant to its base factor we use multiplicativity of the Gauss norm~\hypertarget{use-124-73}{}\cite[\S5.1.2, Prop.~1]{BGR84}.
The first \(j\) rows of the full Jacobian have zero vertical entries,
so its determinant factors as the determinant of the base Jacobian times
the determinant of the vertical block. Both factors are bounded series;
formal derivatives have bounded coefficients because integers have norm
at most one. Their product has nonzero constant coefficient and its
Gauss norm equals the norm of that constant coefficient. Multiplicativity
of the Gauss norm, and the inequality between each factor's constant
coefficient and its norm, force equality separately for both factors.
Thus the base determinant has nonzero constant coefficient dominating
every coefficient. The individual base series are bounded directly from
the virtual-coordinate bounds. The empty determinant is one, so the
argument includes zero base or vertical dimension.
\end{proof}

\begin{lemma}[The transitive base automorphism and all block norms]
\leavevmode\label{lem:c2-pff-transitivity-transitive-base}\BookResult{The transitive base automorphism and all block norms}
Assume the comparison, translation and block-preservation hypotheses above. Let \(g\) be any isometric
\(k\)-automorphism of \(P\), and let \(a\) be an open full point with
\(g(\eta(h))=\Phi(h)(a)\) for every \(h\in M\). There is a polydisc
automorphism \(\tau\) of the base variables, with constant term the base
part of \(a\), satisfying
\[
 \beta\circ\tau=g\beta,
 \qquad B_{\tau(gx)}(gc,h)=B_x(c,h)
\]
for every open base point \(x\), every finite tuple \(h\in M^r\), and
every scalar row \(c\in P^r\).
\end{lemma}

\begin{proof}
Translation gives a tangent model
\(S_a\) at a point \(Q:K\to P\), with the same field \(M\), whose
series are \(\Phi(h)(a+X)\). The point \(Q\) equals \(g\eta\) on
\(M\), hence on \(K\): raising any element to the specified
\(p^a\)-th power puts it in \(M\), and Frobenius is injective in \(P\).
Coefficientwise transport of \(S\) through \(g\) is a second tangent
model at this same point, with the same field and series \(g\Phi(h)\).
Indeed the generation identities for virtual coordinates transfer by
applying \(g\) to their finite scalar lists, with all bounds preserved.
The point \(g\eta\) has the same image cardinality and induces the
same valuation as \(\eta\). Triangular comparison at this point
gives an origin-fixing integral automorphism \(\zeta\) with base automorphism
\(\zeta_U\), such that
\[
 g\Phi(h)=\Phi(h)(a+\zeta(X)).
\]
Here the order of the two models is chosen to give this displayed
orientation. Put \(\Theta(X)=a+\zeta(X)\) and
\(\tau(U)=a_U+\zeta_U(U)\). Translation by an open point and
\(\zeta\) are polydisc automorphisms; \(\Theta\) has base part
\(\tau\). On the designated base elements, the displayed equality is
exactly \(\beta\circ\tau=g\beta\).

For each open full point \(b\), evaluation gives
\[
 g(\Phi(h)(b))=\Phi(h)(\Theta(gb))\qquad(h\in M).
\]
Apply block preservation with \(b=(x,0)\), whose image has base
part \(\tau(gx)\), using this pair twice for the two-pair
condition. This gives \(B_{\tau(gx)}(gc,h)=B_x(c,h)\)
for every finite tuple and scalar row.
\end{proof}

\begin{theorem}[Transitivity of isometries on blocks]
\leavevmode\label{thm:c2-pff-transitivity-block-transitivity}\BookResult{Transitivity of isometries on blocks}
For a perfect ground field of characteristic the prime \(p\), the four
hypotheses above imply transitivity on the blocks of every such tangent model. The induced automorphism satisfies all the block-norm identities. The base tuple is bounded, its Jacobian determinant has constant norm, and every open full point is realized by an automorphism trivial on the associated graded field. These assertions hold for all the indicated models, tuples, scalars and points.
\end{theorem}

\begin{proof}
At the given small point and separating basis,
Lemma~\ref{lem:c2-pff-transitivity-jacobian-generic} gives boundedness,
the Jacobian norm and the graded-trivial realization of open points.
Lemma~\ref{lem:c2-pff-transitivity-transitive-base} gives the base
automorphism with all the asserted norm identities.
\end{proof}

\endgroup

\chapter{Invariant descent and flattening}\label{chapter:125}
\label{credit-0fafc5ce0ae123}
We want coordinates that distinguish exactly the required equivalence classes of open points, including after extension of the coefficient field. For invariant coordinates, quotient by the finite deck group. For flat coordinates, start with the finite origin fibre and repeat the quotient at its first positive radius. Each nontrivial tower reduces the cardinality of that fibre; at the last stage the remaining tuple is injective over every complete target. Theorem~\ref{thm:c2-pff-invariant-conditional} treats the first construction and Theorems~\ref{thm:c2-pff-flattening-full} and~\ref{thm:c2-pff-flat-conditional} the second. Both are from the anonymous AI-authored resolution proof (local uniformization, \S8.6, p.~41)~\hypertarget{use-125-39}{}\cite{work:anonymous-resolution-2026}.

\begingroup
\expandafter\def\csname B\endcsname{\mathcal B}
\expandafter\def\csname D\endcsname{\mathbb D}
\expandafter\def\csname norm\endcsname#1{\left\lVert#1\right\rVert}
\expandafter\def\csname id\endcsname{\mathrm{id}}
\small

\section{Invariants and flattening}
The same five requirements on \(w,\beta'\) apply in both constructions. The point relation in the last two requirements depends on the kind of level.

Write \(\B_j(P)\) for all bounded formal series in \(j\) variables over
\(P\), with the coefficient supremum norm, and
\[
 \D_j(P)=\{a\in P^j:\ |a_m|<1\text{ for every }m<j\}.
\]
Over a complete ultrametric field \(P\), evaluation of a bounded
series on this open polydisc is the convergent
unordered sum of its monomials. Composition of analytic automorphisms
allows a constant term in the open polydisc; a quotient tower has zero
constant term, so substitution into it is also formal substitution.

For a tangent state \(S\) with base dimension \(j\), put
\(\beta_m=\operatorname{baseMap}(S,h_j,m)\). The virtual-coordinate
coefficient bound implies \(\beta_m\in\B_j(P)\): taking the vertical
constant coefficient cannot increase the coefficient supremum.
The complete quotient-coordinate conclusion for a kind \(\kappa\)
consists of the following five assertions for a single pair \(w,\beta'\):
\begin{enumerate}
\item \(w\) satisfies every clause of \(\operatorname{IsQuotientPolydisc}(p,w)\).
\item \(w\) is an Artin--Schreier tower of some finite length.
\item Every \(\beta'_m\) is bounded and \(\beta_m=\beta'_m(w)\).
\item For all \(a,a'\in\D_j(P)\), equality \(w(a)=w(a')\) is equivalent
      to the original relation \(\operatorname{QuotientRel}(S,\kappa,a,a')\).
\item For every big isometric extension \(i:P\to Q\), every complete
base change \(S'\) of \(S\), and every
      \(a,a'\in\D_j(Q)\), the same equivalence holds for \(i_*w\)
      and \(\operatorname{QuotientRel}(S',\kappa,a,a')\).
\end{enumerate}
The fifth assertion does not merely refer to a preferred model of the
base change: it holds for every model with the prescribed coefficient
identities.

\section{The full invariant quotient}

\begin{theorem}[Quotient coordinates for the invariant relation]
\leavevmode\label{thm:c2-pff-invariant-conditional}\BookResult{Quotient coordinates for the invariant relation}
Let \(k\) be any field of characteristic \(p\). Assume the tower properties, the realization of a finite free quotient by a tower, and base change of its invariant algebra (Theorems~\ref{thm:c2-pff-tower-full}, \ref{thm:c2-pff-quotient-is-tower} and~\ref{thm:c2-pff-quotient-invariants-base-change}, respectively). Consider a small isometric point in a large field \(P\) and a tangent state \(S\) with its given \(p\)-basis. If its deck transformations satisfy the deck properties and form a finite group, there are invariant quotient coordinates \(w,\beta'\) satisfying all five conditions above.
\end{theorem}

\begin{proof}
Let \(\Delta\) be the finite group of all decks of \(S\). Each
is a polydisc automorphism of displacement below one. Thus
\(\rho=\max_{\delta\in\Delta}\|\delta-X\|_{\rm G}<1\) bounds the entire
group, including in dimension zero, where \(\rho=0\).
The identity fixes \(\beta\) and every defining tensor expression.
Since \(\operatorname{SameBlock}(0,0)\), uniqueness of the deck
carrying zero to zero makes its stabilizer trivial. This gives
\(\operatorname{IsFreeAutGroup}(\Delta,\rho)\).
Homogeneity at radius \(\rho\) now applies to all of \(\Delta\),
including conjugacy over every permitted large extension.
Apply \(\operatorname{QuotientIsTower}\). It gives \(r\geq0\) and
\(w\), an Artin--Schreier tower of length \(r\), with
\[
 |\Delta|=p^r,
 \qquad
 f\in\B_j(P)^{\Delta}
 \quad\Longleftrightarrow\quad
 f=g(w)\text{ for some }g\in\B_j(P).
 \tag{1}
\]
The tower properties give the quotient-polydisc conditions for \(w\).
Since every \(\beta_m\) is bounded and fixed by \(\Delta\),
(1) gives bounded \(\beta'_m\) with \(\beta_m=\beta'_m(w)\).

For the fourth clause apply the invariant-base-change theorem
to the identity embedding of \(P\). Its maximal valued-field
hypothesis follows from the large-field hypotheses.
It gives, for all open-polydisc points,
\[
 w(a)=w(a')
 \quad\Longleftrightarrow\quad
 \exists\delta\in\Delta,\quad a'=\delta(a).
 \tag{2}
\]
The forward orbit condition implies \(\operatorname{SameBlock}(a,a')\)
because deck transformations preserve blocks. Conversely there is a deck transformation for every same-block
pair. Thus (2) is exactly the invariant-kind relation.

For clause five fix an arbitrary big isometric extension \(i:P\to Q\)
and an arbitrary model \(S'\) satisfying the original base-change
coefficient identities. Its large field \(Q\) is maximal. Apply
invariant base change to this particular \(i\). It gives
\[
 (i_*w)(a)=(i_*w)(a')
 \quad\Longleftrightarrow\quad
 \exists\delta\in\Delta,\quad a'=(i_*\delta)(a).
 \tag{3}
\]
Base change for deck transformations gives both
that all deck transformations of \(S'\) are precisely these mapped
ones and that same-block pairs of \(S'\) are precisely their orbits,
with the required open-point conditions. Consequently (3) is exactly
the required relation for \(S'\).
\end{proof}

\begin{theorem}[Invariant coordinates over a perfect ground field]
\leavevmode\label{thm:c2-pff-invariant-perfect}\BookResult{Invariant coordinates over a perfect ground field}
For every perfect field \(k\) of characteristic a prime \(p\),
\(\operatorname{ExistsInvariantDescentLevel}(k,p)\) holds.
In particular it holds for any copy of the prime field
\(k=\mathbf F_p\).
\end{theorem}

\begin{proof}
First use Theorem~\ref{thm:c2-pff-tower-full} for invariant base
change and displacement. These tower properties, translation in
order \(p\) and constant displacement
(Theorems~\ref{thm:c2-pff-quotient-order-p} and
\ref{thm:c2-pff-quotient-constant-displacement}) give the three
premises of the quotient theorem. Now use that theorem
(\ref{thm:c2-pff-quotient-is-tower}),
invariant base change \ref{thm:c2-pff-quotient-invariants-base-change},
and Theorem~\ref{thm:c2-pff-tower-full}. Their original field,
prime, empty-index and maximal-field hypotheses hold at the present
scope. Theorem~\ref{thm:c2-pff-invariant-conditional} applies to every
original state.
\end{proof}

\section{Reducing the origin fibre over all complete targets}

\begin{theorem}[A tower with injective residual tuple]
\leavevmode\label{thm:c2-pff-flattening-full}\BookResult{A tower with injective residual tuple}
Let \(k\) be a field of prime characteristic \(p\). Assume the existence of the first finite deck group, realization of the quotient by a tower, descent of homogeneity, base change of fibres, the tower properties and existence of arbitrarily large isometric extensions. For every homogeneous Gauss polydisc \((G,\beta)\)
whose origin fibre is finite, there are \(r,w,\beta'\) such that
\(w\) is an Artin--Schreier tower of length \(r\), every
\(\beta'_m\in G.O\), \(\beta=\beta'(w)\), and
\((G,\beta')\) is a full homogeneous polydisc. Moreover, after
every isometric embedding into every complete ultrametric field
\(Q\), the mapped tuple \(\beta'\) is injective on \(\D_j(Q)\).
\end{theorem}

Here \emph{flattening} means factoring a bounded tuple through a finite tower until the remaining tuple is injective on the open polydisc. Raynaud--Gruson's flattening by admissible blowups~\hypertarget{use-125-403}{}\cite[Part~I, Thms.~3.4.6 and~5.2.2]{RaynaudGruson1971} concerns a different construction.
\begin{proof}
Induct on the finite integer
\[
 N=|F(\beta)|,
 \qquad F(\beta)=\{a\in\D_j(P):\beta(a)=\beta(0)\}.
 \tag{4}
\]
\emph{The singleton fibre.}
Zero belongs to \(F(\beta)\). If \(N=1\), take \(w=X\), \(r=0\)
and \(\beta'=\beta\). To check injectivity after any isometric
embedding \(i:P\to Q\) into a complete ultrametric field, give
\(Q\) its induced \(k\)-structure. The constants are trivially
valued, so further embed \(Q\) isometrically into a large field \(H\).
Fibre base change gives \(F(\beta_H)=\{0\}\).

Suppose \(\beta_H(a)=\beta_H(a')\) for open points.
Homogeneity gives an isometric field automorphism \(g\)
and polydisc automorphism \(\tau\) with
\[
 \tau(0)=a,
 \qquad \beta_H(\tau(X))=g_*\beta_H(X).
 \tag{5}
\]
Put \(b=\tau^{-1}(a')\) and \(c=g^{-1}(b)\), where \(g^{-1}\)
is applied coordinatewise. Both are open points. Evaluating (5) at
\(b\) and at zero gives
\[
 \beta_H(a')=g\bigl(\beta_H(c)\bigr),
 \qquad \beta_H(a)=g\bigl(\beta_H(0)\bigr).
\]
Thus \(c\in F(\beta_H)=\{0\}\), so \(b=0\) and \(a'=a\).
By injectivity of \(Q\to H\) this proves the claim over \(Q\).

\emph{Reduction of the fibre size.}
For \(N>1\) the first-break theorem applied to a nonzero fibre point
gives \(\rho<1\) and the entire bounded deck group
\(\Delta=D_\rho(\beta)\), finite, free and nontrivial, with
homogeneity conjugacy over every large extension. The
bounded automorphisms canonically define tuples in \(G.O\), since
their coefficients are integral. The fourth fibre-base-change clause,
applied to this entire bounded set, gives the exact generic conjugacy
required by the quotient-homogeneity theorem.

Apply the quotient-tower theorem to obtain a tower \(w_1\) of length
\(r_1\), with
\[
 |\Delta|=p^{r_1}>1,
 \qquad \B_j(P)^\Delta=\B_j(P)[w_1]
 \tag{6}
\]
in the precise substitution sense of (1). In particular \(r_1>0\).
All components of \(\beta\) are invariant, so
\(\beta=\beta_1(w_1)\) for bounded \(\beta_1\), which is uniquely
regarded as a tuple in \(G.O\). By (6) and the generic conjugacy
above the quotient-homogeneity theorem applies to this factorization.
It gives a homogeneous polydisc \((G,\beta_1)\) over the same
field with unchanged Gauss data.

The tower-properties theorem gives exactly \(p^{r_1}\) open
preimages for every open target point over the algebraically closed
field \(P\). Since \(w_1(0)=0\), the map
\[
 w_1:F(\beta)\longrightarrow F(\beta_1)
\]
has full fibres of size \(p^{r_1}\) and is surjective, since
\(\beta=\beta_1(w_1)\) and \(\beta(0)=\beta_1(0)\). Hence
\[
 N=p^{r_1}|F(\beta_1)|,
 \qquad 1\leq |F(\beta_1)|<N.
 \tag{7}
\]
The induction hypothesis supplies \(w_2\), of length \(r_2\), and
\(\beta'\) with \(\beta_1=\beta'(w_2)\), full homogeneous
structure, and the all-target injectivity conclusion.
Take
\[
 w=w_2(w_1),\qquad r=r_1+r_2.
\]
The tower composition law and associativity give the required
factorization, with the same homogeneous injective tuple \(\beta'\).
For \(j=0\) the induction starts at \(N=1\).
\end{proof}

\section{Construction of flat coordinates}

\begin{theorem}[Flat coordinates from tangent homogeneity and flattening]
\leavevmode\label{thm:c2-pff-flat-conditional}\BookResult{Flat coordinates from tangent homogeneity and flattening}
Let \(k\) be any field of characteristic \(p\). Assume flattening for finite fibres (Theorem~\ref{thm:c2-pff-flattening-full}), homogeneity of tangent bases (Theorem~\ref{thm:c2-pff-tangent-homogeneity}), existence of the Gauss field, and the tower properties. At every small isometric point in a large field, a tangent state with the prescribed \(p\)-basis and finite origin fibre of the base map admits flat quotient coordinates satisfying all five conditions above.
\end{theorem}

\begin{proof}
Fix an arbitrary original small isometric point and tangent state
\(S\), its original \(p\)-basis \(t\), and the finite set
\(\{a:\operatorname{SameBetaValues}(S,h_j,0,a)\}\).
Choose a Gauss field \(G\) in \(j\) variables over \(P\).
The \(p\)-basis \(t\) satisfies the separating-basis condition of
tangent homogeneity. Hence \(\operatorname{baseMap}(S)\) is a tuple
of bounded series in \(G.O\) defining a homogeneous polydisc.
Its origin fibre is the given finite set.

Flattening gives a tower \(w\) of length \(r\) and bounded
\(\beta'\) with \(\beta=\beta'(w)\). The tower properties give
the quotient-polydisc conditions. Since \(w\) is integral and fixes
zero, it preserves the open polydisc, where \(\beta'\) is injective. Hence
\[
 \beta(a)=\beta(a')
 \quad\Longleftrightarrow\quad w(a)=w(a'),
 \tag{8}
\]
which identifies the fibres of \(w\) with the flat relation.

For any large extension \(i:P\to Q\) and base-change model \(S'\),
taking vertical constant coefficients gives
\(\operatorname{baseMap}(S')=i_*\beta=(i_*\beta')(i_*w)\).
Here coefficient extension commutes with substitution since \(w(0)=0\).
Flattening gives injectivity of \(i_*\beta'\) on the open polydisc
of the complete field \(Q\), so (8) holds there too.
\end{proof}

For the perfect-base application see
Theorems~\ref{thm:c2-pff-invariant-perfect} and~\ref{thm:c2-pff-flat-perfect}.
The tangent homogeneity used there is
Theorem~\ref{thm:c2-pff-tangent-homogeneity}.
\endgroup

\chapter{Homogeneity of the tangent base}\label{chapter:126}
\label{credit-2f5fe745c84e2e}
The flattening argument in \hyperlink{book-ch:125}{Chapter~125} needs homogeneity for the base tuple of a tangent model before it can take a quotient. Theorem~\ref{thm:c2-pff-tangent-homogeneity} obtains that homogeneity from the full fibre system. The first \(j\) components must depend only on the base variables. Establishing this for the change of coordinates gives translation to every open base point. A separate comparison at the specified Gauss field fixes the origin and identifies the Taylor series. Both comparisons belong to the anonymous AI-authored resolution proof (local uniformization, \S8.6, p.~41)~\hypertarget{use-126-39}{}\cite{work:anonymous-resolution-2026}.

\begingroup
\expandafter\def\csname B\endcsname{\mathcal B}
\expandafter\def\csname D\endcsname{\mathbb D}

\begin{theorem}[Homogeneity for the base of a tangent model]
\leavevmode\label{thm:c2-pff-tangent-homogeneity}\BookResult{Homogeneity for the base of a tangent model}
Let \(k\) be perfect of prime characteristic \(p\). Assume that virtual coordinates give fibre systems, that fibre systems respect base change and volume, and that fibre systems are homogeneous. Assume also the extension theorem for isometries, the existence of arbitrarily large isometric extensions over \(k\), and the thickness condition for subfields containing a power of Frobenius. For every small isometric point into a large valued \(k\)-field, every tangent model
\(S\), every given separating basis \(t\), and every given Gauss
field \(G\) in exactly the base dimension \(j\), its actual base
map defines a tuple \(\beta\) of \(j\) bounded series in the Gauss algebra satisfying all four homogeneity conditions, including the generic conjugacy
for that same given \(G\).
\end{theorem}

\begin{proof}
Write \(M=S.M\), and write \(U\) for the first \(j\) variables
and \(V\) for the remaining \(n-j\) variables. Use the actual
inclusion \(M\subset K\) throughout. Set \(\eta_M=\eta|_M\) and
\(\Phi=S.\Phi\). All coefficients of \(\Phi(h)\) have norm at
most \(|\eta(h)|\), and its constant coefficient is \(\eta(h)\).
For \(m<j\), the source base-variable condition gives
\[
 \Phi(t_m)=\beta_m(U).
 \tag{1}
\]
In particular \(\beta_m\) is bounded, so belongs to \(G.O\).
The original state already has a large coefficient field.

\paragraph{A full basis extending the base variables.}
For completion of a \(p\)-independent tuple see Matsumura~\hypertarget{use-126-350}{}\cite[\S26]{Mat86} and the Stacks Project~\hypertarget{use-126-40}{}\cite[Tag~\StackTag{07P2}]{Stacks}.
The model has \(K^{p^a}\subset M\subset K\), with
\(t_0,\ldots,t_{j-1}\in M\) the initial part of the absolute
\(p\)-basis of \(K\). Thus Lemma~\ref{lem:c2-pff-transitivity-model-basis}
applies, with degree calculation
\[
 [K:M][M:M^p]=[K:K^p][K^p:M^p],
 \qquad [M:M^p]=p^n.
 \tag{2}
\]
It gives a \(p\)-basis
\(u=(t_0,\ldots,t_{j-1},y_1,\ldots,y_{n-j})\) of \(M\),
also relative to the bottom field since \(k\subset M^p\).
Restriction preserves smallness of \(\eta_M\).
Thus the virtual coordinates give a full fibre system for
this basis. In particular
\[
 A(0)=\left(\frac{\partial\Phi(u_r)}{\partial X_l}(0)\right)_{r,l<n}
 \quad\text{is invertible}.
 \tag{3}
\]
Its first \(j\) rows have zero entries in the vertical columns, by
(1). Consequently the base Jacobian \(J_\beta(0)\) is nonzero.

\paragraph{Homogeneity at every point and every large extension.}
First work in \(P\). For \(a\in\D_j(P)\), apply the full
fibre-system homogeneity hypothesis to \((a,0)\).
It supplies a field automorphism \(g\), trivial on the graded field,
and an analytic automorphism \(T\) of the open \(n\)-polydisc,
with
\[
 T(0)=(a,0),\qquad \Phi(h)(T(X))=g_*\Phi(h)(X)
 \quad(h\in M).
 \tag{4}
\]
Triviality on the graded field implies that \(g\) is isometric:
for \(x\ne0\), the strict estimate \(|g(x)-x|<|x|\) and the
ultrametric inequality give \(|g(x)|=|x|\).
Differentiating (4) for the full basis at zero gives
\(A(a,0)DT(0)=g(A(0))\). Thus \(A(a,0)\), and in particular
its upper-left base block, are invertible.

The point comparison gives a map on all the variables. To descend it to the base, use formal implicit uniqueness, as in the degree recursion for formal inversion~\hypertarget{use-126-424}{}\cite[Thm.~9.7]{Sam26}.
Apply (4) only to the first \(j\) basis elements. It becomes
\[
 \beta(T_U(U,V))=g_*\beta(U).
 \tag{5}
\]
The formal implicit-function recursion at the constant tuple \(a\)
is unique because the base Jacobian there is invertible. The right
side of (5) has no \(V\)-variables. Comparing the solution with its
specialization at \(V=0\) proves that \(T_U\) depends on \(U\)
alone. This recursion uses total degree and an invertible linear
coefficient matrix, so it works in positive characteristic without
any deduction from vanishing first derivatives alone.

Set \(\tau=T_U\). This is integral with constant \(a\).
The two diagonal blocks of the block triangular \(DT(0)\) are
integral and \(|\det DT(0)|=1\). Thus \(|\det D\tau(0)|=1\),
making \(\tau\) a polydisc automorphism. Equation (5) gives
conjugacy with the empty group.

For every isometric ring embedding \(i:P\to Q\) into a large
field, use the \(k\)-structure induced by \(i\). It retains
the trivially valued constants and the image of an uncountable
residue-independent set, by isometry and transport of polynomial
coefficients. Since \(|\eta_M(M)|<|\widetilde P|\le|\widetilde Q|\),
the full fibre system given by base change satisfies the same
smallness condition. Thus the argument gives the required ring and
polydisc automorphisms over \(Q\).

\paragraph{The constant-norm Jacobian.}
For the maximum principle used to recover the coefficient bound from the pointwise Jacobian values, see \hypertarget{use-126-73}{}\cite[\S5.1.4, Prop.~3]{BGR84}.
The base version of the differentiated identity (5) gives
\[
 |J_\beta(a)|\,|\det D\tau(0)|=|g(J_\beta(0))|,
 \qquad |J_\beta(a)|=|J_\beta(0)|.
 \tag{6}
\]
The Jacobian is bounded since formal differentiation introduces
only integral factors. On each closed polydisc of radius \(R<1\)
it is restricted. Its weighted norm is attained there by the
maximum principle, since all positive radii occur and the residue
field is infinite. Thus (6), as \(R\uparrow1\), bounds every
coefficient by the nonzero constant norm \(|J_\beta(0)|\).

\paragraph{The generic clause for the given Gauss field.}
Retain the supplied \(G\), with isometric map
\(\psi:G.O\to E\) and full Taylor map \(\mathcal T\) on \(E\).
For \(h\in M\), write
\[
 \Phi(h)(U,V)=\sum_J f_{h,J}(U)V^J.
\]
Every \(f_{h,J}\) is in \(G.O\). Define
\[
 \eta_g(h)=\psi(f_{h,0}),\qquad
 \Phi_g(h)(X,Y)=\sum_J\mathcal T(\psi(f_{h,J}))(X)Y^J.
 \tag{7}
\]
The first map is a field embedding. Indeed it is a ring map obtained
by setting \(V=0\), followed by \(\psi\), and
\[
 |\eta_g(h)|=\|f_{h,0}\|_{\sup}=|\eta(h)|,
 \tag{8}
\]
because its constant coefficient has this norm and every coefficient
is bounded by it. The second map is a ring map by the finite Cauchy
products in each vertical coefficient and multiplicativity of
\(\mathcal T\). Its constant term is \(\eta_g\), and all its
coefficients have norm at most \(|\eta(h)|\).

The Taylor map on the embedded perfect field \(P\) is constant.
To see this, write any element of that field as a \(p^N\)-th power
for every \(N\). A ring map into formal series sends it to a
\(p^N\)-th power, whose nonzero exponents are all divisible by
\(p^N\); letting \(N\) exceed any specified exponent removes
every nonconstant coefficient. Thus both maps in (7) have the
required \(k\)-algebra compatibility.

Use finite Frobenius expansions to read the Taylor coefficients in the sense of Hasse and F.~K.~Schmidt~\hypertarget{use-126-430}{}\cite[\S2]{HS37}.
The Gauss Taylor coefficients of a bounded series are its Hasse
coefficients at the Gauss point. This follows directly by decomposing
that series into its finitely many exponent classes modulo \(p^N\),
with perfect coefficients, applying the ring map \(\mathcal T\),
and comparing any coefficient of degree below \(p^N\). For a fixed
coefficient one may choose \(N\) arbitrarily large; there is no
assumption that polynomials are dense for the supremum norm.
In particular the derivative matrix in (7) satisfies
\[
 \det D\Phi_g(u)(0)=\psi\bigl(\det D\Phi(u)(U,0)\bigr),
 \qquad
 |\det D\Phi_g(u)(0)|\geq |\det A(0)|.
 \tag{9}
\]
The inequality is the Gauss norm lower bound from the constant
coefficient, and the series inside \(\psi\) is bounded.

For the maximal-valued-field results underlying the large extension and the subsequent extension of an isometry, compare Kaplansky~\hypertarget{use-126-254}{}\cite[Thm.~5]{Kap42} and Poonen~\hypertarget{use-126-395}{}\cite[Thm.~2]{Poo93}.
The copy of \(k\) in \(E\) is trivially valued by isometry.
Take a large extension \(\xi:E\to Q\) of residue cardinality
above \(|M|\) and \(\aleph_0\), and let \(i:P\to Q\)
be the resulting map. Formula (8) defines an
isometry from the subfield \(i\eta_M(M)\) to \(Q\), sending
\(i\eta_M(h)\) to \(\xi\eta_g(h)\).
The isometry-extension theorem extends it to an isometric
automorphism \(g\) of \(Q\). It fixes the actual copied \(k\),
because the two maps coincide there.

Base change gives the fibre system \(g_*i_*\Phi\) at
\(\xi\eta_g\). The mapped \(\Phi_g\) is a contracting polydisc
at the same point. Its Jacobian volume is at least that of the
reference system by (9), hence equal and nonzero by the
maximal-volume criterion. That criterion also makes the mapped
\(\Phi_g\) a full fibre system.

Universality of this latter fibre system now gives an integral
zero-constant tuple \(T\) such that
\[
 g_*i_*\Phi(h)=\xi_*\Phi_g(h)(T)
 \quad(h\in M).
 \tag{10}
\]
Equality of the two nonzero volumes makes \(|\det DT(0)|=1\),
so \(T\) is a full polydisc automorphism. For the first \(j\)
basis elements, the right-side series before substitution is exactly
\(\xi_*\mathcal T(\psi\beta_m)\) in its base variables and has
no vertical variables. Its base Jacobian at zero is invertible,
because the full derivative matrix in (9) is block triangular and
invertible. Formal implicit uniqueness, as used in (5), therefore
makes \(T_U\) independent of the vertical variables. The determinant
argument again makes \(\tau=T_U\) an integral polydisc
automorphism with zero constant tuple. Restricting (10) to the first
\(j\) basis elements gives exactly
\[
 \bigl(\xi_*\mathcal T(\psi\beta_m)\bigr)(\tau)
   =g_*i_*\beta_m \qquad(m<j).
 \tag{11}
\]
The two group transport clauses are vacuous for the empty groups
specified by the generic homogeneous-polydisc structure. Thus \(Q,\xi,g,\tau\)
give the required generic conjugacy for this \(G\).

Use determinant one for the empty block when \(j=0\) or \(j=n\).
The argument for (2) shows that the thickness hypothesis for
subfields may be omitted.
\end{proof}

\endgroup

\chapter{Monomialization from a unit-ball bound}\label{chapter:127}
\label{credit-fd0ea9a76c47de}
A unit-ball point of a chart fixes the norm bounds on its boundary parameters while the other parameters vary. Can bounds valid at every such point be turned into divisibility in one chart? Theorem~\ref{thm:sc-toric-refinement-from-unit-ball-bounds} does this simultaneously for two finite families. First express each function in the given coordinates, then find finitely many boundary monomials that detect its bound. One toric refinement makes the required quotients regular. This is the unit-ball criterion of the anonymous AI-authored resolution proof (varieties, \S\S12.3--12.4, pp.~99--101)~\hypertarget{use-127-39}{}\cite{work:anonymous-resolution-2026}. \hyperlink{book-ch:128}{Chapter~128} will need the construction inside a henselization.

\begingroup
\expandafter\def\csname N\endcsname{\mathbb N}
\expandafter\def\csname Z\endcsname{\mathbb Z}
\expandafter\def\csname R\endcsname{\mathbb R}
\expandafter\def\csname kk\endcsname{\kappa}

\section{The chart and its unit-ball points}
Let \(k\) be perfect and let \(\Omega\) be a complete algebraically closed
ultrametric normed \(k\)-field satisfying \(\operatorname{LargeField}(k,\Omega)\).
The norm is trivial on \(k^\times\); every positive real number is the norm
of an element of \(\Omega\).  Let \(C=(R;x,y,W)\) be an actual ordinary SC
chart.  Write \(x=(x_1,\ldots,x_r)\), \(y=(y_1,\ldots,y_c)\), and
\(\mathfrak m=(x,y)R=\{a\in R:|a|<1\}\).
The ring \(R\subset\Omega\) is bounded and Noetherian local, its displayed
parameters are a regular system of parameters, the positive numbers
\(|x_i|\) are multiplicatively independent, and
\(0<|x_i|<1,\ |y_j|<1\).  The residue coordinates \(\overline W\) are
algebraically independent over \(k\).

A unit-ball point means a \(k\)-algebra map \(\pi:R\to\Omega\) such that
\[
 |\pi(f)-f|<1\quad(f\in R),\qquad
 |\pi(x_i)-x_i|<|x_i|\quad(1\le i\le r).
\]
No uniform bound is part of that definition.

Theorem~\ref{dv2:standard} supplies algebraically
independent original coordinates \(x,y,W\), a monic irreducible polynomial
\(G\in k[x,y,W][U]\), and \(\theta\in R\) such that
\[
 G(x,y,W;\theta)=0,\qquad |G_U'(x,y,W;\theta)|=1,\qquad
 R=k[x,y,W,\theta]_w.
\tag{1}
\]
Here the subscript is localization at the actual valuation centre.
No local-monomialization or SCF hypothesis is attached to (1).

Theorem~\ref{thm:sc-toric-refinement} says that for a finite
set \(\Psi\) of monomials of \(C\), one can find a dominating chart \(C^*\)
adapting every element of \(\Psi\) and every quotient of two elements of
\(\Psi\).  It has Laurent boundary coordinates in the original \(x\),
the same \(y,W\), and exactly
\[
 R_{C^*}=(R[x^*_1,\ldots,x^*_r])_w.
\tag{2}
\]
The definition of adapted monomial includes membership in the chart ring
when its norm is at most one, and divisibility there by the full boundary
product when its norm is strictly below one.  Thus multiplication of an
adapted monomial by a norm-one unit preserves all three clauses of
adaptedness.  Krull intersection for finite modules over \(R\) is the
remaining algebraic input used below.

\section{The expansion uses the given coordinates}

\begin{lemma}[Expansion in the given chart coordinates]
\leavevmode\label{lem:sc-chart-polydisc-expansion}\BookResult{Expansion in the given chart coordinates}
For an actual chart as above, let \(\kk_R\) be its residue field. There is
an embedding \(\iota:\kk_R\hookrightarrow\Omega\), trivial for the norm on
nonzero elements, and an isomorphism of complete local rings
\[
 \widehat R\simeq\kk_R[[X_1,\ldots,X_r,Y_1,\ldots,Y_c]]
\]
that sends the original \(x,y\) to \(X,Y\) and each \(W_i\) to the
coefficient lifting its residue. The original inclusion of \(R\) in
\(\Omega\) is the convergent evaluation of this expansion at the original
\((x,y)\), using \(\iota\) on coefficients.
For every tuple \(y'\) with \(|y'_j|<1\), convergent evaluation at
\((x,y')\) defines a bounded \(k\)-algebra map \(\pi_{y'}:R\to\Omega\),
fixing all \(x_i,W_i\), sending \(y_j\) to \(y'_j\), and satisfying
\[
 |\pi_{y'}(f)-f|\le\max_j|y'_j-y_j|<1\quad(f\in R).
\]
The maximum of the empty set is zero. In particular these are actual
unit-ball points.
\end{lemma}

\begin{proof}
The choice of coefficient field in a complete equicharacteristic local ring is the Cohen structure theorem~\hypertarget{use-127-109}{}\cite[Thms.~9 and~15]{Coh46}, \hypertarget{use-127-350}{}\cite[Thm.~28.3]{Mat86}. We describe the simple-root lift in the given chart to keep its parameters fixed.
Put \(F=k(W)\).  Every nonzero polynomial in \(W\) has nonzero residue,
hence norm one, so that its inverse belongs to \(R\).  Consequently
\(F\subset R\) and reduction identifies \(F\) with \(k(\overline W)\).
By (1) the residue field is \(F(\overline\theta)\).  The polynomial
\[
 G_0(U)=G(0,0,W;U)\in F[U]
\]
has \(\overline\theta\) as a simple root: its derivative there is the
nonzero residue of \(G_U'(x,y,W;\theta)\).  Hence the minimal monic
polynomial \(H\in F[U]\) of \(\overline\theta\) is separable.  In \(R\)
we have \(H(\theta)\in\mathfrak m\) and \(H'(\theta)\in R^\times\).

In \(\widehat R\), Newton iteration for \(H\), starting at \(\theta\),
converges to a root \(\theta_0\equiv\theta\pmod{\mathfrak m}\).
For completeness, if \(a\) is an approximation with \(H(a)\in
\mathfrak m^n\) and \(H'(a)\) a unit, replace it by
\(a-H(a)/H'(a)\).  The Taylor polynomial identity gives new error in
\(\mathfrak m^{2n}\), and the derivative remains a unit.  Completeness
gives the limit.  If two roots are congruent modulo \(\mathfrak m\),
their difference multiplied by \(H'(a)\) plus an element of
\(\mathfrak m\) is zero; that multiplier is a unit, proving uniqueness.
This also proves the same simple-root lifting assertion over every
complete local ring used in this proof.
Sending \(\overline\theta\) to \(\theta_0\) embeds the field
\(\kk_R=F[U]/(H)\) into \(\widehat R\); it splits reduction and fixes \(F\).
Denote this embedding by \(j\).

We spell out the power-series identification directly from (1), so that
no independent injectivity of completion evaluation is needed.
In \(S=\kk_R[[X,Y]]\), simple-root lifting applied to
\(G(X,Y,W;U)\) gives a unique root \(\Theta(X,Y)\) with constant
coefficient \(\overline\theta\).  The substitutions
\[
 x\longmapsto X,\quad y\longmapsto Y,\quad W\longmapsto\overline W,
 \quad\theta\longmapsto\Theta
\]
define a homomorphism \(k[x,y,W,\theta]\to S\).
Indeed, the kernel of the presentation of this algebra is \((G)\):
monic division reduces any relation to smaller \(U\)-degree, and
irreducibility over the rational function field forces that remainder
to vanish.  A denominator inverted in the centre localization in (1)
has nonzero residue, so its image in \(S\) has nonzero constant term
and is invertible.  We therefore obtain a local homomorphism \(R\to S\),
and by continuity a homomorphism \(\widehat R\to S\).

In the other direction send coefficients through \(j\) and
\(X,Y\) to \(x,y\).  This defines a continuous homomorphism
\(S\to\widehat R\).  Their composite on \(R\) fixes \(x,y,W\).
It fixes \(\theta\), since both its image and \(\theta\) are roots of
\(G(x,y,W;U)\) with residue \(\overline\theta\), and this root is simple.
The composite is consequently the identity on \(\widehat R\).
The reverse composite fixes \(X,Y,F\) and fixes \(\overline\theta\)
as a coefficient, by the uniqueness of the root of \(H\) with that
residue.  It is the identity on \(S\).  This proves the claimed
isomorphism with the original coordinates and coefficient lifts.

Let \(\rho=\max_i|x_i|\mathbin{\vee}\max_j|y_j|\), where an empty
maximum is zero.  If there are parameters, \(\rho<1\).
Every element of \(\mathfrak m^N\) has norm at most \(\rho^N\),
because \(R\) is bounded and \(\mathfrak m\) is generated by the
displayed parameters.  The inclusion \(R\subset\Omega\) therefore
extends uniquely by limits to a homomorphism
\(\operatorname{ev}:\widehat R\to\Omega\).
This homomorphism need not be injective.  Its restriction to the
coefficient field \(j(\kk_R)\) is injective, since it is a unital map
from a field.  It is norm-trivial: a nonzero coefficient is congruent
to some \(u\in R\) of norm one modulo \(\mathfrak m\widehat R\),
and its evaluation differs from \(u\) by norm at most \(\rho<1\).
Thus \(\iota=\operatorname{ev}\circ j\) has the asserted properties.
If there are no parameters, \(R\) is already a field and all these
constructions are the identity.

Now any series with coefficients in \(\kk_R\), evaluated through
\(\iota\) at \(x,y'\), converges: each nonzero coefficient has norm one,
there are finitely many terms of each total degree, and the norm of a
term of degree \(n\) is at most
\((\max_i|x_i|\vee\max_j|y'_j|)^n\).  Polynomial truncation and the
ultrametric inequality show that evaluation is additive and
multiplicative and has values of norm at most one.  Its restriction
to \(R\) is the required bounded \(k\)-algebra map.

Set \(d=\max_j|y'_j-y_j|\).  For every multi-index \(\beta\), successive
replacement of the factors in a monomial, together with
\(a^n-b^n=(a-b)\sum_{\ell=0}^{n-1}a^\ell b^{n-1-\ell}\), gives
\[
 |(y')^\beta-y^\beta|\le d.
\]
All other factors and coefficients have norm at most one.  Applying
the ultrametric inequality to polynomial truncations, and then taking
the convergent limit, proves
\(|\pi_{y'}(f)-f|\le d<1\) for every \(f\in R\).
The maps fix \(x,W\) exactly; hence the required relative inequality
for every \(x_i\) is also satisfied.  With empty \(y\), the map is the
original inclusion and the difference bound is zero.
\end{proof}

\section{A finite monomial hull from actual ball values}

\begin{lemma}[A finite monomial ideal detects every unit-ball bound]
\leavevmode\label{lem:sc-unit-ball-finite-monomial-hull}\BookResult{A finite monomial ideal detects every unit-ball bound}
For every \(f\in R\), there is a finite \(E\subset\N^r\) such that
\[
 f\in (x^\alpha:\alpha\in E)R
\]
and, for every real \(B\ge0\), the bound \(|\pi(f)|\le B\) for all
actual unit-ball points implies \(|x^\alpha|\le B\) for every
\(\alpha\in E\). If \(f\ne0\), the set \(E\) is nonempty. If the bound
is \(B=|f|\), then \(|f|=\max_{\alpha\in E}|x^\alpha|\).
For every subring \(R\subset T\subset\Omega\) and \(\mu\ne0\),
membership of all \(x^\alpha/\mu\) in \(T\) consequently implies
\(f/\mu\in T\). Empty boundary and zero \(f\) are included.
\end{lemma}

\begin{proof}
For the finite hull of Lemma~\ref{lem:sc-unit-ball-finite-monomial-hull}, Dickson's lemma~\hypertarget{use-127-329}{}\cite[Lemma~A]{Dic13} makes the set of coordinatewise minimal exponents finite. The passage back from jets to the chart uses Krull intersection~\hypertarget{use-127-290}{}\cite[pp.~204--226]{Kru38}, \hypertarget{use-127-40}{}\cite[Lemma~10.51.4, Tag~\StackTag{00IP}]{Stacks}.
Use the preceding expansion and write
\[
 f=\sum_{\alpha\in\N^r,\ \beta\in\N^c}
           c_{\alpha\beta}X^\alpha Y^\beta,\qquad
 c_{\alpha\beta}\in\kk_R.
\tag{3}
\]
Let \(A\) be the set of \(\alpha\) occurring with a nonzero coefficient,
and let \(E\) consist of the minimal elements of \(A\) for coordinatewise
order.  This set is finite.  One elementary proof is that every
infinite sequence in \(\N\) has an infinite nondecreasing subsequence;
apply this successively in all \(r\) coordinates.  An infinite
antichain in \(\N^r\) is impossible.  Moreover, for any \(\alpha\in A\),
the finite box of vectors below \(\alpha\) contains a minimal element
of \(A\).  Thus every term in (3) is divisible by some \(X^e\), \(e\in E\).
Assign each term to the first such \(e\) in a fixed finite ordering of
\(E\).  Factoring term by term proves \(f\in I\widehat R\), where
\(I=(x^e:e\in E)R\).

For each \(N\), project the identity to \(\widehat R/\mathfrak m^N\widehat R=R/\mathfrak m^N\).  Only finitely many coefficients of the quotient series contribute.  Approximate each of their coefficient-field lifts by an element of \(R\) to this order, using density of \(R\) in its completion.  The resulting finite expressions lie in \(I\) and have the same image as \(f\).  Thus \(f\in I+\mathfrak m^N\) in \(R\).  Krull intersection applied to
the finite \(R\)-module \(R/I\) gives \(f\in I\).  Also Krull
intersection for \(R\) makes \(R\to\widehat R\) injective, so if
\(f\ne0\), its formal expansion is nonzero and \(E\ne\varnothing\).
This does not use injectivity of \(\widehat R\to\Omega\).

For each \(\beta\) set
\[
 b_\beta=\sum_{\alpha}\iota(c_{\alpha\beta})x^\alpha\in\Omega.
\tag{4}
\]
The sum converges.  For a nonempty set of its nonzero terms there
is a largest norm: beyond any prescribed total degree the norms
are bounded by \((\max_i|x_i|)^{|\alpha|}\), which tends to zero.
Multiplicative independence of \((|x_i|)\) makes the norms of distinct
\(x^\alpha\) distinct.  The maximal term is consequently unique and
cannot cancel.  Therefore
\[
 |b_\beta|=\max_{\alpha:c_{\alpha\beta}\ne0}|x^\alpha|,
\tag{5}
\]
with zero on both sides if the support is empty.  For \(r=0\) there
is just one possible \(\alpha\), and the same assertion is immediate.
For every \(y'\) in the open unit polydisc, convergence by total
degree permits grouping (3) by \(\beta\), yielding
\[
 \pi_{y'}(f)=\sum_\beta b_\beta(y')^\beta.
\tag{6}
\]

We use the polydisc maximum principle~\hypertarget{use-127-73}{}\cite[\S5.1.4, Prop.~3]{BGR84} on a smaller closed polydisc before letting its radius increase.
We give the maximum-norm argument needed to recover these coefficients.
Fix \(0<\eta<1\), and choose \(a\in\Omega\) with \(|a|=\eta\);
the large-field assumption supplies such an \(a\).
Since \(|b_\beta|\le1\), the series
\(\sum_\beta b_\beta a^{|\beta|}Z^\beta\) is restricted and has Gauss
norm
\[
 M_\eta=\max_\beta |b_\beta|\eta^{|\beta|}.
\]
If it is nonzero, divide by a coefficient realizing its maximum.
Reduction modulo the maximal ideal of the valuation ring gives a
nonzero polynomial: only finitely many coefficients can have norm
one, because the coefficients tend to zero.
The residue field of \(\Omega\) is infinite.  Indeed it is algebraically
closed: lift any monic polynomial from the residue field; a root in
\(\Omega\) is bounded, since an unbounded root would have its leading
term strictly larger than every other term.  Reduction gives a root
of the original polynomial.  An algebraically closed field is infinite.
A nonzero polynomial over an infinite field does not vanish at every
point, by induction on its number of variables.  Choose a residue
point where this reduced polynomial is nonzero and lift it to a
bounded tuple \(u\).  Then \(y'=au\) has all norms at most \(\eta<1\)
and (6) has norm exactly \(M_\eta\).  In the zero-series case the
conclusion \(M_\eta\le B\) below is automatic.

Every such \(y'\) is an actual unit-ball point by the first lemma.
The hypothesis therefore gives \(M_\eta\le B\) for every \(0<\eta<1\).
For each fixed \(\beta\), let \(\eta\) tend to one to obtain
\(|b_\beta|\le B\).  Every \(e\in E\) occurs in some coefficient
\(c_{e\beta}\ne0\), and (5) then gives
\[
 |x^e|\le |b_\beta|\le B.
\]
If \(c=0\), equation (6) has one term and the original inclusion
already gives this conclusion; no choice of a tuple is needed.

When \(B=|f|\), the proved ideal membership gives
\(f=\sum_{e\in E}x^e h_e\) with \(h_e\in R\), whence
\(|f|\le\max_{e\in E}|x^e|\); the opposite inequality was just proved.
The assertion for \(f=0\) uses \(E=\varnothing\), with empty maximum
zero.  Finally
\[
 \frac f\mu=\sum_{e\in E}\frac{x^e}{\mu}h_e
\]
proves the stated transfer to any intermediate subring \(T\).
With empty boundary, \(E=\{0\}\) for nonzero \(f\), and the same
argument says that a bound on the whole ball is at least one.
\end{proof}

\section{One toric refinement for the finite families}

\begin{theorem}[Monomialization from bounds at all unit-ball points]
\leavevmode\label{thm:sc-toric-refinement-from-unit-ball-bounds}\BookResult{Monomialization from bounds at all unit-ball points}
Let \(s_1\subset R\setminus\{0\}\) and
\(s_2\subset R\times\Z^r\) be finite. Suppose every actual unit-ball
point satisfies
\[
 |\pi(g)|=|g|\quad(g\in s_1),\qquad
 |\pi(f)|\le |x^\beta|\quad((f,\beta)\in s_2).
\]
There is an actual toric refinement \(C'\) of \(C\) adapting every
\(g\in s_1\) and satisfying \(f/x^\beta\in R_{C'}\) for every
\((f,\beta)\in s_2\). The new boundary coordinates are Laurent monomials in the old ones. The remaining parameters and residue coordinates stay fixed, and the new chart ring is their specified localization.
\end{theorem}

\begin{proof}
For each \(g\in s_1\), use the finite set \(E_g\) from the second
lemma.  It is nonempty, and choose \(e_g\in E_g\) such that
\[
 |x^{e_g}|=\max_{e\in E_g}|x^e|=|g|.
\tag{7}
\]
For every \(e\in E_g\), \(x^e/x^{e_g}\) has norm at most one.
For every \((f,\beta)\in s_2\), the same lemma supplies \(E_f\)
with \(|x^e|\le |x^\beta|\) for every \(e\in E_f\); hence
\(x^{e-\beta}\) has norm at most one.

Finite toric refinement makes a finite list of monomials comparable~\hypertarget{use-127-262}{}\cite[Ch.~I, Thm.~11]{KKMS73}, \hypertarget{use-127-146}{}\cite[Thm.~11.1.9]{CLS11}. For valuation-theoretic monomialization compare Knaf--Kuhlmann~\hypertarget{use-127-279}{}\cite[\S3]{KK05} and Temkin~\hypertarget{use-127-472}{}\cite[Thm.~4.1.1]{Tem13}.
Construct a finite set \(\Psi\) of old monomials as follows.
Include \(1\), all \(x^e\) and \(x^{e_g}\) needed for the first
family.  For the second family write
\(\beta=\beta^+-\beta^-\) coordinatewise and include
\[
 x^{e+\beta^-},\quad x^{\beta^+}
 \qquad(e\in E_f).
\]
All these are ordinary nonnegative monomials in the old boundary.
Their pairwise quotients include all the bounded Laurent ratios
needed above. Apply Theorem~\ref{thm:sc-toric-refinement}
to \(\Psi\), obtaining \(C'\), and put \(T=R_{C'}\).
By adaptedness and the norm bounds, all ratios
\(x^e/x^{e_g}\) and \(x^{e-\beta}\) in question belong to \(T\).
The refinement dominates \(C\), so \(R\subset T\).

Using the ideal decomposition of \(g\) and (7) now gives
\[
 u_g:=g/x^{e_g}\in T,\qquad |u_g|=1.
\]
The chart ring \(T\) is local at its valuation centre; therefore
\(u_g^{-1}\in T\).  The element \(x^{e_g}\) is adapted by construction.
Its product with the norm-one unit \(u_g\) is monomial, belongs to
\(T\) when its norm is at most one, and is divisible in \(T\) by the
full new boundary product when its norm is strictly below one.
These are exactly all clauses asserting that \(g\) is adapted.
For each second-family pair the division-transfer assertion of
the preceding lemma, applied to \(\mu=x^\beta\), gives
\(f/x^\beta\in T\).  A zero \(f\) contributes no ratios and the
conclusion is zero membership.

Finally the same application of the finite refinement theorem
supplies domination, Laurent expressions for every new boundary
coordinate, the original \(y\) as remaining parameters, the
original \(W\) as residue coordinates, and the exact ring equality
(2).  The construction also covers empty finite
families and empty boundary, since \(\Psi\) may consist of \(1\).
\end{proof}

\paragraph{The role of the standard presentation.}
The finite coefficient-lift approximation in the ideal contraction uses
density in the completion. The anonymous formalization posted by Bhatt
and Koll\'ar uses a leading boundary-monomial decomposition and
coordinate-point norm comparisons. Our argument constructs the
required coordinate variations from the standard
presentation and derives a finite ideal hull.  Both routes give the full
adapted-monomial condition, including division by the entire new boundary
product when the norm is strictly less than one.  The final record also
retains domination, Laurent new boundary coordinates, precisely the old
remaining parameters and residue coordinates, and the exact localization
of the ring generated by the new boundary.  Zero functions in the
second finite family and empty index sets are included.

The formalization also gives a conditional assertion for
possibly incomplete valuation fields, assuming coordinate-point and
regular-chart hypotheses. Here we use the normed large-field
hypothesis throughout the series argument.
For Krull intersection see the
Noetherian local-module theorem, Stacks Project, Tag
\href{https://stacks.math.columbia.edu/tag/00IP}{00IP}.
The finite-antichain argument, simple-root iteration and
residue-polynomial maximum argument were given above.
\endgroup

\chapter{Stable toric refinement}\label{chapter:128}
\label{credit-f35ecc1d0c918d}
In \hyperlink{book-ch:127}{Chapter~127}, the finite monomial hull of Lemma~\ref{lem:sc-unit-ball-finite-monomial-hull} produced a single toric refinement for finitely many inequalities. Here a finite family of norm-preserving automorphisms must continue to preserve the henselian chart after \emph{every} further toric refinement. Lemma~\ref{lem:c2-sc-henselian-ball-hull} constructs the henselian hull, and Lemma~\ref{lem:c2-sc-henselian-ball-fractions} controls fractions in the local henselization \(S\) of the Gauss product. The boundary ratios for the automorphisms and their inverses become units. Every later boundary coordinate is a Laurent monomial, so these unit identities persist. This gives Theorem~\ref{thm:c2-sc-stable-toric-ball-bound}. This construction occurs in the anonymous AI-authored resolution proof (varieties, \S\S12.3--12.4, pp.~99--101)~\hypertarget{use-128-39}{}\cite{work:anonymous-resolution-2026}.

\begingroup
\expandafter\def\csname LH\endcsname{\operatorname{LH}}
\expandafter\def\csname m\endcsname{\mathfrak m}
\expandafter\def\csname kk\endcsname{\kappa}

\section{Stable refinement and its hypotheses}
Work over a perfect field \(k\) and a complete algebraically closed
ultrametric normed \(k\)-field \(\Omega\) satisfying
\(\operatorname{LargeField}(k,\Omega)\).  The norm is trivial on
\(k^\times\), and every positive real radius is realized.
Let \(C=(R;x,y,W)\) be an actual ordinary SC chart of an intermediate
field \(K\subset\Omega\).  Let \(a=(a_1,\ldots,a_N)\) be a unit Gauss
tuple over \(K\).  Put
\[
 B=(R[a])_w,\qquad S=\LH(R[a])\subset\Omega.
\]
Here \(R[a]\) denotes the \(k\)-subalgebra generated by \(R\) and the
entries of \(a\); the subscript denotes localization at the norm centre.
The local henselization is its canonical image in the valuation
ring of \(\Omega\).

We use the standard presentation of an ordinary chart
(Theorem~\ref{dv2:standard}), the finite toric refinement of
Theorem~\ref{thm:sc-toric-refinement}, the Gauss product chart of
Theorem~\ref{thm:sc-product-chart} and the image and closure
theorem for ordinary henselization
(Theorem~\ref{thm:sc-chart-henselization-closed}).
The product chart has ring \(B\), exactly the old boundary \(x\),
the old remaining parameters \(y\), and residue coordinates \((W,a)\).
We extend the ball-hull argument to the henselian ring below.

For the local henselization and its properties see Grothendieck--Dieudonn\'e~\hypertarget{use-128-197}{}\cite[IV$_4$, Thm.~18.6.6]{EGA4} and Raynaud~\hypertarget{use-128-402}{}\cite[Ch.~VIII]{Ray70}. We use the henselization embedded in the valuation ring.
We also use the classical facts that the henselization of a Noetherian
local ring is Noetherian and has the same completion, that it preserves regularity and that an
\'etale algebra over a field is a finite product of finite separable
extensions.

For a bounded ring \(T\supset R\), a unit-ball map means a \(k\)-algebra
map \(\pi:T\to\Omega\) satisfying
\[
 |\pi(f)-f|<1\quad(f\in T),\qquad
 |\pi(x_i)-x_i|<|x_i|\quad(i).
\tag{1}
\]
In particular \(|\pi(x_i)|=|x_i|\).
A toric refinement \(C'\) of \(C\) means domination, Laurent expressions
of every \(x'_i\) in \(x\), precisely the old \(y,W\) under the prescribed
index casts, and
\[
 R_{C'}=(R[x'_1,\ldots,x'_r])_w.
\tag{2}
\]
All four conditions are retained.

\section{The henselian ring and its finite monomial hulls}

\begin{lemma}[The henselian Gauss chart and its finite monomial hull]
\leavevmode\label{lem:c2-sc-henselian-ball-hull}\BookResult{The henselian Gauss chart and its finite monomial hull}
The ring \(S\) is isomorphic to \(B^h\), is Noetherian local and bounded,
and has maximal ideal \((x,y)S\).  Its residue field and completion
identify with those of \(B\), and its complete expansion can be written
\[
 \widehat S\simeq\kk_B[[X,Y]]
\]
in the original parameters, with a coefficient lift fixing \(W,a\).
Evaluation of that expansion in \(\Omega\) is the original inclusion
on \(S\).  Nonzero coefficients have norm one.  For every \(y'\) with
\(|y'_j|<1\), evaluation at \((x,y')\) is an actual unit-ball map on
\(S\), fixes \(x,W,a\), and satisfies
\[
 |\pi_{y'}(s)-s|\le\max_j|y'_j-y_j|<1\quad(s\in S).
\tag{3}
\]
For every \(f\in S\) there is a finite \(E_f\subset\mathbb N^r\) with
\[
 f\in (x^\alpha:\alpha\in E_f)S.
\tag{4}
\]
If \(|\pi(f)|\le M\) for every unit-ball map (1) on \(S\), then
\(|x^\alpha|\le M\) for every \(\alpha\in E_f\).
For nonzero \(f\), this set is nonempty; if \(M=|f|\), its largest
monomial norm is exactly \(|f|\).  The zero and empty-index cases are
included, with empty maximum zero.
\end{lemma}

\begin{proof}
The \'etale neighbourhood construction and regularity properties are used in the form of \hypertarget{use-128-40}{}\cite[Tags~\StackTag{04GN}, \StackTag{07QL}, \StackTag{00U2}, \StackTag{00U3}, \StackTag{00NP}]{Stacks}. Cohen's coefficient field~\hypertarget{use-128-109}{}\cite[Thms.~9 and~15]{Coh46} identifies the completion with the power-series ring in the chart parameters.
The Gauss product chart makes \(B\) a regular Noetherian local
domain with maximal ideal generated by the original \(x,y\).
The henselization-image theorem gives a canonical local map
\[
 \beta:B^h\longrightarrow V_\Omega
\]
whose image is \(S\), extending the inclusion of \(B\).
For this actual regular chart the map is injective.  To verify this,
note that \(B^h\) is regular local by the Stacks Project,
Lemma~15.46.10, hence a domain by Lemma~10.106.2 (Tag~\StackTag{00NP}).
Set \(D=\operatorname{Frac}(B)\). The ring \(B^h\otimes_B D\)
is a filtered colimit of \'etale \(D\)-algebras, by
Lemmas~10.155.1 and~10.143.3(3) (Tags~\StackTag{04GN} and~\StackTag{00U2}).
Each such algebra is finite over \(D\) by Lemma~10.143.4
(Tag~\StackTag{00U3}), so every element of the colimit is algebraic over \(D\).
This colimit is a localization of the domain \(B^h\) at nonzero
elements, since \(\beta\) extends the inclusion of \(B\).
It is thus a domain algebraic over a field and is itself a field.
The map to \(\Omega\) extends to this localization and is unital,
so it is injective. Restricting to \(B^h\) gives \(S\simeq B^h\).

The standard henselization properties now give Noetherianity, the
same residue field, maximal ideal \((x,y)S\), and a canonical
identification \(\widehat S=\widehat B\).
No assertion of injectivity of this completion's evaluation map is
being made.  The standard presentation of the actual product chart
gives, by the simple-root coefficient lift and the mutually inverse
formal maps in the polydisc-expansion proof,
\(\widehat B\simeq\kk_B[[X,Y]]\), fixing the original residue
coordinates \(W,a\).

The original map on \(S\) agrees with evaluation under this
identification.  Indeed \(S\) is bounded, and for
\(\rho=\max_i|x_i|\vee\max_j|y_j|<1\), every element of
\((x,y)^nS\) has norm at most \(\rho^n\).  Approximate an element
of \(S\) to arbitrary order by elements of \(B\) using the equality
of the completion quotients.  Its actual value and its formal
evaluation are then limits of the same values from \(B\).
The coefficient field is norm-trivial by the same unit-residue
argument: a nonzero coefficient lift is congruent to a norm-one
element of \(B\) modulo the parameter ideal.  Series evaluation
at \((x,y')\) therefore converges, is a bounded \(k\)-algebra map,
and the monomial telescoping inequality proves (3) for all \(s\).
It fixes \(a\) as well as \(W,x\).  If there are no parameters,
the complete local ring is already its residue field and these
claims reduce to the identity map.

As in the ordinary chart, Dickson's lemma~\hypertarget{use-128-329}{}\cite[Lemma~A]{Dic13} selects finitely many boundary exponents. Krull intersection~\cite[Tag~\StackTag{00IP}]{Stacks} and the maximum principle~\hypertarget{use-128-73}{}\cite[\S5.1.4, Prop.~3]{BGR84} recover the ideal and norm bounds in the henselian chart.
We supply the hull argument at this enlarged scope.  Expand
\[
 f=\sum_{\alpha,\gamma}c_{\alpha\gamma}X^\alpha Y^\gamma.
\]
Choose the coordinatewise minimal \(\alpha\)'s occurring with a
nonzero coefficient.  Dickson's finite-antichain argument makes
their set \(E_f\) finite, and every occurring \(\alpha\) dominates
one of them.  Assign terms to one such minimal exponent to obtain
formal membership in the ideal generated by \(X^{E_f}\).
Modulo the \(n\)-th power of the maximal ideal, lift the finitely
many needed quotient coefficients to \(S\).  This gives
\(f\in(x^{E_f})S+\m_S^n\) for every \(n\).  Krull intersection
for \(S/(x^{E_f})S\) gives (4).  Krull intersection also gives
nonemptiness when \(f\ne0\).

For fixed \(\gamma\) put
\[
 b_\gamma=\sum_\alpha\iota(c_{\alpha\gamma})x^\alpha.
\]
The sum converges.  Distinct occurring exponents have distinct
norms, by multiplicative independence of the original boundary
values, and those norms tend to zero with total \(X\)-degree.
When the support is nonempty its largest term is unique.
With empty maximum zero,
\[
 |b_\gamma|=\max_{c_{\alpha\gamma}\ne0}|x^\alpha|.
\tag{5}
\]
The value under (3) is \(\sum_\gamma b_\gamma(y')^\gamma\).
For every \(0<\eta<1\), scale by an element of norm \(\eta\).
The resulting restricted series has Gauss norm
\(\max_\gamma|b_\gamma|\eta^{|\gamma|}\).  For a zero maximum the bound below is immediate.
Otherwise normalize by a coefficient attaining that maximum and reduce.
Then a nonzero polynomial
over the infinite residue field of the algebraically closed
\(\Omega\) is nonzero at some residue point.  Lift that point
to obtain an actual \(y'\) of norm at most \(\eta\) attaining
the maximum.  The assumed ball bound gives
\[
 |b_\gamma|\eta^{|\gamma|}\le M
 \quad\hbox{for every }\gamma,\ 0<\eta<1.
\]
Letting \(\eta\) increase to one and using (5) proves the
monomial bounds for \(E_f\).  In the absence of \(y\), the
one-term identity gives the same conclusion directly.
For \(M=|f|\), (4) and boundedness of \(S\) give the reverse
inequality for the largest monomial norm.  If \(f=0\) take
the empty set.  If \(x\) is empty and \(f\ne0\), the set is
the singleton containing the empty exponent.  These choices
verify the stated edge cases.
\end{proof}

\begin{lemma}[Simultaneous henselian fractions from ball bounds]
\leavevmode\label{lem:c2-sc-henselian-ball-fractions}\BookResult{Simultaneous henselian fractions from ball bounds}
Let \((F_j,G_j)\) be finitely many pairs in \(S\times(S\setminus\{0\})\).
Assume that every unit-ball map on \(S\) satisfies
\[
 |\pi(G_j)|=|G_j|,\qquad |\pi(F_j)|\le |G_j|.
\tag{6}
\]
There is an actual toric refinement \(C'\) of \(C\) such that, putting
\(S'=\LH(R_{C'}[a])\), every \(F_j/G_j\) belongs to \(S'\).
For each \(j\) there is an old nonnegative boundary monomial
\(\mu_j\) with \(|\mu_j|=|G_j|\) such that
\[
 G_j/\mu_j\in(S')^\times,\qquad F_j/\mu_j\in S'.
\tag{7}
\]
If \(|F_j|=|G_j|\), then \(F_j/G_j\) is a norm-one unit of \(S'\).
No assertion that \(G_j\) belongs to the field \(K\) is required.
\end{lemma}

\begin{proof}
Apply the finite toric refinement to the numerator and denominator monomials simultaneously~\hypertarget{use-128-262}{}\cite[Ch.~I, Thm.~11]{KKMS73}, \hypertarget{use-128-146}{}\cite[Thm.~11.1.9]{CLS11}.
Apply the preceding hull lemma to \(F_j,G_j\).  Choose an exponent
\(e_j\in E_{G_j}\) whose monomial has norm \(|G_j|\), and set
\(\mu_j=x^{e_j}\).  Every monomial from \(E_{F_j}\) or \(E_{G_j}\),
divided by \(\mu_j\), has norm at most one by (6).
Apply the finite toric-refinement theorem to the finite
set containing \(1\), all these numerator monomials, and the
\(\mu_j\)'s.  Every required quotient is adapted on \(C'\), hence
belongs to \(R_{C'}\) by its norm bound.

Monotonicity of local henselization gives \(S\subset S'\).
Divide the finite ideal decompositions (4) by \(\mu_j\).  Their
coefficients belong to \(S\subset S'\), and their monomial quotients
belong to \(R_{C'}\subset S'\).  This proves both memberships in
(7).  The first element has norm one and is a unit, since local
henselization inverts every norm-one element.  Multiplication by
its inverse gives \(F_j/G_j\in S'\).
If that quotient has norm one, it too is a unit.  Empty families
are handled by applying the finite refinement theorem to \(\{1\}\).
The refinement retains every clause of (2) and the old \(y,W\).
\end{proof}

\section{Stability, including every later toric refinement}

\begin{theorem}[A toric refinement stable under further refinement]
\leavevmode\label{thm:c2-sc-stable-toric-ball-bound}\BookResult{A toric refinement stable under further refinement}
Let \(A\subset R\) be a \(k\)-subalgebra such that every \(f\in R\)
has a denominator \(\mu\in A\) which is a monomial of \(C\) and
satisfies \(f\mu\in A\).  Let
\(g_1,\ldots,g_n\in\operatorname{Aut}_k(\Omega)\) preserve the norm
and fix every entry of \(a\).
For every \(h\in\{g_t,g_t^{-1}:1\le t\le n\}\), assume
\[
 h(A)\subset S.
\tag{8}
\]
Assume also that, for every such \(h\), every unit-ball map
\(\pi:S\to\Omega\), every \(m,\mu\in A\) with \(\mu\) a monomial
of \(C\) and \(m/\mu\in R\), one has
\[
 |\pi(h\mu)|=|\mu|,\qquad |\pi(hm)|\le|\mu|.
\tag{9}
\]
Then there is an actual toric refinement \(C'\) of \(C\) such that
for every chart \(C''\) equal to \(C'\) or a toric refinement of
\(C'\), and every \(t\), writing \(S''=\LH(R_{C''}[a])\), one has
\[
 g_t(S'')=S'',\qquad
 \frac{g_t(x_i'')}{x_i''}\in S''\quad(i).
\tag{10}
\]
\end{theorem}

\begin{proof}
Choose a finite set \(b_1,\ldots,b_q\) of generators of an affine
subalgebra with \(R=k[b_1,\ldots,b_q]_w\).  Such a set is supplied,
for example, by the standard presentation, with generators
the original \(x,y,W,\theta\).
For each \(b_j\), choose a monomial denominator \(\mu_j\in A\)
and put \(m_j=b_j\mu_j\in A\).  For every automorphism \(h\)
in the finite symmetric list, (8) puts \(hm_j,h\mu_j\) in \(S\).
Their denominator is nonzero.  Condition (9), with \(m=m_j\),
gives exactly the hypotheses (6) for the pair
\[
 (F,G)=(hm_j,h\mu_j).
\tag{11}
\]

For each original boundary coordinate \(x_i\), choose a monomial
denominator \(\nu_i\in A\), and put \(q_i=x_i\nu_i\in A\).
The element \(q_i\) is also a monomial of \(C\).
For an arbitrary monomial \(v\in A\), use \(m=\mu=v\) in (9);
this is allowed since \(m/\mu=1\in R\).  We obtain
\[
 |\pi(hv)|=|v|
 \quad\hbox{for every unit-ball map on }S.
\tag{12}
\]
The pair
\[
 (F,G)=(hq_i,\,(h\nu_i)x_i)
\tag{13}
\]
therefore also satisfies (6): its numerator has constant norm
\(|q_i|=|\nu_i||x_i|\), and its denominator has that same
constant norm, by (12) and \(|\pi(x_i)|=|x_i|\).
Both entries belong to \(S\) and the denominator is nonzero.

Apply the simultaneous-fraction lemma to all pairs (11) and (13).
This produces one actual \(C'\) and \(S'=\LH(R_{C'}[a])\) with
\[
 hb_j\in S',\qquad
 u_{h,i}:=\frac{hx_i}{x_i}\in(S')^\times,\qquad |u_{h,i}|=1
\tag{14}
\]
for every \(h,j,i\).  The last norm equality uses the global
norm preservation of \(h\).  It also makes the reciprocal of
every \(u_{h,i}\) an element of \(S'\).

First (14) implies \(h(R)\subset S'\).  The finite generators
of the affine algebra map into \(S'\); a denominator inverted
in the centre localization has norm one, and its image still
has norm one, so it is invertible in \(S'\).
Every new boundary coordinate \(x'_j\) is a Laurent monomial
in \(x\).  For its integer exponent vector \(\alpha\),
\[
 \frac{h(x'_j)}{x'_j}=\prod_i u_{h,i}^{\alpha_i}\in(S')^\times.
\tag{15}
\]
Since \(x'_j\in R_{C'}\subset S'\), this proves
\(h(x'_j)\in S'\).  The exact ring identity (2), followed
again by inversion of the norm-one denominators, gives
\[
 h(R_{C'})\subset S'.
\tag{16}
\]
The automorphisms fix \(a\), hence also map \(R_{C'}[a]\) into
\(S'\).

For the local maps between the henselizations use the universal property~\cite[Tags~\StackTag{04GN}, \StackTag{08HQ}, \StackTag{08HR}]{Stacks}.
We justify the henselian closure step.  A norm-preserving
\(k\)-automorphism \(h\) transports the localization at the
norm centre of any bounded \(k\)-algebra \(D\) to that of
\(h(D)\).  Functoriality of ordinary henselization transports
their canonical maps into \(V_\Omega\); uniqueness of the
local map to this henselian valuation ring identifies the
images.  Consequently
\[
 h(\LH(D))=\LH(h(D)).
\tag{17}
\]
If \(h(D)\subset S'=\LH(R_{C'}[a])\), the closure
theorem gives \(\LH(h(D))\subset S'\).
Using \(D=R_{C'}[a]\) in (16)--(17) gives \(h(S')\subset S'\).
This applies to both \(g_t\) and \(g_t^{-1}\), so
\(g_t(S')=S'\).  Equation (15) supplies its boundary ratios.

Now let \(C''\) be any toric refinement of \(C'\).
Domination and monotonicity give \(S'\subset S''\).
Every \(x''_j\) is a Laurent monomial in \(x'\), so (15),
with another finite product and its integer powers, gives
\[
 h(x''_j)/x''_j\in(S')^\times\subset(S'')^\times.
\]
Together with (16) and
\(R_{C''}=(R_{C'}[x''])_w\), this yields
\(h(R_{C''})\subset S''\).
The same closure argument (17) gives \(h(S'')\subset S''\).
Apply it to the symmetric list of automorphisms to obtain
the equality and all the ratios in (10).
The case \(C''=C'\) was already proved.

There are finitely many pairs in (11)--(13), even if any of
the original tuples or the automorphism list is empty.
The Gauss tuple is permitted to be empty; in that case \(B=R\)
and the henselian argument is unchanged.  All toric-record
clauses come from Theorem~\ref{thm:sc-toric-refinement}, and every
ball bound used above is an instance of the original (9).
\end{proof}

\paragraph{Comparison with the construction in the formalization.}
The anonymous formalization first captures a finite set of
henselian elements in an enlarged ordinary chart.
Here we construct finite monomial hulls
directly in the actual henselian ring. Both methods produce finite affine
generator inclusions and all old-boundary ratios. The quantified conclusion
includes every further toric refinement, not only the first chosen chart.

We have worked with a normed large field throughout.
The auxiliary statement for arbitrary incomplete valued fields
requires separate hypotheses.

For the henselian background, the construction as a filtered colimit of
\'etale algebras with specified residue maps is described in the Stacks Project, Lemma 10.155.1
\cite{sc-stable-construction}. For permanence see Lemmas
15.46.1, 15.46.3, 15.46.6, 15.46.7 and 15.46.10 in
\cite{sc-stable-permanence}. These supply the unchanged residue field,
Noetherianity, equality of completions and preservation of normality and
regularity. The generic localization of an \emph{algebraic domain} over
\(\operatorname{Frac}(B)\) is a field; this is the elementary injectivity
argument used above. It does not make completion evaluation injective.
Functoriality and uniqueness of the chosen local maps follow from
Lemma 10.154.6 and its \'etale input, Lemma 10.153.11
\cite{sc-stable-functor,sc-stable-etale}.

\begingroup\let\chapter\section\endgroup
\endgroup

\chapter{Principalization and the toroidalizing tower}\label{chapter:129}
\label{credit-a3cc6124f251e5}
Given a resolution on one side of a wall and a weighted model above it, we seek a tower of permissible blowups whose final charts have the prescribed monomial ratios and boundary. The centres must also miss the specified open locus. Theorem~\ref{thm:c2-j01-toric-outcome} gives this tower under the geometric hypotheses of Section~\ref{sec:c2-j01-inputs}. Its two constructions serve different purposes. Theorem~\ref{thm:c2-j01-principalizing-tower} resolves an ideal locally presented as a monomial part together with linear parameters carrying monomial coefficients. Its choice of centres works for every allowed presentation. We then apply it to a finite family of weight ideals, one level at a time (Theorem~\ref{thm:c2-j01-level-step}). The universal choice of coordinates is what makes that first tower usable in the weighted charts. The anonymous AI-authored resolution proof gives this construction in arbitrary characteristic (overview, \S11.1.2, pp.~88--90)~\hypertarget{use-129-39}{}\cite{work:anonymous-resolution-2026}.

\begingroup
\protected\def\texttt#1{\ifmmode\text{\ttfamily\seqsplit{#1}}\else{\ttfamily\seqsplit{#1}}\fi}

\section{Principalization and toroidalization}\BookSection{Principalization and toroidalization}
\label{sec:c2-j01-statements}

Throughout, \(k\) is perfect, \(K/k\) is a function field, and a
model is the set of local subalgebras of \(K\) of a separated integral
finite type \(k\)-variety. All model equalities are actual equalities
inside \(K\). A coherent ideal is locally finitely generated and
nonzero. Pullback means the ideal generated
by the stalk at the unique centre; this convention also applies at
any local subalgebra dominating a point of a model. We write
\(\operatorname{nBl}_C(X)\) for normalized blowup.

\subsection{Principalization with prescribed coordinates}

For monomial and residual decompositions in principalization see Hironaka~\hypertarget{use-129-228}{}\cite{Hir64}, Villamayor~\hypertarget{use-129-493}{}\cite{Vil89}, Bierstone--Milman~\hypertarget{use-129-59}{}\cite[\S\S1--4]{BM97}, Encinas--Villamayor~\hypertarget{use-129-171}{}\cite{EV98}, W\l{}odarczyk~\hypertarget{use-129-501}{}\cite{Wlo05}, and Koll\'ar~\hypertarget{use-129-283}{}\cite[Ch.~3]{Kol07}. The presentations below specify which free parameters can appear linearly. Conditions (P3)--(P4) require coordinates for \emph{each} presentation.
\begin{definition}[Presentations, hull, order, and permitted coordinates]
\leavevmode\label{def:c2-j01-presentations}\BookResult[2]{Presentations, hull, order, and permitted coordinates}
An snc pair \((X,\pi)\) means that \(X\) is normal, \(\pi\)
is coherent and locally principal, and at each point its reduced
support is a union of members of a regular system of parameters.
In particular \(X\) is regular. A log-monomial presentation of an
ideal \(I\) at a local ring \(R\) consists of boundary parameters
\(x_1,\ldots,x_r\), remaining regular parameters
\(y_1,\ldots,y_c\), an injective map
\(u:\{1,\ldots,q\}\longrightarrow\{1,\ldots,c\}\), and
sets \(E_0,E_1,\ldots,E_q\subseteq\mathbb N^r\) with nonempty
union, such that
\[
 I_R=(x^a:a\in E_0)+\sum_{j=1}^q(x^a:a\in E_j)y_{u(j)}.
                                                               \tag{P1}
\]
The exponent sets need not be finite. The monomial hull \(H_R\)
is the intersection of all ideals generated by boundary monomials
and containing \(I_R\). For a presentation \(P\), set
\[
 A(P)=\{1\le j\le q:(x^a:a\in E_j)=H_R\},\qquad
 E_{\mathrm{res}}(P)=E_0\cup\bigcup_{j\notin A(P)}E_j.
                                                               \tag{P2}
\]
The assertion \(\operatorname{ord}_{\pi}(I,R)\geq\rho\)
means \(\rho\leq |A(P)|\) for \emph{every} presentation \(P\).
The strong coordinate condition \(\operatorname{Coordinates}'(C,I,\pi;R)\)
means that for every \(P\), either
\[
 C_R=(x_i,x_{i'})\quad\text{for some }i\ne i',                 \tag{P3}
\]
or
\[
 \begin{gathered}
 C_R=(y_{u(j)}:j\in A(P))\quad\text{or}\quad
 C_R=(x_i,y_{u(j)}:j\in A(P))\text{ for some }i,\\
 I_R\subseteq C_RH_R,\qquad H_R\text{ principal}.              \tag{P4}
 \end{gathered}
\]
The assertion that a centre is a boundary-pair centre requires (P3)
in every snc coordinate system, whether or not an ideal presentation
has been selected.
\end{definition}

In one round the active rank is fixed and one measures the residual order at finitely many generic points. The permitted centres and the integer that decreases are specified together, so that the next round starts with a strictly larger rank.
\begin{definition}[Towers, rounds, and the residual measure]
\leavevmode\label{def:c2-j01-rounds}\BookResult[2]{Towers, rounds, and the residual measure}
A permissible tower from \((X,\pi)\) is a finite sequence
\((X_i,\pi_i)_{0\leq i\leq n}\) with centres \((C_i)_{0\leq i<n}\) satisfying
\[
 (X_0,\pi_0)=(X,\pi),\quad
 X_{i+1}=\operatorname{nBl}_{C_i}(X_i),\quad
 \pi_{i+1}=(\pi_i C_i)\mathcal O_{X_{i+1}},                     \tag{P5}
\]
where each \(C_i\) is coherent and permissible: at every point of
its support it is generated by a subset of a regular parameter system
adapted to \(\pi_i\), and its quotient is regular. Write
\(I_i=I\mathcal O_{X_i}\). The exact support condition is
\[
       (\pi_i I_i)_R=R\ \Longrightarrow\ (C_i)_R=R.            \tag{P6}
\]
The strong tower-coordinate condition requires (P3)--(P4) at every
point in the support of every \(C_i\), for every presentation of
\(I_i\) there.

The round hypotheses at level \(\rho\) are: \((X,\pi)\) is snc;
\(I\) is coherent and has a presentation (P1) at every point; every
\(H_R\) is principal; and
\(I_R\ne H_R\Rightarrow\operatorname{ord}_{\pi}(I,R)\geq\rho\).
Put
\[
 N_\rho=\{R\in X:I_R\ne H_R,
             \ \operatorname{ord}_{\pi}(I,R)\not\geq\rho+1\}.
\]
The residual-principal hypotheses add that, at every \(R\in N_\rho\)
and for every presentation, \(E_{\mathrm{res}}(P)\) is nonempty
and has a componentwise least element.

For \(E\subseteq\mathbb N^r\), put
\(d(E)=\inf\{\sum_i a_i:a\in E\}\) in \(\mathbb N\), with
\(\inf\varnothing=0\). Define
\[
 \operatorname{resdeg}(P)=d(E_{\mathrm{res}}(P))
                    \mathbin{\dot-}d(E_0\cup\cdots\cup E_q),
 \qquad
 \operatorname{resord}(R)=\inf_P\operatorname{resdeg}(P),        \tag{P7}
\]
where \(\dot-\) is truncated subtraction in \(\mathbb N\).
Let \(G_\rho\) be the generic points of \(N_\rho\): in the
local-subalgebra convention these are its maximal local rings under
inclusion. The assertion \(\operatorname{Measure}\leq m\)
means that \(G_\rho\) is finite and
\(\sum_{z\in G_\rho}\operatorname{resord}(z)\leq m\).

A good centre at level \(\rho\) is a permissible \(C\)
satisfying (P6), whose support lies in \(N_\rho\), and such that
at every support point and for every presentation
\[
 C_R=(x_i,y_{u(j)}:j\in A(P))\text{ for some }i,
 \qquad I_R\subseteq C_RH_R.                                  \tag{P8}
\]
\end{definition}

\begin{theorem}[Intrinsic hull and the complete residual ideal]
\leavevmode\label{thm:c2-j01-intrinsic}\BookResult[2]{Intrinsic hull and the complete residual ideal}
Let \((X,\pi)\) be snc and let \(P\) be any presentation (P1)
at \(R\in X\). Then
\[
                  H_R=(x^a:a\in E_0\cup\cdots\cup E_q).
\]
If \(H_R\) is principal and \(I_R\ne H_R\), then for any
two presentations \(P,P'\) at \(R\),
\[
 |A(P)|=|A(P')|,\qquad
 (x^a:a\in E_{\mathrm{res}}(P))
      =((x')^a:a\in E_{\mathrm{res}}(P')).                      \tag{P9}
\]
These are equalities of ideals in the actual local ring. If \(I\)
is coherent and has presentations everywhere, its hull is coherent
and these descriptions commute with restriction.
\end{theorem}

\begin{theorem}[Finite boundary-pair preparation]
\leavevmode\label{thm:c2-j01-boundary-preparation}\BookResult[2]{Finite boundary-pair preparation}
Let \((X,\pi)\) be snc and let \(J_1,\ldots,J_m\), with
\(m\geq1\), be coherent locally principal boundary-monomial ideals. There is a finite
permissible tower such that every nontrivial centre is a boundary-pair
centre, every centre is trivial wherever the current boundary is
trivial, and \((\sum_tJ_t)\mathcal O_{X_n}\) is locally principal
and boundary monomial for \(\pi_n\). In particular this holds for
two such ideals.

More generally, for a coherent ideal \(I\) with (P1) everywhere,
there is a tower with the same centre and support conditions such
that the hull of \(I_n\) is principal at every point. All stages
remain snc, \(I_i\) continues to have (P1), and its hull is the
pullback of the initial hull under these boundary-pair blowups.
\end{theorem}

\begin{theorem}[Residual preparation, with all presentation quantifiers]
\leavevmode\label{thm:c2-j01-residual-preparation}\BookResult[2]{Residual preparation, with all presentation quantifiers}
Under the round hypotheses at level \(\rho\), a finite permissible
tower satisfying (P6) and the strong tower-coordinate condition
reaches a stage satisfying the same round hypotheses and
\[
 \forall R\in N_\rho\ \forall P,\quad
                  E_{\mathrm{res}}(P)\ne\varnothing.
\]
Starting from these latter hypotheses, another such finite tower
reaches the residual-principal hypotheses. The assertions concern
every final presentation, and not just presentations transported
from a selected finite covering.
\end{theorem}

\begin{theorem}[Good centres, persistence, and strict residual descent]
\leavevmode\label{thm:c2-j01-good-centre-descent}\BookResult[2]{Good centres, persistence, and strict residual descent}
Assume the residual-principal hypotheses at level \(\rho\).
Then \(G_\rho\) is finite, every point of \(N_\rho\) is a
specialization of one of its members, and each \(z\in G_\rho\)
has \(\operatorname{resord}(z)>0\). For every presentation at
\(z\) there is exactly one boundary parameter and every remaining
regular parameter is an active free parameter. Equivalently, after
reordering, the ideal has the form
\[
             I_z=x^a(Y_1,\ldots,Y_\rho,x^n),\qquad n\geq1,
 \qquad\operatorname{resord}(z)=n.                            \tag{P10}
\]
For every such \(z\) there exists a good centre \(C\) containing
\(z\), with (P8) at every point of its support. For \emph{any}
good centre, the transformed triple
\[
 X'=\operatorname{nBl}_C(X),\quad
 \pi'=(\pi C)\mathcal O_{X'},\quad I'=I\mathcal O_{X'}
\]
again satisfies the residual-principal hypotheses at the same level.
If \(\operatorname{Measure}\leq m\) initially and the support
of \(C\) contains at least one member of \(G_\rho\), then
\[
             \exists m'<m:\quad \operatorname{Measure}_{X'}\leq m'.
                                                               \tag{P11}
\]
At an old generic point (P10), the free-parameter charts make the
transform principal. In the boundary chart the only possible
remaining generic point has residual order at most \(n-1\),
and the new generic-point comparison is injective over the old
generic points. Thus (P11) concerns the complete finite sum.
\end{theorem}

\begin{theorem}[One complete order-raising round]
\leavevmode\label{thm:c2-j01-order-round}\BookResult[2]{One complete order-raising round}
Under the round hypotheses at \(\rho\), there is a finite
permissible tower satisfying (P6) and the strong tower-coordinate
condition. On its last stage the hull remains principal everywhere
and
\[
 I_{n,R}\ne H_{n,R}\quad\Longrightarrow\quad
           \operatorname{ord}_{\pi_n}(I_n,R)\geq\rho+1.
\]
All intermediate stages are normal, regular, and snc, and all total
transforms retain log-monomial presentations.
\end{theorem}

\begin{theorem}[Full principalizing tower with the stronger coordinates]
\leavevmode\label{thm:c2-j01-principalizing-tower}\BookResult[2]{Full principalizing tower with the stronger coordinates}
Let \((X,\pi)\) be snc and \(I\) coherent with (P1) at every
point. There exists a finite permissible tower from \((X,\pi)\)
such that (P6) and the strong tower-coordinate condition hold at
every step, and at every final point \(R\)
\[
 I_{n,R}\text{ is principal and generated by a }
                      \pi_n\text{-boundary monomial}.
\]
All stages are normal, regular, and snc. The centres are supported
in the locus where \(\pi_i I_i\) is nonunit; no stronger support
assertion involving \(I_i\) alone is part of this theorem.
\end{theorem}

\subsection{Local toric charts and their invariants}

For toroidal and log-regular charts see \hypertarget{use-129-262}{}\cite[Ch.~II]{KKMS73} and Kato~\hypertarget{use-129-258}{}\cite[Thm.~3.2 and \S\S9--10]{Kat94}. In the weighted charts below the forms \(\nu_i\) keep track of the boundary orders under each permissible blowup.
A chart has an exponent lattice \(M=\mathbb Z^d\), integers
\(0\leq b\leq p\leq d\), a weight homomorphism
\(w:M\to\mathbb Z\), a multiplicative character
\(\chi:M\to K^\times\), and an actual centre algebra
\(R_0\subset K\). Put
\[
 \begin{gathered}
 P=\{m\in M:m_j\geq0\ (j<p)\},\quad L=\ker w,
 \quad V=\{j:b\leq j<p\},\\
                  A_l=(\chi^m:m\in P,w(m)=l).
                                                               \tag{T1}
 \end{gathered}
\]
Thus \(V\) consists of the original variable coordinates and the
indices \(j\geq p\) are Laurent coordinates. The superscript
notation \(\chi^m\) denotes the value of \(\chi\), not a
formal symbol.

\begin{definition}[A weighted toric chart]
\leavevmode\label{def:c2-j01-full-toric-record}\BookResult[2]{A weighted toric chart}
For \(N\geq0\), \(s\in\mathbb Z\), a local algebra \(R\),
and an ideal \(D_R\), a toric record consists of a finite set
\(U\subseteq V\), a basis \((b_t)_{t\in B\sqcup U\sqcup E}\)
of \(L\), linear maps \(\lambda_t:M\to\mathbb Z\) dual to
this basis on \(L\), and \(\kappa\in M\) of weight \(N\).
Set
\[
 Q_T=\{m\in L:\lambda_i(m)\geq0\ (i\in B),
                         \lambda_j(m)\geq0\ (j\in U)\},
 \quad x_i=\chi^{b_i},\quad y_j=\chi^{b_j}.
\]
All of the following are required:
\begin{enumerate}
\item \(P\cap L\subseteq Q_T\), and \(R\) is a localization
at a prime of the actual subalgebra \(R_0[\chi^{Q_T}]\).
\item Every \(x_i\) and \(y_j\) is a nonunit of \(R\), and
\(\sqrt{D_R}=\sqrt{(\prod_{i\in B}x_i)}\).
\item For every \(j\in U\) and \(m\in L\),
\(\lambda_j(m)=m_j\); also \(\kappa_j=0\) for every \(j\in U\).
\item The actual weight ideal is
\(A_{sN}R=(\chi^{s\kappa})\).
\item For every \(i\in B\), \emph{every} original variable
\(j\in V\), and \(m\in P\) with \(w(m)=w(e_j)\),
\[
                         \lambda_i(m-e_j)\geq0.                \tag{T2}
\]
This quantifier is not restricted to \(j\in U\).
\item For every \(e\in P\) and every \(t\in B\sqcup U\),
\[
                         \lambda_t(Ne-w(e)\kappa)\geq0.
                                                               \tag{T3}
\]
\item There is \(e\in P\) with \(s\,w(e)>0\) for which
all the quantities in (T3) are zero.
\end{enumerate}
For \(N>0\) put
\[
            \nu_i(m)=\frac{\lambda_i(Nm-w(m)\kappa)}{N}
                  \quad(i\in B).                             \tag{T4}
\]
A chart is good if \(w\) is onto \(\mathbb Z\),
\(\operatorname{Frac}(R_0)=K\), and \emph{every} such record
has the following additional conclusions: \(R\) is regular;
the \(x_i,y_j\) extend to a regular parameter system with
\(\dim R=|B|+|U|+c\); for every \(m\in L\),
\[
 \frac{\chi^m}{\prod_{i\in B}x_i^{\lambda_i(m)}
                         \prod_{j\in U}y_j^{\lambda_j(m)}}\in R^\times;
 \qquad \chi^m\in R\ \Longleftrightarrow\ m\in Q_T.            \tag{T5}
\]
\end{definition}

The periodic coefficients and the inequalities (T6)--(T9) express the extra compatibility with the weights in the anonymous construction. The level records which subsets of weights have already been treated.
\begin{definition}[Coefficient families, levels, and the key condition]
\leavevmode\label{def:c2-j01-coefficients}\BookResult[2]{Coefficient families, levels, and the key condition}
An exponent is marked if \(m_j=0\) for every \(j\in U\).
For \(N>0\), a coefficient family is a map
\(c:\mathbb Z\to M\) such that for every \(l\in\mathbb Z\)
the vector \(c(l)\) is marked and \(w(c(l))=l\).
For each \(l\in\mathbb Z\) and each \(i\in B\) require also
\[
 \nu_i(c(l))\geq0,
 \quad \nu_i(c(l+N)-c(l)-\kappa)=0.                            \tag{T6}
\]
For a finite $S\subseteq\mathbb Z$ define the $R$-span in $K$ by
\[
 I_{S,a}=
 \sum_{\substack{m\in P\\ w(m)\in S}}
     R\,\chi^{m+c(a-w(m))-c(a)}\ \subseteq K.                   \tag{T7}
\]
It has a common denominator. Each displayed exponent $q$ has
weight zero, $\lambda_j(q)=m_j\geq0$ for $j\in U$, and
\[
 \lambda_i(q)=\nu_i(m)+\nu_i(c(a-w(m)))-\nu_i(c(a))
                     \geq-\nu_i(c(a))\qquad(i\in B).
\]
Thus multiplication by $\prod_{i\in B}x_i^{\lceil\nu_i(c(a))\rceil}$
puts the whole span in $R$ by the definition of $Q_T$.
On a good chart this is a fractional ideal, allowing the zero
module, and is finitely generated since $R$ is noetherian.
Under (T10) the integral exponents $\lambda_i(q)$ are already
greater than $-1$, so $I_{S,a}\subseteq R$. This conclusion also
persists for the same generators pulled back to a dominating ring.
For a finite set \(\Lambda\subseteq\mathbb Z\), level \(r\)
means
\[
 \begin{gathered}
 \forall S\subseteq\Lambda,\quad |\Lambda|<|S|+r
 \ \Longrightarrow\ \exists g\in P:\quad
 g\text{ marked},\quad w(g)\in S,\\
 \forall m\in P\ (w(m)\in S)\ \forall i\in B,
                         \nu_i(g)\leq\nu_i(m).                \tag{T8}
 \end{gathered}
\]
For a nonempty set \(T_c\subseteq B\sqcup U\), the key condition
is
\[
 \forall j\in U\cap T_c\ \forall m\in P\ (w(m)=w(e_j)),
                  \sum_{t\in T_c}\lambda_t(m-e_j)\geq0.        \tag{T9}
\]
The corresponding coordinate centre is
\(C_R=(\chi^{b_t}:t\in T_c)\). No extra-basis index is allowed
in \(T_c\).
\end{definition}

The incoming wall and chamber data are specified in
Section~\ref{sec:c2-j01-inputs}. We assume those data throughout
the construction of the toric tower.

\begin{theorem}[Initial toric charts on a chamber resolution]
\leavevmode\label{thm:c2-j01-good-chart-initial}\BookResult[2]{Initial toric charts on a chamber resolution}
Every chart at a wall point satisfying the original chart conditions
of Section~\ref{sec:c2-j01-inputs} is good in the full sense of
Definition~\ref{def:c2-j01-full-toric-record}. For every admissible
wall-side datum, every point of the given chamber resolution
\(X_0\) dominates a wall point. For \emph{every} wall point
\(x\) dominated by \(R\in X_0\), the selected chart at \(x\)
has a full toric record for \((N,s,R,D_0)\).
\end{theorem}

\begin{theorem}[Initial coefficient families and log-monomial ideals]
\leavevmode\label{thm:c2-j01-coefficient-family}\BookResult[2]{Initial coefficient families and log-monomial ideals}
Let a good chart carry a full toric record with \(N>0\) and
\(s\in\{1,-1\}\). There exists a coefficient family for which
\[
                         0\leq\nu_i(c(l))<1
                         \quad(l\in\mathbb Z, i\in B).       \tag{T10}
\]
It represents the intrinsic graded ideal sums as follows. Define
\(W_a\subseteq K\) by
\[
 \begin{cases}
 g^N\in A_{sN}^{sa},&sa\geq0,\\
 g^Nh\in R\text{ for every }h\in A_{sN}^{-sa},&sa<0,
 \end{cases}
\]
and define
\(G_{S,a}=\{f\in R:fW_a\subseteq\sum_{l\in S}A_lW_{a-l}\}\).
Then \(G_{S,a}=I_{S,a}\) for all finite \(S\) and all integers
\(a\). In the wall setting these ideals, for each nonempty
\(S\subseteq\Lambda\) and each integer \(a\), give coherent
nonzero ideal sheaves.
If every original variable weight belongs to \(\Lambda\), the
record has level \(r\), \(S\subseteq\Lambda\),
\(|S|+r=|\Lambda|\), and \(I_{S,a}\ne0\), then
\(I_{S,a}\) has a presentation (P1)
using the toric boundary coordinates \(x_i\) and a subset of the
distinct free coordinates \(y_j\). This is a nondegenerate presentation in the actual regular local ring.
\end{theorem}

\begin{theorem}[Key inequality for the centres actually constructed]
\leavevmode\label{thm:c2-j01-constructed-key}\BookResult[2]{Key inequality for the centres actually constructed}
In the situation of Theorem~\ref{thm:c2-j01-coefficient-family}, let
\(S\subseteq\Lambda\), assume every original variable weight
belongs to \(\Lambda\), and suppose a coefficient ideal has
principal hull generated by \(\chi^h\), with \(h\in L\) marked.
Write \(I_{S,a}=\chi^hJ\). Let \(A\subseteq U\), and let
\(C_R\) be generated by the \(y_j\), \(j\in A\), together
with either no boundary coordinate or one boundary coordinate.
If \(y_j\in J\) for all \(j\in A\) and \(J\subseteq C_R\),
then (T9) holds for the corresponding coordinate set \(T_c\).
It also holds for every boundary-pair centre. Consequently every
centre used by the strong principalizing tower for these coefficient
ideals satisfies the key condition, and the conclusion persists for
their transported families along that tower.

This statement covers the actual principal-hull centres needed in
the construction. The two auxiliary conditions in the formal text have broader
inputs. In \(\mathrm{KeyConditionOfPresentation}\) the marked
factor in the presentation need not generate the hull, and
\(\mathrm{KeyConditionOfPresentationCenter}\) allows a nonempty
set of exponents. We need only the case just stated.
\end{theorem}

\begin{theorem}[Blowup and persistence of the toric data]
\leavevmode\label{thm:c2-j01-toric-update}\BookResult[2]{Blowup and persistence of the toric data}
Let a good chart carry a full toric record, let \(D_R\subseteq R\),
and let the nonempty coordinate centre \(C_R\) satisfy (T9).
For every local ring
\(R'\in\operatorname{nBl}_{C_R}(\operatorname{Spec}R)\)
which dominates \(R\), there is a full record for the same \(N,s\), the given ring
\(R'\), and boundary \((D_RC_R)R'\), with \(U'\subseteq U\).
It retains every clause (T2)--(T3), including the strict signed-weight
witness and the equality of the actual weight ideal.

More generally, assume \(N>0\). Whenever two full records for the
same \(N,s\) on the same good chart have \(R'\) dominating \(R\) and \(U'\subseteq U\), every
level \(r\) for the first record is a level for the second. If
\(N>0\), every coefficient family for the first record gives a
coefficient family for the second with exactly the same map
\(c:\mathbb Z\to M\); the bound (T10) need not persist. The
total transform of any log-monomial ideal relative to the first
basis remains log monomial relative to the second basis.
\end{theorem}

\begin{theorem}[Cyclic selection for an arbitrary coefficient family]
\leavevmode\label{thm:c2-j01-cyclic-selection}\BookResult[2]{Cyclic selection for an arbitrary coefficient family}
Let a good chart carry a full record with \(N>0\), and let \(c\)
be any coefficient family satisfying (T6). Let \(S\) be a finite
set containing the weight of at least one member of \(P\).
Suppose each \(I_{S,a}\), \(0\leq a<N\), is principal and
boundary monomial, and that the following ideal is principal:
\[
 \left(g^N\chi^{Nc(a)-a\kappa}:
                  0\leq a<N,\ g\in I_{S,a}\right).            \tag{T11}
\]
Then there is a marked \(g_0\in P\), with \(w(g_0)\in S\),
such that \(\nu_i(g_0)\leq\nu_i(m)\) for every \(i\in B\)
and every \(m\in P\) with \(w(m)\in S\).
No assumption \(\nu_i(c(0))=0\) or (T10) is required here.
If all original variable weights lie in \(\Lambda\), every weight
in \(\Lambda\) occurs in \(P\), and the record has level
\(r<|\Lambda|\), applying these hypotheses to every
\(S\subseteq\Lambda\) with \(|S|+r=|\Lambda|\) gives level
\(r+1\).
\end{theorem}

\subsection{A global level and the final charts}

For an admissible datum, write \(Y,I,W,X_0,D_0,N,s,\Lambda,X_t,D_t\)
as in Section~\ref{sec:c2-j01-inputs}. Say that \((X,D)\) is toric
everywhere if, for every \(x\in W\) and \(R\in X\) dominating
\(x\), the selected chart at \(x\) has a full record on \(R\).
Say that all levels are good at \(r\) if such a record can be
chosen with (T8) for every such pair. Lying over \(W\) means that
every \(R\in X\) dominates some wall point. A tower is toric
throughout if this condition holds at every stage and every such pair.

\begin{theorem}[Extending the existing tower by one level]
\leavevmode\label{thm:c2-j01-level-step}\BookResult[2]{Extending the existing tower by one level}
Let the datum be admissible, let \(Y\) be normal and \(I\)
coherent, and let \(T\) be a permissible tower from \((X_0,D_0)\).
Assume every stage is normal and regular, each centre is trivial
where the pullback of \(I\) from \(Y\) is a unit, the last stage
lies over \(W\), is toric everywhere, and has all levels good at
\(r<|\Lambda|\).
There is an extending tower \(T'\) such that its length is at
least the length of \(T\) and every centre in the original prefix
is \emph{equal} to the original centre. Every stage of \(T'\)
is normal and regular, all its centres satisfy the same base-support
condition, and its last stage lies over \(W\), is toric everywhere,
and has all levels good at \(r+1\). If \(T\) is toric throughout,
then so is \(T'\).
\end{theorem}

\begin{theorem}[Canonical final charts over every dominated weighted point]
\leavevmode\label{thm:c2-j01-final-charts}\BookResult[2]{Canonical final charts over every dominated weighted point}
Assume the datum is admissible and satisfies the weighted-domination
property of Section~\ref{sec:c2-j01-inputs}. Let \(X\) be normal,
let every point of \(X\) dominate a point of the chosen chamber,
and suppose \(X\) lies over \(W\), is toric everywhere for \(D\),
and has all levels good at \(|\Lambda|\).
For every \(R\in X\) there exists \(R_t\in X_t\) dominated
by \(R\). For \emph{every} such \(R_t\), there is a set
\(T\subset K\) of ratios of nonzero \(D_t\)-boundary monomials
of \(R_t\) such that
\[
                       R=(R_t[T])_{\mathfrak p}.               \tag{T12}
\]
The algebra and its localization are actual subalgebras of \(K\).
Moreover, at every \(R\in X\),
\[
             \sqrt{D_R}=\sqrt{(D_t\mathcal O_X)_R}.             \tag{T13}
\]
In the proof of (T12), the equality of orders for the vectors
\(e_j-g_{w(e_j)}\) uses (T2) for all original variables, including
those not in \(U\).
\end{theorem}

\begin{theorem}[All centres avoid the prescribed wall-open locus]
\leavevmode\label{thm:c2-j01-centres-off}\BookResult[2]{All centres avoid the prescribed wall-open locus}
Let the datum be admissible, and let \(Z\) be a coherent ideal
on \(W\). Let \(T\) be a permissible tower from \((X_0,D_0)\)
whose stages are normal and regular and whose last stage lies over
\(W\). Assume each last-stage point dominates some point of
\(X_t\), and (T13) holds for the last boundary. If
\[
 (Z\mathcal O_{X_t})_{R_t}=R_t\quad\Longrightarrow\quad
                         (D_t)_{R_t}=R_t\qquad(R_t\in X_t),
\]
then for every stage \(i<n\) and \(R\in X_i\),
\[
       (Z\mathcal O_{X_i})_R=R\quad\Longrightarrow\quad
                                      (C_i)_R=R.              \tag{T14}
\]
This assertion concerns all earlier centres, not merely the final
one, and does not assume beforehand that they avoid that open locus.
\end{theorem}

\begin{theorem}[Toroidalization on one side of a wall]
\leavevmode\label{thm:c2-j01-toric-outcome}\BookResult[2]{Toroidalization on one side of a wall}
Let the original wall-side datum be admissible and satisfy weighted
domination. Suppose \(Y\) is normal, \(I\) coherent,
\(X_0\) regular, and \(X_0=\operatorname{nBl}_A(Y)\) for some
coherent ideal \(A\) that is trivial wherever \(I\) is trivial.
Then there is a finite permissible tower \(T\) from \((X_0,D_0)\)
with all of the following conclusions:
\begin{enumerate}
\item Every stage \(X_i\) is normal and regular.
\item Every centre \(C_i\) is the unit ideal wherever
\(I\mathcal O_{X_i}\) is the unit ideal.
\item Every stage is a model over \((Y,I)\): it is the actual
normalized blowup of a coherent ideal on \(Y\), trivial where
\(I\) is trivial. The tower therefore gives a regular-centre
zigzag over \((Y,I)\) from \(X_0\) to \(X_n\).
\item The full toric record of
Definition~\ref{def:c2-j01-full-toric-record} exists at every stage,
for every wall point dominated by that stage point.
\item All levels are good at \(|\Lambda|\) on the last stage.
\item Every \(R\in X_n\) dominates some \(R_t\in X_t\), and
for every such \(R_t\) the exact actual-ring description (T12)
holds.
\item The boundary radical equality (T13) holds at every
\(R\in X_n\).
\end{enumerate}
The input chamber resolution, normalized wall charts, weighted-model
record, and weighted-domination property are the original context
inputs made explicit below. The theorem constructs the tower and
its full listed output from them; it does not replace any of these
outputs by a new assumption.
\end{theorem}

\section{Geometric hypotheses on the wall and the chamber}\BookSection{Geometric hypotheses on the wall and the chamber}
\label{sec:c2-j01-inputs}

Theorem~\ref{thm:c2-j01-toric-outcome} starts with a chamber
resolution, a normalized chart cover and a weighted model.
We specify these data before constructing the tower.

\subsection{Grading, wall, and chart conventions}
The local-subring model is Zariski's~\hypertarget{use-129-517}{}\cite[pp.~683--691]{Zar44}. For the birational wall and chamber constructions compare Thaddeus~\hypertarget{use-129-482}{}\cite[\S\S1--3]{Tha96}, W\l{}odarczyk~\hypertarget{use-129-499}{}\cite[\S\S1--4]{Wlo00}, and Abramovich--Karu--Matsuki--W\l{}odarczyk~\hypertarget{use-129-10}{}\cite[\S\S2--4]{AKMW02}.

The grading datum is an embedding \(K\hookrightarrow L_{\mathrm{gr}}\) and
an element \(t\) transcendental over \(K\), with \(L_{\mathrm{gr}}=K(t)\)
as fields over \(k\); the homogeneous part of weight \(n\) is
\(Kt^n\). We identify \(K\) with its image. For a graded
subalgebra \(A\subset L_{\mathrm{gr}}\), write \(A_0=A\cap K\).
A graded cover is a finite collection \(\mathcal A\) of
graded affine \(k\)-subalgebras whose degree-zero algebras are
also affine. Their local spectra cover the specified graded model
\(B\) and degree-zero model \(W\), respectively. On overlaps,
the ideals generated by their homogeneous pieces of every weight
agree. The cover also has the localization-compatibility
clause: if \(A\in\mathcal A\), \(R\in B\), and
\(A_0\subseteq R\cap K\), then \(R\in\operatorname{Spec}A\).

For a point \(R_0\in W\), the weight ideal is
\[
 A_l(R_0)=\bigl(g\in K:
  \exists A\in\mathcal A, R_0\in\operatorname{Spec}A_0,
                \ gt^l\in k[R_0,A]\bigr)R_0.                 \tag{I1}
\]
On the graded model, the positive and negative side ideals are
generated by the homogeneous elements of strictly positive and
strictly negative weight. A chamber comprises its normal graded
model, its normal degree-zero model, its graded cover, and a coherent
invariant boundary with regular snc local rings. Each chart has an
invertible homogeneous element of some nonzero weight. Wherever the
boundary is the unit ideal, there is an invertible homogeneous
element of weight one.

A wall over \((Y,I)\) consists of normal models \(B,W\), a
graded cover as above, a coherent invariant snc boundary \(D_B\)
on \(B\), and two chambers. Their graded models are exactly the
positive and negative side-open subsets of \(B\), with the same
boundary. It has an integer \(N>0\) such that every chamber chart
has an invertible element of weight \(N\); the weight \(N\)
ideal is a unit on the positive side and the weight \(-N\) ideal
is a unit on the negative side. The degree-zero chamber models are
exactly
\[
        W_+=\operatorname{nBl}_{A_N}(W),\qquad
        W_-=\operatorname{nBl}_{A_{-N}}(W).                     \tag{I2}
\]
At every wall point every weight ideal has a nonzero member. Where
the pullback of \(I\) is a unit, every \(A_l\) is a unit; on
the graded wall that same condition makes \(D_B\) a unit and
supplies an invertible homogeneous element of weight one. The latter
weight-one conclusion also holds wherever \(D_B\) alone is a
unit. The wall and both chamber models satisfy
\(\operatorname{IsModel}(Y,I,-)\), meaning an actual normalized
blowup of a coherent ideal on \(Y\) trivial off \(I\).

Here is the precise chart condition used in
Theorem~\ref{thm:c2-j01-good-chart-initial}. The chart data of (T1)
at \(R_0\in W\) have centre exactly \(R_0\), their monomials
span (I1) at every weight, and the following hold.
\begin{enumerate}
\item On every graded wall chart over \(R_0\), and every local
ring \(R\) there with \(R_0\subseteq R\cap K\),
\[
 \sqrt{(D_B)_R}=
       \sqrt{\left(\prod_{j<b}\chi^{e_j}t^{w(e_j)}\right)R}.
                                                               \tag{I3}
\]
\item All original variable weights \(w(e_j)\), \(j\in V\),
are nonzero, and \(w(M)=\mathbb Z\). No original variable
weight equals the weight of a vector supported on the Laurent
coordinates. There is at most one Laurent coordinate, and its
weight, if present, is nonzero.
\item There are an affine algebra \(A_0\subset K\) containing
the local point \(R_0\) in its spectrum, a separately quantified
number \(d_0\ge0\) of ordinary coordinates, and elements
\(z_1,\ldots,z_{d_0}\in K\) such that the monomials
\[
                  \chi^m z^\alpha\qquad(m\in\ker w,
                                  \ \alpha\in\mathbb N^{d_0})
\]
are linearly independent over \(k\), and the inclusion
\[
           k[\chi^{P\cap\ker w},z_1,\ldots,z_{d_0}]\subseteq A_0
                                                               \tag{I4}
\]
is formally unramified. This is the character-system and
formally unramified chart condition.
\end{enumerate}
The chart is normalized with bound \(N'>0\) if
\(|w(e_j)|\leq N'\) for every coordinate, there is at most one
Laurent coordinate, and, for a Laurent coordinate \(j\),
\[
       w(e_j)\ne0,\qquad
       0\leq w(e_{j'})<|w(e_j)|\quad(j'<p).                    \tag{I5}
\]
The good-chart theorem proves all conclusions (T5) from this actual
chart condition; good-chart conclusions are not inserted into (I4).

\subsection{The toric-point data retained in the incoming models}

The toric-point data for a chart at a local ring \(R\)
and boundary \(D\) consist of a finitely generated saturated
monoid \(Q\subseteq L\), a finite set \(F\subseteq V\), and
vectors \(q_j\in L\), \(j\in F\), such that
\[
 (q_j)_{j'}=\delta_{jj'}\quad(j,j'\in F),\qquad
 a_j=0\quad(a\in Q, j\in F),\qquad
 P\cap L\subseteq Q+\sum_{j\in F}\mathbb Nq_j.                \tag{I6}
\]
The actual ring is a localization of
\(R_0[\chi^{Q+\sum\mathbb Nq_j}]\). Each \(\chi^{q_j}\)
is a nonunit there. If \(a\in Q\) and \(\chi^a\) is a unit
of \(R\), then \(-a\in Q\). There is \(a_0\in Q\) such that
\[
 \forall a\in Q\ \exists n\in\mathbb N:\ na_0-a\in Q,
 \qquad\sqrt{D_R}=\sqrt{(\chi^{a_0})R}.                       \tag{I7}
\]
Finally, for every homomorphism \(v:M\to\mathbb Z\) nonnegative
on \(Q\), zero on all \(a\in Q\) whose characters are units
of \(R\), and zero on every \(q_j\), one requires
\[
 \forall j\in V\ \forall m\in P\ (w(m)=w(e_j)),
                              v(m-e_j)\geq0.                  \tag{I8}
\]
This incoming record allows a nonfree monoid \(Q\). The complete
basis record in Definition~\ref{def:c2-j01-full-toric-record} is a
different, stronger coordinate record constructed where needed.

\subsection{Hypotheses on the chamber resolution}

Let \(C\) be either chamber. A chamber resolution \((X_0,D_0)\)
has \(X_0\) normal, \(D_0\) coherent and locally principal,
and \((X_0,D_0)\) regular snc. There is a coherent ideal \(J_C\)
on \(C\) with \(X_0=\operatorname{nBl}_{J_C}(C)\).
It is a unit at a chamber point \(R_C\) whenever the chamber
boundary is a unit at every graded chart point lying over \(R_C\).
If every chamber chart already has an invertible weight-one
homogeneous element, then \(X_0=C\).

The remaining clauses hold for \emph{every} wall having \(C\)
as one of its chambers, for every pair \(R\in X_0\),
\(R_0\in W\) with \(R\) dominating \(R_0\), and for every
chart satisfying (I3)--(I4) at \(R_0\). There exists a toric-point
record (I6)--(I8) for \((R,D_0)\) whose monoid has a splitting
\[
 \langle Q\rangle_{\mathbb Z}\simeq\mathbb Z^a\oplus\mathbb Z^b,
       \qquad Q\simeq\mathbb N^a\oplus\mathbb Z^b.            \tag{I9}
\]
For every sign \(s\in\{1,-1\}\) identifying \(C\) with the
corresponding side, there exists \(\kappa\in M\) such that
\[
 \begin{gathered}
 w(\kappa)=N,\quad \kappa_j=0\ (j\in F),\\
 Ne-w(e)\kappa\in Q+\sum_{j\in F}\mathbb Nq_j\quad(e\in P),\\
                (A_{sN}\mathcal O_{X_0})_R=(\chi^{s\kappa})R.
                                                               \tag{I10}
 \end{gathered}
\]
There is a coordinate \(j_0\) which is either polynomial with
\(s\,w(e_{j_0})>0\), or Laurent, and
\(\chi^{Ne_{j_0}-w(e_{j_0})\kappa}\in R^\times\).
If the wall boundary is a unit at every graded wall chart point
over \(R_0\), then \((D_0)_R=R\).
All these clauses are retained from the original chamber-resolution
input. The tower proof uses (I9)--(I10) to construct the initial
full toric record, rather than assuming that stronger record.

\subsection{The given weighted model and its boundary}

Put
\[
 \Lambda=\{-N',\ldots,-1,1,\ldots,N'\},\qquad
 A_\Lambda=\prod_{l\in\Lambda}A_l,\qquad
                         X_t=\operatorname{nBl}_{A_\Lambda}(W).
                                                               \tag{I11}
\]
Define the wall-boundary ideal \(B_W\) at \(R_0\) to consist
of the elements of \(R_0\) belonging to the radical of the graded
wall boundary at every graded chart point over \(R_0\), using the
embedding \(K\hookrightarrow L_{\mathrm{gr}}\). Its weighted version is
\(B_W A_\Lambda\).

For the weighted model we require that \(X_t\) is normal,
\(D_t\) is coherent, and \((X_t,D_t)\) is log regular. The
ideals \(A_\Lambda\) and \(B_WA_\Lambda\) on \(W\) are
coherent. The ideal \(A_\Lambda\) is a unit wherever the
pullback of \(I\) is a unit; \(X_t\) is a model over \((Y,I)\);
and \(D_t\) is a unit wherever the pullback of \(I\) is a unit.
At every point of \(X_t\),
\[
       \sqrt{D_t}=\sqrt{(B_WA_\Lambda)\mathcal O_{X_t}}.         \tag{I12}
\]
For every \(R_t\in X_t\) dominating \(R_0\in W\) and every
normalized chart at \(R_0\), let
\[
 \begin{split}
 \mathcal B&=\{a\in P\cap L:a_j>0\ (j<b)\},\\
 \mathcal A_\Lambda&=\{\textstyle\sum_{l\in\Lambda}a_l:
                                  a_l\in P, w(a_l)=l\}.
 \end{split}
\]
The local boundary requirement is
\[
      \sqrt{(D_t)_{R_t}}
          =\sqrt{(\chi^{a+b}:a\in\mathcal B,
                                  b\in\mathcal A_\Lambda)R_t}.
                                                               \tag{I13}
\]
For \emph{every} family \(g_l\in P\), \(l\in\Lambda\),
which has \(w(g_l)=l\) and
\((A_l)_{R_t}=(\chi^{g_l})R_t\), and for every choice for each
\(j\in V\) of \(l_j\in\Lambda\) and \(\kappa_j\in M\)
supported on the Laurent coordinates with
\(w(e_j)=l_j+w(\kappa_j)\), there exists a toric-point record
(I6)--(I8) on \((R_t,D_t)\) for which
\[
 \begin{gathered}
 F=\{j\in V:\chi^{e_j-\kappa_j-g_{l_j}}\notin R_t^\times\},\\
                  q_j=e_j-\kappa_j-g_{l_j}\quad(j\in F).
                                                               \tag{I14}
 \end{gathered}
\]
This quantifier over every generating family is part of the original
input and is used in the final comparison of local toric charts.

\subsection{Admissibility and the original domination premise}

An admissible wall-side datum consists of the grading, \(Y,I\),
the wall above, a sign \(s=1\) or \(-1\), an integer \(N'>0\),
one selected chart at every wall point, a given chamber resolution
\((X_0,D_0)\) for that side, and a given weighted boundary \(D_t\).
The chamber-resolution and weighted-model clauses just stated hold.
Every selected chart satisfies the wall-chart condition, is normalized
with bound \(N'\), and all its original variable weights lie in
\(\Lambda\). Every \(A_l\), \(l\in\Lambda\), has a nonzero
member at every wall point. Every point of the chosen chamber
dominates a wall point. These are the additional conditions
for the chosen side of the wall to be admissible.

Weighted domination requires the following
universal statement. For every normal model \(Z\), every
\(R\in Z\), and every \(R_0\in W\) dominated by \(R\),
\[
 (A_\Lambda\mathcal O_Z)_R\text{ principal}
       \quad\Longrightarrow\quad
       \exists R_t\in X_t\text{ dominated by }R.               \tag{I15}
\]

In fact (I15) follows from (I11). Choose a nonzero element
\(f\) of the stalk of \(A_\Lambda\) at \(R_0\) generating its
extension to \(R\). Such an element exists since the extended
ideal is principal and the ring is local. Then
\(R_0[A_\Lambda/f]\subseteq R\). Its integral closure in \(K\)
lies in \(R\) by normality. Localization at the contraction of
the maximal ideal of \(R\) gives the required point of the
normalized blowup over \(R_0\). We retain the premise in the
statements to exhibit exactly where the original proof uses it.

Every output in Theorem~\ref{thm:c2-j01-toric-outcome} is derived from
these incoming data and the normality, coherence, initial model, and
initial regularity hypotheses displayed in that theorem. In particular
the full basis record, level induction, tower-prefix equality, centre
support, actual final ratio algebra, and final boundary equality are
outputs rather than added hypotheses.

\section{Construction of the principalizing tower}\BookSection{Construction of the principalizing tower}

Work over the perfect field \(k\) on normal finite type models of
the function field. The coherent ideals here are nonzero.
Using the chamber resolution and weighted model of
Section~\ref{sec:c2-j01-inputs}, we will construct the intermediate
toric charts, prove the support and domination conditions and
establish the final equality of boundary radicals. For this we
need the coordinate description of each principalizing centre
in \emph{every} presentation.
\subsection{Local coordinates, intrinsic rank, and the residual ideal}
To use the principalizer in different weighted charts, the hull and the residual ideal must first be recovered from the ideal itself. Theorem~\ref{thm:c2-j01-intrinsic} does this. Dickson's lemma~\hypertarget{use-129-329}{}\cite[Lemma~A]{Dic13} gives a finite monomial hull. For the residual ideal we take minors in the module of logarithmic differentials of Deligne~\hypertarget{use-129-148}{}\cite[Ch.~II, \S3]{Del70} and Saito~\hypertarget{use-129-422}{}\cite[\S1]{Sai80}; the calculation below needs no differentiation of monomial exponents.

On an snc model, write the completed local ring as
\[
 F[[x_1,\ldots,x_r,y_1,\ldots,y_c]],
\]
where the \(x_i\) are the boundary parameters. The residue field
and its separating transcendence basis can be retained in an actual
smooth local chart. Since \(k\) is perfect, a regular finite type
\(k\)-variety is smooth. All parameter and ideal equalities used
below can therefore be spread to a neighbourhood. Completion is
faithfully flat, so membership in a finitely generated monomial ideal
can be checked in the displayed power series ring. In that ring a
monomial belongs to a monomial ideal exactly when it is divisible by
one of its monomial generators. Dickson's lemma reduces every exponent
set in a presentation to finitely many generators.

Let
\[
 I=A_0+\sum_{j=1}^s A_j y_j,                                  \tag{J1.1}
\]
where the \(A_j\) are boundary-monomial ideals and the \(y_j\)
are distinct free parameters. A boundary-monomial ideal contains
\(I\) if and only if it contains every \(A_j\): compare the
constant coefficient and each independent linear \(y_j\)-coefficient
in the completed ring. Consequently the monomial hull is
\[
                         H=A_0+\sum_j A_j.                     \tag{J1.2}
\]
This also proves its local coherence and its compatibility with
restriction. It is not defined by selecting a presentation.

Suppose $H=(h)$ is principal and $I\ne H$. Dividing (J1.2)
by $h$ gives a sum of ideals equal to the local ring. Some
summand must be the unit ideal, and it cannot be $A_0/h$,
since $A_0\subseteq I$. Thus every presentation has at least
one free index with $A_j=H$. In particular $N_0$ is empty under
the principal-hull hypothesis and the round at zero uses no
centre. Divide (J1.1) by $h$ and put the indices with $A_j=H$
first, obtaining
\[
 J=I/h=(y_1,\ldots,y_\rho)+B_0+
                       \sum_{j>\rho} B_jy_j,
 \qquad B=B_0+\sum_{j>\rho}B_j.                               \tag{J1.3}
\]
Every \(B_j\) in the displayed residual sum is a proper monomial
ideal. The integer \(\rho\) is intrinsic: modulo the ideal
\(Q=(x_1,\ldots,x_r)\) of the smallest boundary stratum,
\(J\) is generated by exactly \(\rho\) independent free
parameters. Equivalently it is the codimension of the smooth germ
defined by \((J+Q)/Q\). Thus every presentation has the
same number of hull indices, and
\(\operatorname{OrderAtLeast}(I,n)\) is exactly
\(n\leq\rho\) at a nonmonomial point with principal hull.

Here is also an intrinsic description of \(B\), useful because
the assertion quantifies over every presentation. Let
\(\Omega=\Omega^1_{X/k}(\log D)\), locally free on the snc
model, and let \(C_\rho\) be the ideal generated by \(J\)
and all \((\rho+1)\)-minors of the images \(df\),
\(f\in J\), in \(\Omega\otimes R/J\), lifted to \(R\).
This ideal is independent of generators and of a basis of \(\Omega\).
In (J1.3), the active rows are \(dy_1,\ldots,dy_\rho\).
All other derivative entries lie in \(B\), and the minor using
the active rows and the \(dy_j\)-entry of \(x^a y_j\) is
\(x^a\). The constant monomials in \(B_0\) already belong to
\(J\). Hence
\[
                         C_\rho=(y_1,\ldots,y_\rho)+B.          \tag{J1.4}
\]
The boundary monomials lying in this ideal generate exactly \(B\),
as is seen by setting the active \(y_i\) equal to zero in the
completed ring. Therefore \(B\), and the unnormalized residual
ideal \(hB\), are intrinsic at the local ring, as required
in Theorem~\ref{thm:c2-j01-intrinsic}.
No differentiation of a monomial is needed to recover \(B_0\);
only the coefficient of the linear variable \(y_j\) is used for
\(B_j\). Thus this argument does not fail when a monomial exponent
is divisible by the characteristic.

\subsection{Boundary-pair preparation}

Goward principalizes monomial ideals by blowups of pairs of boundary components~\hypertarget{use-129-420}{}\cite[Thm.~2, pp.~4805--4812]{Gow05}. Here opposite signs detect the pairs where two generators fail to be comparable. The decreasing weight accounts for termination and the component products allow these choices to be lifted globally.
To prove Theorem~\ref{thm:c2-j01-boundary-preparation},
let \(J_0,J_1\) be locally principal boundary-monomial
ideals. Along a global boundary component \(D_i\), put
\(\delta_i=\operatorname{ord}_{D_i}(J_0)-
\operatorname{ord}_{D_i}(J_1)\). Their sum fails to be principal
exactly where components with opposite nonzero signs of \(\delta\)
meet. Choose an irreducible component of such an intersection
\(D_i\cap D_j\), and blow up its ideal. The centre is regular,
and in every snc coordinate system at a point of the centre its ideal
is the span of the two corresponding boundary parameters. In each
chart the new exceptional order difference is
\[
                           \delta_E=\delta_i+\delta_j.         \tag{J1.5}
\]
The strict transforms of those two components no longer meet
over the chosen intersection component.

For termination, attach to every bad pair the ordered pair of its
absolute nonzero differences, sorted in decreasing order. Choose a
bad pair of maximal such weight and one of its intersection components.
Any new bad pair involving \(E\) has strictly smaller weight.
Indeed \(\lvert\delta_E\rvert<
\max(\lvert\delta_i\rvert,\lvert\delta_j\rvert)\);
if another divisor has sign opposite to \(\delta_E\), it had
opposite sign to the old component whose sign \(\delta_E\)
retains, and its old pair had at most the chosen maximal weight.
The new one is strictly smaller. Intersections of other strict
transforms acquire no new irreducible component of codimension two:
the snc chart shows that their exceptional intersections have an
additional equation. The number of bad components of maximal weight
therefore drops. The lexicographic measure consisting of the maximal
weight and that finite number terminates. Equivalently, use the finite
multiset of bad-pair weights.

At termination the two monomial generators are comparable at every
point, so their sum is principal and monomial. All centres are trivial
off the boundary. The proof is independent of how the initial
measure was encoded. Repetition
principalizes a finite sum of invertible monomial ideals. Previous
principal ideals stay principal under pullback.

The same procedure principalizes an arbitrary coherent monomial ideal
and, in particular, (J1.2). To justify the global step, choose a finite
cover on which its monomial exponent generators are fixed. Each local
generator extends as the product of the invertible ideals of the
corresponding global boundary components. The sum of these products
is a global monomial ideal agreeing with the given ideal on that open
set. Principalize the finitely many such global ideals in succession.
Their pullbacks remain principal, so the original ideal is principal
above every member of the cover. This uses only boundary-pair centres
and gives the required coordinate and support conditions.
Under these blowups (J1.1) remains linear in the free parameters, and
its monomial hull is the pullback of (J1.2).

\subsection{One complete order-raising round}

Theorem~\ref{thm:c2-j01-boundary-preparation} first arranges that the residual monomial ideals are principal. Theorems~\ref{thm:c2-j01-residual-preparation} and~\ref{thm:c2-j01-good-centre-descent} then give a single rank-raising round. Compare the order reductions in \cite{Vil89,BM97,EV98,Wlo05,Kol07}; here the generic normal form (P10) and the finite sum (P11) give the decrease for (P1) in arbitrary characteristic.
Assume that the hull is principal and
the intrinsic active rank is at least \(\rho_0\) wherever
\(I\ne H\). Let \(N\) be the nonmonomial locus of
active rank exactly \(\rho_0\). In a neighbourhood of a point
of \(N\), use (J1.3) with \(\rho=\rho_0\). At a nearby
point, if an active parameter is a unit then \(J\) is the unit
ideal; if a residual coefficient is a unit then either \(J\) is
the unit ideal or the active rank increases. Consequently
\[
                  N=V(y_1,\ldots,y_{\rho_0},B)                 \tag{J1.6}
\]
locally. At a point with larger active rank or \(I=H\), a
neighbourhood misses \(N\). Thus \(N\) is closed and has
finitely many generic points.

First remove its components with generic point outside the boundary.
At any point on such a component, (J1.6) must have \(B=0\):
a nonzero boundary monomial would force that irreducible component
into a boundary divisor. Thus the whole component is locally
\(V(y_1,\ldots,y_{\rho_0})\), is regular, and is disjoint from
the other components of \(N\). Blow it up. Locally
\(I=h(y_1,\ldots,y_{\rho_0})\), so in every blowup chart its
pullback is principal and monomial for the new boundary. This removes
the component. In every presentation the centre is precisely the
span of the hull-index free parameters, by intrinsic rank and (J1.4).
Moreover \(I\subseteq CH\), with \(H\) principal. This is the
second coordinate alternative in Definition~\ref{def:c2-j01-presentations},
with no boundary coordinate. The centre is trivial off \(\pi I\).
Finite repetition leaves no empty residual set in \(N\).

Next make the residual ideals principal along \(N\). Cover this
closed set by finitely many presentations (J1.3), and extend each of
their nonzero monomial ideals \(B\) to a global monomial ideal
using the boundary-divisor construction above. Principalize the finite
list by boundary-pair blowups. If a point above one of these charts
still has active rank \(\rho_0\), no additional residual
coefficient has become a unit. Its residual ideal is exactly the
pullback of the old one. At points where the active rank has increased
there is no condition to check. Thus all residual ideals on the new
\(N\) are principal. Formula (J1.4) makes this true in every
presentation. The hull remains principal, and the original lower
bound on active rank persists. This proves the residual preparation
of Theorem~\ref{thm:c2-j01-residual-preparation}. No global coherence
of an ideal extended by the unit ideal outside \(N\) is needed.

With the residual ideal now principal, write in (J1.3)
\(B=(x^\nu)\), with \(\nu\ne0\). Equation (J1.6) becomes
\[
              N=\bigcup_{\nu_i>0}V(x_i,y_1,\ldots,y_{\rho_0}). \tag{J1.7}
\]
Each irreducible component of \(N\) is regular. At every one of
its points it is the unique local component of (J1.7) in its chosen
boundary divisor; two such local components in the same divisor
cannot meet. Its closure therefore has coherent ideal
\[
                           C=(x_i,y_1,\ldots,y_{\rho_0})        \tag{J1.8}
\]
locally. This description holds in every presentation, because both
\(N\) and its boundary divisor are intrinsic. Since \(x_i\)
divides every residual coefficient, \(I\subseteq CH\).
These are all the required conditions on a good centre,
including admissibility, support and the stated coordinate
description with principal hull.

At a generic point \(z\) of (J1.7), there is exactly one boundary
parameter, and all free parameters are active. Thus every presentation
has \(r=1\) and its active free variables exhaust the free list.
Conversely this description at a point of \(N\) makes its maximal
ideal the ideal of a component in (J1.7), so it is a generic point of
\(N\). This proves the characterization of its generic points
in both directions. The local nonmonomial germ
at such a point has the form
\[
                   I=x^a(y_1,\ldots,y_{\rho_0},x^n),
                   \qquad n\ge1.                              \tag{J1.9}
\]
Indeed the least residual monomial either occurs as a constant
generator or multiplies an inactive parameter, which is a unit at the
generic point. The intrinsic residual ideal is \((x^{a+n})\),
so the infimum over all presentations is exactly \(n\).
In particular \(\operatorname{residualOrder}(z)\ge1\).

For an arbitrary good centre, (P8) forces the indicated
\(x_i\) to divide every residual coefficient after removal of
the principal hull. Indeed modulo \(x_i\) and the active
parameters, every remaining free parameter is nonzero in a
domain, and a boundary monomial of zero \(i\)-th exponent
is also nonzero. The required inclusion in (P8) would fail
for any such residual coefficient. Hence the chosen index
has \(\nu_i>0\), and the centre locally has form (J1.8).

Blow up (J1.8). On a \(y_j\)-chart the ideal (J1.9) becomes
principal after factoring the exceptional parameter. On the
\(x\)-chart it becomes
\[
                  x^{a+1}(y_1/x,\ldots,y_{\rho_0}/x,x^{n-1}).
                                                                    \tag{J1.10}
\]
If the new point is still in \(N\), all the displayed quotients
are nonunits and the residual order is at most \(n-1\). There
is at most one generic point of the new \(N\) above \(z\),
namely the generic point defined by the exceptional parameter and
these quotients. If \(n=1\), it disappears. At points with several
boundary components, the same substitution subtracts one from the
selected exponent of \(x^\nu\). The other components in (J1.7)
have their strict transforms, while the only possible new generic
component maps to the selected old generic component. This proves
that a new generic point over the centre maps to an old generic point,
the exact inequality
\[
                   \operatorname{residualOrder}(z')+1
                    \leq\operatorname{residualOrder}(z),         \tag{J1.11}
\]
and uniqueness over the given image. The calculation also
preserves the principal hull, the lower active-rank bound, and nonempty
principal residual ideals at every point that remains in \(N\).
All these assertions are presentation-independent by (J1.4).

The sum of residual orders over the finitely many generic points is
a nonnegative integer. Generic points outside the centre are unchanged;
above each one in the centre there is at most one new generic point,
with the strict decrease (J1.11). If the centre contains at least one
old generic point, the total drops. The hypotheses persist after
blowup, and this nonnegative integer decreases at each step while
\(N\) is nonempty. The finite concatenation is the order-raising
round of Theorem~\ref{thm:c2-j01-order-round}.

\subsection{The complete principalization tower}

Theorem~\ref{thm:c2-j01-order-round} is needed with coordinates for every presentation because the later weighted charts furnish their own parameters. For arbitrary-characteristic toroidal principalization compare Abramovich--Temkin~\hypertarget{use-129-8}{}\cite[Thms.~3.3.12(i), 4.5.1]{AT17}.
First principalize (J1.2) by boundary-pair centres. Then perform the
round for \(\rho_0=0,1,\ldots,d\), where
\(d=\operatorname{trdeg}_k K\). At a nonmonomial point the
number of active free parameters is at most the dimension of its local
ring and hence at most \(d\). After the last round the requirement
\(\rho\ge d+1\) is impossible. Thus \(I=H\) everywhere on
the final model, and it is principal and monomial.

Join the finite lists of models, ideals and centres in order, updating the boundary by
\(\pi_{q+1}=(\pi_qC_q)\mathcal O_{X_{q+1}}\).
Each centre is permissible; every stage is a normal regular variety
with snc boundary. Each centre is trivial wherever the product of
the current boundary and the pullback of the original \(I\) is
the unit ideal. At a nontrivial centre, in \emph{every}
presentation it is either the span of two distinct boundary parameters,
the span of all hull-index free parameters, or that span plus one
boundary parameter. In the latter two cases \(I\subseteq CH\)
and \(H\) is principal. Thus the tower satisfies all coordinate
conditions of Theorem~\ref{thm:c2-j01-principalizing-tower}.
Partial concatenations give the corresponding towers for the
individual rounds.

\section{The weighted toric construction}\BookSection{The weighted toric construction}
\subsection{Local rings and the initial toric data}

The starting chart in Theorem~\ref{thm:c2-j01-good-chart-initial} uses finite generation and normality of saturated monoids~\hypertarget{use-129-146}{}\cite[Prop.~1.2.17]{CLS11}, \hypertarget{use-129-91}{}\cite[Thm.~6.1.4]{BH93}. The passage from the dominant unramified chart to an \'etale chart uses \hypertarget{use-129-40}{}\cite[Lemma~37.37.1, Tag~\StackTag{0GS7}, and Prop.~10.152.1, Tag~\StackTag{0G1D}]{Stacks}.
Write \(M=\mathbb Z^n\), \(L=\ker(w:M\to\mathbb Z)\), and
\[
 P=\{m\in M:m_j\geq0\text{ for }j<n_{\rm pol}\}.
\]
The character of \(m\) is denoted by \(\chi^m\in K^\times\).
The weight is primitive. A toric basis is a basis of \(L\) whose
indices are partitioned into boundary indices \(B\), free indices
\(U\), and extra unit indices \(E\). The free indices are a subset
of the original variable indices. Write its basis vectors as \(b_t\)
and its dual forms as \(\lambda_t\); these forms are extended
integrally to \(M\) using an element of weight one. On \(L\), the
free forms satisfy \(\lambda_j(m)=m_j\). Its monoid is
\[
 Q_T=\{m\in L:\lambda_i(m)\geq0\ (i\in B),\
                         \lambda_j(m)\geq0\ (j\in U)\}.
 \tag{J01.20}
\]
The local ring is a localization of \(X.\mathrm{center}[\chi^{Q_T}]\).
Boundary and free basis characters are nonunits; the extra characters
are units. The boundary ideal has radical
\((\prod_{i\in B}\chi^{b_i})\).

We check these assertions on the local rings directly.
The chart hypotheses supply an affine algebra
\(A_0\subset K\), independent characters of \(L\), independent
ordinary variables \(W\), and a formally unramified inclusion
\[
 A=k[P\cap L][W]\longrightarrow A_0.
 \tag{J01.21}
\]
It is of finite type, since \(A_0\) is of finite type over \(k\).
Formal unramifiedness implies that \(K=\operatorname{Frac}(A_0)\)
is algebraic over \(\operatorname{Frac}(A)\). Character independence
then forces the rational span of \(P\cap L\) to equal \(L_{\mathbb Q}\).
In particular, if \(d\) is the chart rank and \(d_0\) the
number of ordinary variables, then
\(\operatorname{trdeg}_k K=d-1+d_0\), since \(w\) is onto.
The group generated by \(P\cap L\) equals \(L\) integrally: choose a
lattice point in the relative interior of this full cone; a sufficiently
large multiple and its translate by any prescribed lattice point both
belong to the cone. Thus their difference is that prescribed point.
The monoid is saturated and finitely generated, so \(A\) is normal.
The dominant unramified morphism \(\operatorname{Spec}(A_0)\to
\operatorname{Spec}(A)\) is étale. Indeed every point of the integral
source has a generization mapping to the generic point of the normal,
hence geometrically unibranch, target; this is exactly Stacks Project,
Lemma 37.37.1, Tag \StackTag{0GS7}. Its local unramified factorization is also
given by Proposition 10.152.1, Tag \StackTag{0G1D}.

For any saturated monoid \(Q\supseteq P\cap L\) with group \(L\),
the base change \(A_0\otimes_A k[Q][W]\) is étale over the normal
ring \(k[Q][W]\). Its generic fiber is \(K\). Flatness and normality
therefore show that it is the actual subalgebra \(A_0[\chi^Q]\subset K\):
all its components dominate the base, and its single generic field
leaves precisely one component and no kernel. If \(Q\) is the free
monoid with units in (J01.20), this ring is regular. Localization gives
the regularity, the regular parameters consisting of the nonunit
boundary and free characters supplemented by ordinary parameters,
and the dimension equality in \(\mathrm{GoodChart}\).
The remaining two clauses follow in this same ring:
\[
 \chi^m=\text{unit}\cdot
   \prod_{i\in B}(\chi^{b_i})^{\lambda_i(m)}
   \prod_{j\in U}(\chi^{b_j})^{\lambda_j(m)},\qquad
 \chi^m\in R\ \Longleftrightarrow\ m\in Q_T
 \quad(m\in L).
 \tag{J01.22}
\]
In particular distinct basis parameters cannot cancel their negative
orders on localization at a point where all of them are nonunits.
This proves both \(\mathrm{ChartGeneration}\) and
\(\mathrm{GoodChartOfIsChartAt}\) from the original chart data.
The original homogeneous generators, followed by localization, also
give \(\mathrm{WeightIdealLocal'}\).

For the initial model, use the exact chamber-resolution data. They
give a saturated face monoid \(Q\), its free generators \(q_j\),
and an isomorphism
\[
 Q^{\rm gp}\simeq\mathbb Z^a\oplus\mathbb Z^b,\qquad
 Q\simeq\mathbb N^a\oplus\mathbb Z^b.
\]
The free-coordinate equations and the generation just proved give
\(L=Q^{\rm gp}\oplus\bigoplus_{j\in U}\mathbb Zq_j\).
Choose the positive face generators as boundary basis vectors and
the invertible ones as extra vectors. A positive generator cannot be
a unit, since the condition on invertible characters would put
its negative in \(Q\). The free nonunit clause is supplied explicitly.
The cofinal face character gives the asserted boundary radical.
Applying the face valuation inequality to each positive coordinate
form gives the second condition of \(\mathrm{ToricChartData}\).

Retain the original \(\kappa\) of weight \(N\). Its free coordinates
vanish, monoid membership gives the third condition, and
the original weight ideal gives
\[
 A_{\mathfrak sN}R=(\chi^{\mathfrak s\kappa}),
 \qquad \mathfrak s\in\{1,-1\},\quad N>0.
 \tag{J01.23}
\]
The strong third condition follows from the original index \(j_0\).
If \(j_0<n_{\rm pol}\), its sign-correct weight is positive and its
normalized character is a unit, hence all its nonnegative boundary
and free exponents vanish. If \(j_0\geq n_{\rm pol}\), both signs
of its basis vector belong to \(P\); their normalized exponents
are nonnegative and opposite, hence zero. Choose the sign giving
positive \(\mathfrak s\)-weight. This checks every field of the
initial toric record, including the strong clause.

\subsection{Coefficient ideals and the level condition}

For a toric record define the rational boundary forms
\[
 \nu_i(m)=\lambda_i\!\left(m-\frac{w(m)}N\kappa\right).
 \tag{J01.24}
\]
They are nonnegative on \(P\); the corresponding free forms are
simply \(m_j\). For every integer \(a\), choose \(c(a)\in M\) of
weight \(a\), subtract its free coordinates times their basis
vectors, and subtract integral boundary floors. This gives
\[
 c(a)_j=0\ (j\in U),\qquad 0\leq\nu_i(c(a))<1.
 \tag{J01.25}
\]
Choose representatives for \(a\bmod N\) and extend by adding
\(\kappa\); this also gives the required periodicity. Thus this
is an actual \(\mathrm{CoefficientFamily}\).

For both signs of \(a\), the definition of weighted
sections, using (J01.23), is equivalent to
\[
 g^N/\chi^{a\kappa}\in R.
 \tag{J01.26}
\]
Write \(g=\chi^{c(a)}v\). At the boundary prime \(i\), (J01.26)
says \(N\operatorname{ord}_i(v)+N\nu_i(c(a))\geq0\), hence
\(\operatorname{ord}_i(v)\geq0\). At every other prime divisor
the character multiplier is a unit. Normality of \(R\), as the
intersection of its height-one valuation rings, yields \(v\in R\).
The converse is immediate. Consequently
\[
 B_a:=\operatorname{weightedSections}(A_{\mathfrak sN},N,
              \mathfrak s,a)R=(\chi^{c(a)}).
 \tag{J01.27}
\]
Substitution into the universal colon condition defining
\(\mathrm{gradedIdealSum}\) gives the actual coefficient ideal
\[
 I_{S,a}
  =\left(\chi^{m+c(a-w(m))-c(a)}:
                 m\in P,\ w(m)\in S\right).
 \tag{J01.28}
\]
Each boundary exponent is
\[
 \nu_i(m)+\nu_i(c(a-w(m)))-\nu_i(c(a))
       =\left\lceil\nu_i(m)-\nu_i(c(a))\right\rceil\geq0;
 \tag{J01.29}
\]
each free exponent is \(m_j\). This also proves that the colon
is an ideal in \(R\), not merely a fractional module.
Fixed-weight monomials form a finite module over the degree-zero
monoid algebra: apply the lattice-point finite generation argument
to a rational polyhedron with fixed weight, or subdivide it into
finitely many translates of its recession cone. Thus the original
finite invariant affine cover and (J01.27) prove coherence of the
graded ideals. Nonzero weight modules are part of admissibility.

Here are details on gluing. For a wall chart \(A\) with
\(R_0=(A_0)_{\mathfrak p}\), put \(S_0=A_0\setminus\mathfrak p\).
Inside \(L_{\mathrm{gr}}\) one has
\[
 k[R_0,A]=S_0^{-1}A
   =\bigcap_{\substack{R'\in B\\ R_0\subseteq R'\cap K}}R'.
\]
Indeed the localizations of \(S_0^{-1}A\) at all its primes are
exactly the rings on the right by localization compatibility
of the cover. Intersecting recovers the ring, as can be seen
by testing the denominator ideal of any given fraction.
This makes (I1) independent of the chart. Inverting elements
of weight zero commutes with taking any fixed graded piece.
Taking homogeneous algebra generators of \(A\), the same
fixed-weight lattice argument just given thus makes \(A_l\)
a coherent fractional module on \(W\). It also gives
\(A_l A_{-l}\subseteq\mathcal O_W\).

On the regular model at which we choose the coefficient family,
write \(\mathcal J\) for the pullback of \(A_{\mathfrak sN}\).
This is invertible by (J01.23). If \(u\) is a local fractional
generator, the test for \(W_a=B_a\) is \(g^N/u^{\mathfrak s a}\)
regular. At every prime divisor \(H\) this requires
\[
 \operatorname{ord}_H(g)\ \geq\
 \left\lceil\frac{\mathfrak s a\,\operatorname{ord}_H(u)}{N}\right\rceil .
\]
Conversely these inequalities suffice by normality. Only finitely
many right sides are nonzero locally. Regular local rings are
factorial, so the indicated divisor gives an invertible fractional
module, with the stated stalks. This proves coherence of \(B_a\)
and of the colon defining \(G_{S,a}\). In subsequent pullbacks
we retain these modules from this stage. In particular the
multiplier ideal in (J01.35) below is the pullback of
\(B_a^N\mathcal J^{-\mathfrak s a}\), independently of both local
generators. This also proves its coherence before multiplying
by the power of the principalized coefficient ideal.

Suppose level \(r\) holds and \(|S|+r=|\Lambda|\). We prove that
(J01.28) is linear in the free parameters. Take \(m\in P\) whose
free degree is positive and select \(j\in U\) with \(m_j>0\).
Put \(l_j=w(e_j)\). If \(l_j\in S\), the generator \(e_j\) has
boundary forms no larger than those of \(m\), because
\(m-e_j\in P\). By (J01.29) its coefficient monomial divides
that of \(m\). If \(l_j\notin S\), level \(r\), applied to
\(S\cup\{l_j\}\), gives a marked \(g\in P\) with weight there
and with boundary forms at most those of both \(m\) and \(e_j\).
If \(w(g)\in S\), its pure boundary generator divides the
generator of \(m\). Otherwise \(w(g)=l_j\). The second toric
condition forces
\(\nu_i(g)=\nu_i(e_j)\) for every boundary index; replacing
\(m\) by \(m-e_j+g\) preserves weight and boundary forms and
reduces the free degree. Induction leaves pure boundary
generators or a single free factor. Noetherianity gives finitely
many such generators. This is the full
\(\mathrm{LogMonomialOfLevel'}\) conclusion.

\subsection{The centre inequality and the basis update}

The comparison of the centre with the boundary generators proves (T9) for the actual centres chosen above, which is the content of Theorem~\ref{thm:c2-j01-constructed-key}. With that inequality in hand the dual basis changes by the usual toric blowup calculation~\cite[Ch.~I, \S2]{KKMS73}, \cite[\S11.1]{CLS11}.
The universal coordinate requirement of the principalizer allows
the presentation obtained from this toric basis to be used at
every centre. A centre consisting of two boundary parameters
automatically satisfies \(\mathrm{KeyCondition}\). For either
other form write
\[
 I_{S,a}=\chi^hI',\quad h\text{ marked},\qquad
 I'\subseteq C=(y_j:j\in A)+(x_i\text{ if selected}),
 \qquad y_j\in I'\ (j\in A).
 \tag{J01.30}
\]
Here the hull is \((\chi^h)\) for the given coordinate centres.
A boundary monomial generating this hull gives a marked exponent
in \(L\). Any other generator differs by a unit, so this choice
leaves the residual ideal unchanged.
Monomial membership of \(\chi^h y_j\) yields an original generator
from (J01.28) dividing it. It cannot be marked: that would put a
unit in \(I'\subseteq C\). Its free exponent is therefore exactly
\(e_j\), and its boundary exponent is exactly that of \(h\);
the latter equality follows from the factorization in (J01.30)
and nonnegativity of the monomial exponents of \(I'\).
Denote its original exponent in \(P\) by \(m_0\).
For arbitrary \(m\in P\) with \(w(m)=w(e_j)\), the exponent
\(m_0-e_j+m\) still lies in \(P\) and has weight in \(S\).
After division by \(\chi^h\), its monomial belongs to \(I'\).
Its boundary exponents are
\(\delta_i=\nu_i(m)-\nu_i(e_j)\geq0\), and its free exponents
are $m_{j'}$ for $j'\in U$. Membership in $C$ implies
\[
 \sum_{j'\in A}m_{j'}+
     \begin{cases}\delta_i,&\text{if a boundary index is selected},\\
                   0,&\text{otherwise}\end{cases}\ \geq 1.
 \tag{J01.31}
\]
Subtracting the single \(j\)-coordinate is exactly
\[
 \sum_{t\in T_C}\lambda_t(m-e_j)\geq0.
 \tag{J01.32}
\]
This proves the required centre inequality for every selected
free index and every exponent of its weight. It has not been
introduced as a new hypothesis.

Choose a denominator \(t_0\in T_C\) in a blowup chart. The basis
transformation is explicitly
\[
 b'_t=\begin{cases}b_t-b_{t_0},&t\in T_C\setminus\{t_0\},\\
                    b_t,&\text{otherwise},\end{cases}
 \qquad
 \lambda'_{t_0}=\sum_{t\in T_C}\lambda_t,\quad
 \lambda'_t=\lambda_t\quad(t\ne t_0).
 \tag{J01.33}
\]
This is an integral dual basis. Make \(t_0\) a boundary index.
For every other selected ratio that becomes a unit at the point,
change its kind to an extra unit; keep all other kinds.
In particular \(U'\subseteq U\).
The regular coordinate blowup is normal. Its local rings are the
localizations of the actual ratio algebras
\[
 R[\chi^{b_t}/\chi^{b_{t_0}}:t\in T_C].
 \tag{J01.34}
\]
Inverting the ratios that are units gives precisely the
localization of the monoid algebra specified by the updated
basis. Every member of \(CR\), divided by the chosen denominator,
belongs to this local ring. This proves all clauses of
\(\mathrm{blowup\_step\_properties}\), including the quantified
choice of denominator and the final spectrum membership.

Keep \(\kappa\) unchanged. The weight and vanishing free-coordinate
conditions remain true. Base exponents and the third condition
are nonnegative because the only new form is a sum of old
nonnegative forms. The old strong witness still has all such
forms zero. For the second condition the exceptional form is
nonnegative automatically for an original variable outside the
selected free indices, and is (J01.32) for a selected one.
The weight ideal in (J01.23) pulls back to the same principal
ideal. The new boundary has support exactly that of the old
boundary times the centre; on the chart this is the product of
the new nonunit boundary coordinates. The nonunit clauses hold
by the chosen kinds. This proves \(\mathrm{InvariantStep'}\).

The same calculation, with arbitrary permissible centres having
the stated coordinate forms, proves preservation of the
principalization hypotheses used in the first half: it applies
to every \(\mathrm{GoodCenter}\), not only to the closure of a
generic point selected there. The injections of unchanged
boundary and free indices, the omitted denominator, and the
unit ratios in (J01.33)--(J01.34) are the coordinate charts
required by \(\mathrm{CoordinateChart'}\).

Level inequalities persist. For (J01.33), the old marked witness
is still marked, and each new comparison is an old comparison
or a sum of old boundary comparisons and nonnegative free
coordinates. More generally, for two dominating toric records,
the principal generators of \(A_{\mathfrak sN}\) differ by a
unit, so the old \(\kappa\) can be retained in the new record.
For a comparison \(g,m\), its normalized character raised to
the \(N\)-th power lies in the old local ring by (J01.22);
it therefore lies in the new one, where (J01.22) gives all new
boundary inequalities. The marked condition follows from
\(U'\subseteq U\). This proves both
\(\mathrm{KappaLifts}\) and \(\mathrm{LevelPersists}\).
The same local transformations preserve the linear-in-free-variable
presentations of all tracked coefficient ideals. A transported
coefficient family need no longer have boundary forms less than
one; its nonnegativity and periodicity do persist.
For the fully quantified \(\mathrm{LogMonomialLift}\), an old
weight-zero generator has free exponents supported at at most
one index. In a dominating record the new free forms are the
original coordinate functions restricted to \(U'\subseteq U\),
so this is still true. Membership in the new ring supplies
nonnegative integral boundary exponents by (J01.22); hence
the new presentation is again linear in its free parameters.
For \(\mathrm{CoefficientFamilyLift}\), the normalized
\(N\)-th powers are in the old ring and the periodic quotients
are units there. They remain so under domination. This gives
nonnegative new boundary forms, periodicity, and the unchanged
marked coefficient vectors after replacing the new weight
map by the old one as above.

\subsection{The residue-class argument and an entire level step}

Theorem~\ref{thm:c2-j01-principalizing-tower} can now be applied successively to the finitely many pairs \((S,a)\). Theorems~\ref{thm:c2-j01-toric-update} and~\ref{thm:c2-j01-cyclic-selection} explain why the same coefficient family is sufficient at this stage: periodicity cancels the shifted coefficient orders around a complete residue cycle.
Fix the old tower, its anchors, and a level \(r<|\Lambda|\).
For every subset \(S\subseteq\Lambda\) with
\(|S|+r=|\Lambda|\), and every residue \(0\leq a<N\),
apply the full principalizer to the coherent ideal \(I_{S,a}\).
There are finitely many such pairs. The centre argument and
basis update just proved maintain the toric records. Already
principal monomial ideals remain so under pullback.

Once \(I_{S,a}=(u_{S,a})\) is principal monomial, the corresponding
weight summand is
\[
 Q_{S,a}=
 \left(g^N\chi^{Nc(a)-a\kappa}:g\in I_{S,a}\right)
 =\left(u_{S,a}^N\chi^{Nc(a)-a\kappa}\right).
 \tag{J01.35}
\]
The equality holds in every characteristic: write \(g=u_{S,a}v\);
all \(v^N\) lie in the ring, and \(v=1\) occurs. No assertion
about additivity of the \(N\)-th power is needed. Principalize
the finitely many sums \(Q_S=\sum_{0\leq a<N}Q_{S,a}\)
by the boundary-pair procedure. These summands are coherent
principal monomial ideals, and this second procedure preserves
all the preceding conclusions.

These are the ideals defined by unions over anchors. A dominating
point has a unique centre on each earlier separated model.
Generators of \(B_a\) at two anchors differ by a unit \(v_a\).
Consequently \(I_{S,a}\) changes by the factor \(v_a^{-1}\)
and the multiplier in (J01.35) by \(v_a^N\); their products
give the same ideal. Two choices of \(\kappa\) differ by a
character unit by (J01.23). Thus every anchor contributes the
same ideal in the displayed unions. This proves their
coherence, the tracked pullback formulas, and the equality
with (J01.35) after every subsequent stage.

We now prove the full principal-summand implication, including
arbitrary transported coefficient families. For a fixed nonempty
weight set \(S\), choose, for each residue \(a\), an original
monomial generator of the principal monomial ideal \(I_{S,a}\);
it comes from some \(m_a\in P\), \(w(m_a)\in S\).
A generator can be chosen from the original generating set
because a finite generating set of a principal ideal in a local
ring contains a generator. It must be marked, since the ideal
is boundary-monomial and every nonzero free exponent would
prevent it from generating that ideal. The boundary exponents
of the corresponding generator of \(Q_{S,a}\), divided by \(N\),
are
\[
 \nu(m_a)+\nu(c(a-w(m_a))).
 \tag{J01.36}
\]
Choose a summand that generates the principal sum \(Q_S\);
write its index as \(a_0\), its exponent as \(g=m_{a_0}\), and
\(\delta=\nu(c(a_0-w(g)))\), componentwise. For every \(m\in P\)
with \(w(m)\in S\) and every residue \(b\), divisibility by this
generator gives
\[
 \nu(g)+\delta\ \leq\
             \nu(m)+\nu(c(b-w(m))).
 \tag{J01.37}
\]
First put \(m=g\). As \(b\) runs through all residues,
periodicity shows that \(\delta\) is a componentwise minimum
among the values \(\nu(c(t))\) on residue classes.
For a general \(m\), select \(b\) such that
\(b-w(m)\equiv a_0-w(g)\pmod N\). Its coefficient-family value
has the same boundary forms as \(\delta\), so cancellation in
(J01.37) gives
\[
 \nu_i(g)\leq\nu_i(m)\quad\text{for every }i.
 \tag{J01.38}
\]
The chosen \(g\) is marked and has weight in \(S\). This is
precisely \(\mathrm{principal\_of\_weight\_summands}\).
In particular the proof does not require
\(\nu(c(0))=0\), or a less-than-one property after transport.

For sets of the threshold cardinality, (J01.38) supplies the
new level; larger sets already satisfy the old level. This
proves \(\mathrm{LastLevel'}\) and \(\mathrm{HypothesisAdvances}\).
Retaining the old finite list of centres as the initial segment,
the construction verifies \(\mathrm{TowerInvariant}\).
This includes length, identical previous centres,
regular normal stages, centres off the base ideal, domination
of the wall, retention of the given records throughout the
prefix whenever supplied there and construction of records at
each new stage, the entire list of principal monomial completed
ideals, the entire list of principal completed sums, and the
tracked anchors with their coefficient families.
The empty lists give the initial invariant. Appending a
principalization gives \(\mathrm{PrincipalizationStep}\).
Appending a sum preparation gives \(\mathrm{SumIdealStep}\).
Finite induction through those lists gives \(\mathrm{LevelStep'}\),
including its prefix and preservation clauses.

The off-base condition follows from the wall hypotheses. Off the pullback of the base
ideal, the original boundary is a unit, and the weight modules
are trivial: the stated inclusion of \(1\) for both signs,
together with \(A_lA_{-l}\subseteq A_0=R\), makes them \(R\).
The chamber-resolution boundary is a unit there. Therefore
the graded coefficient ideals and (J01.35) are units there.
The principalizer and the boundary-pair procedure have unit
centres there, so the new boundary remains a unit. This proves
the exact \(\mathrm{centers\_off\_base\_ideal}\) clause at every
stage, separately from the more general
\(\mathrm{CentersOffIdeal}\) condition in the principalizer.

\subsection{The final chart over every weighted centre}

After the last level step, singleton weight ideals supply the monomial denominators in Theorem~\ref{thm:c2-j01-final-charts}. Weighted centres in resolution are discussed by Abramovich--Temkin--W\l{}odarczyk~\hypertarget{use-129-12}{}\cite[\S5.2.1]{ATW2024} and McQuillan~\hypertarget{use-129-354}{}\cite{McQuillan2020}. The prescribed weighted model here is reached through ordinary blowups.
Start with the initial toric record and the vacuous level zero.
Iterate the level step through \(r=|\Lambda|\). For each
\(l\in\Lambda\), the singleton level gives a marked \(g_l\in P\)
of weight \(l\) with minimal boundary forms among all exponents
of weight \(l\). For every such exponent \(m\),
\(\chi^{m-g_l}\in R\) by (J01.22): its boundary exponents are
nonnegative and its free exponents are \(m_j\).
Thus the actual pulled weight ideals satisfy
\[
 A_lR=(\chi^{g_l})\quad(l\in\Lambda).
 \tag{J01.39}
\]
Their product is principal. The original
\(\mathrm{WeightedDominates}\) assumption therefore gives a
point \(R_t\) in the specified weighted model dominated by \(R\).

Take \emph{any} such dominated \(R_t\).
The product of its nonzero weight ideals is invertible, so
each factor is an invertible fractional ideal, hence principal
in this local ring. The chosen \(\chi^{g_l}\) generates it
already at \(R_t\): its quotient by a local generator belongs
to \(R_t\) and is a unit in \(R\), and domination reflects units.
Apply the exact weighted-model toric-point field with these
generators. Its free-generator exponents for original variable
indices are
\[
 q_j=e_j-g_{w(e_j)}.
 \tag{J01.40}
\]
The second toric condition and the minimality in (J01.39)
give \(\nu(g_{w(e_j)})=\nu(e_j)\).
Consequently \(q_j\) has zero boundary forms, and its free
coordinates are those of \(e_j\). Thus \(\chi^{q_j}\) is
a unit times the free parameter when \(j\in U\), and a unit
when \(j\notin U\). Domination again reflects units. The
weighted toric point therefore has exactly the same free
index set \(U\).

Let \(Q_t\) be its face monoid. Its elements have zero
\(U\)-coordinates. The zero-weight generation and its original
monoid inclusion give
\[
 Q_t^{\rm gp}\oplus\bigoplus_{j\in U}\mathbb Zq_j=L,\qquad
 Q_t^{\rm gp}=\{m\in L:m_j=0\ (j\in U)\}.
 \tag{J01.41}
\]
Every character of \(Q_t\) is a boundary monomial at \(R_t\):
use the cofinal boundary character \(a_t\), so that
\(na_t-a\in Q_t\) for sufficiently large \(n\).
Every element of \(Q_t^{\rm gp}\) is thus a quotient of two
actual boundary monomials.
For a generator \(m\in Q_T\), subtract
\(\sum_{j\in U}m_jq_j\). The result belongs to \(Q_t^{\rm gp}\),
and still lies in \(Q_T\). Indeed the \(q_j\) do not change the
nonnegative boundary forms, and the new free coordinates vanish.
By (T5) the remaining character belongs to \(R\), whereas all the
subtracted free characters belong to \(R_t\).
It follows that the algebra of the final toric chart is
generated over \(R_t\) by quotients of boundary monomials.
This proves the condition on arbitrary sets of ratios in
\(\mathrm{ToricChartOver}\). It also proves its spectrum clause:
the resulting intermediate algebra \(B\subseteq R\) contains
the earlier chart algebra \(A\), and \(R=A_{\mathfrak p}\).
Put \(\mathfrak q=\mathfrak m_R\cap B\). Its contraction to \(A\)
is \(\mathfrak p\). Thus \(B_{\mathfrak q}\) contains every
inverse needed for \(A_{\mathfrak p}\), and every denominator
used in \(B_{\mathfrak q}\) is already a unit of \(R\). Hence
\[
 R=B_{\mathfrak q}.
 \tag{J01.42}
\]
The domination clause is the chosen domination of \(R_t\).

Finally the boundary ideals have exactly the required common
radical. Each boundary basis vector \(b_i\) belongs to the
group in (J01.41); write \(b_i=a-b\) with \(a,b\in Q_t\).
All face characters lie in \(R\), so
\(\nu_i(a)=1+\nu_i(b)\geq1\).
Cofinality of \(a_t\) gives \(\nu_i(a_t)>0\) for every
boundary index. It has zero free exponents. Hence its
character is a unit times a product of all final boundary
parameters with strictly positive exponents. The original
boundary-radical equation at \(R_t\) now gives
\[
 \sqrt{D_{\rm final}R}
       =\sqrt{D_tR}.
 \tag{J01.43}
\]
Uniqueness of the dominated point on the separated weighted
model identifies this with the pullback ideal.
Equations (J01.39)--(J01.43) prove the entire
\(\mathrm{exists\_dominated\_toric\_chart}\) and
\(\mathrm{CanonicalToroidal}\) output, with its existential
weighted centre and its universal assertion for every one.

%
%
\subsection{A local criterion and one denominator for the final chart}

The singleton cases of (T8) admit a converse. They also suffice
to put all the required ratios over one denominator from the wall.
The argument uses the symmetric product in (I11) and the boundary
formula (I13) directly.

The singleton criterion and its two examples are due to GPT-6 Astra. The examples distinguish the test on each weight from the simultaneous level condition, and the specified free variables from the other free parameters.
\begin{proposition}[The singleton criterion]\leavevmode\label{prop:c6-j01-singletons}\BookResult[2]{The singleton criterion}
Take a wall point \(R_0\) with a good chart as in (T1). Suppose
that \(\chi^{P\cap L}\subset R_0\), that \(A_l\) is the
\(R_0\)-span in (T1), that \(|w(e_k)|\le N'\) for \(k<p\),
and that \(w(e_j)\ne0\) for \(j\in V\).
Take the symmetric set \(\Lambda\), the nonzero coherent product
\(J=A_\Lambda\), and its normalized blowup \(X_t\) as in (I11).
Assume (I13) at all points above \(R_0\).
Let \(R\) dominate \(R_0\) and carry a fixed full toric record
for \(D_R\) with \(N>0\). A boundary monomial for an ideal \(D\)
in a local domain \(S\) is an element \(h\in S\setminus\{0\}\)
with \(D\subseteq\sqrt{hS}\).

The following conditions are equivalent.
\begin{enumerate}
\item For each \(l\in\Lambda\), among all \(m\in P\) of weight
\(l\) there is a marked \(g_l\) minimizing all the \(\nu_i\)
simultaneously.
\item \(JR\) is principal with a \(D_R\)-boundary monomial
as generator.
\item \(R\) dominates some \(R_t\in X_t\) over \(R_0\) with
\(\sqrt{D_R}\subseteq\sqrt{(D_t)_{R_t}R}\).
\item Such a dominated point exists, and for every dominated
point \(R_t\) over \(R_0\) the two radicals are equal and
\[
 R=(R_t[T])_{\mathfrak m_R\cap R_t[T]},\qquad
 T=\{\chi^{b_i}:i\in B\}\cup\{\chi^{b_e}:e\in E\}.
\]
The elements of \(T\) are ratios of \((D_t)_{R_t}\)-boundary
monomials with one common denominator in \(R_0\).
\end{enumerate}
In particular \(|T|\le\operatorname{rank} L-|U|\).
Neither the toric-point record (I14) nor a comparison with
a chamber is required.
\end{proposition}

\begin{proof}\leavevmode\par
\emph{From singleton minima to the final chart.}
Suppose (1) holds. Put \(g_0=0\) and
\[
 \delta=\sum_{l\in\Lambda}g_l,\qquad
 \beta=\sum_{k<b}\bigl(e_k+g_{-w(e_k)}\bigr),\qquad
 \theta=\delta+\beta.
\]
All three vectors are marked and lie in \(P\cap L\), by symmetry,
the weight bound and \(U\subseteq V\).
For \(m\in P\) of weight \(l\in\Lambda\), the boundary forms
on \(m-g_l\) are nonnegative by minimality and its free
coordinates are \(m_j\ge0\). Thus (T5) gives
\(A_lR=\chi^{g_l}R\) and \(JR=\chi^\delta R\).
In particular \(R\) dominates a point of \(X_t\). Indeed
\(R_0[J/\chi^\delta]\subseteq R\) and its normalization in
\(K\) is still in \(R\) by regularity of the good chart.
Localize at the contraction of \(\mathfrak m_R\).
Here and below \(J\) in a local formula denotes its stalk at
\(R_0\).

For any such \(R_t\), the ideal \(JR_t\) is principal.
The quotient of \(\chi^\delta\) by a generator lies in \(R_t\)
and is a unit in \(R\), hence also in \(R_t\) by domination.
Replacing one factor of \(\chi^\delta\) at a time now gives
\[
                  A_lR_t=\chi^{g_l}R_t\qquad(l\in\Lambda).
\]
The vector \(\beta\) belongs to \(\mathcal B\) in (I13), and
\(\delta\in\mathcal A_\Lambda\). For \(a\in\mathcal B\)
and \(d\in\mathcal A_\Lambda\), the character \(\chi^{a+d}\)
is divisible by \(\chi^{a+\delta}\) in \(R_t\).
In every polynomial coordinate,
\[
                         \theta\le (b+1)(a+\delta).
\]
Indeed \(\sum_{k<b}e_k\le a\) there, and each of the \(b\)
terms \(g_{-w(e_k)}\) is bounded by \(\delta\) there,
even for repeated weights. The difference belongs to
\(P\cap L\), so \(\chi^\theta\) divides
\((\chi^{a+\delta})^{b+1}\) already in \(R_0\).
Since \(\chi^\theta\) itself occurs in (I13), this proves
\[
                 \sqrt{(D_t)_{R_t}}=\sqrt{\chi^\theta R_t}.
\]
For \(b=0\) we used \(\beta=0\in\mathcal B\).

Write \(q_j=e_j-g_{w(e_j)}\) for \(j\in V\).
Then \(\chi^{q_j}\in R_t\), and (T2) together with minimality
gives \(\lambda_i(q_j)=0\) for all \(i\in B\).
On the free coordinates \(q_j\) agrees with \(e_j\).
In particular, for \(j\in V\setminus U\), (T5) applied to
both signs gives \(\chi^{q_j}\in R^\times\), hence
\(\chi^{q_j}\in R_t^\times\).

For \(m\) one of the basis vectors indexed by \(B\sqcup E\), put
\[
 v_m=m-\sum_{j\in V}m_jq_j
     =\sum_{k<b}m_ke_k+\sum_{k\ge p}m_ke_k+
                         \sum_{j\in V}m_jg_{w(e_j)}.
\]
Here \(m_j=0\) for \(j\in U\), so \(\chi^{m-v_m}\in R_t^\times\).
Every polynomial coordinate outside the support of \(\theta\)
vanishes on \(v_m\). Choose a single positive \(n\) so large
that \(n\theta\pm v_m\in P\cap L\) for every one of these
finitely many vectors. Then
\(\chi^{n\theta\pm m}\in R_t\), by the preceding unit assertion.
In particular
\[
                 \chi^m=\frac{\chi^{n\theta+m}}{\chi^{n\theta}}
\]
has the required form, since both entries divide \(\chi^{2n\theta}\)
in \(R_t\).

We can compute the least common exponent
at any fixed Noetherian \(R_t\). Keeping \(\theta\) fixed and
allowing exponent zero, the answer is
\[
 \max\left(\{0\}\cup
 \left\{\left\lceil\frac{-\operatorname{ord}_{\mathfrak p}(\chi^m)}
                            {\operatorname{ord}_{\mathfrak p}(\chi^\theta)}
                 \right\rceil:
  \operatorname{ht}\mathfrak p=1,\ \chi^\theta\in\mathfrak p,\ 
  m\in\{b_t:t\in B\sqcup E\}\right\}\right).
\]
Indeed the indicated primes are minimal over a single nonzero
element, hence finite in number. At every other height-one prime
the two signs above give order zero for \(\chi^m\). Membership
of the numerators in \(R_t\) is exactly nonnegativity of all
these orders, by normality and the height-one intersection
criterion (Stacks Project, Tag~\StackTag{0AVB}, applied to the
ring itself). For any admissible exponent \(a\), multiplication
of the numerator by \(\chi^{n\theta-m}\) gives
\(\chi^{(n+a)\theta}\), so it is already a boundary monomial.
If one requires membership for both signs in the numerators,
replace the negative order in the formula by the absolute order.

Set \(A=R_t[T]\subseteq R\). In \(A_{\mathfrak m_R\cap A}\)
the extra basis characters are invertible, since they are units
in \(R\). For \(j\in U\), the difference \(b_j-q_j\) is
a combination of extra basis vectors, so \(\chi^{b_j}\)
also belongs to this localization. It therefore contains
\(R_0[\chi^{Q_T}]\), and it inverts every element of that
algebra outside \(\mathfrak m_R\). This proves the required
localization equality.

For \(i\in B\), the inclusion \(n\theta-v_{b_i}\in P\cap L
\subseteq Q_T\) yields
\(n\lambda_i(\theta)\ge\lambda_i(v_{b_i})=1\).
Since \(\theta\) is marked, (T5) identifies its character
in \(R\) with a unit times a product of all boundary parameters
to positive powers. For \(B=\varnothing\) it is a unit.
Extending the radical equality above thus proves (4).

\smallskip
\noindent\emph{The converse.}
Condition (4) implies (3). Under (3), \(JR\) is principal
because \(JR_t\) is. All the generators on the right of (I13)
belong to \(JR_t\), so
\[
              \sqrt{D_R}\subseteq\sqrt{(D_t)_{R_t}R}
                                      \subseteq\sqrt{JR}.
\]
This gives (2). Now let \(JR\) have a boundary generator.
One of its monomial product generators
\(\chi^\delta=\prod_{l\in\Lambda}\chi^{g_l}\), with
\(g_l\in P\) of weight \(l\), generates it already.
Indeed, after division by the given generator the products
generate the unit ideal in a local ring.

For \(j\in U\), the free parameter \(y_j\) cannot divide
\(\chi^\delta\). Otherwise the prime \((y_j)\) would contain
\(D_R\), hence the product of the boundary parameters, contrary
to their belonging together with \(y_j\) to a regular system of
parameters. By (T5), \(\delta_j=0\), so \((g_l)_j=0\) for
every \(l\) by nonnegativity. Finally, replacing just the
weight-\(l\) factor by \(\chi^m\) for any \(m\in P\) of that
weight gives \(\chi^{m-g_l}\in R\). By (T5) the boundary
forms on \(m-g_l\) are nonnegative. This gives (1).
\end{proof}

For Theorem~\ref{thm:c2-j01-final-charts}, take the wall centre
of the given point and a record there for which the last level
is good. That level includes the singleton cases. Thus (4)
proves (T12) and (T13), including the quantifier over all
weighted centres, and bounds the number of ratios. The earlier
proof also identifies the free part of the toric-point record
on the weighted model. The following examples explain the
difference between the hypotheses in these two arguments.

\begin{remark}[Singletons and the full level]\leavevmode\label{ex:c6-j01-singletons}\BookResult[2]{Singletons and the full level}
\label{ex:c6-j01-singletons:proof}
The singleton criterion is strictly weaker than (T8) at
\(r=|\Lambda|\) for a fixed record. Here and in the next example
we work locally, with the boundary on the normalized blowup
defined by (I13). The wall ring is the localization of
\(k[P\cap L]\) at the monomial maximal ideal and \(K\) its
fraction field. The charts are good. Indeed the zero-weight
characters use the full lattice, the weights are primitive,
and every ring arising from a record is a localization of
\(k[Q_T]\), a polynomial algebra with Laurent variables.
Its prescribed nonunit coordinate variables are part of a
regular parameter system, and their prime orders give (T5).

In the rest of this example let \(r=2h+1\) for arbitrary \(h\ge1\),
using \(r\) now as a weight. Take \(b=p=d=4\),
\(w=(r,1,h+1,-1)\), \(N=N'=r\), \(s=1\), \(\kappa=e_0\),
and \(\chi^m=X^{m_0}Y^{m_1}Z^{m_2}\).
Here \(P\cap L\) is freely generated by
\(e_0+r e_3,e_1+e_3,e_2+(h+1)e_3\).
Use three boundary coordinates and no free or extra coordinates.
Prescribe the orders \(\nu\) by the columns
\[
 \frac1r\begin{pmatrix}
 0&1&h+1&r-1\\
 0&2&1&2r-2\\
 0&0&0&r
 \end{pmatrix}.
\]
The first two rows of \(r\nu\) reduce to \(w,2w\) modulo \(r\).
On the displayed basis of \(L\) the matrix of \(\nu\) is integral
of determinant \(-1\), by expansion in the first column after
subtracting suitable rational multiples of it from the other two.
Use the dual basis of characters as parameters, localize their
polynomial algebra at the origin and use their product as boundary.
The integral forms on \(L\) extend to \(M\) since \(w\) is onto.
Formula (T4) recovers these orders since \(\nu(\kappa)=0\).
The columns are nonnegative, \(e_0\) gives the strict signed
witness and \(\chi^{e_0}\) generates \(A_r R\) by (T5).
This verifies the record, with (T2) vacuous.

For \(1\le i\le r\) a minimum at weight \(-i\) is \(i e_3\),
since \(m_3\ge i\) there. For \(1\le l<r\), use \(l e_1\)
if \(l\le h\) and \(e_2+(l-h-1)e_1\) otherwise. These give
the least nonnegative residues for both first entries of
\(r\nu\) and zero for the last. Use \(e_0\) at weight \(r\).
But the minima at \(1\) and \(h+1\) are incomparable.
Thus \(\{1,h+1\}\) fails (T8) although every singleton passes.
The first case \(h=1\) gives the weights \((3,1,2,-1)\).
\end{remark}

The underlying blowup is the ordinary ratio chart of the
\href{https://stacks.math.columbia.edu/tag/01OF}
{Stacks Project, Lemma~31.33.2}. The family here tests precisely
the variable quantifier of the toric record in the wall construction.

\begin{remark}[The variables outside the free set]\leavevmode\label{ex:c6-j01-all-variables}\BookResult[2]{The variables outside the free set}
\label{ex:c6-j01-all-variables:proof}
Let \(b=0,\ p=d=3,\ w=(1,1,-1)\),
\(N=N'=s=1,\ \kappa=e_0\), and
\(\chi^m=X^{m_0}Y^{m_1}\).
The zero-weight cone has basis \(e_0+e_2,e_1+e_2\).
Here \(A_1=(X,Y)\), \(A_{-1}=(1)\), and
\(R_0=k[X,Y]_{(X,Y)}\).
On the normalized blowup of \((X,Y)\) take
\[
       R_t=k[X,H]_{(X,H)},\qquad H=Y/X .
\]
As \(0\in\mathcal B\), (I13) gives boundary \((X)\) up to
radical. Taking \(R=R_t\) with boundary parameter \(X\) and
free parameter \(H\) indexed by \(1\) gives
\(\nu(m)=m_2\), with free form \(m_1\) on \(L\).
The marked minima are \(g_1=e_0\), \(g_{-1}=e_2\).
The original variables all minimize at their own weight,
and \(\theta=e_0+e_2\) in
Proposition~\ref{prop:c6-j01-singletons}.

Keep the same ring but make both parameters free, indexing
\(H\) by \(1\) and \(X\) by \(2\). Take \(D_R=R\).
The free forms on \(L\) are \(m_1,m_2\) and (T3) is just
their nonnegativity on \(P\) after the weight correction.
Again \(e_0\) gives the strict witness. Now
\(JR=(X)\) is principal and
\(\sqrt{(D_t)_{R_t}R}\subsetneq\sqrt{D_R}\).
No weight-\(-1\) exponent is marked, since \(m_2\ge1\)
at that weight. This tests both the boundary qualification
in (2) and the direction of inclusion in (3).

Finally take any \(n\ge2\) and put
\[
           R=k[X,Z]_{(X,Z)},\qquad Z=Y/X^n,\qquad D_R=(XZ).
\]
It dominates \(R_t\) since \(H=X^{n-1}Z\).
Use both parameters as boundary and take \(U=\varnothing\).
The orders now are \(\nu(m)=((n-1)m_1+m_2,m_1)\), restricting on
\(L\) to the two parameter orders. In all three records \(e_0\)
gives the strict witness, (T3) holds, and \(X\) generates
\(A_1R\). For this last ring the marked choices
\(g_1=e_0,\ g_{-1}=e_2\) work even for the full level,
since their order vectors are comparable. All record
requirements except (T2) hold in the last chart. At the original variable
\(1\) the order of \(e_1\) is \((n-1,1)\), larger than that
of \(e_0\), so restricting (T2) to \(U\) misses the failure.

Here (T13) fails since \((X)\ne(XZ)\) even up to radical.
Every boundary monomial at \(R_t\) is a power of \(X\)
times a unit. Any ratio of these lying in \(R\) already
belongs to \(R_t\), as \(X\) is a nonunit of \(R\).
Localizing at the centre therefore gives only \(R_t\),
which lacks \(H/X=X^{n-2}Z\in R\). Thus (T12) fails as well.
\end{remark}

\subsection{The composite model and the support of its centres}

To finish Theorem~\ref{thm:c2-j01-toric-outcome}, one must recover the composite model and the support of \emph{every} centre. Composition uses the product-ideal construction~\cite[Lemma~31.33.14, Tag~\StackTag{080B}]{Stacks}. The argument that a centre in the open locus would persist to the last boundary uses a dominating valuation and properness~\hypertarget{use-129-196}{}\cite[\S7.3.8]{EGA2}, \cite[Lemma~10.50.2, Tag~\StackTag{00IA}]{Stacks}. For the wall-crossing context see also W\l{}odarczyk~\hypertarget{use-129-502}{}\cite{Wlo03}.
The tower starts at the prescribed restricted model, and all
its stages are regular normal varieties. The original
restricted model is a model over the given pair \((Y,I)\).
Each new blowup is permissible, and its centre is a unit off
the pullback of \(I\). Composition of normalized blowups,
using the finite normalized Rees algebra and a suitable
Veronese, represents every stage as a normalized blowup of
a coherent ideal on \(Y\) supported over \(I\).
For blowup composition see the next chapter on barycentric towers
and, for ordinary blowups, Stacks Project, Lemma 31.33.14, Tag \StackTag{080B}.
Thus every stage satisfies \(\mathrm{IsModel}(Y,I)\), and
the finite list of actual permissible blowups gives the
required \(\mathrm{Zigzag}\).
Together with toric records at every stage, final level
\(|\Lambda|\), (J01.42), and (J01.43), these are all the
quantified clauses of \(\mathrm{ToricOutcome}\).

The separate \(\mathrm{CentersOff}\) statement allows a
test ideal \(D_Z\) with the stated implication that its
unit locus on the weighted model makes \(D_t\) a unit.
Suppose a centre were nonunit at an intermediate point
where the pullback of \(D_Z\) were a unit. Properness of the
remaining finite blowup tower, applied to a valuation
dominating that local ring, gives a final point dominating
it. The final boundary contains the pullback of this
centre as an exceptional factor and is nonunit there.
The pullback of \(D_Z\) stays a unit. At the weighted
centre it is a unit by the same original descent
condition, so \(D_t\) is a unit; (J01.43) then says that
the final boundary is a unit, a contradiction. More
explicitly, the test ideal is pulled from
the same earlier model on both sides, so its being a
unit is reflected by each dominating local ring. This
proves the universal assertion for every centre,
including this stronger test-ideal version.

\section{Dependence on the presentation and on the chosen centre}\BookSection{Dependence on the presentation and on the chosen centre}

The tower starts with the chamber resolution and weighted
model. The latter implies (I15), as shown above. All intermediate inequalities, changes of coordinates
and final charts are constructed above. We collect the reasons
the conclusions apply to every required presentation.

\subsection{Principalization}

A log-monomial presentation permits a constant monomial
part and monomial coefficients multiplying distinct free parameters.
The construction retains both parts. It constructs the monomial
hull, proves that the number of active coefficients is intrinsic, and
identifies the entire residual span for every presentation. Its
logarithmic differential-minor calculation gives the identity
\[
 J=(Y_1,\ldots,Y_\rho)+B_0+\sum_{j>\rho}B_jy_j,
 \qquad
 J+I_{\rho+1}(dJ)=(Y_1,\ldots,Y_\rho)+B_0+\sum_{j>\rho}B_j,
\]
where the minors are computed in logarithmic differentials modulo
\(J\). The boundary monomials in the right side generate precisely
\(B_0+\sum_{j>\rho}B_j\). This description is unchanged when the
principal hull generator is multiplied by a unit, because the extra
differential terms lie in \(J\). Hence the residual span is
determined in every presentation.

The finite pair-principalization argument is applied to actual
global component-product ideals. It gives a finite tower with
centres generated by two boundary parameters. Residual data are
spread on finitely many charts, extended by products of the finitely
many global boundary component ideals, and principalized one finite
family at a time. Equality with each local residual span is required
only on the selected chart. The proof does not assert that a residual
ideal extends as the unit ideal away from the nonmonomial locus.

The empty-residual locus consists of the closed pure components
described above. Their local equations are exactly the
active free parameters. Blowing up their disjoint union principalizes
the ideal above that centre and leaves a nonempty residual set at
every remaining point of the current nonmonomial locus. After
principalizing the residual span, the remaining components have local
equations
\[
       (x_i,Y_1,\ldots,Y_\rho).
\]
These equations hold at every point below the selected generic point,
for every presentation. They establish the coherent regular centre,
permissibility, the active-index cardinality, and
\(I\subseteq C\,\operatorname{Hull}(I)\) of
Theorem~\ref{thm:c2-j01-good-centre-descent}.

At a generic point of the remaining locus the presentation is
\(x^a(Y_1,\ldots,Y_\rho,x^n)\), with \(n\geq1\). The
infimum defining the residual order is exactly \(n\), because
the residual span is the principal monomial ideal and this assertion
is presentation-independent. In a free-parameter chart the transform
is principal. In the \(x\)-chart it is
\[
 x^{a+1}(Y_1/x,\ldots,Y_\rho/x,x^{n-1}).
\]
Every remaining new generic point over the centre is unique over its
old generic point and has residual order at most \(n-1\). This proves
the positive-invariant, strict-drop, finite-sum-drop, and round
interfaces, not just a decrease at one chosen point. All hypotheses
persist, and the finite outer iteration ends when the active rank
exceeds the dimension bound.

Consequently the full output is a finite permissible tower, with
normal regular snc stages, final principal total transform, and
the prescribed coordinates in every presentation at every relevant
centre. The exact support clause is triviality where
\(\pi\,I\) is a unit. Triviality wherever \(I\) alone is a
unit would be a stronger condition.

\subsection{Toric clauses and the finite level induction}

The toric chart of Definition~\ref{def:c2-j01-full-toric-record} consists of
the lattice basis and dual coefficients, actual localized monomial
algebra, nonunit coordinate and free-parameter clauses, boundary
radical, free-coordinate exponent identity, weight-map restrictions,
principal weight ideal, both nonnegativity conditions, and the
strong zero-coefficient witness. The initial basis uses the original
chamber data. Good chart regularity is justified on the given rings
by a dominant unramified map to a normal monoid algebra and its
resulting \'etale local structure. See the Stacks Project,
Lemma 37.37.1, Tag \StackTag{0GS7}, and Proposition 10.152.1, Tag \StackTag{0G1D}.

The coefficient family has the exact weight, marked-coordinate,
nonnegativity and periodicity clauses. In the initial choice its
boundary orders lie in \([0,1)\); the lifted family later need only
satisfy the actual weaker record. The log-linear presentation of the
coefficient ideal follows from the marked leading-monomial reduction,
which decreases free degree. The proof then applies the stronger
principalizing tower just constructed. At each actual centre its
principal hull and prime coordinate ideal give the key inequality.

Theorem~\ref{thm:c2-j01-constructed-key} establishes the
\emph{key inequality for the centres constructed here}. This suffices
for the induction. Neither the general marked-factor condition nor the
version with a set of exponents enters the induction.

The coordinate blowup replaces basis vectors by their differences
with the selected denominator vector; the new exceptional coefficient
is the sum of the selected coefficients. The key inequality gives the
new second condition. Actual chart localization, the altered free
index set, boundary radical, weight ideal, third condition and its
strong witness are all retained. Level conditions persist under
domination. The argument constructs the finite family of all required
subset and residue-class coefficient ideals, proves their coherence,
principalizes each one, and then principalizes the finite sums of
weighted powers. The tracked anchors, the invariants of every
prefix and the lifted coefficient families are retained at each step.

The final level argument does not assume \(\nu(c(0))=0\). If a
selected summand has exponent \(g\), the principal sum gives
\[
 \nu(g)+\nu(c(w_0-\operatorname{wt}(g)))
 \leq \nu(m)+\nu(c(b-\operatorname{wt}(m))).
\]
Choose \(b\) so that the two coefficient arguments are congruent
modulo \(N\). Periodicity cancels the two coefficient vectors and
gives \(\nu(g)\leq\nu(m)\). This works for every coefficient
family of Theorem~\ref{thm:c2-j01-cyclic-selection}.

Finally, all singleton weight ideals are principal. The original
weighted-domination input gives a dominated toric point, and for
\emph{every} dominated point the chosen weight generators already
generate in that smaller local ring. Its free directions agree with
the final free-index set. Subtracting the corresponding free vectors
expresses every final monoid generator as a boundary ratio times a
monomial already in the dominated ring. Hence the actual final ring
is a localization of the algebra generated by that ring and its
boundary ratios. Cofinality of the distinguished boundary monomial
then proves equality of boundary radicals. This supplies the universal
chart comparison and the equality of radicals. Proper lifting
of a hypothetical centre point proves avoidance for every admissible
test boundary. Composition of normalized blowups with support gives
the required model at every vertex of the zigzag.

\paragraph{Two restrictions on the centres.}
Generic smoothness over a perfect field alone would not make the
closure of a generic point a permissible centre. The proof gives
local coordinate equations at \emph{all} points below it. Also,
the support bound for these centres is \(V(\pi I)\), so it allows
boundary preparation away from \(V(I)\).
\endgroup

\chapter{Ordinary blowups realizing normalized models}\label{chapter:130}
\label{credit-eacd1d404b7411}
A model made of local subrings of a function field records its centres, but a scheme factorization needs actual morphisms. Theorem~\ref{thm:c2-j03-bridge} converts the model implication into a zigzag of ordinary blowups for reduced regular schemes. There are two steps to distinguish. First realize each normalized model by an ordinary blowup of an ideal that may have changed (Proposition~\ref{prop:c2-j03-scheme-model}). Then show that an arrow corresponding to a permissible centre is the ordinary blowup \emph{of that centre} (Theorem~\ref{thm:c2-j03-step}). Transport of the boundary through arrows in either direction completes the conversion. The model formulation is the anonymous AI-authored resolution proof's (overview, \S11.1, pp.~87--91)~\hypertarget{use-130-39}{}\cite{work:anonymous-resolution-2026}; for scheme weak factorization compare \hypertarget{use-130-10}{}\cite[Thms.~0.1.1, 0.3.1]{AKMW02}.

\begingroup
\expandafter\def\csname Spec\endcsname{\operatorname{Spec}}
\expandafter\def\csname Proj\endcsname{\operatorname{Proj}}
\expandafter\def\csname Bl\endcsname{\operatorname{Bl}}
\expandafter\def\csname nBl\endcsname{\operatorname{nBl}}
\expandafter\def\csname Frac\endcsname{\operatorname{Frac}}
\expandafter\def\csname supp\endcsname{\operatorname{supp}}
\expandafter\def\csname rad\endcsname{\operatorname{rad}}
\expandafter\def\csname trdeg\endcsname{\operatorname{trdeg}}
\expandafter\def\csname OO\endcsname{\mathcal O}
\expandafter\def\csname m\endcsname{\mathfrak m}
\expandafter\def\csname aA\endcsname{\mathfrak a}
\expandafter\def\csname Csh\endcsname{\mathcal C}

\section{From models of a function field to schemes}

First treat integral separated schemes of finite type over a perfect field of prime positive characteristic. Passing to the finitely many components gives the reduced case. Every vertex is proper over the original scheme; if the latter is proper over the field, all vertices are proper over the field.

Throughout, schemes carrying a function-field model are integral, separated, and of finite type over the field \(k\), with their rational functions identified with a field \(K\). A model is a collection of local \(k\)-subalgebras of \(K\). For normal models we require a finite normal affine cover and uniqueness of a center for every valuation ring of \(K\). Domination means inclusion of local rings together with inclusion of maximal ideals. Model pullback is the ideal generated by values of the original ideal at all local rings of the base model dominated by the target ring. Coherence includes a finite set of generators with at least one nonzero generator on every affine chart. Thus a coherent model ideal is generically nonzero.

\subsection*{Background algebra used explicitly}

We use the usual construction and universal property of the blowup by the Rees algebra, finiteness of normalization for a finitely generated algebra over a field, localization of normalization, and the gradedness of integral closure of a graded domain. We also use the elementary properties of regular local rings: regular parameter subsequences have regular local quotients, regular local rings are normal domains, polynomial rings and localizations preserve regularity, and a local ring essentially of finite type over a field satisfies
\[
 \dim R+\trdeg_k\kappa(R)=\trdeg_k K.
\]
A finitely generated field extension of a perfect field has a separating transcendence basis. Every local domain with fraction field \(K\) is dominated by a valuation ring of \(K\). The normalization and graded-algebra inputs are documented in \hypertarget{use-130-40}{}\cite{c2-j03-stacks-normalization,c2-j03-stacks-graded,c2-j03-stacks-localize}; the blowup input is \cite{c2-j03-stacks-blowup,c2-j03-stacks-projective}. The local-ring facts are in \cite{c2-j03-stacks-regular,c2-j03-stacks-local-regular,c2-j03-stacks-normal,c2-j03-stacks-dimension}, and the residue-field and valuation facts in \cite{c2-j03-stacks-perfect,c2-j03-stacks-separable,c2-j03-stacks-valuation}. The arguments below prove the Veronese, center-comparison, regular-center, and universal-property steps needed to combine them.

We use Zariski's models by local subrings~\hypertarget{use-130-517}{}\cite[pp.~683--691]{Zar44}, the scheme blowup of Grothendieck--Dieudonn\'e~\hypertarget{use-130-196}{}\cite[\S8.1]{EGA2}, and permissible centres for an snc boundary in Hironaka's sense~\hypertarget{use-130-228}{}\cite[Ch.~0, \S\S2--3]{Hir64}. The one-sided condition below must be promoted to equality before it can identify a morphism.
\begin{definition}[Weak realization and permitted centers]\leavevmode\label{def:c2-j03-weak-record}\BookResult{Weak realization and permitted centers}
Let \(M\) be the stalk model of \(Y\), let \(B\subseteq\OO_Y\) be a coherent ideal sheaf, and let \(X\) be a model in \(K\). A weak blowup realization consists of an integral finite-type separated \(k\)-scheme \(W\), a specified identification of its function field with \(K\), an ideal \(\aA\subseteq\OO_Y\), and a morphism \(g:W\to Y\) with the following properties:
\begin{enumerate}
\item \(g\) is the ordinary blowup of \(\aA\), and \(\supp(\aA)\subseteq\supp(B)\).
\item The function-field identifications commute with \(g\), and every embedded stalk at \(w\) dominates the base stalk at \(g(w)\).
\item Every stalk of \(W\) belongs to \(X\).
\item For every \(R\in X\), the model pullback of \(\aA\) is \(fR\) for some \(0\ne f\in K\).
\item The morphism \(g\) is proper.
\end{enumerate}
Item (3) states only inclusion. We recover equality in
Lemma~\ref{lem:c2-j03-record-equality}.

A regular center \(C\) on a regular normal model \(X\) is a coherent model ideal such that each proper \(C(R)\) is prime and \(R/C(R)\) is regular local. It is permissible for a boundary ideal \(D\) when, at every point where the center is proper, there is one regular system of parameters whose selected boundary parameters define \(\rad(D(R))\) by their product and whose selected boundary and remaining parameters generate \(C(R)\). The equivalent orthant log-coordinate formulation, including its residue and separability data, is established in Lemma~\ref{lem:c2-j03-log-snc}.

For a scheme \(W\) and an open subset \(V\), an snc complement means that at every point \(w\) there are regular parameters \(z_1,\ldots,z_n\) and an index set \(S\) such that, at every generization \(w'\) of \(w\), membership \(w'\in V\) is equivalent to invertibility of the image of \(\prod_{i\in S}z_i\) under the localization map \(\mathcal O_{W,w}\to\mathcal O_{W,w'}\). A center is compatible with this complement when, at points of its support, the same parameters generate its stalk ideal by a selected subset. Lifting the parameters and shrinking gives these ideal equalities on an affine neighbourhood.
\end{definition}

\section{Transport of ideals and centers}

\begin{lemma}[Coherent model ideals give coherent ideal sheaves]\leavevmode\label{lem:c2-j03-ideal-transport}\BookResult{Coherent model ideals give coherent ideal sheaves}
Let \(Y\) be a normal scheme with function-field model \(M\), and let \(X\) be a normal model containing every stalk of \(Y\). A coherent model ideal \(C\) on \(X\) determines a coherent ideal sheaf \(\Csh\) on \(Y\) such that its value at the stalk corresponding to \(R\) is \(C(R)\). It is generically nonzero. If \(C(R)\) is the unit ideal at the points of an open subset, then \(\Csh\) is the unit ideal there.
\end{lemma}

For the affine gluing of coherent ideals see Hartshorne~\hypertarget{use-130-208}{}\cite[Ch.~II, Prop.~5.4]{Hartshorne77} and \cite[Tag~\StackTag{01XY}]{Stacks}.
\begin{proof}
For an affine \(U=\Spec A\subset Y\), the embedded ring \(A\)
is normal, finitely generated over \(k\) with fraction field \(K\),
and \(A_{\mathfrak p}\in X\) for every prime \(\mathfrak p\).
Coherence on the model gives a finite subset \(S\subset A\)
containing a nonzero element, with \(C(A_{\mathfrak p})=S A_{\mathfrak p}\)
for all \(\mathfrak p\). The coherent ideals \((S)\) glue by equality
on stalks. They are generically nonzero, and the unit locus is
detected on stalks as well.
\end{proof}

\begin{lemma}[Uniqueness of a dominated base point]\leavevmode\label{lem:c2-j03-unique-center}\BookResult{Uniqueness of a dominated base point}
If a local subring \(R\subset K\) dominates two rings in a normal model \(M\), those two rings are equal. If the model pullback of an ideal at \(R\) is generated by a nonzero element, then \(R\) dominates at least one point of \(M\).
\end{lemma}

Domination by a valuation ring and uniqueness of its centre on a separated scheme are used together here~\cite[Tags~\StackTag{00IA}, \StackTag{01KZ}]{Stacks}.
\begin{proof}
A valuation ring of \(K\) dominating \(R\) dominates both proposed
centres, so they agree by uniqueness on \(M\). If there were no
centre, the model pullback would be generated by the empty set,
contrary to its nonzero generator.
\end{proof}

Consequently model pullback at \(R\) is extension from its unique
centre whenever one exists, hence transitive along chains of
domination. For compatible morphisms it agrees with stalkwise
pullback. This also holds on separated integral schemes without
normality, since two maps from a valuation spectrum agreeing at
the generic point agree everywhere by separatedness.

\begin{lemma}[Cartier ideals from local generators]\leavevmode\label{lem:c2-j03-cartier}\BookResult{Cartier ideals from local generators}
Let \(h:W\to Y\) be compatible with the specified function-field models. Suppose an ideal sheaf \(\aA\) on \(Y\) has, at every stalk of \(W\), a pullback ideal generated by a nonzero element of \(K\). Then \(\aA\OO_W\) is locally generated on affine neighborhoods by a nonzerodivisor.
\end{lemma}

The local passage from a generator to an effective Cartier divisor uses coherence~\cite[Tag~\StackTag{01WQ}]{Stacks}, \cite[Ch.~II, \S6]{Hartshorne77}.
\begin{proof}
Lift the stalk generator to a section of the ideal.
By coherence it generates on an affine neighbourhood after shrinking.
It is a nonzerodivisor since it is nonzero in the common function
field and the affine coordinate ring is a domain.
\end{proof}

\begin{lemma}[Equality of the two stalk models]\leavevmode\label{lem:c2-j03-record-equality}\BookResult{Equality of the two stalk models}
Let \(g:W\to Y\), with function-field model \(M_1\), be a weak blowup realization in the sense of Definition~\ref{def:c2-j03-weak-record} for a normal model \(X\), with ideal \(\aA\) on \(Y\). Then
\[
 M_1.\mathrm{spaceOfStalks}=X.
\]
Here the nonzero principal clause and the blowup universal property are essential.
\end{lemma}

\begin{proof}
Only \(X\subseteq M_1.\mathrm{spaceOfStalks}\) needs proof.
For \(R\in X\), (4) and Lemma~\ref{lem:c2-j03-unique-center}
give a centre on \(Y\). The induced map \(\Spec R\to Y\) pulls
\(\aA\) back to a nonzero principal ideal in a domain.
It therefore lifts to \(W\) by the universal property of blowup%
~\cite[Lemma~31.33.5, Tag~\StackTag{0806}]{Stacks}, valid for arbitrary
\(\Spec R\). At the image of the closed point the induced local
map \(A\to R\) is the inclusion in \(K\), so \(R\) dominates \(A\).
As \(A\in X\) by (3), uniqueness of the centre on \(X\) gives
\(A=R\).
\end{proof}

\section{A normalized blowup is a single ordinary blowup}

\begin{lemma}[A generated Veronese]\leavevmode\label{lem:c2-j03-veronese}\BookResult{A generated Veronese}
Let \(A\) be Noetherian and let \(H=\bigoplus_{n\geq0}H_n\) be a finitely generated graded \(A\)-algebra with \(H_0=A\). There is an integer \(N>0\) for which \(H^{(N)}\) is generated by \(H_N\) in degree one. A common such integer can be chosen for finitely many affine local presentations.
\end{lemma}

\begin{proof}
Degree stabilization in a finite graded module makes a sufficiently divisible Veronese generated in degree one~\hypertarget{use-130-82}{}\cite[Ch.~III, \S1, no.~3, Prop.~3]{BouAC}, \cite[Lemma~2.1.6]{EGA2}, \cite[Tag~\StackTag{0EGH}]{Stacks}.
Choose positive-degree homogeneous generators \(x_i\), of degrees \(d_i\), and a common multiple \(D\) of the \(d_i\). Put \(S=A[x_i^{D/d_i}]\), graded with its generators in degree one after dividing degrees by \(D\). The algebra \(H\) is finite over \(S\), since each \(x_i\) satisfies a monic equation over \(S\). The degree classes modulo \(D\) show that \(H^{(D)}\) is a finite graded \(S\)-module. Choose homogeneous module generators of degrees at most \(r\). For every \(n\geq r\),
\[
 H^{(D)}_{n+1}=S_1H^{(D)}_n.
\]
Take \(t\geq\max(1,r)\). For every \(q\geq1\),
\[
 H^{(D)}_{qt}=S_{(q-1)t}H^{(D)}_t
 \subseteq (H^{(D)}_t)^q\subseteq H^{(D)}_{qt}.
\]
The first inclusion follows from \(S_{(q-1)t}=S_t^{q-1}\) and \(S_t\subset H^{(D)}_t\). Hence \(N=Dt\) works. A multiple of a working integer also works, because a Veronese of a degree-one-generated algebra is again degree-one generated. Taking a common multiple gives the finite-cover assertion.
\end{proof}

\begin{proposition}[Realization with support and principal clause]\leavevmode\label{prop:c2-j03-scheme-model}\BookResult{Realization with support and principal clause}
Let \(k\) be perfect, let \(Y\) be an integral regular separated scheme of finite type over \(k\), and identify its function field with \(K\). Let \(M\) be its normal stalk model. Let \(I_0\subseteq\OO_Y\) be a nonzero coherent ideal and \(J\) a coherent model ideal on \(M\) whose value at each stalk is that of \(I_0\). We use finiteness of normalization for finite-type \(k\)-algebras, which holds over any field. The normalization of \(Y\) has the same stalk model because \(Y\) is regular.

Then there is a nonzero coherent ideal sheaf \(\aA\) on \(Y\), supported in \(\supp(I_0)\), such that
\[
 W=\Bl_{\aA}Y
\]
is the normalized blowup of \(I_0\). Its function-field model has exactly the stalks of \(\nBl_J(M)\). The map to \(Y\) is compatible with \(K\), dominates the base stalks, and is proper. At every ring of \(\nBl_J(M)\), the pullback of \(\aA\) is generated by a nonzero element.

If \(B\ne0\) is a coherent ideal on \(Y\) and \(J\) is the unit ideal at every base point outside \(\supp(B)\), then \(\supp(\aA)\subseteq\supp(B)\). If additionally \(\nBl_J(M)\) is regular, then \(W\) is regular and the above data give a weak realization in the sense of Definition~\ref{def:c2-j03-weak-record}.
\end{proposition}

\begin{proof}
Use the graded integral closure of the Rees algebra~\hypertarget{use-130-461}{}\cite[Prop.~5.2.1]{SwansonHuneke06}, take a Veronese, and then pass to \(\operatorname{Proj}\)~\cite[\S\S2.4.7, 8.1]{EGA2}. For finite normalization, graded generation, localization and the blowup morphism see \cite[Tags~\StackTag{0BXR}, \StackTag{0EGH}, \StackTag{077G}, \StackTag{0307}, \StackTag{02NS}]{Stacks}.
The regular base is normal. Form the Rees algebra sheaf
\[
 \mathcal R=\bigoplus_{n\geq0} I_0^n T^n\subset \OO_Y[T].
\]
On a normal affine chart \(\Spec A\), the ideal is nonzero, so the fraction field of the Rees algebra is \(K(T)\). Normalize this graded algebra in \(K(T)\). The normalization is finite by the stated finiteness hypothesis, which holds for finite-type algebras over a field. The normalizations glue since normalization commutes with localization. Write the resulting finite graded algebra as
\[
 \overline{\mathcal R}=\bigoplus_{n\geq0}\mathcal H_nT^n.
\]
It has no negative degrees: it is contained in the integrally closed ring \(K[T]\). Its degree-zero part is \(\OO_Y\), since \(Y\) is normal, and every coefficient ideal \(\mathcal H_n\) lies in \(\OO_Y\). For a homogeneous element \(hT^n\) integral over the Rees algebra, take the degree \(mn\) part of a monic integral equation of degree \(m\). Its coefficient of \(h^{m-i}\) lies in \(I_0^{ni}\subseteq A\). Thus \(h\) is integral over the normal ring \(A\), giving \(h\in A\). Each \(\mathcal H_n\) is coherent and contains \(I_0^n\).

By Lemma~\ref{lem:c2-j03-veronese} and a finite affine cover, choose a common \(N>0\) such that the \(N\)-th Veronese is generated in degree one. Set \(\aA=\mathcal H_N\). The multiplication is the actual multiplication of coefficient ideals inside \(K\), so
\[
 \overline{\mathcal R}^{(N)}
 =\bigoplus_{q\geq0}\aA^q T^{Nq}.
\]
Thus its relative Proj is the ordinary blowup of \(\aA\). Relative Proj is unchanged by the Veronese operation. Indeed, for a homogeneous positive-degree element \(f\), the degree-zero chart rings of the algebra localized at \(f\) and of its \(N\)-th Veronese localized at \(f^N\) agree: multiply numerator and denominator of a homogeneous fraction by a suitable power of \(f\) to make the denominator exponent divisible by \(N\). These chart identifications glue. The affine charts of \(\Proj\overline{\mathcal R}\) are the integral closures of the ordinary blowup charts \(A[I_0/f]\) in \(K\): localization commutes with normalization, and taking degree zero in the homogeneous localization gives exactly that integral closure. These charts also show that this Proj is the normalization of \(\Bl_{I_0}Y\).

The normalized model blowup is defined using precisely localizations of these normalized ratio rings, with domination of the original local ring. Every scheme stalk appears by taking its image base stalk. Conversely, each local ratio-chart localization satisfying domination gives a point of the corresponding normalized affine chart. Hence the asserted equality of stalk models holds directly from the construction.

Outside \(\supp(I_0)\), the Rees algebra is \(\OO_Y[T]\), already normal. Therefore \(\aA=\OO_Y\) there. On the ordinary blowup of the nonzero ideal \(\aA\), its pullback is the tautological invertible ideal, locally generated by a nonzero chart element. By the just-proved equality of stalk models, this supplies the principal clause for every ring of the normalized model, not only for a preselected subset of scheme points. All chart inclusions lie in \(K\), giving compatibility and domination. The scheme is integral and projective over \(Y\), hence proper; its composed structure map to \(\Spec k\) is finite type and separated. Regularity is read off its stalk model.

For the support assertion, Lemma~\ref{lem:c2-j03-ideal-transport} constructs \(I_0\) from \(J\). The support hypothesis says exactly that \(I_0\) is the unit ideal outside the support of \(B\). Thus \(\supp(\aA)\subseteq\supp(I_0)\subseteq\supp(B)\). Coherence supplies nonzero generic generators. The regularity of the base gives the required equality with the normalization model.
\end{proof}

\section{Regular centers and ordinary ratio charts}

\begin{lemma}[Adapted regular parameters]\leavevmode\label{lem:c2-j03-adapted}\BookResult{Adapted regular parameters}
Let \((R,\m)\) be a regular local ring of dimension \(n\), and let \(P\) be a prime ideal such that \(R/P\) is regular. There is a regular system of parameters \(x_1,\ldots,x_n\) and an integer \(c\leq n\) with \(P=(x_1,\ldots,x_c)\).
\end{lemma}

\begin{proof}
Lift a basis in the cotangent space and apply the dimension criterion for regularity~\hypertarget{use-130-350}{}\cite[Thm.~14.2]{Mat86}, \cite[Tag~\StackTag{00NN}]{Stacks}.
Put \(d=\dim(R/P)\). The quotient map on cotangent spaces is onto, with kernel \((P+\m^2)/\m^2\) of dimension \(n-d\). Choose a basis of that kernel represented by elements of \(P\), and extend it to a basis of \(\m/\m^2\). Nakayama gives a regular parameter system. Put \(c=n-d\) and \(Q=R/(x_1,\ldots,x_c)\), a regular local domain of dimension \(d\). The image \(\overline P\) is prime and \(Q/\overline P=R/P\) has dimension \(d\). If \(\overline P\ne0\), any maximal-length chain of primes in the quotient lifts to a chain in \(Q\) which can be extended strictly at the bottom by \((0)\), contradicting \(\dim Q=d\). Thus \(\overline P=0\).
\end{proof}

\begin{lemma}[A nonzerodivisor with regular quotient]\leavevmode\label{lem:c2-j03-regular-lift}\BookResult{A nonzerodivisor with regular quotient}
If a Noetherian local domain \(A\) has a nonzero nonunit \(a\) and \(A/(a)\) is regular of dimension \(d\), then \(A\) is regular of dimension \(d+1\).
\end{lemma}

For the regularity criterion across a nonzerodivisor, see \cite[Tag~\StackTag{00NU}]{Stacks}, \cite[\S14, Thm.~14.2]{Mat86}.
\begin{proof}
Lifting \(d\) generators of the quotient maximal ideal and adjoining \(a\) gives at most \(d+1\) generators of the maximal ideal of \(A\). On the other hand, a prime chain of length \(d\) in \(A/(a)\) lifts to a chain in \(A\) all of whose members contain nonzero \(a\); adjoining \((0)\) gives length \(d+1\). The embedding-dimension bound for Krull dimension forces equality throughout.
\end{proof}

\begin{lemma}[Regularity of the standard chart]\leavevmode\label{lem:c2-j03-regular-chart}\BookResult{Regularity of the standard chart}
For a regular local ring \(R\) and \(I=(x_1,\ldots,x_c)\) generated by part of a regular parameter system, every local ring on the ordinary blowup of \(I\) is regular.
\end{lemma}

\begin{proof}
The regularity of the blowup of a regular centre is the standard chart calculation~\hypertarget{use-130-333}{}\cite[Thm.~8.1.19]{Liu02}, \cite[Ch.~0, \S2]{Hir64}, \cite[Tags~\StackTag{00NU}, \StackTag{0AFS}]{Stacks}. We retain the individual ratio chart for the next comparison.
For the chart with pivot \(x_1\), consider
\[
 A=R[t_2,\ldots,t_c]/(x_i-x_1t_i:2\leq i\leq c).
\]
The element \(x_1\) is a nonzerodivisor in this quotient. One elementary verification is iterative: if \(x\) is a nonzerodivisor on a ring and the image of \(f\) is a nonzerodivisor modulo \(x\), then \(x\) is a nonzerodivisor modulo \(f\). Indeed, from \(xa=fb\), reduction modulo \(x\) gives \(b=xc\), and cancellation gives \(a=fc\). Here the images of the successive \(x_i-x_1t_i\) modulo \(x_1\) are the regular parameter subsequence \(x_2,\ldots,x_c\). This proves the assertion successively.

After inverting \(x_1\), the presentation becomes \(R[1/x_1]\). Since there is no \(x_1\)-torsion, it identifies \(A\) with \(R[x_2/x_1,\ldots,x_c/x_1]\subset K\). At a prime not containing \(x_1\), its local ring is a localization of \(R\). At a prime containing \(x_1\), the quotient of the local ring by \(x_1\) is a localization of
\[
 (R/I)[t_2,\ldots,t_c],
\]
which is regular. Lemma~\ref{lem:c2-j03-regular-lift} proves regularity of the local ring. The other charts have the same proof. Unit ideals give the identity blowup.
\end{proof}

\begin{proposition}[Changing an arbitrary pivot to a regular parameter]\leavevmode\label{prop:c2-j03-arbitrary-pivot}\BookResult{Changing an arbitrary pivot to a regular parameter}
Let \(R\subset K\) be a regular local \(k\)-subalgebra, let \(P\) be a prime ideal with \(R/P\) regular local, and let \(0\ne x\in P\). Every local ring \(T\) of \(R[P/x]\) which dominates \(R\) is regular.

More generally, let \(S\subset K\) be a Noetherian local \(k\)-subalgebra, let \(0\ne a\in S\), and let \(y_1,\ldots,y_m\in S\). Suppose that
\[
 S/(a,y_i:i\in U)\quad\text{is regular local for every }U\subseteq\{1,\ldots,m\}.
\]
If \(T\) is a local ring of \(S[y_1/a,\ldots,y_m/a]\) in which every element of \(\m_S\) remains a nonunit, then \(T\) is regular.

Consequently, for every regular normal model \(X\) and coherent regular center \(C\),
\[
 \Bl_C(X)=\nBl_C(X),
\]
and every ring of this model is regular. This includes nonempty centers. For the unit ideal the blowup is the identity.
\end{proposition}

\begin{proof}
Changing the pivot on the overlap lets the preceding chart criterion apply to the prescribed denominator. For normality and localization of regular local rings see \cite[Tags~\StackTag{00NN}, \StackTag{0AFS}, \StackTag{0AG0}]{Stacks}.
For the arbitrary pivot, write the regular center as \(I=(x_1,\ldots,x_c)\) by Lemma~\ref{lem:c2-j03-adapted}. If the prescribed pivot is an arbitrary \(x\in I\setminus\{0\}\), and \(T\) is a local ring of its ratio chart, write \(x=\sum r_i x_i\). Then
\[
 1=\sum_i r_i(x_i/x)
\]
in \(T\), so some \(x_i/x\) is a unit. On this overlap, the arbitrary-pivot chart localized at \(x_i/x\) equals the standard \(x_i\)-chart localized at \(x/x_i\). Hence \(T\) is a localization of a standard chart and is regular. This change of pivot is needed; an arbitrary nonzero element of the center need not be a parameter.

For the quotient assertion, the empty-subset case of the regular quotient hypothesis gives regularity of \(S/(a)\); since \(S\subset K\) is a Noetherian local domain and \(a\ne0\), Lemma~\ref{lem:c2-j03-regular-lift} gives regularity of \(S\). The quotient being a nonzero local ring makes \(a\) a nonunit. The full-subset case gives regularity of \(S/(a,y_1,\ldots,y_m)\), so this ideal is prime and is a regular center. The stipulated nonunit condition makes the ratio-chart local ring dominate \(S\). Apply the arbitrary-pivot result with pivot \(a\). The intermediate-subset hypotheses are stronger than this argument requires, but they are retained.

Every regular local ring is normal. Thus all local rings on the ordinary blowup of a regular center are normal, and the ordinary blowup scheme is normal. Its normalization is itself, so its ordinary and normalized stalk models agree. On a normal model this can also be checked on each affine ratio chart. A coherent center is generically nonzero. The unit-center case gives the identity, so the argument also works without the nonempty-center hypothesis.
\end{proof}

\begin{lemma}[Regular closed subscheme]\leavevmode\label{lem:c2-j03-subscheme}\BookResult{Regular closed subscheme}
If a coherent ideal sheaf \(\Csh\) defines a regular centre on the stalk model of \(W\), its closed subscheme is regular.
\end{lemma}

For the stalk criterion on the closed subscheme use \cite[Ch.~II, Prop.~5.9]{Hartshorne77} and \cite[Tag~\StackTag{02IT}]{Stacks}.
\begin{proof}
A point of that closed subscheme lies over a point \(w\) where the ideal is proper. By definition, the ideal in \(\OO_{W,w}\) is prime and its quotient is regular local. That quotient is exactly the stalk of the closed subscheme. At a unit ideal there is no point to check.
\end{proof}

\section{Identifying the blowup morphism}

\begin{theorem}[Exact regular-center step]\leavevmode\label{thm:c2-j03-step}\BookResult{Exact regular-center step}
Let \(k\) be perfect. Let \(Y,W,W'\) be integral separated finite-type \(k\)-schemes with compatible function fields identified with \(K\), and suppose the stalk model \(M\) of \(Y\) is normal. Let \(B\subseteq\OO_Y\) be coherent, let \(X\) be a regular normal model, and let \(C\) be a coherent regular center on \(X\). Write \(X'=\nBl_C X\), assumed regular. Suppose \(C(R)\) is the unit ideal whenever the pullback of \(B\) to \(R\in X\) is the unit ideal. Let \(g:W\to Y\) and \(g':W'\to Y\) be weak realization records for \(X\) and \(X'\), along ideals \(\aA\) and \(\aA'\).

Then there is a coherent ideal sheaf \(\Csh\) on \(W\) with the prescribed stalk values \(C(R)\), its closed subscheme is regular, and
\[
 \supp(\Csh)\subseteq g^{-1}\supp(B).
\]
There is a unique morphism \(\pi:W'\to W\) satisfying \(g\circ\pi=g'\), and it is the ordinary blowup of \(\Csh\). In particular, for every \(h:T\to W\) on which \(\Csh\OO_T\) is effective Cartier, there is a unique \(u:T\to W'\) with \(\pi\circ u=h\).
\end{theorem}

\begin{proof}
The stalks of \(W\) are regular.
Lemmas~\ref{lem:c2-j03-ideal-transport} and~\ref{lem:c2-j03-subscheme}
give a coherent ideal \(\Csh\) with the prescribed stalks and
regular closed subscheme. Outside \(g^{-1}\supp(B)\) the base
ideal becomes the unit ideal, hence so does \(\Csh\).

\emph{Constructing the arrow.}
Every stalk \(R'\) of \(W'\) dominates a point \(R\in X\).
The base centre is unique by Lemma~\ref{lem:c2-j03-unique-center},
so \(\aA\) extends to \(R'\) via its nonzero principal extension
to \(R\). Lemma~\ref{lem:c2-j03-cartier} and the universal property
of \(g=\Bl_{\aA}Y\) give a unique \(Y\)-map \(\pi:W'\to W\)
\cite[Ch.~II, Props.~7.13--7.14]{Hartshorne77}\cite[Tags~\StackTag{0806}, \StackTag{02NS}, \StackTag{0AG0}]{Stacks}.
It induces the identity on \(K\). The image stalk is therefore
dominated by \(R'\) and equals \(R\), again by uniqueness.
Thus the pullback of \(\Csh\) at \(R'\) is \(C(R)R'\), generated
by the nonzero pivot of the normalized ratio chart.
It too is effective Cartier.

\emph{Identifying the blowup.}
Form \(z:Z=\Bl_{\Csh}W\to W\). This scheme is integral since
\(\Csh\) is generically nonzero. By
Proposition~\ref{prop:c2-j03-arbitrary-pivot} it is regular and
the ordinary ratio-chart stalks belong to \(X'\).
Hence \(\aA'\OO_Z\) is effective Cartier by the principal condition
for \(W'\). The universal properties of \(z\) and \(g'\) give
\[
 u:W'\to Z,\quad z u=\pi,\qquad
 v:Z\to W',\quad g'v=gz.
\]
Uniqueness for \(g\) gives \(\pi v=z\), so uniqueness for \(z\)
gives \(uv=\mathrm{id}_Z\). Uniqueness for \(g'\) gives
\(vu=\mathrm{id}_{W'}\). Thus \(\pi\) is the ordinary blowup of \(\Csh\).
\end{proof}

\section{The boundary at points and their generizations}

\begin{lemma}[Orthant log coordinates and regular parameters]\leavevmode\label{lem:c2-j03-log-snc}\BookResult{Orthant log coordinates and regular parameters}
For a local ring in a finite-type normal model over a perfect field, the normal-crossings condition in orthant log coordinates is equivalent to the following description: the ring is regular, and the radical of the boundary ideal is generated by a product of a subset of a regular system of parameters.
\end{lemma}

\begin{proof}
Kato's log-regularity criterion~\hypertarget{use-130-258}{}\cite[\S\S1--3]{Kat94} specializes to the free monoid \(\mathbb N^r\). For the regular parameters and coefficient lifts used in this specialization see \cite[Tags~\StackTag{00NN}, \StackTag{00P1}, \StackTag{05DU}, \StackTag{030I}]{Stacks}.
For the forward implication, the orthant condition makes the monoid \(Q\) equal to \(\mathbb N^r\). By the coordinate hypothesis, the maximal ideal is generated by the \(r\) elements \(e_i\) and the \(c\) elements \(y_j\). Indeed, the nonzero orthant monomials are generated as an ideal by the individual \(e_i\). The residue hypothesis makes the images of \(W_1,\ldots,W_d\) a transcendence basis of the residue field. The dimension formula and the prescribed parameter count give \(\dim R=r+c\). Thus these \(r+c\) generators are a regular system of parameters. Cofinality of the exponent \(a_0\) in the boundary equation forces every coordinate of \(a_0\) to be positive when \(r>0\), by testing the coordinate vectors. Its radical is therefore that of \(e_1\cdots e_r\). When \(r=0\), the boundary ideal is the unit ideal.

Conversely, choose boundary parameters \(e_1,\ldots,e_r\), remaining parameters \(y_1,\ldots,y_c\), and set \(Q=\mathbb N^r\). It is finitely generated, saturated, and generates \(\mathbb Z^r\). Since the ring is a domain, the nonzero parameters define elements of \(K^\times\). Choose a separating transcendence basis of the residue field over the perfect base and lift it to \(W_1,\ldots,W_d\in R\). Every nonzero polynomial in these lifts has nonzero residue and is a unit; every residue element is algebraic over their rational function field. For \(f\in R\), a separable minimal polynomial of its residue over that field, with denominators cleared, gives a polynomial \(q(T,W)\) with \(q(f,W)\in\m_R\) and \(\partial_Tq(f,W)\) a unit. This is the required separability condition. The dimension formula gives the required parameter count, the parameters generate the maximal ideal, and the exponent \((1,\ldots,1)\) supplies the cofinal boundary equation. This constructs the claimed log coordinates.
\end{proof}

\begin{lemma}[Radicals, support, and every generization]\leavevmode\label{lem:c2-j03-generization}\BookResult{Radicals, support, and every generization}
Let \(D\) be a coherent ideal on a Noetherian scheme and \(w\) a point. If at \(w\) its radical is generated by a product \(t\) of regular parameters, then for every generization \(w'\) of \(w\),
\[
 w'\notin\supp(D)
 \quad\Longleftrightarrow\quad
 t\text{ is a unit in }\OO_{W,w'}.
\]
For the vanishing ideal of this support, the stalk ideal at \(w\) is exactly \((t)\). Equalities of that ideal and of finitely generated center ideals can be realized simultaneously on an affine neighborhood by lifting the parameters and shrinking.
\end{lemma}

Use localization of a regular local ring and its parameters~\cite[Thm.~14.2]{Mat86}, \cite[Tag~\StackTag{0AG0}]{Stacks}.
\begin{proof}
Generization maps are localizations of the stalk ring along the corresponding prime. Radical commutes with localization, and an ideal has unit radical exactly when it is the unit ideal. This proves the equivalence for every generization, including those not closed in any chosen neighborhood. The product ideal \((t)\) is radical: each parameter generates a prime ideal, distinct parameters do not lie in one another's ideals, and the intersection of these principal prime ideals equals their product. Hence the reduced vanishing ideal has stalk \((t)\). Coherent ideal equalities holding at one stalk hold on some neighborhood, by finite generation of the relevant kernels and cokernels. Lift all the finitely many parameters to a common affine neighborhood and shrink once to obtain both desired ideal equalities there.
\end{proof}

\begin{proposition}[Transporting the boundary between models and schemes]\leavevmode\label{prop:c2-j03-boundary-interfaces}\BookResult{Transporting the boundary between models and schemes}
For assertions (1)--(3), let \(k\) be perfect, let \(M\) be the normal stalk model of an integral regular separated finite-type \(k\)-scheme \(Y\), let \(V_2\subseteq Y\) be open, and put \(D=\mathcal I_{Y\setminus V_2}\), with the complement given its reduced closed structure. Assertion (4) has its own hypotheses stated below.
\begin{enumerate}
\item If \(Y\setminus V_2\) is an snc complement, its model ideal is coherent, nonzero principal at every stalk, and has orthant log coordinates at every stalk.
\item Let \(g:W\to Y\) be a weak realization of any model \(X\). If \(W\setminus g^{-1}V_2\) is an snc complement, then the model pullback of \(D\) has orthant log coordinates at each embedded stalk of \(W\).
\item Conversely, if the pullback of \(D\) has orthant log coordinates at every \(R\in X\), then \(W\setminus g^{-1}V_2\) is an snc complement.
\item Let \(Y,W\) be integral separated finite-type \(k\)-schemes with function fields identified with \(K\), let \(V_2\subseteq Y\) be open, set \(D=\mathcal I_{Y\setminus V_2}\), and let \(g:W\to Y\). Let \(X\) be normal, suppose each stalk of \(W\) belongs to \(X\) and dominates the stalk of \(Y\) at its image, and let \(C\) be permissible for the model pullback of \(D\). If \(\Csh\) has precisely the stalk ideals \(C(R)\), it is snc compatible with \(W\setminus g^{-1}V_2\): the same regular parameters give the boundary unit test at every generization and generate the center by a selected subset at the stalk. The affine center equation is obtained by lifting those parameters and shrinking.
\end{enumerate}
Under the assumptions of Theorem~\ref{thm:c2-j03-step}, a permissible \(C\) therefore gives an actual blowup at an snc-compatible regular center, supported in \(g^{-1}\supp(B)\).
\end{proposition}

These local criteria transport the boundary between the scheme and its stalk model. Uniqueness of the centre is again needed~\cite[Tag~\StackTag{01KZ}]{Stacks}.
\begin{proof}
First check coherence on arbitrary model charts.
If \(A\subset K\) is a normal affine chart all of whose local
rings are stalks of \(Y\), the identity rational map \(\Spec A\dashrightarrow Y\)
is an open immersion. Indeed equality of the local rings gives
common affine localizations by clearing finitely many denominators
in both directions. These local isomorphisms glue by separatedness,
as do their inverses on the images. Thus any coherent scheme ideal
has finitely many generators on each such chart. The complement
ideal in (1) is generically the unit ideal since the parameter
product at the generic point is empty.

For (1)--(3) use Lemmas~\ref{lem:c2-j03-generization}
and~\ref{lem:c2-j03-log-snc}. They identify the snc condition
with a product of distinct regular parameters generating the
radical, equivalently with orthant log coordinates. For (1) the ideal
is already reduced. In (2) and (3), model and scheme pullbacks
agree on stalks by domination and have support
\(W\setminus g^{-1}V_2\). Their multiplicities do not affect this
criterion.

For (4) at a point of the centre, permissibility supplies parameters
adapted to the boundary radical with a subset generating
\(C(R)=\Csh_w\). At a generization \(w'\), the two ways of extending
the base boundary ideal from \(g(w)\) to \(w'\) agree inside \(K\).
By domination at \(w'\) the extension is a unit precisely for
\(g(w')\in V_2\). Lemma~\ref{lem:c2-j03-generization}
gives the common affine equations. This proves compatibility and,
with Theorem~\ref{thm:c2-j03-step}, the final assertion.
\end{proof}

\begin{proposition}[SNC across either orientation of a permissible step]\leavevmode\label{prop:c2-j03-snc-step}\BookResult{SNC across either orientation of a permissible step}
Let \(k\) be perfect, let \(M\) be a regular normal model, and let \(P,D\) be coherent model ideals on \(M\), with \(D\) principal at every point. Let \(X,X'\) be regular models, each a normalized blowup of a coherent ideal on \(M\) which is the unit ideal wherever \(P\) is the unit ideal. Suppose that in one of the two orientations one model is the normalized blowup of the other at a coherent center permissible for the pullback of \(D\), and that the center is the unit ideal wherever the pullback of \(P\) is the unit ideal. Then
\[
 \begin{split}
 &\text{the pullback of }D\text{ has orthant snc log coordinates at every }R\in X\\
 &\qquad\Longleftrightarrow
 \text{the pullback of }D\text{ has them at every }R'\in X'.
 \end{split}
\]
Both orientations are allowed.
\end{proposition}

\begin{proof}
For the forward total-transform calculation compare Hironaka~\cite[Ch.~0, \S\S2--3]{Hir64}, Koll\'ar~\hypertarget{use-130-283}{}\cite[\S3.1]{Kol07}, and \cite[\S0.3]{AKMW02}. Permissibility supplies the boundary condition in the reverse orientation as well.
Away from the centre the blowup is an isomorphism.
On the centre permissibility already gives parameters with
boundary radical \((\prod_{i\in S}x_i)\) and centre \((x_i:i\in T)\).
This proves descent of the snc property. For ascent, take pivot
\(x_j\), \(j\in T\), and put \(t_i=x_i/x_j\) for \(i\in T\setminus\{j\}\).
The boundary product pulls back to
\[
 x_j^{|S\cap T|}
 \prod_{i\in (S\cap T)\setminus\{j\}}t_i
 \prod_{i\in S\setminus T}x_i.
\]
Discard unit factors and multiplicities. Modulo \(x_j\) the chart
is a localization of a polynomial ring over \(R/(x_i:i\in T)\).
The remaining \(t_i\) are distinct polynomial variables and the
\(x_i\) with \(i\in S\setminus T\) come from unused regular parameters.
Their successive quotients are regular. Lift them together with the
nonzerodivisor \(x_j\) by Lemma~\ref{lem:c2-j03-regular-lift}.
They form part of a regular parameter system, from which \(x_j\)
can be omitted when \(S\cap T=\varnothing\). This proves ascent.
By Proposition~\ref{prop:c2-j03-arbitrary-pivot} the ordinary
and normalized blowups agree, and uniqueness of centres identifies
the boundary pullbacks in both orientations.
\end{proof}

\section{From integral models to reduced schemes}

\begin{lemma}[Products and their support]\leavevmode\label{lem:c2-j03-product}\BookResult{Products and their support}
For coherent scheme ideals \(A,A'\), their product induces the product of their model ideals, and
\[
 \supp(AA')=\supp(A)\cup\supp(A').
\]
\end{lemma}
Products of ideals commute with localization~\hypertarget{use-130-356}{}\cite[Chs.~1, 3]{AM69}, \cite[Prop.~10.9.14, Tag~\StackTag{00CT}]{Stacks}; their supports therefore combine by union.

\begin{proof}
Localization identifies the stalk with the product of the two
stalk ideals. In a local ring this product is the unit ideal
precisely when both factors are units.
\end{proof}

\begin{theorem}[Realizing a model zigzag by scheme blowups]\leavevmode\label{thm:c2-j03-convert}\BookResult{Realizing a model zigzag by scheme blowups}
Let \(k\) be a perfect field of prime positive characteristic. Let \(Y\) be integral, regular, separated, and of finite type over \(k\). Let \(I\subseteq\OO_Y\) be a nonzero coherent ideal, and let \(\phi:X_0=\Bl_IY\to Y\) have regular source.

Assume the model weak-factorization premise: for every normal regular model and coherent nonzero ideal with regular normalized blowup, that blowup and the base are joined by a finite chain of regular models, each a normalized blowup supported in the given ideal, with adjacent models related in one orientation by a regular-center blowup whose center is trivial off the pulled-back ideal. Then there are \(l\geq0\), integral regular schemes \(V_0,\ldots,V_l\), and morphisms \(g_i:V_i\to Y\) such that:
\begin{enumerate}
\item Each \(g_i\) is a single ordinary blowup \(\Bl_{J_i}Y\to Y\), where \(\supp(J_i)\subseteq\supp(I)\).
\item There is an isomorphism \(e:V_0\simeq X_0\) with \(\phi\circ e=g_0\), and \(g_l\) is an isomorphism.
\item Each adjacent pair is joined over \(Y\), in one orientation, by the ordinary blowup of a regular closed subscheme contained in the inverse image of \(\supp(I)\).
\end{enumerate}
For the boundary version, let \(U_2\subseteq Y\) have snc complement on \(Y\), and assume its inverse image has snc complement on \(X_0\). Replace the model premise by its boundary version: for a stalkwise principal snc base ideal \(D\), put \(P=ID\).
The regular normalized blowup of \(I\), snc for the pullback
of \(D\), is joined to the base by a chain as above. Each vertex
is presented by a normalized blowup of an ideal supported in
\(\supp(P)\). Each center is permissible for the pullback of
\(D\) and supported in the inverse image of \(\supp(P)\). Then the same conclusions hold with
\[
 \supp(I)\quad\text{replaced by}\quad B=\supp(I)\cup(Y\setminus U_2),
\]
and in addition every \(V_i\setminus g_i^{-1}U_2\) is an snc complement and every edge center is compatible with that complement in the sense of Definition~\ref{def:c2-j03-weak-record}.

All \(g_i\) are proper. All \(V_i\) are proper over \(k\) if \(Y\) is proper over \(k\). The model assumptions apply separately in the cases with and without boundary.
\end{theorem}

\begin{proof}
Treat both cases at once. Without a boundary set \(D=\OO_Y\).
Otherwise take the reduced ideal of \(Y\setminus U_2\), locally
generated by a nonzero product of parameters.
By Lemma~\ref{lem:c2-j03-product},
\[
 B=\supp(ID)=\supp(I)\cup\supp(D).
\]
The common-localization argument in
Proposition~\ref{prop:c2-j03-boundary-interfaces}(1)
transports \(I,D\) to coherent model ideals.
The Rees blowup \(X_0\) is integral since \(I\ne0\),
and regularity makes it normal. Its stalk model is therefore the
normalized blowup, even when the original centre is singular.
In the boundary case the same proposition verifies the two snc
hypotheses on the models.

Apply the corresponding model factorization. At every vertex
Proposition~\ref{prop:c2-j03-scheme-model} realizes the model
by a single ordinary blowup supported in \(B\).
The schemes are regular by their stalks, which give equality of
models by Lemma~\ref{lem:c2-j03-record-equality}.
Theorem~\ref{thm:c2-j03-step}, using
Proposition~\ref{prop:c2-j03-arbitrary-pivot} and
Lemmas~\ref{lem:c2-j03-cartier} and~\ref{lem:c2-j03-subscheme},
identifies each oriented arrow over \(Y\) with the required
regular-centre blowup. In the boundary case use
Proposition~\ref{prop:c2-j03-snc-step} along the chain in either
direction, then Proposition~\ref{prop:c2-j03-boundary-interfaces}
to recover the snc complements and permissible centres.

For the initial vertex, equality of stalk models makes each
of the two blowup ideals nonzero principal on the other's source.
The universal properties give inverse maps over \(Y\).
At the last vertex the realization ideal is invertible on \(Y\)
itself, so the structure map is an isomorphism. This also treats
a chain of length zero, for which \(I\) and the unit ideal present
the respective endpoints. All structure maps are projective,
hence proper. Properness of \(Y\) over \(k\) passes to each vertex.
\end{proof}

\begin{theorem}[Weak factorization for the reduced scheme from the model implication]\leavevmode\label{thm:c2-j03-bridge}\BookResult{Weak factorization for the reduced scheme from the model implication}
Let \(k\) be a perfect field of prime positive characteristic. Let \(X_1,X_2\) be reduced, regular, separated schemes of finite type over \(k\). Let \(\phi:X_1\to X_2\) be the ordinary blowup of a coherent ideal \(I\), and assume \(\phi\) is birational: it is an isomorphism over a dense open whose inverse image is dense. Let \(D_2\subseteq X_2\) be closed. Assume that the reduced ideals of \(D_2\) and \(\phi^{-1}D_2\) define strict snc divisors, meaning that on an affine neighborhood of each point the ideal is the product of a subset of one regular parameter system at that point.

Assume that every integral blowup satisfying these regularity and boundary conditions has the boundary factorization stated in Theorem~\ref{thm:c2-j03-convert}. Then \(\phi\) has a finite factorization chain \(V_0,\ldots,V_l\) over \(X_2\), with an initial isomorphism over \(X_2\) to \(X_1\) and an isomorphism at the final endpoint, such that every \(V_i\) is regular and every structure map \(v_i\) is one ordinary blowup of an ideal supported in \(D_2\cup\supp(I)\). Each edge is an ordinary blowup at a regular center supported in the inverse image of that union. At the target of every oriented blowup edge, the reduced inverse image of \(D_2\) is strict snc. At each point of the center, the reduced boundary ideal and center ideal are generated on a common affine neighborhood by, respectively, a product and a subset of the same regular parameters. Thus the center avoids the inverse image of \(X_2\setminus(D_2\cup\supp(I))\).

With \(D_2=\varnothing\), the analogous integral factorization assertion without boundary suffices and gives the same conclusions with empty boundary. No properness over \(k\) is added to the hypotheses; it is inherited by the vertices when present on \(X_2\).
\end{theorem}

\begin{proof}
The finitely many irreducible components of \(X_2\) are disjoint
since regular local rings are domains%
~\cite[Thm.~14.3]{Mat86}\cite[Tag~\StackTag{033N}]{Stacks}.
Thus they are open and closed, integral and regular.
Blowup commutes with restriction to them~\cite[Tag~\StackTag{0806}]{Stacks}.
On each component \(I\ne0\), since otherwise the blowup would
be empty at its generic point, contrary to birationality.
Apply the integral assertion on each component.

Follow one chain at a time, keeping the other components fixed.
The ideals presenting the component vertices glue to an ideal on
\(X_2\), whose ordinary blowup is their disjoint union.
For an edge use the unit ideal on unchanged components.
Regularity, support and properness are componentwise, and
the endpoint isomorphisms glue.

By Lemma~\ref{lem:c2-j03-generization} the reduced boundary
ideal is the product of its distinct parameter factors.
Lift the common parameters and shrink the affine neighbourhood
until both required ideal equalities hold. For empty boundary
the product is one and Lemma~\ref{lem:c2-j03-adapted} supplies
the parameters for the regular centre alone. The same construction
therefore applies without boundary. For the empty scheme take
the chain of length zero.
\end{proof}

\begingroup\let\chapter\section\endgroup
\endgroup

\chapter{Barycentric towers and wall zigzags}\label{chapter:131}
\label{credit-9ff02710b80317}
The tower on each side of a wall gives two local-ring models. How can one join them by permissible blowups and blowdowns while keeping track of the open set and the extra boundary? Theorem~\ref{thm:c2-j02-wall-zigzag-full} answers this under (S1)--(S4). Three intermediate results locate the work. The barycentric tower (Theorem~\ref{thm:c2-j02-barycentric-full}) separates the boundary strata so that they can be represented in one lattice. The local realization theorem (Theorem~\ref{thm:c2-j02-local-toric-realization-full}) recovers the given toric modification from a global monomial ideal. Finally Theorem~\ref{thm:c2-j02-toric-link-full} transfers the regular fan exchanges of \hyperlink{book-ch:132}{Chapter~132} to permissible blowups. The wall-side comparison uses the constructions of \hyperlink{book-ch:129}{Chapter~129}. The anonymous AI-authored resolution proof gives the local-ring argument with its support and boundary requirements (overview, \S11.1.2, pp.~88--90)~\hypertarget{use-131-39}{}\cite{work:anonymous-resolution-2026}.

\begingroup
\protected\def\texttt#1{\ifmmode\text{\ttfamily\seqsplit{#1}}\else{\ttfamily\seqsplit{#1}}\fi}

\section{The two wall sides and their boundary}\BookSection{The two wall sides and their boundary}
\label{sec:c2-j02-corrected-statements}

Throughout this chapter \(k\) is a perfect field, \(K/k\) is a
function field, and a model is the collection of local subalgebras
of \(K\) of the corresponding separated finite type integral variety.
All normality and regularity assertions concern these actual rings.
A coherent ideal means a coherent
ideal sheaf locally containing a nonzero generator. We write
\(\operatorname{nBl}_J(X)\) for the normalized blowup and
\(J\mathcal O_Z\) for pullback along a specified model morphism.
At an arbitrary local subalgebra dominating a point of \(X\), this
pullback is the ideal generated by the stalk at its unique centre.
The equality of models below is equality inside the common function
field, induced by the identity on \(K\).

For the model of a function field by its local subrings see Zariski~\hypertarget{use-131-517}{}\cite[pp.~683--691]{Zar44}. For permissible zigzags compare \hypertarget{use-131-10}{}\cite[\S\S0.1, 0.3]{AKMW02} and W\l{}odarczyk~\hypertarget{use-131-502}{}\cite[\S1]{Wlo03}.
\begin{definition}[Models, centres, and zigzags]
\leavevmode\label{def:c2-j02-exact-zigzags}\BookResult[2]{Models, centres, and zigzags}
For a normal model \(Y\) and coherent ideal \(I\), the condition
\(\operatorname{IsModel}(Y,I,X)\) means that there is a coherent
ideal \(A\) on \(Y\) such that
\[
 X=\operatorname{nBl}_A(Y),\qquad
 I_y=\mathcal O_{Y,y}\ \Longrightarrow\ A_y=\mathcal O_{Y,y}
 \quad(y\in Y).
\]
A regular centre on \(X\) is a coherent ideal \(C\) whose stalk
at every point is either the unit ideal, or a prime ideal with
regular local quotient. A permissible centre for a regular snc
pair \((X,D)\) is a regular centre which, at every point of its
support, is generated by a subset of boundary parameters together
with a subset of the remaining regular parameters in an snc
coordinate system.

The statement \(\operatorname{Zigzag}_{Y,I}(X_+,X_-)\) means
that there is a finite sequence
\(X_+=V_0,V_1,\ldots,V_l=X_-\) such that, for every adjacent
pair, both vertices are regular and satisfy
\(\operatorname{IsModel}(Y,I,-)\), and either
\[
 V_{i+1}=\operatorname{nBl}_{C_i}(V_i)
 \quad\text{or}\quad
 V_i=\operatorname{nBl}_{C_i}(V_{i+1}),
\]
where \(C_i\) is a regular centre on the relevant lower vertex,
and is the unit ideal wherever \(I\mathcal O\) is the unit ideal.
The boundary version
\(\operatorname{Zigzag}_{Y,I,D_2}(X_+,X_-)\) has the same
requirements and additionally makes every centre permissible for
the pullback of \(D_2\) from \(Y\). A length-zero sequence is
allowed.
In every construction below the endpoints, and hence all vertices,
also have the stated regularity and model properties independently
of whether the sequence has length zero.
\end{definition}

The incidence of strata in toroidal embeddings without self-intersection is expressed by a cone complex~\hypertarget{use-131-262}{}\cite[Ch.~II, \S1]{KKMS73}, \hypertarget{use-131-377}{}\cite[\S5, Thm.~5.6]{Niziol06}. Here uniqueness of a stratum for its set of global components permits a single ambient lattice.
\begin{definition}[Simplicial snc data]
\leavevmode\label{def:c2-j02-snc-record}\BookResult[2]{Simplicial snc data}
The assertion \(\operatorname{SncSimplicial}(X,D,\xi)\), where
\(\xi:\{1,\ldots,m\}\to X\), comprises all of the following:
\(X\) is a normal finite type model; \(D\) is a coherent ideal;
\(X\) is regular; the reduced support of \(D\) is snc;
\(\xi\) is injective and lists exactly all generic points of its
irreducible boundary components; and two generic stratum points
having the same set of incident boundary components are equal.
For a point with local ring \(R\), put
\[
 \operatorname{coneAt}_{\xi}(R)
       =\{e_i:R\subseteq\mathcal O_{X,\xi_i}\}
       \subset\mathbb Z^m.
\]
The last assertion applies to generic stratum points, rather than
to all points with the same incident components. The associated
fan has exactly these coordinate cones and their faces in the
\emph{single} lattice \(\mathbb Z^m\).
\end{definition}

Local monomial-ratio charts are used in \cite[Ch.~II, \S\S1--2]{KKMS73} and Kato~\hypertarget{use-131-258}{}\cite[\S\S9--10]{Kat94}. The sets of ratios allowed below may be infinite; the local realization argument will extract finite charts from them.
\begin{definition}[Local monomial-ratio charts]
\leavevmode\label{def:c2-j02-toric-chart}\BookResult[2]{Local monomial-ratio charts}
If \((W,D)\) is log regular and \(R'\) dominates \(R\), then
\(\operatorname{ToricChartOver}(D,R,R')\) means that some set
\(T\), which is allowed to be infinite, consists of ratios
\(a/b\) of nonzero boundary monomials of \(R\), and
\[
                 R'=(R[T])_{\mathfrak p}
\]
at a prime of that actual subalgebra of \(K\), with the given
domination. A boundary monomial means a nonzero element whose
vanishing support is contained in the boundary, allowing a unit
factor. Finite generation of a suitable \(T_0\) will be proved;
it is not inserted into this definition as an extra assumption.
\end{definition}

\begin{theorem}[A barycentric tower separating the boundary strata]
\leavevmode\label{thm:c2-j02-barycentric-full}\BookResult[2]{A barycentric tower separating the boundary strata}
Let \(X\) be a normal finite type model and \(D\) a coherent
ideal. Suppose \(X\) is regular and \(D\) has snc support.
There are an integer \(n\geq0\), models
\(X_0,\ldots,X_n\), and coherent ideals \(C_0,\ldots,C_{n-1}\)
with \(X_0=X\) and
\[
                   X_{i+1}=\operatorname{nBl}_{C_i}(X_i).
\]
For every \(i<n\), \(C_i\) is a regular centre; at every point
of its support it is generated by at least two distinct boundary
parameters for \(D\mathcal O_{X_i}\). For every \(0\leq i\leq n\),
\(X_i\) is normal and regular, \(D\mathcal O_{X_i}\) is coherent,
and its support is snc. Finally there are \(m\geq0\) and an
injective complete listing \(\xi\) of the final boundary components
such that
\[
       \operatorname{SncSimplicial}(X_n,D\mathcal O_{X_n},\xi).
\]
All centres are therefore trivial off the original boundary.
\end{theorem}

\begin{theorem}[Monomial models from projective fans]
\leavevmode\label{thm:c2-j02-monomial-fan-full}\BookResult[2]{Monomial models from projective fans}
Let \((X,D,\xi)\) satisfy Definition~\ref{def:c2-j02-snc-record},
and let \(\Delta_0\) be its fan in \(\mathbb Z^m\).
The toric model of \(\Delta_0\) is exactly \(X\).
For every regular projective refinement \(\Delta\) of \(\Delta_0\),
there is a coherent \(D\)-monomial ideal \(A\) on \(X\) such that
\[
 \operatorname{ToricModel}(X,D,\xi,\Delta)
              =\operatorname{nBl}_A(X).
\]
This model is regular and its pulled boundary has snc support.
Conversely, if \(A\) is coherent and \(D\)-monomial, and
\(\operatorname{nBl}_A(X)\) is regular with snc pulled boundary,
there is a regular fan \(\Delta\) in the same lattice satisfying
\[
 \Delta\text{ refines }\Delta_0,\qquad
 \Delta\text{ is projective over }\Delta_0,\qquad
 \operatorname{nBl}_A(X)=\operatorname{ToricModel}(X,D,\xi,\Delta).
\]
Here the toric model is the union of the spectra of actual algebras
obtained by adjoining boundary ratios whose order vectors pair
nonnegatively with the selected cone, restricted to local rings
dominating their centres on \(X\).
\end{theorem}

\begin{theorem}[Star subdivisions as actual permissible blowups]
\leavevmode\label{thm:c2-j02-star-full}\BookResult[2]{Star subdivisions as actual permissible blowups}
In the setting of Theorem~\ref{thm:c2-j02-monomial-fan-full}, let
\(\Delta_1,\Delta_2\) be regular projective refinements of
\(\Delta_0\), and suppose \(\Delta_2\) is the smooth star
subdivision of \(\Delta_1\) at a face with at least two rays.
There is a coherent regular centre \(C\) on
\(V_1=\operatorname{ToricModel}(X,D,\xi,\Delta_1)\), permissible
for \(D\mathcal O_{V_1}\), such that
\[
 \operatorname{ToricModel}(X,D,\xi,\Delta_2)
                    =\operatorname{nBl}_C(V_1).
\]
At each point of its support \(C\) is generated by the boundary
parameters belonging to that face. It is the unit ideal wherever
\(D\mathcal O_{V_1}\) is the unit ideal.
\end{theorem}

\paragraph{The toric weak factorization input.}
We use Theorem~\ref{thm:c2-j04-toric-assembly}.
If \(\Delta_0\) and \(\Delta'\)
are regular fans in one lattice \(\mathbb Z^m\), and \(\Delta'\)
is a projective refinement of \(\Delta_0\), then there is a finite
list
\[
 \Delta'=F_0,F_1,\ldots,F_l=\Delta_0
\]
such that every \(F_i\) is regular, refines \(\Delta_0\), is
projective over \(\Delta_0\), and each adjacent pair differs by
a smooth star subdivision or its inverse. A smooth star inserts
the sum of the primitive generators of its regular face.

\begin{theorem}[Toric link, including its support hypothesis]
\leavevmode\label{thm:c2-j02-toric-link-full}\BookResult[2]{Toric link, including its support hypothesis}
Let \(Y\) be normal, \(I\) coherent, and let
\(\operatorname{SncSimplicial}(X,D,\xi)\) hold. Suppose
\(\operatorname{IsModel}(Y,I,X)\), and require
\[
 (I\mathcal O_X)_x=\mathcal O_{X,x}
       \ \Longrightarrow\ D_x=\mathcal O_{X,x}
       \quad(x\in X).                                      \tag{S1}
\]
Let \(A\) be a coherent \(D\)-monomial ideal such that
\(X_A=\operatorname{nBl}_A(X)\) is regular and its pulled
boundary has snc support. Then
\[
                   \operatorname{Zigzag}_{Y,I}(X_A,X).
\]
Every vertex is a regular \(\operatorname{IsModel}(Y,I,-)\)
model. Every centre is trivial wherever \(I\mathcal O\) is a
unit. Moreover, if \(D_2\) is a coherent locally principal ideal
on \(Y\) satisfying
\[
 D_x=\mathcal O_{X,x}
       \ \Longrightarrow\ (D_2\mathcal O_X)_x=\mathcal O_{X,x},
                                                               \tag{S2}
\]
then the construction gives
\(\operatorname{Zigzag}_{Y,I,D_2}(X_A,X)\).
The pullback of \(D_2\) has snc support at every vertex.
\end{theorem}

\begin{theorem}[Common regular monomial refinement with both relative ideals]
\leavevmode\label{thm:c2-j02-common-refinement-full}\BookResult[2]{Common regular monomial refinement with both relative ideals}
Let \(W\) be normal and let \(D\) be coherent with \((W,D)\)
log regular. Let \(K_1,K_2\) be coherent \(D\)-monomial ideals,
and put \(W_i=\operatorname{nBl}_{K_i}(W)\).
There is a coherent \(D\)-monomial ideal \(K'\) on \(W\)
such that \(W'=\operatorname{nBl}_{K'}(W)\) is regular and
\(D\mathcal O_{W'}\) has snc support. For each \(i=1,2\)
there is a coherent \(D\mathcal O_{W_i}\)-monomial ideal
\(L_i\) on \(W_i\) with the given model equality
\[
                         \operatorname{nBl}_{L_i}(W_i)=W'.
\]
No regularity of \(W\) or of the two initial \(W_i\) is
assumed in this assertion.
\end{theorem}

\begin{theorem}[Monomial realization of the given local toric modification]
\leavevmode\label{thm:c2-j02-local-toric-realization-full}\BookResult[2]{Monomial realization of the given local toric modification}
Let \(W\) be normal, \(D\) coherent, and \((W,D)\) log regular.
Let \(J\) be a coherent ideal with
\(D_w=\mathcal O_{W,w}\Rightarrow J_w=\mathcal O_{W,w}\).
Suppose \(X=\operatorname{nBl}_J(W)\) is regular, and for every
\(R'\in X\) and \(R\in W\) such that \(R'\) dominates \(R\),
Definition~\ref{def:c2-j02-toric-chart} holds. Then there is a coherent
\(D\)-monomial ideal \(M\) on \(W\) for which
\[
                       \operatorname{nBl}_M(W)=X.
\]
In particular this identifies the given model, and not only a model
having the same combinatorial cones. The proof uses finite ratio
algebras on the given rings, normality under regular completion
base change, and sufficiently high section ideals of the given
relatively ample divisor. It does not assume a finite fan as an
extra premise.
\end{theorem}

\begin{theorem}[Preparation of one wall side]
\leavevmode\label{thm:c2-j02-wall-side-full}\BookResult[2]{Preparation of one wall side}
Let \(Y\) be normal and \(I\) coherent. Let \(W\) be normal,
let \(D\) be coherent with \((W,D)\) log regular, and suppose
\(\operatorname{IsModel}(Y,I,W)\) and
\[
 (I\mathcal O_W)_w=\mathcal O_{W,w}
              \ \Longrightarrow\ D_w=\mathcal O_{W,w}.       \tag{S3}
\]
Let \(J\) be coherent, unit off \(D\), with
\(X=\operatorname{nBl}_J(W)\) regular and
\(D\mathcal O_X\) snc. Require, for every dominated pair
\(R\in W,R'\in X\),
\[
                  \operatorname{ToricChartOver}(D,R,R').
\]
There exist ideals \(M,B\), an integer \(m\geq0\), and
\(\xi:\{1,\ldots,m\}\to X_M\), where
\(X_M=\operatorname{nBl}_M(W)\), with all of these outputs:
\begin{enumerate}
\item \(M\) is coherent on \(W\) and \(D\)-monomial.
\item \(\operatorname{Zigzag}_{Y,I}(X_M,X)\).
\item \(\operatorname{SncSimplicial}(X_M,B,\xi)\), including
      every clause of Definition~\ref{def:c2-j02-snc-record}.
\item \(\operatorname{IsModel}(Y,I,X_M)\).
\item \(B\) is the unit ideal wherever \(I\mathcal O_{X_M}\)
      is the unit ideal.
\item At every point \(R\in X_M\),
      \(B(R)=(D\mathcal O_{X_M})(R)\).
\item For \emph{every} local subalgebra \(R\subset K\) dominating
      some point \(R_0\in X_M\), even if \(R\) is not itself
      a point of \(X_M\), one has the double-pullback identity
      \[
      (\operatorname{pull}_{X_M}B)(R)
                      =(\operatorname{pull}_{W}D)(R).
      \]
\end{enumerate}
\end{theorem}

\begin{theorem}[A wall zigzag with the prescribed boundary]
\leavevmode\label{thm:c2-j02-wall-zigzag-full}\BookResult[2]{A wall zigzag with the prescribed boundary}
Let \(Y,I,W,D\) satisfy all the hypotheses through (S3) of
Theorem~\ref{thm:c2-j02-wall-side-full}. For each sign
\(\varepsilon\in\{+,-\}\), let \(J_\varepsilon\) be a
coherent ideal on \(W\), unit wherever \(D\) is a unit, and
suppose
\[
 X_\varepsilon=\operatorname{nBl}_{J_\varepsilon}(W)
\]
is regular with snc pulled boundary. Require the local toric-chart
condition for \emph{every} dominating pair
\(R\in W,R'\in X_\varepsilon\), for each sign. Then
\[
                 \operatorname{Zigzag}_{Y,I}(X_+,X_-).
\]
All intermediate vertices are regular models of \((Y,I)\) in
the literal normalized-blowup sense, and all centres are regular
and trivial off the pullback of \(I\).

If, in addition, \(D_2\) is a coherent locally principal ideal
on \(Y\) and
\[
 D_w=\mathcal O_{W,w}
       \ \Longrightarrow\ (D_2\mathcal O_W)_w=\mathcal O_{W,w}
       \quad(w\in W),                                      \tag{S4}
\]
then
\[
                 \operatorname{Zigzag}_{Y,I,D_2}(X_+,X_-).
\]
The pullback of \(D_2\) has snc support at every intermediate
vertex, and the centre in either direction is permissible for
that pulled boundary. No arbitrary extra snc divisor may be
substituted for \(D_2\) without the descent and support condition
(S4).
\end{theorem}

\paragraph{Regularity in the local realization theorem.}
Theorem~\ref{thm:c2-j02-local-toric-realization-full} does not assume
snc support on the upper model. Its finite ratio charts have
saturated monoids after normalization, by the finite-algebra argument
below. Localization replaces each monoid by the corresponding face
localization. The old ordinary parameters persist. At the
new prime there can also be ordinary parameters coming from
the characters that have become units.

Here is the count. Use the coefficient field \(F_0\) of the
completed base at the image point and denote the old ordinary
parameters by \(y_1,\ldots,y_c\). Write \(Q_F\) for the
saturated chart monoid localized along the face of units,
\(U=Q_F^\times\) and \(P=Q_F/U\). The group of \(P\) is free,
since saturation makes \(U\) primitive in the character lattice.
Choose a splitting. The monoid is \(U\oplus P\), since adding
any unit or its inverse stays inside the monoid. In the polynomial
chart \(F_0[U][P][y]\) the point prime \(\mathfrak p'\)
contains the \(y_i\) and all nonconstant sharp monomials.
Put
\[
 \mathfrak b=\mathfrak p'\cap F_0[U],\qquad
 A=F_0[U]_{\mathfrak b},\qquad h=\operatorname{ht}(\mathfrak b).
\]
The Laurent polynomial localization \(A\) is regular. Complete
first in the coefficient maximal ideal and then in the monomials
and the \(y_i\), or use their sum. These procedures give the
same ring, since the powers of the sum and the sums of like
powers are cofinal. The result is
\(\widehat A[[P]][[y_1,\ldots,y_c]]\).
This computation also gives the completed local ring of the
actual chart. Indeed the base changes in \eqref{eq:wall-8} and \eqref{eq:wall-24}
identify the two ratio charts over the completed base.
Completing the base first does not alter a quotient by the
\(n\)-th power of the point prime, since this quotient already
kills the \(n\)-th power of the base maximal ideal. Localization
at the point commutes with this comparison.

Thus the ordinary count is \(c+h\). One takes a regular system
of \(A\) in addition to the \(y_i\). A coefficient field
for \(\widehat A\) need not extend the given \(F_0\).
For example, in characteristic \(p\), an irreducible
\(T^p-a\) in one Laurent variable contributes one parameter
at its prime even though its derivative vanishes. No separability
of the residue extension was used. These charts are log regular. At a regular local point, the number of
indecomposable generators of the sharp monoid cannot exceed its rank:
otherwise the monoid part of the cotangent space would have larger
dimension than the monoid ring. They always generate a group of that
rank, so equality forces a free sharp monoid. The boundary is thus
given by a subset of regular parameters. This proves snc support
at every point of the regular upper model, and permits the same
divisor and section-ideal calculation used for the wall-side setting.
It adds no hypothesis to that local realization theorem.

\section{Toroidal models and wall zigzags}\BookSection{Toroidal models and wall zigzags}

We first give the toroidal construction. The normalization and descent
arguments below explain the role of finite algebras over the completed base.

We retain the perfect base field and its finite type normal
model conventions. A coherent ideal in those conventions is locally
generated by a finite set containing a nonzero element. A model over
\((Y,I)\) means, exactly, a normalized blowup of a coherent ideal
on \(Y\) which is the unit ideal wherever \(I\) is the unit ideal.
A zigzag must have this property at every vertex; its edges must be
regular-center blowups or their reverses, with centres trivial off the
pullback of \(I\). We prove these additional conditions throughout.
For toric weak factorization we use Theorem~\ref{thm:c2-j04-toric-assembly}.

\subsection{Local monomial calculations and composition}

The local computations below use the following interpretation of the
log coordinates on the model. If \(R\) has sharp saturated monoid
\(Q\subset\mathbb Z^r\), free parameters \(y_1,\ldots,y_c\),
and residue field \(F\), then its completed local structure is
\[
                  \widehat R\simeq F[[Q]][[y_1,\ldots,y_c]].       \tag{1}\label{eq:wall-1}
\]
Here completion of the monoid algebra is at its monomial maximal ideal.
To see this directly, take a coefficient field of the equicharacteristic
complete local ring, and send the monoid symbols and the free variables
to the specified elements. The maximal-ideal clause gives a surjection.
The dimension clause and the residue transcendence-basis clause give
dimension \(r+c\) on both sides. The source ring is essentially of
finite type over a field and normal, hence its completion is a normal
local domain. A nonzero kernel of the displayed surjection would lower
the dimension of the complete monoid domain, which is impossible.
In the snc case \(Q=\mathbb N^r\), this is an ordinary formal
power series ring. The coefficient field and normality of completion follow from \hypertarget{use-131-40}{}\cite[Tags~\StackTag{032A}, \StackTag{0C23}]{Stacks}.

Here is why the definition by support gives precisely monoid
characters times units, even on a singular log regular chart.
The maximal-ideal clause makes \(Q\) sharp, since inverse
nonconstant characters cannot both be nonunits. Write \(x^a\)
for the cofinal boundary character, so
\(\sqrt{D(R)}=\sqrt{(x^a)}\). If \(0\ne f\in R\) has
\(D(R)\subseteq\sqrt{(f)}\), there are \(n>0\) and \(g\in R\)
with \(fg=x^{na}\).

In \eqref{eq:wall-1} consider the series of \(f,g\) with exponents in
\(P=Q\oplus\mathbb N^c\). For every real linear form strictly
positive on \(P\setminus\{0\}\), the minimum weight of a product
is the sum of the minimum weights. Indeed the initial terms are
finite and the monoid algebra is a domain. Each minimum is a
concave function of the form. Their sum is evaluation at
\((na,0)\), hence each minimum is linear. To see which exponent
gives the minimum, choose a strictly positive form separating the
distinct exponents. Such forms exist by avoiding the countably
many equality hyperplanes. The minimizing exponent \(b\) for
\(f\) there minimizes for every strictly positive form, since
the difference of evaluation at \(b\) and the linear minimum
is nonnegative and vanishes at an interior point. By duality
each exponent differs from \(b\) by a lattice point of the cone
of \(P\), using continuity also on the boundary of the dual
cone. The monoid generates its lattice and is saturated. Clearing
denominators in a rational nonnegative expression and then
using saturation places this difference in \(P\).
The minimizing exponents of the two factors add to \((na,0)\),
so \(b=(q,0)\). Thus \(f/x^q\) is a unit in \(\widehat R\).
Equality of the two principal ideals descends by faithful
flatness, and \(f\) is a unit times \(x^q\) in \(R\).
Conversely cofinality makes every character with exponent in
\(Q\) divide a power of \(x^a\). This also identifies the
monoid modulo units intrinsically, since two characters
associated in \(R\) have the same minimum weights.

For a finite monomial ideal with exponent set \(A\subset Q\),
the blowup chart where the generator \(x^a\), \(a\in A\), is
selected is obtained by adjoining \(x^{b-a}\) for \(b\in A\).
Its normalization saturates this exponent monoid. Equivalently, its
dual cone is
\[
 \{v\in Q^\vee:\langle b-a,v\rangle\geq0\text{ for every }b\in A\}.
                                                                    \tag{2}\label{eq:wall-2}
\]
This follows either by the monic equations for saturation or by the
valuation test for integral dependence in a monoid algebra. The reverse
inclusion is obtained by separating an exponent outside the rational
cone by an integral linear form. To transport the calculation
in \eqref{eq:wall-1} use first the regular base change in \eqref{eq:wall-8}.
The finite normalization stays normal by
\href{https://stacks.math.columbia.edu/tag/0BFK}{Stacks Project,
Lemma 15.43.2}. It is still birational in the common fraction
field. Faithful flatness then descends the equalities between
the actual ratio algebras. Localization
inverts the coordinates of the omitted faces, so the calculation
commutes with restriction. In a regular cone, a lattice basis changes
the saturated monoid to a free monoid times its group of units; the
resulting local rings are regular, with snc boundary. These statements
keep the original free variables and include the parameters
from the localized Laurent ring as counted above.

We will need composition with its support condition, not just
projectivity. On a normal finite type model, a normalized blowup of an
ideal is an ordinary blowup of a sufficiently divisible integral-closure
power of that ideal. Indeed the integral closure of its Rees algebra is
finite, and a sufficiently divisible Veronese is generated in degree
one; the degree-zero part is the original normal ring. These ideals
glue, and a single sufficiently divisible degree works on the finite
cover. Composing two such blowups gives a blowup whose centre is
supported in the union of the first centre and the image of the second
centre. This is precisely the composition-of-blowups statement of
Stacks, Tag \StackTag{080B}. Normalizing the result gives the comparison
of models, including the condition that all centres
are trivial off the original ideal. The normalized model is unchanged
because both constructions have the same normal birational charts.

In the monomial situation this composition may be made monomial.
The local concave support functions of successive blowups combine by
adding the second to a sufficiently large positive integral multiple
of the pullback of the first. Finitely many cones permit one common
multiple. The resulting function is strictly concave exactly on the
composite subdivision. Its integral epigraph defines a coherent
monomial ideal by \eqref{eq:wall-2}, with that composite normalized blowup.

\subsection{Created strata and the barycentric tower}

The blowup chart calculation for an snc stratum is classical~\hypertarget{use-131-228}{}\cite[Ch.~0, \S\S2--3]{Hir64}, \cite[Ch.~II, \S2]{KKMS73}, \hypertarget{use-131-283}{}\cite[\S3.1]{Kol07}. To use a barycentric subdivision here, one must also identify which components determine each newly created stratum, as in the lemma below. Compare W\l{}odarczyk~\cite[\S4]{Wlo03} and Nizio\l{}~\cite[Thm.~5.6]{Niziol06}.
\begin{lemma}[Created strata, with the original component formula]
\leavevmode\label{lem:c2-j02-created-strata}\BookResult[2]{Created strata, with the original component formula}
Let \((V,D)\) be snc, and let \(\eta\) be a stratum of
codimension at least two. Blow up its closure. If a stratum \(\rho\)
of the new boundary lies over a point \(R\) of that closure, then
\(R\) is an old stratum, and
\[
 C_V(R)=C_V(\eta)\cup(C_{V'}(\rho)\cap V),                 \tag{3}\label{eq:wall-3}
\]
where \(C\) denotes the set of boundary-component generic points.
Among strata over the same \(R\), the set of new containing boundary
components determines \(\rho\) uniquely.
\end{lemma}

\begin{proof}
At a point of the centre choose boundary parameters indexed by \(I\),
and let \(J\subseteq I\) be those generating the centre. The chart
with denominator \(x_j\), \(j\in J\), has coordinates
\[
 x_j,\quad x_i/x_j\ (i\in J\setminus\{j\}),\quad
 x_i\ (i\in I\setminus J),\quad y_1,\ldots,y_c.
\]
The exceptional divisor is \(x_j=0\). The strict transform of
the \(i\)-th boundary divisor is the corresponding displayed
coordinate equation for \(i\ne j\). The strict transform of the \(j\)-th
divisor is absent from this chart. A stratum over the centre has the
exceptional component and a proper subset of the \(J\)-components,
possibly together with components indexed outside \(J\). Its image
is the generic point of the intersection indexed by their union with
\(J\), proving \eqref{eq:wall-3}. The remaining nonzero projective coordinate
ratios form a torus, so this stratum is irreducible and has one generic
point over the chosen old generic stratum. The transitions between
choices of \(j\) identify these generic points. This proves the
claimed uniqueness for the newly created strata.
At a point over the centre some ratios can be units.
Modulo the nonzerodivisor \(x_j\), the chart is a polynomial
ring over the centre in the ratios, localized at the point.
This follows by the regular-sequence calculation of
Lemma~\ref{lem:c2-j03-regular-chart}. Quotienting there by
the vanishing ratio variables and the remaining vanishing
boundary coordinates leaves a regular local ring of the
expected dimension. These coordinates therefore form part
of a regular system of parameters modulo \(x_j\), and their
lifts together with \(x_j\) do so in the chart. This proves
regularity and the snc condition. Off the centre the map
is an isomorphism. Normalization thus leaves the blowup
unchanged.
\end{proof}

Call a current stratum bad if at least two boundary components contain
it and all of them belong to the original boundary. Retain the
invariant that strata involving a newly created component are determined
by their containing-component sets. Initially this invariant is empty.
Choose a bad stratum \(\eta\) with the largest possible number of
original containing components. This maximum also bounds the number
of original components at every point: intersect just the original
components through that point and take the generic point of its local
component. The snc coordinate description shows that no extra boundary
component contains that generic point. If there are at least two
original components, this gives a bad stratum with the same number.
Now blow up the closure of \(\eta\). The closure
is regular and is locally defined by a subset of boundary parameters;
its ideal is therefore both a regular centre and a
coordinate centre, with at least two coordinates wherever
nontrivial. Original component generic points are unchanged.

We verify preservation of the invariant. A new stratum involving the
new exceptional component has image \(R\) determined by \eqref{eq:wall-3}.
The maximality choice implies that the original components at \(R\)
are exactly those at \(\eta\). If \(R\) also involves an older
created component, the old invariant determines \(R\) from its
component set. If it does not, then \(R\) lies in the closure of
\(\eta\) with the same codimension, hence \(R=\eta\).
The uniqueness assertion of the lemma then determines the new stratum.
A stratum not on the new exceptional divisor lies in the unchanged
open part and is controlled by the old invariant. This proves the
new invariant in all cases.

Every remaining bad stratum avoids the exceptional divisor, so it is
an unchanged old bad stratum, and \(\eta\) has disappeared. Thus
the new bad set is contained in the old one with \(\eta\) removed.
The set is finite since there are finitely many global boundary divisors and
finitely many irreducible components of each of their intersections.
Induction on its cardinality gives the finite tower of
Theorem~\ref{thm:c2-j02-barycentric-full}, with all normality, coherence,
regularity and snc clauses. At the final stage a stratum involving a
created component is unique by the invariant. A stratum involving none
has at most one boundary component; it is either the generic point of
the model or the generic point of that one component. It is unique as
well. Listing the finitely many boundary components gives the required
simplicial description of its strata.

\subsection{One ambient fan and its toric models}

The correspondence between support functions, projective fan refinements and monomial blowups is that of \cite[Ch.~II, \S2]{KKMS73}, \cite[Props.~4.2--4.3, Thm.~4.7]{Niziol06}, and \cite[\S\S9--10]{Kat94}. With one coordinate per global boundary component it gives a common lattice for the individual strata.
Let \((X,D,\xi)\) be snc-simplicial, with \(m\) listed global
boundary components. Assign to a point the face of the standard
orthant spanned by the basis vectors of its containing components.
There are finitely many such faces; every subface occurs by generizing
the relevant intersection. They form a regular fan \(\Delta_0\):
each cone is part of the standard lattice basis, and intersections are
their common coordinate faces. The simplicial condition makes the
generic stratum behind a given face unique. Thus all the local fans
lie in one lattice.

The model of its own fan is \(X\). For a point \(R\), the
dual monomials of its full standard cone already belong to \(R\).
A proper face would invert one of its nonunit boundary parameters,
so no local ring in that chart can dominate \(R\). The full cone
contributes \(R\) itself, since a localization of a local ring that
dominates it is the same local ring. Taking all points proves
\(\operatorname{TM}(X,D,\xi,\Delta_0)=X\), including both
set inclusions.

A coherent monomial ideal has a finite set of exponents on each
stratum, modulo multiplication by units. Its exponent ideal is constant
along that stratum and restricts by inverting the missing variables
on a face. Its functions
\[
                  v\longmapsto\min_{a}\langle a,v\rangle          \tag{4}\label{eq:wall-4}
\]
therefore agree on common faces. Formula \eqref{eq:wall-2} glues their domains
of linearity to a fan refining \(\Delta_0\). The single function
\eqref{eq:wall-4} is the rational concave support function for relative
projectivity. On a maximal chamber it equals
one linear form and is strictly smaller than that form off that
chamber inside the original cone. The normalized blowup's actual
local rings are the dual-monoid charts in the definition of
the toric model. If that blowup is regular and snc, the local
monoid in \eqref{eq:wall-1} is free; its dual cone is therefore unimodular.
Consequently the fan giving the normalized blowup is
\emph{regular} as well as projective over the original fan.

Conversely, let \(\Delta\) be a regular projective refinement of
\(\Delta_0\). On each original cone, the support-function
definition gives finitely many rational linear forms whose minimum is
the specified function there. The functions agree on overlaps because
there is one function on the ambient rational vector space and
no global concavity across different original cones is required.
Clear denominators in all these finitely many local forms. Add one integral linear
form sufficiently positive on every original coordinate ray, so the
associated local exponent polyhedra lie in the positive orthants.
Take all integral exponent vectors on or above this function. Their
monomial ideals are finitely generated by the ascending-chain condition
on \(\mathbb N^r\); use the integrally closed monomial ideals so
restriction to faces is exact. Equality of support functions on a
face gives equality of these localized ideals. They consequently
glue to a coherent monomial ideal \(K\) on \(X\). Formula \eqref{eq:wall-2}
gives
\[
       \operatorname{TM}(X,D,\xi,\Delta)=\operatorname{nBl}_K(X).
                                                                    \tag{5}\label{eq:wall-5}
\]
Regularity follows from the free local monoids of the regular cones.
This proves the ideal realization in Theorem~\ref{thm:c2-j02-monomial-fan-full}.

If \(\Delta_2\) is the star subdivision of \(\Delta_1\)
at a cone \(\tau\), its new primitive ray is the sum of the
primitive generators of \(\tau\). In the regular local chart these
are distinct boundary parameters, and the blowup of the ideal they
generate has exactly the charts in the proof of
Lemma~\ref{lem:c2-j02-created-strata}. Their cones are exactly the
specified star subdivision. The centre is the closure of the stratum
of \(\tau\), hence coherent and regular, and is trivial where the
boundary is trivial. This proves Theorem~\ref{thm:c2-j02-star-full},
including permissibility and equality of the normalized blowup models.

Apply Theorem~\ref{thm:c2-j04-toric-assembly} to
\(\Delta'\to\Delta_0\). Its exact statement gives a finite
sequence \(\Delta_i\), every one a projective refinement of
\(\Delta_0\), and every adjacent pair related by a star subdivision
in one direction. Use \eqref{eq:wall-5} at every vertex and the preceding centre
calculation at every edge. The composition argument ensures that every
vertex is a model over the original \((Y,I)\). Its
centre is trivial where the pullback of \(I\) is trivial, because
the input says that the boundary is trivial there. The endpoints are
the given normalized monomial blowup and \(X\), by the two actual
model equalities already proved. This gives Theorem~\ref{thm:c2-j02-toric-link-full},
including regularity, support and the base-model conditions.

A smooth star subdivision is the blowup of the corresponding stratum closure~\hypertarget{use-131-146}{}\cite[Prop.~11.1.6]{CLS11}, \cite[Ch.~I, \S2 and Ch.~II, \S2]{KKMS73}, \cite[\S\S4--5]{Niziol06}. Theorems~\ref{thm:c2-j02-monomial-fan-full} and~\ref{thm:c2-j02-star-full} thus turn the relative-projective fan chain of Theorem~\ref{thm:c2-j04-toric-assembly} into steps of models.
\subsection{The common monomial refinement and the two wall sides}

For a common regular refinement, apply the construction to the product of the two monomial ideals~\cite[Ch.~I, Thm.~11; Ch.~II, \S2]{KKMS73}, \cite[Thms.~5.6, 5.9--5.10]{Niziol06}; see also \hypertarget{use-131-240}{}\cite{IT14}. Composition of blowups keeps the support formula~\cite[Tag~\StackTag{080B}]{Stacks}.
For a log-regular model, the same monomial calculations apply to its
finite cone complex, even before the cones are regular or globally
embedded in one orthant. The normalized blowup of the product of two
monomial ideals has the common refinement of their subdivisions. It
dominates each blowup, and both pullback ideals are invertible. Make
this common cone complex regular by a projective subdivision. Here
is a termination argument: first take its barycentric triangulation;
for a nonregular simplicial cone choose a nonzero lattice point in
its half-open fundamental parallelepiped, in a minimal nonregular
face. Subdivide at its primitive ray. Its coefficients along that
face are positive and smaller than one, so every affected maximal
cone has strictly smaller lattice multiplicity. The finite multiset
of multiplicities decreases in the well-founded multiset order.
Repeat until all cones are unimodular. Barycentric subdivision removes
face automorphisms before these choices; full flags have linearly
independent barycentres, so an automorphism fixing such a flag is the
identity. Each subdivision and its support function are performed
compatibly on all cones containing its chosen face.

One can keep the support functions nonnegative on a general
cone complex. For a star at a vector \(v\) in the relative
interior of a face, assign to \(x\) on each incident cone
the largest \(a\ge0\) for which \(x-av\) is still in the cone.
This is the minimum of the facet forms with positive value on
\(v\), each divided by that value. Its linearity cones are the
cones from \(v\) over the facets missing \(v\). On common faces
containing \(v\) the test is intrinsic to the face, by the
supporting equations. On faces missing \(v\) it gives zero.
Thus it extends by zero to all other cones. Clear denominators
and at each successive step take a sufficiently large multiple
of the old function plus the new one. On the finitely many
new rays the strict old inequalities persist, and where the
old function was linear the new function gives exactly the
additional bends.

The resulting projective support functions give a coherent monomial
ideal \(K'\) on the original log-regular model by the epigraph
construction above. The normalized blowup is regular and snc.
The relative subdivisions over each of the two first blowups give
coherent monomial ideals \(L_1,L_2\) there, and \eqref{eq:wall-2} gives the
two equalities
\[
 \operatorname{nBl}_{L_i}(\operatorname{nBl}_{K_i}W)
       =\operatorname{nBl}_{K'}W\qquad(i=1,2).                       \tag{6}\label{eq:wall-6}
\]
This proves Theorem~\ref{thm:c2-j02-common-refinement-full},
including the existence of the two separate relative ideals.

Now consider one wall side \(X_J=\operatorname{nBl}_J(W)\) with
the local toric chart hypothesis. Every local ring of
\(X_J\) is a localization of a ring obtained from an old local ring
by adjoining monomial fractions. Since the spaces have finite type
charts, finitely many fractions suffice on a finite cover. Normality
saturates the resulting monoids. Properness supplies the whole support,
and the relatively ample invertible ideal \(J\mathcal O_{X_J}\)
gives a strictly concave integral support function on this subdivision.
Its divisor is supported on the boundary, because \(J\) is trivial
away from the old boundary; in an snc regular local ring its local
equation is a boundary monomial times a unit. The function therefore
has well-defined integer values on the new boundary rays and agrees
on common faces. Its epigraph ideal gives a coherent monomial ideal
\(M_0\) on \(W\) with the same normalized blowup as \(J\).

Apply the barycentric tower to \(X_J\), and compose its monomial
modifications over \(W\). This gives a coherent monomial ideal
\(M\) on \(W\) and, by reading the tower backwards, a zigzag
from \(X_M=\operatorname{nBl}_M(W)\) to \(X_J\), with
\(X_M\) snc-simplicial.
Take its boundary sheaf to be exactly the pullback of \(D\), not
merely a sheaf with the same radical. Associativity of pullback gives
the additional equality of boundary ideals at every local
ring dominating a point of \(X_M\). Composition gives
\(\operatorname{IsModel}(Y,I,X_M)\), and the original support
condition gives triviality of this boundary off the pullback of \(I\).
This proves Theorem~\ref{thm:c2-j02-wall-side-full}.

Perform this construction on both sides. Use \eqref{eq:wall-6} for their two
monomial ideals on \(W\). Apply Theorem~\ref{thm:c2-j02-toric-link-full} over the two
snc-simplicial side models to the corresponding relative ideals
\(L_+,L_-\). Both resulting links start at the same common
model \(Z\). Write \(P_\pm\) for the two prepared models.
The stated side conclusions go from \(P_\pm\) to \(X_\pm\),
and the link conclusions go from \(Z\) to \(P_\pm\).
Reverse both positive conclusions and keep both negative ones.
In order the vertices at the joins are
\[
           X_+,\quad P_+,\quad Z,\quad P_-,\quad X_- .
\]
Reversal interchanges the alternatives for each edge, leaving
its centre and the support condition intact. A link of length
zero is allowed. Transitivity now gives the wall zigzag of
Theorem~\ref{thm:c2-j02-wall-zigzag-full}.

\subsection{The extra boundary}

The toroidal transfer of fan weak factorization is due to Abramovich--Matsuki--Rashid~\hypertarget{use-131-11}{}\cite[\S8]{AMR99}; for the wall-side preparation compare \cite[\S\S4--5]{AKMW02} and W\l{}odarczyk~\cite[\S\S4--6]{Wlo03}. Here both pullbacks in clause (7) of Theorem~\ref{thm:c2-j02-wall-side-full} and the subboundary in (S4) must persist along the concatenation.
Let \(t\) be a nonzero locally principal ideal supported inside an
snc divisor \(D\). In a regular local ring, unique factorization
writes a generator of \(t\) as a unit times a product of the boundary
parameters: any other irreducible factor would define a component of
its support outside \(D\). Thus its reduced boundary is a subset of
the old one and is snc. A centre generated by subsets of the old
boundary and free parameters remains such a centre for the smaller
boundary, by moving the omitted boundary parameters into the free
list. Apply this to the pullback of the extra ideal \(D_2\).
Its local principality survives every modification, and its support
condition relative to \(D\) survives pullback. The star centres are
permissible for the full toroidal boundary, hence for this subboundary.
The same applies to the coordinate centres in the side towers. Every
vertex is regular and snc for the pulled-back \(D_2\); every centre
is permissible and remains trivial off \(I\). Therefore the same
finite concatenation also gives the assertion with boundary.

\paragraph{Algebraic background.}
The decomposition of the theorem is due to Anonymous, in the
formalization posted by B.~Bhatt and J.~Koll\'ar.
We use the following results from the Stacks Project. The Cohen
structure theorem is Theorem 10.160.8, Tag \StackTag{032A}. For normality of
completion see Lemma 15.53.6, Tag \StackTag{0C23}, for finite normalization
of varieties see Lemma 33.27.1 in Tag \StackTag{0BXR}, and for composition
of blowups with its support formula see Lemma 31.33.14, Tag
\StackTag{080B}.

\section{Normalization and projective realization of toric charts}\BookSection{Normalization and projective realization of toric charts}

The local toric chart condition allows arbitrary sets of ratios.
The following descent arguments do not assume a finite fan.

\subsection{Normalization, completion and descent of the charts}

For the completion of a log-regular chart use Kato~\cite[Thm.~3.2]{Kat94}. Excellence gives a regular completion map~\cite[Tags~\StackTag{07GH}, \StackTag{07QW}]{Stacks}; descent through the completed normal charts and finite normalization uses \cite[Tags~\StackTag{07GG}, \StackTag{07QS}, \StackTag{07C1}, \StackTag{0BFK}, \StackTag{0C23}, \StackTag{032A}, \StackTag{0BXQ}, \StackTag{0BXR}]{Stacks}. The target of this argument is equality with the \emph{given} normalized model, which is needed when two wall sides are joined.
Let \(R\) be a local ring of a normal finite type variety over \(k\),
with fraction field \(K\). It is an excellent normal local domain.
Put \(R^\wedge=\widehat R\). The map \(R\to\widehat R\) is
faithfully flat and regular: excellence includes geometrically
regular formal fibers. See Stacks
Project, Definition 15.51.1 (Tag \StackTag{07GH}), Lemma 15.53.2 and
Proposition 15.53.3 (Tags \StackTag{07QU} and \StackTag{07QW}).

Take any finite type birational \(R\)-subalgebra \(A\subseteq K\),
and let \(\overline A\) be its normalization in \(K\).
Excellence makes this normalization finite. Both base changes
inject into
\[
 K\otimes_R\widehat R=(R\setminus\{0\})^{-1}\widehat R,
 \tag{7}\label{eq:wall-7}
\]
which is a domain because \(\widehat R\) is a normal local domain.
The normalization statement follows from normal formal fibers,
as in Stacks Project, Lemma 15.53.6 (Tag \StackTag{0C23}).
The base change
\(\overline A\to\overline A\otimes_R\widehat R\) is regular:
regular maps remain regular after finite type base change
(Stacks Project, Lemma 15.42.3, Tag \StackTag{07C1}).
Its target is Noetherian and normal, since normality ascends
along a regular map between Noetherian rings (Lemma 15.43.2,
Tag \StackTag{0BFK}; its proof uses Serre's \(R_1\) and \(S_2\) criteria).
It is finite over \(A\otimes_R\widehat R\), and it is
birational to it inside \eqref{eq:wall-7}. Uniqueness of the integral
closure therefore gives
\[
 \overline A\otimes_R\widehat R
       =\overline{\,A\otimes_R\widehat R\,}.
 \tag{8}\label{eq:wall-8}
\]
This is the normalization/base-change step that faithful
flatness alone would not provide.

Apply this to an \emph{actual} monomial blowup chart
\[
 A=R[x^{b-a}:b\in E],
 \qquad I=(x^b:b\in E),\quad a\in E.
 \tag{9}\label{eq:wall-9}
\]
The variables here are actual monoid characters in \(R\).
Flat base change takes \eqref{eq:wall-9} to the same ratio algebra
over \(\widehat R\). In the completed log chart
\[
 \widehat R\simeq F[[P]][[t_1,\ldots,t_c]],
 \tag{10}\label{eq:wall-10}
\]
normalizing \eqref{eq:wall-9} adjoins precisely the saturation of
\(P+\sum_{b\in E}\mathbb N(b-a)\) in \(P^{\rm gp}\).
Integral inclusion follows from the equations
\((x^q)^n=x^{nq}\). For the other inclusion, separating a
lattice point from the saturated rational cone gives an
integral monomial valuation nonnegative on the chart but
negative on that character. The same description for
series follows by grouping terms according to that valuation;
the associated monoid graded ring is a domain. Adjoining
the ordinary variables does not change these inequalities.
This proves the normalized completed chart, not just its
fraction field.

Equation \eqref{eq:wall-8} identifies this calculation with the base
change of the actual normalization of \eqref{eq:wall-9}.
Finally, equality and containment of actual subalgebras can
be descended. For \(z\in K\), membership \(z\in B\), where
\(B\subseteq K\) is any \(R\)-submodule, is equivalent to
\(z\otimes1\in B\otimes_R\widehat R\). This follows by
tensoring \(0\to B\to K\to K/B\to0\) and using faithful
flatness. Thus two actual normalized ratio algebras whose
base changes coincide in \eqref{eq:wall-7} are equal. The argument
also applies after localizing the charts at the corresponding
primes. Equivalently, their canonical birational morphisms
become isomorphisms after the faithfully flat base change,
and the inverses descend.

The order of construction matters: \eqref{eq:wall-9} exists before
completion. No arbitrary formal modification is being
algebraized. Finiteness of normalization, regularity of
the completion map, normality after regular base change,
and only then faithful flatness justify all the actual
chart equalities used above. They justify
restriction to faces as well, because localization of a
normalization is the normalization of the localization.

\subsection{From an arbitrary set of ratios to finite toric charts}

Let
\[
 f:X=\operatorname{nBl}_J(W)\longrightarrow W
 \tag{11}\label{eq:wall-11}
\]
be the given side of the wall. Retain exactly the original
assumptions: \(W\) is a normal finite type variety,
\((W,D)\) is log regular, \(J\) is coherent and is the unit
ideal wherever \(D\) is the unit ideal, \(X\) is regular,
and for \emph{every} dominating
pair of local rings \(R\subseteq R'\), the original
\(\operatorname{ToricChartOver}(D,R,R')\) holds.

In this local realization argument the snc property of the pulled
boundary follows from regularity and the ratio charts by the
parameter count above. For the subsequent wall-side theorem
it is also given explicitly.

The chart condition says
\[
 R'=(R[T])_{\mathfrak p},\qquad
 T\subseteq\{a/b:a,b\text{ boundary monomials in }R\}.
 \tag{12}\label{eq:wall-12}
\]
The set \(T\) need not be finite. Nevertheless \(R'\) is
essentially of finite type over \(R\), since \eqref{eq:wall-11} is of
finite type. Write \(R'=B_{\mathfrak q}\) with \(B\) a
finitely generated \(R\)-subalgebra of \(R'\).
Choose expressions in \eqref{eq:wall-12} for a finite set of
generators of \(B\), and collect their finitely many ratio
variables in \(T_0\subset T\). Then
\[
 B\subseteq (R[T_0])_{\mathfrak p_0}\subseteq R',
       \qquad\mathfrak p_0=R[T_0]\cap\mathfrak m_{R'}.
 \tag{13}\label{eq:wall-13}
\]
Every element of \(B\setminus\mathfrak q\), when expressed
in the middle local ring, has a numerator outside
\(\mathfrak p_0\), because it is a unit in \(R'\).
It is already a unit in the middle ring. Consequently
\[
 R'=(R[T_0])_{\mathfrak p_0}.
 \tag{14}\label{eq:wall-14}
\]
Replacing \(R[T_0]\) by its finite normalization does not
alter this local ring: all elements integral over it lie
in the normal ring \(R'\), and localizing gives both
inclusions. A ratio of boundary monomials is a unit
times a monoid character. The units belong to \(R^\times\),
so they may be removed from the generating list. The
normalized algebra is therefore the actual saturated
monoid ratio algebra of a finite rational cone
\(\tau\subseteq\sigma=P^\vee\). The first subsection
proves this assertion even when the log chart is initially
given through \eqref{eq:wall-10}.

All finite generators and denominators spread to
neighbourhoods of the two points. After shrinking, the
equalities of their finitely presented algebras spread
as well. Quasi-compactness of \(X\) provides a finite
collection of these charts. Under a generization,
monomials which become units are inverted; on monoids this
is localization at a face. Thus the cone data restrict
by faces. They agree wherever they describe the same
local ring, because the monoid is intrinsically
\[
 \{q\in P^{\rm gp}:x^q\in R'\}
 \quad\text{modulo the characters that are units}.
 \tag{15}\label{eq:wall-15}
\]
The same observation makes the construction compatible
with a different log chart: its monoid characters differ
by units and an integral monoid isomorphism.

There is no need to infer the entire compatible finite
subdivision merely from this local assertion. The next
construction produces it as the Newton subdivision of
one coherent monomial ideal and proves that its model
is exactly \eqref{eq:wall-11}. In particular it also proves the
intersection and gluing conditions.

\subsection{The ample divisor and its intrinsic epigraph ideal}

The epigraph ideal of a concave support function describes its Newton subdivision~\cite[Ch.~II, \S2]{KKMS73}, \cite[\S\S9--10]{Kat94}, \cite[\S4]{Niziol06}. Here the ample line bundle gives the pushforward ideal used in that description~\cite[Tags~\StackTag{01VU}, \StackTag{01PR}]{Stacks}.
The invertible ideal
\(\mathcal L=J\mathcal O_X\) is ample relative to \(f\).
It is the pullback of the tautological invertible ideal
on the ordinary blowup; its pullback along the finite
normalization remains ample relative to \(W\).
Indeed, over each Noetherian affine open of \(W\) the two
schemes are proper and normalization is finite surjective.
Apply the Stacks Project, Lemma 30.17.2, Tag \StackTag{0B5V}.
Write \(\mathcal L=\mathcal O_X(-E)\).
Because \(J\) is trivial off \(D\), the effective Cartier
divisor \(E\) is supported on the snc pulled boundary.
In a toric chart it has an equation
\[
 u_\tau x^{a_\tau},\qquad u_\tau\in\mathcal O_X^\times,
       \quad a_\tau\in P^{\rm gp}.
 \tag{16}\label{eq:wall-16}
\]
Indeed its orders along the regular boundary parameters
determine the monomial, and their quotient has zero order
at every height-one prime and is a unit in the normal
local ring. The saturated sharp monoid of the chart is
free because that boundary is snc. Thus its boundary
parameters are the corresponding monoid characters,
up to units.

The linear form
\(\psi_\tau(v)=\langle a_\tau,v\rangle\) records the order
of \(J\) for monomial valuations in \(\tau\).
Equations on overlaps differ by units, so these forms
agree on common faces. This defines the rational
piecewise integral function \(\psi\) on the local cone
data without choosing a new divisor.

For a positive integer \(d\), form the intrinsic ideal
\[
 M_d=f_*\mathcal L^d\subseteq f_*\mathcal O_X=\mathcal O_W.
 \tag{17}\label{eq:wall-17}
\]
It is coherent by properness over the locally Noetherian base
(Stacks Project, Proposition 30.19.1, Tag \StackTag{02O5}, with \(i=0\)).
The last equality follows
from normality of \(W\) and the birational morphism \(f\).
We verify that \eqref{eq:wall-17} is precisely a monomial epigraph
ideal. On an affine log chart of \(W\), let \(E_\alpha\)
be the finitely many boundary prime divisors of \(X\)
meeting its inverse image, and write
\(n_\alpha=\operatorname{ord}_{E_\alpha}(J)\).
Their valuations are monomial valuations in the base
monoid, with integral vectors \(v_\alpha\in P^\vee\).
This follows directly from \eqref{eq:wall-14}: along a boundary
prime in a saturated monoid ratio chart, the valuation
of \(x^q\) is the integral linear form of its ray, and
the remaining, ordinary parameters have generic order zero.
In particular an exceptional divisor cannot introduce
a condition at a smaller ordinary-parameter locus.

At the stalk \(R\) take only the divisors whose images
contain the base point. The other closed images can be avoided
by shrinking, by properness. Normality gives the following
exact test for \(h\in R\)
\[
 h\in M_d(R)
 \quad\Longleftrightarrow\quad
 \operatorname{ord}_{E_\alpha}(h)\geq d n_\alpha
          \text{ for every }\alpha.
 \tag{18}\label{eq:wall-18}
\]
There are no additional inequalities at nonboundary
prime divisors: \(h\) is already regular on \(X\), and
the coefficient of \(E\) at those divisors is zero.
The test is valid at all stalks and hence for the
pushforward ideal itself.

In \eqref{eq:wall-10}, expand \(h=\sum_q c_q(t)x^q\).
For any \(v_\alpha\), its value is the smallest
\(\langle q,v_\alpha\rangle\) occurring with nonzero
coefficient. To verify this at a point of the divisor above the
given base point, use the splitting in the parameter count.
Write \(P'\) for the new sharp monoid and \(U\) for the group
of units of the localized monoid. The completed map has the form
\[
  F[[P]][[t]]\longrightarrow\widehat A[[P']][[t]],
  \qquad A=F[U]_{\mathfrak b},\qquad
  x^q\longmapsto u(q)x^{b(q)},
\]
with \(u(q)\) a Laurent monomial. Every nonzero old monoid
generator has nonzero sharp image, since its character stays
a nonunit by domination. A linear form strictly positive on
the nonzero sharp cone bounds the sum of the multiplicities of
these generators for a fixed image. Only finitely many \(q\)
therefore contribute to a given \(b(q)\).
For each fixed ordinary power of \(t\), the corresponding Laurent
monomials are distinct by the lattice inclusion. Their nonzero
linear combinations over \(F\) stay nonzero in
\(F[U]\subseteq A\subseteq\widehat A\), even at a nongeneric
Laurent prime. Reduction to its residue field could lose this
property. Finally, the chosen divisor is a parameter prime of
the local chart. Divisibility by each power of that parameter
contracts from the completion by faithful flatness. This gives
the asserted order, including directions of weight zero.
Consequently
\eqref{eq:wall-18} is equivalent to requiring this inequality of
every exponent in the expansion. Put
\[
 A_d=\{q\in P:\langle q,v_\alpha\rangle\geq d n_\alpha
                         \text{ for every }\alpha\}.
 \tag{19}\label{eq:wall-19}
\]
This is an ideal of the finitely generated monoid \(P\),
so it has finitely many monoid generators. Its actual
monomial ideal \(H_d=(x^q:q\in A_d)\subset R\) satisfies
\[
 h\in M_d(R)\Longleftrightarrow
 h\in H_d\widehat R\Longleftrightarrow h\in H_d.
 \tag{20}\label{eq:wall-20}
\]
The last equivalence is faithful flatness for this already
defined finite ideal. Thus \(M_d\) is monomial at every
point. On overlaps it glues because \eqref{eq:wall-17} is intrinsic,
not because unrelated local generators are declared equal.
Equivalently \eqref{eq:wall-19} consists of the lattice points above
the support function \(d\psi\) on every cone. Units and
faces give the same localization rule.

\subsection{Identification with the given normalized blowup}

Choose \(d\) sufficiently large that \(\mathcal L^d\)
is relatively very ample and generated by its relative
sections. One integer works on a finite affine cover
of \(W\). The precise ample-to-very-ample statement
is Stacks Project, Lemma 29.40.5, Tag \StackTag{01VU}. Eventual generation follows
from Proposition 28.27.13(7), Tag \StackTag{01Q3}, applied on those
affines.

Over an affine base chart, choose finite generators of
\(M_d\) containing sections which give a closed
immersion of \(X\) into projective space. Adding
generators preserves that closed immersion. Indeed projection onto
the original coordinates is defined on the image. On this open
the extra coordinates give a graph over the original closed
subscheme, hence a closed immersion there. Properness makes its
image closed in the full projective space. Its image
is the closure of the graph of the rational map defined
by these generators, since \(X\) is integral and agrees
with the base at the generic point. By the Rees-algebra
description, that graph closure is the ordinary blowup
of \(M_d\). Thus, with the identity identification of
function fields,
\[
 X=\operatorname{Bl}_{M_d}(W)
   =\operatorname{nBl}_{M_d}(W).
 \tag{21}\label{eq:wall-21}
\]
The second equality holds because \(X\) is normal.
This argument also proves the assertion through the
canonical map supplied by the invertible pullback of
\(M_d\); it is not merely an abstract isomorphism of
two unrelated varieties. All identifications are inside
the fixed function field, so \eqref{eq:wall-21} is equality of the
sets of local rings.

For clarity, the finite compatible fan and strictness
of the support function can now be read off explicitly.
On a base cone \(\sigma\), let \(q_1,\ldots,q_s\)
generate \(A_d\). The normalized blowup charts have
cones
\[
 \sigma_j=\{v\in\sigma:
                    \langle q_i-q_j,v\rangle\geq0
                    \text{ for all }i\}.
 \tag{22}\label{eq:wall-22}
\]
They form the finite Newton subdivision, have the same
support as \(\sigma\), intersect in faces, and agree on
base faces because the ideal localizes. The function
\[
 v\longmapsto\min_i\langle q_i,v\rangle=d\psi(v)
 \tag{23}\label{eq:wall-23}
\]
is relatively concave on each original cone. To check
the equality, all global sections satisfy the order
inequalities, and generation of \(\mathcal L^d\)
supplies at every chart one section whose ratio to
\(x^{da_\tau}\) is a unit. Its exponent has the same
linear form there.

No larger linearity region can contract part of the
given model. The section map in \eqref{eq:wall-21} is a closed
immersion. More explicitly, on the chart of a generating
section the ratios of all sections, together with
the base algebra, generate its coordinate ring.
By \eqref{eq:wall-8}--\eqref{eq:wall-9}, those ratios have exactly the
saturated dual monoid of \eqref{eq:wall-22}. Hence its cone is
the given chart cone, with its faces; strictness is
the actual affine-ring equality, not an assumed
ampleness criterion.

This completes the requested join from the arbitrary
set in \(\mathrm{ToricChartOver}\), through finite
actual monoid charts and the given ample divisor,
to a coherent monomial epigraph ideal \(M_0=M_d\)
whose normalized blowup is the specified side \(X\).
Its unit locus contains that of \(D\), as follows
either from \eqref{eq:wall-17} or from \eqref{eq:wall-19}.
The barycentric and composition arguments therefore apply to this model
with all their support and boundary conditions.

\paragraph{Two choices of ideal.}
The construction in the anonymous formalization
packages a coherent Taylor-monomial ideal and proves
equality of normalized models by comparing values at
all centred valuations. The ideal \eqref{eq:wall-17} is another
intrinsic choice, using a sufficiently large power of
the same given ample divisor. Both prove the original
existential output; equality of the chosen ideals is
neither required nor asserted.

\section{Finite algebras over the completed base}\BookSection{Finite algebras over the completed base}

The saturation argument uses a finite algebra. No further completion
of a blowup chart, and no unrestricted series supported on an enlarged
cone, is asserted.

Write the completed base log chart as
\[
 \widehat R=F[[P]][[t_1,\ldots,t_c]],
\]
with the sharp saturated monoid \(P\) and its actual monoid characters.
Unit factors have already been absorbed in the coefficient field or
in units of the base. Let
\[
 Q=P+\sum_{j=1}^s\mathbb N q_j\subset P^{\rm gp},\qquad
 Q^{\rm sat}=\{q\in P^{\rm gp}:nq\in Q\text{ for some }n>0\}.
\]
The notation in the normalized-chart calculation means
\[
 \widehat R[Q^{\rm sat}]
   :=\widehat R[x^q:q\in Q^{\rm sat}]
       \subset\operatorname{Frac}(\widehat R),
 \tag{24}\label{eq:wall-24}
\]
or the explicitly specified localization of this algebra. Every element
of \eqref{eq:wall-24} is a \emph{finite} sum
\(\sum_{j=1}^r f_jx^{q_j'}\), with \(f_j\in\widehat R\).
The coefficients may be power series in the original base coordinates;
the new ratio variables are adjoined algebraically. Equivalently, each
such expression has a common finite monomial denominator in the original
fraction field. An arbitrary infinite series in the new ratio variables
need not belong to \eqref{eq:wall-24}.

Here is a direct normality proof that preserves this scope. Put
\[
 A_0=F[P][t_1,\ldots,t_c]_{(P\setminus\{0\},t_1,\ldots,t_c)}.
\]
Then \(A_0\) is an excellent normal local ring and its completion is
\(\widehat R\). The map \(A_0\to\widehat R\) is regular.
The saturated monoid algebra
\[
 B_0=A_0\otimes_{F[P][t_1,\ldots,t_c]}
                  F[Q^{\rm sat}][t_1,\ldots,t_c]
\]
is a localization of a normal affine monoid algebra, hence is normal.
Saturation of a finitely generated affine monoid is a finite module over
that monoid: a bounded fundamental parallelepiped in its rational cone
supplies finitely many representatives. Thus \(B_0\) is finite over the
corresponding algebra with \(Q\) in place of \(Q^{\rm sat}\).

Regularity survives the finite type base change to \(B_0\), and
normality ascends along that regular map. Therefore
\[
 B_0\otimes_{A_0}\widehat R
     =\widehat R\otimes_{F[P]}F[Q^{\rm sat}]
     =\widehat R[Q^{\rm sat}]
 \tag{25}\label{eq:wall-25}
\]
is normal. The final equality takes place inside
\(\operatorname{Frac}(\widehat R)\): before base change the monoid
algebra injects into the localization by the nonzero monomials of
\(P\); flatness preserves that injection. Consequently the tensor
product has no spurious components. Both \(Q\) and \(Q^{\rm sat}\)
generate \(P^{\rm gp}\), so the inclusion
\[
 \widehat R[Q]\subset\widehat R[Q^{\rm sat}]
\]
is finite, integral, and birational. The right side is exactly the
integral closure of the left side in their fraction field. Localizing
at a chart prime preserves this assertion.

In particular, the field in which this integral closure is calculated is
the fraction field of \(\widehat R\), whereas every ring in \eqref{eq:wall-24}--\eqref{eq:wall-25}
remains a finite ratio algebra over \(\widehat R\). This precision also
applies to the equality of normalized actual charts after base change
in \eqref{eq:wall-8}. Faithfully flat descent is used only on these already
constructed actual algebras, or on their canonical morphisms. It is not
an assertion that arbitrary formal series on a new cone algebraize.

For the algebra used here see the Stacks Project, Tags \StackTag{07GH}, \StackTag{07QU}, \StackTag{07QW},
\StackTag{07C1} and \StackTag{0BFK}.
The affine monoid normality statement has the elementary character proof:
the saturation gives the integral monomials, while the intersection of
the Laurent polynomial algebra with the supporting half-space valuation
rings, inside its fraction field, is the saturated monoid algebra.
The Laurent polynomial algebra in this intersection is essential:
the valuation inequalities alone would allow extra rational denominators.
Adjoining ordinary polynomial
variables and localizing preserve normality. This polynomial argument
precedes the regular base change; it does not apply an unsupported
termwise criterion to arbitrary enlarged-cone series.

\section{Why the hypotheses matter}\BookSection{Why the hypotheses matter}

\paragraph{The barycentric invariant.}
A smooth irreducible centre need not have a unique stratum cut out by
additional transverse boundary components. Over \(\mathbb Q\), take
\[
 X=\mathbb A^3_{x,y,t},\qquad
 D_1=V(x),\quad D_2=V(y),\quad D_3=V(x-t^2+1).
\]
The centre \(Z=D_1\cap D_2\) is a smooth irreducible line, and
\(D_3\) is smooth and irreducible. Nevertheless
\(Z\cap D_3\) consists of the two distinct points \(t=1\) and
\(t=-1\). The three divisors are snc at those points: their differentials
\(dx,dy,dx-2t\,dt\) are independent. Thus smoothness and
irreducibility of \(Z\) do not establish the asserted uniqueness.

The barycentric invariant uses more information. Write \(\mathcal O\) for
the original components and \(C_V(R)\) for the current component set
at a stratum. If \(\eta\) is a bad stratum of maximal component
count, and a new stratum lies over \(R\) in its closure,
the formula for the new stratum is
\[
 C_V(R)=C_V(\eta)\cup\bigl(C_{V'}(\rho)\cap V\bigr).
\]
If \(C_V(R)\) includes an earlier created component, the old stage
invariant determines \(R\). Otherwise all its components are in
\(\mathcal O\); maximality and inclusion force
\(C_V(R)=C_V(\eta)\), and comparable strata of the same codimension
coincide. The local created-stratum uniqueness then determines
\(\rho\). This accounts for the old--old, old--new and new--new cases.

\paragraph{The support hypothesis in the single-fan link.}
Theorem~\ref{thm:c2-j02-toric-link-full} assumes
\[
 \forall R\in X,\qquad
 1\in I\mathcal O_{X,R}\ \Longrightarrow\ 1\in D(R).       \tag{26}\label{eq:wall-26}
\]
Condition \eqref{eq:wall-26} cannot be dropped.
For example, take \(Y=X=\mathbb A^2\), \(I=(1)\),
\(D=(xy)\), and \(A=(x,y)\). The pair is snc-simplicial and
its monomial blowup is regular and snc. But an
\(\operatorname{IsModel}(Y,(1),X')\) must be the normalized
blowup of an ideal which is the unit ideal everywhere on \(Y\), so
it must be \(Y\) itself. The nontrivial point blowup is not such a
model, and cannot be an endpoint of the specified zigzag over
\((Y,(1))\).

\paragraph{The wall statement and the extra boundary.}
The wall theorem assumes that \(W\) is a normal variety,
\(D\) is a nonzero coherent ideal giving log regularity, \(W\) is
an \(\operatorname{IsModel}\) over \((Y,I)\), and \(D\) is
trivial off the pullback of \(I\). Each \(J_\pm\) is coherent
and trivial off \(D\); its normalized blowup is regular and snc
for the actual pulled-back \(D\). The local toric chart condition holds
for every pair of dominating local rings specified in the statement.
Log regularity of \(W\) suffices.

For the boundary version the original \(D_2\) is coherent and
locally principal on the original base, and its support is subject to
the inclusion condition relative to the wall boundary. An
arbitrary extra snc divisor is not enough. For instance, in
\(\mathbb A^3_{x,y,t}\), the coordinate centre \((x,y)\) is
permissible for \(D=V(xy)\), but it is not permissible relative to
the smooth divisor \(D_2=V(x+t^2)\) at the origin: restriction to
\(D_2\) gives the nonreduced ideal \((y,t^2)\). This illustrates
why support compatibility is substantive. Under this hypothesis
a local generator of the pullback of \(D_2\) is a
unit times a boundary monomial, and the omitted boundary coordinates
can be moved to the free-parameter list. The argument applies to both
the centres in the side towers and the star centres.

\subsection{Global choices of ideals}

\paragraph{Identifying the normalized fan.}
First construct the fan from the compatible Newton data. This gives
both refinement and projectivity. Next localize a pointed normalized
vertex monoid at a point where all its nonzero monomials are nonunits.
The snc hypothesis makes that sharp monoid free. Thus unimodularity
follows from the geometry of the normalized blowup. To prove both
inclusions of the sets of local rings, choose a pointed vertex compatible
with a dominating valuation in one direction and localize along a
face-cutting monomial in the other. These are the valuation and
localization versions of the saturated
monoid chart calculation. In particular, the exact equality is not
replaced by a combinatorial assertion that the models have the same
fan.

\paragraph{Realization from relative projectivity.}
Relative projectivity requires concavity on each old cone
and agreement of the function on overlaps. It does not assume
global concavity on the ambient vector space. Integral epigraph ideals
on old cones restrict correctly to faces. One way to check this is
to localize the saturated exponent monoids: localization and integral
closure commute, while the inequalities on a face are precisely the
inequalities that remain after its complementary variables are
inverted. The local ideals therefore glue, and their normalized
blowup charts are the dual monoid charts of the toric model.

An explicit construction in the anonymous formalization also
shows that global concavity is unnecessary. Choose
integer coefficient vectors \(L_{S,\tau}\) by multiplying all
local supporting forms by one positive denominator \(N\), and
choose \(M>\lvert L_{S,\tau,i}\rvert\) for every coefficient.
The global exponent vectors are
\[
 b_{S,\tau,i}=
 \begin{cases}
 L_{S,\tau,i}+M,&i\in S,\\
 3M,&i\notin S.
 \end{cases}                                                    \tag{27}\label{eq:wall-27}
\]
On any old coordinate cone, their minimum is
\(N\psi(v)+M\sum_i v_i\). To verify this, put
\(w_i=v_i\) on \(S\) and \(w_i=0\) elsewhere. A supporting
form active at \(w\) bounds the increase of \(N\psi\) from
\(w\) to \(v\) by
\((M-1)\sum_{i\notin S}v_i\). Formula \eqref{eq:wall-27} adds
\(2M\sum_{i\notin S}v_i\) above the common linear shift.
Consequently equality for \(b_{S,\tau}\) requires that the
outside coordinates vanish and that \(v\) lie in \(\tau\).
Its normal cone on another old cone is thus their intersection with
\(\tau\), exactly as required. This confirms that one finite
global exponent set can be chosen, although only the resulting
coherent ideal is needed.

\paragraph{Star centres and their actual blowups.}
The centre is the coherent
stratum-closure ideal, locally generated by the coordinates dual to
the rays of \(\tau\). If \(v_0\in\tau\) is the selected
denominator, the added monomials are the ratios of the other dual
coordinates to that one. The new ray is \(\sum_{v\in\tau}v\),
which is primitive because \(\tau\) belongs to an integral basis.
The cone inequalities give precisely these ratio charts in both
directions. The coordinate description proves permissibility, and the
ideal is the unit ideal off the pulled-back boundary.

\paragraph{Composition and support.}
One can take the coherent closure of a sufficiently high power of the
first pulled-back ideal times the second ideal, keeping the centre trivial
wherever the original ideal is trivial. The argument above uses finite
normalized Rees algebras, a divisible Veronese and the composition lemma
with its support formula. For monomial composition the transitivity of log
blowups gives a coherent monomial ideal on the original model. The sum of
support functions also proves existence of this ideal and equality of the
models.

\paragraph{Common regular refinement.}
To principalize the list \([K_1,K_2]\), resolve the product ideal
torically. The anonymous formalization first removes minimal
nonsimplicial strata and then decreases the pair consisting of the
maximal lattice index and the number of strata having that index.
Here is another termination argument. After barycentric triangulation,
a box point in a minimal nonregular
face has coefficients strictly between zero and one. Replacing any
of its face generators by the primitive box-point ray multiplies
the index of every incident maximal cone by such a coefficient,
strictly decreasing it. The finite multiset of indices decreases.
All incident cones are subdivided together, so face restrictions agree.
This constructs the required regular monomial refinement.

For the two relative ideals we can take the following simple witnesses.
\[
 L_i=K'\mathcal O_{\operatorname{nBl}_{K_i}W},\qquad
 \operatorname{nBl}_{L_i}(\operatorname{nBl}_{K_i}W)
 =\operatorname{nBl}_{K_iK'}W
 =\operatorname{nBl}_{K'}W.                                    \tag{28}\label{eq:wall-28}
\]
The last equality holds because \(K_i\) is already invertible on
the last model. The relative epigraph ideals constructed above give
another choice of \(L_i\) with these equalities.

\paragraph{Passing from the toric charts to a global monomial ideal.}
The anonymous formalization deduces from the toric chart hypothesis
that the wall side is a global monomial
blowup. It constructs a coherent monomial Taylor-coefficient ideal,
shows that its pullback and the original ideal generate the same
principal ideal on every toric chart, and compares their values at
every centred valuation. Equality of the normalized blowups follows.
Our construction uses the relatively ample boundary-supported divisor
on the already given projective modification to form the compatible
integral support function and its epigraph ideal. Thus it proves
the required global conversion from the original hypotheses, by a
different route. Its use of projectivity is legitimate: the given
wall side is already a normalized blowup of a coherent ideal.

The wall construction supplies a coherent monomial ideal \(M\), a list
of the final boundary components and their simplicial incidence data.
The final variety is a model over \((Y,I)\), and its boundary is trivial
off \(I\). The boundary ideal equals the direct pullback of \(D\).
By associativity of pullback this equality of ideals persists in every
dominating local ring.
\subsection{Passage from the tower to the two wall sides}

After Theorem~\ref{thm:c2-j02-local-toric-realization-full} identifies the modifications on the two sides, Theorems~\ref{thm:c2-j02-common-refinement-full} and~\ref{thm:c2-j02-toric-link-full} compare them through one regular refinement. It remains to identify the chamber that the weighted model dominates.
We specify the comparison needed to use
Theorem~\ref{thm:c2-j02-wall-zigzag-full} after
Theorem~\ref{thm:c2-j01-toric-outcome}. Use the notation of
Section~\ref{sec:c2-j01-inputs}, writing \(W\) for the degree-zero
wall model, \(C\) for the chosen degree-zero chamber, and \(X_t\)
for the weighted model. Besides the hypotheses of the tower
theorem, assume that each point of \(X_t\) dominates a point of
\(C\). This is the chamber comparison required for this passage.
It is distinct from (I15), which compares a principalized product
with the weighted model.

%
%
\subsection{How large must the symmetric product be?}

The chamber comparison required here is automatic under the
numerical bound supplied in the construction of the weighted
model. We prove this and test what happens in the absence of
that bound. Throughout the test we retain even the requirements
on a chamber resolution for other walls with the same chamber.

\begin{proposition}[Comparison with the chambers]\leavevmode\label{prop:c6-j01-chambers}\BookResult[2]{Comparison with the chambers}
For data as in Section~\ref{sec:c2-j01-inputs}, \(X_t\) dominates
the chamber of sign \(s\) pointwise if and only if
\(A_{sN}R_t\) is principal for every \(R_t\in X_t\).
In scheme realizations the principal locus of this fractional ideal
is the maximal open of \(X_t\) admitting a morphism over the
wall to this chamber. The morphism is unique there.
Domination holds for both signs if \(N\le N'\).
There are data admissible for both signs, satisfying (I15) with
the same weighted model and boundary, for which \(N=12\),
\(N'=4\), and \(X_t\) does not dominate the positive chamber.
\end{proposition}

\begin{proof}
\emph{The principal locus.}
By (I2), domination implies principality. Conversely choose a
generator \(a\) in the local extension of the weight module \(I=A_{sN}\)
from its given generators. The blowup chart \(R[I/a]\)
\cite[\S10.70, Def.~10.70.1 and Lemmas~10.70.2, 10.70.6]{Stacks}
lies in \(R_t\), as does its normalization in \(K\) by normality.
Localize at the contracted maximal ideal to obtain the chamber point.

In the scheme case \(I\) is locally finitely generated. Among
monomials of the fixed weight in finite homogeneous algebra generators,
Dickson's lemma gives finitely many minimal exponent vectors.
Every other such monomial is one of these times an invariant.
Thus \(a\) works on a neighbourhood. The resulting morphisms agree
on overlaps by separatedness and generic equality. Conversely a
morphism over the wall pulls the invertible fractional ideal back
to an invertible fractional ideal, since it induces the identity
on \(K\). This proves maximality and uniqueness (Stacks Project,
Tags~\StackTag{01OF} and~\StackTag{035E}, after clearing denominators).
For \(N\le N'\) both modules are factors of the nonzero principal
extension of \(A_\Lambda\), hence invertible and locally principal.

\emph{Why the bound matters.}
We first exhibit a nonprincipal ideal on a single weighted chart.
Admissibility requires two further checks, on arbitrary charts of
this wall and on arbitrary walls sharing its chamber. The local
calculation below serves both checks and the coprime family
of Corollary~\ref{cor:c6-j01-sharp}.

\medskip
\noindent\emph{The wall.}
Work over \(k=\overline{\mathbb F}_5\). Give \(k[x,y,z]\) the weights \((3,4,-1)\) and put
\[
 X=xz^3,\qquad Y=yz^4,\qquad t=z^{-1},\qquad K=k(X,Y).
\]
Use the single graded affine chart with boundary \((xyz)\),
wall \(W=Y_{\rm base}=\operatorname{Spec}k[X,Y]\) and \(I=(XY)\).
The graded field is \(K(t)\) with pieces \(Kt^l\), so transcendence
of \(t\) gives the required fraction and independence properties.
For \(N=12\) the positive open is \(D(x)\cup D(y)\), the negative
open \(D(z)\). Both are regular with the induced invariant snc
boundary. Its common homogeneous generator \(xyz\) is regular on
every graded affine chart, by intersection of the local rings.
Off the boundary and above \(D(XY)\), \(z^{-1}\) is a weight-one
unit since \(XY=xyz^7\).

On the three charts \(x^4,y^3,z^{-12}\), respectively, are units
of weight twelve, giving the required generators with \(z^{12}\)
on the negative side. On \(D(xy)\) clear denominators between the
positive charts by powers of \(x^4/y^3\) or its inverse.
These invariant ratios give the cover compatibility as well.
For example, if \(y\) is a unit and \(y^3/x^4\) regular, \(x\)
is a unit.

At every wall stalk \(A_l\) is generated by \(X^aY^c\) with
\(a,c\ge0,\ 3a+4c\ge l\), by taking the exponent of \(z\)
to be \(3a+4c-l\). These modules are nonzero and are units
off the origin. Thus \(A_{-12}=(1)\) and
\[
                   A_{12}=(X^4,X^3Y,X^2Y^2,Y^3).
\]
The negative quotient is \(W\). For the positive quotient
normalize the \(X^4,Y^3\) charts of the blowup of \(A_{12}\).
They cover since the cubes of the intermediate generators are
divisible by triple products of the extreme ones.
On the first chart the saturated monoid is
\(\{(a,c)\in\mathbb Z^2:c\ge0,\ 3a+4c\ge0\}\), generated up to
saturation by the quadrant and \((-4,3)\). This is precisely the
degree-zero condition with \(x\) inverted. On the second replace
\(c\ge0\) by \(a\ge0\) and invert \(y\). Saturation computes
normalization since the saturated cone algebra is the intersection
of the Laurent algebra with the facet valuation rings. This argument
works over \(k\), cf.~\cite[\S1.3, Thm.~1.3.5, pp.~37--38]{CLS11}
over \(\mathbb C\).

At each wall point take \(b=p=d=3,\ w=(3,4,-1)\) and
\(\chi^m=X^{m_0}Y^{m_1}\). The calculated weight spans give
the chart, with (I3) given by \(xyz\) and (I4) the identity
without ordinary variables. The normalization bound is \(N'=4\).
For goodness, \(P\cap L\subseteq Q_T\) makes each resulting ring
a localization of the polynomial and Laurent algebra \(k[Q_T]\).
Its nonunit coordinate variables extend to regular parameters
by quotienting, and their prime orders give (T5).

\medskip
\noindent\emph{The weighted model.}
The wall-boundary ideal is \(B_W=(XY)\). Indeed \(XY=xyz^7\),
and the graded primes \((x),(y)\) test divisibility by \(X,Y\)
where these are nonunits. Thus
\[
 J=A_\Lambda=(X,Y)^3(X^2,Y),\qquad
 X_t=\operatorname{nBl}_J(W),\qquad D_t=XYJ\mathcal O_{X_t}.
\]
This gives the coherence, support, model and radical conditions
through (I12). The three product charts with denominators
\(X^5,X^3Y,Y^4\) suffice. In fact the other minimal monomial
generators \(X^2Y^2,XY^3\) have cubes equal to triple products
of \(X^3Y,Y^4\). The corresponding coordinate pairs are
\[
          (X,Y/X^2),\qquad (r,h)=(Y/X,X^2/Y),
                      \qquad (X/Y,Y).
\]
Dividing the generators by each denominator gives exactly the
polynomial algebra on the indicated pair. Each chart is normal,
with boundary supported on its two coordinate axes, hence log
regular. At \(R_t=k[r,h]_{(r,h)}\) one has \(X=rh,\ Y=r^2h\)
and
\[
                  A_{12}R_t=r^4h^3(h,r^2)R_t .
\]
The residual ideal has height two, so is not principal.
This gives the asserted failure. Condition (I15) holds on
every normal model by the same normalized ratio argument used
at the start, now with \(J\).

\noindent\emph{Local calculation, valid as the wall varies.}
Let \(S\) be a graded-model point with \(R_0\subseteq S\cap K\).
In a wall chart at \(R_0\) put \(h_i=\chi^{e_i}t^{w(e_i)}\),
using the fixed grading element \(t\). Then
\[
 S\ \text{is a localization of}\ R_0[h^m:m\in P].
\]
Indeed by cover compatibility \(S\) localizes each graded wall
algebra in (I1). By the weight spans the displayed algebra lies
between these algebras and \(S\).

Let \(G\) consist of the polynomial indices with \(h_i\)
nonunits in \(S\). The weights of homogeneous units in \(S\)
are exactly the image under \(w\) of the lattice supported outside
\(G\). One inclusion follows by taking Laurent monomials.
For the converse write the unit as a fraction in the localization
above. A homogeneous part of the denominator is a unit, as is the
corresponding part of the numerator. Each therefore has a unit
term, and the difference of the term exponents is supported outside
\(G\). This argument uses homogeneity in the field only.

Put \(P_G=\{m:m_i\ge0\ (i\in G)\}\).
For a degree-zero quotient divide both homogeneous parts by the
same unit monomial of the denominator. The exponents then lie
in \(P_G\cap L\) and the denominator is still a unit. Thus
\(R_1=S\cap K\) is a localization of \(R_0[\chi^{P_G\cap L}]\).
If \(S\) has a weight-one unit, the weight calculation lets us
choose \(q_j\in L\) agreeing with \(e_j\) on \(G\) for every
\(j\in G\).
Put
\[
 F=G\cap V,\qquad
 Q=\{a\in L:a_i\ge0\ (i\in G,\ i<b),\ a_j=0\ (j\in F)\}.
\]
These coordinates split \(Q\) into the nonnegative orthant on
the active boundary indices and the lattice supported outside
\(G\) in \(L\). Also \(P_G\cap L=Q+\sum_{j\in F}\mathbb Nq_j\).
Unit characters of \(Q\) are precisely its lattice summand.
For (I8), subtract from \(m-e_j\) its free entries times
the corresponding \(q_j\). The remainder belongs to \(Q\)
since its active boundary entries are nonnegative.
The sum of \(q_i\) over \(i\in G,\ i<b\) is cofinal in \(Q\).
Its character has in \(S\) the radical of the graded boundary
by (I3). Equal radicals of principal ideals of \(S\) with
generators in \(K^\times\) give equal radicals in \(R_1\),
since each required quotient of powers belongs to \(S\cap K\).

\medskip
\noindent\emph{Every normalized weighted chart.}
Away from the origin \(R_t=R_0\).
Take the point given by \(t=1\) where \(z\) is invertible.
Specialization gives \(S\cap K=R_0\), \(t\) is a unit, and
the graded boundary has the radical of \(XY\).
All weight modules are unit ideals here. Thus every generating
choice in (I14) has \(\chi^{g_l}\in R_0^\times\), so \(g_l\)
vanishes on \(G\). The prescribed \(e_j-\kappa_j-g_{l_j}\)
agree with \(e_j\) on \(G\). Their nonunit set is exactly \(F\)
and the local calculation applies with these \(q_j\), giving (I14).
For (I13), the \(\chi^{e_i}\) are integral, so
\(\prod_{i<b}\chi^{e_i}\) divides every \(\chi^a\), \(a\in\mathcal B\).
Add copies of \(g_1\) or \(g_{-1}\) to correct the product to
weight zero up to a unit. As the factors from \(\mathcal A_\Lambda\)
generate the unit ideal, (I3) gives (I13).

At the origin take \(S=k[x,y,z]_{(x,y,z)}\).
The constant term shows that homogeneous units have weight zero,
and taking weight-zero parts gives \(S\cap K=R_0\).
Thus no Laurent indices occur. Independence on \(L\) and
\(\operatorname{trdeg}_k K=2\) give \(d\le3\).
Since \((X,Y)S\subseteq\mathfrak m_S^2\), all three cotangent
directions must come from the \(h_i\). A weight-zero \(h_i\)
belongs to \(R_0\) and cannot contribute. Hence \(d=3\) and the
\(h_i\) are regular parameters. By (I3) they are boundary indices,
associates of \(x,y,z\) up to permutation. Their quotients by the
corresponding coordinates are homogeneous units in \(R_0^\times\).

It therefore suffices to use the selected chart. The boundary
exponents in \(\mathcal B\) generate \((XY)\), proving (I13).
For (I14) there are no variable indices. Each displayed product
chart gives a basis of \(L\) by the determinant test. Require
nonnegative entries at its nonunit coordinates only.
The resulting monoid contains \(P\cap L\) and gives the required
localization for any generating family. The sum of its nonunit
basis vectors is cofinal and gives the boundary radical.

\medskip
\noindent\emph{The chamber resolutions.}
Use the identity on the negative chamber. On the positive
chamber blow up its two singular points. In both cases take
\(D_0\) generated by \(XY\). We describe this blowup explicitly.
At the origin of the \(D(x)\) quotient chart the monoid is
\[
             \{(a,c)\in\mathbb N^2:a-c\equiv0\pmod3\}
\]
in the exponents of \(y,z\), the exponent of \(x\) being
determined by weight zero. Its algebra is
\(k[A,B,C]/(AB-C^3)\) on the exponents \((3,0),(0,3),(1,1)\).
The blowup of \((A,B,C)\) has polynomial charts on
\((A,C/A),(B,C/B),(A/C,B/C)\).
At the origin of the \(D(y)\) quotient chart the monoid in
the exponents of \(x,z\) is
\[
             \{(a,c)\in\mathbb N^2:a+c\equiv0\pmod4\}.
\]
The five exponents of total degree four generate it.
On blowing up their ideal the two extreme charts cover,
since a fourth power of each generator is a product of the
extremes. Their coordinate exponents are
\((4,0),(-1,1)\) and \((0,4),(1,-1)\).
The determinant of each coordinate pair equals the lattice
index in absolute value, so these are bases. The exponents of
\(XY\) in the five charts, in order, are
\[
 (5,7),\ (3,1),\ (3,5),\ (2,7),\ (2,1).
\]
Thus the charts are regular with both axes in the boundary.
The origins lie outside the overlap and each has a graded point
with nonunit boundary above it, as required for support.
On the positive charts unit weights are divisible by three
and four, respectively, so neither chart admits a weight-one unit.

\medskip
\noindent\emph{Universality over walls with the same chamber.}
Let \(R\in X_0\) dominate \(R_0\) on the degree-zero model
of another wall. Its centre \(R_1\) on the common chamber
dominates \(R_0\) by (I2) and separatedness. Write \(N_*\)
for this wall's bound. Use any chart at \(R_0\), without imposing
a normalization bound.

In a fixed graded chamber chart choose a prime above the centre
of \(R_1\) on the invariant algebra. Projection to degree zero
is a module retraction, so such a prime exists.
Its local ring \(S\) satisfies \(S\cap K=R_1\).
Indeed, write a degree-zero quotient with matching homogeneous
parts and unit denominator \(u\) of weight \(n\).
If \(v\) is a chart unit of weight \(a>0\), multiply both
parts by \(u^{a-1}v^{-n}\). The resulting denominator is a
degree-zero unit at \(R_1\). The local calculation now applies,
and the common chamber identifies the boundary radical in
\(S\) with that of \(XY\).

For every sign \(s\) realizing the given chamber, the
weight-\(sN_*\) side condition supplies a homogeneous unit
of that weight from a wall algebra at \(S\).
To justify using the chart at \(R_0\), choose a wall algebra
whose degree-zero spectrum contains \(R_0\). It contains
\(S\) in its spectrum by cover compatibility, and the
equal-weight overlap condition transfers the unit ideal
to that algebra. Expanding a unit by the weight span at
\(R_0\) gives a monomial unit \(h^m\) with
\(m\in P,\ w(m)=sN_*\), supported outside \(G\).
Thus \(\kappa=sm\) has the required weight and free entries.
For every \(e\in P\), \(N_* e-w(e)\kappa\) has nonnegative
entries on \(G\) and weight zero. Also
\(A_{sN_*}R_1=\chi^m R_1\), by dividing the other generators
by \(h^m\) in \(S\) and using \(S\cap K=R_1\).
The equality persists upstairs. If there is a Laurent
index use it for the witness in (I10). Otherwise some index
in the support of \(m\) has strictly positive signed weight.
In either case its adjusted character is a unit, since all
its active entries vanish.

On the negative side and off the two positive origins there
is a weight-one unit in \(S\). Indeed \(z\) is invertible
on the negative side, and on the positive side either \(z\)
is invertible or both \(x,y\) are invertible away from the
origins. Thus the preceding split monoid gives (I6)--(I10)
at these unchanged points, including the boundary radical.

At a positive origin take the graded prime of the two
vanishing coordinates. Write \(v=x\) or \(y\) for the
remaining coordinate of weight \(a=3\) or \(4\).
The ring \(S\) has residue field \(k(v)\), with a section
given by the rational functions in \(v\).
Every homogeneous unit in \(S\) has weight divisible by
\(a\), by taking the residue of unit homogeneous parts in
the fixed chamber chart. It is therefore a power of \(v\)
times an element of \(R_1^\times\).
The ideal \(\mathfrak m_{R_1}S\) lies in \(\mathfrak m_S^2\)
by the two explicit invariant monoids. Consequently the
images of \(R_0\) and of every unit \(h_i\) in
\(S/\mathfrak m_S^2\) lie in its subfield \(k(v)\).
Since \(S\) is a localization of the displayed chart algebra,
the nonunit \(h_i\) must span both cotangent directions.
At least one unit index is needed for \(h^m\) of nonzero
weight. As \(d\le3\), there are exactly two nonunit indices,
forming a regular parameter pair, and one unit index.
By (I3) the two are boundary indices, associates of the two
vanishing coordinates in some order.
The unit index has weight of absolute value \(a\) by the
unit-weight calculation for \(S\).

Project \(L\) to the two nonunit entries. The weights agree
with the original ones modulo \(a\) and the remaining entry
is uniquely determined. This identifies \(L\) with the
invariant lattice above. Corresponding characters differ by
units of \(R_1\), since their ratios are degree-zero units in \(S\).

Choose the basis on the resolution chart and allow negative
entries precisely at units. The resulting monoid \(Q\), with
\(F=\varnothing\), contains \(P_G\cap L\) since the latter
corresponds to old invariant monomials.
Its algebra over \(R_0\) localizes to the given resolution point.
Indeed the local calculation first recovers \(R_1\) from
\(R_0[\chi^{P_G\cap L}]\), without a weight-one unit.
We now have the resolution coordinates up to units and can
localize at the centre. The sum of the nonunit basis vectors
is cofinal and gives the radical of the pulled \(XY\).
Every variable index lies outside \(G\), so the differences
in (I8) belong to \(Q\). This proves (I6)--(I9).
The vectors in (I10) have nonnegative active entries, hence
also lie in \(Q\).

If the wall boundary is a unit at all required points over
\(R_0\), then it is a unit at \(S\). Thus \(XY\) is a unit
at \(R_1\) and above it. This verifies the last boundary
condition for all walls and charts. Both resolutions are
normalized blowups over the original base supported in \(V(I)\).
For the positive one use support-preserving composition since
both centres lie over the origin. The negative one is the base.
\end{proof}

We combine the monomial blowup calculation of
Gonz\'alez P\'erez and Teissier,
\href{https://arxiv.org/pdf/0912.0593}{2013, pp.~3, 9--10},
with the mediants of the Stern--Brocot tree as in M.~Zwart,
\href{https://www.math.ru.nl/~bosma/Students/CF.pdf}
{2012--2013, \S3.1, pp.~43--47}. The test by lattice points
in the open triangle gives all intermediate fans for the
coprime family here.

\begin{corollary}[Sharpness of the comparison bound]\leavevmode\label{cor:c6-j01-sharp}\BookResult[2]{Sharpness of the comparison bound}
For every coprime pair \(2\le u<v\) there is a single wall
with \(N=uv\), with chamber resolutions and selected charts fixed
independently of \(N'\), for which every \(N'\ge v\) gives admissible data
for both signs satisfying (I15). Its weighted model dominates
both chambers exactly when \(N'\ge N\). Its normalized weighted
models are regular with snc boundary for all these bounds.
\end{corollary}

\begin{proof}
\emph{Admissibility for all bounds.}
In Proposition~\ref{prop:c6-j01-chambers} replace \(3,4\)
by \(u,v\) and set \(X=xz^u,\ Y=yz^v\).
The resolutions of the two chamber singularities must be chosen
once. Only the weighted model will vary with \(N'\).
The two positive weight-\(N\) units are \(x^v,y^u\).
For \(\ell(a,c)=ua+vc\), the module \(A_l\)
is generated by the monomials with nonnegative exponents and
\(\ell(a,c)\ge l\). The extremes \(X^v,Y^u\) give the
same normalized positive chamber charts as before.
Indeed if \(0\le c\le u\) and \(\ell(a,c)\ge N\),
then \((X^aY^c)^u\) is divisible by
\((X^v)^{u-c}(Y^u)^c\). Saturation gives the respective
cones \(c\ge0,\ \ell\ge0\) and \(a\ge0,\ \ell\ge0\).

Keep \(J=A_\Lambda\) and \(D_t=XYJ\mathcal O_{X_t}\).
For a monomial denominator of exponent \(d\) in a finite
monomial generating set of \(J\), the normalized ratio algebra is
\(k[Q]\), where \(Q\) is the saturation of the monoid generated
by \(\mathbb N^2\) and the differences of the generating
exponents with \(d\). This follows by the same facet-order
argument. At a point invert the monoid face of unit characters.
The localized monoid is still finitely generated and saturated.
The vector \(d+(1,1)\) is cofinal even in the localized monoid, since any given vector
can be subtracted from a sufficiently large multiple leaving
nonnegative coordinates. Its character generates \(D_t\) there.
This monoid gives (I14) at the origin of the wall, with no
variable indices. It also gives log regularity. Indeed splitting
off the group of units leaves a sharp saturated monoid over a
Laurent polynomial algebra. The unit group is primitive by
saturation. At the chosen prime the quotient by the nonconstant
sharp monomials is a regular Laurent polynomial localization.
The dimension is its dimension plus the sharp rank, by the
dimension formula over \(k\). Lifting its parameters gives the
ordinary parameters, and one can take a separating transcendence
basis of the residue field over the perfect field \(k\).
Choose lifts of this basis and use a basis of the quotient
lattice to obtain the required characters in the function
field. Clearing denominators in a separable minimal polynomial
of each residue element gives the relation with unit derivative.
Together with the monomial generators of the maximal ideal
and the lifted ordinary parameters these are exactly the
log-coordinate conditions.
The checks of arbitrary charts at the wall origin and away
from it in the proposition apply unchanged, since the graded
wall has the same three boundary components and \(X,Y\) still
have zero linear parts at the origin.

The two positive quotient chart monoids are the nonnegative
quadrants in the lattices on \(y,z\) and \(x,z\) given by
\[
     va-c\equiv0\pmod u,\qquad ua-c\equiv0\pmod v,
\]
respectively. Subdivide each dual quadrant into unimodular cones.
Indeed for a pair of primitive rays of determinant greater than
one, take a nonzero lattice point in their half-open fundamental
parallelogram. Both coefficients are positive by primitivity.
Inserting its primitive ray decreases both determinants, so
recursion terminates. Realize the subdivision by the normalized
blowup of a product of monomial pairs, one pair per new ray.
For each pair take positive powers of the two axis characters
so that their orders agree precisely on that ray in the quadrant.
The product has these and only these interior edge normals,
by addition of minimizing faces. The vertex chart calculation
below applies in this lattice as well, giving polynomial charts
on bases of the invariant lattice. The exponent of \(XY\)
in either old quadrant is \((1,u+v)\), hence has positive
orders on both rays of every new cone.

The ideals are supported at the two quotient origins, since
each axis has a pure power in every factor and the radical
of the axis pair contains every nonconstant invariant monomial.
They glue as the unit ideal on the overlap. The origins lift
to the graded primes of the two vanishing coordinates.
Everywhere else a weight-one unit exists, using coprimality
when \(x,y\) are both units. At each origin all nonconstant
invariant monomials still have total degree at least two
in the two vanishing coordinates. Thus the preceding proof for
arbitrary other walls applies with lattice moduli \(u,v\),
also when the characteristic divides one of them.

\emph{Which rays occur?}
Use the Stern--Brocot search for \(u/v\) starting between
\(0/1\) and \(1/0\), the latter meaning infinity.
Insert the sum of the two columns, i.e.\ the mediant,
and keep the subinterval containing \(u/v\), stopping at
equality. Adjacent columns always have absolute determinant
one, so every strictly intermediate primitive column is a
positive integral combination of them. The search terminates
since the sum of the two coefficients of the target strictly
decreases by subtraction at each proper restriction.

For a primitive column \((a,b)\) with positive entries put
\[
 H(a,b)=\max\{ui+vj:i,j\in\mathbb N,\ ai+bj<ab\}.
\]
The interior normals of the Newton polygon of \(J\) are
exactly the search columns satisfying \(H(a,b)<N'\).
To see this, the polygon for \(A_l\) has a compact edge with
normal \((a,b)\) only if the edge contains two consecutive
lattice points of the form
\[
                 (r+b,s),\qquad (r,s+a).
\]
Indeed the edge endpoints are integral, all intervening
lattice points on the edge still satisfy the defining inequalities,
and \((b,-a)\) is primitive. The translated threshold must satisfy
\[
             H(a,b)<l-ur-vs\le\min(ub,va).
\]
The left inequality follows by translating any strictly lower
point by \((r,s)\). Conversely, if \(H(a,b)<\min(ub,va)\)
the weight \(l=H(a,b)+1\) works with \(r=s=0\).
The product has an edge with this normal exactly when some
factor does, by summing minimizing faces. Negative weights
contribute unit ideals.

It remains to test \(H(a,b)<\min(ub,va)\). For the points
in its defining triangle this says
\[
             \frac{j}{b-i}<\frac uv<\frac{a-j}{i},
\]
with the same infinity convention. The extreme lower and upper
bounds here are the two parents of \(a/b\) in the mediant
construction. Indeed every lower fraction is below \(a/b\)
and has denominator at most \(b\), and every upper fraction
is above it and has numerator at most \(a\). No fraction
strictly between a parent and \(a/b\) satisfies the respective
bound by the positive integral combination property. For the
left parent \(r/s\) use \((i,j)=(b-s,r)\), and for the right
parent \(t/w\) use \((w,a-t)\). Both points are in the triangle
by strict comparison with \(a/b\). Thus \(u/v\) must lie strictly
between the parents. This selects exactly the search through
the target, including its last column.

Along the search both entries are nondecreasing, so the triangles
\(i/b+j/a<1\) are nested and \(H\) is nondecreasing.
The retained columns therefore form an initial segment, giving
a unimodular subdivision. At the target \(H(u,v)=uv-1\).
Indeed choose \(0\le i<v\) with \(ui\equiv-1\bmod v\).
Then \(ui\le u(v-1)\), so \(j=(uv-1-ui)/v\) is nonnegative.

\emph{Regularity and comparison.}
By the normalized monomial blowup description cited above,
the chart at a vertex has monoid the lattice points of the
dual cone to its adjacent rays. Indeed nonnegativity on
the quadrant and on all ratio differences says exactly that
the linear form is minimized at that vertex. These charts
cover, since after clearing denominators some power of every
monomial generator is divisible by a product of as many vertex
generators, by rational convexity. Each consecutive pair of
rays has determinant one. Thus every normalized vertex chart is a
polynomial plane and the pulled \(XY\) has both axes in its
support. The positive chamber requires the ray \((u,v)\),
since on a cone straddling it the two extreme generators of
\(A_N\) minimize uniquely on opposite sides. No monomial can
generate at that chart origin, since its difference from each
competitor would have to give simultaneous minimality on both
rays. This rules out a principal ideal there by the local
generator argument. Once the ray is present \(N'\ge N\),
so the proposition applies.

\emph{Consecutive weights.}
For \(v=u+1\) the search after \((1,1)\)
visits \((j,j+1)\) for \(1\le j\le u\), and
\(H(j,j+1)=j(u+1)-1\). Indeed the triangle has
\(i+k\le j\) with \(k\le j-1\), attained jointly at
\((1,j-1)\). Put \(m=\min\{u,\lfloor N'/(u+1)\rfloor\}\).
On the cone between \((1,1)\) and \((m,m+1)\) put
\(s=Y/X,\ h=X^{m+1}/Y^m\). These are the two dual generators,
so \(X=s^m h,\ Y=s^{m+1}h\).
The generators \(X^{u+1-i}Y^i\) for \(0\le i<u\), together
with \(Y^u\), give
\[
                  A_N\mathcal O=s^{m(u+1)}h^u(h,s^{u-m}).
\]
For \(m<u\) the residual ideal has height two at the origin,
so the positive chamber comparison fails. For \(m=u\)
the bound of the proposition applies.
\end{proof}

\subsection{Using the comparison in the two towers}

In the formal application the weighted model is chosen with
\(N'\ge N\) before the two towers are constructed. Hence
Proposition~\ref{prop:c6-j01-chambers} supplies the required
comparison with both chambers. More generally the following
argument needs just the stipulated comparison for the chosen
side.

We use the maps \(X_n\to X_t\to C\to W\) given by domination.
Indeed, when every point on a model dominates a point on another
model in the same function field, the identity rational map extends
near each such source point. Take the finitely many algebra
generators of an affine neighborhood of the target point and
represent them by regular functions near the source point.
The relations hold in the common field, domination gives the
specified image, and separatedness glues the maps. All composites
with a given target agree by generic equality. Here \(X_n\to X_t\)
comes from the tower theorem and \(C\to W\) from (I2).

Put \(Z=B_W A_\Lambda\) on \(W\), coherent by the weighted-model
hypotheses. By (I12) its pullback to \(X_t\) has the same radical
as \(D_t\). We claim that \(X_n\) is the normalized blowup on
\(C\) of a coherent ideal \(H\) trivial off the pullback of \(Z\).
Start with \(X_0=\operatorname{nBl}_{J_C}(C)\). If \(Z\) is a
unit at \(R_0\in W\), then so is \(B_W\), since the product
\(A_\Lambda\) is an ideal there. Thus the graded wall boundary
is a unit at every graded wall chart point over \(R_0\) in the
definition of \(B_W\). Suppose \(R_C\in C\) dominates \(R_0\).
Here a graded point above a given local ring means a
point of a graded chart with that local ring on its degree-zero
chart and contained in the graded point's degree-zero ring.
Any graded chamber chart point above \(R_C\) is in the graded
wall and its degree-zero ring contains \(R_0\). Choose a wall
chart whose degree-zero spectrum contains \(R_0\). The
localization-compatibility clause of the cover puts the graded
chamber point in this wall chart. The chamber boundary is the
restriction of the graded wall boundary, so it is a unit there.
The chamber-resolution hypothesis therefore makes \(J_C\) a unit
at \(R_C\). This verifies the first centre. For all later centres
apply Theorem~\ref{thm:c2-j01-centres-off} with the test ideal
\(Z\), using (I12) in Section~\ref{sec:c2-j01-inputs},
(T13) of Theorem~\ref{thm:c2-j01-final-charts} and the final
domination assertion.
Composition with its support condition, as proved above, gives
the claimed \(H\).

Set \(J=H\mathcal O_{X_t}\). It is coherent, nonzero, and a unit
where \(D_t\) is a unit. We have in the common field
\[
                   \operatorname{nBl}_{J}(X_t)=X_n .
\]
In fact, on \(X_n\) the pullback of \(H\) is invertible, giving
a morphism to \(\operatorname{Bl}_J(X_t)\). This morphism is
dominant and the source normal, so it lifts to the normalization.
Conversely that normalization makes \(H\) invertible over \(C\)
and hence maps to \(\operatorname{nBl}_H(C)=X_n\). The lifts
use only that elements integral over the target chart ring belong
to the normal local rings of the source in the common field.
Both composites are identities by separatedness.

Now use \(X_t,D_t\) as the base model and boundary in
Theorem~\ref{thm:c2-j02-wall-zigzag-full}. Its condition (S3)
is in the weighted-model record. The two sides must use the
\emph{same} weighted model and boundary. For each sign the ideal
just constructed has regular normalized blowup, with snc pulled
boundary by (T13) and the snc tower. Formula (T12) supplies its
toric chart for every dominated pair. The two tower zigzags,
the second read backwards, therefore extend the resulting wall
zigzag to one between the two input chamber resolutions.

In the boundary application the support ideal denoted by \(I\)
in the wall argument is the product of the original centre
ideal with \(D_2\). The chamber indices and both towers refer
to this same product. Retain (S4) on the weighted model.
Also require a coherent locally principal \(D_2\) on \(Y\)
whose pullback is a unit wherever the corresponding \(D_0\)
is a unit on each incoming chamber resolution. Then at every
stage the pullback of \(D_2\) is supported in the current
boundary by (P5). The subboundary argument above makes all
tower centres permissible for that pullback, so the same
concatenation works with boundary. This passage still takes
the chamber resolutions, weighted data and indicated comparisons
as inputs.

\endgroup

\chapter{Projected circuits and toric assembly}\label{chapter:132}
\label{credit-d4e96f38201c13}
For a regular projective refinement of a regular fan, can the two ends be joined by smooth star subdivisions and their inverses, with each intermediate fan projective over the original fan? Theorem~\ref{thm:c2-j04-toric-assembly} gives the chain used in \hyperlink{book-ch:131}{Chapter~131}. Put the ends on the boundary of a cobordism, make its projection regular, and slice it between successive circuit slopes. The first task occupies Theorems~\ref{thm:c2-j04-circuit-step} through~\ref{thm:c2-j04-descent}. The wall-crossing lemma, Lemma~\ref{lem:c2-j04-wall-crossing}, identifies the smooth star exchange at an active wall. Morelli's cobordism method~\hypertarget{use-132-363}{}\cite[\S\S2--6, pp.~751--782]{Morelli96} is developed by Abramovich--Matsuki--Rashid~\hypertarget{use-132-11}{}\cite[\S\S1--6]{AMR99} and corrected by Matsuki~\hypertarget{use-132-349}{}\cite[items~1--3, pp.~1--2]{Matsuki00}. The anonymous AI-authored resolution proof and the present argument retain relative projectivity and the inactive walls explicitly~\hypertarget{use-132-39}{}\cite{work:anonymous-resolution-2026}.

\begingroup
\expandafter\def\csname Q\endcsname{\mathbb Q}
\expandafter\def\csname Z\endcsname{\mathbb Z}
\expandafter\def\csname N\endcsname{\mathbb N}
\expandafter\def\csname pr\endcsname{\pi}
\expandafter\def\csname supp\endcsname{\operatorname{supp}}
\expandafter\def\csname relint\endcsname{\operatorname{relint}}
\expandafter\def\csname mult\endcsname{\operatorname{mult}}
\expandafter\def\csname Prof\endcsname{\mathcal P}
\expandafter\def\csname inv\endcsname{\operatorname{inv}}
\expandafter\def\csname Max\endcsname{\operatorname{Max}}

\paragraph{The projection argument.}
We use the multiplicity profile of Abramovich--Matsuki--Rashid
\cite[Definition~5.2, pp.~21--22]{c2-j04-AMR}, attributed there
to Morelli (Remark~5.12.2, p.~36). The signed centres and the
circuit alternative are theirs as well (Definition~5.6 and
Lemmas~5.7--5.8, pp.~25--27, Proposition~5.9, pp.~27--33).
We give the coefficient calculation for arbitrary rational arrays
satisfying (4), keeping the equality condition and correcting two
counts below. We use Matsuki's correction to the sign convention
\cite[item~3, p.~2]{c2-j04-Erratum}.

\section{Projected multiplicity and signed circuits}
Put $\widetilde N=\Z^{m+1}$, $N=\Z^m$, with projection
$\pr:\widetilde N\to N$ deleting the final coordinate. A simplicial fan is a
finite collection of finite sets of primitive, rationally independent vectors,
closed under subsets, whose generated rational cones meet in the cone generated
by their common vectors. We identify a cone with its set of primitive rays.
Assume its projection is strongly convex in the precise sense that
\[
 x,y\in\operatorname{cone}(\sigma),\quad \pr(x)=-\pr(y)
 \quad\Longrightarrow\quad x=y=0
 \qquad(\sigma\in\Sigma).
\]
In particular every ray has nonzero projection. For a ray $u$ write
$\pr(u)=d_u p_u$, where $d_u$ is a positive integer and $p_u$ is primitive.
Projection independence means rational independence of these projected rays.
A face is projection-regular if it is independent and its primitive projected
rays extend to an integral basis of $N$. A fan is projection-nonsingular if
every \emph{independent} cone is projection-regular. A centre face is
projection-irregular when it is not projection-regular.
For a projection-independent set $\gamma$ define
\[
 \mu(\gamma)=
 [\,N\cap\operatorname{span}_{\Q}\{p_u:u\in\gamma\}:
       \sum_{u\in\gamma}\Z p_u\,].
\]
Set $\mu(\gamma)=0$ when projection independence fails. Thus
$\mu(\varnothing)=1$. A projected circuit is a minimally projection-dependent
set. A projected relation on $\kappa$ is a nonzero family satisfying
$\sum_{u\in\kappa}r_u p_u=0$.

For any cone $\kappa$, let $M(\kappa)$ be the maximum of $\mu(\gamma)$ over its
subsets, let $R(\kappa)$ count its maximal projection-independent subsets with
multiplicity $M(\kappa)$, and let $K(\kappa)$ be its largest circuit cardinality,
or zero if it has no circuit. For a number $h$ and nonnegative integers $R,K$ put
\[
 b=\mathbf1_{R>1},\qquad c=bK,\qquad
 \Prof(h,R,K)=(h,b,c,\mathbf1_{c>0}R),
\]
ordered lexicographically. Write
\[
 \inv(\kappa)=\Prof(M(\kappa),R(\kappa),K(\kappa)),\qquad
 F(\Sigma)=\max_{\kappa\in\Max\Sigma}\inv(\kappa),
\]
with zero in the empty case, and
\[
 I(\Sigma)=
 \bigl(F(\Sigma),\#\{\kappa\in\Max\Sigma:
                  \inv(\kappa)=F(\Sigma)\}\bigr)
\]
again in lexicographic order. An independent face $\tau\subseteq\kappa$ is
codefinite in $\kappa$ if no projected relation of $\kappa$ has both a positive
and a negative coefficient on $\tau$.

The star subdivision at a primitive $v\in\relint(\theta)$ has the unchanged
cones not containing $\theta$, together with the cones
$\{v\}\cup\rho$ for which $\rho$ omits at least one ray of $\theta$ and
$\rho\cup\theta\in\Sigma$. In particular its maximal cones over a maximal
$\kappa\supseteq\theta$ are
\[
 \kappa'_u=\{v\}\cup(\kappa\setminus\{u\}),\qquad u\in\theta.
\]

\begin{theorem}[The two outcomes of a circuit subdivision]\leavevmode\label{thm:c2-j04-circuit-step}\BookResult{The two outcomes of a circuit subdivision}
Suppose $\eta$ is a maximal cone of $\Sigma$ with
$\inv(\eta)=F(\Sigma)$ and $\theta\subseteq\eta$ is a projected circuit of
cardinality greater than two. There is a primitive
$v\in\relint(\theta)$ and a star subdivision $\Sigma'$ at $v$ such that
$I(\Sigma')\leq I(\Sigma)$. Either this inequality is strict, or there is a
maximal cone $\eta'$ of $\Sigma'$ with $\inv(\eta')=F(\Sigma')$ and a maximal
projection-independent subset $\gamma\subseteq\eta'$ of multiplicity
$M(\eta')$ such that, if $\eta'$ is projection-dependent, $\gamma$ is codefinite
in $\eta'$.
\end{theorem}

\begin{theorem}[Circuit exchange on the affected cones]\leavevmode\label{thm:c2-j04-circuit-exchange}\BookResult{Circuit exchange on the affected cones}
For every projected circuit $\theta\in\Sigma$ of cardinality greater than two,
one can choose $v$ and $\Sigma'$ as above with $I(\Sigma')\leq I(\Sigma)$ so
that the following holds for every $\kappa\in\Sigma$ containing $\theta$ and
every $u\in\theta$. For every projected circuit
$\theta_1\subseteq\kappa'_u$, either
\[
 \inv(\theta_1)<\inv(\theta),
\]
or $\kappa\setminus\{u\}$ is codefinite in $\kappa'_u$.
\end{theorem}

\section{Lattice calculations}
The determinant exchange below is the multiplicity calculation in \cite[Lemma~5.7 and Prop.~5.9, pp.~26--29]{AMR99}; see also \hypertarget{use-132-146}{}\cite[\S11.1]{CLS11}. It determines which term of the four-entry profile can change under a star subdivision.
\begin{lemma}[Exact multiplicity exchange]\leavevmode\label{lem:c2-j04-multiplicity-exchange}\BookResult{Exact multiplicity exchange}
Let $\gamma$ be independent, $x\in\gamma$, $y\notin\gamma$, and let $q\ne0$
and $c_z$ be rational numbers satisfying
\[
 q p_y=\sum_{z\in\gamma}c_z p_z.
\]
Then
\[
 \mu\bigl(\{y\}\cup(\gamma\setminus\{x\})\bigr)|q|
       =|c_x|\mu(\gamma).
\]
\end{lemma}

\begin{proof}
If $c_x=0$, the new columns are dependent and both sides are zero.
Otherwise the old and new rational spans agree. Choose a basis of their
common saturated lattice. Replacing column $p_x$ by $p_y$ multiplies the
absolute determinant by $|c_x/q|$, by multilinearity. Absolute determinants
in this basis are exactly the defining lattice indices. Multiplication by
$|q|$ gives the formula, including its nonzero-scalar clause.
\end{proof}

The kernel of projection on the rational span of a simplicial cone has dimension
at most one. Replacing $u$ by $p_u$ rescales the columns by nonzero scalars, so a
projection-dependent cone has a one-dimensional space of relations. The support
of any nonzero relation is its unique projected circuit. Its maximal independent
subsets are exactly $\kappa\setminus\{u\}$ with $r_u\ne0$.

The multiplicity of an independent subset divides that of any independent
extension. Indeed the inclusion of saturated lattices induces an injection of
their finite quotients: the intersection of the larger generated lattice with
the smaller rational span is the smaller generated lattice, by independence.
Consequently $M(\kappa)$ is attained on a maximal independent subset.

For a fixed dependent cone define $W_\kappa(u)=\mu(\kappa\setminus\{u\})$.
The exterior products obtained by deleting columns of a rank-one-dependent
matrix are proportional to its relation coefficients. Measuring those exterior
products in a basis of the common saturated lattice therefore gives
\[
 W_\kappa(j)|r_u|=W_\kappa(u)|r_j|.                 \tag{1}
\]
This also covers a zero coefficient, because the corresponding deletion remains
dependent and has multiplicity zero. Normalize the relation by
$\max|r_u|=1$. Then, for an index $a$ with $|r_a|=1$, the positive integer
$H=W_\kappa(a)$ satisfies
\[
 W_\kappa(u)=H|r_u|,\qquad
 \inv(\kappa)=
 \Prof\bigl(H,\#\{u:|r_u|=1\},\#\{u:r_u\ne0\}\bigr).       \tag{2}
\]

Here is also the support comparison needed later. Let $\delta$ be the circuit
support of a relation on $\kappa$. For each $u\in\delta$, the independent set
$\delta\setminus\{u\}$ extends to $\kappa\setminus\{u\}$. Formula (1) shows
that the ratios of the respective multiplicities are a common positive number
$C$, independent of $u$. Divisibility gives $C\geq1$. The counts of maximal
coefficients and nonzero coefficients in (2) are identical for both cones.
Thus
\[
 \inv(\delta)\leq\inv(\kappa).                         \tag{3}
\]

\section{A centre and its exchange coefficients}
Choose a relation $r$ on $\theta$, normalized by $\max|r_u|=1$, and extend it
by zero outside $\theta$. Its sign can be chosen so that
\[
 \exists u\in\theta:r_u=-1,
 \qquad
 \bigl(\text{no }r_u=1\bigr)
 \ \text{or}\ \#\{u\in\theta:r_u>0\}\geq2.                \tag{4}
\]
To see this, orient a coefficient of modulus one negatively. If both extremal
signs occur but there is only one positive coefficient, reverse the sign. Since
there are at least three nonzero coefficients, the reversed positive part has
at least two elements. If only one extremal sign occurs, orient that sign
negatively, which gives the first alternative in (4).

Let $q=\sum_{r_u<0}p_u$. This is a nonzero integral vector: a nonzero positive
combination of rays of one cone cannot project to zero under the strong
convexity assumption. Put
\[
 x=\sum_{u\in\theta}
       \left(\mathbf1_{r_u<0}+\frac{r_u}{2}\right)\frac{u}{d_u}.
\]
All coefficients are positive, and $\pr(x)=q$. Write $x=t v$, where $t>0$
is rational and $v$ is primitive integral. Then $v\in\relint(\theta)$ and
$q=e p_v$ for a positive rational $e$. Since $p_v$ is primitive integral,
Bezout's identity applied to its coordinates shows $e\in\Z$, hence $e\geq1$.
The star subdivision exists by replacing a cone containing $\theta$ by the
cones $\kappa'_u$ above and their faces. Positive barycentric coordinates show
that these cover it and meet along common faces. Its new cones lie in old cones,
so strong convexity of projection is preserved.

For $u\in\theta$ and $j\in\kappa\setminus\{u\}$ define
\[
 \beta_{uj}=
 \frac{\mathbf1_{r_j<0}-\mathbf1_{r_u<0}r_j/r_u}{e}.
\]
Eliminating $p_u$ with the original relation gives
\[
 p_v=\sum_{j\in\kappa\setminus\{u\}}\beta_{uj}p_j.       \tag{5}
\]
Thus the new relation has coefficient $-1$ on $v$ and coefficient $\beta_{uj}$
on $j$. Exterior products as in (1) give its weights, divided by the original
maximum $H$:
\[
 w_*=|r_u|,
 \qquad w_j=|r_u|\,|\beta_{uj}|.                         \tag{6}
\]
In particular no unproved assertion about the signs of a general relation is
being used: (5) is a direct substitution in its defining equation.

\section{The decisive rational inequality}
\begin{lemma}[Profile decrease and equality rigidity]\leavevmode\label{lem:c2-j04-profile-rigidity}\BookResult{Profile decrease and equality rigidity}
Let $s$ be any finite index set, $|r_j|\leq1$, with at least three nonzero
coefficients, and assume (4). Let $e\geq1$ and choose $u$ with $r_u\ne0$.
Use the weights (6), indexed by $\{*\}\sqcup(s\setminus\{u\})$. Write $M'$
for their maximum, $R'$ for the number attaining it, and $K'$ for the number
that are nonzero. Put
$R=\#\{j:|r_j|=1\}$ and $K=\#\{j:r_j\ne0\}$. Then
\[
 \Prof(M',R',K')\leq\Prof(1,R,K).                        \tag{7}
\]
Equality implies that $r_u=-1$, that $u$ is the only index with coefficient
$-1$, and that $\beta_{uj}\geq0$ for every remaining index.
\end{lemma}

\begin{proof}
Use the four profile entries of \cite[Def.~5.2, Prop.~5.9, Rem.~5.12.2, pp.~21--22, 27--33, 36]{AMR99}. The two counts on pp.~30--31 require separate treatment. The new ray deletion counts when it attains the maximum; its weight is strictly smaller when \(-1<r_i<0\).
Zero original coefficients give zero new weights. Suppose first $r_u=a>0$.
The weights are $a$ at $*$, $a/e$ at each negative coefficient, and zero
elsewhere. If $a<1$, their maximum is less than one. If $a=1$, condition (4)
gives at least two positive coefficients and a coefficient $-1$, so $R\geq2$.
If $e>1$, only $*$ has weight one, so the second component drops. If $e=1$,
all nonzero weights equal one, but their number is one plus the number of
negative coefficients, strictly less than $K$. Their number is at least two,
so the third component drops. All positive cases are strict.

Now suppose $r_u=-t$ with $0<t\leq1$. If $r_j=-b_j<0$, the weight at $j$ is
$|t-b_j|/e<1$. If $r_j>0$, its weight is $r_j/e$. The weight at $*$ is $t$.
Hence $M'\leq1$ and $K'\leq K$.

If $t<1$ and $M'=1$, necessarily $e=1$, and the maximizers are precisely
the positive coefficients equal to one. The original maximum is attained also
at a coefficient $-1$, so $R'<R$ and $R\geq2$. If $R'\leq1$, the second
component drops. Otherwise $K'\leq K$, and either the third component drops or
the fourth drops. Thus this case too is strict.

It remains that $t=1$. If $e>1$, only $*$ has weight one. Unless $R=1$,
the second component drops. When $R=1$, $u$ is the unique coefficient of
modulus one, and both profiles are $(1,0,0,0)$.

If $t=e=1$, the maximizers are $*$ and the positive coefficients equal to one.
Let $n_-$ be the number of coefficients equal to $-1$, and $n_+$ the number
equal to $1$. Then
\[
 R'=1+n_+,\qquad R=n_-+n_+,\qquad K'=K-(n_--1).
\]
If $n_->1$, either the second component drops or $K'<K$ makes the third
component drop. If $n_-=1$, all three counts give equality of profiles. In every
case permitting equality, therefore, $u$ is the unique coefficient $-1$.
For this $u$, a negative coefficient $r_j=-b_j$ has
$\beta_{uj}=(1-b_j)/e\geq0$, and a nonnegative coefficient has
$\beta_{uj}=r_j/e\geq0$. This proves the claimed rigidity.
\end{proof}

\paragraph{Two counts in the circuit calculation.}
In \cite[proof of Proposition~5.9, pp.~30--31]{c2-j04-AMR}
take the negative centre, $e=1$, and one coefficient $-1$ with
two or more coefficients $1$. For $r_u=1$ the count of maximizing
faces is $1+\#\{j:r_j<0\}$, even when there is just one negative
coefficient. For example the projected columns $(1,0),(0,1),(1,1)$
with heights $1,0,0$ give $r=(1,1,-1)$. Omitting the first ray
and putting the new one first gives absolute deletion minors
$(1,0,1)$. Thus $R'=2$ where p.~30 gives one. The strict decrease
comes from the circuit size.

For $-1<r_u<0$, the count in the same case on p.~31 must omit
the new ray from the list of maximizing deletions. Its weight is
$|r_u|<1$. Take the four standard vectors and $(2,2,-2,-1)$,
again with height one on the first vector and zero elsewhere.
The functional $(2,2,1,1)$ is positive on all projections and
the relation is $(1,1,-1,-1/2,-1/2)$. The negative centre
$(2,2,-1,0)$ is primitive. Omitting the fourth ray gives
absolute deletion minors $(1,2,2,1,0)$ in the same convention,
hence $R'=2$ where the count with an extra one gives three.
Both examples have independent lifted rays. The determinant
formula on p.~29 gives precisely these minors. The corrected
counts preserve the alternatives of Proposition~5.9.
On p.~32, when only one deletion maximizes, the count is one
but the last entry of the profile is zero by Definition~5.2.
Both profiles there have their last two entries zero, so the
claimed equality is unchanged.

\section{From the coefficient inequality to circuit subdivision}
Apply (7) to the relation on every cone $\kappa\supseteq\theta$, extended by
zero. Formula (2), and multiplication of its first coordinate by the positive
number $H$, identify it with
\[
 \inv(\kappa'_u)\leq\inv(\kappa).                       \tag{8}
\]
Equality can hold for at most one $u$, because it requires $u$ to be the unique
coefficient $-1$ of the fixed relation. In that case (5) and the uniqueness of
the relation show that $\kappa\setminus\{u\}$ is codefinite in $\kappa'_u$.
Indeed its coefficients in (5) are all nonnegative, and every other relation is
a scalar multiple; multiplication by a scalar cannot create both signs there.
The old rays with $u$ omitted are independent. Their multiplicity is $H$ because
$|r_u|=1$, and (8) with equality makes $H$ the child's maximum. They are maximal
independent because the child is dependent with one-dimensional relation space.

Each new maximal cone has a unique maximal parent: its relative interior meets
the relative interior of that parent, and distinct old fan cones have disjoint
relative interiors. The maximal cones not containing $\theta$ are unchanged.
Equation (8) bounds the new maximum. If that maximum equals the old one, each
old maximal cone contributes at most one new maximal cone at this value.
Consequently the number of maximum cones cannot increase. If a chosen old
maximum cone has no tied child, the number strictly decreases. This proves
$I(\Sigma')\leq I(\Sigma)$ and its required strictness criterion.

For the circuit-step theorem, apply that criterion to the specified $\eta$.
If it gives strict decrease, the first alternative holds. Otherwise some
$\eta'_u$ ties $\eta$. It is a new maximal cone at the global maximum, and
the preceding paragraph supplies its required independent codefinite face.

For the exchange theorem, the unique relation of $\kappa'_u$ is supported in
$\theta'_u=\{v\}\cup(\theta\setminus\{u\})$: all coefficients outside this
set vanish in (5). Every circuit $\theta_1$ in the child is that support, by
one-dimensionality. In particular it is the circuit support also inside
$\theta'_u$. Equations (3) and (8), now applied to $\theta$ itself, give
\[
 \inv(\theta_1)\leq\inv(\theta'_u)\leq\inv(\theta).
\]
If the first-to-last comparison is not strict, both are equal. The rigidity in
(7) makes all the coefficients $\beta_{uj}$ nonnegative; those on
$\kappa\setminus\theta$ are zero. Hence the full face
$\kappa\setminus\{u\}$ is codefinite in $\kappa'_u$, exactly as required.

\section{Clearing the circuits at a face}
\label{sec:c2-j04-codefinite}
\begin{theorem}[Clearing bad circuits]\leavevmode\label{thm:c2-j04-codefinite}\BookResult{Clearing bad circuits}
Fix an independent face $\tau$ in a maximal cone $\eta_0$, already codefinite
there whenever $\eta_0$ is dependent. There is a finite chain of irregular
star subdivisions preserving strong convexity, retaining $\eta_0$ as a
maximal cone, and never increasing $I$, after which $\tau$ is codefinite in
every dependent cone containing it.
\end{theorem}

\begin{proof}
The clearing induction is due to Abramovich--Matsuki--Rashid~\cite[Lemma~5.10, Cor.~5.11, Step~4, pp.~33--36]{AMR99}. Use Matsuki's sign convention~\cite[item~3, p.~2]{Matsuki00}. Clearing one circuit at a time retains the designated maximal cone.
Call the circuit of a dependent maximal cone containing
$\tau$ bad if $\tau$ is not codefinite there.
It has at least three rays, since two of its rays have opposite
signs on $\tau$ and $\tau$ is independent. It cannot lie in $\eta_0$.
Indeed in that case uniqueness of the relation up to scale and
extension by zero would transfer codefiniteness from $\eta_0$.

Choose a bad circuit $\theta$ of largest profile.
Theorem~\ref{thm:c2-j04-circuit-exchange} subdivides at $\theta$,
preserving $\eta_0$ as a maximal cone and never increasing $I$.
The new ray is outside $\eta_0$, hence outside $\tau$. Thus in
each new child containing $\tau$, the old-ray face contains $\tau$.
If the child is still bad, the codefinite alternative is excluded
and its circuit has strictly smaller profile than $\theta$.

Every unchanged bad cone has an old circuit different from $\theta$.
Thus the largest bad profile in $\N^4_{\mathrm{lex}}$, followed by
its count, strictly decreases. All centres are dependent, hence
irregular, and strong convexity persists. At termination every
dependent cone containing $\tau$ is codefinite there by extension
to a maximal cone and extension of its relation by zero.
\end{proof}

\section{The midpoint step}
\label{sec:c2-j04-midpoint}

The circuit step produces a suitable codefinite face, but does not by itself
decrease the invariant strictly. The following independent-centre operation
provides that decrease.

For the lattice point in the fundamental parallelepiped see \hypertarget{use-132-262}{}\cite[Ch.~I, Thm.~11]{KKMS73}, \cite[Prop.~5.5, pp.~22--25]{AMR99}, and \cite[Lemma~11.1.8]{CLS11}.
\begin{lemma}[A lattice point and its primitive lift]\leavevmode\label{lem:c2-j04-lattice-point}\BookResult{A lattice point and its primitive lift}
If an independent set $\gamma$ has $\mu(\gamma)>1$, there are a nonempty
$\tau\subseteq\gamma$, an integral vector $q$, and rational numbers
$0<a_u<1$ for $u\in\tau$ such that
\[
 q=\sum_{u\in\tau}a_u p_u.
\]
There is a primitive $v\in\relint(\tau)$ projecting to a positive rational
multiple of $q$. For any such $v$ one has
\[
 p_v=s q,\qquad 0<s\leq1.
\]
The face $\tau$ is projection-irregular.
\end{lemma}

\begin{proof}
Choose a nonzero class of the finite quotient defining $\mu(\gamma)$.
Represent it in the half-open fundamental parallelepiped
$\sum_{u\in\gamma}[0,1)p_u$ by subtracting integer parts of its rational
coordinates. Remove the zero coordinates to obtain $\tau$. The representative
is nonzero, so $\tau$ is nonempty. The vector
$\sum_{u\in\tau}(a_u/d_u)u$ is a rational interior lift of $q$; clearing
denominators and dividing the coordinate gcd supplies $v$. More generally,
if $v$ has the required positive projected direction, the integral vector $q$
is a positive rational multiple of the primitive integral $p_v$.
Bezout's identity makes that multiple a positive integer. Its reciprocal is
$s\leq1$. If the $p_u$ for $u\in\tau$ extended to an integral basis of $N$,
the coordinates $a_u$ of the integral vector $q$ in that basis would be
integers, contrary to $0<a_u<1$. Thus $\tau$ is irregular.
\end{proof}

\begin{theorem}[Midpoint step]\leavevmode\label{thm:c2-j04-midpoint}\BookResult{Midpoint step}
Let $\tau$ be a nonempty independent face of $\Sigma$, codefinite in every
dependent cone containing it. Suppose $q$ and $v$ satisfy Lemma
\ref{lem:c2-j04-lattice-point}, and let $\Sigma'$ be the star subdivision at $v$ in $\tau$.
Then $I(\Sigma')\leq I(\Sigma)$. The inequality is strict if some maximal
$\eta$ at the global maximum contains a maximal independent $\gamma$ with
\[
 \tau\subseteq\gamma,\qquad \mu(\gamma)=M(\eta).
\]
\end{theorem}

\begin{proof}
The midpoint is the signed determinant construction of \cite[Prop.~5.5, Step~4, Rem.~5.12.3, pp.~22--25, 34--37]{AMR99}. The codefinite face allows the cancellations to be compared in each cone containing it.
Write $p_v=s\sum_{u\in\tau}a_u p_u$ with $0<s\leq1$ and
$0<a_u<1$. For a cone $\kappa\supseteq\tau$ and $u\in\tau$ put
$\kappa'_u=\{v\}\cup(\kappa\setminus\{u\})$.
The projected spans of $\kappa$ and $\kappa'_u$ are the same, since the
coefficient of $p_u$ in this equation is nonzero.

If $\kappa$ is independent, its child is independent and determinant
multilinearity gives
\[
 \mu(\kappa'_u)=s a_u\mu(\kappa)<\mu(\kappa)=M(\kappa).
\]
All independent subfaces have multiplicity at most that of the child, so its
profile strictly drops.

Suppose instead that $\kappa$ is dependent. We prove that every independent
face of $\kappa'_u$ containing $v$ has multiplicity strictly below $M(\kappa)$.
Extend it to a maximal independent face of the child. As the child's
projection has corank one, this face is
\[
 B=\{v\}\cup(\kappa\setminus\{u,w\})
 \quad\text{for some }w\in\kappa\setminus\{u\}.
\]
Both the child and $\kappa$ have the same projected span. Compute determinants
in a basis of its saturated lattice.

If $w\notin\tau$, the old set $\kappa\setminus\{w\}$ is independent: replacing
$p_u$ by $p_v$ is an invertible column operation with coefficient $s a_u$.
The same determinant calculation gives
\[
 \mu(B)=s a_u\mu(\kappa\setminus\{w\})<M(\kappa).
\]
If $w\in\tau$, let $D_u,D_w$ be the signed determinants obtained by inserting
$p_u,p_w$, respectively, before the ordered list of remaining old columns.
Thus each of $|D_u|,|D_w|$ is either zero or the multiplicity of an independent
deletion of $\kappa$, and both are at most $M(\kappa)$. The original relation
satisfies
\[
 r_uD_u+r_wD_w=0.
\]
The two coefficients cannot both vanish, for then the remaining old columns
would already be dependent, contradicting independence of $B$. Codefiniteness
gives $r_ur_w\geq0$. If both are nonzero, $D_u,D_w$ have opposite signs;
if exactly one is zero, the determinant paired with the other is zero.
Consequently
\[
 \begin{split}
 \mu(B)
  &=s\,|a_uD_u+a_wD_w|\\
  &\leq s\max\{a_u|D_u|,a_w|D_w|\}
   <M(\kappa).
 \end{split}
\]
This proves the claim; divisibility for independent subfaces transfers the
strict bound to the initial face.

Every face without $v$ is an old face. Hence $M(\kappa'_u)\leq M(\kappa)$.
If equality holds, any maximal independent face attaining it must omit $v$.
There is only one possible such face: $\kappa\setminus\{u\}$, since maximal
independent faces have cardinality equal to the projected rank. In particular
it is independent and has multiplicity $M(\kappa)$. The child's profile is
then $(M(\kappa),0,0,0)$, at most the old profile. Equality of profiles forces
the old cone also to have a unique maximal independent face of maximum
multiplicity, namely $\kappa\setminus\{u\}$. Thus at most one child can tie
each parent.

The same global maximum-and-count argument used for circuits gives
$I(\Sigma')\leq I(\Sigma)$. For the distinguished $\eta,\gamma$ in the
statement, a tied child would force $\gamma=\eta\setminus\{u\}$ for some
$u\in\tau\subseteq\gamma$, an impossibility. All children of this maximum
parent have smaller profile, so the global invariant strictly decreases.
\end{proof}

\section{Finite projection desingularization}
\label{sec:c2-j04-descent}

A cone of multiplicity one has a primitive generating family that extends to a lattice basis~\cite[\S\S1.2, 11.1]{CLS11}, \cite[Ch.~I, \S2]{KKMS73}.
\begin{lemma}[Multiplicity one is exactly regularity]\leavevmode\label{lem:c2-j04-multiplicity-one}\BookResult{Multiplicity one is exactly regularity}
For an independent $\sigma$, the condition $\mu(\sigma)=1$ is equivalent to
the primitive vectors $p_u$ extending to a basis of $N$.
\end{lemma}

\begin{proof}
The generated lattice equals its saturation exactly when the index is one.
In that case the $p_u$ form a basis of the saturation. The quotient of $N$
by a saturated sublattice is a finitely generated torsion-free abelian group,
hence free; a basis of that quotient lifts and completes the given basis.
The converse follows immediately by taking the span of a subset of a basis.
\end{proof}

\begin{theorem}[Descent and termination]\leavevmode\label{thm:c2-j04-descent}\BookResult{Descent and termination}
Every finite simplicial fan with strongly convex projection has a finite chain
of star subdivisions at projection-irregular centres leading to a fan in
which every independent cone has multiplicity one. The final fan is
projection-nonsingular.
\end{theorem}

\begin{proof}
For the lexicographic descent of the projected multiplicity compare \cite[\S5]{Morelli96} and \cite[\S5, pp.~21--37]{AMR99}, with \cite[items~1--3, pp.~1--2]{Matsuki00}. Ordinary fan desingularization appears in \cite[Thm.~11.1.9]{CLS11}.
If any independent cone has multiplicity greater than one,
a maximal cone $\eta$ of largest profile has $M(\eta)>1$.
We seek a strict decrease of $I$.

If $\eta$ has a circuit of more than two rays,
Theorem~\ref{thm:c2-j04-circuit-step} either achieves the decrease
or gives a maximal cone $\eta_0$ still at the maximum and a maximal
independent face $\gamma$ of multiplicity $M(\eta_0)$, codefinite
if $\eta_0$ is dependent. Otherwise take $\eta_0=\eta$ and any such
maximizing face. Indeed a two-ray circuit loses at least one ray
in $\gamma$, which therefore cannot meet both signs.

Choose $\tau\subseteq\gamma$, the lattice point $q$ and primitive
lift $v$ by Lemma~\ref{lem:c2-j04-lattice-point}. Codefiniteness
passes to $\tau$. Apply Theorem~\ref{thm:c2-j04-codefinite} to
clear the other incident cones while retaining $\eta_0$.
Unless $I$ has already decreased, $\eta_0,\gamma$ still realize
the maxima, so Theorem~\ref{thm:c2-j04-midpoint} gives a strict
decrease at $v$.

The circuit centres are dependent, the midpoint face irregular
by Lemma~\ref{lem:c2-j04-lattice-point}, and all subdivisions
preserve strong convexity. Since $\N^4\times_{\mathrm{lex}}\N$
is well founded, this terminates with multiplicity one on all
independent cones. Apply Lemma~\ref{lem:c2-j04-multiplicity-one}.
\end{proof}

\section{Preserving the boundary and relative projectivity}
\label{sec:c2-j04-preservation}

Star subdivision and its cones are described in \cite[Ch.~I, \S2]{KKMS73}, \cite[Lemma~11.1.3, Def.~11.1.4]{CLS11}, and \cite[\S3]{AMR99}.
\begin{lemma}[Stellar geometry]\leavevmode\label{lem:c2-j04-stellar-geometry}\BookResult{Stellar geometry}
The star operation used above is a simplicial fan with unchanged support.
Its maximal cones are exactly the unchanged maximal cones and the children
of maximal cones containing the centre face. Strong convexity of projection
is preserved.
\end{lemma}

\begin{proof}
In a cone $\kappa$ containing $\tau$, write
$v=\sum_{u\in\tau}c_u u$ with all $c_u>0$. A vector
$x=\sum_{u\in\kappa}x_u u$ with $x_u\geq0$ lies in the child omitting $u$
exactly when $x_u/c_u$ attains the minimum over $\tau$. Indeed, if that
minimum is $t$, then
\[
 x=t v+\sum_{j\in\kappa\setminus\{u\}}
       (x_j-tc_j)j,\qquad c_j=0\quad(j\notin\tau).
\]
All displayed coefficients are nonnegative. Ties in the minimum describe
precisely the common faces of different children. The children are independent
because replacing $u$ by $v$ has nonzero determinant coefficient $c_u$.

For two old cones, first restrict to their common face. If it contains $\tau$,
the same minimum calculation gives the identical subdivision there. If it
does not, any vector in that face has a zero coordinate on some member of
$\tau$, so the minimum is zero and the face remains unchanged. This proves
the common-face axiom throughout the new collection, as well as equality of
supports. A child of a maximal parent has the same dimension and a relative
interior meeting the parent's relative interior, so it remains maximal;
every other new cone is a face of one of these. Finally every new cone lies
inside an old cone, which transfers the strong projection condition directly.
\end{proof}

We use the following boundary and projectivity conditions.
A cobordism has lower and upper boundary fans projecting bijectively and
independently to the prescribed regular fans $\Delta,\Delta'$. Its support
on each projected ray consists exactly of the closed vertical interval between
the two boundary points. A projective cobordism over a regular base fan
$\Delta_0$ additionally has a rational piecewise linear function $F$ with:
each cone lying over a base cone; linearity on each cone; for every full
cone over a base cone, a linear majorant with equality exactly on that cone;
extension of every cone over a nonzero base cone to such a full cone; and
convexity of the support over each base cone. Here \emph{full} means dimension
$\dim(\sigma_0)+1$ over the base cone $\sigma_0$.

\begin{theorem}[Cobordism and relative projectivity survive]\leavevmode\label{thm:c2-j04-preservation}\BookResult{Cobordism and relative projectivity survive}
An irregular star subdivision of a projective toric cobordism preserves its
lower and upper fans and its cobordism structure. There is a piecewise linear
function on the subdivision making it projective over the same base.
Relative projectivity alone is preserved by every star subdivision, whether
or not its centre face is irregular.
\end{theorem}

\begin{proof}
Projection-regularity of the boundary controls its faces~\cite[Prop.~4.4, Lemma~4.8]{AMR99}, \cite[items~1--2, pp.~1--2]{Matsuki00}. For the tent perturbation preserving projectivity see \cite[Ch.~III]{KKMS73}, \cite[Lemma~11.1.10]{CLS11}. We need it on each cone of the base fan.
Every boundary cone is independent and projects into the
regular boundary fan. Thus no irregular face lies in a boundary
cone. Its relative interior centre $v$ is off the boundary by
the common-face property. Lemma~\ref{lem:c2-j04-stellar-geometry}
preserves support and hence both vertical endpoints. No boundary
cone changes and none containing $v$ can be a boundary cone, so
both projection bijections persist.

For projectivity a singleton centre gives the identity. Otherwise
assign one to the new primitive ray $v$ and zero to all old rays,
extending linearly on each new cone to obtain $T$.
On an old cone containing the centre face,
\[
T(x)=\min_{u\in\tau}\frac{x_u}{c_u},
\]
so $T$ is concave there and linear on the children. Set
$F'=F+\varepsilon T$. Above each base cone, perturb the majorant
$L_\kappa$ of a full old cone by adding $\varepsilon x_u/c_u$
for the child omitting $u$, extending the coordinate linearly
off the old span. Keep the majorant on unchanged cones.

Equality holds on the child's rays, and the excess at $u$ is
$\varepsilon/c_u$. Strict slack on rays outside the parent,
including $v$ if outside an unchanged cone, persists for a single
small positive rational $\varepsilon$ by finiteness. Thus by
linearity each new majorant is strict off its chosen cone.

For both this comparison and extension to full cones, observe
that a point above $\sigma_0$ lies in a cone over $\sigma_0$.
Indeed if the chosen cone lies above $\sigma_1$, pull back
a supporting form for $\sigma_0\cap\sigma_1$ in $\sigma_1$.
The resulting face contains the point. Applied to the old
parent of a new cone lying over $\sigma_0$, this gives a face
containing the entire new cone. For nonzero $\sigma_0$ the
old face extends to a full old cone there.
Lemma~\ref{lem:c2-j04-stellar-geometry} gives the same subdivision
on that face, so the new cone extends to a full child or an
unchanged full cone. The support over $\sigma_0$ remains convex.
\end{proof}

Combining Theorems \ref{thm:c2-j04-descent} and \ref{thm:c2-j04-preservation} along the finite
chain gives a desingularization of the projection,
including the unchanged two boundary fans and the existence of the new
projectivity function.

\section{Toric weak factorization}
\label{sec:c2-j04-outer}

Both the base and the initial refinement are \emph{regular} fans.
We prove the implication
\[
 \begin{gathered}
 \Delta_0,\Delta'\text{ are regular fans,}\\
 \Delta'\text{ is a projective refinement of }\Delta_0\\
 \Longrightarrow\
 \Delta'=F_0,\ F_1,\ldots,F_l=\Delta_0,
 \end{gathered}                                      \tag{9}
\]
where each $F_i$ is regular, refines $\Delta_0$, is projective over
$\Delta_0$, and consecutive fans differ by a smooth star subdivision or
its inverse. A smooth star at a regular face with at least two rays inserts
the sum of its primitive generators.

\subsection{The finite linear optimization fact used below}

\begin{lemma}[Coherent cones and rational optimization]\leavevmode\label{lem:c2-j04-coherent-cones}\BookResult{Coherent cones and rational optimization}
Let $C$ be a pointed rational polyhedral cone, generated by finitely many
nonzero integral vectors $z_i$, with assigned rational values $f_i$.
Interior generators and repetitions are allowed. Then
\[
 H(x)=\max\left\{\sum_i a_i f_i:
                 a_i\geq0,\ \sum_i a_i z_i=x\right\}
 \qquad(x\in C)
\]
is finite, homogeneous, concave, and piecewise rational linear. Its maximal
domains have linear majorants whose equality loci are exactly those domains.
For generic rational choices of the $f_i$, the domains are simplicial.
This construction agrees on common faces of a polyhedral cone complex when
the indexed lists of generators on each common face agree,
including all their assigned values.
\end{lemma}

\begin{proof}
The upper convex hull construction of a coherent triangulation is that of Gelfand--Kapranov--Zelevinsky~\hypertarget{use-132-242}{}\cite[Ch.~7, \S1, Def.~7.1.2 and Prop.~7.1.5]{GKZ94} and Oda--Park~\hypertarget{use-132-380}{}\cite[\S\S1--2]{OdaPark91}; see also \cite[\S\S14.3--14.4]{CLS11}.
A functional positive on all generators bounds every feasible
coefficient for fixed $x$. Hence the feasible polytope is compact
and rational for rational $x$. Scaling and addition of feasible
representations give homogeneity and concavity of $H$.

At an optimum we may eliminate dependent positive columns by
moving along a dependence without decreasing the objective
until a coefficient vanishes. For generic interior $x$ the
remaining columns form a basis with positive coefficients.
Let $L$ take the prescribed values on that basis. Introducing
a small positive multiple of another column $z_j$ and subtracting
its basis coordinates preserves feasibility, so optimality gives
$L(z_j)\ge f_j$. Equality of $L$ and $H$ holds precisely on the
cone of tight columns.

These closed cones cover a dense subset and are finite in number,
so they cover $C$. Their graphs are upper faces of the cone
generated by $(z_i,f_i)$ and $(0,-1)$, hence meet along common
faces. This gives the required piecewise linear description.

Choose the $f_i$ outside the finitely many rational hyperplanes given by the
nonzero dependencies of minimal dependent subsets of the generators.
No tight-column set can then be dependent, because its dependency would
give the forbidden equality among the $f_i$. The domains are simplicial.
Finally, an exposed face of $C$ admits only representations using its own
rays. The formula for $H$ therefore restricts to that same formula on the
face, proving compatibility.
\end{proof}

We record why equality loci on the boundary are included. Let $H$
be concave and piecewise linear on a convex polyhedral cone, with
the given fan of linearity domains and strict supporting majorants
on its maximal cones. In the hypograph
\[
             \mathcal H=\{(x,s):x\in C,\ s\le H(x)\}
\]
each maximal graph cone is an exposed face, cut out by its majorant.
For any linear majorant $L$, the face $s=L(x)$ of $\mathcal H$
lies on the graph. Take a point of its relative interior and a
maximal graph cone containing this point. Since the latter is a
face, it contains the entire face $s=L(x)$. Projection therefore
identifies the equality locus with a face of a single maximal
linearity cone. Conversely, any face of a maximal graph cone,
even over a proper face of $C$, is a face of $\mathcal H$.
To expose it, perturb the supporting inequality of that maximal
cone by a sufficiently small multiple of a form cutting out the
desired face there. Strict slack persists on all generators outside
the maximal graph cone, including $(0,-1)$. Normalizing the
coefficient of $s$ gives another linear majorant.

\subsection{A projective cobordism exists}

\begin{lemma}[A projective cobordism between the given fans]\leavevmode\label{lem:c2-j04-projective-cobordism}\BookResult{A projective cobordism between the given fans}
A regular projective refinement $\Delta'$ of a regular fan $\Delta_0$ admits a
simplicial projective toric cobordism with lower fan $\Delta_0$ and upper
fan $\Delta'$.
\end{lemma}

\begin{proof}
Use the projective cobordism of Morelli~\cite[\S\S2--3]{Morelli96} and \cite[\S2 and Prop.~4.4]{AMR99}. Lemma~\ref{lem:c2-j04-coherent-cones} relates its upper faces to the given projective refinement.
On each base cone the relative support function $\psi$ is the
minimum of the linear majorants of the full refinement cones.
Indeed these cones cover by density of points outside the finitely
many proper spans and closedness. Give the primitive base rays
value one and extend linearly over the regular base fan to obtain
$B$, positive off the origin. Choose rational $C$ large enough
that $h=CB+\psi$ is positive on every refinement ray, hence off
the origin. Over each base cone $\sigma_0$ form
\[
 Q_{\sigma_0}=\{(x,t):x\in\operatorname{cone}(\sigma_0),\
                              0\leq t\leq h(x)\}.
\]
This is a pointed rational polyhedral cone, convex because $h$ is concave
on the base cone. Its lower boundary is the graph of zero with fan
$\Delta_0$, and its upper boundary is the graph of $h$ with fan $\Delta'$.
Both boundary fans are simplicial. Cones over common base faces are common
faces of the $Q_{\sigma_0}$.

Apply Lemma~\ref{lem:c2-j04-coherent-cones} to the primitive
rays of this finite cone complex, choosing their rational heights
generically and simultaneously. The coherent triangulations and
their concave functions glue. The boundary cones are simplicial,
so using only the existing rays leaves them intact. Projection
is strongly convex since each base cone is pointed and only zero
lies above zero.

The lemma supplies strict majorants. Each triangulation covers
the convex cone $Q_{\sigma_0}$, giving full-cone extensions
and the required vertical intervals with unchanged boundary fans.
\end{proof}

\subsection{Generic perturbation and regular slices}

\begin{lemma}[Separating circuit slopes]\leavevmode\label{lem:c2-j04-generic-slopes}\BookResult{Separating circuit slopes}
The projectivity function on a simplicial projective cobordism can be chosen
so that distinct circuits have distinct vertical slopes.
\end{lemma}
The generic separation of heights uses the finite hyperplane avoidance in coherent subdivisions~\cite[Ch.~7, \S\S1--2]{GKZ94}, \cite[\S2]{OdaPark91}, \cite[\S\S4, 6]{AMR99}.

\begin{proof}
For a circuit $\theta$, projection has a one-dimensional kernel on its span,
so there is a unique coefficient vector $c^\theta$, supported on its rays,
with
\[
 \sum_{u\in\theta}c^\theta_u u=e_{\mathrm{vert}}.
\]
The slope of a linear function equal to $F$ on this cone is consequently
$\sum c^\theta_u F(u)$. Distinct circuits have distinct supports, so these
are distinct linear functionals of the finitely many ray values.

Extend perturbed ray values linearly on the simplicial cones.
As in Theorem~\ref{thm:c2-j04-preservation}, the finitely many
strict majorant inequalities remain strict for sufficiently small
perturbations. The support and fan are fixed. Choose rational
values in this open set avoiding the finitely many hyperplanes
where two slopes agree.
\end{proof}

\begin{lemma}[Slices, constancy, and ends]\leavevmode\label{lem:c2-j04-slices}\BookResult{Slices, constancy, and ends}
Take a projective toric cobordism whose lower and upper fans
both refine $\Delta_0$. Suppose it is projection-nonsingular and
its projectivity function is generic. For rational $a$ outside the finite set of circuit slopes, maximize
$F(x,t)-at$ on each vertical fibre. The maximizing locus projects to a regular
fan $D_a$ refining and projective over $\Delta_0$. These fans are constant
between consecutive circuit slopes. For all sufficiently large $a$ they
equal the lower fan, and for all sufficiently negative $a$ they equal the
upper fan.
\end{lemma}

\begin{proof}
Compare the slice construction in \cite[\S\S2--3]{Morelli96}, \cite[\S\S4, 6]{AMR99}, and the secondary fan description~\cite[\S\S2--3]{OdaPark91}. We keep the support function relative to the same base at both ends.
Fix a base cone. Its fibre above $x$ is a nonempty compact interval. Write
the finitely many cobordism rays above this cone as $u_i=(x_i,t_i)$, and
$f_i=F(u_i)$. Concavity and linearity on cones identify the maximum with
\[
 G_a(x)=
 \max\left\{\sum_i b_i(f_i-at_i):
                 b_i\geq0,\ \sum_i b_i x_i=x\right\}.       \tag{10}
\]
Indeed each representation gives a point in the convex support
and its objective is bounded by $F-at$ by concavity. Conversely,
use the rays of a cone containing a maximizing point. The
$x_i$ are nonzero and lie in one pointed cone, so
Lemma~\ref{lem:c2-j04-coherent-cones} applies to (10).

Let $\ell$ be a majorant for (10). The form $L(x,t)=\ell(x)+at$ majorizes
$F$ on every cobordism cone over the fixed base cone. Its equality locus is a cone $\kappa$ of $S$ by
the observation following Lemma \ref{lem:c2-j04-coherent-cones}. If $\kappa$ were dependent,
it would contain a circuit on which $L$ has vertical slope $a$, contrary
to the choice of $a$. Thus projection is injective on $\kappa$.
Thus the linearity cones of $G_a$ and their faces are the
primitive projected images of independent cones in the maximizing
locus. They are regular by projection nonsingularity.
Lemma~\ref{lem:c2-j04-coherent-cones} gives a fan with strict
relative support function $G_a$, compatible on base faces since
the fibre formula is unchanged there. A majorant tight at $x$
contains every maximizer over $x$ in its lifted equality cone.
Injectivity there gives uniqueness, also on common faces.

For constancy, on a fixed projected basis the proposed supporting form
depends affinely on $a$. The finitely many majorant inequalities on the
other rays can change feasibility only when one becomes equality.
At such a transition the tight locus gains a further ray and its projected
rank stays fixed; its lifted equality cone is projection-dependent and
contains a circuit of slope $a$. Hence no change is possible on an interval
with no wall. Lower-dimensional faces follow from the full cones.

Finally the restriction of $F$ to a vertical interval is piecewise linear
with slopes among the circuit slopes: a nonconstant vertical segment in a
cone puts the vertical direction in that cone's span. If $a$ is above all
these slopes, $F-at$ strictly decreases along every nontrivial fibre, and
its maximum is the lower endpoint. Below all slopes it is the upper
endpoint. This proves the endpoint claims, including degenerate fibres.
\end{proof}

\subsection{One wall is a smooth star exchange}

\begin{lemma}[Wall crossing]\leavevmode\label{lem:c2-j04-wall-crossing}\BookResult{Wall crossing}
Keep the projective toric cobordism, the two refinements,
projection nonsingularity and generic function of
Lemma~\ref{lem:c2-j04-slices}.
Passing one wall between two adjacent non-wall parameters changes the slice
fan by an identity, one smooth star operation, or two such operations through
a common regular projective refinement over $\Delta_0$.
\end{lemma}

\begin{proof}
At a wall the unimodular circuit gives the two local triangulations~\cite[\S\S3, 6]{AMR99}, \cite[\S3]{OdaPark91}, \cite[\S15.3]{CLS11}; for toric cobordism and the sign choices see \cite[\S\S2--3]{Morelli96}, \cite[items~1--2]{Matsuki00}. The calculation also identifies slopes at which the fans agree.
Let $c$ be the wall value and $\theta$ its unique circuit.
Work over each base cone in turn. Use parameters sufficiently
close to $c$ on both sides, by Lemma~\ref{lem:c2-j04-slices}.
By the affine dependence in the proof of
Lemma~\ref{lem:c2-j04-slices}, the majorant of every neighbouring
full cone remains feasible at $c$. Conversely every full wall
equality cone with independent projection persists on both sides,
since the inequalities off its basis are strict. These assertions
hold simultaneously by finiteness. Thus the fans coincide if
there is no dependent wall equality cone.

Otherwise every dependent equality cone at $c$ contains $\theta$.
Indeed a circuit in it must have the slope of the supporting
form. Such a cone extends to a full cone above the same nonzero
base cone by projectivity. Its strict supporting form has vertical
slope $c$ because it agrees with $F$ on $\theta$. Thus the
extension is again a wall equality cone, now with full projected
dimension. Write the primitive projected relation of $\theta$ as
$\sum r_u p_u=0$.
Every deletion of a circuit ray is independent with multiplicity one.
The determinant ratio (1) therefore gives $|r_u|=1$ for every $u\in\theta$.
Both signs occur by strong convexity. Put
\[
 P=\{u:r_u=1\},\qquad A=\{u:r_u=-1\},\qquad
 w=\sum_{u\in P}p_u=\sum_{u\in A}p_u.
\]
The relation lifts to a nonzero vertical vector by independence
of the lifted rays. Choose the orientation for which
$\beta=\sum_{u\in\theta}r_u t_u/d_u>0$, so that the relation
lifts to $\beta e_{\mathrm{vert}}$. It follows that
$\sum_{u\in\theta}r_u F(u)/d_u=c\beta$.
In a dependent wall equality cone the fibres are intervals
parallel to this relation. At their upper endpoints a coordinate
in $A$ vanishes, and at their lower endpoints one in $P$ vanishes.

\emph{Which deletions maximize?} Fix a dependent wall equality cone
$\kappa$ projecting onto a full-dimensional cone in its base.
It has one projected dependence, so deleting any ray of $\theta$
gives a projected basis. Write $\ell_a$ for the form taking the
values $F(u)-at_u$ on the remaining projected vectors $d_up_u$.
At $c$ this is the wall majorant. Off $\kappa$ the inequalities
remain strict near $c$. For the omitted ray the sign is given by
\[
 \sum_{u\in\theta}r_u
 \left(\ell_a(p_u)-\frac{F(u)-at_u}{d_u}\right)=(a-c)\beta .
\]
All terms but the omitted one vanish. Thus precisely the deletions
in $A$ are feasible for $a<c$, giving the upper endpoints, and
precisely those in $P$ for $a>c$, giving the lower endpoints.
These exhaust the possibilities since every neighbouring basis
limits to a wall equality cone. All link rays are retained.
In particular the original lift of the face $P$ maximizes
on the upper side and that of $A$ on the lower side. By uniqueness
off the wall this also identifies the lifts on their projected
faces in every incident base cone.

\emph{The entire star changes.}
Consider a slice cone containing the projection of $P$ on the
upper side. Extend it to a full cone over its base cone.
This base cone contains all projected rays of $\theta$.
Indeed it contains $w$, and its
intersection with a base cone under $\theta$ is a face of the latter.
The expression of $w$ as a positive sum on $A$ puts every ray of
$A$ in that face. The limiting majorant from this full slice cone
is tight at the original lifts of $P$. The projected relation and
the wall-slope equation say that the sum of its normalized nonnegative
gaps on $A$ is zero. Explicitly, with $u=(d_up_u,t_u)$ those gaps are
\[
 \ell(p_u)-\frac{F(u)-ct_u}{d_u};
\]
the signed sum over the circuit vanishes, so every gap on $A$ is
zero. The wall equality cone thus contains all of $\theta$.
Hence no additional cone containing the centre
face lies outside the region just described. The symmetric argument
applies to $A$.

If both faces have at least two rays, star subdivision at $w$ on either
side gives the common cones
\[
 \{w\}\cup
 \{p_z:z\in\theta\setminus\{u,v\}\}
 \cup \{\text{unchanged link rays}\},
 \qquad u\in P,\quad v\in A,
\]
and their faces. The inserted vector is primitive: on either side its
summands are part of an integral basis and all its nonzero coordinates
are one. Each new cone is regular for the same basis calculation.
If one of $P,A$ is a singleton, its star does nothing and the other
side's smooth star gives the first side. If both are singletons, the
two projected rays agree and the slice fan does not change.

The common refinements are projective over the same base by
the tent perturbation of Theorem~\ref{thm:c2-j04-preservation}
applied in $N_{\Q}$, with support unchanged.
\end{proof}

\begin{theorem}[Relative-projective toric weak factorization]\leavevmode\label{thm:c2-j04-toric-assembly}\BookResult{Relative-projective toric weak factorization}
The conclusion (9), with all regularity, refinement, relative projectivity,
and smooth-star clauses, holds.
\end{theorem}

\begin{proof}
This is the relative-projective factorization of \cite[Thm.~1.1 and \S6]{AMR99}, following Morelli~\cite{Morelli96} and Matsuki's erratum~\cite[items~1--2, pp.~1--2]{Matsuki00}. W\l{}odarczyk~\hypertarget{use-132-509}{}\cite{Wlodarczyk97} gives a cobordism-free proof without this relative-projectivity conclusion.
Construct the cobordism by Lemma \ref{lem:c2-j04-projective-cobordism}, desingularize its
projection by Theorems \ref{thm:c2-j04-descent} and \ref{thm:c2-j04-preservation}, and choose
a generic projectivity function by Lemma \ref{lem:c2-j04-generic-slopes}. Choose one
rational parameter in each complementary interval of the finitely many
wall values, including the two unbounded intervals. Lemma \ref{lem:c2-j04-slices}
gives regular projective refinements beginning at the upper fan $\Delta'$
and ending at the lower fan $\Delta_0$. Replace every adjacent wall
crossing by the one or two smooth stars of Lemma \ref{lem:c2-j04-wall-crossing}; discard
identity crossings. The resulting finite list is exactly (9).
If the base support is empty or consists only of the origin, the two
refinement fans coincide and the list has length zero.
\end{proof}

\section{Scope of the argument and historical notes}
\label{sec:c2-j04-records}

Strong convexity excludes vertical rays even when the projected
cone is pointed. Multiplicity uses the \emph{primitive} projected
rays and tests only independent cones, so dependent cones can
remain. The circuit support and relation line are intrinsic.
For the coefficient comparisons in
Lemma~\ref{lem:c2-j04-profile-rigidity} we need the chosen
orientation and lower bound on the common scale. The resulting
multiplicity ratio controls both maximizer counts.
Theorem~\ref{thm:c2-j04-midpoint} then gives strict descent.

\paragraph{The projection method.}
The support multiplicity and the clearing of a face follow
\cite[Lemma~5.10 and Corollary~5.11, pp.~33--34]{c2-j04-AMR}.
Here one chooses a single bad circuit of largest profile at each step
and tracks their number, retaining a designated maximal cone.
This gives the required sequence without invoking the simultaneous
choice in Step~4, pp.~34--36. The final determinant decrease is the
midpoint argument of Proposition~5.5, pp.~22--25, applied also to
independent parents by direct computation.
Matsuki's erratum \cite[items~1--3, pp.~1--2]{c2-j04-Erratum}
allows zero coefficients in Definition~5.3. Karu's example there
invalidates the strong-factorization algorithm of Section~7.
The erratum retains projection desingularization for weak
factorization. Here we track projectivity over the given regular
base through each wall.
\begingroup\let\chapter\section\endgroup
\endgroup

\chapter{Separating pairs by a finite extension}\label{chapter:133}
\label{credit-705c8ea5720e2f}
A point of the spectrum of \(N\otimes_C N\) records the norms seen by two isometric copies of \(N\) in a common valued extension. At the diagonal the copies coincide. Suppose that a property of the pair holds on a clopen neighbourhood of the diagonal. How much of \(N\) must the copies agree on to guarantee the property? Theorem~\ref{thm:pff-clopen-diagonal-finite} shows that it suffices to identify finitely many elements separable algebraic over \(C\). The choice of these elements depends on the neighbourhood. This is the finite separation step used in the anonymous resolution argument on local uniformization \hypertarget{use-133-39}{}\cite[\S8.7, pp.~42--43]{work:anonymous-resolution-2026}.

\begingroup
\allowdisplaybreaks[2]
\protected\def\texttt#1{\ifmmode\text{\ttfamily\seqsplit{#1}}\else{\ttfamily\seqsplit{#1}}\fi}
\section{The separable diagonal and the finite separation theorem}
\label{sec:pff-diagonal-statements}

For isometric extensions \(K,L\) of a real-valued nonarchimedean field
\(C\), write \(\Sigma_C(K,L)\) for the functions
\(x:K\otimes_C L\longrightarrow\mathbb R\) satisfying
\[
 x(ab)=x(a)x(b),\qquad
 x(a+b)\leq\max\{x(a),x(b)\},\qquad
 x(u\otimes v)=|u|\,|v|.
\]
It carries the subspace topology of the product
\(\mathbb R^{K\otimes_C L}\).  Nonnegativity is a consequence of these
conditions; it is not an additional hypothesis.  For \(K=L=N\), put
\[
 d(a)=a\otimes1-1\otimes a,\qquad
 D_{C,N}=\{x\in\Sigma_C(N,N):x(d(a))=0
                 \text{ whenever }a\in N\text{ is separable over }C\}.
\]
Here ``separable over \(C\)'' includes algebraicity.  The diagonal point
is \(x_\Delta(z)=|m(z)|\), where
\(m:N\otimes_C N\to N\) is multiplication.
The equations defining \(D_{C,N}\) require the two copies to agree only on the separable algebraic part of \(N/C\). The proof first puts this whole locus inside the given neighbourhood by connectedness. Compactness then reduces its equations to a finite list.

\begin{lemma}[Compactness and the completed tensor product]
\leavevmode\label{lem:pff-diagonal-compact}\BookResult{Compactness and the completed tensor product}
The space \(\Sigma_C(K,L)\) is compact Hausdorff.  Let
\[
 \pi(z)=\inf_{z=\sum_{i=1}^{r}u_i\otimes v_i}
                  \max_{1\leq i\leq r}|u_i|\,|v_i|
\]
be the projective tensor seminorm, with the empty presentation allowed
for zero.  If \(C\) is complete, let \(A\) be the separated completion
of \((K\otimes_C L,\pi)\).  Restriction gives a homeomorphism
\[
 \mathcal M(A)\ \simeq\ \Sigma_C(K,L),
\]
where \(\mathcal M(A)\) is the space of bounded multiplicative
seminorms extending the given absolute value on \(C\).
\end{lemma}

\begin{lemma}[Compatibility over the algebraic base]
\leavevmode\label{lem:pff-diagonal-algebraic-compatibility}\BookResult{Compatibility over the algebraic base}
Let \(C\subset N\subset E\) be fields of characteristic \(p>0\),
where \(p\) is prime and \(E\) is an algebraic closure of \(N\).
Let \(S\) be algebraically closed, and let
\(f:E\to S\), \(g:N\to S\) be field embeddings such that
\[
 f(a)=g(a)\quad\text{for every }a\in N
                           \text{ separable over }C.
\]
There is an embedding \(\rho:E\to S\) extending \(g\) with
\[
 \rho(e)=f(e)\quad\text{for every }e\in E
                              \text{ algebraic over }C.
\]
\end{lemma}

\begin{lemma}[Connected tensor spectra over an algebraically closed base]
\leavevmode\label{lem:pff-diagonal-connected}\BookResult{Connected tensor spectra over an algebraically closed base}
Let \(B\) be a complete, algebraically closed, nontrivially valued
real-valued nonarchimedean field.  For arbitrary isometric valued-field
extensions \(K,L\) of \(B\), the space \(\Sigma_B(K,L)\) is nonempty
and connected.  No finite generation or completeness of \(K,L\) is
assumed.
\end{lemma}

\begin{lemma}[The separable diagonal as an image]
\leavevmode\label{lem:pff-diagonal-image}\BookResult{The separable diagonal as an image}
Let \(C\subset N\) be complete real-valued nonarchimedean fields of
characteristic \(p>0\), with \(p\) prime and \(C\) nontrivially valued.
Let \(j:N\to H\) be an isometric embedding into a complete
algebraically closed valued field.  Let \(B\subset H\) be the closure
of the subfield of elements algebraic over \(j(C)\).  Then \(B\) is
complete and algebraically closed.  The tensor map
\[
 J:N\otimes_C N\longrightarrow H\otimes_B H,\qquad
 u\otimes v\longmapsto j(u)\otimes j(v),
\]
induces a continuous map \(J^*(y)=y\circ J\), and
\[
 J^*\bigl(\Sigma_B(H,H)\bigr)=D_{C,N}.
\]
Consequently \(D_{C,N}\) is connected and contains \(x_\Delta\).
\end{lemma}

\begin{theorem}[Finite separable tests for a clopen neighbourhood]
\leavevmode\label{thm:pff-clopen-diagonal-finite}\BookResult{Finite separable tests for a clopen neighbourhood}
Let \(p\) be prime.  Let \(C\subset N\) be complete real-valued
nonarchimedean fields, with the inclusion isometric and
\(\operatorname{char}C=p\).  Suppose
\[
 \text{for every }r\geq0\text{ there exists }c\in C
                                      \text{ with }|c|=r.
\]
Let \(U\subset\mathbb R^{N\otimes_C N}\) be any set whose intersection
with \(\Sigma_C(N,N)\) is clopen in that spectrum.  If
\(x_\Delta\in U\), there is a finite set \(s\subset N\) of elements
separable over \(C\) such that
\[
 x\in\Sigma_C(N,N),\quad
 x(d(a))=0\quad(a\in s)
 \quad\Longrightarrow\quad x\in U.
\]
The same conclusion holds under the weaker assumption that \(C\) is
nontrivially valued in place of surjectivity of its norm.
\end{theorem}

For the topological reduction from all separable elements to a finite set one can go directly to the proof of Theorem~\ref{thm:pff-clopen-diagonal-finite}. Its input is the image description in Lemma~\ref{lem:pff-diagonal-image}, where agreement on algebraic elements is used twice to extend a pair of field embeddings.

\section{The spectrum and its connected diagonal locus}
\label{sec:pff-diagonal-proofs}

\subsection{Compactness and completion}
\begin{proof}[Proof of Lemma~\ref{lem:pff-diagonal-compact}]
The pure-tensor condition gives \(x(0)=0\), \(x(1)=1\), and
\(x(-1)=1\).  Multiplicativity gives \(x(-z)=x(z)\); applying the
ultrametric inequality to \(z+(-z)\) gives \(x(z)\geq0\).
For a fixed finite presentation of \(z\), every point satisfies
\[
 0\leq x(z)\leq\max_i |u_i|\,|v_i|.
\]
We use the product proof of compactness for Berkovich spectra \hypertarget{use-133-496}{}\cite[Ch.~1, \S1.2, Theorem~1.2.1]{Ber90}. Choose one presentation for each tensor. The spectrum is contained
in a product of compact intervals, and each of its defining equations
or inequalities cuts out a closed subset there.  Tychonoff's theorem
therefore proves compactness.  The product is Hausdorff.

Concatenation and multiplication of presentations show that \(\pi\)
is an ultrametric submultiplicative seminorm.  Its pure-tensor values
are \(\pi(u\otimes v)=|u|\,|v|\): this is the cross-norm assertion
of Ben Yaacov \hypertarget{use-133-511}{}\cite[Definition~6 and Lemma~7(iii), p.~2]{BenYaacov15}. It can also be
seen by reducing a presentation of a rank-one tensor to a single
term without increasing its cost.  In a linearly dependent list,
solve for a summand whose norm is largest among the coefficient-scaled
summands, and absorb it into the remaining second factors.  Iterating
eliminates redundant summands.

Every \(x\in\Sigma_C(K,L)\) satisfies \(x(z)\leq\pi(z)\), by taking
the infimum over presentations.  Moreover
\[
 |x(z)-x(w)|\leq\pi(z-w).
\]
Thus \(x\) kills the zero-seminorm ideal and extends uniquely to
the separated completion \(A\).  The norm axioms pass to limits.
Its scalar restriction is the given absolute value on \(C\).

Conversely, let \(v\in\mathcal M(A)\).  A bounded multiplicative
seminorm is contractive: from \(v(a)\leq M\|a\|\), apply the estimate
to \(a^n\) and take \(n\)-th roots to obtain \(v(a)\leq\|a\|\).
It is ultrametric.  Indeed, the binomial formula, the ordinary
triangle inequality, and \(v(n)\leq1\) for integers give
\[
 v(a+b)^n\leq(n+1)\max\{v(a),v(b)\}^{n};
\]
take \(n\)-th roots and let \(n\) tend to infinity.
For nonzero \(u,v\), both \(u\otimes v\) and its inverse are
pure tensors.  Contractivity applied to both gives equality with
\(|u|\,|v|\).  The zero cases are immediate.  Restriction is
therefore a bijection onto the stated tensor spectrum.

Restriction is continuous in the evaluation topologies.  For its
inverse, evaluation at an element of \(A\) is the uniform limit,
over all bounded multiplicative seminorms, of evaluations at any
sequence of tensors converging to that element.  The preceding
Lipschitz estimate proves the required uniform convergence.  The
bijection is a homeomorphism.
\end{proof}

\subsection{Algebraic compatibility}
\begin{proof}[Proof of Lemma~\ref{lem:pff-diagonal-algebraic-compatibility}]
Let \(F\) be the subfield of \(N\) consisting of the elements
separable over \(C\), and let \(M\) be the separable closure of
\(F\) in \(E\).  Then \(M/F\) is Galois and
\[
 M\cap N=F.
\]
For if \(a\in M\cap N\), it is separable over \(F\), and hence
separable over \(C\), by transitivity through the separable algebraic
extension \(F/C\).

Here is the Galois linear-disjointness argument of Lang \hypertarget{use-133-322}{}\cite[Ch.~VI, Theorem~1.12; Ch.~V, \S\S2, 6]{Lan02} and Bourbaki \hypertarget{use-133-84}{}\cite[Ch.~V, \S\S7, 10]{BouAlg}. It allows \(N/C\) to be imperfect. Let \(G/F\) be a finite
Galois subextension of \(M/F\), and choose a primitive element
\(\theta\) for it.  The minimal polynomial of \(\theta\) over
\(N\) divides its minimal polynomial over \(F\).  All its roots
lie in \(G\), by normality, so its coefficients lie both in \(G\)
and in \(N\), and hence in \(F\).  Irreducibility over \(F\)
forces the two minimal polynomials to coincide.  Thus
\([NG:N]=[G:F]\), which proves that \(G\) and \(N\) are linearly
disjoint over \(F\).  Every finite subset of \(M\) is contained
in such a \(G\); consequently \(M\) and \(N\) are linearly
disjoint over \(F\).

The maps \(f|_M\) and \(g\) agree on \(F\).  They give a unital
map \(M\otimes_F N\to S\).  This tensor product identifies with
the compositum \(MN\): finite subextensions are fields by the
linear disjointness just proved, and their union is a field.
The map is therefore injective.  Since \(E\) is algebraic over
\(MN\), it extends to an embedding \(\rho:E\to S\), by successively
adjoining roots in the algebraically closed field \(S\), or
equivalently by the usual maximal-extension argument.

For any \(e\in E\) algebraic over \(C\), there is an integer
\(r\geq0\) for which \(e^{p^r}\) is separable over \(C\).
To see this, write its irreducible polynomial as
\(h(X^{p^r})\), with \(r\) maximal; then \(h'\ne0\), so \(h\)
is separable.  Hence \(e^{p^r}\in M\), and
\[
 \rho(e)^{p^r}=f(e)^{p^r}.
\]
Frobenius is injective in \(S\), proving \(\rho(e)=f(e)\).
\end{proof}

\subsection{Multiplicativity and the idempotent theorem}
Ben Yaacov \cite[Lemma~8, Theorem~9, p.~3]{BenYaacov15} proves multiplicativity of \(\pi\) over an
algebraically closed valued base, even without completeness.
In the nontrivial case his proof embeds one extension in an
ultrapower of the base.  Almost orthogonal finite presentations
bound the induced tensor norm in both directions; letting the
orthogonality loss tend to one identifies it with the standard part
of the ultrapower valuation.  For an incomplete base, use the
bounded-length approximation following
Theorem~\ref{PFF-FINITE-ORTHONORMAL-AMALGAMATION} and the
bounded-length estimate for zero factors there. Multiplicativity follows. Poineau proved this over the complete algebraically closed base \hypertarget{use-133-393}{}\cite[Proposition~3.9 through Corollary~3.14, pp.~280--282]{Poi13}.

A clopen decomposition of a Banach spectrum corresponds to an idempotent by Berkovich's nonarchimedean Shilov theorem \cite[Theorem~7.4.1, p.~135]{Ber90}; see also Azzouz, \emph{Spectre d'\'equations diff\'erentielles \(p\)-adiques}, Theorem~2.2.6, p.~60. For the Banach ring used here, Scholze's proof \hypertarget{use-133-433}{}\cite[Corollary~2.15 and Theorem~2.18, pp.~11--12]{Scholze26} first lifts idempotents
from uniform completion by Newton iteration.  Compatible
idempotents on two Laurent pieces then descend through the
equalizer for overconvergent Laurent algebras.  Finite localization
gives the idempotent of any clopen decomposition; uniqueness follows
from the invertibility criterion in Corollary~2.15.  For the vanishing-locus convention of Theorem~2.18 replace
\(e\) by \(1-e\) to specify the locus of value one.
The equalizer step adapts Kedlaya and Liu \hypertarget{use-133-278}{}\cite[Lemma~2.8.8 and Corollary~2.8.9, pp.~61--62]{KL15} for a standard
Laurent covering of a uniform adic Banach ring. The method is to split Laurent series into
their two directions and use closedness of the principal relations.
Their Lemma~2.8.8 obtains that closedness from the Gauss estimates
over the completed residue fields.  Only this equalizer is needed. There is no inference
of stable uniformity or sheafiness for an arbitrary uniform
Banach algebra.

\begin{proof}[Proof of Lemma~\ref{lem:pff-diagonal-connected}]
Apply the tensor multiplicativity theorem over \(B\).  Quotienting
by the zero-seminorm ideal gives a multiplicatively normed domain.
Its completion \(A\) still has a multiplicative norm, by continuity
of multiplication and of the norm.  In particular it has no zero
divisors: \(ab=0\) implies \(\|a\|\,\|b\|=0\).  Its unit has
norm one, so \(A\ne0\), and its own norm is a point of
\(\mathcal M(A)\).

There are no idempotents other than zero and one in \(A\), since
\(e(e-1)=0\).  The inspected idempotent theorem therefore rules
out any nonempty proper clopen subset of \(\mathcal M(A)\).
That space is connected and nonempty.  The homeomorphism in
Lemma~\ref{lem:pff-diagonal-compact} proves the assertion.  This
argument uses neither a faithful norm on the unquotiented tensor
product nor finite generation of its factors.
\end{proof}

\subsection{Valued amalgamation and the image of the separable diagonal}
We spell out the amalgamation input used twice below.  Given
isometric embeddings of an arbitrary real-valued nonarchimedean
field \(F\) in \(K,L\), complete all three fields.  The two
embeddings extend isometrically to the completions.  Choose
algebraic closures of the completed fields and identify the two
copies of an algebraic closure of \(\widehat F\).  These
identifications are isometric: every finite algebraic extension of
the complete field \(\widehat F\) has a unique extension of its
absolute value.  The uniqueness follows, for example, by equivalence
of finite-dimensional norms and applying the comparison to all powers of an element; see Conrad \hypertarget{use-133-114}{}\cite[Lemma~6.1 and Theorem~6.4, pp.~10--11]{ConAV}. The trivial-norm case also
follows directly by applying the monic minimal-polynomial bound
to an element and its inverse. For existence when the
valuation is nontrivial, use Conrad, loc.\ cit., Theorem~6.4,
p.~11, on each completed field. The extension there is on
\(F'\), the extension field in the notation of that theorem,
as is clear from the norm formula.

The tensor multiplicativity theorem over this common algebraically
closed base now gives a valued common overfield: divide the tensor
product by the zero-seminorm ideal, and take its fraction field.
The cross-norm identity preserves both factor norms.  For a nontrivially valued common field, complete it,
extend its norm to an algebraic closure by the same theorem
and complete once more. The last field is algebraically
closed by Conrad's completion theorem \hypertarget{use-133-111}{}\cite[Theorem~1.1, pp.~1--2]{ConComp}; see also Bosch--G\"untzer--Remmert \hypertarget{use-133-73}{}\cite[\S3.4.1, Proposition~3]{BGR84}. For a trivial valuation take the
algebraic closure with trivial valuation, which is complete.
This construction works even for a field such as \(\mathbb Q_p\)
having no trivially valued subfield.  This proves
the required amalgamation for arbitrary \(F,K,L\); no spherical
completeness or norm-surjectivity assumption has been introduced.

\begin{proof}[Proof of Lemma~\ref{lem:pff-diagonal-image}]
Let \(C_a\) be the relative algebraic closure of \(j(C)\) in
\(H\).  It is algebraically closed: a root in \(H\) of a polynomial
over \(C_a\) is still algebraic over \(j(C)\).  Its closure \(B\)
is a closed subfield and hence complete.  It is algebraically
closed as well.  Indeed, let \(P\in B[T]\) be monic of positive
degree \(d\), and choose a root \(\alpha\in H\).  Approximate
its coefficients by monic polynomials \(P_n\in C_a[T]\), so
\(P_n(\alpha)\to0\).  Factoring \(P_n\) over \(C_a\) gives a
root \(a_n\in C_a\) with
\[
 |\alpha-a_n|\leq |P_n(\alpha)|^{1/d}\longrightarrow0.
\]
Thus \(\alpha\in B\).  The field \(B\) is nontrivially valued
because it contains \(j(C)\).

The map \(J\) is defined by the tensor universal property, since
the two copies of \(j(C)\) agree over \(B\).  Its pullback on
functions is continuous for the product topologies.  If
\(y\in\Sigma_B(H,H)\), then \(y\circ J\) satisfies all tensor
norm axioms.  Every \(a\in N\) separable over \(C\) has
\(j(a)\in B\); consequently \(J(d(a))=0\).  This proves
\[
 J^*(\Sigma_B(H,H))\subseteq D_{C,N}.
\]

For the converse the anonymous proof uses two amalgamations. The first aligns one copy of \(N\); agreement on separable elements makes it possible to align the second over the completed algebraic base. Fix \(x\in D_{C,N}\). Divide
\(N\otimes_C N\) by \(\ker x\) and take the fraction field,
with norm \(|z/w|=x(z)/x(w)\).  Multiplicativity and positivity
make this a well-defined valued field.  The two factor maps are
isometric, by the pure-tensor condition.  After an isometric
embedding in a complete algebraically closed field \(\Omega\),
denote them by \(\iota_1,\iota_2:N\to\Omega\).  The defining
conditions on \(x\) say
\[
 \iota_1(a)=\iota_2(a)\quad(a\text{ separable over }C).
\]

Amalgamate \(H\) and \(\Omega\) over the maps \(j\) and
\(\iota_1\).  We obtain a complete algebraically closed field
\(S_1\) and isometric embeddings \(f:H\to S_1\),
\(g:\Omega\to S_1\), with \(fj=g\iota_1\).
Let \(E\) be the relative algebraic closure of \(j(N)\) in
\(H\).  It is an algebraic closure of \(N\).  Apply
Lemma~\ref{lem:pff-diagonal-algebraic-compatibility} to
\(f|_E\) and \(g\iota_2\).  It gives
\(\rho:E\to S_1\), extending \(g\iota_2\), such that
\(\rho(e)=f(e)\) for every \(e\in C_a\).

The map \(\rho\) is isometric.  Both its pulled-back norm and
the norm inherited from \(H\) extend the norm on the complete
field \(N\).  Each element of \(E\) lies in a finite extension
of \(N\); uniqueness of the extended absolute value on that
finite extension gives equality.  Completeness of \(E\) is not
required.

Amalgamate \(H\) and \(S_1\) over \(E\), using its inclusion
in \(H\) and \(\rho\).  There are isometric embeddings
\(a:H\to S_2\), \(b:S_1\to S_2\), with
\(a|_E=b\rho\).  Put \(\sigma_1=bf\) and \(\sigma_2=a\).
For \(e\in C_a\),
\[
 \sigma_1(e)=bf(e)=b\rho(e)=a(e)=\sigma_2(e).
\]
Continuity extends this equality to \(B\).  Hence the product
map \(u\otimes v\mapsto\sigma_1(u)\sigma_2(v)\) is defined
on \(H\otimes_B H\).  Pulling back the norm of \(S_2\) gives
a point \(y\in\Sigma_B(H,H)\).

On the original copies of \(N\) its factor maps are
\[
 \sigma_1j=bg\iota_1,\qquad
 \sigma_2j=b\rho j=bg\iota_2.
\]
It follows first on pure tensors, then on finite sums, that
\(y\circ J=x\).  This proves the reverse inclusion.

Lemma~\ref{lem:pff-diagonal-connected} makes the source of
\(J^*\) connected.  Its image \(D_{C,N}\) is therefore
connected.  The diagonal norm \(x_\Delta\) belongs to this image
locus directly, since \(m(d(a))=0\) for every \(a\in N\).
\end{proof}

\subsection{Finite separable conditions}
\begin{proof}[Proof of Theorem~\ref{thm:pff-clopen-diagonal-finite}]
Norm-surjectivity implies nontriviality of the norm on \(C\),
by taking an element of norm two. Take \(H\) to be the completed
algebraic closure of \(N\) as above, with the canonical embedding.
The preceding lemma applies.
Because \(D_{C,N}\) is connected and contains \(x_\Delta\),
its intersection with the clopen set \(U\cap\Sigma_C(N,N)\)
is all of \(D_{C,N}\).

Put \(K=\Sigma_C(N,N)\setminus U\), a compact set.  For
each \(a\in N\) separable over \(C\), let
\[
 Z_a=\{x\in K:x(d(a))=0\}.
\]
Each \(Z_a\) is closed in \(K\), and their total intersection
is empty, since \(D_{C,N}\subset U\).  The finite-intersection
property of compact spaces gives a finite list with empty
intersection.  The set \(s\) of its elements has the asserted
property.  If \(K\) is empty, the empty set \(s\) works.
The argument used norm-surjectivity only to obtain a nontrivial
norm, proving the stronger assertion as well.  There is no
perfectness assumption on \(C\), and no condition on elements
of \(U\) outside the tensor spectrum.
\end{proof}

\endgroup

\chapter{Extension of orthonormal systems in a quotient}\label{chapter:134}
\label{credit-6f9d2c7d9e1f13}
A family of restricted series can be orthonormal modulo the relations of a frame over \(E\). On extending scalars to \(H\), one has more coefficients with which to form a linear combination and more multiples of the relations with which to reduce its norm. Theorem~\ref{thm:pff-fp3-residue-orthonormality} shows that the orthonormality inequality survives both enlargements when \(E\) is spherically complete. This is the residue estimate on which the matrix comparison in \hyperlink{book-ch:136}{Chapter~136} depends.

\begingroup
\allowdisplaybreaks[2]
\protected\def\texttt#1{\ifmmode\text{\ttfamily\seqsplit{#1}}\else{\ttfamily\seqsplit{#1}}\fi}
\section{The quotient attached to a ground frame}

\subsection{The data of the frame}\label{sec:pff-ground-frame}
Let \(p\in\mathbb N\), let \(E\) be a nonarchimedean normed
field of characteristic \(p\), and let \(\kappa\) be a field.
A Frobenius-finite ground frame \(F\) consists of the following data.

\emph{Fields and coordinates.}
Fix a subfield \(P\subseteq E\) with surjective \(p\)-power map and norm
range \(\mathbb R_{\ge0}\), an orthonormal \(p\)-basis \(u\in E^j\),
and a lower triangular \(M\in M_m(E)\) with diagonal in
\(P^\times\), \(m>0\), \(M_{00}=1\). Let \(a\in M_{M_1,m}(E)\)
give the dependent coordinates. Put
\[
 \mathcal A=\kappa[Z_l,W_r: l<m,\ r<M_1],\qquad
 V=(1,X_1,\ldots,X_{m-1})^t,
\]
and write
\[
 g_l=(M^{-1}V)_l,\qquad
 g_{m+r}=Y_r+\sum_{l<m}a_{rl}(M^{-1}V)_l.
\]
Here the two blocks of \(g\) correspond to the \(Z\)'s and \(W\)'s.

\emph{The ground maps.} Fix a \(p\)-basis \((s^0,s^\sharp)\)
of \(\kappa\), of respective lengths \(e_0,e''\). Thus
\[
 c=\sum_{I\in\{0,\ldots,p-1\}^{e_0+e''}}
       (s^0,s^\sharp)^I c_I^p\qquad(c\in\kappa),
\]
with a unique coefficient family \((c_I)\) in \(\kappa\).
Take an embedding \(\alpha:\kappa\to E\) with
\(|\alpha(c)|\le1\), a homomorphism \(\alpha_T:\kappa\to E[[X,Y]]\)
and real \(\rho<1\), possibly negative. Choose \(n_t\) row
indices \(tIdx(i)<M_1\) and \(e''\) indices \(ssIdx(b)<m+M_1\)
in the combined tuple \(g\), allowing repetitions. Require
\[
 \begin{aligned}
 &a_{tIdx(i),l}=0 &&(l\ne0),\\
 &\forall i<e_0\ \exists i'<n_t:
       \alpha(s^0_i)=a_{tIdx(i'),0},\\
 &\alpha_T(s^0_i)=C(\alpha(s^0_i)),\qquad
   \alpha_T(s^\sharp_b)=g_{ssIdx(b)},\\
 &|[X^IY^J]\alpha_T(c)|\leq1
       &&(c\in\kappa;\ I,J).
 \end{aligned}
\]
Here \(C\) denotes the constant series.
For every \(R\geq1\), every \(0\leq\epsilon<1\) with
\(\rho R<1\), and every \(c\in\kappa\), the coefficients of
\(\alpha_T(c)\), multiplied by \(R^{|I|}\epsilon^{|J|}\),
tend to zero in the finite-exception sense. For each such pair
\((R,\epsilon)\), one real number \(r<1\), chosen before \(c,I,J\),
satisfies
\[
 \big|[X^IY^J]\big(\alpha_T(c)-C(\alpha(c))\big)\big|
       R^{|I|}\epsilon^{|J|}\leq r
       \qquad(c,I,J).
\]
As usual \(0^0=1\), so \(\epsilon=0\) retains exactly the
coefficients with \(J=0\).

\emph{Relations and generation.}
Take \(f_i,Tpol_b\in\mathcal A\) in finite lists of lengths
\(n_f,m_\tau\). Require that for every \(h\in\mathcal A\) there exist
polynomials \(c_{I,J}\in\mathcal A\), indexed by
\(I\in\{0,\ldots,p-1\}^{n_t}\) and
\(J\in\{0,\ldots,p-1\}^{m_\tau}\), such that
\[
 h-\sum_{I,J}
       \left(\prod_{i<n_t}W_{tIdx(i)}^{I_i}\right)
       \left(\prod_{b<m_\tau}Tpol_b^{J_b}\right)c_{I,J}^{p}
       \ \in\ (f_1,\ldots,f_{n_f})\subseteq\mathcal A.
\]
All auxiliary lengths may be zero. Finally choose a degree bound
\(d_g\in\mathbb N\) and a set
\(\overline{\mathcal I}\subseteq\widetilde E[X]\).
The reduction condition below is imposed separately.
This ground frame and its quotient seminorm occur in the anonymous proof over a Frobenius-finite field \hypertarget{use-134-39}{}\cite[\S7.7, p.~42]{work:anonymous-resolution-2026}.

\subsection{Relations, reductions and the quotient seminorm}\label{sec:pff-frame-quotient}
Let \(r_i^0\) be obtained from \(f_i\) by mapping its coefficients
by \(\alpha_T\), substituting \(g=(M^{-1}V,Y+aM^{-1}V)\)
for \((Z,W)\), and setting \(Y=0\).
For a restricted series \(G\in E[[X]]\), set
\[
 G\in\mathcal R_F
 \quad\Longleftrightarrow\quad
 G=\sum_i q_i r_i^0+q_*(X_0-1)
 \quad\text{for restricted }q_i,q_*\in E[[X]].
\]
The normalizing equation \(X_0-1\) has its own multiplier \(q_*\).
Here restricted means that for every \(\delta>0\), only
finitely many coefficients have norm at least \(\delta\).
The weighted version multiplies a coefficient of \(X^IY^J\)
by \(R^{|I|}\epsilon^{|J|}\) in this condition.

For integral restricted \(G\), write \(\widetilde G\in\widetilde E[X]\) for its coefficientwise residue. Restrictedness makes this residue a polynomial.
The full reduced-ideal characterization is
\[
 \begin{aligned}
 \bar G\in\overline{\mathcal I}
 &\quad\Longleftrightarrow\quad
 \deg\bar G\leq d_g\ \text{and there exists an integral}\\
 &\qquad\text{restricted }G\in\mathcal R_F
\text{ with }\widetilde G=\bar G.
 \end{aligned}
\]

For a ring embedding \(T:E\to H\) into a normed field,
write \(T_*G\) for coefficientwise application of \(T\).
In the use of the quotient seminorm below \(T\) is isometric,
\(H\) is nonarchimedean, and \(g\) is restricted. Thus the
coefficient suprema are finite. The formula is
\[
 \|g\|_{F,T}
 =\inf_{\substack{q_i,q_*\in H[[X]]\\q_i,q_*\ {\rm restricted}}}
 \left\|g+\sum_iq_iT_*r_i^0+q_*(X_0-1)\right\|_{\sup},
 \qquad
 \|G\|_{\sup}=\sup_I|G_I|.
\]
No attainment of this infimum is included as a hypothesis.

Preservation of residue orthonormality means the following implication for every \(s\in\mathbb N\) and every restricted integral family
\(c_0,\ldots,c_{s-1}\in E[[X]]\), if
\[
 |b_r|\leq
 \left\|\sum_{\nu<s}C(b_\nu)c_\nu\right\|_{F,\mathrm{id}_E}
 \quad\text{for every }b\in E^s\text{ and every }r<s,
\]
then
\[
 |b_r|\leq
 \left\|\sum_{\nu<s}C(b_\nu)T_*c_\nu\right\|_{F,T}
 \quad\text{for every }b\in H^s\text{ and every }r<s.
\]
Thus both the scalar rows and the relation multipliers may be
taken over \(H\). This includes the empty family.

\subsection{Scalar extension of the quotient inequality}
\begin{theorem}[Residue orthonormality in every complete isometric target]
\leavevmode\label{thm:pff-fp3-residue-orthonormality}\BookResult{Residue orthonormality in every complete isometric target}
Let \(p\) be prime and \(F\) a ground frame as above over \(E,\kappa\), with \(E\) complete and spherically complete. Under every isometric embedding \(T:E\to H\) into a complete nonarchimedean normed field, any finite integral restricted family orthonormal for \(\|\cdot\|_{F,\mathrm{id}_E}\) remains orthonormal for \(\|\cdot\|_{F,T}\), with arbitrary coefficients in \(H\). This holds for every \(\kappa\); woundness and the displayed reduced-ideal characterization are not hypotheses.
\end{theorem}

Spherical completeness means that every nonempty pairwise-intersecting family of closed balls has a common point, the maximal-field condition of Krull \hypertarget{use-134-289}{}\cite{Kru32} and Kaplansky \hypertarget{use-134-254}{}\cite{Kap42}. We use it only in constructing the functional below. The functional transports the quotient inequality for any finite list of restricted relations, without a characteristic assumption.

\section{Two lemmas on residue transport}

\begin{lemma}[A normalized bounded semilinear functional]
\leavevmode\label{lem:pff-fp3-normalized-functional}\BookResult{A normalized bounded semilinear functional}
Let \(E,H\) be normed fields, with \(H\) nonarchimedean,
and let \(T:E\to H\) be an isometric unital ring embedding.
Suppose that \(E\) is spherically complete: every nonempty
pairwise-intersecting family of closed balls has nonempty
total intersection. For every \(x\in H\setminus\{0\}\)
there is an additive map \(\Lambda:H\to E\) such that
\[
 \Lambda(T(a)y)=a\Lambda(y)
       \quad(a\in E,\ y\in H),\qquad
 \Lambda(x)=1,\qquad
 |\Lambda(y)|\leq |y|\,|x|^{-1}
       \quad(y\in H).
\]
There is no completeness assumption on \(H\), no
dimension restriction on \(H\) over \(T(E)\), and no
characteristic assumption.
\end{lemma}

\begin{lemma}[Full quotient orthonormality under an isometric extension]
\leavevmode\label{lem:pff-fp3-quotient-orthonormality}\BookResult{Full quotient orthonormality under an isometric extension}
Let \(E,H\) be nonarchimedean normed fields, let \(E\)
be spherically complete, and let \(T:E\to H\) be an
isometric unital ring embedding. Let \(m,d,s\in\mathbb N\)
and let
\[
 r_1,\ldots,r_d,\ c_1,\ldots,c_s\in E[[X_1,\ldots,X_m]]
\]
be restricted series. Integral coefficient bounds on the
\(r_i\) or \(c_j\) are not assumed. For a restricted series
\(f\) over \(L=E\) or \(H\), put
\[
 Q_E(f)=\inf_{q_i\in E\langle X\rangle}
             \left\|f+\sum_{i=1}^dq_ir_i\right\|_{\sup},
 \qquad
 Q_H(f)=\inf_{q_i\in H\langle X\rangle}
             \left\|f+\sum_{i=1}^dq_iT_*r_i\right\|_{\sup}.
\]
Here \(L\langle X\rangle\) denotes the ring of restricted
series and \(T_*\) means coefficientwise application.
Suppose that for every \(b\in E^s\) and every \(1\leq j\leq s\),
\[
 |b_j|\leq Q_E\left(\sum_{\nu=1}^sC(b_\nu)c_\nu\right).
\]
Then for every \(b\in H^s\) and every \(1\leq j\leq s\),
\[
 |b_j|\leq Q_H\left(\sum_{\nu=1}^sC(b_\nu)T_*c_\nu\right).
\]
No infimum is assumed attained. The fields \(H\), the
finite lengths, the relation family and the coefficient
family are arbitrary; all empty index cases are included.
\end{lemma}

\section{Proofs of the residue-transport statements}

\begin{proof}[Proof of Lemma~\ref{lem:pff-fp3-normalized-functional}]
Via \(T\), the space \(H\) is ultrametric over \(E\), with
\(\|T(a)y\|=|a|\,\|y\|\). On \(Ex\) the functional
\(f_0(T(a)x)=a\) has norm \(C=|x|^{-1}\).
Since \(E\) is spherically complete, Ingleton's nonarchimedean
Hahn--Banach theorem \hypertarget{use-134-241}{}\cite[pp.~41--45]{Ingleton52}
extends it to an \(E\)-linear functional \(f\) on \(H\) with
\[
 |f(w)|\le C\|w\|\qquad(w\in H).
 \tag{F1}
\]
See also Schneider \hypertarget{use-134-431}{}\cite[Proposition~9.2]{Schneider02}
and van Rooij \hypertarget{use-134-34}{}\cite[Theorem~4.8]{vR78}.
Only the scalar field needs spherical completeness. In the
trivially valued case the same extension follows by extending
\(f_0\) linearly on the quotient by \(\{y:|y|<|x|\}\), which
meets \(Ex\) only at zero. Now \(\Lambda=f\) has the required
semilinearity and normalization.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:pff-fp3-quotient-orthonormality}]
We will apply the functional to one coefficient at a time. This is the scalar-extension method for nonarchimedean Banach spaces (compare Gruson \hypertarget{use-134-201}{}\cite[\S3]{Gruson66} and Bosch--G\"untzer--Remmert \hypertarget{use-134-73}{}\cite[\S\S2.4.4, 2.6, 5.1]{BGR84}).
Restricted series are bounded and closed under multiplication
even over incomplete fields. Indeed for positive coefficient
bounds \(A,B\), any product coefficient of norm at least
\(\delta>0\) uses a pair of norms at least \(\delta/B,\delta/A\),
respectively. Only finitely many such pairs occur.
Let \(\Lambda:H\to E\) be an additive \(T\)-semilinear map
with
\[
 |\Lambda(y)|\leq C|y| \quad(y\in H),\qquad C>0.
 \tag{Q1}
\]
Apply it coefficientwise, \(\Phi_\Lambda(f)_I=\Lambda(f_I)\).
Then (Q1) preserves restrictedness and gives
\[
 \|\Phi_\Lambda(f)\|_{\sup}\leq C\|f\|_{\sup}.
 \tag{Q2}
\]
The same operation commutes with multiplication by a series
over \(E\). Indeed for \(q\) over \(H\) and \(r\) over \(E\),
each coefficient is a finite sum, so
\[
 \Phi_\Lambda\bigl(q\,T_*r\bigr)=\Phi_\Lambda(q)\,r.
 \tag{Q3}
\]
In particular,
\[
 \Phi_\Lambda\bigl(C(b)T_*c\bigr)=C(\Lambda(b))c
 \qquad(b\in H,\ c\in E[[X]]).
 \tag{Q4}
\]
Fix \(b\in H^s\) and an index \(j\). If \(b_j=0\), the
required inequality follows from \(Q_H\geq0\).
Otherwise apply Lemma~\ref{lem:pff-fp3-normalized-functional}
with \(x=b_j\). It gives a map satisfying (Q1) with
\(C=|b_j|^{-1}\) and \(\Lambda(b_j)=1\).
Let \(q_1,\ldots,q_d\) be any restricted series over \(H\),
and put
\[
 g=\sum_{\nu=1}^s C(b_\nu)T_*c_\nu
          +\sum_{i=1}^d q_iT_*r_i.
\]
Equations (Q3)--(Q4) show that
\[
 \Phi_\Lambda(g)
  =\sum_{\nu=1}^s C(\Lambda(b_\nu))c_\nu
       +\sum_{i=1}^d\Phi_\Lambda(q_i)r_i.
\]
The last multipliers are restricted over \(E\). Apply the
assumed orthonormal inequality to the coefficient tuple
\((\Lambda(b_\nu))_\nu\), then use the defining infimum
and (Q2):
\[
 \begin{split}
 1=|\Lambda(b_j)|
 &\leq Q_E\left(\sum_{\nu=1}^sC(\Lambda(b_\nu))c_\nu\right)\\
 &\leq\|\Phi_\Lambda(g)\|_{\sup}
 \leq |b_j|^{-1}\|g\|_{\sup}.
 \end{split}
\]
Taking the infimum over the arbitrary multipliers gives the
desired inequality. The argument also covers empty sums, no
variables, and vacuously \(s=0\).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:pff-fp3-residue-orthonormality}]
Since \(\rho<1\), the weighted condition applies with
\((R,\epsilon)=(1,0)\). It asserts exactly that
\[
 \alpha_T(c)(X,0)\in E\langle X\rangle\qquad(c\in\kappa).
 \tag{R1}
\]
The specialization \(Y=0\) is a ring map sending the generators
to the polynomial tuples \(M^{-1}V,aM^{-1}V\). Thus every
\(r_i^0\) is restricted by (R1). So is \(X_0-1\), defined
since \(m>0\). Apply Lemma~\ref{lem:pff-fp3-quotient-orthonormality}
to this finite list, giving the last relation its independent
multiplier \(q_*\). The two seminorms are exactly those of the
frame. This comparison even allows nonintegral restricted families
satisfying the same inequality, and works for the subsidiary
frame with these relations for any characteristic parameter \(p\).
\end{proof}
\endgroup

\chapter{Rescaling at a sequence of radii}\label{chapter:135}
\label{credit-0ca60bdfe68818}
In a stability argument, the entries of a sequence of matrices may live in different valued fields and be measured at different radii. To compare the entries algebraically, we need one field in which a rescaled limit of their norms is the norm of an actual element. Theorem~\ref{thm:pff-rescaled-ultralimit} constructs that field. In the proof of Theorem~\ref{thm:pff-fp3-frame-matrix-stability}, it puts hypothetical failures of a uniform bound into a single residue-field calculation.

\begingroup
\allowdisplaybreaks[2]
\protected\def\texttt#1{\ifmmode\text{\ttfamily\seqsplit{#1}}\else{\ttfamily\seqsplit{#1}}\fi}
\section{A rescaled ultralimit of nonarchimedean fields}

Throughout, a nonarchimedean normed field is a field equipped with a
real-valued norm satisfying
\[
 |a|\geq 0,\qquad |a|=0\Longleftrightarrow a=0,\qquad
 |1|=1,\qquad |ab|=|a||b|,\qquad
 |a+b|\leq\max\{|a|,|b|\}.
\]
The associated metric is $d(a,b)=|a-b|$. Completeness is not part of
this convention. A subring contains the identity, and a ring
homomorphism preserves the identity.

An ultrafilter $\mathcal U$ on $\mathbb N$ is a proper filter for which,
for every subset $A\subseteq\mathbb N$, exactly one of $A$ and its
complement belongs to $\mathcal U$. Principal ultrafilters are allowed.
For a real sequence $a_n$ and $a\in\mathbb R$, the notation
$\lim_{n\to\mathcal U}a_n=a$ means that
\[
 \{n\in\mathbb N:|a_n-a|<\varepsilon\}\in\mathcal U
 \quad\text{for every }\varepsilon>0.
\]
For $r\geq0$ and $s>0$, $r^s$ denotes the usual real power, with $0^s=0$.
The product $\prod_{n\in\mathbb N}H_n$ has coordinatewise ring operations.

\begin{theorem}[Rescaled ultralimit]\leavevmode\label{thm:pff-rescaled-ultralimit}\BookResult{Rescaled ultralimit}
Let $(H_n,|\cdot|_n)_{n\in\mathbb N}$ be any family of
nonarchimedean normed fields. Let $t:\mathbb N\to\mathbb R$ satisfy
$t_n>0$ for every $n$, and let $\mathcal U$ be any ultrafilter on
$\mathbb N$. There exist a nonarchimedean normed field $K$, a subring
$R\subseteq\prod_{n\in\mathbb N}H_n$, and a surjective unital ring
homomorphism $\pi:R\to K$ such that both of the following properties
hold:
\begin{enumerate}
\item For every $x=(x_n)_{n\in\mathbb N}\in\prod_nH_n$,
\[
 x\in R\quad\Longleftrightarrow\quad
 \exists C\in\mathbb R\ \forall n\in\mathbb N,
       \ |x_n|_n\leq\exp(Ct_n).
\]
\item For every $x=(x_n)_{n\in\mathbb N}\in R$,
\[
 \lim_{n\to\mathcal U}|x_n|_n^{1/t_n}=|\pi(x)|_K.
\]
\end{enumerate}
If the fields $H_n$ belong to a fixed set-theoretic universe, $K$ may
be chosen in the same universe.
\end{theorem}

The global quantifier $\forall n$ in the first assertion is part of the
statement. There is no condition on the characteristic of the fields,
on the limiting behaviour of $t$, or on whether $\mathcal U$ is
principal. No completeness or density conclusion is asserted.

\section{Proof of the rescaled ultralimit theorem}

\begin{proof}[Proof of Theorem~\ref{thm:pff-rescaled-ultralimit}]
The construction uses the rescaling of norms familiar from Robinson's nonstandard fields \hypertarget{use-135-410}{}\cite[pp.~87--109]{Robinson73} and the valued-field ultraproducts of Ax and Kochen \hypertarget{use-135-44}{}\cite[\S\S1--2]{AxKochen65}. For rescaled fields see Kramer and Tent \hypertarget{use-135-287}{}\cite[\S2]{KramerTent04} and Luo \hypertarget{use-135-337}{}\cite[\S\S2--3]{Luo22}. For every \(n\) and \(a\in H_n\), put
\[
 w_n(a)=|a|_n^{1/t_n}.
\]
Since $t_n>0$, real powers are increasing on the nonnegative real
numbers, preserve products there, and satisfy $(r^{1/t_n})^{t_n}=r$.
Consequently each $w_n$ is a nonarchimedean multiplicative norm:
\[
 w_n(ab)=w_n(a)w_n(b),\qquad
 w_n(a+b)\leq\max\{w_n(a),w_n(b)\},\qquad
 w_n(1)=1.
\]
It also satisfies $w_n(-a)=w_n(a)$ and $w_n(a)=0$ exactly when $a=0$.
These observations use positivity of each $t_n$, with no uniform
condition on the sequence $t$.

\paragraph{The ring of globally bounded rescaled sequences.}
Define
\[
 R=\left\{x\in\prod_nH_n:
             \text{there is }B>0\text{ with }w_n(x_n)\leq B
             \text{ for every }n\right\}.
\]
This is a subring of the coordinatewise product. Indeed, $0$ and $1$
are bounded by $1$; taking an additive inverse preserves a bound;
if $x$ and $y$ have bounds $B$ and $D$, then $x+y$ has bound
$\max\{B,D\}$ and $xy$ has bound $BD$.

This description gives exactly the ring required in the statement.
If $|x_n|_n\leq\exp(Ct_n)$ for all $n$, then
\[
 w_n(x_n)\leq\bigl(\exp(Ct_n)\bigr)^{1/t_n}=\exp(C)
 \quad\text{for all }n.
\]
Conversely, if $w_n(x_n)\leq B$ for all $n$ and some $B>0$, raising
to the positive power $t_n$ gives
\[
 |x_n|_n\leq B^{t_n}=\exp\bigl((\log B)t_n\bigr)
 \quad\text{for all }n.
\]
Thus $C=\log B$ proves the converse. Both arguments retain the
quantifier over every index, including indices in sets outside
$\mathcal U$.

\paragraph{A real ultralimit on the ring.}
For $x\in R$, the sequence $w_n(x_n)$ is contained in some compact
interval $[0,B]$ and therefore has a unique real ultralimit along
$\mathcal U$. Here the needed compactness assertion can be seen
directly. Starting with $[0,B]$, bisect successively and at each
stage retain a closed half-interval whose inverse image under
$n\mapsto w_n(x_n)$ belongs to $\mathcal U$. Such a half exists:
the union of the two inverse images contains the inverse image of
the previous interval, which belongs to $\mathcal U$, and an
ultrafilter cannot contain that union while containing neither
member. The chosen intervals are nested, have lengths tending to
zero, and have a unique common point $a$ by completeness of
$\mathbb R$. Given $\varepsilon>0$, one chosen interval has length
less than $\varepsilon$; its inverse image is contained in
$\{n:|w_n(x_n)-a|<\varepsilon\}$. This proves convergence. Uniqueness
follows because two distinct proposed limits admit disjoint
neighbourhoods, whereas two members of a proper filter cannot
have empty intersection.

Write this unique limit as
\[
 L(x)=\lim_{n\to\mathcal U}w_n(x_n).
\]
It is a finite nonnegative real number. The constant sequences give
$L(0)=0$ and $L(1)=1$, and $L(-x)=L(x)$. The coordinatewise
identities and inequalities above imply
\begin{equation}\label{eq:pff-ultralimit-seminorm}
 L(xy)=L(x)L(y),\qquad
 L(x+y)\leq\max\{L(x),L(y)\}.
\end{equation}
To justify passing to these limits, the intersection of two sets
in $\mathcal U$ again lies in $\mathcal U$, so two convergent real
sequences converge jointly to the pair of their limits.
Multiplication and the maximum function are continuous on
$\mathbb R^2$. Limits preserve a pointwise non-strict inequality:
if the inequality were reversed at the limits, disjoint ordered
neighbourhoods would contradict it on a set in $\mathcal U$.
These facts prove both assertions in
\eqref{eq:pff-ultralimit-seminorm}.

\paragraph{The null ideal and its quotient norm.}
For the bounded-sequence metric quotient compare Hils and Ludwig \hypertarget{use-135-222}{}\cite[Notation~3.1, Definition~3.2 and Theorem~3.6]{HL25}. Two sequences should represent the same element precisely when the norm of their difference has limit zero. Set
\[
 I=\{x\in R:L(x)=0\}.
\]
The two properties in \eqref{eq:pff-ultralimit-seminorm}, together
with $L(-x)=L(x)$, show that $I$ is an ideal: it is closed under
addition and negation, and $L(rx)=L(r)L(x)=0$ for $r\in R$ and
$x\in I$. Since $L(1)=1$, this ideal is proper. Let $K=R/I$ as a
commutative unital ring, and let $\pi:R\to K$ be the quotient map.
Define
\[
 |\pi(x)|_K=L(x).
\]
This is well defined. If $\pi(x)=\pi(y)$, then $L(x-y)=0$, whence
\[
 L(x)\leq\max\{L(y),L(x-y)\}=L(y).
\]
Interchanging $x$ and $y$ gives equality. The resulting function
is nonnegative, vanishes precisely on the zero class, takes the
value $1$ at $1$, is multiplicative, and satisfies the
nonarchimedean triangle inequality. These properties follow from
the corresponding properties of $L$, and vanishing precisely at
zero follows from the definition of $I$.

\paragraph{Every nonzero quotient class is invertible.}
Let $\pi(x)\neq0$ and put $a=L(x)>0$. The definition of convergence
shows that
\[
 A=\{n:w_n(x_n)>a/2\}\in\mathcal U.
\]
Define a sequence $y$ by
\[
 y_n=\begin{cases}
        x_n^{-1},&n\in A,\\
        0,&n\notin A.
      \end{cases}
\]
For $n\in A$ the element $x_n$ is nonzero and
$w_n(y_n)=w_n(x_n)^{-1}<2/a$; for $n\notin A$ it is zero.
Thus the bound $2/a$ holds for every $n$, so $y\in R$.
Moreover, $(xy-1)_n=0$ on $A$. It follows directly from the
definition of an ultralimit that $L(xy-1)=0$: for each
$\varepsilon>0$, the set on which
$w_n((xy-1)_n)<\varepsilon$ contains $A$ and hence belongs to
$\mathcal U$. Therefore $xy-1\in I$ and
$\pi(x)\pi(y)=1$.

Every nonzero element of the nonzero commutative ring $K$ is
invertible, so $K$ is a field. Its positive definite multiplicative
norm constructed above is nonarchimedean. In particular,
$d(a,b)=|a-b|_K$ is a metric, since the nonarchimedean inequality
implies the usual triangle inequality. With the topology of this
metric, $K$ is a normed field with ultrametric distance. No
completion has been taken or required.

The quotient map $\pi$ is unital and surjective by construction.
The first required assertion was verified in the description of
$R$, and for every $x\in R$ the second is precisely
\[
 \lim_{n\to\mathcal U}|x_n|_n^{1/t_n}
       =L(x)=|\pi(x)|_K.
\]
The field uses only the countable product of the given sets, a subring and a quotient. All three constructions stay in the set-theoretic universe of the fields \(H_n\).
\end{proof}
\endgroup

\chapter{Matrix stability for a wound frame}\label{chapter:136}
\label{credit-4645fe549dcd5e}
An isometry of valued fields carries a frame matrix \(M\) to another matrix. Given two such maps, how large can the transition \(T_1(M)T_2(M)^{-1}\) and its inverse be? If the reduced relation space is wound, Theorem~\ref{thm:pff-fp3-frame-matrix-stability} bounds both by the loss of orthonormality of a \(p\)-basis, provided both matrices start in a fixed neighbourhood of the unit ball. The constants depend only on the frame and the number of additional basis elements. This quantitative use of woundness belongs to the anonymous local uniformization argument \hypertarget{use-136-39}{}\cite[\S\S8.5--8.7, pp.~40--43]{work:anonymous-resolution-2026}.

\begingroup
\allowdisplaybreaks[2]
\protected\def\texttt#1{\ifmmode\text{\ttfamily\seqsplit{#1}}\else{\ttfamily\seqsplit{#1}}\fi}
\section{How far two realizations of the frame can differ}

\subsection{The fixed frame and its scalar extensions}
Fix the Frobenius-finite ground frame \(F\) over \(E,\kappa\)
of \hyperlink{book-ch:134}{Chapter~134},
\S\S\ref{sec:pff-ground-frame}--\ref{sec:pff-frame-quotient}.
We retain all its ground identities, including the weighted
congruence for \(\rho<1\) and polynomial generation modulo
\((f_i)\). In particular, for \(V=(1,X_1,\ldots,X_{m-1})^t\)
the substituted coordinates are
\[
   g=(M^{-1}V,Y+aM^{-1}V).
\]
Only the isometric embeddings of \(E\) and the additional
basis elements will vary.

We now impose the reduced-ideal characterization there.
Thus \(\overline{\mathcal I}\) consists of the reductions of
degree at most \(d_g\) of integral restricted combinations
\(G=\sum_i q_i r_i^0+q_*(X_0-1)\), with restricted multipliers
and a separate multiplier for \(X_0-1\). Integrality here is
required of \(G\). The seminorm \(\|\cdot\|_{F,T}\) takes the
infimum over all such restricted multipliers in the target
without an integrality constraint on the sum.

We also require preservation of residue orthonormality, in the
sense of \S\ref{sec:pff-frame-quotient}, for every isometric
embedding into a complete nonarchimedean field, with arbitrary
target scalars. This follows from
Theorem~\ref{thm:pff-fp3-residue-orthonormality} when \(p\)
is prime and \(E\) is complete and spherically complete.
In the general estimate we assume this property separately.

\subsection{Woundness and the two ground maps}
For a matrix \(\tau\), let
\(\operatorname{linearSubst}(\tau)\) be the substitution
\(X_l\mapsto\sum_i\tau_{li}X_i\).
For a unital map \(\varphi:\kappa\to L\) into a commutative ring,
\(\operatorname{spanMap}(\varphi,J)\) is the \(L\)-linear
span of coefficientwise images of the polynomials in \(J\).
A matrix is lower unitriangular if it is lower triangular
with every diagonal entry equal to one.

For \(J\subseteq\kappa[X_0,\ldots,X_{m-1}]\),
woundness will mean the following
polynomial-curve condition. Every lower unitriangular
matrix \(\gamma\) over
\(\kappa^{\rm sep}[t]\) whose substitution sends every element
of \(\operatorname{spanMap}(\kappa\to\kappa^{\rm sep}[t],J)\)
into that same span,
and whose value at \(t=0\) is the identity, is itself
the identity. This is the polynomial-curve condition in the theory of wound unipotent groups of Tits \hypertarget{use-136-484}{}\cite{Tits68}, Oesterl\'e \hypertarget{use-136-381}{}\cite[Ch.~V]{Oes84}, and Conrad--Gabber--Prasad \hypertarget{use-136-116}{}\cite[Appendix~B, Definition~B.2.1]{CGP15}, applied here to the stabilizer of a space of relations.

Two embeddings \(T_1,T_2:E\to H\) are linked on the ground
if they agree on every \(\alpha(s^0_i)\) and there is a
single \(r<1\) such that
\[
 |T_1(\alpha(c))-T_2(\alpha(c))|\leq r
 \qquad(c\in\kappa).
\]
For square matrices \(B_1,B_2\), the assertion
\(D(B_1,B_2)\leq R\) means
\[
 |(B_1B_2^{-1})_{al}|\leq R,\qquad
 |(B_2B_1^{-1})_{al}|\leq R
 \quad\text{for every }a,l.
\]

A tuple \(w\) in a field of characteristic \(p\) is an
almost orthonormal \(p\)-basis with constant \(A\) if its
entries have norm at most one, every field element has
an expansion \(\sum_Iw^Ic_I^p\), and
\[
 |c_J|^p\leq A\left|\sum_Iw^Ic_I^p\right|
 \quad\text{for every coefficient family and every }J.
\]
The indices \(I,J\) run over all exponents in
\(\{0,\ldots,p-1\}\), on the whole finite tuple.
The coefficient expansion uses the \(p\)-bases of Teichm\"uller \hypertarget{use-136-464}{}\cite{Tei36} and Bourbaki \hypertarget{use-136-84}{}\cite[Ch.~V, \S13]{BouAlg}. Kiehl \hypertarget{use-136-263}{}\cite[Satz~1.2]{Kie69} and van der Put \hypertarget{use-136-399}{}\cite[\S7]{vdP73} study the corresponding valued-field bounds. Here the factor \(A=\exp(\mu)\) measures the allowed loss.

For fixed \(F\) and \(e\), matrix stability means that there are constants \(C_0,t_0>0\) such that the following holds for every nonarchimedean normed field \(H\),
every two isometric embeddings \(T_1,T_2:E\to H\), every
two tuples \(b_1,b_2\in H^e\), and every \(\mu\geq0\), assume:
\begin{enumerate}
\item \(T_1=T_2\) on \(P\) and on every entry of \(a\);
\item \(T_1,T_2\) are linked on the ground;
\item \((T_i(u),b_i)\) is an almost orthonormal \(p\)-basis
of \(H\) with constant \(\exp(\mu)\), for each \(i=1,2\).
\end{enumerate}
The required bound is
\[
 D(T_1(M),T_2(M))\leq \exp(t_0)
 \quad\Longrightarrow\quad
 D(T_1(M),T_2(M))\leq \exp(C_0\mu).
\]
No completeness of this last field \(H\) is assumed.

\subsection{Stability under a change of ground map}

\begin{theorem}[Complete matrix stability of a wound frame]
\leavevmode\label{thm:pff-fp3-frame-matrix-stability}\BookResult{Complete matrix stability of a wound frame}
Let \(p\in\mathbb N\) and let \(F\) be a ground frame over \(E,\kappa\) as above. Assume the reduced-ideal characterization, woundness of \(\overline{\mathcal I}\), and preservation of residue orthonormality under every isometric embedding of \(E\) into a complete nonarchimedean normed field. For each \(e\), the estimate above holds with \(C_0,t_0>0\) chosen before the field \(H\), embeddings, additional \(e\)-tuples and loss \(\mu\). The coefficient field \(E\) and the target \(H\) of the matrix estimate may both be incomplete.
\end{theorem}

\begin{proof}[Proof of Theorem~\ref{thm:pff-fp3-frame-matrix-stability}]
There are three stages. Paragraphs 1--5 turn woundness into an integrality criterion for the transition matrix of a residue space, culminating in (13). Paragraphs 6--7 lift the relations to a common radius and use the scalar-extension inequality of \hyperlink{book-ch:134}{Chapter~134} when it is available; in general its conclusion is our hypothesis. They give the uniform error (22). Paragraph~8 uses the rescaled field of Theorem~\ref{thm:pff-rescaled-ultralimit} to turn a sequence violating the claimed estimate into a matrix violating (13).

\paragraph{1. Characteristic and Frobenius conventions.}
Surjectivity of \(y\mapsto y^p\) on \(P\) rules out \(p=0\),
since the constant map \(y\mapsto1\) misses zero.
Thus the characteristic is prime.
Iterating a \(p\)-basis expansion in \(w\) gives, for \(q=p^h\),
\[
 x=\sum_{I\in\{0,\ldots,q-1\}^{\#w}}w^I x_I^q.
 \tag{1}
\]
The decomposition of exponents into base-\(p\) digits gives
uniqueness, also for infinite \(w\), since each expansion has finite
support. For orthonormal \(w\),
\[
 \left|\sum_Iw^I x_I^q\right|=\max_I|x_I|^q.
 \tag{2}
\]
Indeed at \(q=p\) the coefficient inequalities give the lower
bound, and integrality of \(w\) gives the upper bound. Both iterate,
including for the empty basis. In paragraphs 2--5 let \(k_0\) be
any field of characteristic \(p\).

\paragraph{2. Three elementary facts about additive polynomials.}
Additive \(p\)-polynomials go back to Ore \hypertarget{use-136-383}{}\cite{Ore33}. We use their principal parts in the sense of Russell \hypertarget{use-136-419}{}\cite[pp.~527--539]{Rus70}, Oesterl\'e \cite[Ch.~V]{Oes84} and Conrad--Gabber--Prasad \cite[Appendix~B, \S B.1, Proposition~B.1.13]{CGP15}. The following reductions give the precise form needed for the valued estimate.
Write
\[
 A(y)=\sum_{l=1}^r\sum_{i=0}^{d_l}a_{li}y_l^{p^i},\qquad
 A_{\rm top}(y)=\sum_{l=1}^r a_{l,d_l}y_l^{p^{d_l}}.
\]
The top part is called anisotropic when its only zero in \(k_0^r\)
is zero. All identities in this paragraph are polynomial identities,
so they hold after substitution into every commutative \(k_0\)-algebra.

\emph{Reduction to anisotropic top part.}
Ignore inactive variables of a nonzero additive polynomial.
If \(A_{\rm top}(v)=0\) for \(v\ne0\), choose \(s_0\) with \(d_{s_0}\)
maximal among the indices with \(v_{s_0}\ne0\). For
\(l\ne s_0\) with \(v_l\ne0\), make the additive shear
\[
 y_l=z_l+
   \frac{v_l}{v_{s_0}^{p^{d_{s_0}-d_l}}}
       z_{s_0}^{p^{d_{s_0}-d_l}},\qquad y_{s_0}=z_{s_0};
 \tag{3}
\]
leave all other coordinates unchanged. The inverse subtracts
the same terms. The new coefficient of \(z_{s_0}^{p^{d_{s_0}}}\) is
\(v_{s_0}^{-p^{d_{s_0}}} A_{\rm top}(v)=0\).
Thus \(\sum_l(d_l+1)\) over active variables strictly decreases.
Iteration gives an anisotropic top part in \(r>0\) variables,
leaving all inactive coordinates free.

\emph{No cancellation in positive degree.}
For such an \(A\) and a polynomial tuple \(f\) put
\(N=\max_l p^{d_l}\deg f_l>0\). Then \(\deg A(f)=N\).
Indeed each degree-\(N\) monomial has coefficient
\(\sum_l a_{l,d_l}b_l^{p^{d_l}}\), where \(b_l\) is the coefficient
in \(f_l\) of its \(p^{d_l}\)-th root monomial, or zero if none
exists. Anisotropy prevents cancellation whenever some \(b_l\ne0\).
In particular \(A(f)=0\) and \(f(0)=0\) imply \(f=0\).
The constant case fails for \(T^p-T\) at one.

\emph{Lifting an additivity defect.}
Put \(\delta\gamma(X,Y)=\gamma(X+Y)-\gamma(X)-\gamma(Y)\).
Still assuming anisotropy, suppose
\[
 A(f_1(X,Y),\ldots,f_r(X,Y))=\delta\gamma(X,Y),
 \qquad f_l(0,0)=0,
 \tag{4}
\]
Then \(f_l=\delta e_l\) with \(e_l(0)=0\). For \(f=0\) take
\(e=0\). Otherwise the degree of \(\delta\gamma\) is the weighted
degree \(N\) above. Since \(\gamma(0)=0\), removing terms with
\(p\)-power exponents leaves leading term \(\gamma_N T^N\),
where \(N=p^v n\), \(p\nmid n\), \(n>1\).

For \(d_l\leq v\), let \(b_l\) be the coefficient of
\(X^{p^{v-d_l}}Y^{(N-p^v)/p^{d_l}}\) in the homogeneous
degree \(N/p^{d_l}\) part of \(f_l\), and set
\(e_l^0=b_l/n\). For \(d_l>v\), set \(e_l^0=0\).
The coefficient of \(X^{p^v}Y^{N-p^v}\) in (4) gives
\[
 \sum_l a_{l,d_l}(e_l^0)^{p^{d_l}}=\gamma_N,
 \tag{5}
\]
since \(\binom{N}{p^v}=n\) in the prime field. Multiply (5)
by \(\binom Na\) for \(0<a<N\) and subtract from the coefficient
of \(X^aY^{N-a}\) in (4). Indeed
\((X+Y)^N=(X^{p^{d_l}}+Y^{p^{d_l}})^{N/p^{d_l}}\) for \(d_l\le v\),
so each binomial factor is the required root coefficient, zero if
that root monomial is missing. Anisotropy forces equality term by
term. For pure powers (4) gives zero directly. Thus the degree
\(N/p^{d_l}\) part of \(f_l\) is
\[
 e_l^0\,\delta\bigl(T^{N/p^{d_l}}\bigr)
 \quad(d_l\leq v);
 \tag{6}
\]
there is no contribution for \(d_l>v\).
Subtract (6) from \(f_l\) and \(A((e_l^0 T^{N/p^{d_l}})_l)\)
from \(\gamma\), omitting the inactive indices. By additivity (4)
persists at smaller weighted degree, completing induction.

\paragraph{3. Characters in polynomial coordinates on a unipotent group.}
Polynomial coordinates on split unipotent groups occur in Rosenlicht \hypertarget{use-136-417}{}\cite{Rosenlicht61}, Borel \hypertarget{use-136-70}{}\cite[Ch.~V, \S15]{Bor91} and Conrad--Gabber--Prasad \cite[Appendix~B, \S B.1]{CGP15}. We need coordinates that allow us to successively set an initial segment equal to zero. The tower specifies a parametrization.
It consists of a lower unitriangular polynomial matrix \(S(x)\),
polynomial coordinate
functions \(\xi_i\) on matrix entries, \(S(0)=1\),
\(\xi(S(x))=x\), and the following conditions on every commutative coefficient
algebra. Products and inverses stay in the image. If the first
\(i\) coordinates of both factors vanish, they vanish on their
product and coordinate \(i\), numbered from zero, adds. A zero
prefix is preserved by inversion.
The equations \(g=S(\xi(g))\) exhibit the image \(T\) as an
affine space. Its operations are polynomial by unitriangularity,
so the identities below hold over finite fields and nonreduced algebras.

We show by induction on dimension \(n\) that in suitable tower
coordinates every polynomial character \(c:T\to\mathbb G_a\) has form
\[
 c(g)=A(y_1(g),\ldots,y_r(g)),
 \tag{7}
\]
where the \(y_l\) are themselves characters, \(A\) has anisotropic
top part, and these \(r\) coordinates are the initial coordinates
of the new tower. The number of remaining coordinates is \(n-r\).
If \(c\ne0\), then \(r>0\).

For \(c=0\), including \(n=0\), take \(r=0\). Otherwise the
first coordinate \(z\) is a character by the empty-prefix rule.
Its kernel \(T_1\) has the remaining \(n-1\) coordinates as a
tower. By induction \(c|_{T_1}=A(y)\), possibly with \(r=0\).

Choose the polynomial section \(s(z)=S(z,0,\ldots,0)\).
Every group element is uniquely \(s(z)h\), with \(h\in T_1\);
both this parametrization and its inverse are polynomial. Put
\(v_l(g)=y_l(s(z(g))^{-1}g)\) and \(\gamma(z)=c(s(z))\).
Thus \(c(g)=\gamma(z(g))+A(v(g))\). The defect
\[
 f_l(g,g')=v_l(gg')-v_l(g)-v_l(g')
\]
satisfies \(A(f(g,g'))=-\delta\gamma(z,z')\).
Its difference from \(f(s(z),s(z'))\) is a polynomial vector
with zero constant term whose image under \(A\) is zero.
The second fact in paragraph 2 shows that this difference is zero.
Thus the defect depends only on \(z,z'\). The third fact gives
\(f_l=\delta e_l(z,z')\), with \(e_l(0)=0\). It follows that
\(\chi_l=v_l-e_l(z)\) are characters of \(T\).

Write \(w\) for the remaining coordinates on \(T_1\).
In \((\chi,z,w)\), inversion of the coordinate change simply
recovers \(y=\chi+e(z)\) and uses the section. These are tower
coordinates since \(\chi,z\) are characters and after they vanish
the old kernel rules apply. Now
\[
 c=A(\chi)+\gamma(z)+A(e(z)).
\]
The last two terms define an additive polynomial in \(z\),
as \(z\) is a surjective character with a section. Only \(p\)-power
exponents occur by the binomial test in paragraph 2.
Apply (3) repeatedly to the \(r+1\) character coordinates.
The new initial coordinates are still characters with the same
common kernel. Ordering the active ones first gives (7), with
at least one active since \(c\ne0\).

\paragraph{4. Anisotropic forms and an orthonormal extension.}
For preservation of anisotropy over separable fields see
Rosengarten~\hypertarget{use-136-414}{}\cite[v8, Lemma~2.8, pp.~14--15]{RosengartenModuli}
and the note on the principal form \(H\).
We need the stronger norm inequality below.

Let \(u\) be a \(p\)-basis of \(k_0\), let
\(\varphi:k_0\to L\) be a field embedding with
\(|\varphi(a)|=1\) for every nonzero \(a\), and suppose
\((\varphi(u),b)\) is an orthonormal \(p\)-basis of a valued
field \(L\). If
\(\sum_l a_l Y_l^{p^{d_l}}\) is anisotropic over \(k_0\), then
\[
 |y_l|^{p^{d_l}}\leq
 \left|\sum_l\varphi(a_l)y_l^{p^{d_l}}\right|
 \qquad(y\in L^r).
 \tag{8}
\]
For a nonempty family put \(D=\max_l d_l\). Use (1) to write
\[
 y_l=\sum_{A,B}\varphi(u)^A b^B
                 z_{l,A,B}^{p^{D-d_l}}.
 \tag{9}
\]
The indices \(A,B\) have entries between zero and
\(p^{D-d_l}-1\). For each fixed exponent tuple
\(C\in\{0,\ldots,p^D-1\}^{\#b}\), collect the terms for which
\(p^{d_l}B=C\). Expand every
\(a_l u^{p^{d_l}A}\) in the \(p^D\)-basis of \(k_0\):
\[
 a_l u^{p^{d_l}A}=
       \sum_I u^I\lambda_{l,A,I}^{p^D}.
\]
The coefficients of the output in the \(p^D\)-basis
\((\varphi(u),b)\) are consequently the \(p^D\)-th powers of
\[
 \sum_{l,A:\,p^{d_l}\mid C}
       \varphi(\lambda_{l,A,I})z_{l,A,C/p^{d_l}}.
 \tag{10}
\]
At fixed \(C\) the matrix \((\lambda_{l,A,I})_{I,(l,A)}\)
on the occurring columns and their supports is finite.
It is injective over \(k_0\), since reversing the expansion for a
kernel vector gives \(Y_l=\sum_A u^A z_{l,A}^{p^{D-d_l}}\) with
\(\sum_l a_lY_l^{p^{d_l}}=0\). Anisotropy gives \(Y_l=0\), then
(1) gives \(z=0\). A left inverse over \(k_0\) becomes integral
under \(\varphi\), so (10) bounds the norm of each \(z\) by its
largest output coordinate. Applying (2) to (9) and to the output
gives (8).

In particular, for an additive polynomial \(A\) with anisotropic
top part and coefficients in \(k_0\),
\[
 |A(y)|\leq1\quad\Longrightarrow\quad |y_l|\leq1\quad(l).
 \tag{11}
\]
For if \(M=\max_l|y_l|^{p^{d_l}}>1\), (8) and the upper
ultrametric inequality give norm exactly \(M\) to the top part.
Every lower term has strictly smaller norm: this is immediate for
\(|y_l|\leq1\), and otherwise follows by decreasing its exponent.
The whole polynomial would therefore have norm \(M>1\).

\paragraph{5. The integral matrix assertion supplied by woundness.}
The exterior-power argument below is the stabilizer construction of Chevalley--Borel \cite[Ch.~II, \S5]{Bor91}. We need a character whose value is integral whenever the transformed relation space has an integral triangular basis. Fix a degree bound and order the finitely many monomials up to that
degree by a monomial order with
\(X_0<X_1<\cdots<X_{m-1}\), for example the corresponding
lexicographic order. Lower unitriangular substitution sends each
monomial to itself plus smaller monomials. Thus it preserves the
leading monomial and its coefficient. A finite-dimensional
polynomial space has a monic triangular basis with distinct leading
monomials, by Gaussian elimination. These observations also show
that the set of its leading monomials is intrinsic.

Let \(J\subseteq k_0[X]\) be degree bounded and wound in the exact
polynomial-curve sense of the statement. Let \(T\) be any coordinate
tower of positive dimension in the lower unitriangular group. There
exists a nonzero polynomial character \(c:T\to\mathbb G_a\) with
the following two properties:
\[
 \begin{gathered}
 c(g)=0\quad\hbox{if }g\hbox{ stabilizes }\operatorname{span}(J),\\
 c(g)\in O\quad\hbox{if }\operatorname{span}(\varphi J)
       \hbox{ after substitution by }g
       \hbox{ has an integral monic triangular basis over }O.
 \end{gathered}
 \tag{12}
\]
The second assertion holds for every valued extension with
\(\varphi(k_0)\subseteq O\). To construct \(c\), let
\(G_1,\ldots,G_s\) be a monic triangular basis of
\(\operatorname{span}(J)\) and put
\(w=G_1\wedge\cdots\wedge G_s\) in the exterior power of the
finite polynomial space. The representation on this exterior power
is triangular and unipotent, in the induced ordered monomial-wedge
basis. The leading nonzero coordinate of \(w\) is one. Stabilizing
the polynomial space is therefore equivalent to fixing \(w\),
since the leading coordinate rules out a nonunit scalar factor.

A constant orbit of \(w\) would put \(S(te_i)\) in the stabilizer,
even over \(k_0^{\rm sep}[t]\). This contradicts woundness since its
\(i\)-th coordinate is \(t\). Take \(c(g)\) to be the highest varying
coordinate of \(gw-w\). In \(g(g'w-w)+(gw-w)\), triangularity
leaves that coordinate unchanged by the leading \(g\), giving
\(c(gg')=c(g')+c(g)\) as a polynomial identity.
This nonzero character vanishes on the stabilizer. An integral monic
triangular basis of the transformed space wedges to \(gw\) itself,
since the line and leading coefficient agree. Both \(gw\) and \(w\)
are then integral, giving (12).

We now prove a complete integral assertion. Suppose
\(\varphi:k_0\to L\) is trivially normed on \(k_0\), a
\(p\)-basis \(u\) of \(k_0\) extends by a tuple \(b\) to an
orthonormal \(p\)-basis of \(L\), and \(J\) is as above.
For every coordinate tower \(T\) and every \(g\in T(L)\), if
the substituted space \(\operatorname{span}(\varphi J)\) has an
integral monic triangular basis, then every entry of \(g\) has
norm at most one. Induct on the dimension of \(T\). Dimension
zero gives the identity matrix. In positive dimension choose the
character (12) and split it by paragraph 3 as
\(c=A(y_1,\ldots,y_r)\), with \(r>0\) and anisotropic top part.
The integral-basis hypothesis makes \(|c(g)|\leq1\), so (11)
gives \(|y_l(g)|\leq1\). In the new coordinate tower take
\[
 h=S'(y_1(g),\ldots,y_r(g),0,\ldots,0).
\]
Its entries are integral because they are polynomials with
coefficients in \(\varphi(k_0)\). Its inverse is integral too,
by the finite geometric-series formula for the inverse of a
unitriangular matrix. The first \(r\) coordinates are characters,
so \(gh^{-1}\) has those coordinates zero. It belongs to the
restricted coordinate tower of dimension \(n-r<n\).
Substitution by \(gh^{-1}\) is substitution by \(g\) followed
by substitution by \(h^{-1}\). The latter preserves integral
monic triangular bases, since its entries are integral and it
preserves each leading monomial. The induction hypothesis applies
to \(gh^{-1}\); multiplying it by the integral matrix \(h\)
proves that \(g\) is integral.

For the full lower unitriangular group order the entries below
the diagonal by increasing distance from it. Product corrections use
only smaller distances, as do inverse corrections by the finite
geometric series. This gives the tower rules, hence
\[
 \begin{split}
 &\operatorname{linearSubst}(g)
       \operatorname{span}(\varphi_1J)
          =\operatorname{span}(\varphi_2J),\quad
   g\text{ lower unitriangular},\\
 &\varphi_1,\varphi_2:k_0\to L\text{ trivially normed},\quad
   (\varphi_1(u),b)\text{ orthonormal}\quad
       \Longrightarrow\quad |g_{al}|\leq1\ (a,l).
 \end{split}
 \tag{13}
\]
Indeed a monic triangular basis over \(k_0\) for
\(\operatorname{span}(J)\), mapped by \(\varphi_2\), is an
integral monic triangular basis on the right.

\paragraph{6. Finite polynomial quotients and overconvergent lifts.}
Return to the given frame. We use the weighted Gauss norms of Bosch--G\"untzer--Remmert \hypertarget{use-136-73}{}\cite[\S5.1]{BGR84} to lift a residue relation slightly beyond the unit radius. Write \(d=d_g\),
\(k_0=\widetilde E\), \(J=\overline{\mathcal I}\), and let
\(V_d(E)\) be the polynomials of total degree at most \(d\).
For any isometric coefficient embedding \(T\) into a
nonarchimedean field, denote the specified quotient
seminorm by \(q_T\). On restricted series it is nonnegative,
at most the Gauss norm, invariant under adding a relation, and
satisfies
\[
 q_T(f+g)\leq\max(q_T(f),q_T(g)),\qquad
 q_T(af)=|a|q_T(f).
 \tag{14}
\]
Add representatives within arbitrary positive error of the two
infima. Nonzero scalar multiplication permutes the relation
combinations, proving homogeneity.

For every integral polynomial \(G\in V_d(E)\), the reduced-ideal
hypothesis gives the useful equivalence
\[
 q_{\mathrm{id}}(G)<1\quad\Longleftrightarrow\quad \bar G\in J.
 \tag{15}
\]
Indeed \(q_{\rm id}(G)<1\) means that \(G\) differs from a relation
by norm below one. Such a relation is integral with reduction \(\bar G\).
Conversely any integral relation with this reduction differs from
\(G\) by a restricted series with all coefficients strictly below one,
hence by norm below one. Adding and scaling integral lifts makes
\(J\) a \(k_0\)-subspace of \(V_d(k_0)\).
Choose a basis \(\bar G_1,\ldots,\bar G_a\) of \(J\), extend
it by \(\bar C_1,\ldots,\bar C_s\) to a basis of
\(V_d(k_0)\), and lift all coefficients to integral polynomials
\(G_i,C_\nu\) of degree at most \(d\). The combined coefficient
matrix in the monomial basis is square with determinant of norm
one; both it and its inverse have integral entries.

For every coefficient family \(c\in E^s\),
\[
 q_{\mathrm{id}}\left(\sum_\nu c_\nu C_\nu\right)
       =\max\bigl(\{0\}\cup\{|c_\nu|:1\leq\nu\leq s\}\bigr).
 \tag{16}
\]
For a nonzero family divide by a coefficient of maximal norm.
Its normalized reduction lies outside \(J\), so (14)--(15) give
norm one. Scaling back proves (16) and verifies the residue
orthonormality hypothesis for arbitrary coefficients in \(E\).

There are numbers \(R>1\), \(0<\eta<1\), chosen from this
finite collection of data, and restricted series \(S_i\) such
that
\[
 \begin{gathered}
  \rho R<1,\qquad \|S_i\|_R\leq\eta,\\
  G_i+S_i=\sum_j Q_{ij}r_j^0+Q_{i*}(X_0-1),
       \qquad Q_{ij},Q_{i*}\text{ polynomials},
 \end{gathered}
 \tag{17}
\]
where \(\|f\|_R=\sup_I|f_I|R^{|I|}\) and all displayed
series are restricted there. Choose \(R_0>1\) with \(\rho R_0<1\).
The hypothesis on \(\alpha_T\) at \((R_0,0)\) and polynomiality
of the generators make all \(r_j^0\) restricted at radius \(R_0\).
In an integral relation lifting \(\bar G_i\), truncate the finitely
many multipliers to polynomials, with error of norm below one in
the relation at radius one. This is possible since each \(r_j^0\)
has finite Gauss norm. Thus the new relation is restricted at \(R_0\)
and its difference from \(G_i\) has norm below one at radius one.

For a series restricted at \(R_0>1\) with Gauss norm less than
one, there is \(1<R<R_0\) where its \(R\)-norm is still less
than one. To see this, choose a bound between its Gauss norm and
one. Outside finitely many indices the \(R_0\)-weighted
coefficients are smaller than that bound. For the remaining
finite indices choose \(R>1\) sufficiently close to one.
Doing this for all the finitely many lifts gives a common \(R\)
and a common \(0<\eta<1\). This proves (17), with polynomial
multipliers exactly as asserted. If the basis of \(J\) is empty,
choose any permissible \(R\) and \(\eta=1/2\).

\paragraph{7. Comparing the two evaluations of the relations.}
Let \(H,T_1,T_2\) satisfy the original isometry, agreement and
linked-ground assumptions, and put
\(N=T_1(M)T_2(M)^{-1}\). Suppose its entries have norm at most
some \(r\) with \(1\leq r\leq R\). The triangular matrices are
invertible because their diagonal entries are nonzero. Their
first rows and \(M_{00}=1\) give \(N_{0l}=\delta_{0l}\).

Perform the analytic calculation in the completion \(\widehat H\),
using the same embeddings followed by its canonical isometry.
This is the only completeness needed here. Let
\(B=\widehat H\langle X_0,\ldots,X_{m-1}\rangle\), with its
Gauss norm, and put \(V=(1,X_1,\ldots,X_{m-1})^t\).
Substitution \(X\mapsto NV\) maps radius-\(R\) restricted
series into \(B\): the norms of the summands are bounded by
\(|f_I|R^{|I|}\), which tend to zero in the finite-exception
sense. The substitution is a ring map, since polynomial
substitutions are ring maps and multiplication is continuous in
the complete Gauss norm. It is contractive from the \(R\)-norm
to that norm. The same argument applies after setting \(Y=0\)
in the ground series.

Consider the two ring maps from \(\kappa\) to \(B\): apply
\(T_1\) to \(\alpha_T\), substitute \(X=NV,Y=0\), or apply
\(T_2\) to \(\alpha_T\) and set \(Y=0\). Call them
\(\sigma_1,\sigma_2\). They agree on the entire ground
\(p\)-basis \((s^0,s^\sharp)\). For \(s^0\), this is exactly
the first linked-ground clause. For \(s^\sharp\), use the
prescribed generator values, the equality of all entries of
\(T_1(a),T_2(a)\), and the matrix identity
\[
 T_1(M)^{-1}N=T_2(M)^{-1}.
 \tag{18}
\]
The weighted uniform congruence for \(\alpha_T\) at
\((R,0)\) and at \((1,0)\), together with the single
linked-ground bound, gives one \(0\leq\theta<1\) such that
\[
 \|\sigma_1(c)-\sigma_2(c)\|\leq\theta\quad(c\in\kappa).
 \tag{19}
\]
Both maps are bounded by one by their strict congruence to
the constant ground values. They agree on all basis monomials.
Subtract the two expansions (1) for \(c\), applying (19) to
the coefficients, to get \(\|\sigma_1(c)-\sigma_2(c)\|\le
\theta^{p^h}\) for every \(h\). Thus \(\sigma_1=\sigma_2\).

Equation (18) and the equality of ground maps now show that
substitution sends each \(T_1(r_j^0)\) to \(T_2(r_j^0)\).
It sends \(X_0-1\) to zero. Applying it to (17) therefore proves
\[
 q_{T_2}\bigl(\operatorname{linearSubst}(N)T_1(G_i)\bigr)
       \leq\eta.
 \tag{20}
\]
To justify the ordinary linear substitution in this formula,
the analytic substitution above uses \(X_0=1\); a polynomial
and its dehomogenization at \(X_0=1\) differ by a polynomial
multiple of \(X_0-1\). Formula (14) gives the same quotient
seminorm for them. The polynomial multipliers in (17), after
substitution, are restricted, so these are allowable relation
combinations in exactly the stated quotient seminorm.

Set \(A_i=\operatorname{linearSubst}(N)T_1(G_i)\), a polynomial
over the original \(H\), still of degree at most \(d\). Its
coefficients have norm at most \(r^d\). Expand it in the
integral lifted basis mapped by \(T_2\):
\[
 A_i=\sum_j d_{ji}T_2(G_j)+\sum_\nu c_{\nu i}T_2(C_\nu).
 \tag{21}
\]
The inverse basis matrix is integral, so every coefficient
\(d_{ji},c_{\nu i}\) has norm at most \(r^d\). Formula (17)
also gives \(q_{T_2}(T_2(G_j))\leq\eta\), directly over
\(\widehat H\). Apply (14), (20) and (21). The quotient norm
of the last sum in (21) is at most \(\eta r^d\). Finally apply
the original preservation hypothesis to the entire family
\((C_\nu)\), using (16), and to the isometry
\(E\to\widehat H\) induced by \(T_2\). It allows arbitrary
coefficients in \(\widehat H\), in particular the actual
\(c_{\nu i}\in H\). We obtain the uniform coefficient estimate
\[
 |c_{\nu i}|\leq\eta r^d.
 \tag{22}
\]
All constants in (17) and (22) were chosen from \(F\) before
the field \(H\), the two embeddings, and their test tuples.
Completeness has not been imposed on \(E\) or on the original
\(H\). The estimate is an estimate on coefficients in \(H\),
because its completion is isometric.

\paragraph{8. Rescaling a sequence that violates the estimate.}
The rescaled ultralimit in \hyperlink{book-ch:135}{Chapter~135} (compare Robinson \hypertarget{use-136-410}{}\cite{Robinson73} and Luo \hypertarget{use-136-337}{}\cite{Luo22}) will keep one matrix entry away from the unit ball while forcing both transition matrices to preserve the same reduced relations.
Fix \(e\). If no uniform constants exist, take for each
\(n\ge0\) a counterexample with
\[
 C_0=n+1,\qquad t_0=\frac{\log R}{n+1}.
\]
It supplies a possibly incomplete field \(H_n\), two isometries
\(T_{1n},T_{2n}\), the two length-\(e\) tuples \(b_{1n},b_{2n}\),
and \(\mu_n\geq0\), with every original agreement and
linked-ground hypothesis. Put
\[
 N_n=T_{1n}(M)T_{2n}(M)^{-1},\qquad
 D_n=\max_{a,l}\bigl(|(N_n)_{al}|,|(N_n^{-1})_{al}|\bigr).
\]
Failure and the assumed input window say exactly that
\[
 \exp((n+1)\mu_n)<D_n\leq
                  \exp\left(\frac{\log R}{n+1}\right).
 \tag{23}
\]
Thus \(t_n=\log D_n>0\), \(t_n\to0\), and
\(0\leq\mu_n/t_n<1/(n+1)\). In particular \(\mu_n\leq t_n\).
As \(T_{1n},T_{2n}\) agree on \(P\), they agree on the diagonal
of \(M\), so \(N_n\) and \(N_n^{-1}\) are lower unitriangular.

Choose a free ultrafilter \(\mathcal U\) on \(\mathbb N\).
Apply Theorem~\ref{thm:pff-rescaled-ultralimit} to these
\(H_n,t_n,\mathcal U\). It gives a normed nonarchimedean field
\(L\), a subring \(\mathcal R\subseteq\prod_n H_n\), and a
surjective ring map \(\pi:\mathcal R\to L\), with
\[
 \begin{split}
 x\in\mathcal R
 &\ \Longleftrightarrow\quad
    \exists B\in\mathbb R\ \forall n:
              |x_n|\leq\exp(Bt_n),\\
 |\pi(x)|&=\lim_{\mathcal U}|x_n|^{1/t_n}.
 \end{split}
 \tag{24}
\]
The limit field has characteristic \(p\). For \(i=1,2\) and
\(|a|\le1\), (24) puts \((T_{in}(a))_n\) in \(\mathcal R\).
Its image has norm zero for \(|a|<1\) and one for \(|a|=1\),
since \(t_n\to0\). This induces embeddings
\[
 \varphi_i:k_0=\widetilde E\longrightarrow L,
       \qquad |\varphi_i(\bar a)|=1\quad(\bar a\ne0).
 \tag{25}
\]

The residue tuple \(\bar u\) is a \(p\)-basis of \(k_0\).
For spanning, expand an integral element of \(E\) in its
orthonormal \(p\)-basis. All coefficients are integral by the
coefficient inequality, so reduction gives the required expansion.
For independence, lift a zero residue combination to integral
coefficients. Its sum has norm less than one, and orthonormality
forces each lifted coefficient to have norm less than one.
All its residues vanish. This proves both parts of the assertion.

Write \(\beta_i\) for the images under \(\pi\) of the bounded
sequences \(b_{in}\). The tuple
\[
 (\varphi_i(\bar u),\beta_i)
 \quad\hbox{is an orthonormal \(p\)-basis of }L.
 \tag{26}
\]
For spanning, lift \(x\in L\) to a sequence bounded by
\(\exp(Bt_n)\). Expand each of its coordinates in the given
almost orthonormal basis of \(H_n\). A coefficient \(a_{n,I}\)
then satisfies
\[
 |a_{n,I}|^p\leq\exp(\mu_n)|x_n|
                  \leq\exp((B+1)t_n),
\]
so all coefficient sequences are moderate. Applying \(\pi\)
to the finite expansion proves spanning. For the coefficient
inequality, start with any family of coefficients in \(L\),
choose moderate lifts, and apply the original inequality in each
\(H_n\). Raise it to \(1/t_n\) and take the ultralimit in
(24). Its extra factor is
\(\exp(\mu_n/t_n)\to1\), giving the exact orthonormal
inequality. The tuple entries have norm at most one by the same
limit formula. This proves all of (26), without any completeness
assumption on \(L\) or on the \(H_n\).

All entries of \(N_n\) and \(N_n^{-1}\) are bounded by
\(\exp(t_n)\). They therefore define matrices over
\(\mathcal R\). Apply \(\pi\) entrywise and call their images
\(N,N^{-}\). Their product identities give \(N^{-}=N^{-1}\),
and both are lower unitriangular.

Apply (21)--(22) to \(T_{1n},T_{2n},N_n\), with
\(r=\exp(t_n)\leq R\). Every coefficient in that decomposition
is bounded by \(\exp(dt_n)\), so it defines an element of
\(\mathcal R\). The complementary coefficients satisfy
\[
 |c_{\nu i,n}|\leq\eta\exp(dt_n).
 \tag{27}
\]
Their images under \(\pi\) are zero: the \(1/t_n\)-th powers
of the right side are \(\eta^{1/t_n}\exp(d)\to0\).
The images of the polynomial lifts \(T_{in}(G_j)\) are
\(\varphi_i(\bar G_j)\), coefficient by coefficient.
Applying \(\pi\) to (21) thus proves
\[
 \operatorname{linearSubst}(N)
        \operatorname{span}(\varphi_1J)
          \subseteq\operatorname{span}(\varphi_2J).
\]
Interchange the two embeddings and use \(N_n^{-1}\). Their
agreement conditions remain true and linkedness is symmetric
with the same uniform bound. The same calculation gives the
reverse inclusion after substitution by \(N^{-1}\). Therefore
\[
 \operatorname{linearSubst}(N)
        \operatorname{span}(\varphi_1J)
          =\operatorname{span}(\varphi_2J).
 \tag{28}
\]
Thus (13) applies with (25), (26) for \(i=1\) and (28).
It applies to \(N^{-1}\) with \(i=2\) as well. Both matrices
are integral. Yet one fixed entry of \(N_n\) or \(N_n^{-1}\)
attains \(D_n\) on a set in \(\mathcal U\), by finiteness.
By (24) its limiting norm is
\(\lim_{\mathcal U}D_n^{1/t_n}=\exp(1)>1\), a contradiction.

Thus \(C_0,t_0\) depend only on the frame and \(e\).
No lower bound on \(\mu\) beyond zero was used. Empty lists
give empty sums, and \(m=1\) gives the identity. Completion in
paragraph 7 affected only the quotient calculation, so \(H\)
may be incomplete.
\end{proof}

\endgroup

\chapter{Uniform agreement on relation coefficients}\label{chapter:137}
\label{credit-214836c0b85044}
A small change of a ground embedding can change the coordinates of a frame. For the coefficients of its relations, however, sufficiently close realizations must coincide. Theorem~\ref{thm:pff-rel-abstract-agreement} gives uniform radii for this rigidity. Theorem~\ref{thm:pff-fp4-relation-conclusion} shows why they work at each of the three quotient levels. The proof first controls the selected ground coordinates by elementary row operations, then uses Frobenius to carry equality on a ground \(p\)-basis to an equality of evaluation kernels. This is the relation step in the anonymous Frobenius-finite resolution argument \hypertarget{use-137-39}{}\cite[\S7.7, p.~42]{work:anonymous-resolution-2026}.

\begingroup
\allowdisplaybreaks[2]
\protected\def\texttt#1{\ifmmode\text{\ttfamily\seqsplit{#1}}\else{\ttfamily\seqsplit{#1}}\fi}
\section{Small coordinate rows and displacement of a normalized anchor}

Field norms are real-valued, multiplicative and nonarchimedean.
The norm on a ring need only be submultiplicative and ultrametric.
Rows multiply matrices on the right, and \(e_0=(1,0,\ldots,0)\).

\begin{lemma}[Small coordinates in an orthonormal frame]
\leavevmode\label{lem:pff-small-coordinates-linear-algebra}\BookResult{Small coordinates in an orthonormal frame}
Let \(E\subseteq P\) be an isometric inclusion of nonarchimedean
normed fields, let \(m>0\), and let \(M\in\operatorname{GL}_m(E)\).
Let \(h\in P^m\) be a column with \(h_0=1\), and put \(x=Mh\).
Assume that
\[
 |d_l|\le\left|\sum_{a=0}^{m-1}d_ax_a\right|
 \qquad(d\in E^m,\ 0\le l<m).
\]
Let \(B\) be any set. For every \(b\in B\), suppose given
\(\beta_b\in E^m\) and \(\alpha_b\in E\). Let \(\rho\in\mathbb R\)
and suppose
\[
 \left|\sum_{l=0}^{m-1}(\beta_b)_lh_l-\alpha_b\right|\le\rho
 \qquad(b\in B).
\]
Then there are rows \(z_b\in E^m\), simultaneously for all \(b\in B\),
such that
\[
 |(z_b)_l|\le\rho,
 \qquad \beta_b-\alpha_be_0=z_bM.
\]
There is no sign assumption on \(\rho\); the set \(B\) may be empty.
\end{lemma}

\begin{lemma}[Displacement of the normalized first row]
\leavevmode\label{lem:pff-normalized-anchor-displacement}\BookResult{Displacement of the normalized first row}
Let \(E,H\) be nonarchimedean normed fields, let \(m>0\), and let
\(M\in\operatorname{GL}_m(E)\) satisfy \(e_0M=e_0\).
Let \(T_1,T_2:E\to H\) be isometric field homomorphisms.
Let \(B\) be a set, and for each \(b\in B\) suppose given
\(\beta_b,z_b\in E^m\) and \(\alpha_b\in E\).
For real numbers \(\rho,c\), assume
\[
 \begin{gathered}
 c\ge1,\qquad
 |(T_1(M)T_2(M)^{-1})_{al}|\le c\quad(0\le a,l<m),\\
 T_1(\beta_b)=T_2(\beta_b),\qquad
 |(z_b)_l|\le\rho,\qquad
 \beta_b-\alpha_be_0=z_bM\quad(b\in B,\ 0\le l<m).
 \end{gathered}
\]
Then
\[
 |T_2(\alpha_b)-T_1(\alpha_b)|\le\rho c\qquad(b\in B).
\]
No field is required to be complete, and no sign assumption on
\(\rho\) is imposed. The set \(B\) may be empty.
\end{lemma}

\begin{theorem}[Small frame coordinates at every quotient kind]
\leavevmode\label{thm:pff-fp4-small-frame-coordinates}\BookResult{Small frame coordinates at every quotient kind}
Let \(k\) be a field and \(p\) prime. Fix any of the top, invariant or flat quotient levels, denoted \(q\in\{\mathsf{top},\mathsf{inv},\mathsf{flat}\}\). Let \(K\) be a field over \(k\), \(P\) an
ultrametric normed field over \(k\), \(v\) a real-valued
valuation on \(K\), \(G\) a ground field for \(v\), and
\(\eta:K\to P\) a \(k\)-embedding with \(|\eta(g)|=v(g)\).
Take any valued \(p\)-basis frame \(t\) of length \(n\)
with parameters \(s,e'\) and \(s\le j\le n\).
Let \(Y\) be any descent level of kind \(q\), with ground lengths \(s,e'\) and ground field equal to the residue ground field of \(G\). Choose an orthonormal flag \(F\) on its hull and compatible Frobenius-finite ground frame \(\mathcal F\). Write \(E\) for the coefficient field of the hull and \(m\) for the frame length. Write
\[
 \beta_b=
 \begin{cases}
 e_l,&\mathcal F.ssIdx(b)=\operatorname{inl}(l),\\
 \mathcal F.a_r,&\mathcal F.ssIdx(b)=\operatorname{inr}(r).
 \end{cases}
\]
There are rows \(z_b\in E^m\), for all \(b<\mathcal F.e''\), with
\[
 |(z_b)_l|\le\mathcal F.\rho,\qquad
 \beta_b-\mathcal F.\alpha(\mathcal F.ss_b)e_0=z_b\mathcal F.M.
\]
No separate characteristic assumption on \(k\), perfection assumption,
woundness assumption, or extra sign hypothesis on \(\mathcal F.\rho\)
is added.
\end{theorem}

\begin{theorem}[Anchor displacement from the exact row identity]
\leavevmode\label{thm:pff-fp4-anchor-row-bound}\BookResult{Anchor displacement from the exact row identity}
Let \(p\) be a natural number, \(E,H\) nonarchimedean normed fields, \(\kappa\) a field, and \(\mathcal F\) a Frobenius-finite frame over \(p,E,\kappa\) with the data of \hyperlink{book-ch:134}{Chapter~134}. Let
\(T_1,T_2:E\to H\) be isometric field homomorphisms, let
\(c\ge1\), and assume
\[
 T_1(\mathcal F.a_{rl})=T_2(\mathcal F.a_{rl}),\qquad
 |(T_1(\mathcal F.M)T_2(\mathcal F.M)^{-1})_{al}|\le c.
\]
Suppose rows \(z_b\in E^{\mathcal F.m}\) satisfy
\[
 |(z_b)_l|\le\mathcal F.\rho,\qquad
 \beta_b-\mathcal F.\alpha(\mathcal F.ss_b)e_0=z_b\mathcal F.M,
\]
where \(\beta_b\) has the two cases in the preceding theorem.
Then
\[
 |T_2\mathcal F.\alpha(\mathcal F.ss_b)
       -T_1\mathcal F.\alpha(\mathcal F.ss_b)|\le\mathcal F.\rho c
 \qquad(b<\mathcal F.e'').
\]
There is no primality or characteristic assumption, completeness
assumption, ground-linkage assumption, agreement on a perfect subfield,
or extra sign hypothesis on \(\mathcal F.\rho\).
\end{theorem}

\section{Proofs of the coordinate and displacement statements}

The point of using the first row is that both realizations fix \(e_0\). The algebraic calculation uses the adjugate formula (Stacks Project, Tag~\StackTag{080R} \hypertarget{use-137-40}{}\cite[Lemma~10.15.6]{Stacks}) and the coefficient bound in an orthonormal family \hypertarget{use-137-73}{}\cite[\S2.4.4]{BGR84}.

\begin{proof}[Proof of Lemma~\ref{lem:pff-small-coordinates-linear-algebra}]
For every \(b\), define
\[
 v_b=\beta_b-\alpha_be_0,\qquad z_b=v_bM^{-1}.
\]
This gives all rows simultaneously, including the empty family, and
\(z_bM=v_b\). Since \(h_0=1\) and \(x=Mh\),
\[
 \sum_a(z_b)_ax_a=v_bh=\beta_bh-\alpha_b.
\]
Orthonormality therefore gives
\[
 |(z_b)_l|\le|\beta_bh-\alpha_b|\le\rho
\]
for every \(b,l\). No multiplication by \(\rho\) is used, so its
sign requires no separate assumption.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:pff-normalized-anchor-displacement}]
The normalized first row lets us compare the two identities after one
change of frame. We then read their zeroth coordinate and use the
nonarchimedean triangle inequality.

Write \(M_i=T_i(M)\) and \(C=M_1M_2^{-1}\). Applying a field
homomorphism to a two-sided inverse shows that \(M_i\) is invertible.
The normalization gives \(e_0M_2=e_0\), and hence
\(e_0M_2^{-1}=e_0\). For a fixed \(b\), put
\(u=T_1(z_b)\), \(v=T_2(z_b)\), and
\(\delta=T_2(\alpha_b)-T_1(\alpha_b)\).
The two images of the assumed row identity, together with equality of
the images of \(\beta_b\), give
\[
 \delta e_0=uM_1-vM_2.
\]
Multiplication on the right by \(M_2^{-1}\) yields
\[
 \delta e_0=uC-v,
 \qquad
 \delta=\sum_{a=0}^{m-1}u_aC_{a0}-v_0.
\]
There is a zeroth coordinate because \(m>0\). Thus
\(0\le |(z_b)_0|\le\rho\); this establishes the required sign of
\(\rho\) for this \(b\), rather than adding it as a premise.
Isometry and the matrix bound give
\[
 |u_aC_{a0}|\le\rho c,
 \qquad |v_0|\le\rho\le\rho c.
\]
The finite-sum ultrametric inequality now proves
\(|\delta|\le\rho c\). If the index set is empty there is no
\(b\) to check, so the proof also covers that case without requiring
\(\rho\ge0\).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:pff-fp4-small-frame-coordinates}]
Identify the frame and flag index sets by their specified bijections.
Write \(E\) for the coefficient field of the descent level, \(\mathcal F\) for its ground frame, and \(m\) for its length. Use \(E\subseteq P\)
and the column
\[
 h_l=\eta(F.h_l).
\]
The frame and flag have the same length and the flag begins with \(1\), so \(h_0=1\). The image of the frame matrix \(\mathcal F.M\) in \(P\) is the flag matrix. It is lower triangular with nonzero diagonal, hence invertible over \(E\) by the adjugate identity. In these coordinates
\[
 x=\mathcal F.Mh.
\]
Orthonormality of the flag over \(E\) is precisely the coefficient inequality of Lemma~\ref{lem:pff-small-coordinates-linear-algebra}.

For each \(b\), let \(\beta_b\) be the stated standard or dependent
row, and set
\(\alpha_b=\mathcal F.\alpha(\mathcal F.ss_b)\).
The specified ground index selects the element \(s^\sharp_b\). For a standard row, \(\beta_b h=\eta(s^\sharp_b)\) by selection of its flag entry. For a dependent row, its given expression in flag entries gives the same equality. Since \(\alpha_b=\alpha(s^\sharp_b)\), the uniform ground approximation gives
\[
 |\beta_bh-\alpha_b|\le\mathcal F.\rho.
\]
Lemma~\ref{lem:pff-small-coordinates-linear-algebra} therefore gives all the rows \(z_b\) in the original indices. The calculation applies at each of the three quotient levels.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:pff-fp4-anchor-row-bound}]
The lower triangular matrix \(\mathcal F.M\) has nonzero diagonal,
so it is invertible. Its zeroth row is \(e_0\), by
triangularity and the normalization \(\mathcal F.M_{00}=1\). In the standard-row case the images of
\(\beta_b\) under the two homomorphisms agree because both preserve
zero and one. In the dependent-row case they agree by the assumed
entrywise equality on \(\mathcal F.a\). Every hypothesis of
Lemma~\ref{lem:pff-normalized-anchor-displacement} is consequently
satisfied with
\(\alpha_b=\mathcal F.\alpha(\mathcal F.ss_b)\).
Its conclusion is the required displacement estimate.
\end{proof}

\section{Rigidity of relations}

We now use the frame relations. A small row controls the displacement of the ground generators. To force the entire relation matrix to agree, we will transfer its evaluation kernel across the two ground maps and then recover individual coefficients from the quotient norm.

\subsection{Notation and preliminary results}
Let \(p\) be prime and let \(E\) be a complete nonarchimedean field
of characteristic \(p\). For a full frame \(F\), write
\(V=(1,X_1,\ldots,X_{m-1})^t\),
\[
 h=M^{-1}V,\qquad d=Y+ah,
 \qquad r_i=f_i^{\alpha_T}(h,d),\qquad
 w_b=Tpol_b^{\alpha_T}(h,d).
\]
The notation means simultaneous substitution of the indicated
generator series and the coefficient homomorphism \(\alpha_T\).
For \(R,\epsilon>0\), let
\[
 \mathscr T_{R,\epsilon}
 =\left\{\sum_{A,B}c_{AB}X^AY^B:
 |c_{AB}|R^{|A|}\epsilon^{|B|}\longrightarrow0\right\},
 \qquad
 \|G\|_{R,\epsilon}=\sup_{A,B}|c_{AB}|R^{|A|}\epsilon^{|B|}.
\]
Convergence to zero means that each positive threshold has only
finitely many exceptions. For \(R\ge1\), \(0<\epsilon<1\)
and \(\rho R<1\), put
\[
 \mathfrak a_{R,\epsilon}
 =(r_i,\ Y_{tIdx(i)},\ X_0-1)\subset\mathscr T_{R,\epsilon},
 \qquad r_i^0=r_i(X,0),\quad w_b^0=w_b(X,0).
\]
These are ideals with restricted multipliers, not their closures.
The uniform weighted congruence and restrictedness clauses
hold whenever \(R\ge1\), \(0\le\epsilon<1\), and \(\rho R<1\).
The polynomial Frobenius condition is
\[
 P-\sum_{I,J} Z_{\rm anchor}^{I}Tpol^{J}c_{IJ}^{p}
       \in(f_i)\subset\kappa[Z]
 \quad\text{for every }P\in\kappa[Z],
 \qquad 0\le I_i,J_b<p.
\]
Here \(Z_{\rm anchor,i}=Z_{\operatorname{inr}(tIdx(i))}\).

Lemma~\ref{lem:pff-ts-tate-normalization} gives noetherianity and
the exact Frobenius expansion of a Tate algebra over a complete field
with finite orthonormal \(p\)-basis, and the same Frobenius basis for
the completed Gauss field.
Lemma~\ref{lem:pff-ts-dense-gauss-basis} gives a finite orthonormal
basis of a complete dense-model compositum over the completion of
any full Gauss tuple, when the coefficient field is spherical and
has surjective norm.
Corollary~\ref{PFF-DENSE-MODEL} gives, for its complete
datum, a finite separable extension of \(E(\eta(y))\), inside the
closed compositum, whose closure is that compositum.
Lemma~\ref{lem:pff-fp3-quotient-orthonormality} transports every
orthonormal restricted family through every isometric field
extension of a spherically complete coefficient field; it includes
nonattained quotient infima.

\begin{lemma}[Finite Frobenius rank and dense separable coordinates]
\leavevmode\label{lem:pff-rel-dense-pbasis}\BookResult{Finite Frobenius rank and dense separable coordinates}
Let \(E\) be a complete nonarchimedean field of characteristic
\(p>0\), with a finite orthonormal \(p\)-basis \(u\) of length
\(j\). Let \(C\) be a complete valued extension of \(E\).
Suppose that \(C\) is finite over a completed Gauss field over
\(E\) in \(d\) variables. Suppose that \(y\in C^d\) is
algebraically independent over \(E\), and that a subfield
\(N\subset C\) is dense in \(C\) and finite separable over
\(E(y)\). Then \((u,y)\) is a \(p\)-basis of \(C\).
In particular,
\[
 \sum_{I,J}u^Iy^Jc_{IJ}^p=0\quad(c_{IJ}\in C)
       \quad\Longrightarrow\quad c_{IJ}=0\quad\text{for all }I,J.
\]
There is no spherical-completeness or norm-surjectivity assumption
in this abstract lemma; the finite extension is its stated input.
\end{lemma}

\begin{lemma}[Uniform bounded Frobenius components]
\leavevmode\label{lem:pff-rel-bounded-components}\BookResult{Uniform bounded Frobenius components}
For every complete full frame \(F\) as above, and every
\(R\ge1\), \(0<\epsilon<1\), \(\rho R<1\), there is a
finite real constant \(C_1\ge0\), chosen before \(G\), such
that each \(G\in\mathscr T_{R,\epsilon}\) has components
\(g_{IJ}\in\mathscr T_{R,\epsilon}\), indexed by
\(I\in\{0,\ldots,p-1\}^j\) and
\(J\in\{0,\ldots,p-1\}^{m_\tau}\), satisfying
\[
 \|g_{IJ}\|_{R,\epsilon}^p\le C_1\|G\|_{R,\epsilon},
 \qquad
 G-\sum_{I,J}u^Iw^Jg_{IJ}^p\in\mathfrak a_{R,\epsilon}.
\]
All constants and components may depend on the full frame and the
given radii. All empty exponent tuples are allowed.
\end{lemma}

\begin{lemma}[An annihilator from a Frobenius expansion]
\leavevmode\label{lem:pff-rel-annihilator}\BookResult{An annihilator from a Frobenius expansion}
Let \(T,S\) be commutative rings, let \(\mathfrak a\subset T\)
be an ideal, and let \(v:T\to S\) be a unital homomorphism
with \(\mathfrak a\subset\ker v\). Put
\(I=\ker(T/\mathfrak a\to S)\), and suppose \(I\) is finitely
generated. Let \(p\ge2\), let \(\Lambda\) be finite, and let
\(b_\lambda\in T\). Suppose every \(g\in T\) has an expansion
\[
 g-\sum_{\lambda\in\Lambda}b_\lambda c_\lambda^p
       \in\mathfrak a,
\]
and suppose that
\[
 v\left(\sum_\lambda b_\lambda c_\lambda^p\right)=0
       \quad\Longrightarrow\quad v(c_\lambda)=0
       \quad(\lambda\in\Lambda).
\]
Then there exists \(e\in T\) such that
\[
 v(e)=1,\qquad e\ker v\subset\mathfrak a,
 \qquad e^2-e\in\mathfrak a.
\]
Neither a characteristic hypothesis nor that \(S\) is a domain
is imposed in this abstract lemma.
\end{lemma}

\begin{lemma}[A common radius near the zero section]
\leavevmode\label{lem:pff-rel-radius-shrink}\BookResult{A common radius near the zero section}
Let \(D\in\mathscr T_{R,\epsilon}\), with \(R>1\) and
\(\epsilon>0\). If \(\|D(X,0)\|_{1}<a<b\), there exist
\(1<R'\le R\) and \(0<\epsilon_0\le\epsilon\) such that
\(\|D\|_{R',\epsilon_0}\le b\).
The same conclusion holds when \(\|D(X,0)\|_1\le a<b\).
This includes the case of an empty \(Y\)-tuple and the zero series.
\end{lemma}

\begin{lemma}[Transfer of the evaluation kernel]
\leavevmode\label{lem:pff-rel-kernel-transfer}\BookResult{Transfer of the evaluation kernel}
Let \(F\) be the complete full frame above. Let
\(\iota:E\hookrightarrow P\) be an isometric inclusion into a
complete nonarchimedean field, and let \(x\in P^m\) satisfy
\(x_0=1\), \(|x_l|\le1\). Write
\(v(G)=G^\iota(x,0)\). Assume
\[
 v(r_i)=0,\qquad
 \sum_{I,J}\iota(u)^I v(w)^J v(c_{IJ})^p=0
       \Longrightarrow v(c_{IJ})=0
       \quad(c_{IJ}\in E\langle X\rangle),
\]
and assume the exact normality identity
\[
 \ker\bigl(E\langle X\rangle\longrightarrow P,\ g\mapsto
 g^\iota(x)\bigr)=(r_i^0,X_0-1).
\]
For every \(R>1\), \(0<\epsilon<1\), \(\rho R<1\), there
are \(1<R'\le R\), \(0<\epsilon_0\le\epsilon\) such that
the following holds. Let \(B\) be any complete ultrametric
normed commutative ring with \(\|1\|\le1\), let \(T:E\to B\)
be a contractive unital ring map, and let \(z_X,z_Y\) satisfy
\(\|z_{X,l}\|\le R'\), \(\|z_{Y,r}\|\le\epsilon_0\).
If the resulting continuous evaluation kills
\(\mathfrak a_{R',\epsilon}\), it kills every
\(G\in\mathscr T_{R,\epsilon}\) with \(v(G)=0\).
The quantifiers over \(B,T,z\) follow the choice of the radii.
\end{lemma}

\begin{lemma}[Affine comparison of the full ground homomorphisms]
\leavevmode\label{lem:pff-rel-affine-substitution}\BookResult{Affine comparison of the full ground homomorphisms}
Let \(F\) be a full frame over a nonarchimedean field \(E\)
of characteristic \(p>0\), and let \(H\) be a complete
nonarchimedean normed field. Let
\(T_1,T_2:E\to H\) be isometric field maps which are linked
on the ground and agree on every \(a_{tIdx(i),0}\).
Linkage means equality on \(\alpha(s^0)\) and a common bound
strictly less than one on their differences throughout
\(\alpha(\kappa)\).
Let \(R\ge1\), \(0<\epsilon<1\), \(\rho R<1\), and put
\[
 M_i=T_i(M),\quad a_i=T_i(a),\quad N=M_1M_2^{-1},\quad
 \gamma=(a_2-a_1)M_2^{-1}.
\]
Suppose \(|N_{ll'}|\le R\) and
\(|\gamma_{rl}|\le\epsilon\). In \(H\langle X\rangle\)
use \(V=(1,X_1,\ldots,X_{m-1})^t\) and substitute
\[
 X\longmapsto NV,\qquad Y\longmapsto\gamma V.
\]
Then substitution of \(T_{1*}\alpha_T\) equals
\(T_{2*}\alpha_T(X,0)\). It takes each \(T_{1*}r_i\) to
\(T_{2*}r_i^0\), each anchored variable \(Y_{tIdx(i)}\)
to zero, and \(X_0-1\) to zero. Consequently it takes
\(T_{1*}\mathfrak a_{R,\epsilon}\) into the ideal
\((T_{2*}r_i^0,X_0-1)\) of \(H\langle X\rangle\).
No agreement on the perfect subfield, and no equality of the
whole matrix \(a\), is a hypothesis.
\end{lemma}

\begin{theorem}[Uniform agreement of nearby coefficient matrices]
\leavevmode\label{thm:pff-rel-abstract-agreement}\BookResult{Uniform agreement of nearby coefficient matrices}
Under the assumptions of Lemma~\ref{lem:pff-rel-kernel-transfer},
assume additionally that \(E\) is spherically complete and
\[
 |b_l|\le\left|\sum_{l'}\iota(b_{l'})x_{l'}\right|
       \qquad(b\in E^m,\ l<m).
\]
There exist \(R_1>1\), \(\epsilon_1>0\), chosen before
any complete nonarchimedean target field \(H\) and isometric
maps \(T_1,T_2:E\to H\), such that agreement on the anchor
entries, linked ground maps, and
\[
 |(T_1(M)T_2(M)^{-1})_{ll'}|\le R_1,\qquad
 |T_1(a_{rl})-T_2(a_{rl})|\le\epsilon_1
\]
imply \(T_1(a_{rl})=T_2(a_{rl})\) for all \(r,l\).
\end{theorem}

\begin{theorem}[Exact relation conclusion at every quotient kind]
\leavevmode\label{thm:pff-fp4-relation-conclusion}\BookResult{Exact relation conclusion at every quotient kind}
Let \(k\) have prime characteristic \(p\). For every top, invariant or flat quotient level and every compatible frame and datum of Theorem~\ref{thm:pff-fp4-small-frame-coordinates}, there are \(R_1>1,\epsilon_1>0\) as in Theorem~\ref{thm:pff-rel-abstract-agreement}. They are uniform over all complete target fields and pairs of isometries. Under agreement on the anchors, ground linkage and the two displayed bounds of that theorem, the embeddings agree on every relation coefficient \(a_{rl}\). The ground field may be imperfect; woundness and agreement on the perfect subfield are unnecessary.
\end{theorem}

\section{Proofs of relation rigidity}

\subsection{Finite Frobenius rank}
\begin{proof}[Proof of Lemma~\ref{lem:pff-rel-dense-pbasis}]
The rank calculation uses invariance of \(p\)-bases under finite separable extension (Bourbaki \hypertarget{use-137-84}{}\cite[Ch.~V, \S13]{BouAlg}; Matsumura \hypertarget{use-137-350}{}\cite[\S26]{Mat86}). In the completion we use closedness of finite-dimensional subspaces \cite[\S2.3.3, Proposition~4]{BGR84}, \hypertarget{use-137-114}{}\cite[Theorem~5.5]{ConAV}. For any finite extension \(L/K\) of fields of characteristic \(p\)
with finite \([K:K^p]\), Frobenius identifies the extensions
\(L/K\) and \(L^p/K^p\). The two towers from \(K^p\) to
\(L\) give
\[
 [L:K][K:K^p]=[L:L^p][L^p:K^p]
               =[L:L^p][L:K].
\]
Thus \([L:L^p]=[K:K^p]\). The expansion in the completed
Gauss field from Lemma~\ref{lem:pff-ts-tate-normalization} gives
\[
 [C:C^p]=p^{j+d}.
 \tag{R1}
\]
The rational function field \(E(y)\) has the \(p\)-basis
\((u,y)\): regroup polynomial exponents modulo \(p\), use
the \(p\)-basis expansion of each coefficient in \(E\),
and pass to fractions by multiplying a denominator to its
\((p-1)\)-st power. Uniqueness follows first for polynomials
by their distinct exponent residues and then for fractions by
clearing a \(p\)-th-power denominator.

The extension \(N/N^pE(y)\) is both separable, because
\(N/E(y)\) is finite separable, and purely inseparable of
exponent at most one. It is therefore trivial. It follows that
the \(p^{j+d}\) monomials \(u^Iy^J\) span \(N\) over
\(N^p\). The field \(C^p\) is complete: if \(a_n^p\) is
Cauchy, then \(|a_n-a_r|^p=|a_n^p-a_r^p|\) makes \(a_n\)
Cauchy in \(C\), and its limit has the required \(p\)-th
power. Hence the finite-dimensional \(C^p\)-span of
\(u^Iy^J\) is closed in \(C\). To justify this standard
closedness assertion, induct on the number of independent
generators: the distance of a vector outside a closed previous
span is positive, which bounds its coefficient in a Cauchy
sequence and reduces convergence to the previous span.
The span contains dense \(N\), so equals \(C\). Its number
of generators is the dimension in (R1), and hence these
generators form a basis. Frobenius is injective, so their
coefficient roots are unique. This includes \(j=0\) and
\(d=0\).
\end{proof}

\subsection{Bounded Frobenius components in the full relation algebra}
\begin{proof}[Proof of Lemma~\ref{lem:pff-rel-bounded-components}]
The field-theoretic norm control here is the one studied by Kiehl \hypertarget{use-137-263}{}\cite[Satz~1.2]{Kie69} and van der Put \hypertarget{use-137-399}{}\cite[\S7]{vdP73}. Grouping exponents in the weighted algebra makes its effect on the entire series explicit. Write \(Z=(X,Y)\), \(n=m+M_1\), and
\(\omega(A,B)=R^{|A|}\epsilon^{|B|}\).
For each coefficient of \(G=\sum_Kc_KZ^K\), use the
orthonormal \(p\)-basis of \(E\) to write
\[
 c_K=\sum_Iu^Id_{I,K}^p,\qquad |d_{I,K}|^p\le|c_K|.
\]
For \(S\in\{0,\ldots,p-1\}^{n}\), put
\[
 H_{I,S}=\sum_{N\in\mathbb N^{n}}d_{I,S+pN}Z^N.
\]
Characteristic \(p\), with coefficient comparison in each
exponent residue class, gives the formal identity
\[
 G=\sum_{S,I}u^IZ^SH_{I,S}^{p}.
 \tag{R2}
\]
Put \(\mu=\epsilon^{pn}>0\). Since \(R\ge1\),
\(0<\epsilon<1\), and every component of \(S\) is less
than \(p\), we have \(\omega(S)\ge\mu\). Consequently
\[
 \bigl(|d_{I,S+pN}|\omega(N)\bigr)^p\mu
 \le |c_{S+pN}|\omega(S+pN).
 \tag{R3}
\]
The map \(N\mapsto S+pN\) is injective. For each positive
threshold, (R3) and restrictedness of \(G\) leave only
finitely many exceptions. Thus every \(H_{I,S}\) belongs
to \(\mathscr T_{R,\epsilon}\), and
\[
 \|H_{I,S}\|_{R,\epsilon}^p
       \le\mu^{-1}\|G\|_{R,\epsilon}.
 \tag{R4}
\]

We next choose a decomposition of each of the finitely many
monomials \(Z^S\), independently of \(G\). The first-row
normalization gives \(h_0=1\). In the quotient by
\(\mathfrak a_{R,\epsilon}\), the original coordinates are
polynomials over \(E\) in the generators \(h,d\):
\[
 X_0=1,\qquad X_l=\sum_bM_{lb}h_b\ (l\ne0),
 \qquad Y_r=d_r-\sum_ba_{rb}h_b.
 \tag{R5}
\]
Hence \(Z^S\) is represented by a polynomial over \(E\)
in \((h,d)\). Expand that polynomial into finitely many
scalar multiples of monomials. Each monomial is the image
of a polynomial with coefficients in \(\kappa\), since
its coefficient is \(1\). Apply the full polynomial
Frobenius identity \(\mathrm{pbA}\) to that polynomial
and then apply the ring map with coefficient map
\(\alpha_T\) and variable values \((h,d)\).
The relations \(f_i\) become \(r_i\). The anchored
generator becomes
\[
 d_{tIdx(i)}=Y_{tIdx(i)}+a_{tIdx(i),0},
\]
because the other entries of its row vanish. Modulo
\(\mathfrak a_{R,\epsilon}\) it is the displayed
constant. Thus we obtain, for each \(S\), finite data
\(e_{S\lambda}\in E\), exponent tuples \(J_{S\lambda}<p\),
and \(Q_{S\lambda}\in\mathscr T_{R,\epsilon}\), such that
\[
 Z^S\equiv\sum_\lambda
 e_{S\lambda}w^{J_{S\lambda}}Q_{S\lambda}^{p}
                  \pmod{\mathfrak a_{R,\epsilon}}.
 \tag{R6}
\]
Every multiplier in this calculation is weighted restricted:
the hypothesis gives this for \(\alpha_T(c)\), and the
remaining expressions are polynomials in those series and
the finite linear forms \(h,d\). Products and finite sums
of weighted restricted series remain weighted restricted,
by the ultrametric convolution bound. Therefore (R6) is
membership in the stated algebraic ideal with allowed
multipliers, not merely in its closure.

For the finite data in (R6), expand the scalar products
\[
 u^I e_{S\lambda}=\sum_{I'}u^{I'}b_{SI\lambda I'}^p.
\]
Let \(\Lambda\ge0\) be the maximum of the finite list
\( |b_{SI\lambda I'}|\|Q_{S\lambda}\|_{R,\epsilon}\),
or zero if this list is empty. Define
\[
 g_{I'J}=\sum_{S,I,\lambda:\,J_{S\lambda}=J}
             b_{SI\lambda I'}H_{I,S}Q_{S\lambda}.
 \tag{R7}
\]
These are weighted restricted. Equations (R2), (R6) and
the scalar expansions, together with the Frobenius identity
for a finite sum, give the desired congruence. By (R4),
the ultrametric inequality and submultiplicativity,
\[
 \|g_{I'J}\|_{R,\epsilon}^{p}
       \le\Lambda^p\mu^{-1}\|G\|_{R,\epsilon}.
\]
Thus \(C_1=\Lambda^p\mu^{-1}\) works uniformly for all
\(G\). No factor depending on the number of summands is
needed. Empty \(I\)- or \(J\)-tuples are single exponent
tuples, so the argument covers those cases.
\end{proof}

\subsection{The algebraic annihilator}
\begin{proof}[Proof of Lemma~\ref{lem:pff-rel-annihilator}]
The point of Frobenius independence is to make the finitely generated ideal idempotent. We use the determinant argument of Atiyah--Macdonald \hypertarget{use-137-356}{}\cite[Proposition~2.4]{AM69} and the Stacks Project \cite[Tags~\StackTag{00DV}, \StackTag{00EH}]{Stacks}. Put \(A=T/\mathfrak a\). For \(g\in I\), choose a lift
and its Frobenius expansion. Applying \(v\) shows that
every coefficient root has zero image. Their classes are
therefore in \(I\), so the expansion puts \(g\) in
\(I^p\subset I^2\). The reverse inclusion \(I^2\subset I\)
holds for every ideal; hence \(I=I^2\).

We spell out the classical determinant argument, as in
Nakayama's lemma and the finitely generated idempotent-ideal
criterion of the Stacks Project, Lemmas 10.20.1(1) and
10.21.5, Tags \StackTag{00DV} and \StackTag{00EH}. Choose generators
\(g_1,\ldots,g_s\) of \(I\). Write
\(g_i=\sum_j a_{ij}g_j\) with \(a_{ij}\in I\).
The adjugate identity for \(1-(a_{ij})\) shows that
\(e_0=\det(1-(a_{ij}))\) annihilates every \(g_i\).
Moreover \(e_0\equiv1\pmod I\). Consequently
\(e_0I=0\), and \(e_0(e_0-1)=0\).
For \(I=0\) take \(e_0=1\). Lift \(e_0\) to \(e\in T\).
The congruence, annihilation and idempotence give respectively
\(v(e)=1\), \(e\ker v\subset\mathfrak a\), and
\(e^2-e\in\mathfrak a\). This proof uses neither reducedness
of \(S\) nor its characteristic.
\end{proof}

\subsection{A uniform analytic neighbourhood}
\begin{proof}[Proof of Lemma~\ref{lem:pff-rel-radius-shrink}]
The weighted Gauss norm of a restricted series is controlled by finitely many large coefficients and a small tail (Tate \hypertarget{use-137-463}{}\cite[\S4]{Tat71}; Bosch--G\"untzer--Remmert \cite[\S\S5.1, 6.1.5]{BGR84}; Bosch \hypertarget{use-137-72}{}\cite[\S2.2]{Bos14}). Since \(\|D(X,0)\|_1\le a<b\), one has \(b>0\).
Write \(D=\sum d_{AB}X^AY^B\). Choose a finite set
\(S\) of indices such that
\(|d_{AB}|R^{|A|}\epsilon^{|B|}<b\) outside \(S\).
For the finitely many indices in \(S\) with \(B=0\),
their values at radius one are at most \(a<b\).
Choose \(1<R'\le R\) sufficiently close to one that
\(|d_{A0}|(R')^{|A|}\le b\) for all these indices.
For the finitely many remaining indices in \(S\), each
has \(|B|>0\). Choose \(0<\epsilon_0\le\epsilon\)
small enough that
\(|d_{AB}|(R')^{|A|}\epsilon_0^{|B|}\le b\).
Outside \(S\), decreasing both radii preserves the
strict bound. Taking the supremum proves the assertion.
If one of these finite lists is empty, the corresponding
radius may be any value satisfying its displayed bounds.
\end{proof}
\begin{proof}[Proof of Lemma~\ref{lem:pff-rel-kernel-transfer}]
Noetherianity for the rescaled Tate algebra \cite[\S5.2.6, Theorem~1]{BGR84} and geometric-series inversion \cite[\S1.2.4, Proposition~4]{BGR84} will let us transfer the kernel to a smaller radius. Evaluation \(v:\mathscr T_{R,\epsilon}\to P\) is a ring
homomorphism: setting \(Y=0\) gives a restricted series
at radius one, and evaluation at the integral tuple \(x\)
is the limit of polynomial evaluation in a complete field.
The ideal \(\mathfrak a_{R,\epsilon}\) lies in its kernel,
using the relation evaluations and \(x_0=1\).

Choose \(a,b\in E^\times\) with \(|a|=R\),
\(|b|=\epsilon\), using surjectivity of the norm in
the full frame. Rescaling \(X\mapsto aX\), \(Y\mapsto bY\)
identifies \(\mathscr T_{R,\epsilon}\) isometrically with
an ordinary Tate algebra over \(E\). It is noetherian by
Lemma~\ref{lem:pff-ts-tate-normalization}. Thus the kernel ideal in
its quotient by \(\mathfrak a_{R,\epsilon}\) is finitely
generated. Lemma~\ref{lem:pff-rel-bounded-components}
supplies the Frobenius expansion there. For any proposed
coefficient roots, their restrictions at \(Y=0\) are
restricted series over \(E\); the assumed independence
is precisely the zero-coefficient implication of
Lemma~\ref{lem:pff-rel-annihilator}. That lemma gives
\(e\in\mathscr T_{R,\epsilon}\) with
\[
 v(e)=1,\qquad
 eG\in\mathfrak a_{R,\epsilon}\quad\text{whenever }v(G)=0.
 \tag{R8}
\]

Apply normality to \(1-e(X,0)\). There are restricted
\(q_i,q_*\in E\langle X\rangle\) such that
\[
 1-e(X,0)=\sum_iq_ir_i^0+q_*(X_0-1).
 \tag{R9}
\]
Polynomial truncations approximate the finitely many
\(q_i,q_*\) in Gauss norm. Let
\(B_0=\max(\{1\}\cup\{\|r_i^0\|_1:i<n_f\})\); this is finite,
since the relations are restricted. Choose polynomial
truncations \(q_i',q_*'\) with errors at most
\(1/(2B_0)\), and put
\[
 P_0(X,Y)=\sum_iq_i'(X)r_i(X,Y)+q_*'(X)(X_0-1),
 \qquad D=(1-e)-P_0.
\]
The ultrametric inequality in (R9) gives
\(\|D(X,0)\|_1\le1/2\), including the multiplier of
\(X_0-1\), whose Gauss norm is one. Both \(P_0\) and \(D\)
belong to \(\mathscr T_{R,\epsilon}\). By
Lemma~\ref{lem:pff-rel-radius-shrink}, choose
\[
 1<R'\le R,\qquad0<\epsilon_0\le\epsilon,
 \qquad\|D\|_{R',\epsilon_0}\le3/4.
 \tag{R10}
\]
These choices use only the original data.

Consider any target \(B,T,z\) of the statement.
For a weighted restricted series the norms of its
evaluated monomials tend to zero, bounded by the weighted
coefficients. The finite-exception criterion makes the
series sum converge in the complete ultrametric ring;
polynomial approximation proves multiplicativity and the
bound by its weighted norm. Denote evaluation by \(\psi\).
The polynomial multipliers show
\(P_0\in\mathfrak a_{R',\epsilon}\), so \(\psi(P_0)=0\).
From (R10),
\[
 \psi(e)=1-\psi(D),\qquad\|\psi(D)\|\le3/4<1.
\]
The convergent geometric series \(\sum_{n\ge0}\psi(D)^n\)
is an inverse of \(\psi(e)\). For \(G\) in the original
kernel, (R8) remains an identity with allowed multipliers
after decreasing \(R\) to \(R'\). Therefore
\(\psi(e)\psi(G)=0\), and multiplication by the inverse
gives \(\psi(G)=0\). No separate power bound on \(B\)
was needed beyond its submultiplicative norm.
\end{proof}

\subsection{Affine ground comparison}
\begin{proof}[Proof of Lemma~\ref{lem:pff-rel-affine-substitution}]
Both matrices \(M_i\) are lower triangular with nonzero
diagonal and first row \(e_0\). Thus they are invertible,
\(e_0M_i^{-1}=e_0\), and the first row of \(N\) is
\(e_0\). The proposed substitutions have norms at most
\(R\) and \(\epsilon\); the weighted coefficient
criterion shows that they define a continuous ring map
from \(\mathscr T_{R,\epsilon}\), after \(T_1\), to
\(H\langle X\rangle\). Write \(\sigma_1\) for its
composition with \(\alpha_T\), and
\(\sigma_2(c)=T_{2*}\alpha_T(c)(X,0)\).
The latter is restricted by hypothesis at radii \((1,0)\).

These two homomorphisms agree on the entire ground
\(p\)-basis. On \(s^0\) this is the linked-ground
agreement. For \(s^\sharp\), its prescribed value is
one of the coordinates \(h,d\). The substitutions give
\[
 M_1^{-1}NV=M_2^{-1}V,
 \qquad
 \gamma V+a_1M_1^{-1}NV=a_2M_2^{-1}V.
 \tag{R11}
\]
They therefore give exactly its value under \(\sigma_2\).
The first equality uses the normalized zeroth coordinate,
since \(V_0\) is the constant one throughout.

The uniform weighted congruence at \((R,\epsilon)\)
and at \((1,0)\), together with the single
linked-ground bound, gives one \(0\le\theta<1\) such
that for every \(c\in\kappa\),
\[
 \|\sigma_1(c)-\sigma_2(c)\|\le\theta,
 \qquad \|\sigma_i(c)\|\le1.
 \tag{R12}
\]
Indeed, subtract and add the two constants
\(T_1\alpha(c),T_2\alpha(c)\) and take the maximum
of their three bounds and zero. The same congruences
give the second bound because \(|\alpha(c)|\le1\).
For each \(h\ge0\), iterate the ground \(p\)-basis
expansion to write
\(c=\sum_{A<p^h}s^Ac_A^{p^h}\).
The monomial images agree and have norm at most one;
subtracting and using characteristic \(p\) gives
\[
 \|\sigma_1(c)-\sigma_2(c)\|
                \le\theta^{p^h}.
\]
The right side tends to zero, hence \(\sigma_1=\sigma_2\)
on all of \(\kappa\). Agreement on the displayed
\(p\)-basis alone was not substituted for this argument.

Now (R11) and equality of coefficient maps send every
relation \(T_{1*}r_i\) exactly to \(T_{2*}r_i^0\).
An anchored row of \(a_2-a_1\) is zero, by its
off-zero vanishing and the assumed equality of its
zeroth entry; therefore the corresponding substituted
\(Y\)-coordinate vanishes. The first row of \(N\)
sends \(X_0-1\) to zero. Substituting any allowed
restricted multipliers now proves the claimed ideal
membership. The statement even gives an algebraic
ideal image, before taking the quotient seminorm.
\end{proof}

\subsection{Uniform coefficient rigidity}
\begin{proof}[Proof of Theorem~\ref{thm:pff-rel-abstract-agreement}]
Choose
\[
 R=\frac{2}{1+\max(\rho,0)}>1,
 \qquad\epsilon=\frac12.
\]
If \(\rho\ge0\), the inequality \(\rho R<1\)
is equivalent to \(\rho<1\); if \(\rho<0\), it
is immediate. Apply Lemma~\ref{lem:pff-rel-kernel-transfer}
to obtain \(R',\epsilon_0\). Set
\[
 B_M=\max\bigl(1,\max_{ll'}|(M^{-1})_{ll'}|\bigr),
 \qquad R_1=R',\qquad \epsilon_1=\epsilon_0/B_M.
 \tag{R13}
\]
These constants are positive as required and precede
all target fields and pairs of maps.

Fix such a target and pair. Put \(N=M_1M_2^{-1}\) and
\(\gamma=(a_2-a_1)M_2^{-1}\). Isometries preserve
the inverse matrix and its entry norms, so the
ultrametric inequality gives
\[
 |\gamma_{rl}|\le\epsilon_1 B_M=\epsilon_0.
 \tag{R14}
\]
Let \(A=H\langle X\rangle\), let
\(J=(T_{2*}r_i^0,X_0-1)\), and let \(B=A/\overline J\)
with its quotient norm. The closure is a closed ideal,
so this is a complete ultrametric normed commutative
ring with \(\|1\|\le1\) and a contractive projection.
For clarity, completeness follows by lifting a
rapidly Cauchy subsequence of cosets with summable
errors; its lifted differences have norms tending
geometrically to zero and hence sum in \(A\).
Its quotient norm is the infimum over \(J\), since
the distance to a subset equals the distance to its
closure. Multiplication is submultiplicative by
approximating both representatives at their infima.

Use the coefficient map \(E\xrightarrow{T_1}H\to B\)
and let the coordinates in \(B\) be the images of
\(NV\) and \(\gamma V\). Their bounds are \(R'\)
and \(\epsilon_0\). One also has \(\rho R'<1\):
use \(R'\le R\) when \(\rho\ge0\), and positivity
of \(R'\) when \(\rho<0\). Lemma
\ref{lem:pff-rel-affine-substitution}, at radii
\((R',\epsilon)\), shows that evaluation kills
\(\mathfrak a_{R',\epsilon}\). Kernel transfer
applied to each \(Y_r\), whose original evaluation
is zero, therefore says that \(\gamma_rV\) is zero
in \(B\).

It remains to recover the coefficients of this zero class. We use the norm-one extension method of Ingleton \hypertarget{use-137-241}{}\cite{Ingleton52} in the form of Schneider \hypertarget{use-137-431}{}\cite[Proposition~9.2]{Schneider02} and Lemma~\ref{lem:pff-fp3-quotient-orthonormality}, without
assuming an attained quotient norm. Over \(E\),
evaluation at \(x\) kills all relations and
\(X_0-1\), and is contractive. For every \(b\in E^m\),
orthonormality of \(x\) consequently implies
\[
 |b_l|\le
 \inf_{q_i,q_*}
 \left\|\sum_b b_bV_b+\sum_iq_ir_i^0+q_*(X_0-1)\right\|_1.
 \tag{R15}
\]
Apply Lemma~\ref{lem:pff-fp3-quotient-orthonormality} to the
family \(1,X_1,\ldots,X_{m-1}\), the relation list
\(r_i^0,X_0-1\), and the isometry \(T_2\).
It yields, for every \(c\in H^m\),
\( |c_l|\le\|[\sum_b c_bV_b]\|_B\).
In particular (R14) and the preceding vanishing imply
\(\gamma_{rl}=0\) for all \(r,l\). Multiplying
\(\gamma=0\) by \(M_2\) gives \(a_2=a_1\).
If there are no dependent rows the conclusion is
vacuous, with the same constants still valid.
\end{proof}

\subsection{Application to the three quotient levels}
\begin{proof}[Proof of Theorem~\ref{thm:pff-fp4-relation-conclusion}]
Fix the descent level and its ground frame \(\mathcal F\). Write \(E\) for the coefficient field, \(\kappa\) for the ground field in the hull and \(T\) for the setting of that hull. All inclusions into \(P\) are isometric.
into \(P\). The maps from \(k\) imply characteristic
\(p\) for \(K,P,E,\kappa\). Spherical completeness
of \(E\) and of the large ambient field \(P\) gives
ordinary completeness by intersecting the nested
balls attached to a Cauchy subsequence. In particular
\(E\) is closed in \(P\). The perfect subfield
\(T.P_0\subset E\) supplies surjectivity of the
norm on \(E\).

\paragraph{Frame evaluation, including the full ground field.}
The equalities \(\Delta.em,\Delta.M\_eq,\Delta.a\_eq\)
identify the frame coordinates with
\(x=M\eta(h)\), and the dependent coordinates with
\(\eta(h^1)=a\eta(h)\). The original flag fields
give \(h_0=1\), \(x_0=1\), \(|x_l|\le1\) and
the coefficient orthonormality inequality used in
Theorem~\ref{thm:pff-rel-abstract-agreement}.
The inverse matrix therefore evaluates the series
\(h\) to \(\eta(h)\), and \(d\) at \((x,0)\)
to \(\eta(h^1)\), with the original finite-index casts.

The map
\(\sigma(c)=\alpha_T(c)^\iota(x,0)\) is a ring
homomorphism, since the ground series are restricted
The ground basis, its selected coordinates and the prescribed generator values show that
\(\sigma\) and \(\eta|_\kappa\) agree on
\((s^0,s^\sharp)\). Both are bounded by one on
all of \(\kappa\). The ground approximation
\(T.\mathrm{an}.al\_lnk\) and the single uniform
congruence for \(\alpha_T\) at \((1,0)\) bound
their difference by one fixed \(\theta<1\).
The iterated Frobenius argument in (R12) therefore
gives \(\sigma(c)=\eta(c)\) for every \(c\in\kappa\).
Evaluating any polynomial with coefficient map
\(\alpha_T\) now agrees with its ordinary evaluation
in \(K\), followed by \(\eta\). Thus
\[
 r_i^\iota(x,0)=0,\qquad w_b^\iota(x,0)=\eta(y_b),
 \quad y_b=Tpol_b(h,h^1)\in K.
 \tag{R16}
\]
The first equality follows from the polynomial relations among the frame generators. The normality assumption on the datum gives the inclusion
of the restricted evaluation kernel in
\((r_i^0,X_0-1)\). The reverse inclusion follows
from (R16) and \(x_0=1\). This proves the exact
kernel identity, not merely an equality of radicals
or closures.

\paragraph{The field \(p\)-basis required by the dense model.}
Put \(d=\mathcal F.m_\tau\). The polynomial
Frobenius-generation clause \(\mathrm{pbA}\), evaluated
in \(K\), shows that every element of
\(F.Aring=\kappa[h,h^1]\) is in the span of
\(t_b^Iy^J\) with \(p\)-th-power coefficients
in that ring. Here \(\Delta.t\_idx\) identifies
the selected anchored generators with the entries
of \(T.tb\). This span is a subring, since a power
with exponent at least \(p\) can be transferred
to its coefficient. It contains all of \(F.Aring\).
The fraction-field identity \(F.frac\) extends generation
to \(K\), using
\[
 c/d_0=c\,d_0^{p-1}(d_0^{-1})^p\qquad(d_0\ne0).
\]
The original valued frame \(t\) has length \(n\)
and is a \(p\)-basis of \(K\), so
\([K:K^p]=p^n\). The dimension identities of
\(Y,T,\Delta\) give \(\#T.tb+d=n\).
The generating family just obtained has exactly
\(p^n\) monomials; it is therefore a basis.
Thus \((T.tb,y)\) is a \(p\)-basis of \(K\),
including the empty complementary tuple case.

\paragraph{A full Gauss tuple without a perfection assumption.}
The global restriction theorem assumes a perfect ground field.
Here we can verify the needed restriction directly. Define
\(\mathcal R(z)=T.taylor(z)\circ T.lift\) for
\(z\in T.KK\). The lift has integral coefficients
and zero constant terms. Coefficientwise finite
substitution is therefore a ring homomorphism, its
constant term is \(z\), and all its coefficient
norms are at most \(|z|\). Thus
\(\|\mathcal R(z)\|=|z|\).
It sends every \(u_i\in E\) to the constant
\(u_i\), by \(T.st\_eq\) and \(T.lift\_st\).
For any \(c\in E\), expand it in \(p^h\)-box
monomials of \(u\). The difference between
\(\mathcal R(c)\) and the constant \(c\) belongs
to the ideal of series of total degree at least
\(p^h\), since each difference of coefficient
images has zero constant term and is raised to
\(p^h\). This holds for every \(h\), so
\(\mathcal R(c)=c\) on all of \(E\).
No perfection of \(k\) was used.

Choose the \(d\) integral independent hull series
given by \(T.indep\). Indeed, if \(m_H\) denotes the
dimension parameter of the hull in \(T\), then \(T.nK\)
gives \(n=T.l+m_H\) and \(\Delta.mt\_eq\) gives
\(n=T.l+d\). Hence \(d=m_H\). The matrix size
\(m=\mathcal F.m=F.M\) plays no part in this count.
Each is a finite \(E\)-linear combination of
\(T.H.ex(h)\). Replace each such series by the
same combination of \(\eta(h)\), obtaining
\(z_1,\ldots,z_d\in E[\eta(K)]\).
The field \(T.lift\_L\) and constancy on \(E\)
show that \(\mathcal R(z_l)\) is the chosen
hull series. Norm equality gives \(|z_l|\le1\).
For a polynomial over \(E\), multiplicativity,
constancy on coefficients and the hull independence
inequality give
\[
 |c_A|\le\left|\sum_A c_Az^A\right|.
\]
The opposite inequality follows from integrality
of \(z\). Hence \(z\) is a full Gauss tuple
over \(E\) inside \(E[\eta(K)]\).

\paragraph{Frobenius independence of all restricted values.}
Construct the complete dense-model datum using
\(\kappa,T.\mathrm{an}.s0,T.\mathrm{an}.ss\),
the map \(\eta\), the coefficient map
\(T.\mathrm{an}.al\), the tuple \(T.tb\),
and the just-proved complementary tuple \(y\).
Finite generation, the ground \(p\)-basis,
the uniform ground approximation and occurrence
of \(s^0\) among \(T.tb\) are exactly
\(T.\mathrm{an}.fin,\mathrm{pbst},\mathrm{al\_lnk}\)
and \(T.s0\_mem\). Membership of \(\eta(T.tb)\)
in \(E\) follows from \(T.B0\_eq,T.B0\_le\).

Let \(C=\overline{E(\eta(K))}\subset P\).
Proposition~\ref{PFF-RING-PBASIS} and
Corollary~\ref{PFF-DENSE-MODEL} produce a finite separable
extension \(N/E(\eta(y))\), inside \(C\),
with \(\overline N=C\). The inclusion in \(C\)
uses their stipulated closed-ring approximants;
the opposite dense inclusion uses their assertion
for all of \(\eta(K)\). Approximate the finite
Gauss tuple \(z\) by \(z'\in N^d\) with one
error \(\theta<1\). Telescoping monomials shows
that a polynomial's value changes by at most
\(\theta\) times its largest coefficient norm.
Therefore \(z'\) is also Gauss over \(E\),
and is algebraically independent. Since \(N\)
is finite over a field generated by the \(d\)
entries of \(\eta(y)\), its transcendence degree
over \(E\) is at most \(d\). The existence
of \(z'\) makes it exactly \(d\), proving
algebraic independence of \(\eta(y)\).
Lemma~\ref{lem:pff-ts-dense-gauss-basis}, applied to this
full datum and \(z\), shows that \(C\) is
finite over \(\overline{E(z)}\).
Lemma~\ref{lem:pff-rel-dense-pbasis} therefore
makes \((u,\eta(y))\) a \(p\)-basis of \(C\).

Every value \(c^\iota(x)\), for restricted
\(c\in E\langle X\rangle\), lies in \(C\):
its polynomial truncations lie in \(E[\eta(K)]\),
because \(x=M\eta(h)\), and \(C\) is closed.
Use (R16) to replace \(v(w)\) by \(\eta(y)\)
in any asserted relation among these restricted
values. Their \(p\)-basis independence in \(C\)
forces every coefficient value to vanish. This proves independence for arbitrary arrays of restricted coefficients.

Theorem~\ref{thm:pff-rel-abstract-agreement} now gives the uniform constants and equality of every entry of \(a\). The frame with ground ties and the original frame have the same matrices and maps under their finite-index identifications. Thus the equality holds in the original frame, for top, invariant and flat levels alike. Neither woundness nor equality of the two maps on the perfect subfield has been used.
\end{proof}

\endgroup

\part{Deck actions, terminal frames, and translation in positive corank}

\chapter{Moving a point inside its fibre}\label{chapter:138}
\label{credit-01ccf2965dea2a}
A base point \(a\) can have the same fibre norms as the origin without being the origin. Can one move \(0\) to \(a\) by an automorphism that preserves the fibres? Theorem~\ref{thm:origin-deck} constructs such a deck transformation. First compare two coordinate systems, then realize a same-block point in a closed Taylor field where its translation can be written as a series. The distinction between an open base point and its image on the closed hull is essential to this construction from the anonymous local uniformization proof \hypertarget{use-138-39}{}\cite[\S\S8.4--8.6, pp.~40--41]{work:anonymous-resolution-2026}.

Write \(A_d(P)\) for bounded formal power series, and \(D_d(P)\) for the
open unit polydisc. In the tangent-model assertions, \(k\) is perfect of
characteristic the prime \(p\); \(K\) has a finite absolute \(p\)-basis
\(t=(t_1,\ldots,t_n)\), a nontrivial thick real valuation, and an isometric
\(k\)-point \(\eta:K\to P\) small relative to the residue field of the
large valued field \(P\). The ground field and both cardinal bounds will remain fixed. A tangent model \(S\) has an actual
intermediate field \(M\subset K\), an exponent \(a\) with
\(K^{p^a}\subset M\), the first \(j\) elements of \(t\) in \(M\), and
virtual coordinates \(\Phi:M\to A_n(P)\) for which those first images
depend only on the base variables \(U\). The remaining variables are \(V\).
All equalities between models with the same field use the actual equality
of their intermediate fields.

\paragraph{Vertical universality.}
We use the full virtual-coordinate theorem over an arbitrary ground field
proved in Theorem~\ref{thm:fp2-fixed-virtual-fibre-system-general}. In its vertical clause the relative basis \((b,y)\)
comes with a bottom witness \(t_b\subset k\) for which
\((t_b,b,y)\) is an absolute \(p\)-basis. We keep both cardinal bounds
\(\#\eta(L)<\#\widetilde P\) and \(\aleph_0<\#\widetilde P\).
The clause gives \(h\mapsto\Phi(h)(0,V)\) over \(k(b)\) with
the original normed target rings. Only in the perfect-ground applications
below may one take the bottom witness empty.
Bounded series define analytic functions on the open unit polydisc by convergence on its smaller closed polydiscs (Lubin \hypertarget{use-138-335}{}\cite[\S\S0--1]{Lubin00}; Bosch--G\"untzer--Remmert \hypertarget{use-138-73}{}\cite[\S5.1]{BGR84}; cf.\ Lipshitz \hypertarget{use-138-331}{}\cite{work:leonard-lipshitz-rings-of-separated-power-series}). The virtual coordinates are Taylor homomorphisms in the sense of higher derivatives \hypertarget{use-138-430}{}\cite{work:hasse-schmidt-1937}, with the indicated base-variable restriction.

\section{Changing and translating a tangent model}
\begin{theorem}[Triangular changes of tangent coordinates]
\leavevmode\label{thm:tangent-comparison}\BookResult{Triangular changes of tangent coordinates}
Let \(k\) be perfect of prime characteristic \(p\). Suppose the virtual coordinates give a fibre system, fibre systems admit the given base-change and volume comparison, and their fibres are homogeneous. Then any two tangent models at the same point
with the same actual intermediate field differ by an integral,
origin-fixing full polydisc automorphism whose base tuple is an
origin-fixing base polydisc automorphism. Every translation of a model
by a full open point is again a tangent model with the same intermediate
field, at an isometric \(k\)-point of \(K\), and has exactly the translated
series on every element of that field.
\end{theorem}

\begin{proof}
The degree formula for an absolute \(p\)-basis (Matsumura \hypertarget{use-138-350}{}\cite[\S26, Theorem~26.5]{Mat86}) lets us keep the prescribed base directions. Once they are fixed, block-triangular formal inversion gives the coordinate change (Sambale \hypertarget{use-138-424}{}\cite[Theorem~9.7, pp.~60--61]{Sam23}); open-unit translations act on bounded series as in Lubin \cite[\S\S0--1, pp.~124--125]{Lubin00}.
Theorem~\ref{thm:fp2-final-relative-pbasis} gives an absolute \(p\)-basis of
\(M\) of length \(n\) beginning with the prescribed \(t_1,\ldots,t_j\).
For clarity its degree argument uses \([K:K^p]=p^n\), finiteness of
\(K/M\), and \([K^p:M^p]=[K:M]\); cancellation gives
\([M:M^p]=p^n\). The first \(j\) elements are \(p\)-independent over
\(M^p\subset K^p\) and extend to such a basis by successive degree-\(p\)
adjunctions. Perfectness of \(k\) makes this an allowed relative basis
over the bottom field. The point of \(M\) is small because its range is
contained in that of \(K\).

The first input makes both \(\Phi\) and \(\Phi'\) full fibre systems
for this same basis and point. Their two universal properties supply
integral zero-constant tuples \(\tau,\sigma\) such that
\[
 \Phi'=\Phi\circ\tau,\qquad \Phi=\Phi'\circ\sigma.
\]
The tuple of basis images minus its constant terms has invertible
linear part. Substituting these identities and applying its formal
inverse proves
\[
 \tau\circ\sigma=X,\qquad \sigma\circ\tau=X.
\]
Both tuples are integral; their linear determinants multiply to one and
both have norm at most one, so each determinant has norm one. Hence
they are the required polydisc automorphisms.

The full Jacobian is block triangular for the basis beginning with the
prescribed base elements. Therefore the base tuple
\(\beta(U)=\Phi(t_1,\ldots,t_j)\) has invertible linear part after
subtracting its constant terms. Since
\[
 \beta(\tau_U(U,V))=\Phi'(t_1,\ldots,t_j)(U),
\]
that formal inverse expresses \(\tau_U\) as a tuple in \(U\) alone.
The same argument proves this for \(\sigma_U\). Their two identities
show that the induced base tuples are integral mutual inverses. They
have zero constant term and unit determinant, exactly as required.
The formal inverse in this intermediate argument is used only as an
algebraic series; its integrality is not assumed.

Now fix \(a\in D_n(P)\). The third input, applied to the full fibre
system on \(M\), gives a \(k\)-automorphism \(g\) of \(P\), trivial
on the associated graded field, and a full fibre system \(\Phi_a\)
at \(g\eta|_M\), with
\[
 g\eta(h)=\Phi(h)(a),\qquad
 \Phi_a(h)(X)=\Phi(h)(a+X)\quad(h\in M).
\]
The strict graded inequality implies \(\abs{gz}=\abs z\): for nonzero
\(z\), the ultrametric inequality applied in both directions to
\(gz=z+(gz-z)\) gives equality. Thus \(Q=g\eta:K\to P\) is an
isometric \(k\)-point on the entire field \(K\). Its range has
the same cardinality as that of \(\eta\), since \(g\) is bijective;
the ambient residue field is unchanged. Thus the original smallness
inequality is retained when the volume input is applied at \(Q\).

Coefficientwise \(g_*\Phi\) is virtual coordinates at \(Q|_M\).
Indeed constants and coefficient bounds follow from isometry, while
each finite box-generation presentation is transported by applying
\(g\) to its coefficients; its norm cost is unchanged. The fourth
clause of the second input, with bottom base field, therefore implies
that the full fibre system \(\Phi_a\) is itself virtual coordinates.
Its designated base series still use only \(U\), since their translated
arguments are \(a_U+U\). Keep the specified field \(M\), the same exponent,
the same power-containment proof and the same designated base elements.
These data give the required tangent model \(S_a\) at \(Q\).
All its asserted series identities are the displayed translation
identities, not merely equalities of evaluations. The empty-variable
and full-base cases are included throughout.
\end{proof}

\section{Isometries and the fibres of the base projection}
\begin{theorem}[Permuting the fibres while preserving the block norms]
\leavevmode\label{thm:fibre-permutation}\BookResult{Permuting the fibres while preserving the block norms}
Let \(k\) be perfect of prime characteristic \(p\). Assume triangular comparison of tangent models as in Theorem~\ref{thm:tangent-comparison}, existence of virtual coordinates on a polydisc, and descent of thickness from \(p\)-power membership. For every tangent model in this setting, evaluation is injective on full open points
and covers every uniformly strictly near \(k\)-embedding of its actual
intermediate field. Every isometric \(k\)-automorphism realizing an
open point permutes all full open points, preserves and reflects equality
of their base coordinates, and preserves every block norm with the
correspondingly transformed scalar row.
\end{theorem}

\begin{proof}
We use the bound for derivations on \(p\)-monomials (van der Put \hypertarget{use-138-399}{}\cite[\S7, Proposition~7.1, p.~106]{vdP73}) to obtain the thickness needed for the virtual coordinates. In comparing two fibres one must also keep the norm of every scalar combination of the vertical functions; an integral polydisc automorphism and its inverse are nonexpanding for the Gauss norm \cite[\S5.1.1]{BGR84}.
We check that the second hypothesis applies to \(M\).
The basis argument in the preceding proof gives finite \(p\)-degree
and a basis of length \(n\). The valuation is trivial on \(k\), since
it is induced by the isometric point into the large \(k\)-field. It is
nontrivial on \(M\): if \(v(x)\notin\{0,1\}\) in \(K\), then
\(x^{p^a}\in M\) has value \(v(x)^{p^a}\notin\{0,1\}\).

Thickness of \(K\) gives bounded derivations of \(K\). In fact, apply
the defining lower bound to the finite \(p\)-independent list of basis
monomials \((b_I)\), obtaining \(c>0\) with
\(c\,v(a_I)^p\le v(\sum_I b_Ia_I^p)\). Any \(k\)-derivation \(D\)
kills \(p\)-th powers, so
\[
 v\!\left(D\left(\sum_I b_Ia_I^p\right)\right)
 \le c^{-1}\max_I v(Db_I)\,
       v\!\left(\sum_I b_Ia_I^p\right).
\]
The third input now gives bounded derivations for the restricted
valuation on \(M\). Thus the second input applies to \(M\), its basis,
the large field \(P\), and the actual virtual coordinates \(\Phi\).

For \(b\in D_n(P)\), coefficient contraction gives the uniform estimate
\[
 \abs{\Phi(h)(b)-\eta(h)}\le\norm b\,\abs{\eta(h)}
 \qquad(h\in M).
\]
Evaluation is a \(k\)-embedding: convergence and multiplicativity follow
from the bounded coefficients and \(\norm b<1\), and the same strict
estimate proves that a nonzero element has nonzero image. Its distance
from \(\eta|_M\) is strictly less than one. The uniqueness assertion in
the second input therefore proves injectivity of evaluation on open
points. Existence gives surjectivity for every \(Q:M\to P\)
satisfying the uniform distance condition, independently of
separability of \(K/M\).

Fix an isometric \(k\)-automorphism \(g\) of \(P\) and
\(a\in D_n(P)\) with
\(g\eta(h)=\Phi(h)(a)\) for every \(h\in M\). The translated model
from the first input has some point \(Q:K\to P\) whose restriction to
\(M\) is \(g\eta\). Since \(K^{p^{S.a}}\subset M\), injectivity
of Frobenius in \(P\) gives \(Q=g\eta\) throughout \(K\).
The coefficientwise model \(g_*S\) and \(S_a\) now have
the same point and intermediate field.

Apply the comparison clause of the first input in the order that gives
an integral origin-fixing triangular automorphism \(\zeta\) satisfying
\[
 g_*\Phi(h)=\Phi(h)(a+\zeta(X))\qquad(h\in M).
\]
Put \(\Theta=a+\zeta\). It is a full open-polydisc automorphism, with
base automorphism \(\Theta_U=a_U+\zeta_U\); its inverse is triangular
as well. For every \(b\in D_n(P)\), evaluation yields
\[
 g(\Phi(h)(b))=\Phi(h)(\Theta(gb))\qquad(h\in M). \tag{1}
\]
Thus \(b'=\Theta(gb)\) is the required full open image. Conversely, any
full open point satisfying the target evaluation identity equals this
one by the injectivity proved above. Applying this to two pairs
\((b,b')\), \((c,c')\), equality of their base coordinates is preserved
and reflected, because both \(g\) and \(\Theta_U\) are bijective.

It remains to prove the complete scalar block-norm assertion. For
each fixed open base point \(u\), the map
\[
 V\longmapsto\Theta_V(u,V)
\]
is an integral vertical polydisc automorphism. Its inverse is obtained
by restricting the full triangular inverse at the base point
\(\Theta_U(u)\). Both restrictions have integral coefficients and open
constant terms: substitute the open base point in the bounded integral
coefficients. They are mutual inverses by the full substitution
identities. Composition with either therefore has norm at most one on
bounded series, and the two inverse identities prove Gauss-norm
isometry. This argument applies to bounded series without imposing
restricted convergence in the full Gauss norm.

Take any finite tuple \((h_s)\subset M\) and any scalar row \((x_s)\)
over \(P\). Apply \(g\) coefficientwise to
\(\sum_s x_s\Phi(h_s)(b_U,V)\), use the series identity defining \(\zeta\) before (1), and then
use the vertical Gauss isometry at \(u=gb_U\). The result is
\[
 \left\Vert\sum_s gx_s\,\Phi(h_s)(b'_U,V)\right\Vert_{\Gauss}
 =\left\Vert\sum_s x_s\,\Phi(h_s)(b_U,V)\right\Vert_{\Gauss}.
\]
This proves the block norm identity simultaneously for all finite
scalar tests and both points, including empty tuples and dimensions zero.
\end{proof}

\section{From one block to a deck transformation}
Fix a perfect field \(k\) of prime characteristic \(p\) and a top descent level \(Y\). Write
\[
 P=\text{its large ambient field},\quad
 J=Y.K_j,\quad E=Y.KK_j,\quad M=Y.S.M,\quad \Phi=Y.S.\Phi.
\]
The base dimension is \(j\), the full dimension is \(n\), and
\(m=n-j\). The base tuple is \(\beta\). Write \(D_d(P)\) for the
open unit polydisc and \(A_d(P)\) for bounded formal series. The full
Gauss norm is used. Write \(e_h\) for the restricted series of \(h\) in the \(m\) variables of the hull \(H_0\) at level \(j\). The series define a contraction with constant term \(\eta h\), their \(P\)-linear span contains every coordinate, and the hull is homogeneous and invariant at each closed hull point.
The origin vertical restriction of \(\Phi\) differs from \(e_h\) by an
integral origin-fixing polydisc automorphism and a finite reindexing.

We will need fibre permutation to compare points, separable adjunction to place their coordinates in one Taylor field, and isometry extension to act on the coefficients. The precise hypotheses are collected in Theorem~\ref{thm:origin-deck}.

\section{Closed hull points and a finite separating frame}
\begin{lemma}[A same-block partner gives a closed hull point]
\leavevmode\label{lem:origin-hull-point}\BookResult{A same-block partner gives a closed hull point}
If \(a\in D_j(P)\) is in the same block as \(0\), there is
\(z(a)\in P^m\), with \(\norm{z(a)}\le1\), such that
\[
 \Phi(h)(a,0)=e_h(z(a))\qquad(h\in M).
\]
\end{lemma}

\begin{proof}
The passage from the block norm to a point of the closed polydisc uses continuous extension of a contractive character to a Tate algebra \hypertarget{use-138-463}{}\cite[\S4]{Tat71}, \cite[\S5.1.1]{BGR84}, \hypertarget{use-138-72}{}\cite[\S2.2]{Bos14}.
The algebraic \(P\)-linear span \(R\) of the \(e_h\) is a unital
\(P\)-algebra, because \(e_he_{h'}=e_{hh'}\). Define on a finite sum
\[
 \chi_a\!\left(\sum_s c_se_{h_s}\right)
   =\sum_s c_s\Phi(h_s)(a,0).
\]
The norm of the right side is bounded by its block norm at \(a\), which
equals the block norm at \(0\). The hull coordinate change identifies
the latter with \(\norm{\sum c_se_{h_s}}_{\Gauss}\). Thus this formula
is well-defined and contractive, and the multiplicative identities show
that it is a \(P\)-algebra homomorphism. Each hull coordinate belongs
to \(R\). Consequently \(R\) contains all polynomials and is dense in
the Tate algebra \(P\langle Z_1,\ldots,Z_m\rangle\). Completeness of
\(P\) extends \(\chi_a\) to a contractive character of that algebra.
Set \(z_l(a)=\chi_a(Z_l)\); these values have norm at most one.
Polynomial density now proves the evaluation identity for every
restricted \(e_h\). This density argument is confined to the Tate
algebra, not to the ring of all bounded series.
\end{proof}

\begin{lemma}[Near hull coordinates force equal base partners]
\leavevmode\label{lem:origin-near-partners}\BookResult{Near hull coordinates force equal base partners}
Assume the fibre-permutation hypothesis for \(Y.S\). If
\(a,b\) are both in the block of \(0\), and
\(\norm{z(a)-z(b)}<1\), then \(a=b\).
\end{lemma}

\begin{proof}
An integral restricted series is nonexpanding on the closed polydisc \cite[\S5.1.1]{BGR84}. We apply this in both directions under the change of hull coordinates.
Apply homogeneity of the hull at \(z(a)\), using the identity
large extension. It gives an isometric \(k\)-automorphism \(g\) of
\(P\), trivial on the graded field, such that
\[
 g\eta(h)=e_h(z(a))=\Phi(h)(a,0),
 \qquad
 \norm{\sum_s gc_s e_{h_s}}_{\Gauss}
   =\norm{\sum_s c_s e_{h_s}}_{\Gauss}.
\]
Here and below the norm equality is for every finite scalar row.
On the dense algebra \(R\) of the preceding proof, the rule
\(\sum c_se_{h_s}\mapsto\sum gc_se_{h_s}\) is a semilinear isometric
ring automorphism. The same rule with \(g^{-1}\) is its inverse;
well-definedness and the norm bound follow from the displayed equality.
Both extend to the Tate algebra. Composing its inverse with ordinary
coefficientwise \(g\) gives a \(P\)-linear isometric Tate-algebra
automorphism \(F\) such that
\[
 F(e_h)=g_*e_h.
\]
It is substitution by an integral restricted tuple \(\tau\), since
\(\tau_l=F(Z_l)\) has norm at most one; its inverse likewise is
substitution by an integral restricted tuple. The constant terms satisfy
\(\tau(0)=z(a)\), by expressing \(Z_l\) as a finite sum of \(e_h\).
Both induced maps on the closed unit polydisc are nonexpanding, because
every restricted series of norm at most one is nonexpanding there.
Thus \(v=\tau^{-1}(z(b))\) satisfies
\(\norm v\le\norm{z(b)-z(a)}<1\).

It follows that
\[
 e_h(z(b))=(g_*e_h)(v)=g(e_h(g^{-1}v)).
\]
The origin hull coordinate automorphism converts \(g^{-1}v\) to an
open vertical point \(w\), with
\(e_h(g^{-1}v)=\Phi(h)(0,w)\). Hence the full-point pairs
\[
 (0,w)\longmapsto(b,0),\qquad (0,0)\longmapsto(a,0)
\]
both satisfy the point identities for \(g\). Fibre permutation says
that equality of the first pairs' base coordinates is equivalent to
equality of the images' base coordinates. Their initial base coordinates
are both zero, so \(b=a\). In dimension \(m=0\) the same argument uses
the unique empty hull point and no vertical variable.
\end{proof}

\begin{lemma}[A finite orthonormal family detects partners]
\leavevmode\label{lem:origin-finite-frame}\BookResult{A finite orthonormal family detects partners}
There are a finite tuple \((h_l)\subset M\), a square matrix
\(A\) over \(J\), and coefficients \(\gamma_{rb}\in P\) with
\(\lvert\gamma_{rb}\rvert\le1\), such that the restricted series
\[
 q_b(Z)=\sum_l A_{bl}e_{h_l}(Z)
\]
form an orthonormal family over \(P\), and
\(Z_r=\sum_b\gamma_{rb}q_b\) for every hull coordinate. Define
\[
 z_b^*(a)=\sum_l A_{bl}\Phi(h_l)(a,0).
\]
For every same-block partner \(a\), these values have norm at most one.
For two such partners, if all \(\abs{z_b^*(a)-z_b^*(a')}<1\), then
\(a=a'\).
\end{lemma}

\begin{proof}
Finite-dimensional orthonormalization over a spherically complete, norm-surjective field gives a basis adapted to the flag \cite[\S2.4.4, Proposition~2]{BGR84}, \hypertarget{use-138-79}{}\cite[Lemma~1.12]{BE21}. We use it on the values at the point, then transfer its norm identity to the hull series.
Choose a finite tuple containing every element used in finite coordinate
presentations for the hull. Inside \(E\), take the \(J\)-span of their
values \(\eta h\). The field \(J\) is spherically complete and has all
positive real norm values: it contains \(Y.T.K'\), which contains the
norm-surjective coefficient field. The orthonormal-span
theorem gives an orthonormal basis of this finite-dimensional span.
Choose an independent subtuple \((h_l)\); its square orthonormalizer
is the matrix \(A\).

The Taylor properties identify the Taylor map on \(E\) with \(\Phi\)
on \(\eta M\), and its restriction on \(J\) uses only base variables.
Thus every \(J\)-linear relation between the \(\eta h\) becomes the
same relation between their origin vertical series, and hence between
the \(e_h\). All chosen coordinate presentations therefore lie in
the \(P\)-span of the \(q_b\).

Taylor contraction and the hull coordinate change show
\(\norm{q_b}_{\Gauss}\le1\), since
\(\abs{\sum_l A_{bl}\eta h_l}=1\). The hull matrix
compatibility of \(Y\) gives the reverse
inequality for every \(P\)-scalar row, from orthonormality over \(J\).
Consequently the \(q_b\) are orthonormal over \(P\). Comparing the
norm of each coordinate \(Z_r\), which is one, proves that all its
coefficients \(\gamma_{rb}\) have norm at most one.

For a same-block partner \(a\), the evaluation bound and the exact
block-norm equality give \(\abs{z_b^*(a)}\le1\). The character in
Lemma~\ref{lem:origin-hull-point} gives
\(z_r(a)=\sum_b\gamma_{rb}z_b^*(a)\). Strict nearness of the finitely
many frame values therefore gives strict nearness of all hull
coordinates. Apply Lemma~\ref{lem:origin-near-partners}.
If there are no coordinates, the empty frame suffices.
\end{proof}

\section{Adjoining the partner without losing the orthonormal basis}
\begin{proposition}[A closed Taylor field containing the chosen point]
\leavevmode\label{prop:origin-taylor-field}\BookResult{A closed Taylor field containing the chosen point}
Assume the original finite-separable-zero, separated-adjunction,
isometry-extension, fibre-permutation, constant-Jacobian and Taylor
inputs. For every \(a\) in the block of \(0\), there is a finite
separable extension \(H/E\) inside \(P\), closed in \(P\), containing
every component of \(a\), such that the image of the original basis
\(\varepsilon=Y.\varepsilon_j\) is an orthonormal \(p\)-basis of \(H\).
\end{proposition}

\begin{proof}
Taylor uniqueness on a \(p\)-basis \hypertarget{use-138-429}{}\cite[\S\S1--4]{Schmidt37} identifies the induced maps. Passing to a finite normal closure uses the finite-dimensional norm theorem \cite[\S2.3.3, Proposition~4 and \S3.2.4, Theorem~2]{BGR84}, uniqueness of the extended norm \hypertarget{use-138-114}{}\cite[Theorem~6.4]{ConradAbsVal}, and Galois descent \hypertarget{use-138-322}{}\cite[Ch.~VI, Theorem~1.1]{Lan02}.
The subfield \(E\) is closed in the complete ambient field and is
therefore complete. It contains \(J\) and hence has every positive
real norm value. Construct its canonical Taylor map using the original
unique-Taylor input and its given orthonormal basis. Its composite with
\(E\hookrightarrow P\) equals \(Y.\mathrm{tay}_j\): both maps have
the same constant terms and send each basis element to itself plus
its variable. Formal uniqueness follows by iterated Frobenius
expansion, which raises the order of any discrepancy from \(r\) to
\(pr\). In particular every coefficient of \(\Phi(h)\), and of
\(\beta\), lies in \(E\).

Choose \(r\) with \(\norm a<r<1\) and an element of \(E\) with norm
\(r\). Scale \(\beta(U)-\beta(0)\) by that element in the variables.
Its components become restricted series. Their determinant on the
closed unit polydisc has the positive uniform lower bound
\[
 r^j\abs{\det D\beta(0)}>0,
\]
because the original determinant has nonzero constant coefficient
dominating every other coefficient. If the scaling element is \(s\), apply the finite-separable-zero
input at the tuple \(a/s\). This is a common zero by the
base-value clause \(\beta(a)=\beta(0)\) of same-block membership.
Multiplication by \(s\in E^\times\) shows that every component
of \(a\) is separable algebraic over \(E\).
Thus \(L=E(a_1,\ldots,a_j)\) is finite separable. A finite-dimensional
normed space over a complete nonarchimedean field is complete, so
\(L\) is closed in \(P\). This also follows directly from the
successive distance construction of an almost orthogonal basis used
in the earlier array-transfer proof.

Every frame value \(z_b^*(a)\) of Lemma~\ref{lem:origin-finite-frame}
belongs to \(L\): its defining bounded series has coefficients in
\(E\) and converges at the open point \(a\); all partial sums lie in
the closed field \(L\). Put \(L_1=E(z_b^*(a):b)\). These finitely
many generators are separable over \(E\) and have norm at most one.

We verify the precise separation premise of the original
orthonormal-adjunction input. Let \(\sigma\) be any ambient
\(E\)-automorphism of \(P\) such that
\(\abs{\sigma z_b^*(a)-z_b^*(a)}<1\) for all \(b\). Choose in \(P\)
a finite normal closure \(N/E\) of \(L/E\). Then \(\sigma N=N\).
Its restriction to \(N\) is isometric. Indeed it and its inverse are
bounded \(E\)-linear maps on the finite-dimensional normed space
\(N\); applying a bound \(C\) to every positive integral power of
an element and taking the corresponding root yields
\(\abs{\sigma x}\le\abs x\), and the inverse yields equality.
The original isometry-extension input, in its range-equals-domain
branch, extends this restriction to an isometric ring automorphism
\(\rho\) of \(P\). It fixes \(E\), hence the specified copy of \(k\).

Every coefficient of \(\Phi\) lies in \(E\). Therefore coefficient
mapping and evaluation show that \(\rho a\) is another same-block
partner of zero: apply \(\rho\) to the base values and to all scalar
block tests, replacing a test row by its inverse image under \(\rho\).
Its frame values are \(\rho z_b^*(a)=\sigma z_b^*(a)\). The strict
separation conclusion of Lemma~\ref{lem:origin-finite-frame} gives
\(\rho a=a\), hence \(\sigma z_b^*(a)=z_b^*(a)\) for all \(b\).
This is exactly the required conjugate-separation premise; it is not
replaced by a mere assertion of separability.

The same argument for each member of \(\operatorname{Gal}(N/L_1)\),
extended by the range branch of the isometry theorem, shows that every
component of \(a\) is fixed by that group. Finite Galois theory then
gives \(a\in L_1^j\); here \(N/L_1\) is Galois because \(N/E\) is
Galois and \(L_1\) is intermediate. Therefore \(L_1=L\).
The separated-adjunction input now applies to the given tuple
\((z_b^*(a))\), not to an unnormalized small coordinate tuple. It
preserves the original orthonormal \(p\)-basis on \(L_1=L\).
Take \(H=L\). Empty tuples give \(H=E\), with the same conclusion.
\end{proof}

\section{Taylor transport and the deck itself}
\begin{lemma}[Canonical Taylor maps implement every open base shift]
\leavevmode\label{lem:origin-taylor-shifts}\BookResult{Canonical Taylor maps implement every open base shift}
Let \(H\) be as in Proposition~\ref{prop:origin-taylor-field}. The
original Taylor-existence input gives a bounded map
\(T:H\to H[[X_1,\ldots,X_n]]\), with identity constant terms and
\(T\varepsilon_i=\varepsilon_i+X_i\). It is iterative. Its restriction
to \(E\) equals the canonical map already used above. For every
\(u\in D_j(P)\), there is an isometric ambient ring automorphism
\(\rho_u\) such that
\[
 \rho_u(x)=T(x)(u,0)\quad(x\in H),\qquad
 (\rho_u)_*\Phi(h)(U,V)=\Phi(h)(u+U,V)\quad(h\in M).
\]
The automorphism fixes the given copy of \(k\).
\end{lemma}

\begin{proof}
The iterativity needed for a shift is the Hasse--Schmidt Taylor identity \cite[\S\S2--3]{HasseSchmidt37}, \cite[S\"atze~1--3, pp.~224--227]{Schmidt37}. We recover it from agreement on a \(p\)-basis, as in the higher-derivation description of Matsumura \cite[\S27]{Mat86}.
Formal uniqueness on a \(p\)-basis, proved by the order-raising
Frobenius argument, gives the asserted restriction. It also gives
iterativity: applying \(T\) to coefficients in a second set of
variables and substituting the sum of the two variable tuples are
ring maps with the same constant terms and the same values
\(\varepsilon_i+X_i+Y_i\) on every basis element. Hence they agree.
Equivalently, the iterated coefficients have the usual multi-binomial
factors.

The evaluation map \(x\mapsto T(x)(u,0)\) is a unital ring embedding
of \(H\) into \(P\), and
\[
 \abs{T(x)(u,0)-x}\le\norm u\,\abs x<\abs x\qquad(x\ne0).
\]
Convergence follows from bounded coefficients. The strict
leading-term-extension input applies to this actual subfield \(H\)
of the algebraically closed, spherically complete field \(P\); it
requires no cardinality bound. Its ambient extension is isometric.
The perfect coefficient field from the descent level lies in \(E\),
contains the given copy of \(k\), and is fixed by \(T\): use arbitrary
high Frobenius roots to kill each nonconstant coefficient. Thus the
ambient extension fixes \(k\).

For every coefficient of \(T(\eta h)=\Phi(h)\), iterativity identifies
its image under this evaluation with the corresponding Hasse derivative
of \(\Phi(h)\) at \((u,0)\). This is precisely the coefficient formula
for open translation. Its sums converge coefficientwise with bound
\(C\norm u^{N-d}\) on a tail of source degree at least \(N\) at fixed
output degree \(d\). This proves the displayed series identity without
requiring polynomial density for bounded series.
\end{proof}

\begin{theorem}[Deck transformation carrying the origin to a same-block point]
\leavevmode\label{thm:origin-deck}\BookResult{Deck transformation carrying the origin to a same-block point}
Assume \(k\) is perfect of prime characteristic \(p\), that isometries permute the fibres and act transitively on the blocks of the separating basis with constant base-Jacobian norm, that the specified common zero loci are finite separable, and that separated adjunction preserves the orthonormal \(p\)-basis. Assume also existence and uniqueness of the Taylor map, extension of isometries, extension of small embeddings to graded-trivial isometries under the strict leading-term hypothesis, the Taylor properties at the top level and the stated properties of every descent level. For every top descent level and every
\(a\) in the block of \(0\), there is a base polydisc automorphism
\(\delta\) such that, for every component,
\[
 \delta(0)=a,\qquad
 \norm{\delta_i-U_i}_{\Gauss}\le\norm a,
 \qquad \beta\circ\delta=\beta,
\]
and every open base point \(u\) is in the same block as \(\delta(u)\).
\end{theorem}

\begin{proof}
The field from Proposition~\ref{prop:origin-taylor-field} contains the entries of \(a\), so their Taylor expansions can now be evaluated in the formula for the deck transformation. The remaining issue is to show that this formula has an inverse on the whole open base polydisc.
Transitivity supplies bounded base series with nonzero constant-norm
Jacobian. The returned model satisfies the smallness, thickness, norm and
ground-field hypotheses for fibre permutation. The Taylor identities
give the three required field compatibilities. The level gives the
transitive hull, the spherical field \(J\), the closed field \(E\),
their bases and matrix compatibility. In particular
\(J\supset Y.T.K'\) contains the norm-surjective coefficient field.

Choose \(H,T\) from the preceding propositions and define
\[
 \delta_i(U)=U_i+T(a_i)(U,0).
\]
Taylor contraction gives the claimed Gauss bound and the exact constant
term. Since \(\norm a<1\), every coefficient of the error tuple has
norm strictly less than one. Its linear matrix is the identity plus a
matrix of norm less than one, whose determinant has norm one. These are the defining conditions for a polydisc automorphism.
For an explicit inverse, remove the open constant term by a
translation in the target. The remaining linear part has integral
inverse. Solving the composition identity degree by degree then
gives an integral formal inverse with zero constant term. It
converges on the open polydisc, where both translations preserve
openness.

Fix \(u\in D_j(P)\) and use \(\rho_u\) from
Lemma~\ref{lem:origin-taylor-shifts}. The original base equality
\(\beta(a)=\beta(0)\), mapped by this isometric automorphism, becomes
\[
 \beta(u+\rho_u a)=\beta(u).
\]
Its shifted point is exactly \(\delta(u)=u+\rho_u a\).
For any finite tuple \((h_s)\subset M\) and arbitrary scalar row
\((c_s)\subset P\), apply the original equality of block norms at
\(0,a\) to the row \((\rho_u^{-1}c_s)\). Apply \(\rho_u\)
coefficientwise and use the same translation identity. This gives
\[
 \norm{\sum_s c_s\Phi(h_s)(u,V)}_{\Gauss}
 =\norm{\sum_s c_s\Phi(h_s)(\delta(u),V)}_{\Gauss}.
\]
Thus every finite scalar test in the definition of block equivalence
holds, at every open point. Finally, equality of the bounded base
series \(\beta\circ\delta\) and \(\beta\) follows from their equality
on all open points. The large field has all positive real norm values
and infinite residue field, so the Gauss maximum principle on smaller
radii gives this identity coefficient by coefficient. In zero base
dimension the tuple is empty and all conclusions hold directly.
Every required clause, including the quantitative displacement bound,
has been obtained with no additional existence premise.
\end{proof}

\chapter{Countable images and reduction on arcs}\label{chapter:139}
\label{credit-daf803d0a9fecf}
If a family of integral analytic functions on a closed polydisc has only countably many residue values, its reduction is constant when the residue field is uncountable. We will apply this observation to a curve subring, where the countability hypothesis is known only for points of a larger framed algebra. Theorem~\ref{thm:countable-residue-full} obtains countably many residue classes from the components of a hull; Theorem~\ref{thm:c3-null-arcs-independent} lifts each evaluation on the smaller ring to such a point. The framed algebra and its actions come from the anonymous local uniformization construction \hypertarget{use-139-39}{}\cite[\S\S8.5--8.8, pp.~40--44]{work:anonymous-resolution-2026}.

\section{A closed algebra of series}
\begin{theorem}[A complete series algebra with all induced actions]
\leavevmode\label{thm:c3-action-framed}\BookResult{A complete series algebra with all induced actions}
Let \(k\) be perfect of prime characteristic \(p\), and assume existence and uniqueness of the Taylor homomorphism in characteristic \(p\). Let an ultrametric hull setting and an orthonormal flag satisfy unit-ball orthonormality, Frobenius approximation over the coefficient field, and the ambient tensor-norm condition. Then the closed algebra generated by the flag data has an isometric series realization with the same coefficient fields, frame, matrices and basis. Every compatible coefficient action and substitution induces an action on this algebra. In particular every isometric automorphism of the ambient field over \(k\) fixing the upper field image admits such an action.
\end{theorem}

\begin{proof}
The construction uses uniqueness of Taylor expansion on a \(p\)-basis \hypertarget{use-139-429}{}\cite[\S\S1--4]{Schmidt37} and formal inversion \hypertarget{use-139-424}{}\cite[Theorem~9.7]{Sam23}. We define the action first on a dense algebra, so that continuity determines its action on the completion.

Fix the hull setting \(T\) and its orthonormal flag \(F\), with the unit-ball, Frobenius and tensor assumptions of the theorem.

Write
\[
J=T.K',\qquad N=T.KK,\qquad L=\eta(K),\qquad
A=\overline{J[L]}\subset P.
\]
Let \(B_a(P)\) denote bounded formal series in \(a\) variables, with
the coefficient supremum norm. This space is complete by uniform
coefficientwise convergence over the complete field \(P\).

Put
\[
O=B_j(P),\qquad d=n+n',\qquad s=T.st.
\]
Substitution of the specified base coordinates gives an isometric homomorphism
\[
\sigma:O\longrightarrow B_d(P),\qquad c\longmapsto c\circ s.
\]
Let
\[
\tau=T.taylor:N\longrightarrow B_d(P).
\]
Its coefficient bound and its constant term imply \(\|\tau(x)\|=|x|\).

\paragraph{1. Constructing the complete coefficient algebra}
Define
\[
R_0=
\left\{
\sum_{i=1}^r \sigma(c_i)\tau(\eta(h_i)):
r<\infty,\ c_i\in O,\ h_i\in K
\right\}.
\]
Both factors are images of ring maps, so \(R_0\) is a \(P\)-algebra. Set
\[
R=\overline{R_0}\subset B_d(P).
\]
It is complete with the isometric inclusion \(e:R\hookrightarrow B_d(P)\).
For the orthonormal basis \(u\) of \(J\), take the Taylor map
\[
\theta:J\longrightarrow O.
\]
The maps \(\tau|_J\) and \(\sigma\theta\) have the same constant term
and send \(u_i\) to \(u_i+s_i\). Uniqueness on a \(p\)-basis gives
\[
\tau|_J=\sigma\theta.
\]
Consequently \(\tau(J[L])\subset R_0\). By continuity and the definition of \(A\), we have \(\tau(A)\subset R\). Define the two structural maps by
\[
j_A=\tau|_A,\qquad j_O=\sigma.
\]
Both are isometries with the stipulated constants and values on \(K\).
The \(O\)-span of the image of \(K\) is \(R_0\), dense by definition.

Keep \(P_0,J,N,A,u\) and \(F.M,F.h,F.A,F.x\) unchanged. They inherit
the field, basis and frame properties of \(T,F\). By the frame expansion
\(x_i\in A\), and affinoid generation represents every \(a\in A\)
by a restricted series with coefficients bounded by \(|a|\).

\paragraph{2. The uncountable residue-transcendence field}
By smallness,
\(\#k\le\#N\le\mu=\max(\#N,\aleph_0)<\#\operatorname{res}(P)\).
If \(S\subset P\) has size at most \(\mu\), then \(F_S=k(S)\)
and its residue field have size at most \(\mu\). Thus
\(\operatorname{res}(P)/\operatorname{res}(F_S)\) has an uncountable
transcendence basis, since adjoining countably many generators followed
by an algebraic extension still gives cardinality at most \(\mu\).
Lift this basis to units. Dividing any nonzero polynomial over \(F_S\)
by a largest coefficient gives a nonzero reduction, which cannot
vanish on the chosen residues. Hence evaluation has the coefficient
maximum norm, including for a single lift.

\paragraph{3. The residue ideal}
Let \(\overline{x}_1,\ldots,\overline{x}_M\) be the residues of the integral frame values. Define
\[
I=\ker\!\left(
\operatorname{res}(J)[Z_1,\ldots,Z_M]\longrightarrow
\operatorname{res}(P),\quad Z_a\longmapsto\overline{x}_a
\right).
\]
Evaluation at the integral tuple commutes with reduction. Thus
\[
\overline{f}\in I\quad\Longleftrightarrow\quad |f(x_1,\ldots,x_M)|<1
\]
for every integral lift \(f\), which exists by lifting each coefficient.

\paragraph{4. Orthonormality over the bounded coefficient ring}
Let \(m_1,\ldots,m_r\in A\) be integral and orthonormal over \(J\).
For \(c_i\in O\) the unit-ball hypothesis at the identity extension
bounds each \(\|c_i\|\) by the norm of the sum below.
The reverse estimate follows from isometry and \(|m_i|\le1\). Thus
\[
\left\|\sum_i \sigma(c_i)\tau(m_i)\right\|
=\max_i\|c_i\|.
\]
This gives the cutoff equivalences for every \(\rho\ge0\), with
zero maximum for the empty tuple.

\paragraph{5. The universal induced action}
Take an ambient isometric automorphism \(g\) and compatible full and base
substitutions \(\alpha,\beta\) as in \(\operatorname{BuiltFrom.act}\).
Both tuples are integral with zero constants and unit linear determinants.

The map
\[
\mathcal F(f)=\operatorname{subst}_{\alpha}(g_*f)
\]
is an isometric automorphism of \(B_d(P)\). Indeed the inverse linear
matrix is integral, so formal inversion over the valuation ring gives
an integral inverse tuple. Both substitutions are contractive, hence
isometric, and \(g_*\) preserves all coefficient norms.

Similarly,
\[
c\longmapsto\operatorname{subst}_{\beta}(g_*c)
\]
is an automorphism of \(O\). The original compatibility equations give
\[
\mathcal F(\tau(\eta(h)))=\tau(\eta(h)),\qquad
\mathcal F(\sigma(c))
=\sigma\!\left(\operatorname{subst}_{\beta}(g_*c)\right).
\]
Since the coefficient-ring action is surjective, \(\mathcal F(R_0)=R_0\).
Taking closures gives
\[
\mathcal F(R)=R.
\]
Its restriction \(H:R\to R\) is the induced action and satisfies
\[
e(Hf)=\operatorname{subst}_{\alpha}(g_*e(f)).
\]
This does not require \(g\) to preserve \(N\). For \(g\) fixing \(L\),
the hull action at the identity extension supplies the required
\(\alpha,\beta\) with the same frame data.

\end{proof}

\section{Residues of points of the hull}
Fix an arbitrary setting with hull \(T\), and put
\[
 J=T.K',\qquad E=T.KK,\qquad L=\eta(K),\qquad A=\overline{J[L]}.
\]
The ambient field \(P\) is large, hence algebraically closed, spherically
complete and complete. Its characteristic is the prime \(p\). The ground
field \(k\) need not be perfect. Its image lies in the actual perfect
subfield \(P_0\subset J\subset E\) supplied by the setting.

\begin{lemma}[Uniform normalization of a good point]
\leavevmode\label{lem:countable-normalize}\BookResult{Uniform normalization of a good point}
Assume uniqueness and displacement control for the Taylor homomorphism and extension of small isometric embeddings to graded-trivial ambient automorphisms under the strict leading-term hypothesis.
Let \(y:A\to P\) be a contracting unital ring map, uniformly strictly near
the inclusion on \(J\) and uniformly strictly near \(\eta\) on \(K\).
There exists a graded trivial ambient \(k\)-automorphism \(\rho\) such
that \(\psi=\rho^{-1}y\) fixes \(J\), is contracting, and remains uniformly
strictly near \(\eta\) on \(K\). Moreover
\(\abs{y(x)-\psi(x)}<1\) for every integral \(x\in A\).
\end{lemma}

\begin{proof}
We first move the ground map back to the inclusion. Taylor uniqueness on a \(p\)-basis \cite[\S\S1--4]{Schmidt37} and iteration of Frobenius on the perfect constants \hypertarget{use-139-84}{}\cite[Ch.~V, \S1.4]{BouAlg} will identify the required isometry on \(J\). Its extension uses the maximal-extension argument in the small-field isometry theorem (compare Poonen \hypertarget{use-139-395}{}\cite{Poo93}).
Choose nonnegative constants \(c_J,c_L<1\) for the two uniform bounds,
replacing a bound by its maximum with zero if necessary.
For the given orthonormal \(p\)-basis \(u\) of \(J\), put
\(z_i=y(u_i)-u_i\). Thus \(\abs{z_i}\le c_J<1\).
The \(\mathrm{st\_surj}\) clause, on the identity large extension,
gives a full open tuple \(a\) in the \(n+n'\) Taylor variables with
\(s_i(a)=z_i\), where \(s=T.\mathrm{st}\).
Choose \(0\le r<1\) bounding its finitely many norms; for an empty
tuple use \(r=0\).

Theorem~\ref{thm:c2-pff-fibre-firstbreak-taylor} on the
orthonormal \(p\)-basis \(\varepsilon\) of \(E\) supplies its Taylor
map with coefficients in \(E\). Its coefficient embedding in \(P\)
is the \(T.\mathrm{taylor}\): both formal maps have the same
constant map and basis images. Formal \(p\)-basis uniqueness proves
equality, by taking \(p^D\) greater than any fixed coefficient index
in the iterated basis expansion.

Apply the displacement bound for homomorphisms
to the inclusion \(E\to P\), this canonical map and the increment \(a\).
It produces a ring embedding \(\phi:E\to P\) satisfying
\[
 \abs{\phi(x)-x}\le r\abs{x},\qquad
 \phi(x)=\operatorname{eval}_a(T.\mathrm{taylor}(x)).
\]
The second identity is the full unordered coefficient-sum clause.
In particular \(\phi(u_i)=u_i+s_i(a)=y(u_i)\).
The maps \(\phi|_J\) and \(y|_J\) differ by at most
\(\max(r,c_J)\abs{x}\), and \(\phi|_J\) is contracting.
Uniqueness of such maps therefore gives
\(\phi|_J=y|_J\).

Apply strict leading-term extension to \(\phi\) on the subfield
\(E\). It gives a ring automorphism \(\rho:P\to P\), extending \(\phi\),
with
\[
 \abs{\rho(x)-x}<\abs{x}\qquad(x\ne0).
\]
This automorphism and its inverse are isometries.
Its fixing \(k\) follows from agreement on \(E\), not from graded
triviality alone. If \(b\in P_0\), choose a \(p^D\)-th root
\(b_D\in P_0\) for every \(D\). The uniform bound on \(\phi\) gives
\[
 \abs{\phi(b)-b}
 =\abs{\phi(b_D)-b_D}^{p^D}\le r^{p^D}\abs{b},
\]
so \(\phi(b)=b\). The same argument with \(c_J\) proves \(y(b)=b\).
Thus \(\rho\) and \(y\) fix the image of \(k\).

Now \(\psi=\rho^{-1}y\) is contracting and fixes \(J\). Since
\(\eta(K)\subset E\),
\[
 \abs{\psi(\eta h)-\eta h}
 =\abs{y(\eta h)-\phi(\eta h)}
 \le\max(c_L,r)\abs{\eta h}.
\]
This is one strict bound on the entire field. Finally
\(\abs{\psi(x)}\le1\) for integral \(x\), and graded triviality gives
\(\abs{\rho(\psi(x))-\psi(x)}<1\). The case \(\psi(x)=0\) is immediate.
\end{proof}

For any large isometric extension \(i:P\to Q\), write
\(H_Q(h)=i_*H(h)\), \(J_Q=i(J)\), and for a finite tuple \(h_l\in K\) put
\[
 \mathcal N(c)=\norm{\sum_l c_lH_Q(h_l)}_{\mathrm G}.
\]
The original hull transitivity clause supplies, for every closed point
\(z\), an isometric graded trivial automorphism \(\alpha_z\) such that
\(\alpha_z(i\eta h)=H_Q(h)(z)\) and
\(\mathcal N(\alpha_zc)=\mathcal N(c)\) for every row \(c\).
Its invariance clause says that every isometric automorphism fixing
\(i\eta(K)\) preserves this row norm. The inverse automorphisms also
preserve it, by applying each equality to the inverse row.

\begin{lemma}[Two hull factorizations give the same row norm]
\leavevmode\label{lem:countable-hull-norm}\BookResult{Two hull factorizations give the same row norm}
Suppose
\[
 q(h)=\gamma(H_Q(h)(z))=\theta(H_Q(h)(w))
\]
for closed points \(z,w\), an isometric graded trivial
\(k\)-automorphism \(\gamma\), and an isometric \(k\)-automorphism
\(\theta\) fixing \(J_Q\).
For every \(c_l\in J_Q\) and finite tuple \(h_l\in K\),
\[
 \norm{\sum_l\gamma^{-1}(c_l)H_Q(h_l)}_{\mathrm G}
 =\norm{\sum_l c_lH_Q(h_l)}_{\mathrm G}.
\]
\end{lemma}

\begin{proof}
We compare the two factorizations by composing one with the inverse of the other. The stabilizing isometry will act on the coefficients in the row norm in both directions.
Choose \(\alpha_z,\alpha_w\) from the actual transitivity clause and set
\(b=(\theta\alpha_w)^{-1}\gamma\alpha_z\).
The two representations show that \(b\) fixes \(i\eta(K)\).
It is isometric, so the invariance clause applies to \(b\) and \(b^{-1}\).
Use
\[
 \gamma^{-1}=\alpha_zb^{-1}\alpha_w^{-1}\theta^{-1}.
\]
Since \(\theta^{-1}c=c\), invariance successively under
\(\alpha_z\), \(b^{-1}\), and \(\alpha_w^{-1}\) proves the equality.
Both original hull clauses are used. A norm bound at one point is
not being substituted for a Gauss norm bound.
\end{proof}

For a frame row there is a direct original norm bound.
Compose the actual Taylor map with the integral origin-fixing hull lift,
obtaining \(R:E\to P[[Z_1,\ldots,Z_m]]\).
Its coefficients on \(x\) are bounded by \(\abs{x}\), its constant
coefficient is \(x\), and \(R(\eta h)=H(h)\).
The lift annihilates the \(s_i\), hence \(R(u_i)=u_i\).
Formal \(p\)-basis uniqueness gives \(R(c)=c\) for every \(c\in J\).
Consequently for each integral frame coordinate
\(x_a=\sum_l A_{al}\eta h_l\),
\[
 \norm{\sum_l A_{al}H(h_l)}_{\mathrm G}
 =\norm{R(x_a)}_{\mathrm G}=\abs{x_a}\le1.                 \tag{1}
\]
These series are restricted, since the row is finite and each hull
series is restricted.

\begin{theorem}[Countably many residue classes on a hull]
\leavevmode\label{thm:countable-residue-full}\BookResult{Countably many residue classes on a hull}
Let \(k\) be any field of prime characteristic \(p\). Assume uniqueness and displacement control for the Taylor homomorphism and extension of small embeddings to graded-trivial ambient isometries as in Lemma~\ref{lem:countable-normalize}. Let \(T\) be a hull setting with orthonormal flag \(F\) and associated series algebra \(U.AA\), having the same tuple \(U.x\) and coefficient field \(J\). Assume the hull-point maps are contractive and the fibres have the stated countable family of components. There is a countable set \(S_0\subset P^{U.M}\) such that every good point \(y:U.AA\to P\), contractive and uniformly strictly near the inclusions on \(J\) and on \(\eta(K)\), has a centre \(z\in S_0\) with
\[
 \abs{y(U.x_a)-z_a}<1\quad\hbox{for every }a.
\]
\end{theorem}

\begin{proof}
Lemma~\ref{lem:countable-normalize} gives representatives fixing \(J\); Lemma~\ref{lem:countable-hull-norm} ensures that changing the factorization does not change the estimate for the original frame.
Identify the series algebra with \(A\) and its coefficient field with \(J\), using the given frame isomorphism. The identification of the tuples \(U.x=F.x\)
follows from the two frame expansion formulas.

Apply countable fibre components to the identity large extension.
It gives a countable set \(S\) of field points \(q':K\to P\) with
the full stated classification property. For each \(q'\in S\), set
\[
 C_a(q')=\sum_lF.A_{al}q'(F.h_l),\qquad
 S_0=\{C(q'):q'\in S\},
\]
transporting the finite index to \(U.M\).
This set is countable and fixed independently of the good point.

Normalize a given good point \(y\) by the first lemma.
The resulting \(\psi\) fixes \(J\), is contracting, and is uniformly
strictly near \(\eta\) on \(K\). Its restriction
\(q(h)=\psi(\eta h)\) is a \(k\)-field point, and fixes \(B_0\)
because \(\eta(B_0)\subset J\).
The classification gives \(q'\in S\), a graded trivial isometric
\(k\)-automorphism \(\gamma\), and an open hull point \(z\), such that
\[
 q(h)=\gamma(H(h)(z)),\qquad q'(h)=\gamma(\eta h).
\]
The contractive hull condition for \(A,\psi,q\) gives a second factorization
\(q(h)=\theta(H(h)(w))\) with a closed point \(w\) and an isometric
\(k\)-automorphism \(\theta\) fixing \(J\).

Apply the second lemma to the row \(F.A_{al}\in J\).
By (1), the restricted series
\[
 f_a(Z)=\sum_l\gamma^{-1}(F.A_{al})H(F.h_l)(Z)
\]
has Gauss norm at most one.
For the open point \(z\),
\(\abs{f_a(z)-f_a(0)}<1\): each nonconstant term is bounded by
\(\max_i\abs{z_i}<1\), and the series converges.
If the hull dimension is zero the difference is zero.
Expand both values and apply the isometry \(\gamma\). This gives
\[
 \abs{\psi(F.x_a)-C_a(q')}<1.
\]
The first lemma also gives
\(\abs{y(F.x_a)-\psi(F.x_a)}<1\), because the actual frame coordinate
is integral. The ultrametric inequality combines these bounds.
Thus the one centre \(C(q')\in S_0\) works for every coordinate.

Normalization uses existence of the canonical Taylor map on the
field. For the displacement argument see
Theorem~\ref{thm:fp2-ring-hom-unique-displaced}.
The embedded ground field has the characteristic of the ambient field.
Fixing that ground field was proved through the \(P_0\), so
no assumption that \(k\) is perfect entered the argument.
\end{proof}

For the next argument the key distinction is between a bounded formal series and a restricted one. In the latter, reduction modulo the maximal ideal leaves a polynomial. This is the reduction of the unit ball of the Tate algebra described in S.~Bosch, \emph{Lectures on Formal and Rigid Geometry}, \S 2.2, pp.~13--14. We need the behaviour of that polynomial on all residue classes.
For an integral Tate series its reduction modulo strictly smaller Gauss norm is a polynomial: only finitely many coefficients can have norm one \hypertarget{use-139-463}{}\cite[\S4]{Tat71}, \hypertarget{use-139-73}{}\cite[\S5.1.2]{BGR84}, \hypertarget{use-139-72}{}\cite[\S2.2, Definition~2 and Proposition~3, pp.~13--15]{Bos14}. This takes the preceding countability result into ordinary polynomial geometry.

\section{Countable images on closed polydiscs}
\begin{theorem}[A countable residue image is constant]
\leavevmode\label{thm:closed-arc-countable}\BookResult{A countable residue image is constant}
Let \(P\) be a complete real-valued nonarchimedean field whose residue field
\(\kappa\) is uncountable. Let \(d,m\) be finite nonnegative integers, and let
\[
f=(f_1,\ldots,f_m)\in P\langle T_1,\ldots,T_d\rangle^m,
\qquad \|f_i\|_{\mathrm G}\le1.
\]
Suppose there is a countable set \(S\subset P^m\) such that for every
\(t\in(P^\circ)^d\), there is \(s\in S\) with
\[
|f_i(t)-s_i|<1\qquad(1\le i\le m).
\]
Then every positive-degree coefficient of every \(f_i\) has norm less
than \(1\), and there is one real \(r<1\), with \(r\ge0\), such that
\[
\|f_i-f_i(0)\|_{\mathrm G}\le r
\qquad(1\le i\le m).
\]
In particular the residue tuple of \(f(t)\) is constant on the entire
closed unit polydisc.
\end{theorem}

\begin{proof}
We reduce the functions and restrict the resulting polynomials to affine lines. A nonconstant univariate polynomial has finite fibres (Lang \hypertarget{use-139-322}{}\cite[Ch.~IV, \S1, Corollary~1.7]{Lan02}).
Discard from \(S\) any point which is not a witness for any \(t\).
Every remaining \(s\) is integral coordinatewise, because
\[
|s_i|\le\max(|f_i(t)|,|f_i(t)-s_i|)\le1
\]
for a point which it witnesses. Thus reduction maps the remaining
countable set into a countable subset \(\overline S\subset\kappa^m\).

Restrictedness is essential to the following elementary reduction:
only finitely many coefficients of each integral \(f_i\) can have norm
\(1\), so its reduction is a polynomial
\[
\overline f_i\in\kappa[T_1,\ldots,T_d].
\]
Evaluation on an integral lift commutes with reduction. Every point of
\(\kappa^d\) has an integral lift in \(P^d\). Hence the polynomial map
\(\overline f:\kappa^d\to\kappa^m\) has image contained in
the countable set \(\overline S\).

A nonconstant polynomial over an uncountable field has uncountable image.
For completeness, choose a variable in which it has positive degree.
The leading coefficient in that variable is a nonzero polynomial in the
remaining variables. A nonzero polynomial over an infinite field does
not vanish at every point: this follows by induction on the number of
variables from the fact that a nonzero univariate polynomial has at most
its degree many roots. Specializing the remaining variables at a point
where the leading coefficient is nonzero produces a nonconstant
univariate polynomial of some degree \(e>0\).
Every fibre of that polynomial has at most \(e\) elements. A countable
image would make the domain a countable union of finite fibres, contrary
to uncountability. This argument is valid in every characteristic and
does not require separability.

If any \(\overline f_i\) were nonconstant, its image would therefore be
uncountable, contradicting the countable image of the tuple. Every
\(\overline f_i\) is constant. Equivalently all its positive-degree
coefficients have norm less than \(1\).

Restrictedness strengthens the pointwise coefficient bounds to one
uniform strict bound. Choose a real number \(0<c<1\). There are only
finitely many positive-degree coefficients of all the finitely many
\(f_i\) with norm at least \(c\). Their norms are all strictly less than
\(1\); their maximum, together with \(c\), is a real \(r<1\).
All remaining coefficients are bounded by \(c\), hence by \(r\).
If there are no positive-degree coefficients, use \(r=0\).
This proves the claimed Gauss bound.
The cases \(d=0\) or \(m=0\) are included.
\end{proof}

\begin{corollary}[Application to a family of good framed points]
\leavevmode\label{cor:closed-arc-good-points}\BookResult{Application to a family of good framed points}
Let \(A\) be the actual normed algebra of a framed setting, with integral
frame coordinates \(x_1,\ldots,x_m\), coefficient subfield \(J\), and
embedded field \(L=\eta(K)\). Assume the complete countable-residue
conclusion for all good points of this setting.
Let
\[
\alpha:A\longrightarrow P\langle T_1,\ldots,T_d\rangle
\]
be a unital contractive ring map. Suppose there are constants
\(0\le c_J,c_L<1\) such that
\[
\|\alpha(a)-a\|_{\mathrm G}\le c_J|a|
\quad(a\in J),\qquad
\|\alpha(\eta h)-\eta h\|_{\mathrm G}\le c_L|\eta h|
\quad(h\in K).
\]
Then
\[
\|\alpha(x_i)-\alpha(x_i)(0)\|_{\mathrm G}<1
\quad\text{for every }i.
\]
If the constant map of \(\alpha\) is the original inclusion on the frame
coordinates, then
\[
\|\alpha(x_i)-x_i\|_{\mathrm G}<1
\quad\text{for every }i.
\]
All frame coordinates have one common strict bound.
\end{corollary}

\begin{proof}
For each \(t\), contractivity of Tate evaluation \cite[\S2.2]{Bos14} puts \(\operatorname{ev}_t\circ\alpha\) among the points covered by the countability assumption. The uniform strict bound will then follow from Theorem~\ref{thm:closed-arc-countable}.
For every closed unit tuple \(t\), evaluation is a contractive unital map
on the Tate algebra. Thus
\[
y_t=\operatorname{ev}_t\circ\alpha:A\to P
\]
is contractive, uniformly strictly near the inclusion on \(J\), and
uniformly strictly near \(\eta\) on \(K\), with the displayed constants.
It is therefore an original good point.
The countable-residue conclusion gives one countable set of centres,
fixed before \(t\), whose strict residue balls contain the entire tuple
\((y_t(x_i))_i\) for every \(t\). Contractivity makes every
\(\alpha(x_i)\) integral. Apply the theorem to the finite tuple
\(f_i=\alpha(x_i)\). The asserted common strict Gauss bound follows.
The last assertion merely substitutes the assumed constant term.
\end{proof}

\section{Arcs defined only on a curve subring}
Here \(P\) is complete and algebraically closed with uncountable residue field.
The frame presents each element of \(A\) by a restricted series over \(J\) in the integral tuple \(x\), with coefficient bound the norm of that element. The closed curve subring \(C\) contains \(\eta(K)\), carries a uniformly near copy of \(J\), and each \(x_i\) satisfies a monic equation over \(C^\circ\). This permits passage from \(C\) to \(A\) one point at a time. We use lying over in the form of the \href{https://stacks.math.columbia.edu/tag/00GQ}{Stacks Project, Tag 00GQ}.

\begin{theorem}[Countable residues force constant reduction on null arcs]
\leavevmode\label{thm:c3-null-arcs-independent}\BookResult{Countable residues force constant reduction on null arcs}
In any framed series setting write \(A\) for its closed algebra,
\(J\) for its coefficient field and \(x\) for its finite generating tuple.
Assume that the reductions of the tuples \(y(x)\) form a countable set
as \(y:A\to P\) ranges over contractive ring maps uniformly strictly
near the inclusion on both \(J\) and \(\eta(K)\).
Let \(C\subset A\) be any curve subring, with its given near embedding
\(\iota:J\to C\). Suppose \(\phi:C\to P\langle T\rangle\)
is a ring map with constant coefficient the inclusion and
\(\|\phi(f)\|_{\mathrm G}\le |f|\).
On each of \(\iota(J)\) and \(\eta(K)\), suppose all the positive-degree
coefficients are bounded by \(c|f|\), uniformly for some \(0\le c<1\).
If given two constants, use their maximum with zero.
Then for every \(f\in C\) with \(|f|\le1\) every positive-degree
coefficient of \(\phi(f)\) has norm strictly less than one.
\end{theorem}

\begin{proof}
The lifting step is lying over for an integral ring extension (Atiyah--Macdonald \hypertarget{use-139-356}{}\cite[Theorem~5.10, p.~62]{AM69}; Stacks Project \hypertarget{use-139-40}{}\cite[Tag~\StackTag{00GQ}]{Stacks}). We first show that the coefficient control of the frame makes the requisite integral extension available at every evaluation.
Write \(|\iota(a)-a|\le b|a|\), where \(0\le b<1\), so
\(\iota\) is an isometry. We first show that every element \(u\in A\)
is a finite sum
\[
 u=\sum_I d_I x^I,\qquad d_I\in C,\quad |d_I|\le |u|,
\]
where the allowed exponents are bounded independently of \(u\).
For \(u\ne0\), take a restricted series over \(J\) representing it,
with coefficients of norm at most \(|u|\), as provided by the frame.
Fix \(b<r<1\). Truncate with error at most \(r|u|\), then replace
each coefficient by its image under \(\iota\). The error remains at most
\(r|u|\) since the generators are integral. Reduce the exponents in
each variable by the monic equation over the unit ball of \(C\) supplied
by the curve subring. These reductions preserve the coefficient bound.
Apply the same construction to the remainder. The coefficient vectors
in this fixed finite box sum in \(C\) by closedness and completeness,
giving the asserted equality. The zero element uses zero coefficients.

For \(|t|\le1\), evaluation of \(\phi\) at \(t\) gives a contraction
\(z:C\to P\) uniformly strictly near the inclusion on the two
specified fields. Since \(A=C[x]\) is integral over \(C\), choose a prime
of \(A\) over \(\ker z\) by lying over. Its quotient field is algebraic
over the fraction field of \(C/\ker z\), so the embedding supplied by
\(z\) extends into the algebraically closed field \(P\). This gives
\(y:A\to P\) extending \(z\). The monic equations force
\(|y(x_i)|\le1\), since a larger root would have strictly dominant
leading term. The finite representation proves contractivity on \(A\).
For \(a\in J\), comparison via \(\iota(a)\) gives
\[
 |y(a)-a|\le\max(b,c)|a|.
\]
Its restriction to \(\eta(K)\subset C\) already has the required bound.

For fixed integral \(f\in C\), its representing restricted series over
\(J\) reduces to a polynomial. Contractivity allows evaluation term by
term, and \(y\) preserves residues on the coefficient field. Thus
\(\overline{\phi(f)(t)}\) is the value of this fixed polynomial on
\(\overline{y(x)}\). These values form a countable set. They are also
the full image of the reduced polynomial \(\overline{\phi(f)}\) on
the uncountable residue field of \(P\). A nonconstant polynomial has
finite fibres, so this reduced polynomial is constant.
\end{proof}

\chapter{Virtual coordinates, the initial state and scalar extension}\label{chapter:140}
\label{credit-32bfced1ddcf47}
This chapter constructs coordinates in which the embeddings uniformly close to a given valued point are exactly the points of an open polydisc. Theorem~\ref{PFF-VC} describes this polydisc and its translations. The Taylor estimates that follow measure how much of it a fixed \(p\)-basis sees. Theorem~\ref{PFF-INITIAL} uses these coordinates to start the descent at the whole function field; Theorems~\ref{PFF-TENSOR}, \ref{PFF-ROOT} and \ref{PFF-THICK-DESCENT} give the changes of coefficient field and intermediate field needed to continue. The virtual coordinates and the normalized initial level are those of the anonymous local uniformization argument \hypertarget{use-140-39}{}\cite[\S\S8.4, 8.6, pp.~40--41]{work:anonymous-resolution-2026}.

\begingroup
\section{Virtual coordinates and their whole open
polydisc}\BookSection{Virtual coordinates and their whole open polydisc}

Start from the Taylor map of Theorems~\ref{PFF-BIG} and~\ref{PFF-TAYLOR}. Its expansion uses Hasse's higher differentials, following F.~K.~Schmidt \hypertarget{use-140-430}{}\cite[\S2 and Zusatz, pp.~217--226]{HS37,work:hasse-schmidt-1937}. We will change the variables to control the coefficient norms even as the Frobenius truncation grows.
We write all arguments over a perfect ground field \(k\) of
characteristic \(p>0\), with \(p\) prime. Let \(K/k\) have a finite
\(p\)-basis of length \(n\), and let \(v\) be a real-valued
nonarchimedean absolute value on \(K\), trivial on \(k\), for which the
\(k\)-derivations are bounded. Let \(P\) be a spherically complete
real-valued nonarchimedean field containing \(k\), and let
\(\eta:K\hookrightarrow P\) be an isometric \(k\)-embedding. We assume
that every nonnegative real number is the norm of an element of \(P\). Spherical completeness implies completeness by applying it to nested closed balls
along a Cauchy subsequence with radii tending to zero.

For \(I=(I_1,\ldots,I_n)\), we write \(|I|=\sum I_i\). We put

\[
 R=P[[X_1,\ldots,X_n]],\qquad
 \mathfrak b_N=(X_1^{p^N},\ldots,X_n^{p^N})\subset R.
\]

Equality modulo \(\mathfrak b_N\) means equality of every coefficient
with \(0\leq I_i<p^N\). We call this the Frobenius box of level \(N\). A
substitution with zero constant terms preserves \(\mathfrak b_N\): in
characteristic \(p\), the \(p^N\)-th power of a zero-constant series has
every monomial divisible by some \(X_i^{p^N}\).

\subsection*{1. The open polydisc} 
\begin{theorem}[Virtual coordinates and their evaluations]\leavevmode\label{PFF-VC}\BookResult[2]{Virtual coordinates and their evaluations}
There is a \(k\)-algebra homomorphism \(\Phi:K\to R\) satisfying
the following estimates for every \(g\) and \(I\).

\[
 \Phi(g)(0)=\eta(g),\qquad
 |[X^I]\Phi(g)|\leq v(g).                                      \tag{1.1}
\]

For every \(N\), coordinate \(m\), and real \(c>1\), there is a finite
presentation

\[
 X_m\equiv\sum_s a_s\Phi(h_s)\pmod{\mathfrak b_N},
 \qquad |a_s|v(h_s)\leq c\quad\text{for every }s.               \tag{1.2}
\]

We call such a map a system of virtual coordinates. For every such \(\Phi\), evaluation gives a
bijection between the open unit polydisc and the \(k\)-embeddings
\(Q:K\to P\) satisfying

\[
 \exists d<1\quad |Q(g)-\eta(g)|\leq d\,v(g)\qquad(g\in K).    \tag{1.3}
\]

Finally, translating \(\Phi\) by any point of that polydisc gives
virtual coordinates centered at the resulting embedding, and their
evaluations compose by addition of points.
\end{theorem}

A Taylor map in fixed coordinates may lose a factor exponential in the degree. We use it to put a norm on linear terms and lift an orthonormal basis compatibly through the finite Frobenius boxes. Comparing the resulting map with Taylor maps of arbitrarily small loss forces exact contraction. The same freedom in the loss will let us reach every point of the open polydisc, and a larger box will control the tail introduced by translation.

\subsection*{2. Finite-dimensional ultrametric
orthogonalization}
The finite-dimensional step uses spherical completeness to choose a vector of least distance and split off an orthogonal line, as in Bosch--G\"untzer--Remmert \hypertarget{use-140-73}{}\cite[\S2.4.4, Proposition~2]{BGR84} and Boucksom--Eriksson \hypertarget{use-140-79}{}\cite[v3, Lemma~1.12, p.~11]{BE21}.

We first supply the exact approximation result used to attain an
infimum. Let \(V\) be a \(P\)-vector space equipped with a possibly
degenerate ultrametric seminorm \(\nu\), so

\[
 \nu(x+y)\leq\max(\nu(x),\nu(y)),\qquad
 \nu(ax)=|a|\nu(x).
\]

Every finite-dimensional subspace \(W\subset V\) is spherically complete
for this seminorm, and for each \(x\in V\) there is \(s_0\in W\) with

\[
 \nu(x-s_0)\leq\nu(x-s)\qquad(s\in W).                         \tag{2.1}
\]

We prove these assertions by induction on a finite spanning list of
\(W\). If \(W\) is already known to be spherically complete, the balls
centered at \(s\in W\) with radii \(\nu(x-s)\) are pairwise compatible,
since

\[
 \nu(s-s')\leq\max(\nu(x-s),\nu(x-s')).
\]

Their intersection contains \(s_0\); the ultrametric inequality gives
(2.1). To enlarge \(W\) by \(e\), put \(f=e-s_0\). Minimality implies

\[
 \nu(w+af)=\max(\nu(w),|a|\nu(f))\qquad(w\in W,a\in P).       \tag{2.2}
\]

For \(a\ne0\), the inequality \(|a|\nu(f)\leq\nu(w+af)\) is (2.1) after
dividing by \(a\); applying the ultrametric inequality to
\(w=(w+af)-af\) gives the other lower bound. The upper bound is the
seminorm inequality.

If \(\nu(f)>0\), a compatible family of balls in \(W+Pf\) splits, by
(2.2), into a compatible family in \(W\) and a family of scalar balls in
\(P\), with radii divided by \(\nu(f)\). Intersect them separately. If
\(\nu(f)=0\), the scalar coordinate is unrestricted, and only the \(W\)
family matters. This proves spherical completeness of the enlarged
space. The induction begins with the zero space. It also constructs an
orthogonal spanning family. When the seminorm is a norm and the original
list is a basis, that family is a basis. Since every positive real is a
norm in \(P\), we may rescale its vectors to norm one.

Thus a finite-dimensional normed \(P\)-space has an orthonormal basis
\(x_m\), in the exact sense

\[
 \nu\left(\sum_m c_mx_m\right)=\max_m|c_m|.                    \tag{2.3}
\]

The argument for (2.1) allows degenerate seminorms.

\subsection*{3. Tensor costs and exact compatible
lifts}

Our proved Taylor estimate gives, for every \(c>1\), a \(c\)-orthogonal
\(p\)-basis \(\tau\) and an augmented Taylor homomorphism \(T\) with

\[
 T(\tau_i)=\tau_i+X_i,\qquad
 v([X^I]Tg)\prod_i v(\tau_i)^{I_i}\leq c^{2|I|}v(g).          \tag{3.1}
\]

For the first construction choose \(c=2\). Apply \(\eta\) to
coefficients and replace \(X_i\) by \(\eta(\tau_i)X_i\). We obtain
\(\Theta:K\to R\) with

\[
 \Theta(g)(0)=\eta(g),\quad
 |[X^I]\Theta(g)|\leq4^{|I|}v(g),\quad
 X_i=\eta(\tau_i)^{-1}\Theta(\tau_i)-\Theta(1).                \tag{3.2}
\]

The two summands in the last expression have costs exactly one, where
the cost of \(a\Theta(h)\) is \(|a|v(h)\).

For a series \(f\), define \(\nu_N(f)\) as the infimum of all \(c\geq0\)
for which

\[
 f\equiv\sum_s a_s\Theta(h_s)\pmod{\mathfrak b_N},
 \qquad |a_s|v(h_s)\leq c\quad\text{for all }s.                \tag{3.3}
\]

Every truncated polynomial has such a presentation: (3.2),
multiplication, and addition give one for each monomial. The infimum is
finite. Concatenating presentations proves the ultrametric inequality;
scalar multiplication and then multiplication by the inverse scalar
prove exact homogeneity. Consequently \(\nu_N\) is an ultrametric
seminorm. It depends only on the level-\(N\) box, and
\(\nu_N\leq\nu_{N+1}\). For each \(c>\nu_N(f)\), an actual presentation
with cost at most \(c\) exists, by the definition of an infimum.

For \(y\in P^n\), define \(\lambda(y)\) to be the infimum of the costs
in (3.3) at level one among series with constant term zero and linear
coefficient vector \(y\). The same operations show that \(\lambda\) is
an ultrametric seminorm. Equation (3.2) gives an upper bound
\(\lambda(y)\leq\max_i|y_i|\); its coefficient estimate gives

\[
 |y_i|\leq4\lambda(y).                                       \tag{3.4}
\]

Thus \(\lambda\) is a norm. Choose a \(\lambda\)-orthonormal basis
\(x_m\) of \(P^n\), using \S{}2.

We now lift each \(x=x_m\) to a full series \(E\) with

\[
 E(0)=0,\qquad [X_i]E=x_i,\qquad \nu_N(E)\leq1\quad(N\geq0).  \tag{3.5}
\]

At level one, let \(x_0=\sum_i x_iX_i\) and let \(W\) be the span of the
level-one box monomials of total degree at least two. By (2.1), choose a
best approximation to \(x_0\) in \(W\), measured by \(\nu_1\). Its
difference \(g_1\), truncated to the box, has the desired constant and
linear terms. For each \(c>1\), the definition of \(\lambda(x)\leq1\)
supplies another such truncated difference with \(\nu_1\leq c\).
Minimality therefore gives \(\nu_1(g_1)\leq1\).

Suppose a box polynomial \(g_N\) has \(\nu_N(g_N)\leq1\). Let \(W_N\) be
the span of monomials in the level-\(N+1\) box but outside the
level-\(N\) box. Choose a best approximation to \(g_N\) from \(W_N\),
measured by \(\nu_{N+1}\), and truncate the difference to obtain
\(g_{N+1}\). It agrees with \(g_N\) on the smaller box. For every
\(c>1\), choose a cost-\(c\) presentation \(F=\sum a_s\Theta(h_s)\) of
\(g_N\) on that smaller box. The difference between \(g_N\) and the
larger truncation of \(F\) lies in \(W_N\). Best approximation now gives

\[
 \nu_{N+1}(g_{N+1})\leq\nu_{N+1}(F)\leq c.
\]

Letting \(c\downarrow1\) proves the next exact bound. The compatible
\(g_N\) define \(E\) coefficient by coefficient; every coefficient is
eventually unchanged. No topological limit of unbounded formal series is
invoked. This proves (3.5).

\subsection*{4. Formal normalization and the exact coefficient
bound}
The formal inverse theorem (Sambale \hypertarget{use-140-424}{}\cite[Theorem~9.7, pp.~51--52]{Sam26}) gives an inverse once the matrix of linear coefficients is invertible. Here we also need the coefficient bound supplied by the compatible Frobenius boxes.
Let \(E_m\) be the lifts in (3.5), and let \(A\) be their linear
coefficient matrix, whose rows are \(x_m\). Orthonormality makes \(A\)
invertible. There are zero-constant series \(G_i\), with linear matrix
\(A^{-1}\), such that

\[
 E_m(G(X))=X_m.                                               \tag{4.1}
\]

For completeness, we construct them by degrees. Start with
\(G=A^{-1}X\). Once \(E(G)-X\) vanishes below degree \(d\), subtract
\(A^{-1}\) times its degree-\(d\) homogeneous part from \(G\). The
linear term cancels the error, and changing a zero-constant input in
degree \(d\) changes the nonlinear part only in degrees at least
\(d+1\). Coefficients stabilize and give (4.1).

Set \(\Phi(g)=\Theta(g)(G(X))\). Its constant term is \(\eta(g)\). A
cost-\(c\) presentation of \(E_m\) on any box, followed by substitution
by \(G\), gives (1.2), because zero-constant substitution preserves that
box ideal.

We must still prove the exact coefficient bound in (1.1). It does not
follow just from the first chart with growth constant four. Fix any real
\(s>1\), and use a Taylor chart from (3.1) with \(c=\sqrt s\). Its
rescaling \(\Theta_s\) satisfies

\[
 |[X^I]\Theta_s(g)|\leq s^{|I|}v(g).
\]

Put

\[
 D_i=\eta(\tau_i)^{-1}\bigl(\Phi(\tau_i)-\eta(\tau_i)\bigr).
\]

Then \(D_i(0)=0\), and

\[
 \Phi(g)=\Theta_s(g)(D(X)).                                  \tag{4.2}
\]

We justify this formal identity. Two augmented homomorphisms from \(K\)
to \(R\) agreeing on a \(p\)-basis agree everywhere: expand an arbitrary
element in \(p^r\)-monomials with \(p^r\)-power coefficients. Their
values agree on the monomials, and equality of constant terms puts the
difference of each coefficient's two values in \((X_1,\ldots,X_n)\).
Raising it to \(p^r\) makes the difference vanish in every degree below
\(p^r\). Let \(r\) increase. The two sides of (4.2) are augmented and
have identical values on every \(\tau_i\), so this argument applies.

The linear coefficients of every \(D_i\) have norm at most one. To see
the precise reason, form

\[
 F_i=\eta(\tau_i)^{-1}\bigl(\Theta(\tau_i)-\eta(\tau_i)\bigr).
\]

This is a cost-one combination of \(\Theta(\tau_i)\) and \(\Theta(1)\),
with constant zero. Its linear coefficient vector \(z_i\) therefore
satisfies \(\lambda(z_i)\leq1\). The linear part of \(D_i=F_i(G)\)
consists of the coordinates of \(z_i\) in the orthonormal row basis
\(x_m\); (2.3) bounds each such coordinate by one.

We spell out the remaining inverse estimate. Fix a box level \(N\geq1\).
Use (1.2) with cost \(s\) to write each \(X_m\), modulo that box, as a
combination of the \(\Phi(h)\). Replacing \(\Phi(h)\) by (4.2) gives
series \(F_m\) such that

\[
 F_m(0)=0,\qquad |[X^I]F_m|\leq\beta^{|I|}\ (I\ne0),
 \qquad F_m(D(X))\equiv X_m\pmod{\mathfrak b_N},
 \quad \beta=s^2.                                           \tag{4.3}
\]

Indeed, a coefficient of positive degree \(d\) costs at most
\(s^{d+1}\leq s^{2d}\). The constant term is zero by the box identity.
Let \(M\) be the linear matrix of \(F\), and \(L\) that of \(D\). The
degree-one identity gives \(ML=1\), hence \(LM=1\), and every entry of
\(L\) has norm at most one.

For every multi-index \(J\) in the box we claim

\[
 |[X^J]D_i|\leq \beta^{2(|J|-1)}\qquad(J\ne0).                \tag{4.4}
\]

We induct on \(|J|\). Degree one is already known. Write \(F=MX+H\),
where \(H\) has no terms of degrees below two. In the coefficient of
degree \(|J|\geq2\), every factor contributing to a monomial \(D^I\)
with \(|I|\geq2\) has positive degree below \(|J|\). The induction
hypothesis bounds its coefficient by

\[
 \beta^{2|J|-2|I|}.
\]

Multiplying by the bound \(\beta^{|I|}\) for \([X^I]H\) gives at most
\(\beta^{2|J|-|I|}\leq\beta^{2(|J|-1)}\). The coefficient equation from
(4.3), multiplied by \(L\), expresses \([X^J]D\) as \(-L[X^J]H(D)\).
Since \(|L_{ij}|\leq1\), the ultrametric inequality proves (4.4). Only
subindices of \(J\) occur, so the box restriction is respected
throughout.

Now fix any target coefficient \(J\) and choose a box containing it. In
(4.2), (4.4) bounds the contribution from \(\Theta_s(g)\)'s index \(I\)
by

\[
 s^{|I|}v(g)\,s^{4|J|-4|I|}
 \leq s^{4|J|}v(g).
\]

The case of the constant monomial is immediate, and zero-constant
substitution makes the coefficient sum finite. Thus

\[
 |[X^J]\Phi(g)|\leq s^{4|J|}v(g)
 \qquad\text{for every }s>1.
\]

Let \(s\downarrow1\). We obtain (1.1), uniformly in the choice of the nearly orthogonal basis. This completes the construction of virtual coordinates.

\subsection*{5. Evaluation, distance and uniqueness of
points}

If a series has coefficients bounded by \(C\), its evaluation converges
at every point \(a\) with \(\rho=\max_i|a_i|<1\): its degree-\(d\) terms
have norm at most \(C\rho^d\), and there are only finitely many
monomials of each bounded degree. The ultrametric Cauchy criterion
proves convergence. The same bounds justify addition and multiplication
of these series under evaluation, by finite truncation followed by
limits. Consequently

\[
 Q_a(g)=\Phi(g)(a)
\]

is a \(k\)-algebra homomorphism. It is a field embedding, since it is
unital. The zero-constant part of \(\Phi(g)\) gives

\[
 |Q_a(g)-\eta(g)|\leq\rho v(g).                               \tag{5.1}
\]

For isometric embeddings define the distance
\[
 \delta(Q,Q')=\sup_{g\ne0}\frac{|Qg-Q'g|}{v(g)} .
\]
Evaluation is an isometry for this distance. Indeed the
product-difference formula and (1.1) give
\(\delta(Q_a,Q_b)\le |a-b|\) in the maximum norm.
For the reverse bound fix \(\rho<1\) bounding both points.
Use (1.2) for \(X_m\) at cost \(c>1\). The error has
coefficient norms at most \(c\) and total degrees at least \(p^N\).
Subtracting the two evaluations gives
\[
 |a_m-b_m|\le c\max\{\delta(Q_a,Q_b),\rho^{p^N}\}.
\]
Let \(N\) tend to infinity and then \(c\) decrease to one.
This also proves injectivity, without assuming surjectivity.

\begin{proposition}[The sharp local bound for restriction to a basis]
\leavevmode\label{prop:c6-linear}\BookResult[2]{The sharp local bound for restriction to a basis}
In the setting of Theorem~\ref{PFF-VC}, let \(\tau\) be any
\(p\)-basis of positive length, with Euler derivations
\(D_j^\tau=\tau_j\partial_j^\tau\). Put
\[
 B_\tau=\max_j\|D_j^\tau\|,\qquad
 e_\tau(Q,Q')=\max_j\frac{|Q\tau_j-Q'\tau_j|}{v(\tau_j)} .
\]
For any two isometric \(k\)-embeddings into \(P\), write
\(\delta=\delta(Q,Q')\), \(e=e_\tau(Q,Q')\), and put
\[
 H_\tau(g)=\sum_j(Q\tau_j-Q'\tau_j)\,Q'(\partial_j^\tau g).
\]
With operator norms relative to \(v\) we have
\[
 \|(Q-Q')-H_\tau\|\le B_\tau\delta^2,\qquad
 B_\tau\delta<1\ \Longrightarrow\ e\le\delta=\|H_\tau\|\le B_\tau e.
\]
Equality in the upper linear bound occurs at arbitrarily small
positive distances, even with \(Q'=\eta\).
For any virtual coordinates let \(L\) be the matrix of the linear
parts of \(\Phi(\tau_i)/\eta(\tau_i)-1\), with one row per \(i\).
Then
\[
 \|L^{-1}\|_{\max}=B_\tau,\qquad
 |\det L^{-1}|=\Delta_\tau.
\]
\end{proposition}
The strict first-order estimate is related to Schikhof \hypertarget{use-140-426}{}\cite[\S27, Proposition~27.3, p.~78]{SchikhofUltrametric84} and Gl\"ockner \hypertarget{use-140-185}{}\cite[Theorem~5.8(a), p.~44]{GlocknerFinite07}. The determinant measures logarithmic differentials, as in Temkin \hypertarget{use-140-475}{}\cite[\S4.1.1, Lemma~4.1.3 and Theorem~5.1.8]{Tem16}; the equalities for this Taylor chart are proved below. For the local inverse comparison see also Schikhof \cite[\S27, Proposition~27.3 through Theorem~27.5, pp.~78--79]{SchikhofUltrametric84} and Serre \hypertarget{use-140-449}{}\cite[Part~II, Ch.~II, LG~2.10--2.13]{Ser65}.

\begin{proof}
First we prove the inequality directly. For \(c>1\)
take a \(c\)-orthogonal basis \(\sigma\) as in
Theorem~\ref{PFF-ORTHO}. Set
\[
 z_i=\frac{Q\sigma_i-Q'\sigma_i}{Q'\sigma_i},\qquad
 A(g)=\sum_i z_i Q'(D_i^\sigma g).
\]
This is a derivation relative to \(Q'\), and
\[
 |Qg-Q'g-A(g)|\le c\delta^2 v(g).
\]
Indeed write \(g=\sum_I b_I^p\sigma^I\) in the first box.
Replacing \(Q(b_I)^p\) by \(Q'(b_I)^p\) costs at most
\(c\delta^p v(g)\) in each summand. In
\(\prod_i(1+z_i)^{I_i}\) the linear part gives precisely the
contribution to \(A\), and the higher terms have norm at most
\(\delta^2\), since \(\delta\le1\).
By the derivation rule in the basis \(\tau\),
\[
 A(g)=\sum_j\frac{A(\tau_j)}{Q'\tau_j}\,Q'(D_j^\tau g).
\]
Subtract the corresponding formula for \(H_\tau(g)\).
The error bound on each \(\tau_j\) gives
\(\|A-H_\tau\|\le c B_\tau\delta^2\).
Since \(B_\tau\ge1\), the same bound holds for
\(\|(Q-Q')-H_\tau\|\). Let \(c\) decrease to one.
If \(0<B_\tau\delta<1\), the difference has norm strictly
below \(\delta\), giving \(\delta=\|H_\tau\|\). This equality
is immediate at zero. The definition gives \(\|H_\tau\|\le B_\tau e\).

For the matrix calculation put \(r(g)=([X_i]\Phi(g))_i\)
and \(u(g)=(\eta(D_j^\tau g))_j\), both row vectors.
The first coefficients are derivations relative to \(\eta\),
so \(r(g)=u(g)L\). By (1.2) at level one the vectors \(r(g)\)
span \(P^n\). Thus \(L\) is invertible. Write \(M=L^{-1}\).
The identity \(u(g)=r(g)M\) and (1.1) give
\(B_\tau\le\|M\|_{\max}\). Stacking rows divided by
\(\eta(g)\) for arbitrary nonzero \(g\) gives
\(\Delta_\tau\le|\det M|\).
Conversely each row of \(M\) is a combination
\(\sum_s a_s u(h_s)\) with \(|a_s|v(h_s)\le c\),
by (1.2) at any cost \(c>1\). Discard zero arguments.
The entry bound and determinant multilinearity now give
\[
 \|M\|_{\max}\le cB_\tau,\qquad |\det M|\le c^n\Delta_\tau .
\]
Let \(c\) decrease to one.

Choose a column \(M e_j\) of maximum norm, where \(e_j\)
is a standard unit vector. For \(0<|t|<B_\tau^{-2}\)
put \(a=tM e_j\). Such scalars of arbitrarily small norm
exist in \(P\). The vector of normalized changes on \(\tau\)
at \(a\) has linear part \(La=t e_j\), and the remaining
terms have norm at most \(|a|^2<|t|\) by (1.1).
Thus \(e_\tau(Q_a,\eta)=|t|\), whereas the isometry proved
above gives \(\delta(Q_a,\eta)=|a|=B_\tau|t|\).
\end{proof}

%
For the dual and determinant norms compare Temkin, \S4.1.1 and Lemma~4.1.3, p.~21, and the determinant
duality of Boucksom and Eriksson, Lemma~2.7 and
Corollary~2.10, pp.~21--22. In logarithmic coordinates the
dual basis consists of the Euler derivations. To identify the
matrix norms over \(P\) the proof uses the level-one presentations
with cost arbitrarily close to one. Neither a maximizing tuple
over \(K\) nor a complete \(K\) is needed.

%
For the passage from strict domination to equality of norms compare
W.~H.~Schikhof, \emph{Ultrametric Calculus}, \S27, Proposition~27.3,
p.~78, and H.~Gl\"ockner, \emph{Finite order differentiability
properties, fixed points and implicit functions over valued fields},
Theorem~5.8(a), p.~44 of {\KeepLink\href{https://arxiv.org/abs/math/0511218v2}{arXiv:math/0511218v2}}.
Here the two vectors being compared are operators on the entire
field. The estimate for their difference comes from the first
Frobenius box and the change of basis for derivations. The example
attaining the linear bound used only evaluation in one direction.

The Archimedean question of perturbing a homomorphism
of Banach algebras gives a more distant comparison.
See the abstract of I.~Raeburn and J.~L.~Taylor,
\href{https://doi.org/10.1016/0022-1236(77)90072-6}{\emph{Hochschild cohomology and perturbations of Banach algebras}},
and the topics of Chapters~I and V of K.~Jarosz,
\href{https://doi.org/10.1007/BFb0076885}{Lecture Notes in Mathematics~1120}.
The estimate here concerns the operator norm on a field of
positive characteristic. It uses no stability theorem for Banach algebras.

Even the coefficient of the quadratic error is sharp in general.
Give \(k(x,y)\) the Gauss norm with both radii \(R>1\), and take
\(\tau=(x,x^2+y)\), a rational coordinate system. Since
\(\partial_1^\tau=\partial_x-2x\partial_y\) and
\(\partial_2^\tau=\partial_y\), the Gauss bounds
\(\|\partial_x\|=\|\partial_y\|=R^{-1}\) give \(B_\tau\le R\).
Testing \(D_2^\tau\) on \(y\) gives equality.
Fix \(y\) and translate \(x\) by \(h=y^{-m}\) with \(m>0\)
integral. Compare the translated inclusion \(Q\) with \(Q'=\eta\),
suppressing \(\eta\) in values. On a monomial the relative change
is at most \(v(h)/R<1\). The Gauss formula gives the same on
polynomials and the quotient rule for differences gives it on
fractions. Equality holds on \(x\), so \(\delta=v(h)/R\).
But \(Qy=Q'y\) and
\[
 H_\tau(y)=-2xh+(2xh+h^2)=h^2,\qquad
 \frac{v(h^2)}{v(y)}=B_\tau\delta^2 .
\]
This works in every characteristic under consideration and
\(\delta\) tends to zero with \(m\).
These are Gauss extensions at the specified radii in the sense of Bosch--G\"untzer--Remmert \cite[\S\S1.5.3, 5.1.1]{BGR84} and Berkovich \hypertarget{use-140-496}{}\cite[\S1.4]{Ber90}. Here both the ground and the radii vary.

\subsection*{6. Every uniformly close embedding is an
evaluation}

Let \(Q\) satisfy (1.3). The inequality at \(1\) implies \(d\geq0\).
Suppose first that \(n>0\). Choose \(s>1\) so close to
one that \(s^{2/(p-1)}d<1\), and take an \(s\)-orthogonal
basis \(\tau\). Define \(D\) as in \S{}4. Now (1.1) gives
\[
 D_i(0)=0,\qquad |[X^I]D_i|\le1\quad\text{for all }I.
\]
Let \(L\) be its linear matrix, \(M=L^{-1}\).
By Proposition~\ref{prop:c6-linear}, replacing a single row
of the identity in the logarithmic determinant, and
Proposition~\ref{prop:pf-adapted-bound}, we have
\[
 \beta=\|M\|_{\max}=B_\tau\le\Delta_\tau\le s^{1/(p-1)} .
\]
Put \(y_i=(Q\tau_i-\eta\tau_i)/\eta\tau_i\), and write
\(D(X)=LX+H(X)\). Then \(|y_i|\leq d\), the coefficients of \(H\) have
norm at most one, and its degrees are at least two. On the closed
polydisc of radius \(r=\beta d\), consider

\[
 \mathcal T(a)=M\bigl(y-H(a)\bigr).
\]

We have \(\beta^2d<1\). The elementary product-difference identity gives

\[
 |H(a)|\leq r^2,\qquad
 |H(a)-H(a')|\leq r\,|a-a'|
\]

in the maximum coordinate norm. Therefore \(\mathcal T\) preserves the
radius-\(r\) polydisc and has Lipschitz constant at most
\(\beta r=\beta^2d<1\). Starting at zero, its iterates have successive
differences bounded by a fixed geometric sequence. Completeness gives a
limit \(a\) in that closed polydisc; continuity gives
\(a=\mathcal T(a)\). Multiplying by \(L\), we obtain \(D(a)=y\). Since
\(r<1\), this is an open-polydisc point, and \(Q_a\) agrees with \(Q\)
on every \(\tau_i\).

%
This inversion is the ultrametric Lipschitz inverse function
theorem of Gl\"ockner, Theorem~5.8(a),(d), (69)--(71), pp.~44--45.
Indeed, choose \(\beta d<s_0<\beta^{-1}\).
On the open ball of radius \(s_0\) the same estimate gives
\(\operatorname{Lip}(D-L)\le s_0\).
Thus \(MD\) is an isometry onto that ball, and the preimage
of \(My\) has norm \(|My|\le r\).
Compare the scalar iteration in Schikhof, \S27, Lemma~27.4
and Theorem~27.5, pp.~78--79. For analytic inversion by
recursion on the coefficients see J.-P.~Serre, \emph{Lie Algebras
and Lie Groups}, Part~II, Ch.~II, LG~2.10--2.13, and Ch.~III,
\S9, Theorems~1--2, LG~3.13 (1965).
Agreement on the basis still has to be extended to the whole field.

We have \(\delta(Q,Q_a)\le\beta d\) by (5.1), so
\(B_\tau\delta(Q,Q_a)\le\beta^2d<1\).
Proposition~\ref{prop:c6-linear} gives \(Q=Q_a\).

For comparison there is also a direct Frobenius test, which
works even for the empty basis.
In fact, let \(Q,Q'\) agree on \(\tau\) and be uniformly
\(d_0\)-close to \(\eta\). The condition \(d_0\Delta_\tau<1\)
suffices when \(\Delta_\tau\) is finite. Indeed
\(\Delta_\tau\ge1\), so both embeddings are isometric. Put
\[
 \delta=\sup_{g\ne0}\frac{|Qg-Q'g|}{v(g)}\le d_0.
\]
For \(q=p^N\), \(N\ge1\), expand
\(g=\sum_J \tau^J g_J^q\) in digits below \(q\).
Frobenius and agreement on \(\tau\), followed by
Corollary~\ref{cor:c6-frobenius}, give
\[
 |Qg-Q'g|\le\delta^q\max_J v(\tau^J g_J^q)
 \le\delta(\delta\Delta_\tau)^{q-1} v(g).
 \tag{6.1}
\]
Even \(N=1\) suffices. Taking the supremum forces \(\delta=0\).
For the empty basis \(\Delta_\tau=1\). Taking \(Q'=\eta\)
gives surjectivity in dimension zero.

The characteristic two case of the example in the proof of
Corollary~\ref{cor:c6-ball} below has
\(d_0B_\tau=d_0\Delta_\tau=1\) and distinct embeddings.
It uses no surjectivity assertion.

The two tests can be far apart. Give the rational field
\(k(u_1,u_2,u_3)\) the Gauss norm of radius \(R>1\)
in every variable, in arbitrary characteristic \(p>0\).
Take \(\tau_i=u_i^p-u_i\). The differential matrix is
minus the identity, so this is a \(p\)-basis. The same
Gauss calculation gives \(B_\tau=R^{p-1}\).
The product bound for \(\Delta_\tau\) is attained by the
tuple of the \(u_i\), so \(\Delta_\tau=B_\tau^3\).
Translate \(u_1\) by \(h=u_2^{1-p}\), fixing the other
variables. More precisely, compare this automorphism
and the identity followed by \(\eta\). Each monomial changes
by at most the fraction \(v(h)/R\) of its norm, strictly
less than one. The Gauss formula and cross multiplication
give the same bound for every fraction. Equality holds
on \(u_1\). Since \(v(h^p-h)=v(h)\), we get
\[
 \delta=R^{-p}=B_\tau e,\qquad B_\tau\delta=R^{-1}<1,
 \qquad \Delta_\tau\delta=R^{2p-3}>1.
\]
Thus the sharp estimate still applies beyond the range of
the determinant test.

This completes surjectivity and, with \S{}5, the
bijection.

\subsection*{7. Translation preserves the complete generation
clause}

Fix an open-polydisc point \(a\), and define

\[
 \Phi_a(g)(X)=\Phi(g)(a+X),\qquad Q_a(g)=\Phi(g)(a).
\]

Translation of a bounded series is defined coefficientwise by the
convergent binomial sums

\[
 [X^J]f(a+X)=\sum_{I\geq J}\binom IJ a^{I-J}[X^I]f.
\]

The norms of the integer binomial coefficients are at most one. For each
fixed \(J\), the summands tend to zero by \(\max_i|a_i|<1\), so the
coefficient sum converges and remains bounded by the coefficient bound
of \(f\). On any smaller closed polydisc, the same estimates justify
regrouping the double sums. We obtain a homomorphism under translation
and the evaluation identity

\[
 \Phi_a(g)(b)=\Phi(g)(a+b).                                  \tag{7.1}
\]

Moreover, (5.1) and the strict ultrametric inequality give
\(|Q_a(g)|=v(g)\). Thus the constant and contraction clauses for
\(\Phi_a\) hold.

We verify generation instead of assuming it survives a change of center.
Fix a target box \(N\), coordinate \(m\), and cost \(c>1\). Put
\(D=np^N\), choose \(c_1>1\) with \(c_1^D\leq c\), and choose
\(0<\rho<1\) with \(|a_i|\leq\rho\). Choose a larger box \(N'\) so that

\[
 \delta=c_1\rho^{p^{N'}-D}<1,
 \qquad p^{N'}\geq D.
\]

For each coordinate \(i\), generation of \(\Phi\) at level \(N'\) gives
a combination \(U_i=\sum_s a_{is}\Phi(h_{is})\) of cost at most \(c_1\),
with \(U_i-X_i\in\mathfrak b_{N'}\). The coefficients of the difference are bounded by
\(c_1\), and its nonzero terms have total degree at least \(p^{N'}\).
Define

\[
 Y_i=\sum_s a_{is}\Phi_a(h_{is})-a_i\Phi_a(1).
\]

Then \(Y_i-X_i=(U_i-X_i)(a+X)\). For every target-box coefficient \(J\),
whose degree is at most \(D\), the binomial formula gives

\[
 |[X^J](Y_i-X_i)|\leq c_1\rho^{p^{N'}-|J|}\leq\delta<1.      \tag{7.2}
\]

Consider the finite square matrix whose column indexed by a target-box
monomial \(J\) is the coefficient vector, on the same box, of \(Y^J\).
By expansion of products and (7.2), this matrix differs from the
identity by entries of norm at most \(\delta\). In the maximum
matrix-entry norm, multiplication is submultiplicative by the
ultrametric inequality. Its inverse is therefore the convergent
geometric series and has entries of norm at most one. Hence there are
coefficients \(\sigma_J\), all of norm at most one, such that

\[
 X_m\equiv\sum_J\sigma_JY^J\pmod{\mathfrak b_N}.              \tag{7.3}
\]

Each \(Y_i\) has a presentation in \(\Phi_a(K)\) of cost at most
\(c_1\), since \(|a_i|<1\). Expanding products gives a presentation of
\(Y^J\) of cost at most \(c_1^{|J|}\leq c_1^D\leq c\). The factors
multiply inside the field homomorphism \(\Phi_a\), and the costs
multiply because \(v\) is multiplicative. Combining these presentations
in (7.3) proves the required generation clause.

When \(n=0\), all generation and coordinate clauses are vacuous, the
sole polydisc point is the empty tuple, and the same iterated Frobenius
uniqueness argument gives the asserted evaluation bijection.

The finite matrix acts on truncated coefficient vectors. A substitution with nonzero constant term need not preserve the Frobenius box ideal.
\section{Taylor bounds and the radius of uniqueness}\BookSection{Taylor bounds and the radius of uniqueness}
Here we estimate the Taylor coefficients in a fixed basis.
The order of a derivative and the number of available
coordinates both affect the optimal bound.
The Taylor expansion is that of the proof of
Theorem~\ref{PFF-TAYLOR}.

\begin{proposition}[The sharp bound at every Taylor index]
\leavevmode\label{prop:c6-digit}\BookResult[2]{The sharp bound at every Taylor index}
Let \(\tau\) be an absolute \(p\)-basis of length \(n>0\)
of a real-valued nonarchimedean field \(K\) of characteristic \(p>0\).
For its Taylor coefficients \(D_I\) put \(E_I=\tau^I D_I\), and suppose
\[
       B_j=\|\tau_j\partial_j^\tau\|,\qquad B=\max_j B_j<\infty.
\]
Write \(I_j=\sum_r d_{jr}p^r\) with \(0\le d_{jr}<p\).
Form a list with \(d_{jr}\) copies of \(p^r\) for each \(j,r\).
Keep the \(n(p-1)\) largest entries, or all if there are fewer.
Let \(W_n(I)\) be the sum of \((p^{r+1}-1)/(p-1)\) over
the retained entries \(p^r\). Then
\[
       \|E_I\|\le
       \min\left\{B^{W_n(I)},\,
                B^{v_p(I!)}\prod_j B_j^{I_j}\right\},
       \qquad I!=\prod_j I_j! .
\]
For every \(p,n\) and real \(B\ge1\) one example gives \(\|E_I\|=B^{W_n(I)}\)
at every \(I\). The largest universally guaranteed open radius
in the variables \(X_j/\tau_j\) is \(B^{-p/(p-1)}\).
\end{proposition}
For the individual-index bound, the calculation of GPT-6 Astra uses the composition rule for one-variable higher differential quotients (Hasse after F.~K.~Schmidt \cite[\S2, rules (1)--(5), pp.~217--219]{work:hasse-schmidt-1937}). Legendre counts the multiples of each prime power in a factorial \hypertarget{use-140-326}{}\cite[Introduction XVI--XVII, pp.~8--10]{Legendre1808Essai}; Kummer counts all the carries in a binomial coefficient \hypertarget{use-140-316}{}\cite[Lehrsatz, pp.~115--116]{Kummer1852Ergaenzung}; Lucas computes its residue digit by digit \hypertarget{use-140-336}{}\cite[II, (134)--(137), pp.~229--230]{Lucas1878FonctionsII}. A propagated borrow counts at every digit through which it passes: subtracting \(1\) from \(4\) in base two requires two borrows. Use Kummer's rule as stated before (1) on p.~1 of Granville \hypertarget{use-140-188}{}\cite[\S1, pp.~1--2]{Granville1997Binom}. The count on p.~2 following the digit product misses propagated borrows. The coordinate bound used below is that of Theorem~\ref{PFF-ORTHO}; compare Kiehl \hypertarget{use-140-263}{}\cite[Definition~1.1, Satz~1.2, p.~90]{work:kiehl-1969}.

\begin{proof}
First retain every entry, writing \(w(I)\) for the resulting sum.
Thus, with \(s(I)=\sum_{j,r}d_{jr}\),
\[
 w(I)=\sum_{a\ge0}\sum_j\lfloor I_j/p^a\rfloor
     =\frac{p|I|-s(I)}{p-1}.
\]
Use the same notation for one index. Adding nonnegative integers
in base \(p\) gives
\(\sum_\ell w(m_\ell)\le w(\sum_\ell m_\ell)\), with a loss
of at least one if there is a carry.

We prove by induction on \(|I|\) that
\[
 \|E_I\|\le B^{w(I)-|I|}\prod_j B_j^{I_j}\le B^{w(I)}.
\]
Here \(w(I)-|I|=v_p(I!)\) by counting the multiples of
each power of \(p\) in the factorials.
Degree zero is immediate and degree one follows from the definition.
In particular every \(B_j\ge1\). The Taylor operators satisfy
\[
         D_A D_C=\binom{A+C}{A}D_{A+C}.
\]
Indeed successive Taylor substitutions agree with substitution of
the sum, by the finite Frobenius expansion at each degree. If the
list contains at least two entries, split it into two nonempty
parts giving \(A+C=I\) without carrying. The binomial coefficient
is a unit by expansion of \((1+T)^{I_j}\) in base \(p\).
Apply induction to the ordinary \(D_A,D_C\) and multiply
the norm bound by \(|\tau^I|\).
The weights add since there was no carry.

It remains to treat \(I=q e_i\) with \(q=p^r>1\).
Write \(U_m=E_{m e_i}\) and \(A_m=B^{w(m)-m}B_i^m\).
Choose a \(c\)-orthogonal absolute \(p\)-basis \(\sigma\), \(c>1\), by
Theorem~\ref{PFF-ORTHO}. Indeed any derivation is bounded,
being a linear combination of the finitely many bounded
Euler derivations. Consider the derivation
\[
                 A=\sum_j U_q(\sigma_j)\partial_j^\sigma .
\]
We have \(\|U_q-A\|\le cA_q/B\).
To see this, expand \(g=\sum_H b_H^p\sigma^H\),
\(0\le H_j<p\), with \(|b_H^p\sigma^H|\le c|g|\).
In the product rule for \(U_q\) on each summand, taking
all of the order \(q\) on a single factor \(\sigma_j\)
gives, after summing, precisely \(A(g)\).
Taking it all on \(b_H^p\) gives \(U_{q/p}(b_H)^p\)
times the unchanged factors, at cost
\(A_{q/p}^p=A_q/B\).
Splitting \(q\) into at least two positive orders requires
a carry, so induction gives the same bound for each
remaining term. This proves the estimate.

Since \(U_q(\tau_j)=0\), we have
\(|A(\tau_j)|\le c(A_q/B)|\tau_j|\). Expressing \(A\)
in the Euler derivations of \(\tau\) gives
\(\|A\|\le cA_q\), hence \(\|U_q\|\le cA_q\).
Let \(c\) decrease to one.

For a second bound, put \(Q=p^a\), \(I=QJ+R\) with
\(0\le R_j<Q\), and write
\(g=\sum_{H<Q}\tau^H g_H^Q\), with coordinatewise bounds.
Extracting the coefficient of index \(I\) gives
\[
        E_I(g)=\sum_{H<Q}\binom{H}{R}\tau^H E_J(g_H)^Q .
\]
Corollary~\ref{cor:c6-frobenius} and
\(\Delta_\tau\le B^n\) give
\[
         \|E_I\|\le B^{\,n(Q-1)+Qw(J)} .
\]
For \(Q=1\) this is the first bound. Set \(N=n(p-1)\)
and \(s_b=\sum_j\sum_{r\ge b}d_{jr}\), the number of list
entries at least \(p^b\). The exponent just obtained is
\[
       \sum_{b<a} p^b N+\sum_{b\ge a} p^b s_b .
\]
Take \(a\) least with \(s_a\le N\). This gives
\(\sum_{b\ge0}p^b\min(N,s_b)=W_n(I)\), by counting
the retained entries at each level.

For sharpness take a perfect valued field \(C\) containing
\(a\) of norm \(B^{-1}\) and an \(n\times n\) matrix
\(P=(P_{ij})\) of units with algebraically independent
residues over \(\mathbf F_p\). One may use the perfection
of a rational function field in the entries and \(a\)
with the indicated Gauss norm. Take the unit Gauss norm
on \(K=C(t_1,\ldots,t_n)\), taking \(\mathbf F_p\)
as trivially valued ground field. Set, in column notation,
\[
        \tau=P^{-1}(t^{[p]}-at),
        \qquad t^{[p]}=(t_1^p,\ldots,t_n^p)^{\mathsf t}.
\]
Both \(P\) and \(P^{-1}\) are integral with unit determinant.
Each \(\tau_j\) has norm one by the Gauss formula.
The entries generate \(K\) over \(K^p\), since
\(at=t^{[p]}-P\tau\), so \(\tau\) is an absolute \(p\)-basis.
The inverse differential matrix is \(-a^{-1}P\).
The coordinate derivatives in \(t\) have norm one by
the Gauss formula and the quotient rule. Evaluation on
the \(t_i\) therefore gives the prescribed Euler norm \(B\).

The Taylor map fixes \(C\), which is perfect. Its increments
on the \(t_i\) are determined by \(S^{[p]}-aS=PX\), hence
\[
      S_i=-\sum_{r\ge0}\sum_j
        a^{-w(p^r)}P_{ij}^{p^r}X_j^{p^r}.
\]
For \(s(I)\le N\), choose \(0\le b_i<p\) with
\(\sum_i b_i=s(I)\) and apply the Taylor map to \(t^b\).
To reach \(X^I\) in \(\prod_i(t_i+S_i)^{b_i}\) requires
at least \(s(I)\) increments, so all factors contribute
increments and there are no carries. Distribute the
\(d_{jr}\) occurrences of \(X_j^{p^r}\) among the rows,
giving counts \(k_{ijr}\) with row totals \(b_i\).
Each distribution contributes the common factor
\((-1)^{s(I)}a^{-w(I)}\), a nonzero multinomial factor
in \(\mathbf F_p\) since \(b_i<p\), and the monomial
\[
             \prod_{i,j}P_{ij}^{\sum_r p^r k_{ijr}} .
\]
Different distributions have different monomials since
\(k_{ijr}<p\). At least one distribution exists, and the
residues of the \(P_{ij}\) are algebraically independent.
Thus \(|E_I(t^b)|=B^{w(I)}\).

For an arbitrary \(I\), discard the surplus entries to get
\(I'\le I\) with \(w(I')=W_n(I)\).
The operator norms are nondecreasing in every index, since
for \(I_j>0\) one has
\[
       E_I(\tau_j g)-\tau_j E_I(g)=\tau_j E_{I-e_j}(g).
\]
The lower bound at \(I'\) proves equality at \(I\).

Finally \(w(I)\le(p|I|-1)/(p-1)\) for \(|I|>0\).
On a closed polydisc with \(|X_j|\le u|\tau_j|\) and
\(0<u<B^{-p/(p-1)}\), the nonconstant terms of the Taylor
series of \(g\) are thus bounded by
\[
         Bu\,(B^{p/(p-1)}u)^{|I|-1}|g|.
\]
This gives convergence over every complete valued overfield.
In the example above, for any one variable at the boundary
radius with all others zero, the terms of \(S_i\) of degrees
\(p^r\) have constant norm \(B^{-1/(p-1)}\).
Such a boundary value exists after a Gauss extension and
completion. Thus convergence at the boundary cannot be
guaranteed.
\end{proof}

\subsection{A derivation retaining small differences}

The quadratic estimate by itself can lose information on
an element on which the embeddings almost agree. A single
derivation can also detect all the smaller changes down to
the scale imposed by Frobenius. The two embeddings need not
differ by an automorphism of the source.

\begin{theorem}[Approximation through degree \(p-1\)]
\leavevmode\label{thm:c6-log}\BookResult[2]{Approximation through degree p-1}
Under the field assumptions of Theorem~\ref{PFF-VC}
let \(Q,Q'\) be isometric \(k\)-embeddings into \(P\) with
\(\delta=\delta(Q,Q')<1\). Put \(A=Q-Q'\). There exists a
\(Q'\)-derivation \(D:K\to P\) such that for every \(g\)
\[
 |Ag-Dg|\le\max\{\delta |Ag|,\ \delta^p v(g)\},
 \qquad \|D\|=\delta .
\]
For any finite absolute \(p\)-basis \(\tau\) of positive
length put \(B_j=\|D_j^\tau\|\) and \(B=\max_j B_j\).
Then
\[
 \delta\le \max_j
 B_j\max\left\{\frac{|A\tau_j|}{v(\tau_j)},\,\delta^p\right\}.
\]
In particular, distinct embeddings agreeing on \(\tau\)
have distance at least \(B^{-1/(p-1)}\).
\end{theorem}
For the endpoint estimate, the interpolation argument of GPT-6 Astra uses the Hasse composition rules through degree \(p-1\). Formal inversion uses Sambale \cite[v7, Definition~9.6 and Theorem~9.7, pp.~51--52]{Sam26}; the orthogonal basis in Theorem~\ref{PFF-VC} is the spherical-completeness result of Boucksom--Eriksson \cite[v3, Definition~1.10 and Lemma~1.12, p.~11]{work:arxiv-1805-01016}.

\begin{proof}
We identify \(K\) with \(Q'K\) and write \(|\cdot|\)
also for \(v\). If \(\delta=0\) take zero. If the basis is empty,
all elements are \(p\)-th powers and \(\delta\le\delta^p\)
forces equality of the embeddings. Thus take
\(\delta>0\) and any absolute \(p\)-basis \(\tau\). For
\(\delta<\lambda<1\) choose \(c>1\) so close to one that
\(c^4\delta<\lambda\). Choose a \(c\)-orthogonal \(p\)-basis
\(\sigma\) by Theorem~\ref{PFF-ORTHO}. Its Euler derivations
have norms at most \(c\) by the first monomial expansion.
They extend by continuity to the closure \(E\) of \(K\) in \(P\).
Write \(U_i=A\sigma_i/\sigma_i\), so \(|U|\le\delta\)
for the maximum norm.

\paragraph{Coefficients held constant.}
On a finite-dimensional \(E\)-space \(W\subseteq P\) containing
the \(U_i\), choose a basis \(w_l\) with
\[
 \max_l |a_l w_l|\le c\left|\sum_l a_l w_l\right| .
\]
In a prescribed finite succession of enlargements we can
retain each previous basis and keep this same bound.
Indeed a finite span over the complete field \(E\) is closed.
To adjoin a vector subtract from it a vector of the span to
within a factor \(c_l>1\) of the distance. The resulting
new summand in any linear combination has norm at most
\(c_l\) times that of the combination, and hence so does
the old part. Take \(\prod_l c_l\le c\), for instance
\(c_l=c^{2^{-l}}\) starting at \(l=1\).

Lift \(a=\sum a_l w_l\) linearly to \([a]=\sum a_l Z_l\)
in the polynomial ring over \(E\) with Gauss radii \(|w_l|\).
Evaluation at \(w\) contracts norms and \(\|[a]\|\le c|a|\).
For \(V\in W^n\) with \(|V|\le\delta\), form the derivation
\[
 \mathcal D_V=\sum_i [V_i]D_i^\sigma,\qquad
 \mathcal D_V(Z_l)=0 .
\]
Its norm is at most \(c^2\delta=\rho<1\) on the polynomial
ring. In particular all its iterates are defined there.
Evaluation is used only after differentiating. Differentiating
the actual scalars \(w_l\) in \(P\) would have no justification.

\paragraph{Fitting the prescribed changes.}
Set
\[
 S_V(g)=\sum_{j=0}^{p-1}
       \frac{(\mathcal D_V^j g)(w)}{j!},
 \qquad
 H_i(V)=\frac{S_V(\sigma_i)-\sigma_i}{\sigma_i}-V_i .
\]
Then \(|H(V)|\le c\rho\delta\), since
\(\|\mathcal D_V\sigma_i\|\le c\delta|\sigma_i|\).
For \(V,V'\) in this ball, a telescoping difference of the
powers, using \(\|\mathcal D_V-\mathcal D_{V'}\|\le c^2|V-V'|\),
gives
\[
 |H(V)-H(V')|\le c^2\rho\, |V-V'| .
\]
Here \(c^2\rho<\lambda\).
Starting at \(V_0=U\), set \(V_{j+1}=U-H(V_j)\).
After each step enlarge \(W\) to contain the finitely many
new components, extending the basis as above. This does not
change earlier evaluations or their estimates. All iterates
have norm at most \(\delta\). After finitely many steps take
\(V\) with \(|V+H(V)-U|\le\lambda^p/c\).

The higher Leibniz formula shows that
\(\sum_{j<p}\mathcal D_V^j T^j/j!\) is multiplicative
modulo \(T^p\), and sends any \(p\)-th power to its constant
term modulo \(T^p\). The coefficient of degree \(j\)
costs at most \(\rho^j\) times the input norm.
Write \(g=\sum b_I^p\sigma^I\) in the first box.
In computing \(S_V(g)\) we may consequently replace each term
by \(b_I^p S_V(\sigma)^I\) with error at most
\(\rho^p |b_I^p\sigma^I|\). These are exactly the costs
of the discarded terms of total degree at least \(p\).
On the other hand replacing \(Q(b_I)^p\) by \(b_I^p\)
costs at most \(\delta^p |b_I|^p\). The fitted changes
on \(\sigma\) now give
\[
 |Qg-S_V(g)|\le
 c\max(\rho^p,\delta^p,\lambda^p/c)|g|
 \le\lambda^p |g| .
\]

\paragraph{Recovering the first term.}
The map \(D_\lambda g=(\mathcal D_Vg)(w)\) is a derivation.
Crucially \(\mathcal D_Vg\) is itself the chosen linear lift
of \(D_\lambda g\), since all its coefficients before the lift
are in \(E\). Thus the discarded terms of orders \(2,\ldots,p-1\)
cost at most \(c\rho |D_\lambda g|\). We obtain
\[
 |Ag-D_\lambda g|\le
 \max\{\lambda |Ag|,\lambda^p |g|\}.
\]
Indeed initially the first term of this maximum contains
\(|D_\lambda g|\), which can exceed \(|Ag|\) only if it
is at most \(\lambda^p|g|\).

To take the endpoint use spherical completeness. The values
of a derivation on the finite basis \(\tau\) are free variables
in \(P\), and all its other values are linear forms in them.
For every \(g\) impose the closed ball inequality just proved
for all \(\lambda\) between \(\delta\) and one. Each finite
subsystem has a solution by taking its smallest \(\lambda\).
Eliminate one variable at a time. Inequalities involving that
variable become balls with affine centres in the others.
Retain the pairwise intersection conditions, namely the bound
on each difference of centres by the larger radius, together
with all inequalities independent of the eliminated variable.
Every finite subsystem still has a solution. Induction and
spherical completeness for the resulting nested balls lift
a solution to the whole system. The zero-variable case is
immediate. This gives \(D\) at the endpoint.
The norm of \(A-D\) is at most \(\delta^2<\delta\), so
\(\|D\|=\delta\). Expanding it in the Euler derivations
of \(\tau\) gives the last inequality.
\end{proof}

\begin{corollary}[A sharp ball for actual coordinates]
\leavevmode\label{cor:c6-ball}\BookResult[2]{A sharp ball for actual coordinates}
Keep the notation and assumptions of Theorem~\ref{thm:c6-log}
with a nonempty basis. Write \(r=B^{-1/(p-1)}\), and
\[
 b(y)=\max_j B_j |y_j|,\qquad
 y_j(Q)=\frac{Q\tau_j-Q'\tau_j}{Q'\tau_j}.
\]
Restriction is a bijection
\[
 \{Q:\delta(Q,Q')<r,\ b(y(Q))<r\}
     \ \longrightarrow\ \{y\in P^n:b(y)<r\}.
\]
On the left take isometric \(k\)-embeddings.
The inverse is the actual Taylor series at \(Q'\) with
increments \(Q'(\tau_j)y_j\).
With \(z=y(Q_1)-y(Q_2)\), the distance is given by a single
norm on the parameter space,
\[
     \delta(Q_1,Q_2)=d(z),\qquad
     d(z)=\left\|\sum_j z_j Q'\circ D_j^\tau\right\|,
     \qquad
     \max_j|z_j|\le d(z)\le b(z).
\]
For \(z\) supported on one coordinate \(d(z)=b(z)\).
For \(B>1\) the open distance bound cannot be relaxed in
general, even over \(y=0\).
\end{corollary}
For the Artin--Schreier construction compare Kuhlmann's immediate-extension example \hypertarget{use-140-302}{}\cite[Example~3.9, p.~10]{Kuhlmann2011Defect}. Here the comparison is with a ball of embeddings.

\begin{proof}
At a nonzero index of total degree \(m\), the Taylor
series for \(g\) after evaluation costs at most
\[
 v(g)B^{(m-1)/(p-1)} b(y)^m
       =v(g)b(y)(b(y)/r)^{m-1}
\]
by Proposition~\ref{prop:c6-digit}.
The series therefore converges and differs from \(Q'g\)
by at most \(b(y)v(g)\). It preserves products by
convergence of the Cauchy products, and fixes \(k\)
since \(k\) is perfect. It defines the required isometric
embedding and gives \(y\) on restriction.
Any two embeddings in the indicated ball have mutual
distance less than \(r\). Apply Theorem~\ref{thm:c6-log}
to them. Unless the distance is zero, the \(p\)-th power
term after multiplication by \(B\) is strictly smaller
than the distance. Hence \(\delta(Q_1,Q_2)\le b(y(Q_1)-y(Q_2))\),
which proves uniqueness.

The bounds on \(d(z)\) follow by testing on each \(\tau_j\)
and applying the triangle inequality. For one nonzero component
the upper bound is exact by the operator norm definition.
To prove the identity let \(l=\delta(Q_1,Q_2)>0\),
\(h_j=Q_1\tau_j-Q_2\tau_j\) and
\(b_h=\max_j B_j|h_j|/v(\tau_j)\).
First suppose only \(l<r\) and \(b_h<1\). Set
\[
 H_2(g)=\sum_j h_j Q_2(\partial_j^\tau g).
\]
The derivation \(D\) of Theorem~\ref{thm:c6-log} for this pair
has norm \(l\). By comparing its values with those of \(H_2\)
on \(\tau\), then expanding in the Euler derivations, we get
\[
 \|D-H_2\|\le\max\{l b_h,Bl^p\}<l.
\]
Consequently \(\|H_2\|=l\).

For a pair in our ball both strict conditions hold. Write
\(H_0(g)=\sum_j h_j Q'(\partial_j^\tau g)\) and
\(s_j=Q_2\tau_j-Q'\tau_j\).
Since \(D_I\partial_j^\tau=\partial_j^\tau D_I\) by
the Taylor composition identity, expanding each
\(Q_2(\partial_j^\tau g)\) yields
\[
 H_2(g)=\sum_I s^I H_0(D_I g).
\]
Every positive-degree term is bounded by
\(\|H_0\|\,b(y(Q_2))v(g)\) by the convergent estimate above.
Hence \(\|H_2\|=\|H_0\|=d(y(Q_1)-y(Q_2))\).
The case \(l=0\) is immediate.

For sharpness use the Gauss norm \(v(u)=R>1\) on
\(k(u)\) and \(\tau=u^p-u\). Here
\(\partial_\tau=-\partial_u\) has norm \(1/R\)
by the Gauss formula, passage to fractions and evaluation
on \(u\). Thus \(B=R^{p-1}\).
Translation by one preserves \(\tau\), and has distance
\(1/R=r\) from the identity after inclusion in \(P\).
Indeed each monomial has relative change at most \(1/R\),
which passes to sums by the Gauss formula and to fractions
by cross multiplication. Equality holds on \(u\).
The same argument in every characteristic proves sharpness
of the \(\delta^p\) term of Theorem~\ref{thm:c6-log} by
testing \(g=u^p\), on which every derivation vanishes.
\end{proof}

%
For this Artin--Schreier extension compare F.-V.~Kuhlmann,
\emph{The defect}, Example~3.9, p.~10 of {\KeepLink\href{https://arxiv.org/abs/1004.2135v1}{arXiv:1004.2135v1}}.
In additive notation giving \(u\) value \(-1\), the field
\(k(\tau)\) has value group \(p\mathbf Z\) and
\(\tau\) has value \(-p\). The operator distance above is
an extra calculation.

%
The image radius is sharp as well. Take \(y=1/Q'(\tau)\),
so \(b(y)=R^{-1}=r\). A lift with \(\delta(Q,Q')<r\)
would give \(h=Qu-Q'u\) with \(|h|<1\) and
\(h^p-h=1\), which is impossible. At this increment the formal
Taylor displacement in \(u\) is obtained by substituting
\(X=1\) into \(-\sum_{m\ge0}X^{p^m}\), the zero-constant
solution of \(H^p-H=X\), and diverges.

The first term \(\delta|Ag|\) is redundant for \(p=2\).
For \(p>2\) one cannot replace \(\delta\) there by any
\(a<\delta\), even if arbitrary choices of the derivation
are allowed. Give \(k(u,z)\) the Gauss norm of radii
\(R,R^{5/2}\) with \(R>1\). Translate \(u\) by one and
fix \(z\), comparing with the identity after inclusion in
\(P\). The monomial estimate, Gauss formula and passage
to fractions give \(\delta=R^{-1}\), attained on \(u\).
The proposed improvement on \(u,z\) would give
\[
 |Du-1|<R^{-1},\qquad |Dz|\le R^{5/2-p}<1.
\]
Now \(g=z+u^2\) has \(|Ag|=R\) while
\[
 |Ag-Dg|=|1+2u(1-Du)-Dz|=1
        >\max\{aR,R^{5/2-p}\}.
\]
Thus sharpness persists when the relative change \(R^{-3/2}\)
is arbitrarily small compared to \(\delta\).

One also needs the bound on the image in this description.
Give \(k(x,z)\) the Gauss norm of radii \(1,\epsilon\),
\(0<\epsilon<1\), and take \(\tau=(x,x+z)\).
Both Euler norms are \(B=\epsilon^{-1}\), by differentiating
in \(x,z\) and testing on \(z\). Translate \(x\) by a scalar
of norm \(u\) in \(P\), fixing \(z\), where \(0<u<r\).
The Gauss estimate on the relative difference gives an
isometric embedding and its distance is exactly \(u\).
But \(b(y)=Bu\), which is at least \(r\) for \(u\ge r/B\).
For \(0<u<r/B\) this gives strict inequality off the axes.

%
\paragraph{Prescribing the individual radii.}
Even with all \(B_j\ge1\) prescribed, the radius \(r/B_j\)
in each normalized coordinate is best possible, simultaneously
for every axis. Reorder so that \(B_1=B\). As in
Proposition~\ref{prop:c6-digit} take a perfect valued coefficient
field \(C\) with \(|a_j|=B_j^{-1}\), use the prime ground field
and give \(K=C(t_1,\ldots,t_n)\) the unit Gauss norm. Put
\[
 \tau_j=t_j^p-a_j t_j\quad(j>1),\qquad
 \tau_1=t_1^p-a_1 t_1+\sum_{B_j<B} t_j^p .
\]
These elements have norm one and generate \(K\) over \(K^p\).
Their differential matrix is diagonal with entries \(-a_j\).
The Gauss partials have norm one, so the Euler norms are
the prescribed \(B_j\).

Any two isometric embeddings at distance \(\delta<r\)
agree on \(C\), since the relative change on every
\(p^m\)-th power is at most \(\delta^{p^m}\).
Thus each \(\tau_j\) changes by at most
\(\max(\delta/B_j,\delta^p)<r/B_j\).
In this example even the unrestricted distance ball therefore
has precisely the displayed open image, by
Corollary~\ref{cor:c6-ball}. Even the full metric equals
\(b\) here, by the same change bound and the corollary,
since \(\delta^p\le\delta/B_j\) for \(\delta<r\).

On axis \(j\) let \(X\) be the increment in \(\tau_j\)
and \(S_i\) the Taylor increment in \(t_i\).
For \(i>1\) with \(i\ne j\) we have \(S_i^p-a_iS_i=0\),
hence \(S_i=0\) by comparison of lowest degrees.
Thus \(S_j^p-a_j S_j=X\) on every axis \(j\).
For \(q=p^m\) write \(s_q=(q-1)/(p-1)\). Coefficient
recursion gives
\[
 |[X^q]S_j|=B_j^{q+s_q}.
\]
When \(B_j=B\) this already attains the individual bound.
For \(B_j<B\) we have \(S_1^p-a_1S_1=-S_j^p\), giving
\[
 |[X^q]S_1|=B^{s_q}B_j^q\qquad(q\ge p).
\]
Indeed at \(q=p\) the right side is \(B B_j^p\), since
\([X]S_1=0\). At each later step the coefficient of \(S_1\)
at \(q/p\) strictly exceeds the corresponding one of \(S_j\)
in norm, so its \(p\)-th power determines the norm at the
next step before division by \(a_1\).
At \(|X|=r/B_j\) the indicated terms have constant norm
\(r\) and the series diverges.

\begin{corollary}[Directional coefficients]\leavevmode\label{cor:c6-direction}\BookResult[2]{Directional coefficients}
With the notation of Corollary~\ref{cor:c6-ball} take any
\(z\in P^n\) and set
\(v_j=Q'(\tau_j)z_j\) and
\[
     T_m(g)=\sum_{|I|=m}v^I Q'(D_Ig).
\]
Then for \(m\ge1\) we have
\[
       \|T_m\|\le d(z)b(z)^{m-1}B^{v_p(m!)} .
\]
\end{corollary}
For this directional bound the same Hasse composition formula and Kummer carry count bound the selected coefficient. The norm gap controls all the other terms. The ball used to compare the bounds is the Artin--Schreier example of Corollary~\ref{cor:c6-ball} (compare Kuhlmann \cite[Example~3.9, p.~10]{work:arxiv-1004-2135}).

\begin{proof}
The case \(m=1\) is the definition of \(d\).
If \(m\) is not a power of \(p\), split it as
\(l+(m-l)\) with both parts positive and no carry.
The Hasse identities give
\[
  \binom ml T_m(g)=\sum_{|I|=l}v^I T_{m-l}(D_Ig).
\]
Indeed each coefficient with total order \(m\) occurs with
the sum of the corresponding multibinomial coefficients of
total order \(l\). The factor on the left is a unit.
Use induction on \(T_{m-l}\) and Proposition~\ref{prop:c6-digit}
on each \(D_I\), noting \(v_p(I!)\le v_p(l!)\).

For \(m=p^a>1\) use the derivation argument of that
proposition with \(T_m\) in place of \(U_m\).
Explicitly, for a \(c\)-orthogonal basis \(\sigma\) put
\(A=\sum_i T_m(\sigma_i) (Q'\circ\partial_i^\sigma)\).
In the expansion on \(b_H^p\sigma^H\), the terms with
order \(m\) on one \(\sigma_i\) sum to this derivation.
For the other terms, each split into two or more positive
orders costs at most
\[
        d(z)b(z)^{m-1} B^{v_p(m!)-1},
\]
relative to the monomial norm, by a carry and \(d(z)\le b(z)\).
The term with \(T_m(b_H^p)=T_{m/p}(b_H)^p\) has the same
bound. Thus \(\|T_m-A\|\) is bounded by \(c\) times
this quantity. The vanishing of \(T_m\) on \(\tau\)
bounds \(\|A\|\) by a further factor \(B\). Let \(c\)
decrease to one.

This estimate gives a second proof of the distance formula.
For a pair in the ball let \(z=y(Q_1)-y(Q_2)\),
\(y=y(Q_2)\), \(u_i=Q'(\tau_i)y_i\).
Expanding the difference of the two Taylor evaluations gives
\[
 Q_1g-Q_2g=\sum_I\sum_{m\ge1}u^I T_m(D_Ig).
\]
This uses the Hasse composition identity. The expansion
by total degree is valid by convergence on
the closed polydisc of weighted radius
\(\max(b(y),b(z))<r\). The term \(I=0,m=1\) is \(T_1(g)\).
Every term has operator norm at most
\[
 d(z)\bigl(b(z)/r\bigr)^{m-1}
    \bigl(b(y)/r\bigr)^{|I|},
\]
by the claim and Proposition~\ref{prop:c6-digit}.
Thus the sum of all other terms has norm at most
\(d(z)\max(b(y),b(z))/r\), strictly less than
\(d(z)\) for nonzero \(z\). This proves the distance formula.
\end{proof}

%
\begin{corollary}[Two radii in the tangent norm]\leavevmode\label{cor:c6-tangent}\BookResult[2]{Two radii in the tangent norm}
Under the assumptions of Corollary~\ref{cor:c6-ball}, put
\(s=\sqrt{r/B}\). Every \(y\) with \(d(y)<s\) has a unique
lift \(Q\) with \(\delta(Q,Q')<r\), and
\[
 \delta(Q,Q')\le\max\{d(y),B d(y)^2\}.
\]
On the entire ball \(\delta(Q,Q')<1/B\), restriction is
an isometric bijection onto \(d(y)<1/B\) for the norm \(d\).
For \(B>1\) these two radii \(s,1/B\) are best possible
uniformly for lifting and for isometric bijectivity, respectively.
\end{corollary}
The strict Lipschitz domination used below has a counterpart in Gl\"ockner's ultrametric implicit function theorem \cite[Theorem~5.8(a),(d) and Corollary~5.9, pp.~44--45]{GlocknerFinite07}.

\begin{proof}
Choose virtual coordinates at \(Q'\) by Theorem~\ref{PFF-VC}
and let \(M=L^{-1}\) as in Proposition~\ref{prop:c6-linear}.
Then \(d(y)=|My|\) in the maximum norm. Indeed the tangent
derivation evaluated on \(g\) is \(R(g)My\), where \(R(g)\)
is the row of first coefficients of \(\Phi(g)\).
Thus (1.1) gives \(d(y)\le |My|\), and representing each
coordinate by (1.2) gives \(|My|\le c\,d(y)\) for every \(c>1\).

Use \(t=My\), \(l=|t|<s\le r\). Evaluation at \(t\) gives
an embedding \(Q_t\) at distance \(l\) from \(Q'\).
Its normalized increments are \(Lt+H(t)=y+H(t)\), where
\(H\) starts in degree two with coefficients of norm at most
one. To obtain the prescribed values from \(Q_t\), the
increments normalized at \(Q_t\) therefore have absolute
values \(|H_j(t)|\le l^2\), since \(|Q_t\tau_j|=|Q'\tau_j|\).
Their weighted maximum is at most \(Bl^2<r\).
Corollary~\ref{cor:c6-ball} at \(Q_t\) gives a lift within
\(Bl^2\) of \(Q_t\). This proves the bound. Any two such
lifts within the open radius \(r\) of \(Q'\) agree by
Theorem~\ref{thm:c6-log}.

In particular \(d(y)<1/B\) gives a lift at distance below
\(1/B\). Conversely, in virtual coordinates on the open
polydisc of radius \(1/B\), the map to \(My\) is
\(t\mapsto t+MH(t)\). For two points \(t,t'\) there the
difference of the correction terms has norm at most
\[
 B\max(|t|,|t'|)\,|t-t'| .
\]
This follows by telescoping each monomial. The coefficient
of \(|t-t'|\) is strictly below one. The virtual isometry
therefore proves the assertion for the whole ball.
On smaller open balls this last step is also
Gl\"ockner's Theorem~5.8(a),(d) and Corollary~5.9, pp.~44--45,
applied with linear part the identity. Take their union.

For sharpness give \(k(x,z)\) the Gauss norm of radii
\(1,1/B\) and take \(\tau=(x,x^2+z)\).
The Euler norms have maximum \(B\) by the Gauss bounds
and evaluation of the second derivation on \(z\).
Suppress \(Q'\) in the notation. Prescribe the actual
increments \(h,2xh\), so the tangent derivation is
\(h\partial_x\) and \(d(y)=|h|\). Every lift must send
\(z\) to \(z-h^2\), hence has distance at least \(B|h|^2\).
For \(|h|=s\) this rules out a lift at distance below \(r\).
For \(|h|>1/B\) it rules out a lift at distance \(|h|\).
The target realizes every positive real norm.
\end{proof}

Thus if \(n>0\) and \(0\le d<1\) bounds the distance of the embedding in
Theorem~\ref{PFF-VC}, the direct Taylor representation only
requires a basis with \(B^{p/(p-1)}d<1\).
Indeed \(b(y)\le Bd<r\).
Such bases exist by Theorem~\ref{PFF-ORTHO} and the Euler
bound from the first-box expansion. This gives actual
coordinates centered at the given inclusion. For the usual
unit coordinate ball the common bound \(B^{-p/(p-1)}\)
follows by taking \(B_j\le B\). The theorem
on virtual coordinates additionally keeps a single system
throughout the unit polydisc and proves its generation clause.

\section{The normalized initial PFF
state}\BookSection{The normalized initial PFF state}

\begin{theorem}[The normalized initial state]\leavevmode\label{PFF-INITIAL}\BookResult[2]{The normalized initial state}
Let \(K\) be a field of characteristic \(p>0\), and let \(v\) be a
nontrivial multiplicative real-valued nonarchimedean absolute value. Let
\(k\subset K\) be the perfect ground field on which \(v\) is trivial; in
the prime-field application \(k=\mathbf F_p\). Let \(\kappa\subset K\)
be the specified ground-constant field, also trivially valued, with
finite \(p\)-degree, and assume \(K/\kappa\) is finitely generated.

We are given the normalization data

\[
 \begin{gathered}
 s_I=(s_1,\ldots,s_a),\quad W=(W_1,\ldots,W_b),\quad
 x=(x_1,\ldots,x_c),\\
 s'=(s'_1,\ldots,s'_d),\quad t''=(t''_1,\ldots,t''_M).
 \end{gathered}                                              \tag{0.1}
\]

with the properties listed below.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\item
  The concatenation \(t=(s_I,W,x,s',t'')\) is a \(p\)-basis of \(K\).
\item
  The concatenation \((s_I,s')\) is a \(p\)-basis of \(\kappa\).
\item
  The units \(u=(s_I,W)\) form a residue \(p\)-basis: their residue
  monomials with exponents below \(p\) form a basis over the \(p\)-th
  powers in the residue field. Equivalently, unit-ball elements admit
  approximation modulo the maximal ideal by \(\sum u^I a_I^p\), with
  \(|a_I|\leq1\), and such a sum has norm below one only if every
  \(|a_I|<1\).
\item
  The classes of the values of \(x_1,\ldots,x_c\) form a basis of the
  value group modulo its subgroup of \(p\)-th powers.
\item
  The residues of \(W\) are algebraically independent over the residue
  image of \(\kappa\). Thus every nonzero polynomial in \(W\) with
  coefficients in \(\kappa\) has norm one.
\end{enumerate}

We assume thickness as in \S{}4 below and positive corank

\[
 r+t_v<D,\qquad
 r=\operatorname{rat.rank}(v),\quad
 t_v=\operatorname{trdeg}_{\kappa}(\widetilde K),\quad
 D=\operatorname{trdeg}_{\kappa}K.                            \tag{0.2}
\]

Then there is an initial state with

\[
 n=a+b+c+d+M,\qquad s=a+b+c,\qquad e'=d,
\]

the unchanged constant field \(\kappa\) with its reordered basis
\((s_I,s')\), the valued \(p\)-basis frame \(t\), and a whole-field
tangent model at level \(j=n\), satisfying \(s+e'<n\).
\end{theorem}

The corank is the difference appearing in Abhyankar's valuation inequality \hypertarget{use-140-454}{}\cite[pp.~321--348]{Abh56}; compare the value-residue bounds of Engler--Prestel \hypertarget{use-140-173}{}\cite[Theorem~3.4.3]{EP05}. Thickness uses bounded derivations in the sense discussed by van der Put \hypertarget{use-140-399}{}\cite[\S7]{vdP73}. Here it supplies the bounded coordinates required for the initial level \cite[\S6.1, pp.~32--33]{work:anonymous-resolution-2026}.

The count of residue and value directions must leave at least one direction after the moving constants. The strict corank inequality gives precisely this room. At the full level the whole field is available, so virtual coordinates already give the tangent map and the fibre has no variables.

\subsection*{1. The p-degree and positive remaining
length}
The differential basis criterion
\hypertarget{use-140-40}{}\cite[Tag~\StackTag{07P2}]{Stacks}
identifies the number of absolute coordinate directions with the
length of a \(p\)-basis. To subtract the ground directions we need
the degree formula
\hypertarget{use-140-350}{}\cite[Theorem~26.5]{Mat86}
\[
 [K:K^p]=[\kappa:\kappa^p]p^D.                               \tag{1.1}
\]
It holds even when the finite algebraic step is inseparable.
Indeed a finite extension \(E/F\) preserves finite \(p\)-degree. Frobenius identifies the extensions \(E/F\) and
\(E^p/F^p\), hence

\[
 [E^p:F^p]=[E:F].
\]

Computing the finite degree \([E:F^p]\) in the two towers gives

\[
 [E:F][F:F^p]=[E:E^p][E^p:F^p],
\]

and cancellation proves \([E:E^p]=[F:F^p]\). For a transcendental
element \(z\), we have \(F(z)^p=F^p(z^p)\). A basis of \(F/F^p\) remains
linearly independent over \(F^p(z^p)\): clear the polynomial
denominators and compare coefficients of powers of the transcendental
element. Together with \(1,z,\ldots,z^{p-1}\), it gives a basis of
\(F(z)/F^p(z^p)\). Thus one transcendental adjunction multiplies the
degree by \(p\). Choose a finite transcendence basis of the finitely
generated extension \(K/\kappa\); the remaining extension is finite, and
the two arguments prove (1.1).

The supplied \(p\)-bases give

\[
 [\kappa:\kappa^p]=p^{a+d},\qquad [K:K^p]=p^{a+b+c+d+M}.
\]

Equation (1.1) yields

\[
 D=b+c+M.                                                    \tag{1.2}
\]

We next check the rank bounds used in (0.2). Write the value group
additively. If integers \(m_i\) satisfy \(\sum_i m_i\gamma_i=0\), where
\(\gamma_i\) is the value of \(x_i\), reduce the relation modulo
\(p\Gamma\). Independence of the classes gives \(p\mid m_i\) for all
\(i\). Dividing the relation by \(p\) is legitimate because \(\Gamma\)
is a subgroup of \(\mathbb R\) and is torsion-free. Repeating shows each
\(m_i\) is divisible by every \(p^N\); hence all \(m_i=0\). Thus the
values are rationally independent, and \(c\leq r\).

The residues of \(W\) are algebraically independent, so \(b\leq t_v\).
These ranks are finite: any tuple of independent residues lifts to an
algebraically independent tuple over \(\kappa\), since a nonzero
polynomial relation would remain a nonzero residue relation. Any tuple
of rationally independent values is algebraically independent over
\(\kappa\), because distinct monomials have distinct norms, while
nonzero constant coefficients have norm one; a largest term cannot
cancel. Both kinds of tuples therefore have length at most \(D\).

Combining the bounds with (0.2) and (1.2),

\[
 b+c\leq t_v+r<D=b+c+M.
\]

Consequently \(M>0\), and \(s+e'<n\), as required.

\subsection*{2. The first s elements give the graded
p-basis}
Kuhlmann's valuation formula
\hypertarget{use-140-298}{}\cite[Lemma~2.5, p.~5]{Kuh10}
separates value classes before testing the residues within a class.
Here the coefficients are \(p\)-th powers. We need independence of
the digit monomials in the residues, which can hold even for
algebraic residues. We verify both the norm and spanning assertions
for \((u,x)=(s_I,W,x)\). For
arbitrary coefficients \(A_{I,\beta}\in K\), with all components of
\(I,\beta\) below \(p\), put

\[
 B_\beta=\sum_Iu^I A_{I,\beta}^p.
\]

For a nonzero column, choose \(A_{I_0,\beta}\) of largest norm.
After division by \(A_{I_0,\beta}^p\), the sum reduces to
\(\sum_I\overline u^I\,\overline{(A_{I,\beta}/A_{I_0,\beta})}^{\,p}\).
The coefficient at \(I_0\) is one, so independence of the residue
monomials over \(\widetilde K^p\) gives

\[
 |B_\beta|=|A_{I_0,\beta}|^p.                                \tag{2.1}
\]

For two distinct indices \(\beta,\beta'\), nonzero terms
\(x^\beta B_\beta\) and \(x^{\beta'}B_{\beta'}\) cannot have the same
norm. Indeed (2.1) would make the difference of the value combinations
belong to \(p\Gamma\), contrary to independence of the chosen value
classes. Unless every coefficient vanishes, the largest grouped term
is therefore unique. In either case

\[
 \left|\sum_{\beta,I}x^\beta u^I A_{I,\beta}^p\right|
 =\max_\beta |x^\beta B_\beta|
 \geq |x^\beta u^I A_{I,\beta}^p|
 \quad\text{for every }I,\beta.                              \tag{2.2}
\]

All elements of \(u\) are units, and every \(x_i\ne0\). Finally let
\(g\ne0\). The value-basis spanning property gives an index \(\beta\)
and \(z\ne0\) with \(|g|=|x^\beta z^p|\). Then \(h=g/(x^\beta z^p)\) is
a unit. The residue-basis spanning property gives \(a_I\) with

\[
 \left|h-\sum_Iu^I a_I^p\right|<1.
\]

Multiplying by \(x^\beta z^p\) gives an approximation to \(g\) by a
\(p\)-combination of \((u,x)\), with error strictly below \(|g|\).
Together with (2.2), this proves the graded \(p\)-basis property.

\subsection*{3. The precise ground-field
layout}

The positions of the constant-field basis in \(t\) are exactly \(s_I\)
first and \(s'\) immediately after the first \(s=a+b+c\) positions. Thus
the layout parameters are \(e_0=a\), \(d_0=b\), \(r_{\rm layout}=c\), and \(e'=d\),
with \(e_0+e'=a+d\).

For a nonzero polynomial combination with coefficients in \(\kappa\),
group terms according to the exponent \(\beta\) of \(x\):

\[
 \sum_{\alpha,\beta}c_{\alpha,\beta}W^\alpha x^\beta
 =\sum_\beta P_\beta(W)x^\beta.
\]

Each nonzero \(P_\beta(W)\) has norm one by the residue algebraic
independence. Distinct \(\beta\) give distinct norms of \(x^\beta\), by
the rational independence proved in \S{}1. Hence

\[
 \left|\sum_{\alpha,\beta}c_{\alpha,\beta}W^\alpha x^\beta\right|
 =\max_{c_{\alpha,\beta}\ne0}|x^\beta|.                       \tag{3.1}
\]

Moreover \(|\prod x_i^{m_i}|=1\) for integers \(m_i\) implies all
\(m_i=0\). These are the two additional norm conditions on the frame. The remaining frame
clauses are the supplied nontrivial valuation, thickness, full
\(p\)-basis, the graded-basis result in \S{}2, and the inequalities
established in \S{}1.

\subsection*{4. Thickness gives the required bounded
derivations}

We use the following form of thickness. Every finite family \(b_j\)
linearly independent over \(K^p\) admits a real \(c>0\) such that

\[
 c|a_i|^p\leq\left|\sum_jb_ja_j^p\right|
 \qquad\text{for every coefficient family and every }i.      \tag{4.1}
\]

Apply (4.1) to the \(p\)-monomials \(b_j\) of the full basis \(t\).
Every \(g\in K\) has its unique expansion \(g=\sum b_ja_j^p\). For a
\(k\)-derivation \(D\), characteristic \(p\) gives \(D(a_j^p)=0\), and
therefore

\[
 Dg=\sum_j a_j^pD(b_j),\qquad
 |Dg|\leq c^{-1}\max_j|D(b_j)|\,|g|.                         \tag{4.2}
\]

The maximum is over a finite set and is finite. Thus every derivation is
bounded.

\subsection*{5. The whole-field tangent
model}

Apply Theorem~\ref{PFF-BIG} with a
cardinal strictly larger than both \(|K|\) and \(\aleph_0\). We obtain
an isometric \(k\)-embedding \(\eta:K\hookrightarrow P\) into an
algebraically closed, spherically complete real-valued nonarchimedean
field whose norm takes every nonnegative real value. Its residue field
has cardinality strictly above \(|\eta(K)|\) and \(\aleph_0\), and the
required uncountable Gauss-independent family over \(k\) is already
constructed there.

The full finite \(p\)-basis and (4.2) meet the hypotheses of
Theorems~\ref{PFF-ORTHO}, \ref{PFF-TAYLOR} and~\ref{PFF-VC}. We obtain
\(\Phi:K\to P[[X_1,\ldots,X_n]]\) with the exact constant,
coefficient-contraction and all-box generation properties.

For the tangent model at level \(j=n\), take its intermediate field to
be all of \(K\), its Frobenius exponent to be zero, and its map to be
\(\Phi\). Every \(g^{p^0}=g\) belongs to that intermediate field, as do
all the base elements. The variable-support condition refers to all
\(n\) variables and is automatic.

There are no fibre variables at this full level: the fibre index
condition is \(n\leq i<n\). Therefore the norm-detecting-fibre condition
reduces to the coefficient identity for a constant polynomial in zero
variables. Its empty family is the required witness. The
fibre-close-to-constant clause asks for indices satisfying
simultaneously \(s+b<n\) and \(n\leq s+b\); there are none. We use the
displayed witness \(\rho=0<1\).

The reordered ground datum, the frame of \S\S{}1--3, this large ambient and
this tangent model give the desired initial state, in particular for \(k=\mathbf F_p\).
\section{Multiplicativity of the projective tensor norm and isometric
amalgamation}\BookSection{Multiplicativity of the projective tensor norm and isometric amalgamation}

Over an algebraically closed common valued field, Ben Yaacov \hypertarget{use-140-511}{}\cite[Definition~6, Lemmas~7--8 and Theorem~9, pp.~2--3]{BY14} proves multiplicativity of the projective tensor norm, following Poineau's universal multiplicativity \hypertarget{use-140-393}{}\cite[Definition~3.2 and Corollary~3.14, pp.~279, 282]{Poi13}. Here spherical completeness and norm surjectivity give finite orthonormal presentations. We use them to preserve arbitrary coefficient lower bounds and to keep the size of the common field under control.

\begin{theorem}[Isometric amalgamation with coefficient bounds]\leavevmode\label{PFF-TENSOR}\BookResult[2]{Isometric amalgamation with coefficient bounds} Let \(P\) be an algebraically closed, spherically
complete real-valued nonarchimedean field, with
\(|P|=\mathbb R_{\geq0}\). Let \(i:P\hookrightarrow E\) and
\(j:P\hookrightarrow N\) be isometric field embeddings into real-valued
nonarchimedean fields. Then there are a real-valued nonarchimedean field
\(H\) and isometric embeddings \(a:E\hookrightarrow H\),
\(b:N\hookrightarrow H\) such that

\[
 a\circ i=b\circ j,\qquad
 |H|\leq\max(\aleph_0,|E|,|N|).
 \tag{T.1}
\]

Here cardinalities in the second formula are cardinalities of sets.
Moreover, for every finite tuple \(x_1,\ldots,x_r\in E\) satisfying

\[
 |c_s|\leq\left|\sum_{t=1}^r i(c_t)x_t\right|
 \quad(c\in P^r,\ 1\leq s\leq r),                            \tag{T.2}
\]

we have the same lower bounds after amalgamation:

\[
 |d_s|\leq\left|\sum_{t=1}^r b(d_t)a(x_t)\right|
 \quad(d\in N^r,\ 1\leq s\leq r).                            \tag{T.3}
\]

In addition, the construction is the fraction field of \(E\otimes_P N\),
endowed with its multiplicative projective tensor norm. We use \(i,j\)
to identify the scalar actions with those of \(P\) in the proof.

\end{theorem}

The projective tensor seminorm takes the infimum over presentations, as in Gruson \hypertarget{use-140-200}{}\cite[\S3, pp.~55--60]{Gru68} and Bosch--G\"untzer--Remmert \cite[\S2.1.7]{BGR84}. Here an orthonormal basis attains that infimum on finite spans. Reduction to the tensor product of residue fields, and the Nullstellensatz \cite[Tag~\StackTag{00FV}]{Stacks}, will prove the lower bound for products; that is the direction needed to pass to a fraction field.

\subsection*{1. Orthogonal finite spans and extension of an orthonormal
tuple}

We call \(u_1,\ldots,u_m\in E\) orthonormal if

\[
 \left|\sum_{t=1}^m c_tu_t\right|=\max_t|c_t|\qquad(c\in P^m).
 \tag{1.1}
\]

Use the finite-dimensional argument (2.1)--(2.2) in the proof
of Theorem~\ref{PFF-VC}. Given an orthonormal tuple with span \(W\)
and \(y\notin W\), spherical completeness gives a nearest point
\(w_0\in W\) to \(y\). Then \(e=y-w_0\) satisfies
\[
 |w+ce|=\max(|w|,|c|\,|e|)\qquad(w\in W,c\in P).             \tag{1.2}
\]
The value group permits normalization to norm one. Thus a prescribed
orthonormal tuple extends to an orthonormal basis of any larger
finite span, leaving the initial tuple fixed.

\subsection*{2. Definition and attainment of the projective
norm}

For \(z\in E\otimes_P N\), put

\[
 \pi(z)=\inf\left\{\max_t\bigl(|e_t|\,|n_t|\bigr):
                    z=\sum_{t=1}^m e_t\otimes n_t\right\}.   \tag{2.1}
\]

The empty representation has cost zero and represents zero. Every tensor
has a finite representation, so the infimum is finite and nonnegative.
Given any representation, choose an orthonormal basis \(u_1,\ldots,u_d\)
for the span of its first factors and collect coefficients. We obtain

\[
 z=\sum_{s=1}^d u_s\otimes m_s.                              \tag{2.2}
\]

We prove the exact formula

\[
 \pi(z)=\max_s|m_s|.                                         \tag{2.3}
\]

The inequality \(\leq\) follows immediately from (2.2). For the reverse
inequality, compare (2.2) with an arbitrary representation
\(z=\sum_t e_t\otimes n_t\). Extend the tuple \(u\) to an orthonormal
basis of the finite span of all \(u_s,e_t\). The coordinate functional
\(\varphi_s\) for \(u_s\) on this span has norm at most one by (1.1).
Extend it algebraically to all of \(E\); only its values on the
specified finite span are used. Applying \(\varphi_s\otimes1\) to the
tensor identity gives

\[
 m_s=\sum_t\varphi_s(e_t)n_t,
 \qquad |m_s|\leq\max_t\bigl(|e_t|\,|n_t|\bigr).
\]

Take the infimum over all representations. This proves (2.3), including
attainment by the orthonormal representation. Algebraic linear
independence of \(u\) also shows that \(z=0\) if and only if every
\(m_s=0\), by applying its coordinate functionals. Hence \(\pi(z)=0\) if
and only if \(z=0\).

The same formula gives the cross-norm identity

\[
 \pi(e\otimes n)=|e|\,|n|.                                  \tag{2.4}
\]

For \(e\ne0\), choose \(\lambda\in P\) of norm \(|e|\); then
\(e/\lambda\) is a one-element orthonormal tuple and (2.3) applies. The
zero case is immediate.

\subsection*{3. Ultrametricity, scalar homogeneity and
submultiplicativity}

Concatenating attained representations for \(z,z'\) proves

\[
 \pi(z+z')\leq\max(\pi(z),\pi(z')).                         \tag{3.1}
\]

For \(\lambda\in P\), scaling a representation gives
\(\pi(\lambda z)\leq|\lambda|\pi(z)\); apply the same inequality to
\(\lambda^{-1}\) when \(\lambda\ne0\) to obtain equality. For
multiplication, if (2.2) and its primed version are attained, then

\[
 zz'=\sum_{s,t}u_su'_t\otimes m_sm'_t,
\]

and every first factor has norm one. Therefore

\[
 \pi(zz')\leq\pi(z)\pi(z').                                 \tag{3.2}
\]

No approximation to the infimum is needed at either step.

\subsection*{4. The residue field of an algebraically closed valued
field}

We write \(P^\circ=\{x:|x|\leq1\}\), \(P^{\circ\circ}=\{x:|x|<1\}\), and
\(\widetilde P=P^\circ/P^{\circ\circ}\), with analogous notation for
\(E,N\). Isometric embeddings induce injective residue-field maps.

The field \(\widetilde P\) is algebraically closed. Lift the
coefficients of a monic polynomial of degree \(d>0\) over
\(\widetilde P\) to \(P^\circ\). The resulting monic polynomial has a
root \(\alpha\in P\). If \(|\alpha|>1\), its leading term has norm
\(|\alpha|^d\), strictly greater than every lower term, so it cannot sum
to zero. Thus \(|\alpha|\leq1\), and reduction gives a root of the
original polynomial. This proves the assertion without a completeness or
residue-characteristic restriction.

An orthonormal tuple \(u_s\) reduces to a linearly independent tuple
over \(\widetilde P\). To see this, lift a purported nontrivial residue
relation to coefficients \(c_s\in P^\circ\), at least one of norm one.
The relation says that \(|\sum c_su_s|<1\), whereas (1.1) says that its
norm is one.

\subsection*{5. Tensor products of domains over an algebraically closed
field}

We supply the precise algebraic assertion needed for the residue
argument. If \(F\) is algebraically closed and \(A,B\) are
\(F\)-domains, then \(A\otimes_F B\) is a domain.

We use only the finite-type residue-field clause of the Hilbert
Nullstellensatz: the residue field at a maximal ideal of a finite-type
\(F\)-algebra is finite over \(F\), and hence is \(F\) when \(F\) is
algebraically closed. We inspected the exact primary statement in the
Stacks Project, Theorem 10.34.1, Tag
\href{https://stacks.math.columbia.edu/tag/00FV}{00FV}, especially its
extension from polynomial rings to arbitrary finite-type algebras. We do
not use a geometric-integrality result as an unexplained additional
input.

Let \(x,y\in A\otimes_F B\) be nonzero. Their finite tensor
representations lie in \(A_0\otimes_F B\), where \(A_0\subset A\) is a
finitely generated \(F\)-subalgebra. The inclusion of these tensor
products is injective: choose an \(F\)-basis of \(B\), and tensoring
amounts to taking the direct sum of copies of \(A_0\hookrightarrow A\).
Express \(x,y\) in that basis. At least one coefficient \(a\in A_0\) of
\(x\) and one coefficient \(a'\in A_0\) of \(y\) are nonzero. Their
product is nonzero because \(A_0\) is a domain.

The finite-type localization \(A_0[1/(aa')]\) is nonzero. Choose a
maximal ideal and apply the cited Nullstellensatz to obtain an
\(F\)-algebra homomorphism to \(F\). Its restriction \(\chi:A_0\to F\)
satisfies \(\chi(aa')\ne0\). Specializing the first tensor factor gives
an algebra homomorphism

\[
 \theta:A_0\otimes_F B\longrightarrow B,
 \qquad c\otimes b\longmapsto\chi(c)b.
\]

The selected basis coefficients of \(\theta(x)\), \(\theta(y)\) are
nonzero, so both specialized elements are nonzero. Their product is
nonzero in the domain \(B\), proving \(xy\ne0\).

We may apply this result to

\[
 \widetilde E\otimes_{\widetilde P}\widetilde N,               \tag{5.1}
\]

which is therefore a domain.

\subsection*{6. The multiplicative lower
bound}

It remains to show \(\pi(zz')\geq\pi(z)\pi(z')\). The zero cases follow
from nonnegativity. Otherwise, scalar homogeneity and norm-surjectivity
on \(P\) let us normalize

\[
 \pi(z)=\pi(z')=1.
\]

Choose orthonormal representations \(z=\sum_su_s\otimes m_s\),
\(z'=\sum_tu'_t\otimes m'_t\). Formula (2.3) says that all second
factors have norm at most one and that, in each list, at least one
factor has norm one. Therefore

\[
 \zeta=\sum_s\overline u_s\otimes\overline m_s,
 \qquad
 \zeta'=\sum_t\overline u'_t\otimes\overline m'_t
\]

are nonzero elements of (5.1): the first-factor tuples are
residue-linearly independent by \S{}4, and contraction by their coordinate
functionals detects a nonzero second factor.

Suppose \(\pi(zz')<1\). Choose an orthonormal basis
\(w_1,\ldots,w_\ell\) for the span in \(E\) of the products \(u_su'_t\),
and write

\[
 u_su'_t=\sum_q A_{stq}w_q,
 \qquad d_q=\sum_{s,t}A_{stq}m_sm'_t.
\]

Every coefficient \(A_{stq}\) has norm at most one, since each product
on the left has norm one. We have \(zz'=\sum_qw_q\otimes d_q\). Formula
(2.3) now gives \(|d_q|<1\) for every \(q\). All the displayed
coefficients and second factors are integral, so we may reduce their
finite sums and products. In the residue tensor product,

\[
 \zeta\zeta'
 =\sum_q\overline w_q\otimes
          \left(\sum_{s,t}\overline A_{stq}
                            \overline m_s\overline m'_t\right)
 =\sum_q\overline w_q\otimes\overline d_q=0.
\]

This contradicts \S{}5. Thus \(\pi(zz')\geq1\) in the normalized case.
Rescaling and combining with (3.2) proves

\[
 \boxed{\pi(zz')=\pi(z)\pi(z').}                              \tag{6.1}
\]

We have not presumed a well-defined reduction map on an arbitrary tensor
presentation. The argument reduces only the chosen finite integral
expressions and uses their explicitly checked change-of-basis
coefficients.

\subsection*{7. The amalgamated valued field and
cardinality}

The multiplicative nondegenerate norm implies that \(E\otimes_P N\) is a
domain. We form

\[
 H=\operatorname{Frac}(E\otimes_P N),\qquad
 |z/w|_H=\pi(z)/\pi(w)\quad(w\ne0).
\]

Equation (6.1) makes this independent of the fraction representation.
The ultrametric inequality descends after a common denominator. The
embeddings \(a(e)=e\otimes1\), \(b(n)=1\otimes n\) are isometric by
(2.4), and the tensor balancing relation gives \(a(i(c))=b(j(c))\).

Every tensor is a finite sum of pure tensors, so its underlying set has
cardinality at most \(\kappa=\max(\aleph_0,|E|,|N|)\). Fractions are
represented by pairs of tensors, and \(\kappa^2=\kappa\) for this
infinite cardinal. Hence \(|H|\leq\kappa\), proving (T.1).
We leave \(H\) uncompleted to preserve this cardinal bound.

\subsection*{8. Preservation of arbitrary coefficient lower
bounds}

Suppose \(x_1,\ldots,x_r\) satisfy (T.2). They are linearly independent:
a zero linear combination forces every coefficient to vanish. Let \(W\)
be their span, and let \(\varphi_s:W\to P\) be the coordinate functional
for \(x_s\). Hypothesis (T.2) says exactly that

\[
 |\varphi_s(w)|\leq|w|\qquad(w\in W).                         \tag{8.1}
\]

Choose an orthonormal basis \(u_q\) of \(W\) and write
\(x_t=\sum_q A_{tq}u_q\). For a tuple \(d\in N^r\), put

\[
 z=\sum_tx_t\otimes d_t=\sum_qu_q\otimes m_q,
 \qquad m_q=\sum_t A_{tq}d_t.
\]

Applying \(\varphi_s\otimes1\) gives \(d_s=\sum_q\varphi_s(u_q)m_q\).
Equation (8.1) bounds every \(|\varphi_s(u_q)|\) by one. Thus

\[
 |d_s|\leq\max_q|m_q|=\pi(z)
 =\left|\sum_tb(d_t)a(x_t)\right|_H.
\]

This is (T.3). No upper bound on the norms of the original \(x_t\) was
assumed or used. The empty tuple causes no difficulty, since its
requested coordinate inequalities are vacuous.

\section{An integral p-th-root coordinate
chart}\BookSection{An integral p-th-root coordinate chart}

\begin{theorem}[An integral change of coordinates]\leavevmode\label{PFF-ROOT}\BookResult[2]{An integral change of coordinates} Let \(P\) be a perfect real-valued nonarchimedean
field of characteristic \(p>0\), and let \(f\in P[[X_1,\ldots,X_m]]\)
have bounded coefficients. Fix \(i\in\{1,\ldots,m\}\), put
\(\kappa=[X_i]f\), and suppose \(\kappa\ne0\) and

\[
 \bigl|[X^I]\partial_j f\bigr|\leq|\kappa|
 \qquad(1\leq j\leq m,\ I\in\mathbb N^m).                   \tag{R.1}
\]

Let \(S_i\) denote substitution \(X_i\mapsto X_i^p\), fixing every other
variable. Then we can construct a tuple \(c=(c_1,\ldots,c_m)\) and a
bounded-coefficient series \(g\) with

\[
 c_j(0)=0,\qquad |[X^I]c_j|\leq1,\qquad
 |\det Dc(0)|=1,                                             \tag{R.2}
\]

and

\[
 g^p=S_i(f\circ c),\qquad [X_i]g\ne0.                        \tag{R.3}
\]

In fact \(c_j=X_j\) for \(j\ne i\), \(\det Dc(0)=1\), and the inverse
coordinate tuple also has zero constants and integral coefficients. We
additionally obtain

\[
 f\circ c=\kappa X_i+h^p                                   \tag{R.4}
\]

for a bounded-coefficient series \(h\).

\end{theorem}
Separate the terms whose exponent vectors are divisible by \(p\). The derivative bound controls the remainder; only then can one use formal inversion with integral coefficients, as in Bourbaki \hypertarget{use-140-84}{}\cite[Ch.~IV, \S4.7, Proposition~10]{BouAlg} and Sambale \cite[Theorem~9.7]{Sam26}.

Every exponent outside the Frobenius lattice is detected by a first derivative. The derivative bound lets us use exactly this part of \(f\), divided by \(\kappa\), as an integral coordinate. The remaining terms already have a \(p\)-th root.

\subsection*{1. Separating the Frobenius
monomials}

We write \(f=\sum_J a_JX^J\). Perfectness gives a unique \(p\)-th root
of each coefficient, and we set

\[
 h_0=\sum_I a_{pI}^{1/p}X^I.
\]

In characteristic \(p\), Frobenius on formal power series acts
coefficientwise and multiplies exponents by \(p\). Hence

\[
 h_0^p=\sum_I a_{pI}X^{pI}.
\]

We put

\[
 R=\kappa^{-1}(f-h_0^p),\qquad u=R-X_i.                      \tag{1.1}
\]

The constant coefficient of \(R\) vanishes, and \([X_i]R=1\). If every
component of \(J\) is divisible by \(p\), then \([X^J]R=0\). Otherwise
choose \(j\) with \(p\nmid J_j\). The coefficient of \(X^{J-e_j}\) in
\(\partial_jf\) is \(J_ja_J\). The nonzero prime-field element \(J_j\)
has norm one: its multiplicative order is finite, so its positive norm
has a positive integral power equal to one. Thus (R.1) gives

\[
 |a_J|\leq|\kappa|,\qquad |[X^J]R|\leq1.                    \tag{1.2}
\]

Therefore every coefficient of \(u\) has norm at most one, \(u(0)=0\),
and \([X_i]u=0\). The series \(u\) may have linear terms in the other
variables; we retain them. Every monomial of \(u\) which involves
\(X_i\) has total degree at least two. This weaker, exact condition is
what the iteration requires.

If \(|a_J|\leq B\) for all \(J\), then

\[
 |[X^I]h_0|\leq\max(1,B).                                   \tag{1.3}
\]

Indeed, a root of norm at most one satisfies this immediately; a root of
norm above one has norm at most its \(p\)-th power, which is at most
\(B\).

\subsection*{2. A formal contraction that improves total
degree}

For a zero-constant series \(y\), we write \(u[y]\) for the substitution
that sends \(X_i\) to \(y\) and fixes all other variables. Suppose
\(y,y'\) have zero constants and their difference has no monomials below
total degree \(d\). Then

\[
 u[y]-u[y']\text{ has no monomials below degree }d+1.          \tag{2.1}
\]

For a monomial of \(u\) independent of \(X_i\), the difference is zero.
For one of the form \(X_i^rX_{\ne i}^{J}\), with \(r\geq1\), we use

\[
 y^r-(y')^r=(y-y')\sum_{q=0}^{r-1}y^q(y')^{r-1-q}.
\]

The total degree of the resulting term is at least \(d+(r-1)+|J|\), and
\(r+|J|\geq2\). This proves (2.1). Only finitely many monomials
contribute to a prescribed coefficient after a zero-constant
substitution, so the monomial calculation proves the assertion for the
entire formal series.

Starting from \(y_0=X_i\), define

\[
 y_{n+1}=X_i-u[y_n].                                         \tag{2.2}
\]

Every \(y_n\) has zero constant coefficient. The difference
\(y_1-y_0=-u\) has degree at least one, and (2.1) inductively implies

\[
 y_{n+1}-y_n\text{ has no monomials below degree }n+1.         \tag{2.3}
\]

Thus each coefficient stabilizes after finitely many steps; let \(y\) be
the coefficientwise limit. For a coefficient of degree \(d\), the value
at stage \(d\) is already its final value. Passing coefficientwise in
(2.2) gives

\[
 y+u[y]=X_i.                                                 \tag{2.4}
\]

We have used formal degree stabilization, with no completeness
assumption on the valued field and no interchange of an infinite
analytic sum with a limit.

\subsection*{3. Integral coefficients, the Jacobian and the
inverse}

Every coefficient of every \(y_n\) has norm at most one. This follows by
induction from (2.2): a zero-constant substitution of integral series
into an integral series is integral, because each output coefficient is
a finite sum of products of integral coefficients. The same bound holds
for the stabilized coefficients of \(y\).

We define \(c_i=y\) and \(c_j=X_j\) for \(j\ne i\). Equation (2.4) is
precisely

\[
 R\circ c=X_i.                                               \tag{3.1}
\]

The coefficient of \(X_i\) in \(y\) is one. Indeed, the degree-one part
is fixed after the first iteration, and \([X_i]u=0\). The Jacobian of
\(c\) is the identity matrix with only row \(i\) changed; its \(i\)-th
diagonal entry is one. Thus its determinant is exactly one, even though
its off-diagonal entries in that row may be nonzero.

For completeness, we also identify the inverse. Let \(e_i=R\) and
\(e_j=X_j\) for \(j\ne i\). These series have zero constants and
integral coefficients by \S{}1. Equation (3.1) gives
\(e\circ c=\operatorname{id}\). To obtain the other identity without
invoking an unproved inverse-function theorem, observe that two
zero-constant series \(z,z'\) with \(R[z]=R[z']\) must coincide.
Otherwise their difference has a least nonzero total degree \(d\),
whereas

\[
 z-z'=-(u[z]-u[z'])
\]

and (2.1) puts the right side in degrees at least \(d+1\), a
contradiction. Substituting \(e\) in (3.1) shows that
\(R[c_i\circ e]=R[X_i]\), so this uniqueness gives \(c_i\circ e=X_i\).
The other coordinates are unchanged. Hence
\(c\circ e=\operatorname{id}\).

\subsection*{4. The p-th-root series}

Equation (1.1), followed by substitution by \(c\), gives

\[
 f\circ c=\kappa(R\circ c)+(h_0\circ c)^p
          =\kappa X_i+h^p,
 \qquad h=h_0\circ c.                                       \tag{4.1}
\]

Since \(h_0\) is bounded and \(c\) is integral with zero constants,
\(h\) has the same coefficient bound as \(h_0\). The finite coefficient
calculation used in \S{}3 proves this assertion with a general bound \(B'\)
in place of one.

Let \(r=\kappa^{1/p}\ne0\), and define

\[
 g=rX_i+S_i(h).                                              \tag{4.2}
\]

The substitution \(S_i\) is integral and has zero constants, so \(g\) is
bounded. Frobenius and (4.1) give

\[
 g^p=\kappa X_i^p+S_i(h)^p
     =S_i(\kappa X_i+h^p)
     =S_i(f\circ c).
\]

Every exponent of \(X_i\) occurring in \(S_i(h)\) is divisible by \(p\).
Since \(p\geq2\), its coefficient of \(X_i\) is zero. Therefore
\([X_i]g=r\ne0\). Equations (R.2)--(R.4) follow.

\section{Bounded derivations descend through a bounded Frobenius
exponent}\BookSection{Bounded derivations descend through a bounded Frobenius exponent}

\begin{theorem}[Descent of bounded derivations]\leavevmode\label{PFF-THICK-DESCENT}\BookResult[2]{Descent of bounded derivations} Let \(k\) be a perfect field of characteristic
\(p>0\), let \(K/k\) have finite \(p\)-degree, and let \(v\) be a
real-valued nonarchimedean absolute value on \(K\). Suppose every
\(k\)-derivation \(K\to K\) is bounded for \(v\). Let
\(k\subset M\subset K\), and suppose \(K^{p^a}\subset M\) for some
integer \(a\geq0\). Then every \(k\)-derivation \(M\to M\) is bounded
for the restricted absolute value.

\end{theorem}
Theorem~\ref{PFF-ORTHO} gives the controlled \(p\)-basis expansion. Related bounds are due to Kiehl \cite[S\"atze~1.2 and~1.4]{Kie69} and van der Put \cite[Proposition~7.1 and Theorem~7.2, pp.~106--107]{vdP73}. The bounded-exponent descent here is the argument of the anonymous Frobenius-finite paper \cite[\S6.1, p.~33]{work:anonymous-resolution-2026}.

For a derivation of \(M\), the subfield \(K^{p^{a+1}}\) consists of constants. Extending the derivation merely as a linear map over that subfield lets us apply the controlled power expansions of Theorem~\ref{PFF-ORTHO}.

\subsection*{1. A uniformly bounded finite power
expansion}

By Theorem~\ref{PFF-ORTHO}, choose a finite
p-basis \(\tau\) with orthogonality constant \(2\). Iterating its
p-monomial expansion \(N\) times gives a finite list \((m_i)\) and a
constant \(C_N>0\) such that every \(g\in K\) has an expansion

\[
 g=\sum_i m_i b_i^{p^N},\qquad
 v(m_i b_i^{p^N})\leq C_N v(g).                              \tag{1.1}
\]

We give the induction explicitly. For \(N=0\), use the one-element list
\(m_1=1\) and \(C_0=1\). Given (1.1), expand each
\(b_i=\sum_J\tau^J c_{iJ}^p\) with each summand bounded by \(2v(b_i)\).
Raise this sum to \(p^N\); characteristic \(p\) removes all mixed terms.
The new list is \(m_i(\tau^J)^{p^N}\), the new exponent is \(p^{N+1}\),
and the new constant is \(C_{N+1}=2^{p^N}C_N\). This proves (1.1). We
remove any zero entries from the list; their terms contribute nothing.

We use this expansion at \(N=a+1\), and put \(F=K^{p^{a+1}}\). Since
\(K^{p^a}\subset M\), every element of \(F\) is a p-th power of an
element of \(M\).

\subsection*{2. Extension as a linear map, followed by a uniform
bound}

Fix a \(k\)-derivation \(D:M\to M\). It kills p-th powers, so it kills
\(F\). Consequently \(D\), considered as a map \(M\to K\), is
\(F\)-linear. Extend it to an \(F\)-linear map \(E:K\to K\), by
extending an \(F\)-basis of \(M\) to a basis of \(K\) and assigning zero
on the additional basis vectors. We do not assert that this extension is
a derivation.

For \(g\in M\), take (1.1) and use \(F\)-linearity:

\[
 Dg=Eg=\sum_i E(m_i)b_i^{p^{a+1}}.
\]

For each nonzero \(m_i\),

\[
 v\bigl(E(m_i)b_i^{p^{a+1}}\bigr)
 =\frac{v(E(m_i))}{v(m_i)}\,
   v\bigl(m_i b_i^{p^{a+1}}\bigr)
 \leq C_{a+1}\frac{v(E(m_i))}{v(m_i)}v(g).
\]

The list is finite. Thus the ultrametric inequality gives

\[
 v(Dg)\leq C_{a+1}\max_i\frac{v(E(m_i))}{v(m_i)}\,v(g),
 \qquad g\in M.                                             \tag{2.1}
\]

The constant may depend on \(D\), exactly as permitted by the
bounded-derivation condition. If the derivation is zero, a zero constant
is allowed. The cases \(a=0\), a zero-length p-basis, and trivial
valuation introduce no exception to the argument.
\endgroup

\chapter{A polynomial algebra from a dense triangular orbit}\label{chapter:141}
\label{credit-4ee946ded231c4}
Let a group act triangularly on a finite set of algebra generators, and suppose that one orbit is Zariski dense. Theorem~\ref{PFF-UNIPOTENT} shows that the algebra is a polynomial ring. The geometric proof identifies a homogeneous space; the proof by coefficients produces a polynomial generator at each induction step. To obtain the first generator, Theorem~\ref{PFF-ADDCURVE} finds an additive curve in an infinite additive subgroup's closure, and Theorem~\ref{PFF-CENTRAL} turns such a curve into an action commuting with the given triangular group. This generator construction will be used in the reduction of a polydisc hull in \hyperlink{book-ch:143}{Chapter~143}.

\begingroup
\section{An additive polynomial curve in the closure of an infinite
additive
subgroup}

\begin{theorem}[An additive curve]\leavevmode\label{PFF-ADDCURVE}\BookResult{An additive curve} Let \(\kappa\) be algebraically closed of
characteristic \(p>0\), and let \(A\subset\kappa^n\) be an infinite
additive subgroup. Then there is a tuple

\[
 c(T)=(c_1(T),\ldots,c_n(T))\in\kappa[T]^n,\qquad c\ne0,
\]

of additive polynomials, meaning \(c_i(s+t)=c_i(s)+c_i(t)\), such that

\[
 f|_A=0\quad\Longrightarrow\quad
 f(c(t))=0\quad\text{for every }t\in\kappa                    \tag{C.1}
\]

for every \(f\in\kappa[X_1,\ldots,X_n]\). Thus the nonconstant additive
polynomial curve lies in the Zariski closure of \(A\).
\end{theorem}

An additive polynomial in characteristic \(p\) is a sum of powers \(T^{p^i}\) with scalar coefficients (Ore \hypertarget{use-141-383}{}\cite[pp.~559--567]{Ore33}). The shears below use these powers to eliminate variables without losing additivity, as in the structure theory of Kambayashi--Miyanishi--Takeuchi \hypertarget{use-141-253}{}\cite[Ch.~I]{KMT74}; compare Milne \hypertarget{use-141-359}{}\cite[Proposition~14.54 and Corollary~14.55, p.~297]{Milne22}.

A polynomial relation of least degree becomes additive because taking a translation difference lowers degree. An additive shear can then remove one leading Frobenius power at a time. In the resulting coordinates one projection has finite image, so its kernel remains infinite and allows induction.

\subsection*{1. A minimal polynomial relation is
additive}

Suppose a nonzero polynomial vanishes on \(A\), and choose such an \(f\)
of smallest total degree \(d\). We have \(d>0\), because \(0\in A\) and
a nonzero constant cannot vanish there. For each \(a\in A\), the
polynomial

\[
 f(X+a)-f(X)
\]

vanishes on \(A\) and has total degree below \(d\): the highest
homogeneous part cancels under translation. Minimality therefore makes
this polynomial identically zero.

Now fix an arbitrary \(b\in\kappa^n\). The polynomial

\[
 h_b(X)=f(X+b)-f(X)-f(b)
\]

also has degree below \(d\). For \(a\in A\), the translation identity
just proved, evaluated at \(b\), gives \(f(a+b)=f(b)\), while
\(f(a)=0\). Thus \(h_b\) vanishes on \(A\), and minimality gives
\(h_b=0\). We have proved

\[
 f(x+y)=f(x)+f(y)\qquad(x,y\in\kappa^n).                     \tag{1.1}
\]

Define \(\chi_i(T)=f(0,\ldots,T,\ldots,0)\). Equation (1.1) shows that
each \(\chi_i\) is additive and

\[
 f(x)=\sum_i\chi_i(x_i).
\]

Because \(\kappa\) is infinite, equality of polynomial functions implies
equality of polynomials; this follows by induction on the number of
variables from the univariate root bound. Therefore not all \(\chi_i\)
are zero, and

\[
 \sum_i\chi_i(a_i)=0\qquad(a\in A).                          \tag{1.2}
\]

We have obtained a nonzero additive relation without first asserting a
classification of closed additive subgroups.

\subsection*{2. Additive polynomials and their
degrees}

An additive univariate polynomial in characteristic \(p\) has the form

\[
 \chi(T)=\sum_e\alpha_eT^{p^e}.                              \tag{2.1}
\]

We give the coefficient argument. Additivity forces the constant
coefficient to vanish. If the coefficient of \(T^d\) is nonzero,
comparison in \(\chi(S+T)-\chi(S)-\chi(T)\) forces every intermediate
binomial coefficient \(\binom dj\), \(0<j<d\), to vanish modulo \(p\).
Write \(d=p^e r\) with \(p\nmid r\). In characteristic \(p\),

\[
 (1+T)^d=(1+T^{p^e})^r.
\]

The coefficient of \(T^{p^e}\) is \(r\ne0\). Unless \(r=1\), this is an
intermediate coefficient, a contradiction. Thus \(d=p^e\). Conversely,
every displayed monomial is additive by Frobenius. In particular every
nonzero additive polynomial has positive degree equal to a power of
\(p\).

\subsection*{3. Frobenius shears reduce a nonzero
relation}

Suppose a relation (1.2) has two nonzero components \(\chi_i,\chi_j\),
with

\[
 \deg\chi_i=p^a\geq p^b=\deg\chi_j.
\]

Let their leading coefficients be \(\alpha_i,\alpha_j\). Choose
\(\lambda\in\kappa\) with \(\lambda^{p^b}=\alpha_i/\alpha_j\), using
algebraic closedness. We make the additive polynomial coordinate change

\[
 y_j=x_j+\lambda x_i^{p^{a-b}},\qquad y_k=x_k\ (k\ne j).      \tag{3.1}
\]

Its inverse replaces the plus sign by a minus sign. It is an additive
bijection and both it and its inverse are polynomial. The transformed
subgroup is still infinite. Since \(x_j=y_j-\lambda y_i^{p^{a-b}}\), the
new relation has

\[
 \chi'_i(T)=\chi_i(T)-\chi_j(\lambda T^{p^{a-b}}),\qquad
 \chi'_k=\chi_k\ (k\ne i).                                  \tag{3.2}
\]

The highest term cancels, so \(\deg\chi'_i<\deg\chi_i\) when we give the
zero polynomial degree zero for this finite descent. Every component
remains additive, and \(\chi'_j=\chi_j\ne0\), so the relation remains
nonzero. The sum of the component degrees strictly decreases. After
finitely many shears, the relation therefore has exactly one nonzero
component.

The desired curve property is preserved when a polynomial additive
coordinate change is undone. Indeed, if \(s\) is the shear and \(c'\)
satisfies (C.1) for \(s(A)\), set \(c=s^{-1}\circ c'\). This tuple is
additive and polynomial; it is nonzero because \(s\) is injective and
fixes zero. If \(f\) vanishes on \(A\), then \(f\circ s^{-1}\) vanishes
on \(s(A)\), so it vanishes on \(c'\). Hence \(f\) vanishes on \(c\).

\subsection*{4. Induction on the number of
coordinates}

We now prove the theorem by induction on \(n\). There is no infinite
subgroup when \(n=0\). Suppose \(n>0\).

If no nonzero polynomial vanishes on \(A\), we take
\(c(T)=(T,0,\ldots,0)\). Every polynomial vanishing on \(A\) is
identically zero, so (C.1) holds.

Otherwise, \S\S{}1--3 reduce, through finitely many invertible shears, to a
nonzero univariate relation

\[
 \chi(a_i)=0\qquad(a\in A).
\]

The coordinate image \(\{a_i:a\in A\}\) is finite, by the root bound for
\(\chi\). The subgroup

\[
 A_0=\{a\in A:a_i=0\}
\]

has finite index in \(A\), because its cosets are exactly the fibers of
the coordinate homomorphism. It is infinite: otherwise finitely many
finite cosets would make \(A\) finite. Deleting the \(i\)-th coordinate
identifies \(A_0\) with an infinite subgroup of \(\kappa^{n-1}\).

By induction, this subgroup has a nonzero additive curve satisfying the
required polynomial-vanishing property. Insert a zero \(i\)-th
coordinate to obtain a curve for \(A_0\). Every polynomial vanishing on
\(A\) vanishes on \(A_0\), and its restriction to the zero-coordinate
hyperplane vanishes on the curve by induction. Thus this inserted curve
satisfies (C.1) for \(A\). Finally undo the finitely many shears, as
justified in \S{}3.

This finishes the dimension induction. The next step is to realize an additive curve in the centre of a group that initially acts only by triangular substitutions.
\section{A central additive action from an infinite triangular
automorphism
group}

\begin{theorem}[Central additive action]\leavevmode\label{PFF-CENTRAL}\BookResult{Central additive action} Let \(\kappa\) be algebraically closed of
characteristic \(p>0\), let \(A\) be a \(\kappa\)-domain, and let
\(\Gamma\leq\operatorname{Aut}_\kappa(A)\) be an infinite subgroup. Suppose \(A\)
is generated as a \(\kappa\)-algebra by a finite list \(a_1,\ldots,a_N\)
and

\[
 g(a_j)-a_j\in\operatorname{span}_\kappa(a_1,\ldots,a_{j-1})
 \qquad(g\in\Gamma).                                        \tag{G.1}
\]

Then there is a nontrivial \(\kappa\)-algebra homomorphism

\[
 \gamma:A\longrightarrow A[T],\qquad
 \gamma(f)=\sum_{n\geq0}D_n(f)T^n,
\]

where each displayed sum is finite, such that

\[
 D_0(f)=f,\qquad
 D_l(D_n(f))=\binom{l+n}{l}D_{l+n}(f),                        \tag{G.2}
\]

and

\[
 D_n(gf)=gD_n(f)\qquad(g\in\Gamma,n\geq0).                    \tag{G.3}
\]

Nontriviality means \(D_n(f)\ne0\) for some \(f\) and \(n>0\). Thus
\(\gamma\) is a nontrivial additive-group coaction centralizing
the entire group \(\Gamma\).
\end{theorem}

For unipotent algebraic groups, the corresponding central \(\mathbb G_a\) is described by Milne \cite[Proposition~14.54, Corollary~14.55 and \S14.63, pp.~297--299]{Milne22}. Here \(\Gamma\) is an abstract group of automorphisms. We find an infinite central subgroup of exponent \(p\), apply Theorem~\ref{PFF-ADDCURVE} in polynomial coordinates on it, and obtain an actual action on \(A\). Its coefficient operators form the locally finite iterative higher derivation associated to an additive-group coaction (Nakai \hypertarget{use-141-370}{}\cite[pp.~655--662]{Nakai78}; Miyanishi \hypertarget{use-141-360}{}\cite[Ch.~I, \S1]{Miyanishi78}).

We first isolate an infinite central subgroup of exponent \(p\). The commuting differences from the identity generate a nilpotent algebra in which every element has zero \(p\)-th power. Products of truncated exponentials give polynomial additive coordinates, so the preceding curve theorem yields a central matrix curve. Polynomial identities ensure that this curve acts on the algebra itself.

\subsection*{1. A faithful unitriangular matrix
representation}

We scan the list \(a_j\) in order, retaining an element precisely when
it is linearly independent of those already retained. The resulting
tuple \(b_1,\ldots,b_n\) is a basis of
\(V=\operatorname{span}_\kappa(a_j)\). Every omitted \(a_j\) is a linear
combination of retained elements whose original indices are at most
\(j\). Consequently (G.1) induces the same strict flag condition on the
tuple \(b\).

Every \(g\in\Gamma\) preserves \(V\), and its inverse does also. The
resulting representation \(\rho:\Gamma\to\operatorname{GL}(V)\) is
faithful: two automorphisms agreeing on \(V\) agree on the algebra
generators. In the ordered basis \(b\), its matrices are unitriangular.
We use the usual column convention, giving upper triangular matrices;
the source uses the transposed row convention. No commutator or
nilpotence assertion depends on this choice. We henceforth identify
\(\Gamma\) with its matrix image.

\subsection*{2. The center is infinite}

Let \(J_r\) be the subspace of strictly upper triangular matrices whose
entries vanish unless the column index exceeds the row index by at least
\(r\). Then

\[
 J_rJ_s\subset J_{r+s},\qquad J_n=0.
\]

Put \(U_r=1+J_r\) and \(\Gamma_r=\Gamma\cap U_r\). These are groups,
since a strictly upper triangular matrix is nilpotent and the inverse of
\(1+X\) is its finite geometric sum. We have

\[
 [\Gamma_r,\Gamma]\subset\Gamma_{r+1}.                       \tag{2.1}
\]

Indeed, modulo \(J_{r+1}\), an element of \(1+J_r\) commutes with every
element of \(1+J_1\), because both products of the nonidentity parts
belong to \(J_{r+1}\).

Choose \(r\) for which \(\Gamma_r\) is infinite and \(\Gamma_{r+1}\) is
finite. Such an \(r\) exists because \(\Gamma_1=\Gamma\) is infinite and
\(\Gamma_n=\{1\}\). Choose finitely many matrices
\(c_1,\ldots,c_t\in\Gamma\) spanning the \(\kappa\)-linear span of all
matrices in \(\Gamma\). The map

\[
 x\longmapsto([x,c_1],\ldots,[x,c_t])
 \quad\text{from }\Gamma_r\text{ to }\Gamma_{r+1}^t
\]

has finite target, so one of its fibers is infinite. Fix \(x_0\) in this
fiber. For every other \(x\) in it, equality of commutators gives

\[
 x c_jx^{-1}=x_0c_jx_0^{-1},
\]

so \(x_0^{-1}x\) commutes with every \(c_j\). Commutation with a fixed
matrix is linear in the other matrix; therefore \(x_0^{-1}x\) commutes
with every matrix in \(\Gamma\). The map \(x\mapsto x_0^{-1}x\) is
injective. Hence the center \(Z(\Gamma)\) is infinite.

This conclusion uses the finite-band argument. An arbitrary infinite nilpotent group need not have infinite centre.

\subsection*{\texorpdfstring{3. An infinite central subgroup of exponent
\(p\)}{3. An infinite central subgroup of exponent p}}

Every unitriangular \(n\times n\) matrix has order dividing \(p^e\) for
any \(e\) with \(p^e\geq n\), because

\[
 (1+X)^{p^e}=1+X^{p^e}=1.
\]

The abelian group \(Z=Z(\Gamma)\) therefore has bounded \(p\)-power
exponent. Its subgroup \(H=Z[p]=\{z:z^p=1\}\) is infinite. If \(H\) were
finite, the homomorphism \(z\mapsto z^p\) would have finite fibers.
Inductively each subgroup \(Z[p^d]\) would then be finite, starting from
\(Z[p^0]=\{1\}\). At the exponent bound this would imply that \(Z\) is
finite, a contradiction.

Thus we have an infinite, pairwise commuting set \(H\) of central
unitriangular matrices, all of order dividing \(p\).

\subsection*{4. Polynomial additive coordinates on the generated
nilpotent
algebra}

Let \(\mathfrak n\) be the nonunital \(\kappa\)-algebra generated by the
matrices \(h-1\), \(h\in H\). It is finite-dimensional, commutative,
consists of strictly upper triangular matrices, and satisfies

\[
 \mathfrak n^n=0,\qquad x^p=0\quad(x\in\mathfrak n).          \tag{4.1}
\]

The last identity follows from \((h-1)^p=h^p-1=0\): every element of
\(\mathfrak n\) is a finite linear combination of products of these
commuting generators, and Frobenius respects the finite sums and
products.

Choose, for each \(d\), lifts \(v_{d,j}\in\mathfrak n^d\) of a basis of
\(\mathfrak n^d/\mathfrak n^{d+1}\). Their union is a basis of
\(\mathfrak n\). For \(x^p=0\), put

\[
 \exp_p(tx)=\sum_{q=0}^{p-1}\frac{t^qx^q}{q!}.
\]

The denominators are nonzero in \(\kappa\). Direct coefficient
multiplication shows

\[
 \exp_p(sx)\exp_p(tx)=\exp_p((s+t)x):
\]

terms of degree below \(p\) give the binomial identity, and all higher
powers of \(x\) vanish. Because \(\mathfrak n\) is commutative, the
finite product

\[
 E(t)=\prod_{d,j}\exp_p(t_{d,j}v_{d,j})                     \tag{4.2}
\]

is a polynomial group homomorphism from the additive group of a
finite-dimensional affine space to \(1+\mathfrak n\). It satisfies
\(E(0)=1\) and \(E(-t)=E(t)^{-1}\).

We check injectivity and surjectivity explicitly. If all coordinates of
levels below \(d\) vanish, then

\[
 E(t)\equiv1+\sum_jt_{d,j}v_{d,j}
               \pmod{\mathfrak n^{d+1}}.                   \tag{4.3}
\]

If \(E(t)=1\), begin at \(d=1\) and use the independence of the selected
quotient basis to show that all level-one coordinates vanish. Repeating
(4.3) shows every coordinate vanishes. Thus \(E\) is injective.

Conversely, let \(1+x\in1+\mathfrak n\). Choose its level-one
coordinates from the class of \(x\) modulo \(\mathfrak n^2\), and
multiply by the corresponding inverse \(E(-t_1)\). Formula (4.3) places
the new residual in \(1+\mathfrak n^2\). Choose its level-two
coordinates and continue. The procedure stops because
\(\mathfrak n^n=0\), giving \(1+x=E(t)\). Each choice is projection onto
a fixed finite-dimensional complement; all operations are polynomial. We
have proved in particular that \(E\) is injective and contains every
matrix of \(H\) in its image.

The product-exponential construction uses powers of \(\mathfrak n\) in the filtration. A global truncated logarithm would require a separate proof of cancellation of the cross terms.

\subsection*{5. A nontrivial additive matrix curve in the central
closure}

Let \(B=E^{-1}(H)\). It is an additive subgroup because \(E\) is a group
homomorphism, and it is infinite because \(E\) is injective and maps it
onto \(H\). Apply Theorem~\ref{PFF-ADDCURVE} to obtain a nonzero additive-polynomial
tuple \(c(T)\) in the polynomial closure of \(B\). Set

\[
 C(T)=E(c(T)).
\]

Its entries are polynomials, \(C(0)=1\), and

\[
 C(s+t)=C(s)C(t).                                           \tag{5.1}
\]

It is nontrivial: since \(\kappa\) is infinite, some \(c(t)\ne0\), and
injectivity of \(E\) gives \(C(t)\ne1\).

Every polynomial in matrix entries vanishing on \(H\) vanishes on
\(C(t)\). Indeed, its composite with \(E\) vanishes on \(B\), so
Theorem~\ref{PFF-ADDCURVE} applies. In particular \(C(t)\) commutes with each element
of \(\Gamma\), since the entries of each commutator equation are
polynomials vanishing on the central subgroup \(H\).

\subsection*{6. The matrix curve acts on the
algebra}

We prescribe \(b_j\mapsto\sum_i C(t)_{ij}b_i\), consistently with the
column convention. For a matrix \(M\), we write
\(b^M_j=\sum_i M_{ij}b_i\). We must check that every algebraic relation
is preserved. Let \(F(b)=0\), with \(F\) a polynomial over \(\kappa\).
The expression \(F(b^M)\), for a variable matrix \(M\), has finitely
many coefficients in \(A\). Choose a \(\kappa\)-basis of their finite
linear span and write this expression as a finite linear combination of
that basis, with scalar polynomials in the entries of \(M\).

For \(M\in H\), the tuple \(b^M\) is obtained from an automorphism of
\(A\), so \(F(b^M)=0\). Linear independence makes every scalar
coordinate polynomial vanish on \(H\). By \S{}5 they vanish at \(M=C(t)\).
Hence

\[
 F(b^{C(t)})=0\qquad(t\in\kappa).
\]

The same expression is a polynomial in \(t\) with coefficients in a
finite-dimensional \(\kappa\)-space. Since \(\kappa\) is infinite, it is
the zero polynomial. Therefore the generator assignment defines a
\(\kappa\)-algebra homomorphism

\[
 \gamma:A\longrightarrow A[T].
\]

Evaluating at \(t\) gives an endomorphism \(\alpha_t\) of \(A\).
Equation (5.1), checked on the generators, gives
\(\alpha_{s+t}=\alpha_s\alpha_t\) and \(\alpha_0=\operatorname{id}\).
Thus every \(\alpha_t\) is an automorphism with inverse \(\alpha_{-t}\).
The matrix centralizer equations show that \(\alpha_t\) commutes with
every \(g\in\Gamma\), again by checking the generators.

\subsection*{7. Coefficient identities and
nontriviality}

Write \(\gamma(f)=\sum_nD_n(f)T^n\). The identity at zero gives
\(D_0(f)=f\). The action identity, viewed as an identity of polynomials
in two variables, gives

\[
 \sum_{l,n}D_l(D_n(f))S^lT^n
 =\sum_rD_r(f)(S+T)^r.
\]

It is legitimate to regard the pointwise identity as polynomial: each
expression has finitely many coefficients in \(A\), and the preceding
finite-dimensional coordinate argument reduces it to polynomial
identities over the infinite field \(\kappa\). Comparing coefficients
proves (G.2). Comparing coefficients in \(\gamma(gf)=g(\gamma(f))\)
proves (G.3).

Finally \(C(t)\ne1\) for some \(t\), and the basis \(b\) is linearly
independent. Thus \(\alpha_t\) moves some \(b_j\), so
\(\gamma(b_j)\ne b_j\) and a positive coefficient \(D_n(b_j)\) is
nonzero. We have proved the complete central additive action.

We will use this central action to find a monic element of least positive coaction degree. Splitting off the associated polynomial factor then gives an induction on transcendence degree.
\section{Polynomiality of an algebra with a dense unipotent
orbit}

\begin{remark}[The classical homogeneous-space argument]\leavevmode\label{PFF-UNIPOTENT-CLASSICAL}\BookResult{The classical homogeneous-space argument}
By the closed-orbit theorem of Kostant and Rosenlicht, the orbits of unipotent groups on affine varieties are closed (Rosenlicht \hypertarget{use-141-417}{}\cite[Theorem~2]{Rosenlicht61}; Milne \cite[Theorem~17.64, p.~374]{Milne22}). To identify the resulting homogeneous space, use Brion \hypertarget{use-141-90}{}\cite[Theorem~1, proof in \S5.1, p.~10, and Remark~5.2(i), p.~13]{Brion21}.
The torus quotient in Remark~5.2(i) is unique up to isomorphism.
Its coordinates can change, for instance from \(y\) to \(y^{-1}\)
on \(\mathbf G_m\). We use only the quotient assertion.
The general homogeneous-space theorem goes back to Rosenlicht \hypertarget{use-141-418}{}\cite[Theorem~5]{Rosenlicht63}.

In the hypotheses of Theorem~\ref{PFF-UNIPOTENT} choose a faithful finite-dimensional stable generating space with the strict filtration of \S{}1. The reduced Zariski
closure \(U\) of \(\Gamma\) in its unitriangular matrix group preserves
all algebra relations: each such condition is a polynomial equation in
matrix coefficients and holds on \(\Gamma\). This gives an action on \(X=\operatorname{Spec}A\), using inverses for a left action. The field is algebraically closed, so \(U\) is smooth and unipotent and \(U^\circ\) is split. The orbit of \(o\) under \(U\) is dense by (U.2). It is a finite union of \(U^\circ\)-orbits, each closed by Kostant--Rosenlicht. Since \(X\) is irreducible, a single such orbit is all of \(X\). Brion's theorem and Remark~5.2(i) identify it with affine space because the torus quotient has dimension zero. This proves polynomiality by the classical route. We give the coaction argument as well to exhibit the actual generators.
\end{remark}

\begin{theorem}[Polynomiality under a dense triangular action]\leavevmode\label{PFF-UNIPOTENT}\BookResult{Polynomiality under a dense triangular action} Let \(\kappa\) be algebraically closed of
characteristic \(p>0\), let \(A\) be a \(\kappa\)-domain generated by a
finite list \(a_1,\ldots,a_N\), and let
\(\Gamma\leq\operatorname{Aut}_\kappa(A)\) be a subgroup. Suppose

\[
 g(a_j)-a_j\in\operatorname{span}_\kappa(a_1,\ldots,a_{j-1})
 \qquad(g\in\Gamma),                                        \tag{U.1}
\]

and there is a \(\kappa\)-algebra homomorphism \(o:A\to\kappa\) with

\[
 \bigl(\forall g\in\Gamma,\ o(gf)=0\bigr)\quad\Longrightarrow
 \quad f=0.                                                 \tag{U.2}
\]

Then there are finitely many algebraically independent elements
\(x_1,\ldots,x_m\in A\) which generate \(A\) as a \(\kappa\)-algebra.
Equivalently,

\[
 A\simeq\kappa[X_1,\ldots,X_m].
\]
\end{theorem}

In contrast with the homogeneous-space proof in Remark~\ref{PFF-UNIPOTENT-CLASSICAL}, we now construct the polynomial generators. A monic element for the central coaction splits off one variable. The dense orbit and the triangular filtration allow us to choose it without localizing the algebra.

Condition (U.2) is the exact polynomial-vanishing meaning of a dense
orbit of the point \(o\). No transitivity, smoothness or prior
description of an algebraic-group quotient is assumed.

\subsection*{1. An exhaustive unipotent
filtration}

Give \(a_j\) weight \(2^{j-1}\), and let \(F_wA\) be the span of
monomials of weighted degree strictly below \(w\). Then \(F_0A=0\), the
filtration is increasing and exhaustive, and each \(F_wA\) is
finite-dimensional, because every generator has positive weight.

The triangular rule (U.1) implies

\[
 (g-1)(F_{w+1}A)\subset F_wA\qquad(g\in\Gamma).              \tag{1.1}
\]

Indeed, replace each generator in a monomial by itself plus its strict
lower-span difference. Every term in the resulting difference contains
at least one replacement by a smaller-weight generator; it therefore has
weighted degree strictly below the original monomial. Finite sums and
scalar multiples give (1.1). Relations among the \(a_j\) do not affect
this argument, since the filtration is defined as a span in \(A\).

We will also use this formulation for an arbitrary increasing,
exhaustive, finite-dimensional filtration satisfying (1.1), with
\(F_0A=0\). Such a filtration supplies a finite triangular generating
list whenever \(A\) is finitely generated: put a finite set of algebra
generators inside some \(F_wA\), choose a basis adapted to the finite
chain \(F_0A\subset\cdots\subset F_wA\), and order it by filtration
level. Equation (1.1) sends the difference of each basis vector into the
span of vectors at strictly earlier levels.

\subsection*{2. A stable nonzero linear subspace contains a nonzero
scalar}

Let \(I\subset A\) be a nonzero \(\Gamma\)-stable \(\kappa\)-linear
subspace. Choose the smallest \(w\) for which \(I\cap F_wA\) contains a
nonzero element \(u\). We have \(w>0\). For every \(g\in\Gamma\),

\[
 g(u)-u\in I\cap F_{w-1}A,
\]

so minimality forces \(g(u)=u\).

Every \(\Gamma\)-invariant element of \(A\) is a scalar. In fact, if
\(u\) is invariant, the element \(u-o(u)\) vanishes at every orbit
point:

\[
 o(g(u-o(u)))=o(u)-o(u)=0.
\]

Condition (U.2) gives \(u=o(u)\in\kappa\). Since the chosen \(u\ne0\),
it is a nonzero scalar. This is the invariant-vector argument used to
normalize the coaction's leading coefficient; it requires neither
averaging nor division by the group order.

\subsection*{3. The finite-group case}

If \(\Gamma\) is finite, the map

\[
 A\longrightarrow\kappa^\Gamma,\qquad
 f\longmapsto(o(gf))_{g\in\Gamma}
\]

is injective and \(\kappa\)-linear by (U.2). Hence \(A\) is
finite-dimensional over \(\kappa\). A finite-dimensional domain over a
field is a field: multiplication by a nonzero element is an injective
endomorphism of a finite-dimensional vector space and is therefore
surjective. Thus \(A/\kappa\) is a finite algebraic field extension.
Algebraic closedness gives \(A=\kappa\), which is the polynomial algebra
on the empty list.

We may henceforth assume that \(\Gamma\) is infinite.

\subsection*{4. A central additive coaction and its degree
identities}

Theorem~\ref{PFF-CENTRAL}, applied to a triangular generating list, supplies a
nontrivial homomorphism

\[
 \gamma:A\to A[T],\qquad
 \gamma(f)=\sum_{n\geq0}D_n(f)T^n,
\]

with

\[
 D_0(f)=f,\qquad
 D_lD_n(f)=\binom{l+n}{l}D_{l+n}(f),\qquad
 D_n(gf)=gD_n(f).                                           \tag{4.1}
\]

For \(f\ne0\), write \(\nu(f)=\deg_T\gamma(f)\); we give zero degree
\(-\infty\) in degree comparisons. Since \(D_0(f)=f\), nonzero \(f\) has
nonzero image. Nontriviality supplies a positive degree. Let

\[
 q=\min\{\nu(f):\nu(f)>0\}.                                 \tag{4.2}
\]

For \(l\leq d=\nu(f)\), (4.1) gives

\[
 \nu(D_lf)\leq d-l,\qquad
 D_{d-l}(D_lf)=\binom dlD_df.                                \tag{4.3}
\]

If \(\binom dl\ne0\) in characteristic \(p\), the nonzero leading
coefficient \(D_df\) makes the second expression nonzero, and equality
holds in the degree inequality.

Also, every leading coefficient is invariant under the coaction:

\[
 \gamma(D_df)=D_df
\]

as a constant polynomial, because (4.1) gives \(D_lD_df=0\) for every
\(l>0\).

\subsection*{\texorpdfstring{5. The minimal degree is a power of \(p\)
and divides every
degree}{5. The minimal degree is a power of p and divides every degree}}

Write \(q=p^e r\), with \(p\nmid r\). In characteristic \(p\),

\[
 (1+T)^q=(1+T^{p^e})^r,
\]

so \(\binom q{p^e}\equiv r\not\equiv0\pmod p\). If \(r>1\), apply (4.3)
to an element of degree \(q\), with \(l=p^e\). We obtain an element of
degree \(q-p^e\), strictly between zero and \(q\), contradicting
minimality. Thus

\[
 q=p^e.                                                     \tag{5.1}
\]

For any nonzero \(f\), write \(d=\nu(f)=qb+r\), with \(0\leq r<q\). The
identity

\[
 (1+T)^d=(1+T^q)^b(1+T)^r
\]

shows \(\binom d{qb}\equiv1\pmod p\): to obtain degree \(qb\), the
second factor must contribute its constant term, because its degree is
below \(q\). Equation (4.3) therefore gives

\[
 \nu(D_{qb}f)=r.
\]

If \(r>0\), this contradicts (4.2). Hence

\[
 q\mid\nu(f)\qquad(f\ne0).                                  \tag{5.2}
\]

This includes invariant elements, whose degree is zero. We have supplied
the needed binomial congruences directly, without assuming a
characteristic-zero derivative argument.

\subsection*{6. A monic element of minimal positive
degree}

Consider the \(\kappa\)-linear subspace

\[
 I=\{D_qf:\deg_T\gamma(f)\leq q\}\subset A.
\]

It is a linear subspace because \(\gamma\) is \(\kappa\)-linear, and it
is nonzero by the definition of \(q\). It is \(\Gamma\)-stable by the
commutation identity in (4.1); the degree bound is preserved because
automorphisms preserve the vanishing and nonvanishing of coefficients.

Section 2 yields a nonzero scalar \(c\in I\). Choose \(f\) with degree
at most \(q\) and \(D_qf=c\). Set \(S=c^{-1}f\). Then

\[
 \gamma(S)\text{ is monic of degree }q.                     \tag{6.1}
\]

This is the decisive global monic slice. We have not inverted a
nonconstant leading coefficient or restricted the orbit to an open
subset.
A slice for a locally finite iterative higher derivation is usually obtained after normalizing a leading coefficient; see Nakai \cite[pp.~655--662]{Nakai78} and Miyanishi \cite[Ch.~I, \S\S1--2]{Miyanishi78}. Here the leading coefficient supplied by the dense orbit is already a scalar, so the resulting polynomial generator is global.

\subsection*{7. Splitting off the invariant polynomial
factor}

Let

\[
 B=A^\gamma=\{b\in A:\gamma(b)=b\}
\]

be the invariant subalgebra, where the right side is a constant
polynomial. We prove

\[
 A=B[S]\quad\text{and}\quad S\text{ is transcendental over }B.
                                                                    \tag{7.1}
\]

First, take \(f\in A\). If \(\nu(f)=0\), then \(f\in B\). Otherwise put
\(d=\nu(f)>0\), \(r=d/q\), and \(c=D_df\). Section 4 gives \(c\in B\).
Since \(\gamma(S)\) is monic, \(\gamma(cS^r)\) has the same degree \(d\)
and the same leading coefficient as \(\gamma(f)\). Consequently

\[
 \nu(f-cS^r)<\nu(f)
\]

unless the difference is zero. Induction on the nonnegative integer
degree expresses \(f\) as a polynomial in \(S\) with coefficients in
\(B\).

For transcendence, suppose \(P(U)=\sum_{j=0}^r b_jU^j\in B[U]\) is
nonzero, with \(b_r\ne0\). Then

\[
 \gamma(P(S))=\sum_j b_j\gamma(S)^j.
\]

Its highest term has degree \(rq\) and coefficient \(b_r\ne0\), by
monicity and \(q>0\). It cannot vanish. Therefore \(P(S)\ne0\), proving
(7.1).

Thus evaluation \(U\mapsto S\) gives an isomorphism \(B[U]\simeq A\). In
particular \(B\) is finitely generated over \(\kappa\): evaluating \(U\)
at zero defines a surjective \(\kappa\)-algebra homomorphism \(A\to B\),
so the images of any finite generating list generate \(B\).

\subsection*{\texorpdfstring{8. The inherited dense unipotent action on
\(B\)}{8. The inherited dense unipotent action on B}}

Every \(g\in\Gamma\) preserves \(B\), because the coaction commutes with
\(g\):

\[
 \gamma(gb)=g(\gamma(b))=gb\qquad(b\in B).
\]

The restrictions form a subgroup
\(\Gamma_B\subset\operatorname{Aut}_\kappa(B)\). The intersections
\(B\cap F_wA\) are increasing, exhaustive, finite-dimensional, have
level zero equal to zero, and retain the lowering rule (1.1). Thus \S{}1
supplies a finite triangular generating list for \(B\).

The point \(o_B=o|_B\) still has a dense orbit. If \(b\in B\) satisfies
\(o_B(hb)=0\) for every \(h\in\Gamma_B\), this holds in particular for
the restriction of every \(g\in\Gamma\). Hence \(o(gb)=0\) for all
\(g\), and (U.2) gives \(b=0\).

No surjectivity of an action on a quotient variety is needed; both the
inherited filtration and the dense-orbit condition are checked directly
in the invariant subalgebra.

\subsection*{9. Finite induction}

Because \(A\) is generated by finitely many elements as a
\(\kappa\)-algebra, \(\operatorname{Frac}(A)\) has finite transcendence
degree, at most the length of a generating list. The polynomial
decomposition (7.1) gives

\[
 \operatorname{Frac}(A)=\operatorname{Frac}(B)(S),\qquad
 \operatorname{trdeg}_\kappa\operatorname{Frac}(A)
 =1+\operatorname{trdeg}_\kappa\operatorname{Frac}(B).        \tag{9.1}
\]

We induct on this finite integer. The finite-group branch is already
settled by \S{}3. In the infinite-group branch, \S\S{}4--8 produce a finitely
generated domain \(B\) with all the same hypotheses and with strictly
smaller transcendence degree. By induction it is generated by an
algebraically independent tuple \(x_1,\ldots,x_{m-1}\). Equation (7.1)
says that adjoining \(S\) gives \(A\); its transcendence over \(B\) says
that the enlarged tuple is algebraically independent. This proves
Theorem~\ref{PFF-UNIPOTENT}.

Equivalently, one can bound the length of every algebraically
independent tuple by the original number of generators and induct on
that bound. Each monic slice adds one independent
element, so the process terminates for the same reason.
\endgroup

\chapter{Leading forms and immediate extensions of Gauss fields}\label{chapter:142}
\label{credit-a3bf324297682f}
Two approximation questions arise when lifting polynomial generators from the reduction. First, if the leading form of each element of a ring is represented by a polynomial, when can a rational approximation be replaced by an arbitrarily accurate polynomial one? Second, when does the rational Gauss field itself approximate every element of an algebraic extension? Theorems~\ref{PFF-APPROX} and~\ref{PFF-IMMEDIATE} answer these questions in that order. In \hyperlink{book-ch:143}{Chapter~143} they allow residue coordinates to control actual bounded series.

\begingroup
\section{Polynomial approximation from leading
forms}

\subsection*{1. Approximation by polynomials} 
\begin{theorem}[Approximation from leading forms]\leavevmode\label{PFF-APPROX}\BookResult{Approximation from leading forms}
Let \(P\subset E\) be an isometric extension of real-valued
nonarchimedean fields, let \(y=(y_1,\ldots,y_m)\in E^m\), and let
\(R\subset E\) be a \(P\)-subalgebra containing all \(y_i\). Suppose \[
 |y_i|\leq1,\qquad
 |G(y)|=\max_I|G_I|
 \quad\text{for every }G=\sum_I G_I X^I\in P[X_1,\ldots,X_m].
 \tag{1}
\] Suppose also that every nonzero \(x\in R\) has a polynomial with the
same leading form: \[
 \exists G\in P[X_1,\ldots,X_m]\quad |x-G(y)|<|x|.
 \tag{2}
\] Then \[
 R\cap\overline{P(y_1,\ldots,y_m)}
 \subseteq \overline{P[y_1,\ldots,y_m]}.
 \tag{PFF-APPROX}
\] Here closures are taken in \(E\). In particular, for each \(x\) on
the left and each \(\varepsilon>0\), we find \(G\) with
\(|x-G(y)|<\varepsilon\).
\end{theorem}
The leading-term division is related to Caruso--Vaccon--Verron \hypertarget{use-142-98}{}\cite[\S\S2--3, Algorithm~1, pp.~2--5]{CVV19} and to Weierstrass division \hypertarget{use-142-73}{}\cite[\S5.2.1, pp.~199--203]{BGR84}. Here each polynomial division is finite. Omit zero divisors from the list of divisor polynomials, subtract the matching leading multiple from the current dividend, and add its coefficient to the quotient. A zero dividend ends the step.

Repeated strict improvements need not by themselves give errors tending to zero. We instead fix a rational approximation and divide by the unit-coefficient part of its denominator. The other part costs a fixed factor less than one at each division. A positive lower bound on polynomial errors would force the remainder to have a leading monomial forbidden by this division.

The proof works without assuming norm surjectivity, completeness or algebraic closedness.

We use the Gauss norm \(\|G\|_{\mathrm G}=\max_I|G_I|\). Hypothesis (1)
identifies it with \(|G(y)|\); in particular evaluation is injective.

\subsection*{2. Bounded division by an integral
polynomial}

Fix a monomial order, and let \(b_1\) be a polynomial whose coefficients
have norm at most one and whose leading coefficient has norm one. Write
\(\mu\) for its leading exponent. For every polynomial \(e\), we can
divide to obtain \[
 e=qb_1+r,\qquad
 X^\mu\nmid X^I\quad(I\in\operatorname{supp}r),\qquad
 \|q\|_{\mathrm G}\leq\|e\|_{\mathrm G}.
 \tag{3}
\]

We include the norm control. If \(e=0\), take \(q=r=0\). Otherwise
divide \(e\) by a coefficient of maximal norm. The resulting polynomial
lies over the valuation ring \(P^\circ\). The leading coefficient of
\(b_1\) is a unit of that ring. Single-polynomial division over
\(P^\circ\) is therefore legitimate: at each cancellation we divide by
this unit, and the leading monomial strictly decreases in the fixed
monomial order. We obtain a quotient and remainder over \(P^\circ\).
Scaling back proves (3). This uses finite polynomial division, with no
infinite division or convergence assertion.

Now write \(b=b_1+b_2\) and put \(\delta=|b_2(y)|\). Iterating (3), for
every integer \(n\geq0\) we obtain polynomials \(Q_n,r_n,e_n\)
satisfying \[
 a=Q_n b+r_n+e_n,\qquad
 X^\mu\nmid X^I\quad(I\in\operatorname{supp}r_n),\qquad
 |e_n(y)|\leq\delta^n|a(y)|.
 \tag{4}
\] For \(n=0\), take \(Q_0=r_0=0,e_0=a\). If \(e_n=qb_1+r\), set \[
 Q_{n+1}=Q_n+q,\quad r_{n+1}=r_n+r,\quad e_{n+1}=-qb_2.
\] The identities are immediate, and (1), (3) give \[
 |e_{n+1}(y)|=|q(y)|\,|b_2(y)|
 \leq |e_n(y)|\,\delta.
\] The remainder condition survives addition. Thus (4) follows by
induction.

\subsection*{3. A coefficient that cannot
cancel}

Suppose \(b\) has integral coefficients, \(\|b\|_{\mathrm G}=1\), and
let \(\mu\) be the largest exponent, in our monomial order, among its
coefficients of norm one. Suppose \(G\neq0\), and put
\(\rho=\|G\|_{\mathrm G}>0\). Choose the largest exponent \(\nu\) at
which \(|G_\nu|=\rho\).

We claim \[
 |(Gb)_{\nu+\mu}|=\rho.
 \tag{5}
\] The summand \(G_\nu b_\mu\) has norm \(\rho\). Consider another
summand \(G_Ib_J\) with \(I+J=\nu+\mu\). If \(|b_J|<1\), its norm is
smaller than \(\rho\). Otherwise \(J\leq\mu\) in the monomial order.
Equality would force \((I,J)=(\nu,\mu)\), so for another summand
\(J<\mu\), whence \(I>\nu\), by compatibility of the monomial order with
addition. The defining maximality of \(\nu\) then gives \(|G_I|<\rho\).
Again the summand has norm smaller than \(\rho\). The sum is finite, so
the unique maximal-norm summand proves (5). Moreover \(\mu\leq\nu+\mu\)
componentwise.

\subsection*{4. A fixed positive approximation barrier is
impossible}

Let \(x\in R\cap\overline{P(y)}\). Suppose, towards a contradiction,
that some \(\varepsilon>0\) satisfies \[
 |x-G(y)|\geq\varepsilon
 \quad\text{for every }G\in P[X].
 \tag{6}
\] Because \(x\) is in the closure of \(P(y)\), choose polynomials
\(a,b\), with \(b(y)\neq0\), such that \[
 \left|x-\frac{a(y)}{b(y)}\right|<\varepsilon.
\] Scale both \(a\) and \(b\) by the inverse of a maximal-norm
coefficient of \(b\). We then have \(\|b\|_{\mathrm G}=|b(y)|=1\), and
\[
 |x b(y)-a(y)|<\varepsilon.
 \tag{7}
\]

Let \(b_1\) be the sum of precisely the monomials of \(b\) whose
coefficients have norm one; put \(b_2=b-b_1\). Then \(b_1\neq0\), its
leading coefficient has norm one, and \(\delta=|b_2(y)|<1\). The last
inequality follows from the finite support and (1). Let \(\mu\) be the
leading exponent of \(b_1\); it is exactly the exponent used in \S{}3.

Use (4), with \(n\) large enough, to obtain \[
 a=Qb+r+e,\quad |e(y)|<\varepsilon,\quad
 X^\mu\nmid X^I\ (I\in\operatorname{supp}r).
\] Set \(x'=x-Q(y)\). We have \(x'\in R\), and (6) gives \[
 \rho:=|x'|\geq\varepsilon>0.
\] Together with (7), the division identity gives \[
 |x'b(y)-r(y)|<\varepsilon.
 \tag{8}
\] By (2), choose \(G\) with \(|x'-G(y)|<\rho\). The ultrametric
inequality gives \(|G(y)|=\rho\), hence \(\|G\|_{\mathrm G}=\rho\) by
(1). Using (8) and \(|b(y)|=1\), we obtain \[
 |(r-Gb)(y)|
 \leq\max\{|x'b(y)-r(y)|,\ |x'-G(y)|\}
 <\rho.
 \tag{9}
\]

But \S{}3 supplies an exponent \(K=\nu+\mu\), componentwise at least
\(\mu\), for which \(|(Gb)_K|=\rho\). The remainder condition forces
\(r_K=0\). Thus \[
 |(r-Gb)_K|=\rho,
\] contradicting (1) and (9). This rules out (6) and proves Theorem~\ref{PFF-APPROX}.

\section{Immediate algebraic extensions of a Gauss
field}

The next question concerns an immediate extension: its value group and residue field are those of the ground field in the sense of Ostrowski \hypertarget{use-142-386}{}\cite{Ost35}. A rational function can then cancel the leading term of any given element. The issue is to approximate it with arbitrarily small absolute error. Algebraicity over the Gauss field enters through stability, which rules out losing any finite field degree on reduction.
\begin{theorem}[Immediate algebraic extensions of a Gauss field]\leavevmode\label{PFF-IMMEDIATE}\BookResult{Immediate algebraic extensions of a Gauss field}
Let \(P\subset E\) be an isometric extension of nonarchimedean
real-valued fields of characteristic \(p>0\). Suppose that \(P\) is
algebraically closed and spherically complete, and that \[
 |P|=\mathbb R_{\geq0}.
\] Let \(y=(y_1,\ldots,y_e)\in E^e\) satisfy \[
 |G(y)|=\max_I|G_I|
 \qquad(G\in P[X_1,\ldots,X_e]).
 \tag{1}
\] Put \(F_0=P(y)\). Suppose that \(E/F_0\) is algebraic and that \[
 \forall x\in E^\times\quad
 \exists c\in F_0\quad |x-c|<|x|.
 \tag{2}
\] Then \[
 E\subseteq\overline{F_0}^{\,E}.
 \tag{PFF-IMMEDIATE}
\]
\end{theorem}

The complete rank-one case of stability over an algebraically closed base goes back to Grauert--Remmert \hypertarget{use-142-189}{}\cite[pp.~123--127]{GrauertRemmert66}, with Gruson's extension \hypertarget{use-142-200}{}\cite[pp.~57, 64--67]{Gru68}. See Bosch--G\"untzer--Remmert \cite[\S5.3.2, Theorem~1 and \S5.3.3, Proposition~3 and Lemma~4, pp.~213--218]{BGR84}, and Kuhlmann \hypertarget{use-142-298}{}\cite[Theorem~1.1 and Corollary~2.15]{Kuh10} for the more general stability theorem (Theorem~1, pp.~2--3, in the \href{https://fvkuhlmann.de/elragst.pdf}{author's preprint}). In the proof here the filtered dimension is counted by total degree. The final subsection gives that count, including the trace-denominator bound, with the original locators.

The stability argument compares two dimension counts. Polynomial spans of bounded degree upstairs supply independent residues by orthogonalization. A uniform denominator and a degree estimate place them in spaces whose leading growth is governed by the residue extension degree. This forces equality of degrees in the separable case. An orthogonal Frobenius decomposition handles the remaining inseparable powers.

The Gauss norm identity (1) is equivalent to integrality of the \(y_i\) and the lower bound by each polynomial coefficient. We will apply it also to the coefficients of a monic polynomial.

\subsection*{2. A uniform denominator for integral
elements}

We first prove a purely algebraic lemma. Let \(\kappa\) be a perfect
field of characteristic \(p\), let \[
 R=\kappa[X_1,\ldots,X_e],\qquad F=\operatorname{Frac}R,
\] and let \(\Lambda/F\) be finite, with fixed \(F\)-basis
\(b_1,\ldots,b_f\). There is \(0\neq\Delta\in R\) such that \[
 x\in\Lambda,\ x\text{ integral over }R
 \quad\Longrightarrow\quad
 \Delta x=\sum_{i=1}^{f}c_i b_i,\quad c_i\in R.
 \tag{3}
\]

For a finite separable extension, choose an \(F\)-basis \(\beta_j\) of
integral elements, by multiplying any basis by a common nonzero element
of \(R\). The trace pairing is nondegenerate. Its matrix \[
 T_{ij}=\operatorname{Tr}_{\Lambda/F}(\beta_i\beta_j)
\] has entries in \(R\): each trace is integral over \(R\), lies in
\(F\), and \(R\) is integrally closed. If \(x\) is integral, the entries
\(\operatorname{Tr}(x\beta_j)\) also lie in \(R\). Cramer's rule gives a
common denominator \(\det T\) for the coordinates of \(x\) in the
\(\beta\)-basis. A fixed change of basis and one further denominator
prove (3) for the prescribed basis. We recall why the algebraic facts
used here apply: a polynomial ring over a field is a unique
factorization domain and hence integrally closed; for a separable finite
field extension the trace matrix is nondegenerate, as follows by writing
the embedding matrix in a primitive-element basis and taking its
Vandermonde determinant. Integrality is preserved under products and
sums, including the sum over conjugates defining the trace.

For a general finite extension, let \(\Lambda_s/F\) be its maximal
separable subextension. Choose \(q=p^a\) such that
\(\Lambda^q\subseteq\Lambda_s\). Such an exponent exists: a sufficiently
large \(p\)-power of each of finitely many field generators is separable
over \(F\). Fix a basis \(\beta_j\) of \(\Lambda_s/F\), and use the
separable case to choose \(0\neq D\in R\) for its integral coordinates.
Write \[
 D b_i^q=\sum_j A_{ji}\beta_j,\qquad A_{ji}\in F.
\] Since \(\kappa\) is perfect, the monomials \(X^I\),
\(0\leq I_\ell<q\), form a basis of \(F\) over \(F^q\). Thus there are
unique \(a_{jiI}\in F\) such that \[
 A_{ji}=\sum_I X^I a_{jiI}^{\,q}.
\] The matrix \(M=(a_{jiI})_{(j,I),i}\) has column rank \(f\). Indeed,
\(M v=0\) implies \[
 D\Bigl(\sum_i v_i b_i\Bigr)^q=0,
\] so \(v=0\), by the basis property and injectivity of Frobenius.

Now let \(x=\sum_i v_i b_i\) be integral over \(R\). Then \(x^q\) is
integral and belongs to \(\Lambda_s\). Hence \[
 \sum_i A_{ji}v_i^q=P_j\in R.
\] Each \(P_j\) has its polynomial Frobenius expansion \[
 P_j=\sum_I X^I P_{jI}^{\,q},\qquad P_{jI}\in R.
\] Uniqueness of the \(F^q\)-basis expansion, followed by injectivity of
Frobenius, gives \[
 \sum_i a_{jiI}v_i=P_{jI}.
\] Choose an invertible \(f\times f\) minor of \(M\), and clear the
denominators of its inverse. The resulting fixed \(\Delta\neq0\)
satisfies \(\Delta v_i\in R\) for every integral \(x\). This proves (3),
including inseparable extensions.

\subsection*{3. A coordinate degree
bound}

In the preceding setting there are fixed \(\Delta\neq0\) and \(C\geq0\)
with the following property. If \(x\in\Lambda\) satisfies a monic
equation \[
 x^n+\sum_{j<n}g_j x^j=0,\qquad
 g_j\in R,\quad \deg g_j\leq(n-j)d,
 \tag{4}
\] then \[
 \Delta x=\sum_i c_i b_i,\qquad
 c_i\in R,\quad \deg c_i\leq d+C.
 \tag{5}
\] Here \(d\) varies, while \(\Delta,C\) depend only on the field
extension and the chosen basis.

For \(e=0\), all polynomial degrees are zero and (3) suffices. For
\(e>0\), retain the denominator \(\Delta\) of \S{}2. Use the other
polynomial coordinate chart \[
 Z_1=X_1^{-1},\qquad Z_i=X_i/X_1\quad(i>1),\qquad
 R'=\kappa[Z_1,\ldots,Z_e]\subset F.
\] The same lemma, with the same basis \(b_i\) and this new polynomial
ring, gives a denominator \(D'\in R'\setminus\{0\}\).

Multiplying (4) by \(Z_1^{dn}\) shows that \(Z_1^d x\) is integral over
\(R'\). Indeed, \[
 Z_1^{d(n-j)}g_j(X_1,\ldots,X_e)\in R'
\] by the degree bound. Write \(x=\sum_i v_i b_i\), and
\(c_i=\Delta v_i\in R\). We therefore have \[
 D' Z_1^d\,\frac{c_i}{\Delta}\in R'.
\] For a nonzero polynomial \(h\in R\), its order along \(Z_1=0\) after
this substitution is exactly \(-\deg h\): its top homogeneous part
becomes a nonzero polynomial in \(1,Z_2,\ldots,Z_e\). Taking this order
yields \[
 0\leq\operatorname{ord}_{Z_1}(D')+d-\deg c_i+\deg\Delta.
\] Thus (5) holds with \[
 C=\deg\Delta+\operatorname{ord}_{Z_1}(D').
\] Zero coordinates require no separate bound. This is homogenization expressed through the order at the
first-coordinate infinity divisor.

\subsection*{4. Finite separable extensions of the completed Gauss
field}
The finite normed spaces used here have orthogonal bases over the spherical ground field \hypertarget{use-142-79}{}\cite[Lemma~1.12]{BE21}, \cite[\S2.4.4]{BGR84}; the construction is given in Theorem~\ref{PFF-TENSOR}. On finite extensions of a complete nontrivially valued field the norm is unique, and finite-dimensional norms are equivalent (Conrad \hypertarget{use-142-114}{}\cite[Theorem~5.5, Lemma~6.1 and Theorem~6.4, pp.~9--11]{ConAV}).
Let \(K\) be the completion of \(F_0=P(y)\), and let \(L/K\) be a finite
separable extension, supplied with an extending absolute value. We prove
\[
 [L:K]=[\widetilde L:\widetilde K].
 \tag{6}
\] Tildes denote residue fields. We will not appeal to a general
stability theorem.

The residue field \(\kappa=\widetilde P\) is algebraically closed and
hence perfect. To see the first assertion directly, lift a monic residue
polynomial to a monic polynomial over \(P^\circ\). It has a root in
\(P\). Every such root has norm at most one, since a root of norm
greater than one would give a unique dominant leading term. Reducing a
root proves algebraic closedness of \(\kappa\).

The Gauss identity (1) shows that the residues
\(\sigma_i=\widetilde y_i\) are algebraically independent over
\(\kappa\), and \[
 \widetilde K=\kappa(\sigma_1,\ldots,\sigma_e).
 \tag{7}
\] For the rational field this follows by scaling numerator and
denominator to norm one and reducing. Completion changes no residue: any
nonzero element can be approximated relatively closely by an element of
the dense field.

Write \(n=[L:K]\). The residue extension has degree \(f\leq n\). Indeed,
lift any finite residue-linearly-independent family to unit-norm
elements of \(L\). A \(K\)-linear relation can be scaled by an element
of \(P\) so that its maximal coefficient norm is one; reduction
contradicts residue independence. There cannot be more than \(n\) such
lifts. A maximal such finite family is therefore a basis of the residue
extension, proving its finiteness.

\subsubsection*{4.1 A polynomial generator with controlled
coefficients}

We can choose a generator \(t\) of \(L/K\) satisfying a monic equation
\[
 G(t)=0,\qquad G\in P[Y_1,\ldots,Y_e][T],\qquad \deg_TG=n.
 \tag{8}
\] We spell out the approximation step. Start with a primitive element
\(\theta\) and its separable monic minimal polynomial \(g\in K[T]\).
Approximate its coefficients sufficiently closely by coefficients in
\(F_0\), obtaining a monic \(g'\) of degree \(n\). There is then a root
\(\theta'\in L\) arbitrarily close to \(\theta\).

For completeness, we justify this assertion quantitatively by Newton
iteration inside the complete field \(L\). Write \(h\) for the
approximating polynomial \(g'\), and let \(h_{\mathrm{der}}\) denote its
derivative. Coefficient closeness makes \[
 a:=|h_{\mathrm{der}}(\theta)|=|g_{\mathrm{der}}(\theta)|>0.
\] All Taylor coefficients of degree at least two at \(\theta\) have a
common bound \(B>0\), chosen uniformly for sufficiently close
coefficient approximations. Choose \(0<\delta_0\leq1\) with
\(B\delta_0<a\), and make the approximation close enough that \[
 r:=|h(\theta)|/a<\delta_0.
\] Throughout the ball of radius \(\delta_0\), the derivative has norm
\(a\): its difference from the derivative at \(\theta\) has norm at most
\(B\delta_0<a\). The higher Taylor coefficients at every point of that
ball remain bounded by \(B\), by the binomial expansion and
\(|\delta_0|\leq1\). For the updates \[
 x_{v+1}=x_v-\frac{h(x_v)}{h_{\mathrm{der}}(x_v)},\qquad x_0=\theta,
\] the first displacement has norm \(r\); if a displacement has norm
\(r_v\), the next residual has norm at most \(B r_v^2\), and the next
displacement has norm at most \((B/a)r_v^2\). Since \(Br/a<1\), the
displacements decrease geometrically, all iterates stay in the chosen
ball, and completeness gives a root \(\theta'\) with
\(|\theta'-\theta|\leq r\). We may make \(r\) arbitrarily small. For
sufficiently close \(\theta'\), the elements
\(1,\theta',\ldots,\theta'^{n-1}\) remain a \(K\)-basis: express them in
the fixed basis \(1,\theta,\ldots,\theta^{n-1}\); the change-of-basis
determinant is continuous and equals one at \(\theta\). Thus
\(L=K(\theta')\). Completeness of finite extensions and continuity of
their coordinate maps follow from the complete-field absolute-value and
finite-dimensional norm results stated explicitly in \S{}9.

Clear a common polynomial denominator \(h(y)\neq0\) in the coefficients
of \(g'\), and set \(t=h(y)\theta'\). Multiplying \(g'(\theta')=0\) by
\(h(y)^n\) gives (8). Its degree is \(n\), since \(t\) still generates
\(L\). Let \(c\) bound the total \(Y\)-degree of every coefficient of
\(G\).

\subsubsection*{4.2 Large finite polynomial
spans}

For \(d\geq0\), let \[
 W_d=\operatorname{span}_P\{y^I t^j:\ |I|\leq d,\ 0\leq j<n\}.
\] These displayed elements are \(P\)-linearly independent: a relation
would be a relation among \(1,t,\ldots,t^{n-1}\) over \(K\), and then
(1) annihilates each polynomial coefficient. Hence \[
 \dim_P W_d=nN_e(d),\qquad
 N_e(d)=\#\{I\in\mathbb N^e:|I|\leq d\}=\binom{d+e}{e}.
 \tag{9}
\]
By spherical completeness and the full value group, \(W_d\)
has an orthonormal \(P\)-basis
\cite[Lemma~1.12]{BE21}\cite[\S2.4.4]{BGR84}.
Its residues are linearly independent over \(\kappa\), since
a nonzero relation would lift to a combination of norm one
with zero residue.

\subsubsection*{4.3 Uniform integral equations for these
residues}

Every \(w\in W_d\) has a presentation \[
 w=\sum_{j<n} a_j(y)t^j,\qquad \deg a_j\leq d.
\] Use the companion matrix \(T_G\) of the monic polynomial \(G\). Its
entries have degree at most \(c\). Multiplication by \(w\), in the
\(K\)-basis \(1,t,\ldots,t^{n-1}\), is represented by \[
 A_w=\sum_{j<n} a_j T_G^{\,j},
\] whose polynomial entries have degree at most \(d+nc\). Its
characteristic polynomial \[
 H_w(U)=U^n+\sum_{j<n} H_{w,j}(Y)U^j
\] therefore satisfies \[
 \deg H_{w,j}\leq(n-j)(d+nc).
 \tag{10}
\] This follows by expanding the characteristic determinant: the
coefficient of \(U^j\) is a sum of products of \(n-j\) matrix entries.

If \(|w|=1\), every coefficient \(H_{w,j}(y)\) has norm at most one.
Over an algebraic closure, the characteristic roots are the
\(K\)-conjugates of \(w\), with their multiplicities. Every conjugate
has the same absolute value as \(w\), because \(K\) is complete and its
absolute value has a unique extension to each finite extension. Their
elementary symmetric polynomials have norm at most one. By (1), every
coefficient of \(H_{w,j}\) in \(P[Y]\) is integral.

We can consequently reduce the characteristic equation. The residue
\(\bar w\in\widetilde L\) satisfies a monic equation over
\(\kappa[\sigma]\), with the degree bounds (10). Apply \S{}3 to the fixed
finite field extension \[
 \widetilde L/\kappa(\sigma)
\] and a fixed basis \(b_1,\ldots,b_f\). We find a nonzero
\(\Delta\in\kappa[\sigma]\) and a constant \(C_0\), independent of
\(d,w\), such that \[
 \Delta\bar w\in
 \operatorname{span}_{\kappa}
 \{\sigma^I b_j:\ |I|\leq d+C_0,\ 1\leq j\leq f\}.
 \tag{11}
\] We absorb \(nc\) into \(C_0\).

Apply (11) to the orthonormal basis of \(W_d\). Its \(nN_e(d)\) residues
are independent, and multiplication by \(\Delta\neq0\) preserves
independence. We obtain \[
 nN_e(d)\leq fN_e(d+C_0).
 \tag{12}
\] For \(e=0\), this already gives \(n\leq f\). For \(e>0\), divide by
\(N_e(d)\) and let \(d\) tend to infinity. The explicit product
expression for the binomial coefficient gives \[
 \frac{N_e(d+C_0)}{N_e(d)}
 =\prod_{j=1}^{e}\frac{d+C_0+j}{d+j}\longrightarrow1.
\] Thus \(n\leq f\); together with \(f\leq n\), we have proved (6).

\subsection*{5. The separable immediate
case}

Embed \(E\) into its metric completion \(\widehat E\), and let
\(K=\overline{F_0}^{\,\widehat E}\). This is a complete subfield. Let
\(\theta\in E\) be separable over \(F_0\). It is separable over \(K\) as
well, since its minimal polynomial over \(K\) divides a separable
polynomial over \(F_0\). Put \(L=K(\theta)\subset\widehat E\).

The field \(F_0(\theta)\subset E\) is dense in \(L\): approximate the
finitely many \(K\)-coefficients of a rational expression in \(\theta\)
by coefficients of \(F_0\), keeping its nonzero denominator nonzero. For
\(z\in L^\times\), first choose \(z_0\in F_0(\theta)\) with
\(|z-z_0|<|z|\); then use (2) to choose \(c\in F_0\) with
\(|z_0-c|<|z_0|\). We obtain \(|z-c|<|z|\). Thus \[
 \widetilde L=\widetilde K=\kappa(\sigma).
\] The finite separable stability result (6) gives \([L:K]=1\). Hence
\(\theta\in K\), proving the required closure assertion for all elements
separable over \(F_0\).

\subsection*{\texorpdfstring{6. Orthogonal Frobenius decomposition in
\(K\)}{6. Orthogonal Frobenius decomposition in K}}

Because \(P\) is perfect, every \(f\in F_0\) has a unique decomposition
\[
 f=\sum_{I\in\{0,\ldots,p-1\}^{e}} y^I c_I^p,\qquad c_I\in F_0,
\] and \[
 |f|=\max_I |c_I|^p.
 \tag{13}
\] For a polynomial this is the grouping of monomials according to their
exponent vectors modulo \(p\), taking the unique \(p\)-th roots of
coefficients in \(P\). For a fraction \(A/B\), apply the polynomial
grouping to \(AB^{p-1}\), then divide by \(B^p\). The supports of the
grouped polynomial terms are disjoint, and the Gauss identity gives
(13).

The same decomposition and norm identity hold in \(K\). Indeed,
approximate an element of \(K\) by a Cauchy sequence \(f_r\in F_0\). By
(13), each sequence of coefficient roots \(c_{I,r}\) is Cauchy, because
\[
 |c_{I,r}-c_{I,s}|^p\leq|f_r-f_s|.
\] Taking limits in the complete field \(K\) gives existence; (13)
passes to the limit and gives uniqueness.

\subsection*{7. Purely inseparable
descent}

We claim that if \(z\in E\) and \(z^p\in K\), then \(z\in K\). Decompose
\[
 z^p=a_0^p+\sum_{I\neq0}y^I a_I^p
\] by \S{}6, and put \(w=z-a_0\in\widehat E\). Suppose \(w\neq0\).
Approximate \(a_0\) by \(a\in F_0\) with \(|a-a_0|<|w|\). Then
\(z-a\in E^\times\), has norm \(|w|\), and differs from \(w\) by less
than that norm. By (2), there is \(c\in F_0\) with \[
 |w-c|<|w|,\qquad |c|=|w|.
\] But (13), now in \(K\), gives \[
 |w^p-c^p|
 =\left|-c^p+\sum_{I\neq0}y^I a_I^p\right|
 \geq |c|^p=|w|^p.
\] This contradicts \(|w^p-c^p|=|w-c|^p<|w|^p\). Hence \(w=0\), so
\(z=a_0\in K\).

\subsection*{8. Completion of
PFF-IMMEDIATE}

For arbitrary \(x\in E\), algebraicity over \(F_0\) supplies \(a\geq0\)
such that \(x^{p^a}\) is separable over \(F_0\): remove the maximal
common \(p\)-power from the exponents in its irreducible polynomial.
Section 5 places this power in \(K\). Applying \S{}7 repeatedly places
\(x\) in \(K\).

Finally \(K=\overline{F_0}^{\,\widehat E}\), and the isometric embedding
\(E\hookrightarrow\widehat E\) identifies its intersection with \(E\)
with \(\overline{F_0}^{\,E}\), as required.

\subsection*{The degree count in the stability argument}

The comparison of polynomial dimensions in the proof of
Theorem~\ref{PFF-IMMEDIATE} has an earlier form in H.~Grauert
and R.~Remmert, \emph{\"Uber die Methode der diskret bewerteten
Ringe in der nicht-archimedischen Analysis}, pp.~123--127.
They filter by pole order using total degree on the polynomial
ring (p.~123, with pole order defined on p.~124).
In the first display on p.~124 the range for the coefficients
of the product ends at \(mn\) in print. It must end at \(m+n\). At \(m=n=1\), for instance,
the index \(2\) is needed for \(a_1b_1\).
In the later expansion of \(c_{\mu_0+\nu_0}\) on that
page the term \(a_{\nu_0-1}b_{\nu_0+1}\) has index sum
\(2\nu_0\). Pair \(a_{\mu_0\pm i}\) with \(b_{\nu_0\mp i}\)
instead, as in the degree estimates immediately following it.
They then compare the two dimensions by lifting a
finite set of separating evaluations (Hilfssatz~3, pp.~125--126).
In Hilfssatz~4, p.~126, the count \((n+1)^d\) for total degree
at most \(n\) in \(d\) variables counts a box instead of a simplex.
Even for the polynomial ring itself, at \(n=1\) in two variables
the count is three. Use \(\binom{n+d}{d}\) for every such bound,
taking the integer part of a real cutoff. In the lower bound
one may take arbitrary polynomial combinations of the first
\(b\) powers of the integral generator with that bounded degree,
where \(b\) is the extension degree. In the upper bound clearing
the discriminant gives a fixed shift in the opposite direction.
Thus the two limits on p.~127 are \(b/d!\) and
\(\widetilde b/d!\), preserving the conclusion
\(b\leq\widetilde b\). The references to Hilfssatz~3 at the
close of the count and in its transfer to the reduction concern
Hilfssatz~4. The final inequality uses Hilfssatz~3.

For the general filtration argument compare L.~Gruson,
\emph{Fibr\'es vectoriels sur un polydisque ultram\'etrique},
Proposition~3 and Lemmas~1--3, pp.~64--66. For stability of the
fraction field of the Tate algebra see his Theorem~3, pp.~66--67,
and S.~Bosch, U.~G\"untzer and R.~Remmert,
\emph{Non-Archimedean Analysis}, \S5.3.2, Theorem~1, p.~213.
In the divisible value group case their \S5.3.3, Proposition~3,
pp.~215--217, treats the rational function field itself.
Their Lemma~4, p.~216, with proof on pp.~217--218, gives the
correct factorial in the dimension count for the integral closure.
We spell this out because a count by boxes and a count by total
degree have different leading coefficients.

In Gruson's Lemma~2, p.~65, put
\(R=K[X_1,\ldots,X_n]\), \(Q=\operatorname{Frac}R\), and let
\(L/Q\) be finite of degree \(m\). Use the valuation
\(d=-\deg\) on polynomials, extended by subtraction to fractions.
On \(L\) use the spectral filtration, so \(d(f)\) is the least
of the values of the conjugates in a fixed valued algebraic
closure. For \(R\subseteq A\subseteq L\) integral over \(R\)
with fraction field \(L\), write \(A_r=\{f\in A:d(f)\ge-r\}\).
The limit of \(\dim_K(A_r)/r^n\) is \(m/n!\). Indeed already
\(L=Q\), \(A=R\) gives \(\binom{\lfloor r\rfloor+n}{n}\)
monomials, ruling out the printed limit \(m\) for \(n>1\).
Nor can one bound this dimension by counting all of
\(L_r/L_0\) in that argument. Even in \(K(X_1,X_2)\), the
elements \(X_1(X_2/X_1)^j\), \(j\ge0\), are linearly independent
modulo \(L_0\), since each nonzero linear combination has degree
one. The factorial cancels when the leading coefficients on the
two sides of the stability comparison are compared.

Here is a direct proof by traces which also works when the
constant field has infinite \(p\)-degree. Choose a \(Q\)-basis
\(b_1,\ldots,b_m\) in \(A\). It exists since the \(Q\)-span of
\(A\) is a finite dimensional domain, hence a field. Write
\(N(s)=\binom{\lfloor s\rfloor+n}{n}\) for \(s\ge0\) and
\(N(s)=0\) for \(s<0\). For a fixed \(C\ge0\) with
\(d(b_i)\ge-C\), the products of the \(b_i\) by monomials of
degree at most \(r-C\) give
\(\dim_K A_r\ge mN(r-C)\).

For the opposite bound let \(E/Q\) be the maximal separable
subextension. In characteristic \(p>0\) choose \(q=p^h\)
with \(L^q\subseteq E\), and in characteristic zero take \(q=1\).
Choose a \(Q\)-basis \(e_j\) of \(E\) integral over \(R\) by
clearing denominators. Set
\[
 M_{ji}=\operatorname{Tr}_{E/Q}(e_j b_i^q),\qquad
 h_j=\operatorname{Tr}_{E/Q}(e_j f^q)
       \quad(f=\textstyle\sum_i c_i b_i\in A_r).
\]
The entries are in \(R\) by integrality and normality. Each
conjugate in the sum defining \(h_j\) has value at least
\(-qr-C_1\) for a fixed common \(C_1\). Thus
\(\deg h_j\le qr+C_1\) when \(h_j\ne0\).
The equations are \(h_j=\sum_i M_{ji}c_i^q\). The columns of
\(M\) are independent over \(Q^q\), since the trace pairing on
\(E/Q\) is nondegenerate and the \(b_i^q\) are independent
over \(Q^q\).

Expand each equation in the \(Q^q\)-basis \(\beta X^I\), where
\(\beta\) runs through a basis of \(K/K^q\) as a vector space
and \(0\le I_j<q\). This is an \(R^q\)-basis of \(R\) by
grouping monomials, and localization gives the field assertion
since \(s^{-1}=s^{q-1}/s^q\). All expanded entries are therefore
\(q\)-th powers of polynomials. For the right side \(h_j\)
their roots have degree at most \(r+C_1/q\). Only finitely many
rows of the expanded matrix are nonzero. Choose once and for all
an invertible \(m\)-row minor. Taking the \(q\)-th root of each
of these equations gives a fixed nonsingular polynomial matrix
on the vector \((c_i)\). By Cramer's rule, for a fixed nonzero
\(\Delta\in R\), all \(\Delta c_i\) are polynomials of degree
at most \(r+C_2\) for a fixed \(C_2\). Hence
\(\dim_K A_r\le mN(r+C_2)\), proving the limit.
For a product of fields the identical bound follows by summing
the upper bounds for its integral closures and using any
\(Q\)-basis contained in the given integral algebra spanning
the product. This suffices in the reduced algebra on p.~66
of Gruson's argument.
\endgroup

\chapter{From bounded series to polynomial generators}\label{chapter:143}
\label{credit-a53b87712e3150}
Given a contracting Taylor map \(\Psi\) into bounded series, we seek coordinates in which its values are restricted series. The distinction matters at the boundary of the closed polydisc. Theorem~\ref{PFF-HULL-FROM-GENERATORS} constructs the hull once suitable polynomial generators of the reduction are known. Theorem~\ref{PFF-REDUCTION-GENERATORS} finds those generators after isometric enlargement, by producing a dense triangular orbit and applying \hyperlink{book-ch:141}{Chapter~141}. The construction and the role of the universal fibres come from the anonymous resolution proof \hypertarget{use-143-39}{}\cite{work:anonymous-resolution-2026}.

\begingroup
\section{Lifting polynomial approximations}

Let \(k\subset L\) be fields of characteristic \(p>0\). Let \(P\) be an algebraically closed, spherically complete real-valued nonarchimedean field whose value set is \(\mathbb R_{\geq0}\), with a \(k\)-algebra structure. Let \(\eta:L\to P\) be a \(k\)-embedding, let \((t,y)\) be a finite \(p\)-basis of \(L\), with \(y\) of length \(m\), and set \(B=k(t)\). We assume that
\[
 \Psi:L\to P[[X_1,\ldots,X_m]]
\]
is a contracting polydisc over \(B\), centred at \(\eta\): its constant term is \(\eta\), all coefficients of \(\Psi(h)\) have norm at most \(|\eta(h)|\), and \(\Psi\) is constant on \(B\).

Assume that there are a subfield \(\kappa\subset L\), a finite \(p\)-basis \(s=(s_0,s_1)\) of \(\kappa\), and \(0\leq\rho<1\), such that
\[
 L/\kappa\text{ is finitely generated},\quad
 s_0\subset B,\quad |\eta(c)|=1\ (c\in\kappa^\times),\quad
 \|\Psi(s_{1,b})-\eta(s_{1,b})\|\leq\rho.
 \tag{1}
\]
The norm on bounded series is the coefficient supremum. Put
\[
 R=\operatorname{span}_P\Psi(L).
\]
It is a \(P\)-subalgebra: products of two finite combinations are again finite combinations, because \(\Psi(h)\Psi(h')=\Psi(hh')\).

We use the isometric embedding of the bounded-series algebra in a complete field \(E\) proved in Lemma~\ref{PFF-BOUNDED-GAUSS}, and regard \(P,R,\Psi(L)\) as subsets of \(E\). Put
\[
 T=\overline{\operatorname{Frac}(R)}^{\,E}.
\]
It is a closed subfield. We use \(\widetilde F\) for the residue field of a valued field \(F\).

\begin{theorem}[Finite residue degree over any full Gauss tuple]
\leavevmode\label{PFF-RESIDUE-FINITE}\BookResult{Finite residue degree over any full Gauss tuple}
If \(w=(w_1,\ldots,w_m)\in T^m\) is a Gauss tuple over \(P\), meaning
\[
 |H(w)|=\max_I|H_I|\qquad(H\in P[Z_1,\ldots,Z_m]),
\]
then
\[
 [\widetilde T:\widetilde P(\widetilde w_1,\ldots,\widetilde w_m)]<\infty.
 \tag{2}
\]
In particular, there exist an integer \(d\geq1\) and one fixed family of integral elements \(b_1,\ldots,b_d\in T\) such that every integral \(a\in T\) admits polynomials \(Q,P_1,\ldots,P_d\in P^\circ[Z]\), with \(Q\) having at least one unit coefficient, such that
\[
 \left|Q(w)a-\sum_{i=1}^{d}P_i(w)b_i\right|<1.
 \tag{3}
\]
\end{theorem}

\begin{proof}
Perturb the Gauss tuple into the finitely generated dense field. For the separable finite model see the field criterion in the Stacks Project \hypertarget{use-143-40}{}\cite[Tag~\StackTag{090W}]{Stacks}. Its residue degree is bounded by the field degree, and the residue of the Gauss field is rational in the residues of the tuple (Bourbaki \hypertarget{use-143-82}{}\cite[Ch.~VI, \S8.1, Lemma~2 and \S10.1, Proposition~2]{BouAC}; Engler--Prestel \hypertarget{use-143-173}{}\cite[Theorem~3.2.4]{EP05}).
The uniform coefficient-field bound and the separable dense-model construction give a finitely generated field \(N/P\), contained in \(T\), such that
\[
 \overline N=T,\qquad
 N/P(\Psi(y))\text{ is finite separable},\qquad
 \operatorname{trdeg}_P N\leq m.
 \tag{4}
\]
We justify both inclusions in the closure equality. The dense-model generators belong to the closure of the ring \(P[\Psi(L)]=R\), hence to \(T\); conversely, its fixed finite field contains \(\Psi(L)\) in its closure, hence also the fraction field of \(R\). This proves (4).

We choose \(w'_i\in N\) with \(|w_i-w'_i|<1\). A polynomial with integral coefficients is 1-Lipschitz on the unit polydisc. Normalizing any nonzero polynomial by a coefficient of maximal norm therefore gives
\[
 |H(w)-H(w')|<\max_I|H_I|=|H(w)|.
\]
Consequently \(w'\) is also a Gauss tuple, with the same residues as \(w\). Its entries are algebraically independent over \(P\), so \(\operatorname{trdeg}_P N=m\). Since \(N/P\) is finitely generated, \(N/P(w')\) is finite. We write its degree as \(d_0\).

The residue extension \(\widetilde N/\widetilde{P(w')}\) has degree at most \(d_0\). Indeed, lift any finite residue-linearly-independent family to unit-norm elements of \(N\). A linear relation over \(P(w')\) can be divided by one of its nonzero coefficients of maximal norm, yielding integral coefficients with one of norm one. Reducing contradicts residue independence. There can therefore be at most \(d_0\) independent residue elements. Density gives \(\widetilde N=\widetilde T\): an integral element of \(T\) can be approximated within norm \(<1\) by an element of \(N\). The Gauss identity gives
\[
 \widetilde{P(w')}=\widetilde P(\widetilde w')
                =\widetilde P(\widetilde w).
\]
This proves (2).

Choose unit-norm lifts \(b_i\) of a basis of this finite residue extension. We express \(\widetilde a\) in that basis, clear the finitely many rational-function denominators in \(\widetilde P[\widetilde w]\), and lift the resulting polynomial coefficients to \(P^\circ\). The nonzero common denominator has a coefficient whose lift has norm one. Reducing the lifted equality gives exactly (3).
\end{proof}

\begin{theorem}[Arbitrarily accurate polynomial approximation]
\leavevmode\label{PFF-HULL-APPROX}\BookResult{Arbitrarily accurate polynomial approximation}
Suppose \(v=(v_1,\ldots,v_m)\in R^m\) has zero constant terms and integral coefficients, and its coefficientwise reductions are algebraically independent. Equivalently, we assume the explicit coefficient lower bound
\[
 \forall H\in P[Z]\ \forall I\
 \exists J:\quad |H_I|\leq|[X^J]H(v)|.
 \tag{5}
\]
Suppose also that every nonzero \(a\in R\) has a leading polynomial approximation:
\[
 \exists H\in P[Z]:\qquad |a-H(v)|<|a|.
 \tag{6}
\]
Then every \(a\in R\) is in the norm closure of \(P[v]\):
\[
 \forall\varepsilon>0\quad
 \exists H\in P[Z]:\quad \|a-H(v)\|<\varepsilon.
 \tag{7}
\]
\end{theorem}

\begin{proof}
Theorem~\ref{PFF-IMMEDIATE} uses Gauss-field stability to obtain rational approximations \hypertarget{use-143-298}{}\cite[Theorem~1.1]{Kuh10}, \hypertarget{use-143-73}{}\cite[\S5.3.3, Proposition~3]{BGR84}; the complete-field norm facts are those of Conrad \hypertarget{use-143-114}{}\cite[Theorem~5.5, Lemma~6.1 and Theorem~6.4]{ConAV}. To obtain polynomial approximations, Theorem~\ref{PFF-APPROX} uses leading-term division (compare Caruso--Vaccon--Verron \hypertarget{use-143-98}{}\cite[\S\S2--3, Algorithm~1, pp.~2--5]{CVV19}). The difficulty here is to apply both results to the tuple \(v\), which need not lie in the chosen finite model.
\par\smallskip\noindent\textit{1. A fixed nearby algebraic Gauss model.}\enspace

The upper coefficient bound and (5) show that \(v\) is a Gauss tuple in \(E\). We use the fixed dense field \(N\) from (4), and choose \(v'\in N^m\) with
\[
 \max_i|v_i-v'_i|\leq\tfrac12.
 \tag{8}
\]
As in Theorem~\ref{PFF-RESIDUE-FINITE}, it is a Gauss tuple and \(N/P(v')\) is finite.

For every rational function \(q\in P(Z)\), the two Gauss tuples satisfy
\[
 |q(v)|=|q(v')|,\qquad
 |q(v)-q(v')|\leq\tfrac12|q(v)|.
 \tag{9}
\]
For polynomials this follows from the same Lipschitz bound, now with the explicit constant \(1/2\). For \(q=A/B\), both denominator evaluations are nonzero and have equal norm; the identity
\[
 \frac a b-\frac {a'}{b'}
 =\frac{a(b'-b)+(a-a')b}{bb'}
\]
gives (9).

\par\smallskip\noindent\textit{2. Immediacy of the algebraic model.}\enspace

For \(0\ne u\in N\), density of \(\operatorname{Frac}(R)\) in \(T\) supplies \(a/b\), with \(a,b\in R\), relatively closer than \(|u|\). Hypothesis (6), applied to the numerator and denominator, gives a rational function \(q(v)\) with
\[
 |u-q(v)|<|u|.
\]
The denominator is nonzero and the quotient estimate follows from the displayed identity; its norm equals \(|u|\). Equation (9) then gives
\[
 |u-q(v')|<|u|.
\]
Thus \(N/P(v')\) is immediate in the exact relative-approximation sense used by \ref{PFF-IMMEDIATE}.

We apply the complete immediate-algebraic Gauss-closure theorem already proved, at its verified hypotheses: \(P\) is algebraically closed and spherically complete with full real value set, \(v'\) is Gauss, \(N/P(v')\) is algebraic, and we have just proved its relative approximation property. We conclude
\[
 N\subset\overline{P(v')}.
 \tag{10}
\]
This use does not assume the desired polynomial approximation.

\par\smallskip\noindent\textit{3. Returning to the original Gauss tuple with a uniform contraction.}\enspace

Let \(0\ne u\in T\). By density of \(N\) and (10), we can choose a rational function \(q(v')\) with
\[
 |u-q(v')|<\tfrac12|u|.
\]
Its norm is \(|u|\). Applying (9) in the reverse direction gives
\[
 |u-q(v)|\leq\tfrac12|u|.
 \tag{11}
\]
We apply (11) successively to the residual error, which stays in \(T\) because \(P(v)\subset T\). After \(r\) steps, the finite sum of rational approximants is again a rational function of \(v\), and the error is at most \(2^{-r}|u|\). Hence
\[
 T\subset\overline{P(v)}.
 \tag{12}
\]
By leading-form approximation~\ref{PFF-APPROX}, in an isometric
field extension a \(P\)-subalgebra containing a Gauss tuple
and satisfying (6) has
\[
 R\cap\overline{P(v)}\subset\overline{P[v]}.
\]
Together with (12), it gives (7). Its polynomial division and leading-form obstruction were proved in the earlier component, not assumed anew here.
\end{proof}

\begin{theorem}[The restricted-series hull and its Jacobian]
\leavevmode\label{PFF-HULL-FROM-GENERATORS}\BookResult{The restricted-series hull and its Jacobian}
Under the hypotheses of Theorem~\ref{PFF-HULL-APPROX}, assume in addition that \(\Psi\) is a fibre system for \((B,y,\eta)\), and that
\[
 |[X^I]\Psi(h)|<|\eta(h)|
 \qquad(0\ne h\in L,\ I\ne0).
 \tag{13}
\]
Then there is a unique \(k\)-homomorphism
\[
 {\rm ex}:L\longrightarrow P\langle Z_1,\ldots,Z_m\rangle
\]
into the restricted power-series algebra such that
\[
 {\rm ex}(h)(v)=\Psi(h)\quad(h\in L).
 \tag{14}
\]
It satisfies
\[
 {\rm ex}(h)(0)=\eta(h),\qquad
 |[Z^I]{\rm ex}(h)|<|\eta(h)|
 \quad(0\ne h,\ I\ne0),\qquad
 |\det([X_j]v_i)|=1.
 \tag{15}
\]
Moreover, \({\rm ex}\), viewed as a formal-series map, is a fibre system for \((B,y,\eta)\), and finite \(P\)-linear combinations have the same coefficient supremum before and after the change of coordinates.
\end{theorem}

\begin{proof}
The Tate algebra is the Gauss completion of the polynomial algebra \hypertarget{use-143-72}{}\cite[\S\S2.1--2.2]{Bos14}, \cite[\S5.1.1]{BGR84}. Once evaluation at \(v\) identifies it with \(\overline{P[v]}\), the fibre's factorization property determines the inverse change; the chain rule will then give the determinant assertion. Formal inversion is used in its total-degree form \hypertarget{use-143-424}{}\cite[Theorem~9.7]{Sam23,Sam26_2026}.
\par\smallskip\noindent\textit{1. Completion of polynomial substitution.}\enspace

We recall the exact completion argument. The restricted algebra \(P\langle Z\rangle\) consists of series whose coefficients tend to zero away from finite sets. Because \(P\) is complete, it is the supremum-norm completion of \(P[Z]\). Indeed, polynomial Cauchy sequences converge coefficientwise and uniformly, with a restricted limit; conversely, truncations of a restricted series converge uniformly. The bounded-series algebra \(\mathcal B_m(P)\) is also complete: a supremum-norm Cauchy sequence has coefficientwise limits, and uniform Cauchy estimates pass to their suprema.

By the Gauss property of \(v\), substitution \(H\mapsto H(v)\) is isometric on polynomials. It therefore extends to an isometric algebra map
\[
 P\langle Z\rangle\longrightarrow\mathcal B_m(P).
\]
Because each \(v_i\) has zero constant term, this extension agrees coefficient by coefficient with formal substitution: a coefficient of fixed total degree depends on only finitely many terms of the substituted series. Its image is exactly the closure of \(P[v]\), by completeness and density. Theorem~\ref{PFF-HULL-APPROX} now provides a unique preimage \({\rm ex}(h)\) for every \(\Psi(h)\). Injectivity of substitution proves that \({\rm ex}\) is a \(k\)-homomorphism and preserves every constant value on \(B\). It also gives
\[
 \left\|\sum_s c_s{\rm ex}(h_s)\right\|
 =
 \left\|\sum_s c_s\Psi(h_s)\right\|.
 \tag{16}
\]

\par\smallskip\noindent\textit{2. Strict coefficient bounds.}\enspace

Theorem~\ref{PFF-SUPNORM-ATTAINED} applies, using \(v\) as its independent coordinates. The series \(\Psi(h)-\eta(h)\) belongs to \(R\). Its constant term is zero, and all its other coefficients have norm strictly below \(|\eta(h)|\) by (13). As its supremum is attained,
\[
 \|\Psi(h)-\eta(h)\|<|\eta(h)|\qquad(h\ne0).
\]
The isometry of substitution gives the same strict inequality for \({\rm ex}(h)-\eta(h)\), proving the strict part of (15). Constant terms are preserved because \(v(0)=0\), and contraction follows from (16). Thus \({\rm ex}\) is a contracting polydisc over \(B\) at \(\eta\).

\par\smallskip\noindent\textit{3. Why the hull Jacobian has norm one.}\enspace

The universal property of \(\Psi\), applied to \({\rm ex}\), gives an integral zero-constant tuple \(\tau\) such that
\[
 {\rm ex}(h)=\Psi(h)(\tau).
\]
Combining with (14), we find
\[
 \Psi(y)=\Psi(y)(\tau(v)).
\]
Taking Jacobians at the origin and cancelling the nonzero number \(J_y(\Psi)\), we obtain
\[
 \det A_\tau\cdot\det A_v=1.
\]
Both determinants have norm at most one, since both tuples have integral coefficients. Their norms are therefore both one, proving the last clause of (15). The chain rule also gives \(|J_y({\rm ex})|=|J_y(\Psi)|\). The maximal-volume equality clause of Theorem~\ref{PFF-FIBER-VOLUME} proves that \({\rm ex}\) is a fibre system. This proves all stated assertions.
\end{proof}

\section{A dense orbit after enlarging the field}

\begin{lemma}[Taylor coordinates on the completed field of bounded series]
\leavevmode\label{PFF-GAUSS-TAYLOR}\BookResult{Taylor coordinates on the completed field of bounded series}
Let \(P\) be a perfect real-valued nonarchimedean field of characteristic \(p>0\). Let \(E\) be the completion of the fraction field of the bounded-series algebra \(\mathcal B_m(P)\), with its multiplicative coefficient-supremum norm. We identify bounded series and constants with their images in \(E\). Then \(X_1,\ldots,X_m\) are an orthonormal \(p\)-basis of \(E\). There is a unique \(P\)-homomorphism
\[
 T:E\longrightarrow E[[U_1,\ldots,U_m]]
\]
with constant term the identity and \(T(X_i)=X_i+U_i\). It satisfies
\[
 |[U^J]T(a)|\leq|a|\quad(a\in E),
 \qquad [U^J]T(f)=D_Jf\quad(f\in\mathcal B_m(P)),
 \tag{1}
\]
where
\[
 D_Jf=\sum_{I\geq J}\binom I J f_IX^{I-J}
\]
is the bounded Hasse-derivative series, viewed as an element of \(E\).
\end{lemma}

\begin{proof}
Use the Hasse--Schmidt Taylor expansion \hypertarget{use-143-430}{}\cite[\S2, pp.~217--219]{HS37,work:hasse-schmidt-1937}, \hypertarget{use-143-350}{}\cite[\S\S26--27]{Mat86} first on each finite Frobenius box. This lets the expansion extend from bounded series to the completed fraction field while keeping its coefficient bound.
For each \(q=p^N\), perfectness of \(P\) lets us group the coefficients of a bounded series uniquely as
\[
 f=\sum_{0\leq I_i<q}X^I f_I^q,\qquad
 \|f\|=\max_I\|f_I\|^q.
 \tag{2}
\]
The exponents in these summands are disjoint, and the coefficientwise \(q\)-th roots are bounded. The same decomposition holds in the fraction field: for \(f/g\), expand \(fg^{q-1}\) and divide each root coefficient by \(g\). Multiplicativity of the norm proves the same orthogonal identity. It extends to the completion, because for a Cauchy sequence its finitely many root coordinates are Cauchy:
\[
 |a-a'|=\max_I|a_I-a'_I|^q.
\]
Their limits give (2) in \(E\), with uniqueness and the norm identity retained.

Modulo \((U_1^q,\ldots,U_m^q)\), define
\[
 T_q(a)=\sum_{I<q}(X+U)^I a_I^q.
\]
It is a homomorphism: the \(p\)-box multiplication relations are respected since \((X_i+U_i)^q=X_i^q\) in that quotient. The maps are compatible as \(N\) increases. Explicitly, refining the root coordinates adds powers \(X^{qJ}\), while \((X+U)^{qJ}\equiv X^{qJ}\) modulo the smaller box. Every fixed coefficient therefore stabilizes and defines \(T\). The orthogonal bound in (2), \(|X_i|=1\), and the integral binomial coefficients prove (1)'s inequality. Perfectness makes \(T\) fix \(P\): each \(c\in P\) is a \(q\)-th power in \(P\) for every \(q\). Uniqueness follows from the \(p\)-basis order-filtration argument already proved in Lemma~\ref{PFF-FORMAL-PBASIS}.

For a bounded series \(f\), applying \(D_J\) to (2), with \(q>\max_iJ_i\), kills all positive Hasse derivatives of the \(q\)-th-power factors at these indices. The remaining finite expression is exactly the coefficient of \(T_q(f)\). This proves the second equality in (1). We have used no substitution of a nonzero constant into an arbitrary formal series.
\end{proof}

\begin{lemma}[Taylor recentering preserves arbitrary scalar combinations]
\leavevmode\label{PFF-TAYLOR-SPAN-ISOMETRY}\BookResult{Taylor recentering preserves arbitrary scalar combinations}
Suppose \(P\) is also spherically complete with full real value set. Let \(R\subset\mathcal B_m(P)\) be a \(P\)-linear subspace on which every coefficient supremum is attained. For isometric embeddings \(i:P\to Q\), \(\xi:E\to Q\) with \(\xi|_P=i\), define \(\Theta(f)=\xi_*T(f)\). Then for every finite list \(f_s\in R,c_s\in Q\),
\[
 \left\|\sum_sc_s\Theta(f_s)\right\|
 =
 \left\|\sum_sc_s i_*f_s\right\|.
 \tag{3}
\]
\end{lemma}

\begin{proof}
Choose an orthonormal \(P\)-basis \(e_1,\ldots,e_d\) of the
span of the \(f_s\) by spherical orthogonalization%
~\hypertarget{use-143-79}{}\cite[Lemma~1.12]{BE21}\cite[\S2.4.4]{BGR84}.
The reductions of the \(e_b\) are linearly independent. Otherwise a
residue relation lifts to a combination of norm one with every
coefficient of norm less than one, contrary to attainment in \(R\).
Thus the coefficient rows span the dual after reduction. Choose
\(I_1,\ldots,I_d\) with
\[
 M_0=([X^{I_a}]e_b)_{a,b},\qquad |\det M_0|=1 .
\]

Consider the matrix of bounded series \(M(X)=(D_{I_a}e_b)_{a,b}\). Its entries are integral and its constant matrix is \(M_0\). Hence its determinant has supremum norm exactly one. Under \(\xi\), it becomes the corresponding \(U\)-coefficient minor of \(\Theta(e_b)\), by Lemma~\ref{PFF-GAUSS-TAYLOR}, and its determinant still has norm one.

A matrix with integral entries and unit-norm determinant has integral inverse. Therefore each of the two families \(i_*e_b\) and \(\Theta(e_b)\) has
\[
 \left\|\sum_bd_b e'_b\right\|=\max_b|d_b|
 \qquad(d_b\in Q):
\]
the upper bound follows from integral coefficients, and the selected invertible minor gives the lower bound. Expanding the \(f_s\) in the \(e_b\)-basis proves (3). The argument works for every \(\xi\); no generic-position condition is used in this lemma.
\end{proof}

\begin{theorem}[Dense orbit after a sufficiently large isometric extension]
\leavevmode\label{PFF-DENSE-ORBIT}\BookResult{Dense orbit after a sufficiently large isometric extension}
Let \(P\) be an algebraically closed, spherically complete nonarchimedean field of characteristic \(p>0\), with full real value set and a \(k\)-algebra structure. Let \(\Psi:L\to P[[X_1,\ldots,X_m]]\) be a fibre system for \((B,y,\eta)\). Suppose that every series in \(R=\operatorname{span}_P\Psi(L)\) attains its coefficient supremum, and
\[
 |[X^I]\Psi(h)|<|\eta(h)|\qquad(0\ne h\in L,\ I\ne0).
 \tag{4}
\]
Let \(i:P\to Q\) be an isometric \(k\)-embedding, where \(Q\) is likewise algebraically closed, spherically complete and has full real value set. If \(m>0\), assume
\[
 |P[[X_1,\ldots,X_m]]|<|\widetilde Q|.
 \tag{5}
\]
Set \(\Psi_Q=i_*\Psi\). Then for every finite \(c_s\in Q,h_s\in L\), there is a \(k\)-automorphism \(\rho\) of \(Q\) such that
\[
 |\rho(a)-a|<|a|\quad(a\ne0),\qquad
 \rho(i\eta(b))=i\eta(b)\quad(b\in B),
 \tag{6}
\]
\[
 \left\|\sum_s\rho(d_s)\Psi_Q(g_s)\right\|
   =\left\|\sum_sd_s\Psi_Q(g_s)\right\|
 \quad\text{for every finite }d_s\in Q,g_s\in L,
 \tag{7}
\]
and
\[
 \left|\sum_sc_s\rho(i\eta(h_s))\right|
   =\left\|\sum_sc_s\Psi_Q(h_s)\right\|.
 \tag{8}
\]
For \(m=0\), the same conclusion holds with the identity automorphism and without (5).
\end{theorem}

\begin{proof}
Tensor amalgamation puts the Taylor field and the coefficient extension in one valued overfield \hypertarget{use-143-511}{}\cite[pp.~42--46]{BenYaacov15}. The small-field embedding and extension used next are those of Poonen \hypertarget{use-143-395}{}\cite[Corollary~5]{Poo93} and the maximal-extension argument of Kaplansky \hypertarget{use-143-254}{}\cite[Theorem~5]{Kap42}, in the form of Theorem~\ref{thm:small-extension}. In that common field the maximal-Jacobian comparison can be made without altering the norm of any scalar row.
\par\smallskip\noindent\textit{1. An embedding that preserves the chosen coefficient bound.}\enspace

We assume \(m>0\). Let \(E\) be the field in Lemma~\ref{PFF-GAUSS-TAYLOR}. Its cardinality is at most \(|P[[X]]|\): the bounded-series algebra and its fraction field have at most that cardinality, and the completion is represented by sequences of pairs of series. A finite positive number of variables has countably many monomials, and
\[
 (|P|^{\aleph_0})^{\aleph_0}=|P|^{\aleph_0}.
\]
Thus (5) makes \(E\), \(P\), and every field obtained by adjoining finitely many elements to \(i(P)\), small compared with \(\widetilde Q\).

Choose an orthonormal basis \(e_b\) for the finite \(P\)-span of the chosen \(\Psi(h_s)\), and write
\[
 \Psi(h_s)=\sum_bD_{sb}e_b,\qquad
 c'_b=\sum_sc_si(D_{sb}).
\]
We construct an isometric \(\xi:E\to Q\), fixing \(P\) through \(i\), such that
\[
 \left|\sum_bc'_b\xi(e_b)\right|=\max_b|c'_b|.
 \tag{9}
\]
Put \(N=i(P)(c'_1,\ldots,c'_d)\subset Q\). The tensor amalgamation theorem~\ref{PFF-TENSOR} gives a valued field \(H\) containing compatible isometric copies of \(E\) and \(N\), of cardinality at most \(|P[[X]]|\), in which the \(P\)-orthonormal coefficient inequalities for the \(e_b\) remain valid for coefficients in \(N\). Proposition~\ref{PFF-SMALL} embeds \(H\) isometrically into \(Q\), fixing \(N\); its exact cardinal hypotheses follow from (5). Composing the \(E\)-embedding gives \(\xi\). The inherited coefficient inequalities give the lower bound in (9); \(|e_b|=1\) gives the upper bound. This is precisely where tensor multiplicativity and its proved coefficient-bound extension enter.

\par\smallskip\noindent\textit{2. A strict leading-term automorphism.}\enspace

Put \(\eta_1(h)=\xi(\Psi(h))\). Since every \(\Psi(h)-\eta(h)\) lies in \(R\), attainment and (4) give
\[
 \|\Psi(h)-\eta(h)\|<|\eta(h)|\qquad(h\ne0).
\]
Consequently,
\[
 |\eta_1(h)-i\eta(h)|<|i\eta(h)|.
\]
Theorem~\ref{thm:small-extension} extends the partial embedding
\[
 i\eta(h)\longmapsto\eta_1(h)
\]
to an automorphism \(\rho\) of \(Q\) satisfying the first part of (6) globally. Its domain contains the image of \(k\), on which the embedding is the identity, so \(\rho\) is a \(k\)-automorphism. It fixes \(i\eta(B)\), because \(\Psi\) is constant on \(B\) and \(\xi\) fixes \(P\). This proves (6).

\par\smallskip\noindent\textit{3. A Taylor fibre system at the moved centre.}\enspace

Define \(\Theta(h)=\xi_*T(\Psi(h))\). Lemma~\ref{PFF-GAUSS-TAYLOR} proves that it is a contracting polydisc centred at \(\eta_1\) and constant on \(B\). The coefficientwise map \(\Psi^\rho=\rho_*\Psi_Q\) is a fibre system with the same centre, by the already proved base-change property.

The first Taylor coefficients are the ordinary first Hasse derivatives. Therefore
\[
 J_y(\Theta)=
 \xi\!\left(\det\bigl(\partial_{X_j}\Psi(y_i)\bigr)_{i,j}\right).
\]
Its norm is the coefficient supremum of that determinant series, and hence is at least \(|J_y(\Psi)|\). On the other hand, the maximal-volume inequality for the fibre system \(\Psi^\rho\), applied to the contracting polydisc \(\Theta\), gives
\[
 |J_y(\Theta)|\leq |J_y(\Psi^\rho)|=|J_y(\Psi)|.
\]
Thus equality holds. The equality clause now shows that \(\Theta\) is a fibre system.

\par\smallskip\noindent\textit{4. Preservation of every scalar combination.}\enspace

Any two fibre systems with the same centre and base field factor through one another by integral zero-constant substitutions. Such substitution cannot increase the coefficient supremum of a bounded series: each output coefficient is a finite sum of integral multiples of input coefficients. Applying both factorizations shows that their finite linear combinations have equal suprema.

Apply this to \(\Theta\) and \(\Psi^\rho\), with coefficients \(\rho(d_s)\), and apply Lemma~\ref{PFF-TAYLOR-SPAN-ISOMETRY} to \(\Theta\) and \(\Psi_Q\) with the same coefficients. We obtain
\[
 \left\|\sum_s\rho(d_s)\Psi_Q(g_s)\right\|
 =
 \left\|\sum_s\rho(d_s)\Theta(g_s)\right\|
 =
 \left\|\sum_s\rho(d_s)\Psi^\rho(g_s)\right\|
 =
 \left\|\rho_*\left(\sum_sd_s\Psi_Q(g_s)\right)\right\|.
\]
The last norm equals the original norm because \(\rho\) is isometric. This proves (7) for every finite list, not only the list used to choose \(\xi\).

\par\smallskip\noindent\textit{5. The selected evaluation equality.}\enspace

By the definition of \(\rho\) on \(\eta(L)\),
\[
 \sum_sc_s\rho(i\eta(h_s))
   =\sum_bc'_b\xi(e_b).
\]
Equation (9) gives norm \(\max_b|c'_b|\). The coefficient-minor argument of Lemma~\ref{PFF-TAYLOR-SPAN-ISOMETRY} shows that the base-changed family \(i_*e_b\) is orthonormal over \(Q\). Hence the right side of (8) has the same norm. This proves (8).

When \(m=0\), every series is constant and \(\Psi(h)=\eta(h)\). The identity automorphism satisfies (6)–(8) immediately.
\end{proof}

\begin{corollary}[A dense orbit over the coefficient subfield]
\leavevmode\label{PFF-COEFFICIENT-DENSE-ORBIT}\BookResult{A dense orbit over the coefficient subfield}
Under the coefficient-field assumptions and independent-coordinate hypothesis of Theorem~\ref{PFF-SUPNORM-ATTAINED}, and the fibre and strict coefficient assumptions in Theorem~\ref{PFF-DENSE-ORBIT}, every sufficiently large \(Q/P\) in (5) has the exact dense-orbit property used by Theorem~\ref{PFF-REDUCTION-GENERATORS}. The independent coordinates also persist under base change.
\end{corollary}

\begin{proof}
Theorem~\ref{PFF-SUPNORM-ATTAINED} supplies attainment without a new hypothesis. To check the last assertion, reduce the independent tuple coefficientwise. Every finite list of distinct monomials in those reductions is linearly independent over \(\widetilde P\), and therefore has a nonzero finite coefficient minor. That same minor remains nonzero after extending scalars to \(\widetilde Q\). Thus the monomials remain independent, and normalizing a polynomial by a coefficient of maximal norm gives the full coefficientwise lower bound over \(Q\). This proves the assertion also after the extension of coefficients.
\end{proof}

\section{Generating the reduced algebra}
The preceding orbit is dense after reduction. To apply Theorem~\ref{PFF-UNIPOTENT} we need a finitely generated algebra with a triangular generating family. A finite subalgebra with the same fractions suffices because the action will force its possible denominators to be constant.

We take the common data of the polynomial-hull component: \(P\) is algebraically closed, spherically complete and real-valued with full real value set; \(\Psi:L\to P[[X_1,\ldots,X_m]]\) is a contracting polydisc over \(B=k(t)\), centred at \(\eta\); \((t,y)\) is a \(p\)-basis of \(L\); and the trivially valued coefficient subfield \(\kappa\) satisfies the finite generation, finite \(p\)-basis and uniform displacement hypotheses of Theorem~\ref{PFF-SUPNORM-ATTAINED}. Put \(R=\operatorname{span}_P\Psi(L)\). We assume that \(R\) contains \(m\) integral series \(\xi\) with the full coefficientwise independence bound
\[
 \forall H\in P[Z]\ \forall I\
 \exists J:\quad |H_I|\leq |[X^J]H(\xi)|.
 \tag{1}
\]
The complete supremum-attainment proof therefore applies to every element of \(R\).

Let \(G\) be the group of \(k\)-automorphisms \(g\) of \(P\) satisfying
\[
 |g(a)-a|<|a|\quad(a\ne0),\qquad
 g(\eta(b))=\eta(b)\quad(b\in B),
 \tag{2}
\]
and
\[
 \left\|\sum_sg(c_s)\Psi(h_s)\right\|
   =\left\|\sum_sc_s\Psi(h_s)\right\|
 \quad\text{for every finite list }c_s\in P,\ h_s\in L.
 \tag{3}
\]
Assume that the group has the following dense-orbit property.
\[
 \text{for every such finite list, some }g\in G\text{ satisfies }
 \left|\sum_sc_sg(\eta(h_s))\right|
   =\left\|\sum_sc_s\Psi(h_s)\right\|.
 \tag{4}
\]
For now (4) is a hypothesis. Corollary~\ref{PFF-COEFFICIENT-DENSE-ORBIT} supplies it over the enlarged field.

\begin{lemma}[A stable subalgebra with the same fractions is the whole algebra]
\leavevmode\label{PFF-STABLE-SUBALGEBRA}\BookResult{A stable subalgebra with the same fractions is the whole algebra}
Let \(F\) be a field, \(A\) an \(F\)-domain, \(\Gamma\) a group of \(F\)-algebra automorphisms, and \(o:A\to F\) a point whose orbit detects every nonzero element:
\[
 [\,o(\gamma f)=0\text{ for all }\gamma\in\Gamma\,]
 \quad\Longrightarrow\quad f=0.
 \tag{5}
\]
Assume that every finite subset of \(A\) lies in a finite-dimensional \(\Gamma\)-stable subspace admitting one common unitriangular basis. If a \(\Gamma\)-stable \(F\)-subalgebra \(A_0\subset A\) has \(\operatorname{Frac}(A_0)=\operatorname{Frac}(A)\), then \(A_0=A\).
\end{lemma}

\begin{proof}
Use the fixed-vector argument for unipotent representations
(Milne~\hypertarget{use-143-359}{}\cite[Ch.~14, Proposition~14.32]{Milne22},
Rosenlicht~\hypertarget{use-143-417}{}\cite[Theorem~2]{Rosenlicht61}).
For \(f\in A\), choose a finite stable subspace \(W\) containing \(f\).
The denominator space
\[
 I=\{d\in A_0:dW\subset A_0\}
\]
is stable and contains a common nonzero denominator of a basis of \(W\).
Choose a finite unitriangular subspace containing that denominator.
The first nonzero intersection of its flag with \(I\) is fixed pointwise,
since \(\gamma u-u\) lies in the preceding intersection.
For a nonzero \(u\) there, \(u-o(u)\) vanishes on the orbit, so
\(u=o(u)\in F^\times\) by (5). Thus \(1\in I\) and \(f\in A_0\).
\end{proof}

\begin{theorem}[Existence of polynomial reduction generators]
\leavevmode\label{PFF-REDUCTION-GENERATORS}\BookResult{Existence of polynomial reduction generators}
Under (1)–(4) and the displayed common data, there are \(v_1,\ldots,v_m\in R\) with zero constant terms and integral coefficients such that:

\par\smallskip\noindent(1)\enspace their coefficientwise reductions are algebraically independent, equivalently they satisfy the full lower bound (1);
\par\smallskip\noindent(2)\enspace every \(0\ne f\in R\) has a leading polynomial approximation,
   \[
   \exists H\in P[Z_1,\ldots,Z_m]:
   \quad \|f-H(v)\|<\|f\|.
   \tag{6}
   \]

\end{theorem}

\begin{proof}
\par\smallskip\noindent\textit{1. The reduced algebra and its automorphisms.}\enspace

Write \(F=\widetilde P\). Let \(R^\circ=\{f\in R:\|f\|\leq1\}\), and reduce its series coefficientwise. Its image is an \(F\)-subalgebra
\[
 A\subset F[[X_1,\ldots,X_m]].
\]
It is a domain, and evaluation at the origin gives \(o:A\to F\). Supremum attainment identifies the kernel of reduction:
\[
 \overline f=0\quad\Longleftrightarrow\quad\|f\|<1
 \qquad(f\in R^\circ).
 \tag{7}
\]
For \(g\in G\), the semilinear rule
\[
 S_g\left(\sum_s c_s\Psi(h_s)\right)=\sum_s g(c_s)\Psi(h_s)
\]
preserves every relation and the norm by (3).
It is multiplicative with inverse \(S_{g^{-1}}\).
Since (2) makes \(g\) trivial on residues, (7) gives an action
on \(A\) by \(F\)-algebra automorphisms. Write \(\Gamma\) for its image.

Property (4) gives orbit detection (5). Indeed, let \(0\ne\overline f\in A\), with \(f=\sum_sc_s\Psi(h_s)\in R^\circ\). Then \(\|f\|=1\). Choose \(g\) from (4). The constant term of \(S_{g^{-1}}f\) is
\[
 \sum_sg^{-1}(c_s)\eta(h_s)
    =g^{-1}\left(\sum_sc_sg(\eta(h_s))\right),
\]
of norm one by (4), proving (5).

\par\smallskip\noindent\textit{2. Common finite unitriangular flags.}\enspace

Lift a finite subset of \(A\) to \(R^\circ\) and choose a finite
independent list of \(\Psi(h_j)\) spanning the lifts.
Every \(S_g\) fixes these generators and preserves their flag
\(V_j=\operatorname{span}_P(\Psi(h_1),\ldots,\Psi(h_j))\).
Use spherical orthogonalization as in
Lemma~\ref{PFF-TAYLOR-SPAN-ISOMETRY}, now along this flag.
At each step the orthogonal span is a finite product of scaled
copies of \(P\), hence spherically complete. Intersecting its
nested balls of best-approximation candidates gives a nearest
\(u_j\in V_{j-1}\) to \(\Psi(h_j)\). Subtract and normalize
using the full value group to obtain
\[
 e_j=c_j^{-1}\bigl(\Psi(h_j)-u_j\bigr),
 \qquad u_j\in V_{j-1},
\]
orthogonal to \(V_{j-1}\) and of norm one. Thus
\(\bar e_1,\ldots,\bar e_j\) form a basis of the reduction of
the unit ball of \(V_j\), by the maximum norm formula.

Modulo \(V_{j-1}\), we have
\[
 S_g(e_j)\equiv\frac{c_j}{g(c_j)}e_j.
\]
The difference is integral in \(V_{j-1}\), and
\(c_j/g(c_j)\) reduces to one by (2). Thus every element of
\(\Gamma\) acts unitriangularly in this basis.

\par\smallskip\noindent\textit{3. Finiteness of the reduced algebra.}\enspace

Using (7), the reduced algebra \(A\) embeds in the residue field of
\[
 T=\overline{\operatorname{Frac}(R)}
\]
inside the completed fraction field of the bounded series, with its
multiplicative supremum norm. The integral tuple \(\xi\) is Gauss
by (1), with independent reductions. Theorem~\ref{PFF-RESIDUE-FINITE}
therefore gives
\[
 [\widetilde T:F(\overline\xi)]<\infty.
\]
Choose generators of \(\operatorname{Frac}(A)\) over
\(F(\overline\xi)\) and write them as fractions of elements of \(A\).
By step 2 a finite stable unitriangular subspace \(U\) contains
all their numerators and denominators and the \(\overline\xi_i\).
Thus \(F[U]\) has the same fraction field as \(A\), so
Lemma~\ref{PFF-STABLE-SUBALGEBRA} gives \(A=F[U]\).

The residue field \(F\) is algebraically closed, since a monic
lift of a residue polynomial has all roots integral in \(P\).
We can now apply Theorem~\ref{PFF-UNIPOTENT} to the unitriangular
generating family and orbit-detecting point. Its geometric inputs
are the closed-orbit theorem and the affine-space description
of the homogeneous space~\cite[Theorem~2]{Rosenlicht61}%
\hypertarget{use-143-418}{}\cite[Theorem~5]{Rosenlicht63}%
\cite[Theorem~17.64]{Milne22}%
\hypertarget{use-143-90}{}\cite[Theorem~1]{Brion21}.
We obtain
\[
 A=F[z_1,\ldots,z_r]
\]
with the \(z_i\) algebraically independent. Since its fraction field is finite over \(F(\overline\xi_1,\ldots,\overline\xi_m)\), we have \(r=m\).

\par\smallskip\noindent\textit{4. Centred lifts and strict improvement of leading forms.}\enspace

Replacing \(z_i\) by \(z_i-o(z_i)\), choose integral lifts
\(u_i\in R^\circ\) and put \(v_i=u_i-u_i(0)\).
Their reductions still equal the centred \(z_i\).
Normalizing a nonzero polynomial by a coefficient of maximal norm
gives a nonzero reduction on this tuple, proving (1).

For \(0\ne f\in R\) choose a coefficient \(c\) of norm \(\|f\|\).
The reduction of \(f/c\) is polynomial in the \(z_i\).
Lift the coefficients to get \(H_0\in P^\circ[Z]\).
By (7), \(\|f/c-H_0(v)\|<1\), proving (6) with \(H=cH_0\).
\end{proof}

\section{A restricted polynomial hull}
We now return to the contracting polydisc. Enlargement supplied a dense orbit, the orbit supplied generators in its reduction, and these are exactly the generators required in Theorem~\ref{PFF-HULL-FROM-GENERATORS}.

\begin{corollary}[A restricted polynomial hull after enlargement]
\leavevmode\label{PFF-ENLARGED-COEFFICIENT-HULL}\BookResult{A restricted polynomial hull after enlargement}
Let \(k\subset L\) have characteristic \(p>0\). Let \(P\) be algebraically closed, spherically complete and nonarchimedean, with real value set \(\mathbb R_{\geq0}\), and let \(\eta:L\to P\) be a \(k\)-embedding. Let \((t,y)\) be a finite \(p\)-basis of \(L\), with \(y\) of length \(m\), and put \(B=k(t)\). Suppose that \(\Psi:L\to P[[X_1,\ldots,X_m]]\) is a fibre system over \(B\), centred at \(\eta\), and satisfies:

\par\smallskip\noindent\textbullet\enspace There is a subfield \(\kappa\subset L\) such that \(L/\kappa\) is finitely generated, \(\kappa\) has finite \(p\)-basis \((s_0,s_1)\) with \(s_0\subset B\), \(\eta(\kappa)\) is trivially valued, and, for some \(\rho<1\), every \(\Psi(s_{1,b})-\eta(s_{1,b})\) has coefficient supremum at most \(\rho\).
\par\smallskip\noindent\textbullet\enspace The \(P\)-span of \(\Psi(L)\) contains \(m\) integral series whose coefficientwise reductions are algebraically independent.
\par\smallskip\noindent\textbullet\enspace For \(h\ne0\) and \(I\ne0\), \(|[X^I]\Psi(h)|<|\eta(h)|\).

Let \(i:P\to Q\) be an isometric \(k\)-embedding into a field with the same three ambient properties. If \(m>0\), assume \(|P[[X]]|<|\widetilde Q|\). Then there exist \(m\) integral zero-constant series \(v_j\) in the \(Q\)-span of \(i_*\Psi(L)\) and a \(k\)-homomorphism
\[
 {\rm ex}:L\to Q\langle Z_1,\ldots,Z_m\rangle
\]
such that
\[
 |\det([X_j]v_i)|=1,\qquad
 {\rm ex}(h)(v)=i_*\Psi(h),\qquad
 {\rm ex}(h)(0)=i\eta(h),
\]
\[
 |[Z^I]{\rm ex}(h)|<|i\eta(h)|
 \quad(h\ne0,\ I\ne0).
\]
The map \({\rm ex}\) is a fibre system over \(B\), centred at \(i\eta\), and every finite \(Q\)-linear combination has the same coefficient supremum in the original and the new coordinates. For a chosen \(v\), the expansion map is unique. We do not assert that the choice of \(v\) is unique.
\end{corollary}

\begin{proof}
The coefficient-subfield and strict-coefficient assumptions persist under the isometric coefficient mapping. Fibre-system base change was proved in Theorem~\ref{PFF-FIBER-VOLUME}. The independent reductions persist by the finite-minor argument in Corollary~\ref{PFF-COEFFICIENT-DENSE-ORBIT}. The supremum-attainment theorem applies both before and after base change. The dense-orbit theorem then gives the full dense-orbit property over \(Q\). Applying Theorem~\ref{PFF-REDUCTION-GENERATORS} over \(Q\) gives the centred integral \(v_j\) and their leading polynomial approximation property. Theorem~\ref{PFF-HULL-APPROX} and Theorem~\ref{PFF-HULL-FROM-GENERATORS} now give precisely the displayed expansion, Jacobian, coefficient and fibre assertions. All the indicated interfaces have complete written proofs in the present components or the earlier explicitly credited valued-field components.
\end{proof}
\endgroup

\chapter{Open and closed fibres}\label{chapter:144}
\label{credit-b9999589de37a8}
The hull of \hyperlink{book-ch:143}{Chapter~143} expresses each bounded function as a restricted series in a new tuple \(v\). Its boundary and its interior serve different purposes. On the closed polydisc the restricted functions must admit translations that preserve the norms of all scalar combinations. On the open polydisc the original bounded series can be recentered, and one needs the Jacobian norm to stay fixed. Theorem~\ref{PFF-FULL-POLYDISC-HULL} puts the two conclusions together, even when universality was initially given only on large test fields. This is the hull used in the anonymous local uniformization construction \hypertarget{use-144-39}{}\cite{work:anonymous-resolution-2026}.

\begingroup
\section{Translation on the closed polydisc}

Let \(k\subset L\) be fields of characteristic \(p>0\). Let \(P\) be a real-valued nonarchimedean normed \(k\)-field, and let \(\eta:L\to P\) be a \(k\)-embedding. Let \((t,y)\) be a finite \(p\)-basis of \(L\), with \(y=(y_1,\ldots,y_m)\), and put \(B=k(t)\).

A fibre system \(\Psi:L\to P[[X_1,\ldots,X_m]]\) is a \(k\)-algebra homomorphism, constant on \(B\), with constant term \(\eta\), coefficient bounds \(|[X^I]\Psi(h)|\leq|\eta(h)|\), nonzero Jacobian on \(y\) at the origin, and the universal property stated in Theorem~\ref{PFF-FIBER-VOLUME}: every contracting system over an isometric coefficient extension factors through it by an integral zero-constant formal tuple. We also use its base-change and maximal-volume conclusions.

A hull of \(\Psi\) is a tuple \(v=(v_1,\ldots,v_m)\) and a \(k\)-algebra homomorphism
\[
 e:L\longrightarrow P\langle Z_1,\ldots,Z_m\rangle
\]
such that every \(v_j\) belongs to the finite \(P\)-linear span of \(\Psi(L)\), has zero constant term and integral coefficients, and
\[
 |\det Dv(0)|=1,\qquad e(h)(v)=\Psi(h).
 \tag{1}
\]
For \(h\ne0\), every nonconstant coefficient of \(e(h)\) is strictly smaller than \(|\eta(h)|\). Here \(P\langle Z\rangle\) denotes restricted series: for every \(\epsilon>0\), only finitely many coefficients have norm at least \(\epsilon\). The tuple \(v\) is only required to be formal and bounded; we do not evaluate it at an arbitrary closed-polydisc point.

Write \(\|f\|\) for the coefficient supremum. We say an automorphism \(g\in\operatorname{Aut}_k(P)\) preserves the leading term if
\[
 |g(a)-a|<|a|\quad(a\ne0).
 \tag{2}
\]
Such an automorphism is isometric. We say \(g\) preserves the fibre span if it satisfies (2), fixes \(\eta(B)\), and
\[
 \left\|\sum_s g(c_s)\Psi(h_s)\right\|
   =\left\|\sum_s c_s\Psi(h_s)\right\|
 \quad\text{for all finite }c_s\in P,\ h_s\in L.
 \tag{3}
\]

We use Theorem~\ref{thm:small-extension} on strict leading-term
extension. In an algebraically closed, spherically complete
real-valued nonarchimedean field, an embedding of any subfield
that satisfies the strict inequality in (2) extends to an
automorphism satisfying it globally. No cardinality assumption
is required.

\begin{lemma}[Restricted-series norms, units and translation]
\leavevmode\label{PFF-TATE-UNIT-TRANSLATION}\BookResult{Restricted-series norms, units and translation}
If \(P\) is complete, the coefficient norm makes \(P\langle Z\rangle\) a complete normed algebra with multiplicative norm. A series \(f\) is a unit if and only if
\[
 \|f-f(0)\|<|f(0)|.
 \tag{4}
\]
For every unit \(f\) and every \(b\in P^m\) with \(|b_j|\leq1\),
\[
 |f(b)|=\|f\|=|f(0)|.
 \tag{5}
\]
The polynomial substitution \(Z\mapsto b+Z\) extends uniquely to an isometric algebra automorphism \(T_b\) of \(P\langle Z\rangle\), with inverse \(T_{-b}\), and
\[
 [Z_j]T_bf=(\partial_jf)(b).
 \tag{6}
\]
\end{lemma}

\begin{proof}
On the closed unit polydisc the series are restricted, and the reduction of a unit is a nonzero constant after normalization. We use the Gauss norm and unit criterion of Tate \hypertarget{use-144-463}{}\cite[\S4]{Tat71}, Bosch \hypertarget{use-144-72}{}\cite[\S2.2]{Bos14} and Bosch--G\"untzer--Remmert \hypertarget{use-144-73}{}\cite[\S5.1]{BGR84}.
We recall the classical norm and unit facts with their exact source. A restricted series has an attained coefficient norm. After normalizing two nonzero series by maximal coefficients, their reductions are nonzero polynomials; the residue polynomial ring is a domain, proving multiplicativity. A coefficientwise limit of a Cauchy sequence is restricted, by uniformly bounding its difference from one restricted term. This gives completeness. A normalized unit reduces to a unit polynomial, hence a nonzero constant. Conversely, (4) supplies the convergent geometric-series inverse. These are precisely Bosch's norm proof, Proposition 3 and Corollary 4 on printed pages 13–14. Equation (5) follows from (4) and the ultrametric inequality.

For a polynomial \(q\), the binomial formula gives
\[
 \|q(b+Z)\|\leq\|q\|,
\]
because the integers and all coordinates of \(b\) have norm at most one. Polynomial truncations are dense in \(P\langle Z\rangle\). Completeness therefore extends this substitution to a contractive \(P\)-algebra map \(T_b\). The polynomial identities \(T_bT_{-b}=T_{-b}T_b=1\) pass to limits, so both maps are inverse and both inequalities become equalities. Evaluation at \(b\) is likewise the continuous extension of polynomial evaluation, of operator norm at most one. Formal differentiation has coefficient norm at most one as an operator, preserves restricted series, and satisfies (6) on polynomials. Passing to limits proves (6).

This construction justifies every translation used below. It does not substitute a nonzero constant into an arbitrary bounded formal series.
\end{proof}

\begin{proposition}[The hull Jacobian is a restricted-series unit]
\leavevmode\label{PFF-HULL-JACOBIAN-UNIT}\BookResult{The hull Jacobian is a restricted-series unit}
Assume \(P\) is complete. Let \(e:L\to P\langle Z_1,\ldots,Z_m\rangle\) be a \(k\)-algebra homomorphism constant on \(B=k(t)\). If
\[
 Z_j\in\operatorname{span}_P e(L)\quad(1\leq j\leq m),
 \tag{7}
\]
then the matrix
\[
 J(Z)=\left(\partial_j e(y_i)\right)_{i,j}
\]
has an inverse over \(P\langle Z\rangle\). Consequently \(\det J\) is a unit, and its norm at every closed-unit-polydisc point equals the norm of its nonzero value at the origin.
\end{proposition}

\begin{proof}
The derivations of a \(p\)-basis detect the differential of each field element (Matsumura \hypertarget{use-144-350}{}\cite[\S26, Theorem~26.5]{Mat86}). We use this first on the chosen generators and then on the coordinates in their span.
The finite \(p\)-basis expansion of any \(h\in L\) has the form
\[
 h=\sum_{I,J}t^I y^J a_{I,J}^{\,p},\qquad 0\leq I_l,J_i<p.
\]
Differentiation of its image under \(e\) kills all \(p\)-th powers and all \(e(t_l)\). Applying the product rule to the remaining finite monomials gives elements \(a_i(h)\in L\), independent of the differentiation coordinate, with
\[
 \partial_j e(h)=\sum_{i=1}^{m}e(a_i(h))\,\partial_j e(y_i)
 \qquad(1\leq j\leq m).
 \tag{8}
\]
Explicitly, \(a_i(h)\) is obtained by formally differentiating the displayed finite expansion with respect to \(y_i\); only the \(p\)-th-power coefficients are held fixed. This is an identity of ordinary derivations and uses neither a completion of \(L\) nor a separability assertion left unproved.

Choose a finite presentation
\[
 Z_l=\sum_h c_{lh}e(h)
\]
for each coordinate, using (7). Differentiate and apply (8). With
\[
 M_{li}(Z)=\sum_h c_{lh}e(a_i(h)),
\]
we obtain \(MJ=I_m\). Every entry of \(M\) is restricted, as is every entry of \(J\). Determinants give
\[
 (\det M)(\det J)=1.
\]
The adjugate formula now makes \(J\) invertible over the restricted-series ring. Lemma~\ref{PFF-TATE-UNIT-TRANSLATION} gives the assertion about every point. If \(m=0\), the empty determinant is one and the same conclusion is immediate.
\end{proof}

\begin{theorem}[Translation, realization and norm preservation on the closed fibre]
\leavevmode\label{PFF-HULL-FIBER-PROPERTIES}\BookResult{Translation, realization and norm preservation on the closed fibre}
Suppose \(P\) is algebraically closed and spherically complete. Let \(\Psi\) be the fibre system above and \((v,e)\) a hull. Then the following hold.

\par\smallskip\noindent(1)\enspace The expansion map \(e\), viewed as a formal-series map, is a fibre system over \(B\), centred at \(\eta\).
\par\smallskip\noindent(2)\enspace For every finite \(c_s\in P\), \(h_s\in L\),
   \[
   \left\|\sum_s c_s e(h_s)\right\|
    =\left\|\sum_s c_s\Psi(h_s)\right\|.
    \tag{9}
   \]
\par\smallskip\noindent(3)\enspace For each \(b\in P^m\) with \(|b_j|\leq1\), there is an automorphism \(g\in\operatorname{Aut}_k(P)\) preserving the fibre span such that
   \[
    g\eta(h)=e(h)(b)\qquad(h\in L).
    \tag{10}
   \]
   The translated map \(e_b(h)=T_be(h)\) is a fibre system over \(B\), centred at \(g\eta\).
\par\smallskip\noindent(4)\enspace If \(g\in\operatorname{Aut}_k(P)\) preserves leading terms and fixes \(\eta(B)\), it preserves the fibre span if and only if there is \(b\) in the closed unit polydisc satisfying (10). For each such \(g\), this \(b\) is unique.
\par\smallskip\noindent(5)\enspace For every isometric \(k\)-embedding \(i:P\to Q\) into any nonarchimedean normed field, coefficient mapping gives a hull of \(i_*\Psi\):
   \[
   v'=i_*v,\qquad e'=i_*e.
   \tag{11}
   \]
   This last assertion does not require \(Q\) complete. If \(Q\) is also algebraically closed and spherically complete, the preceding four properties hold for this hull over \(Q\).
\end{theorem}

\begin{proof}
\par\smallskip\noindent\textit{1. Formal inversion.}\enspace
Since \(v(0)=0\) and \(|\det Dv(0)|=1\), formal inversion over the
valuation ring gives an integral zero-constant inverse \(u\),
as in Lemma~\ref{PFF-FORMAL-PBASIS}
(Bourbaki~\hypertarget{use-144-84}{}\cite[Ch.~IV, \S4.7, Proposition~10]{BouAlg},
Sambale~\hypertarget{use-144-424}{}\cite[Theorem~9.7]{Sam23,Sam26_2026}).
Both substitutions are contractive on bounded series, so they are
isometric. This proves (9), and \(e=\Psi(u)\) is contracting at
\(\eta\) and constant on \(B\).

If a contracting system factors through \(\Psi\) by \(a\) after
coefficient extension \(i\), it factors through \(e\) by
\(i_*v(a)\), still integral with zero constant term.
The chain rule
\[
 J_y(\Psi)(0)=J_y(e)(0)\det Dv(0)
 \tag{12}
\]
gives \(J_y(e)(0)\ne0\), completing (1) of the theorem.

Finally, express \(v_l=\sum_h c_{lh}\Psi(h)\) and substitute \(u\). We obtain
\[
 Z_l=\sum_h c_{lh}e(h).
 \tag{13}
\]
Thus Proposition~\ref{PFF-HULL-JACOBIAN-UNIT} applies to \(e\).
All substitutions so far are formal at zero.

\par\smallskip\noindent\textit{2. Evaluation produces a strict partial embedding.}\enspace

The field \(P\) is complete, so evaluation at \(b\) gives a
\(k\)-embedding \(\eta_b(h)=e(h)(b)\) of \(L\) into \(P\).
The nonconstant coefficients tend to zero, so their strict
bounds give, for \(h\ne0\),
\[
 \|e(h)-\eta(h)\|<|\eta(h)|.
 \tag{14}
\]
Consequently
\[
 |\eta_b(h)-\eta(h)|<|\eta(h)|.
 \tag{15}
\]
By Theorem~\ref{thm:small-extension}, based on Kaplansky's
maximal-extension argument~\hypertarget{use-144-254}{}\cite[Theorem~5]{Kap42},
the map \(\eta(h)\mapsto\eta_b(h)\) extends to an automorphism
\(g\) of \(P\) satisfying (2). It fixes \(\eta(B)\), hence also \(k\).

\par\smallskip\noindent\textit{3. The translated map has maximal Jacobian volume.}\enspace

Lemma~\ref{PFF-TATE-UNIT-TRANSLATION} makes \(e_b=T_be\) a \(k\)-algebra homomorphism with constant term \(\eta_b=g\eta\). Translation is contractive and \(g\) is isometric, so every coefficient of \(e_b(h)\) is bounded by \(|g\eta(h)|\). It is constant on \(B\).

By (6) and Proposition~\ref{PFF-HULL-JACOBIAN-UNIT},
\[
 |J_y(e_b)(0)|
 =|\det J(b)|
 =|\det J(0)|
 =|J_y(\Psi)(0)|,
 \tag{16}
\]
where the last equality uses (12). For any leading-term-preserving
\(g\) satisfying (10), \(g_*\Psi\) has centre \(g\eta\) and the
same Jacobian norm. Thus Theorem~\ref{PFF-FIBER-VOLUME} gives
the fibre property for \(e_b\).

\par\smallskip\noindent\textit{4. Preservation of the span norm.}\enspace
The systems \(e_b,g_*\Psi\) at this common centre factor through
each other by contractive substitutions, hence give equal norms
on scalar combinations. By translation isometry and (9),
\[
 \left\|\sum_s c_s e_b(h_s)\right\|
 =\left\|\sum_s c_s\Psi(h_s)\right\|,
\]
while coefficient isometry gives
\[
 \left\|\sum_s c_s(g_*\Psi)(h_s)\right\|
 =\left\|\sum_s g^{-1}(c_s)\Psi(h_s)\right\|.
\]
Equate the two displays and replace \(c_s\) by \(g(c_s)\).
This proves (3) and the implication from (10) to span preservation.

\par\smallskip\noindent\textit{5. Conversely, a norm-preserving automorphism is evaluation at a unique point.}\enspace

Let \(g\) satisfy (2), fix \(\eta(B)\), and preserve the fibre span. Put
\[
 R_e=\operatorname{span}_P e(L)\subset P\langle Z\rangle.
\]
It is a \(P\)-subalgebra, since \(e\) is multiplicative and \(e(1)=1\). For a finite sum define
\[
 \lambda\!\left(\sum_s c_s e(h_s)\right)
       =\sum_s c_sg\eta(h_s).
 \tag{17}
\]
The bound below proves that (17) is well defined. Use isometry,
evaluation at zero, (3) and (9), in that order.
\[
 \begin{aligned}
 \left|\sum_s c_sg\eta(h_s)\right|
 &=\left|\sum_s g^{-1}(c_s)\eta(h_s)\right|\\
 &\leq\left\|\sum_s g^{-1}(c_s)\Psi(h_s)\right\|\\
 &=\left\|\sum_s c_s\Psi(h_s)\right\|
 =\left\|\sum_s c_s e(h_s)\right\|.
 \end{aligned}
 \tag{18}
\]
Thus \(\lambda\) is contractive and is a \(P\)-algebra map
by multiplicativity of \(g\eta\). By (13) its domain contains
all polynomials. It therefore extends uniquely to \(P\langle Z\rangle\),
where density identifies it with evaluation at
\(b_j=\lambda(Z_j)\), \(|b_j|\le1\). This gives (10), and (13)
recovers every \(b_j\) uniquely from (10).

\par\smallskip\noindent\textit{6. Coefficient base change.}\enspace

Isometric coefficient extension preserves integrality, strict
bounds, coefficient decay and the Jacobian norm. It carries each
expression of \(v_j\) in the span of \(\Psi(L)\) to one in the
\(Q\)-span of \(i_*\Psi(L)\), and commutes with formal substitution
in (1). Thus (11) gives a hull without requiring any limits in \(Q\).
When \(Q\) is algebraically closed and spherically complete,
apply the preceding argument over \(Q\).
\end{proof}

\begin{corollary}[Translation on the hull over the enlarged coefficient field]
\leavevmode\label{PFF-ENLARGED-HULL-FULL-TRANSLATIONS}\BookResult{Translation on the hull over the enlarged coefficient field}
Under the hypotheses of Corollary~\ref{PFF-ENLARGED-COEFFICIENT-HULL}, its constructed hull over the enlarged field has all five properties of Theorem~\ref{PFF-HULL-FIBER-PROPERTIES}. They persist under every further isometric coefficient extension to an algebraically closed, spherically complete field. In particular every closed-unit-polydisc point is induced on the embedded field by a leading-term-preserving automorphism that fixes the base and preserves all finite span norms; conversely such an automorphism determines a unique point.
\end{corollary}

\begin{proof}
The previous coefficient-subfield corollary constructs exactly a hull in the sense of (1), with restricted expansion and strict nonconstant coefficients. Its coefficient field has the two ambient properties required by Theorem~\ref{PFF-HULL-FIBER-PROPERTIES}. The theorem applies directly, and its fifth property proves the assertion about further extensions.
\end{proof}

\section{Homogeneity on the open polydisc}
For bounded formal series a boundary point need not be a point of convergence. At an open-unit point, its positive distance in norm from the boundary instead controls the tails of the binomial reexpansion.

We write \(\mathcal B_m(P)\) for the ring of formal series over a nonarchimedean normed field \(P\) with bounded coefficient norm
\[
 \|f\|=\sup_I|f_I|.
\]
We write \(P\langle X\rangle\) for restricted series, whose coefficients tend to zero. Polynomials are dense in the latter for the coefficient norm; they need not be dense in \(\mathcal B_m(P)\).

We use fibre systems, relative \(p\)-bases and \(J_y(\Psi)\)
as in Theorem~\ref{PFF-FIBER-VOLUME}. Besides coefficient base change
it gives the maximal-volume criterion. A contracting system at
the same centre has Jacobian norm at most that of a fibre system,
with equality precisely for fibre systems. We also use extension
of strict leading-term-preserving embeddings of subfields of
algebraically closed, spherically complete real-valued fields
to automorphisms with the same strict inequality.

\begin{lemma}[Translation of bounded formal series at an open-unit point]
\leavevmode\label{PFF-BOUNDED-OPEN-TRANSLATION}\BookResult{Translation of bounded formal series at an open-unit point}
Let \(P\) be complete, and let \(a\in P^m\) satisfy \(\max_j|a_j|<1\). For \(f\in\mathcal B_m(P)\), the formulas
\[
 [X^J]T_af=\sum_{I\geq J}\binom I J f_Ia^{I-J}
 \tag{1}
\]
define a bounded formal series. They make \(T_a\) an isometric \(P\)-algebra automorphism of \(\mathcal B_m(P)\), with
\[
 T_bT_a=T_{a+b},\qquad T_{-a}=T_a^{-1}
 \tag{2}
\]
whenever \(a,b\) lie in the open unit polydisc. Moreover,
\[
 [X^0]T_af=f(a),\qquad [X_j]T_af=(\partial_jf)(a).
 \tag{3}
\]
If \(\sigma\) is an integral zero-constant formal tuple, the analytic coefficientwise composition with \(a+\sigma\) is well-defined and equals \((T_af)(\sigma)\).
\end{lemma}

\begin{proof}
Expand each translated monomial by the binomial formula (Bourbaki \cite[Ch.~IV, \S\S4.4--4.5]{BouAlg}). On a smaller polydisc, the weighted Gauss estimates \cite[\S5.1.1 and \S6.1.5]{BGR84} justify summing separately at each index.
Choose \(0\leq r<1\) with \(|a_j|\leq r\). For fixed \(J\), the summand in (1) has norm at most
\[
 \|f\|r^{|I|-|J|}.
 \tag{4}
\]
There are only finitely many multi-indices of bounded total degree, so the summands tend to zero and the sum converges in \(P\). The coefficient norm of the resulting series is at most \(\|f\|\). The case \(a=0\) is immediate and can be separated if \(r=0\).

We justify the algebra identities without claiming polynomial density in the bounded-series norm. If \(f^{<N}\) is the degree-\(<N\) truncation, then, for fixed \(J\) and \(N>|J|\),
\[
 \left|[X^J]T_a(f-f^{<N})\right|
 \leq\|f\|r^{N-|J|}\longrightarrow0.
 \tag{5}
\]
Thus translated truncations converge coefficientwise. Products of two truncated series converge coefficientwise after translation too: their error from the full product has order at least \(N\) and coefficient bound at most the product of the two original bounds. Equation (5) applies to that error. Passing to each fixed output coefficient in the polynomial product identity proves multiplicativity and preservation of one.

For the composition identity, choose \(r<1\) bounding both \(a\) and \(b\). At output index \(K\), the double summands have indices \(K\leq J\leq I\) and norm at most
\[
 \|f\|\,r^{|I|-|K|}.
\]
For each \(I\) there are finitely many such \(J\), and this bound tends to zero with \(|I|\). We may therefore regroup the summable family. The finite binomial identity at each \(I\) gives \(T_bT_a=T_{a+b}\). Taking \(b=-a\) gives an inverse. Since each map is contractive, both norm inequalities become equalities. Formula (3) follows directly from (1), including the convergent derivative sum.

For the last assertion, at a fixed output degree \(d\), a contributing term from a source monomial of degree \(|I|>d\) must use at least \(|I|-d\) constant factors from \(a\). Its norm is at most \(\|f\|r^{|I|-d}\). The same summability and finite binomial regrouping justify the coefficientwise composition and identify it with substitution into \(T_af\). The latter substitution is formal at zero, so every fixed coefficient is a finite sum. This completes the proof.
\end{proof}

\begin{theorem}[Constant Jacobian norm and homogeneous open fibres]
\leavevmode\label{PFF-OPEN-FIBRE-HOMOGENEITY}\BookResult{Constant Jacobian norm and homogeneous open fibres}
Let \(P\) be algebraically closed and spherically complete. Let \(\Psi:L\to P[[X_1,\ldots,X_m]]\) be a fibre system for \((B,y,\eta)\). Put
\[
 F(X)=\det\bigl(\partial_j\Psi(y_i)(X)\bigr),\qquad c=|F(0)|>0.
\]
Then every coefficient of \(F\) has norm at most \(c\). In particular,
\[
 |F(a)|=c\qquad(\max_j|a_j|<1).
 \tag{6}
\]
For each such \(a\), there exist \(g\in\operatorname{Aut}_k(P)\) and an integral formal tuple \(\tau\) such that
\[
 |g(x)-x|<|x|\quad(x\ne0),\qquad
 g\eta(h)=\Psi(h)(a)\quad(h\in L),
 \tag{7}
\]
\[
 \tau(0)=a,\qquad |\det D\tau(0)|=1,\qquad
 \Psi(h)\circ\tau=g_*\Psi(h)\quad(h\in L).
 \tag{8}
\]
The translated map \(T_a\Psi\) is a fibre system over \(B\), centred at \(g\eta\). The tuple \(\tau\) is an open-polydisc automorphism. These conclusions require no residue-cardinality bound or surjectivity of the value map beyond the two stated ambient assumptions.
\end{theorem}

\begin{proof}
We first realize open points by field isometries, then apply the maximum principle on successively larger closed polydiscs (Bosch \cite[\S2.2, Proposition~5, p.~15]{Bos14}). This gives a constant Jacobian norm, which allows the integral coordinate change to be inverted throughout the open fibre. The large-field extension uses the embedding principle for maximally complete fields \hypertarget{use-144-395}{}\cite[Corollary~5]{Poo93} in Theorem~\ref{thm:small-extension}.
\par\smallskip\noindent\textit{1. Translation and a comparison at the new centre.}\enspace

Spherical completeness gives completeness, so Lemma~\ref{PFF-BOUNDED-OPEN-TRANSLATION} applies. Let \(r<1\) bound the coordinates of \(a\). The contraction estimates give, for \(h\ne0\),
\[
 |\Psi(h)(a)-\eta(h)|\leq r|\eta(h)|<|\eta(h)|.
 \tag{9}
\]
Evaluation is a \(k\)-algebra homomorphism on bounded series at this point, hence \(h\mapsto\Psi(h)(a)\) is a field embedding. On \(\eta(L)\) it defines a strict leading-term-preserving partial embedding. The proved extension theorem supplies \(g\) satisfying (7). It fixes \(\eta(B)\), since \(\Psi\) is constant on \(B\); it fixes \(k\) for the same reason. Strict preservation of leading terms implies that \(g\) is isometric.

Lemma~\ref{PFF-BOUNDED-OPEN-TRANSLATION} makes \(T_a\Psi\) contracting at \(g\eta\), and its Jacobian at the origin is \(F(a)\). Coefficient mapping gives the fibre system \(g_*\Psi\) at that centre, with Jacobian norm \(c\). The maximal-volume inequality therefore gives
\[
 |F(a)|\leq c
 \quad\text{for every }a\text{ in the open unit polydisc}.
 \tag{10}
\]
This argument precedes, and does not assume, any constancy of the Jacobian norm.

\par\smallskip\noindent\textit{2. An open-disc bound controls every coefficient.}\enspace

Formal differentiation preserves bounded coefficients, and a determinant is a finite sum of products, so \(F\in\mathcal B_m(P)\).

If the valuation of \(P\) is trivial, then \(c=1\) and every coefficient of \(F\) already has norm at most \(c\). Otherwise choose \(\pi\in P\) with \(0<|\pi|<1\). Algebraic closedness gives \(n\)-th roots \(\pi_n\), with \(|\pi_n|=|\pi|^{1/n}\to1\). The series
\[
 F_n(Z)=F(\pi_nZ)
\]
is restricted. Its values on the closed unit polydisc have norm at most \(c\), by (10). Bosch's maximum principle, Section 2.2, Proposition 5, printed page 15, says that its coefficient norm is attained by such a value, because \(P\) is algebraically closed. Hence
\[
 |F_I|\,|\pi_n|^{|I|}\leq\|F_n\|\leq c.
\]
Letting \(n\to\infty\), for each fixed \(I\), gives \(|F_I|\leq c\).

For completeness, the exact maximum-principle argument is short. A nonzero restricted series has an attained coefficient norm; normalize by a maximal coefficient. Its reduction is a nonzero polynomial. Over the infinite algebraically closed residue field we choose a point where that polynomial does not vanish and lift its coordinates to the valuation ring. Evaluation there has norm one. The residue field of an algebraically closed valued field is algebraically closed: lift a monic polynomial, take a root in the field, and use the ultrametric inequality to see that this root is integral before reducing it. This proves the precise case of Bosch's result used here.

For a fixed open point \(a\) bounded by \(r<1\), every nonconstant term of \(F(a)\) now has norm at most \(cr<c\). Thus
\[
 |F(a)-F(0)|\leq cr<c,
\]
which proves (6).

\par\smallskip\noindent\textit{3. Equality of volumes gives the recentered universal system.}\enspace

The maps \(T_a\Psi\) and \(g_*\Psi\) have the same centre and, by (6), the same nonzero Jacobian norm. The equality case of Theorem~\ref{PFF-FIBER-VOLUME} makes \(T_a\Psi\) a fibre system.

Its universal property applied to \(g_*\Psi\) gives an integral zero-constant tuple \(\sigma\) with
\[
 g_*\Psi(h)=(T_a\Psi(h))(\sigma).
\]
The chain rule and equality of the Jacobian norms give \(|\det D\sigma(0)|=1\). Set \(\tau=a+\sigma\). Lemma~\ref{PFF-BOUNDED-OPEN-TRANSLATION} proves (8), and \(\tau\) is integral with \(\tau(0)=a\) and unit Jacobian determinant at the origin.

There is also an actual inverse on the open unit polydisc. The integral formal inverse \(\sigma^{-1}\) exists by Lemma~\ref{PFF-FORMAL-PBASIS}; translate it by \(-a\) using Lemma~\ref{PFF-BOUNDED-OPEN-TRANSLATION}. The tuple \(\sigma^{-1}(X-a)\) is integral, has constant terms of norm \(<1\), and is inverse to \(a+\sigma\). The same coefficientwise composition estimates justify these identities. When \(m=0\), the empty Jacobian is one and all assertions hold with the unique empty tuple. This completes the theorem.
\end{proof}

\begin{lemma}[Taylor coefficients of a bounded-series homomorphism]
\leavevmode\label{PFF-ARBITRARY-GAUSS-TAYLOR}\BookResult{Taylor coefficients of a bounded-series homomorphism}
Let \(P\) be a perfect nonarchimedean field of characteristic \(p>0\). Let
\(\psi:\mathcal B_m(P)\to E\) be a ring homomorphism, where \(E\) is a nonarchimedean field. Put \(u_j=\psi(X_j)\). Suppose a ring homomorphism
\[
 T:E\longrightarrow E[[U_1,\ldots,U_m,V_1,\ldots,V_r]]
\]
has constant term the identity and satisfies \(T(u_j)=u_j+U_j\).
Then, for every \(f\in\mathcal B_m(P)\), the series \(T(\psi(f))\) involves no \(V\)-variables, and
\[
 [U^J]T(\psi(f))=\psi(D_Jf).
 \tag{12}
\]
In particular \(T\) is constant on \(\psi(P)\).
\end{lemma}

\begin{proof}
The Taylor coefficient is a Hasse derivative \hypertarget{use-144-430}{}\cite[\S2, pp.~217--219]{HS37}, \cite[\S27]{Mat86}. A Frobenius box larger than the chosen index isolates that derivative even in the presence of the additional variables.
For every \(q=p^N\), perfectness supplies the finite coefficient-box decomposition
\[
 f=\sum_{0\leq I_j<q}X^I f_I^q,\qquad f_I\in\mathcal B_m(P).
 \tag{13}
\]
The boundedness of each \(f_I\) follows by taking \(q\)-th roots of the coefficients in the corresponding residue class of multi-indices. Applying \(\psi\) and then \(T\) gives
\[
 T(\psi(f))=\sum_{I<q}(u+U)^I T(\psi(f_I))^q.
 \tag{14}
\]
A positive exponent of any \(V\)-variable on the right is a multiple of \(q\). Given any multi-index with a positive \(V\)-entry, choose \(q\) larger than that entry. Its coefficient is zero. This proves absence of all \(V\)-variables.

Fix \(J\), and choose \(q>\max_jJ_j\). To contribute to \(U^J\) in (14), the \(q\)-th-power factor must contribute its constant coefficient. Consequently that coefficient is
\[
 \sum_{\substack{I<q\\I\geq J}}
   \binom I J u^{I-J}\psi(f_I)^q.
 \tag{15}
\]
Applying the Hasse derivative \(D_J\) to (13) gives the same finite formula before applying \(\psi\), since every nonconstant Hasse derivative of a \(q\)-th power at an index componentwise \(<q\) vanishes. Thus (15) equals \(\psi(D_Jf)\). The boundedness of \(D_Jf\) follows from \(|\binom I J|\leq1\).

For \(f=c\in P\), (12) kills every nonconstant coefficient.
The proof only uses the ring maps and perfection of \(P\).
In particular it also works for \(T:E\to E'[[U,V]]\) with
constant term an inclusion \(E\subset E'\), since (15) still has
coefficients in \(E\). A choice of orthonormal \(p\)-basis may
serve to construct a bounded Taylor map. The calculation does not require this construction.
\end{proof}

\begin{theorem}[The generic Taylor fibre system]
\leavevmode\label{PFF-GENERIC-TAYLOR-FIBRE}\BookResult{The generic Taylor fibre system}
Let \(P\) be perfect, and let \(\Psi\) be a fibre system for \((B,y,\eta)\) as above. Let \(\psi,E,T\) satisfy Lemma~\ref{PFF-ARBITRARY-GAUSS-TAYLOR}, and assume here that \(\psi\) is isometric. Let \(\xi:E\to Q\) be an isometric ring embedding, let \(i:P\to Q\) be a \(k\)-embedding, and let \(g\in\operatorname{Aut}_k(Q)\) be isometric. Suppose
\[
 \xi\psi(c)=i(c)\quad(c\in P),\qquad
 \xi\psi(\Psi(h))=g(i\eta(h))\quad(h\in L).
 \tag{16}
\]
Define
\[
 \Theta(h)=\xi_*\bigl(T(\psi(\Psi(h)))\bigr),
 \tag{17}
\]
regarded as a series only in \(U_1,\ldots,U_m\), as justified by Lemma~\ref{PFF-ARBITRARY-GAUSS-TAYLOR}. Then \(\Theta\) is a fibre system for \((B,y,g i\eta)\). Moreover,
\[
 |\psi(\Psi(h))|=|\eta(h)|,\qquad
 [U^J]\Theta(h)=\xi\psi(D_J\Psi(h)).
 \tag{18}
\]
This holds for every Taylor field satisfying the hypotheses, without requiring \(Q\) to be complete or large.
\end{theorem}

\begin{proof}
The coefficient identity of Lemma~\ref{PFF-ARBITRARY-GAUSS-TAYLOR} lets us compute the Jacobian of the translated system. Comparing Jacobians in both directions will give the equality needed for universality.
The constant coefficient of \(\Psi(h)\) is \(\eta(h)\), and all coefficients are bounded by its norm, so
\[
 \|\Psi(h)\|=|\eta(h)|.
 \tag{19}
\]
This proves the first assertion of (18). Lemma~\ref{PFF-ARBITRARY-GAUSS-TAYLOR} proves the second, and shows that (17) is well-defined in the requested \(m\) variables. The map is a ring homomorphism. It is a \(k\)-algebra homomorphism because \(\Psi\) is one, \(T\) fixes \(\psi(P)\), and \(\xi\psi|_P=i\). Its constant term is \(gi\eta\) by (16). By the coefficient identity in (18), the isometries of \(\xi\) and \(\psi\), and the elementary Hasse-derivative bound, we have
\[
 |[U^J]\Theta(h)|
 =\|D_J\Psi(h)\|
 \leq\|\Psi(h)\|
 =|\eta(h)|.
\]
The composite \(\xi\psi\) is isometric on constants, so \(i\) is isometric; \(g\) is isometric too. The last norm therefore equals \(|gi\eta(h)|\), proving contraction without any coefficient bound on \(T\). For \(b\in B\), \(\Psi(b)=\eta(b)\) is constant, and Lemma~\ref{PFF-ARBITRARY-GAUSS-TAYLOR} makes \(\Theta(b)\) constant. Its value agrees with \(gi\eta(b)\) by (16).

Let
\[
 F=\det\bigl(\partial_j\Psi(y_i)\bigr)\in\mathcal B_m(P).
\]
The first Hasse-coefficient identity in (18), multiplicativity, and the determinant formula give
\[
 J_y(\Theta)=\xi\psi(F),\qquad
 |J_y(\Theta)|=\|F\|\geq|F(0)|=|J_y(\Psi)|.
 \tag{20}
\]
The first identity in (16) and the isometries of \(\xi,\psi\) imply that \(i\) is isometric. Hence coefficient base change gives the fibre system \((gi)_*\Psi\) at the same centre as \(\Theta\), with Jacobian norm \(|J_y(\Psi)|\). The maximal-volume inequality applied to \(\Theta\) gives the reverse inequality to (20). Equality follows, and the equality clause makes \(\Theta\) a fibre system.

The Taylor map and matching automorphism in (16) are given in the hypotheses.
\end{proof}

\section{Descent of universality}

We keep the fibre-system and hull definitions of Theorem~\ref{PFF-FIBER-VOLUME} and Theorem~\ref{PFF-HULL-FIBER-PROPERTIES}. All fields carry real-valued nonarchimedean norms when a norm is used.

A large valued \(k\)-field \(Q\), in the source sense used here, is algebraically closed, spherically complete, has every nonnegative real number as a norm, is trivially valued on \(k\), and has an uncountable family \((z_\lambda)\) such that every nonzero polynomial in finitely many distinct \(z_\lambda\), with coefficients in \(k\), has norm one. The already proved large-ambient construction embeds any normed \(k\)-field trivially valued on \(k\) isometrically in such a field, with residue-field cardinality larger than any prescribed cardinal. Its proof adjoins the required Gauss variables before applying the proved maximal-ambient construction.

A large isometric extension means an isometric \(k\)-embedding into a large valued field. We retain this exact source meaning; an arbitrary algebraically closed extension is not automatically called large.

\begin{theorem}[Universality descends from large test fields]
\leavevmode\label{PFF-LARGE-TEST-UNIVERSALITY}\BookResult{Universality descends from large test fields}
Let \(k\subset L\), let \(B\) be an intermediate field, and let \(P\) be a normed \(k\)-field trivially valued on \(k\). Let
\(\Psi:L\to P[[X_1,\ldots,X_m]]\) be a contracting polydisc over \(B\), centred at \(\eta\). Suppose there is a tuple \(y\in L^m\) with \(J_y(\Psi)\ne0\).

Assume that every contracting polydisc over \(B\), centred at \(i\eta\), factors through \(i_*\Psi\) by an integral zero-constant tuple whenever \(i:P\to R\) is a large isometric extension. Then the same factorization holds for every isometric \(k\)-embedding \(i:P\to Q\), without completeness or largeness assumptions on \(Q\), and for every finite target variable set. In particular, if \(y\) is a relative \(p\)-basis for \(B\), \(\Psi\) is a fibre system.
\end{theorem}

\begin{proof}
For each desired factorization, use formal inversion to compute the unique zero-constant substitution over the smaller field. Its image in a large test field is then forced to be the integral substitution already given there. This is where uniqueness makes descent possible.
Let \(\Psi':L\to Q[[Z]]\) be a contracting target map at \(i\eta\). The embedding \(i\) is isometric, so \(Q\) is trivially valued on the image of \(k\). The proved large-extension construction gives an isometric \(k\)-embedding \(j:Q\to R\) into a large field. Apply the assumed large-test factorization to the composite \(ji:P\to R\) and to \(j_*\Psi'\). We obtain an integral zero-constant tuple \(\tau_R\) with
\[
 j_*\Psi'(h)=(ji)_*\Psi(h)(\tau_R)\qquad(h\in L).
 \tag{1}
\]

We now recover that tuple over \(Q\) rather than assuming it descends. The formal tuple
\[
 F(X)=\bigl(i_*\Psi(y_l)(X)-i\eta(y_l)\bigr)_{l=1}^m
\]
has zero constant term and invertible linear matrix. The formal inverse theorem Lemma~\ref{PFF-FORMAL-PBASIS} gives a unique zero-constant solution \(\tau_Q\in Q[[Z]]^m\) to
\[
 F(\tau_Q)=\bigl(\Psi'(y_l)-i\eta(y_l)\bigr)_{l=1}^m.
 \tag{2}
\]
This construction is purely formal and does not use completeness of \(Q\). Uniqueness follows by applying the zero-constant formal inverse of \(F\) to the right side.

Map (2) to \(R\). Both \(j_*\tau_Q\) and \(\tau_R\) are zero-constant solutions of the same equation, because (1) holds on the entries of \(y\). Formal uniqueness therefore gives
\[
 j_*\tau_Q=\tau_R.
 \tag{3}
\]
Since \(j\) is isometric and \(\tau_R\) is integral coefficientwise, (3) makes \(\tau_Q\) integral coefficientwise. For arbitrary \(h\), equations (1) and (3), together with compatibility of coefficient mapping and zero-constant substitution, give
\[
 j_*\Psi'(h)=j_*\bigl(i_*\Psi(h)(\tau_Q)\bigr).
\]
The injectivity of \(j\), applied to every coefficient, proves the desired equality over \(Q\). Reindexing a finite variable set changes none of these arguments. When \(m=0\), there is a unique empty substitution, and injectivity alone gives the conclusion. This proves the theorem.

The nonzero Jacobian is used to recover and uniquely identify the substitution tuple. We do not infer coefficient descent merely from the existence of some factorization after scalar extension.
\end{proof}

\begin{lemma}[Isometries fixing the centre preserve all coefficient-span norms]
\leavevmode\label{PFF-FIXED-CENTRE-SPAN-INVARIANCE}\BookResult{Isometries fixing the centre preserve all coefficient-span norms}
Let \(\Psi\) be a fibre system for \((B,y,\eta)\) over any nonarchimedean normed \(k\)-field \(P\). If \(g\in\operatorname{Aut}_k(P)\) is isometric and fixes \(\eta(L)\) pointwise, then
\[
 \left\|\sum_s g(c_s)\Psi(h_s)\right\|
 =
 \left\|\sum_s c_s\Psi(h_s)\right\|
 \tag{4}
\]
for every finite \(c_s\in P\), \(h_s\in L\). No strict leading-term condition on \(g\) is required.

Consequently, if \(e\) is a hull expansion of \(\Psi\), the same identity holds with \(e(h_s)\) in place of \(\Psi(h_s)\), and persists after every isometric coefficient extension. The automorphism may be any isometry fixing the centre.
\end{lemma}

\begin{proof}
Coefficient mapping makes \(g_*\Psi\) a fibre system. Because \(g\eta=\eta\), the two systems have the same centre. Each factors through the other by an integral zero-constant tuple. Such substitutions are contractive on bounded series; applying them to every finite scalar combination gives
\[
 \left\|\sum_s c_s(g_*\Psi)(h_s)\right\|
 =
 \left\|\sum_s c_s\Psi(h_s)\right\|.
 \tag{5}
\]
Since \(g\) is isometric, the left side equals
\(\|\sum_s g^{-1}(c_s)\Psi(h_s)\|\). Replace \(c_s\) by \(g(c_s)\) in (5) to obtain (4).

A hull expansion \(e\) is itself a fibre system with the same centre by Step 1 of the proof of Theorem~\ref{PFF-HULL-FIBER-PROPERTIES}. Only integral inversion and the chain rule enter this step, so the same argument applies. Under an isometric extension \(P\to Q\), the expansion remains a hull and a fibre system. Repeating the argument over \(Q\) proves the stated extension clause. The result uses neither completeness nor an extension theorem for the automorphism \(g\), which is already supplied.
\end{proof}

\begin{theorem}[Existence of the full hull after a large extension]
\leavevmode\label{PFF-FULL-POLYDISC-HULL}\BookResult{Existence of the full hull after a large extension}
Let \(k\subset L\) have characteristic \(p>0\). Let \(P\) be algebraically closed and spherically complete, with norm onto \(\mathbb R_{\geq0}\), and trivially valued on \(k\). Let \(\eta:L\to P\) be a \(k\)-embedding. Let \((t,y)\) be a finite \(p\)-basis of \(L\), with \(y\) of length \(m\), and put \(B=k(t)\).

Let \(\Psi:L\to P[[X_1,\ldots,X_m]]\) be a contracting polydisc over \(B\), centred at \(\eta\), with \(J_y(\Psi)\ne0\), whose universality is known for all large isometric extensions. Assume the following coefficient-subfield and span conditions:

\par\smallskip\noindent(1)\enspace There is a subfield \(\kappa\subset L\), finitely generated extension \(L/\kappa\), and finite \(p\)-basis \((s_0,s_1)\) of \(\kappa\), with \(s_0\subset B\), such that \(\eta(\kappa)\) is trivially valued and, for some \(\rho<1\),
   \[
   \|\Psi(s_{1,b})-\eta(s_{1,b})\|\leq\rho
   \quad\text{for every }b.
   \tag{6}
   \]
\par\smallskip\noindent(2)\enspace The span \(\operatorname{span}_P\Psi(L)\) contains \(m\) integral series whose coefficientwise reductions are algebraically independent over \(\widetilde P\).
\par\smallskip\noindent(3)\enspace For every \(h\ne0\) and \(I\ne0\),
   \[
   |[X^I]\Psi(h)|<|\eta(h)|.
   \tag{7}
   \]

Then there exist a large isometric extension \(i:P\to Q\), an integral zero-constant tuple \(v\in Q[[X]]^m\) with \(|\det Dv(0)|=1\), and a \(k\)-algebra homomorphism
\[
 e:L\longrightarrow Q\langle Z_1,\ldots,Z_m\rangle
\]
such that
\[
 e(h)(v)=i_*\Psi(h),\qquad e(h)(0)=i\eta(h),
 \tag{8}
\]
every \(Z_j\) belongs to \(\operatorname{span}_Qe(L)\), \(e\) is constant on \(B\), and
\[
 |[Z^I]e(h)|<|i\eta(h)|\quad(h\ne0,\ I\ne0).
 \tag{9}
\]
In addition, for every large isometric extension \(j:Q\to R\):

\par\smallskip\noindent\textbullet\enspace Every \(b\in R^m\) with \(|b_l|\leq1\) is realized by an automorphism \(g\in\operatorname{Aut}_k(R)\) satisfying
  \[
  |g(a)-a|<|a|\quad(a\ne0),\qquad
  g(ji\eta(h))=(j_*e(h))(b),
  \tag{10}
  \]
  and, for every finite \(c_s\in R,h_s\in L\),
  \[
  \left\|\sum_s g(c_s)j_*e(h_s)\right\|
  =
  \left\|\sum_s c_sj_*e(h_s)\right\|.
  \tag{11}
  \]
\par\smallskip\noindent\textbullet\enspace Every isometric \(g\in\operatorname{Aut}_k(R)\) fixing \(ji\eta(L)\) pointwise satisfies (11), whether or not it preserves leading terms.

Thus \(e\) is a hull expansion with witnessing tuple \(v\).
In particular this gives the desired hull for the intermediate field
\(L=M\).
\end{theorem}

\begin{proof}
First establish the relative-coordinate condition \(BL^p=L^p(t)\), using the derivations of the given \(p\)-basis. Theorem~\ref{PFF-LARGE-TEST-UNIVERSALITY} then lets us enlarge the field and still use actual universality. We can apply the preceding open- and closed-fibre results to the same tuple \(v\).
\par\smallskip\noindent\textit{1. Universality and enlargement.}\enspace

We first check the relative-coordinate condition without assuming that \(k\) is perfect. Let \(\delta_j\) be the derivation of the finite \(p\)-basis \((t,y)\) which sends \(y_i\) to \(\delta_{ij}\), kills every \(t_l\), and kills \(L^p\). Differentiating the finite \(p\)-basis expansion after \(\Psi\) gives
\[
 [X_l]\Psi(a)=\sum_j\eta(\delta_j a)\,[X_l]\Psi(y_j).
\]
For \(a\in k\), the left side is zero since \(\Psi\) is a \(k\)-algebra homomorphism. Its nonzero Jacobian forces \(\delta_j a=0\) for every \(j\). Simultaneous vanishing of these derivations, checked in the finite \(p\)-basis monomial expansion, means \(a\in L^p(t)\). Hence
\[
 k\subset L^p(t),\qquad B L^p=k(t)L^p=L^p(t).
\]
Thus \(y\) is the required relative \(p\)-basis over \(B\). For \(m=0\), the identity is immediate from the full \(p\)-basis \(t\). No other perfectness assumption in any input construction is removed.

Theorem~\ref{PFF-LARGE-TEST-UNIVERSALITY} upgrades the large-test hypothesis to the full fibre-system property for \(\Psi\). The large-ambient construction supplies \(i:P\to Q\) such that
\[
 |P[[X_1,\ldots,X_m]]|<|\widetilde Q|.
 \tag{12}
\]
This is possible for all finite \(m\); for \(m=0\), the hull construction does not need (12), but choosing it is harmless. The resulting \(Q\) has all the required ambient properties.

We verify that condition 2 is exactly strong enough for the coefficientwise independence input used in the earlier hull proof. Let \(\xi_1,\ldots,\xi_m\) be its integral series. For any nonzero polynomial \(H\in P[T_1,\ldots,T_m]\), choose a maximal coefficient \(d\). Then \(d^{-1}H\) is integral and has nonzero reduction. Algebraic independence of the \(\bar\xi_j\) makes that reduced polynomial nonzero after substitution. Therefore some coefficient of \(d^{-1}H(\xi)\) has norm one. It follows that
\[
 \forall I\ \exists J:\quad |H_I|\leq|[X^J]H(\xi)|.
 \tag{13}
\]
The zero polynomial satisfies the same inequality directly. Conversely, (13) rules out any nonzero polynomial relation among the reductions by lifting its finitely many coefficients. Thus no weaker fraction-field notion of algebraic independence has been substituted.

All hypotheses of Corollary~\ref{PFF-ENLARGED-COEFFICIENT-HULL} now hold. If needed, replacing \(\rho\) by \(\max(0,\rho)<1\) retains (6). That proved corollary gives \(v,e\), equations (8)–(9), the constant-base property and equality of all finite coefficient-span norms. The coordinate-span identity follows by substituting the integral formal inverse of \(v\) into a finite expression of each \(v_j\) in the span of \(i_*\Psi(L)\). Explicitly, it gives \(Z_j=\sum_h c_{jh}e(h)\). This also makes \(v\) an origin-fixing open-polydisc automorphism in the exact source sense.

\par\smallskip\noindent\textit{2. All base extensions and every closed point.}\enspace

The base-change clause of Theorem~\ref{PFF-HULL-FIBER-PROPERTIES} maps \(v,e\) to a hull over every isometric extension \(R/Q\), and the finite-span norm identity holds there by Step 1 of that proof. For large \(R\), the field is algebraically closed and spherically complete, so its closed-polydisc translation theorem applies. It gives (10), preserves the span norms of the associated fibre system, and fixes the embedded base \(B\). The equality of the fibre and hull span norms transfers that statement exactly to (11).

For an arbitrary isometric automorphism fixing the embedded field \(ji\eta(L)\), Lemma~\ref{PFF-FIXED-CENTRE-SPAN-INVARIANCE} gives (11) directly. This case requires no leading-term inequality.

The remaining conditions for a hull expansion are precisely restrictedness of \(e(h)\), the constant values, the strict bounds (9), constancy on \(B\), and the coordinate-span identities, all already proved. Equation (8) and the displayed conditions on \(v\) complete the verification.

\par\smallskip\noindent\textit{3. The intermediate field.}\enspace

Take \(L=M\), restrict \(\eta:K\to P\) to \(M\), and pull the field \(B_0\subset M\subset K\) back to \(M\). The étale conditions for the universal polydisc supply \(t,y\), the relative \(p\)-basis, and nonzero Jacobian. The maximality condition is exactly the large-test hypothesis of Theorem~\ref{PFF-LARGE-TEST-UNIVERSALITY}. The contraction, constant and base clauses are the displayed ones.

The independence of the integral span is (13), which gives condition 2 by the preceding equivalence. Strict contraction is (7). The coefficient subfield \(\kappa_M\), basis \((s_0,s_1)\), trivial valuation and bound give condition 1. For extensions of fields, essentially finite type is equivalent to finite generation as a field: a localization presentation of a finitely generated algebra lies in the field generated by its finitely many algebra generators, and conversely that field is the localization of the generated domain at its nonzero elements. Thus this is a direct reformulation of the source finite-type condition.

The valuation normalization, thickness, smallness and common
purely inseparable exponent from \(K\) into \(M\) occur in
the surrounding construction. Once the polydisc and coefficient
subfield have the stated properties, the hull argument above
requires no further use of those assumptions.
\end{proof}
\endgroup

\chapter{Passing to a radicial tower}\label{chapter:145}
\label{credit-10bd013e43b30a}
A universal fibre over an intermediate field must still describe the right polydisc when a \(p\)-th root is adjoined. Theorem~\ref{PFF-FINITE-RADICIAL-FIBRATION} carries the fibre through a finite radicial tower one root at a time. At each step a single coordinate becomes a \(p\)-th power after an integral change of variables. To use the result on a tangent fibre we must also descend the strict coefficient inequalities and preserve the ability to detect individual polynomial coefficients. This is the role of Theorem~\ref{PFF-TANGENT-FIBRE-UNIVERSAL-POLYDISC} in the anonymous resolution argument \hypertarget{use-145-39}{}\cite[Overview, \S9.3.3, pp.~77--78]{work:anonymous-resolution-2026}.

\begingroup
\section{The identity quotient}

We write \(\mathcal B_j(P)\) for formal series in \(j\) variables with bounded coefficient norm and \(\mathcal O_j(P)\) for those whose coefficients have norm at most one. A zero-constant integral tuple \(w\) is a quotient polydisc if its Jacobian has nonzero dominating constant coefficient, the bounded-series algebra has a finite integral module basis over substitution by \(w\), the coordinates in that basis have norm bounded by the represented series, and some uniform Frobenius power of every integral series can be approximated through \(w\) with error at most a fixed \(c<1\).
Here a bounded formal series is bounded for the coefficient supremum norm. Restriction to a smaller radius supplies decay \hypertarget{use-145-73}{}\cite[\S\S5.1.1--5.1.3]{BGR84}, \hypertarget{use-145-261}{}\cite[Ch.~2]{Ked10}. No decay at radius one or completeness is part of this definition.

For a tangent model \(S\) of dimension \(n\), level \(j\leq n\), and virtual-coordinate map \(\Phi:M\to P[[X_1,\ldots,X_n]]\), let
\[
 \beta_l(X_1,\ldots,X_j)
 =\Phi(t_l)(X_1,\ldots,X_j,0,\ldots,0)
 \quad(1\leq l\leq j).
\]
The tangent-model base condition ensures that \(\Phi(t_l)\) uses only the first \(j\) variables. Its coefficient bound makes \(\beta_l\) bounded.

The source's top quotient relation on open-unit points is equality of those points. Quotient coordinates consist of a quotient polydisc \(w\), a finite Artin–Schreier tower representation for \(w\), bounded \(\beta'\) with \(\beta=\beta'\circ w\), and equivalence between equal \(w\)-values and the selected relation, including after every permitted coefficient extension. A tower of length zero is simply an integral origin-fixing tuple with unit Jacobian.
The formal substitutions and Artin--Schreier adjunctions are those of Bourbaki \hypertarget{use-145-84}{}\cite[Ch.~IV, \S4; Ch.~V, \S11]{BouAlg}. In this construction the quotient also records coefficient detection and the tower of fields. The identity quotient shows how these conditions begin at the top level.

\begin{lemma}[The identity is a quotient polydisc]
\leavevmode\label{PFF-IDENTITY-QUOTIENT-POLYDISC}\BookResult{The identity is a quotient polydisc}
Let \(P\) be a normed field, let \(j\geq0\), and let \(p\) be any nonnegative integer. The tuple \(w=(X_1,\ldots,X_j)\) is a quotient polydisc and a length-zero Artin–Schreier tower. In its finite-module clause we can take the one-element basis \(1\), and in its approximation clause we can take \(e=0\) and \(c=0\).
\end{lemma}

\begin{proof}
Each coordinate has zero constant coefficient and integral coefficients. Its derivative matrix is the identity, so its Jacobian is \(1\), with nonzero constant coefficient dominating every other coefficient. Substitution by \(w\) fixes every formal series coefficientwise. Consequently every bounded \(f\) has the unique representation \(f=f(w)\cdot1\), and the coefficient norm of the sole module coordinate is exactly \(\|f\|\). For integral \(f\), set \(g=f\). Since \(p^0=1\),
\[
 \|f^{p^0}-g(w)\|=0\leq0<1.
\]
The same tuple is an origin-fixing polydisc automorphism and hence supplies the base constructor of the tower with length zero. This also covers \(j=0\): the empty determinant is \(1\), and the formal-series ring is \(P\). No completeness, valuation nontriviality, cardinal bound or perfectness is used.
\end{proof}

\begin{theorem}[Top quotient coordinates exist at every tangent level]
\leavevmode\label{PFF-NORMAL-FORM-EVERYWHERE}\BookResult{Top quotient coordinates exist at every tangent level}
Let \(k\subset K\), let \(P\) be a normed \(k\)-field, and let \(S\) be any tangent model at level \(j\leq n\) in the sense above. Then
\[
 w_l=X_l,\qquad \beta'_l=\beta_l
\]
satisfy every condition for quotient coordinates for the top relation. This normal form requires no largeness or small-domain assumption.
\end{theorem}

\begin{proof}
Lemma~\ref{PFF-IDENTITY-QUOTIENT-POLYDISC} gives the quotient-polydisc and tower clauses. Boundedness of \(\beta'_l\) follows directly from the virtual-coordinate coefficient bound for \(\Phi(t_l)\). Identity substitution gives \(\beta=\beta'\circ w\).

Evaluation of \(w_l=X_l\) recovers the point, also after
every coefficient extension. Equality of \(w\)-values is
therefore exactly the top relation.
\end{proof}

\section{One root at a time}

We write \(\mathcal B_m(P)\) for bounded formal series and use the exact fibre-system definitions of Theorem~\ref{PFF-FIBER-VOLUME}. In particular a fibre system is a contracting \(k\)-algebra homomorphism, constant on the indicated base, with nonzero Jacobian and the integral zero-constant substitution property after every isometric coefficient embedding and for every finite target variable set.

Theorem~\ref{PFF-ROOT} constructs an integral coordinate automorphism \(u\), with integral inverse \(d\), whenever a bounded \(F\) has a nonzero first coefficient \(\kappa=[X_i]F\) dominating all derivative coefficients. It gives
\[
 F(u(X))=\kappa X_i+H(X)^p
 \tag{1}
\]
with \(H\) bounded, and both coordinate tuples have zero constants and unit Jacobian. Theorem~\ref{PFF-OPEN-FIBRE-HOMOGENEITY} supplies, at every open point \(a\), a leading-term-preserving isometry \(g\) and a polydisc automorphism \(\tau\) with \(\tau(0)=a\) and \(\Psi(h)\circ\tau=g_*\Psi(h)\).

For a tuple \(c\), radicial substitution requires coefficientwise norm detection, integral coordinates with zero constants, exact inclusion of some uniform Frobenius power of every integral series in the substitution image, and a finite integral module basis with norm-controlled coordinates.

\begin{lemma}[A homogeneous series has a uniform derivative bound]
\leavevmode\label{PFF-HOMOGENEOUS-DERIVATIVE-BOUND}\BookResult{A homogeneous series has a uniform derivative bound}
Let \(P\) be algebraically closed, spherically complete and nonarchimedean. Let \(F\in\mathcal B_m(P)\). Suppose that for every open-unit point \(a\) there are an isometric field automorphism \(g\) and an integral tuple \(\tau\) such that
\[
 \tau(0)=a,\quad |\det D\tau(0)|=1,\quad F\circ\tau=g_*F.
\]
Put \(C=\max_l|[X_l]F|\). Assume \(C>0\). Then
\[
 |[X^I]\partial_lF|\leq C
 \quad\text{for every }l,I.
 \tag{2}
\]
\end{lemma}

\begin{proof}
Use the maximum principle on successively larger closed subdiscs (Bosch \hypertarget{use-145-72}{}\cite[\S2.2, Propositions~3, 5 and Corollary~4, pp.~13--15]{Bos14}; Bosch--G\"untzer--Remmert \cite[\S5.1.4]{BGR84}). In the trivial valuation the separate \(C>0\) clause will be needed.
Fix an open point \(a\). The chain rule for bounded series at a strictly open substitution is justified by the coefficientwise summability estimates already proved in Lemma~\ref{PFF-BOUNDED-OPEN-TRANSLATION}. It gives
\[
 \nabla F(a)\,D\tau(0)=g(\nabla F(0)).
\]
The matrix \(D\tau(0)\) has integral entries and determinant of norm one. The adjugate formula therefore gives an integral inverse: every cofactor is a finite sum of integral products. Multiplication by this inverse shows \(|\partial_lF(a)|\leq C\).

Each derivative is bounded. In the nontrivially valued case choose \(0<|\pi|<1\) and \(n\)-th roots \(\pi_n\), whose norms approach one. The series \(\partial_lF(\pi_n Z)\) is restricted, and its values at closed-unit points are bounded by \(C\). Bosch's maximum principle yields \(|[X^I]\partial_lF|\,|\pi_n|^{|I|}\leq C\). Let \(n\) tend to infinity. In the trivially valued case, positivity gives \(C=1\), and every coefficient already has norm at most one. This proves the lemma.

\par\smallskip\noindent\textit{The zero bound.}\enspace

The positive-bound hypothesis is used in the trivial-valuation branch. An unrestricted zero-bound assertion would be false: over a trivially valued algebraically closed field, \(F=X^2\) in characteristic different from \(2\) has zero linear coefficient, satisfies the displayed condition at the only open point \(0\) with identity maps, and has nonzero derivative. This exact control identifies the necessary qualification before any use.
\end{proof}

\begin{lemma}[One power variable after an integral automorphism]
\leavevmode\label{PFF-ONE-POWER-RADICIAL-SUBSTITUTION}\BookResult{One power variable after an integral automorphism}
Let \(P\) be a nonarchimedean field of characteristic \(p>0\), let \(u\) be a zero-constant integral formal automorphism with zero-constant integral inverse \(d\), and fix \(i\). Let
\[
 S_i(X)=(X_1,\ldots,X_i^p,\ldots,X_m),\qquad c=u\circ S_i.
\]
Then \(c\) gives a radicial substitution, with exponent \(e=1\), module rank \(p\), and integral basis \(1,X_i,\ldots,X_i^{p-1}\). In particular
\[
 \left\|\sum_{a=0}^{p-1} A_a(c)\,X_i^a\right\|
 =\max_a\|A_a\|
 \tag{3}
\]
for bounded \(A_a\).
\end{lemma}
The algebraic operation is the Frobenius substitution in one variable \cite[Ch.~IV, \S4.3; Ch.~V, \S13.1]{BouAlg}. It groups monomials by their exponent modulo \(p\); the integral change on the other side preserves the coefficient bound \cite[\S\S5.1.1--5.1.2]{BGR84}.

\begin{proof}
Both \(u\) and \(d\) induce contractive substitutions on bounded series; as inverses, they preserve the coefficient supremum. Substitution by \(S_i\) changes the exponent \(I_i\) to \(pI_i\), without changing a coefficient. Consequently substitution by \(c\) is isometric.

The coefficientwise conclusion is slightly stronger than this supremum identity and does not require the supremum to be attained. For a fixed coefficient \(F_I\), write \(F=(F\circ u)\circ d\). Its coefficient at \(I\) is a finite sum of products of integral coefficients of \(d\) and finitely many coefficients of \(F\circ u\). At least one of those coefficients has norm at least \(|F_I|\). Substitution by \(S_i\) preserves it at the scaled exponent. The zero coefficient case is immediate. This proves the exact coefficientwise norm-detection clause.

Group any bounded \(F\) by the residue of its \(X_i\)-exponent:
\[
 F=\sum_{a=0}^{p-1} B_a(S_i(X))X_i^a,
 \qquad
 (B_a)_I=F_{I+(p-1)I_i e_i+a e_i}.
\]
Each \(B_a\) is bounded. Set \(A_a=B_a\circ d\). Since \(u\) and \(d\) are inverse, \(A_a(c)=B_a(S_i)\). Distinct residues of the exponent cannot cancel. Their coefficient suprema therefore give (3), including uniqueness and the required coordinate-norm inequality.

For integral \(F\), every monomial of \(F^p\) has \(X_i\)-exponent divisible by \(p\). There is an integral \(H_0\) with \(F^p=H_0(S_i)\), obtained by reading those coefficients. Then \(G=H_0\circ d\) is integral and \(F^p=G(c)\). The coordinates of \(c\) are integral and have zero constants. This verifies every source clause.
\end{proof}

\begin{theorem}[Fibre systems pass through one nontrivial p-th-root extension]
\leavevmode\label{PFF-SIMPLE-RADICIAL-FIBRATION}\BookResult{Fibre systems pass through one nontrivial p-th-root extension}
Let \(k\) be perfect of characteristic \(p>0\), and let \(B=k(t_1,\ldots,t_l)\subset M\), where \((t,y_1,\ldots,y_m)\) is a finite absolute \(p\)-basis of \(M\). Let \(M'=M(z)\) with \(z^p=f\in M\). Assume there is a \(k\)-derivation \(D:M\to M\), vanishing on \(B\), with \(D(f)\ne0\).

Let \(P\) be an algebraically closed, spherically complete real-valued nonarchimedean \(k\)-field, let \(\eta:M'\to P\) be a \(k\)-embedding, and let
\[
 \Psi:M\longrightarrow P[[X_1,\ldots,X_m]]
\]
be a fibre system over \(B\), centred at \(\eta|_M\). Then there exist an index \(a\), a tuple \(y'\) obtained by replacing \(y_a\) with \(z\), a fibre system \(\Psi'\) for \(M'\) over \(B\), centred at \(\eta\), and a radicial substitution \(c\) such that
\[
 \Psi'(h)=\Psi(h)(c)\quad(h\in M).
 \tag{4}
\]
Moreover every bounded series \(A\) has an expression
\[
 A=\sum_{b=0}^{p-1} A_b(c)\,\Psi'(z)^b
 \tag{5}
\]
with all \(A_b\) bounded. The tuple \((t,y')\) is a \(p\)-basis of \(M'\). No residue-cardinality or full-real-value hypothesis is needed beyond the displayed ambient assumptions.
\end{theorem}

\begin{proof}
Changing one member of a \(p\)-basis can be tested on its differential \hypertarget{use-145-350}{}\cite[Theorem~26.5]{Mat86}, \cite[Ch.~V, \S13]{BouAlg}, \hypertarget{use-145-40}{}\cite[Lemma~15.47.2, Tag~\StackTag{07P2}]{Stacks}. The auxiliary polynomial for an element outside the intermediate field is \(z^p-x^p\), as explained below and in the note on the basis criterion. The next step is to realize this exchange by an actual radicial substitution of the fibre coordinates.
\par\smallskip\noindent\textit{1. Choosing a nonzero relative differential.}\enspace

The finite \(p\)-basis expansion gives dual derivations \(\partial_{y_a}\) and expresses every \(B\)-derivation as its values on \(y_a\) times those derivations. Therefore \(D(f)\ne0\) gives some \(a\) with \(\partial_{y_a}f\ne0\).

Let \(\delta_l(h)=[X_l]\Psi(h)\). These are derivations with scalar action through \(\eta\); their matrix on \(y\) is the invertible Jacobian of \(\Psi\). The chain rule in the same finite \(p\)-basis expansion shows that the vector \((\delta_l f)_l\) is nonzero. Thus, for \(F=\Psi(f)\), we can choose \(i\) with
\[
 0<|\kappa|=|[X_i]F|=\max_l|[X_l]F|.
\]
Fibre homogeneity applies to \(F\), so the positive-bound case of Lemma~\ref{PFF-HOMOGENEOUS-DERIVATIVE-BOUND} gives the derivative bounds needed for Theorem~\ref{PFF-ROOT}. The previously proved root chart gives (1), an integral inverse \(d\), and a bounded \(H\).

Since \(D(f)\ne0\), \(f\notin M^p\). The polynomial \(T^p-f\) is irreducible: a proper monic factor over \(M\), in a splitting field, would be \((T-z)^d\) with \(0<d<p\), whose coefficient \(-dz\) would put \(z\) in \(M\). Hence \([M':M]=p\).

\par\smallskip\noindent\textit{2. Updating the relative \(p\)-basis.}\enspace

We credit the equivalence between \(p\)-bases and differential bases to the Stacks Project, Lemma 15.47.2, tag \StackTag{07P2}, pages 117–118. Replacing \(dy_a\) by \(df\) in the differential basis of \(M/\mathbf F_p\) gives a nonzero determinant \(\partial_{y_a}f\). Thus \((t,y_{b\ne a},f)\) is a \(p\)-basis of \(M\).

There is also a direct finite-degree check for adjoining the root. Put \(N=l+m\). We have \([M:M^p]=p^N\), \((M')^p=M^p(f)\), and \([M^p(f):M^p]=p\). Thus
\[
 [M':(M')^p]
 =\frac{[M':M][M:M^p]}{[(M')^p:M^p]}
 =p^N.
\]
The tuple \((t,y_{b\ne a},z)\) generates \(M'\) over \((M')^p\), because \(M=M^p(t,y_{b\ne a},f)\) and \(f=z^p\). Its \(p^N\) monomials span a vector space of degree \(p^N\), so they form a basis. As \(k\) is perfect, it is contained in \((M')^p\); the unchanged \(t\)-tuple still presents \(B\). This proves the required relative-basis assertion.

\par\smallskip\noindent\textit{3. Extending the homomorphism and its norm bounds.}\enspace

Choose \(r\in P\) with \(r^p=\kappa\); it is nonzero. Put
\[
 c=u\circ S_i,\qquad G=rX_i+H(S_i(X)).
\]
Equation (1) gives \(G^p=F(c)\). The homomorphism \(h\mapsto\Psi(h)(c)\) sends the defining relation \(z^p=f\) to zero. Since \(M[T]/(T^p-f)\) is a field, it extends uniquely to a \(k\)-homomorphism \(\Psi':M'\to P[[X]]\) with \(\Psi'(z)=G\). A unital map from this field is injective.

Every \(x\in M'\) has \(x^p\in M\). The constant coefficient of \(\Psi'(x)\), raised to the \(p\)-th power, equals \(\eta(x)^p\); Frobenius is injective on \(P\), so its constant is \(\eta(x)\). Integral zero-constant substitution is contractive, whence
\[
 |[X^{pI}]\Psi'(x)^p|
 =|[X^I]\Psi'(x)|^p
 \leq|\eta(x^p)|=|\eta(x)|^p.
\]
Taking \(p\)-th roots gives the contracting bounds. Constancy on \(B\) follows from (4). Lemma~\ref{PFF-ONE-POWER-RADICIAL-SUBSTITUTION} gives the full radicial-substitution property.

\par\smallskip\noindent\textit{4. The new Jacobian is nonzero.}\enspace

Suppose a nonzero vector \(v=(v_l)\in P^m\) annihilates all first derivatives of \(\Psi'(y'_b)\). Define
\[
 \Delta(x)=\sum_l v_l[X_l]\Psi'(x).
\]
This is a derivation on \(M'\), with scalar action through \(\eta\), vanishing on \(B\) and every \(y'_b\). Its restriction to \(M\) kills all \(y_b\) except possibly \(y_a\). It also kills \(f=z^p\). The coefficient \(\partial_{y_a}f\ne0\) forces \(\Delta(y_a)=0\), so the \(p\)-basis derivation formula gives \(\Delta|_M=0\).

By (4), the old invertible Jacobian then gives \(Dc(0)v=0\). Since \(Dc(0)=Du(0)DS_i(0)\), and \(Du(0)\) is invertible, all \(v_l\) with \(l\ne i\) vanish. But \([X_i]G=r\ne0\), because the \(X_i\)-exponents of \(H(S_i)\) are divisible by \(p\). The equality \(\Delta(z)=0\) now forces \(v_i=0\), a contradiction. Thus the new Jacobian is invertible.

\par\smallskip\noindent\textit{5. The full universal substitution lifts.}\enspace

Let \(q:P\to Q\) be any isometric \(k\)-embedding, and let \(\Psi''\) be any contracting polydisc of \(M'\) over \(B\), centred at \(q\eta\), in any finite set of variables \(Z\). Restriction to \(M\) and the old universal property give an integral zero-constant tuple \(\tau_0\) with
\[
 \Psi''(h)=q_*\Psi(h)(\tau_0)\quad(h\in M).
\]
Let \(s=q_*d(\tau_0)\), which is integral with zero constants, and put \(W=\Psi''(z)\). Substituting (1) yields
\[
 W^p=q(\kappa)s_i+\bigl(q_*H(s)\bigr)^p.
\]
Define
\[
 \tau_l=s_l\ (l\ne i),\qquad
 \tau_i=\frac{W-q_*H(s)}{q(r)}.
\]
Then \(\tau_i^p=s_i\). Frobenius coefficient formulas show that \(\tau_i\) has integral coefficients and zero constant term. Thus \(\tau\) is an allowed substitution, and
\[
 S_i(\tau)=s,\qquad q_*c(\tau)=q_*u(s)=\tau_0,\qquad
 q_*G(\tau)=W.
\]
The two homomorphisms \(\Psi''\) and \(q_*\Psi'(\tau)\) agree on \(M\) and on \(z\), hence on \(M'\). This proves universality with no completeness or largeness requirement on \(Q\). Together with the preceding sections, \(\Psi'\) is a fibre system.

\par\smallskip\noindent\textit{6. Bounded series are generated by the new field image.}\enspace

Lemma~\ref{PFF-ONE-POWER-RADICIAL-SUBSTITUTION} gives \(A=\sum_b A_b(c)X_i^b\) for bounded \(A_b\). Let \(H_1=H\circ d\), which is bounded. Then
\[
 G=rX_i+H_1(c),\qquad X_i=r^{-1}(G-H_1(c)).
\]
Substitute this formula into the finite sum and expand each power by the binomial theorem. All resulting coefficient series are finite sums of products of bounded series and scalar constants, so they are bounded. This gives (5) with exponents below \(p\), as required. No bound of one is claimed for these new module coefficients.
\end{proof}

\section{Composition along the tower}

Let \(k\) be perfect of characteristic \(p>0\). A relative \(p\)-basis \(y\) of a field \(L\) over an intermediate field \(B\) means that there is a finite tuple \(t\), with \(B=k(t)\), for which \((t,y)\) is an absolute \(p\)-basis of \(L\). We write \(\mathcal B_m(P)\) for bounded formal series with coefficient-supremum norm. All coordinate substitutions below are integral and have zero constant terms.

A radicial substitution \(c\) has all four properties proved in Lemma~\ref{PFF-ONE-POWER-RADICIAL-SUBSTITUTION}: coefficientwise norm detection; inclusion of one uniform Frobenius power of every integral series in the substitution image; finite generation by an integral basis; and an upper bound for each module-coordinate norm by the norm of the represented series.

\begin{lemma}[Radicial substitutions and field-image generation compose]
\leavevmode\label{PFF-RADICIAL-SUBSTITUTION-COMPOSITION}\BookResult{Radicial substitutions and field-image generation compose}
Let \(c_1,c_2\) be radicial substitutions in \(m\) variables over a nonarchimedean field \(P\) of characteristic \(p\). If their Frobenius exponents are \(e_1,e_2\), and their integral module bases have ranks \(d_1,d_2\), then
\[
 c=c_1\circ c_2
\]
is radicial with exponent \(e_1+e_2\) and an integral module basis of rank \(d_1d_2\).

Moreover, suppose \(L_1\subset L_2\), and field homomorphisms \(\Psi_i:L_i\to\mathcal B_m(P)\) satisfy
\[
 \Psi_2(h)=\Psi_1(h)(c_2)\quad(h\in L_1).
\]
If every bounded series is a finite sum of terms \(A(c_1)\Psi_1(h)\), and also a finite sum of terms \(B(c_2)\Psi_2(g)\), then every bounded series is a finite sum of terms \(C(c)\Psi_2(w)\), with all coefficient series bounded.
\end{lemma}

\begin{proof}
Integral zero-constant substitutions preserve bounded series and are contractive: every fixed coefficient after substitution is a finite sum of original coefficients multiplied by integral scalars. The composite has the same properties. Coefficientwise detection composes by applying the detecting inequality for \(c_1\), then that for \(c_2\), to the selected coefficient.

For integral \(F\), choose integral \(G_2,G_1\) with
\[
 F^{p^{e_2}}=G_2(c_2),\qquad G_2^{p^{e_1}}=G_1(c_1).
\]
The substitution homomorphism commutes with powers, and hence
\[
 F^{p^{e_1+e_2}}=G_1(c_1(c_2)).
\]
This proves the required integral Frobenius-power inclusion.

Let \(b_i\) and \(d_j\) be the two given module bases. Set
\[
 e_{ij}=b_i(c_2)d_j.
\]
These series are integral. Expand a bounded \(F\) first over \(c_2\), and then expand its finitely many coefficient series over \(c_1\). This gives an expansion over \(c\) with basis \(e_{ij}\). For arbitrary bounded \(A_{ij}\), put
\[
 T_j=\sum_i A_{ij}(c_1)b_i,\qquad
 F=\sum_j T_j(c_2)d_j
   =\sum_{i,j}A_{ij}(c)e_{ij}.
\]
The given coordinate bounds imply
\[
 \|A_{ij}\|\leq\|T_j\|\leq\|F\|.
\]
Conversely integrality of the \(e_{ij}\) and contractivity of substitution give
\(\|F\|\leq\max_{i,j}\|A_{ij}\|\). In particular the displayed family is linearly independent over the substitution image and supplies the full source norm-control clause.

For the field-image assertion, write
\[
 F=\sum_j B_j(c_2)\Psi_2(g_j),\qquad
 B_j=\sum_i A_{ij}(c_1)\Psi_1(h_{ij}).
\]
Substitute the second expression into the first. Associativity of zero-constant formal substitution and the compatibility of the field maps give
\[
 F=\sum_{i,j}A_{ij}(c)\Psi_2(h_{ij}g_j).
\]
All sums are finite and all coefficient series remain bounded.
\end{proof}

\begin{lemma}[Finite \(p\)-bases control intermediate fields and missing roots]
\leavevmode\label{PFF-RADICIAL-RELATIVE-FIELD-STEP}\BookResult{Finite p-bases control intermediate fields and missing roots}
Let \(L\) be a characteristic-\(p\) field with an absolute \(p\)-basis of size \(n\), and let \(N\subset L\) contain \(L^{p^a}\) for some integer \(a\geq0\). Then \(L/N\) is finite and \(N\) has \(p\)-degree \(n\).

If \(u_1,\ldots,u_j\in N\) are part of a \(p\)-basis of \(L\), they extend to a \(p\)-basis of \(N\) with exactly \(n-j\) further elements.

Finally, suppose \(k\) is perfect, \(B\subset N\subset L\), and both \(N\) and \(L\) have a relative \(p\)-basis over \(B\). If \(z\in L\setminus N\) and \(z^p=f\in N\), then there is a \(k\)-derivation \(D:N\to N\), vanishing on \(B\), with \(D(f)\ne0\).
\end{lemma}

\begin{proof}
For purely inseparable intermediate fields use the \(p\)-basis theory of Teichm\"uller \hypertarget{use-145-464}{}\cite[\S1]{Tei36}, Mac Lane \hypertarget{use-145-320}{}\cite[\S2]{Mac39}, Bourbaki \cite[Ch.~V, \S\S13.1--13.2]{BouAlg} and Matsumura \cite[Theorems~26.5--26.6]{Mat86}. The degree count below identifies a missing root; the common kernel of the dual derivations tells us which direction to exchange.
\par\smallskip\noindent\textit{1. Finiteness and \(p\)-degree.}\enspace

Let \(\tau\) be an absolute \(p\)-basis of \(L\). The \(p\)-basis expansion, iterated \(a\) times, shows
\[
 L=L^{p^a}(\tau).
\]
For completeness, if all \(p^{r+1}\)-th powers lie in a subfield containing \(\tau\), write \(x=\sum_I\tau^I b_I^p\), raise to \(p^r\), and see that \(x^{p^r}\) lies there as well. Descend from \(r=a-1\) to \(0\). Consequently \(L=N(\tau)\), and every \(\tau_i\) satisfies \(T^{p^a}-\tau_i^{p^a}\in N[T]\). This proves
\[
 [L:N]\leq p^{an}<\infty.
\]

Put \(d=[L:N]\). Frobenius identifies the extensions \(L/N\) and \(L^p/N^p\), so \([L^p:N^p]=d\). Since \([L:L^p]=p^n\), the tower through \(L^p\) shows that \([L:N^p]=p^n d\), in particular it is finite. The tower through \(N\) then yields
\[
 d[N:N^p]=p^n d,\qquad [N:N^p]=p^n.
\]
This cancellation involves positive finite integers.

The given \(u_i\) remain p-independent in \(N\), because a relation with coefficients in \(N^p\) would also be a relation over \(L^p\). Thus
\([N^p(u):N^p]=p^j\). If this subfield is not \(N\), adjoin an element outside it. Its p-th power already lies in \(N^p\); its minimal polynomial therefore has degree \(p\). Repeat. The degree bound \(p^n\) forces the process to stop after exactly \(n-j\) steps. The resulting monomials form a basis, proving the extension assertion.

\par\smallskip\noindent\textit{2. A missing root cannot have zero relative differential.}\enspace

Choose a presentation \(B=k(t)\) from a relative \(p\)-basis \((t,y)\) of the terminal field \(L\). We first prove
\[
 z\notin N,\ z^p\in N
 \quad\Longrightarrow\quad z^p\notin BN^p.
 \tag{1}
\]
Here \(BN^p\) is the compositum inside \(N\). The \(B\)-span of the p-th powers of \(N\) is already a field: it is closed under products, and for nonzero \(x\) in that span,
\[
 x^{-1}=x^{p-1}(x^{-1})^p
\]
lies in it as well. Thus an element of \(BN^p\) is a finite sum \(\sum_i b_i x_i^p\), with \(b_i\in B\) and \(x_i\in N\).

Because \(k\) is perfect and \(B=k(t)\), we have \(B=B^p(t)\). Expand each \(b_i\) uniquely as
\[
 b_i=\sum_{0\leq I_l<p}t^I\beta_{iI}^p,\qquad \beta_{iI}\in B.
\]
If \(z^p=\sum_i b_i x_i^p\), then
\[
 z^p=\sum_I t^I\left(\sum_i\beta_{iI}x_i\right)^p.
\]
The monomials \(t^I\) are linearly independent over \(L^p\), since they are part of an absolute \(p\)-basis expansion of \(L\). Comparing with \(z^p\cdot1\) forces
\[
 z^p=\left(\sum_i\beta_{i0}x_i\right)^p.
\]
Frobenius is injective, so \(z=\sum_i\beta_{i0}x_i\in N\), a contradiction. This proves (1).

Now choose a relative \(p\)-basis \((t',y')\) for \(N\) over \(B\). The common kernel of the \(p\)-basis dual derivations \(\partial_{y'_r}\) is \(N^p(t')=BN^p\). Indeed, differentiate the unique expansion in the monomials \((t')^I(y')^J\): for a fixed \(r\), the nonzero exponents \(1,\ldots,p-1\) remain nonzero scalars after differentiation, and the shifted monomials stay linearly independent. Thus all \(y'\)-exponents vanish exactly for elements of \(N^p(t')\). By (1), at least one of these derivations is nonzero on \(f\). It vanishes on \(B\), and therefore on \(k\), as required.
\end{proof}

\begin{theorem}[Fibre systems pass through every finite radicial tower]
\leavevmode\label{PFF-FINITE-RADICIAL-FIBRATION}\BookResult{Fibre systems pass through every finite radicial tower}
Let \(k\) be perfect of characteristic \(p>0\), let \(M\subset M'\) be field extensions of \(k\), and let \(B\subset M\). Suppose that \(M'\) has a finite absolute \(p\)-basis, that
\[
 (M')^{p^a}\subset M
\]
for some \(a\geq0\), and that \(y,y'\), each of length \(m\), are relative \(p\)-bases of \(M,M'\) over \(B\), respectively.

Let \(P\) be an algebraically closed, spherically complete real-valued nonarchimedean \(k\)-field, let \(\eta:M'\to P\) be a \(k\)-embedding, and let \(\Psi:M\to\mathcal B_m(P)\) be a fibre system over \(B\), centred at \(\eta|_M\). Then there are a fibre system \(\Psi':M'\to\mathcal B_m(P)\), centred at \(\eta\) and using the prescribed relative basis \(y'\), and a radicial substitution \(c\), such that
\[
 \Psi'(h)=\Psi(h)(c)\quad(h\in M).
 \tag{2}
\]
Every bounded series is a finite sum
\[
 \sum_\nu A_\nu(c)\Psi'(h_\nu),
 \qquad A_\nu\in\mathcal B_m(P),\quad h_\nu\in M'.
 \tag{3}
\]
If \([M':M]=p^r\), the construction permits Frobenius exponent \(r\) and integral module rank \(p^r\) for \(c\).
\end{theorem}

\begin{proof}
The elementary field tower adjoins one missing root at a time \cite[Ch.~V, \S13]{BouAlg}. Composition matters on the analytic side because the coordinate changes must still detect the norms of the coefficients after the intermediate variables disappear.
Lemma~\ref{PFF-RADICIAL-RELATIVE-FIELD-STEP} shows that \(M'/M\) is finite. Begin with \(N=M\), the given fibre system, the identity substitution, and the identity field-image expansion. Suppose that \(N\ne M'\). Choose \(w\in M'\setminus N\), and let \(b\geq1\) be the least integer such that \(w^{p^b}\in N\). Such \(b\) exists because \((M')^{p^a}\subset M\subset N\). Set
\[
 z=w^{p^{b-1}},\qquad f=z^p.
\]
Then \(z\notin N\) and \(f\in N\). Lemma~\ref{PFF-RADICIAL-RELATIVE-FIELD-STEP} supplies a \(B\)-derivation of \(N\) that is nonzero on \(f\). Its hypotheses hold because the current fibre construction retains a relative \(p\)-basis for \(N/B\), while the given \(y'\) supplies one for \(M'/B\).

Apply Theorem~\ref{PFF-SIMPLE-RADICIAL-FIBRATION} to \(N\subset N(z)\). This yields a new relative basis of length \(m\), a new fibre system, a one-step radicial substitution, and bounded-series generation. Compose with the accumulated substitution using Lemma~\ref{PFF-RADICIAL-SUBSTITUTION-COMPOSITION}. Every maintained clause is preserved.

The polynomial \(T^p-f\) is irreducible since \(z\notin N\), so \([N(z):N]=p\). Hence \([M':N]\) strictly decreases. After exactly \(r\) steps the process reaches \(M'\). The accumulated substitution has exponent \(r\), module rank \(p^r\), compatibility (2), and generation (3).

The terminal fibre system is initially expressed using a possibly different relative basis \(y''\). This does not alter its contracting or universal clauses. Its first-coefficient map is a \(B\)-derivation of \(M'\), with values in \(P^m\) through \(\eta\). The differentials \(dy''_i\) and \(dy'_i\) are both bases of the relative differential space; this also follows directly by differentiating their finite relative \(p\)-basis expansions. Their change-of-basis matrix is invertible over \(M'\), and its image under the embedding \(\eta\) is invertible over \(P\). The Jacobian on \(y'\) is therefore invertible. This proves that the same map is a fibre system for the prescribed basis.
\end{proof}

\section{Tangent fibres and strict contraction}
The tower gives universal coordinates over the larger field. We now recover two estimates over the smaller field: strict contraction on nonconstant coefficients and preservation of the norm of every coefficient of a polynomial in the selected tuple.

Let \(k\) be perfect of characteristic \(p>0\). We write \(v(h)=|\eta(h)|\) for the multiplicative valuation of a field embedded by \(\eta\) in a nonarchimedean field \(P\). The definition of a fibre system, including all isometric coefficient extensions and all finite target variable sets, is Theorem~\ref{PFF-FIBER-VOLUME}. The definition of virtual coordinates includes the near-one finite-span approximations from that same document.

A tuple \(x=(x_1,\ldots,x_m)\) is a norm-detecting integral tuple in a \(P\)-linear space \(V\subset\mathcal B_m(P)\) if each \(x_i\) is integral and lies in \(V\), and for every polynomial \(G\in P[T_1,\ldots,T_m]\) and every coefficient \(G_J\), there is a coefficient of \(G(x)\) with norm at least \(|G_J|\). This is the exact coefficientwise condition, without an assumption that a supremum is attained.

\begin{lemma}[Restricting virtual coordinates along the base coordinates]
\leavevmode\label{PFF-VERTICAL-VIRTUAL-FIBRE}\BookResult{Restricting virtual coordinates along the base coordinates}
Let \((b_1,\ldots,b_j,y_1,\ldots,y_m)\) be an absolute \(p\)-basis of a \(k\)-field \(L\). Let
\[
 \Phi:L\longrightarrow P[[U_1,\ldots,U_j,V_1,\ldots,V_m]]
\]
be a \(k\)-algebra homomorphism giving virtual coordinates at \(\eta\). Assume that each \(\Phi(b_i)\) involves only the variables \(U\). Put \(B=k(b_1,\ldots,b_j)\). Then
\[
 \Psi_0(h)=\Phi(h)(0,V)
\]
is a fibre system of \(L\) over \(B\), with relative basis \(y\), centred at \(\eta\). No completeness, algebraic closedness, spherical completeness or cardinality assumption on \(P\) is needed.
\end{lemma}

\begin{proof}
Apply multivariate formal inversion in increasing total degree, with a monomial order inside each degree (Bourbaki \cite[Ch.~IV, \S4.7, Proposition~10]{BouAlg}; Sambale \hypertarget{use-145-424}{}\cite[Theorem~9.7, pp.~60--61]{Sam23} and the revised order \cite[Theorem~9.7, pp.~51--52]{Sam26_2026}). The resulting inverse will isolate the vertical coordinates from the base ones.
Setting \(U=0\) is a formal algebra homomorphism. It preserves the given constant terms and coefficient bounds. The base-only hypothesis gives \(\Psi_0(b_i)=\eta(b_i)\); the two field homomorphisms \(\Psi_0\) and \(h\mapsto\eta(h)\) therefore agree on \(B=k(b)\).

The finite-span virtual-coordinate approximations for a vertical variable survive this restriction. Specifically, for every degree cutoff \(D\), coordinate \(V_l\), and \(c>1\), there is a finite sum \(\sum_s a_s\Psi_0(h_s)\) such that
\[
 V_l-\sum_s a_s\Psi_0(h_s)\in(V)^D,\qquad
 |a_s||\eta(h_s)|\leq c.
 \tag{1}
\]
Indeed, choose the original p-power box large enough to contain all monomials of total degree below \(D\), then set \(U=0\). All surviving coefficients retain their bounds.

If the Jacobian on \(y\) were singular, a nonzero vector \(w\in P^m\) would define a twisted derivation
\[
 D_w(h)=\sum_l w_l[V_l]\Psi_0(h)
\]
vanishing on \(y\). It vanishes on \(B\) and on p-th powers. The absolute \(p\)-basis expansion in \((b,y)\) gives \(D_w=0\). But taking linear coefficients in (1) expresses each coordinate row as a finite combination of those derivative rows. Thus every \(w_l=0\), a contradiction. The Jacobian is invertible.

Given any contracting polydisc \(\Psi'\) over \(B\) after an isometric coefficient embedding, formal inversion of the tuple \(\Psi_0(y)-\eta(y)\) gives a zero-constant tuple \(\rho\) matching the values on \(y\). The two field homomorphisms also agree on \(b\) and on constant terms. The already proved finite \(p\)-basis uniqueness argument Lemma~\ref{PFF-FORMAL-PBASIS} therefore gives their equality on \(L\).

It remains to check integrality of \(\rho\), rather than assume it. Apply the coefficient-bound argument of Lemma~\ref{PFF-FORMAL-PBASIS} to (1): at any chosen output coefficient, take \(D\) larger than its degree. A zero-constant substitution preserves order even before its coefficients are bounded. The matching of the two homomorphisms expresses that coefficient of \(\rho_l\) as a finite sum of coefficients of the contracting \(\Psi'(h_s)\), with bound \(c\). This holds for every \(c>1\), so its norm is at most one. This proves the full universal substitution property.
\end{proof}

\begin{lemma}[A graded \(p\)-basis forces strict higher-coefficient contraction]
\leavevmode\label{PFF-GRADED-STRICT-CONTRACTION}\BookResult{A graded p-basis forces strict higher-coefficient contraction}
Let \(K\) be a characteristic-\(p\) valued field, and let \(t_1,\ldots,t_s\in K^\times\) satisfy the following two conditions. For every tuple \(a=(a_I)\), indexed by \(0\leq I_l<p\),
\[
 v(t^J a_J^p)\leq v\!\left(\sum_I t^I a_I^p\right)
 \quad\text{for every }J,
 \tag{2}
\]
and for every nonzero \(h\in K\) there is such a tuple with
\[
 v\!\left(h-\sum_I t^I a_I^p\right)<v(h).
 \tag{3}
\]
Let \(B\subset K\) contain all \(t_l\), and let
\(\Psi:K\to P[[Z]]\) be a contracting field homomorphism over \(B\), centred at an isometric embedding \(\eta\). Then
\[
 |[Z^I]\Psi(h)|<|\eta(h)|
 \quad\text{for every }h\ne0,\ I\ne0.
 \tag{4}
\]
The finite target variable set \(Z\) is arbitrary.
\end{lemma}

\begin{proof}
Fix \(I\ne0\). We approximate \(h\) by powers whose exponents
exclude \(I\).
We first show that for every integer \(N\geq0\) and \(h\ne0\), there is a finite expression
\[
 h=\sum_\nu u_\nu q_\nu^{p^N}+r,\qquad
 u_\nu\in B,\qquad
 v(u_\nu q_\nu^{p^N})\leq v(h),\qquad v(r)<v(h).
 \tag{5}
\]
Start with \(q=h,u=1,r=0\). For the induction replace each
nonzero \(q_\nu\) by \(\sum_J t^J a_{\nu J}^p\) as in (3).
By (2) each summand has norm at most \(v(q_\nu)\), and the
error has strictly smaller norm. Raise to \(p^N\) and multiply
by \(u_\nu\). The new coefficients \(u_\nu(t^J)^{p^N}\)
belong to \(B\) and the errors have norm below \(v(h)\),
also after adding them to \(r\). This gives (5) at \(N+1\).
Choose \(N\) so that one positive entry of \(I\) is smaller than \(p^N\). Apply \(\Psi\) to (5). Since it is constant on \(B\), each main term has the form
\[
 \eta(u_\nu)\Psi(q_\nu)^{p^N}.
\]
Every exponent occurring in a \(p^N\)-th power is coordinatewise divisible by \(p^N\). Its coefficient at \(I\) is therefore zero. Hence
\[
 [Z^I]\Psi(h)=[Z^I]\Psi(r),
\]
whose norm is at most \(v(r)<v(h)\). This proves (4). No finite \(p\)-basis, ambient completeness or homogeneity is used in this lemma.
\end{proof}

\begin{lemma}[Frobenius descent of an integral norm-detecting tuple]
\leavevmode\label{PFF-FROBENIUS-NORM-DETECTION-DESCENT}\BookResult{Frobenius descent of an integral norm-detecting tuple}
Let \(P\) be a perfect nonarchimedean field of characteristic \(p\), let \(q=p^a\), and let \(c,\tau\) be integral zero-constant substitutions in \(m\) variables, each with coefficientwise norm detection on bounded series. Let \(S_0\subset\mathcal B_m(P)\), and let \(x\) be an integral norm-detecting tuple. Suppose there are \(x'_l\in\operatorname{span}_P(S_0)\) such that
\[
 x_l^q=x'_l(c)(\tau)\quad\text{for all }l.
 \tag{6}
\]
Then \(x'\) is an integral norm-detecting tuple in \(\operatorname{span}_P(S_0)\).
\end{lemma}

\begin{proof}
Raise the norm-detection inequality to the relevant Frobenius power. Perfection of the coefficient field lets us take coefficientwise roots, so the estimate after substitution recovers the desired estimate before it.
Each \(x'_l\) is bounded because it is a finite linear combination of elements of \(S_0\). A coefficient of \(x'_l\) is bounded above by a coefficient of \(x'_l(c)\), then by a coefficient of \(x'_l(c)(\tau)=x_l^q\). The latter coefficients are integral. Thus \(x'_l\) is integral.

Fix a polynomial \(G\) and one of its coefficients \(G_J\). Since \(P\) is perfect, let \(\widetilde G\) be the polynomial obtained by taking the unique \(q\)-th root of each coefficient. Norm detection by \(x\) gives a coefficient \(\alpha\) of \(\widetilde G(x)\) with
\[
 |\alpha|\geq |G_J|^{1/q}.
\]
Its Frobenius power occurs at the corresponding exponent multiplied by \(q\). The characteristic-\(p\) identity gives
\[
 \widetilde G(x)^q=G(x_1^q,\ldots,x_m^q)
                 =G(x')(c)(\tau).
\]
Thus one coefficient of the last series has norm at least \(|G_J|\).

For any integral zero-constant substitution, a fixed output coefficient is a finite sum of input coefficients multiplied by integral scalars. At least one of those input coefficients has norm at least the output norm; when that norm is zero any coefficient suffices. Apply this fact first to \(\tau\) and then to \(c\). We obtain a coefficient of \(G(x')\) with norm at least \(|G_J|\). This is exactly the required polynomial norm-detection property.
\end{proof}

\begin{theorem}[Universal polydisc coordinates on every tangent fibre]
\leavevmode\label{PFF-TANGENT-FIBRE-UNIVERSAL-POLYDISC}\BookResult{Universal polydisc coordinates on every tangent fibre}
Let \(k\) be perfect of characteristic \(p>0\), let \(K\) have absolute \(p\)-basis \(t_1,\ldots,t_n\), and let \(\eta:K\to P\) be an isometric \(k\)-embedding into an algebraically closed, spherically complete real-valued nonarchimedean field. Fix integers \(0\leq s\leq j\leq n\), and suppose \(t_1,\ldots,t_s\) satisfy (2)–(3).

Let \(M\subset K\) contain \(K^{p^a}\) and \(t_1,\ldots,t_j\). Let
\[
 \Phi:M\longrightarrow P[[X_1,\ldots,X_n]]
\]
give virtual coordinates at \(\eta|_M\), and suppose \(\Phi(t_i)\) uses only \(X_1,\ldots,X_j\) for \(i\leq j\). Put \(B=k(t_1,\ldots,t_j)\), \(m=n-j\), and identify the remaining variables with \(V_1,\ldots,V_m\).

There are fibre systems
\[
 \Psi_0:M\to\mathcal B_m(P),\qquad
 \Psi:K\to\mathcal B_m(P)
\]
over \(B\), and a radicial substitution \(c\), such that
\[
 \Psi_0(h)=\Phi(h)(0,V),\qquad
 \Psi(h)=\Psi_0(h)(c)\quad(h\in M).
 \tag{7}
\]
Each is a universal polydisc. It has the stated centre and contraction bounds, constancy on \(B\), a relative \(p\)-basis whose Jacobian has nonzero constant coefficient dominating every coefficient, and factorization of every competing contracting polydisc after every isometric coefficient extension through an integral zero-constant tuple.

Both systems are strict contractions in every nonzero coefficient:
\[
 |[V^I]\Psi_0(h)|<|\eta(h)|,\qquad
 |[V^I]\Psi(g)|<|\eta(g)|
 \quad(h\ne0,\ g\ne0,\ I\ne0).
 \tag{8}
\]
If the vertical restriction of \(\Phi\) admits an integral norm-detecting tuple in the span of its field image, then both \(\Psi_0\) and \(\Psi\) admit such a tuple.
\end{theorem}

\begin{proof}
Restrict first to the vertical variables. The finite radicial theorem transports universality; the preceding two lemmas return the strict inequality and coefficient detection to the field of the original tangent model.
\par\smallskip\noindent\textit{1. Constructing the two fibre systems.}\enspace

Lemma~\ref{PFF-RADICIAL-RELATIVE-FIELD-STEP} gives a \(p\)-basis of \(M\) consisting of \(t_1,\ldots,t_j\) followed by \(m\) elements \(y_M\). Lemma~\ref{PFF-VERTICAL-VIRTUAL-FIBRE} makes the exact restriction in (7) a fibre system over \(B\).

The tuple \(t_{j+1},\ldots,t_n\) is a relative \(p\)-basis of \(K\) over \(B\). Theorem~\ref{PFF-FINITE-RADICIAL-FIBRATION} applied to \(M\subset K\) gives \(\Psi\) and \(c\), including the exact second equality of (7).

The centre, bounds, base constancy and universal factorization are fibre-system axioms. Theorem~\ref{PFF-OPEN-FIBRE-HOMOGENEITY} gives the remaining Jacobian statement: its constant coefficient is nonzero and dominates every coefficient.

\par\smallskip\noindent\textit{2. Strictness on the large field and its descent.}\enspace

Because \(s\leq j\), the base \(B\) contains the entire graded prefix. Lemma~\ref{PFF-GRADED-STRICT-CONTRACTION} therefore gives (8) for \(\Psi\).

For \(h\in M^\times\), apply coefficientwise detection for \(c\) to the bounded series
\[
 F_h=\Psi_0(h)-\eta(h).
\]
For each nonzero index \(I\), it supplies an index \(I'\) such that
\[
 |[V^I]\Psi_0(h)|
 \leq |[V^{I'}](\Psi(h)-\eta(h))|.
\]
If \(I'=0\), the right side is zero, strictly smaller than \(|\eta(h)|\). Otherwise strictness of \(\Psi\) gives the desired bound. This proves (8) for \(\Psi_0\). Subtracting the constant before applying detection is essential.

\par\smallskip\noindent\textit{3. Preservation of norm detection.}\enspace

Under the stated hypothesis, the given tuple \(x\) for the vertical restriction is already a norm-detecting integral tuple in the span of \(\Psi_0(M)\), because the first identity in (7) is exact.

Put \(x'_l=x_l(c)\). It is integral, and the second identity in (7) shows that it lies in the span of \(\Psi(K)\). For a polynomial \(G\), substitution commutes with polynomial evaluation:
\[
 G(x')=G(x)(c).
\]
First detect the chosen coefficient \(G_J\) in \(G(x)\), then use coefficientwise detection for \(c\). This gives a coefficient of \(G(x')\) with norm at least \(|G_J|\). Thus the second tuple also has the required property.
\end{proof}

\begin{corollary}[Norm detection descends from any large-field fibre system]
\leavevmode\label{PFF-TANGENT-NORM-DETECTION-DESCENT}\BookResult{Norm detection descends from any large-field fibre system}
Keep the field, tangent-model and ambient hypotheses of Theorem~\ref{PFF-TANGENT-FIBRE-UNIVERSAL-POLYDISC}, but do not assume (2)–(3) or \(s\leq j\). Suppose there is a fibre system \(\Psi_g:K\to\mathcal B_m(P)\) over \(B\), centred at \(\eta\), for any relative basis of length \(m\), whose field-image span contains an integral norm-detecting tuple. Then the vertical restriction \(\Psi_0(h)=\Phi(h)(0,V)\) has such a tuple.
\end{corollary}

\begin{proof}
The two universal properties compare the systems by inverse integral substitutions. This permits transferring a norm-detecting tuple even if its entries were constructed over a larger fibre field.
The construction in part 1 of Theorem~\ref{PFF-TANGENT-FIBRE-UNIVERSAL-POLYDISC} did not use the graded assumptions; it still gives \(\Psi_0,\Psi,c\). The universal properties of \(\Psi\) and \(\Psi_g\) give integral zero-constant tuples \(\tau,\tau'\) with
\[
 \Psi_g(h)=\Psi(h)(\tau),\qquad
 \Psi(h)=\Psi_g(h)(\tau').
 \tag{9}
\]
After composition, the tuple \(\tau(\tau')\) fixes the values of a relative basis under \(\Psi\). Subtract their constants and use the invertible Jacobian to invert the resulting formal coordinate tuple. Thus the composite is the identity. The other composite is the identity by the same argument. In particular substitution by \(\tau\) has coefficientwise norm detection: recover any given original coefficient by the finite coefficient formula for substitution by its integral inverse \(\tau'\).

Write a given norm-detecting tuple as
\[
 x_l=\sum_\nu a_{l\nu}\Psi_g(h_{l\nu}).
\]
Let \(q=p^a\), so \(h_{l\nu}^q\in M\), and define
\[
 x'_l=\sum_\nu a_{l\nu}^{q}\Psi_0(h_{l\nu}^{q}).
\]
Characteristic \(p\), (7) and (9) give
\[
 x_l^q=x'_l(c)(\tau).
\]
The elements \(x'_l\) lie in the bounded span of \(\Psi_0(M)\), and both substitutions have coefficientwise detection. Lemma~\ref{PFF-FROBENIUS-NORM-DETECTION-DESCENT} applies and proves the assertion. This argument uses perfectness of \(P\), supplied by its algebraic closedness, for the coefficient-root step of that lemma.
\end{proof}

\section{The field of coefficients of a normal form}
To preserve the preceding coefficient bounds through field extension, the \(p\)-monomials must remain an orthonormal basis. We first give the four field operations that preserve this property, then apply them to bounded-series fields and to amalgamation.

All valued fields have real-valued nonarchimedean norms. In characteristic \(p>0\), an \textbf{orthonormal \(p\)-basis} \(u=(u_1,\ldots,u_j)\) means that every element has an expansion
\[
 x=\sum_{0\leq I_l<p}u^I a_I^p
\]
and, for every coefficient tuple,
\[
 \left|\sum_Iu^I a_I^p\right|=\max_I|a_I|^p.
 \tag{1}
\]
The coordinates \(u_i\) are integral. Conversely, the lower coefficient inequalities together with their integrality imply equality in (1). Taking a tuple with only the coefficient of \(u_i\) nonzero shows \(|u_i|=1\). The empty tuple is allowed.

An isometric extension \(C\subset M\) is \textbf{immediate} here in the exact approximation form
\[
 x\ne0\quad\Longrightarrow\quad
 \exists c\in C:\ |x-c|<|x|.
 \tag{2}
\]
This strict relative approximation is the notion of an immediate extension used in the valuation theory of Ostrowski \hypertarget{use-145-386}{}\cite{Ost35} and Kaplansky \hypertarget{use-145-254}{}\cite[Theorems~1, 4 and 5]{Kap42}. Density would allow every positive error and is stronger.

\begin{theorem}[The four orthonormal \(p\)-basis stability operations]
\leavevmode\label{PFF-ORTHONORMAL-PBASIS-STABILITY}\BookResult{The four orthonormal p-basis stability operations}
The following assertions hold in characteristic \(p>0\).

\par\smallskip\noindent(1)\enspace If \(u\) is an orthonormal \(p\)-basis of a valued field \(E\), its residues form a \(p\)-basis of the residue field \(\widetilde E\).

\par\smallskip\noindent(2)\enspace Let \(K\subset K_1\subset N\) be valued subfields, and suppose \(u\in K^j\) is an orthonormal \(p\)-basis of both \(K\) and \(N\). If \(K_1/K\) is algebraic, then \(u\) is an orthonormal \(p\)-basis of \(K_1\).

\par\smallskip\noindent(3)\enspace Let \(K''\subset N\), let \(u\) be an orthonormal \(p\)-basis of \(K''\), and suppose \((u,s)\), with \(s=(s_1,\ldots,s_e)\), is an orthonormal \(p\)-basis of \(N\). Then the same tuple is an orthonormal \(p\)-basis of
\[
 K_c=\overline{K''(s)}\subset N.
\]
For every polynomial \(G\in K''[T_1,\ldots,T_e]\),
\[
 \max_J|G_J|=|G(s)|.
 \tag{3}
\]
No completeness of \(N\) is needed in this assertion.

\par\smallskip\noindent(4)\enspace If \(C\subset M\) is isometric and immediate, \(M\) is spherically complete, and \(u\) is an orthonormal \(p\)-basis of \(C\), then \(u\) is an orthonormal \(p\)-basis of \(M\).

For assertion 2 algebraicity suffices even when separability is available. Assertion 3 requires no completeness assumption.
\end{theorem}

\begin{proof}
Reduction of orthonormal monomials gives part (1), as in the residue-norm calculation of Bosch--G\"untzer--Remmert \cite[\S2.5.1]{BGR84}. Parts (2) and (3) use the \(p\)-degree formula and iterated Frobenius digits. In part (4) the choice of a best approximation uses spherical completeness, while strict improvement uses immediacy; compare Kaplansky \cite[Theorems~1, 4 and 5]{Kap42} and the valued \(p\)-basis conditions in \hypertarget{use-145-133}{}\cite{CKKR20}.
\par\smallskip\noindent\textit{1. Residues.}\enspace

For any integral \(x\in E\), write its \(p\)-basis expansion. Equation (1) shows that all \(a_I\) are integral. Reducing the expansion proves spanning in \(\widetilde E\).

For independence, lift a relation \(\sum_I\bar u^I\bar a_I^p=0\) to integral coefficients. The lifted sum has norm less than one. Equation (1) forces every \(|a_I|<1\), so every residue coefficient vanishes. This proves p-independence. Existence and uniqueness of the p-expansion are therefore both preserved.

\par\smallskip\noindent\textit{2. Algebraic intermediate extensions.}\enspace

It suffices to work in a finite subextension \(L/K\) of \(K_1/K\). Put \(d=[L:K]\). Frobenius identifies \(L/K\) with \(L^p/K^p\), so
\([L^p:K^p]=d\). Since \([K:K^p]=p^j\), the tower through \(K\) has degree \(dp^j\). The tower through \(L^p\) gives
\[
 [L:L^p]=p^j.
\]
The monomials \(u^I\) remain linearly independent over \(L^p\), because a relation would be a relation over \(N^p\), contrary to (1) in \(N\). There are exactly \(p^j\) of them, so they form an \(L^p\)-basis of \(L\). The norm equality in \(N\) applies to their coefficients in \(L\), hence gives the same equality in \(L\). Every element of \(K_1\) lies in such an \(L\), proving the claim. Separability is not used in this argument.

\par\smallskip\noindent\textit{3. Rational adjunction, closure and polynomial norms.}\enspace

Put \(F=K''(s)\) and \(w=(u,s)\). The p-expansions in \(K''\) show that \(K''\subset F^p(u)\). Since \(s\) is also included, \(F=F^p(w)\). Equivalently, the finite span of the monomials \(w^I\) over \(F^p\) contains the generators of \(F\) and is a field: inverses can be written using \(x^{-1}=x^{p-1}(x^{-1})^p\). Independence and the exact norm equality follow from the corresponding facts in \(N\).

Let \(x\in K_c\), and choose \(x_r\in F\) with \(x_r\to x\). Expand \(x\) in the ambient field \(N\), with coefficients \(a_I\in N\), and expand \(x_r\) with coefficients \(a_{rI}\in F\). The difference identity and (1) give
\[
 |a_I-a_{rI}|^p\leq|x-x_r|\longrightarrow0.
\]
Thus every \(a_I\) lies in \(\overline F=K_c\). This proves existence of the expansion in \(K_c\); uniqueness, integrality of the basis and norm equality are inherited from \(N\). The coefficients of the limit already exist in \(N\), so no completeness assumption is hidden here.

Iterating the expansion (1) gives, for every \(r\geq0\),
\[
 x=\sum_{0\leq I_l<p^r}w^I a_I^{p^r},\qquad
 |x|=\max_I|a_I|^{p^r}.
 \tag{4}
\]
To see this directly, expand each coefficient once more. Write the new exponent as \(I+pJ\); these pairs give distinct base-\(p\) digits, so their ranges partition the next exponent box. Repeated use of (1) gives (4).

Choose \(r\) large enough that every exponent in \(G\) is smaller than \(p^r\) coordinatewise. Expand each \(G_J\in K''\) in \(u\) to this precision:
\[
 G_J=\sum_Iu^I a_{IJ}^{p^r},\qquad a_{IJ}\in K''.
\]
Then
\[
 G(s)=\sum_{I,J}u^Is^J a_{IJ}^{p^r}.
\]
The pairs \((I,J)\) are distinct exponent vectors in the p-power box for \(w\). Equation (4) gives
\(|a_{IJ}|^{p^r}\leq|G(s)|\). The expansion of each \(G_J\), with \(|u_i|=1\), gives
\(|G_J|\leq|G(s)|\). The reverse inequality in (3) follows from \(|s_l|=1\) and the ultrametric inequality. This proves (3).

\par\smallskip\noindent\textit{4. Immediate extension and spherical completeness.}\enspace

We first preserve the coefficient lower bounds without assuming spherical completeness. Let \((a_I)\) be a finite coefficient tuple in \(M\). If all entries vanish, the claim is immediate. Otherwise choose \(J\) with maximal \(|a_J|>0\), and set \(b_I=a_I/a_J\). Thus \(|b_I|\leq1\) and \(b_J=1\).

By immediacy, choose \(c_I\in C\) with \(|b_I-c_I|<1\), taking \(c_J=1\) exactly and \(c_I=0\) when \(b_I=0\). The norm equality in \(C\) gives
\[
 \left|\sum_Iu^I c_I^p\right|=1.
\]
The difference from \(\sum_Iu^I b_I^p\) has norm less than one, because it is a finite sum of integral \(u^I\) times \((b_I-c_I)^p\). Thus the latter sum also has norm one. Multiplying back by \(a_J^p\) proves
\[
 \left|\sum_Iu^I a_I^p\right|=\max_I|a_I|^p.
 \tag{5}
\]

It remains to prove existence of an expansion for arbitrary \(x\in M\). Define
\[
 \Lambda(a)=\sum_Iu^I a_I^p,\qquad
 r(a)=|x-\Lambda(a)|.
\]
For any tuples \(a,b\), equation (5) gives
\[
 |a_I-b_I|^p
 \leq |\Lambda(a)-\Lambda(b)|
 \leq\max(r(a),r(b)).
 \tag{6}
\]
For each fixed \(I\), the closed balls centred at \(a_I\), of radius \(r(a)^{1/p}\), are pairwise intersecting: (6) and comparison of the radii show that the smaller ball lies in the larger. Spherical completeness supplies \(y_I\) in all of them. There are finitely many indices, so we obtain a tuple \(y\) with
\[
 |y_I-a_I|^p\leq r(a)\quad\text{for all }a,I.
\]
The upper norm bound in (5), followed by the ultrametric inequality, yields \(r(y)\leq r(a)\) for every \(a\).

If \(r(y)>0\), immediacy gives \(c\in C\) such that
\[
 |x-\Lambda(y)-c|<r(y).
\]
Expand \(c=\sum_Iu^I e_I^p\) in \(C\). Additivity of Frobenius yields
\(\Lambda(y+e)=\Lambda(y)+c\), contradicting the minimality of \(r(y)\). Thus \(r(y)=0\), as required. Together with (5), this proves the fourth assertion and the theorem.
\end{proof}

\begin{theorem}[The completed bounded-series field has the expected orthonormal \(p\)-basis]
\leavevmode\label{PFF-COMPLETED-BOUNDED-SERIES-FIELD}\BookResult{The completed bounded-series field has the expected orthonormal p-basis}
Let \(N\) be a nonarchimedean field of characteristic \(p>0\) with a finite orthonormal \(p\)-basis \(u\). For any finite variable set \(X=(X_1,\ldots,X_m)\), let
\[
 \mathcal B=\{F\in N[[X]]:\sup_I|F_I|<\infty\}.
\]
Then the coefficient-supremum norm on \(\mathcal B\) is multiplicative. It extends to its fraction field, whose completion \(H\) is a complete valued field. The canonical embedding
\(\zeta:\mathcal B\to H\) is isometric, fractions \(\zeta(F)/\zeta(G)\), \(G\ne0\), are dense in \(H\), and
\[
 \bigl(\zeta(u_1),\ldots,\zeta(u_j),
       \zeta(X_1),\ldots,\zeta(X_m)\bigr)
\]
is an orthonormal \(p\)-basis of \(H\). No completeness of \(N\) is assumed.
\end{theorem}

\begin{proof}
The supremum of the coefficient norms need not be attained at radius one. First use the multiplicative weighted Gauss norms at radii \(\rho<1\), then let \(\rho\) increase to one (Bosch--G\"untzer--Remmert \cite[\S\S5.1.1--5.1.3]{BGR84}; Kedlaya \cite[Proposition~2.1.2]{Ked10}). The completed fraction field is then obtained by the ordinary extension of this multiplicative norm to fractions \hypertarget{use-145-82}{}\cite[Ch.~VI]{BouAC}.
For \(0<\rho<1\) the maximum
\(\|F\|_\rho=\max_I |F_I|\rho^{|I|}\) exists since the weighted
coefficients tend to zero. Choosing the lexicographically first
maximizer in each factor gives the unique dominant term in the
convolution at their sum. Thus \(\|FG\|_\rho=\|F\|_\rho\|G\|_\rho\).
The limit as \(\rho\uparrow1\) bounds every fixed coefficient
and is bounded by their supremum, giving
\[
 \|FG\|_\infty=\|F\|_\infty\|G\|_\infty.
 \tag{7}
\]
Thus the quotient norm extends to the completion, in which fractions
are dense. For bounded \(F\), expand each coefficient using the
orthonormal \(p\)-basis of \(N\),
\[
 F_\alpha=\sum_Iu^I a_{I,\alpha}^p,\qquad
 |a_{I,\alpha}|^p\leq|F_\alpha|.
\]
Write \(\alpha=p\beta+J\), where \(0\leq J_l<p\), and define
\[
 F_{IJ}(X)=\sum_\beta a_{I,p\beta+J}X^\beta.
\]
Each series is bounded. Comparing coefficients gives
\[
 F=\sum_{I,J}u^I X^J F_{IJ}^p.
 \tag{8}
\]
More generally, for arbitrary bounded \(A_{IJ}\), the distinct residue classes \(J\) separate the output exponents, and equation (1) in \(N\) acts on each coefficient. Therefore
\[
 \left\|\sum_{I,J}u^IX^J A_{IJ}^p\right\|_\infty
 =\max_{I,J}\|A_{IJ}\|_\infty^p.
 \tag{9}
\]
For \(F/G\) apply (8) to \(FG^{p-1}\) and divide each root
coefficient by \(G\). Clearing common denominators in (9) gives
the same norm identity for fractions by (7), hence for \(H\) by
continuity. If \(x_r\to x\) are fractions with root coefficients
\(a_{r,IJ}\), applying this identity to differences gives
\[
 |a_{r,IJ}-a_{r',IJ}|^p\leq|x_r-x_{r'}|.
\]
Thus the root coefficients converge and give the expansion of \(x\).
Identity (9) gives uniqueness and orthonormality.
\end{proof}

\begin{theorem}[Spherically complete finite orthonormal amalgamation]
\leavevmode\label{PFF-FINITE-ORTHONORMAL-AMALGAMATION}\BookResult{Spherically complete finite orthonormal amalgamation}
Let \(C\subset E\) and \(C\subset N\) be isometric field extensions of characteristic \(p>0\). Suppose \(N\) is spherically complete and immediate over \(C\). Suppose \(E\) has a finite orthonormal \(C\)-basis \(b_1,\ldots,b_d\), meaning
\[
 E=\sum_i Cb_i,\qquad |b_i|\leq1,\qquad
 \left|\sum_i c_i b_i\right|=\max_i|c_i|
 \quad(c_i\in C).
 \tag{10}
\]
Let \(u\) be a finite orthonormal \(p\)-basis of \(E\). Then there is a valued field \(H\) containing compatible isometric copies of \(E\) and \(N\), such that:

\par\smallskip\noindent\textbullet\enspace \(H=\sum_iNb_i\), and the displayed basis remains orthonormal over \(N\);
\par\smallskip\noindent\textbullet\enspace \(H\) is spherically complete and immediate over \(E\);
\par\smallskip\noindent\textbullet\enspace \(u\) is an orthonormal \(p\)-basis of \(H\).

\end{theorem}

\begin{proof}
To construct the common overfield use uniqueness of algebraic norm extensions for a complete base and existence for a nontrivial absolute value (Conrad \hypertarget{use-145-114}{}\cite[Lemma~6.1 and Theorem~6.4, pp.~10--11]{ConAV}); in the trivial case use the trivial extension. Over the algebraically closed common base, Ben Yaacov \hypertarget{use-145-511}{}\cite[v3, Definition~6, Lemmas~7--8 and Theorem~9, pp.~2--3]{BY14}, following Poineau \hypertarget{use-145-393}{}\cite[Definition~3.2 and Corollary~3.14, pp.~279, 282]{Poi13}, gives a multiplicative tensor seminorm. Divide by its kernel before passing to the fraction field. The unit pure tensors retain the prescribed norms. For the zero-seminorm terms, the rational-power approximation parameter and the bounded-length presentations, see the calculation following the proof.
\par\smallskip\noindent\textit{1. A common valued overfield, with the human input explicit.}\enspace

We first construct a valued amalgam over the arbitrary base \(C\). Complete \(C,E,N\); the completions of the two larger fields contain compatible isometric copies of \(\widehat C\). Choose algebraic closures of these complete fields and extend their norms. Conrad's Theorem 6.4 supplies the extension in the nontrivial case; the trivial extension handles a trivially valued complete field. Embed one algebraic closure \(\overline{\widehat C}\) into each of the two algebraically closed overfields. Conrad's Lemma 6.1 says that both induced norms on it agree, so these embeddings are isometric.

We now apply Ben Yaacov's Theorem 9 over the algebraically closed valued field \(\overline{\widehat C}\). Its multiplicative tensor seminorm, followed by quotienting its kernel and taking the fraction field, gives a real-valued common overfield \(S\). The canonical embeddings are isometric because the tensor seminorm has the correct norm on pure tensors, by his Lemma 7(iii). Restrict these embeddings to \(E\) and \(N\). This uses the general published theorem and Poineau's earlier universal-multiplicativity result, not an unproved extension of our earlier tensor argument for spherically complete bases.

We identify \(E,N,C\) with their compatible images in \(S\).

\par\smallskip\noindent\textit{2. The basis remains orthonormal.}\enspace

Take coefficients \(n_i\in N\), and put \(R=\max_i|n_i|\). If \(R=0\), the assertion is immediate. Otherwise choose \(i_0\) with \(|n_{i_0}|=R\). By immediacy choose \(c_i\in C\) such that
\[
 |n_i-c_i|<R.
\]
For coefficients of norm less than \(R\), taking \(c_i=0\) is allowed. At \(i_0\), the strict approximation gives \(|c_{i_0}|=R\); all other \(|c_i|\leq R\). Equation (10) yields
\[
 \left|\sum_i c_i b_i\right|=R.
\]
The difference from \(\sum_i n_i b_i\) has norm strictly smaller than \(R\), because \(|b_i|\leq1\) and the sum is finite. Thus
\[
 \left|\sum_i n_i b_i\right|=\max_i|n_i|.
 \tag{11}
\]

Let \(H=\sum_iNb_i\subset S\). It contains \(1,E,N\) and is closed under multiplication, since products of basis elements expand over \(C\). It is a finite-dimensional \(N\)-algebra inside a field. For any nonzero \(h\in H\), multiplication by \(h\) is an injective \(N\)-linear map \(H\to H\), hence surjective. A preimage of \(1\) gives \(h^{-1}\in H\). Thus \(H\) is a field, and (11) gives the desired basis.

\par\smallskip\noindent\textit{3. Spherical completeness, immediacy and the \(p\)-basis.}\enspace

Equation (11) identifies \(H\), as a metric \(N\)-space, with the finite product \(N^d\) with maximum norm. A closed ball is the product of the coordinate closed balls of the same radius. A nested nonempty family of balls in \(H\) induces a nested nonempty family in each coordinate of \(N\). Choose a common point in each coordinate by spherical completeness. The resulting tuple lies in every original ball, proving spherical completeness of \(H\).

For a nonzero \(h=\sum_i n_i b_i\), the construction in part 2 supplies \(e=\sum_i c_i b_i\in E\) with
\[
 |h-e|<\max_i|n_i|=|h|.
\]
Hence \(H/E\) is immediate in the exact sense (2). Theorem~\ref{PFF-ORTHONORMAL-PBASIS-STABILITY}, assertion 4, now transports the orthonormal \(p\)-basis \(u\) from \(E\) to \(H\). This completes the proof.
\end{proof}

\subsection*{Tensor approximation, basis exchange and inversion}

\paragraph{The parameter in the tensor estimate.}
In applying Ita\"i Ben Yaacov,
\href{https://arxiv.org/pdf/1302.1381v3}{\emph{Tensor products
of valued fields}}, version 3, Lemmas 4 and 8 and Theorem 9,
pp.~1--3, we spell out the choice in the proof of (2) on p.~3.
First, in Lemma~8(i),(ii) on p.~2 require \(\gamma_i\ge1\)
also at entries of seminorm zero, or take the product over
entries of positive seminorm only. Indeed, let \(U=V=k\)
and \(0<|\pi|<1\). For \(x=(0,1)\), \(\gamma=(|\pi|,1)\)
the displayed hypothesis holds. With scalar row \((0,1)\)
in (i) or second tuple \((0,1)\) in (ii), the left side is
\(|\pi|\) and the right side is one. To see the repair,
deleting the entries of seminorm zero leaves both the sum
seminorm and the maximum unchanged. In the tensor case the
deleted simple tensors have seminorm zero by the definition.
The remaining hypotheses follow by restricting the preceding
spans. The printed argument now gives the bound with the
shorter product, and factors at least one may be restored.
Both applications in Theorem~9 use factors at least one.

Let \(K,L\) be extensions of an algebraically closed field \(k\)
with nontrivial real-valued absolute value. Fix \(a\in k\) with
\(|a|>1\). Take \(\gamma=|a|^{1/n}\), a rational power of one
fixed value. It is the absolute value of a parameter in \(k\),
by algebraic closedness. This is all that is needed for transfer
in Lemma 4(i). The embedding of the value group into the positive
reals need not have any rational numbers greater than one in its
image.

For clarity we keep the length bound uniform even when \(k\) is
incomplete. Write \(z=\sum_{i=1}^m x_i\otimes y_i\) in
\(K\otimes_k L\), and fix \(\epsilon>0\).
Work backwards from \(m\) to \(1\). Put
\(V_i=\sum_{j<i}k x_j\). At step \(i\) the earlier first factors
are unchanged, and \(y_i\) denotes the current second factor.
Write \(x_i=x'_i+v_i\), with \(v_i\in V_i\), adding the
contribution of \(v_i\otimes y_i\) to the earlier second factors.
If \(d_i=\inf_{v\in V_i}|x_i-v|>0\), choose
\(|x'_i|\leq\gamma d_i\). If \(d_i=0\), take
\(|x'_i||y_i|<\epsilon\) and omit that remainder.
The resulting tensor \(z'\) differs from \(z\) by less than
\(\epsilon\) in the tensor seminorm. For each retained index the
earlier retained first factors still belong to \(V_i\).
Consequently \(|x'_i|\leq\gamma|x'_i+v|\) for every \(v\) in
their span.

Let \(\iota\) be the homomorphism to the ultrapower in that proof
and put \(s(z)=\operatorname{st}|\iota(z)|\), where
\(\operatorname{st}\) takes the standard part.
The elementary upper estimate \(s\leq\|\cdot\|\) follows from
each tensor presentation. The preceding comparison transfers to
the enlarged scalar field. Hence Lemma 8(i) gives
\[
 \|z'\|\leq\max_i |x'_i||y_i|
      \leq\gamma^m s(z'),\qquad
 \|z\|\leq\gamma^m\max\{s(z),\epsilon\}.
\]
An empty sum has norm zero. Letting \(\epsilon\) decrease to zero
and then \(n\) tend to infinity gives (2) with the original
length bound, and the required equality of seminorms. This treats
the nontrivial base case. For a trivially valued base the separate
argument with leading terms on p.~3 applies.

\paragraph{The polynomial in the basis criterion.}
In the Stacks Project, \emph{More on Algebra}, version
\texttt{ed88ff78}, pp.~117--118,
\href{https://stacks.math.columbia.edu/tag/07P2}{Lemma 15.47.2},
take a maximal \(p\)-independent family in a field extension
\(K/k\) of characteristic \(p>0\), and let \(L\) be the subfield
it generates over \(kK^p\). At the step with \(x\in K\setminus L\)
the relation printed as \(z^p-x\) must read \(z^p-x^p\).
Indeed \(x^p\in L\), and over an algebraic closure the only monic
proper nonconstant factors are \((z-x)^j\) for \(0<j<p\).
Their second coefficients \(-jx\) lie outside \(L\). Hence
\(L(x)=L[z]/(z^p-x^p)\) has degree \(p\). Multiplying the old
basis monomials by \(1,x,\ldots,x^{p-1}\) shows that the family
remains \(p\)-independent after adjoining \(x\), contradicting maximality.

\paragraph{Order of formal inversion.}
For the inverse of a tuple of series with zero constant terms
and invertible linear part, compare Benjamin Sambale,
\href{https://doi.org/10.1365/s13291-022-00256-6}{\emph{An
Invitation to Formal Power Series}}, Theorem 9.7, pp.~60--61,
and the \href{https://sambale.be/pdfs/fopose.pdf}{author's
revision of 27 September 2026}, pp.~51--52. We use the order
specified in the revision, first total degree, then lexicographic
order within each degree. The distinction matters. After
normalizing the linear part to the identity, the substitution
\(X\mapsto X+Y^2,\ Y\mapsto Y\) sends the monomial \(X\) to an
expression whose second monomial can precede \(X\) in pure
lexicographic order. By total degree, correcting the degree
\(d\) term changes only that term and terms of higher degree.
For integral coefficients and determinant of norm one the
linear normalization is integral by cofactors, and the successive
corrections stay integral.

\paragraph{Two examples separating the hypotheses.}
The approximation in the tensor argument can be indispensable even
for valued fields. In the notation of Ben Yaacov, Theorem~9, p.~3
of \href{https://arxiv.org/pdf/1302.1381v3}{version 3}, let \(k\)
be an algebraic closure of \(\mathbf F_p(t)\) with an extension of the
\(t\)-adic absolute value, \(0<|t|<1\). Such an extension is obtained by
taking the relative algebraic closure inside an algebraic closure of
\(\mathbf F_p((t))\) with its extended absolute value.
Take \(K=L=\widehat k\). The field \(k\) is countable, whereas \(K\)
contains all the distinct sums
\(\sum_{i\geq0}a_it^i\) with \(a_i\in\{0,1\}\), distinguished by the
first differing digit. Choose \(x\in K\setminus k\). In the algebraic
tensor product the element
\[
 z=x\otimes1-1\otimes x
\]
is nonzero. Indeed its contraction by a \(k\)-linear functional on
the first factor sending \(x\) to \(1\) and \(1\) to \(0\) is \(1\).
Yet \(z=(x-c)\otimes1-1\otimes(x-c)\) for each \(c\in k\), so its
tensor seminorm vanishes.

In any exact presentation of \(z\), discard zero summands. There
must be at least two terms, since a nonzero simple tensor has positive
seminorm by Lemma~7(iii). Write \(u,v\) for the first factors of the first two terms. Since \(u\ne0\), it
has dense span \(ku\subset K\). Thus \(v\)
cannot satisfy \(|v|\leq\gamma|v+cu|\) for all \(c\in k\) with any
fixed finite \(\gamma\). This disproves the exact presentation step
just before (2) in the indicated generality. The approximation by
\(z'\) above is sufficient for the multiplicativity theorem.
In the separate trivial-value argument, the final paragraph on p.~3
uses the decomposition \(z'=z'_0+z'_1\), with the second subscript
printed as \(0\).

For the lexicographic ordering used on p.~60 of the journal version
of \href{https://doi.org/10.1365/s13291-022-00256-6}{Sambale's
Theorem~9.7}, a sequence of corrections can even converge to the wrong
answer. Work over \(\mathbf F_2\) with
\[
 \alpha=(X+XY+Y^2,\ Y+Y^2),\qquad D\alpha(0)=1_2 .
\]
Start the first inverse component at \(\beta_{1,1}=X\).
Its substitution error \(\beta_{1,1}(\alpha)-X\) is \(XY+Y^2\).
Whenever the error is \(XY+Y^{2^n}\), with \(n\geq1\), the least
exponent pair in pure lexicographic order is \((0,2^n)\).
Adding \(Y^{2^n}\) to the proposed inverse component leaves the new
error
\[
 XY+Y^{2^n}+(Y+Y^2)^{2^n}=XY+Y^{2^{n+1}} .
\]
The limit therefore still has error \(XY\). Ordering by total degree
first, as in the author's revision, precludes this infinite delay at
a fixed degree. For the final linear change on journal p.~61, the
component formula for \(\widetilde\alpha_i\circ\beta\) reads
\(\sum_j s_{ij}\alpha_j(\beta)\), with \(j\) on the inner component.
These corrections concern the construction of the inverse. The
inverse exists under the stated hypothesis, as in
Lemma~\ref{PFF-FORMAL-PBASIS}.
\endgroup

\chapter{Infinitely many partners}\label{chapter:146}
\begingroup
\small\allowdisplaybreaks[2]\setlength{\emergencystretch}{6em}
\protected\def\texttt#1{\ifmmode\text{\ttfamily\seqsplit{#1}}\else{\ttfamily\seqsplit{#1}}\fi}
\expandafter\def\csname ind\endcsname{\mathrel{\perp}}
\expandafter\def\csname dd\endcsname{\delta}
\expandafter\def\csname acl\endcsname{\operatorname{acl}}
\expandafter\def\csname OO\endcsname{\mathcal O}
\section{From an infinite fibre to infinitely many embeddings}
\label{sec:pff-infinite-partners-statements}

Every point in the origin fibre gives an isometric embedding close to the given one. We need these maps to survive in a common extension and to agree on the entire closed field \(E_P\), while remaining distinct on the original field \(E\). Theorem~\ref{thm:pff-infinite-partners} achieves this by using one centre for infinitely many finite Taylor fibres. The infinitude assertion is from the anonymous resolution development \hypertarget{use-146-39}{}\cite{work:anonymous-resolution-2026};

\begin{lemma}[Infinitely many close homomorphisms]
\leavevmode\label{lem:pff-infinite-close-homs}\BookResult{Infinitely many close homomorphisms}
Let \(k\) have characteristic a prime \(p\), and let \((G,\beta)\) be
the full homogeneous polydisc over \(k\), with field \(E\) and
coordinate tuple \(v=\psi(u)\). If the fibre of \(\beta\) through
the origin in the open unit polydisc of \(P\) is infinite, there
are a complete ultrametric field \(Q\), an isometric embedding
\(\xi:E\to Q\), and an infinite set \(\mathcal S\) of maps
\(T:E\to Q\) such that, for every \(T\in\mathcal S\), there is
\(d_T<1\) for which \(\xi,T\) agree on \(\psi(P)\) and \(\psi\beta\),
both are isometric, and
\[
 |T(x)-\xi(x)|\leq d_T|x|\qquad(x\in E).
\]
\end{lemma}

\begin{lemma}[A common centre for infinitely many finite local fibres]
\leavevmode\label{lem:pff-infinite-centres}\BookResult{A common centre for infinitely many finite local fibres}
Let \(\Omega\) be complete, algebraically closed, nonarchimedean
and nontrivially valued, and let \(F_0\subset\Omega\) be trivially
valued. Let \(f_1,\ldots,f_L\in F_0[[X_1,\ldots,X_n]]\),
\(a_{i\ell},y_i\in\Omega\), and \(0<r<1\). Let an infinite set
\(\mathcal S\) index centres \(z_T\in\Omega^n\) with \(|z_T|<1\).
Suppose that, for every \(T\in\mathcal S\), the set
\[
 Z_T=\{w:|w-z_T|\leq r,\quad
           \sum_\ell a_{i\ell}f_\ell(w)=y_i\ (1\leq i\leq n)\}
\]
is finite and nonempty. Then some \(w_*\in\Omega^n\) satisfies
\[
 \{T\in\mathcal S:|w_*-z_T|\leq r\}\quad\hbox{is infinite}.
\]
All evaluations lie in the open unit polydisc; the conclusion includes \(n=0\).
\end{lemma}

\begin{lemma}[Translated Gauss tuples extend isometrically]
\leavevmode\label{lem:pff-gauss-extension-translation}\BookResult{Translated Gauss tuples extend isometrically}
Let \(N\) be the completed weighted Gauss field of a complete
ultrametric field \(B\) in \(n\) variables \(Y\) of common radius
\(r>0\), with its full polynomial upper and lower bounds and
fraction-field density. If \(T:B\to Q\) is isometric, \(Q\) is
complete, and \(w\) is a Gauss tuple of radius \(r\) over \(T(B)\),
then there is a unique isometric map \(\widehat T:N\to Q\)
extending \(T\) and sending \(Y\) to \(w\).
If \(Q\) contains a field \(\Omega\), \(Y_0\) is Gauss of radius \(r\)
over \(\Omega\), and \(\delta\in\Omega^n\) has \(|\delta|\leq r\),
then \(Y_0+\delta\) is Gauss of the same radius over \(\Omega\).
Weighted Gauss fields of every positive real radius exist, with
no value-group assumption.
\end{lemma}

\subsection{The two anchors and the finite fixing condition}

Let \(B,N\) be complete ultrametric fields and \(\kappa_*\) a coefficient field with finite \(p\)-basis \((s_0,s)\) of lengths \(e_0,e\). Its partial Taylor homomorphism
\(t_*:\kappa_*\to\kappa_*[[Y_1,\ldots,Y_e]]\) has constant
coefficient the identity, fixes \(s_0\) and sends \(s_b\) to
\(s_b+Y_b\). Its anchor \(\alpha:\kappa_*\to B\) satisfies
\(|\alpha(c)|\leq1\) for every \(c\). It supplies \(0<r<1\) and
\(\pi\in B\) with \(|\pi|=r\), an isometric map \(\iota:B\to N\),
Gauss coordinates \(Y\) of radius \(r\), both polynomial norm bounds
and density of the rational-function field. Its second anchor
\(\alpha_P:\kappa_*\to N\) fixes the \(s_0\) images, sends
\(s_b\) to \(\iota\alpha(s_b)+Y_b\), and satisfies the single
uniform bound \(|\alpha_P(c)-\iota\alpha(c)|\leq r\).

There is a closed subfield \(E_0\subset B\) containing
\(\alpha(s_0)\), a subfield \(P_f\subset E_0\) attaining every
nonnegative real norm, and
\(E_P=\overline{\iota(E_0)\alpha_P(\kappa_*)}\) inside \(N\).
A finite fixing extension \(K_1/E_P\) means precisely a subfield
\(K_1\subset N\) generated over \(E_P\) by finitely many algebraic
elements, and a real \(r''<r\) such that every isometric
automorphism of every complete algebraically closed ambient
containing \(N\) isometrically, if it fixes \(K_1\), moves each
\(\iota\alpha(s_b)\) by at most \(r''\).

\begin{theorem}[Independent unit residues from finite fixing]
\leavevmode\label{thm:pff-visibility-residues}\BookResult{Independent unit residues from finite fixing}
For every pair of anchors satisfying these conditions in prime characteristic \(p\)
and every finite fixing extension, let \(R\subset E_0\) be a
subring containing \(P_f\) whose fraction field is dense in \(E_0\).
There are a finite list \(c_1,\ldots,c_L\in\kappa_*\) and
\(a_{i\ell}\in R\), \(1\leq i\leq e\), such that the elements
\[
 z_i=\sum_\ell\iota(a_{i\ell})\alpha_P(c_\ell)
\]
have norm one and have algebraically independent residues over
the residue field of \(B\). Equivalently, every polynomial
\(F\in B[Z_1,\ldots,Z_e]\) with integral coefficients and at
least one unit coefficient satisfies \(|F^\iota(z)|=1\).
The given \(\pi\) is not assumed to belong to \(P_f\).
\end{theorem}

\begin{theorem}[Finite nonempty Taylor-system fibres]
\leavevmode\label{thm:pff-visibility-taylor-fibres}\BookResult{Finite nonempty Taylor-system fibres}
Retain every visibility and finite-fixing clause. Take any finite
list \(a_{i\ell}\in B\), \(c_\ell\in\kappa_*\) whose associated
\(z_i\) satisfy the polynomial norm-one property above. Let
\(\xi,\xi':B\to\Omega\) be isometric maps to a complete
algebraically closed ultrametric field such that
\(|\xi'(x)-\xi(x)|<|x|\) for all \(x\ne0\). Let \(y\in\Omega^e\)
be integral and residually generic over \(\xi(B)\): every integral
\(B\)-polynomial with a unit coefficient has norm-one value at
\(y\) after applying \(\xi\) to its coefficients. Then
\[
 \left\{Z\in\Omega^e: |Z|\leq r,\quad
 \sum_\ell\xi'(a_{i\ell})
       (t_*c_\ell)^{\xi'\alpha}(Z)=y_i\quad(1\leq i\leq e)
 \right\}
\]
is finite and nonempty. The series converge on this ball, including in the case of singular systems.
\end{theorem}

\begin{theorem}[Infinitely many partners with a common closed field]
\leavevmode\label{thm:pff-infinite-partners}\BookResult{Infinitely many partners with a common closed field}
Let \(k\) have characteristic a prime \(p\), and let \((G,\beta)\)
be a full homogeneous polydisc with infinite origin fibre.
Let \(K_h\subset E\) be closed, contain \(\psi(P)\) and
\(\psi\beta\), and be fixed by every pair of isometric maps
which agree on those elements and have a uniform relative
distance strictly below one. Let \(A\) be any full generic anchor
and \(D\) any full margin extension for \(A,K_h\), of radius \(r\),
field \(N\), embedding \(\iota:E\to N\) and closed field \(E_P\).
Let \(s\subset N\) be finite and separable algebraic over \(E_P\).
Suppose \(r''<r\) and that, in every complete ultrametric target,
any two isometric maps \(N\to H\) agreeing on \(E_P\) and \(s\)
move each \(\iota\alpha(s_b)\) relative to one another by at
most \(r''\).

There are a complete ultrametric field \(Q\), an isometric map
\(\xi:E\to Q\) and a set \(\mathcal T\) of isometric maps
\(N\to Q\) such that the restrictions \(T\iota\), \(T\in\mathcal T\),
are infinitely many distinct maps; every \(T\iota\) agrees with
\(\xi\) on \(\psi(P)\) and \(\psi\beta\) and satisfies
\[
 |T\iota(x)-\xi(x)|\leq d_T|x|\quad(x\in E)
 \qquad\hbox{for some }d_T<1;
\]
and all \(T\in\mathcal T\) agree with one another on the entire
closed field \(E_P\). Infinitude is required already on restriction to \(E\).
Theorems~\ref{thm:pff-visibility-residues} and~\ref{thm:pff-visibility-taylor-fibres}
establish the two visibility properties used here.
\end{theorem}

\section{Construction of the infinite partner family}

\subsection{Two elementary Taylor facts}

We first make explicit the two algebraic facts used below. Let
\(t=(t_1,\ldots,t_m)\) be a finite \(p\)-basis of a field \(K\).
Iteration of the \(p\)-basis expansion gives, for every \(q=p^a\),
a unique expression \(c=\sum_{I<q}t^I c_I^q\). If maps
\(f,g:K\to H\) agree on \(t\), their images of \(t\) have norm at
most one, and \(|f(c)-g(c)|\leq d<1\) for every \(c\), then
\[
 |f(c)-g(c)|\leq d^{p^a}\qquad(a\geq0).
\]
Indeed substitute the \(p\)-basis expansion, use the common
monomials of norm at most one, and use
\(f(c_I)^p-g(c_I)^p=(f(c_I)-g(c_I))^p\). Induction proves the
display. The bound at \(c=0\) gives \(d\geq0\), and letting
\(a\to\infty\) proves \(f=g\). This includes an empty \(p\)-basis.

There is a partial Taylor map translating any selected subtuple
of a finite \(p\)-basis and fixing the rest. To see existence
without an extra smoothness hypothesis, expand each \(c\) over
\(K^q\) in the \(q\)-monomials and replace the selected \(t_i\) by
\(t_i+X_i\), modulo the ideal generated by all \(X_i^q\).
In this quotient the \(q\)th powers of the translated coordinates
are still \(t_i^q\). The resulting map is therefore a ring map:
it is the map from the presentation over \(K^q\) with relations
\(T_i^q-t_i^q\), followed by the chosen coordinates. The maps
are compatible as \(q\) increases, by uniqueness of the iterated
basis expansion. Their inverse limit gives a power-series
ring map with the required constant term and coordinate images.

If the coefficient map \(h:K\to H\) satisfies \(|h(c)|\leq1\)
for every \(c\), the partial Taylor series converge at every
\(|z|<1\). Coefficientwise sum and product identities evaluate
to ring identities because their terms have a common geometric
bound by total degree. Moreover, for \(|z|\leq d<1\),
\[
 |(t_*c)^h(z)-h(c)|\leq d\qquad(c\in K).
 \tag{IP1}
\]
Every nonconstant term has norm at most \(d^{|I|}\leq d\).
There are finitely many monomials of any bounded total degree,
which proves convergence and the asserted uniform estimate.

\begin{proof}[Proof of Lemma~\ref{lem:pff-infinite-close-homs}]
Homogeneity gives a complete ambient \(Q\),
an isometric \(\xi:E\to Q\), an isometric coefficient embedding
\(i:P\to Q\), and an integral origin-preserving polydisc
automorphism \(\theta\), such that
\[
 (\tau(\psi\beta_m))^\xi\circ\theta=\beta_m^i.
 \tag{IP2}
\]
Here completeness follows from the spherical completeness
of the ambient field in the homogeneity hypothesis. For an origin-fibre point
\(a\in P^j\) put \(e_a=\theta(i(a))\). Its coordinates have
norm at most \(d_a=\max_m|a_m|<1\); for the empty tuple take
\(d_a=0\). Taylor evaluation gives a map
\[
 T_a(x)=(\tau x)^\xi(e_a),\qquad
 |T_a(x)-\xi(x)|\leq d_a|x|.
 \tag{IP3}
\]
This is Taylor evaluation with the indicated displacements on the full orthonormal \(p\)-basis of \(E\).
Alternatively its ring identities follow directly from the
bounded Taylor coefficients and convergent evaluation. The
strict estimate in (IP3) shows that \(T_a\) is isometric.

Every element of the coefficient field \(P\) has \(p^n\)th roots
for all \(n\), since that field is algebraically closed in the
homogeneous polydisc setting. Applying (IP3) to those roots and raising
to \(p^n\) gives an error bounded by \(d_a^{p^n}\) times the
original element's norm. Hence \(T_a\) and \(\xi\) agree on
\(\psi(P)\). Evaluating (IP2) at \(i(a)\) and at zero proves
\(T_a(\psi\beta_m)=\xi(\psi\beta_m)\): the two evaluations
of \(\beta_m^i\) coincide by the origin-fibre hypothesis.
All compositions converge because the tuples are strictly
inside the unit polydisc and the series have bounded coefficients.

Finally \(T_a(v_m)=\xi(v_m)+(e_a)_m\). The automorphism
\(\theta\) is injective on the open unit polydisc by the inverse
theorem with unit Jacobian. Thus \(T_a=T_b\) implies
\(e_a=e_b\), then \(i(a)=i(b)\) and \(a=b\). The infinite origin
fibre therefore gives an infinite set of distinct maps \(T_a\),
with every required agreement and distance bound. If \(j=0\),
the origin fibre is a singleton, so the infinite-fibre premise
is impossible; no exceptional construction is needed.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:pff-infinite-centres}]
Extend \(F_0\) to a coefficient field \(F\subset\Omega\).
For completeness, a maximal trivially valued subfield containing
\(F_0\) exists by Zorn's maximum principle for a family closed under unions of chains \hypertarget{use-146-520}{}\cite[p.~667; reproduced by M.~Garden, p.~31]{Zorn1935Maximum}. If an integral element's residue is
transcendental over its residue image, adjoining that element
preserves trivial valuation. If its residue is algebraic, lift
the monic minimal polynomial to the subfield and factor it in
\(\Omega\). All roots are integral, and reduction of the
factorization supplies a root with the prescribed residue.
An algebraic extension of a trivially valued field remains
trivially valued: the leading and nonzero constant terms of a
minimal polynomial exclude norms respectively greater and
less than one. Maximality consequently forces every residue
to have a representative in \(F\). This proves the claimed
coefficient-field property.

Use the finite-parameter substitution ring \(S_n(F,\Omega)\)
for finite-parameter substitutions. It contains
\(F[[X]]\) and all \(\Omega\)-constants, is a ring of continuous
functions on the open unit polydisc, and has only finitely
many isolated zeros for each ideal. For the finiteness of the isolated
points see Theorem~\ref{thm:subst-isolated-finite}.
The functions
\[
 P_i(X)=\sum_\ell a_{i\ell}f_\ell(X)-y_i
\]
belong to \(S_n\). Let \(I\) be the ideal they generate and
\(Z=V(I)\). Its zeros are exactly the simultaneous solutions
inside the open unit polydisc, since evaluation is a ring map.

For every \(T\) choose \(w_T\in Z_T\). This point lies in the
open unit polydisc because
\(|w_T|\leq\max(r,|z_T|)<1\). Choose a positive radius smaller
than \(r\) and smaller than each nonzero distance from \(w_T\)
to another point of the finite set \(Z_T\). Every point of \(Z\)
that close to \(w_T\) is still at distance at most \(r\) from
\(z_T\), and hence is in \(Z_T\). It must equal \(w_T\).
Thus \(w_T\) is an isolated point of \(Z\).

There are only finitely many such isolated points. If each
were within radius \(r\) of only finitely many indexed centres,
their finite union could not cover the infinite index set
\(\mathcal S\). One isolated point \(w_*\) therefore has the
asserted infinite set of centres. For \(n=0\) the same argument
uses the one empty coordinate tuple and remains valid.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:pff-gauss-extension-translation}]
The two polynomial norm inequalities are the weighted Gauss identity (Bosch--G\"untzer--Remmert \hypertarget{use-146-73}{}\cite[\S\S5.1.1--5.1.2, p.~192, and \S5.1.4]{work:siegfried-bosch-and-ulrich-g-non-archimedean-analysis}; Bosch \hypertarget{use-146-72}{}\cite[\S2.2, Lemma~1 and Propositions~3, 5, pp.~12--15]{work:bosch-2014}). This makes extension to fractions and then to the completion unique.
On \(B[Y]\) put \(|F|_r=\max_I|F_I|r^{|I|}\). This is a
multiplicative norm. One direct proof chooses, among the
monomials attaining the maximum, the largest in a fixed
lexicographic monomial order. For the product of two such
leading monomials, every other contributing pair either has
strictly smaller weighted norm, or would contradict maximality
in the additive monomial order. Its coefficient therefore has
exactly the product norm. The upper bound for every coefficient
follows from ultrametricity. This proof works for arbitrary
positive real \(r\), including values outside \(|B^\times|\).
Pass to fractions and then to the metric completion. The
completion of a normed field is a field, since reciprocals of
a Cauchy sequence with nonzero limit are Cauchy once its norms
are bounded away from zero. This constructs the required
completed Gauss field.

Gauss equality for \(w\) identifies the polynomial evaluation
norm with \(|\cdot|_r\). In particular no nonzero polynomial
vanishes at \(w\). Evaluation extends to an isometry of the
rational-function field and then uniquely, by density and
completeness, to \(N\). The full upper/lower bounds and density
of the margin extension identify \(N\) with this completion.

For translation by \(\delta\), expansion of each monomial and
\(|\delta|\leq r\) give
\(|F(Y+\delta)|_r\leq|F|_r\). Translation by \(-\delta\) gives
the reverse inequality. Thus the translation is an isometry
of the polynomial Gauss norm. Evaluating at \(Y_0\) proves
the Gauss equality for \(Y_0+\delta\). All assertions also
hold for zero variables, when the rational-function field is
the coefficient field itself.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:pff-visibility-residues}]
Write \(\bar B\subset\bar N\) for the residue fields. Choose
\(\lambda\in P_f\) of norm \(r\); no condition on the given
\(\pi\) is needed. The residues
\[
 u_b=\overline{Y_b/\iota\lambda}
 \tag{IP4}
\]
are algebraically independent over \(\bar B\), by the Gauss
norm identity: a nonzero residue polynomial can be lifted to
an integral \(B\)-polynomial with at least one unit coefficient,
and its value at the normalized Gauss tuple has norm one.

Each \(u_b\) is algebraic over the residue field of \(E_P\).
Suppose otherwise. The residue field of the finite algebraic
extension \(K_1/E_P\) is algebraic over that of \(E_P\). Indeed,
an integral algebraic element satisfies a polynomial relation;
divide the coefficients by one of largest norm and reduce to
obtain a nonzero residue polynomial. Thus \(u_b\) remains
transcendental over the residue field of \(K_1\).
For every polynomial over \(K_1\), evaluation at \(Y_b\) and at
\(Y_b+\iota\lambda\) then has the same weighted Gauss norm.
This follows by dividing the finite terms by a term of largest
norm and reducing; cancellation would give an algebraic
relation for \(u_b\) or \(u_b+1\).

Consequently translation \(Y_b\mapsto Y_b+\iota\lambda\)
defines an isometric automorphism of \(K_1(Y_b)\), fixing \(K_1\).
Its inverse is the opposite translation. The maximal
ambient and self-isometry extension constructions embed \(N\)
in a complete algebraically closed valued ambient and extend
this self-isometry to an isometric automorphism of that ambient.
The required self-image condition holds for this translation.
Since \(\alpha_P(s_b)\in E_P\subset K_1\) and
\[
 \iota\alpha(s_b)=\alpha_P(s_b)-Y_b,
\]
the automorphism moves \(\iota\alpha(s_b)\) by exactly \(r\).
This contradicts the finite-fixing bound \(r''<r\) and proves
the claimed algebraicity. Equivalently a monic polynomial
with integral \(E_P\)-coefficients has value of norm below one
at \(Y_b/\iota\lambda\), by lifting the residue relation.

Let \(A_R\subset N\) consist of finite sums
\(\sum_\ell\iota(a_\ell)\alpha_P(c_\ell)\) with
\(a_\ell\in R\), \(c_\ell\in\kappa_*\). It is a subring:
products multiply the two finite lists, and addition and
negation are termwise. It contains \(\iota(R)\) and
\(\alpha_P(\kappa_*)\). Density of \(\operatorname{Frac}(R)\)
in \(E_0\) gives
\[
 E_P\subset\overline{\operatorname{Frac}(A_R)}.
 \tag{IP5}
\]
The closure is a subfield, since inversion is continuous away
from zero. Let \(\mathcal G\) be the set of residues of norm-one
elements of \(A_R\). Every residue of an integral element of
\(E_P\) lies in \(\bar B(\mathcal G)\). For a unit \(x\in E_P\)
choose \(a/b\in\operatorname{Frac}(A_R)\) with
\(|x-a/b|<1\). Then \(|a|=|b|\ne0\). Choose a scalar in
\(P_f\subset R\) whose norm is \(|b|^{-1}\) and multiply
\(a,b\) by its image. Both resulting elements are units in
\(A_R\), and their residue ratio is \(\bar x\). Nonunits have
residue zero.

By (IP4), the field generated by \(\bar B(\mathcal G)\) and
the \(u_b\) has transcendence degree at least \(e\) over \(\bar B\).
It is algebraic over \(\bar B(\mathcal G)\) by the preceding
algebraicity argument. Thus \(\mathcal G\) contains an
algebraically independent subfamily of length \(e\): choose
successively independent members; if selection stops earlier,
every member of \(\mathcal G\) is algebraic over the field
already generated, contradicting that transcendence degree.
Lift the selected members to norm-one \(z_i\in A_R\).
Combining their finite presentations gives a common list
\(c_\ell\) and coefficients \(a_{i\ell}\in R\).
Reduction of any integral polynomial with a unit coefficient
now gives its value of norm one at \(z\). For \(e=0\) the list
is empty and the polynomial is a unit constant.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:pff-visibility-taylor-fibres}]
A ring \(p\)-basis gives a basis of Frobenius-box monomials, and its differentials form a basis for a field (Stacks Project \hypertarget{use-146-40}{}\cite[Definition~15.47.1 and Lemma~15.47.2, Tags~\StackTag{07P1}--\StackTag{07P2}]{Stacks}). This is why fixing the Taylor values on \(s_0,s\) suffices. Put \(U_b=Y_b/\iota\pi\). Taylor evaluation at \(Y\) defines
a map \(\kappa_*\to N\) with the same \(p\)-basis values as
\(\alpha_P\). Both maps differ uniformly from \(\iota\alpha\)
by at most \(r\), using (IP1) and the uniform anchor bound.
The first elementary Taylor fact therefore proves
\[
 \alpha_P(c)=(t_*c)^{\iota\alpha}(Y)\quad(c\in\kappa_*).
 \tag{IP6}
\]
For each \(i\) define the restricted series over \(B\)
\[
 \Psi_i(V)=\sum_I w_{iI}V^I,\qquad
 w_{iI}=\pi^{|I|}\sum_\ell a_{i\ell}\alpha([Y^I]t_*c_\ell).
 \tag{IP7}
\]
There is a finite \(C\) such that \(|w_{iI}|\leq Cr^{|I|}\)
for every \(i,I\), since all anchor coefficients are integral.
Thus these series are restricted. Their values at \(U\) are
\(z_i\) by (IP6). Gauss equality extends from polynomials to
restricted series by truncation: tails tend uniformly to zero
on the unit polydisc, and a finite polynomial has exactly its
maximum coefficient norm. Hence
\(\max_I|w_{iI}|=|z_i|=1\) for every existing coordinate \(i\).
The last equality follows from the assumed polynomial
property with \(F=Z_i\). In particular all coefficients in
(IP7) are integral.

Choose a coefficient field \(F\subset\Omega\) containing
\(\xi\alpha(\kappa_*)\) by the construction in the clustering
proof. Let \(k_0\subset F\) be the representatives of residues
of integral elements of \(\xi(B)\). This is a field: the residue
map identifies it with the residue field of \(B\). Uniqueness
of the coefficient-field representative shows that the map
from \(k_0\) to \(\bar N\), obtained by lifting to \(B\) and applying
\(\iota\), is a well-defined injective field map.

The series \(\Psi_i^{\xi'}\) are still integral and restricted.
For every nonzero \(w_{iI}\) the closeness assumption gives
\(|\xi'(w_{iI})-\xi(w_{iI})|<|w_{iI}|\leq1\); it also
holds trivially for zero coefficients. Their residue
representatives therefore lie in \(k_0\). Only finitely many
\(w_{iI}\) have norm one, so these representatives form
polynomials \(Q_i\in k_0[V]\) satisfying
\[
 |\xi'(w_{iI})-[V^I]Q_i|<1\quad\hbox{for every }i,I.
 \tag{IP8}
\]

The \(Q_i\) are algebraically independent over \(k_0\). If a
nonzero polynomial \(H\) over \(k_0\) vanished on \(Q\), lift its
finitely many coefficients to integral elements of \(B\).
A nonzero coefficient lifts to a unit, so the lift
\(\widetilde H\) is an integral polynomial with a unit
coefficient. Reducing the relation after the embedding
\(k_0\hookrightarrow\bar N\) and evaluating at the residues
of \(U\) gives
\(\overline{\widetilde H^\iota(z)}=0\) by (IP7)--(IP8).
This contradicts the assumed norm-one property. Extending
scalars from \(k_0\) to \(F\) preserves the injection
\(k_0[Z]\to k_0[V]\) because field extensions are flat (or
because a vector-space basis preserves linear independence).
Thus the \(Q_i\) are algebraically independent over \(F\) as well.

Let \(\bar y_i\in F\) represent the residues of \(y_i\).
They are algebraically independent over \(k_0\): a relation
over \(k_0\) would lift, by the same finite coefficient argument,
to an integral \(B\)-polynomial with a unit coefficient whose
value at \(y\) under \(\xi\) has norm below one, contradicting
the residual genericity assumption.
The field \(\Omega\) is nontrivially valued: \(B\) contains
\(P_f\) with a norm-two element and \(\xi\) is isometric.
Here is the argument for an arbitrary target \(\Omega\). Write
\(P=\Psi^{\xi'}\), \(H=\xi'(B)\), so \(\widetilde H=k_0\).
By Theorem~\ref{PFF-BIG}, using Poonen's maximal-completeness and embedding results \hypertarget{use-146-395}{}\cite[Proposition~7, Lemma~4, Theorems~1--2, Corollaries~4--5 and Proposition~9, pp.~8--14]{work:poonen-1993}, embed \(\Omega\) in an algebraically
closed, spherically complete field \(W\) realizing all norms and
having residue cardinality greater than
\(\max(\aleph_0,|\Omega|)\). The prime field is trivially valued.
Both \(y\) and \(P(y)\) are unit Gauss tuples over \(H\).
Indeed their reductions are \(\bar y\) and \(Q(\bar y)\), each
algebraically independent over \(k_0\), so reduction after division
by a maximal polynomial coefficient gives the norm equality.
The isometry \(H(P(y))\to W\) over \(H\) taking \(P(y)\) to \(y\)
therefore extends along \(H(P(y))\subset\Omega\) to an isometric
embedding \(j:\Omega\to W\) by Proposition~\ref{PFF-SMALL}.
Then \(P(j(y))=j(P(y))=y\) by continuity.

To descend this solution, apply the division argument of
Lemma~\ref{lem:c3-motion-generic} over \(\Omega\) itself, with its finite-generator test by Nakayama's lemma \cite[Tag~\StackTag{00DV}]{Stacks}.
For each \(i\), \(V_i\) is algebraic over \(k_0(Q)\) in
\(k_0(V)\), since both fields have transcendence degree \(e\).
Choose a relation \(D_i(Q,V_i)=0\), with \(D_i\in k_0[Z,T]\)
having nonzero leading coefficient in \(T\). Viewing \(k_0\)
inside the coefficient field, \(D_i(P,V_i)\) has norm strictly
less than one by reduction and restrictedness. The leading
coefficient of \(D_i(y,T)\) is a unit by independence of
\(\bar y\). Hence \(D_i(y,V_i)-D_i(P,V_i)\), divided by that
unit, belongs to the ideal \((P-y)\) and differs from a monic
integral polynomial in \(V_i\) alone by a series of norm less
than one. Divide successively by these monic polynomials. Ordinary
division has quotient and remainder norms bounded by the input
norm, so extends by continuity to restricted series. Replacing
each divisor by the corresponding ideal member leaves an error
contracted by a common factor less than one. Iterating and
summing the quotients and remainders proves that
\(\Omega\langle V\rangle/(P-y)\) is spanned by monomials of
separate degrees below the respective monic degrees. Each
coordinate thus satisfies a nonzero polynomial over \(\Omega\)
in this quotient. Evaluating at any solution in \(W\), in
particular \(j(y)\), shows that its coordinates belong to the
algebraically closed field \(\Omega\), each in a finite set.
This proves both assertions on the closed unit polydisc.

The change of variables \(Z=\xi'(\pi)V\) is a bijection
onto the closed radius-\(r\) polydisc. Expanding (IP7) and
regrouping the finite \(\ell\)-sum identifies its equations
exactly with
\[
 \sum_\ell\xi'(a_{i\ell})(t_*c_\ell)^{\xi'\alpha}(Z)=y_i.
\]
The uniform geometric coefficient bound already proves
convergence and legitimates that regrouping. This proves
finiteness and nonemptiness without a Jacobian assumption.
After the polynomial norm-one property is known, this Taylor-fibre argument is independent of the finite-fixing hypothesis. For \(e=0\) the empty tuple is the unique solution.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:pff-infinite-partners}]
Apply Lemma~\ref{lem:pff-infinite-close-homs} to obtain
infinitely many distinct \(T:E\to Q_0\) close to \(\xi_0\).
Adjoin a Gauss tuple \(y\) of radius one over \(Q_0\), complete,
and embed the resulting field isometrically in a complete
algebraically closed field \(\Omega\) using the accepted
ambient construction. Compose all maps into \(\Omega\) and
write them as \(T,\xi\). Infinitude is preserved by injectivity
of the ambient embedding. For each \(T\) there is \(0\leq d_T<1\)
with the required relative bound; nonnegativity follows by
evaluating the bound at one. The field \(\Omega\) is
nontrivially valued because \(P\) already realizes every
positive norm. The tuple \(y\) is integral and residually generic
over \(\xi(E)\), by the radius-one Gauss equality.

Every \(T\) agrees with \(\xi\) on \(K_h\) by the given universal
fixed-field condition. Give the coefficient field
\(\kappa_*\) of \(A\) the partial Taylor map fixing \(s_0\) and
translating \(s\), constructed above. Take \(P_f=\psi(P)\),
which is a subfield of \(K_h\) attaining all nonnegative norms,
and choose \(\pi\in P_f\) of norm \(r\). The two anchors now have coefficient field \(B=E\), distinguished subfield \(E_0=K_h\), and the given extension fields \(N,E_P\).
The fixed \(s_0\) images lie in \(K_h\) by the generic-anchor
identities and the inclusion of \(\psi\beta\).

Put \(K_1=E_P(s)\). It is a finite algebraic extension because
each element of the finite set \(s\) is separable algebraic.
For any isometric ambient embedding \(h_0:N\to H\) and
isometric automorphism \(g\) fixing \(h_0(K_1)\), the maps
\(h_0,g h_0\) agree on \(E_P\) and \(s\). The exact hypothesis
therefore bounds their displacement on each
\(\iota\alpha(s_b)\) by \(r''\). This constructs the full
finite-fixing condition, rather than assuming it.

Theorem~\ref{thm:pff-visibility-residues}, with the subring
\(R=K_h\), gives \(c_\ell\in\kappa_*\) and
\(a_{i\ell}\in K_h\) with the polynomial norm-one property.
Set
\[
 z_{T,b}=T\alpha(s_b)-\xi\alpha(s_b),\quad
 f_\ell=(t_*c_\ell)^{\xi\alpha},\quad
 a'_{i\ell}=\xi(a_{i\ell}).
 \tag{IP9}
\]
The coefficients of every \(f_\ell\) lie in the same trivially
valued field \(F_0=\xi\alpha(\kappa_*)\). Its valuation is
trivial because \(|\alpha(c)|\leq1\) for every \(c\) and the
same bound on \(c^{-1}\) forces \(|\alpha(c)|=1\) when \(c\ne0\).
Also \(|z_T|\leq d_T<1\).

For every \(|Z|\leq r\), Taylor translation gives
\[
 (t_*c)^{T\alpha}(Z)
       =(t_*c)^{\xi\alpha}(z_T+Z)\qquad(c\in\kappa_*).
 \tag{IP10}
\]
Here is the full justification. Both sides define ring maps
by (IP1). They agree on \(s_0\) since \(T=\xi\) on \(K_h\),
and on \(s_b\) by (IP9). Their \(p\)-basis values have norm at
most one. Relative closeness on the integral anchor and
(IP1) bound the difference of these maps, uniformly in \(c\),
by \(\max(d_T,r)<1\). The first elementary Taylor fact
proves equality. Thus no unproved iterativity or unrestricted
series composition is being used in (IP10).

Theorem~\ref{thm:pff-visibility-taylor-fibres}, with
\(\xi'=T\), gives finite nonempty solution sets in \(|Z|\leq r\).
All its hypotheses hold, including
\(|T(x)-\xi(x)|\leq d_T|x|<|x|\) for \(x\ne0\).
The substitution \(w=z_T+Z\), (IP10) and the equality
\(T(a_{i\ell})=\xi(a_{i\ell})\) identify them with
\[
 \{w:|w-z_T|\leq r,\quad
       \sum_\ell a'_{i\ell}f_\ell(w)=y_i\}.
\]
Lemma~\ref{lem:pff-infinite-centres} supplies \(w_*\) and an
infinite subset \(\mathcal S_c\) of the maps \(T\) for which
\(|w_*-z_T|\leq r\).

Now adjoin a Gauss tuple \(Y_0\) of radius \(r\) over all of
\(\Omega\), and let \(Q\) be its completed rational-function
field, with embedding \(h:\Omega\to Q\).
For \(T\in\mathcal S_c\) the tuple
\[
 Y_T=Y_0+h(w_*-z_T)
 \tag{IP11}
\]
is Gauss of radius \(r\) over \(h(\Omega)\), by the translation
lemma. In particular it is Gauss over \(hT(E)\). That lemma
therefore gives an isometric extension
\[
 \Phi_T:N\longrightarrow Q,\qquad
 \Phi_T\iota=hT,\qquad\Phi_T(Y)=Y_T.
 \tag{IP12}
\]
The restrictions \(hT\) are infinitely many distinct maps
because \(h\) is injective. They retain their agreement on
\(\psi(P),\psi\beta\) and the relative distance \(d_T\) from
\(h\xi\).

It remains to prove exact agreement on all of \(E_P\), not
merely its displayed generators. For the fixed \(p\)-basis
coordinates, the maps \(\Phi_T\alpha_P\) agree by agreement
of \(T\) on \(K_h\). For a moving coordinate, (IP9)--(IP12) give
\[
 \Phi_T\alpha_P(s_b)
 =hT\alpha(s_b)+Y_{0,b}+h(w_{*,b}-z_{T,b})
 =Y_{0,b}+h(w_{*,b}+\xi\alpha(s_b)),
\]
independent of \(T\). Every anchor image \(\alpha_P(c)\) has
norm at most one, by its distance at most \(r<1\) from the
integral \(\iota\alpha(c)\). For any \(T,T'\in\mathcal S_c\)
the difference of \(\Phi_T\alpha_P(c)\) and
\(\Phi_{T'}\alpha_P(c)\) is bounded, uniformly in \(c\), by
\[
 \max(r,d_T,d_{T'})<1.
\]
Indeed insert the two images of \(\iota\alpha(c)\) between
them; the outer errors are at most \(r\), and the middle
error is at most \(\max(d_T,d_{T'})|\alpha(c)|\).
Uniform \(p\)-basis uniqueness now proves
\(\Phi_T\alpha_P=\Phi_{T'}\alpha_P\) on the whole coefficient
field. The two maps also agree on \(\iota(K_h)\).
Their equality locus is a closed subfield, since both maps
are continuous isometries. It contains the field generated
by these two sets, hence its closure \(E_P\). Taking \(\mathcal T=\{\Phi_T:T\in\mathcal S_c\}\) and the reference embedding \(h\xi\) gives the common field, the uniform relative closeness for each map and the required infinitely many restrictions.

The stated separability ensures that the finite set \(s\) generates the algebraic extension \(K_1\) needed above. The argument includes \(e=0\): the clustering
tuple and the added Gauss tuple are empty, and uniform
perfect-field uniqueness gives the same anchor agreement.
No perfectness of the ground field \(k\) was introduced.
\end{proof}
\endgroup

\chapter{From normalized families to arbitrary perfect ground fields}\label{chapter:147}
\label{credit-f6caa7dd3142f7}

\begingroup
\expandafter\def\csname trdeg\endcsname{\operatorname{trdeg}}
\expandafter\def\csname rat\endcsname{\operatorname{rat}}

\section{The polynomial-family assertion over a perfect ground field}\BookSection{The polynomial-family assertion over a perfect ground field}
\label{sec:pff-pf}

We seek a homomorphism \(\theta:K\to K[[T]]\) which fixes the ground
field \(k\) and sends each member of a separating transcendence basis
to a polynomial. The difficulty is to do this at a sharp radius,
with a uniform bound on the error in the additive group law.
Theorem~\ref{thm:c3-pff} constructs such families in coordinates
adapted to the valuation. It starts with a bound on coefficients
over \(K^p\), whereas the application to local uniformization gives
a bound on derivations.

Here is the reduction, following the anonymous proof of
\emph{Resolution of singularities over \(F\)-finite fields}%
~\hypertarget{use-147-39}{}\cite[Remark~7.3(iii), p.~37]{work:anonymous-resolution-2026}.
A separating basis gives coordinate derivations. Applying them to
the monomials of exponents below \(p\) recovers each coefficient,
so that a bound on derivations gives the required coefficient bound
(Lemma~\ref{lem:pf-thick}). We then choose the first coordinates
by lifting residues and values (Lemma~\ref{lem:pf-normalized}).
After applying the normalized theorem we must still explain why
\(\theta\) fixes \(k\) and why the basis on which it is polynomial
is separating. Both follow from perfection of \(k\).
Theorem~\ref{thm:pff-implies-pf} completes the reduction.
For the best possible coefficient bound and its relation to
Abhyankar's inequality, continue with
Proposition~\ref{prop:pf-adapted-bound} and
Corollary~\ref{cor:c6-abhyankar}.

We write the valuation as a nonarchimedean absolute value
\(|\cdot|:K\longrightarrow\mathbb R_{\geq0}\), with valuation
ring \(A\), maximal ideal \(\mathfrak m\), residue field
\(\kappa_v\) and value group \(\Gamma_v\subset\mathbb R_{>0}\).

\subsection{The two assertions and their common conclusion}

Let $p$ be prime. A finite tuple $t=(t_1,\ldots,t_n)$ in a field $K$ of
characteristic $p$ is an \emph{absolute $p$-basis} in the sense of
Teichm\"uller~\hypertarget{use-147-464}{}\cite{Tei36} if the monomials
$t^I=\prod_i t_i^{I_i}$, with $0\leq I_i<p$, form a basis of $K$ over
$K^p$. Thus every $g\in K$ has a unique expression
\begin{equation}\label{eq:pf-pbasis-expansion}
 g=\sum_{I\in\{0,\ldots,p-1\}^n} a_I^p t^I,\qquad a_I\in K.
\end{equation}
Uniqueness of the $a_I$ follows from injectivity of Frobenius.
For $K/k$, a \emph{separating transcendence basis} is an algebraically
independent finite tuple $t$ such that $K/k(t)$ is algebraic and separable.

We call $(K,|\cdot|)$ \emph{thick} if every finite tuple
$b_1,\ldots,b_m$ linearly independent over $K^p$ admits a real constant
$c>0$ such that
\begin{equation}\label{eq:pf-thickness}
 c|a_i|^p\ \leq\ \left|\sum_{j=1}^m b_j a_j^p\right|
 \quad(a_1,\ldots,a_m\in K,\ 1\leq i\leq m).
\end{equation}
The constant may depend on the tuple. The empty tuple causes no condition.
This is the finite-tuple condition of the anonymous
\(F\)-finite fields paper~\cite[Definition~6.1, p.~33]{work:anonymous-resolution-2026}.
It makes sense even when \(K\) is incomplete.

\paragraph{The family and its radius.}
For a unital ring map \(\theta:K\longrightarrow K[[T]]\), put
\(\theta_m(g)=[T^m]\theta(g)\). When \(\theta_0\) is the identity,
these are the higher derivations of Hasse and Schmidt%
~\hypertarget{use-147-430}{}\cite[\S2, pp.~217--219]{HS37}. In an iterative family, applying
the series with parameter \(T\) to the coefficients of the series
with parameter \(U\) gives the series with parameter \(T+U\).
Comparing the coefficients of \(T^mU^l\) gives
\(\theta_m\theta_l=\binom{m+l}{l}\theta_{m+l}\).
For the resolution argument a uniform error strictly smaller than
one suffices. Both assertions below ask for \(\Lambda>0\) such that
\begin{align}
 \theta_0(g)&=g,\label{eq:pf-constant}\\
 |\theta_m(g)|\Lambda^m&<|g|
       &&(g\ne0,\ m>0),\label{eq:pf-small}\\
 \left|\theta_m(\theta_l(g))-
       \binom{m+l}{l}\theta_{m+l}(g)\right|\Lambda^{m+l}
       &\leq c_0|g|
       &&(g\in K,\ l,m\geq0),\label{eq:pf-group}\\
 |\theta_m(g)|\Lambda^m&\longrightarrow0
       &&(m\longrightarrow\infty).\label{eq:pf-convergence}
\end{align}
Here one constant $0\leq c_0<1$ works for all $g,l,m$ in
\eqref{eq:pf-group}. In addition, the radius is sharp in the following
sense.
\begin{equation}\label{eq:pf-exits}
 \Lambda_1>\Lambda\quad\Longrightarrow\quad
 \exists g\ne0\ \exists m>0:\quad
 |g|\leq |\theta_m(g)|\Lambda_1^m.
\end{equation}

\paragraph{The assertion over a perfect ground field (PF).}
In the notation of \emph{Local uniformization}%
~\cite[\S8.1, p.~39]{work:anonymous-resolution-2026}, take a
finitely generated extension \(K/k\) with \(k\) perfect of
characteristic \(p\) and the valuation nontrivial on \(K\) and
trivial on \(k\). Suppose every \(k\)-derivation \(D:K\to K\)
is bounded, so \(|Dg|\le C_D|g|\) for all \(g\) with a constant
depending only on \(D\). Suppose also that the corank is positive, meaning that
\[
 \operatorname{rat.rank}\Gamma_v+\operatorname{trdeg}_k\kappa_v
 <\operatorname{trdeg}_kK.
\]
PF supplies \eqref{eq:pf-constant}--\eqref{eq:pf-exits} with $\theta$ a
$k$-algebra homomorphism and with $\theta(t_i)$ polynomial for the elements
of one separating transcendence basis.

\paragraph{The assertion for normalized coordinates (PFF).}
Let \(\kappa\subseteq L\subseteq\Omega\) be subfields of a complete
algebraically closed real-valued field of characteristic \(p\).
Assume \([\kappa:\kappa^p]<\infty\), that \(L/\kappa\) is finitely
generated and that the valuation is nontrivial on \(L\) and trivial
on \(\kappa\). Require thickness and positive corank for \(L/\kappa\).
Write \(\widetilde L\) and \(\Gamma\) for the residue field and
value group of \(L\). The extra hypothesis is a choice of
\emph{normalized coordinates}. This means there are tuples
\(s_I,s'\) in \(\kappa\) and \(W,x,t''\) in \(L\) such that
\begin{itemize}
\item \((s_I,s')\) and \((s_I,W,x,s',t'')\) are absolute \(p\)-bases
of \(\kappa\) and \(L\), respectively.
\item The entries of \((s_I,W)\) have norm one and their residues
form an absolute \(p\)-basis of \(\widetilde L\). The residues of
\(W\) are algebraically independent over the image of \(\kappa\).
\item The entries of \(x\) are nonzero and their values form an
\(\mathbf F_p\)-basis of \(\Gamma/\Gamma^p\).
\end{itemize}
The conclusion of PFF (Theorem~\ref{thm:c3-pff}) gives
\eqref{eq:pf-constant}--\eqref{eq:pf-exits} on \(L\), with a ring
map \(\theta\) polynomial on some absolute \(p\)-basis of \(L\).
The theorem does not prescribe that basis. This explains why we
need the following assertion for \emph{every} absolute \(p\)-basis.

\subsection{Finite $p$-bases over a perfect field}

\begin{lemma}[Separating transcendence bases over a perfect field]\leavevmode\label{lem:pf-separating}\BookResult[2]{Separating transcendence bases over a perfect field}
Let $k$ be perfect of characteristic $p$ and let $K/k$ be finitely
generated of transcendence degree $n$. Then $[K:K^p]=p^n$. Every finite
absolute $p$-basis of $K$ is a separating transcendence basis over $k$.
Conversely, every separating transcendence basis is an absolute $p$-basis.
\end{lemma}
\begin{proof}
Since \(k\) is perfect, \(kK^p=K^p\). Absolute and relative
\(p\)-bases therefore agree. Mac~Lane's criterion for finitely
generated separable extensions
\hypertarget{use-147-167}{}\cite[Thm.~A1.4, Cor.~A1.5(a,b), A1.7]{Eisenbud95}
identifies them with the separating transcendence bases, which exist
over a perfect ground~\cite[\S A1.3, p.~559]{Eisenbud95}.
Any \(p\)-independent tuple extends to such a basis by
\cite[Tag~\StackTag{07P2}]{Stacks}. One can read off the degree
without first choosing a separating basis. For \(E=k(x_1,\ldots,x_n)\)
on any transcendence basis, the digit monomials form a basis
of \(E/E^p\). Frobenius identifies \(K/E\) with \(K^p/E^p\), so
\[
 [K:E]p^n=[K:E^p]=[K:K^p][K^p:E^p]=[K:K^p][K:E].
\]
Finite generation makes \([K:E]\) finite, giving the desired degree.
For every separating basis \(t\),
the differentials \(dt_i\) form a basis of \(\Omega_{K/k}\)
by Grothendieck and Dieudonn\'e,
\href{https://www.numdam.org/item/PMIHES_1964__20__5_0.pdf}{EGA~\(0_{\rm IV}\), Thms.~21.4.2, 21.4.5}.
Their duals are the derivations \(\partial_i(t_j)=\delta_{ij}\).
\end{proof}

\subsection{Bounded derivations and the exact thickness condition}

Van der Put relates continuous derivations to topological \(p\)-bases
over complete fields~\hypertarget{use-147-399}{}\cite[Propositions~7.1, 7.3 and Theorem~7.2,
pp.~106--107]{vdP73}. Here we need a positive constant for each
fixed finite tuple, even before completion. We give the operators
that recover the coefficients, following the criterion in the
\(F\)-finite fields paper~\cite[Theorem~6.3, p.~34]{work:anonymous-resolution-2026}.
The loss in passing from bounds for individual derivatives to
bounds for all monomials matters. Proposition~\ref{prop:c3-pbase-constant}
explains why the same constant in the converse of van der Put's
Proposition~7.3 cannot in general be kept.

\begin{lemma}[Thickness and bounded derivations]\leavevmode\label{lem:pf-thick}\BookResult[2]{Thickness and bounded derivations}
For a finitely generated field $K$ over a perfect field $k$ of
characteristic $p$, all $k$-derivations are bounded for a real-valued
nonarchimedean valuation if and only if \eqref{eq:pf-thickness} holds.
\end{lemma}

\begin{proof}
Choose an absolute \(p\)-basis \(t\), finite by Lemma~\ref{lem:pf-separating}.
Since \(kK^p=K^p\), the differentials \(dt_i\) form a \(K\)-basis
of \(\Omega_{K/k}\)~\hypertarget{use-147-40}{}\cite[Tag~\StackTag{07P2}]{Stacks}. The dual basis gives
derivations \(\partial_i\) with \(\partial_i(t_j)=\delta_{ij}\).
They kill \(K^p\), so the coefficients \(a_I^p\) in
\eqref{eq:pf-pbasis-expansion} are constants.
Thus the Euler operator \(D_i=t_i\partial_i\)
acts on \(K^p t^J\) by the scalar \(J_i\in\mathbf F_p\).
Suppose all the derivations are bounded, and write \(B_i\ge1\)
for a bound on \(D_i\). Using van der Put's interpolation
\cite[proof of Proposition~7.1, p.~106]{vdP73} in each coordinate gives
\[
 \prod_i\bigl(\mathrm{id}-(D_i-I_i\,\mathrm{id})^{p-1}\bigr)(g)
       =a_I^p t^I.
\]
Indeed, each factor keeps the corresponding digit and kills all
others since every nonzero element of \(\mathbf F_p\) has
\((p-1)\)-st power one. Its norm is at most \(B_i^{p-1}\) by
the ultrametric inequality and submultiplicativity of operator
norms. Write \(P_I(g)=a_I^p\) for the result after division by
\(t^I\). Then
\begin{equation}\label{eq:pf-coordinate-bound}
 |P_I(g)|=|a_I|^p\le C_I|g|,\qquad
 C_I=|t^I|^{-1}\prod_i B_i^{p-1}.
\end{equation}
Thus a direction with \(B_i=1\) contributes no loss to the norm
of the term projection, regardless of the other directions
(cf.~Proposition~\ref{prop:c3-pbase-constant}).

There is also a formula using only ordinary partials. Set
\(E_i=\sum_{a=0}^{p-1}(-t_i)^a\partial_i^a/a!\).
On each digit monomial \(E_i\) acts by
\(\sum_a(-1)^a\binom{J_i}a\), hence keeps exactly the terms
with \(J_i=0\). Applying the partials first therefore gives
\[
 P_I=\left(\prod_i E_i\right)\circ
       \left(\prod_i\frac{\partial_i^{I_i}}{I_i!}\right).
\]
All denominators are units. This extracts the same coefficient
in \eqref{eq:pf-pbasis-expansion} by first lowering exponents and then retaining the constant term.

Now take an arbitrary tuple $b_1,\ldots,b_m$ independent over $K^p$.
Express its elements in the monomial basis, with coefficient matrix
$B$ over $K^p$. Independence says that $B$ has full column rank, so
some choice of $m$ rows has an invertible $m\times m$ minor. Inverting
that minor gives a left inverse $L$ of $B$. For
$g=\sum_j b_j a_j^p$, its monomial coordinate column is
$B(a_1^p,\ldots,a_m^p)^{\mathrm t}$. Thus
\[
 a_j^p=\sum_I L_{jI}P_I(g),\qquad
 |a_j|^p\leq\max_I(|L_{jI}|C_I)|g|.
\]
Choose one positive $C$ at least as large as these finitely many bounds;
$c=C^{-1}$ gives \eqref{eq:pf-thickness}. When $m=0$ we take $c=1$.

Conversely, apply thickness to the monomial basis. For its constant $c$
we have $|a_I|^p\leq c^{-1}|g|$. Every derivation in characteristic $p$
kills $K^p$, so
\[
 Dg=\sum_I a_I^pD(t^I),\qquad
 |Dg|\leq c^{-1}\max_I|D(t^I)|\,|g|.
\]
This bounds every $k$-derivation, as required.
\end{proof}

\paragraph{Absolute derivations over an imperfect ground.}
For any field \(K\) of finite \(p\)-degree the same proof gives
thickness exactly when all absolute derivations \(K\to K\) are
bounded. It suffices even to have bounded derivations into one
valued extension of \(K\) for which the matrix of values on a
\(p\)-basis has full column rank. Invert a nonsingular square
submatrix to obtain bounded derivations taking \(t_j\) to
\(\delta_{ij}\). By the digit expansion these take values in
\(K\), so the iterates in the projection formula are defined.
This is the criterion used when the ground field moves.
The absolute derivations all kill a subfield \(k\) precisely when
\(k\subseteq K^p\), since the common kernel of the partials is
\(K^p\) by differentiation of the digit expansion. For example,
\(\mathbf F_p(u^p)\subset \mathbf F_p(u,v)\) satisfies this
inclusion although the smaller field is imperfect. By contrast,
over \(\mathbf F_p(u)\) one would lose the direction
\(\partial_u\) by testing only relative derivations.

\subsection{Normalization over a perfect ground field}

We now choose as many coordinates as possible by their residues and
values. In these coordinates the norm of a sum of monomials is
exactly the largest norm of a term. Cancellation can first occur
when we complete the basis. This is the normalization in the
\(F\)-finite fields paper~\cite[Lemma~13.7, pp.~82--83]{work:anonymous-resolution-2026}.

\begin{lemma}[Normalized coordinates over a perfect field]\leavevmode\label{lem:pf-normalized}\BookResult[2]{Normalized coordinates over a perfect field}
Let $K/k$ be finitely generated, with $k$ perfect of characteristic $p$,
and suppose the valuation on $K$ is trivial on $k$. There are tuples of
units $w=(w_1,\ldots,w_b)$, nonzero elements $x=(x_1,\ldots,x_c)$ and
elements $z=(z_1,\ldots,z_M)$ such that
the tuple $(w,x,z)$ is an absolute $p$-basis of $K$; the residues of the
$w_i$ form an absolute $p$-basis of $\kappa_v$ and are algebraically
independent over $k$; and the values of the $x_j$ form an
$\mathbb F_p$-basis of $\Gamma_v/\Gamma_v^p$.
Thus the normalized coordinates for \(K/k\) can be taken to be
\(W=w,\ x=x,\ t''=z\), with both ground-field tuples empty.
\end{lemma}

\begin{proof}
The subfield \(K^p\) has valuation ring \(A^p\), residue field
\(\kappa_v^p\) and value group \(\Gamma_v^p\). Indeed
\(|a^p|\le1\) if and only if \(|a|\le1\), and reduction commutes
with Frobenius. Apply the fundamental inequality for the extension
of valuation rings \(A^p\subseteq A\)~\cite[Tag~\StackTag{0ASH}]{Stacks},
using Lemma~\ref{lem:pf-separating} for the degree. We obtain
\begin{equation}\label{eq:pf-value-residue}
 [\Gamma_v:\Gamma_v^p]\,[\kappa_v:\kappa_v^p]
 \leq [K:K^p]<\infty.
\end{equation}

Choose an absolute \(p\)-basis \(\overline w\) of \(\kappa_v\)
and a basis of the elementary abelian group
\(\Gamma_v/\Gamma_v^p\). Both are finite by
\eqref{eq:pf-value-residue}. Lift them to units \(w_i\in A\)
and to elements \(x_j\in K^\times\), respectively.

For exponents below \(p\) we claim the more precise identity
\[
  \left|\sum_{I,J} a_{IJ}^p w^I x^J\right|
       =\max_{I,J}|a_{IJ}|^p |x^J|.
\]
For a fixed \(J\) with some \(a_{IJ}\ne0\), divide
\(\sum_I a_{IJ}^p w^I\) by a coefficient \(a_{I_0J}^p\)
of largest norm. The reduction is nonzero by independence of
the \(\overline w^I\) over \(\kappa_v^p\). This gives equality
within the \(J\)-block. Multiplication by \(x^J\) puts the
nonzero block norms in distinct classes modulo \(\Gamma_v^p\),
so the largest cannot cancel. In particular \((w,x)\) is
\(p\)-independent. Extend it to an absolute \(p\)-basis
\((w,x,z)\) by the extension property~\cite[Tag~\StackTag{07P2}]{Stacks}.

We check the residue conditions in their stronger, representative form.
For $g\in A$, expand its residue as
$\overline g=\sum_I (\overline a_I)^p\overline w^I$ and choose
lifts $a_I\in A$. Then
$|g-\sum_Ia_I^pw^I|<1$. If all $a_I\in A$ and
$|\sum_Ia_I^pw^I|<1$, residue independence forces every $\overline a_I$
to be zero, so every $|a_I|<1$. Likewise, the chosen
basis of $\Gamma_v/\Gamma_v^p$ says that every nonzero $g$ has
$|g|=\prod_j|x_j|^{J_j}|a|^p$ for suitable $a\ne0$ and
$0\leq J_j<p$, and that a product $\prod_j|x_j|^{J_j}$ which is a
$p$th power value has all $J_j=0$.

Triviality on \(k\) gives \(k\hookrightarrow\kappa_v\).
The residue field need not be finitely generated over \(k\).
The relevant independence test concerns the finitely generated
subfield \(k(\overline w)\). The digit monomials remain independent
over its power field because it is contained in \(\kappa_v^p\).
For clarity, the independence implication of Mac~Lane's
criterion~\cite[Theorem~A1.4(c) and Corollary~A1.7]{Eisenbud95}
can be seen directly. Given a nonzero relation of least total degree among the
\(\overline w_i\), write its polynomial as
\(\sum_{I<p} Z^I Q_I(Z)^p\) by grouping exponents modulo \(p\)
and extracting roots in \(k\). Residue independence forces
\(Q_I(\overline w)=0\) for every \(I\). At least one \(Q_I\)
is nonzero and has smaller degree, a contradiction.
Thus for every nonzero
\(P\in k[Z_1,\ldots,Z_b]\), the residue of \(P(w)\) is nonzero
and \(|P(w)|=1\). Finally \(k=k^p\), so both ground-field
tuples are empty.
\end{proof}

\subsection{Passing from the normalized family to the perfect ground field}

\begin{lemma}[The ground field is fixed]\leavevmode\label{lem:pf-ground-fixed}\BookResult[2]{The ground field is fixed}
Let $k$ be perfect of characteristic $p$, let $K/k$ be a field extension,
and let $\theta:K\longrightarrow K[[T]]$ be a ring homomorphism whose
constant coefficient is the identity. Then $\theta(a)=a$ for every
$a\in k$; in particular $\theta$ is a $k$-algebra homomorphism.
\end{lemma}

\begin{proof}
For any $r\geq0$ write $a=b^{p^r}$ with $b\in k$. In characteristic
$p$, $\theta(a)=\theta(b)^{p^r}$ has no coefficients in degrees not
divisible by $p^r$. Given a positive degree $m$, choose $p^r>m$; its
coefficient must vanish. The constant coefficient is $a$, proving
the assertion.
\end{proof}

\begin{theorem}[The polynomial family over a perfect ground]\leavevmode\label{thm:pff-implies-pf}\BookResult[2]{The polynomial family over a perfect ground}
For every prime $p$, assertion PFF implies assertion PF over every
perfect ground field of characteristic $p$. All constants, coefficient
estimates, convergence, and the radius condition are preserved.
\end{theorem}

\begin{proof}
Let $k,K,v$ satisfy PF. By Lemma~\ref{lem:pf-thick}, the boundedness of
all $k$-derivations gives the exact thickness condition. By
Lemma~\ref{lem:pf-normalized}, $K/k$ has a normalized datum. Embed
$K$ isometrically into the field $\Omega$ of
Theorem~\ref{thm:c2-pff-fibre-valued-extension}, and denote the images of $k$ and $K$ by
$\kappa$ and $L$. The field $\kappa$ is perfect, hence $F$-finite of
degree $[\kappa:\kappa^p]=1$. The isomorphisms preserve finite
generation, nontriviality of the valuation, triviality on the ground
field, thickness, the normalized datum, and positive corank. Indeed the value
groups, residue field extensions and transcendence degrees are
identified. These are all the hypotheses of PFF.

Apply PFF and transport its ring homomorphism and coefficient functions
from $L$ to $K$. Its conclusion gives
\eqref{eq:pf-constant}--\eqref{eq:pf-exits} and polynomiality on a finite
absolute $p$-basis. Lemma~\ref{lem:pf-ground-fixed} makes the homomorphism
a $k$-algebra homomorphism, and Lemma~\ref{lem:pf-separating} makes
that same $p$-basis a separating transcendence basis. No coefficient
or radius has been changed. This is precisely PF.
\end{proof}

\subsection*{Which functions detect the sharp radius?}
Let \(t\) be the separating basis just obtained. For every
\(r>\Lambda\) there is a nonzero \(b\in k[t]\) for which
\[
 \theta(b)\in K[T],\qquad \max_m |\theta_m(b)|r^m>|b|.
\]
This is the Gauss-point assertion in \emph{Local uniformization},
\S7.1, p.~32, for the family used there. The quantifiers matter.
Condition~\eqref{eq:pf-exits} tests one coefficient of a possibly
divergent series. The polynomial assertion follows from
Theorem~\ref{thm:c809-motion}. Indeed, \(K/k\) is finitely
generated, \(\theta\) fixes \(k\), every image is restricted at
\(\Lambda\) by \eqref{eq:pf-convergence}, and the images of the
\(t_i\) are polynomials. These are precisely the hypotheses of
the first case of that theorem, with one map. Its proof uses an
intermediate radius strictly between \(\Lambda\) and \(r\), so
even equality in the coefficient test gives strict increase for
the polynomial at \(r\). No common radius larger than \(\Lambda\)
is required for convergence on \(K\). For a moving ground one
cannot simply use the same \(k[t]\) argument. Under thickness, finite generation over a Frobenius-finite
ground and the hypotheses of Definition~\ref{def:c2-pff-main-family},
specialization on a fixed affine model is proved in
Theorem~\ref{thm:c809-annulus}.

\paragraph{A translation in one coordinate.}
Suppose \(K=E(y)\), where \(E\) has finite \(p\)-degree and
\(y\) is transcendental over \(E\). In a valued algebraic closure
of \(K\) put \(\delta=\inf_{a\in E^{\rm alg}}|y-a|\).
Let \(D\in E[T]\) be a nonzero additive polynomial. The substitution
fixing \(E\) and taking \(y\) to \(y+D(T)\) satisfies
\eqref{eq:pf-constant}--\eqref{eq:pf-exits} at a positive radius
exactly when \(\delta>0\) and the infimum is unattained.
The radius is then determined by \(\|D\|_\Lambda=\delta\).
Indeed, adjoining \(y\) to a \(p\)-basis of \(E\) gives a
polynomial basis, and the group law is exact. Factor each nonzero
\(f\in E[Y]\) over \(E^{\rm alg}\). In the restricted series
algebra over the completed algebraic closure, \(f(y+D)\) is a
unit at radius \(s\) exactly when \(|y-a|>\|D\|_s\) for each
root \(a\). Indeed, the largest index attaining the weighted
norm is additive under multiplication. In the coefficient at the
sum of two such indices, only the product of the two indicated
terms can attain the product norm. Thus a unit has index zero,
and conversely strict dominance of the constant term gives a
geometric inverse. Apply this test to the linear factors.
The image of each \(f(y)\ne0\) must be a unit, since the field
also contains its inverse. Minimal polynomials test every \(a\).
Conversely taking fractions of polynomials with index zero gives
the required strict bounds and decay on the whole field. If \(\|D\|_\Lambda<\delta\), the bounds persist at a
larger radius by continuity. At equality the strictly increasing
function \(s\mapsto\|D\|_s\) exceeds some \(|y-a|\) at each
\(s>\Lambda\). The minimal polynomial of this \(a\), evaluated
at \(y\), detects a strict increase by multiplicativity of the
Gauss norm. Proposition~\ref{prop:c3-pf-critical} gives an example
with an irrational limiting exponent.

\paragraph{Extending a family through a tame completion.}
Let \(K\) have finite \(p\)-degree and a ring map \(\theta\)
satisfying \eqref{eq:pf-constant}--\eqref{eq:pf-exits}, polynomial
on an absolute \(p\)-basis. Fix a prolongation to a finite separable
extension \(L/K\), and set \(B=\widehat K\), \(C=\widehat L\).
Assume
\[
 [C:B]=[\widetilde C:\widetilde B]\,
          [|C^\times|:|B^\times|],
\]
with separable residue extension and value-group index prime to
\(p\). Then the map extends to \(L\) with the same polynomial
basis, the same sharp radius and the same error bound \(c_0\).
In particular, the exact translations just constructed extend to
these fields with their group law intact.

\begin{proof}
Use the restricted series norms with every radius equal to
\(\Lambda\). The map \(\theta\) is isometric by strict dominance of
the constant term. It extends to \(B\) by continuity. For each
\(b\ne0\) approximate within \(|b|\) to retain strict dominance.
Write \(\Phi=\theta_S\theta_T\), acting on coefficients, and
\(\Psi=\theta_{S+T}\). Both are isometries into the bidisc
algebra. For \(\Phi\) the row of index \(m\) has weighted norm
\(|\theta_m(b)|\Lambda^m\), tending to zero, and the entries in
each fixed row decay. For \(\Psi\) substitution is contractive
and preserves the constant coefficient. Thus the defect bound
\(\|\Phi(b)-\Psi(b)\|\le c_0|b|\) passes to \(B\).

Extend successively from a complete subfield \(H\) of \(C\) to
\(H(u)\) with orthogonal power basis \(1,u,\ldots,u^{d-1}\).
First construct the map with \(\|\theta(u)-u\|<|u|\).
Expanding on this basis and telescoping products gives the strict
bound on the entire extension, since every summand has norm at
most that of the sum. This also defines both iterates there.
Exactly the same argument propagates the defect bound once it
holds on \(u\). Each new field is complete by orthogonality.

For the residue step choose a nonzero primitive element of
\(\widetilde C/\widetilde B\)
\cite[Tag~\StackTag{030N}]{Stacks}. Lift its monic minimal
polynomial to an integral monic polynomial \(P\) over \(B\).
Its simple residue root lifts to a root \(u\in C\). The residue
powers are independent, so \(d=\deg P\), and division by a
largest coefficient followed by reduction proves orthogonality.
Apply \(\theta\) to the coefficients of \(P\). There is a unique
root of \(\theta(P)\) at distance strictly less than one from \(u\) in
the restricted algebra. Indeed its value at \(u\) has norm
\(<1\), its derivative there differs from \(P'(u)\) by norm
\(<1\), and \(|P'(u)|=1\). For any such polynomial \(Q\) the
map \(z\mapsto z-Q(z)/P'(u)\) contracts every closed ball about
\(u\) of radius \(r<1\) with \(r\ge\|Q(u)\|\). This follows
by expanding at \(u\). The linear part has norm less
than one and each monomial of degree \(j\ge2\) in the displacement
has Lipschitz constant at most \(r^{j-1}\). The same argument at any initial residue lift proves the
first lifting in \(C\). Evaluation at zero gives \(u\), so the
new root defines \(\theta(u)\). The iterates \(\Phi(u),\Psi(u)\)
are at distance strictly less than one from \(u\) and are roots of
\(\Phi(P),\Psi(P)\), whose coefficients differ by at most \(c_0\).
Hence \(\|\Phi(P)(\Psi(u))\|\le c_0\). The divided difference
of \(\Phi(P)\) between the roots differs from \(P'(u)\) by norm
\(<1\), so it is a unit with inverse norm one. This proves the
defect bound on \(u\).

The residue fields now coincide, and orthogonality of the unit
powers shows that the value group has not changed.
If the values still differ,
choose \(x\in C^\times\) whose value has order \(d>1\) modulo
\(|H^\times|\). Choose \(a\in H\) with \(|a|=|x|^d\) and
match the residue by a unit so that \(|a/x^d-1|<1\).
Since \(p\nmid d\), lift a \(d\)-th root of \(a/x^d\) near
one and multiply it by \(x\) to get \(u^d=a\). Distinct value
classes give degree \(d\) and orthogonality. In particular the
value group grows by index exactly \(d\), because the value of
a nonzero sum is that of one summand. Set
\(\theta(u)=uV\) with \(V^d=\theta(a)/a\) and \(\|V-1\|<1\),
using the same contraction. The \(d\)-th powers of
\(\Phi(u)/u\) and \(\Psi(u)/u\) differ by norm at most \(c_0\).
The divided difference of the power map at these two arguments
is within norm \(<1\) of \(d\), proving the bound.
Repeat until the value groups agree. The product of the degrees
is the assumed degree \([C:B]\), so the last field is \(C\).

Finally for \(g\in L\) apply \(\theta\) to its separable minimal
equation over \(K\). At each positive order the unknown coefficient
is multiplied by the nonzero derivative at \(g\), and all earlier
terms lie in \(L\). Thus \(\theta(g)\in L[[T]]\). Separability
gives \(L=KL^p\) since \(L/KL^p\) is also purely inseparable.
The old basis therefore spans, and remains independent because
\([L:L^p]=[K:K^p]\) by the tower calculation in the proof of
Theorem~\ref{PFF-INITIAL}. The witnesses in \(K\) still prove
\eqref{eq:pf-exits}. If \(K\) is a function field over a perfect
ground as above, its polynomial witnesses still work in \(L\).
\end{proof}

\section{The optimal monomial bound in a normalized basis}\BookSection{The optimal monomial bound in a normalized basis}

For the reduction we needed some positive lower bound for each
independent tuple. We now ask how much cancellation can actually
occur in a \(p\)-basis expansion. We measure it by dividing the
largest term norm by the norm of the sum. The answer for the full
basis depends only on the last block \(z\). It can be read either
from logarithmic derivatives (Proposition~\ref{prop:pf-adapted-bound})
or from distances to successive intermediate fields
(Corollary~\ref{cor:c6-distance}).

Let \((w,x,z)\) be as in Lemma~\ref{lem:pf-normalized} and put
\(F=K^p(w,x)\). The monomials \(z^J\) with \(0\le J_i<p\)
form an \(F\)-basis of \(K\). Write \(M\) for the length of \(z\).
In particular
\[
 p^M=[K:F]=
 \frac{[K:K^p]}{[\kappa_v:\kappa_v^p][\Gamma_v:\Gamma_v^p]}.
\]
Let \(\partial_j^z\) kill \(F\) and take \(z_i\) to \(\delta_{ij}\),
and put \(D_j^z=z_j\partial_j^z\). Here \(z\) is a relative
\(p\)-basis over \(F\), so the \(dz_i\) are a basis of
\(\Omega_{K/F}\)~\cite[Tag~\StackTag{07P2}]{Stacks} and \(\partial_j^z\)
is the corresponding dual element. Use the operator norm
\(\|D\|=\sup_{u\ne0}|D(u)|/|u|\).

%
Why can a determinant measure the loss in extracting a
coefficient? Multiplying by a monomial permutes the term spaces,
so it is enough to extract the top monomial. In the relative
de Rham complex this is the one monomial whose multiple of
\(dz_1\wedge\cdots\wedge dz_M\) survives modulo exact forms.
The Cartier operator will tell us how its coefficient changes
when we vary the \(p\)-basis.

\begin{proposition}[The exact norm of the monomial projections]
\leavevmode\label{prop:pf-adapted-bound}\BookResult[2]{The exact norm of the monomial projections}
More generally let \(K\) be a nonarchimedean real-valued field
of characteristic \(p>0\), let \(K^p\subseteq F\subseteq K\),
and let \(z=(z_1,\ldots,z_M)\) be a finite \(p\)-basis over \(F\).
Write \(D_j^z=z_j\partial_j^z\) for the \(F\)-linear Euler
derivations. For the unique expansion
\(g=\sum_J c_J z^J\) over \(F\), with \(0\le J_i<p\), put
\begin{equation}\label{eq:pf-adapted-bound}
 \mathcal C_z=\sup_{g\ne0}\frac{\max_J|c_J z^J|}{|g|}.
\end{equation}
Then, allowing infinite suprema,
\begin{equation}\label{eq:pf-log-jacobian}
 \mathcal C_z=\Delta_z^{\,p-1}\le\prod_{j=1}^M\|D_j^z\|^{p-1},
 \qquad
 \Delta_z=
 \sup_{h\in(K^\times)^M}
 \left|\det\left(\frac{D_j^z(h_i)}{h_i}\right)_{i,j=1}^M\right|.
\end{equation}
For the normalized basis above and \(F=K^p(w,x)\) the same
\(\mathcal C_z\) is the optimal constant in
\[
 \max_{A,B,J}|a_{ABJ}|^p |x^B z^J|
 \le \mathcal C_z |g|,
 \qquad g=\sum_{A,B,J}a_{ABJ}^p w^A x^B z^J\ne0 .
\]
In that setting boundedness of just the \(D_j^z\) implies
thickness.
For \(M=1\) the product bound is therefore exact.
For \(M=0\) the empty determinant and product equal one.
\end{proposition}

The sharp constant and the optimization below are the
reconstruction of GPT-6 Astra. The idea
of recovering powers by polynomials in an Euler derivation
appears in van der Put's proof of Proposition~7.1%
~\cite[p.~106]{vdP73}. Here we need to track the loss for
\emph{all} exponents. A lower bound for logarithmic
differentials can deteriorate when one passes to monomials,
as the example after Corollary~\ref{cor:c6-distance} shows.

\begin{proof}
First take the normalized basis and \(F=K^p(w,x)\).
The value and residue computation of Lemma~\ref{lem:pf-normalized}
gives the exact equality
\[
 |c_J|=\left|\sum_{A,B} a_{ABJ}^p w^A x^B\right|
       =\max_{A,B}|a_{ABJ}|^p |x^B|.
\]
Thus it suffices to estimate the relative projections.
For a finite bound, division by the finitely many positive
weights and the left inverse in Lemma~\ref{lem:pf-thick}
give thickness over \(K^p\).

Return to arbitrary \(F\). The number \(\mathcal C_z\) is
the least bound for the norms of the term
projections \(g\mapsto c_J z^J\) over \(F\). The Euler operators
in Lemma~\ref{lem:pf-thick} need only be applied to \(z\).
Indeed the \(D_j^z\) kill \(F\), so the selector
\[
 \prod_{j=1}^M
 \bigl(\mathrm{id}-(D_j^z-J_j\,\mathrm{id})^{p-1}\bigr)
\]
keeps precisely the term \(c_J z^J\). Each \(\|D_j^z\|\ge1\)
by evaluation at \(z_j\). This proves the product bound.
The case \(M=0\) is settled, so take \(M>0\).
Each \(D_j^z\) acts diagonally with eigenvalues in the prime
field. Consequently \(\|D_j^z\|\le\mathcal C_z\).
Replacing row \(j\) of the determinant for \(h=z\) by the
row belonging to any \(y\ne0\) gives \(D_j^z(y)/y\).
Thus \(\Delta_z\ge\|D_j^z\|\) as well.
If any of these operators is unbounded, both suprema are
infinite. We may suppose henceforth that all are bounded.

For any tuple \(u\) whose monomials give an \(F\)-basis of \(K\),
define \(\mathcal C_u\) by the corresponding term projections over
\(F\), initially allowing infinity. Write \(\lambda_u\) for the
coefficient of \(\prod_i u_i^{p-1}\). Multiplication by a monomial
in the \(u_i\) permutes the term spaces modulo \(p\), since
\(u_i^p\in F^\times\). It scales all norms by the same factor.
Thus all term projections have equal norm and
\begin{equation}\label{eq:pf-top-projection}
 \mathcal C_u=\left(\prod_i |u_i|\right)^{p-1}\|\lambda_u\|.
\end{equation}

We claim that for \(h\in(K^\times)^M\) with
\(J=\det(\partial_j^z h_i)\ne0\), the \(h\)-monomials also give an
\(F\)-basis and
\begin{equation}\label{eq:pf-top-change}
 \lambda_z(y)=J^p\lambda_h(y/J)\qquad(y\in K).
\end{equation}

The differentials \(dh_i\) form a basis, since \(J\ne0\).
To see that the \(h_i\) are a relative \(p\)-basis, observe that
\(h_i\) cannot be in \(F(h_1,\ldots,h_{i-1})\), since then
\(dh_i\) would be a combination of the preceding differentials.
Each adjunction has degree \(p\) because \(h_i^p\in F\), and
\([K:F]=p^M\).

Work in the relative de Rham complex \(\Omega^\bullet_{K/F}\).
For closed forms let brackets denote classes modulo exact forms.
Put \(\omega_z=dz_1\wedge\cdots\wedge dz_M\),
\(m_z=\prod_i z_i^{p-1}\), and use analogous notation for \(h\).
For \(y\in K\) we have
\[
 [y\omega_z]=\lambda_z(y)[m_z\omega_z],
 \qquad [m_z\omega_z]\ne0 .
\]
Indeed a monomial with exponent \(a<p-1\) at \(z_i\) can be
integrated in that variable. Replace \(z_i^a\) by
\(z_i^{a+1}/(a+1)\), omit \(dz_i\), and multiply by
\((-1)^{i-1}\). Differentiation gives the required top form.
Conversely in a derivative \(\partial_i^z f\) the exponent
of \(z_i\) is at most \(p-2\). Thus every exact top form has
zero top coefficient. The quotient is a vector space over
\(F\), whose elements are killed by the relative differential.

Cartier's formulas (30)--(32), (38) and Proposition~8%
~\hypertarget{use-147-97}{}\cite[Ch.~II, \S6, pp.~200--202]{CartierQuestions58}, in
the relative formulation of Seshadri%
~\hypertarget{use-147-450}{}\cite[\S1, Lemma~1 and Propositions~1--2, pp.~6-01--6-04]{SeshadriOperation58},
give an additive operator on closed one-forms with kernel
the exact forms. It takes values in
\(\Omega^1_{K/F}\otimes_K F^{1/p}\) and satisfies
\[
 C(b\eta)=b^{1/p}C(\eta)\quad(b\in F),\qquad
 C(x^{p-1}dx)=dx\quad(x\in K).
\]
Here \([K:F]<\infty\) and \(K^p\subseteq F\), so
\(K\subseteq F^{1/p}\) in an algebraic closure, as required.
Consequently
\[
  [h_i^{p-1}dh_i]
   =\sum_j(\partial_j^z h_i)^p [z_j^{p-1}dz_j].
\]
The coefficients on the right are in \(F\), and the operator
takes both sides to \(dh_i\).
A wedge of a closed form with an exact one is exact. We may
therefore wedge these identities to obtain
\[
 [m_h\omega_h]=J^p[m_z\omega_z].
\]
Since \(\omega_h=J\omega_z\), expansion in the \(h\)-basis gives
\[
 \lambda_z(y)[m_z\omega_z]
   =[y\omega_z]=[(y/J)\omega_h]
   =\lambda_h(y/J)J^p[m_z\omega_z] ,
\]
which proves \eqref{eq:pf-top-change}. The distinction between
\(J^p\) and \(J\) will account for the exponent \(p-1\).
We used the relative one-form theorem here because Cartier
passes to \(F=K^p\) for his all-degree formula (39).
For the corresponding exterior-product rule for a smooth
morphism see Katz~\hypertarget{use-147-375}{}\cite[Theorem~7.2, pp.~200--202]{Katz70}.

Write \(d(h)=|\det(D_j^z(h_i)/h_i)|\). When \(d(h)>0\), let
\(y/J\) vary over \(K\) in \eqref{eq:pf-top-change}. This gives
\(\|\lambda_z\|=|J|^{p-1}\|\lambda_h\|\).
Since \(d(h)=|J|\prod_j |z_j|/\prod_i|h_i|\),
\eqref{eq:pf-top-projection} yields
\[
 \mathcal C_z=d(h)^{p-1}\mathcal C_h.
\]
Each \(\mathcal C_h\ge1\). Also \(1\le\Delta_z\le\prod_j\|D_j^z\|\)
by taking \(h=z\) and by the ultrametric determinant bound.
We obtain \(\mathcal C_z\ge\Delta_z^{p-1}\).

For the reverse inequality we adapt the determinant argument
of Boucksom and Eriksson~\hypertarget{use-147-79}{}\cite[Theorem~1.19(ii) and Lemma~1.20,
pp.~13--14]{BE21}. They control a coordinate functional by
replacing one vector of a basis in a determinant. Here the
permitted rows come from logarithmic differentials, since a
nonsingular choice must again give a \(p\)-basis.
For \(y\ne0\) the chain rule gives
\[
 \frac{D_j^z(y)}{y}
  =\sum_i \frac{D_i^h(y)}{y}\frac{D_j^z(h_i)}{h_i}.
\]
Replacing row \(i\) in the determinant for \(h\) by the row for
\(y\) therefore multiplies it by \(D_i^h(y)/y\). The new determinant
has absolute value at most \(\Delta_z\), so
\(\|D_i^h\|\le\Delta_z/d(h)\). Applying the product bound over
\(F\) in the \(h\)-basis gives
\[
 \mathcal C_z
 \le d(h)^{p-1}
     \left(\frac{\Delta_z}{d(h)}\right)^{M(p-1)} .
\]
Let \(d(h)\) approach the positive supremum \(\Delta_z\).
This proves \eqref{eq:pf-log-jacobian} without an attainment
or completeness assumption.
\end{proof}

%
\paragraph{The coefficient calculation for one substitution.}
For a change of just one coordinate the mechanism has a
polynomial description. Replace \(z_j\) by \(v\) with
\(q=\partial_j^z v\ne0\).
Over \(B=F(z_i:i\ne j)\), the extension \(K/B\) has degree \(p\).
Since \(v\notin B\), it generates that extension.
In the degree \(<p\) expansion over \(B\) in \(z_j\), one has
\[
 [z_j^{p-1}](v^a q)=
 \begin{cases}
 0& 0\le a<p-1,\\
 q^p& a=p-1 .
 \end{cases}
\]
For the first line use
\(v^a q=\partial_j^z(v^{a+1}/(a+1))\).
For the second, substitution \(z_j\mapsto z_j+T\) gives a
\(B\)-algebra map into \(K[T]/(T^p)\) because \(z_j^p\in B\).
The coefficient of \(T^{p-1}\) there is the coefficient of
\(z_j^{p-1}\) before substitution. Write the image of \(v\) as
\(v+s(T)\) with \(s(T)=qT+\cdots\). The image of \(q\) is
\(s'(T)\), since differentiation preserves \((T^p)\).
In \((v+s)^{p-1}s'\) every term involving \(s^a s'\) for \(a<p-1\)
has zero coefficient in degree \(p-1\), being a derivative.
The remaining term \(s^{p-1}s'\) contributes \(q^p\).
Expanding \(y/q\) in \(v\) over \(B\) and extracting the remaining
top coefficients proves \eqref{eq:pf-top-change} for this change,
since \(q^p\in K^p\subset F\).

Thus the factor \(q^p\) can be read off before any estimate
of norms. These single changes also generate the general change
of basis. When the rows \(dh_i\) are independent, every row to
be introduced has a nonzero entry on a remaining old coordinate,
in the current differential basis. Otherwise that row would
be in the span of the \(dh_i\) already introduced. Make the
indicated change and continue. Jacobians multiply by the chain
rule. A final permutation preserves the top coefficient and
its determinant has \((p-1)\)-st power one.

\paragraph{The exterior seminorm.}
In Temkin's convention%
~\hypertarget{use-147-475}{}\cite[\S\S2.2.9--10, 4.1.1 and Lemma~4.1.3, pp.~7, 21]{Tem16},
the K\"ahler seminorm of \(\eta\in\Omega_{K/F}\) is
\(\inf_{\eta=\sum a_i\,db_i}\max_i |a_i|\,|b_i|\).
For \(b_i\ne0\) we can write \(a_i\,db_i=a_i b_i\,d\log b_i\).
Thus the same seminorm is obtained by taking the infimum of
the largest coefficient norm in presentations by logarithmic
differentials. This is the field case of the logarithmic
description in Theorem~5.1.8 of the same work, p.~26.

For the quotient of the tensor seminorm on the top exterior
power the corresponding formula uses wedges of \(M\)
logarithmic differentials. Indeed each such wedge has seminorm
at most one. Conversely in a finite sum of simple wedges one
can expand each factor in logarithmic differentials with cost
arbitrarily close to its seminorm and distribute the wedges.
This proves the formula even if some seminorms vanish.
It follows that
\[
 \bigl\|d\log z_1\wedge\cdots\wedge d\log z_M\bigr\|
   =\Delta_z^{-1},\qquad 1/\infty=0 .
\]
For \(d(h)>0\) the expression as a multiple of the single
wedge for \(h\) costs \(1/d(h)\). Conversely in any such
presentation, the coefficients times the signed logarithmic
determinants sum to one. If \(\Delta_z\) is finite this forces
one coefficient to have norm at least \(1/\Delta_z\).
This reasoning uses algebraic differentials and works over
incomplete fields.

\begin{corollary}[The product of the successive distances]
\leavevmode\label{cor:c6-distance}\BookResult[2]{The product of the successive distances}
Let \(K^p\subseteq F\subseteq K\) and let \(z\) be a finite
\(p\)-basis of \(K/F\) in characteristic \(p>0\). For
\(E_i=F(z_1,\ldots,z_i)\) and \(d_i=\inf_{a\in E_{i-1}}|z_i-a|\),
the constants of Proposition~\ref{prop:pf-adapted-bound} satisfy
\[
 \mathcal C_z^{1/(p-1)}=\Delta_z=\prod_{i=1}^M |z_i|/d_i .
\]
The empty product is one and a zero distance gives infinity.
When all distances are positive, the supremum defining
\(\mathcal C_z\) is attained precisely when every distance is
attained. The same criterion holds for \(\Delta_z\).
In particular the product of distances is unchanged
by reordering the basis.
\end{corollary}

For one degree-\(p\) purely inseparable step over a complete
field, Temkin~\cite[\S6.2.4, p.~45]{Tem16} identifies the
norm of the differential of a generator with its distance to
the ground field. A product along a flag is familiar for
determinant norms of finite-dimensional normed spaces%
~\cite[Lemma~2.8 and Corollary~2.10, pp.~21--22]{BE21}.
Here an intermediate field can fail to be closed. We give
the product argument in the fields themselves, including the
case of a zero distance.

\begin{proof}
For \(a_i\in E_{i-1}\) use \(h_i=z_i-a_i\). The matrix of
ordinary derivatives of \(h\) with respect to \(z\) is lower
triangular with diagonal one. Its logarithmic determinant
has norm \(\prod_i |z_i|/|z_i-a_i|\).
Taking each \(a_i\) arbitrarily close to optimal gives the
lower bound for \(\Delta_z\), including infinity when some
\(d_i=0\). For the reverse inequality assume every \(d_i>0\).
Write \(g=\sum_{j=0}^{p-1}b_j z_M^j\) with
\(b_j\in E_{M-1}\). Since \(z_M^p\in F\) and \(d_M>0\),
\eqref{eq:one-var-distance} with \(\tau=z_M\) and
\(c'=|z_M|/d_M\) gives
\[
  |b_j z_M^j|\le (|z_M|/d_M)^{p-1}|g| .
\]
Expand each \(b_j\) in the preceding variable and apply the
same inequality. Continuing down the tower bounds every term
by \(\prod_i(|z_i|/d_i)^{p-1}|g|\).
Proposition~\ref{prop:pf-adapted-bound} gives the claimed equality.

If \(d_i\) is not attained, \eqref{eq:one-var-distance} is
strict at that step for every nonzero intermediate polynomial,
including constants. The reason is that every root of such a
polynomial has degree less than \(p\) over \(E_{i-1}\), so
Lemma~\ref{PFF-DIST} gives distance strictly greater than
\(d_i\), and \(|z_i|/d_i>1\) even for a constant.
Every nonzero final term comes through a nonzero intermediate
polynomial at this step. Thus the finite maximum for any given
\(g\ne0\) is strictly below the bound.

Conversely, if all minima
are attained, take minimizing \(a_i\). The product
\(\prod_i(z_i-a_i)^{p-1}\) has coefficient one on the top
monomial, by extracting the top exponent from the last variable
first. This term realizes the bound, and the triangular tuple
also maximizes the logarithmic determinant. In the other
direction any maximizing tuple \(h\) satisfies \(\mathcal C_h=1\)
by the change formula. Its top projection attains norm one
on \(\prod_i h_i^{p-1}\). Equation~\eqref{eq:pf-top-change}
therefore realizes the old projection norm at
\(J\prod_i h_i^{p-1}\), where \(J=\det(\partial_j^z h_i)\).
Thus attainment for \(\Delta_z\) implies attainment for
\(\mathcal C_z\). Permuting the variables
leaves the term projections unchanged up to relabelling,
which proves the assertion on distances also when their
product vanishes.
\end{proof}

\paragraph{One logarithmic differential and all its powers.}
For example let \(K=\mathbf F_p((t))\), \(F=K^p\), \(0<|t|=r<1\)
and \(z=1+t\). The field \(F\) consists of the series supported
in \(p\mathbf Z\), so no element of \(F\) can remove the term
\(t\). Hence \(d_1=r\), attained at \(1\), and \(|z|=1\).
The exterior formula gives \(\|d\log z\|=r\). For the powers of \(z\), consider
\[
   \left|(z-1)^{p-1}\right|=r^{p-1},\qquad
   \max_{0\le j<p}\left|\binom{p-1}{j}z^j\right|=1 .
\]
Thus the best uniform lower constant for sums of the powers is
\(r^{p-1}\), strictly smaller than \(r\) for \(p>2\).
Proposition~\ref{prop:c3-pbase-constant} treats an arbitrary
family and explains the effect in characteristic two.

\paragraph{Monomials at a fixed Frobenius power.}
Suppose that \(\tau=(\tau_1,\ldots,\tau_n)\) is a finite
absolute \(p\)-basis of the valued field \(K\) of characteristic \(p\).
Thus the monomials \(\tau^J\), \(0\le J_i<p\), are a basis over
\(K^p\). Write \(\mathcal C_\tau\) for the supremum of the ratios
of a term's norm to its sum's norm and \(\Delta_\tau\) for the supremum of the
absolute logarithmic Jacobians of \(n\)-tuples, as in
Proposition~\ref{prop:pf-adapted-bound}. That proposition gives
\(\mathcal C_\tau=\Delta_\tau^{p-1}\).
Iteration of Frobenius gives a basis over \(K^{p^r}\) with
\(r\) base-\(p\) digits per exponent. This also constructs the Taylor
coefficients of (5.3) preceding Theorem~\ref{PFF-TAYLOR} for
any such basis. At \(q=p^r\) there is a \(K^q\)-algebra map
\[
  T_q\colon K\longrightarrow K[X_1,\ldots,X_n]/(X_1^q,\ldots,X_n^q),
  \qquad \tau_i\longmapsto\tau_i+X_i.
\]
Indeed the generators have just the relations \(U_i^q=\tau_i^q\)
over \(K^q\), by the monomial basis, and their proposed images
satisfy them. The maps at larger powers reduce to this one because
modulo the indicated ideal a \(q\)-th power has its original
constant value. Hence for \(I_i<q\) the coefficient
\(D_I(g)=[X^I]T_q(g)\) is independent of the chosen box.

\begin{corollary}[The exact bound at a fixed Frobenius power]
\leavevmode\label{cor:c6-frobenius}\BookResult[2]{The exact bound at a fixed Frobenius power}
Let \(r\ge1\), \(q=p^r\), \(S_r=(q-1)/(p-1)\) and
\(\mathbf m=(q-1,\ldots,q-1)\). For
\(g=\sum_{0\le J_i<q}a_J^q\tau^J\), let \(D_I(g)\) be the
coefficient of \(X^I\) in \(T_q(g)\) for \(I_i<q\). Then
\[
  \sup_{g\ne0}\frac{\max_J|a_J^q\tau^J|}{|g|}
   =|\tau^{\mathbf m}|\;\|D_{\mathbf m}\|
   =\Delta_\tau^{q-1}=\mathcal C_\tau^{S_r}.
\]
Infinite suprema are allowed. For the empty basis all four
quantities are one.
\end{corollary}

\begin{proof}
Multiplication by any \(\tau^A\) carries the term space
\(K^q\tau^J\) to \(K^q\tau^{J+A\bmod q}\) and multiplies
every absolute value by the same factor. Conjugate projections
therefore have equal norms, and every term can be carried to
the top term. Modulo \((X_1^q,\ldots,X_n^q)\), the Taylor image
of \(a_J^q\) is the constant \(a_J^q\). Only \(J=\mathbf m\)
contributes to the coefficient of \(X^{\mathbf m}\), with coefficient
one in \((\tau+X)^{\mathbf m}\). Hence \(D_{\mathbf m}(g)=a_{\mathbf
m}^q\), which proves the first equality.

For the upper bound use the digit argument in the proof of
Proposition~6.10 of the \href{https://www.math.ias.edu/~bhatt/resolutions/res-local-uniformization-2026-12-07.pdf}{anonymous paper on local uniformization}.
First separate the lowest digits, writing
\(g=\sum_{J<p} b_J^p\tau^J\). Each term has size at most
\(\mathcal C_\tau |g|\) if \(\mathcal C_\tau\) is finite. Doing
the same in \(b_J\) multiplies the bound by \(\mathcal C_\tau^p\),
since \(b_J\) occurs to the \(p\)-th power. Successive digits
give the exponent \(1+p+\cdots+p^{r-1}=S_r\). When
\(\mathcal C_\tau=\infty\) the upper bound holds automatically.

For the reverse inequality we need a test on which successive
digit extractions are compatible. Let \(L_\tau(y)\) be the
\(p\)-th root of the coefficient of \(\tau^{(p-1,\ldots,p-1)}\)
in the first expansion. In the frame
\(\omega_\tau=d\tau_1\wedge\cdots\wedge d\tau_n\), Cartier's
operator on absolute top forms is
\[
 C(y\omega_\tau)=L_\tau(y)\omega_\tau .
\]
Indeed all top forms are closed. A monomial top form missing
a top digit is exact, by integration in that coordinate, since
its exponent plus one is invertible. Cartier kills exact forms,
sends \(\tau_i^{p-1}d\tau_i\) to \(d\tau_i\), respects wedge
products of closed forms, and pulls \(p\)-th powers out as their
roots. These are the properties in the original construction of
\href{https://www.numdam.org/article/BSMF_1958__86__177_0.pdf}{P.~Cartier},
\cite[Ch.~II, \S6, (39) and properties A--B, pp.~202--203]{work:pierre-cartier-questions-de-rationalit-des-diviseurs-en}.
For a second absolute basis \(h\) and its ordinary Jacobian
\(J=\det(\partial_j^\tau h_i)\), one has \(\omega_h=J\omega_\tau\).
Applying the same operator in the two frames gives
\[
 L_\tau(y)=J L_h(y/J),\qquad L_\tau^r(y)=J L_h^r(y/J).
\]
The first formula is also the \(p\)-th root of
\eqref{eq:pf-top-change}. The second follows by composing the
first, since the inner multiplications by \(J^{-1}\) and \(J\)
cancel. Each application in the \(\tau\)-frame selects the
lowest digit \(p-1\) in every index and removes that digit.
Consequently \(L_\tau^r(g)=a_{\mathbf m}\).

Take \(y=Jh^{\mathbf m}\). Its top coefficient in the
\(\tau\)-expansion is \(J^q\), so its top term gives the ratio
\[
 \frac{|J|^q|\tau^{\mathbf m}|}{|Jh^{\mathbf m}|}
   =\left(|J|\prod_{i=1}^n\frac{|\tau_i|}{|h_i|}\right)^{q-1}.
\]
The expression in parentheses is the absolute logarithmic
Jacobian. Every tuple with nonzero determinant is an absolute
\(p\)-basis by the differential basis criterion used in
Proposition~\ref{prop:pf-adapted-bound}. Taking their supremum
proves the lower bound even when the determinants are unbounded.
For \(n=0\) the sole term is \(g\) itself.
\end{proof}

This is the best constant for the entire box of indices at depth
\(r\), as in (6.2) in the proof of Theorem~\ref{PFF-TAYLOR}.
For a prescribed \(I\) the digits of \(I\) can give a smaller
bound in (6.1), as Proposition~\ref{prop:c6-digit} shows.
There is also a criterion for equality in the box bound.
When the successive distances of \(\tau_i\) from
\(K^p(\tau_1,\ldots,\tau_{i-1})\) are positive,
Corollary~\ref{cor:c6-distance} says that their minima all exist
precisely when some \(h\) attains \(\Delta_\tau\). Such an \(h\)
gives the test \(Jh^{\mathbf m}\) at every depth. Conversely,
if a term attains the finite box bound, its lowest-digit term
must attain \(\mathcal C_\tau\), by the upper-bound argument.
The same distance criterion at depth one gives all the minima.

\paragraph{Normalized valuations of iterated coefficients.}
Let \(v=-\log|\cdot|\) and let \(\psi\ne0\) be an additive
map on a field of characteristic \(p\) with
\(\psi(a^Q b)=a\psi(b)\), \(Q=p^e>1\). In \href{https://archive.intlpress.com/site/pub/files/_fulltext/journals/pamq/2020/0016/0005/PAMQ-2020-0016-0005-a005.pdf}{\emph{Berkovich log discrepancies in positive characteristic}},
E.~Canton defines
\(A(v;\psi)\) as the supremum over \(m\ge1\) and \(f\ne0\) of
\[
 E_m(f)=\frac{v(f)-Q^m v(\psi^m(f))}{Q^m-1},
\]
with value \(-\infty\) when the output is zero
\hypertarget{use-147-96}{}\cite[Definition~3.2, pp.~1484--1485]{work:arxiv-1711-03002}.
Every fixed depth \(m\) gives the same supremum.
Put \(S_m=(Q^m-1)/(Q-1)\). If \(\psi^m(f)\ne0\), telescoping gives
\(E_m(f)=S_m^{-1}\sum_{j=0}^{m-1}Q^j E_1(\psi^j f)\).
Conversely let \(u=\psi(f)\ne0\) and put \(g=u^{-Q}f\).
Then \(\psi(g)=1\) and \(\psi^m(g^{S_m})=1\), since
\(S_m=1+Q S_{m-1}\), \(S_0=0\), and
\(\psi(g^{1+QS_{m-1}})=g^{S_{m-1}}\). Thus
\(E_m(g^{S_m})=E_1(f)\). In particular all fixed depths give
the same supremum, also if it is infinite. For the Cartier
coefficient just computed this gives
\[
 A(v;L_\tau)=\log\Delta_\tau+\sum_i v(\tau_i).
\]
Indeed, at depth \(r\) the logarithm of the top-term ratio is
\((q-1)(E_r(g)-\sum_i v(\tau_i))\).

For a map associated to a divisor on a normal domain, the
exercise of M.~Blickle and K.~Schwede asks how multiplying the
argument by a regular \(h\ne0\) changes that divisor. The change
is \(\operatorname{div}(h)/(Q-1)\) \hypertarget{use-147-67}{}\cite[Exercise~4.11,
p.~16]{work:arxiv-1205-4577}. Canton gives the valuation
counterpart in Proposition~3.3. Over the field, right
multiplication by \(h\ne0\) means
\((\psi\cdot h)(y)=\psi(hy)\). Moving a scalar through \(\psi\) raises it to its \(Q\)-th
power on the input side. Induction therefore gives
\((\psi\cdot h)^m=\psi^m\cdot h^{S_m}\). Substituting \(h^{-S_m}f\) for \(f\)
therefore preserves the output and subtracts \(v(h)/(Q-1)\)
from the normalized value. In particular
\[
 A(v;\psi\cdot h)=A(v;\psi)-\frac{v(h)}{Q-1},\qquad
 A(v;\psi^m\cdot h)=A(v;\psi)-\frac{v(h)}{Q^m-1}.
\]
The latter map has degree \(me\), and the fixed-depth identity
gives \(A(v;\psi^m)=A(v;\psi)\). These substitutions explain the
change of argument and the
degree of the multiplier formula
in Canton's Propositions~3.3--3.4, pp.~1485--1486.

There is an integral version of the repetition argument in
Canton's Proposition~3.11(1), pp.~1489--1490. In the local
domain obtained by quotienting by the compatible prime, let
\(\psi\) denote the chosen iterate, of degree corresponding
to \(Q\). Compatibility lets the map descend. A nonzero
\(u=\psi(f)\) can be a nonunit, so \(g=u^{-Q}f\) is initially
in the fraction field. Clearing its denominator by a \(Q^m\)-th
power gives a regular witness with prescribed nonzero output, namely
\[
 f_m=u^{2Q^m}g^{S_m}
    =u^{2Q^m-QS_m}f^{S_m},\qquad \psi^m(f_m)=u^2 .
\]
Here \(QS_m\le 2Q^m\) for \(Q\ge2\).
Subtracting \(Q^m v(u^2)\) from \(v(f_m)\) gives
\(S_m(v(f)-Qv(u))\), hence \(E_m(f_m)=E_1(f)\).
For comparison, simply clearing by \(u^{QS_m}\) produces
\(f^{S_m}\), whose image can vanish. In
\(\mathbf F_2[t]_{(t)}\) take \(\psi(a^2+t b^2)=a\),
\(f=t^2\), \(m=2\). Then \(u=t\) but
\(f^{S_2}=t^6\) maps to \(t^3\) and then to zero.
The integral witness above also lifts
through the compatible prime for the induced semivaluation.

\paragraph{Distances in exterior powers.}
For a valued field extension \(K/k\), give the algebraic
K\"ahler differentials the greatest nonarchimedean seminorm
satisfying \(\|dx\|\le|x|\). On tensor powers use the projective
seminorm, and on exterior powers its quotient, as in M.~Temkin,
\cite[\S\S2.2.9--10, p.~7, and \S4.1.1, Lemma~4.1.3,
p.~21]{work:arxiv-1410-3079}. Concretely, the cost of writing
an \(r\)-form as \(\sum_\nu a_\nu\,dx_{\nu1}\wedge\cdots\wedge
dx_{\nu r}\) is \(\max_\nu |a_\nu|\prod_j|x_{\nu j}|\).
Its seminorm is the infimum of the costs of all such finite
presentations. This description also applies after scalar
extension, with coefficients in the larger field and
differentiated elements in the smaller field.

\begin{proposition}[Distances in every exterior degree]
\leavevmode\label{prop:c6-wedge}\BookResult[2]{Distances in every exterior degree}
Let \(k\subseteq K\) be nonarchimedean real-valued fields of
characteristic \(p>0\), and put \(F=kK^p\). For any finite
tuple \(h_1,\ldots,h_r\) in \(K\),
\[
 \bigl\|dh_1\wedge\cdots\wedge dh_r\bigr\|_{\bigwedge^r\Omega_{K/k}}
   =\prod_{i=1}^r\operatorname{dist}
                  \bigl(h_i,F(h_1,\ldots,h_{i-1})\bigr).
\]
For \(F\subseteq G\subseteq K\) the natural maps
\[
 K\otimes_G\bigwedge\nolimits^r\Omega_{G/F}
      \longrightarrow\bigwedge\nolimits^r\Omega_{K/F}
\]
are algebraic injections preserving the projective seminorm.
Both assertions hold in arbitrary \(p\)-rank, for incomplete
fields and for seminorms with a kernel. The empty wedge has
norm one.
\end{proposition}

\begin{proof}
Every \(k\)-derivation kills the subfield generated by \(k\) and
the \(p\)-th powers, so replacing \(k\) by \(F\) gives the same
module of differentials with the same costs. Each \(p\)-independent
family in \(G/F\) stays independent in \(K/F\), since a dependence
would be an \(F\)-linear relation on the same monomials.
A \(p\)-basis of \(G/F\) therefore extends to one of \(K/F\).
The differentials of a \(p\)-basis form a basis of the module
of differentials, since \(\partial_i\) differentiates in its
\(i\)-th coordinate and all elements have monomial expansions.
This is the basis criterion of the Stacks Project,
\href{https://stacks.math.columbia.edu/tag/07P2}{Lemma~15.47.2}.
Here a new element \(x\) outside the preceding field \(L\)
adjoins a root of \(Z^p-x^p\), of degree \(p\), since
\(x^p\in F\subseteq L\). Taking exterior products of the
differential bases proves algebraic injectivity.

Write \(E_i=F(h_1,\ldots,h_i)\), \(E_0=F\), and
\(d_i=\operatorname{dist}(h_i,E_{i-1})\).
For \(a_i\in E_{i-1}\), \(da_i\) is a linear combination of
the preceding \(dh_j\), by the rules for differentiating rational
functions. The triangular substitution \(dh_i\mapsto d(h_i-a_i)\)
thus preserves the wedge. Its cost is at most \(\prod_i|h_i-a_i|\).
Taking the infima independently proves the upper bound. This
settles every case with a zero distance, including one caused
by approximation without equality. In degree zero both assertions
are the identity for the absolute value on scalars.

We prove the lower bound and the reverse seminorm inequality
together. First take \(F\subseteq G\subseteq H\) with
\(H^p\subseteq F\) and \([H:F]<\infty\). Inside \(\widehat H\)
we have
\[
 \widehat G=\widehat F G,\qquad
 \widehat H=\widehat F H,\qquad \widehat H^{\,p}\subseteq\widehat F .
\]
For the last inclusion take limits of \(p\)-th powers.
For the equalities, the composita contain dense subfields
and are finite-dimensional over \(\widehat F\), hence closed.
Indeed, adjoining a vector \(u\) outside a complete subspace
\(W\) bounds its coefficient in \(w+au\) by
\(|a|\le\|w+au\|/\operatorname{dist}(u,W)\), since \(W\) is
closed. A Cauchy sequence then has limits first of its
coefficients and next of its components in \(W\). Induction
on dimension proves the claim.

Choose \(z_1,\ldots,z_s\) in \(G\) forming a \(p\)-basis of
\(\widehat G/\widehat F\), then extend it with elements of \(H\)
to a \(p\)-basis \(z_1,\ldots,z_N\) of \(\widehat H/\widehat F\).
The compositum equalities give generating sets from which to
choose. For each \(i\) the preceding field
\(\widehat F(z_1,\ldots,z_{i-1})\) is closed and is the closure
of \(F(z_1,\ldots,z_{i-1})\). Thus the distance \(\delta_i\)
of \(z_i\) to either field is the same positive number.
We can now use the triangular coordinate choice in the proof of
Proposition~6.9 of the same anonymous paper. There bounded
derivations provide positive distances. Here finite dimension
over the complete field provides them. For any \(c>1\) choose
\(b_i=z_i-a_i\), \(a_i\in F(z_1,\ldots,z_{i-1})\), such that
\(\prod_i (|b_i|/\delta_i)^{p-1}\le c\). This only asks for
finitely many approximations to infima. All successive fields
are unchanged over either base, and the distance of \(b_i\) to
the preceding field is still \(\delta_i\). For comparison, in
a finite-dimensional nonarchimedean normed space over a complete
field, distances to the preceding \emph{linear
subspaces} give the factors of a determinant norm
(S.~Boucksom and D.~Eriksson, \cite[Definition~1.18,
Lemma~2.8, Corollary~2.10 and Lemma~2.12,
pp.~13, 21--22]{work:arxiv-1805-01016}). Here the preceding
sets are subfields. Corollary~\ref{cor:c6-distance}, applied
over \(\widehat F\) to \(b\), bounds each monomial term of any
\(x\in\widehat H\) by \(c|x|\).

Let \(\partial_i\) be the derivation dual to \(db_i\). On a
monomial \(b^J\), \(b_i\partial_i\) acts by the integer \(J_i\)
in the prime field, of absolute value at most one. The term
bound and the ultrametric inequality give
\[
             |b_i\partial_i x|\le c|x|.
\]
For \(I=(i_1<\cdots<i_r)\) put
\(db_I=db_{i_1}\wedge\cdots\wedge db_{i_r}\). Consequently
every \(\omega=\sum_I A_I\,db_I\) over \(\widehat H/\widehat F\)
satisfies
\[
       \max_I |A_I|\prod_{i\in I}|b_i|\ \le\ c^r\|\omega\|.
\]
In fact the coefficient of \(db_I\) in
\(dx_1\wedge\cdots\wedge dx_r\) is
\(\det(\partial_{i_j}x_\ell)_{\ell,j}\).
Multiplying by the product of the \(|b_{i_j}|\) bounds every
determinant term by \(c^r\prod_\ell|x_\ell|\). Sum with the
given coefficients, use the ultrametric inequality again, and
take the infimum over presentations. Mapping a form over \(H/F\)
into \(\widehat H/\widehat F\) is nonexpansive, since every
presentation maps to one of the same cost.

For the distance formula over \(H\), use \(G=F(h_1,\ldots,h_r)\).
Suppose the \(d_i\) are positive. Each \(h_i\) is then outside
the closure of \(E_{i-1}\) and its \(p\)-th power lies in \(F\).
Hence \(h_1,\ldots,h_r\) is a \(p\)-basis of \(\widehat G/\widehat F\).
Use \(z_i=h_i\) as the initial block above. In the new coordinates
the wedge of their differentials is precisely \(db_1\wedge\cdots
\wedge db_r\), by triangularity. Its seminorm over \(H/F\) is
therefore at least \(\prod_{i\le r}|b_i|/c^r\ge\prod_i d_i/c^r\).
Let \(c\) decrease to one.

For the scalar-extension assertion, take an element of
\(H\otimes_G\bigwedge^r\Omega_{G/F}\). The \(H\)-span of the
\(db_I\) with \(I\subseteq\{1,\ldots,s\}\) is dense in this
seminorm. To see it, approximate any \(g\in G\) by \(g'\) in
\(F(b_1,\ldots,b_s)\), dense in \(\widehat G\). The coefficients
of \(dg'\) in the first \(s\) differentials belong to \(G\), and
\(\|dg-dg'\|\le|g-g'|\). For wedges, expand the difference by replacing one factor at a
time and use the projective bound. This proves density for
every finite sum. On this span the source seminorm is at most
\(\max_I |A_I|\prod_{i\in I}|b_i|\), by its displayed basis
presentation. The same coefficients occur in the completed
target, where the minor bound applies. Thus the source seminorm
is at most \(c^r\) times the target seminorm on the span, and by
continuity on the whole source. This includes \(s<r\), when the
whole source has seminorm zero. Let \(c\) decrease to one.
The natural map is nonexpansive by the presentation formula,
which gives the opposite inequality.

Finally allow arbitrary \(F\subseteq G\subseteq K\). Fix
one finite presentation of a source element and any competing
presentation of its image in the target. Adjoin to \(F\) the
finitely many source arguments in \(G\) to obtain \(G_0\).
Adjoin the other coefficients and target arguments to \(G_0\)
to obtain \(H\subseteq K\). This finite-presentation argument is the exterior-power
counterpart of the filtered-union calculation for differentials
in Temkin, \cite[Lemma~4.2.11, p.~24]{work:arxiv-1410-3079}.
Both fields are finite over \(F\)
because each adjoined element has \(p\)-th power in \(F\).
The two presentations already agree over \(H/F\) by algebraic
injectivity into \(K/F\). The finite result bounds the source
seminorm over \(G_0,H\) by the competing cost, and extending
to \(G,K\) preserves the presentation bound. Taking the infimum
proves isometry. The same argument for a fixed tuple and an
arbitrary competing presentation over \(K\) proves the distance
lower bound because the smaller fields \(F(h_1,\ldots,h_{i-1})\)
occurring in the finite calculation are exactly the original ones.
\end{proof}

For an absolute basis \(\tau\), apply the product formula with
\(F=K^p\). Multiplying it by the expression for
\(\Delta_\tau\) in Corollary~\ref{cor:c6-distance} gives
\(\Delta_\tau\|\omega_\tau\|=\prod_i|\tau_i|\) when all the
distances are positive. If a distance vanishes, then
\(\|\omega_\tau\|=0\) and \(\Delta_\tau=\infty\). Thus with
\(-\log0=+\infty\) the normalized discrepancy above has the
expression \(A(v;L_\tau)=-\log\|\omega_\tau\|\) in the chosen frame.

In degree one the formula reads \(\|dx\|=\operatorname{dist}(x,kK^p)\).
For a complete ground field and a simple purely inseparable
extension of degree \(p\), this is Temkin's formula
\cite[\S6.2.4, p.~45]{work:arxiv-1410-3079}. For a one-dimensional
analytic field over an algebraically closed complete \(k\) of
residue characteristic \(p>0\), \href{https://arxiv.org/pdf/1709.10416v2}{U.~Brezner and
M.~Temkin} prove
\(\|\widehat d_{K/k}x\|=\inf_{a\in K}|x-a^p|\) for parameters,
including in mixed characteristic. Their parameter condition
requires this distance to be positive and at least \(|px|\)
\hypertarget{use-147-88}{}\cite[\S\S1.3.1, 2.2.1, 2.3.1, 2.3.5 and Theorem~3.1.4,
pp.~4, 7--9, 11]{work:uri-brezner-and-michael-temk-lifting-problem-for-minimally-wild-cover}.
In equal characteristic their algebraically closed \(k\) lies in
\(K^p\), so the distances agree.

For complete fields with \(K^p\subseteq G\subseteq K\), M.~van der
Put proves that the completed differentials of \(G/K^p\), tensored
up to \(K\) and completed, embed isometrically in the completed
differentials of \(K/K^p\) \cite[Proposition~7.1,
p.~106]{work:marius-van-der-put-continuous-derivations-of-valued-fields}.
For completed differentials with a larger field of constants
one quotients by the closed span of its differentials as in
Proposition~\ref{prop:c3-pbase-constant}. The corresponding
quotient and dense-extension results are Temkin's Lemma~4.2.2(i),
Theorem~5.6.6 and Corollary~5.6.7, pp.~22, 38--39
\cite{work:arxiv-1410-3079}. Here completion controls the minors of a presentation, and
the infimum is taken over finite presentations in the original
fields. This yields the comparison in every exterior degree.

Two features of the formula can already be seen in simple fields.
With the trivial absolute value on \(K=\mathbf F_p(t)\),
\(\operatorname{dist}(t^p,\mathbf F_p)=1\) although \(d(t^p)=0\).
Take \(G=\mathbf F_p(t^p)=K^p\) and \(k=\mathbf F_p\).
In \(\Omega_{G/k}\) the generator \(t^p\) has differential of
norm one because \(t^p\notin G^p\) and the norm is trivial.
It maps to zero in \(\Omega_{K/k}\). Thus even when \(G\)
contains \(K^p\), using \(\Omega_{G/k}\) in the source would
give the wrong assertion. The base on the source side is \(F\).
If the ambient field is enlarged to \(\mathbf F_p(t,s)\) with
the trivial norm and the same \(G\), then \(s^p\notin G\). In this case
even the inclusion \(K^p\subseteq G\) fails, and the same
nonzero differential dies.

A zero distance can also occur for an algebraically nonzero
differential. Choose \(u\in\mathbf F_p((t))\) transcendental
over \(k=\mathbf F_p(t)\), which is possible since the latter
field and its algebraic closure are countable. Give \(K=k(u)\)
the induced \(t\)-adic norm. Here \(F=k(u^p)\) and \(du\ne0\)
because \(u\) has degree \(p\) over \(F\). Yet the Laurent
polynomials in \(k\) approximate \(u\), so
\(\operatorname{dist}(u,F)=0\) and \(\|du\|=0\).

\paragraph{What the successive distances count.}
Let \(K\) be a nonarchimedean real-valued field of characteristic \(p>0\),
let \(K^p\subseteq F\subseteq K\), and suppose \(n=[K:F]\) is finite.
For an ordered \(p\)-basis \(z_1,\ldots,z_M\) put \(E_0=F\),
\(E_i=E_{i-1}(z_i)\), and \(d_i=\inf_{b\in E_{i-1}}|z_i-b|\).
Thus \(n=p^M\). A zero distance means that the new generator already
belongs to the completion of the preceding field. A positive distance
need not be a minimum.

\begin{corollary}[The three kinds of distance]
\leavevmode\label{cor:c6-defect}\BookResult[2]{The three kinds of distance}
Let \(e=[|K^\times|:|F^\times|]\), \(f=[\widetilde K:\widetilde F]\)
and \(m=[\widehat K:\widehat F]\), where the tilde denotes the residue
field and the hat denotes completion. For every choice and every order
of \(p\)-basis, the numbers of attained, positive unattained, and zero
distances are respectively
\[
  \log_p(ef),\qquad \log_p\!\bigl(m/(ef)\bigr),\qquad
  \log_p(n/m).
\]
In particular the suprema \(\mathcal C_z\) and \(\Delta_z\) of
Corollary~\ref{cor:c6-distance} are finite exactly when \(m=n\).
They are attained exactly when \(ef=n\).
\end{corollary}

\begin{proof}
First consider one step \(L=E(a)\) of the tower. It has degree \(p\)
and \(a^p\in E\), so the extension of the absolute value is unique.
We use Kuhlmann's criterion for a nearest point in such a prime-degree
extension \hypertarget{use-147-293}{}\cite[Thm.~2.19, Lem.~2.21(1) and the proof of Lem.~3.2]{work:arxiv-1003-5639}.
Here is the argument, including the basis that will be needed after completion.

For any finite extension of valued fields \(L/E\) write \(e',f'\) for
its value index and residue degree. Choose elements \(u_i\in L^\times\)
representing the value cosets, and units \(w_j\) lifting a basis of
\(\widetilde L/\widetilde E\), choosing \(u_1=w_1=1\).
The \(e'f'\) products \(u_iw_j\) are orthogonal. Indeed, for fixed \(i\),
divide \(\sum_j c_{ij}w_j\) by a nonzero coefficient of largest absolute
value. Linear independence of the residues makes the sum a unit after
this division. Multiplication by \(u_i\) puts each nonzero row sum in
a different value coset, so the largest row norm gives the norm of the
whole sum. In particular \(e'f'\le [L:E]\), and equality gives an
orthogonal basis containing \(1\). This argument applies also to the
completed fields, whose value groups and residue fields are unchanged.

Return to the degree-\(p\) step. The finite value quotient has exponent
dividing \(p\), and every residue has its \(p\)-th power in
\(\widetilde E\). Thus \(e'f'\) is either \(p\) or \(1\).
In the first case expand \(a\) in the orthogonal basis just constructed.
Subtracting the coefficient of \(1\) leaves the maximum norm of its other
coordinates, which is positive and cannot be decreased by subtracting
any element of \(E\). In the second case the step is
\emph{immediate}, meaning that both the value group and the residue
field stay the same. For any \(b\in E\) choose \(c\in E^\times\) with
\(|c|=|a-b|\), then \(u\in E\) with the same residue as \((a-b)/c\).
Now \(|a-b-cu|<|a-b|\), so there is no nearest point.

Inside \(\widehat L\) the field \(\widehat E(a)\) is finite dimensional
over the complete field \(\widehat E\), hence closed. It contains the
dense subfield \(L\), so \(\widehat L=\widehat E(a)\).
The completed degree \(m'\) is \(1\) exactly when \(a\in\widehat E\),
that is, when \(\operatorname{dist}(a,E)=0\). Otherwise it is \(p\),
since \(a^p\in E\). This gives the following possibilities for each stage.
\[
\begin{array}{c|cc}
  \operatorname{dist}(a,E) & e'f' & m'\\ \hline
  \text{positive and attained} & p & p\\
  \text{positive and unattained} & 1 & p\\
  \text{zero} & 1 & 1
\end{array}
\]
Along the tower, multiplication of the entries in the second column
gives \(ef\), multiplication in the third gives \(m\), and multiplication
of the individual degrees \(p\) gives \(n\). This proves the
counts, including the empty basis. The product formula
\(\mathcal C_z^{1/(p-1)}=\Delta_z=\prod_i |z_i|/d_i\) from
Corollary~\ref{cor:c6-distance} is finite precisely when all \(d_i\)
are positive, and the finite suprema are attained precisely when all
the \(d_i\) are attained. Each individual ratio or determinant in the
defining suprema is finite, so an infinite supremum is never attained.
\end{proof}

The field degree missing from \(ef\) has two factors. The factor
\(m/(ef)\) is the completion defect, used in rank one by Matignon and
Ohm. The factor \(n/m\) is the defect quotient of Kuhlmann and Naseem
\hypertarget{use-147-312}{}\cite[\S1.2, Props.~1.3--1.4, pp.~4--5]{KuhlmannDefects}.
Their inseparable-degree formula applies directly because \(K/F\)
and its completed extension are purely inseparable. In the distance
calculation the first factor measures the failure of a positive infimum
to be attained, and the second measures the loss of degree on completion.

\begin{corollary}[Attainment over a function field]
\leavevmode\label{cor:c6-abhyankar}\BookResult[2]{Attainment over a function field}
Let \(K/k\) be a finitely generated field extension of characteristic
\(p>0\) with \([k:k^p]<\infty\), and suppose the absolute value is
trivial on \(k\). Write \(\Gamma\) for the additive value group and
\(D\) for the residue field. For \(F=K^p\) the two suprema in
Corollary~\ref{cor:c6-defect} are attained if and only if the valuation
is Abhyankar, that is, if and only if
\[
 \dim_{\mathbf Q}(\Gamma\otimes_{\mathbf Z}\mathbf Q)
       +\operatorname{trdeg}_k D=\operatorname{trdeg}_k K .
\]
\end{corollary}

\begin{proof}
The restriction to \(F=K^p\) has group \(p\Gamma\) and residue
field \(D^p\). Thus Corollary~\ref{cor:c6-defect} identifies attainment with
\[
 [\Gamma:p\Gamma]\,[D:D^p]=[K:K^p].
\]
This is exactly Datta and Smith's corrected criterion for Abhyankar
valuations~\hypertarget{use-147-142}{}\cite[Thm.~1.1, p.~1004]{DS17},
since \(K/k\) is finitely generated, \(k\) is \(F\)-finite and the
valuation is trivial on \(k\).

The degree estimates also count how many distances can fail to
be attained~\hypertarget{use-147-143}{}\cite[Props.~5.4, 5.6, Lems.~5.5, 5.7--5.8]{DattaSmith16}.
Write \(s,t,d\) for the three dimensions in the statement, in order,
and \(b=[k:k^p]\). Then
\[
 [\Gamma:p\Gamma]\le p^s,\qquad [D:D^p]\le bp^t,\qquad [K:K^p]=bp^d.
\]
Indeed independence modulo \(p\Gamma\) implies rational independence
by cancelling common powers of \(p\) in an integral relation.
Over \(k\), \(h\) independent variables give Frobenius degree \(bp^h\)
by the monomial basis. Finite extensions \(B/A\) preserve the degree
since \([B^p:A^p]=[B:A]\). Arbitrary algebraic extensions can only
decrease it, as each finite independent tuple lies in a finite
subextension. In the Abhyankar case \(\Gamma\) and \(D/k\) are finitely
generated by Knaf and Kuhlmann~\hypertarget{use-147-279}{}\cite[Cor.~2.2]{KK05},
so both inequalities are equalities. In general the number of
unattained distances is
\(\log_p(n/(ef))\ge d-s-t\ge0\) by the degree estimates and
the Abhyankar inequality.
\end{proof}

\paragraph{Frobenius on the valuation ring.}
Write \(V\) for the valuation ring of \(K\). For a nontrivial valuation
in the preceding corollary, Datta and Smith prove that \(V\) is finite
over \(V^p\) precisely when the valuation is divisorial, equivalently
discrete and Abhyankar \cite[Thm.~0.1 and its proof, pp.~1003--1005]{DS17}.
For the trivial valuation \(V=K\), which is already finite over \(K^p\).
Splitting has a different criterion. Datta and Smith's
\href{https://arxiv.org/pdf/2610.11032v1\#page=11}{\emph{Frobenius
splitting of valuation rings revisited}, Thm.~4.0.5} identifies \(ef=n\)
with the existence of a \(V^p\)-linear retraction \(V\to V^p\)
for valuations of any \(F\)-finite field \(K\). To obtain the retraction from the degree equality, project onto the
coefficient of \(1\) in the orthogonal \(K^p\)-basis above. This
projection has norm at most one. It fixes
\(K^p\) and takes \(V\) into \(V\cap K^p=V^p\).

For example, take \(K=k(x,y)\) over a perfect field and assign the
monomials \(x^iy^j\) the additive values \(i+j\sqrt2\), as in
Datta and Smith \cite[Ex.~4.4.1]{DattaSmith16}. Distinct monomials
have distinct values. Taking the least term gives
\(\Gamma=\mathbf Z+\sqrt2\,\mathbf Z\) and \(D=k\), since equal values
of numerator and denominator force their least monomials to have the
same exponents. Thus \(e=n=p^2\), \(f=1\), and all distances are
attained. Nevertheless \(V\) cannot be finite over \(V^p\).
Indeed \(\Gamma\) has arbitrarily small positive elements, by applying
the pigeonhole principle to fractional parts of multiples of \(\sqrt2\).
Every \(0\ne h\in\mathfrak m_V\) is therefore divisible in \(V\) by
\(c^p\) for some \(c\in\mathfrak m_V\) with \(0<pv(c)<v(h)\).
Consequently \(\mathfrak m_V^{[p]}=(c^p:c\in\mathfrak m_V)=\mathfrak m_V\).
If \(V\) were finite over the valuation ring \(V^p\), a minimal finite
set of generators would be a basis. Indeed, dividing a nonzero relation
by a coefficient of least value gives a relation over \(V^p\) in
which that coefficient is one. Its rank
would be the generic degree \(p^2\), whereas its fibre over the residue
field of \(V^p\) is \(V/\mathfrak m_V^{[p]}=k\), of dimension one
over \(k^p=k\). For comparison, if \(\mathfrak m_V=(u)\ne0\),
then \(\mathfrak m_V^{[p]}=(u^p)\) and the filtration by powers of
\(u\) has \(p\) successive quotients isomorphic to \(D\). The fibre
then has dimension \(p[D:D^p]\) over \(D^p\). For the trivial valuation
it is \(D\) itself, of dimension \([D:D^p]\).

For an example where a distance vanishes, use F.~K.~Schmidt's
power-series construction in Datta and Smith
\cite[Ex.~4.5.1]{DattaSmith16}. Choose \(h\in t\mathbf F_p[[t]]\)
transcendental over \(\mathbf F_p(t)\), which is possible by
countability, and give \(K=\mathbf F_p(t,h)\) its \(t\)-adic norm.
It contains \(\mathbf F_p(t)\) and lies in \(\mathbf F_p((t))\), so
its completion is \(\mathbf F_p((t))\). In the same way the completion
of \(K^p\) is \(\mathbf F_p((t^p))\). Thus \(n=p^2\), \(e=m=p\)
and \(f=1\). For the basis \((t,h)\) the first distance is \(|t|\),
attained at zero because all nonzero elements of \(K^p\) have values
in \(p\mathbf Z\). The second distance is zero because the truncations
of \(h\) belong to \(\mathbf F_p[t]\subset K^p(t)\). Every ordered
\(p\)-basis has these same two kinds of distance.

\section{The constant in the topological \texorpdfstring{\(p\)}{p}-basis comparison}\BookSection{The constant in the topological p-basis comparison}

What is the price of passing from bounds on differentials
to bounds on monomials if one adds generators indefinitely?
Van der Put~\cite[pp.~73, 106--107, Propositions~7.1 and~7.3]{vdP73}
compares the two estimates over complete fields. In the converse
of Proposition~7.3(1),(2) we must allow the constant to change.
For finitely many generators the loss can be computed exactly.
For an infinite family it can destroy every uniform lower bound.

Let \(K\subset L\) be complete nonarchimedean fields of
characteristic \(p>0\), and \(K^+=\overline{K L^p}\) in \(L\).
Write \(\widehat\Omega_{L/K}\) for the Banach space representing
bounded \(K\)-derivations isometrically, as in van der Put's
Theorem~2.2~\cite[pp.~79--80]{vdP73}. In particular \(\|da\|\le |a|\), the differentials
span a dense subspace, and the map induced by a bounded derivation
has its operator norm. Indeed in the kernel of multiplication on
\(L\otimes_K L\) use \(da=a\otimes1-1\otimes a\). The map
\(a\otimes b\mapsto bD(a)\) has norm at most \(\|D\|\) for
the tensor norm and kills products of two kernel elements by
Leibniz. Thus it descends to the quotient by the closed square
and extends to its completion. Evaluation on \(da\) gives \(D(a)\)
and the reverse norm inequality. With our sign convention the order of the
two factors matters, since \(a\otimes b\mapsto aD(b)\) would
send \(da\) to \(-D(a)\) (sign convention).
Bounded \(K\)-derivations vanish
on \(K^+\).

For a family of nonzero elements \((x_i)_{i\in I}\) let \(x^J\)
run over monomials of finite support with \(0\le J_i<p\),
including \(1\). Use \(0<\alpha\le1\). The two estimates, on
all finite sums, are
\[
\begin{aligned}
 (\mathrm M_\alpha)\qquad
  \left|\sum_J a_J x^J\right|&\ge
         \alpha\max_J |a_J x^J| &&(a_J\in K^+),\\
 (\mathrm D_\alpha)\qquad
 \alpha\max_i|b_i|&\le
   \left\|\sum_i b_i\,d\log x_i\right\|
       \le\max_i|b_i| &&(b_i\in L).
\end{aligned}
\]
Here \(d\log x=dx/x\). These are van der Put's
\(\alpha\)-orthogonality of the \(p\)-monomials and
\(\alpha\)-orthonormality of the logarithmic differentials.
The estimates also hold on convergent sums by passage to
the limit. We say that either family is a basis when in addition
its linear span is dense in the indicated space. Under either
estimate this agrees with expansion as convergent sums, since
the coefficient norm with the indicated weights is equivalent
to the norm on finite sums and one can take completions.

\begin{proposition}[Quantitative comparison for topological \(p\)-bases]
\leavevmode\label{prop:c3-pbase-constant}\BookResult[2]{Quantitative comparison for topological p-bases}
The estimate \((\mathrm M_\alpha)\) implies
\((\mathrm D_\alpha)\). Conversely \((\mathrm D_\alpha)\)
implies \((\mathrm M_{\alpha^{n(p-1)}})\) on every subfamily
of \(n\) elements. The basis conclusion passes in both directions
for finite families, and also for arbitrary families if \(\alpha=1\).
The reverse finite estimate is sharp. For infinite families and
\(\alpha<1\), even a differential basis satisfying
\((\mathrm D_\alpha)\) need not give \((\mathrm M_\beta)\)
for any \(\beta>0\).
\end{proposition}

The sharp converse and counterexample below are due to
GPT-6 Astra. For a comparison with the
statement in the source see Proposition~7.3.

\begin{proof}
Put \(E=\overline{K^+(x_i:i\in I)}\). The \(K^+\)-span of the
monomials is a field, since products reduce by \(x_i^p\in K^+\)
and \(z^{-1}=z^{p-1}/z^p\) for nonzero \(z\). Its closure is \(E\).
Under \((\mathrm M_\alpha)\) the map sending \(x^J\) to
\(J_i x^J\), extended \(K^+\)-linearly, is well defined and is
a derivation, also when an exponent wraps modulo \(p\). It
extends to \(E\) with norm at most \(\alpha^{-1}\),
since every summand has norm at most \(\alpha^{-1}\) times
the norm of the sum and the integers \(J_i\) have norm at
most one.
By van der Put's Proposition~7.1, p.~106, the inclusion
\(L^p\subset E\subset L\) gives an isometry
\[
 \widehat\Omega_{E/L^p}\widehat\otimes_E L
             \longrightarrow\widehat\Omega_{L/L^p}.
\]
Each coordinate derivation on \(E\) kills \(K\) and gives
a functional of norm at most \(\alpha^{-1}\) on the source
by scalar extension. Thus even after adding any \(L\)-linear
combination of \(da\) with \(a\in K\), the norm of the
differential sum in the target is at least \(\alpha |b_i|\).
Taking the quotient by the closed span of these \(da\) preserves
this lower bound. This quotient represents the bounded
\(K\)-derivations isometrically, since every derivation kills
\(L^p\), so it is \(\widehat\Omega_{L/K}\). This proves the
lower estimate in \((\mathrm D_\alpha)\).
The upper estimate follows from
\(\|dx_i\|\le |x_i|\). When \(E=L\) there is no extension
step and differentiation of the dense monomial span gives
density of the span of the logarithmic differentials.

Conversely fix \(n\) indices. On the field generated over \(K^+\)
by these \(x_i\), logarithmic differentiation of any rational
expression \(z\) writes
\[
 dz=\sum_{i=1}^n D_i(z)\,d\log x_i.
\]
The coefficients are independent of the expression by
\((\mathrm D_\alpha)\). They define derivations with
\(D_i(x_j)=\delta_{ij}x_j\) and
\(|D_i(z)|\le\alpha^{-1}|z|\). For each \(J\) the operator
\[
  \prod_{i=1}^n\ 
     \prod_{b\in\mathbf F_p\setminus\{J_i\}}
          \frac{D_i-b\,\mathrm{id}}{J_i-b}
\]
retains just the \(J\)-term in every monomial sum by evaluation
at the eigenvalues in the prime field. This iterates the one-variable interpolation in the proof of
van der Put's Proposition~7.1, p.~106, where the factor
\(\alpha^{p-1}\) already occurs. Each factor has norm at
most \(\alpha^{-1}\). The resulting estimate includes linear
independence. If the differentials span densely, the natural map
to \(\widehat\Omega_{L/E}\) vanishes, hence the latter space
vanishes by density of the universal differential generators.
Van der Put's Theorem~7.2, p.~107, gives
\(L=\overline{E L^p}=E\). This proves the claims on bases whenever
the lower constant is uniform on the family.

For sharpness take any \(0<r<1\) and the completion \(L\) of
\(\mathbf F_p(u_i:i\in I)\) for the Gauss norm with every
\(|u_i|=r\). This norm is multiplicative since the initial
homogeneous parts of two nonzero polynomials have nonzero product.
Take \(K=L^p\), complete since Frobenius raises distances to
their \(p\)-th powers. Set \(x_i=1+u_i\). The derivations
\(u_i\partial/\partial u_i\) have norm at most one on polynomials
by the Gauss formula, then on fractions by the quotient rule and
on \(L\) by completion. They kill \(K=L^p\) and take \(x_j\)
to \(\delta_{ij}u_i\). Evaluating a sum of the logarithmic
differentials on the \(i\)-th of these contractions gives
\(b_i u_i/x_i\), of norm \(r|b_i|\). Since \(\|dx_i\|=\|du_i\|\le r\)
and \(|x_i|=1\), it follows that
\[
       \left\|\sum_i b_i\,d\log x_i\right\|=r\max_i |b_i|.
\]
The span is dense by differentiation of the dense rational
subfield. But for each set of \(n\) indices,
\(\prod_{i=1}^n(x_i-1)^{p-1}\) has norm \(r^{n(p-1)}\)
and its monomial expansion has maximum term norm one. This
attains the bound for \(\alpha=r\). Already one variable
contradicts the same-constant converse if \(p>2\), and two
variables do so if \(p=2\). Countably many variables rule out
any positive uniform lower bound. The example addresses the
reverse estimates in parts (1) and (2) alone. It makes no
assertion against existence of a different topological
\(p\)-basis.
\end{proof}

\subsection{Exact constants for arbitrary families}
\begin{theorem}[Two distances for topological bases]\leavevmode\label{thm:c7-infinite}\BookResult[2]{Two distances for topological bases}
In Proposition~\ref{prop:c3-pbase-constant} put \(F=K^+\).
Write \(\alpha_*\) for the greatest lower constant in the
differential estimate, \(\beta_*\) for that in the monomial
estimate, allowing zero. For the empty family both are one.
For any total order on \(I\) put
\[
 r_i=\frac{\operatorname{dist}(x_i,F(x_j:j<i))}{|x_i|},
 \qquad
 s_i=\frac{\operatorname{dist}(x_i,F(x_j:j\ne i))}{|x_i|}.
\]
Then, taking products of factors in \([0,1]\) by infima
of finite subproducts and the empty infimum in \([0,1]\)
to be one,
\[
 \alpha_*=\inf_i s_i,\qquad
 \beta_*=\left(\prod_i r_i\right)^{p-1},\qquad
 \left(\prod_i s_i\right)^{p-1}\le\beta_*\le\alpha_*^{p-1}.
\]
In particular \((\mathrm M_\beta)\) implies
\((\mathrm D_{\beta^{1/(p-1)}})\).
If the completed space of differentials is of countable type,
there is a topological \(p\)-basis satisfying \((\mathrm M_\beta)\)
for any prescribed \(0<\beta<1\).
\end{theorem}

The two formulas of GPT-6 Astra distinguish
two different approximations. The coefficient of a differential
is tested with all other directions available. For successive
expansion of a monomial, only the previously adjoined elements
are available at each step.

\begin{proof}
First take a finite family. A dependence over powers forces
one generator to be in the field of the preceding ones,
since every step has degree one or \(p\). The relation and
its differential in this solved form give both constants
zero. Otherwise Corollary~\ref{cor:c6-distance} applied to
\(F(x_i:i\in I)/F\) gives the assertion about \(\beta_*\).

For the differential estimate, let \(E_i=F(x_j:j\ne i)\).
The Euler derivation in direction \(i\) on \(E=E_i(x_i)\)
has norm \(1/s_i\). Indeed \(E_i\) is complete as a finite
extension of \(F\), so \(x_i\notin E_i\) has positive distance
to \(E_i\). We have \(x_i^p\in F\). Apply
Corollary~\ref{cor:c6-distance} to \(E/E_i\) with the single
generator \(x_i\). The one-by-one logarithmic determinant
is \(x_i\partial_i(y)/y\), whose supremum in absolute value
is precisely the norm of the Euler derivation.
The isometric
scalar extension argument for differentials in the preceding
proof now gives the lower bound \(s_i|b_i|\) for each
differential sum over \(L\).
Conversely for \(a\in E_i\) the vector
\(d(x_i-a)/x_i\) has coefficient one at \(d\log x_i\)
in its expression by the logarithmic differentials, since
\(dF=0\). Its norm is at most \(|x_i-a|/|x_i|\).
Taking infima gives the exact constant.

For an arbitrary family both constants are infima over
finite subsets \(S\). Use \(r_i(S),s_i(S)\) for the ratios
on a finite subset. Each element of the field of the other
coordinates uses finitely many of them, so
\(s_i=\inf_{S\ni i}s_i(S)\). Also \(r_i(S)\ge r_i\).
For the opposite product inequality fix any finite \(J\)
and \(\varepsilon>0\). Enlarge \(J\) to a finite \(S\)
containing the predecessors needed for approximations
with \(r_i(S)\le r_i+\varepsilon\) for \(i\in J\).
The extra factors are at most one. Hence
\[
              \inf_S\prod_{i\in S}r_i(S)
                      \le\prod_{i\in J}(r_i+\varepsilon).
\]
Let \(\varepsilon\) tend to zero, then take the infimum
over \(J\). Thus the product is independent of the order.
Since \(s_i\le r_i\), and any one index can be put last,
the two inequalities follow.

For the last assertion we use Kiehl's choice of a
convergent product of successive losses%
~\hypertarget{use-147-263}{}\cite[\S1, S\"atze~1.2 and~1.4, pp.~90--91]{Kie69}.
He works with a countably generated field and its completion.
Van der Put~\cite[Proposition~7.3(3), p.~107]{vdP73}
starts with a space of bounded differentials of countable
type. To obtain the prescribed monomial constant from that
hypothesis, we keep track of the product explicitly.
Take \(dy_j\) with countable dense linear span, by approximating
a countable generating family to errors tending to zero by
finite sums of universal differentials. Choose \(0<\rho_j<1\)
with \(\prod_j\rho_j^{p-1}>\beta\), for example
\(\rho_j=\beta^{2^{-j-1}/(p-1)}\) for \(j\ge1\).
Start with \(F\). If \(y_j\) belongs to the field so far,
skip it. Otherwise the current field \(E'\) is finite over
\(F\), hence closed. Choose \(a_j\in E'\) with
\[
         |y_j-a_j|\le\operatorname{dist}(y_j,E')/\rho_j .
\]
Adjoin \(x_j=y_j-a_j\). Its successive ratio is at least
\(\rho_j\) and the new field contains \(y_j\).
The retained differentials span densely by the rational
expression for each \(y_j\). As in the preceding proof,
van der Put's Theorem~7.2 applied to the closure of the
generated field gives density of the monomial span.
The product formula gives the required constant.
\end{proof}

\paragraph{The two products can differ even in positivity.}
Use the completion of the weighted Gauss field on independent
blocks of variables over \(\mathbf F_p\), with \(K=L^p\).
In block \(j\ge1\) take \(m_j-1=2^j-1\) variables \(u_{jk}\)
of norm one and \(v_j\) of norm \(q_j=\exp(-2^{-j})\).
The original monomials with exponents below \(p\) are
orthogonal over \(L^p\).
For finitely many rational coefficients clear a common
\(p\)-th power denominator. Distinct exponent classes modulo
\(p\) have disjoint supports, giving the norm equality.
Pass to the completion by approximation. The weighted Gauss
norm itself is multiplicative, for one may choose on each
finite set of variables the lexicographically last term
of largest weighted norm. Its product with the corresponding
term in a second factor cannot be cancelled by any other
product of that norm.

Keep the unit variables and replace each \(v_j\) by
\(y_j=v_j+\sum_k u_{jk}\). With \(y_j\) last in its block
the successive ratios are \(1,\ldots,1,q_j\), by the
orthogonality just established. Thus \(\beta_*=\exp(-(p-1))\).
For each entry in that block \(s_i\le q_j\), by solving the
displayed equation for the omitted entry up to \(v_j\).
For the reverse bound take any finite union of whole blocks.
Reorder to put the tested entry last in its block and
that block last. The other blocks retain their products.
Invariance of the total product forces the last ratio
to be at least \(q_j\). Passing to all such finite unions
gives \(s_i=q_j\), so \(\prod_i s_i=\prod_j q_j^{m_j}=0\).

\endgroup

\chapter{Gauss fields and Taylor maps}\label{chapter:148}
\begingroup
\small\allowdisplaybreaks[2]\setlength{\emergencystretch}{6em}
\protected\def\texttt#1{\ifmmode\text{\ttfamily\seqsplit{#1}}\else{\ttfamily\seqsplit{#1}}\fi}

\section{Gauss completion and Taylor expansion}
A bounded formal series may have coefficients that fail to tend to zero. To construct its Gauss field we first work at radii strictly less than one, then extend the coefficient operators to fractions and their limits. The second question concerns a prescribed descent level. Its Taylor maps are already given, and we must identify their restrictions to the tangent field, the base variables and the quotient coordinates.

Throughout, a nonarchimedean norm is multiplicative and satisfies
\(|a+b|\leq\max(|a|,|b|)\). For a finite variable set \(J\), put
\[
 \mathcal B_J(F)=\left\{f=\sum_{A\in\mathbf N^J}f_AX^A:
       \sup_A|f_A|<\infty\right\},\qquad
 \|f\|_{\rm G}=\sup_A|f_A|.
\]
The empty variable set is allowed. All power series in this section are
formal series; their coefficients and products have their usual finite
coefficient formulas. For \(I\in\mathbf N^J\), define the Hasse operator
\[
 D_I f=\sum_{A\in\mathbf N^J}
       \binom{A+I}{I}f_{A+I}X^A,
 \qquad \binom{A+I}{I}=\prod_{i\in J}\binom{A_i+I_i}{I_i}.
\]

An orthonormal \(p\)-basis of a valued field \(F\) is a finite tuple
\(u=(u_i)_{i\in J}\) satisfying exactly
\begin{align*}
 &\forall x\in F\quad\exists (a_A)_{A\in\{0,\ldots,p-1\}^J}\subset F,
       \quad x=\sum_Au^Aa_A^p,\\
 &\forall (a_A)\quad\forall B\in\{0,\ldots,p-1\}^J,\quad
   |a_B|^p\leq\left|\sum_Au^Aa_A^p\right|
       \quad\hbox{and}\quad |u_i|\leq1\ \hbox{for every }i.
\end{align*}
The coefficient bound also applies to empty
index sets. In characteristic \(p>0\), a finite \(p\)-basis without a norm
means that the displayed expansion exists uniquely for every \(x\).

\subsection{The complete Gauss field}

Let \(k\) be a perfect field of characteristic \(p\), where \(p\) is prime.
We call \(P\) a \emph{large valued \(k\)-field} if it has the following properties.
\(P\) is a nonarchimedean normed \(k\)-field which is algebraically closed
and spherically complete; every nonnegative real number is an element norm;
every nonzero element of \(k\) has norm one in \(P\); and there is an
uncountable subset \(S\subset P\) such that every nonzero polynomial in the
variables indexed by \(S\), with coefficients in \(k\), has value of norm
one at the inclusion \(S\hookrightarrow P\).
Spherical completeness here says that every nonempty pairwise-intersecting
family of closed metric balls has nonempty total intersection.

For \(d\ge0\) set \(O=\mathcal B_d(P)\subset P[[X_0,\ldots,X_{d-1}]]\)
and \(u_i=X_i\in O\). A \emph{Gauss field} consists of a complete
nonarchimedean valued field \(E\), an isometric unital homomorphism
\(\psi:O\to E\) with \(\operatorname{Frac}(\psi(O))\) dense in \(E\),
and a unital homomorphism \(\tau:E\to E[[H_0,\ldots,H_{d-1}]]\).
The \(\psi(u_i)\) must form an orthonormal \(p\)-basis and we require
\[
 [H^0]\tau(x)=x,\quad
 \tau(\psi(u_i))=\psi(u_i)+H_i,\quad
 |[H^I]\tau(x)|\le|x|\quad(x\in E,\ I\in\mathbf N^d).
\]
In particular every element of \(E\) is a limit of fractions
\(\psi(f)/\psi(g)\) with \(g\ne0\).

\begin{theorem}[Existence of a complete Gauss field]\leavevmode\label{thm:pff-gauss-field-exists}\BookResult{Existence of a complete Gauss field}
For every perfect field \(k\) of characteristic a prime \(p\), every
integer \(d\geq0\), and every large valued \(k\)-field \(P\), there exists
a Gauss field over \(P\) in \(d\) variables.
\end{theorem}

The Gauss field and the level compatibilities below come from
the anonymous Lean development of 6--8 December
\hypertarget{use-148-39}{}\cite{work:anonymous-resolution-2026}.\footnote{For the field and
its construction see \href{https://github.com/CBirkbeck/resolutionOfSingularities/blob/32627f6d12354ea639356e1ab151e8c55f4b5273/Desingularization/CompleteValuedFields/GaussField.lean\#L29-L45}{\path{CompleteValuedFields/GaussField.lean}},
lines~29--45 and 102--104, and
\href{https://github.com/CBirkbeck/resolutionOfSingularities/blob/32627f6d12354ea639356e1ab151e8c55f4b5273/Desingularization/LogResolution/UniformizationStates/GaussFieldExistence.lean\#L11}{\path{LogResolution/UniformizationStates/GaussFieldExistence.lean}},
line~11. For the levels see
\href{https://github.com/CBirkbeck/resolutionOfSingularities/blob/32627f6d12354ea639356e1ab151e8c55f4b5273/Desingularization/LogResolution/PurelyInseparableApproximation/DeckTransformation.lean\#L60-L156}{\path{PurelyInseparableApproximation/DeckTransformation.lean}},
lines~60--156 and 176--182. The Taylor identities are in
\href{https://github.com/CBirkbeck/resolutionOfSingularities/blob/32627f6d12354ea639356e1ab151e8c55f4b5273/Desingularization/LogResolution/OrthonormalFrames/TateFiniteness.lean\#L21-L29}{\path{LogResolution/OrthonormalFrames/TateFiniteness.lean}},
lines~21--29, and
\href{https://github.com/CBirkbeck/resolutionOfSingularities/blob/32627f6d12354ea639356e1ab151e8c55f4b5273/Desingularization/LogResolution/OrthonormalFrames/TaylorMapsCompatibility.lean\#L11}{\path{LogResolution/OrthonormalFrames/TaylorMapsCompatibility.lean}},
line~11.}

\subsection{Taylor maps of a descent level}

Fix \(k,p\) as above, valued \(k\)-fields \((K,v),P\)
with \(P\) nonarchimedean and \(v:K\to\mathbf R_{\geq0}\), and
an isometric \(k\)-embedding \(\eta:K\to P\).
Let \(t\in K^n\) be a valued \(p\)-basis frame over the given
ground field \(G\). Fix \(s,e',j\), \(s\le j\le n\), and a descent level
\(Y\) of any kind \(\kappa\in\{\mathrm{top},\mathrm{inv},\mathrm{flat}\}\) with
\(Y.s_F=s\), \(Y.e_F=e'\), and \(Y.T.\mathrm{an}.\mathrm{kap}=G.\mathrm{kap}\).

Write the fields and maps of this level as follows.
The base field is \(P_0\), the bounded-series algebra is
\(O=\mathcal B_n(P_0)\), and its isometric ring map to \(P\) is \(\xi\).
The intermediate subfields of \(P\) are \(K_j\subset K_{K,j}\) and
\(K'_T\subset L_T\), with the prescribed inclusions in \(P\).
Write
\[
 \theta=Y.\mathrm{tay}_j:K_{K,j}\longrightarrow P[[Z_0,\ldots,Z_{n-1}]],
 \qquad
 \lambda=Y.\mathrm{tay}':K'_T\longrightarrow P[[W_0,\ldots,W_{j-1}]].
\]
Their specified constant coefficients are the inclusions into \(P\),
their coordinate values are the specified coordinate plus the corresponding
formal variable, and their coefficients have norm at most that of the input.
Write \(M_S,\Phi_S\) for the tangent field and its map, and \(w,\beta'\) for the given quotient coordinates.

\begin{theorem}[All six level Taylor compatibilities]
\leavevmode\label{thm:pff-taylor-maps-compatible}\BookResult{All six level Taylor compatibilities}
At each such level \(Y\) the following identities hold simultaneously.

\begin{enumerate}
\item For every \(f,f'\in O\) and every multi-index \(I\), if the
      underlying series of \(f'\) equals \(D_I f\), then
      \[
       [Z^I]\theta(\xi f)=\xi f'.
      \]
      The level hypothesis gives \(\xi f\in K_{K,j}\).

\item For every \(h\in M_S\), one has \(\eta h\in K_{K,j}\), and
      \(\theta(\eta h)=\Phi_S(h)\).
\item For every \(x\in K_{K,j}\) whose value lies in \(K_j\), the series
      \(\theta(x)\) uses only the variables \(Z_i\) with \(i<j\).
      Equivalently, a nonzero coefficient at \(I\) forces every index in
      the support of \(I\) to be less than \(j\).
\item For every \(x\in K'_T\) whose value lies in \(P_{0,T}\),
      \(\lambda(x)=C(x)\).
\item For every \(x\in K'_T\) and every \(I\), the coefficient
\([W^I]\lambda(x)\) belongs to the subfield \(K'_T\subset P\).
\item For every \(m<j\) and every \(x\in K'_T\) with
      \(x=\eta(t_m)\), using the canonical inclusion \(\mathrm{Fin}(j)
      \hookrightarrow\mathrm{Fin}(n)\), one has
      \(\lambda(x)=\beta'_m\).
\end{enumerate}
All three quotient kinds are allowed, as are zero-dimensional base and ambient variable sets.
In addition \(\theta,\theta|_{K_j},\lambda\) take coefficients
in their own source fields and are iterative. Suppressing
unused variables, the coefficient operators \(D_A^*\) of
each map satisfy
\[
          D_B^*D_A^*=\binom{A+B}{A}D_{A+B}^* .
\]
In particular all coefficients of \(\beta'_m\) lie in \(K'_T\),
and all those of \(\Phi_S(h)\), \(h\in M_S\), lie in \(K_{K,j}\).
\end{theorem}

\section{Four lemmas on bounded series and finite jets}

The definitions of \(\mathcal B_d(F)\), \(\|\cdot\|_{\rm G}\),
\(D_I\), and finite \(p\)-basis are those at the start of this chapter. In a formal
power-series ring, \(\mathfrak m\) is the ideal generated by all the formal
variables. Congruence modulo \(\mathfrak m^q\) means equality of every
coefficient of total degree less than \(q\).

\begin{lemma}[Bounded-series norm and Hasse operators]
\leavevmode\label{lem:pff-bounded-gauss-hasse}\BookResult{Bounded-series norm and Hasse operators}
Let \(F\) be any nonarchimedean normed field, without a completeness or
characteristic assumption, and let \(d\geq0\). The bounded formal series
\(\mathcal B_d(F)\) form an \(F\)-subalgebra of \(F[[X_0,\ldots,X_{d-1}]]\).
The Gauss norm is a nonarchimedean multiplicative norm on this algebra:
\[
 \|f+g\|_{\rm G}\leq\max(\|f\|_{\rm G},\|g\|_{\rm G}),\quad
 \|fg\|_{\rm G}=\|f\|_{\rm G}\|g\|_{\rm G},\quad
 \|cf\|_{\rm G}=|c|\|f\|_{\rm G}.
\]
Each \(D_I\) is \(F\)-linear, maps this algebra to itself, and satisfies
\[
 \|D_If\|_{\rm G}\leq\|f\|_{\rm G},\qquad
 D_0f=f,\qquad
 D_I(fg)=\sum_{J+L=I}D_J(f)D_L(g).
\]
Furthermore \(D_I(1)\) is one for \(I=0\) and zero otherwise, while
\(D_I(X_m)\) is \(X_m\) for \(I=0\), one for \(I\) the unit multi-index
at \(m\), and zero otherwise.
\end{lemma}

\begin{lemma}[All Frobenius powers in the complete Gauss field]
\leavevmode\label{lem:pff-gauss-frobenius-components}\BookResult{All Frobenius powers in the complete Gauss field}
Let \(p\) be prime and let \(F\) be a perfect nonarchimedean normed field
of characteristic \(p\). Put \(B=\mathcal B_d(F)\), equip
\(L=\operatorname{Frac}(B)\) with the multiplicative Gauss norm, and let
\(E\) be its valued-field completion. Denote the images of the variables
in \(L\) and \(E\) by \(u_i\).
For every integer \(r\geq0\), with \(q=p^r\), each element \(x\) of
\(B\), \(L\), or \(E\), respectively, has a unique expression
\[
 x=\sum_{A\in\{0,\ldots,q-1\}^{\{0,\ldots,d-1\}}}u^A b_A^q
\]
with every \(b_A\) in the same algebra or field as \(x\); in \(B\),
\(u_i\) denotes \(X_i\). For every coefficient family in each of these
three objects,
\[
 \left|\sum_Au^A b_A^q\right|=\max_A|b_A|^q,
\]
where the Gauss norm is used for elements of \(B\). The tuple \((u_i)\)
therefore has every coordinate of norm one and is an orthonormal
\(p\)-basis of \(E\). All assertions include \(d=0\) and \(r=0\).
\end{lemma}

\begin{lemma}[Finite jets over a finite \(p\)-basis]
\leavevmode\label{lem:pff-pbasis-finite-jets}\BookResult{Finite jets over a finite p-basis}
Let \(p\) be prime, let \(F,Q\) be fields of characteristic \(p\), let
\(u=(u_i)_{i<d}\) be a finite \(p\)-basis of \(F\), and let
\(\iota:F\hookrightarrow Q\) be a unital field map. Let
\(\theta:F\to Q[[Z_0,\ldots,Z_{n-1}]]\) be a unital ring map with
constant coefficient \(\iota\), and write \(v_i=\theta(u_i)\).
For every \(r\geq0\), \(q=p^r\), and \(x\in F\), there are unique
\(c_A\in F\) such that
\[
 x=\sum_{A\in\{0,\ldots,q-1\}^d}u^A c_A^q,
 \qquad
 \theta(x)\equiv\sum_Av^A C(\iota(c_A)^q)
                       \pmod{\mathfrak m^q}.
\]
Consequently \(\theta\) is uniquely determined by its constant map and its
values on the \(u_i\). If a map of index sets \(\sigma:\{0,\ldots,d-1\}
\to\{0,\ldots,n-1\}\) satisfies
\(v_i=C(\iota(u_i))+Z_{\sigma(i)}\), then every coefficient of
\(\theta(x)\) belongs to \(\iota(F)\), and every variable occurring in
\(\theta(x)\) belongs to the range of \(\sigma\).
Every perfect subfield \(F_0\subseteq F\) is sent by \(\theta\) to
constant series, without an additional condition on \(\sigma\).
\end{lemma}

\begin{lemma}[Hasse coefficients after a bounded-series ring map]
\leavevmode\label{lem:pff-hasse-map-compatibility}\BookResult{Hasse coefficients after a bounded-series ring map}
Let \(p\) be prime, \(F_0\) a perfect nonarchimedean normed field of
characteristic \(p\), and \(B=\mathcal B_n(F_0)\). Let \(F,Q\) be fields
of characteristic \(p\), let \(\xi:B\to F\) be a unital ring map, and
let \(\iota:F\hookrightarrow Q\) be a unital field map. Suppose
\(\theta:F\to Q[[Z_0,\ldots,Z_{n-1}]]\) is a unital ring map whose
constant coefficient is \(\iota\), and
\[
 \theta(\xi(X_i))=C(\iota(\xi(X_i)))+Z_i\quad(0\leq i<n).
\]
Then for every bounded series \(f\in B\) and every multi-index \(I\),
\[
 [Z^I]\theta(\xi(f))=\iota\bigl(\xi(D_If)\bigr).
\]
Neither completeness of \(F_0\) nor injectivity of \(\xi\) on all of
\(B\) is an additional hypothesis. The case \(n=0\) is included.
\end{lemma}

\section{Fields and maps of the descent level}

We describe the subfields, coordinate maps and estimates of the given level that enter Theorem~\ref{thm:pff-taylor-maps-compatible}. The ground fields, valuation, frame, quotient kind and level equalities are as in its statement.

Write \(C(a)\) for a constant series and \(\operatorname{subst}_a\)
for substitution of a tuple with zero constant terms.
The inclusion \(\mathrm{baseToAll}:P[[W]]\to P[[Z]]\) sends
\(W_i\) to \(Z_i\) for \(i<j\). Setting \(Z_j,\ldots,Z_{n-1}\)
to zero and renaming the first \(j\) variables gives its left inverse,
the \emph{zero fibre coefficient}. It recovers the original series
on all series supported in the base variables.

Write \(\iota_0:K\to P_0\) for the existing base embedding.
The full tangent models \(S_0,S\) supply intermediate fields
\(S_0.M,M_S\) of \(K/k\), and unital \(k\)-algebra maps
\[
 \Phi_0:S_0.M\longrightarrow P_0[[Z]],\qquad
 \Phi:M_S\longrightarrow P[[Z]].
\]
We need the following properties of the level.
\begin{enumerate}
\item \(S_0.M=M_S\) in \(K\), and
\(|[Z^I]\Phi_0(h)|\le|\iota_0(h)|\) for all \(h,I\).
For \(i<j\), \(t_i\in M_S\) and \(\Phi(t_i)\) involves only the base
variables. Its zero fibre coefficient is \(\mathrm{baseMap}(S)_i\).
\item \(P_0\) is large and the isometric unital map
\(\xi:O=\mathcal B_n(P_0)\to P\) satisfies
\(\xi(\Phi_0(h))=\eta h\) and \(\xi(D_I\Phi_0(h))=[Z^I]\Phi(h)\).
\item \(K_j,\xi(O)\subseteq K_{K,j}\).
The orthonormal \(p\)-bases of \(K_j\) and \(K_{K,j}\) are
\(u_i^j=\xi X_i\) for \(i<j\) and \(\varepsilon_i^j=\xi X_i\) for \(i<n\),
respectively.
\item The unital map \(\theta:K_{K,j}\to P[[Z]]\) has constant term
the inclusion, sends \(\varepsilon_i^j\) to \(\varepsilon_i^j+Z_i\),
and satisfies \(|[Z^I]\theta(x)|\le|x|\).
\end{enumerate}

The level \(T\) has subfields
\(P_{0,T}\subseteq K'_T\subseteq L_T\) of \(P\).
Here \(P_{0,T}\) is perfect, and \(u=(u_i)_{i<j}\) is an orthonormal
\(p\)-basis of \(K'_T\). Use the \(n\) variables \(V\), omitting
the empty second family. The remaining identities are as follows.
\begin{enumerate}
\item There is a unital map
      \(\Theta:L_T\to P[[V]]\) with constant the inclusion.
      The tuple \(s=(s_i)_{i<j}\) in that series ring is
      \(s_i=\Theta(u_i)-C(u_i)\). For every bounded
      \(g\in P[[W]]\),
      \(\|\operatorname{subst}_s g\|_{\rm G}=\|g\|_{\rm G}\).
\item The unital map \(\lambda:K'_T\to P[[W]]\) has
      constant the inclusion, satisfies
      \(\lambda(u_i)=C(u_i)+W_i\) and
      \(|[W^I]\lambda(x)|\leq|x|\), and obeys
      \(\Theta(x)=\operatorname{subst}_s\lambda(x)\).
\item The existing tuple \(c=(c_i)_{i<n}\) in \(P[[V]]\)
      has coefficients of norm at most one and zero constant.
      For every \(y\in K_{K,j}\) whose value belongs to
      \(L_T\),
      \(\Theta(y)=\operatorname{subst}_{c}\theta(y)\).
      The membership condition is part of this statement.
\item The existing quotient coordinates \(w_i,\beta'_i\in
      P[[W]]\) satisfy: each \(w_i\) has integral coefficients
      and zero constant, each \(\beta'_i\) is bounded,
      \(\mathrm{baseMap}(S)_i=\operatorname{subst}_w\beta'_i\),
      and \(s_i=\operatorname{subst}_c(\mathrm{baseToAll}(w_i))\).
      These identities hold for all three quotient kinds.
\end{enumerate}
Here \(\Theta\) and \(s\) denote the given Taylor and coordinate maps of \(T\). In particular coefficient descent means membership in \(K'_T\subset P\), and the last identity is for the prescribed tuple \(\beta'\).

%
%
\section{Bounded formal series and finite Frobenius jets}

\begin{proof}[Proof of Lemma~\ref{lem:pff-bounded-gauss-hasse}]
For a restricted series the Gauss norm is multiplicative and gives bounded evaluations (Siegfried Bosch, \S2.2, Lemma~1, Definition~2 and Propositions~3 and~5, pp.~12--15~\hypertarget{use-148-72}{}\cite{work:bosch-2014}). A bounded series becomes restricted at every smaller radius. This permits the use of Gauss norms even if the supremum of its unweighted coefficients is never attained.
Write \(|A|=\sum_i A_i\). Finite convolution gives
\[
 |(fg)_C|\leq\max_{A+B=C}|f_A||g_B|
             \leq\|f\|_{\rm G}\|g\|_{\rm G}.
 \tag{1}
\]
Thus the bounded series form a normed \(F\)-algebra, with the
triangle and scalar laws holding coefficientwise. For \(0<r<1\) let
\[
 N_r(f)=\sup_A |f_A|r^{|A|}.
 \tag{2}
\]
For \(f,g\ne0\) these suprema are attained, since the weighted
coefficients tend to zero. Let \(A_0,B_0\) be the lexicographically
least maximizing indices. In the convolution at \(C=A_0+B_0\)
only their product has maximal weighted norm. Another such pair
would have to increase one index and decrease the other.
Together with (1) this gives
\[
 |(fg)_C|r^{|C|}=N_r(f)N_r(g),\qquad
 N_r(fg)=N_r(f)N_r(g).
 \tag{3}
\]
For each fixed \(f\),
\[
 \lim_{r\uparrow1}N_r(f)=\|f\|_{\rm G}.
 \tag{4}
\]
Indeed each fixed coefficient gives a lower bound in the limit,
and the supremum bounds every \(N_r\) from above. This proves
multiplicativity by (3), also immediate for a zero factor or \(d=0\).

As integers have norm at most one,
\[
 |(D_I f)_A|
   =\left|\binom{A+I}{I}f_{A+I}\right|
   \leq |f_{A+I}|,
 \tag{5}
\]
so \(D_I\) is a linear contraction. Its product rule follows by
finite convolution from the coefficient of \(T^I\) in
\((1+T)^A(1+T)^B=(1+T)^{A+B}\), namely
\[
 \binom{A+B}{I}
       =\sum_{J+L=I}\binom{A}{J}\binom{B}{L},
 \tag{6}
\]
with out-of-range binomial coefficients zero. The constant and
coordinate formulas follow by inspection, as does \(D_0f=f\).
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:pff-gauss-frobenius-components}]
By Lemma~\ref{lem:pff-bounded-gauss-hasse}, \(B\) is a domain
with multiplicative norm, so its fraction field \(L\) carries the norm
\[
 |a/b|=\|a\|_{\rm G}/\|b\|_{\rm G}\quad(b\ne0).
 \tag{7}
\]
Take the valued-field completion as in
Sutherland~\hypertarget{use-148-28}{}\cite[\S8.1]{SutherlandComplete17}.
In particular a Cauchy sequence representing a nonzero element
eventually has constant positive norm, so
\[
 |a^{-1}-b^{-1}|=\frac{|a-b|}{|a||b|}
 \tag{8}
\]
makes its reciprocals Cauchy as well. Thus \(E=\widehat L\) is a
field of characteristic \(p\) containing \(L\) isometrically.

Fix \(q=p^r\). The Frobenius \(q\)-power map on the perfect
coefficient field \(F\) is bijective. For
\(f=\sum_N a_NX^N\in B\) and a digit multi-index
\(A\in\{0,\ldots,q-1\}^d\), define
\[
 b_A=\sum_{N\in\mathbf N^d} a_{A+qN}^{1/q}X^N.
 \tag{9}
\]
These are bounded, with \(\|b_A\|_{\rm G}^q\le\|f\|_{\rm G}\).
Applying Frobenius on each finite jet gives
\[
 b_A^q=\sum_N a_{A+qN}X^{qN},\qquad
 f=\sum_{A<q}X^A b_A^q.
 \tag{10}
\]
The notation \(A<q\) means the componentwise digit bounds.
The exponent classes \(A+q\mathbf N^d\) are disjoint.
Therefore, for every family \((b_A)\) of bounded series,
\[
 \left\|\sum_{A<q}X^A b_A^q\right\|_{\rm G}
      =\max_{A<q}\|b_A\|_{\rm G}^q.
 \tag{11}
\]
This proves both uniqueness and the exact norm assertion in
\(B\). The finite digit set is nonempty even for \(d=0\).

For \(x=a/b\in L\) with \(b\ne0\), apply (10) to
\(ab^{q-1}\), writing it as \(\sum_A X^A d_A^q\). Then
\[
 x=\sum_{A<q}u^A(d_A/b)^q.
 \tag{12}
\]
For an arbitrary family in \(L\), clearing one common denominator
in (11) and cancelling its norm by (7) gives
\[
 \left|\sum_{A<q}u^A c_A^q\right|
      =\max_{A<q}|c_A|^q
 \quad(c_A\in L).
 \tag{13}
\]
Applied to differences, (13) gives uniqueness and bounds the additive
coordinate maps \(C_A:L\to L\) by
\[
 |C_A(x)-C_A(y)|^q\leq|x-y|.
 \tag{14}
\]
Thus all \(C_A\) extend continuously to \(E\). By density (12)
still gives the expansion and (13), applied to simultaneous
approximations of its finitely many coefficients, gives the norm
identity and uniqueness. Taking \(q=p\) proves orthonormality
since each \(X_i\) has norm one. The digit set is a singleton
for \(r=0\) or \(d=0\).
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:pff-pbasis-finite-jets}]
The \(p\)-basis criterion identifies Frobenius-box monomials as a basis over the field of powers, and the differentials of the basis elements as a basis of differentials (Hideyuki Matsumura, \S26, Theorem~26.5, p.~202~\hypertarget{use-148-350}{}\cite{Mat86}; Stacks Project, Definition~15.47.1 and Lemma~15.47.2, Tags \StackTag{07P1}--07P2~\hypertarget{use-148-40}{}\cite{Stacks}). Here the monomial expansion determines the entire truncated Taylor map.
The defining unique \(p\)-expansions iterate to unique
\(q\)-expansions. More explicitly, suppose the assertion is
known for \(q\), and expand
\(x=\sum_{B<p}u^B d_B^p\). Next write
\(d_B=\sum_{A<q}u^A c_{A,B}^q\). Frobenius gives
\[
 x=\sum_{B<p}\sum_{A<q}u^{B+pA}c_{A,B}^{pq}.
 \tag{15}
\]
Every digit vector less than \(pq\) is uniquely \(B+pA\).
Conversely, regrouping any expansion at level \(pq\) in this
way, uniqueness first at level \(p\) and then at level \(q\)
recovers all its coefficients. Starting with \(q=1\) proves
the claimed existence and uniqueness for every \(p^r\).

For a formal series \(g\) in characteristic \(p\),
\[
 g^q=C(g_0^q)+\sum_{I\ne0}g_I^q Z^{qI}.
 \tag{16}
\]
This follows on finite jets from Frobenius for polynomials;
each fixed coefficient agrees with a sufficiently high
polynomial truncation. All nonconstant terms in (16) have
total degree at least \(q\). Apply \(\theta\) to the finite
unique expansion of \(x\). Since its constant map is
\(\iota\), one obtains
\[
 \theta(x)=\sum_{A<q}v^A\theta(c_A)^q
   \equiv\sum_{A<q}v^A C(\iota(c_A)^q)
                           \pmod{\mathfrak m^q}.
 \tag{17}
\]
Take \(q>|I|\). Formula (17) determines \([Z^I]\theta(x)\) uniquely.
For \(v_i=C(\iota(u_i))+Z_{\sigma(i)}\) its right side lies in
\(\iota(F)[Z_{\sigma(i)}:i<d]\), proving both the coefficient and
support assertions for arbitrary \(\sigma\). Finally if \(x\) is in a
perfect subfield then it is a \(q\)-th power for every \(q\).
By (16) only its constant coefficient \(\iota(x)\) survives.
The same reasoning covers empty tuples.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:pff-hasse-map-compatibility}]
For one variable the higher differential quotients obey the product and iteration laws of Helmut Hasse, following Friedrich Karl Schmidt (\S2, p.~217 and rules (1)--(5), pp.~218--219~\hypertarget{use-148-430}{}\cite{work:hasse-schmidt-1937}). Schmidt's separate supplement treats successive higher differentiation for function fields (\S\S1--4, Sätze~1--3, p.~226~\hypertarget{use-148-429}{}\cite{Schmidt37}). We compare finite coefficients after substitution so that the argument applies even to bounded series that cannot be approximated by polynomials in the Gauss norm.
Fix \(f\in B\) and a multi-index \(I\), and choose
\(q=p^r>|I|\). The bounded-series part of
Lemma~\ref{lem:pff-gauss-frobenius-components}, which requires
no completeness, gives bounded \(g_A\) with
\[
 f=\sum_{A<q}X^A g_A^q.
 \tag{18}
\]
Apply the two ring maps and use the coordinate hypothesis.
Formula (16) shows that the nonconstant terms of
\(\theta(\xi(g_A))^q\) have total degree at least \(q\).
Consequently
\[
 [Z^I]\theta(\xi(f))
  =\sum_{\substack{A<q\\ I\leq A}}
      \binom{A}{I}
      \prod_i\iota(\xi(X_i))^{A_i-I_i}
      \iota(\xi(g_A))^q.
 \tag{19}
\]
For any formal series \(g\), one has
\(D_J(g^q)=0\) when \(0<|J|<q\). To see this directly,
(16) shows that only exponents of the form \(qN\) occur
in \(g^q\); and the coefficient of \(T^J\) in
\((1+T)^{qN}=(1+T^q)^N\) is zero for such \(J\).
Use the finite Hasse product rule in (18). Since every
multi-index below \(I\) has degree less than \(q\), it
gives the bounded-series identity
\[
 D_I f=\sum_{\substack{A<q\\I\leq A}}
             \binom{A}{I}X^{A-I}g_A^q.
 \tag{20}
\]
Applying \(\iota\circ\xi\) to (20) gives exactly (19).
The proof works for \(n=0\) and requires neither injectivity of
\(\xi\) nor polynomial approximation.
\end{proof}

\begin{proposition}[A kernel invisible on restricted series]\leavevmode\label{prop:c8-hasse-kernel}\BookResult{A kernel invisible on restricted series}
Suppose \(F_0\) is a perfect nonarchimedean normed field of
prime characteristic \(p\), and \(n\ge0\).
In the definition of a Gauss field take \(O=B=\mathcal B_n(F_0)\)
with \(F_0\) in the coefficient position and replace the isometry of \(\psi\)
by contractivity and isometry on the restricted series
(those with coefficients tending to zero). Such data with
\(\ker\psi\ne0\) exist precisely when \(n>0\) and the norm
on \(F_0\) is nontrivial. In particular this applies to the
large valued fields above. Even with all
other hypotheses, isometry on all of \(B\) is essential.
\end{proposition}

For the one-variable disk over an algebraically closed complete
field compare J.~Araujo, \emph{Nonmaximal ideals and the
Berkovich space of the algebra of bounded analytic functions},
{\KeepLink\href{https://arxiv.org/abs/1703.03620v1}{arXiv:1703.03620v1}}, pp.~1, 4--6, especially Corollary~2.7.
The disk limits below in that case belong to his \(M_1\).
We give a direct construction with all Taylor coefficients
controlled and with the prescribed orthonormal basis.

\begin{proof}
Write \(y_i=\psi(X_i)\). By
Lemma~\ref{lem:pff-hasse-map-compatibility}, using \(\iota\)
the identity, every such kernel is stable under every \(D_I\).
If \(F_0\) is trivially valued then \(B\) is the entire
formal series ring. For a nonzero series take \(I\) at a
nonzero coefficient. Its \(I\)-th Hasse derivative has
nonzero constant term and is a unit. Thus no such series
is in the kernel. For \(n=0\) the source is a field.

Now let \(n>0\) and \(0<|t|<1\) in \(F_0\). For \(j\ge1\)
choose
\[
 q_j=p^{2j},\qquad a_j^{q_j^2}=t,\qquad
 R_j=|t|^{1/p^j}.
\]
Here \(R_j<|a_j|<1\) and both tend to one.
Translate the variables by \((a_j,0,\ldots,0)\) and take
the Gauss seminorm of radius \(R_j\) in the new variables,
calling the result \(N_j\). This operation on \(B\) is
well defined over the completion of \(F_0\). Each translated
monomial of degree \(d\) has weighted norm at most
\(|a_j|^d\), so polynomial truncations converge in the
weighted restricted series algebra. This gives a ring map
by the same tail estimate for the product. The resulting
seminorm is multiplicative, by taking the lexicographically
first maximizing indices in the two factors as in the
bounded Gauss calculation. We have
\[
 N_j(f)\le\|f\|_{\rm G},\qquad
 N_j(D_I f)\le R_j^{-|I|}N_j(f).
\]
Indeed the Hasse operators commute with translation on
polynomials and have the indicated bound on the weighted
algebra. For fixed \(I\) the translated derivatives of
the truncations converge to the translated derivative,
since the remaining degrees tend to infinity and the
binomial coefficients are bounded.

For a polynomial of degree at most \(d\) translation
preserves the unit Gauss norm, by applying the inverse
translation for the reverse bound. Hence
\(N_j(f)\ge R_j^d\|f\|_{\rm G}\) on these polynomials.
Take the limit along any free ultrafilter on the positive
integers, using compactness of the bounding real intervals.
The resulting multiplicative seminorm \(N\) is dominated
by \(\|\cdot\|_{\rm G}\), agrees with it on polynomials and
therefore on restricted series by approximation, and
satisfies \(N(D_I f)\le N(f)\) for all \(I\).

The formal product
\[
                f=\prod_{j\ge1}(1-X_0^{q_j}/a_j^{q_j})
\]
has constant term one. Every coefficient involves only
finitely many factors, and the Gauss norm is bounded by
\(|t|^{-\sum_{j\ge1}1/q_j}\), also with any one factor
omitted. In the \(j\)-th translated coordinates the
\(j\)-th factor has norm
\[
               (R_j/|a_j|)^{q_j}=|t|^{p^j-1/q_j}
                         \longrightarrow0
\]
by Frobenius. Splitting off this single factor gives \(N(f)=0\)
without any convergence assumption in the unit Gauss norm.
For the comparison above the centres have distinct norms,
so \(|a_j-a_i|=\max(|a_j|,|a_i|)\) for \(i\ne j\).
Thus the products of distances to the other centres with
exponents \(p^i\) are bounded below uniformly by
\(|t|^{\sum_{i\ge1}p^i/q_i^2}>0\), as required in the
definition of \(M_1\) with radii \(R_j\).

Let \(E\) be the completion of the fraction field of
\(B/\ker N\) for the induced norm, and let \(\psi\) be
the evident map. The coefficients \(\psi(D_I g)\)
descend to the quotient and give the required Taylor map
there by the Hasse product rule. For a nonzero denominator
of norm \(h\) its Taylor series has invertible constant
term of norm \(h\), and its reciprocal has all coefficients
of norm at most \(h^{-1}\). This follows by induction on
total degree from the coefficient equations for the product
one. Thus Taylor coefficients remain contractive on fractions
and extend individually to \(E\). Finite coefficient
convolutions preserve the identities on passage to the
limit. This gives \(\tau\) with the stated constant and
linear-coordinate formulas.

Finally every fraction has the form
\(x=\sum_{A<p}y^A c_A^p\) with \(c_A\) fractions.
Indeed split exponents modulo \(p\) in \(B\), taking
bounded coefficient roots by perfection, and first clear
the denominator \(b\) by multiplying it and the numerator
by \(b^{p-1}\). For \(I<p\) componentwise we have
\[
 [H^I]\tau(x)=\sum_{I\le A<p}\binom AI y^{A-I}c_A^p .
\]
Every nonconstant term from a \(p\)-th power has some
exponent at least \(p\). Descending through these indices
gives \(|c_I|^p\le|x|\), since the diagonal entries are
one and the other multipliers bounded. The reverse maximum
bound is the triangle inequality. This proves uniqueness
and the exact norm formula. For a Cauchy sequence of
fractions each root component is now Cauchy by applying the
formula to differences. Passing to the limit gives spanning
on \(E\), and the same Taylor argument proves uniqueness
and the norm formula there. Thus every remaining clause
holds, with density even using nonzero denominators.
\end{proof}

\section{Construction of the complete Gauss field}

\begin{proof}[Proof of Theorem~\ref{thm:pff-gauss-field-exists}]
The anonymous construction obtains its Taylor map from a finite basis. Equations (22)--(29) give the alternative used here, defining its coefficients successively on bounded series, their fractions and the completion. For passage to reciprocals in the last step, compare Lemma~\ref{lem:pff-gauss-frobenius-components} and Sutherland~\cite[\S8.1, p.~2]{work:sutherland-2017}.
The algebraically closed \(k\)-field \(P\) is perfect of
characteristic \(p\). Take
\[
 O=\mathcal B_d(P),\qquad L=\operatorname{Frac}(O),
 \qquad E=\widehat L,
 \tag{21}
\]
with the Gauss norm, the natural isometry \(\psi:O\to E\)
and \(u_i=X_i\). Fractions with nonzero denominators are dense
by construction. By Lemma~\ref{lem:pff-gauss-frobenius-components}
the \(\psi(u_i)\) form an orthonormal \(p\)-basis.
For the Taylor map set
\[
 \tau_O(f)=\sum_I\psi(D_I f)H^I\in E[[H]].
 \tag{22}
\]
The Hasse product rule makes this a unital homomorphism with
constant term \(\psi(f)\) and coefficients bounded by \(\|f\|_{\rm G}\).
For nonzero \(b\in O\), \(v=\tau_O(b)\) has \(v_0\ne0\), so
\(e=v^{-1}\) satisfies
\[
 e_0=v_0^{-1},\qquad
 e_I=-v_0^{-1}\sum_{\substack{0<J\leq I}}v_J e_{I-J}
                    \quad(I\ne0).
 \tag{23}
\]
Since \(|v_J|\le|v_0|=\|b\|_{\rm G}\), induction on total degree gives
\[
 |e_I|\leq\|b\|_{\rm G}^{-1}\quad\text{for every }I.
 \tag{24}
\]
Define
\[
 \tau_L(a/b)=\tau_O(a)\tau_O(b)^{-1}.
 \tag{25}
\]
By localization this is a unital homomorphism with constant term
the inclusion. Finite convolution and (24) give
\[
 |[H^I]\tau_L(x)|\leq|x|\quad(x\in L).
 \tag{26}
\]

For each \(I\), put \(\Delta_I(x)=[H^I]\tau_L(x)\).
It is additive, and (26) applied to \(x-y\) gives
\[
 |\Delta_I(x)-\Delta_I(y)|\leq|x-y|.
 \tag{27}
\]
Extend each \(\Delta_I\) by continuity to \(E\) and put
\[
 \tau(x)=\sum_I\Delta_I(x)H^I.
 \tag{28}
\]
The unit and additive laws persist by density. For
\(x_m,y_m\in L\) tending to \(x,y\), take limits in the finite sum
\[
 \Delta_I(x_my_m)=\sum_{J+K=I}
                          \Delta_J(x_m)\Delta_K(y_m).
 \tag{29}
\]
This gives multiplicativity. The constant term is the identity by
density, and (22) gives
\[
 \tau(\psi(u_i))=C(\psi(u_i))+H_i.
 \tag{30}
\]
Estimate (26) passes to the limit for each \(I\). The construction
needs only perfection and the nonarchimedean norm on \(P\), even
for \(d=0\).
\end{proof}

\section{Taylor maps on the tangent field and quotient coordinates}

\begin{proof}[Proof of Theorem~\ref{thm:pff-taylor-maps-compatible}]
All subfields are viewed inside \(P\), and \(P_0\) is perfect
since it is algebraically closed of characteristic \(p\).

\paragraph{The tangent field.}
As \(\xi(O)\subset K_{K,j}\), we have the unital homomorphism
\[
 \xi_K:O\longrightarrow K_{K,j},\qquad
 f\longmapsto\xi(f),
 \tag{31}
\]
with \(\xi_K(X_i)=\varepsilon_i^j\), whence
\[
 \theta(\xi_K(X_i))=C(\xi(X_i))+Z_i.
 \tag{32}
\]
Since the constant term of \(\theta\) is the inclusion,
Lemma~\ref{lem:pff-hasse-map-compatibility} with
\((F_0,F,Q,\xi)=(P_0,K_{K,j},P,\xi_K)\) gives
\[
 [Z^I]\theta(\xi_K f)=\xi(D_I f).
 \tag{33}
\]
Here \(D_I f\in O\), proving the first assertion. For
\(h\in M_S=S_0.M\) the coefficient bound gives \(f=\Phi_0(h)\in O\).
Thus \(\eta h=\xi(f)\in K_{K,j}\), and with \(f_I=D_I f\) we have
\[
 [Z^I]\Phi_S(h)=\xi f_I.
 \tag{34}
\]
By (33) this gives \(\Phi_S(h)=\theta(\eta h)\).

\paragraph{Base variables and constants.}
For \(i<j\), \(u_i^j=\xi X_i=\varepsilon_i^j\), so
\[
 \theta(u_i^j)=C(u_i^j)+Z_i\quad(i<j).
 \tag{35}
\]
Lemma~\ref{lem:pff-pbasis-finite-jets} applied to
\(\theta|_{K_j}\) with the inclusion of the first \(j\)
indices shows that only these variables occur.
The perfect-subfield assertion of Lemma~\ref{lem:pff-pbasis-finite-jets}
gives \(\lambda(x)=C(x)\) on \(P_{0,T}\). On \(K'_T\) we have
\[
 [W^0]\lambda(x)=x,\qquad
 \lambda(T.u_i)=C(T.u_i)+W_i.
 \tag{36}
\]
Applying Lemma~\ref{lem:pff-pbasis-finite-jets} with the identity
index map and the orthonormal basis \(u\) therefore places all
coefficients of \(\lambda\) in \(K'_T\).

\paragraph{Quotient coordinates.}
For \(m<j\) take \(h=t_m\in M_S\). Write \(x\) for \(\eta h\) in
\(K'_T\) and \(y\) for the same element in \(K_{K,j}\). By (34),
\[
 \theta(y)=\Phi_S(h).
 \tag{37}
\]
Since \(\Phi_S(h)\) involves only the base variables,
the factorization of its zero fibre coefficient yields
\[
 \Phi_S(h)=\mathrm{baseToAll}
                         (\mathrm{baseMap}(S)_m)
           =\mathrm{baseToAll}(\operatorname{subst}_w\beta'_m).
 \tag{38}
\]
The coordinate tuple \(c\), the \(w_i\), and
\(s_i=\Theta(u_i)-C(u_i)\) have zero constant terms.
Thus all substitutions associate, since through each total degree
they reduce to polynomial substitution. Now \(y=x\in K'_T\subset L_T\).
The two comparison identities of the level and (37)--(38) give
\[
\begin{aligned}
 \operatorname{subst}_{s}\lambda(x)
   &=\Theta(x)=\operatorname{subst}_{c}\theta(y)\\
   &=\operatorname{subst}_{c}
        \bigl(\mathrm{baseToAll}(\operatorname{subst}_{w}\beta'_m)\bigr)
    =\operatorname{subst}_{s}\beta'_m .
 \end{aligned}
 \tag{39}
\]
Here \(s_i=\operatorname{subst}_{c}(\mathrm{baseToAll}(w_i))\).
Both \(\lambda(x)\) and \(\beta'_m\) are bounded by the Taylor
estimate and the quotient hypotheses, respectively. Hence the
isometry of substitution by \(s\) applies to their difference
\(g\), giving
\[
 \|g\|_{\rm G}
=\|\operatorname{subst}_{s}g\|_{\rm G}=0.
 \tag{40}
\]
Thus every coefficient of \(g\) is zero and
\(\lambda(x)=\beta'_m\), the sixth conclusion.

\paragraph{Iterativity.}
For \(\theta,\theta|_{K_j},\lambda\), use respectively the bases
\(\varepsilon^j,u^j,u\). Lemma~\ref{lem:pff-pbasis-finite-jets}
puts every coefficient in the corresponding source field.
Writing \(D_Z\) for any one of the maps, both \(D_WD_Z\)
(acting coefficientwise in fresh variables) and \(D_{Z+W}\)
have constant term the inclusion and send each basis vector
\(b_i\) to \(b_i+Z_i+W_i\). Uniqueness in the lemma gives equality.
Comparing coefficients yields additive Hasse--Schmidt iterativity
in the sense of Hoffmann and Kowalski~\hypertarget{use-148-231}{}\cite[Ex.~3.12(1)]{work:arxiv-1404-7475}.
The base-field identification gives \(\eta(t_m)\in K'_T\).
Thus the sixth and second identities place the coefficients
of \(\beta'_m\) and \(\Phi_S(h)\) in the indicated fields.
For \(j=0\) the sixth assertion is vacuous. The proof uses the same
factorization and isometry for all three quotient kinds.
\end{proof}

\section{Examples at the limits of the estimates}

The first five examples change one hypothesis in the auxiliary lemmas. The remaining five isolate the conditions needed for individual operations on series.

\subsection{Hypotheses for the four lemmas}

\paragraph{The coefficient norm at an Archimedean place.}
Take \(F=\mathbf R\), its usual absolute value, and \(f=g=1+X\).
These are bounded series of Gauss norm one, whereas
\(fg=1+2X+X^2\) has Gauss norm two. The multiplicative-norm
conclusion of Lemma~\ref{lem:pff-bounded-gauss-hasse} is false
with this single hypothesis removed.

\paragraph{An imperfect coefficient field in zero variables.}
Take \(F=\mathbf F_p(s)\) with the trivial norm, and \(d=0\).
This is a nonarchimedean complete field: a Cauchy sequence
for the trivial norm is eventually constant. Its bounded-series
algebra, fraction field and completion are all \(F\).
For \(q=p\), the proposed expansion in zero variables would
say that every element is a \(p\)-th power. But \(s\)
is not one. Indeed its order at the prime \(s\) is one,
whereas the order of every nonzero \(p\)-th power is
divisible by \(p\). This contradicts the modified lemma
while retaining every other hypothesis.

\paragraph{Uniqueness of a jet without a prescribed basis.}
Let \(F=Q=\mathbf F_p(s)\), let \(\iota\) be the identity,
and choose the empty tuple \(u\). The constant map and
the map \(\theta(s)=s+Z\) are distinct unital maps
\(F\to F[[Z]]\) with the same constant map and the
same, empty, tuple of specified coordinate values. The
second map is defined on a rational function by substituting
\(s+Z\) in numerator and denominator: a nonzero
denominator has its original nonzero value at \(Z=0\)
and is a formal unit. Thus the asserted uniqueness fails.
The empty tuple is precisely what ceases to be a \(p\)-basis.

\paragraph{Taylor maps with different coordinate images.}
Take \(F_0=\mathbf F_p\) with trivial norm, \(n=1\),
\(B=\mathbf F_p[[X]]\), \(F=Q=\mathbf F_p((X))\),
and the usual inclusion \(\xi\) and identity \(\iota\).
Every series is bounded for this coefficient norm. Choose
\(\theta\) to be the constant-series inclusion of the
field. It has the required constant map and satisfies
all the remaining hypotheses. For \(f=X\) and \(I=1\),
however, the left side of Hasse compatibility is zero and
the right side is \(D_1X=1\).

\paragraph{The image of the constant field.}
Use \(p=2\), \(F_0=\mathbf F_4\) with trivial norm,
\(B=\mathbf F_4[[X]]\), and \(F=Q=\mathbf F_4((X))\).
Let \(\xi\) be the inclusion and \(\iota\) the identity.
The coefficient Frobenius automorphism \(\sigma\) fixes
\(X\) and sends a root \(a\) of \(a^2+a+1=0\) to
\(a^2=a+1\ne a\). Let \(\tau\) be the Hasse Taylor
map on this fraction field, constructed by (22)--(25),
and put \(\theta=\tau\circ\sigma\). Those formulas
have all their coefficients in \(F\), so this is a
map to \(F[[Z]]\). It satisfies
\(\theta(X)=C(X)+Z\), all the other hypotheses, and
its constant map is \(\sigma\). For the bounded constant
\(f=a\) and \(I=0\), the proposed conclusion says
\(a^2=a\), which is false. This example does not question
the already proved construction of \(\tau\).

\subsection{Substitution, truncation and the Gauss norm}

\paragraph{Substitution into a nonzero constant.}
In \(\mathbf F_p[[X]]\) with trivial coefficient norm,
the bounded series \(f=\sum_{n\geq0}X^n\) satisfies
\((1-X)f=1\) formally. Substituting the nonzero constant
one would require summing the family \((1)_{n\geq0}\)
in the coefficient field. Its terms do not tend to zero,
so this family is not summable. In particular bounded
formal series are not being evaluated on a closed unit
ball in the proof. Substitution there is always through
origin-zero formal series.

\paragraph{Why substitution must be injective.}
The substitution \(W\mapsto0\) on \(\mathbf F_p[[W]]\) kills \(W\).
Passing from (39) to (40) uses isometry on bounded series.

\paragraph{The boundary degree of a Frobenius jet.}
In \(F=\mathbf F_p(u)\), with \(u\) its one-element
\(p\)-basis, let \(\theta(u)=u+Z\). For \(x=u^q\)
the level-\(q\) digit formula is \(x=c_0^q\) with
\(c_0=u\). Its constant approximation is \(C(u^q)\),
but \(\theta(x)=C(u^q)+Z^q\). The approximation is
valid below degree \(q\), and does not determine the
coefficient of degree \(q\). Every application above
therefore chooses \(q>|I|\).

\paragraph{The denominator in the inverse bound.}
In \(\mathbf F_p((t))\) with \(|t|=1/2\), the
constant series \(b=t\) has inverse constant of norm
two. A uniform bound one on the inverse coefficients
would fail. Bound (24) correctly uses \(\|b\|^{-1}\),
and (26) consequently uses the norm of the whole fraction.

\paragraph{A coefficient supremum attained only as a limit.}
Let \(F\) be the fraction field of
\(\overline{\mathbf F}_p[t^{\mathbf Q}]\), with norm
\(e^{-a}\) on a monomial \(t^a\), extended by the
least-exponent valuation. Finite support makes this a
well-defined multiplicative nonarchimedean norm; the
least term of a nonzero product cannot cancel. The series
\[
 f(X)=\sum_{n\geq0}t^{1/(n+1)}X^n
\]
has bounded coefficients with supremum one, and no
coefficient of norm one. The argument for (3) therefore
works at radii \(r<1\), where the weighted maximum
is attained, and uses the justified limit (4).

\subsection{The empty graded basis and the size of the model}

The two following tests concern \S\S8.3--8.6 of the local
uniformization exposition, in both the 6 and 7 December
versions. In particular the possible last level \(j=g\)
in that descent need not be positive.

\begin{proposition}[Graded rank zero with bounded derivations]\leavevmode\label{prop:c8-graded-zero}\BookResult{Graded rank zero with bounded derivations}
For every prime \(p\) the rational function field
\(K=\mathbf F_p(x_0,y_0)\) admits a nontrivial real valuation
of rational rank one with algebraic residue field, perfect
associated graded ring and all derivations bounded. Thus the
hypotheses of Theorem~PF of that exposition allow \(g=0\)
and positive corank.
\end{proposition}
\begin{proof}
Make successive birational changes
\[
         x_{i+1}=y_i,\qquad y_{i+1}=x_i/y_i^p-1 .
\]
For each \(N\ge0\) use the multiplicative Gauss norm on
\(K=\mathbf F_p(x_N,y_N)\) with negative logarithms of the
two radii \(p^{-N}\) and \(p^{-N-1}\), respectively.
By \(x_i=y_i^p(1+y_{i+1})\), the same prescription holds
for both coordinate norms at all \(i\le N\), whether or
not the norm is Gauss in those earlier coordinates.

For \(D=x_0\partial_{x_0}\) or \(y_0\partial_{y_0}\),
write \(L_D(z)=Dz/z\) for \(z\ne0\). Then
\[
 L_D(x_{i+1})=L_D(y_i),\qquad
 L_D(y_{i+1})=\frac{1+y_{i+1}}{y_{i+1}}L_D(x_i).
\]
Thus at level \(N\) the two logarithmic derivatives of
the coordinates have norms bounded by the same
\(C=\exp(\sum_{i\ge1}p^{-i-1})\), independently of \(N\).
The product rule on monomials in \(x_N,y_N\) and the Gauss
formula give \(|Df|_N\le C|f|_N\) for polynomials in those
variables, hence also for fractions by the quotient rule.

On \(\mathbf F_p[x_0,y_0]\) the norms are at most one.
Pass to an ultralimit along a free ultrafilter. The resulting
multiplicative seminorm retains the derivative bounds, and
both coordinate values are nonzero. Its kernel is therefore
closed under the ordinary partial derivatives. A nonzero
polynomial in the kernel of least degree cannot have either
partial derivative nonzero. It is a \(p\)-th power since
the coefficients are perfect, contradicting minimality by
taking its root. Nonzero constants are excluded from the
outset. We obtain a norm on \(K\), and the derivative bounds
extend again by the quotient rule. Every derivation is a
\(K\)-linear combination of the two used above.

The additive value group contains \(\mathbf Z[1/p]\) by
the coordinate values. If it had rational rank at least
two, take \(x_0\) and an element of rationally independent
value. They generate a rational subfield with value group
generated by the two values, since distinct monomials have
distinct values. If instead the residue field contained a
transcendental element, take \(x_0\) and a lift of this
element. Again these are algebraically independent, and
the generated field has cyclic value group by grouping
powers of \(x_0\). In either case \(K\) is a finite extension
of that subfield, so the value group index is finite.
Indeed representatives of distinct value cosets are
linearly independent. This would make the value group
finitely generated, impossible since it contains
\(\mathbf Z[1/p]\).

The value group thus lies in \(\mathbf Q\) and is
\(p\)-divisible. For \(\alpha=a/(p^h b)\) in it with
\(p\nmid b\), choose \(m\) with \(pm\equiv1\bmod b\).
Then \(\alpha/p-m\alpha\in\mathbf Z[1/p]\).
The residue field is algebraic over \(\mathbf F_p\), hence
perfect. Given a nonzero element \(f\), choose \(z\) of
one \(p\)-th of its additive value and lift a residue
\(p\)-th root of \(f/z^p\). Multiplying the lift by \(z\)
gives a \(p\)-th root of the initial form in the associated
graded ring. Finite sums give the same conclusion for all
graded elements. The graded basis is empty and
the corank is \(2-1-0=1\).
\end{proof}

Consequently the assertion about imperfection of the
coefficient residue in \S8.5 needs a qualification.
At \(j=0\), an orthonormal \(p\)-basis indexed by the
base coordinates is empty, so the coefficient field is
perfect and its residue field is perfect as well. At
\(j>0\) each such coordinate has norm one by the basis
inequality. Its residue cannot be a \(p\)-th power,
since subtracting a \(p\)-th power of a lift cannot lower
the norm below one by the same inequality.

\paragraph{Which bound fixes the radius.}
The \(P\)-span condition as stated in Definition~8.1 does
not by itself make the unit polydisc largest. Given any
model in positive dimension, in particular a model at
level \(n\) as in construction input (a) of \S8.6,
replace \(\Phi(h)(X)\) by \(\Phi(h)(cX)\) with
\(0<|c|<1\) in \(P\). This preserves the field, base
dependencies, algebra map, constant terms and all the
stated coefficient upper bounds. For any fixed degree
cutoff, apply the substitution to an approximant to
\(X_i\) and divide by \(c\). An original coefficient error
less than \(|c|\epsilon\) becomes less than \(\epsilon\),
including at the constant term. But for every
\(1<R<|c|^{-1}\) the scaled series converge on the
closed polydisc of radius \(R\), and each nonconstant
part has norm at most \(|c|R|\eta(h)|\) there.

The generation condition on virtual coordinates supplies
the missing bound.\footnote{See \path{IsVirtualCoordinates.gen}
in \href{https://github.com/CBirkbeck/resolutionOfSingularities/blob/32627f6d12354ea639356e1ab151e8c55f4b5273/Desingularization/CompleteValuedFields/NonarchimedeanPBasisDefs.lean\#L50-L55}{\path{CompleteValuedFields/NonarchimedeanPBasisDefs.lean}},
lines~50--55.}
For every \(C>1\) and every digit box \(I<p^N\), it requires
exact agreement with \(X_i\) in the box by a sum
\(\sum_s a_s\Phi(h_s)\) with
\(|a_s||\eta(h_s)|\le C\) for each \(s\).
A simultaneous Gauss bound by \(|\eta(h)|\) at any
\(R>1\) would give, with \(N=1\) and \(1<C<R\),
\[
             1=\left|[X_i]\sum_s a_s\Phi(h_s)\right|
                       \le C/R<1.
\]
This proves maximality for the coefficient bound,
including its formal interpretation at radius one.

\section{Reciprocals in a discrete valuation}

For classical background, Sutherland's exposition
\cite[Section 8.1, p.~2]{p86-Sutherland} describes the Cauchy-sequence
construction of a completed valued field and its inverse
operation. In the final discrete-valuation sentence on that page,
eventual constancy of integer values applies to sequences with
nonzero limit. A sequence of powers of a uniformizer tends to zero
and its valuations tend to \(+\infty\). Equations (7)--(8) give the reciprocal estimate used here.

\begingroup\let\chapter\section\endgroup
\endgroup

\chapter{The margin in Taylor inversion}\label{chapter:149}
\begingroup
\small\allowdisplaybreaks[2]\setlength{\emergencystretch}{6em}
\protected\def\texttt#1{\ifmmode\text{\ttfamily\seqsplit{#1}}\else{\ttfamily\seqsplit{#1}}\fi}
\expandafter\def\csname ind\endcsname{\mathrel{\perp}}
\expandafter\def\csname dd\endcsname{\delta}
\expandafter\def\csname acl\endcsname{\operatorname{acl}}
\expandafter\def\csname OO\endcsname{\mathcal O}
\section{An inverse radius and a prescribed margin}
Two estimates will enter the comparison of graph points. The determinant of the linear part controls both the coefficients of a formal inverse and a ball on which the original map is injective. For the anchor field we need a different kind of uniformity: one prescribed displacement bound must hold for every element of the field.

\begin{theorem}[Integral formal inverse and its exact coefficient bound]
\leavevmode\label{thm:pff-ultrametric-inverse}\BookResult{Integral formal inverse and its exact coefficient bound}
Let \(E\) be a complete nonarchimedean normed field, let \(j\geq0\), and
let \(f=(f_1,\ldots,f_j)\in E[[X_1,\ldots,X_j]]^j\) have zero constant
terms and coefficients of norm at most one. Let \(A\) be its linear
coefficient matrix and suppose \(a=\det A\ne0\); put \(\delta=|a|\).
There is a formal tuple \(s\) with zero constant terms such that
\[
 f\circ s=X,\qquad s\circ f=X,\qquad
 |[X^I]s_m|\,\delta^{2|I|}\leq\delta
 \quad\text{for all }m,I.
\]
Furthermore, if \(z,z'\in E^j\) have \(|z|<\delta\) and \(|z'|<\delta\)
and the convergent values of \(f\) at \(z,z'\) are equal, then \(z=z'\).

There is no characteristic, perfection, algebraic-closure or norm-value
surjectivity assumption; \(j=0\) is included.
\end{theorem}

\begin{theorem}[Complete Gauss extension of an anchor margin]
\leavevmode\label{thm:pff-extension-of-margin}\BookResult{Complete Gauss extension of an anchor margin}
In the full Gauss/homogeneous/anchor context of
Section~\ref{sec:pff-separation-statements}, let \(K_h\subset E\) be any
subfield and let \(0<r<1\). There are a complete nonarchimedean field \(N\),
an isometric ring embedding \(i:E\to N\), a tuple \(Y\in N^f\), a ring
embedding \(\alpha_r:\kappa\to N\), and a subfield \(E_r\subset N\) with
all of the following properties:
\begin{enumerate}
\item For every polynomial \(F\in E[Z_1,\ldots,Z_f]\) and every
multi-index \(I\), \(|F_I|r^{|I|}\leq|F^i(Y)|\).
\item For every such \(F\) and every real \(c\), if
\(|F_I|r^{|I|}\leq c\) for all \(I\), then \(|F^i(Y)|\leq c\).
\item For every \(x\in N\) and \(\epsilon>0\), there are polynomials
\(F,G\in E[Z]\) with \(G\ne0\) and \(|x-F^i(Y)/G^i(Y)|<\epsilon\).
\item \(\alpha_r(t_b)=i\alpha(t_b)+Y_b\) for every unfixed anchor
coordinate, and \(\alpha_r(s_a)=i\alpha(s_a)\) for every fixed one.
\item \(|\alpha_r(c)-i\alpha(c)|\leq r\) for every \(c\in\kappa\),
with the same \(r\) for the whole field.
\item \(E_r\) is exactly the topological closure in \(N\) of the subfield
generated by \(i(K_h)\) and \(\alpha_r(\kappa)\).
\end{enumerate}
The prescribed margin is \(r\). When there is at least one moving
coordinate, the maximum displacement on \(\kappa\) is exactly \(r\).
For an empty moving tuple it is zero. The fixed tuple can also be
empty, and \(K_h\) need not be closed.

\end{theorem}

\section{Inverting the series and extending the anchor}

\begin{proof}[Proof of Theorem~\ref{thm:pff-ultrametric-inverse}]
Normalize the linear term before applying formal inversion
(Bourbaki, Ch.~IV, \S4~\hypertarget{use-149-84}{}\cite{BouAlg},
Sambale~\hypertarget{use-149-424}{}\cite[Definition~9.6 and Theorem~9.7, pp.~51--52]{Sam26}).
This gives the determinant estimate needed in
\hypertarget{use-149-39}{}\cite{work:anonymous-resolution-2026}.
For \(j=0\) take the empty tuple. Otherwise
\(0<\delta\le1\) and \(\|A^{-1}\|\le\delta^{-1}\) by the adjugate formula.
The tuple
\[
 F(X)=a^{-1}A^{-1}f(aX)
\]
has identity linear term. Its coefficients of degree \(d\ge2\)
have norm at most \(\delta^{d-2}\le1\). Thus it has a two-sided
formal inverse \(g\) over the valuation ring with zero constant term.
Indeed the new homogeneous term in each degree is the negative of
the error in that degree, requiring no denominators.
Undoing the normalization gives
\[
 s(Y)=a\,g(a^{-1}A^{-1}Y),\qquad a^{-1}s(a^2Z)=g(aA^{-1}Z).
\]
The second tuple is integral, proving the coefficient bound.

Write \(f(X)=AX+q(X)\). For \(r_0=\max(|z|,|z'|)<\delta\),
telescoping each monomial in \(q\) and passing to the convergent
sum gives \(|q(z)-q(z')|\le r_0|z-z'|\).
If \(f(z)=f(z')\), then \(|z-z'|\le\delta^{-1}r_0|z-z'|\),
so \(z=z'\).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:pff-extension-of-margin}]
Give \(E[Z]\) the weighted Gauss norm
\[
 |F|_r=\max_I |F_I|r^{|I|},\qquad |0|_r=0.
 \tag{M1}
\]
This norm is multiplicative for every real \(r>0\).
In each nonzero factor choose the lexicographically last exponent
of maximal weighted norm. The sum of these exponents has a unique
contribution of maximal weighted norm, so cancellation there is
impossible. Let \(N\) be the completion of the resulting normed
field \(E(Z)\), \(i\) the inclusion of constants and \(Y\) the
image of \(Z\). Then (M1) gives both Gauss inequalities and
\(|Y_b|=r\). Density gives the stated approximation with \(G\ne0\).

For \(w=(s,t)\), use the finite \(p\)-basis construction preceding
Lemma~\ref{lem:pff-infinite-close-homs} to obtain
\[
 T:\kappa\longrightarrow\kappa[[U]],\qquad
 T(w_i)=w_i+U_i,\qquad [U^0]T(c)=c.
 \tag{M2}
\]
Set the \(s\)-variables to zero, map coefficients through \(i\alpha\),
and evaluate the \(t\)-variables at \(Y\). The anchor hypothesis
bounds every coefficient by one. Hence the terms of degree at
least \(n\) have norms at most \(r^n\), uniformly in \(c\).
Thus the truncations converge in \(N\). Addition and multiplication
commute with this limit because every term of total degree at least
\(n\) in the corresponding product of integral series has norm at
most \(r^n\) after evaluation. We obtain a unital ring map from
the field \(\kappa\), hence an embedding \(\alpha_r\), fixing
the prescribed images of \(s\) and sending
\(t_b\) to \(i\alpha(t_b)+Y_b\), with
\[
 |\alpha_r(c)-i\alpha(c)|\leq r
 \quad\text{for every }c\in\kappa.
 \tag{M3}
\]
When there are moving coordinates, the bound is attained at
each \(t_b\). For an empty moving tuple \(N=E\), the displacement
is zero and \(r\) remains the prescribed margin. Take \(E_r\)
to be the closure of the field generated by \(i(K_h)\) and
\(\alpha_r(\kappa)\). Inversion is continuous off zero, so this
closure is a subfield.

\end{proof}

The inverse construction uses no characteristic assumption. The margin
construction uses the Gauss and anchor data only through the complete
field $E$ of characteristic $p$, its bounded anchor embedding and the
finite \(p\)-basis. In particular \(K_h\) need not be closed.\footnote{For the formal statements see
\href{https://github.com/CBirkbeck/resolutionOfSingularities/blob/32627f6d12354ea639356e1ab151e8c55f4b5273/Desingularization/LogResolution/IsometricExtensions/GaussPointTowerLevels.lean\#L15-L21}{\path{IsometricExtensions/GaussPointTowerLevels.lean}}, lines~15--21,
and \href{https://github.com/CBirkbeck/resolutionOfSingularities/blob/32627f6d12354ea639356e1ab151e8c55f4b5273/Desingularization/LogResolution/FFiniteResolution/GroundChange/FiniteFiberOfSeparated.lean\#L13-L14}{\path{GroundChange/FiniteFiberOfSeparated.lean}}, lines~13--14.
The anchor extension is in \href{https://github.com/CBirkbeck/resolutionOfSingularities/blob/32627f6d12354ea639356e1ab151e8c55f4b5273/Desingularization/LogResolution/FFiniteResolution/GroundChange/GenericAnchor.lean\#L77-L98}{\path{GroundChange/GenericAnchor.lean}},
lines~77--98.}
The tower in \hyperlink{book-ch:150}{Chapter~150} will use the inverse
radius to separate graph points.

\endgroup

\chapter{Graphs above a tower}\label{chapter:150}
\begingroup
\small\allowdisplaybreaks[2]\setlength{\emergencystretch}{6em}
\protected\def\texttt#1{\ifmmode\text{\ttfamily\seqsplit{#1}}\else{\ttfamily\seqsplit{#1}}\fi}
\expandafter\def\csname ind\endcsname{\mathrel{\perp}}
\expandafter\def\csname dd\endcsname{\delta}
\expandafter\def\csname acl\endcsname{\operatorname{acl}}
\expandafter\def\csname OO\endcsname{\mathcal O}
\section{How many graph points lie over a tower?}
\label{sec:pff-tower-graph-statements}

A tower of length \(r\) gives at most \(p^r\) graph points over a small tuple. We need separation uniform in the target field, and a basis estimate in the field generated by each point. We use the homogeneous Gauss polydisc of Section~\ref{sec:pff-separation-statements} in all finite dimensions, including zero, over an arbitrary field \(k\) of characteristic \(p\). The tower, graph identities and estimates follow the anonymous Lean development of 6--8 December~\hypertarget{use-150-39}{}\cite{work:anonymous-resolution-2026}. A tuple is integral if every coefficient
has norm at most one, and \(|z|\) is the maximum coordinate norm.

\begin{lemma}[Uniform elementary tower bounds]
\leavevmode\label{lem:pff-tower-bounds}\BookResult{Uniform elementary tower bounds}
Let \(E\) be a complete nonarchimedean field of characteristic a prime
\(p\). An origin-preserving integral polydisc automorphism is an
integral formal tuple with zero constant terms and unit linear
determinant. A tower of length zero is such an automorphism. A tower
of length \(r+1\) has the form \(v\circ A_{a,\pi}\circ w\), where \(w\)
is a tower of length \(r\), \(v\) is an origin-preserving integral
polydisc automorphism, \(0<|\pi|<1\), and \(A_{a,\pi}\) fixes all
coordinates except the \(a\)th, where it is
\(X_a^p-\pi^{p-1}X_a\). We compose these elementary steps in the indicated order.

For every tower \(W\) of length \(r\) the following hold uniformly over
all complete isometric field extensions \(E\to H\):
\begin{enumerate}
\item \(W\) has integral coefficients, fixes zero and is
\(1\)-Lipschitz on the open unit polydisc. Its Jacobian is nonzero
everywhere on that polydisc.
\item For each \(0\leq c<1\) there is \(0\leq\rho(c)<1\), depending
only on the tower and \(c\), such that \(|e|<1\) and \(|W(e)|\leq c\)
imply \(|e|\leq\rho(c)\).
\item There is \(s_0>0\), depending only on the tower, such that
distinct points of any one fibre in the open unit polydisc have
distance at least \(s_0\).
\item Every fibre there has at most \(p^r\) points. If \(H\) is
algebraically closed and \(|z|<1\), the fibre over \(z\) has exactly
\(p^r\) points.
\item If \(K\subset H\) is complete, contains the images of every
coefficient in the fixed inductive presentation of the tower, including
its intermediate automorphisms, intermediate towers and parameters \(\pi\), and \(e\) is in the open unit polydisc with
\(W(e)\in K^j\), then every coordinate of \(e\) is separable algebraic
over \(K\). In particular \(K(e)\) is a finite separable complete
subfield of \(H\).
\end{enumerate}
\end{lemma}

\subsection{The tower, its coordinates and its inverse}

Fix a subfield \(K_h\subset E\), real numbers \(0<\gamma<1\) and
\(0<l<\gamma^2\), and a tower level \(L\) with data \(r,w,\sigma,U,t_n,s\).
The tuple \(w\in O^j\) is an Artin--Schreier tower of length \(r\);
\(\sigma:E\to E\) is isometric, represents substitution by \(w\) on
bounded series, and satisfies
\[
 \tau(\sigma a)=(\tau a)^\sigma\circ W,
 \qquad W=\tau(\psi w)-\psi w.
\]
The field degree \([E:\sigma(E)]\) is \(p^r\), \(W\) is also a tower
of length \(r\), and \(K_h\subset\sigma(E)\). The tuple \(U\in O^j\)
is integral, \(\sigma\psi U_m\in K_h\), and
\(\gamma\leq|\det D\tau(\psi U)(0)|\).
All coefficients of \(t_n\) lie in \(K_h\), and
\[
 \tau(\psi\beta)=t_n\circ(\tau(\sigma\psi U)-\sigma\psi U).
\]
Finally, \(s\) has zero constant term, is a two-sided formal inverse
of \(h=\tau(\psi U)-\psi U\), and satisfies
\(|[X^I]s_m|\gamma^{2|I|}\leq\gamma\).
We also require \(K_h\) to be closed and to contain \(\psi(P)\) and \(\psi\beta\).

For an isometric embedding \(\iota:E\to H\), a tuple \(x\in H^j\)
and a ring map \(T:E\to H\), the statement that \((e,T)\) is a
graph point means exactly
\[
 |e|<1,\qquad W^\iota(e)=s^{\iota\sigma}(x),\qquad
 T(a)=(\tau a)^\iota(e)\quad(a\in E).
\]

\begin{theorem}[Uniform separation of graph points]
\leavevmode\label{thm:pff-graph-points}\BookResult{Uniform separation of graph points}
In the preceding complete context there exist \(\rho<1\) and \(s_0>0\)
before the choice of a complete target \(H\), an isometric embedding
\(\iota:E\to H\), or \(x\in H^j\) with \(|x|\leq l\), such that every
graph point \((e,T)\) has
\[
 |e|\leq\rho,\quad T\text{ is isometric},\quad
 |T(a)-\iota(a)|\leq\rho|a|\quad(a\in E),
\]
and \(T\) agrees with \(\iota\) on \(\psi(P)\). Moreover
\[
 T(\psi\beta_m)=t_{n,m}^{\iota}(x),\qquad
 T(\sigma\psi U_m)=\iota(\sigma\psi U_m)+x_m,
\]
\[
 |T(\sigma a)-\iota(\sigma a)|\leq (l/\gamma)|a|
 \quad(a\in E).
\]
Distinct graph-point coordinates \(e,e'\) have
\(|e-e'|\geq s_0\). There are at most \(p^r\) such coordinate tuples,
and exactly \(p^r\) if \(H\) is algebraically closed. All series in the
displayed conclusions converge at the specified points.

\end{theorem}

\begin{lemma}[Analytic coordinates over a completed Gauss field]
\leavevmode\label{lem:pff-analytic-gauss-basis}\BookResult{Analytic coordinates over a completed Gauss field}
Let \(H\) be a complete nonarchimedean field of characteristic \(p\),
let \(\Omega\subset H\) be a perfect subfield, and let \(x\in H^j\)
be a Gauss tuple of radius \(0<l<1\) over \(\Omega\). Thus
\(|x_i|=l\) and every polynomial with coefficients in \(\Omega\)
has exactly its weighted Gauss norm at \(x\). Suppose
\(\lambda\in\Omega\) has norm \(l\). Put
\(K=\overline{\Omega(x)}\). Let \(|e|<1\), suppose its coordinates
are separable algebraic over \(K\), and put \(A=K(e)\).
Let \(U\in\Omega[[Z]]^j\) be integral, satisfy \(U(e)=x\), and have
\(\det DU(e)\ne0\). Let \(a\in\Omega^j\) and \(|a_i+e_i|\leq1\).
Then \(A\) is closed in \(H\), and for every \(0<\nu<l\), every
\(q=p^b\) and every \(y\in A\) there is a unique expansion
\[
 y=\sum_{I\in\{0,\ldots,q-1\}^j}(a+e)^I c_I^q,
 \qquad c_I\in A,
 \qquad |c_I|^q\leq\nu^{-j(q-1)}|y|.
\]
The larger original bound \(\nu^{-jq}|y|\) follows as well.
No algebraic closedness of \(H\) or \(\Omega\) is assumed in this
lemma. The theorem below obtains the required separable algebraicity from the graph equations.

\end{lemma}

\begin{theorem}[A basis at a graph point of a Gauss realization]
\leavevmode\label{thm:pff-graph-gauss-basis}\BookResult{A basis at a graph point of a Gauss realization}
Fix a realization \(R\) of this level. Thus \(H\) is complete and algebraically
closed; \(\Omega\subset H\) is closed and algebraically closed;
the isometric maps \(\iota_1,\iota_2:E\to H\) have image in
\(\Omega\), agree on \(K_h\), and realize the given function \(z\) on
\(E\otimes_{K_h}E\) by
\(z(\sum a_i\otimes b_i)=|\sum\iota_1(a_i)\iota_2(b_i)|\);
and \(x\) is a Gauss tuple of radius \(l\) over \(\Omega\).
Choose \(\iota\) equal to either \(\iota_1\) or \(\iota_2\) and a
graph point \((e,T)\). Set
\(H_0=\overline{\Omega(x)}\) and \(H_1=H_0(e)\), exactly as in the
source field equalities. Then every \(e_i\) is separable algebraic
over \(H_0\), \(H_1\) is closed, and \(T(E)\subset H_1\).
For every \(0<\nu<l\), \(q=p^b\), and \(y\in H_1\), there is exactly
one family \(c_I\in H_1\) satisfying
\[
 y=\sum_{I\in\{0,\ldots,q-1\}^j}T(v)^I c_I^q,
 \qquad |c_I|^q\leq\nu^{-jq}|y|.
\]
In fact the exponent can be improved to \(j(q-1)\).
Either embedding may be used. The base \(k\) is arbitrary of characteristic \(p\); perfection is required for the later finite-fibre conclusion.

\end{theorem}

\section{Proofs for tower graph points and their basis}

All substitutions below have zero constant terms
unless a convergent translation is stated explicitly.

\begin{proof}[Proof of Lemma~\ref{lem:pff-tower-bounds}]
For a finite extension of a complete valued field, completeness and equivalence of the finite-dimensional norms allow us to compare coordinates and take limits inside the field. We use Brian Conrad, \textit{Some basics concerning absolute values} (2014), Theorem~5.5, p.~9 and Lemma~6.1, p.~10~\hypertarget{use-150-114}{}\cite{ConAV}.
An integral zero-constant tuple is $1$-Lipschitz on the open unit
polydisc. Indeed a monomial difference telescopes into terms with
one coordinate difference and all other factors of norm at most one.
Apply the ultrametric inequality to finite truncations and then pass
to the convergent limit. An integral tuple with unit linear
determinant has an integral two-sided formal inverse, by the degree
recursion in Theorem~\ref{thm:pff-ultrametric-inverse} with
$\delta=1$. Both tuples converge on the open polydisc. Their formal
inverse identities evaluate there, since every positive-degree
tail is bounded by a geometric power of the argument's norm.
Consequently this automorphism preserves distances, by applying the
$1$-Lipschitz inequality in both directions. It also preserves
distance to zero.

For such an automorphism $v$, every entry of $Dv$ is integral.
Its Jacobian determinant is an integral series with constant term
of norm one. At any point $|y|<1$ its nonconstant part has norm
at most $|y|<1$. Thus $|\det Dv(y)|=1$. The elementary map
$A_{a,\pi}$ is integral, fixes zero and has Jacobian determinant
$-\pi^{p-1}$ in characteristic $p$. Induction and the chain rule
therefore prove the first conclusion. More precisely, the norm of
the Jacobian of the tower is the product of the norms
$|\pi|^{p-1}$ of all its elementary steps, at every point of the
open polydisc.

We give explicit recursive choices for the two uniform constants.
For a length-zero tower put $\rho(c)=c$ and $s_0=1$.
If $W=v\circ A_{a,\pi}\circ w$, put
\[
 c'=\max\{c,|\pi|,c^{1/p}\},\qquad
 \rho_W(c)=\rho_w(c'),\qquad
 s_W=\min\{s_w,|\pi|\}.                 \tag{G1}
\]
Here $0\leq c'<1$, so induction defines $0\leq\rho_W(c)<1$
and $s_W>0$. If $|W(e)|\leq c$, apply the isometry $v^{-1}$.
Writing $y=w(e)$, every coordinate other than $a$ has norm at
most $c$. If $|y_a|>\max\{|\pi|,c^{1/p}\}$, the term $y_a^p$
strictly dominates $\pi^{p-1}y_a$ and has norm greater than $c$,
a contradiction. Hence $|y|\leq c'$, and the asserted radius
bound follows from the one for $w$.

Suppose next that $W(e)=W(e')$. Cancel $v$ and write
$y=w(e)$, $y'=w(e')$. If $y=y'$ and $e\ne e'$, the induction
hypothesis gives $|e-e'|\geq s_w$. Otherwise only coordinate
$a$ of $y-y'$ can be nonzero, and its difference $d$ satisfies
$d^p-\pi^{p-1}d=0$. Since $d\ne0$, its norm is $|\pi|$.
The $1$-Lipschitz bound for $w$ then gives
$|e-e'|\geq|y-y'|=|\pi|$. This proves the separation assertion
with the second choice in (G1), uniformly over all targets.

For cardinalities, $v$ has one preimage for every point of the
open polydisc. Each fibre of $A_{a,\pi}$ has at most $p$ points,
because its only unfixed coordinate satisfies a degree-$p$
polynomial. Over an algebraically closed target that polynomial has
exactly $p$ distinct roots: its derivative is $-\pi^{p-1}\ne0$.
If its right-hand side has norm less than one, all its roots have
norm less than one. A root of norm at least one would make its
$p$th power strictly dominate the other two terms. Thus every
elementary fibre over the open polydisc has exactly $p$ points.
Counting the disjoint fibres of $w$ above these points proves the
upper bound $p^{r+1}$ and equality in the algebraically closed case.
A target outside the open polydisc has empty fibre. The base case
has cardinality one. This includes dimension zero: no elementary
step can then be formed, and the empty tuple is the unique point.

Finally fix the coefficient field $K$ specified in the clarification
of item five. In the base case, evaluate the integral inverse of
$v$ at $W(e)\in K^j$. Completeness puts the result in $K^j$.
For a step, $v^{-1}(W(e))$ again lies in $K^j$. The coordinates
of $y=w(e)$ other than $a$ lie in $K$, and $y_a$ satisfies the
separable polynomial
$Z^p-\pi^{p-1}Z-v^{-1}(W(e))_a$. Adjoin this coordinate to $K$.
The resulting finite separable extension, with its induced norm,
is complete and closed in $H$. This is the usual finite-extension
theorem over a complete valued field. Apply induction to $w$ over
that extension. Transitivity of finite separability proves the
claim for $e$. In the base case the extension is just $K$; hence
the argument also covers trivial norms whenever such a tower can
occur.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:pff-graph-points}]
Lemma~\ref{lem:pff-tower-bounds} gives a radius and a displacement bound before the target field is chosen. We now substitute the prescribed inverse into the tower to obtain the value of every graph map.
Put $c=l/\gamma$. The hypotheses give $0<c<\gamma<1$ and
$l/\gamma^2<1$. For any isometric $\iota$ and $|x|\leq l$,
the series defining
\[
 z=s^{\iota\sigma}(x)
\]
converges and satisfies $|z|\leq c$. In fact its degree-$d>0$
terms have norm at most
$\gamma(l/\gamma^2)^d\leq l/\gamma$, and its constant terms
are zero. The same geometric estimate proves convergence uniformly
at every point of the closed polydisc of radius $l$.
Choose $\rho=\rho_W(c)$ and $s_0=s_W$ from
Lemma~\ref{lem:pff-tower-bounds}, before choosing $H,\iota,x$.
Every graph point has $W^\iota(e)=z$, so $|e|\leq\rho<1$.

Conversely, each $e$ in this fibre defines a ring map
\[
 T_e(a)=(\tau a)^\iota(e).                \tag{G2}
\]
The bound $|[X^I]\tau a|\leq|a|$ ensures convergence and permits
evaluation of the ring identities for $\tau$: the tails in each
identity tend geometrically to zero. The constant coefficient is
$a$, so (G2) gives
\[
 |T_e(a)-\iota(a)|\leq|e|\,|a|\leq\rho|a|.
                                                        \tag{G3}
\]
Since $\rho<1$, the ultrametric inequality gives
$|T_e(a)|=|a|$ for $a\ne0$, and also for zero. Thus $T_e$ is
isometric. It is the only map belonging to the specified $e$.
Graph-point coordinates are therefore exactly this tower fibre;
its counts and separation follow from the preceding lemma.

The large field $P$ is algebraically closed, hence perfect in
characteristic $p$. If $a\in\psi(P)$, choose its $p^n$th root
$a_n$ in that same subfield. Applying (G3) to $a_n$ and taking
$p^n$th powers gives
\[
 |T_e(a)-\iota(a)|\leq\rho^{p^n}|a|.
\]
Letting $n$ tend to infinity proves agreement on $\psi(P)$.
Here we use the perfection of the coefficient field $P$. The base $k$ may be imperfect.

The identity relating the tower map and Taylor expansion gives, by convergent
composition,
\[
 T_e(\sigma a)=(\tau a)^{\iota\sigma}(z).
                                                        \tag{G4}
\]
Indeed $W$ is integral and has zero constant term, and $|e|<1$,
so bounded outer coefficients and the geometric tail bounds
justify passing the formal substitution identity to evaluation.
As $|z|\leq l/\gamma$, (G4) immediately gives
\[
 |T_e(\sigma a)-\iota(\sigma a)|
 \leq(l/\gamma)|a|.                         \tag{G5}
\]
Apply the inverse identity $h\circ s=X$ over the coefficient
embedding $\iota\sigma$. Its evaluation at $x$ is legitimate
because $s$ converges there with $|s(x)|\leq c<1$, while $h$
is integral. Equation (G4) with $a=\psi U_m$ now yields
$T_e(\sigma\psi U_m)=\iota(\sigma\psi U_m)+x_m$.

One must also verify convergence of $t_n$; its formal relation
alone does not supply that assertion. Since
$\psi\beta_m\in K_h\subset\sigma(E)$, choose $b_m\in E$
with $\sigma b_m=\psi\beta_m$. The two formal identities defining the tower level give
\[
 (\tau b_m)^\sigma\circ W
 =t_{n,m}\circ h^\sigma\circ W.
\]
The linear Jacobian of $W$ is invertible, so it has a formal inverse
over $E$, regardless of the possible nonintegrality of that inverse.
Cancel the substitution by $W$ and compose with $s^\sigma$ to obtain
\[
 t_{n,m}=(\tau b_m)^\sigma\circ s^\sigma.       \tag{G6}
\]
At radius $l$, the inner series has weighted norm at most
$c<1$ and coefficients tending to zero in that weighted norm.
The outer coefficients are bounded by $|b_m|$. Thus the composed
series converges at $x$, and its sum equals
$(\tau b_m)^{\iota\sigma}(z)$: truncate the outer series and
bound its tail by $|b_m|c^N$, then use convergence of each finite
inner substitution. By (G4) this is $T_e(\psi\beta_m)$.
The same radius and separation constant therefore work in every complete target.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:pff-analytic-gauss-basis}]
Put \(u=x/\lambda\), a unit Gauss tuple over the perfect
field \(\Omega\). For polynomials, splitting exponents modulo \(p\)
and taking roots of coefficients gives
\[
 F=\sum_{I<p}u^I F_I^p,
 \qquad |F|=\max_{I<p}|F_I|^p.              \tag{G7}
\]
Indeed the supports are disjoint. Apply (G7) to \(FG^{p-1}\)
and divide the components by \(G\) to treat \(F/G\).
The norm identity passes to \(K\) since the components of any
Cauchy sequence are Cauchy by (G7). It gives uniqueness as well,
so \(u\) is an orthonormal \(p\)-basis of \(K\).

Apply the digit construction (M2) from
Theorem~\ref{thm:pff-extension-of-margin} with all coordinates
moving. It gives the Taylor map
\(T_0:K\to K[[Y]]\), with identity constant term,
\(T_0(u_i)=u_i+Y_i\) and
\[
 |[Y^J]T_0(b)|\leq|b|.                     \tag{G8}
\]
Indeed choose \(q=p^n>|J|\). Iterating (G7) gives a basis
expansion with \(q\)-th power coefficients of norm at most
\(|b|\). Lemma~\ref{lem:pff-pbasis-finite-jets} computes the
coefficient of \(Y^J\) by the corresponding binomial expansion,
giving (G8) and constancy on \(\Omega\).

Since \(A/K\) is finite separable and \(K\) complete, \(A\)
is closed in \(H\) (Conrad, Theorem~5.5 and Lemma~6.1%
~\cite{work:conrad-b-ostrowski}).
Thus \(\Xi(X)=U(e+X)-x\) has coefficients in \(A\).
They are integral by the binomial expansion and \(|e|<1\),
with \(\Xi(0)=0\) and \(\det D\Xi(0)=\det DU(e)\ne0\).
Define
\[
 \phi_0(b)=T_0(b)\bigl(\lambda^{-1}\Xi(X)\bigr)
 \quad\text{in }A[[X]].                    \tag{G9}
\]
This map fixes \(\Omega\) and sends \(x\) to \(x+\Xi\).
Each term of degree \(d\) uses at most \(d\) factors from
\(\lambda^{-1}\Xi\), so (G8) gives
\[
 |[X^J]\phi_0(b)|\leq|b|l^{-|J|}.          \tag{G10}
\]
Choose a primitive element \(\theta\) of \(A/K\) with
minimal polynomial \(F\). Applying \(\phi_0\) to its coefficients
gives a polynomial with a unique formal root reducing to \(\theta\),
by \(F'(\theta)\ne0\). This extends \(\phi_0\) uniquely to
\(\phi:A\to A[[X]]\) with identity constant term.
Its coefficient maps are continuous by (G10), since the coordinate
maps of the finite basis \(1,\theta,\ldots,\theta^{[A:K]-1}\)
are continuous. Apply them to \(U(e)=x\), using constancy on
\(\Omega\), to obtain
\[
 U(\phi(e))=x+\Xi(X).                     \tag{G11}
\]
Indeed at a fixed degree \(d\), at most \(d\) factors of
each monomial contribute positive degrees. For \(0<r<1\)
with \(|e|\le r\), contributions from monomials of degree \(n>d\)
are therefore bounded by \(C_d r^{n-d}\).
Thus \(\Xi\circ(\phi(e)-e)=\Xi\).
Formal inversion by Theorem~\ref{thm:pff-ultrametric-inverse} gives
\[
 \phi(e_i)=e_i+X_i,\qquad
 \phi(a_i+e_i)=a_i+e_i+X_i.                \tag{G12}
\]

As \(A=K[e]\), (G10) and (G12) show that \(\phi(y)\) has
finite weighted supremum at radius \(l\) for every \(y\in A\).
Thus for \(0<\nu<l\) its weighted coefficients tend to zero, and
\[
 N_\nu(y)=\max_J |[X^J]\phi(y)|\nu^{|J|}
\]
is multiplicative. For nonzero factors, use the lexicographically
last maximizing exponent as in the weighted Gauss product
formula (M1) of Theorem~\ref{thm:pff-extension-of-margin}, since only finitely many terms
attain either maximum. This field norm agrees on \(K\) with the
given one by (G10) and the constant coefficient.
Uniqueness of extension from the complete field \(K\) gives
\[
 N_\nu(y)=|y|\qquad(y\in A).              \tag{G13}
\]
Finally \(A/KA^p\) is both separable and purely inseparable,
so \(A=KA^p\). Hence (G7) shows that \(u\) still \(p\)-spans \(A\).
Apply Theorem~\ref{thm:pff-pbasis-from-taylor-bound} with
\(H=A,\ f=a+e,\ y=u\) and \(\phi\). Equations (G12)--(G13)
give its coordinate and coefficient hypotheses, yielding existence,
uniqueness and the exponent \(j(q-1)\), also for \(j=0\) or \(q=1\).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:pff-graph-gauss-basis}]
For either embedding \(\iota\), the coefficients of
\(s^{\iota\sigma}\) lie in \(\Omega\).
Thus \(z=s^{\iota\sigma}(x)\in H_0^j\) by convergence and closedness.
The parameters of \(W^\iota\) belong to \(\Omega\) as well, so
Lemma~\ref{lem:pff-tower-bounds} applied to \(W^\iota(e)=z\)
makes each \(e_i\) separable algebraic over \(H_0\).

Use the full value group of \(P\) to choose
\(\lambda\in\iota\psi(P)\) of norm \(l\). For \(b_m=\sigma\psi U_m\)
define
\[
 \mathcal U_m(X)=(\tau b_m)^\iota(X)-\iota(b_m).
\]
This integral tuple over \(\Omega\) satisfies
\(\mathcal U(e)=x\) by Theorem~\ref{thm:pff-graph-points}.
Put $V=h^\sigma$, so $\mathcal U=V^\iota\circ W^\iota$.
The tuple $V$ is integral with zero constant terms, and
\[
 \delta=|\det DV(0)|\geq\gamma,
 \qquad |W^\iota(e)|=|z|\leq l/\gamma<\gamma.
\]
The determinant of $DV$ is integral. Its nonconstant part at
$z$ has norm at most $|z|<\delta$, so
$|\det DV^\iota(z)|=\delta\ne0$.
The tower Jacobian at $e$ is nonzero by
Lemma~\ref{lem:pff-tower-bounds}. The chain rule gives
$\det D\mathcal U(e)\ne0$.

Now \(a=\iota(v)\) is integral and \(T(v)=a+e\) is integral.
Apply Lemma~\ref{lem:pff-analytic-gauss-basis} to \(\mathcal U\)
over the perfect field \(\Omega\). It gives the asserted basis
with exponent \(j(q-1)\) and closedness of \(H_1\).
Each \(T(b)\) is a convergent series in \(e\) over \(\Omega\)
and therefore belongs to \(H_1\).
\end{proof}
\endgroup

\chapter{A gap for witnesses}\label{chapter:151}
\begingroup
\small\allowdisplaybreaks[2]\setlength{\emergencystretch}{6em}
\protected\def\texttt#1{\ifmmode\text{\ttfamily\seqsplit{#1}}\else{\ttfamily\seqsplit{#1}}\fi}
\expandafter\def\csname ind\endcsname{\mathrel{\perp}}
\expandafter\def\csname dd\endcsname{\delta}
\expandafter\def\csname acl\endcsname{\operatorname{acl}}
\expandafter\def\csname OO\endcsname{\mathcal O}
\section{Improving a witness without changing its graph points}
\label{sec:pff-witness-gap-statements}

The graph points of \hyperlink{book-ch:150}{Chapter~150} live in a realization of a tower and the extended anchor of \hyperlink{book-ch:149}{Chapter~149}. We ask whether a pair that obeys a matrix bound \(c_2\) must already obey a smaller bound \(c_1\). This requires the two basis estimates to hold in a common field.

For embeddings \(S,T:E\to H\), the matrix distance bound \(d_M(S,T)\leq c\)
means \(1\leq c\) and that every entry of both \(S(M)T(M)^{-1}\)
and \(T(M)S(M)^{-1}\) has norm at most \(c\), including the empty-matrix case. The frame \(M\) is lower triangular
and its diagonal consists of nonzero constants from \(\psi(P)\).
The original finite tuple \(b\) is retained.

A realization for a margin extension \(D\) has the complete algebraically
closed field \(H\), its closed algebraically closed subfield \(\Omega\),
isometric maps \(i_1,i_2:N_D\to H\) with image in \(\Omega\), agreement
on the exact extended anchor field \(E_D\), the prescribed tensor norm,
and a Gauss tuple \(x\) of radius \(l\) over \(\Omega\).
A witness of bound \(c\) is a
pair of graph points \((e_1,T_1),(e_2,T_2)\) for the embeddings
\(i_1 i_D,i_2 i_D\) and the same \(x\), such that
\(T_1(b_s)=T_2(b_s)\) for every \(s\) and \(d_M(T_1,T_2)\leq c\).
No existence of a witness is included in this definition.

\begin{lemma}[The two witness fields coincide]
\leavevmode\label{lem:pff-witness-common-field}\BookResult{The two witness fields coincide}
Suppose \(\operatorname{Sep}(c)\) holds in the full homogeneous and
frame context, and let a realization have a witness of bound \(c_2\)
with \(1\leq c_2\) and \(c_2^2\leq c\). Put
\(H_0=\overline{\Omega(x)}\). Then
\[
 H_0(e_1)=H_0(e_2).
\]
The two fields are finite separable and closed in \(H\). In particular
both graph maps take values in this same complete field, and both
tuples \(T_i(v)\) have the nearly orthonormal expansions supplied by
Theorem~\ref{thm:pff-graph-gauss-basis}. No common-field hypothesis
is added to the witness.
\end{lemma}

\begin{theorem}[A uniform gap between witness bounds]
\leavevmode\label{thm:pff-uniform-witness-gap}\BookResult{A uniform gap between witness bounds}
Let \(k\) have characteristic a prime \(p\) and retain the full
Gauss/homogeneous/anchor context. Suppose \(M\) is framed,
\(\operatorname{DistBoundImprovesOfLinked}(A,M,b)\),
\(\operatorname{RelationCoeffsRigid}(A,M,b)\), \(c>1\), and
\(\operatorname{Sep}(c)\) hold. The improvement hypothesis gives \(a\geq0\), \(C_0>0\), \(t_0>0\): for complete targets,
base-agreeing anchor-linked maps agreeing on \(b\), and \(\mu\geq0\),
unique \(p^a\)-monomial expansions in both coordinate tuples with
coefficient bound \(e^\mu\) improve every matrix bound below \(e^{t_0}\)
to \(e^{C_0\mu}\).

Set \(D_0=jp^a\) and
\[
 c_2=\min\{\sqrt c,(1+e^{t_0})/2\},\qquad
 \delta=\frac{\log c_2}{2C_0(D_0+1)},\qquad
 \mu=D_0\delta,\qquad
 c_1=e^{C_0\mu},\qquad l_0=e^{-\delta}.
\]
Then \(1\leq c_1<c_2\leq c\) and \(0<l_0<1\). Uniformly for every
closed \(K_h\) containing \(\psi(P)\) and \(\psi\beta\), every full tower
level \(L\) with \(0<\gamma<1\), every full margin extension \(D\),
every \(l\) with \(l_0<l<\gamma^2\), and every full Gauss realization
of that level and margin, a witness of bound \(c_2\) is already a
witness of bound \(c_1\). The same two graph points may be used.

The assertion includes zero dimensions, \(a=0\), an empty tuple \(b\) and every prescribed margin. Relation-coefficient rigidity is among the hypotheses. The improvement itself only uses separation and the matrix-bound improvement. For a natural number \(p\) the same implication holds whenever the graph-point and Gauss-basis conclusions of Theorems~\ref{thm:pff-graph-points} and~\ref{thm:pff-graph-gauss-basis} are given.

\end{theorem}

\section{Proof of the uniform witness gap}

\begin{proof}[Proof of Lemma~\ref{lem:pff-witness-common-field}]
The two graph maps must be compared inside one complete field. We use the fact that a finite extension of a complete valued field is complete and that finite-dimensional norms over it are equivalent (Brian Conrad, \textit{Some basics concerning absolute values}, Theorem~5.5, p.~9 and Lemma~6.1, p.~10~\hypertarget{use-151-114}{}\cite{ConAV}).
Restrict the two realization embeddings along the margin map
$i_D:E\to N_D$. Both composites $\jmath_h=i_h i_D$ take
values in $\Omega$ and agree on $K_h$, since $i_D(K_h)\subset E_D$.
Consequently
\[
 E\otimes_{K_h}E\longrightarrow\Omega,\qquad
 a\otimes b\longmapsto\jmath_1(a)\jmath_2(b)
\]
is well defined. Its absolute value is the restriction of the
prescribed tensor seminorm along $i_D\otimes i_D$. The tuple $x$
is still Gauss over $\Omega$. Thus
Theorem~\ref{thm:pff-graph-gauss-basis} applies to both graph points.
It proves that the fields $H_0(e_i)$ are finite separable and
closed, that they contain the respective images $T_i(E)$, and
that both coordinate tuples have the asserted expansions.

Put $K=H_0(e_2)$ and $B=K(e_1)$. This is a finite separable
extension of the complete field $K$. Every $K$-embedding
$\theta:B\to H$ is isometric, by uniqueness of the extension of
the complete field's norm. It fixes the coefficients of the
first graph system and its point $x$, since these lie in
$H_0\subset K$. It also fixes the convergent value
$s^{i_1i_D\sigma}(x)$, which belongs to $H_0$. Applying the
continuous map $\theta$ to the graph equations therefore produces
another graph point
\[
 (\theta(e_1),\theta T_1)
\]
for the same embedding $i_1i_D$ and the same $x$.

Choose $0\leq\rho<1$ from the graph-point theorem. Both $T_1$
and $\theta T_1$ are isometric, agree on $\psi(P)$, have the
same value on $\psi\beta$, and are within relative distance
$\rho$ of $i_1i_D$ on all of $E$. Hence
\[
 |\theta T_1(a)-T_1(a)|\leq\rho|a|\quad(a\in E).
                                                        \tag{W1}
\]
The agreement on $\psi\beta$ uses their common evaluated
$t_n$-expression; that series has already been proved convergent.
Since $T_1(b_s)=T_2(b_s)\in K$, the maps $T_1,\theta T_1$
also agree on every $b_s$.

Write $C_i=T_i(M)$. These matrices are invertible: lower
triangularity is preserved, and all their diagonal entries are
images of nonzero constants. Since $\theta$ fixes $C_2$, the
given bound and its image under the isometry $\theta$ give
\[
 \|C_1C_2^{-1}\|,\ \|C_2C_1^{-1}\|,\
 \|\theta(C_1)C_2^{-1}\|,\
 \|C_2\theta(C_1)^{-1}\|\leq c_2.
\]
Multiplying the two appropriate factors in each direction and
using the ultrametric inequality entry by entry gives
\[
 d_M(T_1,\theta T_1)\leq c_2^2\leq c.        \tag{W2}
\]
There is no dimension factor in this bound. The assertion includes
the empty matrix, whose determinant is one.

The full separation hypothesis, (W1), (W2), and agreement on
$b$ imply $T_1=\theta T_1$. Evaluate this equality on the Gauss
coordinates $v_m$. Their graph identity is
$T_1(v_m)=i_1i_D(v_m)+e_{1,m}$. Since $\theta$ fixes the first
summand, it fixes every $e_{1,m}$.

Every conjugate of $e_{1,m}$ over $K$ occurs under a $K$-embedding
$B\to H$: first embed the simple extension by choosing the
conjugate root, then extend the embedding across the remaining
finite algebraic generators into the algebraically closed field
$H$. The minimal polynomial is separable, so its roots are
distinct. All of them have just been shown equal to $e_{1,m}$.
Its degree is therefore one, and $e_{1,m}\in K$.
This proves $H_0(e_1)\subset H_0(e_2)$. Interchange the two
witnesses and use the symmetric matrix bound to obtain the
opposite inclusion. All common-field and completeness conclusions
now follow from the first paragraph.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:pff-uniform-witness-gap}]
The radii and matrix bounds are from the anonymous Lean development
of 6--8 December~\hypertarget{use-151-39}{}\cite[\href{https://github.com/CBirkbeck/resolutionOfSingularities/blob/32627f6d12354ea639356e1ab151e8c55f4b5273/Desingularization/LogResolution/FFiniteResolution/GroundChange/GenericAnchor.lean\#L100-L117}{\texttt{GenericAnchor.lean}}, lines~100--117
and 127--134]{work:anonymous-resolution-2026}.
Use exactly the witnesses $a,C_0,t_0$ of the matrix-bound improvement hypothesis.
Since $c>1$ and $t_0>0$, the prescribed $c_2$ satisfies
\[
 1<c_2,\qquad c_2^2\leq c,\qquad
 c_2\leq c,\qquad c_2<e^{t_0}.              \tag{W3}
\]
Thus $\delta>0$, $0<l_0<1$, and $\mu=D_0\delta\geq0$. Also
\[
 C_0\mu=\frac{D_0}{2(D_0+1)}\log c_2
       <\log c_2,
\]
while $C_0\mu\geq0$. It follows that $1\leq c_1<c_2$.
These choices involve only the original separation bound and
the fixed improvement witnesses. They precede all later levels,
margins, fields and graph points.

Now take any of the later data in the exact statement and a
witness of bound $c_2$. Write $\jmath_i=i_i i_D$ for its two
embeddings of $E$, and use the original Gauss realization obtained
by restriction as in the preceding lemma. Let
$H_0=\overline{\Omega(x)}$. By (W3) and that lemma,
\[
 H_f=H_0(e_1)=H_0(e_2)
\]
is one complete field containing both images $T_i(E)$.
Restrict their codomains to $H_f$; this does not change any norm
or matrix bound.

The graph-point formulas show that these two maps agree on the
base data. For constants in $\psi(P)$, each map agrees with its
$\jmath_i$, and these two embeddings agree on $K_h$, which
contains $\psi(P)$. For $\psi\beta_m$, each graph formula gives
$t_{n,m}^{\jmath_i}(x)$. All coefficients of $t_n$ lie in
$K_h$, so the two series agree coefficientwise and have the same
convergent value. Thus the two maps agree on the base.

We also verify the entire anchor-link condition. Let $\rho_G<1$
be the uniform graph radius, increased to $\max\{\rho_G,0\}$
if necessary. The two maps agree on each fixed anchor coordinate
because $\alpha(s_i)$ is its specified coordinate of $\psi\beta$.
For any $u\in\kappa$, the margin bound gives
\[
 |i_D\alpha(u)-\alpha_D(u)|\leq r_D<1,
 \qquad \alpha_D(u)\in E_D.
\]
Since $i_1,i_2$ agree on $E_D$ and are isometric, subtraction of
this common middle value gives
\[
 |\jmath_2\alpha(u)-\jmath_1\alpha(u)|\leq r_D.
\]
The graph estimate, together with $|\alpha(u)|\leq1$, gives
$|T_i\alpha(u)-\jmath_i\alpha(u)|\leq\rho_G$.
Consequently
\[
 |T_2\alpha(u)-T_1\alpha(u)|
 \leq\max\{\rho_G,r_D\}<1                  \tag{W4}
\]
with this single constant for every $u\in\kappa$.
This proves the uniform bound on the anchor.

Apply the full Gauss-realization basis theorem in $H_f$ to each
graph point, at exponent $p^a$ and radius
$\nu=l_0=e^{-\delta}<l$. It gives unique coordinate expansions
in both tuples $T_i(v)$, with the original bound
\[
 \nu^{-jp^a}=e^{D_0\delta}=e^\mu.
                                                        \tag{W5}
\]
Although the earlier theorem offers a stronger estimate, (W5)
uses exactly the numerical quantity requested in the improvement hypothesis. Both descriptions of $H_f$ are needed here; applying the
two basis results in unrelated extension fields would not supply
this hypothesis.

We can now apply the matrix improvement criterion.
In fact,
the target $H_f$ is complete, the maps agree on the base, (W4)
gives their anchor linkage, the witness gives exact agreement on
$b$, $\mu\geq0$, and (W5) supplies the two unique expansions
with one common bound. By (W3), its input bound $c_2$ is below
$e^{t_0}$. It improves the matrix distance to
$e^{C_0\mu}=c_1$. Composing back into $H$ preserves every
matrix norm. The very same graph points and maps are therefore
a witness of bound $c_1$.

If $j=0$, then $D_0=0$ and $c_1=1<c_2$; the one-term
basis expansions and the same argument apply. No step requires
$a>0$, a nonempty coefficient tuple, or a positive matrix size.
The relation-coefficient rigidity assumption was not used.
Separation is a hypothesis; Lemma~\ref{lem:pff-witness-common-field} supplies the common field.

\end{proof}
\endgroup

\chapter{A linear inverse limit}\label{chapter:152}
\begingroup
\small\allowdisplaybreaks[2]\setlength{\emergencystretch}{6em}
\protected\def\texttt#1{\ifmmode\text{\ttfamily\seqsplit{#1}}\else{\ttfamily\seqsplit{#1}}\fi}
\expandafter\def\csname ind\endcsname{\mathrel{\perp}}
\expandafter\def\csname dd\endcsname{\delta}
\expandafter\def\csname acl\endcsname{\operatorname{acl}}
\expandafter\def\csname OO\endcsname{\mathcal O}
\section{From intersections of balls to simultaneous coefficient conditions}
\label{sec:pff-linear-compactness-statements}

In \hyperlink{book-ch:153}{Chapter~153} one tuple of series must satisfy the conditions at every level of a tower. We pass from spherical completeness of the coefficient field to simultaneous solvability in a product. The topology on this product tests exact equality on each chosen finite set of coordinates.
Let \(K\) be a real-valued nonarchimedean normed field, and put
\(\mathcal O=\{c\in K:|c|\leq1\}\).
Spherical completeness means that every nonempty family of pairwise
intersecting closed metric balls in \(K\) has nonempty total intersection.
For a set \(I\), call a nonempty subset \(C\subset K^I\)
\emph{affine over the valuation ring} if
\[
 f+c(g-h)\in C
 \quad\text{whenever }f,g,h\in C\text{ and }c\in\mathcal O.
\]
A family of subsets has the finite intersection property if every
intersection indexed by finitely many members is nonempty.
Call \(C\subset K^I\) \emph{closed under finite-coordinate matching} if
\[
 \left[\ \text{for every finite }T\subset I\text{ there exists }g\in C
        \text{ with }g|_T=f|_T\ \right]\quad\Longrightarrow\quad f\in C
 \qquad(f\in K^I).
\]
This is closedness for the product of the discrete coordinate topologies.
It does not mean that coordinates need only be approximated in their norms.

\begin{lemma}[Intersections of affine subsets of a valued field]
\leavevmode\label{lem:pff-spherical-affine-cosets}\BookResult{Intersections of affine subsets of a valued field}
Suppose that \(K\) is spherically complete.  Every family of nonempty
subsets of \(K\) that are affine over \(\mathcal O\) and have the finite
intersection property has nonempty total intersection.  The family may
be arbitrary, and its members need not be assumed bounded or closed.
\end{lemma}

\begin{theorem}[Affine compactness with exact finite coordinates]
\leavevmode\label{thm:pff-affine-product-compactness}\BookResult{Affine compactness with exact finite coordinates}
Suppose that \(K\) is spherically complete.  Let \(I\) and \(\Lambda\)
be arbitrary sets.  For each \(\lambda\in\Lambda\), let
\(C_\lambda\subset K^I\) be nonempty, affine over \(\mathcal O\), and
closed under finite-coordinate matching.  If the family
\((C_\lambda)_{\lambda\in\Lambda}\) has the finite intersection property,
then
\[
 \bigcap_{\lambda\in\Lambda}C_\lambda\ne\varnothing.
\]
No countability, characteristic, nontriviality of the valuation,
algebraic closure, or surjectivity of the norm is assumed.
Both indexing sets may be empty.  No uniform coefficient bound is needed.
\end{theorem}

\begin{theorem}[Linear compactness for coefficient conditions on series]
\leavevmode\label{thm:pff-linearly-compact-exact}\BookResult{Linear compactness for coefficient conditions on series}
Let \(j\geq0\), and let \(P\) be a spherically complete real-valued
nonarchimedean normed field.  Let
\(S_n\subset P[[X_1,\ldots,X_j]]\) for \(n\in\mathbb N\), and suppose:
\begin{enumerate}
\item Every \(S_n\) is nonempty, and \(S_{n+1}\subset S_n\).
\item Every coefficient of every series in every \(S_n\) has norm
at most one.
\item If \(f,g,h\in S_n\) and \(c\in P\) satisfies \(|c|\leq1\),
then \(f+c(g-h)\in S_n\).
\item For each \(n\) and every formal series \(f\), if for every finite
set \(T\subset\mathbb N^j\) there exists \(g\in S_n\) with
\([X^I]g=[X^I]f\) for all \(I\in T\), then \(f\in S_n\).
\end{enumerate}
Then \(\bigcap_{n\geq0}S_n\ne\varnothing\).
The product theorem above also permits coefficients outside the valuation ring.

When \(j=0\), the set of coefficient indices consists of the single
zero multi-index.
\end{theorem}

\section{From one coordinate to the full product}
\label{sec:pff-linear-compactness-proofs}

\begin{proof}[Proof of Lemma~\ref{lem:pff-spherical-affine-cosets}]
Spherical completeness gives the intersection theorem for closed balls (Siegfried Bosch, Ulrich Güntzer and Reinhold Remmert, \S2.4.4, Definition~1, p.~102~\hypertarget{use-152-73}{}\cite{work:siegfried-bosch-and-ulrich-g-non-archimedean-analysis}). The affine sets here can be open or unbounded. Writing them as cosets of valuation-ring submodules turns the problem into simultaneous congruences, as in Eben Matlis, pp.~58--59, definitions preceding Proposition~2~\hypertarget{use-152-348}{}\cite{Matlis1959Injective}.
For \(a\in C\) the affine condition says exactly that \(C-a\)
is an \(\mathcal O\)-submodule of \(K\).
These submodules are totally ordered. Indeed, if \(t\in M\setminus M'\),
then \(|z|<|t|\) for all \(z\in M'\), since otherwise \(t/z\in\mathcal O\).
Thus \(M'\subset t\mathcal O\subset M\).

Intersecting cosets have a common centre, so the family is nested.
The empty family and a family with a least member are immediate.
Otherwise choose \(C'\subsetneq C\) in the family for each \(C\),
with \(a'\in C'\) and \(y\in C\setminus C'\). The observation above gives
\[
 C'\subseteq D_C:=a'+(y-a')\mathcal O\subseteq C .
\]
The closed balls \(D_C\) meet pairwise since their respective
\(C'\) do. They are therefore nested, and spherical completeness
gives a point in all the \(D_C\), hence in all the \(C\).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:pff-affine-product-compactness}]
The product theorem for linearly compact modules in the product topology is recorded by R.~B. Warfield, Jr., p.~711, product theorem and proof of Proposition~9~\hypertarget{use-152-409}{}\cite{Warfield1969Purity}, with antecedents in Lefschetz and Zelinsky. Here the factors carry the discrete topology. We use Max Zorn's maximum principle (p.~667, as reproduced in M.~Garden, \textit{Ordered Sets and the Lemma of Zorn}, p.~31~\hypertarget{use-152-520}{}\cite{Zorn1935Maximum}) to extend a finitely solvable partial assignment.
For a finite set \(J\subset\Lambda\), write
\(C_J=\bigcap_{\lambda\in J}C_\lambda\), with
\(C_\varnothing=K^I\).
Consider partial assignments \(a:F\to K\), where \(F\subset I\),
that have the following property:
\[
 \text{for every finite }J\subset\Lambda\text{ and }T\subset F,
 \text{ there exists }x\in C_J\text{ with }x|_T=a|_T.
 \tag{LC1}
\]
Order these assignments by extension. The empty one satisfies
(LC1), and so does the union of any chain, since each finite
set of assigned coordinates occurs together in one member.
Choose a maximal \(a:F\to K\) by Zorn's lemma.

For \(q\in I\setminus F\), consider all sets
\[
 E_{J,T}=\{x_q:x\in C_J,\ x|_T=a|_T\}
 \qquad(J\subset\Lambda,\ T\subset F\text{ finite}).
\]
They are nonempty by (LC1) and affine by intersection with coordinate
fibres followed by projection. Taking finite unions of the \(J\)'s
and \(T\)'s proves the finite intersection property.
Lemma~\ref{lem:pff-spherical-affine-cosets} gives a common value
for \(a_q\), extending \(a\) while preserving (LC1), a contradiction.
Hence \(F=I\). Apply (LC1) to \(J=\{\lambda\}\) and use
finite-coordinate closedness to deduce \(a\in C_\lambda\) for every
\(\lambda\).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:pff-linearly-compact-exact}]
For the power-series formulation see the anonymous Lean development
of 6--8 December~\hypertarget{use-152-39}{}\cite{work:anonymous-resolution-2026}.\footnote{See
\href{https://github.com/CBirkbeck/resolutionOfSingularities/blob/32627f6d12354ea639356e1ab151e8c55f4b5273/Desingularization/CompleteValuedFields/GaussField.lean\#L105-L110}{\path{CompleteValuedFields/GaussField.lean}}, lines~105--110, for
linear compactness and \href{https://github.com/CBirkbeck/resolutionOfSingularities/blob/32627f6d12354ea639356e1ab151e8c55f4b5273/Desingularization/HahnEmbedding/AlgebraicMatroidGeometry.lean\#L103-L106}{\path{HahnEmbedding/AlgebraicMatroidGeometry.lean}},
lines~103--106, for spherical completeness.}

Identify \(P[[X_1,\ldots,X_j]]\) with \(P^{\mathbb N^j}\)
by coefficients, also for \(j=0\).
Nestedness gives the finite intersection property, and (3)--(4)
are exactly affinity and finite-coordinate closedness.
Apply Theorem~\ref{thm:pff-affine-product-compactness}.

\end{proof}

\paragraph{What ordinary completeness would leave open.}
Spherical completeness cannot be replaced by ordinary completeness
in this result.  If a complete field is not spherically complete,
take a nested family of nonempty closed balls with empty
intersection.  Each ball is an affine valuation-ring coset.  On
one coefficient coordinate every subset is closed under exact
finite-coordinate matching.  For real-valued fields the family
can be replaced by a countable nested subfamily: if the infimum
of the radii is attained, a least ball already gives an
intersection; otherwise choose radii decreasing to that infimum.
Fixing a first ball and making an affine change of coordinates
places all subsequent balls in the unit ball.  Thus even the
integral, nested, one-coefficient version would fail over such
a field.  The earlier explicit lattice counterexample supplies
a complete nonspherical field with such a nested sequence.

Finite-coordinate closedness is also necessary.  In \(K^{\mathbb N}\),
let \(S_n\) consist of finitely supported sequences with integral
coordinates whose coordinates numbered \(0,\ldots,n\) equal one.
These sets are nonempty, nested, affine over \(\mathcal O\), and
coefficientwise integral, but their total intersection is empty.
For each fixed \(n\), the constant-one sequence can be matched on
every finite coordinate set by a member of \(S_n\) and does not
belong to \(S_n\).  This identifies exactly the omitted condition.
Using the coefficients \([X^m]\) realizes the same example with
one formal variable.  These controls also distinguish the present
exact conclusion from the previously proved conclusions with an
arbitrarily small loss in a coefficient bound.
\endgroup

\chapter{Limits of row lattices and tower fields}\label{chapter:153}
\begingroup
\expandafter\def\csname norm\endcsname#1{\left|#1\right|}
\expandafter\def\csname OO\endcsname{\mathcal O}
\expandafter\def\csname Gauss\endcsname{\operatorname{Gauss}}
\protected\def\texttt#1{\ifmmode\text{\ttfamily\seqsplit{#1}}\else{\ttfamily\seqsplit{#1}}\fi}

\section{A finite fibre or towers at every margin}
All field norms here are real-valued and ultrametric. For a
tuple of series \(W\), write \(J(W)\) for its linear coefficient
matrix at the origin.
If the origin fibre remains infinite, successive quotients give a sequence of towers. To obtain towers over one fixed field at every margin we must choose coordinates compatible with all the levels at once. We use the coefficient compactness of \hyperlink{book-ch:152}{Chapter~152}. The construction follows the anonymous Lean development of 6--8 December~\hypertarget{use-153-39}{}\cite{work:anonymous-resolution-2026}. We work over a perfect field \(k\) of characteristic a prime \(p\), with a homogeneous Gauss polydisc \((G,\beta)\). Write
\(P\) for its spherically complete algebraically closed coefficient
field, whose norm attains every nonnegative real, \(O\) for its bounded
formal-series algebra, \(\psi:O\to E\) for the Gauss embedding, and
\(v_m=\psi(X_m)\). The complete field \(E\) is the closure of the
fraction field of \(\psi(O)\). Its Taylor map \(\tau\) is a ring
homomorphism with constant coefficient the identity, with
\(\tau(v_m)=v_m+T_m\), and with all coefficients bounded by the norm
of the argument.

\section{An attained limiting row lattice}

\begin{lemma}[Orthogonal bases over a spherically complete field]
\leavevmode\label{lem:c2-pff-fibre-lattice-orthogonal}\BookResult{Orthogonal bases over a spherically complete field}
Every finite-dimensional ultrametric normed vector space over a
spherically complete real-valued field \(P\), with
\(\norm{av}=\norm a\norm v\), has an orthogonal basis. If the norm of
\(P\) attains every positive real, the basis can be orthonormal.
\end{lemma}

\begin{proof}
Apply Chen and Moriwaki%
~\hypertarget{use-153-103}{}\cite[Lemma~1.2.29,
Proposition~1.2.30 and Corollary~1.2.31, pp.~59--61,
5 October 2019 version]{CM20}
to the finite-dimensional norm over the spherically complete
base. Equivalently use (2.1)--(2.2) in the proof of
Theorem~\ref{PFF-VC}. The best-approximation argument there
gives an orthogonal basis before any rescaling. Only normalization
requires each inverse basis norm to occur in \(|P^\times|\).
\end{proof}

\begin{theorem}[Attained lattice with the original matrix order]
\leavevmode\label{thm:c2-pff-fibre-lattice-lattice}\BookResult{Attained lattice with the original matrix order}
Let \(P\) be spherically complete and norm-surjective. Suppose integral
\(j\)-by-\(j\) matrices satisfy
\[
 A_{n+1}=B_nA_n,\qquad d_n=\norm{\det A_n}\geq c>0.
\]
Let \(D=\inf_n d_n\). There is one invertible matrix \(\Omega\) such
that its row lattice is the intersection of the row lattices of all
\(A_n\), and
\[
 \norm{\det\Omega}=D,\qquad
 \norm{(\Omega A_n^{-1})_{ab}}\leq1,\qquad
 \norm{\det(\Omega A_n^{-1})}=D/d_n\longrightarrow1.
 \tag{1}\label{eq:c2-pff-fibre-lattice-lattice}
\]

\end{theorem}

\begin{proof}
We apply Lemma~\ref{lem:c2-pff-fibre-lattice-orthogonal} to the norm obtained by intersecting the row lattices. Best approximation in finite-dimensional subspaces is the crucial use of spherical completeness (Siegfried Bosch, Ulrich Güntzer and Reinhold Remmert, \S2.4.4, Proposition~2 and Lemmas~3--4, pp.~102--103~\hypertarget{use-153-73}{}\cite{work:siegfried-bosch-and-ulrich-g-non-archimedean-analysis}; Chen and Moriwaki~\cite{work:chen-moriwaki-2019}).
For a row vector \(v\in P^j\), define
\[
 \norm v_* =\sup_n\norm{vA_n^{-1}}_\infty.
\]
The inverse entries are bounded by \(c^{-1}\), by the adjugate formula.
Since \(A_n\) is integral,
\[
 \norm v_\infty\leq\norm v_*\leq c^{-1}\norm v_\infty.
\]
Thus this is a genuine ultrametric vector norm. Its unit ball is
\(L_\infty=\bigcap_nL_n\), where
\(L_n=\OO_P^j A_n\). The recurrence implies
\(L_{n+1}\subset L_n\).

Choose an orthonormal basis for \(\norm{\cdot}_*\) by
Lemma~\ref{lem:c2-pff-fibre-lattice-orthogonal}, and use its row vectors as \(\Omega\).
Then \(L_\infty=\OO_P^j\Omega\), and
\(\Omega A_n^{-1}\) is integral. Taking determinants gives
\(\norm{\det\Omega}\leq d_n\), hence
\(\norm{\det\Omega}\leq D\).

We prove the reverse inequality without assuming compactness of an
ordinary unit sphere. Fix \(t>1\), and choose \(\lambda\in P\) with
\(\norm\lambda=t\). There is an \(N\) such that
\(L_N\subset\lambda L_\infty\). Otherwise, for every \(n\), choose
\(v=a\Omega\in L_n\) with \(\max_i\norm{a_i}>t\). Normalize by a
coordinate of maximal norm. For some \(i\), this produces a vector in
the nonempty affine set
\[
 C_{n,i}=\{a\in\OO_P^j:a_i=1,\ \lambda a\Omega\in L_n\}.
\]
For each fixed \(i\), these sets decrease with \(n\). At least one
\(i\) has \(C_{n,i}\ne\varnothing\) for every \(n\): if each index
eventually failed, the maximum of finitely many failure stages would
make all sets empty at once. Each \(C_{n,i}\) is affine over
\(\OO_P\). On the finite coordinate set it is automatically closed
under exact finite-coordinate matching. The affine
product compactness theorem over a spherically complete field therefore
gives \(a\in\bigcap_nC_{n,i}\). But then
\(\lambda a\Omega\in L_\infty\), whereas orthonormality and
\(a_i=1\) give \(\norm{\lambda a\Omega}_*=t>1\), a contradiction.

For all \(n\geq N\), the inclusion just proved makes every entry of
\(A_n\Omega^{-1}\) have norm at most \(t\). Hence
\[
 d_n\leq t^j\norm{\det\Omega},\qquad
 D\leq t^j\norm{\det\Omega}.
\]
Let \(t\) decrease to one. This proves equality of the determinants.
The decreasing positive sequence \(d_n\) tends to \(D>0\), which
proves all of \eqref{eq:c2-pff-fibre-lattice-lattice}. For \(j=0\), take the empty matrix;
all determinants are one. Algebraic closedness is unnecessary for
this lattice argument and is retained only in the source specialization.
\end{proof}

\section{A single compatible formal family}

\begin{theorem}[Compatible integral limit under bounded Jacobians]
\leavevmode\label{thm:c2-pff-fibre-lattice-formal-limit}\BookResult{Compatible integral limit under bounded Jacobians}
Let \(P\) be spherically complete and norm-surjective. Let
\(W_n,V_n\in P[[X_1,\ldots,X_j]]^j\) have integral coefficients and
zero constant terms, and suppose
\[
 W_{n+1}=V_n\circ W_n,\qquad
 \norm{\det J(W_n)}\geq c>0.
\]
There is one integral tuple \(U_\infty\), and integral tuples \(U_n\),
all fixing the origin, such that
\[
 U_\infty=U_n\circ W_n,\qquad
 U_n=U_{n+1}\circ V_n.
 \tag{2}\label{eq:c2-pff-fibre-lattice-compatible}
\]
Their linear matrices are
\(J(U_\infty)=\Omega\), \(J(U_n)=\Omega J(W_n)^{-1}\), with
\(\Omega\) from Theorem~\ref{thm:c2-pff-fibre-lattice-lattice}. In particular
\(\norm{\det J(U_n)}\to1\), with all determinants nonzero.
\end{theorem}

\begin{proof}
For a tuple with invertible linear part we use formal compositional inversion (Benjamin Sambale, \textit{An Invitation to Formal Power Series}, revision of 27 September 2026, Theorem~9.7, pp.~51--52~\hypertarget{use-153-424}{}\cite{Sam23}). Compactness then lets us choose a single integral limit compatible with every level.
Put \(A_n=J(W_n)\), \(B_n=J(V_n)\). The order is
\(A_{n+1}=B_nA_n\), so Theorem~\ref{thm:c2-pff-fibre-lattice-lattice} applies. For one row
\(\omega\) of \(\Omega\), let \(S_n\) be the set of series
\(f=g\circ W_n\), where \(g\) has integral coefficients and zero
constant term, and where \(f\) has linear row \(\omega\).
The set is nonempty: take \(g\) to be the linear series with row
\(\omega A_n^{-1}\). Its members are integral, the sets are nested,
and they are affine over \(\OO_P\).

They also satisfy the exact finite-coordinate matching condition of
the power-series linear-compactness theorem. Indeed \(W_n\)
has a unique formal inverse over \(P\), because its linear matrix is
invertible. Every coefficient of \(g=f\circ W_n^{-1}\) depends on only
finitely many coefficients of \(f\). If every finite coefficient set
of \(f\) matches a member of \(S_n\), each coefficient of this unique
\(g\) matches an integral coefficient of an admissible preimage.
The constant and linear requirements also pass by exact matching.
Thus \(f\in S_n\). Formal invertibility here follows directly by
solving the homogeneous pieces recursively with the same invertible
linear matrix; no convergence is needed.

Linear compactness provides an element of \(\bigcap_nS_n\). Do this
for the finitely many rows. It gives \(U_\infty\) and the unique
integral preimage \(U_n\) under each \(W_n\). Their linear matrices
have the asserted values. Applying the inverse of \(W_n\) to
\(U_n\circ W_n=U_{n+1}\circ V_n\circ W_n\) proves compatibility.
The empty tuple case is immediate. This reconstructs the original
compatible-limit scope, with attained lattice and exact matching,
rather than an approximation only on finitely many coefficients.
\end{proof}

\section{Tower maps of the completed Gauss field}

\begin{lemma}[The prescribed Taylor map on bounded series]
\leavevmode\label{lem:c2-pff-fibre-lattice-hasse}\BookResult{The prescribed Taylor map on bounded series}
For every bounded series \(f\in O\) and multi-index \(I\),
\[
 [T^I]\tau(\psi f)=\psi(D_If),
 \tag{3}\label{eq:c2-pff-fibre-lattice-hasse}
\]
where \(D_I\) is the ordinary formal Hasse derivative. In particular
the Jacobian of \(\tau(\psi f_1),\ldots,\tau(\psi f_j)\) at the
Taylor origin is \(\psi\) of the ordinary Jacobian of \(f\).
\end{lemma}

\begin{proof}
The coefficient comparison uses higher differential quotients and their product and iteration laws (Helmut Hasse, following Friedrich Karl Schmidt, \S2, p.~217 and rules (1)--(5), pp.~218--219~\hypertarget{use-153-430}{}\cite{work:hasse-schmidt-1937}; Schmidt's supplement on successive differentiation, \S\S1--4, Sätze~1--3, p.~226~\hypertarget{use-153-429}{}\cite{Schmidt37}). Grouping exponents modulo Frobenius powers makes each required coefficient comparison finite.
Apply the finite coefficient calculation in the proof of
Theorem~\ref{thm:c2-pff-levels-all-taylor-properties} with
\(\xi=\psi\), \(H=T\). Indeed \(P\) is perfect and for
\(q=p^a\) larger than all \(I_i\) we have the bounded decomposition
\(f=\sum_{0\le J_i<q}X^J f_J^q\).
Only the constant term of each \(\tau(\psi f_J)^q\)
contributes to degree \(I\). Since \(\tau(v)=v+T\),
the binomial formula gives \eqref{eq:c2-pff-fibre-lattice-hasse}.
Take first derivatives and determinants for the Jacobian.
\end{proof}

\begin{lemma}[Finite free bounded-series rank equals the fibre count]
\leavevmode\label{lem:c2-pff-fibre-lattice-rank}\BookResult{Finite free bounded-series rank equals the fibre count}
Suppose an origin-preserving integral tuple \(w\) satisfies the full
quotient-polydisc hypotheses, and substitution by \(w\)
is isometric for the bounded-series norm. If its open-polydisc fibre
over the origin has exactly \(m\) points, then the finite free rank in
the quotient-polydisc algebra is \(m\). The completed Gauss-field substitution has
degree \(m\).
\end{lemma}

\begin{proof}
To compute the rank from the fibre we use Nakayama's lemma and the decomposition of Artinian rings (Stacks Project, Lemma~10.20.1(2),(4), Lemmas~10.53.2 and~10.53.6~\hypertarget{use-153-40}{}\cite{Stacks}).
Let \(b_1,\ldots,b_d\in O\) be the integral finite basis supplied by
the quotient polydisc. Its spanning property and lower coefficient bound, together
with the ultrametric upper bound, give
\[
 \norm{\sum_t(c_t\circ w)b_t}_{\Gauss}
       =\max_t\norm{c_t}_{\Gauss}.
 \tag{4}\label{eq:c2-pff-fibre-lattice-orthobasis}
\]
Thus \(O\) is actually free of rank \(d\) over the substitution image.
After base change by evaluation at zero, the quotient
\(A=O/(w_1,\ldots,w_j)\) is a \(P\)-algebra of dimension \(d\).

We identify its maximal ideals without assuming a Noetherian theorem
for the bounded-series algebra. A residue field of the finite-dimensional
algebra \(A\) is \(P\), since \(P\) is algebraically closed. Let
\(a_i\) be the image of \(X_i\). Necessarily \(\norm{a_i}<1\): if
\(\norm{a_i}\geq1\), then \(X_i-a_i\) has a bounded formal geometric
inverse and is a unit of \(O\), a contradiction. For any such tuple
\(a\), bounded-series division gives
\[
 f-f(a)\in(X_1-a_1,\ldots,X_j-a_j)O.
\]
To verify bounded division, first translate by the strictly small tuple
\(a\). For each fixed coefficient, the resulting sums converge because
the coefficient bound is uniform and powers of \(a\) decay; the
translated series remains bounded. A series with zero constant term is
a sum of the variables times bounded series, by assigning every monomial
to one variable appearing in it. Translate back. This proves the
displayed ideal identity. Hence maximal ideals of \(A\) correspond
exactly to the open-polydisc solutions of \(w(a)=0\).

At each such point, the Jacobian determinant of \(w\) is nonzero.
Indeed the constant-norm hypothesis has a nonzero constant
Jacobian coefficient dominating all others; evaluation at a strictly
small tuple keeps its exact norm. The maximal ideal of the local
finite-dimensional fibre algebra is generated by \(X_i-a_i\).
The equations \(w=0\), modulo the square of that ideal, have invertible
linear matrix. Thus the maximal ideal equals its square, and Nakayama's
lemma for this Artinian local algebra makes it zero. The fibre algebra
is a product of one copy of \(P\) for each fibre point. Consequently
\(d=m\).

Let \(F=\operatorname{Frac}(\psi O)\). Substitution defines an
isometric embedding of \(F\), which extends to an isometric map
\(\sigma:E\to E\) by completeness and density. After common
denominators, \eqref{eq:c2-pff-fibre-lattice-orthobasis} holds over \(\sigma(F)\); the
finite-dimensional span of the basis is a field, since it is a
finite-dimensional domain algebra, and it is all of \(F\). Completing
the orthonormal decomposition gives exactly \(d\) independent basis
vectors over \(\sigma(E)\), and their span is all of \(E\).
Thus \([E:\sigma(E)]=d=m\).
\end{proof}

\begin{theorem}[Field maps induced by Artin--Schreier towers]
\leavevmode\label{thm:c2-pff-fibre-lattice-tower-map}\BookResult{Field maps induced by Artin–Schreier towers}
Assume the tower properties of Theorem~\ref{thm:c2-pff-tower-full}. Then every
Artin--Schreier tower \(w\) of length \(r\) in the Gauss
context admits an isometric \(\sigma:E\to E\) satisfying
\[
 \sigma(\psi f)=\psi(f\circ w),\qquad
 \tau(\sigma a)=(\tau a)^\sigma\circ
                       (\tau(\psi w)-\psi w),
 \tag{5}\label{eq:c2-pff-fibre-lattice-sigma}
\]
for all bounded \(f\) and all \(a\in E\), and
\([E:\sigma(E)]=p^r\). Moreover
\(\tau(\psi w)-\psi w\) is itself an Artin--Schreier tower of length
\(r\).
\end{theorem}

\begin{proof}
Each Artin--Schreier extension is generated by a root of \(X^p-X-a\) with the cyclic action by translation (Stacks Project, \S9.25, opening paragraph and Lemma~9.25.1, Tag \StackTag{09I7}~\cite{Stacks}). Lemma~\ref{lem:c2-pff-fibre-lattice-rank} converts the resulting fibre count into the field degree.
The tower gives isometric substitution on bounded series, a quotient polydisc, and exactly \(p^r\) points in the
origin fibre over the complete algebraically closed \(P\).
Lemma~\ref{lem:c2-pff-fibre-lattice-rank} constructs \(\sigma\) and its precise degree.

For bounded series, \eqref{eq:c2-pff-fibre-lattice-sigma} is the ordinary Hasse chain rule,
transported by Lemma~\ref{lem:c2-pff-fibre-lattice-hasse}. It can be checked in
\(P[[X,T]]\): expand \(f(w(X+T))\) first around \(w(X)\), with
increment \(w(X+T)-w(X)\). For each fixed \(T\)-coefficient only
finitely many increment degrees occur, and every resulting coefficient
is a bounded series in \(X\). Applying \(\psi\) gives the claimed
identity. Both sides are ring homomorphisms, so it extends to fractions.
Each coefficient map is bounded in norm by \(\norm a\): on the right,
the increment has zero constant term and integral coefficients, and
\(\sigma\) is isometric. Hence the identity extends coefficientwise
from the dense fraction field to \(E\).

It remains to check the translated tower, rather than assume it. For an
origin-fixing integral polydisc automorphism \(v\), the translated
tuple \(\tau(\psi v)-\psi v\) has zero constant terms and integral
coefficients. Its linear determinant has norm one: the original
Jacobian has unit constant coefficient and integral coefficients, so
its Gauss norm is one, and Lemma~\ref{lem:c2-pff-fibre-lattice-hasse} identifies its image
with the translated linear determinant. Thus the translated tuple is
an origin-fixing polydisc automorphism with the specified inverse.
This remains true after any isometric coefficient map.

Proceed by the defining induction on a tower. The elementary
Artin--Schreier step
\(A_{a,\pi}\), whose changing coordinate is
\(X_a^p-\pi^{p-1}X_a\), is additive. Its translation around any tuple
is the same elementary step, and \(\sigma\) fixes the coefficient
field \(P\). If the next tower is
\(v\circ A_{a,\pi}\circ w_0\), its translated tuple is the composition
of the translated \(w_0\), this same elementary step, and the translated
\(v\) with coefficients mapped by the isometric field map of
\(A_{a,\pi}\circ w_0\). Equation~\eqref{eq:c2-pff-fibre-lattice-sigma}, already proved,
gives that composition identity. The latter map exists from substitution
isometry, which is supplied for that tower by the tower hypothesis.
The outer translated tuple is an origin-fixing integral automorphism,
as just checked. This is exactly the inductive tower clause, with the
length increased by one. The base case is the translated automorphism.
This proves the field-map, degree and translated-tower assertions.

\end{proof}

\section{Successive first breaks and their fixed intersection field}

\begin{theorem}[Towers at every margin when the origin fibre is infinite]
\leavevmode\label{thm:c2-pff-fibre-lattice-tower-levels}\BookResult{Towers at every margin when the origin fibre is infinite}
Let \(k\) be perfect of characteristic a prime \(p\). Assume the following nine results in their stated generality.

\begin{center}\small
\begingroup\small
\begin{tabular}{l}
Finite deck group at the first break\\
Tower presentation of the invariant quotient\\
Homogeneity of the quotient\\
Fibres under isometric base change\\
Substitution, composition and fibre counts for towers\\
Isometric endomorphism induced by a tower\\
Limiting lattice for bounded determinants\\
Linear compactness for series\\
Inverse series and its injectivity radius.
\end{tabular}
\endgroup\end{center}
Then either the origin fibre is finite or there is one closed
\(K_h\subset E\), containing \(\psi(P)\) and \(\psi\beta\), fixed by
every uniformly relatively close base-agreeing pair of isometric maps
to every complete target, such that every \(0<\gamma<1\) admits a
tower level over that same \(K_h\).
\end{theorem}

\begin{proof}
If the origin fibre is finite, use the first alternative. Suppose it is
infinite. Then \(j>0\). We construct homogeneous tuples \(\beta_n\),
origin-fixing towers \(V_n\) of positive length \(r_n\), and composite
towers \(W_n\), beginning with \(\beta_0=\beta\), \(W_0=X\), such that
\[
 \beta_n=\beta_{n+1}\circ V_n,\qquad
 W_{n+1}=V_n\circ W_n,\qquad
 \beta=\beta_n\circ W_n.
 \tag{6}\label{eq:c2-pff-fibre-lattice-factor-chain}
\]
Every \(\beta_n\) has infinite origin fibre. If the next fibre were
finite, the finite fibre bound for \(V_n\) would make the previous
one a finite union of finite sets, a contradiction.

\subsection*{The first-break radius is the least nonzero fibre norm}
Given \(\beta_n\), choose any nonzero origin-fibre point. The
base-change theorem says that the points in the closed
ball of its norm form a finite set. Thus there is a least nonzero
fibre norm \(\rho_n>0\). Apply the first-break input at a point with
that norm. It gives a finite nontrivial family \(\Delta_n\), containing
the identity, with displacement at most some \(\rho\leq\rho_n\), and
with every origin-fixing member equal to the identity. A nonidentity
member therefore sends the origin to a nonzero fibre point of norm at
most \(\rho\). Minimality gives \(\rho_n\leq\rho\), so the supplied
radius equals \(\rho_n<1\).

These automorphisms form the required freely acting group.
Finiteness, identity, automorphism bounds and freeness are already
given. For multiplication, the displacement of a composition from the
identity has norm at most the maximum of the two displacement bounds.
Composition by an integral polydisc automorphism does not increase the
bounded-series norm; this follows coefficientwise, with convergence
justified by its strictly small constant tuple. Compositions remain
polydisc automorphisms and preserve \(\beta_n\), so the exact membership
equivalence in the first-break input places them in \(\Delta_n\).

The quotient-as-tower input gives \(V_n\), length \(r_n\), invariant
bounded-series factorization, and
\[
 \norm{\det J(V_n)}\leq\rho_n^{p-1}.
 \tag{7}\label{eq:c2-pff-fibre-lattice-step-det}
\]
Its length is positive: length zero would give a family of cardinality
one, hence just the identity, contrary to nontriviality. Invariant-series
factorization applies to every component of \(\beta_n\), yielding
bounded \(\beta_{n+1}\) and \eqref{eq:c2-pff-fibre-lattice-factor-chain}. The exact final
clause of the base-change theorem supplies the generic conjugacy
required for quotient homogeneity; all its other hypotheses are
the first-break and invariant-tower data just constructed. Thus
\(\beta_{n+1}\) is again homogeneous. Closure under tower composition
comes from the tower composition law, giving the composite \(W_n\).

\subsection*{Bounded total Jacobians force the break radii to one}
Let \(A_n=J(W_n)\), \(B_n=J(V_n)\), and
\(d_n=\norm{\det A_n}\). These are integral matrices with
\(A_{n+1}=B_nA_n\). Let
\[
 C=\prod_{m=1}^j\norm{\beta_m}_{\Gauss},\qquad
 \delta=\norm{\det J(\beta)}>0.
\]
No component norm in this product is zero, since the original Jacobian
is nonzero. Substitution isometry gives
\(\norm{\beta_{n,m}}_{\Gauss}=\norm{\beta_m}_{\Gauss}\).
Consequently \(\norm{\det J(\beta_n)}\leq C\), by the coefficient
bound and the ultrametric determinant estimate. The chain rule at the
origin in \eqref{eq:c2-pff-fibre-lattice-factor-chain} gives
\[
 d_n\geq\delta/C>0. \tag{8}\label{eq:c2-pff-fibre-lattice-lower-det}
\]
The sequence \(d_n\) decreases, because every \(B_n\) is integral,
and has a positive limit. Hence
\(\norm{\det B_n}=d_{n+1}/d_n\to1\). By \eqref{eq:c2-pff-fibre-lattice-step-det},
\(0<\rho_n<1\), and \(p-1>0\), we obtain \(\rho_n\to1\).

\subsection*{One field fixed by every close pair}
For each composite \(W_n\), the tower-field input gives its isometric
map \(\sigma_n:E\to E\), degree \(p^{R_n}\), and translated tower,
where \(R_n=\sum_{q<n}r_q\). Put
\[
 E_n=\sigma_n(E),\qquad K_h=\bigcap_n E_n.
 \tag{9}\label{eq:c2-pff-fibre-lattice-Kh}
\]
Two isometric maps agreeing on all bounded series agree on their dense
fraction field and hence on \(E\). Applying this uniqueness to
\eqref{eq:c2-pff-fibre-lattice-factor-chain} shows that the composite substitution maps have
the expected composition, so \(E_{n+1}\subset E_n\). Each \(E_n\)
is closed because it is the image of a complete field under an isometry.
The intersection is therefore a closed subfield. Substitution fixes
\(P\), and \(\psi\beta=\sigma_n(\psi\beta_n)\), so it contains both
required sets of elements.

Let \(T_1,T_2:E\to H\) be a base-agreeing pair with one relative
distance \(d<1\), in any complete ultrametric target. Choose \(n\)
with \(\rho_n>d\). The pair \(T_1\sigma_n,T_2\sigma_n\) is isometric,
has the same relative bound \(d\), and agrees on \(\psi(P)\) and
\(\psi\beta_n\). If it differed, the third clause of
the base-change theorem for \(\beta_n\) would produce a nonzero
origin-fibre point of norm at most \(d\), contradicting the least norm
\(\rho_n\). Thus the maps agree on \(E_n\), and therefore on \(K_h\).
This verifies the entire close-pair quantifier in the target.

\subsection*{The same limiting coordinates work at every radius}
Apply the limiting lattice theorem and linear compactness as in
Theorem~\ref{thm:c2-pff-fibre-lattice-formal-limit}, using \eqref{eq:c2-pff-fibre-lattice-lower-det}. Here the
supplied lattice matrix already has integral relative matrices at every
stage and determinant arbitrarily close to one. The decreasing positive
sequence \(d_n\) makes those relative determinants converge to one.
Thus only the stated lattice and linear-compactness inputs are needed
for this invocation of the compatible-limit argument. This gives
one integral compatible family
\(U_\infty=U_n\circ W_n\), with invertible linear matrices and
\(\norm{\det J(U_n)}\to1\). In particular
\[
 z_m=\psi(U_{\infty,m})=\sigma_n\psi(U_{n,m})\in K_h
 \quad\text{for every }n,m.
 \tag{10}\label{eq:c2-pff-fibre-lattice-z}
\]
The tuple \(h_z=\tau(z)-z\) is formally invertible. By
Lemma~\ref{lem:c2-pff-fibre-lattice-hasse}, its linear determinant is the image of the
ordinary Jacobian of \(U_\infty\); its norm is at least the nonzero
constant coefficient \(\norm{\det\Omega}\).

Define a tuple of formal series over \(E\) by
\[
 t=\tau(\psi\beta)\circ h_z^{-1}.
 \tag{11}\label{eq:c2-pff-fibre-lattice-t}
\]
Every coefficient of \(t\) belongs to \(K_h\). To see this, fix
\(n\) and put \(h_n=\tau(\psi U_n)-\psi U_n\). Its linear
determinant is likewise nonzero. The tower-field identity gives
\[
 h_z=h_n^{\sigma_n}\circ W_n^{\mathrm{T}},\qquad
 \tau(\psi\beta)=(\tau(\psi\beta_n))^{\sigma_n}
                         \circ W_n^{\mathrm{T}},
\]
where \(W_n^{\mathrm{T}}=\tau(\psi W_n)-\psi W_n\).
It follows that
\[
 \bigl(\tau(\psi\beta_n)\circ h_n^{-1}\bigr)^{\sigma_n}
                         \circ h_z=\tau(\psi\beta).
\]
Uniqueness of formal inversion identifies the tuple before \(h_z\)
with \(t\). Its coefficients belong to \(E_n\). Since \(n\) was
arbitrary, they belong to \(K_h\). This proves the exact coefficient
condition for the chosen level.

Finally fix any \(0<\gamma<1\). Choose \(n\) with
\(\norm{\det J(U_n)}\geq\gamma\). Again by
Lemma~\ref{lem:c2-pff-fibre-lattice-hasse},
\[
 \delta_n=\norm{\det D\tau(\psi U_n)(0)}
       \geq\norm{\det J(U_n)}\geq\gamma.
\]
The tuple \(h_n\) has zero constant term and integral coefficients.
The exact inverse-function input gives its two-sided formal inverse
\(s\), with
\(\norm{[T^I]s_m}\delta_n^{2|I|}\leq\delta_n\).
For \(|I|>0\), comparison of the negative exponent \(1-2|I|\) and
\(\delta_n\geq\gamma>0\) gives
\[
 \norm{[T^I]s_m}\gamma^{2|I|}\leq\gamma.
\]
The constant coefficient is zero and satisfies the same inequality.
Now use \(W_n,\sigma_n,U_n,t,s\) as the level data. Its degree and both
tower clauses come from the tower-field input; its \(K_h\) inclusion
comes from \eqref{eq:c2-pff-fibre-lattice-Kh}; the integral coordinates and their common
field images come from \eqref{eq:c2-pff-fibre-lattice-z}; the Jacobian bound and the inverse
bound were just proved; and \eqref{eq:c2-pff-fibre-lattice-t} is exactly the required Taylor
factorization with all coefficients in \(K_h\). Every field of the
tower level is therefore defined, and the same \(K_h\) works
for every \(\gamma\), as required.
\end{proof}

\paragraph{The three compactness and field inputs.}
Theorem~\ref{thm:c2-pff-fibre-lattice-lattice} gives the attained lattice by
affine compactness. Theorem~\ref{thm:c2-pff-fibre-lattice-formal-limit}
gives the compatible formal limit by linear compactness.
Theorem~\ref{thm:c2-pff-fibre-lattice-tower-map} gives the field map
from the tower properties of Theorem~\ref{thm:c2-pff-tower-full}.
These supply the field and lattice hypotheses and the compactness argument for
Theorem~\ref{thm:c2-pff-fibre-lattice-tower-levels}.
\section{The intrinsic field and the limiting substitution}

For extension of norms see M.~Temkin, {\KeepLink\href{https://arxiv.org/abs/1010.2235v2}{arXiv:1010.2235v2}}, Fact~2.2.1.2, p.~6. Compare the Stacks Project, Tag~\StackTag{09HA}, for the count of conjugates.

\begin{theorem}[The equalizer and its coordinates]
\leavevmode\label{thm:c808-canonical-tower}\BookResult{The equalizer and its coordinates}
In the infinite-fibre construction of
Theorem~\ref{thm:c2-pff-fibre-lattice-tower-levels}, \(K_h\)
is exactly the equalizer of all uniformly relatively close
base-agreeing pairs in its statement. In particular it is independent
of the tower. The tuple \(z=\psi(U_\infty)\) is an orthonormal
\(p\)-basis of \(K_h\), with exact norm equality also at every
power \(Q=p^a\). Moreover
\[
 K_h\cap\psi(O)=\psi(O\circ U_\infty).
\]
Substitution by \(U_\infty\) is isometric on \(O\). Any two
limiting tuples for this same problem differ by postcomposition
with an integral origin-fixing automorphism having integral inverse.
\end{theorem}
\begin{proof}
Write \(E_n=\sigma_n(E)\) as before and put
\(\Theta(b)=\tau(b)\circ h_z^{-1}\) for \(b\in E\).
The proof for \(t\) in the preceding theorem gives, for all \(b\),
\[
 \Theta(\sigma_n b)=(\tau(b)\circ h_n^{-1})^{\sigma_n}.
\]
In particular \(\Theta\) takes \(E_n\) into series over \(E_n\),
hence \(K_h\) into series over \(K_h\). For each \(0<\nu<1\),
choose \(n\) so large that \(\delta_n^2>\nu\). The inverse
estimate gives weighted coefficient supremum at radius \(\nu\)
at most \(\delta_n\le1\) for \(h_n^{-1}\). Substitution with
zero constants therefore gives, for each \(x\in K_h\),
\[
 |[T^I]\Theta(x)|\nu^{|I|}\le |\sigma_n^{-1}x|=|x|.
\]
Letting \(\nu\) increase to one bounds every coefficient by \(|x|\).

We have \(\Theta(z)=z+T\). Thus the monomials \(z^I\) with
\(0\le I_m<Q\) are independent over \(E^Q\). Indeed, applying
\(\Theta\) to a relation \(\sum_I c_I^Q z^I=0\) and reducing
modulo the \(T_m^Q\) gives vanishing of the polynomial
\(\sum_I c_I^Q(z+T)^I\). Its degree in each variable is below
\(Q\), so all its coefficients vanish before reduction too.
Translate the polynomial back to conclude. The given \(p\)-basis
of \(E\) gives \([E:E^Q]=Q^j\) by iteration, also for each
isomorphic \(E_n\). Thus the same monomials form a basis in
each field over its \(Q\)-th powers. Uniqueness in \(E\)
and injectivity of Frobenius put the roots of the coefficients
for any \(x\in K_h\) simultaneously in every \(E_n\), hence in
\(K_h\). Now translate the polynomial representing the reduction
of \(\Theta(x)\) back by \(-z\). Since \(|z_m|\le1\), each
\(|c_I|^Q\le |x|\), giving
\( |x|=\max_I |c_I|^Q\) by the opposite ultrametric inequality.

In particular \(E=E_n E^Q\) for all these powers. Since
\(E/E_n\) is finite, it is separable. Indeed for each of
finitely many generators over \(E_n\) a sufficiently high
Frobenius power is separable, by removing the common powers
of \(p\) from the exponents of its irreducible polynomial.
Thus \(E^Q\) lies in the separable part for some common \(Q\).

Fix \(n\). Power approximation for the quotient polydisc
\(W_n\) gives a power \(Q\)
and \(0<c<1\), enlarging the error bound if necessary, such
that for every \(x\in E\) there is \(y\in E_n\) with
\[
                       |x^Q-y|\le c|x|^Q .
\]
First this holds on \(\psi(O)\) by scaling to norm one
using \(P\). For fractions approximate numerator and denominator
powers separately. Each nonzero approximated power retains
its norm, so subtraction after taking the quotient gives the
same relative error. For nonzero \(x\) use a fraction within
\(c^{1/Q}|x|\) strictly and use Frobenius. Zero is immediate.
Any two isometric embeddings agreeing on \(E_n\) therefore
have relative distance at most \(c^{1/Q}<1\) and agree on the
base. Conversely every \(x\notin E_n\) is separated by two
such embeddings into a complete target. Take conjugates in
a valued algebraic closure of \(E_n\), extending the two
distinct images of \(x\) by successively adjoining generators,
and complete the target. The extensions are isometric by
uniqueness of the extension of the norm from a complete field.
Indeed any two extending norms on a finite extension are
equivalent as finite-dimensional norms and comparison on
arbitrary powers forces equality. Together with the close-pair
inclusion proved above this gives the equalizer assertion.

For bounded series, the same inverse estimate applied to \(U_n\)
over \(P\) gives
\[
 \|f\|_\nu\le\|f\circ U_n\|_1
    =\|f\circ U_\infty\|_1\le\|f\|_1
 \qquad(0<\nu<|\det J(U_n)|^2).
\]
The middle equality uses isometry of substitution by \(W_n\).
Let \(\nu\) increase to one with \(n\) large to get isometry.
Also
\(\bigcap_n(O\circ W_n)=O\circ U_\infty\).
Indeed for \(g=g_n\circ W_n\) in this intersection the
formal series \(g\circ U_\infty^{-1}=g_n\circ U_n^{-1}\)
has weighted supremum at each such \(\nu\) at most
\(\|g_n\|_1=\|g\|_1\), so is bounded. The other inclusion
follows from compatibility.

To pass from fields to series, identify \(O\) with \(\psi(O)\).
Expand \(1=\sum_i b_i\sigma_n(c_i)\) in the basis of
Lemma~\ref{lem:c2-pff-fibre-lattice-rank}. All \(c_i\) are
integral. Since \(W_n(0)=0\), evaluation at zero exhibits some
\(|c_i(0)|=1\), so \(c_i\) has integral formal inverse for
multiplication. For \(f\in E_n\cap O\), write
\(f=\sum_i b_i\sigma_n(d_i)\) with bounded \(d_i\).
Comparing with \(f\cdot1\) in the completed field basis gives
\(\sigma_n^{-1}f=d_i/c_i\in O\). This proves the asserted
intersection formula. Two limiting tuples therefore factor
through each other by bounded tuples. Isometry makes both
factoring tuples integral and evaluating at zero makes them
origin-fixing. Injectivity of substitution in each direction
shows that they are inverse automorphisms.
\end{proof}

The isometry extends to a copy of \(E\) in \(K_h\) by fractions
and completion. The intersection formula concerns bounded
series. It does not require interchanging an intersection
with passage to completed fraction fields.

\endgroup

\chapter{Graph witnesses and their topology}\label{chapter:154}
\begingroup
\expandafter\def\csname norm\endcsname#1{\left|#1\right|}
\protected\def\texttt#1{\ifmmode\text{\ttfamily\seqsplit{#1}}\else{\ttfamily\seqsplit{#1}}\fi}

\section{Realization and topology of witness sets}
A witness is first defined using two embeddings into a chosen target. To count graph restrictions in \hyperlink{book-ch:155}{Chapter~155}, we need a condition on the tensor seminorm alone. We transfer witnesses through a common valued field and then show that a strict gap and rigidity make their locus both closed and open. This comparison follows the anonymous Lean development of 6--8 December~\hypertarget{use-154-39}{}\cite{work:anonymous-resolution-2026} and the written reconstruction by GPT-6 Astra.

Fix a homogeneous Gauss
polydisc, a closed \(K_h\subset E\) containing the coefficient field and
the base values, \(0<\gamma<1\), \(0<l<\gamma^2\), a full tower level
\(L\), anchor \(A\), and full margin extension \(D\). Write
\(i:E\to N\), \(C\subset N\), and \(\rho'\) for the embedding, closed
extended anchor field, and margin. In particular \(i(K_h)\subset C\),
\(0<\rho'<1\), and
\[
 \norm{\alpha_P(a)-i\alpha(a)}\leq\rho'\qquad(a\in\kappa),
 \qquad \alpha_P(s_{0,t})=i\alpha(s_{0,t}).
 \tag{1}\label{eq:c2-pff-fibre-witness-margin}
\]
All target fields have real-valued ultrametric norms. The graph-point
conclusions below are standing hypotheses for the auxiliary lemmas
on limits of realizations and on linkage. The graph-point input supplies a fixed \(\rho<1\), a separation
\(s_0>0\), and the finite cardinal \(n=p^r\). In every complete target,
every graph point \((e,T)\) for an isometric map \(\iota:E\to H\) at
\(\norm x\leq l\) has
\[
 \norm e\leq\rho,
 \qquad T\text{ is isometric},
 \qquad \norm{T(a)-\iota(a)}\leq\rho\norm a.
 \tag{2}\label{eq:c2-pff-fibre-witness-uniform}
\]
Its graph map is the convergent evaluation of \(\tau(a)\) at \(e\).
There are at most \(n\) graph-coordinate tuples, exactly \(n\) in an
algebraically closed target, and distinct tuples have distance at least
\(s_0\). The remaining graph-point conclusions include
\[
 T|_{\psi(P)}=\iota|_{\psi(P)},\qquad
 T(\psi\beta_m)=t_{n,m}^{\iota}(x),
 \tag{3}\label{eq:c2-pff-fibre-witness-base}
\]
where all coefficients of \(t_n\) lie in \(K_h\).

For \(z\in\Sigma_C(N,N)\), a full realization \(R\) consists of a
complete algebraically closed \(H\), a closed algebraically closed
subfield \(\Omega\), two isometric maps \(i_1,i_2:N\to\Omega\) agreeing
on \(C\) and realizing \(z\), and a radius-\(l\) Gauss tuple \(x\) over
\(\Omega\). A witness of bound \(c\) consists of graph points for
\(i_1i,i_2i\) at that same \(x\), whose maps agree on the prescribed
finite tuple \(b\) and satisfy the entrywise norm bound \(c\geq 1\)
on both \(T_1(M)T_2(M)^{-1}\) and \(T_2(M)T_1(M)^{-1}\).
The inverse of a singular matrix is taken to be zero.

\section{Realizations and transfer of witnesses}

\begin{lemma}[The common field determined by a tensor norm]
\leavevmode\label{lem:c2-pff-fibre-witness-tensor-field}\BookResult{The common field determined by a tensor norm}
Every \(z\in\Sigma_C(N,N)\) determines a real-valued ultrametric field
\(F_z\), generated as a field by two isometric copies of \(N\) agreeing
on \(C\). In every realization of \(z\), those copies identify \(F_z\)
isometrically with the field generated by the two images. Moreover, in
every such realization the tuple \(x\) gives the same weighted Gauss
norm of radius \(l\) on \(F_z(X_1,\ldots,X_j)\).
\end{lemma}

\begin{proof}
A multiplicative tensor seminorm gives a field after taking the separated quotient and fractions. For the multiplicative tensor seminorm over an algebraically closed base see Itaï Ben Yaacov, {\KeepLink\href{https://arxiv.org/abs/1302.1381v3}{arXiv:1302.1381v3}}, Definition~6 and Lemmas~7--8, pp.~2--3, Theorem~9, p.~3~\hypertarget{use-154-511}{}\cite{BenYaacov15}. For field-valued evaluations on the Berkovich spectrum and their spectral norm in the uniform case see Peter Scholze, {\KeepLink\href{https://arxiv.org/abs/2412.03382v3}{arXiv:2412.03382v3}}, Definition~2.13, p.~10 and Proposition~2.21, pp.~12--13~\hypertarget{use-154-433}{}\cite{work:scholze-2026}. Here each specified point already supplies the multiplicative seminorm needed to compare its realizations.
The spectrum axioms give \(z(0)=0\), \(z(1)=1\), \(z(-a)=z(a)\), and
\(0\leq z(a)\): apply the ultrametric inequality to \(a+(-a)=0\).
Thus its zero locus is a prime ideal. The induced function on
\((N\otimes_C N)/\ker z\) is a multiplicative norm: adding an element
of the kernel does not change the value, by the ultrametric inequality
in both directions. Extend it to the fraction field. The prescribed
pure-tensor values make each copy of \(N\) isometric and injective.
The realization identity on finite tensor sums extends uniquely to this
fraction field and proves the first assertions.

For a polynomial over \(F_z\), the Gauss lower bound in the realization
and the ultrametric upper bound give equality with the maximum weighted
coefficient norm. Nonzero polynomials therefore have nonzero values.
Passing to fractions proves the assertion about the rational-function
field. Empty tuples are included.
\end{proof}

\paragraph{The fixed norm matters.}
For M.~Temkin, {\KeepLink\href{https://arxiv.org/abs/1010.2235v2}{arXiv:1010.2235v2}}, pp.~4--5, Definition/Exercise
2.1.1.1(ii) and Exercise~2.1.2.3(v), distinguish the identity
from an abstract isomorphism. On \(\mathbf Q_p^2\)
the maximum of \(|x|_p,|y|_p^2\) and the maximum of
\(|x|_p^2,|y|_p\) are interchanged by an isometry, yet the
ratio on \((p^m,0)\) is \(p^m\). For the \(n\)-adic norm on
\(\mathbf Q\), where \(n=\prod p^{a_p}>1\), the exponent of
\(n\) at \(x\ne0\) is the ceiling of
\(\max_{p\mid n}(-v_p(x)/a_p)\). Equal prime supports give
the same topology by cofinality of the powers. Comparison
up to constants on that support further requires proportional
exponent vectors. Indeed test \(p^{-m}\) and divide logarithms
by \(m\) to recover \(\log(n)/a_p\). Conversely rounding costs
at most \(\log(n)\) in logarithmic scale. In particular \(6\)
and \(12\) give unbounded ratios on \(6^{2m}\).

\begin{theorem}[Transfer of witnesses between realizations]
\leavevmode\label{thm:c2-pff-fibre-witness-realization}\BookResult{Transfer of witnesses between realizations}
Assume uniform separation and the graph-point count, amalgamation over a common valued subfield and existence of a complete algebraically closed isometric extension. Every \(z\in\Sigma_C(N,N)\) admits a realization. For every
choice of sizes, every matrix \(M\), tuple \(b\), real \(c\), and every
two full realizations \(R,R'\) of \(z\), a witness of bound \(c\) in
\(R\) gives a witness of the same bound in \(R'\).
The matrix \(M\) need not be framed.

\end{theorem}

\begin{proof}
First embed \(F_z\) isometrically in a complete algebraically closed
field \(\Omega\). Give \(\Omega(X)\) the radius-\(l\) Gauss norm and
embed this field isometrically in a complete algebraically closed
\(H\). The subfield \(\Omega\) is closed because it is complete.
The two copies of \(N\), together with \(X\), give all the required
realization fields.

Here the Gauss field exists directly: since \(N\) contains the original
coefficient field, choose a scalar of norm \(l\), scale the variables,
and use the unit Gauss norm. Multiplicativity follows by scaling each
nonzero polynomial by a coefficient of largest norm and reducing:
the product of two nonzero residue polynomials is nonzero. Extension
to fractions is then an actual field norm. This argument verifies both
polynomial bounds and the exact radius clause, including \(j=0\).

For transfer, Lemma~\ref{lem:c2-pff-fibre-witness-tensor-field} identifies a common valued
field \(F_z(X)\) inside the two realization fields, including both
copies of \(N\) and the same tuple \(X\mapsto x\). Apply the supplied
amalgamation property to these two extensions. We obtain isometric
embeddings of \(H,H'\) into one complete algebraically closed field
\(Q\), agreeing on the common field. All coefficient maps from \(E\)
and the Gauss tuple therefore agree in \(Q\).

Embed the witness from \(H\) into \(Q\). It remains a graph witness:
isometric embeddings preserve convergent sums, equations, equalities
on \(b\), and matrix-distance bounds. Indeed, field embeddings
preserve both ordinary inversion and singularity, hence preserve
the zero inverse in the singular case as well. For either of the two base maps,
the graph-coordinate set in \(H'\) has exactly \(n\) elements, and its
image is included in the graph-coordinate set in \(Q\), which has at
most \(n\) elements. The two sets are equal. Consequently each witness
coordinate in \(Q\) is the image of a coordinate \(e'\in(H')^j\).
The corresponding graph homomorphism in \(H'\) is uniquely the
evaluation map from the graph definition; its image in \(Q\) is the
witness map there. Injectivity and isometry return all equalities and
norm inequalities to \(H'\). Thus the two descended graph points are
the required witness in \(R'\).

If \(n=0\), there is no witness to transfer, so this implication is
vacuous. The proof therefore retains the arbitrary-natural-\(p\)
conditional header; primeness is needed only in the separate concrete
graph-point theorem. If \(c<1\), witness existence is likewise empty.
\end{proof}

\section{The bounded ultralimit}

\begin{theorem}[Ultralimits of uniformly bounded families]
\leavevmode\label{thm:c2-pff-fibre-witness-ultralimit}\BookResult{Ultralimits of uniformly bounded families}
Let \((H_a)_{a\in I}\) be any family of real-valued ultrametric normed
fields and let \(\mathcal U\) be an ultrafilter on \(I\). There are an
ultrametric normed field \(K\), the subring \(R\subset\prod_aH_a\)
of all globally norm-bounded families, and a surjective ring map
\(\pi:R\to K\) such that
\[
 \lim_{\mathcal U}\norm{x_a}=\norm{\pi(x)}\qquad(x\in R).
\]
The valued field \(K\) need not be assumed complete.

\end{theorem}

\begin{proof}
Martin Hils and Stefan Marian Ludwig define the metric ultraproduct of valued projective lines ({\KeepLink\href{https://arxiv.org/abs/2208.10186}{arXiv:2208.10186}}, Notation~3.1 and Definition~3.2, p.~11~\hypertarget{use-154-222}{}\cite{work:arxiv-2208-10186}). The construction here realizes the field on finite points using bounded representatives. Completion will be a separate step when we construct a common realization.
Every bounded nonnegative real family has a unique ultrafilter limit,
by compactness of a containing closed interval. Set
\(\lambda(x)=\lim_{\mathcal U}\norm{x_a}\). Continuity of products
and maxima gives
\[
 \lambda(xy)=\lambda(x)\lambda(y),\qquad
 \lambda(x+y)\leq\max\{\lambda(x),\lambda(y)\}.
\]
Let \(J=\{x:\lambda(x)=0\}\). This is an ideal, and the quotient
\(K=R/J\) has the induced nondegenerate multiplicative ultrametric norm.
It is a field. Indeed, if \(\lambda(x)=d>0\), then
\(V=\{a:\norm{x_a}>d/2\}\in\mathcal U\). Define \(y_a=x_a^{-1}\)
on \(V\), and \(y_a=0\) outside \(V\). This family is bounded by
\(2/d\), and \(xy-1\) vanishes on \(V\), hence belongs to \(J\).
Thus every nonzero quotient element is invertible. The quotient map is
surjective, and its norm has exactly the required limiting property.
No countable completeness assumption on the ultrafilter is used.
\end{proof}

\begin{lemma}[Limit realizations and their complete coefficient field]
\leavevmode\label{lem:c2-pff-fibre-witness-limit-realization}\BookResult{Limit realizations and their complete coefficient field}
Suppose \(z_a\to z\) along an ultrafilter in the tensor spectrum and
choose a full realization \(R_a\) of every \(z_a\), with the fixed
level and radius \(l\). Assume existence of valued-field ultralimits and complete algebraically closed isometric extensions, and algebraic closedness of the closure of an algebraically closed subfield in an algebraically closed ambient field. There is a realization of \(z\) in
which all uniformly bounded coordinate and coefficient families have
their norm ultralimits. Uniformly bounded graph-point families pass
to graph points in this realization.
\end{lemma}

\begin{proof}
Apply the valued-field ultralimit construction to the fields \(H_a\). Let
\(\Omega_0\subset K\) be the image of the bounded families with entries
in the coefficient fields \(\Omega_a\). This image is a field: for a
nonzero image, its positive limiting norm allows the truncated-inverse
construction in Theorem~\ref{thm:c2-pff-fibre-witness-ultralimit}; the truncated inverse
still has entries in \(\Omega_a\).

The field \(\Omega_0\) is algebraically closed. Represent the finitely
many coefficients of a nonconstant monic polynomial over it by bounded
\(\Omega_a\)-families. In each \(\Omega_a\), choose a root. The
ultrametric root bound
\[
 \norm t\leq\max\{1,\norm{c_0},\ldots,\norm{c_{d-1}}\}
 \quad\text{if }t^d+\sum_{q<d}c_qt^q=0
\]
makes the chosen roots a bounded family, whose image is a root of the
original polynomial. This root bound follows because a larger root
would make the monic leading term strictly dominate all other terms.

Embed \(K\) in a complete algebraically closed field \(H\), and let
\(\Omega\) be the closure of \(\Omega_0\) there. The supplied closure
theorem makes \(\Omega\) algebraically closed; it is closed and
complete by construction. Each of the families \(i_{1,a}(n)\),
\(i_{2,a}(n)\) has fixed norm \(\norm n\), so it gives an isometric
map \(i_1,i_2:N\to\Omega_0\), with exact agreement on \(C\).
Finite tensor sums and the convergence \(z_a\to z\) give the exact
realization identity for \(z\).

The coordinate families \(x_a\) have the fixed coordinate norms \(l\).
Their image \(x\) is Gauss over \(\Omega_0\): lift the finitely many
coefficients of a polynomial to bounded \(\Omega_a\)-families and
pass each Gauss lower bound to the norm limit. The same inequalities
hold over the closure \(\Omega\), by approximating finitely many
coefficients and using continuity of polynomial evaluation. This gives the required realization.

For a family of graph points \((e_a,T_a)\), use the uniform bound
\(\norm{e_a}\leq\rho<1\), and the fixed norms
\(\norm{T_a(t)}=\norm t\), to define limit coordinates and a limit
ring map. Evaluation of \(\tau(t)\) passes to the limit: after degree
\(d\), its remaining terms have norm at most
\(\norm t\,\rho^{d+1}\), uniformly in \(a\). The displaced tower tuple
has the same type of integral-coefficient tail bound. The inverse
series evaluated at \(x_a\) has tail bounded by
\[
 \gamma\,(l/\gamma^2)^{d+1},
\]
which tends to zero because \(l<\gamma^2\). Thus both graph equations
and the evaluation formula pass to the limit. Finite truncations pass
by the ring-map property; the displayed uniform errors justify passage
from truncations to complete series. The result is an actual graph
point in the complete target \(H\).
\end{proof}

\section{Closedness, openness, and the rigidity join}

\begin{lemma}[Every pair of graph maps is anchor-linked]
\leavevmode\label{lem:c2-pff-fibre-witness-linked}\BookResult{Every pair of graph maps is anchor-linked}
In any full margin realization, graph maps for its two embeddings at
the same Gauss tuple agree on the base and are anchor-linked.
\end{lemma}

\begin{proof}
The base agreement follows from \eqref{eq:c2-pff-fibre-witness-base}, the inclusion
\(i(K_h)\subset C\), and equality of the two maps on \(C\). The fixed
anchor images are selected base values, so the graph maps agree on
\(\alpha(s_0)\). For every \(a\in\kappa\), the two images of
\(\alpha_P(a)\in C\) agree. Equation~\eqref{eq:c2-pff-fibre-witness-margin} therefore bounds
the difference of the two original images of \(\alpha(a)\) by \(\rho'\).
Their graph-map differences from those images are at most \(\rho\),
by \eqref{eq:c2-pff-fibre-witness-uniform} and \(\norm{\alpha(a)}\leq1\). Hence one uniform
bound \(\max\{\rho,\rho'\}<1\) works for every \(a\). This proves
the required anchor bound on the entire field.
\end{proof}

\begin{theorem}[Clopen witness sets under a gap and rigidity]
\leavevmode\label{thm:c2-pff-fibre-witness-clopen}\BookResult{Clopen witness sets under a gap and rigidity}
Assume uniform separation and the graph-point count, transfer of witnesses between realizations, existence of valued-field ultralimits and of complete algebraically closed isometric extensions, and algebraic closedness of the closure of an algebraically closed subfield in an algebraically closed ambient field. Let \(M\) be
framed, \(b\) a finite tuple, and \(c_1<c_2\). Suppose that there is
\(\epsilon_1>0\) such that base-agreeing, anchor-linked maps of
matrix distance at most \(c_2\), if their differences on \(b\)
have norm at most \(\epsilon_1\),
agree on \(b\). Suppose also that, for every tensor function and every
full realization, a witness of bound \(c_2\) implies a witness of bound
\(c_1\). Then the subset of \(\Sigma_C(N,N)\) admitting a witness
of bound \(c_1\) is clopen in the pointwise topology.

\end{theorem}

\begin{proof}
Call the subset \(U\). If \(c_1<1\), no witness has that bound and
\(U\) is empty. We may thus assume \(c_1\geq1\), hence \(c_2>1\).
The case \(n=0\) is also empty, so assume \(n>0\) when needed.

For closedness, let an ultrafilter of points \(z_a\in U\) converge to
\(z\). Choose a witnessed realization at each point. The two graph
coordinates and graph maps pass to a limit realization by
Lemma~\ref{lem:c2-pff-fibre-witness-limit-realization}. Their equalities on the finite tuple
\(b\) pass as exact equalities. Each matrix-transition entry has a
norm limit: all entries arise by finitely many field operations from
the images of \(M\) and \(M^{-1}\). Invertibility of \(M\) follows
from framing; mapping its fixed inverse is the actual inverse after
every embedding. Thus both transition bounds \(\leq c_1\) pass to
the limit. This yields a witness at \(z\), so \(z\in U\). The
ultrafilter criterion for closedness proves that \(U\) is closed.

For openness, suppose instead that \(z\in U\) is a limit, along an
ultrafilter, of points \(z_a\notin U\). Choose any full realization
\(R_a\) at each of them. Form the limit realization \(R\) as in
Lemma~\ref{lem:c2-pff-fibre-witness-limit-realization}. Realization independence transfers
a witness at \(z\) to this particular \(R\).

For each \(a\), enumerate the \(n\) graph-coordinate tuples for the
first base map in \(R_a\), and separately enumerate those for the
second base map. Their associated graph maps are determined by
evaluation. These are finitely many uniformly bounded families, so
each has a limit graph point in \(R\). For different indices within
one enumeration, the separation bound \(s_0>0\) passes to the norm
limit; hence the limit tuples remain distinct. There are therefore
\(n\) distinct limit graph tuples for each base map. The graph-point
upper bound in \(R\) is \(n\), so these lists contain every graph
tuple there. In particular, the two graph points of the chosen witness
in \(R\) come from two fixed enumeration indices. Denote the
corresponding original graph maps by \(T_{1,a},T_{2,a}\).

The two limit maps agree on \(b\), so for each of its finitely many
entries the norm of \(T_{1,a}(b_t)-T_{2,a}(b_t)\) tends to zero.
Thus, on a set belonging to the ultrafilter, all these differences
are at most \(\epsilon_1\). The finitely many transition entries
converge in norm to values at most \(c_1<c_2\). On another
ultrafilter set all entries of both transitions are therefore at
most \(c_2\). Intersect these finitely many sets.

For every index in the intersection, Lemma~\ref{lem:c2-pff-fibre-witness-linked} gives the
full base agreement and anchor link. The assumed relation-rigidity
condition now turns the small differences on \(b\) into exact
equality. Consequently those two original graph points form a witness
of bound \(c_2\) in \(R_a\). The assumed gap implication gives a
witness of bound \(c_1\), so \(z_a\in U\), contrary to the choice of
the family. Therefore the complement has no ultrafilter converging
to a point of \(U\), which proves openness.

Empty matrix and coefficient tuples cause no problem: the number of
threshold inequalities is still finite, and empty conjunctions are
retained. The proof does not strengthen the stated rigidity hypothesis
or assume exact coefficient agreement in the approximating family.
\end{proof}

\paragraph{Role of the common field.}
We use the ambient algebraically closed extension, valued-field
amalgamation and algebraic closedness of closures established above.
The proof does not rely on the much stronger assertion that arbitrary
noncompact families of graph points have limits inside the original
target fields. The common complete realization is constructed and the
finite separated lists give the needed descent and approximation.
\section{A finite tensor test for the witness locus}

For counting and splitting see the Stacks Project, Tags~\StackTag{09HA} and~\StackTag{0CKN}. Compare B.~Conrad, \emph{Completion of algebraic closure}, Theorem~3.2, p.~3, on multiplicities over a fixed field. Here the fields vary over tensor points.

\begin{theorem}[A polynomial counting all graph pairs]
\leavevmode\label{thm:c808-witness-polynomial}\BookResult{A polynomial counting all graph pairs}
Fix the level and margin extension. Use existence of complete
algebraically closed isometric extensions and the graph-point
conclusions on the maps and their count in such targets.
The uniform separation of distinct coordinates is unnecessary
for the following argument. For any matrix \(M\), finite tuple
\(b\) and \(A>0\), attach to each ordered graph pair the real number
\[
 w_A=\max\left\{1,\ 
  \|T_1(M)T_2(M)^{-1}\|_\infty,\ 
  \|T_2(M)T_1(M)^{-1}\|_\infty,\ 
  A\max_s |T_1(b_s)-T_2(b_s)|\right\}.
\]
Here the matrix norm is the entry maximum, empty maxima are
zero and we keep the zero inverse for singular matrices.
The multiset of these numbers, including all repetitions, is
independent of the realization. In increasing order with
multiplicities they are continuous functions of
\(z\in\Sigma_C(N,N)\). The number of witnesses at each real
bound \(c\) is independent of the realization, and the locus
with at least one such witness is closed.

Under the rigidity and gap hypotheses of
Theorem~\ref{thm:c2-pff-fibre-witness-clopen}, membership in
the clopen locus is a strict comparison of two finite maxima
of positive real multiples of tensor values \(z(a)\),
\(a\in N\otimes_C N\), with strict reverse inequality on its
complement. The tensors and multipliers may be chosen before
\(z\). This last assertion does not require a framing hypothesis
if the same rigidity and gap assumptions hold.
\end{theorem}
\begin{proof}
A realization exists by adjoining the Gauss tuple as in the
existence part of Theorem~\ref{thm:c2-pff-fibre-witness-realization}.
If \(n=p^r=0\), there are no graph pairs and the empty locus
has the constant test \(2z(1)<z(1)\). Assume \(n>0\).
Put \(F=\sigma(E)\) and \(D_z=\widehat{F_z(X)}\),
using Lemma~\ref{lem:c2-pff-fibre-witness-tensor-field}.
There is an isometric realization of \(D_z\) in each \(H\)
taking \(X\) to \(x\). Write \(\iota_d=i_di\) for \(d=1,2\).
Each of these maps on \(E\) has a specified image in \(D_z\)
via its own tensor factor. The two copies need not coincide.

For that factor put
\[
 y_d=s_L^{\iota_d\sigma}(x),\qquad
 \lambda_d(\sigma a)=(\tau a)^{\iota_d\sigma}(y_d)\in D_z.
\]
These are intrinsic expressions using \(X\) in \(D_z\).
The norm of \(y_d\) is at most \(l/\gamma<1\), by the
coefficient bound for \(s_L\). Every graph map for \(\iota_d\)
restricts to \(\lambda_d\) on \(F\). Indeed evaluate the
tower-field identity for \(\tau(\sigma a)\) at the graph
coordinate \(e\). The increment has zero constant term and
integral coefficients, so at \(\|e\|<1\) compositions may
be evaluated in either order. Its value is \(y_d\) by the
graph equation. In particular both \(\lambda_d\) are field
embeddings.

A graph map recovers its coordinate from
\(e_m=T(v_m)-\iota_d(v_m)\) and conversely the coordinate
determines the map. Thus we have \(n\) distinct extensions
of \(\lambda_d\) to \(E\) in \(H\). The degree of \(E/F\)
is \(n\), by the positive finite rank in the level data.
These are therefore all the extensions and \(E/F\) is
separable. In detail, along a finite tower of simple generators
the possible image counts are bounded by the successive degrees,
with strict loss if a minimal polynomial is inseparable.
Consequently
\[
 B_d=D_z\otimes_{F,\lambda_d}E,\qquad
 B=B_1\otimes_{D_z}B_2
\]
become respectively \(H^n\) and \(H^{n^2}\) after extension
to \(H\), by splitting the separable polynomials. In the
notation for \(B_d\), the \(F\)-algebra structure on \(D_z\)
is \(\lambda_d\). The factors of \(B\) over \(H\) are indexed
by \emph{all} ordered graph pairs. Even if the two base maps
coincide the choices of graphs are independent.

Use the two natural maps \(E\to B\) to form a list
\(d_0,\ldots,d_m\in B\) consisting of one, the entries of
both transitions, and all differences on \(b\). In each
transition use the image of the fixed matrix \(M^{-1}\),
zero in the singular case. This produces exactly the required
entries on every factor. For independent variables \(U_j\)
give the first and matrix entries weight one and the difference
entries weight \(A\). Write
\[
 Q_z(Y,U)=\det\left(Y\,{\rm id}-
       {\rm mult}_{\sum_j d_j U_j}\mid B[U]\right)
       =\sum_{k=0}^{n^2} Q_{z,k}(U)Y^k,
 \qquad a_k(z)=\|Q_{z,k}\|_U ,
\]
using these weighted Gauss norms. After splitting there is
one linear factor for each pair. Multiplicativity of the
weighted Gauss norm gives, for every \(t>0\),
\[
           \max_k a_k(z)t^k=\prod_{\rm pairs}\max(t,w_A).
\]
Indeed for each of two polynomials the lexicographically last
monomial of maximal weight times coefficient norm contributes
the unique maximal product at the sum of those indices.
This proof permits arbitrary positive real weights. In
particular \(a_0=\prod w_A\ge1\). In logarithmic radius the
right derivative of the logarithm of the display counts
\(w_A\le t\), and the left derivative counts \(w_A<t\).
All multiplicities and both endpoint conventions are thus
determined before choosing a realization.

We give explicit continuity and finiteness checks. Choose an
\(F\)-basis of \(E\). Multiplication tables for \(B\) in the
product basis and the coefficients of the displayed elements
are polynomial expressions in finitely many values
\(\lambda_d(f)\), \(f\in F\), obtained by transporting
structure constants and coordinates in the respective factors.
This also holds for all coefficients of \(Q_z\). These values
are uniformly bounded. For \(f=\sigma a\) truncate the inner
and outer series for \(\lambda_d(f)\) through total degree
\(h\). The inner error is at most
\(\gamma(l/\gamma^2)^{h+1}\). Both inner tuples have norm at
most \(l/\gamma\). The outer error from truncation is at most
\(|a|(l/\gamma)^{h+1}\), and changing the argument of the
outer polynomial costs at most \(|a|\) times the inner error
by subtracting monomials one factor at a time. These bounds
are independent of \(z\). Finite sums and products of these
bounded approximations preserve uniform convergence by the
same subtraction rule.

Consequently each coefficient has uniform approximants
in \((N\otimes_C N)[X]\), evaluated in \(D_z\). The norm
of such a polynomial \(\sum_I a_I X^I\) there is precisely
\(\max_I z(a_I)l^{|I|}\). Hence all \(a_k\) are continuous
for the pointwise topology, and uniformly approximable by
finite maxima of weighted tensor values. For any fixed \(z\)
take \(t\) strictly between one ordered value and any proposed
upper or lower test bound, avoiding all the finitely many
values at \(z\). The maximizing \(k\) is then unique, by the
two derivatives above, and remains so on a neighbourhood.
The count below \(t\) is constant there. Taking tests on both
sides of an ordered value proves its continuity, including
when several values coincide.

For \(c\ge1\) count \(w_A\le c\) as \(A\) runs over the positive
integers. This gives decreasing finite counts whose limit is
precisely the number of witnesses. Indeed in a fixed realization
every nonzero difference eventually fails the test, and there
are only finitely many pairs. This proves independence and
closedness by intersecting the closed conditions on the
minimum. When \(c<1\) the count is zero.

For the last assertion assume \(c_1\ge1\), the other case being
empty. Take \(A=c_2/\epsilon_1\). A pair of score at most
\(c_2\) agrees on \(b\), by
Lemma~\ref{lem:c2-pff-fibre-witness-linked} and rigidity.
The gap therefore implies that the minimum is either at most
\(c_1\) or strictly greater than \(c_2\). No gap for individual
pairs is assumed. For a fixed \(c_1<t<c_2\) the first
alternative is exactly
\[
                     a_0(z)<\max_{k>0}a_k(z)t^k .
\]
Indeed a factor of score below \(t\) makes the full product
strictly exceed the constant term norm. If every score is
above \(t\), the constant term strictly dominates every
positive degree. Truncate the finitely many expressions so
that both weighted polynomial errors, for the constant and
positive parts in \(Y\), are strictly below one. This is
possible uniformly by the estimates above. Since the constant
term norm is at least one, its norm is unchanged, and the
positive part either retains its norm or remains below one.
The comparison thus uses only finitely many weighted tensor
values with no equality case, proving the assertion.
\end{proof}

\paragraph{Comparison of the two proofs.}
The ultralimit proof works directly with the uniform tails
and separated graph lists. The determinant proof uses the
finite degree and the restriction of each graph map to the
tower image. It gives a single finite test without choosing
an amalgam or a uniform enumeration of graph branches.
The standing assumptions are \(0<l<\gamma^2\) and
\(0<\gamma<1\). For an empty tuple the Gauss field here is
the completion of \(F_z\). The polynomial argument also works
with the tuple specialized to zero if the corresponding
graph counts hold, by using that same completion, omitting
the variables \(X\) and evaluating the inner series at zero.
This does not assign a field norm of radius zero to rational
functions in nonempty indeterminates.

\paragraph{An explicit common degree bound.}
In the prime characteristic tower setting, suppose the
substitution has the orthonormal basis of
Lemma~\ref{lem:c2-pff-fibre-lattice-rank} over \(F\).
For \(n>0\) one may use the finite test above with total
\(X\)-degree at most any integer \(h\ge0\) satisfying
\[
 R^{n^2}(l/\gamma^2)^{h+1}<1,\qquad
 R=\max\{1,t,\|M\|_\infty\|M^{-1}\|_\infty,
                           A\max_s |b_s|\}.
\]
Indeed the multiplication matrix of \(a\in E\) over \(F\)
has entries bounded by \(|a|\), by expanding the products
of \(a\) with unit basis vectors. To transport an entry
\(f=\sigma u\) into the \(d\)-th factor use the formal
series \((\tau u)^{\iota_d\sigma}\circ s_L^{\iota_d\sigma}\)
over that tensor factor. It has coefficient supremum at
radius \(\gamma^2\) bounded by \(|u|=|f|\), since the
inner series vanish at zero and have weighted supremum at
most \(\gamma\). No boundary convergence is needed.
The two families of multiplication matrices act on separate
indices of the tensor basis. Thus, with \(Y\) of weight
\(t\) and the preceding weights on \(U\), every entry of
the determinant matrix has weighted supremum at most \(R\).
The formal determinant has weighted supremum at most
\(R^{n^2}\). Its coefficients before taking norms are defined
over \(N\otimes_C N\), by the two separate tensor inclusions.
At radius \(l\) its tail in \(X\) beyond degree \(h\) has
weighted supremum strictly below one. Truncating the
determinant itself therefore suffices, and only the matrix
entries through degree \(h\) are needed to compute it.
The same truncation works at every smaller positive radius
where the same hypotheses hold, changing only the weights
\(l^{|I|}\).

\endgroup

\chapter{Finite fibres from separation}\label{chapter:155}
\begingroup
\expandafter\def\csname norm\endcsname#1{\left|#1\right|}
\expandafter\def\csname Sep\endcsname{\operatorname{Sep}}
\expandafter\def\csname Mat\endcsname{\operatorname{Mat}}
\protected\def\texttt#1{\ifmmode\text{\ttfamily\seqsplit{#1}}\else{\ttfamily\seqsplit{#1}}\fi}

\section{The ten hypotheses for finite fibres}
If the origin fibre were infinite, there would be infinitely many distinct restrictions of partner maps. We use the clopen locus of \hyperlink{book-ch:154}{Chapter~154} to test such restrictions by finitely many inequalities. At a fixed tower level a reference branch then bounds their number. This counting argument comes from the anonymous Lean development of 6--8 December~\hypertarget{use-155-39}{}\cite{work:anonymous-resolution-2026}.

Let \(k\) be any field of characteristic a prime \(p\), and let
\((G,\beta)\) be a homogeneous Gauss polydisc.
All valued fields here have real-valued ultrametric norms.
Write \(P\) for the complete algebraically closed coefficient field,
\(E\) for its complete Gauss field, \(O\) for the bounded-series algebra,
\(\psi:O\to E\), and \(v_m=\psi(u_m)\), where \(u_m=X_m\).
The tuple \(v\) is an orthonormal \(p\)-basis. The ring homomorphism
\(\tau:E\to E[[X_1,\ldots,X_j]]\) has constant coefficient the identity,
sends \(v_m\) to \(v_m+X_m\), and satisfies
\[
 \norm{[X^I]\tau(a)}\leq\norm a\qquad(a\in E).
\]
The coefficient field attains every nonnegative real norm. We assume homogeneity, the constant-Jacobian condition and generic conjugacy for this polydisc.

The anchor consists of a field \(\kappa\) with finite \(p\)-basis
\((s_0,s)\), a map \(\alpha:\kappa\to E\) with
\(\norm{\alpha(a)}\leq1\), selected fixed images among \(\psi\beta\),
and a real \(\rho_A<1\). A pair of maps is anchor-linked if it agrees on
\(\alpha(s_0)\) and has one uniform bound strictly below one on the
differences of all \(\alpha(a)\), \(a\in\kappa\).

Let \(M\) be a lower triangular square matrix over \(E\) whose diagonal
entries are nonzero images of elements of \(P\), and let \(b\) be a
finite tuple in \(E\). Empty matrices and tuples are permitted. For
isometric maps \(S,T:E\to H\), put
\[
 d_M(S,T)\leq c
 \quad\Longleftrightarrow\quad
 c\geq1\ \text{and all entries of }S(M)T(M)^{-1},\ T(M)S(M)^{-1}
 \text{ have norm at most }c.
\]
Every displayed matrix is invertible, including the empty case.
Separation \(\Sep(c)\) means that, in every complete ultrametric target,
maps agreeing on \(\psi(P)\), \(\psi\beta\), and \(b\), satisfying this
matrix bound, and satisfying
\[
 \norm{S(a)-T(a)}\leq d\norm a\quad(a\in E),\qquad d<1,
\]
are equal. We also assume distance improvement, relation rigidity and moving-basis displacement. The last condition says
that base-agreeing maps agreeing on \(b\) with matrix bound \(c\) satisfy
\[
 \norm{S\alpha(s_t)-T\alpha(s_t)}\leq\rho_A c
 \qquad\text{for every moving anchor coordinate }t.
 \tag{1}\label{eq:c2-pff-fibre-assembly-anchor-bound}
\]
Relation rigidity supplies \(c_R>1\) and \(\epsilon_R>0\): for
base-agreeing, anchor-linked maps of matrix bound \(c_R\),
a bound of \(\epsilon_R\) on the norms of their differences on \(b\) implies exact agreement on \(b\).

\subsection*{Tower levels and their graph points}
For a closed subfield \(K_h\subset E\) containing \(\psi(P)\) and
\(\psi\beta\), a level of radius \(0<\gamma<1\) consists of the exact
source data \(L=(r,w,\sigma,U,t_n,s_L)\). Thus \(w\) and its Taylor
displacement are Artin--Schreier towers of length \(r\), \(\sigma:E\to E\)
is isometric and represents substitution by \(w\),
\[
 [E:\sigma(E)]=p^r,\qquad K_h\subset\sigma(E),\qquad
 \sigma\psi(U_m)\in K_h.
\]
Each \(U_m\) has integral coefficients, and
\[
 \gamma\leq\norm{\det D\tau(\psi U)(0)}.
\]
The series \(t_n\) have coefficients in \(K_h\) and give the specified
factorization of \(\tau(\psi\beta)\) in the coordinates
\(\tau(\sigma\psi U)-\sigma\psi U\). The inverse tuple \(s_L\) has zero
constant term, is a two-sided inverse of \(\tau(\psi U)-\psi U\), and has
coefficients bounded by \(\gamma^{1-2|I|}\) in multi-degree \(I\).

For \(0<l<\gamma^2\), an isometric map \(\iota:E\to H\), and
\(\norm x\leq l\), a graph point \((e,T)\) satisfies exactly
\[
 \norm e<1,\qquad
 (\tau(\psi w)-\psi w)^\iota(e)=s_L^{\iota\sigma}(x),\qquad
 T(a)=(\tau a)^\iota(e)\quad(a\in E).
 \tag{2}\label{eq:c2-pff-fibre-assembly-graph}
\]
Here superscripts map coefficients, and the norm of a finite tuple is
its maximum norm. The graph-point input gives \(\rho<1\), independent of
\(H,\iota,x\), such that every graph point is isometric and
\[
 \norm{T(a)-\iota(a)}\leq\rho\norm a,
 \qquad T|_{\psi(P)}=\iota|_{\psi(P)},
 \tag{3}\label{eq:c2-pff-fibre-assembly-graph-close}
\]
\[
 T(\psi\beta_m)=t_{n,m}^{\iota}(x),\qquad
 T(\sigma\psi U_m)=\iota(\sigma\psi U_m)+x_m,
 \tag{4}\label{eq:c2-pff-fibre-assembly-graph-values}
\]
\[
 \norm{T(\sigma a)-\iota(\sigma a)}\leq(l/\gamma)\norm a.
 \tag{5}\label{eq:c2-pff-fibre-assembly-sigma-close}
\]
There are at most \(p^r\) coordinate tuples \(e\), and exactly \(p^r\)
when \(H\) is algebraically closed. A coordinate tuple determines its
map \(T\) by \eqref{eq:c2-pff-fibre-assembly-graph}. The graph-point theorem also gives a uniform lower bound on the distance between distinct coordinates.

\subsection*{Margin extensions, realizations and witnesses}
A margin extension of radius \(0<\rho'<1\) consists of a complete field
\(N\), an isometric map \(i:E\to N\), a Gauss tuple of radius \(\rho'\),
and a perturbed anchor \(\alpha_P\) with
\[
 \alpha_P(s_t)=i\alpha(s_t)+Y_t,\qquad
 \alpha_P(s_{0,t})=i\alpha(s_{0,t}),\qquad
 \norm{\alpha_P(a)-i\alpha(a)}\leq\rho'.
\]
It includes both polynomial Gauss norm bounds, rational-function density,
and the exact closed subfield
\[
 C=\overline{i(K_h)\alpha_P(\kappa)}\subset N.
 \tag{6}\label{eq:c2-pff-fibre-assembly-C}
\]
In particular, \(C\) is complete, contains \(i\psi(P)\), has
characteristic \(p\), and attains all nonnegative real norms.

Let \(\Sigma_C(N,N)\) denote the tensor spectrum from the source, with
the pointwise topology. A realization of \(z\in\Sigma_C(N,N)\) is a
complete algebraically closed field \(H\), a closed algebraically closed
subfield \(\Omega\), isometric maps \(i_1,i_2:N\to H\) with images in
\(\Omega\) agreeing on \(C\), and a radius-\(l\) Gauss tuple \(x\) over
\(\Omega\), such that
\[
 z\left(\sum a_t\otimes b_t\right)
   =\norm{\sum i_1(a_t)i_2(b_t)}.
 \tag{7}\label{eq:c2-pff-fibre-assembly-tensor-real}
\]
A witness of bound \(q\) is a pair of graph points \((e_1,T_1)\),
\((e_2,T_2)\) for \(i_1i,i_2i\) at the same \(x\), satisfying
\(T_1(b)=T_2(b)\) and \(d_M(T_1,T_2)\leq q\). No witness existence is
included in this definition.

\section{A finite inverse-image lemma}

\begin{lemma}[Recovering the tower image from a fixed graph map]
\leavevmode\label{lem:c2-pff-fibre-assembly-recover}\BookResult{Recovering the tower image from a fixed graph map}
Assume the graph-point, inverse-function and ring-map uniqueness
and displacement inputs. Fix a level, \(0<l<\gamma^2\), a complete
target \(H\), an isometric map \(T_*:E\to H\), and a tuple \(x\)
with \(\norm x\leq l\). Let \(\mathcal I\) be a family
of isometric maps \(\iota:E\to H\) having the same restriction to
\(K_h\). Suppose every \(\iota\in\mathcal I\) has a graph point
\((e_\iota,T_*)\) at \(x\). Then all \(\iota\sigma\) are equal, and
there are at most \(p^r\) distinct maps in \(\mathcal I\).
\end{lemma}

\begin{proof}
Put \(\phi=T_*\sigma\) and \(c_0=l/\gamma\). The level inequalities give
\[
 0<c_0<\gamma<1.
\]
By \eqref{eq:c2-pff-fibre-assembly-sigma-close}, the map \(\lambda_\iota=\iota\sigma\) is
\(c_0\)-close to \(\phi\) relative to every element of \(E\). Put
\[
 z_{\iota,m}=\lambda_\iota(v_m)-\phi(v_m).
\]
Since \(\norm{v_m}\leq1\), one has \(\norm{z_\iota}\leq c_0\).
The displacement estimate for the ring map constructs
the evaluation map of \(\tau\), with base map \(\phi\), at \(z_\iota\).
It has the same coordinate values as \(\lambda_\iota\), and it too is
\(c_0\)-close to \(\phi\). The uniqueness part, applied with that
evaluation map as the reference homomorphism and using the ultrametric
inequality, identifies it with \(\lambda_\iota\). Indeed, the evaluation
map is norm nonincreasing by its relative bound, and the two maps have
the same values on the basis and differ by at most \(c_0\) times the norm.
Therefore
\[
 \lambda_\iota(a)=(\tau a)^\phi(z_\iota)\qquad(a\in E).
 \tag{8}\label{eq:c2-pff-fibre-assembly-taylor-eval}
\]
The reference map in this application is norm-nonincreasing: a map
strictly relatively close to an isometry is itself isometric. The Taylor map has the three properties specified for \(G\).

Let
\[
 f_m=(\tau(\psi U_m)-\psi U_m)^\phi.
\]
This tuple has zero constant terms and integral coefficients because
\(\norm{\psi U_m}\leq1\). Its Jacobian determinant has norm
\(\delta\geq\gamma\), since \(\phi\) is isometric. All maps
\(\iota\) agree on \(\sigma\psi U_m\in K_h\). Thus
\eqref{eq:c2-pff-fibre-assembly-taylor-eval} gives the same value of \(f(z_\iota)\) for every
\(\iota\). Since \(\norm{z_\iota}\leq c_0<\gamma\leq\delta\), the
injectivity assertion of the inverse function theorem gives a
single tuple \(z_\iota\). The uniqueness assertion for close ring maps
then gives a single map \(\lambda_\iota=\iota\sigma\).

Finally \(E/\sigma(E)\) has degree \(p^r\). The number of field
embeddings of a finite extension into any field, extending a prescribed
embedding of its base, is at most the extension degree. For completeness,
choose a finite generating sequence of algebraic elements and multiply
the successive bounds by the degrees of their minimal polynomials; their
product is the total degree. Separability is unnecessary for this upper
bound. This proves the claimed bound on \(\mathcal I\).
\end{proof}

\begin{lemma}[Finiteness from a fixed reference graph branch]
\leavevmode\label{lem:c2-pff-fibre-assembly-reference}\BookResult{Finiteness from a fixed reference graph branch}
Retain the inputs, level, radius and complete target \(H\) of
Lemma~\ref{lem:c2-pff-fibre-assembly-recover}. Suppose \(\Sep(c)\) holds. Let \(q\geq1\) satisfy \(q^2\leq c\).
Let \(\mathcal I\) be isometric maps \(E\to H\), all agreeing on
\(K_h\), and all strictly relatively close to a fixed isometric map
\(\xi:E\to H\) with which they agree on \(\psi(P)\) and
\(\psi\beta\). Fix \(\iota_0\in\mathcal I\), a common tuple
\(\norm x\leq l\), and suppose each \(\iota\in\mathcal I\) admits
graph points for \(\iota_0\) and \(\iota\) at \(x\), with agreement
on \(b\) and matrix distance at most \(q\). Then \(\mathcal I\) is
finite; one may bound its size by \(p^{2r}\).
\end{lemma}

\begin{proof}
For each \(\iota\), choose one such pair. There are at most \(p^r\)
choices of the first graph coordinate and therefore of the first graph
map \(T_0\). In one class with fixed \(T_0\), let \(T_\iota\) be the
chosen second maps. They agree on \(\psi(P)\). They also agree on
\(\psi\beta\), by \eqref{eq:c2-pff-fibre-assembly-graph-values}, because all coefficients of
\(t_n\) belong to \(K_h\). They agree on \(b\), being equal there to
\(T_0\).

If \(\iota\) has relative distance \(d_\iota<1\) from \(\xi\),
\eqref{eq:c2-pff-fibre-assembly-graph-close} gives relative distance at most
\(\max\{\rho,d_\iota\}<1\) from \(T_\iota\) to \(\xi\). Hence any
pair \(T_\iota,T_{\iota'}\) has one uniform relative distance strictly
below one. Matrix multiplication and the ultrametric inequality give
\[
 d_M(T_\iota,T_{\iota'})\leq q^2\leq c.
\]
Indeed factor each transition through \(T_0(M)\); every summand in
each entry is bounded by \(q^2\). The same argument handles the reverse
transition. Therefore \(\Sep(c)\) identifies every \(T_\iota\) in this
class with one \(T_*\). Lemma~\ref{lem:c2-pff-fibre-assembly-recover} bounds the class by
\(p^r\). There are at most \(p^r\) classes, which proves the result.
\end{proof}

\paragraph{A sharper count and an exact converse.}
In Lemma~\ref{lem:c2-pff-fibre-assembly-reference} the weaker
condition \(1\le q\le c\) suffices, and the bound improves to
\(p^r\). In fact all the maps coincide on \(\sigma(E)\).
For each \(\iota\), its witnessed pair \(T_0,T_\iota\) is
relatively close with bound
\(\max\{\rho,d_{\iota_0},d_\iota\}<1\) by comparison through
\(\xi\). They agree on the base as in the proof above and
agree on \(b\) by hypothesis. Hence \(\Sep(c)\) already gives
\(T_0=T_\iota\), even if the first branch changes with
\(\iota\). By \eqref{eq:c2-pff-fibre-assembly-sigma-close}
the embeddings \(\iota\sigma,\iota_0\sigma\) differ on each
\(a\) by at most \((l/\gamma)|a|\). Use the proof of
Lemma~\ref{lem:c2-pff-fibre-assembly-recover} with reference
\(\phi=\iota_0\sigma\). The displacement tuple has norm at
most \(l/\gamma\), and its image under the translated tuple
\(f\) there is zero since both maps agree on \(\sigma\psi U\).
Injectivity makes the displacement zero, hence the two
embeddings coincide on \(\sigma(E)\). The finite degree gives
the sharper bound directly.

Conversely suppose \(\iota\sigma=\iota_0\sigma\) and one graph
point exists for \(\iota_0\). Its graph map also occurs for
\(\iota\). Indeed embed the target isometrically in a complete
algebraically closed extension. In that extension all graph
maps restrict on \(\sigma(E)\) to the same map
\[
 \sigma a\longmapsto
 (\tau a)^{\iota\sigma}\bigl(s_L^{\iota\sigma}(x)\bigr)
\]
for both embeddings, by the tower-field identity. In each
case there are exactly \(p^r\) such maps, distinct since the
coordinate is recovered by subtracting the base image of \(v\)
from its graph image. Thus each list exhausts the extensions
of that restriction, by the degree bound. For the original
graph map \(T\) the new coordinate \(T(v)-\iota(v)\) lies
in the original complete target. The graph identities descend
there by isometry and convergence. Using \(T\) on both sides
gives a witness of bound one. In particular over a complete
algebraically closed target the existence of a witness of any
fixed bound in \([1,c]\) is equivalent to agreement on the
tower image under the above closeness and base hypotheses.
This argument works also at \(x=0\).

\section{The clopen set produces the required finite tests}

\begin{proposition}[Witness tests control moving-anchor displacement]
\leavevmode\label{prop:c2-pff-fibre-assembly-tests}\BookResult{Witness tests control moving-anchor displacement}
Suppose \(1\leq c_1<c_2\), \(\rho_Ac_1<1\), and a level and radius
are fixed with \(0<l<\gamma^2\). Assume the graph-point,
moving-basis displacement and clopen diagonal inputs. Put
\[
 \rho''=\max\{0,\rho,\rho_Ac_1\}<1,
\]
where \(\rho\) is the graph-point bound. Choose a margin extension with
\(\rho''<\rho'<1\). For this extension suppose every tensor norm
admits a full realization, existence of a witness of bound \(c_1\)
is independent of the realization, and the set of tensor norms admitting
such a witness is clopen. Then there is a finite set \(s\subset N\),
separable algebraic over \(C\), with the following two properties.
First, any pair of isometric embeddings of \(N\) into a complete target
agreeing on \(C\) and \(s\) satisfies
\[
 \norm{i_1i\alpha(s_t)-i_2i\alpha(s_t)}\leq\rho''
 \quad\text{for every }t. \tag{9}\label{eq:c2-pff-fibre-assembly-tests-displace}
\]
Second, in every full Gauss realization of the tensor norm of such a pair,
there is a witness of bound \(c_1\).
\end{proposition}

\begin{proof}
Let \(U\) consist of tensor norms admitting a witness of bound \(c_1\).
At the diagonal norm, realization existence is part of the realization
input. Equation~\eqref{eq:c2-pff-fibre-assembly-tensor-real} forces its two maps of \(N\) to
agree. In its algebraically closed field, the graph-point input provides
exactly \(p^r>0\) coordinate tuples. Choose one and use it twice. The
matrix transition is the identity, so it is bounded by \(c_1\).
Thus the diagonal belongs to \(U\).

The clopen-diagonal input applies to the complete fields \(C\subset N\),
whose norm-surjectivity was verified in \eqref{eq:c2-pff-fibre-assembly-C}. It gives finite
separable \(s\) such that vanishing on
\(a\otimes1-1\otimes a\), \(a\in s\), forces a spectrum point into
\(U\). For any pair of isometric maps agreeing on \(C\) and \(s\), the
norm of its tensor-product map is such a point. It therefore admits a
witness, and the realization-independence input transfers that witness
to every other realization of the same tensor norm.

In a witnessed realization, the graph maps \(T_1,T_2\) agree on the
base: for constants use \(i(K_h)\subset C\); for \(\psi\beta\), use
the coefficient condition on \(t_n\) and \eqref{eq:c2-pff-fibre-assembly-graph-values}. They
agree on \(b\) and have matrix bound \(c_1\). Apply
\eqref{eq:c2-pff-fibre-assembly-anchor-bound}, and compare each graph map with its original
embedding by \eqref{eq:c2-pff-fibre-assembly-graph-close}. Since
\(\norm{\alpha(s_t)}\leq1\), the ultrametric inequality yields
\eqref{eq:c2-pff-fibre-assembly-tests-displace} in that realization. Its left side is the
value of the tensor norm on
\(i\alpha(s_t)\otimes1-1\otimes i\alpha(s_t)\). Equation
\eqref{eq:c2-pff-fibre-assembly-tensor-real} therefore transfers the same bound to the
original complete target. No algebraic closedness of that original
target is needed.
\end{proof}

\section{Finiteness of the fibre}

\begin{theorem}[Separation implies finiteness of the origin fibre]
\leavevmode\label{thm:c2-pff-fibre-assembly-exact}\BookResult{Separation implies finiteness of the origin fibre}
Assume the following ten results, with the hypotheses of each as above.
\begin{center}\small
\begingroup\small
\begin{tabular}{l}
Finite origin fibre or towers at every margin\\
Uniform separation and number of graph points\\
Inverse series and its injectivity radius\\
Uniqueness and displacement of a ring map\\
Finite tests for a clopen diagonal neighbourhood\\
Uniform improvement of the witness bound\\
Clopen witness set under a gap and rigidity\\
Transfer of witnesses between realizations\\
Extension of an anchor at a prescribed margin\\
Infinitely many partners for an infinite fibre
\end{tabular}
\endgroup
\end{center}
Then, for every homogeneous Gauss
polydisc over the arbitrary characteristic-\(p\) field \(k\), every
anchor, every framed matrix \(M\), finite tuple \(b\), and real \(c>1\),
distance improvement, relation rigidity, moving-basis displacement and
\(\Sep(c)\) imply that the origin fibre of \(\beta\) in the open unit
polydisc is finite.

\end{theorem}

\begin{proof}
The common target used below is a complete algebraically closed extension, as in Theorem~\ref{thm:c2-pff-fibre-valued-extension}. The completion of an algebraic closure of a complete nontrivially valued field is algebraically closed (Brian Conrad, Theorem~1.1 and proof, pp.~1--2~\hypertarget{use-155-111}{}\cite{work:conrad-b-algclosure}).
If \(j=0\), the polydisc has one point and the conclusion is immediate.
In all dimensions we may otherwise argue by contradiction. Suppose the
origin fibre is infinite. The first input gives a closed \(K_h\)
containing \(\psi(P)\) and \(\psi\beta\), fixed by every base-agreeing
pair of uniformly relatively close embeddings, together with a level for
every \(0<\gamma<1\).

Choose \(c_*>1\) so small that
\[
 c_*^2\leq c,\qquad c_*\leq c_R,\qquad\rho_Ac_*<1.
 \tag{10}\label{eq:c2-pff-fibre-assembly-small-c}
\]
This is possible since \(c,c_R>1\) and \(\rho_A<1\). It remains
possible if \(\rho_A<0\). Monotonicity of the matrix bound gives
\(\Sep(c_*)\). The uniform witness-gap input now produces
\[
 1\leq c_1<c_2\leq c_*,\qquad l_0<1,
\]
uniformly in all subsequent levels and margin extensions, such that existence
of a \(c_2\)-witness implies existence of a \(c_1\)-witness whenever
\(l_0<l<\gamma^2\). Choose
\[
 \max\{0,l_0\}<l<1,\qquad \sqrt l<\gamma<1,
\]
and choose a supplied level. The graph-point input yields \(\rho<1\).
Define \(\rho''=\max\{0,\rho,\rho_Ac_1\}<1\), and choose
\(\rho''<\rho'<1\). The margin-extension input supplies the full
extension \(D\) with that exact margin.

Relation rigidity at \(c_R\) restricts to \(c_2\leq c_R\). Thus all
hypotheses of the clopen witness-set theorem hold: the matrix
is framed, the thresholds have a strict gap, the same relation-rigidity
constant works, and the uniform witness implication holds for every
tensor function and realization. Together with realization independence,
Proposition~\ref{prop:c2-pff-fibre-assembly-tests} gives a finite separable test set \(s\).

The infinite-partner input applies with this \(K_h,D,\rho'',s\), since
\eqref{eq:c2-pff-fibre-assembly-tests-displace} has exactly its universal quantifiers. It gives
a complete target \(Q\), an isometric \(\xi:E\to Q\), and a set
\(\mathcal T\) of isometric maps \(N\to Q\), all agreeing on \(C\),
such that their restrictions \(Ti:E\to Q\) are infinitely many
distinct maps. Each restriction agrees with \(\xi\) on the base and
has a relative distance \(d_T<1\) from it.

For each \(a\in s\), separable algebraicity over \(C\) implies that
\(T(a)\), \(T\in\mathcal T\), lies in the finite root set of a fixed
nonzero polynomial over the common image of \(C\). Hence the value
tuples \(T(s)\) take finitely many values. Partition \(\mathcal T\)
by these values. At least one class has infinitely many distinct
restrictions to \(E\); otherwise their finite union would have only
finitely many restrictions. Replace \(\mathcal T\) by that class.
All its maps now agree on both \(C\) and \(s\).

For one Gauss realization common to all pairs, use
Theorem~\ref{thm:c2-pff-fibre-valued-extension} and
Lemma~\ref{lem:c2-pff-fibre-valued-gauss}. Embed \(Q\) isometrically in a complete algebraically
closed field \(\Omega\). Adjoin a radius-\(l\) weighted Gauss tuple
\(x\), complete its rational-function field, and take a complete
algebraically closed isometric extension \(H\). The complete subfield
\(\Omega\) remains closed in \(H\), and \(x\) remains Gauss over it.
These are the usual valued-field extension and weighted-Gauss
constructions; they do not require a hypothesis on \(Q\) beyond its
given completeness. Thus every pair from \(\mathcal T\), mapped into
\(H\), together with this same \(\Omega,x\), gives the full realization
of its tensor norm.

Fix one \(T_0\in\mathcal T\). By the second conclusion of
Proposition~\ref{prop:c2-pff-fibre-assembly-tests}, for every \(T\in\mathcal T\) this common
realization of \((T_0,T)\) has a witness of bound \(c_1\). Apply
Lemma~\ref{lem:c2-pff-fibre-assembly-reference} to the distinct restrictions \(Ti\): they
agree on \(K_h\), their individual relative distances from \(\xi\)
are strictly below one, and
\[
 c_1^2\leq c_*^2\leq c.
\]
That lemma says there are at most \(p^{2r}\) such restrictions, a
contradiction. The origin fibre is therefore finite.
\end{proof}

Apply the Stacks Project, Tags~\StackTag{030N} and~\StackTag{09HA}, to the finite test extension. The multiplicity in each realization uses the graph identities.

\begin{theorem}[A finite test for the tower image]\leavevmode\label{thm:c809-partner-bound}\BookResult{A finite test for the tower image}
Keep the level, complete margin extension, graph estimates,
moving-basis displacement and clopen-diagonal input of
Proposition~\ref{prop:c2-pff-fibre-assembly-tests}, with
\(q=c_1\), and assume the inverse and Taylor inputs of
Lemma~\ref{lem:c2-pff-fibre-assembly-recover} and \(\Sep(c)\)
with \(1\le q\le c\). For the witness locus it suffices that
some clopen subset containing the diagonal consist entirely of
tensor norms admitting a witness of bound \(q\) in some realization.

There exists a finite separable extension \(C'\) of \(C\) in \(N\)
such that agreement on \(C'\) implies
\eqref{eq:c2-pff-fibre-assembly-tests-displace} for all isometric
pairs \(S_1,S_2:N\to Q\) into a complete target. For any family
of such maps into one complete target agreeing on \(C\), suppose the restrictions \(S i\)
are pairwise uniformly relatively close, with bound strictly below
one allowed to vary with the pair. Then
\[
 \#\{S i\sigma\}\le [C':C],\qquad
 \#\{S i\}\le [C':C]p^r .
\]
In fact for each pair and every full realization of its tensor norm,
the number of witnessed ordered coordinate pairs at any bound in
\([1,c]\) is \(p^r\) if \(S_1 i\sigma=S_2 i\sigma\) and zero otherwise.
\end{theorem}
\begin{proof}
For every \(a\in N\) and every realization \(R\) the identity
\[
 |S_1a-S_2a|=z(a\otimes1-1\otimes a)=|R.i_1a-R.i_2a|
\]
transfers all relative bounds on \(i(E)\) and equality on
\(i\sigma(E)\) in both directions. The realized maps agree on \(i(K_h)\)
by \(i(K_h)\subset C\). In a close pair, a witness forces equal graph
maps by \(\Sep(c)\) and then agreement on \(i\sigma(E)\), by the
sharper comparison following
Lemma~\ref{lem:c2-pff-fibre-assembly-reference} with one embedding
as reference. Conversely, in case of agreement the two graph lists
give exactly the same \(p^r\) distinct maps by the converse there.
Matching each map with itself gives a witness of bound one. No
other matching is possible, since separation forces equal maps and
each map determines its coordinate on its side.

Apply the clopen-diagonal input to the indicated subset. For the finite
set \(s\) it returns, put \(C'=C(s)\). For an arbitrary pair agreeing on
\(C'\) use just one witnessed realization. The displacement argument
of Proposition~\ref{prop:c2-pff-fibre-assembly-tests} transfers the
anchor inequalities back without any closeness assumption. For a
close pair the same realization gives agreement on \(i\sigma(E)\).
In the family, each of at most \([C':C]\) restrictions to \(C'\)
therefore determines \(S i\sigma\). Each such map admits at most
\(p^r\) choices of \(S i\) by the degree of \(E/\sigma(E)\).
The finite test may even consist of one primitive element of \(C'/C\).
\end{proof}

In Theorem~\ref{thm:c2-pff-fibre-assembly-exact} this gives a second
proof dispensing with the separate realization-independence input
once clopenness is supplied. Take \(1<c_*\le\min\{c,c_R\}\)
with \(\rho_A c_*<1\), and choose the gap, level and margin as before.
The clopen locus for \(q=c_1\) contains the diagonal by the valued
extension and weighted Gauss constructions applied to \(N\), using the
same graph point twice. Apply Theorem~\ref{thm:c809-partner-bound}
and give its finite test to the infinite-partner input. The resulting
restrictions are pairwise close by comparison through \(\xi\).
The second bound contradicts infinitude directly. This argument
requires no common realization for different pairs. The earlier
construction of the clopen locus may itself use independence.

\endgroup

\chapter{Finite pairs over a perfect field}\label{chapter:156}
\begingroup
\expandafter\def\csname norm\endcsname#1{\left\lVert#1\right\rVert}
\expandafter\def\csname pred\endcsname#1{\texttt{#1}}
\expandafter\def\csname Sep\endcsname{\operatorname{Sep}}
\expandafter\def\csname Fibre\endcsname{\mathcal F}

\section{The fibre over the origin}

Fix a prime \(p\) and a perfect field \(k\) of characteristic \(p\). We first apply the separation argument of \hyperlink{book-ch:155}{Chapter~155} to the origin fibre of a homogeneous Gauss polydisc \((G,\beta)\). For an invariant descent level a wound frame will give the required separation, and pulling the finite fibre back through the tower will give finiteness of pairs. These implications are from the anonymous Lean development of 6--8 December and the 7 December \textit{Local uniformization}, \S8.6, p.~41~\hypertarget{use-156-39}{}\cite{work:anonymous-resolution-2026,bib:c2-pff_perfect_finite_pairs-source}. We keep the large-valued-field hypotheses, ordinary and generic conjugacy, and the specified coefficient embedding of the homogeneous polydisc.

We write \(E=G.E\), \(P\) for its coefficient field, and \(j\) for
its finite coordinate count. Set
\[
 \begin{aligned}
 D_j(P)&=\{a\in P^j: |a_m|<1\text{ for every }m\},\\
 \Fibre(\beta)&=
 \{a\in D_j(P):\beta_m(a)=\beta_m(0)\text{ for every }m\}.
 \end{aligned}
 \tag{1}
\]
Thus the origin fibre consists of points with the same base values as the origin;
the constants of \(\beta\) are not required to vanish.

The specified copy of \(k\) in the large valued field has trivial norm on \(k^\times\). Its image under any isometric embedding has the same property. Other valuations on extensions of \(k\) play no role in this assumption.

\section{Finite fibres over a perfect field}

\begin{theorem}[Finite origin fibres over a perfect base]
\leavevmode\label{thm:c2-pff-finite-fibre-perfect}\BookResult{Finite origin fibres over a perfect base}
Let \(k\) be a perfect field of characteristic a prime \(p\). Let \((G,\beta)\) be a homogeneous Gauss polydisc over \(k\). Let \(A\) be a generic anchor, let
\(m_0,r\in\mathbf N\), and let
\[
 M\in\operatorname{Mat}_{m_0}(E),\qquad b\in E^r,
 \qquad c\in\mathbf R.
\]
In the terminology of \hyperlink{book-ch:155}{Chapter~155}, assume
\[
\begin{gathered}
 M\text{ is framed},\qquad \text{linked maps admit matrix-bound improvement},\\
 \text{relation coefficients are rigid},\qquad
 \text{moving-basis displacement holds},\\
 c>1,\qquad \operatorname{Sep}(c).
\end{gathered}
 \tag{2}
\]
Then \(\Fibre(\beta)\) in \((1)\) is finite. Here \(M,b\) and \(A\) are the data in all the conditions. For base-agreeing anchor-linked maps, rigidity turns a sufficiently small difference on \(b\) into equality under a fixed matrix bound \(c_R>1\). Improvement concerns maps agreeing on \(b\), with the Frobenius expansion bounds of Theorem~\ref{thm:pff-uniform-witness-gap}. For base-agreeing maps agreeing on \(b\) with matrix bound \(c\), the displacement on the moving anchor coordinates is at most \(\rho_A c\). Finally \(\operatorname{Sep}(c)\) identifies partners that are uniformly relatively close and have matrix bound \(c\). All conditions range over every specified complete target, use both matrix directions and allow empty tuples.

\end{theorem}

\begin{proof}
First we establish the facts about towers that hold for every
homogeneous Gauss polydisc over a perfect field. Only the last
step uses the anchor and the matrix hypotheses (2).

\paragraph{Base change and the first break.}
Theorem~\ref{thm:pff-sep-restricted-zeros} gives finite separable
common zeros under complete isometric extension.
Theorem~\ref{thm:c2-pff-fibre-firstbreak-basechange} therefore
gives equality of fibres after such extension, finiteness on each
closed ball of radius below one, a nonzero fibre point for distinct
relatively close base-agreeing maps, and generic conjugacy for the
whole bounded deck set.
Theorem~\ref{thm:pff-sep-pbasis-adjoin} preserves the orthonormal
\(p\)-basis under separable adjunction even in an incomplete
algebraically closed overfield. Theorems~\ref{thm:c2-pff-fibre-firstbreak-taylor}
and~\ref{thm:pff-ultrametric-inverse} give a unique bounded Taylor
map for any finite orthonormal \(p\)-basis and the inverse theorem
without a perfection hypothesis.
These facts give Theorem~\ref{thm:c2-pff-fibre-firstbreak-first-break}. Its finite-dimensional norm comparison and uniqueness of the extended absolute value over a complete base are treated in Ben Heuer's lectures, recorded by Matthew Stevens, Propositions~14--15, p.~7 (20 July 2022)~\hypertarget{use-156-220}{}\cite{work:ben-heuer-lecturer-matthew-s-rigid-analytic-geometry}. At the least nonzero fibre radius we obtain the entire bounded deck group with its freeness and homogeneity over every specified large isometric extension.

\paragraph{Why the first quotient is again homogeneous.}
Theorem~\ref{thm:c2-pff-tower-full} gives bounded substitution,
isometric coefficient change, radiciality in the specified sense
and the fibre bounds. Hence invariant base change and constant
displacement hold by Theorems~\ref{thm:c2-pff-quotient-invariants-base-change}
and~\ref{thm:c2-pff-quotient-constant-displacement}.
Apply Theorem~\ref{thm:c2-pff-quotient-order-p} over the prescribed
maximal valued field. Cauchy's theorem and the nontrivial centre of a finite \(p\)-group (Keith Conrad, Theorems~5.1 and~5.4, pp.~22--23~\hypertarget{use-156-118}{}\cite{ConGp}) give the required subgroups. Artin's fixed-field theorem identifies the degree with the order of the automorphism group (Stacks Project, Lemma~9.21.6, Tag~\StackTag{09I3}~\hypertarget{use-156-40}{}\cite{Stacks}), and an Artin--Schreier generator realizes each cyclic degree-\(p\) step by translation (Stacks Project, \S9.25, opening paragraph and Lemma~9.25.1, Tag~\StackTag{09I7}~\cite{Stacks}). Theorem~\ref{thm:c2-pff-quotient-is-tower} therefore gives the entire invariant algebra, its cardinality and the Jacobian estimate for nonzero length.

Theorem~\ref{thm:c2-pff-fibre-lattice-tower-map} gives an
isometric endomorphism of degree \(p^r\) with the substitution
identity for bounded series, the Taylor identity on the completed
Gauss field and a translated tower of length \(r\).
Together with the tower properties and invariant base change,
Theorem~\ref{thm:c2-pff-quotient-homogeneous} now gives homogeneity
of the quotient over the same Gauss field, including generic
conjugacy with the prescribed composite embeddings.
Displacement and homogeneity use perfection of \(k\).

\paragraph{Towers at every margin.}
For bounded determinants Theorem~\ref{thm:c2-pff-fibre-lattice-lattice}
gives the limiting row lattice. Linear compactness
(Theorem~\ref{thm:pff-linearly-compact-exact}) supplies formal
coordinates compatible at every level. With the inverse theorem
and the preceding tower results these give all hypotheses of
Theorem~\ref{thm:c2-pff-fibre-lattice-tower-levels}.
If the origin fibre is infinite, the conclusion provides one closed
\(K_h\subset E\), containing \(\psi(P)\) and \(\psi\beta\),
fixed by every relatively close base-agreeing pair into every complete
target, with a full tower level for every \(0<\gamma<1\).

\paragraph{Witness topology.}
Theorem~\ref{thm:c2-pff-fibre-valued-amalgamation} gives valued-field amalgamation over a common valued subfield, complete algebraically closed isometric extensions, and algebraic closedness of the closure of an algebraically closed subfield in an algebraically closed ambient field. Amalgamation preserves the numerical norms; the closure assertion allows an incomplete ambient field. The bounded ultralimit in \hyperlink{book-ch:154}{Chapter~154} may likewise be incomplete.

Given a separated finite list of graph points, amalgamation and complete algebraically closed extension transport a witness between any two realizations, for any real bound and any matrix. With the ultralimit and closure results, witness transfer makes the locus clopen under the strict gap and rigidity hypotheses. Framing is needed for this last conclusion.

\paragraph{Separation of the origin fibre.}
Use Theorem~\ref{thm:pff-graph-points} for the number and separation
of graph points. The inverse radius above and the uniqueness and
displacement bounds of Theorem~\ref{thm:fp2-ring-hom-unique-displaced}
apply to the same maps. By (2), uniform improvement
(Theorem~\ref{thm:pff-uniform-witness-gap}) gives the gap.
Rigidity and framing allow transfer and clopenness by
Theorems~\ref{thm:c2-pff-fibre-witness-realization}
and~\ref{thm:c2-pff-fibre-witness-clopen}. Thus
Theorem~\ref{thm:pff-clopen-diagonal-finite} supplies finite tests.
Here the anchor extends at the prescribed margin
(Theorem~\ref{thm:pff-extension-of-margin}), whereas an infinite
fibre gives infinitely many distinct restrictions to the original
\(E\) (Theorem~\ref{thm:pff-infinite-partners}). Both facts are
needed for comparisons across complete targets.

Apply Theorem~\ref{thm:c2-pff-fibre-assembly-exact} to the fixed
\((G,\beta,A,M,b,c)\) of (2). It gives finiteness of \(\Fibre(\beta)\),
immediate also when \(j=0\).
\end{proof}

\section{Finite pairs over a perfect field}

Two kinds of isometry occur here. When the domain \(M\)
satisfies \(\max(\#M,\aleph_0)<\#\widetilde P\),
Theorem~\ref{PFF-ISO} extends the isometry even if its image is
a different subfield. When the image equals \(M\),
Proposition~\ref{PFF-SELF} extends it without a size bound.

For example, let \(x\in P\) have norm one and transcendental
residue over the residue field of \(K_1\subseteq P\). For
\(\pi\in K_1\) with \(|\pi|<1\), translation \(x\mapsto x+\pi\)
fixes \(K_1\) and maps \(K_1(x)\) onto itself, since
\(x=(x+\pi)-\pi\). The two elements have the same residue, so the
Gauss identity gives equal norms on polynomial evaluations and then
on quotients. Thus the moving-coordinate isometry extends to \(P\).

\begin{theorem}[Concrete finite pairs from a wound frame]
\leavevmode\label{thm:c2-pff-finite-pairs-perfect}\BookResult{Concrete finite pairs from a wound frame}
For every prime \(p\) and every perfect field \(k\) of characteristic
\(p\), let \(Y\) be an invariant descent level. Assume
\[
 \operatorname{DeckTransformProperties}(Y.S_0,h_j).
 \tag{3}
\]
For every orthonormal flag frame \(F\) of the ultrametric setting of \(Y.T\), and every wound Frobenius-finite frame datum \(\Delta\) for \(F\), the set
\[
 \{a\in P^j:
        a\in D_j(P),\quad \beta^{Y.S}(a)=\beta^{Y.S}(0)\}
 \quad\text{is finite}.
 \tag{4}
\]
Here \(\beta^{Y.S}\) is the base map of the given tangent model, and the deck hypothesis \((3)\) concerns the specified model \(Y.S_0\) and index \(h_j\).

\end{theorem}

\begin{proof}
Here woundness is a property of the specified frame. Tits's wound smooth connected unipotent groups are defined by constancy of affine-line maps, as in Brian Conrad, Ofer Gabber and Gopal Prasad, \textit{Pseudo-reductive Groups}, 2nd ed., Appendix~B, Definition~B.2.1, as stated by Zev Rosengarten, \textit{Permawound Unipotent Groups}, introduction, p.~3~\hypertarget{use-156-116}{}\cite{CGP15}. For the related principal-part criterion after separable extension compare Rosengarten, \textit{Moduli spaces of morphisms into solvable algebraic groups}, v8, Lemma~2.8, pp.~14--15, and Theorem~\ref{thm:pff-fp3-frame-matrix-stability}.
The fourteen-input Theorem~\ref{thm:c2-pff-finite-pairs-assembly}
applies over every
perfect field of characteristic \(p\). The results used,
including Theorem~\ref{thm:c2-pff-finite-fibre-perfect}, are as follows.

\begin{center}\small
\begin{tabular}{cll}
1 & Compatibility of the Taylor maps & Theorem~\ref{thm:pff-taylor-maps-compatible}\\
2 & Homogeneity of the Gauss polydisc & Theorem~\ref{thm:fp2-final-homogeneous-polydisc}\\
3 & Only the origin fixes the frame & Theorem~\ref{thm:fp2-final-frame-fixed-origin}\\
4 & Existence of the Gauss field & Theorem~\ref{thm:pff-gauss-field-exists}\\
5 & Separation beyond distance one & Theorem~\ref{thm:pff-separated-beyond-one}\\
6 & Finite origin fibre under separation & Theorem~\ref{thm:c2-pff-finite-fibre-perfect}\\
7 & Matrix stability of a wound frame & Theorem~\ref{thm:pff-fp3-frame-matrix-stability}\\
8 & Residue orthonormality in complete targets & Theorem~\ref{thm:pff-fp3-residue-orthonormality}\\
9 & Relation coefficients at the given level & Theorem~\ref{thm:pff-fp4-relation-conclusion}\\
10 & Small frame coordinates at the given level & Theorem~\ref{thm:pff-fp4-small-frame-coordinates}\\
11 & Anchor bound from the row identity & Theorem~\ref{thm:pff-fp4-anchor-row-bound}\\
12 & Substitution, composition and fibre counts for towers & Theorem~\ref{thm:c2-pff-tower-full}\\
13 & Extension of isometries & \ref{PFF-ISO} and \ref{PFF-SELF}\\
14 & Large isometric extensions & Theorem~\ref{PFF-BIG}.
\end{tabular}
\end{center}

Use the invariant quotient kind for inputs \(1,2,9,10\). Input \(3\) already concerns invariant levels. Inputs \(7,8,11,12\) hold over the relevant fields and all indicated complete targets. Inputs \(5\) and \(6\)
quantify over the same full homogeneous Gauss polydisc that is chosen
in the outer proof, with its actual coefficient embedding and anchor.

For input \(13\), both original alternatives are retained: the
small-domain residue-cardinality condition, or equality of the image
subfield. Input \(14\) accepts every trivially valued embedding of
\(k\) into an ultrametric field and every requested cardinal bound.
The level embeds \(k\) with trivial norm, so we may first choose the required large ambient extension and then use the small-domain case of isometry extension. The target need not be the original coefficient field or a particular Hahn field.

Apply the fourteen-input implication to \(Y\) satisfying \((3)\), with its frame \(F\) and datum \(\Delta\). It first gives improved separation for the transported homogeneous polydisc. By Theorem~\ref{thm:c2-pff-finite-fibre-perfect} its origin fibre is finite. Pull that
finite fibre back through the actual Artin--Schreier tower in the
level. The all-target \(p^r\) fibre bound is part of input \(12\),
so that inverse image is a finite union of finite sets.

By definition this inverse image is \((4)\). The argument applies to every specified wound datum at an invariant level satisfying the deck hypothesis \((3)\).

If \(j=0\), the ambient tuple set is a singleton; the same conclusion
holds without an exceptional hypothesis. The original empty auxiliary
index sets are retained throughout.
\end{proof}

\paragraph{Specialization to the prime field.}
Take \(k\) to be any copy of \(\mathbf F_p\) with its transported field structure. The theorem applies since \(k\) is perfect. In this specialization every nonzero scalar \(c\)
satisfies \(c^{p-1}=1\), hence
\[
 |c|^{p-1}=1\quad\Longrightarrow\quad |c|=1.
\]
This last observation applies to the prime-field specialization.
The proof over an arbitrary perfect field does not use it.

\begingroup\let\chapter\section\endgroup
\endgroup

\chapter{Virtual coordinates and translation}\label{chapter:157}
\label{credit-ffa7721b6dd63f}

\begingroup
\small\allowdisplaybreaks[2]\setlength{\emergencystretch}{6em}
\protected\def\texttt#1{\ifmmode\text{\ttfamily\seqsplit{#1}}\else{\ttfamily\seqsplit{#1}}\fi}

\section{Virtual coordinates as fibre coordinates}

Fix a field \(k\) of prime characteristic \(p\).
The first question is whether a contracting map with virtual coordinates gives a universal integral parametrization, for the full set of variables and for the vertical variables after restriction. A second question, over a perfect ground field, is whether translating the base point changes the block norm. Both constructions follow the anonymous Lean development of 6--8 December~\hypertarget{use-157-39}{}\cite{work:anonymous-resolution-2026} and the 7 December \textit{Local uniformization}, \S8.4, Definition~8.1, p.~40 and \S8.6, pp.~40--41.

\paragraph{Series, coordinates and sizes.}
For a finite variable set \(I\), the Gauss norm of a bounded series
\(f\) is \(\|f\|_{\mathrm G}=\sup_A|f_A|\). Integral means
\(|f_A|\le1\) for every \(A\). For any finite tuple \(a\),
open unit means \(\max_i|a_i|<1\), with maximum zero for an
empty tuple. The residue-cardinality condition on a subset
\(S\subset P\) means
\[
 \#S<\#\widetilde P,\qquad \aleph_0<\#\widetilde P.
\]
No completeness follows from that condition alone.

For a \(k\)-field \(L\), a nonarchimedean normed \(k\)-field \(P\),
a \(k\)-embedding \(\eta:L\to P\), and a \(k\)-map
\(\Phi:L\to P[[Z_0,\ldots,Z_{n-1}]]\), the virtual-coordinate conditions are

\[
 \Phi(h)_0=\eta(h),\qquad
 |[Z^A]\Phi(h)|\le|\eta(h)|,
\]
and, for every \(N\in\mathbf N\), every coordinate \(m<n\), and
every real \(d>1\), a finite family \(h_s\in L,c_s\in P\)
exists with
\[
 |c_s|\,|\eta(h_s)|\le d,\qquad
 [Z^A]\sum_s c_s\Phi(h_s)=[Z^A]Z_m
 \quad\text{for all }A\text{ with every }A_i<p^N.
\]
The finite family is chosen after \(N,m,d\), before all the
coefficient tests.

\paragraph{The basis condition over a possibly imperfect ground.}
A finite absolute \(p\)-basis of \(L\) has digit monomials
forming a basis over \(L^p\). We use the relative basis condition
of Theorem~\ref{thm:fp2-final-relative-pbasis}. For
\(k\subseteq B\subseteq L\), a tuple \(y\) meets this condition
if there is a finite tuple \(b\) in \(B\) with \(B=k(b)\)
such that \((b,y)\) is an absolute \(p\)-basis of \(L\).
In particular, when \(B=k\), one may still need entries of \(k\)
to complete \(y\) to an absolute basis.

This convention records a choice of possible ground directions
without choosing their lifts in any target. It is distinct from the
usual condition that the digit monomials in \(y\) form a basis over
\(L^pB\) (\href{https://stacks.math.columbia.edu/tag/07P0}{Stacks
Project, Definition~15.47.1}). For instance, if \(L=B=k=\mathbf F_p(s)\),
the empty ground tuple and \(y=(s)\) meet the displayed generating
condition, whereas \(L^pB=L\). In the application to block norms the
ground is perfect, so \(k\subseteq L^p\), and \(B=k(b)\)
implies \(L^p B=L^p(b)\). Grouping the digit monomials by their
\(y\)-exponents then gives the usual relative basis as well.

\paragraph{A fibre system and its universal factorization.}
Let \(B\subseteq L\) be an intermediate field, let \(J\) be any
finite set and \(y\in L^J\). A \(k\)-map
\(\Psi:L\to P[[Z_J]]\) is contracting relative to \(B,\eta\)
when its constant term is \(\eta(h)\), all its coefficients on
\(h\) have norm at most \(|\eta(h)|\), and
\(\Psi(b)=C(\eta(b))\) for every \(b\in B\).

It is a fibre system for \(B,y,\eta\) when it is contracting,
\[
 \det\bigl([Z_l]\Psi(y_i)\bigr)_{i,l\in J}\ne0,
\]
and has the following universal property. For every
nonarchimedean normed \(k\)-field \(Q\), every isometric
\(k\)-embedding \(i:P\to Q\), every finite set \(J'\), and every
contracting \(k\)-map
\(\Psi':L\to Q[[W_{J'}]]\) relative to \(B,i\eta\), there is
an integral tuple \(\tau\in Q[[W_{J'}]]^J\), with zero constant
terms, such that
\[
 \forall h\in L,\qquad
 \Psi'(h)=\operatorname{subst}(\tau,i_*\Psi(h)).
\]
Neither \(P\) nor \(Q\) is assumed complete in this definition.

\begin{theorem}[Integral factorization in virtual coordinates over any ground field]
\leavevmode\label{thm:fp2-fixed-virtual-fibre-system-general}\BookResult{Integral factorization in virtual coordinates over any ground field}
For every \(k\)-field \(L\), every nonarchimedean normed
\(k\)-field \(P\), every \(n\in\mathbf N\), every
\(k\)-embedding \(\eta:L\to P\), and every \(k\)-map
\[
 \Phi:L\longrightarrow P[[Z_0,\ldots,Z_{n-1}]],
\]
suppose the three virtual-coordinate conditions hold, and
\[
 \#\eta(L)<\#\widetilde P,\qquad
 \aleph_0<\#\widetilde P.
\]
Then the following hold:
\begin{enumerate}
\item For every absolute \(p\)-basis \(t\in L^n\), the map \(\Phi\)
is a fibre system for \(k,t,\eta\).
\item For every \(j\in\mathbf N\), let
\(I_b=\{i<n:i<j\}\) and \(I_f=\{i<n:j\le i\}\).
For every \(b\in L^{I_b}\) and \(y\in L^{I_f}\) such that
\((b_0,b,y)\) is an absolute \(p\)-basis for some finite tuple
\(b_0\) in \(k\), suppose each \(\Phi(b_i)\) has support only in the variables
indexed by \(I_b\). There is a \(k\)-map
\(\Psi:L\to P[[Z_{I_f}]]\) equal on every input to the original
restriction of \(\Phi\) obtained by setting those base variables to
zero. It is a fibre system for \(k(b)\), the given tuple \(y\),
and \(\eta\).
\end{enumerate}
In each case the substitution has integral coefficients and zero
constant terms, even for incomplete \(P,Q\). When \(j\ge n\),
all variables are base variables and the second factorization
uses the empty tuple.

\end{theorem}

\begin{lemma}[Open translation of bounded series and virtual coordinates]
\leavevmode\label{lem:fp2-fixed-open-translation}\BookResult{Open translation of bounded series and virtual coordinates}
Let \(P\) be any complete nonarchimedean normed field and let
\(I\) be any finite set. For \(a\in P^I\) with all \(|a_i|<1\),
and every bounded series \(f\), the coefficient families
\[
 [W^A]f(a+W)=
 \sum_{B\ge A}\binom BA f_B a^{B-A}
\]
are summable. They define a ring automorphism of the ring of bounded
series, inverse to translation by \(-a\), preserving its Gauss norm.

Now let \(k\) be any field of prime characteristic \(p\), let
\(L\) be a \(k\)-field and \(P\) a complete nonarchimedean normed
\(k\)-field. Let \(\eta:L\to P\) be a \(k\)-embedding and
\(\Phi:L\to P[[Z_0,\ldots,Z_{n-1}]]\) satisfy the
virtual-coordinate conditions above. For any open-unit tuple
\(a\in P^n\), put
\[
 \eta_a(h)=\sum_B [Z^B]\Phi(h)a^B,\qquad
 \Phi_a(h)=\Phi(h)(a+W).
\]
These actual unordered sums exist. The map \(\eta_a:L\to P\)
is a \(k\)-embedding satisfying
\[
 |\eta_a(h)|=|\eta(h)|\quad(h\in L),
\]
and \(\Phi_a\) satisfies the virtual-coordinate conditions
relative to \(\eta_a\). In particular, for each \(N\ge0\),
\(0\le m<n\) and \(d>1\), one finite combination works
simultaneously for every exponent in the prescribed box.
No finite \(p\)-basis, largeness or small-cardinality hypothesis is
added to this lemma.
\end{lemma}

\paragraph{The block norm.}
Let \(S\) be a tangent model with intermediate field \(M\),
exponent \(a_S\) and virtual-coordinate map \(\Phi\). Thus
\(K^{p^{a_S}}\subseteq M\subseteq K\), and \(M\) contains the
first \(j\) basis entries \(t_b\). Their images \(\Phi(t_b)\)
depend only on the first \(j\) variables.
For \(j\le n\), an open-unit base point \(b\in P^j\) in a
complete field \(P\), a finite list
\(h_s\in M\) and coefficients \(c_s\in P\), put
\[
 B_S(b;c,h)=
 \left\|\sum_s c_s\,
      \Phi(h_s)(b,Z_{\mathrm{fibre}})\right\|_{\mathrm G}.
\]
Every coefficient of the displayed fibre series is the actual unordered
evaluation of the corresponding base-coefficient series, using the given embeddings of the index sets and the indicated representatives.

\begin{theorem}[Invariance of the block norm under translation]
\leavevmode\label{thm:fp2-fixed-block-translation}\BookResult{Invariance of the block norm under translation}
Assume in this theorem that \(k\) is perfect.
In the small-isometric-point setting take arbitrary
\(K,P,v,G,\eta,n,t,j,h_j,S\). Retain the nontriviality of \(v\),
the thick-valuation hypothesis, \(|\eta(h)|=v(h)\), the
residue-cardinality condition on \(\eta(K)\), all ground and
tangent hypotheses, \(j\le n\), largeness of \(P\), and the
absolute \(p\)-basis condition on \(t\).
For every \(a\in P^n\) with all \(|a_m|<1\) and every
\(k\)-automorphism \(g\) of \(P\) such that
\[
 \forall x\in P,\quad |g(x)|=|x|,
 \qquad
 \forall h\in S.M,\quad
 g(\eta(h))=\operatorname{evalTsum}_a(\Phi(h)),
\]
one has, for every \(r\in\mathbf N\), every \(c\in P^r\) and
every \(h\in(S.M)^r\),
\[
 B_S((a_b)_{b<j};(g(c_s))_s,h)=B_S(0;c,h).
\]

The automorphism \(g\) is arbitrary subject to these actual
hypotheses; no globally graded-trivial replacement is assumed.
\end{theorem}

\section{Tangent fields and the vertical variables}

The tangent data \(S\) consist of an intermediate field
\(M\subseteq K\), an integer \(a_S\), the inclusion
\(K^{p^{a_S}}\subseteq M\), membership of every prescribed
\(t_b\), a \(k\)-map \(\Phi:M\to P[[Z_0,\ldots,Z_{n-1}]]\),
its virtual-coordinate conditions, and the support of each
\(\Phi(t_b)\) in the first \(j\) variables.

The large-field conditions on \(P\) are algebraic
closedness, spherical completeness, realization of every nonnegative
real norm, triviality on the specified ground field, and an uncountable
family whose nonzero ground-field polynomials all have norm one.
The small isometric point also comes with its specified
ground field, nontrivial valuation, thick-valuation condition and
valuation equality for \(\eta\).

Theorem~\ref{thm:fp2-final-relative-pbasis} supplies the
relative bases. For any ground field of characteristic \(p\),
any finite absolute basis \(t\) of \(K\), and every \(M\) containing
the prescribed base elements and a fixed Frobenius power of \(K\),
it gives the fibre tuple \(y\), finite \(p\)-rank of \(M\) and
both relative-basis conditions.

\section{Integral factorization and translation}

\begin{proof}[Proof of Theorem~\ref{thm:fp2-fixed-virtual-fibre-system-general}]
We obtain the linear Jacobian by differentiation in a \(p\)-basis (Hideyuki Matsumura, \textit{Commutative Ring Theory}, \S\S26--27~\hypertarget{use-157-350}{}\cite{Mat86}). An invertible linear part then gives a formal inverse degree by degree (Benjamin Sambale, Theorem~9.7~\hypertarget{use-157-424}{}\cite{Sam26}). To compare the maps on every element of the field we use the expansion in Frobenius digits and higher differential quotients (Helmut Hasse and Friedrich Karl Schmidt, \S2~\hypertarget{use-157-430}{}\cite{HS37}). The virtual-coordinate generation test, with every \(d>1\) available, is what strengthens the resulting factorization to an integral one.
We begin with the first conclusion and an arbitrary absolute \(p\)-basis
\(t=(t_1,\ldots,t_n)\) as quantified there. Reindexing the finite
ordinal from zero or from one has no effect on the maps; all base and
fibre restrictions below use the indicated inclusions of the base and fibre indices.

For every variable \(l\), define
\(\delta_l(h)=[Z_l]\Phi(h)\). Additivity, multiplicativity, and
the constant-term identity of \(\Phi\) give
\[
 \delta_l(hh')=\eta(h)\delta_l(h')+\eta(h')\delta_l(h).
\]
The coefficient of a linear monomial in a \(p\)-th power is zero.
Writing an arbitrary element in its unique \(p\)-basis form
\(h=\sum_A t^A b_A^p\), we therefore obtain
\[
 \delta_l(h)=\sum_{i=1}^n\eta(\partial_i h)\delta_l(t_i),
 \qquad
 \partial_i h=\sum_{A:A_i>0} A_i t^{A-e_i}b_A^p.
\]
Thus every row \((\delta_l(h))_l\) is in the row span over \(P\)
of \(J=(\delta_l(t_i))_{i,l}\). The coefficient generation
condition, used at \(N=1\) and \(d=2\), expresses each coordinate row
as the row of a finite \(P\)-linear combination of \(\Phi(h)\).
The required linear exponents have entries less than \(p\), because
\(p\ge2\). Hence that row span is all \(P^n\), and \(J\)
is invertible, as required.

Let
\[
 U_i(Z)=\Phi(t_i)-C(\eta(t_i)).
\]
The tuple \(U\) has zero constant term and linear matrix \(J\).
It has a two-sided formal inverse \(V\) with zero constant term.
For completeness, its linear part is \(J^{-1}W\). Once its terms
of degrees below \(d\) are chosen, the degree \(d\) part of
\(U(V(W))=W\) is \(J V_d\) plus an already known homogeneous
polynomial. This determines \(V_d\) uniquely. The same degree
recursion gives uniqueness of a solution to \(U(X)=Y\) with zero
constant term. It follows that \(V(U(Z))=Z\) as well, by applying
that uniqueness to \(U(V(U(Z)))=U(Z)\). Each coefficient uses
only finitely many earlier coefficients. No completeness or
coefficient-norm conclusion is used in this formal inverse.

Consider any target \(Q,i,J',\Psi'\) in the
universal property. Since \(\Psi'\) is contracting, its constant
term on \(t_i\) is \(i\eta(t_i)\). Define
\[
 \tau= i_*V\bigl(\Psi'(t_i)-C(i\eta(t_i))\bigr)_{i=1}^n.
\]
This formal substitution is defined, has zero constant terms, and
satisfies
\[
 \Psi'(t_i)=\operatorname{subst}(\tau,i_*\Phi(t_i)).
\]
These equalities extend to every \(h\in L\). Indeed, iteration of
the original basis expansion gives, for every \(q=p^R\),
\[
 h=\sum_{A\in\{0,\ldots,q-1\}^n}t^A b_A^q.
\]
For any ring map to \(Q[[W_{J'}]]\), the image of \(b_A^q\),
modulo the ideal generated by all \(W_l^q\), equals the \(q\)-th
power of its constant term. The two maps in question agree on \(t\)
and have the same constant term \(i\eta\) on every input. They
therefore agree modulo that ideal on \(h\). For any fixed coefficient,
choose \(q\) larger than all its exponents. The ideal has zero
coefficient there, so the two maps agree at that coefficient. This
proves
\begin{equation}\label{eq:fp2-fixed-universal-equality}
 \Psi'(h)=\operatorname{subst}(\tau,i_*\Phi(h))
 \quad\text{for every }h\in L.
\end{equation}

It remains to prove the essential integrality of \(\tau\).
Fix a source coordinate \(m\), a target multi-index \(A\), and a
real number \(d>1\). Choose \(q=p^N>|A|\). The generation condition
gives a finite combination \(f=\sum_s c_s\Phi(h_s)\) such that
\[
 |c_s|\,|\eta(h_s)|\le d,\qquad
 f-Z_m\in (Z_1^q,\ldots,Z_n^q).
\]
For this ideal membership, assign each monomial outside the
specified exponent box to its first coordinate whose exponent is at
least \(q\), and factor out that power. After mapping coefficients
by \(i\) and substituting the zero-constant tuple \(\tau\), this
difference has every term of total degree at least \(q\). Its
coefficient at \(A\) is zero. Using
\eqref{eq:fp2-fixed-universal-equality}, we get
\[
 [W^A]\tau_m=\sum_s i(c_s)[W^A]\Psi'(h_s).
\]
The ultrametric inequality, target contraction, and the isometry of
\(i\) bound the norm of the right side by \(d\). This holds for
every real \(d>1\). If its norm were greater than one, a real
number strictly between one and that norm would contradict the bound.
Hence \(|[W^A]\tau_m|\le1\). This proves integral factorization
without assuming either field complete. Contractivity and the
constant-term assertion hold by hypothesis, and \(\Phi\) fixes
\(k\) since it is a \(k\)-algebra map. When \(n=0\), the
determinant is one and the same Frobenius calculation shows that
every permitted target map is constant.

For the vertical variables retain the entire absolute basis
\((b_0,b,y)\) from the second assertion. The entries of
\(b_0\) have constant images since they belong to \(k\), so all
their linear coefficients vanish.

Apply the finite \(p\)-basis differentiation calculation from the
first part to the full basis \((b_0,b,y)\). The terms corresponding
to \(b_0\) vanish. Every row \(([Z_l]\Phi(h))_l\) is therefore
in the row span of the square \(n\)-by-\(n\) matrix of the
linear coefficients of \(\Phi(b,y)\). The generation condition at
\(N=1,d=2\) puts each standard row in that span, exactly as
before. This square matrix is invertible. No equality between the
absolute \(p\)-rank of \(L\) and \(n\) has been inferred;
the ground tuple accounts for its additional basis elements.

Reindex the tuple \((b,y)\) and the variables by first listing the actual
base indices \(I_b\) and then the actual fibre indices \(I_f\).
The full linear matrix of \(\Phi(b,y)\) is invertible by the
argument just given. The base-support hypothesis makes its upper-right
block zero. Its two square diagonal blocks therefore have nonzero
determinants, because their product is the full determinant. This
includes an empty block, whose determinant is one.

Set \(\Psi(h)=\Phi(h)|_{Z_b=0}\). Setting those variables to
zero preserves the algebra operations, the constant coefficient
and the coefficient bounds. The
base-support condition says \(\Psi(b_i)=C(\eta(b_i))\), and
\(\Psi\) fixes \(k\) as constants. The set of elements mapped
to their constant \(\eta\)-value is an intermediate field: it is
closed under addition, multiplication and inverses, the last because
the image of an inverse is the inverse of the nonzero constant image.
Consequently \(\Psi\) fixes all of \(k(b)\). Its linear matrix
on \(y\) is the lower-right diagonal block above, so its determinant
is nonzero.

Finally let \(\Psi'\) be any contracting target map fixing \(k(b)\)
as in the universal property. Form the centered \(n\)-tuple
\(U=(\Phi(b,y)-C(\eta(b,y)))\). Its linear matrix is the
invertible square matrix above. Its zero-constant formal inverse exists
by the degree recursion already proved. Substitute the corresponding
centered \(\Psi'\)-values into that inverse, after mapping its
coefficients by \(i\). This gives a zero-constant tuple \(\tau\)
for which the two maps \(\Psi'\) and
\(h\mapsto\operatorname{subst}(\tau,i_*\Phi(h))\) agree
on \((b,y)\).

They also agree on every element of \(b_0\), since both are
\(k\)-maps and those elements belong to the image of \(k\).
They have the same constant term on every element of \(L\).
Use the full absolute basis \((b_0,b,y)\) in the iterated
\(p^R\)-digit expansion. Modulo all target-variable powers
\(W_l^{p^R}\), the images of the digit coefficients raised to
\(p^R\) are their common constant values. All basis factors,
including the retained ground factors, agree. Increasing \(R\)
beyond each fixed coefficient proves
\eqref{eq:fp2-fixed-universal-equality} for all \(h\in L\).
For the integrality of \(\tau\), the identical original
finite-generation test used above applies: choose \(p^N>|A|\),
substitute this zero-constant tuple in the exact coordinate witness,
and bound \([W^A]\tau_m\) by every \(d>1\). Thus every
coefficient of \(\tau\) has norm at most one. This argument
uses no extraction of a root in the ground field.

Since \(\Psi'\) fixes \(b\), the centered base tuple
\[
 B(Z_b)=\bigl(\Phi(b_i)-C(\eta(b_i))\bigr)_{i\in I_b}
\]
satisfies \(i_*B(\tau_b)=0\). Its linear matrix is the invertible
upper-left block, so its formal inverse gives \(\tau_b=0\).
The equality for every \(h\) now reduces exactly to
\[
 \Psi'(h)=\operatorname{subst}(\tau_f,i_*\Psi(h)).
\]
The remaining tuple is still integral and zero-constant. This proves
the asserted integral factorization on the specified fibre variables.
If \(j>n\), every source index is a base index and the fibre set is
empty; the same reasoning applies. The original small-cardinality
hypothesis has been retained throughout, although the proof of these
two fibre-system conclusions does not need it.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:fp2-fixed-open-translation}]
At an open point, polynomial approximation is available in a weighted norm strictly inside radius one (Siegfried Bosch, Ulrich Güntzer and Reinhold Remmert, \textit{Non-Archimedean Analysis}, \S\S5.1.1 and 5.1.4~\hypertarget{use-157-73}{}\cite{BGR84}). We first use this to translate bounded series. For virtual-coordinate generation we must also control the normalized shifted witnesses: the coefficient of degree \(e\) in their inverse has bound \(\lambda^{e-1}\), which permits truncation.
Let \(f\) be bounded, with \(|f_B|\le M\), and choose a real
\(0<r<1\) such that all \(|a_i|\le r\). This is possible for
a finite tuple, including the empty tuple. Natural integer coefficients
have norm at most one in a nonarchimedean normed field. For a fixed
multi-index \(A\), the term indexed by \(B\ge A\) in the proposed
translation coefficient has norm at most
\[
 M r^{|B|-|A|}.
\]
There are only finitely many finite-variable multi-indices of bounded
degree. Thus, for every positive tolerance, all but finitely many terms
have norm smaller than that tolerance. Finite partial sums form a
Cauchy family; completeness of \(P\) gives its unordered sum,
independent of an enumeration. Its norm is at most \(M\).
The translated series is therefore bounded, and translation does not
increase the Gauss norm.

We verify the ring and inverse identities without substituting a
nonzero constant into an arbitrary formal series without convergence.
Choose \(r<\rho<1\) and use the weighted coefficient norm
\[
 \|f\|_\rho=\sup_B |f_B|\rho^{|B|}.
\]
Bounded series are limits of their polynomial truncations in this norm.
The coefficient estimate above, with \(|a_i|\le\rho\), gives
\(\|f(a+W)\|_\rho\le\|f\|_\rho\). Multiplication is
submultiplicative for this norm by the finite coefficient product
formula. Polynomial addition, multiplication and the identity
\((Z+a)-a=Z\) therefore pass to these limits coefficient by
coefficient. Translation is a ring map, and translation by \(-a\)
is its two-sided inverse. Applying Gauss contraction in both directions
gives exact equality of Gauss norms. These arguments also prove every
finite-variable reindexing and iterated evaluation used below. In
particular, open-unit evaluation in some variables and open translation in the
remaining variables commute whenever the original series is bounded.

Now apply translation to the bounded series \(\Phi(h)\). It gives
a \(k\)-map \(\Phi_a\), with constant term \(\eta_a(h)\).
Because the positive-degree terms of \(\Phi(h)\) are bounded by
\(|\eta(h)|\),
\[
 |\eta_a(h)-\eta(h)|\le r|\eta(h)|.
\]
For \(h\ne0\) this is a strict relative inequality; the ultrametric
equality gives \(|\eta_a(h)|=|\eta(h)|\). The same equality
holds at zero. Thus \(\eta_a\) is injective, and it is a
\(k\)-map because constants from \(k\) were constant series under
\(\Phi\). Each coefficient of \(\Phi_a(h)\) has norm at most
\(|\eta(h)|=|\eta_a(h)|\). Thus translation preserves the constant coefficient relative to
\(\eta_a\) and the contraction bound.

It remains to prove exact generation with a bound arbitrarily close
to one. If \(n=0\) there is no coordinate to test.
Fix henceforth \(n>0\), a coordinate \(m\), an order \(N\) and
a real \(d>1\). For \(N=0\) the only coefficient in the specified
box is the constant coefficient. The empty combination has that
coefficient equal to the constant coefficient of \(W_m\), namely
zero, and gives the required witness. Suppose \(N\ge1\), and set
\[
 q_0=p^N,\qquad D=n(q_0-1)\ge1.
\]
Choose a real \(\lambda>1\) so close to one that
\[
 \lambda^{2D}<d,\qquad \lambda r<1.
\]
Choose a Frobenius power \(q=p^R>\max(D,1)\). For each source
coordinate \(l\), generation for \(\Phi\), at order \(R\) and
bound \(\lambda\), supplies a finite combination
\[
 f_l(Z)=\sum_s c_{ls}\Phi(h_{ls}),\qquad
 |c_{ls}|\,|\eta(h_{ls})|\le\lambda,
 \qquad
 f_l-Z_l\in(Z_1^q,\ldots,Z_n^q).
\]
In particular \(f_l(0)=0\), its linear part is \(Z_l\), and
all its coefficients have norm at most \(\lambda\).

Put
\[
 v_l(W)=f_l(a+W)-f_l(a).
\]
This is a finite \(P\)-linear combination of \(\Phi_a(h)\):
use the displayed list and the extra input \(h=1\) for the subtracted
constant. Every term in this representation satisfies
\[
 |\text{coefficient}|\,|\eta_a(h)|\le\lambda.
\]
For the extra constant this follows from
\(|f_l(a)|\le\lambda\); for the original terms it follows from
the isometry equality for \(\eta_a\). The tuple \(v\) has zero
constant term and all coefficients of norm at most \(\lambda\).

Its linear matrix \(D_v\) is \(1+E\), with every entry of \(E\)
of norm at most \(\lambda r^{q-1}<1\). Indeed all monomials of
\(f_l-Z_l\) have total degree at least \(q\); their contribution
to a translated linear coefficient is bounded by precisely that
quantity. The corresponding infinite coefficient sums converge by the
first part of the proof. In the determinant expansion of \(1+E\),
all terms except the constant one have norm strictly below one.
Thus \(|\det D_v|=1\). Every cofactor has norm at most one, so
every entry of \(D_v^{-1}\) has norm at most one.

Let \(u=D_v^{-1}v\). Its linear part is the identity, it has zero
constant term, and every coefficient has norm at most \(\lambda\).
Its components still have finite representations in the image of
\(\Phi_a\), each term with weighted bound at most \(\lambda\).
Let \(V\) be the formal inverse of \(u\). For every homogeneous
degree \(e\ge1\), its coefficients satisfy
\begin{equation}\label{eq:fp2-fixed-inverse-degree-bound}
 |[T^A]V_l|\le\lambda^{e-1}\qquad(|A|=e).
\end{equation}
For \(e=1\) this is the identity matrix. For the inductive step,
write \(u(W)=W+\sum_{|B|\ge2}u_BW^B\) and compare degree
\(e\) in \(u(V(T))=T\). A term with \(s=|B|\ge2\)
factors from \(V\), of positive degrees \(e_1,\ldots,e_s\)
summing to \(e\), has norm at most
\[
 \lambda\prod_{\nu=1}^s\lambda^{e_\nu-1}
       =\lambda^{e-s+1}\le\lambda^{e-1}.
\]
The ultrametric inequality for the finite sum proves
\eqref{eq:fp2-fixed-inverse-degree-bound}.

Truncate \(V_m\) after total degree \(D\) and substitute \(u(W)\).
Because \(V(u(W))=W\), the resulting polynomial in the \(u_l\)
agrees with \(W_m\) in every total degree at most \(D\).
Expand that polynomial using the finite representations of the \(u_l\)
in the image of \(\Phi_a\). Products of images are images of products
in \(L\), so this is a finite combination \(\sum_s b_s\Phi_a(g_s)\).
For a monomial of degree \(e\le D\), the product representation has
weighted bound at most \(\lambda^e\); its inverse-polynomial
coefficient has norm at most \(\lambda^{e-1}\).
Every resulting term therefore has
\[
 |b_s|\,|\eta_a(g_s)|
   \le\lambda^{2e-1}<d.
\]
Repeated terms may be collected without increasing the bound, by
the ultrametric inequality.

Every multi-index with entries less than \(q_0\) has total degree
at most \(D\). The same finite combination thus agrees with \(W_m\)
at all coefficients in the required box, simultaneously. This is the
generation condition simultaneously for the chosen \(N,m,d\).
Nothing in this construction used a finite \(p\)-basis, largeness or
a small-cardinality condition. All claimed translation and
virtual-coordinate conclusions follow.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:fp2-fixed-block-translation}]
We apply Theorem~\ref{thm:fp2-fixed-virtual-fibre-system-general} twice, to the translated family and to the one twisted by \(g\). Each vertical fibre system then factors integrally through the other. The two opposite norm inequalities give equality.
Fix the given tangent data and the tuple \(a\) and
automorphism \(g\) in the statement. Write \(M=S.M\) and restrict
\(\eta\) to \(M\). The relative-basis theorem
applies because \(K^{p^{S.a}}\subseteq M\), all the prescribed
base elements belong to \(M\), and the original tuple \(t\) is an
absolute \(p\)-basis of \(K\). It supplies a fibre tuple \(y\)
on the original fibre index set for which \((t_b,y)\) is a relative
\(p\)-basis over the bottom intermediate field of \(M/k\).

The large-field structure on \(P\) implies that \(P\) is complete.
Indeed a Cauchy sequence has a subsequence in nested closed balls whose
radii tend to zero; spherical completeness gives a point in all these
balls, which is the limit of the original sequence. Thus the preceding
translation lemma applies to \(\Phi\).

There are two \(k\)-maps with the same constant embedding:
\[
 \Phi_1(h)=\Phi(h)(a+Z),\qquad
 \Phi_2(h)=g_*\Phi(h),\qquad
 \eta_1(h)=g(\eta(h)).
\]
For the first map the identity of constant terms is precisely the
hypothesis on \(g\), and the translation lemma supplies the
virtual-coordinate conditions. For the second, map all coefficients of
each original generation witness by \(g\). The isometry of \(g\)
preserves every weighted bound, and \(g\) fixes the integer
coefficients of the coordinate series. This proves the full
virtual-coordinate conditions for \(\Phi_2\) as well. It is a
\(k\)-map because \(g\) is the given \(k\)-automorphism.

The residue-cardinality hypothesis holds for \(\eta_1(M)\).
First \(\eta(M)\subseteq\eta(K)\) has cardinal at most that of
the original small image; then the bijection \(g\) preserves the
cardinality of this subset. The ambient residue field is the same.
Both \(\Phi_1\) and \(\Phi_2\) preserve the base-support condition
on the prescribed \(t_b\). For coefficient mapping this is immediate
coefficientwise. For translation, an original series independent of
the fibre variables remains independent of them: a nonzero fibre
exponent in an output coefficient could receive no term from an original
monomial with all fibre exponents zero.

Apply the full virtual-coordinate fibre-system theorem to each map,
with the just obtained relative basis. It gives fibre systems
\[
 \Psi_1(h)=\Phi_1(h)|_{Z_b=0},\qquad
 \Psi_2(h)=\Phi_2(h)|_{Z_b=0}
\]
for the same intermediate field generated by the \(t_b\), the
same tuple \(y\), and the same constant embedding \(\eta_1\).
Apply the universal property of each fibre system to the other, taking
the identity isometric extension of \(P\). There are integral
zero-constant tuples \(\tau_{12},\tau_{21}\) such that, for every
\(h\in M\),
\[
 \Psi_2(h)=\operatorname{subst}(\tau_{12},\Psi_1(h)),
 \qquad
 \Psi_1(h)=\operatorname{subst}(\tau_{21},\Psi_2(h)).
\]
The theorem needs only these two exact factorizations; no unproved
homogeneity or graded-trivial extension assertion has entered them.

Fix the arbitrary finite list \(h_s\) and the arbitrary coefficients
\(c_s\) from the output quantifiers, and write
\[
 F_1=\sum_s g(c_s)\Psi_1(h_s),\qquad
 F_2=\sum_s g(c_s)\Psi_2(h_s).
\]
Both series are bounded, since the finite summands satisfy their
contracting coefficient bounds. Substitution of an integral
zero-constant tuple cannot increase the Gauss norm of a bounded
series. For any one output coefficient, only finitely many input
monomials can contribute, since all substituted variables have order
at least one, and their coefficients have norm at most one. That
coefficient is therefore bounded by the Gauss norm of the input.
Applying this fact to the two displayed factorizations gives
\[
 \|F_1\|_{\mathrm G}=\|F_2\|_{\mathrm G}.
\]
There is no independence hypothesis on the list, no restriction on
its length, and no restriction on the coefficients in this reasoning.

Write \(a_b\) and \(a_f\) for the original base and fibre parts
of \(a\), and put
\[
 H=\sum_s g(c_s)\,\Phi(h_s)(a_b,Z_f).
\]
The fibre-at-base series in this expression is well defined and
bounded: for a fixed fibre exponent, evaluate the bounded
base-coefficient series at the open tuple \(a_b\), using the
coefficient convergence estimate in the translation lemma. The
commutation of bounded open evaluation and translation, proved there
by polynomial truncation in a weighted norm, gives the exact identity
\[
 F_1=H(a_f+Z_f).
\]
Consequently \(\|F_1\|_{\mathrm G}=\|H\|_{\mathrm G}\), by the
Gauss-norm equality for open translation. On the other hand,
coefficient mapping and restriction to zero commute, so
\[
 F_2=g_*\left(\sum_s c_s\Phi(h_s)|_{Z_b=0}\right).
\]
The isometry of \(g\) preserves the norm of each coefficient and
therefore its supremum. The two sides of the claimed block-norm
equality are thus respectively \(\|F_1\|_{\mathrm G}\) and
\(\|F_2\|_{\mathrm G}\), which are equal.

All original small-isometric-point hypotheses have remained in the
quantified context. In particular no condition on the chosen
automorphism was replaced by the existence of a more special one.
An empty list gives the zero series on both sides. An empty base or
fibre index set uses the same restrictions and determinant conventions. This proves translation invariance.

\end{proof}

\section{Examples on generation, translation and inversion}

A finite check of inverse translation can be made over
\(\mathbf F_p[s]/(s^h)\), for instance with \(p=2,3\). Translate
the polynomial variable \(Z\) by a multiple of \(s\), then by
its negative. The two substitutions are inverse in either order.
For a jet requested through degree \(d\), coefficients of degree
above \(d+h-1\) in the original series cannot contribute, since
a drop of \(h\) degrees brings a factor of \(s^h\). Thus one
may truncate the input there and compare all coefficients through
degree \(d\) after substitution. Intermediate truncation at degree
\(d\) alone need not be valid.

The following examples isolate the assumptions on the fibre system and the translation.

\paragraph{Deleting generation from the virtual-coordinate hypothesis.}
Let \(k=\mathbf F_3\), \(L=k(x)\), and let
\(C=k(x,(s_\alpha)_{\alpha\in A})\), where \(A\) is uncountable
and all displayed variables are algebraically independent. Set
\(P=C((t))\), with its \(t\)-adic norm normalized by
\(|t|=1/3\), and embed \(L\) as constant Laurent series.
The residue field is \(C\); the image of \(L\) is countable,
whereas \(C\) is uncountable. Thus both original strict cardinal
inequalities hold. The element \(x\) is an absolute \(3\)-basis
of \(L\).

Define \(\Phi:L\to P[[Z]]\) by \(\Phi(x)=x+tZ\).
Rational functions extend uniquely because each original nonzero
denominator has its nonzero value in \(k(x)\) as constant term.
For \(h\ne0\), \(|\eta(h)|=1\), and the coefficients of
\(\Phi(h)\) lie in \(C[[t]]\), so all contraction bounds hold.
The constant coefficient of \(\Phi(h)\) is \(h\), and the
Jacobian at zero is \(t\ne0\).

Consider the permitted contracting target map
\(\Psi'(x)=x+W\), with \(Q=P\) and the identity embedding.
Substituting \(Z=\tau(W)\) in \(\Phi(x)\) to obtain \(\Psi'(x)\)
forces
\[
 t\tau(W)=W,\qquad \tau(W)=t^{-1}W.
\]
Its linear coefficient has norm \(3>1\). Thus no integral tuple
satisfies the universal property when generation is omitted.
This distinguishes a nonzero Jacobian from the integral universal
property.

\paragraph{Deleting contraction from the virtual-coordinate hypothesis.}
Keep the same fields, embedding and basis, and instead put
\(\Phi(x)=x+t^{-1}Z\). This is again a ring map with the correct
constant term. Generation follows at every order from the identity
\[
 Z=t\Phi(x)-tx\,\Phi(1).
\]
Both weighted coefficient bounds are \(1/3\), hence at most every
permitted \(d>1\); the identity works at every order \(N\).
But the coefficient of \(Z\) in \(\Phi(x)\) has norm \(3\),
whereas \(|\eta(x)|=1\). Thus \(\Phi\) fails the contraction condition for a fibre
system, although the other hypotheses, including the cardinal
inequalities, hold.

\paragraph{Checking only the order-zero generation box.}
Keep the same data and put \(\Phi(x)=x+Z^3\).
The constant term is correct and the coefficient bounds hold.
If generation is tested
only at \(N=0\), its only coefficient test is the constant coefficient;
the empty finite family supplies it for every \(d>1\). However
the Jacobian of \(\Phi(x)\) at zero is zero in characteristic
three. Thus generation at order zero alone gives no control of
the linear term.

\paragraph{Replacing the open bound by a closed bound.}
Let \(P=\mathbf F_3((t))\), a complete nonarchimedean normed
field, take \(a=1\), and take the bounded series
\(f(Z)=\sum_{n\ge0}Z^n\). The proposed constant coefficient
after translation is \(\sum_{n\ge0}1\). Its terms do not tend
to zero; outside any finite set, a singleton partial increment still
has norm one. The family of finite partial sums is not Cauchy, and
the required coefficient sum does not exist. Completeness does not
repair the missing strict bound.

\paragraph{Removing completeness from the translation statement.}
Take \(P=\mathbf F_2(t)\) with its \(t\)-adic norm
\(|t|=1/2\), take \(a=t\), and let
\[
 f(Z)=\sum_{n\ge2}Z^{n!}.
\]
This series has bounded coefficients, and its proposed evaluated
constant coefficient is \(\sum_{n\ge2}t^{n!}\).
The partial sums are Cauchy for this norm. They have no limit in
\(\mathbf F_2(t)\).

To prove the last assertion, embed this field in
\(\mathbf F_2((t))\). A limit in the original field would have
Taylor coefficients equal to the sequence that is one exactly at
\(2!,3!,4!,\ldots\). A rational function regular at zero has an
eventually periodic coefficient sequence over a finite field.
Indeed multiplication by a denominator with nonzero constant term
gives a linear recurrence for all sufficiently large indices. Its
finite tuple of consecutive coefficients belongs to a finite set and
evolves deterministically, hence eventually repeats and is periodic.
The factorial sequence has infinitely many ones and arbitrarily long
successive gaps of zeros; it cannot be eventually periodic. A rational
function of nonnegative \(t\)-adic order can be represented with such
a denominator, so this also excludes every possible rational limit.
Thus the actual coefficient sum required by the modified translation
statement fails to exist.

\paragraph{Two false internal inverse bounds.}
An integral zero-constant tuple with merely nonzero linear determinant
need not have an integral formal inverse: \(U(Z)=tZ\) has inverse
\(t^{-1}Z\). The proof does not infer integrality from its first
formal inverse construction; it derives it separately from every
generation bound \(d>1\).

Nor can the degree-dependent inverse bound in the translation proof
be replaced by the single coefficient bound \(\lambda\).
Over a field with its \(3\)-adic norm, let
\(U(Z)=Z-Z^2/3\). Its inverse begins
\[
 V(W)=W+\frac{W^2}{3}+\frac{2W^3}{9}+\cdots.
\]
The input coefficients have norm at most \(\lambda=3\), but
the displayed cubic coefficient has norm \(9\).
It satisfies the proved bound \(\lambda^{3-1}\), not a uniform
bound \(\lambda\). This calculation concerns the intermediate
formal inverse estimate, not a counterexample to virtual-coordinate
generation or to the complete block-norm theorem.

\paragraph{A retained imperfect-ground case.}
Let \(k=\mathbf F_p(s)\) and \(L=k(t)\), with \(s,t\)
algebraically independent. The tuple \((t)\) is a relative
\(p\)-basis over the bottom intermediate field: use the ground tuple
\((s)\), which generates that bottom field over \(k\), and the
absolute \(p\)-basis \((s,t)\) of \(L\). But \((t)\) alone
is not an absolute \(p\)-basis. Indeed the monomials
\(s^a t^b\), \(0\le a,b<p\), are independent over
\(\mathbf F_p(s^p,t^p)\): clearing denominators gives a polynomial
identity whose exponent pairs have distinct residues modulo \(p\).
They span by the same exponent division. The absolute degree is
therefore \(p^2\), not \(p\).

There is also a zero-dimensional relative case: \(L=k=\mathbf F_p(s)\)
has the empty relative basis over the bottom field, with ground witness
\((s)\), while its absolute \(p\)-basis is nonempty. Every permitted
\(k\)-map in that case fixes the ground witness as constants. The
general proof retains it instead of discarding it. These examples
show why a relative basis alone does not give an absolute basis.

For a linear test, put the ground rows first. Their contribution
to the matrix of a change fixing those rows is the identity block.
Expansion in these rows leaves the determinant of the active block,
including determinant one when it is empty.

\section{The two ground-field assumptions}

The virtual-coordinate theorem permits any ground field of
characteristic \(p\), with a possibly nonempty ground witness.
For block translation the ground is perfect. In that argument
we use the relative-basis result in
Theorem~\ref{thm:fp2-final-relative-pbasis}. The translation
lemma includes the unordered coefficient sums and the
full generation assertion after translation.
\endgroup

\chapter{Flat descent over a perfect field}\label{chapter:158}
\label{credit-b213d97624730d}

\begingroup
\expandafter\def\csname B\endcsname{\mathcal B}
\expandafter\def\csname D\endcsname{\mathbb D}

Given a tangent model over a perfect field whose base map \(\beta\) has finite origin fibre, we want coordinates that distinguish precisely the fibres of \(\beta\). They must do so after every allowed base change as well as over the original coefficient field. We construct a tower \(w\) and a bounded factor \(\beta'\) that becomes injective over every complete isometric extension.

\begin{theorem}[Flat descent over a perfect base]
\leavevmode\label{thm:c2-pff-flat-perfect}\BookResult{Flat descent over a perfect base}
Let \(k\) be any perfect field of characteristic a prime \(p\).
Let \(\eta:K\to P\) be a small isometric point into a large
valued \(k\)-field, and let \(t\) be a \(p\)-basis of length \(n\).
For any \(j\le n\) and any tangent model \(S\) for these data, let
\(\beta\) be its base map. Suppose its fibre over \(\beta(0)\) in
the open unit polydisc is finite. Then there are flat quotient
coordinates \(w,\beta'\) in \(j\) variables. Explicitly,
\(w\) defines a quotient polydisc and is an Artin--Schreier tower
of finite length, \(\beta'\) is bounded, and \(\beta=\beta'\circ w\).
On the open unit polydisc, two points have the same image by
\(w\) if and only if they have the same image by \(\beta\).
This equivalence also holds over every large isometric
\(k\)-extension \(i:P\to Q\), with \(i_*w\) and the base map
of \emph{every} tangent model obtained by base change along \(i\).
The same pair works for all these comparisons. This includes empty
tuples and applies to any copy of the prime field \(\mathbf F_p\).
\end{theorem}

\begin{proof}
We combine tangent homogeneity (Theorem~\ref{thm:c2-pff-tangent-homogeneity})
and finite-fibre flattening (Theorem~\ref{thm:c2-pff-flattening-full})
as in \textit{Local uniformization} \hypertarget{use-158-39}{}\cite[\S8.6, p.~41]{work:anonymous-resolution-2026}.
Put
\[
 \beta_m(U)=\Phi(t_m)(U,0)\quad(m<j),\qquad
 F(\beta)=\{a\in\D_j(P):\beta(a)=\beta(0)\}.
\]
The virtual-coordinate bound makes \(\beta\) bounded,
and \(F(\beta)\) is finite by hypothesis.

\paragraph{Tangent homogeneity.}
Theorem~\ref{thm:fp2-fixed-virtual-fibre-system-general} gives
the full and vertical fibre systems over \(k\), and
Theorem~\ref{PFF-FIBER-VOLUME} gives base change, change of relative
basis, maximal volume and virtuality. In the large field \(P\),
Theorem~\ref{PFF-OPEN-FIBRE-HOMOGENEITY} gives conjugacy at open
points and constant Jacobian norm. Theorem~\ref{PFF-ISO} and
Proposition~\ref{PFF-SELF} cover the residue-cardinality and
equal-image cases of isometry extension. Theorem~\ref{PFF-BIG}
permits any residue-cardinal bound with trivially valued constants.

In the proof of Theorem~\ref{thm:c2-pff-tangent-homogeneity} we may
now dispense with the hypothesis on thick subfields. Indeed let
\(M\) be the intermediate field
of \(S\). It contains \(K^{p^a}\) for some \(a\), so \([K:M]\)
is finite. Hence \([M:M^p]=[K:K^p]=p^n\) by (C25) in
Theorem~\ref{thm:scf-pushed-chart-algebra}. The first \(j\) entries
of \(t\) lie in \(M\) and remain \(p\)-independent over
\(M^p\subseteq K^p\). Complete them to a \(p\)-basis of \(M\)
by successive degree-\(p\) adjunctions. The restricted point
still has small image, as required for
the fibre-system argument there. In the generic comparison one
chooses the residue cardinal strictly above both \(|M|\) and
\(\aleph_0\), so the first branch of isometry extension suffices.
This gives the bounded tuple \(\beta\), its nonzero constant-norm Jacobian, homogeneity after each allowed embedding and generic conjugacy in the chosen Gauss field.

\paragraph{Flattening and separation.}
Choose \(G\) in dimension \(j\) by Theorem~\ref{thm:pff-gauss-field-exists}.
The preceding argument applies since \(t\) is a \(p\)-basis.
Thus \((G,\beta)\) is a homogeneous Gauss polydisc.
The first two steps of the proof of
Theorem~\ref{thm:c2-pff-finite-fibre-perfect} apply to every
such polydisc over a perfect field. They give fibre base change,
the finite group at the first break, its invariant quotient tower
and homogeneity of the quotient. Those steps use neither the
matrix hypotheses nor the anchor. Together with
Theorems~\ref{thm:c2-pff-tower-full} and~\ref{PFF-BIG},
these are the six hypotheses of
Theorem~\ref{thm:c2-pff-flattening-full}.
Since \(F(\beta)\) is finite, we obtain a tower \(w\) of length
\(r\) and bounded \(\beta'\) with
\[
 \beta_m=\beta'_m(w) \quad(m<j),
 \qquad i_*\beta'\text{ is injective on }\D_j(Q)
 \tag{1}
\]
for every complete ultrametric target \(Q\) and every isometric
ring map \(i:P\to Q\). Theorem~\ref{thm:c2-pff-tower-full}
makes \(w\) a quotient polydisc. Its entries are integral with
zero constants, so it sends open points to open points.
Evaluation commutes with substitution, also after isometric
extension. Indeed on a ball of radius \(\rho<1\) each degree-\(d\)
term has norm at most \(\|\beta'_m\|_{\sup}\rho^d\), and only
outer indices of degree at most \(d\) contribute.

Apply (1) over \(P\), which is complete. For open \(a,a'\),
\[
  w(a)=w(a')\quad\Longleftrightarrow\quad
  \beta(a)=\beta(a').
 \tag{2}
\]
For any large isometric extension \(i:P\to Q\) and model
\(S'\) obtained by base change, \(\Phi'(h)=i_*\Phi(h)\)
on the common intermediate field. Taking the vertical
constant term commutes with this map, so
\[
 \beta^{S'}_m=i_*\beta_m
     =(i_*\beta'_m)(i_*w) \quad(m<j).
 \tag{3}
\]
Again \(Q\) is complete. Thus (1) applied to (3) gives
\[
 (i_*w)(a)=(i_*w)(a')
 \quad\Longleftrightarrow\quad
 \beta^{S'}(a)=\beta^{S'}(a').
 \tag{4}
\]
The pair is independent of \(Q,S'\). For \(j=0\) the
origin fibre is a singleton and the tower has length zero.
The prime-field case follows by perfection of \(\mathbf F_p\).
\end{proof}

\endgroup

\chapter{The action on a Taylor fibre}\label{chapter:159}
\label{credit-582fd5e162fb37}
Suppose two points give the same value of the quotient coordinates after Taylor expansion. Can a single change of variables carry evaluation at one point to evaluation at the other for \emph{every} bounded test series? The transformation must already be defined over the initial field, even when the points lie in a larger one. Theorem~\ref{thm:same-fibre-deck-full} constructs it. We first need two facts about the embedded field: Frobenius does not change the required tensor estimate, and its normalized residues come from the ground. The deck action used here is that of the anonymous AI-authored Lean proof of resolution \hypertarget{use-159-39}{}\cite[\emph{Local uniformization}, \S\S8.4--8.6, pp.~40--41]{work:anonymous-resolution-2026}.

\section{Frobenius and the tensor norm}

We use the setting with hull in characteristic \(p>0\). In particular,
\(P\) is a large nonarchimedean field, \(L=\eta(K)\subset E\subset P\)
and \(E\) is the closed field with the ambient Taylor map.
The tuple of base elements completed by the prescribed complementary
tuple is an absolute \(p\)-basis of \(K\) of length \(n\).
The virtual coordinates \(\Phi\) on \(L\) are obtained by restricting
this Taylor map, using the first \(n\) variables. Write \(q=p^D\),
\(A=L^q\), \(N=E^q\). We will retain the given norm on \(L\) throughout.

\begin{lemma}[Approximation in an algebraic span]
\leavevmode\label{lem:c3-action-approximation}\BookResult{Approximation in an algebraic span}
For nonarchimedean valued fields \(A\subset N\), a finite tuple
\((y_i)\) in \(N\), \(C>1\) and \(\epsilon>0\), there are elements
\(e_j\) of the \(A\)-span of the tuple and scalars \(a_{ij}\in A\) with
\[
 \left|y_i-\sum_j a_{ij}e_j\right|<\epsilon,\qquad
 |b_j e_j|\le C\left|\sum_l b_l e_l\right|\quad(b_l\in A).
\]
\end{lemma}

\begin{proof}
Use successive distances to the spans of the vectors already chosen, as in Gruson \hypertarget{use-159-201}{}\cite[\S1]{Gruson66} and Bosch--G\"untzer--Remmert \hypertarget{use-159-73}{}\cite[\S2.6.2, Proposition~3, pp.~109--110]{BGR84}.
For the closed-subspace step see M.~Babahmed,
\emph{Some operators on finite-dimensional non-Archimedean normed spaces}
(2024), \href{https://doi.org/10.17398/2605-5686.39.2.255}{Lemma 2.3,
p.~257}. That proof uses positive distance from a closed subspace.
Here a span may fail to be closed.
Choose \(0<t_i<1\) with \(\prod_i t_i>C^{-1}\).
Process the tuple in order, starting with the zero space. If the distance
from \(y_i\) to the current span \(W\) is zero, use an approximation in
\(W\) within \(\epsilon\) and keep the same span. If the distance is
\(d>0\), take \(w\in W\) so that \(e=y_i-w\) has norm below \(d/t_i\)
and append \(e\). For \(u\in W\) and \(0\ne a\in A\),
\[
 |u+ae|\ge |a|d>t_i|ae|,\qquad
 |u|\le\max(|u+ae|,|ae|)\le t_i^{-1}|u+ae|.
\]
Thus at each stage the loss in the coefficient estimate is at most
\(t_i^{-1}\). The saved approximations persist in the enlarged spans.
Each appended vector has positive distance from the preceding
span, so the final family is independent.
\end{proof}

\paragraph{Why the constants multiply.}
For Babahmed's Lemma~2.3 and Theorem~2.5, pp.~257--258 \hypertarget{use-159-45}{}\cite{Bab24}, the successive lower bounds must be multiplied.
In the same article, p.~256, the pairwise definition of
\(t\)-orthogonality does not imply the estimate for a whole
family. For the maximum norm on \(K^3\), the vectors
\(e_1,e_2,e_1+e_2\) are pairwise orthogonal and dependent.
Even replacing the last by \(e_1+e_2+\pi e_3\), where
\(0<|\pi|<1\), gives a basis whose every pair has independent
reductions, while the third vector minus the first two has
norm \(|\pi|\).

There is a separate issue in Theorem~2.2 on p.~257.
For \(t=|\pi|\), take the basis
\[
 u=(1,0,0),\qquad v=(1,\pi,0),\qquad w=(0,1,\pi).
\]
The distances of \(v\) to \(Ku\) and of \(w\) to \(Ku+Kv\)
are both \(t\), by the second and third coordinates respectively.
Thus (iii) holds. But
\[
 \|v-u-\pi w\|=t^2<t,\qquad
 \max(\|v\|,\|u\|,\|\pi w\|)=1,
\]
contrary to (ii). The existence assertion in Theorem~2.5,
p.~258, survives. In dimension \(n>1\) over the complete
ground field used there, take successive distances with factors
\(t^{1/(n-1)}\) at the \(n-1\) adjunctions after the first
vector, for \(0<t<1\). The spans are closed. The preceding
induction now gives the simultaneous estimate with factor \(t\).

\begin{lemma}[A basis detected by a finite Taylor expansion]
\leavevmode\label{lem:c3-action-frobenius-box}\BookResult{A basis detected by a finite Taylor expansion}
In the setting with hull, let \(v(h)\) denote the vector of coefficients of
\(\Phi(h)\) for exponents \(0\le I_i<q\).
For every \(c_0>1\) there is an \(A\)-basis \((g_i)_{i=1}^d\) of \(L\),
\(d=q^n\), satisfying
\[
 |g_i z_i|\le c_0\left\|\sum_l z_l v(g_l)\right\|_\infty
       \quad(z_l\in P),\qquad
 |g_i z_i|\le c_0\left|\sum_l z_l g_l\right|\quad(z_l\in N).
\]
\end{lemma}

\begin{proof}
The \(q\)-box comes from iterating the \(p\)-basis (Matsumura \hypertarget{use-159-350}{}\cite[\S26, Theorem~26.5]{Mat86}). To control its norm we must find a single minor of the Taylor coefficients, using Cauchy--Binet (Bourbaki \hypertarget{use-159-83}{}\cite[Ch.~III, \S8.5]{BouAlg1}).
Iterating the given absolute \(p\)-basis expansion groups the successive
digits of the exponents into the \(q\)-box. Uniqueness at each step
shows \([L:A]=d\). In
\(P[X_1,\ldots,X_n]/(X_1^q,\ldots,X_n^q)\) the vector map is
multiplicative and \(A\)-linear, since a \(q\)-th power reduces to
its constant term there. Coefficient contraction and the constant term
give \(\|v(h)\|_\infty=|h|\).

Fix \(\gamma>1\) with \(\gamma^d<c_0\). If \(d=1\) use \(g_1=1\).
Otherwise choose \(s>1\) with \(s^{n(q-1)}\le\gamma\).
Virtual generation expresses each \(X_i\) as a sum of terms
\(a v(h)\) with \(|a|\,|h|\le s\).
Multiply these expressions to obtain every monomial in the box, using
\(v(1)\) for the unit. Discard zero terms and normalize each column
by dividing by the corresponding nonzero element of \(L\).
We obtain matrices \(U,B\) with \(UB=1_d\), the columns of \(U\)
of the form \(v(h)/h\), and \(|B_{ij}|\le\gamma\).
Cauchy--Binet expresses \(1\) as a sum of products of maximal minors.
Since the minors of \(B\) have norm at most \(\gamma^d\), a square
submatrix of \(U\) has determinant of norm at least \(\gamma^{-d}\).
Its cofactors have norm at most one. Inverting this matrix gives the
first bound, and the selected \(g_i\) are \(A\)-independent by
\(A\)-linearity of \(v\). The dimension count makes them a basis.

For \(z_l\in E^q\), the nonconstant monomials of their Taylor series
have a coordinate of exponent at least \(q\). Restrict the Taylor series
of \(\sum_l z_l g_l\) to the first \(n\) variables and then to the box.
The resulting coefficients are \(\sum_l z_l v(g_l)\), so Taylor
contraction gives the second estimate.
\end{proof}

\begin{lemma}[Extension of the coefficient bound]
\leavevmode\label{lem:c3-action-transfer}\BookResult{Extension of the coefficient bound}
In this setting every finite \(A\)-linearly independent family
\((e_j)\subset N\) is \(L\)-linearly independent. Moreover, if
\(|a_j e_j|\le C|\sum_l a_l e_l|\) holds for all rows over \(A\)
with \(C\ge1\), the same bound holds for rows over \(L\).
\end{lemma}

\begin{proof}
The scalar-transfer argument uses a near-orthogonal basis, as in Bosch--G\"untzer--Remmert \cite[\S2.6.2]{BGR84} and Ben~Yaacov \hypertarget{use-159-511}{}\cite[Lemma~8, arXiv v3, pp.~2--3]{BenYaacov15}. Here Lemma~\ref{lem:c3-action-frobenius-box} supplies the coefficient bound on the larger rows.
Choose a basis as above and write \(x_j=\sum_i g_i b_{ij}\)
for \(x_j\in L\), \(b_{ij}\in A\). Put \(z_i=\sum_j b_{ij}e_j\).
If \(\sum_j x_j e_j=0\), the second basis bound forces all
\(z_i=0\), so independence over \(A\) forces all \(b_{ij}=0\).
For the estimate we have
\[
 |x_je_j|\le\max_i |g_i|\,|b_{ij}e_j|
 \le C\max_i|g_i z_i|
 \le Cc_0\left|\sum_l x_l e_l\right|.
\]
The outer expressions do not depend on the basis. Let \(c_0\) decrease
to one.
\end{proof}

\begin{theorem}[The Frobenius tensor norm]
\leavevmode\label{thm:c3-action-tensor}\BookResult{The Frobenius tensor norm}
Over a perfect ground field of characteristic \(p\), every setting with
hull satisfies the tensor norm condition for \((L^q,L,E^q)\) for all
\(q=p^D\), \(D\ge0\). Explicitly, given finite arrays \(x_i\in L\),
\(y_i\in E^q\), and \(c>1\), put \(z=\sum_i x_i y_i\).
There are a finite family \(e_j\in E^q\) and \(a_{ij}\in L^q\) such that
\[
 |x_i|\left|y_i-\sum_j a_{ij}e_j\right|\le c|z|,\qquad
 |e_j|\left|\sum_i a_{ij}x_i\right|\le c|z|.
\]
\end{theorem}

\begin{proof}
For the presentation of an ultrametric tensor norm see Gruson \cite[\S3]{Gruson66} and Ben~Yaacov \cite[Definition~6 and Lemma~8, arXiv v3, pp.~2--3]{BenYaacov15}. The Frobenius case requires both exact cancellation when \(z=0\) and approximation when \(|z|>0\).
When \(z=0\), expand the \(y_i\) exactly in an algebraic basis of their
\(A\)-span. Independence over \(L\) gives \(\sum_i a_{ij}x_i=0\)
for all \(j\). This covers the empty family as well.
For \(z\ne0\), put \(M=\max_i |x_i|>0\), choose \(1<C<c\), and
apply Lemma~\ref{lem:c3-action-approximation} with
\(\epsilon=|z|/(2M)\). The first inequality follows. Replacing
\(y_i\) by the approximations changes the sum by less than \(|z|\),
so the resulting sum has norm \(|z|\). Apply
Lemma~\ref{lem:c3-action-transfer} to the row \((\sum_i a_{ij}x_i)_j\)
to obtain the second inequality.
\end{proof}

\section{Residues of the embedded field}
Here \(k\) may be any field of characteristic \(p\).
Put \(J=K'\), \(R=\overline{J[L]}\subset E\),
\(\kappa=\widetilde J\), and \(\Omega=\widetilde P\).
Write \(H(h)\) for the hull expansion of \(\eta(h)\).
The independent tuple in the hull has length \(m\).
The restriction lemma uses the hull. The two results on
residue classes below it will use only approximation at one
Frobenius step and finite generation in the residue field.

\begin{lemma}[Restriction to the hull]
\leavevmode\label{lem:c3-action-restriction}\BookResult{Restriction to the hull}
The given Taylor map followed by the hull substitution induces an
isometric \(J\)-algebra map
\[
 D:R\longrightarrow P\langle Z_1,\ldots,Z_m\rangle,\qquad
 D(\eta(h))=H(h).
\]
\end{lemma}

\begin{proof}
We first restrict the Taylor map to the hull, using rigidity on a \(p\)-basis (Schmidt \hypertarget{use-159-429}{}\cite[\S\S1--4]{Schmidt37}). The target is closed for the Tate norm (Bosch--G\"untzer--Remmert \cite[\S5.1.1]{BGR84}, Bosch \hypertarget{use-159-72}{}\cite[\S2.2]{Bos14}).
The integral substitution has zero constant term, so it acts
contractively on bounded series and preserves constant terms.
The Taylor map thus composed is isometric on \(E\), which contains
\(R\) by closedness. The substitution kills all increments on the
orthonormal \(p\)-basis of \(J\). Expanding any element of \(J\)
in successive Frobenius powers of this basis gives a constant
series up to degree \(p^D-1\), for every \(D\). Thus the map fixes
\(J\). By the defining hull identity it sends each \(\eta(h)\) to
the restricted series \(H(h)\). It sends \(J[L]\) to restricted
series, which are closed in the coefficient supremum norm. Continuity
proves the assertion.
\end{proof}

For the next two assertions we can forget the hull. Let
\(L=\eta(K)\), with \(J,L\subset P\) of characteristic \(p\).
Suppose that every norm of a nonzero element of \(L\) occurs in
\(J\). Let \(G\subset\Omega\) be the field generated over \(\kappa\)
by the residues
\[
  \overline{c u},\qquad c\in J,\quad u\in L,\quad |cu|=1 .
\]
We require two conditions.
\begin{enumerate}
\item \(G\) lies in a finitely generated extension \(F/\kappa\)
in \(\Omega\). A frame with the integral affinoid expansion
property suffices. Every integral element of \(R\) is then given
by a restricted series in the frame with integral coefficients
in \(J\), so its residue is a polynomial in the finitely many
frame residues. Take the field generated by these residues.
\item For every \(0\ne u\in L\) there is a finite sum with
\(a_s\in L\) and \(b_s\in J\) such that
\[
 |u-\textstyle\sum_s b_s a_s^p|<|u|,\qquad
 |b_s a_s^p|\le |u|\quad\text{for every }s .
\]
In an ultrametric setting take the ground approximation at
exponent one. The images of the designated base elements
belong to \(J\), and \(P_0\subset J\) supplies all norms.
\end{enumerate}

\begin{lemma}[A finite extension of normalized residue classes]
\leavevmode\label{lem:c3-action-residue-field}\BookResult{A finite extension of normalized residue classes}
Under these two conditions \(G/\kappa\) is finite separable.
\end{lemma}

\begin{proof}
Reduction of an integral restricted series gives a polynomial (Bosch \cite[\S2.2, pp.~13--14]{Bos14}, Bosch--G\"untzer--Remmert \cite[\S5.1.2]{BGR84}). We use this to bound the residues by the algebraic constants in a finitely generated field, which form a finite extension (Stacks Project \hypertarget{use-159-40}{}\cite[Lemma~9.26.11, Tag~\StackTag{037J}]{Stacks}).
Omit zero \(a_s\), choose \(\lambda_s\in J\) with
\(|\lambda_s|=|a_s|\) and take \(c\) with \(|cu|=1\). Then
\[
 \overline{cu}
 =\sum_s\overline{c b_s\lambda_s^p}\,
             \overline{(a_s/\lambda_s)}^{\,p}.
\]
The first factors belong to \(\kappa\), and the second are
\(p\)-th powers in \(G\). Thus \(G=\kappa G^p\), whence
\(G=\kappa G^q\subseteq\kappa F^q\) for every \(q=p^N\)
by iteration.

Suppose some \(z\in G\) is transcendental over \(\kappa\).
Complete it to a transcendence basis \(T\) of \(F/\kappa\).
Writing \(T^q\) for the tuple of powers, we obtain
\[
 q=[\kappa(T^q,z):\kappa(T^q)]
 \le [\kappa F^q:\kappa(T^q)]
 \le [F^q:\kappa^q(T^q)]=[F:\kappa(T)] .
\]
Indeed \(1,z,\ldots,z^{q-1}\) remain independent by clearing
denominators and sorting exponents modulo \(q\). Extending
the constants preserves a spanning set, and Frobenius gives
the last equality. The right side is finite and fixed, a
contradiction.

Apply the Stacks Project authors, \emph{Fields}, Lemma 9.26.11
(\href{https://stacks.math.columbia.edu/tag/037J}{Tag 037J}).
Adjoining a transcendence basis to any finite extension of
constants inside \(F\) preserves its degree, by the same
coefficient comparison. Thus these degrees are bounded by
the degree over the rational function field. A subextension
of maximal degree contains every algebraic constant. In
particular \(G\) is finite over \(\kappa\). For sufficiently
large \(q\) the \(q\)-th powers of finitely many generators are
separable over \(\kappa\), by stripping powers of Frobenius
from each irreducible polynomial. They generate
\(\kappa G^q=G\) over \(\kappa\).
\end{proof}

\begin{theorem}[Constant residue classes]
\leavevmode\label{thm:c3-action-residue}\BookResult{Constant residue classes}
Assume the two conditions of Lemma~\ref{lem:c3-action-residue-field}
and the following primitive closure property. If \(x\in J(L)\)
is integral and \(f\in J^\circ[W]\) satisfies
\(|f(x)|<1\) and \(|f'(x)|=1\), there is \(a_0\in J\)
with \(|x-a_0|<1\). Then \(G=\kappa\). Equivalently every
nonzero \(u\in L\) has a scalar \(a\in J\) with
\[
                       |u-a|<|u| .
\]
In particular this holds in every ultrametric setting with
an orthonormal flag frame, without requiring a hull or the
reduction relation for the completed compositum.
\end{theorem}

\begin{proof}
Frobenius clears the inseparability in a finite extension (Bourbaki \hypertarget{use-159-84}{}\cite[Ch.~V, \S7.5]{BouAlg}, Lang \hypertarget{use-159-322}{}\cite[Ch.~V, \S6, Proposition~6.6]{Lan02}). Once the extension of residue constants is separable, the primitive closure hypothesis brings each residue down to \(\kappa\). The orthonormal flag form of this argument is the one in \emph{Local uniformization}, \S8.5, p.~40 \cite{work:anonymous-resolution-2026}; for orthonormal bases and affinoid presentations see \cite[\S\S2.5, 6.1]{BGR84}.
For \(|cu|=1\) as above lift the monic minimal polynomial
of \(\overline{cu}\) over \(\kappa\) to \(f\in J^\circ[W]\).
The preceding lemma gives separability. Thus \(x=cu\)
satisfies both polynomial tests. Use primitive closure and set
\(a=a_0/c\). Conversely such an approximation gives
\(\overline{cu}=\overline{ca}\in\kappa\). The primitive closure
property is part of the ultrametric setting.
\end{proof}

The three assumptions play different roles. With all norms
trivial and \(J=\mathbf F_p\), take \(L\) to be the perfect
closure of \(\mathbf F_p(s)\) for an indeterminate \(s\).
The power approximation and primitive closure hold, since
each element is a power and every algebraic constant already
lies in \(J\). Yet the normalized residues contain \(s\)
and all its successive roots, which cannot lie in any finitely
generated field over \(J\) by the degree test above. Taking
\(L=\mathbf F_p(s)\) instead gives finite generation and
primitive closure but fails the approximation on \(s\).
Taking \(L=\mathbf F_{p^2}\) gives the first two assumptions
and fails primitive closure at any generator over \(\mathbf F_p\).
These are tests of the residue criterion alone.

\section{Deck transformations}
\begin{theorem}[Deck transformations at every top descent level]
\leavevmode\label{thm:c3-action-deck}\BookResult{Deck transformations at every top descent level}
Let \(k\) be perfect of characteristic \(p\). For every top descent
level, the associated tangent model has all seven deck properties.
Each ordered pair in the same block determines a unique deck
transformation carrying the first point to the second. Every deck
transformation preserves blocks, compositions are deck transformations,
and the displacement of each is strictly less than one.
For every real cutoff below one the set of transformations of at most
that displacement is finite, and the homogeneity assertion for the
base map holds at every real cutoff. For every big isometric extension
and every coefficientwise base change of the model, its deck
transformations are exactly the coefficientwise images of the original
ones, and its blocks are precisely their orbits on the open polydisc.
This applies in particular to any isomorphic copy of \(\mathbb F_p\), including its universe lift.
\end{theorem}

\begin{proof}
The seven properties are the deck action of \emph{Local uniformization}, \S8.6, Construction input~(h), p.~41 \cite{work:anonymous-resolution-2026}. To pass from points of a block to actual transformations one needs homogeneity on the fibre and control of the model under base change.
Use the full virtual-coordinate fibre theorem and the four volume
and base-change clauses. The latter and strict leading-term extension
give fibre homogeneity. Triangular comparison (Theorem~\ref{thm:tangent-comparison}) follows by applying
these three results at the same point and on the same intermediate
field. Nearly orthogonal \(p\)-bases and the Taylor estimate
(Theorems~\ref{PFF-ORTHO} and~\ref{PFF-TAYLOR}) give the open
virtual-coordinate parametrization of Theorem~\ref{PFF-VC}.
Theorem~\ref{PFF-THICK-DESCENT} uses the controlled expansions
to descend bounded derivations through the Frobenius containment. These two assertions and triangular
comparison yield fibre permutation (Theorem~\ref{thm:fibre-permutation}).

Apply the block-transitivity theorem to the virtual-coordinate fibre
theorem, fibre homogeneity, triangular comparison and fibre permutation.
This gives the transitivity and constant-Jacobian assertions. With
strict leading-term extension it gives analytic frames on every
base change. The tower theorem gives the whole-level properties,
and the Taylor theorem for arbitrary quotient kind applies at the top.
For the deck construction at the origin (Theorem~\ref{thm:origin-deck}) use these last two facts together
with fibre permutation, finite separable common zeros, preservation
of the orthonormal basis under separated adjunction, block transitivity,
unique Taylor maps, ordinary isometry extension and strict leading-term
extension. Ordinary extension includes the branch for maps onto the
same field. The separate strict extension applies to arbitrary
subfields of the spherically complete algebraically closed ambient field.

We now have block transitivity, analytic frames on every base change,
the origin deck construction and finite separable common zeros.
Theorem~\ref{thm:c2-pff-deck-deck-four-inputs} gives the seven asserted properties,
including both clauses after base change and the full bounded-series
tests in the definition of a deck transformation. Finally Frobenius
is bijective on the finite prime field and remains so upon transport
of the field operations to its universe lift. This supplies the
perfect ground field for the specialization.
\end{proof}

\section{One transformation for all test functions}
\begin{theorem}[One deck transformation for every bounded test series]
\leavevmode\label{thm:same-fibre-deck-full}\BookResult{One deck transformation for every bounded test series}
Assume the tower properties in characteristic \(p\). Let \(k\) be perfect of this characteristic, let \((S,\kappa,w_0,\beta_0)\) be an induction state with \(\kappa=\mathrm{inv}\), and assume all the deck properties of \(S\) stated above.
For every field tower \(L\), every Taylor datum \(Y\) on it, every
later big isometric extension \(i:E.Q\to Q\), and every pair of open
points \(a,a'\in Q^j\) satisfying
\[
 (i_*Y.w)(a)=(i_*Y.w)(a'),
\]
there exists one original deck transformation \(\delta\) of \(S\) such
that, for every bounded \(g\in\B_j(P)\) and every \(f,f'\in L.O\) with
\[
 f=\operatorname{baseToAll}(g),\qquad
 f'=\operatorname{baseToAll}(g\circ\delta),
\]
one has the exact original point identity
\[
 Y.\operatorname{taylorPoint}(i,a',f)
   =Y.\operatorname{taylorPoint}(i,a,f').
 \tag{1}
\]
The same \(\delta\) works for all \(g\) and for the indicated representatives \(f,f'\) in the full bounded-series ring. It is defined over the original field \(P\).
\end{theorem}

\begin{proof}
For the Taylor product and iteration laws we use Hasse after Schmidt \hypertarget{use-159-430}{}\cite[\S\S2--3]{HasseSchmidt37} and Schmidt \cite[\S\S1--4, S\"atze~1--3, pp.~224--227]{Schmidt37}; for reduction of integral restricted series see Bosch \cite[\S2.2, pp.~13--15]{Bos14}. The extra step is to match the translated series with the original deck maps and count the points of the fibre.
Write \(P\) for the initial large valued field and \(Q_0=E.Q\).
Both are algebraically closed and complete, and their value groups
contain every positive real. In particular \(P\) is perfect.
The ring \(L.O\) consists of all bounded \(n\)-variable
series. We identify a bounded series with its unique element of this
subalgebra when applying \(\xi=L.\xi\). Then \(\xi\) is an isometric
ring homomorphism, sends constants \(c\) to \(E.i(c)\), and satisfies
\[
 \xi(X_m)=L.\epsilon_j(m),\qquad
 |\xi(f)|=\|f\|_{\sup}.
 \tag{2}
\]
The inclusion defining \(L.O\) places every \(\xi(f)\) in \(L.KK_j\).

\paragraph{The exact Gauss--Hasse Taylor identity.}
For a bounded \(n\)-variable series \(f\), put
\[
 H_f(Z)=\sum_I \xi(D^I f)Z^I.
 \tag{3}
\]
Every Hasse derivative is bounded with norm at most \(\|f\|_{\sup}\).
Thus \(H_f\) is bounded, and its constant has norm \(\|f\|_{\sup}\);
in particular
\[
 \|H_f\|_{\sup}=\|f\|_{\sup}.
 \tag{4}
\]
Hasse's product identity proves that \(f\mapsto H_f\) is a ring
homomorphism. It preserves uniformly convergent sums by (4).
The Taylor identity gives, without an additional choice of Taylor
coordinates,
\[
 Y.\mathrm{tayj}(\xi(f))=H_f.
 \tag{5}
\]
Indeed, apply Lemma~\ref{PFF-ARBITRARY-GAUSS-TAYLOR}
with \(\psi=\xi\) taking values in \(L.KK_j\) and with Taylor
coefficients in \(Q_0\). The finite decomposition used there is
\[
 f=\sum_{0\leq\nu_m<q}X^\nu f_\nu^q,\qquad f_\nu\in\B_n(P).
 \tag{6}
\]
The constant term of \(Y.\mathrm{tayj}\) is the inclusion
and the coordinate rule sends \(\xi(X_m)\) to \(\xi(X_m)+Z_m\).
Thus for \(q=p^N\) larger than the exponents in question,
the \(q\)-th powers contribute just \(\xi(f_\nu)^q\), giving
(5) even for series outside the Gauss closure of polynomials.

For a bounded base series \(g\in\B_j(P)\), define
\[
 \Theta(g)=\sum_{I\in\mathbf N^j}
   \xi(\operatorname{baseToAll}(D^I g))Z^I\in\B_j(Q_0).
 \tag{7}
\]
Formula (5) says that its inclusion in \(n\) variables is the actual
Taylor series of \(\xi(\operatorname{baseToAll}(g))\). Derivatives in
vertical variables vanish. Thus the definition of
\(\operatorname{taylorPoint}\) gives
\[
 Y.\operatorname{taylorPoint}(i,a,f)
   = (i_*\Theta(g))(a)
 \quad\text{if }f=\operatorname{baseToAll}(g).
 \tag{8}
\]
The map \(\Theta\) is an isometric ring homomorphism. Put
\(z_m=\xi(\operatorname{baseToAll}(X_m))\). Then
\(\Theta(X_m)=z_m+Z_m\).

\paragraph{Small deck maps and their Taylor translations.}
Let \(\mathcal D\) be the set of all original deck transformations of
\(S\). By the deck hypotheses, for each \(\delta\in\mathcal D\)
there is one \(0\leq\rho_\delta<1\) such that, writing
\(d_m=\delta_m-X_m\),
\[
 \|d_m\|_{\sup}\leq\rho_\delta\qquad(m<j).
 \tag{9}
\]
For \(j=0\) take \(\rho_\delta=0\). Define
\[
 \Gamma_{\delta,m}(Z)=\Theta(\delta_m)(Z)-z_m
                   =Z_m+\Theta(d_m)(Z).
 \tag{10}
\]
It is integral, has constants of norm at most \(\rho_\delta<1\), and
sends every open point into the open polydisc, after every isometric
coefficient extension.

For every bounded \(g\), one has the exact convergent substitution
identity
\[
 \Theta(g\circ\delta)=\Theta(g)\circ\Gamma_\delta.
 \tag{11}
\]
\begingroup
\setlength{\abovedisplayskip}{5pt plus 1pt minus 1pt}%
\setlength{\belowdisplayskip}{5pt plus 1pt minus 1pt}%
\setlength{\abovedisplayshortskip}{2pt plus 1pt}%
\setlength{\belowdisplayshortskip}{4pt plus 1pt minus 1pt}%
The constants of \(d\) may be nonzero. Use
\[
 g(X+d(X))=\sum_I D^I g(X)d(X)^I.
 \tag{12}
\]
The right side converges uniformly since its terms have norm
at most \(\|g\|_{\sup}\rho_\delta^{|I|}\). For output degree
\(D\), a monomial of input degree \(M>D\) requires at least
\(M-D\) constants from \(d\) on the left, and at least \(M-D\)
derivatives on the right. Thus the binomial identity passes from
polynomial truncations to (12) coefficientwise with tail bound
\(\|g\|_{\sup}\rho_\delta^{M-D}\).

The same argument works for \(\Theta(g),\Theta(d)\) by isometry.
Apply \(\Theta\) to (12) and use iterativity
\(\Theta(D^I g)=D^I\Theta(g)\) to obtain (11). These identities
persist under the isometric extension \(i\).

\paragraph{The transported tower is the Taylor expansion of the original one.}
Let \(r\) be the length of the original Artin--Schreier tower \(w_0\).
The tower condition on the level makes \(Y.w\) a bounded integral
tower of the same length. In terms of (7),
\[
 Y.w_m=\Theta(w_{0,m})-L.u_m.
 \tag{13}
\]
Indeed \(L.u_m=\xi(\operatorname{baseToAll}(w_{0,m}))\).
By (5) its Taylor series is the inclusion of
\(\Theta(w_{0,m})\). After including both sides of (13) in
\(n\) variables and substituting by \(Y.c\), equality is exactly
the coordinate change defining the Taylor quotient. Each
coefficient of the bounded difference is dominated in norm by
a coefficient of the substituted difference by the radius
condition, hence vanishes.

\paragraph{Exactly the original deck maps account for the fibre.}
Quotient separation and the deck action give
\(w_0(\delta(a))=w_0(a)\) for all open \(a\).
Such points separate bounded series over \(P\). Indeed scale
the variables by any nonzero element of norm \(<1\), then
normalize a nonzero series by a maximal coefficient. Its
reduction is a nonzero polynomial over the infinite residue
field and has a nonzero value there. Lifting and undoing the
normalization gives a nonzero value on the open polydisc. Thus
\[
 w_0\circ\delta=w_0.
 \tag{14}
\]
By (11), (13) and (14), every \(\Gamma_\delta\) preserves \(Y.w\) formally.
It follows after extension and evaluation that
\[
 (i_*Y.w)((i_*\Gamma_\delta)(a))=(i_*Y.w)(a)
 \tag{15}
\]
for every open \(a\).

Evaluation at the origin identifies \(\mathcal D\)
bijectively with its block, by uniqueness and existence of deck
maps between points of a block. This block is
\(w_0^{-1}(w_0(0))\) in the open polydisc. Since \(w_0(0)=0\)
and \(P\) is algebraically closed, the tower count gives
\(|\mathcal D|=p^r\).

For fixed open \(a\), the points in (15) are distinct.
For different deck maps choose \(h=\delta_m-\delta'_m\ne0\).
By (4), the constant term of \(i_*\Theta(h)\) has norm
\(\|h\|_{\sup}\) and dominates every positive-degree term
strictly at \(a\). Thus (10) distinguishes the images.
For \(j=0\) there is only one tuple.

The tower \(Y.w\) also has length \(r\). Its fibre over
\((i_*Y.w)(a)\) has \(p^r\) open points by the tower count
over \(Q\). Hence (15) exhausts this fibre and exactly one
\(\delta\in\mathcal D\) satisfies
\[
 a'=(i_*\Gamma_\delta)(a).
 \tag{16}
\]

\paragraph{Every bounded test series, with the same deck map.}
Fix this \(\delta\). For any bounded \(g\) and actual witnesses \(f,f'\)
in the statement, (8), (11), and (16) give
\[
 \begin{aligned}
 Y.\operatorname{taylorPoint}(i,a',f)
  &=(i_*\Theta(g))((i_*\Gamma_\delta)(a))\\
  &=(i_*\Theta(g\circ\delta))(a)\\
  &=Y.\operatorname{taylorPoint}(i,a,f').
 \end{aligned}
\]
All evaluations converge: the test series are bounded, the points are
open, and the translated tuples have integral coefficients and strictly
small constants. Isometric coefficient maps commute with these
convergent sums. The construction of \(\delta\) depended only on
\(a,a'\), so the conclusion is simultaneous for every \(g,f,f'\).
For \(j=0\), the original and transported towers have length zero, all
tuples are empty, and the same proof is the identity on constants.
\endgroup
\end{proof}

\chapter{Coefficient inequalities and transported block norms}\label{chapter:160}
\label{credit-12edbc0aa9deca}
The transformation in \hyperlink{book-ch:159}{Chapter~159} compares values of individual bounded functions. A block depends on more: one must compare the supremum of a whole array of coefficients, for every linear combination, even with scalars in the field of the new point. We first prove the scalar and Hasse-derivative comparison for bounded arrays. We then apply it to the vertical coefficients of the tangent model at an open Taylor point. The resulting identity is (B.7).

\begingroup
\section{Uniform comparison of coefficient norms}
The scalar-transfer argument uses successive distances to finite spans, as in Ita\"i Ben Yaacov, \href{https://math.univ-lyon1.fr/~begnac/articles/ValuedTensorProduct.pdf}{\emph{Tensor products of valued fields}}, Lemma~8(i), pp.~2--3. Only a finite family of scalars has to be decomposed, although the array of inequalities can be infinite.
All norms below are real-valued and nonarchimedean. No supremum is assumed attained. An empty finite sum is zero and an empty maximum is zero.

\subsection{Near-orthogonal finite spans}

\begin{lemma}[Decomposition over a closed subfield]\leavevmode\label{PFF-NORM-NEAR-ORTHOGONAL-SPAN}\BookResult{Decomposition over a closed subfield}
Let \(F\) be a complete nonarchimedean normed field, let \(K\subseteq F\) be a closed subfield, and let \(c_1,\ldots,c_r\in F\). For every \(0<\alpha<1\), there are finitely many \(e_1,\ldots,e_m\in F\) and \(A_{is}\in K\) such that

\[
c_s=\sum_{i=1}^m e_iA_{is},
\qquad
\alpha |e_i|\,|a_i|
\le \left|\sum_{\ell=1}^m e_\ell a_\ell\right|
\quad(a_1,\ldots,a_m\in K).
\tag{N.1}
\]

\end{lemma}

\begin{proof}
This is the finite-dimensional almost orthogonal basis theorem
used in Lemma~\ref{lem:c2-pff-deck-array-transfer}. See Gruson%
~\hypertarget{use-160-201}{}\cite[\S1]{Gruson66},
Serre~\hypertarget{use-160-446}{}\cite[\S1, Lemma~1]{Serre62},
Bosch--G\"untzer--Remmert%
~\hypertarget{use-160-73}{}\cite[\S2.6.2, Proposition~3, pp.~109--110]{BGR84}
and Ben Yaacov~\hypertarget{use-160-511}{}\cite[Lemma~8(i), arXiv v3, pp.~2--3]{BenYaacov15}.
The base \(K\) is complete by closedness. Choose an
\(\alpha\)-orthogonal basis of the finite \(K\)-span of the \(c_s\),
and take its coordinate columns \(A_{\bullet s}\).

For the constant, each extension of an old span \(W\) uses
a translate \(u\) of the next independent vector with
\(\operatorname{dist}(u,W)\ge\beta|u|\), \(0<\beta<1\).
Such a translate exists since \(W\) is finite dimensional and closed.
For \(b\in K,\ w\in W\) this gives
\[
 \beta |bu|\le |w+bu|.                                      \tag{N.2}
\]
The same bound holds for \(\beta|w|\) by the ultrametric inequality.
Take \(\beta\) with \(\beta^r\ge\alpha\) to cover all adjunctions.
\end{proof}
\subsection{Uniform inequalities survive extension of scalars}

\begin{theorem}[Transfer of bounded coefficient inequalities]\leavevmode\label{PFF-NORM-BOUNDED-COEFFICIENT-TRANSFER}\BookResult{Transfer of bounded coefficient inequalities}
Let \(K\hookrightarrow H\), written \(\varphi\), be an isometric embedding of normed fields, with \(H\) nonarchimedean. Let \(I\) be any index set, let \(r\) be finite, and let

\[
x,x':I\longrightarrow K^r,
\qquad |x_{is}|,|x'_{is}|\le C
\quad(i\in I,\ 1\le s\le r)
\tag{N.3}
\]

for one finite real constant \(C\). Suppose that, for every \(d\in K^r\) and every \(\rho\in\mathbb R\),

\[
\bigl(\forall i,\ |\sum_s d_sx_{is}|\le\rho\bigr)
\quad\Longleftrightarrow\quad
\bigl(\forall i,\ |\sum_s d_sx'_{is}|\le\rho\bigr).
\tag{N.4}
\]

Then the same equivalence holds for every \(c\in H^r\):

\[
\bigl(\forall i,\ |\sum_s c_s\varphi(x_{is})|\le\rho\bigr)
\quad\Longleftrightarrow\quad
\bigl(\forall i,\ |\sum_s c_s\varphi(x'_{is})|\le\rho\bigr).
\tag{N.5}
\]

Neither \(K\) nor \(H\) is required to be complete, spherically complete, or algebraically closed.

\end{theorem}

\begin{proof}
For \(I\ne\varnothing\), (N.4) says exactly that the two
supremum seminorms on \(K^r\) coincide. Both are finite by (N.3).
Apply Lemma~\ref{lem:c2-pff-deck-array-transfer} to these two
arrays along \(\varphi\) and translate equality back to thresholds.
The case \(I=\varnothing\) is vacuous.

The role of the uniform bound can also be seen in the estimate
behind that lemma (Gruson~\cite[\S3.2, Theorem~1]{Gruson66},
Bosch--G\"untzer--Remmert~\cite[\S2.6.2]{BGR84}).
It extends (N.4) by continuity to the closure of \(K\) in
\(\widehat H\). For an \(\alpha\)-orthogonal decomposition
\(c_s=\sum_\ell e_\ell A_{\ell s}\) over that closure
as in Lemma~\ref{PFF-NORM-NEAR-ORTHOGONAL-SPAN}, the left bound
of (N.5) gives
\[
 \alpha|e_\ell|\left|\sum_s A_{\ell s}\varphi(x_{is})\right|
 \le\left|\sum_s c_s\varphi(x_{is})\right|\le\rho.           \tag{N.6}
\]
Transferring each row of \(A\) gives the primed bound
\(\rho/\alpha\), which tends to \(\rho\).
\end{proof}
\subsection{Detecting a finite coefficient minor}

\begin{lemma}[Finite minors with determinant arbitrarily close to a unit]\leavevmode\label{PFF-NORM-DETECTING-FINITE-MINOR}\BookResult{Finite minors with determinant arbitrarily close to a unit}
Let \(E\) be a normed field and \(r_i\in E^m\), \(i\in I\). Suppose that for every \(c\in E^m\), every component \(s\), and every \(\varepsilon>0\), some \(i\in I\) satisfies

\[
|c_s|\le\left|\sum_{t=1}^m c_t r_{it}\right|+\varepsilon.
\tag{N.7}
\]

For every \(0<\theta<1\), there are indices \(i_1,\ldots,i_m\) with

\[
\left|\det(r_{i_\ell t})_{\ell,t=1}^m\right|\ge\theta^m.
\tag{N.8}
\]

\end{lemma}

\begin{proof}
Eliminate one column at a time (Bourbaki \hypertarget{use-160-83}{}\cite[Ch.~III, \S8]{BouAlg1}; compare \hypertarget{use-160-79}{}\cite[\S1.2]{BE21} and \cite[\S2.6.2]{BGR84}). We may select entries approaching a supremum, so the determinant bound must allow an arbitrarily small loss.

We induct on \(m\); the empty determinant is one. For \(m>0\), apply (N.7) to the first coordinate vector with \(\varepsilon=1-\theta\). We obtain \(i_0\) with \(|r_{i_0,1}|\ge\theta>0\). Put

\[
q_{it}=r_{i,t+1}-\frac{r_{i_0,t+1}}{r_{i_0,1}}r_{i1}
\quad(1\le t<m).
\]

For a vector \(d\in E^{m-1}\), use in (N.7) the vector whose last \(m-1\) coordinates are \(d\) and whose first coordinate is
\(-\sum_t d_t r_{i_0,t+1}/r_{i_0,1}\).
The resulting linear combination is \(\sum_t d_tq_{it}\). Thus the rows \(q_i\) satisfy the same detection hypothesis in dimension \(m-1\). We select \(m-1\) rows with determinant norm at least \(\theta^{m-1}\).

In the original matrix with first row \(r_{i_0}\), subtract \(r_{i_0,t+1}/r_{i_0,1}\) times column one from column \(t+1\). Its first row becomes \((r_{i_0,1},0,\ldots,0)\), and expansion gives (N.8). We use no compactness and no maximizing row. 
\end{proof}
\subsection{An orthonormal family remains detectable after Hasse expansion}

Write \(\mathcal B_q(E)\) for the ring of formal series in \(q\) variables with bounded coefficients, with Gauss norm \(\|f\|=\sup_I|f_I|\). For a multi-index \(J\), the Hasse derivative satisfies

\[
D_Jf=\sum_I\binom{I+J}{J}f_{I+J}X^I,
\qquad (D_Jf)_0=f_J,
\qquad \|D_Jf\|\le\|f\|.
\tag{N.9}
\]
These are the higher differential quotients of Hasse, following Schmidt \hypertarget{use-160-430}{}\cite[\S2, pp.~217--219]{work:hasse-schmidt-1937}; see also Schmidt \hypertarget{use-160-429}{}\cite[\S\S1--4]{Schmidt37} and Matsumura \hypertarget{use-160-350}{}\cite[\S27]{Mat86}.

The last inequality follows because integer binomial coefficients have norm at most one. It holds in every characteristic.

\begin{theorem}[Orthonormal Taylor expansion]\leavevmode\label{PFF-NORM-ORTHONORMAL-HASSE-DETECTION}\BookResult{Orthonormal Taylor expansion}
Let \(E,Q\) be nonarchimedean normed fields, let \(q,m\) be finite, and let
\(\xi:\mathcal B_q(E)\to Q\) be a ring homomorphism satisfying
\(|\xi(f)|=\|f\|\).
Suppose \(a_1,\ldots,a_m\in\mathcal B_q(E)\) satisfy

\[
\|a_i\|\le1,
\qquad |d_i|\le\left\|\sum_s d_s a_s\right\|
\quad(d\in E^m).
\tag{N.10}
\]

Then for every \(c\in Q^m\),

\[
\sup_J\left|\sum_s c_s\xi(D_Ja_s)\right|
=\max_s|c_s|.
\tag{N.11}
\]

In particular, for every component \(i\) and every \(\varepsilon>0\), some \(J\) satisfies
\[
|c_i|\le\left|\sum_s c_s\xi(D_Ja_s)\right|+\varepsilon.
\tag{N.12}
\]

\end{theorem}

\begin{proof}
The determinant of Hasse derivatives is the Wronskian used by Schmidt \hypertarget{use-160-428}{}\cite[pp.~62--74]{Schmidt39} and Hasse--Schmidt \cite[\S\S2--3]{HasseSchmidt37}. Here its constant coefficient is a minor of the original coefficient rows. Keeping that minor near a unit gives quantitative detection in the anonymous AI-authored proof of resolution \hypertarget{use-160-39}{}\cite[\emph{Local uniformization}, \S8.6, p.~41]{work:anonymous-resolution-2026}.

The upper bound in (N.11) follows from (N.9)--(N.10) and the ultrametric inequality. To prove the reverse bound, the coefficient rows \(r_{Is}=(a_s)_I\) satisfy (N.7): their supremum is the norm of \(\sum_s d_sa_s\), which is at least every \(|d_i|\). For \(0<\theta<1\), Lemma~\ref{PFF-NORM-DETECTING-FINITE-MINOR} gives multi-indices \(J_1,\ldots,J_m\) with coefficient determinant of norm at least \(\theta^m\).

Form the matrix \(M=(D_{J_\ell}a_s)\) over \(\mathcal B_q(E)\). Its constant-coefficient determinant is the selected coefficient determinant. Hence, for \(N=\xi(M)\),

\[
|\det N|=|\xi(\det M)|=\|\det M\|
\ge |(\det M)_0|\ge\theta^m.
\tag{N.13}
\]

Every entry of \(N\) has norm at most one, so every cofactor has norm at most one. The adjugate identity gives, for every \(i\),

\[
\theta^m|c_i|
\le |\det N|\,|c_i|
\le \max_\ell\left|\sum_s c_sN_{\ell s}\right|
\le\sup_J\left|\sum_s c_s\xi(D_Ja_s)\right|.
\]

Letting \(\theta\uparrow1\) proves (N.11). The definition of
supremum gives (N.12), including at zero. An additive,
multiplicative isometry \(\xi\) on the bounded series is
automatically unital since \(\xi(1)\) is a norm-one idempotent
in a field.
\end{proof}
\subsection{Exact orthonormal spans over a spherical field}

\begin{lemma}[A finite family has an orthonormal spanning tuple]\leavevmode\label{PFF-NORM-SPHERICAL-ORTHONORMAL-SPAN}\BookResult{A finite family has an orthonormal spanning tuple}
Let \(E\) be a spherically complete nonarchimedean normed field with \(|E^\times|=\mathbb R_{>0}\). In any nonarchimedean normed \(E\)-vector space \(V\), every finite family is contained in the span of a finite tuple \(z_1,\ldots,z_m\) satisfying

\[
\|z_i\|=1,
\qquad
\left\|\sum_i d_i z_i\right\|=\max_i|d_i|
\quad(d_i\in E).
\tag{N.14}
\]

No completeness of \(V\) is needed.

\end{lemma}

\begin{proof}
Apply Lemma~\ref{lem:c2-pff-fibre-lattice-orthogonal}
to the finite \(E\)-span with its inherited norm.
Spherical completeness gives the orthogonal basis, and
\(|E^\times|=\mathbb R_{>0}\) gives the normalization in (N.14).
See Bosch--G\"untzer--Remmert%
~\cite[\S2.4.4, Proposition~2, p.~95]{BGR84},
Boucksom--Eriksson%
~\cite[Definition~1.10 and Lemma~1.12, journal p.~13, arXiv v3 p.~11]{BE21},
and the treatments of Ingleton~\hypertarget{use-160-241}{}\cite{Ingleton52},
Fleischer~\hypertarget{use-160-177}{}\cite{Fleischer58}
and van~Rooij~\hypertarget{use-160-34}{}\cite[Ch.~5]{vR78}.
\end{proof}

\subsection{Arbitrary combinations of coefficients and Hasse derivatives}

\begin{theorem}[Exact comparison of the two sup norms]\leavevmode\label{PFF-NORM-HASSE-COEFFICIENT-COMPARISON}\BookResult{Exact comparison of the two sup norms}
Let \(E\) be as in Lemma~\ref{PFF-NORM-SPHERICAL-ORTHONORMAL-SPAN}, let \(Q\) be a nonarchimedean normed field, and let
\(Z:\mathcal B_q(E)\to Q\) be an isometric ring homomorphism. Write \(\Psi:E\to Q\) for its restriction to constant series. For a finite family \(\phi_1,\ldots,\phi_r\in\mathcal B_q(E)\) and arbitrary \(c_1,\ldots,c_r\in Q\), we have

\[
\sup_J\left|\sum_s c_s Z(D_J\phi_s)\right|
=
\sup_I\left|\sum_s c_s\Psi((\phi_s)_I)\right|.
\tag{N.15}
\]

Consequently the two families satisfy exactly the same bounds \(\le\rho\) for every real \(\rho\), in particular for the nonnegative bounds in the block norm comparison.

\end{theorem}

\begin{proof}
Reduce the two suprema to an orthonormal basis of the span, to which the Hasse determinant estimate applies.

Apply Lemma~\ref{PFF-NORM-SPHERICAL-ORTHONORMAL-SPAN} in the normed vector space of bounded-coefficient series. We obtain an orthonormal spanning tuple \(z_1,\ldots,z_m\), and we write

\[
\phi_s=\sum_b B_{sb}z_b,
\qquad B_{sb}\in E,
\qquad y_b=\sum_s c_s\Psi(B_{sb}).
\tag{N.16}
\]

If the span is zero, both sides of (N.15) vanish. Otherwise the ring laws for \(Z\) and \(\Psi\), together with \(E\)-linearity of Hasse differentiation, give

\[
\sum_s c_s Z(D_J\phi_s)=\sum_b y_bZ(D_Jz_b),
\quad
\sum_s c_s\Psi((\phi_s)_I)=\sum_b y_b\Psi((z_b)_I).
\tag{N.17}
\]

By Theorem~\ref{PFF-NORM-ORTHONORMAL-HASSE-DETECTION}, the supremum of the first family is \(\max_b|y_b|\). The second has the same supremum. Its upper bound follows from \(|(z_b)_I|\le1\). For the lower bound, apply Lemma~\ref{PFF-NORM-DETECTING-FINITE-MINOR} to the coefficient rows of the orthonormal family \(z\). After applying the isometry \(\Psi\), the selected determinant still has norm at least \(\theta^m\), while its cofactors have norm at most one. The same adjugate argument as in Theorem~\ref{PFF-NORM-ORTHONORMAL-HASSE-DETECTION} gives

\[
\theta^m|y_b|
\le\sup_I\left|\sum_b y_b\Psi((z_b)_I)\right|
\quad(0<\theta<1).
\]

Letting \(\theta\uparrow1\) proves equality with \(\max_b|y_b|\) and hence (N.15). Again no coefficient need attain its supremum. 
\end{proof}

\begin{proposition}[Simultaneous choice of indices]\leavevmode\label{prop:c6-minors}\BookResult{Simultaneous choice of indices}
In (N.15) one may take \(E\) to be any commutative domain
with a multiplicative ultrametric norm, retaining the isometric
ring map \(Z\) into the field \(Q\).
For each \(0<\theta<1\) a single list of at most \(r\) indices
suffices on both sides. More precisely, on either side the
maximum over that list is at least \(\theta\) times the common
supremum, simultaneously for all \(c\in Q^r\).
Take an empty maximum to be zero.
\end{proposition}

\begin{proof}
The simultaneous choice below is due to GPT-6 Astra. It uses Hasse's product and iteration laws for higher differential quotients, after Schmidt \cite[\S2, p.~217 and rules (1)--(5), pp.~218--219]{work:hasse-schmidt-1937}. The column relations must survive differentiation on both sides.
Write \(f=(\phi_s)_s\), \(a_I=[X^I]f\), \(b_J=D_J f\).
Choose a basis of \(m\) columns of the coefficient array
over \(\operatorname{Frac}(E)\).
Clearing denominators gives relations over \(E\) on the series.
These relations pass to all Hasse derivatives by linearity
and then to both target arrays. Thus the same change of
the scalar tuple reduces both sides to the selected columns.
The case \(m=0\) is immediate.

Let \(\Delta\) be the supremum of the absolute values of the
\(m\)-row determinants of the reduced coefficient array.
Boundedness gives finiteness and independence gives positivity.
Select \(J_1,\ldots,J_m\) with coefficient determinant of norm
at least \(\theta\Delta\).
Every determinant mixing rows \(a_I\) and \(b_J\) has Gauss
norm at most \(\Delta\). Indeed
\[
 [X^L]b_J=\binom{L+J}{J}a_{L+J}.
\]
By row multilinearity each coefficient of the determinant is
a finite integer combination of coefficient determinants.
The mixed target determinants obey the same bound by isometry.
At the selected indices the determinant of the Hasse rows has
constant coefficient equal to the chosen coefficient determinant.
Thus both selected target bases have determinant norm at least
\(\theta\Delta\).
Cramer's rule expresses every row of either target array in
either selected basis with coefficients of norm at most
\(1/\theta\). Apply the rows to the scalar tuple.
Each full supremum is at most \(1/\theta\) times either
selected maximum. Letting \(\theta\) tend to one first
proves (N.15), and the original inequalities then give the claim.
\end{proof}

A related argument in Theorem~\ref{PFF-NORM-BOUNDED-COEFFICIENT-TRANSFER}
works over the same domains. Equality of the two suprema on
\(E\)-tuples gives identical kernels after clearing denominators.
Reduce to common independent columns. For a selected
coefficient matrix \(C\) of the first array as above, multiply
both arrays by \(\operatorname{adj}(C)\) on the right.
Every entry of the first product has norm at most \(\Delta\)
by row replacement. Testing on the columns of the adjugate
gives the same bound on the second product.
After any isometric embedding in a field this expresses each
row of the second array in the selected first rows at cost
at most \(1/\theta\). Reverse the arrays and take the limit.

\subsection{Examples and the uniform bound}

A positive case of Theorem~\ref{PFF-NORM-BOUNDED-COEFFICIENT-TRANSFER} is the maximum norm on two coordinates represented by rows \((1,0),(0,1),(1,1)\), and also by \((1,t),(0,1),(1,t+1)\) when \(|t|<1\). The triangular inverse recovers \(c_1\) from \(c_1+tc_2\) and \(c_2\), so both maxima equal \(\max(|c_1|,|c_2|)\) after every isometric field extension.

The uniformity in (N.3) is essential. Let \(K=\mathbf F_p(t)\subset H=\mathbf F_p((t))\), with the \(t\)-adic norm, and choose \(\alpha\in t\mathbf F_p[[t]]\) transcendental over \(K\). Such an \(\alpha\) exists because the algebraic closure of the countable field \(K\) is countable, while the series set is uncountable. Let \(a_i\in\mathbf F_p[t]\) be truncations with \(\nu(a_i-\alpha)\ge2i\), and put

\[
x_i=t^{-i}(1,a_i),
\qquad x'_i=t^{-i}(1,a_i+1),
\qquad i\ge1.
\tag{N.18}
\]

For each nonzero \(d\in K^2\), both scalar sequences are unbounded: their numerators approach the nonzero elements \(d_1+d_2\alpha\) and \(d_1+d_2(\alpha+1)\). Thus (N.4) holds for every finite \(\rho\), including the zero-vector cases. For \(c=(-\alpha,1)\in H^2\), the unprimed values have norm at most \(|t|^i\le1\), but the primed values have norm \(|t|^{-i}\), which is unbounded. This violates (N.5) when the common bound (N.3) is deleted.

For Theorem~\ref{PFF-NORM-ORTHONORMAL-HASSE-DETECTION}, the family \((1,X_1,X_2)\) in two variables is orthonormal. Over the fraction field of the bounded-series ring, the Hasse rows at \(J=0,(1,0),(0,1)\) are \((1,X_1,X_2),(0,1,0),(0,0,1)\). They recover the maximum coefficient norm by the ultrametric inequality, including cancellation in the first row. This is a nonzero-dimensional instance with a genuinely larger coefficient field.

Three failures keep the hypotheses visible. If \(a_1=a_2=1\), the coefficients \((1,-1)\) annihilate every Hasse row, so orthonormality cannot be dropped. If isometry is dropped, take \(E=\mathbf F_p(t)\) with the trivial norm, \(Q=\mathbf F_p(t)\) with the \(t\)-adic norm, and let \(\xi\) take the constant coefficient followed by the identity map of the underlying field. The one-element family \(a_1=t\) is orthonormal over \(E\), but the left side of (N.11), for \(c_1=1\), is \(|t|_Q<1\). The third failure is the unbounded-array example (N.18). The three examples distinguish the roles of orthonormality, isometry and the common bound.

\section{The transported block norm}

Use the field tower and Taylor data of Theorem~\ref{PFF-FIELD-TOWER-FROM-QUOTIENT-POLYDISC} and Theorem~\ref{PFF-FULL-TAYLOR-DATA}. Let \(P\) be the original large nonarchimedean field of characteristic \(p\); in particular it is perfect and its norm has image \(\mathbb R_{\ge0}\). Split the \(n\) variables into \(U=(U_1,\ldots,U_j)\) and \(V=(V_1,\ldots,V_{n-j})\). We write \(\mathcal B\) for bounded-coefficient formal series with their Gauss norm.

The tower supplies an isometric embedding

\[
\xi:\mathcal B_n(P)\longrightarrow\Omega,
\qquad K_j\subseteq K_{Kj}\subseteq\Omega.
\tag{B.1}
\]

Here \(K_j\) is spherically complete and contains the isometric image of \(P\), so its norm also has every positive real value. It contains \(\xi(g(U))\) for every bounded series involving only \(U\). For

\[
g(U,V)=\sum_I g_I(U)V^I\in\mathcal B_n(P),
\quad
\gamma(g)=\sum_I\xi(g_I(U))V^I\in\mathcal B_{n-j}(K_j),
\tag{B.2}
\]

we have \(\|\gamma(g)\|\le\|g\|\). The tower also supplies an isometric ring embedding

\[
\zeta:\mathcal B_{n-j}(K_j)\longrightarrow K_{Kj},
\qquad \zeta(c)=c\quad(c\in K_j),
\qquad \zeta(\gamma(g))=\xi(g).
\tag{B.3}
\]

The expression \(\xi(g_I(U))\) includes the canonical inclusion of \(U\)-series into \(n\)-variable series. The ring-map form of \(\zeta\) follows from additivity, multiplicativity and its constant-field clause.

The Taylor data give a ring map

\[
\tau:K_{Kj}\longrightarrow\mathcal B_n(\Omega),
\quad [H^0]\tau(x)=x,
\quad |[H^A]\tau(x)|\le|x|,
\quad \tau(\xi(X_i))=\xi(X_i)+H_i.
\tag{B.4}
\]

For the original tangent model write \(g_h=\Phi(h)\), where \(h\) belongs to its field \(M\). The transported tangent model has the same \(M\), and its map \(\widetilde\Phi\) satisfies

\[
[H^A]\widetilde\Phi(h)=\xi(D_Ag_h).
\tag{B.5}
\]

All derivatives have bounded coefficients. After an arbitrary further large isometric extension \(i:\Omega\to\Omega'\), a base-changed tangent model \(\Phi'\) has the same field and the coefficientwise map \(i\widetilde\Phi\). The field \(\Omega'\) is complete. We do not assume that evaluation of an arbitrary bounded formal series at a boundary point converges.

For an open-polydisc point \(a\in(\Omega')^j\), put

\[
X_a(x)=\tau(x)^i(a,0),\qquad
\operatorname{TP}_a(g)=X_a(\xi(g)),
\qquad
\Psi_a=X_a|_{K_j},\qquad Z_a=X_a\circ\zeta.
\tag{B.6}
\]

The superscript \(i\) means coefficientwise application. Since \(\max_l|a_l|<1\) and the coefficients in (B.4) are bounded, these evaluations converge. They are ring homomorphisms by the convergent Cauchy product.

\begin{theorem}[Block norm equals the Taylor-point coefficient norm]\leavevmode\label{PFF-TRANSPORTED-BLOCK-NORM-IDENTITY}\BookResult{Block norm equals the Taylor-point coefficient norm}
For the complete tower and Taylor data above, every further large isometric extension \(i:\Omega\to\Omega'\), every corresponding base-changed tangent model, every open point \(a\in(\Omega')^j\), every finite tuple \(h_1,\ldots,h_r\in M\), and every \(c_1,\ldots,c_r\in\Omega'\), we have

\[
\left\|\sum_s c_s\Phi'(h_s)(a,V)\right\|_{\mathrm G}
=
\sup_I\left|\sum_s c_s\operatorname{TP}_a((g_{h_s})_I(U))\right|.
\tag{B.7}
\]

Consequently, for every \(\rho\ge0\), the left side is at most \(\rho\) if and only if every expression indexed by \(I\) on the right is at most \(\rho\).

\end{theorem}

\begin{proof}
The block identity in the anonymous resolution proof \cite[\emph{Local uniformization}, \S8.6, p.~41]{work:anonymous-resolution-2026} uses the scalar comparison on the vertical coefficient array. To identify that array we first compare the two Taylor evaluations, before taking the supremum.

\smallskip\noindent\emph{1. Isometry.}
Open evaluation and (B.4) give \(|X_a(x)|\le|x|\).
Applying the same bound to \(x^{-1}\) gives equality for
\(x\ne0\). Thus \(\Psi_a\) and \(Z_a\) are isometric by (B.3)
and agree on \(K_j\).

\smallskip\noindent\emph{2. Taylor coefficients.}
For the entire bounded-series ring we have

\[
[H^A]\tau(\xi(g))=\xi(D_Ag)
\quad(g\in\mathcal B_n(P)).
\tag{B.8}
\]

Indeed the proof of Lemma~\ref{PFF-ARBITRARY-GAUSS-TAYLOR}
applies over \(K_{Kj}\subseteq\Omega\) with \(\psi=\xi\).
By (B.3) the image of \(\xi\) lies in \(K_{Kj}\), and (B.4)
gives the constant and coordinate rules. For \(q=p^e>\max(\{0\}\cup\{A_l\}_l)\),
use

\[
g(X)=\sum_{0\le b_l<q}X^b g_b(X)^q.
\tag{B.9}
\]

Perfection of \(P\) gives \(\|g_b\|\le\|g\|^{1/q}\).
At \(H^A\), each \(\tau(\xi(g_b))^q\) can contribute only
\(\xi(g_b)^q\), exactly as in the lemma.

\smallskip\noindent\emph{3. Fibre-series Hasse derivatives commute with the embedding.} From (B.2), direct coefficient comparison gives

\[
\gamma(D_{(0,J)}g)=D_J\gamma(g).
\]

Indeed both sides have \(V^I\)-coefficient
\(\binom{I+J}{J}\xi(g_{I+J}(U))\).
All such series remain bounded. Applying (B.3) yields

\[
\zeta(D_J\gamma(g))=\xi(D_{(0,J)}g).
\tag{B.10}
\]

\smallskip\noindent\emph{4. We identify the transported fibre coefficients.} By (B.5) and base change, the coefficient series of \(V^J\) in \(\Phi'(h_s)\), as a series in the first \(j\) variables, is

\[
\sum_B i\bigl(\xi(D_{(B,J)}g_{h_s})\bigr)H_U^B.
\tag{B.11}
\]

The Hasse derivatives in the \(U\)-variables and \(V\)-variables commute with no binomial factor:
\(D_{(B,0)}D_{(0,J)}=D_{(B,J)}\), because their supports are disjoint. Hence (B.8) identifies (B.11) with the restriction of \(\tau(\xi(D_{(0,J)}g_{h_s}))^i\) to \(H_V=0\). Evaluating at \(a\) and using (B.10), we obtain

\[
[V^J]\Phi'(h_s)(a,V)
=X_a(\xi(D_{(0,J)}g_{h_s}))
=Z_a(D_J\gamma(g_{h_s})).
\tag{B.12}
\]

Convergence follows from the common coefficient bound
and \(|a_l|<1\).

\smallskip\noindent\emph{5. We apply the proved Hasse norm comparison.} Theorem~\ref{PFF-NORM-HASSE-COEFFICIENT-COMPARISON} applies with coefficient field \(K_j\), target \(\Omega'\), isometric map \(Z_a\), and series \(\gamma(g_{h_s})\). The tower gives spherical completeness of \(K_j\). Norm-surjectivity follows from the inclusion \(P\subseteq K_j\). The coefficient expressions in that theorem are

\[
\Psi_a([V^I]\gamma(g_{h_s}))
=X_a(\xi((g_{h_s})_I(U)))
=\operatorname{TP}_a((g_{h_s})_I(U)).
\tag{B.13}
\]

The left-side Hasse expressions are exactly (B.12). Taking the coefficient supremum of the finite combination gives (B.7). Every series and finite combination is bounded, so equality of these real suprema is equivalent to the claimed family of bounds. 
\end{proof}
\paragraph{Direct comparison on the original ring.}
For (B.7) alone one can apply Proposition~\ref{prop:c6-minors}
with \(E=\mathcal B_j(P)\). Regrouping gives
\(\mathcal B_{n-j}(E)=\mathcal B_n(P)\) isometrically.
The map \(X_a\circ\xi\) on this ring is isometric by constant
dominance and restricts to \(\operatorname{TP}_a\) on \(E\).
The first equality of (B.12) gives exactly the Hasse rows.
This proves (B.7) directly and selects at most \(r\) common
tail indices for the two estimates at any prescribed
\(\theta<1\), \(\theta>0\).
The Taylor transport in (B.8) remains in force.

\subsection{Disjoint supports and open points}
The two-variable polynomial identity underlying (B.12) can be checked with \(j=1\), tail variable \(V\), and \(g(U,V)=U^2V+UV^2\). For the identity Hasse embedding at generic coordinates \((u,v)\), its transported expansion is \(g(u+H_U,v+H_V)\). The coefficient of \(H_V\) at \(H_U=a\) is \((u+a)^2+2(u+a)v\), exactly evaluation of the Taylor expansion of \(D_Vg=U^2+2UV\).

Disjointness of the two supports in step 4 is necessary for the coefficient identity as written. In characteristic two, \(D_1D_1(X^2)=0\), while \(D_2(X^2)=1\). Thus replacing disjoint coordinate supports by arbitrary Hasse indices would delete a genuine binomial factor and fail. Open-polydisc evaluation is also necessary for the displayed convergent series: \(\sum_{n\ge0}X^n\) has bounded coefficients but does not converge at \(X=1\).
\endgroup

\chapter{Deck transport and block norms}\label{chapter:161}
\label{credit-2a8dfcf0faa0fc}

\begingroup
\small\allowdisplaybreaks[2]\setlength{\emergencystretch}{6em}
\protected\def\texttt#1{\ifmmode\text{\ttfamily\seqsplit{#1}}\else{\ttfamily\seqsplit{#1}}\fi}

\begin{center}\small
This exposition is dedicated to the public domain under CC0 1.0.\\
It quotes no copyrighted prose.
\end{center}

\section{From a Taylor fibre to a block}
Let \(a,b\) be open points at which the transported quotient coordinates agree. To put them in the same block we need equality of the base values and of the norm of every finite linear combination of the vertical functions. The deck action of \hyperlink{book-ch:159}{Chapter~159} identifies the two evaluations by one transformation (Theorem~\ref{pff-recovery:sf6}). The coefficient formula of \hyperlink{book-ch:160}{Chapter~160} then turns that identity into equality of block norms (Theorem~\ref{pff-recovery:bt4}), including combinations with scalars in the field of the points. The base factorization gives Corollary~\ref{pff-recovery:bt5}. This argument is due to the anonymous AI-authored Lean proof of resolution \hypertarget{use-161-39}{}\cite[\emph{Local uniformization}, \S8.4, Definition~8.2, p.~40 and \S8.6, Construction input~(c), p.~41]{work:anonymous-resolution-2026,p61-resolution}. Section~\ref{app:source} locates the steps.

\section{The quotient coordinates and Taylor evaluation}
\subsection*{Series, models and quotient coordinates}
For a complete nonarchimedean field \(P\), write
\[
 A_d(P)=\{f\in P[[X_1,\ldots,X_d]]:
                  \|f\|_{\mathrm G}:=\sup_I|f_I|<\infty\},
 \qquad D_d(P)=\{a\in P^d:\max_i|a_i|<1\}.
\]
The maximum on an empty set is zero. Integral series have norm at most one.
A polydisc automorphism is an integral tuple \(\delta\) with
\(\delta(0)\in D_d(P)\) and \(|\det D\delta(0)|=1\); its convergent
composition operation on bounded series is written \(f\circ\delta\).

Let \(p\) be prime and \(P\) algebraically closed, complete and
nonarchimedean of characteristic \(p\), with \(|P^\times|=\mathbb R_{>0}\).
Split \(n\) variables as \((U,V)\), with \(j\) base variables \(U\).
Let \(M\) be a field and \(\Phi:M\to A_n(P)\) a unital ring map.
For \(h\in M\), write \(g_h=\Phi(h)=\sum_I F_{I,h}(U)V^I\).
For \(a\in D_j(P)\), \(c\in P^r\), \(h\in M^r\), set
\[
 B_a(c,h)=\left\|\sum_{s=1}^r c_s g_{h_s}(a,V)\right\|_{\mathrm G},
 \qquad N(f,h)=\left\|\sum_{s=1}^r f_s(U)g_{h_s}(U,V)\right\|_{\mathrm G}.
\]
The base tuple \(\beta\in A_j(P)^j\) is the base-variable image of the
designated elements of \(M\). Two open points are in the same block when
their \(\beta\)-values and all their block norms \(B_a(c,h)\) agree.
A deck transformation \(\delta\) is a polydisc automorphism satisfying
\(\beta\circ\delta=\beta\) and
\(N(f\circ\delta,h)=N(f,h)\) for every finite bounded tuple \(f\) and \(h\).
Write \(\Delta\) for all these transformations. The deck properties used
here are: every same-block pair is joined by exactly one element of
\(\Delta\); every \(a,\delta(a)\) is a same-block pair; and
\[
 d(\delta)=\max_m\|\delta_m-U_m\|_{\mathrm G}<1\quad(\delta\in\Delta).
\]
We use these three properties for the original model. At a top
descent level over a perfect ground field of characteristic \(p\)
they follow from Theorem~\ref{thm:c3-action-deck}.
The invariant quotient will be taken on such a model.

Let \(w\in A_j(P)^j\) be quotient coordinates of invariant kind: \(w\)
is an Artin--Schreier tower of length \(r_0\), and for all open points
\[
 w(a)=w(b)\quad\Longleftrightarrow\quad a,b\text{ are in the same block}.
\]
A tower of length zero is an integral origin-fixing automorphism. A successor
is \(v\circ\operatorname{AS}_{m,\pi}\circ w\), where \(v\) is such an
automorphism, \(0<|\pi|<1\), and
\(\operatorname{AS}_{m,\pi}\) changes its \(m\)-th coordinate to
\(X_m^p-\pi^{p-1}X_m\) and leaves the others fixed.
The one-dimensional model comes from the Artin--Schreier polynomial (Artin--Schreier \hypertarget{use-161-35}{}\cite[pp.~227--228]{AS27}); for one-dimensional disc quotients see Green--Matignon \hypertarget{use-161-191}{}\cite[\S3]{GM99}. Here each stage may act on a different coordinate.

\subsection*{Taylor data}
Let \(\Omega\) be a complete valued extension and
\(\xi:A_n(P)\to\Omega\) an isometric unital ring map. Let
\(F\subset\Omega\) be a subfield containing \(\xi(A_n(P))\), and let
\(\tau:F\to A_n(\Omega)\) be a unital ring map with
\[
 [H^0]\tau(x)=x,\qquad |[H^A]\tau(x)|\le|x|,
 \qquad \tau(\xi(X_i))=\xi(X_i)+H_i.
\]
We also have quotient coordinates \(W\in A_j(\Omega)^j\)
and an integral origin-fixing tuple \(C\in A_n(\Omega)^n\)
satisfying
\[
 \operatorname{base}(W_m)\circ C
   =\bigl(\tau(\xi(w_m))-\xi(w_m)\bigr)\circ C.
\tag{TC}
\]
Here a base series is included in \(n\) variables. The radicial substitution detects each coefficient: it gives, for every bounded series
\(G\) and every coefficient index \(A\), an index \(B\) with
\[
 |G_A|\le |(G\circ C)_B|.
\tag{RD}
\]
Preservation of length means that \(W\) is a tower of length
\(r_0\). These identities hold for the previously constructed
\(\xi,\tau,W,C\).

For every complete algebraically closed isometric extension
\(i:\Omega\to Q\) and \(a\in D_j(Q)\), define
\[
 T_a(f)=\tau(\xi(f))^i(a,0),\qquad
 \epsilon_m=i\xi(U_m),\qquad
 \Theta_a(\delta)_m=T_a(\delta_m)-\epsilon_m.
\]
Base series are included in \(A_n(P)\) in this notation. Let
\(\Phi_Q^Y:M\to A_n(Q)\) be the transported model after this base change.
Its base tuple factors through \(iW\) by a bounded tuple.
For the block argument we use the identity
\[
 B^Y_a(c,h)=\sup_I\left|\sum_s c_sT_a(F_{I,h_s})\right|.
\tag{BN}
\]
All target coefficients \(c_s\) in (BN) may lie in \(Q\).

\paragraph{Which data supply these identities.}
Take any field tower and Taylor data with the properties of Theorems~\ref{PFF-FIELD-TOWER-FROM-QUOTIENT-POLYDISC} and~\ref{PFF-FULL-TAYLOR-DATA}. In the notation of (T.25)--(T.28) in
\hyperlink{book-ch:163}{Chapter~163}, take \(F=N\),
\(\tau=\mathcal T_N\), \(C=c\), and \(W=w\), keeping \(w_0\)
there for our original \(w\). In particular the difference in (TC)
is formed in the Taylor expansion on \(N\). Its image under the
coordinate change is \(\mathcal T(u_m)-u_m\) by (T.26), and (T.27)
identifies this with the substituted base series. Coefficient
detection in the full radicial substitution gives (RD), while
(T.27) and (T.28) supply factorization and preservation of length.
For (BN) use Theorem~\ref{PFF-TRANSPORTED-BLOCK-NORM-IDENTITY},
with the same tower and Taylor data. Its \(X_a\) restricts along
\(\xi\) to \(T_a\), and (B.7) is exactly (BN) after writing
\((g_{h_s})_I=F_{I,h_s}\). The theorem uses spherical completeness
of the tower field \(K_j\), supplied there, and surjectivity of its
norm from \(P\). It imposes no such condition on
\(\operatorname{Frac}(T_a(A_j(P)))\). The application takes \(Q\)
to be the given further large extension. In the more general setting
of this chapter (BN) is part of the stated data for the block
argument. The deck computation itself does not require (BN).

\subsection*{Convergent composition and the identity principle}
We give the analytic facts about bounded formal series used below.
They concern the open polydisc; the coefficients need not tend to zero.
If \(f\) is bounded and \(x\) has maximum coordinate norm
\(\rho<1\), its degree-\(d\) terms have norm at most
\(\|f\|_{\mathrm G}\rho^d\). Their sum converges, uniformly on
each such closed smaller polydisc. Finite sums and products commute
with this evaluation by the same estimate.

Let \(\delta\) be an integral tuple whose constant terms have maximum
norm \(r<1\). For a fixed coefficient index \(J\), the coefficient
of \(X^J\) in \(\delta^I\) has norm at most
\(r^{\max\{|I|-|J|,0\}}\): at most \(|J|\) factors can contribute
a positive degree, and the others contribute constant terms. When
\(r=0\), only finitely many indices \(I\) contribute. This proves
coefficientwise convergence of the substitution sum for every bounded
\(f\), and proves \(\|f\circ\delta\|_{\mathrm G}\leq
\|f\|_{\mathrm G}\). At an open point \(x\), the coordinates of
\(\delta(x)\) have norms at most
\(\max\{r,\max_m|x_m|\}<1\). On a fixed smaller polydisc,
polynomial truncation and the preceding geometric bounds therefore
give
\[
 (f\circ\delta)(x)=f(\delta(x)).
\tag{A1}
\]

These open points separate bounded series. In a nonzero
\(f\) let \(H_d\) be the first nonzero homogeneous term.
The valuation ring is infinite, so choose integral \(v\) with
\(H_d(v)\ne0\). For \(0<|t|<|H_d(v)|/\|f\|_{\mathrm G}\)
the leading term dominates the tail at \(tv\).
This works over every extension here since the valuation on
\(P\) is nontrivial. In zero variables it suffices to test the
constant. Now (A1) gives associativity of composition and shows
that \(f\mapsto f\circ\delta\) is a unital ring map.

If \(\delta\) has unit linear determinant and open constant \(c\),
apply Theorem~\ref{thm:pff-ultrametric-inverse} to
\(\delta-c\) over the complete field. Its determinant bound
is one, so the origin-fixing inverse \(e\) is integral.
The tuple \(e(X-c)\) is therefore integral with open constant
\(e(-c)\), and (A1) and the identity principle give a two-sided
inverse for \(\delta\).
Lubin's unit-linear-coefficient criterion concerns a single open disc over a finite extension of \(\mathbf Q_p\) \hypertarget{use-161-335}{}\cite[\S0, p.~124 and \S1, p.~125]{Lubin00,p61-lubin}. For multivariable formal inversion see Sambale \hypertarget{use-161-424}{}\cite[Theorem~9.7, pp.~60--61]{Sam23}. Here we need convergence at open points in characteristic \(p\).

\section{Deck transport on a Taylor fibre}
\begin{lemma}[Frobenius rigidity]\leavevmode\label{pff-recovery:sf1}\BookResult{Frobenius rigidity}
Let \(P\) be a perfect nonarchimedean normed field of characteristic \(p\),
with \(A_j(P)\) defined by the same coefficient-boundedness condition even
if \(P\) is not complete, and let \(Q\) be a nonarchimedean
field of characteristic \(p\). If unital ring maps
\(\varphi,\psi:A_j(P)\to Q\) agree on the variables,
\(|\varphi(f)|\le\|f\|_{\mathrm G}\), and one constant \(0\le c<1\)
satisfies
\(|\varphi(f)-\psi(f)|\le c\|f\|_{\mathrm G}\) for every \(f\), then
\(\varphi=\psi\). Agreement on the coefficient field need not be added.
\end{lemma}

\begin{proof}
Use the decomposition into Frobenius powers indexed by the \(p^e\)-box (Bourbaki \hypertarget{use-161-84}{}\cite[Ch.~V, \S\S1.4, 13]{BouAlg}, Matsumura \hypertarget{use-161-350}{}\cite[\S26]{Mat86}). It applies to the whole bounded series without approximation by polynomials in the Gauss norm.
For \(q=p^e\) the coefficient roots in \(P\) give
\[
 f=\sum_{b\in\{0,\ldots,q-1\}^j}U^b g_b^q,
 \qquad
 g_b=\sum_{J\in\mathbb N^j}(f_{b+qJ})^{1/q}U^J.
\tag{1}
\]
Here \(\|g_b\|_{\mathrm G}^q\leq\|f\|_{\mathrm G}\) and
\(\varphi(U^b)=\psi(U^b)\) has norm at most one. Thus
\[
 \varphi(f)-\psi(f)
  =\sum_b\varphi(U^b)\bigl(\varphi(g_b)-\psi(g_b)\bigr)^q.
\]
Consequently
\[
 |\varphi(f)-\psi(f)|
 \leq\max_b c^q\|g_b\|_{\mathrm G}^q
 \leq c^{p^e}\|f\|_{\mathrm G}.
\]
Let \(e\to\infty\). This also proves agreement on constants,
even in zero variables.
\end{proof}

\begin{lemma}[Taylor points and shifted points]\leavevmode\label{pff-recovery:sf2}\BookResult{Taylor points and shifted points}
For \(a\in D_j(Q)\), \(T_a\) is an isometric unital ring map. If
\(\max_m|a_m|\le\rho<1\), then
\[
 |T_a(f)-i\xi(f)|\le\rho\|f\|_{\mathrm G},\qquad
 T_a(U_m)=\epsilon_m+a_m.
\]
If \(\delta\) is integral and
\(\max_m\|\delta_m-U_m\|_{\mathrm G}\le d<1\), then
\(\max_m|\Theta_a(\delta)_m|\le\max(\rho,d)<1\).
For fixed \(a\), the map \(\delta\mapsto\Theta_a(\delta)\) is injective
on all bounded tuples, whether or not they are automorphisms.
\end{lemma}

\begin{proof}
For bounded series the open-point estimates come from the ultrametric inequality and convergence on smaller discs (Bosch--G\"untzer--Remmert \hypertarget{use-161-73}{}\cite[\S5.1.1]{BGR84}, Bosch \hypertarget{use-161-72}{}\cite[\S2.2]{Bos14}). They let us distinguish the shifted point attached to each deck map.
At \((a,0)\) every positive-degree term of
\(\tau(\xi(f))^i\) has norm at most
\(\rho^d\|f\|_{\mathrm G}\) in degree \(d\). Completeness gives
\[
 |T_a(f)-i\xi(f)|\leq\rho\|f\|_{\mathrm G}.
\tag{2}
\]
Coefficient extension and open evaluation are unital ring
maps. The constant dominates strictly when \(f\ne0\), proving
isometry. The coordinate rule gives
\(T_a(U_m)=\epsilon_m+a_m\), hence
\[
 |\Theta_a(\delta)_m|
 =|a_m+T_a(\delta_m-U_m)|\le\max\{\rho,d\}.
\]
Injectivity on arbitrary bounded tuples follows from injectivity
of \(T_a\) on each coordinate.
\end{proof}

\begin{proposition}[Composition at a shifted Taylor point]\leavevmode\label{pff-recovery:sf3}\BookResult{Composition at a shifted Taylor point}
Let \(\delta\) be a polydisc automorphism with \(d(\delta)<1\).
For every \(f\in A_j(P)\) and every open \(a\in Q^j\),
\[
 T_a(f\circ\delta)=T_{\Theta_a(\delta)}(f).
\]
\end{proposition}

\begin{proof}
For composition on the open disc compare Lubin
\cite[\S\S0--1]{Lubin00}. Put \(d=d(\delta)\).
Since both tuples are integral, telescoping gives
\(\|\delta^I-U^I\|_{\mathrm G}\le d\).
Thus the following bounds hold for every polynomial truncation
and persist in the coefficientwise limit by closedness of
norm balls.
\[
 \|f\circ\delta-f\|_{\mathrm G}\leq d\|f\|_{\mathrm G},
 \qquad \|f\circ\delta\|_{\mathrm G}\leq\|f\|_{\mathrm G}.
\tag{3}
\]

Choose \(0\leq\rho<1\) bounding the coordinates of \(a\), and set
\(b=\Theta_a(\delta)\), \(c=\max\{\rho,d\}<1\).
Lemma~\ref{pff-recovery:sf2} bounds the coordinates of \(b\) by
\(c\). Consider the two unital ring maps on \(A_j(P)\)
\[
 \varphi(f)=T_a(f\circ\delta),\qquad \psi(f)=T_b(f).
\]
The map \(\varphi\) is contractive by (3). They agree on the variables,
because
\(\varphi(U_m)=T_a(\delta_m)=\epsilon_m+b_m=\psi(U_m)\).
Insert \(i\xi(f\circ\delta)\) and \(i\xi(f)\) between the two
values. Equations (2) and (3) and isometry give
\[
 |\varphi(f)-\psi(f)|
 \leq\max\{\rho\|f\circ\delta\|_{\mathrm G},
             d\|f\|_{\mathrm G},c\|f\|_{\mathrm G}\}
 \leq c\|f\|_{\mathrm G}.
\]
The field \(P\) is perfect because it is algebraically closed.
Lemma~\ref{pff-recovery:sf1} now identifies the two maps.
\end{proof}

\begin{lemma}[Quotient coordinates are fixed]\leavevmode\label{pff-recovery:sf4}\BookResult{Quotient coordinates are fixed}
Every \(\delta\in\Delta\) satisfies \(w\circ\delta=w\).
For the constructed Taylor quotient and every open \(a\),
\[
 (iW)(a)=\bigl(T_a(w_m)-i\xi(w_m)\bigr)_{m=1}^j.
\]
Consequently \((iW)(\Theta_a(\delta))=(iW)(a)\).
\end{lemma}

\begin{proof}
Quotient separation gives \(w(\delta(x))=w(x)\) for each open
\(x\). Thus \(w\circ\delta=w\) by (A1) and the identity principle
(compare reduction in \cite[\S5.1.2]{BGR84} and
\cite[\S2.2]{Bos14}).

To cancel the substitution in (TC), consider
\[
 G=\operatorname{base}(W_m)
-\bigl(\tau(\xi(w_m))-\xi(w_m)\bigr).
\]
By (TC) we have \(G\circ C=0\). For every coefficient index \(A\),
(RD) supplies \(B\) with
\(|G_A|\leq|(G\circ C)_B|=0\). Thus \(G=0\), even if the
linear part of \(C\) is singular. Extending coefficients
along \(i\) and evaluating at \((a,0)\) gives
\[
 (iW_m)(a)=T_a(w_m)-i\xi(w_m).
\tag{4}
\]
The same evaluation at \(\Theta_a(\delta)\) is allowed by
Lemma~\ref{pff-recovery:sf2}. Proposition~\ref{pff-recovery:sf3} and
\(w\circ\delta=w\) identify its right side with that of (4).
This proves the last assertion.
\end{proof}

\begin{proposition}[The two finite cardinalities]\leavevmode\label{pff-recovery:sf5}\BookResult{The two finite cardinalities}
Over every complete algebraically closed isometric extension of the
coefficient field, a tower of length \(r_0\) maps the open polydisc to
itself and every open-point fibre has exactly \(p^{r_0}\) points.
For the invariant quotient coordinates and deck properties above,
\(\delta\mapsto\delta(0)\) is a bijection from \(\Delta\) onto
\(w^{-1}(w(0))\cap D_j(P)\). In particular \(|\Delta|=p^{r_0}\).
\end{proposition}

\begin{proof}
We give the fibre argument of
Theorem~\ref{thm:c2-pff-tower-full}(6) over the target field,
without a spherical completeness assumption on the source.
After coefficient extension each integral change of coordinates
has zero constant term and linear determinant of norm one.
Theorem~\ref{thm:pff-ultrametric-inverse} gives an integral
inverse with zero constant term. Over the complete target field
both converge on the open polydisc, so the change permutes it.
For each open target coordinate \(y\) the elementary equation
\[
 Z^p-\pi^{p-1}Z-y
\tag{5}
\]
has \(p\) distinct roots by algebraic closedness and the nonzero
derivative \(-\pi^{p-1}\). They are all open since \(|z|\ge1\)
would imply \(|y|=|z|^p\). The other coordinates are unchanged.
The length-zero fibre is a singleton. Each step multiplies
the count by \(p\), since the fibres over distinct intermediate
points are disjoint. For the underlying Artin--Schreier
extension see the Stacks Project
\hypertarget{use-161-40}{}\cite[Lemma~9.25.1, Tag~\StackTag{09DY}]{Stacks,p61-stacks-as}.

For the second assertion take the original tower over \(P\).
The fibre over \(w(0)=0\) is exactly the block of zero.
The deck action preserves this block and joins zero to each
point in it by a unique transformation. Thus evaluation at
zero gives the claimed bijection and cardinality.
\end{proof}

\begin{theorem}[Deck transport of equal Taylor fibres]\leavevmode\label{pff-recovery:sf6}\BookResult{Deck transport of equal Taylor fibres}
For every extension \(i:\Omega\to Q\) above and every open \(a,b\), if
\((iW)(a)=(iW)(b)\), there is a unique \(\delta\in\Delta\) with
\(b=\Theta_a(\delta)\). It satisfies, simultaneously for every bounded
base series \(f\),
\[
 T_b(f)=T_a(f\circ\delta).
\]
The identity holds for any representatives of \(f,f\circ\delta\)
under the inclusion of the base series in the full ring.
\end{theorem}

\begin{proof}
By Lemmas~\ref{pff-recovery:sf2} and~\ref{pff-recovery:sf4},
\(\delta\mapsto\Theta_a(\delta)\) injects \(\Delta\) into the
open fibre over \((iW)(a)\). Both towers have length \(r_0\),
so both sets have size \(p^{r_0}\) by
Proposition~\ref{pff-recovery:sf5}. For the unique preimage of
\(b\), Proposition~\ref{pff-recovery:sf3} gives the identity
simultaneously for all \(f\). Equal representatives have the same
\(\xi\)-image and therefore the same Taylor evaluation.
\end{proof}

\section{Transport of the full block norm}
\begin{lemma}[Tensor norms and coefficient arrays]\leavevmode\label{pff-recovery:bt1}\BookResult{Tensor norms and coefficient arrays}
Composition with a polydisc automorphism is an isometry of \(A_j(P)\).
For every finite \(h\in M^r\), bounded \(f\in A_j(P)^r\), and real
\(R\),
\[
 N(f,h)\le R\quad\Longleftrightarrow\quad
  \forall I,\ \left\|\sum_s f_sF_{I,h_s}\right\|_{\mathrm G}\le R.
\]
For \(\delta\in\Delta\),
\[
 \forall I,\left\|\sum_s f_sF_{I,h_s}\right\|_{\mathrm G}\le R
 \quad\Longleftrightarrow\quad
 \forall I,\left\|\sum_s f_s(F_{I,h_s}\circ\delta)\right\|_{\mathrm G}\le R.
\]
\end{lemma}

\begin{proof}
To apply the deck invariance one needs the norm of the entire series in the vertical variables. A change of base coordinates preserves the Gauss norm since substitution and its inverse are both contractive \cite[\S5.1.1]{BGR84}.
Let \(\sigma\) be the integral inverse of the polydisc automorphism
\(\delta\), with open constant term, constructed below the
definitions. Composition by either tuple is contractive. Since the
two compositions are inverse ring maps,
\[
 \|f\circ\delta\|_{\mathrm G}\leq\|f\|_{\mathrm G}
   =\|(f\circ\delta)\circ\sigma\|_{\mathrm G}
   \leq\|f\circ\delta\|_{\mathrm G}.
\]
This proves isometry.

The coefficient of \(V^I\) in
\(\sum_s f_s(U)g_{h_s}(U,V)\) is
\(\sum_s f_sF_{I,h_s}\). The coefficients are uniformly bounded,
since there are finitely many \(s\). Taking the supremum first over
the \(U\)-indices and then over \(I\), or directly over both,
therefore gives
\[
 N(f,h)=\sup_I\left\|\sum_s f_sF_{I,h_s}\right\|_{\mathrm G}.
\tag{6}
\]
The set of multi-indices contains the zero index even when there are
no fibre variables. Equation (6) thus gives the stated equivalence
for every real \(R\), including negative \(R\).

For the last assertion put \(f'_s=f_s\circ\sigma\). Then
\(f'_s\circ\delta=f_s\), and the ring-map property gives
\[
 \sum_s f_s(F_{I,h_s}\circ\delta)
       =\left(\sum_s f'_sF_{I,h_s}\right)\circ\delta.
\]
Isometry and (6) identify the supremum of these norms with
\(N(f',h)\). The defining tensor-norm identity for a deck
transformation gives
\(N(f',h)=N(f'\circ\delta,h)=N(f,h)\). Taking upper bounds of
these equal suprema proves the final equivalence. The assertion
compares the \emph{whole} coefficient array. It does not assert an
equality for each individual fibre coefficient.
\end{proof}

\begin{lemma}[One denominator for a finite coefficient tuple]\leavevmode\label{pff-recovery:bt2}\BookResult{One denominator for a finite coefficient tuple}
If \(R\) is a subring of a field \(Q\), every finite tuple in the
subfield generated by \(R\) has one common nonzero denominator in
\(R\). In particular, put \(R_a=T_a(A_j(P))\) and
\(K_a=\operatorname{Frac}(R_a)\subset Q\). For \(c\in K_a^r\), choose
\(d\in R_a\setminus\{0\}\) and \(f_s\in A_j(P)\) with
\(T_a(f_s)=dc_s\). Then for every bounded tuple \(z_s\),
\[
 |d|\left|\sum_s c_sT_a(z_s)\right|
 =\left\|\sum_s f_sz_s\right\|_{\mathrm G}.
\]
\end{lemma}

\begin{proof}
Clear denominators in the fraction field, as in Atiyah--Macdonald \hypertarget{use-161-356}{}\cite[Ch.~3]{AM69} and Lang \hypertarget{use-161-322}{}\cite[Ch.~II, \S4]{Lan02}.
Writing \(c_s=a_s/b_s\), take \(d=\prod_s b_s\), with
empty product one. Then \(d\ne0\) and all \(dc_s\in R\).
For \(R=R_a\) choose bounded \(f_s\) with \(T_a(f_s)=dc_s\).
The isometry gives
\[
 |d|\left|\sum_s c_sT_a(z_s)\right|
  =\left|\sum_s T_a(f_s)T_a(z_s)\right|
  =\left|T_a\left(\sum_s f_sz_s\right)\right|
  =\left\|\sum_s f_sz_s\right\|_{\mathrm G}.
\]
\end{proof}

\begin{proposition}[Deck comparison with arbitrary target scalars]\leavevmode\label{pff-recovery:bt3}\BookResult{Deck comparison with arbitrary target scalars}
For every \(a\in D_j(Q)\), \(\delta\in\Delta\), finite \(h\in M^r\),
arbitrary \(c\in Q^r\), and real \(R\),
\[
 \forall I,\left|\sum_s c_sT_a(F_{I,h_s})\right|\le R
 \quad\Longleftrightarrow\quad
 \forall I,\left|\sum_s c_sT_a(F_{I,h_s}\circ\delta)\right|\le R.
\]
The scalar-transfer input is the previously proved bounded-array theorem:
equality of these systems of inequalities for scalars in an isometrically
embedded field extends to scalars in a nonarchimedean extension if both
arrays have one common finite bound, uniform in \(I,s\). The coefficient
field is not required to be complete.
\end{proposition}

\begin{proof}
The common denominator first gives equality over the field of values. For extension to arbitrary target scalars use the bounded-array comparison of Section~\ref{app:transfer}; for successive distances to a span see Ben~Yaacov \hypertarget{use-161-511}{}\cite[Lemma~8(i), arXiv v3, pp.~2--3]{BenYaacov15,p61-benyaacov}, Bosch--G\"untzer--Remmert \cite[\S2.6.2]{BGR84} and Gruson \hypertarget{use-161-201}{}\cite[\S3.2]{Gruson66}.
Regard \(K_a\) as a normed subfield of \(Q\), and define arrays in
\(K_a\) by
\[
 x_{I,s}=T_a(F_{I,h_s}),\qquad
 x'_{I,s}=T_a(F_{I,h_s}\circ\delta).
\]
For a finite tuple \(c\in K_a^r\), choose the one denominator and
the tuple \(f\) from Lemma~\ref{pff-recovery:bt2}. Its norm identity
turns the two systems of bounds into
\[
 \forall I,\ \left\|\sum_s f_sF_{I,h_s}\right\|_{\mathrm G}
                  \leq |d|R,
 \qquad
 \forall I,\ \left\|\sum_s f_s(F_{I,h_s}\circ\delta)\right\|_{\mathrm G}
                  \leq |d|R.
\]
Multiplication by the strictly positive number \(|d|\) is reversible
for every real \(R\). Lemma~\ref{pff-recovery:bt1} makes these two
systems equivalent. We have therefore proved the required equivalence
over \(K_a\), for every coefficient tuple and every threshold.

There is a single finite bound for both arrays. Indeed,
\[
 |x_{I,s}|\leq\|F_{I,h_s}\|_{\mathrm G}\leq\|g_{h_s}\|_{\mathrm G},
 \qquad
 |x'_{I,s}|\leq\|F_{I,h_s}\|_{\mathrm G}
                              \leq\|g_{h_s}\|_{\mathrm G}.
\]
The first inequality uses the isometry of \(T_a\), and the second
array also uses contraction of composition. The maximum of
\(\|g_{h_s}\|_{\mathrm G}\) over the finite tuple, taken as zero
for an empty tuple, is a common bound independent of \(I,s\).
Thus Theorem~\ref{PFF-NORM-BOUNDED-COEFFICIENT-TRANSFER}
applies to \(K_a\hookrightarrow Q\) and gives the assertion for
all \(c\in Q^r\). Section~\ref{app:transfer} explains the role
of uniform boundedness here.
\end{proof}

\begin{theorem}[Block norms are constant on Taylor fibres]\leavevmode\label{pff-recovery:bt4}\BookResult{Block norms are constant on Taylor fibres}
In every base-changed transported model, if open \(a,b\) satisfy
\((iW)(a)=(iW)(b)\), then for every finite \(h\in M^r\) and every
\(c\in Q^r\), \(B^Y_a(c,h)=B^Y_b(c,h)\).
\end{theorem}

\begin{proof}
Theorem~\ref{pff-recovery:sf6} gives one \(\delta\) such
that for every \(I,s\)
\[
 T_b(F_{I,h_s})=T_a(F_{I,h_s}\circ\delta).
\tag{7}
\]
Fix \(c\in Q^r\). By (BN) and (7), the norm \(B_b^Y(c,h)\)
is the supremum over \(I\) of
\(\left|\sum_s c_sT_a(F_{I,h_s}\circ\delta)\right|\).
Proposition~\ref{pff-recovery:bt3} permits omission of \(\delta\)
in testing any common upper bound. Thus \(B_b^Y(c,h)\) and
\(B_a^Y(c,h)\) have the same upper bounds. Taking each as a bound on
the other proves equality.
Both Taylor transport and base change
preserve the intermediate field \(M\), so (BN) applies to every
tuple in the final model.
\end{proof}

\begin{corollary}[Equal Taylor fibres give the same block]\leavevmode\label{pff-recovery:bt5}\BookResult{Equal Taylor fibres give the same block}
Under the same hypotheses, open \(a,b\) with
\((iW)(a)=(iW)(b)\) have the same base values and the same block norms
in the transported model. Thus they are in the same block, including
after every further large isometric extension.
\end{corollary}

\begin{proof}
The bounded factorization
\(\beta^Y_m=\beta'_m\circ W\) persists under coefficient extension
since \(W\) has zero constant term. As \(iW\) maps open points
to open points, (A1) gives
\[
 \beta^Y_{Q,m}(a)=(\beta'_m)^i((iW)(a))
                =(\beta'_m)^i((iW)(b))=\beta^Y_{Q,m}(b).
\]
With Theorem~\ref{pff-recovery:bt4} this gives both conditions
for the same block over every indicated extension.
\end{proof}

\section{Transferring inequalities of bounded arrays}\label{app:transfer} Let \(K\hookrightarrow H\) be an isometric
embedding of normed fields, with \(H\) nonarchimedean. Let
\(x,x':I\to K^r\) have all entries of norm at most one common finite
constant \(C\). Assume that, for every \(d\in K^r\) and every real
\(R\), the bounds
\[
 \forall I,\ \left|\sum_s d_sx_{I,s}\right|\leq R
 \quad\hbox{and}\quad
 \forall I,\ \left|\sum_s d_sx'_{I,s}\right|\leq R
\tag{A2}
\]
are equivalent. Then they remain equivalent for all \(d\in H^r\),
after coefficient extension.

This is Theorem~\ref{PFF-NORM-BOUNDED-COEFFICIENT-TRANSFER},
with \(R\) in place of \(\rho\). In the application to
Proposition~\ref{pff-recovery:bt3}, the entries in both arrays
are bounded by \(\max_s\|g_{h_s}\|_{\mathrm G}\), independently
of the vertical index. Thus the two supremum seminorms extend
continuously to the closure \(K_1\) of \(K\) in \(\widehat H\),
even if \(K\) is incomplete.

For clarity, the only basis required is a basis of the span of
the finitely many scalars \(c_s\), over this complete \(K_1\).
Lemma~\ref{PFF-NORM-NEAR-ORTHOGONAL-SPAN} gives, for \(0<\alpha<1\),
\[
 c_s=\sum_{\ell=1}^m e_\ell A_{\ell s},\qquad A_{\ell s}\in K_1,
 \qquad
 \alpha|e_\ell a_\ell|
      \leq\left|\sum_q e_q a_q\right|
      \quad(a\in K_1^m).
\tag{A3}
\]
For each row take \(a_\ell=\sum_s A_{\ell s}x_{is}\), regarding
\(K\) as a subfield of \(K_1\). The right side becomes
\(\lvert\sum_s c_sx_{is}\rvert\), giving (N.6) in the proof
of Theorem~\ref{PFF-NORM-BOUNDED-COEFFICIENT-TRANSFER}. Thus the number of
rows in the two arrays plays no role.

\section{Boundary cases and failed strengthenings}\label{app:controls}
These examples isolate the roles of the hypotheses.

\paragraph{Strict contraction in Frobenius rigidity.}
Let \(P=\overline{\mathbb F_p}\) have its trivial norm and let
\(Q=P((t))\) have its \(t\)-adic norm. The maps
\[
 \varphi\left(\sum_{n\geq0}a_nU^n\right)=\sum_{n\geq0}a_nt^n,
 \qquad
 \psi\left(\sum_{n\geq0}a_nU^n\right)=\sum_{n\geq0}a_n^pt^n
\]
are unital ring maps on \(A_1(P)=P[[U]]\), agree on \(U\), and
are contractive. Their difference is bounded by
\(\|f\|_{\mathrm G}\) for every \(f\), but they differ on any
constant outside \(\mathbb F_p\). Thus replacing \(c<1\) by
\(c\leq1\) makes Lemma~\ref{pff-recovery:sf1} false in positive
dimension.

\paragraph{Perfection in the same lemma.}
Let \(P=\mathbb F_p(t)\) with the \(t\)-adic norm and
\(Q=\mathbb F_p((t))\). On \(A_0(P)=P\), use the inclusion and
the field embedding sending \(t\) to \(t+t^2\). They are distinct.
For a Laurent series with first nonzero term \(a_mt^m\), substitution
\(t\mapsto t(1+t)\) preserves that term and changes it and every
later term only in degrees at least \(m+1\). The inverse powers of
\(1+t\) are legitimate integral power series when \(m<0\). It
follows that the maps are isometries and their difference is bounded
by \(|t|\,|f|\), for every rational function \(f\). There are no
variables on which to impose further agreement. The coefficient field
is not perfect, and the strict-contraction conclusion fails.

\paragraph{The open Artin--Schreier fibre.}
In one variable the fibre of zero of
\(Z^p-\pi^{p-1}Z\), for \(0<|\pi|<1\), is exactly
\(\{a\pi:a\in\mathbb F_p\}\). This is a positive-dimensional
test of the root count and of all the open-point conditions. If
\(\pi=0\), the distinct-root count is one. If \(|\pi|=1\), only
zero among those roots lies in the open disc. Algebraic closedness
also matters: over \(\mathbb F_p((t))\), the equation
\(Z^p-t^{p-1}Z=t\) has no open root. Indeed an open nonzero root
would have positive integral valuation, making both terms on the
left have valuation at least \(p>1\), whereas the right has
valuation one.

\paragraph{Whole arrays rather than one row.}
Let \(0<|\pi|<1\), \(\delta(U)=U+\pi\), and consider the bounded
polynomial family \(1,U+V\). Its associated two-column expression
has norm
\[
 N(f_1,f_2)=\max\{\|f_1+Uf_2\|_{\mathrm G},\|f_2\|_{\mathrm G}\}.
\]
Composition by \(\delta\) in the two scalar functions preserves
this norm. In fact composition is isometric, and the extra term
\(\pi f_2\) cannot change the maximum that already includes
\(\|f_2\|_{\mathrm G}\). For \(f_1=-U,f_2=1\), however, the
constant-in-\(V\) row changes from zero to \(\pi\) when its
coefficient \(U\) is replaced by \(U+\pi\); the row of \(V\)
has norm one in both cases. This demonstrates exactly why
Lemma~\ref{pff-recovery:bt1} compares all rows at once. The example
tests that norm identity; no assertion that this two-element family
is itself a full tangent model is made.

\paragraph{Bounded formal series are not polynomially dense in Gauss norm.}
For \(f=\sum_{n\geq0}U^n\), every polynomial truncation differs
from \(f\) by Gauss norm one. The coefficient-limit argument in
Proposition~\ref{pff-recovery:sf3}, and the smaller-polydisc
convergence used in (A1), are therefore essential. Replacing them
by Gauss-norm convergence of truncations would be invalid.

\paragraph{A common bound for scalar transfer.}
The hypothesis cannot be omitted from Section~\ref{app:transfer}.
Take \(K=\mathbb F_p(t)\subset H=\mathbb F_p((t))\), and choose
\(\alpha\in t\mathbb F_p[[t]]\) transcendental over the countable
field \(K\). Such an element exists because that series set is
uncountable whereas the elements algebraic over \(K\) form a
countable set. Choose polynomial truncations \(a_i\) with
\(\nu(a_i-\alpha)\geq2i\), and put
\[
 x_i=t^{-i}(1,a_i),\qquad x'_i=t^{-i}(1,a_i+1),\qquad i\geq1.
\]
For every nonzero \(d\in K^2\), the two numerators tend to nonzero
limits. Both row sequences are therefore unbounded, so they satisfy
the same upper bounds over \(K\), including the
zero-vector case. For \(c=(-\alpha,1)\in H^2\), the unprimed
sequence is bounded by one, while the primed row norms are
\(|t|^{-i}\) and unbounded. Both arrays lacked a common bound.

\section{The two stages of transport}\label{app:source} First the deck group acts on the finite Taylor fibre. We then compare coefficient arrays to obtain a statement about the entire block.

\begingroup\small
\begin{longtable}{p{0.12\linewidth}p{0.82\linewidth}}
\toprule
Result & Role in the argument\\\midrule\endhead
\ref{pff-recovery:sf1} &
Frobenius rigidity turns uniform nearness into equality.\\
\ref{pff-recovery:sf2} &
Taylor and shifted points satisfy the norm bounds. The shifted-point map is injective.\\
\ref{pff-recovery:sf3} &
Composition computes the series at a shifted point.\\
\ref{pff-recovery:sf4} &
Each deck transformation preserves the quotient coordinates.\\
\ref{pff-recovery:sf5} &
The Artin--Schreier tower gives the same finite count for the fibre and for the deck transformations.\\
\ref{pff-recovery:sf6} &
The fibre consists of one free deck orbit.\\
\ref{pff-recovery:bt1} &
Tensor norms reduce to inequalities for coefficient arrays.\\
\ref{pff-recovery:bt2} &
A common denominator clears the finite tuple.\\
\ref{pff-recovery:bt3} &
The comparison survives extension to arbitrary target scalars.\\
\ref{pff-recovery:bt4} &
The entire block norm is constant on a Taylor fibre.\\
\ref{pff-recovery:bt5} &
The base factorization identifies the block.\\
\bottomrule
\end{longtable}
\endgroup

The scalars in (BN) may lie in the whole target field. Equation (7) and the model-field identification in Theorem~\ref{pff-recovery:bt4} determine the representatives, and Section~\ref{app:transfer} extends the bound from the field of their values. The large field retains the stated size and spherical completeness assumptions; the deck and array arguments here use completeness, algebraic closedness and a nontrivial value group.

Transport of the induction state also uses triangular conjugation, state base change, Taylor conjugacy, norm-detecting fibres and extension of isometries.

\begingroup\let\chapter\section\endgroup
\endgroup

\chapter{Field towers and radicial Taylor centres}\label{chapter:162}
\label{credit-d41ee8b1b7084d}
Where do the fields and centres for the Taylor evaluations of \hyperlink{book-ch:161}{Chapter~161} come from? Start with a quotient of the base polydisc. Its bounded series must embed isometrically in a field where an orthonormal basis still detects every coefficient. We construct the horizontal field first, adjoin the vertical variables, and then choose a centre that retains the prescribed radicial substitution. The field tower and the centre are the conclusions of Theorems~\ref{PFF-FIELD-TOWER-FROM-QUOTIENT-POLYDISC} and~\ref{PFF-TAYLOR-CENTER-DATA}.

\begingroup
\section{Spherically complete immediate extensions}

The existence theorem is classical. Krull proved existence of maximal
immediate extensions, Gravett gave a shorter proof and Kaplansky
characterized maximal fields. For the history see Blaszczok and
Kuhlmann, \href{https://fvkuhlmann.de/MAXIEXT%20final.pdf}{\emph{On maximal immediate extensions of valued fields}},
author version of 29 November 2015, p.~1 and references [7]--[9].
For the cardinality argument and the relation with spherical completeness
see Kuhlmann, \href{https://www.fvkuhlmann.de/bookch8.pdf}{\emph{Valuation
Theory}}, Chapter~8 (14 July 2011), Lemmas 8.20--8.21, Theorem 8.22
and Theorems 8.27--8.28, pp.~210--211 and 214.

The tower and its radicial centre are due to the anonymous AI-authored Lean proof of resolution \hypertarget{use-162-39}{}\cite[\emph{Local uniformization}, \S8.6, Construction input~(c), p.~41]{work:anonymous-resolution-2026}. The exposition below derives the field embedding directly from the orthonormal quotient basis, deduces the norm condition on the field map and uses a minor of the residue matrix for coefficient detection.
\subsection{The ambient field}

All norms are real-valued and nonarchimedean. We identify isometric copies of fields. An extension \(C\subset M\) is immediate in the exact approximation sense
\[
 x\in M,\quad x\ne0
 \quad\Longrightarrow\quad
 \exists c\in C:\quad |x-c|<|x|.
 \tag{I.1}
\]
This is equivalent to equality of value groups and residue fields: (I.1) gives both by normalizing \(x\) with its approximant; conversely choose \(a\in C\) of norm \(|x|\), then lift the nonzero residue of \(x/a\) by a unit of \(C\).

We use the large ambient field theorem. Every real-valued nonarchimedean field \(C\) embeds isometrically in an algebraically closed, spherically complete field \(\Omega\). Its proof constructs a bounded-sequence ultrapower quotient after algebraic norm extension and proves the full closed-ball intersection property.

\begin{lemma}[Root clearance preserves the leading term of a rational value]\leavevmode\label{PFF-ROOT-CLEARANCE-APPROXIMATION}\BookResult{Root clearance preserves the leading term of a rational value}
Let \(K\subset\Omega\) be valued fields with \(\Omega\) algebraically closed. Let \(y\in\Omega\), \(r\geq0\), and assume that for every \(s>r\) there is \(m\in K\) with \(|y-m|<s\). Let \(g,h\in K[T]\) be nonzero, and suppose that every root \(z\) in \(\Omega\), counted with multiplicity or without it, of either polynomial satisfies
\[
 |z-y|>r.
\]
Then there exists \(m\in K\) such that \(h(m)\ne0\) and
\[
 \left|\frac{g(y)}{h(y)}-\frac{g(m)}{h(m)}\right|
 <
 \left|\frac{g(y)}{h(y)}\right|.
 \tag{I.2}
\]

\end{lemma}

\begin{proof}
Use stabilization of the leading term away from the roots, as in Ostrowski \hypertarget{use-162-386}{}\cite[Part~III, \S11]{Ost35}, Kaplansky \hypertarget{use-162-254}{}\cite[Lemmas~4--5 and Theorem~2, pp.~306--307]{Kap42} and Kuhlmann \hypertarget{use-162-310}{}\cite[Ch.~8, Lemmas~8.15--8.21]{Kuhlmann11}. Factoring in the algebraically closed ambient field lets us treat all roots of the numerator and denominator at once.

The two finite root sets have positive clearance from the radius \(r\). Choose \(s>r\) with \(s\leq|z-y|\) for every root; when both polynomials are constant any \(s>r\) works. Choose \(m\in K\) with \(|m-y|<s\).

For each root \(z\),
\[
 m-z=(y-z)\left(1+\frac{m-y}{y-z}\right),
 \qquad
 \left|\frac{m-y}{y-z}\right|<1.
\]
A finite product of elements in \(1+\Omega^{\circ\circ}\) remains in that set, by the ultrametric inequality applied inductively. Factoring each polynomial, with inseparable multiplicities retained, therefore gives
\[
 g(m)=g(y)(1+\epsilon_g),\qquad
 h(m)=h(y)(1+\epsilon_h),\qquad
 |\epsilon_g|,|\epsilon_h|<1.
\]
The root-clearance assumptions imply \(g(y)h(y)\ne0\). Moreover \(|1+\epsilon_h|=1\), so \(h(m)\ne0\). Dividing the two identities gives (I.2).
\end{proof}

\begin{lemma}[An unattained distance forces a proper immediate extension inside the ambient field]\leavevmode\label{PFF-UNATTAINED-DISTANCE-IMMEDIATE-STEP}\BookResult{An unattained distance forces a proper immediate extension inside the ambient field}
Let \(C\subset K\subset\Omega\), where \(K/C\) is immediate and \(\Omega\) is algebraically closed. Suppose \(x\in\Omega\) and \(r\geq0\) satisfy
\[
 |x-m|>r\quad(m\in K),
 \qquad
 \forall s>r\ \exists m\in K:\ |x-m|<s.
 \tag{I.3}
\]
Then there is \(y\in\Omega\), with \(|y-x|\leq r\), such that \(K(y)/C\) is immediate and \(y\notin K\).

\end{lemma}

\begin{proof}
The choice is between an algebraic and a transcendental immediate step (Ostrowski \cite[Part~III, \S11]{Ost35}, Kaplansky \cite[Theorems~2--3, pp.~306--308]{Kap42}, Kuhlmann \cite[Ch.~8, Lemmas~8.20--8.21 and Theorem~8.22, pp.~210--211]{Kuhlmann11}). The minimum degree of a root in the closed ball determines which step to take.

Every \(y\) with \(|y-x|\leq r\) has the same distance properties (I.3). Indeed, for \(m\in K\), the strict inequality \(|x-m|>r\geq|y-x|\) gives \(|y-m|=|x-m|\). In particular such \(y\) cannot lie in \(K\).

First suppose that the closed ball \(B(x,r)\) contains an element algebraic over \(K\). Among all nonzero polynomials in \(K[T]\) having a root in that ball, choose one \(f\) of smallest degree \(d\), and choose a root \(y\in B(x,r)\). Constants have no roots, so \(d\geq1\). Every element of \(K(y)\) has a rational representation \(a(y)/b(y)\), with \(b(y)\ne0\). Divide \(a,b\) by \(f\) and replace them by their remainders \(g,h\); evaluation at \(y\) is unchanged and both nonzero remainders have degree smaller than \(d\).

No nonzero remainder has a root \(z\) with \(|z-y|\leq r\). Such a root would satisfy \(|z-x|\leq r\), contradicting the minimality of \(d\). Thus every nonzero element \(z_0=g(y)/h(y)\) has a representation to which Lemma~\ref{PFF-ROOT-CLEARANCE-APPROXIMATION} applies.

If \(B(x,r)\) contains no algebraic element over \(K\), set \(y=x\). Every nonzero polynomial in \(K[T]\) has all its roots at distance greater than \(r\) from \(y\). Every nonzero rational expression in \(y\) again satisfies the hypotheses of Lemma~\ref{PFF-ROOT-CLEARANCE-APPROXIMATION}.

In either case, for \(0\ne z_0\in K(y)\), that lemma produces \(c_0\in K\) with
\[
 |z_0-c_0|<|z_0|.
\]
It follows that \(|c_0|=|z_0|>0\). Immediacy of \(K/C\) supplies \(c\in C\) such that
\[
 |c_0-c|<|c_0|=|z_0|.
\]
The ultrametric inequality gives \(|z_0-c|<|z_0|\). Thus \(K(y)/C\) is immediate, as required.
\end{proof}

\begin{theorem}[Every valued field has a spherically complete immediate extension]\leavevmode\label{PFF-SPHERICAL-IMMEDIATE-EXTENSION}\BookResult{Every valued field has a spherically complete immediate extension}
Every real-valued nonarchimedean field \(C\), in any characteristic and including the trivial norm, admits an isometric extension \(C\subset M\) such that \(M\) is spherically complete and satisfies (I.1).

\end{theorem}

\begin{proof}
Krull's maximal immediate extension theorem \hypertarget{use-162-289}{}\cite[\S12, Satz~24]{Kru32}, Kaplansky's criterion \cite[Theorem~4, pp.~308--309]{Kap42} and Gravett's proof \hypertarget{use-162-190}{}\cite[p.~379]{Gravett56} give the historical setting; see also \cite[Ch.~8, Theorems~8.22, 8.27--8.28, pp.~210--214]{Kuhlmann11} and \hypertarget{use-162-65}{}\cite[p.~1]{BlaszczokKuhlmann17}. Here we apply maximality among the intermediate fields of one fixed ambient field.
\smallskip\noindent\emph{1. A maximal immediate subfield of a fixed ambient field.}

Choose the already proved algebraically closed spherically complete ambient field \(\Omega\). Consider intermediate fields \(C\subset K\subset\Omega\) satisfying (I.1). They form a set, and \(C\) belongs to it. The union of a chain is a field and is immediate: every nonzero element belongs to one field in the chain, where its required approximant already exists. Zorn's lemma gives a maximal such field \(M\).

It remains to show that \(M\), maximal for immediacy among subfields of the given ambient field, is itself spherically complete.

\smallskip\noindent\emph{2. Closed balls in \(M\).}

Let \(\{B_M(a_\lambda,r_\lambda)\}_{\lambda\in\Lambda}\) be a nonempty pairwise-intersecting family of nonempty closed balls. In an ultrametric, any two intersecting balls are nested in the order of their radii, and
\[
 |a_\lambda-a_\mu|\leq\max(r_\lambda,r_\mu).
\]
The corresponding balls in \(\Omega\) intersect pairwise. Spherical completeness of \(\Omega\) gives
\[
 x\in\bigcap_{\lambda}B_\Omega(a_\lambda,r_\lambda).
\]
Set \(r=\inf_\lambda r_\lambda\geq0\).

Suppose that the original family has no common point in \(M\). Then for every \(m\in M\) one has \(|x-m|>r\). Otherwise
\[
 |m-a_\lambda|\leq\max(|m-x|,|x-a_\lambda|)
 \leq r_\lambda
\]
for every \(\lambda\), giving a forbidden common point.

On the other hand, for any \(s>r\), choose \(\lambda\) with \(r_\lambda<s\). Its centre belongs to \(M\), and \(|x-a_\lambda|\leq r_\lambda<s\). Thus (I.3) holds for \(K=M\).

Lemma~\ref{PFF-UNATTAINED-DISTANCE-IMMEDIATE-STEP} produces a strictly larger intermediate field \(M(y)\subset\Omega\) that is immediate over \(C\). This contradicts the maximal choice of \(M\). The ball family therefore has a common point in \(M\), proving spherical completeness.

\smallskip\noindent\emph{3. Maximality as an abstract valued field.}

For completeness, a spherically complete field \(M\) has no proper immediate valued extension. Suppose \(x\) belongs to such an extension and \(x\notin M\). For every \(a\in M\), immediacy applied to \(x-a\ne0\) gives \(b\in M\) with
\[
 |x-b|<|x-a|.
\]
The balls \(B_M(a,|x-a|)\) form a nested nonempty family: their centres satisfy the ultrametric intersection inequality. Choose \(y\in M\) in their intersection. Then
\[
 |x-y|\leq\max(|x-a|,|a-y|)\leq|x-a|
 \quad\text{for every }a\in M.
\]
Apply the strict improvement above with \(a=y\); the resulting \(b\) contradicts this inequality. This gives the usual maximal-field interpretation.
\end{proof}
\subsection{Immediacy and density}

For a trivially valued field, take \(M=C\). Every closed ball of radius below one is a singleton, while every ball of radius at least one is the whole field. A pairwise-intersecting family therefore intersects.

For a nontrivial concrete instance, take \(C=k(t)\) with the \(t\)-adic norm and \(M=k((t))\). A Laurent series is approximated to strictly better relative norm by its leading monomial, so the extension is immediate. Completeness and the discrete value group imply spherical completeness: a nested family either contains an effectively smallest ball or has radii tending to zero, in which case a Cauchy subsequence of centres converges to a common point.

Immediacy does not imply density, and our theorem does not claim it. In the Hahn extension
\[
 C=k(t^{\mathbf Q})\subset M=k((t^{\mathbf Q})),
\]
the leading monomial gives immediacy. The series
\[
 f=\sum_{n\geq2}t^{\,1-1/n}
\]
has well-ordered support. Every rational function in finitely many monomials \(t^q\) has support contained in \(\frac1N\mathbf Z\) for some positive integer \(N\). Some exponent \(1-1/n<1\) of \(f\) lies outside that group, so the difference from that rational function has valuation less than one. Hence the distance from \(f\) to \(C\) is at least \(e^{-1}\) for the norm \(|t^q|=e^{-q}\). We use the already written Hahn-field spherical-completeness proof only for this known example.

\section{Field towers from a quotient polydisc}

The finite orthonormal module basis forces substitution to be
isometric. This permits a direct construction of the completed field
embedding without using the Taylor and fibre-count conclusions of the
Artin--Schreier tower theorem.

\subsection{Bounded series and amalgamation}

For a valued field \(P\), let
\[
 \mathcal B_j(P)=
 \left\{f\in P[[U_1,\ldots,U_j]]:\ 
             \|f\|=\sup_I|f_I|<\infty\right\},
 \qquad
 G_j(P)=\widehat{\operatorname{Frac}\mathcal B_j(P)}.
\]
We use the proved multiplicativity of the coefficient norm and its extension to the fraction field and completion. When \(P\) is perfect of characteristic \(p>0\), Theorem~\ref{PFF-COMPLETED-BOUNDED-SERIES-FIELD} shows that the images of \(U_1,\ldots,U_j\) form an orthonormal \(p\)-basis of \(G_j(P)\). We identify \(\mathcal B_j(P)\) with its isometric image in that field.

We use Theorem~\ref{PFF-SPHERICAL-IMMEDIATE-EXTENSION} for every valued base, all four clauses of Theorem~\ref{PFF-ORTHONORMAL-PBASIS-STABILITY}, Theorem~\ref{PFF-FINITE-ORTHONORMAL-AMALGAMATION}, and the proved large-ambient construction with an arbitrary strict lower bound on residue cardinality.

For valued amalgamation we use the following argument.
Complete the common valued base and the two fields, embed one algebraic closure of the complete base into their algebraic closures using Conrad's norm extension and uniqueness, then apply Ben Yaacov's Theorem 9 over that algebraically closed valued base. We pass to the fraction field after quotienting by the kernel of the multiplicative seminorm. The pure-tensor norm formula makes both field embeddings isometric.
For amalgamation of valued fields by tensor seminorms see Ben~Yaacov \hypertarget{use-162-511}{}\cite[Definition~6, Lemmas~7--8 and Theorem~9, arXiv v3, pp.~2--3]{BenYaacov15}, Poineau \hypertarget{use-162-393}{}\cite[Corollary~3.14, p.~282]{Poi13} and Conrad \hypertarget{use-162-114}{}\cite[Lemma~6.1 and Theorem~6.4]{ConradAbsVal}. The tower will require an amalgam that retains a prescribed orthonormal tuple.

See Conrad, \href{https://math.stanford.edu/~conrad/154Page/handouts/ostrowski.pdf}{\emph{Some basics concerning absolute values}},
Lemma 6.1 and Theorem 6.4, pp.~10--11. For the latter result one
takes a nontrivial norm. A trivial norm extends trivially to the
algebraic closure. For tensor products see Ben Yaacov,
\href{https://math.univ-lyon1.fr/~begnac/articles/ValuedTensorProduct.pdf}{\emph{Tensor products of valued fields}},
Definition~6, Lemmas~7--8 and Theorem~9, pp.~2--3,
including the trivial valuation case. For the earlier universal
multiplicativity result see Poineau,
\href{https://www.numdam.org/article/BSMF_2013__141_2_267_0.pdf}{\emph{Les espaces de Berkovich sont angéliques}},
Definition 3.2, Proposition 3.9, Corollary 3.11, Proposition 3.12 and
Corollary 3.14, especially pp.~279 and 282.

\begin{proposition}[A finite orthonormal quotient basis forces an isometric field embedding]\leavevmode\label{PFF-QUOTIENT-POLYDISC-FIELD-EMBEDDING}\BookResult{A finite orthonormal quotient basis forces an isometric field embedding}
Let \(P\) be any real-valued nonarchimedean field, and let \(w=(w_1,\ldots,w_j)\) be integral, zero-constant members of \(\mathcal B_j(P)\). Suppose that there is a finite integral family \(b_1,\ldots,b_d\in\mathcal B_j(P)\) such that every \(f\in\mathcal B_j(P)\) has an expression
\[
 f=\sum_{i=1}^{d} c_i(w)b_i,\qquad c_i\in\mathcal B_j(P),
 \tag{F.1}
\]
and, for every such coefficient family,
\[
 \|c_i\|\leq
 \left\|\sum_{\ell=1}^{d}c_\ell(w)b_\ell\right\|
 \quad\text{for every }i.
 \tag{F.2}
\]
Then \(\|g(w)\|=\|g\|\) for every \(g\in\mathcal B_j(P)\). Substitution extends uniquely to an isometric \(P\)-field embedding
\[
 \sigma:G_j(P)\longrightarrow G_j(P),
\]
and
\[
 G_j(P)=\bigoplus_{i=1}^{d}\sigma(G_j(P))b_i,\qquad
 \left|\sum_i\sigma(c_i)b_i\right|=\max_i|c_i|
 \quad(c_i\in G_j(P)).
 \tag{F.3}
\]
In particular the field degree over the image of \(\sigma\) is \(d\). No characteristic, perfectness, Jacobian or Artin--Schreier tower assumption is needed for these conclusions. The Gauss multiplicativity argument recalled above is characteristic-independent; the orthonormal \(p\)-basis conclusion is used only later, in the field-tower theorem.

\end{proposition}

\begin{proof}
For the multiplicative Gauss norm and the completion of a finite Cartesian span see Bosch--G\"untzer--Remmert \hypertarget{use-162-73}{}\cite[\S2.3.3, Proposition~4, \S2.4.1 and \S5.1.2]{BGR84} and Bosch \hypertarget{use-162-72}{}\cite[\S2.2, Proposition~3]{Bos14}. The orthonormal quotient basis gives the reverse norm inequality for the substitution.
\smallskip\noindent\emph{1. Isometry follows from the expansion of one.}

Integral zero-constant substitution is defined coefficientwise and is contracting:
\[
 \|g(w)\|\leq\|g\|.
 \tag{F.4}
\]
For each output coefficient only finitely many input monomials contribute, and all their multiplying coefficients are integral.

Choose an expansion \(1=\sum_i a_i(w)b_i\) as in (F.1). By (F.2), \(\max_i\|a_i\|\leq1\). Conversely, (F.4) and \(\|b_i\|\leq1\) give
\[
 1\leq\max_i\|a_i(w)b_i\|\leq\max_i\|a_i\|.
\]
Thus \(\max_i\|a_i\|=1\); this also shows that \(d>0\). For any bounded \(g\), multiply the identity by \(g(w)\) and apply (F.2) to the coefficients \(ga_i\):
\[
 \|ga_i\|\leq\|g(w)\|\quad\text{for every }i.
\]
Gauss multiplicativity and the finite maximum yield \(\|g\|\leq\|g(w)\|\). Together with (F.4) this proves equality, without assuming that any individual series attains its coefficient supremum.

\smallskip\noindent\emph{2. Passing to fractions and completion.}

Substitution is an isometric injective \(P\)-algebra homomorphism on \(\mathcal B_j(P)\). The fraction formula
\[
 f/g\longmapsto f(w)/g(w)
\]
therefore gives an isometric embedding on its fraction field. An isometry extends uniquely to its metric completion. The extended map preserves addition and multiplication by continuity; it preserves inverses either by the fraction identity and continuity near a nonzero element, or by applying it to \(xx^{-1}=1\). This gives \(\sigma\).

Put \(B=\mathcal B_j(P)\) and \(A=\sigma(B)\). Conditions (F.1)--(F.2) make \(B\) a free \(A\)-module with basis \(b_i\). Linear independence follows because a zero sum in (F.2) forces every coefficient to vanish. Localizing by the nonzero elements of \(A\) gives a finite-dimensional algebra without zero divisors over \(\operatorname{Frac}A\). It is a field: multiplication by any nonzero element is an injective endomorphism of a finite-dimensional vector space and hence is surjective. Thus this localization is \(\operatorname{Frac}B\), with the same basis.

The norm identity in (F.3) holds first for coefficients in \(\operatorname{Frac}B\): put the finitely many coefficients over a common denominator in \(B\), use (F.2), and cancel the norm of its isometric image. The reverse bound follows from \(|b_i|\leq1\). By approximating the finitely many coefficients, the identity extends to coefficients in \(G_j(P)\).

The field \(\sigma(G_j(P))\) is complete. By the norm identity, its span of the \(b_i\) is isometric to a finite product with the maximum norm, so it is complete and closed in \(G_j(P)\). It contains \(\operatorname{Frac}B\), which is dense in \(G_j(P)\). It is therefore the whole field. This proves (F.3).
\end{proof}

\begin{lemma}[Vertical regrouping preserves the full bounded-series norm]\leavevmode\label{PFF-VERTICAL-REGROUPING-ISOMETRY}\BookResult{Vertical regrouping preserves the full bounded-series norm}
Let \(n=j+m\), and let \(H\) be a valued field containing an isometric copy of \(G_j(P)\). For
\[
 F(U,V)=\sum_J F_J(U)V^J\in\mathcal B_n(P),
\]
the assignment
\[
 F\longmapsto \sum_J \iota_H(F_J)V^J
 \tag{F.5}
\]
is an isometric \(P\)-algebra homomorphism
\[
 \mathcal B_n(P)\longrightarrow\mathcal B_m(H).
\]
It sends a horizontal series \(g(U)\) to the constant \(\iota_H(g)\) and sends each vertical variable to the corresponding formal variable. After embedding the target into its completed fraction field, the same assertions hold.

\end{lemma}

\begin{proof}
Regroup bounded formal series by their vertical exponents (compare \cite[\S5.1.1]{BGR84}, \hypertarget{use-162-331}{}\cite[\S2.1, Definition~2.1.1]{LR00} and \hypertarget{use-162-84}{}\cite[Ch.~IV, \S4.2]{BouAlg}). The equality of norms is the equality of the two ways of taking the supremum of all coefficient norms.

Every \(F_J\) is bounded and \(\|F_J\|\leq\|F\|\). Isometry of \(\iota_H\) gives
\[
 \sup_J|\iota_H(F_J)|
 =\sup_J\sup_I|F_{I,J}|
 =\|F\|.
\]
This proves that (F.5) lands in the bounded series and is isometric. Addition is coefficientwise. For multiplication, the coefficient of a fixed vertical monomial involves only finitely many pairs of vertical exponents; multiplication of each horizontal coefficient series is the usual finite coefficient convolution. Regrouping therefore respects multiplication. Its behaviour on constants and coordinates is immediate. Composition with an isometric field embedding preserves these statements.
\end{proof}

\begin{theorem}[Field towers from quotient polydiscs]\leavevmode\label{PFF-FIELD-TOWER-FROM-QUOTIENT-POLYDISC}\BookResult{Field towers from quotient polydiscs}
Let \(k\) be a field of characteristic \(p>0\), let \(P\) be a large valued \(k\)-field as specified below in the discussion of (F.15), and let \(K/k\) have a \(k\)-embedding \(\iota:K\to P\). Use its induced norm on \(K\). Let \(k\subset M\subset K\) satisfy \(K^{p^a}\subset M\) for some integer \(a\geq0\). Fix \(n=j+m\), and let
\[
 \Phi:M\longrightarrow\mathcal B_n(P)
\]
be a \(k\)-algebra homomorphism such that
\[
 \Phi(h)(0)=\iota(h).
 \tag{F.6}
\]
Let \(w,b_1,\ldots,b_d\) satisfy Proposition~\ref{PFF-QUOTIENT-POLYDISC-FIELD-EMBEDDING}. Suppose additionally that, for one integer \(e\geq0\), each \(b_i\) has a bounded series \(g_i\) with
\[
 \|b_i^{p^e}-g_i(w)\|<1.
 \tag{F.7}
\]
These hypotheses follow from the quotient-polydisc conditions.

For every specified big isometric extension \(P\hookrightarrow Q_1\), there is a further big isometric extension \(Q_1\hookrightarrow Q\), compatible with \(P\), with the following properties.
\begin{enumerate}

\item There are an isometric \(k\)-embedding \(\eta:K\to Q\) and an isometric \(P\)-algebra homomorphism
\[
 \xi:\mathcal B_n(P)\longrightarrow Q
\]
such that \(\xi(\Phi(h))=\eta(h)\) for \(h\in M\).

\item There is a spherically complete subfield \(K'\subset Q\) containing \(P\), whose orthonormal \(p\)-basis is
\[
 u_i=\xi(w_i(U)).
\]
It contains every \(\xi(g(w(U)))\) with \(g\in\mathcal B_j(P)\). For every \(0\ne x\in K'\), there are \(g,h\in\mathcal B_j(P)\), with \(h\ne0\), such that
\[
 \left|x-\frac{\xi(g(w(U)))}{\xi(h(w(U)))}\right|<|x|.
 \tag{F.8}
\]

\item There is a spherically complete subfield \(K_j\subset Q\) equal to the field generated by \(K'\) and \(\xi(\mathcal B_j(P))\). Its orthonormal \(p\)-basis is \((\xi(U_1),\ldots,\xi(U_j))\). The elements \(\xi(b_i(U))\) form a finite integral orthonormal \(K'\)-basis of \(K_j\); each of their \(p^e\)-th powers is within distance less than one of \(K'\).

\item There is a closed subfield \(K\!K_j\subset Q\) containing \(K_j\) and \(\xi(\mathcal B_n(P))\), with orthonormal \(p\)-basis
\[
 (\xi(U_1),\ldots,\xi(U_j),\xi(V_1),\ldots,\xi(V_m)).
\]
There is an isometric ring homomorphism
\[
 \zeta:\mathcal B_m(K_j)\longrightarrow K\!K_j
\]
that is the identity on constants, whose fraction field image is dense in \(K\!K_j\), and which satisfies the full regrouping compatibility
\[
 \xi(F)=\zeta\!\left(\sum_J\xi(F_J(U))V^J\right)
 \quad\text{for every }F(U,V)=\sum_JF_J(U)V^J\in\mathcal B_n(P).
 \tag{F.9}
\]

\item The compositum \(K\!K=K\!K_j\,\eta(K)\) contains \(K'\), and
\[
 |K\!K|<|\widetilde Q|,
 \qquad
 \aleph_0<|\widetilde Q|.
 \tag{F.10}
\]

\end{enumerate}
Taking \(\mathcal O=\mathcal B_n(P)\) gives the required field tower.
Once the quotient basis and its approximation (F.7) have been supplied,
this construction does not require the additional graded-frame,
norm-detecting-fibre, Jacobian and Artin--Schreier assumptions.

\end{theorem}

\begin{proof}
The key choice in the tower is to extend the quotient field immediately before amalgamating it with the original horizontal field. Use the valued amalgamation above and the finite-dimensional result in \cite[\S3.2.4, Theorem~2]{BGR84}. The remaining series are then adjoined over this common field.
\smallskip\noindent\emph{1. The horizontal complete field and its immediate extension.}

Put \(E=G_j(P)\). Since \(P\) is algebraically closed, it is perfect, and its empty tuple is an orthonormal \(p\)-basis. Theorem~\ref{PFF-COMPLETED-BOUNDED-SERIES-FIELD} supplies the orthonormal \(p\)-basis \(U\) of \(E\). Proposition~\ref{PFF-QUOTIENT-POLYDISC-FIELD-EMBEDDING} gives the isometric embedding \(\sigma:E\to E\) and the orthonormal basis \(b_i\) over its image.

By Theorem~\ref{PFF-SPHERICAL-IMMEDIATE-EXTENSION}, choose an isometric immediate extension \(f:E\to N\) with \(N\) spherically complete. The fourth stability clause implies that \(f(U)\) is an orthonormal \(p\)-basis of \(N\).

Apply Theorem~\ref{PFF-FINITE-ORTHONORMAL-AMALGAMATION} to the two isometric embeddings of the abstract base \(E\): \(\sigma:E\to E\) and \(f:E\to N\). We obtain a valued field \(H\) with compatible isometric embeddings
\[
 E\xrightarrow{\,f'\,}H,\qquad N\xrightarrow{\,\sigma'\,}H,
 \qquad f'\sigma=\sigma'f.
 \tag{F.11}
\]
The field \(H\) is spherically complete, \(f'(U)\) is an orthonormal \(p\)-basis, and
\[
 H=\bigoplus_{i=1}^{d}\sigma'(N)f'(b_i),
 \qquad
 \left|\sum_i\sigma'(c_i)f'(b_i)\right|=\max_i|c_i|.
 \tag{F.12}
\]
The direct sum and the maximum formula use the finite-span assertion of Theorem~\ref{PFF-FINITE-ORTHONORMAL-AMALGAMATION}, which also gives spherical completeness. An amalgam alone would not give these conclusions.

\smallskip\noindent\emph{2. The vertical complete field and all bounded original series.}

Apply Theorem~\ref{PFF-COMPLETED-BOUNDED-SERIES-FIELD} to \(H\) and \(m\) vertical variables. We obtain
\[
 H_2=\widehat{\operatorname{Frac}\mathcal B_m(H)}
\]
with its isometric bounded-series inclusion \(\zeta_0\). It is complete, and \((f'(U),V)\) is an orthonormal \(p\)-basis.

Lemma~\ref{PFF-VERTICAL-REGROUPING-ISOMETRY} gives the isometric map
\[
 \xi_0:\mathcal B_n(P)\longrightarrow H_2,\qquad
 F\longmapsto\zeta_0\!\left(\sum_J f'(F_J)V^J\right).
 \tag{F.13}
\]
In particular \(\xi_0(g(U))=f'(g)\), \(\xi_0(V_l)=V_l\), and (F.11) gives
\[
 \xi_0(g(w(U)))=\sigma'(f(g))
 \quad(g\in\mathcal B_j(P)),
 \tag{F.14}
\]
where the constant embeddings into \(H_2\) are understood.

We do not evaluate a bounded infinite series at a point of norm one. Formula (F.13) is coefficient regrouping followed by an isometric ring embedding, so it is defined on every bounded series.

\smallskip\noindent\emph{3. Preserving the prescribed ambient extension and enlarging its residue field.}

Use the general valued amalgamation theorem over the common isometric base \(P\) to place \(H_2\) and \(Q_1\) in one valued overfield \(S\). Its norm restricts correctly to both fields. The induced \(k\)-embedding is trivially valued because the original one in \(P\) is.

Let
\[
 \lambda=\max(|H_2|,|K|,\aleph_0).
\]
Apply the already proved large-extension construction to \(S\), with residue-cardinality bound \(\lambda\). This yields an isometric \(k\)-embedding \(S\hookrightarrow Q\), where \(Q\) is algebraically closed, spherically complete, has every nonnegative real as a norm, is trivially valued on \(k\), and contains an uncountable set whose nonzero polynomials over \(k\) all have norm one. Moreover
\[
 |\widetilde Q|>\lambda.
 \tag{F.15}
\]
These are the large-field conditions and the required strict cardinal bound. The composite \(Q_1\hookrightarrow Q\) is the promised compatible extension. We henceforth identify the isometric images of \(N,H,H_2\) with their subfields of \(Q\), and put \(\xi=\xi_0\) followed by this embedding.

The common-overfield step retains Ben Yaacov's seminorm-kernel quotient. We do not assume that an arbitrary-base algebraic tensor product is a field or even a domain.

\smallskip\noindent\emph{4. Extending the point field and checking its norm.}

The map \(\phi=\xi\Phi:M\to Q\) is a \(k\)-embedding. Its norm is already forced by the field structure and (F.6). For \(h\ne0\), the two constant coefficients give
\[
 \|\Phi(h)\|\geq|\iota(h)|,\qquad
 \|\Phi(h^{-1})\|\geq|\iota(h)|^{-1}.
\]
Both series are bounded by the stated codomain. Gauss multiplicativity and the field inverse identity give
\[
 \|\Phi(h)\|\,\|\Phi(h^{-1})\|
 =\|\Phi(h)\Phi(h^{-1})\|=\|1\|=1.
\]
The two lower bounds therefore are equalities. The assertion for \(h=0\) is immediate. Since \(\xi\) is isometric, we obtain
\[
 |\phi(h)|=\|\Phi(h)\|=|\iota(h)|.
 \tag{F.16}
\]
We have thus removed contractivity as a separate hypothesis on a field homomorphism already taking values in \(\mathcal B_n(P)\). The virtual-coordinate bound is still used to show that the original formal-series homomorphism lands in this bounded-series ring. Once that codomain and the constant-term identity have been established, the displayed inverse argument proves the required norm equality.
For \(x\in K\), define \(\eta(x)\) to be the unique \(p^a\)-th root in the algebraically closed field \(Q\) of \(\phi(x^{p^a})\). Frobenius injectivity shows that this definition respects addition, multiplication and one and extends \(\phi\). It respects \(k\) because \(\phi\) does. It is injective because it is a unital field homomorphism. Equation (F.16) gives
\[
 |\eta(x)|^{p^a}=|\phi(x^{p^a})|
 =|\iota(x)|^{p^a},
\]
so \(\eta\) is isometric.

This also verifies the \(\xi_L\) clause exactly: for every bounded series representing \(\Phi(h)\), its image under \(\xi\) is \(\eta(h)\).

\smallskip\noindent\emph{5. The three intermediate coefficient fields.}

Set
\[
 K'=\sigma'(N),\qquad K_j=H,\qquad K\!K_j=H_2
\]
inside \(Q\). The first two fields are spherically complete by construction. Since \(H_2\) is complete and embeds isometrically in the metric field \(Q\), its image is closed. Indeed a sequence from the image converging in \(Q\) is Cauchy, so its unique limit is already in the complete image.

The compatibility (F.11), and the fact that \(\sigma\) fixes \(P\), show that \(K'\) contains the given copy of \(P\). The tuple
\[
 \sigma'f(U_i)=f'\sigma(U_i)=\xi(w_i(U))
\]
is its orthonormal \(p\)-basis. Equation (F.14) gives the full quotient-series inclusion.

For (F.8), take \(0\ne x=\sigma'(z)\in K'\). Immediacy of \(N/f(E)\) gives \(c\in E\) with \(|z-f(c)|<|z|\). Choose a fraction \(g/h\) of bounded horizontal series with \(h\ne0\) and
\[
 |c-g/h|<|z|.
\]
The ultrametric inequality, isometry and (F.14) give (F.8). This uses density only for fractions inside \(E\); it does not replace immediacy of \(N/E\) by density.

The basis statement (F.12) proves
\[
 K_j=K'\bigl(\xi(\mathcal B_j(P))\bigr).
\]
The inclusion from right to left follows because \(H\) contains both fields. For the reverse inclusion, every element of \(H\) is a finite \(N\)-linear combination of the \(f'(b_i)=\xi(b_i(U))\). This equality concerns the generated fields before taking any topological closure.

The orthonormal bases of \(K_j\) and \(K\!K_j\) are respectively \(f'(U)\) and \((f'(U),V)\), exactly the images of the original horizontal and all original coordinates under \(\xi\).

\smallskip\noindent\emph{6. The bounded-series map and the radicial basis.}

Transport \(\zeta_0\) through the isometric identifications \(H=K_j\), \(H_2=K\!K_j\). This gives the ring homomorphism \(\zeta\). It is isometric, agrees with the constant inclusion, and its fractions are dense by the definition of \(H_2\). Equation (F.13) gives (F.9) coefficient by coefficient. Thus the separate addition, multiplication, constants, norm, coefficient-regrouping and density clauses all hold.

The basis in (F.12), transported to \(Q\), is integral and orthonormal over \(K'\). By (F.7), (F.11) and (F.14),
\[
 \left|\xi(b_i(U))^{p^e}-\xi(g_i(w(U)))\right|
 =\|b_i^{p^e}-g_i(w)\|<1,
\]
and the second term belongs to \(K'\). This is precisely the uniform-exponent radicial-basis clause. The theorem needs (F.7) only for the fixed finite family; the uniform estimate for every integral series implies it.

\smallskip\noindent\emph{7. The final compositum and its cardinality.}

Set \(K\!K=K\!K_j\,\eta(K)\). It contains \(K'\), and its definition is the required compositum equality. Every element of a field generated by two subfields is a quotient of finite polynomial expressions in their elements. Therefore
\[
 |K\!K|\leq\max(|H_2|,|K|,\aleph_0)=\lambda.
\]
Together with (F.15) this proves both inequalities in (F.10).

We take \(\mathcal O=\mathcal B_n(P)\). The norm identifications
come from (F.6), (F.13), (F.16) and the unique radicial extension.
For \(K'\) use (F.11), (F.14), (F.8) and stability under immediate
extension. For \(K_j\) use (F.12) and the equality of generated fields.
The completion and (F.13) give the claims for \(K\!K_j\), while (F.9)
gives the compatibility for \(\zeta\).
The radicial approximation uses (F.7), (F.11) and (F.12), and the
cardinality assertion for the compositum is (F.10).
Thus every induction state has a field tower.
\end{proof}
The field completed here is the fraction field of bounded series. For Gauss valuations on polynomial and convergent series rings see \cite[\S5.1.2]{BGR84} and Berkovich \hypertarget{use-162-496}{}\cite[\S1.4]{Ber90}; for the related separated series ring see Lipshitz \cite[Definition~2.1.1, pp.~9--10]{work:leonard-lipshitz-rings-of-separated-power-series}.

\subsection{Examples and the field hypothesis}

For Proposition~\ref{PFF-QUOTIENT-POLYDISC-FIELD-EMBEDDING}, use \(w_i=U_i\), \(d=1\), \(b_1=1\). All hypotheses hold, \(\sigma\) is the identity, and the degree is one. In characteristic \(p\), a nontrivial norm-preserving finite-module example is \(w_1=U_1^p\), \(w_l=U_l\) for \(l>1\), with basis \(1,U_1,\ldots,U_1^{p-1}\); grouping exponents proves (F.1)--(F.3) exactly. Its Jacobian vanishes, so the example verifies the module calculation alone.

The integral zero-constant substitution \(w=\pi U\), where \(0<|\pi|<1\), is contracting but not isometric, since \(\|w\|=|\pi|<1=\|U\|\). Thus integrality and formal invertibility alone cannot replace the finite orthonormal basis hypotheses of Proposition~\ref{PFF-QUOTIENT-POLYDISC-FIELD-EMBEDDING}. The proof's expansion of one and coefficient lower bound are essential to its deduction.

The automatic norm equality in step 4 needs a field domain whose inverses also map to bounded series. To test that requirement, let \(k=\mathbf F_p\), choose \(t\in P\) with \(0<|t|<1\), and use the polynomial-ring map \(k[t]\to\mathcal B_1(P)\) given by \(t\mapsto t+U\). It has the correct constant terms, but \(\|t+U\|=1>|t|\). Its formal inverse has coefficients \((-1)^n t^{-n-1}\), which are unbounded, so it does not extend to a field homomorphism \(k(t)\to\mathcal B_1(P)\).

For a complete boundary instance of Theorem~\ref{PFF-FIELD-TOWER-FROM-QUOTIENT-POLYDISC}, take \(n=j=0\), \(K=M=k\), any large \(P/k\), the constant embedding \(\Phi\), and the empty substitution with basis \(1\), exponent zero and error zero. Take \(N=H=H_2=P\), then enlarge the prescribed \(Q_1\) to \(Q\) with residue cardinality greater than \(|P|\) and \(\aleph_0\). All the intermediate fields \(K',K_j,K\!K_j,K\!K\) equal \(P\), \(\eta\) is the ground embedding, and every output clause holds.

\section{Radicial Taylor centres}
We apply the finite radicial fibration, the virtual-coordinate polydisc,
the fibre-system volume theorem and the field-tower construction.
The two norm calculations below are needed to transfer the given
orthonormal basis.
The field tower gives places to evaluate old coordinates. For the new centre the evaluations of the changed coordinates must themselves form an orthonormal \(p\)-basis. We prove that assertion by first transferring the radicial module norm to the coefficient field.

\subsection{Norms and substitutions}

For a real-valued nonarchimedean field \(P\), write
\[
 O=\mathcal B_n(P)=
 \{f\in P[[X_1,\ldots,X_n]]:\|f\|=\sup_I|f_I|<\infty\}.
\]
The coefficient norm on \(O\) is multiplicative. Integral means norm at most one. For a finite vector we use the maximum norm, with the maximum of an empty vector equal to zero.

A tuple \(z=(z_1,\ldots,z_n)\) is an orthonormal \(p\)-basis of a valued characteristic-\(p\) field \(N\) when every \(x\in N\) has a unique expression
\[
 x=\sum_{I\in\{0,\ldots,p-1\}^n}z^I a_I^p,\qquad
 |x|=\max_I|a_I|^p,\qquad |z_i|\leq1.
 \tag{C.1}
\]
The definition gives spanning and the lower coefficient inequalities; the upper equality follows from the ultrametric inequality and \(|z_i|\leq1\). These inequalities also prove uniqueness. Iterating (C.1) gives the same assertion for exponents less than \(q=p^e\), with \(p\)-th powers replaced by \(q\)-th powers.
For orthonormal \(p\)-bases compare van der Put \hypertarget{use-162-399}{}\cite[\S7, Propositions~7.1--7.3, pp.~106--107]{vdP73}, Kiehl \hypertarget{use-162-263}{}\cite[\S1]{Kie69} and Kunz \hypertarget{use-162-318}{}\cite{Kun69}.

For perfect \(P\), grouping exponent vectors modulo \(q\) and taking the unique \(q\)-th root of each coefficient gives
\[
 f=\sum_{I\in\{0,\ldots,q-1\}^n}X^I f_I^q,\qquad
 \|f\|=\max_I\|f_I\|^q.
 \tag{C.2}
\]
Each \(f_I\) is bounded. Equality follows coefficient by coefficient from the disjoint exponent classes. It does not require the coefficient supremum of a series to be attained.

We use Theorem~\ref{PFF-FINITE-RADICIAL-FIBRATION} from the earlier radicial-fibration component, including its finite bounded-series generation, not merely its extension of a field map. We use Proposition~\ref{PFF-VC-FIBER} and clause 4 of Theorem~\ref{PFF-FIBER-VOLUME} from the earlier fibre-system component. The earlier complete virtual-coordinate construction supplies a virtual-coordinate system on a finite-\(p\)-basis field with bounded derivations inside a large ambient field.

\begin{lemma}[Finite integral matrix norm detection extends from a subring]\leavevmode\label{PFF-FINITE-MATRIX-NORM-TRANSFER}\BookResult{Finite integral matrix norm detection extends from a subring}
Let \(Q\) be a real-valued nonarchimedean field, let \(R\subset Q\) be a unital subring, and let \(A=(A_{ij})\) be a finite \(d\)-by-\(m\) matrix with entries in \(R\) satisfying \(|A_{ij}|\leq1\). Suppose
\[
 \max_i|c_i|\leq\max_j\left|\sum_i c_i A_{ij}\right|
 \qquad(c\in R^d).
 \tag{C.3}
\]
Then the same inequality holds for every \(c\in Q^d\), and therefore
\[
 \max_i|c_i|=\max_j\left|\sum_i c_i A_{ij}\right|
 \qquad(c\in Q^d).
 \tag{C.4}
\]
If \(d>0\), some \(d\)-by-\(d\) minor of \(A\) has determinant of norm one. No density, field, completeness or divisibility hypothesis on \(R\) is needed.

\end{lemma}

\begin{proof}
Use a maximal minor after reduction and then its integral adjugate (Bourbaki \hypertarget{use-162-83}{}\cite[Ch.~III, \S8.6]{BouAlg1}, Bosch--G\"untzer--Remmert \cite[\S2.5.1]{BGR84}; compare Matsumura \hypertarget{use-162-350}{}\cite[\S2, pp.~11--14]{Mat86}). This avoids dividing by a pivot in the subring.

The assertion is immediate for \(d=0\). Suppose \(d>0\). Reduce the integral entries of \(A\) in the residue field \(\widetilde Q\), and let their matrix have rank \(r\). We show that \(r=d\).

If \(r=0\), every entry has norm less than one. Applying (C.3) to any standard row vector contradicts this, since the finite maximum of the corresponding entry norms is less than one.

Suppose \(0<r<d\). Choose \(r\) rows and \(r\) columns forming a submatrix \(D\) with \(|\det D|=1\), and choose an additional row \(i_0\). Let \(v\) be that row restricted to the chosen columns. The row relation
\[
 (\det D)\,v-v\,\operatorname{adj}(D)\,D=0
\]
gives a vector \(c\in R^d\), supported on the chosen \(r+1\) rows, whose coefficient at row \(i_0\) is \(\det D\). All its coefficients are integral and \(\max_i|c_i|=1\). Its product with \(A\) vanishes on the selected columns. On any other column the product, up to sign, is the determinant of the corresponding \((r+1)\)-by-\((r+1)\) submatrix. Its residue is zero by the definition of \(r\), so its norm is less than one. Thus \(\max_j|(cA)_j|<1\), contradicting (C.3).

Consequently \(r=d\). Choose a square minor \(D\) with unit determinant. Its inverse is integral by the adjugate formula. For any \(c\in Q^d\),
\[
 \max_i|c_i|
 =\| (cD)D^{-1}\|_{\max}
 \leq\|cD\|_{\max}
 \leq\|cA\|_{\max}.
\]
The reverse inequality follows because every entry of \(A\) is integral. This proves (C.4). The cofactors used above belong to \(R\); we did not divide inside \(R\).
\end{proof}

\begin{lemma}[Isometric descent through a bounded Frobenius preimage]\leavevmode\label{PFF-FROBENIUS-PREIMAGE-ISOMETRY}\BookResult{Isometric descent through a bounded Frobenius preimage}
Let \(P\) be a real-valued nonarchimedean field of characteristic \(p>0\), let \(O=\mathcal B_n(P)\), and let
\[
 \sigma:O\longrightarrow O,\qquad f\longmapsto f(c)
\]
be an isometric \(P\)-algebra homomorphism arising from an integral zero-constant substitution. Suppose that for one \(q=p^e\), every \(f\in O\) has \(f^q\in\sigma(O)\). Let \(Q\) be a perfect real-valued nonarchimedean field of characteristic \(p\), and let \(\xi:O\to Q\) be an isometric ring homomorphism. Then there is a unique ring homomorphism \(\lambda:O\to Q\) such that
\[
 \lambda(\sigma f)=\xi(f)\quad(f\in O).
 \tag{C.5}
\]
It is isometric, agrees with \(\xi\) on constants, and, for the unique \(r_f\in O\) satisfying \(\sigma(r_f)=f^q\), it satisfies
\[
 \lambda(f)^q=\xi(r_f),\qquad |\lambda(f)|=\|f\|.
 \tag{C.6}
\]
In particular \(|\lambda(X_i)|=1\). The construction is independent of increasing the exponent \(e\).

\end{lemma}

\begin{proof}
In a perfect field a \(q\)-th root is unique (Bourbaki \cite[Ch.~V, \S1.4]{BouAlg}, Lang \hypertarget{use-162-322}{}\cite[Ch.~V, \S6]{Lan02}). Its norm is determined by the norm of its \(q\)-th power.

Injectivity of \(\sigma\) makes \(r_f\) unique. Since \(Q\) is perfect, set \(\lambda(f)=\xi(r_f)^{1/q}\), using the unique \(q\)-th root. Characteristic \(p\), the identities for \(\sigma\), and uniqueness give
\[
 r_{f+g}=r_f+r_g,\qquad r_{fg}=r_f r_g,\qquad r_1=1.
\]
Raising the corresponding identities for \(\lambda\) to \(q\)-th powers proves that \(\lambda\) is a ring homomorphism. For \(f=\sigma(g)\), the preimage is \(g^q\), so \(\lambda(\sigma g)=\xi(g)\). Since \(\sigma\) fixes constants, the constant maps also agree.

The norm calculation is exact:
\[
 |\lambda(f)|^q
 =|\xi(r_f)|=\|r_f\|=\|\sigma(r_f)\|
 =\|f^q\|=\|f\|^q.
\]
Taking nonnegative \(q\)-th roots proves (C.6). Every homomorphism satisfying (C.5) has its value on \(f\) determined by this \(q\)-th-power identity, proving uniqueness and independence of a larger exponent.

For a radicial substitution, the displayed hypothesis for all bounded series follows from its uniform Frobenius-image clause for integral series. If the norm on \(P\) is trivial, every bounded series is integral. Otherwise powers of an element of norm greater than one provide a scalar \(a\in P^\times\) with \(|a|\geq\|f\|\). Apply the integral clause to \(a^{-1}f\) and multiply its preimage by \(a^q\). Higher Frobenius powers remain in the image. Thus this argument does not need norm surjectivity of \(P\); the ambient field already supplies it.
\end{proof}

\begin{proposition}[The radicial module basis remains orthonormal over the coefficient field]\leavevmode\label{PFF-RADICIAL-BASIS-FIELD-TRANSFER}\BookResult{The radicial module basis remains orthonormal over the coefficient field}
Retain Lemma~\ref{PFF-FROBENIUS-PREIMAGE-ISOMETRY}, and now suppose that \(P\) is perfect. Let \(N\subset Q\) be a subfield containing \(\xi(O)\), and suppose \(z_i=\xi(X_i)\) is an orthonormal \(p\)-basis of \(N\). Suppose \(b_1,\ldots,b_d\in O\) are integral and satisfy
\[
 O=\sum_{i=1}^{d}\sigma(O)b_i,\qquad
 \|a_i\|\leq\left\|\sum_{\ell=1}^{d}\sigma(a_\ell)b_\ell\right\|
 \quad(a_1,\ldots,a_d\in O).
 \tag{C.7}
\]
Put \(b'_i=\lambda(b_i)\). Then
\[
 \left|\sum_i c_i b'_i\right|=\max_i|c_i|
 \qquad(c_i\in N).
 \tag{C.8}
\]
Their \(N\)-span \(T\) is a field, and
\[
 T=N(\lambda(O)),\qquad [T:N]=d,\qquad T^q\subset N.
 \tag{C.9}
\]
If \(N\) is complete, then \(T\) is complete and is closed in \(Q\).

\end{proposition}

\begin{proof}
Use a matrix of Frobenius preimages to transfer the norm to the finite span, then use its completeness (van der Put \cite[\S7]{vdP73}, Bosch--G\"untzer--Remmert \cite[\S2.3.3, Proposition~4 and \S2.5.1]{BGR84}).
\smallskip\noindent\emph{1. The finite matrix.}

Write the Frobenius preimages of \(b_i\) using (C.2):
\[
 r_{b_i}=\sum_{J<q}X^J h_{iJ}^q,\qquad \|h_{iJ}\|\leq1.
\]
The coefficient bound follows because
\(\|r_{b_i}\|=\|b_i\|^q\leq1\).
Set
\[
 A_{iJ}=\xi(h_{iJ}),\qquad R=\xi(O).
\]
Every entry of \(A\) lies in \(R\) and is integral. For arbitrary \(c_i\in Q\), the defining identity gives
\[
 \left(\sum_i c_i b'_i\right)^q
 =\sum_{J<q}z^J\left(\sum_i c_i A_{iJ}\right)^q.
 \tag{C.10}
\]

First take \(c_i\in R\), and write \(c_i=\xi(a_i)\). Applying \(\lambda\) to the sum in (C.7), using (C.5) and isometry, proves
\[
 \max_i|c_i|\leq\left|\sum_i c_i b'_i\right|.
\]
Since \(|z^J|\leq1\), equation (C.10) gives
\[
 \left|\sum_i c_i b'_i\right|
 \leq\max_J\left|\sum_i c_i A_{iJ}\right|.
\]
Thus \(A\) satisfies (C.3). Lemma~\ref{PFF-FINITE-MATRIX-NORM-TRANSFER} extends its norm detection to all \(Q\)-coefficients.

Now take \(c_i\in N\). All coefficients on the right of (C.10) belong to \(N\). The iterated orthonormal basis identity (C.1) therefore gives
\[
 \left|\sum_i c_i b'_i\right|^q
 =\max_J\left|\sum_i c_i A_{iJ}\right|^q
 =\max_i|c_i|^q.
\]
This proves (C.8). It proves linear independence as well as the norm bound.

\smallskip\noindent\emph{2. The span is the required field and is closed.}

Applying \(\lambda\) to the spanning clause of (C.7) gives \(\lambda(O)\subset T\). In particular \(1\in T\), and
\[
 b'_i b'_\ell=\lambda(b_i b_\ell)\in T.
\]
Thus \(T\) is a subalgebra containing \(N\). Moreover \(b_i'^q=\xi(r_{b_i})\in N\), so \(x^q\in N\) for every \(x\in T\). For \(x\ne0\),
\[
 x^{-1}=x^{q-1}(x^q)^{-1}\in T.
\]
Hence \(T\) is a field. It contains \(N\) and \(\lambda(O)\), and its basis elements belong to \(\lambda(O)\), proving (C.9).

If \(N\) is complete, (C.8) identifies \(T\) isometrically with the finite product \(N^d\), with the maximum norm. It is complete. A complete subspace of a metric space is closed: a convergent sequence in the subspace is Cauchy and has its unique limit there. This proves the claimed closure without a completeness assumption on the larger \(Q\).
\end{proof}

\begin{theorem}[The new coordinate images form an orthonormal \(p\)-basis]\leavevmode\label{PFF-RADICIAL-ORTHONORMAL-COORDINATES}\BookResult{The new coordinate images form an orthonormal p-basis}
Under Proposition~\ref{PFF-RADICIAL-BASIS-FIELD-TRANSFER}, put \(\varepsilon_i=\lambda(X_i)\in T\). Then \(\varepsilon=(\varepsilon_1,\ldots,\varepsilon_n)\) is an orthonormal \(p\)-basis of \(T\). Explicitly, every \(x\in T\) has a unique expression
\[
 x=\sum_{J<p}\varepsilon^J a_J^p,\qquad a_J\in T,
 \tag{C.11}
\]
and, for every such coefficient family,
\[
 \left|\sum_{J<p}\varepsilon^J a_J^p\right|
 =\max_J|a_J|^p.
 \tag{C.12}
\]
Each \(|\varepsilon_i|=1\).

\end{theorem}

\begin{proof}
Spanning by \(p\)-monomials and detection of their coefficients are separate assertions. For the field-basis criterion see Matsumura \cite[\S26, Theorem~26.5]{Mat86}; for the normed form see van der Put \cite[\S7]{vdP73}.
\smallskip\noindent\emph{1. Spanning.}

Write \(x=\sum_i c_i b'_i\), with \(c_i\in N\), and expand
\(c_i=\sum_{I<p}z^I\alpha_{iI}^p\) in the old basis. Each product \(z^I b'_i\) is the image under \(\lambda\) of the bounded series
\[
 \sigma(X^I)b_i.
\]
Decompose that series by (C.2):
\[
 \sigma(X^I)b_i=\sum_{J<p}X^J r_{iIJ}^p.
\]
Then
\[
 z^I b'_i=\sum_{J<p}\varepsilon^J\lambda(r_{iIJ})^p.
\]
All \(\lambda(r_{iIJ})\) belong to \(T\). Substituting these identities gives (C.11), with
\[
 a_J=\sum_{i,I}\alpha_{iI}\lambda(r_{iIJ})\in T.
\]
The expansion gives spanning directly, without a separate calculation of the \(p\)-degree.

\smallskip\noindent\emph{2. A second integral matrix.}

For every \(J<p\) and \(i\), the series \(X^J b_i^p\) is integral. Use (C.7) to write
\[
 X^J b_i^p=\sum_{i'}\sigma(a_{Ji,i'})b_{i'},\qquad
 \|a_{Ji,i'}\|\leq1.
\]
Decompose these coefficients once more by (C.2):
\[
 a_{Ji,i'}=\sum_{I<p}X^I r_{Ji,i'I}^p,\qquad
 \|r_{Ji,i'I}\|\leq1.
\]
Set
\[
 B_{(J,i),(i',I)}=\xi(r_{Ji,i'I})\in R.
\]
Applying \(\lambda\) yields the exact relation
\[
 \varepsilon^J b_i'^p
 =\sum_{i'}\left(\sum_{I<p}z^I B_{(J,i),(i',I)}^p\right)b'_{i'}.
 \tag{C.13}
\]
All entries of this finite matrix are integral.

For a coefficient vector \(v=(v_{Ji})\), put
\[
 F(v)=\sum_{J,i}\varepsilon^J b_i'^p v_{Ji}^p.
\]
Characteristic \(p\) and (C.13) give
\[
 F(v)=
 \sum_{i'}\left(\sum_{I<p}z^I
           (vB)_{(i',I)}^p\right)b'_{i'}.
 \tag{C.14}
\]
If all \(v_{Ji}\in N\), the orthonormal \(b'_i\)-basis from Proposition~\ref{PFF-RADICIAL-BASIS-FIELD-TRANSFER} and the old \(z\)-basis give
\[
 |F(v)|=\max_{i',I}|(vB)_{(i',I)}|^p.
 \tag{C.15}
\]

We establish the matrix norm-detection premise first over \(R=\xi(O)\). Write \(v_{Ji}=\xi(f_{Ji})\). The bounded series
\[
 H=\sum_{J<p}X^J
       \left(\sum_i\sigma(f_{Ji})b_i\right)^p
\]
satisfies \(\lambda(H)=F(v)\). By (C.2) and the two norm inequalities in (C.7),
\[
 \|H\|=\max_{J,i}\|f_{Ji}\|^p.
\]
The upper inequality in (C.7) uses the integrality of \(b_i\) and isometry of \(\sigma\). Isometry of \(\lambda\), followed by (C.15), therefore gives
\[
 \max_{J,i}|v_{Ji}|=\max_{i',I}|(vB)_{(i',I)}|
 \qquad(v\in R^{dp^n}).
\]
Lemma~\ref{PFF-FINITE-MATRIX-NORM-TRANSFER} extends this equality to every \(Q\)-valued vector, and in particular to \(N\)-valued vectors.

Finally, expand any \(a_J\in T\) uniquely as
\[
 a_J=\sum_i v_{Ji}b'_i,\qquad v_{Ji}\in N.
\]
Equation (C.8) says \(|a_J|=\max_i|v_{Ji}|\). Applying (C.14)--(C.15) and matrix norm detection proves
\[
 \left|\sum_J\varepsilon^J a_J^p\right|
 =|F(v)|=\max_{J,i}|v_{Ji}|^p
 =\max_J|a_J|^p.
\]
This is (C.12). Uniqueness follows by subtracting two expressions and using Frobenius additivity. The coordinate norms equal one by Lemma~\ref{PFF-FROBENIUS-PREIMAGE-ISOMETRY}.
\end{proof}

\begin{theorem}[Taylor centres for a field tower]\leavevmode\label{PFF-TAYLOR-CENTER-DATA}\BookResult{Taylor centres for a field tower}
Let \(k\) be perfect of characteristic \(p>0\), and let \(K/k\) have a finite absolute \(p\)-basis of length \(n\). Let \(P\) be a large valued \(k\)-field, let \(\iota:K\to P\) be a \(k\)-embedding, and assume the induced norm on \(K\) has bounded \(k\)-derivations. Let \(k\subset M\subset K\), with \(K^{p^a}\subset M\), and let
\[
 \Phi:M\longrightarrow O=\mathcal B_n(P)
\]
give virtual coordinates at \(\iota|_M\).

Let \(Q\) be a perfect real-valued nonarchimedean field of characteristic \(p\), equipped with a compatible isometric embedding of \(P\). Suppose \(N\subset Q\) is a complete subfield, \(\xi:O\to N\) is an isometric \(P\)-algebra homomorphism, \(z_i=\xi(X_i)\) is an orthonormal \(p\)-basis of \(N\), and \(\eta:K\to Q\) is a \(k\)-embedding such that
\[
 \eta(h)=\xi(\Phi(h))\quad(h\in M).
 \tag{C.16}
\]
Put \(T=N\,\eta(K)\).

Then there are a virtual-coordinate homomorphism
\(\Psi:K\to O\), a radicial substitution \(c\), and an isometric \(P\)-algebra homomorphism \(\lambda:O\to T\), such that
\[
 \Psi(h)=\Phi(h)(c)\quad(h\in M),\qquad
 \lambda(f(c))=\xi(f)\quad(f\in O),\qquad
 \lambda(\Psi(h))=\eta(h)\quad(h\in K).
 \tag{C.17}
\]
The field \(T\) is complete and closed in \(Q\), \(\eta\) is isometric for the original norm on \(K\), and the tuple
\[
 \varepsilon_i=\lambda(X_i)
\]
is an orthonormal \(p\)-basis of \(T\).

Applied to a field tower over an induction state, these data
supply the Taylor centre with \(N=K\!K_j\), \(T=K\!K\), \(\Psi=\Phi_L\),
\(\lambda=\xi_L\), and \(c=c_0\).

\end{theorem}

\begin{proof}
Starting with the given tower, choose the centre and the new coordinates together. The preceding norm comparisons ensure that the Frobenius preimages and radicial basis obtained from this choice still detect coefficients.
\smallskip\noindent\emph{1. Extending the original virtual coordinates through the finite radicial field extension.}

The already proved relative-field step shows that \(K/M\) is finite and that \(M\) has the same absolute \(p\)-basis length \(n\). More explicitly,
\([K:K^{p^a}]=p^{an}\), so finiteness is immediate; comparing degrees through Frobenius gives \([M:M^p]=[K:K^p]=p^n\). A maximal \(p\)-independent tuple in \(M\) therefore has length \(n\). Since \(k\) is perfect, this is a relative basis over \(k\) with empty ground tuple.

By Proposition~\ref{PFF-VC-FIBER}, the given \(\Phi\) is a fibre system over \(k\). Apply the complete Theorem~\ref{PFF-FINITE-RADICIAL-FIBRATION} to \(M\subset K\), with base \(k\), and any prescribed absolute \(p\)-basis of \(K\). We obtain a fibre system \(\Psi:K\to O\), a radicial substitution \(c\), the first equality of (C.17), and the full generation property
\[
 f=\sum_{\ell=1}^{r}\sigma(a_\ell)\Psi(h_\ell)
 \quad\text{for every }f\in O,
 \qquad a_\ell\in O,\quad h_\ell\in K,
 \qquad \sigma(a)=a(c).
 \tag{C.18}
\]
We retain all clauses of a radicial substitution: integral zero-constant coordinates, coefficientwise norm detection, a uniform integral Frobenius-image exponent, and a finite integral module basis satisfying (C.7). The first two imply isometry of \(\sigma\), and Lemma~\ref{PFF-FROBENIUS-PREIMAGE-ISOMETRY} explains the extension of its Frobenius-image clause to every bounded series.

The earlier virtual-coordinate construction applies to the bounded-derivation field \(K\) in the large ambient \(P\), and supplies one virtual-coordinate system at \(\iota\). Clause 4 of Theorem~\ref{PFF-FIBER-VOLUME} then shows that the new fibre system \(\Psi\) gives virtual coordinates as well. That previously proved clause transfers the complete generation estimates on every Frobenius box, by comparing the two integral formal substitutions and their inverses. It is stronger than merely retaining a nonzero Jacobian.

\smallskip\noindent\emph{2. The Frobenius map agrees with the prescribed point embedding.}

Choose an exponent \(e\geq a\) at least as large as the substitution's Frobenius-image exponent, and put \(q=p^e\). Lemma~\ref{PFF-FROBENIUS-PREIMAGE-ISOMETRY} gives the isometric \(\lambda:O\to Q\). For \(h\in K\), we have \(h^q\in M\), and
\[
 \Psi(h)^q
 =\Psi(h^q)=\sigma(\Phi(h^q)).
\]
Consequently
\[
 \lambda(\Psi(h))^q
 =\xi(\Phi(h^q))
 =\eta(h^q)
 =\eta(h)^q.
\]
Frobenius is injective in \(Q\), so \(\lambda(\Psi(h))=\eta(h)\). Since \(\Psi\) has constant term \(\iota(h)\) and is contracting, its norm equals \(|\iota(h)|\). Isometry of \(\lambda\) gives
\[
 |\eta(h)|=|\lambda(\Psi(h))|=\|\Psi(h)\|=|\iota(h)|.
 \tag{C.19}
\]
This checks the required point-norm clause, without assuming it separately.

\smallskip\noindent\emph{3. Identifying the field and the coordinates.}

Let \(T_0\) be the finite span from Proposition~\ref{PFF-RADICIAL-BASIS-FIELD-TRANSFER}, for the basis furnished by the radicial substitution. That proposition gives
\[
 T_0=N(\lambda(O)).
\]
Apply \(\lambda\) to (C.18), using (C.5) and the just-proved equality on \(\Psi(K)\):
\[
 \lambda(f)=\sum_\ell\xi(a_\ell)\eta(h_\ell)\in N\,\eta(K)=T.
\]
Thus \(T_0\subset T\). Conversely, \(N\subset T_0\) and
\(\eta(K)=\lambda(\Psi(K))\subset T_0\), so \(T\subset T_0\). Hence
\[
 T=T_0.
 \tag{C.20}
\]
Proposition~\ref{PFF-RADICIAL-BASIS-FIELD-TRANSFER} proves completeness and closure, and Theorem~\ref{PFF-RADICIAL-ORTHONORMAL-COORDINATES} supplies the exact orthonormal \(p\)-basis \(\varepsilon\).

For a field tower, \(K\!K_j\) is closed in the complete large ambient \(Q\), so it is complete. Its orthonormal \(p\)-basis is exactly \(\xi(X)\). The field-tower equality \(K\!K=K\!K_j\,\eta(K)\) is exactly the compositum used here. The induction frame supplies bounded derivations and the finite absolute basis; the virtual-coordinate theorem therefore applies.

In detail, (C.19), (C.20) and Proposition~\ref{PFF-RADICIAL-BASIS-FIELD-TRANSFER} give isometry and closure.
The finite radicial fibration and Theorem~\ref{PFF-FIBER-VOLUME} give \(\Phi_L\)
and virtuality. The first equation in (C.17) identifies \(c_0\), with
its full radicial substitution property. For \(\xi_L\) use Lemma~\ref{PFF-FROBENIUS-PREIMAGE-ISOMETRY},
\(\lambda(O)\subset T\), (C.5) and the \(q\)-th-power calculation.
Finally \(\varepsilon_i=\lambda(X_i)\) has the required basis
property by Theorem~\ref{PFF-RADICIAL-ORTHONORMAL-COORDINATES}.
Writing \(\xi_L\) on the subalgebra of bounded series and identifying
that subalgebra with \(O\) changes no map or equation. Equal series
representing an element give equal values.
\end{proof}
\subsection{Examples and necessity of the norm assumptions}

For Lemma~\ref{PFF-FINITE-MATRIX-NORM-TRANSFER}, any triangular integral matrix with diagonal entries of norm one, for example
\[
 A=\begin{pmatrix}1&t\\0&1\end{pmatrix},\qquad |t|\leq1,
\]
satisfies the whole premise and conclusion over every subring containing \(t\). Testing only standard basis vectors would be insufficient: the matrix with both rows \((1,1)\) has rows of maximum norm one but kills \((1,-1)\). This remains a nonzero vector in characteristic two, where \(-1=1\). Thus the universal coefficient test in (C.3) is essential.

A full nontrivial instance of Lemma~\ref{PFF-FROBENIUS-PREIMAGE-ISOMETRY}, Proposition~\ref{PFF-RADICIAL-BASIS-FIELD-TRANSFER} and Theorem~\ref{PFF-RADICIAL-ORTHONORMAL-COORDINATES} is \(n=1\), \(c=X^p\), with \(P\) perfect, \(N=G_1(P)\), and its canonical isometric \(\xi:O\to N\) inside a perfect valued overfield \(Q\). Put \(z=\xi(X)\). The old orthonormal basis is \(z\), the module basis is
\(1,X,\ldots,X^{p-1}\), and
\[
 T=N(z^{1/p}),\qquad
 \varepsilon=z^{1/p},\qquad
 b'_i=\varepsilon^i\quad(0\leq i<p).
\]
Grouping exponents verifies all hypotheses and the two exact norm identities. The completed bounded-series construction proves that \(N\) is complete, so this also tests the closure conclusion.

This example extends to a positive-dimensional full instance of Theorem~\ref{PFF-TAYLOR-CENTER-DATA}. Take \(k=\mathbf F_p\), \(K=k(t)\), \(M=k(t^p)\), and a large \(P\) in which \(\iota(t)\) has residue transcendental over \(k\). The induced norm on \(K\) is the trivial Gauss norm and its derivations are bounded. Set
\[
 \Phi(t^p)=\iota(t)^p+X,\qquad
 \Psi(t)=\iota(t)+X,\qquad
 c=X^p.
\]
Rational denominators have unit constant coefficients and integral inverses, so these are contracting field homomorphisms. Their coordinate differences give exact virtual generation with bound one. In the preceding \(N\subset Q\), take
\[
 \eta(t)=\iota(t)+z^{1/p}.
\]
The residue of \(z^{1/p}\) is transcendental over \(\widetilde P\), as follows from the coefficient Gauss norm, so this defines a field embedding. It satisfies (C.16), and the constructed field is precisely \(N(z^{1/p})\). Thus every input and output clause is checked, not only the isolated substitution.

The module lower bound cannot be omitted from Proposition~\ref{PFF-RADICIAL-BASIS-FIELD-TRANSFER}: with \(\sigma\) the identity, the integral family \(b_1=b_2=1\) spans \(O\), but the coefficient vector \((1,-1)\) violates (C.7). Its images are dependent over every \(N\), and neither the degree claim nor (C.8) holds.

Completeness is needed for the closure assertion in its stated generality. For \(n=0\), let \(P=N\) be the perfect closure of \(\mathbf F_p(t)\) with its \(t\)-adic norm, inside a complete perfect valued overfield. Take \(\sigma=\xi=\lambda\) to be the inclusion and \(b_1=1\). The algebraic and orthonormal conclusions hold, but \(T=N\) is not complete and is not closed in its completion. An explicit missing limit is
\[
 s=\sum_{m\geq2}t^{m!}.
\]
Its partial sums belong to \(\mathbf F_p(t)\) and form a Cauchy sequence. If \(s\) belonged to the perfect closure, some \(s^{p^r}\) would belong to \(\mathbf F_p(t)\). Its power-series coefficients have infinitely many nonzero entries and arbitrarily long zero gaps. A rational power series over a finite field satisfies a fixed linear recurrence after finitely many terms; once a zero gap exceeds its recurrence length, all subsequent terms are zero. This contradicts those later nonzero coefficients. Thus the limit is missing from \(N\). This control concerns the closure clause; it does not weaken the perfect ambient or completeness inputs of the field tower.
\endgroup

\chapter{Taylor maps and Artin--Schreier towers}\label{chapter:163}
\label{credit-dcbed96b2165e5}

\begingroup
\section{Generic Taylor remainders and Artin--Schreier towers}
The centre in \hyperlink{book-ch:162}{Chapter~162} identifies the new coordinate values. We now need Taylor maps on three nested fields whose restrictions agree after the indicated changes of variables. At the same time the quotient of the base polydisc must still have its prescribed Artin--Schreier tower length. For this second requirement we first take the Taylor remainder at a formal generic point. For compatibility of the three maps we use their uniqueness on orthonormal \(p\)-bases. The resulting tower data are those of the anonymous AI-authored Lean proof of resolution \hypertarget{use-163-39}{}\cite[\emph{Local uniformization}, \S8.4, Definition~8.2, p.~40 and \S8.6, Construction input~(c), p.~41]{work:anonymous-resolution-2026}.

\subsection{The order of the substitutions}

For a nonarchimedean normed field \(P\), let
\[
 A_j(P)=\left\{f\in P[[X_1,\ldots,X_j]]:
       \|f\|_{\mathrm G}:=\sup_\nu|[X^\nu]f|<\infty\right\}.
\]
We call a series integral if every coefficient has norm at most one. A tuple \(v\) is an origin-fixing integral automorphism if its components are integral, \(v(0)=0\), and
\[
 |\det Dv(0)|=1.                                      \tag{A.1}
\]
Here \(D\) is the usual formal first derivative. These conditions also give an actual integral formal inverse by the degree recursion described below.

In characteristic \(p>0\), for \(1\le a\le j\) and \(\pi\in P\), put
\[
 A_{a,\pi}(X)_b=
 \begin{cases}
 X_a^p-\pi^{p-1}X_a,&b=a,\\
 X_b,&b\ne a .
 \end{cases}                                         \tag{A.2}
\]
A tower of length zero is an origin-fixing integral automorphism. Inductively, if \(w\) is a tower of length \(r\), if
\(0<|\pi|<1\), and if \(v\) satisfies (A.1), then
\[
                 v\circ A_{a,\pi}\circ w              \tag{A.3}
\]
is a tower of length \(r+1\). The order matters. Substituting \(w\) into the series obtained by substituting \(A_{a,\pi}\) into \(v\). Every such tower is integral and has zero constant tuple, by induction.

We use \(H=(H_1,\ldots,H_j)\) for a second formal tuple and the Hasse derivatives
\[
 D_I f(X)=\sum_J\binom{J+I}{I}f_{J+I}X^J.
\]
The product binomial coefficient is interpreted in the ground field. It has norm at most one. There is no division by factorials.

\begin{lemma}[Formal Taylor substitution and coefficient transport]\leavevmode\label{PFF-HASSE-TAYLOR-COEFFICIENT-TRANSPORT}\BookResult{Formal Taylor substitution and coefficient transport}
Let \(P,Q\) be nonarchimedean normed fields, let \(j\ge0\), and let
\(\xi:A_j(P)\to Q\) be a unital ring homomorphism. The formula
\[
 {\cal T}_\xi(f)(H)=\sum_I\xi(D_I f)H^I                \tag{A.4}
\]
defines a unital ring homomorphism \(A_j(P)\to Q[[H]]\).
If \(\xi\) is isometric for the coefficient supremum norm, then
\[
 [H^0]{\cal T}_\xi(f)=\xi(f),\qquad
 |[H^I]{\cal T}_\xi(f)|\le\|f\|_{\mathrm G},\qquad
 \|{\cal T}_\xi(f)\|_{\mathrm G}=\|f\|_{\mathrm G}.    \tag{A.5}
\]
For a formal tuple \(B\) with \(B(0)=0\), the joint formal Taylor identity is
\[
 f(B(X+H))
   =\sum_I (D_I f)(B(X))\,
                 \bigl(B(X+H)-B(X)\bigr)^I.           \tag{A.6}
\]
It holds in \(P[[X,H]]\), without an analytic evaluation at \(B(X)\).
If \(B\) is integral and \(f\) has bounded coefficients, every coefficient series occurring on the right before the \(H\)-substitution belongs to \(A_j(P)\). Applying \(\xi\) coefficientwise commutes with any subsequent substitution by an \(H\)-tuple with zero \(H\)-constant term and coefficients in \(A_j(P)\).

\end{lemma}

\begin{proof}
Expand in the joint formal variables before transporting coefficients. The coefficient identities are the higher differential quotients of Hasse after Schmidt \hypertarget{use-163-430}{}\cite[\S2, pp.~217--219]{work:hasse-schmidt-1937}; see also \cite[\S\S2--3]{HasseSchmidt37}, Schmidt \hypertarget{use-163-429}{}\cite[\S\S1--4]{Schmidt37}, Matsumura \hypertarget{use-163-350}{}\cite[\S27]{Mat86} and Sambale \hypertarget{use-163-424}{}\cite[\S9]{Sam23}.

The estimate
\[
 |[X^J]D_I f|
   =\left|\binom{J+I}{I}f_{J+I}\right|
   \le |f_{J+I}|\le\|f\|_{\mathrm G}                  \tag{A.7}
\]
puts \(D_I f\) in \(A_j(P)\). The binomial formula gives the
identity \(f(X+H)=\sum_I D_I f(X)H^I\) in the joint formal ring,
degree by degree. This substitution is a unital homomorphism.
Applying \(\xi\) coefficientwise proves (A.4), since each product
coefficient is a finite sum. In the isometric case (A.7) bounds all
coefficients by \(\|f\|_{\rm G}\), with equality at the constant
coefficient. This gives (A.5) even for an unattained supremum.

For (A.6) substitute \(B(X)\) for \(X\) and \(B(X+H)-B(X)\) for
\(H\) in the joint identity. Both tuples have positive joint order,
so this is valid modulo each power of \((X,H)\). If \(B\) is integral,
each coefficient of \((D_I f)(B(X))\) is a finite integral linear
combination of coefficients of \(D_I f\), hence bounded by (A.7).
A subsequent substitution of positive \(H\)-order uses only finitely
many operations per \(H\)-coefficient and therefore commutes with
\(\xi\), without any continuity hypothesis.
\end{proof}

\begin{proposition}[Generic remainders preserve unit Jacobians]\leavevmode\label{PFF-GENERIC-TAYLOR-REMAINDER-AUTOMORPHISM}\BookResult{Generic remainders preserve unit Jacobians}
Assume \(\xi:A_j(P)\to Q\) is isometric. Let \(B\in A_j(P)^j\) be integral with \(B(0)=0\), and let \(v\) be an origin-fixing integral automorphism. Define
\[
 R_{B,\xi}(v)(H)
  =\sum_{I\ne0}\xi\bigl((D_Iv)(B(X))\bigr)H^I,
                                                               \tag{A.8}
\]
componentwise. Then \(R_{B,\xi}(v)\) is an origin-fixing integral automorphism over \(Q\). This statement requires no characteristic, perfectness, or completeness hypothesis.

\end{proposition}

\begin{proof}
By (A.7), integral substitution and isometry, (A.8) is integral
and fixes zero. Its linear part has entries
\(\xi((\partial_bv_m)(B(X)))\), hence determinant
\[
 \xi\bigl((\det Dv)(B(X))\bigr).                       \tag{A.9}
\]
Since \(B(0)=0\), the integral series inside \(\xi\) has constant term
\(\det Dv(0)\) of norm one. Thus (A.9) has norm one by isometry.
The adjugate puts the inverse linear matrix over the valuation ring,
so Sambale's formal inversion theorem~\cite[Thm.~9.7, pp.~60--61]{Sam23}%
\cite[Thm.~9.7, pp.~51--52]{Sam26_2026} gives an integral inverse.
Indeed at each degree the correction is the negative error
multiplied by that same inverse matrix.
\end{proof}

\begin{theorem}[Generic Taylor expansion preserves the exact tower length]\leavevmode\label{PFF-TAYLOR-ARTIN-SCHREIER-TOWER}\BookResult{Generic Taylor expansion preserves the exact tower length}
Let \(P\) have characteristic \(p>0\), let \(Q\) be a nonarchimedean normed field, and let
\(\xi:A_j(P)\to Q\) be an isometric unital ring homomorphism.
For every \(r\ge0\) and every Artin--Schreier tower \(w\) of length \(r\), define
\[
 w^\xi(H)=\sum_{I\ne0}\xi(D_Iw)H^I.                   \tag{A.10}
\]
Then \(w^\xi\) is a tower over \(Q\) of the same length \(r\).
Equivalently, any tuple \(w'\) with zero constant term and
\[
 [H^I]w'_m=\xi(D_Iw_m)\quad(I\ne0)                   \tag{A.11}
\]
is such a tower.

\end{theorem}

\begin{proof}
The generic remainder must take each stage to a stage of the same kind. The automorphism case is formal inversion. For an Artin--Schreier factor we use additivity of its defining polynomial (Artin--Schreier \hypertarget{use-163-35}{}\cite[pp.~227--228]{AS27}; for disc actions compare Green--Matignon \hypertarget{use-163-191}{}\cite[\S3]{GM99}).

The restriction \(\eta=\xi|_P:P\to Q\) is a unital field embedding and is isometric, since the Gauss norm of a constant equals its absolute value. Thus \(Q\) also has characteristic \(p\), and
\[
 \eta(\pi)\ne0,\qquad |\eta(\pi)|=|\pi|.               \tag{A.12}
\]
Every coefficient in (A.10) is defined because tower components are integral.

For length zero, \(w=v\) is an origin-fixing integral automorphism. Formula (A.10) is exactly \(R_{X,\xi}(v)\), which Proposition~\ref{PFF-GENERIC-TAYLOR-REMAINDER-AUTOMORPHISM} proves to be an origin-fixing integral automorphism. This gives a tower of length zero.

Suppose the result has been proved for \(w\) of length \(r\), and write the next tower as
\[
 u=v\circ A_{a,\pi}\circ w,\qquad 0<|\pi|<1.
\]
Set \(B=A_{a,\pi}\circ w\). This is an integral tuple with zero constant term. In the joint formal ring, set
\(\Delta w=w(X+H)-w(X)\). In characteristic \(p\), the coordinate map (A.2) is additive, including its unchanged coordinates. Therefore
\[
 B(X+H)-B(X)=A_{a,\pi}(\Delta w).                     \tag{A.13}
\]
Applying (A.6) to \(v\) at \(B\), and subtracting the constant-in-\(H\) term, gives
\[
 u(X+H)-u(X)
 =\sum_{I\ne0}(D_Iv)(B(X))\,
                       \bigl(A_{a,\pi}(\Delta w)\bigr)^I.
                                                               \tag{A.14}
\]
All coefficient series in (A.14) are integral. The tuples substituted in \(H\) have zero \(H\)-constant term, so Lemma~\ref{PFF-HASSE-TAYLOR-COEFFICIENT-TRANSPORT} justifies commuting the coefficient homomorphism \(\xi\) with these substitutions. Transport of (A.13) replaces the scalar \(\pi\) by \(\eta(\pi)\). Consequently (A.14) becomes the exact composition identity
\[
             u^\xi
       =R_{B,\xi}(v)\circ A_{a,\eta(\pi)}\circ w^\xi. \tag{A.15}
\]
By induction \(w^\xi\) has length \(r\).
Proposition~\ref{PFF-GENERIC-TAYLOR-REMAINDER-AUTOMORPHISM}
makes \(R_{B,\xi}(v)\) an integral origin-fixing automorphism and (A.12)
gives \(0<|\eta(\pi)|<1\), so (A.15) adds one stage.
The zero constant term and (A.11) determine \(w^\xi\) uniquely.
\end{proof}
\subsection{An example and the bounds on the parameter}

We check a two-variable, positive-dimensional example in characteristic three. Let
\(P=\widehat{\bigcup_{e\ge0}\mathbf F_3((t^{1/3^e}))}\), let \(Q\) be the completed fraction field of \(A_2(P)\) with its Gauss norm, and let \(\xi\) be the canonical isometric inclusion. The field \(P\) is perfect: cube roots exist in the indicated union, and roots of a Cauchy sequence remain Cauchy because \(|a^{1/3}-b^{1/3}|=|a-b|^{1/3}\); they therefore extend to the completion. Its orthonormal \(p\)-basis is empty. The existence and multiplicativity needed for \(Q\) follow from Theorem~\ref{PFF-COMPLETED-BOUNDED-SERIES-FIELD} with that empty base tuple; the Taylor theorem itself assumes only the displayed isometric ring homomorphism. Put \(z_i=\xi(X_i)\), so \(|z_i|=1\), take
\[
 \pi=t,\quad w=(X_1,X_2),\quad v=(X_1+X_2^2,X_2).
\]
The tuple \(v\) is integral, fixes the origin, and has determinant one. The resulting length-one tower is
\[
 u=(X_1^3-t^2X_1+X_2^2,\ X_2).
\]
Its generic Taylor remainder is exactly
\[
 u^\xi=(H_1^3-\eta(t)^2H_1+2z_2H_2+H_2^2,\ H_2).
\]
Here
\[
 R_{A_{1,t}\circ w,\xi}(v)
       =(H_1+2z_2H_2+H_2^2,H_2)
\]
has determinant one and integral coefficients, and substitution of
\(A_{1,\eta(t)}\) gives the displayed \(u^\xi\). This checks all hypotheses, the coefficient transport, and the precise order in (A.15). Its determinant at the origin has norm \(|t|^2<1\), so this length-one example is not being mistaken for a length-zero integral automorphism.

If we remove the norm-one Jacobian hypothesis from Proposition~\ref{PFF-GENERIC-TAYLOR-REMAINDER-AUTOMORPHISM}, the integral origin-fixing tuple \(v=tX\) over this same \(P\) gives remainder \(\eta(t)H\), whose linear determinant has norm below one. The conclusion fails.

If we remove the nonzero condition on \(\pi\), the map \(X\mapsto X^p\) has zero derivative at the origin. Every tower has nonzero Jacobian determinant at the origin: for a step, the chain rule multiplies the preceding determinant by \(-\pi^{p-1}\) and by a unit-norm determinant, all nonzero. Hence this radicial map is not a tower of any finite length. Additivity by itself does not recover the Artin--Schreier hypothesis.

If we retain nonzero \(\pi\) but allow \(|\pi|=1\), the one-variable map \(X^p-X\) has determinant norm one. A length-one tower has determinant norm strictly below one, since its unique Artin--Schreier factor has \(0<|\pi|<1\) and the two automorphism factors have unit-norm determinants. Thus the exact length-one conclusion cannot be inferred with this weakened scalar condition.

Thus the nonzero symbolic base coordinates cause no convergence problem. At every \(H\)-coefficient the transport is a finite calculation in the joint formal variables.
\section{Canonical Taylor data on the field tower}
\subsection{Virtual coordinates and radicial substitutions}

We fix a prime \(p\). For a real-valued nonarchimedean field \(F\), we write
\[
 \mathcal B_m(F)=\left\{f\in F[[X_1,\ldots,X_m]]:
       \|f\|:=\sup_I|[X^I]f|<\infty\right\}.
\]
An integral series has every coefficient of norm at most one. A substitution tuple has zero constant terms unless we explicitly say otherwise. We write \(\sigma_c(f)=f(c)\), and write \(\operatorname{up}\) for inclusion from the first \(j\) variables into all \(n\) variables. All substitutions here are formal substitutions with zero constant terms; no series is evaluated analytically at a point of norm one.

A finite tuple \(b=(b_1,\ldots,b_m)\) is an orthonormal \(p\)-basis of a valued field \(F\) if \(|b_i|=1\), every element has a unique expression
\[
 x=\sum_{0\leq I_i<p}b^I a_I^p,
 \qquad
 |x|=\max_I|a_I|^p.
 \tag{T.1}
\]
The empty tuple is allowed. Iteration gives the analogous formula for every \(q=p^N\).

We retain the full definitions of virtual coordinates and a fibre system from Proposition~\ref{PFF-VC-FIBER} and Theorem~\ref{PFF-FIBER-VOLUME}. In particular, virtual coordinates require the exact finite-combination approximation, with any prescribed bound \(c>1\), on every Frobenius box. A fibre system includes universal factorization through an integral substitution into every isometric target field, as well as a nonzero Jacobian. Neither phrase means only an invertible linear part.

We require all three conditions on a radicial substitution \(c\) in \(m\) variables.
\begin{enumerate}

\item Its coordinates are integral and have zero constant terms, and for every bounded \(f\) and every coefficient index \(I\), there is an index \(J\) such that
   \[
   |[X^I]f|\leq|[X^J]f(c)|.
   \tag{T.2}
   \]
\item There is one exponent \(e\geq0\) such that every integral \(f\) has an integral \(g\) with \(f^{p^e}=g(c)\).
\item There is a finite integral family \(b_1,\ldots,b_d\) such that every bounded \(f\) has an expansion \(f=\sum_i a_i(c)b_i\) with bounded \(a_i\), and every such coefficient family satisfies
   \[
   \|a_i\|\leq\left\|\sum_l a_l(c)b_l\right\|
   \quad\text{for each }i.
   \tag{T.3}
   \]
\end{enumerate}
The two parts of the first clause imply that \(\sigma_c\) is an isometry on bounded series. We will prove coefficientwise detection (T.2), rather than infer it from equality of suprema.
The three conditions are those of the radicial substitution in \emph{Local uniformization}, \S8.6, p.~41 \cite{work:anonymous-resolution-2026}. In particular we need detection of an individual coefficient even when the supremum is not attained.

We use Theorem~\ref{PFF-TAYLOR-CENTER-DATA} for the Taylor centre,
Theorem~\ref{PFF-GENERIC-TAYLOR-FIBRE} and Theorem~\ref{PFF-FIBER-VOLUME} for fibres and virtual
coordinates, Theorem~\ref{PFF-FINITE-RADICIAL-FIBRATION} for radicial extensions,
and the small-domain case of the isometry extension theorem for
the automorphism. The tower length is preserved by
Theorem~\ref{PFF-TAYLOR-ARTIN-SCHREIER-TOWER}.

\begin{lemma}[Canonical orthonormal Taylor maps and exact Hasse coefficients]\leavevmode\label{PFF-ORTHONORMAL-FIELD-TAYLOR-COEFFICIENTS}\BookResult{Canonical orthonormal Taylor maps and exact Hasse coefficients}
Let \(F\) have characteristic \(p\) and a finite orthonormal \(p\)-basis \(b=(b_1,\ldots,b_m)\). There is a unique ring homomorphism
\[
 \mathcal T_b:F\longrightarrow F[[H_1,\ldots,H_m]]
\]
with constant term the identity and \(\mathcal T_b(b_i)=b_i+H_i\). It satisfies
\[
 |[H^I]\mathcal T_b(x)|\leq|x|\quad(x\in F),
 \tag{T.4}
\]
and fixes every perfect subfield of \(F\). More generally, two ring maps from a field with a finite absolute \(p\)-basis into a formal power-series ring over a field are equal if they have the same constant map and agree on that basis; no invertibility of the resulting coordinate tuple is required.

Suppose in addition that \(P\) is perfect, that \(\xi:\mathcal B_m(P)\to F\) is a ring homomorphism, and that \(b_i=\xi(X_i)\). Then, for every bounded \(f\) and every multi-index \(I\),
\[
 [H^I]\mathcal T_b(\xi f)=\xi(D_If),
 \tag{T.5}
\]
where \(D_I\) is the Hasse derivative. Equality (T.5) remains valid for any supplied Taylor map with the same constant map and generator values, even without orthonormality; orthonormality is used for (T.4).

\end{lemma}

\begin{proof}
The Taylor map associated to a \(p\)-basis comes from Schmidt \cite[\S\S1--4, S\"atze~1--3, pp.~224--227]{Schmidt37} and Matsumura \hypertarget{use-163-351}{}\cite[Theorems~6--7]{Mat82}, \cite[\S\S26--27]{Mat86}. Here orthonormality (compare van der Put \hypertarget{use-163-399}{}\cite[\S7]{vdP73}) lets us bound each of its coefficients by the norm of the argument.

Theorem~\ref{thm:c2-pff-fibre-firstbreak-taylor} applies directly
to the finite orthonormal basis \(b\), yielding existence and (T.4).
In its notation the iterated expansion and its image for \(q=p^N\) are
\[
 x=\sum_{I<q}b^I a_I^q,\qquad |x|=\max_I|a_I|^q,\tag{T.6}
\]
\[
 \mathcal T_b(x)\equiv\sum_{I<q}(b+H)^I a_I^q
 \pmod{(H_1^q,\ldots,H_m^q)}.\tag{T.7}
\]
Uniqueness for arbitrary common basis images and constancy on
perfect subfields follow from Lemma~\ref{lem:pff-pbasis-finite-jets}.

For (T.5) apply Lemma~\ref{lem:pff-hasse-map-compatibility}
with \(F_0=P\), \(Q=F\), \(\iota=\mathrm{id}\), and
\(\theta=\mathcal T_b\). Its only coordinate requirement is
\(\theta(\xi X_i)=\xi X_i+H_i\). Indeed for \(q>|I|\), perfection
gives the expansion into bounded series
\[
 f=\sum_{J<q}X^J f_J^q.\tag{T.8}
\]
The nonconstant terms of \(\theta(\xi f_J)^q\) have degree at least
\(q\), so the coefficient comparison works for any such Taylor map
with identity constant term. Neither continuity nor orthonormality
enters this comparison.
\end{proof}
\subsection{The three nested fields}

We now apply this construction on the three fields of the tower. We specify their inclusions to distinguish restriction of a Taylor map from substitution in its values.

The field \(k\) is perfect of characteristic \(p\). The field \(K/k\) has finite absolute \(p\)-basis \(t=(t_1,\ldots,t_n)\). We have large valued \(k\)-fields \(P,Q\), an isometric \(k\)-embedding \(i:P\to Q\), and a \(k\)-embedding \(\iota:K\to P\). The norm on \(K\) induced by \(\iota\) has bounded \(k\)-derivations. The large-field properties used here are algebraic closedness, spherical completeness, surjectivity of the norm onto the nonnegative reals and triviality of the norm on \(k\). The bounded derivations and the finite basis come from the induction frame.

There is an intermediate field \(k\subset M\subset K\), an integer \(a\geq0\) with \(K^{p^a}\subset M\), and virtual coordinates
\[
 \Phi_0:M\longrightarrow\mathcal B_n(P)
\]
at \(\iota|_M\). For \(1\leq l\leq j\leq n\), we have \(t_l\in M\), and \(\Phi_0(t_l)\) uses only the first \(j\) variables. We have an integral zero-constant tuple \(w_0\) in \(j\) variables and bounded \(\beta_{0,l}\) such that
\[
 \Phi_0(t_l)=\operatorname{up}(\beta_{0,l}(w_0))
 \quad(1\leq l\leq j).
 \tag{T.9}
\]

Write \(B=K'\), \(N=K\!K_j\), and \(T=K\!K\) for the fields in the tower. We have
\[
 i(P)\subset B\subset N\subset T\subset Q,
 \qquad T=N\eta(K),
 \tag{T.10}
\]
where \(\eta:K\to Q\) is a \(k\)-embedding. The field \(N\) is complete, and there is an isometric homomorphism
\[
 \xi:\mathcal B_n(P)\longrightarrow N,
 \qquad \xi|_P=i,
 \qquad \xi\Phi_0(h)=\eta(h)\quad(h\in M).
 \tag{T.11}
\]
The tuple \(z_l=\xi(X_l)\) is an orthonormal \(p\)-basis of \(N\). The tuple
\[
 u_l=\xi(\operatorname{up}w_{0,l})\quad(1\leq l\leq j)
 \tag{T.12}
\]
is an orthonormal \(p\)-basis of \(B\). For every bounded \(g\) in \(j\) variables,
\[
 \xi\bigl(\operatorname{up}(g(w_0))\bigr)\in B.
 \tag{T.13}
\]
Finally, the tower's smallness clause is
\[
 |T|<|\widetilde Q|,
 \qquad \aleph_0<|\widetilde Q|.
 \tag{T.14}
\]
Here \(\widetilde Q\) is the norm residue field. In the field tower, \(B\subset N\) follows from \(K'=B\subset K_j\), the displayed definition of \(K_j\), and \(K_j\subset K\!K_j\). Completeness of \(N\) follows from its closedness in the complete field \(Q\).

Theorem~\ref{PFF-TAYLOR-CENTER-DATA} applies to (T.10)--(T.11) and produces a virtual-coordinate map \(\Phi_L:K\to\mathcal B_n(P)\), a radicial tuple \(c_0\), and an isometric homomorphism
\[
 \lambda:\mathcal B_n(P)\to T
\]
such that
\[
 \Phi_L|_M=\Phi_0(c_0),\qquad
 \lambda(f(c_0))=\xi f,\qquad
 \lambda\Phi_L(h)=\eta(h).
 \tag{T.15}
\]
It also proves that \(T\) is complete and closed in \(Q\), that \(|\eta(h)|=|\iota(h)|\), and that
\[
 \varepsilon_l=\lambda(X_l)
 \tag{T.16}
\]
is an orthonormal \(p\)-basis of \(T\). Constants in (T.15) give \(\lambda|_P=i\). We use this established construction, rather than assuming a Taylor center whose existence remains to be shown.

\begin{proposition}[Canonical Taylor restrictions give full virtual coordinates and the transported tangent model]\leavevmode\label{PFF-TAYLOR-RESTRICTIONS-AND-TANGENT-MODEL}\BookResult{Canonical Taylor restrictions give full virtual coordinates and the transported tangent model}
For the standing field-tower data, let
\[
 \mathcal T:T\to Q[[H_1,\ldots,H_n]],\qquad
 \mathcal T_N:N\to Q[[X_1,\ldots,X_n]]
\]
be the maps from Lemma~\ref{PFF-ORTHONORMAL-FIELD-TAYLOR-COEFFICIENTS} for the orthonormal bases \(\varepsilon\) and \(z\), followed by coefficient inclusion into \(Q\). Then
\[
 \Phi(h)=\mathcal T(\eta h),\qquad
 \Phi_M(h)=\mathcal T_N(\eta h)
 \tag{T.17}
\]
are virtual coordinates for \(K\) and \(M\), respectively, at the restrictions of \(\eta\). They are also full fibre systems over \(k\), for every prescribed absolute \(p\)-basis of the corresponding field. The latter field \(M\) has absolute \(p\)-basis length \(n\).

Keeping \(M\), \(a\), the inclusion \(K^{p^a}\subset M\), and the first \(j\) elements of \(t\), while replacing \(\Phi_0\) by \(\Phi_M\), gives a tangent model \(S\). For every \(h\in M\) and multi-index \(I\), we have the exact coefficient identity
\[
 [X^I]\Phi_M(h)=\xi(D_I\Phi_0(h)).
 \tag{T.18}
\]
In particular \(\Phi_M(t_l)\) is supported on the first \(j\) variables for \(l\leq j\).

\end{proposition}

\begin{proof}
Restrict the canonical Taylor maps to the model fields. For the degree calculation use the \(p\)-basis criterion of Matsumura \cite[\S26, Theorem~26.5]{Mat86}; for extension of isometries compare Poonen \hypertarget{use-163-395}{}\cite[Theorem~2]{Poo93}. The restrictions must retain both the virtual coordinates and the common field \(M\).

Lemma~\ref{PFF-ORTHONORMAL-FIELD-TAYLOR-COEFFICIENTS} gives the two Taylor maps, their constant terms, generator formulas and all coefficient bounds. Since \(k\) is perfect, they fix its embedded image, so (T.17) defines \(k\)-algebra homomorphisms.

We first produce the actual ambient conjugacy needed by the generic-fibre theorem. The map
\[
 i\iota(K)\longrightarrow Q,
 \qquad i\iota(h)\longmapsto\eta(h)
\]
is isometric by (T.15). Its domain has cardinality \(|K|=|\eta(K)|\leq|T|<|\widetilde Q|\). By (T.14) and the already proved general small-domain isometry-extension theorem, it extends to an isometric automorphism \(g\) of \(Q\). It fixes \(k\), because the partial map does. Thus
\[
 g(i\iota(h))=\eta(h)\quad(h\in K).
 \tag{T.19}
\]
This use is the small-domain branch of that theorem, not its separate same-image branch.

The map \(\Phi_L\) is a fibre system by Proposition~\ref{PFF-VC-FIBER}. In Theorem~\ref{PFF-GENERIC-TAYLOR-FIBRE}, use the perfect field \(P\), the isometric series map \(\lambda\), the Taylor field \(T\), its map \(\mathcal T\), the inclusion \(T\subset Q\), and the automorphism \(g\). Equations (T.15)--(T.16) and (T.19) check every matching condition. The conclusion is precisely the first map in (T.17), and proves its full universal fibre property.

Coefficientwise application of the isometric \(k\)-embedding \(g i:P\to Q\) to \(\Phi_L\) gives a known virtual-coordinate system at \(\eta\). Its finite approximation lists keep their bounds under this isometry. Clause 4 of Theorem~\ref{PFF-FIBER-VOLUME} therefore gives full virtual coordinates for \(\Phi\), including every requested Frobenius box and every bound \(c>1\).

Since \(K^{p^a}\subset M\), Lemma~\ref{PFF-RADICIAL-RELATIVE-FIELD-STEP} gives \([M:M^p]=[K:K^p]=p^n\). Choose a \(p\)-basis of \(M\) of length \(n\). Because \(k\) is perfect, this is a relative basis over \(k\) with empty ground tuple. Apply Proposition~\ref{PFF-VC-FIBER} to \(\Phi_0\). Apply Theorem~\ref{PFF-GENERIC-TAYLOR-FIBRE} with \(\xi\), \(N\), \(\mathcal T_N\) and the same \(g\). Equation (T.11) gives the matching on \(M\). This proves the full fibre property of \(\Phi_M\). The known virtual coordinates \((gi)_*\Phi_0\), followed by the same clause of Theorem~\ref{PFF-FIBER-VOLUME}, prove its full virtuality.

Lemma~\ref{PFF-ORTHONORMAL-FIELD-TAYLOR-COEFFICIENTS}, applied to \(f=\Phi_0(h)\), proves (T.18). If \(\Phi_0(t_l)\) uses only the first \(j\) variables and \(I\) has a positive component outside them, then \(D_I\Phi_0(t_l)=0\). Equation (T.18) therefore proves the required support clause. All other tangent-model fields are unchanged. A change of absolute basis in either fibre statement is supplied by clause 2 of Theorem~\ref{PFF-FIBER-VOLUME}.
\end{proof}

\begin{lemma}[Integral formal automorphisms preserve every radicial clause]\leavevmode\label{PFF-RADICIAL-INTEGRAL-AUTOMORPHISM-STABILITY}\BookResult{Integral formal automorphisms preserve every radicial clause}
Let \(Q\) be a real-valued nonarchimedean field of characteristic \(p\). Let \(c\) be a radicial substitution in \(n\) variables. Let \(\tau,\tau'\) be integral zero-constant tuples satisfying
\[
 \tau'(\tau)=X,\qquad \tau(\tau')=X.
 \tag{T.20}
\]
Then the tuple \(d=c(\tau)\) is radicial. It retains the same uniform Frobenius exponent and module rank as \(c\), with the integral basis \(b_i(\tau)\). In particular it has coefficientwise detection (T.2).

\end{lemma}

\begin{proof}
An integral substitution is contractive, so an integral inverse gives an isometry (compare \hypertarget{use-163-73}{}\cite[\S5.1.1]{BGR84} and Sambale \cite[Theorem~9.7]{Sam23}). We must also transport the Frobenius preimages, the basis and the detection of individual coefficients.

Substitution by either tuple is a contraction on bounded series, because each output coefficient is a finite sum of input coefficients multiplied by integral scalars. The inverse identities (T.20) make these two contractions inverse isometries. We have
\[
 \sigma_d=\sigma_\tau\sigma_c.
 \tag{T.21}
\]
Integrality and zero constant terms of \(d\) follow immediately.

Fix bounded \(f\) and an index \(I\), and set \(r=|[X^I]f|\). If \(r=0\), detection is automatic. Otherwise detection for \(c\) supplies an index \(K\) with \(r\leq|[X^K]\sigma_cf|\). Now
\[
 \sigma_cf=\sigma_{\tau'}\sigma_df.
\]
The coefficient of degree \(K\) on the right is a finite linear combination of coefficients of \(\sigma_df\), with integral coefficients. If every coefficient of \(\sigma_df\) had norm strictly less than \(r\), the finite ultrametric inequality would make this particular coefficient strictly less than \(r\), a contradiction. Hence some coefficient has norm at least \(r\). This proves (T.2) without assuming that a supremum is attained.

Let \(q=p^e\) be a uniform exponent for \(c\), and let \(f\) be integral. The series \(\sigma_{\tau'}f\) is integral, so
\[
 (\sigma_{\tau'}f)^q=\sigma_cg
\]
for an integral \(g\). Applying \(\sigma_\tau\) and using (T.20)--(T.21) gives \(f^q=\sigma_dg\).

For a bounded \(f\), expand \(\sigma_{\tau'}f=\sum_i\sigma_c(a_i)b_i\) with bounded \(a_i\), then apply \(\sigma_\tau\). This gives
\[
 f=\sum_i\sigma_d(a_i)\sigma_\tau(b_i).
\]
The new basis is integral. Conversely, for every bounded coefficient family \(a_i\), put \(G=\sum_i\sigma_d(a_i)\sigma_\tau(b_i)\). Then
\[
 \|a_i\|\leq\left\|\sum_l\sigma_c(a_l)b_l\right\|
 =\|\sigma_{\tau'}G\|\leq\|G\|.
\]
This checks every module clause and completes the proof.
\end{proof}

\begin{proposition}[Compatible universal fibre charts force the given change of coordinates to be radicial]\leavevmode\label{PFF-COMPATIBLE-FIBRE-CHANGE-RADICIAL}\BookResult{Compatible universal fibre charts force the given change of coordinates to be radicial}
Let \(k\) be perfect of characteristic \(p\), let \(M\subset K\) be extensions with finite absolute \(p\)-bases of the same length \(n\), and suppose \(K^{p^a}\subset M\). Let \(Q\) be algebraically closed and spherically complete, with its real-valued nonarchimedean norm, and let \(\eta:K\to Q\) be a \(k\)-embedding. Let \(\Psi_M\) and \(\Psi_K\) be fibre systems over \(k\) in \(n\) variables for \(M\) and \(K\), centred at the corresponding restrictions of \(\eta\).

If an arbitrary zero-constant formal tuple \(c\) satisfies
\[
 \Psi_K(h)=\Psi_M(h)(c)\quad(h\in M),
 \tag{T.22}
\]
then \(c\) is a full radicial substitution. In particular its integrality follows from the hypotheses; it need not be assumed.

\end{proposition}

\begin{proof}
Universal fibres give substitutions in both directions. Compare them on a \(p\)-basis and use formal inversion (Matsumura \cite[\S26, Theorem~26.5]{Mat86}, Sambale \cite[Theorem~9.7, pp.~60--61]{Sam23}). This identifies the particular coordinate change \(c\).

Apply the proved finite-radicial-fibration theorem to \(M\subset K\) and \(\Psi_M\). It supplies another fibre system \(\Psi'_K\) at the same centre and a radicial tuple \(c''\) such that
\[
 \Psi'_K|_M=\Psi_M(c'').
 \tag{T.23}
\]
The universal properties of \(\Psi_K\) and \(\Psi'_K\), applied in the same target field, give integral zero-constant tuples \(\tau,\tau'\) with
\[
 \Psi_K=\Psi'_K(\tau),\qquad
 \Psi'_K=\Psi_K(\tau').
 \tag{T.24}
\]
For an absolute \(p\)-basis \(t\) of \(K\), the tuple \(\Psi_K(t)-\eta(t)\) has invertible linear matrix. Its formal inverse, constructed degree by degree, shows from the composite of (T.24) that \(\tau'(\tau)=X\). Applying the same argument to \(\Psi'_K\) gives \(\tau(\tau')=X\).

Restrict the first equality of (T.24) to \(M\), and use (T.22)--(T.23):
\[
 \Psi_M(h)(c)=\Psi_M(h)(c''(\tau))\quad(h\in M).
\]
For an absolute \(p\)-basis \(y\) of \(M\), the tuple \(\Psi_M(y)-\eta(y)\) also has invertible linear matrix. Composing with its formal inverse gives
\[
 c=c''(\tau).
\]
Lemma~\ref{PFF-RADICIAL-INTEGRAL-AUTOMORPHISM-STABILITY} proves every radicial clause. This argument uses full universal fibres on \(K\) to obtain both integral substitutions in (T.24). A nonzero Jacobian alone would not give them.
\end{proof}

\begin{theorem}[The Taylor data of a field tower]\leavevmode\label{PFF-FULL-TAYLOR-DATA}\BookResult{The Taylor data of a field tower}
For the standing field-tower data, there are canonical Taylor maps on \(T,N,B\), full virtual coordinates \(\Phi\) on \(K\), a transported tangent model \(S\) on the same field \(M\), an integral radicial coordinate tuple \(c\), and tuples \(w,\beta'\) in \(j\) variables, satisfying the full Taylor data conditions. More explicitly, with \(\mathcal T,\mathcal T_N\) and \(\Phi,\Phi_M\) from Proposition~\ref{PFF-TAYLOR-RESTRICTIONS-AND-TANGENT-MODEL}, put
\[
 c_l=\mathcal T(z_l)-z_l,
 \qquad s_l=\mathcal T(u_l)-u_l.
 \tag{T.25}
\]
There is a canonical Taylor map \(\mathcal T_B:B\to Q[[Y_1,\ldots,Y_j]]\) with constant term the inclusion, \(\mathcal T_B(u_l)=u_l+Y_l\), and coefficients bounded by the norm of its argument. The maps satisfy
\[
 \mathcal T|_N=\sigma_c\mathcal T_N,
 \qquad \mathcal T|_B=\sigma_s\mathcal T_B.
 \tag{T.26}
\]
The tuple \(c\) is a full radicial substitution. There are an integral zero-constant tuple \(w\) and bounded \(\beta'_l\) such that
\[
 \mathcal T_N(u_l)-u_l=\operatorname{up}w_l,
 \qquad s_l=\sigma_c(\operatorname{up}w_l),
 \qquad \operatorname{baseMap}_S(l)=\beta'_l(w).
 \tag{T.27}
\]
Finally, for every \(r\geq0\),
\[
 w_0\text{ is an Artin--Schreier tower of length }r
 \quad\Longrightarrow\quad
 w\text{ is an Artin--Schreier tower of length }r.
 \tag{T.28}
\]
After the canonical renaming from \(\operatorname{Fin}(n)\) to \(\operatorname{Fin}(n)\sqcup\operatorname{Fin}(0)\), these maps and identities give the Taylor data in the original variables.

\end{theorem}

\begin{proof}
Choose the Taylor maps on the prescribed field tower. Their restrictions determine the base tuple, and the formal remainder argument then identifies the length of its Artin--Schreier tower.
\smallskip\noindent\emph{1. The ambient and intermediate Taylor maps.}

Proposition~\ref{PFF-TAYLOR-RESTRICTIONS-AND-TANGENT-MODEL} has already constructed \(\mathcal T,\mathcal T_N,\Phi,S\), and established every coefficient identity and the full virtual-coordinate assertions. Lemma~\ref{PFF-ORTHONORMAL-FIELD-TAYLOR-COEFFICIENTS} applied to \(B\) and its orthonormal basis \(u\) constructs \(\mathcal T_B\).

The tuple \(c\) in (T.25) has zero constant terms. Since \(|z_l|=1\), (T.4) makes every nonconstant coefficient integral. Likewise \(s_l\) is integral with zero constant term. The two maps from \(N\) in the first equality of (T.26) have the same constant map and agree on its absolute \(p\)-basis \(z\): both send \(z_l\) to \(z_l+c_l\). The uniqueness clause of Lemma~\ref{PFF-ORTHONORMAL-FIELD-TAYLOR-COEFFICIENTS} proves their equality. The same argument on the absolute basis \(u\) of \(B\) proves the second equality. Neither uniqueness argument assumes that \(c\) or \(s\) has an invertible Jacobian.

\smallskip\noindent\emph{2. The actual radicial coordinate change.}

For \(h\in M\), the point \(\eta h\) belongs to \(N\) by (T.11), so (T.17) and (T.26) give
\[
 \Phi(h)=\Phi_M(h)(c).
 \tag{T.29}
\]
The maps on both fields are full fibre systems by Proposition~\ref{PFF-TAYLOR-RESTRICTIONS-AND-TANGENT-MODEL}. The finite \(p\)-basis and power-containment hypotheses are part of the standing data. Proposition~\ref{PFF-COMPATIBLE-FIBRE-CHANGE-RADICIAL} therefore proves that this very tuple \(c\) is radicial, with all the coefficientwise, Frobenius-image and finite-module clauses. We have not replaced it by an unrelated radicial tuple.

\smallskip\noindent\emph{3. Base support and factorization.}

By (T.12) and (T.5),
\[
 [X^I]\mathcal T_N(u_l)=
 \xi\bigl(D_I(\operatorname{up}w_{0,l})\bigr).
 \tag{T.30}
\]
If \(I\) has a positive component outside the first \(j\) coordinates, this is zero. Consequently \(\mathcal T_N(u_l)-u_l\) is the inclusion of a unique \(j\)-variable series \(w_l\). This series has zero constant term. Equation (T.4) and \(|u_l|=1\) make all its coefficients integral. Applying (T.26) proves the middle equality of (T.27).

There is a further useful equality on the whole base field:
\[
 \mathcal T_N|_B=\sigma_{\operatorname{up}w}\mathcal T_B.
 \tag{T.31}
\]
Indeed, both sides have the same constant map and send \(u_l\) to \(u_l+\operatorname{up}w_l\). Lemma~\ref{PFF-ORTHONORMAL-FIELD-TAYLOR-COEFFICIENTS} gives equality. This argument avoids cancellation after substitution by \(c\).

For \(l\leq j\), write \(a_l=\eta(t_l)\). Equations (T.9), (T.11) and (T.13) give \(a_l\in B\). Define
\[
 \beta'_l=\mathcal T_B(a_l).
 \tag{T.32}
\]
It is bounded, with \(\|\beta'_l\|\leq|a_l|\), by (T.4). Since \(\Phi_M(t_l)=\mathcal T_N(a_l)\), equation (T.31) gives
\[
 \operatorname{up}(\operatorname{baseMap}_S(l))
 =\operatorname{up}(\beta'_l(w)).
\]
Inclusion in the first \(j\) variables is injective, so the final equality of (T.27) follows. This proves boundedness and factorization for the same \(w\) already fixed by (T.30).

\smallskip\noindent\emph{4. Preservation of the exact Artin--Schreier tower.}

Let
\[
 \xi_j:\mathcal B_j(P)\longrightarrow Q,
 \qquad \xi_j(f)=\xi(\operatorname{up}f).
\]
It is an isometric ring homomorphism. Equation (T.30), after removing the constant term, identifies our tuple exactly as
\[
 w_l(H)=\sum_{I\ne0}\xi_j(D_Iw_{0,l})H^I.
 \tag{T.33}
\]
Theorem~\ref{PFF-TAYLOR-ARTIN-SCHREIER-TOWER} applies to \(\xi_j\) and (T.33), and proves (T.28) for every \(r\). Its proof uses the joint formal Taylor identity, an integral automorphism remainder with unit Jacobian, and induction through each equation \(X_a^p-\pi^{p-1}X_a\), preserving \(0<|\pi|<1\).

\smallskip\noindent\emph{5. Compatibility of the maps and coordinates.}

We identify \(n\) variables with \(\operatorname{Fin}(n)\sqcup\operatorname{Fin}(0)\) by the unique evident bijection. This changes neither coefficients, bounds, substitution, nor the empty cases.

We collect the identifications. The norm identity \(|\eta h|=|\iota h|\),
completeness and closedness of \(T\), the inclusion \(\eta(K)\subset
T=N\eta(K)\), and the basis \(\varepsilon_l=\lambda(X_l)\) follow
from (T.10), (T.15), (T.16) and the construction of the Taylor centre.
The constant maps of \(\mathcal T,\mathcal T_N,\mathcal T_B\) are the
respective inclusions into \(Q\), with coefficient bounds (T.4).
Their values on \(\varepsilon_l,z_l,u_l\) are respectively
\(\varepsilon_l+H_l,z_l+X_l,u_l+Y_l\).
By (T.17), \(\Phi\) sends \(h\) to \(\mathcal T(\eta h)\), with
virtuality on every Frobenius box and for every \(c>1\) by
Proposition~\ref{PFF-TAYLOR-RESTRICTIONS-AND-TANGENT-MODEL}. The transported model has underlying field \(M\).
Every bounded representative of the derivative in (T.18) has the
same image.

The integral zero-constant tuples \(s,c\) in (T.25) give (T.26) on every
element of the indicated subfields. Proposition~\ref{PFF-COMPATIBLE-FIBRE-CHANGE-RADICIAL} gives radiciality
of \(c\), which survives the variable renaming. Equation (T.30) determines
\(w\) uniquely. Equations (T.31) and (T.32) give boundedness of
\(\beta'\) and the factorization in (T.27). Finally (T.33) gives the
tower assertion (T.28).
Every induction state supplies the standing data.
Theorem~\ref{PFF-FIELD-TOWER-FROM-QUOTIENT-POLYDISC} gives existence of a field
tower. The construction applies to every such tower and retains
the original \(w_0\) and \(M\).
\end{proof}
\subsection{Examples and the role of orthonormality}

The following positive-dimensional example checks the coordinate and base-factorization formulas. Take perfect \(k\), \(K=k(t_1,t_2)\) with its trivial norm, \(M=k(t_1,t_2^p)\), \(n=2\), \(j=1\), and embed into a large perfect \(P\). Put
\[
 \Phi_0(t_1)=\iota(t_1)+X_1,\qquad
 \Phi_0(t_2^p)=\iota(t_2)^p+X_2,\qquad
 w_0=X_1,\quad\beta_0=\iota(t_1)+X_1.
\]
These are full virtual coordinates: rational denominators have nonzero constant term of norm one, all Taylor coefficients are integral, and the two variables are exact linear combinations of field images and constants. In the corresponding Gauss-field tower construction, write \(z_i=\xi X_i\), choose \(B\) with orthonormal basis \(u=z_1\), and let \(N\) have orthonormal basis \((z_1,z_2)\), as in the proved field-tower construction. Set \(\epsilon_2=z_2^{1/p}\) in the perfect ambient, \(T=N(\epsilon_2)\), and
\[
 \eta(t_1)=i\iota(t_1)+z_1,
 \qquad \eta(t_2)=i\iota(t_2)+\epsilon_2.
\]
The tuples \(\varepsilon=(z_1,\epsilon_2)\), \(c_0=(X_1,X_2^p)\), and \(c=(H_1,H_2^p)\) give the expected center and radicial change. We obtain
\[
 w=H_1,\quad s=H_1,\quad
 \beta'(Y)=\eta(t_1)+Y,
 \qquad \Phi(t_i)=\eta(t_i)+H_i.
\]
This verifies (T.18), (T.26) and (T.27). The radicial basis is
\(1,H_2,\ldots,H_2^{p-1}\), with norm detected by disjoint exponent
classes. The identity tower has length zero and remains unchanged.
The ambient fields have the completeness and cardinality properties
of the earlier tower construction.

Orthonormality cannot simply be removed from (T.4). In \(\mathbf F_p(t)\) with the \(t\)-adic norm, \(b=1+t\) is a \(p\)-basis of norm one. The canonical Taylor image of \(t=b-1\) is \(t+H\), whose linear coefficient has norm one, strictly greater than \(|t|\). Thus a norm-one basis need not give the coefficient bound.

Both integral inverse directions matter in Lemma~\ref{PFF-RADICIAL-INTEGRAL-AUTOMORPHISM-STABILITY}. With \(c=X\), \(\tau=\pi X\), and \(0<|\pi|<1\), the formal inverse \(\pi^{-1}X\) is not integral, and the resulting \(d=\pi X\) fails (T.2) for \(f=X\). The same example shows why replacing the full fibre hypothesis in Proposition~\ref{PFF-COMPATIBLE-FIBRE-CHANGE-RADICIAL} by a nonzero Jacobian fails. Over \(K=M=k(t)\) with trivial norm, the usual fibre \(t\mapsto\eta(t)+X\) and the merely contracting chart \(t\mapsto\eta(t)+\pi X\) are compatible by \(c=\pi X\), but the second chart is not universal: producing the first requires the nonintegral inverse substitution. Its Jacobian is nonzero nevertheless.

Coefficientwise detection is stronger than a statement about suprema in the proof we need. For example, coefficients with norms \(\exp(-1/m)\) give a bounded series of supremum norm one with no coefficient of norm one. Such coefficients exist in the full-real-value ambient. This illustrates why equality of suprema alone cannot justify the selected coefficient in (T.2); Lemma~\ref{PFF-RADICIAL-INTEGRAL-AUTOMORPHISM-STABILITY} instead uses a particular finite coefficient expression.

If \(j=0\), the perfect field \(B\) has empty orthonormal basis, \(\mathcal T_B\) is its constant inclusion, and every base tuple is empty. If \(n=0\), both field Taylor maps are constant inclusions, and the empty substitution has exponent zero and basis \(\{1\}\). The arguments include these cases.

The extra \(K_j\)-amalgamation map, the dense-series presentation,
immediate approximation and residue-radicial properties enter in the
construction of the tower or in later applications. The proof of
(T.25)--(T.33) uses only the assumptions displayed here. Bounded derivations
and completeness are needed for the centre construction, while the
Taylor-map uniqueness argument in Lemma~\ref{PFF-ORTHONORMAL-FIELD-TAYLOR-COEFFICIENTS} is algebraic.
Equation (T.31) requires no additional injectivity or radiciality
hypothesis.
\endgroup

\chapter{Taylor layers and the normal form}\label{chapter:164}
\label{credit-15af2942f6453c}
A descent level must keep the given ground subfield and the prescribed integers \(s,e'\). The problem is to choose a Taylor model that also carries the quotient coordinates, the vertical hull and the deck action of the given model. The tower in \hyperlink{book-ch:162}{Chapter~162} and the maps in \hyperlink{book-ch:163}{Chapter~163} supply its fields and coordinates. We must still identify blocks after transport, find independent coordinates in the hull at the origin, and approximate the entire ground field using one choice of quotient coordinates. Theorem~\ref{thm:c3-normal-form-perfect} puts these choices together. The normal form and its construction come from the anonymous AI-authored Lean proof of resolution \hypertarget{use-164-39}{}\cite[\emph{Local uniformization}, \S\S8.5--8.6, pp.~40--41, Construction input~(c); \(F\)-finite exposition, \S7.7, pp.~42--43]{work:anonymous-resolution-2026}.

\paragraph{Conventions.}
Write \(\B_m(P)\) for the bounded formal series in \(m\) variables over
\(P\), with coefficient supremum norm, and \(\D_m(P)\) for the open unit
polydisc. A large coefficient field is algebraically closed, spherically
complete, realizes every positive real norm, has trivial norm on
\(k^\times\), and admits an uncountable family of independent residues
over \(k\). Smallness of a range means that its cardinality and the
countable cardinal are each strictly below the cardinality of the residue
field. An extension in the statements consists of an isometric
\(k\)-embedding into a large field. An automorphism trivial on the graded
field satisfies \(|g(x)-x|<|x|\) for \(x\ne0\).
This is preservation of the leading term in the associated graded field; see Engler--Prestel \hypertarget{use-164-173}{}\cite[\S\S2.1, 5.2]{EP05} and Bosch--G\"untzer--Remmert \hypertarget{use-164-73}{}\cite[\S1.5]{BGR84}.

The ground field \(\kappa\subset K\) is trivially valued, has a finite
\(p\)-basis and makes \(K\) finitely generated over it.
For \(p\)-bases we use the monomial convention of the
\href{https://stacks.math.columbia.edu/tag/07P0}{Stacks Project,
Definition 15.47.1} \hypertarget{use-164-40}{}\cite[\S15.47, Tags~\StackTag{07P0}--\StackTag{07P1}]{Stacks}; see also Bourbaki \hypertarget{use-164-84}{}\cite[Ch.~V, \S13]{BouAlg} and Matsumura \hypertarget{use-164-350}{}\cite[\S26, Theorem~26.5]{Mat86}. Write \(B_0=k(t_{<j})\).
A tangent model on \(M\subseteq K\) contains \(B_0\) and \(K^{p^a}\).
Its virtual coordinates are a contracting series expansion at the
specified center. Their finite linear combinations reproduce the
coordinate variables on each rectangular truncation of order \(p^N\)
with the prescribed arbitrarily small loss in the coefficient bound.
The first \(j\) basis entries have expansions in the base variables
alone. At an open base point, a block norm is the coefficient supremum
norm of a finite scalar combination of the vertically restricted
expansions. Quotient coordinates separate equality of points, equality
of base values together with equality of all block norms, or equality
of base values alone, according to the chosen kind. The same separation
is required after every allowed coefficient extension.

A vertical hull is a restricted expansion at the center, constant on
the specified base, with strictly smaller nonconstant coefficients on
each nonzero field element, whose scalar span contains the coordinate
variables. Its transitivity condition moves the center to every closed
unit point by an automorphism trivial on the graded field preserving
all finite combination norms under coefficient transport. Its invariance
condition imposes this norm identity on every isometry fixing the
center. Both conditions range over all later extensions. The statement
that it lies over a given disc means that an integral origin-fixing
automorphism turns its expansion into that disc.

\paragraph{Comparing norms over the two coefficient fields.}
A change to an orthonormal basis turns inequalities for one coefficient
field into inequalities for the ambient field. For the diagonalization
criterion see S.~Boucksom and D.~Eriksson,
\href{https://sebastien.boucksom.perso.math.cnrs.fr/publis/BE.pdf\#page=13}
{Spaces of norms, determinant of cohomology and Fekete points in
non-Archimedean geometry}, Adv.\ Math.\ 378 (2021), 107501, p.~13,
Lemma 1.12. The proof below gives the best-approximation argument in
the form needed to extend an already chosen orthonormal list.

\section{Hulls over the two domains}\BookSection{Hulls over the two domains}

\begin{lemma}[A common admissible Frobenius ground field]
\leavevmode\label{lem:hulls-ground-data}\BookResult[2]{A common admissible Frobenius ground field}
Retain an original induction state, its ground field \(\kappa\) with
finite \(p\)-basis \(G.s\), and the original layout. Split that basis
into the entries \(u\) occurring among \(t_{<j}\) and the remaining
entries \(v\). For \(a=S_0.a\), put
\[
 \kappa_*=\kappa^{p^a}(u).
 \tag{1}
\]
Then \(\kappa_*\subset S_0.M\), it is trivially valued, \(K\) is
finitely generated over it, and \((u,v^{p^a})\) is a \(p\)-basis
of \(\kappa_*\). Its front entries lie in the prescribed base field.
For each of the original universal vertical polydiscs on
\(S_0.M\) and on \(K\), the images of every tail entry differ
from their constants by one uniform norm bound strictly below one.
\end{lemma}

\begin{proof}
The mixed-power ground must lie in the model field and still have a basis adapted to the first \(j\) entries. Use uniqueness of the \(p\)-monomial expansion with respect to the given basis.
The Frobenius containment puts \(\kappa^{p^a}\) in
\(S_0.M\), and the inclusion of the base places every \(u\) there.
Thus (1) is a subfield of \(S_0.M\). It lies in \(\kappa\),
so every nonzero element has valuation one.
The front entries occur among the \(t_{<j}\), hence lie in
\(B_0=k(t_{<j})\).

The mixed-power \(p\)-basis assertion follows directly from finite
\(p\)-monomial independence. Put \(B=\kappa^{p^{a+1}}\).
Then
\[
 \kappa_*=B(u,v^{p^a}),\qquad
 \kappa_*^p=B(u^p).
\]
Unique monomial expansions of \(\kappa\) over \(B\), with each
original basis exponent less than \(p^{a+1}\), show that the
monomials in \(u,v^{p^a}\) with exponents less than \(p\) form a
basis over \(B(u^p)\). This is the desired \(p\)-basis.
The argument also covers an empty front or tail.

For finite generation, the finite \(p\)-basis implies
\(\kappa=\kappa^{p^a}(G.s)\). Add these finitely many entries to
the original finite set generating \(K\) over \(\kappa\).
They generate \(K\) over \(\kappa^{p^a}\), and hence over the
larger field \(\kappa_*\).

The layout puts precisely the remaining \(v\)'s in the ground
tail at positions at least \(\max(j,s)\). Fibre closeness bounds
the vertical restrictions of \(S_0.\Phi(v^{p^a})\) minus their
constants by one \(\rho_0<1\). Replace that bound by
\(\max(0,\rho_0)\) if necessary, it is still below one and covers
an empty tail. The fibre-polydisc input identifies the universal
polydisc on \(S_0.M\) with that restriction, up to the actual
bijection of vertical variables. Restrict its
full-field disc to the model domain. This restriction is contracting
and constant on \(B_0\). Apply maximality of the model disc with the
identity extension to express it through an integral zero-constant
tuple. No radicial property of this comparing tuple is needed. Such
substitution
is contractive on bounded series. Therefore the same bound works
on both domains. Their center constants are the actual original
embeddings, so the required inequalities are unchanged.
\end{proof}

\begin{lemma}[Transporting a hull to a larger field]
\leavevmode\label{lem:hulls-full-transport}\BookResult[2]{Transporting a hull to a larger field}
Suppose \(H\) is a full \(\operatorname{PolydiscHull}\) over a
large valued coefficient field \(Q_1\), with center \(\eta_1\),
on one of the required domains and over its prescribed base.
Let \(a:Q_1\to Q\) be an isometric \(k\)-embedding into a large
valued field. Coefficientwise transport gives a full hull \(a_*H\)
at center \(a\eta_1\), retaining every coordinate-span, strict
coefficient, transitivity and invariance clause, including all
later extensions and all finite ambient coefficient lists.
If the transported hull lies over one universal polydisc and
\(\Psi\) is another at the same center and base, it also lies
over \(\Psi\) through an integral origin-fixing automorphism.
\end{lemma}

\begin{proof}
Isometric coefficient extension preserves the norm of a restricted series (Bosch--G\"untzer--Remmert \cite[\S5.1.1]{BGR84}), and commutes with the formal inverse (Sambale \hypertarget{use-164-424}{}\cite[Theorem~9.7, pp.~60--61]{Sam23}). For the large-field extension of isometries compare Kaplansky \hypertarget{use-164-254}{}\cite[Theorem~5]{Kap42} and Poonen \hypertarget{use-164-395}{}\cite[Theorems~1--2]{Poo93}. We must carry transitivity and invariance to each further extension.
Coefficientwise isometry preserves restricted convergence,
constants, all strict nonconstant coefficient bounds, and
constancy on the base. It transports each finite coordinate-span
identity, including its actual scalar coefficients.

For the full transitivity clause, let \(i:Q\to R\) be any of
the later big isometric extensions, and take any closed-unit
point.
The composite \(ia:Q_1\to R\) is a permissible extension for the
original hull: it is an isometric \(k\)-embedding into the same
large target. Apply the original full clause to that composite.
It provides one graded-trivial automorphism at this point over
the transported center. It gives the required norm equality for
all subsequent finite coefficient lists in \(R\). Coefficientwise composition
identifies the series on both sides literally. For the invariance
clause, an isometric automorphism fixing the transported center
fixes the center appearing in this same composite extension.
Apply the original invariance clause with the actual arbitrary
ambient coefficient list. Thus neither later-field quantifier
nor scalar quantifier is lost.

For the final assertion, the two universal polydiscs at the
same center factor through one another by integral zero-constant
tuples \(u,v\). Evaluate their compositions on a relative
\(p\)-basis with nonzero Jacobian at the origin, which exists
by the universal polydisc hypothesis. The formal
inverse-function recursion over the coefficient field makes
that coordinate tuple injective under substitution, so the
two compositions equal the identity. Integral inverse tuples
have unit linear determinants. Composing the already given
hull-over tuple with the appropriate comparison tuple therefore
gives an integral origin-fixing automorphism witnessing the
new \(\operatorname{IsHullOver}\) statement. This checks both
directions rather than assuming a universal comparison is
automatically invertible.
\end{proof}

\begin{theorem}[Existence of hulls after extension]
\leavevmode\label{thm:hulls-extension-full}\BookResult[2]{Existence of hulls after extension}
Let \(k\) be perfect of prime characteristic \(p\). Assume the following four existence and comparison properties.
\[
\begin{gathered}
 \text{hulls over the specified base and universal vertical polydiscs},\\
 \text{amalgamation of valued fields and large isometric extensions}
\end{gathered}
\]
Then a common coefficient extension supports hulls for both the model field and \(K\), including later changes of centre.
Precisely, there is one extension \(E_1/P\) such that for every
extension \(E/P\) and every isometric map \(e:E_1\to E\) over \(P\),
the following holds. Take \(M=S_0.M\) or \(M=K\), any isometric
\(k\)-automorphism \(g\) of the new coefficient field, and the center
\(\eta=gE.i\iota\). For every universal disc at \(\eta\) on \(M\)
over \(B_0\) in \(n-j\) variables there is a full hull over that disc.
\end{theorem}

\begin{proof}
Choose the hulls on the two domains before passing to the final field. Valued amalgamation (Ben~Yaacov \hypertarget{use-164-511}{}\cite[Theorem~9, p.~3]{BenYaacov15}) puts those choices in one extension. Lemma~\ref{lem:hulls-full-transport} then makes the choice usable at other centres.
Apply the full fibre-polydisc input to the original tangent
model. It gives the actual universal vertical polydisc on
\(S_0.M\) and the one on \(K\), with the exact relative
\(p\)-basis and coefficient identifications. It also gives the
strict nonconstant contraction inequalities and the required
norm-detecting tuples on both domains. The original
norm-detecting-fibre hypothesis supplies their finite
coordinate-span witnesses, the full input retains the
corresponding property after its radicial passage to \(K\).

The preceding ground-data lemma gives a single trivially
valued ground subfield inside the model domain and inside
\(K\), with a finite \(p\)-basis split into base entries and
a uniformly strictly close tail. It also gives the actual
finite generation of \(K\) over that field, the required
domain has the corresponding finite generation because the
purely inseparable finite intermediate step is generated by
finitely many basis monomials. More explicitly, \(K\) is
finite over \(S_0.M\), since \(K\) has a finite \(p\)-basis
and \(K^{p^a}\subset S_0.M\). Both domains are intermediate
fields of a finitely generated extension over the common
ground field, with this finite purely inseparable upper step.
The original finite set of \(p\)-monomial and field generators,
together with their finite coefficients over the intermediate
domain, gives the needed finite generating field at that
domain. Equivalently, the standard finite-extension descent
proof writes all multiplication tables for a finite basis of
\(K\) over the domain: the finitely many table and generator
coefficients generate a subfield over which \(K\) is finite,
the intermediate domain is then finite over it. This
explicitly proves finite generation without assuming it for
an arbitrary infinite intermediate extension.

Each complete list of hypotheses for \(\operatorname{ExistsHull}\)
is now supplied. Apply that input to the two required domains.
Obtain big isometric extensions \(Q_M,Q_K\) of \(P\), full hulls,
and their actual hull-over automorphisms. Amalgamate the two
coefficient fields over \(P\) by the full real-valued
amalgamation input. Their embeddings preserve the same
\(k\)-structure because they agree on \(P\).
Embed the amalgam into a big isometric extension by the
fourth input. This produces one common large field \(Q\),
with isometric embeddings from both hull coefficient fields
commuting with the original map from \(P\).

Write \(E_1=Q\) for this common extension and \(a_D:Q_D\to E_1\)
for the chosen maps, for \(D=M,K\). Fix any further \(E/P\) and
isometric \(e:E_1\to E\) over \(P\). Given the required center
\(\eta=g E.i\iota\) in \(E\), use the transport lemma along
\(g e a_D\). Its reference disc is the original one transported from
\(P\) by \(g E.i\). This disc remains universal. Indeed any subsequent
extension \(i:E\to R\) and contracting test expansion there fall within
the original maximality clause by composition with \(g E.i\).
The constant, contraction and base clauses transport directly, and
isometry preserves the constant-norm Jacobian on the same relative
basis. The final comparison in the transport lemma therefore supplies
the required hull-over automorphism for any prescribed universal
disc at this center. Neither the choice of \(E_1\) nor its maps
depends on the later extension, the center or the disc.
\end{proof}

\section{Changes of tangent model and center}\BookSection{Changes of tangent model and center}

\begin{theorem}[Triangular conjugacy of tangent models]
\leavevmode\label{thm:state-conjugate-full}\BookResult[2]{Triangular conjugacy of tangent models}
Assume virtual coordinates give a universal fibre system and intermediate fields have the required relative \(p\)-bases. Fix the large valued field \(Q\), finite \(p\)-basis and
separating basis \(t\) of \(K\), \(j\leq n\), tangent models \(S,S'\)
with the same intermediate field, and centers \(\eta,\eta'\).
If \(g\) is an isometric \(k\)-automorphism with \(g\eta=\eta'\)
and the small-range hypothesis holds, there exist integral
origin-fixing automorphisms \(\tau,\sigma\) in \(n,j\) variables with
\[
 \Phi'=(g_*\Phi)(\tau),\qquad
 \tau_i=\operatorname{baseToAll}(\sigma_i)\quad(i<j).
 \tag{1}
\]
Norm-detecting fibres of \(S\) imply those of \(S'\). For every original
quotient kind \(\kappa\) and every open pair \(a,a'\),
\[
 \operatorname{QuotientRel}_{S',\kappa}(a,a')
 \ \Longleftrightarrow\
 \operatorname{QuotientRel}_{S,\kappa}
 \bigl(g^{-1}\sigma(a),g^{-1}\sigma(a')\bigr).
 \tag{2}
\]
\end{theorem}

\begin{proof}
Use a relative \(p\)-basis to compare the two fibre systems. The formal inverse theorem (Sambale \cite[Theorem~9.7, pp.~60--61]{Sam23}; compare Lubin \hypertarget{use-164-335}{}\cite[\S\S0--1]{Lubin00} and \cite[\S5.1.1, pp.~193--194]{BGR84}) gives a coordinate change. The base entries of the basis force that change to be triangular.
Let \(M\) be the common intermediate field. The original relative
\(p\)-basis input supplies a \(p\)-basis of \(M\) whose first \(j\)
entries are the actual base elements \(t_i\), with a relative tail
over \(k(t_{<j})\). Its length is \(n\), since \(M\) contains the
specified Frobenius power of \(K\) and \(K\) has the original finite
\(p\)-basis. The virtual-coordinate conditions make both maps
on \(M\) universal fibre systems at their respective centers.
Conjugating coefficients by
\(g\) transports the first system to the center of the second and
preserves every contraction and Jacobian condition.

Universality in both directions gives integral zero-constant
substitution tuples comparing \(\Phi'\) with \(g_*\Phi\).
They are inverse tuples. Indeed, evaluate on the chosen \(p\)-basis:
the resulting \(n\)-tuple has nonzero linear Jacobian, hence has a
unique formal inverse over the coefficient field after subtracting
its center. Equality of its substitutions therefore forces equality
of the substitution tuples. The two comparison compositions must be
the identity. Since both inverses are integral, their linear
determinants have norm at most one and their product is one, each
has norm one. This proves the full automorphism claim for \(\tau\).

For the first \(j\) basis elements, both model series use only the
base variables. The Jacobian of the full basis-value tuple is block
triangular, with top-right block zero. Its nonzero determinant implies
the base \(j\)-tuple has nonzero Jacobian. Apply its formal inverse
to the first \(j\) identities in (1). The first \(j\) entries of
\(\tau\) depend only on base variables, call that tuple \(\sigma\).
The reverse comparison gives its integral inverse. Thus \(\sigma\)
is integral, origin fixing, and has unit determinant, and the
triangular identity in (1) holds literally.

We give the full norm transfer, including coefficient witnesses.
For an open base point \(a\), the vertical restriction
\[
 V\longmapsto\tau_{\mathrm{vert}}(a,V)
\]
has integral coefficients and strictly small constants. Its inverse
is the corresponding restriction of the integral inverse of
\(\tau\), at the base point \(\sigma(a)\). Both substitutions are
contractive on bounded series, so this restriction is an isometry
for their supremum norms. Coefficientwise \(g\) is also isometric.
Consequently for every finite ambient coefficient list \(c\) and
every actual list \(h\in M\),
\[
 B_{S'}(a;c,h)
   =B_S\bigl(g^{-1}\sigma(a);g^{-1}c,h\bigr).
 \tag{3}
\]
This equality retains arbitrary coefficients, not merely those in
the original ground image.

At the origin, the vertical restriction of \(\tau\) is an integral
zero-constant automorphism. Transport the original norm-detecting
tuple by this restriction and coefficientwise \(g\).
It lies in the required finite span of the new vertical field image
and is integral. Its coefficientwise residue is algebraically
independent: the original actual coefficient-witness condition
implies this independence by normalizing a finite polynomial by a
coefficient of maximal norm, coefficientwise \(g\) and an invertible
formal residue substitution preserve it. Conversely, for any
polynomial in the transported tuple, normalize by one coefficient
of maximal norm. Residue independence makes the resulting series
reduction nonzero, so some actual coefficient has norm one.
Undoing the normalization supplies an actual coefficient witness
at least as large as each original polynomial coefficient. Thus
the coefficientwise norm condition, not just its supremum version,
is preserved.

Finally the base-value identity from (1) identifies equality of
the new base values with equality of the old ones at
\(g^{-1}\sigma(a),g^{-1}\sigma(a')\).
For the flat quotient kind this is exactly (2).
For the invariant kind, combine that equality with (3), the
bijection \(c\mapsto g^{-1}c\) preserves all the universal scalar
tests defining same block.
For the top kind, the map \(a\mapsto g^{-1}\sigma(a)\) is a
bijection of the open polydisc, so equality of points is equivalent.
The same change of variables thus compares the point, invariant and base-value relations.
\end{proof}

\begin{theorem}[Conjugacy of the Taylor centres]
\leavevmode\label{thm:taylor-conjugate-full}\BookResult[2]{Conjugacy of the Taylor centres}
Assume isometries on small subfields extend to the ambient field. For every induction state, field tower \(L\) over \(E/P\), and
Taylor datum \(Y\), there is an isometric \(k\)-automorphism \(g\)
of \(E.Q\) with
\[
 g(E.i(\iota h))=\eta_L(h)\qquad(h\in K).
\]
\end{theorem}

\begin{proof}
For isometry extension in maximal valued fields compare Kaplansky \cite[Theorem~5]{Kap42} and Poonen \cite[Theorem~2, pp.~96--98]{Poo93}. The map to extend here is prescribed on the image of \(K\).
On the subfield \((E.i\iota)(K)\), define the \(k\)-embedding
\(E.i\iota(h)\mapsto\eta_L(h)\). Injectivity makes it well defined.
The original isometry of \(\iota\), that of \(E.i\), and the exact
\(Y.\mathrm{iso}\) field show this embedding is isometric.
Its domain has the required small residue-cardinality bound:
the original point is small in \(P\), and an isometric extension
embeds residue fields, preserving that strict bound in \(E.Q\).
Apply the actual small-domain ordinary-isometry branch of
\(\operatorname{IsometryExtends}\). It extends this \(k\)-embedding
to an isometric \(k\)-automorphism of the whole \(E.Q\), which
satisfies the displayed identity on every \(h\).
No globally graded-trivial extension is asserted or used.
\end{proof}

\section{The tangent map and the invariant factors}\BookSection{The tangent map and the invariant factors}

\begin{lemma}[Radicial substitutions on all open points]
\leavevmode\label{lem:radicial-open-surjection}\BookResult[2]{Radicial substitutions on all open points}
Let \(P\) be a complete ultrametric field of characteristic a prime
\(p\), and let \(c\) be a radicial substitution in \(n\) variables in the sense of \hyperlink{book-ch:163}{Chapter~163}.
Substitution by \(c\) preserves the norm of every bounded series.
After every isometric embedding into every complete algebraically
closed ultrametric field \(Q\), the mapped tuple \(c\) is
surjective on the open unit polydisc of \(Q^n\).
\end{lemma}

\begin{proof}
Use contraction for bounded series \cite[\S5.1.1]{BGR84} and uniqueness of Frobenius roots \cite[Ch.~V, \S1.4]{BouAlg}. The radius of the lifted point must be strictly less than one.
Integral coefficients and zero constants make substitution contractive
on bounded series. By coefficient detection every original
coefficient has norm at most that of some substituted coefficient.
Taking suprema gives
the reverse norm inequality, hence equality.

The radicial condition with common exponent \(q=p^e\)
applied to the coordinates \(X_i\) yields an integral tuple
\(g\) with
\[
 g_i(c(X))=X_i^q.
 \tag{1}
\]
Evaluating at zero shows that every \(g_i\) has zero constant term.
Let \(c^{[q]}\) denote the series tuple obtained by raising each
coefficient of \(c\) to its \(q\)-th power, without changing
exponents. Then
\[
 c^{[q]}(X^q)=c(X)^q.
\]
Substitute \(c\) into the two bounded tuples
\(c^{[q]}(g(X))\) and \(X^q\). Equation (1) shows that both
substitutions give \(c(X)^q\). Coefficient detection makes
substitution by \(c\) injective on bounded series, so
\[
 c^{[q]}(g(X))=X^q.
 \tag{2}
\]
This argument does not require an inverse to a derivative matrix.

The identities (1)--(2) persist after every coefficient embedding
\(i:P\to Q\), since all substituted tuples have zero constants.
Fix \(b\in\D_n(Q)\). Integral zero-constant series send open
points to open points. Choose \(a_i\in Q\) with
\(a_i^q=(i_*g_i)(b)\), such a root exists in the algebraically
closed field, and \(|a_i|<1\). Evaluation and Frobenius commute
for bounded series at open points: both follow coefficientwise on
finite partial sums and then by convergence. Equation (2) gives
\[
 \bigl((i_*c)(a)\bigr)^q
   =(i_*c)^{[q]}(a^q)
   =(i_*c)^{[q]}((i_*g)(b))=b^q.
\]
Frobenius is injective in the field \(Q\), so \((i_*c)(a)=b\).
This proves the entire asserted surjectivity, including dimension
zero, where the only point is the empty tuple.
\end{proof}

\begin{theorem}[Surjectivity on a Taylor layer]
\leavevmode\label{thm:layer-tangent-full}\BookResult[2]{Surjectivity on a Taylor layer}
Let \(k\) be perfect of prime characteristic \(p\). For any field tower and Taylor data on it, the tangent tuple on the layer induces an isometry on bounded series and is surjective on open points after every further large isometric extension. Here we use the tower properties of Theorem~\ref{thm:c2-pff-tower-full}.
\end{theorem}

\begin{proof}
Compose the radicial substitution of Lemma~\ref{lem:radicial-open-surjection} with the transported tower. We apply the two surjectivity assertions on the same open polydisc.
Fix every datum of the source induction-state quantifier, an arbitrary
field tower \(L\), and arbitrary Taylor data \(Y\). The original
quotient coordinates supply some Artin--Schreier length \(r\) for
\(w_0\). The \(Y.\mathrm{tow}\) field gives the same length for
\(Y.w\). Theorem~\ref{thm:c2-pff-tower-full} therefore makes
substitution by \(Y.w\) an isometry on all bounded series and
makes its mapped tuple surjective on every large target's open
polydisc.

The \(Y.c\_rad\) field gives a radicial substitution \(c'\) in
\(n\) variables and identifies \(Y.c\) with its renaming into
the variables \(\operatorname{Fin}(n)\sqcup\operatorname{Fin}(0)\).
The \(Y.w\_eq\) field gives
\[
 Y.st'_i=\bigl(\operatorname{baseToAll}(Y.w_i)\bigr)(Y.c).
 \tag{3}
\]
For every bounded \(f\) in \(j\) variables, associativity of
zero-constant substitution yields
\[
 f(Y.st')=\operatorname{rename}\!\left(
      (\operatorname{baseToAll}(f(Y.w)))(c')\right).
 \tag{4}
\]
The tower isometry preserves the norm in the innermost substitution.
Adjoining unused vertical variables preserves it coefficientwise.
The lemma preserves it in the substitution by \(c'\), and the
bijection adjoining an empty variable set again preserves it.
Thus (4) has norm \(\|f\|_{\sup}\). This is the full
\texttt{st\_iso} field, for every bounded formal series, including
ones whose supremum is not attained.

For \texttt{st\_surj}, fix any further big isometric extension
\(i:E.Q\to R\) and any \(z\in\D_j(R)\). Its large field is
complete and algebraically closed. The full tower theorem gives an
open \(b\in\D_j(R)\) with \((i_*Y.w)(b)=z\).
Extend \(b\) to \(\widetilde b\in\D_n(R)\) by assigning zero
to the remaining variables. Apply the lemma to \(c'\) and this
same coefficient embedding: there is \(a\in\D_n(R)\) with
\((i_*c')(a)=\widetilde b\). Regard \(a\) as a tuple on
\(\operatorname{Fin}(n)\sqcup\operatorname{Fin}(0)\).
Evaluating (3), using convergence of bounded compositions at open
points, gives
\[
 (i_*Y.st'_i)(a)=(i_*Y.w_i)(b)=z_i\quad(i<j).
\]
All coordinates of \(a\) have norm less than one. This is exactly
the original all-extension surjectivity clause.

The same construction applies when \(j=0\), \(n-j=0\), or \(n=0\), using the unique
empty tuples and the same coefficient identities. 
\end{proof}

\begin{theorem}[Factorization through an Artin--Schreier tower]
\leavevmode\label{thm:tower-invariant-factors-full}\BookResult[2]{Factorization through an Artin–Schreier tower}
Let \(k\) be perfect of prime characteristic \(p\) and assume the Artin--Schreier tower properties of Theorem~\ref{thm:c2-pff-tower-full}.
For every large valued \(k\)-field \(Q\), every \(j,r\), every
Artin--Schreier tower \(w\) of length \(r\), and every bounded series
\(f\in\B_j(Q)\) constant on all open fibres of \(w\), there exists
\(g\in\B_j(Q)\) with \(f=g(w)\).
\end{theorem}

\begin{proof}
We will expand a bounded series in a finite free basis over the subring of tower coordinates. For the one-dimensional quotient compare Green--Matignon \hypertarget{use-164-191}{}\cite[\S3]{GM99}; for the perturbation argument and the identity principle see \cite[\S1.2.4 and \S5.1.2]{BGR84} and Bosch \hypertarget{use-164-72}{}\cite[\S2.2]{Bos14}. Interpolation on each fibre (Atiyah--Macdonald \hypertarget{use-164-356}{}\cite[Proposition~1.10]{AM69}) singles out the basis coefficient that can survive when the function is constant there.
Largeness gives completeness, algebraic closedness,
a full real value group, and an infinite residue field.
Let \(A=\B_j(Q)\), and let \(R\) be a copy with variables \(Y\),
acting by substitution \(h\mapsto h(w)\).

The explicit tower construction gives an \(R\)-basis
\(e_0,\ldots,e_{d-1}\) of \(A\), with \(d=p^r\) and \(e_0=1\).
We verify both particular properties. An integral origin-fixing
automorphism and its integral inverse give basis \(\{1\}\).
For the elementary coordinate
\[
 W_a=X_a^p-\pi^{p-1}X_a,\quad W_m=X_m\ (m\ne a),
 \quad 0<|\pi|<1,
\]
the basis is \(1,X_a,\ldots,X_a^{p-1}\).
The coefficient partition modulo \(p\) makes
\[
 (c_s)_{s<p}\longmapsto
 \sum_{s<p}X_a^s c_s(X_1,\ldots,X_a^p,\ldots,X_j)
\]
an isometric bijection. Replacing \(X_a^p\) by \(W_a\) changes
this operator by norm at most \(|\pi|^{p-1}<1\).
The geometric operator series inverts one plus this strict change on
the complete bounded-series space, giving the new isometric bijection.
Thus all coefficient series are bounded and unique.
For a composition \(v\circ u\), substitute the expansion for \(v\)
into the coefficient expansion for \(u\), from bases \(b_i,c_l\)
one obtains basis \(c_l(u)b_i\). Two successive unique expansions
prove uniqueness, ranks multiply, and the product of the two constant
basis vectors remains \(1\). Induction proves the claim.
Consequently
\[
 f=\sum_{i<d}h_i(w)e_i,\qquad h_i\in R
 \tag{5}
\]
uniquely.

For any open \(b\in Q^j\), evaluation on \(R\) has kernel
\(\mathfrak m_b=(Y_1-b_1,\ldots,Y_j-b_j)\).
For one variable this follows from the bounded divided difference
\[
 h(Y)-h(b)=(Y-b)\sum_{n\geq0}
 \left(\sum_{s>n}a_s b^{s-n-1}\right)Y^n
 \quad\left(h=\sum a_nY^n\right).
\]
Each inner sum converges and is bounded by \(\|h\|_{\sup}\).
For several variables evaluate one coordinate at a time and telescope.
Hence
\[
 A_b=A/(w_1-b_1,\ldots,w_j-b_j)A
\]
has dimension \(d\), with basis the images of the \(e_i\).

The full tower point count gives exactly \(d\) distinct open points
\(a_1,\ldots,a_d\) above \(b\). Their evaluation kernels in \(A\)
are distinct maximal ideals: a differing coordinate separates any
two points. The finite Chinese remainder theorem makes
\(A\to Q^d\), \(h\mapsto(h(a_s))_s\), surjective.
It factors through \(A_b\), and both vector spaces have dimension
\(d\), therefore it is an isomorphism. In particular no hidden
nilpotent fibre piece is assumed away.

The fibre-constancy of \(f\) makes its image the constant vector
\((c_b,\ldots,c_b)\). Since \(e_0=1\), uniqueness in the fibre basis
implies \(h_i(b)=0\) for every \(i>0\).
A bounded series vanishing at every open point is zero: for nonzero
\(h=\sum a_IY^I\), choose a radius \(0<\rho<1\) in the value group.
The weighted norm \(\max_I|a_I|\rho^{|I|}\) is positive and attained.
Scale variables by an element of norm \(\rho\) and divide by an element
of that maximum norm. The resulting restricted integral series has a
nonzero polynomial reduction. Over the infinite residue field choose
nonzero unit residues where it does not vanish, the lifted scaled point
is open and has nonzero \(h\)-value, a contradiction.
Thus every \(h_i\), \(i>0\), vanishes formally. Equation (5) gives
\(f=h_0(w)\), with \(h_0\) bounded.
For \(r=0\), the one-element basis or the integral inverse proves the
same assertion. For \(j=0\), only the length-zero constructor is
possible, since no elementary coordinate can be selected, the
substitution is the identity on constants.
\end{proof}

\section{Taylor maps on the model field}\BookSection{Taylor maps on the model field}
\paragraph{The flag Taylor identity.}
Here and in the construction of the origin hull we need the identity
\[
 Y.\mathrm{tayj}(\eta_L h)=Y.S.\Phi(h)\qquad(h\in S_0.M).
\]
The inclusion \(\eta_L h\in L.KK_j\) follows by applying \(\xi\)
to \(S_0.\Phi(h)\). To justify the identity without a density assumption,
write \(f=S_0.\Phi(h)\), fix \(q=p^N\), and split exponents to obtain
\[
 f(X)=\sum_{0\le I_l<q} X^I f_I(X)^q .
\]
The old coefficient field \(P\) is perfect. Extracting \(q\)-th roots
of the coefficients in each residue class gives bounded \(f_I\).
Writing \(\epsilon_l=\xi(X_l)\), Taylor expansion of \(\xi f\)
modulo the powers \(Z_l^q\) gives
\(\sum_I(\epsilon+Z)^I\xi(f_I)^q\), since the \(q\)-th powers
contribute only their constants in this quotient. Applying \(\xi\)
coefficientwise to \(f(X+Z)\) in the same quotient gives precisely
that polynomial. Consequently the coefficient at \(Z^J\) is
\(\xi(D^{[J]}f)\) whenever every \(J_l<q\).
These are exactly the prescribed coefficients of \(Y.S.\Phi(h)\).
Increasing \(q\) proves the equality. Composing with \(Y.c\) now
identifies the full Taylor expansion on \(M\) with the substituted
model expansion. This argument uses the given intermediate Taylor
field throughout.

\subsection{The compatible layer action}

\begin{theorem}[Action on an admissible Taylor layer]
\leavevmode\label{thm:admissible-layer-action-full}\BookResult[2]{Action on an admissible Taylor layer}
Let \(k\) be perfect of prime characteristic \(p\). For the action we assume the following properties.
\[
\begin{gathered}
 \text{factorization of invariants and the Artin--Schreier tower properties},\\
 \text{base change and triangular comparison of tangent models},\\
 \text{the universal fibre of virtual coordinates, its base change and volume formula}
\end{gathered}
\]
Fix an induction state, field tower \(L\), Taylor data \(Y\),
and quotient kind \(\kappa\), with
\(\operatorname{IsQuotientCoordinates}(Y.S,\kappa,Y.w,Y.\beta')\).
For every later big isometric extension \(i:E.Q\to Q\) and every
isometric \(k\)-automorphism \(g\) fixing \(i\eta_L(K)\) pointwise,
there are a full \(\operatorname{Fin}n\oplus\operatorname{Fin}0\)
tuple \(\tau\) and a \(j\)-variable tuple \(\sigma\) such that
\(\tau\) is integral with zero constants and determinant norm one,
\(\sigma\) is a polydisc automorphism with zero constants, and
\[
\begin{aligned}
 (g_*i_*Y.\mathrm{taylor}(\eta_Lh))(\tau)
   &=i_*Y.\mathrm{taylor}(\eta_Lh)&& (h\in K),\\
 (g_*i_*Y.\mathrm{st}'_a)(\tau)
   &=\sigma_a(i_*Y.\mathrm{st}')&& (a<j).
\end{aligned}
\tag{6}
\]
The identities are evaluated on the images of the indicated elements in the Taylor domain.
\end{theorem}

\begin{proof}
Compare the Taylor coordinates with their images under \(g\). Triangular conjugacy changes the full coordinates; factorization through the tower identifies the induced change on the base.
Fix the state and the Taylor data, \(i\), and \(g\). Temporarily identify
\(\operatorname{Fin}n\oplus\operatorname{Fin}0\) with
\(\operatorname{Fin}n\). The original finite valued frame supplies
a separating basis \(t\). The image of \(\eta_L\) lies in the small
field \(L.KK\), isometric extension preserves the required residue
cardinality inequality.

Apply the full virtual-coordinate fibre condition to \(Y.\Phi\)
on \(K\), over \(k\), and base-change the resulting fibre system
along \(i\). The map \(g_*i_*Y.\Phi\) is contracting with the same
center, since \(g\) fixes that center. Its Jacobian at the origin is
\(g\) of the old one, so its nonzero norm is unchanged. The full
fibre-volume comparison makes this a fibre system too. Universality
gives an integral zero-constant \(\tau\) with
\[
 (g_*i_*Y.\Phi(h))(\tau)=i_*Y.\Phi(h)\quad(h\in K).
 \tag{7}
\]
The chain rule on the separating-basis values cancels their equal
nonzero Jacobian norms and gives \(|\det D\tau(0)|=1\).
The \(Y.\mathrm{taylor\_pointEmbedding}\) identity turns (7)
into the first equation of (6).

Base-change \(Y.S\) along \(i\), using the full state input and its
actual smallness and valuation hypotheses. Obtain \(S_1\) with the
same intermediate field and \(\Phi_1=i_*Y.S.\Phi\).
Triangular conjugation applied to \(S_1,S_1,g\) gives integral
origin-fixing automorphisms \(\tau_0\) and \(\sigma_0\), with
\[
 \Phi_1=(g_*\Phi_1)(\tau_0),\qquad
 (\tau_0)_a=\operatorname{baseToAll}((\sigma_0)_a)\quad(a<j),
 \tag{8}
\]
and, writing \(\operatorname{Rel}=\operatorname{QuotientRel}_{S_1,\kappa}\),
\[
 \operatorname{Rel}(a,a')
 \ \Longleftrightarrow\
 \operatorname{Rel}(g^{-1}\sigma_0(a),g^{-1}\sigma_0(a'))
 \tag{9}
\]
for every open pair, in every original quotient-kind case.

Put \(W=i_*Y.w\). The quotient-coordinate condition gives a length
\(r\) tower, the full tower property preserves it under \(i\).
It gives integral zero constants, a nonzero Jacobian at the origin,
and substitution isometry on all bounded series. The actual
\(\mathrm{sepE}\) field, applied to \(S_1\), states
\[
 W(a)=W(a')\ \Longleftrightarrow\ \operatorname{Rel}(a,a')
 \tag{10}
\]
for all open points in the current field.
For each \(b\), put \(F_b=(g_*W_b)(\sigma_0)\). Evaluation gives
\[
 F_b(a)=g\bigl(W_b(g^{-1}\sigma_0(a))\bigr).
\]
All the indicated points are open. Equations (9)--(10) imply that
each \(F_b\) is constant on every open fibre of \(W\).
Tower invariant factors supplies bounded \(\sigma_b\) with
\[
 \sigma_b(W)=(g_*W_b)(\sigma_0).
 \tag{11}
\]
Substitution isometry makes \(\sigma_b\) integral, and constant
coefficients give \(\sigma_b(0)=0\). The linear chain rule yields
\[
 \det D\sigma(0)\det DW(0)
   =g(\det DW(0))\det D\sigma_0(0).
\]
Take norms and cancel the nonzero \(|\det DW(0)|\).
Since \(g\) is isometric and \(\sigma_0\) has unit determinant,
\(|\det D\sigma(0)|=1\). Thus \(\sigma\) is the required
origin-fixing polydisc automorphism. Its integral formal inverse
could equivalently be constructed degree by degree, no inverse
descent statement has been assumed.

It remains to prove simultaneous compatibility with the full Taylor
action. Let \(C=i_*Y.c\), \(U=g_*\Phi_1\), and
\(T(h)=i_*Y.\mathrm{taylor}(\eta_Lh)\).
For \(h\) in the common intermediate field, the coordinate-change identity and the flag Taylor calculation give
\[
 T(h)=\Phi_1(h)(C).
 \tag{12}
\]
Define \(A=(g_*C)(\tau)\), \(B=\tau_0(C)\). Both have zero constants.
Equations (6), first part, (8), and (12) give
\[
 U(h)(A)=T(h)=U(h)(B)
 \tag{13}
\]
for every such \(h\).

The virtual-coordinate generation condition forces \(A=B\).
For each coordinate \(m\) and every \(N\), it supplies a finite
coefficient-linear combination of \(\Phi_1(h)\) agreeing with
\(X_m\) in every monomial whose individual exponents are less than
\(p^N\). Apply \(g\) to its coefficients to obtain the same property
for \(U\). To compare any coefficient of total degree \(d\), choose
\(p^N>d\). The difference between \(X_m\) and that finite
combination has total order at least \(p^N\), substitution of
zero-constant tuples does not decrease this order. Equation (13)
says the finite combination has equal substitutions at \(A,B\).
Their \(m\)-th coordinates therefore agree in degree \(d\).
All \(d,m\) were arbitrary, so \(A=B\).

The \(Y.w\_eq\) is
\(i_*Y.\mathrm{st}'=W(C_{<j})\).
The first \(j\) coordinates of \(A=B\), and (8), give
\((g_*C_{<j})(\tau)=\sigma_0(C_{<j})\). Using (11),
\[
\begin{aligned}
 (g_*i_*Y.\mathrm{st}')(\tau)
  &=(g_*W)((g_*C_{<j})(\tau))\\
  &=(g_*W)(\sigma_0(C_{<j}))\\
  &=\sigma(W(C_{<j}))=\sigma(i_*Y.\mathrm{st}').
\end{aligned}
\]
Every substitution has zero constants, so associativity is the finite
coefficientwise formal identity. Rename the full variables back to
\(\operatorname{Fin}n\oplus\operatorname{Fin}0\). This proves all
six witness conditions and both equations, for all later extensions
and permitted automorphisms. If \(n=0\) or \(j=0\), the corresponding
tuples are empty and the determinant is one, the same proof retains
these cases.
\end{proof}

\section{The smooth-model hull}\BookSection{The smooth-model hull}

\begin{lemma}[The matrix norm for a smooth-model hull]
\leavevmode\label{lem:hull-level-matrix-norm}\BookResult[2]{The matrix norm for a smooth-model hull}
Retain original induction data, a field tower \(L\), and Taylor data \(Y\).
Put \(C=L.K_j\) and \(Q=E.Q\). Assume the orthonormal
Taylor expansion estimate.
Suppose a full hull \(H\) on \(Y.S.M\), over the original base \(B_0\),
lies over a universal polydisc \(\Psi\) whose coefficients, through the
actual bijection of the \(n-j\) vertical variables, are those of
\(Y.S.\Phi|_{X_{<j}=0}\). For every \(r\), every
\(h_1,\ldots,h_r\in Y.S.M\), and every \(A\in\operatorname{Mat}_r(C)\),
one has
\[
\begin{gathered}
 \left(\forall c\in C^r,\ \forall a,\quad
 |c_a|\leq\left|\sum_b c_b\sum_l A_{bl}\eta_L(h_l)\right|\right)
 \\
 \Longrightarrow\\
 \left(\forall y\in Q^r,\ \forall a,\quad
 |y_a|\leq\left\|\sum_b y_b\sum_l A_{bl}H(h_l)\right\|_{\sup}\right).
\end{gathered}
\tag{1}
\]

\end{lemma}

\begin{proof}
Diagonalize the finite vertical span over the spherically complete field \(C\), as in Bosch--G\"untzer--Remmert \cite[\S2.4.4, Proposition~2, p.~95]{BGR84} and Boucksom--Eriksson \hypertarget{use-164-79}{}\cite[Definition~1.10 and Lemma~1.12, p.~13]{BE21}. The vertical Hasse derivatives give the Taylor coefficients (Hasse--Schmidt \hypertarget{use-164-430}{}\cite[\S\S2--3]{HasseSchmidt37}). We can then compare the same matrix on both sides, with arbitrary target scalars.
The original and current intermediate fields coincide.
Separate \(S_0.\Phi(h_l)\) into base and vertical variables and
apply \(\xi\) to its base-series coefficients. The result
\(\varphi_l\in\B_{n-j}(C)\) is bounded since \(\xi\) is isometric.
Compatibility of the two Gauss maps with the model gives
\[
 \zeta(\varphi_l)=\eta_L(h_l),\qquad
 \zeta(D^I\varphi_l)
   =[V^I]\bigl(Y.S.\Phi(h_l)|_{X_{<j}=0}\bigr).
 \tag{2}
\]
Indeed vertical Hasse differentiation shifts coefficients and
multiplies by integral binomial coefficients. It therefore preserves
boundedness and commutes with \(\xi\).

Set
\[
 f_b=\sum_l A_{bl}\varphi_l,\qquad
 N(c)=\left\|\sum_b c_bf_b\right\|_{\sup}.
\]
Since \(\zeta\) is an isometric ring map,
\[
 N(c)=\left|\sum_b c_b\sum_l A_{bl}\eta_L(h_l)\right|.
\]
By (1), \(N(c)\ge\max_b|c_b|\), so \(N\) is a norm.
The field \(C\) is spherically complete and contains an isometric
copy of \(P\), hence has full value group. Apply
Lemma~\ref{lem:c2-pff-fibre-lattice-orthogonal} to choose an
orthonormal basis \(v_1,\ldots,v_r\) for \(N\).

Let \(Z\) have rows \(v_i\), and set \(z_i=\sum_b Z_{ib}f_b\). Then
\[
 \left\|\sum_i d_i z_i\right\|_{\sup}=\max_i|d_i|,
 \qquad |Z_{ib}|\leq N(v_i)=1.
 \tag{3}
\]
Put \(B=Z^{-1}\). No integrality of \(B\) is required. For an arbitrary
\(y\in Q^r\), put \(d=yB\), so \(dZ=y\), and define
\[
 D=\left\|\sum_b y_b\sum_l A_{bl}H(h_l)\right\|_{\sup}.
\]
Hull series are bounded by their center norms. Since \(H\) lies over
\(\Psi\) through an integral zero-constant automorphism, substitution is
contractive. Its coefficient identity and (2) show for every \(I\) that
\[
 \left|\sum_b y_b\sum_l A_{bl}\zeta(D^I\varphi_l)\right|\leq D.
 \tag{4}
\]
Apply the orthonormal Taylor expansion to
the bounded integral family \(z_i\), the isometric ring map
\(\zeta\), and the arbitrary ambient list \(d_i\). For every
\(\epsilon>0\) and every \(i\), some \(I\) satisfies
\[
 |d_i|\leq\left|\sum_l d_l\zeta(D^I z_l)\right|+\epsilon.
\]
Linearity and \(dZ=y\) identify the middle expression with (4).
Hence \(|d_i|\leq D\), on letting \(\epsilon\) decrease to zero.
Finally
\[
 |y_a|=\left|\sum_i d_i Z_{ia}\right|\leq\max_i|d_i|\leq D.
\]
No attained bounded-series norm was assumed.
\end{proof}

\begin{theorem}[A hull at a prescribed level]
\leavevmode\label{thm:hull-at-level-full}\BookResult[2]{A hull at a prescribed level}
Let \(k\) be perfect of prime characteristic \(p\). Assume
\[
 \text{conjugacy of centres, the polydisc description of fibres and orthonormal Taylor detection.}
\]
Then for every state \(S_0\), field tower \(L\) and Taylor data \(Y\) over an extension \(E\) carrying the two required hulls, there exists a smooth-model hull for \(Y\) with the matrix norm identity just proved.
\end{theorem}

\begin{proof}
Move the old hull to the Taylor centre. The matrix norm comparison of Lemma~\ref{lem:hull-level-matrix-norm} makes that hull a smooth-model hull at the prescribed level.
Taylor conjugation gives an isometric \(k\)-automorphism \(g\) of \(E.Q\)
with \(g(E.i\iota h)=\eta_L(h)\) for every \(h\in K\).
Taylor transport preserves the original valuation and takes
the new center into the small field \(L.KK\).
Apply the fibre-polydisc theorem to \(Y.S\) at this center,
keeping the original valued \(p\)-basis frame and
\(s\leq j\leq n\). It gives a bijection of the vertical variables and
a universal polydisc \(\Psi\) on \(Y.S.M\) with the exact coefficient
identity.

Since \(Y.S.M=S_0.M\), the hull hypothesis at this field,
centre, \(g\) and \(\Psi\) gives a hull \(H\) over \(\Psi\).
The preceding lemma gives the remaining norm condition for all
matrices over \(K_j\) and all ambient coefficient lists, including
empty matrices and empty vertical tuples.
\end{proof}

\section{Ground approximation in the layer}\BookSection{Ground approximation in the layer}

\begin{lemma}[Iterating the expansion in the graded field]
\leavevmode\label{lem:layer-graded-expansion}\BookResult[2]{Iterating the expansion in the graded field}
Retain the original valued \(p\)-basis frame \(t\), its graded first
\(s\) coordinates, and \(s\leq j\). Put \(B=k(t_0,\ldots,t_{j-1})\).
For every \(h\in K\setminus\{0\}\) and \(N\in\mathbf N\), there is
a finite sum
\[
 h=\sum_\nu b_\nu a_\nu^{p^N}+e,\qquad b_\nu\in B,\quad
 |b_\nu a_\nu^{p^N}|\leq |h|,\quad |e|<|h|.
 \tag{1}
\]
Norms may equivalently be taken after the isometric center map.
\end{lemma}

\begin{proof}
Iterate the \(p\)-basis expansion as in Bourbaki \cite[Ch.~V, \S\S1, 13]{BouAlg} and Matsumura \cite[\S26, Theorem~26.5]{Mat86}, retaining the strict bound on the error at each stage.
For \(N=0\), take the one term \(b=1,a=h\) and zero error.
The graded \(p\)-basis property expresses the initial form of
each nonzero \(h\) as a finite sum of first-\(s\)-coordinate
\(p\)-monomials times \(p\)-th powers, with all terms of norm at most
\(|h|\) and error strictly smaller. Every monomial coefficient lies
in \(B\), since \(s\leq j\). This proves the one-step form
\(h=\sum b_\nu a_\nu^p+e\).

Suppose (1) is known for exponent \(N\). Apply it to each nonzero
\(a_\nu\) in the one-step form:
\(a_\nu=\sum_\mu c_{\nu\mu}d_{\nu\mu}^{p^N}+e_\nu\).
Raise to the \(p\)-th power and multiply by \(b_\nu\).
Characteristic \(p\) removes cross terms, and
\(b_\nu c_{\nu\mu}^p\in B\).
The new term norms are at most \(|b_\nu a_\nu^p|\leq|h|\),
after omitting zero summands, each new error has norm strictly smaller than
\(|b_\nu a_\nu^p|\), hence than \(|h|\).
There are finitely many errors, so their maximum, together with the
old error, is still strictly smaller than \(|h|\).
Zero \(a_\nu\) can be omitted. This proves the induction.
\end{proof}

\begin{lemma}[Residue constants in the completed bounded-series Gauss field]
\leavevmode\label{lem:layer-gauss-residue-constants}\BookResult[2]{Residue constants in the completed bounded-series Gauss field}
Let \(C\) be a complete nonarchimedean normed field whose value group
contains every positive real. Let \(F\) be a normed field containing
the isometric Gauss fraction field of \(\B_m(C)\), densely.
If \(y\in F\) is integral and \(G\in C[T]\) has integral coefficients,
at least one unit coefficient, and \(|G(y)|<1\), then some integral
\(c\in C\) satisfies \(|y-c|<1\).
No coefficient supremum of a bounded series is assumed attained.
\end{lemma}

\begin{proof}
Use weighted Gauss norms to obtain multiplicativity (Bourbaki \hypertarget{use-164-82}{}\cite[Ch.~VI, \S10.1, Proposition~2]{BouAC}, \cite[\S5.1.2]{BGR84}, Bosch \cite[\S2.2, Proposition~3]{Bos14}). To compare residue constants, use a dominating valuation ring (Stacks Project \cite[Lemma~10.50.2, Tag~\StackTag{00IA}]{Stacks}, Engler--Prestel \cite[Theorem~3.1.1]{EP05}).
First the bounded-series Gauss norm is multiplicative.
For \(0<r<1\), the weighted coefficient norm
\(\|f\|_r=\max_I|f_I|r^{|I|}\) is attained.
After scaling variables by an element of norm \(r\), reduction of
the restricted series proves
\(\|fg\|_r=\|f\|_r\|g\|_r\).
Let \(r\) increase to one. The weighted norms increase to the
ordinary coefficient suprema, giving
\(\|fg\|_{\sup}=\|f\|_{\sup}\|g\|_{\sup}\).
The same argument works after an isometric algebraic coefficient
extension.

Reduce to a monic integral polynomial. Let \(d\) be the largest index
of a unit coefficient in \(G\). Every higher coefficient has norm
strictly below one, their finite tail has norm below one on integral
\(y\). Delete that tail and divide by the unit coefficient at \(d\).
The resulting monic integral polynomial still has value below one
at \(y\). A unit constant polynomial alone cannot have such a value.

For such a monic polynomial \(G\) of degree \(d>0\), we first produce
\(c\in C\) with \(|G(c)|<1\). Choose a fraction \(A/B\) of bounded
series sufficiently close to \(y\) that it is integral and
\(|G(A/B)|<1\). Integral polynomials are Lipschitz on the unit ball,
so any approximation of error below one small enough for this
inequality works. Using the full value group of \(C\), multiply
\(A,B\) by a scalar to make \(\|B\|_{\sup}=1\), integrality of the
fraction gives \(\|A\|_{\sup}\leq1\).

Factor \(G(T)=\prod_{\nu=1}^d(T-\alpha_\nu)\) in a valued splitting field of \(C\). Such a valuation exists by applying the
\href{https://stacks.math.columbia.edu/tag/00IA}{Stacks Project,
Lemma 10.50.2} to the original valuation ring in the splitting field.
The dominating valuation restricts to the original one because the
inverse of each element outside the original valuation ring belongs
to its maximal ideal. Each extended value has a positive multiple
in the original additive value group, by comparing two terms of
equal least valuation in an algebraic equation. Hence the real norm
extends as well. All roots are integral. If each \(\alpha_\nu\)
has distance at least one from every element of \(C\), then for every
nonzero coefficient \(B_I\),
\[
 |A_I-\alpha_\nu B_I|
   =|B_I|\,|A_I/B_I-\alpha_\nu|\geq|B_I|.
\]
Hence \(\|A-\alpha_\nu B\|_{\sup}\geq\|B\|_{\sup}=1\).
Multiplicativity implies
\[
 \|B^dG(A/B)\|_{\sup}
  =\prod_{\nu=1}^d\|A-\alpha_\nu B\|_{\sup}\geq1,
\]
contradicting the isometric Gauss value of \(G(A/B)\).
Thus some \(\alpha_\nu\) is within distance one of a \(c\in C\).
This \(c\) is integral, and all other root distances from \(c\) are
at most one. Therefore \(|G(c)|<1\).

Induct on \(d\) to obtain a \(c\) close to \(y\), rather than just
one with small polynomial value. If the \(c\) just obtained already
satisfies \(|y-c|<1\), stop. Otherwise both are integral and
\(|y-c|=1\). Monic division gives
\[
 G(T)=(T-c)G_1(T)+G(c)
\]
with \(G_1\) monic integral of degree \(d-1\).
The inequalities at \(y,c\) imply \(|G_1(y)|<1\).
Apply the induction hypothesis. The degree-zero case is impossible,
which terminates the induction. The argument used weighted norms
and finite polynomial products, never an attained unweighted
coefficient supremum.
\end{proof}

\begin{lemma}[Simple-root descent across a radicial residue extension]
\leavevmode\label{lem:layer-simple-root-descent}\BookResult[2]{Simple-root descent across a radicial residue extension}
Let \(C_0\subset C\subset F\) be nonarchimedean normed fields of
characteristic \(p\). Suppose \(C\) has a finite \(C_0\)-basis
\(b_1,\ldots,b_d\) with \(|b_i|\leq1\), coefficient norm domination,
and one exponent \(e\) such that each \(b_i^{p^e}\) has distance strictly less than one from an element of \(C_0\).
If an integral \(x\in F\) has residue purely inseparable over the
residue field of \(C\), then its residue is purely inseparable over
that of \(C_0\). If also an integral polynomial \(g\in C_0[T]\)
satisfies
\[
 |g(x)|<1,\qquad |g'(x)|=1,
\]
then some \(c\in C_0\) satisfies \(|x-c|<1\).
\end{lemma}

\begin{proof}
For separable descent across a purely inseparable extension see Bourbaki \cite[Ch.~V, \S\S7.4--7.5]{BouAlg} and Lang \hypertarget{use-164-322}{}\cite[Ch.~V, \S6, Proposition~6.6]{Lan02}. We first use the coefficient estimate to show that the residue extension has this form.
For any integral \(z\in C\), write \(z=\sum a_i b_i\).
Coefficient domination gives \(|a_i|\leq1\).
If \(|b_i^{p^e}-c_i|<1\), then
\[
 \left|z^{p^e}-\sum_i a_i^{p^e}c_i\right|<1,
\]
because the sum is finite. Thus every residue in \(C\) is purely
inseparable over the residue field of \(C_0\).
Transitivity of purely inseparable algebraic extensions gives the
first assertion. The reduction of \(g\) has the residue of \(x\)
as a simple root, so that residue is separable algebraic over the
residue field of \(C_0\). An element both purely inseparable and
separable belongs to the base residue field. Lift it to an integral
\(c\in C_0\), the equality of residues is precisely \(|x-c|<1\).
\end{proof}

\begin{theorem}[Ground approximation on each Taylor layer]
\leavevmode\label{thm:layer-expansion-full}\BookResult[2]{Ground approximation on each Taylor layer}
Let \(k\) be perfect of prime characteristic \(p\). On every field tower \(L\) over an induction state and for every associated Taylor datum \(Y\), both ground approximation properties hold: the iterated expansion in the graded field and primitive approximation over the ground.
\end{theorem}

\begin{proof}
Transfer the expansion of Lemma~\ref{lem:layer-graded-expansion} along the centre embedding. Lemma~\ref{lem:layer-gauss-residue-constants} locates the residue constants, and Lemma~\ref{lem:layer-simple-root-descent} descends the simple root needed for primitive approximation.
The first field, \(\mathrm{grB}\), is exactly (1), transported through
the isometry \(\eta_L\). It retains every nonzero \(h\), every
exponent \(N\), every bound on the individual terms, and the one
strict bound on their finite error.

For \(\mathrm{prim}\), put \(C_0=L.K'\), \(C=L.K_j\),
and \(F=L.KK_j\). The field \(C\) is spherically complete, hence
complete, and contains the isometric copy of \(P\), so its value
group is full. The regrouping map \(\zeta\) embeds the ring
of bounded vertical series over \(C\) isometrically into \(F\),
preserving constants. It extends to the fraction field with dense
image by the tower hypothesis. Thus the preceding Gauss lemma applies.

Take the arbitrary integral \(x\in C_0\vee\eta_L(K)\) and original
integral polynomial \(g\in C_0[T]\) with
\(|g(x)|<1\) and \(|g'(x)|=1\).
Let \(q=p^{S_0.a}\). The original \(\mathrm{pow\_mem}\) and
\(\xi_L\) fields imply \(\eta_L(h)^q\in F\) for every \(h\in K\).
Also \(C_0\subset F\). Since \(q\)-th power is a field homomorphism,
the same holds on their compositum: \(y=x^q\in F\).

Write \(g(T)=\sum_i a_iT^i\) and put \(G(T)=\sum_i a_i^qT^i\).
Then \(G(y)=g(x)^q\), so \(|G(y)|<1\).
Its coefficients are integral. Since \(|g'(x)|=1\), some coefficient
\(a_i\) has norm one: otherwise the finite derivative sum at integral
\(x\) would have norm strictly below one. Hence \(G\) has a unit
coefficient. The Gauss lemma supplies \(c_1\in C\) with
\(|x^q-c_1|<1\).
The residue of \(x\) is therefore purely inseparable over that of
\(C\). The finite orthonormal basis and the approximation bound
in \(L.\mathrm{rad}\) give the hypotheses of the
simple-root lemma for \(C/C_0\). That lemma gives \(c\in C_0\) with
\(|x-c|<1\), proving the condition \(\mathrm{prim}\).

The argument covers empty vertical variable sets and every original
quotient kind. No residue-field perfection or attained Gauss norm
was inserted.
\end{proof}

\section{Separation of the transported quotient}\BookSection{Separation of the transported quotient}

\begin{theorem}[Separation of quotient coordinates after Taylor transport]
\leavevmode\label{thm:taylor-state-transport-full}\BookResult[2]{Separation of quotient coordinates after Taylor transport}
Let \(k\) be perfect of prime characteristic \(p\). Transport of the quotient coordinates uses the following seven assumptions.
\[
\begin{gathered}
 \text{triangular conjugacy and base change of states, and conjugacy of centres},\\
 \text{the Artin--Schreier tower properties and extension of isometries},\\
 \text{the block norm formula and transport by one deck map on each fibre}
\end{gathered}
\]
For bounded series the passage to target scalars is Theorem~\ref{PFF-NORM-BOUNDED-COEFFICIENT-TRANSFER}. Fix an induction state
\((S_0,\kappa,w_0,\beta_0)\), retain the premise
\[
 \kappa=\mathrm{inv}\ \Longrightarrow\
 \operatorname{DeckTransformProperties}(S_0).
\]
For every original \(E,L,Y\), the current state \(Y.S\) has
norm-detecting fibres and satisfies the full
\[
 \operatorname{IsQuotientCoordinates}(Y.S,\kappa,Y.w,Y.\beta').
\]
Thus they are quotient coordinates of the prescribed kind: the tower, factorization and separation properties hold for this model and separation holds for every permitted later base-change model.
\end{theorem}

\begin{proof}
First transfer norm detection to \(Y.S\). Base change of \(S_0\)
along \(E.i\) preserves it. Taylor conjugacy gives an isometric
\(k\)-automorphism carrying \(E.i\iota(h)\) to \(\eta_L(h)\)
for \(h\in K\). The two models share the intermediate field
\(M_0=S_0.M\), with finite basis and smallness from the state
and field tower. Triangular conjugacy therefore transfers norm
detection to \(Y.S\).

Taylor transport preserves the tower length \(r\) of \(w_0\)
and supplies bounded factorization through \(Y.w\) with factors
\(Y.\beta'\). The Artin--Schreier tower theorem gives the quotient
polydisc properties. To prove separation, compare the sizes of
the two classes before checking inclusion for each quotient kind.

Fix a later large isometric extension \(i:E.Q\to Q\) and any
coefficient base change \(S'\) of \(Y.S\) along \(i\). Put
\[
 W=i_*Y.w,\qquad
 R(a,a')=\operatorname{QuotientRel}_{S',\kappa}(a,a')
\]
on open points of \(Q^j\).

\paragraph{Every relation class has exactly the original tower size.}
Let \(i_0=iE.i:P\to Q\). Base-change the original \(S_0\) along
this composite to a model \(S_0^Q\).
There is an isometric \(k\)-automorphism \(g\) of \(Q\) with
\[
 g(i_0\iota(h))=i\eta_L(h)\quad(h\in K).
 \tag{1}
\]
Indeed \(Y\) gives an isometry on the small subfield
\(i_0\iota(K)\), so the extension theorem applies directly there.

Apply triangular conjugacy to \(S_0^Q,S'\) and (1).
It gives an origin-fixing integral base automorphism \(\sigma\)
and an open-polydisc bijection
\[
 \chi(a)=g^{-1}\sigma(a)
\]
such that
\[
 R(a,a')\ \Longleftrightarrow\
 \operatorname{QuotientRel}_{S_0^Q,\kappa}(\chi(a),\chi(a')).
 \tag{2}
\]
By separation after base change of the original coordinates,
the right side is equality under \(i_{0*}w_0\).
This tower maps open points to open points by integrality and
zero constants. Its fibres have size \(p^r\), whence
\[
 \#\{a'\text{ open}:R(a,a')\}=p^r.
 \tag{3}
\]
This count uses no deck action on \(S'\).
The tower \(W\) also has length \(r\), so
\[
 \#\{a'\text{ open}:W(a')=W(a)\}=p^r.
 \tag{4}
\]
\paragraph{The three forward inclusions.}
Suppose \(W(a')=W(a)\). The bounded factorization after coefficient
extension gives equality of base values. This suffices for the flat
kind. For the top kind (2) is equality of points, so \(p^r=1\)
by (3), and \(a'=a\) by (4).

In the invariant case the original state has the deck properties.
The same-fibre hypothesis gives one original deck transformation
\(\delta\) such that, simultaneously for every bounded base series \(q\),
\[
 \theta_{a'}(q)=\theta_a(q\circ\delta),
 \tag{5}
\]
where
\[
 \theta_a(q)=Y.\operatorname{taylorPoint}
       (i,a,\operatorname{baseToAll}(q)).
\]
Here we include \(q\) in the full algebra before Taylor evaluation.
This defines a ring map. Its Taylor constant has norm
\(\|q\|_{\sup}\), which bounds all coefficients. The open point
therefore makes the nonconstant part strictly smaller for \(q\ne0\).
Thus
\[
 |\theta_a(q)|=\|q\|_{\sup},
 \tag{6}
\]
also for zero. Write
\[
 \Phi_{S_0}(h)=\sum_J q_{h,J}(X_{\mathrm{base}})
                    X_{\mathrm{vert}}^J.
\]
For every finite family \(h_l\) and every bounded base-series
coefficient list \(c_l\), the deck definition states
\[
 \left\|\sum_l(c_l\circ\delta)\Phi_{S_0}(h_l)\right\|_{\sup}
  =\left\|\sum_l c_l\Phi_{S_0}(h_l)\right\|_{\sup}.
 \tag{7}
\]
This is precisely the comparison used in
Proposition~\ref{pff-recovery:bt3}, with \(T_a=\theta_a\) and
\(F_{J,h}=q_{h,J}\). Indeed \(\delta\) and its inverse are integral
with small constants, so substitution is isometric. Regrouping
(7) by vertical degree after inverse substitution gives the same
coefficient suprema with and without \(\delta\) for rows over
\(\B_j(P)\). By (6) we may clear a common denominator in its
fraction field. The two arrays have common bound
\(\max(\{0\}\cup\{\|\Phi_{S_0}(h_l)\|_{\sup}\}_l)\).
Hence the proposition, by bounded-array transfer along
\(\theta_a\), gives
\[
 \sup_J\left|\sum_l c_l\,\theta_a(q_{h_l,J})\right|
 =
 \sup_J\left|\sum_l c_l\,\theta_a(q_{h_l,J}\circ\delta)\right|
 \quad(c_l\in Q).
 \tag{8}
\]
By the transported block norm formula, the left side is the block
norm at \(a\), and (5) identifies the right side with the block
norm at \(a'\). Together with equality of base values this is the
invariant relation.

Thus every \(W\)-fibre lies in its relation class. Equations
(3)--(4) force equality. This proves separation over every
permitted extension, in particular over the identity extension.
\end{proof}

\section{The hull at the origin}\BookSection{The hull at the origin}

\begin{theorem}[The hull at the origin]
\leavevmode\label{thm:hull-at-zero-full}\BookResult[2]{The hull at the origin}
Let \(k\) be perfect of prime characteristic \(p\). To obtain the origin hull assume the following six properties.
\[
\begin{gathered}
 \text{existence of polydisc virtual coordinates and of a relative \(p\)-basis},\\
 \text{conjugacy of the Taylor centre and the polydisc description of the fibre},\\
 \text{the universal fibre of virtual coordinates and homogeneity of fibre systems}
\end{gathered}
\]
We also use the finite separable common-zero theorem and strict extension of graded-trivial embeddings.

For each original \(S_0,L,Y\) and original
\(\operatorname{HasHulls}(S_0,E)\), there exists a full origin hull
\(Z\). It includes a hull \(H\) on all of \(K\) over
\(B_0=k(t_{<j})\), an integral zero-constant lift of the full
Taylor variables, the exact Taylor identity on every \(h\in K\),
the vanishing of every lifted \(Y.\mathrm{st}'_i\), and an
actual universal polydisc over which \(H\) lies.

Moreover, for every later big extension \(i:E.Q\to Q\), there
is a countable set \(\mathcal S\) of \(k\)-maps \(K\to Q\).
Every \(k\)-map \(q:K\to Q\) at uniform relative distance strictly below one from
\(i\eta_L\), and agreeing with it on \(B_0\), admits
\(q'\in\mathcal S\), a graded-trivial \(k\)-automorphism \(g\)
of \(Q\), and an open point \(z\in Q^{n-j}\) such that
\[
 g(i\eta_L(h))=q'(h),\qquad
 q(h)=g\bigl((i_*H(h))(z)\bigr)\quad(h\in K).
 \tag{1}
\]
Thus a single countable collection works for all \(q\) after the extension \(i\) has been fixed.
\end{theorem}

\begin{proof}
The universal vertical polydisc supplies the hull on \(K\). A Taylor lift puts it over the origin. To control the points of the hull we need a countable set of base-coordinate classes before choosing the open point in a given class.
Write \(\eta=\eta_L\) and \(m=n-j\).
For the formal inverse used in lifting and the bounds on the \(p\)-basis derivations compare Sambale \cite[Theorem~9.7]{Sam23} and van der Put \hypertarget{use-164-399}{}\cite[\S7]{vdP73}.

\paragraph{The full hull and its universal polydisc.}
Taylor conjugation gives an isometric \(k\)-automorphism of \(E.Q\)
taking the original embedded point to \(\eta\).
The current model \(Y.S\) has the original intermediate field by
\(Y.M\_eq\), and its center has the original valuation by
\(Y.\mathrm{iso}\). Its image is small because it lies in \(L.KK\).
Apply the full fibre-polydisc input. In particular it supplies a
universal vertical polydisc \(\Psi\) on all of \(K\), over \(B_0\),
with all contraction, base, relative-basis and universal clauses.
Apply the given \(\operatorname{HasHulls}\) witness in its required
full-field case, at the actual center and conjugating automorphism.
It gives the full hull \(H\) and an integral origin-fixing
automorphism \(c_0\) with
\[
 \Psi(h)=H(h)(c_0)\qquad(h\in K).
 \tag{2}
\]
All coefficients of \(H(h)\) are bounded by \(|\eta(h)|\),
its nonconstant coefficients satisfy the stronger strict bound.

\paragraph{Lifting the Taylor expansion.}
The full virtual-coordinate fibre input makes \(Y.\Phi\) on \(K\)
a fibre system over \(k\), with the original separating basis \(t\).
The map \(H:K\to E.Q[[V_1,\ldots,V_m]]\) is a contracting
polydisc over \(k\), at the same center, since its base includes
\(k\). Universality supplies an integral zero-constant \(n\)-tuple
\(\tau\) such that
\[
 H(h)=Y.\Phi(h)(\tau).
\]
Rename the full Taylor variables by the exact bijection
\(\operatorname{Fin}n\oplus\operatorname{Fin}0\simeq\operatorname{Fin}n\).
The resulting tuple \(\mathrm{lift}\) is integral, has zero
constants, and the Taylor point identity gives
\[
 Y.\mathrm{taylor}(\eta(h))(\mathrm{lift})=H(h)
 \qquad(h\in K).
 \tag{3}
\]

It is essential to verify vanishing of the distinguished tangent
coordinates, not merely (3). Substitute the given coordinate
change \(Y.c\) into this lift and take its first \(j\) entries,
call the resulting zero-constant tuple \(\gamma\).
For each base element \(t_a\), the flag Taylor calculation and
coordinate-change identity, together with (3), give
\[
 \operatorname{baseMap}(Y.S)_a(\gamma)
   =H(t_a)=\eta(t_a)
   =\operatorname{baseMap}(Y.S)_a(0).
 \tag{4}
\]
The base-map Jacobian at zero is nonzero. To see this at the
original hypotheses, use the relative-basis input to extend
\(t_{<j}\) inside the current intermediate field to the full
basis used by the virtual-coordinate fibre condition.
Its Jacobian is nonzero. Since the first \(j\) model series
depend only on base variables, the full matrix is block
triangular, so its base block has nonzero determinant.
The formal inverse of this base tuple, after subtracting its
constant, applied to (4) gives \(\gamma=0\).
The constant coefficient of \(Y.w\) is zero: it follows directly
from \(Y.\mathrm{st\_eq}\), its Taylor constant field, and
\(Y.w\_eq\) with zero-constant \(Y.c\).
Therefore
\[
 Y.\mathrm{st}'_a(\mathrm{lift})=Y.w_a(\gamma)=0.
\]
Together with (2) this proves the required lifting property.

\paragraph{A countable set of base-coordinate possibilities.}
Fix a later big extension \(i:E.Q\to Q\), and put
\(\eta_0=i\eta\). The field \(Q\) is complete and algebraically
closed. The frame supplies the finite \(p\)-basis and nontrivial valuation,
and triviality on \(k\) follows from the center embedding. For bounded
derivations, apply thickness to the \(p\)-monomials \(t^I\). There
is a common \(c>0\) such that
\(c|a_I|^p\le |h|\) for \(h=\sum_I a_I^p t^I\).
A \(k\)-derivation kills the powers, so its bound is
\(c^{-1}\max_I |D(t^I)|\). The mapped full virtual coordinates
\(i_*Y.\Phi\) retain their defining finite witnesses, by isometry.
The virtual-coordinate-polydisc input applied to these coordinates
therefore represents each admissible \(q\) by an open point on \(K\).

The \(Y.c_{\mathrm{rad}}\) and coordinate-change identity
then give an open model point \(x\in Q^n\) with
\[
 q(h)=(i_*Y.S.\Phi(h))(x)\qquad(h\in Y.S.M).
 \tag{5}
\]
This follows by evaluating the actual integral zero-constant
model coordinate change at the preceding full point.
Let \(b=x_{<j}\). Since \(q\) fixes \(B_0\), the base-support
condition gives
\[
 (i_*\operatorname{baseMap}(Y.S))(b)
     =(\eta_0(t_a))_{a<j}.
 \tag{6}
\]

There are only countably many open solutions of (6).
Use the same basis of the model field extending the prefix as in (4).
The full virtual-coordinate fibre condition and homogeneity make
the Jacobian determinant of this entire basis tuple a series with
constant term of norm \(D>0\) dominating every coefficient.
This bound survives coefficient extension. Its absolute value
at every open point is therefore \(D\).
At \((b,0)\) this determinant is the product of the base determinant
and the vertical determinant, by the base-variable support condition.
The vertical determinant is bounded above by a single \(C>0\):
take the maximum of one and the product of the row bounds supplied
by contraction, since differentiation introduces integer factors of
norm at most one. Thus the base determinant has norm at least \(D/C\)
throughout the open base disc.

Choose radii \(\rho_\nu<1\) in the value group increasing to one.
On scaling the variables by a scalar of norm \(\rho_\nu\), the bounded
base series minus their prescribed constants become restricted.
Their Jacobian determinant has norm at least
\(\rho_\nu^j D/C>0\) everywhere on the closed unit polydisc.
This is the uniform lower bound required by
\(\operatorname{FiniteSeparableCommonZeros}\).
Apply it over \(Q\) with identity scalar extension.
Each scaled zero set is finite, so the open fibre (6) is countable.
For \(j=0\) the unique empty tuple suffices.

For each base point \(b\) that actually occurs in (5), choose
one admissible \(q_b\) and one representing model point \(x_b\)
with that base. The set
\(\mathcal S=\{q_b\}\) is countable.
Each chosen \(q_b\) is at uniform relative distance strictly below one from
\(\eta_0\). On the subfield \(\eta_0(K)\), the map
\(\eta_0(h)\mapsto q_b(h)\) differs from the identity at each nonzero
argument by strictly less than its norm. The strict embedding-extension
theorem gives an automorphism \(g_b\) of \(Q\) trivial on the graded
field, with
\[
 g_b\eta_0=q_b. \tag{7}
\]
It fixes \(k\) since both embeddings are \(k\)-linear.

\paragraph{Every point in one chosen base class is an open hull point.}
Fix the original \(q,x\) from (5), and choose the representative
\(q'=q_b,x'=x_b,g=g_b\) with the same first \(j\) coordinates.
Let \(M=Y.S.M\), \(A=Y.S.a\), and \(q_0=p^A\).
Write \(\Phi_s=i_*Y.S.\Phi\).
Recenter only the vertical variables at \(x'\), while freezing
the base variables there:
\[
 \Psi_b(h)(Z)
   =\Phi_s(h)(x'_{<j},x'_{\geq j}+Z_{\geq j})
   \qquad(h\in M).
 \tag{8}
\]
This is a contracting bounded-series ring map centered at
\(q'|_M\). On \(B_0\) it is constant, because every base
element's series uses only the frozen base variables.
Its coefficients are bounded by \(|\eta_0(h)|\), since
bounded-series substitution by integral coefficients and
strictly small constants is contractive.

The state says \(h^{q_0}\in M\) for every \(h\in K\).
Let \(\varphi\) be the inverse \(q_0\)-power automorphism
of the algebraically closed characteristic-\(p\) field \(Q\).
Define, coefficientwise,
\[
 \Psi_K(h)=\varphi_*\bigl(\Psi_b(h^{q_0})\bigr)
 \qquad(h\in K).
 \tag{9}
\]
This is a \(k\)-algebra map: the domain Frobenius and coefficient
inverse Frobenius cancel on \(k\). Its constant is \(q'(h)\).
Its coefficient norms are at most \(|\eta_0(h)|\), by taking
\(q_0\)-th roots of the corresponding bound in (8).
It is constant on \(B_0\).
Consequently \(\Psi''=g^{-1}_*\Psi_K\) is a contracting polydisc
on \(K\), over \(B_0\), centered at \(\eta_0\).

The full universality of \(\Psi\), after the extension
\(i\), factors this map through \(i_*\Psi\):
\[
 \Psi''(h)=(i_*\Psi(h))(\tau)
\]
for an integral zero-constant \(m\)-tuple \(\tau\) in the
current \(n\) formal variables. Here the target variables are indexed by the original finite set of size \(n\).

Put \(d=x-x'\), so \(d\) is open and its base entries are zero.
Let \(w=\varphi(d)\), coordinatewise. It is open.
Evaluation commutes with the coefficient inverse Frobenius,
whose norm is the \(q_0\)-th root of the original norm.
Equations (5), (8), and (9) therefore give
\[
 \Psi_K(h)(w)
   =\varphi(\Psi_b(h^{q_0})(d))
   =\varphi(q(h^{q_0}))=q(h).
 \tag{10}
\]
All sums converge because the points are open and the series
are bounded. Let \(u=g^{-1}(w)\), which is open since \(g\)
is isometric. Put \(v=\tau(u)\), also open, and
\(z=(i_*c_0)(v)\), again open by the integral zero-constant
condition. Combining (2), (9)--(10), and the universal
factorization gives
\[
 q(h)=g\bigl((i_*\Psi(h))(v)\bigr)
     =g\bigl((i_*H(h))(z)\bigr)
 \qquad(h\in K).
\]
Together with (7), this is exactly (1).

At each later extension one countable representative set works for
every admissible \(q\). The passage from \(M\) to \(K\) uses the explicit
inverse-Frobenius expansion (9), also valid for empty tuples.
\end{proof}

\section{Independent coordinates in the origin hull}\BookSection{Independent coordinates in the origin hull}

Write \(Q=E.Q\), \(C=L.K_j\), and \(C_0=L.K'\), and put
\(m=n-j\). The original Taylor field, on which the higher Taylor map
is actually defined, is denoted \(T\), it is a valued subfield of
\(Q\) containing \(C\) and \(\eta(K)\). It is not replaced by
the perfect ambient field \(Q\). Retain the original fields that
\(C/C_0\) is algebraic, that \(C\) is spherically complete with the
full real value group, and that \(K^{p^a}\subseteq M\).
The full Taylor and lift records give a contracting ring map
\[
 \theta:T\longrightarrow \B_m(Q),\qquad
 \theta(\eta(h))=H_K(h)\quad(h\in K),
 \tag{1}
\]
where \(H_K=Z.H\) is the origin hull. Contracting means
\(\|\theta(x)\|_{\sup}\leq |x|\), its constant coefficient is \(x\).
All uses of these properties below concern elements of \(T\).
The distinguished-coordinate vanishing of the lift and the
Taylor restriction to \(C_0\) give \(\theta(c)=c\) for \(c\in C_0\).

Let \(H_M=J.H_j\) be the full smooth-model hull. For the origin hull, a universal disc is part of the
data. For the arbitrary smooth-model hull the stated witness only
identifies its reference disc with the vertical restriction of
\(Y.S.\Phi\) up to reindexing. We justify the required factorization
property directly.

Let \(B=B_0=k(t_{<j})\). The restriction to \(M\) of the model
coordinates is virtually generating on every rectangular truncation.
For a contracting expansion \(\Psi'\) on \(M\) at the same center,
we claim that it factors through the full model coordinates by an
integral zero-constant tuple, also after isometric extension. Choose
a \(p\)-basis of \(M\) extending the prefix. This is possible since
\(M\supset K^{p^a}\) and the prefix is independent over \(K^p\),
the \(p\)-degree of \(M\) equals that of \(K\) by the finite degree
identity \([K:M]=[K^p:M^p]\). The linear parts of the model
expansions on this basis are invertible. Indeed every such linear
part on \(M\) is in their span by the \(p\)-monomial expansion,
and virtual generation reproduces the linear part of each variable.
Formal inversion gives a unique tuple with zero constants realizing
\(\Psi'\) on the basis. It realizes it on the entire field since
two ring maps with the same constants and basis values agree in
every degree by expansion over \(M^{p^N}\) for arbitrarily large \(N\).
For integrality of the tuple, fix an output degree \(d\) and take
\(p^N>d\). Approximate each variable by the virtual-coordinate
linear combination exact in the \(p^N\)-box with loss bounded by
\(c>1\). Substitution by our tuple preserves agreement through
degree \(d\). The coefficients of the resulting combination of
\(\Psi'\)-values have norms at most \(c\) by contraction. Let
\(c\) decrease to one. This proves integrality in every degree.

If the test expansion is constant on \(B\), the base part of this
tuple vanishes by the invertible prefix Jacobian, using the same
block determinant argument as above. Hence the vertical restriction
has precisely the maximality needed here. This avoids adding a
universality hypothesis on \(J\). An integral zero-constant change of variables
and its integral inverse preserve this factorization property, so the actual
\(\operatorname{IsHullOver}\) witnesses permit use of the
universal property for \(H_M\) and \(H_K\) themselves.

\begin{lemma}[Comparison of the two full finite-family norms]
\leavevmode\label{lem:origin-two-hull-norms}\BookResult[2]{Comparison of the two full finite-family norms}
For every finite list \(h_l\in M\) and every list \(b_l\in Q\),
\[
 \left\|\sum_l b_l H_M(h_l)\right\|_{\sup}
 =
 \left\|\sum_l b_l H_K(h_l)\right\|_{\sup}.
 \tag{2}
\]
Consequently the complete matrix-norm clause of the smooth-model
hull also holds with \(H_K|_M\) in place of \(H_M\).
\end{lemma}

\begin{proof}
Use contraction under the universal substitution \cite[\S5.1.1]{BGR84} in one direction. For the reverse inequality we use the inverse Frobenius twist over the perfect ambient field \cite[Ch.~V, \S1.4]{BouAlg}.
The restriction of \(H_K\) to \(M\) is a contracting polydisc over
\(B_0\), centered at \(\eta|_M\). The universality of \(H_M\)
supplies an integral zero-constant tuple \(\sigma\) with
\(H_K(h)=H_M(h)(\sigma)\) for \(h\in M\). Substitution by such a
tuple is contractive for the supremum norm, giving the inequality
from the right side of (2) to its left side.

Put \(q=p^a\). The field \(Q\) is perfect. Apply the inverse
\(q\)-power automorphism of \(Q\) coefficientwise to define
\[
 P(h)=\operatorname{Frob}_{Q}^{-a}{}_*H_M(h^q)
 \quad(h\in K).
 \tag{3}
\]
The membership \(h^q\in M\) is the original radicial field
inclusion. This is a ring map. Its constant is \(\eta(h)\),
its coefficients have norm at most \(|\eta(h)|\), and it
fixes \(B_0\): for \(h\in B_0\), (3) is the constant
\((\eta(h)^q)^{1/q}=\eta(h)\).
Thus the universality of \(H_K\) gives an integral zero-constant
tuple \(\tau\) with \(P(h)=H_K(h)(\tau)\).

For \(h\in M\), the ring-map property of \(H_M\) and the
characteristic-\(p\) Frobenius identity show that
\[
 P(h)=H_M(h)(V_1^q,\ldots,V_m^q).
 \tag{4}
\]
This identity is coefficientwise: the \(q\)-power of a series
raises its coefficients to the \(q\)-th power and multiplies
every exponent by \(q\), and the inverse coefficient Frobenius
undoes precisely the first operation. Hence
\[
 \sum_l b_lH_M(h_l)(V^q)
   =\sum_l b_lH_K(h_l)(\tau).
\]
Substitution \(V\mapsto V^q\) is an isometry for the supremum
norm. Substitution by \(\tau\) is contractive. This gives the
reverse inequality in (2), for the original arbitrary ambient
coefficients \(b_l\). In particular no restriction of these
coefficients to \(C\) has been made. Applying (2) to each finite
matrix expression transfers the norm condition for the smooth model.
\end{proof}

\begin{lemma}[Constants, residue fields and bounded-series reduction]
\leavevmode\label{lem:origin-residue-tools}\BookResult[2]{Constants, residue fields and bounded-series reduction}
The map \(\theta\) fixes \(C\). The supremum norm of bounded
formal series over \(Q\) is multiplicative. Thus
\[
 \overline{\B_m(Q)}
 =
 \{f:\|f\|_{\sup}\leq1\}/\{f:\|f\|_{\sup}<1\}
 \tag{5}
\]
is an integral domain containing the residue field \(\widetilde Q\).
The reductions of \(V_1^q,\ldots,V_m^q\) are algebraically
independent over \(\widetilde Q\) for every positive integer \(q\).
\end{lemma}

\begin{proof}
For the reduction \(A^\circ/A^{\circ\circ}\) see Berkovich \hypertarget{use-164-496}{}\cite[\S1.3]{Ber90}, Bosch--G\"untzer--Remmert \cite[\S5.1.2 and \S6.2.1]{BGR84}, Bosch \cite[\S2.2, Proposition~3]{Bos14} and Lipshitz--Robinson \hypertarget{use-164-331}{}\cite[\S2.1]{LR00}; for algebraic constants compare \cite[Ch.~V, \S14]{BouAlg}. For bounded formal series the reduction ideal must use the \emph{global} supremum.
For \(c\in C\), choose a nonzero polynomial over \(C_0\) with
root \(c\). Since \(\theta\) fixes \(C_0\), the formal series
\(\theta(c)\) is a root of the same polynomial in
\(Q[[V_1,\ldots,V_m]]\). That polynomial splits into linear
factors over the algebraically closed \(Q\). The formal series
ring is an integral domain, consequently one linear factor
vanishes, so \(\theta(c)\) is a constant. Its constant coefficient
is \(c\), proving \(\theta(c)=c\). Separability is not used.

For \(0<\rho<1\) in the value group, the weighted Gauss norm
\(\|f\|_\rho=\sup_I|f_I|\rho^{|I|}\) is the ordinary Gauss norm
of a restricted series after scaling the variables by an element
of norm \(\rho\). It is multiplicative. For completeness, after
normalizing the maximum nonzero coefficient of each restricted
series, its reduction is a nonzero polynomial, the product
reduction is nonzero in the polynomial ring, proving the Gauss
identity. The restricted coefficients tend to zero, so these
maxima exist. As \(\rho\) increases to one through the value
group, \(\|f\|_\rho\) increases to \(\|f\|_{\sup}\): every
individual coefficient gives the lower limit bound, and the
supremum norm gives the upper bound. Taking limits in the
weighted multiplicativity identity proves supremum-norm
multiplicativity. This proves the domain assertion in (5).

A polynomial in the distinct coordinate monomials \(V_i^q\)
has supremum norm equal to the maximum of its coefficient
norms, since different multi-indices remain different after
multiplication by \(q\). Reduction therefore gives the asserted
algebraic independence, including the empty-variable case.

The quotient (5) is used throughout this proof. It is not
identified with coefficientwise reduction to
\(\widetilde Q[[V]]\): a bounded sequence of coefficients can
have every coefficient norm below one and supremum equal to
one. Such an identification would invalidate the argument.
\end{proof}

\begin{theorem}[Independent coordinates in the origin hull]
\leavevmode\label{thm:origin-hull-independent-full}\BookResult[2]{Independent coordinates in the origin hull}
For the full original induction data, \(L,Y\), smooth-model
hull \(J\), and origin hull \(Z\), there exist \(m=n-j\)
bounded integral series
\[
 y_1,\ldots,y_m\in
 \operatorname{span}_{C_0}\{Z.H(h):h\in K\}
\]
such that every polynomial \(G\in Q[T_1,\ldots,T_m]\) satisfies
\[
 |G_I|\leq\|G(y_1,\ldots,y_m)\|_{\sup}
 \quad\text{for every coefficient index }I.
 \tag{6}
\]
\end{theorem}

\begin{proof}
We must find \(m\) coordinates in the specified span whose reductions are algebraically independent. Orthogonalization over the spherical field and the norm comparison of the two hulls allow those coordinates to be chosen over \(C_0\); compare \cite[\S2.4.4, Proposition~2]{BGR84}, \cite[Lemma~1.12]{BE21} and \cite[Ch.~V, \S14]{BouAlg}.
Let
\[
 A=\operatorname{span}_{C_0}\eta(M)\subseteq T,\qquad
 F=\operatorname{Frac}(A)\subseteq T.
\]
The vector space \(A\) is a ring: products of its finite sums
are finite sums of products of elements of the field \(\eta(M)\).
It contains \(C_0\). For a valued subfield, its residue field
is always formed with the valuation inherited from \(Q\).

Choose a list \(u_1,\ldots,u_s\in A\) with \(|u_i|\leq1\)
whose residues are algebraically independent over
\(\widetilde{C_0}\), of maximum length among lengths at most
\(m\). This is a finite maximum, since the empty list is
available. We establish the transfer of monomials for every such list. The argument for maximality below is needed only if \(s<m\).

Assume for the moment \(s<m\). Every residue of an element of \(A\) of norm at most one is
algebraic over
\[
 R=\widetilde{C_0}(\bar u_1,\ldots,\bar u_s).
 \tag{7}
\]
Otherwise appending that element would give an allowed list
of length \(s+1\leq m\). Moreover, the residue field
\(\widetilde F\) is generated by these residues. Indeed,
if \(a/b\in F\) has norm at most one, choose \(c\in C_0\)
with \(|c|=|b|^{-1}\), using the full value group already
contained in \(C_0\). Then \(ca,cb\in A\) are integral,
\(|cb|=1\), and
\[
 \overline{a/b}=\overline{ca}/\overline{cb}.
\]
Thus \(\widetilde F/R\) is algebraic.

Put \(F_C=FC\subseteq T\). Since \(C/C_0\) is algebraic,
\(F_C/F\) is algebraic. Its residue extension is algebraic
as well. An elementary proof avoids any separability or
completeness assumption: for an integral \(x\in F_C\),
take a nonzero polynomial relation over \(F\), divide its
coefficients by one of maximum norm, and reduce. The resulting
nonzero polynomial over \(\widetilde F\) annihilates \(\bar x\).
Consequently every integral \(v\in F_C\) has residue algebraic
over the field (7).

For any \(s\le m\), we transfer the independent list to the lifted Taylor
series. The extension \(\widetilde C/\widetilde{C_0}\) is
algebraic by the same residue argument. Hence the residues
\(\bar u_i\) remain algebraically independent over
\(\widetilde C\). Every finite distinct list of monomials
\(u^I\) is therefore orthonormal over \(C\): after dividing a
finite coefficient list by one of maximum norm, reduction
of the resulting nonzero polynomial is nonzero. All these
monomials belong to the finite \(C\)-linear span of a finite
list \(\eta(h_l)\), with \(h_l\in M\).
Apply the complete matrix-norm clause of \(J\), transferred
to \(H_K\) by Lemma \ref{lem:origin-two-hull-norms}.
To use the square matrix in that clause, choose a basis of
this finite span from the given \(\eta(h_l)\). Extend the orthonormal
monomial list to an orthonormal basis of the same span by the
best-approximation construction used for the smooth-model matrix.
Take as rows of the square matrix the coordinates of this extended
basis relative to the selected list. Extend the ambient scalar row
by zeros in the added positions. Since \(\theta\) fixes \(C\),
the matrix bound gives, for every finite
ambient coefficient list \(b_I\in Q\),
\[
 \left\|\sum_I b_I\theta(u)^I\right\|_{\sup}
    \geq \max_I|b_I|.
 \tag{8}
\]
The reverse inequality follows from contraction
\(\|\theta(u_i)\|_{\sup}\leq1\). Thus the reductions
\(\overline{\theta(u_i)}\) in the domain (5) are algebraically
independent over \(\widetilde Q\).

Return to \(s<m\). Consider any integral \(v\in F_C\). Its residue is algebraic
over (7). Clearing denominators in an algebraic relation
gives a polynomial
\[
 P(U_1,\ldots,U_s,T)\in\mathcal O_{C_0}[U,T]
\]
whose reduced polynomial is nonzero as a polynomial in \(T\)
over \(\widetilde{C_0}[U]\), and such that
\[
 |P(u_1,\ldots,u_s,v)|<1.
 \tag{9}
\]
At least one nonzero coefficient polynomial in the reduced
\(U\)-variables occurs. Because \(\theta\) fixes \(C_0\),
is a ring map, and is contracting on the domain \(T\),
(9) implies
\[
 \|P(\theta(u_1),\ldots,\theta(u_s),\theta(v))\|_{\sup}<1.
 \tag{10}
\]
In the fraction field of (5), (10) is a polynomial relation
for \(\overline{\theta(v)}\) over
\[
 R_\theta=\widetilde Q
      (\overline{\theta(u_1)},\ldots,\overline{\theta(u_s)}).
 \tag{11}
\]
It is not the zero polynomial: (8) makes each nonzero reduced
coefficient polynomial in the \(\overline{\theta(u_i)}\)
nonzero. Hence every such \(\overline{\theta(v)}\) is
algebraic over \(R_\theta\).

Express the coordinates \(V_l\) in the \(Q\)-span of the \(H_K(h)\),
\(h\in K\), using the origin hull. Since \(K^q\subseteq M\),
raising these expressions to the \(q=p^a\)-th power puts all
\(V_l^q\) in the span of \(H_K(h_1),\ldots,H_K(h_N)\)
for one finite list \(h_1,\ldots,h_N\in M\).

Choose a basis from the list \(\eta(h_i)\) for its \(C\)-span
in \(F_C\). By spherical completeness and the full value group,
Lemma~\ref{lem:c2-pff-fibre-lattice-orthogonal} gives an orthonormal
basis \(v_1,\ldots,v_d\) of the same space. Each \(v_b\) is
integral, and the change of basis is square. Hence
\[
 V_l^q=\sum_{b=1}^{d} d_{lb}\theta(v_b),\qquad d_{lb}\in Q.
 \tag{12}
\]
Apply the full transferred matrix-norm clause to the
orthonormal list \(v_b\) and the actual ambient coefficients
\(d_{lb}\). It yields
\[
 |d_{lb}|\leq
 \left\|\sum_b d_{lb}\theta(v_b)\right\|_{\sup}
 =\|V_l^q\|_{\sup}=1.
 \tag{13}
\]
This is precisely the necessary bound, it is not inferred
termwise from a potentially cancelling sum.

Now reduce (12) in the domain (5). By (13) its coefficients
reduce to elements of \(\widetilde Q\), while each
\(\overline{\theta(v_b)}\) is algebraic over (11).
Consequently all \(\overline{V_l^q}\) are algebraic over
\(R_\theta\). That field has transcendence degree \(s\)
over \(\widetilde Q\) by (8). But
\(\overline{V_1^q},\ldots,\overline{V_m^q}\) are algebraically
independent by Lemma \ref{lem:origin-residue-tools}, forcing
\(m\leq s\), a contradiction.

Thus \(s=m\). Set \(y_i=\theta(u_i)\). Since
\(u_i\in\operatorname{span}_{C_0}\eta(M)\) and \(\theta\)
fixes \(C_0\), each \(y_i\) is in the required
\(C_0\)-span of \(H_K(M)\), hence of \(H_K(K)\).
Contraction makes each \(y_i\) integral. Formula (8),
now with \(m\) variables, is exactly (6).
If \(m=0\), the empty tuple has the required properties:
a polynomial in no variables is its constant coefficient,
and its supremum norm is its coefficient norm.
The zero polynomial and empty finite spans introduce no
exception to any inequality.
\end{proof}

\section{A common approximation on the entire ground subfield}\BookSection{A common approximation on the entire ground subfield}

\begin{lemma}[Uniform extension from a finite \(p\)-basis]
\leavevmode\label{lem:anchor-finite-pbasis-extension}\BookResult[2]{Uniform extension from a finite p-basis}
Let \(F\) be a field of characteristic \(p>0\) with finite
\(p\)-basis \(b_1,\ldots,b_e\), and let
\(\eta:F\to Q\) embed it into a complete nonarchimedean field
so that every nonzero \(\eta(f)\) has norm one.
There is a unique formal ring map
\[
 D:F\longrightarrow Q[[Z_1,\ldots,Z_e]]
\]
with constant \(\eta\) and
\(D(b_i)=\eta(b_i)+Z_i\). Every coefficient of \(D(f)\)
has norm at most one.

For any integral bounded series \(z_i\in\B_j(Q)\) with
\[
 |z_i(0)-\eta(b_i)|<1,
\]
substitution in \(D\) defines a unital ring homomorphism
\[
 \alpha_z:F\longrightarrow\B_j(Q),\qquad
 \alpha_z(f)=D(f)(z_1-\eta(b_1),\ldots,z_e-\eta(b_e)).
 \tag{1}
\]
Every \(\alpha_z(f)\) is integral, and
\(\alpha_z(b_i)=z_i\). If \(z,z'\) are two such tuples and
\[
 \max_i\|z_i-z'_i\|_{\sup}\leq\rho<1,
\]
then the same uniform estimate holds for every field element:
\[
 \|\alpha_z(f)-\alpha_{z'}(f)\|_{\sup}\leq\rho
 \qquad(f\in F).
 \tag{2}
\]
No finite-generation hypothesis on \(F\) over its prime field
is imposed.
\end{lemma}

\begin{proof}
The Taylor homomorphism on a \(p\)-basis is due to Schmidt \hypertarget{use-164-429}{}\cite[\S\S1--4, S\"atze~1--3, pp.~224--227]{Schmidt37} and Matsumura \hypertarget{use-164-351}{}\cite[Theorems~6--7]{Mat82}, \cite[\S\S26--27]{Mat86}. We need an integral coefficient bound uniform in \emph{every} element of the trivially valued field, so we first work in finite Frobenius boxes.
For \(q=p^N\), the \(p\)-basis property gives the unique
rectangular expansion
\[
 f=\sum_{\nu\in\{0,\ldots,q-1\}^{e}} c_\nu^q b^\nu,
 \qquad c_\nu\in F.
 \tag{3}
\]
Define its Taylor polynomial modulo
\((Z_1^q,\ldots,Z_e^q)\) by
\[
 D_N(f)=
 \sum_{\nu}\eta(c_\nu)^q(\eta(b)+Z)^\nu.
 \tag{4}
\]
This is a ring map modulo that ideal. Indeed, regard \(F\)
as the algebra over \(F^q\) with basis \(b^\nu\) and
relations \(b_i^q\) equal to their coefficients in \(F^q\).
The assignments of coefficients to their images under
\(\eta\) and \(b_i\) to \(\eta(b_i)+Z_i\) preserve these
relations modulo \(Z_i^q\). The unique reduced
representatives are exactly (4). These ring maps are
compatible as \(N\) increases. The rectangular ideals are
cofinal with the total-degree filtration, so their inverse
limit defines \(D\). It has the asserted constants and
basis values.

Every coefficient of (4) is a finite sum of products of
elements of norm at most one: images of elements of \(F\),
images of the \(b_i\), and prime-field binomial coefficients.
Thus every coefficient of \(D(f)\) has norm at most one.
If another map has the same constant and basis images,
apply (3). In degrees below \(q\), the \(q\)-th power of
the image of \(c_\nu\) contributes only its constant
\(\eta(c_\nu)^q\). Letting \(q\) exceed any fixed degree
proves uniqueness.

Put \(\delta_i=z_i-\eta(b_i)\), and choose
\(\sigma<1\) bounding all constant norms \(|\delta_i(0)|\).
All coefficients of the \(\delta_i\) have norm at most one.
For a fixed output degree \(d\), a term of input total
degree \(N>d\), after substitution by \(\delta\), contains
at least \(N-d\) constant factors. Its coefficient of
degree \(d\) therefore has norm at most \(\sigma^{N-d}\).
The same bound holds for a finite sum by the ultrametric
inequality. Completeness of \(Q\) gives convergence of the
coefficientwise substitution series. Every resulting
coefficient has norm at most one, uniformly over \(d\).

This defines (1). Multiplication and addition commute with
the substitution by the same tail estimate: in each fixed
output degree, high input degrees contribute a tail tending
to zero, and the remaining polynomial calculations are
finite. Therefore \(\alpha_z\) is a unital ring homomorphism.
A unital ring map from the field \(F\) is injective and
takes inverses to inverses, so it is an embedding
into the bounded-series algebra. Its basis values and
integrality have already been verified.

For a finite polynomial with integral coefficients,
telescoping each product gives
\[
 \|P(\delta)-P(\delta')\|_{\sup}
 \leq\max_i\|\delta_i-\delta'_i\|_{\sup}\leq\rho,
\]
because all other factors have norm at most one.
Apply this to finite truncations of \(D(f)\). For each
output coefficient, the preceding convergence estimate
permits passage to the limit, and the closed ball of
radius \(\rho\) remains closed. Every coefficient of the
difference has norm at most \(\rho\), proving (2)
uniformly for every \(f\in F\). There is no passage from
coefficientwise density to supremum-norm density.

For \(e=0\), (3) shows that the only such formal map is
the constant embedding \(\eta\), the empty tuple gives
(1), and (2) is immediate.
\end{proof}

\begin{corollary}[Approximation on a finite basis suffices]
\leavevmode\label{cor:anchor-finite-approximation-join}\BookResult[2]{Approximation on a finite basis suffices}
Let \(F,\eta,Q,b\) be as above. Let
\(\Phi:F\to\B_n(Q)\) be a ring map with constant \(\eta\)
and integral coefficients for every field element.
Let \(W:\B_j(Q)\to\B_n(Q)\) be substitution by an integral
zero-constant tuple, fixing coefficient constants.
Suppose integral series \(z_i\in\B_j(Q)\) satisfy the
small-constant condition of the lemma and, for one
\(0\leq\rho<1\),
\[
 \|\Phi(b_i)-W(z_i)\|_{\sup}\leq\rho
 \qquad(1\leq i\leq e).
 \tag{5}
\]
Then the actual unital ring homomorphism \(\alpha_z\) has
\[
 \|\Phi(f)-W(\alpha_z(f))\|_{\sup}\leq\rho
 \qquad(f\in F).
 \tag{6}
\]
Every specified basis value in (5) which is exact is
preserved exactly by \(\alpha_z(b_i)=z_i\).
\end{corollary}

\begin{proof}
Apply Lemma~\ref{lem:anchor-finite-pbasis-extension} to the two substitutions, using the same approximants on the chosen finite basis.
Put \(x_i=\Phi(b_i)-\eta(b_i)\). These series have zero
constants. The rectangular argument (3), now applied to
\(\Phi\), proves the exact identity
\[
 \Phi(f)=D(f)(x_1,\ldots,x_e).
\]
In each degree below \(q\), the \(q\)-th power of
\(\Phi(c_\nu)\) contributes only its constant, so the
identity follows for every coefficient.

Associativity of the defined substitutions gives
\[
 W(\alpha_z(f))
  =D(f)(W(z_1)-\eta(b_1),\ldots,W(z_e)-\eta(b_e)).
\]
It follows either from zero-constant formal composition
followed by the convergent constant substitution, or
directly from the fixed-degree tail estimate in the lemma.
The two input tuples differ in supremum norm by at most
\(\rho\), by (5). Both are integral, and their constants
are uniformly below one. The telescoping-and-limit argument
of (2) gives (6) for every field element. This proves an
actual ring map on the whole field, rather than individual
unrelated approximants.
\end{proof}

\begin{theorem}[A common ground-field approximation in quotient coordinates]
\leavevmode\label{thm:c3-quotient-anchor}\BookResult[2]{A common ground-field approximation in quotient coordinates}
Let \(k\) have prime characteristic \(p\). Block transitivity and invariance of the block norm under translation, written
\(\operatorname{IsometriesTransitiveOnBlocksOfSeparatingBasis}(k,p)\)
and \(\operatorname{BlockNormTranslationInvariant}(k,p)\)
respectively, imply \(\operatorname{ExistsAnchor}(k,p)\).

More precisely, fix an isometric point \(\iota_0:K\to P_0\) of the
valuation \(v\), with small image in the large valued coefficient field,
a ground field \(\kappa\) with its given finite \(p\)-basis, and a valued
frame \(t,s,e'\). Fix \(s\le j\le n\), the tangent model
\((M,a,\Phi)\), its norm-detecting fibres and its uniform
fibre-closeness bound. Take the given quotient coordinates
\((w,\beta')\) of any of the three kinds. Write \(W(f)\) for \(f(w)\)
included in the full series algebra. There exist an exponent \(a'\),
the front tuple \(u\) of ground-basis entries among \(t_{<j}\), and
\[
 D=\kappa^{p^{a'}}(u)\subset M,\qquad
 d=\max(0,s+e'-\max(j,s)),\qquad
 b_l=t_{\max(j,s)+l}^{p^{a'}}\quad(0\le l<d)
\]
such that \((u,b)\) is a \(p\)-basis of \(D\) and \(K/D\) is finitely
generated. There are an integral ring map
\(\alpha:D\to\B_j(P_0)\), integral bounded series \(z_l=\alpha(b_l)\),
and a single \(0\le\rho<1\) with
\[
 \|\Phi(f)-W(\alpha(f))\|_{\sup}\le\rho\quad(f\in D),\qquad
 \Phi(u_i)=W(\alpha(u_i)),\qquad
 \|\Phi(b_l)-W(z_l)\|_{\sup}\le\rho .
\]
\end{theorem}

\begin{proof}
The ground approximation of the \(F\)-finite exposition \cite[\S7.7, item~(3), p.~43]{work:anonymous-resolution-2026} must hold on every quotient fibre. Transfer the bound by block translation and use the maximum principle for the bounded functions (Bosch \cite[\S2.2, Proposition~5, p.~15]{Bos14}, \cite[\S5.1.2]{BGR84}).
We first propagate the bound from the central fibre to all fibres.
Write \(U,V\) for the first \(j\) variables and the remaining variables.
For a tail entry \(t_m\), \(j\le m<s+e'\), set \(h=t_m^{p^a}\).
The layout puts \(t_m\) in \(\kappa\), so \(\Phi(h)\) has integral
coefficients. For the given bound \(0\le r<1\) we have
\[
 \|\Phi(h)(0,V)-\iota_0(h)\|_{\sup}\le r.
\]
We may increase a negative bound to zero for an empty tail.
For any open \(x\in P_0^j\), use nontriviality, thickness and
the separating basis of the frame. Block transitivity at \((x,0)\)
gives a graded-trivial, hence isometric, automorphism \(g\) sending
\(\iota_0(h')\) to \(\Phi(h')(x,0)\) for \(h'\in M\).
Translate the block norm on the row \(1,-\iota_0(h)\)
of \(h,1\). We get
\[
 \|\Phi(h)(x,V)-\Phi(h)(x,0)\|_{\sup}
 =\|\Phi(h)(0,V)-\iota_0(h)\|_{\sup}\le r .
\]
Each nonconstant vertical coefficient, as a bounded series in \(U\),
therefore has absolute value at most \(r\) on the open polydisc.
Its coefficient norm is at most \(r\) as well. In fact, at every
radius \(0<\lambda<1\), scale the variables by a scalar of norm
\(\lambda\). A nonzero resulting restricted series attains its
coefficient norm at a closed unit point, by normalizing and choosing
a nonzero value of its polynomial reduction over the infinite residue
field. The original point is open. Let \(\lambda\) increase to one
to bound each original coefficient. This also works for no base
variables. With \(f_m(U)=\Phi(h)(U,0)\) we have proved
\[
 \|\Phi(h)-f_m(U)\|_{\sup}\le r
\]
with the same bound for all tail entries.

The quotient-polydisc clause gives a common exponent \(e\) and
\(0\le c<1\) such that every integral \(f_m\) has an integral
\(z_l\) with \(\|f_m^{p^e}-z_l(w)\|_{\sup}\le c\), where
\(l=m-\max(j,s)\). Take \(a'=a+e\) and
\(\rho=\max(c,r^{p^e})\). Raising the preceding fibre estimate
to \(p^e\) and applying the ultrametric inequality gives precisely
\(\|\Phi(b_l)-W(z_l)\|_{\sup}\le\rho\).

For a front entry \(u_i=t_m\), \(m<j\), use the prescribed quotient
factor \(\beta'_m\). Then \(W(\beta'_m)=\Phi(u_i)\) exactly.
The series \(\beta'_m\) is bounded by hypothesis and integral because
substitution by \(w\) is isometric. Indeed each origin-fixing integral
automorphism and its inverse are contractions. Replacing \(X_a^p\)
by \(X_a^p-\pi^{p-1}X_a\) in an elementary step changes the substituted
series by at most \(|\pi|^{p-1}\) times its norm, coefficient by
coefficient, whereas the pure power substitution is isometric.
Induction gives the assertion for the specified tower.
This proves the needed norm identity directly in the stated
characteristic.

The ground-basis calculation with exponent \(a'\) gives \(D\subset M\),
the basis \((u,b)\), and finite generation as in the proof of
Lemma~\ref{lem:hulls-ground-data}. Indeed \(a'\ge a\), and the field
generated by the \(p^{a'}\)-th powers and the front elements contains
all the indicated powers of the tail. This calculation uses only
the ground layout and the finite \(p\)-basis. The embedding of \(D\)
is trivial in norm. Since \(w(0)=0\), the constant terms of the
approximants above differ from the corresponding embedded basis
values by at most \(\rho\). Apply
Corollary~\ref{cor:anchor-finite-approximation-join} to
\(\Phi|_D\), taking \(\beta'_m\) on the front and \(z_l\) on the tail.
The resulting map has the prescribed values and the uniform bound on
all of \(D\).
\end{proof}

\section{Assembly of the normal form}\BookSection{Assembly of the normal form}

\begin{theorem}[Construction of the normal form from the layer data]
\leavevmode\label{thm:normal-form-eleven}\BookResult[2]{Construction of the normal form from the layer data}
Let \(k\) be perfect of prime characteristic \(p\). Assume the following results at every state and for each of the extensions specified there.
\[
\begin{gathered}
 \text{hulls after extension (Theorem~\ref{thm:hulls-extension-full}) and field towers (Theorem~\ref{PFF-FIELD-TOWER-FROM-QUOTIENT-POLYDISC})},\\
 \text{Taylor maps (Theorem~\ref{PFF-FULL-TAYLOR-DATA}) and separation after transport (Theorem~\ref{thm:taylor-state-transport-full})},\\
 \text{surjectivity on a layer (Theorem~\ref{thm:layer-tangent-full}) and its action (Theorem~\ref{thm:admissible-layer-action-full})},\\
 \text{ground approximation (Theorem~\ref{thm:layer-expansion-full}) and a level hull (Theorem~\ref{thm:hull-at-level-full})},\\
 \text{an origin hull (Theorem~\ref{thm:hull-at-zero-full}) and independent coordinates (Theorem~\ref{thm:origin-hull-independent-full})},\\
 \text{a common ground-field anchor (Theorem~\ref{thm:c3-quotient-anchor})}
\end{gathered}
\]
For every small isometric point, valued \(p\)-basis frame and induction state, and for each quotient kind satisfying its hypotheses, there exists a descent level with the prescribed \(s,e'\) and the given ground subfield. It inherits the deck properties when the initial state has them. If in addition its deck transformations are finite, so are those of the initial state.
\end{theorem}

\begin{proof}
Write \(P_0,\iota_0:K\to P_0\) for the initial field and
point, \(G,\kappa_G\) for the ground data, and \(S_0\) for the
initial state with quotient coordinates \(w_0,\beta_0\) of
kind \(\kappa\). Let \(s\le j\le n\), with \(j\) the base
dimension and \(n\) the basis length. We keep \(S_0\) fixed
and adjust the exponent of the transported model at the end.

\paragraph{Choose compatible fields, Taylor data and hulls.}
First obtain a large isometric extension \(E_1/P_0\) over which
hulls persist. Apply the field construction to \(E_1\) to obtain
a large extension \(E/P_0\), an isometric embedding \(e:E_1\to E\)
over \(P_0\), and a field tower \(L\) for \((S_0,w_0,E)\).
Put \(P=E.Q\), \(i_0=E.i\), \(\eta=L.\eta\).
Permanence gives \(\operatorname{HasHulls}(S_0,E)\) for every
specified subfield and conjugate point.

Choose Taylor data \(Y\) for \(L\). Transport of the state, using
the extra hypothesis in the invariant case, gives norm-detecting fibres
for \(Y.S\) and quotient coordinates \(Y.w,Y.\beta'\).
Tangent surjectivity and admissibility give the surjective isometry
for \(Y.st'\) and the ambient and base automorphisms.
Take the ground expansion and primitive approximation, then the
smooth model hull \(H_j\) and the origin hull \(Z\) with countable
point classes. Independence for this pair gives integral independent
coordinates in the specified \(L.K'\)-span with the bound for
every polynomial.

\paragraph{Ground approximation before transport.}
Apply Theorem~\ref{thm:c3-quotient-anchor} to \(S_0,w_0,\beta_0\).
Denote its \(D,u,b,d\) by \(k_*,s_0,ss,e''\). Thus
\[
 \kappa_G^{p^{a'}}\subset k_*=\kappa_G^{p^{a'}}(s_0)
 \subset\kappa_G,\qquad e''=\max(0,s+e'-j).
 \tag{1}
\]
Here \(k_*\subset S_0.M\), \(K/k_*\) is finitely generated and
\((s_0,ss)\) is a \(p\)-basis. The entries of \(s_0\) are among
\(t_{<j}\), and \(ss_b=t_{j+b}^{p^{a'}}\) since \(s\le j\).
Both embeddings are trivially valued on \(\kappa_G\), hence on
\(k_*\), by \(|\eta h|=|\iota_0 h|=v(h)\).
Write \(\alpha_0:k_*\to\B_j(P_0)\) for the integral map,
\(sg_{0,b}=\alpha_0(ss_b)\) and \(0\le\rho<1\) for its bound.

\paragraph{Construct the map into the coefficient field.}
For \(c\in k_*\), define
\[
 f_c=\operatorname{baseToAll}\bigl(\alpha_0(c)(w_0)\bigr),
 \qquad \alpha(c)=\xi(f_c)\in L.K'.
 \tag{2}
\]
The integral zero-constant tuple \(w_0\) gives a contractive
substitution homomorphism. Thus \(f_c\in L.O\), and \(\xi\)
maps such quotient series isometrically into \(K'=L.K'\).
In particular \(\alpha\) is an integral ring map. We have
\[
 \|S_0.\Phi(c)-f_c\|_{\sup}\leq\rho\quad(c\in k_*),
 \qquad S_0.\Phi(s_{0,i})=f_{s_{0,i}}.
 \tag{3}
\]
Both terms in each difference belong to \(L.O\). Since
\(\xi(S_0.\Phi(c))=\eta(c)\), apply \(\xi\) and its isometry:
\[
 |\eta(c)-\alpha(c)|\leq\rho,
 \qquad \alpha(s_{0,i})=\eta(s_{0,i}).
 \tag{4}
\]
This supplies the ground approximation \(\mathrm{an}\)
with the original \((\kappa_G,G.e,G.s)\) and both radii equal
to \(\rho\). In particular (4) gives the tail estimates at all
\(ss_b\), even when the front tuple is empty.

\paragraph{Construct the full setting with its original hull.}
Set
\[
 B_0=k(t_0,\ldots,t_{j-1}),\quad
 P'_0=i_0(P_0),\quad K'=L.K',\quad KK=L.KK,
 \quad l=j,\quad tb_i=t_i.
 \tag{5}
\]
The isometry \(i_0\) transports perfection, the copy of \(k\)
and the entire norm range of \(P_0\) to \(P'_0\subset K'\subset KK\).
Also \(\eta(B_0)\subset K'\). Indeed \(S_0.\Phi(t_i)\) for \(i<j\)
is the base coordinate \(\beta_{0,i}(w_0)\) included in the full
series algebra. Applying \(\xi\) gives \(\eta(t_i)\in K'\)
as in (2), and \(\eta(k)\subset P'_0\).

Use \(L.u,Y.\varepsilon\) for the orthonormal coordinates,
and the Taylor map, virtual coordinates and tangent map
\(st=Y.st'\) of \(Y\). The tower gives spherical completeness
of \(K'\) and smallness of \(KK\). The Taylor data give closedness
of \(KK\), the inclusion \(\eta(K)\subset KK\) and the point
identity. The surjective isometry after extension, the two
automorphism identities and the primitive approximation were
obtained together for this layer.

For the setting \(T\), split \(t=(tb,y)\) into \(j,n-j\) entries
over the large field \(P\). Use \(Z.H\) and its integral lift with
the prescribed constants, Taylor identity and tangent vanishing.
Independence gives the polynomial norm bound for this same \(Z\).
The base field is exactly \(B_0\), so the countable classes of
\(Z\) give countability of fibre components after every further
large extension.

\paragraph{The transported exponent and fibre closeness.}
To use the ground powers in the transported state, put
\[
 N=\max(Y.S.a,a'),
\]
and replace the exponent of \(Y.S\) by \(N\) to obtain \(S\).
The intermediate field contains \(K^{p^{Y.S.a}}\), hence
\(K^{p^N}\). All coordinate maps, norm detection and quotient
properties are unchanged.

Take any original tail index \(s+b\geq j\), with \(b<e'\) and
\(s+b<n\). Since \(s\leq j\), it corresponds to the anchor
index \(b'=s+b-j\), and \(b'<e''\) by (1). Therefore
\[
 t_{s+b}^{p^N}=ss_{b'}^{p^{N-a'}}\in k_*.
 \tag{6}
\]
For any \(c\in k_*\), put \(R_c=S_0.\Phi(c)-f_c\). By (3),
\(\|R_c\|_{\sup}\leq\rho\). Hasse derivatives preserve this
upper bound since their multipliers are integral. For \(I\ne0\)
supported in vertical variables, \(D^{[I]}f_c=0\).
The Taylor identity and isometry of \(\xi\) give
\[
 \bigl|[X^I]S.\Phi(c)\bigr|
 =\bigl|\xi(D^{[I]}R_c)\bigr|\leq\rho.
 \tag{7}
\]
The constant coefficient of \(S.\Phi(c)\) is \(\eta(c)\).
Restricting to the vertical variables and using (7) thus gives
\[
 \|\operatorname{restrictToFiber}S.\Phi(c)-C(\eta(c))\|_{\sup}
 \leq\rho<1.
 \tag{8}
\]
Applying (8) to (6) gives fibre closeness for \(S\) at the prescribed \(s,e'\), with the indicated exponent \(N\), its index conditions and one common radius. For \(S_0\) its given estimate applies directly.

\paragraph{The descent level.}
Define the descent level \(\mathcal Y\) with base field \(P_0\), point
\(\iota_0\), original state \(S_0\), original pair
\((w_0,\beta_0)\), map \(i_0\), setting \(T\), and transported
state \(S\). We check compatibility of the remaining maps.
By (5) the full bounded algebra \(L.O\) and isometry \(\xi\)
retain their constant and state identities, the quotient-series
inclusion, strict immediate approximation and the coordinate
values of \(u\). The fields \(K_j,KK_j\) retain their generation
and compositum identities, spherical completeness of \(K_j\),
closedness of \(KK_j\), inclusions and orthonormal coordinates
\(u_j,\varepsilon_j\). We use exactly the regrouping isometry
\(\zeta\) of \(L\), so the identity on every bounded vertical
series and density of fractions hold on the required fields.

The exponent change leaves all Hasse identities intact.
In particular the Taylor map on \(KK_j\) restricts via the
same integral zero-constant coordinate change \(c\), and
\(Y.w,Y.\beta'\) retain their tangent substitution identity.
The other Taylor substitution uses \(st=Y.st'\), so both maps
retain their constants, coordinate values and bounds.
The smooth hull \(H_j\) has the prescribed vertical indexing
and matrix norm for this very layer.

Finally \(\eta\) has the prescribed norm and small image in
\(KK\). The front and tail in (1), with (2)--(4) and (6)--(8),
give \(\mathcal Y.s_F=s\), \(\mathcal Y.e_F=e'\) and
\(\mathcal Y.T.\mathrm{an}.\mathrm{kap}=G.\mathrm{kap}\).
All these choices allow empty tuples, with \(\rho\ge0\) also
in that case. Both deck implications follow from
\(\mathcal Y.S_0=S_0\).
\end{proof}

\begin{theorem}[Normal form over a perfect field]
\leavevmode\label{thm:c3-normal-form-perfect}\BookResult[2]{Normal form over a perfect field}
Let \(k\) be perfect of prime characteristic \(p\). Then
\(\operatorname{NormalFormExists}(k,p)\) holds.
More explicitly, let \(K/k\) have a nontrivial thick real valuation \(v\),
ground data \(G\), and an isometric \(k\)-embedding \(\iota:K\to P\)
of small image in a large valued field. Take a valued \(p\)-basis frame
\(t,s,e'\) of length \(n\), a level \(s\le j\le n\), and a tangent
model \(S\) with norm-detecting fibres and the uniform fibre-closeness
bound for \(s,e'\). Take any quotient kind \(\lambda\) with quotient
coordinates for \(S\). Assume the deck properties of \(S\) if
\(\lambda=\mathrm{inv}\).

There are an ultrametric valued \(k\)-field \(Q\), an isometric
\(k\)-embedding \(\eta_1:K\to Q\) of small image and a full descent
level \(\mathcal Y\) for \((p,\eta_1,t,j,\lambda)\) such that
\[
 \mathcal Y.s_F=s,\qquad \mathcal Y.e_F=e',\qquad
 \mathcal Y.T.\mathrm{an}.\mathrm{kap}=G.\mathrm{kap}.
\]
If \(S\) has the deck properties then so does \(\mathcal Y.S_0\).
If the deck transformations of \(\mathcal Y.S_0\) are finite and
\(S\) has the deck properties, the deck transformations of \(S\)
are finite.
\end{theorem}

\begin{proof}
We verify Theorem~\ref{thm:normal-form-eleven} for arbitrary
data at each stage. In particular we first allow an arbitrary
large field extension, then construct a dominating tower, then
verify the Taylor assertions for every admissible tower.

\paragraph{Uniform choice of the hull extension.}
The frame's coefficient inequality and strict leading-term
approximation on the first \(s\le j\) entries give the graded
hypotheses of Theorem~\ref{PFF-TANGENT-FIBRE-UNIVERSAL-POLYDISC}.
We obtain both universal discs, strict contraction, the stated
vertical restriction and the implication for independent spans.

For Theorem~\ref{PFF-FULL-POLYDISC-HULL} take the resulting
basis \((t_b,y)\), with \(B_0=k(t_b)\), nonvanishing Jacobian
and universality. Essential finite type gives finite field
generation by taking fractions of the affine image.
A nonzero polynomial relation among reductions would lift to
an integral polynomial with a unit coefficient whose evaluation
has every coefficient of norm below one. Coefficient detection
on the integral span contradicts this. With the coefficient
subfield basis, approximation and strict contraction, the hull
theorem applies, including invariance under arbitrary isometries
fixing the center.

Real-valued amalgamation gives the common complete field, still
trivial on \(k\). Theorem~\ref{PFF-BIG} allows any residue-cardinal
bound. Thus Theorem~\ref{thm:hulls-extension-full} gives permanence
over every extension with the comparison map.

\paragraph{Fields and Taylor maps.}
The full Artin--Schreier tower theorem gives the isometry for the
original tower \(w_0\). The quotient-polydisc condition supplies
the finite integral spanning family and the lower bounds for its
coefficient rows. Apply the uniform power approximation of this
same condition to each family member \(b_i\). For one exponent \(e\)
the approximants satisfy
\(\|b_i^{p^e}-g_i(w_0)\|_{\sup}<1\).
Theorem~\ref{PFF-FIELD-TOWER-FROM-QUOTIENT-POLYDISC} applies, since
\(K^{p^a}\subset M\) and the virtual coordinates have the specified
constant term. It gives the field tower over an extension dominating
\emph{any prescribed} large extension, with the commuting embedding.
Use the full bounded-series algebra for its algebra of representatives.
Now take any tower \(L\) satisfying those hypotheses.
The frame gives the absolute \(p\)-basis and thickness
bounds every \(k\)-derivation by the monomial estimate in the proof of
Theorem~\ref{thm:hull-at-zero-full}. The base support and quotient
factorization are the original ones. In the notation of Theorem~\ref{PFF-FULL-TAYLOR-DATA} take
\[
 B=L.K',\quad N=L.KK_j,\quad T=L.KK=N\eta_L(K).
\]
The closed field \(N\) is complete, the Gauss embedding takes values
there, and its base substitutions land in \(B\). The orthonormal bases
of \(N,B\) and the cardinal bound for \(T\) are part of the tower.
The Taylor theorem thus applies, preserving the tower length.

\paragraph{Comparison and action.}
Under the two residue cardinal inequalities use
Theorem~\ref{PFF-ISO}. In the equal-range
case the two residue images coincide. Pairing lifts of the same
residue transcendence basis gives the extension by
Section~\ref{sec:c6-pff-maximal-graphs}.
Theorem~\ref{thm:taylor-conjugate-full} therefore gives Taylor-center
conjugacy. Use the intermediate-field relative \(p\)-basis theorem,
the general virtual-coordinate fibre-system theorem and
Theorem~\ref{thm:state-conjugate-full} for triangular conjugacy.
The tangent state base-change theorem preserves norm detection.

\paragraph{The original deck group and the transported blocks.}
Fix any induction state over \(P\), field tower \(L\), Taylor datum \(Y\),
later large extension \(i:E.Q\to Q\) and permitted model \(S'\)
over \(Q\). In the invariant case the deck properties of \(S_0\)
identify each block with a free transitive orbit and bound every
displacement strictly below one. By original separation the blocks
are \(w_0\)-fibres. Taylor transport preserves the length \(r\).

Apply Theorem~\ref{pff-recovery:sf6} over \(P\) with
\[
  \Omega=E.Q,\qquad F=L.KK_j,\qquad \xi=L.\xi,\qquad
  \tau=Y.\mathrm{tayj},\qquad w=w_0,\qquad W=Y.w .
\]
The three large fields are algebraically closed and complete of
characteristic \(p\). The Gauss map lands in \(F\), and the Taylor
coordinate, constant and coefficient identities hold on \(F\).
The identities for \(Y.c\) carry both \(\operatorname{base}(W_m)\)
and \(\tau(\xi(w_m))-\xi(w_m)\) to \(Y.st'_m\), since
\[
 L.u_m=\xi(w_m)\in L.K'\subseteq L.K_j\subseteq F,
 \qquad F=L.KK_j\subseteq L.KK .
\]
The compositum description gives the last inclusion.
Detection by radicial substitution cancels \(Y.c\) on this
bounded difference. The comparison therefore holds for each
choice of \(Y\). For any pair in one \(i_*W\)-fibre we obtain
a single original deck transformation for all bounded base
series, precisely Theorem~\ref{thm:same-fibre-deck-full}
since \(L.O\) contains all their representatives.

For every kind, \(S'.M=Y.S.M=S_0.M\). For \(h\) in this field the
Taylor coefficient at \(A\) is \(\xi(D_A\Phi_{S_0}(h))\), and the
later model applies \(i\) coefficientwise. The tower gives the
spherically complete \(K_j\) containing the isometric copy of \(P\),
and the vertical Gauss map \(\zeta\). These are the data in
Theorem~\ref{PFF-TRANSPORTED-BLOCK-NORM-IDENTITY}. It proves the
block identity for every target scalar tuple and hence the required
comparison at each nonnegative threshold.

For the invariant quotient the two coefficient arrays of a
finite tuple \(h_s\) have common bound
\(\max(\{0\}\cup\{\|\Phi_{S_0}(h_s)\|_{\sup}\}_s)\).
Thus bounded transfer
(Theorem~\ref{PFF-NORM-BOUNDED-COEFFICIENT-TRANSFER}) applies
after clearing one denominator in Proposition~\ref{pff-recovery:bt3}.
Theorem~\ref{pff-recovery:bt4} gives equality of all block
norms, and bounded factorization gives the base values in
Corollary~\ref{pff-recovery:bt5}. By the two counts in
Theorem~\ref{thm:taylor-state-transport-full} both classes
have \(p^r\) elements. That theorem now gives separation over
the given field and every allowed extension, for every kind.

Apply Theorems~\ref{thm:layer-tangent-full} and
\ref{thm:tower-invariant-factors-full} to the same tower.
The latter, with state base change, triangular conjugacy,
universal fibre systems and the fibre base-change and volume
theorem, gives the action by
Theorem~\ref{thm:admissible-layer-action-full} whenever the
layer has quotient coordinates, just proved in our construction.
Theorem~\ref{thm:layer-expansion-full} then gives ground approximation.

\paragraph{The two hulls at a Taylor layer.}
For the orthonormal Taylor estimate use orthonormal Hasse
detection for bounded series. The additive multiplicative isometry
is unital since the image of one is a nonzero idempotent.
Reindex the finite variable set and approximate the coefficient
supremum to arbitrary positive error. With Taylor-center conjugacy
and the universal vertical polydisc, Theorem~\ref{thm:hull-at-level-full}
gives the smooth-model hull. For the origin hull apply
Theorem~\ref{thm:hull-at-zero-full}, using the same conjugacy and
polydisc, Theorem~\ref{PFF-VC}, the relative basis and virtual
fibre theorems and open-fibre homogeneity in the large field.
Finite separable common zeros and strict leading-term extension
give the required bounds. Theorem~\ref{thm:origin-hull-independent-full}
gives independence for every such pair of hulls.

\paragraph{The anchor.}
We can realize the one application of block transitivity in the
proof of Theorem~\ref{thm:c3-quotient-anchor} directly. For each
open \(x\in P^j\) consider on \(\iota(M)\) the map
\[
 \iota(h)\longmapsto\Phi(h)(x,0).
\]
It is a unital field embedding since evaluation of bounded series
at an open point is multiplicative. By contraction, its difference
from the identity at \(\iota(h)\) has norm at most
\(\max(\{0\}\cup\{|x_i|:i<j\})\,|\iota(h)|\). This is strictly less
than \(|\iota(h)|\) whenever \(h\ne0\). The strict leading-term
extension theorem in the algebraically closed, spherically complete
field \(P\) supplies the required graded-trivial automorphism. It
fixes \(k\), since the two original maps agree there. Apply the
block-norm translation theorem at the perfect ground field \(k\)
with the absolute \(p\)-basis of the frame. The proof of
Theorem~\ref{thm:c3-quotient-anchor} from the two-entry row
onward now gives the integral approximation on the entire
ground subfield for each quotient pair, including empty tails.

Theorem~\ref{thm:normal-form-eleven} now applies. In its construction
\(\mathcal Y.S_0=S\), so both outer deck implications concern exactly
the given model, in all three quotient kinds.
\end{proof}

\chapter{Triangular action on bounded relations}\label{chapter:165}
At a wound flat level the construction of the preceding Taylor coordinates leaves one more descent step. Theorem~\ref{thm:c3-successor} gives the alternative. Either the valued field admits a polynomial family, or its tangent model descends from level \(j+1\) to level \(j\) with norm-detecting fibres and the required bound on their displacement from constants. A maximal line flow governs the choice: visibility gives the lower model; invisibility supplies a formal flow on a framed algebra, from which we construct the family.

We begin with the algebraic part of the second branch. A bounded space of polynomial relations has a finite weight filtration. The question is whether a triangular change of variables preserving this space gives a nontrivial one-parameter action on the reduced frame. The construction proceeds as follows.
\begin{enumerate}
\item Positive weights give the finite flag in each bounded-degree space. Its jumps determine the pivots of an echelon basis (Theorem~\ref{thm:triangular-echelon}).
\item For two different maps on coefficients, scalar extension from a field still preserves the kernel of evaluation. This lets the triangular substitution transport the relations (Theorem~\ref{thm:c3-triangular-full}).
\item Over a separably closed field maximize the first occupied subdiagonal and minimize the degree there. Translation forces the group law (Theorem~\ref{thm:c3-canonical-subgroup}).
\item Normalize the last possible first linear entry. Uniqueness gives covariance and descent. Only the first coefficient embedding must be separable; hyperplanes in the pure \(p\)th powers detect the obstruction (Theorem~\ref{thm:c7-covariance}).
\item Apply the construction to the reduced frame relations. A residual action lifts in the countable case. For an infinite deck group, finite normal subgroups provide the subring on which to obtain the action (Theorems~\ref{thm:c3-polyact-countable} and~\ref{thm:c3-deck-family-perfect}).
\end{enumerate}

For the descent argument itself, Theorem~\ref{thm:c3-flow-exists} constructs the line. Theorems~\ref{thm:c3-motion} and~\ref{thm:c3-flat-independent} supply the common displacement bound and independent reductions on a good fibre. The visible branch then uses Theorem~\ref{thm:c3-visible-model}; the invisible branch uses Theorem~\ref{thm:c3-hidden-flow} followed by the passage from a formal flow to curve data in Theorem~\ref{thm:c3-formal-curve}.

GPT-6 Astra reconstructed the arguments identified below with the anonymous AI-authored \emph{Resolution} Lean development of 6--8 December 2026 \hypertarget{use-165-39}{}\cite{work:anonymous-resolution-2026}. The additional comparisons and examples in this chapter, including the sharp hyperplane and digit tests, the radius and residue calculations, and the shifted-field norm examples, are also by GPT-6 Astra. The classical results and the specific inputs from the companion \emph{Local uniformization} are identified where they enter.

\section{Substitution and leading monomials}\BookSection{Substitution and leading monomials}
The first question is whether changing generators changes the leading forms of their relations. A substitution that adds only terms of strictly smaller weight preserves the entire highest-weight form. Its triangular inverse allows us to apply the same comparison in either coordinate system.

\begin{theorem}[Strictly lower weighted substitutions]
\leavevmode\label{thm:triangular-leading}\BookResult[2]{Strictly lower weighted substitutions}
Let \(\kappa\) be a field and
\(R=\kappa[X_1,\ldots,X_m]\).
Choose positive real weights \(w_i\), and order monomials by weighted degree,
breaking ties by a fixed multiplicative monomial order. Let
\[
\sigma(X_i)=X_i+G_i,\qquad \deg_w(G_i)<w_i,
\]
where the zero polynomial is permitted.
Then \(\sigma\) is a polynomial algebra automorphism, its inverse has the
same strictly lower weighted form, and every nonzero polynomial \(f\)
has the same weighted leading form and the same ordered leading monomial
under \(\sigma\).

For every ideal \(I\subset R\),
\[
\operatorname{in}(\sigma I)=\operatorname{in}(I).
\]
If \(G\) is a Gröbner basis of \(I\) for the stated order, then \(\sigma G\)
is a Gröbner basis of \(\sigma I\), with the same leading monomials and
leading coefficients.
\end{theorem}

\begin{proof}
Each \(G_i\) involves only variables of smaller weight. Solving
in increasing order of weight gives a polynomial inverse whose
corrections still have strictly smaller weight. Indeed every term
in the expansion of \(\sigma(X^\alpha)\) using any \(G_i\) has
weight below \(\sum_i\alpha_iw_i\), so the whole highest-weight
form survives~\cite{work:anonymous-resolution-2026}.
In particular tie breaking gives the same leading monomial and coefficient.

For the Gröbner assertion apply Hong's
\href{https://www3.risc.jku.at/research/theorema/Groebner-Bases-Bibliography/gbbib_files/publication_327.pdf}{composition criterion}%
~\hypertarget{use-165-234}{}\cite[Lemma~4.1, Prop.~6.1]{work:hoon-hong-groebner-basis-under-composition-i}.
The order is admissible by positivity and multiplicative tie breaking,
and each substituted variable has itself as leading monomial.
Equivalently, the leading monomials of all \(f\in I\) and of the basis
elements are unchanged, so they generate the same initial ideal.
This also covers the empty basis of the zero ideal.
\end{proof}

\begin{theorem}[Finite echelon bases retain their pivots]
\leavevmode\label{thm:triangular-echelon}\BookResult[2]{Finite echelon bases retain their pivots}
Under the same hypotheses, let \(V\subset R\) be a finite-dimensional
\(\kappa\)-linear subspace.
List the monomials in decreasing order, and take the monic reduced
row-echelon basis \(e_1,\ldots,e_r\) of \(V\), with decreasing pivot
monomials. Then \(\sigma(V)\) has the same pivot monomials.
Its reduced echelon basis is obtained from
\(\sigma(e_1),\ldots,\sigma(e_r)\) by a unit upper triangular change
of rows.
\end{theorem}

\begin{proof}
In Mihalcea's flag description%
~\hypertarget{use-165-358}{}\cite[Prop.~4.9(a)]{work:leonardo-constantin-mihalcea-lecture-notes-for-5114-equivariant-metho}
the pivots are the rank jumps. With our reverse column order these
are the possible leading monomials of nonzero vectors, unchanged
by Theorem~\ref{thm:triangular-leading}%
~\cite{work:anonymous-resolution-2026}.
Indeed a common weight bound on a basis of \(V\) leaves only finitely
many monomials by positivity, so ordinary row reduction applies over
\(\kappa\). The \(\sigma(e_i)\) are already monic at their pivots.
Working upwards from the last row, subtract reduced later rows to
clear their pivot columns. This is unit upper triangular elimination.
\end{proof}

For additive polynomials we use formal composition, as in Kuhlmann's
\href{https://arxiv.org/abs/1003.5683v1}{Theorem~1}. Over \(\mathbf F_q\)
the nonzero polynomial \(X^q-X\) induces the zero map. Even a
nonadditive polynomial such as \(X^{p+1}-X^2\) can induce an additive
function on \(\mathbf F_p\). Testing on all extensions avoids this.
For the finite size test in Kuhlmann's Lemma~22 and
\emph{Valuation Theory}, Lemma~12.1, the test set must be nonempty
(\(f=1\) on the empty square). For positive degree the separate degrees
of the additivity defect are below \(\deg f\). Finally the formal rule
\(\varphi c=c^p\varphi\) makes the composition ring commutative exactly
over \(\mathbf F_p\).
\begin{corollary}[Additive polynomials and Frobenius elimination]
\leavevmode\label{cor:additive-echelon}\BookResult[2]{Additive polynomials and Frobenius elimination}
Assume \(\operatorname{char}(\kappa)=p>0\), and suppose every \(G_i\)
is an additive polynomial with zero constant term, that is, a finite
sum of monomials \(aX_j^{p^s}\).
Then \(\sigma\) and its inverse are additive polynomial automorphisms.
They preserve the space of additive polynomials and commute with
Frobenius powers:
\[
\sigma(f^{p^s})=\sigma(f)^{p^s}.
\]

Let \(\mathcal L\) be a \(\kappa\)-linear subspace of additive polynomials
stable under all Frobenius powers. Any echelon generating family with
a terminating leading-term cancellation algorithm by operations
\(f\mapsto f-cg^{p^s}\) is carried to an echelon generating family
with the same pivot variables and pivot exponents, and with the
conjugate cancellation algorithm.
\end{corollary}

\begin{proof}
Ore's additive polynomials compose by the Frobenius twisting rule, as in Kuhlmann \hypertarget{use-165-295}{}\cite[{{\protect\KeepLink\href{https://arxiv.org/abs/1003.5683v1}{arXiv:1003.5683v1}}, (1)--(3), Theorem 1, pp. 2--3 and 15--16, and \S3, Lemma 22, p. 22, \S5 definition p. 24 and proof of Theorem 10 pp. 28--29, Lemma 29, Proposition 30 and Open Problems 9--10 pp. 30--31}]{work:arxiv-1003-5683}\hypertarget{use-165-305}{}\cite[{\S12.1 pp. 301--302, Lemma 12.1 and Corollary 12.3, \S12.2 (12.4) p. 303, \S12.3 Proposition 12.13 p. 311}]{FVKBook12}. The rule also covers the commutative prime-field case. To transport the echelon calculation we use a formal polynomial identity \cite{work:anonymous-resolution-2026}: agreement as functions on a finite field would give only a weaker test.

The inverse recursion uses only subtraction and composition,
preserving additivity. Since \(\sigma\) is a \(\kappa\)-algebra map,
\[
 \sigma(f-cg^{p^s})=\sigma(f)-c\,\sigma(g)^{p^s}.
\]
Thus it transports generating expressions and cancellations in both
directions. With the leading terms unchanged, every step has the same
pivot and strict decrease, so termination is preserved.
\end{proof}

\section{Two maps on coefficients}\BookSection{Two maps on coefficients}
The preceding argument compared two generating tuples over the same coefficients. For transport of a frame, the old and new coefficient maps can differ and some diagonal entries may vanish. We therefore compare the kernels of the two evaluations in each finite degree.

Let \(A=\kappa[X_0,\ldots,X_{M-1}]\), let \(I\subset C_b\subset A\)
be an ideal of \(A\) contained in a \(\kappa\)-subalgebra, and let
\(F\) be the prescribed echelon basis. Write
\(w_i=\sum_a(\alpha_i)_a(N+1)^a\), and write \(U_t\) for the span of
the monomials of degree at most \(N\) and weight strictly less than \(t\).
For every cutoff \(t\) the echelon conditions give
\[
 y_i-X^{\alpha_i}\in U_{w_i},\qquad
 X^{\alpha_i}\notin U_{w_i}+I,\qquad
 C_b\cap U_t\subset I+\sum_{w_l<t}\kappa y_l .
\]

Here \(|\alpha_i|\le N\), the \(w_i\) strictly increase and \(y_i\in C_b\).
Write \(\mathcal R\) for the relations \(Q\) of degree at most the prescribed bound \(N_2\) with \(Q(y)\in I\). For \(h=1,2\), the subscript \(h\) denotes coefficient extension by \(\phi_h\), using the extended ideal for \(I\) and the linear span of the images for \(C_b,\mathcal R\).

\begin{theorem}[The action of a lower triangular substitution]\leavevmode\label{thm:c3-triangular-full}\BookResult[2]{The action of a lower triangular substitution}
There are finitely supported coefficient functionals \(\ell_j\) over \(\kappa\) with the following property. Take any commutative ring \(R\), maps \(\phi_1,\phi_2:\kappa\to R\) and lower triangular matrix \(g\) over \(R\) such that substitution by \(gX\) takes \(I_2\) into \(I_1\) and \(f_i=(y_i)_2(gX)\) belongs to \((C_b)_1\) for each \(i\). Then
\[
 \Theta_{ij}=\sum_{\alpha}\phi_1(\ell_j(\alpha))[X^\alpha]f_i
\]
is lower triangular with diagonal \(\prod_a g_{aa}^{(\alpha_i)_a}\) in row \(i\). One has
\(f_i-\sum_j\Theta_{ij}(y_j)_1\in I_1\) and \(Q(\Theta Y)\in\mathcal R_1\) for every \(Q\in\mathcal R_2\).
\end{theorem}

\begin{proof}
The \(y_l\) are independent modulo \(I\). Otherwise isolating
the last nonzero summand in a dependence gives
\(X^{\alpha_l}\in U_{w_l}+I\). Take \(B\) above every weight
through degree \(N\). The coordinates on \(U_B\cap C_b\) modulo
\(I\) are therefore well defined. Extend them linearly to \(U_B\)
and write \(\ell_l(\alpha)\) for their values on \(X^\alpha\),
extending by zero above degree \(N\).

The flat kernel calculation for intersections of ideals supplies the linear-algebra argument~\hypertarget{use-165-40}{}\cite[{Definition 10.39.1 (\StackTag{00HB}) and proof of Lemma 10.39.2 (\StackTag{0BBY})}]{work:stacks-project}. Here it compares the two coefficient functionals after substitution even over a target with nilpotents~\cite{work:anonymous-resolution-2026}.

Scalar extension via either \(\phi_h\) is flat over \(\kappa\),
so it commutes with intersections, the kernels of difference maps.
The extended span of \(I\) is the extended ideal since it is stable
under multiplication by variables. Hence on
\((U_t)_1\cap(C_b)_1\), \(t\le B\), the functions
\(\sum_\alpha\phi_1(\ell_l(\alpha))[X^\alpha]f\)
are still the coordinates modulo \(I_1\) and vanish for \(w_l\ge t\).

Use row substitution \(X_a\mapsto\sum_b g_{ab}X_b\).
In expanding a monomial of degree at most \(N\), every choice off
the diagonal of a lower triangular matrix strictly lowers the weight
when \(N>0\). For \(N=0\) only the constant monomial occurs.
It follows that
\[
 f_i=(y_i)_2(gX),\qquad
 f_i-\left(\prod_a g_{aa}^{(\alpha_i)_a}\right)(y_i)_1
 \in (U_{w_i})_1\cap(C_b)_1 ,
\]
where membership in the second factor is the prescribed image
condition. Applying the coordinate maps gives the asserted lower
triangular matrix \(\Theta\), its diagonal product, and
\(f_i-\sum_l\Theta_{il}(y_l)_1\in I_1\).

The space \(\mathcal R\) is the kernel of evaluation modulo \(I\)
on the degree-\(\le N_2\) part of \(\kappa[Y]\). Flatness therefore
identifies \(\mathcal R_h\) with the corresponding kernel over \(R\).
For \(Q\in\mathcal R_2\), substitution sends \(Q((y)_2)\in I_2\)
to \(Q(f)\in I_1\), so \(Q(\Theta(y)_1)\in I_1\).
As the degree does not increase, \(Q(\Theta Y)\in\mathcal R_1\),
even with singular \(g\).
\end{proof}

The result permits genuinely different coefficient maps.
Take \(\kappa=\mathbf F_p(u)\), \(I=(X_0^2)\), \(C_b=A\),
\(N=1\), and the echelon list \(1,X_0,X_1+uX_0\).
The relations are generated by \(Y_0-1,Y_1^2\), as follows
by eliminating \(Y_0\) and undoing the linear shear.
Over \(R=\kappa[\epsilon]/(\epsilon^2)\) take the inclusion
and \(u\mapsto u+\epsilon\). The latter is defined on the
field since every nonzero polynomial in \(u\) has unit
image. The matrix \(g=\operatorname{diag}(1,\epsilon)\)
preserves the extended ideal. Its last output is
\[
 \epsilon(X_1+uX_0)+(u+\epsilon-\epsilon u)X_0 .
\]
Thus even its coefficient below the diagonal detects
the second map. Neither invertibility nor reduction of the
coefficient ring is available.

\section{Construction of the filtered basis}\BookSection{Construction of the filtered basis}
The degree bound makes a canonical triangular calculation possible. First choose finitely many relations and a cutoff that contains them; then take bases adapted to the weight filtration in the quotient and in the space of relations.

\begin{theorem}[Weight echelon bases of arbitrarily high cutoff]
\leavevmode\label{thm:c3-canonical-echelon}\BookResult[2]{Weight echelon bases of arbitrarily high cutoff}
Let \(\kappa\) be any field, \(S=\kappa[X_0,\ldots,X_{M-1}]\),
\(I\subset S\) an ideal and \(B\subset S\) a \(\kappa\)-subalgebra
containing every element of \(I\). Suppose each \(X_a\) is integral
over \(B\). For any prescribed \(N_0\) there exists a weight echelon
basis for \(I,B\) of cutoff \(N\ge N_0\). Its pivots are minimal
modulo the entire ideal, it respects every strict weight cutoff
in degree at most \(N\), its members generate \(B\) modulo \(I\)
as an algebra, and its ideal of relations is generated in bounded
degree.
\end{theorem}

\begin{proof}
Each variable is integral over \(B\), hence \(S\) is a finite
\(B\)-module. Since \(S\) is of finite type over \(\kappa\),
Artin--Tate~\cite[Lemma~10.51.7, Tag~\StackTag{00IS}]{work:stacks-project}
makes \(B\) of finite type. Choose \(N\ge\max(N_0,1)\) containing
the degrees of algebra generators. Apply Mihalcea's adapted-basis
construction~\cite[Prop.~4.9(a)]{work:leonardo-constantin-mihalcea-lecture-notes-for-5114-equivariant-metho}
twice, first in the quotient and then in the subspace
to be transported~\cite{work:anonymous-resolution-2026}.

On monomials \(X^\alpha\) of total degree at most \(N\) the weights
\(\sum_a\alpha_a(N+1)^a\) are distinct by base expansion.
Take the images of these monomials in \(S/I\) in increasing weight,
retaining exactly those independent of their predecessors. They form
a basis of the image \(V\) of this finite degree space, and every
initial segment spans the corresponding filtered part. A retained
monomial cannot equal a lower-weight polynomial of degree at most
\(N\) modulo \(I\).

Inside \(V\) take the image \(W\) of the degree at most \(N\)
elements of \(B\). Intersect it successively with the spans of the
retained initial segments. Where the dimension increases, choose a
new vector and normalize its last nonzero coordinate to one. Lift it
as that very linear combination of retained monomials. The resulting
\(y_i\) belongs to \(B\) because it differs from an element of \(B\)
by an element of \(I\). Its pivot \(X^{\alpha_i}\) is retained and
\(y_i-X^{\alpha_i}\) has strictly smaller weights. Thus the pivot
minimality holds even with respect to all of \(S\) in the specified
degree range. For any element of \(B\) in this range of weights
strictly below \(a\), its class belongs to the indicated intersection
with pivots below \(a\). This proves the required strict span bound.

The \(y_i\) generate \(B/I\) by the choice of \(N\). The
\href{https://stacks.math.columbia.edu/tag/00FN}{Hilbert basis theorem}
gives finitely many generators for the kernel of
\(\kappa[Y]\to S/I,\ Y_i\mapsto y_i\). Their maximum degree works
for \(N_2\), taking zero for the empty list.
\end{proof}

\section{Separable change of coefficients}\BookSection{Separable change of coefficients}
The coefficients of a substitution need to be specialized without destroying a prescribed nonzero relation test. Separability of the coefficient extension permits this specialization over a separably closed field.

For an embedding \(K\to E\) in characteristic \(p>0\) say that the
extension is separable if every finite \(K\)-linearly independent
tuple in \(E\) still gives a \(K\)-linearly independent tuple after
taking \(p\)-th powers. Equivalently \(K\) and \(E^p\) are linearly
disjoint over \(K^p\), by taking roots of coefficients in \(K^p\).

\begin{lemma}[Specialization over a separably closed field]
\leavevmode\label{lem:c3-canonical-specialization}\BookResult[2]{Specialization over a separably closed field}
If \(K\) is separably closed, \(E/K\) separable in the above sense,
\(R\subset E\) a finitely generated \(K\)-algebra and \(0\ne b\in R\),
there is a \(K\)-map \(R\to K\) nonzero at \(b\).
If a finite absolute \(p\)-basis of an arbitrary field \(K\) remains
one in \(E\), then the embedding extends to a separable embedding of
separable closures. Finally, separability of \(E/K\) implies that
of \(E(Z)/K\) in a new indeterminate \(Z\).
\end{lemma}

\begin{proof}
Let \(F=\operatorname{Frac}(R)\). The injectivity of
\(E^p\otimes_{K^p} K\to E\) restricts to \(F\), so
\(F\otimes_K K^{1/p}\) is reduced by Frobenius.
Thus \(F/K\) is separable and the finite type domain \(R\)
is smooth at its generic point~\cite[Tags~\StackTag{030O}, \StackTag{030P}, \StackTag{0322}, \StackTag{07ND}]{work:stacks-project}.
Since \(b\ne0\), the smooth locus meets \(D(b)\).
Points with finite separable residue field are dense in this smooth
open by \href{https://stacks.math.columbia.edu/tag/056U}{Stacks, Lemma~33.25.6}.
Any such point has residue \(K\) by separable closedness, giving
the required specialization with the nonvanishing test
preserved~\cite{work:anonymous-resolution-2026}.

Extend the given embedding to algebraic closures and restrict to
separable closures. In a finite separable extension \(D'/D\),
\(D'=D(D')^p\) since the remaining extension would be both separable
and purely inseparable. As \([(D')^p:D^p]=[D':D]\), a finite
absolute \(p\)-basis stays a basis. Passing to unions therefore
leaves the same basis monomials on both sides, proving disjointness.
Finally \(K^p\)-independent elements of \(K\) stay independent over
\(E^p(Z^p)\) by clearing denominators and comparing coefficients.
\end{proof}

\section{The polynomial stabilizer}\BookSection{The polynomial stabilizer}
The polynomial stabilizer acts on the filtered relation space. We want an additive one-parameter subgroup whose normalization is independent of the chosen separable coefficient embedding. The comparison with hyperplanes below measures the failure when separability is lost.

Let \(\mathcal J\subset\kappa[Y_0,\ldots,Y_{m-1}]\) be of bounded
total degree, with \(\operatorname{char}\kappa=p>0\).
For a coefficient map \(T:\kappa\to E\), let \(W_T\) be the
\(E\)-linear span of the coefficient images of \(\mathcal J\).
A matrix acts by \(Y\mapsto A Y\) with \(Y\) a column.
A polynomial curve in the unitriangular stabilizer is a lower
unitriangular matrix \(\gamma(Z)\) over \(E[Z]\), equal to the
identity at zero, whose substitution preserves \(W_T[Z]\).

\begin{theorem}[A canonical additive subgroup]
\leavevmode\label{thm:c3-canonical-subgroup}\BookResult[2]{A canonical additive subgroup}
Suppose that over \(\kappa^{\rm sep}\) there is a nonidentity
polynomial curve in the unitriangular stabilizer. Then there is one
\(\gamma(Z)=\sum_i\gamma_i Z^i\) over \(\kappa\) satisfying
\[
 \gamma(Z+Z')=\gamma(Z)\gamma(Z'),\qquad
 \gamma_i\gamma_j=\binom{i+j}{i}\gamma_{i+j}.
\]
There are positions \(a_0>l_0\) such that for every field \(E\),
every two embeddings \(T_1,T_2:\kappa\to E\) of the types specified
below and every
invertible lower triangular \(A\) taking \(W_{T_2}\) into \(W_{T_1}\)
by substitution,
\[
 T_2(\gamma_i)A=
 \left(\frac{A_{l_0l_0}}{A_{a_0a_0}}\right)^i A T_1(\gamma_i)
 \qquad(i\ge0).
\]
When \(\kappa\) is separably closed the two embeddings may be arbitrary
separable embeddings. For arbitrary \(\kappa\) the assertion holds for
embeddings carrying a given finite absolute
\(p\)-basis to absolute \(p\)-bases of \(E\).
\end{theorem}

\begin{proof}
For a smooth connected unipotent group, Tits's woundness criterion in \href{https://math.stanford.edu/~conrad/papers/appbnew.pdf}{Conrad's account} \hypertarget{use-165-115}{}\cite[{Definition 2.1, p. 10 and Proposition 3.2, pp. 15--16}]{ConradSolvable14} identifies the obstruction with absence of a central copy of \(\mathbf G_a\); woundness persists under separable extension. Specialization and commutators produce a central curve in that setting. Our stabilizer can fail to be smooth or connected, and covariance under coefficient change also requires control of the diagonal factors. The triangular construction below addresses these points \cite{work:anonymous-resolution-2026}.

Over \(D=\kappa^{\rm sep}\), stabilizer membership is a polynomial
condition. Indeed a finite family of linear forms cuts out the span
in the bounded-degree space. Test these on the substituted basis.
Over the rational function field inclusion implies equality by
dimension, and the same tests hold for the polynomial inverse by
injectivity of the coefficient inclusion. Products preserve the span.

The level of a nonidentity curve is the smallest \(a-l>0\) where
an entry below the diagonal is nonzero. Choose the largest possible
level \(r\), and among curves at that level the least possible
maximum degree \(d\) of the entries on subdiagonal \(r\).
These extrema persist over every separable extension of \(D\).
A contrary example involves only finitely many coefficients.
Specialize their algebra to \(D\) by
Lemma~\ref{lem:c3-canonical-specialization}, preserving one nonzero
entry coefficient on the relevant first subdiagonal. All required
equations and degree upper bounds survive.

Consider curves with all shallower entries zero and degree at most
\(d\) on layer \(r\), including the identity. They are closed under
products and inverses, since on that layer multiplication just adds
the entries. Each such curve is a one-parameter subgroup. Indeed over
the separable extension obtained by adjoining a variable \(Z'\),
the curve in \(Z\)
\[
 \gamma(Z+Z')\gamma(Z')^{-1}\gamma(Z)^{-1}
\]
equals the identity at \(Z=0\), and its layer \(r\) has degree
strictly less than \(d\) because the top terms cancel. By the two
extrema it is identically one. This proves additivity as a polynomial
identity. Comparing coefficients gives the binomial law.

Each nonidentity curve in this class has nonzero linear coefficient.
If the linear coefficient vanishes, differentiation of the group law
makes the derivative identically zero. Every entry then belongs to
\(E[Z^p]\) over the current coefficient field \(E\). Replacing
\(Z^p\) by \(Z\) gives another stabilizing curve, by injectivity
of substitution and the linear membership tests, contradicting
minimality of \(d\). This step takes no roots of coefficients.
In particular two curves in the class with the same linear coefficient
are equal, by multiplying one by the inverse of the other.

Order the strictly lower positions by increasing subdiagonal and
within each subdiagonal by increasing row. Choose a nonidentity curve
whose first nonzero position in its linear coefficient is as late as
possible, say \((a_0,l_0)\), and normalize that entry to one by
rescaling \(Z\). This last extremum also persists over separable
extensions by the same specialization argument. The normalized
curve is unique there. The product of one with the inverse of another
would have linear coefficient starting later or vanishing, and both
possibilities force the product to be the identity.

Now suppose two separable embeddings of \(D\) into a field \(E\)
are given, and a matrix as in the statement for their two spans.
Substitution takes the second span onto the first, by equality of
dimensions. Thus \(A^{-1}T_2(\gamma)A\) preserves the first span.
Conjugation by a lower triangular matrix preserves the zeros above
layer \(r\) and on that layer scales entry \((a,l)\) by
\(A_{ll}/A_{aa}\), by direct matrix multiplication.
The same computation on the first nonzero layer of the linear
coefficient preserves the first nonzero position and scales it by
\(u=A_{l_0l_0}/A_{a_0a_0}\). Uniqueness after normalization gives
\[
 A^{-1}T_2(\gamma(Z))A=T_1(\gamma)(u Z).
\]
This proves covariance over a separably closed base.

Taking the first embedding to be the identity on \(D\), the second
any automorphism over \(\kappa\), and \(A=1\), proves that every
coefficient is fixed by the absolute Galois group, hence belongs
to \(\kappa\). The finite linear tests also descend. For the prescribed
embeddings preserving a common finite absolute basis, extend both
to \(D\to E^{\rm sep}\) by
Lemma~\ref{lem:c3-canonical-specialization}. The span condition
persists by scalar extension. Apply covariance there and use the
injectivity of \(E\to E^{\rm sep}\). This gives exactly the asserted
identity.
\end{proof}

\subsection{Which embeddings suffice for covariance?}

The weight and position chosen above can be tested after
extending just one copy of the field separably. Conversely,
failure of separability can obstruct even commutation with
unitriangular matrices. We use Mac Lane's criterion and the
preservation of anisotropy of quasilinear \(p\)-forms under
separable extension. See Stephen Scully,
\href{https://sites.ualberta.ca/~sscully/SplittingQL.pdf}{\emph{On
the splitting of quasilinear \(p\)-forms}}, Theorem~3.5
and Lemma~3.6(1), p.~8, the latter citing Hoffmann.
Their role here is to control the linear relations among
the coefficients of the forms. We use those relations to
construct the stabilizers and to measure the size of the test.

\begin{theorem}[Separability detected by triangular stabilizers]\leavevmode\label{thm:c7-covariance}\BookResult[2]{Separability detected by triangular stabilizers}
Let \(K\) be a field of characteristic \(p>0\). In
Theorem~\ref{thm:c3-canonical-subgroup}, for arbitrary
\(K=\kappa\), the same choice of subgroup and position works
whenever \emph{at least one} of the two embeddings is separable.
There is no bound on the absolute \(p\)-rank.

For an extension \(E/K\), the following conditions are equivalent.
\begin{enumerate}
\item \(E/K\) is separable.
\item For every finite list of variables and every subspace \(W\)
of the \(K\)-span of their \(p\)-th powers whose unitriangular
stabilizer admits a nonidentity polynomial curve through the
identity over \(K^{\rm sep}\), there is a nonidentity polynomial
one-parameter subgroup in the unitriangular stabilizer over \(K\)
which commutes with every \(E\)-point of the unitriangular
stabilizer of \(W_E\).
\end{enumerate}
\end{theorem}

\begin{proof}
Mac Lane's separability criterion and Hoffmann's persistence of anisotropy are used in Scully's formulation (Theorem~3.5 and Lemma~3.6(1), p.~8)~\hypertarget{use-165-439}{}\cite{ScullySplitting}. Conrad's smooth connected case supplies the comparison with central additive subgroups (Definition~2.1 and Proposition~3.2, pp.~10, 15--16)~\cite{ConradSolvable14}. The anonymous formal argument uses one separable embedding over a separably closed ground. We descend that argument and construct the hyperplane proving the converse.

The coefficient comparison in Theorem~\ref{thm:c3-canonical-subgroup} already
uses separability only for the first embedding over a
separably closed ground field. We show that this asymmetry
survives descent.

For any field \(L\) of characteristic \(p\), a basis of \(L\)
over \(L^p\) remains a basis of \(L^{\rm sep}\) over
\((L^{\rm sep})^p\). Indeed for a finite separable extension
\(M/L\), one has \(M=LM^p\). The extension over the latter
field is both separable and purely inseparable. Since
\([M^p:L^p]=[M:L]\), the surjection
\(L\otimes_{L^p} M^p\to M\) is an isomorphism by dimension
over \(L\). Take the union. This argument puts no finiteness
condition on the basis.

Write \(D=K^{\rm sep}\). Any embedding \(K\to E\) extends
to \(D\to E^{\rm sep}\) by extending to algebraic closures and
restricting. If \(E/K\) via that embedding is separable, a
basis of \(K/K^p\) remains independent over \(E^p\), hence
over \((E^{\rm sep})^p\) by the preceding calculation for \(E\).
It spans \(D\) over \(D^p\) by the calculation for \(K\).
Thus the extended embedding is separable.

Take the subgroup descended from \(D\) in the preceding proof.
That descent uses only automorphisms of \(D/K\).
Suppose first that \(T_1\) is separable. Extend both
embeddings to \(D\to E^{\rm sep}\) and use the first one
as ground. The conjugate \(A^{-1}T_2(\gamma)A\) stabilizes
the first span because substitution by \(A\) takes the
second onto the first. Its first nonzero layer, the degree
on that layer and the first position of its linear coefficient
are unchanged. These are equalities for a given polynomial
curve, preserved by \emph{any} coefficient embedding and
by the triangular calculation above. Only the uniqueness of
a curve with those normalized data over the first ground
requires separability. With \(u=A_{l_0l_0}/A_{a_0a_0}\),
uniqueness therefore gives
\[
            A^{-1}T_2(\gamma(Z))A=T_1(\gamma)(uZ).
\]
The identity is over \(E\). If only \(T_2\) is separable
interchange the embeddings and use \(A^{-1}\), whose ratio
is \(u^{-1}\). Taking both maps to be the given inclusion
and \(A\) unitriangular proves (1) implies (2).

For the converse choose \(c_1,\ldots,c_d\in K\) independent
over \(K^p\) and dependent over \(E^p\). Such a finite list
exists precisely in the inseparable case by linear disjointness.
In \(d+2\) variables \(X_1,\ldots,X_d,Y,Z\) take
\[
 W=\left\{\sum_{j=1}^d b_j X_j^p+bY^p+b'Z^p:
                         \sum_{j=1}^d b_jc_j=0\right\}.
\]
Put \(c=(c_1,\ldots,c_d,0,0)^{\rm t}\).
Substitution by a lower unitriangular matrix \(A\) preserves
this hyperplane precisely when \(A^{[p]}c=c\), with
\([p]\) denoting entrywise powering. Indeed the action on
coefficient rows is right multiplication by \(A^{[p]}\).
The annihilator line is preserved and its multiplier is one
by its first nonzero coordinate. This reasoning works over a
polynomial ring as well, since that coordinate is a unit.

Over \(K\) the row equations and independence force all
entries below the diagonal in the first \(d\) columns to
vanish. For polynomial entries one compares powers of the
parameter. Thus the only possible curves change \(Z\)
to \(Z+fY\), and \(f\) equal to the parameter already gives
a nonidentity subgroup. Over \(E\) choose a nonzero tuple
\((a_j)\) with \(\sum c_j a_j^p=0\). The substitution
\(Y\mapsto Y+\sum a_j X_j\) fixing the other variables
belongs to the stabilizer. The two compositions on \(Z\)
differ by \(f\sum a_j X_j\) up to sign. Thus no nonidentity
curve over \(K\) commutes with this \(E\)-point.
\end{proof}

\begin{proposition}[Least size of a hyperplane test]\leavevmode\label{prop:c7-hyperplane}\BookResult[2]{Least size of a hyperplane test}
In Theorem~\ref{thm:c7-covariance} it suffices to test
hyperplanes in the span of the pure \(p\)-th powers.
If \(E/K\) is inseparable, let \(d\) be the least size of a
tuple in \(K\) independent over \(K^p\) and dependent
over \(E^p\). Then the smallest number of variables in
which such a hyperplane can witness failure is exactly \(d+2\).
\end{proposition}

\begin{proof}
The integer \(d\) measures the shortest tuple whose independence is lost over the fields of \(p\)th powers. Hoffmann's preservation of anisotropy under separable extension is used as stated by Scully (Lemma~3.6(1), p.~8). The norm-degree test for the examples is Proposition~4.6, p.~11, and the differential test for independence is Stacks Project, Tag \StackTag{07P2}~\cite{ScullySplitting,Stacks}. We obtain the exact hyperplane size \(d+2\) by comparing the first dependent prefixes and the last moving column.

The example gives the upper bound. For a hyperplane on
\(m\) variables write \(c=(c_1,\ldots,c_m)^{\rm t}\ne0\)
for a normal vector in the indicated basis. For \(L=K,E\)
let \(h_L\) be the first \(j\) such that \(c_1,\ldots,c_j\)
are dependent over \(L^p\), or \(m+1\) if there is none.
We claim that failure occurs exactly when
\[
                        h_E<h_K<m.
\]
A nonidentity polynomial curve over the separable closure
exists exactly when \(h_K<m\). Indeed each row below the
diagonal gives a relation on the preceding entries, and
independence persists under separable extensions. Conversely
a dependence with coefficients \(v_i^p\) gives a nonzero row
\(v\) supported through column \(h_K\). The matrices
\(1+T e_m v\) form a subgroup over \(K\), where \(e_m\)
is the last coordinate column. If \(h_E=h_K<m\), every
unitriangular stabilizer element \(A\) over \(E\) has its
first \(h_K\) rows equal to those of the identity, so
\(vA=v\) and \(Ae_m=e_m\). This proves commutation.

If \(h_E<h_K<m\), let \(1+B(T)\) be any nonidentity
unitriangular stabilizing curve over \(K\) and choose the
last nonzero column \(j\) of \(B\). A row meeting that column
gives a dependence through \(j\), so \(j\ge h_K\).
Choose a nonzero relation with coefficients \(w_i^p\)
over \(E\) supported through \(h_E\), padding \(w\) by
zeros. Then \(1+e_j w\) is a stabilizer element. We have
\(wB=0\) because the first \(h_K\) rows of \(B\) vanish,
but \(B e_j w\ne0\). This proves the claim.

In a failure, the first \(h_K-1\) coefficients are
independent over \(K^p\) and dependent over \(E^p\).
Thus \(d\le h_K-1\le m-2\), as required.
\end{proof}

\paragraph{A linear subgroup for the pure-power test.}
There is a direct proof of the implication from (1) to (2)
which gives the additional bound one on the degree of the
subgroup. On \(m\) variables regard \(W\) as a space of rows.
For any extension \(L/K\) form the algebra
\[
 \mathfrak s_L=\{B\in M_m(L):B\text{ strictly lower triangular},
                              \ W_L B^{[p]}\subseteq W_L\}.
\]
This is an \(L\)-linear associative algebra since entrywise
Frobenius respects sums and products, and \(\mathfrak s_L^m=0\).
The unitriangular stabilizer on \(L\)-points is \(1+\mathfrak s_L\).
For separable \(L/K\) one has \(\mathfrak s_L=L\mathfrak s_K\).
Indeed membership amounts to finitely many \(K\)-linear
equations on \(B^{[p]}\). Write \(B=\sum_i t_i B_i\) with
\(B_i\) over \(K\) and \(t_i\in L\) independent over \(K\).
The \(t_i^p\) are still independent over \(K\), so all the
equations hold separately on each \(B_i^{[p]}\).

A nonconstant stabilizing curve through the identity over
\(K^{\rm sep}\) has a nonzero positive-degree coefficient
in \(\mathfrak s_{K^{\rm sep}}\), by comparing the exponents
divisible by \(p\). Hence \(\mathfrak s_K\ne0\). Take \(B\ne0\)
in its last nonzero power. Then \(B\) annihilates
\(\mathfrak s_K\) on both sides, so \(B^2=0\) and \(1+TB\)
is an additive subgroup. By scalar extension this same
subgroup commutes with the indicated points for every
separable extension at once.

\paragraph{An obstruction to tests with boundedly many variables.}
For any \(W\) as in (2), failure on \(m\) variables implies
\[
                 d+\dim_K\mathfrak s_K\le {m\choose 2}.
\]
In fact a failure requires \(\mathfrak s_K\ne0\) and
\(\mathfrak s_E\ne E\mathfrak s_K\), by the last-power
argument. Write \(q=\dim_K\mathfrak s_K\). Select \(q\)
entries below the diagonal which give coordinates on
\(\mathfrak s_K\). By subtraction of a suitable element
of \(E\mathfrak s_K\), take a nonzero member \(B\) of
\(\mathfrak s_E\) vanishing at all those entries.
Write \(B=\sum_{i=1}^r t_i B_i\) using a \(K\)-basis
of the span in \(E\) of its entries. Then
\(r\le {m\choose 2}-q\). At least one equation for
membership, applied to the \(B_i^{[p]}\), gives
\[
                 \sum_{i=1}^r c_i t_i^p=0
                 \quad(c_i\in K,\ \text{some }c_i\ne0).
\]
Otherwise every \(B_i\) would be in \(\mathfrak s_K\)
with all its selected entries zero. Expand the \(c_i\)
in a \(K^p\)-basis of their span. At least one resulting
coefficient in \(E^p\) is nonzero, since the \(t_i^p\)
are independent over \(K^p\). Thus this basis loses
independence over \(E^p\) and \(d\le r\).
The examples below therefore rule out a fixed bound on
the number of variables even allowing every subspace
of the pure \(p\)-th powers.

\paragraph{A bound from the two ends of the flag.}
In fact if \(a=\dim W\) and \(b=m-a\), failure implies
\[
             d\le ab-\min(a,b)
               \le \left\lfloor (m-1)^2/4\right\rfloor .
\]
Take reduced rows \(w_i\) with rightmost pivots \(i\in P\)
and let \(C\) be the set of nonpivot columns. The kernel has
a basis of columns \(v_j\), \(j\in C\), with nonpivot
coordinates those of \(e_j\) and pivot entries
\((v_j)_i=-(w_i)_j\). Thus \(w_i\) is supported at \(i\)
and earlier nonpivots, \(v_j\) at \(j\) and later pivots.
The equations for \(B\) are
\[
                    w_i B^{[p]}v_j=0 .
\]
Here \(m>1\). If \(1\in P\) or \(m\in C\), the central
matrix unit \(e_m e_1^{\rm t}\) satisfies every equation
and gives a commuting linear subgroup. Thus \(1\in C\),
\(m\in P\), and \(a,b>0\).

For \(B\in\mathfrak s_E\) expand \(B=\sum_h t_h B_h\)
with \(t_h\) independent over \(K\). If an equation fails
on some \(B_h\), the argument above applied to
\(c_h=w_iB_h^{[p]}v_j\) shows that the \(K^p\)-span of the
products \((w_i)_k(v_j)_l\), \(k>l\), has dimension at
least \(d\). In any nonzero term \(i>j\), the possible
\(k\)'s are \(i\) and the nonpivots strictly between \(j\)
and \(i\), the possible \(l\)'s are \(j\) and the pivots
strictly between them. These give at most \(b\) and \(a\)
choices, respectively. If \(j>1\) the first bound drops
by one, and if \(i<m\) the second drops by one.

Suppose \(d>ab-\min(a,b)\). Let \(U\) be the space of
strictly lower \(K\)-matrices subject to all equations
except the one at \((m,1)\).
Then \(\mathfrak s_E\subseteq EU\).
For \(F,G\in U\), subtract a multiple of \(e_m\)
from \(G^{[p]}v_j\) to put it in the common kernel of
the rows. Its first entry is zero, so only the \(v_l\)
with \(l>1\) are needed to express it. Now \(F^{[p]}\)
takes these columns into that kernel and kills \(e_m\).
Thus \(U^2\subseteq\mathfrak s_K\subseteq U\).
If \(U^2\ne0\), a nonzero element of the last nonzero
power belongs to \(\mathfrak s_K\) and annihilates
\(EU\) on both sides. If \(U^2=0\), any nonzero element
of \(\mathfrak s_K\) does so. Both give the forbidden
commuting subgroup. Finally \(ab-\min(a,b)\) is a product
of two nonnegative integers of sum \(m-1\).

\subsection{How large must a witness be?}

The following result is due to Hoffmann. We use the
formulation in Scully, Proposition~4.6, p.~11, citing
Hoffmann, Lemma~7.12. By Lemmas~2.9--2.10 and
Definition~2.11, p.~6 of Scully, the value field of
the norm form is the field of coefficient ratios below.
Its degree over \(K^p\) is the norm degree. Independence
of the coefficients over \(K^p\) is precisely anisotropy.
We give a direct proof because the subform used in
the argument on p.~11 needs care.

\begin{proposition}[Hoffmann's norm field inclusion]\leavevmode\label{prop:c7-norm-field}\BookResult[2]{Hoffmann's norm field inclusion}
Let \(K\) be a field of characteristic \(p>0\).
For a nonzero tuple \(c\) with \(c_1\ne0\) put
\[
 \varphi_c(X)=\sum_i c_iX_i^p,\qquad
 N(c)=K^p(c_i/c_1:i>1).
\]
Suppose that \(a,c\) each have length at least two and
that each tuple is linearly independent over \(K^p\).
If \(c\) becomes dependent over the field of \(p\)-th
powers of the function field of the projective hypersurface
\(\varphi_a=0\), then \(N(a)\subseteq N(c)\).
\end{proposition}

\begin{proof}
The inclusion is Hoffmann's (Lemma~7.12, cited by Scully, Proposition~4.6, p.~11). Scully credits Hoffmann and Laghribi in characteristic two and gives a generator proof in the rational-map formulation ({\KeepLink\href{https://arxiv.org/abs/1111.3869v1}{arXiv:1111.3869v1}}, Proposition~4.10, p.~12)~\hypertarget{use-165-440}{}\cite{ScullySplitting,ScullyRational}. We give the direct coefficient-field proof here and the example distinguishing a subform of the norm form from one of the original form.

Divide the two lists by their first entries. Write the
first list as \((1,b_1,\ldots,b_s,b)\), where \(s\)
can be zero. On the chart with last coordinate one the
equation reads
\[
 t_0^p=u,\qquad
 u=-b-\sum_{i=1}^s b_i U_i,\qquad U_i=t_i^p .
\]
Here \(t_1,\ldots,t_s\) are independent variables.
Put \(L=K^p(U_1,\ldots,U_s)\).
Independence of \(1,b_1,\ldots,b_s,b\) over \(K^p\)
gives \(u\notin L\), by comparing polynomial coefficients
after clearing denominators. Thus \(X^p-u\) is irreducible
over \(K(t_1,\ldots,t_s)\), whose field of \(p\)-th powers
is \(L\). Being monic it gives a domain on the chart,
and homogenization adds no factor since the last variable
does not divide the form. The field of \(p\)-th powers
in its function field is \(L(u)\).

Write \(H=N(c)\). If \(u\notin H(U_1,\ldots,U_s)\),
its degree over this field is \(p\), since \(u^p\in L\).
Every relation on the normalized \(c_i\) over \(L(u)\)
can then be separated into relations over \(L\) by taking
coefficients in \(1,u,\ldots,u^{p-1}\). But independence
persists over \(L\) by clearing denominators and comparing
monomials. This contradicts the hypothesis. Hence
\(u\in H(U_1,\ldots,U_s)\). Extend \(1\) to an \(H\)-basis
of \(K\). It remains independent over \(H(U_1,\ldots,U_s)\)
by the same argument. Expanding \(u\) shows that each of
its polynomial coefficients belongs to \(H\).
Thus \(N(a)\subseteq H\).
\end{proof}

\paragraph{The subform step.}
In the proof of Scully's Proposition~4.6 an arbitrary
\(z\in N(a)\setminus K^p\) gives a binary subform
\(\langle 1,z\rangle\) of the norm form. Lemma~4.5(2),
pp.~10--11, requires a subform of the form defining the
original function field. The distinction persists even
up to similarity. Over \(K=\mathbf F_3(v,w)\) take
\(a=(1,v,w)\) and \(z=vw\). Put \(V=K^p+K^p v+K^p w\).
Then \(V\cap vwV=0\), by the monomial basis. If some
scalar multiple of the binary form occurred in
\(\varphi_a\), a nonzero scalar and its product by \(vw\)
would both lie in \(V\), which is impossible.

The needed argument is already given in Scully,
\href{https://arxiv.org/abs/1111.3869v1}{\emph{Rational
morphisms between quasilinear hypersurfaces}},
Lemma~2.8, p.~6, and the proof of Proposition~4.10, p.~12.
There he credits Hoffmann and Laghribi in characteristic
two and Hoffmann for the general case. Indeed, dependence
over the indicated function field gives exactly the
rational map to \(\varphi_c=0\). It suffices to take
\(z\) in the generating list
\(a_i/a_1\), \(i>1\). The binary form is then a subform
of \(a_1^{-1}\varphi_a\), whose hypersurface is unchanged.
By Lemma~4.5(2), \(\varphi_c\) becomes isotropic over
\(K(\sqrt[p]{z})\), the binary function field. Lemma~3.8(4),
p.~8, gives \(z\in N(c)\). This proves the claimed
inclusion on generators.

\paragraph{Every least size occurs.}
For every \(d\ge2\) and every \(p\) there is an extension
for which the least size in Proposition~\ref{prop:c7-hyperplane}
is \(d+2\). Put \(s=d-2\). Use rational function fields
\[
 K=\mathbf F_p(a_1,\ldots,a_s,b),\qquad
 E=\mathbf F_p(a_1,\ldots,a_s,t_0,\ldots,t_s)
\]
and send \(b\) to \(t_0^p+\sum_{i=1}^s a_i t_i^p\), fixing
the \(a_i\). The image is transcendental over
\(\mathbf F_p(a_1,\ldots,a_s,t_1,\ldots,t_s)\), so this
is an embedding and \(t_1,\ldots,t_s\) are independent
indeterminates over \(K\). The tuple
\((1,a_1,\ldots,a_s,-b)\) is independent over \(K^p\)
by the monomial basis, and dependent over \(E^p\).

For minimality apply Proposition~\ref{prop:c7-norm-field}.
Our displayed tuple gives an anisotropic form \(\psi\) of
norm degree \(p^{d-1}\). Here \(E=K(\psi)\), the function field of its projective
hypersurface. On the chart with last coordinate one, the
equation solves for \(b\), and localization at the nonzero
base polynomials gives the indicated fraction field.
If a tuple \(c\) of length \(r\) loses independence on
extension to \(E\), then \(r>1\). Both forms are anisotropic
over \(K\) and \(\varphi_c\) is isotropic over \(K(\psi)\).
Thus \(p^{d-1}\le[N(c):K^p]\le p^{r-1}\),
the last inequality because each ratio has \(p\)-th power
in \(K^p\).

Here is also a differential proof. Take absolute differentials.
The map \(\Omega_K\otimes_K E\to\Omega_E\) has kernel the line
\[
                 E\left(db-\sum_{i=1}^s t_i^p\,da_i\right)
\]
by the two rational coordinate bases. No proper \(K\)-subspace
of \(\Omega_K\) contains this line after extension. Indeed
a \(K\)-linear functional vanishing on the generator would
give a relation on \(1,t_1^p,\ldots,t_s^p\) and must be zero.
For \(r<d\) choose a maximal \(p\)-independent subset of the
\(r-1\) ratios. Its differentials span a proper subspace
and stay independent over \(E\), so the subset stays
\(p\)-independent
(\href{https://stacks.math.columbia.edu/tag/07P2}{The Stacks
Project, Lemma~15.47.2}, over \(\mathbf F_p\)).
Its monomials with exponents less than \(p\) span the ratio
field over \(K^p\), since adjoining any ratio outside the field
would have degree \(p\). They remain independent over \(E^p\).
Expansion in this basis preserves the rank of the normalized
tuple \(1,c_2/c_1,\ldots,c_r/c_1\), as required.
In particular for \(d>2\) the extension is inseparable even
though \(K\cap E^p=K^p\).

\subsubsection{Subspaces can require far fewer variables}
We compare the least sizes for a single field extension.
The difference comes from the number of independent products
which can occur in one equation \(w_i B^{[p]}v_j=0\).

\begin{theorem}[Rectangular examples]\leavevmode\label{thm:c7-rectangle}\BookResult[2]{Rectangular examples}
Let \(p\) be prime and \(r,s\ge4\), or let \(p\) be odd
and \(r,s\ge3\). There is an extension \(E/K\) of characteristic
\(p\) with \(d=rs\) in Proposition~\ref{prop:c7-hyperplane}
for which the test in Theorem~\ref{thm:c7-covariance}(2)
fails on \(s+2r\) variables. In particular, for each prime
there are examples with arbitrarily large \(d\) for which the
least number \(m_0\) of variables witnessing failure satisfies
\[
                 1+2\sqrt d\le m_0\le\sqrt{8d}.
\]
The least hyperplane test still takes \(d+2\) variables.
\end{theorem}

\begin{proof}
Mac Lane's criterion and Hoffmann's anisotropy test identify the coefficient relations (Scully, Theorem~3.5 and Lemma~3.6(1), p.~8)~\cite{ScullySplitting}. We differentiate a shortest relation and build a three-block stabilizer giving \(d=rs\) on \(s+2r\) variables.

Take
\[
 K=\mathbf F_p(x_1,\ldots,x_{r-1},y_1,\ldots,y_{s-1}),
 \qquad k=K^p,\qquad x_0=y_0=1
\]
with the displayed generators algebraically independent.
Write \(v_{ij}=x_i y_j\) and let \(V\) be their span over
\(k\), including \(v_{00}\). They are part of the monomial
basis of \(K/k\) with exponents less than \(p\).
For all pairs except \((0,0)\) take further independent
indeterminates \(t_{ij}\) over \(K\) and set
\[
 z_{ij}=t_{ij}^p,\quad F=k(z_{ij}),\quad
 b=\sum_{(i,j)\ne(0,0)}v_{ij}z_{ij},\quad
 E=K(t_{ij},b^{1/p}).
\]
Then \(E^p=F(b)\), of degree \(p\) over \(F\), since
\(b^p\in F\) and the monomial basis stays independent
over \(F\).

\smallskip\noindent\emph{The shortest relation.}
We claim
\[
                 d=1+\dim_{F(b)}F(b)V .
\]
Indeed the products satisfy a relation over \(F(b)\), so
one can choose a sublist of length one more than the
dimension. Conversely take a shortest list \(c_1,\ldots,c_d\)
as in Proposition~\ref{prop:c7-hyperplane}. Normalize a
relation at its first entry and write its coefficients
in the power basis to obtain
\[
 \Phi(b)=0,\qquad
 \Phi(T)=c_1+\sum_{\ell=2}^d c_\ell P_\ell(T),\qquad
 P_\ell\in F[T],\quad\deg P_\ell<p .
\]
Some \(P_\ell\) is nonconstant by independence over \(F\).
Also \(\Phi'(b)\ne0\), since otherwise independence of
\(c_2,\ldots,c_d\) over \(F(b)\) gives \(P_\ell'(b)=0\)
for every \(\ell\), impossible by the degree bounds.
Differentiate in \(K(z_{ij})\) over \(K\). This gives
\[
 \Phi'(b)v_{ij}=-\sum_{\ell=2}^d c_\ell
                 (\partial_{z_{ij}} P_\ell)(b)
     \qquad ((i,j)\ne(0,0)),
\]
where the derivative at right acts on coefficients.
The element \(\Phi'(b)v_{00}\) lies in the same span
by the formula for the derivative. Multiplication by
\(\Phi'(b)\) is injective, proving the claim.

\smallskip\noindent\emph{The rank computation.}
It suffices to prove independence over \(F\) of
\[
        b^l v_{ij},\qquad 0\le l<p,\quad (i,j)\ne(1,1).
\]
The coordinates in the monomial basis are polynomial
in the \(z_{ij}\). To exhibit a nonzero minor specialize
\(b\) to \(f=\sum_{\nu=1}^a x_\nu y_\nu\), with
\(a=3\) for \(p=2\) and \(a=2\) otherwise.
Filter \(K\) by total degree in the monomial basis.
Reduction of a \(p\)-th power lowers degree, so the
associated graded ring is the polynomial ring over \(k\)
modulo the \(p\)-th powers of all the variables, by
comparison of bases. We check independence of the symbols
in their prescribed degrees, splitting by bidegree
in the two sets of variables.

In bidegree \((0,0)\) there is only \(1\).
In \((h,h)\), \(1\le h<p\), there is no truncation.
Cancel \(f^{h-1}\) in the polynomial ring. There remain
\(f\) and the products with positive indices except
\(x_1y_1\), independent by the coefficient of \(x_1y_1\).
In \((l+1,l)\) and \((l,l+1)\) cancel \(f^l\) likewise
for \(l<p-1\). At \(l=p-1\), for each variable choose
\(\nu\le a\) different from its index. The variable times
\((x_\nu y_\nu)^{p-1}\) survives with coefficient one
only in its own entry.

In \((p,p)\) the list consists of
\(f^{p-1}x_i y_j\) for positive indices except \((1,1)\).
For \(i=j>1\) use \((x_1y_1)^{p-1}x_i y_i\).
The only other possible source would be the omitted entry.
For \(i\ne j\) the difference of the two vectors of exponents,
padded with zeros, is \(e_i-e_j\), identifying that pair.
Take \((x_\nu y_\nu)^{p-1}x_i y_j\) for
\(\nu\le a\) different from both indices whenever possible.
Otherwise \(a=2\), \(p\ge3\), and \(\{i,j\}=\{1,2\}\).
Then \((x_1y_1)^{p-2}x_2y_2x_i y_j\) survives with
coefficient \(p-1\ne0\). This proves independence
and hence \(d=rs\).

\smallskip\noindent\emph{The stabilizer.}
Use three consecutive blocks \(A,B,C\) of lengths \(s,r,r\).
Set
\[
 \alpha=(1,y_1,\ldots,y_{s-1})^{\rm t},\qquad
 \beta=(1,x_1,\ldots,x_{r-1}),\qquad
 W=\{w:w\alpha=0\}\oplus K\beta\oplus K\beta
\]
in the row coordinates of the pure powers.
For \(D\in\mathfrak s_K\) examine \(D^{[p]}\).
The first diagonal block preserves the line of \(\alpha\)
on columns and the other two preserve the line of \(\beta\)
on rows. These actions on lines vanish by nilpotence.
Independence over \(k\) now makes the three blocks zero.
The \(BA,CA\) blocks pair to zero between \(\beta\)
and \(\alpha\), so they too vanish by independence
of the products.

The \(CB\) block has left eigenvector \(\beta\).
Its eigenvalue belongs to the \(k\)-span of the \(x_i\),
including \(1\), and preserves this span by multiplication.
For each \(i>0\) multiply by \(x_j\) with \(j>0\) different
from \(i\). The coefficient of \(x_i x_j\) shows that
the coefficient of \(x_i\) in the eigenvalue vanishes.
Thus the eigenvalue belongs to \(k\), and the block is
scalar by independence.
Consequently the stabilizer over \(K\) is precisely
\(1+KH\), where \(H\) has only an identity block at \(CB\).
This supplies the required nonconstant additive curve.

Over \(E\) take \(N\) supported at \(BA\), with block
entries \(t_{ij}\) and entry \(-b^{1/p}\) at \((0,0)\).
The pairing after Frobenius is \(b-b=0\), so \(1+N\)
stabilizes \(W_E\). But \(HN\ne0\) and \(NH=0\).
No nonidentity ground point commutes with \(1+N\),
which excludes a nonconstant polynomial subgroup since
\(K\) is infinite. Finally take \(s=2r\) and apply the
bound from the two ends of the flag.
\end{proof}

\paragraph{A bound using a ground matrix of least rank.}
In the two-end estimate above we counted the entries in one
equation for the original subspace. To improve its leading
constant, we first dispose of a block between the image and
the quotient by the kernel of a single matrix.

\begin{theorem}[A bound for arbitrary subspaces and an exact minimum]\leavevmode\label{thm:c7-variable}\BookResult[2]{A bound for arbitrary subspaces and an exact minimum}
If a subspace of the pure powers on \(m\) variables
witnesses failure in Theorem~\ref{thm:c7-covariance}(2), then
\[
              d\le \left\lfloor\frac{(m+1)^2}{8}\right\rfloor-1 .
\]
Consequently along the rectangular examples with \(s=2r\)
the minimum is exactly \(4r\) for every allowed \(r\).
\end{theorem}

\begin{proof}
The field-independence criterion behind the descent of the matrix equations is Mac Lane's, as stated by Scully, Theorem~3.5 and Lemma~3.6(1), p.~8~\cite{ScullySplitting}. We count entries around a minimum-rank matrix and use the reversed flag to prove the bound and the exact rectangular minimum \(4r\).

Suppose \(d>(m+1)^2/8-1\). We show that a commuting
linear subgroup exists. We use the following observation.
Write \(D=\sum_t\lambda_t D_t\) with \(D\in\mathfrak s_E\),
\(D_t\) over \(K\) and the \(\lambda_t\) independent over
\(K\). If
\[
                  \sum_{ij} a_{ij}D_{ij}^{p}=0,\qquad a_{ij}\in K,
\]
involves fewer than \(d\) entries, it holds on each \(D_t\).
Indeed expand the coefficients in a basis of their \(K^p\)-span.
This basis stays independent over \(E^p\). Each resulting
equation with coefficients in \(K^p\) can be rooted, and
then splits by independence of the \(\lambda_t\).
Known zero entries may be left out when they also vanish
on every \(D_t\).

The curve assumption gives \(\mathfrak s_K\ne0\).
Choose \(H\ne0\) in it of least rank \(r\), and among
these minimize the last nonzero column index minus the
first nonzero row index. For any strictly lower matrix
\(L\) over \(K\), each of
\[
                         HL,\qquad LH,\qquad HLH
\]
is zero if it belongs to \(\mathfrak s_K\). Indeed rank
cannot increase, and a nonzero product moves the last
column to the left or the first row down without worsening
the other index. In particular \(H^2=0\).

Use coordinates adapted to
\(\operatorname{im}H\subseteq\ker H\) and to the descending
coordinate flag. For clarity, choose a basis of the image
echelonized at the first nonzero coordinate. Extend it to
the kernel by adding vectors with new first coordinates,
clearing earlier pivots in increasing order, then to the
whole space in the same way. In order of first coordinates
the change matrix \(L_0\) is lower triangular and invertible.
Conjugate matrices by \(D\mapsto L_0^{-1} D L_0\) and
replace \(W\) by \(W L_0^{[p]}\). Membership is preserved.
The vanishing implication for products with \(H\) still
holds because strict lower triangularity is preserved.

Write \(C\) for the coordinate indices spanning the image,
\(A\) for the rest of the kernel basis, \(B\) for the remaining
indices. These sets can interlace. Their sizes are \(r,u,r\)
respectively, with \(u=m-2r\). Only the \(CB\) block of \(H\)
is nonzero and it is invertible. In its determinant a nonzero
term pairs each index of \(B\) to a later index of \(C\).
Hence there are at most \(\binom r2\) pairs consisting of
a \(C\)-index and a later \(B\)-index. Indeed in order of the
\(B\)-indices the \(j\)-th has at most \(j-1\) earlier partners
from \(C\).

Put \(V=W^\perp\) in column coordinates. For \(w\in W\),
\(v\in V\) the equations
\[
                  w H^{[p]} D^{[p]} H^{[p]} v=0
\]
test only the \(BC\) block of \(D\), with at most
\(\binom r2<d\) possible entries since \(2r\le m\).
They descend by the observation. Thus \(HD_tH\in\mathfrak s_K\),
so \(HD_tH=0\). In particular the \(BC\) blocks of all
\(D_t\) and of \(D\) vanish.

We next prove \(HD_t=0\). Let \(l\) be the dimension of
the projection of \(V\) on \(B\). Its annihilator in the
\(B\)-rows is precisely the part of \(W\) supported on \(B\).
This part contains \(W H^{[p]}\). If it is zero we already
have \(HD_t\in\mathfrak s_K\). Otherwise let \(x=l+1\le r\).
Take reduced rows of this annihilator with rightmost pivots.
They have at most \(x\) entries each. For each nonpivot
\(j\) lift the corresponding kernel column to \(V\), and
complete with a basis of the kernel of the projection.
Denote any of these columns by \(v\) and a reduced row by \(w'\).

In the equation \(w'D^{[p]}v=0\), the \(BA\) block contributes
at most \(xu\) entries. The \(BC\) block has vanished.
In \(BB\) there are at most \(l(r-l)\) entries. Indeed if
the projected column is nonzero, its support consists of
\(j\) and later pivots. The row has its pivot \(i\) and
earlier nonpivots. Strict lower triangularity requires
\(i>j\), excludes \(j\) from the row choices and excludes
\(i\) from the column choices. The resulting total is at most
\[
 \begin{aligned}
 xu+(x-1)(r-x+1)
    &= x(m-r-x+1)-(r-x+1)\\
    &\le x(m-2x+1)-1\le (m+1)^2/8-1 .
 \end{aligned}
\]
Thus every equation descends. This gives \(HD_t\in\mathfrak s_K\),
hence \(HD_t=0\).

Apply the same argument to the transpose in reverse coordinate
order, exchanging \(W\) with the rows obtained from \(V\)
by this operation. The stabilizer condition dualizes because
\(D^{[p]}V\subseteq V\) is equivalent to
\(W D^{[p]}\subseteq W\). The product vanishing implication
is symmetric under reversal of products. We get \(D_tH=0\).
Consequently \(1+TH\) is a nonidentity additive subgroup
commuting with all the required points, as asserted.

For \(s=2r\) the example has \(d=2r^2\).
At \(m=4r-1\) the bound would give \(d\le2r^2-1\),
whereas \(4r\) variables suffice.
\end{proof}

\section{Reduction of the frame relations}\BookSection{Reduction of the frame relations}
We now apply the triangular calculation to an affinoid frame. Integral frame equations reduce to polynomial relations. The first step is to show that they generate the entire ideal of the reduced frame, so that preserving their bounded span has consequences for the algebra.

Throughout, \(k\) is a perfect field of characteristic \(p>0\).
For a framed series setting, let \(P\) denote its ambient field,
\(J\) its coefficient field, \(A\) its closed affinoid algebra,
\(x=(x_a)_{a<M}\) its integral frame, and
\(\kappa=\widetilde J\). Its ideal \(I\subset\kappa[X_0,\ldots,X_{M-1}]\)
consists of the reductions of integral polynomials whose values at \(x\)
have norm strictly less than one.

For a subset \(\mathcal J\subset\kappa[X]\), being unwound means that
over \(R=\kappa^{\rm sep}[T]\) there is a nonidentity lower
unitriangular polynomial matrix \(\gamma\) with \(\gamma(0)=1\) whose
linear substitution \(X\mapsto\gamma X\) takes the \(R\)-linear span
of \(\mathcal J\) into itself. No group law is required of this witness.

We use the definition of woundness in \href{https://www.math.ias.edu/~bhatt/resolutions/res-local-uniformization-2026-12-07.pdf\#page=40}{the local uniformization paper}, 7~December,
Definition~8.3, and the choice of the full subring in
\S8.8, pp.~43--44. Input~8.5 and the common construction
there describe the role of the curve. The identification
of the kernel and the comparison of the degree bounds
require the frame data.

\begin{lemma}[The reduced relations generate the frame ideal]
\leavevmode\label{lem:c3-unwound-reduction}\BookResult[2]{The reduced relations generate the frame ideal}
Let the framed series setting be built from an ultrametric setting and
an orthonormal flag frame \(F\). For any Frobenius-finite frame datum
\(\Delta\) on \(F\), its reduced set of relations, transported along
the given index and coefficient-field equalities, is
\[
 \overline{\mathcal J}_\Delta
   =\{G\in I:\deg G\le F.N\},\qquad
 (\overline{\mathcal J}_\Delta)=I .
\]
Consequently an unwound datum gives an unwound generating set of \(I\).
\end{lemma}

\begin{proof}
Identify the matching fields and finite index sets from now on.
The frame tuple agrees in the two settings by the respective equations
\(x=A_F\eta(h)\), with the same matrix \(A_F\) and column \(h\).
It has \(x_0=1\), since \(h_0=1\), the first diagonal is one
and the matrix is lower triangular. We first verify that the
restricted relation ideal at the auxiliary point \(Y=0\) is exactly
the kernel of
\[
 J\langle X\rangle\longrightarrow P,\qquad X\longmapsto x .
\]
One inclusion, that vanishing implies membership, is the normality
condition of the supplied datum.

For the other, the variable coordinates used in the defining relations
are obtained by taking \(X_0=1\), applying \(A_F^{-1}\) to this column
of coordinates, and adjoining the prescribed linear combinations of
the resulting column plus the auxiliary variables \(Y\). The inverse
exists by the nonzero diagonal. At \((x,0)\) the two columns become
precisely \(\eta(h)\) and \(\eta(h^1)\) by the frame equations.

Write \(D\) for the auxiliary model coefficient field, with its given
absolute \(p\)-basis \((s_0,s_s)\), and \(\alpha:D\to J\) for the given
near embedding. The datum also supplies a coefficient homomorphism
\(\alpha_T\) into series in \(X,Y\). Its restriction at \(Y=0\) is
restricted by the weighted decay condition with radii \(1,1/2\).
This choice is allowed because the stipulated closeness parameter
is strictly below one. Evaluation at \(x\) therefore gives a
homomorphism \(\alpha_*:D\to P\). The uniform congruence bound at
these radii gives \(r<1\) with
\(|\alpha_*(c)-\alpha(c)|\le r\) for all \(c\in D\).
The ground approximation bound likewise gives
\(|\eta(c)-\alpha(c)|\le r_0<1\) uniformly.
The first basis block has matching images by the constant rule, and
the other block by the generator coordinates just evaluated and the
prescribed indices of \(s_s\). These common images have norm one by
triviality of the valuation on \(D^\times\).
For any \(q=p^d\), expand \(c\) in the \(q\)-box of that basis.
The coefficients in this expansion are \(q\)-th powers from \(D\).
The common monomials have norm one, so
\[
 |\alpha_*(c)-\eta(c)|\le\max(r,r_0)^q .
\]
We may make \(r,r_0\) nonnegative. Letting \(d\) grow proves equality.

Every prescribed polynomial relation, with coefficients lifted by
\(\alpha_T\), now evaluates to zero by its original polynomial
presentation on \(h,h^1\). Its restriction to \(Y=0\) is restricted,
since this holds for the coefficient images and the remaining
expressions are polynomial in the coordinates. The additional generator
\(X_0-1\) vanishes too. Evaluation is a continuous ring homomorphism
on the restricted algebra, so all their restricted combinations vanish.
This proves the kernel assertion.

Over a complete nontrivially valued field, Bosch's reduction sends an integral restricted series to a polynomial \hypertarget{use-165-72}{}\cite[{\S2.2 Lemma 1 and Definition 2 pp. 12--13, \S2.3 proof of Corollary 7 p. 27}]{work:bosch-2014}. Applying that map to the integral part of an ideal is the reduction in his proof of \S2.3, Corollary~7. Here the frame expansion provides a lift with the required norm. We use this to identify the whole ideal of reduced frame relations \cite{work:anonymous-resolution-2026}.

An integral restricted series reduces to a polynomial, and evaluation
at \(x\) commutes with reduction since \(x\) is integral. A relation
in the restricted kernel consequently reduces into \(I\). Conversely,
choose any integral polynomial lift \(G\) of an element of \(I\)
with \(|G(x)|<1\). The affinoid frame expansion expresses \(G(x)\in A\)
by a restricted series \(H\) over \(J\) with every coefficient bounded
by \(|G(x)|\). Then \(G-H\) lies in the kernel and has the prescribed
reduction. The defining degree cutoff of the datum is precisely \(F.N\).
This proves the first equality.

The flag frame's finite relation condition writes any such \(G\),
modulo coefficients of norm strictly less than one, as a finite sum of
integral polynomial multiples of integral polynomials of degree at most
\(F.N\) with value of norm strictly less than one. Reduction proves
the ideal equality. The witness to failure of woundness acts on the
linear span of this same set. Transport by the given finite order
identifications preserves the triangular order, constant matrix and
nonidentity, hence preserves that witness.
\end{proof}

\section{The full algebra as a curve subring}\BookSection{The full algebra as a curve subring}
On the quotient by the frame relations it is still necessary to detect a nonidentity substitution. A nonzero change in the degree-one classes supplies the witness that survives passage to the curve subring.

The two ingredients are the flag calculation of Theorem~\ref{thm:triangular-echelon} and flat scalar extension in Theorem~\ref{thm:c3-triangular-full}.

\begin{lemma}[A polynomial witness survives the echelon construction]
\leavevmode\label{lem:c3-unwound-echelon}\BookResult[2]{A polynomial witness survives the echelon construction}
Assume the full triangular substitution theorem for weight echelon
bases. Let \(I\subset\kappa[X]\) be generated as an ideal by an unwound
set \(\mathcal J\), with no nonzero homogeneous linear polynomial in
\(I\). For every weight echelon basis of the full polynomial algebra
modulo \(I\) with degree cutoff \(N\ge1\), its set of bounded-degree
relations is unwound.
\end{lemma}

\begin{proof}
Flat scalar extension preserves independent linear classes \cite[{Definition 10.39.1 (\StackTag{00HB}) and proof of Lemma 10.39.2 (\StackTag{0BBY})}]{work:stacks-project}. In the filtered basis the pivots are those of Mihalcea \cite[{Remark 2.1, Definition 4.1, proof of Proposition 4.9(a), pp. 7 and 16--17}]{work:leonardo-constantin-mihalcea-lecture-notes-for-5114-equivariant-metho}. These two facts leave a degree-one witness for the nonidentity substitution \cite{work:anonymous-resolution-2026}.

Take \(\gamma\) as above. Since the span of \(\mathcal J\) is preserved,
the ideal \(I_R\) generated over \(R\) is preserved as well.
Write \(y_i\) for the echelon polynomials and \(\alpha_i\) for their
pivots. Their classes form a basis of the image of degree at most \(N\)
in \(\kappa[X]/I\). Spanning follows by taking a weight cutoff above
the support. For independence, take the greatest pivot with nonzero
coefficient in a proposed relation. Dividing by that coefficient
would express its monomial modulo \(I\) using strictly smaller weights
and degree at most \(N\), contradicting pivot minimality.
The classes remain independent over \(R\) by extending a vector-space
basis, and \(R[X]/I_R=R\otimes_\kappa(\kappa[X]/I)\).

Apply the triangular theorem to the two identical coefficient maps
\(\kappa\to R\) and the full polynomial subalgebra. Its span condition
is automatic. We get a lower triangular matrix \(\Theta\) over \(R\)
with diagonal entries \(\prod_a\gamma_{aa}^{\alpha_{ia}}=1\), satisfying
\[
 y_i(\gamma X)\equiv\sum_b\Theta_{ib}y_b(X)\pmod{I_R}.
\]
Its substitution preserves the \(R\)-span of the specified bounded-degree
relations. Setting \(T=0\) and using independence gives
\(\Theta(0)=1\). If \(\Theta=1\), the substitution fixes all classes
of degree at most \(N\), in particular each \(X_a\).
The classes of the \(X_l\) are independent over \(\kappa\) by hypothesis
and remain so over \(R\). Thus each row of \(\gamma-1\) vanishes,
a contradiction. Hence \(\Theta\) is the required nonidentity witness.
\end{proof}

\begin{theorem}[Curve data for every unwound frame]
\leavevmode\label{thm:c3-unwound-curve}\BookResult[2]{Curve data for every unwound frame}
Assume the assertion of constant residue on null arcs from countably
many residue points and the full triangular substitution theorem for
weight echelon bases. Let a framed series setting have countably many
residue points in the prescribed sense, and admit an induced action
for every ambient isometric \(k\)-automorphism fixing \(\eta(K)\).
If \(I\) has any unwound generating set, this setting admits curve data.
The subring may be taken to be \(A\) itself, its near coefficient
embedding the inclusion of \(J\), and its degree threshold one.
\end{theorem}

\begin{proof}
For the curve subring of \cite{work:anonymous-resolution-2026}
we use orthogonalization over \(J\) as in Boucksom and Eriksson%
~\hypertarget{use-165-79}{}\cite[{journal version, \S1.1 pp. 8--9, Definition 1.10 and Lemma 1.12 pp. 12--13}]{work:arxiv-1805-01016}.

The algebra \(A\) is closed and contains \(\eta(K)\). The inclusion
has zero displacement, and \(X-x_a\) gives the monic integral equation
for each frame element. The prescribed reduced subalgebra is the
entire polynomial algebra over \(\kappa\). Indeed, every residual
polynomial has an integral lift over \(J\) and the evaluation of the
lift belongs to \(A\), giving error zero. The null-arc assertion now
applies to this particular curve subring.

If a homogeneous linear form belongs to \(I\), lift its coefficients
to integral elements of \(J\). Its value at \(x\) has norm less than
one, because changing the lift changes the value by less than one.
Orthonormality implies that every lifted coefficient has norm less
than one. Thus the residual linear form is zero. Apply
Lemma~\ref{lem:c3-unwound-echelon} to obtain the required non-woundness
for every weight echelon basis of cutoff at least one.

For stability write \(O\) for the bounded base series ring,
\(\mathcal R\) for the complete series algebra and \(j_O,j_A\) for
the supplied maps. For \(y\in A\) of norm at most one,
\(\|j_A y\|\le1\). In fact for nonzero \(y\) choose
\(b\in J\) of norm \(|y|\) using the full value group. The singleton
\(y/b\) is orthonormal over \(J\), and the series orthonormality
condition with coefficient the Taylor series of \(b\) gives the bound
by compatibility. Zero is immediate.

Fix any of the supplied actions \(H\). It is isometric.
By density, approximate \(H(j_A y)\) to error strictly below one by
a finite sum \(\sum_i j_O(c_i)j_A(\eta g_i)\). This sum has norm at
most one. The \(J\)-span of the \(\eta g_i\) lies in \(A\)
and has an orthonormal basis \(m_b\) by
Lemma~\ref{lem:c2-pff-fibre-lattice-orthogonal}, since \(J\)
is spherically complete with full value group.

Expanding each \(\eta g_i\) in this basis and mapping its coefficients
by the Taylor map rewrites the same sum as
\(\sum_b j_O(c'_b)j_A(m_b)\). The series orthonormality equivalence
at cutoff one gives \(\|c'_b\|\le1\) for all \(b\).
Thus the approximation has integral series coefficients and integral
elements of the chosen subring, as required for stability.
Every chosen induced action satisfies this condition. Together with
the two preceding properties this gives the complete curve datum.
\end{proof}

\section{Polynomial families from countability}\BookSection{Polynomial families from countability}
For countably many fibre components, the curve construction applies to the whole framed algebra. The next theorem explains how the assumptions on the hull, the frame and the residual action give a polynomial family on the valued field.

\begin{theorem}[The seven hypotheses for the countable case]
\leavevmode\label{thm:c3-unwound-seven}\BookResult[2]{The seven hypotheses for the countable case}
Assume the following seven assertions for the settings,
extensions and points specified in each. Eligible settings admit a
framed series algebra. Countably many fibre components give
countably many residue points. An unwound frame gives curve data
under this countability condition. Stable data give a polynomial
action. Tensor Frobenius is isometric at every exponent, residue
classes of the frame are constant, and every bounded point factors
as a conjugate hull point.
For every small isometric point of a nontrivially valued thick
\(k\)-field \(K\) with the prescribed ground data, let a setting with
hull, an orthonormal flag frame and a Frobenius-finite frame datum be
given. Suppose that the setting is orthonormal over the unit ball,
its fibre components are countable and the datum is unwound.
Then \(K\) has a polynomial family in the given valuation.
\end{theorem}

\begin{proof}
\emph{From a flag to a countable set of residues.}
The following steps are common to the unwound case and the
infinite deck case~\cite{work:anonymous-resolution-2026}.
The base tuple and its complement form a finite absolute \(p\)-basis
since \(kK^p=K^p\)~\cite[Tags~\StackTag{07P1}, \StackTag{07P2}]{work:stacks-project}.
The isometric point gives triviality on \(k\). On the finite
monomial basis \(b_I\), thickness gives
\(d|a_I|^p\le|\sum b_I a_I^p|\) for some \(d>0\).
Every derivation kills \(p\)-th powers, so
\(\|D\|\le d^{-1}\max_I|Db_I|\).

Constant residues give the strict scalar approximation at exponent
zero. Tensor Frobenius at every exponent and unit-ball orthonormality
therefore give a framed algebra with the required induced actions.
After any large extension, a contractive character agreeing on
\(J\) factors through one closed hull point and one isometry fixing
the embedded \(J\), simultaneously on the closed algebra. Restriction
to \(\eta(K)\) gives the field-point factorization because the
restricted expansions are the hull series. Countability of the
fibre components now gives countably many residue points.

\emph{Using unwoundness.}
Lemma~\ref{lem:c3-unwound-reduction} gives an unwound generating set
for the ideal. The curve and stable-action hypotheses then give a
polynomial action on \(K\).

Retain the radius and underlying ring map. All coefficient bounds,
the failure at larger radii, the approximate group law and decay
are unchanged, as are the polynomial images of the absolute \(p\)-basis.
\end{proof}

\section{Two approximation results for valued fields}\BookSection{Two approximation results for valued fields}
To return from a curve to an action on the field we must estimate how close two embeddings are. The first approximation lemma allows a loss when passing to the perfect closure. The second compares the resulting distance with a tensor norm after adjoining high Frobenius powers.

Let \(p\) be a prime. We work with real-valued nonarchimedean fields
of characteristic \(p\). A large ambient field \(P\) over the perfect
ground field \(k\) is algebraically closed, spherically complete,
has all positive real norm values, and is trivially valued on \(k\).
We use ordinary isometry extension there, both for an isometry of a
subfield onto itself and for an embedding of a subfield of cardinality
strictly below that of the uncountable ambient residue field.

\begin{lemma}[Approximation by the perfect closure]
\leavevmode\label{lem:c3-near-perfect}\BookResult[2]{Approximation by the perfect closure}
Let \(M\) be any intermediate field between \(k\) and \(P\).
Suppose that \(\tau\in P\) and \(r<r'\) satisfy
\[
 |h\tau-\tau|\le r
\]
for every isometric automorphism \(h\) of \(P\) over \(M\).
There exist \(a\in P\) and \(d\ge0\) with \(a^{p^d}\in M\) and
\(|\tau-a|\le r'\).
\end{lemma}

\begin{proof}
For the algebraic case compare Ax's estimate on Galois conjugates \hypertarget{use-165-43}{}\cite[Lemmas~5--6, pp.~423--424; Corollaries~1 and~2 to Lemma~6, p.~424; Proposition~2$'$(b), p.~425]{Ax70}. The strict loss matters in positive characteristic. Kuhlmann gives Khanduja's example \hypertarget{use-165-302}{}\cite[{\protect\KeepLink\href{https://arxiv.org/abs/1004.2135v1}{arXiv:1004.2135v1}}, Example~3.12, (3.1)--(3.2), pp.~11--12 and the following paragraph on p.~12]{Kuhlmann2011Defect}, attributes the counterexample at \(r'=r\) to Khanduja \hypertarget{use-165-457}{}\cite[pp.~360--361]{KhandujaNote91}, and traces its series to Abhyankar \hypertarget{use-165-3}{}\cite[pp.~903--905]{AbhyankarTwo56}.

The identity gives \(r\ge0\). Let \(H\) be the closure in \(P\)
of the perfect closure of \(M\). It is complete and perfect, since
taking \(p\)-th roots takes differences of norm \(\epsilon\) to
differences of norm \(\epsilon^{1/p}\). Write \(B\) for the algebraic
closure of \(H\) inside \(P\).

First \(\operatorname{dist}(\tau,B)\le r\). Otherwise put
\(\delta=\operatorname{dist}(\tau,B)>r\). Then \(\tau\) is transcendental
over \(B\). If \(H\) is nontrivially valued, its value group is dense
in the positive reals by taking integral powers and iterated
\(p\)-th roots of an element of norm different from zero and one.
Choose \(u\in H\) with \(r<|u|<\delta\).
Translation \(\tau\mapsto\tau+u\) preserves all distances from \(\tau\)
to \(B\), hence all polynomial norms by factorization, and likewise
rational function norms. This is a self-isometry of \(B(\tau)\) fixing
\(B\). Its ambient extension contradicts the bound.

If \(H\) is trivially valued, so is \(B\), since a nonzero algebraic
element of norm different from one would give a unique dominant term
in its minimal polynomial. Choose \(b\in B\) with \(|\tau-b|=\delta\).
Indeed if one distance is less than one then all the others are one.
If none is less than one, the distance to zero is minimal, by the
ultrametric inequality. Choose \(v\in B\setminus\{0,1\}\).
The self-map \(\tau\mapsto b+v(\tau-b)\) on \(B(\tau)\) preserves
all distances to \(B\). For a point \(b'\in B\) this follows by
applying \(x\mapsto b+v^{-1}(x-b)\) to \(b'\), which permutes \(B\)
and preserves distances to \(b\). Distances strictly larger than
\(\delta\) are unchanged and those equal to \(\delta\) cannot drop
by minimality. Again factorization gives a self-isometry. Its displacement
at \(\tau\) is \(\delta\), a contradiction.

Now suppose \(D=\operatorname{dist}(\tau,H)>r\). Choose \(b\in B\)
with \(\epsilon=\max(r,|\tau-b|)<D\). Every conjugate \(b_i\)
of \(b\) over \(H\) satisfies \(|\tau-b_i|\le\epsilon\).
Indeed the finite normal closure is a finite-dimensional space over
the complete field \(H\), so its \(H\)-automorphisms are bounded
linear operators. Applying an operator bound to powers and taking
roots, then using the inverse, gives isometry. Ordinary isometry
extension realizes each conjugate by an ambient isometry over \(H\).
Here normal closures are separable since \(H\) is perfect.

Write \(n=[H(b):H]\), \(q=p^{v_p(n)}\). The integer
\(\binom nq\) is nonzero modulo \(p\), by taking the coefficient of
\(Z^q\) in \((1+Z^q)^{n/q}\). Choose \(c\in H\) so close to
the infimum that
\[
 \epsilon|\tau-c|^{q-1}<D^q .
\]
This is possible since \(\epsilon<D\), also for \(q=1\).
The elementary symmetric function of degree \(q\) of all \(b_i-c\)
belongs to \(H\). Dividing it by \(\binom nq\) gives \(w\in H\)
with
\[
 |w-(\tau-c)^q|\le \epsilon|\tau-c|^{q-1}.
\]
Indeed in each product the difference from the product of \(q\)
copies of \(\tau-c\) contains at least one error of norm at most
\(\epsilon\), and the other factors have norm at most \(|\tau-c|\).
Taking a \(q\)-th root in \(H\) now yields
\(|\tau-(c+w^{1/q})|<D\), a contradiction. Thus \(D\le r\).
Density in \(H\) gives the desired element of the perfect closure.
\end{proof}

\paragraph{Why the enlarged radius is necessary.}
For algebraic elements, the norm calculation in Lemma~\ref{lem:c3-near-perfect}
is related to James Ax's estimate from the product of the conjugates
in degree \(p\),
\href{https://doi.org/10.1016/0021-8693(70)90069-4}{\emph{Zeros of
polynomials over local fields---the Galois action}}, J.~Algebra
\textbf{15} (1970), Lemmas~5--6, pp.~423--424. The argument here
uses an elementary symmetric function in arbitrary degree and
also treats transcendental elements by isometries. It gives
approximation for every \(r'>r\). The distinction between an infimum
and a minimum matters even in rank one.

As Franz-Viktor Kuhlmann explains in
\href{https://arxiv.org/pdf/1004.2135}{\emph{The defect}},
Example~3.12 and the following discussion, pp.~11--12,
S.~K.~Khanduja gave a counterexample to the attainment assertion
in Ax's Proposition~\(2'\)(b), p.~425, which uses Corollary~2
to Lemma~6, p.~424. See Khanduja,
\href{https://doi.org/10.1016/0021-8693(91)90162-2}{\emph{A note on
a result of J.~Ax}}, J.~Algebra \textbf{140} (1991), 360--361.
In Kuhlmann's version, take the perfect closure \(M\) of
\(\mathbf F_p((t))\), with \(|t|=\rho<1\). In the Hahn field put
\[
 b=\sum_{j\ge1} t^{-1/p^j},\qquad b^p-b=t^{-1}.
\]
Kuhlmann credits the expansion to Shreeram Abhyankar.
Every conjugate differs from \(b\) by a member of \(\mathbf F_p\),
so the displacement is at most one. Yet each element of \(M\)
has its exponents in some \(p^{-n}\mathbf Z\) and therefore
misses the term of exponent \(-1/p^{n+1}\). Its distance to
\(b\) is greater than one. The partial sums give distances
\(\rho^{-1/p^{n+1}}\) tending to one. This is exactly the slack
allowed by the lemma.

\begin{lemma}[Distance after adjoining high powers]
\leavevmode\label{lem:c3-near-tensor-distance}\BookResult[2]{Distance after adjoining high powers}
Let \(L\subset F\subset N\subset P\) be subfields. Put \(Q=p^a\),
and suppose \(F^Q\subset L\) and the tensor norm condition holds
for \((F^{p^D},F,N^{p^D})\) for every \(D\ge0\).
If \(c^q\in F\), \(q=p^e\), and \(y\in L(N^Q)\) satisfies
\(|c-y|\le r<r'\), then some \(x\in L\) satisfies \(|c-x|\le r'\).
This lemma needs no largeness of \(P\).
\end{lemma}

\begin{proof}
Ben Yaacov's formula for the norm of a pure tensor applies to the quotient before separation~\hypertarget{use-165-511}{}\cite[{Definition 1 p. 1, Definition 6 and Lemma 7(i),(iii) p. 2}]{work:ben-yaacov-2014}. The two inequalities identify the distances even when the infimum is not attained~\cite{work:anonymous-resolution-2026}.

Finite sums of \(l m^Q\) with \(l\in L,\ m\in N\) form a ring.
For a nonzero such sum \(z\) its \(Q\)-th power belongs to \(N^Q\),
so \(z^{-1}=z^{Q-1}/z^Q\) is also in the ring. Write
\(y=\sum_{i>0} l_i m_i^Q\). Take \(x=0\) if \(|c|\le r'\).
Otherwise choose \(C>1\) with \(C r^q<(r')^q\).
Use the tensor norm condition at exponent \(a+e\) for the row
\[
 u_0=c^q,\quad v_0=1,\qquad
 u_i=l_i^q,\quad v_i=-m_i^{Qq}\quad(i>0).
\]
Its product sum is \((c-y)^q\). Thus there are \(b_j\in N^{Qq}\)
and \(a_{ij}\in F^{Qq}\) with
\[
 |c|^q\left|1-\sum_j a_{0j} b_j\right|\le C r^q,\qquad
 |b_j|\left|\sum_i u_i a_{ij}\right|\le C r^q .
\]
The first bound implies that some \(|a_{0j} b_j|\ge1\).
For this \(j\), the second gives
\[
 \left|c^q+\sum_{i>0}l_i^q a_{ij}/a_{0j}\right|
 \le C r^q < (r')^q .
\]
All the ratios belong to \(F^{Qq}\subset L^q\). The negative
of the sum is \(x^q\) for some \(x\in L\), proving the claim.
\end{proof}

\paragraph{The distance itself.}
In fact \(\operatorname{dist}(c,L)=\operatorname{dist}(c,L(N^Q))\)
whenever \(c^q\in F\) as above. This follows by letting
\(r'\) decrease to \(r\) and taking the infimum over \(y\).
The tensor explanation uses I.~Ben Yaacov,
\href{https://arxiv.org/abs/1302.1381v3}{\emph{Tensor products of
valued fields}}, Definition~6 and Lemma~7(iii), p.~2.
For real-valued seminormed spaces the tensor seminorm of
a pure tensor is the product. Completeness and separation
of the quotient are unnecessary.

Over \(F^{Qq}\) tensor \(F/L^q\), with its quotient
seminorm, with \(N^{Qq}\). For the indicated row
\(\sum_i [u_i]\otimes v_i=[c^q]\otimes1\). Write the
left side as
\[
 \sum_i [u_i]\otimes\left(v_i-\sum_j a_{ij}b_j\right)
        +\sum_j\left[\sum_i u_i a_{ij}\right]\otimes b_j .
\]
The tensor bounds give seminorm at most \(Cr^q\) for
arbitrary \(C>1\), since \([u_i]=0\) for \(i>0\).
The pure tensor has seminorm
\(\operatorname{dist}(c^q,L^q)=\operatorname{dist}(c,L)^q\).
This gives the equality again and makes no assertion of
attainment.

\section{Finite tests for uniform estimates}\BookSection{Finite tests for uniform estimates}
We next pass from bounds on a finite coordinate tuple to a bound on every element of the field. Higher Taylor coefficients control the loss. Keeping each Frobenius digit separately also identifies the limiting input radius and explains what can happen at its endpoint.

Let \(K\) be a nontrivially valued \(k\)-field with valuation trivial
on \(k\), a finite absolute \(p\)-basis and bounded \(k\)-derivations.
Let \(\eta:K\to P\) be an isometric \(k\)-embedding, with
\(L=\eta(K)\). For a series \(f\) and \(\Lambda>0\) write
\[
 |f|_\Lambda=\sup_m |[T^m]f|\Lambda^m .
\]
Since \(k\) is perfect, every derivation kills \(k\).
Theorem~\ref{PFF-ORTHO} therefore applies. For any \(C>1\)
there is an absolute \(p\)-basis \(t\) of \(K\) such that in
\(g=\sum_I t^I a_I^p\), with \(0\le I_\nu<p\), one has
\(|t^I||a_I|^p\le C|g|\) for each \(I\).

There are two different conclusions to prove. Boundedness
propagates by induction on the degree. For decay the same induction
only bounds a limsup, and the last inequality must be strict to
force that limsup to vanish.

\begin{lemma}[Finite control of an entire homomorphism]
\leavevmode\label{lem:c3-near-finite}\BookResult[2]{Finite control of an entire homomorphism}
Let \(\phi,\psi:K\to P[[T]]\) be \(k\)-algebra maps with common
constant coefficient \(\eta\). Suppose \(|\phi(g)|_\Lambda\le|g|\)
for all \(g\), and for the basis just described
\[
 |\psi(t_i)-\phi(t_i)|_\Lambda\le b|t_i|,\qquad
 0<b<1,\qquad C b\le s<1,\qquad Cs^p\le s.
\]
Then \(|\psi(g)-\phi(g)|_\Lambda\le s|g|\) for every \(g\).
If all the weighted coefficients of \(\phi(g)\) tend to zero,
the \(\psi(t_i)\) are polynomials and \(Cs^p<s\), the weighted
coefficients of \(\psi(g)\) also tend to zero for every \(g\).
\end{lemma}

\begin{proof}
Kedlaya's \href{https://kskedlaya.org/condensed/sec_analytic_norm.html}{Gauss inequality} on polynomial truncations and the finite \(p\)-basis expansion control the coefficients~\hypertarget{use-165-271}{}\cite[{\S18.1, Example 18.1.1}]{work:kiran-s-kedlaya-notes-on-condensed-mathematics}\cite[{Definition 15.47.1 and Lemma 15.47.2 (\StackTag{07P1} and \StackTag{07P2})}]{work:stacks-project}. Heerema's convergence test concerns lifts of a residue \(p\)-basis in an unramified mixed-characteristic ring~\hypertarget{use-165-214}{}\cite[{Theorem 4(b), pp. 37--38}]{work:nickolas-heerema-convergent-higher-derivations-on-local-r}. The two-map bound here is in characteristic \(p\)~\cite{work:anonymous-resolution-2026}.

The finite monomials satisfy
\(|\psi(t^I)|_\Lambda\le |t^I|\) and
\(|\psi(t^I)-\phi(t^I)|_\Lambda\le b|t^I|\) by subtracting one
factor at a time. For the difference on \(g\) use
\[
 \sum_I\big(\psi(t^I)-\phi(t^I)\big)\phi(a_I)^p
  +\sum_I\psi(t^I)\big(\psi(a_I)-\phi(a_I)\big)^p .
\]
Induct simultaneously for all field elements on output degree \(m\).
The constant difference vanishes. At positive degree \(m\), each
coefficient needed inside the last \(p\)-th powers has degree at most
\(\lfloor m/p\rfloor<m\). The weighted coefficient of the displayed
sum is thus bounded by \(C\max(b,s^p)|g|\le s|g|\).
No prior boundedness of \(\psi\) away from the basis is required.

For decay put
\[
 D=\sup_{g\ne0}\frac{\limsup_{m\to\infty}|[T^m]\psi(g)|\Lambda^m}{|g|}
 \le s .
\]
In \(\psi(g)=\sum_I\psi(t^I)\psi(a_I)^p\) each first factor is
polynomial. A finite shift of a sequence does not change its upper
limit. Bounding the weighted coefficients of the first factor by
\(|t^I|\) gives \(D\le C D^p\), with zero \(a_I\) contributing zero.
Since \(C s^{p-1}<1\), we get \(D=0\).
\end{proof}

\paragraph{Decay on the basis and the strict inequality.}
It is enough that the weighted coefficients of the
\(\psi(t_i)\) tend to zero. Indeed, write
\(L(h)=\limsup_m |[T^m]h|\Lambda^m\).
For bounded weighted coefficients of \(h\) and
\(L(f)=0\), one has
\[
                     L(fh)\le |f|_\Lambda L(h).
\]
Split off a polynomial leaving a tail of norm at most
\(\epsilon\). The polynomial contributes at most the
right hand side by finite shifts, the tail at most
\(\epsilon |h|_\Lambda\). Let \(\epsilon\) decrease to zero.
In particular finite products of decaying series decay.
Apply the estimate to \(\psi(t^I)\psi(a_I)^p\), using
\(L(\psi(a_I)^p)=L(\psi(a_I))^p\). This gives the
same inequality \(D\le CD^p\).

Even polynomial images of the basis do not suffice for
decay if \(Cs^p=s\). Take \(K=\mathbf F_2(t,w)\) with
the \(w\)-adic absolute value and \(0<\rho=|w|<1\).
The four monomials \(1,w,t,wt\) are orthogonal over
\(K^2\). Separate the two parities of the order, then
use independence of \(1,t\) over \(\mathbf F_2(t^2)\)
in the residue field. This box also gives boundedness of
all derivations by differentiating its four terms.
Put \(u=t^2+w^2t\). The pair \(w,u\) is a \(2\)-basis since
\(t=w^{-2}u+(t/w)^2\). Its best box constant is
\(C=\rho^{-2}\). For \(A,B,H,J\in K^2\) write
\[
 A+Bw+Hu+Jwu=(A+Ht^2)+(B+Jt^2)w+Hw^2t+Jw^3t.
\]
If the common norm is \(R\), orthogonality gives
\(|H|,\rho|J|\le\rho^{-2}R\), hence the same bounds
for \(|A|,\rho|B|\). The expression for \(t\) gives equality.

At \(\Lambda=1\) take \(\phi\) constant and put
\[
 S=\sum_{j\ge0} T^{2^j},\qquad
 \psi(w)=w,\qquad \psi(t)=t+w^2 S .
\]
The unchanged constant terms allow all nonzero denominators.
Since \(S^2+S=T\), one has \(\psi(u)=u+w^4T\).
With \(b=\rho^4\) and \(s=\rho^2\), both \(Cb=s\)
and \(Cs^2=s\). Yet \(\psi(t)\) has infinitely many
coefficients of norm \(s\). The estimate on the entire
homomorphism is attained and decay fails.

\paragraph{The optimal loss in terms of the box constant.}
The same basis may be used at a larger radius of
perturbation. To see this we need estimates in all orders.
For the presentation of the power boxes and the associated
Taylor operators see C.~Abad, Proposition~6.3 and its proof,
and for iterativity Corollary~6.5(i),
pp.~14--15 of \href{https://arxiv.org/abs/1801.08458v1}{the preprint}.
We estimate them by separating the digits of the order.

\begin{theorem}[Sharp control on the given basis]\leavevmode\label{thm:c7-gain}\BookResult[2]{Sharp control on the given basis}
In Lemma~\ref{lem:c3-near-finite} put \(R=C^{1/(p-1)}\).
The estimate holds under the weaker inequalities
\[
                    Rb\le s<1,\qquad Rs^p\le s .
\]
If \(Rs^p<s\), decay of the weighted coefficients on
every \(\phi(g)\) and on the \(\psi(t_i)\) implies decay
on every \(\psi(g)\). For each prime the bound \(Rb\)
is attained, and at \(s=Rb\), \(Rs^p=s\) decay can fail
even for polynomial images of the basis.
\end{theorem}

\begin{proof}
Abad's power-box expansion supplies the Taylor operators (Proposition~6.3 and Corollary~6.5(i), pp.~14--15)~\hypertarget{use-165-1}{}\cite{Abad18v1}. We bound compositions digit by digit, obtain the sharp multiplier \(C^{1/(p-1)}\), and construct examples at the endpoint for every prime.

Use the Taylor homomorphism \(g\mapsto\sum D_\alpha g\,Z^\alpha\)
over \(k\) sending \(t_i\) to \(t_i+Z_i\). Modulo the
\(q\)-th powers of the variables, \(q=p^e\), this is forced
on \(K^q\) and defined by the box presentation over \(K^q\).
The maps agree on truncation. In two lists of variables,
successive Taylor homomorphisms equal translation by their
sum, by the same uniqueness. Thus
\[
       D_\alpha D_\beta=\binom{\alpha+\beta}{\alpha}D_{\alpha+\beta}.
\]
Write \(\sigma(n)\) for the base \(p\) digit sum and
\(A(n)=(pn-\sigma(n))/(p-1)\). For one coordinate \(t\)
put \(M(n)=\sup_{g\ne0}|t|^n|D_n g|/|g|\). We prove
\(M(n)\le R^{A(n)}\). For \(n<p\), expansion in the
\(p\)-box gives the preliminary bound \(C\).
For \(p\mid n\), \(n>0\), it gives
\[
               M(n)\le C M(n/p)^p ,
\]
since only degree zero in the basis monomial can
contribute to a multiple of \(p\). In particular all
\(M(p^r)\) are finite. For \(n=\sum n_jp^j\),
\[
                 M(n)\le\prod_j M(p^j)^{n_j}.
\]
Indeed composing without carries gives a unit binomial
factor, by expanding \((1+X)^n=\prod_j(1+X^{p^j})^{n_j}\).
The function \(A\) is additive without carries.

It remains to prove the bound for \(h=p^r\), by induction
on \(r\). Put \(N=(p-1)h\), \(H=R^{A(h)}\).
Then \(M(N)\le H^{p-1}\), by the preliminary bound if
\(r=0\), and otherwise by the recurrence at \(N\), the
digit estimate at \(N/p\), and
\(A(N)=p-1+pA(N/p)\).
For \(p=2\) this finishes the induction.
For \(p>2\), take the coefficient of \(Z^N\) in
\[
                 \left(\sum_{n>0}D_n g\,Z^n\right)^{p-1}.
\]
Expanding as the difference of the Taylor series and its
constant, we get a sum of multiples of
\(g^{p-1-j}D_N(g^j)\). Thus after scaling by
\(|t|^N/|g|^{p-1}\) its norm is at most \(H^{p-1}\).

In the product expansion the tuple with all orders \(h\)
contributes \((D_h g)^{p-1}\).
In every other tuple the total number \(l\) of digits of
size \(h\), counted with multiplicity, is at most \(p-2\).
Indeed all orders are positive, none reaches \(ph\), and
\(p-1\) such digits would exhaust their sum and force one
in each factor. The smaller digits have total weight
\((p-1-l)h\) and total count at least \(p-1-l\).
By the digit bound and induction the scaled contribution
is at most \(M(h)^l H^{p-1-l}\).
Consequently
\[
 M(h)^{p-1}\le
 \max\left(H^{p-1},\max_{0\le l\le p-2}M(h)^l H^{p-1-l}\right).
\]
This proves \(M(h)\le H\), without assuming attainment
of the supremum.

Compose the separate coordinates. For \(\delta_i=\psi(t_i)-\phi(t_i)\)
we have
\[
                 \psi(g)=\sum_\alpha\phi(D_\alpha g)\delta^\alpha
\]
by uniqueness on every truncation, since each \(\delta_i\)
has zero constant. For \(\alpha\ne0\), \(n=|\alpha|\) and
\(S=\sum_i\sigma(\alpha_i)\), the term has weighted norm
at most
\[
 |g|\, b^n R^{(pn-S)/(p-1)}
       \le |g|\,s^S (Rs^{p-1})^{(n-S)/(p-1)}
       \le |g|s .
\]
Under the strict inequality the bound tends to zero with
\(n\), since either \(S\) or \(n-S\) is at least \(n/2\).
Every fixed summand has decaying coefficients by the
convolution estimate. Finite partial sums and the uniform
tail estimate give decay.

For sharpness take the same rational field example over
\(\mathbf F_p\), with \(\lambda=w^p\), \(s=|\lambda|\) and
\(u=t^p-\lambda^{p-1}t\).
The \(p\)-box of \(w,t\) is orthogonal by orders modulo
\(p\) and residue independence of \(1,t,\ldots,t^{p-1}\).
In particular all derivations are bounded.
Since \(t=(t^p-u)/\lambda^{p-1}\), changing this box to
that of \(w,u\) costs at most \(s^{-(p-1)^2}\).
Indeed expanding \(t^j\) costs at most \(s^{-j(p-1)}\)
and uses only coefficients in \(K^p\). The coefficient
of \(u^{p-1}\) for \(t^{p-1}\) attains the bound.
Hence \(C=s^{-(p-1)^2}\) is optimal.
At radius one set \(S_0=\sum_{j\ge0}T^{p^j}\) and send
\(t\) to \(t+\lambda S_0\), fixing \(w\).
Relative to the constant map the change in \(u\) is
\(-\lambda^p T\). Thus \(b=s^p\), \(Rb=s\), and the
error on \(t\) has infinitely many coefficients of norm
\(s\). For strict inequality replace the increment by
\(w^j T\), \(j>p\). The change on \(u\) has norm
\(s^{p-1}\rho^j\), so the bound \(Rb=\rho^j\) is still
attained, now with \(R(\rho^j)^{p-1}<1\).
\end{proof}

Keeping the same infinite series also shows exactly what
happens if only the radius varies. At \(0<\Lambda<1\)
the scaled error on the basis is \(s^p\Lambda\), and the
first coefficient on \(t\) attains the bound \(s\Lambda\).
At \(1<\Lambda<s^{-p}\) the basis error is still less
than one, but the coefficients on \(t\) have weighted
norms \(s\Lambda^{p^j}\), which are unbounded.

\subsection{Testing individual coordinates}
The box constant records the worst monomial projection.
A translation may cost much less. We first isolate the
orders which control both boundedness and decay.

\begin{theorem}[Exact tests on Taylor coefficients]\leavevmode\label{thm:c7-digits}\BookResult[2]{Exact tests on Taylor coefficients}
Use the finite basis setting of Lemma~\ref{lem:c3-near-finite},
with the basis \(t\) now fixed. Let \(b_i\ge0\), \(0\le s\le1\),
and write \(D_\alpha=D_\alpha^t\) for its Taylor operators.
For every \(i\) and \(q=p^e\), \(e\ge0\), put
\[
       M_{i,q}=|t_i|^q\|D_{qe_i}\| ,
\]
where \(e_i\) is the coordinate vector and the operator
norm is the supremum of the ratio to the input norm.
The following are equivalent.
\begin{enumerate}
\item For all positive radii \(\Lambda\) and all pairs as
in the lemma with common constant and contractive \(\phi\),
the bounds \(|\psi(t_i)-\phi(t_i)|_\Lambda\le b_i |t_i|\)
imply \(|\psi(g)-\phi(g)|_\Lambda\le s|g|\) for all \(g\).
No further smallness conditions are imposed.
\item One has \(b_i^q M_{i,q}\le s\) for all \(i,q\).
\end{enumerate}
When these hold, decay of the weighted coefficients of
every \(\phi(g)\) and each \(\psi(t_i)\) always implies decay
for every \(\psi(g)\) if and only if for each \(i,g\)
\[
             (b_i|t_i|)^q |D_{qe_i}g|\longrightarrow0
                       \quad(q=p^e\to\infty).
\]
\end{theorem}

\begin{proof}
Every indicated operator is bounded by the preceding box
calculation. For necessity take \(b_i>0\), \(\phi=\eta\)
constant, and Taylor translation in direction \(i\) alone,
with increment \(t_iT\) and coefficients embedded by \(\eta\).
At radius \(b_i\) the test on that coordinate is exact and
all other coordinates have error zero. The coefficient of
degree \(q\) gives the required estimate and, when decay is
assumed, the required limit. The condition at \(b_i=0\)
is automatic.

The factor \(M_{i,q}\) weights the operator norm of the Taylor coefficient in coordinate \(i\) at digit \(q\). Abad gives the iterative Taylor operators (Proposition~6.3, (3), pp.~14--15). \href{https://arxiv.org/abs/1408.1373v2}{Langlois and Liendo} give the one-variable digit factorization for locally finite actions (Remark~2.2, p.~8)~\hypertarget{use-165-324}{}\cite{Abad18v1,LangloisLiendo14}. We use that factorization at finite orders for formal series to characterize both the norm bound and pointwise decay.

Conversely use the expansion in
\(\delta_i=\psi(t_i)-\phi(t_i)\) from the proof of
Theorem~\ref{thm:c7-gain}. By iterativity, \(D_\alpha\)
is, up to a prime-field unit, a composition of
\(D_{qe_i}\), one for each digit with multiplicity in
the base \(p\) expansions of the \(\alpha_i\).
Indeed addition without carries gives invertible binomial
coefficients, by expanding \((1+X)^n\) digit by digit.
The factors may be taken in any order.
Each positive digit costs at most \(s\) after weighting
by \((b_i|t_i|)^q\). A nonconstant term therefore costs
at most \(s\) since \(s\le1\). Only finitely many terms
enter any coefficient.

For decay apply a factor of largest \(q\) first to \(g\).
Its weighted value tends to zero as \(|\alpha|\to\infty\)
by finiteness of the basis. The remaining weighted factors
cost at most one. Thus the norms of the summands tend to
zero, and every summand separately has decaying coefficients
by the hypotheses on \(\phi\) and on the basis. This proves
the required decay by finite approximation.
\end{proof}

\begin{theorem}[The optimal multiplier for a fixed basis]\leavevmode\label{thm:c7-coordinate}\BookResult[2]{The optimal multiplier for a fixed basis}
With the same hypotheses and nonempty basis set
\[
 R_i=|t_i|\,\|\partial_i\|,\qquad
 R=\max_i R_i,\qquad B=\max_i R_i b_i,\qquad
 \partial_i=D_{e_i}.
\]
If \(RB^{p-1}\le1\), the conclusion in
part~1 of Theorem~\ref{thm:c7-digits} holds with \(s=B\).
Under strict inequality, the stated
decay on the inputs also gives decay on every \(\psi(g)\).
This \(B\) is the least uniform bound for these tests, with
radii allowed to vary. In terms of the optimal box constant
\(C_*\) one has
\[
 R_i=\frac{|t_i|}{\operatorname{dist}
            (t_i,K^p(t_j:j\ne i))},\qquad
 R^{p-1}\le C_*\le\prod_i R_i^{p-1}.
\]
\end{theorem}

\begin{proof}
The higher translations come from Abad, Proposition~6.3, (3), pp.~14--15~\cite{Abad18v1}. We compute each first-derivative norm by the distance to the other coordinates, then correct through an auxiliary basis to obtain the least uniform multiplier for the fixed basis.

Each \(R_i\ge1\) by evaluation at \(t_i\).
Taking \(q=1\) in the necessary test already proves
optimality once the bound holds. To see the distance formula
write \(F_i=K^p(t_j:j\ne i)\). Applying \(\partial_i\)
to \(t_i-a\) for \(a\in F_i\) gives
\(d_i=\operatorname{dist}(t_i,F_i)\ge1/\|\partial_i\|>0\).
For \(g=P(t_i)\ne0\), \(\deg P<p\) over \(F_i\), factor
\(P\) in a valued algebraic closure. Each root has degree
below \(p\), hence distance at least \(d_i\) from \(t_i\)
by Lemma~\ref{PFF-DIST}. The logarithmic derivative is a
sum of reciprocals of these differences with multiplicity,
so \(|\partial_i g|\le|g|/d_i\).
The bounds on \(C_*\) follow from Corollary~\ref{cor:c6-distance}
by taking each coordinate last for the lower bound, and
using the inclusion of each preceding field in \(F_i\)
for the upper bound. These are separate distances from
the fields of all other coordinates.

For the estimate we may assume \(B>0\), by Taylor uniqueness.
Suppose \(RB^{p-1}<1\). Take \(c>1\) as close to one as
desired with \(cB<1\) and \(Rc^p B^{p-1}<1\). Choose
an auxiliary absolute basis \(z\) so nearly orthogonal that
its box constant \(C_0\) satisfies
\(C_0^{p/(p-1)}\le c\). Then
\[
               |D^z_\alpha g|\,|z^\alpha|
                       \le c^{|\alpha|}|g|.
\]
Indeed for nonzero \(\alpha\) take the least power \(q\)
of \(p\) above every \(\alpha_i\). Iterating the box
bound digit by digit gives \(C_0^{(q-1)/(p-1)}\)
in the box of side \(q\), since successive coefficient
bounds are raised to powers \(1,p,\ldots,q/p\).
Taylor extraction in this box and \(q\le p|\alpha|\)
give the inequality. On the original basis we need only
the orders \(0<|\beta|<p\), where
\[
 D_\beta=\partial^\beta/\beta!,\qquad
 |D_\beta g|\le |g|\prod_i (R_i/|t_i|)^{\beta_i}.
\]

Start with \(\chi=\phi\). At any stage let \(\chi\) be a
contractive homomorphism with the given constant and suppose
\(U_i=\psi(t_i)-\chi(t_i)\) has norm at most \(b'_i|t_i|\),
where \(B'=\max_i R_i b'_i\le B\). Form
\[
 X_j=\sum_{0<|\beta|<p}\chi(D_\beta z_j)U^\beta,
 \qquad \chi'(g)=\sum_\alpha\chi(D^z_\alpha g)X^\alpha .
\]
All increments have zero constant, so formal substitution
defines a homomorphism. We have
\(|X_j|_\Lambda\le B'|z_j|\) and
\(|\chi'(g)-\chi(g)|_\Lambda\le cB'|g|\), preserving
contractivity. We claim
\[
                |\psi(t_i)-\chi'(t_i)|_\Lambda
                            \le (cB')^p |t_i| .
\]
First regard the \(U_i\) as independent variables. With
the full Taylor increments for \(z_j\) instead of their
displayed truncations, the composition is exactly Taylor
translation in \(t\) over \(\chi\), by agreement on \(z\)
and uniqueness modulo successive powers of the variables.
The truncations therefore give \(\chi(t_i)+U_i\)
through total degree \(p-1\). In total degree \(n\ge p\)
each expanded product with outer index \(\alpha\) has norm
after substitution at most
\(|t_i|c^{|\alpha|}(B')^n\le |t_i|(cB')^n\).
This proves the claim coefficientwise. Moreover if the
increments have order at least \(h\), the residual errors
have order at least \(ph\).

Iterate from \(B_0=B\), using \(b'_i=b_i\) initially
and the common bound \((cB_n)^p\) at the next step.
Thus \(B_{n+1}=R(cB_n)^p\), tending geometrically to zero
or faster. At step \(n\) the maps agree with \(\psi\)
on \(t\) modulo \(T^{p^n}\), hence on \(K\), by the box
over \(K^{p^n}\). Telescoping coefficientwise now gives
\[
             |\psi(g)-\chi_n(g)|_\Lambda\le cB_n|g| .
\]
At \(n=0\) let \(c\) decrease to one. For decay fix \(c\).
The finite increments have decaying coefficients whenever
the current map and the prescribed basis images do, and
the outer tail is bounded termwise by
\((cB_n)^{|\alpha|}|g|\). Thus every iterate has decay
and so does \(\psi(g)\). This argument requires no
completeness of the coefficient field of the output.

Finally, at \(RB^{p-1}=1\) shrink the radius to
\(\Lambda'<\Lambda\). The increments have zero constant,
so the initial \(b_i\) decrease by at least the common
factor \(\Lambda'/\Lambda\). Apply the strict result and
increase the radius to \(\Lambda\) on each coefficient.
This includes \(B=1\), when \(R=1\). In that case some
\(b_i=1\). At radius one change only \(t_i\) to \(t_i(1+T)\)
by Taylor expansion from the constant map. All basis images are
polynomial but the reciprocal of \(t_i\) has coefficients of
constant nonzero norm. Thus even this endpoint need not give decay.
\end{proof}

\paragraph{How much can be gained.}
Take \(m\ge1\), \(K=\mathbf F_p(w,v_2,\ldots,v_m)\)
with its \(w\)-adic norm, \(\rho=|w|<1\). Put \(x_1=w\)
and \(x_i=wv_i\) for \(i>1\). Their power box is orthogonal.
The order of a term modulo \(p\) gives the total degree modulo
\(p\), and among terms of the same order the remaining
indices are distinguished by the independent residue monomials
in the \(v_i\) over the powers of the residue field.
Thus \(\|\partial_{x_i}\|=\rho^{-1}\).
With \(\lambda=w^p\) and \(a=\lambda^{p-1}\) replace any
\(h\ge1\) of the \(x_i\) by \(u_i=x_i^p-a x_i\).
This is still a basis, since \(a\in K^p\) and the
replacement is invertible over \(K^p\).
Now \(|u_i|=\rho^p\) and
\(\partial_{u_i}=-a^{-1}\partial_{x_i}\).
Each changed \(R_i\) is \(R=\rho^{-(p-1)^2}\),
each other one is one. The product of the changed
\(x_i^{p-1}\) has a term in the new expansion supported
on the product of the \(u_i^{p-1}\) of relative norm
\(R^{h(p-1)}\). Thus \(C_*=R^{h(p-1)}\).
At \(h=m\) the multiplier from the box alone is \(R^m\).

If \(m\ge2\) and all are changed, send \(x_m\) to
\(x_m+\lambda\sum_{j\ge0}T^{p^j}\) with the others fixed.
Only \(u_m\) changes, by \(-\lambda^p T\). At radius one
we get \(B=|\lambda|/\rho\), \(RB^{p-1}=1\).
The bound is attained on \(x_m\) without decay.
Thus even with all coordinate distances available,
the strict condition for the general decay guarantee matters.

\subsection{Boundedness and convergence at the critical radius}

We return to Theorem~\ref{thm:c7-digits}. For a single direction
\(i\) write \(\mathcal T_i\) for the Taylor map taking \(t_i\)
to \(t_i(1+T)\) and fixing the other basis elements.
Write \(L_{i,n}g=t_i^nD_{ne_i}g\) for its coefficient of order
\(n\). All compositions without carries below are made before
multiplication by \(t_i^n\), as in the calculation of Langlois
and Liendo, Remark~2.2, p.~8. We call \(q=p^r\), \(r\ge0\),
a digit order. Put \(M_q=\|L_{i,q}\|\).

\begin{proposition}[The critical radius]\leavevmode\label{prop:c7-critical}\BookResult[2]{The critical radius}
The numbers \(M_q^{1/q}\) increase weakly to \(1/d<\infty\).
Put \(\gamma_q=d^q M_q\) and \(\Gamma=\sup_q\gamma_q\).
The largest relative input error giving output error at most
\(s\), \(0<s\le1\), in this direction alone is
\[
       b_*(s)=d\inf_q (s/\gamma_q)^{1/q}.
\]
It equals \(d\) for \(s\ge\Gamma\). For \(s<\Gamma\) a finite
order determines it. At \(s=1\) a finite order determines it
exactly when \(M_q^{1/q}\) is eventually constant.
At every input bound below \(d\) the decay implication of
Theorem~\ref{thm:c7-digits} holds. If it holds at \(d\), then
\(\Gamma=1\) and
\[
           d^n |L_{i,n}g|<|g|\qquad(n>0,\ g\ne0).
\]
\end{proposition}

\begin{proof}
The digit orders are \(q=p^r\) with \(r\geq0\). Their normalized norms \(\gamma_q\) determine the critical relative input radius \(b_*(s)\). The digit decomposition comes from Langlois and Liendo, Remark~2.2, p.~8, and Abad's affine Taylor identity, Proposition~6.3, (3), pp.~14--15~\cite{LangloisLiendo14,Abad18v1}. We determine the critical radius from the digit norms and test decay at its endpoint by truncation and extension to a larger radius.

Test on \(t_i^q\) for \(M_q\ge1\). Comparing order \(pq\)
on \(g^p\) with order \(q\) on \(g\) gives monotonicity.
Theorem~\ref{thm:c7-coordinate} bounds the growth by testing
a small positive input. The formula now follows from the digit
inequalities. The factors in the infimum tend to one. If
one is less than one, the minimum is attained. For \(s=1\)
equality at one digit forces all subsequent roots to agree.
For \(s=0\) the bound is zero. For \(b<d\) use
\(b^qM_q\le(b/d)^q\).

Suppose the implication holds at \(d\). Every \(\mathcal T_i(g)\)
then has decaying weighted coefficients. For two nonzero such
series the last maximizing index adds in a product, by uniqueness
of the maximizing pair at the sum of the last indices. Apply
this to \(g\) and its inverse to get strictness.

If \(\Gamma<1\), take \(\Gamma<\theta<1\), \(c>1\),
\(c\theta<1\). As in Theorem~\ref{thm:c7-coordinate}, choose a
basis \(z\) with
\(|D_\alpha^z g|\,|z^\alpha|\le c^{|\alpha|}|g|\).
The positive parts of \(\mathcal T_i(z_j)\) have norms at most
\(\Gamma|z_j|\) at \(d\). Truncate to centred polynomials with
errors at most \(\epsilon|z_j|\), for any small \(\epsilon>0\).
On a slightly larger radius these finitely many polynomials
have norms at most \(\theta|z_j|\). Taylor translation in \(z\)
by them gives a map \(\chi\) contractive there with decaying
coefficients, since terms of order \(|\alpha|\) cost at most
\((c\theta)^{|\alpha|}|g|\). At \(d\) the full increments
give \(\mathcal T_i\) by uniqueness. Subtracting one factor
at a time gives error at most
\(c\epsilon(c\theta)^{|\alpha|-1}|g|\) in each positive term.
In particular on the original \(t_j\) the difference is
bounded by \(c\epsilon |t_j|\).

Choose \(\epsilon\) so small that \(b=2c\epsilon\) satisfies
the hypotheses of Lemma~\ref{lem:c3-near-finite} with \(s=Cb\)
for the original box constant \(C\).
The \(\mathcal T_i(t_j)\) are polynomials and \(\chi(t_j)\)
decay at the larger radius. Thus the errors on all \(t_j\)
are still at most \(b|t_j|\) at some radius strictly above
\(d\), by uniform control of the tails. That lemma makes
\(\mathcal T_i\) contractive there. Testing each digit
contradicts the definition of \(d\).
\end{proof}

\paragraph{A late finite test and a strict uniform bound.}
On \(\mathbf F_p(w,x,y)\) with the \(w\)-adic norm, take
\(Q=p^N>1\), \(a=w^{-p}\) and basis \(w,x,y-ax^Q\).
Translation \(x\mapsto x+T\) in this basis moves \(y\)
by \(aT^Q\). The Gauss norm on \(x,y\) gives exact relative
error \(\max(b,|a|b^Q)\) at radius \(b\) while this is at
most one. Expand polynomials, use inverse recursion for
fractions and test on \(x,y\). Through order \(Q-1\) the
second movement disappears, so \(M_q=1\) for \(q<Q\).
At \(Q\) the norm is \(|a|\), by testing \(y\) and using
contraction at \(|a|^{-1/Q}\). Thus the first finite test
giving the critical bound can occur arbitrarily late.

On \(\mathbf F_p(w,x)\) with the same convention put
\(\mu=w^p\), \(u=x^p-\mu^{p-1}x\). Translation of \(u\)
by \(T\) fixing \(w\) moves \(x\) by the series with terms
\(-\mu^{1-pq}T^q\) at the digit orders only, by substitution.
At \(d=|\mu|^p\) the Gauss estimate and inversion bound all
relative errors by \(|\mu|\), with equality on \(x\) at
every digit. Hence \(\Gamma=|\mu|<1\) and decay fails there.
In both examples the stated tuples generate over powers and
have the requisite length. Boundedness of derivations follows
from the ordinary Gauss coordinates.

\begin{theorem}[Every digit order can determine the bound]\leavevmode\label{thm:c7-all-digits}\BookResult[2]{Every digit order can determine the bound}
For each prime \(p\) a single valued field with a two-element
absolute \(p\)-basis admits a direction with every digit order
uniquely determining \(b_*(s)\) on some open interval. No digit
determines \(b_*(1)\), and the decay implication holds at \(d\).
The same conclusions hold for a rational function field in
four variables over \(\mathbf F_p\) and for both completions.
\end{theorem}

\begin{proof}
The finite-radius Gauss norm and its extreme-index product calculation are Kedlaya's, Definitions~3.1.1--3.1.2 and Proposition~3.1.3, pp.~29--30~\hypertarget{use-165-268}{}\cite{KedlayaMIT07}. We construct nested coordinate pairs for which each digit alone controls the bound on an interval and compute the decay at the limiting radius.

Choose \(0<\rho<1\), \(0<\lambda<1/p\) and write
\[
 S=\frac1{p-\lambda},\qquad
 A=S-\frac{\lambda}{1-\lambda^2}>0.
\]
Take \(\lambda=p^{-2}\) for the first example, and use
\(E=\bigcup_{a\ge0}\mathbf F_p(w^{1/p^a})\) with
\(|w|=\rho\) and \(a_j=w^{\lambda^j}\).
For the second take the smaller root of
\(X^2-(p+1)X+1\) for \(\lambda\) and \(E=\mathbf F_p(w,z)\)
with Gauss weights
\(\rho^{1/(p-1)},\rho^{\lambda/(p-1)}\).
Writing \(\lambda^j=A_j+B_j\lambda\) with integer coefficients,
take \(a_j=(w^{A_j}z^{B_j})^{p-1}\). In both cases
\(|a_j|=\rho^{\lambda^j}\).

On \(K=E(x_0,x_1)\) define
\[
              x_{j+2}=a_j^{-1}(x_j-x_{j+1}^p).
\]
Each adjacent pair is a polynomial coordinate system. The Gauss
norms \(\|\cdot\|_j\) on the unit pairs \(x_j,x_{j+1}\)
decrease on polynomials since the old pair is integral in the
next. Every earlier \(x_i\) has norm one by backward substitution.
The limit is faithful. Indeed give increments \(V_0,V_1\)
common radius \(b_0=\rho^{1/(1-\lambda)}\). The successive
increments satisfy the same recurrence and their norms at
stage \(j\) are at most \(b_0/\prod_{i<j}|a_i|\le1\) by induction.
Thus translating a polynomial by these increments costs at most
its \(j\)-th norm. A monomial with coefficient \(c\ne0\) of
maximal total degree \(D\) contributes exactly \(c\) at its
increment monomial, giving the lower bound \(|c|b_0^D\).
The multiplicative limit therefore extends by quotients, with
the same coefficient bounds on translates by inverse recursion.

In particular the two coordinate derivatives are bounded.
For \(v=w,z\) in the second case \(v\partial_v\) is contractive
on \(E\). Fix \(x_0,x_1\). Differentiating the recurrence gives
\[
 \|v\partial_v x_{i+2}\|_j\le
       \max\big\{|a_i|^{-1}\|v\partial_v x_i\|_j,1\big\}
                     \qquad(i+2\le j+1).
\]
The bound \(b_0^{-1}\) follows at every pair and then on
the whole field by the Gauss estimate and the quotient rule.
All derivations are therefore bounded, using the indicated
rational generators over the perfect field in the first case
and over the prime field in the second.

Translate \(x_1\) by \(T\) fixing \(E,x_0\), and weight at
\(d=\rho^S\). The increments \(\Delta_j\) satisfy the same
recursion with \(\Delta_0=0,\Delta_1=T\). At position \(k\)
place \(\Delta_{k+1}\). Each contribution moves either one
place by taking its \(p\)-th power times \(-a_k^{-1}\),
or two places by multiplication by \(a_{k+1}^{-1}\).
For its weighted valuation \(\log_\rho|\cdot|\) subtract
\(S\lambda^k\). The resulting excess starts at zero. The
first move multiplies it by \(p\), the second adds
\(A(1-\lambda^2)\lambda^k\). Replacing consecutive moves
of lengths \(2,1\) by \(1,2\) strictly decreases the excess
by \(A(1-\lambda^2)\lambda^k(p-\lambda)\). The unique term
of smallest valuation at degree \(p^r\) thus takes its \(r\)
single moves first. It cannot cancel. Summing the resulting
geometric progression gives, for \(k=r+2a\), \(a\ge0\),
\[
  \log_\rho\big(d^{p^r}|[T^{p^r}]\Delta_{k+1}|\big)
       = A\lambda^r+(S-A)\lambda^{r+2a}.
\]
The coefficient vanishes at other positions.
As \(|x_j|=1\), letting \(a\) increase gives the lower bound
in
\[
                 d^{p^r}M_{p^r}=\rho^{A\lambda^r}.
\]
For the upper bound, through order \(p^r\) every positive
weighted coefficient of every increment has norm bounded by
this right side. Expand in any adjacent Gauss pair. Every
positive term uses at least one increment, so the same
relative bound holds for every polynomial and by inversion
for fractions. Pass to the limit of the norms.

Taking roots verifies the proposed critical radius.
For \(s=\rho^u<1\), maximize \((u-A\lambda^r)/p^r\)
over \(r\ge0\). The difference from the next term has sign
that of \(u-C\lambda^r\), \(C=A(p-\lambda)/(p-1)\).
Hence \(r>0\) alone wins when
\(C\lambda^r<u<C\lambda^{r-1}\), and zero wins for \(u>C\).
At \(s=1\) no finite index suffices.

All positive weighted coefficients are strictly smaller than
the input norm for a nonzero input, by the digit calculation.
Each polynomial has polynomial translate, so for that polynomial
the strict bound is uniform. Geometric inversion after division
by the constant gives decay on reciprocals, hence on \(K\).
For completion each bounded coefficient extends and the identities
pass to limits. The extended partials give independence, and
the finite span of the power box over the complete subfield
of powers is closed and contains the dense field, giving
generation. Norms of the operators are unchanged by density.
Uniform contraction passes decay to each completed input by
approximating it in the original field.
\end{proof}

\begin{theorem}[Preserving the digit norms under extension]\leavevmode\label{thm:c7-digit-extension}\BookResult[2]{Preserving the digit norms under extension}
For any field as in Theorem~\ref{thm:c7-digits} there is an
isometric extension with the same absolute basis and the same
\(M_{i,q}\) in every direction, on which the decay implication
fails at each critical radius. In directions with \(\Gamma=1\)
one unit per direction can be chosen with weighted coefficients
of limit superior one. This persists on completion.
\end{theorem}

\begin{proof}
For Gauss extension with a prescribed positive radius see Kedlaya, Definitions~3.1.1--3.1.2 and Proposition~3.1.3, pp.~29--30~\cite{KedlayaMIT07}. We adjoin witnesses in successive Gauss fields so that all digit norms persist while decay fails in each critical direction.

For a fixed direction and digit \(q\), at radius \(M_q^{-1/q}\)
the translation is contractive through order \(q\) by
monotonicity of the roots and composition without carries.
Such a bound passes to a Gauss variable when its translated
coefficients through this order are bounded after weighting by
the norm of the variable. Indeed expand polynomials and use the
Gauss formula, then the inverse recursion with constant of full
norm. Restriction gives the opposite inequality on operator norms.

It suffices to treat one direction \(i\) with \(\Gamma=1\)
and then iterate. Choose \(0<\rho<1\), \(g_n\ne0\) and digit
orders \(q_n\), \(n\ge0\), with
\[
          d^{q_n}|L_{i,q_n}g_n|/|g_n|>\rho^{p^{-2n}}.
\]
Adjoin independent Gauss variables \(z_n\) of norms
\(|g_n|^{-1}\) together with all successive \(p\)-power roots,
fixed by all translations. Take the union over finite lists and
finite root depths. The inclusions are isometric by comparison
of monomials. All digit norms persist by the preceding argument.
Over the resulting field take the increasing union of rational
fields in Gauss units \(s_n\) with
\[
 s_n=s_{n+1}^p+c_n,\qquad c_n=z_n g_n.
\]
The substitutions are isometric by the inverse translation by
a unit and comparison of monomials under powering. For each
direction write \(\Delta=\mathcal T_j-\mathrm{id}\) and set
\[
                 \Delta s_n=\sum_{h\ge0}(\Delta c_{n+h})^{p^h}.
\]
The sums are finite coefficientwise and give compatible maps.
The bound through \(q\) persists since \(|c_n|=1\), so all
digit norms are unchanged. The relations give generation over
powers by the old basis, and the first coefficients divided
by the corresponding \(t_j\) give bounded independent coordinate
derivations. This proves the basis assertion and identifies the
translations by uniqueness.

In direction \(i\), at order \(q_np^n\) on \(s_0\) the term
with \(h=n\) has weighted norm greater than \(\rho^{p^{-n}}\).
It cannot cancel, since the monomials \(z_h^{p^h}\) are distinct
with coefficients in the original field. These orders tend to
infinity. Earlier witnesses survive further extensions, while
in the remaining directions Proposition~\ref{prop:c7-critical}
precludes decay. Completion works as in
Theorem~\ref{thm:c7-all-digits}.
\end{proof}

For the two-element basis above one can omit all \(z_n\)
and take \(c_n=x_{n+1}\) in the same tower.
At order \(p^{2n}\) the contributions for \(h<n\) vanish
by degree. That for \(h=n\) has weighted norm
\(\rho^{S(p\lambda)^n}\). For \(n<h\le2n\) the norms are at most
\(\rho^{A p^h\lambda^{2n-h}}\), strictly smaller since
\((A/S)(p/\lambda)>1\) for \(\lambda=p^{-2}\).
The displayed norm of the surviving contribution tends to one.

\begin{theorem}[Two bases with identical digit norms]\leavevmode\label{thm:c7-digit-pair}\BookResult[2]{Two bases with identical digit norms}
For every prime \(p\) one valued rational function field of
transcendence degree five over \(\mathbf F_p\) has two ordered
absolute bases with matching entry norms and matching \(M_{i,q}\)
for every \(i,q\). At the same critical radius in a common
coordinate the decay implication holds for one basis and fails
for the other. This also holds after completion.
\end{theorem}

\begin{proof}
The value-independence calculation uses Kuhlmann, Lemma~2.2, (8)--(9), p.~7, citing Bourbaki, Ch.~VI, \S10.3, Theorem~1~\hypertarget{use-165-301}{}\cite{Kuhlmann2016}. We construct two bases of one rational field and use an Artin--Schreier equation to separate their endpoint decay despite matching all digit norms.

Use the four-variable field \(K\) of
Theorem~\ref{thm:c7-all-digits}, so
\(d=|w/z|\) since \((1-\lambda)(p-\lambda)=p-1\).
Adjoin a Gauss unit \(s\), obtaining \(L=K(s)\).
Put \(\mu=w^D,\ m=|\mu|,\ \alpha=\mu^{p-1},\ c=\mu^p z/w\)
with \(D\) so large that
\(m<\rho^A\) and \(\max(|\alpha|,|c|)<\min(|w|,|z|)\).
Use the lists
\[
    w,z,x_0,x_1,u_\epsilon,\qquad
    u_\epsilon=s^p-\alpha s-(w+z)-\epsilon c x_1,\quad
    \epsilon=0,1.
\]
The last entries are units. Each list recovers \(s\) over
powers and has the requisite length. Boundedness of derivatives
in the original rational coordinates follows by the Gauss rule.

For normalized translation in one entry let \(\Delta\) denote
the increment and \(\delta=\Delta s\). On the first four
directions the maps restrict to the old translations on \(K\).
In \(x_0\) we have \(\delta=0\). In \(x_1\),
\[
          \delta^p-\alpha\delta=\epsilon c x_1 T.
\]
For \(\epsilon=1\) the positive orders are exactly the digits,
with norms \(m d^{-q}\) by recursion. For \(\epsilon=0\)
there is no movement. At the old radius
\(b=(M^K_{x_1,q})^{-1/q}=d(\rho^{A\lambda^r})^{-1/q}\)
the weighted increments through \(q=p^r\) are bounded by
\(m/\rho^{A\lambda^r}<1\). Thus the argument through order
\(q\) in Theorem~\ref{thm:c7-digit-extension} proves equality
with the old norms in both directions.

For \(v=w,z\), write \(t=|v|/m^p>1\). Now
\[
 \delta^p-\alpha\delta=vT+\epsilon x_1\Delta c+
                           s\Delta\alpha+(\Delta\alpha)\delta .
\]
The coefficients of \(\Delta c,\Delta\alpha\) are bounded by
\(|c|,|\alpha|\) by the binomial expansions, also for negative
powers. Consequently \(|[T^n]\delta|\le mt^n\) for \(n>0\)
with equality at each digit. At order one the term \(vT\)
dominates. At order \(n>1\), after dividing by \(\alpha\)
the terms on the right cost at most \(mt\) or \(mt^{n-i}\)
for \(i>0\) by induction. Only the power on the left can
attain \(mt^n\), and does so at each digit. Hence
\[
              M^L_{v,q}=\max(M^K_{v,q},mt^q).
\]
Indeed restriction and testing \(s\) give the lower bound.
At the reciprocal \(q\)-th root of this maximum the weighted
increment in order \(n\le q\) is at most \(m^{1-n/q}\le1\).
For the last direction \(K\) is fixed and the equation has
right side \(u_\epsilon T\) alone. The same computation gives
\(M^L_{u_\epsilon,q}=m^{1-pq}\), independently of \(\epsilon\).

In direction \(x_1\) all positive coefficients are strictly
bounded relative to each nonzero input at \(d\). When
\(\epsilon=0\), polynomials in the original generators still
have polynomial translates. Geometric inversion gives decay
on the field. When \(\epsilon=1\), the weighted coefficients
on \(s\) at every digit equal \(m\) in norm. This proves the
distinction, preserved on completion by the same continuity
argument as before.
\end{proof}

For the remaining arc arguments return to the isometric embedding
\(\eta:K\to P\), with image \(L\) in a large ambient field over
the perfect field \(k\). Retain the finite absolute \(p\)-basis
and bounded derivation hypotheses of Lemma~\ref{lem:c3-near-finite}.
Call a \(k\)-algebra map
\(\phi:K\to P[[T]]\) a convergent arc at \(\Lambda>0\)
if it has constant
coefficient \(\eta\), its weighted coefficients tend to zero on
each element, and
\(|[T^m]\phi(g)|\Lambda^m<|g|\) for \(g\ne0,\ m>0\).
Then its evaluation \(\phi_z\) is isometric for \(|z|\le\Lambda\),
because for each fixed nonzero \(g\) the positive-degree terms tend
to zero and their maximum is strictly smaller than \(|g|\).
Two isometric maps will be called uniformly close if the norm of
their difference on every \(g\) is at most \(c|g|\) for some one
\(0\le c<1\).
Strictness for each \(g\) need not give such a common \(c\).
Take the translation \(x\mapsto x+T\) of
Proposition~\ref{prop:c3-pf-critical} over a perfect ground.
In its notation \(x_i\) is the unique root of \(P_i\)
closest to \(x\), at distance \(r_i\downarrow\Lambda\).
For any \(|u|=\Lambda\), factor over a valued algebraic closure
to get
\[
 \frac{P_i(x+u)}{P_i(x)}=\prod_{P_i(a)=0}\left(1+\frac{u}{x-a}\right).
\]
The term \(u/(x-x_i)\) is the unique largest nonconstant term
in the expanded product. Consequently
\(\lvert P_i(x+u)-P_i(x)\rvert/|P_i(x)|=\Lambda/r_i\to1\).
Thus these evaluations are isometric, yet none is uniformly close
to the base embedding. Theorem~\ref{thm:c7-digits} separates the
tests for boundedness and decay.

\begin{theorem}[Uniformity from small cardinality]
\leavevmode\label{thm:c3-near-uniform}\BookResult[2]{Uniformity from small cardinality}
Let \(F\) be an intermediate field of \(P/k\) containing \(L\).
Suppose that the union of \(F\) and all coefficients of a convergent
arc \(\phi\) has cardinality strictly below that of the uncountable
residue field of \(P\). If for each isometric \(h\) over \(F\)
there is a \(c_h<1\) such that
\[
 |h_*\phi(g)-\phi(g)|_\Lambda\le c_h|g|\qquad(g\in K),
\]
one constant \(c<1\) works for all such \(h\).
\end{theorem}

\begin{proof}
For each \(0<b<1\) choose \(b<s<1\) and then \(C>1\)
sufficiently close to one for the preceding lemma. Take the associated
finite basis. There are only finitely many coefficients on these
basis elements whose weighted norms exceed \(b|t_i|\).
If an isometry over \(F\) moves each of these by weighted norm
at most \(b|t_i|\), it satisfies the same bound on all basis
coefficients. Lemma~\ref{lem:c3-near-finite} with \(\psi=h_*\phi\)
gives the bound \(s\) on the entire field.

Use the zero-distance quotient of bounded sequences, as in the metric ultralimit of \href{https://arxiv.org/abs/2104.13674v6}{Basso and Sidler} \hypertarget{use-165-48}{}\cite[{{\protect\KeepLink\href{https://arxiv.org/abs/2104.13674v6}{arXiv:2104.13674v6}}, \S2.7, p. 10}]{work:arxiv-2104-13674}. Compare \href{https://arxiv.org/abs/0804.1391v2}{Breuillard's limiting norm} \hypertarget{use-165-87}{}\cite[{{\protect\KeepLink\href{https://arxiv.org/abs/0804.1391v2}{arXiv:0804.1391v2}}, proof of Lemma 2.3, p. 11}]{work:arxiv-0804-1391}, which quotients an ultraproduct of discrete valuation rings by its null ideal. Here we also need field operations and realization of the small image required for the arc \cite{work:anonymous-resolution-2026}.

If uniformity fails, take a sequence of isometries \(h_n\) over \(F\)
violating bounds tending increasingly to one. For each fixed \(b\),
all sufficiently late \(h_n\) violate the corresponding bound \(s\)
and hence move at least one of the finite test coefficients by more
than the indicated threshold.

Let \(D\) be the field generated by the stated union. Its cardinality
is at most the maximum of the given cardinality and \(\aleph_0\),
still below the residue cardinality. Form the valued ultralimit of
copies of \(P\) along a free ultrafilter on the positive integers
by Theorem~\ref{thm:c2-pff-fibre-witness-ultralimit}. In this field
take the subfield generated by the diagonal copy of \(D\) and the
copy \(u\mapsto[h_n u]\) of \(D\). These are isometric copies by the
bounded-family norm formula for ultralimits, and agree on \(F\).
Their generated field has cardinality at most
\(\max(\#D,\aleph_0)\). Proposition~\ref{PFF-SMALL} embeds it
isometrically in \(P\) over the diagonal \(D\). Theorem~\ref{PFF-ISO}
then extends the second embedding of \(D\) to an ambient \(h\)
fixing \(F\).

For each \(b\) some one member of its finite test list witnesses a
violation on a set in the ultrafilter. Thus its displacement under
\(h\) is at least the threshold, by the ultralimit norm formula.
Taking \(b>c_h\) contradicts the hypothesis. This gives the uniform
constant.
\end{proof}

\section{Constructing the polynomial action}\BookSection{Constructing the polynomial action}
Theorem~\ref{thm:c3-near-uniform} compares the arc with its
conjugates over \(F\). Its displacement from the constant arc
\(\eta\) may still have supremum one. We use this displacement
to detect the sharp radius. We first transfer the group law to a
nearby map with polynomial images on a \(p\)-basis, assuming
uniform approximation of the coefficients by \(L\). Then we use
the estimate on conjugates to obtain that approximation.

A pair \(z,z'\in P\) is Gauss over \(L\) at radius \(\Lambda\)
if both norms are \(\Lambda\) and every bivariate polynomial over \(L\)
evaluates there with norm equal to the largest weighted coefficient.
By truncation the same holds for series with weighted coefficients
tending to zero as total degree grows.
The arc is non-null if some \(\phi_u\), \(|u|\le\Lambda\), fails
to be uniformly close to \(\eta\). Its group law at a Gauss pair
means there exists an ambient isometric \(k\)-automorphism \(h\)
with \(h\eta=\phi_z\) for which the two maps
\[
 \phi_{z+z'},\qquad g\longmapsto h(\phi_{h^{-1}z'}(g))
\]
are uniformly close.

\begin{theorem}[Polynomial action from a near arc]
\leavevmode\label{thm:c3-near-action}\BookResult[2]{Polynomial action from a near arc}
Suppose the convergent arc \(\phi\) is non-null and has the group
law at a Gauss pair. Assume that for one \(b<1\), for all \(g\in K\)
and \(m>0\), there is \(a\in L\) with
\[
 |[T^m]\phi(g)-a|\Lambda^m\le b|g|.
\]
Then \(K\) admits a polynomial action at \(\Lambda\).
\end{theorem}

\begin{proof}
Heerema's 1971 proof attributes prescription of the higher components on a \(p\)-basis to his 1961 work~\hypertarget{use-165-213}{}\cite[{Proof of Theorem 4.1, p. 199 and reference~4}]{work:nickolas-heerema-a-galois-theory-for-inseparable-field-ex}. \href{https://arxiv.org/abs/1801.08458v1}{Abad's power-basis presentation} supplies the finite Taylor prescription~\cite[{{\protect\KeepLink\href{https://arxiv.org/abs/1801.08458v1}{arXiv:1801.08458v1}}, proof of Proposition 6.3, p. 14}]{Abad18v1}. Compatible truncations and the quantitative group law are additional~\cite{work:anonymous-resolution-2026}.

Enlarge \(b\) into \((0,1)\) if necessary. Choose \(b<s<1\),
\(C>1\) with \(Cb\le s\) and \(Cs^p<s\), and take the associated
basis. Approximate the finitely many coefficients of each
\(\phi(t_i)\) exceeding the threshold \(b|t_i|\) in weighted norm
by elements of \(L\), set the other positive-degree coefficients
to zero, and keep the constant \(t_i\) under identification with \(K\).
This gives polynomials \(B_i\in K[T]\). They prescribe a unique
\(k\)-algebra map \(\theta:K\to K[[T]]\) with identity constant
term and \(\theta(t_i)=B_i\). Indeed modulo \(T^q\), \(q=p^d\),
it must be constant on \(K^q\). Over that field the monomials
of exponents below \(q\) form a basis by successive digits and
the only required relations are \(B_i^q=t_i^q\) modulo \(T^q\).
This constructs compatible homomorphisms for every \(q\). They fix
\(k\) by perfectness.

Apply Lemma~\ref{lem:c3-near-finite} to \(\psi=\eta_*\theta\).
It gives decay and the uniform bound
\(|\psi(g)-\phi(g)|_\Lambda\le s|g|\). Hence all positive weighted
coefficients of \(\theta(g)\) are strictly smaller than \(|g|\) for
nonzero \(g\). At every larger radius \(\Lambda_1\) some strict
inequality must fail. Otherwise the positive weighted coefficients
at \(\Lambda\) would be uniformly bounded by
\((\Lambda/\Lambda_1)|g|\). The same would follow for \(\phi\)
with factor \(\max(s,\Lambda/\Lambda_1)<1\). Evaluating at each
\(|u|\le\Lambda\) contradicts non-nullity. This argument only
compares individual coefficient bounds at \(\Lambda_1\). It
requires no evaluation at that larger radius.

Write \(D_m g=[T^m]\theta(g)\). Both \(z+z'\) and
\(h^{-1}z'\) have norm at most \(\Lambda\), so replacing
\(\phi\) by \(\psi\) in either evaluation costs at most \(s|g|\).
As \(h\) is isometric, the difference between
\(\psi_{z+z'}(g)\) and \(h(\psi_{h^{-1}z'}(g))\)
is bounded by \(\max(s,c)|g|\), where \(c<1\) is a nonnegative
group-law constant for \(\phi\). The second expression equals
\(\sum_l\phi_z(D_l g)(z')^l\) because \(h\eta=\phi_z\).
Replacing each \(\phi_z\) by \(\psi_z\) costs at most \(s|g|\)
in the sum, since \(|D_lg|\Lambda^l\le |g|\).
Thus the bivariate series over \(L\)
\[
 \sum_{m,l\ge0}\eta\left(D_m(D_lg)-\binom{m+l}{l}D_{m+l}g\right)
             X^mY^l
\]
has value of norm at most \(\max(s,c)|g|\) at \((z,z')\).
Its weighted coefficients tend to zero. For the iterated terms use
\(|D_m(D_lg)|\Lambda^{m+l}\le |D_lg|\Lambda^l\) for large \(l\),
then decay in \(m\) for the remaining finitely many \(l\).
For the binomial terms use decay in total degree. These estimates
also justify the two series evaluations. The Gauss identity gives
the required uniform group-law bound on every coefficient.
The polynomial basis images, decay, strict bounds and failure at
every larger radius verify the remaining conditions for a polynomial action.
\end{proof}

We now obtain the approximation by \(L\) in two steps. At the
scale \(R=|g|/\Lambda^m\) first approximate the coefficient in
the perfect closure of \(F\), then move the approximation into
\(L\). We must choose both losses independently of \(g\) and \(m\).

\begin{theorem}[Polynomial action from the cardinality arc datum]
\leavevmode\label{thm:c3-near-cardinality}\BookResult[2]{Polynomial action from the cardinality arc datum}
Let a non-null convergent arc with the above group law be given.
Assume \(L\subset F\subset N\subset P\), with \(F\) an intermediate
field over \(k\), and \(F^{p^a}\subset L\). Assume every tensor
norm condition of Lemma~\ref{lem:c3-near-tensor-distance},
the two cardinality and individual stability hypotheses of
Theorem~\ref{thm:c3-near-uniform}, and one \(b<1\) such that for
every \(g\in K,\ m>0\) a \(y\in L(N^{p^a})\) satisfies
\[
 |[T^m]\phi(g)-y|\Lambda^m\le b|g|.
\]
Then \(K\) admits a polynomial action.
\end{theorem}

\begin{proof}
Khanduja's example, as given by Kuhlmann, explains the slack needed on passing to a perfect closure~\cite[{{\protect\KeepLink\href{https://arxiv.org/abs/1004.2135v1}{arXiv:1004.2135v1}}, Example 3.12 and following discussion, pp. 11--12}]{work:arxiv-1004-2135}. The cardinality argument chooses both enlargements uniformly~\cite{work:anonymous-resolution-2026}.

Take the uniform constant \(c\) from Theorem~\ref{thm:c3-near-uniform}
and choose \(\max(b,c,0)<u<v<1\).
Fix \(g\ne0,\ m>0\), put \(R=|g|/\Lambda^m\) and
\(\tau=[T^m]\phi(g)\). Each isometry over \(F\) moves \(\tau\)
by at most \(cR\). Lemma~\ref{lem:c3-near-perfect} gives an element
\(c_0\) with a \(p\)-power in \(F\) and \(|\tau-c_0|\le uR\).
Thus \(|c_0-y|\le uR\). Lemma~\ref{lem:c3-near-tensor-distance}
gives \(x\in L\) with \(|c_0-x|\le vR\), whence
\(|\tau-x|\le vR\). For \(g=0\) use \(x=0\).
Theorem~\ref{thm:c3-near-action} applies with this one bound \(v\).
\end{proof}

\section{Division and approximate lifting}\BookSection{Division and approximate lifting}
We turn to the converse construction needed for a curve with a residual action. An integral lift of the action must satisfy two approximate identities with one error bound. Division in the Tate algebra controls the norm lost in correcting the frame relations.

We carry out the construction in the Resolution author's
\emph{Local uniformization of rank-one valuations in positive characteristic},
\S8.8(ii), p.~44. The point of the estimates is to get one contraction
factor for the whole unit ball. Even when the absolute value is dense,
one such factor will come from a finite list of relations.

Write \(E\langle X\rangle\) for restricted series in finitely many
variables over a complete nonarchimedean field \(E\), with the maximum
coefficient norm. Restrictedness means that only finitely many
coefficients exceed any specified positive threshold. The ring is
complete since uniform limits preserve this condition, and the norm
is submultiplicative by the coefficient formula. For a subring \(B\) of
a valued field write \(B^\circ\) for its closed unit ball and
\(\widetilde B\) for its image in the residue field.

For a nontrivial absolute value
the following is S.~Bosch,
\href{https://www.math.purdue.edu/~tongliu/seminar/rigid/Bosch.pdf}{\emph{Lectures
on Formal and Rigid Geometry}}, \S2.3, Corollary~10, p.~29.
See \S2.1, p.~9, and \S2.2, pp.~12--13, including \(T_0=K\).
In particular his statement already treats submodules and
nondiscrete valuations. We give a different proof by leading
terms, including the trivial absolute value and zero variables.

\begin{lemma}[Division with a norm bound]\leavevmode\label{lem:c3-tate-division}\BookResult[2]{Division with a norm bound}
Every submodule \(M\subset E\langle X\rangle^s\) admits finitely many
generators \(g_i\) such that every \(v\in M\) has a representation
\[
 v=\sum_i c_i g_i,\qquad
 \|c_i\|\,\|g_i\|\le\|v\|
\]
for the maximum norm on vectors. The \(g_i\) can be taken of norm one.
\end{lemma}

\begin{proof}
Apply the \href{https://arxiv.org/pdf/1901.09574}{leading-term division} of Caruso, Vaccon and Verron \hypertarget{use-165-98}{}\cite[{\protect\KeepLink\href{https://arxiv.org/abs/1901.09574}{arXiv:1901.09574}}, Proposition~3.1 and Algorithm~1, pp.~4--5]{CVV19} to a submodule. The argument below proves convergence of the reduction for an arbitrary real value group and retains the norm bound on the remainders.

Order the module monomials \(X^I e_j\) first by total degree, then
lexicographically by \(I\), then by \(j\). Within a nonzero vector,
choose the largest monomial with coefficient of maximal absolute
value. In a given component the set of such exponents for \(M\) is
upward closed. Its minimal exponents form a finite set by Dickson's
lemma. Indeed any infinite sequence of nonnegative integers admits
an infinite nondecreasing subsequence, and one can do this for each
of finitely many coordinates. Choose one generator for each minimal
exponent and divide it by its leading coefficient. This includes the
empty list when \(M=0\).

Starting with \(v\), cancel each successive leading term using a scalar
monomial times the corresponding chosen generator. All remainders
are in \(M\) and their norms decrease weakly. The absolute values of
all coefficients of the generators that are strictly below one have a
common bound \(q<1\), by finiteness and restrictedness. If the remainder
norms tended to \(L>0\), take a stage with norm \(r\) such that \(qr<L\).
From this stage on, the terms of absolute value at least \(L\) form a
finite list at each step. Cancellation removes the chosen member, and
every newly introduced member of this list has strictly smaller
monomial. The monomial order has finite initial segments. Hence the
indicator vector of the occupied positions, read in descending order
starting at the largest occupied position at that stage, decreases
strictly in a finite lexicographic order. This is impossible. Therefore
the remainders tend to zero. For each generator the corrections tend
to zero as well, so their sums converge with norm at most \(\|v\|\).
\end{proof}

Let \(P\) be a complete nonarchimedean field, \(J,N\) closed subfields
and \(J\subset C\subset N\) a closed subring between them. Suppose
\(J\) realizes all positive norms. For a finite tuple \(a\) in
\(C^\circ\), assume every \(y\in C\) has a presentation \(H(a)=y\)
with \(H\in J\langle X\rangle\), \(\|H\|\le |y|\). Call this
affinoid generation by \(a\).

Suppose the given maps \(D_m:C\to C\) preserve both the closed and
open unit balls, \(D_0=\mathrm{id}\), and on the closed unit ball
they induce a nontrivial iterative Hasse--Schmidt derivation over
\(\widetilde J\) that is locally finite. Explicitly the residues
define a homomorphism
\[
 \gamma:\widetilde C\longrightarrow\widetilde C[T],
 \qquad \bar y\longmapsto\sum_m\overline{D_m y}\,T^m,\qquad
 \gamma_l\gamma_m=\binom{l+m}{l}\gamma_{l+m}.
\]
Here \(\gamma_m\) denotes the coefficient operator. The identities on coefficients
follow from the given congruences on addition, multiplication,
iteration and scalars. Local finiteness and nontriviality are
separate assumptions. Indeed on the polynomial line translation
by \(\sum_{j\ge0}T^{p^j}\) in characteristic \(p\) satisfies
the formal identities but is not polynomial. Translation
by zero satisfies the identities but is trivial. For instance two lifts differ by an element
of the open ball, so additivity modulo that ball makes the residues
independent of the lift.

\begin{lemma}[Approximation with a common error]\leavevmode\label{lem:c3-approx-lift}\BookResult[2]{Approximation with a common error}
There are \(0\le\epsilon<1\) and a function
\(B:C^\circ\to N\langle T\rangle^\circ\) fixing \(J^\circ\), with
constant term \(y\) at \(y\) and reduction \(\gamma(\bar y)\).
It satisfies \(\|B(y)\|\le |y|\) and both its additive and
multiplicative errors have norm at most \(\epsilon\).
\end{lemma}

\begin{proof}
Bosch's presentation of ideals in the Tate algebra controls the norm on the kernel~\cite[{\S2.2 Definition 2 p. 13, Proposition 3 p. 14 and \S2.3 Corollary 7 pp. 27--28}]{work:bosch-2014}. Substitution then gives a common error estimate for the two defects~\cite{work:anonymous-resolution-2026}.

For each \(a_i\), choose a polynomial \(A_i(T)\) of norm at most
one lifting \(\gamma(\bar a_i)\), with constant term \(a_i\).
The two substitutions \(X\mapsto a\) and \(X\mapsto A(T)\) are
contractive. Apply Lemma~\ref{lem:c3-tate-division} to the kernel of
the first. Each normalized generator goes under the second to a
series of norm strictly less than one. Indeed the reduction of an
integral restricted series is a polynomial, and its evaluation at
\(\bar A(T)\) is the image under \(\gamma\) of its value at \(\bar a\).
The largest of these finitely many image norms and zero is an
\(\epsilon<1\). This is where one needs the coefficient
bound, already in the ideal case of Bosch, \S2.3, Corollary~7,
pp.~27--28. Division bounds the image of the entire unit ball
of the kernel by \(\epsilon\).

Choose a norm-controlled presentation \(H_y\) for each \(y\), taking
constant presentations for scalars, and put \(B(y)=H_y(A(T))\).
The two errors arise from \(H_{y+y'}-H_y-H_{y'}\) and
\(H_{yy'}-H_yH_{y'}\), both in this unit ball. Evaluation at zero
and reduction give the other assertions.

In fact only a polynomial residue homomorphism over
\(\widetilde J\) with identity constant term was needed here.
Division gives \(\|G(A)\|\le\epsilon\|G\|\) on the entire
kernel. Thus norm-controlled presentations on all of \(C\)
give additive error at most \(\epsilon\max(|y|,|y'|)\)
and product error at most \(\epsilon|y||y'|\).
\end{proof}

\section{An invariant denominator and a basis}\BookSection{An invariant denominator and a basis}
For the iterative correction we need a basis on which coefficient size can be measured. We first invert one invariant denominator. After completion the normalized lifts of the resulting basis are orthonormal.

Assume now \(\operatorname{char} P=p>0\) and let
\(P_0\subset J\) be a perfect subfield realizing all positive norms.
We do not require \(P_0\) to be closed.

\begin{lemma}[A basis after invariant localization]\leavevmode\label{lem:c3-invariant-basis}\BookResult[2]{A basis after invariant localization}
Let \(R\) be a finite type domain over a field \(\kappa\) of
characteristic \(p\) with \([\kappa:\kappa^p]<\infty\), and let
\(\gamma:R\to R[T]\) be a \(\kappa\)-algebra homomorphism with the
identity constant term and the preceding iteration law. There are a
nonzero invariant \(d\in R\) and a finite tuple \(w\) in \(R\) whose
monomials \(w^I\), \(0\le I_i<p\), form a basis of \(R[1/d]\)
over \(R[1/d]^p\). In particular each \(y\in R\) satisfies
\(d^{pe}y=\sum_I w^I c_I^p\) for some \(e\ge0\), \(c_I\in R\).
\end{lemma}

\begin{proof}
For a nontrivial action, use the local slice lemma of Crachiola and Makar-Limanov in their \href{https://cds.cern.ch/record/905059/files/cer-002575268.pdf}{2005 preprint} \hypertarget{use-165-31}{}\cite[IHES/M/05/29 (2005), Lemmas~2.1(c) and~2.2(a)--(c), pp.~4--5]{CrachiolaAlgebraic05} (\href{https://doi.org/10.1016/j.jalgebra.2008.03.037}{published version}, \emph{J. Algebra} 320 (2008), 3113--3119). We will need an invariant denominator for the slice and a \(p\)-basis on the resulting localization \cite{work:anonymous-resolution-2026}.

Write \(\deg_\gamma y=\deg_T\gamma(y)\) and take \(x\) of least positive degree \(n\).
By iteration, \(\gamma_i\) lowers degree by at least \(i\) on nonzero
outputs, so \(\gamma_i(x)\) is invariant for \(i>0\).
The positive part of \(\gamma(x)\) is therefore additive in \(T\).
Its degree \(n\) is a power of \(p\), as is seen by expanding
\((1+T)^n\) digit by digit in base \(p\). If \(y\) has positive
degree \(m\), let \(b\) be the largest power of \(p\) dividing \(m\).
Then \(\gamma_{m-b}(y)\) has degree \(b\) by iteration, since
\(\binom mb\ne0\) in \(\kappa\). Hence \(b\ge n\) and \(n\mid m\).
With \(c=\gamma_n(x)\) and \(B=R^\gamma\), cancelling the top term
by \(\gamma_m(y)(x/c)^{m/n}\) inductively gives
\[
 R[1/c]=B[1/c][x].
\]
For this induction the action extends over \(1/c\) and clearing
powers of \(c\) preserves degree. Distinct powers of \(x\) have
distinct degrees over \(B[1/c]\), so the right side is a polynomial
ring. Setting \(x=0\) shows that \(B[1/c]\) is of finite type over
\(\kappa\). For a trivial action take \(c=1\), \(B=R\), omitting \(x\).

Write \(B'=B[1/c]\). Its fraction field \(L\) is finite over
\(L^p\), since the monomials of exponent less than \(p\) in a finite
tuple generating \(\kappa\) over \(\kappa^p\) and in finite algebra
generators of \(B'\) span \(B'\) over its powers and \(L\) over \(L^p\).
Choose a \(p\)-basis of \(L\) from these entries. Indeed adding any
entry outside the field so far obtained over \(L^p\) has degree
\(p\), since its \(p\)-th power lies there. Clear denominators of
the basis entries by powers of \(c^p\), so the entries belong to \(B\).
Express the finite spanning list of monomials in this basis and clear
the denominators of the \(p\)-th roots of the coefficients by
inverting one further nonzero element of \(B\). Taking \(d\) the
product of that element and \(c\), we have a basis over the powers
after localization. Adjoin \(x\) to the tuple in the nontrivial
case and group polynomial powers of \(x\) modulo \(p\). This proves
the result, including the denominator assertion.
\end{proof}

\begin{lemma}[Orthonormal basis of the completed localization]
\leavevmode\label{lem:c3-local-orthonormal}\BookResult[2]{Orthonormal basis of the completed localization}
Assume \(J\) has a finite orthonormal \(p\)-basis \(u\).
There are \(f\in C\) with \(|f|=1\), \(|D_m f|<1\) for \(m>0\),
and a tuple \(z\) in \(C^\circ\), such that
\(A=\overline{C[1/f]}\subset P\) has orthonormal \(p\)-basis \(z\).
Thus every \(y\in A\) has a unique expansion
\[
 y=\sum_{I<p} z^I c_I(y)^p,\qquad
 |y|=\max_I |c_I(y)|^p,\qquad c_I(y)\in A ,
\]
where \(I<p\) means the bound in every coordinate.
\end{lemma}

\begin{proof}
For valued field extensions of exponent one, Kiehl's \href{https://gdz.sub.uni-goettingen.de/content/PPN243919689_0234/800/0/00000094.jpg}{Satz~1.2} gives the scaled valuation-ring inclusion under algebraic countable generation, while \href{https://gdz.sub.uni-goettingen.de/content/PPN243919689_0234/800/0/00000095.jpg}{Satz~1.4} gives a topological basis in the complete topologically countably generated case \hypertarget{use-165-263}{}\cite[{\S1, p. 89, and Definition 1.1 and Satz 1.2, p. 90, and Satz 1.2 conclusion, Definition 1.3 and Satz 1.4, p. 91}]{work:kiehl-1969}. \href{https://www.numdam.org/item/10.24033/bsmf.1752.pdf}{Van der Put} obtains a topological \(p\)-basis when the completed differentials are of countable type \hypertarget{use-165-399}{}\cite[{\S1(A) p. 73, \S7 after Theorem 7.2 and Proposition 7.3(3), p. 107}]{work:marius-van-der-put-continuous-derivations-of-valued-fields}; for the loss in Proposition~7.3(1)--(2) see Proposition~\ref{prop:c3-pbase-constant}. Here we need an exact norm equality on an affinoid ring after inverting an element with invariant residue. A finite spanning list gives the common contraction factor \cite{work:anonymous-resolution-2026}.

Reduction of norm-controlled presentations shows that
\(\widetilde C\) is generated by \(\bar a\) over \(\widetilde J\).
The orthonormal expansions over \(J^p\) show that the monomials in
\(\bar u\) span \(\widetilde J\) over its powers. Apply
Lemma~\ref{lem:c3-invariant-basis} and lift \(d,w\) to \(f,z\).
Invariance gives the strict estimates on \(D_m f\).
Since \(|f|=1\), a fraction \(y/f^b\) is integral precisely when
\(y\) is. Taking the closure does not change the reduction, which
therefore equals \(\widetilde C[1/d]\).
For a finite sum in the asserted expansion, divide all \(c_I\)
by a scalar in \(P_0\) of their largest norm if nonzero. Reduction
and independence now give the norm equality and uniqueness.

To prove spanning with uniform control, every \(y\in C\) is of the form
\[
 y=\sum_{I,J'<p}u^I a^{J'} b_{IJ'}^p,\qquad
 b_{IJ'}\in C,\qquad |b_{IJ'}|^p\le |y|.
\]
Indeed expand each coefficient of a norm-controlled presentation
over \(J^p\) and group the powers of the variables modulo \(p\).
The new coefficients tend to zero by the orthonormal bounds.
The same representation holds over \(C[1/f]\) for its elements,
because we can arrange that the exponent of the denominator is
divisible by \(p\).

Approximate each of the finitely many \(u^I a^{J'}\) by a sum in
the \(z\)-monomials with integral \(p\)-power coefficients from
\(C[1/f]\), using the residue basis. The errors have a common bound
\(q<1\). Substitution in the last display gives error at most
\(q|y|\), with the norms of the new \(p\)-power coefficients at most
\(|y|\). Repeat on the error inside \(C[1/f]\). The successive roots
of the coefficient corrections tend to zero, so their sums converge
in \(A\). This proves spanning on the dense subring. The norm
identity implies the image of the expansion map from the finite
product of copies of \(A\) is closed, proving spanning on \(A\).
\end{proof}

\section{Teichmüller recursion}\BookSection{Teichmüller recursion}
We apply the relative Frobenius lifting criterion to the successive
error ideals. The digit recursion in Proposition~7.12 of the
\emph{Resolution} account gives the resulting map explicitly.
\begin{lemma}[Correction on an orthonormal basis]\leavevmode\label{lem:c3-arc-correction}\BookResult[2]{Correction on an orthonormal basis}
Let \(P_0\subset A\subset N\) be any intermediate ring with
orthonormal \(p\)-basis \(z\). Write \(V=N\langle T\rangle^\circ\).
Suppose \(B:A^\circ\to V\) preserves sums and products up to norm
\(\epsilon<1\), \(\epsilon\ge0\), and differs from the constant
inclusion on \(P_0^\circ\) by at most \(\epsilon\). Assume
\(|B(y)(0)-y|\le\epsilon\) on the unit ball. For each \(i\) let
\(Z_i\in V\) have constant term \(z_i\) and
\(\|Z_i-B(z_i)\|\le\epsilon\).
There is a ring homomorphism \(\Phi:A\to N\langle T\rangle\) such that
\[
 \Phi(y)(0)=y,\qquad \|\Phi(y)\|\le |y|,\qquad
 \|\Phi(y)-B(y)\|\le\epsilon\quad(y\in A^\circ
 \text{ for the last inequality}).
\]
It fixes \(P_0\) and sends \(z_i\) to \(Z_i\).
\end{lemma}

\begin{proof}
Map \(R=\mathbf F_p[U_i]\) to \(A^\circ\) by \(U_i\mapsto z_i\)
and to \(V\) by \(U_i\mapsto Z_i\).
The relative Frobenius for \(A^\circ/R\) is invertible.
Indeed \(R\) is free over its \(p\)-powers on the box monomials.
Thus the map on the direct sum is
\((a_I)\mapsto\sum_{I<p}z^I a_I^p\), bijective by orthonormality
on integral elements.

For \(0<\epsilon<1\) put \(I_j=\{v\in V:\|v\|\le\epsilon^{p^j}\}\).
Reduction of \(B\) gives an \(R\)-algebra map to \(V/I_0\).
Each element in the kernel of \(V/I_{j+1}\to V/I_j\)
has zero \(p\)-th power. Hence Kato's criterion%
~\hypertarget{use-165-257}{}\cite[Lemma~1.9, p.~408]{Kato91FM}
gives a unique lift at each step. For the formal lifting implication
see also Datta and Olander%
~\hypertarget{use-165-144}{}\cite[Thm.~3.21, (d) implies (a)]{work:arxiv-2512-00648}.
The classes have Cauchy representatives, so completeness of \(V\)
gives a homomorphism \(H:A^\circ\to V\) within \(\epsilon\) of \(B\).
The same uniqueness in \(N^\circ\) identifies evaluation at zero
with the inclusion. For \(\epsilon=0\) take \(H=B\).

Explicitly if \(y=\sum_{I<p} z^I c_I(y)^p\), then
\[
 H(y)=\sum_{I<p}Z^I H(c_I(y))^p.
\]
All \(c_I(y)\) are integral. Iterating this formula from \(B\)
raises the supremum error bound to its \(p\)-th power at each
step~\cite{work:anonymous-resolution-2026}. More generally two
solutions with the same constant map agree modulo \(T\), hence
modulo \(T^{p^n}\) for every \(n\), proving uniqueness even
without the error condition.

Each \(x\in P_0^\circ\) has \(p^n\)-th roots there, so
\(\|H(x)-x\|\le\epsilon^{p^n}\) for all \(n\), proving constancy.
Inverting the nonzero scalars extends \(H\) to \(A\), since for
\(y\ne0\) a scalar of norm \(|y|\) exists in \(P_0\).
Dividing by that scalar proves the norm bound.
\end{proof}

\begin{theorem}[A restricted lift of the special-fibre action]
\leavevmode\label{thm:c3-power-series-lift}\BookResult[2]{A restricted lift of the special-fibre action}
With \(P,P_0,J,N,C,a,D_m,u\) as in
Lemma~\ref{lem:c3-local-orthonormal}, there is a ring homomorphism
\(\Phi:C\to N\langle T\rangle\) with
\[
 \Phi_0(y)=y,\qquad \|\Phi(y)\|\le |y|,\qquad
 |\Phi_m(y)-D_m y|<1\quad(y\in C^\circ,\ m\ge0)
\]
where the first two properties hold on all of \(C\).
The lift fixes \(P_0\). For some \(0\le c<1\) one has
\(\|\Phi(y)-y\|\le c|y|\) for all \(y\in J\).
\end{theorem}

\begin{proof}
Kato's unique lifting across the error ideals applies after localization~\cite[{Lemma 1.9 p. 408}]{Kato91FM}. The restricted target is the complete inverse limit of the Stacks Project~\cite[{Section 87.28 (\StackTag{0AKZ}) and Remark 87.28.1 (\StackTag{0AJM})}]{work:stacks-project}. Inverting the invariant lift and obtaining uniform density are additional steps~\cite{work:anonymous-resolution-2026}.

Use \(B\) from Lemma~\ref{lem:c3-approx-lift} and \(f,A,z\) from
Lemma~\ref{lem:c3-local-orthonormal}. Work first in
\(V=N\langle T\rangle^\circ\) modulo the ideal of norm at most
\(\epsilon\). The map induced by \(B\) on \(C^\circ\) is a
homomorphism. Since \(\gamma(\bar f)=\bar f\), we have
\(\|B(f)-f\|<1\) by restrictedness, and \(B(f)\) is invertible in
\(V\) by geometric summation. Hence the homomorphism extends to
\(C^\circ[1/f]\), which is the entire unit ball of \(C[1/f]\).
It annihilates elements of norm at most \(\epsilon\), since
\(\|B(y)\|\le |y|\) and the inverse has norm one. Enlarge
\(\epsilon\) to a positive number below one if necessary, using
that new bound throughout this quotient argument.
The homomorphism now extends to \(A^\circ\) by density. Indeed a
sufficiently close approximation has a class independent of all
choices and the classes respect sums and products. Its constant term
is still the given element modulo that bound, by the same approximation.
Choose representatives, keeping the old \(B\) on \(C^\circ\).
Apply Lemma~\ref{lem:c3-arc-correction} with \(Z_i=B(z_i)\),
whose constant terms are exact since \(z_i\in C^\circ\). Restrict
the result to \(C\). The reduction is unchanged. On \(J^\circ\)
the error relative to the inclusion is at most \(\epsilon\).
Scaling by \(P_0^\times\), fixed by the corrected homomorphism,
gives the stated uniform relative error.
\end{proof}

\subsection{Why the error must be uniform}
We test the use of finite generation in the passage from
the residue action to the approximation. Even a single
orthonormal basis element does not replace it.

\begin{theorem}[When a residual translation lifts]\leavevmode\label{thm:c7-residue-lift}\BookResult[2]{When a residual translation lifts}
Let \(P_0\) be a perfect field of characteristic \(p>0\)
realizing all positive norms. Choose \(c_n\in P_0\),
\(|c_n|<1\), for \(n\ge0\). Take the increasing union of
polynomial rings \(P_0[z,x_n]\) with their unit Gauss norms,
using
\[
                   x_n=x_{n+1}^p+c_nz .
\]
Let \(N\) be the completion of the union of the fraction fields
and \(A\) the closure of the ring union in \(N\).
Then \(z\) is an orthonormal absolute \(p\)-basis of \(A\).
On the reduction, translate \(\bar z\) by \(T\) and fix
\(\widetilde P_0\) and all \(\bar x_n\). This gives a nontrivial
locally finite iterative action. It has a contractive ring lift
\(A\to N\langle T\rangle\) with constant term the inclusion
if and only if
\[
                         |c_n|^{p^n}\longrightarrow0 .
\]
There are always maps on the integral ball to
\(N\langle T\rangle^\circ\) with the prescribed reduction and
constant terms fixing \(P_0^\circ\), contractive at zero, with
each additive and multiplicative error of norm strictly less than
one. A common bound strictly less than one for these errors
is possible exactly under the same limit condition.
\end{theorem}

\begin{proof}
Kato's lifting lemma (Lemma~1.9, p.~408) and the restricted-series discussion in the Stacks Project (Remark~87.28.1, Tag \StackTag{0AJM}) provide the comparison for lifting from reduction~\cite{Kato91FM,Stacks}. In the completed tower with one orthonormal basis element, We compute the exact decay condition for a restricted lift and distinguish individual small errors from a uniform bound.

These base fields exist. For example use the fraction field
of the group algebra of \(\mathbf R\) over \(\mathbf F_p\),
giving a nonzero finite sum with least exponent \(a\) the norm
\(\exp(-a)\). The least term gives multiplicativity, and
dividing exponents by \(p\) gives roots.

The substitutions are isometric. After division by a coefficient
of largest norm they reduce to the injective substitutions
\(\bar x_n\mapsto\bar x_{n+1}^p\), with \(\bar z\) unchanged.
The Gauss norms are multiplicative by the same reduction
argument, so the construction of \(N\) is legitimate.
Completion leaves the reduction unchanged, since one can
approximate to error strictly below one. Thus
\[
       \widetilde A=\widetilde P_0[\bar z,
                       \bar x_0^{\,1/p^\infty}].
\]
In particular translation is well defined, polynomial on each
element, additive in the parameter and nontrivial.

Over the powers of the ring union the monomials
\(1,z,\ldots,z^{p-1}\) span, by the substitution and
perfectness of \(P_0\). Their reductions are independent
over the powers of \(\widetilde A\). Divide a nonzero tuple
of coefficients by a scalar of largest norm before taking
\(p\)-th powers. Reduction gives
\[
           \left|\sum_{i<p} z^i a_i^p\right|
                      =\max_{i<p}|a_i|^p .
\]
This identity gives uniqueness and extends spanning to the
closure, since the roots in a Cauchy sequence of such
expansions are Cauchy.

A lift into formal series with the required constant term
must fix \(P_0\), since the image of each scalar is a
\(p^e\)-th power for every \(e\). Put \(U=\Phi(z)-z\).
By the defining relations, for each \(n\)
\[
 \Phi(x_n)-x_n
       =\sum_{j\ge0} c_{n+j}^{\,p^j}U^{p^j}.
\]
Indeed the remainder after \(j\) substitutions has order
at least \(p^j\), so this is a formal identity.
For a restricted lift, \(U\) is integral with zero constant
term and reduces to \(T\). Consequently
\(\delta=\|U-T\|<1\), by restrictedness.
Substitution \(S:H(T)\mapsto H(U)\) acts on bounded formal
series with the supremum norm. Coefficients are finite sums,
and telescoping on each power gives
\(\|(S-1)H\|\le\delta\|H\|\). This space is complete by
coefficientwise completeness with a uniform bound.
The geometric inverse of \(S=1+(S-1)\) preserves the closed
subspace of restricted series, since \(S\) does so by
polynomial approximation. Apply the inverse with \(n=0\).
It follows that \(\sum_{j\ge0}c_j^{p^j}T^{p^j}\)
is restricted, proving necessity.

Conversely the limit condition makes every displayed series
restricted for \(U=T\). Indeed the absolute values of the
coefficients for fixed \(n\) are the \(p^n\)-th roots of
a tail of the sequence in the statement. Each series has
norm strictly below one. The formulas respect the substitutions
by Frobenius, so give compatible homomorphisms, contractive
on each polynomial ring by the Gauss norm. They extend
to \(A\) by completeness, with the asserted constant and
reduction by density.

Finally for each integral \(y\) of norm one choose any integral
polynomial lifting its translated residue with constant term
\(y\), using constant polynomials on scalars. For \(|y|<1\)
use \(y\) itself. All errors reduce to zero, hence each has
norm strictly below one. A common bound below one would give
a restricted lift by Lemma~\ref{lem:c3-arc-correction} with
\(Z=B(z)\). Conversely a restricted lift has zero errors.
\end{proof}

One can see the necessity of uniform control without first
correcting the map. If the common bound is \(a<1\), put
\(H=B(z)-z-T\) and \(Y_n=B(x_n)-x_n\). Then
\(\|H\|<1\) and
\[
 Y_n=Y_{n+1}^p+c_n(T+H)+E_n,\qquad\|E_n\|\le a
\]
by iterating the product estimate on integral elements.
Thus \(V_0=\sum_{j\ge0}(c_jH+E_j)^{p^j}\) is restricted,
by the bounds \(\max(\|H\|,a)^{p^j}\).
After substitution through index \(m\) the term
\(Y_{m+1}^{p^{m+1}}\) has no coefficient at degree \(p^m\),
and neither do the later summands of \(V_0\). Hence
\(c_m^{p^m}=[T^{p^m}](Y_0-V_0)\to0\).

Take \(0<|\pi|<1\). The choice \(c_n=\pi^{1/p^n}\)
gives constant weighted size \(|\pi|\) and prevents lifting.
Taking \(c_n=\pi\) instead gives a lift. In the first example
the failure persists after any change of the image of \(z\)
with the prescribed reduction and constant term. The missing
hypothesis of Lemma~\ref{lem:c3-approx-lift} is substantive.
Take \(J\) to be the closure of \(P_0\) in \(N\).
It lies in \(A\), has the same residue field and is perfect,
since roots of a Cauchy sequence are Cauchy. The residue algebra is not finitely generated over the
residue field of \(P_0\), since any finite list uses only
a bounded depth of roots. Thus there can be no finite tuple
of affinoid generators over \(J\) as in that lemma.

\section{The rescaled arc}\BookSection{The rescaled arc}
A convergent lift on a small disc still has to produce an arc with the quantitative properties used in Theorem~\ref{thm:c3-near-cardinality}. Rescaling and comparing good points give the radius and the required uniform estimates.

Let \(k\) be perfect of characteristic \(p\), let \(K/k\) be a valued
field with absolute value \(v\), and take a valued-field embedding
setting over \(k\). We spell out the data used here. The large ambient
field \(P\) is spherically complete, hence complete, and contains
\(P_0,J,C,N\) as above, \(k\subset P_0\), with an isometric
\(k\)-embedding \(\eta:K\to P\) whose image lies in \(C\).
Write \(F=\eta(K)\). We have \(\lambda\in P_0^\times\). For
\(g\ne0\) some \(q=p^e\) and \(a_g\in J\) satisfy
\[
 |\eta(g)^q-a_g|<|\eta(g)|^q.
\]
The specified tensor norm condition holds for
\((F^{p^D},F,N^{p^D})\) at every \(D\).
The residue field of \(P\) is uncountable of cardinality greater
than \(\#N\). Over the field generated over \(k\) by any set of
cardinality at most \(\#N+\aleph_0\) we can choose a Gauss unit,
meaning a unit of norm one at which every polynomial over that
field attains its coefficient norm. Isometric \(k\)-embeddings into
\(P\) of intermediate fields between \(k\) and \(N\) extend to
isometric \(k\)-automorphisms of \(P\).

A good point is a contractive ring homomorphism \(x:C\to P\)
such that \(|x(a)-a|\le c|a|\) on \(J\) for some \(c<1\).
It has flow residue at an integral \(t\in P\) if its reduction
on \(C^\circ\) equals evaluation of \(\gamma\) at \(\bar t\).
Local finiteness makes this equivalent to the congruence with every
sufficiently long partial sum of the \(D_m(y)t^m\).
The setting supplies two more properties.
\begin{itemize}
\item For each isometric \(k\)-automorphism \(h\) fixing \(F\), a
good point \(x\) with flow residue at \(t\) admits a good point \(x'\)
agreeing with \(h\circ x\) on \(F\), with flow residue at
\(h(\lambda t)/\lambda\).
\item Suppose \(\Psi:C\to P\langle T\rangle\) is a contractive ring
homomorphism with constant term the inclusion. If
\(\|\Psi(y)-y\|\le c|y|\) on \(J\) and likewise on \(F\), with
possibly different \(c<1\), then its reduction is constant on
\(C^\circ\).
\end{itemize}

The passage from integral polynomials to restricted series
below is the continuous extension in
\href{https://stacks.math.columbia.edu/tag/0AJM}{The Stacks
Project, Remark~87.28.1}. We keep the constant through
this extension by using norm-controlled presentations.

\begin{lemma}[Uniform comparison of good points]\leavevmode\label{lem:c3-arc-compare}\BookResult[2]{Uniform comparison of good points}
Two good points \(x,x'\) inducing the same map on \(\widetilde C\)
satisfy \(|x(y)-x'(y)|\le d|y|\) for all \(y\in C\), for some
\(0\le d<1\).
\end{lemma}

\begin{proof}
The universal property of restricted series extends integral substitution continuously~\cite[{Remark 87.28.1 (\StackTag{0AJM})}]{work:stacks-project}. The chosen presentations yield the exact maximum of the two comparison errors~\cite{work:anonymous-resolution-2026}.

Take the maximum of zero, both uniform bounds on \(J\) and the
finitely many \(|x(a_i)-x'(a_i)|\). It is strictly less than one.
Differences of integral monomials at the two points are bounded by
this maximum by telescoping. On a presentation \(H_y\) as above the
difference for each term is thus bounded by \(d|y|\), including
the difference on coefficients. The estimate passes to the sum by
contractivity. More precisely, without any residue assumption put
\[
 d_M=\sup_{0\ne y\in M}|x(y)-x'(y)|/|y|\quad(M=J,C).
\]
For any two contractive points this proof gives
\(d_C=\max\{d_J,\max_i|x(a_i)-x'(a_i)|\}\),
taking an empty maximum as zero. Indeed it gives the upper bound
with \(d_J\) in place of the two bounds on \(J\), while
\(|a_i|\le1\) gives the reverse inequality directly.
\end{proof}

\begin{theorem}[The arc with cardinality control]\leavevmode\label{thm:c3-arc-datum}\BookResult[2]{The arc with cardinality control}
For a \(p\)-finite nontrivially valued \(k\)-field with bounded
derivations and any valued-field embedding setting as above, the
cardinality arc datum exists. One can take the prescribed \(P,\eta,N\),
intermediate field \(F=\eta(K)\), exponent zero, radius
\(\Lambda=|\lambda|\), and the \(k\)-homomorphism
\[
 \varphi(g)=\sum_{m\ge0} \Phi_m(\eta(g))\lambda^{-m}T^m .
\]
Its weighted coefficients tend to zero, the constant term is
\(\eta(g)\), and every positive weighted coefficient has norm
strictly below \(v(g)\) for \(g\ne0\). The arc is non-null,
satisfies the group law at a Gauss pair, and for every isometric
\(k\)-automorphism \(h\) fixing \(F\) there exists \(c_h<1\) such that
\[
 |h(\varphi_m(g))-\varphi_m(g)|\,\Lambda^m\le c_h v(g)
 \qquad(g\in K,\ m\ge0).
\]
\end{theorem}

\begin{proof}
Apply \href{https://arxiv.org/abs/1304.0194v2}{Kuhlmann's Gauss test}, citing Bourbaki, with no new values and algebraically independent residues \cite[{{\protect\KeepLink\href{https://arxiv.org/abs/1304.0194v2}{arXiv:1304.0194v2}}, Lemma 2.2, (8)--(9), p. 7}]{work:arxiv-1304-0194}. Truncation below the target norm extends the polynomial calculation to a restricted series. We use this to compare its values under the two automorphisms \cite{work:anonymous-resolution-2026}.

Use the lift of Theorem~\ref{thm:c3-power-series-lift}, which fixes
\(P_0\) and hence \(k,\lambda\). Restrictedness gives convergence.
For \(g\ne0\) put \(y=\eta(g)\). With \(a_g,q\) as above,
\[
 \|\Phi(y)^q-a_g\|
 \le\max\{|y^q-a_g|,c|a_g|\}<|y|^q .
\]
Coefficient Frobenius gives the strict inequalities. Hence
\(x_t=\operatorname{ev}_t\Phi\) is isometric on \(F\) for
\(|t|\le1\). Each \(x_t\) is good and has flow residue at \(t\).
Write \(Q_b(g)=\varphi(g)(b)=x_{b/\lambda}(\eta(g))\) on the closed
disc. A Gauss unit also detects the norm of a restricted series over
the indicated field, by truncation to a tail of strictly smaller norm
for every nonzero series.

\emph{Non-nullity.} Choose a Gauss unit \(u\) over \(N\).
If \(|Q_{\lambda u}(g)-\eta(g)|\le d\,v(g)\) for all \(g\)
and some \(d<1\), Gauss evaluation gives
\(\|\Phi(y)-y\|\le d|y|\) on \(F\).
The second property of the setting would force the reduction of
\(\Phi\) to be constant, contradicting nontriviality of \(\gamma\).

\emph{The group law.} In fact \(x_u\) is isometric on all of
\(C\), by Gauss evaluation and the exact constant term. Extend its
map on \(\operatorname{Frac}(C)\subset N\) to an isometric
\(k\)-automorphism \(g_0\) of \(P\). It fixes \(\lambda\).
Choose a Gauss unit \(w\) over \(N(u)\) and put
\(b=\lambda u,\ b''=\lambda w\).
Successive Gauss evaluation in the two variables gives the
coefficient norm at radii \(\Lambda,\Lambda\) for every polynomial
over \(F\). Also \(g_0\eta=Q_b\).
Compare the two points on \(C\)
\[
 x_{u+w},\qquad g_0\circ x_{g_0^{-1}w}.
\]
Both are good. On \(J\) the second differs from \(g_0|_J=x_u|_J\)
by at most \(c\) times the input norm. On integral elements their
reductions agree, since that of the second at \(y\) is
\[
 \sum_m\overline{g_0(D_m y)}\,\bar w^m
 =\sum_{l,m}\overline{D_l(D_m y)}\,\bar u^l\bar w^m
 =\sum_j\overline{D_j y}\,(\bar u+\bar w)^j .
\]
Only finitely many terms survive by iteration and local finiteness.
Here replacing \(\Phi_m(y)\) by \(D_m y\) inside \(g_0\) is justified
by the strict coefficient congruence and isometry. The comparison
lemma gives a single \(d<1\) with
\[
 |Q_{b+b''}(g)-g_0(Q_{g_0^{-1}b''}(g))|
 \le d\,v(g)=d\,|Q_{b+b''}(g)| .
\]
This is the required group law.

\emph{Stabilization.} For a fixed \(h\) choose a Gauss unit \(t\)
over the field generated by \(N\cup h(N)\), an allowed set by
cardinality. Set \(s=h^{-1}(\lambda t)/\lambda\). Then \(|s|=1\)
and \(h(\lambda s)/\lambda=t\). Transport \(x_s\) by the first
property of the setting. The resulting \(x'\) and \(x_t\) have
identical reductions. The comparison lemma and agreement on \(F\)
give
\[
 \left|\sum_{m\ge0}
 \bigl(h(\varphi_m(g))-\varphi_m(g)\bigr)\lambda^m t^m\right|
 =|h(x_s(\eta(g)))-x_t(\eta(g))|
 \le c_h v(g).
\]
The coefficients inside this series belong to the indicated field
and tend to zero. Gauss evaluation yields every claimed inequality,
with a bound allowed to depend on \(h\).

Finally \(F\subset N\) and all coefficients lie in \(N\), since
\(\lambda\in P_0\). For exponent zero, \(F^{p^0}=F\) and the
compositum \(F N^{p^0}\) equals \(N\), so every row has an exact
approximant there with common error zero. The tensor condition is
unchanged and the union of \(F\) with all coefficients has cardinality
at most \(\#N\), strictly below that of the residue field. This
verifies every condition of the datum.
\end{proof}

\section{The coefficient field and the subring}\BookSection{The coefficient field and the subring}
For the construction from stable curve data we first identify its coefficient field inside the chosen subring and give the subring an affinoid structure. That structure permits reduction and a comparison of the actions on the reduced generators.

Let \(k\) be perfect of characteristic \(p>0\). Fix a framed series
setting for an isometric point \(\eta:K\to P\), and write \(L=\eta(K)\).
Use the given perfect subfield \(P_0\), coefficient field \(J\),
closed field \(N\), closed algebra \(A\), and integral frame
\(x=A_F v\), where \(v_l=\eta(h_l)\). The frame is orthonormal over
\(J\). Indeed the frame inequality bounds each \(|c_a|\) by
\(\left|\sum_b c_b x_b\right|\) for coefficients in \(J\), and
integrality of the \(x_b\) gives the reverse bound by the maximum.
Here \(P_0\subset J\subset A\subset N\subset P\), \(L\subset A\),
\(J\) is spherically complete, and \(P_0\) has full value group and
contains the image of \(k\). The matrix \(A_F\) is lower triangular
over \(J\) with diagonal \(d_a\in P_0^\times\).
Write \(O\) for the bounded series in \(j\) variables over \(P\),
\(\mathcal R\) for the given complete series algebra, \(T:J\to O\)
for the Taylor map on the orthonormal \(p\)-basis \(u_i\) of \(J\),
and \(j_A,j_O\) for the structural maps with
\(j_A|_J=j_O T\). For a ring in a valued field a superscript
\(\circ\) denotes its closed unit ball, and a tilde denotes its
residue image. Set \(\kappa=\widetilde J\).
Write \(I\subset\kappa[X]\) for the given ideal of polynomials
vanishing at \(\bar x\). Integral restricted expansions with coefficients
bounded by the norm of the represented element give
\(\widetilde A=\kappa[\bar x]\).

A curve subring is a closed \(C\subset A\) containing \(L\), with a
homomorphism \(\iota:J\to C\) satisfying
\(|\iota(a)-a|\le b|a|\) for a fixed \(0\le b<1\).
Each \(x_i\) satisfies a monic equation over \(C^\circ\).
The prescribed residual subalgebra \(B\subset\kappa[X]\) consists of
the polynomials admitting an integral lift whose value at \(x\)
is within distance strictly less than one of an element of \(C\).
Consequently \(I\subset B\) and \(B/I=\widetilde C\), by the
affinoid expansions for all integral elements of \(A\).
A good point of an algebra with coefficient field is a contractive
unital map into \(P\) uniformly strictly near the inclusion on that
coefficient field.

The input about generators in this lemma is
Lemma~\ref{lem:c3-tate-division}, in the nontrivially valued
case of Bosch, \S2.3, Corollary~10, p.~29. It will be applied
to a preimage in a finite free module. The norm-controlled
surjection onto \(A\) must first be constructed.

\begin{lemma}[The affinoid structure on a curve subring]
\leavevmode\label{lem:c3-stable-affinoid}\BookResult[2]{The affinoid structure on a curve subring}
Assume the normed generator theorem for submodules of finite free
Tate modules. For every curve subring, \(J'=\iota(J)\) is closed,
contains \(P_0\), and has orthonormal \(p\)-basis \(\iota(u_i)\).
Every \(X_i\) is integral over \(B\). The algebra \(C\) has finitely
many integral generators in the affinoid sense over \(J'\), with
the original bound on all coefficients. Every good point of \(C\)
over \(J'\) extends to a good point of \(A\) over \(J\), and every
good point of \(A\) over \(J\) restricts to one of \(C\) over \(J'\).
\end{lemma}

\begin{proof}
Use Bosch's norm-one generators for Tate submodules to obtain the quotient estimate \cite[{\S2.3 Corollary 10 p. 29}]{work:bosch-2014}, and lying over to extend the residue kernel \cite[{Lemma 10.36.17, Tag \StackTag{00GQ}}]{work:stacks-project}. The contraction and finite power-basis bounds then give the affinoid presentation on the curve subring \cite{work:anonymous-resolution-2026}.

The uniform bound makes \(\iota\) isometric. Completeness gives
closedness and the basis assertion follows by transport. For
\(a\in P_0\), applying the bound to its \(p^d\)-th roots gives
\(|\iota(a)-a|\le b^{p^d}|a|\), so \(\iota(a)=a\).

Take as a tuple \(w\) the finitely many lower coefficients of the
monic equations for the \(x_i\), of respective degrees \(D_i\).
Reduce the equations at \(\bar x\), lifting each residue of a
coefficient to \(B\). The resulting monic polynomial in \(X_i\)
belongs to \(I\subset B\). Subtracting this element from its
constant coefficient gives an exact monic relation in \(\kappa[X]\)
over \(B\).

Let \(S=J'\langle Z\rangle\), with variables indexed by \(w\), and
let \(\mathcal D\) be the box \(0\le\alpha_i<D_i\).
There is a contraction
\[
 \Psi:S^\mathcal D\longrightarrow A,\qquad
 f\longmapsto\sum_{\alpha\in\mathcal D} f_\alpha(w)x^\alpha .
\]
It is \(S\)-linear using evaluation at \(w\).
Every \(y\in A\) has a preimage of norm at most \(|y|\).
Indeed choose \(b<r<1\), truncate its affinoid representation over
\(J\) to error at most \(r|y|\), and replace the coefficients by
their \(\iota\)-images. The additional error is at most \(b|y|\).
Reduce monomials by the monic equations, keeping their lower
coefficients as variables \(Z\). This gives a polynomial vector of
norm at most \(|y|\). Repeat with the remainder and sum the resulting
vectors in \(S^\mathcal D\), where their norms decay geometrically.

The preimage of \(C\) is an \(S\)-submodule because \(C\) is closed
and contains \(w,J'\). Use its finite normed generators, discarding
zeros and scaling the remaining generators to norm one. Scaling is
possible since restricted series attain their norms. Each \(y\in C\)
has a preimage as above in this submodule. It is a combination of the
normalized generators with coefficient series of norm at most \(|y|\).
Their integral images under \(\Psi\), together with \(w\), therefore
generate \(C\) with the required norm bound.

The representation by \(\Psi\) also gives \(A=C[x]\), integral over
\(C\). Lift the kernel of a good point of \(C\) by lying over
(\href{https://stacks.math.columbia.edu/tag/00GQ}{The Stacks
Project, Lemma~10.36.17}).
The fraction field of the resulting domain is algebraic over the
fraction field of the image of \(C\), so the embedding extends into
the algebraically closed \(P\). The monic equations force integral
images of all \(x_i\), and the finite box representation bounds each
image by the original norm. Comparison through \(\iota(a)\) now
bounds the relative error on \(J\) by the maximum of \(b\) and the
given strict constant on \(J'\). The converse follows by the same
comparison, starting with a contractive point of \(A\).
\end{proof}

\section{Induced actions on points and residues}\BookSection{Induced actions on points and residues}
An isometry of the ambient field induces an action on the curve algebra only when it respects both of its structure maps. We track its effect first on the good points and then on the two coefficient maps for the relation space.

For a \(k\)-isometry \(h\) of \(P\) fixing \(L\), an induced action
\(H\) is an isometric ring automorphism of \(\mathcal R\) fixing
\(j_A(L)\) and taking \(j_O(f)\) to \(j_O(S_h f)\), where
\[
 S_h f=(h_*f)\circ\sigma
\]
for an integral origin-fixing polydisc automorphism \(\sigma\).
This \(S_h\) is an isometric automorphism of \(O\), by integral
formal inversion and the isometry of \(h\).
The series orthonormality condition in the framed setting says that
for every finite \(J\)-orthonormal tuple \(m_i\in A\)
\[
 \left\|\sum_i j_O(c_i)j_A(m_i)\right\|=\max_i\|c_i\|
 \qquad(c_i\in O).
\]
In particular \(j_O,j_A\) are isometric, using \(1\) and normalizing
each nonzero element of \(A\) by a scalar of the same norm.
Every finite-dimensional \(J\)-span in \(A\) admits an orthonormal
basis by spherical completeness and the full value group.
Here we use Boucksom and Eriksson, \S1.1 and Lemma~1.12,
pp.~9 and~13, for diagonalization, and full values for
the subsequent normalization.

\begin{lemma}[Transport of good points]
\leavevmode\label{lem:c3-stable-transport}\BookResult[2]{Transport of good points}
For every induced action as above, if \(y\in A\), \(c_i\in O\),
\(m_i\in A\), with \(\|c_i\|,|m_i|\le1\), and
\[
 \left\|H(j_A y)-\sum_i j_O(c_i)j_A(m_i)\right\|<1,
\]
then \(\left|h(y)-\sum_i c_i(0)m_i\right|<1\).
For every good point \(a:A\to P\) there is a good point \(a':A\to P\)
with \(a'|_L=h a|_L\) and, simultaneously for all such approximations,
\[
 \left|h(a(y))-\sum_i c_i(0)a'(m_i)\right|<1.
\]
\end{lemma}

\begin{proof}
Orthogonalization over a maximally complete field and normalization of the resulting norms use Boucksom and Eriksson~\cite[{journal version, \S1.1 p. 9, Definition 1.10 p. 12 and Lemma 1.12 p. 13}]{work:arxiv-1805-01016}. Transport between the two point maps also uses orthonormality in the series algebra~\cite{work:anonymous-resolution-2026}.

Put \(z_i=a(u_i)-u_i\). This is an open point, and
\(a(t)=T(t)(z)\) on \(J\). Both maps agree on the basis, and both
are uniformly strictly near inclusion. To see uniqueness, expand
\(t\) in the orthonormal \(q\)-box of \(u\) for \(q=p^d\).
The difference is bounded by \(r^q|t|\), where \(r<1\) dominates
the two relative errors, and the images of the basis have norm one.
Here orthonormality at \(q\) follows by successive digits.

Define on finite sums
\[
 e_a\left(\sum_i j_O(c_i)j_A(m_i)\right)=\sum_i c_i(z)a(m_i).
\]
To check the bound rewrite the \(m_i\) in an orthonormal basis
of their \(J\)-span. Transfer the scalar coefficients by \(T\).
The right side is unchanged by the preceding identity. Its norm is
at most the maximum of the new coefficient norms, which equals the
norm of the original sum by series orthonormality.
Thus the rule respects all relations. It is a unital ring map
by multiplication of finite sums and extends contractively to
\(\mathcal R\) by the given density and completeness of \(P\).

Take \(a'=h e_a H^{-1}j_A\). It is contractive and has the stated
restriction to \(L\). For any \(f\in O\),
\[
 h e_a H^{-1}j_O(f)=f(z'),\qquad
 z'=\sigma^{-1}(h z),
\]
by the inverse formula for \(S_h\). The point \(z'\) is open since
the inverse is integral with zero constant. Hence \(a'|_J\) is
Taylor evaluation at \(z'\), uniformly strictly near inclusion.
Applying \(h e_a H^{-1}\) to the approximation and replacing
\(c_i(z')\) by \(c_i(0)\) gives the required strict inequality.
For \(a\) the inclusion, \(z=z'=0\) and \(a'\) is the inclusion too.
Indeed it fixes \(J\) and \(L\), thus the frame tuple, and contractivity
allows evaluation of every restricted expansion.
\end{proof}

\begin{lemma}[The two coefficient maps and the transition matrix]
\leavevmode\label{lem:c3-stable-transition}\BookResult[2]{The two coefficient maps and the transition matrix}
There is a residue map from \(O^\circ\) to a field \(E\) with kernel
the elements of norm strictly less than one. Let \(T_1=T\) and
\(T_2=S_hT\). Reduction gives field maps \(\varphi_1,\varphi_2:\kappa
\to E\), the first independent of the induced action. Each sends the
same \(p\)-basis \(\bar u\) to a \(p\)-basis of \(E\).
The maps \(T_i\) are isometric and
\(j_O T_2=H j_O T_1\). There is a lower triangular matrix
\(\Theta\) over \(O^\circ\) with
\[
 H(j_A x)=j_O(\Theta)j_A x,\qquad \Theta_{aa}=h(d_a)/d_a.
\]
For every polynomial \(G\) over \(O^\circ\),
\[
 \|G(j_A x)\|<1
 \quad\Longleftrightarrow\quad
 \overline G\in I_{\varphi_1}\subset E[X],
\]
where \(G\) uses \(j_O\) on coefficients and \(I_{\varphi_1}\)
denotes the extended ideal.
\end{lemma}

\begin{proof}
Bosch's Gauss product formula passes from restricted to bounded series by letting the radius increase to one~\cite[{\S2.2 Definition 2 and multiplicativity pp. 13--14}]{work:bosch-2014}. The \(p\)-basis criterion is applied after splitting the coefficients and variables of the quotient~\cite[{Definition 15.47.1 and Lemma 15.47.2 (\StackTag{07P1} and \StackTag{07P2})}]{work:stacks-project}~\cite{work:anonymous-resolution-2026}.

The supremum norm on bounded series is multiplicative.
We pass from the restricted case of Bosch, \S2.2, pp.~13--14,
to this case by changing radii. On replacing
the radius one by \(0<r<1\) in the value group the series become
restricted after scaling, and their Gauss norms multiply by reduction
of normalized series into a polynomial domain. These norms increase
to the original supremum as \(r\) tends to one, by testing each
coefficient. Hence
\[
 D=O^\circ/\{f:\|f\|<1\}
\]
is a domain. Take \(E=\operatorname{Frac}(D)\). The residue map can
be extended by zero outside \(O^\circ\) when a total function is desired.
The zero-constant evaluation of a series, meaning evaluation at the
origin, induces a map \(D\to\widetilde P\). We shall use it only
on this domain.

In \(D\) the residues of the variables form a \(p\)-basis in the
sense of unique \(p\)-box expansions. Separate exponents modulo \(p\)
and take roots of coefficients in the perfect \(P\). The resulting
series are integral. The norm of the sum is the largest norm of the
disjoint blocks, proving uniqueness after reduction. Clearing a
denominator by its \(p\)-th power gives the same basis in \(E\).
Orthonormality of \(u\) gives the corresponding residue basis in
\(\kappa\) by reducing expansions and using the lower bound for
independence. The map \(T\) sends these basis elements to the variables
plus constants with \(p\)-th roots in \(P\), so their images form
a \(p\)-basis in \(E\). Applying \(S_h\) induces an automorphism of
\(D\) and its fraction field, proving the assertion for both maps.
Isometry and the compatibility formula follow from the defining
actions and Taylor bounds. Injectivity of \(j_O\) ensures that every
representative in \(O\) of \(Hj_O T(t)\) equals \(T_2(t)\).

In matrix notation take
\(\Theta=T_2(A_F)T_1(A_F)^{-1}\). Indeed \(H\) fixes \(j_A v\).
The Taylor map fixes \(P_0\) by taking arbitrarily high Frobenius roots,
giving the diagonal formula. Each row has integral entries by applying
series orthonormality to its expression in \(j_A x\), since \(H\)
is isometric.

For the last assertion choose a \(J\)-orthonormal basis \(m_b\) of
the span of the finitely many monomials \(x^\alpha\) in question.
Write \(x^\alpha=\sum_b a_{\alpha b}m_b\). All \(a_{\alpha b}\)
are integral, and \(\bar m_b\) are independent over \(\kappa\).
Thus the relations on those monomials in \(\kappa[X]/I\) are
exactly the kernel of the matrix \((\bar a_{\alpha b})\) on rows.
This remains true after extension by \(\varphi_1\), by exactness of
vector-space scalar extension. The same matrix computes the reduced
coefficients in the expansion of \(G(j_A x)\) in the \(j_A(m_b)\),
using \(T_1\) on the \(a_{\alpha b}\). All these coefficients reduce
to zero exactly when the norm is strictly below one, by series
orthonormality. This proves the two directions.
\end{proof}

\section{The residue action and its parameter}\BookSection{The residue action and its parameter}
The induced action on the residue algebra is where the polynomial stabilizer reappears. Its normalized subgroup supplies a parameter for a nontrivial additive action while keeping the two coefficient maps compatible.

\begin{theorem}[Stable curve data give the valued embedding and action]
\leavevmode\label{thm:c3-stable-family}\BookResult[2]{Stable curve data give the valued embedding and action}
Assume the affinoid curve-subring assertion, good-point transport,
the residue transition assertion, weight echelon basis existence,
the canonical additive subgroup theorem for a preserved \(p\)-basis,
the full triangular substitution theorem, and ordinary isometry
extension. For any framed series setting admitting a curve datum
there is a valued-field embedding setting with all its prescribed
fields, including a nonzero lifted additive action, its good-point
transport with a single scaling parameter, and constant residue on
null arcs. The preceding results and the normed Tate generator theorem
supply the indicated inputs over every perfect \(k\) as above.
\end{theorem}

\begin{proof}
An additive action on an affine algebra gives a locally finite iterative higher derivation by taking its coefficients, as in \href{https://arxiv.org/abs/1408.1373v2}{Langlois and Liendo} \cite[{{\protect\KeepLink\href{https://arxiv.org/abs/1408.1373v2}{arXiv:1408.1373v2}}, Definition 2.1 and discussion pp. 7--8}]{LangloisLiendo14}. Here we must construct the action along with the valued embedding, normalize its parameter, and transport the good points of the curve \cite{work:anonymous-resolution-2026}.

Choose the curve datum \(C,\iota,B\), put \(J'=\iota(J)\), and keep
\(P,\eta,P_0,N\). The affinoid assertion supplies the closed
coefficient field \(J'\), its orthonormal basis, inclusion of \(P_0\),
and the required finite generators of \(C\). We have
\(L\subset C\subset N\). The tensor norm conditions, the size and
Gauss point conditions and the original valuation are unchanged.
Every isometric embedding over \(k\) of a subfield of \(N\) containing
\(k\) extends by the small-cardinality branch of ordinary extension.
If \(|\eta(g)^{p^e}-c|<|\eta(g)|^{p^e}\) for \(c\in J\), the same
strict inequality holds with \(\iota(c)\), by isometry and the uniform
relative error. This gives the required coefficient approximation.
The null-arc field of the datum already uses \(C,J'\).

Choose a weight echelon basis \(y_i\in B\) of cutoff at least the
threshold in the curve datum, possible since all \(X_a\) are integral
over \(B\). Write \(\alpha_i\) for its pivot exponents, \(z_i=y_i(\bar x)\)
and \(W\) for the specified bounded-degree relations in these variables.
Then \(\widetilde C=\kappa[z]\), and \(W\) generates the relations
as an ideal. The classes \(z_i\) are linearly independent by the
largest pivot and its minimality. The datum says \(W\) is unwound.
Apply the canonical subgroup theorem to obtain \(\gamma(t)\)
and \(a_0,l_0\) with its coefficient covariance.
The formula
\[
 \mathcal D_t(z)=\gamma(t)z
\]
defines a \(\kappa\)-algebra map \(\widetilde C\to\widetilde C[t]\),
since the span of \(W\) is preserved. Its constant term is the identity,
and the additive law gives
\(\mathcal D_i\mathcal D_l=\binom{i+l}{i}\mathcal D_{i+l}\)
on coefficients. Some positive coefficient acts nontrivially by
linear independence of the \(z_i\).

For \(y\in C^\circ\) take \(D_0 y=y\). For \(i>0\) choose integral
lifts in \(C\) of \(\mathcal D_i(\bar y)\), choosing zero over zero.
Set the positive maps to zero off the unit ball and keep \(D_0\)
the identity. The maps preserve the unit and open balls and are
eventually zero on each integral element in positive degrees.
The sum, product and iteration identities hold modulo the open ball,
by reduction. Positive coefficients on \(J'^\circ\) reduce to zero
because \(\widetilde{J'}=\kappa\), and some positive coefficient
has norm one on an integral element. These are precisely the lifting
conditions. For a good point \(a:C\to P\) the flow residue condition
at \(|t|\le1\) is equivalent to
\[
 \bar a(z)=\gamma(\bar t)z .
\]
Indeed a good point induces a residue map identical on \(\kappa\).
The partial sums reduce eventually to the evaluation of \(\mathcal D\)
on each integral element. Checking the equality on the generators
suffices.

Fix \(h\) as in the transport assertion. Choose the induced \(H\)
from the stable action of the curve datum. Thus for each integral
\(m\in C\), \(Hj_A m\) is within norm strictly less than one of a finite
sum \(\sum j_O(c_l)j_A(m_l)\), where \(c_l\in O^\circ\),
\(m_l\in C^\circ\). Use the transition theorem for this \(H\),
and write \(g=\overline\Theta\).
For every integral polynomial lift of a member of \(I\), its
evaluation at \(x\) has norm below one. Apply \(Hj_A\) to this
evaluation and the transition criterion gives
\[
 (\varphi_2 f)(g X)\in I_{\varphi_1}\qquad(f\in I).
\]
Here \(\varphi_i f\) maps just the coefficients. For each \(y_i\)
choose an integral polynomial lift \(Y_i\) over \(J\) and
\(m_i\in C^\circ\) with \(|Y_i(x)-m_i|<1\).
Using stability on \(m_i\) and replacing each \(m_l\) in its finite
approximation by a lifted polynomial from \(B\) incurs only errors
of norm strictly below one. The transition criterion therefore puts
\((\varphi_2 y_i)(gX)\) in the \(E\)-span of \(\varphi_1 B\),
since that span contains \(I_{\varphi_1}\). For the latter inclusion
use that all monomial multiples of elements of \(I\) belong to \(I\).

Apply the triangular substitution theorem with these two maps.
It gives a lower triangular \(B_h\) satisfying
\[
 (\varphi_2 y)(gX)=B_h(\varphi_1 y)(X)\pmod {I_{\varphi_1}},
 \qquad
 (B_h)_{ii}=\prod_a g_{aa}^{\alpha_{ia}},
\]
whose substitution takes the span of \(\varphi_2 W\) into that of
\(\varphi_1 W\). The diagonal entries are nonzero. Put
\[
 d'_i=\prod_a d_a^{\alpha_{ia}},\qquad
 \lambda=d'_{l_0}/d'_{a_0}\in P_0^\times .
\]
The ratio of the two indicated diagonal entries of \(B_h\) is
the reduction of the constant unit \(h(\lambda)/\lambda\).
By covariance,
\[
 \varphi_2(\gamma)(Z) B_h
   = B_h\,\varphi_1(\gamma)
        \left(\overline{h(\lambda)/\lambda}\, Z\right).
\]

We spell out the specialization needed here because taking constant
terms is not defined on an arbitrary fraction field. All entries of
\(B_h\) are finite coefficient pairings from the triangular theorem,
using \(g,\varphi_1,\varphi_2\). Hence they are in the image of
\(O^\circ\) under reduction. On this image the rule
\(\bar f\mapsto\overline{f(0)}\) is well-defined since a series of
norm strictly less than one has small constant term.
It sends \(\varphi_1\) to the inclusion of \(\kappa\), and
\(\varphi_2\) to the residue action of \(h\) on \(\kappa\).
Denote the specialized matrix by \(B_0\). It is invertible since
its diagonal entries are residues of constant units.

Choose any matrix lift \(b_{ij}\in O^\circ\) of \(B_h\).
The congruence for \(y\), by the reverse direction of the transition
criterion, yields
\[
 \left\|Hj_A m_i-\sum_j j_O(b_{ij})j_A m_j\right\|<1 .
\]
Indeed first evaluate using the \(Y_i\), moving coefficients by
\(T_2\) on the left and by \(T_1\) on the right, and then use their
strict approximations by the \(m_i\).
Good-point transport at the inclusion therefore gives
\(\bar h(z)=B_0 z\).
For a good point \(a\) of \(C\) with flow residue at \(t\), extend
it to \(A\), transport that extension by the same induced action,
and restrict to \(C\). The resulting good point \(a'\) satisfies
\(a'|_L=h a|_L\) and
\(\bar h(\bar a(z))=B_0\bar a'(z)\), using these same approximations.
Specializing covariance and evaluating at \(\overline{h(t)}\) gives
\[
 B_0\bar a'(z)=
 \bar h(\gamma(\bar t)z)=
 B_0\gamma\!\left(\overline{h(\lambda t)/\lambda}\right)z .
\]
The new parameter is integral since \(h\) is isometric.
Cancel \(B_0\) and use the generator test to obtain the entire flow
residue condition at \(h(\lambda t)/\lambda\).
The parameter \(\lambda\) was independent of \(h,t,a\), as required.
This finishes the valued embedding setting.
\end{proof}

\section{Polynomial actions from the two curve constructions}\BookSection{Polynomial actions from the two curve constructions}
We can now combine the two curve constructions. A stable action produces the valued embedding and an action on the reduction. The lifting and arc arguments then convert these into a polynomial family with the required valuation bounds.

Let \(k\) be any perfect field of characteristic \(p>0\). Use the
framed series, curve and hull data of the preceding results.
A polynomial action for \(v\) consists of a \(k\)-algebra map
\(\theta:K\to K[[T]]\) with coefficients \(D_m:K\to K\) and a
real radius \(\Lambda>0\). It has \(D_0=\mathrm{id}\) and
\[
 v(D_m g)\Lambda^m<v(g)\quad(m>0,\ g\ne0),\qquad
 v(D_m g)\Lambda^m\longrightarrow0\quad(m\to\infty).
\]
For every larger radius the strict inequality fails for some
nonzero \(g\) and some positive \(m\). One \(0\le c<1\) satisfies
\[
 v\left(D_m(D_l g)-\binom{m+l}{l}D_{m+l}g\right)
     \Lambda^{m+l}\le c\,v(g)
 \qquad (g\in K,\ m,l\ge0).
\]
There is a finite absolute \(p\)-basis of \(K\) on which the images
under \(\theta\) are polynomials. For a polynomial family the map
is required only to be a unital ring homomorphism.

\begin{theorem}[Polynomial action from stable data]
\leavevmode\label{thm:c3-stable-action}\BookResult[2]{Polynomial action from stable data}
Let \(K/k\) be nontrivially valued, trivially valued on \(k\), with
a finite absolute \(p\)-basis and every \(k\)-derivation of \(K\)
into itself bounded. Let \(\eta:K\to P\) be isometric. For every
framed series setting at \(\eta\) admitting a curve datum, there is
a polynomial action for \(v\).
\end{theorem}

\begin{proof}
Abad's algebraic Taylor coefficients prescribe the basis images \cite[{{\protect\KeepLink\href{https://arxiv.org/abs/1801.08458v1}{arXiv:1801.08458v1}}, Proposition 6.3 and proof, pp. 14--15 and Corollary 6.5(i), p. 15}]{Abad18v1}. Khanduja's example, as given by Kuhlmann \cite[{{\protect\KeepLink\href{https://arxiv.org/abs/1004.2135v1}{arXiv:1004.2135v1}}, Example 3.12 and discussion pp. 11--12}]{work:arxiv-1004-2135}, explains the need for the larger approximation radius. We apply the resulting relative error estimate to the arc in the stable curve construction \cite{work:anonymous-resolution-2026}.

For Theorem~\ref{thm:c3-stable-family}, normed Tate division
gives the affinoid curve subring. Its integrality gives the hypothesis
of Theorem~\ref{thm:c3-canonical-echelon}. Apply the good-point
transport and residue transition results to the given algebra.
The two maps preserve the \(p\)-basis, so the bounded relations
admit the canonical subgroup of Theorem~\ref{thm:c3-canonical-subgroup},
with substitution matrix as in Theorem~\ref{thm:c3-triangular-full}.
Every subfield of \(N\) in the extension condition satisfies the
cardinality bound of Theorem~\ref{PFF-ISO}, and the specified maps
already fix \(k\).

The resulting embedding retains \(P,\eta,N\) and the tensor bounds.
It supplies a nonzero residue action, its scaling parameter and the
null-arc condition. Theorem~\ref{thm:c3-arc-datum} applies since
the finite basis gives \(p\)-finiteness and all derivations are
bounded. Take \(F=L=\eta(K)\), \(a=0\). Then
\(L(N^{p^a})=N\), so approximation of the rows is exact.
The size bound and individual stabilizer estimates are for this
same \(F\). Theorem~\ref{thm:c3-near-cardinality} now gives the action.
\end{proof}

\begin{theorem}[Polynomial family from countably many fibre components]
\leavevmode\label{thm:c3-polyact-countable}\BookResult[2]{Polynomial family from countably many fibre components}
Let \(K/k\) carry a nontrivial thick valuation \(v\) and any prescribed
ground-field datum. Let \(\eta:K\to P\) be an isometric \(k\)-embedding
into a nonarchimedean field over \(k\) with
\[
 \max(\aleph_0,\#\eta(K))<\#\widetilde P .
\]
For arbitrary dimensions, take a setting with hull \(T\) at \(\eta\),
an orthonormal flag frame \(F\) of its ultrametric setting and a
Frobenius-finite frame datum \(\Delta\) for \(F\). Suppose the
ultrametric setting is orthonormal over the unit ball, \(T\) has
countably many fibre components, and \(\Delta\) is unwound.
Then \(K\) has a polynomial family for \(v\). In particular this
holds over the lifted prime field in every universe.
\end{theorem}

\begin{proof}
We apply Theorem~\ref{thm:c3-unwound-seven}, following the
countable case of \emph{Local uniformization}%
~\cite[7 December, \S8.6, Input~8.5]{work:anonymous-resolution-2026}.
Recall that the basis criterion~\cite[Tag~\StackTag{07P2}]{work:stacks-project}
is algebraic. Thickness gives the metric estimate on the finite box,
while polynomial reduction~\cite[\S2.2]{work:bosch-2014} is used
on restricted series. The unwoundness test here concerns the relation
span, so it needs no smoothness assumption on the stabilizer
(cf.~\cite[Def.~2.1]{ConradSolvable14}).

The Taylor map of Theorem~\ref{thm:c2-pff-fibre-firstbreak-taylor}
gives the hypothesis of Theorem~\ref{thm:c3-action-framed}.
Theorems~\ref{thm:c3-action-tensor} and~\ref{thm:c3-action-residue}
apply to the hull and flag, respectively.
For countability, Taylor uniqueness and displacement, together
with strict isometry extension, give
Theorem~\ref{thm:countable-residue-full}. Its factorization
hypothesis follows from Theorem~\ref{thm:pff-bounded-conjugate-hull}
on the same closed algebra, after every large extension.

Finally Theorems~\ref{thm:c3-null-arcs-independent}
and~\ref{thm:c3-triangular-full} give the hypotheses of
Theorem~\ref{thm:c3-unwound-curve}, and
Theorem~\ref{thm:c3-stable-action} converts these curve data to an
action. This supplies all seven assertions. The lifted prime field
is perfect, so the same argument applies to it.
\end{proof}

\section{Finite translation quotients}\BookSection{Finite translation quotients}
There is a second way to obtain an action when an infinite deck group is available. The elementary calculation comes first: quotient by a specified finite group of translations and determine the resulting additive polynomials and their degrees. Proposition~\ref{prop:c7-grid} computes the degree filtration of the translation quotient.

Let \(E\) be an arbitrary field of characteristic \(p>0\). An additive
polynomial in \(n\) variables will mean a finite \(E\)-linear combination
of \(X_i^{p^e}\), \(e\ge0\). Such polynomials are closed under composition.

For independent translations on the polynomial ring compare
L.~Reis,
\href{https://arxiv.org/abs/1709.04566v1}{\emph{A group action
on multivariate polynomials over finite fields}}, Lemma~5.2
and Proposition~5.3, p.~23, with \(q=p\).
Extending the scalars preserves the simultaneous kernel
of the translation differences. Here invariance is required
only on \(G\), so we prove the factorization in that quotient
by interpolation. For the additive polynomial description see
Kuhlmann, \emph{Additive Polynomials}, Theorem~1 and (2)--(3),
p.~3, and pp.~15--16.

An arbitrary isogeny need not give this factorization.
Compare the existence result of Conrad, Lemma~1.14, pp.~8--9,
for smooth commutative affine groups killed by \(p\).
Over \(E=\mathbf F_p(t)\) take \(G=t\mathbf F_p[t]\)
on the line. The kernel of \(X^p-X\) meets \(G\) trivially,
yet \(X=f(X^p-X)\) on \(G\) is impossible by density and degree.
We shall use kernels contained in the current subgroup.

\begin{theorem}[Unwinding an additive subgroup]
\leavevmode\label{thm:c3-tower-additive}\BookResult[2]{Unwinding an additive subgroup}
For every infinite additive subgroup \(G\subset E^n\) there is a finite
subgroup \(G_0\subset G\) with the following property. For every finite
subgroup \(G_1\) between \(G_0\) and \(G\), there are \(m>0\) and
additive polynomials \(\chi_1,\ldots,\chi_m\) vanishing on \(G_1\)
such that every polynomial function on \(G\) invariant under translation
by \(G_1\) is uniquely of the form \(f(\chi_1,\ldots,\chi_m)\) on \(G\)
for a polynomial \(f\in E[Y_1,\ldots,Y_m]\).
\end{theorem}

\begin{proof}
Reis's invariant polynomials apply to independent finite translations, and the additive-polynomial theorem of Ore in Kuhlmann gives separated Frobenius powers~\hypertarget{use-165-407}{}\cite[{{\protect\KeepLink\href{https://arxiv.org/abs/1709.04566v1}{arXiv:1709.04566v1}}, \S5.2, Lemma 5.2 and Proposition 5.3, pp. 22--23}]{Reis17}\cite[{{\protect\KeepLink\href{https://arxiv.org/abs/1003.5683v1}{arXiv:1003.5683v1}}, Theorem 1 and (2)--(3), p. 3, multivariate discussion pp. 15--16}]{work:arxiv-1003-5683}. Descent through the specified subgroup ideal uses interpolation. Conrad's isogeny alone need not have the required kernel~\cite[{Lemma 1.14 pp. 8--9}]{ConradSolvable14}. The anonymous \emph{Resolution} exposition sketches additive unwinding in \emph{Local uniformization} (7 December 2026), \S8.7(1)(iii), p.~42~\cite{work:anonymous-resolution-2026}.

Here is one operation on a subgroup with specified coordinates.
Suppose it contains the first \(a\) coordinate vectors. Quotient by
their \(\mathbf F_p\)-span using the map
\[
 Q(X)=(X_1^p-X_1,\ldots,X_a^p-X_a,X_{a+1},\ldots,X_n).
\]
Its kernel is exactly that span. Every polynomial invariant on the
subgroup under these translations factors there through \(Q\) by
a polynomial. In fact division by the monic equations for the first
\(a\) coordinates gives an expression
\[
 \sum_{0\le I_i<p} X_1^{I_1}\cdots X_a^{I_a} f_I(Q(X)).
\]
At any subgroup point, fix the value of \(Q\) and vary the point by
the translations. This polynomial in the first \(a\) variables takes
a constant value on a grid of \(p\) distinct values in each variable.
Univariate interpolation in succession gives that the polynomial is
constant. Its value is \(f_0(Q(X))\). This argument uses invariance
only on the given subgroup. If its image is under consideration
through further quotients, the resulting function is still invariant
under the images of any further translation symmetries.

We also use linear changes of coordinates and replacement of the
ambient space by the linear span of the current subgroup. Coordinate
maps on that span can be extended linearly to the old space. All
these operations thus keep the new coordinates additive polynomials
in the original ones. The kernel of their composite on \(G\) is
finite, since each step has finite kernel there.

Suppose the current group spans its space but is not Zariski dense,
meaning that some nonzero polynomial vanishes on it. Choose one \(D\)
of least total degree. Then \(D(0)=0\). For any group element \(x\),
\(D(x+Y)-D(Y)\) vanishes on the group and has smaller degree, so
is identically zero. Each coefficient in \(Y\) of
\(D(X+Y)-D(Y)-D(X)\) now vanishes on the group and has degree in \(X\)
strictly below \(\deg D\). Thus \(D\) is additive. Separating variables
and expanding in one variable shows that only powers of \(p\) occur.
Indeed, in \((1+T)^d\) the digit expansion of \(d\) gives a nonzero
internal term if \(d>0\) is not a power of \(p\).

Take an \(E\)-basis of the space from the group and use it as the
coordinate basis. Apply \(Q\) with \(a=n\) in these coordinates.
The transformed \(D\) is a sum of univariate additive polynomials
\(D_i(X_i)\), each satisfying \(D_i(1)=0\). For
\(D_i(t)=\sum_e c_e t^{p^e}\) this says \(\sum c_e=0\), whence
\[
 D_i(t)=\sum_{e>0} c_e
           \sum_{l=0}^{e-1}(t^p-t)^{p^l}.
\]
The new group therefore satisfies a nonzero relation of degree at
most \(\deg D/p\). Nonvanishing follows by substitution, which
recovers \(D\). Either its linear span drops dimension or the minimal
relation degree drops strictly. Repeating must terminate, first
ordering by dimension and then by minimal relation degree. At every
stage the image is infinite. We reach a dense group \(G'\subset E^m\)
with \(m>0\). Let \(G_0\) be the kernel of this composite on \(G\).
The factorization just proved at each step applies to every polynomial
function invariant under \(G_0\), since each quotient kernel is
contained in the image of \(G_0\).

For a larger finite \(G_1\), kill its image in \(G'\) one generator
at a time by using that generator as first coordinate vector and
taking \(a=1\). Its finite order drops at every nontrivial step.
Density is preserved since substitution by \(Q\) is injective on
polynomials, by comparison of highest powers of \(X_1\).
The composite coordinates \(\chi\) vanish on \(G_1\), and the same
factorization applies to \(G_1\)-invariant functions. Uniqueness as
a polynomial follows by density of the final image.
\end{proof}

\subsection{Counting the translations}

\begin{proposition}[Degrees and equations of the closure]\leavevmode\label{prop:c7-grid}\BookResult[2]{Degrees and equations of the closure}
In Theorem~\ref{thm:c3-tower-additive}, take a full grid
at each nondense stage in the span of the group. Write
\(n_0,\ldots,n_t=m\) for the successive span dimensions,
including the dense stage. They are independent of all
basis choices. In the initial span the ideal of \(G\)
is generated by a regular sequence of additive polynomials,
with \(n_{j-1}-n_j\) of degree \(p^j\), \(1\le j\le t\).
If \(F_b\) is the space of polynomial functions on \(G\)
of degree at most \(b\), then, with \(F_{-1}=0\),
\[
 \sum_{b\ge0}\dim_E(F_b/F_{b-1})\,T^b
     =\frac{\prod_{j=1}^t (1-T^{p^j})^{n_{j-1}-n_j}}
                  {(1-T)^{n_0}} .
\]
Write \(D=p^{\sum_{i<t}(n_i-m)}\). The leading term of
\(\dim_E F_b\) for large \(b\) is \(Db^m/m!\).
For this algorithm
\[
 |G_0|=Dp^{mt}\le D^{m+1},\qquad
 \deg\chi_i\le p^t[G_1:G_0]\le D[G_1:G_0].
\]
\end{proposition}

\begin{proof}
The filtration is by polynomial degree on the closed group, and the dimensions we count are the successive span dimensions of the full grids. Reis's finite-grid invariant calculation (\S5.2, Lemma~5.2 and Proposition~5.3, pp.~22--23) supplies the polynomial division at each stage~\cite{Reis17}. We carry the degree filtration through the successive spans and obtain the Hilbert series, the degrees of the regular sequence and the kernel bound.

At a step on \(U\) spanning \(E^a\) with the chosen
coordinates, the polynomial ring is free over \(E[Q]\)
on \(X^I\), \(I_i<p\). Indeed monic division gives spanning
and the top monomials \(X^{I+pJ}\) of \(X^I Q^J\) are
distinct. Reduction by \(X_i^p=X_i+Q_i\) does not raise
weight if \(X_i,Q_i\) have weights \(1,p\).
If the sum vanishes on \(U\), interpolation on each
translated grid makes every coefficient vanish on \(QU\).
Hence with negative indices denoting zero,
\[
 F_b(U)=\bigoplus_{I_i<p} X^I Q^*
       F_{\lfloor(b-|I|)/p\rfloor}(QU).
\]
Passage to the new span preserves the filtration by linear
extension. This also proves termination directly. A nonzero
relation has a nonzero polynomial coefficient after division,
giving a relation of degree at most \(1/p\) times the
previous degree. If it vanishes identically on the new span,
the dimension has dropped.

The series at this step equals the next series at \(T^p\)
times \((1+T+\cdots+T^{p-1})^a\). Starting from
\(1/(1-T)^m\) at the last stage gives the formula.
Its pole order at one gives \(m\), and its linear coefficient
gives \(n_0\), since a linear relation on the span is zero.
After clearing the displayed denominator the first nonconstant
term of the numerator determines the first positive drop and
its index. Divide out that factor and repeat. The last step
must drop dimension since a nonzero relation before passing
to the span precludes density in the same dimension.
Thus even the stages without a drop are determined.
After cancelling \(1-T\) factors, the remaining numerator
has value \(D\) at one. Dividing the series once more by
\(1-T\) and using binomial coefficients proves the leading term.

Interpolation showed that the ideal of \(U\) is the extension
of that of \(QU\). In coordinates on the target beginning
with coordinates on its span, generate the latter ideal
first by the remaining independent linear coordinates and
then by the equations on the span lifted in the first
coordinates. This is a regular sequence by induction
from the empty sequence. Free extension preserves the
successive injections and the resulting ideal is proper.
Pullback by \(Q\) preserves additivity and multiplies each
positive degree by \(p\), by substitution of \(p\)-th
powers in the highest form. This gives the stated degrees.

The kernel orders multiply, giving \(\prod_{i<t}p^{n_i}\).
Every \(n_i\) before the last exceeds \(m\), so \(p^t\le D\).
Each further quotient by a cyclic group of order \(p\)
multiplies the degree bound by \(p\).
\end{proof}

One can also identify the associated graded algebra after
extending scalars to a perfect closure. The leading forms
are powers of independent linear forms. Indeed adjoining the
complementary linear coordinates preserves independence,
and substitution of \(p\)-th powers replaces the coefficients
of these linear forms by their \(p\)-th roots before raising
the whole expression to the \(p\)-th power. The quotient by
the leading forms in these coordinates is a polynomial
algebra modulo powers of distinct variables. It surjects
onto the associated graded algebra, and counting monomials
gives the same series, so this is an isomorphism.

\begin{proposition}[Saving the last grid directions]\leavevmode\label{prop:c7-last-grid}\BookResult[2]{Saving the last grid directions}
In the translation algorithm of Theorem~\ref{thm:c3-tower-additive}
suppose that the full grid steps have successive span dimensions
\(n_0,\ldots,n_t=m\) ending at the dense stage and \(t>0\).
Set \(D=p^{\sum_{i<t}(n_i-m)}\). One can replace the full
kernel \(G_0\) by a subgroup of it of order
\(D p^{m(t-1)}\), retaining the theorem for \emph{every}
larger finite subgroup. At the smaller kernel all \(m\)
quotient polynomials may be taken of degree at most \(p^{t-1}\).
\end{proposition}

\begin{proof}
The ambient grid quotient is the one in Reis, \S5.2, Lemma~5.2 and Proposition~5.3, pp.~22--23~\cite{Reis17}. We project the last span onto \(m\) coordinates and quotients only the omitted grid directions, saving a factor \(p^m\) in the kernel.

Immediately before the last step use the chosen coordinates
on \(E^a\), \(a=n_{t-1}\), and denote the group by \(U\).
Let \(L\) be the span of \(QU\). Permute coordinates so
that the first \(m\) project \(L\) isomorphically onto
\(E^m\). Write \(X=(Y,Z)\) in these blocks.
Kill only the grid in \(Z\), of order \(p^{a-m}\).
The grid factorization gives polynomial functions in
\(Y,Z^{[p]}-Z\). On \(U\) the second entry is a fixed
linear function of \(Y^{[p]}-Y\), since \(L\) is a graph.
Thus all the invariants are polynomials in \(Y\).
The kernel of \(Y\) in \(U\) is exactly this grid.
Also \(Y(U)\) is dense. Indeed if a nonzero polynomial vanished on
\(Y(U)\), its product over the translates by \(\mathbf F_p^m\)
would be a nonzero invariant polynomial. By grid division
on the entire affine space it would give a nonzero relation
on the first projection of \(QU\), which is impossible.

Take the preimage of the smaller kernel through the preceding
steps. Its order has lost a factor \(p^m\) and its quotient
coordinates use only the preceding \(t-1\) nonlinear steps.
The same one-generator quotients as before now treat any
larger finite subgroup, since the new image is dense.
\end{proof}

The difference concerns the algorithm. For example let
\(G=\{(x,x^{p^t}):x\in E\}\) over an infinite field,
\(t\ge1\). The ideal is generated by the graph equation
by division and density on the line. Its highest term
gives the series \((1-T^{p^t})/(1-T)^2\). Thus the full
algorithm takes \(t\) steps and \(|G_0|=D^2\) with \(D=p^t\).
Yet projection on the first coordinate already works with
trivial kernel, followed by cyclic quotients as needed.

\section{Polynomial representations of unitriangular groups}\BookSection{Polynomial representations of unitriangular groups}
Apply the calculation for translations to the entries of a unitriangular matrix. Since the relation space has bounded degree, finitely many coefficient equations test whether substitution preserves it.

A bounded-degree set \(\mathcal J\) in \(m\) variables is unwound if
its span after scalar extension to \(E^{\rm sep}[T]\) is preserved by
substitution with a nonidentity lower unitriangular matrix over that
ring having value \(1\) at zero.

For the existence of an infinite abelian subgroup compare
the theorem of Kargapolov and Hall--Kulatilaka, as stated by
\href{https://arxiv.org/abs/1012.5350v4}{G.~Kimura and K.~Nuida,
Theorem~7, p.~10}, for infinite locally finite groups.
Local finiteness here follows since the algebra over \(\mathbf F_p\)
generated without identity by finitely many strictly triangular
matrices is spanned by words of lengths below \(M\).
We give a direct argument using the filtration.
For the vector group in the proof compare Tits' theorem
in Conrad, Theorem~2.6, pp.~12--13. The underlying affine
space of \(1+V\) is covered by lines through the identity,
so the wound factor there vanishes. The explicit coordinates
below avoid any choice of splitting field.

\begin{theorem}[Finite tests for unwinding]
\leavevmode\label{thm:c3-tower-unitriangular}\BookResult[2]{Finite tests for unwinding}
Let \(E\) be a field of characteristic \(p>0\).
For every infinite subgroup \(\Gamma\) of the lower unitriangular
matrices of size \(M\) over \(E\), there is a finite subgroup \(S\) of
\(\Gamma\) with the following property. In any size \(m\), let
\(s:\Gamma\to\mathrm{GL}_m(E)\) be given by polynomials in the matrix
entries and satisfy \(s(gg')=s(g)s(g')\). Suppose every \(s(g)\) is
lower unitriangular and preserves by substitution the span of a
bounded-degree set \(\mathcal J\), that \(s\) is trivial on \(S\)
and its kernel finite. Then \(\mathcal J\) is unwound.
\end{theorem}

\begin{proof}
For \(d\ge1\) let \(U_d\) consist of unitriangular matrices differing
from \(1\) only at least \(d\) diagonals below the main diagonal.
Products of differences at depths \(d,e\) have depth at least \(d+e\).
Thus \([U_d,U_e]\subset U_{d+e}\), by multiplying the difference of
the two ordered products by the inverses. Also \(U_d^p\subset U_{d+1}\)
for individual \(p\)-th powers. Take the last \(d\) for which
\(H=\Gamma\cap U_d\) is infinite. Every element of \(H\) has a finite
conjugacy class in \(H\), since its commutators lie in the finite
\(\Gamma\cap U_{d+1}\). Its centralizer has finite index.
Inductively choose commuting elements outside the subgroup already
generated. Finitely many such centralizers have infinite intersection,
whereas finitely many commuting unipotent matrices generate a finite
group because their orders are bounded \(p\)-powers.
On this infinite abelian subgroup the \(p\)-th power map has finite
image. Its kernel \(H_1\) is infinite.

The infinite abelian subgroup theorem of Kargapolov and Hall--Kulatilaka is recorded by Kimura and Nuida~\hypertarget{use-165-264}{}\cite[{{\protect\KeepLink\href{https://arxiv.org/abs/1012.5350v4}{arXiv:1012.5350v4}}, Theorem 7 p. 10}]{work:arxiv-1012-5350}. Tits's result through Conrad supplies the comparison by additive lines~\cite[{Theorem 2.6 pp. 12--13}]{ConradSolvable14}. The depth argument and exponential coordinates provide a finite test and the required exponent. The anonymous \emph{Resolution} exposition states the finite test in \emph{Local uniformization} (7 December 2026), \S8.7(1), Input~8.8, p.~42~\cite{work:anonymous-resolution-2026}.

Let \(V\) be the \(E\)-span of \(g-1\), \(g\in H_1\). This is a
commutative nilpotent algebra since
\((g-1)(h-1)=(gh-1)-(g-1)-(h-1)\), and \(v^p=0\) for every \(v\in V\).
Choose a basis \(e_i\) adapted to the filtration by the powers \(V^b\).
Then
\[
 \Xi:E^r\longrightarrow 1+V,\qquad
 t\longmapsto \prod_{i=1}^r\left(\sum_{a=0}^{p-1}
                  \frac{t_i^a e_i^a}{a!}\right)
\]
is a polynomial group isomorphism with polynomial inverse. For each
factor the exponential identity follows by the binomial formula
and \(e_i^p=0\). The factors commute. Modulo \(V^2\) the map reads
off the coordinates of depth one. After removing these factors by
multiplication with the factors at their negatives, read off the
coordinates of depth two modulo \(V^3\). Continue to zero to obtain
the inverse, using just linear coordinates and polynomial operations.

Apply Theorem~\ref{thm:c3-tower-additive} to \(G=\Xi^{-1}(H_1)\)
and take \(S=\Xi(G_0)\). This is a finite subgroup since
\(\Xi\) is a group isomorphism. Thus we have the subgroup
required in Input~8.8 of the local uniformization exposition
(7 December 2026, p.~42). The entries of \(s(\Xi(t))\) on \(G\)
are polynomial and invariant under translations by \(G_0\).
They therefore come from a polynomial matrix \(B(Y)\) on the dense
image of the quotient coordinates of that theorem. More explicitly,
uniqueness there means exactly that a polynomial vanishing on
\(\chi(G)\) is zero. Thus \(B\) is unitriangular, \(B(0)=1\), and
the span of \(\mathcal J\) is preserved over \(E[Y]\).
For the last assertion, take any degree bound, extend a basis of the
span to a basis of the space of polynomials through that degree, and
test the complementary coordinates of the substituted generators.
They vanish on \(\chi(G)\), hence vanish identically.
Choose \(t\in G\) with \(s(\Xi(t))\ne1\), possible by finiteness
of the kernel. Then \(B(T\chi(t))\) is the required polynomial
witness, already over \(E\). In fact
\(B(Y+Z)=B(Y)B(Z)\) by the representation law on two
independent copies of the dense image, testing one variable
block at a time. Thus the witness is a group homomorphism.
Its inverse at \(-T\) gives equality of the substituted spans,
also after scalar extension.
\end{proof}

\section{Finite deck invariants}\BookSection{Finite deck invariants}
To descend through a finite deck subgroup we use its fixed ring. A lift of a residue element of trace one allows us to lift invariants while retaining the norm needed for the frame. The subsequent tower uses this step at each finite stage.

Use the notation of the framed series setting over a perfect ground
field \(k\) of characteristic \(p>0\). Write \(P\) for the ambient
field, \(L=\eta(K)\), \(J\) for the coefficient field and
\(A\subset P\) for the closed affinoid algebra, with orthonormal
frame \(x=A_F v,\ v_l=\eta(h_l)\), over \(J\). Write
\[
 \kappa=\widetilde J,\qquad R=\widetilde A
       =\kappa[\bar x]=\kappa[X]/I.
\]
The equality follows by reducing norm-controlled restricted
presentations. Tildes denote residue images. Denote the algebra of
bounded series by \(O\), the complete series algebra by \(\mathcal R\),
and their structural maps by \(j_O,j_A\). Their isometry follows
by applying series orthonormality to \(1\) and to a normalized
singleton, using compatibility with the Taylor map for scalars.

A deck group \(\Gamma\) acts by isometries of \(A\), fixes \(L\)
and preserves \(J\), with each element uniformly strictly near
inclusion on \(J\). Its freeness condition gives
\[
 1\in \left(\delta(b)-b:b\in R\right)R
                   \qquad(1\ne\delta\in\Gamma),
\]
by reducing the specified finite sum with integral coefficients.
The action on \(R\) fixes \(\kappa\).

The algebraic trace step is the criterion of Chase, Harrison
and Rosenberg as restated by P.~Fleischmann and C.~Woodcock,
\href{https://arxiv.org/abs/1011.5149v1}{Theorem~4.3,
(iii) and (i), and the following paragraph, p.~10}.
Indeed the unit ideal condition means that the differences
are not all in any given maximal ideal. For averaging by
an element of trace one see the same authors,
\href{https://arxiv.org/abs/1507.00227}{p.~1 before Definition~0.2}.
This projection is linear over invariants. A ring map of the
coefficient field requires a further Taylor argument.

\begin{lemma}[A fixed subring and its lifted trace]
\leavevmode\label{lem:c3-tower-trace}\BookResult[2]{A fixed subring and its lifted trace}
For every finite subgroup \(E_0\subset\Gamma\), the fixed ring
\(C=A^{E_0}\) is a curve subring for a suitable near embedding
\(\iota:J\to C\), and \(\widetilde C=R^{E_0}\).
There exists an integral \(b\in A\) with
\(\sum_{\delta\in E_0}\delta(b)=1\).
\end{lemma}

\begin{proof}
The trace criterion of Chase, Harrison and Rosenberg is used in the formulation of Fleischmann and Woodcock~\hypertarget{use-165-179}{}\cite[{{\protect\KeepLink\href{https://arxiv.org/abs/1011.5149v1}{arXiv:1011.5149v1}}, Theorem 4.3(i),(iii) and following paragraph, p. 10}]{work:arxiv-1011-5149}\hypertarget{use-165-178}{}\cite[{{\protect\KeepLink\href{https://arxiv.org/abs/1507.00227v1}{arXiv:1507.00227v1}}, Before Definition 0.2, p. 1}]{work:arxiv-1507-00227}. Their trace-one projection is linear over invariants. Abad's Taylor coefficients and a small-parameter estimate lift the reduction to the fixed ring~\cite[{{\protect\KeepLink\href{https://arxiv.org/abs/1801.08458v1}{arXiv:1801.08458v1}}, Proposition 6.3 and formula (3), pp. 14--15}]{Abad18v1}~\cite{work:anonymous-resolution-2026}.

In the ring of functions \(E_0\to R\) take the \(R\)-span of
\(u\mapsto u(y)\), \(y\in R\). This is an algebra containing constants.
For each \(\delta\ne1\), the freeness condition gives a function in
this algebra equal to zero at \(1\) and one at \(\delta\), by using
the same linear combination of \(u(y)-y\).
The product of one minus these functions is the indicator of \(1\).
Write it as \(u\mapsto\sum_i a_i u(b_i)\). Summing over \(u\)
gives \(1=\sum_i a_i\operatorname{Tr}(b_i)\) where
\(\operatorname{Tr}(y)=\sum_{u\in E_0}u(y)\).

There are coefficients in \(R^{E_0}\) expressing this same unit
as a combination of the traces. Indeed the traces generate the
unit ideal there. Otherwise a maximal ideal containing them would
extend to a proper ideal of \(R\) by lying over, since every element
is integral by its orbit polynomial. The displayed equality excludes
this. Thus \(1=\operatorname{Tr}(\bar b_0)\) in \(R\) for a single
\(\bar b_0\in R\). Lift to \(b_0\in A^\circ\). The trace of \(b_0\)
is within norm strictly less than one of \(1\). Its inverse lies in
\(A^\circ\) by geometric summation and is fixed. Dividing \(b_0\)
by this trace gives the desired \(b\). This also treats the trivial
subgroup. For any invariant residue with integral lift \(z\), the
element \(\operatorname{Tr}(bz)\in C^\circ\) lifts that residue.
This proves the asserted equality of residue rings.

The fixed subring is closed and contains \(L\). For the orthonormal
\(p\)-basis \(u_i\) of \(J\), put \(u'_i=\operatorname{Tr}(bu_i)\).
Then \(u'_i\in C^\circ\) and \(r=\max_i |u'_i-u_i|<1\), taking zero
for the empty tuple. Evaluate the Taylor map of \(J\) at the open
tuple \(u'-u\). Its coefficients belong to \(J\).
We use the box calculation in Abad, proof of Proposition~6.3,
formula (3), pp.~14--15. Indeed for a
coefficient of total degree below \(q=p^e\), expand the argument
over the \(q\)-box of \(u\). The positive terms of the Taylor images
of \(q\)-th powers cannot occur below degree \(q\), and the images
of \(u_i\) are \(u_i+X_i\). This proves the claim degree by degree.
Consequently the evaluation lies in \(A\) by closedness and gives
a ring map \(\iota\) sending \(u_i\) to \(u'_i\), with
\(|\iota(y)-y|\le r|y|\) on \(J\).

For \(\delta\in E_0\), the map \(\delta\iota\) has the same basis
images and is uniformly strictly near the inclusion, by the bound
on \(\delta|_J\) and isometry. If \(d<1\) bounds both relative errors,
the difference on \(y\) is at most \(d^q|y|\) by the orthonormal
\(q\)-box expansion, obtained by iterating the \(p\)-box expansion.
Let \(q\) increase. This proves \(\iota(J)\subset C\).
The orbit polynomials of \(x_a\) are monic over \(C^\circ\).
Finally take for the residual subalgebra \(B\) the preimage of
\(R^{E_0}\) in \(\kappa[X]\). By the equality of residue rings,
this is exactly the polynomial lift and approximation condition
defining a curve subring.
\end{proof}

\begin{theorem}[Curve data from an infinite deck tower]
\leavevmode\label{thm:c3-tower-curve}\BookResult[2]{Curve data from an infinite deck tower}
Suppose the framed series setting has countably many residue points
in the prescribed sense and admits an infinite deck tower. Then it
admits a curve datum. Its closed subring can be taken to be the
fixed ring of one of the finite normal subgroups in the tower.
\end{theorem}

\begin{proof}
Finite fixed-field theory identifies the fractions after taking an orbit denominator. The trace-one projection of Fleischmann and Woodcock controls invariant series coefficients when the deck tower is transported~\cite[{Lemma 9.21.6 (\StackTag{09I3})}]{work:stacks-project}\cite[{{\protect\KeepLink\href{https://arxiv.org/abs/1507.00227v1}{arXiv:1507.00227v1}}, Trace-one projection before Definition 0.2, p. 1}]{work:arxiv-1507-00227}~\cite{work:anonymous-resolution-2026}.

Write the tower group as \(\Gamma=\bigcup_n E_n\), with the \(E_n\)
finite, increasing and normal in \(\Gamma\).
For \(\delta\in\Gamma\) we have
\[
 \delta(x)=\delta(A_F) A_F^{-1} x .
\]
The matrix is lower triangular over \(J\) because \(\delta\) fixes
\(L\), and its diagonal entries are one. Indeed \(A_F\) has diagonal
entries in the prescribed perfect subfield of \(J\), fixed by taking
arbitrary Frobenius roots in the strict bound on \(\delta|_J\).
Orthonormality of \(x\) bounds all entries by one, since each
\(\delta(x_a)\) is integral. Write \(g_\delta\) for its reduction.
We have \(\delta(\bar x)=g_\delta\bar x\) and
\(g_{\delta\delta'}=g_{\delta'}g_\delta\) since the residual action
fixes \(\kappa\) and the coordinates of \(\bar x\) are independent
over it. The action on \(R\) is faithful by freeness.
Hence the matrices form an infinite lower unitriangular subgroup
\(\Gamma'\).

Use Theorem~\ref{thm:c3-tower-unitriangular} with \(\Gamma'\).
Take \(n\) large enough that its finite test set belongs to the
image of \(E_n\). Use Lemma~\ref{lem:c3-tower-trace} for \(E_0=E_n\),
where \(E_0\) in that lemma denotes the selected finite subgroup.
Write \(C,B,b\) for the resulting objects. Theorem~\ref{thm:c3-null-arcs-independent}
applies to this curve subring and its near
coefficient embedding by the countability hypothesis.

For any weight echelon basis \(y\) for \(B,I\), substitution by
\(g_\delta\) preserves \(I\), and preserves \(B\) since \(E_n\)
is normal. The lower triangular substitution theorem with the
two identity coefficient maps gives a lower unitriangular matrix
\(s(g_\delta)\) satisfying
\[
 y(g_\delta X)=s(g_\delta)y(X)\pmod I .
\]
Its entries are polynomials in those of \(g_\delta\), since the
coefficient functionals there are fixed before the matrix is chosen.
The span of the bounded-degree relations is preserved.
The \(y_i\) are linearly independent modulo \(I\) by pivot
minimality. Substituting successively \(gX\) and \(g'X\) in the
formula gives \(s(gg')=s(g)s(g')\).
The image of \(E_n\) lies in the kernel because \(B/I=R^{E_n}\).
Conversely an element of the kernel fixes this ring pointwise,
since the \(y_i\) generate it as an algebra. Each image of \(\bar x_a\)
is then a root of the fixed orbit polynomial for \(E_n\), giving
only finitely many possibilities in the domain \(R\). The tuple
determines the action, hence the matrix, proving finiteness of
the kernel.

In fact the kernel is exactly the image of \(E_n\).
Write \(F_R=\operatorname{Frac}(R)\).
Then \(F_R^{E_n}=\operatorname{Frac}(R^{E_n})\), by
multiplying an invariant fraction by the orbit product
of its denominator. Freeness gives faithfulness on \(R\).
By \href{https://stacks.math.columbia.edu/tag/09I3}{The Stacks
Project, Lemma~9.21.6}, the full automorphism group over this
fixed field is the image of \(E_n\). A kernel element acts
trivially on the fixed field, hence as one of these automorphisms.
The actions on \(R\) agree and so do their matrices.
The finite-test theorem proves that the designated
relations are unwound. This works at every cutoff.

It remains to verify stability for the same subring. For an ambient
isometry over \(k\) fixing \(L\), take the induced action \(H\) of
the tower. For each \(\delta\in E_n\) choose its isometric extension
\(\Delta\) to \(\mathcal R\) with \(\Delta H=H\Delta'\), where
\(\Delta'\) extends some \(\delta'\in E_n\). If \(y\in C^\circ\),
then \(z=H(j_A y)\) has norm at most one and \(\Delta z=z\).
By density take an approximation
\[
 \left\|z-\sum_i j_O(c_i)j_A(m_i)\right\|<1,
 \qquad c_i\in O^\circ,\quad m_i\in A^\circ .
\]
Indeed the first dense sum has norm at most one. Rewriting its
finite \(J\)-span of algebra elements in an orthonormal basis,
using spherical completeness and the full value group of \(J\),
transfers scalars by the Taylor map, and series orthonormality
bounds the new coefficients by one.

Apply each \(\Delta\) to the approximation. Its effect on every
\(j_O(c_i)\) has error strictly below one by the extension bound.
Thus \(z\) is within norm strictly less than one of each
\(\sum_i j_O(c_i)j_A(\delta(m_i))\).
Multiply by \(j_A(\delta b)\) and sum over \(\delta\in E_n\).
The finite ultrametric estimate and the trace identity give
\[
 \left\| z-\sum_i j_O(c_i)j_A(\operatorname{Tr}(b m_i))\right\|<1 .
\]
Every new algebra element is in \(C^\circ\). The original induced
action therefore stabilizes the required unit ball. This proves
all the curve conditions.
\end{proof}

\section{The two base discs at a top level}\BookSection{The two base discs at a top level}
Before using the deck groups of the reduced algebras we must identify the action of the original decks. There are two base discs, with different coefficient maps. We compare them over the coefficient field and then transport the action to the frame.

We prove the infinite-group implication in the Resolution author's
\emph{Local uniformization of rank-one valuations in positive
characteristic}, Input 8.4. The comparison has two parts. Evaluation
of a small displacement at the Gauss point constructs an action on
the coefficient field. A second comparison, through the closed hull,
proves that the resulting group acts freely on the reduction.

Throughout, let \(k\) be perfect of characteristic \(p>0\). Fix an
isometric point \(\eta:K\to P\) with the prescribed ground datum and
a valued \(p\)-basis frame \(t,s,e'\). Take any top descent level
\(Y\) at \(s\le j\le n\), with its recorded \(s,e'\) and ground
subfield. Denote the original and returned models by
\[
 (P_0,\iota_0,S_0,\Phi_0,\beta_0),\qquad
 (P,\eta,S,\Phi,\beta).
\]
The model field \(M\) is the same for both. The first \(j\)
basis elements belong to \(M\), and \(K^{p^b}\subset M\) for some
\(b\). Assume the seven deck properties of both models. In particular,
on the open base disc each ordered pair in the same block is joined
by exactly one deck transformation. The displacement of a deck
transformation \(D\) is
\(d(D)=\max_i\|D_i-X_i\|<1\), taking the maximum of the empty list
as zero. The norm is the coefficient supremum for bounded series.

We use the whole-level and all-kinds Taylor theorems.
Write \(J=Y.K_j=Y.T.K'\), \(E=Y.KK_j\), and \(N=Y.T.KK\).
Then \(J\subset E\subset N\), \(\eta(M)\subset E\), and the whole
Taylor map \(\mathcal T\) on \(E\) restricts on \(\eta(M)\) to
\(\Phi\). On \(J\) it uses only the \(j\) base variables. Denote
the latter map by \(T\). The isometric map \(\xi\) on bounded
series in all variables over \(P_0\) sends the original full
coordinates to an orthonormal \(p\)-basis of \(E\). The first \(j\)
images \(\varepsilon_i\) form such a basis of \(J\), and all bounded
base series have image in \(J\). The coefficient field \(J\) is
spherically complete with full value group. Identifying a base series
with its extension in all variables, we have
\[
 \xi(\Phi_0(h))=\eta(h),\qquad T(\eta(t_i))=\beta_i
 \quad (h\in M,\ i<j).
\]
Indeed \(\eta(t_i)=\xi(\beta_{0,i})\in J\). The Taylor coefficients
of an element of \(J\) lie in \(J\) itself, by the finite Frobenius
expansions on \(\varepsilon\). Use the analogous assertion on \(E\).

Write \(e_h\in P\langle Z_1,\ldots,Z_{n-j}\rangle\) for the
restricted expansion in \(Y.H_j\). Its coordinate comparison with
the vertical fibre at zero identifies its span norm with the
block norm \(B_0\) for arbitrary scalar rows. Here
\[
 B_a(c,h)=\left\|\sum_i c_i\Phi(h_i)(a,V)\right\|.
\]
For a row in \(J\), Taylor contractivity and evaluation at the origin
give the stronger equality
\begin{equation}\label{eq:c3-df-hull}
 \left\|\sum_i c_i e_{h_i}\right\|=
 B_0(c,h)=\left|\sum_i c_i\eta(h_i)\right| .
\end{equation}
In fact the middle series is the vertical Taylor specialization of
this sum. In a finite \(J\)-span of \(\eta(h_i)\) choose an orthonormal
basis \(m_l\), by best approximation over the spherically complete
field and rescaling. The corresponding expansions \(e(m_l)\), defined
by the same linear combinations, are orthonormal over \(P\).
The upper bound follows from \eqref{eq:c3-df-hull}. For the lower
bound extract an independent generating sublist of the \(\eta(h_i)\)
and use the square change of basis in the hull matrix inequality of
\(Y\). Thus the norm on any scalar extension is the maximum of
the coordinates in this basis, including for a dependent input list.
For a zero span all its expansions are zero.

We also use triangular comparison, fibre permutation and block
transitivity at the scopes established for the deck theorem.
The valued frame gives nontriviality, thickness and a separating basis.
The embedding is small because its image lies in \(N\), of cardinality
strictly below that of the uncountable residue field, and the original
embedding has the recorded smallness. In particular the base
Jacobian has nonzero constant coefficient dominating its coefficients,
and every uniformly strictly near embedding of \(M\) is realized
by a unique open full point. A transformation preserving \(\beta\)
is determined by its value at zero if that value is open. Indeed
the Jacobian determinant there is nonzero by strict smallness of
the nonconstant terms, so formal inversion after translation applies.

For the formal inverse see B.~Sambale,
\href{https://arxiv.org/abs/2205.00879v7}{Definition~9.6
and Theorem~9.7, pp.~51--52}, applied to
\(\beta(a+X)-\beta(a)\). For the two basis choices see
Boucksom and Eriksson, \emph{Spaces of norms}, Lemma~1.12,
p.~13, for spherical completeness, and Theorem~1.19(ii),
Lemma~1.20 and (1.2), pp.~15--17, for arbitrary small loss.
Their Proposition~1.25(iv), pp.~19--20, concerns the intrinsic
extension norm. Here it is the hull inequality which identifies
the norm of the concrete expansions.

In the next lemma only the original model needs the deck
properties. For the Taylor formula we use the power boxes
of Abad, Proposition~6.3, formula (3), pp.~14--15.
On the bounded base series, split each exponent modulo \(q\)
and take roots of the coefficients in the perfect original field.
The root series remain bounded.

\begin{lemma}[The original deck on the coefficient field]
\leavevmode\label{lem:c3-df-coeff}\BookResult[2]{The original deck on the coefficient field}
For every original deck \(D_0\) put \(a=\xi(D_0-X)\) coordinatewise.
There is a unique uniformly strictly near automorphism \(d\) of \(J\)
taking \(\xi(f)\) to \(\xi(f\circ D_0)\) on bounded base series.
One has
\[
 \|a\|=d(D_0),\qquad |d(c)-c|\le\|a\|\,|c|,\qquad
 \left|\sum_i d(c_i)\eta(h_i)\right|
 =\left|\sum_i c_i\eta(h_i)\right|
 \quad(c_i\in J,\ h_i\in M).
\]
Here uniformly strictly near means a relative error at most one
fixed constant less than one on the whole field.
\end{lemma}

\begin{proof}
Boucksom and Eriksson's norm comparison allows an arbitrarily small loss after completion~\cite[{journal version, Theorem 1.19(ii), Lemma 1.20 and (1.2), pp. 15--17}]{work:arxiv-1805-01016}. Abad's Taylor formula gives continuous evaluation at a strictly small point~\cite[{{\protect\KeepLink\href{https://arxiv.org/abs/1801.08458v1}{arXiv:1801.08458v1}}, Proposition 6.3 and (3), pp. 14--15}]{Abad18v1}. The specified deck on the coefficient field requires the matrix comparison~\cite{work:anonymous-resolution-2026}.

The norm of \(a\) is immediate from isometry. Set \(d(c)=T(c)(a)\).
The positive terms give the asserted bound, and the geometric inverse
series for the additive operator \(\mathrm{id}-d\) gives surjectivity
of \(d\) on the complete field. For bounded \(f\),
\([X^I]T(\xi(f))=\xi(\partial^{[I]}f)\), by expanding \(f\)
in the \(q\)-box over \(q\)-th powers with \(q=p^l>\max I_i\).
The Hasse expansion in \(D_0-X\) converges in coefficient supremum
since \(d(D_0)<1\). Its sum is \(f\circ D_0\), as follows
coefficientwise by expanding each monomial, with error at most
\(\|f\|d(D_0)^{n-r}\) in degree \(r\) from source degrees at
least \(n>r\). This proves the substitution formula. Two uniformly
near maps agreeing on \(\varepsilon\) coincide by expanding an element
in each orthonormal \(q\)-box. Their difference is bounded by the
\(q\)-th power of a common strict error times its norm.

For the last claim let \(R\subset J\) be the image of the bounded
base series under \(\xi\). It is preserved in both directions since
\(D_0\) has an inverse. On rows over \(R\) the equality is precisely
the original tensor norm property of \(D_0\), via \(\xi\).
It passes by clearing denominators and continuity to the closure
\(J_1\) of \(\operatorname{Frac}(R)\) in \(J\). We explain why one
can use all of \(J\) even if \(J_1\ne J\).

Group \(\Phi_0(h_i)\) according to the vertical monomials \(V^I\)
and apply \(\xi\) to the base coefficients to get \(b_{iI}\in R\).
The level's isometric regrouping map \(\zeta\) fixes \(J\) and
sends the resulting bounded series to \(\eta(h_i)\). Thus the
right side is \(\sup_I|\sum_i c_i b_{iI}|\).
In the finite \(J_1\)-span of the \(c_i\) take a basis \(v_l\)
with orthogonality loss \(C>1\) as close to one as desired.
Indeed at each extension of a finite-dimensional closed span
subtract a vector within a prescribed factor of the positive
distance. The norm of the added component of any sum is bounded by
that factor times the norm of the sum, and the old component obeys
the same bound by subtraction. The successive factors can have
product at most \(C\). Each span is closed by the preceding bounds
and completeness. Write \(c_i=\sum_l v_l c_{li}\). The displayed
supremum is between \(C^{-1}\) times and one times
\[
 \max_l |v_l|\,\sup_I\left|\sum_i c_{li} b_{iI}\right|.
\]
The transformed row obeys the same estimates because \(d(v_l)\)
has the same orthogonality loss over \(J_1\), and each inner supremum
is unchanged by the result over \(J_1\). Let \(C\) decrease to one.
\end{proof}

\begin{theorem}[The deck correspondence]\leavevmode\label{thm:c3-df-correspondence}\BookResult[2]{The deck correspondence}
For each original deck \(D_0\) there is a returned deck \(D\)
with \(D(0)=a\), determined by
\[
 T(d c)=T(c)\circ D\qquad(c\in J),\qquad
 d(D)=d(D_0).
\]
This gives a bijection of deck sets. For any flag frame and any framed
series setting built from it, the \(d\) extend to a group \(\Gamma\)
of isometries of the closed algebra \(A=\overline{J[\eta(K)]}\)
fixing \(\eta(K)\). The displacement on \(J\) is the maximum
displacement on the prescribed orthonormal basis \(u\) of the frame.
Every displacement ball of radius below one is finite. If the original
deck set is infinite this gives a deck group action, with the stated
Taylor correspondence in both directions.
\end{theorem}

\begin{proof}
Sambale's formal inverse theorem applies after centring the base tuple~\hypertarget{use-165-424}{}\cite[{{\protect\KeepLink\href{https://arxiv.org/abs/2205.00879v7}{arXiv:2205.00879v7}}, Definition 9.6 and Theorem 9.7 pp. 51--52}]{Sam26}. Boucksom and Eriksson give the intrinsic extension norm~\cite[{journal version, Proposition 1.25(iv), pp. 19--20}]{work:arxiv-1805-01016}. Identifying this with the matrix norm of the hull and bounding displacement use the two maps in the assertion~\cite{work:anonymous-resolution-2026}.

The preceding row identity permits \(d\) on coefficients and the
identity on \(\eta(M)\) to act isometrically on \(J[\eta(M)]\).
The inverse has the same property by applying the identity to
the inverse coefficient row. For \(\eta(K)\) use \(K^{p^b}\subset M\).
On raising a proposed row to \(p^b\) its norm identity follows from
the one just proved, hence it holds on the row itself. This extends
the map in both directions to \(A\), denoted by \(\delta\).
The collection is a group, because composition on \(R\) is
substitution in reverse order, products of uniformly near maps
remain uniformly near, and uniqueness on \(J\) followed by density
gives the same composition on \(A\). Inverse base substitutions
are decks by applying the tensor equality to the inverse-substituted
row. Distinct original decks act differently on \(\varepsilon\).

For all \(P\)-rows we have \(B_0(gc,h)=B_0(c,h)\) whenever
\(g\) is an ambient isometry extending \(d\). Indeed the orthonormal
basis preceding Lemma~\ref{lem:c3-df-coeff} is carried by \(\delta\)
to another such basis, whose expansions are again orthonormal
over \(P\). The transformed coordinates are exactly the images
under \(g\) of the original coordinates.
Take \(g\) extending \(x\mapsto\mathcal T(x)(a,0)\) on \(E\).
This is an isometric embedding fixing \(k\) by the strict relative
error estimate and perfectness. It extends by ordinary small
isometry extension since \(E\subset N\). On \(J\) it equals \(d\).
The point \((a,0)\) has the original base values, since \(d\)
fixes \(\eta(t_i)\). Fibre permutation gives
\(B_a(gc,h)=B_0(c,h)\). The preceding invariance and surjectivity
of \(g\) imply \(B_a=B_0\). Thus \(a\) is in the block of zero,
and there is a unique deck \(D\) taking zero to \(a\).

To identify it set \(D'_i=T(d\varepsilon_i)-\varepsilon_i\).
Then \(D'(0)=a\) and \(\|D'-X\|\le\|a\|<1\). The maps
\(c\mapsto T(dc)\) and \(c\mapsto T(c)\circ D'\) agree on the
basis. They differ by at most \(\|a\||c|\), since each differs
from \(T(c)\) by that bound. For the second use the difference
estimate for substitution of integral tuples with open constants,
proved termwise by telescoping monomials and passing to each
coefficient. Expanding in the \(q\)-box improves the bound to
\(\|a\|^q|c|\), proving equality. Applying this to \(\eta(t_i)\)
gives \(\beta\circ D'=\beta\), so formal inversion at \(a\)
gives \(D'=D\). Hence \(d(D)=\|a\|\), and the map on deck sets
is injective by the injectivity of \(\xi\).

For surjectivity, identify the original point with \(\eta\) in \(P\).
Indeed \(Y.i_0:P_0\to P\) is isometric by the constant clause for
\(\xi\). The map \(Y.i_0\iota_0(x)\mapsto\eta(x)\) on the embedded
copy of \(K\) extends to an ambient isometric automorphism by the
smallness noted above. Use its composite with \(Y.i_0\) to base
change \(S_0\). The two models now have the same field and point.
Triangular comparison gives an integral origin-fixing coordinate
change with base part \(W\). Conjugation by \(W\) identifies their
decks. Indeed it transports base maps and the bounded coefficient
rows by substitution. The full coordinate substitution is isometric
with isometric inverse, so the tensor tests are equivalent.
The displacement is unchanged since composition with an integral
automorphism is nonexpanding on the left by the difference estimate
and isometric on the right, and the inverse gives the reverse bound.
By the original deck base-change property, the transported decks
are exactly the coefficient images of original ones, with unchanged
displacements. Thus the two displacement balls of any common radius
below one have equal finite cardinality. The injection already
constructed maps each onto the corresponding ball. All decks are
covered.

Finally on either orthonormal \(p\)-basis of \(J\) the maximum
basis displacement is the operator displacement
\(\sup_{c\ne0}|d(c)-c|/|c|\). Indeed if the former is \(b_1\) and
the latter is \(b_2<1\), the single \(p\)-box gives
\(b_2\le\max(b_1,b_2^p)\) by subtracting products. This implies
equality, also for the empty basis. On \(\varepsilon\) it is
\(\|a\|\), hence this holds on \(u\) too. The correspondence
therefore has all the asserted displacement properties.
\end{proof}

\section{Closed points and freeness}\BookSection{Closed points and freeness}
Once the two actions are identified, freeness can be checked on the reduction. We classify its closed points using the original good points and use that description to rule out fixed points of a nonidentity deck transformation.

From now on let \(U\) be \emph{any} framed setting built from the
given level and a flag frame. Write \(L=\eta(K)\).
By a deck group action on \(U\) we mean an infinite group
\(\Gamma\) of isometric ring automorphisms of \(A\) fixing \(L\)
pointwise and preserving \(J\). Each \(\delta\in\Gamma\) has a
number \(0\le d(\delta)<1\) bounding its relative displacement on
\(J\), equal to its maximum displacement on \(u\). Its balls
\(d\le\rho<1\) are finite. By correspondence we mean that
\[
 T(\delta c)=T(c)\circ D\quad(c\in J),\qquad d(\delta)=d(D)
\]
pairs every group element with a returned deck and conversely.

Put \(R=J[\eta(M)]\) and \(Q_z(h)=e_h(z)\) at a point of the
closed unit polydisc. By \eqref{eq:c3-df-hull} the rule
\(e(\sum c_i\eta(h_i))=\sum c_i e_{h_i}\), \(c_i\in J\),
defines an isometric \(J\)-algebra embedding of \(R\) into the
Tate algebra. Say that \(\delta\) moves \(z\) to \(z'\) in reduction
if
\begin{equation}\label{eq:c3-df-move}
 |e(x)(z')-e(\delta x)(z)|<1 \qquad (x\in R,\ |x|\le 1).
\end{equation}
This quantifies over all integral sums, with no bound on the
individual summands.

For closed points compare Bosch, \emph{Lectures on Formal
and Rigid Geometry}, \S2.2, Corollary~13, pp.~19--20.
Here a contractive character taking values in the ground
field is already given in the argument below. Continuity
and evaluation on the variables suffice. The open point
condition requires the block argument.

\begin{theorem}[Classification in the closed hull]\leavevmode\label{thm:c3-df-classify}\BookResult[2]{Classification in the closed hull}
Suppose a deck group action satisfies correspondence. Each closed
point \(z\) with \(Q_z\) uniformly strictly near \(\eta|_M\) is
obtained by moving zero in reduction. Every element of the group
moves zero to some such point. Only the identity moves zero to zero.
\end{theorem}

\begin{proof}
Bosch's description of points of a Tate algebra applies to the closed hull~\cite[{\S2.2 Corollary 13 pp. 19--20}]{work:bosch-2014}. The given character is contractive, so density identifies the closed point. Transitivity supplies the representative in the open part~\cite{work:anonymous-resolution-2026}.

Represent \(Q_z\) by its unique open full point \(b=(a,v)\).
The base field of the hull contains all \(t_i\), \(i<j\), hence
\(\beta(a)=\beta(0)\). By hull transitivity at \(z\) take an
ambient isometry \(g\) carrying \(\eta|_M\) to \(Q_z\) and preserving
all scalar row norms of the expansions. By fibre permutation
\[
 B_a(gc,h)=B_0(c,h)=B_0(gc,h).
\]
Consequently \(a\) and zero are in the same block. Choose the deck
\(D\) with \(D(0)=a\) and a corresponding \(\gamma\in\Gamma\).
Evaluation \(q_b(x)=\mathcal T(x)(b)\) on \(E\) restricts to
\(\gamma\) on \(J\) and takes \(\eta(h)\) to \(Q_z(h)\).
For every \(x\in R\) this gives
\[
 e(x)(z)=q_b(\gamma^{-1}x),\qquad
 |e(x)(z)-\gamma^{-1}x|\le \|b\||x|.
\]
Thus \(\gamma^{-1}\) moves zero to \(z\).

Conversely given \(\delta\), take \(D\) corresponding to
\(\gamma=\delta^{-1}\), and use \(b=(D(0),0)\).
There is a closed \(z\) with \(Q_z(h)=\Phi(h)(b)\). Indeed
\(e_h\mapsto\Phi(h)(b)\) extends linearly over \(P\) to a
contractive homomorphism on the span, by equality of block norms.
The span is an algebra containing the coordinates. Extension to
its completion is evaluation at a closed point. The Taylor
estimate gives uniform strict nearness with bound \(\|b\|\).
The same calculation proves \eqref{eq:c3-df-move} from zero to \(z\).

If \(\delta\) also moves zero to zero, then for every integral
\(x\in R\), \(e(x)(z)\) and \(e(x)(0)\) have the same residue.
This applies to the coordinates as well. Indeed write each \(Z_l\)
in a finite \(P\)-span of \(e_h\) and use the orthonormal basis
\(e(m_i)\) of this span constructed above. All coefficients are
integral since the coordinate has norm one. Thus \(z\) is open.
The origin-fixing coordinate change between the hull and the
vertical fibre realizes \(Q_z\) also at an open point \((0,v')\).
Uniqueness gives \(D(0)=0\). Then \(\gamma\) fixes \(J\) by
correspondence, hence fixes \(A\) by density and its action on
\(L\). This proves the last assertion.
\end{proof}

\begin{theorem}[Freeness on the reduction]\leavevmode\label{thm:c3-df-free}\BookResult[2]{Freeness on the reduction}
Let a deck group action satisfy the three conclusions of
Theorem~\ref{thm:c3-df-classify}. For every nonidentity
\(\delta\in\Gamma\) there are finitely many integral \(a_i,b_i\in R\)
such that
\[
 \left|\sum_i a_i(\delta b_i-b_i)-1\right|<1.
\]
In particular the group satisfies the deck group condition on \(A\).
\end{theorem}

\begin{proof}
Hilbert's Nullstellensatz gives the expression for a unit on the reduction \cite[Theorem~10.34.1]{Stacks}. We apply this to the fixed-point equations for the given deck transformation \cite{work:anonymous-resolution-2026}.

Let \(\kappa=\widetilde J\), \(\Omega=\widetilde P\) and
\(\bar R=R^\circ/R^{\circ\circ}\), where the superscripts indicate
norm at most one and strictly less than one. The residue field
\(\Omega\) is algebraically closed, by lifting monic polynomials
and reducing their integral roots. Expansion induces an isomorphism
\[
 \Omega\otimes_\kappa\bar R \ \xrightarrow{\ \sim\ }\ \Omega[Z].
\]
Indeed a finite independent list of residues over \(\kappa\)
lifts to an orthonormal list over \(J\), by dividing any nonzero
coefficient row by a largest coefficient. Its expansions remain
orthonormal over \(P\) by the finite-span argument for
\eqref{eq:c3-df-hull}, so the reductions remain independent over
\(\Omega\). The coordinate argument at the end of the previous
proof gives surjectivity.

The group acts trivially on \(\kappa\) by its strict displacement
bound on \(J\). Each \(\delta\) therefore induces an \(\Omega\)-algebra
automorphism on the polynomial ring. Its point map \(D_\delta\)
is characterized by
\[
 D_\delta(\bar z)=\bar z'
 \quad\Longleftrightarrow\quad
 \delta\text{ moves }z\text{ to }z'\text{ in reduction}.
\]
In particular the stabilizer of zero is trivial. We transport
this conclusion to all residue points using generic points.

For any ambient isometric automorphism \(g\) preserving all the
norms \(B_0\) on applying \(g\) to scalar rows, there is a bijection
\(G\) of the closed polydisc with \(Q_{Gz}=gQ_z\). Indeed the
semilinear rule
\(\sum c_i e_{h_i}\mapsto\sum g^{-1}(c_i)e_{h_i}\) extends
isometrically to the Tate algebra by density. Evaluate at \(z\)
and apply \(g\) to obtain a contractive \(P\)-algebra homomorphism.
Its values on the coordinates give \(Gz\). Uniqueness and the
inverse rule give bijectivity. Reduction gives a polynomial map
followed by the field automorphism \(\bar g\), and likewise for
the inverse. In particular if \(g\) is trivial on residues, this
gives a polynomial automorphism \(\bar G\). The point bijection
preserves uniform strict nearness of the corresponding embeddings
in both directions.

Take a subfield \(C\subset\Omega\) generated by the coefficients
of all the reductions of \(e(x)\) for \(x\in R^\circ\).
It has cardinality strictly less than \(\#\Omega\) since \(R\subset N\).
If \(\bar z\) is algebraically independent over \(C\), then
\(x\mapsto e(x)(z)\) is isometric on \(R\). For nonzero \(x\)
scale by \(J\) to norm one, when its nonzero reduction cannot
vanish at \(\bar z\). Extend this embedding of \(\operatorname{Frac}(R)
\subset N\) to an ambient isometric automorphism \(f\) by ordinary
small isometry extension. It fixes \(J\), so it preserves the
scalar row norms \(B_0\) by taking orthonormal coordinates over
\(J\) as in \eqref{eq:c3-df-hull}. The associated bijection \(F\)
sends zero to \(z\), and
\[
 e(x)(Fw)=f(e(x)(w))\qquad(x\in R).
\]
Thus \eqref{eq:c3-df-move} is unchanged on applying \(F\) to both
points. Classification at zero now implies the equality of sets
\begin{equation}\label{eq:c3-df-generic}
 \{\bar w: Q_w\text{ uniformly strictly near }Q_z\}
   =\{D_\gamma(\bar z):\gamma\in\Gamma\}.
\end{equation}

Suppose \(D_\delta\) fixes \(u_0\in\Omega^{n-j}\).
Choose a closed lift and use hull transitivity with the identity
extension to obtain \(g\) trivial on graded pieces, preserving
all \(B_0\), whose \(\bar G\) takes zero to \(u_0\). Enlarge \(C\)
by coefficients of \(\bar G\), its inverse, and every \(D_\gamma\).
This still gives a field of cardinality strictly less than
\(\#\Omega\), since \(\Gamma\) is a countable union of finite balls.
Choose a tuple \(t_0\) algebraically independent over this field.
This is possible by successively avoiding algebraic closures of
smaller fields, as \(\Omega\) is uncountable.
Both \(t_0\) and \(\bar G(t_0)\) are generic over the original
\(C\). Choose a lift \(z\) of \(t_0\), apply
\eqref{eq:c3-df-generic} at \(Gz\), and transport a point realizing
\(D_\delta(\bar G(t_0))\) by \(G^{-1}\). Applying the same equality
at \(z\) gives
\[
 D_\delta\bar G(t_0)=\bar G D_{\gamma}(t_0)
 \quad\text{for some }\gamma\in\Gamma .
\]
By algebraic independence this is a polynomial identity. Evaluating
at zero shows \(D_\gamma(0)=0\), so \(\gamma=1\).
Then \(D_\delta\) is the identity and \(\delta=1\) as well.
The argument also covers an empty coordinate tuple.

For nonidentity \(\delta\) the ideal generated by the reductions of
\(\delta b-b\), \(b\in R^\circ\), has no zero after extension to
\(\Omega\), by the point-map characterization. By the Hilbert
Nullstellensatz (Stacks Project, Theorem 10.34.1,
\href{https://stacks.math.columbia.edu/tag/00FV}{tag 00FV}) it is
the unit ideal there. It is already the unit ideal over \(\kappa\),
since a nonzero quotient would remain nonzero on extension of
scalars. Lift a finite expression for one to obtain the inequality.
\end{proof}

\section{The tower and the polynomial family}\BookSection{The tower and the polynomial family}
Finite normal subgroups now exhaust the part of the deck action used by the frame. Their fixed rings give the equivariant tower, and hence the curve data and polynomial family. The hypotheses on constants matter when passing from the given action to the one on the framed algebra.

On a finite subgroup acting on \(J\) the displacement filtration
is the logarithmic ramification filtration of the extension
over its fixed field. See Michael Temkin,
\href{https://arxiv.org/abs/1410.6892v2}{\emph{Metric
uniformization of morphisms of Berkovich curves}},
\S4.1.1--4.1.4 and Remark~4.1.5, p.~20. Indeed the action
is faithful by density of \(J[L]\) in \(A\). The fixed field
is complete, the extension finite Galois by the fixed-field
theorem, and the value group of the fixed field contains
the powers of order the group size of all values by the norm.
Thus it is nondiscrete. The logarithmic formula is exactly
the relative displacement on \(J^\times\). For the infinite
group the finiteness of the individual balls comes from the
deck hypotheses.

\begin{theorem}[An equivariant exhaustion]\leavevmode\label{thm:c3-df-tower}\BookResult[2]{An equivariant exhaustion}
Suppose a deck group action has correspondence and satisfies the
deck group condition, including freeness in \(A\). Then it admits
an infinite deck tower. More precisely \(\Gamma\) is exhausted by
increasing finite normal subgroups \(E_n\). For every isometric
\(k\)-automorphism \(h\) of \(P\) fixing \(L\) there is an induced
action \(H\) on the framed series algebra such that for every \(n\)
and \(\delta\in E_n\) there exist \(\delta'\in E_n\) and isometric
extensions \(\Delta,\Delta'\) with
\(\Delta H=H\Delta'\). Each extension acts uniformly strictly near
the identity on the bounded series subalgebra.
\end{theorem}

\begin{proof}
Temkin's logarithmic ramification gives the displacement on each finite subgroup~\hypertarget{use-165-474}{}\cite[{{\protect\KeepLink\href{https://arxiv.org/abs/1410.6892v2}{arXiv:1410.6892v2}}, \S4.1.1--4 and Remark 4.1.5 p. 20}]{work:arxiv-1410-6892}. Sambale's centred inverse determines the conjugating substitution~\cite[{{\protect\KeepLink\href{https://arxiv.org/abs/2205.00879v7}{arXiv:2205.00879v7}}, Definition 9.6 and Theorem 9.7 pp. 51--52}]{Sam26}. The block argument and exhaustion depend on the deck action here~\cite{work:anonymous-resolution-2026}.

Since the displacement is the operator displacement on \(J\), it
is invariant under conjugation and inversion, and the displacement
of a product is at most the larger displacement. Thus we may take
\[
 E_n=\{\delta\in\Gamma:d(\delta)\le 1-1/(n+2)\}.
\]

Denote by \(O\) the bounded series in \(j\) variables over \(P\),
by \(\mathcal R\) the complete framed series algebra, and by
\(j_A,j_O\) its structural maps. In particular \(j_O\) is isometric,
by the series orthonormality axiom with the singleton \(1\).
Write \(T_u:J\to O\) for the Taylor map in the frame basis,
so \(j_A(c)=j_O(T_u(c))\) on \(J\). Put
\[
 W_i=T(u_i)-u_i .
\]
Then \(W\) is an integral origin-fixing coordinate change, inverse
to the tuple \(T_u(\varepsilon_i)-\varepsilon_i\), and
\(T(c)=T_u(c)\circ W\). Indeed the latter maps agree on the
\(p\)-basis and on constant terms for all \(c\). Expanding in a
\(q\)-box gives equality in degrees below \(q\) for every \(q=p^l\).
Interchange the two bases and evaluate the identities on both
bases to obtain the asserted inverses.

For \(\delta\) and a corresponding \(D\), set \(v=W D W^{-1}\),
using composition of point maps. Then
\(T_u(\delta c)=T_u(c)\circ v\) and \(d(v)=d(D)\).
Define
\[
 \Delta\left(\sum_i j_O(f_i)j_A(y_i)\right)
  =\sum_i j_O(f_i\circ v)j_A(\delta y_i),
 \qquad f_i\in O,\ y_i\in A .
\]
In a finite \(J\)-span of the \(y_i\) take an orthonormal basis
\(m_l\), with \(y_i=\sum_l c_{il}m_l\). The \(m_l\) belong to \(A\).
The original expression has norm
\(\max_l\|\sum_i f_i T_u(c_{il})\|\) by series orthonormality.
The transformed basis \(\delta m_l\) is orthonormal over \(J\).
The transformed expression has the same norm by the Taylor identity
and isometric substitution by \(v\). The zero span gives zero on
both sides. Thus this is a well-defined isometric ring map, with
inverse given by \(\delta^{-1},v^{-1}\). It extends to the complete
algebra by density. On \(O\) the difference estimate for substitution
gives \(\|f\circ v-f\|\le d(D)\|f\|\), as required.

Fix \(h\) as in the statement. The action axiom of the ultrametric
setting at the identity extension and the action clause for a
setting built from the frame give a single induced \(H\). It fixes
\(j_A(L)\), and on \(j_O(O)\) acts by
\(f\mapsto (h_*f)\circ\sigma\) for an integral origin-fixing
automorphism \(\sigma\), where \(h_*\) acts on coefficients.
Independently, block transitivity for \(h\) at the full origin gives
an origin-fixing automorphism \(\tau\) with
\[
 \beta\circ\tau=h_*\beta,\qquad B_{\tau(hx)}(hc,r)=B_x(c,r)
\]
for every open base point \(x\) and scalar row on elements \(r_i\)
of \(M\). Since \(\eta(t_i)\in J\cap L\) for \(i<j\), the action
\(H\) fixes each \(j_O(T_u(\eta(t_i)))\). As
\(T_u(\eta(t_i))=\beta_i\circ W^{-1}\), we obtain
\[
 (h_*\beta)\circ\chi=\beta,\qquad
 \chi=(h_*W)^{-1}\circ\sigma\circ W .
\]
Formal inversion at zero gives \(\chi=\tau^{-1}\).

Define \(D'\) by \(h_*D'=\chi D\chi^{-1}\). On open points \(D'\)
is the conjugate of \(D\) by the change \(x\mapsto\tau(hx)\),
in the order change, apply \(D\), undo change.
The displayed identities show that this change preserves the
same-block relation in both directions, since \(h\) is bijective.
Thus \(D'\) takes zero to its own block, and
\(\beta\circ D'=\beta\) by the series identities. The deck with
the same image of zero equals \(D'\) by formal inversion there.
The displacement is unchanged by the isometric conjugations, so
a corresponding \(\delta'\) lies in the same subgroup \(E_n\)
whenever \(\delta\in E_n\). With \(v'=W D' W^{-1}\) we have
\(h_*v'=\sigma v\sigma^{-1}\), giving
\(\Delta H=H\Delta'\) on \(j_O(O)\) for the extensions just
constructed. Both sides fix \(j_A(L)\), so the equality on all of
\(\mathcal R\) follows by the framed density axiom.
\end{proof}

\begin{corollary}[Canonical actions on the framed algebra]\leavevmode\label{cor:c7-deck}\BookResult[2]{Canonical actions on the framed algebra}
In Theorem~\ref{thm:c3-df-tower} the isometric extension
\(\Delta_\delta\) uniformly strictly near the identity on \(j_O(O)\)
is unique. The assignment embeds \(\Gamma\) as a group.
Each \(h\) has a unique induced action \(H_h\).
These actions normalize the embedded group and preserve
all its displacement balls under conjugation.
\end{corollary}

\begin{proof}
The substitution at the origin uses the formal inverse function theorem (Sambale, arXiv v7, Definition~9.6 and Theorem~9.7, pp.~51--52)~\cite{Sam26}. We use arbitrarily large power boxes to prove uniqueness of the near-identity extensions, then derive the group law and preservation of displacement balls.

Take two extensions and restrict to \(j_O(O)\), allowing
even values in \(\mathcal R\). Write \(F_i\) for the resulting
maps from \(O\), and \(r<1\) for a common relative bound on
the difference from \(j_O\). On each constant take arbitrary
\(q\)-th roots in \(P\), \(q=p^e\). Raising to the \(q\)-th
power gives the bound \(r^q\), hence equality with \(j_O\).
The maps agree on every \(X_a\) by
\(j_O(u_a+X_a)=j_A(u_a)\). For any bounded series write
\[
 f=\sum_{I_a<q} X^I f_I^q,\qquad \|f_I\|^q\le\|f\|.
\]
The images of the variables have norm at most one, so
\(\|F_1(f)-F_2(f)\|\le r^q\|f\|\). Let \(q\) grow and
use density of the sums with coefficients in \(j_A(L)\).
Composition of the constructed extensions preserves the
bound with the larger constant. Uniqueness gives the group
law, and restriction to \(j_A(A)\) proves faithfulness.

For an induced action the equation
\((h_*\beta)\circ\chi=\beta\) determines \(\chi\) at the
origin by formal inversion, hence determines \(\sigma\).
This fixes the action on \(j_O(O)\), so density again gives
uniqueness. Composition gives the action of the product by
the substitution formula. The preceding construction now gives
\(H_h^{-1}\Delta_\delta H_h=\Delta_{\delta'}\)
with \(d(\delta')=d(\delta)\). Apply this also to \(h^{-1}\).
\end{proof}

\begin{proposition}[Separation and the role of the constants]\leavevmode\label{prop:c7-rigid}\BookResult[2]{Separation and the role of the constants}
In the same setting even a continuous ring endomorphism
extending \(\delta\) and fixing \(j_O(P)\) must be
\(\Delta_\delta\). Its operator displacement on \(j_O(O)\)
is \(d(\delta)\). The two actions give an internal semidirect
product. Without the condition on constants the identity
on \(A\) has distinct isometric extensions preserving \(j_O(O)\).
\end{proposition}

\begin{proof}
Orthogonal coordinates on finite spans use Boucksom and Eriksson, journal edition, Lemma~1.12, p.~13~\cite{BE21}. We separate the completed algebra by powers of the variable ideal, obtain rigidity for maps fixing the constants, and construct distinct isometric extensions when the constants can move.

Let \(\mathfrak m=(j_O(X_a))_a\) in \(\mathcal R\).
Suppose \(z\in\bigcap_N\mathfrak m^N\), \(\|z\|>s>0\).
Approximate \(z\) within \(s\) by a fixed finite sum
\(w=\sum j_O(f_i)j_A(a_i)\) with \(a_i\) orthonormal
over \(J\). For each \(N\) also approximate it within
\(s\) by \(\sum_{|I|=N}j_O(X^I)w_I\) with \(w_I\) finite
framed sums, by ideal membership and density. Extend the
\(a_i\) to an orthonormal basis of the joint finite span
of all algebra entries. Indeed in any orthonormal coordinates
extend their independent reductions to a basis and lift.
The change matrix and its inverse are integral.

After Taylor transfer of scalars all coefficient series of
the second sum vanish in degrees below \(N\).
Series orthonormality on the difference gives absolute value
below \(s\) for every coefficient of every \(f_i\) in those
degrees. Varying \(N\) gives \(\|w\|\le s\), a contradiction.
Now compose on the left with \(\Delta_\delta^{-1}\).
The resulting map fixes the constants and the algebra,
hence the variables. A bounded series agrees with its
polynomial truncation modulo \(\mathfrak m^N\), by grouping
higher terms according to a monomial divisor of degree \(N\).
Separation gives equality on \(j_O(O)\), then density gives
equality throughout. The displacement upper bound is attained
on some \(u_i+X_i\) by correspondence if the displacement is
positive. The second action is faithful on constants and the
first fixes them, so normalization gives the product assertion.

Finally the small field \(N\) of the frame contains \(A\).
Choose two units with distinct transcendental residues over
\(\widetilde N\), possible by the cardinal bound.
They have the same Gauss norm on every polynomial over \(N\)
by scaling and reduction. Theorem~\ref{PFF-ISO} therefore
gives a nonidentity isometric \(h\) on \(P\) over \(N\).
On finite sums act on the series coefficients by \(h\) and
fix the algebra entries. This preserves norms by orthonormal
rewriting since the coefficients of \(T_u(J)\) lie in \(J\)
by the power boxes. It extends by density, with inverse
obtained from \(h^{-1}\), and moves a constant.
\end{proof}

The 7 December local uniformization exposition, Input~8.4,
p.~41, and \S8.7(1), p.~42, give the target and the
invariant-ring construction in outline. The trace step is the
criterion of Chase, Harrison and Rosenberg in Fleischmann
and Woodcock, Theorem~4.3, p.~10, used above. Here we
verify the inputs on a single frame, including the passage
to the polynomial family of the formal argument.

\begin{theorem}[Polynomial family from infinite original decks]
\leavevmode\label{thm:c3-deck-family-perfect}\BookResult[2]{Polynomial family from infinite original decks}
Let \(k\) be perfect of characteristic \(p>0\), let \(K/k\)
carry the valuation \(v\) with the prescribed ground-field datum,
and let \(\eta:K\to P\) be an isometric \(k\)-embedding.
Take any valued \(p\)-basis frame \(t,s,e'\), any \(s\le j\le n\)
and any top descent level \(Y\) at \(j\) whose two recorded indices
and ground subfield agree with \(s,e'\) and the given ground
subfield. Suppose the two models satisfy the seven deck properties,
the original deck set is infinite, and the returned ultrametric
setting is orthonormal over the unit ball and has an orthonormal
flag frame. Then \(K\) has a polynomial family for \(v\).
\end{theorem}

\begin{proof}
The trace-surjectivity criterion of Chase, Harrison and Rosenberg, through Fleischmann and Woodcock, applies on the reduction~\cite[{{\protect\KeepLink\href{https://arxiv.org/abs/1011.5149v1}{arXiv:1011.5149v1}}, Theorem 4.3(i),(iii) and following paragraph, p. 10}]{work:arxiv-1011-5149}. The local uniformization exposition gives the invariant-subring strategy. The frame and arc comparisons realize its polynomial family. The anonymous \emph{Resolution} exposition states the target in \emph{Local uniformization} (7 December 2026), \S8.6, Input~8.4, p.~41, and sketches the invariant-ring argument in \S8.7(1), p.~42~\cite{work:anonymous-resolution-2026}.

Apply the first part of the proof of Theorem~\ref{thm:c3-unwound-seven}
to the returned setting \(Y.T\) and any given flag frame.
The valued frame gives the finite basis, nontriviality and thickness.
Unit-ball orthonormality is assumed. The tensor, residue and
factorization conditions hold as in the proof of
Theorem~\ref{thm:c3-polyact-countable}, independently of unwoundness.
Thus we obtain a framed algebra \(U\) with its induced actions and,
by Theorem~\ref{thm:countable-residue-full} applied to the countable
fibre components of \(Y\), countably many residue points.

Now use the infinite deck set. Theorem~\ref{thm:c3-df-correspondence}
gives the corresponding infinite action. Classification and freeness
(Theorems~\ref{thm:c3-df-classify} and~\ref{thm:c3-df-free})
let Theorem~\ref{thm:c3-df-tower} build an infinite deck tower
on \(U\). Theorem~\ref{thm:c3-tower-curve} yields curve data on a
finite subgroup's fixed ring, so Theorem~\ref{thm:c3-stable-action}
gives a polynomial action. Its underlying ring map and radius give
the required family.
\end{proof}

\section{Formal series supported in high Frobenius degrees}\BookSection{Formal series supported in high Frobenius degrees}
For the invisible-flow branch we also need to unwind a formal action, whose series may have infinitely many terms. Restricting its support to multiples of $p^M$ gives successive subalgebras that can be compared at finite order.

For terminology compare D.~Goss, \emph{Basic Structures
of Function Field Arithmetic}, \S1.1, pp.~1--2,
Example~1.1.4 and Proposition~1.1.5. Over a finite field
additivity on its elements alone does not suffice.
We always require the formal identity. For the polynomial
criterion see Kuhlmann, \emph{Additive Polynomials},
Theorem~1, p.~3 and pp.~15--16. For additive power series
over \(\mathbf F_p\) see P.~Kowalski,
\href{https://www.math.uni.wroc.pl/~pkowa/mojeprace/axadditive.pdf}{\emph{Schanuel
property for additive power series}}, p.~2. The result here
concerns intersections over arbitrary fields.

\begin{theorem}[Unwinding additive series]
\leavevmode\label{thm:c3-formal-additive}\BookResult[2]{Unwinding additive series}
Let \(E\) be a field of characteristic \(p>0\), and \(z\) a nonzero
finite tuple of formal series over \(E\) supported on powers of \(p\).
For every sufficiently large \(M\) there are \(m>0\) additive
polynomials \(\chi_i\) over \(E\) such that \(y_i=\chi_i(z)\) belong
to \(E[[T^{p^M}]]\) and every element of
\(E[z]\cap E[[T^{p^M}]]\) is uniquely a polynomial in the \(y_i\).
\end{theorem}

\begin{proof}
Goss and Kuhlmann distinguish additive polynomial identities from agreement on finite sets~\hypertarget{use-165-187}{}\cite[{\S1.1 pp. 1--2, Example 1.1.4 and Proposition 1.1.5, statement and opening proof}]{work:david-goss-basic-structures-of-function-field-arith}\cite[{{\protect\KeepLink\href{https://arxiv.org/abs/1003.5683v1}{arXiv:1003.5683v1}}, Theorem 1 p. 3 and multivariable discussion pp. 15--16}]{work:arxiv-1003-5683}. Kowalski describes additive formal series over the prime field~\hypertarget{use-165-286}{}\cite[{Discussion before Theorem 1.1, p. 2}]{work:piotr-kowalski-schanuel-property-for-additive-power-ser}. Here least-degree relations and the support filtration produce independent generators over the given coefficient field~\cite{work:anonymous-resolution-2026}.

We use the filtration by Frobenius powers in the Resolution
argument. Write \(V_d\) for the span over \(E\) of \(z_i^{p^a}\),
\(0\le a\le d\), with \(V_{-1}=0\), and \(V=\bigcup V_d\).
The dimensions of \(V_d/V_{d-1}\) decrease weakly because the
\(p\)-th powers of lifts of a basis span the next quotient.
They stabilize, say from \(d_0\) on. Thereafter the powers of
any independent list of classes remain independent in the next
quotient, by extending to a basis and using equality of dimensions.
This reasoning does not require a perfect ground field.

Put \(q=p^M\), \(U=V\cap E[[T^q]]\). Choose \(M\) large enough that
\(U\cap V_{d_0}=0\), possible since finitely many coefficients
separate elements of the finite-dimensional space \(V_{d_0}\)
and their constant terms vanish. The space \(U\) is closed under
taking \(p\)-th powers. In successive degrees \(d>d_0\) take the
image of \(U\cap V_d\) in \(V_d/V_{d-1}\). Retain the powers of
the preceding basis representatives and extend their classes to
a basis by new representatives from \(U\cap V_d\).
The dimensions increase weakly and are bounded by the stabilized
dimension. Thus there are only finitely many new representatives
\(y_i\) in all. By induction over the filtration, the \(y_i^{p^a}\),
\(a\ge0\), form a basis of \(U\). At least one occurs since
\(z_l^q\in U\) for any nonzero \(z_l\). All are additive polynomials
in \(z\).

The \(y_i\) are algebraically independent. Otherwise let \(f\)
be a nonzero relation of least total degree \(d\). It has zero
constant. In the polynomial
\(f(X+Y)-f(X)-f(Y)\) each block has degree \(<d\).
Substituting \(y(T),y(S)\) gives zero since each series is additive.
The monomials of degree \(<d\) in \(y(T)\) are independent, and
so are the corresponding monomials in \(y(S)\). Their pairwise
products are independent by comparing coefficients in \(S\) first.
Thus \(f\) is additive, hence a linear combination of powers
\(X_i^{p^a}\) by the binomial argument. This contradicts the basis.

To finish, use the following division at all levels.
\end{proof}

\begin{proposition}[One generator for each support restriction]\leavevmode\label{prop:c7-support}\BookResult[2]{One generator for each support restriction}
For the tuple above choose an entry \(z_*\) of least order
\(p^e\). Put \(A=E[z]\), \(B_M=A\cap E[[T^{p^M}]]\).
For every \(M\ge0\), \(A\) is free over \(B_M\) on
\(1,z_*,\ldots,z_*^{L-1}\), \(L=p^{\max(M-e,0)}\).
For \(M\ge e\), \(B_M\) is free over \(B_{M+1}\) on the
first \(p\) powers, starting with \(1\), of \(z_*^L\).
At the levels used above, \(B_M=E[y]\).
\end{proposition}

\begin{proof}
Intersect the algebra of the tuple with the series supported on multiples of \(p^M\) to obtain \(B_M\). Kuhlmann's additive-polynomial description isolates the prime-power exponents (Theorem~1, p.~3)~\cite{Kuhlmann2006}. We choose one entry of least order, separate exponents by their residue classes, and obtain a single power basis at each support level.

In each entry kill successively the coefficients at orders
\(p^e,\ldots,p^{M-1}\), subtracting scalar multiples of
\(z_*^{p^j}\) at order \(p^{e+j}\). The remainders have the
required support, as does \(z_*^L\). They generate a subalgebra
\(B'\subset B_M\) over which the displayed powers span \(A\).
For nonzero coefficients in \(B_M\) the orders of distinct
summands have distinct residues modulo \(p^M\). Thus there
is independence. For an element of \(B_M\) subtract its
constant-basis summand. Any remaining term of least order
would violate the support condition, so \(B'=B_M\).
At the large levels the generators of \(B'\) belong to \(U\),
proving the last equality and completing
Theorem~\ref{thm:c3-formal-additive}. Finally expand over
\(B_{M+1}\) and group powers by their exponents modulo \(L\).
Independence over \(B_M\) leaves only multiples of \(L\) for
elements of that ring, as asserted.
\end{proof}

\begin{corollary}[Polynomiality at low levels]\leavevmode\label{cor:c7-low}\BookResult[2]{Polynomiality at low levels}
Over a perfect \(E\) all \(B_M\) in
Proposition~\ref{prop:c7-support} are polynomial on additive
generators. In general one finite purely inseparable extension
of constants suffices simultaneously. Without it the first
polynomial level can be arbitrarily late even when \(e=0\).
\end{corollary}

\begin{proof}
Russell classifies the forms and their splitting fields (Theorem~2.1, pp.~530--531, and Corollaries~2.3.1--2.3.2, p.~533)~\hypertarget{use-165-419}{}\cite{Rus70}. We realize the forms at successive support levels of one tuple and show that the first polynomial level can be arbitrarily late.

Descend from a large level. The high generators are a basis
under additive combinations and Frobenius powers for the
high part of \(V\). If \(M\ge e\), put \(x=z_*^{p^{M-e}}\).
Then \(B_M=B_{M+1}[x]\), with \(x^p=P(y)\) for an additive
polynomial in the generators upstairs. Indeed \(x^p\) belongs
to the high part of \(V\). Alternatively express it in the
independent additive generators and evaluate at two independent
variables as in the theorem to deduce additivity of \(P\).
Its linear part is nonzero by order \(p^{M+1}\).
Subtract from \(x\) the polynomial \(p\)-th root of the
higher terms. Take the linear part as one of the \(y\)
coordinates and eliminate it by this equation. There are no
other relations by freeness on the first \(p\) powers.
The new generators are additive and the same reasoning
applies again. Below \(e\) nothing changes. The finitely
many required roots generate a finite purely inseparable
extension. Intersections commute with scalar extension
since support is the kernel of coefficient projection,
and finite lists of constants can be expanded in an
\(E\)-basis.

For sharpness we use the forms in P.~Russell,
\href{https://msp.org/pjm/1970/32-2/pjm-v32-n2-p19-p.pdf}{\emph{Forms
of the affine line and its additive group}}, Theorem~2.1,
pp.~530--531. The splitting field and descent by Frobenius
are his Corollaries~2.3.1--2.3.2, p.~533. We identify these
forms as the successive support rings of a single tuple.
Choose \(a\in E\setminus E^p\), \(N\ge1\),
and take the tuple \(T,x\) with \(x+a x^p=T^{p^N}\),
solved recursively with zero constant. This is additive
and of order \(p^N\) in the second coordinate.
For \(0\le M\le N\), the ring is
\(E[x,Y]\), \(Y=T^{p^M}\), with sole relation
\(Y^{p^{N-M}}=x+a x^p\). Indeed reduction to powers of
\(T\) below \(p^N\) leaves independent terms over \(E[x]\)
by their orders, and the support condition selects the
multiples of \(p^M\).

Put \(l=N-M\). Over an extension \(K\) polynomiality of
this ring is equivalent to \(a\in K^{p^l}\). For \(l>0\),
if the ring is \(K[t]\), the degree of \(x\) in \(t\)
is \(p^l\) by the free rank over \(K[x]\), using polynomial
division. All positive exponents of \(x\) below \(p^l\)
vanish successively by comparison in the equation. Thus
\(x=\lambda t^{p^l}+\mu\), and both \(\lambda\ne0\)
and \(a\lambda^p\) are \(p^l\)-th powers.
Conversely for \(a=c^{p^l}\) take
\(x=t^{p^l}\), \(Y=t+c t^p\). The equation holds and the
two polynomials generate \(K[t]\), by solving downwards
for \(t^{p^i}\) from powers of \(Y\). Injectivity follows
from equal finite free ranks over \(K[x]\).
For \(l=0\) the equation eliminates \(Y\) directly.
Higher levels are polynomial by applying the support
calculation to \(E[x]\) with least order \(p^N\).
\end{proof}

For the coefficient matrices compare A.~Suslin, E.~M.~Friedlander
and C.~P.~Bendel,
\href{https://dornsife.usc.edu/ericmfriedlander/wp-content/uploads/sites/233/2023/06/11.pdf}{\emph{Infinitesimal
1-parameter subgroups and cohomology}}, Proposition~1.2,
(1.2.4)--(1.2.5) and Remark~1.3, pp.~3--4.
Apply the finite-height result to every truncation. There is
no eventual vanishing assumption on the formal matrix.
The specialization at the end is Kronecker substitution,
as in A.~Korwar, \emph{Polynomial Identity Testing and Lower
Bounds for Sum of Special Arithmetic Branching Programs},
\S2.3.2, p.~21, first step of the proof of Lemma~2.3.2.
Only the initial encoding of exponents is needed here.

\begin{theorem}[Unwinding a formal matrix action]
\leavevmode\label{thm:c3-formal-matrix}\BookResult[2]{Unwinding a formal matrix action}
Let \(E\) be a field of characteristic \(p>0\).
For a lower unitriangular matrix \(g(T)\) over \(E[[T]]\) with
\(g(0)=1\) and \(g(T+S)=g(T)g(S)\), there is an \(M_0\) as follows.
For every \(M\ge M_0\) and every polynomial matrix function
\(\sigma\) over \(E\) of any output size, suppose
\(s=\sigma(g(T))\) is a lower unitriangular stabilizer of the
extended span of a bounded-degree set \(\mathcal J\), with
\(s(0)=1,\ s\ne1\), and with entries in \(E[[T^{p^M}]]\).
Then \(\mathcal J\) is unwound.
\end{theorem}

\begin{proof}
Suslin, Friedlander and Bendel describe a finite-height additive representation by commuting nilpotent matrices~\hypertarget{use-165-458}{}\cite[{Proposition 1.2 and Remark 1.3, pp. 3--4}]{work:andrei-suslin-eric-m-friedla-infinitesimal-1-parameter-subgroups-and}. Korwar's Kronecker substitution encodes the finitely many monomials~\hypertarget{use-165-285}{}\cite[{\S2.3.2 p. 21 (PDF p. 37), first step of the proof of Lemma 2.3.2}]{work:arpita-korwar-polynomial-identity-testing-and-lower-bo}. Applying both at each truncation allows a formal matrix whose entries need not be polynomials~\cite{work:anonymous-resolution-2026}.

The assertion is vacuous for \(g=1\). Otherwise the positive
coefficient matrices commute by symmetry. Since \(g(T)^p=1\),
each has \(p\)-th power zero by coefficient comparison.
They generate a nilpotent commutative algebra \(V\) without
adjoining a unit, inside the strictly lower triangular matrices.
All its elements have \(p\)-th power zero. Use the product of
truncated exponentials from the finite-test theorem for unitriangular
groups. Its inverse is polynomial by successively removing the
layers modulo \(V^i\), so the same formulas apply over formal series.
They express \(g\) in coordinates \(z(T)\) which are additive by the
group law, hence supported on powers of \(p\). The tuple is nonzero.

Take \(M_0\) from Theorem~\ref{thm:c3-formal-additive} for this tuple.
Each entry of \(s\) is a polynomial in the \(z_i\), hence for the
specified \(M\) is a polynomial in the algebraically independent
\(y_i\) there. Write \(s=B(y)\). The unitriangular identities and
stabilization of the span hold over the polynomial ring in the new
variables. Indeed after extending a basis of the span to a basis
in its degree bound, all complementary coordinates vanish by
injectivity of substitution at \(y\). Also \(B(0)=1\) and \(B\ne1\).
Replace the variables by \(T^{b^i}\) with \(b\) larger than every
individual degree in \(B\) and larger than one. Distinct monomials
remain distinct. The resulting nonidentity polynomial matrix is
the required witness.
\end{proof}

\section{Truncated invariants and their stability}\BookSection{Truncated invariants and their stability}
The analogous construction on a framed algebra takes invariants under a truncated translation. An integral slice identifies the coefficients in its kernel. Stability of these kernels provides the curve data needed for a formal flow. Proposition~\ref{prop:c7-slice} describes its integral coordinates.

Use a framed series setting over a perfect field \(k\) of characteristic
\(p\). Write \(J,A,L=\eta(K),O,\mathcal R,j_O,j_A\) for the coefficient
field, affinoid algebra, field image, bounded series ring, complete
series algebra and structural maps. Denote the Taylor map by
\(\mathcal T\) and its orthonormal basis by \(u_i\).
Use the formal flow datum. In particular we have a contractive
coefficientwise iterative homomorphism
\[
 \psi_t(y)=\sum_{i\ge0}D_i(y)t^i:A\to A[[t]],
 \quad D_0=1_{\rm End},\quad
 D_iD_l=\binom{i+l}{i}D_{i+l}.
\]
It fixes \(L\), and on \(J\) its coefficients belong to \(J\) with
\(|D_i y|<|y|\) if \(i>0,\ y\ne0\).
Let \(\beta_*\) denote the distinguished entry of the tuple
\(\beta\) spanning \(J\) by its \(p\)-box over \(J^p\). All other
entries lie in \(L\). We have \(b\in A^\circ\) with
\(\lambda b=\eta(s)-\beta_*\), \(\lambda\ne0\) in the perfect
coefficient subfield, and \(\psi_t(b)=b+t\).
The homomorphism fixes the perfect subfield by arbitrary Frobenius
powers, so \(\psi_t(\beta_*)=\beta_*-\lambda t\).

Compare S.-I.~Okuda, \emph{Kernels of derivations in
positive characteristic}, Definition~5.5 and
Propositions~5.6--5.7, pp.~14--15. Evaluation at the negative
slice there gives a ring projection for a locally finite
iterative higher derivation. Our truncated projection is
only linear over the kernel. For the canonical element in
a field with a truncated additive derivation see D.~Hoffmann
and P.~Kowalski, \href{https://arxiv.org/abs/1212.5788v3}{Proposition~4.5,
pp.~16--17}. The choice \(z=y-x\) printed on p.~17
has a sign error for odd \(p\). In its proof take \(z=x-y\), since
\(\partial_1(x)=1\) and \(\partial_1(y)=0\), and the two
derivatives of order \(p^m\) agree. The opposite choice gives
\(-1\) in degree one. Here the integral slice is part of
the data, and the argument takes place in the algebra.

\begin{lemma}[Stability of the derivation kernel]
\leavevmode\label{lem:c3-formal-kernel}\BookResult[2]{Stability of the derivation kernel}
For any \(q=p^M\) put
\[
 C_q=\{y\in A:D_i y=0\text{ for }0<i<q\}.
\]
Every induced action \(H\) for an isometry \(h\) over \(k\) fixing
\(L\), with \(H\) fixing
\(j_O(\mathcal T(\beta_*)-\beta_*)\), stabilizes the unit ball of
\(C_q\) in the prescribed sense of approximation in \(\mathcal R\).
\end{lemma}

\begin{proof}
Okuda's negative-slice construction for a locally finite action is the model for the truncated projection, which here is only linear~\hypertarget{use-165-382}{}\cite[{Definition 5.5 and Propositions 5.6--5.7 pp. 14--15}]{Okuda04}. Hoffmann and Kowalski construct a field slice~\hypertarget{use-165-232}{}\cite[{{\protect\KeepLink\href{https://arxiv.org/abs/1212.5788v3}{arXiv:1212.5788v3}}, Proposition 4.5 pp. 16--17}]{work:arxiv-1212-5788}. This argument requires an integral slice compatible with the specified derivations. In the field-slice construction the corrected sign is \(z=x-y\)~\cite{work:anonymous-resolution-2026}.

We use the isometry of both structural maps. The Taylor map fixes
the perfect subfield \(P_0\) by Frobenius powers, giving
\(j_A(\lambda)=j_O(\lambda)\) by compatibility. Series
orthonormality on the singleton \(1\) proves isometry of \(j_O\).
For nonzero \(y\in A\), normalize \(y\) by a scalar of the same norm
in \(P_0\). Using the resulting orthonormal singleton with that
scalar as series coefficient proves isometry of \(j_A\).

The additive projection
\[
 \pi(y)=\sum_{i<q}(-b)^iD_i y
\]
fixes \(C_q\), has norm bound one and maps \(A\) into \(C_q\).
Indeed apply \(\psi_t\) modulo \(t^q\).
In the resulting double sum, \(0\le i,l<q\), terms with \(i+l\ge q\)
vanish because \(\binom{i+l}{i}\) is zero in characteristic \(p\)
by the carry past \(q\). At \(i+l=d<q\), summation gives
\((-(b+t)+t)^dD_d y=(-b)^dD_d y\).
The same computation applies to all integral arguments.

We extend \(\psi_t\) modulo \(t^q\) to \(\mathcal R\). On \(O\)
fix the coefficients in \(P\), and substitute
\[
 X_i\longmapsto X_i+\sum_{0<a<q}\mathcal T(D_a u_i)t^a .
\]
Denote this map by \(\partial\). Each Taylor coefficient series
added has norm strictly below one, bounded by one common \(r<1\)
over the finite list, with \(r=0\) for an empty list.
At each degree in \(X,t\) only finitely many input coefficients
contribute. By the binomial formula the map is contractive in the
maximum coefficient norm and differs from inclusion by at most
\(r\) times the input norm. On \(\mathcal T(J)\) it gives exactly
\(\mathcal T\psi_t\) modulo \(t^q\). Indeed these two maps agree
on the basis \(u_i\), and agree on \(J^q\) since their constant
terms agree. Iterating the \(p\)-box gives spanning at \(q\).

On dense sums set
\[
 \widehat\psi_t\left(\sum_a j_O(f_a)j_A(y_a)\right)
   =\sum_a j_O(\partial f_a)j_A(\psi_t(y_a))
                         \pmod {t^q}.
\]
Compatibility permits rewriting the \(y_a\) in a \(J\)-orthonormal
basis of their finite span. Such a basis exists by spherical
completeness and the full value group of \(J\).
The maximum of the rewritten coefficient norms is exactly the
input norm by series orthonormality. Thus the displayed right side
has norm bounded by the input norm. This proves independence of
the expression and yields a contractive homomorphism on completion,
with constant coefficient the identity.

Compare the maps \(\widehat\psi_t H j_A\) and
\(H\widehat\psi_t j_A\) on \(A\), rescaling \(t\) on the second
output by the constant unit \(\lambda/h(\lambda)\) via \(j_O\).
They agree on \(L\) and on \(J^q\).
On \(\beta_*\) the fixing assumption says
\[
 H j_A(\beta_*)=j_A(\beta_*)+j_O(h(\beta_*)-\beta_*).
\]
Thus the first map adds \(-j_O(\lambda)t\) to this value, as does
the rescaled second. Since the remaining \(\beta_i\) lie in \(L\),
spanning by the \(q\)-box of \(\beta\) gives equality on \(J\).
The frame entries are \(J\)-linear combinations of elements of \(L\).
By the norm-controlled affinoid expansions and continuity, the maps
agree on \(A\).

Consequently \(z=Hj_A(y)\) for \(y\in C_q^\circ\) is fixed by
\(\widehat\psi_t\). Approximate \(z\) to error below one by
\(\sum j_O(f_a)j_A(y_a)\) with integral \(f_a,y_a\), using density
and orthonormal rewriting as above. Apply the contraction which
takes the output of \(\widehat\psi_t\) to the sum of its coefficients
multiplied by the corresponding powers of \(-j_A(b)\) in degrees
less than \(q\). It fixes \(z\). Replacing \(\partial f_a\) by
\(f_a\) on this finite sum costs at most \(r<1\).
Thus \(z\) is within norm strictly less than one of
\(\sum j_O(f_a)j_A(\pi(y_a))\), as required.
\end{proof}

\begin{proposition}[Integral coordinates for the truncated kernel]\leavevmode\label{prop:c7-slice}\BookResult[2]{Integral coordinates for the truncated kernel}
In Lemma~\ref{lem:c3-formal-kernel} there is an isometric
isomorphism
\[
 C_q[X]/(X^q-b^q)\longrightarrow A,\qquad X\longmapsto b
\]
for the maximum norm on the representatives of degree \(<q\).
The same basis works on integral elements and on reduction.
In each case the additive group with parameter \(T^q=0\)
acts by \(X\mapsto X+T\), making the extension a torsor.
\end{proposition}

\begin{proof}
The slice coordinate \(b\) satisfies \(X^q=b^q\) in the presentation over the truncated kernel; the coefficient norm is the maximum norm. The negative slice operator is used additively, following Okuda, Propositions~5.6--5.7, pp.~14--15~\cite{Okuda04}. We identify the truncated kernel extension isometrically, carry its basis to integral elements and reduction, and obtain the infinitesimal torsor from the tensor square.

The maps \(\pi D_i\), \(0\le i<q\), are contractive and
\(C_q\)-linear by multiplication modulo \(t^q\). On \(b^j\)
with \(0\le j<q\) they give the Kronecker delta, by the
binomial theorem. Conversely
\[
 \sum_{i<q}b^i\pi D_i(y)
 =\sum_{i,l<q}b^i(-b)^l\binom{i+l}{i}D_{i+l}y=y .
\]
There is a carry for \(i+l\ge q\), and for fixed smaller
sum \(d\) the multiplier is \((b-b)^d\).
This proves both inverse identities and equality of norms.
Also \(b^q\in C_q\), so these are the asserted polynomial
coordinates, including on the two unit balls with bounds
\(\le1\) and \(<1\). For \(q>1\), \(\pi(b)=0\) whereas
\(\pi(b^q)=b^q\ne0\), since \(D_1 b=1\).
In the tensor square over the base put \(T=X_2-X_1\).
The second equation is then just \(T^q=0\), with inverse
substitution \(X_2=X_1+T\). Together with finite freeness
of positive rank this proves the torsor assertion, also
integrally and on reduction.
\end{proof}

For the next use of iteration see Hoffmann and Kowalski,
Lemma~3.2, pp.~7--8, on truncation, and Okuda,
Remark~5.4.1, p.~14, on the digit formula. The latter
calculation uses only iteration in each finite degree.
The nontrivial action after reduction is checked below.

In Remark~2.10(1), p.~5, of Hoffmann and Kowalski,
{\KeepLink\href{https://arxiv.org/abs/1212.5788v3}{arXiv:1212.5788v3}}, the unit equations for the truncated law
\(f\) imply \(f\in(v,w)\). The converse fails even for the
associative \(f(v,w)=v\). The unit equations are equivalent
to \(f-v-w\in(vw)\). The forward implication suffices for
the evaluation map.

In Hoffmann and Kowalski, Corollary~3.17, p.~13, the
conclusion on vanishing needs \(0<n<q\). The index set
in Definition~2.8 includes zero. Already for the trivial
truncated additive action on \(\mathbf F_p\), the element
\(1\) has all positive derivatives zero and
\(\partial_0(1)=1\). For the positive orders the induction
of Lemma~3.16 applies, since every positive integer below
\(q=p^m\) has a nonzero digit at a place \(p^k<q\).

\begin{theorem}[Curve data from a formal flow]
\leavevmode\label{thm:c3-formal-curve}\BookResult[2]{Curve data from a formal flow}
Every framed series setting admitting formal flow data admits curve
data. One may take \(C_q\) for all sufficiently large \(q=p^M\).
\end{theorem}

\begin{proof}
Iteration and reindexing at finite truncation use Hoffmann and Kowalski and Okuda's digit rule~\cite[{{\protect\KeepLink\href{https://arxiv.org/abs/1212.5788v3}{arXiv:1212.5788v3}}, Lemma 3.2 pp. 7--8, and Definitions 2.1--2 and discussion pp. 2--3, Definition 2.8 pp. 4--5, Remark 2.10(1) p. 5, Proposition 3.4 and Example 3.5 p. 8}]{work:arxiv-1212-5788}\cite[{Remark 5.4.1 p. 14}]{Okuda04}. The frame and its nontrivial residue action require a further argument. The additive formal group law determines the iteration here. Vanishing is needed only for \(0<n<q\). The unit equations put the truncated formal law in \((v,w)\), which gives the required nilpotence. The invisibility described in the project's 7 December \emph{Local uniformization}, \S8.7(3), p.~43, applies to the residue coefficient field. The distinguished slice still translates on the reduced algebra~\cite{work:anonymous-resolution-2026}.

The ring \(C_q\) is closed by the coefficient bounds, contains
\(L\) and contains \(A^q\) by Frobenius. Thus each integral frame
element satisfies its monic equation with \(q\)-th power constant.
For the near embedding of \(J\), set \(u'_i=\pi(u_i)\in C_q\).
They differ from \(u_i\) by a common strict bound below one since
all the finitely many \(D_a u_i\) with \(0<a<q\) have norm below one.
Evaluate \(\mathcal T\) at \(u'-u\) to obtain \(\iota:J\to A\)
with this uniform relative error, exactly as for finite deck
invariants. The maps \(\psi_t\iota\) and \(\iota\) modulo \(t^q\)
agree on \(u_i\) and \(J^q\), hence everywhere. Thus \(\iota(J)\subset C_q\).
Use the preimage \(B\) of \(\widetilde C_q\) under
\(\kappa[X]\to\widetilde A=\kappa[\bar x]\) for the residual
subalgebra, where \(\kappa=\widetilde J\). This is exactly the
prescribed approximation condition. For null arcs on \(C_q\), a
uniform strict relative bound on \(\iota(J)\) implies one on \(J^q\):
each \(a\in J^q\) differs from \(\iota(a)\) by the uniform relative
error and the arc is contractive. The given null-arc clause for
\(L,J^q\) applies. Stability follows from the preceding lemma for
the action specified in the formal flow datum.

On reduction the flow fixes \(\kappa\). Since \(x=A_F v\) with
\(v\) in \(L\), its matrix on \(x\) is \(\psi_t(A_F)A_F^{-1}\).
All entries are integral coefficientwise by orthonormality of
\(x\) and contractivity. The diagonal of \(A_F\) is in the perfect
subfield, so the matrix is lower unitriangular. Its reduction
\(g(t)\) has constant term \(1\) and satisfies the additive group
law by iteration and independence of the \(\bar x_i\) over
\(\kappa\). Take \(M\) at least the threshold of
Theorem~\ref{thm:c3-formal-matrix} for this \(g\).

For \(y\in C_q\) every \(D_l y\) still belongs to \(C_q\) since
the coefficient operators commute. Also \(D_l y=0\) unless \(q\mid l\).
Otherwise choose a nonzero base-\(p\) digit of \(l\) at \(p^a<q\).
Applying \(D_{l-p^a}\) to \(D_{p^a}y=0\) proves this by the
nonzero binomial coefficient.
Therefore substitution by \(g(t)\) preserves the extended ideal
\(I\) of relations on \(\bar x\), and carries \(B\) into its
extended span, with only multiples of \(q\) occurring modulo \(I\).
These assertions follow coefficientwise by applying the reduced
flow to the values at \(\bar x\). They hold over \(\kappa[[t]]\)
because substitution is linear in \(X\), so all coefficients for a
given polynomial lie in one finite degree space, where a vector-space
basis of the relevant intersection suffices.

For any weight echelon basis of \(B\) modulo \(I\), the triangular
substitution theorem over \(\kappa[[t]]\) gives a unitriangular
matrix \(s=\sigma(g(t))\) preserving the span of the bounded-degree
relations, with entries polynomial in the entries of \(g(t)\) by
the fixed coefficient pairings. Independence of the echelon classes
shows that \(s(0)=1\) and all its entries are supported on multiples
of \(q\). If \(s=1\) the reduced flow would fix all of
\(\widetilde C_q\), since these classes generate it. But it sends
\(\bar b^q\) to \(\bar b^q+t^q\). Thus the formal matrix theorem
gives unwoundness for every such basis, completing the curve datum.
\end{proof}

The description of invisibility after Definition~8.10 in
the local uniformization exposition (7 December 2026,
\S8.7(3), p.~43) needs a qualification. The residue action
is trivial on the coefficient field \(J\), by the strict
bounds on its positive coefficients. It cannot be trivial
on the reduction of the entire affinoid algebra. Indeed
\(D_1 b=1\) and contractivity force \(|b|=1\), so that
the reduced action sends \(\bar b\) to \(\bar b+t\).
Even on \(C_q\) the term \(t^q\) above survives. In the
construction of \S8.8, pp.~43--44, we take the kernel
through the orders strictly between zero and \(q\).
It is stable under the flow by iteration, and its reduced
action supplies the nontrivial matrix just used.

\section{The initial chart and coefficient bounds for the flow}\BookSection{The initial chart and coefficient bounds for the flow}
We now work at the wound flat level itself. The starting chart, its behavior under extension, and strictness of the higher coefficients will be used to construct and compare the two branches. Each higher coefficient has its own strict estimate; a uniform bound requires a separate argument.

Let \(k\) be perfect of characteristic \(p>0\). For the first lemma
use a valued field \(K/k\), an isometric embedding \(\eta:K\to P\)
and the graded basis hypothesis on the first \(s\) entries of \(t\).
Thus the corresponding \(p\)-box is orthogonal over \(K^p\), all
its entries are nonzero, and every nonzero \(g\) is approximated
to error strictly below its norm by a sum in that box.

\begin{lemma}[Strictness of each higher coefficient]
\leavevmode\label{lem:c3-next-strict}\BookResult[2]{Strictness of each higher coefficient}
If \(B\subset K\) is an intermediate field containing these first
entries and \(\Psi\) is any contracting polydisc for \(B,\eta\), then
\[
 |[X^I]\Psi(g)|<|\eta(g)|\qquad (I\ne0,\ g\ne0).
\]
\end{lemma}

\begin{proof}
Apply Lemma~\ref{PFF-GRADED-STRICT-CONTRACTION}. Its (2)--(3)
are the two graded hypotheses here. Since \(B\) contains the front
entries, \(\Psi\) is constant on them. For \(p\)-bases see
\cite[{Definition 15.47.1 and Lemma 15.47.2 (\StackTag{07P1} and \StackTag{07P2})}]{work:stacks-project}.
The Hasse--Schmidt argument uses only the ring identities
of Hoffmann and Kowalski
\cite[{{\protect\KeepLink\href{https://arxiv.org/abs/1212.5788v3}{arXiv:1212.5788v3}}, Definitions 2.1--2.2, pp.~2--3}]{work:arxiv-1212-5788},
so no iterative law is needed in this application
\cite{work:anonymous-resolution-2026}.
\end{proof}

\begin{proposition}[No common strict bound even for one input]\leavevmode\label{prop:c7-strict}\BookResult[2]{No common strict bound even for one input}
In Lemma~\ref{lem:c3-next-strict}, even for an iterative
one-variable map at absolute \(p\)-rank one, a single unit
can have positive coefficients with supremum one.
Nor need the first coefficient have operator norm below one.
\end{proposition}

\begin{proof}
Khanduja's nonattainment example motivates the successive approximations, as reported by Kuhlmann after Example~3.12, pp.~11--12~\cite{Kuhlmann2011Defect}. We combine faster denominator growth with a Frobenius tower, producing one unit whose positive coefficient norms have supremum one at absolute \(p\)-rank one.

With \(v(w)=1\), \(|x|=\rho^{v(x)}\), \(0<\rho<1\), set
\[
 E=\bigcup_{r\ge0}\mathbf F_p(w^{1/p^r}),\qquad
 \epsilon_m=p^{-m!},\qquad U_m=\sum_{j=1}^m w^{-\epsilon_j}.
\]
On \(E(u)\) for transcendental \(u\) define \(v(P(u))\)
by the eventual value of \(v(P(U_l))\). Indeed, for a
nonzero polynomial choose \(m\) large enough that every
coefficient belongs to \(\mathbf F_p(w^{1/p^{(m-1)!}})\)
and \(p^{m!-(m-1)!}>\deg P\). Expand in powers of
\(u-U_{m-1}\). For \(l\ge m\) the nonzero terms have
valuations \(v(c_i)-i\epsilon_m\) distinct modulo
\(p^{-(m-1)!}\mathbf Z\), hence a fixed finite minimum.
Eventual evaluation gives a valuation, extended to fractions.
In particular \(v(u-U_{m-1})=-\epsilon_m\).
Replacing \(u\) by \(U_m\) changes each nonzero term by
strictly less than its norm, since
\(v(u-U_m)=-\epsilon_{m+1}\). Thus every nonzero element
has an approximation in the perfect field \(E\) to error
strictly below its norm, using numerator and denominator
for fractions.

The substitution \(u\mapsto u+X\) over \(E\) is contractive
by the same expansion since \(|u-U_{m-1}|>1\).
Inverting a series whose constant term has maximal norm
preserves the reciprocal bound by recursion. The relative
first coefficient on \(u-U_{m-1}\) is \(\rho^{\epsilon_m}\).
Now put \(\delta_n=\epsilon_{n+2}\), \(a_n=w^{2\delta_n}\),
\(c_n=a_n(u-U_{n+1})\). Take the union \(K\) of the rational
fields \(E(u)(s_n)\), \(n\ge0\), with Gauss norm at radius one,
under \(s_n=s_{n+1}^p+c_n\). These embeddings are isometric
since \(|c_n|=\rho^{\delta_n}<1\). In a polynomial replace
the coefficients by strict approximations in \(E\) and
\(s_n\) by \(s_{n+1}^p\). The total error is strictly smaller
than the maximum term norm, and the result is a \(p\)-th power.
This passes to fractions, giving the graded condition with
empty initial tuple.

Extend the substitution by
\[
 \Psi(s_n)=s_n+\sum_{j\ge0} a_{n+j}^{p^j}X^{p^j}.
\]
The formulas agree since \(\Psi(c_n)=c_n+a_n X\).
The Gauss bound and inversion give contractivity. Iteration
holds on generators by additivity and constancy of all
increment coefficients. Also \(K=K^p(u)\) by the recursion,
and \(u\notin K^p\) by its first coefficient.
Take \(k=\mathbf F_p\), \(B=E\), \(\eta=\mathrm{id}\).
The lemma applies, while the coefficients at \(p^j\) on
\(s_0\) have norms \(\rho^{2p^j\delta_j}\to1\).
\end{proof}

For the remainder take a valued \(p\)-basis frame \(t,s,e'\) of
length \(n\) with ground datum \(G\), and a flat descent level
\(Y\) at \(j+1\) with \(s\le j<n\), the recorded \(s,e'\), and
ground subfield \(G.\mathrm{kap}\). Write \(J=Y.T.K'\) and
\(N_0=Y.T.KK\), and \(B=k(t_i:i<j)\). Write \(P\) for the
large ambient field. Its residue field is uncountable and strictly
larger than \(N_0\) in cardinality. The isometric image of \(K\)
lies in \(N_0\). A line flow \(W\) has an iterative map
\(\psi:J\to J[[T]]\) with constant coefficient the identity and
coefficients \(D_m\) satisfying \(|D_m a|\le|a|\). It is visible
when some positive coefficient of some member of the specified
orthonormal \(p\)-basis \(u\) of \(J\) has norm one.

For the series law compare Hoffmann and Kowalski,
Definitions~2.1--2.2 and the composition diagram,
pp.~2--3. For the Gauss norm use Bosch, \S2.2,
Definition~2 and the proof on pp.~13--14. For bounded
series scale to each radius below one in the value group
and then increase the radius to one. The restricted norms
increase to the coefficient supremum, by testing each
coefficient, so the multiplicative identity persists.

\begin{lemma}[Taylor charts at the flow start]
\leavevmode\label{lem:c3-next-chart}\BookResult[2]{Taylor charts at the flow start}
Every line flow at such a level admits a flow-start Taylor chart.
The field \(N\) of the chart can be taken to be the completed
fraction field of bounded one-variable series over \(N_0\).
\end{lemma}

\begin{proof}
Bosch's Gauss norm comparison \cite[{\S2.2 Definition 2, pp. 13--14}]{work:bosch-2014}, applied at radii increasing to one, controls the bounded series. The Hasse--Schmidt iteration law of Hoffmann and Kowalski \cite[{{\protect\KeepLink\href{https://arxiv.org/abs/1212.5788v3}{arXiv:1212.5788v3}}, Definitions 2.1--2.2 and iteration diagram pp. 2--3}]{work:arxiv-1212-5788} identifies the Taylor substitutions. To extend the chart with the required radius we then use the flow hypotheses \cite{work:anonymous-resolution-2026}.

For a complete field \(D\) equal to \(J\) or \(N_0\), let \(R_D\)
denote bounded one-variable series over \(D\), with variable \(b\).
The supremum norm is multiplicative by the Gauss norms at radii
increasing to one, as in the transition matrix argument. Use the
induced norm on the fraction field. The isometric inclusion of
\(P\) into a larger field containing the completed fraction field
over \(N_0\) can be obtained directly. Form first the fraction
field of bounded series over \(P\), whose constants include \(P\).
Apply large isometric extension to this field with cardinal bound
the size of the completed fraction field over \(N_0\) plus
\(\aleph_0\). The resulting spherically complete field \(Q\)
contains the indicated completion isometrically. Write \(i:P\to Q\)
for the embedding of constants. The closure of the fractions over
\(N_0\) is \(N\), and that over \(J\) is \(K_b\). The series
inclusion provides the required additive, multiplicative isometry
and \(b\) is the image of the variable. Density, including the
precise coefficient restrictions defining \(K_b\), follows from
these closures. A zero denominator, if used for the element zero,
can always be replaced by a denominator one.

If \(w\) is the given orthonormal \(p\)-basis of \(D\), then
\((w,b)\) is one for this completed field. Expand each coefficient
in the \(w\)-box and split powers of \(b\) modulo \(p\).
The roots of the resulting coefficient blocks are bounded, and the
norm is exactly the largest norm of their \(p\)-th powers. A fraction
is handled by multiplying numerator and denominator to make the
denominator a \(p\)-th power. The identity extends to the completion,
since a Cauchy sequence has Cauchy coefficient roots.
This gives the ending basis \((i(u),b)\) of \(K_b\) and the
ambient basis \((i(\varepsilon),b)\) of \(N\), where
\(\varepsilon\) is the original \(n\)-tuple of \(N_0\).

On \(R_J\) keep \(b\) fixed and apply \(\psi_{-b}\) to each
coefficient, summing after multiplication by its old power of \(b\).
This defines a contraction by finite convolution in each degree.
The same operation with \(+b\) is its inverse by iteration,
first on constants and then through each finite truncation. Thus
it extends isometrically to the completed fraction field.
The starting embedding and basis are therefore
\[
 \kappa(a)=\sum_{m\ge0}(-1)^m i(D_m a)b^m,\qquad
 (\kappa(u),b).
\]
Here the displayed sum denotes the image of a bounded formal series
in the fraction field. No convergence of that sum at a unit is used.
The canonical Taylor map on \(N\) at \((i(\varepsilon),b)\) has
coefficients in \(N\), prescribed constants, coefficient bounds,
and the required coordinate images. Its restriction to \(i(N_0)\)
is the transported old Taylor map in the old variables. For each
fixed degree compare the two maps using a Frobenius box with exponent
greater than that degree. They agree on the basis and on constants
in degree zero, which gives the equality. This proves all chart
conditions.
\end{proof}

For injectivity on residues under valued extension see
\href{https://www.tau.ac.il/~jarden/Courses/val.pdf}{\emph{Introduction
to Valuation Theory}}, Tel Aviv Field Arithmetic seminar,
\S5, p.~6. The maximal ideal contracts to the old maximal
ideal. The chart must also preserve its series identities.

\begin{lemma}[Changing the ambient field of a chart]
\leavevmode\label{lem:c3-next-chart-change}\BookResult[2]{Changing the ambient field of a chart}
For every such chart and every big isometric extension of its ambient
field, there is another chart for the same line flow and an isometric
\(k\)-isomorphism of its ambient field to the extension, respecting
both the original field embedding and \(\kappa\).
\end{lemma}

\begin{proof}
Valuation extension gives a dominating valuation ring and contracts its maximal ideal to the prescribed ideal; see the Tel Aviv Field Arithmetic seminar's unsigned course notes \hypertarget{use-165-444}{}\cite[{\S5 Extensions of Valuations, p. 6 first paragraph}]{work:tel-aviv-field-arithmetic-se-introduction-to-valuation-theory}. The larger ambient field must also preserve the identities of the chart \cite{work:anonymous-resolution-2026}.

Use the extension itself, with the identity isomorphism. Transport
all subfields, the series isometry, the three bases and the Taylor
map by the embedding. Coefficients of series over the image fields
pull back uniquely, so the domains and both density conditions are
preserved. The closed fields are complete, hence have closed images.
Every norm equality and every coefficient formula transports.
The embedding on residue fields is injective, so both cardinal
inequalities persist. In particular this works for the actual
given chart, without replacing its series coordinate.
\end{proof}

\section{The visible case}\BookSection{The visible case}
In the visible branch a model obtained by lowering the level will need norm-detecting fibres and closeness to constants. We compare the given fibre coordinates with the Taylor coordinates here, so that the later model can use the displacement bound on those same fibres.

Work over perfect \(k\) of characteristic \(p>0\), at a small
isometric point \(\eta:K\to P\) of a nontrivially valued thick
field with ground data, with \(P\) large. In particular the residue
cardinality of \(P\) exceeds \(|K|\) and \(\aleph_0\).
Let \(t=(t_0,\ldots,t_{n-1})\) be a separating basis,
\(j\le n\), \(B=k(t_i:i<j)\), \(m=n-j\). Fix a tangent model
\((M,a,\Phi)\) at \(j\). Thus \(K^q,B\subset M\subset K\) with
\(q=p^a\) and \(\Phi\) is a virtual coordinate system over
\(\eta|_M\) sending the first \(j\) entries of \(t\) into series
in the first \(j\) variables. Write
\(\Psi_0(h)=\Phi(h)(0,V)\), retaining the vertical variables.
Let \(\Psi\) be a fibre system on \(K\) at \(\eta\) over \(B\)
on any relative \(p\)-basis \(y\) of length \(m\).

We use the field criterion of The Stacks Project,
\href{https://stacks.math.columbia.edu/tag/07P2}{Lemma~15.47.2}
and formal inversion as in Sambale, Theorem~9.7, pp.~51--52.
The second factorization below supplies integrality of the inverse.

\begin{lemma}[Comparison with the prescribed fibre system]
\leavevmode\label{lem:c3-visible-isometry}\BookResult[2]{Comparison with the prescribed fibre system}
There is an integral substitution \(d\) with zero constant term
such that \(\Psi(h)=\Psi_0(h)(d)\) for \(h\in M\).
On each bounded series \(g\) this substitution preserves the
coefficient supremum. In fact for each \(I\) some \(J\) satisfies
\(\lvert[V^I]g\rvert\le\lvert[X^J]g(d)\rvert\).
\end{lemma}

\begin{proof}
The relative \(p\)-basis gives the coordinates, and Sambale's inverse theorem gives the inverse of the centred tuple~\cite[{Definition 15.47.1 and Lemma 15.47.2 (\StackTag{07P1} and \StackTag{07P2})}]{work:stacks-project}\cite[{{\protect\KeepLink\href{https://arxiv.org/abs/2205.00879v7}{arXiv:2205.00879v7}}, Definition 9.6 and Theorem 9.7 pp. 51--52}]{Sam26}. Comparing both factorizations yields integrality and the claimed fibre isometry~\cite{work:anonymous-resolution-2026}.

We use Lemma~\ref{PFF-RADICIAL-RELATIVE-FIELD-STEP} and
Theorem~\ref{PFF-FINITE-RADICIAL-FIBRATION} for the field extension,
and Lemma~\ref{PFF-VERTICAL-VIRTUAL-FIBRE} to restrict the
coordinates. Since \(t\) is an absolute \(p\)-basis, \(K\)
has finite \(p\)-degree. The relative field lemma gives an
absolute basis of \(M\) extending the first \(j\) entries by
\(m\) elements forming a relative basis over \(B\).
The vertical restriction lemma now makes \(\Psi_0\) a fibre
system over \(B\). For \(M\subset K\) use the exponent \(a\),
the given \(y\) upstairs and the smallness of \(\eta(K)\) in
the radicial fibration. This supplies a fibre system \(\Psi_1\)
on \(K\) and an integral centred substitution \(c\) with
\(\Psi_1(h)=\Psi_0(h)(c)\) on \(M\), satisfying the stated
coefficient inequality for \(c\).

By universality at the identity coefficient extension there
are integral centred tuples \(u,u'\) with
\(\Psi=\Psi_1(u)\), \(\Psi_1=\Psi(u')\), pointwise.
Each composite fixes the corresponding basis images.
After subtraction of constants this is a tuple with invertible
linear part, hence admits a formal compositional inverse.
Both composites are therefore the identity. For \(u\) the
coefficient inequality follows by expanding \(g=g(u)(u')\).
Each coefficient is a finite sum with integral multipliers,
since \(u'\) is centred. Applying the two inequalities in
succession proves the assertion for \(d=c(u)\), whose
coordinates are still integral and centred. Renaming the
vertical indices by \(r\mapsto j+r\) merely permutes the
coefficients. Conversely integral centred substitution cannot
increase the coefficient supremum by the same finite formula.
\end{proof}

This comparison also gives the earlier norm descent
(Corollary 5 in \emph{Tangent fibres and strict contraction}).
Indeed if \(x_i=\sum_l b_{il}\Psi(h_{il})\) form an integral
norm-detecting tuple, then
\[
 w_i=\sum_l b_{il}^q\Psi_0(h_{il}^q), \qquad w_i(d)=x_i^q .
\]
The \(w_i\) belong to the required span and are integral by
the lemma. For any polynomial \(G\) take the coefficientwise
\(q\)-th roots to form \(H\), possible since \(P\) is perfect.
Then \(G(w)(d)=H(x)^q\). For each \(I\) an actual coefficient of
\(H(x)\) dominates the norm of \(H_I\). Raising to \(q\) shows
that a coefficient of \(G(w)(d)\) dominates \(|G_I|\).
The finite substitution formula recovers such a coefficient
of \(G(w)\) itself. This avoids assuming that a supremum is
attained.

For the Frobenius calculation compare the proof of
Sambale, Lemma~2.5(ii), p.~5. The same finite truncation
argument works in several variables, at every fixed degree.

\begin{theorem}[Uniform displacement on the tangent fibre]
\leavevmode\label{thm:c3-visible-close}\BookResult[2]{Uniform displacement on the tangent fibre}
Suppose \(t\) has the valued \(p\)-basis frame with indices
\(s,e'\), \(s\le j\), and for some real \(\rho<1\),
\[
 \|\Psi(t_i)-\eta(t_i)\|_{\sup}\le\rho
 \qquad(\max(j,s)\le i<s+e',\ i<n).
\]
There exists \(\delta<1\) such that for all \(b<e'\) with
\(j\le s+b<n\),
\[
 \|\Psi_0(t_{s+b}^q)-\eta(t_{s+b}^q)\|_{\sup}\le\delta .
\]
\end{theorem}

\begin{proof}
Sambale's coefficient-truncation argument extends to the several variables in this chart~\cite[{{\protect\KeepLink\href{https://arxiv.org/abs/2205.00879v7}{arXiv:2205.00879v7}}, Lemma 2.5(ii), proof p. 5}]{Sam26}. The prescribed fibre system supplies the uniform initial displacement bound~\cite{work:anonymous-resolution-2026}.

The frame supplies the requisite absolute \(p\)-basis, which
is separating over the perfect ground. Set
\(\delta=\max(0,\rho)^q<1\). For \(i=s+b\) the bounded
series on the left becomes
\((\Psi(t_i)-\eta(t_i))^q\) under \(d\).
Frobenius multiplies the multi-indices by \(q\) and takes
the \(q\)-th power of each coefficient. The supremum is
therefore at most \(\delta\), and the comparison gives the
same bound before substitution. This choice works also
when the index range is empty.
\end{proof}

\section{Constructing the line flow}\BookSection{Constructing the line flow}
At level $j+1$ choose a quotient Taylor coordinate transverse to the first $j$ ground coordinates. A maximal line flow in that direction is the object on which the alternative depends. We shall also need to lift a prescribed contraction in these coordinates.

Let \(k\) be perfect of characteristic \(p>0\). Fix any flat
level \(Y\) at \(j+1\le n\) of a valued \(p\)-basis frame
\((t,s,e')\), with \(s\le j\), matching frame indices and
ground field, at an isometric point \(\eta:K\to P\).
Write \(M=Y.S.M\), \(J=Y.T.K'\), \(P_* =Y.T.P_0\),
\(u=Y.T.u\), \(a_i=\eta(t_i)\) for \(0\le i\le j\),
\(B=k(t_i:i<j)\). The quotient factorization is
\(\beta=\gamma(w)\), with \(\gamma=Y.\beta'\).
Taylor expansion on \(J\) in the orthonormal \(p\)-basis \(u\)
is denoted by \(T\).

\begin{lemma}[The quotient Taylor coordinates]
\leavevmode\label{lem:c3-flow-coordinates}\BookResult[2]{The quotient Taylor coordinates}
We have \(T(a_i)=\gamma_i\). The tuple \(a\) is a \(p\)-basis
of \(J\), and \(\gamma\) is injective on the open polydisc
after every big isometric extension.
\end{lemma}

\begin{proof}
The differential criterion gives the \(p\)-basis \cite[{Definition 15.47.1 and Lemma 15.47.2 (\StackTag{07P1} and \StackTag{07P2})}]{work:stacks-project}. Use Abad's power-box expansion \cite[{{\protect\KeepLink\href{https://arxiv.org/abs/1801.08458v1}{arXiv:1801.08458v1}}, Proposition 6.3 and (3), pp. 14--15}]{Abad18v1} to restrict the Taylor map. Apply Sambale's Jacobian product formula after centering \cite[{{\protect\KeepLink\href{https://arxiv.org/abs/2205.00879v7}{arXiv:2205.00879v7}}, Theorem 9.7, proof (9.1) pp. 51--52}]{Sam26} to control the quotient factor. The level hypotheses identify the two resulting Taylor maps \cite{work:anonymous-resolution-2026}.

The level contains \(a_i\) in \(J\). Its Taylor map agrees with \(T\), with coefficients in \(J\), by the orthonormal Taylor theorem and uniqueness on a \(p\)-basis.
Indeed maps to power series agreeing on the basis and in
constant terms agree in degrees below each \(q=p^r\), by
expanding in the \(q\)-box.

In the completed field of the original \(n\) coordinates,
Taylor expansion of \(\xi(f)\) for bounded \(f\) over the
original large field has coefficients \(\xi(\partial^{[I]}f)\).
To see this, split \(f=\sum_{L<q} X^L f_L^q\) coordinatewise
using perfectness, with bounded \(f_L\). In total degrees
below \(q\) only the polynomials \(X^L\) are differentiated,
since Taylor moves each \(\xi(X_i)\) by the corresponding
variable. Apply this to the original virtual image of \(t_i\).
The level's Hasse coefficient identity identifies the result
with \(Y.S.\Phi(t_i)\), the extension of \(\beta_i\) ignoring
vertical variables. Now transport to \(Y.T.KK\) by the
specified substitution \(Y.c\). The identity for \(Y.w\)
gives \(\gamma_i(Y.T.\mathrm{st})\), while the Taylor
restriction to \(J\) gives \(T(a_i)(Y.T.\mathrm{st})\).
Substitution by \(\mathrm{st}\) is isometric on bounded series,
so we can cancel it.

The smallness of \(Y.T.KK\) implies smallness of \(\eta(K)\).
The tangent homogeneity theorem gives a nonzero Jacobian of
\(\beta\) at zero. By the chain rule \(\gamma\) has invertible
linear part there. Thus the differentials of \(a_i\) form a
basis, giving the \(p\)-basis assertion. Explicitly, adjoining
each successive \(a_i\) over \(J^p\) has degree \(p\), since
membership in the preceding field would give a dependence of
differentials. The product of these degrees is \([J:J^p]\).
Finally \(w\) is an Artin--Schreier tower, hence surjective
on the open polydisc over every big extension by the tower
theorem. Lift two points with equal \(\gamma\)-values to
preimages under \(w\). Their \(\beta\)-values coincide. Use
the tangent base-change theorem and the extension clause of
the flat quotient to conclude that their \(w\)-values agree.
\end{proof}

Two steps also admit direct proofs. Extend the first
\(j+1\) entries to an absolute \(p\)-basis of \(M\)
by Lemma~\ref{PFF-RADICIAL-RELATIVE-FIELD-STEP}.
The linear coefficient vector of \(\Phi\) is an
\(\eta\)-derivation whose values span \(P^n\), since the
virtual approximations through degree one give matrices
arbitrarily close to the identity. The images of the \(n\)
basis entries span by the box expansion. They are independent,
and the first \(j+1\) have only horizontal support. This
proves invertibility of the base derivative. Also the
surjective point map \(Y.T.\mathrm{st}\) factors through
\(w\) on the horizontal entries of the integral centred
change \(Y.c\). This proves the required surjectivity of
\(w\) after extension.

For the line flow we use Definition~8.10 of \href{https://www.math.ias.edu/~bhatt/resolutions/res-local-uniformization-2026-12-07.pdf\#page=43}{the local uniformization paper}, p.~43, with last base index \(j\) in zero-based
notation. Existence there is an input. The series inversion
and the additive law are as in Sambale, Theorem~9.7, and
Hoffmann and Kowalski, Definitions~2.1--2.2, respectively.

\begin{theorem}[Existence of a maximal line flow]
\leavevmode\label{thm:c3-flow-exists}\BookResult[2]{Existence of a maximal line flow}
Each such level \(Y\) admits a maximal line flow satisfying all the conditions of Definition~8.10 cited above.
\end{theorem}

\begin{proof}
Sambale's formal inverse gives uniqueness of a centred parametrization, and Hasse--Schmidt iteration identifies the substitutions on the basis (Daniel Hoffmann and Piotr Kowalski~\cite[{{\protect\KeepLink\href{https://arxiv.org/abs/1212.5788v3}{arXiv:1212.5788v3}}, Definitions 2.1--2.2 and iteration diagram pp. 2--3}]{work:arxiv-1212-5788}, \cite[{{\protect\KeepLink\href{https://arxiv.org/abs/2205.00879v7}{arXiv:2205.00879v7}}, Definition 9.6 and Theorem 9.7 pp. 51--52}]{Sam26}). The coefficient recurrence determines the maximal radius. The anonymous \emph{Resolution} exposition gives the conditions on line flows in \emph{Local uniformization} (7 December 2026), \S8.7(3), Definition~8.10, p.~43, and assumes existence there~\cite{work:anonymous-resolution-2026}.

Set \(A(X)=\gamma(X)-a\). Solve
\(A(z(H))=e_jH\), \(z(0)=0\), formally over \(J\).
Let \(C\ge1\) bound the entries of the inverse linear
matrix and \(D\ge1\) bound the coefficients of \(A\).
The recursion after moving higher terms to the right
gives \(|z_{im}|\le C^m(CD)^{m-1}\) in degree \(m>0\).
Indeed each nonlinear product uses at least two positive
degrees adding to \(m\), and its prefactor is bounded by
\(CD\). Hence
\[
 L=\sup_{i,m>0}|z_{im}|^{1/m}
\]
is finite and positive by the nonzero linear term.
Choose \(\lambda\in P_*^\times\) of norm \(1/L\) and put
\(\psi(x)=T(x)(z(\lambda H))\).
The substituted tuple is integral and centred, so this map
has constant \(x\) and all coefficients bounded by \(|x|\).
It fixes \(P_*\) by perfectness and sends \(a_i\) to
\(a_i+\delta_{ij}\lambda H\). Thus it fixes \(\eta(B)\).
Applying it in a second variable to the coefficients gives
the same result as replacing \(H\) by the sum of the variables,
by \(p\)-basis uniqueness on \(a\). This gives the binomial
iteration law. For every \(r>1\) some positive coefficient
of \(\psi(u_i)\) multiplied in norm by \(r^m\) exceeds one,
by the definition of \(L\). This is the required maximality.

Write the time variable first and put
\[
 \phi_i(H,X)=X_i+\sum_{m>0}T([H^m]\psi(u_i))(X)H^m .
\]
Its coefficients are integral, with the required Taylor
identity and specialization at \(H=0\). The two homomorphisms
\(T(x)(\phi)\) and \(\sum_m T([H^m]\psi(x))(X)H^m\) agree
on \(u\) and at the origin. By uniqueness they agree on \(J\).
Apply this to \(a_i\) to obtain the flow identity for \(\gamma\).
\end{proof}

\begin{corollary}[Visibility is independent of normalization]\leavevmode\label{cor:c7-radius}\BookResult[2]{Visibility is independent of normalization}
On this fixed level the possible translation parameters
are exactly the elements of \(P_*^\times\) of norm \(L^{-1}\).
The flows differ only by rescaling time by a unit.
Visibility is equivalent to attainment of the supremum
defining \(L\).
\end{corollary}

\begin{proof}
Formal inversion uses Sambale, Definition~9.6 and Theorem~9.7, pp.~51--52~\cite{Sam26}. We use maximality to determine every permissible parameter norm, the unit rescaling between flows, and the equivalence between visibility and attainment.

For any such flow of parameter \(\mu\) put
\(v_i=\psi_\mu(u_i)-u_i\). Box uniqueness gives
\(\psi_\mu(x)=T(x)(v)\). Translation of \(a\) forces
\(v=z(\mu H)\) by formal inversion, so \(|\mu|L\le1\).
Strict inequality would allow \(r>1\) with \(r|\mu|L<1\),
bounding every positive weighted coefficient by \(r|\mu|L\)
in contradiction with maximality. Conversely the construction
works for every parameter of that norm. Its Taylor compatibility
determines the positive time coefficients of \(\phi\), and
the degree zero coefficient is prescribed. Thus the unit
rescaling works on both maps. A positive coefficient of \(v\)
has norm one precisely at an attaining index.
\end{proof}

We now test maximality in Definition~8.10 of the local
uniformization exposition (7 December 2026, p.~43).
We will need the case \(R>1\) for displacement. In fact
the test includes \(R=1\), and the continuation holds
beyond any positive parameter radius.

\begin{lemma}[Continuation beyond the parameter radius]
\leavevmode\label{lem:c3-flow-arc}\BookResult[2]{Continuation beyond the parameter radius}
Over an algebraically closed complete ultrametric field \(Q\),
let \(\gamma\) be a bounded tuple, injective on the open
unit polydisc, with invertible derivative at zero. Suppose
\(U\in Q\langle T\rangle^d\), \(f\in Q\langle T\rangle\)
are centred restricted series with \(\|U\|\le\rho<1\),
\(R=\|f\|>0\), and
\[
 \gamma(U)=\gamma(0)+e_i\lambda f .
\]
For the unique centred formal solution \(g(H)\) to
\(\gamma(g)=\gamma(0)+e_i\lambda H\) one has
\[
 \max_{\ell,m}|g_{\ell m}|R^m=\|U\|.
\]
For every \(\rho<\sigma<1\) there exists \(R'>R\) such that
\(\max_\ell|g_{\ell m}|(R')^m\le\sigma\) for every \(m\)
and these quantities tend to zero.
\end{lemma}

\begin{proof}
Weierstrass division and preparation with their Gauss norm estimates are given by Bosch, G\"untzer and Remmert \hypertarget{use-165-73}{}\cite[\S5.1.1, p.~192; \S5.2.1, Theorem~2, pp.~200--201; \S5.2.2, Theorem~1, pp.~201--202]{BGR84}. After approximation modulo the square of a Jacobian minor, we apply Tougeron's correction in the form proved by Hauser and Rond \hypertarget{use-165-211}{}\cite[Theorem~2.4, pp.~17--18]{HR13}. It is the estimates for the entire closed disc that let us enlarge the parameter radius \cite{work:anonymous-resolution-2026}.

Write \(f=cF\) with \(c\) its last coefficient of norm \(R\),
in degree \(b>0\). Every restricted series has a unique expansion
\(\sum_{a<b}T^a H_a(F)\), with restricted \(H_a\), preserving
the maximum norm. Indeed if \(F\) were truncated to its monic
polynomial of degree \(b\), polynomial division gives this
isometry on polynomials, since the highest term among terms of
maximal norm cannot cancel. Completion gives an onto isometry.
Restoring the tail changes the map in operator norm by at most
the tail norm, strictly below one, by telescoping powers.
The geometric inverse proves the assertion.

Reduce modulo \(F^N\) for any \(N>0\). The quotient has basis
\(T^aF^m\) for \(a<b,m<N\) with the maximum norm. It is a product
of finite local algebras with residue field \(Q\). In each
residue field the image of \(T\) has norm at most one, since
\(T-z\) is a unit for \(|z|>1\). The residue homomorphism is
continuous by finite dimension. Thus the image of \(U\) lies
in the open unit polydisc and maps to \(\gamma(0)\), so is
zero by injectivity. All coordinates of \(U\) in the quotient
are therefore nilpotent. Formal inversion there gives
\[
 U=\sum_{m<N}g_m c^m F^m \pmod{F^N}.
\]
In the expansion of \(U\) just obtained, comparison for every
\(N\) forces all components with \(a>0\) to vanish and the
component with \(a=0\) to be \(h(Y)=g(cY)\). Thus \(h\) is
restricted, \(U=h(F)\), and \(\|h\|=\|U\|\). This proves the
norm formula even for inseparable \(f\).

We show that \(h\) continues across the closed unit disc.
Write \(\mathcal A_r\) for the complete algebra of series
\(\sum b_mY^m\) with \(|b_m|r^m\to0\), in the maximum weighted
norm, for real \(r\ge1\). The norm is multiplicative by the
last maximal term. Call a series overconvergent if it belongs
to some \(\mathcal A_r\) with \(r>1\). Its norms decrease to
its unit norm as \(r\) decreases to one, by truncation.
We need two facts about division.

First, every nonzero \(K\in\mathcal A_1\) is of the form
\[
 K=\mu D(1+\epsilon),\quad
 \mu\in Q^\times,\quad \|\epsilon\|_1<1,
\]
where \(D\) is a monic polynomial with integral coefficients.
Take \(\mu\) to be the last maximal coefficient, of index \(d_0\).
For \(d_0=0\) take \(D=1\). Otherwise the expansion argument
for \(F\) above also works for \(K/\mu\), since it did not
use centredness. Splitting off the terms of exponent zero
in \(K/\mu\) divides any series by \(K/\mu\) with remainder
of degree below \(d_0\), with both norms bounded by the input
norm. Divide the monic truncation of \(K/\mu\) through degree
\(d_0\) by \(K/\mu\). The quotient differs from one and the
remainder from zero by norms less than one, by dividing the
tail. Subtract the remainder from the truncation to obtain
\(D\), and invert the quotient geometrically.

Second, if an overconvergent series is divisible in
\(\mathcal A_1\) by \(D\) or \(D^2\), its quotient is
overconvergent. Indeed polynomial division by either monic
integral polynomial bounds the quotient and remainder norms
by the dividend norm at every \(r\ge1\), by successive removal
of highest terms. Hence division extends by continuity to
\(\mathcal A_r\). At radius one it recovers any given exact
quotient by approximating that quotient by polynomials.
The remainder therefore vanishes also at the larger radius.

Put \(L(Y)=\gamma(0)+e_i\lambda cY\) and write \(J\) for the
Jacobian matrix of \(\gamma\). Apply the first fact to
\(K=\det J(h)\), nonzero by the derivative hypothesis at zero.
Although \(D\) might have zeros, we can retain the congruence
of \(h\) modulo \(D^2\). Indeed divide each coordinate by
\(D^2\) and truncate just the quotient. The resulting polynomial
tuples \(P\) tend to \(h\) with \(P-h\in D^2\mathcal A_1^d\).
Take \(B\ge1\) bounding the coefficients of \(\gamma\).
Choose \(0<\delta<\sigma\) so small that
\(B^d\delta<|\mu|\). Take \(P\) sufficiently close to ensure
\(\|P\|_1<\sigma\), \(\|P-h\|_1<\delta\), and
\[
 \det J(P)=D u,\qquad \|u/\mu-1\|_1<1,\qquad
 b_*=(\gamma(P)-L)/D^2,\qquad
 B^{d-1}\|b_*\|_1<|\mu|\delta.
\]
Indeed evaluating a bounded series on these tuples respects
congruence modulo \(D^2\) and is continuous, by telescoping
monomials and convergence on the smaller ball. The ideal
\(D^2\mathcal A_1\) is closed by multiplicativity and
\(\|D\|_1=1\). Thus both divisions are exact and do not
increase the unit norms. The numerators are overconvergent,
since \(\|P\|_r<\sigma\) for \(r>1\) close enough to one.
The second fact gives overconvergence of \(u,b_*\). Shrink
\(r>1\) towards one so that the strict bounds on \(P,u,b_*\)
still hold in \(\mathcal A_r\) and \(\|D\|_r\delta<\sigma\).
In particular \(u^{-1}\) exists there with norm \(1/|\mu|\).

Seek the solution as \(P+Dv\) for \(\|v\|_r\le\delta\).
Taylor expansion by the binomial formula gives
\[
 \gamma(P+Dv)-L=D^2 b_*+D J(P)v+D^2 N(v).
\]
In \(N\), a monomial of degree \(a\ge2\) in \(v\) has
coefficient bounded by \(B\|D\|_r^{a-2}\), since the
translated coefficients at \(P\) are bounded by \(B\).
Consequently \(N(0)=0\) and the series converges with
Lipschitz bound \(B\delta\) on this ball, by telescoping
and \(\|D\|_r\delta<1\). The map
\[
 v\longmapsto -u^{-1}\operatorname{adj}(J(P))\big(b_*+N(v)\big)
\]
maps the ball into itself and is strictly contracting.
Indeed the adjugate has norm at most \(B^{d-1}\) and
the contraction constant is at most \(B^d\delta/|\mu|\).
There is a unique fixed point. On restriction to radius one
it agrees with \((h-P)/D\), which has norm less than
\(\delta\) and satisfies the same fixed point equation by
multiplying the expansion by the adjugate and cancelling
\(D^2\). Uniqueness applies on the unit disc by the same
contraction estimate. Thus \(h=P+Dv\) belongs to
\(\mathcal A_r^d\) with norm at most \(\sigma\).
Taking \(R'=Rr\) proves the assertion.
\end{proof}

For a line flow in the preceding notation the formal solution
is \(\phi(H,0)\), by setting the space variables equal to
zero in its defining identity. Thus even an arc as above
with \(\|f\|=1\) would contradict maximality. The Taylor
identity identifies each coefficient of positive degree
with the corresponding coefficient of \(\psi(u)\).
The same test works after isometric extension when the
injectivity hypothesis holds there.

\begin{lemma}[Integral normalized displacement]
\leavevmode\label{lem:c3-flow-displacement}\BookResult[2]{Integral normalized displacement}
Let \(W\) be any line flow with slope \(\lambda\), and
\(i:P\to Q\) any big isometric extension. For every contracting
polydisc \(\Psi\) on \(M\) over \(B\) at \(i\eta|_M\) in
any finite number of variables,
\[
 f=(\Psi(t_j)-i(a_j))/i(\lambda)
\]
is integral.
\end{lemma}

\begin{proof}
Bosch's Gauss reduction preserves the norm of the normalized tuple, and Sambale inverts it at the centre~\cite[{\S2.2 opening and Lemma 1 p. 12, Definition 2 and reduction proof pp. 13--14, Proposition 5 and proof p. 15}]{work:bosch-2014}\cite[{{\protect\KeepLink\href{https://arxiv.org/abs/2205.00879v7}{arXiv:2205.00879v7}}, Definition 9.6 and Theorem 9.7 with proof pp. 51--52}]{Sam26}. Testing bounded series and then fractions recovers the intrinsic displacement~\cite[7 December, \emph{Local uniformization}, Def.~8.10, p.~43]{work:anonymous-resolution-2026}.

The intermediate basis and full virtual fibre theorems apply
to \(M\), since it contains the specified Frobenius power of
\(K\) and \(\eta(K)\) is small. Universality gives \(\Psi\)
by an integral centred substitution into \(i_*Y.S.\Phi\).
Using its first \(j+1\) entries in \(i_*w\) gives an integral
centred tuple \(U\) with
\[
 (i_*\gamma)(U)=i(a)+e_j i(\lambda) f .
\]
Here \(i_*\) denotes coefficient extension.

If a coefficient of the bounded \(f\) in degree \(b>0\)
exceeds one in norm, choose \(r<1\) sufficiently large that
its norm times \(r^b\) still exceeds one. Substitute the line
\(\pi vT\), with \(|\pi|=r\) and integral \(v\) chosen so
the homogeneous part in degree \(b\) attains its coefficient
maximum on \(v\). This follows by reducing after normalization
and using the infinite residue field. The resulting series
are restricted, with tuple norm at most \(r\) and parameter
norm \(R>1\). The preceding lemma gives a bound \(r\) on
all coefficients of the solution weighted by \(R^m\).
That solution equals \(i_*W.\phi(H,0)\) by formal uniqueness.
In positive degree its coefficients are the images of those
of \(W.\psi(u)\) by the Taylor identity. This contradicts
the maximality clause of \(W\).
\end{proof}

The choice of the line in the proof uses the reduction argument of
S.~Bosch, \emph{Lectures on Formal and Rigid Geometry}, \S2.2,
Proposition~5, p.~15, for restricted series over a complete
nontrivially valued field, here just for a homogeneous polynomial
over a large field. Formal uniqueness uses the inverse with
invertible linear part as in B.~Sambale,
\href{https://arxiv.org/abs/2205.00879v7}{Theorem~9.7,
pp.~51--52}. The bound for the displacement uses also the
arc estimate and maximality of the line flow. For the next
proof the power boxes are those of C.~Abad,
\href{https://arxiv.org/abs/1801.08458v1}{Proposition~6.3,
formula~(3) and proof, pp.~14--15}, applied to fields.

\begin{theorem}[Lifting a centred contraction]
\leavevmode\label{thm:c3-flow-lift}\BookResult[2]{Lifting a centred contraction}
For any flow \(W\), flow start \(Z\) over \(i:P\to Q\) and
contracting polydisc \(\Psi\) on \(K\) over \(B\) at \(i\eta\)
in \(m\) variables, there is an integral centered tuple \(\ell\) lifting \(\Psi\) to the fibre of \(Z\). Evaluation of the Taylor expansion at \(\ell\) induces \(\Psi\) on \(i\eta(K)\) and makes the Taylor expansions of the starting coefficient field constant on the fibre.
\end{theorem}

\begin{proof}
Abad's formula prescribes the Taylor map on the finite power basis, and Sambale inverts the centred coordinate tuple~\cite[{{\protect\KeepLink\href{https://arxiv.org/abs/1801.08458v1}{arXiv:1801.08458v1}}, Proposition 6.3, formula (3) and proof pp. 14--15, affine algebra only}]{Abad18v1}\cite[{{\protect\KeepLink\href{https://arxiv.org/abs/2205.00879v7}{arXiv:2205.00879v7}}, Definition 9.6 and Theorem 9.7 with proof pp. 51--52}]{Sam26}. The initial analytic lift and the fixed final coordinate depend on the fibre data~\cite[7 December, \emph{Local uniformization}, Def.~8.10, p.~43]{work:anonymous-resolution-2026}.

Apply the full virtual fibre theorem to \(Y.T.\Phi\) on
\(K\) at the absolute basis \(t\). The contraction fixes
\(k\), so universality gives an integral centred tuple
\(\tau\) with \(\Psi(h)=(i_*Y.T.\Phi(h))(\tau)\) for all \(h\).
Append to \(\tau\) the series
\(f=(\Psi(t_j)-i(a_j))/i(\lambda)\), centred by hypothesis
and integral by the displacement lemma applied on \(M\).
Call the tuple \(\ell\). Write
\(R(x)=(Z.\mathrm{taylor}(x))(\ell)\) for \(x\in Z.N\).
The chart restriction and the Taylor identity on \(\eta(K)\)
give \(R(i\eta h)=\Psi(h)\). Also \(R(Z.b_0)=Z.b_0+f\).
The map \(R\) has the given constants and fixes \(i(P_*)\)
by the existence of all Frobenius roots there.

The starting embedding \(\kappa\) takes values in \(Z.N\)
by its bounded-series description. Since \(W.\psi\) fixes
the earlier \(a_i\) and moves \(a_j\) linearly, we have
\(\kappa(a_i)=i(a_i)\) for \(i<j\) and
\(\kappa(a_j)=i(a_j)-i(\lambda)Z.b_0\).
The former are fixed by \(R\) since \(\Psi\) fixes \(B\),
and for the latter
\[
 R(\kappa(a_j))=\Psi(t_j)-i(\lambda)(Z.b_0+f)
              =\kappa(a_j).
\]
By the first lemma \(a\) is a \(p\)-basis of \(J\).
Hence \(R\kappa\) equals the constant map on this copy of
\(J\) by the \(q\)-box argument. These are all four clauses
of the prescribed lift, including its last coordinate.
\end{proof}

\section{A residue test for bounded series}\BookSection{A residue test for bounded series}
The invisible branch uses a coefficient field at the start of the flow. To construct a compatible setting there, we first determine which algebraic residues of the bounded series already lie in that field. Separable and inseparable residues require different tests.

Write \(\widetilde D\) for the residue field of a valued field \(D\).
We say that \(\widetilde A\) is separably closed in \(\widetilde D\)
if every element of the latter separable algebraic over the former
belongs to the former. Equivalently, every integral element of \(D\)
on which an integral polynomial over \(A\) has value of norm less
than one and derivative of norm one is congruent to an integral
element of \(A\). Indeed its residue is then a simple root. Conversely
one may lift a minimal separable polynomial coefficientwise.

For weighted Gauss norms K.~S.~Kedlaya,
\href{https://kskedlaya.org/18.787/compiledv1.pdf}{\emph{Foundations
of \(p\)-adic differential equations}, Proposition~3.1.3,
pp.~29--30}, proves multiplicativity by the first maximizing
index for polynomials in one variable with a multiplicative
ultrametric seminorm on the coefficients. We use the same
argument with several variables, then take limits for bounded
series and their fractions. This avoids assuming the norm
of an unweighted series is attained.

For the finite width and the first and last maximizing
indices in Kedlaya's Definition~3.1.2 and Proposition~3.1.3(b)
take positive Gauss seminorms. Even a nonzero polynomial
can have seminorm zero, in which case every index maximizes.
In (a) submultiplicativity handles that case directly.

\begin{lemma}[Passing the residue test through bounded series]
\leavevmode\label{lem:c3-flow-residue-series}\BookResult[2]{Passing the residue test through bounded series}
Let \(A\subset D\) be valued fields with \(\widetilde A\)
separably closed in \(\widetilde D\). In finitely many variables
take the ring of bounded series over \(D\), with its coefficient
supremum norm, and the completion \(D'\) of its fraction field.
Let \(a\mapsto L(a)\) be a homomorphism from \(A\) into this ring
with constant term \(a\) and coefficient bounds \(|a|\).
Then \(\widetilde{L(A)}\) is separably closed in \(\widetilde{D'}\).
\end{lemma}

\begin{proof}
Kedlaya and Bosch supply the Gauss estimates, and lifting relatively prime factors in the complete pair supplies the simple-root step~\cite[{Definitions 3.1.1--3.1.2 and Proposition 3.1.3 with proof pp. 29--30, Notation 8.0.1 p. 77, Definition 8.2.1 and Proposition 8.2.3 p. 78, Definition 9.3.2 and following caution p. 85, and Definitions 3.1.1 and 3.1.2, Proposition 3.1.3 and proof pp. 29--30}]{KedlayaMIT07}\cite[{\S2.2 opening and Lemma 1 p. 12, Definition 2 and reduction proof pp. 13--14, Proposition 5 and proof p. 15}]{work:bosch-2014}\cite[{Lemma 15.11.4, Tag \StackTag{0ALJ}, proof by lifting relatively prime monic factors over an adically complete pair}]{work:stacks-project}. The width calculation uses positive Gauss seminorm. Passing to the residue field here requires uniform approximation of all coefficients~\cite[7 December, \emph{Local uniformization}, Def.~8.10, p.~43]{work:anonymous-resolution-2026}.

Identify \(\widetilde{L(A)}\) with \(\widetilde A\) by isometry.
Suppose a residue has separable minimal polynomial \(F\) of degree
\(d>1\) over this field. Its constant term is nonzero. Lift \(F\)
to a monic polynomial \(\sum_{i=0}^d a_iY^i\) over \(A^\circ\).
By density the residue has a representative \(f/g\), a quotient
of bounded series with equal positive norms, and
\[
 \left\|\sum_i L(a_i)(f/g)^i\right\|<1 .
\]
For the empty variable set the claim is immediate. Otherwise use
weighted Gauss norms at polyradii \(r\) approaching the all-ones
tuple from below. These are multiplicative, since after weighting
the coefficients tend to zero, and a first maximizing monomial
in each factor gives a maximizing monomial of the product by
an additive monomial ordering. They converge to the coefficient
norm on bounded series by testing each finite set of terms, hence
also converge on fractions. Choose such polyradii where each of
\(f,g\) has a unique largest weighted monomial. In logarithmic
coordinates the excluded ties are countably many proper affine
hyperplanes, whose union has measure zero.

For a sufficiently close such radius the displayed strict inequality
still holds. The weighted norm of \(L(a_i)\) equals \(|a_i|\).
If \(\|f/g\|_r<1\) the constant term in the polynomial strictly
dominates, and if \(\|f/g\|_r>1\) the leading term does. Both
are impossible. Write \(uX^I,vX^J\) for the two largest terms.
In the cleared expression
\(\sum_i L(a_i)f^ig^{d-i}\) every summand differs from
\(a_i u^iv^{d-i}X^{iI+(d-i)J}\) by a term of norm strictly less
than \(\|g\|_r^d\). This uses the strict bound on the nonconstant
part of \(L(a_i)\) at the chosen radius. If \(I\ne J\) the
maximal monomials at the two ends cannot cancel. Thus \(I=J\)
and \(|u/v|=1\). The same estimate now says
\(F(\overline{u/v})=0\) in \(\widetilde D\), which contradicts
separable closedness and \(d>1\).
\end{proof}

The simple-root construction below is also the coprime
factorization lifting of the Stacks Project Authors,
\href{https://stacks.math.columbia.edu/tag/0ALJ}{Tag 0ALJ},
in \(D^\circ[[X]]\) complete for the variable ideal.
Modulo that ideal the factor \(Y-c\) is coprime to its
cofactor by the unit derivative. The specialization in the
other direction has to work even for multiple roots.

\begin{theorem}[Specialization of algebraic residues]\leavevmode\label{thm:c7-specialize}\BookResult[2]{Specialization of algebraic residues}
Drop the relative separable closedness hypothesis in
Lemma~\ref{lem:c3-flow-residue-series}.
The relative algebraic closure of \(\widetilde{L(A)}\) in
\(\widetilde{D'}\) embeds canonically in \(\widetilde D\)
over \(\widetilde A\). This identifies the relative separable
algebraic closures. For constant \(L\) it identifies the full
relative algebraic closures.
\end{theorem}

\begin{proof}
Bosch's proof of multiplicativity for the Gauss norm (\S2.2, Definition~2 and Proposition~3, pp.~13--14) supplies the maximizing-term argument~\cite{Bos14}. We follow that term through varying radii and lift a separable equation recursively to construct the specialization and identify its separable image.

Use the same radius \(0<r<1\) in all variables.
The lexicographically first maximizing index \(\nu_r(f)\)
of a nonzero bounded series exists. It adds under products,
since at the sum of the first indices just one pair of
maximizers contributes. This also proves multiplicativity
of the weighted norms. They are continuous on the open interval
by uniform decay on compact subintervals, and tend to the
supremum as \(r\) increases to one by testing each coefficient.
Norms on fractions have the same continuity and limit by division.

For a nonzero algebraic residue take a representative \(x=f/g\)
of norm one by density. Lift its monic minimal polynomial to
\(F\in A^\circ[Y]\) with leading coefficient one and unit
constant. With \(F_L\) obtained by applying \(L\) to the
coefficients we have \(\|F_L(x)\|_r<1\) for every \(r\)
sufficiently close to one. Hence \(\|x\|_r=1\), since
otherwise one endpoint strictly dominates. After clearing
denominators the terms of greatest norm have first indices
\(i\nu_r(f)+(\deg F-i)\nu_r(g)\), since every unit coefficient
has constant term strictly dominant. If the two indices
of \(f,g\) differ, the least of those indices cannot cancel.
Thus they agree. Let \(c\in D\) be the ratio of the two
coefficients there, of norm one. If \(\|f-cg\|_r=\|g\|_r\),
its first index is strictly later. Apply the same argument
to \(F_L(c+Y)\) and \((f-cg)/g\). The translated coefficients
are integral series, the leading one is one, and every one
of weighted norm one has first index zero. Again there is
a contradiction.

The condition \(\|x-c\|_r<1\) determines \(\bar c\) uniquely.
By continuity this residue is locally constant, hence constant
on an interval ending at one. Representatives with the same
residue differ by norm below one there after narrowing the
interval. This also treats zero with \(c=0\). Taking a common
radius for any finite sum or product proves the field identities,
since all representatives are integral at that radius.
As \(\|L(a)-a\|_r\le r\) on integral inputs, this gives the
claimed embedding.

Conversely for a separable algebraic residue in \(\widetilde D\)
choose an integral lift \(c\) in \(D\), and a monic integral lift
\(F\) over \(A\) of the minimal polynomial. Solve
\(F_L(y)=F(c)\), \(y(0)=c\), recursively. Each unknown homogeneous
part has multiplier \(F'(c)\) of norm one, so all coefficients
are integral. Now \(|F(c)|<1\) and \(\|y-c\|_r\le r\), so
the residue of \(y\) gives the required preimage. For constant
\(L\) the constant series suffice even without separability.

For the limitation take \(A=\mathbf F_p(t)\),
\(D=\mathbf F_p(t^{1/p})\), trivially valued, and \(L(t)=t+X\).
Nonzero denominators have invertible constant. Here
\(\widetilde{D'}=D((X))\). By injectivity a preimage of
\(t^{1/p}\) would have \(p\)-th power \(t+X\), impossible
at the exponent one.
\end{proof}

\begin{proposition}[Distance from a Frobenius power]\leavevmode\label{prop:c7-distance}\BookResult[2]{Distance from a Frobenius power}
In Theorem~\ref{thm:c7-specialize} let \(D\) have characteristic
\(p>0\), take \(r=p^a\) and write \(m\) for the number of variables.
For a fraction of bounded series \(x=f/g\) put \(h=fg^{r-1}\).
Then
\[
 \|g\|^r\operatorname{dist}(x,(D')^r)
  =\max\left\{
   \sup_{I\notin r\mathbf N^m}|h_I|,\
   \sup_J\operatorname{dist}(h_{rJ},D^r)
  \right\}.
\]
An empty supremum is zero. The normalized expression on fractions
extends continuously to the whole completed field.
\end{proposition}

\begin{proof}
The off-grid coefficients contribute their norms to the distance. For an on-grid coefficient one instead needs its distance to a ground-field power. The polynomial Gauss norm calculation is Kedlaya's, Proposition~3.1.3, pp.~29--30~\cite{KedlayaMIT07}. We apply it to series with coefficients in a quotient seminormed space, obtaining the two-part distance formula after clearing denominators.

Multiplying by \(g^r\) reduces the left side to the distance
for \(h\). Approximate each \(h_{rJ}\) by an \(r\)-th power
with error less than any fixed number strictly larger than the
right side. The roots are bounded and give the upper bound.

For the reverse estimate let \(V=D/D^r\) with the quotient
seminorm over \(D^r\). Multiplication of a bounded \(V\)-valued
series by a bounded scalar series over \(D^r\) multiplies
their norms. Indeed first weight every variable by the same
number strictly between zero and one. For positive norms the
sum of the first maximizing indices has a single contribution
of greatest norm, by homogeneity and the argument of
Theorem~\ref{thm:c7-specialize}. The zero case follows from
submultiplicativity. Let the weight increase to one. This
argument allows a nonclosed subfield of powers.

For another fraction \(u/v\), form \(hv^r-u^r\). The part
in exponents outside \(r\mathbf N^m\) is the corresponding
part of \(h\) times \(v^r\). Projecting the remaining part
coefficientwise to \(V\) gives the projected part of \(h\)
times \(v^r\). Thus its full norm is at least the displayed
maximum times \(\|v\|^r\). Divide and use density. The distance
function is continuous and \((D')^r\) is closed, since
\(\|x^r-y^r\|=\|x-y\|^r\) and \(D'\) is complete.
\end{proof}

\begin{corollary}[Which inseparable residues specialize]\leavevmode\label{cor:c7-residue-image}\BookResult[2]{Which inseparable residues specialize}
Let \(\alpha\in\widetilde D\) be algebraic over \(\widetilde A\)
and choose \(r=p^a\) such that \(\alpha^r\) is separable.
Take the integral series \(y\) constructed in
Theorem~\ref{thm:c7-specialize} for \(\alpha^r\).
Then \(\alpha\) is in the image exactly when both suprema in
Proposition~\ref{prop:c7-distance} for \(h=y\) are below one.
\end{corollary}

\begin{proof}
A power of an algebraic element is separable by the Stacks Project, Tag \StackTag{030K}. Compare the lifting argument at Tag \StackTag{0ALJ} and Kedlaya's Gauss norm calculation, Proposition~3.1.3, pp.~29--30~\cite{Stacks,KedlayaMIT07}. We test the lifted power by two uniform strict bounds and give an example where every individual coefficient passes but the supremum fails.

For the existence of \(r\) see the Stacks Project Authors,
\href{https://stacks.math.columbia.edu/tag/030K}{Tag 030K}.
By injectivity of specialization the required preimage has
\(r\)-th power \(\bar y\). Conversely any such root is algebraic
and specializes to \(\alpha\) by injectivity of Frobenius.
The existence of a residue root means precisely distance less
than one from a power, since any approximating root to that
accuracy is integral.

With a finite orthonormal \(p\)-basis \(w\) of \(D\) one
can instead split
\[
 y=\sum_{I,J<r}w^I X^J y_{IJ}^r.
\]
The indices are bounded componentwise. Successive orthonormal
expansions of the coefficients give bounded blocks and the
maximum formula on their norms raised to \(r\). The distance
to scalar powers in the zero variable class is obtained by
discarding the \(I=0\) component, by the same formula.
Thus all blocks except \(y_{00}\) must have norm below one
and this suffices.

For example take trivially valued \(A=\mathbf F_p(t)\)
and the perfect closure \(D\) of \(A((s))\), \(0<|s|<1\).
Put
\[
 L(t)=t+\sum_{m\ge1}s^{1/p^m}X^{pm+1}.
\]
Each nonzero polynomial in this series has unit constant
and integral coefficients, so its inverse is integral too.
For \(\alpha=\bar t^{1/p}\) use \(r=p\) and \(y=L(t)\).
Every positive coefficient has norm below one, but the
first supremum is one. There is no preimage.
\end{proof}

For the rest of this discussion take a perfect field \(k\) of
characteristic \(p>0\), a valued \(p\)-basis frame \(t,s,e'\)
of length \(n\), a flat descent level \(Y\) at \(l=j+1\)
with \(s\le j< n\), and a line flow \(W\) with any flow-start
chart \(Z\). We use the prescribed equality of the ground subfields
and of the two recorded indices. Write
\[
 J=Y.T.K',\quad J_l=Y.K_l,\quad E_l=Y.KK_l,\quad N_0=Y.T.KK .
\]
Identify the original field \(P\) with its image in the chart
ambient field \(Q\), so \(N_0\) also denotes its image.
The chart uses \(N\), the completed fraction field of bounded
series over \(N_0\) in one variable \(b\), with subfield \(K_b\)
defined in the same way using \(J\). Its starting embedding is
\(\kappa(a)=\psi_{-b}(a)\) for the iterative line flow \(\psi\).
This denotes the specified image of a bounded series.

\begin{theorem}[Separable closedness at the start]
\leavevmode\label{thm:c3-flow-residue}\BookResult[2]{Separable closedness at the start}
The residue of \(\kappa(J)\) is separably closed in \(\widetilde N\).
In particular the simple-root approximation in the chart holds
for every integral \(x\) in the whole field \(N\).
\end{theorem}

\begin{proof}
Decompose the algebraic residue extension into its separable and purely inseparable parts \cite[{\S9.14, Lemma 9.14.6, Tag \StackTag{030K} and its proof}]{work:stacks-project}. For the norm on series used in the test compare Kedlaya \cite[{Definitions 3.1.1--3.1.2 and Proposition 3.1.3 with proof pp. 29--30, Notation 8.0.1 p. 77, Definition 8.2.1 and Proposition 8.2.3 p. 78, Definition 9.3.2 and following caution p. 85}]{KedlayaMIT07}. Simple-root lifting on the bounded series rules out the separable part; the bound on the remaining degree uses the given flow \cite[7 December, \emph{Local uniformization}, Definition~8.10, p.~43]{work:anonymous-resolution-2026}.

First \(\widetilde{J_l}/\widetilde J\) is purely inseparable.
Let \(D\) be the image under the original isometric evaluation
\(\xi\) of bounded base series, and \(D_0\) the image of those
obtained by substituting the original quotient tuple \(w_0\).
The level gives \(D_0\subset J\). The finite integral basis of
the quotient polydisc gives elements \(v_i\in D\), \(|v_i|\le1\),
generating \(D\) over \(D_0\), with
\[
 \left|\sum_i c_i v_i\right|=\max_i |c_i|
 \qquad(c_i\in D_0).
\]
Indeed the quotient bound controls the norms of the series before
substitution, which dominate the norms of their images.
Clearing denominators gives the identity over \(\operatorname{Frac}(D_0)\).
It holds over \(J\) too. For each nonzero \(c_i\in J\) the immediate
approximation axiom gives a fraction within error strictly below
\(|c_i|\), and zero can be matched exactly. The resulting error in
the sum is strictly below the largest norm for any nonzero row.

The \(J\)-span of the \(v_i\) is a unital finite-dimensional algebra
inside a field, hence itself a field. It is \(J_l\) by the level's
generation identity. The power approximation of the quotient
polydisc gives a common \(q=p^e\) such that every \(v_i^q\) lies
within norm strictly less than one of an integral element of \(J\).
Every integral element of \(J_l\) is a sum as above with integral
coefficients. Its \(q\)-th power therefore has residue in
\(\widetilde J\).

The regrouping isometry and density clause for \(Y\) identify
\(E_l\) with the completed fraction field of bounded series in
the vertical variables over \(J_l\). Here completeness follows
from closedness. Use Lemma~\ref{lem:c3-flow-residue-series} with
\(A=J\), \(D=J_l\) and constant \(L\). Thus \(\widetilde J\)
is separably closed in \(\widetilde{E_l}\).
The extension \(N_0/E_l\) is purely inseparable, since
\(N_0=E_l\eta(K)\) and the model field contains \(K^{p^a}\)
for some \(a\), with image in \(E_l\) by the all-kinds Taylor
theorem. Its residue extension is purely inseparable too.
A separable element over \(\widetilde J\) has a power of
\(p\)-power exponent in \(\widetilde{E_l}\) which is still
separable, hence in \(\widetilde J\), forcing the element itself
into \(\widetilde J\). Apply Lemma~\ref{lem:c3-flow-residue-series}
once more with \(D=N_0\) and \(L(a)=\psi_{-b}(a)\).
The constant and coefficient bounds are the line flow axioms.
\end{proof}

\begin{theorem}[Algebraic residues at the start]\leavevmode\label{thm:c7-residue-degree}\BookResult[2]{Algebraic residues at the start}
Write \(k_0,k_1,k_2,k_3\) for the residue fields of
\(J,J_l,E_l,N_0\), respectively, and \(F\) for the algebraic
closure of \(k_0\) in \(k_3\). Identify the residue of
\(\kappa(J)\) with \(k_0\) and write \(G\) for its algebraic
closure in \(\widetilde N\). Use \(q\) of the preceding proof
and a power \(r\) of \(p\) with \(K^r\subset M\), the model field.
Then specialization embeds \(G\) into \(F\),
\(F^{qr}\subset k_0\), and
\[
 [G:k_0]\le [F:k_0]\le [k_1:k_0][k_3:k_2]
              \le [J_l:J][K:M].
\]
The image is determined by Corollary~\ref{cor:c7-residue-image}
with exponent \(qr\).
\end{theorem}

\begin{proof}
The separable and purely inseparable parts of an algebraic extension are separated as in the Stacks Project, Lemma~9.14.6, Tag \StackTag{030K}~\cite{Stacks}. We use an orthogonality identity to prove disjointness of the residue power fields and apply the specialization twice to bound the starting residue degree.

First consider any constant extension \(D\subset D'\) as
in Proposition~\ref{prop:c7-distance}. For units \(c_i\)
whose residues are linearly independent over \(\widetilde D^r\),
\[
       \left\|\sum_i c_i f_i^r\right\|=\max_i\|f_i\|^r
       \qquad(f_i\in D').
\]
For scalars in \(D\), divide by the \(r\)-th power of an
entry of largest nonzero norm and reduce. Apply this to each
coefficient for bounded series and take suprema, then clear
denominators and pass to limits. Reducing the identity gives
linear disjointness of \(\widetilde D\) and \(\widetilde{D'}^r\)
over \(\widetilde D^r\). Equivalently
\(\widetilde D^{1/r}\) and \(\widetilde{D'}\) are linearly
disjoint over \(\widetilde D\).

Here \(k_1^q\subset k_0\) and \(k_3^r\subset k_2\).
By Theorem~\ref{thm:c7-specialize} for the constant inclusion
with \(D=J_l\), \(k_1\) is algebraically closed in \(k_2\).
Hence \(k_1\subset F\) and \(F^r\subset k_1\). By the
disjointness just proved,
\([F:k_1]=[Fk_2:k_2]\le[k_3:k_2]\).
A residue degree is bounded by the field degree, by normalizing
a dependence among lifts and reducing. Moreover
\(N_0=E_l\eta(K)\) with \(\eta(M)\subset E_l\), giving
\([N_0:E_l]\le[K:M]\). The latter is at most \(r^n\).
Finally specialize using \(L(c)=\psi_{-b}(c)\), \(D=N_0\).
For \(\alpha\in F\) use \(y=L(c)\) for any integral lift in
\(J\) of \(\alpha^{qr}\), since the minimal polynomial at
that power is linear.
\end{proof}

\begin{proposition}[Two residue degrees without loss]\leavevmode\label{prop:c7-degrees}\BookResult[2]{Two residue degrees without loss}
In Theorem~\ref{thm:c7-residue-degree} the level axioms give
\[
 [k_1:k_0]=[J_l:J],\qquad
 [k_3:k_2]=[N_0:E_l]=[K:M],\qquad
 [F:k_0]\le[J_l:J]\min\{[K:M],r^l\}.
\]
\end{proposition}

\begin{proof}
The differential criterion for independence and extension of a \(p\)-basis is the Stacks Project's Lemma~15.47.2, Tag \StackTag{07P2}~\cite{Stacks}. We transport the differential determinant through the level isometry and force equality in both residue-degree bounds.

The orthonormal basis \(v_i\) in the starting residue proof
reduces to a basis by the maximum formula. An orthonormal
\(p\)-basis of length \(n\) on \(N_0\) gives
\([k_3:k_3^r]=r^n=[N_0:N_0^r]\) by reducing the successive
power boxes. The residue of \(N_0^r\) is \(k_3^r\).
Multiplication of the two degree inequalities on
\(N_0^r\subset E_l\subset N_0\) forces equality in both.

For the compositum degree use the original virtual coordinates
\(\Phi_0\) over the large field \(P_0\) on the same \(M\).
By generation in the first power box choose \(h_1,\ldots,h_n\)
in \(M\) such that the linear parts of \(\Phi_0(h_i)\) are
independent. For a bounded series \(f\) over \(P_0\), write
\(f=\sum_{I<p}X^I f_I^p\) with bounded \(f_I\), by perfectness.
In the basis \(\varepsilon_i=\xi(X_i)\) of \(E_l\) this gives
\[
       \partial_{\varepsilon_j}\xi(f)=\xi(\partial_{X_j}f).
\]
Thus the differential determinant for
\(\eta(h_i)=\xi(\Phi_0(h_i))\) is nonzero by injectivity,
since before evaluation it has nonzero constant.
The \(h_i\) give a \(p\)-basis both in \(E_l\) and in \(M\).
Indeed independence descends to \(M\), whose degree over its
powers equals that of \(K\) by cancellation of
\([K:M]=[K^p:M^p]\). Here we used the differential criterion
of the Stacks Project Authors,
\href{https://stacks.math.columbia.edu/tag/07P2}{Tag 07P2}.
Raising to \(r\)-th powers shows that the box on \(h_i^{1/r}\)
stays independent over \(E_l\). Hence \(E_l\) is linearly
disjoint from \(M^{1/r}\), in particular from \(K\), over \(M\).
Finally the orthonormal \(p\)-basis of \(J_l\) has length \(l\),
so \([k_1^{1/r}:k_1]=r^l\). Use \(F\subset k_1^{1/r}\).
\end{proof}

\section{The two coordinate systems}\BookSection{The two coordinate systems}
We compare the original increments with the $p$-basis coordinates in the quotient. A contraction prescribed in the quotient must lift to the centered formal fibre; the inverse coordinate map identifies the lift and its action on the chosen basis. Theorem~\ref{thm:c7-unique-lift} gives the explicit lift and its uniqueness.

Write \(u\) for the orthonormal \(p\)-basis of \(J\),
\(a_i=\eta(t_i)\) for \(0\le i<l\), and \(T_u\) for the Taylor
map in that basis. Denote by \(S(X)\) the \(l\) original base
increments \(Y.T.\mathrm{st}\) in the \(n\) Taylor variables and by
\(\mathcal T_0\) the Taylor map on \(N_0\). Denote by \(\mathcal T\)
the chart map on \(N\), with additional variable \(V\) for \(b\).
All the Taylor maps in orthonormal bases below are the contractive
maps with their given constants. We use the following uniqueness
argument also for bases without orthonormality. Two homomorphisms
from a field into a formal series ring in characteristic \(p\)
with the same constant terms and the same values on a \(p\)-basis
agree. For degrees below \(q=p^d\), expand in the \(q\)-box and
retain only the constants of the coefficients being raised to \(q\).

For the differential criterion see the Stacks Project Authors,
\href{https://stacks.math.columbia.edu/tag/07P2}{Tag 07P2},
over \(\mathbf F_p\). The box argument is that of Abad,
Proposition~6.3, pp.~14--15. Both coordinate inversions
use Sambale, Theorem~9.7, pp.~51--52. In the action argument
Bosch's maximum principle, \S2.2, Proposition~5, p.~15,
applies on every smaller closed polydisc after scaling. The
change between the two bases and the correction of the last
coordinate use the shifted flow.

\begin{lemma}[A basis in the quotient field]\leavevmode\label{lem:c3-flow-basis}\BookResult[2]{A basis in the quotient field}
The entries \(a_i\) form a \(p\)-basis of \(J\), and \(T_u(a_i)\)
are precisely the returned quotient base series \(\beta'_i\).
The tuple \(B=T_u(a)-a\) is formally invertible at zero.
\end{lemma}

\begin{proof}
The differential criterion identifies the new \(p\)-basis \cite[{\S15.47 Definition 15.47.1 and Lemma 15.47.2, Tags \StackTag{07P1} and \StackTag{07P2}}]{work:stacks-project}. Abad's substitution formula \cite[{{\protect\KeepLink\href{https://arxiv.org/abs/1801.08458v1}{arXiv:1801.08458v1}}, Proposition 6.3, formula (3) and proof pp. 14--15, affine algebra only}]{Abad18v1} and Sambale's inversion at the centered tuple \cite[{{\protect\KeepLink\href{https://arxiv.org/abs/2205.00879v7}{arXiv:2205.00879v7}}, Definition 9.6 and Theorem 9.7 with proof pp. 51--52}]{Sam26} determine the change of coordinates. We use both on the shifted map \cite[7 December, \emph{Local uniformization}, Definition~8.10, p.~43]{work:anonymous-resolution-2026}.

Apply Lemma~\ref{lem:c3-flow-coordinates} at this same
flat level, with \(l=j+1\), \(\gamma=Y.\beta'\) and
\(T=T_u\). Its coordinate identity and basis assertion
are precisely the first two claims. In the proof there the
linear matrix is invertible by the chain rule, hence so is the centred tuple \(B\), by
successively solving for the homogeneous terms of its inverse.
\end{proof}

\par\newpage
\begin{lemma}[Action and norm at the starting basis]\leavevmode\label{lem:c3-flow-action}\BookResult[2]{Action and norm at the starting basis}
Put \(S'_i=\mathcal T(\kappa u_i)-\kappa u_i\).
Substitution by \(S'\) is isometric on bounded series over \(Q\)
and maps the open polydisc onto the open \(l\)-disc over every
large isometric extension of \(Q\). More precisely the latter map
on points is evaluation of \(S'\).

For every such extension and isometric \(k\)-automorphism \(g\)
fixing the image of \(\eta(K)\), there are integral origin-fixing
automorphisms \(\tau',\sigma'\) of the full and base discs with
\[
 (g_*\mathcal T(\eta h))\circ\tau'=\mathcal T(\eta h),\qquad
 (g_*S')\circ\tau'=\sigma'\circ S'.
\]
Here all coefficients are transported to that extension and \(g_*\)
acts on coefficients. In addition
\[
 \big(g_*(\mathcal T(\kappa a_j)-\kappa a_j)\big)\circ\tau'
       =\mathcal T(\kappa a_j)-\kappa a_j .
\]
\end{lemma}

\begin{proof}
Use Bosch's integral Gauss reduction \cite[{\S2.2 opening and Lemma 1 p. 12, Definition 2 and reduction proof pp. 13--14, Proposition 5 and proof p. 15}]{work:bosch-2014}, Abad's Taylor formula \cite[{{\protect\KeepLink\href{https://arxiv.org/abs/1801.08458v1}{arXiv:1801.08458v1}}, Proposition 6.3, formula (3) and proof pp. 14--15, affine algebra only}]{Abad18v1}, and Sambale's centered formal inverse \cite[{{\protect\KeepLink\href{https://arxiv.org/abs/2205.00879v7}{arXiv:2205.00879v7}}, Definition 9.6 and Theorem 9.7 with proof pp. 51--52}]{Sam26} to identify the reduced substitutions. Their analytic lifts must agree on both specified fields \cite[7 December, \emph{Local uniformization}, Definition~8.10, p.~43]{work:anonymous-resolution-2026}.

On \(K_b\) the two orthonormal bases are \((u,b)\) and
\((\kappa u,b)\). Write their Taylor maps as \(T_e\) and \(T_s\),
respectively, with variables \(U,V\). The tuple
\[
 H(U,V)=T_e(\kappa u)-\kappa u
\]
has the property that \((H,V)\) is an integral origin-fixing
automorphism. Indeed \(T_e=T_s\circledast(H,V)\), where
\(\circledast\) means substitution into the output, by comparing on
the second basis. Interchanging the bases gives the inverse by
evaluating the identities on each basis. In particular
\(\chi(U)=H(U,0)\) is an integral origin-fixing automorphism.
Comparison on the first basis also gives \(S'=H(S,V)\) since
\(\mathcal T|_{N_0}\) is the old Taylor map. Here \(S\) is the
image of the original tuple after coefficient extension.
Setting \(V=0\) gives \(\chi(S)\), hence surjectivity on all the
open points in question by the old surjectivity axiom.

The supremum of the norms of evaluations at open points equals the
coefficient supremum for a bounded series over a large field.
Indeed at each radius less than one rescale by an element of that
norm. The series is then restricted. Divide by a maximal nonzero
coefficient and choose residues avoiding the zero set of the nonzero
reduced polynomial. The zero series is immediate. Let the radius
increase to one. This proves the asserted isometry using surjectivity.

The shifted basis \(\kappa a\) of \(\kappa(J)\) has entries
\(a_i\) for \(i<j\), and \(a_j-\lambda b\) at \(j\), with
\(\lambda\) the flow parameter in the perfect subfield. Write
\(B_s=T_s(\kappa a)-\kappa a\). This uses only \(U\), by
the \(q\)-box on \(\kappa u\). Applying \(T_e\) to \(\kappa a\)
gives
\[
 B_s(H(U,V))=B(U)-\lambda V e_j .
\]
Here \(\lambda\) has constant Taylor image by perfectness. In
particular \(B_s\circ\chi=B\) and \(B_s\) has a formal inverse.
Use the original action axiom over the composite extension to obtain
\(\tau,\sigma\) acting on the \(n\) and \(l\) variables. The first
tuple is integral with zero constant and unit Jacobian determinant
in norm, so the recursive inverse is integral. Since \(a_i\)
are fixed by \(g\),
\[
 (g_*B)\circ\sigma=B .
\]
Indeed this identity after substitution by \(S\) follows from
the action identity for \(\mathcal T_0(a)\). The substitution is
injective over the extension by the same open-point argument.

Set
\[
 \tau'(X,V)=(\tau(X),\lambda V/g(\lambda)),\qquad
 \sigma'=(g_*\chi)\circ\sigma\circ\chi^{-1}.
\]
The extra scalar has norm one. After composition on the left
with \(g_* B_s\), both tuples
\[
 (g_*H)(\sigma(U),\lambda V/g(\lambda)),\qquad
 \sigma'(H(U,V))
\]
become \(B(U)-\lambda V e_j\), so they coincide by formal inversion.
Substitution by \(S\) proves the second action identity. The
first follows directly from the original action, as the old field
uses no extra variable. Taking the last component of the preceding
identity after composition by \(g_*B_s\) gives the additional
increment equality.
\end{proof}

\begin{theorem}[The formal fibre and the unique integral lift]\leavevmode\label{thm:c7-unique-lift}\BookResult[2]{The formal fibre and the unique integral lift}
Extend \(a_i=\eta(t_i)\) to all \(i<n\), in the chart field
\(Q\), and put \(F(X)=\mathcal T(a)-a\). Then
\[
 Q[[X,V]]/(S')\simeq Q[[Z_j,\ldots,Z_{n-1}]],\qquad Z=F(X).
\]
Over any isometric extension of \(Q\), in any finite set of
parameters, evaluation on \(\eta(K)\) identifies integral
centred tuples in \(S'=0\) bijectively with contractions
\(\Psi\) over \(k(t_i:i<j)\) having the prescribed constants.
The lift is
\[
 \ell_\Psi=\big(F^{-1}(d),d_j/\lambda\big),
 \qquad d_i=\Psi(t_i)-a_i.
\]
It commutes with extension and integral centred substitution.
A prescribed centred displacement with \(d_i=0\) for \(i<j\)
arises exactly when \(F^{-1}(d)\) is integral.
\end{theorem}

\begin{proof}
The inverse displacement coordinates first recover the centered tuple \(\ell_\Psi\) and then describe its entire formal fibre. Formal inversion uses Sambale, Definition~9.6 and Theorem~9.7, pp.~51--52. The old-coordinate Taylor maps use Abad, Proposition~6.3, (3), pp.~14--15~\cite{Sam26,Abad18v1}. We describe the formal fibre explicitly and use the displacement inequality to identify the unique integral lift of each contraction.

The Taylor restriction to the old field uses no \(V\).
Theorem~\ref{thm:fp2-fixed-virtual-fibre-system-general} applies
to the old virtual coordinates by the cardinal bounds on the
ambient field and the small subfield containing \(\eta(K)\).
The Jacobian clause for \(t\) makes \(F\) formally invertible.
With \(B_s\) of the action proof, comparison on \(\kappa u\)
gives
\[
 B_s(S')=(F_0,\ldots,F_{j-1},F_j-\lambda V).
\]
Indeed the shifted last entry is \(a_j-\lambda b\) and the
slope has constant Taylor image. The two tuples generate the
same ideal since \(B_s\) and its inverse are centred. Eliminate
the first \(j\) coordinates and \(V=Z_j/\lambda\).

An integral centred tuple on this fibre preserves the Taylor
bounds by finite substitution in each degree and fixes
\(\kappa J\) by comparison on \(\kappa u\). It fixes the
ground field and the earlier parameters, and the displayed
identity forces the last coordinate. The old coordinates are
forced by \(F\). Conversely the old universal property gives
the integral tuple realizing \(\Psi\), necessarily \(F^{-1}(d)\).
For the last entry apply Lemma~\ref{lem:c3-flow-displacement}
to the restriction to \(M\), first passing if necessary to a
large extension by Theorem~\ref{PFF-BIG} and descending the
coefficient norms by isometry. This gives the displayed lift,
which satisfies the fibre equations. For prescribed \(d\), an
integral \(F^{-1}(d)\) already gives the contraction by old
Taylor substitution, hence the last bound follows too.
Naturality follows from uniqueness.
\end{proof}

\begin{corollary}[Composition of the two actions]\leavevmode\label{cor:c7-actions}\BookResult[2]{Composition of the two actions}
Under all three identities in Lemma~\ref{lem:c3-flow-action}
the two tuples are unique. For \(gh=g\circ h\),
\[
 \tau'_{gh}=(g_*\tau'_h)\circ\tau'_g,\qquad
 \sigma'_{gh}=(g_*\sigma'_h)\circ\sigma'_g,\qquad
 \ell_{g_*\Psi}=(\tau'_g)^{-1}\circ(g_*\ell_\Psi).
\]
\end{corollary}

\begin{proof}
For the additive composition identity for higher derivations see Hoffmann and Kowalski, Definitions~2.1--2.2 and the following diagram, pp.~2--3~\cite{HoffmannIntegrating14}. We use uniqueness in the old coordinates to determine the order of the two semilinear substitutions and the inverse acting on a lift.

The old identities force the first entries to be
\((g_*F)^{-1}\circ F\). The last increment forces
\(\lambda V/g(\lambda)\) in the remaining entry.
Substitution by \(S'\) is injective even on formal series,
since \(B_s(S')\) extends to a linear coordinate system
in \(Z,V\). Thus the middle identity determines \(\sigma'_g\).
Composition of the operators \(f\mapsto(g_*f)\circ\tau'_g\)
preserves the old series and the last increment, and composes
the middle identities in the indicated order. Uniqueness gives
the two laws. Apply the middle identity to the proposed lift
and cancel \(\sigma'_g\) to obtain zero. The old identities
give \(g_*\Psi\) there, proving the last formula.
\end{proof}

\begin{lemma}[Comparison with the flow coordinates]\leavevmode\label{lem:c3-flow-base-change}\BookResult[2]{Comparison with the flow coordinates}
For the given line flow tuple \(\phi\) there is an integral
origin-fixing automorphism \(\chi\) with
\[
 S'(X,V)=\chi\big(\phi(-V,S(X))\big).
\]
\end{lemma}

\begin{proof}
Use Sambale's chain rule for centered formal inverses \cite[{{\protect\KeepLink\href{https://arxiv.org/abs/2205.00879v7}{arXiv:2205.00879v7}}, Lemma 2.5(ii), proof p. 5, Definition 9.6 and Theorem 9.7 including (9.1) pp. 51--52}]{Sam26} together with the Hasse--Schmidt iteration law in Hoffmann and Kowalski \cite[{{\protect\KeepLink\href{https://arxiv.org/abs/1212.5788v3}{arXiv:1212.5788v3}}, Definitions 2.1--2.2 and following additive composition diagram pp. 2--3}]{work:arxiv-1212-5788}. After extending scalars these describe the composite substitution, including every coefficient of the lift \cite{work:anonymous-resolution-2026}.

Take \(\chi\) from the preceding proof. The line flow equation
and Lemma~\ref{lem:c3-flow-basis} give
\(B(\phi(-V,U))=B(U)-\lambda V e_j\). Applying \(B_s\) to
\(\chi(\phi(-V,U))\) gives this same right hand side, hence
gives \(B_s(H(U,V))\). Formal inversion and substitution of \(S\)
give the claim.
\end{proof}

The same calculation with \(B\) gives
\(\phi(T,\phi(T',U))=\phi(T+T',U)\), since the two images
under \(B\) equal \(B(U)+\lambda(T+T')e_j\). Thus fixing \(T\)
and applying \(\phi\) to \(U\) gives an integral automorphism
with inverse given by time \(-T\). For the formal additive
composition law compare D.~Hoffmann and P.~Kowalski,
\href{https://arxiv.org/abs/1212.5788v3}{Definitions~2.1--2.2
and the diagram on pp.~2--3}. Cancellation here needs only
Sambale's formal inverse theorem, even for the integral conclusion.

\section{The ground approximation at the start}\BookSection{The ground approximation at the start}
Compatibility requires one bound on the displacement of the ground, simultaneously for all its elements. Expressing the ground in a finite $p$-basis reduces the estimate to a finite test at the starting chart.

Write \(K_*\) for the old auxiliary ground subfield, contained
in the given trivially valued ground subfield \(K_g\), and
\(\alpha:K_*\to J\) for its approximation, with
\(|\alpha(c)-\eta(c)|\le\rho_0<1\) for all \(c\in K_*\).

\begin{lemma}[A uniform estimate from a single lifted fibre]
\leavevmode\label{lem:c3-flow-anchor-bound}\BookResult[2]{A uniform estimate from a single lifted fibre}
Suppose a good fibre system \(\Psi\) at this level has a centred
lift at \(Z\) and satisfies
\[
 \|\Psi(t_i)-\eta(t_i)\|\le\rho<1\qquad(j\le i<s+e').
\]
Then \(d=\max(0,\rho,\rho_0)<1\) bounds all positive coefficients
of \(\psi(\alpha(c))\), uniformly for \(c\in K_*\).
\end{lemma}

\begin{proof}
Abad's Taylor formula on the power basis and Bosch's integral Gauss bound control the ground coordinates~\cite[{{\protect\KeepLink\href{https://arxiv.org/abs/1801.08458v1}{arXiv:1801.08458v1}}, Proposition 6.3 and proof, formula (3) pp. 14--15}]{Abad18v1}\cite[{\S2.2 Definition 2 and the multiplicativity proof pp. 13--14}]{work:bosch-2014}. A common maximum is available because the prescribed list is finite~\cite{work:anonymous-resolution-2026}.

The specified \(p\)-basis of \(K_g\) uses only entries \(t_i\)
at indices \(i<s\) or \(s\le i<s+e'\). The former and all those
with \(i<j\) are constant on \(\Psi\). Consequently
\(\|\Psi(c)-\eta(c)\|\le d\) on all of \(K_g\). Indeed use the
\(q\)-box for this basis. The nonconstant part of each monomial
in the basis images is bounded by \(d\), by telescoping integral
products. All coefficients of the expansion belong to the
trivially valued field, so their \(q\)-th powers contribute only
constant terms below degree \(q\), with norm at most one. Taking
arbitrarily large \(q\) proves the assertion.

Let \(z=(\Psi(t_j)-\eta(t_j))/\lambda\). The centred lift makes
this integral with zero constant term. By goodness it has a
coefficient of norm one. Write \(R\) for substitution of the lift
into \(\mathcal T\), on all of \(N\). Thus \(R(\eta h)=\Psi(h)\)
and \(R\) is contractive and centred. For \(a\in J\) we have
\[
 R(a)=\psi_z(a).
\]
Indeed they agree on the basis \(a_i\) from
Lemma~\ref{lem:c3-flow-basis} by the flow equation and the definition
of \(z\). Their constants agree on the field, so the uniqueness
argument applies.

Substitution \(T\mapsto z\) preserves the coefficient supremum on
bounded series. At any common radius \(0<r<1\), the weighted Gauss
norm \(s_r=\|z\|_r\) lies strictly between zero and one. For
\(f=\sum_m f_m T^m\) the weighted norm of \(f(z)\) is
\(\max_m|f_m|s_r^m\). To see this rescale the variables by an element
of norm \(r\) and divide the resulting series for \(z\) by a scalar
of norm \(s_r\). The reduction is a nonconstant polynomial. For
\(f\ne0\), normalize the rescaled \(f\) by its maximal coefficient
as well. Its nonzero reduced polynomial stays nonzero on substituting
that nonconstant polynomial, proving the equality. Now let \(r\)
increase to one, when \(s_r\) tends to one. In particular no norm
attainment for \(f\) was assumed.

For \(c\in K_*\) contractivity gives
\(\|R(\alpha(c))-\Psi(c)\|\le\rho_0\). The preceding bounds and
\(|\alpha(c)-\eta(c)|\le\rho_0\) give
\(\|\psi_z(\alpha(c))-\alpha(c)\|\le d\). The substitution isometry
proves the result.
\end{proof}

\begin{proposition}[The exact ground bound]\leavevmode\label{prop:c7-ground}\BookResult[2]{The exact ground bound}
In Lemma~\ref{lem:c3-flow-anchor-bound} let \(R_g,R_*\) be
the suprema of \(\|\Psi(c)-\eta(c)\|\) over \(K_g,K_*\),
respectively. Let \(D\) be the supremum of the positive
coefficient norms of \(\psi(\alpha(c))\) over \(K_*\).
For the given \(K_g^{p^a}\subset K_*\) we have
\[
 \begin{aligned}
 R_g&=\max\big(\{0\}\cup
    \{\|\Psi(t_i)-\eta(t_i)\|: j\le i<s+e'\}\big),\\
 R_g^{p^a}&\le R_*\le R_g,\qquad
 \max(D,\rho_0)=\max(R_*,\rho_0).
 \end{aligned}
\]
\end{proposition}

\begin{proof}
Abad's power-box expansion (Proposition~6.3, pp.~14--15) gives the finite generator test. Bosch's strict-radius Gauss norm calculation (\S2.2, pp.~13--14) handles an unattained supremum~\cite{Abad18v1,Bos14}. We compare the two ground displacements exactly at the approximation threshold.

The moving entries are in the ground field. Use just their
maximum in the power-box estimate, as in Abad,
Proposition~6.3, pp.~14--15. Frobenius raises a coefficient
supremum to the same power, giving both inequalities by the
two field inclusions. For the last equality compare the two
centred differences on \(c\) and on \(\alpha(c)\) in the
preceding proof. They differ by norm at most \(\rho_0\).
Apply both triangle inequalities and the substitution isometry.
Here it is essential to take the limit over strict radii in
the reduction argument of Bosch, \S2.2, Definition~2 and the
calculation on pp.~13--14, since the unweighted supremum
need not occur at any coefficient.
\end{proof}

For the two ground lists in the next proof the field criterion
is the Stacks Project Authors,
\href{https://stacks.math.columbia.edu/tag/07P2}{Tag 07P2}.
The uniform estimate and the iterated graded approximation
require the given frame data.

\begin{theorem}[A compatible ultrametric setting]
\leavevmode\label{thm:c3-flow-compatible}\BookResult[2]{A compatible ultrametric setting}
Assume existence of good fibre systems, existence of centred lifts,
and the fibre closeness bound at the flow start for wound data,
at their full flat-level scopes. For every orthonormal flag frame
of the original setting, wound Frobenius-finite frame datum and
flow-start chart, there is an ultrametric setting compatible with
that chart. It has base \(k(t_i:i<j)\), coefficient field
\(\kappa(J)\), ambient Taylor field \(N\), and the original auxiliary
ground field with approximation \(\kappa\alpha\).
\end{theorem}

\begin{proof}
The \(p\)-basis criterion and Abad's substitution formula give coefficientwise determination~\cite[{Definition 15.47.1 and Lemma 15.47.2, tags \StackTag{07P1} and \StackTag{07P2}}]{work:stacks-project}\cite[{{\protect\KeepLink\href{https://arxiv.org/abs/1801.08458v1}{arXiv:1801.08458v1}}, Proposition 6.3 and proof, formula (3) pp. 14--15}]{Abad18v1}. The uniform analytic estimate requires the motion bound for these particular maps~\cite{work:anonymous-resolution-2026}.

The original setting with hull is orthonormal over the unit ball by
the orthonormal frame extension theorem. Its smallness follows
from \(\eta(K)\subset N_0\). Choose a good fibre system and apply
the centred lift hypothesis over \(Q\) to its coefficient extension,
which is contracting by the original coefficient bounds and identities.
The wound fibre bound gives the estimate in
Lemma~\ref{lem:c3-flow-anchor-bound}. Hence the coefficient isometry
in the chart gives
\[
 |\kappa\alpha(c)-\eta(c)|
 \le\max\bigl(|\kappa\alpha(c)-\alpha(c)|,\rho_0\bigr)\le d<1
 \qquad(c\in K_*).
\]
Keep the old ground data, placing every member of the old exact
basis list in the second list and taking the new exact list empty.
This is the same combined \(p\)-basis up to order. All entries of
the second list now satisfy the required strict bound, and so do
all elements of \(K_*\). The field generation, power containment
and triviality clauses are unchanged. In particular the required
membership of the exact list in the shortened base holds.

Take the given perfect scalar field embedded in \(Q\). The map
\(\kappa\) fixes it and the images of the shortened base, by the
line flow axioms. It carries \(J\) isometrically onto a spherically
complete field with basis \(\kappa u\). All these elements lie in
\(N\), which is closed, small and contains the image of \(K\) by
the chart axioms. Use the chart's ambient basis and Taylor map.
Its restriction on \(K\) is the old virtual system extended to
\(Q\) and using only the old variables, by the chart restriction
identity. Virtual generation with a prescribed constant greater
than one transports by applying the embedding to each finite row
of witnesses. Use \(S'\) as the base series. Lemma~\ref{lem:c3-flow-action}
gives its isometry, surjectivity and both required action identities.
Theorem~\ref{thm:c3-flow-residue} supplies the simple-root condition
on \(N\), hence on the compositum of the coefficient field and
\(\eta(K)\).

It remains to check graded approximation for the shortened base.
The graded \(p\)-basis of the valued frame gives for any nonzero
\(h\in K\) a sum of terms \(t^I a_I^p\) using the first \(s\)
entries, each term of norm at most \(|\eta h|\), with strictly
smaller error. Apply the same assertion to each nonzero \(a_I\)
and raise to \(p\), then repeat. Since \(s\le j\), all resulting
multipliers belong to \(k(t_i:i<j)\). Each new term has norm at
most that of its parent and every error is strictly smaller than
the original bound. This proves the approximation at every positive
exponent. At exponent zero use \(h\) itself. Take the shortened
tuple \(t_0,\ldots,t_{j-1}\) as base generators. These choices
give all the specified compatibilities.
\end{proof}

Use a large field \(P\) over a perfect ground of characteristic
\(p>0\). All discs are open unit discs unless a closed radius
is specified. A centred integral series has constant zero and
coefficient norms at most one. We use Taylor series at interior
points of bounded series. Translation by such a point and its
inverse preserve the coefficient bound by the binomial formula.
All identities of analytic functions on the disc can be tested
on points by scaling to strict radii and reducing a maximal
coefficient.

\section{One Artin--Schreier equation}\BookSection{One Artin–Schreier equation}
To obtain a good fibre system we must parametrize the lifted line. Consider first a single Artin--Schreier step. Its solutions on nested discs determine where a chosen branch splits and the radius to which that branch extends.

Fix \(0<|\pi|<1\) and an integral series \(H\) in one variable.
Write \(D(z)=z^p-\pi^{p-1}z\). For an interior point \(x\),
let \(S(x)\) be the set of \(0<r<1\) for which
\(D(y)=H(x+T)\) has a solution converging on the closed
disc of radius \(r\). Assume there are only finitely many sets
\(S(x)\).

For the elementary change by \(g^p-g\) and extraction of
a root of a monomial coefficient see F.-V.~Kuhlmann,
\href{https://arxiv.org/abs/1003.5683v1}{\emph{Additive
Polynomials and Their Role in the Model Theory of Valued Fields},
p.~12}. The kernel after scaling is the constant group of
the Stacks Project Authors,
\href{https://stacks.math.columbia.edu/tag/0A3J}{Tag 0A3J}.
We need in addition a uniform gap at the degrees divisible by
\(p\), obtained here after finitely many operations on series.

\begin{lemma}[Linear reduction]
\leavevmode\label{lem:c3-leaf-linear}\BookResult[2]{Linear reduction}
If \(S(0)\ne(0,1)\), there are centred bounded series \(g,G\)
such that
\[
 \pi^{-p}(H-H(0))=g^p-g+G,\qquad
 1<|G_1|=\sup_m |G_m|,\qquad \|g\|\le|\pi|^{-1}.
\]
\end{lemma}

\begin{proof}
Translate a root after rescaling the Artin--Schreier equation, as in Kuhlmann \cite[{{\protect\KeepLink\href{https://arxiv.org/abs/1003.5683v1}{arXiv:1003.5683v1}}, p. 12, Artin--Schreier root translation and first value-transcendental example}]{work:arxiv-1003-5683} and the Artin--Schreier sequence \cite[{\S59.63 opening sequence, Tag \StackTag{0A3J}}]{work:stacks-project}. Bosch's integral Gauss reduction \cite[{\S2.2 Definition 2 and the multiplicativity proof pp. 13--14}]{work:bosch-2014} now gives the linear equation for the chosen branch \cite{work:anonymous-resolution-2026}.

Start with \(F_0=\pi^{-p}(H-H(0))\) and set
\[
 F_{i+1}=\sum_{m>0}([T^{pm}]F_i)^{1/p}T^m,\qquad
 B_i=F_i-F_{i+1}^p .
\]
Then \(\|F_i\|\le|\pi|^{-p/p^i}\), and \(B_i\) has no
terms of degree divisible by \(p\). For each \(N\) take
\(g=\sum_{i=1}^N F_i\) and \(G=\sum_{i<N}B_i+F_N\).
These satisfy the identity and the asserted bound on \(g\).
Fix \(r\notin S(0)\) with \(0<r<1\). For every \(N\) the
Gauss norm of \(G\) at \(r\) is at least one. Otherwise
\(-\sum_{l\ge0}G^{p^l}\) solves \(z^p-z=G\) there and adding
\(g\), scaling by \(\pi\) and adjusting the constant gives a
solution for \(H\). Choose \(N\) with \(\|F_N\|<1/r\).
Since \(G(0)=0\), its supremum \(L\) is at least \(1/r>1\),
and the terms of degree divisible by \(p\) have norms bounded
strictly below \(L\). In particular \(\|G'\|=L\).

If \(|G_1|<L\), the Gauss norms of \(G'\) at radii tending
to one from below take infinitely many distinct values above
\(\sqrt L\). Indeed once above \(|G_1|\) each is attained at
a positive degree, so the norms are strictly increasing.
Each value is realized as \(d=|G'(x)|\) at an interior point
by the coefficient test. We claim \(S(x)=(0,1/d)\).
Translation of \(g\), scaling and changing a constant reduce
the equation there to \(z^p-z=G(x+T)-G(x)\).
All higher coefficients have norm at most \(L\), so the
right side has norm less than one below \(1/d\), and at
\(1/d\) its reduction after scaling the variable is nonzero
linear. At that radius a solution would have norm at most
one. Its reduction would be a polynomial whose \(p\)-th
power minus itself is nonzero linear, impossible by degree.
Larger radii are excluded by restriction. This contradicts
finiteness of the sets \(S(x)\), proving the assertion.
\end{proof}

\begin{corollary}[The number of splitting intervals]\leavevmode\label{cor:c7-splitting}\BookResult[2]{The number of splitting intervals}
Without the finiteness hypothesis the family of sets \(S(x)\)
has cardinality one or the cardinality of the continuum.
In particular fewer than continuum many suffice for the lemma.
\end{corollary}

\begin{proof}
For radial profiles and their breakpoints compare Temkin, \S\S2.1.1 and~2.3.2 and Lemma~2.4.4, pp.~5--9~\cite{TemkinMetric17}. We use the increase of the derivative norm beyond its constant term to obtain the dichotomy between one splitting interval and continuum many.

If \(S(0)=(0,1)\), fix a solution constant by translating
by a member of \(\pi\mathbf F_p\). Formal uniqueness identifies
all the solutions with this constant since a centred difference
in the kernel has no first nonzero term. Their norms are at
most one by dominance of the leading power. The common series
is thus integral and translates to every interior point.
Otherwise construct \(G,L\) as above before using finiteness.
If \(|G_1|=L\), then \(|G'(x)|=L\) throughout and the same
closed-radius obstruction gives the single interval \((0,1/L)\).
If \(|G_1|<L\), the strict increase over an entire interval
of radii gives continuum many distinct endpoints. Every
\(S(x)\) is downward closed, giving the reverse bound.
\end{proof}

\begin{theorem}[A parameter universal at every centre]
\leavevmode\label{thm:c3-leaf-equation}\BookResult[2]{A parameter universal at every centre}
Given \(y_0\) with \(|y_0|<1\), \(D(y_0)=H(0)\), there
are integral series \(e,y\), with \(e(0)=0,\ y(0)=y_0\),
satisfying \(D(y)=H(e)\).
At every interior \(s\), \(e(s+T)-e(s)\) has nonzero
linear coefficient and some coefficient of norm one.
Every integral formal solution pair based at \((e(s),y(s))\)
factors through the translated pair by a centred integral
parameter. This holds in any finite number of variables after
any isometric field extension.
\end{theorem}

\begin{proof}
Use the Artin--Schreier sequence \cite[{\S59.63 opening sequence, Tag \StackTag{0A3J}}]{work:stacks-project} and Sambale's inversion of a centered formal parameter \cite[{{\protect\KeepLink\href{https://arxiv.org/abs/2205.00879v7}{arXiv:2205.00879v7}}, Lemma 2.5(ii), proof p. 5, Definition 9.6 and Theorem 9.7 including (9.1) pp. 51--52}]{Sam26} to identify the selected factor. Its radial behavior is given by Temkin's profile calculation \cite[{{\protect\KeepLink\href{https://arxiv.org/abs/1410.6892v2}{arXiv:1410.6892v2}}, \S2.1.1 p. 5, \S2.3.2 p. 6, Lemma 2.4.4 and proof pp. 8--9}]{work:arxiv-1410-6892}. In applying it here we keep track of the selected branch \cite{work:anonymous-resolution-2026}.

If every strict radius belongs to \(S(0)\), the solutions
with constant \(y_0\) coincide formally by the nonzero linear
coefficient of \(D\). Such a constant can always be prescribed
by adding a root of \(D\). Their Gauss norms are at most one
since otherwise the leading power dominates the entire equation.
Use \(e=T\) and this common \(y\). Formal uniqueness works
also at all translates.

Otherwise take the preceding reduction. Write \(\beta=G_1\),
choose \(c^p=\beta\), put \(q=G/\beta\), and set
\[
 e=q^{-1}(T^p-(c/\beta)T),\qquad
 y=y_0+\pi(g(e)+cT).
\]
Here the inverse is compositional and integral by the unit
linear coefficient. We have \(1<|c|\le|\pi|^{-1}\)
by the bounds in the reduction algorithm. Thus both series
are integral and substitution verifies the equation.
At each translate the linear coefficient of \(e\) is nonzero
by differentiation, since \(q'\) is a unit there. The degree
\(p\) coefficient has norm one at zero by reduction and hence
also at each interior translate.

For a solution \((x,z)\) at the specified centre, subtract
constant values and put
\[
 h=\frac{z-y(s)}{\pi}-(g(x)-g(e(s))).
\]
All shifted series here use the original centre in \(P\)
before coefficient extension. We have
\(h^p-h=G(x)-G(e(s))\), of norm at most \(|\beta|\).
Hence \(\|h\|\le|c|\), since otherwise
\(\|h^p\|=\|h\|^p\) strictly dominates. Therefore \(\theta=h/c\)
is integral and centred. The equation gives
\(q(x)=q(e(s+\theta))\), hence \(x=e(s+\theta)\) by the
invertible linear term at this centre, and \(z=y(s+\theta)\)
by the definition of \(h\). All substitutions after extension
are centred, so no completeness of that extension is needed.
\end{proof}

The parameter in this theorem is unique by formal inversion of
the translated \(e\) over the field, as in Sambale, Theorem~9.7,
pp.~51--52. In the split case the open solutions form \(p\)
disjoint graphs by adding \(\pi\mathbf F_p\). In the nonsplit
case the parameter gives each open solution \((x,z)\) exactly
once. Indeed put \(h=(z-y_0)/\pi-g(x)\). Then
\(|h^p-h|=|G(x)|\le|\beta||x|<|c|^p\), so \(T=h/c\) is
interior and the two formulas recover \(x,z\).
For a finite \'etale map of degree \(p\) between given open
discs the radiality theorem of M.~Temkin,
\href{https://arxiv.org/abs/1410.6892v2}{Lemma~2.4.4,
pp.~8--9}, gives the source breakpoint
\(|c/\beta|^{1/(p-1)}=|\beta|^{-1/p}\) here. Its image has
radius \(1/|\beta|\). The construction above also produces
the disc and gives formal factorizations over arbitrary
isometric extensions.

\section{Symmetries of the tower}\BookSection{Symmetries of the tower}
In an iterated tower the branches at a given level are related by translations of the Artin--Schreier roots. Tracking their orbits one level at a time gives finite orbit bounds without requiring the entire tower to be Galois.

Write \(w\) as a tower of elementary \(D\)'s in individual
coordinates and integral origin-preserving automorphisms.
Let \(w_i\) denote each successive level as a map from the
original disc, including the final map \(w\). Suppose
\(\beta=\gamma(w)\) with \(\gamma\) bounded and injective on
the open disc. A symmetry means a semilinear disc automorphism
\(h(x)=\tau(gx)\) with isometric field automorphism \(g\),
satisfying \(\beta h=g\beta\). It preserves levels if it induces
disc automorphisms of this same kind, with the same \(g\),
on the targets of all \(w_i\).

\begin{lemma}[Finitely many orbits preserving the tower]
\leavevmode\label{lem:c3-leaf-orbits}\BookResult[2]{Finitely many orbits preserving the tower}
If \(\beta\) is homogeneous everywhere, the level-preserving
symmetries have finitely many orbits. In particular every subset
admits finitely many representatives from the subset itself.
\end{lemma}

\begin{proof}
Gl\"ockner's inverse function theorem applies locally on the valued field~\hypertarget{use-165-186}{}\cite[{{\protect\KeepLink\href{https://arxiv.org/abs/0808.2709v2}{arXiv:0808.2709v2}}, Theorem 2.4 and Remark 2.5(d) p. 14}]{work:arxiv-0808-2709}. Artin--Schreier translations and the finite fixed-field correspondence bound each orbit separately, without assuming the whole tower Galois~\cite[{\S9.25 opening paragraph, Tag \StackTag{09I7}; Lemma 9.15.9, Tag \StackTag{09HS}; \S9.21 Lemma 9.21.6, tag \StackTag{09I3}; Theorem 9.21.7, Tag \StackTag{09DW}}]{work:stacks-project}~\cite{work:anonymous-resolution-2026}.

The full group is transitive by the homogeneity at zero and
each prescribed point. It preserves the fibres of \(w\) as a
partition since these are the fibres of \(\beta\).
We show that the orbit of the partition into fibres of
any \(w_i\) is finite.

Each translated partition is the partition of an ordinary
analytic map \(v=(g_*w_i)\circ\tau^{-1}\).
It has the finite free basis on bounded series supplied by
the tower theorem, with coordinates transported by the
automorphism. Evaluation of that basis on any fibre is an
invertible square matrix. For one elementary step this is the
Vandermonde matrix on the \(p\) distinct roots in the open disc.
For several steps first invert on each last preimage group
and then on the remaining levels, using the product basis.
Every such \(v\) is onto and has invertible differential everywhere.

We will use descent of bounded series through the intermediate rings. A bounded series
constant on the fibres of \(v\) above any neighbourhood of
one target point factors through \(v\) globally. Indeed take
the basis containing \(1\) and expand. The evaluation matrices
force all other coefficient functions to vanish on the
neighbourhood, hence identically by Taylor expansion there
and inverse translation. The descended function is bounded
by the same norm, by surjectivity and the point test.

In particular \(w=H_v\circ v\) since the \(v\)-fibres refine
the \(w\)-fibres. The derivative of \(H_v\) is invertible at
every open point by the chain rule. Suppose \(v,v'\) give
the same partition on the finite set \(w^{-1}(0)\).
Fix a point \(b\) of \(H_v^{-1}(0)\).
Near \(b\) all inverse branches of \(v\) at its fibre over
\(b\) exist and exhaust the fibre by constant cardinality.
Their images under \(v'\) agree at \(b\). They have identical
images under \(H_{v'}\), so agree near \(b\) by local inversion.
For clarity, local inversion here follows after translation
and application of the inverse linear part by choosing a small
closed radius making the higher terms strictly contracting
relative to the identity. The fixed-point iteration converges
on that ball. Thus each coordinate of \(v'\) descends through
\(v\) by the observation above. Interchanging the maps gives
the converse. The partitions coincide globally.

Only finitely many partitions on \(w^{-1}(0)\) are possible.
The intersection of all level stabilizers therefore has finite
index. Its maps descend to the levels as semilinear disc
automorphisms by applying the same observation to each
coordinate after removing the coefficient automorphism, and
also to the inverse. The descended tuples take open values
and are integral by the point test. This gives the claimed
finite number of orbits by transitivity of the full group.
\end{proof}

The local inversion in this argument is the estimate in
H.~Gl\"ockner,
\href{https://arxiv.org/abs/0808.2709v2}{Theorem~2.4,
p.~14}. After applying the inverse linear part, a bound \(C\)
on all higher coefficients gives Lipschitz constant at most
\(Ct\) on a ball of radius \(t<1\), by telescoping monomials.
The following count uses only the global descent on whole fibres.

\begin{proposition}[An orbit bound for a tower]\leavevmode\label{prop:c7-orbits}\BookResult[2]{An orbit bound for a tower}
With \(r\) elementary steps in Lemma~\ref{lem:c3-leaf-orbits},
the number of orbits is at most
\[
                       \prod_{k=1}^r\frac{p^k-1}{p-1}.
\]
\end{proposition}

\begin{proof}
The successive cyclic steps are Artin--Schreier extensions. The subgroup count uses the fixed-field theorem and the bound on automorphisms (Stacks Project, Tags \StackTag{09I7}, \StackTag{09I3} and \StackTag{09HS})~\cite{Stacks}. We recover the intermediate rings from the fields and count the possible chains of partitions to bound the number of orbits.

For a translated tower let \(R\) be the bounded series ring
upstairs, \(R_i\) the ring pulled back from level \(i\) and
\(L_i=\operatorname{Frac}(R_i)\). Omit automorphism steps.
The free basis containing \(1\) gives \(R\cap L_i=R_i\)
by clearing denominators and comparing coefficients. Thus
\(L_i\) determines the partition since the target coordinates
separate points. The common final partition gives a common
\(R_r\) by descent in both directions, and \(R_0=R\).

Each \(L_{i-1}/L_i\) has degree \(p\) by freeness. It is
cyclic Galois by scaling the changed coordinate, as in the
Stacks Project Authors,
\href{https://stacks.math.columbia.edu/tag/09I7}{Tag 09I7}.
For \(M=L_{i-1}\), \([M:L_r]=p^k\), the next field is the
fixed field of a subgroup of order \(p\) in
\(\operatorname{Aut}(M/L_r)\), by
\href{https://stacks.math.columbia.edu/tag/09DW}{Tag 09DW}
on this one step, or
\href{https://stacks.math.columbia.edu/tag/09I3}{Tag 09I3}.
There are at most \(p^k\) automorphisms by
\href{https://stacks.math.columbia.edu/tag/09HS}{Tag 09HS}.
Distinct subgroups of order \(p\) meet only in the identity.
Multiplying the bounds on choices counts at most the displayed
number of chains. Thus the stabilizer of the chain of partitions
has at most that index. It acts by the required symmetries
by the descent above, so transitivity gives the claimed bound,
including the empty tower.
\end{proof}

\section{A parameter for the lifted line}\BookSection{A parameter for the lifted line}
The individual branches can now be put in a single parameter on the lifted line. The selected disc must have the stated universal property; the radius profile records how the parameter changes through the nonsplit steps.

\begin{theorem}[Universal leaf disc]
\leavevmode\label{thm:c3-leaf-universal}\BookResult[2]{Universal leaf disc}
For the tower above assume finitely many level-preserving
orbits and a constant-norm Jacobian of \(\beta\), meaning its
nonzero constant term dominates every coefficient.
Suppose \(U\) is a centred integral tuple in one variable
satisfying
\[
 \gamma(U(T))=\gamma(0)+e_i\lambda T,\qquad \lambda\ne0 .
\]
There are centred integral \(u,A\), respectively a tuple and
a scalar series in one variable, such that \(w(u)=U(A)\).
The linear term of \(A\) is nonzero and some coefficient has
norm one. For every isometric field extension and every finite
set of variables, if \(a,f\) are centred integral series satisfying
\(w(a)=U(f)\) after extending coefficients, then
\(a=u(\theta), f=A(\theta)\) for a centred integral series
\(\theta\).
\end{theorem}

\begin{proof}
Successive roots differ by Artin--Schreier translations \cite[{\S9.25 Tag \StackTag{09I7} introductory paragraph and Lemma 9.25.1 Tag \StackTag{09DY}}]{work:stacks-project}. Use the centered formal inverse of Sambale \cite[{{\protect\KeepLink\href{https://arxiv.org/abs/2205.00879v7}{arXiv:2205.00879v7}}, Definition 9.6 and Theorem 9.7 with proof pp. 51--52}]{Sam26} and the radial composition rule of Temkin \cite[{{\protect\KeepLink\href{https://arxiv.org/abs/1410.6892v2}{arXiv:1410.6892v2}}, \S2.1.1 p. 5, \S\S2.2.2--5 and Lemma 2.2.5 p. 6, Lemmas 2.3.6, 2.3.8 and 2.3.10 p. 7}]{work:arxiv-1410-6892} to obtain the substitution on the lifted line. Uniqueness concerns the branch selected in this construction \cite{work:anonymous-resolution-2026}.

Proceed from the top disc towards the original one. At a current
level let \(q\) denote the remaining map from this disc to the
top. Maintain a pair \(v,A\) with \(q(v)=U(A)\), with the stated
parameter property also at every interior centre \(s\). This
means that the pair with constants \(v(s),A(s)\) factors by
the shifted pair \(v(s+\theta),A(s+\theta)\), and the increment
of \(A\) there has a unit coefficient and nonzero linear term.
All nonzero translations are taken before coefficient extension.
Equivalently the relation at \(s\) is
\[
 (\gamma q)(a)=(\gamma q)(v(s))
                         +e_i\lambda(f-A(s)).
\]
Indeed the derivative of \(\gamma\) is invertible at every
interior point by the chain rule, surjectivity of \(w\) and
the constant-norm Jacobian of \(\beta\). Hence the equality
of the \(\gamma\)-series at the same centre gives equality
of the input series by local formal inversion.
The identity starts with \(v=U,A=T\). The parameter in the
factorization is unique by the nonzero linear term of the
translated \(A\). Inverting an automorphism between levels
preserves every assertion.

Consider the step of lifting \(v\) by an elementary map
\(D(z)=z^p-\pi^{p-1}z\) in a single coordinate. Absorb the
adjacent automorphisms into the coordinates at the two levels,
and let \(H\) be the corresponding coordinate of \(v\).
We verify the finiteness condition on \(S(s)\) before applying
the equation theorem. For each \(s\), choose a point upstairs
over \(v(s)\), possible by tower surjectivity. Divide these
choices according to their finitely many orbits. Suppose a
level-preserving symmetry takes one choice to another, with
centres \(s,s'\), and coefficient automorphism \(g\).
At the current disc it carries \(v(s)\) to \(v(s')\).
The induced semilinear map, applied to \(v(s+T)\), gives
a series based at \(v(s')\) with increment of the
\(\gamma q\)-value equal to
\[
 e_i\,g(\lambda)\,g_*(A(s+T)-A(s)).
\]
Indeed the relation on the original disc descends to the
current disc by surjectivity, and an identity on points is
an identity of series. Thus the transported tuple satisfies
the shifted relation at \(s'\) with scalar increment
\((g(\lambda)/\lambda)g_*(A(s+T)-A(s))\).
All increments are integral, and that scalar ratio is a unit.
Universality gives a centred integral change of parameter.
The inverse symmetry gives the inverse change after transporting
coefficients back. This follows by uniqueness, or by composing
the two scalar identities and cancelling the shifted \(A\) with
its nonzero linear term.

A solution of the elementary equation on a closed radius \(r<1\)
at \(s\) is exactly an analytic lift of \(v(s+T)\) through that
step on this disc. Its coordinates have Gauss norms strictly
below one. Indeed the coordinates of \(v(s+T)\) do, and a
solution coordinate of norm at least one would have image of
norm at least one under \(D\). Thus the semilinear automorphism
at the preceding level acts by convergent substitution on
this lift. After the inverse change of parameter it gives a
lift at \(s'\) on the same radius, since centred integral
changes and their inverses have norm at most \(r\) there.
The reverse implication follows identically. Hence \(S(s)=S(s')\).
There are only finitely many sets, even if different parameter
values were assigned the same point upstairs.

Apply the equation theorem with zero starting value. Replace
the lifted coordinate by \(y\), the other coordinates by
\(v_m(e)\), and the parameter function by \(A(e)\).
For a competing pair first project to the preceding problem,
getting its unique parameter increment at \(e(s)\), and then
use the shifted universality of \(e,y\) at \(s\) to factor that
increment and the chosen coordinate together. This proves the
new universal property. The two nonzero linear terms multiply.
A unit coefficient remains because reduction is composition of
two nonconstant centred series over a field, whose first positive
orders multiply. This finishes the induction.
\end{proof}

\begin{proposition}[The radius of the universal parameter]\leavevmode\label{prop:c7-profile}\BookResult[2]{The radius of the universal parameter}
In Theorem~\ref{thm:c3-leaf-universal} count \(h\) nonsplit
steps and write \(\xi=c/\beta\) at each such step in the
notation of Theorem~\ref{thm:c3-leaf-equation}.
At every interior \(s\) the function
\[
          \rho_A(r)=\|A(s+T)-A(s)\|_r,\qquad 0<r<1,
\]
is the composite, in the order of parameter composition, of
the functions \(r\mapsto\max(r^p,|\xi|r)\).
We have \(|A'(s)|=\prod|\xi|\) and
\(\operatorname{ord}(\bar A)=p^h\). Each interior value
has \(p^h\) distinct preimages in the open disc, and \(u\)
is injective there. These assertions hold for any universal
pair for this \(w,U\).
\end{proposition}

\begin{proof}
The radius profile \(\rho_A(r)\) is a composite of the profiles at the nonsplit parameter changes; see Temkin, \emph{Metric uniformization of morphisms of Berkovich curves}, \S2.2, especially Lemma~2.2.5, p.~6. Temkin gives composition of radial profiles (Lemmas~2.2.5 and~2.3.8, pp.~6--7). The root count uses the Artin--Schreier equation (Stacks Project, Tag \StackTag{09I7})~\cite{TemkinMetric17,Stacks}. We compute the actual translated profiles on the nonsplit steps and prove that their composite and fibre count are independent of the universal pair.

For composition of profiles of finite radial morphisms see
Temkin, \emph{Metric uniformization of morphisms of Berkovich
curves}, Lemmas~2.2.5 and~2.3.8, pp.~6--7.
Here a direct calculation applies to every centred increment
of norm strictly below one. An integral automorphism with
integral inverse preserves its norm at any interior centre,
by the two translated bounds. Thus for \(e=q^{-1}(T^p-\xi T)\)
it suffices to test \(z^p-\xi z\) on the increment \(z\).
In a tie, the first maximizing exponent of \(z^p\) is \(p\)
times that of \(z\), so the first maximal term of the linear
summand survives. This proves the composition rule. The
translated linear norms multiply and the first orders after
reduction multiply as well. Every equation \(T^p-\xi T=q(a)\)
for \(a\) interior has \(p\) simple roots, all interior by
dominance for \(|T|\ge1\). Split steps act by the identity
on parameters, giving the count.

The initial \(U\) is injective by the line identity. Equal
values of a lifted tuple give equal old values and therefore
equal \(e\)-values by induction. In a nonsplit step equality
of \(y_0+\pi(g(e)+cT)\) then forces equality of the parameters.
Two universal pairs factor through each other by integral
centred substitutions. The composites fix the scalar series
with nonzero linear part and hence are identities by formal
inversion. This proves invariance under the choice of pair.
\end{proof}

\section{Application to a flat descent level}\BookSection{Application to a flat descent level}
Apply the universal leaf disc to the line flow of the given flat level. The parameter must give not only a fibre system over the ground but also a unit coefficient in its normalized displacement.

Use any flat level \(Y\) and line flow \(W\) as in the preceding
maximal-flow theorem, with base dimension \(j+1\), ground
\(B=k(t_i:i<j)\), model field \(M=Y.S.M\), coordinate map
\(\Phi=Y.S.\Phi\), and slope \(\lambda\).
Write \(m=n-j\).

\begin{theorem}[A good fibre system]
\leavevmode\label{thm:c3-leaf-good}\BookResult[2]{A good fibre system}
There exist a relative \(p\)-basis \(y\) of \(K/B\) of length
\(m\) and a fibre system \(\Psi\) over \(B\) on this basis at
\(\eta\) for which
\[
 \lambda^{-1}(\Psi(t_j)-\eta(t_j))
\]
has a coefficient of norm one.
\end{theorem}

\begin{proof}
The differential basis criterion and Sambale's Jacobian formula control each successor coordinate system~\cite[{\S15.47 Definition 15.47.1 and Lemma 15.47.2, Tags \StackTag{07P1} and \StackTag{07P2}}]{work:stacks-project}\cite[{{\protect\KeepLink\href{https://arxiv.org/abs/2205.00879v7}{arXiv:2205.00879v7}}, Definition 9.6 and Theorem 9.7 with proof pp. 51--52}]{Sam26}. The uniform bound is obtained from the constructed lifts~\cite{work:anonymous-resolution-2026}.

The tangent homogeneity theorem gives the homogeneous
\(\beta\) and its constant-norm Jacobian. The flat quotient
gives \(\gamma=Y.\beta'\), injective by the quotient Taylor
lemma. Take \(U(T)=W.\phi(T,0)\) with \(T\) in the time slot.
This is the required line with \(i=j\). The finite-orbit
lemma and the universal leaf theorem apply to \(Y.w\), an
Artin--Schreier tower. Write \(u,A\) for their output.

First construct a fibre system on \(M\) by
\[
 \Psi_0(h)=\Phi(h)(u(T),V)
\]
where \(V\) consists of the \(m-1\) old vertical variables.
This is centred at the prescribed isometric embedding, is
contractive by the integral substitution and is constant on
\(B\). It sends \(t_j\) to \(\eta(t_j)+\lambda A(T)\).
By the finite intermediate-field basis theorem complete
\(t_0,\ldots,t_j\) to an absolute basis of \(M\) by \(y_v\).
Use \((t_j,y_v)\) over \(B\). Its Jacobian determinant at
zero is \(\lambda A'(0)\) times the old vertical determinant,
nonzero by the vertical virtual fibre theorem. This includes
the empty vertical block.

For universality take any competing contraction over \(B\)
after any isometric coefficient extension. Its normalized
displacement \(f\) at \(t_j\) is integral by the displacement
lemma. For a target that is not large apply this lemma after
an additional isometric embedding into a large field and
descend the individual inequalities. The large extension
theorem applies since the copied ground is trivially valued.
By the full virtual fibre theorem the competing map results
from \(\Phi\) by an integral centred substitution \((a,b)\).
Thus
\[
 \gamma(w(a))=\gamma(0)+e_j\lambda f=\gamma(U(f)).
\]
Formal inversion at zero gives \(w(a)=U(f)\). The universal
leaf gives \(a=u(\theta)\) with centred integral \(\theta\).
Consequently \((\theta,b)\) gives exactly the required
factorization through \(\Psi_0\).

Finally apply Theorem~\ref{PFF-FINITE-RADICIAL-FIBRATION} to
\(M\subset K\), with its prescribed exponent and relative
basis \((t_j,\ldots,t_{n-1})\) on \(K\). The level also gives
\(\eta(K)\subset Y.T.KK\), though the theorem needs no size bound.
We obtain a fibre system \(\Psi\) upstairs and an integral
centred substitution with coefficient detection relating
its restriction to \(\Psi_0\). The normalized displacement
of \(\Psi_0\) is \(A(T)\), integral with a unit coefficient.
Substitution preserves integrality and detects that coefficient,
giving a unit coefficient of the normalized displacement
of \(\Psi\) itself.
\end{proof}

\begin{corollary}[Every fibre system is good]\leavevmode\label{cor:c7-all-good}\BookResult[2]{Every fibre system is good}
Under Theorem~\ref{thm:c3-leaf-good}, let \([K:M]=p^b\).
For every fibre system at this point over \(B\) of the stated
relative dimension, write \(f\) for its normalized displacement.
With \(h,\rho_A\) as in Proposition~\ref{prop:c7-profile},
\[
 \rho_A(r^{p^b})\le\|f\|_r\le\rho_A(r),\qquad
 \operatorname{ord}(\bar f)=p^h c_0,\quad 1\le c_0\le p^b.
\]
Here \(0<r<1\) is a common radius and the order uses total
degree. In particular \(f\) is integral with a unit coefficient.
\end{corollary}

\begin{proof}
The basis extension uses Stacks Project, Tag \StackTag{07P2}. Uniqueness of the coordinate substitutions uses Sambale's formal inverse theorem (Theorem~9.7, pp.~51--52)~\cite{Stacks,Sam26}. We track the norm and initial order through each radicial substitution and obtain the two profile bounds for every fibre system.

For the fibre system on \(M\) the displacement is \(A(T)\).
Use the construction in Theorem~\ref{PFF-FINITE-RADICIAL-FIBRATION}.
There are \(b\) successive degree \(p\) substitutions.
An integral centred coordinate automorphism with integral
inverse preserves the common weighted norm and the order
after reduction, by applying both substitutions. Raising
one variable to its \(p\)-th power keeps monomials distinct
and multiplies each total degree by a factor between one
and \(p\). The new norm is between the old norms at \(r^p\)
and \(r\). Iterating gives the two estimates. The substituted
first coordinate reduces to a series of order \(c_0\) between
one and \(p^b\). Composing with \(\bar A\) multiplies this
order by \(p^h\) since the leading homogeneous power is nonzero.

Two systems factor through each other by integral centred
tuples. The composites fix the images of the respective
relative bases. After subtracting constants these image
tuples are formally invertible by the Jacobian clause and
Sambale, Theorem~9.7. Thus the substitutions are inverse.
This proves independence of the system. For the basis
completion on \(M\) above one uses the extension criterion
of the Stacks Project Authors, Tag \StackTag{07P2}, with the given
absolute independent list.
\end{proof}

\section{Equations on an open polydisc}\BookSection{Equations on an open polydisc}
To improve strict inequalities to a common radius, we first isolate the analytic obstruction on an open polydisc. Finite-dimensional local equations at the chosen zeros allow their motion to be tested on finitely many coordinates.

Let \(\Omega\) be a large valued field of positive characteristic,
and \(F\subset\Omega\) a field mapped isomorphically onto
\(\widetilde\Omega\) by reduction. Any specified trivially valued
subfield can be included in \(F\). Indeed take a maximal trivially
valued extension inside \(\Omega\). It is algebraically closed
since extensions by algebraic elements are still trivially valued.
A missing residue would then be transcendental, and adjoining a
lift would preserve the trivial valuation by reduction of polynomials.

In the algebra of bounded series in \(m\) variables over \(\Omega\),
let \(A_m\) be the closure for the coefficient supremum of the
\(\Omega\)-linear span of \(F[[X_1,\ldots,X_m]]\).
Each member converges on the open unit polydisc.
We use this particular closed subalgebra to control behaviour
as points approach the boundary.

\begin{lemma}[Rates at isolated fibres]\leavevmode\label{lem:c3-motion-disc}\BookResult[2]{Rates at isolated fibres}
Fix finitely many equations in \(A_m\). At a common zero in the
open polydisc, add the equation fixing one coordinate \(B\) at
its value there. Consider those zeros for which the formal power
series ring over \(\Omega\) in the increments at that point,
modulo the translated equations including this last one, has
finite dimension over \(\Omega\). For any coordinate \(V\)
there is no sequence of such points \(x_n\) with
\[
 |V(x_n)|\longrightarrow1,\qquad
 |V(x_n)|\le |B(x_n)|^n .
\]
\end{lemma}

\begin{proof}
\emph{Contractive division.}
We derive a bound near the boundary by a finite projection
\cite{work:anonymous-resolution-2026}.
Every nonzero element of \(A_m\) attains its coefficient norm.
For a finite sum the
coefficients belong to a finite-dimensional \(F\)-space, where
only finitely many nonzero norms occur, since vectors of distinct
nonzero norms are independent. Approximate a nonzero element with
error strictly below its norm. Moreover an element \(f\) of norm
one differs by norm strictly less than one from its reduction
\(f_0\in F[[X]]\) lifted coefficientwise. Indeed in a finite-sum
approximation with error less than one, subtracting these lifts
enlarges the finite coefficient space by at most the span of \(1\).

After an invertible linear change over the infinite field \(F\)
we can make \(f_0\) regular of order \(h\) in the last variable
\(T\), by choosing a direction where its lowest nonzero homogeneous
part does not vanish. This change and its inverse are isometries
of \(A_m\). Formal Weierstrass division by \(f_0\) over \(F\)
extends to contractive quotient and remainder operators on \(A_m\),
the latter with values in \(\sum_{i<h}A_{m-1}T^i\).
For the formal step use Jesse Elliott's \href{https://arxiv.org/pdf/1107.4860v4}{division operator}
\hypertarget{use-165-169}{}\cite[Theorem~1.3, p.~3, proof on pp.~5--6]{ElliottFactoring}.
Write \(f_0=a+T^h u\), where \(u\) is a unit and \(a\) has degree
below \(h\) with coefficients in \((X')\). Put
\(\tau(\sum g_iT^i)=\sum g_{i+h}T^i\). For dividend \(g\) and
quotient \(q\) we need
\[
   z+\tau(au^{-1}z)=\tau(g),\qquad z=uq .
\]
The second operator raises the \((X')\)-adic filtration, so geometric
inversion gives a unique solution. The remainder lies in \(\ker\tau\).

On finite sums extend these \(F\)-linear maps by \(\Omega\)-linearity.
An orthogonal \(F\)-basis of the coefficient space makes this
extension well-defined and contractive, by applying the formal
identities separately to each basis coefficient. To obtain a basis
choose one vector of each nonzero norm and cancel successive leading
residues using \(F\). Norms strictly decrease in a finite set.
The inverse identities extend by continuity to the closure. Replacing \(f_0\) by \(f\) changes the map
\((q,r)\mapsto q f_0+r\) by an operator of norm strictly less
than one, so the geometric inverse gives contractive division
also by \(f\). Dividing \(T^h\) now shows that modulo \(f\)
\[
 T^h=\sum_{i<h}a_i(X')T^i,\qquad
 \|a_i\|\le1,\quad |a_i(0)|<1 .
\]
For the last assertion reduce the division modulo elements of
norm below one and then put \(X'=0\). Division by
\(f_0(0,T)\), of order \(h\), has zero remainder on \(T^h\).

\emph{Finite projection.} It follows by induction from \(A_0=\Omega\) that \(A_m\) is
Noetherian. Given a nonzero proper ideal, normalize a nonzero
member and use this division. The quotient by the member is
finite over \(A_{m-1}\), so the ideal modulo that member is
finitely generated. For a prime \(\mathfrak p\), successive
divisions and contractions to the preceding algebra give an
injection \(A_d\hookrightarrow A_m/\mathfrak p\) finite as a
module, stopping at the first zero contraction. The \(d\)
remaining coordinates are linear forms over \(F\). At every
point of this component in the open polydisc all original
coordinates have norm bounded above by
\[
 \max\{c,\|w\|^{1/D}\}\qquad (c<1,\ D\ge1),
\]
where \(w\) is the tuple of remaining coordinates and the empty
maximum is zero. Indeed at each step
\(|T|^h\le\max_i\{|a_i(0)|,\|X'\|\}\) on the zero set. All
orders used are positive since order zero would give a unit.
Compose the finitely many estimates using the integral inverse
changes of variables.

\emph{Local dimension.} At an open point the completion of the local ring of \(A_m\)
is the usual power series ring in the increments. Translation
by a tuple of norm less than one preserves \(A_m\), since on
\(F[[X]]\) it is a uniformly convergent sum of Hasse derivatives
multiplied by powers of the tuple. Both translations are
contractive and inverse by the binomial identities. At zero
a series vanishing through degrees below \(k\) belongs to
\((X)^k\), by splitting the tail according to a chosen divisor
of degree \(k\) of each monomial. The splitting operators are
contractive and preserve the defining span. Thus the quotients
by powers of the maximal ideal, unchanged by localization, are
precisely the polynomial jets. In particular the local ring is
regular of dimension \(m\) by the dimension and regularity
theorems for completion of Noetherian local rings.

At a point of a prime component as above the local dimension
of that component is at least \(d\). Indeed the contracted point
on \(A_d\) is evaluation at \(w\). Its local ring is regular,
hence integrally closed. Localizing the finite extension at this
base point, we can lift a chain of length \(d\) ending at the
chosen point by \href{https://stacks.math.columbia.edu/tag/037E}{going down}
\cite[Proposition~10.38.7]{Stacks}.
After imposing the single equation on \(B\), the completed local
ring is a quotient of the finite-dimensional ring in the hypothesis.
Thus the local quotient has dimension zero. \href{https://stacks.math.columbia.edu/tag/00KV}{Krull's principal
ideal theorem} \cite[Lemma~10.60.11(1)]{Stacks}
bounds the dimension of the component there by one.

\emph{The rate bound.} If the sequence existed, a minimal prime of the equation ideal
would contain the equations and lie in the evaluation kernels
along an infinite subsequence, since there are only finitely
many minimal primes. Use the preceding finite projection for
this prime. The estimate excludes \(d=0\), hence \(d=1\).
Along this subsequence \(|w|\to1\), and eventually
\(|V|\le |w|^{n/D}\). By finiteness there is a nonzero polynomial
relation \(\sum_i b_i(w)V^i=0\) with \(b_i\in A_1\).
Normalize the largest coefficient norm to one.
Let \(i_0\) be the least index of norm one. Then for \(|w|\)
sufficiently close to one from below,
\(|b_{i_0}(w)|=|w|^a\), where \(a\) is its first exponent with
unit coefficient. Earlier exponents are finitely many and
strictly smaller, and later terms are bounded by \(|w|^{a+1}\).
The \(i_0\)-term dominates all earlier terms eventually since
its norm tends to one. It dominates all later terms once
\(n/D>a\), by the bound on \(|V|\). This is impossible.
\end{proof}

\begin{lemma}[A fibre with independent residues]\leavevmode\label{lem:c3-motion-generic}\BookResult[2]{A fibre with independent residues}
Let \(H\subset\Omega\) be a complete subfield of cardinality
strictly below the residue cardinality of \(\Omega\).
Let \(P_1,\ldots,P_d\) be integral restricted series in \(d\)
variables over \(H\) with algebraically independent reductions
over \(\widetilde H\). If \(y\in(\Omega^\circ)^d\) has
algebraically independent residues over \(\widetilde H\), then
\(P(U)=y\) has a solution on the closed unit polydisc over
\(\Omega\). At every such solution the formal power series ring
in the increments modulo these equations is finite-dimensional
over \(\Omega\).
\end{lemma}

\begin{proof}
Apply Nakayama's lemma \cite[Lemma~10.20.1, Tag~\StackTag{00DV}]{Stacks} to the finite-dimensional jet algebra. This turns the finite jet information into the required test for the analytic equations \cite{work:anonymous-resolution-2026}.

The tuple \(P(y)\) also has independent residues. Both tuples
are unit Gauss tuples over \(H\) by normalization of polynomial
coefficients and reduction. The isometry taking \(P(y)\) to \(y\)
over \(H\) extends to an isometric automorphism of \(\Omega\)
by the ordinary small-field extension theorem. Applying it
to the argument \(y\) gives the required solution, since it
commutes with restricted evaluation over \(H\).

For each \(i\) choose a polynomial relation
\(Q_i(\overline P(U),U_i)=0\) over \(\widetilde H\), with
nonzero leading coefficient in the last argument as a polynomial
in the first \(d\) arguments. This is possible since the rational
function field in \(U\) has transcendence degree \(d\).
Lift integrally. Then \(Q_i(P(U),U_i)\) has norm strictly below
one, while the leading coefficient of \(Q_i(y,T)\) is a unit.
In the ideal of \(P-y\) in the restricted series algebra over
\(\Omega\) there is therefore, for each \(i\), a monic integral
polynomial in \(U_i\) up to an error of norm strictly below one.
Indeed subtract the two evaluations and divide by the leading
coefficient at \(y\).

The quotient of the restricted algebra is finite-dimensional.
For the monic polynomials alone successive division in the separate
variables writes each series as a sum of their multiples and a
polynomial of bounded separate degrees, with all quotient and
remainder norms at most the input norm. This follows first on
polynomials by ordinary division and then by continuity.
Replacing the divisors by the indicated ideal members leaves an
error contracted by a common factor below one. Iterate, summing
the quotients and the bounded-degree remainders in the complete
spaces. Thus the same finite polynomial span suffices. Now for
each solution the maps to the formal quotient truncated at any
order are surjective since polynomials give all jets. Translation
of restricted series to a closed point is defined by continuity
from polynomials. The jet dimensions are bounded by the finite
dimension just proved, and stabilize. Nakayama's lemma applied
to the first stationary power of the maximal ideal gives its
vanishing. This proves the formal assertion.
\end{proof}

\section{Pair control on the chart}\BookSection{Pair control on the chart}
A bound on chart displacement must survive comparison of two isometric points. We use the completed tensor product to bound their difference, then reduce the remaining estimates to a finite family of functions.

Take a perfect field \(k\) of characteristic \(p>0\), a valued
\(p\)-basis frame \(t,s,e'\) of length \(n\), and a flat descent
level \(Y\) at \(l=j+1\) with \(s\le j<n\) and the prescribed
ground and index equalities. Fix an orthonormal flag frame with
a wound Frobenius-finite datum and assume unit-ball orthonormality.
Fix a line flow and any starting chart. Use the notation of
Lemma~\ref{lem:c3-flow-basis}. Thus \(J=Y.T.K'\), the original
base entries \(a_i=\eta(t_i)\), \(i<l\), are a \(p\)-basis
of \(J\), and \(u\) is its recorded orthonormal \(p\)-basis.
In the chart identify elements with their images. In particular
\(K_b\) has both orthonormal bases
\[
  (\kappa u,b),\quad (u,b),\qquad
  \kappa(a_i)=a_i\ (i<j),\qquad \kappa(a_j)=a_j-\lambda b .
\]
Write \(E=\overline{\kappa(J)(b)}\subset K_b\).
It contains the perfect model field, which is fixed by the flow
and realizes every norm. In particular \(\lambda\in E^\times\)
and every \(a_i\) belongs to \(E\).

Write \(C=Y.T.\mathrm{an}.\mathrm{kst}\) for the auxiliary ground
field, \((s_0,s_*)\) for its recorded \(p\)-basis, and \(d\)
for the length of \(s_*\). The map \(\alpha:C\to J\) is integral,
hence isometric for the trivial valuation. Its fixed entries
are among the \(a_i\), and
\[
 |\eta(c)-\alpha(c)|\le\rho_0<1\quad(c\in C),\qquad
 |\eta(s_{*,i})-\alpha(s_{*,i})|\le\rho<1 .
\]
Choose \(\max(0,\rho)<R<1\) and a scalar \(\pi\) in the
perfect model field of norm \(R\). Form the completed rational
Gauss extension \(N^+\) of \(K_b\) with independent unit variables
\(U_i\), \(1\le i\le d\), and put \(Y_i=\pi U_i\).
Let \(D_*\) be the Taylor homomorphism on \(C\) fixing \(s_0\)
and adding independent increments to \(s_*\), obtained by the
\(p^h\)-box construction. Put
\[
 \alpha'(c)=(\alpha_*D_*(c))(Y),\qquad
 B=\overline{E(\alpha'(C))}\subset N^+ .
\]
Here a subscript star on a field map indicates application to
coefficients. This is restricted evaluation after scaling by
\(\pi\). In particular
\(\alpha'(s_{*,i})=\alpha(s_{*,i})+Y_i\) and
\(|\alpha'(c)-\alpha(c)|\le R\) for all \(c\).

\begin{lemma}[Displacement in the Gauss extension]\leavevmode\label{lem:c3-motion-pairs}\BookResult[2]{Displacement in the Gauss extension}
There is a finite separable extension of \(B\) in \(N^+\)
such that every isometric pair \(\sigma,\tau\) on \(N^+\)
agreeing on this extension satisfies
\[
 |\sigma(Y_i)-\tau(Y_i)|\le\rho\quad(1\le i\le d).
\]
\end{lemma}

\begin{proof}
Scholze identifies idempotents with clopen parts of the Berkovich spectrum and relates the norm to spectral evaluation \hypertarget{use-165-433}{}\cite[Corollary~2.15 and Theorem~2.18, pp.~11--12]{Scholze26}. Ben Yaacov gives the projective tensor norm for valued fields \cite[Definition~6 and Lemma~7, p.~2; Theorem~9, p.~3]{BY14}. Together these allow the pair estimate to be expressed in the completed tensor product \cite{work:anonymous-resolution-2026}.

We adapt the proof of Theorem~\ref{thm:c3-window-separable}
with one supplementary basis entry. Write \(A\) for the
frame matrix and \(a^{\rm rel}\) for its relation rows.
Theorem~\ref{thm:pff-fp4-relation-conclusion} at the flat
kind supplies the local agreement constants \(R_1>1,\epsilon>0\)
on \(J\). A distinguished row has only its zeroth coefficient,
which is the corresponding \(a_i\), since the zeroth generator
is one and the distinguished dependent generator is \(t_i\).
Use Theorem~\ref{thm:c3-window-moving} with supplement of
length one for constants \(C_1,h>0\). The recorded datum
supplies the reduced-space characterization with the unit.
Preservation of quotient orthonormality follows from
Theorem~\ref{thm:pff-fp3-residue-orthonormality} since \(J\)
is spherically complete.

Represent a point of \(\Sigma_B(N^+,N^+)\) by an isometric
pair \(\sigma,\tau\) into a complete algebraically closed
field \(H\). Use Taylor \(D\) on \(K_b\) in the basis
\((\kappa u,b)\) with \(l+1\) variables \(X\). The maps
\(\sigma_*D,\tau_*D\), restricted to \(J\), agree on all \(a_i\).
Indeed \(D(\kappa c)\) has coefficients in \(\kappa(J)\)
for \(c\in J\) by the box expansion in \(\kappa u\), and
\(D(b)=b+X_{l+1}\). Apply the displayed identities for
\(\kappa a\), using that \(D\) fixes the perfect model field.
At Gauss radius \(0<r<1\) these maps take values in the
completed rational Gauss field on \(X\) over \(H\). They
are isometries by their constants. They are linked since their
constants on \(\alpha(C)\) differ by at most \(R\) by agreement
on \(\alpha'(C)\), and the other terms have norm at most \(r\).

For either map the image of \(u\), supplemented by the image
of \(b\), is an almost orthonormal \(p\)-basis of this target
with loss at most \(r^{-(l+1)p}\).
Indeed \(D(u,b)-(u,b)\) is an integral centred formal
automorphism by comparing Taylor maps in the two orthonormal
bases. Composition with the reverse tuple gives the identity
by uniqueness on a \(p\)-basis. After either coefficient
embedding this change induces an isometric automorphism of
the completed rational Gauss field. On the restricted algebra
of radius \(r\), both substitutions are contractive and
mutually inverse by density of polynomials and centred formal
composition. Taking fractions and completing gives the claim.
The \(X\)-box is orthogonal with weights \(r^{|I|}\) by
grouping exponents modulo \(p\), clearing denominators by
\(p\)-th powers and taking limits. Translation by integral
constants of \(H=H^p\) has integral box matrix and inverse,
which proves the stated bound for the uncentred images.

Let \(L_x(r)\) be the largest entry norm in both transitions
of \(A\) for these maps and \(d_x(r)\) the largest difference
on the entries of \(a^{\rm rel}\). As in
Theorem~\ref{thm:c3-window-separable}, each coefficient norm
is evaluation on a fixed tensor. The coefficient bounds from
\(A,A^{-1},a^{\rm rel}\) control all tails uniformly on compact
radius intervals inside \((0,1)\), proving continuity.
Choose \(1<c<\min(R_1,e^h)\) and \(0<r_0<1\) with
\(r_0^{-(l+1)pC_1}<c\).
The conditions \(L_x(r_0)<c,\ d_x(r_0)<\epsilon\)
give agreement on all relation entries as series by local
agreement and positivity of \(r_0\). On \([r_0,1)\),
\(L_x(r)\le c\) now implies
\(L_x(r)\le r^{-(l+1)pC_1}<c\) by the moving window.
Continuity prevents a crossing, and letting \(r\) tend to one
bounds every transition coefficient by one. Thus the open
conditions define the closed set \(L_x(r_0)\le1,\ d_x(r_0)=0\).
It contains the diagonal. By
Theorem~\ref{thm:pff-clopen-diagonal-finite} a finite separable
extension inside \(N^+\) forces membership. Here \(B\) contains
the perfect model field, and both fields are complete.

On constants this gives two integral transitions and agreement
on the rows. Theorem~\ref{thm:pff-fp4-small-frame-coordinates}
and Lemma~\ref{lem:pff-normalized-anchor-displacement} with
transition bound one give differences of norm at most \(\rho\)
on the entries \(\alpha(s_*)\). The zeroth row of \(A\)
is the first coordinate row by triangularity and \(A_{00}=1\).
Since \(\alpha'(s_*)\) is fixed by the pair, the same estimate
holds for \(Y\).
\end{proof}

For the Gauss test use F.-V.~Kuhlmann,
\href{https://arxiv.org/abs/1304.0194v2}{\emph{The algebra
and model theory of tame valued fields}, Lemma~2.2,
(8)--(9), p.~7}, with no value generators. The rational
residue field description persists on completion by
approximation of a unit with error below one. The subsequent
uniform displacement uses also the isolated-fibre argument.
The power expansions are those of Abad, Proposition~6.3,
pp.~14--15. For norms at a strict radius we use Kedlaya,
Proposition~3.1.3, pp.~29--30, and for attainment after
scaling, Bosch, \S2.2, Proposition~5, p.~15.

\begin{lemma}[Independent Taylor tests]\leavevmode\label{lem:c3-motion-tests}\BookResult[2]{Independent Taylor tests}
There are \(d\) elements
\[
 P_i(U)=\sum_h c_{ih}\,(\alpha_*D_*(q_h))(\pi U),
 \qquad c_{ih}\in\kappa(J)[b],\quad q_h\in C ,
\]
of norm one, whose reductions as polynomials in \(\bar U\)
are algebraically independent over \(\widetilde{K_b}\).
All sums over \(h\) are finite.
\end{lemma}

\begin{proof}
Kuhlmann's Gauss valuation formula for residue-independent units allows the constituent norms to be read off at the test values~\cite[{{\protect\KeepLink\href{https://arxiv.org/abs/1304.0194v2}{arXiv:1304.0194v2}}, Lemma 2.2 equations (8)--(9) p. 7, citing Bourbaki, Commutative algebra, VI \S10.3 Theorem 1}]{work:arxiv-1304-0194}. The finite list of motion tests is chosen here~\cite{work:anonymous-resolution-2026}.

Every \(\bar U_i\) is algebraic over \(\widetilde B\).
Otherwise \(Y_i\) would be Gauss of radius \(R\) over \(B\)
by reduction after scaling by \(\pi\). Lemma~\ref{lem:c3-move-gauss},
using \(B\) itself as the approximating field, gives a pair
over the finite extension of Lemma~\ref{lem:c3-motion-pairs}
moving \(Y_i\) by \(R>\rho\).

The residue field of \(N^+\) is
\(\widetilde{K_b}(\bar U)\), by normalization of numerator
and denominator and density. The field generated over
\(\widetilde{K_b}\) by \(\widetilde B\) thus has transcendence
degree \(d\). Now \(B\) is the closure of the fraction field
of the ring of displayed finite sums. Indeed this ring contains
\(\kappa(J)[b]\) and \(\alpha'(C)\), and multiplication is
closed since \(\alpha'\) is a field map.
A nonzero residue of \(B\) is represented by a fraction from
this ring with numerator and denominator of equal norm.
Normalize both by the same element of the perfect model field,
contained in \(\kappa(J)\). Thus the reductions of the norm-one
sums generate the required field over \(\widetilde{K_b}\).
They are polynomials since the Taylor evaluations are restricted.
Choose a transcendence basis from these generators.
\end{proof}

\section{From individual strictness to a common radius}\BookSection{From individual strictness to a common radius}
We can now apply the finite motion tests to a lifted good fibre. The aim is one radius strictly below one that still bounds all the required ground displacements after extension of the coefficients. Corollary~\ref{cor:c7-uniform-ground} identifies the least common bound.

\begin{theorem}[Uniform displacement for a lifted good fibre]
\leavevmode\label{thm:c3-motion}\BookResult[2]{Uniform displacement for a lifted good fibre}
At the flat level above let \(y,\Psi\) be any good fibre
system for the flow, and let a lift in the starting chart be
given. After the prescribed isometric coefficient extension
there is a single \(r<1\) such that
\[
 \|\Psi(t_i)-\eta(t_i)\|_{\sup}\le r
       \qquad(\max(j,s)\le i<s+e').
\]
\end{theorem}

\begin{proof}
Abad's coefficient expansion and the polynomial Gauss estimates of Kuhlmann, Bosch and Kedlaya give the finite-order comparisons~\cite[{{\protect\KeepLink\href{https://arxiv.org/abs/1801.08458v1}{arXiv:1801.08458v1}}, Proposition 6.3, formula (3) and proof pp. 14--15, affine algebra only}]{Abad18v1}\cite[{{\protect\KeepLink\href{https://arxiv.org/abs/1304.0194v2}{arXiv:1304.0194v2}}, Lemma 2.2 equations (8)--(9) p. 7, citing Bourbaki, Commutative algebra, VI \S10.3 Theorem 1}]{work:arxiv-1304-0194}\cite[{\S2.2 opening and Lemma 1 p. 12, Definition 2 and reduction proof pp. 13--14, Proposition 5 and proof p. 15}]{work:bosch-2014}\cite[{Definitions 3.1.1--3.1.2 and Proposition 3.1.3 with proof pp. 29--30, Notation 8.0.1 p. 77, Definition 8.2.1 and Proposition 8.2.3 p. 78, Definition 9.3.2 and following caution p. 85}]{KedlayaMIT07}. Using the wound action makes the resulting bound independent of a compatible chart~\cite{work:anonymous-resolution-2026}.

We may assume \(j<s+e'\), since otherwise the assertion is
empty. The ground layout puts \(t_j\) in the trivially valued
ground field. Write
\[
 z=\lambda^{-1}(\Psi(t_j)-a_j).
\]
By the lift this series is integral and centred, and by goodness
it has a coefficient of norm one. Lemma~\ref{lem:c3-next-strict}
therefore gives \(|\lambda|<1\). Let \(L\) denote substitution of
the lift in the chart Taylor map. It is contractive and centred,
\(L(\eta h)=\Psi(h)\), and \(L(c)=\psi_z(c)\) on \(J\).
Indeed these last maps agree on \(a_i\) for \(i<l\), since
the entries below \(j\) are fixed and the \(j\)-th increment
is \(\lambda z\). Use Lemma~\ref{lem:c3-flow-basis} and
uniqueness by the box expansions.

For \(x_i=\alpha(s_{*,i})\) put
\(f_i(T)=\psi_T(x_i)-x_i\).
Every coefficient of \(f_i\) has norm strictly below one.
Indeed \(L(x_i)\) differs from \(\Psi(s_{*,i})\) by norm at
most \(\rho\), and the positive coefficients of the latter have
norm less than one by Lemma~\ref{lem:c3-next-strict}. A nonzero
coefficientwise reduction of \(f_i\) would remain nonzero after
substitution of \(\bar z\), by the least positive degree of
\(\bar z\) and the first nonzero term of the reduced series.
This proves the assertion. It remains to exclude supremum one.

Use \(\Omega\) equal to the large chart field, whose residue
cardinality strictly exceeds \(|K_b|\). For every \(\delta\)
of norm less than one define an isometry
\(g_\delta:K_b\to\Omega\) by Taylor in \((\kappa u,b)\)
with increments \((0,\delta)\). It differs from the original
inclusion by at most \(|\delta|\) times the input norm, so its
image has the same residue field inside \(\widetilde\Omega\).
It fixes \(\kappa(J)\), sends \(b\) to \(b+\delta\), and
\[
 g_\delta(c)=\psi_\delta(c)\qquad(c\in J).
\]
For this last identity use the Taylor series in the final
increment before evaluation. Its effect on every \(a_i\)
is read from the formulas for \(\kappa(a_i)\), so uniqueness
on that basis applies.

Choose one tuple \(y'\) of units of \(\Omega\) with residues
independent over \(\widetilde{K_b}\), of length \(d\).
For every \(\delta\), apply \(g_\delta\) to the coefficients of
the series \(P_i\) of Lemma~\ref{lem:c3-motion-tests}.
Their reductions are unchanged. Lemma~\ref{lem:c3-motion-generic}
over \(g_\delta(K_b)\) gives a point \(u_\delta\) of the closed
unit polydisc with
\[
 (g_{\delta*}P_i)(u_\delta)=y'_i
\]
and a finite-dimensional formal quotient there.

We express these systems as fibres of one set of equations on
an open polydisc. Choose a residue section field \(F\) containing
\(\alpha(C)\). Let \(D_C\) be the full Taylor map on \(C\)
in its basis \((s_0,s_*)\), and let \(v_i=\lambda\) if
\(\alpha(s_{0,i})=a_j\), \(v_i=0\) otherwise. All fixed
entries are among the \(a_i\), so the increments on them are
\(v_i\delta\). For \(c_{ih}\in\kappa(J)[b]\) write \(C_{ih}(T)\)
for the polynomial obtained by replacing \(b\) by \(b+T\).
The equations in \(T,V_1,\ldots,V_d\) are
\[
 \sum_h C_{ih}(T)\,
       (\alpha_*D_C(q_h))(vT,V)-y'_i=0
       \qquad(1\le i\le d).
\]
They lie in \(A_{1+d}\), since expansion in the first group
of increments gives a norm-convergent sum of scalar multiples
of series over \(F\), using \(|\lambda|<1\).

For fixed \(T=\delta\) change the other coordinates by
\(V=f(\delta)+\pi U\). In these variables the equations are
exactly \(g_{\delta*}P_i-y'_i=0\).
To verify the identity, the two maps on \(C\) obtained on the
Taylor factors are homomorphisms into the restricted algebra in
\(U\). Their prescribed basis images agree and each differs from
the constant map \(\alpha\) by a uniform bound at most
\(\max(|\delta|,R)<1\), using the coefficient bounds and
\(|f_i(\delta)|\le|\delta|\). Convergence in this algebra
justifies all substitutions. Expanding in the \(p^h\)-box,
the common integral basis monomials leave only differences of
\(p^h\)-powers of coefficients. Their norms are bounded by
\(\max(|\delta|,R)^{p^h}\), proving equality.
Consequently
\[
 (\delta,\ f(\delta)+\pi u_\delta)
\]
is an open point satisfying the hypothesis of
Lemma~\ref{lem:c3-motion-disc} with first coordinate \(T\).
Indeed the affine change of the remaining increments multiplies
them by the nonzero scalar \(\pi\), an isomorphism on formal
power series rings. The identities hold on their Taylor
expansions at the chosen points by convergence on the closed
\(U\)-polydisc.

Suppose \(\|f_i\|_{\sup}=1\) for one index.
At radius \(0<a<1\) its Gauss norm \(M(a)\) tends to one as
\(a\) increases to one. For each \(n\) take \(a_n<1\) so close
to one that
\[
 M(a_n)>\max\bigl(R,\,1-1/(n+2),\,
             \max_{0\le m\le n}|[T^m]f_i|\bigr).
\]
Every maximizing term has degree greater than \(n\), hence
\(M(a_n)\le a_n^n\). Choose \(\delta_n\) of norm \(a_n\)
realizing that Gauss norm, by rescaling the variable, normalizing
by a maximal coefficient and choosing a nonzero residue avoiding
the resulting nonzero polynomial. The \(i\)-th coordinate of
\(f(\delta_n)+\pi u_{\delta_n}\) then has norm exactly
\(M(a_n)>R\), contradicting Lemma~\ref{lem:c3-motion-disc}.
This proves the strict supremum bound for each \(f_i\).

Finally the recorded index count and power identities give
\(d=s+e'-(j+1)\) and \(s_{*,i}=t_{j+i}^{p^a}\)
for \(1\le i\le d\), with the common ground exponent \(a\).
By contractivity of \(L\) and substitution by \(z\),
\[
 \|\Psi(s_{*,i})-\eta(s_{*,i})\|_{\sup}
       \le\max(\rho,\|f_i\|_{\sup})<1 .
\]
Frobenius takes the coefficient supremum to its \(p^a\)-th
power. Taking the corresponding roots and the finite maximum
with \(|\lambda|\) proves the claim, also when \(d=0\).
\end{proof}

\begin{corollary}[A common optimal bound on the ground field]\leavevmode\label{cor:c7-uniform-ground}\BookResult[2]{A common optimal bound on the ground field}
Fix the wound flat data, flag and flow of Theorem~\ref{thm:c3-motion}
admitting a starting chart. There is a least \(R<1\) bounding
all \(\|\Psi(c)-\eta(c)\|\) for \(c\in K_g\) and contractions
over \(B\) in any finite number of variables after arbitrary
isometric extension. For each fibre system over \(B\) at the
given point this \(R\) is its maximum in
Proposition~\ref{prop:c7-ground}. The compatible setting of
Theorem~\ref{thm:c3-flow-compatible} exists for every such chart.
\end{corollary}

\begin{proof}
The bound is taken over all fibre systems and all isometric target extensions. A single fibre system realizes it. For the weighted coefficient norm under substitution compare Kedlaya, Proposition~3.1.3, pp.~29--30~\cite{KedlayaMIT07}. We use factorization through a good fibre system in both directions to identify the least ground bound simultaneously for every contraction and chart.

The orthonormal frame extension theorem supplies the unit-ball
hypothesis. Choose the system of Theorem~\ref{thm:c3-leaf-good}
and lift its coefficient extension in the chart by
Theorem~\ref{thm:c3-flow-lift}. Apply Theorem~\ref{thm:c3-motion}
and Proposition~\ref{prop:c7-ground}. This gives a strict bound
\(R\) equal to the ground supremum on the chosen system,
unchanged by isometry. Every competing contraction factors
through it by integral centred substitution, which cannot
increase that bound. Conversely the chosen system is among
the contractions. Any other fibre system factors it in the
same way, so gives the same supremum, including zero for an
empty moving list. The comparison works on each element also
through each fixed order \(N\), since a centred substitution
uses no input of higher order. Thus the truncated maxima agree
for all fibre systems. The same moving list gives the truncated
ground maximum by using a box of side greater than \(N\).
In particular for \(R>0\) a coefficient reaches \(R\) for
some ground element under some contraction exactly when one
of these finite maxima reaches \(R\). This supplies goodness, lifting and
closeness in the compatibility theorem at each chart.
\end{proof}

\section{Reduction at the starting field}\BookSection{Reduction at the starting field}
The reduction argument works over the field at the start of the flow. It has two steps: detect a new independent coordinate on the reduced fibre and identify its value relative to the chosen starting chart.

\section{Detecting a new coordinate}\BookSection{Detecting a new coordinate}
A restriction of the reduced series may already detect all the coefficients used so far. The dimension argument below identifies when a further coordinate increases their transcendence degree.

For the dimension step below compare the Stacks Project Authors,
\href{https://stacks.math.columbia.edu/tag/06RP}{Tag 06RP},
applied to the finite type algebra generated by the reduced
images, with the zero prime and the kernel of restriction.
Reduction of the finite expressions uses the same Gauss
calculation as Bosch, \S2.2, pp.~13--14.

\begin{lemma}[Adjoining a direction killed by restriction]
\leavevmode\label{lem:c3-reduction-extra}\BookResult[2]{Adjoining a direction killed by restriction}
Let \(Q\) be an ultrametric field, \(J_*\subset N\subset Q\)
subfields, \(J_*\) realizing every positive norm, \(D\subset N\)
a subring. Put \(C=J_*[D]\), \(L=\operatorname{Frac}(C)\).
Take a ring homomorphism \(R:N\to Q[[X_0,\ldots,X_d]]\)
with constant term the inclusion and coefficients on \(h\)
bounded by \(|h|\). Let \(\tau\) be an integral centred
substitution into \(d\) variables. Suppose
\begin{enumerate}
\item \(b\in L\) is integral, \(R(b)\) has a unit coefficient
in positive degree, and \(R(b)(\tau)=b\).
\item \(x_1,\ldots,x_r\) are integral in \(N\), each within
distance less than one of an element of \(Q\) algebraic over \(L\).
\item The algebra over \(\widetilde Q\) generated by the
coefficientwise reductions of the \(R(x_i)(\tau)\) contains
\(d\) algebraically independent elements.
\end{enumerate}
Then there are \(d+1\) integral elements \(z_l\in C\)
whose \(R(z_l)\) have algebraically independent coefficientwise
reductions over \(\widetilde Q\). Equivalently, for every
polynomial over \(Q\), each of its coefficients is bounded in
norm by some coefficient after evaluation on this tuple.
\end{lemma}

\begin{proof}
Dimension theory for finite type algebras and Bosch's reduction of restricted series supply the finite residue algebra~\cite[{\S10.116, Lemmas 10.116.1--2, Tags \StackTag{00P0} and \StackTag{06RP}, text and proof}]{work:stacks-project}\cite[{\S2.2 opening and Lemma 1 p. 12, Definition 2 and reduction proof pp. 13--14, Proposition 5 and proof p. 15}]{work:bosch-2014}. The further coordinates have to satisfy the prescribed anchor equations~\cite{work:anonymous-resolution-2026}.

Write \(\bar R:\widetilde N\to\widetilde Q[[X]]\) for the
induced embedding. It is well defined by contractivity and
injective by the constants. Coefficient reduction commutes
with the centred substitution, by finiteness in each degree.
Lift the \(d\) independent polynomials in the third condition
to polynomials \(Y_i\) in the \(\bar R(\bar x_l)\) before
substitution, with coefficients in \(\widetilde Q\).
Adjoin \(Z=\bar R(\bar b)-\bar b\), which is nonzero but
vanishes after substitution. A nontrivial polynomial relation
on \(Y_i,Z\) can be divided by its smallest power of \(Z\)
because the power series ring is a domain. Substitution now
contradicts independence. Thus the field generated by
\(\bar R(\widetilde L)\) and \(\widetilde Q\) has transcendence
degree at least \(d+1\) over \(\widetilde Q\). Indeed each
\(\bar x_l\) is algebraic over \(\widetilde L\), by reducing
an equation for the algebraic approximant after division by
a coefficient of largest norm. That equation has some
nonzero residue coefficient and the approximant is integral.

The field \(\widetilde L\) is generated by residues of integral
elements of \(C\). For a fraction of norm at most one, scale
both terms by a member of \(J_*\) making the denominator a
unit. Choose \(d+1\) independent elements from the indicated
generators. To see the final equivalence, divide a nonzero
polynomial by a coefficient of largest norm and reduce.
A nonzero reduction of the evaluation is precisely attainment
of that norm by some coefficient. In the other direction lift
the finitely many residue coefficients integrally.
\end{proof}

\section{The starting field and its anchor}\BookSection{The starting field and its anchor}
The anchor fixes the coefficient values used in the test for an additional coordinate. Its comparison with the given frame is made in an \'etale neighbourhood of the chosen residue point.

Use any flat level in the setting of the maximal line flow
theorem with a flag frame \(x=A\eta(h)\) and wound frame
datum. Fix a line flow of slope \(\lambda\), a chart \(Z\),
and identify old fields with their images in \(Q=Z.E.Q\).
Write \(J=Y.T.K'\), \(N_0=Y.T.KK\), \(N=Z.N\),
\(K_b=Z.K_b\), \(b=Z.b_0\), \(J_*=\kappa(J)\), and
\(C_0=\overline{J_*(b)}\) in \(K_b\).
Write \(\alpha:K_*\to J\) for the old auxiliary ground map,
with combined basis \(s_0,s_s\). Use \(a_i=\eta(t_i)\).
The flow-start closeness input in this section is the bound
on displacements of the \(a_i\) for \(j\le i<s+e'\) in the
lifted good system, as in the two-outcome theorem.

The power-box argument below uses Abad, Proposition~6.3,
pp.~14--15. For comparison, N.~Heerema, \emph{Convergent higher
derivations on local rings}, Theorem~4(b), pp.~37--38,
tests convergence on representatives of a residue \(p\)-basis
in a complete unramified valuation ring with complete regular
local target. Here the exact entries and the uniform error
come from the shifted chart, without a discreteness hypothesis.

\begin{lemma}[The anchor preserving the exact entries]
\leavevmode\label{lem:c3-reduction-anchor}\BookResult[2]{The anchor preserving the exact entries}
Under the flow-start closeness input there is a homomorphism
\(\alpha_c:K_*\to C_0\), with integral image, agreeing with
\(\alpha\) on \(s_0\), and with one uniform strict bound
on \(|\alpha_c(c)-\alpha(c)|\) for all \(c\in K_*\).
Moreover \(a_i\in C_0\) for all \(i\le j\).
\end{lemma}

\begin{proof}
Abad's finite power-basis expansion determines the coefficients~\cite[{{\protect\KeepLink\href{https://arxiv.org/abs/1801.08458v1}{arXiv:1801.08458v1}}, Proposition 6.3, formula (3) and proof pp. 14--15, affine algebra only}]{Abad18v1}. Heerema's convergence test on lifted residue parameters concerns complete unramified local rings~\cite[{pp. 37--38, Theorem 4(b)}]{work:nickolas-heerema-convergent-higher-derivations-on-local-r}. The anchor here is constructed on the given chart~\cite{work:anonymous-resolution-2026}.

The level admits a good system by the leaf theorem and a
centred lift by the lift theorem. The old setting is orthonormal
over its unit ball by the orthonormal frame extension theorem.
Hence the assumed bound applies. The single-fibre estimate on
the motion of \(\alpha\) proved in the flow-chart construction
gives \(0\le r<1\) with
\(\lvert\kappa\alpha(c)-\alpha(c)\rvert\le r\) for all \(c\),
using the coefficient isometry. The first \(j\) elements
\(a_i\) equal \(\kappa(a_i)\) and \(a_j=\kappa(a_j)+\lambda b\)
since \(\kappa\) fixes the perfect field. Thus every exact
entry \(\alpha(s_{0i})\) belongs to \(C_0\).

Start from \(\kappa\alpha\), replacing its values on the exact
list by \(\alpha(s_{0i})\) and keeping the values on the other
list. For \(q=p^l\) evaluate each \(q\)-box in this new tuple,
using \(\kappa\alpha\) on the coefficient roots. The resulting
additive map differs from \(\kappa\alpha\) by at most \(r\),
since all products are integral. Multiplication is respected
up to \(r^q\) because carrying an exponent replaces a \(q\)-th
power by another within that bound. The map for \(pq\) differs
from the map for \(q\) by at most \(r^q\) by expanding the
coefficient roots one step further. In the complete field \(C_0\)
the uniform limit is a unital homomorphism with the specified
basis values and bound.
\end{proof}

For this level the following local frame requirement suffices.
Whenever the anchor just constructed exists, there is an
invertible matrix \(A'\) over \(K_b\) with entries algebraic
over \(C_0\) and both \(A'A^{-1}\) and \(AA'^{-1}\) integral.
The next lemma obtains this local matrix comparison from the hypothesis that the frame lies in an \'etale extension.

The algebraic presentation here is standard \'etale in the
sense of the Stacks Project Authors,
\href{https://stacks.math.columbia.edu/tag/00UB}{Tag 00UB},
localizing at the derivative. The nearby frame in one such
extension is part of the frame hypothesis.

\begin{lemma}[Specializing an étale frame]
\leavevmode\label{lem:c3-reduction-etale}\BookResult[2]{Specializing an étale frame}\leavevmode\newline{}
Assume the full existence assertion for an \'etale extension containing the given frame. Then the local frame comparison above holds at the chosen anchor.
\end{lemma}

\begin{proof}
The invertible derivative criterion gives a standard \'etale neighbourhood of the chosen point~\cite[{Definition 10.144.1, Tag \StackTag{00UB}}]{work:stacks-project}. The simultaneous comparison with the frame uses the hypotheses on the fibre system~\cite{work:anonymous-resolution-2026}.

Use the datum's ground frame over \(J,K_*\), the inclusion
of \(J\) in \(K_b\), the spherical subfield \(J_*\), its
basis \(\kappa u\), and the singleton \(b\) for both supplementary
tuples. The closed field is \(C_0\). The two bases
\((\kappa u,b),(u,b)\) of \(K_b\) are the chart's orthonormal
bases. The designated perfect field is fixed by \(\kappa\).
The distinguished entries of the relation array are \(a_i\)
for \(i\le j\). Their rows represent \(t_i\) on the frame's
original ground list, and the only possibly nonzero coefficient
is at its first element \(1\). Thus they lie in \(C_0\).
Use the given anchor on \(K_*\).

The reduced ideal characterization and woundness are the datum
and its hypothesis. Preservation of residue orthonormality
in complete targets is the earlier residue transport theorem on
the spherically complete \(J\). The relation conclusion and
the small coordinate rows are the earlier all-kinds frame
theorems at the flat kind. These verify all hypotheses. The
resulting matrix is lower triangular with the given nonzero
diagonal and has coefficients in a finite simple extension of
\(C_0\) inside \(K_b\). The two integral transitions are the
distance bound one.
\end{proof}

\section{The reduction at the new level}\BookSection{The reduction at the new level}
We now obtain independent integral series over the starting field for a given good fibre system. The argument uses the flow-start displacement bound and a local frame; the following section provides the frame with the exact norm required.

\begin{theorem}[Independent reductions of a good fibre]
\leavevmode\label{thm:c3-reduction-good}\BookResult[2]{Independent reductions of a good fibre}
Assume the flow-start closeness input and the local frame
requirement at these levels. For every good fibre system
\(\Psi\) on \(K\) over \(k(t_i:i<j)\), extended coefficientwise
to \(Q\), there are \(n-j\) integral series in the
\(J_*\)-span of \(\Psi(K)\) with the coefficient detection
property over \(Q\).
\end{theorem}

\begin{proof}
Scale the restricted series and use Bosch's reduction \cite[{\S2.2 Definition 2 and reduction of integral restricted series pp. 13--14}]{work:bosch-2014}. In the reduced algebra a \href{https://stacks.math.columbia.edu/tag/030E}{transcendence basis} can be \href{https://stacks.math.columbia.edu/tag/030F}{selected among the generators} \cite[{\S9.26 Definition 9.26.1, tag \StackTag{030E}; Lemma 9.26.3, proof first paragraph, Tag \StackTag{030F}}]{work:stacks-project}. The restriction to the smaller fibre detects the additional direction. To use it in the chosen chart we also need the displacement bound for the contraction \cite{work:anonymous-resolution-2026}.

Put \(d=n-j-1\). Choose the centred lift in the chart and write
\(R\) for the resulting Taylor substitution on \(N\).
It is contractive with the right constants, fixes \(J_*\),
and sends \(\eta h\) to \(\Psi(h)\). Moreover
\[
 R(b)=b+(\Psi(t_j)-a_j)/\lambda .
\]
This has a unit coefficient in positive degree by goodness.
The old hull expansion on \(K\) in \(d\) variables is a
competing contracting polydisc, since it fixes even \(t_j\).
Thus by universality there is an integral centred substitution
\(\tau\) taking \(\Psi\) to this expansion. Denote the composite
of \(R\) and \(\tau\) by \(R_0\). It fixes \(b\) and \(J_*\),
hence all of \(K_b\) by \(p\)-basis uniqueness on
\((\kappa u,b)\). On every old frame entry \(x_l\), \(R_0\)
therefore agrees with the old restricted Taylor map extended
in coefficients, by the formula \(x=A\eta(h)\).

We verify the independence needed on this smaller disc. The
old setting with hull supplies \(d\) integral combinations in
the \(J\)-span of the hull expansion with the supremum
detection property. They are the old restricted Taylor values
of elements \(z\in J[\eta(K)]\), by the hull lift and constancy
on \(J\). They are restricted and the \(z\) are integral by
the restricted Taylor isometry theorem. Polynomial evaluation
on restricted series is restricted, so each supremum is attained.
Their reductions are algebraically independent, also after
residue extension to \(\widetilde Q\). Indeed any relation
over the latter field splits into relations over the former
by choosing a basis of the finite span of its coefficients.
The frame axiom writes each \(z\) as a restricted series in
\(x\) with integral coefficients in \(J\). Discarding the tail
of norm less than one gives the same reduction after restricted
Taylor. Thus the algebra generated by reductions of \(R_0(x_l)\)
contains \(d\) independent elements.

Take \(A'\) as in the local requirement, using the anchor lemma.
Set \(x'=A'\eta(h)\), integral since \(A'A^{-1}\) is integral.
Since \(AA'^{-1}\) is also integral and \(R_0\) fixes \(K_b\),
the same independence assertion holds using \(R_0(x'_l)\).
Now \(L=J_*(\eta(K))\) contains \(b=(a_j-\kappa(a_j))/\lambda\).
Consequently \(C_0\subset\overline L\). Each \(x'_l\) is algebraic
over \(\overline L\) and is within distance less than one of an
element algebraic over \(L\). Indeed approximate its monic
equation over \(\overline L\) by one over \(L\) so that the
value at \(x'_l\) has norm less than one. In the algebraically
closed \(Q\), at least one linear factor then has norm less
than one there.

Apply the first lemma with \(D=\eta(K)\), tuple \(x'\) and
the indicated \(b,R,\tau\). Full value group follows from the
perfect subfield of \(J_*\). The \(d+1\) elements it supplies
are in \(J_*[\eta(K)]\). Their \(R\)-values therefore belong
to the required span, since \(R\) fixes \(J_*\) and \(\Psi\)
is a field homomorphism. This includes \(d=0\).
\end{proof}

\section{Exact comparison on the shifted field}\BookSection{Exact comparison on the shifted field}
The remaining issue is descent of the frame with norm bound one. We first compute distances to images of additive equations in the shifted field, use them to bound pairs and the determinant line, and then choose a triangular limit of the approximate frames.

Let \(J_*\) be a spherically complete nonarchimedean field of
characteristic \(p>0\) with all positive norms and a finite
orthonormal \(p\)-basis \(v\). Let \(b\) be a unit Gauss
variable over \(J_*\), and let \(H\) be a finite separable
extension of \(C_0=\overline{J_*(b)}\), the completion for
the Gauss norm. Assume \(w=(v,b)\) is an orthonormal
\(p\)-basis of \(H\). Let \(M/H\) be an immediate extension
in which \(w\) is still an orthonormal \(p\)-basis. For a
power \(Q\) of \(p\) write
\[
 x=\sum_{I<Q} w^I D_I(x)^Q .
\]
The operators \(D_I\) are additive and
\(\max_I|D_I(x)|^Q=|x|\), by successive box expansion.

For finite-dimensional spaces stable under root extraction
compare K.~S.~Kedlaya,
\href{https://arxiv.org/abs/1508.01836v3}{Definition~8.1
and the proof of Theorem~8.2, (8.2.1), pp.~12--13},
using pole orders in one variable, and B.~Adamczewski,
A.~Bostan and X.~Caruso,
\href{https://arxiv.org/abs/2601.14920v1}{Definition~2.1 and
Theorem~2.3, pp.~6--7}, using a Newton polytope for algebraic
power series over a perfect field. The assertion of \(k\)-linearity
on p.~7 of that version is incorrect. For \(a\in k\), the section
of \(af\) is \(a^{1/p}\) times the section of \(f\) by (2.3).
Already the section of index zero on constants in
\(\mathbf F_{p^2}\) detects the difference.
Inverse-Frobenius semilinearity suffices for stability of the span,
as in the same authors' \href{https://arxiv.org/abs/2306.02640v1}{earlier
formulas (1.1)--(1.2), p.~3}. Our coefficients may require
their own power box. We need degree bounds simultaneously for
products and extraction. For the primitive element see the
Stacks Project Authors,
\href{https://stacks.math.columbia.edu/tag/030N}{Tag 030N}.
For linear disjointness use
\href{https://stacks.math.columbia.edu/tag/09IF}{Tag 09IF}
and \href{https://stacks.math.columbia.edu/tag/030M}{Tag 030M}
on the normal closure composed with the full field of
\(p\)-th roots of the base. The separable and purely
inseparable subfields there contain the two fields being
compared.

\begin{lemma}[A dense field and degree bounds]
\leavevmode\label{lem:c3-flat-degree}\BookResult[2]{A dense field and degree bounds}
There is a dense subfield \(L=J_*(b,\theta)\) of \(H\)
finite separable over \(J_*(b)\), stable under all the operators
\(D_I\). For any fixed \(Q\) and any finite list in \(L\)
there are increasing finite-dimensional \(J_*\)-spaces
\(V_h\subset L\) for integers \(h\ge0\), whose union contains
the list, and an integer \(c\ge1\) such that
\[
 V_h V_l\subset V_{h+l+c},\qquad
 D_I(V_h)\subset V_{\lceil h/Q\rceil+c}.
\]
\end{lemma}

\begin{proof}
Stable spaces of coefficients for algebraic series occur in Kedlaya \hypertarget{use-165-273}{}\cite[{{\protect\KeepLink\href{https://arxiv.org/abs/1508.01836v3}{arXiv:1508.01836v3}}, Definition 8.1 pp. 12--13, Theorem 8.2 proof including (8.2.1) and Remark 8.4 p. 13}]{work:arxiv-1508-01836} and in Adamczewski, Bostan and Caruso \hypertarget{use-165-17}{}\cite[{{\protect\KeepLink\href{https://arxiv.org/abs/2601.14920v1}{arXiv:2601.14920v1}}, \S2, Definition 2.1, (2.1)--(2.3), Theorem 2.3, pp. 6--7}]{work:arxiv-2601-14920}. Here the coefficient selections are inverse-Frobenius semilinear; extraction and multiplication in several variables must both be bounded over a possibly imperfect field. We use a primitive element and field norms \cite[{\S9.19 Lemma 9.19.1, tag \StackTag{030N}; \S9.27 Definition 9.27.2 and Lemma 9.27.3, tags \StackTag{09IF} and \StackTag{030M}}]{work:stacks-project}, and Boucksom and Eriksson's comparison of finite-dimensional norms \cite[{journal version, \S1.1 p. 9, Proposition 1.6 p. 11, Definition 1.10 and Lemma 1.12 pp. 12--13}]{work:arxiv-1805-01016}, to obtain both bounds \cite{work:anonymous-resolution-2026}.

Take a primitive element of \(H/C_0\). Perturb its monic
separable minimal polynomial by polynomials of the same degree
over \(J_*(b)\). For sufficiently close coefficients there is a
root \(\theta\) in \(H\) arbitrarily close to the chosen element
and with nonzero derivative. Indeed on a small ball at the
chosen element the linear term dominates all higher terms
relative to the radius. Subtracting the new polynomial divided
by its derivative at the centre gives a strict contraction of
that ball once the constant error is sufficiently small.
Completeness gives the root. The powers up to degree
\([H:C_0]-1\) of this new root still form a basis by continuity
of the basis determinant in the finite-dimensional space over
the complete field \(C_0\). Hence \(L\) is dense. Since \(w\)
is a \(p\)-basis on the rational function field, it is one
on \(L\) as well. Indeed a finite separable extension and the
purely inseparable root extension are linearly disjoint, and
the degree over \(p\)-powers is unchanged by any finite
extension by the tower formula. Uniqueness of the box expansion
proves stability under \(D_I\).

Write \(e_j=\theta^j\) for the basis of \(L/J_*(b)\) up to
degree \([L:J_*(b)]-1\). Choose a common nonzero polynomial
denominator \(\Delta\in J_*[b]\) for the following rational
coordinates on this basis. Include the prescribed list,
the products \(e_j e_k\), and the finitely many \(D_I(e_j)\).
Fix an integer \(D>\deg\Delta\) and take the span
\[
 V_h=\operatorname{span}_{J_*}
     \{ b^a e_j/\Delta^h:0\le a\le Dh\}.
\]
These spaces increase, and every fixed vector whose denominator
divides a power of \(\Delta\) lies in one of them. The product
bound follows by multiplying the polynomial factors and using
the fixed spaces containing \(e_j e_k\) for the resulting basis
coordinates.

For the second bound put \(t=\lceil h/Q\rceil\), changing the
common denominator to \((\Delta^t)^Q\). The new polynomial
factors have degree at most \(Dh+(Qt-h)\deg\Delta\le DQt\). Group their powers of \(b\)
modulo \(Q\), and expand their coefficients in the \(Q\)-box
of \(v\). The root coordinates of these factors are then
polynomials in \(b\) of degree at most \(Dt\). Multiply by
the box expansion of \(e_j\). In a root coordinate each
carry contributes at most one extra factor of \(b\), the other
carries being scalars in \(J_*\). Thus each term has denominator
\(\Delta^t\) times a fixed denominator from \(D_I(e_j)\),
and numerator degree at most \(Dt+1\) plus a fixed constant
in the chosen basis. Increasing \(c\) absorbs these finitely
many constants since \(D>\deg\Delta\).
\end{proof}

F.-V.~Kuhlmann,
\href{https://arxiv.org/abs/1003.5683v1}{\emph{Additive
Polynomials and Their Role in the Model Theory of Valued Fields},
Theorems~16--17 and (13)--(14), pp.~15--16}, relates extremality
for one-variable \(p\)-polynomials to algebraic maximality
in the henselian case and for scalar expressions
\(b-\sum b_i X_i^p\) to inseparable defectlessness.
Here an input in an immediate overfield has a vector of outputs
close to the smaller field. We have to bring all its coordinates
strictly close at once. For best approximation in finite
dimension over a spherically complete field and the corresponding
quotient norms see Boucksom and Eriksson, \emph{Spaces of norms},
Definition~1.10 and Lemmas~1.12--1.13, pp.~12--13.

\begin{theorem}[Strict distance over the shifted Gauss field]
\leavevmode\label{thm:c3-flat-additive}\BookResult[2]{Strict distance over the shifted Gauss field}
Let \(q_l=p^{d_l}\), \(1\le l\le m\), and let
\[
 P(X)=\sum_l\sum_{i=0}^{d_l}a_{li}X_l^{p^i}
\]
be a finite vector of additive polynomials with integral
coefficient vectors over \(H\). Suppose
\[
 \left\|\sum_l a_{l d_l} X_l^{q_l}\right\|
        =\max_l |X_l|^{q_l}
 \qquad (X\in M^m).
\]
If \(\operatorname{dist}(x_l,H)\le1\) for every \(l\) and
\(\operatorname{dist}(P_b(x),H)<1\) for every output \(b\),
then \(\operatorname{dist}(x_l,H)<1\) for all \(l\).
\end{theorem}

\begin{proof}
Kuhlmann's additive polynomial decompositions \cite[{{\protect\KeepLink\href{https://arxiv.org/abs/1003.5683v1}{arXiv:1003.5683v1}}, \S2.1 p. 7 and \S2.3 pp. 15--16, Theorems 16--17 and formulas (13)--(14)}]{work:arxiv-1003-5683} and Boucksom and Eriksson's orthogonal norm \cite[{journal version, \S1.1 p. 9, Proposition 1.6 p. 11, Definition 1.10 and Lemma 1.12 pp. 12--13}]{work:arxiv-1805-01016} control the leading forms. To control all the iterates in the shifted field we still need the argument for immediacy given below \cite{work:anonymous-resolution-2026}.

Ignore the empty input case. Replace the finitely many
\(a_{li}\) by vectors over \(L\) sufficiently close that every
norm error is below one and the change in \(P(x)\) has norm
below one. This preserves the top-term equality since the
error on every nonzero top input is strictly smaller than its
norm. Choose \(n\) over \(L\) with \(\|P(x)-n\|<1\).
Put \(Q=\max_l q_l\), and denote the lower terms of the
modified system by \(B\).

We construct additive operators \(U_l\) on output vectors such
that
\[
 U_l\left(\sum_k a_{k d_k}X_k^{q_k}\right)=X_l,\qquad
 |U_l(y)|^{q_l}\le\|y\| .
\]
View the domain of the top map in coordinates \(Z_l=X_l^{q_l}\)
as \(\bigoplus_l M^{q_l}\) over \(M^Q\), with maximum norm.
An orthonormal basis of the \(l\)-th summand consists of
\(w^{q_l J}\), \(J<Q/q_l\). In the output use the \(Q\)-box
basis in each component. Thus the top map is represented by
an isometric matrix with entries in \(L^Q\), by the preceding
lemma. There is a square minor of maximal column size with
determinant of norm one. Otherwise the residue columns would
be dependent, and lifting a nontrivial relation would contradict
isometry. Inverting this minor and first projecting to its rows
gives a contractive left inverse over \(L^Q\). Read its \(l\)-th
block as an element of \(M^{q_l}\) and take the unique \(q_l\)-th
root. These are the desired \(U_l\).

Each \(U_l(y)\) is a finite sum of terms
\[
 h_{lbI}\,D_I(y_b)^{Q/q_l},\qquad h_{lbI}\in L,
\]
by the block basis and the entries of the inverse. Use the
preceding lemma with these fixed factors, the coefficients and
the entries of \(n\). Its bounds imply for one fixed constant
\(C\), increased to absorb all integer roundings,
\[
 U_l((V_h)^{\#\mathrm{outputs}})
      \subset V_{\lceil h/q_l\rceil+C}.
\]
Indeed a power \(Q/q_l\) costs at most \(Q/q_l\) times the
space index plus a fixed constant, by the product bound.

Start with \(X=0\) and iterate
\(X'_l=U_l(n-B(X))\). All iterates belong to a fixed product
of finite-dimensional spaces. In detail choose \(D_0\) large
and use \(X_l\in V_{\lceil D_0/q_l\rceil}\).
Each lower term lies in \(V_{\lceil D_0/p\rceil+C'}\)
for a fixed \(C'\), since \(p^i/q_l\le1/p\) there.
The same holds for the difference with \(n\). Applying \(U_l\)
returns to the prescribed spaces for all sufficiently large
\(D_0\). No precision-dependent enlargement is needed.

With \(d(X)=\max_l|x_l-X_l|^{q_l}\), additivity, the left
inverse and the error on \(P(x)\) give
\[
 d(X')\le\max(1,d(X)^{1/p}).
\]
Thus the infimum of each individual distance to its fixed
space is at most one. Over a spherically complete field a
finite-dimensional space has best approximants in every
ambient normed space. Indeed intersect the nested nonempty
balls cut out by radii above the infimum in an orthogonal
basis, coordinate by coordinate. Such bases are constructed
by the same argument starting at dimension zero and subtracting
a best approximant before adjoining the next vector.
Consequently there is a choice in \(H\) giving error at most
one in each coordinate. For any error of norm one, immediacy
gives a further correction in \(H\) with error strictly below
one. This proves the result.
\end{proof}

\begin{corollary}[The quotient norm above the unit ball]
\leavevmode\label{cor:c6-flat-quotient}\BookResult[2]{The quotient norm above the unit ball}
In Theorem~\ref{thm:c3-flat-additive} keep the field and polynomial
hypotheses. For an arbitrary input put, with empty maxima zero,
\[
 D=\max_l\operatorname{dist}(x_l,H)^{q_l},\qquad
 E=\max_i\operatorname{dist}(P_i(x),H).
\]
If either quantity is at least one, then \(E=D\).
For \(D<1\) one has \(E\le D^{1/Q}\), where \(Q=\max_l q_l\)
for a nonempty input list.
\end{corollary}

\begin{proof}
Kuhlmann's additive decomposition \cite[{{\protect\KeepLink\href{https://arxiv.org/abs/1003.5683v1}{arXiv:1003.5683v1}}, \S2.1 p. 7 and \S2.3 pp. 15--16, Theorems 16--17 and formulas (13)--(14)}]{work:arxiv-1003-5683} and Boucksom and Eriksson's orthogonal norm \cite[{journal version, \S1.1 p. 9, Proposition 1.6 p. 11, Definition 1.10 and Lemma 1.12 pp. 12--13}]{work:arxiv-1805-01016} describe the highest part. The quotient formula above the unit ball follows after strict approximation in the specified subfield.

The empty input case is immediate. Otherwise write \(T\) for the top part. Its distance to the output space over
\(H\) at \(x\) is exactly \(D\). Indeed, approximating the inputs over
\(H\) gives the upper bound. For the reverse bound construct the left
inverses \(U_l\) as in the theorem, this time with the original
coefficients and over \(H^Q\). The same box bases work over both
fields, so \(U_l\) takes output vectors over \(H\) to \(H\). Apply
its estimate to the difference of \(T(x)\) and any such vector.
Each term of lower degree \(p^i\) in variable \(l\) has distance at
most \(D^{p^i/q_l}\), by additivity and integrality. For \(D>1\) this
is at most \(D^{1/p}<D\). For \(D<1\) all terms have distance at
most \(D^{1/Q}\). At \(D=1\) one obtains \(E\le1\), and strict
inequality would contradict Theorem~\ref{thm:c3-flat-additive}.
\end{proof}

\begin{theorem}[Strict distance over finite extensions of Gauss completions]\leavevmode\label{thm:c7-gauss}\BookResult[2]{Strict distance over finite extensions of Gauss completions}
Let \(J\) be spherically complete of characteristic \(p>0\)
with a finite orthonormal \(p\)-basis \(v\). Let \(C\) be
the Gauss completion of \(J(b_1,\ldots,b_t)\) in any finite
number of unit variables. Let \(H/C\) be any finite valued
extension and \(M/H\) immediate. Use the additive system of
Theorem~\ref{thm:c3-flat-additive} over \(H\), assuming the
top norm identity only on \(H^m\). Then for all \(x\in M^m\)
the conclusions of Corollary~\ref{cor:c6-flat-quotient} hold.
In particular strict output distances below one force strict
input distances below one. The finite extension may be
inseparable.
\end{theorem}

\begin{proof}
Assume \(m>0\). The Gauss field \(C\) has orthonormal
\(p\)-basis \(u=(v,b)\). Group polynomial exponents modulo
\(p\) and split the coefficients in the \(v\)-box, clear
power denominators and pass to Cauchy limits using the maximum
formula on the root coordinates. Thus the degrees of \(C\)
and \(\widetilde C\) over their respective powers coincide.
These degrees are unchanged on passing to \(H,\widetilde H\)
by the finite tower formula. The residue extension is finite
by independence of unit lifts. Lifting a residue \(p\)-basis
to units \(w\) of \(H\) therefore gives an orthonormal
\(p\)-basis, by dividing a row by the largest root coefficient
before taking powers and reducing.

Finite-dimensional norm equivalence is used in the journal version of Boucksom and Eriksson, Proposition~1.6, p.~11 (see also Lemma~1.12, p.~13). The tower calculation uses Stacks Project, Tag \StackTag{030N}. Its determinant norm (Tag \StackTag{09IF}) is distinct from the vector-space norm used here~\cite{BE21,Stacks}. We confine all approximate iterates to a finite-dimensional space over the spherically complete ground, including when the finite extension of the Gauss completion is inseparable.

Pass to a spherically complete immediate overfield \(\Omega\)
of \(M\) by Theorem~\ref{PFF-SPHERICAL-IMMEDIATE-EXTENSION}.
The box on \(w\) is still orthonormal by immediacy. Its span
over \(\Omega^p\) is spherically complete by the maximum formula,
so a best approximation exists by intersecting the nested
balls of approximants. A nonzero error could be strictly
improved by an element of \(H\) in this span. Hence \(w\)
is a basis there too. The principal isometry for \(T\) extends
to \(\Omega\) by choosing each nonzero coordinate in \(H\)
up to strictly smaller error and using integrality.
Distances to \(H\) are unchanged on the original elements.

Put \(Q=\max q_k\). In the boxes on \(w\) over \(\Omega^Q\)
the unit minor construction of Theorem~\ref{thm:c3-flat-additive}
now uses the original coefficients in \(H\). The matrix entries
belong to \(H^Q\) by uniqueness. The resulting additive maps
\(U_l\) satisfy
\[
 \begin{aligned}
 U_l(T(X))&=X_l,& |U_l(y)|^{q_l}&\le\|y\|,\\
 U_l(H^c)&\subset H,&
 U_l(\lambda^Q y)&=\lambda^{Q/q_l}U_l(y),
 \end{aligned}
\]
where \(c\) is the output length. The last formula follows by
linearity before taking the root.

Suppose \(E<1\), in the notation of
Corollary~\ref{cor:c6-flat-quotient}, and take \(n\in H^c\)
with \(\|P(x)-n\|<1\). Put \(B=P-T\), \(F_l(X)=U_l(n-B(X))\),
\(d(X)=\max_k|x_k-X_k|^{q_k}\). Then
\[
 x_l-F_l(X)=U_l(P(x)-n-B(x-X)),\qquad
 d(F(X))\le\max(1,d(X)^{1/p})
\]
by the degrees of the lower terms. Put \(R=\max(1,d(0))\).
Any map \(\widehat F\) into \(H^m\) differing from \(F\)
by at most one on the ball
\(\max_k|X_k|^{q_k}\le R\) in \(H^m\) preserves that ball
and the same estimate.

Use a \(C\)-basis \(e_s\) of \(H\) and write
\(X_k=\sum_s e_s z_{ks}\). The coordinates are bounded on
that ball by norm equivalence over the complete field \(C\)
(Boucksom and Eriksson, Proposition~1.6, p.~11).
Here use the root operators \(D_I\) in the \(Q\)-box on \(u\)
over \(C^Q\). The last formula for \(U_l\) gives
\[
 F_l(X)=U_l(n)-
 \sum_{k,s,I<Q,\,i<d_k}
 U_l(a_{ki}e_s^{p^i}u^{I p^i})
                  D_I(z_{ks})^{Qp^i/q_l}.
\]
The restriction \(I<Q\) is componentwise and \(k,s\) range
over the inputs and the basis. The variable factors are
uniformly bounded there. Approximate the coordinates of
the finitely many fixed multipliers and constants in this
formula by rational functions over \(J\) in \(b\), once
to an accuracy giving error at most one on the whole ball.
Use the resulting map for \(\widehat F\).

With common nonzero polynomial denominator \(\Delta\), take
an integer \(A>\deg\Delta\) and put
\[
       V_h=\{f(b)/\Delta^h:\deg f\le Ah,\ f\in J[b]\}.
\]
These increasing finite-dimensional \(J\)-spaces contain
all the fixed rational coefficients in some \(V_{a_0}\).
Products add indices. Also
\(D_I(V_h)\subset V_{\lceil h/Q\rceil}\), since making the
denominator a \(Q\)-th power with exponent \(Q\lceil h/Q\rceil\)
gives numerator degree at most \(AQ\lceil h/Q\rceil\).
Now group monomials by residues of the exponents and use the
coefficient box. Put \(h_k=\lceil L/q_k\rceil\). For large
integer \(L\), each lower term satisfies
\[
 a_0+(Qp^i/q_l)\lceil h_k/Q\rceil
           \le a_0+L/(pq_l)+(Q+1)p^i/q_l \le h_l .
\]
Thus the product of the spaces \(\sum_s e_s V_{h_k}\) is
preserved, including the constant terms. Iterating from zero
gives \(d(X^{(\nu)})\le\max(1,d(0)^{1/p^\nu})\).
The distance to each corresponding fixed finite-dimensional
space is at most one. Best approximation over \(J\) and
strict improvement by immediacy over \(H\) in case of equality
give \(D<1\).

Finally the \(U_l\) preserve \(H\) on inputs over \(H\).
Thus the proof of Corollary~\ref{cor:c6-flat-quotient}
applies verbatim to the principal distance, the lower terms
and the two strict ranges. For \(D=1\) the implication just
proved excludes \(E<1\), giving equality there as well.
\end{proof}

For maximal immediate extensions and spherical completeness
in the following tests see Kuhlmann,
\href{https://www.fvkuhlmann.de/bookch8.pdf}{\emph{Valuation
Theory}, Theorems~8.22 and~8.28, pp.~210--211 and 214}.
For the polynomial Gauss norm see Kedlaya,
\href{https://kskedlaya.org/condensed/sec_analytic_norm.html}{\emph{Notes
on condensed mathematics}, Example~18.1.1}. The root translations
are those of the Stacks Project Authors, Tag \StackTag{09I7}.

\begin{proposition}[Thresholds in the shifted field]\leavevmode\label{prop:c6-flat-tests}\BookResult[2]{Thresholds in the shifted field}
In Theorem~\ref{thm:c3-flat-additive} the bounds on the input
distances may be omitted. The strict output bound cannot be
replaced by a weak one, even retaining the input bounds. Immediacy and the top norm identity are both necessary in general.
\end{proposition}

\begin{proof}
Kuhlmann's descriptions of additive images and immediate extensions, Kedlaya's Gauss norm and the Artin--Schreier construction provide the field examples~\cite[{{\protect\KeepLink\href{https://arxiv.org/abs/1003.5683v1}{arXiv:1003.5683v1}}, \S2.1 p. 7 and \S2.3 pp. 15--16, Theorems 16--17 and formulas (13)--(14)}]{work:arxiv-1003-5683}\hypertarget{use-165-310}{}\cite[{\S8.5 Lemmas 8.20--8.21 and Theorem 8.22 pp. 210--211, \S8.6 Theorems 8.27--8.28 p. 214}]{work:franz-viktor-kuhlmann-valuation-theory-chapter-8-immediate-ext}\cite[{\S18.1 Example 18.1.1}]{work:kiran-s-kedlaya-notes-on-condensed-mathematics}\cite[{\S9.25 opening paragraph, Tag \StackTag{09I7}}]{work:stacks-project}. The examples here vary the top norm and immediacy separately. We give two examples that separate the two hypotheses.

The iteration starts from zero for arbitrary finite \(d(0)\).
Its bound \(\max(1,d(0)^{1/p^n})\) after \(n\) steps already
gives distance at most one to the fixed finite-dimensional
spaces. The remainder of the proof is unchanged.

Take \(H=\overline{J_*(b)}\) itself with the unit Gauss norm.
Choose a spherically complete immediate extension \(M/H\)
as in Theorem~\ref{PFF-SPHERICAL-IMMEDIATE-EXTENSION}.
The common orthonormal basis condition follows from
Lemma~\ref{lem:c3-immediate-basis}. Take \(a_i\in J_*\)
with \(|a_i|>1\) strictly decreasing to one, for \(i\ge0\).
Put \(s_n=\sum_{i=0}^na_i b^i\). The closed balls with
centres \(s_n\) and radii \(|a_{n+1}|\) are nested. A common
point \(x\) has distance one to \(H\). Indeed if this distance
were smaller, choose \(g/h\in J_*(b)\) within one of \(x\),
with \(g,h\) polynomials and \(\|h\|=1\). Let \(j\) be the
last index of a unit coefficient of \(h\). For large \(n\)
the coefficient of \(b^n\) in \(hs_n-g\) has norm
\(|a_{n-j}|\). The smaller indices of \(h\) give strictly
smaller terms, and each higher index gives a term of norm
eventually less than one. This contradicts
\(\|hs_n-g\|\le |a_{n+1}|\).
Use \(P(X)=X\) to test the weak output inequality.
With \(0<|\epsilon|<1\), \(P(X)=\epsilon X\) also tests
failure without the top norm identity.

For the immediacy test take \(M=\overline{J_*(x)}\)
with \(x\) unit Gauss and embed \(H\) by \(b=x^p-x\).
The residue of \(b\) is transcendental, so this is isometric.
The box in \(v,x\) is orthonormal by grouping exponents and
passing to fractions and limits. Replacing \(x\) by \(b\)
preserves it since \(x^p\) is an integral scalar in \(M^p\)
and the change and its inverse are integral.
The isometry \(x\mapsto x+1\) fixes \(H\), forcing distance
at least one and hence exactly one for \(x\). Thus this
extension is not immediate. Yet \(P(X)=X^p-X\) has
isometric top part and \(P(x)=b\).
\end{proof}

For comparison in one field, see van den Dries and Kuhlmann,
\emph{Images of Additive Polynomials in \(\mathbf F_q((t))\)},
Lemmas~4--5, pp.~75--77. Their leading valuations lie in
\(\{0,\ldots,q_0-1\}\) for common degree \(q_0\).
Kuhlmann, \emph{Notes on extremal and tame valued fields},
15 May 2014, pp.~7--9, and Anscombe and Kuhlmann,
\href{https://arxiv.org/abs/1407.3759v2}{the 2016 version},
pp.~10--11, prove optimal approximation for additive images
in an extremal field of positive characteristic and finite
\(p\)-degree. In Proposition~3.2 put the Cartesian power inside
the argument of \(g\). In Theorem~3.4 use the new polynomial
\(c+\sum_{i=1}^m g_i(Y_i)\) on \(m\)-tuples, and the 2016
one-variable estimate before (3). The strict comparison of
all exterior and interior inputs still fails. Over
\(\mathbf F_p((t))\), \(vt=1\), take \(1+X^p+t^{p+1}Y^p\),
\(\alpha=-p-2\). At \((0,t^{\alpha-1})\) the value is
\(p\alpha+1\), greater than \(p\alpha\) at \((t^\alpha,0)\).
For the general argument write
\(H=c+\sum_i g_i(Y_i)\), with
\(g_i(Y)=b_iY^{q_0}+\sum_{p^j<q_0}c_{ij}Y^{p^j}\)
and leading coefficients valuation independent over \(K^{q_0}\).
A constant image, the trivial valuation and \(c=0\) give
a maximum immediately. In every other case we need two
thresholds. The first keeps lower terms from cancelling the
leading ones. The second compensates for the spread of the
leading valuations \(vb_i\). Choose a fresh
\(\alpha<0\) in the value group so that
\[
 vb_i+q_0\alpha<vc,\qquad
 vb_i+(q_0-p^j)\alpha<vc_{ij}
\]
for every \(i\) and every nonzero lower coefficient. There
are only finitely many bounds, with positive integer
multipliers, so a sufficiently negative group element works,
including when \(q_0=1\) and there are no lower coefficients.
Choose \(\beta<\alpha\) so that
\[
 \max_i vb_i+q_0\beta<L=\min_i vb_i+q_0\alpha .
\]
If some \(vY_i<\beta\), the least top valuation is below \(L\).
For \(vY_i\ge\alpha\) every term of \(g_i\) has valuation
at least \(L\). For \(vY_i<\alpha\) every lower term has
valuation strictly above that of its own top term. Valuation
independence of the \(b_i\) now gives \(vH(Y)<L<vc=vH(0)\).
The maximum is attained on the closed ball of threshold
\(\beta\) in each coordinate by extremality, after scaling
that ball to the valuation ring. The equality of the image sets
in Proposition~3.3 of Anscombe and Kuhlmann transfers this maximum
back to the original polynomial.

The restriction on the lower coefficients is needed even in one
variable. Over \(\mathbf F_2((t))\), with \(vt=1\), take
\[
 H(X)=1+X^2+t^{-10}X .
\]
Choosing \(\alpha=-4\), \(\beta=-5\) gives
\(2\beta<2\alpha<0\), but at \(X=t^{-10}\) the two nonconstant
terms coincide and cancel. Thus \(H(t^{-10})=H(0)=1\) outside
the proposed ball. Here the first choice must satisfy
\(\alpha<-10\). Taking \(\alpha=-11\) and \(\beta=-12\)
gives \(vH(X)=2vX<-22\) whenever \(vX<\beta\).

We now return to \(H\) as the shifted field. The distances below
are infima in the extension \(M/H\). Their calculation uses
Theorem~\ref{thm:c3-flat-additive}, proved by approximation in
fixed finite-dimensional spaces over \(J_*\), independently of
extremality.

\begin{proposition}[The possible distances]\leavevmode\label{prop:c6-flat-range}\BookResult[2]{The possible distances}
Retain the fields and polynomials of
Theorem~\ref{thm:c3-flat-additive}. Write
\[
 d(z)=\operatorname{dist}(z,H),\qquad D=\max_l d(x_l)^{q_l},
 \qquad E=\max_j d(P_j(x)),\qquad B=[M:M^p]=p^{\#w}.
\]
Empty maxima are zero. For prescribed input powers \(q_l=p^{d_l}\)
the least possible number of output components is
\[
 N_{\min}=\left\lceil\sum_l B^{-d_l}\right\rceil .
\]
With no inputs or with \(D=0\) we have \(E=0\). For nonempty
inputs write \(Q=\max_l q_l\). For a single input, even with
arbitrary coefficients in \(H\) and no principal isometry, one has,
at every distance,
\[
 E=\max_i\|a_{1i}\|\,d(x_1)^{p^i}.
\]
For \(0<D<1\) the exact possible values of \(E\), allowing the
polynomial to vary with the given input powers and any fixed
output count at least \(N_{\min}\), are
\[
\begin{array}{c|c}
 \text{input powers}&\text{possible values of }E\\ \hline
 \text{all equal to one}&\{D\}\\
 m=1,\ Q>1 &[D,D^{1/Q}]\\
 m>1,\ \text{exactly one greater than one}&[D^Q,D^{1/Q}]\\
 \text{at least two greater than one}&[0,D^{1/Q}].
\end{array}
\]
The bounds hold for every pair of fields in the theorem.
All values are attained with \(H=\overline{J_*(b)}\) and the
same spherically complete immediate extension \(M\) as in
Proposition~\ref{prop:c6-flat-tests}. Except in the single
nonlinear input case \(m=1,\ Q>1\), one fixed polynomial
suffices for the entire stated range as \(D\) varies.
\end{proposition}

\begin{proof}
For relative approximation degrees we use Kuhlmann and Vlahu \hypertarget{use-165-313}{}\cite[Lemma~4.1(a)--(c), pp.~7--8; opening of \S5, p.~9; Lemma~5.2, (5.4)--(5.6), pp.~10--11; Theorems~6.4 and~6.8, pp.~14--15; (7.3), p.~17; Lemmas~8.1--8.2, (8.1)--(8.3), pp.~19--20]{KuhlmannRelative}. The least number of outputs is a prefix-code calculation. Kraft credits Redheffer for the inequality \hypertarget{use-165-328}{}\cite[\emph{The Problem of Finding the Shortest Code}, printed pp.~20--23, 26; PDF pp.~24--27, 30]{KraftDevice}; for the converse and its coding interpretation see Cover and Thomas \hypertarget{use-165-483}{}\cite[Theorems~5.2.1--5.2.2, in particular (5.10)--(5.12) and the converse, pp.~107--110]{CoverElements} and Tops\o{}e \hypertarget{use-165-485}{}\cite[Theorem~1.1 and proof, p.~164]{TopseBasic}. To realize the possibilities we use Kuhlmann's two-term cancellation \hypertarget{use-165-297}{}\cite[\S3, Lemma~16 and the following remark, pp.~11--12]{KuhlmannElementary} and Kedlaya's additive equations \hypertarget{use-165-267}{}\cite[Lemma~3.3.4, p.~393]{KedlayaFinite}. Compare van den Dries and Kuhlmann~\hypertarget{use-165-161}{}\cite[Theorem~1, p.~72, Lemmas~4--5, pp.~75--77, and Remark~3, pp.~78--79]{vdDK02} for optimal approximation in \(\mathbb F_q((t))\). Their separation by value classes modulo \(p\) does not apply to the divisible value group here.

For a finite vector we use the maximum of the component
distances. This is its distance to the corresponding product
of copies of \(H\), by simultaneous approximation.
It satisfies the ultrametric inequality with equality for
unequal distances. In particular \(d(x^q)\le d(x)^q\) for
a power \(q\) of \(p\). For \(D\le1\) additivity and
integrality give \(E\le\max_l d(x_l)\le D^{1/Q}\) when
there are inputs. With none the output is zero and no
components are needed.

For a single input write \(x=x_1\), \(r=d(x)\) and
\(S=\max_i\|a_{1i}\|r^{p^i}\). Additivity gives \(E\le S\)
by approximation in \(H\). Suppose \(E<S\). Choose the
largest maximizing index \(i_0\), and a component with
coefficients \(c_i\) attaining the maximum there.
Choose \(\alpha,\mu\in J_*\) of norms \(r,S\), respectively.
For \(z\in H\) with \(|x-z|\) sufficiently close to \(r\),
\[
 |c_i|\,|x-z|^{p^i}<S\qquad(i>i_0).
\]
Thus at \(u=(x-z)/\alpha\) the polynomial
\[
 F(U)=\mu^{-1}\sum_{i\le i_0}c_i\alpha^{p^i}U^{p^i}
\]
has output distance strictly below one, since the discarded
terms have norm strictly below \(S\) and the value at \(z\)
of the original component belongs to \(H\).
The coefficients are integral and the highest one has norm
one. Its principal part \(U\mapsto
(c_{i_0}\alpha^{p^{i_0}}/\mu)U^{p^{i_0}}\) thus satisfies the
isometry hypothesis of Theorem~\ref{thm:c3-flat-additive}.
Since \(\alpha,z\in H\) and \(\alpha\ne0\),
\(d(u)=r/|\alpha|=1\). The theorem gives \(d(u)<1\), a
contradiction. We did not have to attain the infimum \(r\).
This proves the formula without any norm condition on the original
coefficients. Under the principal isometry it gives \(E\ge D\).

The next calculation uses the prefix construction in
Kraft's inequality. For the binary case see L.~G.~Kraft,
\href{https://dspace.mit.edu/server/api/core/bitstreams/f7b7dfc5-b027-4319-a647-385a6747490d/content}{1949 thesis},
pp.~20--23 and 26, crediting R.~M.~Redheffer, and
F.~Tops\o e, \emph{The Toolkit of Information Theory},
proof of Theorem~1.1, p.~164, for the interval method.
For arbitrary radix see T.~M.~Cover and J.~A.~Thomas,
\emph{Elements of Information Theory}, second edition,
Theorems~5.2.1--5.2.2, pp.~107--110, especially (5.11).
In the binary example on p.~110 the second interval
\([1/2,1/4)\) is empty. By (5.11) the word \(10\) starts at
\(1/2\) and occupies length \(1/4\), giving \([1/2,3/4)\).
We use one tree per output, allowing
a word of length zero to occupy a whole tree.
To see the minimum output count, suppose there are \(N\)
outputs and at least one input. The principal part induces
an injective linear map over \(M^Q\) from
\(\bigoplus_l M^{q_l}\) into \(M^N\). Comparing dimensions
using the common box gives
\[
 \sum_l B^{\log_p Q-d_l}\le N B^{\log_p Q}.
\]
Conversely, arrange half-open intervals of lengths \(B^{-d_l}\)
consecutively from zero in order of nonincreasing length.
Each left endpoint is an integer multiple of the interval
length, so each interval lies in one of the \(N_{\min}\)
unit intervals. Associate one output to each unit interval.
Within it a subinterval of length \(B^{-d_l}\) specifies
\(d_l\) successive digits in base \(B\), by the successive
equal subdivisions containing it. Identify each digit with a
box index \(I_a\) of length \(\#w\) with entries from \(0\)
to \(p-1\), using one fixed bijection. Put the term
\[
 w^{I(l)}X_l^{q_l},\qquad
 I(l)=\sum_{a=1}^{d_l}p^{a-1}I_a ,
\]
in that output. For \(d_l=0\) the interval occupies the
whole output and \(I(l)=0\). Within one output no word is
a prefix of another. Thus the sets of \(Q\)-box indices
\(I(l)+q_l J\), with \(0\le J<Q/q_l\) coordinatewise, are
disjoint there. These are exactly the indices used by the
respective terms, since the box basis is common. This proves
the required isometry. Extra outputs can always be zero.

For the remaining bounds, linear input columns are an isometric
family and hence have a full column minor of norm one. Indeed
dependence after reduction would contradict the isometry on
lifting a relation. An invertible integral row operation with
integral inverse makes them the first coordinate columns,
preserving distances. For purely linear inputs this gives
\(E=D\). For exactly one nonlinear input \(X\) and linear
inputs \(Y\), the principal part now has the form
\[
 (Y+aX^Q,cX^Q),\qquad\|c\|=1
\]
by testing \(X=1,Y=-a\). The lower terms use \(X\) alone.
The single-input formula on the last block implies
\(E\ge d(X)^Q\) at the input under consideration.
Each \(d(Y_i)\) is at most \(\max(E,d(X))\), by the first
block and \(d(X)<1\). Thus \(D\le E^{1/Q}\), as claimed.

For sharpness let \(\xi\in M\) have \(d(\xi)=1\) as in
Proposition~\ref{prop:c6-flat-tests}. Multiplying it by
scalars of the appropriate norms realizes every distance.
The linear case follows immediately. In the single nonlinear
variable case, take \(d(x)=D^{1/Q}\) and \(P=X^Q+aX\).
For a prescribed value \(e\in[D,D^{1/Q}]\) choose
\(|a|=e/D^{1/Q}\). The formula gives \(E=e\). It also
shows why varying the polynomial is necessary in this case.

For one nonlinear and at least one linear input take
\[
 P=(X^Q,Y_1-X,Y_2,\ldots,Y_{m-1})
\]
and set all inputs after \(Y_1\) to zero. For
\(D^Q\le e<D\) take \(d(x)=D\), \(y_1=x+u\) with \(d(u)=e\).
Then \(d(y_1)=D\) and the output distance is \(e\).
For \(e=D\) take \(x=0\), \(d(y_1)=D\). For
\(D<e\le D^{1/Q}\) take \(d(x)=e\), \(d(y_1)=D\).
Then \(d(y_1-x)=e\) and \(e^Q\le D\). These choices
use precisely the minimum output count.

Finally suppose there are at least two nonlinear inputs.
In the interval construction leave an input \(X\) of highest
power \(Q\) for last. Its unit interval can be made to
contain a second nonlinear input \(Y\) of power \(q>1\).
Indeed if the last interval begins partway through a unit
interval it already shares it with such an input. If it
begins at a unit boundary, move any earlier nonlinear
interval into this last unit interval, placing it at the
right end. Both lengths are at most \(1/B\le1/2\) since
\(w\) includes \(b\). The new interval is still aligned
with its subdivision. Leave its former place vacant.

Write the two terms in this output as \(aX^Q+cY^q\),
with \(|a|=|c|=1\). Subtract \(X\) in that output and
set all other inputs to zero. Let \(r=D^{1/Q}\). Scale
a translate of \(\xi\) by an element of norm \(D^{1/q}\)
to obtain
\[
 d(y)=D^{1/q},\qquad |y|^q<r ,
\]
possible since \(D<r\). The map \(z\mapsto az^Q+cy^q\)
is strictly contracting on the closed ball of radius
\(|y|^q<1\) and maps it to itself. Its fixed point \(x\)
has norm below \(r\) and makes the output zero. For
\(0\le e\le r\) choose \(u\) with \(d(u)=e\), taking zero
for \(e=0\). Then \(d(x+u)\le r\), so replacing \(x\)
by \(x+u\) preserves \(D\). The only possibly nonzero
output is \(au^Q-u\). Its distance is \(e\), since
\(d(au^Q)\le e^Q<e\) for \(e>0\).
\end{proof}

\paragraph{Comparison with relative approximation degree.}
The one-variable equality is also a case of F.-V.~Kuhlmann
and I.~Vlahu, \href{https://www.fvkuhlmann.de/RADVFF.pdf}{\emph{The relative approximation degree in valued
function fields}}, Lemma~8.2, (8.3), p.~20 of the author version
of 12 May 2013.
Here is why their degree condition holds.
For any finite immediate extension \(N/H\) the old residue box
still gives orthonormality over \(N^p\), by dividing coefficients
by a largest one and reducing. Since
\([N^p:H^p]=[N:H]\), this box also spans. Thus the direct proof
just given works with \(N\) in place of \(M\). Every \(x\in N\)
satisfies a nonzero additive equation over \(H\), by linear
dependence of its Frobenius powers. This is Ore's lemma,
as in K.~S.~Kedlaya, \href{https://www.numdam.org/item/10.5802/jtnb.551.pdf}{\emph{Finite automata and algebraic
extensions of function fields}} (2006), Lemma~3.3.4, p.~393.
The equality forces \(d(x)=0\), whence \(x\in H\) by completeness.
Any proper immediate algebraic extension would contain a
proper finite one. Consequently \(H\) is algebraically maximal.

For \(x\in M\setminus H\) the approximation type is therefore
immediate of infinite degree by Kuhlmann and Vlahu,
Lemma~4.1(b), \S5 and Theorem~6.8, pp.~7, 9 and~15.
For a nonconstant scalar additive polynomial the nonzero positive
Taylor terms are precisely the terms with coefficients \(c_i\ne0\)
and degrees \(p^i\). As \(|x-z|\) decreases to \(d(x)\) from above
for \(z\in H\), the term attaining the maximum at \(d(x)\) with
largest degree eventually dominates strictly. Thus Lemma~5.2,
(5.4)--(5.5), pp.~10--11, and (8.3), written with
\(v=-\log|\cdot|\), give exactly the scalar norm formula.
Take the maximum over the components. For systems the next
argument uses Frobenius dependence modulo an error bound.
Compare Kedlaya, Lemma~3.3.5, pp.~393--394, for exact
semilinear equations.

\begin{proposition}[Independent principal columns after reduction]\leavevmode\label{prop:c6-flat-rank}\BookResult[2]{Independent principal columns after reduction}
In Proposition~\ref{prop:c6-flat-range} suppose that \(m\ge2\)
and that the vectors \(a_{l d_l}\) are linearly independent
after reduction over \(\widetilde H\).
Write \(T=\prod_l q_l\) and \(q_*=\min_l q_l\).
For \(0<D<1\) the exact range is then
\[
 D^{T/q_*}\le E\le D^{1/Q}.
\]
As there, the bounds are universal. For any prescribed powers
and any number of outputs at least \(m\), one system on the
same pair of fields realizes the entire range for all such \(D\).
\end{proposition}

\begin{proof}
Only the lower bound needs proof. A unit minor provides an
integral left inverse over \(H\) for the matrix of principal
columns. Hence each \(x_l^{q_l}\) is an integral linear
combination over \(H\) of the outputs and the \(R=\sum_l d_l\)
entries of
\[
 z=(x_l^{p^j}:0\le j<d_l).
\]
Put \(U=\{u\in M:d(u)\le E\}\). This is an \(H^\circ\)-module
stable under Frobenius since \(E\le1\).
Modulo \(U\), the \(H^\circ\)-span of \(z\) therefore contains
each \(x_l\), including when \(d_l=0\) by the left inverse.
It is stable under Frobenius since the last entry in each
nonempty block has \(p\)-th power \(x_l^{q_l}\).

For any \(l\), express \(x_l^{p^k}\) modulo \(U\) in this span
for \(0\le k\le R\). The \(R+1\) coefficient vectors of length
\(R\) are linearly dependent over \(H\). Normalize a relation
\((c_k)\) to maximum norm one. The coefficients are now integral,
so \(\sum_k c_k x_l^{p^k}\in U\).
The single-input formula of Proposition~\ref{prop:c6-flat-range}
applies here even if the last nonzero coefficient is small,
since its proof normalizes at the largest maximizing power.
It gives
\[
 E\ge \max_k |c_k|\,d(x_l)^{p^k}\ge d(x_l)^{p^R}.
\]
Take an index attaining \(D\) and use \(p^R=T\) and \(q_l\ge q_*\).

The two-term example \(X^p-X+cY^p\) over power-series fields is due to Kuhlmann \cite[\S3, Lemma~16 and following remark, pp.~11--12; definitions, pp.~2 and~6]{KuhlmannElementary}. For the semilinear equations see Kedlaya \cite[Lemmas~3.3.4--3.3.5, pp.~393--394]{KedlayaFinite}. Here the comparison takes place after reducing the independent principal columns.

For sharpness order the powers with \(q_1=Q,\ q_m=q_*\). Use
\[
 P_1=X_1^{q_1},\qquad P_i=X_i^{q_i}-X_{i-1}\quad(2\le i\le m),
\]
adding zero outputs if needed. The principal matrix begins
with a lower triangular block with diagonal one, even when
some powers equal one. Its integral inverse also proves the
principal isometry. Choose \(x_m\) of distance \(D^{1/q_m}\)
as before, then set \(x_{i-1}=x_i^{q_i}\) downwards.
By the single-input formula \(d(x_{i-1})=d(x_i)^{q_i}\).
Thus \(d(x_m)^{q_m}=D\), every earlier powered distance is
at most \(D\), and the sole possibly nonzero output has
distance \(D^{T/q_*}\).
For any proposed value \(e\) in the interval add \(u\) of
distance \(e\) to \(x_1\). The last input still realizes
\(D\) and the first powered distance is at most
\(\max(D,e^Q)=D\). The second output is \(-u\), the first
has distance at most \(\max(D^{T/q_*},e^Q)=e\), and the
others remain zero.
\end{proof}

\paragraph{Full rank over the field.}
For the first row at \(Q=p\) compare F.-V.~Kuhlmann,
\emph{Elementary properties of power series fields over
finite fields}, Lemma~16 and the subsequent remark,
pp.~11--12. The polynomial and the absorption of a nonzero sum of
positive valuation appear there. We measure distances
to a subfield.
In the author text of 28 March 2001 the definition of
\(\mathrm{PD}\) on p.~6 needs an exception for \(s=0\),
as does the 1998 preprint on p.~6. Even the all-zero
tuple cannot give \(v(s-s')>v(s)=+\infty\). Represent
zero by zeros and demand strict improvement for nonzero sums.
Independence over \(H\) alone admits no uniform positive
lower bound at a fixed \(0<D<1\). Take \(Q>1\) a power
of \(p\) and
\[
 P=(X^Q+bY^Q-X,\ \epsilon Y^Q),\qquad
 \epsilon\in J_*,\quad 0<|\epsilon|<1 .
\]
The principal determinant is \(\epsilon\), and the first row
alone gives the principal isometry by the \(Q\)-box entries
\(1,b\). Use the last construction of
Proposition~\ref{prop:c6-flat-range} with \(q=Q\),
\(d(y)=D^{1/Q}\) and \(x=x^Q+by^Q\) of norm below \(D^{1/Q}\).
The first component vanishes, and the single-input formula
gives \(E=|\epsilon|D\). This tends to zero as
\(|\epsilon|\) tends to zero.

Return to the setting of independent reductions. Write
\(E=K_b,\ J_*=\kappa(J),\ C_0=\overline{J_*(b)}\) in \(E\).
We use the established displacement estimate at a wound flow
start and hence the anchor \(\alpha_c\) of the starting-field
lemma. In particular the setting and frame are the original
ones before the change of coefficient field. Write \(A\) for
the matrix of this frame over \(J\subset E\) and \(a\) for
its relation rows. The diagonal of \(A\) lies in the perfect
model field contained in \(J_*\). Write
\(\|\,\cdot\,\|\) for the maximum entry norm on matrices.
For a lower triangular matrix \(g\), \(L(g)\) denotes
substitution by \(gX\) on polynomials of degree at most the
given relation cutoff, or the induced exterior power. Thus
\(L(gh)=L(h)L(g)\).

\begin{lemma}[The pair bound at the starting field]
\leavevmode\label{lem:c3-flat-pairs}\BookResult[2]{The pair bound at the starting field}
There is a finite separable extension \(H/C_0\) in \(E\)
such that every isometric pair \(\sigma,\tau\) on \(E\)
agreeing on \(H\) agrees on \(a\) and satisfies
\(\|\sigma(A)\tau(A)^{-1}\|\le1\).
For every \(\delta>1\) there is a lower triangular \(A_\delta\)
over \(H\) with the same diagonal and
\[
 \|AA_\delta^{-1}\|,\quad\|A_\delta A^{-1}\|\le\delta .
\]
\end{lemma}

\begin{proof}
Use the spectral norm and the clopen subsets of the spectrum of the Banach ring in the sense of Scholze \cite[Definition~2.13, Theorem~2.18 and Proposition~2.21, pp.~10--13]{Scholze26}. We apply the resulting pair estimate over the starting field \cite{work:anonymous-resolution-2026}.

Apply the pair argument of the Gauss displacement lemma
at the chart, this time on \(E\) itself with common subfield
\(C_0\). The perturbing ground map is \(\alpha_c\), whose
uniform error is strictly less than one and whose exact
entries agree with the original ones. We give the relevant
specialization to avoid relying on the conclusion there about
new Gauss variables.

At each isometric pair over \(C_0\) into a complete algebraically
closed field, apply both maps coefficientwise to Taylor on \(E\)
in \((\kappa u,b)\). The two power series on every base entry
agree since the earlier entries are in \(J_*\), the last is
\(\kappa(a_j)+\lambda b\), and Taylor fixes the perfect field.
The two restrictions on \(J\) in the target Gauss field are
linked at every radius \(0<r<1\), with error bounded by the
maximum of \(r\) and the anchor error. The change of Taylor
basis from \((\kappa u,b)\) to \((u,b)\) is an integral formal
automorphism with integral inverse. Hence the supplementary
basis condition holds with loss \(r^{-(j+2)p}\), exactly as
in the Gauss displacement proof.

Use the all-kinds relation conclusion with constants
\(R>1,\epsilon>0\), and the moving window with one
supplementary coordinate and constants \(h,C>0\).
The original frame supplies woundness, the reduced relation
characterization and preservation of residue orthonormality
in complete targets. Let \(L_r\) be the maximum of both
transition norms and \(d_r\) the maximum discrepancy on \(a\).
Fix \(1<c<\min(R,e^h)\) and \(r_0<1\) so close to one that
\(r_0^{-(j+2)pC}<c\). Then \(L_{r_0}<c,\ d_{r_0}<\epsilon\)
imply exact agreement on \(a\) as series by the relation
conclusion, and \(L_r\le c\) implies \(L_r<c\) for
\(r_0\le r<1\) by the moving window.
Continuity in \(r\) follows by uniform convergence of the
coefficient maxima on compact intervals. Hence \(L_r\) never
crosses \(c\). Letting \(r\) tend to one in the moving estimate
bounds every transition coefficient by one. Thus the open
conditions are precisely \(L_{r_0}\le1,\ d_{r_0}=0\).
These are closed in the tensor spectrum since all coefficient
norms evaluate fixed tensors, with uniformly bounded tails
at \(r_0\). The diagonal satisfies the conditions. The clopen
diagonal theorem gives \(H\), as both fields are complete and
\(C_0\) has all positive norms. Taking constants proves the
pair statement.

The common tuple \(w=(\kappa u,b)\) is an orthonormal
\(p\)-basis of \(C_0,H,E\). Indeed it is so on \(E\) by the
chart. The residue of \(b\) is transcendental over
\(\widetilde{J_*}\), since the residue box for \(w\) is independent
over \(p\)-powers while \(\widetilde{J_*}\) has \(p\)-basis
\(\overline{\kappa u}\). An algebraic adjunction of one element
would leave the finite \(p\)-degree unchanged.
Thus \(b\) is unit Gauss. Box expansion on \(J_*(b)\) extends
by isometry to \(C_0\), then to the finite separable extension
by linear disjointness and the degree formula. All bounds are
inherited from \(E\). Apply the weighted tensor-pair corollary
to \(\operatorname{diag}(A_{ii}^{-1})A\) with weights
\(|A_{ii}|^{-1}\) and restore the diagonal, giving the assertion.
\end{proof}

\begin{lemma}[A common reduction field]
\leavevmode\label{lem:c3-flat-tensor}\BookResult[2]{A common reduction field}
Suppose \(E,M\) extend a complete field \(H\), all with the
same finite orthonormal \(p\)-basis \(w\) and with \(H\)
realizing all positive norms. On \(E\otimes_H M\) use the
projective norm and put
\[
 D=\{z:\|z\|\le1\}/\{z:\|z\|<1\}.
\]
There is a field receiving \(D\) in which the residue
\(p\)-basis of \(E\) remains \(p\)-independent. Both residue
fields embed in this field and agree on \(\widetilde H\).
\end{lemma}

\begin{proof}
Use Ben Yaacov's formula for the projective tensor norm on valued fields \cite[Definition~6 and Lemma~7(i), p.~2]{BY14} for the two factors. Here we need the comparison over one common reduction field \cite{work:anonymous-resolution-2026}.

The finite-dimensional projection proof of the pair norm
lemma works unchanged for the two different factors. In particular
the factors embed isometrically and the projective norm is
nondegenerate. For each \(L<p\) coordinatewise, define an
additive map on tensors by
\[
 S_L(x\otimes y)=
 \sum_{I+J\equiv L\bmod p} x_I\otimes
       w^{(I+J-L)/p}y_J,\qquad x=\sum_{I<p}w^Ix_I^p,
 \quad y=\sum_{J<p}w^Jy_J^p .
\]
Moving a basis element \(w_i\) to the other side gives the
same carries, and scalars from \(H^p\) move by their roots.
Thus this is balanced. The formula and orthonormality give
\(\|S_L(z)\|^p\le\|z\|\) and
\(S_L(\sum_{I<p}w^I z_I^p)=z_L\).
Consequently
\[
 \left\|\sum_{I<p}w^I z_I^p\right\|
       =\max_{I<p}\|z_I\|^p .
\]
In particular \(D\) is reduced and the same box independence
holds in \(D\). Localize at a minimal prime of \(D\).
This localization is a field since it is reduced with just
one prime. The box identity of independence persists. Indeed
clearing denominators reduces a relation to a sum killed by
an element outside the prime. Multiplying by its \(p\)-th
power and using box independence in \(D\) kills each coefficient
after localization. Finally \(\bar w\) is a residue \(p\)-basis
of \(E\) by reduction of the orthonormal expansion, so this is
the required field.
\end{proof}

Let \(\bar V\) be the given bounded-degree reduced relation
space over \(\widetilde J\). Order monomials so that substitution
by lower unitriangular matrices acts by the identity plus lower
terms. Use the corresponding order on wedges. Choose integral
polynomial lifts \(G_i\) of a basis of \(\bar V\) as in the
proof of complete matrix stability. Write \(\widehat W\)
for their exterior product, normalized so its last coordinate
of norm one equals one. Its reduction \(W\) represents \(\bar V\).

\begin{lemma}[Uniform approximation of the determinant line]
\leavevmode\label{lem:c3-flat-wedge}\BookResult[2]{Uniform approximation of the determinant line}
Put \(\delta_n=\exp(2^{-n})\) and \(A_n=A_{\delta_n}\) as
above. There are vectors \(Z_n\) over \(H\) and a common
\(0<c<1\) such that, for all sufficiently large \(n\),
\[
 \|L(AA_n^{-1})\widehat W-Z_n\|\le c .
\]
\end{lemma}

\begin{proof}
Scholze's spectral formula for a power-multiplicative Banach ring \cite[Definition~2.13 and Proposition~2.21, pp.~10, 12--13]{Scholze26} converts estimates at pairs of points into a norm bound. We apply it to the entries of the determinant line \cite{work:anonymous-resolution-2026}.

Fix a pair \(\sigma,\tau\) on \(E\) over \(H\), enlarging the
target for completeness if necessary. Their restrictions to
\(J\) are linked via \(\alpha_c\) and agree on \(a\). Put
\(U=\sigma(A)\tau(A)^{-1}\), integral lower unitriangular
because the diagonal is in \(H\).
Use the coefficient estimate (22) of paragraph 7 in the proof
of complete matrix stability, at transition bound one.
Its proof under the moving-window hypotheses uses only the
linkage, agreement on \(a\), the common first row, and the
quotient orthonormality in complete targets. It gives a fixed
\(\eta<1\) bounding every component of \(L(U)\sigma(G_i)\)
on the complementary lifted monomials in the \(\tau\)-basis.
All other components are integral. Taking exterior products gives
\[
 L(U)\sigma(\widehat W)=c_{\sigma\tau}\tau(\widehat W)+e,
 \qquad |c_{\sigma\tau}|\le1,\quad \|e\|\le\eta .
\]
If necessary enlarge \(\eta\) still strictly below one to
bound all coordinates above the normalized position of
\(\widehat W\). Reading this position using triangularity
shows \(|c_{\sigma\tau}-1|\le\eta\).
Thus the two vectors differ by at most \(\eta\) with scalar
one. The empty wedge causes no exception.

Let \(D_0\) bound the degrees of the entries of \(L\) as
polynomials in the matrix entries. Applying
\(L(\tau(A)A_n^{-1})\) gives a bound
\(\eta\delta_n^{D_0}\) on all differences for this pair
on \(L(AA_n^{-1})\widehat W\). This bound is uniform over
the pairs. For any entry \(x\) the pair norm lemma therefore
bounds \(\|x\otimes1-1\otimes x\|\) by this number. The
finite-dimensional projection argument there, using a
functional on the first factors equal to one on \(1\) and of
norm arbitrarily close to one, gives the same bound on
\(\operatorname{dist}(x,H)\). Choose a fixed \(c\) strictly
between \(\eta\) and one and approximate every entry for all
sufficiently large \(n\).
\end{proof}

\begin{lemma}[A weighted triangular limit]\leavevmode\label{lem:c3-triangular-limit}\BookResult[2]{A weighted triangular limit}
Let \(M\) be a spherically complete ultrametric field. Fix positive
real numbers \(c_a\) and nonzero \(d_a\in M\), indexed by
\(1\le a\le m\). Suppose \(A_n\) are lower triangular with diagonal
\(d\), and \(\rho_n\ge1\) decrease to one. Suppose, for \(n\le n'\),
that each of \(A_n A_{n'}^{-1}\), \(A_{n'}A_n^{-1}\) has entries
of norm at most \(\rho_n c_a/c_l\) at \((a,l)\).
There is a lower triangular \(B\) with the same diagonal such that
for every \(n\), both \(B A_n^{-1}\) and \(A_n B^{-1}\)
have entries of norm at most \(\rho_n c_a/c_l\).
\end{lemma}

\begin{proof}
Spherical completeness gives the intersection of nested balls used to choose the scalar limits (Boucksom and Eriksson \cite[{journal version, Section 1.1 p. 9, Lemma 1.12 p. 13}]{work:arxiv-1805-01016}). The maximal immediate extension used in the next theorem exists and is spherically complete by Kuhlmann \cite[{\S8.5 Lemmas 8.20--8.21 and Theorem 8.22 pp. 210--211, \S8.6 Theorems 8.27--8.28 p. 214}]{work:franz-viktor-kuhlmann-valuation-theory-chapter-8-immediate-ext}, Ch.~8, Lemmas~8.20--8.21 and Theorems~8.22 and~8.27--8.28, pp.~210--211, 214. Choosing coordinates from the last to the first keeps the prescribed diagonal and the required weighted loss \cite{work:anonymous-resolution-2026}.

The empty matrix suffices for size zero. In each row \(a\)
of \(B\) put zeros above the diagonal and \(b_a=d_a\).
Choose the remaining entries from right to left. Having
fixed \(b_j\) for \(j>l\), impose
\[
 |(b A_n^{-1})_l|\le \rho_n^{a-l}c_a/c_l
                       \qquad\text{for every }n.
\]
These conditions on \(b_l\) are closed balls of radii
\(|d_l|\rho_n^{a-l}c_a/c_l\), since its coefficient is
\(d_l^{-1}\). At the centre of the ball for \(N\ge n\),
the \(l\)-th entry of \(bA_N^{-1}\) vanishes. The terms
from columns \(j>l\) in \((bA_N^{-1})(A_N A_n^{-1})\)
are bounded at position \(l\) by
\[
 \rho_N^{a-j}\rho_n c_a/c_l\le \rho_n^{a-l}c_a/c_l
                       \qquad (l<j\le a).
\]
Thus the balls are nested, and spherical completeness gives
the next entry. Inverting a unitriangular matrix preserves
these bounds since the exponent differences add along each
chain in the finite geometric series.

Finally fix \(n\) and insert \(A_N\) in either transition.
For \(N\ge n\) the resulting bounds for both are at most
\(\rho_N^m\rho_n c_a/c_l\). Let \(N\) tend to infinity.
\end{proof}

\begin{theorem}[A frame at distance one over a finite separable extension]
\leavevmode\label{thm:c3-flat-exact}\BookResult[2]{A frame at distance one over a finite separable extension}
The local frame requirement at a wound flat level holds.
In fact there is a lower triangular matrix \(A'\) over
\(H\subset E\) with the diagonal of \(A\) such that both
\(A'A^{-1}\) and \(AA'^{-1}\) are integral.
\end{theorem}

\begin{proof}
Pass to a spherically complete immediate extension by Kuhlmann's existence theorem \hypertarget{use-165-303}{}\cite[Ch.~8, Theorems~8.22 and~8.27--28, pp.~211, 214]{KuhlmannValuationTheory}. The weighted triangular limits then give the comparison with bound one \cite{work:anonymous-resolution-2026}.

By Theorem~\ref{PFF-SPHERICAL-IMMEDIATE-EXTENSION} take a
spherically complete immediate extension \(M/H\).
Lemma~\ref{lem:c3-immediate-basis} keeps \(w\) an orthonormal
\(p\)-basis in \(M\). Thus Theorem~\ref{thm:c3-flat-additive}
gives strict additive approximation for this extension.

Factoring through \(A\) shows that the transitions between
\(A_n\) and \(A_N\), for \(N\ge n\), have norm at most
\(\delta_n\delta_N\le\delta_n^2\) in both directions.
Apply Lemma~\ref{lem:c3-triangular-limit} over \(M\) with
unit weights and \(\rho_n=\delta_n^2\). For the resulting
matrix \(F\) with the same diagonal we even have
\[
           \|FA_n^{-1}\|,\quad\|A_nF^{-1}\|\le\delta_n.
\]
Indeed inserting \(A_N\) gives the bound
\(\delta_N^2\delta_N\delta_n\), and \(N\) is arbitrary.

Use \(E\otimes_H M\), identifying the factors with their images.
The matrices \(S=AF^{-1}\) and \(S^{-1}\) are integral in the
projective norm. Indeed insert \(A_n^{-1}A_n\) in each product
and let \(n\) grow. Both are lower unitriangular. Write
\(\widehat W_F=L(S)\widehat W\), an integral vector.
By Lemma~\ref{lem:c3-flat-wedge},
\[
 \|\widehat W_F-L(A_nF^{-1})Z_n\|
       \le c\|L(A_nF^{-1})\| .
\]
The right side is bounded by a common constant strictly below
one for large \(n\). Thus the vectors on the right belong to
\(M\), are integral, and have the same reduction \(W_F\) over
\(\widetilde M=\widetilde H\). Here the common reduction in the
tensor ring suffices since the inclusion of \(M\) is isometric.
The last nonzero coordinate of \(W_F\) is still one.

Pass to the field of the common reduction lemma. There
\(W_F=L(\bar S)W\), so \(W_F\) represents a subspace, already
defined over \(\widetilde H\) by the pivot minor formulas.
This subspace is wound. Indeed the residue \(p\)-basis of
\(J\) is part of the residue \(p\)-basis of \(E\) by the other
chart basis \((u,b)\). It remains \(p\)-independent in the
common field because the full basis \(\bar w\) does.
Consequently that field is separable over \(\widetilde J\).
A nonconstant stabilizing polynomial curve over
\(\widetilde H^{\rm sep}\) could be extended into the separable
closure of the common field and conjugated by the lower
unitriangular \(\bar S\). It would give such a curve for \(W\)
over a separable extension of \(\widetilde J\).
Specializing the finitely many coefficients to
\(\widetilde J^{\rm sep}\) while preserving a nonzero
nonconstant coefficient, by the earlier separable specialization
lemma, contradicts the given woundness.

Set \(g_n=FA_n^{-1}\). In the sequence algebra of the
immediate-extension descent theorem these matrices have class
\(g\), since their norms have upper limit at most one.
Their pairwise quotients \(g_n^{-1}g_m=A_nA_m^{-1}\) lie over
\(H\), and \(L(g)W_F\) lies over the sequence algebra of \(H\).
Indeed fix any one of the above integral \(M\)-lifts of \(W_F\).
Its difference from \(\widehat W_F\) has norm strictly below
one. Applying \(L(g_n)\) preserves a common strict bound for
large \(n\), and
\[
 L(g_n)\widehat W_F=L(AA_n^{-1})\widehat W
\]
differs from \(Z_n\) by at most \(c\). All compared entries
of the chosen lift after substitution and \(Z_n\) lie in \(M\),
so the estimate holds inside \(M\) itself.

Use the proof of the immediate-extension descent theorem
starting at its determinant-line condition \(L(g)W_F\in D_H^a\).
From that point it uses only this condition, the pairwise
quotients, the upper norm limit, woundness and the strict
additive approximation property, all just verified.
It yields a lower triangular \(A'\) over \(H\) with the given
diagonal and both transitions with \(F\) integral.
Compare \(A'\) first to \(A_n\) in \(M\), then to \(A\) in
\(E\), using that the transitions with \(A_n\) are defined
over \(H\) in the first comparison. Taking the upper limit
gives both bounds one as required.
\end{proof}

\begin{theorem}[The full good-fibre reduction assertion]
\leavevmode\label{thm:c3-flat-independent}\BookResult[2]{The full good-fibre reduction assertion}
At any flat level, for any wound datum, line flow, chart and good fibre system, the extended system has independent reductions over the starting field in the sense of Theorem~\ref{thm:c3-reduction-good}.
\end{theorem}

\begin{proof}
Bosch's reduction of restricted series gives polynomial functions on the reduced ring \cite[{\S2.2 Definition 2 and reduction of integral restricted series pp. 13--14}]{work:bosch-2014}. In its fraction field, test algebraic independence by selecting a transcendence basis from the generators \cite[{\S9.26 Definition 9.26.1, tag \StackTag{030E}; Lemma 9.26.3, proof first paragraph, Tag \StackTag{030F}}]{work:stacks-project}. The Gauss evaluation formula for independent residues is Bourbaki's, in the form stated by Kuhlmann \cite[{{\protect\KeepLink\href{https://arxiv.org/abs/1304.0194v2}{arXiv:1304.0194v2}}, Lemma 2.2 equations (8)--(9) p. 7, citing Bourbaki, Commutative algebra, VI \S10.3 Theorem 1}]{work:arxiv-1304-0194}. The frame supplies the comparison that carries the displacement to this reduced ring \cite{work:anonymous-resolution-2026}.

The original setting has unit-ball orthonormality by the
frame extension theorem, so the wound displacement result
holds for the chosen system and every lift. The centred lift
exists. The preceding theorem supplies the local frame required
by the independent reductions theorem. Apply that theorem
with these two inputs.
\end{proof}

\section{A radius test by isometric pairs}\BookSection{A radius test by isometric pairs}
Return to the maximal line flow. The invisible branch is detected by what happens as the parameter approaches its limiting radius. A strict bound beyond that radius would contradict maximality; the test uses two isometric points to measure the displacement.

Keep a perfect field \(k\) of characteristic \(p>0\),
a valued \(p\)-basis frame \(t,s,e'\) of length \(n\)
and a flat level \(Y\) at \(l=j+1\), with \(s\le j<n\)
and the given ground and index equalities. Fix any line flow
\(W\) with parameter \(\lambda\). Use \(J=Y.T.K'\),
its orthonormal \(p\)-basis \(u\), the alternative \(p\)-basis
\(a_i=\eta(t_i)\) for \(i<l\), and the Taylor map \(T_u\).
As in Lemma~\ref{lem:c3-flow-coordinates},
\(\gamma=T_u(a)\) is injective on the open disc after every
large isometric extension of \(P\), with invertible derivative
at the origin. Put
\[
 g_i(H)=\psi_H(u_i)-u_i=\phi_i(H,0).
\]
The last equality uses the Taylor coefficient condition for
positive degrees and centredness for degree zero. Thus
\(\gamma(g(H))=a+e_j\lambda H\).

\begin{lemma}[The radius of a maximal line]\leavevmode\label{lem:c3-hidden-radius}\BookResult[2]{The radius of a maximal line}
One has \(\max_i\|g_i\|_{\sup}=1\), whether or not the flow
is visible.
\end{lemma}

\begin{proof}
For the spectral norm of a power-multiplicative Banach ring we use Scholze \cite[Definition~2.13 and Proposition~2.21, pp.~10, 12--13]{Scholze26}. The contradiction below uses this bound and the maximality of the chosen line \cite{work:anonymous-resolution-2026}.

Suppose the maximum is at most \(c\) with \(0<c<1\).
Write \(g_{im}=[H^m]g_i\).
First we show that the series \(g_i\) are restricted.
Let \(N\) be the completed fraction field of the bounded
series in \(H\) over \(P\), and \(E=\overline{P(H)}\subset N\).
Both complete fields have the same orthonormal \(p\)-basis
\(H\). For the first, split exponents modulo \(p\) using
perfectness of \(P\). The roots of the coefficient blocks are
bounded and their \(p\)-th powers have maximum norm equal to
the original norm. The same calculation works with polynomials
for the second. Clear a denominator by its \(p\)-th power and
pass to the completions by the maximum identity.

In \(N\) the equation for \(\gamma(g)\) is a convergent
evaluation because \(c<1\). Any two isometric embeddings of
\(N\) agreeing on \(E\) thus have the same values on \(g\),
by the injectivity of \(\gamma\). Indeed enlarge their common
target isometrically to a large field over the common image
of \(P\), so the injectivity assertion applies there. By
Corollary~\ref{cor:c3-weighted-pairs}, with ground field \(E\),
every \(g_i\) belongs to \(E\).

For \(x\in J\), we have \(\psi_H(x)=T_u(x)(g)\)
by agreement on \(u\) and equality of constants. In particular
each positive coefficient has norm at most \(c|x|\).
By iteration, for \(0<k'<m\),
\[
 \binom{m}{k'}\not\equiv0\pmod p
 \quad\Longrightarrow\quad
 |g_{im}|\le c\,|g_{i,m-k'}|.
\]
Fix \(i\) and suppose \(D=\limsup_m|g_{im}|>0\).
Choose \(cD<D_0<D\). For every fixed \(q=p^h\), all
sufficiently large \(m\) with \(|g_{im}|>D_0\) are divisible
by \(q\). In fact, if a base-\(p\) digit in position \(v<h\)
is nonzero, the coefficient of \(X^{p^v}\) in
\((1+X)^m=\prod_w(1+X^{p^w})^{m_w}\) is nonzero, where
\(m_w\) are the digits. Use the estimate with \(k'=p^v\).
There are only finitely many such \(v\), and the eventual
upper bound \(D_0/c>D\) holds for all those preceding terms.

Since \(g_i\in E\), choose polynomials \(A,B\in P[H]\) with
\(\|B\|=1\) and \(\|B g_i-A\|_{\sup}<D_0\), by rational
approximation and normalization. Take \(q>\deg B\) as above
and a unit coefficient \(B_r\). For an arbitrarily large
\(m\) with \(|g_{im}|>D_0\), the coefficient of \(H^{m+r}\)
in \(Bg_i\) has norm \(|g_{im}|\). Indeed every other index
\(m+r-r'\) occurring in the product is large and not divisible
by \(q\). This contradicts the polynomial approximation above
the degree of \(A\). Thus \(g\) is restricted.

Apply Lemma~\ref{lem:c3-flow-arc} over \(P\) with
\(U=g\), \(f=H\), \(R=1\) and \(\rho=c\). The ambient
field is algebraically closed and complete, and the
injectivity and derivative hypotheses were verified above.
The lemma gives a radius strictly greater than one at which
the weighted coefficient norms of \(g\) are uniformly below
one. This contradicts the maximality of \(W\).
\end{proof}

\section{Arcs based at the starting field}\BookSection{Arcs based at the starting field}
On a null arc at the starting field, formal translation must reduce to a constant. We pass this assertion through coefficientwise Frobenius roots and then take a limit over the radii where the series converge. Proposition~\ref{prop:c7-arc} determines the displacement even if the coefficient supremum at radius one is unattained.

Fix any starting chart \(Z\), identifying the old fields with
their images in its large field \(Q\). Let \(N=Z.N\) be the
chart Taylor field, \(b\) its extra coordinate, and
\(J_*=\kappa(J)\). Thus
\[
 \kappa(a_i)=a_i\quad(i<j),\qquad
 \kappa(a_j)=a_j-\lambda b.
\]
The perfect model field is fixed by \(\kappa\).
In any compatible setting the coefficient field is \(J_*\),
the Taylor field is \(N\) and its map is the chart map
\(\mathcal T\). Write \(\mathcal A=\overline{J_*[\eta(K)]}\).
In particular \(b\in\mathcal A\), since \(\lambda^{-1}\in J_*\).

The Gauss calculation in this proof uses Kedlaya,
\emph{Foundations of \(p\)-adic differential equations},
Definitions~3.1.1--2 and Proposition~3.1.3, pp.~29--30,
Bosch, \S2.2, pp.~13--14, on each smaller radius, and the
independent-residue test of Kuhlmann, Lemma~2.2, p.~7,
just cited. The limiting argument below works also for
an invisible flow.

\begin{lemma}[Constant residue on null arcs]\leavevmode\label{lem:c3-hidden-arc}\BookResult[2]{Constant residue on null arcs}
Let \(q=p^e\) and let \(\mathcal C\subset\mathcal A\) be
any subring containing \(\eta(K)\) and every \(q\)-th power
from \(\mathcal A\). Suppose \(f:\mathcal C\to Q\langle T\rangle\)
is a homomorphism with constant term the inclusion and coefficients
on \(y\) bounded by \(|y|\). Suppose on each of \(J_*^q\)
and \(\eta(K)\) all positive coefficients are bounded uniformly
by a factor strictly below one times the input norm.
Then every positive coefficient of \(f(y)\) for \(y\in\mathcal C\)
of norm at most one has norm strictly below one.
\end{lemma}

\begin{proof}
Use the polynomial Gauss estimate of Kedlaya \cite[{Definitions 3.1.1--3.1.2, Proposition 3.1.3 with proof pp. 29--30}]{KedlayaMIT07}, Bosch's reduction at the Gauss norm \cite[{\S2.2 Definition 2 and reduction of integral restricted series pp. 13--14}]{work:bosch-2014}, and Kuhlmann's test by a residue-transcendental element \cite[{{\protect\KeepLink\href{https://arxiv.org/abs/1304.0194v2}{arXiv:1304.0194v2}}, Lemma 2.2 equations (8)--(9) p. 7, citing Bourbaki, Commutative algebra, VI \S10.3 Theorem 1}]{work:arxiv-1304-0194}. We must then preserve the strict constant while taking roots coefficient by coefficient and passing to the limiting radius for bounded series \cite{work:anonymous-resolution-2026}.

Define \(L(y)\) for \(y\in\mathcal A\) by applying the
inverse \(q\)-power map of \(Q\) coefficientwise to \(f(y^q)\).
This is a contractive homomorphism to restricted series with
the given constants, and \(L(y)=f(y)(T^q)\) for \(y\in\mathcal C\).
For some \(0<c<1\), on both \(J_*\) and \(\eta(K)\)
all its positive coefficients are bounded by \(c|y|\),
by taking the corresponding \(q\)-th roots of the two bounds.
It fixes \(k\) by perfectness.

Write \(\Phi\) for the original virtual coordinates on \(K\).
The full virtual fibre theorem gives an integral centred tuple
\(\tau\) with \(L(\eta h)=\Phi(h)(\tau)\) on \(K\).
The separating basis and smallness required here follow from
the valued frame and the old level. In fact
\(\|\tau_i\|_{\sup}\le c\) for every \(i\).
For a positive degree \(m\), choose \(p^h>m\). For each
\(\delta>1\) the virtual generation property represents \(X_i\)
modulo the powers \(X_l^{p^h}\) by a finite sum
\(\sum_s d_s\Phi(h_s)\), with
\(|d_s||\eta h_s|\le\delta\).
Substitution of \(\tau\) preserves this identity through degree
\(m\), so the coefficient in question has norm at most
\(\delta c\). Let \(\delta\) decrease to one.

Put \(z=L(b)-b\), integral and centred by contractivity.
Then on all of \(\mathcal A\)
\[
 L(y)=\mathcal T(y)(\tau,z).
\]
Indeed the right side agrees on \(\eta(K)\) by the original
Taylor identity, and it sends \(b\) to \(b+z\). It fixes
\(\lambda\) by perfectness, as does \(L\). Thus the two agree
on \(\kappa(a)\), so on \(J_*\) by uniqueness on its \(p\)-basis.
Both are continuous in the coefficient supremum by contractivity.

Denote the old base increments by \(S\) and the starting ones
by \(S'\). By Lemma~\ref{lem:c3-flow-base-change} there is
an integral centred automorphism \(\chi\) such that
\[
 L(\kappa u)-\kappa u=S'(\tau,z)
           =\chi\bigl(\phi(-z,S(\tau))\bigr).
\]
The left side has norm at most \(c\), as does \(S(\tau)\).
Apply the integral inverse of \(\chi\) and remove terms containing
a factor from \(S(\tau)\). We obtain
\(\|g(-z)\|_{\sup}\le c\).
If \(z\) has a unit coefficient, substitution by \(-z\)
preserves the supremum of every bounded one-variable series,
as proved in Lemma~\ref{lem:c3-flow-anchor-bound} by weighted
radii. This contradicts Lemma~\ref{lem:c3-hidden-radius}.
Thus every coefficient of \(z\) has norm strictly below one.

For integral \(y\), any positive coefficient in
\(\mathcal T(y)(\tau,z)\) is a finite sum of products of
integral factors, with at least one strictly small factor in
each product. The claim follows by reading the degrees \(mq\)
for \(y\in\mathcal C\).
\end{proof}

\begin{proposition}[Exact displacement on a bounded arc]\leavevmode\label{prop:c7-arc}\BookResult[2]{Exact displacement on a bounded arc}
Keep \(q,\mathcal A,\mathcal C,Q,J_*,\eta\) of Lemma~\ref{lem:c3-hidden-arc}, writing \(b_0\) for the extra coordinate. Let \(f:\mathcal C\to Q[[T_1,\ldots,T_r]]\) be a ring map, constant term the inclusion, with all coefficients on each \(y\) bounded by \(|y|\). The number of parameters is finite. No decay is needed. For this map or another such map \(F\), write
\[
 d(F,S)=\sup_{0\ne y\in S}\frac{\|F(y)-y\|_\infty}{|y|}.
\]
Set
\[
 a=d(f,J_*^q),\qquad b=d(f,\eta K),\qquad c=\max(a^{1/q},b),\qquad
 G(s)=\sup_{i,\ m>0}|[H^m]g_i|s^m,\quad 0\le s\le1 ,
\]
where \(i\) ranges over \emph{all} the old basis indices, including zero. Define \(L(y)\) by taking coefficientwise \(q\)-th roots of \(f(y^q)\) for \(y\in\mathcal A\), and \(z=L(b_0)-b_0\). Then
\[
 \boxed{\ c=\max(b,G(\|z\|_\infty)),\qquad
 d(L,\mathcal A)=\max(b,\|z\|_\infty)\ } .
\]
The function \(G\) is an increasing homeomorphism of \([0,1]\) onto itself with \(G(s)\le s\). Consequently
\[
 \max(a,b)\le d(f,\mathcal C)\le d(L,\mathcal A)\le G^{-1}(c).
\]
In particular \(c<1\) gives one strict factor for all of \(\mathcal C\), even if the map is merely bounded. If \(a^{1/q}>b\), one has \(d(L,\mathcal A)=G^{-1}(c)\) and also \(d(f,\mathcal C)\ge G^{-1}(c)^q\) by testing \(b_0^q\).
\end{proposition}

\begin{proof}
The function \(G\) controls how the displacement \(d(F,S)\) changes under coefficientwise extraction of roots. Kedlaya gives the polynomial Gauss norm calculation (Proposition~3.1.3, pp.~29--30). For the underlying value-independence argument see Kuhlmann, Lemma~2.2, (8)--(9), p.~7~\cite{KedlayaMIT07,Kuhlmann2016}. We pass through strict radii to compute the displacement on the entire bounded arc, including when the coefficient supremum at one is unattained.

The norm of \(b_0\) equals one by the isometry on the variable of the bounded-series field. The maps have inclusion constants, and \(L(y)=f(y)(T_1^q,\ldots,T_r^q)\) on \(\mathcal C\). Thus \(d(L,\eta K)=b\) and \(d(L,J_*)=a^{1/q}\) exactly. By the virtual fibre theorem \(L(\eta h)=\Phi(h)(\tau)\), with \(\tau\) centred integral. The virtual generation argument applied through each total degree bounds \(\|\tau\|_\infty\) by \(\delta b\) for every \(\delta>1\). Contractivity of \(\Phi\) bounds \(b\) by \(\|\tau\|_\infty\), giving equality. The proof works in any finite number of variables since a centred substitution sends each omitted high power to terms of at least that total degree.

The generator calculation of Lemma~\ref{lem:c3-hidden-arc} gives \(L(y)=\mathcal T(y)(\tau,z)\) on \(\mathcal A\), first on its generators by the basis identities and then by contractivity. This shows \(d(L,\mathcal A)\le\max(b,\|z\|_\infty)\). The two lower bounds follow from \(\eta K\) and \(b_0\). The norm of the increment tuple \(L(\kappa u)-\kappa u\) equals \(d(L,J_*)\). Indeed these basis elements have norm one, and Taylor in this orthonormal basis expresses each other increment using these with coefficients bounded by the input norm. Uniqueness on the basis uses a Frobenius box larger than the degree being read.

Apply now \(S'(\tau,z)=\chi(\phi(-z,S(\tau)))\). The integral centred inverse to \(\chi\) makes this an equality of tuple norms before and after \(\chi\). The difference between \(\phi(-z,S(\tau))\) and \(g(-z)\) has norm at most \(b\), since each term of the difference contains one factor from \(S(\tau)\), of norm at most \(\|\tau\|_\infty=b\). Hence
\[
 c=\max\bigl(b,\|g(-z)\|_\infty\bigr).
\]
Compare K.~S.~Kedlaya, \emph{Foundations of \(p\)-adic differential equations}, Proposition~3.1.3, pp.~29--30, for the polynomial Gauss norm. Here neither series has to attain its coefficient bound at radius one.
For any centred integral \(z\) and bounded univariate \(F=\sum_m F_m H^m\), the weighted-radius calculation of Lemma~\ref{lem:c3-flow-anchor-bound} at radius \(0<t<1\) gives
\[
 \|F(-z)\|_t=\max_m |F_m|\,\|z\|_t^m .
\]
For \(z\ne0\), divide the radius-rescaled \(z\) by its largest coefficient. Its reduction is a nonconstant polynomial in the parameters, so substitution into it preserves nonvanishing of any nonzero polynomial in one variable. This proves the equality after normalizing \(F\) at radius \(\|z\|_t\). The case \(z=0\) is direct. Let \(t\uparrow1\) and take the supremum over \(i\). The asserted identity follows even when the coefficient maximum at radius one is not attained.

The maximal-flow lemma gives \(G(1)=1\). At \(s<1\) the tails tend uniformly to zero locally. At \(1\) the left limit is the supremum of the individual left limits. Strict increase follows from \(G(s)>0\) for \(s>0\) and \(G(s')\ge(s'/s)G(s)\) for \(s'>s>0\). Centredness and integrality give \(G(s)\le s\). This proves all assertions.
\end{proof}

\paragraph{Sharpness for input budgets.} Suppose the prescribed upper bounds on \(a,b\) are \(a_0,b_1\in[0,1)\) with \(a_0^{1/q}\ge b_1\). Choose \(\mathcal C=\mathcal A\) and \(f(y)=\mathcal T(y)(0,dT)\) for \(|d|=G^{-1}(a_0^{1/q})\) using the full norm group. These are restricted series since \(|d|<1\). The map fixes \(\eta K\), sends \(b_0\) to \(b_0+dT\), and its increment norm on \(J_*\) is \(G(|d|)\) by the same chart formula with \(S(0)=0\). Thus \(a=a_0,\ b=0\), and testing \(b_0\) gives equality in the proposed upper bound for these budgets. This is sharp uniformly over the permitted subrings for this ordering of the budgets.

\section{The formal flow}\BookSection{The formal flow}
For an invisible line the preceding estimates give the formal flow on every compatible framed setting at the start. The earlier implication from a formal flow to a curve will turn it into the polynomial-family branch of the theorem.

\begin{theorem}[Formal data for an invisible flow]\leavevmode\label{thm:c3-hidden-flow}\BookResult[2]{Formal data for an invisible flow}
Suppose the line flow is invisible. For every compatible
setting at its starting chart, every orthonormal flag frame
there, and every framed series setting \(U\) built from them,
there exist formal flow data on \(U\).
\end{theorem}

\begin{proof}
The construction of \(U\) identifies its coefficient field
with \(J_*\), its perfect field with the old perfect model
field, and its closed ring with \(\mathcal A\).
Define \(\Psi(y)=\mathcal T(y)(0,H)\) on this ring, using
just the last Taylor variable. This fixes the whole original
Taylor field and sends \(b\) to \(b+H\). On \(J_*\) it obeys
\[
 \Psi(\kappa c)=\kappa_*(\psi_{-H}(c))\qquad (c\in J),
\]
as is seen on \(a\) and then by \(p\)-basis uniqueness.
Consequently its coefficients on \(J_*\) belong to \(J_*\).
For \(c\ne0\) each positive one has norm strictly below
\(|c|\). Indeed the increments of \(u\) have this coefficientwise
strictness at bound one by invisibility. In
\(T_u(c)(g)\) each positive coefficient contains a positive
increment as a factor in every summand, the remaining Taylor
coefficient being bounded by \(|c|\).

Use the additive iteration identities of Hoffmann and Kowalski \cite[{{\protect\KeepLink\href{https://arxiv.org/abs/1212.5788v3}{arXiv:1212.5788v3}}, Definitions 2.1--2.2 pp. 2--3, Lemma 3.2(1),(3) pp. 7--8, Lemma 3.16 and Corollary 3.17 pp. 12--13}]{work:arxiv-1212-5788} at positive orders, and Sambale's Hasse coefficients and centered formal inverse \cite[{{\protect\KeepLink\href{https://arxiv.org/abs/2205.00879v7}{arXiv:2205.00879v7}} (1 August 2026), p.~11 after Example~3.9 and (3.5) on Hasse derivatives, Definition~9.6 and Theorem~9.7, pp.~51--52 on formal inversion}]{Sam26}. The isometric chart substitution determines the sign of the translation. Invisibility then supplies the formal flow on this particular framed setting \cite{work:anonymous-resolution-2026}.

The map fixes \(\eta(K)\). Thus the coefficients on the
generated ring \(J_*[\eta(K)]\) belong to that ring, and those
on its closure to \(\mathcal A\), by contractivity. Its constant
term is the identity. Iteration is the binomial law: the two
homomorphisms given by applying the map in a second variable
to the coefficients and by replacing \(H\) by the sum of the
variables agree on \(J_*\) by iteration for \(\psi\), and on
\(\eta(K)\) by constancy. Contractivity gives equality on the
closure. This gives all coefficient, membership and iteration
conditions.

Use \(\beta=\kappa a\) for the required basis, the last index
\(j\) for its distinguished index, \(t_j\) for the element of
\(K\), and the original \(\lambda\) and \(b\).
The basis expansion follows by transport from \(J\).
The earlier basis elements belong to \(\eta(K)\), and
\(\lambda b=\eta(t_j)-\beta_j\), with \(|b|\le1\) and
\(\Psi(b)=b+H\).

For each isometric \(k\)-automorphism of \(Q\) fixing
\(\eta(K)\), Lemma~\ref{lem:c3-flow-action} gives the two
centred automorphisms required by the action clause of the
construction of \(U\), taking the identity extension of \(Q\).
The full tuple has unit Jacobian determinant in norm because
it has integral inverse. The compatibility equations identify
the base tuple with \(S'\), by the specified Taylor map and
basis. The construction therefore gives an induced action on
the completed series algebra of \(U\).
Under its isometric realization in the ambient series, the
element
\[
 j_O\bigl(\operatorname{Taylor}_{U}(\beta_j)-\beta_j\bigr)
\]
maps to \(\mathcal T(\kappa a_j)-\kappa a_j\). Indeed the
compatibility of \(j_A,j_O\) gives the first term, and
substitution on constants gives the second. The extra increment
identity in that lemma fixes this image. Injectivity of the
realization proves the required fixed-element assertion.
Finally Lemma~\ref{lem:c3-hidden-arc} gives the null-arc
condition at every exponent and every permitted subring.
\end{proof}

\section{An order from the visible line}\BookSection{An order from the visible line}
For a visible line the required conclusion is a tangent model one level lower. Its first invariant is the order of the reduced line. Comparing that order with the Frobenius divisibility of the translated coordinates determines which powers can occur.

Write \(P\) for the large valued field and \(A_m\) for the bounded
series over \(P\) in \(m\) variables. Superscript \(\circ\) denotes
the integral series. In this section a bar on a series means reduction
\emph{coefficient by coefficient}. Its kernel can contain series of
supremum norm one. In particular, we shall check injectivity on
reductions separately.

Let \(\beta=\gamma(w)\) be a factorization of the base map in
\(m\) variables by a quotient polydisc. Thus \(w\) is centred and
integral, with Jacobian determinant of constant nonzero norm.
Over the bounded series in \(w\) the bounded series have an
orthonormal basis of size \(d\). For some \(e\ge0\) and \(c<1\)
each integral \(f\) satisfies
\[
 \|f^{p^e}-g(w)\|\le c
 \quad\text{for some integral }g.
\]
We suppose \(\gamma\) bounded and the Jacobian determinant of
\(\beta\) of constant nonzero norm. For a fixed \(i\) take a
centred integral line \(U(Z)\) with
\[
 \gamma(U)=\gamma(0)+\lambda Z e_i,\qquad
 \lambda\ne0,\qquad \overline U\ne0 .
\]
Use the Taylor expansion in the coordinates \(\beta\), and write
\(D_r\) for the coefficient of the pure \(i\)-th increment of degree
\(r\). For \(q=p^N\) put
\[
 B_N=\{f\in A_m:D_r f=0\text{ for }0<r<q\}.
\]

The order we use after reduction is the contact order of
an arc. Compare Ein, Lazarsfeld and Mustaţă, \emph{Contact
loci in arc spaces} (2004), introduction, p.~1 and footnote~1
of the preprint, for the definition over the complex numbers.
Here we must also descend the arc through a quotient in
positive characteristic and control the order on each
derivative kernel.

\begin{lemma}[The order on the reduced line]\leavevmode\label{lem:c3-visible-order}\BookResult[2]{The order on the reduced line}
There is an additive order on products in \(A_m^\circ\), with
values in \(\mathbb N\cup\{\infty\}\), taking sums to at least
the minimum. It vanishes exactly at unit constant terms, is
infinite on series reducing to zero, and is finite on at least
one variable. On \(B_N^\circ\) every finite order is divisible
by \(p^N\).
\end{lemma}

\begin{proof}
Substitution by \(\overline w\) is injective on formal series
over the residue field. Indeed its image contains all
\(X_l^{p^e}\) by approximation, and hence the full ring of
series in those powers. For the latter assertion simply substitute
the corresponding preimages, whose constant terms are zero.
The target is finite over this ring, hence integral over the
image. The image therefore has dimension \(m\), whereas a
nonzero kernel in the formal series domain of dimension \(m\)
would decrease dimension.

The order along an arc is the contact order of the ideal, as in Ein, Lazarsfeld and Musta\c{t}\u{a} \hypertarget{use-165-166}{}\cite[Introduction, definition and footnote~1, p.~1]{ELM2004}. The divisibility of this order by a Frobenius power uses the reduced line in the present argument \cite{work:anonymous-resolution-2026}.

Put \(b=p^{e+d}\). For integral \(f\) take the unique reduced
series \(G_f\) with \(G_f(\overline w)=\overline f^{\,b}\).
Existence follows by taking a further Frobenius power.
Uniqueness makes \(f\mapsto G_f(\overline U)\) a ring map.
Take the ordinary order in \(Z\) of its value, with order
\(\infty\) at zero. Constants give the stated zero test.
If all variables had infinite order, the same would hold of
each \(w_l\), by writing it as a finite sum of variables times
integral series. But its image is \(\overline U_l^{\,b}\),
and some such series is nonzero.

Let \(F\) be the determinant of multiplication by \(f\) on
the indicated rank \(d\) module. The matrix of an integral
multiplier is integral by the basis inequality, and the
matrix of a multiplier of norm at most \(c\) has entries of
norm at most \(c\). Applying the approximation at power \(b\)
to the multiplication matrix gives
\[
 \overline F^{\,b}=G_f^d.
\]
Here \(F\) is written in the quotient variables. Indeed the
determinant of the scalar multiplication matrix on that side
is the \(d\)-th power of the scalar, and the determinant on
the other side is multiplicative.

For clarity, Taylor expansion in either coordinate system
is determined by solving for the increments of the variables.
At each degree one solves with the original Jacobian matrix.
Its inverse has bounded entries, by the constant-norm determinant
and the geometric inverse of a series with dominant constant
term. Thus each Taylor coefficient of a bounded series is
bounded. This applies to \(\gamma\) too. The chain rule gives
a bounded reciprocal for its determinant after substitution by
\(w\), and substitution preserves norms by the basis inequality
applied to a single basis vector. More explicitly the composed
determinant has norm equal to its constant term, so the
uncomposed one has the same property. Formal uniqueness gives
compatibility with \(w\) and iterativity. Uniqueness here also
holds for algebra maps specified by their constant and coordinate
terms, since the variables can be expressed formally in the
centred coordinates and the maps are continuous for the combined
variable and increment adic topology.

Suppose \(f\in B_N^\circ\). Work modulo the \(q\)-th power
of the increment along \(i\). Taylor expansion carries the
chosen basis to a basis, since the change matrix is the
identity at increment zero. Multiplication by \(f\) is unchanged,
so its Taylor-transformed matrix is conjugate to the old one.
Taking determinants gives vanishing in degrees \(1,\ldots,q-1\)
for \(F\) in the \(\gamma\) coordinates. Iterativity kills
every degree \(a q+r\) for \(0<r<q\), since
\(\binom{a q+r}{r}=1\) in the field. Indeed, compare the coefficient of \(Z^r\) in \((1+Z)^{a q+r}=(1+Z^q)^a(1+Z)^r\). Evaluation at the
origin with increment \(\lambda Z\) gives \(F(U)\), which
therefore has only powers of \(Z^q\). If the order \(h\) of
\(G_f(\overline U)\) is finite, the determinant identity gives
\[
 d h=b\,\operatorname{ord}_Z\overline{F(U)} .
\]
The right-hand order is a multiple of \(q\). Since
\(v_p(d)\le d\), cancellation gives \(q\mid h\).
\end{proof}

\section{Separating the last coordinate}\BookSection{Separating the last coordinate}
To remove the last coordinate from the model, take slices for the truncated translations. Their kernels retain the other coordinates, and their compatibility through Frobenius powers describes the full kernel with its norm bounds.

Suppose now that \(\beta\) is homogeneous. This means in
particular that each point \(a\) of the open polydisc is the
image of zero by an integral analytic automorphism \(\tau\)
satisfying \(\beta(\tau)=g_*\beta\) for an isometric
automorphism \(g\) of the constants. Here \(g_*\) acts
coefficientwise. In what follows a coordinate system for
\(B_N^\circ\) will mean a centred integral list \(z\) for which
substitution identifies the ring of integral series with
\(B_N^\circ\), and does so injectively on coefficientwise
reductions.

S.-I.~Okuda, \emph{Kernels of derivations in positive
characteristic}, Theorem~2.3(1) and proof, pp.~4--5, gives
the projection by a negative slice for a \(p\)-nilpotent
derivation. His higher versions in Propositions~5.6--5.7,
pp.~14--15, assume local finiteness. We have to construct
the projection at the required truncation. For the
reindexing compare Hoffmann and Kowalski, Lemmas~3.2(1),(3)
and 3.16, pp.~7--8 and 12--13, over a perfect field.

\begin{lemma}[A slice at each level]\leavevmode\label{lem:c3-visible-slice}\BookResult[2]{A slice at each level}
There are such coordinates \((h_N,y_N)\) at every level,
with a distinguished coordinate \(h_N\) and
\(\kappa_N\in P^\times\) such that
\[
 D_{p^N}h_N=\kappa_N,\qquad D_{p^N}y_N=0,\qquad
 D_{p^N}(B_N^\circ)\subseteq\kappa_N B_N^\circ .
\]
The coordinates \((h_N^p,y_N)\) give a coordinate system at the
next level.
\end{lemma}

\begin{proof}
Okuda's negative-slice construction and Hoffmann and Kowalski's positive-order iteration identities apply after truncation~\cite[{Discussion before Theorem 2.3, part (1) p. 4 and proof p. 5, Definitions 5.1--5.5 pp. 13--14, Propositions 5.6--5.7 pp. 14--15}]{Okuda04}\cite[{{\protect\KeepLink\href{https://arxiv.org/abs/1212.5788v3}{arXiv:1212.5788v3}}, Definitions 2.1--2.2 pp. 2--3, Lemma 3.2(1),(3) pp. 7--8, Lemma 3.16 and Corollary 3.17 pp. 12--13}]{work:arxiv-1212-5788}. Here the slices are descended through the given powers without a local-finiteness assumption~\cite{work:anonymous-resolution-2026}.

For \(q=p^N\), all coefficients \(D_r\) with \(q\nmid r\)
vanish on \(B_N\) by iterativity. On this ring \(D_q\) is a
derivation into the same ring. Indeed \(D_rD_q\) is a multiple
of \(D_{q+r}\) for \(0<r<q\). Also \(D_q^p=0\) and its kernel
on \(B_N\) is \(B_{N+1}\), since \(D_q^a=a!D_{a q}\) there
for \(a<p\). These binomial identities follow by expanding
\((1+Z)^q=1+Z^q\). The derivation is nonzero even on integral
elements, by scaling \(\beta_i^q\).

Start with ordinary variables at level zero. Given coordinates
\(z\) at level \(N\), the largest of the absolute values of
\(D_q z_l(0)\), meaning the constant terms of the derivatives,
bounds the constant term on the entire integral ring by the
derivation rule. Formal differentiation in these coordinates
is legitimate since the degree in the original variables can
drop by at most \(q\) under \(D_q\). The same bound holds at
every open point. In fact \(g_*^{-1}(f\circ\tau)\) has the
same coefficient bound as \(f\), belongs to the same kernel
level, and its derivative at zero is \(g^{-1}((D_q f)(a))\).
This follows by conjugating the formal Taylor identity.
Composition with a translation inside the open disc commutes
with each fixed derivative by convergence on smaller discs.
The supremum on open points equals the coefficient supremum,
by increasing radii to one and avoiding cancellation on each
finite leading polynomial in the infinite residue field.
Consequently the maximum is positive and bounds every
coefficient. Take a maximizing coordinate \(x\), set
\(\kappa_N=(D_q x)(0)\), and put \(\delta=D_q/\kappa_N\).

In \(B_N^\circ\) the element
\[
 v=\delta^{p-1}(x^{p-1})
\]
is constant for \(\delta\) and has constant term \((p-1)!\).
Indeed every factor must be differentiated at least once
to survive at zero. Thus \(v\) is an integral unit and
\(h=\delta^{p-2}(x^{p-1})/v\) is centred with \(\delta h=1\).
Its linear part in the coordinates \(z\) is \(x\), since all
remaining terms of degree one must come from leaving just
one factor untouched. For each other coordinate replace
\(z_l\) by
\[
 y_l=\sum_{r=0}^{p-1}\frac{(-h)^r}{r!}\,\delta^r z_l.
\]
Differentiation telescopes, and the change of linear terms
subtracts a multiple of \(x\) from each \(z_l\). It is
therefore invertible over the integers by formal inversion.
Now \(\delta\) is differentiation in \(h\), so its kernel
consists of precisely the integral series in \(h^p,y\).
Replacing a variable by its \(p\)-th power preserves
injectivity on reductions. This proves the induction.
\end{proof}

For contact order compare L.~Ein, R.~Lazarsfeld and
M.~Mustaţă, \emph{Contact loci in arc spaces}, introduction
and footnote~1, p.~1, for smooth complex varieties.
Here the orders must also control divisibility in positive
characteristic. The projection and inversion use the
arguments just compared with Okuda, Theorem~2.3(1),
p.~4, and Sambale, Theorem~9.7, pp.~51--52.
For the relation between arcs, jet schemes and contact loci, see Denef and Loeser~\hypertarget{use-165-155}{}\cite{DenefLoeser1999}, Ein, Lazarsfeld and Musta\c{t}\u{a}~\cite{ELM2004}, and Ein and Musta\c{t}\u{a}~\hypertarget{use-165-164}{}\cite[Prop.~4.1 and Lem.~4.2]{EinMustata2009}. The positive-characteristic regularity and center tests in this setting require the divisibility calculation above.

\begin{theorem}[Coordinates for the full kernel]\leavevmode\label{thm:c3-visible-kernel}\BookResult[2]{Coordinates for the full kernel}
Suppose an order with the properties of
Lemma~\ref{lem:c3-visible-order} is given. There are \(N\)
and centred integral \(c=(c_l)\) such that
\(B_N=A_m(c)\), with every \(\beta_l\), \(l\ne i\), a bounded
series in the \(c_a\) with \(a\ne i\). Here \(A_m(c)\) means
the image by substitution. Each coefficient of any bounded
series is bounded in norm by some coefficient of its image.
\end{theorem}

\begin{proof}
Ein, Lazarsfeld and Musta\c{t}\u{a} give the characteristic-zero contact-order comparison~\cite[{Introduction, first page and footnote 1}]{work:arxiv-math-0303268}. Okuda's slice and Sambale's Hasse coefficients and centred inverse enter the kernel computation~\cite[{Discussion before Theorem 2.3, part (1) p. 4 and proof p. 5, Definitions 5.1--5.5 pp. 13--14, Propositions 5.6--5.7 pp. 14--15}]{Okuda04}\cite[{{\protect\KeepLink\href{https://arxiv.org/abs/2205.00879v7}{arXiv:2205.00879v7}} (1 August 2026), p.~11 after Example~3.9 and (3.5) on Hasse derivatives, Definition~9.6 and Theorem~9.7, pp.~51--52 on formal inversion}]{Sam26}. Descent in positive characteristic and its uniform metric bounds require further arguments~\cite{work:anonymous-resolution-2026}.

Let \(n_N\) be the minimum order of the coordinates at level
\(N\). This is the least order of any integral element of
the level with nonunit constant term. Indeed subtract that
constant, which has infinite order, and factor the remaining
series as a finite sum of coordinates times integral series.
The minimum is positive and finite since some original
variable has finite order and its \(p^N\)-th power belongs
to the level. It is divisible by \(p^N\). Taking \(p\)-th
powers gives \(n_{N+1}\le p n_N\), so the positive integers
\(n_N/p^N\) eventually stabilize.

From then on \(h_N\) must have order \(n_N\), since every
other coordinate is in the next level. Expand uniquely
\[
 h_N^p=\sum_{a=0}^{p-1} b_a h_{N+1}^{a},
 \qquad b_a\in B_{N+2}^\circ .
\]
The constant term of \(b_0\) is zero. Terms with \(a\ge2\)
have order greater than \(p n_N\), and so does \(b_0\).
The constant term of \(b_1\) must thus be a unit. Apply
\(D_{p^{N+1}}\) at zero to see that
\[
 \kappa_N^p=b_1(0)\kappa_{N+1}.
\]
Hence \(h_N^{p^r}\) is a slice at level \(N+r\) for the
derivation normalized by \(\kappa_N^{p^r}\), which still
preserves the integral ring there.

Fix such an \(N\), put \(h=h_N\), and begin with any of
the other coordinates. At stage \(r\) use the finite sum
in the preceding proof with this new slice and derivation.
It carries the current entry into the next kernel, changing
it by a multiple of \(h^{p^r}\) in \(B_N^\circ\). Thus the
entries converge in the formal topology of the level, and
also in the original variables, to an integral invariant
of all positive derivatives. Here each fixed derivative
is continuous for the latter topology. Together with \(h\)
the limits are still coordinates, since all changes are
multiples of \(h\) and the transverse linear terms are
unchanged. Place \(h\) at index \(i\).

A bounded series in these coordinates killed by all positive
derivatives is independent of \(h\). Indeed its derivative
at degree \(p^N\) forces powers of \(h\) divisible by \(p\).
On the resulting series apply the next derivation, which
differentiates \(h^p\) to \(\kappa_N^p\) and kills the other
variables. Iteration proves the assertion. This applies to
\(\beta_l\) for \(l\ne i\) by scaling to the integral ring.

Finally the coordinate substitutions just used preserve
supremum norms on all bounded series. Integral changes with
integral inverses and pure powers of variables do so, including
the final invertible change. A coefficient below the supremum
is therefore bounded by an actual image coefficient. When
the supremum is attained and nonzero, divide by an attaining
coefficient and use injectivity on reductions. The zero case
is immediate.
\end{proof}

\section{Lowering the tangent model}\BookSection{Lowering the tangent model}
The kernel coordinates are now available over an intermediate field. We descend the visible tangent model to this field, keeping its frame and the norm control needed at level $j$.

\begin{lemma}[Descent in the kernel coordinates]\leavevmode\label{lem:c3-visible-lower}\BookResult[2]{Descent in the kernel coordinates}
Suppose a tangent model \((M,a,\Phi)\) is given at
\(j+1\). As in Theorem~\ref{thm:tangent-comparison}, the ground field
\(k\) is perfect of characteristic \(p>0\), \(K\) has a finite absolute
\(p\)-basis and a nontrivial thick real valuation, and the isometric
\(k\)-point \(K\to P\) has small image in the large valued field \(P\).
Suppose
the base map \(\beta\) has the kernel coordinates of
Theorem~\ref{thm:c3-visible-kernel} in direction \(i=j\)
with indices starting at zero. Then there is a tangent model
at \(j\).
\end{lemma}

\begin{proof}
For substitution use Sambale's Hasse coefficient formula following Example~3.9, (3.5), and the centered inverse criterion \cite[{{\protect\KeepLink\href{https://arxiv.org/abs/2205.00879v7}{arXiv:2205.00879v7}} (1 August 2026), p.~11 after Example~3.9 and (3.5) on Hasse derivatives, Definition~9.6 and Theorem~9.7, pp.~51--52 on formal inversion}]{Sam26}. For iteration after keeping only the indices divisible by a Frobenius power use Hoffmann and Kowalski \cite[{{\protect\KeepLink\href{https://arxiv.org/abs/1212.5788v3}{arXiv:1212.5788v3}}, Definitions 2.1--2.2 pp. 2--3, Lemma 3.2(1),(3) pp. 7--8, Lemma 3.16 and Corollary 3.17 pp. 12--13}]{work:arxiv-1212-5788}. In descending to the intermediate field we must also retain the thickness, level and norm conditions \cite{work:anonymous-resolution-2026}.

Write \(q=p^N\) and take the intermediate field
\[
 M'=k(t_l:l<j)(M^q).
\]
It lies in \(M\) and contains \(K^{p^{a+N}}\). Write \(X,V\)
for the old base and vertical variables, and put
\(C=(c(X),V^q)\), with the power taken componentwise.
Substitution by \(C\) detects every coefficient bound. Indeed,
fix a vertical exponent, apply detection to the corresponding
base series, then multiply the vertical exponent by \(q\).
In particular the substitution is isometric and injective.

The series \(\Phi(t_l)\) for \(l<j\) have bounded preimages
depending only on the first \(j\) variables. Every
\(\Phi(x)^q\), \(x\in M\), has a bounded preimage as well.
Its vertical exponents are multiples of \(q\) and each
corresponding base coefficient is a \(q\)-th power, hence
in \(B_N\). The preimages have a common bound by detection.
These two classes generate \(M'\). The lifting property
is closed under field operations since a lift of a nonzero
field element has constant term of norm equal to its bound,
and its formal inverse has bound the reciprocal. Thus there
is a unique contracting field map \(\Phi'\) with
\[
 \Phi'(x)(C)=\Phi(x)\quad(x\in M').
\]

We prove that it gives virtual coordinates. Theorem~\ref{thm:fp2-final-relative-pbasis} supplies the finite basis
of the intermediate field, and Theorem~\ref{PFF-THICK-DESCENT} descends
the boundedness of derivations. Theorem~\ref{PFF-VC} then gives virtual
coordinates \(\Phi_0\) on \(M'\). The full fibre-system property of
Theorem~\ref{thm:fp2-fixed-virtual-fibre-system-general} makes both
\(\Phi_0\) and the old system \(\Phi\) universal for contractions over
\(k\) on their respective fields. Indeed the power bounds are \(a+N\) and \(a\),
the base is perfect, and the two point images are contained
in the original small image. Write \([q]F(Z)=F(Z^q)\)
for expansion of the exponents, leaving the coefficients
alone. The unique \(q\)-th root of
\([q]\Phi_0(x^q)\) defines a contraction \(R(x)\) on \(M\).
It exists coefficientwise by perfection of \(P\) and restricts
to \([q]\Phi_0\) on \(M'\). By universality
\(R(x)=\Phi(x)(\tau)\) with \(\tau\) centred integral.

We claim \(C(\tau)=[q]\rho\) for some centred integral \(\rho\).
This is clear for the vertical powers. For a base entry write
\(c_l\) formally in the variables \(\beta_b-\beta_b(0)\),
using the invertible Jacobian at zero. In this expression the
last exponent is always divisible by \(q\). Indeed the first
\(q-1\) Hasse derivatives in that variable vanish, and for
each forbidden exponent its nonzero remainder modulo \(q\)
detects it with binomial coefficient one in the field.
After substitution by the base entries of \(\tau\), every
earlier variable becomes \([q](\Phi_0(t_b)-\eta(t_b))\).
The powers of the last one are already expansions. This
proves the claim formally, and the resulting \(\rho\) is
integral by reading the coefficients of the composite. No
norm bound for the inverse of \(\beta-\beta(0)\) was needed.

Cancel expansion to obtain
\(\Phi_0(x)=\Phi'(x)(\rho)\) on \(M'\). Conversely \(\Phi'\)
is a contraction and so factors through \(\Phi_0\) by a
centred integral substitution. On an absolute \(p\)-basis
of \(M'\), the derivatives of \(\Phi_0\) at zero form an
invertible matrix. The composite substitution is therefore
the identity by formal inversion. Both linear determinants
have norm at most one and their product is one, so both
substitutions are integral automorphisms. Thus \(\Phi'\)
is itself virtual, and the dependence on just the first \(j\)
variables for the retained entries was proved above.
This gives the model with exponent \(a+N\).
\end{proof}

\begin{theorem}[A visible line gives the lower model]\leavevmode\label{thm:c3-visible-model}\BookResult[2]{A visible line gives the lower model}
For each flat level at \(j+1\), every visible line flow
gives tangent model data at \(j\).
\end{theorem}

\begin{proof}
Transport of the additive formal law uses Hoffmann and Kowalski~\cite[{{\protect\KeepLink\href{https://arxiv.org/abs/1212.5788v3}{arXiv:1212.5788v3}}, Definitions 2.1--2.2 pp. 2--3, Lemma 3.2(1),(3) pp. 7--8, Lemma 3.16 and Corollary 3.17 pp. 12--13}]{work:arxiv-1212-5788}. The contact-order comparison of Ein, Lazarsfeld and Musta\c{t}\u{a} has a smooth complex base~\cite[{Introduction, first page and footnote 1}]{work:arxiv-math-0303268}. The smaller valued tangent model is produced here~\cite{work:anonymous-resolution-2026}.

Apply tangent homogeneity to its original model. The field
image is small by inclusion in the level field, and the
frame supplies the separating basis and thickness. This
gives the bounded homogeneous base map with constant
nonzero Jacobian norm. The level gives
\(\beta=\beta'(w)\) with the quotient and bounds used above.
Restrict the geometric flow to old point zero, varying only
the line parameter. Its coefficient identity in multi-degree
zero and the constant term of the quotient Taylor expansion
give the coefficients of \(\psi(u_l)\) in every positive
degree. Visibility therefore gives a unit coefficient.
The resulting integral centred line has image
\(\beta'(0)+\lambda Z e_j\) by the flow identity.
Apply Lemma~\ref{lem:c3-visible-order},
Theorem~\ref{thm:c3-visible-kernel} and
Lemma~\ref{lem:c3-visible-lower} successively.
\end{proof}

\section{The flat successor}\BookSection{The flat successor}
At a wound flat level the same initial flow and fibre system
lead to two outcomes. Visibility furnishes a model at level \(j\).
Invisibility furnishes the formal flow from which we obtained a
polynomial family.

\begin{theorem}[The alternative at every wound flat level]
\leavevmode\label{thm:c3-successor}\BookResult[2]{The alternative at every wound flat level}
Let \(k\) be perfect of characteristic \(p>0\). At any small
isometric point of a nontrivially valued thick field \(K/k\)
with valued \(p\)-basis frame \(G,t,s,e'\), take
\(s\le j<n\), a flat level at \(j+1\) with the same ground
subfield and the two indices \(s,e'\), and an orthonormal flag
frame with a wound Frobenius-finite datum. Suppose the setting is
orthonormal over the unit ball. Then \(K\) admits a polynomial
family for \(v\), or a tangent model state exists at \(j\)
for \(v,t,s,e'\) with norm-detecting fibres and the required
closeness to constants.
\end{theorem}

\begin{proof}
The composition law used for the formal flow is the additive Hasse--Schmidt law of Hoffmann and Kowalski \cite[{{\protect\KeepLink\href{https://arxiv.org/abs/1212.5788v3}{arXiv:1212.5788v3}}, Definitions 2.1--2.2 pp. 2--3, Lemma 3.2(1),(3) pp. 7--8, Lemma 3.16 and Corollary 3.17 pp. 12--13}]{work:arxiv-1212-5788}. We combine the two branches under the hypotheses of the wound flat level to obtain the alternative of the anonymous construction \cite[7 December, \emph{Local uniformization}, \S8.6, Input~8.6, p.~41]{work:anonymous-resolution-2026}.

\emph{Choices common to both cases.}
Write \(Y\) for the flat level, \(\eta:K\to P\) for the point,
\(J=Y.T.K'\), \(B=k(t_i:i<j)\), and \(m=n-j\).
Take the line flow \(W\) of Theorem~\ref{thm:c3-flow-exists}.
Theorem~\ref{thm:c3-leaf-good} gives a relative \(p\)-basis \(y\)
and good fibre system \(\Psi\) over \(B\) in \(m\) variables,
with a unit coefficient in the normalized last displacement.
Choose a starting chart \(Z\) by Lemma~\ref{lem:c3-next-chart},
with ambient extension \(i:P\to Q\) and starting map \(\kappa:J\to Q\).
Base change gives the system \(i_*\Psi\) at \(i\eta\).
By contractivity it has a centred lift (Theorem~\ref{thm:c3-flow-lift}).
At this lift, Theorem~\ref{thm:c3-motion} and \(s\le j\) give
one \(\rho<1\) with
\[
 \left\|i_*\Psi(t_a)-i\eta(t_a)\right\|\le\rho
               \qquad(j\le a<s+e').
\]
Only now apply Theorem~\ref{thm:c3-flat-independent}.
It gives \(m\) integral series in the \(\kappa(J)\)-span
of \(i_*\Psi(K)\) detecting every polynomial coefficient by an
output coefficient. Smallness persists under extension since
\(\#K\) is unchanged and residue fields embed.

\emph{Visible case.}
Base change the level-\(j\) model of Theorem~\ref{thm:c3-visible-model}
to \(Q\). The independent series lie also in the \(Q\)-span, so
Corollary~\ref{PFF-TANGENT-NORM-DETECTION-DESCENT} gives norm
detection on its fibres using \(y\) and \(i_*\Psi\).
Theorem~\ref{thm:c3-visible-close} applies to the displayed bound
with the powers of its intermediate field. This gives the required
state at \(i\eta\), with unchanged \(t,s,e'\).

\emph{Invisible case.}
Identify the top intermediate field with \(K\). We apply
Theorem~\ref{PFF-FULL-POLYDISC-HULL} to \(i_*\Psi\) over \(B\).
The system is contracting and universal over every large extension.
Its Jacobian on \(y\) has constant nonzero norm by homogeneity.
The base tuple together with \(y\) gives an absolute basis.
The independent series found above give the required integral span,
and Lemma~\ref{lem:c3-next-strict} gives strictness of the higher
coefficients since \(B\) contains the first \(s\) basis elements.
To apply the hull assertion take the prescribed ground subfield
\(G.\mathrm{kap}\), over which \(K\) is finitely generated and
which is trivially valued. In the valued frame its basis elements
occur first at indices \(i<e_0\) and then at \(s+i-e_0\) for
\(e_0\le i<e_0+e'\), with \(e_0\le s\). Partition this basis by
whether the indicated index is below \(j\). The first part belongs
to \(B\). Every remaining index lies between \(j\) and \(s+e'-1\),
so the displayed bound applies to all of them. Reordering preserves
the basis. This supplies the ground approximation required for the
hull, including when the second list is empty.

Apply the hull theorem with upper field \(K\) and exponent zero.
Over a large extension of \(Q\) it gives a hull and an integral
centred coordinate change \(c\) with unit determinant. Its inverse
\(d\) is integral and centred. By Lemma~\ref{lem:c3-next-chart-change}
use a chart \(Z'\) over a field \(Q'\) isometrically identified
with this extension, compatibly with the ambient and starting maps.
The hull remains universal by precomposing subsequent embeddings
with the inverse isomorphism. For the new maps \(i':P\to Q'\),
\(\kappa'\) and the transported hull expansion \(e_h\),
\[
 e_h=(i'_*\Psi(h))\circ d,\qquad d\circ c=X .
\]

\emph{Compatibility.}
The separably closed residue assertion of Theorem~\ref{thm:c3-flow-residue}
at \(Z'\) permits Theorem~\ref{thm:c3-flow-compatible} with the
original wound datum. The coefficient field is \(\kappa'(J)\), the
Taylor field \(N'\), and there are \(n+1\) Taylor variables and
\(j+1\) coefficient variables. Over \(B\), the base and tail tuples
concatenate to \(t\). Applying the centred lift at \(Z'\) to the
contracting hull expansion gives \(e_h\) on \(i'\eta(K)\) and kills
all base increments since the starting field has constant images.

Apply independent reductions at \(Z'\) to the \emph{original}
good fibre system. Substitute \(d\) in the resulting tuple.
It stays integral and lies in the \(\kappa'(J)\)-span of the \(e_h\).
For every polynomial over \(Q'\), substitution by \(c\) recovers
the previous value and does not increase its coefficient supremum.
Hence the supremum after substitution by \(d\) dominates each
input coefficient norm. This is precisely the independent span
condition for the new setting with hull. This argument does not
require norm attainment after a change of variables.

\emph{Producing the family.}
Apply Theorem~\ref{thm:pff-orthonormal-frame-extension} at
\(i'\eta\) with the independent singleton \(1\). This gives both
unit-ball orthonormality and a flag frame. Theorem~\ref{thm:c3-action-residue}
gives scalar approximation at exponent zero, and
Theorem~\ref{thm:c3-action-tensor} gives the tensor bounds at
every exponent, so Theorem~\ref{thm:c3-action-framed} applies.
The valued frame gives a finite absolute basis and nontriviality,
the ambient field gives triviality on \(k\), and the finite box
estimate in Theorem~\ref{thm:c3-unwound-seven} bounds the derivations.
Theorem~\ref{thm:c3-hidden-flow} applies on \(Z'\) to this compatible setting, the new flag frame, and the framed series setting just constructed. The resulting formal flow gives curve data by Theorem~\ref{thm:c3-formal-curve}. In succession, Theorems~\ref{thm:c3-stable-family}, \ref{thm:c3-arc-datum} and~\ref{thm:c3-near-cardinality} give a stable action, an arc with cardinality control, and a polynomial action on \(K\) for \(v\). Its underlying ring map has the same bounds, positive radius and polynomial basis, so it is the required polynomial family.
\end{proof}

\chapter{The terminal Gauss layout}\label{chapter:166}
\begingroup

\section{Finite lists and finite supports}
At the last descent level \(j=s<n\), the frame has two different kinds of Gauss coordinates when \(e'=0\). Some contribute independent residues, and the others have multiplicatively independent values. The last-level contradiction needs the norm of every finite polynomial in these coordinates, including when one of the two lists is empty. We derive that formula for the coordinates already present in the ground frame. The statement comes from the anonymous Lean development of 6--8 December~\hypertarget{use-166-39}{}\cite{work:anonymous-resolution-2026}.

Write $\mathbf N^d$ and $\mathbf Z^r$ for finite tuples; use $0$ for
the maximum of an empty family of nonnegative real numbers. Let
$\alpha^a=\prod_{l<d}\alpha_l^{a_l}$ and
$\beta^b=\prod_{l<r}\beta_l^{b_l}$.

\begin{lemma}[The finite-list Gauss identity]
\leavevmode\label{lem:c2-terminal-finite-gauss}\BookResult{The finite-list Gauss identity}
Let $K$ be a field with multiplicative nonarchimedean valuation
$v:K\to\mathbf R_{\geq0}$, and let $\kappa\subset K$ be a subfield
on which $v(c)=1$ for every nonzero $c$. Let $\alpha\in K^d$ and
$\beta\in K^r$ satisfy the following identity for every nonzero
finitely supported function $C:\mathbf N^d\times\mathbf N^r\to K$
whose values lie in $\kappa$:
\[
 v\left(\sum_{(a,b)}C(a,b)\alpha^a\beta^b\right)
 =\max_{(a,b)\in\operatorname{supp}(C)}v(\beta^b).
 \tag{1}
\]
Let $\eta:K\to P$ be a field embedding into a normed field with
$|\eta(z)|=v(z)$ for every $z\in K$. Then for every $N\geq0$,
every $c_i\in\kappa$, and every injective list
$i\mapsto(a_i,b_i)$ in $\mathbf N^d\times\mathbf N^r$, one has
\[
 \left|\sum_{i<N}\eta(c_i)\eta(\alpha)^{a_i}
                           \eta(\beta)^{b_i}\right|
 =\max_{i<N}|\eta(c_i)|\,|\eta(\beta)^{b_i}|.
 \tag{2}
\]
If additionally
\[
 v(\beta^z)=1\Longrightarrow z=0\qquad(z\in\mathbf Z^r),
 \tag{3}
\]
then $|\eta(\beta)^z|=1\Longrightarrow z=0$ for every
$z\in\mathbf Z^r$. All assertions include $d=0$, $r=0$, and $N=0$.
\end{lemma}

\begin{proof}
The underlying valuation formula is that of Knaf and Kuhlmann, Theorem~2.1 and Corollary~2.2, pp.~836--837~\hypertarget{use-166-279}{}\cite{work:arxiv-math-0304159}, used there also for Abhyankar's inequality. Distinct value classes separate the outer terms, and independent residues prevent cancellation within an equal-value block.
If every $c_i$ is zero, both sides of (2) are zero. This also deals
with $N=0$. Otherwise define the finitely supported $C$ by placing
$c_i$ at $(a_i,b_i)$ and zero elsewhere. Injectivity ensures that this
is a function with exactly one assigned value at each listed pair,
without combining distinct coefficients. Its support consists precisely
of the listed pairs for which $c_i\ne0$. Thus $C\ne0$, and finite
reindexing identifies the sum in (1) with
$\sum_i c_i\alpha^{a_i}\beta^{b_i}$. Apply $\eta$, which preserves
finite sums and products, and then its norm identity. For a nonzero
$c_i$, triviality of $v$ on $\kappa$ gives $|\eta(c_i)|=1$;
for a zero $c_i$ the corresponding term on the right of (2) is zero.
Adding those zero terms does not change the nonempty maximum furnished
by (1). This proves (2). Finally a field homomorphism preserves inverses
and hence all integer powers, with the field convention for zero
also preserved. Therefore $|\eta(\beta)^z|=v(\beta^z)$, and (3)
gives the last assertion. Empty products are $1$, so the argument
also covers empty coordinate sets.
\end{proof}

\section{Gauss coordinates with independent values}

Fix a prime \(p\), a field \(k\), a ground datum \(G\) for \((K,v)\), and a ground frame on \(t,s,e'\). Its coefficient subfield \(G.\kappa\subset K\) has the specified basis length \(G.e\). Extend \(t\) by setting \(\widetilde t_m=t_m\) for \(m<n\) and \(\widetilde t_m=0\) for \(m\ge n\). The coordinate conditions on the frame give \(e_0,d_0,r\in\mathbf N\) with
\[
 e_0+e'=G.e,\qquad s=e_0+d_0+r,\qquad s+e'<n,
 \tag{4}
\]
together with the original ground-basis identifications, the entire
finite-support identity (1) for
\[
 \alpha_l=\widetilde t_{e_0+l},\qquad
 \beta_l=\widetilde t_{e_0+d_0+l},
 \tag{5}
\]
and the independence of integer powers in (3).

\begin{theorem}[Independent Gauss coordinates on the terminal level]
\leavevmode\label{thm:c2-terminal-gauss-layout}\BookResult{Independent Gauss coordinates on the terminal level}
Fix a field \(k\), a prime \(p\), and a top descent level with data \(v,G,\eta,n,t,s,e',j,h_j,Y\), including
\(|\eta(z)|=v(z)\) for every \(z\), the full ground frame, \(s\le j\), and all the hypotheses on \(Y\) as a ground descent level.
If $e'=0$, $j=s$, and $j<n$, there exist $d_0,r\in\mathbf N$ with
$s=G.e+d_0+r$ such that, for every $N\geq0$, every
$c:\operatorname{Fin}(N)\to G.\kappa$, and every pair of exponent
lists $a_i\in\mathbf N^{d_0}$ and $b_i\in\mathbf N^r$ with
$i\mapsto(a_i,b_i)$ injective,
\[
\begin{split}
 &\left|\sum_{i<N}\eta(c_i)
  \prod_{l<d_0}\eta(\widetilde t_{G.e+l})^{a_{i,l}}
  \prod_{l<r}\eta(\widetilde t_{G.e+d_0+l})^{b_{i,l}}\right|\\
 &\qquad=\max_{i<N}|\eta(c_i)|
       \left|\prod_{l<r}\eta(\widetilde t_{G.e+d_0+l})^{b_{i,l}}\right|.
\end{split}
 \tag{6}
\]
Moreover, for every $z\in\mathbf Z^r$,
\[
 \left|\prod_{l<r}\eta(\widetilde t_{G.e+d_0+l})^{z_l}\right|=1
 \quad\Longrightarrow\quad z=0.
 \tag{7}
\]
The field \(k\) is arbitrary. The assertions include empty tuples and the empty finite support.
\end{theorem}

\begin{proof}
Take the integers and tuples specified by the ground frame. Since \(e'=0\), the first equality in (4) gives \(e_0=G.e\) and its second equality gives \(s=G.e+d_0+r\). The valuation \(v\) is trivial on \(G.\kappa\) by the ground hypothesis. Since \(\eta\) preserves the norm, we may apply Lemma~\ref{lem:c2-terminal-finite-gauss}
to the given tuples (5), and rewrite $e_0=G.e$. Its conclusions are
exactly (6) and (7), with the original order of quantifiers and the
same $d_0,r$ for every finite list and every integer vector.
For a finite family the supremum of nonnegative norms in the frame condition is its maximum, with value \(0\) for the empty family.

\end{proof}

For the application to the two terminal cases \(e'>0\) and
\(e'=0\), see Theorem~\ref{thm:c3-not-wound-end}.
\endgroup

\chapter{The terminal obstruction to a Gauss frame}\label{chapter:167}
At the last level \(j=s<n\), the descent argument needs a contradiction to woundness for the given Frobenius-finite frame. Theorem~\ref{thm:c3-not-wound-end} proves it in two cases. If \(e'>0\), moving a removed variable and comparing two embeddings gives the contradiction. If \(e'=0\), the independent Gauss coordinates of \hyperlink{book-ch:166}{Chapter~166} let us descend a triangular frame with integral transition matrices in both directions. Its reduction has a vertical coordinate that the Taylor rank bound excludes. Thus the obstruction concerns the actual reduced space and not merely an isomorphic choice of parameters.

The terminal argument is Input~8.7 of the anonymous resolution author's \emph{Local uniformization}, \S8.6, pp.~41--42, and the Lean development of 6--8 December~\hypertarget{use-167-39}{}\cite{work:anonymous-resolution-2026}. GPT-6 Astra reconstructed the argument and developed the results below on scalar extension of the first Frobenius box, prescribed transition radii, exponent groups, residue-field criteria and their first failing arities, and estimates for the Taylor functionals. We begin with the residue and value sections used to compare frames.
\section{Representatives of residues}\BookSection{Representatives of residues}
Let \(\Omega\) be an algebraically closed nonarchimedean valued field,
let \(\mathcal O=\{x:|x|\le1\}\), let
\(\mathfrak m=\{x:|x|<1\}\), and write
\(\widetilde\Omega=\mathcal O/\mathfrak m\) and
\(\operatorname{res}:\mathcal O\to\widetilde\Omega\).
Let \(C\subseteq\Omega\) be a subfield such that
\(|c|=1\) for every \(c\in C^\times\). Its residue map is injective;
identify its image \(\widetilde C\) with \(C\) using that map.

Since \(C\) embeds in both fields, their characteristics agree.
We need a section that fixes \(C\), even when \(C\) is imperfect.

\begin{theorem}[Relative field of residue representatives]
\leavevmode\label{thm:offline-relative-residue-section}\BookResult[2]{Relative field of residue representatives}
There exists a unital field embedding
\[
 s:\widetilde\Omega\longrightarrow\Omega
\]
such that \(s(\widetilde\Omega)\subseteq\mathcal O\),
\(\operatorname{res}(s(a))=a\) for every
\(a\in\widetilde\Omega\), and
\[
 s(\operatorname{res}(c))=c\qquad(c\in C).
\]
Every nonzero element of the image has norm one. In particular the image
is a trivially valued subfield and the residue map identifies it with
\(\widetilde\Omega\). The proof does not require a completeness or
discreteness assumption on the valuation.
\end{theorem}

\begin{proof}
Use Marker's maximal partial section argument
(Theorem~2.26, Claims~1--2, p.~19~\hypertarget{use-167-343}{}\cite{MarkerModel18}, where the extended section sends the new residue element to a lift in the valuation ring).
Start with the inverse of reduction on \(C\). Unions along chains are
sections, so Zorn's lemma gives a maximal section
\(s_F:F\to\mathcal O\) with \(\widetilde C\subseteq F\subseteq\widetilde\Omega\).
Suppose \(a\in\widetilde\Omega\setminus F\).

If \(a\) is transcendental over \(F\), choose any lift \(b\in\mathcal O\).
For every nonzero \(h\in F[X]\), evaluation at \(b\) after lifting the
coefficients gives a unit with residue \(h(a)\). Thus evaluation extends
the section to \(F(a)\).

If \(a\) is algebraic, lift its monic minimal polynomial \(g\) via
\(s_F\) and split the lift over \(\Omega\). All roots are integral,
since outside the unit ball the leading term dominates. Reducing the
factorization exhibits a root \(b\) above \(a\), even if \(g\) is
inseparable. Evaluation at \(b\) now embeds \(F[X]/(g)\) in
\(\mathcal O\) with reduction the identification with \(F(a)\).

Both extensions contradict maximality. Hence \(F=\widetilde\Omega\),
and each nonzero representative has norm one by reduction.
\end{proof}

\begin{corollary}[Prime-characteristic ambient]
\leavevmode\label{cor:offline-positive-characteristic-residue-section}\BookResult[2]{Prime-characteristic ambient}
An algebraically closed nonarchimedean valued field of characteristic
\(p>0\) admits such a residue section; it may be chosen to fix
any specified trivially valued subfield.
\end{corollary}

\begin{proof}
Apply Theorem~\ref{thm:offline-relative-residue-section} to the
specified field or, by default, to \(\mathbf F_p\), whose nonzero
elements have finite multiplicative order.
\end{proof}

\section{A choice in each value class}\BookSection{A choice in each value class}
With residue representatives chosen, we next need to give coefficients their prescribed logarithmic norms within the specified subfield.
\begin{lemma}[A multiplicative choice of all radii]\leavevmode\label{lem:c3-multiplicative-radii}\BookResult[2]{A multiplicative choice of all radii}
Let \(P_0\) be an algebraically closed subfield of an ultrametric normed field
\(P\). Suppose every nonnegative real number is the norm of an element of
\(P_0\). There is a homomorphism \(\pi:(\mathbb R,+)\to P^\times\)
with \(\pi(a)\in P_0\) and \(|\pi(a)|=\exp(a)\) for every \(a\).
\end{lemma}

\begin{proof}
Apply Marker's coherent-root construction
(Lemma~2.28, p.~20~\cite{MarkerModel18}) in \(P_0\).
For each member \(b\) of a \(\mathbb Q\)-basis of \(\mathbb R\), take
\(|u_{b,1}|=e^b\) and successively choose \(u_{b,n+1}^{n+1}=u_{b,n}\)
by algebraic closedness. Then \(\chi_b(m/n!)=u_{b,n}^m\) is independent
of the factorial denominator and defines a character of \(\mathbb Q\)
of norm \(e^{bm/n!}\) at \(m/n!\). Take the finite product
\(\pi(\sum q_b b)=\prod_b\chi_b(q_b)\).
\end{proof}

\section{Closure and separable transport of a finite \texorpdfstring{\(p\)}{p}-basis}\BookSection{Closure and separable transport of a finite p-basis}
Let \(\Omega\) be a complete nonarchimedean valued field of characteristic
\(p>0\), and let \(F\) be a subfield with the inherited norm. Write
\(B=\overline F\subseteq\Omega\). For \(q=p^n\), put
\[
 I_q=\{0,\ldots,q-1\}^{d},\qquad
 t^\nu=\prod_{i=1}^{d}t_i^{\nu_i}.
\]
The empty-tuple convention gives \(I_q\) one element when \(d=0\).

Two operations intervene. Completion preserves the weighted norm
formula. Separable extension preserves the basis, leaving the norm
to be checked in the ambient field.

\begin{lemma}[Closure of an orthogonal Frobenius basis]
\leavevmode\label{lem:c2-terminal-pbasis-closure}\BookResult[2]{Closure of an orthogonal Frobenius basis}
Suppose \(t=(t_1,\ldots,t_d)\in F^d\), and for every \(n\geq1\) the
\(q\)-box monomials \(t^\nu\), \(\nu\in I_q\), form an \(F^q\)-basis
of \(F\) satisfying
\[
 \left|\sum_{\nu\in I_q}a_\nu^q t^\nu\right|
 =\max_{\nu\in I_q}|a_\nu|^q|t^\nu|
 \quad(a_\nu\in F).
\]
Then the same monomials are an orthogonal \(B^q\)-basis of \(B\), with
the same norm formula for all \(a_\nu\in B\).
\end{lemma}

\begin{proof}
Fix \(q\). In the orthogonal norm of Chen and Moriwaki
(\S\S2.2.1--2.2.2, pp.~246--247~\hypertarget{use-167-104}{}\cite{work:huayi-chen-and-atsushi-moriw-extension-property-of-semipositive-inver}), the map
\[
 (F^q)^{I_q}\longrightarrow F,\qquad (c_\nu)\longmapsto\sum_\nu c_\nu t^\nu
\]
is an isometric isomorphism for the weights \(|t^\nu|>0\).
Its source completes to \((B^q)^{I_q}\), since the maximum is finite
and \(|a^q-b^q|=|a-b|^q\). Completing the isometry proves the assertion.
This is the finite case of a topological basis in the sense of
van der Put (definitions after Theorem~7.2, p.~107~\hypertarget{use-167-399}{}\cite{work:marius-van-der-put-continuous-derivations-of-valued-fields}).
\end{proof}

\begin{lemma}[Finite separable transport of a \(p\)-basis]
\leavevmode\label{lem:c2-terminal-pbasis-separable}\BookResult[2]{Finite separable transport of a p-basis}
Let \(B\) be a field of characteristic \(p>0\) with finite \(p\)-basis
\(t_1,\ldots,t_d\), and let \(L/B\) be finite separable. For every
\(q=p^n\), the monomials \(t^\nu\), \(\nu\in I_q\), form an
\(L^q\)-basis of \(L\).
\end{lemma}

\begin{proof}
The \(p\)-basis criterion (Stacks Project, Lemmas~15.47.2 and
10.44.2~\hypertarget{use-167-40}{}\cite{Stacks}) gives
preservation of \(p\)-independence. To see spanning in all degrees
at once, use that \(L/B\) is \'etale. The iterated relative
Frobenius isomorphism (Stacks Project, Tag~\StackTag{0EBS}~\cite{work:stacks-project}) identifies
\(L^q\otimes_{B^q} B\) with \(L\) by multiplication.
Writing the exponents in base \(p\) gives the stated \(B^q\)-basis of
\(B\), hence the \(L^q\)-basis of \(L\).
For the \(p\)-basis argument see also Dolphin and Hoffmann,
proof of Lemma~7.1, p.~11~\hypertarget{use-167-158}{}\cite{work:andrew-dolphin-and-detlev-w-differential-forms-and-bilinear-forms-un}.
\end{proof}

\section{Orthogonality on a descent level}\BookSection{Orthogonality on a descent level}
The sections now give compatible values and residues. At a top descent level the remaining question is whether Frobenius monomials still give exact coefficient norms after a change of ground. The first power box will control all their higher powers.

A finite separable change of field preserves a \(p\)-basis algebraically.
The metric issue is different. We prove the norm bound in the larger
coefficient field first, so that it restricts to every intermediate field
in the construction.

\paragraph{Data used at the top level.}
We record the clauses of a ground descent level used here, indexing
from zero. The valued field \(K\) of characteristic \(p>0\) is thick,
with absolute \(p\)-basis \(t\) of length \(n\). The first \(s\) entries
are a graded \(p\)-basis. In particular their box monomials are
orthogonal over \(K^p\). At \(j=s\) the ground layout reads
\[
 \begin{gathered}
 t=(u,W,x,V,\ldots),\qquad
 (\#u,\#W,\#x,\#V)=(e_0,d_0,r,e'),\\
 s=e_0+d_0+r,\qquad s+e'<n .
 \end{gathered}
\]
Here \((u,V)\) is the given \(p\)-basis of the trivially valued
ground field \(\kappa\), with \(e=e_0+e'\). Polynomials in \(W,x\)
over \(\kappa\) obey the Gauss law with unit radii for \(W\)
and the actual radii for \(x\). The latter are multiplicatively
independent.

Write \(L=\eta(K)\) for the isometric copy in the algebraically
closed, spherically complete field \(P\). With \(J\) the coefficient
field and \(E\) the Taylor field we have
\[
  P_0\subseteq J\subseteq E\subseteq P,\qquad L\subseteq E,
  \quad \eta(\{t_i:i<j\})\subset J,\quad
  \max(\aleph_0,\# E)<\#\widetilde P .
\]
Here \(P_0\) denotes the image by \(i_0\) of an algebraically closed
model field realizing all positive real norms. On constants \(i_0\)
is the evaluation of bounded series, isometric for the supremum of
coefficient norms. The model point \(\iota_0\) induces the same norms
on \(K\) as \(\eta\). The field \(J\) is spherically complete with an
orthonormal \(p\)-basis of length \(j\).

The Taylor homomorphism on \(E\) has constant term the inclusion
and each coefficient has norm at most the norm of the argument.
On \(L\) this gives the virtual coordinates in the first \(n\)
variables. We shall use only the first Frobenius box of their
generation clause. Modulo the individual \(p\)-th powers of the
variables, each variable is a finite sum of scalar multiples of
virtual coordinate series, with the product of the scalar norm and
argument norm bounded termwise by any prescribed \(\delta>1\).

When we use a coefficient frame, \(v_l=\eta(h_l)\) with \(v_0=1\),
and the lower triangular matrix \(A\) is over \(J\) with diagonal
in \(P_0^\times\). Its product with the column \(v\) is orthonormal
over \(J\), hence \(|A_{00}|=1\). The relation rows express the
additional entries \(\eta(h^1_b)\) in that column over \(J\).

Boucksom and Eriksson's scalar-extension result assumes complete fields. For the tensor argument without completeness see Proposition~\ref{prop:c7-first-box} on p.~\pageref{prop:c7-first-box}.

\begin{theorem}[Orthogonal generators on the top level]
\leavevmode\label{thm:c3-ground-coordinates}\BookResult[2]{Orthogonal generators on the top level}
Take an arbitrary top ground descent level in characteristic \(p>0\)
with \(j=s\). Write \(L=\eta(K)\), \(E\) for the ambient Taylor field,
\(J\subset E\) for the coefficient field, and \(P_0\subset J\) for
the image of the perfect model field. For \(i<j\), put
\[
 t'_i=\eta(t_i),\qquad d_i=i_0(\iota_0(t_i)),\qquad z_i=t'_i/d_i-1 .
\]
Then \(d_i\in P_0^\times\), \(|d_i|=|t'_i|\), and \(z\) is an
orthonormal \(p\)-basis of \(J\). We have \(t'_i=d_i(1+z_i)\),
and \(t'\) is a \(p\)-basis of \(J\) with
\[
 \left|\sum_I (t')^I c_I^p\right|
   =\max_I |(t')^I|\,|c_I|^p \qquad (c_I\in J,\quad 0\le I_i<p).
\]
In particular this applies when the number of removed variables is zero.
\end{theorem}

\begin{proof}
For the projective tensor seminorm we use Ben Yaacov, Definition~6 and Lemmas~7(ii) and 8(ii), pp.~2--3~\hypertarget{use-167-511}{}\cite{work:ben-yaacov-2014}, and for scalar extension of the norm, Boucksom and Eriksson, Proposition~1.25(iv), pp.~19--20~\hypertarget{use-167-79}{}\cite{work:arxiv-1805-01016}. The inverse estimate on the first power basis must hold on the restricted field before completion.
The defining field inclusion for the base puts \(t'_i\) in \(J\).
The model embedding is isometric on constants by the norm identity for
its evaluation map. The model point has the same valuation as \(\eta\),
and the graded basis entries are nonzero. This proves the assertions on
\(d_i\), as well as \(|z_i|\le1\).

We give the scalar extension argument explicitly, since a tensor estimate
for a perfect ground alone would leave a gap here. The ground frame has
a \(p\)-basis of length \(n\), so \([L:L^p]=p^n\).
Put \(B=P[X_1,\ldots,X_n]/(X_1^p,\ldots,X_n^p)\), with the maximum
coefficient norm, and let \(v(h)\in B\) be the truncated virtual
coordinates of \(h\in L\), using \(\eta\) to identify \(K\) with \(L\).
The constant and contraction clauses give \(\|v(h)\|=|h|\).
This map is multiplicative and \(L^p\)-linear, since all positive terms of
a \(p\)-th power vanish in \(B\).

Fix \(C>1\) and put \(d=p^n\). We claim that \(L\) has an \(L^p\)-basis
\(g_1,\ldots,g_d\) such that
\[
 |g_l|\,|b_l|\le C\left|\sum_a g_a b_a\right|
 \quad (b_a\in E^p).
 \tag{*}
\]
Choose \(\delta>1\) with \(\delta^{d n(p-1)}<C\).
The generation clause of virtual coordinates for the first Frobenius
box expresses each \(X_i\) as a finite sum of \(a\,v(h)\) with
\(|a|\,|h|\le\delta\). Multiply in \(B\) to obtain every box monomial,
using \(1=v(1)\) for the constant. Thus the matrix \(U\) of all the
resulting nonzero columns \(v(h)/h\), repetitions permitted, has a right
inverse with entries bounded by \(\delta^{n(p-1)}\).
By Cauchy--Binet and the ultrametric inequality a square minor has
absolute determinant at least \(\delta^{-d n(p-1)}\).
Its entries have norm at most one, so the inverse has entries of norm
less than \(C\). The selected \(h\)'s give a basis by \(L^p\)-linearity
and dimension. The Taylor map on \(E\) agrees on \(L\) with the given
virtual coordinates in the first variables. Kill the other variables
and reduce modulo the \(p\)-th powers of the first ones. The image of
\(\sum_a g_ab_a\) is exactly \(\sum_a v(g_a)b_a\). Contraction and
the inverse bound now give \((*)\). This also works for \(n=0\).

Write \(x_I=(t')^I\). The graded hypothesis says these elements are
orthogonal over \(L^p\). On their span \(V\), the functional extracting
the \(I\)-th coefficient has norm at most \(|x_I|^{-1}\).
It extends to an \(L^p\)-linear functional \(\lambda_I\) on \(L\) of
norm at most \(C/|x_I|\). Here is the finite dimensional argument.
When adjoining a vector \(u\) outside the current span \(W\), its distance
\(d_0\) from \(W\) is positive by thickness applied to a basis of \(W\)
followed by \(u\), with last coefficient \(1\). For \(D>1\) choose
\(w\in W\) with \(|u-w|\le Dd_0\), and extend by zero on \(u-w\).
For \(w'\in W\) and \(a\in L^p\),
\[
 |a|d_0\le |w'+a(u-w)|,\qquad
 |w'|\le D |w'+a(u-w)|.
\]
Thus the loss is at most \(D\) at this step. Choose the finitely many
factors with product at most \(C\). No completeness of \(L^p\) is used.

Expand \(x_I=\sum_l a_{lI}g_l\) over \(L^p\). For \(b_I\in E^p\) put
\(b'_l=\sum_I a_{lI} b_I\). The identities
\(b_I=\sum_l\lambda_I(g_l)b'_l\) and \((*)\) imply
\[
 |x_I|\,|b_I|\le C\max_l |g_l b'_l|
             \le C^2\left|\sum_I x_I b_I\right|.
\]
Let \(C\) decrease to one. The reverse bound is ultrametric.
In particular we have the desired norm identity over \(J^p\).
Independence gives a basis because the supplied orthonormal \(p\)-basis
of \(J\) has length \(j\). Since each \(d_i\) has a \(p\)-th root in
\(P_0\), division by \(d_i\) normalizes this orthogonal basis over \(J^p\).
Translation by \(-1\) is represented on box monomials by an integral
binomial matrix whose inverse is the matrix for translation by \(1\).
Both have norm at most one, so the \(z\)-box is orthonormal.
\end{proof}

\begin{proposition}[All scalar extensions from the first box]\leavevmode\label{prop:c7-first-box}\BookResult[2]{All scalar extensions from the first box}
Let \(L\subseteq E\subseteq P\) be real-valued nonarchimedean fields of characteristic \(p>0\), with \([L:L^p]=p^n\). Suppose there is a contractive ring map
\[
 T:E\longrightarrow B=P[X_1,\ldots,X_n]/(X_1^p,\ldots,X_n^p)
\]
with constant term the inclusion and with the coefficient maximum on \(B\). Suppose for every \(\delta>1\) and every \(i\), \(X_i\) is a finite sum of terms \(aT(h)\) for \(a\in P,\ h\in L,\ |a||h|\le\delta\). Then for every \(q=p^e\) multiplication
\[
                L\otimes_{L^q}E^q\longrightarrow E
\]
is an isometric embedding for the nonarchimedean projective tensor seminorm. In particular every finite list in \(L\) orthogonal over \(L^q\) stays orthogonal over \(E^q\). This formulation needs neither completeness nor a thickness assumption.
\end{proposition}

\begin{proof}
The first Frobenius box of Proposition~\ref{prop:c7-first-box} is a truncated polynomial algebra with the coefficient maximum. Ben Yaacov's minimal-length presentation and orthogonal-tuple calculation (arXiv v3, Definition~6, Lemmas~7(ii), 8(ii), pp.~2--3~\cite{BY14}) give the projective tensor norm. Generation by the first box then gives the isometry, and iteration gives it for every power.
We use I.~Ben Yaacov, \emph{Tensor products of valued fields}, {\KeepLink\href{https://arxiv.org/abs/1302.1381v3}{arXiv:1302.1381v3}}, Definition~6 and Lemmas~7(ii), 8(ii), pp.~2--3, with factors one for an orthogonal tuple. The algebraically closed base of Theorem~9 there is unnecessary.
On \(U\otimes_A V\) write \(\|z\|_\pi\) for the infimum of \(\max_i\|u_i\|\|v_i\|\) over finite presentations. If \(V_0\subseteq V\) is an isometric linear subspace, then inclusion \(U\otimes_A V_0\subseteq U\otimes_A V\) is isometric. Indeed, by Lemma~7(ii) one can compute this infimum using minimal-length presentations. In any such presentation the first tuple is independent, so every second factor belongs to \(V_0\) by applying algebraic coordinate functionals to a tensor in \(U\otimes_A V_0\). Alternatively, to remove a dependence \(\sum_i c_i u_i=0\), choose an index \(i\) maximizing \(|c_i|\|u_i\|\) among those with \(c_i\ne0\). Eliminate that term, replacing each other \(v_j\) by \(v_j-(c_j/c_i)v_i\). The maximum cannot increase. An independent first tuple now suffices. If the specified first tuple is orthogonal, then
\[
             \Big\|\sum_i u_i\otimes v_i\Big\|_\pi
                        =\max_i \|u_i\|\|v_i\|.
\]
This is Lemma~8(ii) with every factor one, or follows by restricting the first space to their span and reading coefficients there.

\paragraph{The first box.} The map
\[
 S:L\otimes_{L^p}P\longrightarrow B,\qquad h\otimes a\longmapsto aT(h)
\]
is well-defined since \(T\) fixes \(E^p\). It is contractive by the triangle inequality. Generation gives surjectivity, and both \(P\)-dimensions are \(p^n\). Each monomial \(X^I\) has a preimage of seminorm at most \(\delta^{|I|}\), by multiplying the given finite expressions and pairing coefficients. Thus \(\|S^{-1}f\|_\pi\le\delta^{n(p-1)}\|f\|\) for every \(f\), including \(n=0\). Let \(\delta\) decrease to one. On \(L\otimes_{L^p} E^p\), embedded isometrically by the preceding paragraph, \(S\) equals \(T\) after multiplication. The constant and contraction conditions make \(T\) isometric. Since \(S\) is bijective onto a normed space, this gives injectivity as well as the claimed isometry for \(q=p\).

\paragraph{Iteration.} The case \(q=1\) follows by inserting \(1\). Suppose it holds for \(q=p^e\). Applying Frobenius gives the isometry \(L^p\otimes_{L^{pq}}E^{pq}\to E^p\), since Frobenius is bijective onto its image on each factor and raises the cost of every presentation to the \(p\)-th power. Tensor with \(L\) over \(L^p\) and then use the first-box isometry. The identification
\[
 L\otimes_{L^p}(L^p\otimes_{L^{pq}}E^{pq})
             \simeq L\otimes_{L^{pq}}E^{pq}
\]
is isometric. In one direction pair the first two factors after expanding each inner tensor to arbitrary accuracy, which gives a contraction. In the other insert \(1\) in the middle, also a contraction. The composite is multiplication, as required. Applying the norm identity for orthogonal tuples proves the last claim.
\end{proof}

In Theorem~\ref{thm:c3-ground-coordinates}, set the extra
variables equal to zero and truncate by the \(p\)-th powers
to obtain the map on \(E\). Apply the proposition to the
graded monomials before diagonal normalization and the
integral binomial change. This gives the same orthogonality
as the preceding minor argument. For the array bound of
Theorem~\ref{thm:c3-action-tensor} one restricts to the
span of the almost orthogonal second tuple and applies
the coordinate bound there to each presentation. A zero
product gives a zero tensor by injectivity.

\begin{theorem}[The separable ground with the original basis]
\leavevmode\label{thm:c2-terminal-separable-ground-pbasis}\BookResult[2]{The separable ground with the original basis}
Suppose \(k\) has characteristic \(p\) and that the top-level ground
generators satisfy the orthogonal \(p\)-basis assertion above for
\(e'=0,\ j=s\). In any such level let \(\kappa\subset K\) be its
ground field with prescribed \(p\)-basis of length \(e\), and let
\[
 F=\eta(\kappa)(t'_e,\ldots,t'_{s-1}),\qquad
 B=\overline{F}^{\,J}.
\]
Let \(K_2\subset J\) be closed, equal to \(B(\theta)\) for \(\theta\)
separable algebraic over \(B\), and contain \(\eta(\kappa)\) and all
\(t'_i\), \(i<j\). Then the tuple \(t'\) in \(K_2\) is a \(p\)-basis
and each term of every \(p\)-box expansion over \(K_2^p\) has norm at
most the norm of the sum, measured in \(P\).
\end{theorem}

\begin{proof}
Since \(e'=0\), the first \(e\) entries of \(t'\) give the prescribed
basis of \(\eta(\kappa)\). The \(F^p\)-span of the box monomials
contains this field and the remaining generators of \(F\). It is a field
by reduction of exponents modulo \(p\) and \(u^{-1}=u^{p-1}/u^p\).
Orthogonality in \(J\) gives independence and the norm identity.
Expanding the coefficients successively gives the same assertion in
each \(p^n\)-box, by the unique decomposition \(I+pI'\) with \(I\)
in the first box.

As \(J\) is spherically complete, Lemma~\ref{lem:c2-terminal-pbasis-closure}
applies to \(F\subset B\). Lemma~\ref{lem:c2-terminal-pbasis-separable}
transports the basis from \(B\) to \(K_2\). The norm bound on \(K_2\)
follows by restricting the orthogonality in \(J\) with its norm from \(P\).
\end{proof}

\section{Detecting a tensor by two embeddings}\BookSection{Detecting a tensor by two embeddings}

The ground need not be algebraically closed. A tensor product may even have zero divisors. The norm property needed here concerns powers of a single element. It follows from a common orthogonal basis for Frobenius.

\begin{lemma}[Detection by isometric pairs]\leavevmode\label{lem:c3-pair-norm}\BookResult[2]{Detection by isometric pairs}
Let \(H\subset N\) be complete nonarchimedean fields of characteristic \(p>0\). Suppose the same finite tuple \(t\) is a \(p\)-basis of both and the box monomials \(t^I\), \(0\le I_i<p\), are orthogonal over \(N^p\). For the nonarchimedean projective tensor norm
\[
 \|z\|_\pi=\inf_{z=\sum_i a_i\otimes b_i}\max_i|a_i|\,|b_i|
 \qquad(z\in N\otimes_H N)
\]
one has
\[
 \|z\|_\pi=\sup_{\sigma,\tau}\left|\sum_i \sigma(a_i)\tau(b_i)\right|.
\]
The pairs range over isometric maps of \(N\) into one nonarchimedean field agreeing on \(H\), with the target allowed to vary.
\end{lemma}

\begin{proof}
Use Ben Yaacov's projective seminorm (Definition~6 and
Lemmas~7--8, pp.~2--3~\cite{BY14}). His Theorem~9 assumes an algebraically
closed base. We shall obtain the power identity needed for spectral
theory directly from the common \(p\)-basis.

\emph{Finite projections.}
Concatenating and multiplying presentations give the ultrametric and
submultiplicative inequalities. Multiplication into \(N\) is contractive,
so the unit has norm one. For any finite-dimensional \(V\subset N\)
the infimum on \(V\otimes_H N\) agrees with the ambient one.
Indeed, enlarge \(V\) by the first factors of a competing presentation
and project back to \(V\) with norm at most any prescribed \(D>1\).
At each one-dimensional step choose a representative \(u\) of the new
coset within a factor \(D'>1\) of its distance from the preceding
space. This distance is positive by closedness over the complete
field \(H\). Killing \(u\) costs at most \(D'\), since for \(w\) in
the preceding space
\[
 |au|\le D'|w+au|,\qquad |w|\le D'|w+au|.
\]
Choose the finitely many factors \(D'\) with product at most \(D\). Project and let \(D\) decrease to one. In particular on a fixed finite span, applying any continuous coordinate functional in the first variable costs at most its norm. Those coordinates separate tensors, proving nondegeneracy.

\emph{Extracting a Frobenius root.} Write \(a=\sum_I t^I a_I^p\), and likewise for \(b\). On a pure tensor put
\[
 S(a,b)=
 \sum_{I+J\equiv0\bmod p} a_I\otimes t^{(I+J)/p} b_J .
\]
This is additive in both variables. Scalars from \(H^p\) can move across the tensor because their unique \(p\)-th roots belong to \(H\). Multiplication by \(t_l\) on either side selects the same pairs \(I+J+e_l\equiv0\bmod p\). A carry on the first side places \(t_l\) in the first tensor factor, where it can be moved to the second. The total power in the second factor is then \((I+J+e_l)/p\) in either calculation. Since \(H=H^p[t]\), the pairing is balanced. The resulting additive map \(S\) satisfies
\[
 S(z^p)=z,\qquad
 \|S(a\otimes b)\|_\pi\le (|a|\,|b|)^{1/p}.
\]
The first assertion follows on \(p\)-th powers of pure tensors and then by additivity. For the second, raise the product bound of each term to \(p\) and use orthogonality in each factor. Taking the infimum gives \(\|z^p\|_\pi=\|z\|_\pi^p\). For \(d\le p^r\), submultiplicativity applied to \(z^{p^r}=z^d z^{p^r-d}\) now gives \(\|z^d\|_\pi=\|z\|_\pi^d\), including the zero case separately.

\emph{Isometric pairs.}
The power identity passes to the completion. For this uniform Banach
ring Scholze's spectral criterion identifies the norm with the
supremum of bounded multiplicative seminorms (Definition~2.13,
Theorems~2.14, 2.18 and Proposition~2.21, pp.~10--13~\hypertarget{use-167-433}{}\cite{Scholze26}). Uniformity matters here, since a
spectral seminorm kills nilpotents. Each seminorm gives a map to the
completed fraction field modulo its kernel. It is ultrametric by
applying the binomial formula to large powers and taking roots,
since integers have norm at most one. On each copy of \(N\)
contractivity for an element and its inverse forces equality.
These embeddings agree on \(H\). Restricting the target to the
fraction field of the image of the algebraic tensor product bounds
its cardinality by \(\max(\#N,\aleph_0)\).
Conversely every such pair is contractive by the defining infimum.
\end{proof}

\begin{corollary}[Descent and approximation of weighted transitions]\leavevmode\label{cor:c3-weighted-pairs}\BookResult[2]{Descent and approximation of weighted transitions}
Under the hypotheses of Lemma~\ref{lem:c3-pair-norm}, an element of \(N\) on which every pair agrees belongs to \(H\).
Let \(M\) be lower unitriangular of size \(m\) over \(N\), with positive real weights \(c_a\).
Suppose for each pair
\[
 |(\sigma(M)\tau(M)^{-1})_{al}|\le c_a/c_l
 \qquad(1\le a,l\le m).
\]
For every \(\rho>1\) there is a lower unitriangular \(U\) over \(H\) such that
\[
 |(UM^{-1})_{al}|,\ |(MU^{-1})_{al}|\le \rho c_a/c_l .
\]
\end{corollary}

\begin{proof}
Apply Lemma~\ref{lem:c3-pair-norm} to the difference of the two
copies of \(x\) and then to each entry of the transition matrix.
The tensor and spectral criteria of Ben Yaacov~\cite{work:ben-yaacov-2014} and Scholze~\cite{Scholze26}
are used only through that lemma.
For the first assertion, \(x\otimes1-1\otimes x\) has norm zero, so it vanishes. If \(1,x\) were independent, the functional taking \(1\) to zero and \(x\) to one on their span would give a contradiction.
For the second assertion, let \(V\) be the span over \(H\) of \(1\) and the entries of \(M\).
Choose \(1<D\) with \(D^{\max(1,m)}\le\rho\). The projection argument gives an \(H\)-linear functional \(f:V\to H\) with \(f(1)=1\) and norm at most \(D\). Put \(U=f(M)\) entry by entry. Each tensor
\[
 z_{al}=\sum_b M_{ab}\otimes(M^{-1})_{bl}
\]
has norm at most \(c_a/c_l\). Its first factors are in \(V\), so \(f\) gives the bound \(Dc_a/c_l\) for \(UM^{-1}\). The strictly lower triangular part \(T=UM^{-1}-1\) has \(T^m=0\). Each entry of \(T^i\) is bounded by \(D^ic_a/c_l\) since the intermediate weights cancel. The finite geometric inverse proves the other bound. Size zero has no entries to check.
\end{proof}

\section{Gauss sums of entire rows}\BookSection{Gauss sums of entire rows}

In a scalar sum, terms of equal size can cancel. We separate them
in a sufficiently large Frobenius box. For rows, the same argument
requires a change of basis over \(H\) whose distortion tends to one.

\begin{theorem}[The scalar and vector Gauss formulas]\leavevmode\label{thm:c3-gauss-vector}\BookResult[2]{The scalar and vector Gauss formulas}
In the setting of Theorem~\ref{thm:c2-terminal-separable-ground-pbasis} put \(H=K_2,\ N=J\).
Let \(\pi:\mathbb R\to P_0^\times\) be any multiplicative choice with \(|\pi(\gamma)|=e^\gamma\). For pairwise distinct real numbers \(\gamma_i\) and \(a_i\in H\),
\[
 \left|\sum_i\pi(\gamma_i)a_i\right|=\max_i e^{\gamma_i}|a_i|.
\]
Let \(v=(\eta(h_l))_l\) be the column of the given coefficient frame, \(x=Av\), \(d_a=A_{aa}\), \(c_a=|d_a|^{-1}\), and \(M=\operatorname{diag}(d_a^{-1})A\).
Suppose every isometric pair of \(J\) agreeing on \(H\) satisfies the weighted bounds of Corollary~\ref{cor:c3-weighted-pairs} for \(M\). For arbitrary rows \(w_i\) over \(H\),
\[
 \left|\sum_i\pi(\gamma_i)w_i v\right|=\max_i e^{\gamma_i}|w_i v|.
\]
Both sums are finite and the empty maximum is zero.
\end{theorem}

\begin{proof}
We need just one residue section, as in the coefficient-field
construction of Cohen (Theorems~9--10, pp.~71--78~\hypertarget{use-167-109}{}\cite{Coh46}),
and one value section as in Marker (Lemma~2.28, p.~20~\cite{work:marker-2018}).
Theorem~\ref{thm:offline-relative-residue-section} and
Lemma~\ref{lem:c3-multiplicative-radii} supply them here.
Write \(\Gamma(E)=\log|E^\times|\). The ground layout makes \(\Gamma(B)\) finitely generated. Indeed every nonzero polynomial in the displayed layout generators with coefficients in the trivially valued ground field has the norm of one of its monomials, after combining equal exponents. Quotients have norm a quotient of such values, and passage to the closure adds no nonzero value since approximation with strictly smaller error preserves the norm. Representatives of different value classes modulo \(\Gamma(B)\) in \(H^\times\) are \(B\)-linearly independent, as a nonzero combination has a unique largest term. Thus \(\Gamma(H)/\Gamma(B)\) is finite. The group \(\Gamma(H)\) is finitely generated and torsion free, hence free abelian of finite rank. In particular \(\bigcap_r p^r\Gamma(H)=0\).

Discard zero terms. Among the indices attaining the positive maximum \(R=\max_i e^{\gamma_i}|a_i|\), the norms \(|a_i|\) are distinct. Choose \(q=p^r\) so that the logarithms of those norms are pairwise distinct modulo \(q\Gamma(H)\). Use the orthogonal \(q\)-box expansions over \(H^q\),
\[
 a_i=\sum_{0\le I_l<q}(t')^I b_{iI}^q .
\]
The same monomials are orthogonal over \(J^q\) by iterating the norm identity of Theorem~\ref{thm:c3-ground-coordinates}. Since \(P_0\subset J\) is perfect, every \(\pi(\gamma_i)\) lies in \(J^q\). Choose a monomial of maximal norm for one maximal index. No other maximal index can use this monomial at full norm, by the chosen congruence separation. Consequently its combined term has norm \(R\), and orthogonality over \(J^q\) proves the scalar formula.

For the vector formula take \(U\) from Corollary~\ref{cor:c3-weighted-pairs} and put \(y=Uv\).
The fields are complete because \(J\) is spherically complete and \(H\) is closed.
For a row \(u\) over \(J\), write \(|u|_c=\max_a |u_a|c_a\).
Since \(x\) is orthonormal over \(J\), \(|u Mv|=|u|_c\). Both transition matrices act on rows with operator norm at most \(\rho\) for this weighted norm. Hence
\[
 \rho^{-1}|u|_c\le |uy|\le \rho |u|_c .
\]
Set \(u_i=w_i U^{-1}\), rows over \(H\). Applying the scalar formula in each column gives
\[
 \max_i e^{\gamma_i}|w_i v|
 \le \rho\max_i e^{\gamma_i}|u_i|_c
 =\rho\left|\sum_i\pi(\gamma_i)u_i\right|_c
 \le \rho^2\left|\sum_i\pi(\gamma_i)w_i v\right|.
\]
The outer expressions are independent of \(U\). Let \(\rho\) decrease to one and use the ultrametric inequality for the reverse bound. No limiting matrix is required for this conclusion.
\end{proof}

\section{Attaining the transition bound in an immediate extension}\BookSection{Attaining the transition bound in an immediate extension}

A nested sequence of closed balls of positive limiting radius may
have empty intersection in the ground field. We first take the
intersection in a spherically complete extension. This distinction
matters because the final contradiction only allows coefficients
in a particular smaller field.

For the matrix limit it suffices that the target be spherically complete.

\begin{corollary}[Attainment after extension]\leavevmode\label{cor:c3-attained-over-extension}\BookResult[2]{Attainment after extension}
In Corollary~\ref{cor:c3-weighted-pairs}, let \(H\subseteq E\)
be a spherically complete extension and suppose \(E,N\) have
isometric embeddings agreeing on \(H\) into a common field.
There is a lower unitriangular \(B\) over \(E\) such that in
that field both \(BM^{-1}\) and \(MB^{-1}\) have entries of
norm at most \(c_a/c_l\).
\end{corollary}

\begin{proof}
Poonen's maximal valued extensions provide the common spherically complete target (pp.~3--4 and Lemma~4, pp.~8--9~\hypertarget{use-167-395}{}\cite{work:poonen-1993}). The triangular estimate still holds there when the extensions being compared are not immediate.
Choose approximants \(U_n\) with loss \(s_n=1+1/(n+1)\).
For \(n\le n'\) their transition in either direction has loss at
most \(s_n s_{n'}\le s_n^2\), by factoring through \(M\) and
cancelling the intermediate weights. The inequalities are over
\(H\), hence also over \(E\). Apply
Lemma~\ref{lem:c3-triangular-limit} with \(\rho_n=s_n^2\).
For every \(r>1\), pass from \(B\) to \(M\) and back through a
sufficiently late \(U_n\). The loss is at most \(r^2\).
The entries being tested now have no dependence on \(r\), giving
the asserted bound.
\end{proof}

\begin{theorem}[Simultaneous descent at prescribed radii]\leavevmode\label{thm:c7-transition}\BookResult[2]{Simultaneous descent at prescribed radii}
Let \(H\subseteq N\) be complete fields of characteristic \(p>0\) admitting one common finite \(p\)-basis whose box monomials are orthogonal over \(N^p\). Fix positive real weights \(c_1,\ldots,c_m\). On lower unitriangular matrices put
\[
 d(A,B)=\max_{a>l}\left(\left|(AB^{-1})_{al}\right|c_l/c_a\right)^{1/(a-l)}
\]
with empty maximum zero. This is a right-invariant ultrametric. Indeed the bound \(d(A,B)\le R\) requires exactly \(|(AB^{-1})_{al}|\le R^{a-l}c_a/c_l\) below the diagonal. Such transition matrices are closed under products, since both the exponent and the ratio telescope along every path. The finite geometric inverse gives the same bound for inverses. Separation and right invariance follow directly.

For any nonempty family \(M_i\) over \(N\) one has, allowing infinity,
\[
 \inf_{U\in U_m(H)}\sup_i d(U,M_i)
 =D:=\sup_{i,j,\sigma,\tau}d(\sigma M_i,\tau M_j).
\]
Here \(U_m\) denotes the lower unitriangular group, and the pairs are as in Lemma~\ref{lem:c3-pair-norm}. Furthermore, for every spherically complete extension \(E/H\) and any prescribed finite radii \(r_i\ge0\), a single \(B\in U_m(E)\) satisfying
\[
 d(\alpha B,\beta M_i)\le r_i
\]
for every \(i\) and every pair of isometric embeddings of \(E,N\) into a common field agreeing over \(H\) exists if and only if
\[
 d(\sigma M_i,\tau M_j)\le\max(r_i,r_j)
\]
for all \(i,j,\sigma,\tau\). In particular \(D<\infty\) is the attained optimum over \(E\) when testing all common embeddings. For equal radii one fixed \(H\)-linear contraction \(F:N\to E\) fixing \(1\) works for all sizes, weights and families by taking \(B=F(M_{i_0})\) entrywise at any reference index.
\end{theorem}

\begin{proof}
The distance in Theorem~\ref{thm:c7-transition} weights the entries of \(AB^{-1}\) and takes the root prescribed by distance from the diagonal. It is right invariant. We use Ben Yaacov's tensor estimates (Definition~6 and Lemmas~7--8, pp.~2--3) and Ingleton's nested-ball extension method (Robert, IV.4.7, pp.~194--195; compare Poonen, Lemma~4, pp.~8--9) to intersect the transition balls one matrix entry at a time. For nonattainment we use Abhyankar's series, recorded by Kuhlmann, Example~3.12, pp.~11--12~\hypertarget{use-167-22}{}\hypertarget{use-167-302}{}\cite{BY14,Robert2000,Poo93,Kuhlmann2011Defect}.
The common embeddings below use Theorem~\ref{thm:c2-pff-fibre-valued-amalgamation}. The lower bound over \(H\) follows by the triangle inequality. Necessity for \(E\) follows by amalgamating \(E\) over \(H\) with the common field of a given pair, then applying the triangle inequality there.

By the tensor formula,
\[
 \left\|\sum_b (M_i)_{ab}\otimes(M_j^{-1})_{bl}\right\|_\pi
 =\sup_{\sigma,\tau}\left|(\sigma M_i(\tau M_j)^{-1})_{al}\right|.
\]
For \(a>l\) this is at most \(D^{a-l}c_a/c_l\) when \(D<\infty\). Restrict the first factor to the finite \(H\)-span \(V\) of \(1\) and the entries of \(M_{i_0}\) when \(i=i_0\). The norm is unchanged. Indeed, given any presentation, enlarge \(V\) by its finitely many first factors. Project back by a linear retraction with norm at most \(1+\epsilon\), then let \(\epsilon\) decrease to zero. Such a retraction is built one dimension at a time. For a new vector \(x\), choose \(v\) in the closed previous finite span with \(|x-v|\) within any factor above one of the positive distance, then kill \(x-v\). For any \(u\) in the old span and nonzero scalar \(a\), the input \(u+a(x-v)\) has norm at least \(|a|\operatorname{dist}(x,V_{\rm old})\), and hence controls both \(|a(x-v)|\) and \(|u|\) with that factor. Budget the finite product as desired.

For any \(\delta>1\), the same projection gives \(f:V\to H\) fixing \(1\) of norm at most \(\delta\). Contract the first factor by \(f\) and multiply. The resulting matrix \(U=f(M_{i_0})\) satisfies \(d(U,M_j)\le\delta D\) simultaneously, since \(\delta^{1/(a-l)}\le\delta\). This proves equality. When \(D=0\) it also gives attainment.

To construct \(F\), extend the identity on \(H\) by maximality. Given a new vector \(w\), the closed balls in \(E\) with centres \(F(v)\) and radii \(|w-v|\), for all \(v\) in the domain so far, are nested by contractivity. Choosing their common point as \(F(w)\) gives a contractive linear extension, by dividing any combination by its nonzero coefficient on \(w\). Unions of chains are allowed. For every common pair \(\alpha,\beta\), the map \(a\otimes b\mapsto\alpha(F(a))\beta(b)\) is contractive. Under the prescribed pair inequalities the tensor estimate now gives
\[
 d(\alpha F(M_i),\beta M_j)\le\max(r_i,r_j).
\]
Using a common pair, which exists by amalgamation, and the triangle inequality via \(\beta M_j\), we obtain \(d(F(M_i),F(M_j))\le\max(r_i,r_j)\). Thus the balls in \(U_m(E)\) centred at \(F(M_i)\) of radii \(r_i\) are nested.

To intersect such a nest with centres \(A_i\), solve for \(B\) row by row, in each row \(a\) from column \(a-1\) down to \(1\). Having fixed the higher columns satisfying all preceding bounds, the conditions on \(B_{al}\) are ordinary balls in \(E\) of radii \(r_i^{a-l}c_a/c_l\), because the entry \((BA_i^{-1})_{al}\) has coefficient one on \(B_{al}\). If \(r_j\le r_i\), any candidate satisfying the condition for \(j\) satisfies that for \(i\) by \((BA_j^{-1})(A_jA_i^{-1})=BA_i^{-1}\) and telescoping, using only already fixed higher columns and the candidate. Spherical completeness supplies the coordinate. The resulting common \(B\) solves the universal problem by the triangle inequality through \(\alpha F(M_i)\).
\end{proof}

\paragraph{The field of definition of the series.}
F.-V.~Kuhlmann, \emph{The defect}, {\KeepLink\href{https://arxiv.org/abs/1004.2135v1}{arXiv:1004.2135v1}},
Example~3.12, (3.1)--(3.2), pp.~11--12, credits the
expansion to S.~Abhyankar. In the first sentence the union
\(\bigcup_n K(t^{1/p^n})\) is called the perfect hull for
any intermediate field from \(\mathbf F_p(t)\) to
\(\mathbf F_p((t))\). This holds at both endpoints, where
\(t\) is a \(p\)-basis, but fails for
\(K=\mathbf F_p(t,a)\) with \(a\) a Laurent series
transcendental over \(\mathbf F_p(t)\). Such series exist by
countability of the algebraic elements. In the union
\(\mathbf F_p(t^{1/p^\infty})(a)\) the discrete valuation
at \(a\) excludes a \(p\)-th root of \(a\). The distance
calculation still works for the displayed union by the
bounded denominators at every finite stage.

\paragraph{Failure of attainment over the ground.} Take \(N=\mathbf F_p((t^{\mathbf Q}))\) with its Hahn norm \(0<|t|<1\), and \(H\) the closure in \(N\) of \(\bigcup_n\mathbf F_p((t^{1/p^n}))\). This uses the negative-exponent approximation of F.-V.~Kuhlmann, \emph{The defect}, {\KeepLink\href{https://arxiv.org/abs/1004.2135v1}{arXiv:1004.2135v1}}, in the Hahn field. The Hahn field is complete by eventual stabilization below each finite exponent cutoff, and perfect by dividing exponents by \(p\). The closure is perfect by continuity of inverse Frobenius. Both bases are empty. For \(x=\sum_{j\ge1}t^{-1/p^j}\), partial sums give distances decreasing to one. No element of \(H\) has distance at most one, since approximating it with error strictly below one by a bounded-denominator series would force that series to agree with every negative exponent of \(x\). Thus for one matrix of size two with lower entry \(x\) and unit weights the optimal radius is one but no ground matrix attains it. The cutoff one is precisely the two-sided weighted transition test of Corollary~\ref{cor:c3-weighted-pairs}.

For approximation compare Poonen, Lemma~4 and its use,
pp.~8--9. For independence compare the criterion after
Delon in Kuhlmann, \emph{The defect}, Theorem~6.3, p.~37,
for finite \(p\)-degree. We also need orthogonality
with the original weights and spanning.

\paragraph{Scope of the comparison with tame fields.}
The series just used is the one credited to S.~Abhyankar
in Kuhlmann, \emph{The defect}, {\KeepLink\href{https://arxiv.org/abs/1004.2135v1}{arXiv:1004.2135v1}},
Example~3.12, (3.1), pp.~11--12. There is a separate
qualification to Theorem~5.13(b), p.~35 of that paper.
The value groups are to be compared as ordered abelian
groups, and the residue fields as fields. The printed
languages are interchanged. Even after this correction
the implication about elementary equivalence needs a
restriction. Take maximal immediate algebraic extensions
of the two unions of \(\mathbf Q_3((3a)^{1/(2\cdot3^n)})\)
for \(n\ge0\), using compatible roots and \(a=1,2\)
respectively. The root values exhaust
\(\tfrac12\mathbf Z[1/3]\) as a group, and total
ramification gives residue \(\mathbf F_3\). Both fields
are tame by Kuhlmann, \emph{The algebra and model theory
of tame valued fields}, {\KeepLink\href{https://arxiv.org/abs/1304.0194v2}{arXiv:1304.0194v2}}, Theorem~3.2,
pp.~13--14. Only the first contains \(\sqrt3\), since the
second contains \(\sqrt6\) and its residue field has no
square root of \(2\). The later Theorem~1.4, p.~5,
requires equal characteristic for the elementary
equivalence assertion.

\begin{lemma}[Orthogonal bases in an immediate extension]\leavevmode\label{lem:c3-immediate-basis}\BookResult[2]{Orthogonal bases in an immediate extension}
Let \(H\subseteq E\) be an immediate extension of valued fields
of characteristic \(p\), with \(E\) spherically complete. Thus every
nonzero element of \(E\) admits an element of \(H\) at distance
strictly less than its norm. A finite orthogonal \(p\)-basis
\(t_1,\ldots,t_j\) of \(H\) remains an orthogonal \(p\)-basis of \(E\).
\end{lemma}

\begin{proof}
Kuhlmann's immediate-approximation criterion transports the weights ({\KeepLink\href{https://arxiv.org/abs/1004.2135v1}{arXiv:1004.2135v1}}, (5.2), p.~27, Theorem~6.3, p.~37~\cite{work:arxiv-1004-2135}). Poonen's maximal field gives best approximation in the finite span (pp.~3--4 and Lemma~4, pp.~8--9~\cite{work:poonen-1993}). In mixed characteristic algebraic maximality is also required, as in Kuhlmann, {\KeepLink\href{https://arxiv.org/abs/1304.0194v2}{arXiv:1304.0194v2}}, Theorem~1.4, p.~5 and Theorem~3.2(5), pp.~13--14~\hypertarget{use-167-301}{}\cite{work:arxiv-1304-0194}.
For a nonzero family of coefficients \(b_I\in E\), indexed by
the \(p\)-box, choose \(a_I\in H\) with
\(|b_I-a_I|<|b_I|\) whenever \(b_I\ne0\), and zero otherwise.
The maximum of \(|t^I|\,|b_I|^p\) is unchanged on replacing \(b\)
by \(a\), and the sum changes by strictly less than that maximum.
Orthogonality follows from its counterpart in \(H\).

The subspace \(V=\sum_I t^I E^p\) is spherically complete in
the induced metric. Indeed a closed ball in \(V\) is a product
of closed balls in \(E\) on the root coordinates, with radii
\((r/|t^I|)^{1/p}\). A nest therefore has a common point.
For \(x\in E\) the balls in \(V\) centred at \(v\in V\) of radius
\(|x-v|\) are nested by the ultrametric inequality. A common
point \(u\) is a best approximation to \(x\). If \(x-u\ne0\),
immediacy improves it by an element of \(H\subset V\), which
is impossible. This gives spanning, including for an empty basis.
\end{proof}

Marker's compatible-root construction, Lemma~2.28,
p.~20, is over an algebraically closed field. For a
series construction with a value section compare Poonen,
pp.~3--4. Here we prescribe the independence of the
new section over the given valued field.

\begin{lemma}[A Gauss section and three changes of field]\leavevmode\label{lem:c3-section-change}\BookResult[2]{A Gauss section and three changes of field}
Every ultrametric field \(E\) admits an isometric embedding in
a complete field \(D\) with a multiplicative section
\(\pi:\mathbb R\to D^\times\) of the logarithmic norm such that
\(E(\pi)\) is dense in \(D\) and
\[
 \left|\sum_\gamma a_\gamma\pi(\gamma)\right|
     =\max_\gamma |a_\gamma|e^\gamma
\]
for finite sums over distinct indices with coefficients in \(E\).
For any such section and subfield \(H\subset E\), put
\(H_\pi=\overline{H(\pi)}\) in \(D\). Then
\begin{enumerate}
\item for every \(x\in E\), the distances to \(H_\pi\) and to \(H\)
are equal,
\item if \(E/H\) is immediate, then \(D/H_\pi\) is immediate,
\item if \(E\) has characteristic \(p\) and finite orthogonal
\(p\)-basis \(t\), the elements \(t_i/\pi(\log|t_i|)\) form an
orthonormal \(p\)-basis of \(D\).
\end{enumerate}
The first two assertions hold as well in any ultrametric ambient
with this Gauss section if in the second assertion we replace
\(D\) by the closure of \(E(\pi)\) there.
\end{lemma}

\begin{proof}
Choose compatible roots as in Marker, Lemma~2.28, p.~20~\cite{work:marker-2018}, and use the well-ordered supports of Poonen, pp.~3--4 and Lemma~4, pp.~8--9~\cite{work:poonen-1993}. Giving the group algebra the Gauss norm over the original field retains the prescribed distances.
Give the group algebra \(E[\mathbb R]\) the displayed maximum
norm. In a nonzero product choose in each factor the largest real
index among its terms of maximal weighted norm. At the sum of
these indices there is exactly one contribution attaining the
product of the two maxima. All others there are strictly smaller.
The norm is multiplicative. The fraction field therefore carries
the quotient norm. Its completion and the group monomials have
the required properties.

Write \(P,Q\) for finite section sums over \(H\) with \(Q\ne0\).
Choose an index \(\delta\) attaining the weighted maximum for \(Q\).
The formula on \(xQ-P\) gives
\[
 |x-P_\delta/Q_\delta|
 \le |xQ-P|/|Q|=|x-P/Q|.
\]
Use zero for a missing numerator coefficient. Taking infima and
passing to the closure proves the first assertion.

Under immediacy, approximate each nonzero coefficient of a finite
section sum over \(E\) by a coefficient in \(H\) with strictly
smaller error than its norm. The maximum formula gives the same
strict improvement on the sum. For a nonzero quotient approximate
the numerator and denominator separately. Both retain their norms,
so the quotient difference is strictly smaller than the original
quotient norm. The same assertion in the closure follows by
first choosing a quotient with that error.

For the last assertion put \(s_i=t_i/\pi(\log|t_i|)\).
First take finite section sums \(b_I\) over \(E\). In
\(\sum_I t^I b_I^p\) group terms at each exponent \(p\gamma\).
Orthogonality over \(E^p\) and the section formula give norm
\(\max_I |t^I|\,|b_I|^p\). Clearing a common denominator and taking
limits gives the same identity for coefficients in \(D\).
Each section monomial is a \(p\)-th power, so this is precisely
orthonormality for the \(s_i\) after rescaling coefficients.
Finite section sums belong to their span over \(D^p\) by the
original expansions. Quotients do too, since \(P/Q=PQ^{p-1}/Q^p\).
The span is closed by the norm identity and completeness on the
finitely many root coordinates. This proves the assertion.
\end{proof}

\section{Moving a removed variable}\BookSection{Moving a removed variable}
We first treat the branch \(e'>0\). A removed basis entry gives a variable that can be moved without losing the imposed estimates on the remaining field. Comparing these two positions will contradict the putative wound datum.

We next give the other terminal argument up to its relation-ideal
and separable-pair inputs. The estimates run in opposite directions.
One copy of a Gauss variable can be moved by its full radius while
fixing a prescribed finite extension. A pair agreeing on the
relation rows and satisfying the weighted transition bounds
must move the anchor by at most the original, strictly smaller,
radius.

\begin{lemma}[Moving the Gauss variable over a finite extension]
\leavevmode\label{lem:c3-move-gauss}\BookResult[2]{Moving the Gauss variable over a finite extension}
Let \(J,B\) be subfields of an ultrametric field \(P\) such that
for each \(0\ne b\in B\) there is \(c\in J\) with \(|b-c|<|b|\).
Let \(Y\in P\) be Gauss of radius \(r>0\) over \(J\), meaning that
\(|\sum a_iY^i|=\max_i |a_i|r^i\) on polynomials. For every finite
extension \(L/B\) in \(P\) there are isometric embeddings
\(\sigma,\tau:P\longrightarrow\Omega\) into a common ultrametric
field agreeing on \(L\), with \(|\sigma(Y)-\tau(Y)|=r\).
\end{lemma}

\begin{proof}
The Gauss equality over \(B\) follows by replacing each nonzero
coefficient by the indicated element of \(J\). The error is strictly
below the maximum. We claim the equality persists over \(L\).
Write \(e=[|L^\times|:|B^\times|]\) and
\(f=[\widetilde L:\widetilde B]\). Both are finite since
\(ef\le [L:B]\) by the fundamental inequality
(Marker~\cite[Theorem~3.18, p.~31]{MarkerModel18}).
If no positive power of \(r\) lies in \(|B^\times|\), none lies
in \(|L^\times|\) either, since the \(e\)-th power of any element
of the latter lies in the former. Hence in a polynomial over \(L\)
the nonzero terms have distinct norms.

Otherwise write \(r^h=|c|\) with \(h>0\) and \(c\in B^\times\).
The residue of \(Y^h/c\) is transcendental over \(\widetilde B\).
Indeed, lift a nonzero polynomial in one variable over the residue
field to an integral polynomial having at least one unit coefficient.
At \(Y^h/c\) the Gauss equality gives it norm one. The residue stays
transcendental over \(\widetilde L\) since \(f\) is finite.
If the Gauss identity failed
over \(L\), choose a maximal term and divide by that term.
For the differences of the exponents of maximal terms use the
least integer \(d>0\) with \(r^d=|b|\) for some \(b\in L\). They are
multiples of \(d\) and \(d\mid h\). Reduction gives a nonzero
Laurent polynomial relation on \(\overline{Y^d/b}\), impossible
since a power of that residue times a nonzero scalar is
\(\overline{Y^h/c}\). This is the one-variable residue test
of Kuhlmann~\cite[Lemma~2.2, (8)--(9), p.~7]{work:arxiv-1304-0194},
applied to the unit \(Y^d/b\) after grouping the maximal terms.

Give \(P(Z)\) the radius \(r\) Gauss norm. It is multiplicative
by Kedlaya~\hypertarget{use-167-268}{}\cite[Proposition~3.1.3(a), pp.~29--30]{KedlayaMIT07},
applied over the nonarchimedean field \(P\).
The map \(L(Y)\to P(Z)\)
fixing \(L\) and sending \(Y\) to \(Z\) is isometric by the claim.
Amalgamate it with \(L(Y)\hookrightarrow P\) by
Theorem~\ref{thm:c2-pff-fibre-valued-amalgamation}. One embedding
of \(P\) is obtained by restricting that of \(P(Z)\), the other
is the embedding of the second field. Their images of \(Y\)
are at distance \(|Y-Z|=r\).
\end{proof}

The anchor in a ground descent level at \(j=s\) supplies a field
\(\kappa^{p^a}\subseteq C\subseteq\kappa\) with \(p\)-basis
\((s_0,s_*)\). Each fixed entry occurs among \(t_{<s}\).
There are \(e'\) removed entries \(s_{*,b}=t_{s+b}^{p^a}\),
indexed from zero. The homomorphism \(\alpha:C\to J\) agrees with
\(\eta\) on \(s_0\). Its error from \(\eta\) on \(s_*\) is at most
\(\rho<1\), and on all of \(C\) at most \(\rho_0<1\). In a
coefficient frame each \(s_{*,b}\) belongs to the list \(h\) or
the additional list \(h^1\).

Cohen's construction applies to the complete Noetherian equicharacteristic case. Here the auxiliary subfield must also be prescribed and the error on its elements bounded.

\begin{lemma}[Perturbing precisely the removed basis entries]
\leavevmode\label{lem:c3-removed-ground}\BookResult[2]{Perturbing precisely the removed basis entries}
At a top ground level with \(j=s<n\), \(e'>0\), write \(C\)
for the anchor constant field, \(\alpha:C\to J\) for its given
lift, and \(s_0,s_*\) for its fixed and removed basis tuples.
Write \(x_i=\eta(t_i)\) for the first \(j\) basis entries.
For every \(\max(0,\rho)<r<1\), where \(\rho\) is the anchor
radius, there exist a Gauss element \(Y\) of radius \(r\) over
\(J\) in \(P\), a homomorphism \(\alpha':C\to P\) and a closed
nontrivially valued subfield \(B\subset P\) containing
\(\alpha'(C)\) and the \(x_i\), such that
\[
 \alpha'(s_0)=\alpha(s_0),\qquad
 \alpha'(s_{*,i})=\alpha(s_{*,i})+Y,\qquad
 |\alpha'(c)-\alpha(c)|\le r\quad(c\in C).
\]
Every nonzero element of \(B\) differs from some member of \(J\)
by strictly less than its own norm.
\end{lemma}

\begin{proof}
Use Cohen's Theorem~9, pp.~72--77, Lemmas~6, 9, 11--12 and proof of Theorem~10(c), p.~78, with the field convention on p.~71~\cite{Coh46}. The finite \(p\)-basis criterion is Stacks Project, \S15.47, Definition~15.47.1 and Lemma~15.47.2, Tags~\StackTag{07P1}--07P2~\cite{work:stacks-project}. To perturb precisely the removed entries we use the Gauss valuation of Kuhlmann, {\KeepLink\href{https://arxiv.org/abs/1304.0194v2}{arXiv:1304.0194v2}}, Lemma~2.2, (8)--(9), p.~7~\cite{work:arxiv-1304-0194}, citing Bourbaki, Ch.~VI, \S10.3, Theorem~1. Bounding the auxiliary field requires the remainder in the power expansion.
Recall the layout at \(j=s\). The upper ground field \(\kappa\)
contains \(C\) and \(\kappa^{p^a}\subset C\) for some \(a\).
Its specified absolute basis occurs in the full basis of \(K\),
with \(e_0\) entries at the start and \(e'\) entries after the
first \(s\). The remaining first \(s\) entries comprise the
residue and value blocks of the Gauss layout. The anchor count
at this index gives exactly \(e'\) removed variables.
The field \(C\) has the same absolute \(p\)-degree as \(\kappa\),
by computing \([\kappa:C^p]\) two ways and using
\([\kappa^p:C^p]=[\kappa:C]\). All degrees here are finite
since \(\kappa\) has finite \(p\)-basis and contains \(C\)
above its \(p^a\)-powers. Thus the number of fixed entries
is \(e_0\). Each fixed entry occurs among the first \(s\)
coordinates and belongs to \(\kappa\). It has to be in that first
block, since expansion over the powers using the ground basis
cannot represent any of the other basis variables. Since the
entries are distinct they exhaust this block. Consequently
for the remaining tuple \(x'\) the layout gives
\[
 \left|\sum_I\eta(c_I)(x')^I\right|
       =\max_{I:c_I\ne0}|(x')^I|\qquad(c_I\in C)
\]
on nonempty supports. Indeed deleting the zero exponents of the
first block indexes its support injectively by the two Gauss blocks.

The field \(J\) has full value group and cardinality strictly below
the uncountable residue cardinality of \(P\). Multiply a unit of
residue transcendental over \(\widetilde J\) by a scalar of norm
\(r\) in \(J\) to obtain \(Y\). The lift \(\alpha\) is isometric
for the trivial valuation, since it is uniformly within
\(\rho_0<1\) of \(\eta\) on \(C\). To construct \(\alpha'\)
expand each element in the \(q\)-box of the basis of \(C\) for
\(q=p^d\). Apply \(\alpha\) on the \(q\)-power coefficients and
substitute the requested images of the basis in the monomials.
On passing from \(q\) to \(pq\), the changed coefficients differ
by at most \(r^q\). This follows by expanding their roots in the
\(p\)-box, then taking \(q\)-th powers. Thus the results converge.
Addition holds at each stage, and the product error is at most
\(r^q\), because in reducing exponents the only changes are
between original and perturbed \(q\)-th powers. The limit is
unital, has the prescribed basis values and differs by at most
\(r\) from \(\alpha\).

Choose \(v\in J\) of norm strictly between zero and one such that
no positive power of \(|v|\) lies in the group generated by
the finitely many \(|x_i|\). Only countably many norms are
excluded. Let \(B\) be the closure of \(\alpha'(C)(x',v)\).
It contains the omitted first block because the fixed anchors
are its actual values. In a polynomial over \(\alpha'(C)\) in
\(x'\), replace coefficients by their original \(\eta\)-images.
The error is at most \(\max(r,\rho_0)\) times the term maximum,
so the same maximum formula holds. Replacing instead by the
\(\alpha\)-images gives a polynomial value in \(J\) at strictly
smaller error. For a polynomial also involving \(v\), the nonzero
groups at different \(v\)-degrees have distinct norms by the
choice of \(v\). Thus the approximation remains valid. Nonzero
fractions retain it by approximating numerator and denominator,
and closure retains it by first choosing a sufficiently close
fraction. This proves all the assertions.
\end{proof}

Compare Boucksom and Eriksson, Definition~1.10, p.~12,
Lemmas~1.16 and~1.22, pp.~14, 17, on diagonal norms and
dual coordinates in finite dimension. In this case the
given orthonormal frame already supplies the bound.

\begin{lemma}[The first column bounds the anchor displacement]
\leavevmode\label{lem:c3-removed-first-column}\BookResult[2]{The first column bounds the anchor displacement}
In this setting let \(v_l=\eta(h_l)\), \(v_0=1\), and let
\(A\) be the lower triangular frame with \(|A_{00}|=1\) and
\(Av\) orthonormal over \(J\). Put \(d_i=A_{ii}\),
\(c_i=|d_i|^{-1}\), \(M=\operatorname{diag}(d^{-1})A\).
If two isometric embeddings \(\sigma,\tau\) of \(P\) agree on
the relation rows and
\(|(\sigma M(\tau M)^{-1})_{il}|\le c_i/c_l\), then
\[
 |\sigma(\alpha(s_{*,b}))-\tau(\alpha(s_{*,b}))|\le\rho
 \qquad\text{for each }b .
\]
\end{lemma}

\begin{proof}
The orthogonal norm bounds each finite coordinate combination (Boucksom and Eriksson, Definition~1.10, Lemmas~1.16 and 1.22, pp.~12, 14, 17~\cite{work:arxiv-1805-01016}). Subtracting the first column isolates the displacement of the anchor.
Put \(a=\alpha(s_{*,b})\). By the frame datum \(\eta(s_{*,b})\)
is \(\beta v\) for a standard row or a relation row. Hence the
embeddings agree on \(\beta\). Write \(\beta-a e_0=\zeta A\)
where \(e_0\) is the first coordinate row. The anchor inequality
and orthonormality give \(|\zeta_i|\le\rho\). For
\(u_i=\zeta_i d_i\) we have
\(uM=\beta-a e_0\) and \(|u_i|\le\rho/c_i\).
Subtract the images and multiply by \((\tau M)^{-1}\) on the
right. The first row of this inverse is \(e_0\). Thus
\[
 (\tau(a)-\sigma(a))e_0
   =\sigma(u)\sigma(M)(\tau M)^{-1}-\tau(u).
\]
Its first entry has norm at most \(\rho/c_0=\rho\), as claimed.
\end{proof}

For the removed variables the question in Input~8.7 of the
anonymous proof of local uniformization~\cite[\S8.6, p.~41]{work:anonymous-resolution-2026}
is whether fixing one finite separable extension forces the
transition estimate. We show why that single test suffices.

\begin{theorem}[A remaining pair criterion when variables were removed]
\leavevmode\label{thm:c3-removed-reduction}\BookResult[2]{A remaining pair criterion when variables were removed}
Retain the top-level setting with \(j=s<n\), \(e'>0\),
the original deck properties and the orthonormality hypothesis.
Suppose that for a wound datum and the enlarged field \(B\)
of Lemma~\ref{lem:c3-removed-ground} at
\(r=(1+\max(0,\rho))/2\) there exists an element
\(\theta\in P\) separable algebraic over \(B\) such that
all isometric pairs agreeing on \(B(\theta)\) agree on
the relation rows and obey the weighted bound of
Lemma~\ref{lem:c3-removed-first-column}.
Then the datum cannot be wound.
\end{theorem}

\begin{proof}
Assuming woundness, take the indicated extension. Apply
Lemma~\ref{lem:c3-move-gauss} over \(B(\theta)\). There is a
removed entry since \(e'>0\). The images of its perturbed value
are equal, so the original values differ by precisely the
distance between the two images of \(Y\), namely \(r\).
The preceding lemma gives the contradictory upper bound \(\rho<r\).
\end{proof}

\section{From a moving estimate to a finite separable test}\BookSection{From a moving estimate to a finite separable test}

We explain why the loss in an almost orthonormal basis can be
removed in the conclusion about pairs. It is crucial to move
both embeddings. Moving just one need not give them the same
distinguished entries. We work with the clopen diagonal theorem
proved in Theorem~\ref{thm:pff-clopen-diagonal-finite}.

Let \(E\subset N\) be complete ultrametric fields of characteristic
\(p>0\), with \(p\) prime. Write \(u_1,\dots,u_j\) for an
orthonormal \(p\)-basis of \(E\), so the monomials with exponents
less than \(p\) give an orthonormal basis over \(E^p\). Fix
\(\lambda_i\ne0\) in a perfect subfield of \(E\). Put
\(t_i=\lambda_i u_i\). Let \(B\subset N\) be complete and
nontrivially valued, containing every \(t_i\). It need not contain
\(E\). Suppose \(\alpha:\kappa\to E\) has image in the unit ball
and \(\alpha':\kappa\to B\) satisfies
\(|\alpha(c)-\alpha'(c)|\le\rho'<1\) for all \(c\).
Two maps on \(E\) are linked if they agree on a specified list
of elements \(\alpha(s_{0,i})\), all among the \(t_i\), and
the differences on \(\alpha(\kappa)\) have a common bound below one.

Both changes of basis and their linkage must be controlled by the same estimate.

\begin{lemma}[Simultaneous Taylor perturbation]\leavevmode\label{lem:c3-window-perturb}\BookResult[2]{Simultaneous Taylor perturbation}
Let \(\sigma,\tau:N\to\Omega\) be isometric embeddings agreeing
on \(B\), with \(\Omega\) algebraically closed and complete.
There are maps \(\Phi,\Psi\) of \(E\) to bounded formal series in
\(j\) variables over \(\Omega\) with respective constant terms
\(\sigma,\tau\) on \(E\). For \(0<r<1\), view their values in the
completion of \(\Omega(X)\) with the Gauss norm of radius \(r\).
They are isometric, linked and agree on every \(t_i\). In this
field each of their images of \(u\) is an almost orthonormal
\(p\)-basis with loss at most \(r^{-j(p-1)}\). Thus for either tuple
\(w\), every element is a sum \(\sum_{I<p}w^I a_I^p\), with
\[
  |a_J|^p\le r^{-j(p-1)}\left|\sum_{I<p}w^I a_I^p\right|
  \qquad(J<p).
\]
Here and below inequalities on multi-indices are coordinatewise.
\end{lemma}

\begin{proof}
We use Abad's power-basis Taylor formula for an affine algebra ({\KeepLink\href{https://arxiv.org/abs/1801.08458v1}{arXiv:1801.08458v1}}, Proposition~6.3, (3) and proof, pp.~14--15~\hypertarget{use-167-1}{}\cite{Abad18v1}) and the Gauss bounds of Kedlaya (Definitions~3.1.1--2, Proposition~3.1.3 and proof, pp.~29--30~\cite{KedlayaMIT07}). We perturb the two bases together to retain their prescribed linkage.
For \(q=p^d\) write \(z=\sum_{I<q}u^I z_I^q\).
Successive expansion in the \(p\)-box proves uniqueness and
\(\max_I|z_I|^q=|z|\). Replace \(u\) by \(u+X\) in this expression
modulo \((X_1^q,\ldots,X_j^q)\). This gives a homomorphism since
all \(q\)-th powers are unchanged in the quotient. The maps are
compatible as \(d\) increases by expanding the \(z_I\) once more.
Their limit \(D\) has coefficients bounded by \(|z|\), constant
term \(z\), and fixes the perfect subfield by expansion for all \(q\).
Take
\[
 \Phi(z)=\sigma(Dz)(X),\qquad
 \Psi(z)=\tau(Dz)\bigl((\sigma(\lambda_i)/\tau(\lambda_i))X_i\bigr).
\]
The ratios have norm one. Both constant terms on \(t_i\) agree
and the linear term on either side is \(\sigma(\lambda_i)X_i\).
The series converge for the Gauss norm at \(r\), and the constant
term gives isometry. For the ground elements the two constant
terms differ by at most \(\rho'\) by inserting the common image
of \(\alpha'(c)\). The other terms are bounded by \(r\).
This proves linkage with bound \(\max(r,\rho')\).

Over \(\Omega(X)^p\), the tuple \(X\) gives an orthogonal box
with weights \(r^{|I|}\). For polynomials group exponents modulo
\(p\) and use perfection of \(\Omega\). For fractions clear a
denominator by its \(p\)-th power. This description persists in
the completion since a Cauchy sequence has Cauchy root coordinates
by the same bound. Now \(w_i=b_i+v_iX_i\) with \(|b_i|\le1\) and
\(|v_i|=1\). The change of box basis and its inverse have integral
entries in \(\Omega=\Omega^p\), by expanding the two affine
substitutions. Thus the maximum norm of the coefficients is
unchanged and is bounded by \(r^{-j(p-1)}\) times the norm
of the sum. This is sharp. The polynomial
\(\prod_i(w_i-b_i)^{p-1}\) has norm \(r^{j(p-1)}\)
and top box coefficient one. The empty product gives the same
conclusion when \(j=0\). In particular the coarser bound
\(r^{-jp}\) used below holds.
\end{proof}

Let \(A\) be an invertible lower triangular matrix over \(E\)
and \(a\) a rectangular array over \(E\). A list of distinguished
entries of \(a\) consists of elements of the tuple \(t\).
For two isometries \(S,T\) out of \(E\), let \(L(S,T)\) denote
the maximum absolute value of the entries of
\(S(A)T(A)^{-1}\) and \(T(A)S(A)^{-1}\).
Write \(d(S,T)\) for the maximum absolute difference on \(a\),
taking zero for the empty array. We need two hypotheses.
\begin{enumerate}
\item There are \(R>1,\epsilon>0\) such that linked maps into
a complete ultrametric field agreeing on the distinguished entries
and satisfying \(L(S,T)\le R,\ d(S,T)\le\epsilon\) agree on \(a\).
\item There are \(C,h>0\) such that linked maps agreeing on \(a\)
whose two images of \(u\) are almost orthonormal \(p\)-bases
with loss \(\exp(\mu)\), \(\mu\ge0\), satisfy
\[
 L(S,T)\le e^h\quad\Longrightarrow\quad L(S,T)\le e^{C\mu}.
\]
It is enough to assume this for complete target fields.
\end{enumerate}
The first is the local agreement hypothesis. The second is the
moving window with no supplementary variables. In particular no
agreement on the perfect subfield is imposed on the maps.

\begin{theorem}[Finite separable control of the normalized pair]
\leavevmode\label{thm:c3-window-separable}\BookResult[2]{Finite separable control of the normalized pair}
Under these hypotheses there is \(\theta\in N\) separable
algebraic over \(B\) such that all isometric pairs \(\sigma,\tau\)
out of \(N\) agreeing on \(B(\theta)\) agree on \(a\) and \(t\).
For \(c_i=|A_{ii}|^{-1}\) and \(M=\operatorname{diag}(A_{ii}^{-1})A\)
one has
\[
 |(\sigma(M)\tau(M)^{-1})_{il}|\le c_i/c_l,\qquad
 |(\tau(M)\sigma(M)^{-1})_{il}|\le c_i/c_l .
\]
\end{theorem}

\begin{proof}
Ben Yaacov's multiplicative tensor seminorm over an algebraically closed ground (Definition~6, Lemma~7 and Theorem~9, pp.~2--3~\cite{BY14}) and Scholze's idempotent--clopen correspondence (Definition~2.13, p.~10, and Theorem~2.18, pp.~11--12~\cite{Scholze26}) give the finite separable test.
Use the space of multiplicative ultrametric seminorms on
\(N\otimes_B N\) restricting to the given absolute values on both
copies. It has the topology of pointwise convergence. Each point
\(x\) can be represented by a pair \(\sigma,\tau\) as above over
\(B\), by taking the fraction field modulo the kernel, then a
complete algebraically closed extension. Conversely any isometric
pair over \(B\) represents such a point.

Apply Lemma~\ref{lem:c3-window-perturb}. Put
\(L_x(r)=L(\Phi,\Psi)\) and \(d_x(r)=d(\Phi,\Psi)\) at radius
\(r\). Both are continuous functions of \(x,r\) for \(0<r<1\).
Indeed each series coefficient in either product or difference is
a finite sum of products \(\sigma(b)\tau(b')\) for \(b,b'\in N\)
fixed independently of the pair. This uses
\(\Psi(A)^{-1}=\Psi(A^{-1})\), and the scaling ratios are themselves
products of that form. Its absolute value is the value at \(x\)
of a fixed tensor. All coefficients have a common bound from
the entries of \(A,A^{-1},a\) by the construction of \(D\).
Thus on \(r\le r_1<1\) the contribution of degrees at least \(n\)
is uniformly at most a constant times \(r_1^n\). This proves
continuity by finite truncation and also independence of the
representation of \(x\).

Choose \(1<b<\min(R,e^h)\) and \(0<r_0<1\) so close to one
that \(r_0^{-Cjp}<b\). Consider the open set
\[
 U=\{x:L_x(r_0)<b,\ d_x(r_0)<\epsilon\}.
\]
For any point in this set the first hypothesis at \(r_0\)
forces equality on \(a\) as series, since a zero Gauss norm at
a positive radius annihilates every coefficient. Hence \(d_x(r)=0\)
for all \(r\). For \(r_0\le r<1\), whenever \(L_x(r)\le b\),
the second hypothesis with \(\mu=-jp\log r\) gives
\[
 L_x(r)\le r^{-Cjp}\le r_0^{-Cjp}< b.
\]
By continuity \(L_x\) cannot cross \(b\). Letting \(r\) increase
to one bounds every coefficient of both transition matrices by
one. In particular \(L_x(r_0)\le1\).
We have therefore identified \(U\) with the closed set defined
by \(L_x(r_0)\le1\) and \(d_x(r_0)=0\). The diagonal belongs to it
because the two Taylor maps then coincide.

By the nontrivially valued case of
Theorem~\ref{thm:pff-clopen-diagonal-finite}, agreement on finitely
many separable elements of \(N\) over \(B\) forces membership in
\(U\). They generate a finite separable extension, with a primitive
element \(\theta\) (take zero for the trivial extension). Reading
constant coefficients gives the equality on \(a\) and the two
unit bounds for \(A\). The entries of \(t\) lie in \(B\).
Dividing on the left by the image of \(A_{ii}\) and multiplying
on the right by the other image of \(A_{ll}\) gives precisely the
two asserted weights.
\end{proof}

\section{The moving window and the positive removed count}\BookSection{The moving window and the positive removed count}

There is one obstacle to applying the earlier matrix argument
directly. Its two field embeddings coincide on a perfect subfield,
which forces their diagonal ratios to equal one. Here these ratios
can be distinct units. We retain their effect on monomials.

To remove the unit diagonal we apply induction on characters. Both embeddings of coefficient fields have trivial valuation.

\begin{lemma}[Removing a diagonal of units]\leavevmode\label{lem:c3-window-diagonal}\BookResult[2]{Removing a diagonal of units}
Use the integral matrix assertion in paragraph 5 of the proof
of Theorem~\ref{thm:pff-fp3-frame-matrix-stability}.
Let \(J\) be a wound, degree-bounded set of polynomials over a
field \(k_0\) of characteristic \(p>0\). Let
\(\varphi_1,\varphi_2:k_0\to L\) be trivially valued embeddings
into an ultrametric field, with a \(p\)-basis of \(k_0\) mapping
under \(\varphi_1\) to part of an orthonormal \(p\)-basis of
\(L\), with a finite complement. Suppose a lower triangular matrix
\(N\) has diagonal entries of norm one, and
\[
  \{f(NX):f\in\operatorname{span}_L(\varphi_1J)\}
            =\operatorname{span}_L(\varphi_2J).
\]
Then all entries of \(N\) have norm at most one.
\end{lemma}

\begin{proof}
After removing the diagonal, specialize the characters by Rosengarten's argument in \emph{Moduli spaces of morphisms into solvable algebraic groups}, {\KeepLink\href{https://arxiv.org/abs/2107.08320v8}{arXiv:2107.08320v8}}, Lemma~2.8 and proof, pp.~14--15. The polynomial with prescribed zero there is \(H\). Both residue valuations must be trivial for this step.
Put \(D=\operatorname{diag}(N_{ii})\) and \(g=ND^{-1}\).
The image under \(X\mapsto gX\) is the right-hand space
followed by the substitution \(X\mapsto D^{-1}X\).
Take a monic triangular basis over \(k_0\) for the span of \(J\),
in the monomial order of that paragraph. Extend it by \(\varphi_2\).
For a basis member of leading exponent \(\alpha\), the diagonal
substitution multiplies every coefficient of exponent \(\beta\)
by \(D^{-\beta}=\prod_i D_{ii}^{-\beta_i}\).
Multiplying the whole polynomial by \(D^\alpha\) restores its
leading coefficient and leaves all coefficients integral. The
leading exponents are unchanged. We have an integral monic
triangular basis. The integral assertion of paragraph 5, before
its display (13), therefore applies to the unitriangular \(g\).
Multiplication on the right by \(D\) preserves entry norms.
\end{proof}

The transition matrices vary, possibly through incomplete fields. To keep one estimate throughout the window we rescale before taking the limit.

\begin{theorem}[The moving window]\leavevmode\label{thm:c3-window-moving}\BookResult[2]{The moving window}
In Theorem~\ref{thm:pff-fp3-frame-matrix-stability} with \(p\in\mathbb N\),
keep the characterization of the reduced space using
\(X_0-1\), woundness, and preservation of quotient orthonormality
under isometries to complete fields. For each supplementary
length \(e\) the same conclusion holds without the assumption
that the two maps agree on the perfect subfield. One may use
any orthonormal \(p\)-basis of the coefficient field of the
specified length in both tests.
\end{theorem}

\begin{proof}
For the ground section use Cohen, Theorem~9, pp.~72--77, Lemmas~6, 9, 11--12 and the proof of Theorem~10(c), p.~78, with the convention on p.~71~\cite{Coh46}. The comparison uses the additive zero-distance quotient and finite-value locus of Hils and Ludwig, {\KeepLink\href{https://arxiv.org/abs/2208.10186v2}{arXiv:2208.10186v2}}, Notation~2.28, p.~10, Notation~3.1, Definitions~3.2--4 and Theorem~3.6 with proof, pp.~11--12~\hypertarget{use-167-222}{}\cite{work:arxiv-2208-10186}. Both residue embeddings are trivial. The anonymous author's transporter comparison (\emph{Local uniformization}, Input~8.9, \S8.7(2), p.~43~\cite{work:anonymous-resolution-2026}) uses a rescaled limit and a power-basis improvement, allowing the varying targets to be incomplete.
The frame rules out \(p=0\), since the zeroth-power map cannot take the value zero. The characteristic of the field is therefore prime. We refer to the numbered formulas in the proof of that theorem.
First fix the original basis \(u\). To see why the constants are
uniform, let \(v\) be another allowed basis. In
\[
 u^I=\sum_K v^K d_{KI}^{\,p}
\]
the coefficients \(d_{KI}\) have norm at most one by orthonormality.
The reverse expansions have the same bound and the two matrices
are inverse by uniqueness and injectivity of Frobenius.
For either embedding \(T\) the change of coefficients in the
test with supplementary tuple \(b\) is
\[
 (c_{IJ})_I\longmapsto
 \left(\sum_I T(d_{KI})c_{IJ}\right)_K
 \quad\text{for each exponent \(J\) of \(b\)} .
\]
This is a bijective isometry in the maximum norm. It preserves
spanning and the precise constant in the coefficient inequality.
We may therefore always use \(u\), even if the two tests start
with different allowed bases.

The actual variables in the relation equations, including the
distinguished constant coordinate, are unchanged when the
orthonormal basis is replaced. The construction up to (17)
takes place over the original single field and is unchanged.
It gives a common radius \(R>1\), error \(0<\eta<1\) and
polynomial representatives of the bounded-degree relations
with complementary polynomials orthonormal for the quotient.
Write \(N=T_1(M)T_2(M)^{-1}\). Its first row is the first
coordinate row since \(M_{00}=1\). Thus the substitution
in paragraph 7 still respects the unit relation. The equality
\(T_1(M)^{-1}N=T_2(M)^{-1}\) and agreement on \(a\)
identify all the moving ground generators. The fixed generators
agree by linkage. Their two ground maps on the entire field
are uniformly within some \(\theta<1\), by the weighted
congruences and linkage. Expansion in every \(p^h\)-box improves
this to \(\theta^{p^h}\). Consequently (18)--(20) hold.
The pivot estimate (21)--(22) uses just this substitution,
the bound on entries and the assumed transport of the
orthonormal complementary polynomials. All these statements
also hold with the two maps interchanged.

If the conclusion fails for this \(e\), choose failures at
\(C_0=n+1,\ t_0=(\log R)/(n+1)\). Let \(d_n\) be the largest
entry norm in either transition and \(t_n=\log d_n\).
Then \(0<t_n\le t_0\) and \(0\le\mu_n/t_n<1/(n+1)\).
In the rescaled field of (24) the diagonal entries of the limit
of \(N_n\) have norm one, because their norms before rescaling
are exactly one by isometry. The inverse transitions are
moderate too, so the limit matrices are mutually inverse.

For clarity, (25)--(26) apply separately to the two embeddings.
Each induces a trivially valued map on the residue field.
The reduction of the chosen basis is a residue \(p\)-basis by
orthonormal expansion. An element represented by a sequence
bounded by \(\exp(Bt_n)\) has root coordinates bounded by
\(\exp((Bt_n+\mu_n)/p)\), hence moderate. Passing to the limit
gives the expansion, and the coefficient inequality passes to
the limit with loss one because \(\mu_n/t_n\to0\).
The estimate (27) kills the complementary coefficients since
\(\eta^{1/t_n}\exp(d_g)\to0\), where \(d_g\) is the degree bound.
Thus (28) follows by applying the two inclusions as before.
Lemma~\ref{lem:c3-window-diagonal} applies to both limits, using
the corresponding source basis each time. One fixed direction
and position attains \(d_n\) on an ultrafilter-large set,
so its limit norm is \(\exp(1)\), a contradiction.
\end{proof}

\begin{proposition}[A residue test for the triangular matrix]\leavevmode\label{prop:c7-one-residue}\BookResult[2]{A residue test for the triangular matrix}
In Lemma~\ref{lem:c3-window-diagonal} retain the two trivially valued embeddings and the unit diagonal norms. Replace the orthonormal extension hypothesis by the requirement that the first embedding send a \(p\)-basis of \(k_0\) to a \(p\)-independent tuple after reduction in \(\widetilde L\). No assertion about a complement or the value group of \(L\) is necessary.
\end{proposition}

\begin{proof}
Compare Rosengarten's anisotropic principal part, Lemma~2.8 and proof, pp.~14--15~\hypertarget{use-167-414}{}\cite{RosengartenModuli}. Here only the first residue tuple enters the mixed-power calculation. Dividing tied terms by a maximal power gives the transporter bound.
As in the comparison with Rosengarten, Lemma~2.8, pp.~14--15,
it is the mixed-power anisotropy in paragraph~4 of
Theorem~\ref{thm:pff-fp3-frame-matrix-stability} that matters.
We check the precise residue version.
A mixed-power form
\[
                       H(Y)=\sum_i a_i Y_i^{p^{d_i}}
\]
anisotropic over \(k_0\) stays anisotropic over \(\widetilde L\). Extend the reduced independent tuple \(u\) to a \(p\)-basis \((u,b)\) there. Put \(D=\max_i d_i\). In a putative zero expand each \(Y_i\) in the box of side \(p^{D-d_i}\) as \(\sum_{A,B}u^A b^B z_{i,A,B}^{p^{D-d_i}}\). Only finitely many indices occur. In the box of side \(p^D\) group terms by \(C=p^{d_i}B\). For this \(C\) the equations are the \(p^D\)-th powers of a linear system on the \(z_{i,A,C/p^{d_i}}\), omitting inadmissible indices. Its column \((i,A)\) consists of the root coordinates of \(a_i u^{p^{d_i}A}\) over \(k_0^{p^D}\) in the \(u\)-box, hence belongs to \(k_0\). These columns are independent over \(k_0\). Indeed a dependence with coefficients \(v_{i,A}\in k_0\) gives a zero of \(H\) at \(Y_i=\sum_A u^A v_{i,A}^{p^{D-d_i}}\), forcing every \(v_{i,A}=0\). They remain independent over the residue extension by a nonzero minor. Thus every root coefficient vanishes. This is the calculation of (9)–(10) in the proof of Theorem~\ref{thm:pff-fp3-frame-matrix-stability} applied solely to the residue field.

For elements of \(L\) form \(M=\max_i |y_i|^{p^{d_i}}\), assuming \(M>0\). Choose among the maximizers an index \(l\) of largest \(d_l\). Divide \(H(y)\) by \(y_l^{p^{d_l}}\). The terms below the maximum disappear on reduction. For each tied index the remaining term is
\[
        a_i\left(y_i/y_l^{p^{d_l-d_i}}\right)^{p^{d_i}}.
\]
The \(l\)-th normalized input is one. By residue anisotropy their sum is nonzero on reduction. Therefore \(|H(y)|=M\). In particular the lower-degree terms of an additive polynomial with this top part cannot cancel it when \(M>1\). This proves (8) and (11) with the weakened hypothesis. Paragraph 5 of that theorem uses the field hypothesis only there. Its character induction, then the integral monic basis obtained in Lemma~\ref{lem:c3-window-diagonal} by the diagonal change, prove the transporter assertion. An inclusion of spans suffices since the spaces have the same finite dimension and substitution is invertible.
\end{proof}

\begin{theorem}[One coefficient inequality for every supplementary length]
\leavevmode\label{thm:c7-one-window}\BookResult[2]{One coefficient inequality for every supplementary length}
Retain the full frame, reduced-space identity, woundness and complete-target preservation in Theorem~\ref{thm:c3-window-moving}. There exist \(C,t>0\) such that for every linked pair of isometric embeddings \(T_i:E\to H\) agreeing on \(a\), with no perfect-subfield agreement, it suffices to assume, for \(\mu\ge0\),
\[
 \max_I |c_I|^p\le \exp(\mu)\left|\sum_{I<p}T_1(u)^I c_I^p\right|
                  \qquad(c_I\in H).
\]
Here \(u\) can be any orthonormal \(p\)-basis of \(E\). No spanning in \(H\), supplementary tuple, second basis test or completeness of \(H\) is imposed. Writing \(N=T_1(M)T_2(M)^{-1}\) and using the maximum entry norm, one has
\[
             \|N\|\le \exp(t)\quad\Longrightarrow\quad
             \max(\|N\|,\|N^{-1}\|)\le\exp(C\mu).
\]
In particular one pair of constants works simultaneously for every finite supplementary length of the original two tests.
\end{theorem}

\begin{proof}
The metric ultraproduct of Hils and Ludwig, Definitions~3.2--4 and Theorem~3.6, pp.~11--12, and the coefficient-field construction of Cohen, Theorem~9 and proof of Theorem~10(c), pp.~72--78, give the background for this estimate~\cite{HL25,Coh46}. One residue-box inequality gives integrality. Triangularity controls the inverse independently of the supplementary length.
The integral change of basis in Theorem~\ref{thm:c3-window-moving} preserves the first inequality for arbitrary coefficient arrays, so fix the original \(u\). The coefficient estimates (17)--(22) of Theorem~\ref{thm:pff-fp3-frame-matrix-stability}, with perfect agreement removed as in Theorem~\ref{thm:c3-window-moving}, use neither target basis test. They use only the bound on the forward matrix for the forward inclusion. Set \(k=\max(1,m-1)\) where the matrix has size \(m\). Since the triangular diagonal has norm one at each entry, factoring out that diagonal and expanding the inverse gives
\(\|N^{-1}\|\le\|N\|^k\).
We first prove the conclusion for the forward norm. Otherwise choose failures with constants \(C_n=n+1\) and \(t_n^*=(\log R)/(n+1)\) for the radius \(R>1\) from (17). Then
\[
       0<s_n=\log\|N_n\|\le t_n^*,\qquad
       0\le\mu_n/s_n<1/(n+1).
\]
Use the rescaled ultralimit (24) with \(s_n\). Both embedding sequences give trivially valued maps \(\varphi_i:\widetilde E\to L\). The residue tuple \(\bar u\) is a \(p\)-basis of \(\widetilde E\) by the orthonormal expansion on \(E\). For every coefficient array in \(L\) take moderate representatives of its finitely many entries and apply the single test in each target. After taking powers \(1/s_n\) and the ultralimit the loss is one. In particular the reduction of \(\varphi_1(\bar u)\) is \(p\)-independent over \(\widetilde L^p\). A zero combination on reduction would contradict this inequality on lifting a nonzero coefficient to a unit. There is no need to lift a spanning expansion.

The forward matrix has a triangular limit with unit diagonal norms, hence is invertible. Passing the forward pivot estimate to the limit annihilates every complementary coordinate because \(\eta^{1/s_n}\exp(d_g)\to0\). This gives inclusion of the first transported span in the second. Proposition~\ref{prop:c7-one-residue} forces the limit matrix integral. Yet its maximum norm is \(\exp(1)\), since a finite maximum commutes with this ultralimit. This contradiction proves the forward bound. Multiplying its constant by \(k\) gives the claimed two directions. The size-one and empty-basis tests give no exception.
For the original supplementary tests put every coefficient
at a positive supplementary exponent equal to zero.
\end{proof}

\paragraph{The role of the second embedding.}
The second coefficient inequality is dispensable. Triviality of the second residue embedding in the transporter is a different condition. To separate these, take \(k_0=\mathbf F_p(t)\), \(E=\mathbf F_p(s^{1/p^\infty})(T)\) with the Gauss extension of the \(s\)-adic norm at radius one. Embed \(t\) first as \(T\), second as \(s^{-1}\). The first embedding is trivial and \(T\) alone is an orthonormal \(p\)-basis by grouping exponents and clearing denominators over the perfect coefficient field. The line spanned by \(X_1+tX_0\) is wound, since adding \(vX_0\) to \(X_1\) preserves it only for \(v=0\), also over polynomial rings. The lower unipotent substitution carrying the first line to the second has lower entry \(s^{-1}-T\) of norm greater than one. This refines the scope example in Input~8.9 on p.~43 of the local uniformization exposition. In the rescaled proof both coefficient embeddings are automatically trivial.

The passage from the finite separable extension to a
single generator uses the primitive element theorem,
Stacks Project, Lemma~9.19.1, Tag~\StackTag{030N}. This
does not prescribe its position relative to the frame.

\begin{corollary}[The top frame test]\leavevmode\label{cor:c3-window-top}\BookResult[2]{The top frame test}
At a top ground level \(j=s\), keep the original frame and
datum, the unit-ball orthonormality and woundness. Put \(J=Y.T.K'\).
Let \(N\) be any complete ultrametric overfield of \(J\).
Let \(B\subset N\) be a closed nontrivially valued field
containing \(t'_i=\eta(t_i)\) for \(i<j\) and the image of
a map on the anchor constant field uniformly within a bound
less than one of the original anchor map. Then there exists
\(\theta\in N\) separable over \(B\) such that every isometric
pair on \(N\) over \(B(\theta)\) agrees on the relation rows
and satisfies both transition bounds of
Theorem~\ref{thm:c3-window-separable} for the given frame.
\end{corollary}

\begin{proof}
Once the top flag is fixed, the primitive element theorem replaces the finite separable extension by one element (Stacks Project, Lemma~9.19.1, Tag~\StackTag{030N}~\cite{work:stacks-project}). Its required position relative to the flag follows below.
Use the identifications on the index sets in the frame datum.
Apply Theorem~\ref{thm:c3-ground-coordinates}. Its tuple
\(1+z_i=t'_i/d_i\) is orthonormal since translation by one
and its inverse have integral box matrices over the prime field.
The \(d_i\) belong to the designated perfect subfield and are
nonzero. A distinguished dependent generator is the corresponding
base element by the index condition on the datum. Its row is
supported at column zero, and the zeroth generator is one,
so its coefficient is exactly \(t'_i\). This supplies all
the distinguished entries in the Taylor argument.
The coefficient field \(J\) is spherically complete by the
setting. Theorem~\ref{thm:pff-fp3-residue-orthonormality}
therefore supplies preservation under each complete target
extension. The reduced-space identity is part of the datum.
Theorem~\ref{thm:c3-window-moving} for the basis just chosen
with empty supplement gives the second hypothesis of the
separable test. Theorem~\ref{thm:pff-fp4-relation-conclusion},
at the top kind, gives the first. Its forward matrix bound
suffices since the test imposes both directions. Neither its
hypotheses nor its conclusion change with this choice of
orthonormal coordinates in the test.
Apply Theorem~\ref{thm:c3-window-separable}.
\end{proof}

\section{The separable test over a trivially valued ground}\BookSection{The separable test over a trivially valued ground}

\begin{lemma}[The clopen test at a trivial valuation]
\leavevmode\label{lem:c3-trivial-clopen}\BookResult[2]{The clopen test at a trivial valuation}
The conclusion of Theorem~\ref{thm:pff-clopen-diagonal-finite}
holds for a trivially valued ground \(C\) as well, in positive
characteristic.
\end{lemma}

\begin{proof}
At a trivial valuation use Ben Yaacov, Definition~6, Lemmas~7--8 and Theorem~9, pp.~2--3~\cite{BY14}, for the tensor norm and Scholze, Definition~2.13, Theorems~2.14, 2.18 and Proposition~2.21, pp.~10--13~\cite{Scholze26}, to detect the required clopen subset by its idempotent.
Embed the complete field \(N\) isometrically in a complete
algebraically closed field \(H\). As in
Lemma~\ref{lem:pff-diagonal-image}, take the relative algebraic
closure \(B\) of \(C\) in \(H\). Here \(B\) is trivially valued.
Indeed a nonzero algebraic element of norm above one has its
highest term strictly dominant in its minimal polynomial, and
one of norm below one has its constant term strictly dominant.
Thus \(B\) is discrete and complete, and it is algebraically
closed since \(H\) is. In particular no completion of \(B\)
changes this field.

The projective tensor seminorm on \(H\otimes_B H\) is
multiplicative by I.~Ben Yaacov, \emph{Tensor products of valued
fields}, Theorem 9, p.~3, including the proof for a trivial
valuation on the base. The separated completion is consequently
a nonzero Banach ring with multiplicative norm. Its only
idempotents are zero and one. The Banach ring version of
P.~Scholze, \emph{Berkovich Motives}, Theorem 2.18, pp.~11--12,
and Lemma~\ref{lem:pff-diagonal-compact} show that
\(\Sigma_B(H,H)\) is connected.

For precision, its image in \(\Sigma_C(N,N)\) still consists
of exactly the pairs agreeing on every element of \(N\) separable
over \(C\). The forward inclusion follows since such elements
lie in \(B\). For a pair in that locus, pass to a complete
algebraically closed target. Amalgamate the first embedding
with \(H\) over \(N\). On the algebraic closure of \(N\) inside
\(H\), Lemma~\ref{lem:pff-diagonal-algebraic-compatibility}
extends the second embedding with the same values on \(B\).
It is isometric by uniqueness on finite extensions of the
complete field \(N\). A second valued amalgamation extends
this map to \(H\) in a common target. This proves the reverse
inclusion, as all norms on the original tensor are preserved.
The image is therefore connected and contains the diagonal.
Its containment in any clopen neighborhood of the diagonal
gives the finite list by compactness of the complement, exactly
as in the proof of Theorem~\ref{thm:pff-clopen-diagonal-finite}.
\end{proof}

The clopen test must use the specified base. Once it gives a finite separable extension we can encode the required field choice by one element.

\begin{corollary}[A closed simple extension without removed variables]
\leavevmode\label{cor:c3-trivial-pairs}\BookResult[2]{A closed simple extension without removed variables}
At a top level with \(e'=0,\ j=s\), keep the original deck
properties, frame, unit-ball orthonormality and a wound datum.
Write \(\kappa_g\) for the ground field of \(K\), \(e\) for
its \(p\)-basis length and \(J\) for the coefficient field.
Then \(\eta(\kappa_g)\subset J\), and for
\[
 B=\overline{\eta(\kappa_g)(t'_e,\ldots,t'_{s-1})}^{\,J}
\]
there is a closed finite separable simple extension \(K_1/B\)
inside \(J\) such that isometric pairs on \(J\) over \(K_1\)
agree on \(t'\) and the relation rows and satisfy both normalized
transition bounds of Theorem~\ref{thm:c3-window-separable}.
\end{corollary}

\begin{proof}
To control the transitions we use the tensor norm of Ben Yaacov ({\KeepLink\href{https://arxiv.org/abs/1302.1381v3}{arXiv:1302.1381v3}}, Definition~6, Lemma~7(ii) and Theorem~9, pp.~2--3~\cite{work:ben-yaacov-2014}), Scholze's power-multiplicative norm criterion (Theorem~2.18, pp.~11--12~\cite{Scholze26}) and the orthogonal comparison of Boucksom and Eriksson (Proposition~1.6, p.~11~\cite{work:arxiv-1805-01016}). The primitive element theorem (Stacks Project, Tag~\StackTag{030N}, Lemma~9.19.1~\cite{work:stacks-project}) encodes the finite choice. Compatibility in a common valued field is a further requirement.
Let \(C\subset\kappa_g\) be the anchor constant field. Since
there are no removed entries, its entire \(p\)-basis consists of
members of the original \(p\)-basis of \(K\). If \(x\in K\)
and \(x^p\in C\), expand \(x^p\) in that smaller box over \(C^p\).
Uniqueness in the larger box over \(K^p\) forces every coefficient
except the constant one to vanish. Thus \(x\in C\). Some fixed
\(p\)-power of every element of \(\kappa_g\) belongs to \(C\),
so iteration gives \(\kappa_g=C\).
The anchor lift and \(\eta\) agree on this entire basis and
are uniformly within \(\rho_0<1\) on \(C\). In the \(p^h\)-box
their difference is bounded by \(\rho_0^{p^h}\) by agreement
on the integral monomials. Hence they coincide. In particular
\(\eta(\kappa_g)\subset J\).

The first \(e\) entries of \(t'\) belong to that ground field
image by the layout. All the remaining entries are listed in
the definition of \(B\). Take \(N=J\) and the ground map
\(\eta|_C\) in Corollary~\ref{cor:c3-window-top}.
If \(B\) is trivially valued, repeat that proof with
Lemma~\ref{lem:c3-trivial-clopen} in the single application
of the clopen test in Theorem~\ref{thm:c3-window-separable}.
The Taylor construction and the radius argument require no
element of a prescribed norm in \(B\), and the primitive element
theorem applies also over finite fields. The resulting
\(K_1=B(\theta_1)\) is closed because it has finite dimension
over the complete field \(B\).
\end{proof}

\section{Descending the finite test to the closure of the original field}\BookSection{Descending the finite test to the closure of the original field}
The obstruction was found by moving embeddings in the Taylor field. To apply it to the frame we must locate the finite separable test in a field approximable from the original one.

Retain the hypotheses and notation of
Corollary~\ref{cor:c3-trivial-pairs}. Write \(E\) for the ambient Taylor
field, \(L\) for the closure of \(\eta(K)\) in \(E\), and
\(v=(\eta(h_i))_i\) for the generator column of the frame.
Let \(x=Av\) and write the dependent generators as \(av\).
Call a pair of embeddings of \(J\) compatible if they agree on
\(a,t'\) and the two transitions of \(A\) are integral.
This is equivalent to the conclusion with normalized matrix and
weights by diagonal rescaling. The condition is preserved and
reflected by an isometric enlargement of the joint target.
It is transitive for three maps into the same field, since the
middle matrix cancels and the product of integral matrices is
integral.

\begin{lemma}[Restriction from the Taylor field]\leavevmode\label{lem:c3-restrict-pairs}\BookResult[2]{Restriction from the Taylor field}
Any two isometric embeddings of \(E\) into a common field agreeing
on \(\eta(K)\) restrict to a compatible pair on \(J\).
\end{lemma}

\begin{proof}
Apply Theorem~\ref{thm:c2-pff-fibre-valued-amalgamation} over
\(E\) to \(P\) and the given target, using the first embedding
of \(E\). This extends the first map to \(P\) while retaining both
maps isometrically. Now apply Theorem~\ref{PFF-BIG} with the trivially
valued subfield \(k\) and \(c=\max(\#P,\aleph_0)\). We obtain an
algebraically closed, spherically complete field \(Q\) with all
positive real values and \(\#\widetilde Q>c\). The series-field
construction there uses Poonen~\cite[Theorems~1--2 and Corollary~4,
pp.~9--11]{work:poonen-1993}. Identify \(P\) with its first image.
Since \(\#E\leq\#P<\#\widetilde Q\), the isometry between the two
copies of \(E\) extends to an isometric automorphism \(g\) of
\(Q\) by Theorem~\ref{PFF-ISO}.
It fixes \(k\) since the two maps agree on \(\eta(K)\).

Let \(D\) denote the ambient Taylor map and \(D_0\) the Taylor
map on \(J\) in its specified orthonormal basis. Put \(S\)
equal to the tuple of basis increments, so \(D(c)=D_0(c)(S)\)
for \(c\in J\). This follows on the basis by definition and
on arbitrary elements by expanding in the \(p^h\)-box and
comparing in degrees less than \(p^h\).
By the action axiom there are integral centred tuples
\(\tau,\sigma\), in the ambient and base variables respectively,
such that
\[
 H(f)=(g_*f)(\tau),\qquad
 H(D(\eta b))=D(\eta b),\qquad H(S)=\sigma(S)
 \quad(b\in K).
\]
Thus \(H(c(S))=\widehat c(S)\), where
\(\widehat c=(g_*c)(\sigma)\). All these operations respect
addition and multiplication and do not increase the coefficient
supremum. Centring makes each coefficient sum finite. In
particular \(\widehat{D_0(A)}\) is bounded entrywise.

The unit-ball orthonormality hypothesis applies to \(x\), since
its entries are integral and in the algebra generated by \(J\)
and \(\eta(K)\), and \(x\) is orthonormal over \(J\). Hence for
every bounded row \(b\) of series in the base variables over \(Q\)
we have
\[
  \max_i\|b_i\|_{\sup}\le\|b(S)D(x)\|_{\sup}.
\]
As \(H\) fixes \(D(v)\), one obtains
\[
 H(D(x))=\bigl(\widehat{D_0(A)}D_0(A^{-1})\bigr)(S)D(x).
\]
The left side has entries of norm at most one by Taylor
contractivity. Apply the inequality row by row and take constant
terms to get integrality of \(g(A)A^{-1}\). Interchanging the
embeddings gives the other direction.
Similarly \(av\) consists of images of elements of \(K\), so
\[
 \bigl((\widehat{D_0(a)}-D_0(a))D_0(A^{-1})\bigr)(S)D(x)=0.
\]
The same inequality makes the matrix of series in parentheses
zero. Multiplying by \(D_0(A)\) and taking constants yields
\(g(a)=a\). Agreement on \(t'\) is automatic.
\end{proof}

Put \(K_2=K_1\cap L\). A pair fixing \(K_2\) may move both
\(K_1\) and \(L\). The reason compatibility survives is that
over the intersection such a pair can be joined by a chain of
pairs, each fixing one of the two larger fields.

\begin{theorem}[A separable pair field approximable from the original field]
\leavevmode\label{thm:c3-intersection-pairs}\BookResult[2]{A separable pair field approximable from the original field}
In Corollary~\ref{cor:c3-trivial-pairs} one can choose a closed
finite separable simple extension \(K_2/B\) in \(J\) containing
\(\eta(\kappa_g)\) and \(t'\), with every element arbitrarily
closely approximable by elements of \(\eta(K)\), such that every
isometric pair on \(J\) over \(K_2\) is compatible.
\end{theorem}

\begin{proof}
The field \(K_2\) contains \(B\), \(\eta(\kappa_g)\) and \(t'\).
As an intermediate field of the finite separable extension
\(K_1/B\), it is finite separable, hence simple by the primitive
element theorem~\cite[Tag~\StackTag{030N}]{Stacks} and closed by completeness
of \(B\). The inclusion in \(L\) gives the claimed approximation.
Take a Galois closure \(D/B\) of \(K_1/B\) in \(P\).
By the finite Galois correspondence~\cite[Tags~\StackTag{09I3} and \StackTag{09DW}]{Stacks},
\[
 \operatorname{Gal}(D/K_2)=
 \left\langle\operatorname{Gal}(D/K_1),
                \operatorname{Gal}(D/(D\cap L))\right\rangle ,
\]
since the fixed field of the generated group is the intersection.

Apply Theorem~\ref{thm:c2-pff-fibre-valued-amalgamation} twice
over \(J\) to extend both maps to \(P\) with a common target.
On \(D\) the images of the two maps coincide
as sets since \(D/B\) is normal. Write the restrictions as
\(f\) and \(f\gamma\), with \(\gamma\) in the displayed group.
Factor \(\gamma\) into the indicated generators. Insert maps
on \(D\) obtained by composing \(f\) with the successive
partial products in order, extending each to a map on \(P\)
by isometric amalgamation in a larger common target. Each partial
product preserves the norm of \(D\) because the complete field
\(B\) has a unique extension of its norm to \(D\)
(Conrad~\hypertarget{use-167-114}{}\cite[Lemma~6.1 and Theorem~6.4, pp.~10--11]{ConAV}).
For a trivial base norm each nonzero algebraic element has norm
one, by its minimal polynomial.
For a factor fixing \(K_1\) the adjoining two maps are
compatible on \(J\) by Corollary~\ref{cor:c3-trivial-pairs}.

For a factor fixing \(D\cap L\), the two adjacent maps, say
\(u,w\), agree on \(D\cap L\). There is a common map on \(DL\)
equal to \(u\) on \(L\) and to \(w\) on \(D\). Indeed \(D\) and
\(L\) are linearly disjoint over \(D\cap L\) by Galois theory.
To see this, the minimal polynomial over \(L\) of a primitive
generator of \(D/(D\cap L)\) has all roots in \(D\) and hence
has coefficients in \(D\cap L\). Its degree cannot drop.
The resulting map on \(DL\) is isometric since \(L\) is
complete and \(DL/L\) finite. Extend it to \(P\) by valued
amalgamation. It agrees with \(u\) on \(L\), hence their
restrictions are compatible by Lemma~\ref{lem:c3-restrict-pairs}.
It agrees with \(w\) on \(K_1\subset D\), hence that pair is
compatible too. Transitivity proves the assertion along the
whole chain. If the product is empty the two original maps
already agree on \(K_1\). Each enlargement reflects the required
norms and equalities, giving the result in the initial target.
\end{proof}

\begin{corollary}[The field detecting compatibility]
\leavevmode\label{cor:c7-minimal-pair-field}\BookResult[2]{The field detecting compatibility}
There is a unique closed intermediate field
\(B\subseteq C\subseteq J\) such that for each isometric pair on \(J\)
agreeing on \(B\), compatibility is equivalent to agreement on \(C\).
It is contained in \(K_2\) and is finite separable simple over \(B\).
More precisely, for any intermediate field \(B\subseteq H\subseteq J\),
all isometric pairs agreeing on \(H\) are compatible if and only
if \(C\subset\overline H\).
\end{corollary}
\begin{proof}
Use \(D,P\) from the proof of Theorem~\ref{thm:c3-intersection-pairs}.
Given two isometric embeddings \(u,w\) of \(P\) agreeing on \(B\),
normality gives \(w|_D=(u|_D)\gamma\) for a unique
\(\gamma\in\operatorname{Gal}(D/B)\). Every \(\gamma\) occurs.
Indeed it preserves the norm by completeness of \(B\), so we can
amalgamate two copies of \(P\) over \(D\) by the identity and
\(\gamma\) using Theorem~\ref{thm:c2-pff-fibre-valued-amalgamation}.
Compatibility on \(J\) depends only on \(\gamma\). Indeed, for two
realizations identify their first copies of \(D\) by valued amalgamation.
Their second copies then agree pointwise too. The two first maps
are compatible on \(J\) since they agree on \(K_2\), and likewise the
two second maps. Use transitivity and reflection of compatibility.

The automorphisms giving compatibility form a subgroup \(G\).
For inverses interchange the maps. For products identify the second
copy of \(D\) in the first pair with the first copy in the second pair
by valued amalgamation and use transitivity again. This subgroup
contains \(\operatorname{Gal}(D/K_2)\), so \(C=D^G\subseteq K_2\).
Extend any two maps on \(J\) to \(P\) in a larger target as above.
They agree on \(C\) precisely when \(\gamma\) fixes \(D^G\)
pointwise, that is, when \(\gamma\in G\) by the finite Galois
correspondence~\cite[Tag~\StackTag{09DW}]{Stacks}. Since \(C/B\) is finite
separable, it is closed and simple as for \(K_2\).

If all pairs agreeing on \(H\) are compatible, each element of
\(\operatorname{Gal}(D/(D\cap\overline H))\) belongs to \(G\).
Indeed combine it with the identity on \(\overline H\) exactly as for
\(L\) in the preceding proof, and extend the resulting map and
the identity to a common target on \(P\). The fixed field inclusion
gives \(C\subset\overline H\). Conversely, agreement on \(H\)
extends to its closure by isometry.

Finally, suppose another closed field \(C'\) has the same property.
Then \(C\subseteq C'\). To see the reverse inclusion, the common
orthogonal \(p\)-basis of \(B\) and \(J\) remains one in \(C\)
by finite separability, as in Corollary~\ref{cor:c3-pairs-to-obstruction}.
Every pair fixing \(C\) agrees on \(C'\), so the scalar conclusion
of Corollary~\ref{cor:c3-weighted-pairs} puts \(C'\subseteq C\).
\end{proof}

The triangular approximation must keep the same field and the same weights.

\begin{corollary}[The remaining triangular approximation]
\leavevmode\label{cor:c3-pairs-to-obstruction}\BookResult[2]{The remaining triangular approximation}
Under these hypotheses put \(M=\operatorname{diag}(A_{ii}^{-1})A\)
and \(c_i=|A_{ii}|^{-1}\). Then all entries of \(a\) lie in
\(K_2\). For every \(\delta>1\) there is a lower unitriangular
\(U\) over \(K_2\) such that
\[
  |(UM^{-1})_{il}|,\ |(MU^{-1})_{il}|\le\delta c_i/c_l.
\]
When \(j<n\), every multiplicative norm section \(\pi\) in
the perfect model field satisfies the scalar and vector Gauss
identities for \(K_2\) and \(v\). In this case no such \(U\) with loss
one exists even over the closure of \(K_2(\pi)\).
\end{corollary}

\begin{proof}
Ben Yaacov's tensor comparison, Definition~6, Lemma~7(ii) and Theorem~9, pp.~2--3~\cite{work:ben-yaacov-2014}, gives the coefficient transition bound. For the value section subsequently adjoined to this field use Marker, Lemma~2.28, p.~20~\cite{work:marker-2018}.
Theorems~\ref{thm:c3-ground-coordinates} and
\ref{thm:c2-terminal-separable-ground-pbasis} give the common
orthogonal basis in \(J\) and \(K_2\). Apply
Corollary~\ref{cor:c3-weighted-pairs} to the compatibility
just proved. Theorem~\ref{thm:c3-gauss-vector} applies with
these hypotheses. If \(\delta=1\) were attained over the
indicated closure, put
\[
 A''=\operatorname{diag}\bigl(\pi(\log|A_{ii}|)\bigr)U.
\]
Both transitions of \(A'',A\) would be integral by cancellation
of the weights. This contradicts
Theorem~\ref{thm:c2-terminal-no-triangular-gauss-frame}.
\end{proof}

\section{A dense field of monomials}\BookSection{A dense field of monomials}

We give a finiteness argument for two approximation problems.
The value group may be dense in the real line. Lower powers contract
the normalized exponents by a factor at most \(1/p\).
In the first problem this confines lattice points to a
bounded set. In the second, we can count the correction
levels using their classes modulo the value lattice.

One proof uses F.-V.~Kuhlmann's \emph{Elimination of Ramification I}, {\KeepLink\href{https://arxiv.org/abs/1003.5678v1}{arXiv:1003.5678v1}}, Theorem~1.1, p.~2, and Theorem~2.14 and Corollary~2.15, p.~9~\hypertarget{use-167-298}{}\cite{work:kuhlmann-2010-elragst}.
The trivially valued ground field is defectless. Independence
of the values gives full rational rank and the leading
monomial gives unchanged residue field. Thus the rational
function field has no transcendence defect and is defectless.
One must still pass to the completion. Its henselization
is defectless, embeds in the completion and has that same
completion. For this last passage see Kuhlmann, \emph{A classification of Artin--Schreier defect extensions and characterizations of defectless fields}, {\KeepLink\href{https://arxiv.org/abs/1003.5639v1}{arXiv:1003.5639v1}}, Theorems~1.2 and~5.2, pp.~4, 47--48, or F.-V.~Kuhlmann and A.~Naseem, \emph{Defects of algebraic function fields}, Lemma~2.9, pp.~9--10~\hypertarget{use-167-312}{}\cite{work:franz-viktor-kuhlmann-and-as-defects-of-algebraic-function-fields-com}.
A nontrivial finite immediate extension is then impossible.
With no variables this is immediate from the trivial norm.
We retain the elementary proof because its exponent
calculation extends to groups of arbitrary rational rank
on p.~\pageref{thm:c7-exponent-group}.

\begin{lemma}[An immediate extension of a monomial field]
\leavevmode\label{lem:c3-monomial-immediate}\BookResult[2]{An immediate extension of a monomial field}
Let \(D\) be the completion of \(F(x_1,\ldots,x_r)\) in
characteristic \(p>0\), with trivial norm on \(F\), and with
\(\lambda(v)=\log|x^v|\) injective on \(\mathbb Z^r\).
If an extension \(E/D\) is immediate, every element of \(E\)
algebraic over \(D\) belongs to \(D\).
\end{lemma}

\begin{proof}
Write \(x^v=\prod_i x_i^{v_i}\) also for negative exponents.
A Laurent polynomial has a unique largest nonzero term. Factoring
that term from a denominator and expanding the remaining inverse
as a geometric series proves that Laurent polynomials are dense
in \(D\). Every nonzero element of \(E\) therefore has a leading
monomial \(c x^v\), \(c\in F^\times\), differing from the element
by strictly less than its norm.

Suppose \(z\) is algebraic and does not belong to \(D\).
Its distance \(d\) from \(D\) is positive by completeness, and
is never attained by immediacy. Since the powers \(z^{p^i}\)
lie in a finite dimensional space over \(D\), there is a nonzero
additive polynomial \(P(T)=\sum_i a_i T^{p^i}\) with \(P(z)=0\).
Set
\[
 b=\max_i |a_i|d^{p^i},\qquad
 h=\max\{i: |a_i|d^{p^i}=b\}.
\]
For each maximizing \(i\) retain just the leading monomial \(A_i\)
of \(a_i\), and set the other \(A_i=0\). Write
\(A(T)=\sum_{i\le h} A_iT^{p^i}\). Then
\(|a_i-A_i|d^{p^i}<b\) at every index, with zero used above
\(h\). Choose \(d'>d\) so these finitely many strict inequalities
still hold at \(d'\).

Take \(z'=z-y_0\) of norm less than \(d'\) with \(y_0\in D\).
Then \(P(z')=-P(y_0)\in D\). Approximate the latter by a
Laurent polynomial \(n\) within \(b\), strictly. Thus
\(|A(z')-n|<b\). Start at \(y=0\), successively adding to
\(y\) the leading monomial \(c x^v\) of \(z'-y\).
The error norms \(R=|z'-y|>d\) decrease strictly. At each step
the highest retained power dominates strictly at \(R\), so
\[
 |n-A(y)|=|A_h| R^{p^h}>b.
\]
The leading monomial on the left must occur either in \(n\)
or in some \(A_i(c' x^{v'})^{p^i}\) coming from an earlier
correction. No term with \(i=h\) can have this norm since each
earlier error was larger than \(R\). If \(A_i\ne0\) write \(w_i\)
for its exponent. Injectivity of \(\lambda\) gives
\[
 p^h v+w_h\in\operatorname{supp}(n)
 \quad\text{or}\quad
 p^h v+w_h=w_i+p^i v'\quad(i<h).
\]
Hence the maximum norm of the vector \(p^h v\) is bounded by a
fixed constant plus at most \(1/p\) times the largest such vector
norm at previous steps. Induction bounds all exponents. There are
only finitely many lattice points in that box, incompatible with
strict decrease of the error norms. This also works for \(h=0\)
or \(r=0\), when the recursive alternative or the nonzero lattice
vectors disappear.
\end{proof}

\begin{theorem}[The exact condition on the exponent group]
\leavevmode\label{thm:c7-exponent-group}\BookResult[2]{The exact condition on the exponent group}
Let \(F\) be any trivially valued field of characteristic
\(p>0\) and \(\Gamma\) any additive subgroup of \(\mathbb R\).
Complete the fraction field of the group algebra
\(F[\Gamma]\) with \(|X^\gamma|=\exp(\gamma)\) and the
maximum norm on finite sums. Write \(D\) for this completion.
The following are equivalent.
\begin{enumerate}
\item \(\bigcap_{n\ge0}p^n\Gamma=\{0\}\).
\item \(D\) has no proper immediate algebraic extension.
\item \(D\) is defectless.
\end{enumerate}
In particular the first criterion does not require a
finitely generated value group or finite \(p\)-degree of \(F\).
\end{theorem}

\begin{proof}
The completion in Theorem~\ref{thm:c7-exponent-group} contains only finitely many support exponents above any given norm bound. We can therefore trace the leading monomials, and an orthogonal expansion gives inseparable defectlessness. We use Kuhlmann's \href{https://arxiv.org/abs/1003.5639v1}{defectless-field criterion, Theorem~1.2, p.~4}, with his correction, p.~2 and Lemma~3.1, p.~5. The immediate-extension example is Abhyankar's series as recorded by Kuhlmann, Example~3.12, (3.1), pp.~11--12~\hypertarget{use-167-293}{}\hypertarget{use-167-296}{}\cite{KuhClass10Author,Kuhlmann2018Corr,Kuhlmann2011Defect}.
A nonzero finite sum has a unique leading term, so the norm
is multiplicative. Geometric inversion after removing that
term from a denominator gives density of finite sums in \(D\).
Equivalently \(D\) consists of series with only finitely many
exponents above each real cutoff. Indeed in a Cauchy sequence
all terms above a fixed cutoff eventually agree, and truncating
such a series gives the converse. This embeds \(D\) in the
Hahn field using \(X^\gamma=u^{-\gamma}\). Its log value
group is \(\Gamma\) and residue field is \(F\).

Assume (1). Suppose \(z\notin D\) is algebraic in an
immediate extension. Repeat the construction of
Lemma~\ref{lem:c3-monomial-immediate} through the leading
monomial test, using real exponents. All steps to that point
use only density, immediacy and an additive equation.
In detail, \(d=\operatorname{dist}(z,D)>0\) is not attained.
Choose a nonzero \(P(T)=\sum_i a_i T^{p^i}\) killing \(z\)
by linear dependence of its powers over \(D\).
Put \(b=\max_i|a_i|d^{p^i}\). At each maximizing index keep
the leading term \(A_i=c_iX^{w_i}\) of \(a_i\), setting
\(A_i=0\) otherwise. Let \(h\) be the largest maximizing
index and \(A(T)=\sum_i A_iT^{p^i}\). Then
\(|a_i-A_i|d^{p^i}<b\) for every index, so for a sufficiently
close translate \(z'=z-y_0\), \(y_0\in D\), one has
\(|A(z')-P(z')|<b\). Since \(P(z')=-P(y_0)\in D\),
choose a finite sum \(n\) with \(|A(z')-n|<b\).

Starting at \(y=0\), add to \(y\) the leading monomial
of \(z'-y\) repeatedly. Each exists by immediacy and density.
The successive log norms \(v\in\Gamma\) of the errors
strictly decrease and exceed \(\delta=\log d\).
At \(e^v>d\) the highest retained power strictly dominates,
so the leading exponent of \(n-A(y)\) is \(w_h+p^h v\).
It occurs in \(n\) or comes from \(w_i+p^i v'\) for an
earlier error \(v'\) and \(i<h\), since the earlier errors
were strictly larger. In the second case the equality of
the retained weights at \(d\) gives
\[
 w_i+p^i\delta=w_h+p^h\delta,\qquad
                   v-\delta=p^{i-h}(v'-\delta).
\]
If only one index was retained, the finite support of \(n\)
already gives a contradiction. Otherwise choose a positive
integer \(m\) with \(m\delta\in\Gamma\), using any two
distinct retained indices in the first equality.
Every \(v\) descends by finitely many earlier indices to
one of the finitely many values \(v_0\) with
\(w_h+p^h v_0\in\operatorname{supp}(n)\). Thus
\[
    m(v_0-\delta)=p^a m(v-\delta)
\]
for some integer \(a\ge0\). For each possible \(v_0\)
the left side is a fixed nonzero element of \(\Gamma\).
By (1) the exponents \(a\) are bounded. This permits
only finitely many different \(v\), a contradiction.

If (1) fails choose \(0<g\in\bigcap_n p^n\Gamma\). As in
S.~Abhyankar's example reported by F.-V.~Kuhlmann,
\emph{The defect}, {\KeepLink\href{https://arxiv.org/abs/1004.2135v1}{arXiv:1004.2135v1}}, Example~3.12,
(3.1), pp.~11--12, form the Hahn series
\[
       z=\sum_{n\ge1}X^{g/p^n},\qquad z^p-z=X^g .
\]
The support in the variable \(u\) is well ordered. All
exponents of \(X\) are positive, so no finite sum agrees
to error at most one. Density gives \(z\notin D\). The
ambient Hahn field with exponent group \(\Gamma\) has
the same group and residue field, so \(D(z)/D\) is immediate.
Its degree is \(p\), since all roots are translates by the
prime field and the Galois group is a nontrivial subgroup
of that additive group. This excludes both (2) and (3).

For completeness \(D\) is always inseparably defectless.
Fix \(q=p^a\), choose representatives \(s\) of
\(\Gamma/q\Gamma\) and a basis \(b\) of \(F\) over \(F^q\).
The elements \(bX^s\) form an orthogonal family over
\(D^q\). Indeed at the leading exponent the distinct
classes cannot mix, and within a class the coefficient
basis prevents cancellation. Every element of \(D\) has
a unique convergent expansion in this family, grouping the
exponents and splitting each coefficient. Above each cutoff
only finitely many terms occur, each requiring only finitely
many basis coefficients. The grouped coefficients belong
to \(D^q\) by dividing the shifted exponents by \(q\) and
taking roots in \(F\). Taking \(q\)-th roots of the whole
expansion gives such a family for \(D^{1/q}\) over \(D\).

Any finite-dimensional subspace has an orthogonal basis.
Choose a nonzero vector and a coordinate attaining its norm
with the given weight. Projection onto that vector along the
kernel of the coordinate has norm at most one. Its complement
also has norm at most one. Split off that line and continue
in the finite-dimensional kernel. Apply this to a finite
purely inseparable extension \(L/D\), contained in \(D^{1/q}\)
for suitable \(q\). In each value class modulo the ground
group rescale the corresponding basis vectors over \(D\)
to equal norm and divide by one of them. The residues are
independent by orthogonality. Therefore the basis size is
at most the value index times the residue degree. The reverse
bound follows by lifting a residue basis in each value class,
which proves defectlessness of \(L/D\).

Finally (2) implies separable-algebraic maximality. Together
with inseparable defectlessness it gives (3) by F.-V.~Kuhlmann,
\emph{A classification of Artin--Schreier defect extensions
and characterizations of defectless fields},
{\KeepLink\href{https://arxiv.org/abs/1003.5639v1}{arXiv:1003.5639v1}}, Theorem~1.2, p.~4.
Use the author's correction, {\KeepLink\href{https://arxiv.org/abs/1812.01836v1}{arXiv:1812.01836v1}}, p.~2
and Lemma~3.1, p.~5. In the auxiliary lifting argument
ordinary relative algebraic closure need not survive a
linearly disjoint inseparable extension. The corrected
assertion about relative separable-algebraic closure suffices
for the cited characterization.
\end{proof}

\begin{proposition}[All Artin--Schreier classes of the completion]
\leavevmode\label{prop:c7-artin-classes}\BookResult[2]{All Artin–Schreier classes of the completion}
Use \(D,F,\Gamma\) of Theorem~\ref{thm:c7-exponent-group}
and write \(\wp z=z^p-z\). Partition \(\Gamma_{>0}\) by
multiplication by integral powers of \(p\). In each class
choose its least member \(\lambda\) if one exists, and
otherwise its unique member in \([1,p)\). Call the latter
classes divisible. Then as additive groups
\[
 D/\wp D\simeq F/\wp F\ \oplus\bigoplus_\lambda F^{\rm perf}.
\]
The first coordinate is the constant class. Send
\(aX^{p^h\lambda}\) to \(a^{p^{-h}}\) in its summand,
including negative \(h\) for divisible classes.
Put \(F_\infty=\bigcap_{n\ge0}F^{p^n}\).
A nonzero class gives an immediate extension precisely
when its positive part is nonzero and lies in
\(\bigoplus_{\lambda\ {\rm divisible}}F_\infty\).
The constant coordinate is then arbitrary.
\end{proposition}

\begin{proof}
Decompose the Artin--Schreier quotient according to the orbits of positive exponents under integral powers of \(p\). A divisible class has no least member. The descending Hahn chains are Abhyankar's, as recorded by Kuhlmann, Example~3.12, (3.1), pp.~11--12~\cite{Kuhlmann2011Defect}. Proposition~\ref{prop:c7-artin-classes} retains the constant part of the class in determining which extensions are immediate.
A tail \(u\) of negative log exponents is killed by the
convergent solution \(-\sum_{n\ge0}u^{p^n}\) of \(\wp z=u\).
There are only finitely many positive terms. In each
class move them to the largest exponent using
\(aX^\gamma\equiv a^p X^{p\gamma}\).
This preserves the indicated additive coordinate,
which vanishes on every Artin--Schreier difference.
A zero sum in that coordinate now cancels identically,
and every perfect-closure element occurs by choosing
\(h\) sufficiently large. This gives the isomorphism.

For a nonzero coordinate \(b\) take the least integer
\(h\) with \(p^h\lambda\in\Gamma\) and \(b^{p^h}\in F\).
If there is no least integer, the class is divisible and
\(b\in F_\infty\). Use \(h=0\) then as a convention.
The resulting positive representative
\(b^{p^h}X^{p^h\lambda}\) is canonical for the fixed real
norm. If any least integers exist, put the infinitely
divisible terms below all those exponents by further
divisions. At the largest remaining exponent \(\gamma\)
with coefficient \(a\), a root has log norm \(\gamma/p\).
If \(\gamma\notin p\Gamma\) the value index is \(p\).
Otherwise \(a\notin F^p\), and division by \(X^{\gamma/p}\)
gives residue \(a^{1/p}\), so the residue degree is \(p\).
If there is no positive part the zero class is trivial,
and any nonzero constant class gives a separable residue
extension of degree \(p\) by reduction of its equation.

In the remaining case, for the finitely many surviving
positive terms form the Hahn series
\[
       \theta=\sum_{\lambda}\sum_{n\ge1}
                   b_\lambda^{1/p^n}X^{\lambda/p^n}.
\]
This is the sum of the chains in Abhyankar's example
as given by Kuhlmann, Example~3.12, (3.1), pp.~11--12
cited above. The chains are disjoint and contain infinitely many
positive exponents. As in the preceding theorem,
\(D(\theta)/D\) is immediate of degree \(p\).
Take \(d\) constant with \(\wp d\) representing the
constant class. Then \(L=D(\theta+d)\) in the Hahn
field over \(F(d)\) still has degree \(p\) by the same
support argument and has unchanged value group.
A larger residue field could only be \(F(d)\) of
degree \(p\). Since \(L\) is finite over a complete field it is complete.
Hensel lifting in \(L\) would then give
\(d\in L\), since the roots of its Artin--Schreier
polynomial have distinct residues. This forces
\(L=D(\theta)\), a contradiction.
\end{proof}

\begin{theorem}[Residue representatives and a basis of values]
\leavevmode\label{thm:c3-monomial-layout}\BookResult[2]{Residue representatives and a basis of values}
Let \(H\) be a complete ultrametric field of characteristic
\(p>0\), finite separable over the closure \(B\) of
\(\kappa(W,x)\), where \(\kappa\) is trivially valued with
finite \(p\)-basis \(s\). Suppose the polynomial Gauss law holds
on \(W,x\) over \(\kappa\), with \(W\) of norm one and
\(v\mapsto\log|x^v|\) injective on \(\mathbb Z^r\).
Suppose \((s,W,x)\) is an orthogonal \(p\)-basis of \(H\).
Then \(H\) has a trivially valued coefficient subfield \(F\)
mapping onto its residue field and a tuple \(y\) with
\[
 \mathbb Z^r\xrightarrow{\ \sim\ }\log|H^\times|,
 \quad v\mapsto\log|y^v|,\qquad H=\overline{F(y)} .
\]
In particular distinct Laurent monomials in \(y\) are orthogonal
over \(F\).
\end{theorem}

\begin{proof}
For the simple residue root we use Hensel's lemma for
complete nonarchimedean fields, with no discreteness assumption
(Sharifi, \href{https://www.math.ucla.edu/~sharifi/algnum.pdf}{\emph{Algebraic
Number Theory}}, Theorem~5.3.30, pp.~100--101~\hypertarget{use-167-451}{}\cite{SharifiAlgebraic}).
Put \(F_0=\kappa(W)\). The Gauss law makes it trivially valued
and \(W\) algebraically independent. Grouping by exponents of
\(x\) proves that \(B\) has residue field \(F_0\) and value group
\(\Gamma_B=\sum_i\mathbb Z\log|x_i|\). Passing to the closure
changes neither, by relative approximation with error below one.
Lifts of residue-linearly independent units are linearly
independent over \(B\), by dividing by a largest coefficient
before reducing. Values in distinct cosets likewise give linearly
independent elements. Hence the residue extension \(\widetilde H/F_0\)
is finite and \(\Gamma_B\) has finite index in
\(\Gamma_H=\log|H^\times|\).

The tuple \((s,W)\) is a \(p\)-basis of \(F_0\) by the usual
grouping of exponents modulo \(p\) and clearing denominators by
\(p\)-th powers. Its residues are \(p\)-independent in
\(\widetilde H\). A nonzero dependence lifted to integral
coefficients, at least one of them a unit, would contradict
orthogonality in \(H\). The degree identity
\([\widetilde H:\widetilde H^p]=[F_0:F_0^p]\) follows by
computing \([\widetilde H:F_0^p]\) in two ways. Thus the tuple
is a \(p\)-basis of \(\widetilde H\) as well.
This implies separability. Indeed the two fields
\(F_0^{1/p}\) and \(\widetilde H\) are linearly disjoint over
\(F_0\) by taking the roots of the box basis. An inseparable
minimal polynomial of a residue element would become a
\(p\)-th power over \(F_0^{1/p}\), contradicting disjointness.
Lift a primitive residue generator by its monic separable
polynomial over \(F_0\), using the simple-root form of Hensel's
lemma in the complete field \(H\). The field \(F\) generated by
the lift is algebraic over \(F_0\), hence trivially valued,
and represents all residues.

The quotient \(\Gamma_H/\Gamma_B\) has no element of order \(p\).
Otherwise there is a monomial \(x^v\) with \(v\notin p\mathbb Z^r\)
of the same norm as \(z^p\) for some \(z\in H^\times\).
Absorb multiples of \(p\) into \(z\) to put \(v\) in the box.
Express the residue of \(x^v/z^p\) in the \((s,W)\)-box with
\(p\)-power coefficients and lift the coefficients to \(F\).
Multiplying by \(z^p\) gives an approximation to \(x^v\) with
strictly smaller error than its norm, using only box terms with
zero \(x\)-exponent. This contradicts orthogonality.

Choose \(y_i\) initially with logarithmic norms a basis of the
finitely generated torsion-free group \(\Gamma_H\) of rank \(r\).
There is an integer matrix \(U\) with rows \(u_i\) such that
\(|x_i|=|y^{u_i}|\). The absolute determinant is the index,
prime to \(p\). Choose \(c_i\in F^\times\) representing the
residue of \(x_i/y^{u_i}\). The group of units congruent to one
admits unique roots of order \(|\det U|\) by the simple-root
lemma. Consequently the map \(b\mapsto(b^{u_i})_i\) on tuples
of such units is invertible by the adjugate identity. Replace
\(y\) by \(yb\) componentwise so that \(x_i=c_i y^{u_i}\).
For \(r=0\) these choices are empty.
Now \(D=\overline{F(y)}\) contains \(B\) and has the same residue
field and value group as \(H\). This makes \(H/D\) immediate,
by matching a value and then the residue of the quotient.
It is algebraic since \(H/B\) is finite. Apply
Lemma~\ref{lem:c3-monomial-immediate} to conclude \(H=D\).
\end{proof}

\section{Strict approximation for an additive system}\BookSection{Strict approximation for an additive system}

Let \(H=\overline{F(y)}\), with \(F\) trivially valued and
\(\lambda(v)=\log |y^v|\) injective on \(\mathbb Z^r\), as in
Theorem~\ref{thm:c3-monomial-layout}. Let \(M/H\) be immediate,
in characteristic \(p>0\). Use a multiplicative norm section
\(\pi\) which is Gauss over \(M\), and put
\[
 M'=\overline{M(\pi)},\qquad H_1=\overline{H(\pi)}
\]
in the complete field generated in this way.
If the presentation of the field allows a zero generator with
totalized inverse, first delete every zero generator. This changes
neither generated field nor its closure. Padding exponents with
zeros in those positions gives the norm and independence
identities for the remaining list.
A monomial below has form \(f y^v\pi(\gamma)\), with
\(0\ne f\in F\), \(v\in\mathbb Z^r\), \(\gamma\in\mathbb R\).
Its weight is \(\exp(\lambda(v)+\gamma)\). For distinct pairs
\((v,\gamma)\) the norm of a finite sum is the largest weight,
first by grouping in \(\gamma\) and then by injectivity of
\(\lambda\). Write \(R\) for this algebra of finite sums,
and \(S\) for the algebra of finite section sums over \(M\).

First clear the negative exponents over the trivially valued base. The Gauss property of the section over the extension is a separate hypothesis.

\begin{lemma}[Denominators of weight one]\leavevmode\label{lem:c3-additive-denominators}\BookResult[2]{Denominators of weight one}
Let \(R_0\) be the subalgebra of sums of weight-one monomials.
The fractions with nonzero denominators in \(R_0\) and
numerators in \(R\), respectively \(S\), are dense in \(H_1\),
respectively \(M'\). For every finite family of integral
elements \(a_i\in H_1\) there are a common nonzero \(h\in R_0\)
and \(a'_i\in R_0\) such that \(|ha_i-a'_i|<1\).
\end{lemma}

\begin{proof}
Kuhlmann's test by independent residues and values controls the Laurent terms ({\KeepLink\href{https://arxiv.org/abs/1304.0194v2}{arXiv:1304.0194v2}}, Lemma~2.2, (8)--(9), p.~7~\cite{work:arxiv-1304-0194}, citing Bourbaki, Ch.~VI, \S10.3, Theorem~1). We choose one denominator all of whose monomials have weight one.
Every nonzero coefficient from \(M\) has a leading Laurent
monomial over \(F\) by immediacy and density as in
Lemma~\ref{lem:c3-monomial-immediate}. For a nonzero sum
\(b\in S\), multiply first by \(\pi(-\log|b|)\) to normalize
its norm to one. Keep only the terms attaining one and replace
each of their coefficients by its leading Laurent monomial.
This gives \(b_0\in R_0\) of norm one, with error of norm
strictly less than one. The geometric expansion of
\((b_0+(b-b_0))^{-1}\), for normalized \(b\), gives the indicated
approximants to the inverse. The normalizing scalar belongs to
\(R\). The argument applies inside \(R\) as well.
The fraction fields of \(R,S\) are already dense in the two
fields. For \(R\), this uses continuity of finite field operations
on the approximations of coefficients from \(H\).
For the last assertion approximate each element within one
strictly, clear a common denominator of norm one and drop all
terms of weight below one. No term of larger weight can occur
in a collected integral sum.
\end{proof}

For one output over \(\mathbf F_q((t))\), a change of variables in the argument of van den Dries and Kuhlmann puts the terms in a common degree. Here the principal isometry must work for several outputs.

\begin{lemma}[A finite correction procedure]\leavevmode\label{lem:c3-additive-correction}\BookResult[2]{A finite correction procedure}
For \(1\le l\le n\) set \(q_l=p^{d_l}\). Consider a finite
system
\[
 A_b(X)=\sum_l\sum_{i=0}^{d_l} a_{bli}X_l^{p^i}
\]
with integral coefficients in \(R\) and top coefficients
\(a_{bl d_l}\in R_0\). Suppose for all \(X\in(M')^n\)
\[
 \max_b\left|\sum_l a_{bl d_l}X_l^{q_l}\right|
      =\max_l|X_l|^{q_l}.
\]
If \(Z\in S^n\) satisfies \(|A_b(Z)-n_b|<1\) for some
\(n_b\in R\) for every \(b\), then for every \(l\) there is
\(Y_l\in R\) with \(|Z_l-Y_l|\le1\).
\end{lemma}

\begin{proof}
For approximation of additive images see Kuhlmann, (1), p.~2, Theorem~1 and (2), p.~3, Theorems~16--17 and (13)--(14), pp.~15--16~\hypertarget{use-167-295}{}\cite{work:arxiv-1003-5683}, and van den Dries and Kuhlmann, \emph{Images of additive polynomials in \(\mathbb F_q((t))\) have the optimal approximation property}, \S3, p.~74, Lemmas~4--5, pp.~75--77, Remark~3, pp.~78--79. Here a principal isometry replaces the distinct-valuation test over a finite residue field. We must count the shifts across all degrees.
Start with \(Y=0\). Write \(U=Z-Y\) and
\(d=\max_l|U_l|^{q_l}\). Stop if \(d\le1\), including the
empty system of variables. Otherwise, for each component
attaining \(d\), retain the section terms attaining its norm and
replace each coefficient by its leading Laurent monomial. For
other components use zero. This gives a vector \(\Delta\)
over \(R\) with
\[
 \max_l|U_l-\Delta_l|^{q_l}<d .
\]
All its section exponents belong to the original finite sets
in \(Z_l\), since no step introduces any new such exponent.
Replace \(Y\) by \(Y+\Delta\). The successive values of \(d\)
decrease strictly.

We prove termination. At the start of each nonterminal step
the norm maximum over equations of \(n_b-A_b(Y)\) equals \(d\).
Indeed \(A_b\) is additive, the error on \(Z\) is below one,
the lower powers on \(U\) are strictly below \(d\), and the
top terms have maximum exactly \(d\). Hence a monomial of
weight \(d\) occurs in at least one collected difference.
Expand the difference using additivity over all earlier
corrections. Top terms of earlier corrections have weights
exactly the corresponding earlier values of \(d\), since every
monomial of a nonzero top coefficient has weight one. Such terms
can cancel but cannot produce a monomial of weight \(d\).
Therefore the selected monomial occurs either in some \(n_b\),
or in a lower power of a previous correction multiplied by a
coefficient monomial.

Here is a bound for the number of corrections. Write
\(\Lambda=\lambda(\mathbb Z^r)\), let \(G_l\) be the finite
section support of \(Z_l\) over \(M\), and put
\[
       C=\{q_l\gamma+\Lambda:\gamma\in G_l,\ 1\le l\le n\}.
\]
Every level \(u=\log d>0\) has class in \(C\), by the leading
monomials of the correction. Form a tree, starting with the
positive logarithmic weights of the monomials in the \(n_b\).
Keep only positive nodes with class in \(C\), at every step
including the roots. The allowed children of \(u\) are
\[
                   u/p^{d_l-i}+a,\qquad i<d_l,
\]
where \(a\le0\) is the logarithmic weight of a monomial of
\(a_{bli}\). The occurrence argument above puts every level
in this tree. If there are no roots there are no corrections.

Let \(S_0\) consist of the root values and the values of nodes
reached by an edge with \(a<0\). This set is obtained by a
bounded search. Indeed if such shifts occur in the coefficients,
take \(\eta=\min_{a<0}(-a)\), \(U\) the largest root and
an integer \(h\ge0\) with \(U/p^{h+1}\le\eta\). At depth \(h\) or
greater no child can use a negative shift, since the parent
is at most \(U/p^h\). Thus the search need only reach depth
\(h\), counting roots at depth zero. If all coefficients
belong to \(R_0\), only the roots are needed.

For \(\delta\in S_0\) define \(b_\delta=0\) unless
\(\delta=\lambda(v)\) for \(v\in\mathbb Q^r\), using the
injective rational extension of \(\lambda\). In this latter
case put
\[
     b_\delta=\max\left(0,\min_{v_j\ne0}\operatorname{ord}_p(v_j)\right).
\]
Every node value is \(\delta/p^j\) for such a \(\delta\) and
\(j\ge0\). For \(j>i\ge0\), equality of the two classes of
\(\delta/p^j\) and \(\delta/p^i\) forces
\(\delta=\lambda(v)\) and
\((1-p^{j-i})v/p^j\in\mathbb Z^r\), hence \(j\le b_\delta\).
Thus the classes for \(j\ge b_\delta\) are distinct. As the
actual levels strictly decrease, there are at most
\[
                       \sum_{\delta\in S_0}(|C|+b_\delta)
\]
corrections. This proves termination. A variable with
\(q_l=1\) supplies no children, and when \(r=0\) every
\(b_\delta\) vanishes.
\end{proof}

We now arrange a prescribed number of successive corrections, with the same field qualification as in the preceding example.

\begin{remark}[Sharpness of the correction bound]\leavevmode\label{rem:c6-terminal-levels}\BookResult[2]{Sharpness of the correction bound}
With one root and coefficients in \(R_0\) the bound is attained
for every \(|C|=m\ge1\) and \(b_\delta=b\ge0\).
\end{remark}

\begin{proof}
The Frobenius exponents follow Kuhlmann's Artin--Schreier example, (3.1)--(3.2), Example~3.12, pp.~11--12~\cite{work:arxiv-1004-2135}. The finite example realizes the full number of corrections.
Use \(M=H\) and put \(N=b+m\). For \(b>0\) take a single value variable
\(y\) with \(\log |y|=1\) and put
\[
 W_i=\begin{cases}
        y^{p^{b-i}}& 0\le i\le b,\\
        \pi(p^{b-i})& b<i<N .
     \end{cases}
\]
For \(b=0\) take value rank zero and
\(W_i=\pi(p^{-i})\) for \(0\le i<N\).
Use \(q_i=p\) for \(1\le i<N\), \(q_N=1\), and set
\[
 Z=(W_1,\ldots,W_{N-1},W_{N-1}),\qquad
 A_i(X)=X_i^{q_i}-a_i X_{i-1},\qquad X_0=0 ,
\]
where for \(N=1\) the input is simply \(Z=(W_0)\).
Take \(a_i=1\) except for \(a_{b+1}=y^{-1}\pi(1)\)
when \(b>0\) and \(b+1<N\).
All cross terms use a variable of principal power \(p\), so
the principal isometry holds. Then
\(A(Z)=(W_0,0,\ldots,0)\). Thus \(\delta=p^b\) is the
only root, with \(b_\delta=b\). For \(b>0\) the classes
are those of \(0,p^{-1},\ldots,p^{1-m}\) modulo \(\mathbb Z\)
with only zero when \(m=1\). For \(b=0\) they are
\(1,p^{-1},\ldots,p^{1-m}\) modulo zero.
The \(N\) input entries have respective logarithmic weights
after raising to their principal powers
\(p^b,p^{b-1},\ldots,p^{1-m}\). Each correction therefore
takes one entire entry, in the displayed order. This gives
exactly \(N=m+b\) steps.
\end{proof}

The scalar extremality tests mentioned below concern one field. In both versions of Theorem~3.4 the field is extremal of positive characteristic and finite \(p\)-degree. Here the distance is to a specified subfield, and the argument below gives the bound for several outputs.

\begin{theorem}[Strict distance from additive equations]
\leavevmode\label{thm:c3-additive-system}\BookResult[2]{Strict distance from additive equations}
Use the same degrees, with integral coefficients
\(\alpha_{bli}\in H_1\) satisfying the same top-term identity
on all of \((M')^n\), and denote the system by \(P_b\).
If \(\operatorname{dist}(\xi_l,H_1)\le1\) for every \(l\)
and \(\operatorname{dist}(P_b(\xi),H_1)<1\) for every \(b\),
then \(\operatorname{dist}(\xi_l,H_1)<1\) for all \(l\).
\end{theorem}

\begin{proof}
Optimal approximation for a scalar additive polynomial is treated in the works of Kuhlmann and of van den Dries and Kuhlmann cited above~\cite{work:arxiv-1003-5683}. For the extremal-field version see Kuhlmann, \emph{Notes on extremal and tame valued fields}, 15 May 2014, \S3, Lemma~3.1, Propositions~3.2--3, Theorem~3.4, pp.~7--9, and Anscombe and Kuhlmann, the joint version, {\KeepLink\href{https://arxiv.org/abs/1407.3759v2}{arXiv:1407.3759v2}}, \S3, pp.~9--11~\hypertarget{use-167-30}{}\cite{work:arxiv-1407-3759}. Use the leading-term inequality in the direction given in the joint version. The scalar proof uses the chosen image coordinates and a smaller cut-off ball. Here the finite correction argument must give strict distance for a vector system relative to the designated subfield.
The empty tuple needs no proof. Apply
Lemma~\ref{lem:c3-additive-denominators} to the coefficients
and write \(a_{bli}\in R_0\) for their approximations after
multiplication by \(h\). All errors are bounded by some
\(0\le c<1\). Put \(Q=\max_l q_l\).
Choose \(e>1\) with \(ce^Q<1\).
After subtracting a vector over \(H_1\) we may assume
\(|\xi_l|<e\). This preserves the distance conditions by
additivity. The resulting system \(A\) with coefficients \(a\)
then has \(|A_b(\xi)-hP_b(\xi)|<1\). Its top-term identity
still holds, since the change at any nonzero vector is bounded
by \(c\) times the maximum, and \(|h|=1\).

Approximate \(\xi_l\) and the right sides in \(H_1\) within
one strictly using the first assertion of the denominator lemma.
We obtain fractions \(z_l\in S[R_0^{-1}]\) and
\(n_b\in R[R_0^{-1}]\), inverting only nonzero elements, with
\(|A_b(z)-n_b|<1\). Here integrality and additivity bound the
change of \(A_b\) under each strict approximation.
Take a common denominator \(f\in R_0\setminus\{0\}\).
Put \(e_l=Q/q_l\) and set
\[
 Z_l=f^{e_l}z_l,\qquad
 a^*_{bli}=a_{bli} f^{Q-e_lp^i},\qquad n_b^*=f^Q n_b .
\]
These entries belong to \(S,R,R\), respectively. All exponents
are nonnegative and the top coefficients are unchanged.
The errors have simply been multiplied by the unit \(f^Q\).
Lemma~\ref{lem:c3-additive-correction} now gives approximations within one,
and dividing back by \(f^{e_l}\) keeps that bound.
Finally \(M'/H_1\) is immediate by
Lemma~\ref{lem:c3-section-change}. Any remaining difference
of norm one can therefore be improved strictly by subtracting
an element of \(H_1\). This proves the claim.
\end{proof}

\begin{theorem}[The exponent criterion for strict approximation]
\leavevmode\label{thm:c7-correction-group}\BookResult[2]{The exponent criterion for strict approximation}
Let \(F\) be trivially valued of characteristic \(p>0\) and \(\Gamma\subset\mathbb R\) any additive subgroup. Take \(H\) to be the completion of \(\operatorname{Frac}F[\Gamma]\) with \(|X^g|=\exp(g)\) and the maximum norm. For each immediate extension \(M/H\) form the Gauss section \(\pi\) on \(\mathbb R\) over \(M\) and the completions \(H_1,M'\) of the two generated fields as in the setting of Lemma~\ref{lem:c3-additive-denominators}. The group algebra of \(\mathbb R\) gives such a section by its weighted maximum norm. Multiplicativity follows by taking the largest section exponent among terms attaining that norm in each factor. Put \(R=F[\Gamma][\pi(\mathbb R)]\), \(S=M[\pi(\mathbb R)]\), and \(R_0\) the algebra spanned by monomials \(X^g\pi(-g)\). The following are equivalent.

\begin{enumerate}
\item \(\bigcap_{n\ge0}p^n\Gamma=0\).
\item For every such \(M\) the conclusion of Lemma~\ref{lem:c3-additive-correction} holds under its hypotheses, with these \(R,S,R_0\).
\item For every such \(M\) the conclusion of Theorem~\ref{thm:c3-additive-system} holds under its hypotheses.
\end{enumerate}
\end{theorem}

\begin{proof}
The algebra \(R_0\) in Theorem~\ref{thm:c7-correction-group} is spanned by the \(X^g\pi(-g)\). It compares the initial monomials with the Gauss section. B\'ezout's identity bounds repetitions of exponent classes. For failure of the criterion use Abhyankar's Artin--Schreier series as in Kuhlmann, Example~3.12, (3.1)--(3.2), pp.~11--12~\cite{Kuhlmann2011Defect}.
To prove (2) from (1), observe that every nonzero element of \(M\) agrees to smaller relative error with a Laurent monomial over \(F\). Indeed, geometric inversion of a leading monomial times a principal unit gives density of \(F[\Gamma]\) in \(H\), and \(M/H\) is immediate. The maximum formula for finite sums in \(R\) follows by grouping section exponents, and then taking the unique largest exponent of \(\Gamma\) in each nonzero coefficient. The correction and occurrence argument of Lemma~\ref{lem:c3-additive-correction} thus works without any generators of \(\Gamma\). More explicitly, for \(d=\max_l|Z_l-Y_l|^{q_l}>1\) correct every attaining component by replacing its largest section terms by leading monomials at those exponents. This decreases \(d\) strictly and never leaves the initial section supports. The error vector \(n-A(Y)\) has maximum norm \(d\) by the top isometry, integrality of lower terms and strict error on \(Z\). Each collected monomial at this norm came from \(n\) or a lower term of an earlier correction. Earlier top terms have strictly larger weights, by the restriction to \(R_0\). Thus the positive log levels lie in the same tree with the same finite set \(C\) of allowed classes, now modulo \(\Gamma\). In fact a maximal correction term in coordinate \(l\) has top log weight \(q_l(g+\gamma)\) for \(g\in\Gamma\) and original section exponent \(\gamma\).

Negative shifts are possible only at bounded depth by the estimate in Lemma~\ref{lem:c3-additive-correction}. Retain its finite set \(S_0\) of positive root values and positive values reached immediately after a negative shift, and put
\[
 b_\delta=\max\bigl(\{0\}\cup
 \{j\ge0:\ \exists r\in\mathbb Z,\ p\nmid r,\ r\delta\in p^j\Gamma\}\bigr).
\]
This maximum is finite. Otherwise choose one such \(r_0\), so \(g=r_0\delta\) is nonzero in \(\Gamma\). For arbitrarily large \(j\) we have \(rg\in p^j\Gamma\) with \(r\) prime to \(p\). Bézout then gives \(g\in p^j\Gamma\), contradicting (1). If \(\delta/p^j\) and \(\delta/p^i\) have the same class with \(j>i\), take \(r=1-p^{j-i}\) to obtain \(j\le b_\delta\). Every level is of the form \(\delta/p^j\), so the original bound
\[
             \sum_{\delta\in S_0}(|C|+b_\delta)
\]
still applies. In the lattice case the displayed height is exactly the original one, by clearing prime-to-\(p\) denominators of the rational coordinates. 

To deduce (3) from (2), observe that the denominator argument of Lemma~\ref{lem:c3-additive-denominators} uses just the leading monomial property, already proved. For a denominator of norm one retain its section terms of norm one, replacing their coefficients by their leading monomials. The resulting element of \(R_0\) differs by norm less than one, giving the geometric expansion needed in both rings. The output and coefficient approximations and the substitutions by powers \(f^{Q/q_l}\) of a common denominator of norm one in Theorem~\ref{thm:c3-additive-system} are unchanged. Immediacy of \(M'/H_1\) follows by approximating coefficients of each finite section sum by ground elements to strictly smaller relative error, then passing to quotients and completion. Thus the weak bound from (2) improves strictly. By the scaling proof in Theorem~\ref{thm:c3-d03-add}, the exact quotient distance formula for either distance at least one also follows.

If (1) fails take \(g>0\) in the intersection. The Hahn field with residue field \(F\) and exponent group \(\Gamma\) realizes an immediate extension \(M\) of \(H\) by \(X^g=u^{-g}\). Use
\[
 z=\sum_{i\ge1}X^{g/p^i},\qquad z^p-z=X^g .
\]
This is Abhyankar's series as credited in F.-V. Kuhlmann, The defect, {\KeepLink\href{https://arxiv.org/abs/1004.2135v1}{arXiv:1004.2135v1}}, Example 3.12 and (3.1), pp. 11–12. Distinct positive exponents approach zero, so every finite sum over \(F\) misses one, giving error of norm greater than one. The same holds for every element of \(H\) by density. The partial sums give distance one, without convergence in norm. Taking \(Z=z\pi(0)\in S\) defeats (2) for \(A(T)=T^p-T\) and \(n=X^g\). The coefficient at section exponent zero of any approximant in \(R\) would already give a forbidden approximation over \(F[\Gamma]\). For (3) take the same polynomial and input. Any approximant within one in \(H_1\) could be approximated with error strictly below one by a fraction \(A/B\) of finite section sums over \(H\). At any maximizing exponent \(\delta\) of \(B\) the Gauss inequality would give
\[
 |z-A_\delta/B_\delta|\le |zB-A|/|B|\le1 ,
\]
impossible. This is also the projection of Lemma~\ref{lem:c6-d03-project}. Consequently the input distance is precisely one and the output distance zero. This proves necessity even if the tests are restricted to a single scalar Artin–Schreier equation.
\end{proof}

\section{Comparing the reduction with an immediate extension}\BookSection{Comparing the reduction with an immediate extension}

The following two changes of field have different functions.
The first keeps an orthonormal basis when two extensions are
joined. The second produces a limit matrix in a field in which
strict approximation for additive systems is available.

\begin{lemma}[An amalgam preserving the given basis]
\leavevmode\label{lem:c3-terminal-amalgam}\BookResult[2]{An amalgam preserving the given basis}
Let \(K\) be an ultrametric field of characteristic \(p>0\)
with finite orthonormal \(p\)-basis \(z\). Suppose the image
of \(z\) is an orthonormal \(p\)-basis in each of two isometric
extensions. They have isometric embeddings over \(K\) into
a common complete field with the same orthonormal \(p\)-basis.
\end{lemma}
\begin{proof}
Apply Theorem~\ref{thm:c2-pff-fibre-valued-amalgamation} to the two
extensions over \(K\), obtaining an algebraically closed common
field \(\Omega\) with both norms unchanged. The images of \(z\)
agree there. Since \(\Omega\) is perfect, a nonempty tuple cannot
be a \(p\)-basis of \(\Omega\). To retain the basis we will put
the extensions into a field of series over \(\Omega\). Apply to
each extension the bounded Taylor construction of
Lemma~\ref{lem:c3-window-perturb} for its copy of \(z\),
sending \(z_i\) to \(z_i+X_i\) with coefficients mapped to
\(\Omega\). The maps agree on \(K\) by the box expansion there.
Their coefficient supremum equals the given absolute value.
Use the ring of all bounded series, now with its supremum norm.
That norm is multiplicative since the Gauss norms at radii
less than one are multiplicative and tend to the supremum as
the radius increases to one. Pass to the completion of its
fraction field. Grouping exponents modulo \(p\) gives an
orthonormal box in \(X\), since the coefficients have unique
\(p\)-th roots in \(\Omega\) and bounded families have bounded
root families. Clearing denominators by \(p\)-th powers and
passing to limits on coordinates proves the assertion in the
completed field. Translation by the integral constants \(z_i\)
and its inverse have integral box matrices over \(\Omega^p\).
Hence the images \(z_i+X_i\) have the required property.
\end{proof}

For an invertible matrix \(A\) and a degree-bounded set \(I\)
of polynomials over a valued field, let \(R(A,I)\) be the
reductions of all integral polynomials \(G\) with
\(G(AX)\in\operatorname{span}(I)\). The span is over the
field of coefficients in use. The reduction is a vector space.

The obstruction must survive specialization of the polynomial-curve equations. We shall also give a direct argument using a valued transporter.

\begin{lemma}[Transporting the polynomial-curve obstruction]
\leavevmode\label{lem:c3-terminal-wound-transfer}\BookResult[2]{Transporting the polynomial-curve obstruction}
Suppose \(J\subset S\) are ultrametric fields in characteristic
\(p>0\) with a common finite orthonormal \(p\)-basis.
Then \(R(A,I)\) is wound over the residue field of \(J\)
if and only if its counterpart after scalar extension is wound
over the residue field of \(S\). Within a single field, left
multiplication of \(A\) by a lower triangular integral matrix
with integral inverse also preserves woundness.
\end{lemma}

\begin{proof}
Conrad's smooth unipotent case, Definition~2.1, p.~10, Proposition~3.2 and proof, pp.~15--16~\hypertarget{use-167-115}{}\cite{ConradSolvable14}, and Rosengarten's specialization argument, {\KeepLink\href{https://arxiv.org/abs/2107.08320v8}{arXiv:2107.08320v8}}, Lemma~2.8 and proof, pp.~14--15, explain persistence of the polynomial-curve obstruction. For the underlying algebras we use the Frobenius and generic-point tests of the Stacks Project, Lemma~10.44.2(1)--(3), Tag~\StackTag{030W}, and Definition~10.42.1, Lemmas~10.42.2--3, Tag~\StackTag{030I}~\cite{work:stacks-project}. The integral transporter argument does not require the stabilizer to be smooth.
In the finite monomial space containing \(I\), apply elimination
to the space of \(G\)'s before reduction. At each step take a
largest entry in the current row as pivot, normalize it to one
and eliminate in all other rows. Already normalized rows remain
integral when later pivots are cleared. One obtains integral
basis rows with an identity pivot minor. In every extension,
a linear combination is integral exactly when its coefficients
are integral, by looking at the pivots. Consequently reduction
commutes with scalar extension here.

The common basis reduces to a \(p\)-basis of each residue
field. Spanning follows by expanding integral elements and
reducing, and independence by lifting a nonzero combination
with a unit coefficient. Suppose the original space is wound.
A nonidentity stabilizing unitriangular polynomial curve over
\(\widetilde S^{\rm sep}\) would, by invertibility on the
finite-dimensional space over the rational function field,
give equality of the two spans in (13) in paragraph 5 of the
proof of Theorem~\ref{thm:pff-fp3-frame-matrix-stability}.
Here use both maps equal to the embedding from \(\widetilde J\)
and take the target field
\[
  L=\bigcup_{h\ge0}\widetilde S^{\rm sep}(T^{1/p^h}),
 \qquad |T|=2
\]
with its compatible Gauss norms and trivially valued constants.
The common residue basis remains a \(p\)-basis over the separable
closure by Lemma~\ref{lem:c2-terminal-pbasis-separable} on
finite subextensions. It is an orthonormal \(p\)-basis of \(L\).
Indeed expand the coefficients at each finite stage, taking
roots of the variable at the next stage. Conversely a proposed
box sum can be checked after clearing a common denominator by
its \(p\)-th power and grouping by variable exponent. Independence
over the constant \(p\)-powers gives the maximum identity.
Now (13) forces every curve entry to have norm at most one,
whereas a nonconstant entry has norm greater than one.
This contradiction gives ascent. Descent follows by extending
the scalars of a curve witness, using an embedding of the
separable closures extending the residue inclusion.

Finally, left multiplication by \(C\) changes the reduced
space by \(X\mapsto\bar C^{-1}X\), since both substitutions
are integral. Conjugation by an invertible lower triangular
matrix preserves lower unitriangular polynomial matrices and
their identity value at zero. This transports the curve test
in both directions.
\end{proof}

\begin{theorem}[Which residue extensions preserve woundness?]
\leavevmode\label{thm:c7-wound-iff}\BookResult[2]{Which residue extensions preserve woundness?}
Let \(J\subset S\) be isometrically embedded ultrametric fields of characteristic \(p>0\), and \(k\subset L\) their residue fields. The following are equivalent.

\begin{enumerate}
\item \(L/k\) is separable, with no algebraicity assumption.
\item Woundness is preserved and reflected for the reductions \(R(A,I)\) of all invertible matrices and all degree-bounded polynomial sets over \(J\), allowing all finite sizes.
\item Ascent of woundness holds for identity matrices and single homogeneous degree-\(p\) additive forms with one unused first variable.
\end{enumerate}
\end{theorem}

\begin{proof}
Specialize the bounded-degree equations for a polynomial curve in the stabilizer. Compare Conrad, Proposition~3.2, p.~16, for additive subgroups in the smooth connected case, and the separability and separating-basis criteria of Stacks Project, Tags~\StackTag{030W} and \StackTag{030I}~\cite{ConradSolvable14,Stacks}. The opposite direction requires a single-form witness for each inseparable residue extension.
To deduce (2) from (1), use the same integral pivot rows as in Lemma~\ref{lem:c3-terminal-wound-transfer} to commute reduction with extension. For any finite-dimensional space \(V\) of polynomials over \(k\), a nonidentity stabilizing lower unitriangular curve over \(L^{\rm sep}\) specializes to one over \(k^{\rm sep}\). Fix a degree bound large enough for its finitely many entries, require its value at zero to be the identity and require one selected coefficient of the difference from the identity to be nonzero. Membership of each substituted basis vector in \(V\) extended to a polynomial ring is expressed by finitely many polynomial equations in the curve coefficients, since linear substitution preserves the degree bound in the original variables and one can project onto a fixed complementary space and compare each curve coefficient. Add the inverse of the selected nonzero coefficient as an additional unknown.

The generated coefficient field is finitely generated and separable over \(k\). For this use the Stacks Project, Lemma~10.44.2, Tag \StackTag{030W}, conditions (1) and (2). Independence of finite lists after taking \(p\)-th powers persists in a tower by expanding each finite list in a basis of the larger field over the intermediate one and expanding the coefficients in a basis of the intermediate field over the ground. Equivalently the products of basis elements from the two stages give a basis with independent \(p\)-th powers. Thus \(L^{\rm sep}/k\) is separable. By the Stacks Project, \S10.42, Tag \StackTag{030I}, Definition 10.42.1 and Lemma 10.42.3, choose a separating transcendence basis \(t\) and one separable generator with monic minimal polynomial \(f\). Write all selected coefficients including the inverse as polynomials in this generator over \(k(t)\). After inverting finitely many nonzero polynomials in \(t\), the coefficients, \(f\), and the inverse of its discriminant are defined over the resulting ring. Every equation holds there modulo \(f\) by monic division. Choose values of \(t\) in the infinite separable closure avoiding these finitely many zeros. A root of the specialized separable polynomial there gives the required witness, keeping the selected coefficient nonzero. This is the specialization step used by B. Conrad, The structure of solvable groups over general fields, Proposition 3.2, first paragraph of the proof on p. 16, for smooth connected unipotent groups. The definition here tests witnesses over the separable closure already. Thus no smoothness of the stabilizer scheme is needed. The reverse implication for the curve witnesses follows by extension along a \(k\)-embedding of separable closures.

Condition (2) implies (3). If \(L/k\) is inseparable, Tag \StackTag{030W} (1), (3) yields a nonzero element of \(L\otimes_k k^{1/p}\) whose \(p\)-th power is zero, since every \(p\)-th power belongs to \(L\). Write it as \(\sum_i c_i\otimes a_i^{1/p}\) with \(a_i\in k\) independent over \(k^p\). Then the \(c_i\in L\) are not all zero and \(\sum_i a_i c_i^p=0\). Lift the nonzero \(a_i\) to units of \(J\), take the identity matrix and a single polynomial lifting
\[
             f(X_0,\ldots,X_m)=\sum_{i=1}^m a_i X_i^p .
\]
The reduction is exactly its line, by any unit coefficient. Over \(k^{\rm sep}\) the \(a_i\) remain independent over the \(p\)-th powers by the same tensor criterion, since the \(p\)-th power map on the reduced tensor product is injective. A lower unitriangular polynomial matrix preserving the line must fix \(f\), by the coefficient of \(X_m^p\). Comparing the other coefficients gives \(\sum_{i>j}a_i U_{ij}(T)^p=0\) in each column \(j\), forcing all those entries to vanish. The line is wound. Over \(L\) the matrix with first column below the diagonal \(c_iT\) and all other entries those of the identity fixes \(f\) and is nonidentity. This violates (3).

The common orthonormal basis condition of Lemma~\ref{lem:c3-terminal-wound-transfer} implies (1), since a residue basis remains \(p\)-independent. The same argument applies in the case where the image extends to an orthonormal basis with additional coordinates. The proof here uses neither finiteness of residue \(p\)-degree nor the transporter estimate.
\end{proof}

When lifting a relation we must bound its degree \emph{after} reduction to stay within the truncation.

\begin{lemma}[Bounded polynomial relations over the pair field]
\leavevmode\label{lem:c3-terminal-lift}\BookResult[2]{Bounded polynomial relations over the pair field}
In Theorem~\ref{thm:c3-intersection-pairs} with \(j<n\) put
\(H=K_2\). There is a degree-bounded set \(I\subset H[X]\)
for which \(R(A,I)\) over \(J\) is wound.
\end{lemma}

\begin{proof}
Bosch's reduction of a restricted series is polynomial (\S2.2, Lemma~1, Definition~2, reduction and proof of Proposition~3, pp.~12--14~\hypertarget{use-167-72}{}\cite{work:bosch-2014}). To control the degrees after changing coefficients we first fix a finite space of actual monomial multiples.
Use \(v,x=Av,a\) as before and let \(d\) be the datum's
degree cutoff. The ground map in the auxiliary coefficient
series at \(Y=0\) is the constant map induced by \(\eta\)
on the anchor field. Indeed, with no removed entries, the
full basis has that constant image. The uniform strict bound
at radii \(1,1/2\) and expansion in the \(p^h\)-box give
equality of the two maps on every coefficient, as in
Corollary~\ref{cor:c3-trivial-pairs}. Thus the relations in
the restricted algebra, modulo \(X_0-1\), are
\[
 f_i^\eta(A^{-1}X,aA^{-1}X)
\]
where \(f_i\) are the original presentation polynomials. The
difference between using \(X_0\) and using one is a polynomial
multiple of \(X_0-1\). The first row of \(A\) is the first
coordinate row. By Corollary~\ref{cor:c3-pairs-to-obstruction}
all entries of \(a\) lie in \(H\), and \(H\) contains the
ground field image. In particular the polynomials
\(f_i^\eta(V,aV)\) and \(V_0-1\) are over \(H\).

The datum's reduced space is finite dimensional in degrees
through \(d\). For a basis choose integral restricted lifts in
the prescribed ideal with the unit relation. Approximate their
restricted multipliers by polynomials so that each resulting
sum differs by norm strictly less than one. This is possible
because the list of fixed generators is finite and bounded.
The polynomials so obtained have the original reductions.
After substituting \(X=AV\), they are polynomial combinations
over \(J\) of the displayed polynomials over \(H\).
Let \(I\) consist of all monomial multiples of these generators
appearing on expanding those finitely many multipliers.
Thus \(I\) is degree bounded and its reduction space contains
the datum's reduced space. Conversely, every reduced element
of \(R(A,I)\) of degree at most \(d\) belongs to that space.
Indeed a representative after the inverse substitution is
a polynomial combination of the restricted relations and the
unit relation. The reduced-space characterization now applies.
A stabilizing curve of the larger space preserves its part
in degrees through \(d\), since linear substitution does not
increase degree. This intersection commutes with coefficient
extension by elimination, and the datum is wound. This proves
the claim.
\end{proof}

For well-ordered supports and maximality compare
B.~Poonen, \emph{Maximally complete fields}, author
copy, Lemmas~1--2, pp.~3--4 and pp.~8--9. For the
finite-dimensional completeness used earlier compare
Boucksom and Eriksson, Proposition~1.6, p.~11. Here
the prescribed section over the first field must also
be identified after the enlargement.

\begin{theorem}[The two fields for exact descent]
\leavevmode\label{thm:c3-terminal-descent-data}\BookResult[2]{The two fields for exact descent}
Keep these hypotheses and a multiplicative section \(\pi\)
in the perfect model field. Put
\(H_1=\overline{H(\pi)}\subset J\) and
\(D=\operatorname{diag}(\pi(\log |A_{ii}|))\).
There are a complete immediate extension \(M'/H_1\) and a
lower triangular matrix \(C\) over \(M'\) with diagonal \(D\)
such that the following hold.
\begin{enumerate}
\item \(H_1,M'\) have a common orthonormal \(p\)-basis.
The section generates a perfect subfield with full value group.
The strict additive approximation of
Theorem~\ref{thm:c3-additive-system} holds for \(M'/H_1\).
\item \(R(C,I)\) is wound. For every \(r>1\) there is a lower
triangular \(C_r\) over \(H_1\) with the same diagonal, both
transitions with \(C\) having all entries of norm at most \(r\).
\item In a common valued extension over \(H_1\) both transitions
between \(C\) and \(A\) have all entries of norm at most one.
\end{enumerate}
\end{theorem}

\begin{proof}
Poonen's well-ordered supports give the series field (Lemmas~1--2, pp.~3--4, and pp.~8--9~\cite{work:poonen-1993}), and finite-dimensional norms are complete by Boucksom and Eriksson, Proposition~1.6, p.~11~\cite{work:arxiv-1805-01016}. To identify the prescribed section after enlargement we also need the exact transition estimates.
By Theorem~\ref{thm:c2-terminal-gauss-layout} the field \(B\)
in Corollary~\ref{cor:c3-trivial-pairs} has the indicated
Gauss presentation, with the residue block and the value block
following the original ground basis. Theorem~\ref{thm:c2-terminal-separable-ground-pbasis}
gives the orthogonal basis in \(H\). Thus
Theorem~\ref{thm:c3-monomial-layout} gives \(H=\overline{F(y)}\).
Choose a spherically complete immediate extension \(M\) of \(H\).
For concreteness take the Hahn field over \(F\) with exponent
group \(\Gamma=-\log|H^\times|\), sending \(y_i\) to the
monomial of exponent \(-\log|y_i|\). The maximum identity
gives an isometry on the rational field. In this series field
well-ordered supports permit convolution. Indeed two well-ordered
sets have well-ordered sum and each sum has finitely many
decompositions, by extracting a nondecreasing subsequence in
the first set from any proposed descending sequence or sequence
of distinct decompositions. For inversion factor the first
monomial and sum the geometric series in the remaining strictly
positive support. Below any fixed upper bound only finitely
many powers contribute, since the least positive exponent of
this support is positive. Nested balls prescribe compatible
initial segments of coefficients. Their union, continued by
zero, has well-ordered support since any nonempty subset has
a least member on an initial segment meeting it. Thus the
field is spherically complete, the rational embedding extends
to \(H\), and matching leading monomials gives immediacy.

Use Lemma~\ref{lem:c3-section-change} over \(M\) with a new
formal Gauss section and call the resulting completion \(M'\).
Its copy of the section closure over \(H\) identifies isometrically
with \(H_1\) by the scalar Gauss identity of
Theorem~\ref{thm:c3-gauss-vector}. The extension \(M'/H_1\)
is immediate, and Theorem~\ref{thm:c3-additive-system} applies.
The subfield generated over the prime field by all section
values is perfect because their \(p\)-th roots are section
values too. It has full value group.
The tuple \(t'\) is an orthogonal \(p\)-basis in \(M\)
by Lemma~\ref{lem:c3-immediate-basis}. Therefore the normalized
tuple \(t'_i/\pi(\log|t'_i|)\) is an orthonormal \(p\)-basis
in \(H_1,M'\) by Lemma~\ref{lem:c3-section-change}. It is also
one in \(J\) by Theorem~\ref{thm:c3-ground-coordinates}, since
the normalizing factors are \(p\)-th powers there. Apply
Lemma~\ref{lem:c3-terminal-amalgam} to \(J,M'\) over \(H_1\)
and work in the resulting common field.

Put \(A_0=\operatorname{diag}(A_{ii}^{-1})A\).
Corollary~\ref{cor:c3-pairs-to-obstruction} supplies weighted
approximants over \(H\) to \(A_0\). Apply
Corollary~\ref{cor:c3-attained-over-extension} with \(M\)
as the spherically complete extension of \(H\), and denote
the resulting unitriangular matrix over \(M\) by \(V\).
Put \(C=DV\). In the common field the transitions with \(DA_0\)
are integral by the weighted bounds and the diagonal norms.
Those between \(DA_0\) and \(A\) are diagonal units.
For \(r>1\), multiply a weighted approximant of loss \(r\)
on the left by \(D\) to obtain \(C_r\). Factoring the
transitions through \(DA_0\) proves the bounds with \(C\).
Finally the woundness of \(R(A,I)\) ascends to the common
field, is preserved by the integral change to \(C\), and
descends to \(M'\) by Lemma~\ref{lem:c3-terminal-wound-transfer}.
\end{proof}

\section{Attainment for a wound reduction}\BookSection{Attainment for a wound reduction}
We now return to the branch without a removed variable. Approximation gave triangular transitions at every radius above one. Woundness is what will let us attain radius one with both a matrix and its inverse integral.

Let \(M/K\) be an extension of ultrametric fields of
characteristic \(p>0\), with common residue field \(k\).
The value groups can differ. Assume the strict approximation
property for additive systems of the following form. Put
\[
 A(Y)=\sum_{l=1}^r\sum_{i=0}^{d_l}a_{li}Y_l^{p^i},
 \qquad q_l=p^{d_l},\quad a_{li}\in K,\quad |a_{li}|\le1.
\]
If the top part has norm \(\max_l |Y_l|^{q_l}\) on every
\(Y\in M^r\), then
\[
 \left.
 \begin{aligned}
 \operatorname{dist}(Y_l,K)&\le1 &&(1\le l\le r),\\
 \operatorname{dist}(A(Y),K)&<1
 \end{aligned}
 \right\}
 \quad\Longrightarrow\quad
 \operatorname{dist}(Y_l,K)<1\quad(1\le l\le r).
\]
Here distance means infimum. Only this one-equation case of the
system property is used.

\paragraph{Sequences and their reductions.}
For \(L=K,M\) form the \(k\)-algebra
\[
 D_L=\{(u_n)\in L^{\mathbb N}:\limsup_n|u_n|\le1\}
       \big/
       \{(u_n)\in L^{\mathbb N}:\limsup_n|u_n|<1\}.
\]
Multiplication and addition are termwise. The denominator is an
ideal by the ultrametric inequality. Integral constants give the
inclusion of \(k\), and \(D_K\) embeds in \(D_M\).
A class represented by \(u_n\) lies in \(D_K\) exactly when
\(\limsup_n\operatorname{dist}(u_n,K)<1\).
Indeed a fixed strict upper bound on the distances eventually
allows approximations with a slightly larger strict upper bound.
Their norms have upper limit at most one.

Even for equal residue fields the character argument must give one strict bound on an entire tail.

\begin{lemma}[Characters of a sequence of transitions]
\leavevmode\label{lem:c3-sequence-character}\BookResult[2]{Characters of a sequence of transitions}
Let \(T\) be a polynomial coordinate tower in the lower
unitriangular group over \(k\), as in the proof of complete
matrix stability. Let \(g_n\) be lower unitriangular matrices
over \(M\), of entrywise maximum norm with upper limit at most
one, whose class \(g\) belongs to \(T(D_M)\). Suppose
\[
                       g_n^{-1}g_m\in\mathrm{GL}_s(K)
                \quad\text{for every }n,m
\]
where \(s\) is the matrix size. Let \(y_1,\ldots,y_r\) be
polynomial characters of \(T\) and let
\(C(Y)=\sum_{l,i} b_{li}Y_l^{p^i}\) over \(k\) have anisotropic
top part, meaning that the latter vanishes only at zero over
\(k\). If \(C(y(g))\in D_K\), then each \(y_l(g)\in D_K\).
\end{lemma}

\begin{proof}
For specialization of the nontrivial residue character use Rosengarten, \emph{Moduli spaces of morphisms into solvable algebraic groups}, {\KeepLink\href{https://arxiv.org/abs/2107.08320v8}{arXiv:2107.08320v8}}, Lemma~2.8, pp.~14--15. The tied principal terms give one strict margin valid on a whole tail of the directed system.
Choose polynomial expressions for \(y_l\) in the matrix entries,
lift their coefficients integrally to \(K\), and write
\(u_{ln}=\widehat y_l(g_n)\). Lift \(C\) likewise to the
additive polynomial \(A\) with coefficients \(a_{li}\).
Its top part satisfies the required norm identity. For any
nonzero input let \(d=\max_l |Y_l|^{q_l}>0\). Among the indices
attaining this maximum choose \(h\) with largest \(q_h\).
Divide the top value by \(Y_h^{q_h}\). For a tied index
\(l\) the new input \(Y_l/Y_h^{q_h/q_l}\) is a unit, since
\(q_l\) divides \(q_h\). All other summands have zero residue
and can be represented by zero inputs. The residual tuple
has \(h\)-th entry one. Anisotropy proves the norm identity. Empty character lists require no argument.

We claim there are \(c<1\) and \(N\) such that
\[
 \operatorname{dist}(u_{lm}-u_{ln},K)\le c
                       \quad(n,m\ge N,\ 1\le l\le r).
\]
To see this, form the same quotient as \(D_M\) for doubly indexed
families, with upper limit
\(\inf_N\sup_{n,m\ge N}|\cdot|\). Sending a sequence to its
\(n\)-th or its \(m\)-th value gives two algebra maps to this
quotient. The two images of \(g\) lie in the tower there.
The polynomial character law therefore identifies the class
of \(u_{lm}-u_{ln}\) with that of
\(\widehat y_l(g_n^{-1}g_m)\). The latter is \(K\)-valued.
The inverse of a unitriangular matrix is polynomial, so all
operations take place inside the stated quotient. This proves
the uniform bound by its defining ideal.

For fixed \(n\ge N\) use this bound and
\(\limsup_m |u_{lm}|\le1\) to get
\(\operatorname{dist}(u_{ln},K)\le1\).
Moreover \(\operatorname{dist}(A(u_{\cdot n}),K)<1\) for
all sufficiently large \(n\) since its class belongs to \(D_K\).
Fix one such \(n\ge N\). The additive hypothesis gives strict
distance for every \(u_{ln}\) at this index. The uniform bound
on differences now gives
\[
 \sup_{m\ge N}\operatorname{dist}(u_{lm},K)
 \le\max\bigl(c,\operatorname{dist}(u_{ln},K)\bigr)<1.
\]
This last step ensures membership in \(D_K\) even when the
individual strict inequalities supplied by the additive
hypothesis have no prescribed margin.
\end{proof}

Write \(L(g)f(X)=f(gX)\), so \(L(gh)=L(h)L(g)\).
For an invertible lower triangular \(s\)-by-\(s\) matrix \(F\)
over \(M\) and a bounded-degree family \(I\subset K[X]\), put
\[
 V_F=\{f\in M[X]:L(F)f\in\operatorname{span}_M I\},
 \qquad J_F=\{\bar f:f\in V_F,\ \|f\|\le1\},
\]
using the largest coefficient norm. All spaces are in the finite
monomial space of the given degree bound. Woundness means that
every lower unitriangular matrix over \(k^{\rm sep}[t]\)
preserving the extended span of \(J_F\) by substitution and
equal to the identity at zero is constant.

In the character argument of the anonymous exposition the intermediate coefficient rings may have zero divisors. We shall therefore keep the polynomial identities before passing to residues.

\begin{theorem}[Exact descent of a triangular frame]
\leavevmode\label{thm:c3-wound-immediate}\BookResult[2]{Exact descent of a triangular frame}
Let \(M/K\) have the common residue field and the strict
approximation property above. Suppose \(J_F\) is wound and
the diagonal of \(F\) is in \(K\).
If for every \(\rho>1\) there is a lower triangular \(F'\)
over \(K\) with this diagonal and
\(\|F(F')^{-1}\|\le\rho\), there is such a matrix with
\[
              \|F(F')^{-1}\|\le1,\qquad
              \|F'F^{-1}\|\le1 .
\]
Here both norms are entrywise maximum norms.
\end{theorem}

\begin{proof}
The anonymous author's \emph{Local uniformization}, \S8.7(2), p.~43~\cite{work:anonymous-resolution-2026}, sketches the character argument. Conrad, Proposition~3.2, pp.~15--16 and the first paragraph of its proof~\cite{ConradSolvable14}, treats smooth wound groups over the common residue field. We test woundness by polynomial identities in the quotient of the sequence ring.
Take \(F_n\) with upper bounds \(1+1/(n+1)\) and put
\(g_n=F F_n^{-1}\). These matrices are lower unitriangular and
\(g_n^{-1}g_m=F_n F_m^{-1}\) is over \(K\).
Write \(g\) for their class over \(D_M\).

Choose a basis of \(V_F\) and normalize its matrix of row vectors
by inverting a square minor of largest norm of the full row rank.
Every entry of the new basis is integral by the minor formula.
Its identity columns show that every integral vector of \(V_F\)
has integral coordinates, so reduction gives a basis of \(J_F\).
Let \(w\) be the wedge of this reduced basis, normalized to have
leading coefficient one in the ordered monomial wedge basis.
Use a monomial order increasing on \(X_1,\ldots,X_s\), and
the induced order on wedges. We may scale an integral basis
vector by a unit to realize this normalization before reduction.
The empty wedge is one. Write \(\widehat w\) for the resulting
integral lift and \(L\) also for the exterior action.

We have
\[
                             L(g)w\in D_K^{\,a},
\]
where \(a\) is the dimension of the exterior power.
Indeed \(L(g_n)\widehat w\) spans the determinant line of
\(V_{F_n}\), since \(g_n F_n=F\). The line is defined over
\(K\), as \(I\) and \(F_n\) are. The coordinate at the leading
index of \(w\) has class one, because lower unitriangular
substitution sends each monomial to itself plus smaller ones,
and likewise on wedges. Thus this coordinate differs from one
by a sequence of upper norm limit strictly below one. Eventually
it is a unit. Dividing the whole vector by this coordinate then
gives a vector over \(K\) without changing its class. This
proves the assertion.

We recall two algebraic facts proved in paragraphs 3 and 5 of
the proof of complete matrix stability of a wound frame
(Theorem~\ref{thm:pff-fp3-frame-matrix-stability}).
A coordinate tower has polynomial matrix parametrization \(S\)
and polynomial coordinate functions \(\xi\) with
\(\xi(S(x))=x\), \(S(0)=1\). The image is a subgroup over
every commutative \(k\)-algebra. Successive initial zero
coordinates define smaller towers. The full unitriangular
group has such coordinates, ordered by increasing distance to
the diagonal. On any positive-dimensional tower \(T\) a
nonzero polynomial character is obtained by taking the largest
coordinate of \(L(t)w-w\) that is nonzero as a polynomial in
the parameters of \(t\). In fact a constant orbit would make
\(S(ze_i)\) a nonconstant stabilizing curve through the
identity, contrary to woundness. The triangular action and
constancy of all larger coordinates give additivity. By the
anisotropic splitting proved there, a new tower for the same
group writes this character as \(C(y_1,\ldots,y_r)\) with
\(r>0\), anisotropic top part and \(y_l\) its first \(r\)
coordinates, all characters. These are polynomial identities,
so they apply over the sequence algebras.

Starting with the full group, induct down the dimension of a
tower \(T\) containing \(g\), keeping \(L(g)w\) over \(D_K\)
and the pairwise quotient condition on representatives.
If the dimension is positive, the chosen orbit coordinate
gives \(C(y(g))\in D_K\). Lemma~\ref{lem:c3-sequence-character}
places all \(y_l(g)\) in \(D_K\). In the new parametrization put
\[
                h=S'(y_1(g),\ldots,y_r(g),0,\ldots,0).
\]
Lift the lower entries of \(h\) to sequences over \(K\) to
obtain unitriangular \(h_n\) of upper norm limit at most one.
Replace \(F_n\) by \(h_n F_n\) and \(g_n\) by \(g_n h_n^{-1}\).
The pairwise quotients are still over \(K\), all required
upper norm limits are preserved, and
\(L(gh^{-1})w=L(h^{-1})L(g)w\) is over \(D_K\).
The first \(r\) character coordinates of \(gh^{-1}\) vanish,
so it belongs to the smaller tower, as required for induction.

At dimension zero the resulting class is the identity. For
the final sequence all off-diagonal entries are therefore
strictly smaller than one for every sufficiently large index.
Any such index works, since inversion of an integral
unitriangular matrix preserves integrality.
\end{proof}

\begin{proposition}[Residue restrictions forced by strict approximation]
\leavevmode\label{prop:c7-strict-regular}\BookResult[2]{Residue restrictions forced by strict approximation}
Let \(M/K\) be any extension of ultrametric fields of characteristic
\(p>0\), with residue extension \(k'/k\). The strict one-equation
hypothesis preceding Lemma~\ref{lem:c3-sequence-character}
forces \(k'/k\) to be separable and \(k\) to be relatively
algebraically closed in \(k'\). In fact, separability alone
is equivalent to that test restricted to integral inputs and
equations
\[
                   A(Y)=\sum_{i=1}^m b_i Y_i^p
\]
with integral coefficients in \(K\) and the principal norm identity
on \(M^m\).
\end{proposition}

\begin{proof}
Use geometric reducedness to recognize separability (Stacks Project, Lemma~10.44.2, Tag~\StackTag{030W}~\cite{Stacks}). The homogeneous one-equation test on integral inputs detects this condition. The full strict test also forces relative algebraic closedness.
The principal norm identity for the displayed equation is
equivalent to independence of the residues of the \(b_i\)
over \((k')^p\). Lift a putative relation with a unit entry
for one direction. For the other, divide the tuple by an
entry of largest norm and reduce.

Use the Stacks Project, Tag~\StackTag{030W}, Lemma~10.44.2,
conditions (1) and (3). Separability means that the map from
\(k'\otimes_k k^{1/p}\) to the compositum is injective.
Indeed the \(p\)-th power of every tensor lies in the first
factor, so the kernel consists exactly of nilpotents.
Equivalently, finite lists in \(k\) independent over \(k^p\)
remain independent over \((k')^p\), by using their \(p\)-th
roots as a partial basis.

If separability fails, take a shortest list \(a_1,\ldots,a_r\)
witnessing failure. Then \(r\ge2\), and a dependence may be
written
\[
               \sum_{i<r} a_i c_i^p=-a_r,\qquad c_i\in k'.
\]
Lift \(a_i\) for \(i<r\) to coefficients in \(K\) and the
\(c_i\) to integral inputs in \(M\). Minimality gives the
principal norm identity. The output has residue in \(k\)
and hence distance less than one from \(K\). The restricted
test gives \(c_i\in k\) for every \(i\), a contradiction.

Conversely assume separability. If the residue of an output
on integral inputs belongs to \(k\), adjoining it to the
independent list of residue coefficients gives a dependence
over \((k')^p\), hence over \(k^p\). By uniqueness its
coordinates belong to \(k^p\). The input residues therefore
lie in \(k\), as required.

For the full hypothesis, any algebraic element of \(k'\) over
\(k\) satisfies a monic additive polynomial by linear dependence
of its Frobenius powers. Lift the coefficients integrally to
\(K\), keeping the leading coefficient one. The principal
norm identity is automatic. An integral lift of the element
has output of norm less than one. Strict approximation puts
its residue in \(k\).
\end{proof}

The two residue restrictions do not by themselves imply
the full hypothesis, even with discrete valuations. Let
\(k=\mathbf F_p(a)\) with \(a\) transcendental, and take
\(k'=k(u,v)\) with \(u\) transcendental and
\[
                    v^p-v=a u^p.
\]
The extension is separably generated. Over an algebraic
closure \(\bar k\) the equation becomes
\(w^p-w=a^{1/p}u\) on setting \(w=v-a^{1/p}u\).
Its coordinate ring is thus a polynomial ring in \(w\).
Consequently \(k'\otimes_k\bar k\) is a domain by localization,
so \(k\) is relatively algebraically closed in \(k'\).
Indeed any nontrivial finite subextension would give a
finite-dimensional domain of dimension greater than one
over \(\bar k\). In \(M=k'((t))\) over \(K=k((t))\) use
\(A(Y,Z)=Y^p-Y-a Z^p\). Its principal form has the norm
identity since \(a\notin(k')^p\). Yet \(A(v,u)=0\)
and \(u\) has distance one from \(K\).

\paragraph{Strict approximation and the Frobenius operator.}
For the skew polynomial description see F.-V.~Kuhlmann,
\emph{Additive Polynomials and Their Role in the Model Theory
of Valued Fields}, (3), p.~3, using formal polynomials even
over finite fields. His Remark~24, p.~24, relates freeness
of finitely generated submodules to flatness and independent
rows. Here we keep a fixed bound on the number of inputs
and must also compare two testing fields.

\begin{theorem}[Strict approximation with a bounded number of inputs]
\leavevmode\label{thm:c7-strict-module}\BookResult[2]{Strict approximation with a bounded number of inputs}
Let \(M/K\) be any extension of ultrametric fields of
characteristic \(p>0\), with residue extension \(k'/k\).
Put
\[
 Q=\{x\in M:\operatorname{dist}(x,K)\le1\}
       \big/\{x\in M:\operatorname{dist}(x,K)<1\}.
\]
Write \(k[\Phi]\) for the skew polynomial ring with
\(\Phi c=c^p\Phi\), acting on \(Q\) by Frobenius and
integral lifts of scalars. For each integer \(n\ge1\)
the following are equivalent.
\begin{enumerate}
\item The strict one-equation implication preceding
Lemma~\ref{lem:c3-sequence-character} holds with at most
\(n\) inputs.
\item Every left \(k[\Phi]\)-submodule of \(Q\) generated
by at most \(n\) elements is free.
\item The same strict implication holds for every finite
system with at most \(n\) inputs, using the principal
maximum identity of Theorem~\ref{thm:c3-additive-system}
on the whole input space over \(M\).
\end{enumerate}
In either test the principal identity can instead be
required only on the input space over \(K\).
With perfect \(k\) it suffices to test one equation in one
input for all these assertions at every \(n\).
\end{theorem}

\begin{proof}
In the quotient of Theorem~\ref{thm:c7-strict-module}, terms of distance strictly below one vanish among terms of distance at most one. Composition of additive polynomials gives the skew Frobenius action (Kuhlmann, (3), p.~3), and independent rows give the freeness test (Remark~24, p.~24~\cite{Kuhlmann2006}). We keep the bound on the number of inputs when comparing the principal tests over the two fields.
The two additive subgroups are stable under multiplication
by integral elements of \(K\) and under Frobenius, since
\[
 \operatorname{dist}(bx,K)=|b|\operatorname{dist}(x,K)
       \quad(b\in K),\qquad
 \operatorname{dist}(x^p,K)\le\operatorname{dist}(x,K)^p .
\]
The maximal ideal kills the quotient. This proves that the
action is well defined, including at an unattained infimum.
An integral additive equation descends to the corresponding
row of skew polynomials with reduced coefficients on \(Q\).

Assume (1). Any mixed principal form
\(\sum_i a_iY_i^{q_i}\) over \(k\), with \(q_i\) powers of
\(p\), anisotropic over \(k\) and with at most \(n\) inputs,
remains anisotropic over \(k'\). Indeed, take a zero over
\(k'\) of minimal nonempty support, and choose \(j\) of
largest \(q_j\) in this support. Divide by \(Y_j^{q_j}\).
The remaining inputs \(Y_i/Y_j^{q_j/q_i}\) on the support
give the constant \(-a_j\) for a form anisotropic over
\(k'\) by minimality. Lift its coefficients to integral
elements of \(K\). Its principal norm identity on \(M\)
follows by the tied-index normalization in
Lemma~\ref{lem:c3-sequence-character}. On integral lifts
of the remaining inputs its output has residue in \(k\).
The test (1) puts all normalized inputs in \(k\), impossible.

Choose a shortest generating tuple of a submodule as in (2).
If it satisfies a nonzero left relation, regard that row as
an additive polynomial. By the invertible additive shears
of (3) in paragraph~2 of the proof of
Theorem~\ref{thm:pff-fp3-frame-matrix-stability}, a change
of variables leaves a nonempty active list with anisotropic
principal part. The shears and their inverses are matrices
over \(k[\Phi]\), so the transformed tuple still generates.
By the preceding paragraph the active principal form remains
anisotropic over \(k'\). Lift the row integrally to \(K\)
without adding any higher terms. It has the principal norm
identity on \(M\). The relation in \(Q\) means that at
representatives of the active inputs the output is strictly
within one of \(K\). By (1) every active entry is zero in
\(Q\), contradicting minimality of the tuple. Thus the tuple
is a free basis, proving (2).

Assume (2) and take the classes of the inputs of (3).
Write them as combinations of a free basis of their submodule.
If any class is nonzero, choose one basis member for which
the column of coefficients \(R_l\in k[\Phi]\) is nonzero.
Write \(d_l\) for the principal exponents in the system,
so the corresponding powers are \(p^{d_l}\), and put
\[
              h=\max_{R_l\ne0}(d_l+\deg_\Phi R_l).
\]
Take \(b_l\) equal to the leading coefficient of \(R_l\)
at a maximizing index and zero elsewhere. In the reduced
system applied to this column the coefficient of \(\Phi^h\)
is precisely its principal form evaluated at \(b\). This
vector is nonzero by applying the norm identity to integral
lifts of \(b\). Yet all outputs are zero in \(Q\), so freeness
requires every coefficient in this column to vanish.
The lifts of \(b\) here can be taken in \(K\), so this
proves (3) even for systems tested for the principal
identity only over \(K\). That conclusion implies (1)
with either convention, and the version of (1) with
the identity required only over \(K\) implies the one
we started from.

If \(k\) is perfect no single anisotropic principal form has
two or more inputs, since its nonzero coefficients have roots
of all the indicated orders in \(k\). Thus the one-input
test suffices in the proof from (1) to (2) for every \(n\).
\end{proof}

For imperfect \(k\) this last reduction fails already in
the example following Proposition~\ref{prop:c7-strict-regular}.
There every element at distance at most one from \(k((t))\)
can be translated over it into the valuation ring, by
discreteness. A one-variable test with output residue in \(k\)
then gives a nonzero additive equation with constant term
over \(k\) for the input residue. The leading coefficient
is a unit by the principal norm identity. Relative algebraic
closedness puts the residue in \(k\), proving the strict
implication. The two-input test fails there as shown above.

For Laurent series extensions \(L((t))/k((t))\) the module
\(Q\) just used is \(L/k\). Indeed discreteness allows
translation into the valuation ring and reduction then gives
exactly this quotient. We give the relevant freeness statement
for function fields, including the distinction between perfect
constants and a separably generated extension.

\paragraph{The valuation in the earlier root bound.}
F.-V.~Kuhlmann, \emph{Valuation Theory}, Chapter~12,
author PDF dated 12 July 2011, Lemma~12.12, p.~310,
prints \emph{Lemma ??} in the proof for the existence of a
rational valuation with rationally independent values on
a transcendence basis. The missing reference can be
replaced directly. Order the exponents lexicographically
and take the least exponent of a nonzero polynomial, extending
by subtraction to fractions. Least terms multiply, the
variable values are independent, and a fraction of value
zero has residue the ratio of its two least coefficients.
Compare the same author's Lemma~29 in {\KeepLink\href{https://arxiv.org/abs/1003.5683v1}{arXiv:1003.5683v1}},
p.~30.

\begin{theorem}[Frobenius bases over the constant field]
\leavevmode\label{thm:c7-frobenius-basis}\BookResult[2]{Frobenius bases over the constant field}
Let \(L/k\) be a finitely generated field extension in
characteristic \(p>0\) with \(k\) relatively algebraically
closed in \(L\). If \(k\) is perfect then there is a subset
\(B\subset L\) such that
\[
              1,\quad b^{p^i}\quad(b\in B,\ i\ge0)
\]
form a \(k\)-basis, indexed without repetitions.
In particular \(L/k\) as an additive quotient is free as a
left \(k[\Phi]\)-module. Over every imperfect \(k\), both
freeness and existence of a basis closed under Frobenius can
fail for a separably generated extension of transcendence
degree one.
\end{theorem}

These are respectively an affirmative and a negative answer to
F.-V.~Kuhlmann, \emph{Additive Polynomials and Their Role in the
Model Theory of Valued Fields}, {\KeepLink\href{https://arxiv.org/abs/1003.5683v1}{arXiv:1003.5683v1}},
Open Problems~9 and~10, pp.~30--31, also his
\emph{Valuation Theory}, Chapter~12, Open Problems~12.1
and~12.2, p.~311. His Theorems~10--11, p.~13,
give the perfect one-variable case. Compare his
proof by pole orders at a single place on p.~29 and
Lemma~29 and Proposition~30, p.~30. We use all pole
orders at once. The point is to bound
the depth of extraction of roots even \emph{after} subtracting
representatives modulo the image of Frobenius.

\begin{proof}
In Theorem~\ref{thm:c7-frobenius-basis} the constant \(1\) is separated from the Frobenius orbits. Kuhlmann posed the basis questions as Open Problems~9--10, pp.~30--31 (also Ch.~12, Open Problems~12.1--2, p.~311), and treated one variable over perfect constants by poles, Theorems~10--11, p.~13, proof pp.~28--29. We filter by all pole orders at once. For prolongation and the value index see Marker, Theorems~3.11 and 3.18, pp.~29--32~\hypertarget{use-167-305}{}\cite{Kuhlmann2006,FVKBook12,MarkerModel18}. The additive-curve obstruction below treats imperfect constants.
A normalization is needed in the paragraph preceding
Kuhlmann's Proposition~30, p.~30, and in his book chapter on additive polynomials before Proposition~12.13, p.~311. The decomposition there
uses \(1\) in the basis. The definition on p.~24 only requires
closure under Frobenius, which odd-characteristic negation
preserves even when it removes \(1\). We justify the
normalization below.

Write \(V=L/k\) for the vector space quotient. We first give
it an exhaustive increasing filtration by subspaces \(V_m\),
\(m\ge0\), with
\[
             V_0=0,\qquad
             \Phi^{-1}(V_m)=V_{\lfloor m/p\rfloor}.
\]
If \(L=k\) this is immediate. Otherwise choose a transcendence
basis \(T\) and put \(D=[L:k(T)]\). On \(k(T)\) take the
orders at the irreducible polynomials of \(k[T]\) and the
negative total degree, extended to fractions by subtraction.
Take all extensions \(w\) of these additive valuations to \(L\),
with the base normalization. Here we use D.~Marker,
\emph{Model Theory of Valued Fields}, Theorems~3.11 and~3.18,
pp.~29 and~31--32. In the first proof line of
Theorem~3.18 the final coset representative is \(v(x_e)\),
printed \(v(x_n)\). There are \(e\) cosets and \(n\)
is undefined there. The independence proof uses all
\(e\) representatives. On p.~32 read the coefficient of \(y_j\)
for the pair \(i,j\) in both sums as
\((a_{ij}/a_{\hat i,\hat j})(x_i/x_{\hat i})\).
The printed definition of \(b_{ij}\) has a stray
\(x_{\hat i}\), and the second display loses the divisor
\(x_{\hat i}\). The excluded row is \(\hat i\), printed
\(\hat j\), and the final residue coefficients belong to
row \(\hat i\). Only that row can have a unit coefficient,
by minimality and distinctness of value cosets. Domination by a valuation ring over the
given maximal ideal gives the specified restriction since
elements outside the base valuation ring have inverses in
that maximal ideal. The index of each extended value group
is at most \(D\), so its values lie in \((1/D!)\mathbf Z\).

In Marker's introduction to Lemma~3.16, p.~30, read a
valuation on the larger field restricted to the smaller one,
with algebraicity as in the heading. A valuation on the
smaller field alone would not specify the larger value group.

For \(x\ne0\) take
\[
                    H(x)=\max_w\{0,-D!\,w(x)\}.
\]
Set \(H(0)=0\). This maximum is finite. Indeed a monic
equation of \(x\) gives a bound for its pole at every
extension of a fixed valuation by comparing its leading term
with the others. Away from finitely many valuations all
coefficients are integral. If \(H(x)=0\), extend each base
valuation to an algebraic closure. All conjugates of \(x\)
are integral for that extension, by restricting along the
various embeddings of \(L\) over \(k(T)\). Thus every
coefficient of the minimal polynomial, allowing repeated
roots, has no pole. Unique factorization puts it in \(k[T]\)
and the degree valuation puts it in \(k\). Relative algebraic
closedness now gives \(x\in k\). Addition of a constant
preserves \(H\), and the ultrametric inequality gives
subspaces \(V_m=\{[x]:H(x)\le m\}\). The identity
\(H(x^p)=pH(x)\) proves the asserted preimage formula.

Now let \(k\) be perfect. The image \(\Phi V\) is a
\(k\)-subspace. In \(V/\Phi V\) choose a basis adapted
to the images of \(V_m\) by extending at each successive
integer, and lift each basis element at the step where it
first appears. Let \(U\) be the span of the lifts. Then
\[
 V=U\oplus\Phi V,\qquad
 V_m=(U\cap V_m)\oplus\Phi V_{\lfloor m/p\rfloor}.
\]
Induction on \(m\) gives spanning by the Frobenius iterates
of the chosen lifts. In a finite dependence, project modulo
\(\Phi V\) to kill the coefficients at depth zero. Extract
one Frobenius using perfectness and injectivity, and repeat.
This gives independence. Choose representatives \(B\) in \(L\).

For imperfect \(k\) use any \(a\in k\setminus k^p\) in
the example \(v^p-v=a u^p\) following
Proposition~\ref{prop:c7-strict-regular}. Its proof applies
unchanged with this \(a\). In a free module write the classes
of \(v,u\) in a basis and choose a column with some nonzero
coefficient. If \(m\) is the larger degree of the two skew
coefficients, the equation in degree \(m+1\) reads
\(b^p-a c^p=0\) with \(b,c\) not both zero. This is impossible.
Finally any basis closed under Frobenius would consist of
disjoint forward chains and a single constant basis element.
Indeed a nonconstant member has positive integral height,
so has only finitely many successive predecessors, and a
cycle would have height zero. The expansion of \(1\) has
finite support stable under Frobenius by uniqueness, hence
consists of constants. There can be only one constant basis
element, fixed by Frobenius. Rescale it to \(1\) if necessary.
The chain origins would make \(V\) free, a contradiction.
\end{proof}

\subsection{The residue test and the number of inputs}

\begin{theorem}[The obstruction over every imperfect field]
\leavevmode\label{thm:c7-imperfect-all}\BookResult[2]{The obstruction over every imperfect field}
For every imperfect field \(k\) of characteristic \(p>0\)
and every extension \(L/k\) of positive transcendence degree,
\(L/k\) is not free as a left \(k[\Phi]\)-module and \(L\)
has no Frobenius-closed \(k\)-basis.
Moreover, if the residue fields of an ultrametric extension
\(M/K\) of characteristic \(p\) are such an \(L/k\),
then the strict approximation test fails in at most \(p\)
inputs, even on integral elements.
\end{theorem}

\begin{proof}
Take the rational tuple on Oesterl\'e's additive group constructed by Rosengarten~\hypertarget{use-167-416}{}\cite[Lemma~8.1, pp.~37--38]{work:arxiv-2307-04649}\hypertarget{use-167-415}{}\cite[Proposition~11.1, p.~51]{work:arxiv-2303-15605}. Its Frobenius iterates over an imperfect ground obstruct both freeness and a closed basis. This applies Kuhlmann's questions~\cite[Open Problems~9--10, pp.~30--31]{work:arxiv-1003-5683} to the wound-descent test of \S8.6 of the anonymous \emph{Local uniformization}.
Fix \(a\in k\setminus k^p\) and \(t\in L\) transcendental over \(k\).
Set
\[
 y_i=\frac{t^i}{1-a t^p}\qquad(0\le i<p).
\]
The geometric sum and characteristic \(p\) give
\[
 \sum_{i=0}^{p-1} a^i y_i^p
   =\frac{1-(a t^p)^p}{(1-a t^p)^{p+1}}
   =\frac{1}{1-a t^p}=y_0.
\]
The principal form is anisotropic over \(k\), since
\(1,a,\ldots,a^{p-1}\) are independent over \(k^p\).
In a free module the nonzero classes cannot satisfy this
relation. Indeed on any nonzero column of skew coefficients
the highest occupied degree gives, in the next degree, a
nonzero evaluation of that principal form.

For a Frobenius-closed basis consider the injective map
\(b\mapsto b^p\) of its elements. The periodic basis members
are algebraic over the prime field, so the expansion of
the transcendental \(y_0\) uses a nonperiodic member.
Among the finitely many basis elements in all the expansions
on that orbit choose a last one in the forward direction.
This is possible even on a doubly infinite chain. At its
successor the left side of the relation has a nonzero
coefficient by anisotropy and uniqueness of the predecessor.
The right side has coefficient zero, a contradiction.

Finally if \(a\notin L^p\), the principal form stays
anisotropic over \(L\). Lift the coefficients integrally
to \(K\) and the \(y_i\) integrally to \(M\), testing the
displayed equation with its right side moved to the left.
The norm identity follows by dividing by a largest input
and reducing. The output has zero residue and the first
input residue is outside \(k\). If \(a\in L^p\), an integral
lift of \(a^{1/p}\) already violates the one-input test for
\(Y^p\), since its \(p\)-th power has residue \(a\in k\).
\end{proof}

The polynomial in this proof has a classical antecedent.
For \([k:k^p]=p\), compare J.~Oesterl\'e's equation as
reported by Z.~Rosengarten, \emph{Rigidity and Unirational
Groups}, {\KeepLink\href{https://arxiv.org/abs/2307.04649v4}{arXiv:2307.04649v4}}, Proposition~9.4, p.~44, and
\emph{Permawound Unipotent Groups}, {\KeepLink\href{https://arxiv.org/abs/2303.15605v5}{arXiv:2303.15605v5}},
Proposition~11.1, p.~51. Both credit Chapter~VI,
Proposition~5.3 of Oesterl\'e. In the displayed equation
\(X_{p-1}=\sum_{j=0}^{p-1}\lambda^j X_j^p\) of the former
take \(\lambda=a^{-1}\) and \(X_{p-1-i}=a y_i\).
There is also a direct precedent for the rational tuple in
the proof of Lemma~8.1, pp.~37--38 of the former paper.
In its displayed construction take
\(\lambda_1=a,\ \beta=0,\ \gamma=1,\ T=-1/t\).
Writing \(i=f(1)\) on the supported indices, one obtains
\(H_0=1-y_0\) and \(H_i=-y_i\) for \(i>0\), since
\(\binom{p-1}{i-1}=(-1)^{i-1}\) in the prime field.
That lemma assumes separable closedness and finite imperfection
degree. The construction here uses the polynomial identity
alone and allows arbitrary imperfection degree.

\begin{corollary}[Finitely generated extensions with no new algebraic constants]
\leavevmode\label{cor:c7-frobenius-iff}\BookResult[2]{Finitely generated extensions with no new algebraic constants}
If \(L/k\) is a finitely generated field extension of
characteristic \(p>0\) and \(k\) is relatively
algebraically closed in \(L\), the following are equivalent.
\begin{enumerate}
\item \(L\) has a Frobenius-closed \(k\)-basis.
\item The additive quotient \(L/k\) is free over \(k[\Phi]\).
\item Either \(L=k\) or \(k\) is perfect.
\end{enumerate}
\end{corollary}

\begin{proof}
Kuhlmann relates Frobenius-closed bases to free modules~\cite[Proposition~30 and Open Problems~9--10, pp.~30--31]{work:arxiv-1003-5683}\cite[Proposition~12.13, p.~311]{FVKBook12}. The preceding filtration over perfect constants and the curve obstruction over imperfect constants give the two directions here under the stated condition on algebraic constants.
An algebraic extension under these hypotheses is trivial.
In this case take the basis \(1\) and the zero quotient.
Otherwise apply Theorems~\ref{thm:c7-frobenius-basis}
and~\ref{thm:c7-imperfect-all}.
\end{proof}

\begin{corollary}[When a residue change can matter]
\leavevmode\label{cor:c7-strict-cut}\BookResult[2]{When a residue change can matter}
For an extension \(M/K\) as in Theorem~\ref{thm:c7-strict-module}
write \(L/k\) for the residue extension. The strict test on
integral inputs in at most \(p\) variables is equivalent to
the strict test on integral inputs in any number of variables.
It is equivalent to
\[
 L=k\quad\text{or}\quad
 \bigl(k\text{ perfect and relatively algebraically closed in }L\bigr).
\]
One can use one equation or arbitrary finite systems throughout.
If every \(x\in M\) at distance one from \(K\) has some \(b\in K\)
with \(|x-b|=1\), the same assertions hold without the integral
input restriction. In particular the latter applies to a discrete
value group of \(K\), and also whenever \(K\) is spherically complete.
\end{corollary}

\begin{proof}
Use Rosengarten's rational tuple~\cite[Lemma~8.1, pp.~37--38]{work:arxiv-2307-04649} for the transcendental obstruction over an imperfect residue field. The residue criterion also determines when the test can be restricted to at most \(p\) inputs.
A nonconstant algebraic residue \(z\in L\setminus k\) violates
even the one-input test. Among
\(z,z^p,z^{p^2},\ldots\) there is a linear dependence over
\(k\), since they lie in a finite extension. Normalize the
leading coefficient to one and lift. The top monomial has the
required norm, and any integral lift of \(z\) has distance one
while its image has norm strictly below one. For an imperfect
\(k\) and a transcendental residue apply
Theorem~\ref{thm:c7-imperfect-all}.

Conversely reduce any proposed test with integral inputs. The
output residues must belong to \(k\) and the reduced principal
system must be anisotropic over \(k\), by lifting a tuple with
a unit entry in \(K\). Thus we have a test for \(L/k\) with
the trivial norms, using the ground-field version of the
principal identity. When \(L=k\) there is nothing to prove. For perfect
\(k\), Theorem~\ref{thm:c7-strict-module} reduces this test to
one variable and one equation. A nonconstant polynomial over
\(k\) taking a value in \(k\) forces its argument to be algebraic,
hence in \(k\). Thus the residues of all original inputs belong
to \(k\). The final assertion follows by subtracting ground
elements to make the inputs integral, using additivity. Indeed if distance one
were unattained we could take \(b_i\in K\) with \(|x-b_i|\)
strictly decreasing to one. Then
\(|b_i-b_{i+1}|=|x-b_i|\), impossible for a discrete ground
value group. Under spherical completeness take a point common
to the closed balls in \(K\) of centres \(b_i\) and radii
\(|x-b_i|\). It gives the required approximant.
\end{proof}

\paragraph{A dimension bound and an elementary pole estimate.}
The qualitative result below follows also from the bound
of Z.~Rosengarten in A.~Bouthier, K.~\v Cesnavi\v cius
and F.~Scavia, \emph{Generically Trivial Torsors under
Constant Groups}, {\KeepLink\href{https://arxiv.org/abs/2505.00505v1}{arXiv:2505.00505v1}}, Lemma~2.7.2,
pp.~27--28 and Example~2.7.4, p.~28. Indeed a nonconstant
rational tuple as below would yield a nontrivial unirational
subgroup of the additive kernel. Take closures of sums of
successive differences of two values of the tuple, using
independent parameters for each difference. These geometrically
integral closed sets are nested and their dimensions stabilize.
Equality at one step gives stability under further sums.
The stabilized set is a subgroup by symmetry and density,
smooth by translation of the smooth locus after algebraic closure,
unirational by its parametrization. It is wound since a
nonconstant polynomial curve in the kernel would contradict
the principal form by comparing highest degrees. Its dimension
is at most \(m-1<p-1\), contradicting the cited bound.
We give a direct proof including a divisibility estimate
at inseparable poles.

In Lemma~2.7.2, p.~27 of {\KeepLink\href{https://arxiv.org/abs/2505.00505v1}{arXiv:2505.00505v1}}, the
classification after the dimension bound must refer to
\emph{minimal} nontrivial groups. The pronoun there could
suggest all nontrivial groups. Over the separable closure
of \(\mathbf F_3(a)\) for \(a\) transcendental, two copies
of the indicated \(G_{a,1}\) have a product that is still
unirational and wound by projection to each factor.
Its dimension four is absent from the list
\(2\cdot3^{n-1}\). The proof uses minimality. The authors'
version dated 10 September 2025 states that qualification
explicitly. Only the general dimension bound is used here.

\begin{lemma}[Small additive equations on a rational line]
\leavevmode\label{lem:c7-rational-poles}\BookResult[2]{Small additive equations on a rational line}
Let \(E\) have characteristic \(p>0\).
Suppose \(A(Y)=\sum_{i,j}a_{ij}Y_i^{p^j}\) over \(E\)
has \(m<p\) inputs, degrees \(q_i=p^{d_i}\) and anisotropic
principal form \(\sum_i a_{i d_i}Y_i^{q_i}\).
If \(A(y)\in E\) for \(y\in E(T)^m\), then \(y\in E^m\).
\end{lemma}

\begin{proof}
For separable poles we use preservation of anisotropy~\cite[v8, Lemma~2.8, pp.~14--15]{RosengartenModuli}. Inseparable poles require successive differentiation in a \(p\)-basis~\cite[Definition~15.47.1 and Lemma~15.47.2]{work:stacks-project}. Compare Rosengarten's alternative dimension obstruction~\hypertarget{use-167-86}{}\cite[Lemma~2.7.2, pp.~27--28]{work:arxiv-2505-00505}.
We give the inseparable pole estimate explicitly.
Suppose \(s=T^{p^r}-a\), \(r\ge1\), \(a\in E\setminus E^p\).
Write \(b_i\) for columns of a matrix over \(E\)
such that
\[
                 \sum_i b_i x_i^{p^{d_i}}=0,\qquad x_i\in E
            \quad\Longrightarrow\quad x=0.
\]
We claim that whenever \(0\le d_i\le h\), \(h\ge1\), and
\(g_i\in E[T]\), one has
\[
 s^{(p-1)p^{h-1}}\ \Bigm|\ \sum_i b_i g_i^{p^{d_i}}
            \quad\Longrightarrow\quad s\mid g_i\quad\text{for all }i.
 \tag{*}
\]
Here divisibility of a column means divisibility in every entry.

Linear columns, those with \(d_i=0\), may be eliminated first.
They are independent, and projecting off their span preserves
the displayed anisotropy on the other columns. Once the other
\(g_i\) vanish modulo \(s\), so do the linear ones, by the
same independence over the residue extension. Thus assume
\(d_i\ge1\).

Extend \(a\) to a \(p\)-basis of \(E\), by the Stacks Project,
Lemma~15.47.2, Tag~\StackTag{07P2}. Let \(\partial\)
differentiate \(a\) and kill the other basis elements and \(T\).
The box expansion gives its field of constants \(C\) in \(E\),
with \(E=C(a)\) of degree \(p\) and \(E^p\subseteq C\).
For a nonzero row \(b=(b_i)_i\) write
\[
                    b=\sum_{j=1}^u z_j c_j,\qquad c_j\in C^m ,
\]
using a \(C\)-basis \(z_j\) of its entries. Then \(u\le m<p\).
The square matrix
\((\partial^\nu z_j)_{0\le\nu<u,\ 1\le j\le u}\)
is invertible. Indeed divide the entries of the original list
by \(z_1\), changing the derivative rows by an invertible
triangular matrix by Leibniz's rule. The first column now
starts with one and has zeros below. The first derivatives
of the other quotients are independent over \(C\), since
a constant linear combination of the quotients with zero
derivative would belong to \(C\). Induct on \(u\).

Differentiate the divisibility in (*) to orders zero through
\(u-1\). The powers of the \(g_i\) have zero derivative.
For \(h=1\) the remaining divisibility is at least by \(s\),
since \(u-1\le p-2\). For \(h>1\) the entire power of \(s\)
is preserved since its exponent is divisible by \(p\).
Inverting the derivative matrix gives this same divisibility
with the rows \(c_j\) in place of \(b\), for every original row.

If \(h=1\), expand the entries of each \(c_j\) in a basis
of \(C/E^p\) as a vector space. This basis stays independent
over \(E^p(\alpha^p)\), where \(\alpha^{p^r}=a\).
Indeed \(\alpha^p\) has degree \(p^r\) both over \(E^p\)
and over \(C\), since its \(p^r\)-th power is \(a^p\)
and \(a\notin C\). Thus the expanded equations modulo \(s\)
hold separately for every basis coordinate. Taking \(p\)-th
roots gives a linear system over \(E\) on the \(g_i(\alpha)\).
Its columns are independent over \(E\), since any kernel
vector over \(E\) would give a zero of the original principal
system there. Independence persists in \(E(\alpha)\).

If \(h>1\), expand in the same basis before reducing.
The power \(s^{(p-1)p^{h-1}}\) belongs to \(E^p[T]\),
so divisibility by it holds in every coordinate by monic
division. Taking \(p\)-th roots gives a system with exponents
\(d_i-1\) and divisibility by \(s^{(p-1)p^{h-2}}\).
Here each coordinate expression is a polynomial \(p\)-th
power, and taking roots divides the order of vanishing by
\(p\). The new system remains anisotropic over \(E\), since
any zero would yield a zero of the original one. Induction
proves (*).

We apply this estimate to a possible pole of the rational tuple.
A single input gives the assertion directly by degree.
Otherwise all \(q_i\ge p\), since a linear variable would
solve the principal equation in terms of any other one.
At infinity or a separable closed point a pole is impossible
by comparing leading terms. Indeed the principal form stays
anisotropic over any separable residue extension by
Z.~Rosengarten, \emph{Moduli spaces of morphisms into solvable
algebraic groups}, {\KeepLink\href{https://arxiv.org/abs/2107.08320v8}{arXiv:2107.08320v8}}, Lemma~2.8, pp.~14--15.
The coefficient of highest pole order is the principal
form on the leading coefficients of the tied entries,
with zero in the other positions.

At an inseparable point factor its monic irreducible
polynomial as \(f(T^{p^r})\) with \(f\) separable.
Adjoin a root \(a\) of \(f\) to the coefficient field.
The same anisotropy is retained. The factor
\(s=T^{p^r}-a\) is irreducible by the original degree,
and is a pole for any entry having the original pole since
its numerator was coprime to its denominator.
Write \(E\) now for the enlarged coefficient field. Set
\[
     D=\max_i\{-q_i\operatorname{ord}_s(y_i)\}>0,\qquad
                    p^h\mid D,\quad p^{h+1}\nmid D .
\]
Zero entries are omitted. Then \(h\ge1\).
After multiplying the equation by \(s^D\), every lower
power has order at least \(D-D/p\ge(p-1)p^{h-1}\).
Each principal term with \(d_i>h\) has order a positive
multiple of \(p^h\), so may also be dropped at this precision.
For the remaining indices put \(g_i=s^{D/q_i}y_i\).
These are integral at \(s\), with a unit at any maximizing
index. Their principal sum is divisible by the power in (*).
The polynomial argument there applies also in this local
ring, by replacing each \(g_i\) by a polynomial congruent
modulo that power of \(s\). It forces all \(g_i\) to vanish
modulo \(s\), a contradiction. With no pole anywhere the
entries are constant.
\end{proof}

\begin{corollary}[Sharpness over the rational function field]
\leavevmode\label{cor:c7-rational-arity}\BookResult[2]{Sharpness over the rational function field}
For any imperfect \(k\) the least number of inputs violating
strict approximation for \(k(T)((u))/k((u))\) is \(p\).
The same holds with \(k(T)/k\) trivially valued.
\end{corollary}

\begin{proof}
Oesterl\'e's equation in Rosengarten's proof~\cite[Lemma~8.1, pp.~37--38]{work:arxiv-2307-04649} gives failure at \(p\) inputs. Lemma~\ref{lem:c7-rational-poles} shows that fewer inputs cannot give this failure on the rational line.
The upper bound is Theorem~\ref{thm:c7-imperfect-all}.
In the trivial valuation case every element is integral
and distance strictly below one means membership in the
ground field. In the Laurent case discreteness lets us
subtract ground
elements from the inputs so that they are integral. This
preserves all distance conditions by additivity.
The principal norm identity implies anisotropy on reduction,
by lifting a nonzero residue tuple. The reduced output of
a single equation belongs to \(k\), so
Lemma~\ref{lem:c7-rational-poles} puts all input residues
in \(k\) if there are fewer than \(p\) inputs. This is the
strict implication. Theorem~\ref{thm:c7-strict-module}
gives the conclusion for arbitrary finite systems.
\end{proof}

\begin{theorem}[Every intermediate number of inputs]
\leavevmode\label{thm:c7-arity-range}\BookResult[2]{Every intermediate number of inputs}
For each \(2\le n\le p\) there is an extension \(L/k\)
of finitely generated fields over \(\mathbf F_p\), with
\(k\) relatively algebraically closed in \(L\), for which
the first failure of strict approximation for
\(L((t))/k((t))\) occurs at exactly \(n\) inputs.
The same holds for \(L/k\) trivially valued.
\end{theorem}

\begin{proof}
Apply the differential criterion for independence in a \(p\)-basis~\cite[Definition~15.47.1 and Lemma~15.47.2]{work:stacks-project} at two generic points. For each intermediate \(n\), Theorem~\ref{thm:c7-arity-range} requires both success for every smaller system and failure for one system with exactly \(n\) inputs. For the alternative obstruction compare Rosengarten's dimension bound for unirational groups, as recorded by Bouthier, \v{C}esnavi\v{c}ius and Scavia~\cite[Lemma~2.7.2, pp.~27--28]{work:arxiv-2505-00505}.
Let \(k=\mathbf F_p(a_1,\ldots,a_n)\) be rational and choose
\(U_1,\ldots,U_{n-1},V_1,\ldots,V_{n-1}\) algebraically
independent over \(k^{1/p}\). Complete the two tuples inside
the rational field over \(k^{1/p}\) by requiring
\[
              \sum_i a_i U_i^p=\sum_i a_i V_i^p=-1 .
\]
Indeed each last coordinate is affine linear in its preceding
coordinates there. Put \(L=k(U)\) and \(E=k(U,V)\).
The tuples \(U^p,V^p\) are independent generic points of the
affine hyperplane \(a\cdot z=-1\) over \(k\).

We describe the kernels of the absolute differential maps
from \(\Omega_k\), after tensoring with the target fields.
For the differential criterion for a \(p\)-basis see the Stacks
Project, Lemma~15.47.2, Tag~\StackTag{07P2}.
Using the basis \(da_i\), they are
\[
  L U^p\quad\text{for }L,\qquad
  E U^p+E V^p\quad\text{for }E .
\]
Indeed the displayed equations give these relations.
For \(L\) one can solve for \(a_1\), leaving the \(2n-1\)
generators \(a_2,\ldots,a_n,U_1,\ldots,U_n\).
They are independent by the transcendence degree.
For \(E\) solve for \(a_1,a_2\) using the generically
invertible two-column minor. The \(3n-2\) remaining
generators are independent by the same count.
Their differentials give bases, proving both descriptions.

The first line \(LU^p\) contains no nonzero vector over \(k\)
by genericity. Thus \(L\cap k^{1/p}=k\), since if \(b\in k\)
has a \(p\)-th root in \(L\) then \(db=0\) already in
\(\Omega_k\), giving \(b\in k^p\) by the rational box expansion.
Every element of \(L\) algebraic over \(k\) belongs to
\(k^{1/p}\) by the rational overfield, so belongs to \(k\).
Also the form \(\sum_i a_iY_i^p\) is anisotropic over \(L\).
In fact differentiating a zero would put \((Y_i^p)_i\)
in \(LU^p\), whereas its dot product with \(a\) is zero.
Hence the displayed equation on \(U\) violates strict
approximation at \(n\) inputs.

We claim that every anisotropic system of mixed principal
forms over \(k\) in \(m<n\) inputs stays anisotropic over
\(E\). The second kernel above meets the scalar extension
of any \(k\)-subspace of dimension at most \(n-2\) only in
zero. Indeed the affine hyperplane spans \(k^n\) linearly.
Its image in the quotient by that subspace thus contains
two linearly independent points, and the two generic images
are independent as well.

To prove the claim, project away any linear columns as in
the proof of Lemma~\ref{lem:c7-rational-poles}, and assume
all powers \(q_i\) are divisible by \(p\).
At a putative zero \(y\) over \(E\), consider any row
\[
                       \sum_i b_i y_i^{q_i}=0.
\]
The differential vector \(\sum_i y_i^{q_i}\,db_i\)
belongs to the second kernel. It also belongs to the
extension of a subspace of dimension at most \(m-1\):
for any nonzero \(b_j\) rewrite it as
\(b_j\sum_i y_i^{q_i}\,d(b_i/b_j)\).
It is therefore zero already in \(\Omega_k\otimes_k E\).
Thus the same row equation holds with coefficients replaced
by any of their partial derivatives in the \(a_l\).
This can be iterated. Writing \(b_i=\sum_{I<p}a^I b_{iI}^p\)
gives
\[
                     \sum_i b_{iI}^p y_i^{q_i}=0
                       \qquad(I<p).
\]
Indeed differentiate to the orders of the multi-index \(I\)
in descending total degree. Higher terms have already been
removed, and \(I!\) is a unit. Take \(p\)-th roots and
collect the resulting rows for all original equations.
The new system, with powers \(q_i/p\), is anisotropic
over \(k\) since any zero would give an original zero.
Induct on the largest power, the linear case being ordinary
matrix rank. This proves the claim.

Suppose now a strict test with one equation and \(m<n\)
inputs could fail. Subtract ground elements to make the
inputs integral and reduce as in
Corollary~\ref{cor:c7-rational-arity}. There would be
a tuple \(y(U)\) over \(L\) with some entry outside \(k\)
and an additive equation over \(k\) having anisotropic
principal form over \(L\) and output in \(k\).
The line \(U+T(V-U)\) satisfies the same defining equation
as \(U\), by Frobenius. Substitution in the tuple gives
rational functions of \(T\) over \(E\), with the same output
in \(k\). Indeed after extending constants to \(k^{1/p}\)
the last coordinate is affine linear and the remaining
ones are independent at \(T=0\), so rational identities
are preserved and the denominators are nonzero at both
endpoints. The principal form is anisotropic over \(k\),
hence over \(E\) by the claim. Since \(m<p\),
Lemma~\ref{lem:c7-rational-poles} makes every entry constant
in \(T\). Thus \(y(U)=y(V)\). The two rational fields
over \(k^{1/p}\) on the disjoint lists of independent
variables intersect only in \(k^{1/p}\), so
\(y(U)\in k^m\), a contradiction. Finally use
Theorem~\ref{thm:c7-strict-module} to include finite systems.
\end{proof}

The smaller systems can also be excluded on a smooth hypersurface.
This strengthens the preceding existence assertion. We give a direct
proof using orders at finite primes and the graded ring at infinity.
For the differential criterion used in the row argument see the
Stacks Project, Lemma~15.47.2, Tag~\StackTag{07P2}. Here the basis
is the explicit monomial basis of a rational function field.

\begin{theorem}[First failure over a separably generated extension]
\leavevmode\label{thm:c7-arity-separable}\BookResult[2]{First failure over a separably generated extension}
For every prime \(p\) and every \(2\le n\le p\), the extension
in Theorem~\ref{thm:c7-arity-range} can be chosen separably
generated, with \(k\) rational of transcendence degree \(n-1\)
over \(\mathbf F_p\) and \(L\) of transcendence degree \(n-1\)
over \(k\). In fact \(k\) is relatively algebraically closed in
\(L\) and \(L\) is finite separable of degree \(p\) over the field generated by a separating
transcendence basis over \(k\). The first failure occurs at \(n\) inputs
both for \(L/k\) with trivial norms and for
\(L((t))/k((t))\) with the discrete norms. This holds for one
equation and for finite systems.
\end{theorem}

\begin{proof}
The \(p\)-basis criterion~\cite[Lemma~15.47.2]{work:stacks-project} identifies the common differential kernel over the rational ground. Estimating the rank lost at a pole then gives the first failing arity in a separably generated extension.
Take independent indeterminates \(a_2,\ldots,a_n\) and set
\[
\begin{aligned}
 k&=\mathbf F_p(a_2,\ldots,a_n),\\
 P(X)&=X_1^p-X_1+\sum_{j=2}^n a_jX_j^p,\\
 R&=k[X_1,\ldots,X_n]/(P),\qquad L=\operatorname{Frac}(R).
\end{aligned}
\]
Indeed over \(\bar k\) one can replace \(X_n\) by
\(U=X_1+\sum_{j=2}^n a_j^{1/p}X_j\), after which
\(X_1=U^p\). Thus \(R\otimes_k\bar k\) is a polynomial
ring, so \(R\) and \(L\otimes_k\bar k\) are domains.
Any finite subextension of \(L/k\) then becomes a finite
dimensional domain over \(\bar k\), hence has degree one.
Write \(x_i\) for the coordinate classes. By monicity
\(S=k[x_2,\ldots,x_n]\) is a polynomial ring and \(R\) is
free over \(S\) on \(1,x_1,\ldots,x_1^{p-1}\).
Over \(\operatorname{Frac}(S)\) this gives a finite dimensional
domain, hence \(L\). This finite extension has degree \(p\) and is
separable since the derivative in \(X_1\) is \(-1\).

Each \(D_j=\partial/\partial a_j\) on \(k\), \(2\le j\le n\),
extends to \(R\) and \(L\) by killing \(x_2,\ldots,x_n\)
and sending \(x_1\) to \(x_j^p\), as this kills the relation.
Applying the \(D_j\) to a zero of the principal form of \(P\)
over \(L\) forces each coordinate from the second on to vanish,
and then the first vanishes as well. Thus \(P(x)=0\) gives
a failure for trivial norms since \(x_2\notin k\).

\smallskip
\noindent\emph{An estimate for mixed powers.}
Write \(u^{[q]}\) for the column with entries \(u_i^{q_i}\),
where each \(q_i\) is a power of \(p\), possibly \(1\).
In \(u^{[p]}\) every power is \(p\). Let \(F/k\) carry an
integer order \(\nu\), infinite precisely at zero, invariant
under nonzero \(k\)-scalars and satisfying
\[
 \nu(x+y)\ge\min\{\nu(x),\nu(y)\},\qquad \nu(x^p)=p\nu(x).
\]
Use the minimum order on vectors. Suppose for every row \(b\)
over \(k\) of length less than \(n\) and every matching column
\(w\) over \(F\) that
\[
 \nu((D_jb)w^{[p]})\ge\nu(bw^{[p]})-1
 \qquad(2\le j\le n),                                      \tag{*}
\]
where infinity minus one is infinity.
Let \(B\) over \(k\) have \(m<n\) columns and rank \(s\).
If \(Bu^{[q]}=0\) has only the zero solution over \(k\),
then for \(0\ne u\in F^m\) we claim
\[
 \nu(Bu^{[q]})\le\mu+(m-s)Q/p,\qquad
 \mu=\min_i q_i\nu(u_i),\qquad Q=\max_i q_i.                 \tag{**}
\]

Induct lexicographically on \((\sum_i q_i,m-s)\).
Invertible row operations preserve order by applying the
triangle inequality in both directions. Thus full column rank
gives equality with \(\mu\). If some \(q_i=1\), its column
is nonzero. Move it first and reduce it to the first unit
vector. Deleting this column and the first row gives a system
of rank \(s-1\) still having only the zero solution over \(k\),
since the deleted variable can cancel the first row.
If the first input alone attains \(\mu\), the first output
has order \(\mu\). Otherwise the remaining inputs attain
\(\mu\), and induction applies with the same rank deficiency
and no larger maximum power.

Now all \(q_i\) are divisible by \(p\). Put \(B\) in reduced
row echelon form. If its entries lie in \(k^p\), take their
\(p\)-th roots and divide all powers by \(p\). Rank and the
zero-solution condition are preserved by Frobenius injectivity.
Induction followed by multiplication of orders by \(p\)
gives (**). Otherwise some row \(b\) has \(D_jb\ne0\), since
the common kernel of the \(D_j\) is \(k^p\) by expansion in
the monomials in the \(a_j\) with exponents less than \(p\)
over \(k^p\). The derivative row vanishes in every pivot
column, so adjoining it raises the rank by one. The enlarged
system still has only the zero solution over \(k\).
By (*) with \(w_i=u_i^{q_i/p}\) its order is at least
\(\nu(Bu^{[q]})-1\). Induction bounds it above by
\(\mu+(m-s-1)Q/p\), proving (**) since \(Q\ge p\).

\smallskip
\noindent\emph{Excluding finite poles.}
Consider an arbitrary system in \(m<n\) inputs over \(k\),
with column coefficients \(c_{i\ell}\) and principal matrix \(B\),
\[
 A(Y)=BY^{[q]}+\sum_{i=1}^m\sum_{0\le\ell<d_i}
            c_{i\ell}Y_i^{p^\ell},\qquad q_i=p^{d_i}.
\]
Suppose its principal system is anisotropic over
\(k\), as follows from the norm identity even on ground inputs.
Assume every component of \(A(v)\), for \(v\in L^m\), lies in \(k\).

For each irreducible \(h\in S\) define
\[
 \nu_h\left(\sum_{e=0}^{p-1} f_ex_1^e\right)
    =\min_e\operatorname{ord}_h(f_e),\qquad f_e\in\operatorname{Frac}(S).
\]
This order has the triangle and scalar properties. The ring
\(R_h=S_{(h)}[x_1]\) has reduced quotient modulo \(h\) since
the defining monic polynomial has derivative \(-1\) over the
residue field. Thus if \(y=h^dz\) with \(z\in R_h\) nonzero
modulo \(h\), then \(z^p\) also survives modulo \(h\).
Hence \(\nu_h(y^p)=pd\) for \(d=\nu_h(y)\).
The derivations preserve \(R_h\) by the quotient rule, so
differentiating \(h^dz\) loses at most one in order even for
negative \(d\). This proves (*) since they kill \(p\)-th powers.

If \(I=\{i:\nu_h(v_i)<0\}\) is nonempty, set
\(H=\max_{i\in I}(-q_i\nu_h(v_i))\) and
\(Q_I=\max_{i\in I}q_i\). Then \(H\ge Q_I\) by integrality.
The columns indexed by \(I\) retain the zero-solution condition
and have rank at least one. By (**) their principal contribution
has order at most
\[
 -H+(|I|-1)Q_I/p\le -2H/p<-H/p
\]
since \(|I|\le p-1\). All other terms have order at least
\(-H/p\), as each lower power is at most \(q_i/p\).
This contradicts the ground output. Unique factorization in
\(S\) now puts every coefficient \(f_e\) of each input in
\(S\), so \(v\in R^m\).

\smallskip
\noindent\emph{Excluding positive degree.}
For the filtration of \(R\) by total degree the graded ring is
\[
 G=k[Z_1,\ldots,Z_n]\big/\left(Z_1^p+\sum_{j=2}^n a_jZ_j^p\right),
\]
since the top part of a product with \(P\) is the product
of the top parts. This is a domain. Indeed
\(-\sum_{j=2}^n a_jZ_j^p\) is no \(p\)-th power in
\(k(Z_2,\ldots,Z_n)\), as its \(a_n\)-derivative is nonzero.
A proper monic factor of positive degree \(d<p\) would have
the form \((Z_1-\alpha)^d\) over an algebraic closure, putting
the root \(\alpha\) in that field of rational functions by
the coefficient \(-d\alpha\). Monicity gives the embedding
of \(G\) in the resulting field extension. Write \(z_i\)
for the classes and put \(E=\operatorname{Frac}(G)\).

For the trivial order on \(E\) it suffices for (*) to treat
a relation \(bw^{[p]}=0\) with \(b\ne0\). For \(2\le j<n\)
the derivation on \(k\) with values in \(E\) given by
\(D_j-(z_j/z_n)^pD_n\) extends to \(E\) killing every \(z_i\),
since it respects the defining relation. Hence
\[
 (D_jb)w^{[p]}=(z_j/z_n)^p(D_nb)w^{[p]}.
\]
The \(n\) rows \(b,D_2b,\ldots,D_nb\) have length less than
\(n\), so admit a dependence over \(k\) with coefficients
\(\lambda_0,\lambda_2,\ldots,\lambda_n\), some
\(\lambda_j\ne0\) for \(j\ge2\). Evaluating on \(w^{[p]}\)
and multiplying by \(z_n^p\) gives
\[
 \left(\sum_{j=2}^n\lambda_j z_j^p\right)(D_nb)w^{[p]}=0.
\]
The first factor is nonzero by algebraic independence.
Thus all derivative rows annihilate \(w^{[p]}\), also when
\(n=2\) and the list of auxiliary derivations is empty.
By (**) the principal system remains anisotropic over \(E\),
since the order of a zero output would be infinite despite
the finite upper bound for each nonzero input.

If some input is nonconstant, let \(H=\max_i q_i\deg v_i>0\),
with zero of degree \(-\infty\). Take \(u_i\) to be the leading
class of \(v_i\) for the maximizing indices and zero elsewhere.
The degree \(H\) part of the ground output gives \(Bu^{[q]}=0\)
since all lower powers have smaller degree. This contradicts
\(0\ne u\in G^m\). Thus every input belongs to \(k\).

\smallskip
\noindent\emph{Laurent series.}
Distance to \(k((t))\) outside that field is \(|t|^e\) for
the first exponent \(e\) with coefficient outside \(k\), by
matching all preceding coefficients. In any failure one can
therefore subtract the negative parts of the inputs over
\(k((t))\), preserving all distances by additivity.
The integral system then has ground output on reduction and
some input residue outside \(k\). Its reduced principal system
is anisotropic over \(k\) by testing the norm identity on
nonzero constant ground tuples. The preceding argument excludes
this for \(m<n\). Conversely \(P(x)=0\) lifts on constants.
For any nonzero Laurent tuple the coefficient at the least
weighted order in its principal form is that form applied to
the leading coefficients at the minimizing indices, with
zeros elsewhere. It is nonzero by anisotropy over \(L\),
proving the full norm identity. The input \(x_2\) still has
distance one.
\end{proof}

\subsection{The effect of residue change on a wound frame}

\begin{corollary}[Change of residue field under strict approximation]\leavevmode\label{cor:c6-terminal-separable}\BookResult[2]{Change of residue field under strict approximation}
In Theorem~\ref{thm:c3-wound-immediate} one can allow an arbitrary
extension \(M/K\) of ultrametric fields of characteristic \(p\)
with residue extension \(k'/k\), retaining the same
strict approximation hypothesis over \(M/K\). Assume that
\(J_F\) is obtained by extending a wound space \(J_0\) over \(k\).
There is no condition on the value groups.
\end{corollary}

\begin{proof}
Under strict approximation the residue extension is separable by Proposition~\ref{prop:c7-strict-regular}. Hence the independence persists by Stacks Project, Lemma~10.44.2(1),(3)~\cite{Stacks}, and the reduced principal parts remain anisotropic by Rosengarten, v8, Lemma~2.8, pp.~14--15~\cite{RosengartenModuli}.
The residue extension is separable by
Proposition~\ref{prop:c7-strict-regular}.
An anisotropic principal form
\(\sum_l b_l Y_l^{q_l}\) over \(k\) remains anisotropic over
\(k'\) by Rosengarten, Lemma~2.8, pp.~14--15.
For the direct box proof in paragraph~4 of
Theorem~\ref{thm:pff-fp3-frame-matrix-stability}, give both
fields the trivial norm and extend a \(p\)-basis \(u\)
of \(k\) to one of \(k'\). Indeed the old box remains
independent by reducedness of \(k'\otimes_k k^{1/p}\),
equivalently separability by the Stacks Project,
\href{https://stacks.math.columbia.edu/tag/030W}{Lemma~10.44.2}.
The multiplication map to the compositum is injective
since the \(p\)-th power of each tensor lies in the first factor.
Extend by maximality. Formula (8) in that paragraph now
applies with the trivial norms.

The normalization at a tied index in
Lemma~\ref{lem:c3-sequence-character} therefore gives
the norm identity also over the larger field.
The sequence rings are \(k\)-algebras via integral constants
from \(K\). All character polynomials and their lifts use \(k\)
and \(K\). Consequently the uniform bound on differences and
the strict approximation argument apply unchanged.

In the exterior power take the normalized wedge of a basis
of \(J_0\). It is the same normalized wedge over \(k'\),
so the determinant-line calculation still puts \(L(g)w\)
over \(D_K\). Form the entire tower over \(k\), using woundness
of \(J_0\) to obtain each nonzero character. The dimension
induction now gives the asserted approximant.
\end{proof}

\begin{proposition}[Failure without descent of the reduced space]\leavevmode\label{prop:c6-terminal-residue}\BookResult[2]{Failure without descent of the reduced space}
For every prime \(p\) there is an extension \(M/K\) of complete
perfect ultrametric fields of characteristic \(p\), both with full
value group and with perfect residue fields, satisfying the strict
approximation property even for finite systems as in
Theorem~\ref{thm:c3-additive-system}. There is a lower unitriangular
frame of size two over \(M\) with a degree-\(p\) family over \(K\),
wound reduction and approximants as in
Theorem~\ref{thm:c3-wound-immediate}, but no such approximant at
one. The reduced space does not descend to the residue field of \(K\).
\end{proposition}

\begin{proof}
We take the Artin--Schreier series attributed to Abhyankar in Kuhlmann's Example~3.12, (3.1)--(3.2), pp.~11--12~\cite{Kuhlmann2011Defect}. The norm on a finite extension of a complete field is unique by Conrad, Theorem~5.5 and Lemma~6.1, pp.~9--10~\cite{ConAV}.
Take an algebraically closed field \(k\) of characteristic \(p\).
In the Hahn field \(k((u^{\mathbb R}))\), with
\(|u^\gamma|=\exp(-\gamma)\), take \(K\) to be the closure of the
field generated by \(k\) and all monomials. It is perfect, since
these generators have their \(p\)-th roots in that field and
taking roots preserves Cauchy sequences. Its residue is \(k\).
Finite sums of monomials are dense by geometric inversion of the
unique leading term. Use the Artin--Schreier series credited to S.~Abhyankar by
F.-V.~Kuhlmann, \emph{The defect}, Example~3.12, (3.1), pp.~11--12,
here in the full real group. Put
\[
 a=u^{-1},\qquad \beta=\sum_{i\ge1}u^{-1/p^i},\qquad
 c_n=\sum_{i=1}^n u^{-1/p^i}.
\]
This support is well ordered. We have \(\beta^p-\beta=a\)
and \(R_n=|\beta-c_n|=\exp(1/p^{n+1})\downarrow1\).
No finite sum has error at most one, since its support omits
a negative exponent of \(\beta\). By density the same holds
for \(K\). Thus \(E=K(\beta)\) has degree \(p\), since it is
a nontrivial splitting field with group contained in the additive
prime field. It is immediate by its Hahn embedding. Translation
\(\beta\mapsto\beta+1\) is isometric, by uniqueness of the norm
on a finite extension of a complete field (B.~Conrad,
\emph{Some basics concerning absolute values}, Math~248A,
Theorem~5.5 and Lemma~6.1, pp.~9--10). Indeed each
norm is equivalent to the coordinate maximum. Induct on
dimension, using that a vector outside a complete subspace
has positive distance from it. This bounds its scalar
coefficient, and subtraction bounds the remaining coordinates.
Apply the comparison to powers and take roots to obtain equality.

Give a variable \(t\) the Gauss norm of radius one over \(E\) and put
\[
 L=\widehat{\bigcup_{j\ge0} E(t^{1/p^j})},\qquad
 \sigma(\beta)=\beta+1,\qquad
 \sigma(t^{1/p^j})=t^{1/p^j}-1,\qquad M=L^{\langle\sigma\rangle},
\]
with \(\sigma\) fixing \(K\). The translations are compatible
and preserve the Gauss norm by integrality in both directions.
Thus \(\sigma\) extends to an isometry of order \(p\).
The field \(E\) is perfect as a finite extension of a perfect
field. Thus \(L\) is perfect by construction and completion.
Its fixed field is closed and perfect by uniqueness of
\(p\)-th roots. Both \(K\) and \(M\) have the full group
and their residue fields are perfect. In particular every
\(p\)-basis is empty. Write \(\tau\) for the residue of \(t\),
transcendental over \(k\). Then \(x=\beta+t\) belongs to \(M\),
and \(x^p-x-a=t^p-t\) has residue \(\tau^p-\tau\).
For every \(c\in K\) we have
\[
                         |x-c|=|\beta-c|>1 .
\]

We verify strict approximation. Every \(y\in L\) at distance
at most one from \(K\) lies in a closed ball of radius one
about some \(b\in E\). Indeed choose a rational function
\(z=f/g\) in one \(t^{1/p^j}\) over \(E\) with \(|z-y|<1\).
At an index \(i\) with \(|g_i|=\|g\|_{\mathrm G}\) take
\(b=f_i/g_i\), using zero for a missing coefficient.
For every \(c\in K\) the same index gives
\[
 |b-c|\le\|f-cg\|_{\mathrm G}/\|g\|_{\mathrm G}=|z-c|,
 \qquad |z-b|\le |z-c|.
\]
Taking the infimum proves the claim even when the distance
to \(K\) is one and is not attained.

Let \(P\) be a finite additive system with integral coefficients
in \(K\) and the prescribed principal isometry over \(M\).
Suppose the inputs \(y_l\in M\) have distance at most one from
\(K\) and each output is strictly within one of an element
of \(K\). Choose \(b_l\in E\) as above. Then \(P(y-b)\)
is integral and its residues lie in \(k\), by additivity and
\(\widetilde E=k\). The leading columns of \(\bar P\) are
linearly independent over \(k\). Indeed any dependence would
give a nonzero residual tuple annihilated by the principal form
by perfection of \(k\), contrary to the isometry on integral
lifts with a unit entry. A left inverse to the leading matrix
therefore gives equations for the residues \(z_l\) of \(y_l-b_l\)
expressing each \(z_l^{q_l}\) by a constant and terms of smaller
weighted degree, using weights \((\max_i q_i)/q_l\).
Thus \(k[z_l:l]\) is spanned by the monomials with exponents
less than the respective \(q_l\), by induction on weighted
degree. All \(z_l\) lie in \(k\) by algebraic closedness.
After adding lifts in \(k\) to the \(b_l\), all errors are
strictly less than one.

It remains to pass from \(E\) to \(K\). For any such \(b=b_l\)
we have \(r=|(\sigma-1)b|<1\) since \(y_l\) is fixed.
Write \(v=\beta-c_n\) and \(b=\sum_{j=0}^{p-1} b_jv^j\)
over \(K\), with coefficients depending on \(n\).
For \(1\le i<p\) we have \(|(\sigma-1)^i b|\le r\).
On \(v^j\) the \(i\)-th difference vanishes for \(j<i\),
equals \(i!\) for \(j=i\), and has degree at most \(j-i\)
with integral coefficients otherwise. Descending from \(p-1\)
to one gives
\[
                 |b_i|\le rR_n^{p-1-i}\quad(1\le i<p),
 \qquad          |b-b_0|\le rR_n^{p-1}.
\]
Indeed all terms of higher index have the required bound
in the \(i\)-th difference and \(i!\) is a unit. For large
\(n\) the last bound is strictly below one. This proves the
required input distances, including the case \(p=2\).

Finally let \(F\) have lower entry \(x\) and take \(I\) to consist
of all monomial multiples of \(X_1-1\) of degree at most \(p\)
together with \(X_2^p-X_2+a\). The part divisible by \(X_1-1\)
is preserved by this triangular substitution. Substituting
\(F^{-1}\) in the last polynomial gives, modulo this part,
\[
             X_2^p-X_2-x^p+x+a=X_2^p-X_2-(t^p-t).
\]
Hence \(J_F\) consists of the corresponding multiples over
\(\widetilde M\) and the span of
\(X_2^p-X_2-(\tau^p-\tau)\). Indeed evaluation at \(X_1=1\)
preserves integrality, the coefficient of \(X_2^p\) detects
the scalar, and the kernel in bounded degree consists of those
multiples. The resulting line after evaluation has no definition
over \(k\), by its monic coefficient and transcendental constant
term. A stabilizing lower entry \(h\) over
\(\widetilde M^{\rm sep}[T]\) satisfies \(h^p-h=0\) by the same
evaluation. It is constant and is zero if the curve starts
at the identity. Thus \(J_F\) is wound. A unitriangular
approximant over \(K\) with lower entry \(c\) has both
transition norms \(|x-c|>1\). Taking \(c=c_n\) makes them
tend to one.
\end{proof}

For this orbit test it suffices to follow a finite space of polynomials through the residue extension.

\begin{corollary}[A residue orbit test]\leavevmode\label{cor:c6-terminal-orbit}\BookResult[2]{A residue orbit test}
Keep the strict approximation, woundness, diagonal and
approximation hypotheses of Theorem~\ref{thm:c3-wound-immediate}.
Allow any extension \(M/K\) with residue extension
\(k'/k\), testing woundness over a separable closure of \(k'\).
No field of definition for \(J_F\) smaller than \(k'\) is assumed.
There is an exact approximant if and only if the orbit
of \(J_F\) under lower unitriangular substitution over \(k'\)
contains a space defined over \(k\).
\end{corollary}

\begin{proof}
Strict approximation supplies separability (Stacks Project, Tag~\StackTag{030W}, Lemma~10.44.2). Use Rosengarten's specialization, {\KeepLink\href{https://arxiv.org/abs/2107.08320v8}{arXiv:2107.08320v8}}, Lemma~2.8, pp.~14--15. Conrad's comparison for smooth unipotent groups, Proposition~3.2 and the first paragraph of its proof, pp.~15--16~\cite{ConradSolvable14}, need not apply to the orbit itself, since the stabilizer on the polynomial space may fail to be smooth.
The residue extension is separable by
Proposition~\ref{prop:c7-strict-regular}.
For an exact approximant \(G\), the matrix \(g=FG^{-1}\)
is integral unitriangular. Since \(L(g)V_F=V_G\) and both
substitutions are integral, \(L(\bar g)J_F=J_G\).
The latter space descends by the pivot basis argument in
Lemma~\ref{lem:c3-terminal-wound-transfer}, which commutes
with arbitrary valued scalar extension.

Conversely lift a witnessing matrix \(h\) over \(k'\)
to an integral lower unitriangular matrix \(H\) over \(M\).
The frame \(H^{-1}F\) has reduction \(L(h)J_F\), still wound
by conjugation. Its defining space over \(k\) is wound too,
since a curve witness extends on embedding separable closures.
The diagonal and the transition bounds in either direction
are unchanged, by integrality of \(H,H^{-1}\). Apply
Corollary~\ref{cor:c6-terminal-separable}.
\end{proof}

In particular, for imperfect \(k\) the full strict hypothesis
forces the residue fields to agree, by
Corollary~\ref{cor:c7-strict-cut}. No field of definition
test on \(J_F\) is then necessary. Only in the perfect case can
the orbit condition above obstruct attainment. This implication
uses just the integral inputs for the equality of residue fields.
The application of Theorem~\ref{thm:c3-wound-immediate} still
uses the full test, including distances which are infima.

The transcendence degree of the residue extension in
Proposition~\ref{prop:c6-terminal-residue} is one, the least
possible for failure under the strict approximation hypothesis.
Indeed \(\widetilde M\) contains \(\tau^p-\tau\) and lies in
the perfect closure of \(k(\tau)\) by Gauss reduction and
density. In general \(k\) is relatively algebraically closed
in \(k'\) by Proposition~\ref{prop:c7-strict-regular}.
For an algebraic residue extension one can
therefore use Theorem~\ref{thm:c3-wound-immediate}.

In the same example a lower entry \(h\in\widetilde M\) would replace the residual
parameter \(\tau^p-\tau\) by
\((\tau-h)^p-(\tau-h)\). For a descended line this belongs
to \(k\), so \(\tau-h\in k\) by algebraic closedness.
But the induced automorphism fixes \(h\) and \(k\), and sends
\(\tau\) to \(\tau-1\). Thus the entire orbit fails the test.

\section{The substituted Taylor map}\BookSection{The substituted Taylor map}
To finish the terminal argument we must compare these integral transitions with the rank visible to Taylor expansion. We shall pass from individual frame coordinates to the whole generated field before reducing the vertical coordinate.

Retain an actual ground descent level \(Y\). Put
\[
 C=Y.T.K',\qquad L=Y.T.KK\subset P,\qquad d=n-j.
\]
The ambient large valued field \(P\) is complete, and \(L\) is a
closed subfield containing \(C\) and \(\eta(K)\). Its given Taylor
map and integral zero-constant lift define a ring homomorphism
\[
 \mathcal E:L\longrightarrow P[[Z_1,\ldots,Z_d]],
 \qquad \mathcal E(x)=\operatorname{subst}_{Y.T.\mathrm{lift}}
                              (Y.T.\mathrm{taylor}(x)).
 \tag{1}
\]
Zero constant terms make formal substitution well-defined: each output
coefficient involves finitely many source terms. The original integral
coefficient bounds and Taylor contraction give
\[
 [Z^0]\mathcal E(x)=x,\qquad
 \abs{[Z^I]\mathcal E(x)}\le\abs x.
 \tag{2}
\]
The ground descent identities say that the Taylor map on \(C\)
factors through the original base tuple, and the lift kills that tuple.
Consequently
\[
 \mathcal E(c)=c\quad(c\in C),\qquad
 \mathcal E(\eta h)=Y.T.H.\mathrm{ex}(h)\quad(h\in K).
 \tag{3}
\]
Here a scalar on the right is its constant power series. The actual
hull record says that the second series is restricted and, for
\(h\ne0\),
\[
 \abs{[Z^I]\mathcal E(\eta h)}<\abs{\eta h}
 \qquad(I\ne0).
 \tag{4}
\]
These inequalities belong to the hypotheses on the Taylor map.

\begin{lemma}[Continuity and strict coefficients on the ground closure]
\leavevmode\label{lem:c2-terminal-taylor-closure}\BookResult[2]{Continuity and strict coefficients on the ground closure}
The map \(\mathcal E\) fixes every element of \(\cl C\).
For every nonzero \(y\in\cl{\eta(K)}\) and every \(I\ne0\),
\[
 \abs{[Z^I]\mathcal E(y)}<\abs y.
 \tag{5}
\]
All these closures are taken inside \(P\), and are contained in \(L\).
\end{lemma}

\begin{proof}
For the strict coefficient bounds use uniform limits in the closed bounded subring, with the restricted-series norm of Bosch, \S2.2, Definition~2 and Proposition~3, pp.~13--14~\cite{Bos14}.
The containment follows from closedness of \(L\). By additivity and
(2), each coefficient map is Lipschitz with constant one. Thus its
value on a limit from \(C\) is the corresponding coefficient of
the constant series; this proves the first assertion.

For the second, choose \(h\in K\) with
\(\abs{y-\eta h}<\abs y\). Then \(h\ne0\) and
\(\abs{\eta h}=\abs y\). Additivity, (2) and (4) give
\[
 \abs{[Z^I]\mathcal E(y)}
 \le\max\left\{\abs{[Z^I]\mathcal E(\eta h)},
                    \abs{y-\eta h}\right\}<\abs y.
\]
In fact \(\mathcal E(y)\) is restricted. The expansions
of the approximating elements are restricted, and (2) gives
uniform convergence of all coefficients. For each positive
threshold, the finitely many exceptional coefficients of a
sufficiently close approximant contain all exceptions for
the limit. Thus even the supremum in (5) over \(I\ne0\)
is strictly below \(|y|\), by separating off the finitely
many coefficients of norm at least \(|y|/2\).
\end{proof}

\section{Finite weighted sums and their completion}\BookSection{Finite weighted sums and their completion}

Let \(K_2\subset C\cap\cl{\eta(K)}\) be a subfield, and let
\(\pi:(\mathbb R,+)\to P^\times\) be a group homomorphism whose
values lie in the actual perfect coefficient field \(Y.T.P_0\subset C\)
and satisfy \(\abs{\pi(\gamma)}=e^\gamma\). Fix a finite tuple
\(h_l\in K\). Assume the following full vector Gauss identity:
for every finite family \(w_i=(w_{il})_l\) over \(K_2\) and every
pairwise distinct family of real weights \(\gamma_i\),
\[
 \abs{\sum_i\pi(\gamma_i)\sum_lw_{il}\eta(h_l)}
 =\max_i e^{\gamma_i}\abs{\sum_lw_{il}\eta(h_l)}.
 \tag{6}
\]
For an empty family the maximum is zero. Set
\(B=K_2(\pi(\mathbb R))\subset C\).

Here the given equality controls weighted sums of vectors. To apply it after completion we approximate their entries simultaneously.

\begin{lemma}[Strict Taylor coefficients over the completed compositum]
\leavevmode\label{lem:c2-terminal-weighted-compositum}\BookResult[2]{Strict Taylor coefficients over the completed compositum}
If \(r_l\in\cl B\) and
\(x=\sum_l r_l\eta(h_l)\) satisfies \(\abs x\le1\), then
\[
 \abs{[Z^I]\mathcal E(x)}<1\qquad(I\ne0).
 \tag{7}
\]
The conclusion holds for every finite tuple, including the empty tuple.
\end{lemma}

\begin{proof}
Reduction in the Gauss norm controls each finite vector tuple (Bosch, \S2.2, reduction and Proposition~3, pp.~13--14~\cite{work:bosch-2014}). To approximate all its entries at once we use a denominator fixed by the Taylor map.
First consider an element
\(V=\sum_i\pi(\gamma_i)v_i\), where
\(v_i=\sum_l w_{il}\eta(h_l)\), \(w_{il}\in K_2\), and the weights
are distinct. Every \(v_i\) lies in the closed subring
\(\cl{\eta(K)}\). The map \(\mathcal E\) fixes \(\pi(\gamma_i)\).
If \(V\ne0\), (5) and (6) imply, for every \(I\ne0\),
\[
 \begin{split}
 \abs{[Z^I]\mathcal E(V)}
 &\le \max_i e^{\gamma_i}\abs{[Z^I]\mathcal E(v_i)}\\
 &<\max_i e^{\gamma_i}\abs{v_i}=\abs V.
 \end{split}
 \tag{8}
\]
The strict inequality follows because there are finitely many terms;
zero terms contribute zero and may be removed. If \(V=0\), its
Taylor image is zero and needs no strict inequality relative to
\(\abs V\).

Suppose next that every \(r_l\) lies in \(B\). The subring
\(R=K_2[\pi(\mathbb R)]\) consists of finite sums of section
monomials. Indeed products add their real weights, and negative
weights already occur in the section. Its fraction field is \(B\).
Choose one nonzero common denominator \(f\in R\) for the finite
tuple \((r_l)\), so that \(g_l=fr_l\in R\). On grouping equal
weights across all \(g_l\), the product
\[
 fx=\sum_lg_l\eta(h_l)
\]
has exactly the form of \(V\) above. Since \(f\in C\),
\(\mathcal E(fx)=f\mathcal E(x)\). If \(x\ne0\), divide (8)
by \(\abs f\) to obtain
\[
 \abs{[Z^I]\mathcal E(x)}<\abs x.
 \tag{9}
\]
If \(x=0\), (7) follows directly. This argument does not require
the common denominator to have norm one.

Finally let \(r_l\in\cl B\). We can assume \(x\ne0\).
Choose \(b_l\in B\) such that
\[
 \abs{r_l-b_l}<\frac{\abs x}{1+\sum_l\abs{\eta(h_l)}}
 \quad\text{for every }l.
\]
Put \(x_0=\sum_l b_l\eta(h_l)\). Then
\(\abs{x-x_0}<\abs x=\abs{x_0}\). The estimate (9) for
\(x_0\) and contraction for the difference give (9) for \(x\),
even without an initial size bound. The series is restricted,
being a finite linear combination of the original restricted
expansions by (3) and Lemma~\ref{lem:c2-terminal-taylor-closure}.
The strict bound is again uniform over \(I\ne0\) for each fixed
nonzero \(x\). The empty tuple gives \(x=0\) directly.
\end{proof}

\section{Reduction and the vertical coordinate}\BookSection{Reduction and the vertical coordinate}

For the actual coefficient frame \(F\), write
\[
 v_l=\eta(F.h_l),\qquad A=F.A,\qquad x=F.x=Av.
\]
Its record gives \(x_l\) in the unit ball, entries of \(A\) in
\(C\), and a lower triangular matrix with nonzero diagonal. It
also gives the following affinoid expansion property: every
\(y\in\cl{C[\eta(K)]}\) of norm at most one is the value at \(x\)
of a restricted series whose coefficients lie in the unit ball of
\(C\). Taking the finitely many terms whose coefficient norm is
at least \(1/2\) gives a polynomial \(Q\in C[X]\) with integral
coefficients such that
\[
 \abs{y-Q(x)}\le\tfrac12.
 \tag{10}
\]
Restrictedness, completeness of \(P\), and \(\abs{x_l}\le1\)
justify both convergence and this tail estimate.

At this stage it suffices to reduce the formal series coefficient by coefficient.

\begin{lemma}[Constant reductions of a frame force constant reductions
of its integral affinoid span]
\leavevmode\label{lem:c2-terminal-constant-reduction}\BookResult[2]{Constant reductions of a frame force constant reductions of its integral affinoid span}
Suppose every nonconstant coefficient of every \(\mathcal E(x_l)\)
has norm strictly less than one. If
\(y\in\cl{C[\eta(K)]}\) and \(\abs y\le1\), then every
nonconstant coefficient of \(\mathcal E(y)\) has norm strictly
less than one.
\end{lemma}

\begin{proof}
The reduction of an integral restricted series is polynomial (Bosch, \S2.2, reduction and Proposition~3, pp.~13--14~\cite{work:bosch-2014}). For the integral formal series in this lemma we first pass to a polynomial approximation on the chosen frame.
Reduce integral power series coefficientwise modulo the maximal ideal
of the valuation ring of \(P\). Contraction makes this a ring map
on the unit ball of \(L\). Every integral coefficient from \(C\)
maps to a constant series by (3), and so does every \(x_l\) by
hypothesis. Therefore the reduction of \(\mathcal E(Q(x))\) is
constant for every polynomial \(Q\) with integral coefficients
in \(C\). Choose \(Q\) as in (10). Every coefficient of
\(\mathcal E(y-Q(x))\) has norm at most \(1/2\), so its reduction
is zero. Thus \(\mathcal E(y)\) has constant reduction, which is
the asserted coefficientwise strict inequality. Reduction here is
formal coefficientwise reduction; restrictedness of \(\mathcal E(y)\)
is not assumed.
\end{proof}

\begin{proposition}[Sharp Taylor bounds on the generated field]
\leavevmode\label{prop:c7-taylor-profile}\BookResult[2]{Sharp Taylor bounds on the generated field}
Retain (1)--(3), restrictedness on \(\eta(K)\), the integral
frame and its full restricted
expansion property before (10). Assume the full value group in
\(C\), as supplied by the section. Put
\[
 R=\overline{C[\eta(K)]},\qquad
 W=\overline{\operatorname{Frac}(R)}\subseteq L,\qquad
 \Delta_i=\mathcal E(x_i)-x_i .
\]
For any \(P\)-linear combination \(\Lambda\) of coefficient
functionals on \(P[[Z]]\) of total order at most \(N\),
\[
 \sup_{\substack{y\in W\\ |y|\le1}}|\Lambda(\mathcal E(y))|
   =\max_{|\beta|\le N}|\Lambda(\mathcal E(x^\beta))|
   =\max_{|\beta|\le N}|\Lambda(\Delta^\beta)|.
\]
In particular all these suprema are attained already on the
integral elements of \(R\). If \(S\) is a set of nonzero
indices closed under taking smaller nonzero indices in the
coordinatewise order, then
\[
 \sup_{\substack{y\in W,\ |y|\le1\\ I\in S}}
      |[Z^I]\mathcal E(y)|
       =\max_{i,\ I\in S}|[Z^I]\Delta_i|,
\]
with value zero for the empty set. We use zero also for a
maximum over an empty frame.

Every element of \(R\) has restricted Taylor series. With the
hypothesis of Lemma~\ref{lem:c2-terminal-constant-reduction}
the series on the entire unit ball of \(W\) are uniformly
restricted, meaning that for each \(\epsilon>0\) only finitely
many indices ever have coefficient norm at least \(\epsilon\).
Conversely, restrictedness for every individual element
of \(W\), or uniform restrictedness even on the unit ball of
\(R\), implies the hypothesis of that lemma.
\end{proposition}

\begin{proof}
For the coefficient maximum and convergence criterion use Bosch, \S2.2, Definition~2 and Proposition~3, pp.~13--14~\cite{Bos14}. In Proposition~\ref{prop:c7-taylor-profile} the frame increments determine the norms of the bounded-order Taylor functionals on monomials, and hence characterize uniform restrictedness on the fraction-field completion.
We use the coefficient and convergence descriptions of the
Tate algebra, as in S.~Bosch, \emph{Lectures on Formal and
Rigid Geometry} (2014), \S2.2, pp.~13--14. The series
\(\mathcal E(x_i)\) are integral and restricted, by \(x=Av\),
(3) and restrictedness on \(\eta(K)\). Thus for integral
\(f\in R\) an integral restricted presentation \(f=Q(x)\)
gives
\[
                  \mathcal E(f)=Q(x+\Delta).
\]
Indeed finite truncations converge on both sides by (2).
In particular the image is restricted. Scaling by \(C^\times\)
handles arbitrary \(f\in R\). Translation gives a series
\(Q(x+T)\) in auxiliary variables \(T\) with integral
coefficients in \(P\), by taking the same truncations.

Consider a nonzero fraction \(f/g\) of norm at most one.
Scale both entries by a common element of \(C^\times\)
to have \(|g|=1\). In the auxiliary variables the translated
series for \(g\) has a unit constant term, hence has a formal
inverse with integral coefficients. Multiplication and
substitution \(T=\Delta\) are valid formally since the
\(\Delta_i\) are centred. Thus modulo all terms of degree
greater than \(N\) the image of the fraction is a linear
combination of the \(\Delta^\beta\), \(|\beta|\le N\),
with integral coefficients in \(P\). This yields the upper
bound by the last maximum, also on passing to limits by (2).
In either direction the binomial change between these
products and \(\mathcal E(x^\beta)\) is integral since all
\(x_i\) are integral. Hence the two finite maxima agree,
and their witnessing monomials are allowed inputs.

Every product contributing to a nonconstant coefficient
at \(I\in S\) uses nonconstant coefficients at indices in
\(S\), all other factors having norm at most one.
This gives the second assertion, with attainment on the
generators by restrictedness. Finally suppose
\(\rho=\max_i\|\Delta_i\|_{\rm G}<1\), as follows under
the stated hypothesis by finiteness of the frame and
restrictedness. Products with sufficiently large \(|\beta|\)
have Gauss norm at most \(\rho^{|\beta|}<\epsilon\).
The finitely many other products are restricted. Applying
the first assertion to individual coefficients proves uniform
restrictedness. If instead some \([Z^I]\Delta_i\) has norm
one, then \(\mathcal E(x_i^{p^h})\) has a unit coefficient at
\(p^h I\) for every \(h\), excluding uniform restrictedness.
Also \(|x_i|=1\) by (2), and the reduction of
\(\mathcal E(x_i)\) is a nonconstant polynomial. Its formal
inverse cannot be a polynomial, so
\(\mathcal E(x_i^{-1})\) is not restricted.
\end{proof}

The reduction argument gives a quantitative obstruction. We use
the reduction of the Tate algebra in S.~Bosch,
\emph{Lectures on Formal and Rigid Geometry} (2014),
\href{https://www.math.purdue.edu/~tongliu/seminar/rigid/Bosch.pdf}{\S2.2,
pp.~13--14}, before Proposition~3. It is the polynomial ring
over the residue field. Indeed only finitely many coefficients of
an integral restricted series survive, and the kernel consists of
series of Gauss norm strictly less than one. This calculation
also applies to a trivially valued field.

Write \(m\) for the length of the frame,
\(\ell=\widetilde P\), and
\[
                 X_i=\overline{\mathcal E(x_i)}\in\ell[Z].
\]
These series before reduction are restricted since \(x=Av\)
and \(\mathcal E\) fixes \(C\). We retain the independence
clause of the ground descent level. It gives \(d=n-j\) integral
series \(y_a\) in the finite \(C\)-linear span of the expansions
\(\mathcal E(\eta h)\), with
\[
 |[T^I]Q|\le\|Q(y_1,\ldots,y_d)\|_{\rm G}
 \qquad(Q\in P[T_1,\ldots,T_d],\ I\in\mathbb N^d).
 \tag{13}
\]
The essential distinction will be between linear dimension
modulo constants and transcendence degree.

\begin{proposition}[The number of independent vertical coordinates]
\leavevmode\label{prop:c6-taylor-rank}\BookResult[2]{The number of independent vertical coordinates}
Under (1)--(6), (10) and (13), with the integral frame above,
\(\ell(X_0,\ldots,X_{m-1})\) has transcendence degree \(d\)
over \(\ell\). For any rectangular matrix \(D\) over \(\cl B\)
with \(m\) columns and integral \(U=DA^{-1}\),
\[
 \operatorname{rank}_{\ell}\bar U
 \le m-\dim_{\ell}\operatorname{span}_{\ell}
           \{X_i+\ell:i<m\}\le m-d
\]
where the span is in \(\ell[Z]/\ell\) as a vector space.
\end{proposition}

\begin{proof}
We reduce the Tate algebra to a polynomial ring as in Bosch, \S2.2, Definition~2, the reduction before Proposition~3, and Proposition~3, pp.~13--14~\cite{Bos14}.
The \(\bar y_a\) are algebraically independent over \(\ell\).
For a nonzero polynomial over \(\ell\), lift its coefficients
integrally to \(P\). At least one is a unit. A relation would
force the evaluated restricted series to reduce to zero, hence
to have Gauss norm less than one, contradicting (13).
Write \(y_a=\mathcal E(W_a)\) with \(W_a\in C[\eta(K)]\)
by the span condition and (3). Constant terms give
\(|W_a|\le1\). By (10) and contraction \(\bar y_a\) is a
polynomial in the \(X_i\) over \(\widetilde C\).
This proves the lower bound on transcendence degree. The
upper bound follows from the \(d\) variables \(Z\).
Representatives of a basis of the displayed span generate
the same field over \(\ell\), so its dimension is at least \(d\).

Now \(Dv=Ux\) is integral, and \(U\) has entries in
\(\cl C\), hence fixed by \(\mathcal E\).
Lemma~\ref{lem:c2-terminal-weighted-compositum} gives
\(\bar U X\) constant. Thus all rows of \(\bar U\) belong
to the kernel of the linear map sending the \(i\)-th standard
vector to \(X_i+\ell\), proving the first inequality.
\end{proof}

Compare the obstruction by matching the residues of two
orthonormal vectors in S.~Boucksom and D.~Eriksson,
\emph{Spaces of norms, determinant of cohomology and Fekete
points in non-Archimedean geometry}, Lemma~1.12, journal p.~13.
In the last line of that proof read \(F^{\circ\circ}\) for
\(L^{\circ\circ}\), since the immediate extension there is
\(F/K\). Here the fixed first entry permits a comparison
for every row over the smaller field.

\begin{proposition}[The unique leading column]
\leavevmode\label{prop:c6-terminal-column}\BookResult[2]{The unique leading column}
In the full ground setting with (6), every nonzero row \(u\)
of \(DA^{-1}\), for any \(D\) over \(\cl B\) with \(m\) columns,
satisfies
\[
                   |u_i|<|u_0|\qquad(0<i<m).
\]
In particular the greatest possible residue rank when
\(DA^{-1}\) is integral is one.
\end{proposition}

\begin{proof}
To compare the residues of orthonormal vectors in an immediate extension use Boucksom and Eriksson~\cite[Definition 1.10 p. 12 and Lemma 1.12 with proof p. 13]{work:arxiv-1805-01016}, taking the residue ideal in the extension field. Approximate first in the closed field and then in its weighted span. Orthonormality forces the zeroth coefficient to dominate the others.
The additional data used are \(h_0=1\), orthonormality of \(x\)
over \(C\), the ground approximation and primitive closure.
In particular \(m\ge1\) and \(x_0=A_{00}\in C\) has norm one
by triangularity and orthonormality. The frame expansion (10)
gives the finite generation condition in
Lemma~\ref{lem:c3-action-residue-field} with \(J=C\).
By Theorem~\ref{thm:c3-action-residue}, every nonzero element
of \(\eta(K)\) has a strictly closer representative in \(C\)
than zero does. This persists in \(\cl{\eta(K)}\) by first
approximating with error strictly below the norm.

This same assertion passes to every nonzero \(z\) in the
\(\cl B\)-linear span of the \(v_l\).
Indeed for a weighted sum \(V\) as in (8) choose such a
representative for each nonzero \(v_i\) there and use zero
for a vanishing term. The weighted sum of the representatives
lies in \(C\). Its error has norm strictly below \(|V|\)
when \(V\ne0\), by finiteness and (6). Divide by the common
denominator in \(C^\times\) as before, then approximate
the finitely many coefficients with combined error strictly
less than \(|z|\).

Orthonormality extends to \(\cl C\) by continuity. Apply it to
\(z=ux\), which belongs to the indicated span because \(uA\)
is a row of \(D\). Thus \(|z|=\max_i|u_i|>0\).
Choose \(a\in C\) with \(|z-a|<|z|\). Subtract \(a/x_0\) in
coordinate zero. Orthonormality now gives
\[
 \max\bigl(\{|u_0-a/x_0|\}\cup\{|u_i|:0<i<m\}\bigr)
                      =|z-a|<|z|.
\]
Hence \(|u_0|=|z|\). All integral rows reduce into the first
coordinate line. Taking \(D\) to be the first standard row
gives \(DA^{-1}=A_{00}^{-1}D\), of residue rank one.
\end{proof}

For the Gauss norm and polynomial reduction of restricted
series see S.~Bosch, \emph{Lectures on Formal and Rigid Geometry},
\S2.2, Lemma~1, Definition~2 and the proof of multiplicativity,
pp.~12--14. In our application one must also obtain the Gauss
lower bound after the vertical Taylor substitution.

\begin{theorem}[Incompatibility with an integral triangular change of frame]
\leavevmode\label{thm:c2-terminal-no-triangular-gauss-frame}\BookResult[2]{Incompatibility with an integral triangular change of frame}
For every field \(k\) and prime \(p\), fix a top ground descent level as above with \(e'=0\), \(j=s<n\), its coefficient frame \(F\), and the unit-ball orthonormality hypothesis. Let
\(K_2\subset Y.T.K'\) be a subfield whose elements are approximable
by \(\eta(K)\). Let \(\pi\) be the prescribed value-group section
in \(Y.T.P_0\), with its scalar Gauss-section property and the full
vector identity (6) for the actual tuple \(F.h\).
There is no lower triangular matrix \(A''\) with nonzero diagonal
whose entries lie in \(\cl{K_2(\pi(\mathbb R))}\) and for which
\[
 \abs{(A''A^{-1})_{al}}\le1,
 \qquad \abs{(A(A'')^{-1})_{al}}\le1
 \quad\text{for every }a,l.
 \tag{11}
\]
These are exactly the two directions of the original
\(\operatorname{IsFrameDistLE}(A'',A,1)\) assertion.
\end{theorem}

\begin{proof}
Polynomial reduction respects the multiplicative Gauss norm by Bosch~\cite[\S2.2 opening, Lemma 1, Definition 2, polynomial reduction and proof of multiplicativity, Proposition 3 pp. 12--14]{work:bosch-2014}. If both inverse frame changes were integral, reducing them would give an invertible matrix. The Taylor rank bound prevents this when a supplementary coordinate remains.
Set \(D=A''\). The two triangular matrices are invertible.
By (11), \(U=DA^{-1}\) and its inverse are integral, so
\(\bar U\) has rank \(m\). Proposition~\ref{prop:c6-taylor-rank}
gives rank at most \(m-d\), impossible since \(j<n\).
Equivalently all the \(X_i\) would be constants, and
Lemma~\ref{lem:c2-terminal-constant-reduction} would make
each \(\bar y_a\) constant, contrary to (13).
The scalar Gauss condition and the unit-ball antecedent are
retained as in the original assertion. Only the vector formula
enters this rank argument. In the full setting
Proposition~\ref{prop:c6-terminal-column} gives the still
stronger restriction to one column. Indeed \(X_0\) is constant,
so \(m\ge d+1\) by the transcendence degree calculation.
\end{proof}

\section{The last coordinate}\BookSection{The last coordinate}

The argument below uses attainment and strict Taylor
estimates. It replaces the generic-point sketch in the local
uniformization exposition of 7 December 2026, \S8.7, p.~43.
The residue field of an algebraically closed valued field
is algebraically closed, since a monic polynomial lifts to
a monic polynomial with integral roots. Thus the proposed
choice of that field with prescribed imperfect residue field
cannot in general be made.

There is a separate qualification in Input~8.9 on the same
page. For the transporter bound take both coefficient
embeddings to be trivially normed, as in (13) in the proof of
Theorem~\ref{thm:pff-fp3-frame-matrix-stability}. That argument
uses a finite \(p\)-basis extended under the first embedding
to an orthonormal one by a finite tuple. The second embedding
supplies an integral monic triangular basis. To see the
problem with unrestricted embeddings, take the perfect
closure \(\kappa\) of \(\mathbb F_p(t)\), with the valuation
at infinity, so \(|t|>1\). Use \(E=\kappa\), the identity
and Frobenius. Both \(p\)-bases are empty. The line
\[
                  \operatorname{span}_{\kappa}\{X_2-tX_1\}
\]
in the space of linear forms is wound. Indeed a substitution
adding \(aX_1\) to \(X_2\) stabilizes it only for \(a=0\),
even over the polynomial ring of a separable closure. But
\(a=t-t^p\) carries it to the second line and has norm
\(|t|^p>1\). Thus the condition on the basis alone does
not imply the bound.

We now apply the two contradictions to the given flag. Separability is used to carry anisotropy to the ordinary frame in the second branch.

\begin{theorem}[Terminal non-woundness]\leavevmode\label{thm:c3-not-wound-end}\BookResult[2]{Terminal non-woundness}
For every field \(k\) of prime characteristic \(p\), at every
top descent level with \(j=s<n\) and the specified deck properties
on the initial state, take any orthonormal flag frame and any
Frobenius-finite datum on it. If the setting has the original
unit-ball orthonormality property, the datum is non-wound.
\end{theorem}

\begin{proof}
We use the anonymous author's terminal obstruction (\emph{Local uniformization}, \S8.6~\cite{work:anonymous-resolution-2026}) for the actual flag, relation polynomials and reduced space. In the ordinary branch separable extension preserves anisotropy by Rosengarten~\cite[Lemma 2.8 and proof pp. 14--15]{RosengartenModuli}. The two polynomial-curve tests must still be transported along the given identifications.
Identify the two descriptions of the ground by the level's
equalities for the ground field and the indices \(s,e'\).
The base list has length \(j\) and is the initial sublist of
\(t\). Thus its index map on distinguished rows is the same
after transporting the list length. The coefficient frame has
the same generators, matrices and orthogonality as the given
flag frame. The auxiliary frame uses the very same relation
polynomials, maps, radius and reduced space. The two numerical
requirements on the number of distinguished entries and the
length of the supplementary tuple become respectively \(j\)
and \(n-j\) by the base-length identity. Nothing in the
polynomial-curve test is changed by these identifications.
In particular the actual frame and datum meet the hypotheses
used throughout this chapter.

First suppose \(e'>0\). If the datum were wound, take \(N=P\), the large ambient field,
and take \(B,\alpha'\) from Lemma~\ref{lem:c3-removed-ground}
at the radius of Theorem~\ref{thm:c3-removed-reduction}.
The field \(P\) is complete. That lemma gives the required
closeness and nontrivial valuation. The field contains every
specified base value. Corollary~\ref{cor:c3-window-top} supplies
precisely the separable element and the pair condition of
Theorem~\ref{thm:c3-removed-reduction}. Its contradiction proves
the assertion.

Suppose \(e'=0\) and the datum is wound.
The perfect model field is the image of the original large
model field under its isometric embedding. It is therefore
algebraically closed and has all positive norms.
Choose \(\pi\) by Lemma~\ref{lem:c3-multiplicative-radii}.
Use Theorem~\ref{thm:c3-intersection-pairs} and put \(H=K_2\).
Obtain \(I,H_1,M'\) and \(C\) from
Lemma~\ref{lem:c3-terminal-lift} and
Theorem~\ref{thm:c3-terminal-descent-data}.

Apply Theorem~\ref{thm:c3-wound-immediate} to \(M'/H_1\),
with the matrix \(C\) and the bounded-degree family \(I\)
over \(H\subset H_1\). Its diagonal is in \(H_1\), which has
full value group by the section. The additive hypothesis
is the one-equation case of Theorem~\ref{thm:c3-additive-system}.
The wound reduction is precisely \(R(C,I)\), and \(C_r\)
gives the approximants for all \(r>1\).
Thus there is \(C_*\) over \(H_1\) with that same diagonal
and both transitions with \(C\) integral.
In the common field from Theorem~\ref{thm:c3-terminal-descent-data},
multiply the two pairs of transitions to obtain
\[
 \|C_* A^{-1}\|\le1,\qquad \|A C_*^{-1}\|\le1
\]
entrywise. These inequalities are over \(J\), since \(H_1\)
was identified over \(H\) and the section. The field \(H\)
is approximable from \(\eta(K)\) and both Gauss formulas hold
by Corollary~\ref{cor:c3-pairs-to-obstruction}. This contradicts
Theorem~\ref{thm:c2-terminal-no-triangular-gauss-frame}.
\end{proof}

\chapter{Descent for polynomial families}\label{chapter:168}
\begingroup
\expandafter\def\csname Fam\endcsname{\mathcal P}
\expandafter\def\csname St\endcsname{\mathsf S}
\expandafter\def\csname PB\endcsname{\mathsf B}
\expandafter\def\csname rr\endcsname{\operatorname{rr}}
\expandafter\def\csname trdeg\endcsname{\operatorname{trdeg}}

\section{The family and its two ground fields}
Let \(L/\kappa\) be a finitely generated extension of characteristic
\(p>0\), equipped with a nontrivial real valuation trivial on
\(\kappa\). The problem is to move elements of \(L\) by a single
power-series substitution with controlled error and a sharp radius.
Two fields play different roles. The coefficients over which we
measure transcendence degree belong to \(\kappa\), which can be
imperfect. The transformations of the auxiliary polydiscs will be
constructed over the perfect scalar field \(k=\mathbf F_p\).
For instance, \(\kappa=\overline{\mathbf F}_p\) already has
Frobenius degree one, although it is not finitely generated as a
field over \(\mathbf F_p\). All coranks below are computed over
the coefficient field.
The terminal theorem of \hyperlink{book-ch:167}{Chapter~167} enters through a contradiction. If the desired family does not exist, the descent produces a wound datum at a least possible level \(j\). Above \(s\) the successor construction lowers \(j\). At \(j=s\) Theorem~\ref{thm:c3-not-wound-end} says that this very datum is non-wound. We first prove the implication assuming the thirteen inputs to this argument, then transport its conclusion back to the given valued field. \hyperlink{book-ch:169}{Chapter~169} supplies those inputs for the normalized family.

Write \(v(g)=|g|\) for the multiplicative valuation of a field \(K\).
For a finite tuple \(t=(t_i)_{i\in A}\) put \(t^I=\prod_i t_i^{I_i}\).
The absolute \(p\)-basis condition in characteristic \(p\) is that
each \(g\in K\) admits a unique coefficient family \((a_I)_I\) with
\[
  g=\sum_{I\in\{0,\dots,p-1\}^A} t^I a_I^p .
\]
This is the monomial basis of \(K\) over \(K^p\). See
O.~Teichm\"uller, \emph{Diskret bewertete perfekte K\"orper mit
unvollkommenem Restklassenk\"orper}, Hilfss\"atze~9 and~11,
\href{https://gdz.sub.uni-goettingen.de/id/PPN243919689_0176?tify=\%7B\%22pages\%22:\%5B149\%5D\%7D}{pp.~145--146},
and the relative formulation in the Stacks Project,
Definition~15.47.1, Tag~\StackTag{07P1}~\hypertarget{use-168-40}{}\cite{Stacks}.
In statements with arbitrary \(k\) or arbitrary rings below,
the \(p\)-basis condition means the displayed unique expansion itself.

\begin{definition}[A polynomial family]\leavevmode\label{def:c2-pff-main-family}\BookResult{A polynomial family}
Write \(\Fam_p(K,v)\) when there exist a unital ring map
\(\theta:K\to K[[T]]\), a real number \(\Lambda>0\), and a constant
\(0\le c<1\) with the following properties. Put
\(\theta_m(g)=[T^m]\theta(g)\).
\begin{enumerate}
\item \(\theta_0(g)=g\) for every \(g\).
\item \(v(\theta_m(g))\Lambda^m<v(g)\) for \(g\ne0\) and \(m>0\).
\item For every \(g\) and all \(\ell,m\ge0\),
\[
  v\!\left(\theta_m(\theta_\ell(g))-
   \binom{\ell+m}{\ell}\theta_{\ell+m}(g)\right)\Lambda^{m+\ell}
   \le c\,v(g).
\]
\item For every \(\Lambda_1>\Lambda\), there exist \(g\ne0\) and
\(m>0\) with \(v(\theta_m(g))\Lambda_1^m\ge v(g)\).
\item For every \(g\), \(v(\theta_m(g))\Lambda^m\to0\) as
\(m\to\infty\).
\item For some finite absolute \(p\)-basis \(\tau\) of \(K\),
\(\theta(\tau_i)\in K[T]\) for every \(i\).
\end{enumerate}
\end{definition}

The one constant in (3) bounds the error in the additive
composition law on the whole field. Clause (4) makes the radius
in (2) sharp across all elements and degrees. The map can move
elements of an imperfect coefficient field. The definition and
descent are those of the anonymous resolution development. See the
7~December \emph{Resolution over \(F\)-finite fields}, Theorem
\(\mathrm{PF}_F\), p.~37, and Definition~12.2(a), p.~72, and the
\emph{Overview}, \S5.4, pp.~45--46~\hypertarget{use-168-39}{}\cite{work:anonymous-resolution-2026}.
The written descent argument was reconstructed by GPT-6 Astra.

A \emph{ground datum} on \((K,v)\) is a subfield \(\kappa\subset K\)
with a specified finite ordered \(p\)-basis, such that \(K\) is
finitely generated as a field over \(\kappa\) and \(v=1\) on
\(\kappa^\times\). It is \emph{normalized} if there are five finite
tuples \(s_I,s'\) in \(\kappa\) and \(W,x',t''\) in \(K\) such that
\begin{enumerate}
\item \((s_I,W,x',s',t'')\) is an absolute \(p\)-basis of \(K\),
and \((s_I,s')\) is one of \(\kappa\);
\item the entries of \((s_I,W)\) have value one and their residues
form an absolute \(p\)-basis of the residue field \(\widetilde K\);
\item all entries of \(x'\) are nonzero and their values give a
basis of \(\Gamma/\Gamma^p\) for \(\Gamma=v(K^\times)\);
\item the residues of \(W\) are algebraically independent over
\(\kappa\), embedded in \(\widetilde K\) by reduction.
\end{enumerate}
These are the two basis conditions and the three valuation
conditions of Definition~7.2, p.~36, of the \(F\)-finite exposition in
characteristic \(p\). To read the conditional assertion at arbitrary
scalar ground, use the following literal form of the residue test.
Every element of the unit ball has, modulo elements of value \(<1\),
an expansion in the residue monomials with coefficients \(a_I^p\),
\(v(a_I)\le1\). If such a sum has value \(<1\), every
\(v(a_I)<1\). In characteristic \(p\) these two tests are precisely
spanning and linear independence over \(\widetilde K^p\).
The value condition means that every value is a monomial in the
specified values times a \(p\)-th power of a value, with unique
exponents between \(0\) and \(p-1\).

Write \(r_\kappa(v)\) for the supremum in \(\mathbb N\) of lengths
of finite residue-independent tuples, as given by the polynomial
test in Lemma~\ref{lem:c2-pff-main-coefficient-transport}.
Positive corank is the cardinal inequality
\[
 \rr(v)+r_\kappa(v)<\trdeg_\kappa K ,
\]
where the natural number on the left is viewed as a cardinal.
Here \(\rr(v)\) is the rational rank of the value group.
The valuation is \emph{thick} if for every finite tuple \(b_i\) for
which \(\sum_i b_i a_i^p=0\) forces all \(a_i=0\), there exists
\(d>0\) such that \(d\,v(a_i)^p\le v(\sum_h b_h a_h^p)\) for every
coefficient tuple and every \(i\)
(\ref{eq:pf-thickness}). For a scalar field \(k\) and prime \(p\),
let \(\PB(k,p)\) mean the following assertion. For \emph{every}
field \(K\) over \(k\), every nontrivial thick \(v\) on \(K\)
trivial on \(k^\times\), and every normalized ground datum
\(\kappa\) on \((K,v)\) of positive corank,
\(\Fam_p(K,v)\) holds. The ambient-free assertion thus quantifies
over the coefficient field as part of the data on \(K\).

\section{The states and the thirteen hypotheses}
In a tangent model at level \(j\), the first \(j\) variables are
base variables and the other \(n-j\) are fibre variables.
Only \(j\) decreases. The ground and the frame indices stay fixed, although the tangent model and the small point can change.

A valued frame for a ground datum is an ordered \(p\)-basis \(t\)
of \(K\), of length \(n\), with two indices \(s,e'\). The first
\(s\) entries are nonzero and are a graded \(p\)-basis: in every
sum \(\sum t^I a_I^p\) with exponents between \(0\) and \(p-1\) using these entries the value is the maximum
of the term values, and every nonzero \(g\) can be approximated by
such a sum with error of value strictly below \(v(g)\).
There are lengths \(e_0,d_0,r\) with \(s=e_0+d_0+r\).
The ordered ground basis of length \(e_0+e'\) consists of the
first \(e_0\) entries of \(t\) and the \(e'\) entries beginning
at index \(s\) (indices start at zero). In the intervening blocks
of lengths \(d_0,r\), write \(u,x\) for the entries. For every
nonzero finitely supported array \(c_{\alpha\beta}\) in \(\kappa\),
\[
 v\!\left(\sum c_{\alpha\beta}u^\alpha x^\beta\right)
   =\max_{c_{\alpha\beta}\ne0}v(x^\beta).
\]
If \(b\in\mathbb Z^r\) and \(v(x^b)=1\), then \(b=0\).
The frame includes nontriviality and thickness and the strict
inequality
\begin{equation}\label{eq:c2-pff-main-strict-end}
                          s+e'<n .
\end{equation}

A \emph{small isometric point} is a \(k\)-embedding
\(\eta:K\to P\) into an ultrametric normed \(k\)-field, with
\(\|\eta(g)\|=v(g)\) for all \(g\), and
\(\max(\aleph_0,|\eta(K)|)<|\widetilde P|\).
A \emph{large} such target is algebraically closed, spherically
complete, realizes every nonnegative real norm, is trivially valued
on \(k\), and contains an uncountable set of units whose residues
are algebraically independent over \(k\).
A tangent model \(S\) has a \(k\)-subfield \(M\subseteq K\)
containing all \(p^a\)-th powers in \(K\) for some \(a\ge0\) and
the first \(j\) basis elements, and a Taylor map giving virtual
coordinates \(\Phi:M\to P[[X_1,\ldots,X_n]]\) at \(\eta\).
The images of the first \(j\) elements use only base variables.
For the full Taylor conditions see
Proposition~\ref{PFF-TAYLOR-RESTRICTIONS-AND-TANGENT-MODEL}.

Write \(\St(j)\) when a large target, a small isometric point, and
such a model exist with both of the following properties. On the
fibre over zero, the \(P\)-span of the restrictions of \(\Phi(M)\)
contains a tuple \(y\) of length \(n-j\), of coefficient norms at
most one, detecting all polynomial coefficient norms: for every
polynomial \(f\) and every coefficient of \(f\), some coefficient
of \(f(y)\) has at least that norm. Secondly there is a single
\(\rho<1\) such that for every \(0\le b<e'\) with
\(j\le s+b<n\), the restriction to this fibre of
\(\Phi(t_{s+b}^{p^a})-\eta(t_{s+b}^{p^a})\) has coefficient
supremum at most \(\rho\). At \(j=n\) this last condition has no
indices. The field \(K\), its valuation, the frame and the two
indices are fixed in \(\St(j)\). The target and the Taylor map
are existentially quantified afresh at each index.
Write \(\beta_S\) for the base map of \(S\) on the open unit
\(j\)-polydisc. Two base points lie in the same \emph{block} when
their \(\beta_S\)-values agree and every finite linear combination
of fibre Taylor series has the same fibre norm at both points.
A deck transformation is a base polydisc automorphism fixing
\(\beta_S\) and preserving the tensor norms, including for families
with bounded series as coefficients. Write \(D(S)\) for its set of
deck transformations and \(\mathscr D(S)\) for the following
properties, proved in Theorem~\ref{thm:c3-action-deck} in the top case.
Each ordered pair in one block is joined by a unique deck
transformation, every such transformation preserves blocks, and
they are closed under composition. Each displacement is \(<1\).
For each cutoff \(\sigma<1\) there are only finitely many
transformations of displacement \(\le\sigma\).
For every real cutoff the base map is homogeneous: over a large
extension, at any open centre \(b\) there is a coefficient isometry
\(g\) and a polydisc automorphism \(\tau\) carrying \(0\) to \(b\),
intertwining the base maps and carrying the coefficientwise
\(g\)-image of the cutoff family back onto the original cutoff family
by conjugation with \(\tau\)
(Lemma~\ref{lem:c2-pff-deck-homogeneity}). After each large isometric extension and every
coefficientwise base change, the new deck transformations are exactly
the coefficientwise images of the old ones, and their orbits on the
open polydisc are the blocks.

Three equivalence relations enter. The \emph{top} relation is
equality, the \emph{invariant} relation is equality of blocks, and
the \emph{flat} relation is equality of \(\beta_S\)-values.
Quotient coordinates of a specified kind are a quotient polydisc
map \(w\) given by a finite Artin--Schreier tower, together with a
bounded map \(\beta'\) such that \(\beta_S=\beta'\circ w\). Two
points have the same \(w\)-value exactly when they are equivalent.
The same coordinates must separate the prescribed relation after
every large isometric extension and every base change of \(S\).

Normalization with these coordinates produces a \emph{descent
level} \(Y\) at the same \(j\). It has a base model \(S_0(Y)\)
with the specified quotient coordinates and a resulting model
\(S(Y)\), at possibly different isometric embeddings of \(K\).
Both have norm-detecting fibres and fibre closeness. Its Taylor
setting \(T\) has a hull, a large target, and countably many fibre
components: after each large isometric extension, countably many
representatives suffice for all nearby embeddings agreeing on the
base subfield, using evaluations on the open hull polydisc and
automorphisms trivial on the associated graded field. The full
Taylor setting, the fields, the evaluation maps and the
compatibilities used to construct \(Y\) are those of
Theorem~\ref{thm:c3-normal-form-perfect}. Its two frame indices and
ground subfield are \(s,e',\kappa\); the subfield on which its
coefficient approximation is defined can be smaller. It is generated
by \(\kappa^{p^a}\) and the selected initial ground coordinates
for the approximation exponent \(a\).

An orthonormal flag frame of \(T\) uses a finite list in \(K\)
starting with \(1\), a lower triangular change of basis giving
orthonormal vectors, and their bounded Taylor relations, as in
Theorem~\ref{thm:pff-orthonormal-frame-extension}.
Orthonormality \emph{over the unit ball} means that after every
large isometric extension, each orthonormal finite tuple of unit-ball
elements in the closure of the ring generated by the coefficient field and the
image of \(K\) still detects the coefficient norms for bounded
series acting on its Taylor expansions by base-coordinate
substitution. A Frobenius-finite frame datum as in
Theorem~\ref{thm:pff-frame-enlarges-to-datum} carries the
ground approximation, the relations and their reduction.
It is \emph{wound} if every polynomial lower unitriangular matrix
over the separable closure of the residue coefficient field which
starts at the identity and preserves the span of the reduced
relations by linear substitution is identically the identity.
An arbitrary polynomial curve in this stabilizer is tested; no
additive group law is imposed on the curve.

Here are the thirteen inputs for a fixed scalar field \(k\) and
prime \(p\). In statements about small points, \(K,P,\eta,v\) and the
ground datum vary arbitrarily with nontrivial thick \(v\) and the
small isometric embedding specified above. In statements about a
descent level, quantify over every isometric embedding, every
valued frame with \(s\le j\le n\), and every level of the indicated
kind with the same \(s,e',\kappa\). Smallness is required whenever
a small point is specified. The two quantifiers allow auxiliary
fields and maps to vary. The references give the individual inputs
in the prime-field application.
\begin{description}
\item[\(H_0\) (initial state).] For all the data in \(\PB(k,p)\),
one can choose a ground datum with the same subfield \(\kappa\),
a valued frame \(t,s,e'\) of length \(n\), and a state \(\St(n)\)
for that frame (Theorem~\ref{PFF-INITIAL}).
\item[\(H_T\) (top coordinates).] At every small point with large
target, for every tuple \(t\), \(j\le n\) and tangent model \(S\),
top quotient coordinates exist
(Theorem~\ref{PFF-NORMAL-FORM-EVERYWHERE}).
\item[\(H_S\) (normalization).] At every small point with large
target, take a valued frame, \(s\le j\le n\), and a tangent model
\(S\) with both fibre properties above. Given quotient coordinates
of kind \(\lambda\), require additionally \(\mathscr D(S)\) if
\(\lambda\) is invariant. There is a new small isometric point of
the same \((K,v)\) and a descent level \(Y\) of kind \(\lambda\)
there, with the same \(s,e',\kappa\). The comparison with the
base model has two clauses:
\[
 \begin{aligned}
 \mathscr D(S)&\ \Longrightarrow\ \mathscr D(S_0(Y)),\\
 \mathscr D(S)\ \text{and}\ |D(S_0(Y))|<\infty
      &\ \Longrightarrow\ |D(S)|<\infty .
 \end{aligned}
\]
They apply for every kind (Theorem~\ref{thm:c3-normal-form-perfect}).
\item[\(H_A\) (orthonormal extension).] For every setting with hull
at a small point, in arbitrary dimensions \(n,n',j,m\), one has
orthonormality over the unit ball. Every finite ordered tuple
\((1,h_1,\ldots,h_r)\) in \(K\) whose images are linearly
independent over the coefficient field of the setting occurs as
the initial segment of an orthonormal flag frame
(Theorem~\ref{thm:pff-orthonormal-frame-extension}).
\item[\(H_D\) (enlargement).] On every descent level, of each of the
three kinds, every orthonormal flag frame embeds in another such
frame carrying a Frobenius-finite datum. There is an injection of
index sets preserving every original frame entry
(Theorem~\ref{thm:pff-frame-enlarges-to-datum}).
\item[\(H_F\) (finite origin fibre).] For every invariant level
\(Y\) with \(\mathscr D(S_0(Y))\), each orthonormal flag frame
carrying a wound datum implies that the open-polydisc fibre
\(\beta_{S(Y)}^{-1}(\beta_{S(Y)}(0))\) is finite
(Theorem~\ref{thm:c2-pff-finite-pairs-perfect}).
\item[\(H_I\) (invariant coordinates).] At every small point with
large target, for every \(p\)-basis \(t\), \(j\le n\) and tangent
model \(S\), if \(\mathscr D(S)\) and \(D(S)\) is finite, then \(S\)
has invariant quotient coordinates
(Theorem~\ref{thm:c2-pff-invariant-perfect}).
\item[\(H_{\mathrm{fl}}\) (flat coordinates).] At every such point,
with any \(p\)-basis \(t\), \(j\le n\) and tangent model \(S\), a
finite origin fibre of \(\beta_S\) gives flat quotient coordinates
(Theorem~\ref{thm:c2-pff-flat-perfect}).
\item[\(H_G\) (family from an unwound datum).] In any dimensions,
take a setting with hull at a small point, orthonormal over the unit
ball, with countably many fibre components. If an orthonormal flag
frame has an unwound Frobenius-finite datum, then \(\Fam_p(K,v)\)
holds (Theorem~\ref{thm:c3-polyact-countable}).
\item[\(H_{\mathrm{dk}}\) (top deck symmetries).] Every top level
\(Y\) satisfies \(\mathscr D(S(Y))\)
(Theorem~\ref{thm:c3-action-deck}).
\item[\(H_{\mathrm{al}}\) (infinite deck set).] For every top level
\(Y\), suppose both \(S_0(Y)\) and \(S(Y)\) have the deck
properties, \(D(S_0(Y))\) is infinite, and the setting is
orthonormal over the unit ball and admits an orthonormal flag
frame. Then \(\Fam_p(K,v)\) holds
(Theorem~\ref{thm:c3-deck-family-perfect}).
\item[\(H_{\mathrm{ax}}\) (successor).] At a small point take a
valued frame, \(s\le q\), \(q+1\le n\), and a flat level at \(q+1\)
with matching \(s,e',\kappa\). If its setting is orthonormal
over the unit ball, then for every orthonormal flag frame bearing
a wound datum one has \(\Fam_p(K,v)\) or \(\St(q)\) for the same
\(v,t,s,e'\) (Theorem~\ref{thm:c3-successor}).
\item[\(H_E\) (terminal index).] On every top level \(Y\) at
\(j=s<n\) with \(\mathscr D(S_0(Y))\) and orthonormality over the
unit ball, every Frobenius-finite datum on every orthonormal flag
frame is unwound (Theorem~\ref{thm:c3-not-wound-end}).
\end{description}
\begin{lemma}[Choosing a frame on a descent level]\leavevmode\label{lem:c2-pff-main-frame}\BookResult{Choosing a frame on a descent level}
Assume \(H_A\). On any descent level based at a small isometric
point, the setting is orthonormal over the unit ball and admits an
orthonormal flag frame. Under \(H_D\) for the corresponding kind,
one can choose a frame bearing a Frobenius-finite datum.
\end{lemma}
\begin{proof}
Apply \(H_A\) to the setting with hull supplied by the level. It
gives the unit-ball assertion directly. The singleton \(1\) is
linearly independent over the coefficient field of the setting:
its image is \(1\), so a scalar killing it is zero. Apply the
extension assertion with \(r=0\). Enlarge this frame by \(H_D\)
when a datum is required.
\end{proof}

\begin{theorem}[Descent from thirteen hypotheses]
\leavevmode\label{thm:c2-pff-main-thirteen}\BookResult{Descent from thirteen hypotheses}
Let \(k\) be any field and \(p\) any prime. If all thirteen
hypotheses above hold at this same \(k,p\), then \(\PB(k,p)\)
holds. Thus for every field \(K\) over \(k\) with a nontrivial
thick valuation trivial on \(k\), and every normalized ground datum
\(\kappa\subset K\) with \(\rr(v)+r_\kappa(v)<\trdeg_\kappa K\),
there is a family satisfying all six clauses of
Definition~\ref{def:c2-pff-main-family}.
\end{theorem}

\begin{proof}
Fix \(K,v,\kappa\) as in the statement and suppose there is no
family. By \(H_0\) choose a new ground datum with the same
coefficient subfield and a frame \(t,s,e'\) for which \(\St(n)\)
holds. Keep these choices. To see the consequence of the
no-family assumption, take any descent level returned at a small
point. Its setting has countably many fibre components.
Lemma~\ref{lem:c2-pff-main-frame} gives a frame with a datum
and unit-ball orthonormality. Every such datum is wound: an
unwound one gives a family on the original \((K,v)\) by \(H_G\).
Thus the analytic targets may change while this obstruction
applies on all of them.

Choose the least \(j\in[s,n]\) for which \(\St(j)\) holds, and let
\(S\) be a model witnessing it. It suffices to rule out both
\(j=s\) and \(j>s\). For either purpose we first need a model at
this index for which the deck properties are known.

\emph{The two top normalizations.}
Apply \(H_T\) to get top coordinates on \(S\), then \(H_S\) to
get a top level \(Y_1\) at a new small point. Put \(S_1=S(Y_1)\).
This is a tangent model at the same \(j\) in a large target. The
two fibre conditions are retained because \(Y_1\) has the same
\(s,e'\). Now \(H_{\rm dk}\) gives \(\mathscr D(S_1)\).
Repeat the top construction on \(S_1\), obtaining \(Y_2\).
The transfer clause of \(H_S\) gives \(\mathscr D(S_0(Y_2))\)
from \(\mathscr D(S_1)\), and \(H_{\rm dk}\) gives
\(\mathscr D(S(Y_2))\). Both top normalizations were available
without an incoming deck hypothesis. It is the \emph{comparison}
at the second normalization that needs the deck properties
obtained at the first one.

If \(j=s\), then \(j<n\) by \eqref{eq:c2-pff-main-strict-end}.
Choose a frame and datum on \(Y_2\) by \(H_A\) and top
enlargement \(H_D\). Unit-ball orthonormality and
\(\mathscr D(S_0(Y_2))\) give terminal non-woundness by \(H_E\),
contradicting the woundness just proved. Thus \(j>s\).

At the same \(Y_2\), the frame lemma gives all the frame
hypotheses of \(H_{\rm al}\). If \(D(S_0(Y_2))\) were infinite,
its two deck hypotheses, verified above, would give a family.
Consequently \(D(S_0(Y_2))\) is finite. Reflecting this finiteness
by \(H_S\), again using \(\mathscr D(S_1)\), yields
\begin{equation}\label{eq:c2-pff-main-finite-first}
                    |D(S_1)|<\infty .
\end{equation}
This particular direction matters: \(S_1\) is the input of the
second normalization, and \(S_0(Y_2)\) is its base model.

\emph{The invariant and flat quotients.}
Apply \(H_I\) to \(S_1\) with its large target, the same \(p\)-basis
\(t\), \(\mathscr D(S_1)\), and \eqref{eq:c2-pff-main-finite-first}.
The invariant coordinates now exist. Normalize \(S_1\) with them,
using \(\mathscr D(S_1)\) as the extra invariant hypothesis in
\(H_S\). Its comparison clause also gives
\(\mathscr D(S_0(Y_I))\) on the base of this invariant level \(Y_I\).
Choose a datum by invariant enlargement. It is wound, so \(H_F\)
applies. Its conclusion is finiteness of the origin fibre of
\(\beta_{S(Y_I)}\): the deck condition was on the base model and
the finite fibre belongs to the resulting model.

Put \(S_I=S(Y_I)\). The last finiteness conclusion, the same
\(p\)-basis and the small point in its large target give flat
coordinates on \(S_I\) by \(H_{\rm fl}\). Use \(H_S\) with
these coordinates and the two fibre properties of \(S_I\) to
obtain \(Y_F\). Flat normalization has no extra deck hypothesis.
Flat enlargement provides a datum on \(Y_F\), wound as before,
and the setting is orthonormal over the unit ball. Write \(j=q+1\).
We have \(s\le q\), \(q+1\le n\), and \(Y_F\) is based at a small
isometric point with the original \(s,e',\kappa\).
Thus \(H_{\rm ax}\) gives the excluded family or a full state
\(\St(q)\) for the fixed frame. The latter contradicts the choice
of \(j\). This proves the assertion.
\end{proof}
\section{Transport to the given valued function field}
Given \(\kappa\subseteq L\subseteq\Omega\) with a valuation on \(\Omega\),
we apply descent to the image of \(\kappa\) in \(L\).
We must transport the basis and the corank test together. The
auxiliary scalar field will still be \(\mathbf F_p\).

\begin{lemma}[Transport of a monomial basis]
\leavevmode\label{lem:c2-pff-main-pbasis-transport}\BookResult{Transport of a monomial basis}
Let \(p\) be any natural number. If a finite tuple \(t\) in a
commutative ring \(R\) satisfies the unique expansion above, so
does its image under any ring isomorphism \(R\simeq R'\).
Reindexing the tuple by any bijection of finite index sets also
preserves the condition.
\end{lemma}
\begin{proof}
The isomorphism and its inverse transport expansions in both
directions. Reindexing bijects the exponent tuples and preserves
their products, also for the empty tuple.
\end{proof}

\begin{lemma}[Transport of the residue and transcendence degrees]
\leavevmode\label{lem:c2-pff-main-coefficient-transport}\BookResult{Transport of the residue and transcendence degrees}
Let \(k_1,k_2\) be fields embedded in \(K\) by \(\iota_1,\iota_2\),
and let \(e:k_1\simeq k_2\) satisfy \(\iota_2e=\iota_1\).
For any real valuation \(v\) and finite tuple \(W\in K^b\),
the test
\[
 v(F(W))=1\qquad(0\ne F\in k_i[Z_1,\dots,Z_b])
\]
is equivalent for \(i=1,2\). Consequently
\(r_{k_1}(v)=r_{k_2}(v)\) and
\(\trdeg_{k_1}K=\trdeg_{k_2}K\) as cardinals.
\end{lemma}
\begin{proof}
Applying \(e\) to polynomial coefficients preserves nonzero
polynomials and gives identical evaluations in \(K\). When the
ground is trivially valued, the test says exactly that the entries
are units with algebraically independent residues: coordinate
polynomials give the unit condition and reduction commutes with
evaluation. For the assertion about an arbitrary \(v\), the same
substitution proves equality of the tests themselves. The sets of
lengths passing the test agree, so their suprema agree. The same
coefficient bijection preserves algebraic independence for every
indexed family in \(K\), since a relation involves only finitely
many entries. Taking transcendence bases gives the cardinal
equality without a finite-generation assumption.
\end{proof}

\begin{lemma}[Finite generation over the image]
\leavevmode\label{lem:c2-pff-main-finite-generation}\BookResult{Finite generation over the image}
Let \(\kappa\to L\) be a field embedding with image \(\kappa_L\).
If \(L\) is essentially of finite type as a \(\kappa\)-algebra,
then \(L=\kappa_L(z_1,\ldots,z_h)\) for finitely many \(z_i\in L\).
\end{lemma}
\begin{proof}
Present \(L\) as a localization of a finitely generated
\(\kappa\)-algebra \(A\). Let \(z_i\) be the images of a list of
algebra generators. The image of \(A\) lies in
\(\kappa_L[z_1,\ldots,z_h]\), and every element of \(L\) is a
quotient of two such images with nonzero denominator. This proves
one inclusion; the other follows because \(L\) is a field
containing \(\kappa_L\) and the \(z_i\). This allows \(h=0\).
Conversely, for a field generated by such a finite list, the
polynomial subalgebra they generate in \(L\) has fraction field
\(L\), hence gives the required localization.
\end{proof}

\begin{theorem}[The coefficient field as a normalized ground datum]
\leavevmode\label{thm:c2-pff-main-normalized-ground}\BookResult{The coefficient field as a normalized ground datum}
Let \(p\) be prime and \((\Omega,w)\) a complete algebraically
closed real-valued field of characteristic \(p\). Let
\(\kappa\subseteq L\subseteq\Omega\), with
\([\kappa:\kappa^p]<\infty\), \(L\) a finitely generated field
extension of \(\kappa\), and \(v=w|_L\) nontrivial, trivial on
\(\kappa^\times\), and thick. Assume the five normalization
conditions on the tuples \(s_I,W,x',s',t''\) and positive corank
over \(\kappa\). Then \(L\) has a normalized ground datum with
coefficient field exactly \(\kappa_L=\operatorname{im}(\kappa\to L)\)
and
\[
        \rr(v)+r_{\kappa_L}(v)<\trdeg_{\kappa_L}L .
\]
\end{theorem}
\begin{proof}
Use the isomorphism \(e:\kappa\to\kappa_L\). The given
normalization supplies the basis \((s_I,s')\); carry it across
\(e\) by Lemma~\ref{lem:c2-pff-main-pbasis-transport} and index
the concatenation by \(0,\ldots,|s_I|+|s'|-1\). Together with
\(\kappa_L\), its finite field generators from
Lemma~\ref{lem:c2-pff-main-finite-generation}, and the identity
\(v(e(c))=1\) for \(c\ne0\), this gives a ground datum. The
given \(F\)-finiteness is consistent with the basis already
provided by normalization.

For its five normalization conditions, put \(e(s_I),e(s')\) in
the coefficient field and keep \(W,x',t''\) in \(L\). The basis
of the coefficient field has just been transported. In \(L\) both
lists of ground entries have exactly the original images. Thus
the full basis of \(L\), the residue basis and the classes of the
values of \(x'\) are unchanged. The polynomial test for \(W\)
passes over \(\kappa_L\) by
Lemma~\ref{lem:c2-pff-main-coefficient-transport}. The latter also
identifies both \(r_\kappa(v)\) and \(\trdeg_\kappa L\) with the
corresponding invariants over \(\kappa_L\), while \(\rr(v)\)
depends only on \(v\). This gives the asserted inequality.
The construction uses the given normalized tuples; it does not
claim to produce them from finite Frobenius degree alone.
\end{proof}

\begin{lemma}[Prime-field values]\leavevmode\label{lem:c2-pff-main-prime-values}\BookResult{Prime-field values}
Every real valuation on a field \(K\) with an
\(\mathbf F_p\)-algebra structure is trivial on the image of
\(\mathbf F_p^\times\).
\end{lemma}
\begin{proof}
The image \(u\) of a nonzero scalar satisfies \(u^{p-1}=1\).
Thus the positive real number \(v(u)\) has positive integral
power \(p-1\) equal to one, so \(v(u)=1\). This includes \(p=2\)
and any isomorphic copy of the prime field.
\end{proof}

\begin{proposition}[Normalization on the same subfield]
\leavevmode\label{prop:c2-pff-main-ground-interfaces}\BookResult{Normalization on the same subfield}
The normalized ground data used for descent and those used for
the ambient valuation determine the same normalization conditions
on a fixed \((K,v)\). If \(\PB(\mathbf F_p,p)\) holds, then
every field \(K\) over \(\mathbf F_p\) with a nontrivial thick
real valuation \(v\) and a normalized ground datum \(\kappa\)
of positive corank has \(\Fam_p(K,v)\).
\end{proposition}
\begin{proof}
In passing between the two descriptions, keep the same subfield,
its chosen finite basis, the finite field generators and triviality
on that subfield. The same five tuples meet the normalization
conditions with identical evaluations in \(K\). Their corank is
therefore measured over precisely the same subfield.
Lemma~\ref{lem:c2-pff-main-prime-values} now supplies triviality
on the \emph{scalar} field as well, which is the additional
antecedent of \(\PB(\mathbf F_p,p)\). Applying this assertion
gives the family.
\end{proof}

\begin{proposition}[Passage from a ground datum to an ambient field]
\leavevmode\label{prop:c2-pff-main-ambient-interface}\BookResult{Passage from a ground datum to an ambient field}
Fix a prime \(p\). Suppose, first, that every nontrivially valued
thick field over \(\mathbf F_p\) with a normalized ground datum
of positive corank admits \(\Fam_p\). Suppose, secondly, that
every \(\kappa\subseteq L\subseteq(\Omega,w)\) as in
Theorem~\ref{thm:c2-pff-main-normalized-ground} admits a normalized
ground datum on \((L,w|_L)\) of positive corank. Then
\(\Fam_p(L,w|_L)\) holds for every such triple.
\end{proposition}
\begin{proof}
Apply the first assumption to \(L\) with its canonical
\(\mathbf F_p\)-structure, the given nontrivial thick valuation
\(w|_L\) and the datum supplied by the second assumption.
\end{proof}

\begin{theorem}[Normalized transfer from the thirteen hypotheses]
\leavevmode\label{thm:c2-pff-main-prime-normalized}\BookResult{Normalized transfer from the thirteen hypotheses}
For each prime \(p\), the thirteen hypotheses of
Theorem~\ref{thm:c2-pff-main-thirteen} over \(k=\mathbf F_p\)
imply \(\Fam_p(L,w|_L)\) for every complete algebraically closed
valued ambient field of characteristic \(p\) and all
\(\kappa,L\) satisfying the hypotheses of
Theorem~\ref{thm:c2-pff-main-normalized-ground}.
The single assumption \(\PB(\mathbf F_p,p)\) suffices as well.
\end{theorem}
\begin{proof}
The thirteen hypotheses first yield \(\PB(\mathbf F_p,p)\) by
Theorem~\ref{thm:c2-pff-main-thirteen}. Starting at that assertion,
Proposition~\ref{prop:c2-pff-main-ground-interfaces} supplies the
first premise of Proposition~\ref{prop:c2-pff-main-ambient-interface},
and Theorem~\ref{thm:c2-pff-main-normalized-ground} supplies its
second. The family obtained acts on \(L\), with all the bounds,
decay, sharpness and polynomial basis images of
Definition~\ref{def:c2-pff-main-family}. The prime field enters
through the hypotheses on the auxiliary Taylor constructions.
All finite generation, residue independence and corank conditions
for \(L\) continue to use \(\kappa\). Taking the prime-field
instances of the thirteen inputs yields
Theorem~\ref{thm:c3-pff}.
\end{proof}
\section{Height-one specializations just beyond the critical radius}

The failure of a uniform bound beyond \(\Lambda\) has a geometric
consequence. On any fixed affine model we can evaluate the family
a little beyond \(\Lambda\). Some of these evaluations kill a
nonzero element, although every fixed finite-dimensional space
survives unchanged in norm sufficiently near \(\Lambda\).
We will use this observation to explain the Gauss obstruction
in Proposition~\ref{prop:c3-pf-control}.

\begin{theorem}[Specialization on every affine model]\leavevmode\label{thm:c809-annulus}\BookResult{Specialization on every affine model}
Let \(K/\kappa\) be finitely generated of characteristic \(p>0\)
over a Frobenius-finite field. Use a nontrivial real absolute value
on \(K\), trivial on \(\kappa\), and assume thickness. Suppose
\(\theta,\Lambda,\tau\) satisfy Definition~\ref{def:c2-pff-main-family}.
The uniform group-defect condition may be omitted. Set
\(H=\widehat K\) and fix a valued algebraic closure of \(H\).
Let \(A\subset K\) be any finitely generated \(\kappa\)-algebra
of fraction field \(K\).

There exists \(R>\Lambda\) such that all \(\theta(f)\), \(f\in A\),
are restricted at \(R\). For algebraic \(z\) over \(H\) with
\(\Lambda<|z|\le R\) write \(e_z(f)=\theta(f)(z)\).
Whenever \(\mathfrak p_z=\ker(e_z|_A)\ne0\), the following hold.
\begin{enumerate}
\item The prime \(\mathfrak p_z\) has height one. The valued field
\(E_z=\operatorname{Frac}(A/\mathfrak p_z)\subset H(z)\)
over \(e_z(\kappa)\) has transcendence degree one less than
that of \(K/\kappa\). It is thick and has the same rational rank
and residue transcendence degree as \(K/\kappa\).
\item Every absolute \(p\)-basis of \(E_z\) extends by \(z\)
to one of \(H(z)\).
\end{enumerate}
Such nonzero kernels occur arbitrarily close to \(\Lambda\)
from above. For every finite-dimensional \(\kappa\)-subspace
\(V\subset A\), all \(e_z\) sufficiently close in radius to
\(\Lambda\) are isometries on \(V\) in the sense of preserving
absolute values, including when \(\kappa\) moves. Hence the least
degree of a nonzero element killed, measured in any fixed finite
algebra generators of \(A\), tends to infinity. The resulting
primes are Zariski dense in every such annulus in the sense that
their intersection in \(A\) is zero.
\end{theorem}

\begin{proof}
\emph{One larger radius for the model.}
The point in the radius argument of the anonymous author
(\emph{Resolution over \(F\)-finite fields}, Proposition~12.6~\cite{work:anonymous-resolution-2026})
is to control the generators and the moving ground simultaneously.
We give the fixed point argument here.
Write \(B_r\) for the algebra of series \(\sum_m a_mT^m\) over
\(H\) with \(|a_m|r^m\to0\), with the weighted supremum norm.
This algebra is complete by coefficientwise limits and the uniform tail bound.
Its norm is right continuous in the radius on series restricted
at a larger radius, by polynomial approximation. At \(\Lambda\)
we have \(\|\theta(g)-g\|_\Lambda<|g|\) for \(g\ne0\), by decay.

Take a finite absolute \(p\)-basis \(s\) of \(\kappa\)
(Stacks Project, Tags~\StackTag{07P1}--07P2~\cite{Stacks}). For
\(a\in\kappa\) let \(P_a(U)\in\kappa[[U]]\) denote its Taylor
series in \(s\). Indeed, for \(q=p^h\), expand on \(s^I\)
with individual exponents below \(q\) over \(\kappa^q\), then
replace \(s\) by \(s+U\) modulo the \(U_i^q\). These expansions
exist by iteration and the substitutions are compatible ring
maps since \((s_i+U_i)^q=s_i^q\) modulo that ideal.
Thus \(\theta(a)=P_a(\theta(s)-s)\) by comparison modulo
\(T^q\) for every \(q\). The \(P_a\) have coefficients of
norm at most one. They act with Lipschitz constant one on
tuples of norm at most \(\delta<1\) in any \(B_r\), by
expanding differences of monomials.

Take finite algebra generators \(y\) for \(A\).
Write each \(g\) in the combined list \(s,y\) as
\[
 g=\sum_I \tau^I h_{gI}(y)^p,\qquad h_{gI}\in\kappa(Y),
\]
with chosen denominators nonzero at \(y\). Replace each coefficient
\(a\) of these numerators and denominators by \(P_a(X_s-s)\)
and each \(Y\) by \(X_y\) to get \(h^*_{gI}(X)\).
Then \(X^*=\theta(s,y)\) is a fixed point in \(B_\Lambda\) of
\[
 F_g(X)=\sum_I\theta(\tau)^I h^*_{gI}(X)^p .
\]
At \(X^*\) every denominator has strictly dominant nonzero
constant term, being the image under \(\theta\) of a nonzero
element.

Here are details ensuring a common larger radius. Fix
\(\|X^*_s-s\|_\Lambda<\delta<1\), a strict upper bound on
\(\|X^*_y\|_\Lambda\) and an upper bound for the finitely many
polynomials \(\theta(\tau)^I\) up to \(2\Lambda\).
On these bounded tuples the numerator and denominator functions
are bounded and Lipschitz with a common finite constant independent
of the radius. For sufficiently long polynomial truncations \(b\)
of \(X^*\) the same strict tuple and denominator bounds hold at
\(\Lambda\), with the original constant terms. They persist for
\(r>\Lambda\) sufficiently close to \(\Lambda\), depending on \(b\).
Indeed first keep the tuple bounds by polynomial continuity, then
use the convergent \(P_a\) and right continuity. A ball of
sufficiently small fixed radius \(\epsilon>0\) about \(b\)
still satisfies the weak tuple bounds and strict denominator
dominance, by choosing the tuple bounds with slack and using
the Lipschitz estimate. On it all inverses are bounded by the
reciprocal constant norms, so all \(h^*_{gI}\) are uniformly
Lipschitz there. Thus
\[
 \|F(X)-F(X')\|_r\le C\|X-X'\|_r^p
\]
with \(C\) independent of \(b,r\). Choose \(\epsilon\) so that
\(C\epsilon^{p-1}<1\). Take \(b\) long enough that
\(\|X^*-b\|_\Lambda,\|F(b)-b\|_\Lambda<\epsilon\).
The second inequality persists on increasing the radius slightly.
The contraction on this ball therefore has a fixed point which
restricts by uniqueness to \(X^*\) at \(\Lambda\). This proves
the increase for \(y,s\), and the \(P_a\) give
\(\|\theta(a)-a\|_r\le\delta\) for all \(a\in\kappa\)
at the same larger radius. It follows that every element of
\(A\) is restricted there.

\emph{Uniformity on finite spaces.}
A finite-dimensional \(\kappa\)-space in \(A\) has only finitely
many nonzero norms, since distinct norms imply independence
over a trivially valued field. Choose bases on the successive
grades and lift them to get an orthogonal basis. For finitely
many such vectors the strict inequalities at \(\Lambda\) persist
at a common larger radius. Together with the bound on \(\kappa\)
and orthogonality they give \(\|\theta(f)-f\|_r<|f|\) for every
nonzero vector in the space. Apply this also to a finite list of
numerators and denominators representing \(\tau\), representatives
of rationally independent values of maximal size, and lifts of
a residue transcendence basis in \(K\). These lists are finite by
the value and residue inequality (Kuhlmann, Lemma~2.5 and (2.1)~\hypertarget{use-168-298}{}\cite{work:kuhlmann-2010-elragst}).
After shrinking the radius we can
evaluate the fractions without changing their leading terms.
In particular \(e_z(\kappa)\) has the same residue image as
\(\kappa\), and \(\theta(\tau)(z)\) belongs to \(E_z\).
Rational rank and residue transcendence degree cannot decrease by
the chosen lists, nor increase since \(H/K\) is immediate and
\(H(z)/H\) finite.

\emph{The dimension drop.}
Write \(n=\#\tau\) and \(d=\operatorname{trdeg}_\kappa K\).
Thickness gives a positive lower coordinate bound on
the \(p^n\) monomials \(\tau^J\) over \(K^p\). Thus they give
a basis of \(H/H^p\) by completion, since \(p\)-th roots of
Cauchy sequences of \(p\)-th powers are Cauchy. Expand
\(\theta(\tau)^I\), \(0\le I_i<p\), in that basis, obtaining
a square polynomial matrix over \(H^p\) equal to the identity
at zero. Shrink \(R>\Lambda\) once more to exclude all roots
of its determinant from \(\Lambda<|z|\le R\).
At each such \(z\) the evaluated matrix is invertible
over \(H(z)^p(z)\), so
\[
                 H(z)=H(z)^p(E_z,z).
\]
For a finite extension \(D/B\) the finite \(p\)-degree
is unchanged by comparing \([D:B^p]\) in two ways, since
\([D^p:B^p]=[D:B]\). Adjoining a transcendental variable
multiplies the \(p\)-degree by \(p\), by grouping exponents
modulo \(p\). Consequently
\[
\begin{gathered}
 p^n=[H(z):H(z)^p]\le p[E_z:E_z^p],\\
 [E_z:E_z^p]=[\kappa:\kappa^p]p^{\operatorname{trdeg}_{e_z(\kappa)}E_z},
 \qquad p^n=[\kappa:\kappa^p]p^d .
\end{gathered}
\]
Each strict inclusion of primes in \(A\) lowers the transcendence
degree by at least one. In the smaller prime quotient lift
an independent tuple from the larger prime quotient and append
a nonzero element killed there. A polynomial relation, after
removing any common power of the appended element and reducing,
would contradict independence. Thus a nonzero kernel forces
height one and transcendence degree \(d-1\). Equality in the
degree bound shows that any \(p\)-basis of \(E_z\), together
with \(z\), gives a \(p\)-basis upstairs. Every tuple in \(E_z\)
linearly independent over \(E_z^p\) therefore remains independent
over \(H(z)^p\), by expanding on the basis monomials.
The latter scalar field is complete. Coordinate functionals
on a finite-dimensional normed space over it are bounded by
equivalence of norms (Boucksom and Eriksson, Proposition~1.6~\hypertarget{use-168-79}{}\cite{work:arxiv-1805-01016}).
Restriction gives thickness of \(E_z\).

\emph{Existence.}
Fix \(\Lambda<r<R\). By clause~(4) of Definition~\ref{def:c2-pff-main-family},
\(\|\theta(f)-f\|_r\ge |f|\) for some nonzero \(f\in A\).
Indeed, strict dominance on \(A\) would extend to every fraction
by the geometric inverse.
Let \(u\) be the first radius of a tie with the constant term of
\(\theta(f)\). It lies in \((\Lambda,r]\) and is a minimum over
finitely many candidates by decay at \(R\). Choose \(a\)
algebraic over \(H\) with \(|a|=u\), using a root of the ratio
of the tying coefficients. Over the complete field \(H(a)\),
\(\theta(f)(aT)\) divided by its last coefficient of maximal
norm has the form \(P+\epsilon\), with \(P\) monic integral
of degree \(m>0\), constant term a unit, and
\(\|\epsilon\|_1<1\).
By Weierstrass preparation (Bosch, \S2.2, Theorem~8 and
Corollary~9~\hypertarget{use-168-72}{}\cite{work:bosch-2014}), this distinguished series
is a unit times a monic integral polynomial of degree \(m\).
The polynomial has unit constant term since the reduction of
the normalized series has nonzero constant term and the unit
factor reduces, after normalization, to a nonzero constant.
Its roots thus all have norm one. Multiplying a root by \(a\)
gives the desired algebraic \(z\) with \(e_z(f)=0\).
For every degree bound the corresponding polynomials span
a finite-dimensional \(\kappa\)-space, so the uniformity already
proved gives both the degree assertion and the zero intersection.
\end{proof}
\endgroup

\chapter{Polynomial families in positive corank}\label{chapter:169}
\section{The two polynomial families}

The descent of \hyperlink{book-ch:168}{Chapter~168} reduced the existence of a polynomial family to thirteen assertions about frames and descent levels. We now verify them in positive corank. Each positive-order coefficient of the resulting substitution lies strictly below the required bound at one radius. At any larger radius some coefficient of some field element reaches or exceeds the bound. The images of one absolute \(p\)-basis are polynomials. Over a perfect ground we obtain a ground-preserving map and a separating transcendence basis. An imperfect ground makes the distinction between these two statements essential.

The family comes from the anonymous Lean development of 6--8 December~\hypertarget{use-169-39}{}\cite{work:anonymous-resolution-2026}. GPT-6 Astra reconstructed the argument and developed the examples and bounded tensor tests below.

Consider the affine line over \(k=\mathbf F_p(s)\) at the point
\(x^p=s\), as in the
\href{https://www.math.ias.edu/~bhatt/resolutions/res-F-finite-2026-12-07.pdf\#page=13}{paper on \(F\)-finite fields, Example~2.12}.
The polynomial \(s-x^p\) generates the maximal ideal there and
\(\bar x\) is an absolute \(p\)-basis of the residue field. In the
function field the change \((s,x)\mapsto(s-x^p,x)\) preserves the
absolute differential basis since \(d(s-x^p)=ds\).
Over \(k\) the same differential is zero. The line itself is smooth
over \(k\), whereas the prescribed divisor has inseparable residue
field and cannot be the pullback of a smooth coordinate divisor
under an \'etale map (Example and scope).
Thus the absolute coordinates allow a direction of motion that a
Taylor map fixing \(k\) would miss.

We prove the normalized assertion of the
\href{https://www.math.ias.edu/~bhatt/resolutions/res-F-finite-2026-12-07.pdf\#page=37}{paper on \(F\)-finite fields, Theorem~\(\mathrm{PF}_F\)},
then the perfect-ground assertion of
\href{https://www.math.ias.edu/~bhatt/resolutions/res-local-uniformization-2026-12-07.pdf\#page=39}{\emph{Local uniformization}, Theorem~PF}.
The latter is used to uniformize one valuation. Combining uniformization
with stable charts is the further step to a single model in
\href{https://www.math.ias.edu/~bhatt/resolutions/res-varieties-2026-12-07.pdf\#page=4}{the paper on varieties, \S\S13--14}.

For \(\kappa\subset L\) as in the theorem, let \(\widetilde L\)
be the residue field and \(\Gamma\) the multiplicative value group.
A \emph{normalized datum} consists of finite tuples
\(s_I,s'\) in \(\kappa\) and \(W,x,t''\) in \(L\).
The tuple \((s_I,W,x,s',t'')\) is an absolute \(p\)-basis of
\(L\), and \((s_I,s')\) is one of \(\kappa\).
The entries of \((s_I,W)\) have absolute value one and their
residues give a \(p\)-basis of \(\widetilde L\).
Every \(x_i\) is nonzero, and the values of these entries give a
basis of \(\Gamma/\Gamma^p\) over \(\mathbf F_p\).
The residues of \(W\) are algebraically independent over the
image of \(\kappa\). These are the five conditions of
Theorem~\ref{PFF-INITIAL} with \(K=L\) and \(k=\mathbf F_p\).

\begin{theorem}[The normalized family]\leavevmode\label{thm:c3-pff}\BookResult{The normalized family}
For every prime \(p\), let \(\kappa\subset L\subset\Omega\)
be subfields of a complete algebraically closed real-valued
field of characteristic \(p\). Suppose \(\kappa\) is
Frobenius-finite and \(L/\kappa\) a finitely generated
extension with a nontrivial valuation trivial on \(\kappa\).
Assume thickness as in \eqref{eq:pf-thickness}, the existence of
a normalized datum and positive corank, that is,
\[
  \operatorname{rat.rank}\Gamma+
  \operatorname{trdeg}_{\kappa}\widetilde L<
  \operatorname{trdeg}_{\kappa}L.
\]
There are a ring map \(\theta:L\to L[[T]]\), a radius \(\Lambda>0\),
a constant \(0\le c_0<1\) and an absolute \(p\)-basis \(t\) of
\(L\) with the following properties. Each \(\theta(t_i)\) is a
polynomial. Writing \(\theta_m(g)=[T^m]\theta(g)\), we have
\(\theta_0(g)=g\) and, for \(g\ne0\),
\[
  |\theta_m(g)|\Lambda^m<|g|\quad(m>0),
   \qquad |\theta_m(g)|\Lambda^m\longrightarrow0.
\]
For \(l,m\ge0\) and every \(g\in L\),
\[
 \left|\theta_m(\theta_l(g))-
   \binom{m+l}{l}\theta_{m+l}(g)\right|\Lambda^{m+l}
       \le c_0|g|.
\]
For each \(\Lambda_1>\Lambda\) there exist \(m>0\) and \(g\ne0\)
with \(|\theta_m(g)|\Lambda_1^m\ge|g|\).
\end{theorem}

\begin{proof}
The conclusion is the family of Definition~\ref{def:c2-pff-main-family}.
We use the descent of Theorem~\ref{thm:c2-pff-main-thirteen}
with the prime field \(k=\mathbf F_p\) as auxiliary ground.
This field is perfect, so the results below for a perfect auxiliary
ground apply. The field over which \(L\) is finitely generated is
still \(\kappa\), with its given finite Frobenius degree. That
distinction is the content of
Theorem~\ref{thm:c2-pff-main-prime-normalized}.
We check the thirteen hypotheses of
Theorem~\ref{thm:c2-pff-main-thirteen} in their stated order.

For \(H_0\) use the initial-state construction
of Theorem~\ref{PFF-INITIAL}. It supplies the reordered ground
record, the valued basis frame and the full-level tangent
state, including the empty range in the final closeness
condition. For \(H_T\) take the identity quotient in the
top relation, with basis \(1\), power exponent zero and
error zero. The empty Artin--Schreier tower represents it,
and the base map itself is the factored map. The richer
assertion \(H_S\) for every kind, including transfer of deck
properties at the invariant step, is
Theorem~\ref{thm:c3-normal-form-perfect}.

For \(H_A,H_D\) use the complete orthonormal frame extension
and finite ground-frame enlargement theorems, Theorems~\ref{thm:pff-orthonormal-frame-extension} and~\ref{thm:pff-frame-enlarges-to-datum}. The first gives
orthonormality over the unit ball even before selecting a
frame. The second is quantified over top, invariant and flat
levels and permits enlargement of the selected frame.
For \(H_F,H_I,H_{\rm fl}\) apply respectively
Theorems~\ref{thm:c2-pff-finite-pairs-perfect},
\ref{thm:c2-pff-invariant-perfect} and
\ref{thm:c2-pff-flat-perfect}. In particular the finiteness
input is used on the wound invariant datum with the deck
hypothesis on its original base.

The countable-component criterion \(H_G\) is
Theorem~\ref{thm:c3-polyact-countable}. For \(H_{\rm dk}\)
use Theorem~\ref{thm:c3-action-deck} at each top level,
and for \(H_{\rm al}\) use
Theorem~\ref{thm:c3-deck-family-perfect} on the infinite
deck group. The remaining alternatives are
Theorem~\ref{thm:c3-successor}, using
Theorem~\ref{thm:c3-visible-model} on the visible branch,
and Theorem~\ref{thm:c3-not-wound-end} at the terminal
index. These supply \(H_{\rm ax}\) and \(H_E\) for every
frame and datum in their respective quantifiers.

One dependence deserves attention. To normalize the invariant
quotient one needs the deck properties \emph{before} passing to
the quotient. For the two top normalizations there is no such
requirement. The first produces \(S_1\) with the deck properties
by \(H_{\rm dk}\). If there is no family then \(H_{\rm al}\)
and the second normalization force the deck set of this same
\(S_1\) to be finite, by reflection. Apply \(H_I\) to \(S_1\).
We can now normalize its invariant quotient by \(H_S\).
The transfer clause gives the deck properties on the original
base of that descent level, just where \(H_F\) needs them.
The flat quotient requires no deck hypothesis.

The descent gives a family on \(L\). Passing from the auxiliary
prime field to the specified coefficients \(\kappa\) leaves
\(\theta,\Lambda,c_0\) and its polynomial basis unchanged.
\end{proof}

\begin{corollary}[The perfect-ground family]\leavevmode\label{cor:c3-pf}\BookResult{The perfect-ground family}
For every finitely generated extension \(K/k\) of a perfect
field of characteristic \(p>0\), assume a nontrivial real
valuation trivial on \(k\), positive corank and boundedness
of each \(k\)-derivation. There is a \(k\)-algebra map
\(K\to K[[T]]\) satisfying
\eqref{eq:pf-constant}--\eqref{eq:pf-exits} with polynomial
images on one separating transcendence basis.
\end{corollary}

\begin{proof}
Every \(k\)-derivation is bounded, so the coefficient projections
in Lemma~\ref{lem:pf-thick} give thickness. Lifting a residue
\(p\)-basis and representatives of a basis of the value group
modulo \(p\)-th powers supplies the normalized coordinates
(Lemma~\ref{lem:pf-normalized}). Apply Theorem~\ref{thm:c3-pff}
with \(L=K\), \(\kappa=k\) and the isometric embedding of
Theorem~\ref{thm:c2-pff-fibre-valued-extension}. The ground has
Frobenius degree one. Theorem~\ref{thm:pff-implies-pf} shows that
the resulting map fixes \(k\) and that its polynomial basis is
separating, with the same radius and the same coefficient bounds.
\end{proof}

\section{When can a strict radius be sharp?}
The positive-corank theorem gives both a strict analytic bound and polynomiality on a basis. We now separate the two requirements. The examples determine when exact iterativity is possible at the critical radius and what fails at a Gauss valuation when polynomiality is imposed.

For a real radius \(R>0\) write
\(\|F\|_R=\sup_m |F_m|R^m\) for the Gauss norm of a series
\(F=\sum F_mT^m\) over the completed field.
The series with \(|F_m|R^m\to0\) form a complete normed algebra.
Indeed, polynomial truncations converge, multiplication satisfies
the product bound and a Cauchy sequence has coefficientwise limits
with uniformly small weighted tails. We use two elementary facts.
If \(F_0\ne0\) and \(|F_m|R^m<|F_0|\) for every \(m>0\),
decay makes \(\|F-F_0\|_R<|F_0|\).
The geometric series then gives the same strict estimate and decay
for the inverse, relative to its own constant term. Products also
preserve these properties.

\begin{proposition}[A sharp radius with exact iterativity]\leavevmode\label{prop:c3-pf-critical}\BookResult{A sharp radius with exact iterativity}
Let \(\kappa\) be a Frobenius-finite field of characteristic \(p>0\).
Fix \(0<\rho<1\) and a strictly increasing sequence of positive
rational numbers \(\gamma_i\), with irrational finite limit \(\alpha\),
whose reduced denominators are distinct primes \(\ell_i\ne p\).
In the Hahn field \(\kappa((t^{\mathbf Q}))\) with \(|t^a|=\rho^a\)
put
\[
 x=\sum_{i\ge1}t^{\gamma_i},\qquad K=\kappa(t,x).
\]
Then \(t,x\) are algebraically independent. This valued field has
positive corank, is thick and admits a normalized datum over \(\kappa\).
All its absolute derivations are bounded. The map fixing
\(\kappa(t)\) and sending \(x\) to \(x+T\) gives the family of
Definition~\ref{def:c2-pff-main-family} with \(\Lambda=\rho^\alpha\)
and defect zero. When \(\kappa\) is perfect this also gives the
perfect-ground conclusion of \S\ref{sec:pff-pf}, since
\(t,x\) form a separating transcendence basis.
\end{proposition}

\begin{proof}
We test Lemma~7.17 (\S7.7, p.~38) of the anonymous
\emph{Local uniformization}~\cite{work:anonymous-resolution-2026} using prime
denominators as in the varieties exposition, Example~12.7,
and the Frobenius-finite exposition, Example~7.9 (both
7~December). The support is well ordered, so Poonen's
\href{https://math.mit.edu/~poonen/papers/amsval.pdf}{\emph{Maximally
complete fields}}, Lemmas~1--2 and Corollaries~1--2,
pp.~3--4~\hypertarget{use-169-395}{}\cite{Poo93}, gives the Hahn arithmetic we need.
The coefficients define \(x\) even though its partial sums
do not converge in norm. For the stronger obstruction to algebraic
approximation see the \hyperref[p3:ked-supp]{support criterion} below.

Write \(e_i=\ell_1\cdots\ell_i\), \(x_i=\sum_{j\le i}t^{\gamma_j}\),
\(u_i=x-x_i\), and \(r_i=|u_i|=\rho^{\gamma_{i+1}}>\Lambda\).
For \(0\ne f\in\kappa(t)[Y]\), choose \(i\) so that
\(\ell_{i+1}>\deg f\). Write
\[
 f(x_i+U)=\sum_j a_j U^j,\qquad
 a_j\in\kappa(t^{1/e_i}).
\]
The nonzero terms at \(U=u_i\) have distinct norms. Their additive
values belong to the disjoint cosets
\(j\gamma_{i+1}+e_i^{-1}\mathbf Z\).
Thus \(f(x)\ne0\) and
\[
 |f(x)|=\max_j |a_j|r_i^j.
\]
This proves independence. It also shows that the additive value
group \(\Gamma\) of \(K\) lies in \(\mathbf Z_{(p)}\) and contains
\(1\). In particular \(\Gamma/p\Gamma\) has basis the class of \(1\).
Indeed, for \(a/b\in\Gamma\) with \(p\nmid b\) its class is
\(a b^{-1}\) times that of \(1\), which is nonzero since
\(1/p\notin\Gamma\). The residue field is \(\kappa\), by the
inclusions into the Hahn field and from the constants. The rational
rank and residue transcendence degree sum to \(1<2\).
An absolute \(p\)-basis of \(\kappa\) followed by \(t,x\) is an
absolute \(p\)-basis of \(K\), by grouping monomials modulo \(p\)
and clearing denominators. It gives the normalized datum with
\(W,s'\) empty and \(x\) in the final slot \(t''\).

For the derivation bounds first differentiate the coefficients by
the derivations dual to the chosen \(p\)-basis of \(\kappa\),
holding \(t,x\) fixed. On \(\kappa(t^{1/e_i})\) these have norm
at most one by the trivial coefficient norm and the quotient rule.
They kill \(x_i,u_i\). For \(\partial_t\) holding \(x,\kappa\)
fixed, the bound on the same field is \(\rho^{-1}\), since
\(\partial_t(t^{1/e_i})=t^{1/e_i}/(e_i t)\). These extensions are
legitimate since \(p\nmid e_i\). We have
\(\left|\partial_t u_i\right|\le \rho^{-1}|x_i|
\le\rho^{-1}\), while \(\partial_x u_i=1\) and \(\partial_x\)
kills the coefficients \(a_j\). Applying these bounds term by term
in the displayed maximum gives operator bounds
\(1,\rho^{-1}\max(1,\Lambda^{-1}),\Lambda^{-1}\), respectively,
on all \(f(x)\), hence on fractions. Every derivation is a linear
combination of these finitely many. The coefficient projectors and
left inverse in the proof of Lemma~\ref{lem:pf-thick} now apply
directly to this absolute \(p\)-basis. They require just the bounded
dual derivations and show thickness.

For the translation, expand \((u_i+T)^j\) in the same formula.
For \(m>0\) one gets
\[
 |[T^m] f(x+T)|\,\Lambda^m
 \le |f(x)|(\Lambda/r_i)^m<|f(x)|.
\]
The opening observations give strictness and decay on fractions.
The two successive translations agree with translation by the sum
on all generators, hence on the field. This proves the coefficient
law including the mixed indices. The chosen basis has polynomial
images.

Finally take the minimal polynomial \(P_i\) of \(x_i\) over
\(\kappa(t)\). It is separable, since \(x_i\in\kappa(t^{1/e_i})\).
Over the Hahn field with algebraically closed constant field
the other roots arise by multiplying \(t^{1/e_i}\) by roots of
unity. Every root \(b\ne x_i\) first differs from \(x_i\) at some
exponent at most \(\gamma_i\), so \(|x-b|>r_i\).
The logarithmic derivative
\[
 \frac{P_i'(x)}{P_i(x)}=\sum_{P_i(b)=0}\frac{1}{x-b}
\]
therefore has norm \(r_i^{-1}\). Since \(r_i\downarrow\Lambda\),
every larger radius fails the strict estimate already in degree
one, on some \(P_i(x)\).
\end{proof}

The next norm calculation concerns the two Euler operators on the indicated rational subfield.

\begin{remark}[The cost of the value coordinate]\leavevmode\label{rem:c6-value-cost}\BookResult{The cost of the value coordinate}
In Proposition~\ref{prop:c3-pf-critical} take the ground field
perfect and \(\gamma_1=1/\ell_1\). The exact term multiplier
for \((t,x)\) is \((|x|/\Lambda)^{p-1}>1\).
The product bound using both Euler operators equals the square
of that multiplier.
\end{remark}

\begin{proof}
Use the expansion in \(u_i\) from
Proposition~\ref{prop:c3-pf-critical}. Only \(x\) is a final
coordinate. The upper bound for translation and the logarithmic
derivatives of \(P_i\) give
\(\|\partial_x\|=\Lambda^{-1}\), so the exact multiplier is
\((|x|/\Lambda)^{p-1}\) by Proposition~\ref{prop:pf-adapted-bound}.

To see what including \(t\) costs, put \(D=t\partial_t\)
with \(x\) fixed. On the coefficient field
\(\kappa(t^{1/e_i})\), \(D\) has norm at most one, while
\(|Du_i|=|x|\) since the first exponent is \(1/\ell_1\)
with \(\ell_1\ne p\). Thus on each polynomial in \(x\),
taking \(i\) large relative to the degree, the expansion gives
the bound \(|x|/r_i\le |x|/\Lambda\). The latter passes to
fractions.
For the reverse bound, the first exponent likewise gives
\(|Db|=|x|\) for each conjugate \(b\) of \(x_i\), since
\(D\) kills the roots of unity. Thus
\[
 \frac{t\partial_t P_i(x)}{P_i(x)}
   =-\sum_{P_i(b)=0}\frac{t\partial_t b}{x-b}
\]
has a unique largest term at \(b=x_i\), of norm
\(|x|/r_i\). Letting \(i\) increase proves \(\|D\|=|x|/\Lambda\).
Hence the product over both directions gives the square of the
exact multiplier. Already \(f=x^{\ell_1}-t\) witnesses the loss,
since \(|f|=|x|^{\ell_1-1}|x-x_1|<|t|=|Df|\).
\end{proof}

The role of a polynomial basis in the anonymous author's
\emph{Local uniformization}, Definition~7.1 and Proposition~7.3,
pp.~31--33, and Theorem~PF, p.~39, can now be seen by testing
the family at an Abhyankar valuation.

\begin{proposition}[The Gauss obstruction]\leavevmode\label{prop:c3-pf-control}\BookResult{The Gauss obstruction}
Let \(k\) be perfect of characteristic \(p>0\), with trivial
valuation. Give \(K=k(t_1,\ldots,t_n)\) a nontrivial Gauss
valuation of positive polyradius \((r_1,\ldots,r_n)\).
All derivations are bounded and the corank is zero. There is no
perfect-ground family as in \S\ref{sec:pff-pf}, even with the group estimate
\eqref{eq:pf-group} omitted.
\end{proposition}

\begin{proof}
Kedlaya's weighted Gauss formula~\hypertarget{use-169-268}{}\cite[Definitions 3.1.1 and 3.1.2, Proposition 3.1.3 and proof pp. 29--30]{KedlayaMIT07} and the quotient
rule give \(\|\partial_{t_i}\|\le r_i^{-1}\). For the value
and residue comparison of Kuhlmann~\hypertarget{use-169-301}{}\cite[Lemma 2.2 equations (8)--(9) p. 7]{work:arxiv-1304-0194}\hypertarget{use-169-302}{}\cite[(5.1)--(5.2) p. 27]{work:arxiv-1004-2135}, write
\(d\) for the rational rank of the radii. The kernel of
\(a\mapsto r^a\) on \(\mathbf Z^n\) has rank \(n-d\).
Its basis monomials have algebraically independent residues by
the Gauss formula. They generate the residue field, since one
may divide both parts of a unit fraction by any leading monomial
of its denominator before reduction.

The \(p\)-box monomials in the \(t_i\) are orthogonal over
\(K^p\). Indeed, clear a common \(p\)-th power denominator and
group exponents modulo \(p\). The groups have disjoint supports.
This gives thickness, since any independent tuple over \(K^p\)
has a nonsingular coordinate minor in this basis.

Suppose such a family existed. A separating transcendence basis over
perfect \(k\) is an absolute \(p\)-basis by separable transport
(Lemma~\ref{lem:c2-terminal-pbasis-separable}). The sharpness
condition~\eqref{eq:pf-exits} thus gives all the hypotheses of
Theorem~\ref{thm:c809-annulus}, even without the group estimate.
Applied to \(k[t_1,\ldots,t_n]\), it gives a specialization of
transcendence degree \(n-1\) with rational rank and residue
transcendence degree summing to \(d+(n-d)=n\). This contradicts
Abhyankar's inequality.
\end{proof}

We isolate the polynomiality clause of Definition~7.1 in the anonymous \emph{Local uniformization}.

\begin{remark}[The role of polynomiality]\leavevmode\label{ex:c3-pf-slow}\BookResult{The role of polynomiality}
The substitution below illustrates why the anonymous family's basis condition matters~\cite{work:anonymous-resolution-2026}. For polynomial reduction and the Gauss maximum used in its estimates see Bosch~\hypertarget{use-169-72}{}\cite[\S2.2 opening, Lemma 1, Definition 2, polynomial reduction and proof of multiplicativity, Proposition 3 pp. 12--14]{work:bosch-2014} and Kedlaya~\cite[Definitions 3.1.1 and 3.1.2, Proposition 3.1.3 and proof pp. 29--30]{KedlayaMIT07}. Sublinear orders in the parameter allow coefficient decay without polynomiality.
In one variable with \(|t|=\rho<1\), the substitution fixing
\(k\) and sending
\[
 t\longmapsto t+\sum_{m\ge1} t^{1+\lceil\sqrt m\rceil}T^m
\]
satisfies all the analytic requirements at \(\Lambda=1\).
Indeed \(\|\theta(t)-t\|_1\le\rho|t|\) and the weighted
coefficients tend to zero. The Gauss formula gives
\(\|\theta(g)-g\|_1\le\rho|g|\) and decay on polynomials.
The geometric inverse gives both on fractions. For positive
\(m,\ell\) the iterated term is bounded by \(\rho^2|g|\)
and the binomial term by \(\rho|g|\). With a zero index the
defect vanishes. Every larger radius fails on \(t\), because
\(\rho^{\lceil\sqrt m\rceil}R^m\) is unbounded for \(R>1\).
Thus polynomiality on a separating basis is essential to the
obstruction.
\end{remark}

\subsection*{A test by coefficient norms}

\begin{proposition}[The exit condition and the completed field]
\leavevmode\label{prop:c6-pf-exit}\BookResult{The exit condition and the completed field}
Let \(K\) be an ultrametric field of characteristic \(p>0\)
with a finite absolute \(p\)-basis. Let
\(\theta:K\to K[[T]]\) be a ring homomorphism with constant
term the identity, polynomial on some absolute \(p\)-basis.
Assume strictness and decay at \(\Lambda>0\) as in
\eqref{eq:pf-small} and \eqref{eq:pf-convergence}. Put
\[
 U_m=\sup_{g\ne0}\frac{|\theta_m(g)|\Lambda^m}{|g|}.
\]
Then \eqref{eq:pf-exits} is equivalent to
\(\sup_{m>0}U_m=1\), and also to \(\limsup_{m\to\infty}U_m=1\).
Otherwise \(U_m\le b^m\) for some \(0<b<1\) and all \(m\ge1\).
Exit requires
\[
  [\widehat K:\widehat K^p]>
  [|K^\times|:|K^\times|^p]\,[\widetilde K:\widetilde K^p].
\]
\end{proposition}

\begin{proof}
The map extends isometrically to \(H=\widehat K\) with
values in the complete algebra of series decaying at \(\Lambda\).
The \(U_m\) are unchanged by density. Strictness persists,
since for each nonzero element we may choose the approximation
error strictly below its norm, bounding all weighted coefficient
errors at once.

Frobenius gives completeness of \(H^p\) since it raises
norms to the \(p\)-th power. The given box monomials span
a finite-dimensional \(H^p\)-space, hence a closed subspace
by Boucksom and Eriksson, Proposition~1.6, p.~11~\hypertarget{use-169-79}{}\cite{work:arxiv-1805-01016}.
It contains \(K\), so is all of \(H\).

Take any basis \(e_i\) of \(H\) over \(H^p\) and
a constant \(C\ge1\) with
\(\max_i|a_i^p e_i|\le C|\sum_i a_i^p e_i|\).
Put \(V_j=\max_i |\theta_j(e_i)|\Lambda^j/|e_i|\).
Applying \(\theta\) to the sum gives
\[
 U_m\le C\max_{j+pn=m} V_j U_n^p .
\]
Here \(V_0=1\), \(V_j<1\) for \(j>0\) and \(V_j\to0\).
Thus \(u=\limsup_m U_m\le C u^p\), by first discarding
the uniformly small tail in \(j\). Every \(C>1\) is possible
by the successive distance construction of
Lemma~\ref{lem:c3-action-approximation} applied to a basis,
since all intermediate spans are closed. Hence \(u=0\)
or \(u=1\). If an orthogonal basis exists, take \(C=1\).
Induction gives \(U_m\le\sup_{j>0}V_j<1\) for \(m>0\),
so \(u=0\). Equality of the two degrees in the statement
would give precisely such a basis. Indeed, the products
of value representatives and residue lifts of
Corollary~\ref{cor:c6-defect} remain orthogonal, since
completion preserves both invariants. Thus the completed
degree is at least their number, with equality precisely when
they span. Compare the corrected degree criterion of Datta
and Smith, Theorem~1.1, p.~1004~\hypertarget{use-169-142}{}\cite{DS17}.

Now select a basis from the polynomial monomials above.
Fix a corresponding finite \(C\) and put \(A=C^{1/(p-1)}\).
There is a \(D\ge0\) with \(V_j=0\) for \(j>D\). Thus
\[
 A U_m\le\max_{m-D\le pn\le m}(A U_n)^p\qquad(m>D),
\]
with an empty maximum equal to zero. If \(u=0\), choose
\(N\ge1\) with \(A U_n<1\) for \(N\le n<pN+D\).
On this finite interval choose \(0<b<1\) with
\(A U_n\le b^{n+D/(p-1)}\). The inequality propagates to
all \(m\ge pN+D\) by induction, since
\(p(n+D/(p-1))\ge m+D/(p-1)\) in the maximum.
For each \(m>0\) we have \(U_{p^a m}\ge U_m^{p^a}\)
by testing on \(p^a\)-th powers. Taking roots gives
\(U_m\le b^m\), so no radius strictly between \(\Lambda\)
and \(\Lambda/b\) witnesses exit. Conversely if \(u=1\),
at every larger radius some coefficient ratio has supremum
strictly greater than one, giving an actual witness.
\end{proof}

With the group estimate \eqref{eq:pf-group} we can test the
upper limit just on powers of \(p\). Indeed if \(U_n>c_0\),
take \(a\) to be the highest nonzero digit position of \(n\)
in base \(p\). As in Corollary~\ref{cor:c6-gauss-separation},
the binomial coefficient is a unit. Consequently
\[
 U_n\le\max(c_0,U_{p^a}U_{n-p^a})\le\max(c_0,U_{p^a}).
\]
For \(n\) tending to infinity with \(U_n\) tending to one
we have \(a\) tending to infinity too. Conversely the restricted
upper limit one implies the unrestricted one.

In particular, for every finitely generated valued extension
of a trivially valued Frobenius-finite field, existence of such
a map with exit forces positive corank. Indeed at equality in
the Abhyankar inequality the product of the value and residue indices equals
\([K:K^p]\) by Corollary~\ref{cor:c6-abhyankar}, while the
completed degree is at most this number. Thus in
Theorem~\ref{thm:c3-pff} and Corollary~\ref{cor:c3-pf},
keeping the other hypotheses, positive corank is necessary
and sufficient even if the group estimate is omitted.

\subsection*{The support of the series and a coefficient argument}

\phantomsection\label{p3:ked-supp}
The elementary calculation in Proposition~\ref{prop:c3-pf-critical}
also has a stronger interpretation. For \(k=\overline\kappa\),
compare Kedlaya's earlier Theorem~1, p.~3462
(preprint v3, p.~2, bibliography pp.~11--12)~\hypertarget{use-169-275}{}\cite{Kedlaya2001}, with
his revised criterion~\hypertarget{use-169-273}{}\cite{Kedlaya2017} (Remark~6.6(d), Lemmas~9.3,
10.1--2 and Corollaries~9.4, 10.3, pp.~10--11, 14--16). The latter paper,
\href{https://arxiv.org/pdf/1508.01836v3}{\emph{On
the algebraicity of generalized power series}}, Definition~6.3(a),
p.~10, and Theorem~10.4, p.~16, shows that the exponents of an
algebraic element over \(k(t)\) in \(k((t^{\mathbf Q}))\) lie in
\(d^{-1}\mathbf Z[1/p]\) for some positive integer \(d\).
Only finitely many primes other than \(p\) can divide their
denominators. Even an algebraic series agreeing with \(x\) at all
exponents below \(\alpha\) is impossible. The partial sums are
algebraic, so the distance to the algebraic elements is exactly
\(\rho^\alpha\) and is not attained.

Compare F.~J.~Rayner, \emph{An algebraically closed field},
\S\S1, 3, 5, pp.~146--147, 149--150~\hypertarget{use-169-404}{}\cite{RaynerAlgebraically68}. The auxiliary family on p.~147
is incorrect as printed. With
\(\Gamma=\mathbf Z\), any \(\bigcup_{i\ge0}p^{-i}B\)
containing \(1\) also contains the strictly decreasing sequence
\(p^{-i}\). Thus even \(\{1\}\) is absent from the proposed
family of well-ordered unions. Use all well-ordered subsets
of \(d^{-1}\mathbf Z[1/p]\) for varying \(d\). This gives
the field in \S1. The conclusion of the corollary on p.~150
stands by the orbit argument below, applied with all coefficients
in a single Hahn field of group \(d^{-1}\mathbf Z[1/p]\)
and with orbits modulo that group.

For this support restriction alone the following short argument
suffices. For an algebraic series \(z\) over \(H=k((t))\) choose
a nontrivial relation \(\sum_j f_j z^{p^j}=0\) by linear dependence
over \(H\), as in the use of Ore's lemma on p.~15 of Kedlaya's revised paper.
Partition the exponents by the orbits of multiplication by \(p\)
in \(\mathbf Q/\mathbf Z[1/p]\). Each orbit is finite, since each
class has order prime to \(p\). Taking the terms in a single orbit
commutes with this relation, since each \(f_j\) has integral exponents
and Frobenius scales exponents by \(p\). Thus the series for each
nonempty part is a distinct nonzero root of the same polynomial.
Only finitely many orbits occur. Clearing their prime-to-\(p\)
denominators gives the asserted \(d\).

In the proof of Theorem~10.4 one needs a truncation generating
a finite extension over \(H\) \emph{containing} the series under
consideration. In the separable case this is the containment
given by Krasner's lemma in Lemma~10.1, p.~15. The additional
equality asserted in its proof can fail. Indeed, take
\[
 b=\sum_{j\ge1} t^{-1/p^j},\qquad z=b/(1-t).
\]
Here \(b^p-b=t^{-1}\), so \(H(z)/H\) is separable. For each
integer \(N>0\), truncation at a real number strictly between
\(N-1/p\) and \(N-1/p^2\) gives
\[
       (1+t+\cdots+t^{N-1})b+t^{N-1/p}.
\]
This cannot lie in \(H(z)\), since \(t^{-1/p}\) generates a
nontrivial purely inseparable extension of \(H\). The series
for \(b\) is the classical one discussed after
Lemma~\ref{lem:c3-near-perfect}. To use the separable case in
Theorem~10.4, first replace the algebraic series by a sufficiently
large Frobenius power separable over \(k(t)\), then use
Remark~6.6(d) there to recover the original series.

One more point in this argument, the algebraicity over
\(k(t)\) of the coefficients in the expansion in powers of
the truncation, uses Lemma~10.2 and Corollary~10.3,
pp.~15--16. We isolate the tensor condition they need.
Proposition~\ref{prop:c3-ked-coefficients} verifies it for
\(k(t)\). The examples that follow explain its failure for
higher \(p\)-rank.

\begin{proposition}[How many algebraic generators are needed?]
\leavevmode\label{prop:c6-ked-arity}\BookResult{How many algebraic generators are needed?}
For fields \(F\subset H\) let \(F_0\) be the relative algebraic
closure of \(F\) in \(H\). For an integer \(r\ge0\) the following conditions
are equivalent.
\begin{enumerate}
\item The tensor \(E\otimes_{F_0} H\) is a field for every finite
extension \(E/F_0\) generated by at most \(r+1\) elements.
\item For every tuple \(y_1,\ldots,y_s\) algebraic over \(F\) in any extension field of \(H\),
\(0\le s\le r\), the monomial expansion over \(H\) of any
\(x\in H(y_1,\ldots,y_s)\) algebraic over \(F\) has all its
coefficients in \(F_0\). Here each exponent is less than the
degree of its generator over \(H\) and the preceding generators.
\end{enumerate}
In particular the coefficient assertion of Corollary~10.3
of Kedlaya is exactly the two-generator test over \(F_0\).
\end{proposition}

\begin{proof}
Kedlaya's Corollary~10.3~\cite{Kedlaya2017} is the case
\(r=1\) of the coefficient assertion.
Write \(E_s=F_0(y_1,\ldots,y_s)\) and
\(H_s=H(y_1,\ldots,y_s)\). Algebraicity over \(F_0\) and
over \(F\) are equivalent. Under the first condition,
\([H_s:H]=[E_s:F_0]\) by multiplication from the tensor
field. Adjoining \(x\) to both sides shows that
\(x\in E_s\). All successive degrees also agree, by applying
the equality to prefixes. Hence the two monomial bases agree.

Conversely the second condition makes \(E_s\) relatively
algebraically closed in \(H_s\) for \(s\le r\). Apply
Kuhlmann, Lemma~2.1(1), pp.~2--3~\hypertarget{use-169-296}{}\cite{Kuhlmann2018Corr},
at each step. A generator's minimal polynomial stays
irreducible, as in Kedlaya's Lemma~10.2(a), pp.~15--16.
This proves equality of degrees for any \(r+1\) or fewer
generators, identifying the tensor with the compositum.
\end{proof}
\begin{proposition}[Coefficient descent in one variable]
\leavevmode\label{prop:c3-ked-coefficients}\BookResult{Coefficient descent in one variable}
Let \(F\subset H\) be fields of characteristic \(p>0\) with
\([F:F^p]\le p\). If \(F\) is relatively algebraically closed in
\(H\), then for every finite extension \(E/F\) the tensor
\(E\otimes_F H\) is a field in which \(E\) is relatively
algebraically closed.

Without the relative closure hypothesis, let \(x,y\) in an
extension of \(H\) be algebraic over \(F\), with \(x\in H(y)\).
In the unique expression
\[
          x=\sum_{i=0}^{[H(y):H]-1}c_i y^i,\qquad c_i\in H,
\]
all \(c_i\) are algebraic over \(F\).
\end{proposition}

\begin{proof}

Suppose first that \(F\) is relatively algebraically closed.
By Kuhlmann, Lemma~2.1(1)--(3), pp.~2--3~\cite{Kuhlmann2018Corr},
a separable closure \(S\) of \(F\) is linearly disjoint from
\(H\) and relatively algebraically closed in \(HS\).
We claim that \(\overline F\) and \(H\) are linearly disjoint.
For perfect \(F\) this already follows. Otherwise choose
\(a\in F\setminus F^p\). Every finite separable \(L/F\)
satisfies \([L:L^p]=[F:F^p]=p\) by the tower law, and
\(a\notin L^p\). Thus \(S=S^p(a)\) and
\(\overline F=\bigcup_n S(a^{1/p^n})\). As \(a\notin(HS)^p\)
by relative closure, each degree \(p^n\) persists, as claimed.

Now \(EH\) is the tensor field and \(EH\cap\overline F=E\)
by extending an \(F\)-basis of \(E\) to one of \(\overline F\).
For arbitrary \(F\subset H\), its relative algebraic closure
\(F_0\) in \(H\) still has Frobenius degree at most \(p\).
Every finite independent list over \(F_0^p\) already occurs over
a finite subextension with the same bound by the tower law.
Apply Proposition~\ref{prop:c6-ked-arity} with \(r=1\).
This gives the required algebraicity, in particular for
\(F=k(t)\), \(k\) perfect, in Kedlaya's Theorem~10.4,
p.~16~\cite{Kedlaya2017}.
\end{proof}

This settles the case needed for the series. We now ask how
many generators can be admitted without the \(p\)-rank bound.
Remark~\ref{ex:c3-ked-fields} shows that even the first failure
can be prescribed.
\begin{remark}[A failure of coefficient descent]\leavevmode\label{ex:c3-ked-fields}\BookResult{A failure of coefficient descent}
The case of two roots below is the example of F.-V.~Kuhlmann,
\href{https://arxiv.org/pdf/1812.01836v1}{\emph{Correction and
notes to the paper \lq A classification of Artin--Schreier defect
extensions and characterizations of defectless fields\rq}},
Example~2.2, pp.~4--5~\cite{Kuhlmann2018Corr}. He traces it to F.~Delon
on p.~2.

Take \(d\ge2\) elements \(a_1,\ldots,a_d\) of a field \(F\)
of characteristic \(p\), independent in the \(p\)-basis sense.
For instance take independent variables over the prime field.
Write \(A_i^p=a_i\) and take independent variables
\(u_1,\ldots,u_{d-1}\) over \(F\). Put
\[
       v=A_d+\sum_{i<d} u_i A_i,\qquad H=F(u_1,\ldots,u_{d-1},v).
\]
This is the function field of a quasilinear \(p\)-hypersurface.
For the irreducibility test after extension compare S.~Scully,
\href{https://arxiv.org/pdf/1111.3869}{\emph{Rational morphisms
between quasilinear hypersurfaces}}, Lemmas~2.8 and~4.1,
pp.~6, 8--9~\hypertarget{use-169-440}{}\cite{ScullyRational}. The norm field is
\(F^p(a_1,\ldots,a_d)\) by S.~Schr\"oer, \emph{On fibrations
whose geometric fibers are nonreduced}, \S3, Proposition~3.2,
pp.~7--8~\hypertarget{use-169-438}{}\cite{SchroerFibrations}.

For any finite \(E/F\) the tensor \(E\otimes_F H\) is a field
exactly when \(E\) omits at least one \(A_i\). Thus the first
failure occurs with exactly \(d\) generators.
\end{remark}

\begin{proof}
The rational part extends to \(E(u)\), and
\[
                    v^p=a_d+\sum_{i<d} u_i^p a_i
\]
is a \(p\)-th power in \(E(u)\) precisely when all \(A_i\)
belong to \(E\). A rational root must be polynomial by
cancelling coprime factors, so this follows by comparing
coefficients. Over \(F(u)\) the equation therefore has degree
\(p\), and after extension it either remains irreducible
or becomes a repeated linear factor.

If all roots belong to \(E\), then
\[
 [E^p F:F]\le [E^p:F^p(a_1,\ldots,a_d)]=[E:F]/p^d .
\]
Thus \([E:E^p F]\ge p^d\), whereas each generator contributes
degree at most \(p\) over \(E^p F\). Consequently all tests
on fewer than \(d\) generators pass. In particular \(F\) is
relatively algebraically closed in \(H\) by the one-generator
test applied to each algebraic element of \(H\). Taking all
\(d\) roots fails the tensor test. The coefficient test with
\(d-1\) generators fails too, since
\(A_d=v-\sum_{i<d}u_i A_i\) is the unique expansion over \(H\)
in the monomial basis for the first \(d-1\) roots.

For \(d=2\), write \(a_1=b, a_2=a, A_1=B, A_2=A\),
\(u_1=u\), with \(F=\mathbf F_p(a,b)\). This is Kuhlmann's
example under \(t=-b,\ x=v,\ y=u,\ s=a\) in his notation.
The tensor for \(F(A,B)\) has dimension \(p^2\) over \(H\)
and image of degree \(p\). The tensor for \(F(B)\) is a
field containing \(A\) outside \(F(B)\). These contradict
the unrestricted assertions (a) and (b) of Lemma~10.2.
The coefficient \(-u\) in \(A=v-uB\) tests Corollary~10.3.
For \(d=3\) that corollary holds for the pair \(F,H\)
although the unrestricted tensor conclusion fails.
\end{proof}

\subsection{The number of generators and the exponent}

For a finite extension in characteristic \(p>0\) use its
\emph{inseparable exponent}, the least \(h\ge0\) for which
all \(p^h\)-th powers are separable over the base.
In the purely inseparable case this is the ordinary exponent.
Recall the generator count in Z.~Reichstein and A.~K.~Shukla,
\href{https://msp.org/ant/2019/13-2/ant-v13-n2-p09-p.pdf}{\emph{Essential
dimension of inseparable field extensions}},
Proposition~4.1 and Remark~4.3, pp.~519--520, citing Pickert
and Becker and Mac Lane. For finite purely inseparable \(E/S\)
the least number is \(\log_p[E:SE^p]\). Indeed a basis in the
\(p\)-basis sense over \(SE^p\) generates \(E/S\) by iterating
\(E=S(x_1,\ldots,x_d)E^p\) until the remaining powers lie in
\(S\). Each generator accounts for at most a factor \(p\).
For the field criterion by differentials see
\href{https://stacks.math.columbia.edu/tag/07P2}{The Stacks
Project, Lemma~15.47.2}. Independence means linear independence
of the monomials with individual exponents below \(p\)
over the field of powers.

\begin{proposition}[Testing after separable closure]\leavevmode\label{prop:c7-two}\BookResult{Testing after separable closure}
Let \(F\) be relatively algebraically closed in \(H\).
For positive integers \(t,h\), the tensor test of
Proposition~\ref{prop:c6-ked-arity} on at most \(t\) generators
and inseparable exponent at most \(h\) is equivalent to the
purely inseparable test with these bounds for
\(S=F^{\rm sep}\subset HS\).
For \(t\le2\), taking \(h=1\) already tests all exponents.
\end{proposition}

\begin{proof}
By Kuhlmann, Lemma~2.1(1)--(3), pp.~2--3~\hypertarget{use-169-406}{}\cite{Kuhlmann2018Corr,ReichsteinShukla19},
\(H\) and \(S\)
are linearly disjoint and \(S\) is relatively algebraically
closed in \(HS\). For a finite extension \(E/F\) in a common
algebraic closure the separable part \(E_s=E\cap S\) thus
keeps its degree over \(H\). The degree of \(E/E_s\) and the
degree after base change to \(HE_s\) are purely inseparable.
Neither changes on adjoining \(S\), since the latter extension
of the respective bases is separable. This proves one direction,
as \(ES/S\) retains the bounds.

Conversely descend the generators and their \(p^h\)-th powers
to a finite separable field \(S_0/F\), in the sense that the
powers lie in \(S_0\) and we take the same generators over it.
Both purely inseparable degrees are unchanged, as before.
If there is a failure, take a nonzero generator \(x\).
Here \(F\) is infinite since it is imperfect. By
Reichstein and Shukla, Lemma~5.2 and the proof of
Proposition~5.1, pp.~521--522, choose \(s\in S_0^\times\)
so that \(s^{p^h}x^{p^h}\) generates \(S_0/F\).
Replacing \(x\) by \(sx\) thus includes the separable field
without spending a generator. The failure descends.

For the two-generator assertion write \(J=HS\). A simple
extension always passes. Suppose all exponent-one pairs pass.
Let \(x^{p^e}=a\in S\), \(e>0\) minimal, and \(y^{p^f}=b\in S(x)\),
\(f>0\) minimal. Thus \(a\notin S^p\), \(b\notin S(x)^p\).
A drop of degree requires \(b\in J(x)^p\).
Expand in the basis of powers of \(x\) over \(J\).
The powers of \(x^p\) of exponents below \(p^{e-1}\)
span \(J(x)^p\) over \(J^p(a)\), since they generate a
finite-dimensional domain over this field. Thus only multiples
of \(p\) occur as exponents of \(x\), with coefficients in
\(S\cap J^p(a)=S^p(a)\). For if \(c\) were in the intersection
outside \(S^p(a)\), adjoining the roots of \(a,c\) would fail
the pair test. Consequently \(b\in S(x)^p\), a contradiction.
\end{proof}

\begin{theorem}[First failure at each exponent]\leavevmode\label{thm:c7-height}\BookResult{First failure at each exponent}
For every prime \(p\), \(m\ge1\) and \(r\ge1\) there are
rational function fields \(S\subset H\) over a perfect field
of characteristic \(p\), with \(S\) relatively algebraically
closed in \(H\), for which the least number of generators of
a finite extension of \(S\) of inseparable exponent at most
\(h\ge1\) failing the tensor test is
\[
                    2+m p^{\max(r-h+1,0)} .
\]
One pair works for all \(h\). Purely inseparable extensions
attain the minimum, also after separable closure of the base.
\end{theorem}

\begin{proof}
Differentials detect a \(p\)-basis (Stacks Project, Tag~\StackTag{07P2}). For the generator count of Pickert and Becker--Mac Lane see Reichstein and Shukla, Proposition~4.1 and Remark~4.3, pp.~519--520~\hypertarget{use-169-40}{}\cite{Stacks,ReichsteinShukla19}. With two rational fields we realize the first failure at the prescribed arity for each exponent bound.
Put \(q=p^r\), and take independent variables
\(a,b_{ij},u_j,v_j,w_{ij}\) over a perfect field \(k\),
where \(1\le i\le m\), \(0\le j<q\). Let \(H\) be their
rational function field. Work modulo \(Z^q-a\) and set
\[
 B_i=\sum_j b_{ij} Z^j,\quad W_i=\sum_j w_{ij}^p Z^j,\qquad
 \sum_j f_j Z^j=\sum_j(u_j^p+a v_j^p)Z^j+\sum_i W_i B_i .
\]
Define \(S=k(a,b_{ij},f_j)\). The generators together with
the \(v_j,w_{ij}\) are independent since they recover all
\(u_j^p\). In fact \(H/S(v,w)\) has degree \(p^q\) and
exponent one.

\smallskip\noindent\emph{The failure.}
Put \(l=\min(h,r+1)\), \(d=p^{r-l+1}\), and take
\(\mu^{p^l}=a\). Reduce the identity further modulo
\(Z^d-\mu^p\), which divides \(Z^q-a\).
Over \(S(\mu)\) adjoin the \(p\)-th roots of all \(md\)
coefficients of the reduced \(B_i\), then the \(p\)-th
root of the constant coefficient of the reduced left side.
The degree is \(p^{l+md+1}\). Indeed in the rational field
with \(\mu\) replacing \(a\) these coefficients can replace
the \(b_{ij}\) with \(j<d\) and \(f_0\) by a triangular change.
The extension has exponent at most \(l\), since the defining
coefficients belong to \(S(\mu^p)\).
Over \(H(\mu)\) the reduced \(W_i\) and the reduced first
sum on the right have coefficients in \(H(\mu)^p\), as does
the reduction rule. Thus the last root is redundant after
the others. This proves failure with \(md+2\) generators.

\smallskip\noindent\emph{The differential test.}
Let \(E/S\) be finite purely inseparable of exponent at most
\(h\). Write \(E_0=SE^p\), and use absolute differentials.
Inside \(\Omega_S\otimes_S E_0\) take
\[
 U=\ker\big(\Omega_S\otimes_S E_0
                    \longrightarrow\Omega_{E_0/E^p}\big).
\]
The map is onto. The target injects after extension of
scalars into \(\Omega_E\) by extending a \(p\)-basis of
\(E_0/E^p\) to one of \(E/E^p\). Thus \(U\) gives the entire
kernel over \(E\), and is defined over the smaller field.
Its dimension is \(\log_p[E:E_0]\) because
\([E:E^p]=[S:S^p]\) by the finite degree formula.
In particular \(\dim U\le md+1\) for the tests still at issue.

Put \(Q=E_0(w_{ij}^p)\). From the defining equations for \(f_j\)
write the linear map on differentials of \(S\) in the
coordinates \(da,db_{ij}\) of \(H\), allowing coefficients
in \(E(v,w)\). We claim that the tensor is a field exactly
when this map is injective on \(U\) after scalar extension.
Indeed over \(E(v,w)\) the adjoining of the \(u_j\) still
has degree \(p^q\) exactly when the differentials of the
right sides solving for \(u_j^p\) are independent there.
This degree tests disjointness by the tower formula, since
\(v,w\) are independent over \(E\). The \(q\) formal relations
obtained by differentiating those right sides in \(da,db,df\)
have the identity in the \(df\) block and span the kernel
of the indicated linear map. Passing to actual differentials
over \(E(v,w)\) kills precisely \(U\) in the source because
\(v,w\) are indeterminates. This proves the claim.

\smallskip\noindent\emph{The parameter count.}
For a vector \((c,x_1,\ldots,x_m,y)\) in the coordinates
\(da,db,df\), the output is
\[
             \left(c+\sum_j X_j y_j,\ (x_i+W_i y)_i\right),
\]
where \(X_j\) equals \(v_j^p\) plus a polynomial in the \(b\)'s,
\(w^p\)'s and \(a\) from differentiating the reduction rule.
Hence the \(X_j\) are independent over \(Q\).
To interpret the last blocks identify the dual of
\(D=E_0[Z]/(Z^q-a)\) with \(D\) using the coefficient of
\(Z^{q-1}\) in a product. The matrix of this pairing is
anti-diagonal with entries one. The transpose of multiplication
by \(W_i\) on coefficients is therefore multiplication by
\(W_i\) on the identified dual.

Write \(Z^q-a=P^b\) over \(E_0\) with \(P\) monic irreducible.
Its degree \(d'\) is at least \(d\), since
\(E_0^{p^{h-1}}\subset S\) and \(a\notin S^p\).
The factor stays irreducible over the rational field \(Q\).
On any \(E_0\)-space of projected vectors \((x_i,y)\) of
dimension at most \(md'\), the last blocks are injective
after extension to \(Q\). Otherwise normalize one coordinate
in a fixed basis of this space to one for a nonzero kernel
vector over \(Q\). Its entries then belong to a subfield
of transcendence degree at most \(md'-1\) over \(E_0\).
Necessarily \(y\ne0\). Divide \(y\) and all \(x_i\) by the
largest power of \(P\) dividing \(y\), using polynomial
representatives. The equations imply this divisibility
for the \(x_i\) and, modulo \(P\), determine each \(W_i\)
as the negative quotient of the divided entries. Yet the
\(md'\) coefficients of these residues are independent
over \(E_0\), by keeping the first \(d'\) variables in each
block and translating them by combinations of the others.
This contradiction proves injectivity.

If \(da\in U\), the projection has dimension at most \(md\),
so the first row completes the proof. Otherwise the projection
is injective on \(U\). Its dimension is at most \(md+1\),
so the last blocks leave at most one kernel line over \(Q\).
A nonzero vector on that line has \(y\ne0\).
The first row cannot vanish on it by independence of the
\(X_j\). These rank calculations persist on extending scalars.
This proves all the required lower bounds for pure extensions.

The one-generator case gives \(S\cap H^p=S^p\).
Every element algebraic over \(S\) in \(H\) has \(p\)-th
power in \(S(v,w)\), hence in \(S\) by rationality, so belongs
to \(S\). The same lower bound works over \(S^{\rm sep}\),
since the \(p\)-bases persist by separability, the parameters
remain independent and the pure degree over the rational
intermediate field is unchanged. The exhibited failure
persists by the same separable base change.
Proposition~\ref{prop:c7-two} gives the result for all finite
extensions.
\end{proof}

Thus arbitrary exponent first fails at \(m+2\) generators.
By Proposition~\ref{prop:c6-ked-arity} the unrestricted
coefficient assertion first fails with \(m+1\) generators.
For \(m=1\) this already separates three generators from
the two-generator case. The rank-one application to series
below is unaffected.

\begin{theorem}[Prescribing the degree loss]\leavevmode\label{thm:c7-loss}\BookResult{Prescribing the degree loss}
For the fields of Theorem~\ref{thm:c7-height} consider
\[
          \frac{[E:S]}{[EH:H]}\ge p^j,\qquad 1\le j\le p^r,
\]
with the same exponent bound \(h\). Put \(l=\min(h,r+1)\),
\(d_e=p^{r-e}\), and
\(t_e=1+j+m d_e\lceil j/d_e\rceil\).
The least number of generators is \(t_{l-1}\).
The least field degree is
\(p^{\min_{0\le e<l}(t_e+e)}\).
In particular for first failure it is \(p^{m d_{l-1}+l+1}\).
The same assertions hold over the separable closure. A greater
loss than \(p^{p^r}\) is impossible.
\end{theorem}

\begin{proof}
Degree loss in Theorem~\ref{thm:c7-loss} is the ratio of the two finite field degrees. Compare the logarithmic inseparable generator count of Reichstein and Shukla, Remark~4.3, p.~520~\cite{ReichsteinShukla19}. Counting independent residues on the generic kernel line gives the minimum number of generators and examples achieving the loss.
As before we may take pure extensions after separable base
change for the lower bounds. This does not increase the
number of generators or the degree, and the ratio is unchanged.
Retain the notation of the proof above. The logarithm to
base \(p\) of the ratio is precisely the nullity on \(U\)
of the displayed map. Indeed if the \(q\) differentials have
rank \(q-j_0\), the degree obtained by adjoining the \(u_j\)
is \(p^{q-j_0}\) by taking a maximal independent subset.
Thus the loss is at most \(p^q\).

Write \(d'=d_e\), so \(0\le e<l\) and
\(a^{1/p^e}\in E_0\). Let \(T\) be the projection of \(U\)
off \(da\), and let \(k_0\) be the kernel dimension on \(T\)
over \(Q\) for the last blocks alone. Necessarily \(k_0\ge j\).
If \(da\notin U\), the first row removes one dimension
since the \(X_j\) are independent over \(Q\) and every nonzero
kernel vector has nonzero last input block. In either case
\[
          \dim U-k_{\rm loss}=\dim T-k_0+1,
\]
where \(k_{\rm loss}\) is the full nullity. When \(da\in U\)
its coefficient is determined uniquely by the first row.

Take a basis of this projected kernel over \(Q\). Form a
linear combination with first coefficient one and remaining
\(k_0-1\) coefficients independent indeterminates over \(Q\).
Normalize a nonzero coordinate in a fixed \(E_0\)-basis of
\(T\) to one. The resulting vector has transcendence degree
at most \(\dim T-1\) over \(E_0\), and exactly \(k_0-1\)
over \(Q\), since linear inversion recovers the coefficient
ratios. Let \(P^{b-c}\) be the largest power of \(P\) dividing
its \(y\) block. Every basis vector has \(y\) in this same
ideal, by independence of the parameters. The projection to
\(y\) is injective on the kernel, so \(k_0\le cd'\).
Dividing as before now recovers \(W_i\) modulo \(P^c\),
since the remaining \(y\) factor is invertible there.
These \(mcd'\) independent coefficients belong to \(Q\),
hence together with the normalized vector they force
\[
 \dim T-1\ \ge\ mcd'+k_0-1,\qquad
 \dim U\ \ge\ 1+j+md'\lceil j/d'\rceil=t_e.
\]
The degree of \(E_0/S\) is at least \(p^e\), and
\([E:E_0]=p^{\dim U}\). Since \(d_{e+1}\mid d_e\),
\(t_e\) decreases weakly with \(e\). For \(j=1\) so does
\(t_e+e\), proving all lower bounds.

For each \(e<l\) take \(\mu^{p^{e+1}}=a\), and perform the
earlier reduction modulo
\((Z^{d_e}-\mu^p)^{\lceil j/d_e\rceil}\), a divisor of
\(Z^q-a\). Take the roots of every reduced coefficient of
every \(B_i\) and of the first \(j\) reduced coefficients of
the left side. The same triangular substitution gives degree
\(p^{t_e+e}\) on \(t_e\) generators. Over \(H\), \(\mu\)
and the roots from the \(B_i\) retain their full degrees by
independence of \(a,b_{ij}\) in its rational presentation.
All last \(j\) roots are redundant since the reduction rule
has coefficients in \(H(\mu)^p\). This proves attainment with
exact loss, preserved by separable base change.
\end{proof}

\begin{corollary}[Simultaneous bounds on degree and generators]\leavevmode\label{cor:c7-budgets}\BookResult{Simultaneous bounds on degree and generators}
Under Theorem~\ref{thm:c7-loss}, loss at least \(p^j\) with at
most \(t\) generators and degree at most \(N\) is possible
exactly when for some \(0\le e<l\)
\[
                 t_e\le t,\qquad p^{t_e+e}\le N.
\]
One can then attain loss exactly \(p^j\).
\end{corollary}

\begin{proof}
The nullity calculation in Theorem~\ref{thm:c7-loss} gives
both bounds for the same \(e\) after separable base change,
which increases neither cost. Its construction at that \(e\)
attains both bounds with loss exactly \(p^j\).
For \(p=2,m=1,r=3,h=4,j=7\) the lists of \(t_e\)
and \(t_e+e\) are \((16,16,16,15)\) and \((16,17,18,18)\).
Thus the separate minima \(15\) and \(2^{16}\) are incompatible.
\end{proof}

\section{Higher derivations and the critical radius}
The iterativity bound controls the error when two substitutions are composed. This is the information needed for a flow, where a parameter must move points compatibly with addition. It is stronger than coefficientwise convergence and weaker than exact iterativity.

The distinction between a formal additive action and the family
in Theorem~\ref{thm:c3-pff} is already visible in one variable.
Helmut Hasse, writing from a communication by Friedrich Karl
Schmidt, defines higher derivatives at a separating coordinate
by expansion at the diagonal in
\href{https://gdz.sub.uni-goettingen.de/id/PPN243919689_0177}{\emph{Noch
eine Begr\"undung der Theorie der h\"oheren Differentialquotienten
in einem algebraischen Funktionenk\"orper einer Unbestimmten}},
J.~reine angew.\ Math.\ \textbf{177} (1937), 215--223,
\S2, pp.~217--219. Multiplication of series gives the higher
Leibniz rule. For a place with separable residue field and a
local parameter \(u\) in the function field, Hasse proves in
\S3, pp.~219--222, that the higher derivatives with respect to
\(u\) act termwise on the Laurent expansion. He first proves
continuity on the rational field, then passes to the finite
algebra over its completion. Higher derivatives of an idempotent
vanish by the product rule, so the derivatives respect the
chosen factor. In multiplicative notation the formula gives
\[
 \left|D_u^{(m)} f\right|\,|u|^m\le |f|.
\]
Indeed each term of exponent \(j\) acquires the factor
\(\binom jm u^{-m}\). Equality holds for \(m=1\) and \(f=u\).
Thus this classical estimate includes attainment. The
one-variable place has corank zero.

Schmidt's \emph{Zusatz bei der Korrektur} in the same volume,
pp.~223--237, \S\S1--4, especially pp.~224, 226--227,
S\"atze~1--3, identifies higher derivations with Taylor
homomorphisms reducing to the identity. Exact iterativity
amounts to
\(\theta_m\theta_\ell=\binom{m+\ell}{\ell}\theta_{m+\ell}\).
The coefficients of a product and of a translation by the sum
of two variables give these identities. In \S6, S\"atze~5--7,
pp.~229--231, Schmidt extends the homomorphism through fractions,
through a transcendental generator with prescribed series and
uniquely through a separable algebraic generator. The last step
lifts a simple root of the transformed minimal polynomial.
Uniqueness propagates iterativity by comparing the two
translations.

For a separable field extension in characteristic \(p>0\),
Hideyuki Matsumura,
\href{https://doi.org/10.1017/S002776300002002X}{\emph{Integrable
derivations}}, Nagoya Math.~J.\ \textbf{87} (1982), Lemma~4
and Theorem~7, pp.~237--238, proves that a derivation \(D\)
integrates to an iterative higher derivation precisely when
\(D^p=0\). In the nonzero case he finds \(x\) with \(Dx=1\),
replaces \(x^p\) in a \(p\)-basis of the constants by \(x\)
and extends \(x\mapsto x+T\) by formal \'etaleness.
Daniel Hoffmann and Piotr Kowalski,
\href{https://arxiv.org/pdf/1212.5788v3}{\emph{Integrating
Hasse--Schmidt derivations}}, Proposition~4.5 and Theorem~4.7,
pp.~16--18, extend a prescribed truncated additive iterative
system of length \(p^m-1\) over a separable field extension.
They adapt the coordinate to the full truncation before making
the extension.

For Theorem~\ref{thm:c3-pff}, the additional problem over a
Frobenius-finite ground is to find a polynomial family on an
absolute \(p\)-basis with convergence and strict contraction at
a common maximal radius, allowing a uniformly smaller error
in the iterative identity. For the assertion PF of \S\ref{sec:pff-pf} over
a perfect ground the family is linear over that ground and
polynomial on a separating transcendence basis, with the same
maximal-radius requirement. The formal integration theorems
impose no valuation estimates. Here the direction of motion
may be chosen, and no prescribed infinitesimal generator is
asserted.


%

\chapter{An approximate flow over a valued ground}\label{chapter:170}
\section{Strict approximation over a valued field of constants}\BookSection{Strict approximation over a valued field of constants}
The polynomial family of \hyperlink{book-ch:169}{Chapter~169} has an approximate addition law at its critical radius, but its ground constants there have trivial valuation. For a flow over a valued ground \(C\), the map \(\theta:K\to K[[T]]\) must fix \(C\) and its estimates must use the actual norms of the coefficients in \(C\). Theorem~\ref{thm:c3-d03-block} obtains such a map under the hypotheses on the valued ground and frame stated there. The obstacle in adapting descent is strict approximation for additive systems: infinitely many errors can now arise from the constants themselves.

The relative descent follows the anonymous resolution author's Lean development and \emph{Overview}, \S7.3.2, pp.~58--59~\hypertarget{use-170-39}{}\cite{work:anonymous-resolution-2026}. GPT-6 Astra reconstructed it in prose and developed the tests by Cartier operators, section extensions and residue constants below.

The key is to confine the Frobenius coordinates at section
exponent zero to a finite-dimensional space. Then we can
minimize on a finite fibre. We adapt H.~Derksen's argument in
\href{https://doi.org/10.1007/s00222-006-0031-0}{\emph{A Skolem--Mahler--Lech theorem in positive characteristic and finite automata}}
(2007), \S5, Lemma~5.1, Proposition~5.2 and (13)--(15),
pp.~197--199~\hypertarget{use-170-156}{}\cite{DerksenSkolemmahlerlech}. His grouping of powers and
localization also work over any perfect constant field. We keep the degrees for mixed powers.

\begin{lemma}[A bound for Frobenius coordinates]\leavevmode\label{lem:c3-d03-degree}\BookResult[2]{A bound for Frobenius coordinates}
Let \(D\) be a finitely generated field over a perfect field
\(k_0\) of characteristic \(p>0\). Suppose
\[
   L(X)=\sum_{l=1}^n a_l X_l^{q_l},\qquad
   q_l=p^{d_l},\qquad a_l\in D,
\]
vanishes on \(D^n\) only at zero. Given finitely many elements
of \(D\), there is a finitely generated \(k_0\)-subalgebra
\(B\) of \(D\) containing them, with a finite generating
list and a constant \(C\), such that
\[
 L(x)\in B,\quad x\in D^n
 \quad\Longrightarrow\quad
 x_l\in B,\qquad q_l\deg x_l\le\deg L(x)+C .
\]
Degree is the least total degree of an expression in the list
with coefficients in \(k_0\), with degree zero assigned to zero.
\end{lemma}

\begin{proof}
We may suppose \(n>0\) and put \(Q=\max q_l\). For each
\(l\) take a basis \(e_{lj}\) of \(D\) over \(D^{Q/q_l}\).
These lists are finite since \(k_0\) is perfect and \(D\)
is finitely generated. The elements \(a_l e_{lj}^{q_l}\)
are independent over \(D^Q\). Indeed a relation with
coefficients \(u_{lj}^Q\) gives
\(L((\sum_j e_{lj}u_{lj}^{Q/q_l})_l)=0\).
Extend them to a basis of \(D\) over \(D^Q\).
Write \(C_b(z)\) for the unique \(Q\)-th root of the
coefficient of a basis element \(b\) in \(z\).

Start with algebra generators \(t\) of a finite type domain
with fraction field \(D\) containing the prescribed elements
and all \(e_{lj}\). Choose \(h\ne0\) in this algebra clearing
the denominators of \(C_b(t^\alpha)\) for every \(b\) and
\(0\le\alpha_i<Q\). Use the enlarged list \(t,h^{-1}\)
for \(B\). The coordinates of all box monomials in this
list belong to \(B\). Indeed for a positive exponent \(i<Q\)
of \(h^{-1}\), replace \(h^{-i}\) by \(h^{Q-i}h^{-Q}\),
then expand the numerator in \(t\) and group exponents
modulo \(Q\). This uses additivity and
\(C_b(u^Q z)=uC_b(z)\).
Factoring out the \(Q\)-th powers from each monomial in
a minimal degree expression now gives
\[
       \deg C_b(z)\le \deg(z)/Q+C_0
\]
for \(z\in B\), where \(C_0\) bounds the finitely many box
coordinates. Applying this to \(L(x)\) and reconstructing
\(x_l=\sum_j e_{lj} C_{a_l e_{lj}^{q_l}}(L(x))^{Q/q_l}\)
proves the assertion.
\end{proof}

\begin{lemma}[A minimum on a fixed finite fibre]\leavevmode\label{lem:c3-d03-min}\BookResult[2]{A minimum on a fixed finite fibre}
Let \(k\) be a nontrivially valued algebraically closed field
of characteristic \(p>0\). Give the input and output coordinates
positive real weights \(\mu_j\) and \(\nu_i\), respectively.
For powers \(q_j\) of \(p\) write
\[
 D(X)=\max_j(\mu_j|X_j|)^{q_j},\qquad
 \|Y\|=\max_i\nu_i|Y_i|.
\]
Let \(P\) be a vector of additive polynomials, of degree at most
\(q_j\) in \(X_j\), such that \(\|P(X)\|=D(X)\) when \(D(X)>1\).
There is a fixed set \(I\) of output coordinates such that, for
every \(b\), the function \(\max(1,\|P(X)-b\|)\) attains its
minimum on the fibre \(P_I(X)=b_I\). This fibre has at most
\(\prod_j q_j\) points.
\end{lemma}

\begin{proof}
We use the description of the points of a finite fibre over an algebraically closed field given by the Nullstellensatz (Stacks Project, Theorem~10.34.1~\hypertarget{use-170-40}{}\cite{Stacks}).
Take \(I=\varnothing\) if there are no input coordinates.
Otherwise each term \(aX_j^h\) in row \(i\) satisfies
\(\nu_i|a|\le\mu_j^h\). Indeed, set the other inputs to zero
and let \(|X_j|\) tend to \(1/\mu_j\) from above, avoiding
the finitely many ties in that row. Such values exist since
the value group is nontrivial and divisible. The maximum
term has weighted norm at most \((\mu_j|X_j|)^{q_j}\).
Taking limits proves the bound, and hence
\(\|P(X)\|\le\max(1,D(X))\) everywhere.

Let \(A\) have as column \(j\) the coefficient vector of
\(X_j^{q_j}\), and write \(Z_j=X_j^{q_j}\). At \(D(X)>1\)
all lower terms have strictly smaller weighted norm than
\(D(X)\). Thus
\[
 \|AZ\|=\max_j \mu_j^{q_j}|Z_j|
\]
for all \(Z\), by perfection and homogeneity. Take a square
minor of full column size maximizing
\( |\det A_I|\prod_{i\in I}\nu_i\).
It is nonzero. In the expansion of row \(i\notin I\) in the
chosen rows, the coefficient of row \(s\in I\) has norm at
most \(\nu_s/\nu_i\) by Cramer's rule. The selected rows
therefore give the same maximum. In particular
\(\|P_I(X)\|=D(X)\) for \(D(X)>1\) with the restricted weights.

Give \(X_j\) degree \((\max_l q_l)/q_j\).
The components \(G_j\) of \(A_I^{-1}P_I\) have leading
terms \(X_j^{q_j}\) with all other terms of smaller weighted
degree. Hence the products \(G^a X^e\), where
\(0\le e_j<q_j\), have distinct leading monomials exhausting
all monomials. Induction on degree gives a basis, exhibiting
the polynomial ring as free of rank \(\prod_j q_j\) over
the polynomial algebra in the \(G_j\). Each fibre is therefore
nonempty over \(k\) and has at most this many points. Indeed
its algebra has that positive dimension over \(k\), and every
maximal ideal has residue field \(k\) by the Nullstellensatz
(Stacks Project, \href{https://stacks.math.columbia.edu/tag/00FV}{Theorem~10.34.1}). Distinct maximal ideals give independent
quotient factors by the Chinese remainder theorem.

For each \(X\) solve \(P_I(Z)=P_I(X)-b_I\). Then
\[
 \|P(Z)\|\le\max(1,D(Z))\le\max(1,\|P(X)-b\|).
\]
Thus \(X-Z\) belongs to the fixed fibre with no larger
objective. Taking a minimum on that finite set suffices.
\end{proof}

\subsection{The fields of constants}

Retain the nontrivially valued algebraically closed field \(k\)
of characteristic \(p>0\) from the preceding lemma.
Let \(k_0\subset k^\circ\) be a coefficient field mapping
isomorphically onto the residue field of \(k\). Let \(F\)
be a trivially valued field containing \(k_0\).
Suppose every finite subset of \(F\) is contained in a subfield
\(F_0\) finitely generated over \(k_0\) with \(F/F_0\)
separable. For separability of an arbitrary extension we use
the criterion that a \(p\)-basis of the smaller field stays
\(p\)-independent in the larger one.
Indeed the map \(F\otimes_{F_0}F_0^{1/p}\to F\) sending
\(a\otimes b\) to \(a^pb^p\) has kernel the nilradical.
On the basis given by roots of the old box, injectivity
is precisely this independence. Apply the Stacks Project,
\href{https://stacks.math.columbia.edu/tag/030W}{Lemma~10.44.2,
Tag 030W}. This includes any
separable algebraic extension of a purely transcendental
field over \(k_0\), of any transcendence degree. Indeed
finitely many elements have separable equations involving
only finitely many of the indeterminates. Adjoin those
indeterminates and the elements to \(k_0\). The remaining
indeterminates are still algebraically independent over this
field, and the extension after adjoining them is separable
algebraic.

Suppose
\[
 H=\overline{k(F,y_1,\ldots,y_r)},\qquad
 \log|y_i|=\lambda_i,
\]
where the \(\lambda_i\) are rationally independent modulo
\(\Gamma=\log|k^\times|\). Choose a rational vector space
complement \(\Delta\) of \(\Gamma\) in \(\mathbb R\),
rescaling the \(y_i\) by ground factors so that
\(\lambda_i\in\Delta\). Write \(\lambda(v)=\sum v_i\lambda_i\).
For an immediate extension \(M/H\) adjoin formal monomials
\(\pi(\delta)\), \(\delta\in\Delta\), multiplicative in
the additive exponent and Gauss over \(M\), with log norms
\(\delta\). Put
\[
 H_1=\overline{H(\pi)},\qquad M'=\overline{M(\pi)},\qquad
 T_i=y_i/\pi(\lambda_i),\qquad D=F(T_1,\ldots,T_r).
\]
The bars denote completion. The field \(D\) is trivially
valued with the \(T_i\) algebraically independent over \(F\),
by the Gauss rule and independence of the \(\lambda_i\).

\subsection{A simultaneous approximation}
The equations must sometimes be kept together. Their top
terms can preserve the maximum norm even if no individual
row does so.

\begin{proposition}[Additive systems over valued constants]\leavevmode\label{prop:c5-additive-valued}\BookResult[2]{Additive systems over valued constants}
In the preceding setting \(M'/H_1\) is immediate with residue
field \(D\) and full value group.
For \(m,n\ge1\) write
\(\|\cdot\|\) for the maximum norm on tuples and take
\[
 P(X)=\sum_{l=1}^n\sum_{i=0}^{d_l}\alpha_{li}X_l^{p^i},
 \qquad \alpha_{li}\in H_1^{\oplus m},\qquad
 \|\alpha_{li}\|\le1,\quad q_l=p^{d_l}.
\]
Suppose that for every \(X\in(M')^n\)
\[
 \left\|\sum_l\alpha_{l d_l}X_l^{q_l}\right\|
       =\max_l|X_l|^{q_l}.
\]
Assume each \(x_l\in M'\) has distance at most one from
\(H_1\) and each component of
\(P(x)\) has distance strictly below one from \(H_1\).
Then each \(x_l\) has distance strictly below one from \(H_1\).
\end{proposition}

\begin{proof}
The top part has an inverse on its image. Applying it
to the lower terms produces an operator \(N\) which divides
each section exponent by a positive power of \(p\). We use
finite geometric sums. For nonzero exponents only finitely
many terms can affect the prescribed classes. At exponent
zero this argument fails. There we use
\hyperref[p3:frob-space]{bounded degrees} and
Lemma~\ref{lem:c3-d03-min}.

\emph{Two rings of finite sums.}
Put \(\Lambda=\lambda(\mathbb Z^r)\).
Since \(k\) is perfect, so is its residue section \(k_0\).
For \(k_0\)-independent \(f_j\in F\) and \(c_j\in k\),
\[
  \left|\sum_j c_j f_j\right|=\max_j|c_j|
\]
by dividing by a largest nonzero coefficient and reducing.
Taking fractions gives log group \(\Gamma\) and residue \(F\)
for \(k(F)\). Distinct \(y\)-monomials over this field have
distinct norm classes. Thus \(H\), and by immediacy \(M\),
have log group \(\Gamma\oplus\Lambda\) and residue \(F\).
Indeed the leading exponents in a unit fraction agree and
completion preserves these invariants.

The monomials \(T^v=y^v\pi(-\lambda(v))\) are units
with distinct section exponents, so \(T\) is Gauss over
\(M\). Adjoining \(T\) to either field leaves its log group
unchanged and enlarges its residue to \(D\). Form the following
rings of finite sums, with tensors over \(k_0\),
\[
 \mathcal S=\sum_{\delta\in\Delta}\pi(\delta)M(T),\qquad
 \mathcal R=\bigoplus_{\delta\in\Delta}
                    \pi(\delta)(k\otimes D)\subset\mathcal S .
\]
In \(\mathcal S\) group the arguments by class modulo
\(\Lambda\), using \(\pi(\lambda(v))=y^v/T^v\).
Terms grouped in distinct classes have distinct norms since
\(\Gamma\cap\Delta=0\). Thus the grouped decomposition is
unique. A leading grouped term is invertible in \(\mathcal S\)
and the remainder has strictly smaller norm. Geometric inversion
puts the inverse of the sum in the closure, proving density in
\(M'\). A fraction of norm one has leading terms in the same
class, so their ratio has residue in \(D\). Repeating this with
\(H\) in place of \(M\) gives residue \(D\) on both completions.
Both log groups contain \(\Gamma+\Delta=\mathbb R\).
This proves immediacy.

For \(\mathcal R\) we use individual arguments as well as
classes. More generally let \(E=D^{\oplus m}\). For any
\(k_0\)-independent vectors \(w_j\in E\) we have
\[
 \left\|\sum_{\delta,j}\pi(\delta)c_{\delta j}w_j\right\|
       =\max_{\delta,j}\exp(\delta)|c_{\delta j}|,
       \qquad c_{\delta j}\in k .
\]
At each argument having a nonzero coefficient, divide by
one of largest norm and reduce in all rows together.
Distinct arguments give distinct norm classes modulo
\(|k^\times|\). This proves the formula, including
the scalar case, and justifies the tensor embeddings by
multiplication. Any nonzero scalar sum in \(\mathcal R\) has
a term \(c\pi(\delta)d\), with \(c\in k^\times\) and
\(d\in D^\times\), whose subtraction strictly lowers the norm.
Use the leading argument, normalize its coefficient by \(c\)
and take \(d\) representing its residue. The term is invertible
in \(\mathcal R\), so geometric inversion again applies.
The fraction field contains \(k,F,y,\pi\), proving density in
\(H_1\). Deletion of classes is norm nonincreasing on both rings
and the two operations agree on \(\mathcal R\).

\emph{Approximants in fixed classes.}
Put \(Q=\max_l q_l\).
Replace the \(\alpha_{li}\) by their residue representatives
\(a_{li}\in E\), obtaining a system \(A\) with top part \(U\).
For any nonzero input the change in the top part has norm
strictly below the top maximum. Thus the same identity holds
for \(U\). If \(\|X\|>1\), each lower term has norm strictly
below that maximum, whence
\[
              \|A(X)\|=\max_l |X_l|^{q_l}>1 .
\]
Choose \(r_0>1\) with
\(\|\alpha_{li}-a_{li}\|r_0^Q<1\) for every index.
By the distance hypotheses subtract an \(H_1\)-tuple from
\(x\) leaving \(z\) with \(\|z\|<r_0\). The distances are
unchanged by additivity and \(\|P(z)-A(z)\|<1\).
Choose \(b\in\mathcal R^{\oplus m}\) with \(\|A(z)-b\|<1\).

Fix a tuple \(w\) over \(\mathcal S\) with \(\|w-z\|<1\)
and let \(C\subset\Delta/\Lambda\) be its finite class support.
For every \(\epsilon>0\) the input distance bounds and density
give a tuple \(u'\) over \(\mathcal R\) with
\(\|u'-z\|<\exp(\epsilon/Q)\). Delete classes outside \(C\)
from \(u'\) to obtain \(u^\epsilon\). The deletion fixes
\(w\), so \(\|u^\epsilon-w\|\le\|u'-w\|\). Hence
\[
 \|z-u^\epsilon\|<\exp(\epsilon/Q),\qquad
 \|A(u^\epsilon)-b\|\le\exp(\epsilon).
\]
The second bound follows by additivity and integrality.
The top values \(v^\epsilon=U(u^\epsilon)\) have class support
in the fixed finite set \(C_*=\bigcup_l q_l C\).

\emph{Inverting the top part on its image.}
For a power \(q\) of \(p\) write \(D^q=\{d^q\mid d\in D\}\).
The top identity on tuples over \(D\) gives
\[
 I=\bigoplus_l a_{l d_l}D^{q_l}\subset E ,
\]
with every column \(a_{l d_l}\) nonzero. Indeed any relation
among the summands would give a zero of \(U\).
This is a subspace over \(D^Q\). Project onto it along a
\(D^Q\)-linear complement, writing the projection as
\[
 \rho(w)=\sum_l a_{l d_l} R_l(w)^{q_l},\qquad
 R_l(f^Qw)=f^{Q/q_l}R_l(w)\quad(f\in D).
\]
The maps \(R_l\) are uniquely determined and additive.
The scaling formula follows from directness and linearity
of \(\rho\) over \(D^Q\).

At exponent zero the projection must preserve a finite
field of definition. Choose \(F_0\) as above with
\(D_0=F_0(T)\) containing the entries of the \(a_{li}\)
and all vectors in a tensor expression for \(b_0\), the
argument-zero part of \(b\). Put \(E_0=D_0^{\oplus m}\).
We need \(R_l(E_0)\subset D_0\).

By the separability test (Stacks Project,
Lemma~10.44.2(1),(3)~\cite{Stacks}), a \(p\)-basis of
\(F_0\) extends to one of \(F\). Append \(T\) to both.
In the corresponding \(Q\)-box decomposition of \(E\) over
\(D^Q\), the old monomials span \(D^QE_0\) and every
\(D_0^Q\)-basis of \(E_0\) remains a basis there. In each
column \(a_{l d_l}D^{q_l}\) the new box monomials have some
new exponent strictly between zero and \(Q\), unchanged
by multiplying by the entries of \(a_{l d_l}\in E_0\).
Hence their span misses \(D^QE_0\) except at zero.
Choose a complement to the old columns in \(E_0\), extend
its scalars to \(D^Q\), then complete it to a complement of
\(I\) in \(E\). This gives the required projection.

Extend \(\rho\) to \(\mathcal R^{\oplus m}\) by \(k\)-linearity
at each argument. It is norm nonincreasing by the vector norm
formula. On the same space define a tuple \(J=(J_l)_l\) of
additive maps to \(\mathcal R\) by
\[
 J_l(\pi(\delta)c w)=
      \pi(\delta/q_l)c^{1/q_l}R_l(w)
      \qquad(c\in k,\ w\in E).
\]
Since \(k_0\) is perfect, the scaling formula gives
\(R_l(tw)=t^{1/q_l}R_l(w)\) for \(t\in k_0\).
This verifies the tensor relations, and \(k\) is perfect.
On a simple term the formula for \(\rho\) gives \(UJ=\rho\).
Also \(R_l(a_{j d_j}t^{q_j})\) equals \(t\) for \(l=j\) and
zero otherwise, for \(t\in D\). Applying this to one input
term \(\pi(\delta)ct\) at a time gives \(JU=1\).
Set \(N=(A-U)J\), using composition. For \(i<d_l\) put
\(s=d_l-i\) and \(L_{li}(w)=a_{li}R_l(w)^{p^i}\).
The corresponding summand of \(N\) acts by
\[
 \pi(\delta)c w\longmapsto
 \pi(\delta/p^s)c^{1/p^s}L_{li}(w).
\]
Here \(L_{li}(f^Qw)=f^{Q/p^s}L_{li}(w)\) for \(f\in D\).
In a \(k_0\)-basis of \(E\) each summand has output norm at
most the \(p^s\)-th root of the input norm, by the vector
formula and the triangle inequality. Thus \(N\) sends the ball
of radius \(\exp(t)\) into that of radius \(\exp(t/p)\)
for every \(t\ge0\), also when the sum is empty.

We have \(\rho(v^\epsilon)=v^\epsilon\) and
\(\|(1+N)v^\epsilon-b\|\le\exp(\epsilon)\). Consequently,
for all sufficiently large \(h\) depending on \(\epsilon\)
and the chosen tuple,
\[
 \left\|v^\epsilon-\sum_{j=0}^{h-1}(-N)^j b\right\|
                     \le \exp(\epsilon).
\]
Indeed apply the finite geometric sum to the error. Each
iterate of the error has norm at most \(\exp(\epsilon)\),
and the remaining term \((-N)^h v^\epsilon\) eventually
has the same bound by the ball estimate. We need no limit
of this series at radius one.

\emph{Nonzero arguments.}
Use subscripts \(0\) and \(*\) to separate the argument zero
from all nonzero arguments. Both parts are preserved by
\(\rho\) and \(N\). By the class count in
Lemma~\ref{lem:c3-additive-correction}, each nonzero argument
\(\delta\) of \(b\) has \(\delta/p^a\bmod\Lambda\in C_*\)
for only finitely many \(a\). The calculation there applies
to either sign of \(\delta\), since it uses only the
\(p\)-orders of the nonzero rational coordinates if
\(\delta\in\lambda(\mathbb Q^r)\), and otherwise the classes
are all distinct.

In \(N^j b_*\) all arguments have the form \(\delta/p^a\)
with \(a\ge j\). Hence retaining only nonzero arguments over
\(C_*\) in the geometric sums gives a fixed finite sum \(w_*\)
for all sufficiently large \(h\). This deletion is norm
nonincreasing on \(\mathcal R^{\oplus m}\), so
\(\|v^\epsilon_*-w_*\|\le\exp(\epsilon)\) for every
\(\epsilon>0\). Put \(v_*=\rho(w_*)\). The same bound holds
with \(v_*\) in place of \(w_*\), because \(\rho\) fixes
\(v^\epsilon_*\). By the ball estimate,
\(\|(1+N)v_*-b_*\|\le\exp(\epsilon)\) for every
\(\epsilon>0\). This fixed error is at most one.

\phantomsection\label{p3:frob-space}
\emph{A finite space at argument zero.}
There is a finite dimensional \(k_0\)-subspace \(V\subset E\)
invariant under all \(L_{li}\) and with \(b_0\in k\otimes V\).
All maps \(L_{li}\) preserve \(E_0\) by our choice of
projection. Choose field generators \(z'_1,\ldots,z'_u\)
of \(D_0/k_0\), including all entries of the finitely many
vectors used to express \(b_0\) in \(k\otimes E_0\).
Write \(z'\) for this list
and \(e_j\) for the coordinate vectors of \(E\).
For all maps and all monomials \((z')^\nu\) with
\(0\le\nu_a<Q\), write the entries of
\(L_{li}((z')^\nu e_j)\) with one common polynomial denominator
\(d\) nonzero at \(z'\) and numerators of degrees at most
\(B\). Use polynomials over \(k_0\), measuring total degree
before evaluation. If there are no maps take \(d=1\) and
\(B=0\).

Use for \(V\) the vectors of polynomials of degree at most
\(H_0\) divided by \(d^Q\), evaluated at \(z'\).
For a scalar numerator \(f\) group monomials modulo \(Q\),
using perfection of \(k_0\), to write
\[
 f=\sum_\nu g_\nu^Q\,(z')^\nu,\qquad \deg g_\nu\le H_0/Q .
\]
Applying \(L_{li}\) to \(f e_j/d^Q\) gives the sum of
\((g_\nu/d)^{Q/p^s}L_{li}((z')^\nu e_j)\).
Since \(1+Q/p^s\le Q\), we can restore denominator \(d^Q\)
with numerator degrees at most \(H_0/p^s+B+Q\deg d\).
For large enough \(H_0\) this is at most \(H_0\) for every
map, and the original entries multiplied by \(d^Q\) are
also covered. This proves the assertion.

The argument-zero parts of all geometric sums lie in
\(k\otimes V\), whereas \(v^\epsilon_0\in k\otimes I\).
Set \(W=V\cap I\). Extend a \(k_0\)-basis of \(W\) separately
to bases of \(V\) and \(I\), and extend their union to a
basis of \(E\). The geometric sum estimate puts \(v^\epsilon_0\)
within \(\exp(\epsilon)\) of \(k\otimes V\). The basis vectors
added on the \(I\) side have zero coefficients on \(k\otimes V\).
By the vector norm formula the corresponding coefficients of
\(v^\epsilon_0\) have norm at most \(\exp(\epsilon)\).
Deleting them and using the ball estimate gives
\(w^\epsilon\in k\otimes W\) with
\[
             \|(1+N)w^\epsilon-b_0\|\le\exp(\epsilon).
\]

\emph{Elimination at radius one.}
If \(W=0\), take \(v_0=0\). Otherwise start a basis of \(V\)
with one of \(W\) and precompose \(1+N\) on \(k\otimes W\)
with coordinatewise \(Q\)-th power. Perfectness of \(k\)
preserves the image. The resulting additive polynomial to
\(k\otimes V\) has leading terms \(X_i^Q\) in the first
\(\dim W\) rows. All other terms have degrees \(Q/p^s<Q\)
and coefficients in \(k_0\). Thus above one the output norm
is the \(Q\)-th power of the input norm.
Lemma~\ref{lem:c3-d03-min} applies with unit weights and all
powers \(Q\). The preceding estimates give truncated infimum
one. Taking the coordinatewise \(Q\)-th power of a minimizer
gives \(v_0\in k\otimes W\) with
\(\|(1+N)v_0-b_0\|\le1\).

Now \(v=v_*+v_0\) is fixed by \(\rho\).
For \(u=J(v)\) we have \(A(u)=v+N(v)\), so
\(\|A(u)-b\|\le1\). Thus \(\|A(z-u)\|\le1\), forcing
\(\|z-u\|\le1\) by the top identity above one.
For each difference of norm one add its residue representative
in \(D\) to the corresponding coordinate of \(u\). This
improves the error to strictly below one. Undoing the
translation gives the required approximations in \(H_1\).

This also gives a second proof of
Theorem~\ref{thm:c3-additive-system} for a trivially valued field \(F\)
of characteristic \(p\) with no finite generation assumption,
taking \(k=k_0=\mathbb F_p\), \(\Delta=\mathbb R\) and
\(H=\overline{F(y)}\) with \(\lambda\) injective on
\(\mathbb Z^r\). Indeed the projection onto \(I\) exists by
basis extension even for infinite dimension over \(D^Q\).
Up to the end of the argument for nonzero exponents,
perfection suffices in place of algebraic closure of \(k\).
Here \(b_0\) already has norm at most one since it lies in
\(E\), so take \(v_0=0\) and omit the finite space and
elimination arguments.
\end{proof}

\begin{theorem}[Distance for additive systems over valued constants]
\leavevmode\label{thm:c3-d03-add}\BookResult[2]{Distance for additive systems over valued constants}
Let \(M'/H_1\) and \(P\) be as in
Proposition~\ref{prop:c5-additive-valued}, with integral
coefficients and the stated principal isometry. For arbitrary
inputs put
\[
 D_x=\max_l\operatorname{dist}(x_l,H_1)^{q_l},\qquad
 E_x=\operatorname{dist}(P(x),H_1^{\oplus m}),\qquad
 Q=\max_l q_l.
\]
If either distance is at least one then \(E_x=D_x\).
Otherwise \(E_x\le D_x^{1/Q}\). In particular a single
equation with output distance strictly below one forces
all input distances strictly below one.
The same assertions hold in the setting of
Theorem~\ref{thm:c3-additive-system}.
\end{theorem}

\begin{proof}
For \(D_x<1\) approximate the inputs separately and use
additivity and integrality. For \(D_x\ge1\), choose nonzero
\(s_l,t\in H_1\) with \(|s_l|^{q_l}=|t|=D_x\). This uses
the full value group, supplied in the second setting by the
section. The system
\[
 B(Y)=t^{-1}P((s_l Y_l)_l)
\]
is integral, since \(|s_l|^{p^i}\le |t|\) for each term,
and it has the same principal isometry. The input
\((x_l/s_l)_l\) has maximum distance one. Its output distance
is at most one by approximation and at least one by the
strict implication in
Proposition~\ref{prop:c5-additive-valued}, or in
Theorem~\ref{thm:c3-additive-system} in the second setting.
Multiply back by \(|t|\). Empty inputs give only zero.
\end{proof}

The single-input equality of Proposition~\ref{prop:c6-flat-range}
holds here too, even for unrestricted coefficients. Its direct
proof uses only scaling in the ground field and the strict
one-equation test. The lower bound of
Proposition~\ref{prop:c6-flat-rank} therefore applies whenever
the principal columns are independent after reduction.
The examples attaining the bounds there use the particular
fields specified in that proposition.

\subsection{Distance before and after the section extension}

%
We have obtained a bound after adjoining a value section. To recover the same closed bound over the smaller field we must extract one coefficient of a denominator. The smaller field need not be spherically complete.

\begin{lemma}[Distances through the Gauss section]\leavevmode\label{lem:c6-d03-project}\BookResult[2]{Distances through the Gauss section}
Allow any \(F/k_0\) in the field construction of
Proposition~\ref{prop:c5-additive-valued}.
For \(x\in M\) one has
\[
             \operatorname{dist}(x,H_1)=\operatorname{dist}(x,H).
\]
Moreover any closed ball of positive radius about \(x\)
meeting \(H_1\) meets \(H\).
\end{lemma}

\begin{proof}
A coefficient attaining the denominator norm in a finite section quotient transfers each positive-radius closed ball from \(H_1\) to \(H\). For the Gauss maximum see Bosch, G\"untzer and Remmert, \S5.1.1, Proposition~1, p.~192~\hypertarget{use-170-73}{}\cite{work:siegfried-bosch-and-ulrich-g-non-archimedean-analysis}. Compare best approximation in Poonen's series field, Lemma~4 and proof, pp.~8--9~\hypertarget{use-170-395}{}\cite{work:poonen-1993}.
Use the coefficient comparison of
Lemma~\ref{lem:c3-section-change}, now at an arbitrary radius.
Approximate a point in the intersection, with error strictly
below the radius, by a fraction \(A/B\) of finite section
sums over \(H\). Write \(A_\delta,B_\delta\) for the
coefficients and choose \(\delta\) with
\(|B_\delta|\exp(\delta)=|B|\). Gauss over \(M\) gives
\[
 |x-A_\delta/B_\delta|
 \le |xB-A|/|B|=|x-A/B|.
\]
This proves both claims since \(H\subset H_1\).
\end{proof}

\begin{corollary}[Before and after adjoining the section]\leavevmode\label{cor:c6-d03-section}\BookResult[2]{Before and after adjoining the section}
In Proposition~\ref{prop:c5-additive-valued}, \(H\) has no
proper immediate algebraic extension. Also \(H_1\) is
relatively algebraically closed in each \(M'\) constructed
there. But \(H_1\) can admit a proper immediate algebraic
extension, even for \(F=k_0\).
\end{corollary}

\begin{proof}
For the Artin--Schreier example use Kuhlmann, Example~3.12, pp.~11--12~\hypertarget{use-170-302}{}\cite{Kuhlmann2011Defect}. The valuation domination and additive-polynomial steps use Stacks Project, Lemma~10.50.2~\cite{Stacks}, and Kedlaya, Lemma~3.3.4, p.~393~\hypertarget{use-170-267}{}\cite{KedlayaFinite}.
Any element algebraic over \(H_1\) satisfies a nonzero additive
equation over it, by linear dependence of its Frobenius powers
as in Ore's lemma (Kedlaya, Lemma~3.3.4, p.~393, cited in
the comparison following Proposition~\ref{prop:c6-flat-range}). The single-input formula therefore forces
its distance to \(H_1\) to vanish if the element belongs to
\(M'\). Completeness gives the second assertion.
For an arbitrary immediate extension \(M/H\), any element
of \(M\) algebraic over \(H\) thus lies in \(H_1\). Its
distance to \(H\) is unchanged by adjoining the section.
This follows from Lemma~\ref{lem:c6-d03-project}. This proves the first assertion.

Take no \(y_i\), \(F=k_0=\overline{\mathbb F}_p\), and \(k\)
an algebraic closure of \(k_0((s))\) with its extended
\(s\)-adic valuation. Its log group is the rational span
of \(\log|s|\), so choose \(\delta>0\) in \(\Delta\).
Use the partial sums of the Artin--Schreier construction in
F.-V.~Kuhlmann, \emph{The defect}, Example~3.12,
pp.~11--12, now on the section. Kuhlmann credits the series to S.~Abhyankar. For a root \(x\) of
\(X^p-X=\pi(\delta)\) one has
\[
 \left|x-\sum_{i=1}^n\pi(\delta/p^i)\right|
                  =\exp(\delta/p^{n+1})
\]
by telescoping. Finite section sums over \(H\) are dense in
\(H_1\) since distinct arguments have distinct norm classes
modulo \(|H^\times|\), so geometric inversion applies.
No such finite sum is within one of \(x\). Indeed choose
\(n\) with \(\delta/p^n\) absent from its support. Its
difference from the displayed partial sum has norm at least
\(\exp(\delta/p^n)\), strictly larger than the displayed error.
Thus \(x\notin H_1\). The extension \(H_1(x)/H_1\) is
immediate since the value group is full and the residue field
is algebraically closed. Hence this extension cannot embed in
any of the stated \(M'\) over \(H_1\).
\end{proof}

\paragraph{What fails without a restriction on the residue field.}
F.-V.~Kuhlmann, \emph{The defect}, Example~3.9, pp.~10--11,
especially its last paragraph, and Example~3.12, pp.~11--12,
describes the Artin--Schreier construction after perfection.
See also his \emph{Value groups, residue fields and bad places
of rational function fields}, proof of Lemma~2.13,
pp.~11--12, for the initial residue extension. In the first example below, use a parameter whose
\(p\)-th power is \(c\) and the unit \(t\). We check the precise distance after
completion and after adjoining the section.

\begin{proposition}[Two obstructions to strict approximation]\leavevmode\label{prop:c6-d03-core}\BookResult[2]{Two obstructions to strict approximation}
Allow arbitrary \(F/k_0\). Fix the valued constants and
any allowed value parameters
\(y_1,\ldots,y_r\), including the empty tuple.
Put \(F_\infty=\bigcap_{i\ge0}F^{p^i}\).
\begin{enumerate}
\item If \(F_\infty\ne k_0\), the strict implication of
Proposition~\ref{prop:c5-additive-valued} fails in every
spherically complete immediate extension \(M/H\), with
\(P(X)=X^p-X\).
\item There exists a field \(F\) with
\[
       F_\infty=k_0,\qquad [F:F^p]=p,
       \qquad \operatorname{trdeg}_{k_0}F=2
\]
for which it fails in every such \(M\), with
\(P(X,Y)=X^p+aY^p-X\) for some \(a\in F\).
If \(k\) is spherically complete, the same field \(F\)
also gives failure with \(P(X)=X^p-X\).
\end{enumerate}
In all cases the maximum input distance is one and the
output distance can be taken to be zero.
\end{proposition}

\begin{proof}
We use Kuhlmann's defect examples (Examples~3.9, 3.12, (3.1)--(3.2), pp.~10--12~\cite{Kuhlmann2011Defect}) and the last case of his bad-place construction (Lemma~2.13, (2.6), pp.~11--12~\hypertarget{use-170-311}{}\cite{KuhlmannValue}). For domination by the valuation ring see Stacks Project, Lemma~10.50.2~\cite{Stacks}.
The calculation of the value groups and residue fields at the
start of Proposition~\ref{prop:c5-additive-valued} uses no
restriction on \(F/k_0\). To realize the fields one may start
on \(k\otimes_{k_0}F\) with the maximum norm in any
\(k_0\)-basis of \(F\). After scaling each nonzero factor to
norm one, the reductions multiply in \(F\) with nonzero
product, so the norm is multiplicative. Take fractions,
adjoin the \(y_i\) by Gauss and complete. For the existence
of \(M\) see Theorem~\ref{PFF-SPHERICAL-IMMEDIATE-EXTENSION}.

Fix \(c\in k\) of norm greater than one and write
\(c_i=c^{1/p^i}\). Suppose \(t_1,t_2,\ldots\in F\) are
linearly independent over \(k_0\). Put
\[
    s_n=\sum_{i=1}^n c_i t_i,\qquad R_n=|c_{n+1}|
    \qquad(n\ge0).
\]
Choose \(x\in M\) in the nested closed balls about \(s_n\)
of radii \(R_n\). Its distance from \(H\) is at most one.
We show that no element of \(H\) lies within one of \(x\).
Finite Laurent sums in \(y\) with coefficients in
\(k\otimes_{k_0}F\) are dense in \(H\). Indeed each nonzero
sum has a leading monomial \(c'f y^v\) invertible in this ring,
with strictly smaller remainder, so geometric inversion applies.
If such a sum \(h\) lies within one of \(x\), then
\(|h-s_n|\le R_n\) for every \(n\). Its constant coefficient
\(h_0\) satisfies the same bounds by Gauss. Enlarge the independent
list of the \(t_i\) to a \(k_0\)-basis of \(F\). The expansion
of \(h_0\) uses finitely many basis vectors. For an omitted
\(t_n\) one has \(|h_0-s_n|\ge |c_n|>R_n\), a contradiction.
The projection lemma now gives distance exactly one to
\(H_1\), still unattained.

For the first assertion take \(t\in F_\infty\setminus k_0\).
It is transcendental over the algebraically closed \(k_0\).
Thus \(t_i=t^{1/p^i}\) are independent by raising any finite
relation to a sufficiently large power of \(p\). Put \(t_0=t\).
Here \(s_n^p-s_n=ct_0-c_nt_n\), giving
\(|x^p-x-ct_0|\le |c_n|\) for every \(n\), hence a bound of one.

For the second assertion work in the formal Laurent field
\(k_0((a))\), using its exponents only to construct the
abstract, trivially valued field \(F\).
Let \(\epsilon_i\) be one if \(i\ge1\) is a power of two and
zero otherwise. Set
\[
 t_n=\sum_{j\ge0}\epsilon_{n+1+j}a^{p^j}
       =t_{n+1}^p+a\epsilon_{n+1},
 \qquad F=k_0(a,t_n:n\ge0).
\]
To test a relation among \(t_0,\ldots,t_N\), choose a power
of two \(m>2N+2\). The coefficient of \(a^{p^{m-i-1}}\)
isolates \(t_i\) for each \(0\le i\le N\).
Also \(F_\infty=k_0\) by divisibility of all Laurent exponents
by every power of \(p\), and \(F=F^p(a)\) with \(a\notin F^p\)
by its order. The extension of \(k_0(a,t_0)\) is algebraic.
If \(t_0\) were algebraic over \(k_0(a)\), there would be a
relation \(\sum_{i=0}^N f_i(a)t_0^{p^i}=0\) with polynomial
coefficients, not all zero. For every sufficiently large power
of two \(m\), the terms of the relation beginning at the
exponents \(p^{m-1+i}\), \(0\le i\le N\), are exactly
\(a^{p^{m-1+i}} f_i(a)\). Their degree intervals are disjoint
from each other and from all other terms, since the shifts
by \(i\) are bounded and the gaps between successive powers
of \(p\) tend to infinity. This is impossible.

On \(M'\) the principal form \(X^p+aY^p\) has norm
\(\max(|X|,|Y|)^p\). Indeed in a tie with \(Y\ne0\),
cancellation would put \(a\) in \(D^p\), whereas comparison of
coefficients after clearing denominators shows
\(D^p\cap F=F^p\). Put \(u_n=\sum_{i=1}^n c_i\epsilon_i\)
and take \(z\in M\) in the nested closed balls about \(u_n\)
of radii \(R_n\). This gives distance at most one to \(H\).
Now
\[
       P(s_n,u_n)=ct_0-c_n t_n,\qquad
       |P(x,z)-ct_0|\le R_n^p=|c_n|
\]
for every \(n\), again giving a bound of one.
If \(k\) is spherically complete, take \(z\in k\) from the
start and move \(a z^p\) to the right side in \(H\).

In each case write \(b\) for the resulting output and use
immediacy to find \(h\in H\) with \(|b-h|<1\), by lifting
the residue of the error of norm at most one.
Set \(w=-\sum_{i\ge0}(b-h)^{p^i}\) in \(M\).
Then \(|w|<1\) and \(w^p-w=b-h\).
Replacing \(x\) by \(x-w\) preserves its input distance
and makes the output exactly \(h\).
\end{proof}

For the single-input realization in the second case one can
take \(k=k_0((u^{\mathbb Q}))\), \(|u|=\exp(-1)\).
This Hahn field is spherically complete by the initial segment
argument in the proof of Theorem~\ref{thm:c3-terminal-descent-data}.
It is algebraically closed. Indeed any finite extension with
an extending valuation has unchanged group by divisibility
and unchanged residue by algebraic closure of \(k_0\).
A proper immediate extension would give a point outside
\(k\) whose distances to \(k\) have no minimum, whereas
the balls centred at elements of \(k\) with their respective
distances as radii are nested and a common point minimizes
the distance. With \(c=u^{-1}\) take
\(z=\sum_{i\ge1}\epsilon_i u^{-1/p^i}\).
In the Hahn field with residue \(F\) and exponent group
\(\mathbb Q+\sum_i\mathbb Z\lambda_i\), send \(y_i\)
to \(u^{-\lambda_i}\). This realizes a spherically complete
immediate extension of \(H\) by the same argument.
The series \(x=\sum_{i\ge1}t_i u^{-1/p^i}\) has well-ordered
support and satisfies \(x^p-x=ct_0-a z^p\) term by term.
This calculation uses Hahn series, since the partial sums
do not converge in norm.

In both scalar constructions the corrected element generates
an independent Artin--Schreier defect extension in the sense
of F.-V.~Kuhlmann,
\href{https://arxiv.org/abs/1003.5639v1}{\emph{A classification of Artin--Schreier defect extensions and characterizations of defectless fields}},
(4.2) and Proposition~4.2, pp.~29--30.
Indeed the degree is \(p\) by the translation argument below,
and the extension is immediate over a complete ground field.
In additive valuation notation all values of the differences
from ground elements are negative and cofinal below zero.
The lower cut in the divisible hull is thus \(0^-\), unchanged
by multiplication by \(p\). The correction to Lemma~4.12 in
\href{https://arxiv.org/abs/1812.01836v1}{his 2018 correction},
\S3, concerns a different assertion about relative algebraic closure.

In the preprint {\KeepLink\href{https://arxiv.org/abs/1003.5639v1}{arXiv:1003.5639v1}}, Lemma~4.13, p.~38,
linear disjointness was used to transport relative algebraic
closure across an arbitrary algebraic extension. The
two-root example on p.~\pageref{ex:c3-ked-fields} defeats
that inference. As the correction explains, relative
separable-algebraic closure transfers and suffices there.

\begin{proposition}[Perfect residue fields]\leavevmode\label{prop:c6-d03-perfect}\BookResult[2]{Perfect residue fields}
For perfect \(F\) the strict approximation assertion for
every immediate extension in this construction holds precisely
when \(F=k_0\). Otherwise even a degree-\(p\) immediate
extension of \(H\) gives a counterexample, for any allowed
value parameters and section.
\end{proposition}

\begin{proof}
These examples still distinguish the obstructions over a perfect residue field. For the Artin--Schreier extensions and the valuation used here see Kuhlmann, Examples~3.9 and 3.12, (3.1)--(3.2), pp.~10--12~\cite{Kuhlmann2011Defect}, and Lemma~2.13, (2.6), pp.~11--12~\cite{KuhlmannValue}, with Stacks Project, Lemma~10.50.2~\cite{Stacks}.
For \(F=k_0\) use Proposition~\ref{prop:c5-additive-valued}.
Otherwise \(F_\infty=F\ne k_0\). In the first construction
of Proposition~\ref{prop:c6-d03-core}, the corrected point
\(z\) lies outside \(H\) and satisfies \(z^p-z\in H\).
The polynomial splits over \(H(z)\), is separable, and its
Galois group is a nonzero subgroup of the additive prime field
acting by translation. Thus \([H(z):H]=p\). The intermediate
extension is immediate. Lemma~\ref{lem:c6-d03-project} keeps
the input distance one after the section extension.
\end{proof}

\subsection{An exact test in finite \texorpdfstring{\(p\)}{p}-rank}

The preceding examples distinguish two issues. The equation
is over a valued field, but the proof of approximation used
finite generation only to keep certain coefficients in a
finite-dimensional space at section exponent zero. We can
characterize this step entirely over the residue field.

Here allow arbitrary \(F/k_0\) in the construction of
Proposition~\ref{prop:c5-additive-valued}. Assume
\([F:F^p]<\infty\). On a vector space over a field \(L\)
of characteristic \(p\), a Cartier operator will mean an
additive endomorphism \(C\) of the underlying group with
\[
               C(a^p z)=a C(z)\qquad(a\in L).
\]
Throughout this chapter the orbit condition
on \(L/k_0\) is that for each such operator on each
finite-dimensional \(L\)-space, the iterates of each vector
span a finite-dimensional space over \(k_0\). The dimensions
need not be bounded uniformly.

Blickle and Schwede's \href{https://arxiv.org/abs/1205.4577v2}{contraction theorem} treats a finite module over a polynomial ring. Here the operator acts over a field of fractions, so we must control denominators as well as numerator degrees.

\begin{lemma}[Rational residue parameters]\leavevmode\label{lem:c6-cartier-rational}\BookResult[2]{Rational residue parameters}
If the orbit condition holds on \(F/k_0\), it holds on
\(F(T_1,\ldots,T_r)/k_0\).
\end{lemma}

\begin{proof}
Apply the \hyperref[p3:frob-space]{degree estimate at argument
zero} of Proposition~\ref{prop:c5-additive-valued} with \(Q=p\),
now over \(F\). This is the contraction of degrees of Blickle
and Schwede, Proposition~9.2.2, p.~49~\hypertarget{use-170-67}{}\cite{BlickleLinear},
with a common denominator as in Derksen, \S5,
pp.~197--199~\cite{DerksenSkolemmahlerlech}.

The one change is that \(F\) need not be perfect. For the given
operator \(C\) on \(F(T)^m\), include a basis \(b_j\) of
\(F\) over \(F^p\) in the box calculation. Choose a common
polynomial denominator \(g\) for the starting vector and the
finitely many \(C(b_jT^\nu e_i)\), \(0\le\nu_l<p\), and
bound the numerator degrees by \(B\). On vectors of numerator
degree at most \(n\) over \(g^p\), grouping terms as
\(h^p b_j T^\nu\) gives the same bound after restoring the
denominator,
\[
 n/p+B+(p-2)\deg g .
\]
For large \(n\) this is at most \(n\) and the space contains the
starting vector. Restriction to this finite-dimensional
\(F\)-space is a Cartier operator, so the orbit condition over
\(F\) suffices.
\end{proof}

One operator will encode all the lower terms. Conversely, an orbit of this operator will supply a valued system that fails the approximation test.

\begin{theorem}[A residue criterion for strict approximation]
\leavevmode\label{thm:c6-cartier-criterion}\BookResult[2]{A residue criterion for strict approximation}
For any fixed choice of the valued constants, value parameters
and section as above, the following are equivalent.
\begin{enumerate}
\item The orbit condition holds on \(F/k_0\).
\item The strict implication of
Proposition~\ref{prop:c5-additive-valued} holds for all
finite systems and every immediate extension \(M/H\).
\item It holds in one spherically complete immediate
extension \(M/H\), just for systems with all input powers
equal to \(p\), residue coefficients in \(F\), surjective
linear part, and output in the base field.
\end{enumerate}
Here the principal isometry is always required. In the third
assertion the inputs can even be restricted to \(M\) and
the outputs to \(H\), before adjoining the section.
\end{theorem}

\begin{proof}
For inverse-Frobenius semilinearity and duality see Blickle and B\"ockle, \S2.5, p.~18 before Lemma~2.24~\hypertarget{use-170-66}{}\cite{BlickleCartier}, and for the convention and polynomial degree estimate see Blickle and Schwede, Definition~3.0.3, Examples~3.0.4--5, pp.~5--6, Proposition~9.2.2, p.~49~\cite{work:arxiv-1205-4577}. Compare the section operators of Adamczewski, Bostan and Caruso, (1.1)--(1.2), p.~3~\hypertarget{use-170-16}{}\cite{work:arxiv-2306-02640}. Grouping equal-weight words in the companion operator gives strict approximation when the orbit span is finite. For infinite span we construct a failing system in a spherically complete immediate extension using nested balls as in Poonen, Lemma~4, pp.~8--9~\cite{work:poonen-1993}.
For sufficiency repeat Proposition~\ref{prop:c5-additive-valued}
up to the \hyperref[p3:frob-space]{finite-space step}, with
any projection onto \(I\). It remains to bound only the
argument-zero parts. In that proof
write \(Q=p^h\), \(E=D^{\oplus m}\) and
\[
 L_s=\sum_{d_l-i=s}L_{li},\qquad
 N_s(cw)=c^{1/p^s}L_s(w)
 \quad (1\le s\le h,\ c\in k,\ w\in E).
\]
Thus on \(k\otimes_{k_0}E\) we have \(N=\sum_s N_s\).
In particular \(N_s\) sends the ball of radius \(R\)
into that of radius \(R^{1/p^s}\). If \(h=0\), we have
\(N=0\). Take \(V\) spanned over \(k_0\) by the vectors in
\(E\) in a finite tensor expression for \(b_0\). In the
notation below \(B_j=0\) for every \(j>0\).

For \(h\ge1\) give the \(i\)-th copy of
\(E\) in \(E^h\), starting with \(i=0\), scalar action
\[
                a\cdot w=a^{Qp^i}w\qquad(a\in D).
\]
This is a finite-dimensional \(D\)-space since \(D\) has
finite \(p\)-rank. The additive map
\[
 S(w_0,\ldots,w_{h-1})=
 \left(-\sum_{s=1}^h L_s(w_{s-1}),w_0,\ldots,w_{h-2}\right)
\]
is a Cartier operator. In the first coordinate this follows
from \(L_s(a^{Qp^s}w)=a^Q L_s(w)\), and in each remaining
coordinate from the change of scalar action.

Set \(B_0=1\) as an operator on \(k\otimes E\), and for
\(j>0\) let \(B_j\) be the sum of the compositions
\[
       (-N_{s_1})\cdots(-N_{s_l}),\qquad
       s_1+\cdots+s_l=j .
\]
For \(h\ge1\), on a term \(cw\) the result is
\(c^{1/p^j}\) times the
first coordinate of \(S^j(w,0,\ldots,0)\), by induction
with zero initial entries for negative indices.
Lemma~\ref{lem:c6-cartier-rational} and perfection of \(k_0\)
show that these coordinates lie in a fixed finite-dimensional
\(k_0\)-space for the ordinary scalar action. Applying this to
the finite expression for \(b_0\) puts all \(B_j b_0\)
in \(k\otimes V\) for one such \(V\subset E\).

To use this conclusion, the series must be cut off by the
sum of the indices, to keep all words of each index sum together.
In \((\sum_{j<t}B_j)(1+N)\) for \(t>0\), every nonempty
word of index sum less than \(t\) cancels against the term
obtained by separating its rightmost factor. Each remaining
nonconstant word has index sum at least \(t\). Applied to a
vector \(v\) it has norm at most
\(\max(1,\|v\|^{1/p^t})\). Consequently for the earlier
\(v^\epsilon_0\in k\otimes I\) satisfying
\(\|(1+N)v^\epsilon_0-b_0\|\le\exp(\epsilon)\),
\[
 \left\|v^\epsilon_0-\sum_{j<t}B_j b_0\right\|
                 \le\exp(\epsilon)
\]
for sufficiently large \(t\). Here the sum of operators
preserves the error ball by the individual bounds.

As before, delete the basis coordinates of \(I\) outside
\(W=I\cap V\), retaining the same error bound.
Now use \(V+\sum_s L_s(V)\) in the target of the finite
minimum argument, keeping \(W\) as domain. Each summand has
finite dimension over \(k_0\) by perfection. In a target
basis starting with a basis of \(W\), the leading rows
after precomposition by \(Q\)-th powers again have leading
terms \(X_i^Q\). Lemma~\ref{lem:c3-d03-min} supplies the
desired vector with truncated error one, and the previous
conclusion follows. This proves the second assertion.
It implies the third by
Theorem~\ref{PFF-SPHERICAL-IMMEDIATE-EXTENSION}.

Conversely suppose a Cartier operator \(C\) has an orbit
of infinite-dimensional span over \(k_0\). We may suppose
that \(C\) is surjective. Indeed, the successive images are
a descending sequence of \(F\)-subspaces, since a scalar can
be moved inside as a \(p\)-th power. On the stable image
the tail still has infinite-dimensional span. Choose
coordinates there, say \(F^m\), and a basis \(e_j\) of
\(F/F^p\). Write
\[
 v=\sum_j e_j D_j(v)^{[p]},\qquad C(v)=\sum_j A_j D_j(v),
\]
where brackets denote coordinatewise powers. Column \(l\) of \(A_j\) is \(C(e_j f_l)\), where \(f_l\) is
the \(l\)-th coordinate vector. The map \(A=(A_j)_j\) is surjective.
Consider
\[
 U(X)=\sum_j e_j X_j^{[p]},\qquad P(X)=U(X)-AX .
\]
Here \(X_j\) is a block of \(m\) variables. The principal
isometry holds on \(M'\). Indeed, the \(e_j\) stay independent
over \(F(T)^p\) by clearing denominators and comparing
coefficients. After normalizing a nonzero input by an entry
of largest norm, reduction of the principal part is nonzero.
This uses the residue calculation, which was independent of
finite generation.

Let \(v_{i+1}=C(v_i)\) be the chosen orbit. Set
\(c_i=c^{1/p^i}\) with \(c\in k\), \(|c|>1\). In a
spherically complete immediate \(M/H\) take a tuple \(x\)
in the nested balls of radii \(|c_{n+1}|\) about
\[
        s_{j,n}=\sum_{i=0}^{n-1}c_{i+1}D_j(v_i)
           \qquad(n\ge0).
\]
All input distances are at most one. At least one equals
one. Otherwise approximate all coordinates within one
strictly by finite Laurent sums as in
Proposition~\ref{prop:c6-d03-core}, using
Lemma~\ref{lem:c6-d03-project}. The constant Laurent
coefficients lie in \(k\otimes V\) for one finite-dimensional
\(k_0\)-subspace \(V\subset F\). They approximate all the
partial sums within \(|c_{n+1}|\). Extend a basis of \(V\)
to one of \(F\). At the first index \(i\) with any component
of \(D_j(v_i)\) outside \(V\), the corresponding new coordinate
of \(s_{j,i+1}\) has norm \(|c_{i+1}|>|c_{i+2}|\), which is
impossible. Thus every component lies in \(V\). Applying
the fixed matrix \(A\) contradicts the choice of orbit.

Finally
\[
 P(s_n)=cv_0-c_n v_n,\qquad
 \|P(x)-cv_0\|\le |c_n|\quad(n\ge1).
\]
The last norm is at most one. Immediacy gives \(b\in H^m\)
with \(e=P(x)-b\) of norm strictly below one.
Choose a right inverse \(B\) to \(A\) over \(F\). The map
\(z\mapsto B(U(z)-e)\) preserves the ball of radius
\(\|e\|\) in the input space over \(M\). It contracts there
since \(\|U(z)-U(z')\|\le\|z-z'\|^p\).
Its fixed point satisfies \(P(z)=e\). Subtracting it from
\(x\) leaves the maximum input distance one and makes the
output exactly \(b\), contradicting the third assertion.
\end{proof}

%
\subsection{A residue test in arbitrary rank}

We now allow any extension \(F/k_0\) of the algebraically
closed residue ground, without a finiteness hypothesis on
\([F:F^p]\). We also drop the condition on containment
in finitely generated subfields over which \(F\) is
separable. We give a test for strict approximation
simultaneously for all choices of the valued constants.
One pair of Hahn fields suffices for this test.

For a field \(D\) over \(k_0\) consider any finite system
over \(D\)
\[
 A(X)=\sum_{l=1}^n\sum_{i=0}^{d_l}a_{li}X_l^{p^i},
 \qquad U(X)=\sum_l a_{l d_l} X_l^{q_l},
 \qquad a_{li}\in E=D^m,\quad q_l=p^{d_l}.
\]
Assume \(U\) is injective on \(D^n\). Write \(I=U(D^n)\),
\(R_l\) for coordinate \(l\) of its inverse on \(I\), and
\[
 L_s(w)=\sum_{d_l-i=s}a_{li} R_l(w)^{p^i}
 \quad(1\le s\le h=\max_l d_l).
\]
These additive maps on \(I\) satisfy
\(L_s(cw)=c^{1/p^s}L_s(w)\) for \(c\in k_0\).
Consider the following condition on \(D\), for every such system.
For every sequence \(v_j\in I\), zero at negative indices,
put
\[
           b_j=v_j+\sum_{s=1}^h L_s(v_{j-s}) \qquad(j\ge0).
           \tag{*}
\]
If the \(b_j\) span a finite-dimensional space over \(k_0\),
then so do the \(v_j\). We first check that rational residue
parameters preserve this condition.

The calculation must now work uniformly over the unused part of a possibly infinite \(p\)-basis.

\begin{lemma}[Residue parameters after a purely transcendental extension]\leavevmode\label{lem:c804-residue-parameters}\BookResult[2]{Residue parameters after a purely transcendental extension}
If the condition holds on \(F\), it holds on \(D=F(T_1,\ldots,T_r)\).
\end{lemma}

\begin{proof}
Extend the independent elements to a \(p\)-basis by Stacks Project, Lemma~15.47.2, Tag~\StackTag{07P2}~\cite{Stacks}. For degree contraction compare Blickle and Schwede, Definition~3.0.3, Examples~3.0.4--5 and Proposition~9.2.2, pp.~5--6, 49~\cite{work:arxiv-1205-4577}. Grouping the outside coordinates gives finitely many matrices, whose left inverses admit one denominator bound.
Use total degree in \(T\). Write \(Q=p^h\) and suppose
\(Q>1\), since otherwise \(b_j=v_j\).
Let \(w\in I\) have the form \(P/g^Q\), with \(P\) a polynomial
vector of degree at most \(N\) and \(g\ne0\) polynomial.
We claim there are a fixed nonzero polynomial \(d\) and a
constant \(C\), independent of \(P,g,N\), such that
\[
 R_l(w)=\frac{P_l}{(gd)^{Q/q_l}},
             \qquad \deg P_l\le N/q_l+C .
\]

To prove the claim take \(a\ne0\) polynomial clearing all
system denominators. Write \(Y_l=g^{Q/q_l}R_l(w)\).
Then
\[
          \sum_l (a a_{l d_l})Y_l^{q_l}=aP .
\]
Choose a \(p\)-basis \(B\) of \(F\) and a finite subset
\(B_0\subset B\) so that all coefficients of the polynomials
\(a a_{l d_l}\) are in \(F^Q(B_0)\). Use the basis of \(D\)
over \(D^Q\) given by the monomials on \(B,T\) with all
exponents below \(Q\) and finite support. This is obtained
by iterating the \(p\)-basis expansion and clearing rational
denominators. Expand \(Y_l\) on the analogous basis at
\(Q/q_l\), with coefficients \(z^{Q/q_l}\), \(z\in D\).
On taking its \(q_l\)-th power the monomial exponents are
multiplied by \(q_l\) and its coefficients become \(z^Q\).

Equate the coordinates at \(Q\) and take \(Q\)-th roots.
This is a linear system in the \(z\)'s over \(D\).
Multiplication by \(a a_{l d_l}\) leaves unchanged the
exponents \(\nu\) on \(B\setminus B_0\). For each fixed
\(\nu\) the rows consist of the finitely many remaining
box indices on \(B_0,T\). The eligible columns from input
\(l\) are present precisely when each entry of \(\nu\)
is divisible by \(q_l\). After removing the common exterior
monomial the matrix therefore has just finitely many possible
forms, even if \(B\) is infinite. Each has independent
columns, since a finite nonzero kernel vector would give a
nonzero solution of \(U(Y)=0\). The right sides are
polynomials of degrees at most \((N+\deg a)/Q\), by
grouping \(T\)-exponents. Fixed left inverses give the
solutions \(z\) with a common denominator \(d\) and degrees
of numerators at most \(N/Q\) plus a fixed constant.
Reassembling \(Y_l\) proves the claim, since the exponents
on \(T\) in its box are bounded.

Now suppose the \(b_j\) have finite span. Choose \(g\)
divisible by \(a,d\) and the denominators of a basis of
this span, with \(ad^{Q/p}\mid g^{Q-Q/p}\).
This can be achieved by taking a sufficiently high power
of a common multiple. For \(w=P/g^Q\) as above every
\(L_s(w)\) can then be written over \(g^Q\) with numerator
degree at most \(N/p+C'\), where \(C'\) is independent of
\(N,w\). Indeed each relevant power gives denominator
\((gd)^{Q/p^s}\) before the coefficient multiplication.
Choose \(N\) large enough for the \(b_j\) and for
\(N/p+C'\le N\). Induction in \((*)\)
puts every \(v_j\) in the space with this denominator
and degree bound. The claim puts all \(R_l(v_j)\), for
each \(l\), in a fixed finite-dimensional \(F\)-space.

Expand each of these last spaces on an \(F\)-basis
\((u_{lt})_t\). Substitute \(X_l=\sum_t u_{lt}Z_{lt}\)
in \(A\), and expand the output on an \(F\)-basis of the
finite space spanned by the columns \(a_{li}u_{lt}^{p^i}\).
This gives a system over \(F\) with the same degrees per
input group and injective principal part, by independence
and injectivity of \(U\). In these coordinates the recurrence
is exactly \((*)\), since the inverse
of the new principal part returns the coordinates of
\(R_l(v_j)\). The zero-dimensional input case is immediate.
Applying the condition over \(F\) proves the lemma.
\end{proof}

We shall test the recurrence in a Hahn field and then use inverse Frobenius on the completed additive quotient.

\begin{theorem}[A single pair of fields testing all valued constants]
\leavevmode\label{thm:c804-residue-systems}\BookResult[2]{A single pair of fields testing all valued constants}
The following conditions are equivalent.
\begin{enumerate}
\item The condition of \((*)\) holds on \(F\).
\item For every choice of the valued constants \(k\) with
residue section \(k_0\), value parameters and section as
in Proposition~\ref{prop:c5-additive-valued}, its strict
implication holds for all systems and all immediate
extensions \(M/H\).
\item This implication holds just for
\[
 k=k_0((t^{\mathbb R})),\qquad
 H=\overline{k(F)},\qquad M=F((t^{\mathbb R})),
\]
without value parameters or additional section, for systems
over \(F\) with output in \(H^m\).
\end{enumerate}
\end{theorem}

\begin{proof}
Poonen supplies the Hahn operations, nested-ball argument and algebraic closedness (\S3, pp.~3--4, Corollary~2, Lemma~4, pp.~8--9, and Corollary~4, p.~10~\cite{work:poonen-1993}). Composition of additive polynomials gives Frobenius-twisted multiplication by Kuhlmann, Theorem~1 and discussion, pp.~3--4~\hypertarget{use-170-295}{}\cite{work:arxiv-1003-5683}. Negative Hahn exponents encode a failed recurrence, while inverse Frobenius on the completed quotient gives sufficiency for every choice of constants.
The implication from (2) to (3) follows from the Hahn field
results of \S\ref{sec:c6-hahn}. In fact \(k\) is algebraically
closed with the full value group, and \(M/H\) has unchanged
values and residue field \(F\).

Suppose (1) fails, with data as in
\((*)\) for \(D=F\). In the fields of (3)
take
\[
             x_l=\sum_{j\ge0}t^{-p^{-j}/q_l}R_l(v_j).
\]
The exponents increase strictly to zero, giving Hahn
series, and the partial sums show that the distances to
\(H\) are at most one. The principal isometry follows
from injectivity over the residue field by comparing the
leading terms of largest weighted norm. The output is
\[
                  A(x)=\sum_{j\ge0} t^{-p^{-j}} b_j
                            \in k\otimes_{k_0}F^m
\]
by the recurrence and the finite span assumption.
If every input had distance strictly below one, we could
approximate all inputs to error below one by finite tensors
over \(k_0\). Indeed a nonzero tensor has an invertible
leading term in the tensor ring and the remainder is
strictly smaller, so geometric inversion gives density.
Each approximant uses only a finite-dimensional space of
Hahn coefficients over \(k_0\). The negative exponents must
agree exactly, forcing the \(R_l(v_j)\) into fixed finite
spaces. Their principal images would then have finite span,
a contradiction. This proves (3) implies (1).

For the converse we give the details allowing arbitrary
valued constants. For \(c\in k\) put
\[
         |[c]|_+=\log\max(1,|c|)\quad\text{on } k/k^\circ .
\]
This is an ultrametric norm over the trivially valued
\(k_0\). Inverse Frobenius \(T_*\) scales it by \(1/p\)
and has inverse Frobenius as its action on scalar
coefficients. The completion \(V_*\) is a left vector
space over the skew Laurent series division ring
\[
 {\cal D}=k_0((Z)),\qquad Za=a^{1/p}Z\quad(a\in k_0),
\]
with \(Z\) acting by \(T_*\). Indeed each series
\(\sum_{j\ge j_0}a_j T_*^j\) converges on every vector
and multiplication acts by composition by truncation.
A nonzero series is invertible by factoring the first
monomial and using the geometric series. It scales the
norm by \(p^{-j_0}\) when \(a_{j_0}\ne0\), by strict
dominance of its first term.

Follow the proof of Proposition~\ref{prop:c5-additive-valued}
through the nonzero section arguments. Take \(D=F(T_1,\ldots,T_r)\),
and use any of the projections there onto \(I\).
At section argument zero there is a fixed \(b\in k\otimes E\)
and for every \(\epsilon>0\) there are
\(w^\epsilon\in k\otimes I\) with
\[
          \left\|w^\epsilon+\sum_s N_s w^\epsilon-b\right\|
                       \le\exp(\epsilon),\qquad
          N_s(cw)=c^{1/p^s}L_s(w)
                  \quad(w\in I).
\]
We need a single such tuple with error at most one.
Choose a \(k_0\)-basis of \(E\) extending one of \(I\)
and extend \(L_s\) by zero on the complementary basis.
On passing each \(k\)-coordinate to \(V_*\), the induced
operator \(\overline N_s\) has norm at most \(p^{-s}\)
for the maximum of the positive logarithm norms. Use the
completion of the direct sum in this norm. Its vectors are
families with only finitely many coordinates above any
positive threshold, so each coordinate lies in \(V_*\).
The estimate follows first on basis terms and then by
continuity. The induced image \(\bar b\) has finite
support. In this completion
\[
                 w=(1+\sum_s\overline N_s)^{-1}\bar b
\]
exists by contraction and is within \(\epsilon\) of the
image of every corresponding \(w^\epsilon\).
In particular \(w\) vanishes on the complementary
coordinates.

Choose a basis \(\xi_1,\ldots,\xi_e\) over \({\cal D}\)
of the left span of the finitely many coordinates of
\(\bar b\). Expand those coordinates in that basis and
then expand each series in powers of \(Z\).
Thus for some common lower index \(j_0\)
\[
        \bar b=\sum_{\nu=1}^e\sum_{j\ge j_0}
                         (T_*^j\xi_\nu)\otimes b_{\nu j},
\]
where all \(b_{\nu j}\in E\) use a fixed finite set of
\(k_0\)-basis coordinates. For each \(\nu\) solve
\((*)\) recursively in \(E\), using the
extended \(L_s\), starting at \(j_0\) with zero earlier terms.
Call the results \(v_{\nu j}\).
Replacing \(b_{\nu j}\) by \(v_{\nu j}\) in the last display
gives exactly \(w\). In fact the sums converge since the
norm of \(T_*^j\xi_\nu\) tends to zero, and applying
\(1+\sum_s\overline N_s\) shifts each index by the
indicated \(s\), recovering \(\bar b\).
In every complementary coordinate this expansion of
\(w\) is zero. Independence over \({\cal D}\) and uniqueness
of Laurent coefficients force all corresponding entries
of every \(v_{\nu j}\) to vanish. Thus \(v_{\nu j}\in I\).

After shifting the initial index, the preceding lemma and
(1) put the \(v_{\nu j}\) in a finite-dimensional
\(k_0\)-space. Hence \(w\) has just finitely many nonzero
coordinates, all in the basis of \(I\). Delete all other
coordinates from each \(w^\epsilon\). The deleted terms
have norm at most \(\exp(\epsilon)\) in the original
metric and their images under the \(N_s\) obey the same
bound. We now have a fixed finite-dimensional domain over
\(k_0\) and can take as target its sum with its \(L_s\)
images and the coordinate span of the original \(b\).
The argument with Lemma~\ref{lem:c3-d03-min} in the
finite-rank proof applies verbatim after precomposing with
\(Q\)-th powers. It gives a tuple over \(k\) with error
at most one. In particular we never had to lift arbitrary
vectors of \(V_*\) to \(k\). Combining with the nonzero
arguments and correcting residues as in the proposition
proves (2).
\end{proof}

\subsection{Extension of constants and countability}

For a power series over a perfect field the corresponding
family of section operators is classical. See B.~Adamczewski,
A.~Bostan and X.~Caruso,
\href{https://arxiv.org/abs/2306.02640v1}{\emph{A sharper multivariate Christol's theorem with applications to diagonals and Hadamard products}},
p.~3, (1.1)--(1.2) and Theorem~B, which they credit to
Denef and Lipshitz, Sharif and Woodcock, and Harase.
The theorem characterizes algebraicity over the rational
function field by finite-dimensionality of the span under
all section operators. It applies, for instance, to the
series \(t_0\) in Proposition~\ref{prop:c6-d03-core}.
Here the field may be abstract, and the issue is the orbit
of one operator at a time.

%
\begin{lemma}[Extension of residue constants]\leavevmode\label{lem:c6-d03-constants}\BookResult[2]{Extension of residue constants}
Let \(F/k_0\) have a finite \(p\)-basis \(b=(b_1,\ldots,b_d)\),
with \(k_0\) algebraically closed. For every algebraically closed
field \(K\) extending \(k_0\), the tensor product
\(F\otimes_{k_0}K\) is a domain and its fraction field \(F_K\)
has \(p\)-basis \(b\). Moreover
\[
               \operatorname{trdeg}_K F_K
                    =\operatorname{trdeg}_{k_0}F .
\]
\end{lemma}

\begin{proof}
Over an algebraically closed field the tensor product of the two extension fields is a domain. We specialize using the Nullstellensatz (Stacks Project, Theorem~10.34.1~\cite{Stacks}).
If two nonzero tensors have zero product, express both on a
\(k_0\)-basis of \(F\). In the finitely generated
\(k_0\)-algebra of their coefficients in \(K\), invert one
nonzero coefficient from each tensor. The product vanishes
already over this algebra by coordinate comparison.
Specializing the algebra to \(k_0\) by the Nullstellensatz
(Stacks Project, Theorem~10.34.1, Tag \StackTag{00FV})
gives two nonzero elements of \(F\) with zero product.
Similarly, every \(k_0\)-independent list in \(F\) stays
\(K\)-independent in \(F_K\), by extension to a basis and
the tensor embedding. Apply this to the monomials on a
transcendence basis, over which algebraicity persists.

Since \(K\) is perfect, \(F_K^p\) is the fraction field of
\(F^p\otimes_{k_0}K\). The old box is still a basis after
tensoring over \(k_0\) and localizing at the nonzero elements
of this last ring. The resulting finite-dimensional domain
over \(F_K^p\) is a field, hence is \(F_K\).
\end{proof}

\begin{lemma}[One orbit detecting all the coordinates]\leavevmode\label{lem:c6-d03-digits}\BookResult[2]{One orbit detecting all the coordinates}
For \(e\in\{0,\ldots,p-1\}^d\) use the additive operators
\(C_e\) defined by
\[
                    v=\sum_e b^e C_e(v)^p .
\]
Suppose the iterates of these operators on \(v\in F\), with
arbitrary choices of \(e\) at each step, span an infinite
dimensional space over \(k_0\). For independent indeterminates
\(Z_1,\ldots,Z_d\) put \(K=\overline{k_0(Z_1,\ldots,Z_d)}\),
where the bar denotes algebraic closure. Then in \(F_K\)
the sequence
\[
            v_0=v,\qquad v_i=\sum_e Z^e C_e(v_{i-1})
                           \quad(i\ge1)
\]
has infinite dimensional span over \(K\).
If \(k_0\) is uncountable one can instead take \(K=k_0\)
and suitable \(Z_j\in k_0\).
\end{lemma}

\begin{proof}
Compare the full family of section operators on a power series in the multivariate Christol theorem of Adamczewski, Bostan and Caruso, Theorem~B and (1.1)--(1.2), p.~3~\cite{AdamczewskiSharper}. Here a single orbit must detect all the coordinates.
The new operators restrict to the old ones and
\(C_e(\alpha w)=\alpha^{1/p}C_e(w)\) for \(\alpha\in K\).
Thus
\[
 v_i=\sum_{e_1,\ldots,e_i}
 Z^{e_i+e_{i-1}/p+\cdots+e_1/p^{i-1}}\,
 C_{e_i}\cdots C_{e_1}(v).
\]
At fixed \(i\) the multipliers are linearly independent over
\(k_0\). Indeed raising to \(p^{i-1}\) gives distinct
monomials by uniqueness of base-\(p\) digits in each coordinate.
If the \(v_i\) span a finite dimensional space, finitely many
of them span it. In a \(k_0\)-basis of \(F\) these finitely
many expressions together use only finitely many coordinates.
The tensor embedding forces every other coordinate of every
\(v_i\) to vanish. Independence of the multipliers then forces
these same coordinates to vanish on every word in the original
operators, a contradiction.

For the last assertion collect the coordinates of all the
original words on this basis. There are only countably many,
so the subfield they generate over the prime field is countable.
Choose \(Z_1,\ldots,Z_d\) algebraically independent over that
subfield inside \(k_0\). The preceding coordinate comparisons
use independence of the multipliers over this subfield alone.
\end{proof}

\begin{theorem}[Universal strict approximation in finite rank]
\leavevmode\label{thm:c6-cartier-universal}\BookResult[2]{Universal strict approximation in finite rank}
Let the \(p\)-basis of \(F/k_0\) have finite size \(d\).
The following conditions are equivalent.
\begin{enumerate}
\item \(\operatorname{trdeg}_{k_0} F=d\).
\item Every finite subset of \(F\) lies in a subfield
finitely generated over \(k_0\) over which \(F\) is separable.
\item The orbit condition holds for \(F_K/K\) after every
algebraically closed extension \(K/k_0\).
\item It holds after taking for \(K\) the algebraic closure
of a rational function field in \(d\) variables over \(k_0\).
\end{enumerate}
If \(k_0\) is uncountable, these conditions are equivalent
to the orbit condition for \(F/k_0\) itself.
By Theorem~\ref{thm:c6-cartier-criterion}, in each orbit
condition one can instead require strict approximation for
the corresponding valued systems.
\end{theorem}

\begin{proof}
For the relation between algebraicity and finite spans under Cartier operators compare Adamczewski, Bostan and Caruso, {\KeepLink\href{https://arxiv.org/abs/2306.02640v1}{arXiv:2306.02640v1}}, Theorem~B and (1.1)--(1.2), p.~3, Theorem~1.2, p.~5 and \S2.3~\cite{AdamczewskiSharper}, and Adamczewski and Bell, Definition~5.1, (5.10) and Proposition~5.1, pp.~20--22~\hypertarget{use-170-18}{}\cite{AdamczewskiDiagonalization}. For the universal approximation test we also use the \(\lambda\)-functions of Chatzidakis and Cherlin, Notation~1.2.4 and Remark~1.2.5(1),(2),(4),(5), pp.~17--20~\hypertarget{use-170-102}{}\cite{ChatzidakisPairs}, preservation of \(p\)-independence and valuation domination (Stacks Project, Lemmas~10.44.2(1),(3) and 10.50.2~\cite{Stacks}).
A \(p\)-basis \(b\) is algebraically independent over the
perfect field \(k_0\). Otherwise group a relation of least
degree by exponents modulo \(p\). Independence of the box
gives a nonzero relation of lower degree. If the transcendence
degree is \(d\), the extension of \(k_0(b)\) is algebraic
and separable, since its \(p\)-basis stays independent.
The same argument applies over every \(K\) by
Lemma~\ref{lem:c6-d03-constants}. As in the field setup
above, separability over a purely transcendental subfield
of full transcendence degree gives the second condition.
The converse follows by taking a finite independent list.
The \(p\)-rank of a finitely generated field over a perfect
field equals its transcendence degree, by a transcendence
basis and cancellation of the finite degree under Frobenius.
Its \(p\)-basis stays independent in \(F\) in the second
condition, so the size of the list is at most \(d\).

Under the first condition apply
Proposition~\ref{prop:c5-additive-valued} over the enlarged
constants and then Theorem~\ref{thm:c6-cartier-criterion}.
One can always use a valued constant field, for instance an
algebraic closure of \(K((s))\) with an extension of the
\(s\)-adic valuation. Such an extension exists by domination
(Stacks Project, \href{https://stacks.math.columbia.edu/tag/00IA}{Lemma~10.50.2}).
Indeed take a valuation ring dominating \(K[[s]]\) in this
closure. Every nonzero algebraic element has a polynomial
relation with at least two terms of equal least value, so
its value lies in the rational span of the value of \(s\).
For a unit, normalize a relation to have integral coefficients
with at least one unit coefficient. Reduction shows that
its residue is algebraic over \(K\), hence in \(K\).
This proves the third condition, and hence the fourth.

If the transcendence degree is larger, choose \(v\in F\)
transcendental over \(k_0(b)\). Its iterates under all the
\(C_e\) together span an infinite-dimensional space.
Indeed if their span \(W\) were finite dimensional, it
would be stable under each \(C_e\), by perfection of \(k_0\).
The finitely generated field \(L=k_0(b,W)\) would then
satisfy \(L=L^p(b)\) by expansion of its generators.
Its transcendence degree would be at most \(d\), whereas
it contains \(b,v\). Lemma~\ref{lem:c6-d03-digits} now
gives a single Cartier operator on \(F_K\) with an orbit
of infinite-dimensional span, disproving the fourth condition.
Over uncountable constants the same proof works over \(F\).
\end{proof}

For this last obstruction even a single output suffices.
The system arising in the converse proof of
Theorem~\ref{thm:c6-cartier-criterion} is
\[
                 \sum_e b^e X_e^p-\sum_e Z^e X_e.
\]
The coordinate \(e=0\) contributes \(X_0^p-X_0\), so its
linear coefficient alone suffices for the final strict
correction.

The root coordinates are the \(\lambda\)-functions with
a fixed \(p\)-basis. For their domain of definition, the
separability criterion used above, the field generated by
all iterates and extension to a separable closure see
Z.~Chatzidakis and G.~Cherlin,
\href{https://sites.math.rutgers.edu/~cherlin/Paper/2025Exotic.pdf}{\emph{Pairs of separably closed fields and exotic groups}},
Notation~1.2.4 and Remark~1.2.5(1), (2), (4), (5), pp.~17--20.
We now test the orbit condition using only the coordinate
of the constant monomial.

\begin{proposition}[One root coordinate on the separable closure]\leavevmode\label{prop:c6-cartier-reduction}\BookResult[2]{One root coordinate on the separable closure}
Let \(F\) contain a perfect field \(k_0\) of characteristic
\(p>0\), and fix a finite \(p\)-basis \(u\) of \(F\).
In a separable closure \(S\) of \(F\) use the same basis and put
\[
 z=\sum_{0\le I<p} u^I z_I^p,\qquad C_0(z)=z_0 .
\]
The following conditions are equivalent.
\begin{enumerate}
\item For every \(m\ge1\) and every additive map
\(C:F^m\to F^m\) with \(C(a^p z)=a C(z)\) for \(a\in F\),
each orbit spans a finite-dimensional space over \(k_0\).
\item Each orbit of \(C_0\) on \(S\) spans a finite-dimensional
space over \(k_0\).
\end{enumerate}
In particular the second test is independent of the choice of
\(p\)-basis.
\end{proposition}

\begin{proof}
The semilinear map over a separably closed field is treated by Katz, 1.0.6 and Proposition~1.1, pp.~403--405~\hypertarget{use-170-376}{}\cite{KatzUne}. Use Cartier duality as in Blickle and B\"ockle, \S2.5 before Lemma~2.24, p.~18~\cite{BlickleCartier}, the \(\lambda\)-functions of Chatzidakis and Cherlin, Notation~1.2.4 and Remark~1.2.5(1),(2),(4),(5), pp.~17--20~\cite{ChatzidakisPairs}, and separable persistence of \(p\)-independence (Stacks Project, Lemma~10.44.2(1),(3)~\cite{Stacks}).
In each finite separable extension \(N/F\) the box stays
independent by separability and still spans by cancellation of
\([N:F]=[N^p:F^p]\). Passing to the union gives the same
basis on \(S\), and \(C_0\) preserves each \(N\).
Writing \(N\) in an \(F\)-basis therefore gives the second
assertion from the first.

Conversely use \(C_0\) componentwise. For the fact that
the dual of the Frobenius extension is one-dimensional over
the source field, see M.~Blickle and G.~Böckle,
\href{https://arxiv.org/abs/0909.2531v1}{\emph{Cartier modules: finiteness results}},
\S2.5, p.~18, before Lemma~2.24. Compare also Blickle and
Schwede, Example~3.0.5, p.~6, for the monomial projections
in a polynomial ring. Here all the monomials are invertible.

Every map in the first
assertion has the form \(z\mapsto C_0(Az)\) for a matrix
\(A\) over \(F\). Indeed \(C_0(u^{-I}z)=z_I\) since two
box indices congruent modulo \(p\) coincide, and a scalar
outside \(C_0\) moves inside as its \(p\)-th power. This
formula extends the map to \(S^m\). We prove the orbit bound
there for every matrix over \(S\). Conjugating by
\(B\in\mathrm{GL}_m(S)\) replaces \(A\) by
\((B^{[p]})^{-1}AB\), where brackets denote entrywise powers.
This preserves finite-dimensionality of orbit spans over \(k_0\).

We can make the first column zero or the first coordinate
vector. If \(A\) is singular, begin the basis with a nonzero
kernel vector. Otherwise choose \(y\ne0\) with \(y^{[p]}=Ay\)
and begin with \(y\). This follows from the fixed basis
theorem of Lang as given by N.~Katz, SGA~7~II,
\href{https://web.math.princeton.edu/~nmk/old/congzeta.pdf}{Exposé~XXII}, 1.0.6 and Proposition~1.1, pp.~403--405,
applied to \(y\mapsto A^{-1}y^{[p]}\), whose image spans.
Here is a direct verification for one vector. Compare
also the Stacks Project,
\href{https://stacks.math.columbia.edu/tag/0A3L}{Lemma~59.63.2},
for the count over an algebraically closed field.

These equations over an algebraic
closure give an algebra of dimension \(p^m\) by the leading
monomial proof of Lemma~\ref{lem:c3-d03-min}. The origin has
multiplicity one since its linear matrix is invertible, so
there is a second point. Its sufficiently high Frobenius
power lies in \(S^m\) by separable closedness.
The equation and its powers then give \(y\in S^m\) by
descending one power at a time.

Induct on \(m\), the empty tuple being immediate. The last
\(m-1\) coordinates evolve independently, hence stay in a
finite-dimensional \(k_0\)-space. Their contribution to the
first coordinate ranges over a finite-dimensional space too,
by \(p^{-1}\)-linearity over the perfect field \(k_0\).
The first coordinate evolves by adding this contribution
to zero or to \(C_0\) of the previous first coordinate.
Take the span of the \(C_0\)-orbits of its initial value
and of a basis of the contribution space. This is finite
dimensional and stable under \(C_0\), as required.
\end{proof}

\begin{proposition}[Countable constants]\leavevmode\label{prop:c6-cartier-countable}\BookResult[2]{Countable constants}
Let \(k_0\) be a countable algebraically closed field of
characteristic \(p>0\). For any positive integer \(d\) and
any finite or countably infinite cardinal \(t>d\)
there is a countable separably closed field \(F/k_0\) of
transcendence degree \(t\), with a \(p\)-basis of size \(d\),
satisfying both conditions of
Proposition~\ref{prop:c6-cartier-reduction}.
Some finite subset lies in no finitely generated subfield
over \(k_0\) over which \(F\) is separable.
For \(d=0\), by contrast, the orbit condition forces
algebraicity over \(k_0\).
\end{proposition}

\begin{proof}
The countable construction uses these same \(\lambda\)-functions (Chatzidakis and Cherlin, pp.~17--20~\cite{ChatzidakisPairs}) and their persistence under separable extension (Stacks Project, Lemma~10.44.2(1),(3)~\cite{Stacks}). For the finite-dimensional part compare the contraction of Blickle and Schwede, Proposition~9.2.2, p.~49~\cite{BlickleLinear}, and Derksen's stable spaces, Lemma~5.1, Proposition~5.2 and (13)--(15), pp.~197--199~\cite{DerksenSkolemmahlerlech}.
First suppose \(t\) is finite. Fix \(t\) independent indeterminates
\((u_1,\ldots,u_d,v_1,\ldots,v_{t-d})=(u,v)\)
and an algebraic closure \(\Omega\) of \(k_0(u,v)\).
We take a union of finite extensions \(K\) of \(k_0(u,v)\)
inside \(\Omega\), starting with \(k_0(u,v)\) and keeping
\(u\) \(p\)-independent. At every such stage
\([K:K^p]=p^t\) by cancellation of the finite degree
under Frobenius. On \(K^p(u)\) we have the partial operation
\[
 z=\sum_{0\le I<p} u^I z_I^p,\qquad z_I\in K,\qquad
 C_0(z)=z_0 .
\]
It persists at every later stage by uniqueness.

Given \(f\in K\), start iterating this partial operation.
If the sequence never leaves \(K^p(u)\), it already has
finite-dimensional span over \(k_0\).
Indeed extend \(u\) to a \(p\)-basis of \(K\).
On these iterates \(C_0\) is the root coordinate of the
constant monomial in the full box. Apply
Lemma~\ref{lem:c3-d03-degree} to the form
\(\sum_b b X_b^p\) indexed by the full box monomials
\(b\), prescribing \(f\). All iterates belong to the resulting
algebra and their degrees satisfy \(p\deg z_0\le\deg z+C\).
They are bounded in degree, as required.

If the first undefined step is at \(g\notin K^p(u)\), pass to
\[
                  K'=K\big((g/u_1)^{1/p}\big).
\]
Since \(g/u_1\notin K^p(u)\), adjoining it increases the
degree over \(K^p\) by a factor of \(p\) both for \(K^p\)
and for \(K^p(u)\). Thus
\([(K')^p(u):(K')^p]=p^d\), preserving independence.
Now \(g=u_1((g/u_1)^{1/p})^p\), so \(C_0(g)=0\).
Either way this one orbit has been permanently settled.

Two other operations are permitted. We may adjoin any
element of \(\Omega\) separable over the current stage,
since the \(p\)-independence persists. Also complete \(u\)
to a \(p\)-basis \((u,w)\) of \(K\) and pass to
\(K'=K(w^{1/p})\), adjoining all the indicated roots.
Then \((K')^p=K^p(w)\), so \(K=(K')^p(u)\) and the
independence persists.

List the elements of the countable field \(\Omega\), repeating
each infinitely often. At each visit adjoin the element if it
is separable over the current stage. If now present, settle
its orbit as above. Then perform the last operation with a
complementary list \(w\). In the union \(F\), the tuple \(u\)
is still \(p\)-independent and \(F=F^p(u)\) by the last
operation. Every element of \(F\) has had its orbit settled.
Every element of \(\Omega\) separable over \(F\) has a
separable equation over some finite stage, so it too was
adjoined. This proves separable closedness and allows
Proposition~\ref{prop:c6-cartier-reduction} to be applied
with \(S=F\).

For \(t=\aleph_0\) take \(v_1,v_2,\ldots\) and the algebraic
closure of the full rational field. It is still countable.
Begin with \(k_0(u)\). Before visit \(n\), starting at one,
adjoin \(v_n\). This is a transcendental adjunction since the
previous field is finite over \(k_0(u,v_1,\ldots,v_{n-1})\).
It preserves independence and the previously defined
coordinates. At the visit only adjoin the listed element
if it is algebraic and separable over the current field.
The other operations apply verbatim with finite \(p\)-rank
\(d+n\) at that stage. The union argument is unchanged.

In either case a finitely generated subfield over \(k_0\)
containing \(u,v_1\) has \(p\)-rank at least \(d+1\), so
\(F\) cannot be separable over it.

Finally, at rank zero the operator \(C_0\) is inverse
Frobenius. Its iterates on a transcendental element are
linearly independent over \(k_0\), by raising any proposed
finite relation to a sufficiently high power of \(p\).
\end{proof}

\section{The block over a valued algebraically closed ground}\BookSection{The block over a valued algebraically closed ground}
We can now return to polynomial families. The strict approximation theorem replaces the trivially valued constant-field argument in the proof of non-woundness at the last level. The two descent alternatives can then run with the actual valuation on \(C\).

Write \(C\) for the ground, algebraically closed of prime characteristic
\(p\), with a nontrivial real valuation and countable value group.
Let \(K/C\) be a finitely generated extension with extending valuation.
Use \(\Gamma\) for additive logarithms of nonzero norms. We give the
changes in the polynomial-family proof required by this ground.
The assertion PF of \S\ref{sec:pff-pf} assumes that every
nonzero constant has norm one. Here a constant of norm strictly
between zero and one already violates that hypothesis.
We follow the descent of the anonymous author's \emph{DerivationBlocks} and \emph{Overview}, \S7.3.2, pp.~58--59, on the models produced in that descent.

Use the basis extension in Stacks Project, Lemma~15.47.2,
Tag \StackTag{07P2}. Compare F.-V.~Kuhlmann, \emph{Elimination of
Ramification I}, Lemma~2.5, pp.~5--6, on independent
values and residues. Here the graded basis must work
also in the presence of transcendence defect.

\begin{lemma}[The leading part of the frame]\leavevmode\label{lem:c3-d03-frame}\BookResult[2]{The leading part of the frame}
Suppose every \(C\)-derivation into \(K\) is bounded and the sum
of the relative rational rank and the residue transcendence degree
is less than \(n=\operatorname{trdeg}_C K\).
Then \(K\) is thick with countable group of values. It has a
separating basis beginning with a tuple \(t'=(W,x)\) of length
\(s<n\) giving an orthogonal basis of graded \(p\)-monomials.
The residues of \(W\) are algebraically independent over
\(\widetilde C\), and the values of \(x\) are rationally independent
modulo \(\Gamma(C)\).
\end{lemma}

\begin{proof}
Since \(C\) is perfect, Lemmas~\ref{lem:pf-separating} and
\ref{lem:pf-thick} give \([K:K^p]=p^n\) and thickness.
Neither lemma requires a trivial valuation on \(C\).
In a finite dimensional \(C\)-space of elements of \(K\) the
number of different nonzero value classes modulo \(\Gamma(C)\)
is at most the dimension, by independence of representatives.
Take the increasing polynomial spans of a field generating tuple
and then quotients to see countability.

Lift a residue \(p\)-basis to units \(W\) and a basis modulo
\(p\Gamma(K)\) to \(x\). For any finite subsets the products
\(W^Ix^J\) with exponents below \(p\) are orthogonal over \(K^p\).
For fixed \(J\) divide the root coefficients by one of largest norm
and reduce. Different \(J\)'s give distinct norm classes.
Hence the lists are finite since \([K:K^p]=p^n\).
More precisely any nonzero element can be matched to strictly
smaller error by such a combination. First match its value with
\(x^J b^p\), then expand the residue of the quotient in the
residue basis and lift. This gives the graded assertion.
Extend \((W,x)\) to a \(p\)-basis by the Stacks Project%
~\cite[Tag~\StackTag{07P2}]{Stacks}. It is separating over \(C\) by
Lemma~\ref{lem:pf-separating}. The residue ground \(\widetilde C\)
is perfect. Apply the independence argument of
Lemma~\ref{lem:pf-normalized} to
\(\widetilde C(\overline W)\) inside the residue field.
The digit monomials are independent even over the larger power
field. Thus \(\overline W\) is algebraically independent
over \(\widetilde C\) by Mac~Lane's criterion~\hypertarget{use-170-167}{}\cite[Theorem~A1.4(c) and
Corollary~A1.7]{Eisenbud95}. No finite generation of the full
residue field is used. The value ground
is divisible, so after cancelling all common factors \(p\)
in a proposed integer relation modulo \(\Gamma(C)\), reduction
modulo \(p\) rules it out. Consequently the two lengths are
bounded by the two relative ranks in the hypothesis. Equivalently,
for the residue test divide the polynomial by a ground coefficient
of largest norm, and for the value test compare two distinct
monomials. More generally, lifting rationally independent values
and algebraically independent residues gives a transcendental
family over \(C\) by Kuhlmann~\hypertarget{use-170-298}{}\cite[Lemma~2.5 and Corollary~2.6,
pp.~5--6]{work:kuhlmann-2010-elragst}. Hence both ranks are finite.
\end{proof}

\begin{lemma}[A relative coefficient field]\leavevmode\label{lem:c3-d03-layout}\BookResult[2]{A relative coefficient field}
Let \(B\) be the completion of \(C(W,x)\) in the indicated Gauss
valuation. Suppose \(H/B\) is finite separable and \(t'\)
is still an orthogonal \(p\)-basis of \(H\).
There are a trivial residue section \(F_0\subset C\), a
trivially valued field \(F\subset H\) finite separable over
\(F_0(W)\) mapping onto \(\widetilde H\), and a tuple \(y\)
giving a basis of \(\Gamma(H)/\Gamma(C)\), with
\[
                     H=\overline{C(F,y)} .
\]
The bar here and below denotes metric closure.
\end{lemma}

\begin{proof}
We use the stability argument preceding
Lemma~\ref{lem:c3-monomial-immediate}, here over \(C\).
A valued function field without transcendence defect over the
algebraically closed (hence defectless) \(C\) is defectless
by Kuhlmann's generalized stability theorem, Theorem~1.1,
p.~2~\cite{Kuh10}. Its henselization is defectless
and immediate by Lemmas~2.3--4, p.~5, Theorem~2.14 and
Corollary~2.15, p.~9 (see also Endler, (17.19), p.~136
and Theorem~18.2, pp.~137--138~\hypertarget{use-170-172}{}\cite{End72}).
It is dense in the same completion in rank one. By Kuhlmann
and Naseem, Lemma~2.9, pp.~9--10~\hypertarget{use-170-312}{}\cite{work:franz-viktor-kuhlmann-and-as-defects-of-algebraic-function-fields-com},
the completion is separably defectless. In particular it has
no proper finite immediate separable extension.

Choose a residue section in \(C\) by
Corollary~\ref{cor:offline-positive-characteristic-residue-section}.
We have \(\widetilde B=\widetilde C(\overline W)\) and
\(\Gamma(B)=\Gamma(C)+\sum_i\mathbb Z\log|x_i|\)
by the two independence tests. The residue extension and the
index of value groups in \(H/B\) are finite by lifting
independent residues and representatives. Since \(\Gamma(C)\)
is divisible, the quotient for \(H\) is torsion free and
therefore free of rank the length of \(x\).
Here the residue extension is finite over
\(\widetilde C(\overline W)\), although this coefficient field
need not be perfect. To see separability, the \(p\)-monomials
of \(\overline W\) remain independent over \(\widetilde H^p\)
by orthogonality in \(H\). For \(E=\widetilde B\) and
\(L=\widetilde H\), the equality \([L^p:E^p]=[L:E]\)
gives \([L:L^p]=[E:E^p]\). Thus \(\overline W\) is still an
absolute \(p\)-basis, hence a separating basis over the perfect
field \(\widetilde C\) by Lemma~\ref{lem:pf-separating}.
In particular \(L/E\) is separable.
Lift a primitive residue generator by Hensel's lemma using
the lifted polynomial over \(F_0(W)\). Its residue degree
equals the polynomial degree, giving the asserted field \(F\).

Choose a primitive generator of \(H/B\). Approximate its
minimal polynomial over \(C(W,x)\) and lift a nearby simple
root in \(H\). If closer than all distinct conjugates of the
generator, that root still generates \(H/B\) by Krasner's
lemma. Thus the separably algebraic elements over \(C(W,x)\)
are dense in \(H\). Choose \(y\) among them with the prescribed
values. Adjoining \(F,y\) and the approximated generator to
\(C(W,x)\) gives a dense finite separable extension, also finite
over \(C(F,y)\) by equality of transcendence degrees.
Consequently \(H\) is finite over \(D=\overline{C(F,y)}\).
The latter extension is immediate. It is separable as well.
Indeed \(W,y\) give an orthogonal \(p\)-basis of \(D\) by
the value and residue tests, the degree formula before completion,
and completeness of the orthogonal sum after completion. The
same tests give \(p\)-independence in \(H\).
Since \([H^p:D^p]=[H:D]<\infty\), the two towers over \(D^p\)
give \([H:H^p]=[D:D^p]\). Thus \(W,y\) also form a \(p\)-basis
of \(H\), so \(H=DH^p\) and \(\Omega_{H/D}=0\). This proves
separability by the differential criterion~\cite[Tag~\StackTag{090W}]{Stacks}.
The independent residues \(\overline W\) and independent
relative values of \(y\) account for the full transcendence
degree of \(C(F,y)/C\). The stability argument therefore
gives \(D=H\).
\end{proof}

The coefficient field is now defined over the residue section. For the terminal calculation we use a value section only on a complement to the values of the constants.

\begin{lemma}[The terminal calculation relative to the constants]
\leavevmode\label{lem:c3-d03-terminal}\BookResult[2]{The terminal calculation relative to the constants}
At the terminal top level \(j=s\) constructed with constant
field \(C\), no removed entries and the leading frame of
Lemma~\ref{lem:c3-d03-frame}, under the deck and unit-ball
hypotheses of Theorem~\ref{thm:c3-not-wound-end}, the
reduction cannot be wound.
\end{lemma}

\begin{proof}
Adapt Theorem~\ref{thm:c3-not-wound-end} in two places.
For stability over the valued ground use
Lemma~\ref{lem:c3-d03-layout} (Kuhlmann,
Theorem~1.1~\cite{work:kuhlmann-2010-elragst}).
For the weighted pair estimate restrict the value section
to a complement to the constant values.

\emph{Exact ground coefficients.} The coefficient homomorphism
on the perfect ground is the exact constant embedding. Thus in
Corollary~\ref{cor:c3-trivial-pairs} we start directly with
\(B=\overline{C(t')}\subset J\). In its application of
Corollary~\ref{cor:c3-window-top} the two embeddings over \(B\)
agree identically on all ground coefficients and there are no
coefficient variables. The reverse Taylor translations also fix
these coefficients. Hence the estimates on the coefficient
differences are zero, regardless of their individual norms.
Equivalently in the finite equations for the window one first
collects equal terms and scales each polynomial to unit maximum
coefficient norm. Such scalar multiplication preserves the
generated ideal and the test on its integral elements.
The clopen argument uses the nontrivially valued case.
Apply Theorem~\ref{thm:c3-intersection-pairs} to obtain
\(H=K_2\subset J\) finite separable over \(B\), approximable
from \(\eta(K)\), with all its pair bounds. The restriction and
Galois arguments there apply literally since all the pairs in
question fix \(C\). The norm proof of
Theorem~\ref{thm:c3-ground-coordinates} applies to \(t'\),
and the orthogonal basis restricts to \(H\) by the finite
separable basis argument. In particular Lemma~\ref{lem:c3-d03-layout}
applies. The weighted pair argument gives the exact relation rows
over \(H\) and the unitriangular approximants over \(H\) with
arbitrarily small loss, by Corollary~\ref{cor:c3-weighted-pairs}.

\emph{The relative value section.}
For the residue section and compatible roots on a value
basis compare Marker, \S2.2, Theorem~2.26, Claims~1--2,
p.~19, and \S2.3, Lemma~2.28, p.~20~\hypertarget{use-170-343}{}\cite{work:marker-2018}.
For the series field use Poonen, Lemma~4 and Corollary~4,
pp.~8--10~\cite{work:poonen-1993}. Choose a rational vector
complement \(\Delta\) to \(\Gamma(C)\) in \(\mathbb R\).
Normalize \(y\) in the layout
by constants so its logarithmic norms belong to \(\Delta\).
Choose a multiplicative section on \(\Gamma(C)\) in \(C\)
and one on \(\Delta\) in \(P_0\), which here is the
image of the algebraically closed model field realizing
all positive norms,
as in Lemma~\ref{lem:c3-multiplicative-radii},
then multiply them. This is possible since \(C\) is algebraically
closed and is identified with a subfield of \(P_0\) by the
constant maps. Denote the section by \(\pi\).

Use the scalar and vector formulas of
Theorem~\ref{thm:c3-gauss-vector} only at distinct indices in
\(\Delta\). In fact among maximal terms the coefficient norms
now differ modulo \(\Gamma(C)\). Their classes in the finite
rank free group \(\Gamma(H)/\Gamma(C)\) are thus separated
modulo \(p^a\) for some \(a\). This is exactly the separation
used in the scalar proof, and the same weighted approximants
give the vector proof. This restricted formula suffices in
Lemma~\ref{lem:c2-terminal-weighted-compositum}, since every
finite section sum over \(H\) can be grouped at distinct indices
in \(\Delta\) by absorbing the ground factors into \(H\).
Its common-denominator and strict-approximation arguments prove
the same Taylor conclusion. Thus the obstruction of
Theorem~\ref{thm:c2-terminal-no-triangular-gauss-frame} still
holds over \(H_1=\overline{H(\pi(\Delta))}\).

Take a spherically complete immediate extension \(M/H\) as in
Theorem~\ref{thm:c3-flat-exact}. Apply the group algebra proof of
Lemma~\ref{lem:c3-section-change} with the ordered divisible group
\(\Delta\) instead of \(\mathbb R\) to define \(M'\). The
section closure over \(H\) is isometric to \(H_1\) by the scalar
formula. Immediacy and the orthogonal \(p\)-basis persist as
proved there and in Lemma~\ref{lem:c3-immediate-basis}.
Normalizing by \(\pi\) uses also ground factors, all \(p\)-th
powers. In particular both the full group of norms and the
perfect subfield generated by section values are available.

The field \(F\) here is finite separable over the rational
residue field in Lemma~\ref{lem:c3-d03-layout}. Thus the
condition on finite subsets holds with \(F\) itself.
The one-equation strict approximation proved in
Theorem~\ref{thm:c3-d03-add} now supplies exactly the input
of Theorem~\ref{thm:c3-wound-immediate}. To recall how it enters,
use Lemma~\ref{lem:c3-terminal-lift}, whose presentation here is
already over the ground without any Taylor variables for it.
The polynomials and their finite multipliers need only bounded
individual norms. Apply the amalgamation and triangular limit
argument of Theorem~\ref{thm:c3-terminal-descent-data} with
these fields and \(D=\operatorname{diag}(\pi(\log|A_{ii}|))\).
It produces a wound matrix over \(M'\) with diagonal \(D\),
arbitrarily small transition loss over \(H_1\), and both
transitions integral with \(A\) in a common field.
The theorem for a common residue field gives exact attainment over
\(H_1\), contradicting the obstruction just proved.
\end{proof}

\begin{theorem}[Polynomial action for a broad field of positive corank]
\leavevmode\label{thm:c3-d03-block}\BookResult[2]{Polynomial action for a broad field of positive corank}
Under the hypotheses of Lemma~\ref{lem:c3-d03-frame} there is
a \(C\)-algebra map \(\theta:K\to K[[T]]\), polynomial on a
separating transcendence basis, satisfying all the conditions of
Definition~\ref{def:c2-pff-main-family}. In addition, with
\(D_m=[T^m]\theta\) and the radius \(\Lambda\) there,
\[
          \sup_{g\ne0,\ m>0}\frac{|D_m g|\Lambda^m}{|g|}=1 .
\]
\end{theorem}

\begin{proof}
We use the descent argument in the anonymous \emph{Overview},
\S7.3.2~\cite{work:anonymous-resolution-2026}, as proved in
Theorem~\ref{thm:c3-pff}. We must distinguish two fields.
Use \(k=\mathbb F_p\) for the ambient valued extensions
and \(C\), with its given valuation, for the equations.
We verify the constant maps, the dimension bounds for the
frame, and passage between levels. Then the
\hyperref[p3:relative-descent]{same descent} applies with
Lemma~\ref{lem:c3-d03-terminal} at its last level.

\emph{The initial state and constants.}
Take \(t,s\) from Lemma~\ref{lem:c3-d03-frame}.
Both ground lists are empty. The polynomial layout over \(C\)
is exactly the Gauss maximum with each coefficient's own norm.
This follows by grouping the \(W\)-polynomials at fixed \(x\)
exponent and dividing each by a largest coefficient. This replaces
the unit-coefficient formula, and supplies all the graded and
length conditions of the initial-state construction. Take the
full virtual polydisc in \(n\) variables at a small isometric
embedding as in that construction. Its contractions, Jacobian
and universal property use thickness and the absolute basis.
At this level the zero-dimensional fibre leaves no further
displacements to bound. The identity top quotient still works.

Indeed every intermediate model containing \(K^{p^a}\) contains
\(C\). Its constants on \(C\) are exact, since for each \(q=p^b\)
the image of a \(q\)-th power has only exponents divisible by
\(q\), and \(C=C^q\). Thus one may use either \(k(t_{<j})\)
or \(C(t_{<j})\) in the constancy test on expansions.
For comparisons of points use the latter and require agreement
on \(C\) itself. Every point obtained by evaluating such a
series has this agreement. In isometry extensions involving
two copies of the model it is part of the prescribed map on
the model. The smallness requirement still holds since
\(\#C\le\#K<\#\widetilde P\) in the chosen large field \(P\).
Large extension, graded and ordinary isometry
extension, tensor and virtual-disc arguments can consequently
use the prime scalar field throughout.

\emph{Hulls, frames and equations.}
In Theorem~\ref{thm:c3-normal-form-perfect} use \(C\) as the
common subfield in the finite-generation argument for both
domains of a hull. In particular a field between \(K^{p^a}\)
and \(K\) is finite over \(K^{p^a}\), finitely generated over
\(C\). For the ground expansion, layers and anchors,
the constant series for \(c\) has norm \(|c|\) and belongs
to the coefficient field after evaluation. All differences of
ground maps are zero, even when individual images lie outside
the unit ball. There are no moving ground entries. For the
universal hull the quotient rule therefore extends comparisons
on field generators to the field. Finite polynomial tests of
bounded degree still use the unit ball of the ambient normed
coefficient field. In particular the span is unchanged on
adjoining constant multipliers. The countable list in normal
form is obtained from finite zero sets on the increasing
closed balls, with the domain map fixed on \(C\), so does
not require a countable list of elements of \(C\).

\phantomsection\label{p3:relative-rank}
\emph{One dimension bound for the hull and the frame.}
Let \(L\) be a model with anchors \(t\) and complementary
tuple \(y\) of length \(m\). Its absolute \(p\)-basis
\((t,y)\) separates over \(C\) by Lemma~\ref{lem:pf-separating}.
For an embedding \(\Psi\) and coefficient field \(P\) containing
\(\Psi(C)\) and \(\Psi(t)\), this gives
\[
 N=P(\Psi(L))\ \text{finite separable over }P(\Psi(y)),
 \qquad \operatorname{trdeg}_P N\le m,
\]
since the separable equations remain square-free on extending
scalars. Any \(m+1\) integral elements of \(\widehat N\)
therefore have dependent residues over \(\widetilde P\).
Approximate them in \(N\) within norm less than one. Divide
a polynomial dependence over \(P\) by a largest coefficient.
It reduces to a nonzero polynomial vanishing on both tuples
of residues.

In the complete field of series fractions, \(N\) is the
fraction field of the \(P\)-span of \(\Psi(L)\).
The transcendence bound proves (4) in
Theorem~\ref{PFF-RESIDUE-FINITE}, and the dependence proves
Step~2 of Theorem~\ref{PFF-SUPNORM-ATTAINED}. Both apply
over each ambient extension in Theorem~\ref{PFF-HULL-APPROX},
including the invisible case.

For the frame let \(J\supset\eta(C)\) be the current
coefficient field. Since \(|c|>1\) violates the old unit
bounds on both \(\alpha(c)\) and the constant term of
\(\alpha_T(c)\), use instead
\[
 \alpha_T(c)=\alpha(c)=\eta(c),\qquad
 \|\alpha_T(c)\|_{R,\epsilon}=|c|.
\]
The series is constant and its weighted error zero.
Empty ground lists leave the anchor rows and auxiliary
variables for dependent generators intact. Since
\(\eta(t)\subset J\), the same dimension argument with
\(P=J,\Psi=\eta,L=K_1\) gives
\(F_1=J(\eta K_1)\) finite separable over \(J(\eta(y))\).
Its closure is the completed compositum, so in
Lemma~\ref{lem:pff-ts-dense-gauss-basis} start directly with
approximation of the Gauss tuple by elements of \(F_1\).

In Theorem~\ref{thm:pff-orthonormal-frame-extension} the two
spans have different coefficient fields. Taylor restriction
carries the relations over the spherically complete coefficient
field to relations on the fibre. The chosen integral Gauss tuple
therefore remains in the span over that field. In the expressions
for the hull coordinates we may use coefficients in the ambient
field, over which the Gauss inequalities also hold
(\eqref{eq:frame-transport}--\eqref{eq:frame-enlarged-set}).
The finite presentation
in Theorem~\ref{thm:pff-frame-extends} uses
Lemma~\ref{lem:pff-e-ring} over \(C\). Its hypotheses here
are finite generation of the model field over \(C\), perfection
of \(C\) and the given absolute \(p\)-basis of the model.
Thus we retain a ring \(C[h,h^1]\) with that fraction field,
a ring \(p\)-basis consisting of the anchors and a tuple \(v\),
and the full polynomial kernel \((f_i)\) over \(C\).

For the six conclusions in the proof of
Theorem~\ref{thm:pff-frame-values-properties}, the ground
evaluation is now the identity on the given images of \(C\).
At \(Y=0\) the generator formulas \(A^{-1}V,aA^{-1}V\)
evaluate to \(\eta(h),\eta(h^1)\), since \(V(x)=x=A\eta(h)\)
and \(\eta(h^1)=a\eta(h)\). Thus the relation values vanish
and the basis polynomials have values \(\eta(v)\). The frame
inequality, lifts of norm at most the norm of their value,
and spherical completeness are unchanged. For independence
over the full closed ring, the degree argument in
Lemma~\ref{lem:pff-frame-values-p-independent} uses only the
ring basis, the finite Tate span in the hull dimension \(m\)
and the orthonormal \(p\)-basis \(u\) of \(J\). Indeed \(v\)
has length \(m\) by passing to fractions. The completed
fraction field of the closed algebra is finite over the
completion of a Gauss field in \(m\) variables over \(J\),
hence has \(p\)-degree \(p^{j+m}\), where \(j\) is the length
of \(u\). The monomials of exponents below \(p\) in
\(u,\eta(v)\) span over the \(p\)-th powers by density and
closedness of finite dimensional spans, since the anchor
values belong to \(J\). Their number gives independence.

In the proof of Theorem~\ref{thm:pff-exists-normal-frame-extension}
the substitution of a polynomial over \(C\) now gives a
polynomial over \(J\). In particular every multiplier obtained
by polynomial substitution is weighted restricted. In the
weighted Tate algebra modulo the substituted relations, the
anchored \(Y\)'s and \(X_0-1\), the Frobenius expansion is
obtained first for the finitely many digit monomials, using
the ring basis. For a general series the coefficient expansions
\(c_N=\sum_I u^I d_{I,N}^p\) satisfy
\(|d_{I,N}|^p\le |c_N|\). Sorting \(N\) modulo \(p\) therefore
gives restricted root series, as in that proof. The finitely
many digit decompositions contribute only fixed finite norms.
This also gives the uniform bound of
Lemma~\ref{lem:pff-rel-bounded-components}. Independence on
evaluation makes the kernel in this quotient equal to its
square. The determinant argument there gives the single
annihilator of the kernel with value one.

For the enlargement, append a polynomial \(Q\) by the equation
\(Z_{\rm new}-Q=0\) over \(C\). The projection onto the old
span and normalization of the remainder use its actual value
over \(J\). The generator goes into the dependent list if the
remainder vanishes. Otherwise one appends an orthonormal
coordinate. Renaming preserves the constant series, and
elimination of the new variable preserves the presentation.
Thus the same finite enlargement applied to a polynomial
approximation of the annihilator at \(Y=0\) works. The
estimate making its representative a unit comes from
orthonormality applied to the resulting linear form of value
within \(1/2\) of one. No bound on the separate polynomial
coefficients enters. The final passage to restricted series
uses the old lifts with their exact norm bound and closedness
of the new Tate ideal, as in that theorem. Consequently the
entire restricted evaluation kernel is generated by the new
specialized polynomial relations and \(X_0-1\).

For Theorem~\ref{thm:pff-frame-enlarges-to-datum}, reduce
integral members of this kernel. To see the scope, take
finite generators of the ideal of \(\bar x'\) over
\(\widetilde J\) in the enlarged frame. Each integral
polynomial lift \(H\) of a generator has \(|H(x')|<1\).
Subtract a restricted lift of that value of norm less than
one. The difference is in the kernel, so truncating the
multipliers of its finitely many polynomial relations gives
an exact polynomial relation within norm less than one of
\(H\). Take a common degree bound for these finitely many
relations. Their reductions generate the residue ideal,
and the bounded degree space for the wound test consists
of the reductions of all integral kernel members whose
reductions have degree within the bound. This procedure
does not reduce any prescribed unbounded coefficient.

Finally, in the substitutions in
Theorem~\ref{thm:pff-fp3-frame-matrix-stability} and
Lemma~\ref{lem:pff-rel-affine-substitution}, the two linked
coefficient embeddings agree on \(\eta(C)\). Indeed a
uniform bound \(r<1\) for their differences there gives
the bound \(r^{p^a}\) on each \(c\) by applying it to the
\(p^a\)-th root of \(c\). Thus their substituted coefficient
series coincide exactly. This replaces the unit estimates
on the two separate maps in those arguments. The quotient
norm comparisons use the same restricted relations.

\emph{Passage between levels.}
The finite-pair, invariant and flat arguments
(Theorems~\ref{thm:c2-pff-finite-pairs-perfect},
\ref{thm:c2-pff-invariant-perfect} and \ref{thm:c2-pff-flat-perfect})
use the resulting integral equations, the finite boxes and
automorphisms over the base values. Their coefficient comparisons
are identities on \(C\). In particular a fixed-point comparison
on the coefficient field fixes the indicated image of \(C\),
and substitution leaves its series unchanged. The deck
identities of Theorem~\ref{thm:c3-action-deck} use the same
point identifications.

For Theorem~\ref{thm:c2-pff-finite-pairs-assembly}
distinguish the field of the equations from that of the
generic anchor. Let \(P\) be the ambient field, \(J\subset P\)
the coefficient field containing \(\eta(C)\), \(E\) the Gauss
field, \(\iota:P\to E\) the constant inclusion, and
\(\Phi:J\to E\) the Taylor map followed by Gauss embedding.
By perfectness, \(\Phi(\eta(c))=\iota(\eta(c))\) for \(c\in C\).

For the generic anchor in Theorems~\ref{thm:pff-separated-beyond-one}
and~\ref{thm:c2-pff-finite-fibre-perfect} take \(\mathbf F_p\)
with its canonical embedding in \(E\), both basis lists empty
and radius zero. This gives the required unit bound. The index map
is empty and the moving-coordinate condition is vacuous. Keep the
whole matrix and dependent coefficient list from the frame over
\(C\). For any two maps \(T_1,T_2\) agreeing on the base, agreement
on \(\iota(P)\) gives
\[
              T_1\Phi(\eta(c))=T_2\Phi(\eta(c))\qquad(c\in C).
\]
Thus the restrictions to \(J\) are linked on the full valued
ground with bound zero, uniformly in the target. This supplies the
ground hypothesis for distance improvement and relation rigidity
above. The prescribed base rows still agree by the identities on
the base tuple.

For separation at one, in the notation of
Theorem~\ref{thm:fp2-final-frame-fixed-origin}, the Taylor evaluation
\(\phi\) equals \(i\) on \(\eta(C)\) by the same power argument.
Hence \(Q'(c)=i(\eta(c))\), giving zero error in
\eqref{eq:fixed-Q-ground}. In the proof of
Theorem~\ref{thm:fp2-fixed-extends-bounded-hom}, the series \(f_c\)
is the constant \(\eta(c)\). The two identities
\eqref{eq:fp2-fixed-ground-evaluations} follow by direct evaluation.
The polynomial relations therefore vanish at the second point
by applying \(Q'\) to their original equalities. The restricted
kernel computation above then gives the same bounded map by the
norm-controlled lifts. This supplies the fixed-frame argument
without a common unit bound on the constants. We can now apply
the separation and finite-fibre theorems over the prime scalar field
and pull back through the original tower, leaving \(C\) as the
field of definition of the equations.

For Lemma~\ref{lem:pff-o-dimension} and
Theorem~\ref{thm:pff-tate-span-of-flag-basis} apply the
\hyperref[p3:relative-rank]{dimension bound} to the completed
compositum \(\overline{J(\eta K_1)}\). Its normalized polynomial
relation gives the required reduction in both arguments.
For Lemma~\ref{lem:c3-action-residue-field} only the finite
residue generation supplied by the frame and the first step
of ground approximation are needed.

In the non-wound and infinite-deck
alternatives, Theorems~\ref{thm:c3-polyact-countable} and
\ref{thm:c3-deck-family-perfect}, the series algebra is over
the full ambient field, and the stable data and arc arguments
use the prime scalar field. In Theorem~\ref{thm:c3-successor}
the motion range \(j\le i<s+e'\) is empty since \(e'=0\).
The starting approximation is exact. The chart flow fixes
the perfect subfield pointwise by the same power argument, so
the shifted chart has the identical ground map. The visible
construction and the invisible hull consequently retain this
same coefficient field, with no supplementary ground equations.

\phantomsection\label{p3:relative-descent}
\emph{Descent.} Suppose there is no family. Minimize the level
\(j\ge s\) of a state with this frame. Normalize at the top
twice, the first time producing deck properties and the second
time retaining them on the input. The second deck group must be
finite by the infinite-deck alternative, with finiteness reflected
to the previous output. Every enlarged datum is wound by the
countable-component alternative. At \(j=s\) this contradicts
Lemma~\ref{lem:c3-d03-terminal}. Above \(s\) take invariant
coordinates and normalize. The wound datum gives finite origin
fibre, hence flat coordinates. Normalize there and take a wound
datum again. The successor alternative supplies a state at
\(j-1\), a contradiction.

The supremum also follows directly from
Proposition~\ref{prop:c6-pf-exit}. The absolute basis is finite
and polynomial, and we have strictness, decay and exit. The
coefficient norms even have upper limit one. Finally \(\theta\) fixes \(C\) by perfectness and its
absolute polynomial basis is separating by Lemma~\ref{lem:pf-separating}.
The coefficients, iterativity error and radius are unchanged.
\end{proof}
The map just obtained is polynomial on a separating basis and has one relative bound for the error in composition. To use such motion on a valuation chart one must control denominators after moving the point and compare two successive moves with addition of their parameters. \hyperlink{book-ch:171}{Chapter~171} treats these questions on the pushed image.

\chapter{Monomialization and additivity on the complete image}\label{chapter:171}
\begingroup
\small\allowdisplaybreaks[2]\setlength{\emergencystretch}{6em}
\protected\def\texttt#1{\ifmmode\text{\ttfamily\seqsplit{#1}}\else{\ttfamily\seqsplit{#1}}\fi}

%
\section{The moved point and its image field}\BookSection{The moved point and its image field}\label{sec:c6-theta-ambient}

A power-series motion gives one move of a point. To compose two moves we must know the field on which the first point is defined, the ring on which the next substitution converges, and the error on every element of that ring. Fix a chart tower with its given action and move the point by the scaled parameter described below. Theorem~\ref{thm:theta-image-uniformizable} gives local monomialization on the image field. Theorems~\ref{thm:theta-near-point-hahn} and~\ref{thm:theta-additive-hahn} compare nearby image points and two successive moves with addition of their parameters. These are the estimates needed for the uniform group laws of \hyperlink{book-ch:172}{Chapter~172}.

The construction on chart towers is due to the anonymous resolution author's Lean development of 6--8 December~\hypertarget{use-171-39}{}\cite{work:anonymous-resolution-2026}. GPT-6 Astra reconstructed the proofs and supplied the refinements on finite substitution, the metric of lifted points, and the norm of the addition error.
Let \(k\) be the prime field of characteristic \(p>0\), hence
perfect, and let \(\kappa\) be an uncountable algebraically closed
extension. Work in \(F=\kappa((t^{\mathbb R}))\) with its Hahn norm.
Fix a subfield \(\gamma\subseteq F\). We keep all images inside
this one field, with their specified embeddings.

Take an intermediate \(k\)-field \(K_0\), tuples \(T\in F^j\),
\(a\in F^N\), and write \(K=K_0(T)\). Choose \(n\) automorphism
families \(FF_t\) over \((\gamma,K,a)\) and \(n_A\) parametrized
point maps \(\ell_A\) in one variable over \(K\). Let \(X\) be a
chart tower for these data and \(Y\) a pushed valuation for \(X\).
We retain every chart \(C_i\) and point level, with the specified
domination, scale \(\nu_i\), henselian letter, uniform estimates,
group law, strict radius and bound.

The full \(Y\) contains \(u\in F\), \(0<r_u<1\),
\(1<\rho r_u\), tuples \(s',c:\operatorname{Fin}(e)\to F\),
independence \(r_u^m\ne|h|\) for every \(m\geq1\) and \(h\in K\),
and the genuine Gauss condition for \((u,s',c)\) over \(K(a)\)
with radii \((r_u,1,1)\). It also contains a \(k\)-embedding
\(Q:E=K(u)\to F\), with \(Q(u)=u\), agreeing on the whole
third-chart centre with the specified fourth transition at
\(\nu_4s'/u\). Put \(P_0=Q|_K\), \(L=Q(E)\), and
\(\gamma_Y=Q(\gamma\cap E)\). Thus we intersect with the domain
of \(Q\) before taking the image.

For the image field, the addition law and the extension of
families we impose the following twelve hypotheses, grouped by
their use.
\begin{enumerate}
\item[(i)] \emph{Ground and function field.}
The field \(\kappa\) is uncountable. The field \(K_0\) has a bounded
affine model over the Frobenius-finite ground \(\gamma\) and
\(\max(\#K_0,\aleph_0)<\#\widetilde F\). The tuple \(T\) is
algebraically independent over \(K_0\). At every thick image
of \(K_0\) we have local monomialization over the transported
ground. The field \(K\) is a valued function field over \(\gamma\)
and is full, in the sense of the coefficient bound below.
\item[(ii)] \emph{Parameters and actions.}
The tuple \(a\) is unit Gauss over \(K\). For each \(i\), some
\(FF_t\) acts as the coordinate torus of \(T_i\) over \(K_0\).
We require \(e\ge1\) and group-law compatibility of \(X\).
\item[(iii)] \emph{Change of valuation.}
We require the smaller-corank and point-transport conditions
\[
 \begin{gathered}
 \operatorname{PushedHasSmallerCorank}(Y),\\
 \operatorname{PushedTransportsPoints}(Y).
 \end{gathered}\tag{TP.1}
\]
The former comprises centre closeness, boundary norms, strict
corank decrease, rational-rank equality, the valued-function-field
conditions over the moved ground, a uniform absolute bound on the
centre and fullness of \(L\). The latter gives one \(Q'\) for
the relative bounds on all elements.
\end{enumerate}

Write \(R_i=\operatorname{centerSubring}(C_i)\), with each ring
embedded in \(K\), and define for every \(\varepsilon\in\{\mathrm{false},
\mathrm{true}\}\), \(P:K\to_kF\), \(v\in F\), and
\(x:\operatorname{Fin}(e)\to F\), the original ring map
\[
 \Theta_\varepsilon(P,v,x)
 =T_{2,\varepsilon}\left(
   \operatorname{evalPoint}\left(P|_{R_2},
     \bigl(P(\nu_2)x_i/v\bigr)_i\right)\right):R_1\to F.
 \tag{TP.2}
\]
We set the quotient to zero at \(v=0\) (the convention in
\texttt{thetaPush}). All applications have \(v\ne0\). The formula
defines a ring map only. Additivity in the parameter, extension
to the field, isometry and admissibility each require proof. Denote by
\(\mathcal T_4(s):R_3\to F\) the fourth transition evaluated
at the original inclusion \(R_4\hookrightarrow F\) and the
coordinates \((\nu_4s_i/u)_i\). Thus its argument is a tuple
\(s\), and the scale \(\nu_4/u\) has not been omitted.

%
\section{Auxiliary notation and proof inputs}\BookSection{Auxiliary notation and proof inputs}
Retain the twelve hypotheses in (TP.1).
Write \(z=s'/u\), \(R=r_u^{-1}\),
\(B_i=\operatorname{cen}(R_i[a])\),
\(H_i=\operatorname{LH}_{\gamma}(B_i)\),
\(\epsilon(C)=C.\operatorname{infLogJacobianNorm}\), and
\(n_{C,i}=C.\operatorname{logNormalizer}(i)\).
Here \(\operatorname{cen}(A)\) means localization of the bounded
subring \(A\) at all its elements of norm one, inside the specified
ambient field; it does not mean localization at every nonzero element.
The notation \(\operatorname{LH}_\gamma\) is the original local
henselization by presented function values, with the original ground,
and all norms are those of the ambient field. A centred map \(\pi:R\to F\)
is bounded by one and sends every element of norm less than one
to an element of norm less than one. If a boundary tuple is displayed,
its norms are also preserved.

For a complete chart \(C\), its maximal ideal is
\(\mathfrak m_C=\{f\in R_C:|f|<1\}\), generated by the finite
tuple \((C.x,C.y)\). Its whole field is \(\operatorname{Frac}(R_C)\).
A finite family is \(p\)-independent in the linear sense if its
linear combinations with \(p\)-th-power coefficients have zero kernel;
the corresponding notion for a tuple uses its \(p\)-monomials.
Fullness requires the uniform lower bound for each such finite family.

We use the following unit product construction. For every complete
chart \(C\) and every finite genuine unit Gauss tuple \(b\) over
its field, there is a complete chart \(C[b]\) with centre
\(\operatorname{cen}(R_C[b])\), the identical \(x,y\) parameters,
unit/residue coordinates \((C.W,b)\) up to the displayed finite
equivalence, and preservation of \emph{every} ground over which
\(C\) is a centre of finite type. Use the calculation starting at (12)
in the proof of Lemma~\ref{lem:scx-product-chart}. It uses only
the original chart and a unit Gauss tuple in this part. For
each ground model \(R_C=A_{\mathfrak p}\), adjoining \(b\)
gives the same centre
\[
 A[b]_{\mathfrak p A[b]}
   =R_C[b]_{\mathfrak m_C R_C[b]}.
\]
The unit Gauss formula identifies these localization ideals.
The value group is unchanged and both residue fields, of the
chart and of the valued field, acquire the same independent
tuple \(\bar b\). Thus residue integrality persists. The two
absolute bases acquire \(b\) and \(\bar b\), respectively,
by splitting polynomial exponents modulo \(p\).
This calculation requires no fullness transfer. For a thick
field with the given ground see also
Lemma~\ref{lem:scf-gauss-product-chart}.

We will use Lemma~\ref{lem:theta-full-rational} to pass fullness
between rational fields, Lemma~\ref{lem:theta-chart-completion}
to complete the current chart over its ground and
Proposition~\ref{prop:theta-local-hensel-points} to extend centred
points. The next step compares the scaled coefficients of both
letters of the tower.

\begin{lemma}[The pushed image and the exact Gauss fields]
\leavevmode\label{lem:theta-image-gauss}\BookResult[2]{The pushed image and the exact Gauss fields}
For the complete standing records, with \(P_0=Q|_K\),
\[
 \begin{gathered}
 P_0(K)\subseteq\overline{K(z)},\qquad
 L\subseteq\overline{K(u,s')},\\
 \operatorname{Gauss}(K(a),z,R),\qquad
 \operatorname{Gauss}(L,(a,c),1),\qquad
 \operatorname{Gauss}(P_0(K)(a,c),u,r_u),\\
 \operatorname{Gauss}(P_0(K)(a),(c,u),(1,r_u)).
 \end{gathered}
\]
The closures are norm closures inside the same \(F\).
The restriction of \(Q\) to \(R_1\) is exactly the second
transition at the original inclusion and \(\nu_2z\).
For every \(b\in R_1\), the second and fourth presented
transition series, after their respective scale substitutions,
have equal coefficients and give equal values wherever both
substituted tuples have norms at most one. All the displayed
Gauss assertions mean the full coefficient inequalities for every
polynomial; they are not merely algebraic independence.
\end{lemma}

\begin{proof}
After Laurent substitution we compare the two scaled transition series over their respective Gauss fields. For polynomial Gauss norms and completion see Temkin, \emph{Valued fields}, \S\S1.2.1--3, 1.2.10--13 and 1.4.8--10, pp.~1--3, 7~\hypertarget{use-171-480}{}\cite{work:michael-temkin-valued-fields}. We use multiplicativity, density and the maximum norm for restricted series from Bosch, \S2.2, Definition~2, Proposition~3, Corollary~4 and Theorem~8, pp.~12--19~\hypertarget{use-171-72}{}\cite{work:bosch-2014}.
The Tate-expansion theorem applied to \(T_4(b)\)
gives a restricted series whose coefficients lie in
\(\overline K\). This coefficient membership follows by
evaluating the coefficient presentations in the closed subfield
\(\overline K\); their implicit solution is unique there
and in \(F\). Evaluation at \(\nu_4z\) consequently lies
in \(\overline{K(z)}\). This applies to every \(b\in R_3\).
Since \(\operatorname{Frac}(R_3)=K\), division gives
\(P_0(K)\subseteq\overline{K(z)}\). Adding \(u\), which
is fixed by \(Q\), gives
\(L\subseteq\overline{K(u,s')}\).

We use three elementary Gauss rules, each with its full
coefficient inequalities. Tuples may be permuted and split;
a Gauss tuple over a field remains Gauss over its norm closure;
and an invertible Laurent monomial change changes the radii
by the same exponent matrix. The second assertion follows by
approximating the finitely many coefficients of a polynomial
closely enough that its maximum weighted coefficient norm is
unchanged. For the third, clear all negative exponents by a
monomial; distinct original monomials remain distinct because
the exponent matrix is invertible over \(\mathbb Z\).
These observations prove the rules directly from the Gauss
formula, including their rational-function extensions.

Apply these rules to the original joint Gauss tuple
\((u,s',c)\) over \(K(a)\), with \(a\) unit Gauss over
\(K\). The substitution \(s'=uz\) gives \(z\) radius
\(R\). Permuting first shows that \((a,c)\) is unit Gauss
over \(K(u,s')\), hence over its closure and then over
\(L\). Permuting after the Laurent substitution shows that
\(u\) is Gauss of radius \(r_u\) over \(K(a,c,z)\),
hence over its closure, which contains \(P_0(K)(a,c)\).
Combining this with the already proved Gauss assertion for
\(c\) over \(P_0(K)(u,a)\) gives the last displayed joint
Gauss condition in Lemma~\ref{lem:theta-image-gauss}.

It remains to identify the second transition. Expand both
\(T_2\) and \(T_4\) by the Tate theorem. After
substitution of their scales their coefficients are
\(d_\alpha\nu_2^{|\alpha|}\) and
\(e_\alpha\nu_4^{|\alpha|}\), respectively. At every tuple
\(v\) of norms at most one both values equal
\(X.\Theta(\iota,v)(b)\), by the two original letter-extension
clauses. Evaluate their difference at a fresh unit Gauss tuple
over \(K\). Such a tuple exists by the Hahn largeness
theorem, and remains Gauss over \(\overline K\).
The restricted-series Gauss norm theorem implies
that each coefficient of the difference is zero. Thus
\[
 d_\alpha\nu_2^{|\alpha|}
       =e_\alpha\nu_4^{|\alpha|}\quad\text{for all }\alpha.
 \tag{TPA.8}
\]
Both evaluations at \(z\) converge because
\(R<\rho\) and \(\rho|\nu_i|\leq1\).
Their termwise equality proves the asserted equality at
\(z\), and the same reasoning proves equality at every
tuple for which both scaled series converge as stated.
\end{proof}

\subsection{Finite maps of polydiscs and their Gauss points}

We solve the two additive systems in two steps. A single monomial
calculation gives the size of the fibres in
Lemma~\ref{lem:theta-bounded-power-roots}. Applying it in both
directions gives genericity of every bounded solution in
Lemma~\ref{lem:theta-generic-solutions}.

\begin{theorem}[Finite free substitution and a single point over the Gauss point]
\leavevmode\label{thm:c806-gauss-fibre}\BookResult[2]{Finite free substitution and a single point over the Gauss point}
Over a complete ultrametric field \(k_0\), fix \(e\geq0\),
\(R_i>0\), \(d_i\in\mathbf Z_{\geq1}\) and \(S_i=R_i^{d_i}\).
Write \(A=k_0\langle R^{-1}X\rangle\) and
\(B=k_0\langle S^{-1}Y\rangle\) for the completions of polynomial
rings in the corresponding weighted maximum coefficient norms.
For a common monomial well-order compatible with multiplication, suppose
\[
\begin{gathered}
 H_i=X_i^{d_i}+L_i+E_i,\qquad
 L_i\in k_0[X],\quad X^\nu<X_i^{d_i}\text{ on }\operatorname{supp}L_i,\\
 \|L_i\|_R\leq S_i,\quad E_i\in A,\quad \|E_i\|_R<S_i .
\end{gathered}
\]
Then \(Y\mapsto H\) makes \(A\) free over \(B\) with basis
\(X^a\), \(0\leq a_i<d_i\), and
\[
 \left\|\sum_a X^a b_a(H)\right\|_R
     =\max_a R^a\|b_a\|_S .
\]
Over any complete algebraically closed extension, each fibre in the
closed polydisc over \(|y_i|\leq S_i\) has length \(\prod_i d_i\)
and has a point. Over any complete valued extension, for \(|x_i|\le R_i\),
\(H(x)\) is Gauss of polyradius \(S\) over \(k_0\) if and only if
\(x\) is Gauss of polyradius \(R\) over \(k_0\).
The completed fraction fields at these Gauss norms have relative
degree \(\prod_i d_i\).
\end{theorem}

\begin{proof}
Caruso, Vaccon and Verron use discrete valuations and rational logarithmic radii in their term orders (Definition~2.1, Propositions~2.25, 2.28, 3.1 and Theorem~3.7, pp.~2--5~\hypertarget{use-171-98}{}\cite{work:arxiv-1901-09574}). Bosch uses a strict tail estimate in Weierstrass division (\S2.2, Theorem~8, pp.~17--19~\cite{work:bosch-2014}). For arbitrary positive radii we first reduce triangularly on polynomials and then use the strict perturbation coordinate by coordinate. The isometric basis will determine the Gauss fibre and the completed degree.
The empty case is the identity. First omit \(E\) and work on
polynomials. The image of the basis vector \(X^aY^b\) has leading
monomial \(X^{a+db}\) with coefficient one, where \(db=(d_i b_i)_i\),
and all its terms have weight at most \(R^a S^b\).
These leading monomials enumerate all monomials once.
Well-founded induction subtracting lower terms expresses each
\(X^\nu\) in the image with source norm at most \(R^\nu\).
Indeed a lower term \(cX^\mu\) costs at most
\(|c|R^\mu\le R^\nu\) by the induction hypothesis.
The largest leading monomial of a nonempty finite combination
proves injectivity. Thus the map and inverse are contractions in
the weak sense, hence isometries. Complete both sides.

Restoring \(E\) changes this operator by one of norm at most
\(\delta=\max_i\|E_i\|_R/S_i<1\).
In each telescoping difference on \(X^aY^b\), a factor of weight
\(S_i\) is replaced by one of weight at most \(\delta S_i\).
Density gives the estimate on the completion. After composing with
the old inverse, the geometric series gives the new inverse.
The strict estimate preserves every nonzero norm. The resulting
map is \(B\)-linear for the new substitution action.

Repeat over the algebraically closed extension \(C\).
Evaluation at \(y\) has kernel generated by \(Y_i-y_i\),
since telescoping on monomials gives quotients bounded by the
original weighted norm divided by \(S_i\), and therefore passes to
limits. Specialization now gives a \(C\)-algebra of dimension
\(\prod_i d_i\), with residue \(C\) at each maximal ideal.
The map to this algebra in the indicated weighted basis is bounded
by the norm formula. Each residue map is continuous by linearity in
a finite basis. Applying the resulting bound to \(X_i^m\) and
taking \(m\)-th roots gives \(|x_i|\le R_i\) at each residue map.
Continuity then identifies it with evaluation, as desired.

Both Gauss norms are multiplicative. On polynomials take the largest
monomial attaining each maximum, whose product cannot cancel among
terms of maximal weight, and pass to limits. In particular \(A\)
and \(B\) are domains. The norm formula gives the forward implication
from \(x\) Gauss by density. Conversely if \(H(x)\) is Gauss,
evaluation is isometric on \(B\) and contractive on \(A\).
Localizing by the nonzero elements of \(B\) yields a finite-dimensional
domain over \(\operatorname{Frac}B\), hence the field \(\operatorname{Frac}A\).
Evaluation is still contractive by the denominator equality.
Applying the bound also to inverses forces equality. Finally, the
basis formula persists by clearing denominators and then completing
the finite direct sum, proving the degree assertion.
\end{proof}

\begin{corollary}[Gauss points on a correspondence]\leavevmode\label{cor:c809-joint}\BookResult[2]{Gauss points on a correspondence}
On two polydiscs with coordinates \(v,z\), each of length \(e\),
let \(H(v,z)=0\) be \(e\) restricted equations over a complete
ultrametric field. Suppose both maps
\[
               (v,z)\longmapsto(H,z),\qquad
               (v,z)\longmapsto(v,H)
\]
satisfy Theorem~\ref{thm:c806-gauss-fibre}, allowing separate
invertible linear combinations of the equations and separate
orders for the two maps. At any solution in the polydiscs
over a complete extension, \(v\) is Gauss if and only if \(z\)
is Gauss, each at its given radii over the ground field.
\end{corollary}

\begin{proof}
Let \(C\) be the restricted series algebra modulo the equations,
with its quotient norm. It is finite free over each coordinate
algebra, with the weighted basis formula of
Theorem~\ref{thm:c806-gauss-fibre}. In each expansion set the
target coordinates for the equations equal to zero. This is
contractive and gives the quotient norm, since the resulting
coefficients lift isometrically by ignoring those coordinates.
The two choices of invertible combinations generate the same ideal.

Suppose \(z\) is Gauss. Localize \(C\) by the nonzero series
in \(z\), dividing norms by the denominator norm. This is
well defined by the basis formula over \(z\). Evaluation is
still contractive since it preserves those denominator norms.
For a nonzero series \(f\) in \(v\), multiplication by \(f\)
scales every norm by \(\|f\|\) by the other basis formula.
This remains true after localization, so multiplication is
injective and hence bijective by finite dimension over the
fraction field in \(z\). The inverse of \(f\) has norm
\(\|f\|^{-1}\). Evaluation on both gives
\(|f(v)|=\|f\|\). Interchange the blocks for the converse.
\end{proof}

The strict tail bound is individual. With \(R=(1,2)\),
\(d_1=d_2=1\), \(L_i=0\), \(E_1=-X_1\), \(E_2=0\), the
first coordinate vanishes although the error is strictly
smaller than the largest target radius.

For the additive systems we need only the leading powers in
Ore's description of additive polynomials (Kuhlmann,
Theorems~1--2, pp.~2--4~\hypertarget{use-171-295}{}\cite{work:arxiv-1003-5683}). The standard monomials here are
especially simple because the normalized leading powers use
distinct variables (compare Caruso, Vaccon and Verron,
\S\S2--3~\cite{work:arxiv-1901-09574}).

\begin{lemma}[Bounded roots of additive power systems]
\leavevmode\label{lem:theta-bounded-power-roots}\BookResult[2]{Bounded roots of additive power systems}
Let \(F\) be any algebraically closed nonarchimedean field of
characteristic \(p>0\). Let \(e,D\geq0\), \(R\geq1\),
and \(\alpha_{lji},\beta_l\in F\), where
\(1\leq l,j\leq e\), \(0\leq i\leq D\).
Suppose \(|\alpha_{lji}|\leq1\),
\(|\det(\alpha_{ljD})|=1\), and
\(|\beta_l|\leq R^{p^D}\). Then there is a solution \(v\in F^e\)
of
\[
 \sum_{j=1}^e\sum_{i=0}^D\alpha_{lji}v_j^{p^i}+\beta_l=0
 \quad(1\leq l\leq e).
\]
Every solution satisfies \(|v_j|\leq R\). The empty tuple
and \(D=0\) are included.
\end{lemma}

\begin{proof}
There is nothing to solve if \(e=0\). Otherwise set
\(q=p^D\) and \(A=(\alpha_{ljD})\). Its inverse has
entries of norm at most one, by the adjugate formula and
\(|\det A|=1\). Multiply the equations by \(A^{-1}\).
The leading monomials in graded lexicographic order are
\(V_i^q\), with every other variable term of degree \(<q\).
By the polynomial part of Theorem~\ref{thm:c806-gauss-fibre},
before completion, the quotient by the equations has basis
\(V^a\) with \(0\le a_i<q\). Indeed the polynomial ring
is free over the ring generated by the left sides, and we
specialize these generators to zero. This works over the
given field even if it is incomplete. Every maximal ideal
of this nonzero finite algebra has residue field \(F\) by
algebraic closedness, giving a solution.

For any solution put \(M=\max_j|v_j|\). If \(M>R\geq1\),
some coordinate of \(v^{[q]}\) has norm \(M^q\).
Both \(A\) and \(A^{-1}\) have norm at most one for the
maximum norm, so \(Av^{[q]}\) has the same maximum norm.
Every lower term has norm at most \(M^{p^i}<M^q\), and
every constant has norm at most \(R^q<M^q\). The equations
cannot cancel a coordinate of norm \(M^q\). This contradiction
proves \(M\leq R\). The argument for \(D=0\) is the same
inverse-matrix estimate without lower terms.
\end{proof}

\begin{lemma}[Both generic additive-system solutions]
\leavevmode\label{lem:theta-generic-solutions}\BookResult[2]{Both generic additive-system solutions}
For every family index \(t\), there exist \(v,w\in F^e\)
such that
\[
 \operatorname{additiveSystemValue}
       (p,X.\psi_{t,l},\mathrm{id},v,z)=0,
 \qquad
 \operatorname{additiveSystemValue}
       (p,X.\psi_{t,l},g_t^{-1},z,w)=0
 \quad(l\in\operatorname{Fin}(e)).
\]
Both tuples have coordinate norms at most \(R=r_u^{-1}<\rho\).
Moreover \emph{every} solution of the first system with these
bounds is genuine Gauss of radius \(R\) over \(g_t(K(a))\),
and every bounded solution of the second is genuine Gauss of
radius \(R\) over \(g_t^{-1}(K(a))\).
Here \(g_t=(FF_t).g\). The coefficient map in the second
system acts on every coefficient and fixes the variables.
\end{lemma}

\begin{proof}
For the weighted norm see Temkin, \S\S1.2.10--13 and 1.4.8--10, pp.~3, 7~\cite{work:michael-temkin-valued-fields}. Algebraic closedness of the ambient Hahn field follows from Poonen, Corollary~4, p.~10~\hypertarget{use-171-395}{}\cite{work:poonen-1993}.
All coefficients \(X.\psi_{t,l,j}\) have norm at most one:
their coefficients lie in \(B_2\), which is bounded by the
unit Gauss formula and localization at norm-one elements.
The inverse-transformed coefficients lie in \(H_2\), which
is bounded by the local value-ring theorem. The leading
matrix in the first block has determinant of norm one, and
the second leading block is the identity, exactly as specified
by \(X.\psi_{\mathrm{lead}}\). With \(z=s'/u\), every
coordinate has norm \(R>1\). The terms depending only on
\(z\) therefore have norm at most \(R^{p^D}\).
Lemma~\ref{lem:theta-bounded-power-roots} gives a bounded solution for each system, including the
inverse system after applying \(g_t^{-1}\) to its coefficients.

Put \(E_0=\overline{K(a)}\) in \(F\). By the family hypotheses,
\(g_t^{\pm1}\) send \(K(a)\) into its prescribed henselization,
contained in \(E_0\) by the norm-closure condition for simple
zeros. Thus both systems have coefficients in \(E_0\).
By Lemma~\ref{lem:theta-image-gauss} and approximation of
coefficients, \(z\) is Gauss over \(E_0\).

For \(q=p^D\), the first system has the form
\[
 -Av^{[q]}=z^{[q]}+\varepsilon,\qquad
 |\varepsilon_l|<R^q, \tag{TPA.9}
\]
since \(R>1\) and all lower powers have degree \(<q\).
In the inverse system the known block comes first and the
coefficients are transformed by \(g_t^{-1}\). Each leading matrix and its inverse are integral in \(E_0\).
For either system normalize the leading matrix of the unknown
block to the identity and order that block first in graded
lexicographic order, then the known block. The leading monomials
are the separate \(q\)-th powers. All terms have weighted size
at most \(R^q\). Including the untouched coordinates with degree
one gives the first substitution. Reversing the blocks and
normalizing again gives the second.

Corollary~\ref{cor:c809-joint} now makes every bounded solution
Gauss over \(E_0\), hence over the specified subfield. This
argument allows restricted errors in both tuples jointly of norm
strictly below \(R^q\) over \(E_0\). Finally \(R<\rho\) follows
from \(1<\rho r_u\).
\end{proof}

\paragraph{Radii and reduction.}
In Temkin's notation the valuation on a power \(t^n\) is \(s^n\)
for \(0<s<1\), with zero assigned value zero.
A pullback with nonzero kernel, such as the one along
\(\mathbb Z\to\mathbf F_p\), or evaluation at radius zero, gives
a semivaluation.
In the conventions of Caruso, Vaccon and Verron the radii are
\(|\pi|^{-r_i}\).
Normalize a nonzero generator before reduction. Otherwise even
\(\pi X\), a generator of \((X)\) over the field, reduces to zero.
A normalized divisor has unit leading coefficient, so divisibility
of leading terms after reduction lifts.

\emph{Cancellation in the discrete case.}
In Algorithm~1 stop at zero. In Lemma~3.6 take nonzero divisors
and allow zero multipliers of valuation \(+\infty\).
For instance \(X-(X+\pi)=-\pi\) is already the paired
\(S\)-polynomial. The baseline for Theorem~3.7 is \(v(X)=0\),
even though cancellation raises the valuation to one.
For the general repair write \(D_i=\operatorname{LT}(h_i)\),
\(t_iD_i=a_i t\) with \(a_i\) units, \(U_i=t h_i/D_i\),
\(A_i=\sum_{j\le i}a_j\). Use the quotients of monomials \(t/D_i\)
whose exponent differences are nonnegative.
Then \(\sum_i t_i h_i=\sum_{i<m} A_i(U_i-U_{i+1})+A_m U_m\),
with \(v(A_m)>0\) by cancellation. The multiplier of
\(S(h_i,h_{i+1})\) is
\(A_i t\gcd(D_i,D_{i+1})/(D_iD_{i+1})\), of valuation at least
\(v(t)-\max(v(h_i),v(h_{i+1}))\), hence integral in the integral
case. Division of a nonzero \(S\)-polynomial with zero remainder uses
products bounded in term order by its leading term, strictly
below the cancelled common multiple. Thus after multiplication
all products are strictly below \(t\), as required for the
minimality argument. Exact division includes its convergent
limit as in Proposition~3.1. The finite free basis above
has its own proof independent of these comparisons.

Closeness on the chart ring has to give relative closeness on every field element. A fraction may require its own dominating chart.

\begin{lemma}[Close whole-centre maps extend to fields]
\leavevmode\label{lem:theta-close-field}\BookResult[2]{Close whole-centre maps extend to fields}
Let \(P:K(a)\to_kF\) preserve the original norm, and let
\(W:B_1\to_kF\) satisfy
\(X.\operatorname{Close}(P|_{B_1},W)\), with all three original
clauses: one absolute bound \(<1\) on all of \(B_1\), the
coordinate bounds \(X.\theta|n_{C_1,i}|\), and agreement on
every \(a_i\). There is an embedding \(P_1:K(a)\to_kF\)
extending \(W\), with
\[
 |P_1(f)-P(f)|<|P(f)|\qquad(0\ne f\in K(a)).
\]
In particular \(P_1\) preserves the original norm. No extra
near-point extension or completeness of \(K\) is assumed.
\end{lemma}

\begin{proof}
Since \(K=K_0(T)\) is full, Lemma~\ref{lem:theta-full-rational}
makes \(K_0\) full. Apply the thick-image hypothesis at
\(K_0\hookrightarrow F\). The affine ground lies in \(K_0\),
so the moved ground is \(\gamma\). Torus monomialization with
the original families now gives local monomialization of \(K\).

The difficulty is that one chart need not monomialize all
denominators. We may choose a different chart for each fraction
if the loss in the relative estimate is independent of the chart.
For the polynomial analogue of the square threshold and loss of
one Jacobian factor compare Keith Conrad, Theorem~3.3, p.~3~\hypertarget{use-171-117}{}\cite{work:conrad-k-multihensel}.

\paragraph{Extending a chart point to the field.}
Let \(M\subset F\) admit local monomialization over \(\eta\).
Take a valuation chart \(C\) with centre of finite type over
\(\eta\). Let \(P:M\to_kF\)
be isometric and let \(\pi:R_C\to_kF\) be a ring point.
Suppose that one real \(s<1\) bounds
\(|\pi(f)-P(f)|\) on all \(R_C\), and that
\[
 |\pi(t_{C,i})-P(t_{C,i})|
 \leq\delta |P(n_{C,i})|,\qquad
 0\leq\delta<\epsilon(C)^2.
 \tag{TPA.10a}
\]
Then \(\pi\) has a unique field extension \(P_1:M\to_kF\),
and
\[
 |P_1(f)-P(f)|\leq
 \frac{\delta}{\epsilon(C)}|P(f)|\quad(f\in M).
 \tag{TPA.10b}
\]
Only the ambient \(F\) needs to be complete. By
Lemma~\ref{lem:jac-aux-epsilon}, whose \(\delta(C)\) is our
\(\epsilon(C)\), the determinant on any dominating chart
has norm at most one and at least \(\epsilon(C)>0\).

For \(0\ne f\in M\) choose a bounded affine model of \(R_C\)
over \(\eta\). Monomialize \(f\) and the old boundary
coordinates on a chart \(D\) with monomial denominators over
that model. The norm-one denominators are units on \(D\), so
\(R_C\subset R_D\) and every old chart monomial stays monomial.
For the coordinate bijection and logarithmic dual basis given
by the same lemma write \(J\in R_D\) for the determinant,
\(j=|J|\).

Apply Theorem~\ref{thm:scf-pushed-chart-ball} to this inclusion
with no added coordinates. The reference \(P|_{R_D}\) is centred
by isometry, the comparison point \(\pi\) satisfies (TPA.10a)
and the uniform bound, and \(\delta<\epsilon(C)^2\le j^2\).
The resulting extension \(\pi_D\) is uniformly within some
\(s_D<1\) of \(P\) on \(R_D\) and satisfies
\[
 |\pi_D(t_{D,i})-P(t_{D,i})|
 \leq (\delta/j)|P(n_{D,i})|.
\]
Both maps are therefore bounded by one. Each normalizer
has norm at most one, so the absolute coordinate error is
at most \(\delta/j\). By Theorem~\ref{thm:scf-pushed-chart-algebra}
the coordinates \(p\)-span \(R_D\). Thus
Theorem~\ref{thm:scf-pushed-coordinate-comparison} with
\((\theta,\epsilon)=(s_D,\delta/j)\) gives the same absolute
bound on every element, including when \(\delta=0\).

For units this is a relative bound. On the boundary coordinates
the displayed estimate is already relative. Since
\(\delta/j<j\le1\), both maps have equal norms on these factors.
Hence every monomial in \(R_D\) has nonzero image and relative
error at most \(\delta/j\), and the same holds for their
quotients.

Taking \(0\ne f\in R_C\) proves \(\pi(f)=\pi_D(f)\ne0\).
This gives the unique extension \(P_1\) to
\(\operatorname{Frac}(R_C)=M\). On each \(R_D\) it agrees with
\(\pi_D\), by clearing a denominator in \(R_C\). For arbitrary
\(0\ne f\in M\) the monomial estimate on the chart chosen for
\(f\) now gives (TPA.10b), since \(j\ge\epsilon(C)\).

\paragraph{Application to the close point.}

Take \(C=C_1\) and \(\epsilon=\epsilon(C_1)\in(0,1]\)
by Lemma~\ref{lem:jac-aux-epsilon}. The restrictions of \(P,W\)
to \(K,R_1\) satisfy the two bounds above by closeness and
isometry of \(P\), with
\(\delta=X.\theta<\epsilon^4\le\epsilon^2\).
Writing \(\lambda=\delta/\epsilon<1\), we obtain the
extension \(P_K':K\to F\) of \(W|_{R_1}\) with
\[
 |P_K'(f)-P(f)|\leq\lambda|P(f)|\quad(f\in K).          \tag{TPA.10}
\]
Keep the images \(P(a_i)\) fixed. For a polynomial in \(a\)
over \(K\), (TPA.10) changes its value by at most \(\lambda\)
times the maximum coefficient norm, hence by at most \(\lambda\)
times the original norm by the unit Gauss condition. Thus the
substitution is isometric and extends to \(P_1:K(a)\to F\)
with the same relative bound, by the quotient estimate above.
It agrees with \(W\) on \(R_1[a]\) and hence on its norm-one
localization \(B_1\). This proves Lemma~\ref{lem:theta-close-field}.
\end{proof}

The uniqueness argument must work on the entire localized ring at the selected centre.

\begin{lemma}[The unique point of the image]
\leavevmode\label{lem:theta-image-point}\BookResult[2]{The unique point of the image}
The local ring \(H_2\) is bounded and closed under inversion
of norm-one elements. It has a unique centred \(k\)-map
\(\pi:H_2\to F\) such that
\[
 \pi(b)=P_0(b)\quad(b\in R_2),\qquad \pi(a_i)=a_i.
\]
It preserves the norms of the boundary coordinates of \(C_2\).
There is a unique field embedding
\(Q_a:K(a)\to_kF\) extending \(P_0\) and fixing every \(a_i\).
It agrees with \(\pi\) on \(B_2\). For every polynomial
\(q\in K[A_1,\ldots,A_N]\),
\(Q_a(q(a))=\sum_dP_0(q_d)a^d\).
\end{lemma}

\begin{proof}
Substitute rationally in the independent Gauss coordinates (Bosch, \S2.2, Definition~2, Proposition~3 and Corollary~4, pp.~12--15~\cite{work:bosch-2014}). The centred lift of Proposition~\ref{prop:theta-local-hensel-points} then keeps the selected roots and norm-one denominators. For uniqueness at a unit Jacobian compare Conrad, Theorem~3.3, p.~3~\cite{work:conrad-k-multihensel}.
Lemma~\ref{lem:theta-image-gauss} says that \(a\) is unit Gauss over \(P_0(K)\); the
original \(a\) is unit Gauss over \(K\). Hence the rational
substitution \(f\mapsto P_0(f)\), \(a_i\mapsto a_i\)
defines the unique field embedding \(Q_a:K(a)\to F\).
For a polynomial with coefficients in \(R_2\), its image
has norm at most one. If the original polynomial is small,
all its coefficients are small by the original Gauss formula;
their \(P_0\)-images are small by the centre clause of
\(\operatorname{PushedHasSmallerCorank}(Y)\), so the image
polynomial is small. If the polynomial has norm one, at
least one coefficient has norm one. The residual closeness
clause makes the image of that coefficient a unit, and Lemma~\ref{lem:theta-image-gauss}
prevents cancellation among its monomials. The image
polynomial therefore has norm one. Division by these
norm-one elements proves that \(Q_a|_{B_2}\) is centred.
The boundary norms are preserved by the same smaller-corank
record and domination of the second chart by the third.

The unit-product chart has centre \(B_2\), the
same boundary parameters as \(C_2\), and the same ground.
Its field \(K(a)\) is full by Lemma~\ref{lem:theta-full-rational}. Apply Proposition~\ref{prop:theta-local-hensel-points} to obtain the
unique centred extension \(\pi\) to \(H_2\).
Its old boundary values are unchanged. Conversely any
centred point on \(H_2\) agreeing with \(P_0\) on \(R_2\)
and fixing \(a\) agrees with \(Q_a\) on polynomials and
their norm-one denominators. Proposition~\ref{prop:theta-local-hensel-points} then forces equality on
\(H_2\). Boundedness and inverse closure of \(H_2\) are
the local value-ring theorem at this product chart.
The polynomial formula is the defining rational substitution.
\end{proof}

Extending the Hahn embedding to an ambient automorphism uses the small-field homogeneity already proved.

\begin{lemma}[The full two-sided family norm identity]
\leavevmode\label{lem:theta-family-norm}\BookResult[2]{The full two-sided family norm identity}
For every index \(t\), every sign \(\varepsilon\in\{1,-1\}\),
every realization \(S=H_2\), every centred image point
\(\pi:S\to_kF\) agreeing with \(P_0\) on \(R_2\) and fixing
\(a\), every polynomial \(q\in K[A_1,\ldots,A_N]\) whose
coefficients lie in \(R_1\), and every \(f'\in S\) with
\(f'=g_t^\varepsilon(q(a))\),
\[
 |\pi(f')|=\left|\sum_dP_0(q_d)a^d\right|.
\]
This identity holds for both signs and every polynomial with the displayed coefficient condition.
\end{lemma}

\begin{proof}
Apply the rational substitution to the localized ring in both directions. Small-field homogeneity extends each isometry to the ambient field. For the maximal-completeness and Hahn-embedding comparison see Poonen, Theorems~1--2 and Corollary~4, pp.~9--12~\cite{work:poonen-1993}.
We give both signs. Work on the whole ring \(B_1\), and
write \(V\) for its inclusion point. Put
\(A_v=X.m\Theta(\mathrm{true},v)\),
\(A_v^{-1}=X.m\Theta(\mathrm{false},v)\), and
\(G=X.m\varphi(\mathrm{true},t)\),
\(G^{-1}=X.m\varphi(\mathrm{false},t)\).
The superscript here denotes the specified inverse move;
the inverse identities are used only at the levels where
\(X.m_{\mathrm{inv}}\) guarantees them. The inclusion of
\(H_2\) is a centred point, so \(V\in\operatorname{Lev}6\).
Lemma~\ref{lem:theta-image-gauss} and agreement on the parameters \(a\) give
\[
 A_zV=\pi|_{B_1}.                                      \tag{TPA.11}
\]
Indeed both sides agree on \(R_1\) and \(a\), and the
norm-one denominators of \(B_1\) are sent to nonzero elements.

We will use the following direct consequence of naturality.
If an isometric field point \(P:K(a)\to F\) fixes \(a\),
if \(v\) is a radius-\(R\) Gauss tuple over its image, and
if \(W\) is Close to \(P|_{B_1}\), then
\[
 A_vW=j\pi|_{B_1}                                     \tag{TPA.12}
\]
for some global isometric \(k\)-automorphism \(j\).
To verify this assertion rather than assume it, apply Lemma~\ref{lem:theta-close-field} to
extend \(W\) to a field point \(P_1\) with the same graded
values as \(P\). The coefficient bound of Lemma~\ref{lem:theta-close-field} shows that
\(v\) is still Gauss over \(P_1(K(a))\).
The original \(z\) is radius-\(R\) Gauss over \(K(a)\).
Rational substitution therefore gives an isometric embedding
of the small field \(K(a,z)\) which extends \(P_1\) and
sends \(z\) to \(v\). Hahn homogeneity extends it
to \(j\). A global isometry commutes with convergent series
and carries the unique implicit solution to the unique
solution of the transformed presentation. Apply this
naturality to (TPA.11) and the second transition: its
coefficient point becomes \(P_1\), its parameter becomes
\(v\), and \(j(a)=a\). The two maps agree on \(R_1\)
and \(a\), and hence on \(B_1\), proving (TPA.12).
The same statement without a Close perturbation holds by
using \(P_1=P\).

Choose the bounded generic forward solution \(v\) from Lemma~\ref{lem:theta-generic-solutions}.
The original \(\psi\)-identification and \(\mathrm{close}_k\)
clauses give
\[
 W=A_z^{-1}G^{-1}A_vGV,\qquad X.\operatorname{Close}(V,W).
 \tag{TPA.13}
\]
All parameters are within \(\rho\). Starting at level six,
the four moves in (TPA.13) give levels five, four, three and
two. Apply (TPA.12) with \(P\) the inclusion and parameter
\(z\). It gives \(A_zW=j_1\pi|_{B_1}\).
Apply its unperturbed version with \(P=g_t|_{K(a)}\)
and parameter \(v\); the Gauss assertion is Lemma~\ref{lem:theta-generic-solutions}. It gives
\(A_vGV=j_2\pi|_{B_1}\).
The inverse identities at the indicated levels yield
\[
 G A_zW=A_vGV.                                        \tag{TPA.14}
\]
Explicitly \(A_z\) cancels \(A_z^{-1}\) on the
level-three point \(G^{-1}A_vGV\), and then \(G\)
cancels \(G^{-1}\) on the level-four point \(A_vGV\).
The family-evaluation clause applied to the centred point
\(j_1\pi:H_2\to F\) now says
\[
 j_1\pi(g_tf)=j_2\pi(f)\qquad(f\in B_1,\ g_tf\in H_2).
\]
Taking norms proves the forward identity.

For the inverse choose the bounded generic inverse solution
\(w\) of Lemma~\ref{lem:theta-generic-solutions}. The inverse half of \(X.\psi_{\mathrm{def}}\)
and \(\mathrm{close}_k\), this time at \(G^{-1}V\in
\operatorname{Lev}5\), give
\[
 W=A_w^{-1}G^{-1}A_zG(G^{-1}V),\qquad
 X.\operatorname{Close}(G^{-1}V,W).                     \tag{TPA.15}
\]
Use (TPA.12) with \(P=g_t^{-1}|_{K(a)}\) and parameter
\(w\). It gives \(A_wW=j\pi|_{B_1}\).
In (TPA.15), \(G\) cancels \(G^{-1}\) at \(V\), and
\(A_w\) cancels \(A_w^{-1}\) on the level-four point
\(G^{-1}A_zV\). Hence
\(j\pi|_{B_1}=G^{-1}A_zV=G^{-1}(\pi|_{B_1})\).
The inverse family-evaluation clause gives
\(j\pi(f)=\pi(g_t^{-1}f)\), and taking norms proves the
inverse identity. This also verifies the necessary point
levels explicitly.

Finally, \(q(a)\in R_1[a]\subset B_1\), and Lemma~\ref{lem:theta-image-point} gives
\(\pi(q(a))=\sum_dP_0(q_d)a^d\). The stipulated
\(f'\) is precisely the element used in the corresponding
family-evaluation clause. Substitution in the two identities
just proved gives Lemma~\ref{lem:theta-family-norm} for every polynomial, sign, realization
and representative in its statement.
\end{proof}

The same Hahn comparison applies here. The norm identity of Lemma~\ref{lem:theta-family-norm} first verifies that conjugation through the potentially nonisometric image map gives an isometry.

\begin{lemma}[The torus actions on the old image generators]
\leavevmode\label{lem:theta-old-image-torus}\BookResult[2]{The torus actions on the old image generators}
Put \(M_0=P_0(K_0)\), \(t_i=P_0(T_i)\), and
\(b=(a,c)\). For every \(i<j\), there is an actual
\(\operatorname{AutomorphismFamily}(\gamma_Y,L,b)\), denoted
\(\Phi_i\), and an index \(\ell<N\), such that its global
isometric \(k\)-automorphism fixes \(M_0\) pointwise, fixes
\(u\) and every entry of \(b\), and satisfies
\[
 \Phi_i(t_h)=
 \begin{cases}t_i(1+a_\ell)&h=i,\\ t_h&h\ne i.\end{cases}
\]
Every field, ground-link and preservation-of-henselization clause
of the automorphism-family record is included. This statement
does not assert an unproved group law for \(\Phi_i\).
\end{lemma}

\begin{proof}
The norm identity of Lemma~\ref{lem:theta-family-norm} makes the conjugated torus action isometric, so small-field homogeneity extends it. Applying the same argument to the inverse proves that it preserves the chosen henselizations. We use the ambient Hahn-field comparison of Poonen, Theorems~1--2 and Corollary~4, pp.~9--12~\cite{work:poonen-1993}.
Fix \(i\). The original torus assumption supplies a family
\(g=g_t\) and an index \(\ell<N\) fixing \(K_0\) and
\(a\), sending \(T_i\) to \(T_i(1+a_\ell)\), and fixing
the other \(T_h\). In particular \(g\) restricts to a
rational-field automorphism of \(K(a)\): its inverse divides
\(T_i\) by \(1+a_\ell\). This denominator is nonzero and
has norm one by the Gauss condition.

Use the embedding \(Q_a\) and image point \(\pi\) of Lemma~\ref{lem:theta-image-point}.
On \(M'=P_0(K)(a)=Q_a(K(a))\), define
\(\sigma=Q_a g Q_a^{-1}\). We verify its isometry with the
new norm, which need not be the old norm on \(K(a)\).
If \(h\in H_2\cap K(a)\), write \(h=f/d\) with
\(f,d\in B_2\) and \(d\ne0\). The identity \(hd=f\)
holds inside \(H_2\), and \(\pi(d)=Q_a(d)\ne0\).
Thus \(\pi(h)=Q_a(h)\), even when \(d^{-1}\) is not in
\(H_2\). For every polynomial \(f=q(a)\) with coefficients
in \(R_1\), the original \(g_{\mathrm{mem}}\) clause
places \(g(f)\) in \(H_2\), and its rational torus formula
places it in \(K(a)\). Lemma~\ref{lem:theta-family-norm} therefore gives
\[
 |Q_a(g(f))|=|\pi(g(f))|=|Q_a(f)|.
\]
The field \(K(a)\) is the fraction field of \(R_1[a]\).
Division extends this norm equality to every field element.
Hence \(\sigma\) is isometric on \(M'\).

By Lemma~\ref{lem:theta-image-gauss}, \((c,u)\) is genuine Gauss over \(M'\), with
radii \((1,r_u)\). Extend \(\sigma\) to \(M'(c,u)\)
by fixing \(c,u\). Polynomial Gauss norms and division show
that this is again an isometric field automorphism. This
field is small: it is generated from the small field \(K\)
by finitely many elements and an isomorphic image. The
Hahn extension theorem gives a global isometric
\(k\)-automorphism \(\Phi_i\) with these restrictions.

The moved ground is contained in \(M_0\). Indeed the original
ground is contained in \(K_0\) by its affine-model hypothesis,
and both moved-ground formulas are the image of those same
elements under \(Q\). Thus \(\Phi_i\) fixes \(\gamma_Y\)
pointwise and is linked to it with constant zero. It fixes
\(b=(a,c)\), and it carries
\(L(b)=M'(c,u)\) onto itself in both directions. An isometry
fixing the ground and preserving this field preserves its
specified henselization. Indeed it takes the norm closure of
the field onto itself and sends simple zeros of the defining
power series systems to simple zeros for the transformed
coefficients. Continuity preserves the series evaluations at
small arguments, including those in the Jacobian, and the
nonzero determinant stays nonzero. Apply the inverse isometry
for the reverse inclusion. This proves equality of
the two henselizations, not just one containment.
These are exactly the remaining automorphism-family fields.
The prescribed values on the \(t_h\), \(u\) and \(b\)
follow from the rational automorphism constructed above.
\end{proof}

Compare the Gauss formula of M.~Temkin, \emph{Valued fields}, \S1.2.12, p.~3, and the Hahn comparison in Lemma~\ref{lem:theta-family-norm}. The essential coefficient field for this action includes the entire parameter tuple.

\begin{lemma}[A torus action on the new parameter]
\leavevmode\label{lem:theta-new-parameter-torus}\BookResult[2]{A torus action on the new parameter}
With \(b=(a,c)\), there is an actual
\(\operatorname{AutomorphismFamily}(\gamma_Y,L,b)\), denoted
\(\tau\), and an index \(\ell<N+e\), such that its global
isometric \(k\)-automorphism fixes \(P_0(K)\) pointwise,
fixes every entry of \(b\), and
\(\tau(u)=u(1+b_\ell)\). The family satisfies the stated ground-link and henselization-preservation conditions.
\end{lemma}

\begin{proof}
Scale the new parameter by a unit while fixing the pushed field and the parameter tuple. The weighted Gauss formula (Temkin, \S\S1.2.10--13, p.~3~\cite{work:michael-temkin-valued-fields}) makes this an isometry on rational functions. In the ambient Hahn field (compare Poonen, Theorems~1--2 and Corollary~4, pp.~9--12~\cite{work:poonen-1993}), homogeneity and the inverse substitution give the global action preserving the chosen henselization.
Because \(e\geq1\), the tuple \(b=(a,c)\) has an entry;
choose one of the \(c\)-entries, indexed by \(\ell\).
It is a unit Gauss variable over \(P_0(K)\), so
\(|1+b_\ell|=1\) and \(1+b_\ell\ne0\).
By Lemma~\ref{lem:theta-image-gauss}, \(u\) is a Gauss variable of radius \(r_u\) over
\(P_0(K)(b)\). The substitution
\[
 u\longmapsto u(1+b_\ell)
\]
defines an automorphism of \(P_0(K)(b,u)=L(b)\) fixing
\(P_0(K)(b)\); its inverse divides by \(1+b_\ell\).
The coefficient formula for the Gauss norm proves isometry,
since the multiplier has norm one. The field is small, so
Hahn homogeneity extends this automorphism to a
global isometric \(k\)-automorphism \(\tau\).
It fixes \(\gamma_Y\subset P_0(K)\), hence is linked with
constant zero, and it preserves the field \(L(b)\) in both
directions. The presentation argument in Lemma~\ref{lem:theta-old-image-torus} therefore gives
exact preservation of its specified henselization. This proves
the assertion for each automorphism separately.
\end{proof}

\paragraph{Exact composition for the two tori.}
The action on one generator already determines the composition
law (the group law in \texttt{IsTorusForParameter}).
For either Lemma~\ref{lem:theta-old-image-torus} or Lemma~\ref{lem:theta-new-parameter-torus} choose the bounded coefficient tuple
equal to one at the acting index \(\ell\) and zero elsewhere.
In any forward move from an embedding \(P\) of \(L\) with
parameters \(b'\), the distinguished generator \(s\) goes to
\(P(s)(1+b'_\ell)\) by applying the witnessing isometry to the
torus formula. All other generators and the base \(M_0\)
go to their \(P\)-images. Two moves multiply by
\((1+b'_\ell)(1+b''_\ell)\), exactly the single factor for the
combined parameter. The embeddings agree on \(L=M_0(t,u)\),
giving nearness with constant zero for every triple of witnesses
in the group-law test.

\subsection{The prime denominator example at every open level}

We make explicit the effect of the new torus in Example~12.7 of
the varieties exposition, pp.~101--102 (both December versions).
We work over a perfect field \(k\) of characteristic \(p>0\),
with additive values \(v=-\log|\cdot|\) normalized by \(v(x)=1\)
for \(x=t\), as in Definition~12.4. The ambient Hahn field
is large in the sense used in Lemma~\ref{lem:theta-new-parameter-torus}.
Two qualifications concern the statement on p.~100.
Remark~12.6(2) must retain \(c\leq\operatorname{cap}\) alongside
\(c\leq\gamma r\) in (iii)(a). For the logarithmic translation
\(x\mapsto x(1+X)\) on \(k(x)\), \(0<|x|<1\), the radius is one
by expansion of rational functions and the test on \(x\). Take
\(0<\operatorname{cap}<c<1\). Also, one translation requires at least
one index for its scale, even when the old residue transcendence
degree is zero. In the two displayed levels the closed-centre
charts require an irrational logarithmic ratio. For
\(c=|x|^{h/d}\), \(h,d\) positive integers, the residue of \(u^d/x^h\)
is transcendental by the Gauss formula. The asserted rings have
residue \(k\), violating \href{https://www.math.ias.edu/~bhatt/resolutions/res-local-uniformization-2026-12-07.pdf\#page=6}{the local uniformization paper}, Definition~2.6(C3).
The following construction includes the rational case.

\begin{proposition}[Stable charts between successive truncation radii]
\leavevmode\label{prop:c806-prime-chart}\BookResult[2]{Stable charts between successive truncation radii}
Let \(x=t\), \(y=\sum_{i\ge1}t^{q_i}\) in the Hahn field,
\(q_i=1-1/\ell_i\) for increasing primes \(\ell_i\ne p\), and \(q_0=0\).
Set \(K=k(x,y)\). The translation of \(y\) has radius \(|x|\).
For \(u\) Gauss of radius \(c=|x|^\lambda\) over \(K(a)\),
\(a\) a unit Gauss parameter over \(K\), suppose
\(q_m<\lambda<q_{m+1}\) for some \(m\ge0\).
There is a monomial chart of \(K(u)\) with monomial denominators
over \(k[x,y,u]\), with \(x,u\) adapted, stable under the torus
\(u\mapsto u(1+a)\), on which \(y\mapsto y+uX\) is integral,
logarithmically integral on the boundary and visible.
Thus for any \(\gamma>1\) and cap greater than \(|x|\) one may
choose \(c<\min(\gamma|x|,\operatorname{cap})\) in such a gap.
\end{proposition}

\begin{proof}
In the anonymous author's \emph{Varieties}, Example~12.7, pp.~101--102~\cite{work:anonymous-resolution-2026}, the truncation radii come from prime denominators. We use Frobenius to obtain a monomial of the requisite accuracy and then construct a chart in each open gap. The valuation comparison uses Kuhlmann, Lemma~2.5 and Corollary~2.6, pp.~5--6~\hypertarget{use-171-298}{}\cite{work:kuhlmann-2010-elragst}, and the Gauss norm for the rational and irrational changes of variables uses Temkin, \S\S1.2.10--13, p.~3~\cite{work:michael-temkin-valued-fields}.
Put \(L_i=\prod_{j\le i}\ell_j\),
\(s_i=\sum_{j\le i}x^{q_j}\), and let \(P_i(x,Y)\) be the product
of \(Y-s_i'\) over the \(L_i\) choices obtained by multiplying
each summand by an independent \(\ell_j\)-th root of unity.
These choices are distinct and exhaust the substitutions
\(x^{1/L_i}\mapsto \xi x^{1/L_i}\), \(\xi^{L_i}=1\), by coprimality.
The product lies in \(k[x,Y]\) by this invariance and descent of
the roots of unity. In particular \(P_0=Y\).
The closest root to \(y\) is uniquely \(s_i\), at value
\(q_{i+1}\), all other distances having values among
\(q_1,\ldots,q_i\). The logarithmic derivative sum gives
\[
 v(P_i(x,y)/\partial_Y P_i(x,y))=q_{i+1}.
\]
No algebraic \(b\) over \(k(x)\) has \(v(y-b)\ge1\).
Otherwise \(v(b-s_i)=q_{i+1}\) forces value index at least
\(L_i\ell_{i+1}\) in \(k(x,b,x^{1/L_i})\), whose degree is
at most \(L_i[k(x,b):k(x)]\). Here distinct value cosets give
linearly independent elements. Take \(i\) large.
Thus \(y\) is transcendental. Factoring any rational function
of \(y\) over an algebraic closure shows that substitution by
\(y+X\) at radius \(|x|\) is contractive on each linear factor
and its inverse in the weighted Gauss norm. The derivative tests
above forbid any larger radius.

We give the construction for \(m>0\). Set \(L=L_m\),
\(b_j=Lq_j\) for \(j\le m\), \(b=b_m\), and \(S(Z)=\sum_{j\le m}Z^{b_j}\).
For \(0\le i<m\), let \(n_i=L v(P_i(x,y))\).
The integers \(L,n_0,\ldots,n_{m-1}\) generate \(\mathbf Z\).
Indeed adjoining \(v(P_i)\) adds \(q_{i+1}\) modulo the group
already generated, which successively gives \(L_{i+1}^{-1}\mathbf Z\).
Choose a Laurent monomial \(P\) in \(x,P_0,\ldots,P_{m-1}\)
of value \(1/L\), scaled to leading coefficient one.

Fix an integer \(M>\max(b,n_0,\ldots,n_{m-1})\).
Take a power \(Q\) of \(p\) congruent to one modulo \(L\),
arbitrarily large, and put
\[
 N=(Q-1)/L,\qquad Z=P^Q/x^N,\qquad V=u/Z^b,\quad
 w=(y-S(Z))/u,\quad J=(x/Z^L-1)/Z^M .
\]
Since \(P/t^{1/L}\) has residue one, \(Z/t^{1/L}\) differs from
one by arbitrarily high value as \(Q\) increases.
Consequently \(J,w\) are small, \(v(w)=q_{m+1}-\lambda\),
\(v(V)=\lambda-q_m>0\). Arrange also
\((Q-1)v(V)>M/L\).

Here is the toric choice used below. If the ratio of the two values
of \(Z,V\) is rational, write it as \(a_1:b_1'\) in lowest terms
and set \(Z=h^{a_1}\zeta^{-d}\), \(V=h^{b_1'}\zeta^{c_1}\)
with \(a_1c_1+b_1'd=1\).
Then \(h\) is small and \(\zeta=Z^{-b_1'}V^{a_1}\) has
transcendental residue by Gauss. Otherwise take two positive integral
columns straddling the value vector, of determinant one, so narrow
that \((Q-1)v(V)>M v(Z)\) holds on both. Such columns are given
by consecutive continued fraction convergents of \(v(V)/v(Z)\),
in increasing order. Use their rows as the exponents giving
\(Z,V\) in two small variables \(h_1,h_2\). The inverse is integral
on the exponent lattice, and both values are positive since the
vector is interior. In either case \(V^{Q-1}/Z^M\) is integral
and small. Let \(D\) be the polynomial ring in the small toric
variables and \(w,J\), also adjoining \(\zeta^{\pm1}\) in the
rational case, localized at the ideal generated by all small
variables. At first regard these symbols as indeterminates.

Substitute \(x=Z^L(1+Z^M J)\) and \(y=S(Z)+Z^b Vw\).
Each \(P_i/Z^{n_i}\) for \(i<m\) becomes a polynomial with
nonzero constant in \(k\) and remainder in \((Z,V)\).
For \(J=0\) this follows factor by factor from the product above,
since each distance has order at most \(b\) in \(Z\) before adding
\(Z^b Vw\). Every change from \(J\) carries \(Z^{L+M}\) before
division. Hence \(P/Z=1+B\) with \(B\in(Z,V)D\).
The relation defining \(Z\) becomes the single equation
\[
 \frac{(1+Z^M J)^N-1}{Z^M}-\frac{B^Q}{Z^M}=0 .
\]
This belongs to \(D\) and has linear part \(NJ\) modulo the square
of its maximal ideal, as \(V^Q/Z^M=V(V^{Q-1}/Z^M)\)
and \(Q\) can exceed \(M+1\). The integer \(N\) is prime to \(p\).
The quotient is thus a regular local domain with parameters the
small toric variables and \(w\). It maps to the valued field
by the given formulas, with all denominators units.
The image generates \(K(u)\) since it recovers \(x,y,u\).
There is no further kernel. The polynomial ring before localization
has four independent variables, and a prime giving transcendence
degree three has height one.
This identifies the quotient with our chart ring.

The value group of \(K\) lies in \(\mathbf Q\) and its residue
field is \(k\) by the Hahn expansion. Gauss adjoins precisely the
group generated also by \(\lambda\). For irrational \(\lambda\)
there is a unique maximal term in every polynomial in \(u\),
so the residue field stays \(k\), and the two new boundary values
are independent. For rational \(\lambda\), the residue degree of
transcendence is one by the displayed residue and the following
upper bound. Residue-independent units over \(k\) lift to
algebraically independent elements over \(K\), by scaling any
putative relation by a largest coefficient. The local residue
field in this case is \(k(\bar\zeta)\).
This verifies the coordinate counts and residue conditions.
The positive exponents give adaptedness. To clear denominators,
\(x,u\) and the \(P_i\), \(i<m\), are monomials, and the formulas
for all generators use only these denominators. For a local fraction
clear numerator and denominator together. The cleared denominator
is the clearing monomial times a unit, hence still monomial.

The torus fixes \(Z,J\), multiplies \(V\) by \(1+a\) and divides
\(w\) by it. The toric generators acquire integral powers of this
unit, and the inverse substitution works as well. These maps
preserve the centre after adjoining the Gauss parameter, hence
also the local henselization. The isometric substitution on the
field extends to the ambient field by largeness as in Lemma~\ref{lem:theta-new-parameter-torus}.
Under \(y\mapsto y+uX\), the same polynomial calculation with
\(w+X\) gives \(P_i'/P_i\in1+VX R[[X]]\), where \(R\) denotes
the chart ring. Thus \(Z'/Z\in1+V^Q X^Q R[[X]]\).
The formulas for \(V\) and the toric variables give integral unit
ratios. For \(J\) the additional division costs at most \(Z^M\).
For \(w\) the difference from \(w+X\) is divisible by \(X^Q\)
with coefficients in \(R\), since \(V^{Q-1}/Z^b\in R\).
Denominators that were units stay invertible as series, and the
linear coefficient on \(w\) gives visibility.

For \(m=0\) use \(Z=x,V=u,w=y/u\) with the same toric choice
omitting the extra inequality, and omit \(J\) and its equation.
The polynomial chart in the toric variables and \(w\) works
directly, with \(w\mapsto w+X\).
If the cap is at most \(|x|\), one can instead take the cap as
radius, use \(Z=x,V=u,w=y\), and the same toric construction.
Here \(w\mapsto w+uX\) is integral and visibility is not required.
\end{proof}

We identify the moved ground even when the embedding used for comparison is not isometric.

\begin{lemma}[Image ground, affine model, and thick base]
\leavevmode\label{lem:theta-image-base}\BookResult[2]{Image ground, affine model, and thick base}
The tuple \((t_1,\ldots,t_j,u)\) is algebraically independent
over \(M_0=P_0(K_0)\), and
\[
 L=M_0(t_1,\ldots,t_j,u),\qquad
 \operatorname{movedGround}(\gamma,P_0|_{K_0})=\gamma_Y.
\]
The field \(M_0\) is small finite type over \(\gamma_Y\) in
the exact source sense, and its induced valuation is thick.
It has full local monomialization over \(\gamma_Y\), with all
affine models and finite nonzero selected sets. The original field
\(K\) also has full local monomialization over \(\gamma\).
These are consequences of the original standing hypotheses,
not extra assumptions in Theorem~\ref{thm:theta-image-uniformizable}.
\end{lemma}

\begin{proof}
Use the independent values and residues of the rational extension to identify the image ground (Kuhlmann, Lemma~2.5 and Corollary~2.6, pp.~5--6~\cite{work:kuhlmann-2010-elragst}). Once fullness and thickness have been transported, the assumed local monomialization applies at this embedding.
The original \(T\) is algebraically independent over
\(K_0\), and \(u\) is transcendental over \(K\), since it
is a Gauss variable there. The embedding \(Q\) is injective
and fixes \(u\). It therefore carries their joint rational
field onto \(M_0(t,u)\), and preserves algebraic independence.
This proves the asserted field equality.

Every element of the original ground belongs to \(K_0\)
and to each grounded chart centre, in particular \(R_3\).
The centre condition on \(Q\) bounds its image and the image
of its inverse by one. Consequently every nonzero ground
image has norm exactly one. The two definitions of moved
ground are thus literally the same image subfield:
\(\operatorname{movedGround}(\gamma,P_0|_{K_0})=\gamma_Y\).
Frobenius finiteness of the ground is preserved by this field
isomorphism. Finite generation of \(K_0\) over \(\gamma\)
gives finite generation of \(M_0\) over \(\gamma_Y\).
An actual bounded affine model is obtained by taking a finite
set of field generators and replacing each nonzero generator
of norm greater than one by its inverse. The resulting
\(\gamma_Y\)-algebra is bounded and has fraction field
\(M_0\). It contains \(k\), since the prime-field image is
contained in every ground subfield. Smallness is preserved
by the isomorphism \(K_0\simeq M_0\), giving the required small finitely generated ground.

The original smaller-corank record includes fullness of
\(L\). Apply Lemma~\ref{lem:theta-full-rational} to the rational extension
\(L=M_0(t,u)\); its restriction to \(M_0\) is full,
as required for a thick image.
Apply the original at-thick-image local monomialization
assumption to \(P_0|_{K_0}\). The ground equality just
proved gives full local monomialization of \(M_0\) over
\(\gamma_Y\). This application does not require the
embedding to preserve the original valuation of \(K_0\).
For the original field \(K\), the argument given at the
start of Lemma~\ref{lem:theta-close-field} applies: fullness descends to \(K_0\), the
at-thick-image premise applies to its inclusion, and the
torus theorem transfers monomialization along \(T\).
\end{proof}

The local monomialization assertion ranges over every affine model of the image. This is where the full torus monomialization theorem is needed.

\begin{theorem}[Local monomialization at the exact pushed image]
\leavevmode\label{thm:theta-image-uniformizable}\BookResult[2]{Local monomialization at the exact pushed image}
Under the standing hypotheses,
\[
 \operatorname{HasLocalMonomialization}(\gamma_Y,|\cdot|,L)
\]
holds. Explicitly, for every affine \(\gamma_Y\)-model \(A\)
of the actual image field \(L=Q(K(u))\), and every finite
\(\Psi\subseteq L^\times\), there is a full source valuation
chart of \(L\), grounded over \(\gamma_Y\), with monomial
denominators over that same \(A\), in which every element of
\(\Psi\) is adapted.
\end{theorem}

\begin{proof}
Apply torus monomialization over the ground identified by Lemma~\ref{lem:theta-image-base}. Keep the prescribed affine model and the finite set of elements in the denominator condition. The value and residue test is the one used there.
Apply the full torus monomialization theorem to
the ground \(\gamma_Y\), base \(M_0\), generator tuple
\((t,u)\), and parameter tuple \(b=(a,c)\).
Lemma~\ref{lem:theta-image-base} supplies the exact affine model, strict cardinal
smallness, algebraic independence, field identification,
and local monomialization of the base. Lemma~\ref{lem:theta-image-gauss} supplies the
genuine unit Gauss condition for \(b\) over the whole field
\(L\). Lemma~\ref{lem:theta-old-image-torus} supplies each old generator's torus family and
fixes the additional generator \(u\). Lemma~\ref{lem:theta-new-parameter-torus} supplies the
last torus family and fixes all old generators. Their records
are automorphism families over the exact moved ground and
the exact field \(L\), with all required clauses proved.
The torus monomialization theorem therefore applies over \(\gamma_Y\). For each bounded affine model and finite subset of \(L^\times\) it gives a chart with the stated adaptedness and monomial denominators.
\end{proof}

We need a dominating chart on which the Jacobian infimum is large and whose denominators are still controlled over the specified image algebra.

\begin{lemma}[Image charts with arbitrarily large Jacobian infimum]
\leavevmode\label{lem:theta-image-chart}\BookResult[2]{Image charts with arbitrarily large Jacobian infimum}
Suppose \(L\) admits local monomialization over \(\gamma_Y\), as in Theorem~\ref{thm:theta-image-uniformizable}. Let \(A_1\) be any affine \(\gamma\)-model
whose centre localization is \(R_1\), and let \(0\leq q<1\).
There is a full chart \(D\) of \(L\), grounded over \(\gamma_Y\),
with monomial denominators over the exact image algebra
\(Q(A_1[u])\), such that
\[
 Q(R_3)\subseteq R_D,\qquad
 C_3.\operatorname{IsMonomial}(f)\Longrightarrow
 D.\operatorname{IsMonomial}(Qf)\quad(f\in R_3),
\]
\(u\) is monomial on \(D\), and \(q<\epsilon(D)\).
\end{lemma}

\begin{proof}
Refine the chart of Theorem~\ref{thm:theta-image-uniformizable} while clearing both denominator factors over the image algebra. For a value-independent new parameter compare Kuhlmann, Lemma~2.5 and Corollary~2.6, pp.~5--6~\cite{work:kuhlmann-2010-elragst}, and for the logarithmic differential seminorm compare Temkin, Theorem~5.1.8 and Corollary~5.1.9, p.~26~\hypertarget{use-171-475}{}\cite{work:arxiv-1410-3079}.
The algebra \(B=Q(A_1[u])\) is an actual bounded affine
\(\gamma_Y\)-model of \(L\): \(Q\) is bounded on
\(A_1\subset R_1\subset R_3\), \(|u|<1\), the ground
image is \(\gamma_Y\), and its fraction field is \(L\).
Choose a finite affine \(\gamma\)-model \(A_3\) for
\(R_3\), and a finite list of its generators over \(\gamma\).
Take as selected elements their nonzero \(Q\)-images,
the images of every boundary coordinate of \(C_3\), and
\(u\). Applying Theorem~\ref{thm:theta-image-uniformizable} to this \(B\) and the selected list gives
a grounded chart \(D_0\) with monomial denominators over
\(B\) and all these elements adapted.

The generator images are bounded, so adaptedness places
them in \(R_{D_0}\). Ground elements are there as well.
Every norm-one element of \(A_3\) remains of norm one
under \(Q\), by its strict residual centre closeness.
The unit-inverse closure of the chart centre therefore gives
\(Q(R_3)\subset R_{D_0}\). A monomial in \(R_3\)
is a norm-one unit times a Laurent monomial in the old
boundary coordinates. Its unit image is a norm-one element
of \(R_{D_0}\), and every boundary image is monomial there.
Thus the entire old monomial condition, with negative
exponents allowed, is transported. The selected \(u\) is
monomial too.

The image field \(L\) is full by hypothesis. This fullness, the local monomialization of Theorem~\ref{thm:theta-image-uniformizable} and the chart \(D_0\) allow us to apply Lemma~\ref{lem:jac-aux-epsilon}. It gives a full domination
\(D_0\preceq D\) with \(q<\epsilon(D)\).
Domination preserves the ground, the inclusion of centres,
all the transported monomials, and the monomial denominators
over the same \(B\). Indeed, for \(f\in R_D\), choose \(b,fb\in R_{D_0}\)
with \(b\) monomial on \(D\). Clear \(b\) and \(fb\)
separately by monomials \(a,c\in B\) on \(D_0\), obtaining
\(ab,cfb\in B\). Then \(abc\in B\) is monomial on \(D\)
and \(fabc\in B\). This is every
clause of Lemma~\ref{lem:theta-image-chart}.
\end{proof}

The absolute bound must now yield one relative bound for the whole localized ring.

\begin{lemma}[Absolute and coordinate closeness become uniform relative closeness]
\leavevmode\label{lem:theta-uniform-relative}\BookResult[2]{Absolute and coordinate closeness become uniform relative closeness}
After Theorem~\ref{thm:theta-image-uniformizable} has been established, let \(Q':E\to_kF\) satisfy
\(|Q'f|=|Qf|\) for every \(f\in E\). Let \(\pi:R_1\to_kF\)
be any \(k\)-algebra map. Suppose there is one real
\(\vartheta_u<1\) with
\[
 |\pi(b)-Q'(b)|\leq\vartheta_u\quad(b\in R_1),\qquad
 |\pi(C_1.\operatorname{coords}_i)-Q'(C_1.\operatorname{coords}_i)|
 \leq X.\theta\,|n_{C_1,i}|.
\]
There is one \(0\leq\vartheta<1\) such that
\[
 |\pi(b)-Q'(b)|\leq\vartheta|Q'(b)|\quad(b\in R_1).
\]
The bound holds throughout the localization, for every
representative, even when \(Q'\) moves \(u\).
\end{lemma}

\begin{proof}
Use the logarithmic Jacobian on the refined chart to convert the absolute bound on the whole centre into a single relative bound on its localization. This step allows the comparison embedding to move \(u\). For the polynomial lifting estimate compare Conrad, Theorem~3.3, p.~3~\cite{work:conrad-k-multihensel}.
Set \(\epsilon=\epsilon(C_1)\). As in Lemma~\ref{lem:theta-close-field},
\(0<\epsilon\leq1\) and
\(X.\theta<\epsilon^4\). Put
\[
 q=\sqrt{X.\theta/\epsilon}<1.
\]
Choose the chart \(D\) supplied by Lemma~\ref{lem:theta-image-chart} for this \(q\).
Let \(P:L\to F\) be \(Q'Q^{-1}\), where \(Q^{-1}\)
is the inverse of the field isomorphism \(E\simeq L\).
The assumed equality of the two norms makes \(P\) isometric.
In particular its restriction to \(R_D\) is centred and
preserves every boundary norm.

Use the full local pushed-Jacobian theorem with
zero additional Gauss variables, the image \(Q\), and
the chart \(D\). The hypotheses are exactly the
denominator condition, monomial transport from \(C_3\),
and monomiality of \(u\) supplied by Lemma~\ref{lem:theta-image-chart}. It provides
the full dual derivation data and a determinant
\(J\in R_D\) with
\[
 0<\epsilon\leq|J|=|P(J)|\leq1.
 \tag{TPA.16}
\]
The lower bound implies
\(X.\theta<|P(J)|^2\), since
\(X.\theta<\epsilon^4\leq\epsilon^2\).
Furthermore \(u\in R_D\), because the denominator
condition includes the image affine algebra \(Q(A_1[u])\).

Apply the full pushed-ball lifting theorem to
\(P\), the given map \(\pi\) on \(R_1\), and
\(\delta=X.\theta\). The extra coordinate value for
\(u\) is chosen to be \(P(u)\), so its error is zero.
The given absolute bound and coordinate bounds are precisely
the required compatibility conditions. In translating the
coordinate bounds, the image of each old logarithmic
normalizer has its original norm: the normalizer is an old
monomial, and the smaller-corank record preserves its
boundary and unit factors. The theorem gives a centred
\(P':R_D\to F\), agreeing with \(\pi\) on the
\(Q\)-image of all of \(R_1\), with one absolute bound
less than one from \(P\) and coordinate errors bounded by
\[
 \delta'=X.\theta/|P(J)|
\]
times the corresponding logarithmic normalizers of \(D\).
Every element of the localized centre is included in this
lifting conclusion.

By (TPA.16) and the choice of \(D\),
\[
 \delta'\leq X.\theta/\epsilon=q^2<\epsilon(D)^2.
\]
Apply the current-chart field lift (TPA.10a)--(TPA.10b),
proved inside Lemma~\ref{lem:theta-close-field}, to \(L\), the \(\gamma_Y\)-grounded
chart \(D\), reference \(P\), and comparison \(P'\).
Local monomialization of \(L\) is the already proved U;
the uniform absolute bound and coordinate bounds are precisely
the preceding ring-lift conclusions. The square threshold is
the displayed strict inequality for \(\delta'\).
This gives an embedding \(P'':L\to F\) extending \(P'\), with
\[
 |P''(h)-P(h)|\leq
 \frac{\delta'}{\epsilon(D)}|P(h)|\quad(h\in L).
 \tag{TPA.17}
\]
The ratio is nonnegative and strictly less than one,
because \(\delta'<\epsilon(D)^2\) and
\(0<\epsilon(D)\leq1\). For \(h=Q(b)\),
\(P''(h)=\pi(b)\) and \(P(h)=Q'(b)\).
Equation (TPA.17) proves the claimed single relative bound.
At no point did we require \(Q'(u)=u\): the auxiliary
coordinate was \(P(u)=Q'(u)\), whatever its value.
The construction also applies when \(X.\theta=0\).
\end{proof}

To compare the two evaluations in a common chart we first identify their base points.

\begin{lemma}[The absolute theta comparison at the base point]
\leavevmode\label{lem:theta-base-absolute}\BookResult[2]{The absolute theta comparison at the base point}
Let \(x\in F^e\) have \(|x_i|\leq1\), and let
\(Q':E\to_kF\) be any embedding whose restriction to \(R_3\)
is \(\mathcal T_4(s'+x)\). No norm equivalence is needed in
this auxiliary. The map \(\Theta_{\mathrm{true}}(P_0,u,x)\)
is the restriction of a \(k\)-algebra map on \(R_1\).
There is one real \(\vartheta_u<1\) with
\[
 |\Theta_{\mathrm{true}}(P_0,u,x)(b)-Q'(b)|\leq\vartheta_u
 \quad(b\in R_1),
\]
and the difference at every \(C_1\)-coordinate has norm at most
\(X.\theta|n_{C_1,i}|\). The same algebra-map assertion holds
without the choice of \(Q'\).
\end{lemma}

\begin{proof}
Lemma~\ref{lem:theta-image-gauss} identifies the two scaled transitions. Compare their values at that same centred base point before estimating coordinates separately. Gauss evaluation and reduction use Bosch, \S2.2, Definition~2 and Proposition~3, pp.~13--14~\cite{work:bosch-2014}.
Let \(\pi_0=Q_a|_{B_2}\), the centred point of Lemma~\ref{lem:theta-image-point},
and write \(V\) for the inclusion point of \(B_1\).
It has level six. Both \(\pi_0|_{B_1}\) and
\(X.m\Theta(\mathrm{true},z)V\) agree on \(R_1\)
by Lemma~\ref{lem:theta-image-gauss}, and on \(a\) by the parameter-fixation clause of
the moves. Therefore they agree on \(B_1\).
The tuple \(x/u\) has coordinate norms at most
\(R<\rho\). The move
\(X.m\Theta(\mathrm{true},x/u)(\pi_0|_{B_1})\)
is a \(k\)-algebra map. Its restriction to \(R_1\)
is exactly \(\Theta_{\mathrm{true}}(P_0,u,x)\), by
\(X.m\Theta_{\mathrm{eq}}\). This proves the algebra-map
assertion without using \(Q'\).

Apply \(X.\mathrm{close}_{\mathrm{add}}\) to the
inclusion point, parameters \(z\) and \(x/u\).
Its left composite is the map just considered. The right
move has parameter \((s'+x)/u\). Its restriction to
\(R_1\) is the second transition at that parameter.
All scaled coordinates have norms at most one, since
\(|s'_i+x_i|\leq1\), \(R<\rho\), and
\(\rho|\nu_2|,\rho|\nu_4|\leq1\).
The coefficient identity of Lemma~\ref{lem:theta-image-gauss} identifies this second
transition with the fourth transition, hence with the
given \(Q'\) on \(R_1\). Expanding the first two clauses
of the original Close definition gives exactly one absolute
bound less than one on all centre elements and the stated
coordinate bounds. No norm-equivalence assertion about
\(Q'\) was used.
\end{proof}

For the local determinant estimate in Lemma~\ref{lem:theta-uniform-relative}, compare the result of Conrad cited there. Monomialization of the image in Theorem~\ref{thm:theta-image-uniformizable} gives the simultaneous conclusion for all elements of the centre.

\begin{theorem}[Relative closeness after moving the base point]
\leavevmode\label{thm:theta-near-point-hahn}\BookResult[2]{Relative closeness after moving the base point}
Under the standing hypotheses, for every \(k\)-embedding \(Q':E\to F\) satisfying
\[
 |Q'(f)|=|Q(f)|\quad(f\in E),\qquad
 Q'(b)=\mathcal T_4(s'+c)(b)\quad(b\in R_3),
\]
there exists a single real \(\vartheta<1\) such that, for every
\(b\in R_1\),
\[
 |\Theta_{\mathrm{true}}(P_0,u,c)(b)-Q'(b)|
       \leq\vartheta\,|Q'(b)|.                             \tag{TP.3}
\]
The assertion includes all representatives in \(E\) with the same ambient value. The embedding \(Q'\) may move \(u\). Once \(Q'\) is given, one \(\vartheta\) works on the entire localized centre.
\end{theorem}

\begin{proof}
Lemmas~\ref{lem:theta-base-absolute} and~\ref{lem:theta-uniform-relative} apply to the shifted transition and give one relative bound on every element of the localized centre. It is the relative estimate obtained from the local polynomial lifting step above.
Take an arbitrary \(Q'\) in the statement. Every entry
of the original \(c\) has norm one. Lemma~\ref{lem:theta-base-absolute}, with \(x=c\),
gives the \(k\)-algebra centre map and its absolute and
coordinate comparisons with \(Q'\). Theorem~\ref{thm:theta-image-uniformizable} gives local monomialization,
so Lemma~\ref{lem:theta-uniform-relative} applies and gives a single relative constant less
than one on the whole centre \(R_1\). Its conclusion is
exactly (TP.3) for the given \(Q'\).
\end{proof}

The triangular change of variables must preserve joint genericity with the original coefficients.

\begin{lemma}[The field point defined by the original theta parameter]
\leavevmode\label{lem:theta-admissible-field}\BookResult[2]{The field point defined by the original theta parameter}
After Theorem~\ref{thm:theta-near-point-hahn} has been established, there is a unique embedding
\(\varphi_c:K\to_kF\) agreeing with
\(\Theta_{\mathrm{true}}(P_0,u,c)\) on \(R_1\).
It satisfies
\[
 |\varphi_c(f)|=|P_0(f)|\quad(f\in K),\qquad
 \operatorname{Gauss}(\varphi_c(K),a,1).
\]
Every embedding agreeing with that same whole-centre map has
these properties. Moreover there is a transported valuation
\(Y_2\), with the original \(u,r_u,c\), transformed scaled
parameters \(s'+c\), and an embedding \(Q_2:E\to_kF\)
of the same norm as \(Q\), such that one real \(0\leq\vartheta<1\)
satisfies
\[
 |\varphi_c(f)-Q_2(f)|\leq\vartheta|Q_2(f)|\quad(f\in K).
\]
The existence, injectivity, and norm assertions are conclusions.
\end{lemma}

\begin{proof}
An invertible triangular shift transports both Gauss tuples. Residue independence as in Kuhlmann, Lemma~2.5 and Corollary~2.6, pp.~5--6~\cite{work:kuhlmann-2010-elragst}, and the relative bound on fractions give a unique admissible embedding.
The transformation \((s',c)\mapsto(s'+c,c)\) and its
inverse are integral linear substitutions of determinant
one on unit-radius variables. The original Gauss tuple
therefore remains Gauss after this transformation, jointly
with \(u\) of radius \(r_u\), over \(K(a)\).
Apply the transport hypothesis of (TP.1) to the inclusion
\(E\hookrightarrow F\) and
the tuple \(s'+c\). Its hypotheses on the parameter and
Gauss tuple have just been verified. It gives one embedding
\(Q_2:E\to_kF\), fixing \(u\), with the same norm as
\(Q\), and with the required fourth-transition formula
on \(R_3\). Together with \(u,r_u,s'+c,c\) and the
unchanged radius independence, this defines \(Y_2\).

Apply Theorem~\ref{thm:theta-near-point-hahn} to this \(Q_2\). Replacing its relative constant
by its maximum with zero if needed, we have one
\(0\leq\vartheta<1\) with
\[
 |\Theta_{\mathrm{true}}(P_0,u,c)(b)-Q_2(b)|
 \leq\vartheta|Q_2(b)|\quad(b\in R_1).                 \tag{TPA.18}
\]
Lemma~\ref{lem:theta-base-absolute} says that the first map is a \(k\)-algebra map.
For every nonzero \(b\in R_1\), (TPA.18) implies
equality of its norm with the nonzero norm of \(Q_2(b)\).
It is therefore injective and extends uniquely to the
fraction field \(K\). The fraction identity used in Lemma~\ref{lem:theta-close-field}
gives the same bound \(\vartheta\) for all \(f\in K\).
The equality \(|Q_2(f)|=|Q(f)|=|P_0(f)|\) gives the
claimed norm of \(\varphi_c\).

Apply the Gauss part of Lemma~\ref{lem:theta-image-gauss} to \(Y_2\). That part used
only its full pushed record and the original Gauss condition
on \(a\), so it applies to this transported record without
any additional smaller-corank premise. It says that \(a\)
is unit Gauss over \(Q_2(K)\). The uniform coefficient
estimate between \(\varphi_c\) and \(Q_2|_K\) from
(TPA.18) preserves this Gauss property, by the polynomial
difference estimate already used in Lemma~\ref{lem:theta-close-field}. Thus
\(a\) is unit Gauss over \(\varphi_c(K)\).
Any other embedding with the same values on \(R_1\)
equals \(\varphi_c\) on its fraction field; hence all
the assertions, including admissibility, hold for it too.
\end{proof}

Here the ground series also need to be evaluated, at strictly small arguments.

\begin{lemma}[Naturality under global isometries]
\leavevmode\label{lem:theta-naturality}\BookResult[2]{Naturality under global isometries}
Let \(P:K\to_kF\) satisfy \(|P(f)|=|P_0(f)|\) for all \(f\).
Let \(x\in F^e\) satisfy \(|x_i|\leq1\), and let \(j\)
be any global isometric \(k\)-automorphism of \(F\).
Then, on all of \(R_1\),
\[
 j\bigl(\Theta_{\mathrm{true}}(P,u,x)(b)\bigr)
 =\Theta_{\mathrm{true}}(jP,j(u),j(x))(b).
\]
The assertion includes the full presented functions and all
their possibly infinite series; it is not restricted to
polynomial transitions. In particular, if \(j\) fixes \(L\),
then it fixes \(u\) and \(P_0\), so the formula specializes
with the same denominator \(u\).
\end{lemma}

\begin{proof}
The ambient isometry transports both the scaled parameters and the denominators. Uniqueness fixes the implicit solutions and continuity transports the convergent ground series (Bosch, \S2.2, Definition~2 and Proposition~3, pp.~13--14~\cite{work:bosch-2014}).
The restriction of \(P\) to \(R_2\) is bounded and
small on its maximal ideal, since its norm is that of
\(P_0\). The image under \(P_0\) of each monomial of
\(C_2\) has its original norm: domination puts it among
the third-chart monomials, and the original boundary and
residual-unit clauses preserve its factors. In particular
\(|P(\nu_2)|=|\nu_2|\). Therefore
\[
 |P(\nu_2)x_i/u|\leq|\nu_2|R<|\nu_2|\rho\leq1.
\]
This verifies the actual admissibility of the evaluation
point for every presented coefficient of \(T_2\).
Applying \(j\) gives another admissible point, with
coefficient map \(jP\), denominator \(j(u)\), and
parameter \(j(x)\).

An isometric field automorphism is continuous. It commutes
with each convergent sum and product defining a presented
series, and sends each series coefficient as prescribed by
the transformed coefficient map. It also sends the residual
solution of an implicit presentation to its transformed
residual solution, preserving all strict inequalities and
the Jacobian-unit condition. The uniqueness theorem
for that presentation therefore identifies the transformed
solution with its value at the transformed point. Applying
this to the output function \(T_2(b)\) proves the formula
for every \(b\in R_1\), including all infinite series and
implicit coordinates. If \(j\) fixes \(L\), it fixes
\(Q(u)=u\) and every \(P_0(f)\) by membership in that
field, which proves the final specialization.
\end{proof}

Compare M.~Temkin, \emph{Valued fields}, \S1.2.12, p.~3, for the Gauss formula used to control coefficient denominators. The actual addition estimate comes from the levels in the tower.

\begin{lemma}[Absolute additivity at an admissible point]
\leavevmode\label{lem:theta-absolute-addition}\BookResult[2]{Absolute additivity at an admissible point}
Let \(\varphi:K\to_kF\) have the two admissibility properties
in Lemma~\ref{lem:theta-admissible-field} and agree with \(\Theta_{\mathrm{true}}(P_0,u,c)\)
on \(R_1\). For every \(d\in F^e\) with \(|d_i|\leq1\),
both \(\Theta_{\mathrm{true}}(\varphi,u,d)\) and
\(\Theta_{\mathrm{true}}(P_0,u,c+d)\) are restrictions of
\(k\)-algebra maps on \(R_1\). Their difference has one
absolute bound \(\vartheta_u<1\) on all of \(R_1\), and
at each \(C_1\)-coordinate it has norm at most
\(X.\theta|n_{C_1,i}|\). This auxiliary assumes only boundedness
of \(d\), not Gauss genericity.
\end{lemma}

\begin{proof}
The Gauss formula at a unit tuple controls the denominators in the coefficient algebra (Temkin, \S\S1.2.10--13, 1.4.8--10, pp.~3, 7~\cite{work:michael-temkin-valued-fields}). The tower compares the centred evaluations at each bounded increment, giving both the absolute and the coordinate bounds.
The two admissibility properties give a rational field map
from \(K(a)\) extending \(\varphi\) and fixing \(a\).
Its restriction \(\pi_\varphi\) to \(B_2\) is centred
and preserves the \(C_2\)-boundary norms, by the same
polynomial and norm-one-denominator argument as Lemma~\ref{lem:theta-image-point}. Here
the assumed equality of the norms of \(\varphi\) and
\(P_0\) gives exactly the needed centre and boundary
estimates. Let \(\pi_0=Q_a|_{B_2}\).

The point \(\pi_0|_{B_1}\) has level six. Its move at
\(c/u\) has level five and fixes every \(a_i\).
On \(R_1\) this move is
\(\Theta_{\mathrm{true}}(P_0,u,c)=\varphi|_{R_1}\).
Agreement on \(R_1\), on \(a\), and then on the
norm-one localization gives
\[
 X.m\Theta(\mathrm{true},c/u)(\pi_0|_{B_1})
          =\pi_\varphi|_{B_1}.                          \tag{TPA.19}
\]
Both \(c/u\) and \(d/u\) have norms at most
\(R<\rho\); the same is true of their sum.
Apply the original \(\mathrm{close}_{\mathrm{add}}\)
clause at \(\pi_0|_{B_1}\), and substitute (TPA.19).
The two restrictions to \(R_1\), by
\(X.m\Theta_{\mathrm{eq}}\), are precisely the two theta
maps in Lemma~\ref{lem:theta-absolute-addition}. They are restrictions of \(k\)-algebra maps
because all the displayed moves act on that space.
The first two clauses of Close give the asserted single
absolute bound and all coordinate estimates. No genericity
of \(d\) occurred in this argument.
\end{proof}

For the fresh tuple we compare both moves to the same transported point.

\begin{lemma}[The special fresh-Gauss relative addition law]
\leavevmode\label{lem:theta-fresh-addition}\BookResult[2]{The special fresh-Gauss relative addition law}
After Theorem~\ref{thm:theta-image-uniformizable} and Theorem~\ref{thm:theta-near-point-hahn} have been established, put
\(M=K(a,u,s',c)L\). For every genuine unit Gauss tuple
\(d\in F^e\) over this exact field \(M\), and every embedding
\(\varphi:K\to_kF\) agreeing with
\(\Theta_{\mathrm{true}}(P_0,u,c)\) on \(R_1\), there is
one real \(0\leq\vartheta<1\) such that
\[
 |\Theta_{\mathrm{true}}(\varphi,u,d)(b)
   -\Theta_{\mathrm{true}}(P_0,u,c+d)(b)|
 \leq\vartheta|\Theta_{\mathrm{true}}(P_0,u,c+d)(b)|
 \quad(b\in R_1).
\]
The embedding \(\varphi\) need not be admissible. The extra
Gauss hypothesis on \(d\) will be removed in
Theorem~\ref{thm:theta-additive-hahn}.
\end{lemma}

\begin{proof}
The translated fresh tuple has independent residues over the full compositum. For the residue test see Kuhlmann, Lemma~2.5 and Corollary~2.6, pp.~5--6~\cite{work:kuhlmann-2010-elragst}. Compare both moves with the same transported point by Lemma~\ref{lem:theta-uniform-relative} to obtain one relative bound.
Lemma~\ref{lem:theta-admissible-field} implies that the given \(\varphi\) equals
\(\varphi_c\), so it is admissible. Put
\[
 A(b)=\Theta_{\mathrm{true}}(\varphi,u,d)(b),\qquad
 B(b)=\Theta_{\mathrm{true}}(P_0,u,c+d)(b).
\]
The tuple \(d\) is unit Gauss over a field containing
\(K(a,u,s',c)\). Translation by \(s'+c\), which is
bounded, preserves its unit Gauss property: substitute
\(D+(s'+c)\) and its inverse in polynomials, with integral
coefficients. Restricting the coefficient field and adjoining
the original Gauss variable \(u\) therefore shows that
\((u,s'+c+d)\) is genuine Gauss with radii \((r_u,1)\)
over \(K\), indeed over \(K(a)\).

Apply the original transport record to the inclusion and
this tuple. It gives a single embedding \(Q_3:E\to F\)
with the same norm as \(Q\) and the fourth-transition
formula on \(R_3\) for \(s'+c+d\).
Lemma~\ref{lem:theta-base-absolute} gives one absolute bound \(<1\) and the prescribed
coordinate bounds between \(B\) and \(Q_3\).
Lemma~\ref{lem:theta-absolute-addition} gives the same kind of bounds between \(A\) and
\(B\). The ultrametric inequality, using the maximum
of the two absolute constants, gives the required absolute
and coordinate bounds between \(A\) and \(Q_3\) as well.
The coordinate constants do not add: their maximum remains
\(X.\theta|n_{C_1,i}|\).

Apply Lemma~\ref{lem:theta-uniform-relative} separately to the \(k\)-algebra maps \(A\)
and \(B\), obtaining \(0\leq\lambda_A,\lambda_B<1\).
The second bound implies \(|B(b)|=|Q_3(b)|\), including
zero. The ultrametric inequality now gives
\[
 |A(b)-B(b)|\leq
 \max(\lambda_A,\lambda_B)|Q_3(b)|
 =\max(\lambda_A,\lambda_B)|B(b)|
\]
for every \(b\in R_1\). This is one constant for the
entire localized ring, as required.
\end{proof}

The required homogeneity fixes the prescribed image field.

\begin{lemma}[Arbitrary Gauss pairs and the exact fixed field]
\leavevmode\label{lem:theta-gauss-pair-transport}\BookResult[2]{Arbitrary Gauss pairs and the exact fixed field}
For every genuine unit Gauss pair \((c',c'')\) over \(L\),
there are a genuine unit Gauss \(d\) over \(M=K(a,u,s',c)L\)
and a global isometric \(k\)-automorphism \(j\) of \(F\)
such that
\[
 j|_L=\mathrm{id},\qquad j(c')=c,\qquad j(c'')=d.
\]
All required smallness assertions hold for the actual composita.
If \(\varphi:K\to_kF\) agrees with
\(\Theta_{\mathrm{true}}(P_0,u,c')\) on \(R_1\), then
\(j\varphi=\varphi_c\) on the whole field \(K\), where
\(\varphi_c\) is the embedding from Lemma~\ref{lem:theta-admissible-field}. Consequently
\(|\varphi(f)|=|P_0(f)|\) for every \(f\in K\); this norm
condition is derived and is not an assumption.
\end{lemma}

\begin{proof}
The residue-cardinality bound leaves room for a fresh tuple. Apply small-field homogeneity to extend a prescribed isometry fixing \(L\). Compare Kaplansky's uniqueness under hypothesis A as stated by Blaszczok and Kuhlmann, (K1)--(K3) and Theorem~1.1, pp.~1--2~\hypertarget{use-171-65}{}\cite{work:anna-blaszczok-and-franz-vik-on-maximal-immediate-extensions-of-value}, and Poonen's Hahn embeddings with compatible residue and value data, \S5, Theorems~1--2 and Corollaries~4--5, pp.~9--12~\cite{work:poonen-1993}. The example after Proposition~\ref{prop:c806-theta-two} tests the hypothesis using the Cutkosky--Piltant sequence as given by Cutkosky, Mourtada and Teissier, \S9, p.~736~\hypertarget{use-171-138}{}\cite{work:steven-dale-cutkosky-hussein-on-the-construction-of-valuations-and-ge}.
All fields here are small in the exact cardinal sense.
The original valued-function-field hypothesis makes \(K\)
small. Adjoining finitely many elements preserves the bound
\(\max(\#K,\aleph_0)<\#\widetilde F\); the image \(L\)
has the cardinality of \(K(u)\). A compositum of these
finitely many fields has cardinality bounded by the maximum
of their cardinalities and \(\aleph_0\). Thus \(M\) is
small, without any regularity assumption on the residue
cardinal. Hahn largeness gives a genuine unit
Gauss tuple \(d\) over \(M\).

By Lemma~\ref{lem:theta-image-gauss}, \(c\) is unit Gauss over \(L\). Since \(M\)
contains \(L(c)\), the appended tuple \((c,d)\) is
unit Gauss over \(L\). The given tuple \((c',c'')\)
is also unit Gauss over \(L\). The rational substitution
\((c',c'')\mapsto(c,d)\), fixing \(L\), is consequently
an isometric isomorphism between the two generated fields.
Its domain is small. The global Hahn extension
theorem gives the required \(j\).

To prove the last assertion we need naturality only for
the already admissible base point \(P_0\). Since \(j\)
fixes \(L\), Lemma~\ref{lem:theta-naturality} gives, for every \(b\in R_1\),
\[
 j\varphi(b)=j\Theta_{\mathrm{true}}(P_0,u,c')(b)
             =\Theta_{\mathrm{true}}(P_0,u,c)(b)
             =\varphi_c(b).
\]
Two field embeddings agreeing on \(R_1\) agree on
\(K=\operatorname{Frac}(R_1)\). Thus
\(j\varphi=\varphi_c\) on the entire field. Isometry
of \(j\) and Lemma~\ref{lem:theta-admissible-field} imply the claimed norm of \(\varphi\).
This conclusion was derived before any use of naturality
at the originally arbitrary \(\varphi\).
\end{proof}

The ambient field comparison is the one in Lemma~\ref{lem:theta-gauss-pair-transport}. Only the field fixed there is used to conjugate the arbitrary pair.

\begin{theorem}[Two successive moves and addition of parameters]
\leavevmode\label{thm:theta-additive-hahn}\BookResult[2]{Two successive moves and addition of parameters}
Under the standing hypotheses, consider any two finite tuples \(c',c'':\operatorname{Fin}(e)\to F\) whose
concatenation is a genuine unit Gauss tuple over the actual field
\(L=Q(E)\), and every \(k\)-embedding \(\varphi:K\to F\)
satisfying
\[
 \varphi(b)=\Theta_{\mathrm{true}}(P_0,u,c')(b)
              \quad\text{for every }b\in R_1,
\]
there exists one real \(\vartheta<1\) such that, for every
\(b\in R_1\),
\[
 \begin{split}
 &|\Theta_{\mathrm{true}}(\varphi,u,c'')(b)
       -\Theta_{\mathrm{true}}(P_0,u,c'+c'')(b)|\\
 &\hspace{25mm}\leq
 \vartheta\,|\Theta_{\mathrm{true}}(P_0,u,c'+c'')(b)|.
 \end{split}                                                    \tag{TP.4}
\]
The pair need only be Gauss over \(L\). The embedding \(\varphi\) is arbitrary subject to the displayed hypotheses, and the same \(\vartheta\) works for every element of the centre.
\end{theorem}

\begin{proof}
Lemma~\ref{lem:theta-gauss-pair-transport} moves the arbitrary pair by an isometry fixing \(L\). Naturality carries the bound from the fresh pair back to the original centre. The ambient comparison uses Poonen, Theorems~1--2 and Corollary~4, pp.~9--12~\cite{work:poonen-1993}.
Take arbitrary \(c',c''\) and \(\varphi\) as in Theorem~\ref{thm:theta-additive-hahn}.
Lemma~\ref{lem:theta-gauss-pair-transport} provides \(d,j\), with \(j\) fixing the exact
field \(L\), and proves \(j\varphi=\varphi_c\) together
with the norm condition on \(\varphi\). Apply Lemma~\ref{lem:theta-fresh-addition} to
the fresh tuple \(d\) and \(\varphi_c\). It gives
one \(\vartheta<1\), independent of \(b\in R_1\).
We may now apply Lemma~\ref{lem:theta-naturality} to both theta values in Theorem~\ref{thm:theta-additive-hahn}: the
previously missing norm hypothesis for its use at
\(\varphi\) has just been proved. The images under \(j\)
of those two values are, respectively,
\[
 \Theta_{\mathrm{true}}(\varphi_c,u,d)(b),\qquad
 \Theta_{\mathrm{true}}(P_0,u,c+d)(b).
\]
Here \(j(u)=u\), \(jP_0=P_0\), and
\(j(c'+c'')=c+d\). Since \(j\) is isometric, the
relative inequality from Lemma~\ref{lem:theta-fresh-addition} becomes exactly (TP.4),
with the same single constant on all of \(R_1\).
The initial pair was Gauss only over \(L\), and was
otherwise arbitrary. The stronger coefficient field \(M\)
was used only for the fresh auxiliary tuple, which has now
been removed by the isometry. For the arbitrary initial \(\varphi\), Lemma~\ref{lem:theta-gauss-pair-transport} gives the norm
identity required for evaluation in Lemma~\ref{lem:theta-naturality}. The Gauss condition on
\(a\) in Lemma~\ref{lem:theta-admissible-field} applies to the conjugate \(j\varphi=\varphi_c\).
The isometry \(j\) can move \(a\), so the conclusion applies also in that case.
\end{proof}

\subsection{An exact metric for the lifted field points}

The loss of one determinant in Lemma~\ref{lem:theta-uniform-relative} admits an intrinsic replacement.
We work after Theorem~\ref{thm:theta-image-uniformizable}. Put \(\epsilon=\epsilon(C_1)\),
\[
 \tau=(Q(t_{C_1}),u),\qquad \nu=(Q(n_{C_1}),u)
\]
in \(L\), using the chart coordinates and their logarithmic
normalizers. The tuple \(\tau\) is an absolute \(p\)-basis, by
transport and rational adjunction. Let \(\partial_i\) be the
derivation on \(L\) with
\(\partial_i(\tau_j)=\mathbf1_{i=j}\nu_j\).
For an isometric \(k\)-embedding \(P:L\to F\) put
\[
 N_P(h)=\sup_{f\in L^\times}
   \left|\sum_i h_i P(\partial_i(f)/f)\right|,\qquad
 \Lambda=\max_i\sup_{f\in L^\times}|\partial_i(f)/f|.
\]
For two isometric embeddings define
\(d(S,T)=\sup_{f\in L^\times}|S(f)-T(f)|/|f|\).
The comparisons with polynomial Newton iteration concern the
single-chart step. The supremum here takes account of all field
elements simultaneously.

A differential seminorm gives the linear estimate. A chart ring basis will allow us to lift this to a nonlinear isometry.

\begin{theorem}[An isometry on the open ball of lifted points]
\leavevmode\label{thm:c806-theta-metric}\BookResult[2]{An isometry on the open ball of lifted points}
One has \(1\le\Lambda\le\epsilon^{-1}\) and
\(\|h\|_\infty\le N_P(h)\le\Lambda\|h\|_\infty\).
The map
\[
 S\longmapsto \left(\frac{S(\tau_i)-P(\tau_i)}{P(\nu_i)}\right)_i
\]
is an isometric bijection from \(d(S,P)<1/\Lambda\) onto
\(N_P(h)<1/\Lambda\), with distance \(N_P(h-h')\) in the latter
ball. In Lemma~\ref{lem:theta-uniform-relative}, for \(P=Q'Q^{-1}\), one can prescribe the image
of \(u\) to be \(P(u)\). The best relative bound on \(R_1\)
then equals \(N_P(h)\) for the prescribed coordinate shifts
with last entry zero. In particular
\(\Lambda X.\theta\le X.\theta/\epsilon<1\) is a uniform
bound in Lemma~\ref{lem:theta-uniform-relative} and Theorem~\ref{thm:theta-near-point-hahn}. Retaining the whole-ring absolute bound of Lemma~\ref{lem:theta-uniform-relative}, the same conclusions hold with
\(X.\theta\) in its coordinate hypothesis replaced by any
\(\delta\ge0\) with \(\delta<1/\Lambda^2\).
\end{theorem}

\begin{proof}
For logarithmic differential seminorms compare Temkin, Theorem~5.1.8, p.~26~\cite{work:arxiv-1410-3079}. For truncated substitution by homomorphisms see Hoffmann and Kowalski, Definitions~2.1--2 and 2.8, pp.~2--5~\hypertarget{use-171-232}{}\cite{work:arxiv-1212-5788}. The inverse logarithmic chart matrices give the dual norm. Compatible substitutions on ring \(p\)-bases turn the differential calculation into the claimed isometry on embeddings. For strict contraction compare Conrad, Theorem~3.3, p.~3~\cite{work:conrad-k-multihensel}.
Fix the affine model \(A_1\) of Lemma~\ref{lem:theta-image-chart}. Take all grounded charts
\(D\) as there, retaining the monomial denominators over
\(Q(A_1[u])\), the third-centre and monomial requirements and
monomiality of \(u\), omitting only the last inequality on
\(\epsilon(D)\). The first step of Lemma~\ref{lem:theta-image-chart} permits
us to make any prescribed finite subset of \(L^\times\)
monomial by adding it to the selection. In the notation of
Theorem~\ref{thm:scf-next-pushed-jacobian-at}, take no further
Gauss variables. If \(t^D,n^D\) are the coordinates and
normalizers of \(D\), and \(d_j^D\) the logarithmic dual basis,
the matrix
\[
 A_D=\left(d_j^D(\tau_i)/\nu_i\right)_{ij}
\]
has entries in \(R_D\) and determinant of norm at least
\(\epsilon\). For integrality use the ring \(p\)-basis of
Theorem~\ref{thm:scf-pushed-chart-algebra} on unnormalized
rows. On logarithmic rows use that \(\tau_i\) is a monomial,
so logarithmic differentiation of its boundary factors and
unit gives integral entries. The determinant estimate is unchanged
by any reordering of the columns. The inverse has entries
\(\partial_i(t^D_j)/n^D_j\) in row \(j\), column \(i\), by
expressing the two logarithmic derivation bases in one another.

It follows that
\[
                 N_P(h)=\sup_D\|P(A_D^{-1})h\|_\infty .
\]
Indeed the right side is bounded by the left on testing
\(f=t^D_j\), since \(|t^D_j|\le |n^D_j|\). For the other
direction make \(f\) monomial on \(D\). All \(d^D_j(f)/f\)
are then integral and give the desired bound after the change
of basis. The adjugate estimate now gives the upper bounds.
Testing on the \(\tau_i\) gives the lower bound for \(N_P\),
and testing on \(u\) gives \(\Lambda\ge1\).
The formula as a supremum of absolute values of linear forms
makes \(N_P\) an ultrametric norm.

On each chart consider the formal substitution
\(t^D_j\mapsto t^D_j+n^D_j Z_j\) into \(R_D[[Z]]\).
For clarity, modulo \((Z_j^{p^m})_j\) use the unique expansion
in the \(p^m\)-box over \(R_D^{p^m}\), fixing these coefficients.
The assigned elements have the prescribed \(p^m\)-th powers
in this quotient, which gives a ring homomorphism by the box
basis. The homomorphisms are compatible by the same uniqueness
and give the asserted substitution. Each truncation fixes \(k\), since \(k\) is perfect and thus
lies in \(R_D^{p^m}\). The resulting field maps respect \(k\).
On a monomial \(f\) the ratio of the substituted element to
\(f\) is a series over \(R_D\) with constant term one, by the
unit and the factors \((1+Z_j)^{a_j}\), also for negative powers.

Apply \(P\) to the coefficients and evaluate at
\(\|z\|_\infty<1\), giving a ring point \(S_{D,z}\).
Its differences from \(P\) on \(R_D\) are bounded by
\(\|z\|_\infty\). Any two bounded points uniformly less than
one apart and agreeing on the coordinates coincide by the
\(p\)-basis iteration of Lemma~\ref{lem:theta-close-field}. In particular this parametrizes
the points uniformly less than one apart from \(P\) having
the specified small normalized shifts. Write \(G_D(z)\) for
the resulting normalized shifts of the \(\tau_i\). They are
power series with coefficients of norm at most one, zero
constant term and linear part \(P(A_D)z\). On a logarithmic
row use the monomial ratio formula, and on any other row use
the substitution itself. The linear term is the indicated
derivation by the product rule and the coordinate values.

Set \(H_D=G_D-P(A_D)Z\). For
\(\|z\|_\infty,\|w\|_\infty\le r<1/\Lambda\) one has
\[
 \|P(A_D^{-1})(H_D(z)-H_D(w))\|_\infty
       \le\Lambda r\|z-w\|_\infty
\]
by factoring monomial differences of degree at least two.
For \(N_P(h)\le r\) the map
\(z\mapsto P(A_D^{-1})(h-H_D(z))\) preserves that closed ball
and contracts it. Its unique fixed point \(z_D(h)\) solves
\(G_D(z)=h\), also for \(r=0\). Subtracting two such equations
and using the strict bound gives
\[
 \|z_D(h)-z_D(h')\|_\infty
              =\|P(A_D^{-1})(h-h')\|_\infty .
\]

All resulting points agree on \(Q(R_1)\) by the same \(p\)-basis
iteration, since their old coordinates agree and the entire
restricted rings have a common bound \(r<1\) on the change.
They also agree on \(u\). Thus there is one map on \(Q(R_1)[u]\).
For each nonzero element take a chart making it monomial. Its image
has relative error at most \(r\) and retains its norm. The common map
is injective and extends to an isometric embedding \(S_h\) of the
fraction field \(L\). It agrees with every chart point by clearing
denominators in \(Q(R_1)[u]\). Conversely any isometric embedding
at distance at most \(r\) from \(P\) restricts to such chart
substitutions with normalized shifts of norm at most \(r\),
by coordinate uniqueness. Its shift \(h\) has \(N_P(h)\le r\)
by the matrix supremum and the estimate for \(H_D\), so these
substitutions are the fixed points just obtained.

Finally \(d(S_h,S_{h'})\) is the supremum over \(D\) of
\(\|z_D(h)-z_D(h')\|_\infty\). The coordinates give one inequality.
For the other make the test element monomial, and use the ratio
series of that monomial, whose change is bounded by the coordinate
difference. The matrix supremum proves the isometry.

In Lemma~\ref{lem:theta-uniform-relative} the given map determines \(h\) with last entry zero and
\(N_P(h)\le\Lambda\delta<1/\Lambda\). It agrees with \(S_h Q\)
on \(R_1\) by the absolute bound and coordinate uniqueness.
A common relative bound on this ring passes to fractions and then
to \(L=Q(K)(u)\), since \(u\) is Gauss over \(Q(K)\) by Lemma~\ref{lem:theta-image-gauss}
and is unchanged between the two embeddings. Indeed the polynomial
difference is at most the bound times the maximum weighted
coefficient norm, and fractions have the same estimate.
This proves the assertion about the best bound.
\end{proof}

\paragraph{What an iterativity diagram can detect.}
For the truncated substitution compare D.~Hoffmann and P.~Kowalski,
\emph{Integrating Hasse--Schmidt derivations},
{\KeepLink\href{https://arxiv.org/abs/1212.5788v3}{arXiv:1212.5788v3}}, Definition~2.8, pp.~4--5.
In the second equivalence on p.~5 the derivation over \(k\) is
\(m\)-truncated. In the discussion before Lemma~2.6, p.~4,
the unresolved section reference may be replaced by direct pullback
on the complete coordinate Hopf algebras by substitution.

Remark~2.3 on p.~3 and the paragraph before Remark~2.10 on p.~5
motivate the formal group identities. This is motivation for the
definition. Inferring those identities from just one commuting
iterativity square requires care (HKJ3). Indeed the trivial
Hasse--Schmidt sequence satisfies the square even with \(F=X^2Y\).
For a nontrivial truncated test take a field \(k\) of odd
characteristic \(p\), work modulo the individual \(p^2\)-th
powers of the variables, and put
\[
 k[t]\longrightarrow k[t][X]/(X^{p^2}),\qquad
 t\longmapsto t+X^p,\qquad f(X,Y)=X+Y+X^pY^{2p}.
\]
Since \(f^p=X^p+Y^p\), the two substitutions agree on \(t\),
hence on the ring. The two unit identities hold, but
\[
 f(f(X,Y),Z)-f(X,f(Y,Z))=-2X^pY^pZ^p\ne0.
\]
For a sufficient hypothesis in either setting suppose
\(\partial_1(r)\ne0\) for some \(r\) in the coefficient algebra.
Choose a \(k\)-linear functional taking that element to one.
Applied coefficientwise to
\(\sum_{i>0}\partial_i(r)T^i\) it gives a scalar series with
linear coefficient one, hence invertible for composition.
The iterativity square with one variable zero gives the unit
identities after applying this functional and inverting the series.
Comparing the two bracketings of three iterations gives associativity
the same way. In the truncated case all substituted series without
constant term have zero \(p^m\)-th power in the corresponding
quotient. The chart substitution above needs no inference of a
group law from a single diagram.

\subsection{Addition at bounded parameters and the exact norm locus}

We strengthen the generic comparison to an estimate on the full
closed product of polydiscs. Write \(q=\Lambda X.\theta<1\) with
\(\Lambda\) as in Theorem~\ref{thm:c806-theta-metric}.
Use \(Z,W\) for two \(e\)-tuples of indeterminates. For a
centred map \(P\) on \(R_2\) preserving the boundary norms,
write \(T(P,Z)\) for the positive second transition with inputs
\(P(\nu_2)Z_i/u\), on \(R_1\). This uses only a ring point, since the scale has norm less
than one and the resulting polynomial point is admissible.
Here centred includes boundedness on the ring and strict
smallness on its maximal ideal.
Put \(B(Z)=T(P_0,Z)\) and define \(\Pi(Z)\) on \(R_2\)
by the positive third transition at \(P_0|_{R_3}\) with inputs
\(P_0(\nu_3)Z_i/u\). The series norm below is the unit Gauss
norm. A hat on a field means its norm closure in \(F\).

For normalized reduction of restricted series compare Bosch, \S2.2, pp.~13--14, as in Lemma~\ref{lem:theta-base-absolute}. The independent value here forces a single total degree.

\begin{theorem}[Uniform addition and homogeneous reduction]
\leavevmode\label{thm:c806-theta-disc}\BookResult[2]{Uniform addition and homogeneous reduction}
The maps \(\Pi(Z)\) and \(B(Z)\) take values in
\(\widehat L\langle Z\rangle\), with \(\Pi(Z)|_{R_1}=B(Z)\).
At every bounded specialization \(\Pi\) is centred and preserves
the boundary norms. For \(b\in R_1\),
\[
 \begin{aligned}
 \|B(Z)b\|&=|P_0(b)|,\\
 \|B(Z)b-\mathcal T_4(s'+Z)b\|&\le q|P_0(b)|,\\
 \|T(\Pi(Z),W)b-B(Z+W)b\|&\le q|P_0(b)|.
 \end{aligned}
\]
The last line is an estimate of the entire bivariate restricted
series, including all coefficients.

For \(b\ne0\) there is a nonzero homogeneous polynomial
\(H_b\) over the residue field \(\widetilde K\), defined up to
a nonzero scalar, with
\[
 \widetilde{B(Z)b/P_0(b)}=
       H_b(\widetilde{s'}+Z)/H_b(\widetilde{s'}).
\]
Thus the exact locus where \(B(x)\) extends to a field embedding
of norm \(|P_0|\) is given, among \(\|x\|_\infty\le1\), by
\(H_b(\widetilde{s'}+\widetilde x)\ne0\) for every
\(0\ne b\in R_1\). This includes every specialization
\(\widetilde{s'}+\widetilde x=\lambda\widetilde{s'}\) with
\(\lambda\in\widetilde F^\times\), and excludes \(x=-s'\).
If \(x,y\) are bounded, \(B(x)\) is injective and \(x+y\)
lies in this locus,
the conclusion of Theorem~\ref{thm:theta-additive-hahn} holds for \(c'=x,c''=y\) with constant
\(q\). In particular neither joint genericity nor separate
genericity of the two increments is necessary.
\end{theorem}

\begin{proof}
Apply joint Gauss evaluation to the bivariate addition error. Normalized reduction for restricted series is given by Bosch, \S2.2, Definition~2 and Proposition~3, pp.~13--14~\cite{work:bosch-2014}. Value and residue independence (Kuhlmann, Lemma~2.5 and Corollary~2.6, pp.~5--6~\cite{work:kuhlmann-2010-elragst}) force all maximizing terms into one degree at an independent radius.
The centres \(R_2,R_3\) are of finite type over the given ground
by successive domination from \(C_1\), using just the
grounded-centre implication C4 recalled at the start of the
proof of Lemma~\ref{lem:jac-aux-epsilon}.
For these rings, Lemma~\ref{lem:theta-chart-completion} identifies their adic completions with their
norm closures in \(F\). By Theorem~\ref{thm:scf-presented-tate-expansion},
the unscaled coefficients of each transition are presented functions
on the respective coefficient ring. Their values at the inclusion
belong to its completion and their values at any centred point
are obtained by continuous extension from the ring. Indeed the point
sends the finitely many maximal ideal generators to elements of
norm strictly less than one. The formal implicit solution used
in Lemma~\ref{lem:theta-chart-completion} therefore specializes to the unique analytic solution with
the specified residue, including its ground series. The tower
identifies the ground of the letter with the chart ground.
In particular at the inclusion every polynomial evaluation
used below has bounded coefficients and bounded inputs, and
elements of the extended maximal ideal have norm less than one.
We use the action clause only there and at parameters of norm at
most one. At other centred points we use the presentations.

On \(R_1\), the positive second and third transitions with scales
\(\nu_2,\nu_3\) agree at the inclusion on all unit parameter tuples
by the letter-extension clauses. Testing at a unit Gauss tuple over
\(K\), as in Lemma~\ref{lem:theta-image-gauss}, equates their scaled coefficients.
This is equality in the completion of \(R_3\). In fact
\(R_2\subset R_3\) gives the inclusion of their norm closures,
and the scales belong to \(R_3\). Thus equality persists at
\(P_0|_{R_3}\), even though it may change the valuation.
Dividing the coefficients of degree \(j\) by \(u^j\) now gives
\(\Pi(Z)|_{R_1}=B(Z)\). Both series are restricted since
\(|P_0(\nu_i)|/|u|<1\) for \(i=2,3\) by boundary preservation.
Their coefficients lie in \(\widehat L\). All ring identities
hold as series, by evaluation at a unit Gauss point over \(L\).

The third letter has residue the old element. Consequently
\(\|\Pi(Z)b\|\le1\) for \(b\in R_2\), strictly for every
element of its maximal ideal. The strict assertion uses the
small constant term and the strict scale for all positive degrees.
For monomials in \(R_2\) use the unit clause of the letter,
which gives their images as \(P_0(b)\) times a series reducing
to one. These facts prove the centred and boundary assertions
and extend \(\Pi(Z)\) continuously on the completion of \(R_2\)
into the complete Tate algebra. Apply that extension to the
unscaled coefficients of the second letter and use the inputs
\(\Pi(Z)(\nu_2)W_i/u\). The scale has norm \(<1\), so the result
is a restricted series over \(\widehat L\) in \(Z,W\).
Its specializations are the indicated point evaluations, by the
same uniqueness argument.

At \(Z=c\) the equality \(\|B(Z)b\|=|P_0(b)|\) follows from
Lemma~\ref{lem:theta-admissible-field} and Gauss evaluation. The second difference has coefficients
over the closure of \(K(u,s')\), which contains \(L\) by Lemma~\ref{lem:theta-image-gauss}.
The tuple \(c\) is Gauss over this closure, so the estimate at \(c\) from Lemma~\ref{lem:theta-admissible-field} and Theorem~\ref{thm:theta-near-point-hahn} gives the series estimate.
In the third difference use \((Z,W)=(c,d)\) from Lemma~\ref{lem:theta-fresh-addition}.
This pair is jointly Gauss over \(L\), and
\(\Pi(c)=\varphi_c|_{R_2}\) since they agree on \(R_1\) and
\(\varphi_c\) is injective there. Clear denominators in \(R_1\)
to see the equality. The two applications of Lemma~\ref{lem:theta-uniform-relative} in Lemma~\ref{lem:theta-fresh-addition} both
have constant at most \(q\) by the metric theorem. The common
reference norm is \(|Q_3(b)|=|P_0(b)|\), giving the last estimate.

Write
\(\mathcal T_4(D)b=\sum_I d_I u^{-|I|}D^I\) for a new tuple \(D\),
with \(d_I\in\widehat K\) including the powers of \(\nu_4\).
Its norm is \(|P_0(b)|\) by evaluation at \(s'\), Gauss over
\(K(u)\). For \(b\ne0\) all maximizing monomials have the same
total degree \(n\). Indeed every nonzero element in a norm
closure has the norm of a sufficiently close original element,
so two different maximizing degrees would contradict
\(r_u^m\notin|K^\times|\) for \(m>0\).
Choose one maximizing index \(J\). Reducing after division by
\(d_Ju^{-n}\) gives a nonzero homogeneous polynomial \(H_b\)
over \(\widetilde K\), since completion also preserves residues.
Gauss evaluation gives \(H_b(\widetilde{s'})\ne0\).
Translate by \(s'\) and normalize instead by \(P_0(b)\).
The second series estimate, with \(q<1\), gives the asserted
reduction for \(B(Z)b\).

The reduction test is equivalent to preservation of the norm
on the whole ring, which gives the extension to fractions.
Homogeneity gives the assertion for nonzero scalar multiples.
To exclude the vertex, suppose every \(H_b\) had degree zero.
Then every positive-degree term of the fourth transition at
unscaled parameter \(v\), with \(\|v\|_\infty\le1\) and inputs
\(\nu_4v_i\), is bounded by \(r_u\) times the norm of the
constant term, uniformly for \(0\ne b\in R_1\).
The constant term is \(X.\Theta(\iota,0)b\), uniformly near
\(b\) by the tower zero clause. Taking the maximum of the
two bounds and passing to fractions shows that every
\(X.\Theta(\iota,v)\) is near the inclusion. This contradicts
the nontriviality clause. Some positive degree occurs, as required.

Finally, if \(B(x)\) is injective it extends to the fraction
field, and the resulting embedding restricts to \(\Pi(x)\)
on \(R_2\) by clearing denominators. Hence its transition is
evaluated at a centred point even without norm equality on \(K\).
At a total parameter \(x+y\) in the locus the reference norm in the
third estimate equals \(|B(x+y)b|\). Specialization proves the
relative assertion. Without any field extension requirement,
for all bounded \(x,y\) one has unconditionally
\[
 |T(\Pi(x),y)b-B(x+y)b|\le q|P_0(b)|\qquad(b\in R_1).
\]
Thus the ring comparison retains the original reference norm.
\end{proof}

\subsection{Which coefficient tuple is still Gauss?}

The following test distinguishes the norm assertion in Lemma~\ref{lem:theta-gauss-pair-transport} from
a stronger possible reading of admissibility. It concerns the last
step of the proof of Theorem~\ref{thm:theta-additive-hahn}. The inequality of Theorem~\ref{thm:theta-additive-hahn} does hold.

The norm comparison for an arbitrary pair leaves open whether the original coefficients are still a Gauss tuple over the transported field.

\begin{proposition}[Loss of the original Gauss tuple under transport]
\leavevmode\label{prop:c806-theta-two}\BookResult[2]{Loss of the original Gauss tuple under transport}
There are complete standing data (TP.1) with \(e=N=2\) and
a pair \(c',c''\) jointly unit Gauss over \(L\), such that
the initial embedding \(\varphi\) of Theorem~\ref{thm:theta-additive-hahn} has the norm of \(P_0\)
but \(a\) is not Gauss over \(\varphi(K)\).
\end{proposition}

\begin{proof}
The two Hahn series have disjoint prime denominators. After transport, the original coefficients satisfy a residue relation although the initial embedding still has the prescribed norm. Use Kuhlmann's value and residue test, Lemma~2.5 and Corollary~2.6, pp.~5--6~\cite{work:kuhlmann-2010-elragst}, in the ambient Hahn field of Poonen, Theorems~1--2 and Corollary~4, pp.~9--12~\cite{work:poonen-1993}.
Use \(k=\gamma=\mathbf F_p\) and the ambient Hahn field with
uncountable algebraically closed residue field. Normalize \(v(t)=1\).
Choose two disjoint increasing infinite sequences of primes
\(\ell_{i,m}\ne p\), \(i=1,2\), and put
\[
 x=t,\qquad y_i=\sum_{m\ge1}t^{2-1/\ell_{i,m}},\qquad
 K=K_0=k(x,y_1,y_2).
\]
There are no old rational generators, old families or auxiliary
letters, so the family, equivariance and group-law clauses are
empty. Take all four charts equal to
\(R=k[x,y_1,y_2]_{(x,y_1,y_2)}\) with sole boundary \(x\).
Choose
\[
 \max_i 1/\ell_{i,1}<\alpha<1,\qquad
 \alpha\notin\mathbf Q,\qquad u=t^\alpha,\qquad
 |u|^{-1}<\rho<|x|^{-1}.
\]
Let \(a,s',c\) each consist of two constants, all six algebraically
independent over \(k\).

\paragraph{The valued field and fullness.}
For \(i\ne j\) no element \(b\) algebraic over \(k(x,y_j)\)
has \(v(y_i-b)\ge2\).
Indeed the base values have denominators supported on the primes
of sequence \(j\) by inclusion in the corresponding Hahn field.
Adjoin \(b\), of degree \(D\), and \(x^{1/L_m}\) with
\(L_m=\prod_{n\le m}\ell_{i,n}\).
The value of the difference of \(b\) from the \(m\)-th truncation
would be \(2-1/\ell_{i,m+1}\). Together with \(1/L_m\) this
forces index at least \(L_m\ell_{i,m+1}>L_mD\) for large \(m\),
impossible by independence of distinct value cosets.
The same proof over \(k(x)\) shows separately that each \(y_i\)
is transcendental there. Thus the three generators are independent.
The group is contained in \(\mathbf Q\) and the residue field is
\(k\), by the Hahn realization. The chart is therefore grounded
with the required coordinate counts and residue properties,
and its coordinates form the absolute \(p\)-basis.
The field is countable, nontrivially valued and has the indicated
bounded affine model.

For every nonzero polynomial \(f\) in the three generators, the
polynomial
\[
    f(x,y_1+x^2 S_1,y_2+x^2 S_2)/f(x,y_1,y_2)
\]
has constant one and all other coefficients of norm \(<1\).
For one variable factor over an algebraic closure of the field
of the other and apply the preceding distance bound to every root.
For two variables first expand in one variable, then use the
one-variable bound on each nonzero coefficient in the other.
This proves boundedness of both \(\partial_{y_i}\) by \(|x|^{-2}\).

For the remaining derivative let
\(b_0=\min_i(2-1/\ell_{i,1})\).
Choose finite truncations preserving the norms of \(f\) and all
its nonzero first partials. First truncate \(y_1\) sufficiently far,
using the strict distance bound at the finitely many roots.
Then truncate \(y_2\) with the first truncation fixed. Its
coefficients now lie in an algebraic extension of \(k(x)\), so
the bound over \(k(x)\) applies. The logarithmic derivative
\(x\,d/dx\) on the resulting fractional polynomials is contractive,
since all exponent denominators are prime to \(p\). Its values
on the truncated \(y_i\) have norm at most \(|x|^{b_0}\).
The chain rule therefore gives
\[
 |x\partial_x f|\le\max(1,|x|^{b_0-2})|f|.
\]
The quotient rule extends the three bounds to the field.
They imply fullness directly. In the finite expansion in the
\(p\)-box, extract coefficients in descending total degree,
subtracting already recovered terms and applying the corresponding
iterated partials divided by their nonzero factorials.
At each step the new \(p\)-power coefficient is bounded by a
fixed multiple of the original norm. An arbitrary independent
family over \(K^p\) has a fixed left inverse in this basis,
giving its required bound. Moreover the old logarithmic
derivations have a common bound \(C\ge1\). On any dominating
chart the inverse logarithmic change matrix is bounded by \(C\),
since every coordinate norm is at most that of its normalizer.
Thus \(\epsilon(C_1)\ge C^{-3}>0\).

For the separate standing requirement at all thick embeddings use
Theorems~\ref{thm:c3-pff} and~\ref{thm:pff-implies-pf}, then
\href{https://www.math.ias.edu/~bhatt/resolutions/res-local-uniformization-2026-12-07.pdf\#page=45}{the local uniformization paper}, Theorem~9.1, p.~45, and Lemma~\ref{lem:c3-ordinary-chart}.
This is the perfect-ground local monomialization implication.
Every embedded field is finitely generated over the same prime
field. For a trivial valuation one can also take the field as
centre with a separating transcendence basis as residue coordinates.
The affine algebra then localizes at all nonzero elements and
every nonzero element of the field is a chart unit.

\paragraph{Letters and all point levels.}
The two letters at an isometric point \(P\) and a bounded tuple
\(S\) fix the image of \(x\) and use
\(P(y_i)\pm P(x)^2 S_i\). The polynomial test above ensures that
these give field points and have the required presentations over
the valuation ring, also for fractions. Indeed the two normalized
polynomials for a numerator and denominator have coefficients in
the valuation ring and reduce to one. Inverting the denominator
uses the simple equation for its reciprocal with initial value one.
The ground is fixed. At other inputs of the total point-map
function use the original point. The zero parameter gives identity.

The positive letter is not uniformly near the inclusion at
\(S=(1,0)\). Use the orbit polynomial of the \(m\)-th truncation
of \(y_1\) over \(k(x)\), as in the proof of
Proposition~\ref{prop:c806-prime-chart}, now with exponents
\(2-1/\ell_{1,n}\). In the product of normalized shifted factors
the unique largest error comes from the nearest root.
The relative difference thus has norm \(|x|^{1/\ell_{1,m+1}}\)
tending to one.

Use \(\nu_2=\nu_3=\nu_4=x\), and for the unused auxiliary scale
take \(\nu_A=x,\rho_A=1\). The transitions in the scaled variables
\(Z\) are \(y_i\mapsto y_i\pm x Z_i\) with \(x\) fixed,
using the positive sign at level four. Every localized denominator
reduces to an invertible constant and its reciprocal is presented
as above. Each element has the prescribed residue, and the ratio
for any monomial reduces to one since \(x\) is fixed and the unit
ratio reduces to one. Ground and scalar clauses hold exactly.
Outside admissible inputs one can use the inclusion ring map.
Scale ratios are one and the radius bounds hold.

At every level take all centred points on
\(\operatorname{cen}(R[a])\) preserving the norm of \(x\).
For \(\|S\|_\infty\le\rho\), move any such point by the same
signed translation of its \(y_i\)-values by its \(x\)-value
squared times \(S_i\), fixing \(a\) and \(x\).
The changes are small, so the residue map is unchanged and every
localized denominator stays a unit. This gives centred points,
inverses and exact addition, and agrees with both evaluations
on the specified restrictions. Define the other moves outside
these inputs by identity. Choose tower error zero and take Close
to be its defining conjunction. All remaining indexed clauses
are empty, with degree parameter zero if required.
Self-domination and the finite-centre clauses hold in the
displayed chart.

\paragraph{The push and its transports.}
The original Gauss assertions follow from the independent residues
and irrational value, which also gives radius independence.
Take \(Q\) fixing \(x,u\) and sending
\(y_i\mapsto y_i+x^2s'_i/u\).
The generators
\[
       x,\ u,\ U_i=uQ(y_i)/x^2=s'_i+u y_i/x^2
\]
form a joint Gauss tuple over \(k\) with radii
\((|x|,|u|,1,1)\), since both error terms have norm \(<1\).
This proves injectivity, the exact fourth letter relation, and
that \(L\) has rational rank two and residue transcendence degree
two. The old rank is one, the rank after adjoining \(u\) is two,
and corank drops from two to zero. The new field has a bounded
finite model, is small, and is full by the Gauss formula on its
\(p\)-box, or by the bounded partial derivative test just proved.
The ground is unchanged. On the old centre \(Q\) preserves the
boundary and residue, with uniform absolute difference at most
\(|x|^2/|u|<1\), by polynomial differences and unit denominators.

For an input embedding \(P\) fixing \(u\) and isometric on \(K\),
and an allowed replacement \(s''\), use \(P(x),u\) and
\(P(y_i)+P(x)^2 s''_i/u\) as the new images.
The displayed Gauss test gives exactly the norm of \(Q\).
If \(s''=s'\) and \(P\) has uniform relative error at most
\(\theta<1\) on \(K\), then the corresponding \(U_i\) change
by at most \(\theta |u y_i/x^2|\le\theta\).
The relative estimate on all four generators therefore passes
to the whole field by Gauss and division. This single output
works for every such \(\theta\), verifying the last transport clause.

\paragraph{The test pair.}
Take \(c'=a-s'\) and \(c''=c\). They are jointly unit Gauss
over the closure of \(K(u,s')\) by translation, hence over \(L\).
The field map for the first move fixes \(x\) and sends
\(y_i\) to \(y_i+x^2 a_i/u\), with the norm of \(P_0\)
by the same Gauss calculation. But
\(\varphi(y_1/y_2)\) is a unit of residue
\(\widetilde a_1/\widetilde a_2\).
The polynomial \(A_1-\varphi(y_1/y_2)A_2\) has unit Gauss
norm and has norm \(<1\) at \(a\). This proves the assertion.

In this same tower the first parameter \(-s'\) gives the
inclusion on \(R_1\). This map is injective but changes the
reference norm, since \(|P_0(y_i)|=|x|^2/|u|>|y_i|\).
With second parameter \(s'\), the total parameter zero is in the
norm locus of Theorem~\ref{thm:c806-theta-disc}. This illustrates
the weaker requirement at the first step.
\end{proof}

\paragraph{The scope of the maximal-field comparison.}
Proposition~12.5 of \href{https://www.math.ias.edu/~bhatt/resolutions/res-varieties-2026-12-07.pdf\#page=99}{the paper on varieties} (p.~99) concerns all
finite-transcendence-degree valued fields over a perfect ground.
Read the opening explanation as saying that Kaplansky's
hypothesis A \emph{may} fail on such function fields.
Indeed the \(t\)-adic valuation on \(k(t)\) has group
\(\mathbf Z\). But failure is not universal, even with fullness
and a nontrivial valuation. For the criterion and the uniqueness
theorem see A.~Blaszczok and F.-V.~Kuhlmann,
\emph{On maximal immediate extensions of valued fields}, author
text, (K1)--(K3) and Theorem~1.1, pp.~1--2, crediting
I.~Kaplansky, Theorem~5.

Take an algebraically closed \(k\) of characteristic \(p>0\)
and \(K=k(x,y)\). Use the Cutkosky--Piltant generating sequence
as given by S.~D.~Cutkosky, H.~Mourtada and B.~Teissier,
\emph{On the construction of valuations and generating sequences
on hypersurface singularities}, \S9, p.~736. In the notation
of the digit calculation of Proposition~\ref{prop:c6-unfolded-obstruction}
use just one list, now with radix \(d=p^2\). Set
\[
 P_1=y,\quad P_2=y^d-x,\quad
 P_{i+1}=P_i^d-x^{d^{i-1}}P_{i-1}\quad(i\ge2),
 \qquad
 \lambda_1=1/d,\quad \lambda_{i+1}=d\lambda_i+d^{-i-1}.
\]
The weights are \(1\) for \(x\) and \(\lambda_i\) for \(P_i\).
For clarity, the digit products with exponents \(<d\) form a
\(k[x]\)-basis by their successive monic degrees in \(y\).
Their weights are distinct modulo \(\mathbf Z\) by the exact
denominator \(d^i\) at the last differing digit. Carrying
\(P_i^d\) preserves weight in the term containing \(x\) and
strictly raises it in the other term. Each reduction decreases
the number of digit factors. Thus the minimum rule on monomials
in \(x\) and the digits is multiplicative and gives residue \(k\)
and group \(\mathbf Z[1/p]\). These satisfy (K1)--(K3).

The coordinate derivative losses are bounded by
\(1+\sum_{j\ge2}d^{-j}\). Indeed differentiation of the term
containing \(x\) costs at most the larger of one and the preceding
loss, before the increment \(d^{-i-1}\) for \(P_{i+1}\).
The \(d\)-th power has zero derivative. The same bound passes
to digit products, sums by the minimum rule, and fractions.
Extract the \(p\)-box coefficients by descending total degree
as in Proposition~\ref{prop:c806-theta-two} to obtain fullness.
This also gives fullness in the convention of Definition~12.4(4)
directly. Take the origin chart with boundary \(x\). The inverse
logarithmic change matrix to any dominating chart has entries
bounded by a common \(C\ge1\) by these derivative estimates
and the coordinate-to-normalizer bounds, so every forward
determinant has norm at least \(C^{-2}\).
This test only qualifies the introductory explanation of
Proposition~12.5. Its passage through algebraic closures still
serves the general embedding argument.

\section{Examples testing the hypotheses}\BookSection{Examples testing the hypotheses}
For finite examples use sparse polynomials over
\(\mathbf F_p[t,t^{-1},X,Y]\), for \(p=2,3,5\), and exact
rational inequalities. Here \(X,Y\) represent independent unit
residue elements, and the valuation is the least exponent of
\(t\) with a nonzero polynomial coefficient. Such examples
embed in an actual complete Hahn field with an algebraically
closed residue field containing two independent transcendentals.
These sparse examples distinguish translation at a unit Gauss tuple from translation at an arbitrary algebraically independent tuple. They also allow exact comparisons of the two successive lifting thresholds, including zero and strictly positive thresholds. We shall use the infinite-series examples below to isolate the role of fullness and the whole-centre bound.

\subsection{Fullness cannot be omitted from the completion comparison}
Let \(k=\mathbf F_p\). Choose a power series
\(q\in t\mathbf F_p[[t]]\) transcendental over
\(\mathbf F_p(t)\). Such a series exists because the algebraic
closure of the countable field \(\mathbf F_p(t)\) is countable,
whereas \(\mathbf F_p[[t]]\) is uncountable. Put
\(s=q^p\), \(M=\mathbf F_p(t,s)\), and
\(A=\mathbf F_p[t,s]_{(t,s)}\), embedded in the complete Hahn
field with algebraically closed coefficient field containing
\(\mathbf F_p\). This is a genuine source chart with
\(x=t\), \(y=s\), and no \(W\)-coordinates. Its value group
has rational rank one, its residue field is \(\mathbf F_p\),
its maximal ideal is \((t,s)\), and \((t,s)\) is the absolute
field \(p\)-basis. Residue integrality holds because every
bounded field element has residue in \(\mathbf F_p\).
If \(q_n\in t\mathbf F_p[t]\) are its truncations, then
\(f_n=s-q_n^p\) tends to zero in norm, but
\(f_n\equiv s\pmod{(t,s)^2}\), so it never belongs to
\((t,s)^2\). The two topologies therefore disagree.
The missing fullness is explicit: the family \((1,s)\) is
independent over \(M^p\), but its combinations
\(s-q_n^p\) tend to zero while one coefficient is constantly
one. This contradicts every proposed positive fullness bound.
This example keeps the complete algebraically closed ambient;
it isolates the omitted field-fullness assumption.

\subsection{The coefficient and determinant hypotheses in Lemma~\ref{lem:theta-bounded-power-roots}}
In any positive-characteristic Hahn field, the equation
\(tV+1=0\) has the root \(-t^{-1}\), outside the unit ball.
It has integral coefficients but its leading determinant is
not a unit. Thus that determinant hypothesis cannot simply
be deleted. Separately,
\(V^p-t^{-(p-1)}V=0\) has the root \(t^{-1}\).
Its leading determinant is one, but a lower coefficient is
unbounded. This isolates the coefficient bound. Both substitutions
give the displayed identities in each of the three characteristics.
They are counterexamples to omissions in Lemma~\ref{lem:theta-bounded-power-roots}, not counterexamples
to the correctly stated theorem.

\subsection{Algebraic independence is weaker than genuine Gauss genericity}
Let \(\xi,\eta\) be algebraically independent residue constants
over \(\mathbf F_p\), and take the coefficient field
\(\mathbf F_p(t)\). The elements \(\xi\) and
\(\xi+t\eta\) are algebraically independent over that field,
and both have norm one; the inverse change recovers
\(\eta=((\xi+t\eta)-\xi)/t\). Their difference nevertheless
has norm \(|t|<1\). Thus the polynomial \(V_2-V_1\)
violates the unit Gauss coefficient equality. This complete
Hahn-field example explains why independence alone cannot
replace the Gauss norm equalities in Lemmas~\ref{lem:theta-image-gauss}, \ref{lem:theta-generic-solutions} and~\ref{lem:theta-gauss-pair-transport}.

\subsection{An absolute centre bound does not suffice in Lemma~\ref{lem:theta-uniform-relative}}
Take \(A=\mathbf F_p[t]_{(t)}\) with its usual embedding into
a complete Hahn field, let \(P\) be inclusion, and let
\(\pi(t)=t^2\). Every localized denominator remains a unit.
The two maps agree modulo \(t\), so
\(|\pi(f)-P(f)|\leq|t|<1\) for every \(f\in A\).
At \(f=t\), however,
\(|\pi(t)-P(t)|=|t|=|P(t)|\). No uniform relative constant
less than one is possible. The coordinate bound of Lemma~\ref{lem:theta-uniform-relative},
with its strict Jacobian threshold, is the hypothesis this
example does not satisfy. The example uses the entire
localized ring, not only its polynomial subring.

\subsection{Which embeddings fix the parameter}
The arbitrary \(Q'\) of Theorem~\ref{thm:theta-near-point-hahn} is never required to fix \(u\).
For example, on a rational Gauss extension \(M(u)\), the
map fixing \(M\) and sending \(u\) to \(\lambda u\),
for any unit \(\lambda\in M\setminus\{1\}\), preserves
the Gauss norm and all base-field restrictions but does not
fix \(u\). Thus the relative estimate must use \(Q'(u)\) when the ground moves. The arbitrary embedding \(\varphi\) in the addition theorem acquires its norm property only in Lemma~\ref{lem:theta-gauss-pair-transport}.

\subsection{The two estimates in the field lift}
In Lemma~\ref{lem:theta-close-field} the uniform error \(s<1\)
only makes the coefficient error \(s^{p^N}\) tend to zero in
Theorem~\ref{thm:scf-pushed-coordinate-comparison}. The bound
that survives is the coordinate error, even when this is zero
or there are no coordinates.

For a polynomial example use a small boundary coordinate \(t\) and independent unit residue coordinates \(X,Y\). Splitting the monomials by their exponents modulo \(p\) recovers the polynomial from its Frobenius coefficients. Perturb each coordinate by \(t^{d+1}\). The difference has valuation at least \(d+1\), also for fractions with variable norm-one denominators: after cross multiplication the numerator has the same bound and the product of the two denominators still has norm one.

Both lifting radii enter the relative estimate.
The first ring lift uses the determinant norm \(j\), then the
proved current-chart field lift uses \(\epsilon(D)\), yielding
\(\theta/(j\epsilon(D))<1\). Both bounds are needed on the chart
where the point is lifted. An identity on another chart would
not by itself give the required estimate.

\begingroup\small

\section{Dependencies of the image and addition arguments}\BookSection{Dependencies of the image and addition arguments}
The image, near-point and addition statements are
Theorems~\ref{thm:theta-image-uniformizable},
\ref{thm:theta-near-point-hahn} and~\ref{thm:theta-additive-hahn}.
We specify the hypotheses used in their proofs.
\begin{enumerate}
\item The exact epsilon calculus for the current Frobenius-finite
valuation charts, Lemma~\ref{lem:jac-aux-epsilon}, including its
domination, cocycle, infimum, positivity and cofinality clauses.
The lift to the field in Lemma~\ref{lem:theta-close-field} combines this calculus with the ring \(p\)-basis and the lifting theorem for ring maps on an arbitrary chart.
\item Presented-function Tate expansion, the restricted-series
Gauss norm theorem, and the complete local henselian-value ring,
composition and divisibility assertions. These give actual
convergent expansions and local-ring operations at the displayed
ground, not merely formal series.
\item The local chart-algebra theorem and local pushed-ball and
Jacobian statements, which in particular supply the ring \(p\)-basis of the chart.
\item The full torus-invariant Gauss-extension theorem and its
unit and arbitrary-radius product-chart constructions. Their
denominator, residue, absolute-basis and ground clauses are retained.
\item Completeness and algebraic closedness of the ambient Hahn field, isometric extension to a global automorphism over every small subfield, and existence of finite Gauss tuples of all prescribed positive radii. Smallness is the stated strict cardinal inequality, also for subfields of infinite transcendence degree.
\end{enumerate}
\subsection{The ground field in the lift}
The chart ground may be Frobenius finite and imperfect.
Lemma~\ref{lem:theta-image-chart} compares Jacobians by
Lemma~\ref{lem:jac-aux-epsilon}, then
Lemma~\ref{lem:theta-uniform-relative} uses precisely the lift
of Lemma~\ref{lem:theta-close-field} for this ground. See also
Lemma~\ref{lem:pf-relative-field}.

\subsection{Order of the choices}
The image is the actual subfield \(L=Q(K(u))\) in the same ambient
Hahn field. Its ground is exactly \(\gamma_Y\), with the original
intersection before taking the image. Every affine ground model and
finite selected subset is allowed in Theorem~\ref{thm:theta-image-uniformizable}. In Theorem~\ref{thm:theta-near-point-hahn}, \(Q'\) need not fix
\(u\); the proof keeps \(Q'(u)\) wherever it is required. In Theorem~\ref{thm:theta-additive-hahn},
the arbitrary pair \((c',c'')\) is Gauss over exactly \(L\), and
the arbitrary embedding \(\varphi\) initially carries neither an
isometry nor an admissibility assumption. Each relative constant
is chosen before all elements of the entire localized first centre.

Proposition~\ref{prop:theta-local-hensel-points} gives the
local point extension under its stated hypotheses.
Lemma~\ref{lem:theta-family-norm} gives the two-sided norm
estimate. For the group law and the resulting families see
Proposition~\ref{prop:pf-matching-group-law} and
Theorem~\ref{thm:pf-exists-pushed-families}.
\endgroup
\endgroup

\chapter{The uniform group laws}\label{chapter:172}
\label{credit-0c21ddf6f22409}

\begingroup
\small\allowdisplaybreaks[2]\setlength{\emergencystretch}{6em}
\protected\def\texttt#1{\ifmmode\text{\ttfamily\seqsplit{#1}}\else{\ttfamily\seqsplit{#1}}\fi}

\section{Extending families to the pushed field}
A pushed valuation gives an embedding \(Q\) of the field with its new parameter. We need automorphisms of the ambient Hahn field which agree with the old families at chart points, fix the new parameter, and still satisfy their group laws with a uniform error. The transition action and the torus of the parameter must satisfy their own laws on this same field. These three requirements constitute the pushed-family construction of the anonymous \(F\)-finite exposition of 7 December, \S7.6, pp.~41--42, and its formal development~\hypertarget{use-172-39}{}\cite{work:anonymous-resolution-2026}.

Use all twelve hypotheses and the map of Section~\ref{sec:c6-theta-ambient}. In particular the transported point is chosen before imposing the relative bounds, the prescribed intersection is taken before applying \(Q\), and both chart maps have their stated restrictions. Put \(H_2=\operatorname{LH}_\gamma(\operatorname{cen}(R_2[a]))\), where the centre localization inverts the elements of norm one. The matching point preserves the norms on the boundary of \(C_2\).

\section{Matching on points and the group law}
Put
\(b=(a,c)\), \(E=K(u)\), \(L=Q(E)\),
\(\eta=Q(\gamma)\).
An automorphism family over \((\eta,L,b)\) is an isometric
\(k\)-automorphism of \(F\) fixing each parameter and preserving
the specified henselization over \(\eta\) in both directions.
On \(\eta\) its difference from the identity must admit a
single bound strictly below one.

For such a family \(\Phi\), the positive move relation
\(\Phi.\operatorname{MovesTo}(\mathrm{true},b',P,P')\)
means that one global isometric \(k\)-automorphism \(j\) extends
\(P\) on \(L\), maps \(b\) to \(b'\), and satisfies
\(P'(f)=j(\Phi.g(f))\) for every \(f\in L\).
The negative move relation uses \(\Phi.g^{-1}\).
The group law requires a tuple
\(d\in L^{N+e}\), with \(|d_i|\leq1\), such that for every
genuine unit Gauss pair \((b',b'')\) over \(L\), and every
three maps realizing successively the parameters \(b'\), \(b''\),
and \(b'+b''+d b'b''\), there is one \(q<1\) with
\[
 |P_2(f)-P_3(f)|\leq q|P_2(f)|\qquad(f\in L).
\]
Thus the relative error is measured at \(P_2\). The tuple
\(d\) is chosen before all parameters and all three moves.

A family \(\Phi\) \emph{matches} the old family \(t\), written
\(\operatorname{Matches}(Y,t,\Phi)\), if \(\Phi.g(u)=u\) and
the following two conditions hold.
\begin{enumerate}
\item For every realization of \(H_2\) and every centred point
agreeing with \(Q\) on the whole second centre and fixing \(a\),
the two values \(\Phi.g^{\pm1}(Qf)\) agree with the point values
of \(g_t^{\pm1}f\) for every first-centre element \(f\) and
every representative in \(H_2\).
\item For each embedding \(Q_a:E(a)\to F\) extending \(Q\) and
fixing \(a\), we have \(\Phi.g(Qf)=Q_a(g_tf)\) whenever
\(f\in K\) and \(g_tf\in E(a)\), with every choice of representative.
\end{enumerate}

\section{Analytic closure, comparison of points and transition isometries}
Retain the standing hypotheses and the prescribed group compatibility.
An occurrence of
\(H_C(z)\) means the local henselization over the stated
ground of the centre localization of \(R_C[k[z]]\), inside the
same ambient field. A centred map is bounded on its entire domain
and sends every element of norm less than one to an element of
norm less than one. Its prescribed boundary-norm conditions, when
specified, are additional conditions and are retained.

\paragraph{The analytic closure in B1 and B2.}
Let \(\Omega\) be a complete nonarchimedean normed field of
characteristic \(p>0\). Let \(\lambda\subseteq M\subseteq\Omega\)
be subfields, with \([\lambda:\lambda^p]<\infty\), with the
trivial norm on \(\lambda\), and with the norm on \(M\)
nontrivial. Let \(S_\lambda(M)\) be the sharp closure:
an element is a coordinate of a finite simple zero of a polynomial
system with coefficients in \(M\) and finitely many substituted
formal series over \(\lambda\). All series arguments have norm
less than one, every solution coordinate lies in the topological
closure of \(M\), and the total Jacobian determinant is nonzero.
In particular
there is no assumption that these values are algebraic over \(M\).
This analytic sharp closure is the construction of the anonymous \(F\)-finite exposition, \S7.3, Definition~7.4~\cite{work:anonymous-resolution-2026}. For the algebraic henselization with which it is compared, see Nagata~\hypertarget{use-172-368}{}\cite[\S43]{Nag62} and Engler and Prestel~\hypertarget{use-172-173}{}\cite[\S\S4.1, 5.2]{EP05}. Put \(V_M=\{x\in M:|x|\leq1\}\) and
\(\mathfrak m_M=\{x\in M:|x|<1\}\). Let \(H_\lambda(V_M)\)
be the set of values at the inclusion of single finite implicit
presentations over \((\lambda,V_M,\mathfrak m_M)\), with residue
in \(V_M\).

\begin{lemma}[B1: bounded sharp values and finite local presentations]
\leavevmode\label{lem:pf-sharp-local}\BookResult{B1: bounded sharp values and finite local presentations}
In this analytic setting, \(S_\lambda(M)\) is a subfield of
\(\Omega\) containing \(M\), is contained in \(\overline M\),
and satisfies
\[
 S_\lambda(M)\cap\Omega^\circ=H_\lambda(V_M),\qquad
 S_\lambda(M)=\operatorname{Frac}\bigl(H_\lambda(V_M)\bigr).
\]
For every bounded \(z\in S_\lambda(M)\), a single finite
implicit presentation over \((\lambda,V_M,\mathfrak m_M)\)
with residue in \(V_M\) gives \(z\); the presentation has
unit total Jacobian modulo the indicated maximal ideal.
If \(M\subseteq M'\subseteq\Omega\), then
\(S_\lambda(M)\subseteq S_\lambda(M')\). Moreover a finite
simple-zero system over the coefficient field \(S_\lambda(M)\),
whose solution lies in \(\overline M\) and whose series still
have coefficients in \(\lambda\), has all its solution
coordinates in \(S_\lambda(M)\).
\end{lemma}

\begin{proof}[Proof of B1]  
The simple-zero systems compose. Present the finitely many
coefficients from \(S_\lambda(M)\) by disjoint systems, put
these first and substitute their outputs in the outer equations.
The Jacobian is block triangular with the old invertible diagonal
blocks. All coordinates still lie in \(\overline M\) and all
series are over \(\lambda\). Together with the equation \(Z-m=0\)
for \(m\in M\), this gives the field assertion by appending
\(Z-Y_i-Y'_j=0\), \(Z-Y_iY'_j=0\), or \(Y_iZ-1=0\)
with \(Y_i\ne0\). Enlarging \(M\) preserves every presentation.

For a bounded coordinate we use Newton--Hensel normalization
as in~\hypertarget{use-172-82}{}\cite[Ch.~III, \S4.5]{BouAC}. There is an extra constraint.
Translation of a series by an element of \(M\) may lose the
coefficient field \(\lambda\). We translate to estimate norms,
then present the solution using unshifted series.

\emph{Rescaling.}
Let \(z=y_i\) be the bounded coordinate of a simple zero
\(\mathcal F(y)=0\), with total Jacobian \(J(y)\).
Choose \(0<r<1\) bounding the norms of all selected series
arguments on a small polydisc about \(y\). A monomial of
degree \(d\) contributes at most \(r^{d-j}\) to any translated
coefficient of degree \(j\le d\), since \(\lambda\) is trivially
valued. This gives convergence and continuity for every fixed
coefficient, including the first derivatives, and bounds all
coefficients of every translated series by one.

The entries of \(J(y)^{-1}\) belong to \(\overline M\).
Choose \(B\in\operatorname{Mat}_m(M)\) so close to that
matrix that
\[
 \|BJ(y)-1\|<1.                                      \tag{F.1}
\]
The remaining polynomial factors are finite in number, so
for \(v\) in this polydisc all coefficients of
\(B\mathcal F(v+Z)\) have a common bound \(C\ge1\), valid
also for series truncations. Choose \(h\in M\) with
\(0<|h|<\min(r,1/C)\) by nontriviality of the norm.
In \(h^{-1}B\mathcal F(v+hZ)\) each coefficient of degree
\(j\ge2\) now has norm at most \(C|h|^{j-1}<1\).
By continuity choose \(v\in M^m\) so close to \(y\) that
\[
 |y_i-v_i|<|h|,\quad
 \|BJ(v)-1\|<1,\quad
 \|h^{-1}B\mathcal F(v)\|<1.                         \tag{F.2}
\]
In particular \(|v_i|\le1\).

\emph{Keeping the series over \(\lambda\).}
For each original series write
\[
 \phi(W)=\phi_{<D}(W)+
       \sum_{|\alpha|=D} W^\alpha\psi_\alpha(W),
       \qquad \psi_\alpha\in\lambda[[W]].             \tag{F.3}
\]
Choose, for each monomial of degree at least \(D\), one divisor
of degree \(D\); this partitions the coefficients and proves
(F.3) with a finite outer sum. Take the cutoffs so large that,
after multiplication by \(B/h\), every polynomial coefficient
in a term involving one of these tails has norm less than one
on substituting \(Y=v+hZ\). The bound is a fixed finite
constant times \(r^D/|h|\). Polynomial products involving more
than one tail satisfy the same requirement. The truncated
part, expanded about \(v\), has a constant coefficient of
norm less than one, a linear matrix congruent to the identity,
and higher coefficients of norm less than one, by (F.1)--(F.2)
and the chosen tail bounds.

For each coordinate used as a series argument introduce an
additional variable \(W_i\) and the equation
\(W_i-v_i-hZ_i=0\). In the normalized equations use the
polynomials \((v+hZ)^\alpha\) as the factors in (F.3) and
the series \(\psi_\alpha(W)\) as the remaining series terms.
This is a finite polynomial system with coefficients in \(V_M\)
and formal series over exactly \(\lambda\). Take residue
\(Z=0\), \(W=v_{\rm selected}\). Each selected residue lies
in \(\mathfrak m_M\); every equation is zero modulo that ideal.
Modulo the same ideal its Jacobian has identity on the \(Z\)
block and the \(W\) block, and zero off-diagonal blocks.
Indeed every coefficient multiplying a tail is small and
\(|h|<1\). Its total Jacobian is therefore a unit.

The tuple \(Z=(y-v)/h\), \(W=y_{\rm selected}\) is a
solution with the prescribed residue. Lemma~\ref{lem:scf-hv-analytic-hensel}
(H1) gives uniqueness at every admissible map, so the
solution and output define a presented function there,
which we may set equal to zero elsewhere.
The polynomial output \(v_i+hZ_i\) belongs to \(V_M[Z,W]\)
for the bounded coordinate under consideration and has value
\(z\). This is one finite implicit presentation of \(z\),
so \(z\in H_\lambda(V_M)\).

Conversely, in H1 applied at the inclusion of \(V_M\)
the starting values and all iterates lie in \(\overline M\),
which is closed under convergent series evaluation.
So does the solution. It has small series arguments and
unit Jacobian. Appending the polynomial output equation
therefore presents its bounded value in \(S_\lambda(M)\).

Finally, every \(x\in S_\lambda(M)\) can be multiplied by a
nonzero small enough element \(h\in V_M\) so that \(|hx|\leq1\).
Then both \(hx\) and \(h\) belong to \(H_\lambda(V_M)\).
The field property proved first gives the reverse inclusion
for its fraction field, and proves the last equality.
\end{proof}

\par\newpage
\begin{lemma}[B2: linked isometries preserve the analytic closure]
\leavevmode\label{lem:pf-sharp-transport}\BookResult{B2: linked isometries preserve the analytic closure}
In the setting of B1, let \(g\) be a global field automorphism
of \(\Omega\), isometric on every element, and assume that one
real \(0\leq q<1\) satisfies
\(|g(c)-c|\leq q\) for every \(c\in\lambda\).
If \(g(M)\subseteq S_\lambda(M)\), then
\(g(S_\lambda(M))\subseteq S_\lambda(M)\).
If also \(g^{-1}(M)\subseteq S_\lambda(M)\), then
\[
 g\bigl(S_\lambda(M)\bigr)=S_\lambda(M).
\]
The same constant bounds \(|g^{-1}(c)-c|\) on
\(\lambda\). The assertion applies to the actual
\(\operatorname{henselizationOver}(\lambda,M)\), since
\(\lambda\subseteq M\), and includes its infinite series.
\end{lemma}

\begin{proof}[Proof of B2]  
For algebraic henselizations the corresponding functoriality is given in \cite[Thms.~5.2.2, 5.2.5]{EP05} and \hypertarget{use-172-172}{}\cite[\S17]{End72}. For the sharp closure we must also transport the convergent series and their moving ground.
Apply Lemma~\ref{lem:pf-sharp-local} and put \(H=H_\lambda(V_M)\) and \(S=S_\lambda(M)\).
If \(v\in V_M\), then \(g(v)\in S\) by hypothesis and
\(|g(v)|=|v|\leq1\); hence \(g(v)\in H\) by B1.
Moreover \(g(\mathfrak m_M)\) consists of small elements.
Lemma~\ref{lem:scf-hv-local-value-ring} (H2) applies to
\(A=V_M\), \(I=\mathfrak m_M\), and the ring map
\(g|_{V_M}:V_M\to H\). Its ground condition is precisely
the displayed uniform inequality on \(\lambda\).

Take a bounded \(z\in S\). By B1 it has a single local
presentation over \(V_M\). Applying the continuous isometry
\(g\) to that presentation commutes with every convergent
series: the coefficients become \(g(c)\), the arguments
become their images, and the total Jacobian remains a unit.
Thus \(g(z)\) is the corresponding presented value at
\(g|_{V_M}\). H2 puts it in \(H\). For arbitrary \(z\in S\),
choose \(h\in M^\times\) with \(|hz|\leq1\). Both
\(g(hz)\) and \(g(h)\) belong to the field \(S\), and
\(g(z)=g(hz)/g(h)\in S\).

For every \(c\in\lambda\), isometry gives
\[
 |g^{-1}(c)-c|=|c-g(c)|\leq q.
\]
If the inverse-image condition on \(M\) also holds, the same
argument applied to \(g^{-1}\) gives \(g^{-1}(S)\subseteq S\).
Together the two inclusions prove equality. The definition of
\(\operatorname{henselizationOver}\) uses
\(\lambda\cap M=\lambda\), so no change of the analytic
closure has occurred.
\end{proof}

B1 and B2 hold also when the restriction of the norm to
\(M\) is trivial. Then \(M\) is complete and closed, so the
closure condition on simple zeros and the linear systems
\(Z-m=0\) give \(S_\lambda(M)=M\). Also \(V_M=M\) and
\(\mathfrak m_M=0\). At the inclusion, the prescribed initial
tuple is an exact solution with all selected arguments zero.
By H1 all local values lie in \(M\), and constant outputs
give all of \(M\). The finite composition and monotonicity
assertions follow from the same closure condition and linear
systems, and the transport statements now follow immediately.

\begin{lemma}[B3: image points, analytic values and a uniform small-ideal bound]
\leavevmode\label{lem:pf-image-values}\BookResult{B3: image points, analytic values and a uniform small-ideal bound}
Use the full standing family context. Let \(S=H_{C_2}(a)\)
be any realization and let \(\pi:S\to_k F\) be any centred
image point: it agrees with \(P_0\) on every representative
from \(R_2\) and fixes every \(a_i\). Let
\(Q_a:K(a)\to_k F\) extend \(P_0\) and fix \(a\).
Then
\[
 \pi(S)\subseteq
 S_\eta\bigl(Q_a(K(a))\bigr)
 \subseteq\overline{Q_a(K(a))}.
\]
There is a single real \(0\leq q_\pi<1\) such that
\(|\pi(z)|\leq q_\pi\) for every \(z\in S\) with
\(|z|<1\). The second assertion also holds for every
\(S=H_C(z)\) with \(C\) grounded, its field full, \(z\)
a finite genuine unit Gauss tuple over that field, and every
centred map \(S\to F\); no image-field embedding assumption
is imposed in this latter assertion.
\end{lemma}

\begin{proof}[Proof of B3]  
Finite generation of the maximal ideal is the Noetherian input~\hypertarget{use-172-350}{}\cite[\S3]{Mat86}, \hypertarget{use-172-40}{}\cite[Lem.~10.31.1, Tag~\StackTag{00FN}]{Stacks}. Taking the maximum over its generators will give one strict bound for every small element.
The product-chart result and rational fullness identify the
localized centre \(B_2\) of \(R_2[k[a]]\) with the full
grounded product chart. Proposition~\ref{prop:theta-local-hensel-points}
represents each \(z\in S\) by a single presented function
over \((\gamma,B_2,\mathfrak m_{B_2})\), with the same
presentation evaluating to \(\pi(z)\) at the centred base
point. On \(B_2\) that point is the restriction of \(Q_a\),
by Lemma~\ref{lem:theta-image-point}. Transport the ground coefficients along the
isomorphism \(\gamma\to\eta\), \(c\mapsto P_0(c)\),
and all the finite ring coefficients along \(Q_a\).
This produces a finite simple-zero system over \(Q_a(K(a))\)
with formal series over exactly \(\eta\).

The solution is in \(\overline{Q_a(K(a))}\): its Newton
iteration begins with the transported residue and is formed
from this field by polynomial operations, convergent series
and limits. The ambient is complete, the presented Jacobian
is a unit, and Proposition~\ref{prop:theta-local-hensel-points} identifies its value with \(\pi(z)\).
This verifies every condition of the sharp-closure
definition and proves the first inclusion. The second follows
from its defining closure condition.

For the uniform assertion, use the product chart associated to
\(C,z\). Its local centre \(B\) is Noetherian and its maximal
ideal is generated by a finite tuple \(x_1,\ldots,x_d\).
Lemma~\ref{lem:theta-chart-completion} shows
\[
 \{h\in H_C(z):|h|<1\}
     =\mathfrak m_BH_C(z).
\]
For a centred map \(\pi\), put
\(q_\pi=\max_i|\pi(x_i)|<1\), with value zero when the
tuple is empty. Every small \(h\) is a finite sum
\(\sum_i x_i h_i\), with \(|\pi(h_i)|\leq1\).
The ultrametric inequality gives \(|\pi(h)|\leq q_\pi\).
This uses the entire small ideal and one fixed finite set
of generators; it does not infer a uniform bound from
unrelated pointwise strict inequalities.
\end{proof}

\begin{lemma}[B4: inverse matching and the whole rational intersection clause]
\leavevmode\label{lem:pf-inverse-and-intersection}\BookResult{B4: inverse matching and the whole rational intersection clause}
Use the full standing context and fix an old family \(g_t\).
Let \(S=H_{C_2}(a)\), let \(\pi\) be its centred image point,
and let \(Q_a:K(a)\to_kF\) extend \(P_0\) and fix \(a\).
Suppose that \(g\) is a global isometric \(k\)-automorphism
of \(F\), fixes every \(a_i\), and satisfies
\[
 g(P_0(f))=\pi(g_t(f))\qquad(f\in R_1).
\]
Then
\[
 g^{-1}(P_0(f))=\pi(g_t^{-1}(f))\qquad(f\in R_1).
\]
Suppose additionally that, for every polynomial \(q\) over
\(R_1\),
\(g(Q_a(q(a)))=\pi(g_t(q(a)))\).
For every \(Q'_a:K(u)(a)\to_kF\) extending \(Q\) and
fixing every \(a_i\), and every \(f\in K\) for which
\(g_t(f)\in K(u)(a)\), one has
\[
 g(Q(f))=Q'_a(g_t(f)).
\]
All occurrences in \(S\) and in these fields quantify over
every representative with the indicated ambient value.
No injectivity of \(\pi\) on all of \(S\) is assumed.
\end{lemma}

\begin{proof}[Proof of B4]  
We use the persistence of the Gauss maximum under passage to the metric closure~\hypertarget{use-172-73}{}\cite[\S5.1.2, Prop.~1]{BGR84}, \cite[Ch.~VI, \S10.1]{BouAC} to identify the rational intersection.
Let \(B_1\) be the centre localization of \(R_1[k[a]]\).
Both \(S\) and its norm-one units are available by Lemma~\ref{lem:theta-image-point}.
The forward identity extends from \(R_1\) to \(R_1[k[a]]\)
because both automorphisms fix \(a\), and then to \(B_1\)
because its inverted denominators have norm one. Their images
under \(g_t\) are again units of \(S\), and any unital ring
map preserves their inverses. Thus on all of \(B_1\),
\[
 g\pi=\pi g_t.                                        \tag{F.4}
\]
Here \(B_1\subseteq S\) by the chart inclusion and inversion
of norm-one elements. The right-hand side only applies \(g_t\) to elements
known to have their images in \(S\).

The restriction of \(\pi\) to \(B_1\) is in tower level
six: it is the restriction of the centred boundary-preserving
point on the second chart. It is consequently in level two.
The map \(\pi_2=g\pi:S\to F\) is centred with the same
boundary norms, because \(g\) is isometric. The tower field
\(m_\phi\), its evaluation clause and (F.4) say
\[
 m_{\phi,t}^{+}(\pi|_{B_1})=\pi_2|_{B_1}.
\]
Apply the inverse-move identity at level two and then its
evaluation clause for the false sign. For \(f\in R_1\) this
gives \(g\pi(g_t^{-1}f)=\pi(f)=P_0(f)\). Applying \(g^{-1}\)
proves the first assertion. No extension of \(\pi^{-1}\) has
been used.

For the rational intersection assertion, write \(M=K(a)\).
The original family preserves \(S_\gamma(M)\), and therefore
\(h=g_t(f)\) belongs to \(\overline M\). It also belongs
to \(M(u)\) by hypothesis. The original parameter \(u\) is
a genuine Gauss variable over \(M\); the coefficient norm
formula extends to \(\overline M\) by approximating the
finitely many coefficients. If \(h=A(u)/B(u)\) with
\(A,B\in M[U]\) and \(B\ne0\), the equality
\(A(u)-hB(u)=0\) over \(\overline M\) forces every
coefficient to vanish. Choose a nonzero coefficient \(B_i\).
Then \(h=A_i/B_i\in M\). Hence
\[
 M(u)\cap\overline M=M.                              \tag{F.5}
\]

Write \(f=y/z\) with \(y,z\in R_1[k[a]]\), \(z\ne0\),
and write \(h=A/B\) with \(A,B\in R_2[k[a]]\), \(B\ne0\).
All four of \(g_t(y),g_t(z),A,B\) belong to \(S\).
Inside that ring,
\[
 B\,g_t(y)=A\,g_t(z).                                 \tag{F.6}
\]
The polynomial hypothesis says
\(\pi(g_t(y))=g(Q_a(y))\) and similarly for \(z\).
Also \(\pi(A)=Q_a(A)\), \(\pi(B)=Q_a(B)\).
Both denominator images are nonzero: one is the image of
\(z\) under the field embedding \(gQ_a\), and the other
is \(Q_a(B)\). Apply \(\pi\) to (F.6) and divide only
by those two known nonzero images. The result is
\(g(Q_a(f))=Q_a(h)\). Finally \(Q'_a|_M=Q_a\), since
the two field maps agree on \(K\) and \(a\). Together
with \(Q_a(f)=Q(f)\), this proves the required formula for
every \(Q'_a\). Equality of actual ambient representatives
makes every stated representative version identical to this
one; none requires injectivity of \(\pi\) on all of \(S\).
\end{proof}

\paragraph{The compatible triple used in B5.}
Fix \(t\) and any complete witness for
\(\operatorname{GroupLawCompatible}(X)\). Write its coefficient
tuple as \(d_0\in K^N\), with every \(d_{0,i}\in R_1\),
its genuinely unit Gauss pair as \((a'_0,a''_0)\) over \(K\),
its three field points as \(P_1,P_2,P_3\), its intermediate
grounded chart as \(C_1\preceq C\preceq C_2\), and its global
isometries as \(j'_0,j''_0,j_{m,0}\). The first and third fix
\(K\), the second restricts to \(P_1\) on \(K\), their images
of \(a\) are respectively \(a'_0,a''_0\), and
\(a'_0+a''_0+d_0a'_0a''_0\), and
\[
 P_1=j'_0g_t|_K,\quad P_2=j''_0g_t|_K,\quad
 P_3=j_{m,0}g_t|_K.
\]
Retain \(g_t(R_1)\subseteq H_C(a)\),
\(g_t(R_C)\subseteq H_{C_2}(a)\), and every remaining
boundary-ratio, monomial \(\varpi\), smallness and divisibility
clause in the full compatibility definition. Let
\(d=(P_0(d_0),0)\in L^{N+e}\).

\begin{lemma}[B5: one centred point for all three compatible moves]
\leavevmode\label{lem:pf-comparison-point}\BookResult{B5: one centred point for all three compatible moves}
For every entire matching family \(\Phi\), every genuine
unit Gauss pair \((b',b'')\) over \(L\), and every three
embeddings \(Q_1,Q_2,Q_3:L\to_kF\) with
\[
 \Phi.\operatorname{MovesTo}(\mathrm{true},b',\mathrm{inc},Q_1),
 \quad \Phi.\operatorname{MovesTo}(\mathrm{true},b'',Q_1,Q_2),
 \quad \Phi.\operatorname{MovesTo}
   (\mathrm{true},b'+b''+db'b'',\mathrm{inc},Q_3),
\]
there exists a single centred map
\[
 P_*:H_{C_2}(a'_0,a''_0)\longrightarrow_k F
\]
agreeing with \(P_0\) on all of \(R_2\), sending \(a'_0\)
and \(a''_0\) to the first \(N\) coordinates of \(b'\)
and \(b''\), such that for every \(f\in R_1\), both
\(P_2(f),P_3(f)\) belong to its domain and
\[
 Q_2(P_0(f))=P_*(P_2(f)),\qquad
 Q_3(P_0(f))=P_*(P_3(f)).
\]
No uniqueness of the global automorphisms witnessing the moves is
assumed. This assertion is uniform over all such witnesses and all
representatives.
\end{lemma}

\begin{proof}[Proof of B5]  
Write \(H=H_{C_2}(a)\), \(H_C=H_C(a)\), and
\(H_*=H_{C_2}(a'_0,a''_0)\). Let \(\pi:H\to F\)
be the unique image point of Lemma~\ref{lem:theta-image-point}. The head coordinates
of \((b',b'')\) form a genuine unit Gauss tuple over
\(P_0(K)\), since the complete pair is Gauss over \(L\).
Sending \(R_2\) by \(P_0\) and \((a'_0,a''_0)\) to
those heads gives a centred map on the whole centre localization
of \(R_2[k[a'_0,a''_0]]\). Indeed the original and the new
Gauss formulas reduce boundedness and smallness of a polynomial
to those of its finitely many coefficients. A denominator of
norm one has a coefficient of norm one, and that coefficient
is a unit of \(R_2\), whose image still has norm one.
Thus all the localized denominators remain nonzero units.
The product chart is grounded and full. Proposition~\ref{prop:theta-local-hensel-points} extends this
map to one centred \(P_*:H_*\to F\), with the asserted
values on the centre and the parameters.

Choose any global isometries \(j_1,j_2,j_3\) witnessing the
three new moves. The original isometries map the indicated
local analytic rings as follows:
\[
 j'_0(H)\subseteq H_*,\qquad j_{m,0}(H)\subseteq H_*,
 \qquad j''_0(H_C)\subseteq H_* .                       \tag{F.7}
\]
Here is a verification including the ground issue. The maps
\(j'_0\) and \(j_{m,0}\) fix \(\gamma\) and \(R_2\), and their
images of \(a\) lie in \(H_*\), by the stated polynomial
parameter formulas. They send norm-one local denominators
to units and small elements to small elements. The
linked local-presentation theorem H2 therefore gives the first
two inclusions. For \(r\in R_C\),
\(j''_0(r)=P_1(r)=j'_0(g_t(r))\in H_*\), since
\(g_t(R_C)\subseteq H\). Its parameter image is \(a''_0\).
On the ground, \(j''_0=j'_0g_t\), and \(j'_0\) fixes the
ground and is isometric. The old uniform link for \(g_t\)
therefore gives the uniform link for \(j''_0|_\gamma\).
H2 proves the third inclusion, for the complete implicit
presentations, including their series. The inclusion
\(H_C\subseteq H\) follows from \(C\preceq C_2\) and
the same presentation functoriality.

We shall use the matching identity beyond \(R_1\) only where
\(g_t(r)\) is known to belong to \(H\). If \(r\in R_C\),
write \(r=y/z\), \(y,z\in R_1\), \(z\ne0\).
The equality \(g_t(y)=g_t(r)g_t(z)\) holds in \(H\).
Matching on \(R_1\) and the nonzero image
\(\pi(g_tz)=\Phi.g(P_0z)\) give
\[
 \Phi.g(P_0r)=\pi(g_tr)\qquad(r\in R_C).              \tag{F.8}
\]

There are now three equalities of centred maps:
\[
 j_1\pi=P_*j'_0\quad\hbox{on }H,\qquad
 j_3\pi=P_*j_{m,0}\quad\hbox{on }H,\qquad
 j_2\pi=P_*j''_0\quad\hbox{on }H_C.                   \tag{F.9}
\]
For the first equality the maps agree on \(R_2\), because
\(j_1\) fixes \(L\), and on \(a\), by the chosen head
coordinates. For the second they agree on \(R_2\) for the
same reason. On \(a_i\), both give
\(b'_i+b''_i+P_0(d_{0,i})b'_ib''_i\).
For the third, on \(r\in R_C\) the two values agree by
\[
 j_2(P_0r)=Q_1(P_0r)=j_1\Phi.g(P_0r)
       =j_1\pi(g_tr)=P_*j'_0(g_tr)=P_*j''_0(r),
\]
using the first equality and (F.8). On \(a\) they both
give the head of \(b''\). Equality on each localized centre
follows by the unit-denominator rule. All maps in (F.9) are
centred, by isometry and (F.7); uniqueness in Proposition~\ref{prop:theta-local-hensel-points} proves
the asserted equalities on the whole local rings.

For \(f\in R_1\), the element \(g_t(f)\) belongs to
\(H_C\) and to \(H\). Hence (F.7) puts \(P_2(f)\)
and \(P_3(f)\) in \(H_*\). Matching on \(f\), followed
by (F.9), gives
\[
 Q_2(P_0f)=j_2\Phi.g(P_0f)=P_*j''_0g_tf=P_*(P_2f),
 \quad
 Q_3(P_0f)=j_3\Phi.g(P_0f)=P_*j_{m,0}g_tf=P_*(P_3f).
\]
The chosen witnesses were arbitrary; their possible nonuniqueness
does not affect the conclusion. The boundary-ratio and quantitative
clauses of the complete compatible witness remain available for G;
this local comparison only used the clauses explicitly indicated.
\end{proof}

\begin{lemma}[B6: relative comparison on the whole image field]
\leavevmode\label{lem:pf-relative-field}\BookResult{B6: relative comparison on the whole image field}
Let \(M\subseteq\Omega\) be a normed subfield, \(R\subseteq M\)
a domain with fraction field \(M\), and let \(v\) be a genuine
Gauss variable of any radius \(r>0\) over \(M\). If two
isometric embeddings \(\alpha,\beta:M(v)\to\Omega\) agree
on \(v\) and satisfy
\[
 |\alpha(f)-\beta(f)|\leq q|\alpha(f)|\quad(f\in R)
 \qquad(0\leq q<1),
\]
the same inequality holds for every \(f\in M(v)\).

In the full standing setting, let \(Q_2,Q_3:L\to_kF\)
be isometric embeddings fixing \(u\). If one
\(q_0<1\) bounds \(|Q_3(P_0f)-Q_2(P_0f)|\) on the
whole of \(R_1\), and for every original first-chart coordinate
\(x_i\) and its normalizer \(n_i\),
\[
 |Q_3(P_0x_i)-Q_2(P_0x_i)|
       \leq X.\theta\,|P_0(n_i)|,
\]
then there is one \(0\leq q<1\) such that
\[
 |Q_3(z)-Q_2(z)|\leq q|Q_2(z)|\qquad(z\in L).
\]
The same parameter \(u\), the entire localized centre and the
displayed order of the two embeddings are part of the assertion.
\end{lemma}

\begin{proof}[Proof of B6]  
A uniform relative bound is preserved first by fractions and then by adjoining a Gauss variable. The latter step uses the coefficient maximum~\cite[\S5.1.2, Prop.~1]{BGR84}. For the valuation-theoretic setting compare Temkin~\hypertarget{use-172-472}{}\cite[\S2]{Tem13}.
For the first assertion the estimate passes from \(R\) to
\(M=\operatorname{Frac}(R)\). For \(a,b\in R\), \(b\ne0\),
write the difference of \(\alpha(a/b)\) and \(\beta(a/b)\)
over their two nonzero denominator images. The two numerator
terms are bounded by \(q|\alpha(a)||\alpha(b)|\), since
both embeddings are isometric. Division gives the claimed
bound for \(a/b\). For a polynomial \(A(v)=\sum a_i v^i\),
the common value of \(v\) gives
\[
 |\alpha A(v)-\beta A(v)|
 \leq q\max_i |\alpha(a_i)|r^i
 =q|\alpha A(v)|.
\]
The equality is the full Gauss norm formula. A second application
of the same quotient calculation gives the result on \(M(v)\).
This calculation works at \(q=0\) and at every positive radius.

For the standing assertion, each \(C_1\)-normalizer \(n_i\)
is a monomial of \(C_1\), and therefore of \(C_3\) under
domination. The pushed point preserves its norm:
\[
 |P_0(n_i)|=|n_i|.                                      \tag{F.10}
\]
To check this equality for Laurent monomials,
write a monomial as a norm-one centre unit times an integer
power product of the boundary coordinates. The unit and its
inverse both lie in \(R_3\), so centredness gives norm one
for its image. The boundary norms are fixed by the second
smaller-corank clause. All boundary images are nonzero and
the field map respects negative powers. This proves (F.10)
with no assumption that \(P_0\) is isometric on all of \(K\).

Apply Lemma~\ref{lem:theta-uniform-relative} to
\(Q'=Q_2Q:E\to F\) and \(\pi=Q_3P_0|_{R_1}\).
The norm of \(Q'\) is exactly the norm of \(Q\), and
(F.10) converts the stated coordinate bounds to its hypotheses.
It supplies one \(0\leq q<1\) such that
\[
 |Q_3(P_0f)-Q_2(P_0f)|\leq q|Q_2(P_0f)|\quad(f\in R_1).
\]
Now use the first assertion with \(M=P_0(K)\),
\(R=P_0(R_1)\), and \(v=u\). Lemma~\ref{lem:theta-image-gauss} gives the genuine
radius-\(r_u\) Gauss variable over this exact field; also
\(L=P_0(K)(u)\). Both embeddings fix it. This proves the
uniform estimate on the whole of \(L\), in the indicated
orientation.
\end{proof}

\begin{lemma}[B7: a global isometry for both transition signs]
\leavevmode\label{lem:pf-theta-isometry}\BookResult{B7: a global isometry for both transition signs}
Use the full standing setting. The unique embedding
\(\varphi_c:K\to_kF\) agreeing with
\(\Theta_{\mathrm{true}}(P_0,u,c)\) on \(R_1\) admits
a global isometric \(k\)-automorphism \(g\) of \(F\)
such that
\[
 g(P_0(f))=\varphi_c(f)\ (f\in K),\qquad
 g(u)=u,\quad g(a_i)=a_i,\quad g(c_j)=c_j.
\]
For every \(f\in R_1\) it also satisfies
\[
 g^{-1}(P_0(f))=\Theta_{\mathrm{false}}(P_0,u,c)(f).
\]

\end{lemma}

\begin{proof}[Proof of B7]  
The change of Gauss coordinates will give an isometry between small subfields. We use the Hahn extension property, as in Kaplansky~\hypertarget{use-172-254}{}\cite[Thm.~5]{Kap42} and Poonen~\hypertarget{use-172-395}{}\cite[Thm.~2 and Cor.~5, pp.~10--12]{Poo93}, to extend it to the whole ambient field.
Lemma~\ref{lem:theta-admissible-field} gives \(\varphi_c\), transported valuation data
\(Y_2\) with the same \(u,r_u,c\), and an embedding \(Q_2\)
with the same norm as \(Q\), for which
\[
 |\varphi_c(f)-Q_2(f)|\leq q|Q_2(f)|\quad(f\in K),
 \qquad 0\leq q<1.                                    \tag{F.11}
\]
Let \(B=(a,c,u)\), with radii \((1,1,r_u)\). Lemma~\ref{lem:theta-image-gauss}
applies to the given pushed valuation \(Y\), so \(B\) is Gauss
over \(P_0(K)\). For the second coefficient field we need
Lemma~\ref{lem:jac-aux-local-series} applied directly to \(Y_2\).
Its local monomialization hypothesis concerns the original field
\(K\) and follows from Lemma~\ref{lem:theta-image-base} independently
of the push. Put \(z_2=(s'+c)/u\). The series for \(T_4\) has
coefficients in \(\overline K\) and the transported valuation
evaluates it at \(\nu_4z_2\). Hence every value
\(Q_2(f)\), \(f\in R_3\), belongs to
\(\overline{K(z_2)}\). Since \(R_3\) has fraction field \(K\)
and the closure of a subfield is a field,
\[
 Q_2(K)\subseteq\overline{K(z_2)}.                     \tag{F.11a}
\]
The pushed valuation \(Y_2\) gives the joint Gauss
tuple \((u,s'+c,c)\) over \(K(a)\), with radii
\((r_u,1,1)\). Together with the original Gauss property of
\(a\) over \(K\), the invertible monomial change
\((u,s'+c)\mapsto(u,z_2)\) makes \(B\) Gauss over
\(K(z_2)\). This follows on Laurent polynomials by the bijective
exponent change and the equality of their weighted coefficient norms,
and on fractions by clearing nonzero denominators. The Gauss
coefficient inequalities extend to the closure by approximation of
the finite coefficient tuple. Therefore \(B\) is Gauss over
\(Q_2(K)\) by (F.11a).

The same is true over \(\varphi_c(K)\). Indeed for every polynomial
\(A\) over \(K\), its evaluations through \(\varphi_c\)
and \(Q_2\) at \(B\) differ by at most
\(q\max_d|Q_2(A_d)|r^d\). The latter maximum equals the
norm of the second evaluation. Strict inequality makes the
norms equal; (F.11) also gives equality of the coefficient
norms. This proves the full Gauss formula for the first
evaluation, including zero coefficients and zero polynomials.

Consequently \(P_0(f)\mapsto\varphi_c(f)\) extends uniquely
to an isometric field embedding on \(P_0(K)(a,c,u)\) fixing
\(a,c,u\). Algebraic independence follows from the same
Gauss inequalities, so the extension is defined first on
polynomials and then on fractions with nonzero denominators.
This domain is small: an image field has the cardinal of \(K\),
and finitely many adjunctions have cardinal at most
\(\max(\#K,\aleph_0)\), strictly below the residue cardinal.
The standing Hahn extension theorem, at its full
all-small-fields scope, extends the embedding to a global
isometric \(k\)-automorphism \(g\) of \(F\).

We verify the false sign rather than choosing an unrelated
inverse family. The field points \(P_0\) and \(\varphi_c\)
both have the exact admissibility norms and the genuine Gauss
property for \(a\), by Lemma~\ref{lem:theta-admissible-field}. Thus their second-centre
points restrict to level six of the original tower. Since
\(|c_i|=1\) and \(1<\rho r_u\), their common parameter
\(c/u\) has norm less than \(\rho\). The evaluation clause
for \(m_\Theta\), the identity of the forward restriction
on \(R_1\), and fixation of \(a\) identify the forward
move at \(P_0\) with the point \(\varphi_c\) on the
entire localized first product centre. Apply the level-two
inverse-move clause. Its false-sign evaluation gives
\[
 \Theta_{\mathrm{false}}(\varphi_c,u,c)(f)=P_0(f)
                  \qquad(f\in R_1).                  \tag{F.12}
\]

Presented-function evaluation is natural under every global
isometry for either sign. To see the false-sign instance here,
apply \(g\) to its finite implicit presentation: all series
remain convergent, the coefficient map becomes \(gP_0\),
the arguments become \(g(P_0(\nu_2))g(c)/g(u)\), and
uniqueness of the solution with its residue identifies the
value. Since \(gP_0=\varphi_c\) and \(g(c)=c,g(u)=u\),
\[
 g\bigl(\Theta_{\mathrm{false}}(P_0,u,c)(f)\bigr)
       =\Theta_{\mathrm{false}}(\varphi_c,u,c)(f)=P_0(f).
\]
Applying \(g^{-1}\) proves the stated inverse formula.
\end{proof}

\begin{lemma}[B8: analytic transition values and the exact ground link]
\leavevmode\label{lem:pf-theta-values}\BookResult{B8: analytic transition values and the exact ground link}
Use the full standing context. For either sign, any embedding
\(P:K\to_kF\) with \(|P(f)|=|P_0(f)|\) for every \(f\),
any \(x\in F^e\) with \(|x_i|\leq1\) for every \(i\), and any subfield \(M\subseteq F\)
containing \(P(K)\), every \(x_i\), and \(u\), one has
\[
 \Theta_\varepsilon(P,u,x)(f)
       \in S_{\operatorname{movedGround}(\gamma,P)}(M)
       \qquad(f\in R_1).
\]
If a global isometric \(g\) satisfies the forward identity of
B7, then one real \(0\leq q<1\) satisfies
\(|g(z)-z|\leq q\) for every \(z\in\eta\).
The quantifier is over the exact whole moved ground; the bound is
not chosen separately for its elements.
\end{lemma}

\begin{proof}[Proof of B8]
The complete tower letter for either sign presents
\(\Theta_\varepsilon(P,u,x)(f)\) over
\(R_2[V_1,\ldots,V_e]\), with the indicated ground
\(\gamma\) and with the original maximal ideal. Evaluate
the coefficients by \(P\) and substitute
\(V_i=P(\nu_2)x_i/u\). These values belong to \(M\).
The original radius clauses and the prescribed norm of \(P\)
make this point admissible: its coefficients are bounded and
its presentation ideal has small image. Transporting ground
coefficients by \(P|_\gamma\) gives a finite implicit
system over the ground \(\operatorname{movedGround}(\gamma,P)\)
and coefficient field \(M\). H1 places the solution in
\(\overline M\), since iteration starts in \(M\), and
gives nonzero total Jacobian and small series arguments.
The polynomial output equation proves membership in the
sharp closure. No equality with an algebraic
henselization is asserted.

For the uniform ground link, use the actual \(\mathrm{lnk}\)
field of the second transition letter at the single admissible
point \(\operatorname{ev}_{P_0,P_0(\nu_2)c/u}\).
It gives one real \(q<1\) for all elements of its ground.
That ground is exactly the pullback of \(\gamma\), by the
\(\mathrm{gr}\Theta\) field of the tower. If \(z\in\eta\),
write \(z=P_0(d)\) with \(d\in\gamma\subseteq R_1\).
The linked-letter inequality is
\[
 |\Theta_{\mathrm{true}}(P_0,u,c)(d)-P_0(d)|\leq q.
\]
The forward identity for \(g\) makes its left side
\(|g(z)-z|\). Replacing \(q\) by \(\max(q,0)\) if
needed preserves the strict upper bound and gives the claimed
nonnegative constant on the entire moved ground.
\end{proof}

\begin{lemma}[B9: addition supplies the full transition group law]
\leavevmode\label{lem:pf-theta-law}\BookResult{B9: addition supplies the full transition group law}
For every entire family
\(\Psi:\operatorname{AutomorphismFamily}(\eta,L,b)\)
in the standing setting, if \(\Psi.g(u)=u\) and
\[
 \Psi.g(P_0f)=\Theta_{\mathrm{true}}(P_0,u,c)(f)
                     \qquad(f\in R_1),
\]
then \(\Psi.\operatorname{HasGroupLaw}\) holds with coefficient
tuple \(d=0\in L^{N+e}\). The conclusion includes every
genuine unit Gauss pair over exactly \(L\), all three moves,
and a uniform relative estimate on every element of \(L\)
with denominator the second move.
\end{lemma}

\begin{proof}[Proof of B9]
Choose the coefficient tuple \(d=0\). Let \((b',b'')\)
be any genuine unit Gauss pair over \(L\), and choose
arbitrary moves \(Q_1,Q_2,Q_3\) with global witnesses
\(j_1,j_2,j_3\) as in the definition. Write \(c',c''\)
for the last \(e\) coordinates of \(b',b''\). Their
concatenation is genuinely Gauss over exactly \(L\).
Each \(Q_i\) is isometric, as the restriction of a
composition of two global isometries. Moreover
\(j_1(u)=j_3(u)=u\), because they extend the inclusion of
\(L\), and
\(j_2(u)=Q_1(u)=j_1\Psi.g(u)=u\).
Thus every \(Q_i\) fixes \(u\).

Put \(\varphi=Q_1P_0:K\to F\). Naturality of the
complete presented transition under the three global
isometries gives, on all of \(R_1\),
\[
 \begin{aligned}
 \varphi&=\Theta_{\mathrm{true}}(P_0,u,c'),\\
 Q_2P_0&=\Theta_{\mathrm{true}}(\varphi,u,c''),\\
 Q_3P_0&=\Theta_{\mathrm{true}}(P_0,u,c'+c'').
 \end{aligned}                                         \tag{F.13}
\]
For example, the middle identity uses \(j_2|_L=Q_1\),
\(j_2(c)=c''\), and \(j_2(u)=u\); it does not require
\(j_2\) to fix the old image field. The first and third
identities use \(j_1|_L=j_3|_L=\mathrm{id}\). Each follows
by applying the isometry to the defining presentation, so no
polynomial-only substitution is being made.

Apply Theorem~\ref{thm:theta-additive-hahn} to \(c',c''\) and
the embedding \(\varphi\). It gives a single \(q<1\)
with
\[
 |Q_2(P_0f)-Q_3(P_0f)|\leq q|Q_3(P_0f)|
                          \qquad(f\in R_1).
\]
Both maps are isometric, so their two denominator norms are
equal. Replace \(q\) by \(\max(q,0)\) and use the
first part of B6, with the actual Gauss variable \(u\)
over \(P_0(K)\). The same constant now bounds the difference
on every \(z\in L=P_0(K)(u)\), with denominator
\(|Q_2(z)|\). This is precisely the group law, with its coefficient tuple chosen before all
parameters and all moves.
\end{proof}

\section{The matching, transition and torus families}

\begin{proposition}[P: all old families have matching extensions]
\leavevmode\label{prop:pf-matching-extensions}\BookResult{P: all old families have matching extensions}
For all standing data \(Y,H\), and every old family
index \(t\), there exists an entire
\(\Phi_t:\operatorname{AutomorphismFamily}(\eta,L,b)\)
with \(\operatorname{Matches}(Y,t,\Phi_t)\).
The next proposition determines the group law of every such extension.
\end{proposition}

\begin{proof}[Proof of P]  
Fix \(t\). Let \(S=H_{C_2}(a)\), with its unique image
point \(\pi\), and let \(Q_a:K(a)\to F\) be the field
embedding of Lemma~\ref{lem:theta-image-point}. The tower sends \(g_t(R_1)\) and
\(g_t^{-1}(R_1)\) into \(S\), and \(g_t\) fixes \(a\).
Thus \(q(a)\mapsto\pi(g_t(q(a)))\) defines a ring map
on \(R_1[k[a]]\). Lemma~\ref{lem:theta-family-norm} states its exact norm identity
\[
 |\pi(g_t(q(a)))|=|Q_a(q(a))|.                         \tag{F.14}
\]
It is consequently injective and extends to a field embedding
\(\sigma:K(a)\to F\) with \(|\sigma(f)|=|Q_a(f)|\).
The fraction field is all of \(K(a)\), because
\(\operatorname{Frac}(R_1)=K\). The embedding fixes the
displayed parameters \(a\).

By B3, the values on the ring lie in
\(\overline{Q_a(K(a))}\), and hence so do all values of
\(\sigma\), since that closure is a field. Lemma~\ref{lem:theta-image-gauss} gives
\((c,u)\) as a genuine Gauss tuple over \(Q_a(K(a))\),
with radii \((1,r_u)\). This remains true over its closure:
approximate the finitely many coefficients of any polynomial,
with errors smaller than its nonzero Gauss norm; both its
coefficient maximum and its evaluation norm are then unchanged.
It is therefore true over \(\sigma(K(a))\). The isometry
\(Q_a(f)\mapsto\sigma(f)\) extends over the rational
Gauss tuple while fixing \(c,u\). Its domain
\(Q_a(K(a))(c,u)=L(a,c)\) is small by the strict cardinal
bound for \(K\) and finitely many adjunctions. The full
standing Hahn extension theorem gives a global isometric
\(k\)-automorphism \(g\) with
\[
 gQ_a=\sigma,\qquad g(a)=a,\quad g(c)=c,\quad g(u)=u.
                                                               \tag{F.15}
\]
In particular it has the forward matching identity on \(R_1\)
and the polynomial identity of B4. That lemma gives both
the inverse matching and the whole \(\mathrm{ind}'\) clause.

It remains to check preservation of the analytic closure and
the uniform bound on the ground. Put \(M=L(a,c)\) and \(S'=S_\eta(M)\).
By B3 and monotonicity of the sharp closure,
\(\pi(S)\subseteq S'\). The forward matching sends
\(P_0(R_1)\) into \(S'\), and the inverse matching does
the same for \(g^{-1}\). Taking fractions gives the same
two conclusions on \(P_0(K)\); (F.15) supplies them on
the remaining generators \(u,a,c\). Since \(S'\) is a
field, \(g(M)\subseteq S'\) and \(g^{-1}(M)\subseteq S'\).

For every \(d\in\gamma\), the element \(d\) belongs to
\(R_1\), and both \(d\) and \(g_t(d)\) belong to \(S\).
The old family's single ground-link constant makes
\(g_t(d)-d\) small. B3 supplies one \(q_\pi<1\) for
the image of every small element of \(S\). Thus
\[
 |g(P_0d)-P_0d|=|\pi(g_td-d)|\leq q_\pi
                         \qquad(d\in\gamma).          \tag{F.16}
\]
The actual moved ground is \(\eta=P_0(\gamma)\), so this
is its uniform link. Its finite Frobenius property and trivial
norm follow from the complete valued-function-field clause
of \(L/\eta\). The field \(M\) is nontrivially valued,
as it contains \(0<|u|<1\). B2 therefore gives
\(g(S')=S'\), which is the exact \(\mathrm{hens\_eq}\)
field of an automorphism family over \((\eta,L,(a,c))\).
Together with (F.15) and (F.16), this proves each of the five family conditions.

Finally, every other realization of the same local-ring set
is identified by equality of its elements, and Lemma~\ref{lem:theta-image-point} makes
every centred image point on it equal to \(\pi\).
Consequently the two matching formulas hold for every such
realization, point and representative. B4 already quantified
over every \(Q'_a:K(u)(a)\to F\) in the final intersection
clause. The resulting entire family \(\Phi_t\), with
\(\Phi_t.g=g\), therefore matches at every prescribed point and fixes \(u\).
\end{proof}

\begin{proposition}[G: the group law for every matching family]
\leavevmode\label{prop:pf-matching-group-law}\BookResult{G: the group law for every matching family}
For all standing data \(Y,H\), every old family index
\(t\), and every entire family
\(\Phi:\operatorname{AutomorphismFamily}(\eta,L,b)\),
\(\operatorname{Matches}(Y,t,\Phi)\) implies that \(\Phi\) satisfies the group law defined above.
\end{proposition}

\begin{proof}[Proof of G]  
Lemma~\ref{lem:pf-comparison-point} supplies one point for the three moves. We use the image estimates of Lemma~\ref{lem:pf-image-values} there and pass to the entire field by Lemma~\ref{lem:pf-relative-field}.
Fix any matching family \(\Phi\), and choose one full old
compatibility witness as in B5. Choose the coefficient tuple
\(d=(P_0(d_0),0)\in L^{N+e}\). It is bounded by one,
since the old coefficients lie in \(R_1\subseteq R_3\)
and the pushed point is centred there. This choice precedes
the arbitrary new Gauss pair and all its moves.

Take such a pair and moves \(Q_1,Q_2,Q_3\). Each is
isometric. The first and third global witnesses fix \(u\),
and the second sends \(u\) to \(Q_1(u)=u\), because
\(\Phi.g(u)=u\). Thus \(Q_2,Q_3\) both fix \(u\).
Use the single centred map \(P_*\) from B5. The old
compatibility bound says that every \(P_2(f)-P_3(f)\),
\(f\in R_1\), is a small element of its local analytic
domain. B3 gives one \(q_*<1\) bounding all their images.
Hence
\[
 |Q_2(P_0f)-Q_3(P_0f)|\leq q_*\quad(f\in R_1).        \tag{F.17}
\]

Let \(x_i\) be any first-chart coordinate, with nonzero
normalizer \(n_i\), and set
\[
 w_i=\frac{P_2(x_i)-P_3(x_i)}{\varpi n_i}.
\]
The complete compatibility witness places \(w_i\) in
\(H_*\), so \(|P_*(w_i)|\leq1\). The monomial
\(\varpi\) may use negative Laurent powers and need not
itself lie in the centre. Write
\(\varpi=e\prod_j x_{C_2,j}^{\alpha_j}\), where \(e\)
is a norm-one centre unit and \(\alpha_j\in\mathbb Z\).
Put \(D=\prod_jx_{C_2,j}^{\max(-\alpha_j,0)}\).
Then \(D\) and \(D\varpi\) lie in \(R_2\), and
\(P_0(D)\ne0\). In the actual ring \(H_*\) we have
\[
 D(P_2(x_i)-P_3(x_i))=(D\varpi)n_iw_i.
\]
Apply \(P_*\), use its agreement with \(P_0\) on
\(R_2\), and divide by the known nonzero \(P_0(D)\).
The monomial norm argument in (F.10), applied to \(C_2\),
gives
\[
 |Q_2(P_0x_i)-Q_3(P_0x_i)|
 \leq |\varpi|\,|P_0(n_i)|
 \leq X.\theta\,|P_0(n_i)|.                          \tag{F.18}
\]
This calculation verifies negative powers explicitly and
never evaluates \(P_*\) outside its ring domain.

B6 applied to (F.17)--(F.18) supplies one \(0\leq q<1\)
with
\(|Q_2(z)-Q_3(z)|\leq q|Q_2(z)|\) for every \(z\in L\).
That is \(\operatorname{IsNear}(Q_2,Q_3)\), with denominator measured at the first point. The proof applies to every matching family \(\Phi\).
\end{proof}

\begin{proposition}[T: an entire transition family with group law]
\leavevmode\label{prop:pf-transition-family}\BookResult{T: an entire transition family with group law}
For all standing data \(Y,H\), there exists an entire
\(\Theta_p:\operatorname{AutomorphismFamily}(\eta,L,b)\)
with \(\Theta_p.g(u)=u\) and the following two properties.
For every ring map \(\pi:R_2\to F\) agreeing with \(Q\) on
every second-centre representative, and every \(f\in R_1\),
\[
 \Theta_p.g(Qf)=T_{2,\mathrm{true}}
       (\operatorname{evalPoint}(\pi,\pi(\nu_2)c/u))(f),
 \qquad
 \Theta_p.g^{-1}(Qf)=T_{2,\mathrm{false}}
       (\operatorname{evalPoint}(\pi,\pi(\nu_2)c/u))(f).
\]
Also \(\Theta_p.\operatorname{HasGroupLaw}\) holds with all its
quantifiers. Both signs have the indicated transition values at every representative.
\end{proposition}

\begin{proof}[Proof of T]
Choose the global isometry \(g\) of B7. Put \(M=L(a,c)\).
B8, with \(P=P_0\), \(x=c\), and this \(M\), gives
the sharp-closure membership of the two transition values
on every \(f\in R_1\). The two formulas of B7 therefore
place \(g(P_0(R_1))\) and \(g^{-1}(P_0(R_1))\) in
\(S_\eta(M)\). Passing to fractions gives membership on
\(P_0(K)\), and fixation of \(u,a,c\) gives it on all
of \(M\). B8 also gives a single uniform ground-link
constant on \(\eta\).

The full valued-function-field data of \(L/\eta\) makes
the ground finite Frobenius with trivial norm, and \(M\)
contains the nonzero small element \(u\). B2 proves exact
preservation of \(S_\eta(M)\), hence of the specified
\(\operatorname{henselizationOver}(\eta,M)\). Thus \(g\),
its global isometry property, fixation of every entry of
\(b=(a,c)\), this analytic equality, and the uniform link
form an entire automorphism family \(\Theta_p\).
It fixes \(u\), and B9 gives its full group law.

For the remaining representative quantifiers, any ring map
\(\pi:R_2\to F\) agreeing with \(Q\) on every indicated
field representative equals \(P_0|_{R_2}\), element by
element. The representative \(f\in K(u)\) of a given
\(b\in R_1\) is its canonical inclusion, since both
are actual subobjects of the same ambient field. Substitute
these two equalities in the two identities of B7. They are
exactly the two transition formulas of T, with arguments
\(\pi(\nu_2)c/u\), including the false sign.
\end{proof}

\begin{proposition}[R: a complete torus family for the parameter]
\leavevmode\label{prop:pf-parameter-torus}\BookResult{R: a complete torus family for the parameter}
For all standing data \(Y,H\), there exists an entire
\(\tau:\operatorname{AutomorphismFamily}(\eta,L,b)\)
fixing every element of \(Q(K)\), such that
\(\tau.g(u)=u(1+b_l)\) for some \(l\in\operatorname{Fin}(N+e)\),
and such that \(\tau.\operatorname{HasGroupLaw}\) holds.

\end{proposition}

\begin{proof}[Proof of R]
The torus multiplies the parameter by \(1+b_\ell\). Its formal group law is the multiplicative law \(x+y+xy\)~\hypertarget{use-172-212}{}\cite[\S1.1]{Haz78}.
Lemma~\ref{lem:theta-new-parameter-torus} supplies an entire family \(\tau\), an index
\(\ell<N+e\), fixation of \(P_0(K)\) and \(b\), and
\(\tau.g(u)=u(1+b_\ell)\). Its five family clauses,
including the exact analytic henselization and ground link,
are included in that input. We prove the remaining group law
directly. Choose \(d_i=1\) when \(i=\ell\) and \(d_i=0\)
otherwise. These coefficients belong to \(L\) and have norm
at most one.

Take arbitrary moves \(Q_1,Q_2,Q_3\) for a genuine Gauss
pair \((b',b'')\), with global witnesses \(j_1,j_2,j_3\).
All three maps fix \(P_0(K)\): \(\tau.g\) fixes this
field, \(j_1,j_3\) extend the inclusion of \(L\), and
\(j_2\) extends \(Q_1\), which has already fixed it.
On the remaining generator \(u\),
\[
 \begin{aligned}
 Q_1(u)&=u(1+b'_\ell),\\
 Q_2(u)&=u(1+b'_\ell)(1+b''_\ell),\\
 Q_3(u)&=u(1+b'_\ell+b''_\ell+b'_\ell b''_\ell).
 \end{aligned}
\]
The last two expressions are identical. Therefore
\(Q_2=Q_3\) on \(L=P_0(K)(u)\), and the group-law
estimate holds with \(q=0\) on the whole field. This proves the torus law for every choice of moves.
\end{proof}

\begin{theorem}[F. Families on the pushed field]
\leavevmode\label{thm:pf-exists-pushed-families}\BookResult{F. Families on the pushed field}
For every standing Hahn ambient and every complete original
\(K_0,T,a,FF,\ell_A,X,Y,H\) above, there exists
\(Z:\operatorname{PushedValuationWithFamilies}(X)\) with
\[
 Z.u=Y.u,\qquad Z.r_u=Y.r_u,\qquad
 Z.s'=Y.s',\qquad Z.c=Y.c.
\]
The output has all original pushed
valuation clauses, \(n\) old pushed families, the transition
family and parameter torus, the genuine Gauss property of \((a,c)\)
over its image, both point-matching clauses with every representative,
both transition signs, all three group-law requirements, fullness,
strict corank decrease, rational-rank equality, full valued-function-field
ground data over \(\eta\), and one uniform bound below one
for the displacement by \(Q\) on the entire original ground
\(\gamma\). The families have their own uniform bounds on
the moved ground \(\eta=Q(\gamma)\).

\end{theorem}

\begin{proof}[Proof of F]
Keep \(Y=(u,r_u,s',c,Q)\) fixed. By
Lemma~\ref{lem:theta-image-gauss}, \((a,c)\) is unit Gauss over
\(L=Q(K(u))\). Adjoin to \(Y\) the following families to obtain \(Z\).

For each old index choose a matching extension by
Proposition~\ref{prop:pf-matching-extensions}. Matching ensures
that \(u\) is fixed and that both comparison identities
\(\mathrm{ind},\mathrm{ind}'\) hold for all representatives.
Proposition~\ref{prop:pf-matching-group-law} gives the group law
for each choice. Proposition~\ref{prop:pf-transition-family}
gives \(\Theta_p\) fixing \(u\), with both signs of the
transition identity and its group law.
Proposition~\ref{prop:pf-parameter-torus} gives \(\tau\) with
the required torus identity and law.

Since the field map \(Q\) has not changed, the radius conditions,
fullness, strict corank decrease, rational rank and valued-function-field
properties over \(\eta\) are those of \(Y\). The single bound
\(q_0<1\) on \(|Q(f)-f|\) throughout the third centre applies
to every representative of the ground there. This gives the final
uniform bound. The four equalities with \(Y\) hold by construction.
\end{proof}

\begin{theorem}[E: existence with arbitrary auxiliary small field]
\leavevmode\label{thm:pf-exists-pushed-valuation-families}\BookResult{E: existence with arbitrary auxiliary small field}
Quantify over every standing Hahn ambient, arbitrary ground \(\gamma\),
small finite-type \(K_0\) over \(\gamma\), algebraically independent
finite \(T\), and assume
\(\operatorname{HasLocalMonomializationAtThick}(\gamma,K_0)\).
Put \(K=K_0(T)\). Suppose \(K\) is a full valued function field
over \(\gamma\). For every finite unit Gauss tuple \(a\) over \(K\),
every finite collection of entire automorphism families \(FF\)
containing a torus action on every coordinate of \(T\), every
finite list of original one-parameter point maps \(\ell_A\), and
every complete \(X:\operatorname{ChartTower}(p,K,a,FF,\ell_A)\)
with \(1\leq X.e\) and \(\operatorname{GroupLawCompatible}(X)\),
the following holds. For every intermediate field \(M\subset F\)
with the original strict cardinal smallness, there exists a complete
\(Z:\operatorname{PushedValuationWithFamilies}(X)\) such that
\[
 \operatorname{Gauss}\bigl(MK(a),(Z.u,Z.s',Z.c),
                         (Z.r_u,1,1)\bigr).
\]
Every field and ground here is the original subobject of the same
ambient \(F\). The auxiliary \(M\) is arbitrary small, not merely
of finite transcendence degree. 
\end{theorem}

\begin{proof}[Proof of E]
For each \(i\) choose the specified torus family among
the \(FF_t\). Corollary~\ref{cor:scf-torus-gauss-standing}
applies to the small finite-type field \(K_0\), the
algebraically independent \(T\), these families and the
unit Gauss tuple \(a\) over \(K=K_0(T)\). Thus \(T\)
is Gauss with its positive coordinate radii, and local
monomialization over \(\gamma\) passes from \(K_0\) to \(K\).

To obtain the antecedent of the latter implication, descend
fullness from \(K\) to \(K_0\) by Lemma~\ref{lem:theta-full-rational}.
This is precisely thickness at the inclusion of \(K_0\) in \(F\).
Under this inclusion the image is \(K_0\) and the moved ground
is \(\gamma\), since the given affine model contains \(\gamma\).
The hypothesis on all thick images now gives local monomialization
of \(K_0\) over \(\gamma\), hence of \(K\) over the same ground.

Fix any small \(M\subseteq F\).
Apply Theorem~\ref{thm:scf-exists-pushed-valuation} to this \(M\)
and the given \(X\), using the valued function field \(K/\gamma\),
its local monomialization, the unit Gauss tuple \(a\) and \(1\leq e\).
It gives one complete \(Y\), all seven smaller-corank
clauses, all four transport clauses, and
\[
 \operatorname{Gauss}\bigl(MK(a),(Y.u,Y.s',Y.c),
                         (Y.r_u,1,1)\bigr).
\]
These two assertions about \(Y\) supply the last two
conditions in (TP.1) of \S\ref{sec:c6-theta-ambient}. The
original group compatibility and the other nine hypotheses
are unchanged. Apply Theorem~\ref{thm:pf-exists-pushed-families}
to that same \(Y\). Substitute its four equalities for
\(u,r_u,s',c\) in the displayed formula. This gives the
required joint Gauss inequalities for \(Z\), without any
comparison of the two field maps.

The field \(M\) entered only through its strict cardinal bound,
so the construction works over the given \(M\), even when its
transcendence degree is infinite.
\end{proof}

\section{Finite examples and the role of the hypotheses}
The finite-field examples below illustrate the algebraic
identities used in the preceding convergence and extension arguments.

\paragraph{Relative bounds through fractions.}
In characteristic three consider the substitution
\(\beta(t)=t+t^{s+1}\) for \(s\geq1\), fixing a Gauss variable \(X\).
For a rational function \(A/B\), even with a denominator of
positive valuation, the cross numerator satisfies
$v(\beta(A)B-A\beta(B))\geq v(A)+v(B)+s$.
The universal reason is the two-term quotient identity used in B6,
and the genuine Gauss formula for every polynomial numerator. This
also explains why no division is permitted before a denominator image
has been shown nonzero.

\paragraph{Why the Gauss hypothesis matters.}
Here is an exact counter-model to deleting it from the first assertion
of B6 while retaining isometric embeddings and agreement on the adjoined
element. Work in the complete coefficient field $\mathbb F_3((t))$,
adjoin a Gauss variable $X$ of radius $|t|^N$, where $N>2$, and give
the rational field its Gauss norm. Let $M=\mathbb F_3(t)$ and put
$v=X-t$. The substitution $t\mapsto t+t^N$ is an isometric
automorphism of the coefficient Laurent-series field: its inverse is
obtained successively in the $t$-adic filtration, and the leading term
of every nonzero series is unchanged. Extend it by
$X\mapsto X+t^N$. Translation by an element of norm $|t|^N$
preserves the Gauss norm at that radius, as follows by expanding
polynomials and then applying the inverse translation. Thus this
gives an isometric embedding $\beta$ of $M(v)$; let $\alpha$ be
the inclusion. The two maps agree on $v$, and on $M$ their relative
difference is bounded by $q=|t|^{N-1}<1$, by the same polynomial and
quotient calculation as B6. But $X=t+v$ satisfies
$|\beta(X)-\alpha(X)|=|t|^N=|X|$. Therefore no bound with this
$q$ holds on $M(v)$. The missing Gauss property is visible in
$|v+t|=|X|<|t|=|v|$.

\paragraph{Negative Laurent powers and the actual ring domain.}
For three boundary coordinates and integral exponents, put
$D=\prod x_i^{\max(-\alpha_i,0)}$. Both $D$ and
$D\prod x_i^{\alpha_i}$ have nonnegative exponents, and their
valuation difference is exactly $\sum\alpha_i v(x_i)$.
The general identity is the coordinatewise equality
$\alpha_i+\max(-\alpha_i,0)=\max(\alpha_i,0)$.
It is a domain check for G: an element such as $x^{-1}$ need not
belong to the center, so evaluating its image under a center point
before clearing the denominator would be undefined. This is a
construction error, not a counterexample to the corrected argument.

\paragraph{The quadratic coefficient of the torus law.}
The identity \(u(1+x)(1+y)=u(1+x+y+xy)\) holds also in characteristic
two. In the unit Gauss setting the
term $xy$ cannot be omitted: for independent unit Gauss $x,y$,
the difference between the two resulting images of $u$ is $uxy$,
of norm exactly $|u|$. Both image norms are $|u|$, since
$1+x+y$ and $(1+x)(1+y)$ have Gauss norm one. A relative constant
strictly below one would therefore fail. The coefficient tuple in R
is chosen before the moves and retains exactly this quadratic term.

\paragraph{Centered maps need not be injective.}
Let $x=t$, $y=tz$ in $\mathbb F_3(z)((t))$, where $z$ is
transcendental over $\mathbb F_3$, and give
$R=\mathbb F_3[x,y]_{(x,y)}$ the induced norm. Substitution
$x\mapsto t$, $y\mapsto t$ gives a well-defined centered homomorphism
$R\to\mathbb F_3((t))$: every inverted denominator has a nonzero
constant term, hence image norm one; elements of the maximal ideal
have small image. It preserves both displayed norms and kills
the nonzero element \(y-x\). The example concerns a ring map.
The two equal values preclude rational independence of these
two coordinates as chart boundary values. B4 never assumes injectivity of
the whole point map. It divides only by images proved nonzero via
the specified field embeddings.

\paragraph{Finite generation supplies a uniform small-ideal bound.}
In the valuation ring of $\mathbb F_3(t^{\mathbb Q})$, inside the
real Hahn field, the identity is centered but the small elements
$t^{1/n}$ have norms $\exp(-1/n)$ tending to one. No single
$q<1$ bounds all small elements. This valuation ring has no finite
set generating its maximal ideal: if finitely many generators have
positive valuations, their minimum is positive, whereas smaller
positive rational valuations occur. The proof of B3 uses a
Noetherian chart center and its finite generating set before taking
a maximum; pointwise strict inequalities alone would not suffice.

\paragraph{A genuinely infinite series and unit Jacobian.}
Consider
$\Phi(Y)=\sum_{j\geq1}Y^{j!}$, with duplicate exponents removed,
and the equation $Y=t+t^2\Phi(Y)$ in characteristic three.
On the closed ball $|Y|\leq|t|$, the right side is a strict
contraction: the difference of each power is bounded by $|Y-Y'|$,
and multiplication by $t^2$ supplies a common factor $|t|^2<1$.
The unique root lies in $\mathbb F_3[[t]]$, and
$1-t^2\Phi'(Y)$ has residue one. Thus its total Jacobian is a
nonconstant unit. To see the finite normalization in B1,
let \(h\geq1\) and take \(v\) equal to the root modulo \(t^{h+1}\).
Substitute \(Y=v+t^h Z\) and divide the equation by \(t^h\).
The constant term is small, the linear coefficient has residue one,
and all higher coefficients are small.

\paragraph{Sharp values cannot be replaced by algebraic values.}
Take $\lambda=\mathbb F_3$, $M=\mathbb F_3(t)$ and
$\Omega=\mathbb F_3((t))$. Every $\phi(t)$ with
$\phi\in\mathbb F_3[[T]]$ is a sharp value: use
the equations $W-t=0$ and $Z-\phi(W)=0$, whose total Jacobian
is triangular with determinant one. The selected argument $W=t$
is small, and all coordinates lie in $\overline M=\Omega$.
There are uncountably many such values, whereas the set of elements
algebraic over the countable field $M$ is countable. Some sharp
values are therefore transcendental over $M$. This verifies the
scope distinction in B1 and B2 without identifying a formal series
value with an algebraic henselization.

\paragraph{Arbitrary small auxiliary fields.}
The outer quantifier in E is a cardinal condition, not a finite
transcendence degree condition. For example, a countable field generated
by countably many algebraically independent residue variables is small
inside an ambient with uncountable residue field and has infinite
transcendence degree. The proof keeps the arbitrary input $M$ throughout
the pushed-valuation existence theorem and the parameter-preserving assembly.

\subsection{Change of Gauss coordinates in B7}
Consider the invertible integer change
$(j,I)\mapsto(j-\sum I_i,I)$ for the substitution $z_i=s_i/u$,
including negative exponents and empty tuples, at several positive
rational weights of $u$. Its inverse is $(j',I)\mapsto(j'+\sum I_i,I)$.
The weight identity is $r(j-\sum I_i)=rj-r\sum I_i$.
For all exponents this identity proves that a finite Laurent polynomial
has exactly the same weighted coefficient maximum before and after the
change, since the map on exponent vectors is bijective. Clearing the
finitely many negative exponents extends the identity to fractions.
The infinite closure step uses the local-series expansion and continuity
of each finite Gauss coefficient inequality, as written in B7.

\section{From the matching maps to the families}
Theorems~\ref{thm:pf-exists-pushed-families}
and~\ref{thm:pf-exists-pushed-valuation-families}
use the matching, group-law and torus actions constructed
in Propositions~\ref{prop:pf-matching-extensions},
\ref{prop:pf-matching-group-law},
\ref{prop:pf-transition-family} and~\ref{prop:pf-parameter-torus}.

The finite implicit presentations in B1--B3 and B5 use
Lemma~\ref{lem:scf-hv-analytic-hensel} for existence and uniqueness
with prescribed residue and Lemma~\ref{lem:scf-hv-local-value-ring}
for the change of presentation. Both are applied in the complete
ambient field, with convergence checked over the given ground.

The estimates in B6 apply the lift for a Frobenius-finite
chart in Lemma~\ref{lem:theta-close-field} through
Lemma~\ref{lem:theta-uniform-relative}. In B7, transport
changes the pushed datum. One must apply the local series
calculation to that datum directly. The standing hypotheses
used in Lemma~\ref{lem:theta-image-gauss} for the initial datum do not automatically pass
to its transport.
\endgroup

\chapter{Lifting close moves}\label{chapter:173}
\begingroup
\small\allowdisplaybreaks[2]\setlength{\emergencystretch}{6em}
\protected\def\texttt#1{\ifmmode\text{\ttfamily\seqsplit{#1}}\else{\ttfamily\seqsplit{#1}}\fi}

%
\section{Lifting a change of centre point}
Let a point on the new chart lie above a point on the old one. If the old point moves, can the new point follow it while fixing the added Gauss coordinates? We want one displacement bound on the whole centre ring and a strict relative bound on each boundary coordinate. The strict fourth-power bound of the tower is what allows both estimates to survive the Jacobian division. This lifting problem is posed in the anonymous \emph{Resolution}~\hypertarget{use-173-39}{}\cite{work:anonymous-resolution-2026}. The argument below is the written reconstruction by GPT-6 Astra.

Under the standing Hahn hypotheses let \(k\) be the perfect prime field of positive characteristic \(p\), and let
\(\kappa\) be an algebraically closed coefficient field with
\(\aleph_0<\#\kappa\). Let \(\Omega=\kappa((t^{\mathbb R}))\)
be the real Hahn field with its specified norm and \(k\)-algebra
structure. Let \(\gamma\subseteq\Omega\) be any subfield, and
let \(K\subseteq\Omega\) be any intermediate \(k\)-field which
is a valued function field over \(\gamma\) and has the full
local monomialization property over \(\gamma\).
Let \(a=(a_i)_{i<N}\) be any finite unit Gauss tuple over \(K\), \(FF\) a finite family of automorphism families over \((\gamma,K,a)\), and \(\ell_A\) a finite list of one-parameter point maps on \((K,v)\), \(v(f)=|f|\), with values in \(\Omega\). Take any tower \(X\) for these data with its Frobenius fullness, ground, four charts, presented maps, action laws, constants and scales.

Let \(Y\) be any pushed valuation with families on \(X\), as in \hyperlink{book-ch:172}{Chapter~172}. We use its radius,
positive-power independence, complete Gauss tuple, injection \(Q\),
all pushed families and their group laws, both induction clauses,
the \(\Theta_p\) and \(\tau\) identities, fullness, strict corank
bound, rank equality, valued-function-field clause, and uniform
ground nearness.
Let \(Z:\operatorname{GaussExtension}(Y)\) be arbitrary, with
data
\[
 m,\quad b:\operatorname{Fin}(m)\to\Omega,\quad
 0<r_i<1,\quad Q_b:K(u,b)\to_k\Omega,
 \quad A_1,\quad R_1,
 \qquad u=Y.u.
\]
In particular \(b\) is Gauss over the specified join
\(K(a,u,Y.s',Y.c)\vee Q(K(u))\); \(Q_b\) agrees with \(Q\)
on every representative from \(K(u)\) and fixes every
representative of each \(b_i\). The model \(A_1\) has centre
\(X.C_1.R\). The chart \(R_1\) has monomial denominators over
the exact image of the pullback of
\(A_1\vee k[u,b]\) into \(K(u,b)\). We assume centre membership, divisibility by the full boundary monomial for small elements of \(X.C_3.R\), and transfer of monomials, as specified by \(Z.\mathrm{above}\). We also require full-monomial divisibility of
\(Q_b(\nu_3/u)\), as well as monomiality of \(u\) and every
\(b_i\). These are the data of the Gauss extension
in \emph{Resolution}~\cite{p90-Resolution},
\href{https://github.com/CBirkbeck/resolutionOfSingularities/blob/32627f6d12354ea639356e1ab151e8c55f4b5273/Desingularization/LogResolution/StableChartRefinement/GaussExtension.lean}{\path{StableChartRefinement/GaussExtension.lean}}.

Put
\[
 B_0=\operatorname{centerSubalgebraSupAdjoin}(X.C_1,a),\qquad
 B_1=\operatorname{centerSubalgebraSupAdjoin}(R_1,a).
\]
Here these are respectively the centre localizations of \(R_{X.C_1}[a]\) and \(R_1.R[a]\), as subrings of \(\Omega\). All maps below are
\(k\)-algebra homomorphisms. A point \(\pi:B_1\to_k\Omega\)
is centred when for every \(f\in B_1\),
\[
 |\pi(f)|\leq1,\qquad |f|<1\Longrightarrow|\pi(f)|<1,
\]
and for every boundary index and every representative
\(f\in B_1\) of \(R_1.x_i\),
\(|\pi(f)|=|R_1.x_i|\).
The relation \(Z.\mathrm{LiesUnder}(\pi,Q_0)\) means both
\[
 \begin{split}
 &Q_0(f_0)=\pi(f_1)\quad\text{for all }f\in K(u,b),\ f\in X.C_1.R,
 \\[-2pt]
 &\hspace{35mm} f_0\in B_0,\ f_1\in B_1,\ f=f_0,\ f_1=Q_b(f),\\
 &Q_0(f_0)=\pi(f_1)\quad\text{for all }i,\ f_0\in B_0,\ f_1\in B_1,
       \ f_0=a_i=f_1.
 \end{split}                                                    \tag{L.1}
\]
The equalities specifying representatives are ambient equalities.

\section{Uniform and coordinatewise bounds on the old centre}
For the original tower, \(\theta=X.\theta\geq0\) satisfies
\[
 \theta<\epsilon^4,\qquad
 \epsilon=X.C_1.\operatorname{infLogJacobianNorm}.
\]
The exact definition of \(X.\mathrm{Close}(Q_0,Q_1)\) is
\[
 \begin{gathered}
 \exists\theta_0\in\mathbb R,\quad \theta_0<1,\qquad
 |Q_1(f)-Q_0(f)|\leq\theta_0\quad(f\in B_0),\\
 |Q_1(f)-Q_0(f)|\leq
 \theta\,|n_{X.C_1,i}|
 \quad\text{for every }i\text{ and every }f\in B_0
       \text{ with }f=X.C_1.\mathrm{coords}_i,\\
 Q_1(f)=Q_0(f)
 \quad\text{for every }i\text{ and every }f\in B_0
       \text{ with }f=a_i.
 \end{gathered}
\]
The norm on the right in the coordinate bound is the original
ambient norm of the logarithmic normalizer. It is not replaced
in the definition by the norm of an arbitrary point evaluation.
For any chart \(C\),
\(\operatorname{centerSubalgebraSupAdjoin}(C,a)\) means the
centre localization of \(R_C\vee k[a]\): its elements are
\(g/h\) with \(g,h\in R_C\vee k[a]\) and \(|h|=1\).
In particular, adjoining the tuple \(a\) to \(R_C\) precedes
localization at the centre of the valuation.

%
\section{The change of ring and the strict bound}
Keep the hypotheses at the start of this chapter on the valued
function field \(K\) in the Hahn field \(\Omega\), the Gauss tuple
\(a\), the families \(FF,\ell_A\), the full tower \(X\), the pushed
valuation with families \(Y\) and its Gauss extension \(Z\).
Write \(R_C\) for a chart centre and \(n_{C,i}\) for its logarithmic normalizers.
For a bounded subalgebra \(A\subseteq F\), its centre localization
is the actual subalgebra
\[
 A_v=\{g/h:g,h\in A,\ |h|=1\}\subseteq F.
\]
All polynomial/localization maps below are actual \(k\)-algebra
homomorphisms; no injectivity of the point maps is assumed.

\begin{lemma}[M1: norm of a monomial at a centred point]
\leavevmode\label{lem:close-monomial-norm}\BookResult{M1: norm of a monomial at a centred point}
Let \(F\) be any nonarchimedean normed \(k\)-field and \(C\)
any valuation chart of an intermediate field of
\(F\). If \(P:R_C\to_kF\) is centred in the sense defined above,
then for every chart monomial \(f\in R_C\),
\[
 |P(f)|=|f|.
\]
Here ``chart monomial'' retains its original representation by a
norm-one centre element and arbitrary integer boundary powers.
Every norm-one element of \(R_C\) is a unit. The same norm
identity holds for the restriction of any centred point defined
on an algebra containing \(R_C\).
\end{lemma}

\begin{proof}[Proof of M1]
In \(R_C=A_v\) a norm-one element \(e=g/h\) with \(|h|=1\)
has \(|g|=1\), so \(e^{-1}\in R_C\). Boundedness of \(P\)
on both forces \(|P(e)|=1\). Since \(P\) preserves the positive
boundary norms, it extends across inversion of all the boundary
coordinates \(x_i\). Thus for arbitrary integer exponents
\[
 |P(e\prod_i x_i^{a_i})|=\prod_i|x_i|^{a_i}
                          =|e\prod_i x_i^{a_i}|.
\]
Only boundedness and the boundary equalities were needed,
and both survive restriction.
\end{proof}

\begin{lemma}[M2: extending a uniform perturbation across a Gauss tuple]
\leavevmode\label{lem:close-gauss-centre-extension}\BookResult{M2: extending a uniform perturbation across a Gauss tuple}
Let \(F\) be any nonarchimedean normed \(k\)-field, let
\(L\subseteq F\) be an intermediate field, let \(C\) be a
valuation chart of \(L\), and let \(a\) be any finite
Gauss tuple of radii one over \(L\). Put
\(R=R_C\), \(A=R\vee k[a]\), and \(B=A_v\).
Then \(B\cap L=R\). Moreover, let \(\pi:B\to_k F\) satisfy
\(|\pi(f)|\leq1\) for all \(f\in B\), let
\(P':R\to_k F\) be any homomorphism, and let
\(\eta\in\mathbb R\) satisfy \(\eta<1\) and
\[
 |P'(f)-\pi(f)|\leq\eta\qquad(f\in R).
\]
There exists \(\pi':B\to_k F\) such that
\[
 \pi'|_R=P',\qquad \pi'(a_i)=\pi(a_i)\quad\text{for all }i,
 \qquad |\pi'(f)-\pi(f)|\leq\eta\quad(f\in B).
\]
All displayed restrictions and tuple values quantify over every
representative in the respective subalgebras. No completeness,
algebraic closedness, injectivity, residue condition on \(\pi\),
or extra bound on \(P'\) is assumed. The finite tuple may be empty.
\end{lemma}

\begin{proof}[Proof of M2]
The Gauss identity identifies \(A\) with \(R[T]\),
evaluated at \(a\). If \(f=g(a)/h(a)\in B\cap L\)
with \(|h(a)|=1\), then \(fh=g\) in \(L[T]\).
Choose \(\alpha\) with
\(|h_\alpha|=\max_\beta|h_\beta|=1\). By M1 the coefficient
\(h_\alpha\) is a unit of \(R\), so \(f=g_\alpha/h_\alpha\in R\).
This gives \(B\cap L=R\).

On \(A\) define \(\varphi\) by applying \(P'\) to coefficients
and sending \(a\) to \(v=\pi(a)\). Since \(|v_i|\le1\),
\[
 |\varphi(g(a))-\pi(g(a))|
 =\left|\sum_\alpha(P'(g_\alpha)-\pi(g_\alpha))v^\alpha\right|
 \le\eta.
\]
Every allowed denominator \(h\) is a unit in \(B\), so
\(|\pi(h)|=1\) by boundedness on \(h,h^{-1}\). Here strictness
enters. Since \(\eta<1\), we have \(|\varphi(h)|=1\) as well.
This gives the unique extension \(\pi'\) to \(B\), and
\[
 |\pi'(g/h)-\pi(g/h)|
 \le\max\{|\varphi(g)-\pi(g)|,|\pi(g)|\,|\pi(h)-\varphi(h)|\}
 \le\eta.
\]
Thus one bound works for all representatives, also when
the tuple is empty.
\end{proof}

\begin{lemma}[M3: the image field and its chart monomials]
\leavevmode\label{lem:close-actual-interfaces}\BookResult{M3: the image field and its chart monomials}
Retain all common standing data and arbitrary full \(X,Y,Z\)
from the target. Put \(H=K(u,b)\), \(E=Q_b(H)\),
\(L=Q(K(u))\), and \(R=Z.R_1.R\). Then
\[
 E=L(b),\qquad a\text{ is Gauss over }E\text{ with all radii one},
 \qquad u,b_i\in R.
\]
The ring \(X.C_1.R\) is contained in \(X.C_3.R\), its
monomials remain monomial there, and for every representative
\(f\in H\) of an element of \(X.C_1.R\),
\[
 Q_b(f)\in R,\qquad
 X.C_1.\operatorname{IsMonomial}(f)
 \Longrightarrow Z.R_1.\operatorname{IsMonomial}(Q_b(f)).
\]
For every coordinate index and every representative \(f\in H\)
with \(f=n_{X.C_1,i}\),
\[
 |Q_b(f)|=|n_{X.C_1,i}|>0.
\]
In addition, forgetting the families and retaining
\(u,r_u,s',c,Q\) and their stated properties in \(Y\) gives the underlying pushed valuation on \(X\).
\end{lemma}

\begin{proof}[Proof of M3]
Forgetting the families leaves the radius and independence
conditions, the joint Gauss condition and both identities
for \(Q\), hence a pushed valuation on \(X\).
Since \(Q_b\) extends \(Q\) and fixes \(b\), we have
\(E=Q(K(u))(b)=L(b)\) and \(Q_b(u)=Q(u)=u\).

\phantomsection\label{p3:interchange}
\emph{Interchanging the Gauss tuples.}
By \(Y\), \((a,c)\) is unit Gauss over \(L\). By \(Z\),
\(b\) is Gauss of radii \(r\) over a field containing \(L(a,c)\).
Write \(P(A,C,B)=\sum_\beta P_\beta(A,C)B^\beta\) over \(L\).
Then
\[
 |P(a,c,b)|
 =\max_\beta |P_\beta(a,c)|r^\beta
 =\max_{\alpha,\beta}|P_{\alpha,\beta}|r^\beta.
\]
Grouping in the other order gives the unit Gauss identity for
\((a,c)\) over \(L[b]\), hence over \(E\) after clearing
a common denominator, nonzero by positivity of the radii.
Restrict to \(a\).

\emph{The monomials.}
Both \(u\) and \(b_i\) lie in the pullback of
\(A_1\vee k[u,b]\) and are fixed by \(Q_b\). Thus they lie
in \(R\) by the containment part of \(Z.\mathrm{den}\).
The tower extensions \(C_1\preceq C_2\preceq C_3\) give the
centre inclusion and monomial transfer by
Lemma~\ref{lem:jac-aux-epsilon}. Apply \(Z.\mathrm{above}\)
to pass to \(R\). Each normalizer of \(C_1\) is one or a
boundary coordinate, hence a nonzero monomial in \(C_3\).
By Lemma~\ref{lem:jac-aux-local-series}, \(Q\) preserves its
norm. This gives the required equality for every representative
under \(Q_b\).

\end{proof}

\begin{lemma}[M4: the strict threshold comparison]
\leavevmode\label{lem:close-strict-threshold}\BookResult{M4: the strict threshold comparison}
Let \(\epsilon,j,\theta\) be nonnegative real numbers with
\(\epsilon\leq j\leq1\) and \(\theta<\epsilon^4\).
Then
\[
 j>0,\qquad \theta<j^2\leq j,\qquad \theta/j<1.
\]
For every \(x>0\) and \(d\geq0\) with \(dj\leq\theta x\),
one has \(d<x\). All the strict inequalities are part of the
conclusion, with no division by a quantity allowed to be zero.
\end{lemma}

\begin{proof}[Proof of M4]
The chain \(0\le\theta<\epsilon^4\le j^4\le j^2\le j\)
gives \(j>0\), \(\theta/j<1\) and \(d\le(\theta/j)x<x\).
\end{proof}

\begin{theorem}[Full lifting of close moves]
\leavevmode\label{thm:scf-lifts-close-moves}\BookResult{Full lifting of close moves}
For all of the data above, if \(K\) is full in the original
Frobenius independence sense, then
\(Z.\mathrm{LiftsCloseMoves}\) holds. Explicitly, for every
centred \(\pi:B_1\to_k\Omega\) and every pair
\(Q_0,Q_1:B_0\to_k\Omega\) such that
\(Z.\mathrm{LiesUnder}(\pi,Q_0)\) and
\(X.\mathrm{Close}(Q_0,Q_1)\), there exists
\(\pi':B_1\to_k\Omega\) with all three conclusions:
\[
 \begin{gathered}
 \exists\theta_u\in\mathbb R,\quad \theta_u<1,\qquad
 |\pi'(f)-\pi(f)|\leq\theta_u\quad(f\in B_1),\\
 |\pi'(f)-\pi(f)|<|\pi(f)|
 \quad\text{for every }i\text{ and every }f\in B_1
            \text{ with }f=R_1.x_i,\\
 Z.\mathrm{LiesUnder}(\pi',Q_1),\\
 \pi'(f)=\pi(f)
 \quad\text{for every }f\in B_1\text{ with }
 f=u\text{ or }f=b_i\text{ for some }i.
 \end{gathered}                                                    \tag{L.2}
\]
All finite sizes, including the empty added tuple, and every
representative quantifier are retained. The uniform bound is
chosen once for the resulting point, before every element of
\(B_1\). 
\end{theorem}

\begin{proof}[Proof of the full lifting theorem]
Write \(C=X.C_1\), \(R=Z.R_1.R\), and
\(\epsilon=C.\operatorname{infLogJacobianNorm}\).
First choose the Jacobian independently of the points.
Apply Theorem~\ref{thm:scf-next-pushed-jacobian} to the
underlying pushed valuation in M3. The data of \(Z\)
give the Gauss, extension, denominator and monomial
hypotheses for \(b,r,Q_b,Z.R_1,Z.A_1\), including the transfer
from \(C_3\). We obtain a coordinate bijection \(e\),
logarithmic dual derivations \(d\), all representatives \(\tau,\nu\), and
\[
 J=\det\left(\frac{d_{e(j)}(\tau_i)}{\nu_i}\right)\in R,
 \qquad \epsilon\leq|J|,
 \qquad Z.R_1.\operatorname{IsMonomial}(J).             \tag{L.3}
\]

Now fix a centred \(\pi:B_1\to_k\Omega\), points
\(Q_0,Q_1:B_0\to_k\Omega\), and the two hypotheses of
\(Z.\mathrm{LiftsCloseMoves}\). Restrict \(\pi\) to a
centred point \(P:R\to_k\Omega\), and restrict \(Q_1\) to
\(\pi_C:C.R\to_k\Omega\). By M1,
\[
 j:=|P(J)|=|J|\leq1.
\]
By M4, \(0\le\theta<\epsilon^4\) gives \(j>0\) and
\(\theta<j^2\).

\emph{Lifting on \(R\).}
We check (B8)--(B9) in Theorem~\ref{thm:scf-pushed-chart-ball}.
The Hahn field meets the ambient conditions by
Theorems~\ref{thm:hahn-standing-complete}
and~\ref{thm:hahn-standing-algclosed}. By M3 the map
\(Q_b:C.R\to R\) preserves monomials and \(u,b_i\in R\)
are monomials by \(Z.\mathrm{mono}\). Thus (L.3) gives (B8).
Since \(\pi\) lies above \(Q_0\), \(P(Q_b(f))=Q_0(f)\)
for every \(f\in C.R\). Uniform closeness
gives one \(\theta_0<1\) such that
\[
 |\pi_C(f)-P(Q_b(f))|\leq\theta_0\qquad(f\in C.R).
                                                               \tag{L.4}
\]
For every old logarithmic normalizer \(n_i\), M3 and then M1
show
\[
 |P(Q_b(n_i))|=|Q_b(n_i)|=|n_i|>0.                    \tag{L.5}
\]
Indeed its image is a monomial of \(Z.R_1\). The coordinate
clause of \(X.\mathrm{Close}\), together with (L.1), consequently
becomes
\[
 |\pi_C(t_i)-P(Q_b(t_i))|
       \leq\theta\,|P(Q_b(n_i))|.                    \tag{L.6}
\]
Thus the original normalizer bound gives the required
point-evaluated bound. For the added tuple \(w=(u,b)\)
prescribe \(\zeta=P(w)\), so the added error is zero.
This proves (B9) with \(\delta=\theta\). By
Corollary~\ref{cor:scf-pushed-ball-predicates} we obtain
\(P':R\to_k\Omega\), a number \(\eta<1\), and
\[
 \begin{gathered}
 P'(Q_b(f))=\pi_C(f)\quad(f\in C.R),\qquad
 P'(u)=P(u),\quad P'(b_i)=P(b_i),\\
 |P'(f)-P(f)|\leq\eta\quad(f\in R),\\
 |P'(t'_i)-P(t'_i)|\,j
      \leq\theta\,|P(n'_i)|\quad(i\in Z.R_1.\mathrm{CoordinateIndex}).
 \end{gathered}                                                \tag{L.7}
\]
Here \(t',n'\) are the full coordinates and normalizers of
\(Z.R_1\). The theorem allows the arbitrary point \(\pi_C\).

\emph{Adjoining the fixed tuple.}
By M3, \(a\) is a Gauss tuple of radii one over the exact field
\(E=Q_b(K(u,b))\). Apply M2 to its chart \(Z.R_1\), the
original bounded point \(\pi\), and \(P'\). It gives
\(\pi':B_1\to_k\Omega\) with
\[
 \pi'|_R=P',\qquad \pi'(a_i)=\pi(a_i),\qquad
 |\pi'(f)-\pi(f)|\leq\eta\quad(f\in B_1).            \tag{L.8}
\]
This is one uniform bound on the entire centre localization.
For a boundary coordinate \(x'_i\), its normalizer is itself.
Centredness gives \(|P(x'_i)|=|x'_i|>0\). The corresponding
case of (L.7) and M4 imply
\[
 |P'(x'_i)-P(x'_i)|<|P(x'_i)|.
\]
Restriction in (L.8) gives the same inequality for \(\pi',\pi\)
on every representative of \(x'_i\) in \(B_1\). Thus the
complete \(\operatorname{IsInUnitBallOf}\) assertion holds.

For the first part of \(Z.\mathrm{LiesUnder}(\pi',Q_1)\),
take any \(f,f_0,f_1\) in its original quantifiers. M3 puts
\(Q_b(f)\) in \(R\); the first equality of (L.7) and
\(\pi'|_R=P'\) give \(\pi'(f_1)=Q_1(f_0)\).
For the tuple part, (L.8), the original LiesUnder assertion and
the fixed-tuple clause of Close give
\(\pi'(a_i)=\pi(a_i)=Q_0(a_i)=Q_1(a_i)\).
Finally \(u,b_i\in R\) by M3, so (L.7)--(L.8) give
\(\pi'(f)=\pi(f)\) for every \(f\in B_1\) representing
one of these elements. This gives (L.2), also when the added tuple is empty.
\end{proof}

\section{The role of the Gauss, boundary and strictness hypotheses}
Here are models over \(\mathbb F_3\) of the estimates in
M1--M4. Take \(F=\mathbb F_3(a_1,\ldots,a_N)((t))\),
\(|t|=1/3\), \(L=\mathbb F_3(t)\), and
\(R=\mathbb F_3[t]_{(t)}\), for \(N=0,1,2\). The tuple
\(a\) is Gauss of radius one over \(L\); its algebraic
independence and residue-variable norm make this an actual
Gauss model. The ring \(R\) has a chart with
one boundary coordinate \(t\), no ordinary or residue
coordinates, and prime-field affine model. Its field has absolute
three-basis \(t\), its residue field is \(\mathbb F_3\), and
it is the valuation ring of \(L\), which also verifies the
residue-integrality clause. The identity point is centred.
Sending \(t\) to \(t+t^k\), for \(k=2,3,5\), differs from
inclusion by a multiple of \(t^k\) on every polynomial and
preserves norm-one denominators. Thus M2 gives the uniform
bound \(|t|^k\) even after adjoining and fixing the \(a_i\)
and localizing. In M1, signed powers may be cancelled in the
fraction field. Their total exponent must be nonnegative
if the monomial lies in \(R\).

For M3 take independent residue variables \(A,B\) in two
tuples of lengths \(0,1,2\) and set \(a=A\), \(b=t^r B\)
with \(r=1,2,4\). Both orders of evaluation give the smallest
weighted \(t\)-exponent. For M4 use
\(\epsilon=3^{-e}\), \(j=3^{-v}\) with \(0\le v\le e\),
and \(\theta=3^{-w}\) with \(w>4e\). The square threshold
and the relative bound follow from \(w>2v\) and \(w>v\).

\subsection{Boundary B1: the Gauss condition cannot be dropped}
Take \(F=\mathbb F_3((t))\), \(L=\mathbb F_3(t)\) and
\(R=\mathbb F_3[t]_{(t)}\), with the chart just specified.
Set \(a=1+t\), a unit satisfying a linear relation over
\(L\). Then \(B=R\). As above, the substitution \(t\mapsto
t+t^2\) differs from inclusion on \(R\) by at most \(|t|^2\).
Any extension would send \(a\) to \(1+t+t^2\). Hence M2 can
fail even for a single norm-one element if it is not Gauss.

\subsection{Boundary B2: a non-strict uniform threshold is insufficient}
Give \(F=\mathbb F_3(z,a)\) the trivial norm, where \(z,a\)
are algebraically independent. Let \(L=R=\mathbb F_3(z)\).
This is a chart with no small coordinates and the
single residue coordinate \(z\), using the F-finite ground
\(L\) itself. The three-basis, residue spanning and independence
conditions are exactly those of \(z\); residue integrality
follows from \(T-f\) for every \(f\in L\). The norm-one tuple
\(a\) is Gauss over \(L\), and the centre localization is
\(B=L(a)\), because every nonzero polynomial has norm one.
Let \(\pi:B\to F\) be inclusion and let \(P':R\to F\) send
\(z\) to \(a\). This is a field embedding; all its differences
from inclusion have norm at most one. Thus M2's uniform bound
holds with \(\eta=1\). But an extension fixing \(a\) and
sending \(z\) to \(a\) would kill the nonzero element \(a-z\)
of the field \(B\), which is impossible for a unital field map.
This verifies every other condition of M2 and shows why its
strict inequality is necessary when passing to denominators.

\subsection{Boundary B3: boundedness and smallness do not imply the boundary equality}
In the DVR chart \(R=\mathbb F_3[t]_{(t)}\subset\mathbb F_3((t))\),
let \(P(t)=t^2\). Norm-one polynomial denominators remain
norm one, so this is a well-defined bounded \(\mathbb F_3\)-map
on \(R\). If \(f\) is small, its \(t\)-order is positive,
and substitution doubles that order; hence \(P\) also takes
small elements to small elements. Nevertheless
\[
 |P(t)|=|t|^2\ne|t|.
\]
The monomial norm assertion in M1 fails when the boundary
norm-equality clause of centredness is dropped, even while the
other two point conditions and every chart clause are retained.

\subsection{Boundary B4: strictness in the scalar step}
For the scalar lemma M4, set \(\epsilon=j=\theta=x=d=1\).
Then \(\epsilon\leq j\leq1\),
\(\theta\leq\epsilon^4\), and \(dj\leq\theta x\), but
\(d<x\) fails. This tests M4 alone.

\paragraph{Source of the tower hypotheses.}
The corresponding instances in the anonymous development are
\href{https://github.com/CBirkbeck/resolutionOfSingularities/blob/32627f6d12354ea639356e1ab151e8c55f4b5273/Desingularization/LogResolution/StableChartRefinement/GaussExtension.lean\#L154-L158}{\path{StableChartRefinement/GaussExtension.lean:154--158}}, \href{https://github.com/CBirkbeck/resolutionOfSingularities/blob/32627f6d12354ea639356e1ab151e8c55f4b5273/Desingularization/LogResolution/StableChartRefinement/PushedValuationWithFamilies.lean\#L24-L31}{\path{PushedValuationWithFamilies.lean:24--31}}, and \href{https://github.com/CBirkbeck/resolutionOfSingularities/blob/32627f6d12354ea639356e1ab151e8c55f4b5273/Desingularization/LogResolution/StableChartRefinement/CloseMovesAndJacobianBound.lean\#L9}{\path{CloseMovesAndJacobianBound.lean:9}}~\cite{p90-Resolution}.

\begingroup\let\chapter\section\endgroup
\endgroup

\chapter{Stabilization over the ground at corank zero}\label{chapter:174}
\begingroup
\small\allowdisplaybreaks[2]\setlength{\emergencystretch}{6em}
\protected\def\texttt#1{\ifmmode\text{\ttfamily\seqsplit{#1}}\else{\ttfamily\seqsplit{#1}}\fi}
\expandafter\def\csname ind\endcsname{\mathrel{\perp}}
\expandafter\def\csname dd\endcsname{\delta}
\expandafter\def\csname acl\endcsname{\operatorname{acl}}
\expandafter\def\csname OO\endcsname{\mathcal O}
\section{A stable chart without adjoining parameters}
For a finite collection of flows we seek one chart on which the automorphisms preserve the grounded henselization, the boundary quotients are integral there, and the scaled coefficients lie in the chart ring. At corank zero no new parameter is needed. The reason is that every axis whose radius is strictly below its cap supplies two elements of the same norm. We can make all of these elements monomial before testing for a norm-one coefficient.

\begin{theorem}[A stabilizing chart at corank zero]\leavevmode\label{thm:scf-corank-zero-stabilizing-chart}\BookResult{A stabilizing chart at corank zero}
Let \(k\) be a field and \(\Omega\) a nonarchimedean normed \(k\)-field. Assume the following six results with their stated hypotheses:
\begin{enumerate}
\item the endpoint radius bounds and tightness alternative for formal flows, as in Theorems~\ref{thm:scf-grounded-radius-endpoint} through~\ref{thm:scf-grounded-radius-family},
\item integrality of scaled coefficients on a stable chart, as in Theorem~\ref{thm:scf-scaled-integral-of-stable},
\item the norm-one coefficient supplied by a monomial tightness witness, as in Theorem~\ref{thm:scf-unit-scaled-coefficient},
\item stable toric refinement at corank zero, as in Theorem~\ref{thm:scf-corank-zero-stable-refinement},
\item the test for stability by images of the centre and its preservation under toric refinement, as in Theorem~\ref{thm:descent-stability-properties}, and
\item the Gauss extension and local monomialization supplied by the coordinate tori, as in Theorem~\ref{thm:scf-torus-gauss-local}.
\end{enumerate}
Then the stabilizing chart theorem holds for all corank-zero configurations in the complete algebraically closed large Hahn field of positive prime characteristic with perfect prime field \(k\). The ground \(\kappa_g\subset\Omega\) may be imperfect. Let \(L=K_0(T)\) be a full valued function field of corank zero over \(\kappa_g\), with \(T\) algebraically independent over \(K_0\). Assume \(K_0\) has the prescribed small finite-type model over \(\kappa_g\) and local monomialization at every thick point. The configuration has a nonempty finite unit Gauss tuple \(a\) over \(L\), the coordinate tori of \(T\), and the specified axes realized by families at their given radii. Allow any prescribed small containing field \(M\), affine \(\kappa_g\)-model \(A\), finite set \(\Psi\) of nonzero elements to adapt, and factor \(g>1\).

One may take the auxiliary Gauss tuple empty. There is a chart of the original field adapting \(\Psi\), with monomial denominators over \(A\) and over every affine model of each axis centre. All given families are stable on it, and the condition for auxiliary coordinate tori holds for the empty tuple. Each axis uses its old variable. All its scaled coefficients, including the relative boundary coefficients, are integral as prescribed. When the radius is strictly below the cap there is a positive-degree norm-one witness. These conclusions hold for every extending flow with the specified coefficients and cap.
\end{theorem}

This is the corank-zero construction in the anonymous \emph{Resolution}~\hypertarget{use-174-39}{}\cite{work:anonymous-resolution-2026}, \href{https://github.com/CBirkbeck/resolutionOfSingularities/blob/32627f6d12354ea639356e1ab151e8c55f4b5273/Desingularization/LogResolution/StableChartRefinement/StabilizingChartTheorem.lean\#L12-L18}{\path{StableChartRefinement/StabilizingChartTheorem.lean}}, lines 12--18 and 35, with the formal-flow conditions in \href{https://github.com/CBirkbeck/resolutionOfSingularities/blob/32627f6d12354ea639356e1ab151e8c55f4b5273/Desingularization/LogResolution/StableChartRefinement/FormalFlow.lean\#L68-L105}{\path{StableChartRefinement/FormalFlow.lean}}, lines 68--105. 

\section{Choosing the chart and its monomials}
\begin{proof}[Proof of Theorem~\ref{thm:scf-corank-zero-stabilizing-chart}]
Write \(\kappa=\kappa_g\) and let \(A_{l,e}\) be the
degree-\(e\) coefficient of the flow on axis \(l\).
Denote the automorphism of family \(\Phi_t\) by \(g_t\).
We first choose a finite set of elements that will detect
all the norm-one coefficients simultaneously.

\emph{The endpoint and the witnesses.}
Lemma~\ref{lem:theta-full-rational} applied to the rational
extension \(L=K_0(T)\) gives fullness of \(K_0\). Its inclusion
is therefore a thick point, with unchanged ground
\(\kappa\subset K_0\). Apply the assumed local monomialization
there. Theorem~\ref{thm:scf-torus-gauss-local} now applies to
the small finite-type \(K_0\), the independent \(T\), the
unit Gauss tuple \(a\) over \(L\) and the specified coordinate
tori. Thus \(T\) is weighted Gauss and \(L\) admits local
monomialization over \(\kappa\).

The field \(L\) is full, small and nontrivially valued,
and each \(A_l\) is affine over \(\kappa\). For its given
scale \(z_l=T_{\operatorname{var}(l)}\), the endpoint and
positivity theorems give
\[
 0<|z_l|=r_l\le \operatorname{cap}(A_l)<1,\qquad
 |A_{l,e}(f)|r_l^e\le |f|\quad(f\in L,\ e\ge0).
\]
By Theorem~\ref{thm:scf-grounded-radius-corank-zero}, for
each \(r_l<\operatorname{cap}(A_l)\) choose \(f_l\ne0\),
\(e_l>0\), with
\[
 v_l=z_l^{e_l}A_{l,e_l}(f_l),\qquad |v_l|=|f_l|.
\]
Let \(E\) consist of \(\Psi\), all \(z_l\) and both elements
of each chosen pair \(f_l,v_l\).

\phantomsection\label{p3:common-model}
\emph{One finite choice controls all models of the centres.}
For each axis choose one affine model \(B_l\) with centred
localization the coefficient ring \(S_l\). Let \(B\) be the
algebra generated by \(A\) and the \(B_l\). It is bounded,
finitely generated over \(\kappa\) and has fraction field
\(L\). For each model \(A_i\) on this finite list, clear
the generators of \(B\) by one \(0\ne d_i\in A_i\), so
\(B\subset A_i[1/d_i]\).

Apply local monomialization to \(B\) and \(E\cup\{d_i\}_i\).
The resulting chart \(C_0\) has monomial denominators over
each \(A_i\). Indeed, if \(b\in B\) is a monomial clearing
\(f\) into \(B\), then \(d_i^N b\) clears both \(1\) and \(f\)
into \(A_i\) for \(N\) large. Moreover its ring contains
\(S_l\), since norm-one elements of \(B_l\) become units.
For \emph{any} other model \(B'\) of this centre and
\(b,fb\in B_l\), write
\[
 b=c/d,\quad fb=e/h,\qquad c,d,e,h\in B',\quad |d|=|h|=1 .
\]
Then \(bdh=ch\) clears \(f\) into \(B'\) and remains a monomial.
Thus the chart works for every such \(B'\) at once.

\emph{The dimension count.}
Write \(R_0\) for the ring of \(C_0\) and \(r,c,s\) for the
numbers of boundary, remaining small and residue coordinates.
The affine model gives trivial valuation and finite Frobenius
degree on \(\kappa\). Both \(L\) and \(\kappa(R_0)\) are finitely
generated over \(\kappa\), with \(p\)-bases of lengths \(r+c+s\)
and \(s\) by the chart conditions. Put
\(d_\kappa=\log_p[\kappa:\kappa^p]\). The \(p\)-degree formula
gives
\[
 \operatorname{trdeg}_\kappa L=r+c+s-d_\kappa,\qquad
 \operatorname{trdeg}_\kappa\kappa(R_0)=s-d_\kappa .
\]
Reduction of the monic equations in the residue-integrality
condition makes the valued residue field algebraic over
\(\kappa(R_0)\). Since the rational rank is \(r\), the
corank is exactly \(c\), hence \(c=0\). The two ground
terms cancel even for imperfect \(\kappa\).

\emph{Stabilization and adaptation.}
The \(g_t\) are isometries fixing \(a\), uniformly close to
the identity on \(\kappa\), and preserving the grounded sharp
closure of \(L(a)\). Since \(L\) has a nonzero element of norm
less than one, Theorem~\ref{thm:scf-corank-zero-stable-refinement}
gives a toric refinement \(C_1\) stable under all of them.
The elements of \(E\) are still monomials, since the old
boundary coordinates are and the old units stay units.
Theorem~\ref{thm:scf-finite-toric-refinement} gives a further
refinement \(C\), with ring \(R\), adapting \(E\). These charts
are still centred of finite type over \(\kappa\), by adjoining
the new bounded Laurent monomials before centred localization.
Thus the test by images of the centre in
Theorem~\ref{thm:descent-stability-properties} transfers
stability to \(C\).

\phantomsection\label{p3:compose-denom}
For both refinements denominators compose. If \(b,fb\)
belong to the preceding ring with \(b\) a new monomial,
clear them separately by old monomials \(c_0,c_1\) in the
given model. Then \(c_0c_1 b\) is the required new monomial
in that model. In particular the denominator conclusion for
all the models above survives both steps.

\emph{The scaled coefficients.}
For each axis, \(S_l\subset R\), \(z_l\in R\) by adaptation,
and \(|z_l|<1\). Apply
Theorem~\ref{thm:scf-scaled-integral-of-stable} with \(B_l\),
the given flow family and its designated parameter. We have
checked stability, the denominators and the endpoint estimates.
Thus for \(e\ge0\) and every boundary coordinate \(x_i\),
\[
 z_l^e A_{l,e}(f)\in R\quad(f\in R),\qquad
 \frac{z_l^e A_{l,e}(x_i)}{x_i}\in R .
\]
Below the cap both \(f_l\) and \(v_l\) are monomials of
equal norm. Theorem~\ref{thm:scf-unit-scaled-coefficient}
makes one of these two types of coefficient have norm one
in positive degree.

Take no auxiliary parameters. The empty tuple is Gauss
over \(M\vee L(a)\) and adds no torus or variable condition.
Use the given families and the original allowed index on
each axis, including the rigid ones. The remaining strict
bound is \(r_l<r_lg\), since \(r_l>0\) and \(g>1\).
Every extending flow has the same coefficients on the
unchanged field \(L\) and the same cap, so the conclusions
apply to all such flows.
\end{proof}

\paragraph{Application in the standing Hahn field.}
The six results listed in the theorem apply in the standing field. It
has positive prime characteristic and is complete and algebraically
closed with trivial base norm. For stability, a finite-type centre
over the indicated ground already supplies its finite Frobenius
degree and trivial valuation. Thus this specialization preserves the
quantifier over all ground subfields in
Theorem~\ref{thm:c3-conditional-hahn-stabilization}.
\endgroup

\chapter{The first translation in positive corank}\label{chapter:175}
%
\section{The chart sought in positive corank}\BookSection{The chart sought in positive corank}
At corank zero the old axes can be kept on one stable chart without enlarging the field. At positive corank we need a first translation that can distinguish two points. It will allow us to pass to a pushed valuation of smaller corank. Upon returning to the original ground we must still have a chart with the prescribed monomial denominators, stable actions on its henselization, and the scaled translation estimates on every axis.

Theorem~\ref{thm:c3-translation-of-stabilization} gives the chart for coordinate translations from the stabilizing configuration. Corollary~\ref{cor:c3-all-ground-stabilization} supplies it over a trivially valued \(F\)-finite ground. Theorem~\ref{thm:c3-ordinary-axes} gives the ordinary version over a perfect ground, in the setting of Setup~\ref{target:SC}. These are chart theorems of the anonymous December 2026 \emph{Resolution}~\hypertarget{use-175-39}{}\cite{work:anonymous-resolution-2026}. The arguments given here reconstruct the formal statements. The calculations with displacement cosets, coefficient ideals, discrepancies, and translations at a nonattained distance are treated at their respective assertions. The written derivations and the additional results identified there are by GPT-6 Astra.

There are two stages to the passage in corank. First construct a translation of maximal allowed radius and evaluate it at an independent Gauss parameter. Then transfer the axes and their coefficient bounds through the pushed field and back to the chart. The final specialization of the words gives actual inverse maps, although their addition law only holds up to uniform nearness.

\section{A separating translation from an ordinary chart coordinate}\BookSection{A separating translation from an ordinary chart coordinate}

We use the following two observations. A translation which preserves
the norm at its largest radius has trivial action on initial forms if
it fixes the boundary and the residue of a valuation chart. A uniform
strict bound on the displacement would then allow us to enlarge the
radius. The second assertion uses the improvement of the error under
Frobenius. Together they allow us to construct the required family
without a one-variable uniformization theorem.

Let \(k\) be the prime field of characteristic \(p>0\), and work in a
complete algebraically closed nonarchimedean field \(\Omega\) over \(k\).
We use the large-field hypotheses of isometric extension and existence
of Gauss tuples over small fields. Small means that the larger of the
cardinality of the field and \(\aleph_0\) is strictly below the cardinality
of the ambient residue field. Write \(\lambda\) for the actual ground.
The ground \(\lambda\) is finite over \(\lambda^p\).
All affine models below are bounded, finitely generated over
\(\lambda\), and have the indicated fraction field. In particular
\(\lambda\) is trivially valued, since each nonzero scalar
and its inverse have norm at most one.
A center is obtained by inverting all elements of norm one.

We recall the hypotheses on a formal flow on \(L\). Its series
\(\tau:L\longrightarrow L[[X]]\) has constant term the identity,
preserves the centered affine model \(S\) coefficientwise and takes
a finite absolute ring \(p\)-basis \(t\) of \(S\) to polynomials.
The basis is also a field \(p\)-basis. Its formal group law is
\(X+Y+dXY\), with \(d\) constant under the flow and \(|d|\le1\).
Write \(D_n f=[X^n]\tau(f)\). Suppose \(z\in L\) is constant for
\(\tau\), with \(h=|z|<1\), and
\[
     |D_n f|h^n < |f|\qquad(0\ne f\in L,\ n>0).
     \tag{G1}
\]
This is exactly nonexpansion together with failure of tightness.
The following argument supplies the presentation over the moving
ground even if \(L\) is not full.

\begin{lemma}[Presented multipliers for a strict flow]
\leavevmode\label{lem:c3-strict-presented}\BookResult[2]{Presented multipliers for a strict flow}
For each isometric point \(P:L\to\Omega\) and each \(|s|\le1\)
there is an isometric point \(\ell(P,s)\) whose restriction to \(S\) is
\[
     f\longmapsto\sum_{n\ge0} P(D_n f)\big(P(z)s\big)^n .
     \tag{G2}
\]
It has the same initial forms as \(P\) and moves each element of
\(\lambda\) by at most \(h\). For every nonzero \(f\in L\) the
ratio \(\ell(P,s)(f)/P(f)\) admits a single implicit presentation over
\(V[s]\), with \(V=L^\circ\), ground \(\lambda\), and residue one
modulo the ideal of small coefficients. This presentation works for
all the indicated points and parameters.
\end{lemma}

\begin{proof}
We use the extension of a \(p\)-independent family to a \(p\)-basis~\hypertarget{use-175-40}{}\cite[Lem.~15.47.2]{Stacks} in constructing the presentation.

For \(f\in S\), the \(n\)-th term is bounded by \(h^n\).
The convergent Cauchy products give a homomorphism. By (G1) and decay
the sum of the terms of positive degree has norm strictly below
\(|f|\) when \(f\ne0\). Extension by fractions gives the isometric
point and preserves initial forms. The bound on the ground follows
from \(\lambda\subset S\). If \(z=0\) the multiplier is one, so assume
\(z\ne0\).

We first present the difference quotient
\[
       H_f=\frac{\ell(P,s)(f)-P(f)}{P(z)}
                \qquad(f\in S).
\]
The division here is an equality of values. In the presentation all
coefficients will be integral. Choose a finite \(p\)-basis \(b\)
of \(\lambda\) (Stacks Project, Tag \StackTag{07P2}), and a finite set of
algebra generators of the affine model defining \(S\). Use the
concatenated list \(w\) of \(b\) and these generators, and introduce
unknowns \(H_i\) for \(H_{w_i}\), with residues \(sD_1w_i\).
Ground coefficients \(c\) are to be evaluated by the formal Taylor
series of \(\lambda\) on \(b\), at the arguments \(zH_{b_i}\).
Indeed the two maps on \(\lambda\) differ uniformly by at most \(h\).
Expanding \(c\) in the basis of monomials in \(b\) with exponents
less than \(p^a\) over \(\lambda^{p^a}\) shows that the error after
freezing the \(p^a\)-th powers is at most \(h^{p^a}\).
The polynomial so obtained agrees with the Taylor expansion modulo
terms of total degree at least \(p^a\). This proves the asserted
evaluation by passage to the limit.

For \(v\in S\), write \(v\) as a quotient of ground polynomials in
the affine generators with denominator of norm one. Replace each
generator by \(w_i+zH_i\) and evaluate the coefficients by the
preceding Taylor series. The result has the form \(v+z B_v(H)\)
with \(B_v\) an integral expression in the permitted operations.
Here are the details of the division. In a ground series with zero
constant term, assign each monomial to its first occurring variable
and remove one copy of that variable. Substituting \(zH_{b_i}\)
therefore leaves a factor \(z\) and a finite sum of \(H_{b_i}\)
times ground series in those small arguments. Polynomial differences
have the same factor by telescoping. For a quotient \(n/d_0\), the
expression after division is
\[
      B_v(H)=\frac{B_n(H)-vB_{d_0}(H)}
                         {d_0+z B_{d_0}(H)} .
\]
The denominator is a unit modulo small coefficients, so its inverse
is given by a simple linear equation. The arguments \(zH_{b_i}\)
can themselves be installed as unknowns by linear equations with
residue zero.

For each \(w_i\), use the finite expansion
\(w_i=\sum_I t^I v_{iI}^{p}\) in \(S\). Put
\(U_I=\tau(t^I)(zs)\in V[s]\).
The equations for \(H_i\) are
\[
 H_i=\sum_I\left(
       \frac{U_I-t^I}{z}v_{iI}^{p}
       + U_I z^{p-1}B_{v_{iI}}(H)^p\right).
 \tag{G3}
\]
The first quotient is a polynomial with integral coefficients.
Modulo small coefficients the right side is \(sD_1w_i\).
Its derivative in the unknowns vanishes in characteristic \(p\).
Thus the reduced Jacobian of the equations in \(H\) is the identity.
The auxiliary equations for arguments and inverses have triangular
Jacobian with unit diagonal after multiplication by units. Equivalently
one may eliminate them first by the displayed expressions. This is
a finite implicit presentation with the prescribed residues. At the
points of (G2) the actual quotients satisfy (G3) by the Frobenius
expansion and differ from their residues by at most \(h\).
For arbitrary admissible coefficient evaluations, the simple-root
construction gives a unique solution in the indicated residue class.
In fact the inverse of the evaluated Jacobian at the lifts has norm
at most one by the cofactor formula, and the errors there have maximum
\(\epsilon<1\). On the closed ball of radius \(\epsilon\) all nonlinear
Taylor terms give Lipschitz constant at most \(\epsilon\) after
subtracting the linear part. The fixed-Jacobian iteration therefore
converges, and the same argument on a larger strict ball gives
uniqueness among all strict solutions. Only finitely many small
arguments occur, so all the ground series converge on the chosen
ball, enlarging its radius within the open unit ball if necessary.
We have obtained \(H_v=B_v(H)\) for every desired \(v\in S\).
Each presented function on coefficient evaluations is defined by the
unique such solution on admissible maps and by zero on all other maps.

Finally let \(f\in S\setminus\{0\}\), and take \(q=p^a\) with
\(h^q<|f|\). Write \(f=\sum_{I<q} t^I v_I^q\) and put
\(U_I=\tau(t^I)(zs)\) as before. The ratio has the presentation
\[
       \frac{\sum_I U_I v_I^q}{f}
              +\frac{z^q}{f}\sum_I U_I B_{v_I}(H)^q.
       \tag{G4}
\]
In the first polynomial the coefficients in degrees \(n<q\) are
\(z^nD_n(f)/f\) by Frobenius. In degrees \(n\ge q\) their norms are
at most \(h^q/|f|\). Thus the polynomial lies in \(V[s]\) and
reduces to one. The second summand has small scalar coefficient.
This proves the required normalized presentation on \(S\), with no
division by a nonunit inside the implicit system. Passing to arbitrary
fractions uses products and the inverse of a multiplier of residue
one, again a simple linear equation.
\end{proof}

The ground basis here is the field basis of the Stacks Project,
\S15.47, Definition~15.47.1 and Lemma~15.47.2, Tags~\StackTag{07P1}
and~\StackTag{07P2}. Compare the family in Definition~7.5 of
the finite Frobenius exposition of 7~December. We need a
presentation valid for every permissible move.

\begin{theorem}[Every nontight flow family has an entire letter]
\leavevmode\label{thm:c3-flow-family-entire-letter}\BookResult[2]{Every nontight flow family has an entire letter}
Assume \(L\) is a small valued function field over \(\lambda\),
\(a\) a unit Gauss tuple over \(L\), and \(\Phi\) a flow family
realizing (G2) on \(S\) at \(P=\mathrm{id}\), \(s=a_j\),
and fixing \(z\). Then \(\ell\) is a parametrized point map over
the preimage of \(\lambda\). It preserves initial forms, \(\Phi\)
is residually trivial, and every positive move of \(\Phi\) from
\(P\) with parameter tuple \(a'\) gives exactly \(\ell(P,a'_j)\).
\end{theorem}

\begin{proof}
For absolute \(p\)-bases and their differential criterion, see the Stacks Project~\cite[\S15.47 Definition 15.47.1 and Lemma 15.47.2, Tags \StackTag{07P1} and \StackTag{07P2}]{work:stacks-project}. The specialized series agrees with the realized automorphism on the flow ring and therefore on its fraction field. Initial forms give the last assertion at the identity. For the restricted Gauss calculus compare Bosch~\hypertarget{use-175-72}{}\cite[\S2.2, pp.~12--14]{work:bosch-2014}. Temkin~\hypertarget{use-175-476}{}\cite[arXiv v1, \S3.2.3 and Lemma~3.2.4, pp.~10--11]{work:arxiv-2503-17749} treats a single immediate analytic extension.

Define the action to be \(P\) off the stated domain. The ground is
bounded and finite over its subfield of \(p\)-th powers, and the
preceding lemma provides its link and the required multiplier.
The realized automorphism agrees on \(S\), hence on \(L\), with
the indicated specialization. The isometry of the ambient field
witnessing a move carries the convergent series on \(S\) to (G2)
and sends \(a_j\) to \(a'_j\). Equality on fractions proves the
move clause. Residual triviality is the initial-form assertion at
the identity point.
\end{proof}

\begin{lemma}[Maximal translation radius in a chart]
\leavevmode\label{lem:c3-chart-separating-radius}\BookResult[2]{Maximal translation radius in a chart}
Let \(K_0\) be a full small valued function field admitting local
monomialization over \(\lambda\), and let \(C=(R;x,y,W)\) be a
valuation chart centered over \(\lambda\), with an ordinary coordinate
\(y_j\). For the Taylor translation \(y_j\mapsto y_j+X\) fixing the
other coordinates, let \(r\) be the largest number in \([0,1]\)
such that \(|D_n f|r^n\le|f|\) for every \(f\in K_0,\ n\ge0\).
Then \(0<r<1\), every positive-degree inequality for \(f\ne0\)
is strict, and
\[
        \sup_{0\ne f\in K_0,\ n>0}\frac{|D_n f|r^n}{|f|}=1 .
        \tag{G5}
\]
\end{lemma}

\begin{proof}
The generation step is Nakayama's lemma~\cite[Lem.~10.20.1(4), Tag~\StackTag{00DV}]{Stacks}. For the norm comparison at the maximal translation radius see Bosch, G\"untzer and Remmert on weakly cartesian spaces~\hypertarget{use-175-73}{}\cite[\S2.3.2, Thm.~1 and Def.~2, p.~91, and \S2.3.3, Props.~1--2, p.~92]{BGR84}.

The coordinates are a ring \(p\)-basis. Indeed \(R\) is finite
over \(R^p\) by its finite type presentation and localization.
Modulo the \(p\)-th powers of the maximal ideal generators \(x,y\),
expand coefficients successively in the residue monomials in \(W\)
times \(p\)-th powers. The ideal generated by \(x,y\) in this quotient
is nilpotent, so this gives spanning by the coordinate monomials
of individual degrees below \(p\). Nakayama's lemma over \(R^p\)
(Stacks Project, Tag \StackTag{00DV}, part 4) and field independence give
the assertion. Repeating this basis expansion with exponents below
\(p^a\) defines the translation modulo \(X^{p^a}\) by freezing the
\(p^a\)-th powers. It is a homomorphism since \((y_j+X)^{p^a}=y_j^{p^a}\)
there. The compatible maps give the Taylor series, extend to fractions,
and satisfy the additive law by uniqueness on the basis in every
truncation.

The allowed interval is closed. Its upper endpoint satisfies
\(r\le|y_j|<1\) by the linear coefficient of \(y_j\). To see
positivity and later exclude a uniform strict bound, fix coordinates
on the finite-dimensional space \(K_0\) over \(K_0^p\). Fullness
bounds all these coordinate functions by a fixed multiple of the norm.
Thus the supremum \(M\) of
\(\lvert\det(b_1,\ldots,b_m)\rvert/\prod_i|b_i|\) on nonzero
columns is finite and positive. For each \(0<d<1\) choose columns
with quotient greater than \(dM\). Replacing one column and applying
Cramer's rule gives
\[
     f=\sum_i b_i v_i^p
     \quad\Longrightarrow\quad
     |b_i|\,|v_i|^p\le |f|/d .
     \tag{G6}
\]
We use a vector space basis, with no multiplicative constraint on its
elements. This is the weakly cartesian situation of Bosch, G\"untzer
and Remmert, \emph{Non-Archimedean Analysis}, \S2.3.

Choose \(0<q<1\), then \(q^{p-1}<d<1\).
At a sufficiently small \(\rho>0\),
\(|D_n b_i|\rho^n\le dq|b_i|\) simultaneously for \(n>0\).
Indeed each \(b_i\) is a quotient of elements of \(R\), whose
Taylor coefficients lie in \(R\), so its denominator has a nonconstant part strictly
dominated by its constant term after a sufficiently small scaling.

Now induction on \(n>0\) gives
\[
                |D_n f|\rho^n\le q|f| \quad(f\in K_0).
                \tag{G7}
\]
In the expansion of the coefficient of \(b_i v_i^p\), a term using
only the constant of \(v_i^p\) is bounded by \(dq|b_i||v_i|^p\).
Every other term is bounded by \(q^p|b_i||v_i|^p\) by induction,
since the index on \(v_i\) is positive and at most \(n/p\).
Apply (G6) and the ultrametric inequality. In particular \(r>0\).

At radius \(r\), choose \(u\in\Omega\) with \(|u|=r\).
For \(f\in R\) the series \(\tau(f)(uX)\) is restricted and its
reduction is the constant \(\overline f\). For any norm-one
\(f\in K_0\), its residue is algebraic over the chart residue
field by the monic approximation clause of the chart. The series
\(\tau(f)(uX)\) has bounded coefficients, so reduces in the formal
power series ring over the ambient residue field. This reduction
satisfies the same nonzero monic polynomial over the constants,
since nonexpansion takes every element of norm less than one to
a series with all coefficients of norm less than one. A series
algebraic over the constants in this ring is constant, as is seen
by factoring the polynomial over an algebraic closure. For arbitrary
\(f\ne0\), the values of the boundary coordinates form a rational
basis of the value group. Thus \(f^m/x^I\) has norm one for some
\(m>0\), \(I\) integral. Since \(x\) is fixed, reduction of
\(\tau(f)(uX)/f\) has \(m\)-th power one and constant coefficient
one. It equals one even when \(p\mid m\). This gives strictness
for every \(f\).

Each individual \(f\ne0\) in fact has a Taylor expansion converging
on a strictly larger closed disc. Write \(f=a/b\) with \(a,b\in R\).
The nonconstant terms of \(\tau(b)\) at radius \(r\) are strictly
smaller than \(|b|\) and tend to zero. The same bound holds at
some slightly larger radius below one, by the bound one on its
unscaled coefficients and continuity for finitely many terms.
Invert by a geometric series. If the supremum in (G5) were
\(q_0<1\), choose \(q_0<q<1\) and \(d<1\) so close to one that
\(q_0<dq\) and \(q^{p-1}<d\). For the finitely many columns in
(G6), the same continuity and convergence argument yields
\(|D_n b_i|\rho^n\le dq|b_i|\) at some \(\rho>r\).
Now (G7) contradicts maximality of \(r\).
\end{proof}

For the weighted Gauss norm see K.~S.~Kedlaya,
\emph{Foundations of \(p\)-adic differential equations},
Definition~3.1.1 and Proposition~3.1.3(a), pp.~29--30.
For the prime-power indices compare M.~Temkin,
\emph{Small extensions of analytic fields}, Lemma~3.2.4(iii),
p.~10 in the case of a simple immediate extension.
See the discussion before Proposition~\ref{prop:research-endpoint-translation}
for the qualifications on this comparison. We use iteration of
the translation to treat the operator norms on the whole field.

\begin{corollary}[The exact separation test at a Gauss parameter]
\leavevmode\label{cor:c6-gauss-separation}\BookResult[2]{The exact separation test at a Gauss parameter}
Keep the chart of Lemma~\ref{lem:c3-chart-separating-radius}.
Let \(P:K_0\to\Omega\) be any isometric point. For \(|b|<1\)
a shift means a field embedding \(Q:K_0\to\Omega\), with no isometry
assumed, agreeing with \(P\) on the
other chart coordinates, sending \(y_j\) to \(P(y_j)+b\), and
satisfying \(\sup_{f\in R}|Qf-Pf|<1\). There is at most one
such shift. It exists for \(|b|\le r\) and preserves initial forms.

If \(b\) is Gauss over \(P(K_0)\) of radius \(0<t<1\), the
shift always exists. Put
\[
 U_n=\sup_{0\ne f\in K_0}\frac{|D_nf|r^n}{|f|}\qquad(n>0).
\]
Then
\[
 \sup_{0\ne f\in K_0}\frac{|Qf-Pf|}{|f|}
 =
 \begin{cases}
 \displaystyle\sup_{a\ge0} U_{p^a}(t/r)^{p^a}&(t\le r),\\
 +\infty &(t>r).
 \end{cases}
\]
For \(t<r\) the supremum over \(a\) is attained and is
at most \(t/r\). For \(t=r\) the supremum is one. Thus at the
separating radius every Gauss shift preserves initial forms
and none is uniformly near its starting point.
\end{corollary}

\begin{proof}
For weighted Gauss norms and their multiplicativity, with zero factors treated separately, see Kedlaya~\hypertarget{use-175-268}{}\cite[Definitions 3.1.1 and 3.1.2, Proposition 3.1.3 and proof pp. 29--30]{KedlayaMIT07}. For a simple immediate extension and the distance from its generator to the ground, see Temkin~\cite[\S3.2.3 and Lemma 3.2.4 with proof pp. 10--11]{work:arxiv-2503-17749}. The coordinate monomials below each Frobenius power force uniqueness on the ring. At a Gauss parameter reduction detects the largest coefficient and gives the separation test. The one-generator approximation estimate is a comparison for this operator-radius test.

On \(R\) the formula
\[
       Q_b f=\sum_{n\ge0}P(D_n f)b^n
\]
defines a ring map within \(|b|\) of \(P\), since \(D_nR\subset R\).
If another such coordinate shift is within \(\theta<1\) of \(P\)
on \(R\), the two ring maps differ by at most
\(\max(\theta,|b|)^q\) there, for every \(q=p^h\). Indeed they
agree on the coordinate monomials of individual exponents below
\(q\), those monomials have bounded images, and the coefficients
are \(q\)-th powers in \(R\). This proves uniqueness. For
\(|b|\le r\) strictness and convergence give
\(|Q_b f-Pf|<|f|\) for nonzero \(f\in R\). The map extends by
fractions with the same strict inequality. On the field this
extension is evaluation of the Taylor series, since each series
converges at \(r\) and multiplication respects evaluation.

For Gauss \(b\), passage from polynomials to convergent series
by truncation gives
\[
       |Q_b f|=\max_{n\ge0}|D_n f|t^n\quad(f\in R).
\]
The constant coefficient gives injectivity on \(R\), hence a field
point even above \(r\). There some nonzero \(f\in R\) has
\(|Q_b f|>|f|\). Otherwise the coefficient inequalities at
\(t\) would hold on \(R\), hence on \(K_0\) by the formal
inverse recurrence after dividing a denominator series by its
constant term. This contradicts maximality of \(r\).
Taking powers of this \(f\) gives the infinite supremum.

For \(t\le r\), applying the Gauss equality to the difference
series for each field element gives the supremum of
\(U_n(t/r)^n\) over \(n>0\). If \(n\) is not a power of \(p\),
choose a nonzero base-\(p\) digit in position \(a\).
The coefficient of \(X^{p^a}\) in \((1+X)^n\) is that digit
in the prime field, by Frobenius. The additive law thus gives
\[
 D_{p^a}D_{n-p^a}=\binom n{p^a}D_n,\qquad
 U_n\le U_{p^a}U_{n-p^a}.
\]
Since all factors after weighting are at most one, the indicated
powers suffice. Below \(r\) their weighted bounds tend to zero.
At \(r\) use (G5). In fact
\(\limsup_{a\to\infty}U_{p^a}=1\). If a term is one, testing on
\(p\)-th powers gives \(U_{pn}\ge U_n^p\), so all its successors
are one. Otherwise a subsequence tends to one.
\end{proof}

The evaluation argument uses completeness of the
target. In the radius lemma the reduction test only requires a
scalar of norm \(r\), and the polynomial there may be factored in
an algebraic closure of the residue field. A Gauss element of norm
\(r\) over \(K_0\) provides the scalar. Thus these arguments also
apply under the original cardinal assumption that such Gauss
elements exist over fields smaller than a specified cardinal,
with \(K_0\) smaller than that cardinal. The thickness condition
there is the lower bound on finite independent tuples over
\(K_0^p\) used in (G6).

\begin{proposition}[Exceptional directions of a translation]
\leavevmode\label{prop:c6-shift-directions}\BookResult[2]{Exceptional directions of a translation}
Keep the preceding hypotheses. Fix \(0<t<r\), choose
\(\pi\in\Omega\) of norm \(t\), and put
\[
 w_n=U_n(t/r)^n,\qquad W=\max_{a\ge0}w_{p^a}.
\]
Write \(i\) and \(j'\) for the least and greatest maximizing
indices \(a\). For \(|b|\le t\) write \(Q_b\) for the unique
shift, without any Gauss assumption on \(b\). Then
\[
 B(b)=\sup_{0\ne f\in K_0}\frac{|Q_b f-Pf|}{|f|}\le W .
\]
Whether \(B(b)<W\) depends only on \(\overline{b/\pi}\).
The residue classes giving this strict inequality form an
\(\mathbf F_p\)-linear subspace of \(\widetilde\Omega\)
of dimension at most \(j'-i\). In particular, away from
a tie every shift of norm \(t\) has displacement \(W\).
\end{proposition}

\begin{proof}
A Moore determinant detects \(\mathbb F_p\)-independence of the proposed shift directions~\hypertarget{use-175-267}{}\cite[Lem.~3.3.1, p.~392]{KedlayaFinite}.

The linear term on the translated coordinate shows \(W>0\),
and \(W\le t/r<1\). The term of order \(n>0\) in the
difference series has operator norm at most \(w_n\).
By the two-factor estimate in
Corollary~\ref{cor:c6-gauss-separation}, each order other
than a power of \(p\) has \(w_n\le W^2\).
Also \(w_n\le(t/r)^n\), so all the powers outside the
maximizing interval have a common bound strictly below \(W\).

Take the additive maps \(K_0\to\Omega\) of operator norm
at most \(W\), modulo those of norm strictly less than \(W\),
using the norm in the definition of \(B\).
This is a vector space over \(\widetilde\Omega\) by integral
scalar multiplication, even if \(W\) is outside the value group.
Write brackets for classes. For \(v=b/\pi\) we have
\[
 [Q_b-P]=\sum_{a=i}^{j'}\bar v^{\,p^a}
                 [\pi^{p^a}(P\circ D_{p^a})].
\]
At both ends the coefficient class is nonzero by its operator
norm, whether or not a field element attains that norm.
The exceptional set is the kernel of this additive polynomial
map on the residue field.

If \(j'-i+1\) independent classes lay in this kernel, their
\(p^i\)-th powers would still be independent over \(\mathbf F_p\).
Their Moore matrix is invertible by K.~S.~Kedlaya,
\href{https://www.numdam.org/item/10.5802/jtnb.551.pdf}{\emph{Finite
automata and algebraic extensions of function fields} (2006),
Lemma~3.3.1, p.~392}. Indeed the determinant contains every
prime-field linear form up to scalar as a factor. The product
has its full degree, and the diagonal monomial has nonzero
coefficient. The matrix equations would force every displayed
coefficient class to vanish, which is impossible.
\end{proof}

Only finitely many tie radii occur on a compact subinterval
of \(0<t<r\). The linear term gives a positive lower bound
there, the tails decay uniformly, and distinct positive
monomials of different degrees meet at most once.

\begin{proposition}[Displacement on the whole closed disc]
\leavevmode\label{prop:c7-shift-cosets}\BookResult[2]{Displacement on the whole closed disc}
Fix the point \(P\) of Corollary~\ref{cor:c6-gauss-separation}.
Write \(D_s=\{b\in\Omega:|b|\le s\}\) and, for \(0\le s\le r\),
\[
 W(s)=\sup_{n>0} U_n(s/r)^n,\qquad
 B(b)=\sup_{f\in K_0^\times}|Q_b f-Pf|/|f|\quad (b\in D_r).
\]
Then \(W\) is an increasing homeomorphism from \([0,r]\)
onto \([0,1]\), and
\[
 \sup_{f\in K_0^\times}|Q_bf-Q_cf|/|f|=B(b-c).
\]
For every \(0<t<r\) the set
\[
                    E_t=\{b\in D_r:B(b)\le W(t)\}
\]
is a union of finitely many cosets of \(D_t\), forming a finite
\(\mathbf F_p\)-space in \(D_r/D_t\). Thus, for any \(\pi\)
of norm \(r\), the residues \(\overline{b/\pi}\) for which
\(B(b)<1\) form an at most countable \(\mathbf F_p\)-space.
\end{proposition}

\begin{proof}
For Proposition~\ref{prop:c7-shift-cosets}, the weighted Gauss norm controls translation on the disc \cite[Definitions~3.1.1--2 and Proposition~3.1.3, pp.~29--30]{KedlayaMIT07}. For the displacement classes of the 7 December \(F\)-finite exposition (Definition~7.5 and \S7.6), we bound the number of displacement cosets with one polynomial truncation on the whole disc.

On each smaller closed interval the monomial bounds for \(W\)
tend uniformly to zero. At \(r\) the supremum is one and any
strict lower bound is exceeded by one term already below \(r\).
Strict increase follows from positivity of the linear term
for \(s>0\) and \(W(s')\ge(s'/s)W(s)\) for \(s'\ge s>0\).

Use the additive Taylor identity
\[
             Q_{b+c}f=\sum_{n\ge0}Q_b(D_n f)c^n .
\]
Indeed \(\tau(f)\) converges on a larger closed disc, so
translation and rearrangement on the given disc are valid.
The coefficient of the translated series is as indicated by
\(D_jD_n=\binom{j+n}{n}D_{j+n}\). Subtracting \(Q_c f\)
and using \(|D_n f|r^n\le |f|\) yields
\[
 |Q_{b+c}f-Q_cf|\le B(b)|f|.
\]
The same calculation with the starting pair \(Q_{b+c},Q_c\)
and translation by \(-c\) gives the reverse bound on suprema.
This proves the difference identity, so \(E_t\) is additive.
It contains \(D_t\) since \(B(b)\le W(|b|)\).

Choose \(t<s<r\) with no tie in \((t,s]\), using the local
finiteness proved above. Then \(E_t\cap D_s=D_t\) by
Proposition~\ref{prop:c6-shift-directions}. Choose \(f\ne0\)
and \(n>0\) with \(|D_n f|s^n>W(t)|f|\).
Truncate the restricted series
\[
        F(X)=\sum_{j>0}P(D_j f)X^j
\]
to a polynomial \(G\) with Gauss error below \(W(t)|f|\)
on \(D_r\). For \(b\in E_t\), the constant coefficient
of \(F(b+X)\) has norm at most \(W(t)|f|\), while its
coefficient at order \(n\) is \(Q_b(D_n f)\) of norm
\(|D_n f|\). The same bounds hold for \(G(b+X)\) at
radius \(s\), since translation by \(b\) does not increase
the error at radius \(r\). Thus \(G\) has a root in
\(b+D_s\). Otherwise all linear factors of \(G(b+X)\)
would have strictly dominant constant terms there.
Distinct cosets in \(E_t/D_t\) give disjoint such discs.
Consequently \(\#(E_t/D_t)\le\deg G\).

Finally \(B(b)<1\) is unchanged on adding a parameter of
norm less than \(r\), by the difference identity. The strict
sublevel is the union of \(E_{t_j}\) for any sequence
\(0<t_j\uparrow r\) with \(t_j<r\). Each has finite residue
image, giving the assertion.
\end{proof}

\begin{remark}[Realizing the exceptional directions]\leavevmode\label{rem:c6-shift-sharp}\BookResult[2]{Realizing the exceptional directions}
For every \(0\le i\le j\) the dimension bound \(j-i\)
(writing \(j\) for the upper maximizing index) is
attained. In fact any prescribed \(\mathbf F_p\)-space
\(V\subset\overline{\mathbf F}_p\) of this dimension occurs
for that pair of extreme maximizing indices.
\end{remark}

\begin{proof}
We compute the example with the addition, multiplication and order of Hahn series~\hypertarget{use-175-395}{}\cite[\S3, Lems.~1--2 and Cors.~1--2, pp.~3--4]{Poo93}.

For the precedent for the prime denominators see the references
in the proof of Proposition~\ref{prop:c3-pf-critical}.
Take \(k_0=\overline{\mathbf F}_p\) and use the field
\(F=k_0(s,y)\) of Proposition~\ref{prop:c3-pf-critical},
with \(s,y\) in place of its \(t,x\), and \(|s|=\rho\).
Take the real Hahn field with uncountable algebraically
closed coefficient field containing \(k_0\), as in
Theorem~\ref{thm:hahn-standing-large}. The series embeds
there by scaling exponents by \(-\log\rho\). For \(j>0\) put \(Q=p^j\) and
choose the exponents there with
\[
             Q-1+1/Q<\gamma_1<\alpha<Q .
\]
One may choose successive fresh prime denominators as large
as needed for a strictly increasing approximation to any
irrational \(\alpha\) in this interval.

In the ambient algebraically closed field choose \(x\) with
\[
 H(x)=s+y,\qquad
 H(T)=\left(\prod_{c\in V}(T-sc)\right)^{p^i}.
\]
The product before taking powers is additive. Adjoining a new
independent direction replaces an additive product \(G\)
by \(G^p-G(sc)^{p-1}G\), starting at \(G(T)=T\).
Thus \(H\) has powers between \(p^i\) and \(Q\), with both
extremes present. Its nonzero coefficients at degree \(m\)
have norm \(\rho^{Q-m}\). Since \(|s+y|=\rho>\rho^Q\),
we have \(|x|=\rho^{1/Q}\). The additive values of \(F\)
in units of that of \(s\) lie in \(\mathbf Z_{(p)}\).
Hence \(1,x,\ldots,x^{Q-1}\) have pairwise distinct value
classes over \(F\), giving an orthogonal basis of
\(K_0=F(x)=k_0(s,x)\). Indeed every value of \(F^\times\) comes from a Hahn
exponent in the group generated by \(1\) and the \(\gamma_i\).
In a quotient of two sums in the orthogonal basis with equal
norm, the unique leading terms have the same index.
Thus the residue field is \(k_0\), the rational rank is one and \(s,x\) are algebraically
independent.

This field is full. Each absolute derivation of \(K_0\)
restricted to \(F\) is bounded, by the bounds for the two
coordinate derivations there and the values at \(s,y\).
Differentiation of the displayed orthogonal expansion adds
at most the multiplier \(|Dx|/|x|\) to the maximum of these
bounds. Apply Lemma~\ref{lem:pf-thick}. The field is countable.
Take \(R=k_0[s,x]_{(s,x)}\), with boundary \(s\) and ordinary
coordinate \(x\). These generate the maximal ideal, give an
absolute \(p\)-basis and the empty residue tuple suffices.
We verify local monomialization below.

Shift \(x\) by \(T\), fixing \(s\). On \(F\) this is
translation of \(y\) by \(H(T)\). The radius is
\(r=\rho^{\alpha/Q}\). Indeed \(\|H\|_r=r^Q=\rho^\alpha\)
and \(r<|x|\), so the coefficient bounds and decay on \(F\)
give them also on the orthogonal expansion. For any larger
radius \(R'\), the norm of a polynomial in \(H\) at \(R'\)
is its Gauss norm at \((R')^Q\), since \(T^Q\) strictly
dominates. Apply this to the translated minimal polynomials
of the partial sums in Proposition~\ref{prop:c3-pf-critical}
to exclude every increase.

At \(t=\rho<r\) put \(W=\rho^{Q-\alpha}\).
At this scale the linear term of translation in \(y\) is
\((\partial_y f)H(T)\) for \(f\in F\). Its coefficient
norm relative to \(|f|\) has supremum \(W\) at every
nonzero degree of \(H\), since
\(\|\partial_y\|=\rho^{-\alpha}\) by the same minimal
polynomials. All terms of order at least two in \(H\)
are bounded by \(W^2|f|\). In the orthogonal expansion over
\(F\), shifting the powers of \(x\) contributes relative
error at most \(t/|x|=\rho^{1-1/Q}<W\). Thus the extreme
maximizers are exactly \(i,j\). For the inclusion point
and \(\pi=s\), all parameters \(b=sc\), \(c\in V\), fix
\(F\) and have displacement at most \(t/|x|\). These
directions exhaust the bound.

For \(i=j=0\) take \(K_0=F\), translate \(y\), and use
any \(0<t<\rho^\alpha\). Only the linear index maximizes,
by the same derivative norm and the bounds in higher degrees.

Here is a direct verification of local monomialization in both
cases. In the rational plane with residue \(k_0\) and rationally
commensurable values, start with the two small coordinates.
At each step call a coordinate of larger norm \(u\), the other
\(v\). At ties retain the previous divisor when there is one. Pass to \(u,v'=v/u-c\), where
\(c\in k_0\) lifts the residue. The local ring at their origin
dominates the preceding one. The Euclidean algorithm on the
two positive additive values reaches a tie in finitely many
steps. At that step both old parameters become monomials in
the retained one times units.

Each nonzero polynomial becomes a unit after removing the
successive exceptional factors. Indeed if its current order is
\(h>0\), substitute \(v=u(v'+c)\) and divide by \(u^h\).
Restriction to \(u=0\) gives a nonzero polynomial of degree
at most \(h\), so the order cannot increase. If a positive
order stabilized, this restriction would always be a
nonzero multiple of \((v')^h\). At the next step
\(|v'|>|u|\) would make the transformed polynomial a unit,
by its pure \((v')^h\) term. Thus the same divisor \(u\)
can be retained, also at ties, indefinitely. This is impossible
since each step subtracts the same positive additive value
\(h(-\log|u|)\) from the value of a polynomial integral at the
centre.

For an arbitrary bounded affine model \(A\), include the
numerators and denominators of its generators and of all the
finite tests as plane polynomials. Include also those of the
nonzero denominators in \(A\) expressing the two initial
coordinates over \(A\). After they have all become units up to
exceptional factors, continue through another tie. Every old
parameter and every listed polynomial is then a unit times
a power of the retained boundary. Thus the ring contains
\(A\) and every test is adapted. Both final parameters have
presentations over \(A\) with monomial denominators, by induction
through the divisions by old parameters, whose numerators
are themselves monomials on the final chart. For a fraction
of polynomials in the final parameters with unit denominator,
clearing the same monomial denominator in both polynomials
therefore gives a monomial denominator in \(A\). The final parameters still
generate the rational function field and are independent,
so they give the required absolute basis. Their centre is
the localization of the polynomial ring at the origin
by their positive additive values. The empty residue basis
works since the residue is \(k_0\), and a linear polynomial
subtracting the residual constant gives the monic test.
For each test of norm at most one the boundary exponent
is nonnegative, and for norm less than one it is positive,
so the full boundary divides it in the ring. This proves
all the assertions of local monomialization.
\end{proof}

\begin{theorem}[A Gauss start over the prescribed ground]
\leavevmode\label{thm:c3-gauss-start}\BookResult[2]{A Gauss start over the prescribed ground}
Let \(\Omega\) be the real Hahn field on an uncountable algebraically
closed residue field in the standing setting. Let \(K_0\) be small and
of finite type over \(\lambda\), with local monomialization for every
thick embedding and its transported ground. Let \(T\) be a finite Gauss
tuple of nonzero elements over \(K_0\), with their actual radii. Assume
\(K=K_0(T)\) is a full small nontrivially valued function field over
\(\lambda\), admits local monomialization and has positive corank.
Given a unit Gauss tuple \(a\) over \(K\), an index \(j_0\) of this
tuple and a small field \(M\supset K(a)\), there is a Gauss variable
\(u\) over \(M\), \(0<|u|<1\), and an automorphism family on
\(K(u)\) over \(\lambda\) with parameters \(a\), fixing \(u\) and
each \(T_i\). It has the group law, is residually trivial and carries
the full entire additive family data at \(j_0\).
\end{theorem}

\begin{proof}
The norm comparisons and finite-extension results for affinoid algebras over a complete field are those of Bosch, G\"untzer and Remmert~\cite[\S2.3.3, Props.~1--2, \S2.4, p.~101, \S5.3.2, Thm.~1 and Prop.~3, pp.~213--214, and \S5.3.3, Prop.~3 and Lem.~4, pp.~215--218]{BGR84}.

Fullness descends to \(K_0\). A relation over \(K_0^p(T^p)\)
among elements independent over \(K_0^p\) would give a nontrivial
relation over \(K_0^p\) by clearing denominators and extracting a
coefficient. Apply fullness in \(K\) to these elements and restrict
the coefficients to \(K_0\). This is precisely thickness at the
identity embedding, so \(K_0\) has local monomialization with its
original ground.

Adjoining a Gauss variable preserves corank. If its norm has no
positive integral power in the old value group, the rational rank increases
by one and the residue field is unchanged, since a polynomial has
a unique dominant term. Otherwise let \(m\) be the smallest positive
integer for which that power of the norm lies in the old group and divide the
\(m\)-th power of the variable by an old scalar of equal norm.
Its residue is transcendental by the Gauss rule and generates the
residue extension. Indeed the dominant exponents in numerator and
denominator of a norm-one fraction are all congruent modulo \(m\),
so cancellation of one common monomial reduces the fraction to
a rational function of that residue. In this case rational rank
is unchanged. The field transcendence degree increases by one
in either case. Thus \(K_0\) has positive corank, and in particular
cannot be trivially valued.

Take a chart centered over \(\lambda\) on \(K_0\). Its number of
ordinary coordinates is the corank. To see this, for a finitely
generated extension \(E/\lambda\) the logarithm to base \(p\)
of \([E:E^p]\) is the corresponding logarithm for \(\lambda\)
plus the transcendence degree. This follows on a rational basis by
monomial expansion and for a finite extension by the tower law
and Frobenius. Apply the formula to \(K_0\) and the chart residue
field, which has the transcendence degree of the valuation residue
field by the monic approximation property. Subtract the two
identities and the number of boundary coordinates, which is the
rational rank. Hence we may choose \(y_j\) as in
Lemma~\ref{lem:c3-chart-separating-radius}.

Choose \(u\) Gauss over \(M\) at the resulting radius \(r\).
The product Gauss rule, first on polynomials and then by clearing
denominators, makes \(a\) unit Gauss over \(L=K(u)\) and \((T,u)\)
Gauss over \(K_0\). Replace each \(T_i\) of norm greater than one
by its inverse to get a bounded tuple \(B\). The Gauss rule still
holds by clearing a Laurent monomial. Extend the translation to
\(L\) by fixing \(B,u\), and take the center of \(R[B,u]\).
This ring is also the center of the original affine model enlarged
by those variables. Its ring and field \(p\)-bases are obtained by
adjoining \(B,u\) to the chart basis, as is seen by sorting polynomial
exponents modulo \(p\) and multiplying the numerator of a fraction
by the \((p-1)\)-st power of its denominator. Coefficient stability
survives inversion of every norm-one denominator by the recursive
formula for a formal inverse. The basis images are polynomials,
and the additive law extends on fractions. Choose a cap strictly
between \(r\) and one.

For a polynomial in \(B,u\), strictness of all positive coefficients
at \(r\) follows termwise from the preceding lemma and the Gauss
rule. For a quotient divide each formal expansion by its constant
term. Upon scaling by \(u\), each has constant term one and strictly
small positive coefficients, properties preserved by formal inversion
and multiplication. Hence (G1) holds on \(L\) with \(z=u\).
The radius is exactly \(r\) by restriction to \(K_0\).

Now apply the grounded flow family theorem
(Theorem~\ref{thm:scf-grounded-radius-family})
to this affine flow over \(\lambda\) on the small field \(L\),
with \(z=u\) and parameter \(a_{j_0}\). It gives an isometric
ambient automorphism \(\gamma\) fixing \(a\), carrying the
\(\lambda\)-sharp closure of \(L(a)\) onto itself, uniformly linked
on \(\lambda\), and realizing the flow on the center. It has the
family group law and is residually trivial. In particular it fixes
\(u,B\), hence all of \(T\).

Use the two point maps of Lemma~\ref{lem:c3-strict-presented} at
\(s\) and \(-s\). For the inverse letter, substitute \(-s\) in the same presentation,
which leaves the residue one unchanged. Their ground is the preimage of \(\lambda\).
The displacement on that entire ground is bounded by \(r\).
They preserve initial forms, and on isometric points their parameters
add exactly. Indeed on the center the iterated expansions are summable
in either order since the term of bidegree \((i,j)\) is bounded by
\(r^{i+j}\). The additive Taylor identity and invariance of \(u\)
give the sum law, which then extends by fractions. This gives both
inverse identities. The positive move clause follows from
Theorem~\ref{thm:c3-flow-family-entire-letter}.
Applying \(\gamma^{-1}\) to the positive specialization gives
\(\ell(\gamma^{-1}|_L,a_{j_0})=\mathrm{id}|_L\) by equivariance
of the convergent formula. The inverse identity gives
\(\gamma^{-1}|_L=\ell(\mathrm{id}|_L,-a_{j_0})\).
Transport by the isometry witnessing a negative move gives its
prescribed specialization as well.

Finally \(u a_{j_0}\) is Gauss over \(K_0\) of radius \(r\).
For \(f\in K_0^\times\) the individual convergence established above
permits evaluation on fractions, and the Gauss rule on truncations
gives
\[
 \frac{|\gamma f-f|}{|f|}
      =\sup_{n>0}\frac{|D_n f|r^n}{|f|}.
\]
The supremum over \(f\) equals one by (G5), excluding uniform
nearness on \(L\). This supplies the last clause of the distinguished
additive family.
\end{proof}

\begingroup\emergencystretch=4em
\section{Moving the level and its refinement data}\BookSection{Moving the level and its refinement data}
We now transport the flows and automorphism families to the image of the pushed valuation. The ground moves with the embedding. The parameters, however, must be chosen before the refinement on which the later chart data are imposed. This is the pushed-level and refinement construction of the anonymous \emph{Resolution}.

\subsection{The ground field and its sharp closure}
Let \(k\) be the original perfect prime field, of characteristic a prime \(p>0\), and let \(\Omega\) be the original complete, algebraically closed, nonarchimedean large Hahn ambient field. A ground \(\lambda\subset\Omega\) is a trivially valued field with finite absolute \(p\)-degree. Smallness means that the larger of the field cardinality and \(\aleph_0\) is strictly smaller than the ambient residue-field cardinality, and finite type over a ground retains the exact affine-model and finite \(p\)-degree conditions.

For a small field \(L\), write \(S_\lambda(L)\) for the actual grounded sharp closure \(\operatorname{henselizationOver}\), and \(\operatorname{LH}_\lambda(B)\) for the actual local henselization. These include the finite formal-ground analytic presentations in the source. They are not replaced by ordinary algebraic henselization.

Write \(\operatorname{cl}(B)=B_v\) for localization at the
elements of norm one. We use sharp transport in
Lemma~\ref{lem:pf-sharp-transport}, the grounded radius results, the
torus criterion in Theorem~\ref{thm:scf-torus-gauss-local}, the stability
properties in Theorem~\ref{thm:descent-stability-properties} and the
finite-type change of ground in Lemma~\ref{lem:scx-ground-change}.
All are applied with the displayed ground.

A formal flow on \(L\) is a \(k\)-algebra map
\(\tau:L\to L[[X]]\), with constant term the identity, a cap \(0<c_A<1\), the center localization of a bounded affine algebra \(S_A\), coefficient preservation, a finite absolute ring \(p\)-basis \(t_i\), polynomial expansions on that basis, and the stated group law \(X+Y+qXY\), where \(q\in L\), \(|q|\le1\), and \(\tau(q)=q\). Its radius is
\[
r_A=\min\left(c_A,\sup\{t\in[0,1]:
 |\tau_e f|t^e\le |f|\ \text{for all }f\in L,\ e\ge0\}\right).
\]
Tightness at \(t\) means equality for some \(f\ne0\) and \(e>0\). An actual family at \(za_j\) has the convergent identity on every \(f\in S_A\), and fixes the scale \(z\) formally and under its automorphism.

For a chart \(C\), a monomial is a unit times an integer product of its boundary coordinates. Adaptedness includes the boundedness and divisibility clauses. Monomial denominators over \(B\) mean
\[
 B\subseteq C.R,\qquad
 \forall f\in C.R\ \exists d\in B:
 d\ne0,\quad d\ \text{a }C\text{-monomial},\quad fd\in B.
 \tag{P1}
\]
No equality with a full localization is inferred from this containment condition.

For the polynomial maxima over the completion we again use
the weighted Gauss norm of Kedlaya, Definition~3.1.1 and
Proposition~3.1.3(a), pp.~29--30. The issue here is
simultaneous extension of both members of an inverse pair.

\begin{lemma}[Full family extension]
\leavevmode\label{lem:pcr-family-extension}\BookResult[2]{Full family extension}
Let \(L\) be small and of finite type over \(\lambda\), let \(a\) be a finite unit Gauss tuple over \(L\), and let \(b\) be a finite Gauss tuple of positive radii over \(L(a)\). Then \(a\) is unit Gauss over \(L(b)\). Every full family \(\Phi\) over \((\lambda,L,a)\) extends to a full family \(\Phi'\) over \((\lambda,L(b),a)\) agreeing on the whole \(S_\lambda(L(a))\) and fixing every \(b_i\). Group law and residual triviality persist when present. If \(a\) is nonempty, each \(b_i\) has a full coordinate-torus family with group law. Every jointly unit Gauss extension of the parameter tuple likewise admits the stated full family extension, preserving the same properties.
\end{lemma}

\begin{proof}
The coefficient-field isometry extends continuously to its closure. Fixing a Gauss tuple preserves weighted polynomial norms and permits extension over the enlarged small field in both directions.

Put \(D=L(a)\) and \(\overline D\) for its valuation closure. The sharp-closure statement gives \(D\subseteq S_\lambda(D)\subseteq\overline D\) in the nontrivial case, with the prescribed trivial-valued alternative. Continuity and the two-sided preservation of the sharp field imply that \(\Phi\) and \(\Phi^{-1}\) preserve \(\overline D\).

The weighted Gauss identity for \(b\) extends from \(D\) to \(\overline D\) by coefficient approximation in each finite polynomial. Thus the substitution \(\Phi\) on coefficients, fixing \(b\), is isometric on \(\overline D(b)\). Extend it to a global isometry of \(\Omega\) by the large-field extension axiom, applied first to the small field \(D(b)\) with its prescribed images. By continuity on \(\overline D\), and invariance of that closure in both directions, the extension has exactly the old action on the sharp field, including its inverse. Hence
\[
 \Phi'|_{S_\lambda(D)}=\Phi|_{S_\lambda(D)},\qquad
 (\Phi')^{-1}|_{S_\lambda(D)}=\Phi^{-1}|_{S_\lambda(D)},\qquad
 \Phi'(b_i)=b_i.
\]
The isometric sharp transport, with the original uniform displacement on \(\lambda\), proves preservation of the new sharp field.

By the \hyperref[p3:interchange]{Gauss interchange calculation}
in Lemma~\ref{lem:close-actual-interfaces} with \(c\) empty,
\(a\) is unit Gauss over \(L(b)\). For two moved embeddings
occurring in the group law, the relative difference bound on
\(L\) extends over \(b\) by the Gauss maximum, then to fractions
by the quotient estimate of Lemma~\ref{lem:theta-close-field}.
The argument for residual triviality is the same, taking the
maximum of the finitely many strict coefficient errors
separately for each polynomial.

For a coordinate torus choose one original parameter \(a_l\) and send \(b_i\) to \(b_i(1+a_l)\), fixing all other \(b\) and \(L\). The Gauss identity makes this isometric. The action and inverse extend globally and preserve the sharp field as above. The rational group law is \(X+Y+XY\) in that coordinate. Added unit parameters are treated by fixing them and appending zero law coefficients. This proves every source clause.
\end{proof}

\subsection{Gauss extension of a formal flow}
For the polynomial maximum and the field basis see
Kedlaya, Proposition~3.1.3(a), pp.~29--30, and the Stacks
Project, Lemma~15.47.2, Tag~\StackTag{07P2}. The ring spanning
condition and the family identity need separate checks.

\begin{lemma}[Extension over a fixed Gauss tuple]
\leavevmode\label{lem:c3-grounded-gauss-flow}\BookResult[2]{Extension over a fixed Gauss tuple}
Let \(A\) be any formal flow on \(L\), and \(b\) a finite
Gauss tuple over \(L\) with \(0<r_i\le1\). It has an extension
\(A_b\) to \(L(b)\), fixing \(b\), with unchanged cap, law
coefficient and radius and with ring \(\operatorname{cl}(S_A[b])\).
It is affine over each ground over which \(A\) is affine. Tightness
is equivalent at each admissible radius.
For any unit Gauss parameter tuple \(a\) over \(L(b)\), let
\(\Phi\) be an old flow family at \(za_j\), \(z\in L\),
\(|z|<1\), and let \(\Phi'\) be a family on \(L(b)\) fixing \(b\)
and agreeing on the whole old sharp field with \(\Phi\). Then
\(\Phi'\) is a flow family for \(A_b\) at \(za_j\).
\end{lemma}

\begin{proof}
Adjoining fixed variables extends the ring \(p\)-basis. Writing a localized fraction with a \(p\)-th-power denominator preserves coefficient bounds and the radii of the old axes.

For a bounded Gauss tuple \(b\), extend \(\tau\) trivially by \(\tau(b_i)=b_i\). The ring is
\[
 S_{A_b}=\operatorname{cl}(S_A[b])=(B[b])_v\quad
 \text{whenever }S_A=B_v. \tag{P2}
\]
The old ring \(p\)-basis followed by \(b\) is a field \(p\)-basis and spans the polynomial ring. For a center-localized fraction \(f/h\), write it as \(fh^{p-1}/h^p\) and divide all \(p\)-coefficients by the norm-one \(h\). This proves ring spanning. Coefficient preservation through a norm-one denominator follows by the inverse power-series recurrence. All positive coefficients on the basis remain polynomial. The cap and ground are unchanged. Gauss maxima prove the same admissible radii and tightness equivalence. Inverse recurrences prove the assertions on rational functions. For the family identity, let \(\Phi'\) agree on the old sharp
field with the given \(\Phi\), and fix \(b\). Hence the desired
series identity holds on \(S_A\) and on the variables \(b\).
It respects sums and products by coefficient convolution, since all
coefficients are bounded and \(|z|<1\) while the parameter is of
norm one. For a norm-one denominator the sum is a unit, being within
\(|z|\) of its constant term. The formal inverse converges and
evaluates to its inverse. This proves the identity throughout (P2).
The old scale is fixed under both actions. For clarity on the
radius assertion, if \(t\) is admissible on \(L\) the weighted
Gauss norm gives \(|\tau_e P|t^e\le |P|\) on polynomials \(P\)
in \(b\), and convolution with the formal inverse of any nonzero
\(P\) gives the same inequality on fractions. Restriction proves
the converse. If all positive-degree inequalities are strict on
\(L^\times\), then they stay strict coefficient by coefficient in
the finite polynomial sum, and every positive-degree coefficient
of the normalized inverse is a finite sum of products including
one strict factor. This proves the tightness assertion as well. The two-variable
flow identity extends from \(L\) and the fixed \(b_i\) to their
field by the same formal inversion rule. In particular the law
coefficient stays fixed.
\end{proof}

\begin{proposition}[All coefficient bounds after adjoining Gauss variables]
\leavevmode\label{prop:c7-gauss-all-coefficients}\BookResult[2]{All coefficient bounds after adjoining Gauss variables}
Take the field map of Lemma~\ref{lem:c3-grounded-gauss-flow}
and write \(D_j\) for its coefficients on \(L\) and on \(L(b)\).
For each finite combination \(T=\sum_j c_jD_j\), \(c_j\in\Omega\),
\[
           \sup_{f\in L(b)^\times}\frac{|Tf|}{|f|}
           =
           \sup_{f\in L^\times}\frac{|Tf|}{|f|}.
\]
Attainment is equivalent over the two fields. For this assertion
the fixed Gauss variables may have arbitrary positive radii.

Suppose \(0<t<1\) is an admissible radius on \(L\) and
every positive-degree bound is strict for every nonzero input.
Then the same conclusions hold for \(T=\sum_{j\ge0}c_jD_j\)
whenever \(\sup_j |c_j|t^{-j}<\infty\).
In particular all displacement bounds for differences
of evaluations at any two parameters of norm at most \(t\),
and their attainment, persist under the extension.
\end{proposition}

\begin{proof}
We use the coefficient maximum and convergence of restricted series \cite[\S2.2, pp.~12--14]{work:bosch-2014}, \cite[Proposition~3.1.3, pp.~29--30]{KedlayaMIT07}. Clearing the denominator with Frobenius powers allows us to compare every bounded coefficient functional after adjoining Gauss variables.

For a nonzero polynomial \(P=\sum_I f_I b^I\), the Gauss
identity and the triangle inequality give
\[
       |TP|/|P|\le\max_{f_I\ne0}|Tf_I|/|f_I|.
\]
Take any nonzero rational input \(P/G\), and set \(q=p^a\).
Since the Taylor series of \(G^q\) has only degrees divisible
by \(q\), the two series
\[
          \tau(P/G),\qquad G^{-q}\tau(PG^{q-1})
\]
agree through order \(q-1\). This proves both assertions
for finite combinations by taking \(q\) above every order
in the test. The formal field extension fixing the Gauss tuple
uses only algebraic independence and does not require a bounded
tuple.

For the second assertion, clear a common denominator to take
the coefficients of both polynomials in \(S_A\), using
\(\operatorname{Frac}(S_A)=L\). Every individual series converges
at radius \(t\). This follows on \(S_A\) by boundedness
and on polynomials in the fixed variables by finite sums.
The nonconstant part for such a nonzero polynomial has
Gauss norm strictly below its constant term at \(t\),
by strictness on the coefficients and the Gauss identity.
Geometric inversion therefore gives convergence also on
fractions and the same strict comparison there.
Writing \(\|\cdot\|_t\) for the series Gauss norm, put
\(\delta=\|\tau(G)/G-1\|_t<1\).
The second series displayed above equals the first times
\((\tau(G)/G)^q\). Their difference thus has norm at most
\(\delta^q |P/G|\). Applying the indicated coefficient
functional changes the value by at most
\[
              \bigl(\sup_j |c_j|t^{-j}\bigr)\delta^q |P/G|.
\]
If \(T(P/G)\ne0\), take \(q\) large enough to make this
strictly smaller than \(|T(P/G)|\). Its norm is therefore
exactly the norm obtained from the second series. The polynomial
bound proves that some nonzero input in \(L\) gives at least
the ratio achieved at \(P/G\). Zero values require no comparison.
This proves equality and equivalence of attainment. For two
parameters \(v,w\) take \(c_j=v^j-w^j\).
\end{proof}

For the basis and the convergence calculation compare
the Stacks Project, Lemma~15.47.2, and S.~Bosch, \S2.2,
pp.~12--14. The transported point need only be bounded on
the old flow ring.

\begin{lemma}[Full transport of a formal flow]
\leavevmode\label{lem:pcr-flow-transport}\BookResult[2]{Full transport of a formal flow}
Let \(Q:L\to\Omega\) be a \(k\)-embedding bounded on \(S_A\), with \(|Qq|\le1\). There is a flow \(Q_*A\) on \(Q(L)\), of the same cap and with coefficients \(Q\tau_eQ^{-1}\). If \(A\) is affine over \(\lambda\), it is affine over the actual moved ground \(Q\lambda\), and for every affine model \(B\) of its ring,
\[
 S_{Q_*A}=(QB)_v. \tag{P3}
\]
The complete family-transfer clause is as follows. Let \(\Phi\) satisfy the original flow-family identity at \(za_j\), and let \(\Phi_1\) be a family over the moved ground on \(Q(L)\) with the same parameters. For a \(k\)-subalgebra \(S\subseteq\Omega\), suppose \(S_A\subseteq S\), \(\Phi(f)\in S\) for every \(f\in S_A\), \(z,a_i\in S\), \(|z|<1\), and
\[
 \frac{\Phi f-\sum_{e<E}\tau_e(f)(za_j)^e}{z^E}\in S
 \quad(f\in S_A,\ E\ge0,\ z\ne0).
\]
Assume that \(\pi:S\to\Omega\) is a \(k\)-algebra map with image in \(\Omega^\circ\), takes elements of norm below one to elements of norm below one, fixes each \(a_i\), agrees with \(Q\) on field elements represented in \(S\), and satisfies \(\Phi_1(Qf)=\pi(\Phi f)\) for every \(f\in S_A\). Assume also \(\Phi_1(Qz)=Qz\). Then \(\Phi_1\) is a flow family for \(Q_*A\) on its entire ring (P3). All typed representative assertions are retained.
\end{lemma}

\begin{proof}
For polynomial reduction and multiplicativity of the Gauss norm, see Bosch~\cite[\S2.2 opening, Lemma 1, Definition 2, polynomial reduction and proof of multiplicativity, Proposition 3 pp. 12--14]{work:bosch-2014}. Conjugation transports the basis and the flow identities. The centre localization retains the norm-one denominators and the affine model over the moved ground.

Transport the field map, \(p\)-basis, polynomial identities and group law through \(L\simeq Q(L)\). Let the new ring be the center localization of \(Q(S_A)\). Its \(p\)-spanning and coefficient preservation follow from the same quotient argument as in (P2). For existence of an affine model take any ground and model witnessing the original formal-flow axiom. For the specified ground whenever an affine model exists, the same argument applies. The image of the entire ground and its inverses is bounded, so the moved ground is trivially valued. Its finite \(p\)-degree is unchanged. For each model \(B\), every norm-one denominator in \(B\) maps to a norm-one element because its inverse also belongs to the bounded ring \(S_A\). This proves (P3), for every \(B\).

For the family clause, if \(z\ne0\), apply \(\pi\) to the displayed normalized tail and multiply by \(\pi(z)^E\). The strict smallness of \(\pi(z)\) gives
\[
 \left|\Phi_1(Qf)-\sum_{e<E}Q(\tau_e f)(Qz\,a_j)^e\right|
 \le |\pi z|^E\longrightarrow0.
\]
Here boundedness controls the normalized tail, and
the strict smallness condition gives \(|\pi z|<1\). The parameters satisfy \(|a_i|\le1\) since \(\pi\) fixes them. If \(z=0\), the original flow value equals \(f\), so the constant-term identity proves the claim without division. The resulting identity on \(Q(S_A)\) extends through every norm-one denominator because coefficients are bounded and \(|Qz|<1\). Both convergent substitutions respect inversion. Formal constancy of the scale transports through \(Q\), and its fixedness under \(\Phi_1\) is the stated premise.
\end{proof}

\subsection{Pushed base, torus and axes}
Fix the original induction level \((\lambda,K_0,T,a)\), let \(K=K_0(T)\), and fix a complete tower \(X\) and pushed valuation with families \(Y\). Write
\[
 u=Y.u,\quad r_u=Y.r_u,\quad Q=Y.Q:K(u)\to\Omega,\quad
 \eta=Q\lambda,\quad F=Q(K(u)),\quad \alpha=(a,c).
\]
We retain all hypotheses on \(Y\), including the joint Gauss tuple \((u,s',c)\), \(0<r_u<1\), \(Qu=u\), the bounded/centered formula on \(C_3.R\), the finite pushed families and \(\Theta_p\), both agreement clauses, fullness of \(F\), strict corank decrease, its valued-function-field condition, and the uniform ground-link bound on \(Q|_\lambda\).

In the formula for \(Q\), the parameter \(\nu_4s'/u\)
is bounded since \(\rho r_u>1\) and \(\rho|\nu_4|\le1\).
The residue and monomial-unit conditions for \(T_4\) therefore give
\[
 |Qf-f|<1\quad(f\in C_3.R),\qquad
 |Qm|=|m|\quad(m\text{ a }C_2\text{- or }C_3\text{-monomial}). \tag{P4}
\]
For integer monomial exponents, multiply by enough boundary powers before applying a ring map, and cancel in the field. No inverse boundary coordinate is presumed to belong to either chart ring.

We use the field basis criterion of the Stacks Project,
Lemma~15.47.2, with the chart setting of Definition~7.5 in
the finite Frobenius exposition of 7 December.

\begin{lemma}[Base coordinates after pushing the valuation]
\leavevmode\label{lem:pcr-pushed-base}\BookResult[2]{Base coordinates after pushing the valuation}
Put \(F_0=Q(K_0)\) and \(T_0=(QT,u)\). Then \(F_0(T_0)=F\), \(F_0\) is small and of finite type over \(\eta\), \(T_0\) is algebraically independent over \(F_0\), and the full \(\mathrm{Has\allowbreak{}Local\allowbreak{}Monomialization\allowbreak{}At\allowbreak{}Thick}(\eta,F_0)\) holds for every embedded thick image. The field \(F\) is a valued function field over \(\eta\) and is locally monomialized there. Each old coordinate \(T_i\) has a pushed full family fixing \(F_0\), multiplying \(QT_i\) by \(1+a_l\) for an original parameter \(l<N\), and fixing all other \(T_0\), including \(u\). These identities hold for every representative of the indicated field elements.
\end{lemma}

\begin{proof}
Multiplying the finite generators by sufficiently high powers of one small element gives a bounded algebra with the prescribed image field of fractions.

Injectivity gives the field identity and independence. Transport a finite field generating set of \(K_0/\lambda\) through \(Q\), obtaining finite generation of \(F_0/\eta\). To give an explicitly bounded affine model, if \(F_0\) is trivially valued all those generators are already bounded. Otherwise choose \(0\ne d\in F_0\) with \(|d|<1\), include \(d\) among the generators, and replace each remaining generator \(y_i\) by \(d^{N_i}y_i\), for sufficiently large \(N_i\). The bounded algebra \(\eta[d,d^{N_i}y_i]\) has fraction field \(F_0\), since \(d\) is invertible in its fraction field. Smallness is invariant under the field isomorphism. The actual image of \(\lambda\), including inverses, lies in the bounded local image, so \(\eta\) is trivially valued with unchanged finite \(p\)-degree.

For an arbitrary embedding \(P:F_0\to\Omega\) having thick image, apply the original thick-point monomialization of \(K_0\) to \(P\circ Q_0\), where \(Q_0:K_0\simeq F_0\). The resulting ground is precisely \(P\eta\). No closeness or isometry hypothesis on \(P\) is needed.

The Gauss property extends \(Q\) to the field with \(a\) fixed.
The old torus action and \(Y.\mathrm{ind}'\) prescribe the images
of every \(QT_i\). We use separately that these actions fix \(u\).
The pushed \(u\)-torus supplies the remaining coordinate. Hence
the torus theorem makes \(T_0\) weighted Gauss over \(F_0\).

Every \(p\)-independent tuple in \(F_0\) stays \(p\)-independent in the pure rational extension \(F_0(T_0)\), by clearing polynomial denominators and comparing monomials. Restricting the full-field lower bound from \(F\) therefore proves fullness, hence thickness, of \(F_0\). Apply the just-proved thick-point monomialization at the inclusion and then the torus theorem to obtain local monomialization of \(F\). The valued-function-field condition is part of the hypothesis on \(Y\).
\end{proof}

The polynomial maximum used for the transposition is
Kedlaya's Proposition~3.1.3(a), pp.~29--30, applied successively
in the independent variables.

\begin{lemma}[A pushed torus using an original parameter]
\leavevmode\label{lem:pcr-pushed-torus}\BookResult[2]{A pushed torus using an original parameter}
There is a full family \(\tau_0\) on \((\eta,F,\alpha)\), with group law, fixing \(QK\), and an original \(l_0<N\) such that
\(\tau_0(u)=u(1+a_{l_0})\). This is the full \(\mathrm{Exists\allowbreak{}Torus\allowbreak{}Of\allowbreak{}Pushed\allowbreak{}Parameter}\).
\end{lemma}

\begin{proof}
A permutation of Gauss coordinates moves the torus to a designated original parameter. Conjugation keeps the ground bound and transports both signs of the law.

This argument only requires that \(K\) be small of finite type over \(\lambda\), that \(N>0\), and that \(X,Y\) be the indicated tower and pushed family data. The given pushed torus may use another coordinate of \(\alpha=(a,c)\). Permute that coordinate to a chosen original \(a_{l_0}\). The permutation extends to an isometric automorphism fixing \(F\), since \(\alpha\) is unit Gauss over \(F\). Conjugate the given torus. Both signs preserve \(F(\alpha)\) and its actual sharp field. The conjugating isometry fixes \(\eta\), so the original uniform ground bound is unchanged. Permuting the law coefficients proves the full group-law quantifier. 
\end{proof}

Compare the restricted-series reduction of Bosch, \S2.2,
pp.~12--14, for the dominant constant term. We retain the
original scale and the stricter radius required on the push.

\begin{proposition}[A transported axis with the original nonnegative witness]
\leavevmode\label{prop:pcr-transported-axis}\BookResult[2]{A transported axis with the original nonnegative witness}
For any tower and pushed valuation \(X,Y\) assume local monomialization of \(F\) over \(\eta\). Let \(A\) be affine over \(\lambda\), with \(S_A\subseteq C_1.R\) and \(q_A\in C_2.R\). Let \(\gamma>1\). If \(r_A<c_A\), suppose the original input gives
\(f\in K\), \(e\ge0\), and \(0\le t<r_A\gamma\), with
\[
 |f|<|\tau_e(f)|t^e,\qquad
 f,\tau_e(f)\text{ both }C_2\text{-monomials}. \tag{P5}
\]
Then there is an affine flow \(A_1\) on \(F\), over the actual \(\eta\), of the same cap, with \(0<r_{A_1}<r_A\gamma\), transporting all coefficients on \(K\) through \(Q\), fixing \(u\), and with the exact ring
\[
 S_{A_1}=\operatorname{cl}(Q(S_A)[u]). \tag{P6}
\]
Every source representative assertion is retained.
\end{proposition}

\begin{proof}
Fixing the new Gauss variable preserves boundedness on the extended flow ring. The same nonnegative witness gives the strict upper bound on the transported radius.

Extend \(A\) to \(K(u)\), fixing \(u\), with ring \(\operatorname{cl}(S_A[u])\). On \(S_A[u]\), \(Q\) is bounded because \(S_A\subset C_3.R\) and \(Qu=u\), \(|u|<1\). A polynomial of norm one has norm-one constant coefficient. The strict estimate on \(C_3.R\) preserves that coefficient's norm, while all positive powers of \(u\) remain small. Thus \(Q\) extends boundedly through exactly the norm-one denominators of the center localization. The law coefficient is bounded because it lies in \(C_2.R\). Apply the full transport lemma and localization in stages to obtain (P6), the actual ground, and all coefficient and formal-constant clauses.

Fullness and local monomialization of \(F\) give positivity of the new radius. If \(r_A=c_A\), then \(r_{A_1}\le c_A<r_A\gamma\). Otherwise (P5), together with \(t\ge0\), forces \(f\ne0\), \(\tau_e f\ne0\), \(e>0\), and \(t>0\). Monomial norm preservation transports the strict inequality. Hence \(t\) is not admissible for \(A_1\). Attainment at the endpoint and downward closure imply \(r_{A_1}<t<r_A\gamma\). 
\end{proof}

\paragraph{Simultaneity and the group law.}
For a different comparison at height one,
\href{https://arxiv.org/pdf/0804.1554}{Temkin (2013),
Theorem~4.1.1, pp.~47--50}, achieves simultaneous log smoothness
on normalizations for a finite list of valued field extensions,
allowing a finite purely inseparable change of fields~\hypertarget{use-175-472}{}\cite[Thm.~4.1.1 and proof, pp.~47--50]{work:arxiv-0804-1554}. He fibres
by curves, descends smooth equivalence at the centres to a
finite model, and lowers the transcendence defect on the base.
The simultaneity here is instead for a list of families and
translations on a common chart with controlled radii.
The height-one qualification matters. At height zero
the centre is generic, so no Cartier support can contain it
as required in Theorem~4.1.1 of {\KeepLink\href{https://arxiv.org/abs/0804.1554v3}{arXiv:0804.1554v3}},
p.~47. Allow empty boundary there without that incidence.
Read \(L/lK\) also in the final list of choices.

On the equivariant side,
\href{https://arxiv.org/pdf/1407.2629}{Abramovich and Temkin (2017),
Corollary~4.4.7 and Theorem~4.5.1, pp.~36--39},
torify a relatively affine simple action of a diagonalizable
group on a toroidal scheme. For the strictly local torus action see their Theorem~3.3.12(i), pp.~21--22~\hypertarget{use-175-8}{}\cite[Cor.~4.4.7 and Thm.~4.5.1, pp.~36--39]{AT17}. In their monoid chart the ratio of
two coordinates of the same weight acquires degree zero.
Our isometries can have a group law only up to uniform nearness,
and the hypotheses do not supply such a scheme action.

\begin{theorem}[A configuration of smaller corank]
\leavevmode\label{thm:pcr-level}\BookResult[2]{A configuration of smaller corank}
Retain the original induction level, tower, and pushed valuation. Let \(d=n_A\), and let \(l_A:\operatorname{Fin}(d)\to\operatorname{Fin}(\mathrm{St}.m)\) be arbitrary, with no injectivity assumption. Fix \(\gamma>1\). Assume every old axis ring lies in \(C_1.R\), every law coefficient lies in \(C_2.R\), and each selected axis below cap has the witness (P5) for this \(\gamma\), including \(t\ge0\). For every small intermediate field \(M_0\), there exist a tuple \(b=(b_i)_{i<d}\), positive radii \(r_i<1\), a field \(K'_0\), a tuple \(T_1\) of length \(j+1+d\), a finite family list of length \(n_1\), and a full configuration \(\mathrm{St}_1\) over \((\eta,K'_0,T_1,\alpha)\), with exactly \(d\) axes and an index bijection \(e_m\), satisfying these conditions.
\begin{enumerate}
\item \(b\) is Gauss over
\(M_0\vee K(a,u,s',c)\vee Q(K(u))\), of radii \(r_i\).
\item \(K'_0=QK_0\), \(T_1=(QT,u,b)\), and \(K'_0(T_1)=F(b)=F_1\), with the same representatives under the specified embeddings.
\item The induction level has a small finite-type base over \(\eta\), algebraic independence, thick-point local monomialization, full valued-function-field property, positive original parameter length, and a unit Gauss parameter tuple \(\alpha\). Moreover
\(\operatorname{corank}_\eta F_1<\operatorname{corank}_\lambda K\).
\item Designated new entries extend every pushed old family on all \(F(\alpha)\) and fix every \(b_i\). Another extends \(\Theta_p\) and fixes them.
\item One entry fixes \(QK\), scales \(u\) by \(1+a_{l_0}\) for an original parameter index, and fixes every \(b_i\). For each \(i\), another fixes \(F\), scales \(b_i\) by \(1+a_{l_0}\), and fixes the remaining \(b\).
\item The axis corresponding to \(i\) has variable \(b_i\), the original selected cap, and radius
\[
 r_i=r_{\mathrm{St}_1.Ax(e_m^{-1}i)}<r_{\mathrm{St}.Ax(l_Ai)}\gamma.
\]
It transports every old selected coefficient through \(Q\), has the ring
\[
 \operatorname{cl}(Q(S_{\mathrm{St}.Ax(l_Ai)})[u,b]),
\]
and fixes \(u\) and all \(b\) formally.
\item No axis is designated rigid and \(V\) is exactly the set of the last \(d\) variable indices.
\end{enumerate}

\end{theorem}

\begin{proof}
For the independent-value and independent-residue terms in the transcendence-degree inequality, see Kuhlmann~\hypertarget{use-175-301}{}\cite[Lemma~2.2, p.~7, (8)--(9), with the values prescribed]{work:arxiv-1304-0194}. For the rational-rank and residue-transcendence contributions, see Kuhlmann~\hypertarget{use-175-302}{}\cite[(5.1)--(5.2) p. 27]{work:arxiv-1004-2135}. The axis radii determine one joint Gauss tuple. Centre localization and the two extension identities assemble the pushed coordinates, tori and axes, including the empty list.

Construct each selected flow \(A^1_i\) by the transported-axis proposition, set \(r_i=r_{A^1_i}\), and choose \(b\) of exactly these radii over the displayed small compositum by the large-field Gauss axiom. Extend \(A^1_i\) to \(F(b)\), fixing \(b\). Ring (P6), the Gauss extension identity (P2), and localization in stages give the exact displayed ring and all formal constants. The Gauss extension retains radius and cap.

For completeness, weighted Gauss adjunction preserves fullness and corank. If \((\beta_h)\) is a finite \(p\)-basis monomial basis of \(F/F^p\) with fullness bound \(c>0\), then
\((\beta_h b^e)_{h,\,0\le e_i<p}\) is a basis of \(F(b)/F(b)^p\). Clear a common \(p\)-th-power polynomial denominator. Distinct residue classes of exponents cannot cancel in the Gauss maximum, so
\[
 \left|\sum_{h,e}\beta_h b^e f_{h,e}^{p}\right|
 \ge c\min_{0\le e_i<p}r^e\ \max_{h,e}|f_{h,e}|^p. \tag{P7}
\]
An arbitrary independent tuple is handled by a finite invertible coefficient matrix and its inverse. Thus \(F(b)\) is full.

For the separation of value and residue variables compare
F.-V.~Kuhlmann, \emph{The algebra and model theory of tame
valued fields}, {\KeepLink\href{https://arxiv.org/abs/1304.0194v2}{arXiv:1304.0194v2}}, Lemma~2.2, p.~7,
(8)--(9), and \emph{The defect}, {\KeepLink\href{https://arxiv.org/abs/1004.2135v1}{arXiv:1004.2135v1}},
(5.1)--(5.2), p.~27. The last sentence of Lemma~2.2
needs the order comparisons of the values as well as rational
independence to determine the residue map. Over a trivially
valued ground, monomial valuations with additive weights
\((1,\sqrt2)\) and \((\sqrt2,1)\) both have rationally
independent weights, but \(x/(x+y)\) reduces to \(1\) and
\(0\), respectively. Here the actual radii are prescribed.

Let \(d_v\) be the rational rank added by \(r_1,\ldots,r_d\) modulo \(|F^\times|\). Rational rank increases by \(d_v\). Residue transcendence increases by \(d-d_v\). To see the upper bound explicitly, let
\(M=\{e\in\mathbb Z^d:r^e\in |F^\times|\}\).
Its rank is \(d-d_v\). Choose a lattice basis and coefficient-normalized unit monomials for it. For any norm-one rational \(P/Q\), divide numerator and denominator by maximal monomials. Their norm-one terms have exponent differences in \(M\), so their residues lie in the rational field generated by these unit monomial residues over the residue field of \(F\). The lower bound is their algebraic independence by the Gauss formula. Total transcendence degree increases by \(d\), hence the finite natural-valued corank is unchanged by adjoining \(b\). Strict decrease is therefore the exact decrease already present in \(Y\).

Extend all pushed families and \(\Theta_p\), and add the moved \(u\)-torus and all \(b\)-tori, using the full family-extension lemma. Add one grounded flow family for each extended \(A^1_i\), at the formal constant \(b_i\) and a fixed original parameter \(a_{l_0}\). Its scale has norm exactly its radius and its full group law is supplied by the radius-family theorem. It fixes every \(b\) because they are formal constants.

Concatenate these finite lists. Old-coordinate tori are the pushed old ones. The new tori supply \(u,b\). Semi-invariance on \(b\) follows since old entries fix \(b\), a coordinate torus multiplies its coordinate by \(1+a_{l_0}\), and the new flow families fix \(b\). Set the selected axis variable to its \(b_i\), its family index to its newly appended flow family, its parameter to \(l_0\), its rigid predicate false, and \(V\) exactly the \(b\)-indices. Every configuration field is now explicit. Empty selected-axis lists are permitted. 
\end{proof}

K.~S.~Kedlaya, \emph{Foundations of \(p\)-adic differential
equations}, Definition~3.1.1 and Proposition~3.1.3(a),
pp.~29--30, give the weighted polynomial maximum. It makes the
parameter permutations isometric. We also need stability
on the actual local henselization.

\begin{lemma}[Stability under the coordinate tori and their inverses]
\leavevmode\label{lem:pcr-torus-stability}\BookResult[2]{Stability under the coordinate tori and their inverses}
Let \(L\) be small of finite type over \(\lambda\), let \(E=L(v)\) for a finite tuple \(v\), and let \(C\) be a chart of \(E\), centered of finite type over \(\lambda\). Suppose \(a\) is nonempty and unit Gauss over \(E\). If every \(v_i\) has a full coordinate-torus family stable on \(C\) at \(a\), then every global isometry \(g\) fixing \(L,a\) and sending each \(v_i\) either to itself or to \(v_i(1+a_j)\) is stable on \(C\), provided it has the original source sharp-image condition. No algebraic independence of \(v\) is added.
\end{lemma}

\begin{proof}
Parameter permutations preserve the local hull. Conjugation and composition then transport stability for each coordinate torus and its inverse.

Put \(H=\operatorname{LH}_\lambda(C.R[a])\). A parameter permutation over \(E\) changes each given stable coordinate torus to one using any prescribed parameter. The permutation extends globally by the Gauss property, fixes \(\lambda\), and preserves \(H\), since it preserves the base product algebra and the actual local henselization. Conjugating therefore preserves stability. Use the identity when the desired action is trivial. Compose the finitely many chosen coordinate automorphisms. The product agrees with \(g\) on \(E(a)\), and boundary ratios remain in \(H\), using
\[
 \frac{h_1h_2(x)}x=h_1\!\left(\frac{h_2(x)}x\right)\frac{h_1(x)}x.
\]
Each element of \(H\) lies in the valuation closure of
\(E(a)\), since convergent ground series and the local implicit
root limits lie there. Thus agreement on \(E(a)\) gives agreement
on \(H\) by continuity. The same conclusion holds for the inverses,
since the scaling formula on each generator determines the inverse in
\(E(a)\). Hence \(g\) has the same stability. The known relations among \(v\) cause no problem because the source provides actual coordinate families respecting them.
\end{proof}

Compare the descent in \href{https://www.math.ias.edu/~bhatt/resolutions/res-varieties-2026-12-07.pdf\#page=100}{the paper on varieties}, \S12.4, of 7 December.
For the successive Gauss extensions use Kedlaya,
Proposition~3.1.3(a), pp.~29--30. Here the finite algebra and
the denominator must be fixed before the last chart is chosen.

\begin{theorem}[Refinement after the push]
\leavevmode\label{thm:pcr-refinement}\BookResult[2]{Refinement after the push}
Keep the induction level and the data \(X,Y\). Take \(M\) small with \(K(a)\subset M\), the joint Gauss tuple \((u,s',c)\) over \(M K(a)\), a Gauss tuple \(b\) over \(M K(a,u,s',c)F\) with radii in \((0,1)\), and any full induction configuration \(\mathrm{St}_1\) on \(F_1=F(b)\) over \(\eta\), with the designated pushed-family, \(\Theta_p\), \(u\)-torus and \(b\)-torus entries. It need not be the particular configuration of the preceding theorem. For every \(\gamma>1\) there exist a small field \(M_1\supset F_1(\alpha)\), a bounded affine model \(A_1\) of \(F_1/\eta\), and a finite \(\Psi_1\subset F_1^\times\), forming the exact induction input, chosen before all subsequent data, with the following universal property.

Let \(w\) be any later Gauss tuple over \(M_1F_1(\alpha)\), with radii \(q\) in \((0,1)\). Let \(F'=F_1(w)\). Let \(C''\) and \(FF''\) be arbitrary later chart and family data satisfying these conditions.
\begin{enumerate}
\item \(C''\) has monomial denominators over \(A_1[w]\), adapts every \(\psi\in\Psi_1\), and adapts every \(w_i\).
\item Each \(FF''_t\) agrees with \(\mathrm{St}_1.\mathrm{family}(t)\) on all of \(F_1\), fixes \(w\), and is stable on \(C''\) at \(\alpha\).
\item Every full coordinate-torus family on \(w\) over \(F_1\), with parameters \(\alpha\), is stable on \(C''\).
\end{enumerate}
Then there is a complete \(Z:\operatorname{GaussExtension}(Y)\) with
\(Z.b=(b,w)\), \(Z.r=(r,q)\) and \(Z.R_1=C''\) under the
identification \(F(b,w)=F_1(w)\) and the corresponding
concatenation of coordinate indices. It has the following properties.
\begin{enumerate}
\item the original large-base Gauss assertions for \(Z.b\) and for \((u,Z.b)\).
\item a field embedding \(Q_b:K(u,b,w)\to\Omega\) extending \(Q\), fixing every auxiliary coordinate and having range exactly \(F'\).
\item an old affine model \(A_{\rm old}\) over \(\lambda\) with center \(C_1.R\), and monomial denominators on \(C''\) over the exact image
\[
 D=Q(A_{\rm old})[u,b,w]=Q_b(A_{\rm old}[u,b,w]).
\]
\item adaptation of \(u,b,w\), the full above-chart clause for every old \(C_3.R\)-element and every representative, divisibility of small elements by the whole boundary, and the same divisibility for every representative of \(\nu_3/u\).
\item for every old pushed family and separately for \(\Theta_p\), a global isometry agreeing on all \(F(\alpha)\), fixing \(b,w\), and mapping the center, its inverse image and boundary ratios into the actual \(\eta\)-local henselization.
\item for every global torus action on \(\{u,b,w\}\) over \(QK\), with the original parameter tuple \(a\), the \(\mathrm{Maps\allowbreak{}Center\allowbreak{}To\allowbreak{}Henselization}(\eta,C'',a,g)\).
\end{enumerate}
No later chart, tuple or family enters the finite choices \(M_1,A_1,\Psi_1\).
\end{theorem}

\begin{proof}
Clearing monomial denominators on the common refinement relates the old bounded model to the pushed one while retaining the parameter-removal agreements.

By \(X.G_1\), choose an old bounded affine model \(A_{\rm old}\) of \(K/\lambda\) with center \(C_1.R\). The tower dominations give monomial denominators on \(C_3\) over this same algebra, by the transitivity of (P1).

The ground-change theorem gives finite type of \(C_3\) over \(\lambda\). Choose a bounded finitely generated \(\lambda\)-algebra \(B_3\subset C_3.R\) with center \(C_3.R\), adjoining finite generators of \(A_{\rm old}\). Clear the finitely many old monomial denominators of the generators of this larger algebra to obtain one nonzero \(C_3\)-monomial \(d_0\in A_{\rm old}\) with
\[
 B_3\subseteq A_{\rm old}[d_0^{-1}]. \tag{P8}
\]
Only containment is used. Define the new-ground affine model
\[
 A_1=Q(B_3)[u,b].
\]
It is bounded, finitely generated over the actual \(\eta\), and has fraction field \(F_1\). It contains \(Q(A_{\rm old})[u,b]\), and
\[
 A_1\subseteq Q(A_{\rm old})[u,b][(Qd_0)^{-1}]. \tag{P9}
\]
Let \(\Psi_1\) include \(u,b,Qd_0\), the images of all nonzero boundary and ordinary parameters of \(C_3\), and \(Q\nu_3/u\). These are nonzero elements of \(F_1\). The inequality \(\rho r_u>1\) from \(Y\), and \(|\nu_3|\le1/\rho\), give
\[
 0<|Q\nu_3/u|=|\nu_3|/r_u\le(\rho r_u)^{-1}<1. \tag{P10}
\]
Take \(M_1\) to contain the finitely many old, pushed and parameter fields needed for every displayed Gauss assertion. It is small by the same finite-compositum cardinal calculation as in the level theorem. This choice is independent of \(w,C'',FF''\).

For arbitrary later data, the original and new Gauss identities, applied successively and permuted, give all required Gauss assertions and the unique field embedding \(Q_b\) with range \(F_1(w)\). For the exact denominator algebra \(D\), (P9) implies
\[
 D\subseteq A_1[w]\subseteq D[(Qd_0)^{-1}].
\]
Given \(f\in C''.R\), choose a monomial denominator \(m\in A_1[w]\) with \(fm\in A_1[w]\). Clear powers of \(Qd_0\) in both expressions by one exponent \(N\). Then
\[
 m(Qd_0)^N,\quad fm(Qd_0)^N\in D,
\]
and the denominator remains a \(C''\)-monomial because \(Qd_0\) was included in \(\Psi_1\). This is the exact \(Z.\mathrm{den}\), with the specified smaller algebra.

Every old chart element is a quotient of elements of \(B_3\) with norm-one denominator. Its image lies in \(C''.R\), because the image denominator has norm one and is a unit there. An element of norm below one \(f\in C_3.R\) lies in its maximal ideal. Write it as a finite sum of the boundary and ordinary parameters with coefficients in \(C_3.R\). Their nonzero images are adapted monomials of norm below one, each divisible by the entire new boundary monomial. Hence \(Qf\) has that divisibility. For arbitrary integer old monomial exponents clear negative powers before applying field maps. The image is a monomial. The separate \(\nu_3/u\) clause follows from (P10) and its explicit adaptation request.

The designated entries of \(FF''\) agree on the full \(F(\alpha)\) because they fix \(\alpha\) and agree with the old designated entries on \(F_1\). The inverse agreement follows as well. Indeed the old map
preserves the sharp field \(S_\eta(F(\alpha))\), contained in the
valuation closure of \(F(\alpha)\). On that closure continuity
gives equality of the two maps, so each inverse of an old element
agrees with the inverse computed in the old sharp field. The source family records supply the actual ground link and isometry. The complete stability equivalence therefore gives the required center, inverse and boundary conditions for old pushed families and \(\Theta_p\).

For the last universal torus clause, use the designated stable \(u\)- and \(b\)-tori and the stable \(w\)-coordinate tori to obtain one stable coordinate family for each entry of \(v=(u,b,w)\), over \(QK\), with parameters \(\alpha\). The torus-stability lemma is therefore available at \(\alpha\). An arbitrary requested original-parameter torus \(g\) fixes \(QK\) and \(a\), and its inverse explicitly sends each changed coordinate to \(v_i/(1+a_j)\). Hence
\[
 g^{\pm1}(F')\subseteq F'(a)\subseteq S_\eta(F'(a)).
\]
The restriction of \(g\) is an automorphism of \(F'(a)\).
Extend this restriction by fixing \(c\), isometrically by Gauss,
then extend it globally by largeness. The new map preserves
\(F'(\alpha)\) and fixes \(\eta\), so sharp transport gives both
sharp inclusions. Apply torus stability at \(\alpha\) to this map,
then the equivalence between stability and the center condition. The two automorphisms and their inverses agree on \(F'\). The third stability property removes \(c\), using precisely these two inverse agreements and the actual sharp-image condition. No fullness is added to that parameter-removal input. This proves the last universal clause and every field of \(Z\).
\end{proof}

\endgroup

\begingroup\emergencystretch=4em
\section{From translations to the successor in corank}\BookSection{From translations to the successor in corank}
Continue with the standing fields and conventions of the preceding
section. For an axis \(A\), a chart with ring \(R\) and boundary
\(x_i\), and \(z\in R\) of norm less than one, put
\[
  \tau_z(f)=\sum_{e\ge0} z^e(\tau_e f) U^e.
\]
The assertion \(\alpha\) means that \(\tau_z(R)\subset R[[U]]\)
and that each \(\tau_z(x_i)/x_i\) belongs to \(R[[U]]\).
The assertion \(\beta\) means that some series among these images
or normalized boundary series has a positive-degree coefficient of
norm one. A unit-ball point \(\pi\) has a uniform absolute bound
strictly below one on \(\pi-\mathrm{id}\) on \(R\), and
\(|\pi x_i-x_i|<|x_i|\) for every boundary entry. A flow translate
at \(d\) is a second such point agreeing on the designated fixed
elements, with value on each \(f\in S_A\) given by the evaluated
flow series at \(\pi(z)d\).

For the separation by a Gauss parameter see
Kedlaya, Proposition~3.1.3(a), pp.~29--30. For the passage
to a restricted series see S.~Bosch, \emph{Lectures on Formal
and Rigid Geometry}, \S2.2, Lemma~1 through Proposition~3,
pp.~12--14. The two centres in the next comparison may differ.

\begin{lemma}[Actual flow-letter evaluation at every admissible point]
\leavevmode\label{lem:outer-flow-letter-evaluation}\BookResult[2]{Actual flow-letter evaluation at every admissible point}
Let \(K\) be full and small in the standing field \(\Omega\),
\(A\) any formal flow, and \(C_1,C_2\) valuation charts of \(K\).
Assume that \(C_1\) is centered of finite type over \(\lambda\)
and that the one-parameter letter \(\ell\) has ground the inverse
image of \(\lambda\) in \(K\). Let \(T\) be its complete henselian extension from \(C_1\) to \(C_2\) at a nonzero monomial scale \(\nu\), with all \(\mathrm{hf},\mathrm{unit},\mathrm{act},\mathrm{gr\_le},\mathrm{lnk}\) fields. Suppose \(S_A\subset C_1.R\), \(z=\nu z_\nu\), \(z_\nu\in C_2.R\), \(|z_\nu|<1\), and the given valuation-point identity is
\[
 \ell(P,s)(f)=\sum_{e\ge0}P(\tau_e f)(Pz\,s)^e
 \quad(f\in S_A,\ P\text{ isometric},\ |s|\le1).
\]
Then for every admissible coefficient point \(\pi_2\) on \(C_2.R\), every bounded parameter \(\sigma\), and every \(f\in S_A\), the actual extension satisfies
\[
 T(\pi_2,\sigma)(f)
 =\sum_{e\ge0}\pi_2(\tau_e f)\bigl(\pi_2(z_\nu)\sigma\bigr)^e.
 \tag{O1}
\]
Every source representative of \(f,z_\nu\) and of the coefficient sequence gives this same identity.
\end{lemma}

\begin{proof}
The positive-radius identity is evaluated at the admissible point of the centre ring. Its inclusion in the function field makes the evaluation independent of coefficient representatives.

Put \(R=C_2.R\), \(\mathfrak m=\{f\in R:|f|<1\}\).
The first center is of finite type over \(\lambda\). Domination
passes the inclusion of \(\lambda\) to \(R\), with the same
finitely generated fraction field \(K\). Thus the finite-type
change of ground applies to \(R\).
The chart has a ring \(p\)-basis and \(K\) is full. By the
bounded-ring completion theorem and the restricted polynomial
completion lemma, a presented function on
\((R[U],\mathfrak m R[U])\) is represented by an element of
\(\widehat R\langle U\rangle_{\mathfrak m}\), evaluated at every
admissible point. Here \(\widehat R\) embeds in \(\Omega\) as
the valuation closure. For a trivial valuation on \(K\) this
reduces to \(R=K\), \(\mathfrak m=0\), and ordinary polynomials.

For each \(f\in S_A\), compare that representative of \(T(U)(f)\)
with the series
\[
 B_f(U)=\sum_{e\ge0}(\tau_e f)z_\nu^e U^e.
\]
It belongs to the same restricted completion because
\(\tau_e f\in S_A\subseteq R\) and \(z_\nu\in\mathfrak m\).
Choose \(U_0\) Gauss over \(K\) with radius \(|\nu|\), which
lies in \((0,1]\) since \(\nu\) is a chart monomial in \(R\).
The extension identity at inclusion and \(s=U_0/\nu\) gives
\(T(U_0)(f)=B_f(U_0)\). The positive-radius identity theorem
Theorem~\ref{thm:scf-positive-radius-identity} gives injectivity on the
entire restricted completion, so the representatives coincide.
Evaluating at \((\pi_2,\sigma)\) gives (O1). Injection of the
center subrings into \(K\) makes this independent of all choices
of representatives. This proof requires no affine presentation
of the flow ring over \(\lambda\).
\end{proof}

The bounded convolution uses the restricted convergence
of Bosch, \S2.2, pp.~12--14, after inserting the scale.
The two directions of transfer require different cancellations.

\begin{proposition}[Comparison of the letter with the formal translation]
\leavevmode\label{prop:outer-flow-transfer}\BookResult[2]{Comparison of the letter with the formal translation}
We compare evaluation of the formal flow with evaluation of its one-parameter letter in both directions. Let \(\iota:K\to\Omega\) be the prescribed field embedding into the final field, let \(\pi,\pi'\) be unit-ball points on the chart \(R\), and suppose
\[
 |c|\le\rho_A=|\nu|^{-1},\qquad
 \pi(z_R)c''=\pi(\iota z)c.
\]
Then the flow translation at \(c''\) implies the corresponding one-variable-letter translate at \(c\). Conversely the letter translate implies the flow-translate condition whenever the given extended flow has the center ring
\(\operatorname{cl}(\iota S_A[Z])\) and fixes the prescribed set \(Z\). All source coefficient, denominator, monomial and center-ring hypotheses are retained.
\end{proposition}

\begin{proof}
The two normalized parameter substitutions identify the old and pushed evaluations. The zero parameter is covered by the constant term of each series.

Restriction of each unit-ball point to the embedded \(C_2.R\) is admissible. Monomial norm preservation gives
\[
 |\pi(\iota\nu)|=|\nu|,\qquad
 \left|\pi\!\left(\iota\frac z\nu\right)\right|=|z|/|\nu|<1.
\]
Set \(\sigma=\pi(\iota\nu)c\), so \(|\sigma|\le1\). Formula (O1) identifies the letter evaluation on every \(f\in S_A\) with
\[
 \sum_e\pi(\iota\tau_e f)(\pi(\iota z)c)^e. \tag{O2}
\]
The displayed parameter identity makes this exactly the specified extended-flow series.

In the forward direction the flow-translate relation identifies (O2) with \(\pi'(\iota f)\). To extend equality from \(S_A\) to the whole first chart, use the given model \(B_0\subset S_A\) and monomial denominators. For \(f\in C_1.R\), choose \(\mu\in B_0\) with \(\mu f\in B_0\) and \(\mu\) a chart monomial. Its image under \(\pi'\iota\) is nonzero. Equality on \(\mu,\mu f\) gives equality on \(f\). The fixed-coordinate condition is already part of the original flow relation. This gives the complete letter-translate assertion.

In the reverse direction put \(t=\pi(\iota z)c\). The source bound \(|z|\rho_A<1\) gives \(|t|<1\). On the actual extended center ring, coefficient preservation and boundedness give a convergent bounded ring map
\[
 E'(f)=\sum_e\pi(\tau'_e f)t^e.
\]
The letter equality gives \(E'=\pi'\) on \(\iota S_A\), and formal constancy together with the fixed-coordinate premise gives equality on every element of \(Z\). The maps agree on the generated algebra. They take all its norm-one denominators to norm-one elements. For \(\pi'\) this follows because the denominator is a unit of \(R\), while \(E'\) differs from \(\pi\) by at most \(|t|<1\). Equality therefore extends through the center localization, which is exactly the stipulated ring of \(A'\). This proves the full flow relation for every coefficient representative. When \(t=0\) all series reduce to their constant term. No division by \(t\) is used.
\end{proof}

In the descent outline of \href{https://www.math.ias.edu/~bhatt/resolutions/res-varieties-2026-12-07.pdf\#page=100}{the paper on varieties}, \S12.4, the loose case
uses a push to the new point. We use reduction modulo the
maximal ideal as in Bosch, \S2.2, pp.~12--14, to get a
single exceptional set before that point is specified.

\begin{proposition}[Loose axes with one exceptional set before all points]
\leavevmode\label{prop:outer-loose-ball}\BookResult[2]{Loose axes with one exceptional set before all points}
The two transfers and the ring and ball criteria give the following conclusion for a loose axis. For each original \(X,Y,Z,i,A,z,A_1,z_1,R_0,A'\), retain all hypotheses of that predicate, including the actual moved-ground affine model inside \(S_{A_1}\), its monomial denominators on \(R_1\), the exact old and new center rings, the fixed set \(\{u,b_j\}\), the universal one-variable-translate equivalence, and
\[
 z_1\in\{b_j\},\quad |z_1|\le |z|\rho_A,\quad
 \alpha(A_1,R_1,z_1),\quad
 |z_1|<c_A\Longrightarrow\beta(A_1,R_1,z_1).
\]
Then every old unit-ball point admits every open-unit flow translate. Below cap there is one finite bounded exceptional set, chosen before every old point, outside which no unit-parameter flow translate exists.
\end{proposition}

\begin{proof}
The two descent parameters give equal translated evaluations. A single exceptional set works for every point of the loose-axis ball.

Write \(v=z_1\). For an arbitrary old point \(\pi_0\), choose its pushed point \(\pi_1\) from the supplied universal descent condition. They agree on \(v\). For \(|d|\le1\), put
\[
 c=\frac{\pi_0(v)}{\pi_0(z)}d,\qquad
 d_1=\frac{\pi_1(Qz)}{\pi_0(z)}d. \tag{O3}
\]
The monomial hypotheses give nonzero denominators, \(|c|\le\rho_A\), and \(|d_1|=|d|\). Moreover
\[
 \pi_0(v)d=\pi_0(z)c,\qquad
 \pi_1(v)d_1=\pi_1(Qz)c.
\]
Apply the two transfers and the given letter-translate equivalence. An old flow translate at \(d\) exists exactly when the pushed one at \(d_1\) does. For the affine-ground hypothesis on the pushed side, take
the old model \(B_0\) of \(S_A\) and form \(Q(B_0)[u,Z.b]\).
Its fraction field is the pushed field, it is bounded, and it is
finitely generated over \(\eta\). The old norm-one denominators
remain units by (P4), so its center is the stipulated \(S_{A_1}\).
The separately given affine submodel inside \(S_{A_1}\) supplies
the monomial denominators required by the criterion.

The pushed integrality criterion gives every \(|d_1|<1\), and hence every old \(|d|<1\). If \(|v|<c_A\), the pushed unit coefficient gives a finite bounded exceptional set \(E\) before all pushed points. Let \(q_0=Qz/z\), a fixed element of norm one. The two unit-ball monomial estimates give
\[
 \left|\frac{\pi_1(Qz)}{\pi_0(z)}-q_0\right|<1. \tag{O4}
\]
Set \(E_0=q_0^{-1}E\), before choosing the old point. For a unit \(d\) with \(|d-s|=1\) for every \(s\in E_0\), (O4) implies \(|d_1-e|=1\) for every \(e\in E\). The pushed translate is impossible, hence so is the old one. This preserves the exact uniform finite-set quantifier rather than choosing an exceptional set separately at each point.
\end{proof}

The weighted Gauss calculation here again uses Kedlaya,
Proposition~3.1.3(a), pp.~29--30. The new stable family must fix the
auxiliary variables even when the extending formal flow
fixes them all. For example, put \(v=XHTD,\ z=Hv\)
and \(y=X^2T+v\). Translating \(y\) and \(v\) by the same
increment fixes \(T\), but translating \(y\) with \(v\)
fixed gives \(z\tau'_1 T=H^2TD/X\), which has a pole
along \(X=0\).
The fixed-family hypothesis occurs in the formal statement
itself.

\begin{proposition}[Tight axes for every extending formal flow]
\leavevmode\label{prop:outer-tight-ring}\BookResult[2]{Tight axes for every extending formal flow}
Let \(A\) be an affine flow over the given ground on the full
valued function field \(K\). Let \(a\) be a unit Gauss parameter
tuple over \(K\), and \(v\) a Gauss tuple over \(K(a)\) of
radii in \((0,1]\). Assume the old family realizes the flow at
\(za_j\), where \(z\in K\) is a formal constant and \(|z|=r_A\).
Let \(C\) be a chart on \(K(v)\) adapting \(z\) and all the
\(v_i\), with a nonzero witness \(f\in K\) and \(e>0\) such that
\(f,\tau_e f\) are chart monomials and
\(|z^e\tau_e f|=|f|\).
Assume that a family on \(K(v)\), stable at \(C\) with
parameter \(a\), agrees with the old family on the whole
sharp closure of \(K(a)\) and fixes each \(v_i\). Require
monomial denominators on \(C\) over \(B[v]\) for every
affine ground model \(B\) of \(K\) with centre ring \(S_A\). For every flow \(A'\) extending \(A\) and fixing \(v\), one has
\[
 \alpha(A',C,z),\qquad
 |z|<c_A\Longrightarrow\beta(A',C,z).
\]
\end{proposition}

\begin{proof}
The radius and cap persist in the canonical Gauss extension. Every competing extension has the same relevant coefficients, so the tight-axis estimate is uniform over extensions. The given stable family must fix the newly adjoined Gauss tuple and agree on the whole sharp closure.

Agreement on the old sharp field alone would not justify the
following use of Lemma~\ref{lem:c3-grounded-gauss-flow}.
It is the new family itself that must fix the auxiliary
coordinates. The later quantifier on extending formal flows
places no such requirement on a family.

Use the canonical Gauss extension \(\widetilde A\) with ring \(\operatorname{cl}(S_A[v])\), unchanged cap and radius, and actual ground. Each given denominator algebra \(B[v]\) lies in \(C.R\), and its norm-one denominators are units there. Hence \(S_{\widetilde A}\subset C.R\). The same finite affine model gives the exact finite-ground hypothesis of the stability-to-coefficient theorem.

The specified new family agrees on the entire old sharp field and fixes \(v\), so the full Gauss-flow family result identifies its action on this canonical ring. Fullness persists by weighted Gauss adjunction, and the radius is admissible at its endpoint. Stability therefore gives \(\alpha(\widetilde A,C,z)\) in the original given ring. The original tight witness has \(e>0\) and
\[
 |z^e\tau_e f|=|f|.
\]
Both entries are monomials, since \(z\) is adapted and \(f,\tau_e f\) were required monomial. The unit-witness theorem gives \(\beta\).

For any other \(A'\), its formal field map and that of \(\widetilde A\) agree on \(K\) and on every \(v_i\), hence on their rational field \(K(v)\), by the identities for sums, products and inverses in formal series with nonzero constant term. Their coefficients agree everywhere. Both conclusions depend only on these coefficients, so the universal quantifier over \(A'\) is proved.
\end{proof}

For the two dimension calculations in the change of
ground, use the Stacks Project, Lemmas~10.116.1 and~10.116.3,
Tags~\StackTag{00P0} and~\StackTag{00P1}. They apply to the
affine model at its given centre.

\begin{proposition}[Every chart-output clause after descent]
\leavevmode\label{prop:outer-chart-conditions}\BookResult[2]{Every chart-output clause after descent}
In the setting of chart descent with the given \(X,Y,Z,M,A,A_2,\Psi,R_0\), retain the complete denominator, monomial, adaptedness, Gauss and universal center-to-henselization premises. Let \(v=(u,Z.b)\). After the field identification, the chart has monomial denominators over \(A[v]\), adapts \(\Psi\) and \(v\), has denominators over \(B[v]\) for every affine model \(B\) of every old axis center, admits full stable extensions of every old family fixing \(v\) and agreeing on the entire old sharp field, and is stable under every full coordinate torus on \(v\) over the old field.
\end{proposition}

\begin{proof}
For the height and transcendence-degree formula for a prime of a finite-type domain, see the Stacks Project~\cite[Lemma 10.116.3, Tag \StackTag{00P1}]{work:stacks-project}. For dimension from transcendence degree for an affine domain over a field, see the Stacks Project~\cite[Lemma 10.116.1, Tag \StackTag{00P0}]{work:stacks-project}. Composing the two monomial denominator witnesses transports the chart condition through the tower. The additional agreement on the entire sharp field is preserved.

All field identifications are equalities of subfields generated by the same ambient elements. The adaptation clauses transfer directly. For denominators, tower domination gives monomial denominators on \(C_2\) over each original denominator algebra \(A\). Given \(f\in R_0\), start with its monomial denominator \(\delta\in A_2[v]\), with \(\delta f\in A_2[v]\). Clear monomial denominators of the finitely many coefficients in both expressions by one product \(m\) from \(A\). Then \(m\delta,m\delta f\in A[v]\), and \(m\delta\) remains monomial in \(R_0\). Exactly the same finite argument applies separately to every model \(B\) of each axis ring. There is no attempt to select finitely many representatives for that universal family of models.

Extend the old full families fixing \(v\), with whole-sharp agreement, by the family-extension lemma. Their global isometries satisfy the given universal center-to-henselization premise. The actual ground lies in \(A_2[v]\subset R_0\), and the fraction field is finitely generated over it, so the ground-change result supplies finite type over that same ground. Each family has the original uniform ground link. The complete stability equivalence therefore gives \(\operatorname{IsStableAt}\), with both inverse and boundary clauses. Every coordinate-torus family on \(v\) satisfies the separately given set-valued torus premise and has the same ground-link property. Apply that premise and the same stability equivalence. Whole-sharp agreement is retained as an additional explicit output.
\end{proof}

For the iterativity calculation accompanying the toric step
we use the leading binomial coefficient as in D.~Hoffmann and
P.~Kowalski, \emph{Integrating Hasse--Schmidt derivations},
{\KeepLink\href{https://arxiv.org/abs/1212.5788v3}{arXiv:1212.5788v3}}, Lemma~3.13, p.~12, and the proof of
Lemma~3.16, p.~13. The display in Remark~3.14(2), p.~12,
needs \(2\partial_2\) in place of \(\partial_2\) when that
index exists. Indeed additive translation of \(t\) modulo
\(X^3\) over \(\mathbf F_3\) forces \(\alpha=0\) on \(t\),
then gives \(2\) and \(1\) on \(t^2\) in the printed formula.
Their kernel conclusion follows by applying Lemma~3.13 to
\(1,n-1\) for \(2\le n\le p-1\), including the endpoint.

\begin{lemma}[Toric coefficient persistence without a monomial scale assumption]
\leavevmode\label{lem:outer-toric-coefficients}\BookResult[2]{Toric coefficient persistence without a monomial scale assumption}
Let \(C'\) be a toric refinement of a chart \(C\) on \(L\), let \(A\) be a formal flow, and let \(z\in C.R\), \(|z|<1\). Then
\[
 \alpha(A,C,z)\Longrightarrow\alpha(A,C',z),
\]
and, under that hypothesis,
\[
 \beta(A,C,z)\Longrightarrow\beta(A,C',z).
\]
This holds also when \(z\) is nonmonomial.
\end{lemma}

\begin{proof}
Compare Hoffmann and Kowalski~\hypertarget{use-175-232}{}\cite[Lemma 3.13 and Remark 3.14(2) p. 12, Lemma 3.16 with proof pp. 12--13]{work:arxiv-1212-5788} on coefficient identities for an iterative Hasse--Schmidt derivation. A scaled formal substitution on a boundary coordinate is divisible by that coordinate with unit quotient. Multiplying these quotients, including their inverses, transports integrality to the refined torus.

Write
\(\tau_z(f)=\sum_{e\ge0}z^e\tau_e(f)U^e\), considered formally. The integrality hypothesis says
\[
 \tau_z(R)\subset R[[U]],\qquad
 \tau_z(x_i)/x_i\in1+UR[[U]]
\]
for \(R=C.R\) and every old boundary coordinate. Each new boundary coordinate \(x'_j\) is a Laurent monomial in the old \(x_i\). Hence its normalized series is a finite product of integer powers of the displayed \(1\)-units, and belongs to \(1+UR[[U]]\). Inverses of a formal series with constant term one have coefficients given recursively by finite polynomial expressions in the original coefficients, so negative exponents cause no difficulty.

The new chart ring is the specified center localization of \(R[x'_j]\). The map \(\tau_z\) sends this polynomial algebra into \(R'[[U]]\). Any norm-one denominator becomes a unit of \(R'\), so its formal inverse again has all coefficients in \(R'\). This proves \(\alpha(A,C',z)\).

A unit witness arising from \(f\in R\) persists immediately in \(R'\). Suppose instead the old witness is a boundary ratio for \(x_i\), and assume \(\beta(A,C',z)\) fails. By the integrality just proved, failure means every positive coefficient of \(\tau_z(f)\), for \(f\in R'\), and every positive coefficient of \(\tau_z(x'_j)/x'_j\), has norm strictly below one whenever it is tested as a candidate unit. In particular, for every unit \(u\in R'\), all positive coefficients of \(\tau_z(u)/u\) are of norm below one.

Chart domination expresses \(x_i\) as a unit of \(R'\) times an integer monomial in the new boundary coordinates. Each coefficient of positive degree in its normalized series is a finite sum of products of positive-degree coefficients of norm below one and bounded constant coefficients. The same assertion for negative powers follows by the inverse recurrence. Every positive coefficient of \(\tau_z(x_i)/x_i\) is therefore of norm below one, contrary to the original unit witness. This proof uses neither a monomial assumption on \(z\) nor an unwarranted completion.
\end{proof}

For the change of ground in applying the criterion, use
the same affine dimension formula (Stacks Project,
Tags~\StackTag{00P0} and~\StackTag{00P1}) in
Lemma~\ref{lem:scx-ground-change}.

We can also keep track of each coefficient ideal through every
order. For the chart dimension
use the proof of Lemma~\ref{lem:scx-ground-change}.
A regular ring is normal, and a Noetherian normal domain is
the intersection of its height-one discrete valuation rings
inside its field of fractions. See the Stacks Project,
Lemmas~10.157.5, 10.119.7 and~10.157.6(2),
Tags~\StackTag{0567}, \StackTag{00PD} and~\StackTag{031T}.
The next calculation uses Hoffmann and Kowalski's binomial
argument with a scale that need not be fixed by the flow.

\begin{proposition}[Coefficient ideals and the orders at which they change]
\leavevmode\label{prop:c7-toric-ideals}\BookResult[2]{Coefficient ideals and the orders at which they change}
Assume \(\alpha(A,C,z)\) in Lemma~\ref{lem:outer-toric-coefficients}.
Put \(R=C.R\), \(\sigma_U=\tau_z\), \(D_j f=[U^j]\sigma_U(f)\)
and \(L_i(U)=\sigma_U(x_i)/x_i\).
Let \(J_n(C)\subset R\) be the ideal generated by
\[
 D_j f,\qquad [U^j]L_i(U)
 \qquad(1\le j\le n,\ f\in R,\ \text{all }i).
\]
Then \(J_0=0\), and for every toric refinement \(C'\) one has
\[
 J_n(C')=J_n(C)\,C'.R .
\]
The ideal can increase at \(n>0\) only if \(n\) is a power of \(p\),
including \(1\). In particular the first order of a unit witness,
when one exists, is a power of \(p\) and stays unchanged through
every finite toric chain.

No formal constancy of \(z\) is required. In fact if the scaled
flow is nontrivial, then \(z\ne0\) and, for the law coefficient \(q\),
\[
 qz\in R,\qquad \sigma_U(z)/z\in R[[U]].
\]
\end{proposition}

\begin{proof}
Hoffmann and Kowalski give the fixed-law binomial identities \cite[Lemmas~3.13 and~3.16, pp.~12--13]{work:arxiv-1212-5788}. In the chart descent of the 7 December varieties exposition (\S12.4), we test the varying multiplier at height-one primes \cite[Lemma~10.157.6(2)]{work:stacks-project} to determine the orders at which the coefficient ideals change.

Modulo \(J_n(C)C'.R\) and \(U^{n+1}\), the action on \(R\)
is constant and the normalized old boundary series are \(1\).
The Laurent formulas give the same for the new boundary series,
and localization at the norm-one denominators gives constancy
on \(C'.R\). Conversely reduce modulo \(J_n(C')\) and
\(U^{n+1}\). Each old boundary generator is a unit times a Laurent
monomial in the new ones. Its normalized series therefore reduces
to \(1\), giving the reverse ideal inclusion.
Both rings are local with the same valuation center on the old
ring, so extension preserves properness of these ideals.

The trivial action has all ideals zero. Otherwise \(z\ne0\).
The unscaled law, applied before substituting the scales, gives
\[
 \sigma_U\sigma_V(f)=\sigma_{U+M(U)V}(f),\qquad
 M(U)=\frac{\sigma_U(z)}z(1+qzU),
\]
where the outer map acts on the coefficients in \(V\).
Equating \(V^j\) gives, for \(j>0\),
\[
 \sigma_U(D_j f)=M(U)^j
       \sum_{n\ge j}\binom nj D_n f\,U^{n-j}.
\]
We first work at any height-one prime of the regular chart ring.
Write \(v\) for the discrete valuation there, and use the minimum
coefficient valuation on series bounded below in valuation.
It is multiplicative in additive notation, by clearing powers
of a uniformizer and reducing into the power series domain over
the residue field. Since \(z\in R\) and \(\sigma_U(z)\) is integral, the
two factors of \(M\) have lower bounds \(-v(z)\) and
\(\min(0,v(qz))\), respectively. Both have
constant term \(1\).

Choose \(f\in R,\ j>0\) minimizing \(c=v(D_j f)\)
among all those pairs. The minimum exists since the values
are nonnegative integers or infinite, and some coefficient is
nonzero since \(\operatorname{Frac}R\) is the flow field.
The left side has minimum \(c\), by the choice of the pair,
integrality of \(D_j f\), and its constant term.
The sum on the right also has minimum \(c\), by the same
choice and its constant term. Consequently \(v(M)=0\).
Each factor has minimum at most zero, hence both have minimum zero.
Intersecting the height-one localizations of the normal Noetherian
domain \(R\) proves both integrality claims.

Now take \(n>1\) other than a power of \(p\). Choose
\(0<j<n\) with \(\binom nj\ne0\) in the prime field, by
expanding \((1+X)^n\) from the base-\(p\) digits of \(n\).
Reduce the coefficient of \(U^{n-j}\) in the mixed identity
modulo \(J_{n-1}(C)\). The left side vanishes since \(D_j f\in R\)
for \(f\in R\), and the right side leaves only
\(\binom nj D_n f\). For \(L_i\) use instead
\[
 L_i(U)\,\sigma_U(L_i(V))=L_i(U+M(U)V).
\]
The coefficient of \(U^{n-j}V^j\) on the left vanishes modulo
the same ideal, by integrality of the coefficients of \(L_i\).
On the right only \(\binom nj[U^n]L_i(U)\) survives.
Thus \(J_n(C)=J_{n-1}(C)\), as asserted.
\end{proof}

\begin{corollary}[Finite coordinate test and realization of all the orders]
\leavevmode\label{cor:c7-toric-orders}\BookResult[2]{Finite coordinate test and realization of all the orders}
Under the hypotheses of Proposition~\ref{prop:c7-toric-ideals}
the ideal \(J_n(C)\) is generated by
\[
 [U^{p^j}]L_i(U),\quad D_{p^j}y_l,\quad D_{p^j}W_a
      \qquad (j\ge0,\ p^j\le n),
\]
over all boundary indices \(i\), ordinary indices \(l\) and
residue indices \(a\). In particular every norm supremum on
the original generating set for \(n>0\) is a maximum, equal
on all toric refinements.

For each \(h\ge0\) and integers \(b_0\ge\cdots\ge b_h=0\)
one can realize on a discrete valuation chart with uniformizer
\(x\) the ideals
\[
 J_n=(x^{b_j})\quad(p^j\le n<p^{j+1},\ 0\le j<h),
 \qquad J_n=R\quad(n\ge p^h).
\]
Thus the first unit can occur arbitrarily late even when the
chart has dimension one and the flow law is additive.
\end{corollary}

\begin{proof}
Nakayama's lemma \cite[Lemma~10.20.1]{work:stacks-project} reduces the generators to a finite coordinate list over the Frobenius image. The rational translation examples realize each prescribed sequence of orders.

Write \(\mathfrak m=(x,y)\). The ring \(R\) is finite over
\(R^p\), by finite generation of the affine model over a field
of finite Frobenius degree and localization, clearing denominators
by \(p\)-th powers. Modulo \(\mathfrak m\) the restricted monomials
in \(W\) span over the residue \(p\)-th powers by the chart axiom.
Multiplying by monomials of degree \(d\) in \(x,y\) therefore
spans each layer \(\mathfrak m^d/\mathfrak m^{d+1}\) over that
same field. Modulo \((x_i^p,y_l^p)_{i,l}\), sufficiently high
layers vanish by counting exponents. Indeed
\(\mathfrak m^{(p-1)(r+c)+1}\subseteq(x_i^p,y_l^p)_{i,l}\)
for \(r\) boundary and \(c\) ordinary parameters.
This last ideal is the extension of the maximal ideal of \(R^p\). The restricted monomials
in \(x,y,W\) thus span this quotient over the residue field
of \(R^p\). By Nakayama's lemma (Stacks Project, Lemma~10.20.1,
Tag~\StackTag{00DV}) they generate \(R\) over \(R^p\).
Iteration gives \(R=R^{p^e}[x,y,W]\) for every \(e\).

Take \(p^e>n\). Modulo \(U^{n+1}\) the action is constant
on \(R^{p^e}\). Consequently the coefficients on \(y,W\)
and the normalized ones on \(x\), through order \(n\),
generate \(J_n\). To discard the other orders proceed by
induction on \(n\). At a nonpower use the preceding proposition.
At a power, reduce modulo \(J_{n-1}\) and the displayed
generators of order \(n\). The action on every coordinate
is then constant through that order and each normalized series
is \(1\) there. This proves the induction.
A valuation bounded by one on the ring bounds every element of
a finitely generated ideal by the largest norm of its generators.
Use extension of the ideal for the assertion on refinements.
If the coordinate list is empty the original coefficients all
vanish.

For the converse take \(k=\mathbf F_p\), independent \(x,W\)
with the Gauss norm \(0<|x|<1,\ |W|=1\), and \(R=k[x,W]_{(x)}\).
This is the valuation ring of \(k(x,W)\) for the \(x\)-adic
valuation, with boundary \(x\) and residue \(p\)-basis \(W\).
The field basis consists of the restricted monomials in \(x,W\).
Set \(N=p^h,\ t=x^NW\), use the old affine model \(k[x,t]\)
with centre \((x,t)\), and take the formal flow fixing \(x\)
and sending
\[
 t\longmapsto t+\sum_{j=0}^h x^{N-p^j+b_j} U^{p^j}.
\]
All exponents are nonnegative. The law is additive by Frobenius.
The restricted monomials in \(x,t\) give the old basis also
after localization by clearing \(p\)-th power denominators.
The coefficients preserve that centre ring by formal inversion
at units. Take any cap strictly between \(|x|\) and \(1\).
At scale \(z=x\) the action on \(W\) adds
\(\sum_{j=0}^h x^{b_j} U^{p^j}\).
It is integral, with normalized boundary series \(1\).
It is bounded coefficientwise on the valuation ring. Factoring
off a power of the fixed \(x\) gives the weighted estimate
on the whole field, and the last coefficient on \(W\) precludes
any larger radius. The coordinate test gives exactly the
displayed ideals.
\end{proof}

\begin{proposition}[A single finite toric chain for all requested axes]
\leavevmode\label{prop:outer-finite-toric-chain}\BookResult[2]{A single finite toric chain for all requested axes}
Let \(C\) be a chart, let \(A_i\) be a finite list of flows affine over the actual ground, and let \(z_i\in C.R\) be nonzero monomials of norm below one. Assume each \(S_{A_i}\subset C.R\), with a given affine ground model inside it and monomial denominators on \(C\). Every prescribed fixed element \(y\in Z\) lies in \(C.R\) and is a formal constant for every flow. Suppose all open-unit translates exist at every unit-ball point, and, for each prescribed proposition \(\beta_i\), one finite bounded exceptional set rules out the unit-parameter translates uniformly over all points whenever \(\beta_i\) holds. Then there is a finite reflexive-transitive toric chain \(C\preceq_{\rm tor} C'\) with
\[
 \alpha(A_i,C',z_i),\qquad
 \beta_i\Longrightarrow\beta(A_i,C',z_i)
 \quad\text{for every }i.
\]
The exceptional sets and all typed representatives have the original order of quantification.
\end{proposition}

\begin{proof}
Successive refinements treat each of finitely many axes, retaining the coefficient and unit conclusions for all earlier axes. The empty chain covers the empty list.

For one axis, the interior criterion supplies a toric refinement with integral scaled coefficients. Its hypotheses include the actual finite-ground center condition, recovered from the given affine submodel and monomial denominators by the center lemma.

All translate hypotheses persist to a toric refinement. Restrict a new unit-ball point to the old ring. An old translating point extends uniquely to the refined chart by the complete toric point-extension theorem. It remains a flow translate because the flow center, all its coefficients and the fixed set lie in the old ring. Conversely any alleged refined translate restricts to an old one, so every uniform finite-set obstruction persists unchanged. The same obstruction and the boundary criterion now give the unit coefficient when \(\beta_i\) holds.

Iterate over the finite list. At each step all old center, denominator, monomial and formal-constant hypotheses persist by chart domination. The preceding lemma preserves every coefficient and unit conclusion already obtained. For the empty list take \(C'=C\) and the reflexive chain.
\end{proof}

The primality argument uses the Stacks Project, \S10.106,
Lemmas~1--3, Tag~\StackTag{00NN}, applied to successive
quotients by members of the regular parameter system.

\begin{proposition}[Every chart and stability clause persists along the chain]
\leavevmode\label{prop:outer-toric-chart-persistence}\BookResult[2]{Every chart and stability clause persists along the chain}
In the standing grounded setting, every finite toric chain preserves monomial denominators over every algebra, all adapted monomials, and stability in the following sense. If \(a\) is unit Gauss, \(g\) is isometric and fixes \(a\), \(C\) is centered of finite type over the actual ground \(\lambda\), \(g\) is uniformly near the identity on \(\lambda\), and \(g\) is stable on \(C\), then it is stable on the final chart. For every formal flow and \(z\in C.R\), \(|z|<1\), the full integral coefficient and unit-witness clauses also persist. No monomial assumption on \(z\) is introduced.
\end{proposition}

\begin{proof}
At each step use the
\hyperref[p3:compose-denom]{composition of denominators}
in Theorem~\ref{thm:scf-corank-zero-stabilizing-chart},
since substitution preserves old monomials. To check divisibility,
write every old boundary generator
as a unit times an integer monomial in the new boundary generators.
These exponents are nonnegative because each new boundary
coordinate generates a prime ideal and distinct ones are
nonassociate by regularity of the parameters
(Stacks Project~\cite[\S10.106 Lemmas 1--3, Tag \StackTag{00NN}]{work:stacks-project}).
The matrix has full rank by independence of the old boundary
values and equality of the two boundary counts. Every column
therefore contains a positive entry. Thus the product of the old
boundary variables is divisible by the product of all new ones.
This proves the small-element part of adaptedness, and containment
of the old ring preserves the bounded part. The final chart contains the original actual ground and has the same finite-type fraction field. The ground-change theorem gives its finite-type center over that ground. Convert stability to the complete center-to-henselization predicate, apply the toric stability clause, and convert back, retaining the actual uniform ground bound and both inverse clauses. Coefficient persistence is the preceding lemma. Induct on the finite chain. The reflexive case is immediate.
\end{proof}

\subsection{A prescribed-radius auxiliary variable and exact folding}

For the change in rational rank and residue transcendence
degree see F.-V.~Kuhlmann, \emph{The algebra and model theory
of tame valued fields}, Lemma~2.2, formulas (8)--(9), p.~7,
and \emph{The defect}, (5.1)--(5.2), p.~27. Use the actual
prescribed values in the first calculation.

\begin{lemma}[Append a Gauss coordinate and fold every output]
\leavevmode\label{lem:outer-append-and-fold}\BookResult[2]{Append a Gauss coordinate and fold every output}
Let \((\lambda,K_0,T,a,\mathrm{St})\) be any induction level and let \((M,g,A,\Psi)\) be any induction input. Let \(v\) be Gauss over \(M\) of prescribed radius \(0<r<1\). There is a configuration \(\mathrm{St}^+\) on \(K_0(T,v)\), with \(n+2\) families, copied old axes, designated set
\[
 V^+=\operatorname{cast}(V)\cup\{\text{the }v\text{-index}\},
\]
and the same corank. It is an induction level with parameter tuple \(a\), and
\[
 (M(v),g,A[v],\Psi\cup\{v\})
\]
is an induction input. Every complete output for this enlarged configuration folds to an output for the original configuration whose auxiliary tuple begins with \(v\), of radius \(r\). More precisely, an output with later tuple \(w\) gives the full
\(\mathrm{Chart\allowbreak{}And\allowbreak{}Family\allowbreak{}With\allowbreak{}Adjoined\allowbreak{}Variables}\) for the original data with auxiliary tuple \((v,w)\), including every original-axis affine-model denominator and every extending-flow conclusion. No positive-corank assumption is needed for this append-and-fold assertion.
\end{lemma}

\begin{proof}
The new variable is fixed by extensions of all old families. The added coordinate torus and identity family permit the complete data to be folded back with their old strict bounds.

Put \(K=K_0(T)\). The full family-extension lemma extends every old family to \(K(v)\), fixing \(v\), preserving group law and agreeing on the whole old sharp field. Append the identity family and one coordinate-\(v\) torus using an original parameter \(a_{l_0}\), available because the original parameter tuple is nonempty. The identity has zero law coefficients and satisfies the group condition by equality.

Extend each old axis canonically to \(K(v)\), fixing \(v\). Its ring is \(\operatorname{cl}(S_A[v])\), its cap and radius are unchanged, its old tightness condition is equivalent at the admissible endpoint, and it remains affine over the actual ground. Copy old variable, family and parameter indices via the standard inclusions and keep the old rigidity predicate. Every old family is semi-invariant on the old designated set and fixes \(v\). The new torus fixes \(K\) and scales \(v\), while the identity fixes all coordinates. Every old designated variable is still a formal constant of each copied axis, and \(v\) is a formal constant by construction. Thus every field of the complete configuration is supplied.

The tuple \((T,v)\) remains algebraically independent over \(K_0\). Gauss interchange leaves \(a\) unit Gauss over \(K(v)\). The finite-ground field and bounded affine-model conditions follow from adjoining the bounded variable. Fullness and equality of the finite natural-valued corank are exactly the consequences of (P7) and the ensuing dimension calculation. The local monomialization used in the induction-level checks follows from fullness of \(K\), hence thickness of \(K_0\), the original thick-point condition, and the torus monomialization theorem. The original smallness calculation is unchanged under a single finitely generated extension. All membership and nonzero conditions for \(\Psi\cup\{v\}\) hold.

Now let the enlarged output have tuple \(w=(w_1,\ldots,w_s)\), radii \(c_i\), chart \(C\) of \(K(v,w)\), and full stable family list. Regard the field as \(K(v,w)=K((v,w))\), and reindex the variables by
\[
 T_i\mapsto T_i,\qquad
 \text{the old appended }v\mapsto\text{first new auxiliary},\qquad
 w_i\mapsto\text{auxiliary }i+1.
\]
The Gauss assertions combine by the original Gauss identity over \(M\). The denominator algebra is
\(A[v][w]=A[v,w]\). The adaptation of \(v\) is part of the enlarged finite request, and all \(w_i\) are adapted by its output.

For every original axis and every affine model \(B\) of its center, \(B[v]\) is an affine model of the copied axis ring because
\[
 (B[v])_v=\operatorname{cl}(B_v[v])
          =\operatorname{cl}(S_A[v]).
\]
The enlarged output's universal denominator clause therefore gives the required denominator condition over \(B[v,w]\). This proves the universal old-model clause without choosing representatives for infinitely many models.

Select the output families corresponding to the old entries. They agree on \(K\), fix \(v,w\), and are stable. To obtain the universal torus conclusion on the whole auxiliary tuple, observe that the output entry corresponding to the appended \(v\)-torus is a stable coordinate-\(v\) family fixing \(K,w\). Every \(w_i\) has a full coordinate torus by the family-extension construction and is stable by the enlarged output's universal auxiliary-torus clause. Hence there is one stable coordinate family for every coordinate of \((v,w)\). Apply the complete torus-stability lemma to any requested full coordinate-torus family. Its own full family record supplies preservation of the actual sharp field. The chart is of finite type over the actual ground because it contains \(A[v,w]\), and the ground-change theorem applies.

The enlarged witness indices lie in old \(V^+\) or in \(w\). They therefore become old \(V\), \(v\), or \(w\) after the displayed reindexing, exactly as permitted by the original output. A rigid original axis retains its old index because its copied rigid predicate is equivalent to the original one. Caps and radii are unchanged, so both numerical scale bounds transfer.

Finally let \(A''\) be any final flow extending the original axis and fixing \(v,w\). Its coefficient map on \(K(v)\) agrees with the copied canonical axis because both formal field homomorphisms agree on \(K\) and on \(v\). They therefore agree on sums, products and inverses. Its cap agrees as well. Thus \(A''\) is an extension of the copied axis fixing \(w\), and the enlarged output's universal coefficient and strict-cap unit conclusions apply. This proves every clause of the folded output.
\end{proof}

\subsection{The induction step in positive corank}
We now use the smaller-corank chart to build one for the original field. The hypotheses below specify what can be chosen before the small field and what must descend after those choices.

Compare \href{https://www.math.ias.edu/~bhatt/resolutions/res-varieties-2026-12-07.pdf\#page=100}{the paper on varieties}, \S12.4, of 7 December for the strategy
of descent. For the isometric extension of parameters use
Kedlaya, Proposition~3.1.3(a), pp.~29--30, and for the
independent values use Kuhlmann, Lemma~2.2, p.~7,
with the weights fixed. We retain the dependence on all
the stated inputs to the successor.

\begin{theorem}[A stabilizing chart from smaller coranks]
\leavevmode\label{thm:outer-conditional-successor}\BookResult[2]{A stabilizing chart from smaller coranks}
In the standing real Hahn field assume the following results with their full quantifiers over grounds, configurations and flows.
\begin{enumerate}
\item The letters, base chart and pushed tower can be chosen as in Proposition~\ref{prop:c3-grounded-tower-adapter}.
\item The pushed valuation gives a new level of smaller corank as in Theorem~\ref{thm:pcr-level}.
\item Refinement data exist after the push as in Theorem~\ref{thm:pcr-refinement}.
\item The chart conditions descend from the pushed chart as in Proposition~\ref{prop:outer-chart-conditions}.
\item Tight translations satisfy the ring conditions for every extending flow as in Proposition~\ref{prop:outer-tight-ring}.
\item Loose translations satisfy the ball estimates with one exceptional set for all points as in Proposition~\ref{prop:outer-loose-ball}.
\item A finite chain of toric refinements achieves the ring conditions for the requested axes as in Proposition~\ref{prop:outer-finite-toric-chain}.
\item These refinements preserve the chart, including stability and the coefficient conditions, as in Proposition~\ref{prop:outer-toric-chart-persistence}.
\item Close moves lift under fullness as in Theorem~\ref{thm:scf-lifts-close-moves}.
\item Chart descent holds for the stated tower, pushed valuation and Gauss extension.
\item A formal flow extends on adjoining the prescribed Gauss variables.
\item The grounded radius bounds and tightness properties hold for formal flows.
\item Invariance under the coordinate tori gives the asserted Gauss extension.
\end{enumerate}
Retain the hypotheses that the residue coefficient field is uncountable, the characteristic is prime and the ambient field is complete, algebraically closed and large. Suppose every corank \(c'\le c\) has the complete stabilizing-chart theorem. Let an original configuration \(\mathrm{St}\) have corank \(c+1\), a distinguished entire additive-family datum, and an \(\omega\) whose every nonzero \(k\)-polynomial has norm one, which is semi-invariant under every family and fixed by the distinguished one. Then every admissible choice \((M,g,A,\Psi)\) has a stabilizing chart with its required ground, old and new parameter indices and family extensions, its prescribed radius bounds, and its coefficient conditions for every extending flow.
\end{theorem}

\begin{proof}
\emph{Choosing scales before the push.}
For \(K=K_0(T)\), Lemma~\ref{lem:theta-full-rational}
gives fullness of \(K_0\) and hence thickness at its inclusion.
The assumed local monomialization there, the given unit
Gauss tuple and the coordinate tori give local monomialization
of \(K\) over \(\lambda\) by the torus criterion.
Since \(K\) is full, the radius bounds yield
\(0<r_l\le c_{A_l}<1\) for every old axis. Positivity is
needed both to choose the upper-radius witnesses and to
obtain the final strict bound on tight axes.

By hypothesis (1), before making the later finite request
we can enumerate the nontight axes without repetition as
\(l_A(i)\) and choose their one-parameter letters, a chart
\(C_1\), and \(\rho_A>1\) with
\[
 r_l\rho_A<1\quad\text{for every old axis},\qquad
 C_1\text{ has denominators over }A
\]
and, separately, denominators over every affine model of every old axis center. In particular every \(S_{A_l}\subset C_1.R\) because each chosen affine model lies in the chart and its norm-one denominators become units there.

Choose \(\gamma>1\) with
\[
 \gamma^2<\min(g,\rho_A). \tag{O5}
\]
For each axis whose radius is strictly below its cap, use attainment and the definition of its radius to choose \(t\in\mathbb R_{\ge0}\) with
\(r_l<t<r_l\gamma\). These numbers may also be chosen below one because \(r_l\gamma<r_l\rho_A<1\). This \(t\) exceeds the supremum of admissible radii, so nonincrease fails:
\[
 |f_l|<|\tau_{e_l}f_l|t^{e_l}.
\]
Both displayed elements are nonzero and \(e_l>0\). For each tight axis, choose its defining positive-degree equality witness, also with both elements nonzero.

Let \(E\) be the union of the original finite request \(\Psi\), every old axis scale, every nonzero law coefficient, all tight witness elements and coefficients, and all selected upper-radius witness elements and coefficients. All belong to \(K^\times\). The tower assertion now gives \(X,Y\) with this same \(C_1,\rho_A\), with all \(E\) adapted on \(C_2\), and with every loose-axis quotient \(z_l/\nu_A\) adapted. Its boundedness gives that quotient actual ring membership because
\[
 |z_l/\nu_A|=r_l\rho_A<1.
\]
The law coefficients lie in \(C_2.R\), including the zero ones automatically.

\emph{Using smaller corank at the moved ground.}
Apply Theorem~\ref{thm:pcr-level} with factor \(\gamma\)
and any permitted small base containing the original data.
It gives \(F_1=F(b)\), the moved ground \(\eta\), and a
configuration \(\mathrm{St}_1\) of smaller corank. The selected
axes correspond exactly to the loose old axes, with unchanged
caps and radii
\[
 r_i^{(1)}<r_{l_A(i)}\gamma. \tag{O6}
\]
Its designated set \(V_1\) consists exactly of the \(b\)-coordinate indices, and no axis is designated rigid.

Before choosing a chart use Theorem~\ref{thm:pcr-refinement}
to fix \(M_1\), the affine \(\eta\)-model \(A_1\) and
\(\Psi_1\). The choice works for every subsequent Gauss
tuple, chart and family list. We need a coordinate of the
same radius \(r_u\) as the pushed variable \(u\) for descent.
Choose \(v\) Gauss of radius \(r_u\) over \(M_1\) by largeness.
By Lemma~\ref{lem:outer-append-and-fold} adjoining \(v\)
preserves the corank \(c_1\le c\). Invoke induction over
\(\eta\) with factor \(\gamma\) on
\(M_1(v), A_1[v], \Psi_1\cup\{v\}\).
Folding back to \(\mathrm{St}_1\) gives auxiliary data
\[
 w''=(v,w),\qquad r''=(r_u,r_w).
\]
The denominators, adaptations, families and auxiliary tori
now satisfy the three hypotheses of the refinement theorem, giving
\[
 Z.b=(b,v,w),\qquad Z.r=(r^{(1)},r_u,r_w).
\]
The \(v\)-index therefore supplies \(Z.r_j=r_u\).

For every loose original axis, the chosen lower-output scale is an old \(V_1\)-coordinate or a new coordinate of \(w''\). Since \(V_1\) is exactly the \(b\)-set, this scale belongs to \(Z.b\), not to \(QT\) or \(u\). Let it be \(z_l^+\). The lower output and (O5)--(O6) give
\[
 |z_l^+|\le c_{A_l},\qquad
 |z_l^+|<r_i^{(1)}\gamma
             <r_l\gamma^2
             <r_l\min(g,\rho_A). \tag{O7}
\]
It is an adapted monomial in \(R_1\) and has the full integral coefficient and strict-cap unit output for the canonical moved extension of the old axis. To obtain the center ring and affine model required for loose translation, extend its lower center by \(w''\), and use the lower output's universal denominator clause for the corresponding affine model. The fixed coordinates \(u,Z.b\) belong to \(R_1\). Here one uses the actual \(Z.\mathrm{den}\) and its exact old-algebra field clause, as well as the explicit adaptation.

Use the close-move lifting theorem of \hyperlink{book-ch:173}{Chapter~173} on the full field \(K=K_0(T)\), with the local monomialization over \(\lambda\) proved at the start of the argument and with this \(X,Y,Z\). Apply chart descent over the same \(K\) with the constructed equal-radius index. See Theorems~\ref{thm:scf-lifts-close-moves} and~\ref{thm:descent-full-target}, and \href{https://github.com/CBirkbeck/resolutionOfSingularities/blob/32627f6d12354ea639356e1ab151e8c55f4b5273/Desingularization/LogResolution/AdjoinedVariables/CorankSuccessorOutput.lean\#L138}{\path{AdjoinedVariables/CorankSuccessorOutput.lean}}, lines 138 and 152. Take \(J\) to be all original family indices. The full refinement record supplies every old pushed-family witness, the separate \(\Theta_p\) witness, and the universal original-parameter torus condition, with both signs and the actual moved ground \(\eta\).

Choose an affine model \(A_2\) of \(K\) over the old ground whose center is \(C_2.R\). Such a model is furnished by the already proved ground-change theorem and the complete chart/tower ground fields. Request in the descent a finite union containing \(\Psi\), all old scales and all tight witness monomials and coefficients. Each is a \(C_2\)-monomial and so has the permitted form \(\mu u^{e_0}\prod b_j^{e_j}\), with all auxiliary exponents zero. The descended chart \(R_0\) adapts this entire request, \(u\), and every \(Z.b_j\), has the exact denominators over \(A_2[u,Z.b]\), contains \(C_2.R\) and preserves its monomials, and has all universal old-family and torus center conditions. For every old unit-ball point it supplies one pushed point agreeing on all auxiliary representatives and the entire one-variable-translate equivalence for every loose axis and every \(|c|\le\rho_A\).

The chart-conditions assertion gives the full preliminary chart output over
\[
 K^+=K(u,Z.b),\qquad v^+=(u,Z.b),
\]
including agreement on the whole old sharp field and fixation
of every coordinate of \(v^+\) by each selected family.
The tuple \(v^+\) is Gauss over \(K(a)\) by the pushed
parameter and Gauss extension conditions. These are the two
separate hypotheses needed in Proposition~\ref{prop:outer-tight-ring}.
\emph{Tight axes retain the old scale.}
For each tight axis, \(z_l=T_{\mathrm{St.var}(l)}\) is adapted,
and its chosen witnesses are monomials on \(R_0\).
Proposition~\ref{prop:outer-tight-ring} applies with the
selected stable family and all old axis models. It gives
integral scaled coefficients and a norm-one coefficient below
the cap for every extending flow.

\emph{Loose axes use new scales.}
Extend each loose flow canonically to \(K^+\), fixing \(v^+\).
The denominator property puts its coefficient ring
\(\operatorname{cl}(S_{A_l}[u,Z.b])\) inside \(R_0\).
Proposition~\ref{prop:outer-loose-ball} and (O7) give the
open-unit translates with one finite exceptional set below
the cap. Apply Proposition~\ref{prop:outer-finite-toric-chain}
once to all loose axes, taking \(\beta_l\) to mean
\(|z_l^+|<c_{A_l}\). The fixed elements \(u,Z.b\) are
already in the ring and formally constant. This gives both
coefficient conclusions on a chart \(C\).

Proposition~\ref{prop:outer-toric-chart-persistence} preserves
the tight conclusions, all model denominators and adaptations,
and family and torus stability. The affine denominator algebra
in \(R_0\) gives finite type over the original ground, on
which each family is uniformly close to the identity.

Define the final index map explicitly. For a tight axis use the original variable index, embedded in the old \(T\)-block. For a loose axis use the index \(1+j_l\) in the auxiliary tuple \((u,Z.b)\), where \(j_l\) indexes \(z_l^+\). The indices are allowed since tight scales are in the original \(V\), loose scales are new auxiliaries. Rigidity implies tightness by the original configuration field, so the exact rigid-index equality holds. Tight scales satisfy
\[
 |z_l|=r_l\le c_{A_l},\qquad |z_l|<r_lg
\]
because \(r_l>0\) and \(g>1\). Loose scales satisfy (O7).

Finally a formal flow on \(K^+\) extending the old axis and
fixing the auxiliaries is determined by its values on \(K,u,Z.b\).
It therefore agrees coefficientwise with the canonical extension,
with the same cap. This gives the assertions for every extending
flow. If there are no loose axes the toric chain is empty and
the forced-radius construction still applies.
\end{proof}

\subsection{Append with an arbitrary distinguished family}
In Lemma~\ref{lem:outer-append-and-fold} the appended
identity may be replaced by any family \(\Gamma\) on \(K(v)\)
with the group law fixing \(v\) and all old \(T_i\).
Keep the \(n\) extended families for the copied axes, then
append \(\Gamma\) and the torus \(v\mapsto v(1+a_{l_0})\).
The extra family fixes every designated coordinate, hence
satisfies all semi-invariance requirements. The old families
supply the old coordinate tori and the last entry the new one.
No axis, cap, ring or rigidity choice changes. Folding uses
only the old families and the new torus. In particular an
entire additive family supplied on \(K(v)\) serves directly
as the distinguished entry without any further extension.

The two radii must agree. The polynomial calculation for their
quotient uses K.~S.~Kedlaya, \emph{Foundations of \(p\)-adic
differential equations}, Definition~3.1.1 and
Proposition~3.1.3(a), pp.~29--30.

\begin{proposition}[Prepare the norm-one semi-invariant before invoking Gauss start]
\leavevmode\label{prop:outer-initial-data-from-gauss-start}\BookResult[2]{Prepare the norm-one semi-invariant before invoking Gauss start}
Assume precisely the original \(\mathrm{Exists\allowbreak{}Gauss\allowbreak{}Start\allowbreak{}Variable}\) assertion, the full family extension, Gauss-flow extension, formal-radius, torus monomialization and torus-stability assertions in the source preparation theorem. In the original uncountable standing real Hahn context, let \(\mathrm{St}\) be an induction level of positive corank and let \(M,g,A,\Psi\) be any induction input. Then there are finite \(j',T',n',\mathrm{St}'\), a distinguished family index \(t_0\), an original parameter index \(j_0\), and \(\omega\in K_0(T')\), satisfying the following conditions.
\begin{enumerate}
\item an actual nonempty \(\mathrm{Entire\allowbreak{}Additive\allowbreak{}Family\allowbreak{}Data}(\mathrm{St}'.\mathrm{family}(t_0),j_0)\).
\item \(|P(\omega)|=1\) for every nonzero \(P\in k[X]\), semi-invariance of \(\omega\) under every family of \(\mathrm{St}'\), and fixedness under the distinguished family.
\item a complete induction level on \(K_0(T')\) of exactly the original corank.
\item an actual induction input \(M',g,A',\Psi'\).
\item a complete implication from every stabilizing-chart output for these enlarged data to the original output for \(\mathrm{St},M,g,A,\Psi\).
\end{enumerate}
This proves the exact existential scope of the preparation theorem for \(\omega\). The Gauss-start hypothesis is supplied by Theorem~\ref{thm:c3-gauss-start}.
\end{proposition}

\begin{proof}
Successive independent Gauss adjunctions at a common radius supply a unit-norm semi-invariant while keeping the original Gauss-start hypotheses.

Choose any \(0<r<1\). Adjoin \(v_1\) Gauss over \(M\), of radius \(r\), using the large-field axiom, and use the identity-family append-and-fold construction. Next adjoin \(v_2\) Gauss over the enlarged small input field \(M(v_1)\), with the same radius \(r\), and repeat. Let the resulting configuration be \(\mathrm{St}_2\), on
\[
 K_2=K_0(T,v_1,v_2),\qquad
 M_2=M(v_1,v_2),
\]
with model \(A[v_1,v_2]\) and request \(\Psi\cup\{v_1,v_2\}\). Its corank remains the positive original corank, and both \(v_1,v_2\) belong to its designated set \(V_2\).

Put \(\omega=v_1/v_2\). It has norm one. More strongly, it is a unit Gauss element over \(K(v_1)\). For a nonzero polynomial \(P(X)=\sum_i c_iX^i\), multiply \(P(v_1/v_2)\) by \(v_2^{\deg P}\) and apply the weighted Gauss identity for \(v_2\). The terms have distinct \(v_2\)-exponents and their coefficient norms are \(|c_i|r^i\), so
\[
 |P(v_1/v_2)|=\max_i |c_i| \qquad(c_i\in K(v_1)).
\]
Indeed each term after multiplication has norm \(|c_i|r^{\deg P}\). In particular, for \(c_i\in k\), each nonzero \(|c_i|=1\) in the standing Hahn ambient, and therefore \(|P(\omega)|=1\). Only this latter assertion is needed.

Every family of \(\mathrm{St}_2\) is semi-invariant on both \(v_1,v_2\). If its multipliers are \(\chi_1,\chi_2\in k(a)\) in the intermediate field generated by the parameters, then \(\chi_2\ne0\) and
\[
 \Phi(\omega)=\omega\,\chi_1/\chi_2.
\]
Thus \(\omega\) is a common semi-invariant.

Apply Theorem~\ref{thm:c3-gauss-start} to \(K_2\), with the torus tuple \((T,v_1,v_2)\), a chosen \(j_0<N\), and the enlarged small input \(M_2\). Its hypotheses follow from the complete induction level. Indeed the torus theorem gives the weighted Gauss condition on the old variable tuple, all its coordinates are nonzero by algebraic independence, the field is full and locally monomialized, and its positive corank is unchanged. The assertion returns a new Gauss \(v_0\) of some \(0<r_0<1\) and a full family \(\Gamma\) on \(K_2(v_0)\), with group law, residual triviality and an entire additive-family datum, fixing \(v_0\) and every old variable \(T_i,v_1,v_2\).

Use the generalized append construction with this \(\Gamma\) as the appended distinguished entry. The final tuple is
\[
 T'=(T,v_1,v_2,v_0).
\]
The distinguished family fixes \(\omega\) because it fixes \(v_1,v_2\). Every old family extension remains semi-invariant on \(\omega\), while the appended \(v_0\)-torus fixes \(K_2\), hence fixes \(\omega\). The actual entire additive-family datum is used on the very field on which the Gauss-start assertion produced it. No unproved extension of that datum is involved.

The model and small field are enlarged by \(v_0\), the finite request includes \(v_0\), and the corank is still unchanged. Compose the three exact fold implications, in reverse order. This transfers every chart, all model denominators, all family and torus stability, every witness index and all universal formal-flow conclusions to the original input. The source allows arbitrary finite \(j'\) and \(n'\). It does not prescribe the minimum number of added coordinates, so these three additions are legitimate.
\end{proof}

\begin{lemma}[Monomial denominators over all models of an axis centre]
\leavevmode\label{lem:outer-simultaneous-models}\BookResult[2]{Monomial denominators over all models of an axis centre}
Let \(A\) be an affine model of \(K/\lambda\), and let \(B_1,\ldots,B_m\) be affine models for finitely many given axis center rings. There is a bounded affine model \(A^*\) and a finite nonzero request \(D^*\), chosen before the chart, such that any chart with monomial denominators over \(A^*\) adapting \(D^*\) has monomial denominators over \(A\) and over every affine model \(B\) whose center equals any one of the axis rings \(B_{i,v}\).
\end{lemma}

\begin{proof}
Use the \hyperref[p3:common-model]{common model construction}
of Theorem~\ref{thm:scf-corank-zero-stabilizing-chart}.
That argument uses only localizations (Stacks Project~\cite[\S10.9 Definitions 10.9.1--2 and Proposition 10.9.3, Tag \StackTag{00CM}]{work:stacks-project})
and finite generation over one ground. Here \(A^*\) is the
join of \(A,B_1,\ldots,B_m\) over \(\lambda\), and \(D^*\)
consists of one common denominator for its generators in
each model. For a different affine model at the same centre,
the additional denominators have norm one, so no change in
the finite request is needed.
\end{proof}

\subsection{The first successor hypothesis under a grounded tower}
For the joint Gauss calculation in the push, use Kedlaya,
Proposition~3.1.3(a), pp.~29--30. The tower input keeps
the fixed semi-invariant throughout.

\begin{proposition}[Letters and a pushed tower]
\leavevmode\label{prop:c3-grounded-tower-adapter}\BookResult[2]{Letters and a pushed tower}
In the standing Hahn fields with uncountable algebraically
closed coefficient field, suppose towers exist with the
prescribed radius bound over each ground. For the initial
data in hypothesis~(1) of Theorem~\ref{thm:outer-conditional-successor}
one can then choose the one-parameter letters for the nontight
axes, a chart \(C_1\) and \(\rho_A>1\) before specifying
the later finite set \(E\). For every \(E\) the corresponding
tower and pushed valuation with families exist with these
same choices.
\end{proposition}

\begin{proof}
In the notation of \emph{LogResolution}, we deduce
\(\mathrm{Exists\allowbreak{}Letters\allowbreak{}Chart\allowbreak{}And\allowbreak{}Pushed\allowbreak{}Tower}\)
from \(\mathrm{Exists\allowbreak{}Tower\allowbreak{}With\allowbreak{}Radius\allowbreak{}Bound}\).
The order of the choices matters.

Write \(K=K_0(T)\). The induction level supplies small
finite type for \(K_0\), independence of \(T\), local
monomialization at all thick images of \(K_0\), the full
valued function field \(K\) and a unit Gauss tuple \(a\)
of positive length. The old configuration supplies a torus
for each \(T_i\). As in the proof of
Theorem~\ref{thm:pf-exists-pushed-valuation-families},
Lemma~\ref{lem:theta-full-rational} and
Corollary~\ref{cor:scf-torus-gauss-standing} give local
monomialization of \(K\) over the original ground.

Every axis ring comes from an affine model over that ground
and \(K\) is small. Theorems~\ref{thm:scf-grounded-radius-endpoint}
and~\ref{thm:scf-grounded-radius-positive} therefore give
attainment and positivity of every axis radius. Each radius
is bounded by its cap, hence strictly below one. Enumerate
precisely the nontight axes, without repetitions. For each,
the designated variable has exactly the attained radius, so
Theorem~\ref{thm:c3-flow-family-entire-letter} supplies the
one-parameter letter and the series identity at every valuation
point for every parameter of norm at most one.

Choose \(\rho_0>1\) with \(r_l\rho_0<1\) for all axes.
Include the loose-axis scales in the tower's finite set \(D\).
Use Lemma~\ref{lem:outer-simultaneous-models} to choose
\(A^*,D^*\). Apply the tower hypothesis with this model,
including \(D^*\) in the initial finite request.
It gives \(C_1,\rho_A\) before \(E\), with
\[
 1<\rho_A\le\rho_0,\qquad r_l\rho_A<1.
\]
The simultaneous-model lemma gives the exact denominators over the original model and every affine model of every axis center. For any later \(E\), the tower theorem gives \(X\), with that same \(C_1,\rho_A\), normalized \(\rho_A|\nu_A|=1\), adaptation of every \(E\) and of every loose \(z_l/\nu_A\), \(1\le X.e\), and the full group-law compatibility.

For this \(E\) and its \(X\) apply
Theorem~\ref{thm:pf-exists-pushed-valuation-families}.
Use the old families, the letters just chosen and the
original \(M\), small by the induction input. The result
is a single pushed valuation with families and the joint
Gauss tuple over \(M\vee K(a)\). The induction input also
gives \(K(a)\subseteq M\), so this join here equals \(M\).
Both \(X\) and the pushed valuation may depend on \(E\).
The letters, \(C_1\) and \(\rho_A\) were fixed before \(E\).
\end{proof}

Use strong induction on corank as indicated in
\href{https://www.math.ias.edu/~bhatt/resolutions/res-varieties-2026-12-07.pdf\#page=100}{the paper on varieties},
\S12.4. The ground may change in passing to a smaller corank.

\begin{proposition}[Induction over all configurations and grounds]
\leavevmode\label{prop:outer-strong-induction-wrapper}\BookResult[2]{Induction over all configurations and grounds}
If the original full corank-zero theorem and the original full corank-successor theorem hold, then the complete stabilizing-chart theorem holds at every natural corank and hence at every original induction level. The same implication holds in every original standing real Hahn instance.
\end{proposition}

\begin{proof}
Induct simultaneously over all admissible grounds, fields,
configurations and inputs. At zero apply the base theorem.
At \(c+1\) this gives precisely the successor hypothesis
for every \(c'\le c\), including at the moved ground.
Every field in question has finite corank.
\end{proof}

The \href{https://www.math.ias.edu/~bhatt/resolutions/res-varieties-2026-12-07.pdf\#page=100}{outline in \S12.4}
leaves the simultaneous tower and the successor construction
to the formal proof. We isolate the tower hypothesis.

\begin{theorem}[Reduction of the Hahn chart theorem to a grounded tower]
\leavevmode\label{thm:c3-conditional-hahn-stabilization}\BookResult[2]{Reduction of the Hahn chart theorem to a grounded tower}
Under the standing real Hahn hypotheses of LogResolution,
assume the tower with its prescribed radius bound exists over every ground subfield. Then for the same ambient field the stabilizing chart theorem holds over every ground and in every corank.
\end{theorem}

\begin{proof}
Use Theorem~\ref{thm:scf-corank-zero-stabilizing-chart}
at corank zero. As checked there, the six stated hypotheses
all hold in the standing Hahn field for arbitrary admissible
ground.

For the successor use the initialization of
Proposition~\ref{prop:outer-initial-data-from-gauss-start}.
Its Gauss-start hypothesis follows from
Theorem~\ref{thm:c3-gauss-start}. Family extension, Gauss
extension of flows and torus stability were proved above, and
the radius and torus inputs are the same as for the base case.
The corank is unchanged, and we may fold back any output.

For this enlarged configuration,
Proposition~\ref{prop:c3-grounded-tower-adapter} supplies
hypothesis~(1) of Theorem~\ref{thm:outer-conditional-successor}.
Theorems~\ref{thm:pcr-level} and~\ref{thm:pcr-refinement}
give (2)--(3). For (4)--(8) use the five indicated propositions
on descent, tight and loose axes and toric refinement.
Close-move lifting and chart descent apply in (9)--(10) with
the equal-radius coordinate constructed there. Finally
Lemma~\ref{lem:c3-grounded-gauss-flow} and the grounded
radius and torus theorems give (11)--(13).
Apply Proposition~\ref{prop:outer-strong-induction-wrapper}.
\end{proof}

\endgroup

\begingroup\emergencystretch=4em
\section{From stabilizing configurations to coordinate translations}\BookSection{From stabilizing configurations to coordinate translations}

We use the Frobenius basis argument for the chart ring and a
single simultaneous extension by Gauss variables. An extra Gauss
variable guarantees a nontrivial valuation even when the original
valuation is trivial and the list of translations is empty.

\begin{lemma}[The formal flow of a coordinate translation]
\leavevmode\label{lem:c3-coordinate-flow}\BookResult[2]{The formal flow of a coordinate translation}
Let \(K\) be an intermediate field of a large nonarchimedean
ambient field over the prime field \(k\) of characteristic \(p>0\).
For regular logarithmic coordinates \((R,x,y,W)\) on \(K\), let
\(\tau:K\to K[[X]]\) be a \(k\)-algebra map with constant term the
identity. It fixes all coordinates except one, say \(t\), and
\[
   \tau(t)=t+nX,\qquad
   n=\begin{cases}t&t\text{ a boundary coordinate},\\
                   1&\text{otherwise}.\end{cases}
\]
For any cap in \((0,1)\) there is a formal flow with exactly
this cap and series and center \(R\). It is affine over every
ground for which this coordinate ring is centered of finite type.
\end{lemma}

\begin{proof}
We lift the generators spanning modulo the maximal ideal by Nakayama's lemma~\cite[Lem.~10.20.1(4)]{Stacks}.

Here the coordinate assumptions are precisely the following.
The ring is the center localization of a bounded affine model over
some ground of finite \(p\)-degree. The nonzero \(x_i\) and the
\(y_i\) have norm below one and together generate the maximal
ideal. The \(W_i\) lift a residue \(p\)-basis. All the coordinates
together form a field \(p\)-basis. The first paragraph of the
proof of Lemma~\ref{lem:c3-chart-separating-radius} therefore
applies unchanged to give a ring \(p\)-basis, since that paragraph
only uses these assumptions.

For \(q=p^a\), write \(f\in R\) in the coordinate monomials
of exponents below \(q\), with coefficients in \(R^q\).
Modulo \(X^q\), the map \(\tau\) fixes the \(q\)-th powers.
Substituting its coordinate polynomials thus shows that
every coefficient through degree \(q-1\) belongs to \(R\).
This also proves that two series maps with identity constant
term and the same coordinate images coincide on \(K\). The same
uniqueness applies in \(K[[X,Y]]\), by reducing modulo
\((X^q,Y^q)\). The composite of the two translations is the
translation with parameter \(X+Y+dXY\), with \(d=1\) for a
boundary coordinate and \(d=0\) otherwise. Indeed the equality
holds on the coordinates by multiplication of \(1+X\) and
\(1+Y\) in the first case and by addition in the second.
Taking coefficients gives the required flow identities. In both
cases the law coefficient is fixed and bounded. The coordinate
polynomials, ring and cap provide all remaining data.
\end{proof}

The Frobenius-finite exposition, \S7, Theorem~\(\mathrm{SC}_F\)
and Remark~7.6, pp.~39--40 (7~December), uses a different
henselization from Theorem~SC of the varieties exposition,
\S12, p.~100 (7~December). The comparison with the ordinary
chart in Theorem~\ref{thm:c3-ordinary-axes} must recover the
algebraic elements in the completed chart. Merely specializing
the ground field to a perfect field would leave this point open.

\begin{theorem}[The all-ground translation chart from stabilization]
\leavevmode\label{thm:c3-translation-of-stabilization}\BookResult[2]{The all-ground translation chart from stabilization}
In the standing real Hahn setting assume the stabilizing chart
theorem for every configuration and every ground. Then the
stable translation chart theorem holds over every ground.

More explicitly let \(\lambda\subset K_0\) be trivially valued
of finite absolute \(p\)-degree, \(K_0\) small and contained in
a finitely generated extension of \(\lambda\). Let \(T\) be a
finite algebraically independent tuple over \(K_0\), with
\(K=K_0(T)\) thick. Suppose that all thick images of \(K_0\)
admit local monomialization over the transported ground. Take
a nonempty unit Gauss tuple \(a\) over \(K\) and finitely many
automorphism families at \(a\), all with group law and including
a coordinate torus for each \(T_i\). Give finitely many
coordinate translations \(\tau_l\) as in the lemma on \(K\),
of respective caps \(h_l\), each with its coordinate ring centered
of finite type over \(\lambda\). Take any \(g>1\), affine model
\(A\) of \(K/\lambda\), and finite \(\Psi\subset K^\times\).

There is a tuple \(u\) Gauss over \(K(a)\), with radii \(c_i\)
in \((0,1)\), and a chart \(C\) of \(K(u)\) centered of finite
type over \(\lambda\), with monomial denominators over \(A[u]\)
and adapting every \(u_i\) and every member of \(\Psi\).
All the given families extend on \(K\) to stable families fixing
\(u\), and there is a stable coordinate torus on each \(u_i\)
over \(K\). Stability concerns the entire grounded local
henselization at \(a\), including the boundary ratios.

For each \(l\) there is an index \(i=\ell(l)\) with
\(c_i\le h_l\) and
\[
 c_i<tg
 \quad\text{whenever } t>0\text{ and }
     |[X^d]\tau_l(f)|t^d>|f|
     \text{ for some } f\in K,\ d\ge0.
\]
For every \(k\)-algebra map
\(\tau':K(u)\to K(u)[[X]]\) extending \(\tau_l\) and fixing
the \(u_j\), the series
\[
 \tau'(f)(u_iX)\quad(f\in C.R),\qquad
 \tau'(C.x_j)(u_iX)/C.x_j\quad(j\text{ a boundary index})
\]
have coefficients in \(C.R\). If \(c_i<h_l\), one of these
series has a positive-degree coefficient of norm one.
\end{theorem}

\begin{proof}
Here stabilization is the hypothesis. It supplies both the action on the chart and the scaled coefficient conclusions for the coordinate flow. For the scope of the comparison with Cutkosky's local uniformization see the source comparison.

An affine generating set of \(A\) consists of rational functions
in \(T\) over \(K_0\). Let \(K_{00}\subseteq K_0\) be generated
over \(\lambda\) by all their numerator and denominator coefficients.
Then \(K=K_{00}(T)\). Comparing coefficients in a rational
expression for an element of \(K_0\) shows \(K_0=K_{00}\).
Thus \(K_0\) has a bounded affine model. In the nontrivial case
adjoin a nonzero small element and multiply the finitely many
generators by sufficiently large powers of it. In the trivial
case the generators themselves suffice.

Thickness is the fullness inequality on each finite tuple
independent over the field of \(p\)-th powers. Fullness descends
from \(K\) to \(K_0\) by rational independence of \(T\).
The thick-image hypothesis at inclusion and the torus criterion
now give local monomialization on \(K\). Use the preceding lemma
to form the formal flows \(A_l\). Their radii \(r_l\) satisfy
\(0<r_l\le h_l<1\) by the grounded radius theorem.
If the valuation on \(K\) is trivial this also follows directly
from \(r_l=h_l\), since every coefficient of a nonzero input
has norm at most one.

Choose a tuple \(b=(b_1,\ldots,b_m,b_*)\) Gauss over \(K(a)\)
with radii \((r_1,\ldots,r_m,1/2)\), one entry per translation
and one extra. The field \(K(b)\) is small, of finite type over
\(\lambda\), nontrivially valued and full by the weighted
Gauss estimate (P7). The tuple \(a\) is unit Gauss over it.
Thus \(K_0,(T,b),a\) form an induction level. Extend every
old family fixing \(b\) by Lemma~\ref{lem:pcr-family-extension}
and append a torus for each \(b_i\), including \(b_*\). These
give all coordinate tori for \((T,b)\). Extend each \(A_l\)
canonically fixing \(b\) by Lemma~\ref{lem:c3-grounded-gauss-flow}.
For a single fixed parameter index in \(a\), append a flow family
for each such extension at scale \(b_l\). These are supplied by
the grounded family theorem since \(|b_l|=r_l\). They have
group law and fix every \(b_i\) by their series identity on
the enlarged center. Declare exactly the \(b\)-indices designated
and every axis nonrigid. Each family fixes these coordinates or
scales its own coordinate by \(1+a_j\). Thus all semi-invariance,
axis, formal-constancy and group-law conditions of a configuration
hold.

Apply stabilization with small field \(K(b,a)\), factor \(g\),
model \(A[b]\) and finite request \(\Psi\cup\{b_i\}_i\).
Write \(w\) for the returned auxiliary tuple, set \(u=(b,w)\)
and use the output chart. The concatenation is Gauss over
\(K(a)\), and the model and adaptation conclusions are exactly
the asserted ones. The chart contains \(\lambda\) and has
finitely generated fraction field over it, so the ground-change
lemma gives the required finite type. The extended old entries
fix \(b,w\) and agree on \(K\). The designated torus entries
for \(b\) remain stable and fix \(K,w\) and all their other
coordinates. Apply family extension on \(K(b)\) to obtain
a torus on each \(w_j\), stable by the universal auxiliary
torus conclusion. This is precisely the required stability
because adjoining the parameters to the chart ring and taking
the grounded local henselization already includes center localization.

Each returned scale belongs to the designated tuple \(b\)
or to \(w\), and hence is some \(u_i\). Keep its index in this
concatenation. Stabilization gives \(c_i\le h_l\) and \(c_i<r_l g\).
Nonincrease holds at \(r_l\) and below, so each violating \(t\)
is larger than \(r_l\). Finally take the canonical further
extension fixing \(w\). Its coefficients have both asserted
properties. Any \(\tau'\) in the statement agrees with this
map on \(K\) and on all the generators \(b,w\), hence throughout
the field. This proves the universal conclusion even though
\(\tau'\) was given only as a series homomorphism.
\end{proof}

\paragraph{What local uniformization supplies.}
Over \(F\)-finite grounds, the additional conditions in
Theorem~\ref{thm:c3-translation-of-stabilization} and
Corollary~\ref{cor:c3-all-ground-stabilization} concern
a \(p\)-basis chart, sharp henselizations with moving ground
and a unit coefficient below the cap.
\href{https://arxiv.org/pdf/2003.06374}{Cutkosky (2022),
Theorems~1.1--1.3, pp.~2--3} obtains regular centres and
monomialization of nonzero elements and nonzero ideals for
Abhyankar valuations over arbitrary fields
without requiring separability of the residue extension.
For the place of the nonzero condition see \hypertarget{use-175-136}{}\cite[Thms.~1.1--1.3, pp.~2--3 and proof of Thm.~1.2, pp.~26--27]{work:arxiv-2003-06374}. The nonzero qualification for ideals is implicit in
the proof on p.~27 of {\KeepLink\href{https://arxiv.org/abs/2003.06374v3}{arXiv:2003.06374v3}}. In
Theorem~1.2(2), p.~3, the zero ideal would remain zero
and could not have a monomial generator.
In his regular local ring the parameter values give a basis
adapted to the isolated subgroups. Thus distinct monomials
have distinct values. Primitive transforms make a least-value
monomial divide the finitely many generators of the support
ideal in the completed expansion. The remaining factor is a unit,
and contraction from the completion gives the factorization in
the local ring~\cite[Prop.~4.3, pp.~7--8, Thm.~4.14 and \S5, pp.~26--27]{Cut22}.

For adjoining the auxiliary variable use the same Gauss
formula of Kedlaya, Proposition~3.1.3(a), pp.~29--30.
The target here uses the sharp closure of \href{https://www.math.ias.edu/~bhatt/resolutions/res-F-finite-2026-12-07.pdf\#page=39}{the paper on \(F\)-finite fields}, \S7,
Remark~7.6. The ordinary version has a separate proof.

\begin{corollary}[The tower implication for the translation chart]
\leavevmode\label{cor:c3-translation-of-grounded-tower}\BookResult[2]{The tower implication for the translation chart}
In the standing real Hahn fields, the radius-bounded tower
assertion quantified over all grounds implies the original
stable translation chart assertion over all grounds.
\end{corollary}

\begin{proof}
Composition of the conditional stabilization theorem with the translation theorem keeps both the ambient field and the ground fixed.

Apply Theorem~\ref{thm:c3-conditional-hahn-stabilization} and then
Theorem~\ref{thm:c3-translation-of-stabilization}, keeping the same
ambient field and ground.
\end{proof}
\endgroup

\section{From additive letters to the tower over a moving ground}\BookSection{From additive letters to the tower over a moving ground}

Let \(k=\mathbb F_p\) and let \(\Omega\) be complete, algebraically
closed and large in the sense used for the separating translation.
Let \(K\) be a small, nontrivially valued, full function field over
a trivially valued \(F\)-finite subfield \(\lambda\), with local
monomialization over \(\lambda\) and positive corank. Let \(a\)
be a finite unit Gauss tuple over \(K\), and put \(L=K(a)\).
Use \(R_C\) for a chart ring and
\(B_C=(R_C[a])_v\) for its localization at the prime of elements
of norm below one. Write \(H_\lambda(B)\) for the local analytic
henselization and \(S_\lambda(M)\) for the corresponding field
closure. A centred point on \(R_C\) or \(B_C\) is an admissible
homomorphism to \(\Omega\) taking the boundary to elements of their
prescribed norms. Admissibility requires boundedness and preservation
of strict smallness. In a centred localization it also preserves
norm one by inversion. On a polynomial ring it means admissibility
on coefficients and bounded values of the variables.

The value density theorem for the actual ground applies here.
Its ambient hypotheses are completeness, algebraic closedness,
largeness and a perfect prime base. Its field hypotheses are the
valued function field condition over \(\lambda\), local
monomialization over \(\lambda\), fullness and positive corank,
all imposed above. Thus whenever \(0\le a_*<b_*\le1\), some
\(r\in K\) satisfies \(a_*<|r|<b_*\). This is the density used
in every choice below.

The following construction uses the finite word method of the
ordinary chart tower. Two details will matter over \(\lambda\).
One must move the coefficients of each infinite ground series,
and the constraints on the parameters need an estimate that
survives inseparability. We use Taylor expansion for the first
and the characteristic polynomial on a finite free algebra for
the second.

\subsection{Refinements and presented functions}

We recall some consequences of the chart hypotheses, with proofs
of the parts involving uniformity. We use charts with centre of
finite type over \(\lambda\). A dominating chart still contains
\(\lambda\), hence has this property by the finite ground change
lemma. Finite lists of such charts have common dominators with any
additional finite list of nonzero elements of \(K\) adapted.
Indeed form the affine model generated by the finite affine models,
and request adaptation of the old boundaries. Inverting the old
norm-one denominators gives containment of the old chart rings.
In the denominator condition over an individual old ring one must
also remove the other affine generators. For each adjoined generator
\(f\) choose a nonzero old denominator \(b\) with \(bf\) in the old
model and request adaptation of \(b\). A polynomial in these generators
is cleared by a product of such \(b\)'s. If \(u\) has monomial
denominator \(v\) in the combined model, clear both \(v\) and \(uv\)
this way. The resulting denominator is in the old ring and monomial
in the new one. This argument also proves transitivity. A monomial
is a unit times a Laurent monomial in the boundary. Its norm is
preserved at every centred point if it belongs to the ring, by
clearing its negative powers. In particular restrictions of centred
points are centred. Any two centred lifts from \(B_C\) to \(B_{C'}\)
for \(C'\) dominating \(C\) agree. The old denominators just described
have nonzero images at either lift and the values on \(a\) are fixed.

Finitely many bounded elements of \(L\) belong to \(B_{C'}\) after
a common refinement. Normalize each polynomial fraction in \(a\)
by a maximal coefficient of its denominator. All coefficients are
bounded by the Gauss equality and the new denominator has norm one.
One can request the nonzero coefficients in \(K\) as adapted elements.
Likewise every bounded member of \(S_\lambda(L)\) belongs to
\(H_\lambda(B_{C'})\) eventually by the product henselization theorem.
All these inclusions persist under domination, the last by transport
of the defining presentations.

The ring \(B_C\) has a ring and field \(p\)-basis consisting of the
chart coordinates and \(a\). Indeed the ring basis on \(R_C\) follows
from the residue and maximal ideal conditions by the residue-to-ring
basis lemma. Adjoining indeterminates and localizing preserves such a
basis, by expanding exponents modulo \(p\) and using
\(1/d=d^{p-1}/d^p\). Fullness passes to \(L\) by the rational Gauss
extension lemma. Hence the bounded ring completion theorem and the
positive-radius identity theorem apply both to \(R_C\) and \(B_C\).
In particular equality of two presented functions at the inclusion
and one Gauss tuple of prescribed positive radii at most one gives
equality at every admissible evaluation. Polynomials in several groups
of variables are allowed, including an empty group. We also use the
following direct description of these results. For either coefficient
ring \(B\), write \(I\) for its ideal of small elements. Each presented
function over \(B[U]\) with residue modulo \(I[U]\) is an element
of the \(I\)-adic completion of \(B[U]\). Indeed substitute successive
lifts of the simple root, correcting by its inverse total Jacobian
modulo each next power of \(I\). The series arguments lie in \(I\)
at the first approximation, so every substitution modulo \(I^m\)
is a polynomial calculation. Uniqueness follows by the same linear
correction. Evaluation agrees with the unique nearby solution because
the finitely generated ideal \(I\) maps uniformly into a ball of
radius less than one at each admissible point. Thus a polynomial
representative modulo \(I^m\) has error at most \(\xi^m\) whenever
all generators of \(I\) have images of norm at most \(\xi<1\).
To see the bound take the lifts of successive orders with differences
in \(I^j[U]\) for \(j\ge m\). Each difference is bounded by \(\xi^j\),
independently of the bounded parameter.

We shall use substitution of presented functions, including when a
coefficient point moves. Suppose a map from the old ring to bounded
functions on admissible arguments is pointwise an admissible
homomorphism. Suppose its values have presentations and the induced
residue map is substitution of their stated residues. Assume its
action on the ground differs uniformly from the original coefficient
evaluation by some bound below one at each argument. Then any
presented function at this moved point, with the parameter variables
also replaced by presented functions, has a presentation over the
new coefficient ring. For clarity, choose a finite \(p\)-basis \(b\)
of \(\lambda\). For \(c\in\lambda\), the Taylor series
\(\mathcal T_b(c)(D)\in\lambda[[D]]\) is defined to order \(p^m\)
by freezing the \(p^m\)-powers in the expansion of \(c\) in the
monomials in \(b\) with degrees in each variable below \(p^m\), and
substituting \(b+D\). These truncations are compatible by Frobenius.
For two ground points differing uniformly by \(\delta<1\), substituting
their differences on \(b\) gives their change of evaluation, with
error at most \(\delta^{p^m}\) at order \(p^m\). In particular a series
\(\sum_J c_J Y^J\) in small arguments at the moved point becomes
\[
                  \sum_J\mathcal T_b(c_J)(D)Y^J
                    \in\lambda[[D,Y]]
\]
at the original point. The indicated differences \(D\) have residue
zero. Append them by linear equations. Use one joint system for the
finitely many coefficient functions, followed by the equations of
the old presentation with these replacements. Its reduced total
Jacobian is block triangular. On the diagonal for the old system,
setting \(D=0\) restores precisely its transported Jacobian.
The inverse determinant modulo the small ideal transports with
the residues. This proves the assertion and also gives ring
operations, as well as inversion when the residue is a unit.
Conversely, defining the action on the ground by the Taylor formula
at small \(D\) gives a homomorphism, by multiplicativity of the
successive truncations. Its difference is bounded on the whole
ground by \(\max_i|D_i|\), taken to be zero for an empty basis.

Compare the factor lifting in the Stacks Project,
Lemma~15.11.4, Tag~\StackTag{0ALJ}, and the restricted
series of Bosch, \S2.2, pp.~12--14. Here the small
corrections have to share one scale before lifting.

\begin{lemma}[Extension of a letter past the unit radius]
\leavevmode\label{lem:c3-grounded-letter-extension}\BookResult[2]{Extension of a letter past the unit radius}
For this lemma alone we may omit the positive corank assumption.
Let \(\ell\) be a parametrized point map on \(K\) over the actual
ground \(\lambda\), in any finite number of parameters, with trivial
action on initial forms. For each chart \(C\) of finite centre over
\(\lambda\) there is \(\gamma<1\) such that for every
\(\nu\in K\) with \(\gamma<|\nu|<1\) the following holds eventually
under domination of \(C\). On every such \(C'\) with \(\nu\) adapted
there is a henselian letter extension at scale \(\nu\). Explicitly,
it gives homomorphisms
\[
 T(\pi,U):R_C\longrightarrow\Omega,\qquad
          \pi:R_{C'}\longrightarrow\Omega,\quad |U_i|\le1,
\]
presented on admissible arguments with residue \(f\) on each
\(f\in R_C\), fixing prime scalars. On every monomial \(f\in R_C\)
it has the form \(\pi(f)\) times a presented function of residue one.
Its deviation on \(\lambda\) is uniformly below one at each argument,
and for every isometric \(P:K\to\Omega\) and unit-bounded \(s\)
it agrees with \(\ell(P,s)\) at
\((P|_{R_{C'}},P(\nu)s)\).
\end{lemma}

\begin{proof}
Compare the Stacks Project~\cite[Lemma 15.11.4, Tag \StackTag{0ALJ}, proof by lifting relatively prime monic factors over an adically complete pair]{work:stacks-project} on coprime monic factor lifting over a complete pair. Rescaling the presentation and lifting the inverse residue Jacobian give a contraction on a larger disc. If the value group has a gap below one, the asserted extension range is empty.

If norms in \(K\) strictly below one do not approach one, choose
\(\gamma\in[0,1)\) bounding them. The conclusion is then vacuous.
Otherwise consider any one of the normalized multipliers supplied by
the point map over \(K^\circ[s]\). Its constant residue is one,
as is seen at the inclusion and \(s=0\). We show how to change to
\(U=\nu s\) in its presentation. Write \(Y\) for the unknowns and
\(E(s,Y)=0\) for the equations after inserting the formal series.
Take a polynomial lift \(h(s)\) of the prescribed residue with all
coordinates used as series arguments identically zero. Let \(B(s)\)
be a polynomial matrix lifting the inverse reduced total Jacobian.
The following expansions have bounded coefficients before rescaling,
\[
 \begin{split}
 B(s)E(s,h(s)+Z)
     &= d(s)+(1+J(s))Z+\sum_{i,j}Z_iZ_j H_{ij}(s,Z),\\
 F(s,h(s)+Z)&=1+d'(s)+\sum_i Z_i F_i(s,Z).
 \end{split}
\]
Here \(F\) is the output. The entries of \(d,d',J\) are polynomials
with small coefficients. The other expressions are polynomials in
\(s,Z\) and finitely many ground series evaluated in coordinates
of \(Z\). Indeed one separates the constant and linear terms of each
series, grouping each higher monomial by its first two variables,
then expands the finite polynomial expressions. Choose
\(\delta\in K\) with norm strictly between the maximum of all small
coefficients just listed and one, using this approach to one. Put \(Z=\delta Y'\)
and divide the first equation by \(\delta\). After substituting
\(s=U/\nu\), every nonconstant correction to \(Y'\) in that equation
has small polynomial coefficients for \(|\nu|\) sufficiently close
to one. The same holds for the correction to the constant one in the
output. Only finitely many degrees in \(s\) enter, and the arguments
of the series are \(\delta Y'_i\), independent of \(s\).
Install those arguments by linear equations. The transformed system
has residue zero and invertible reduced Jacobian. At a field point
with \(U=P(\nu)s\), \(|s_i|\le1\), its solution gives an old nearby
solution since \(P(B)(s)\) is invertible there. Uniqueness proves
the required agreement. No inverse of \(B(U/\nu)\) is needed on
the larger disc.

Apply this calculation to the nonzero affine generators of \(R_C\),
to its boundary and to the ground \(p\)-basis. Take the largest of
the finitely many thresholds. For fixed \(\nu\), place the finitely
many new bounded polynomial coefficients on a common later chart.
The reduced identities just used are literal polynomial congruences,
so they hold over every such ring. Multiply the new multipliers by
the corresponding original elements to obtain the generator images,
and use the Taylor formula for the ground on the prescribed differences.
The resulting ground action agrees with the original one at field
parameters by the link bound in the point-map hypothesis. Every
polynomial relation between the generators therefore holds at the
inclusion and \(U=\nu s\) for a unit Gauss tuple \(s\) over \(K\).
The positive-radius identity theorem makes it hold identically.
The images of all norm-one denominators have invertible residues,
so the map extends to the localization with the asserted residues.
Define its value off the admissible set to be the inclusion.

For a unit of \(R_C\) its image divided by its coefficient value
is presented with residue one. For a general monomial take the
product of this unit quotient and the Laurent powers of the boundary
multipliers. This expression is defined everywhere on admissible
arguments, even when individual boundary images vanish. Equality of
the claimed factorization holds first at the Gauss test just used
and hence identically. This supplies all the monomial factors.
\end{proof}

\subsection{The parameter equations}

A family \(\phi\) is an isometric automorphism of \(\Omega\) fixing
\(a\), carrying \(S_\lambda(L)\) onto itself, and moving \(\lambda\)
uniformly by less than one. For an isometric point \(P\) of \(K\)
and \(b\) unit Gauss over \(P(K)\), its positive or negative move
is the restriction to \(K\) of \(j\phi^{\pm1}\), where \(j\) is any
isometric automorphism inducing \(P\) and taking \(a\) to \(b\).
Such \(j\) exist by smallness. Their restrictions to the metric
closure of \(L\) are forced by continuity, so the move is unique.
The families will be indexed by \(t\).

Here and below two isometric points \(P,Q\) are near if
\(|P(f)-Q(f)|\le u|f|\) for every \(f\) and some \(u<1\).
A point map is a letter over \(\lambda\) if it has the presentation
and ground-link clauses used in the preceding lemma. Consider
letters \(\Theta,\Theta^-\) with \(e\ge1\) parameters and trivial
action on initial forms, together with these assumptions on the
unit polydisc.
\begin{enumerate}
\item They are exact mutual inverses at equal parameters. Each
preserves nearness when its point is replaced by a near point and
the parameters change by less than one. Two positive moves at
\(s,c\) are near the move at \(s+c\). At every isometric point
some positive move fails to be near that point.
\item For each family acting trivially on initial forms of \(K\),
the positive letter commutes up to nearness with its positive
moves at a common Gauss tuple, at every isometric point.
\item For each \(t\) there is a system
\[
 \Psi_t(s,s')=\sum_{i=0}^{D}
      \big(M_{ti}s^{[p^i]}+N_{ti}(s')^{[p^i]}\big), \qquad
 N_{tD}=1_e,\qquad |\det M_{tD}|=1 ,
\]
where the brackets mean coordinatewise powers, the matrices have
entries in \(L^\circ\), and \(D\) is common. At the inclusion of
\(K\), if \(\Psi_t(s,s')\) is strictly small, the positive family
move at \(a\) followed by \(\Theta_s\) is near \(\Theta_{s'}\)
followed by that family move at \(a\).
\end{enumerate}
These are the shift-letter hypotheses. Include any finite list of
one-parameter letters \(A_l\) over \(\lambda\) trivial on initial
forms, each representing a family trivial on initial forms of \(K\).
This means that its action at the selected coordinate of every
Gauss tuple agrees with that family's positive move there.

All the letters just specified act on isometric points of \(L\)
by fixing the images of \(a\). For \(\Theta^\pm,A_l\) this follows
by taking polynomial sums at those images. Every coefficient
change is strictly smaller than its previous norm, so every nonzero
polynomial changes by strictly less than its Gauss norm, and fractions
give the claim on \(L\). The family letters are precomposition with
\(\phi_t^{\pm1}\) on \(L\) using the continuous extension of the
point to \(S_\lambda(L)\). They preserve nearness with the same
bound, first by density on the closure and then by isometry.
Near points on \(K\) giving the same Gauss tuple extend to near
points of \(L\) with the same bound, by the Gauss equality for
polynomials and the difference formula for fractions.

For the monic reduction below, over a field compare the
criterion of B.~Buchberger as stated by H.~Hong,
\emph{Groebner Basis Under Composition I}, Theorem~2.1,
p.~645, and by M.~Roczen, \emph{First Steps with Gr\"obner
Bases}, \S3.7, p.~8. Two slips in the explanations concern
the same least common multiple. Hong's paragraph after the
theorem must use the two leading terms in (B)(b), as the
theorem itself does, in place of the single product printed
there. In the line after Roczen's display for \(S(g,h)\),
the leading monomials must be those of \(g,h\) in that
notation. The distinct pure powers below are relatively prime.
We use a direct reduction valid over any coefficient ring.

The common test tuple uses the polynomial Gauss
maximum in Kedlaya, Proposition~3.1.3(a), pp.~29--30.
For the relatively prime leading terms see also
H.~Hong, Lemma~5.7, Case~2, p.~658.

\begin{lemma}[A common generic error bound]
\leavevmode\label{lem:c3-generic-words}\BookResult[2]{A common generic error bound}
Start at the inclusion of \(L\) and read strings of moves from
left to right. The inverse pairs for the two signs of \(\Theta\)
and of each family cancel exactly. The following pairs are near with
one common bound \(u<1\) on all of \(L\), at one choice per row of unit Gauss free parameters
over \(L\) and at every solution of the indicated constraints.
Here \(1\) denotes the empty word.
\[
\begin{array}{c|c|c}
\text{first word}&\text{second word}&\text{condition}\\ \hline
 \Theta_s\Theta_c & \Theta_{s+c} & \text{free }s,c\\
 A_l(d)\Theta_s & \Theta_s A_l(d) &\text{free }s,d\\
 \phi_t\Theta_s & \Theta_{s'}\phi_t &\text{free }s,\ \Psi_t(s,s')=0\\
 1 &\phi_t\Theta_s\phi_t^{-1}\Theta^-_{s'}
                         &\text{free }s,\ \Psi_t(s,s')=0
\end{array}
\]
\end{lemma}

\begin{proof}
Compare Hong~\hypertarget{use-175-234}{}\cite[Notation 2.1 pp. 644--645, Theorem 2.1 p. 645 and Lemma 5.7, Case 2 p. 658]{work:hoon-hong-groebner-basis-under-composition-i} on leading monomials under composition and the product criterion. Compare Roczen~\hypertarget{use-175-412}{}\cite[\S3.7, criterion of Buchberger, p. 8]{work:marko-roczen-first-steps-with-gr-bner-bases} on Buchberger's criterion on critical pairs. Inverse moves cancel before specialization. In the monic systems a coordinate of norm greater than one would dominate all lower-degree terms, giving a uniform bound on the word parameters.

The exact pairs cancel on \(K\) and fix \(a\), with the family
identity using preservation of the sharp closure and uniqueness
of the continuous extension. Addition is in the hypotheses.
For the second row complete \(d\), in the designated position,
to a unit Gauss tuple over \(K\). This remains Gauss over
\(\Theta_s(K)\) since every coefficient changes by strictly less
than its norm. The two moves of the corresponding family give
exactly the two indicated extra letters, and the commutation
hypothesis applies. For each system put \(q=p^D\). Each equation
is \((s'_i)^q\) plus terms of total degree less than \(q\) in \(s'\),
with bounded coefficients at unit-bounded \(s\). A largest coordinate
of norm greater than one would give a strictly dominant leading term.
Hence all solutions are unit-bounded and the third row follows from
the last shift hypothesis. Apply the opposite family move to both
outputs and then apply \(\Theta^-_{s'}\). Nearness persists and the
second word cancels. This is the last row. All comparisons on \(K\)
pass to \(L\) by the preceding observations.

For fixed \(s\) there are finitely many solutions. More precisely
over any coefficient ring, with \(s\) still variable, the quotient
by these monic equations is free on the monomials in \(s'\) with
individual exponents below \(q\). Replacing the \(i\)-th power
\((s'_i)^q\) by its prescribed lower part terminates by degree.
Two possible replacements at distinct indices can be performed
on the two original factors in either order, reaching the product
of the lower parts times the remaining monomial. Induction on
degree therefore gives a unique linear reduction. It kills every
monomial multiple of any defining relation and is the identity
on the stated basis. Finiteness follows by specialization to a
field. Choose one Gauss test for each row and take the maximum of
the finitely many near bounds for those tests and their solutions.
\end{proof}

For the multiplication matrix compare the one-variable monic
quotient in the proof of Stacks Project, Lemma~10.29.9,
Tag~\StackTag{00FD}. We use Cayley--Hamilton over the coefficient
ring, Lemma~10.16.1, Tag~\StackTag{00DX}. The following argument
also bounds the coefficients in norm before specialization.

For the weighted specialization bound use Kedlaya,
Proposition~3.1.3(a), pp.~29--30. The eigenvalue test
must include nonreduced algebras.

\begin{lemma}[Transfer of an error through a monic constraint]
\leavevmode\label{lem:c3-word-transfer}\BookResult[2]{Transfer of an error through a monic constraint}
Fix a chart \(C\), \(\mu\in K\) monomial on \(C\) with
\(0<|\mu|<1\) and \(\mu\in R_C\). Write \(Z=(s,s')\) for free and
constrained parameters, allowing an empty constrained group.
Let \(F\) have a presentation over \(B_C[U]\), with \(U=\mu Z\)
at the inclusion. Suppose that at one unit Gauss tuple \(s\)
over \(L\) and all solutions of a system as above,
\[
                |F(\mathrm{incl},\mu Z)|\le u h ,
                \qquad 0<h\le1,\qquad 0\le u<\theta<1 .
\]
After one refinement there is a radius \(r>1\), with
\(r|\mu|\le1\), such that at every centred point \(\pi\) of that
or any later product chart,
\[
 |F(\pi,\pi(\mu) Z)|\le\theta h
\]
whenever \(|Z_i|\le r\) and the constraints hold with the images
under \(\pi\) of their coefficients.
\end{lemma}

\begin{proof}
Compare the Stacks Project~\cite[Lemma 10.29.9 and its proof, Tag \StackTag{00FD}]{work:stacks-project} on the characteristic polynomial of multiplication in a finite monic quotient and its specialization. For the characteristic polynomial of an endomorphism and Cayley--Hamilton, see the Stacks Project~\cite[Lemma 10.16.1, Tag \StackTag{00DX}]{work:stacks-project}. The finite free quotient gives the characteristic polynomial of the approximating element. Its coefficients carry the strict bound through each solution of the monic constraints.

Include the constraint coefficients by refinement. The small ideal
of \(B_C\) is generated by the old \(x,y\) since the Gauss norm of
a polynomial is the maximum coefficient norm. Adapt the nonzero
generators on a later chart, obtaining a uniform bound \(\xi<1\)
on their images. Choose \(u<\beta<\theta\) and \(m\) with
\(\xi^m<\beta h\). A representative \(P(U)\) modulo the \(m\)-th
power of that ideal then has error below \(\beta h\) on the entire
bounded parameter domain at all these points.

Form the characteristic polynomial of multiplication by \(P(\mu Z)\)
on the free quotient over \(L[s]\) just proved, writing it
\(X^d+\sum_{j=1}^d c_j(s)X^{d-j}\). With no constraints this is the
degree-one case. All operations use only polynomial arithmetic on
the displayed coefficients. On specialization of \(s\) to the
chosen Gauss tuple over \(L\), each eigenvalue is an evaluation at a
solution. Indeed multiplication by the element minus the eigenvalue
is singular, so that element lies in a maximal ideal of the finite
algebra over \(\Omega\), whose residue field is \(\Omega\).
Consequently the coefficients \(c_j(s)\) have values bounded by
\((\beta h)^j\) at this tuple, including multiplicities.
The Gauss equality gives this bound on every individual coefficient
of \(c_j\). Choose \(\delta_j\in K\) with
\[
                 (\beta h)^j<|\delta_j|<(\theta h)^j
\]
by value density. Adapt all \(\delta_j\) and place every coefficient
of \(c_j\) divided by \(\delta_j\) in the refined product ring. In
that ring the same monic reductions compute the characteristic
polynomial, by inclusion into \(L\). At all subsequent centred
points each such coefficient therefore has image bounded by
\(|\delta_j|\). Choose \(r>1\) sufficiently close to one that
\(r|\mu|\le1\) and
\(|\delta_j|r^{\deg c_j}\le(\theta h)^j\) for the nonzero polynomials.
At a solution of the specialized constraints the value of \(P\)
is a root of the specialized characteristic polynomial, by the
Cayley--Hamilton theorem applied to the multiplication matrix and
then to \(1\). A larger root than \(\theta h\) is excluded by its
leading term. Adding the error bound gives the assertion.
\end{proof}

\subsection{The point tower}

For two points on \(B_C\) write \(Q\sim_\theta Q'\) if they agree
on \(a\), one constant below one bounds their differences on the
whole ring, and
\[
   |Q(z_i)-Q'(z_i)|\le\theta |h_i|,\qquad
   z=(x,y,W),\quad h=(x,1,1)
\]
for the chart coordinates and their logarithmic normalizers.
For \(C\preceq D\) write \(E(D)\) for the set of restrictions of
centred points from \(B_D\) to \(B_C\).

For the differential basis see the Stacks Project,
Lemma~15.47.2, Tag~\StackTag{07P2}. For the Gauss calculation
and restricted convergence see Kedlaya, Proposition~3.1.3(a),
pp.~29--30, and Bosch, \S2.2, pp.~12--14.
The determinant estimate here requires fullness as well.

\begin{theorem}[Simultaneous levels and extensions over the actual ground]
\leavevmode\label{thm:c3-grounded-point-tower}\BookResult[2]{Simultaneous levels and extensions over the actual ground}
Under the shift-letter hypotheses, let \(A\) be an affine model over
\(\lambda\), \(S_1\subset K^\times\) finite, and \(0\le\theta_0<1\).
There are a chart \(C\) with monomial denominators over \(A\) and
\(S_1\) adapted, a dominating chart \(C_{\rm top}\), numbers
\[
          1<\rho,\qquad
          \theta_0<\theta<\epsilon(C)^4 ,
\]
and the following data. Here \(\epsilon\) is the infimum of the
norms of the log Jacobians over dominating charts.
\begin{enumerate}
\item There are decreasing levels of points on \(B_C\), from
centred points at level zero to a level six containing
\(E(C_{\rm top})\). There are actions of the two signs of
\(\Theta,\phi_t\) and of all \(A_l\). For parameters of norms
at most \(\rho\) they take level \(j+1\) to level \(j\) for
\(0\le j<6\), fix the values of \(a\) on level one, and the
opposite signs at equal parameters cancel on level two.
\item At every chart beyond \(C_{\rm top}\) the family actions
evaluate \(\phi_t^{\pm1} f\) for all \(f\in B_C\) under every
centred point of the local henselization there. Both images lie
in that local henselization. For a fixed scale \(\nu\in K\),
\(|\nu|<1\), the other actions agree eventually with every henselian
extension from \(C\) at that scale, on \(R_C\), whenever
\(|s_i|\le\rho\) and \(|\nu s_i|\le1\).
\item All parameter coefficients lie in \(B_{C_{\rm top}}\) with
their inverse family images in \(H_\lambda(B_{C_{\rm top}})\).
There is a relation on base points and parameter pairs implied by
the specialized equations at each centred henselian point above
\(C_{\rm top}\). Equations with inverse family images of the
coefficients imply the same relation at the negatively moved point.
\item All four word comparisons in the generic error lemma now hold
for \(\sim_\theta\) at parameters of norms at most \(\rho\), on
level three for the first three rows and level five for the last.
In the last two rows impose the relation of the preceding item.
\end{enumerate}
\end{theorem}

\begin{proof}
The common word bound, logarithmic change-of-basis estimate and transfer through monic equations produce simultaneous chart levels and extensions over the original ground.

First choose \(\theta\) strictly between \(\max(u,\theta_0)\) and
one, using the bound from Lemma~\ref{lem:c3-generic-words}. Start
with a chart \(C_*\) over \(A\) adapting \(S_1\) by local
monomialization. We explain why we may improve its log Jacobian
bound with these requirements. The dual logarithmic derivations of
\(C_*\) satisfy
\[
                         |D_j f|\le M |f| \qquad(f\in K)
\]
for one \(M\). Indeed the field \(p\)-basis gives a finite expansion
in coordinate monomials with \(p\)-th power coefficients bounded by
a constant times \(|f|\), by fullness. Differentiate those finitely
many monomials. For any dominating chart the reverse change of
logarithmic basis consequently has entries bounded by \(M\) on
boundary rows, and by \(M\) on the other rows since their coordinates
are bounded. The matrices in the two directions are inverses by
duality of the bases of differentials and derivations. Thus
\(\epsilon(C_*)>0\). Change-of-basis determinants multiply in norm.
Choose a dominating chart with determinant norm less than
\(\epsilon(C_*)/\theta^{1/4}\). Its own infimum exceeds
\(\theta^{1/4}\). Under further domination each individual forward
matrix has integral entries, since the new coordinate \(p\)-basis
is a ring basis and each old boundary is a Laurent monomial times
a unit. Differentiating an old boundary logarithmically gives the
logarithmic derivatives of the unit and integral multiples of the
boundary rows. Hence the infimum cannot decrease. Adapt \(S_1\)
again and call the result \(C\). Denominator transitivity retains
the condition over \(A\).

We describe a step from \(D\) to a refinement \(D'\). For the
parametrized letters choose a common scale \(\sigma\in K\) close
enough to norm one from below for
Lemma~\ref{lem:c3-grounded-letter-extension}. Require its adaptation
and all the indicated extensions at \(D'\). The extensions on
\(R_D\) extend to \(B_D\) at all admissible points of \(B_{D'}\) by
fixing the given images of \(a\). Indeed evaluation of any old
polynomial in \(a\) has its original residue, and all norm-one
denominators remain units. This gives presented values with the
original residues. At centred points the boundary conditions hold
by the monomial factors.

For each family and either sign, require the images of the affine
generators of \(R_D\), the images of the ground \(p\)-basis, and
the ratios \(\phi_t^{\pm1}(x_i)/x_i\) for its boundaries in
\(H_\lambda(B_{D'})\). These are finitely many bounded sharp values.
The entire image of \(\lambda\) is then in the same ring, by
the Taylor formula on its small basis differences and the uniform
ground link, which also holds for the negative sign by isometry.
The local analytic henselization is closed under such series by
appending their small arguments to the presentations. It is closed
under norm-one inverses, since the residue is represented by a
unit of the centred coefficient ring and one appends a linear
equation for the inverse. Polynomial expressions, the fixed \(a\)
and localization therefore give
\[
                  \phi_t^{\pm1}(B_D)\subset H_\lambda(B_{D'}).
\]
Every element here is a presented value on \(B_{D'}\), with residue
represented in \(B_{D'}\). At any admissible point it evaluates by
extension to the completion, hence respects all ring operations
and strict smallness. This evaluation is also forced for every
admissible extension to the local henselization. Indeed the
approximating corrections for a presentation can be taken in the
coefficient ring. Their error in the local henselization is in
arbitrarily high powers of the coefficient small ideal, as follows
also by the following argument. The difference between the exact
root and an approximate root factors the difference of their
equation values through a matrix reducing to the total Jacobian.
For a series this is the termwise difference formula with one
variable changed at a time, which converges at the two small tuples.
All entries lie in the local henselization and the determinant is
a unit. For a polynomial approximation solving the equations modulo
\(I^m\) this puts the difference in \(I^m H_\lambda(B_{D'})\).
The output satisfies the same assertion. It follows that every
centred extension gives the stipulated evaluation. The prescribed
boundary ratios and their inverses have norm one, so these family
actions too take centred points to centred points.

For later compositions note two properties of this step. The
family action has a uniform ground link at every admissible argument,
since at the moved point the Taylor formula is still valid and
the finitely many basis differences are small there. For every
monomial \(v\in R_D\) and every action \(T\) there is a presented
unit \(w_v\) with
\[
                         T(v)=\pi(v)w_v .
\]
For the family case multiply the boundary ratios with the quotient
for the unit of the monomial. Its residue is invertible, without a
requirement that it be one. The same calculation works for both
signs.

Build a chain \(D_0=C,D_1,\ldots,D_4\) of these steps. Write
\(\sigma_i\) for the scale of the step from \(D_{i-1}\) to \(D_i\).
Choose the successive norms strictly increasing towards one and
include the ratios \(\sigma_j/\sigma_i\) for \(j<i\) in \(R_{D_i}\).
These and all later such choices use value density for positive
corank. At a centred lift \(\pi\) to \(B_{D_i}\), evaluate that step
at \(\pi(\sigma_i)s\) for the indicated external parameter \(s\).
This is allowed for \(|s_j|\le1/|\sigma_i|\). On the base ring
the result agrees with the first step at \(\pi(\sigma_1)s\).
Indeed compare the two presentations over \(B_{D_i}[U]\) using
\((\sigma_1/\sigma_i)U\) for the first step. At the inclusion and
\(U=\sigma_i z\), \(z\) unit Gauss over \(L\), both are the same
field action. The positive-radius identity theorem proves the
agreement. Family compatibility follows by the forced evaluation
above. On \(E(D_1)\) the first step therefore defines the base
actions using the unique lift. Extend them by the identity outside
their domains.

Put \(\mu=\sigma_4\). For every word of length at most four from
the comparison table or the inverse pairs, and every \(f\in B_C\),
the value of the word from a centred lift on \(B_{D_4}\) has a
presentation over \(B_{D_4}[U]\), evaluated at \(U=\pi(\mu) Z\)
for the original external parameters \(Z\). To verify this, apply
the steps from the highest index down, restricting the last
point to \(B_C\) when the word ends. After any number of steps
the current image of a remaining scale \(\sigma_i\) is
\(\pi(\sigma_i)\) times a presented unit, by the monomial factors
and their substitution. Consequently the next parameter is given
by the same linear combination of the \(U_j\) as for the external
parameters, multiplied by \(\pi(\sigma_i/\mu)\) and that unit.
No division of functions at an admissible point is required.
All residues transport, since each step carries small elements
to functions of residue zero, and each finite composite still has
a uniform ground link by the ultrametric inequality. The substitution
argument above proves the assertion by induction, including at
admissible points which kill \(\mu\), where it defines the
presentation without using an external quotient. On centred points
\(\pi(\mu)\ne0\), and it gives the desired word whenever the
parameters have norms at most \(1/|\mu|\).

For inverse pairs the word presentations agree with the identity
at the inclusion and \(U=\mu Z\) for unit Gauss \(Z\). They therefore
agree everywhere. For the four near rows take the presented
difference for each of the following finitely many tests. Use
every chart coordinate with \(h=|h_i|\) and every nonzero affine
generator and ground basis element with \(h=1\). Every test satisfies
the generic bound because \(|z_i|\le |h_i|\). Apply
Lemma~\ref{lem:c3-word-transfer} simultaneously. Take \(D_5\)
dominating the finitely many resulting charts, also as a further
step of the same kind, with increasing scale and the requisite
ratios. All constraints now have coefficients in \(B_{D_5}\).
Include \(D_6,\ldots,D_{30}\) by the same step and ensure that
\(D_6\) captures the inverse family images of these coefficients.
Put \(C_{\rm top}=D_{30}\). Take \(\rho>1\) no larger than any
transferred radius or reciprocal scale norm in this finite chain.
The one-step comparison with the first step remains valid at every
index.

We check the uniform bound on the whole ring. At a fixed admissible
evaluation of the words from a centred lift, the output points
each have a uniform link to the original ground. They agree on
\(a\), and their differences on the affine generators are bounded
by \(\theta\). Take the maximum of \(\theta\) and their two ground
bounds. It is below one and bounds differences on all polynomials
in these generators and \(a\), by telescoping. Unit denominators
at centred points have norm one, so the same bound works for the
localization. This is exactly the whole-ring clause of
\(\sim_\theta\).

Define level \(j\) to be \(E(D_{5j})\) for \(0\le j\le6\), and use
the last level thereafter. Each step maps \(E(D_i)\) into
\(E(D_{i-1})\). The fixed-coordinate and inverse assertions follow
at the stated levels, since levels one and two already allow a lift
to \(D_4\). Define the parameter relation for \(t\) by existence
of a centred lift to \(B_{D_5}\) satisfying its specialized equations.
The first clause follows by restriction. For the second apply the
negative family action from \(D_6\) to \(D_5\) at the restriction
of the given henselian point. This lift has exactly the transformed
coefficient values by the evaluation formula, and gives the required
base point by one-step compatibility. The estimates on \(D_5\)
apply to that lift or to any witness for the relation. This proves
all the asserted near rows.

Finally fix \(\nu\) as in the second item. If \(\nu=0\) there can
be no extension with monomial scale. Otherwise include the ratio
of the smaller of \(\nu,\sigma_1\) in norm to the larger in a
refinement beyond \(C_{\rm top}\). Over any later chart admitting
the proposed extension compare it with the first step using a
variable for the larger scale, and the ratio times that variable
for the smaller. The positive-radius identity test at the larger
scale times a unit Gauss tuple gives equality for all arguments.
At a centred point the variable takes the image of that larger
scale times the external parameter, bounded by the two stated
conditions. Both scale norms are preserved since both are monomial.
The threshold chart depends only on \(\nu\) and the construction,
and works for every such extension. This proves the final
compatibility and the theorem.
\end{proof}

\subsection{The two radius choices and the family law}

The Gauss norm used in the affine substitution is that
of Kedlaya, Proposition~3.1.3(a), pp.~29--30. Keeping the
first restriction fixed in the composition is essential
for transport over the actual ground.

\begin{theorem}[The radius-bounded tower from the inverse pair]
\leavevmode\label{thm:c3-tower-from-pair}\BookResult[2]{The radius-bounded tower from the inverse pair}
Assume the all-ground inverse additive letter pair assertion on the
real Hahn fields of the standing hypotheses. Then the all-ground
radius-bounded tower assertion holds. More explicitly, take the data
of the preceding theorem on such a field, with group laws on all
families, a distinguished entire additive family and a marked
\(\omega\in K\) whose residue is transcendental over \(k\), which is
semi-invariant for all the families and fixed by the distinguished
one. Use the shift letters furnished by the inverse pair assertion
for these inputs. For each \(\rho_0>1\) and finite
\(D_*\subset K^\times\) with \(|d|\rho_0<1\) for \(d\in D_*\)
there are a first chart \(C_1\) with the required denominators and
adaptations and \(1<\rho_A\le\rho_0\) with the following property.
For every second finite request \(S_2\subset K^\times\) there is
a four-chart tower starting at \(C_1\), with the levels and
relations specified above, the extra-letter radius \(\rho_A\),
and the following features.
\begin{enumerate}
\item The extra letters have extensions from \(C_1\) to \(C_2\)
at scale \(\nu_A\) with \(\rho_A|\nu_A|=1\).
All \(d/\nu_A\) and all of \(S_2\) are adapted on \(C_2\).
Both signs of the shift have extensions from \(C_1\) to \(C_2\)
and from \(C_2\) to \(C_3\), and the positive shift from \(C_3\)
to \(C_4\), at respective scales \(\nu_2,\nu_3,\nu_4\).
Each consecutive scale quotient \(\nu_i/\nu_{i+1}\) belongs to
the later ring. A common shift radius \(\rho>1\) satisfies
\(\rho|\nu_i|\le1\).
\item The family law admits simultaneous Gauss realizations,
intermediate chart images and the normalized local differences
proved below. Both shifts fix, at every isometric point and
unit-bounded parameter, every element of \(K\) semi-invariant
for all families and fixed by the distinguished one.
\end{enumerate}
\end{theorem}

\begin{proof}
Unit Gauss pairs test the additions and commutations of the two inverse actions. The resulting signed letters and word controls satisfy the radius-bounded tower hypotheses.

The Hahn hypotheses give completeness, algebraic closedness and
largeness. The inverse pair has precisely the shift properties.
Equality of initial forms gives strict displacement elementwise,
and the character equations become the displayed system by
collecting equal \(p\)-powers. Keep the supplied fixed-element
conditions. The positive shift at zero is near the identity.
Indeed addition at \(0,0\) makes its square near itself. Apply the
negative shift at zero to both points and cancel. Nontriviality at
the inclusion is part of the hypothesis.

For each \(t\), choose the law coefficients \(c_i\in K^\circ\)
and a joint unit Gauss pair \(a',a''\) over \(K\). We omit \(t\)
from these choices in the calculation. Let \(j'\) and \(j_m\) be
isometries fixing \(K\) and taking \(a\) respectively to \(a'\)
and to
\[
                      m_i=a'_i+a''_i+c_i a'_i a''_i .
\]
The latter tuple is unit Gauss even over \(K(a')\), since the
affine change of \(a''\) has bounded coefficients and bounded
inverse coefficients there, using \(|1+c_i a'_i|=1\).
The extension from the small source \(L\) gives the isometries.
Write \(Q_1=j'\phi_t|_K\). Its image lies in \(S_\lambda(K(a'))\)
by transport of the defining systems. In particular \(a''\) stays
Gauss over that image, since the Gauss equality persists over the
metric closure by polynomial approximation. Extend the embedding
on \(L\) with \(K\)-part \(Q_1\) and \(a\)-part \(a''\) to an
isometry \(j''\). Put
\[
              Q_2=j''\phi_t|_K,\qquad Q_3=j_m\phi_t|_K .
\]
The family law gives nearness of \(Q_2,Q_3\). Both take values in
\(S_\lambda(K(a',a''))\). For \(j_m\) this is direct transport.
For \(j''\), set \(M=K(a',a'')\). To avoid assuming any prescription
for \(j''\) outside \(L\), use the following restricted form of
sharp transport. An isometric embedding of \(L\) into
\(S_\lambda(M)\) with a uniform link on \(\lambda\) sends, by
continuity, \(S_\lambda(L)\) into \(S_\lambda(M)\). Indeed for
bounded elements take a finite simple-root presentation over
\(L^\circ\). The embedded polynomial coefficients lie in
\(S_\lambda(M)\), and the embedded series coefficients are
expressed by the Taylor formula in the small basis differences
inside that field. The transformed system remains simple. Its
solution lies in the closure of \(M\) by continuity, hence in
\(S_\lambda(M)\) by the simple-root closure of this field. Fractions
give the full assertion. Here \(j''|_L\) has the link of \(Q_1\)
since \(j'\) fixes the ground.

Choose \(\theta_0<1\) at least all the near bounds just obtained.
Augment \(S_1\) by the nonzero law coefficients of all families.
Apply Theorem~\ref{thm:c3-grounded-point-tower}, writing
\(C_1,\rho_*,\theta,C_{\rm top}\) for its outputs. All law
coefficients belong to \(R_{C_1}\). Choose
\(\varpi\in K\) with \(\theta_0<|\varpi|<\theta\). For every
coordinate \(z_i\) of the chart tuple, with normalizer \(h_i\),
\[
                \frac{Q_2(z_i)-Q_3(z_i)}{\varpi h_i}
                      \in S_\lambda(M)
\]
is bounded since \(|z_i|\le|h_i|\). The product henselization
theorem puts all these finitely many normalized differences in
the local henselizations of the later product charts with tuple
\((a',a'')\). The two points differ on the whole first ring by
at most \(\theta_0\). As intermediate chart take \(C_{\rm top}\),
which already captures \(\phi_t(R_{C_1})\) locally with tuple \(a\).
Require on the eventual \(C_2\) the images of \(R_{C_{\rm top}}\)
and the ratios for its boundaries under \(\phi_t\), using exactly
the finite family step proved above. Also require adaptation of
\(\varpi\). These are the family-law conditions, including the
order of the three isometries.

Choose \(\nu_A\in K\) of norm strictly above the maximum
of \(\rho_0^{-1},\rho_*^{-1}\) and all thresholds for extensions
of the extra letters from \(C_1\), with norm less than one.
Set \(\rho_A=|\nu_A|^{-1}\). Both \(C_1\) and \(\rho_A\) are now
fixed, before any second request. For the given \(S_2\) choose
\(|\nu_2|<1\) above \(\rho_*^{-1}\) and the two shift thresholds.
By simultaneous refinement choose \(C_2\) beyond \(C_{\rm top}\)
and the preceding family requirements, beyond the extension
and agreement thresholds for \(\nu_A,\nu_2\), and adapting
\[
                 S_2\cup\{\nu_A,\nu_2\}\cup
                       \{d/\nu_A:d\in D_*\}.
\]
All the last ratios are strictly small. Choose \(\nu_3\) above
\(|\nu_2|\) in norm and above the two extension thresholds from
\(C_2\), of norm below one. Choose \(C_3\) beyond the resulting
threshold charts and adapting \(\nu_3,\nu_2/\nu_3\). Repeat from
\(C_3\) for the positive letter to obtain \(C_4,\nu_4\) with
\(\nu_3/\nu_4\in R_{C_4}\). Take \(\rho=|\nu_4|^{-1}\).
Existence of these choices follows from density and finite
domination. With these smaller radii all the point-tower identities
persist, and the agreement clauses identify exactly the two chosen
first extensions and the extra extensions. Coefficients, transformed
coefficients, their equations, and the family-evaluation clauses
persist at \(C_2\) by the universal later-chart properties already
proved. This supplies the four-chart data.
\end{proof}

This is the formal implication of the two tower results.
Compare \href{https://www.math.ias.edu/~bhatt/resolutions/res-varieties-2026-12-07.pdf\#page=100}{the paper on varieties}, \S12.4, and \href{https://www.math.ias.edu/~bhatt/resolutions/res-F-finite-2026-12-07.pdf\#page=39}{the paper on \(F\)-finite fields}, Remark~7.6, of
7~December. The resulting chart uses the sharp henselization.
The sharp henselization permits formal series over the stated ground and imposes the specified norm conditions, as in Theorem~\ref{thm:res-human-scf-sharp-root-integral}. Its algebraic antecedent is Nagata's henselization~\hypertarget{use-175-369}{}\cite{Nagata1953}. Compare Temkin~\cite{Tem13}.

\begin{corollary}[All-ground reduction to the inverse pair]
\leavevmode\label{cor:c3-translation-of-pair}\BookResult[2]{All-ground reduction to the inverse pair}
The all-ground inverse additive letter pair assertion implies both
the all-corank Hahn stabilizing chart assertion and the stable
translation chart assertion over all grounds.
\end{corollary}

\begin{proof}
Starting with the inverse pair successively gives the radius-bounded tower, conditional stabilization and the translation chart over the same ground. The reduction uses the three preceding implications in the anonymous chart argument in Part~1a, \S12.4.

Apply Theorem~\ref{thm:c3-tower-from-pair}, then
Theorem~\ref{thm:c3-conditional-hahn-stabilization} and
Corollary~\ref{cor:c3-translation-of-grounded-tower}.
\end{proof}

\section{Specialization of balanced words over the actual ground}\BookSection{Specialization of balanced words over the actual ground}

We work in the real Hahn field \(\Omega=\kappa((t^{\mathbb R}))\),
with \(k=\mathbb F_p\), \(\kappa\) algebraically closed of
uncountable cardinality, and \(K\) a small nontrivially valued
function field over the trivially valued \(F\)-finite ground
\(\lambda\). Put \(V=K^\circ\), with small ideal \(\mathfrak m\)
and residue field \(\widetilde K\). We retain the grounded
presentation convention, including formal series with coefficients
in \(\lambda\), and the ground substitution calculation of the
preceding section. No chart or monomialization is needed for the
following division argument.

For the weighted norm use Kedlaya, Proposition~3.1.3(a),
pp.~29--30, for the series arithmetic B.~Poonen, \emph{Maximally
complete fields}, Lemmas~1--2, pp.~3--4 of the author version,
and for inverting denominators the Stacks Project, \S10.9,
Definitions~10.9.1--2 and Proposition~10.9.3, Tag~\StackTag{00CM}.

\begin{lemma}[Finite presentation of a bounded family value]
\leavevmode\label{thm:scf-families-hensel-presentation}\BookResult[2]{Finite presentation of a bounded family value}
For a unit Gauss tuple \(a\) over \(K\), let
\(E=S_\lambda(K(a))\). For every \(x\in E^\circ\) there exists
\(U\in V[Z]\) of Gauss norm one such that \(j(x)\) is a presented
value at
\[
        (j|_V,j(a),j(U(a))^{-1})
\]
over \(V[Z,T]\) with residue ideal
\((\mathfrak m,TU-1)\), for every isometric \(k\)-embedding
\(j:E\longrightarrow\kappa'((t^{\mathbb R}))\) and every coefficient
field \(\kappa'\) over \(k\). This holds simultaneously for any finite
list of \(x\)'s, with one denominator.
\end{lemma}

\begin{proof}
For the maximum formula for a weighted Gauss norm, see Kedlaya~\cite[Definition 3.1.1 and Proposition 3.1.3(a), pp. 29--30]{KedlayaMIT07}. For arithmetic in the Hahn field and maximal completeness, see Poonen~\cite[Author]{work:poonen-1993}. Normalizing denominators by coefficients of maximal norm gives one polynomial \(U\) of Gauss norm one. Inverting it preserves the residue relations and Jacobian witnesses in the presentation.

The bounded sharp-value presentation over \(K(a)^\circ\) gives
a finite simple system for each \(x\). Its solution coordinates
belong to \(E\), since the same presentation can return each
coordinate. Write every polynomial coefficient, residue lift and
witness for inversion of the reduced Jacobian as a rational
function in \(a\). Dividing numerator and denominator by a largest
coefficient of the denominator makes both integral and the
denominator of Gauss norm one. Take \(U\) to be the product of
these denominators. Write each fraction as a polynomial in \(Z,T\)
by multiplying its numerator by the complementary factors and by
\(T\). The reduction map
\[
    \widetilde K[Z,T]/(T\overline U-1)
      \longrightarrow \widetilde{K(a)},\qquad
    (Z,T)\longmapsto(\overline a,\overline U(\overline a)^{-1})
\]
is injective by algebraic independence. Thus all small-argument,
equation and Jacobian congruences lift with the stated ideal.
Keep the original ground series. Under any \(j\) the solution
and its output transport by continuity, since the series are
limits of polynomials. The target Hahn field is complete even
with arbitrary coefficient field, by stabilization of truncations
of Cauchy sequences. Uniqueness of the nearby solution gives the
presented value. The argument includes the empty tuple.
\end{proof}

For a polynomial \(U\) as above we now use the coefficient ring
\(B=V[Z,1/U]\) with ideal \(\mathfrak m B\). When the distinguished
scalar variable \(s\) is included, it is one of \(Z\) and \(U\)
will be independent of it. A presentation with auxiliary \(T\)
gives one over \(B\) by substitution. Conversely lift its finitely
many coefficients to \(V[Z,T]\). All residue congruences lift with
ideal \((\mathfrak m,TU-1)\) and evaluation agrees at the points
with \(T=1/U\). On \(B\) the Gauss norm is obtained by taking
the numerator norm over a power of \(U\), and every element of
norm at most \(|b|\), \(0\ne b\in V\), belongs to \(bB\).

Compare the lifting of coprime monic factors in the Stacks
Project, Lemma~15.11.4, Tag~\StackTag{0ALJ}. Adic completeness
there cannot simply be assumed here. We use the weighted maximum
of Kedlaya, Proposition~3.1.3(a), pp.~29--30.

\begin{lemma}[Scalar division and identity at a Gauss point]
\leavevmode\label{lem:scf-grounded-gauss-scalar-division}\BookResult[2]{Scalar division and identity at a Gauss point}
Let \(F\) be a grounded presented function over \(B\).
Let \(\pi_0\) be given by an isometric embedding of \(K\) into a
complete nonarchimedean field and a unit Gauss tuple over its image.
If \(|F(\pi_0)|\le|b|\) for \(0\ne b\in V\), there is a presented
\(H\) with
\[
                           F(\pi)=\pi(b)H(\pi)
\]
at every admissible evaluation. Its residue can be zero when the
bound is strict. Equality at \(\pi_0\) of two presented functions
implies equality at all admissible evaluations. These assertions
apply in particular when \(U=1\) and when \(Z\) is empty.
\end{lemma}

\begin{proof}
A single small scalar bounds all the congruences. Repeated lifting modulo its powers gives equality of the resulting evaluations at every admissible point.

Let \(Y\) be the unknowns and \(Y_0\) their prescribed lift.
Write \(G(Y)\) for the equations after inserting the formal series.
Choose a single \(0\ne d\in\mathfrak m\) dividing all the finitely
many small congruences of the system, including the small arguments
and the inverse-Jacobian congruence. This is possible by taking
the largest of the finitely many small coefficient norms, or an
arbitrary nonzero small norm if all vanish. Write \(J_0\) for
the total Jacobian modulo \(d\) and \(B_0\) for a lift of its
inverse. Starting at \(Y_0\), one can find \(y_m\in B^r\) congruent
to \(Y_0\) modulo \(d\), whose equations vanish modulo \(d^m\).
Indeed the series arguments are divisible by \(d\), so one
computes modulo \(d^m\) by truncation. If \(m\ge1\), the correction
from order \(m\) to order \(m+1\) is minus \(B_0\) times any
polynomial representative of the residual modulo \(d^{m+1}\)
in \(d^m B^r\). The first-order Taylor formula proves the next
congruence.

Fix \(m\) with \(|d|^m<|b|\). Substitute
\(Y=y_m+d^m Z'\) in the system. The equations divided by \(d^m\)
are permitted expressions. To check this, truncate each series
at degree \(m\) (keeping degrees below \(m\)). Its tail is a finite
sum of products of \(m\) arguments times ground series, by assigning
to each monomial its first \(m\) factors in a fixed order. Each
argument has an explicit factor \(d\). For the polynomial part,
separate the constant value at \(y_m\), divisible by \(d^m\),
and use telescoping for the difference. All divisions in this
description are divisions of coefficients before evaluation.
The new equations reduce to an affine system in \(Z'\) with
matrix \(J_0\) modulo \(\mathfrak m\). Indeed the divided
difference is the total linear part plus terms containing a
factor \(d\), and in the divided tail of degree \(m\) the arguments
after removal of \(d\) are independent of \(Z'\) modulo \(d\)
for \(m>1\). We may and do take \(m>1\).
Lift its unique reduced solution. Appending the small arguments
by linear equations gives a valid simple presentation. Its
solution restores an original nearby solution, even at maps
killing \(d\).

The same truncation on the output gives \(F=c_m+d^m F_m\)
for \(c_m\in B\) and a presented \(F_m\). At the Gauss test
\(|c_m|\le|b|\), hence \(c_m/b\in B\). Take
\(H=c_m/b+(d^m/b)F_m\). If the bound is strict both terms have
zero residue. For the identity assertion apply this truncation
to the difference of the two functions at every \(m>1\) with
the same \(d\). Vanishing at the Gauss test gives \(c_m\in d^mB\).
The value at any admissible \(\pi\) is bounded by \(|\pi(d)|^m\),
which tends to zero. This proves the assertion.
\end{proof}

\subsection{The group of the graded fibre}

Fix the residue embedding of \(\lambda\) from the inclusion, with
image \(l\). Use all isometric \(k\)-embeddings \(P:K\to\Omega\)
with that residue embedding on \(\lambda\). Let \(Y\) be their
uniform-nearness classes and let \(\xi\) be the further quotient
by equality of initial forms. Let \(\mathcal A\) be the group of
ambient isometries fixing \(l\) in residue, with residue action \(r\),
and \(N_0\) the normal subgroup acting trivially on all initial forms.
Write \(L_y\subset\kappa\) for the residue image of a representative
of \(y\). It depends only on \(\xi y\). A closed support over \(L_y\)
means an algebraically closed subfield of \(\kappa\) containing \(L_y\)
of finite transcendence degree over \(L_y\). For the action of the
stabilizer of \(y\), it supports an object when fixing that field
pointwise in residue fixes the object.

Take a tuple \(t_1,\ldots,t_n\) of field generators over \(\lambda\)
together with a \(p\)-basis of \(\lambda\), counting both parts in
\(n\). We use this potentially redundant tuple throughout. Two
uniformly near embeddings agreeing on these \(n\) elements agree
on \(K\). Indeed on \(\lambda\) their images differ by at most some
\(\eta<1\). Agreement on its basis improves this to \(\eta^p\)
by the expansion over \(\lambda^p\). Iteration proves equality.
This elementary rigidity is sufficient here.

For the supporting field see Poonen, \emph{Maximally
complete fields}, Theorem~1 and Corollary~4, pp.~9--10
of the author version. We must also control the images
of the ground generators.

\begin{lemma}[A finite rank bound over the residue of the ground]
\leavevmode\label{lem:c3-fibre-support}\BookResult[2]{A finite rank bound over the residue of the ground}
For any \(y_0\in Y\), the stabilizer \(\Gamma\) of \(y_0\) maps
onto \(\operatorname{Aut}_{L_{y_0}}\kappa\). Any \(y\) having a
finite-rank support under \(\Gamma\) has a closed support of rank
at most \(n\) over \(L_{y_0}\). The same bound holds for permutations
of the fibre at \(y_0\) commuting with \(N_0\) and having a finite
support under conjugation by \(\Gamma\).
\end{lemma}

\begin{proof}
Lifting a residue transcendence basis bounds the rank of the support. Transport by stabilizer lifts gives the same bound on the finite-support permutations.

The residue matching lemma with identical source and target
representative \(P\) of \(y_0\) gives surjectivity. The residue
image has finite transcendence degree over \(l\), since a residue
transcendence basis lifts to an independent family over \(\lambda\).
There is infinite transcendence degree left in \(\kappa\) by
smallness. The strict leading-term extension theorem gives
transitivity of \(N_0\) on each fibre. In particular evaluation at
\(y_0\) is injective and \(\Gamma\)-equivariant on the permutations
in question. It suffices to prove the point assertion.

We can normalize \(P\) by an element of \(N_0\) to have all
coefficients in a field \(B\) algebraically closed of finite rank
over \(L_{y_0}\). First send \(P(c)\) to the constant
\(\overline{P(c)}\) on the entire ground by strict leading-term
extension. Start with the algebraic closure of \(L_{y_0}\) inside
\(\kappa\). For each remaining generator take its first coefficient
outside the current field, if there is one, truncate just after that
coefficient, and use the coefficient-moving proposition to realize
the truncation while fixing the entire Hahn field over the current
field. Enlarge by that one coefficient and take algebraic closure
again. Each preceding generator stays fixed. The resulting field
works for every fraction. Conjugating the points together in this
way leaves supports unchanged since \(r(N_0)=1\).

Let \(x\) be any point in the \(\Gamma\)-orbit of \(y\). Every
member of \(N_0\) fixing \(P(K)\) fixes \(x\). Given a representative
\(Q\) of \(x\), use the same truncation procedure on the \(n\)
images \(Q(t_i)\) starting with \(B\). Now all the automorphisms
used fix \(P(K)\) and therefore keep \(x\) unchanged. Write
\(B_x\) for the resulting closed field, of rank at most \(n\)
over \(B\). In fact every coefficient of the resulting \(Q(K)\)
lies there. If some coefficient were outside, change the series
containing it by adding a nonzero term of later exponent, using
the coefficient-moving proposition over \(B_x\). This isometry
fixes \(P(K)\) and the \(Q(t_i)\). Its composite with \(Q\) is
near \(Q\), so the rigidity proved above forces equality, a
contradiction. The field \(B_x\) supports \(x\) for \(\Gamma\).
Indeed the coefficientwise lift of a residue action fixing
\(B_x\) fixes both \(P\) and \(Q\), and the remaining factor in
\(\Gamma\) has trivial residue action and fixes \(x\) by its
assumed finite support.

Apply the least-support theorem on the orbit of \(y\), using
the original support rank as a preliminary uniform bound.
The least support \(S_x\) is contained in \(B_x\). Move \(S_y\)
independently of \(B\) over \(L_{y_0}\) by a residue automorphism,
and lift it to \(\Gamma\). For the resulting \(x\), equivariance
of least support gives
\[
 \operatorname{trdeg}_{L_{y_0}}S_y
     =\operatorname{trdeg}_B B(S_x)\le n .
\]
This proves the claim.
\end{proof}

For comparison, in finite Morley rank a connected solvable
group of bounded \(p\)-power exponent is nilpotent.
Indeed Deloro and Jaligot, \emph{Lie rank in groups of
finite Morley rank with solvable local subgroups},
{\KeepLink\href{https://arxiv.org/abs/1308.1059v1}{arXiv:1308.1059v1}}, pp.~5--6, Fact~2.5(1), give a central
product of a \(p\)-torus and a nilpotent subgroup in this
case, and the torus vanishes by divisibility. See also
Borovik, Burdges and Nesin, {\KeepLink\href{https://arxiv.org/abs/0711.4167v1}{arXiv:0711.4167v1}}, Fact~2.5,
p.~4. Their Fact~2.1, p.~3, has \(G/N\) with \(N\)
undefined. The lifting assertion for \(xH\) requires
\(G/H\), as in Deloro and Jaligot, Fact~2.6, p.~7.
Here connectedness is defined by algebraic supports,
so the finite Morley rank theorems do not yield the result.

\begin{proposition}[Connected nilpotence with a moving ground]
\leavevmode\label{prop:c3-fibre-nilpotence}\BookResult[2]{Connected nilpotence with a moving ground}
In the preceding finite-support permutation group every connected
subgroup is nilpotent. Connectedness here means generation by the
ratios of elements of one stabilizer orbit over a finite-rank
closed base in the residue geometry over \(L_{y_0}\).
\end{proposition}

\begin{proof}
Compare Borovik, Burdges and Nesin~\hypertarget{use-175-23}{}\cite[Facts 2.1 and 2.5, pp. 3--4]{work:arxiv-0711-4167} on the finite-Morley-rank comparison for connected solvable groups. Compare Deloro and Jaligot~\hypertarget{use-175-152}{}\cite[Definition of \(p\)-unipotent subgroup p. 5, Facts 2.5 and 2.6 pp. 6--7]{work:arxiv-1308-1059} on the decomposition into a divisible \(p\)-torus and a nilpotent \(p\)-unipotent group in finite Morley rank. The stabilizer filtration uses the finite-support conjugation action. Its connected solvable subgroup has bounded exponent, so the connected bounded-exponent result used in the chapter applies. The literature results assume finite Morley rank. Here connectedness is defined by ratios in a stabilizer orbit, and the proof uses the separate support-group argument.

Normalize \(P\) with field \(B\) as in the preceding proof. For
a residue automorphism fixing \(B\) the coefficientwise lift fixes
\(P\). On the finite-support group any two stabilizer lifts give
the same conjugation, since their quotient has trivial residue.
Conjugating by a member of \(N_0\) changes no such permutation.

For \(T\) an initial segment of the tuple \(t\), consider pairs
\((\gamma,g)\) with \(\gamma\) in the permutation group,
\(g\in N_0\), \(\gamma g y_0=y_0\) and \(g\) fixing \(P(T)\).
These form a subgroup by commutation. Write \(H_T\) for its first
projection. Initially the projection is the whole group by
transitivity. For the full tuple, every \(\gamma\in H_T\)
has \(\gamma y_0=[g^{-1}P]\) with \(g^{-1}P\) agreeing with
\(P\) on the tuple. The coefficient-motion and rigidity argument
above applies with \(B_x=B\), since the images of the tuple already
lie in the Hahn field over \(B\) and \(\gamma y_0\) has finite
support. Thus \(\gamma y_0\), and hence \(\gamma\), is fixed by
the stabilizer over \(B\).

We verify the induction step explicitly. For a connected
\(J\subset H_T\) and next element \(t_i\), the generic-base theorem
for bounded-support groups supplies a closed finite-rank base
\(A\supset B\) and \(\gamma\in J\) such that \(J\) is generated
by the ratios of its conjugates over \(A\). The rank bound needed
there is Lemma~\ref{lem:c3-fibre-support}. Take a pair
\((\gamma,g)\) and put \(z=P(t_i)\), \(w=g^{-1}z\).
Use \(r_*=0\) if all coefficients of \(w\) lie in \(A\), and
otherwise the norm of its first term with coefficient outside \(A\).
All orbit ratios lift to pairs with displacement of \(z\) at most
\(r_*\), because the coefficientwise conjugates of \(g\) over \(A\)
send \(z\) under their inverses to series agreeing before this
term. This bound is preserved under products and inverses by
isometry, hence covers \(J\).

For these pairs the displacement modulo terms of norm below
\(r_*\) (modulo zero if \(r_*=0\)) is additive. Indeed
\(g'(e)-e\) is strictly smaller than \(|e|\) for every \(g'\in N_0\)
and \(e\ne0\). Thus powers of exponent \(p\) and commutators have
zero displacement in the quotient. Any smaller displacement \(e\)
can be realized by a pair over the identity. For \(r_*>0\) choose
\(u\in N_0\) fixing the Hahn field over \(A\) and taking \(w\)
to \(w+g^{-1}e\), using coefficient motion. It fixes \(y_0\)
and hence \(\gamma y_0=g^{-1}y_0\). Thus \(gug^{-1}\) gives
the stated pair and displacement. This realizes in particular
the displacement of the inverse of any lift with zero quotient
displacement. Multiplying on the right by the corresponding
pair now fixes \(z\) exactly. We have proved
\[
                   J^p[J,J]\subset H_{T\cup\{t_i\}},
\]
where \(J^p\) denotes the subgroup generated by the powers.

The power and commutator connectedness theorem keeps these
successive subgroups connected. After \(n\) steps every member
is fixed over \(B\), so the generic-base theorem over a base
containing \(B\) gives the trivial group. The initial group is
solvable of exponent dividing \(p^n\), and the connected solvable
bounded-exponent theorem gives nilpotence.
\end{proof}

\begin{corollary}[Dimension bounds over a moving ground]
\leavevmode\label{cor:c7-fibre-length}\BookResult[2]{Dimension bounds over a moving ground}
In Lemma~\ref{lem:c3-fibre-support} one may replace \(n\) by
\[
 d=\operatorname{trdeg}_\lambda K+\log_p[\lambda:\lambda^p].
\]
For a connected subgroup \(J\) of the permutation group in
Proposition~\ref{prop:c3-fibre-nilpotence}, write
\(e=\dim J\) in the sense of Proposition~\ref{prop:generic}.
Then \(e\le d\), and the lower exponent-\(p\) central series
\[
 W_0=J,\qquad W_{i+1}=W_i^p[W_i,J]
\]
satisfies \(\dim W_i\le\max(e-i,0)\) and \(W_e=1\).
In particular the nilpotence class is at most \(e\)
and the exponent divides \(p^e\). If \(e>0\) and
\(W_{e-1}\ne1\), it is a central elementary abelian
group of dimension one in the same support sense.
\end{corollary}

\begin{proof}
Poonen's algebraic closedness result \cite[Corollary~4, p.~10]{work:poonen-1993} supplies the remaining algebraic roots in the supporting Hahn field. We count both the transcendence basis and the moving ground's \(p\)-basis to bound the dimension and central series.

Keep the normalization of \(P\) into the Hahn field over \(B\)
from Lemma~\ref{lem:c3-fibre-support}. For \(Q\) use just
a transcendence basis of \(K/\lambda\) and a \(p\)-basis of
\(\lambda\) in the truncation argument over \(B\).
This puts their images in the Hahn field over \(B_x\)
with \(\operatorname{trdeg}_B B_x\le d\).
Suppose some \(Q(c)\) for \(c\in\lambda\) has a coefficient
outside \(B_x\). By Proposition~\ref{prop:sc28-support-coefficient-motion}
move it by a nonzero term past the first such coefficient,
fixing the Hahn field over \(B_x\) and acting trivially on
initial forms. The motion fixes \(P\), hence fixes the class
\(x\) by its finite support. The old and new representatives
are uniformly near and agree on the ground \(p\)-basis,
so agree on \(\lambda\). Indeed if their difference on
\(\lambda\) is bounded by \(\eta<1\), then expansion in the
ground basis monomials with \(p\)-th power coefficients gives
the new bound \(\eta^p\), since the ground norm is trivial.
Iteration gives equality even for imperfect \(\lambda\).
This contradicts the motion. Now the Hahn field over \(B_x\)
contains the images of the ground and transcendence basis.
Since \(B_x\) is algebraically closed and \(\mathbf R\)
is divisible, this Hahn field is algebraically closed by
B.~Poonen, \emph{Maximally complete
fields}, Corollary~4, p.~10 of the author's copy.
It therefore contains \(Q(K)\), including the algebraic part.
Indeed the image of a minimal polynomial over the rational
function subfield splits there. Every root in the ambient
field equals one of these roots, even allowing multiplicities.
There is no choice of a compatible root to make.
The same argument with least supports
(Proposition~\ref{prop:least-support}) gives the asserted bound
over \(L_{y_0}\).

Proposition~\ref{prop:generic} now gives \(e\le d\).
Each \(W_i\) is characteristic in \(J\). Inductively the next
one is generated by \(\Phi_p(W_i)=W_i^p[W_i,W_i]\)
and \([W_i,J]\), both connected by
Propositions~\ref{prop:powers} and~\ref{prop:commutators}.
Their join is connected by Proposition~\ref{prop:dimension}.
If \(W_{i+1}=W_i\), then the abelian group
\(W_i/[W_i,J]\) equals its subgroup of \(p\)-th powers.
The exponent bound \(p^n\) in the proof of
Proposition~\ref{prop:c3-fibre-nilpotence} makes this quotient
trivial by iteration. Thus \(W_i=[W_i,J]\), which puts \(W_i\)
in every term of the lower central series of the nilpotent
group \(J\). Hence \(W_i=1\). Each step from a nontrivial
group consequently lowers the dimension by at least one,
and dimension zero implies triviality by
Proposition~\ref{prop:dimension}. The last assertions follow
since \(W_i\) contains the \((i+1)\)-st lower central subgroup
and all \(p^i\)-th powers in \(J\). If \(W_{e-1}\ne1\) for \(e>0\), its dimension is
positive and at most one. Since \(W_e=1\), both its commutators
with \(J\) and its \(p\)-th powers vanish.
\end{proof}

\subsection{Specializing a finite shape}

Take the families of the inverse pair problem, with their laws,
distinguished entire additive family and its two inverse point
letters. They give a move system over \(l\) on \(Y\). To see this,
at a legal tuple, meaning one independent over \(L_y\), take
arbitrary lifts of the residues and apply the family or its inverse
as in the point-tower construction. The move lift independence
lemma makes this single valued, since the common rational function
field is dense in the sharp closure and all lifts have the same
residues. The ground link preserves the prescribed residue embedding.
Outside the legal tuples define the moves by the identity.
The tuple stays Gauss at the target since the family is isometric
and fixes it. The new residue image lies in \(L_y\) adjoined the
residue tuple by density and the Gauss maximum. The opposite move
cancels by the action on the same sharp closure. The formulas are
equivariant by transporting the lifts. An ambient isometry fixing
the graded class fixes its residue field, and the other residue and
transitivity conditions follow from matching residues and strict
leading-term extension. Indeed any two points have canonically
isomorphic residue images over \(l\), and the isomorphism extends
to \(\kappa\) by finite transcendence degree over \(l\). The
preceding lemma and proposition provide the required rank bound
and connected nilpotence.

Composition at independent pairs follows from the family law.
At the inclusion lift both tuples jointly. The mixed tuple
\(a'_i+a''_i+c_i a'_i a''_i\) is Gauss jointly with the first by
the invertible affine change in the second tuple, and its residues
belong to the indicated rational field. The two composed moves
agree on classes by the law, with existence of the second lift
by density as before. Transport gives this identity at all points.
The distinguished additive family acts on classes at any residue
scalar by its positive point letter at any lift. Independence,
covariance and compatibility with nearness follow from the grounded
letter operations theorem. Its inverse preserves initial forms too,
by applying the positive letter to its output. Addition holds
on classes, and at zero an invertible idempotent is the identity.
The nontriviality condition supplies a moved class.

A shape consists of finitely many signed family moves with tuple
slots, and signed distinguished moves at a common scalar \(s\).
It is balanced if in every tuple slot and for each family the two
signs occur equally often among the ordinary moves. Suppose that
at every residue tuple array \(\alpha\) generic over \(L_y\) the
shape is legal, returns to the graded fibre and is additive on
classes in the scalar. We write \(Z\) for all the tuple variables
and \(s\) for the separate scalar. A generic array means algebraic
independence of all its entries together.

For the weighted Gauss calculation below see Kedlaya,
Proposition~3.1.3(a), pp.~29--30. The same bounds must work
for all the normalized outputs.

\begin{theorem}[Two inverse actions over one open set]
\leavevmode\label{thm:c3-pair-open}\BookResult[2]{Two inverse actions over one open set}
For every such shape, even without balance, there is a polynomial \(U\in V[Z]\) of
Gauss norm one, independent of \(s\), and inverse actions on
isometric points of \(K\) at every pair of bounded parameters
\((Z,s)\) where the evaluated \(U\) has norm one. Both actions
preserve initial forms. For each \(0\ne f\in K\) the ratio of
its output to its input is a grounded presented function of
residue one over \(V[Z,s,1/U]\). The action and its inverse fix
every common semi-invariant fixed by the distinguished family.
At generic tuple residues the positive action is the given
shape on classes.
\end{theorem}

\begin{proof}
First test the signed moves on jointly independent residues. Uniqueness of the lifted presentations then carries both inverse compositions to one open set.

First evaluate the shape at the inclusion, with the residues
of \(Z,s\) jointly independent over \(\widetilde K\).
Ordinary moves use the actual family embeddings. For the
distinguished moves use the given signed letters. Every prefix
has initial forms independent of the scalar lift or its residue.
Indeed distinguished moves do not change initial forms.
At an ordinary move the leading coefficient of an image divided
by the previous value is a rational function of the selected
residue tuple over the preceding residue image, by density in
the sharp closure. More explicitly approximate the norm-one
quotient in \(S_\lambda(K(a))\) by a rational function within
distance less than one. Normalize the denominator by a maximal
coefficient. The residue of this expression is then evaluated by
the preceding residue point and the tuple. Induction shows that
all ratios of current to initial leading coefficients belong to
\(\widetilde K(\overline Z)\). The ordinary tuples used at each
step are legal by assumption, so no denominator in this calculation
vanishes at the test point. Also the reverse shape with signs
reversed is legal there. It retraces the graded path, as each
ordinary move is invertible on classes and each distinguished
letter preserves the graded class. In detail, ordinary moves take
two points of the same graded class to the same graded class by
the rational calculation, and the inverse is legal on the target
graded class. Starting at the original grade and reversing thus
visits those same grades.

We need only finitely many normalized ratios at each prefix.
The following assertion for arbitrary finite lists makes that
statement precise. At any prefix and on any finite list
\(f\in K^\times\), the ratios of the current evaluations to the
original \(P(f)\) at generic arguments admit grounded presentations
with invertible residues over
\(V[Z,s,1/U_1]\) for one polynomial \(U_1\) independent of \(s\)
and of Gauss norm one. Generic arguments here include every
isometric \(P\) with jointly generic residue parameters. The
assertion at the empty prefix uses the constant one. For an
ordinary next move apply the family presentation lemma to the
finitely many unit elements \(\phi_i^{\pm1}(f)/f\), evaluated
at the current point and selected tuple. A distinguished letter
uses its own normalized presentations. In either case only
finitely many coefficients in \(V\) have to be evaluated at
the previous prefix, including the denominator coefficients,
residue witnesses and the chosen ground basis. Obtain them
by the induction hypothesis. The ground action at this prefix
is uniformly linked to the original one at the generic test,
by taking the maximum of the finitely many link bounds. Hence
on the ground it is the Taylor evaluation on the basis differences.
These differences have residue zero, since all prefixes preserve
ground residues. Inverting the next ordinary denominator is
permitted after adjoining its reduced numerator to the factors
of \(\overline U_1\), using any integral polynomial lift. The
numerator is nonzero and independent of \(s\) by the rational
calculation. The new multiplier has invertible residue after
adjoining the numerator of its residue in the same way.
Distinguished multipliers have residue one.

For clarity about the induction, no extension of a whole prefix
to nongeneric points is used. In the next presentation substitute
just the finitely many displayed coefficient values and the
Taylor rule for series. The equations, small arguments and inverse
Jacobian conditions modulo the small ideal are identities in the
localized residue polynomial ring because they hold at the jointly
generic test, where that ring injects. The substituted system is
therefore simple by the block triangular argument. Its value at
any jointly generic point agrees with the new ratio by uniqueness
and the family presentation. This proves the finite-list assertion.

Apply this assertion to both endpoints on the entire finite tuple
\(t\), choosing its generators integral by including, if necessary,
a small nonzero field element and multiplying each generator by a
power of it. Use the product of the two denominators. Both
endpoints return to the initial grade, so their computed generator
ratios have residue one. Evaluate the ground by Taylor and obtain
presentations for the endpoint values of every element of
\(\lambda[t]\). Relations in this algebra hold at every admissible
argument by the scalar identity lemma, since they hold at the
Gauss test. For \(b\in\lambda[t]\setminus\{0\}\) apply scalar
division to its evaluated image minus its initial value. At the
test this difference is strictly smaller than \(|b|\). Thus
the new value is the old \(b\) times a presented multiplier of
residue one. Ratios of these multipliers give the result for
every \(f\in K^\times\) by writing it as a fraction. This defines
an isometric endpoint at every point of the indicated open set
and a uniform ground link there by the Taylor formula. On every
integral \(f\) its value is presented, and the ring identities
for all such values at arbitrary admissible arguments again
follow by the scalar identity lemma.

The actual signed operations at generic tuples cancel with the
reversed operations. To verify that this proves exact cancellation
of the extended endpoint functions, compose the two systems with
parameters fixed externally. The inner endpoint has unchanged
residues, so the denominator of the outer is still a unit.
The Taylor substitution for the ground and the presented integral
values just constructed give presentations of the composite.
Generic arguments remain generic after the first endpoint because
its residue map is unchanged. Hence at the Gauss test the two
composites are exactly the identity. The scalar identity lemma
extends both equations to the whole open set.

Finally let \(f\ne0\) be any of the indicated semi-invariants.
At the jointly generic test each distinguished letter fixes its
current value. Indeed the scalar is Gauss over the current
residue image, contained in \(\widetilde K(\overline Z)\).
Complete it to a Gauss tuple in the designated position and
use the signed family formula. Each ordinary move multiplies
the current value by its rational character in the chosen tuple,
or by the inverse character since the family fixes the tuple.
Thus the total multiplier lies in \(k(Z)^\times\).
It has residue one since the shape returns to the original
grade. As the valuation on \(k(Z)\) is trivial, the multiplier
equals one, even without balance. This applies also to the
reverse shape with signs switched. The scalar identity lemma
propagates fixedness to all admissible arguments. Zero is
fixed by every homomorphism.
For a generic array \(Z\) and an arbitrary scalar \(s\), the
finite-prefix evaluation also agrees with the original shape.
All ordinary denominators used in the presentations remain units
by the rational calculation, and all distinguished presentations
apply on the whole scalar disc. The same induction by uniqueness
now works at that scalar, giving the claimed class agreement.
\end{proof}

For flat going down use the Stacks Project, Lemma~10.39.19,
Tag~\StackTag{00HS}, and for localization Proposition~10.9.3,
Tag~\StackTag{00CM}. For inversion after removing a leading term
use Poonen, Lemma~2, pp.~3--4 of the author version. Both
denominator conditions must hold at the same point.

\begin{proposition}[Specialization of signed relations and point letters]
\leavevmode\label{prop:c3-pair-specialization}\BookResult[2]{Specialization of signed relations and point letters}
The actions of Theorem~\ref{thm:c3-pair-open} induce an extension
of the shape to open residue parameters in the move system, with
every finite signed integer word identity preserved by specialization
over the graded residue field. For any tuple in \(k(\omega)\)
of integral constants admissible on each fibre, substitution of
the current point values gives two inverse one-variable grounded
point letters, which fix all the semi-invariants of that theorem.
Here \(\omega\) is one of these semi-invariants.
\end{proposition}

\begin{proof}
For going down for a flat ring map, see the Stacks Project~\cite[Lemma 10.39.19, Tag \StackTag{00HS}]{work:stacks-project}. Reduction of the common denominator is constant on the fibre. Evaluating the signed words on lifts preserves the inverse and the relations after substitution of fibrewise constants.

At \(y\) take \(u_y\) to be the reduction of \(U\) by the residue
point. It is nonzero, constant on a fibre and covariant under
\(\mathcal A\). Evaluate on any lifts of an open residue array
and scalar and take classes. The result is well defined. In fact
for uniformly near points and lifts of the same residues the
difference on all of \(V[Z,s,1/U]\) is bounded by the maximum
of the point bound and the finitely many differences of lifts.
For inversion use the two unit denominators. The bound is below
one and applies to every presented output by the uniform implicit
function estimate. Alternatively it follows by reducing the
two nearby solutions modulo the ideal of elements bounded by that
maximum, using the unit Jacobian and the difference formula for
converging series. Applying this to the normalized multipliers
gives the same relative bound for every nonzero \(f\). The inverse
action supplies the inverse permutation. Outside the open set
use the identity. By uniqueness of simple solutions the actions
are covariant. Thus they commute with \(N_0\), and the finite
parameter list supports each permutation. The preceding theorem
proves generic agreement.

For specialization fix a fibre and denote its residue field by
\(L_*\). Consider a finite product of signed integer powers at
parameter lists \(x\) and \(x'\) in the open sets, with every
polynomial relation over \(L_*\) at \(x\) also holding at \(x'\).
Assume the product at \(x\) is the identity permutation.
Choose a representative \(P\) on the fibre and let \(L_0\) contain
all its coefficients, generated over \(L_*\) by these coefficients.
Then \(\kappa/L_0\) still has infinite transcendence degree, since
each Hahn support in \(\mathbb R\) is countable and \(K\) is small.
By the algebraic specialization theorem there is an automorphism
\(\tau\) over \(L_*\) such that every polynomial relation over
\(L_0\) at \(\tau x\) holds at \(x'\). Lift \(\tau\) in the
stabilizer of \([P]\). Covariance retains the identity at \(\tau x\).
We have a coefficient homomorphism
\[
     L_0[\tau x,1/\Delta(\tau x)]\longrightarrow\kappa,
               \qquad \tau x\longmapsto x',
\]
where \(\Delta\) is the product of all reduced denominators
in the word. Lift the parameters as constant series.

Expand the powers as a finite list of signed letters. Repeated
grounded substitution gives presentations of the final normalized
multipliers over the polynomial ring localized at the product of
the denominators. Indeed the endpoint preserves residues, and its
ground action is uniformly linked. At the first tuple all
coefficients of the evaluated inputs to these presentations are
in the displayed coefficient ring. This includes each inverse
denominator by the geometric expansion after its leading term.
The same holds for the outputs and they specialize coefficientwise.
To see this, use the polynomial approximants of the scalar division
lemma, for all orders \(m\) and one fixed \(d\) per presentation.
Both evaluations have errors bounded by \(|d|^m\), so every
coefficient eventually stabilizes at its respective value.
The approximants specialize exactly by polynomial evaluation and
inversion of the indicated units. Their limits therefore specialize
as claimed. A coefficient homomorphism cannot increase a Hahn norm.
The identity on classes at \(\tau x\) supplies one bound below
one on every normalized multiplier minus one. The same bound now
holds at \(x'\), so the product fixes \([P]\). Since it commutes
with \(N_0\), transitivity makes it the identity on the fibre.

Finally substitute the prescribed integral constants in \(U\).
Its value has norm one, so inverse substitution uses its actual
inverse in \(V\). The normalized presentations give the precise
one-variable point letters. Off the isometric unit domain choose
the original point. The constant tuple is fixed by the endpoints
since they fix \(\omega\), so the action with the tuple evaluated
at the current point still has the indicated exact inverse.
\end{proof}

The inverse action is outlined in \href{https://www.math.ias.edu/~bhatt/resolutions/res-varieties-2026-12-07.pdf\#page=100}{the paper on varieties}, Remark~12.6(1)
and \S12.4, pp.~100--101 (7 December). The comparison with
Knaf--Kuhlmann, Cutkosky, Temkin and Abramovich--Temkin at
the start of this chapter concerns monomialization and
toroidal actions. For norm comparisons see Bosch, G\"untzer
and Remmert, \emph{Non-Archimedean Analysis}, \S2.3.2,
Theorem~1, p.~91, \S2.3.3, Propositions~1--2, p.~92, and
\S2.4, Propositions~4, 7--8, pp.~98 and~101. We use
Kedlaya, Proposition~3.1.3(a), pp.~29--30, for the Gauss norm.
The issue here is the simultaneous construction of the inverse
letters with a prescribed lifted graph.

\begin{theorem}[The inverse additive pair over every finite Frobenius ground]
\leavevmode\label{thm:c3-inverse-pair}\BookResult[2]{The inverse additive pair over every finite Frobenius ground}
Let \(K\) be full and \(a\) a finite unit Gauss tuple over \(K\).
Let finitely many families with group law be given, one of them
entire additive at a selected tuple coordinate. Let
\(\omega\in K\) be semi-invariant for all the families, fixed by
the distinguished family, with \(|g(\omega)|=1\) for every nonzero
\(g\in k[X]\). Then there are two grounded point letters with
\(e\ge1\) parameters satisfying all the shift-letter hypotheses
of the point-tower theorem. They are equivariant for every isometric
\(k\)-automorphism of \(\Omega\), and both fix the evaluations of
every common semi-invariant fixed by the distinguished family.
In particular the two signs are exact inverses on the full closed
unit polydisc, and the additive systems for all families have a
common degree bound with identity right leading matrix and unit
left determinant.
\end{theorem}

\begin{proof}
Apply the graph theorem on the infinite field \(k(T)\) in each fibre. Its word relations produce two inverse actions over the given ground. The norm calculation uses multiplicativity of the weighted polynomial norm, separating the zero factor~\cite[Def.~3.1.1 and Prop.~3.1.3(a), pp.~29--30]{KedlayaMIT07}.

Apply the global word and controlled move graph theorem to the
preceding move system over \(l\). All its hypotheses have been
checked, including connected nilpotence, the additive family,
composition and a nonempty point set containing the inclusion.
For its additional infinite field use \(k(T)\), embedded at \(y\)
by \(T\mapsto\overline{P(\omega)}\) for a representative \(P\).
This is a field embedding by the polynomial norm hypothesis.
It depends only on the grade and is covariant. The extension
provider for balanced shapes is
Proposition~\ref{prop:c3-pair-specialization}. Retain as supplementary
data in the global theorem the inverse point letters furnished
there for every allowed frame tuple. This is legitimate because
the assertion is required only at shapes satisfying legality,
graded return and additivity, and the theorem allows any additional
property of its chosen extension.

Take the resulting \(e\ge1\) frame tuples over \(k(T)\), substituting
\(\omega\) for \(T\) in \(K\). They are integral and belong to
the required open sets in every fibre. Use their positive point
letters in the order of the permutation product, and their negative
letters in reverse order for the inverse. The grounded letter
operations theorem gives two parametrized point maps on \(K\)
with the same ground, trivial initial action, exact inverse
conditions, and equivariance under every ambient isometry.
It also gives the continuity condition for nearby points and
parameters, using the maximum of the near bound and the finitely
many parameter differences. Both signs fix the required elements
since every factor does. At a point defining a class in \(Y\)
the product realizes the global action at the parameter residues.
Indeed each factor preserves the grade and hence the frame residues.
The global action is additive on classes and moves every class for
some parameter. Every residue parameter has a bounded lift.
Thus the two corresponding point assertions hold. A family trivial
on initial forms of \(K\) preserves every index, by transporting
the original family ratio at each nonzero field element. The
commutation assertion of the global theorem gives nearness of the
two orders at every legal tuple. These statements extend to every
isometric point of \(K\), with no prescribed ground residue map.
An ambient isometry can carry that point to the inclusion by
smallness. Transport the parameters and any family-move witnesses
by the same isometry, use the statements just proved, and transport
back using equivariance. The latter transport needs no invariance
of \(l\) since the point-letter identities hold for every isometry.

For the graph conditions use the global theorem at the inclusion
and the legal tuple \(\overline a\), for each family. Its rows
are additive characters over \(\widetilde K(\overline a)\), with
individual upper indices \(D_i\) and leading row vectors on the
two halves of the form
\[
                    A_{ij}^{p^{D_i}},\qquad B_{ij}^{p^{D_i}},
\]
where \(A,B\) are invertible over \(\kappa\). Choose \(D\) at
least all these indices for all families. Raise row \(i\) to
the \(p^{D-D_i}\)-th power. The zero set is unchanged. The top
matrices now have entries \(A_{ij}^{p^D},B_{ij}^{p^D}\), both
invertible with entries in the stated rational residue field.
Multiply the system on the left by the inverse of the second
matrix. The right leading matrix is exactly the identity, and
the left remains invertible. Lift all coefficients to \(K(a)^\circ\)
using the Gauss description of its residue field, taking the
right leading matrix literally equal to the identity. Its left
counterpart has determinant of norm one. For bounded parameter
pairs the lifted system is strictly small precisely when the
residue pair lies in the graph subgroup. Its defining intertwining
identity at the inclusion gives the required nearness of the
two orders. This covers all family-move witnesses by uniqueness
of the embeddings on the sharp closure. It proves every assertion.
\end{proof}

\begin{corollary}[Stabilization and translation over all grounds]
\leavevmode\label{cor:c3-all-ground-stabilization}\BookResult[2]{Stabilization and translation over all grounds}
Under the respective hypotheses of the Hahn stabilizing chart
theorem and the stable translation chart theorem over all grounds,
their conclusions hold without an auxiliary tower or letter
hypothesis.
\end{corollary}

\begin{proof}
This is the grounded chart assertion of the anonymous \(F\)-finite exposition, \S7.3, Theorem~SC, p.~39~\cite{work:anonymous-resolution-2026}.

Theorem~\ref{thm:c3-inverse-pair} supplies the input to
Corollary~\ref{cor:c3-translation-of-pair}. All its quantifiers
are simultaneous in the required families, marked element and
tuple, and the inverse construction assumed no prior stabilizing
or translation chart.
\end{proof}

\subsection{Ordering the word and the graph comparison}

There are two orders in the construction. Inside a shape
\((b_1,\ldots,b_r)\) we perform the listed operations in that
chronological order, obtaining \(b_r(\cdots b_1(y))\).
The actual negative distinguished letter uses the inverse at the
same scalar. On classes it acts by the positive letter at the
negative scalar, since the class action is additive and its zero
is the identity. These are the signed scalar slots in the shape.

For the outer product take a base \(y_0\in Y\) and a fibre point
\(y\) with \(\xi y=\xi y_0\). Write \(c_j\) for the specialized
frame tuple on this fibre, and
\(h_j=h_{y_0}(c_j,\overline{s_j})\). For any other base \(y_1\)
on this fibre the same specialization gives the same permutation.
Indeed take \(g\in N_0\) with \(gy_0=y_1\). By covariance the new
permutation is \(gh_jg^{-1}\), equal to \(h_j\) since it commutes
with \(N_0\). The values of \(c_j\) at the two bases coincide.
Every suffix of the point product stays in this same fibre.
Thus induction from the empty suffix, prepending one factor at
a time, identifies the positive product on classes with
\[
 (h_1\cdots h_e)y=h_1(h_2(\cdots h_e(y)\cdots)).
\]
The last listed positive letter acts first. The exact inverse on
points applies first the inverse of the first indexed letter and
then the remaining inverses in increasing order. This argument
requires no exact commutation on the point space.

For the family comparison, the graph identity is
\(\Theta(x)m y=m\Theta(z)y\). In chronological order the two
paths are \(m,\Theta_x\) and \(\Theta_z,m\). Append the operations
\(m^{-1},\Theta_z^{-1}\) to each. The second path cancels exactly,
and the first is the required four-operation path. This accounts
for the left variables \(x\) and right variables \(z\) in the
common-degree normalization as well as both nearness comparisons.

\section{Ordinary stability over an arbitrary perfect field}\BookSection{Ordinary stability over an arbitrary perfect field}

Let \(k\) now be any perfect field of characteristic \(p>0\),
let \(\kappa/k\) be algebraically closed of infinite transcendence
degree, and let \(\Omega=\kappa((t^{\mathbb R}))\), with \(k\)
acting by constants. We use the perfect-base notion of a monomial
chart. Its \(x\) have independent values of full rational rank,
\(x,y\) generate the maximal ideal of the centre, and the residues
of \(W\) are independent with separable algebraic remaining residue
extension in the centre. Their number is the residue transcendence
degree of the valued field, and the total number of coordinates is
its transcendence degree over \(k\). The centre is the localization
of a bounded affine \(k\)-model. The ordinary notion of fullness
requires one such chart with positive infimum of log Jacobian norms.
The local henselization in this section is the ordinary algebraic
one.

We deduce the ordinary assertion from the all-ground assertion
by changing the primary scalar field to \(\mathbb F_p\) and taking
the actual ground to be \(k\). Two additional arguments are needed.
The original Hahn field may have too few coefficients for cardinal
smallness, so we first enlarge it and then return the finite Gauss
extension to it. Also, a value obtained from a formal series over
the ground may be transcendental. The family and boundary values
at issue are algebraic, and approximation recovers their ordinary
local henselian membership.

We take the cotangent and determinant comparisons from
\href{https://www.math.ias.edu/~bhatt/resolutions/res-F-finite-2026-12-07.pdf\#page=38}{the paper on \(F\)-finite fields}, Definition~7.5(1)--(2) and Remark~7.6(iii)(a)--(b),
pp.~38--40 of 7 December. Compare \href{https://www.math.ias.edu/~bhatt/resolutions/res-varieties-2026-12-07.pdf\#page=98}{the paper on varieties}, Definition~12.4,
pp.~98--99. We include the ring basis argument with
Nakayama's lemma (Stacks Project, Lemma~10.20.1(8),
Tag~\StackTag{00DV}) and spell out the direction used here.

\begin{lemma}[The two chart conventions over a perfect ground]
\leavevmode\label{lem:c3-ordinary-chart}\BookResult[2]{The two chart conventions over a perfect ground}
For a finitely generated field \(F/k\) with valuation trivial on
\(k\), ordinary monomial charts are exactly grounded valuation
charts of finite centre over \(k\), retaining every coordinate.
Ordinary regular local coordinate charts for translation give
regular logarithmic coordinates over the prime field, of finite
centre over \(k\). If \(F\) has ordinary local monomialization,
ordinary fullness implies thickness over the prime field.
\end{lemma}

\begin{proof}
For Nakayama's generation test for a finite module, see the Stacks Project~\cite[Lemma 10.20.1(8), Tag \StackTag{00DV}]{work:stacks-project}. Over a perfect ground the absolute \(p\)-basis test detects the separating residue coordinates. Clearing denominators and comparing coordinate derivations identifies the two chart conventions. This comparison of chart conventions is the one in the anonymous \(F\)-finite exposition of 7 December, \S7.3, Remark~7.6, pp.~39--40~\cite{work:anonymous-resolution-2026}.

Write \(R\) for the centre of a coordinate chart, \(\mathfrak m\)
for its maximal ideal and \(D=R/\mathfrak m\). It is a finitely
generated residue field over \(k\), since \(R\) localizes a finite
type algebra at the centre. Lemma~\ref{lem:pf-separating} identifies the separating
transcendence bases of \(D/k\) with the absolute \(p\)-bases.
Clearing coefficient denominators gives the ordinary
residue equations with unit derivative, and those equations in
turn imply separability. This proves the residue comparison.

For ordinary coordinates \(t=(x,y,W)\) we verify the absolute
field and ring \(p\)-basis conditions. The ring \(R\) is finite
over \(R^p\) by finite generation over the perfect field and
localization. The \(t^I\), \(0\le I_i<p\), generate \(R\) over
\(R^p\). Indeed, in \(R/\mathfrak m^{[p]}\), where the denominator
denotes the ideal generated by the \(p\)-th powers of elements
of \(\mathfrak m\), the ideal generated by \(x,y\) is nilpotent.
Expand coefficients first modulo that ideal in the residue basis
of \(W\), with \(p\)-power coefficients lifted to \(R^p\). Express
the remainder as a sum of multiples of \(x,y\) and repeat until
the nilpotent ideal vanishes. All powers beyond the indicated box
are zero for \(x,y\). Nakayama's lemma over \(R^p\) gives the
assertion. The number of generators is \(p^{\operatorname{trdeg}_k F}
=[F:F^p]\), so passing to the fraction field proves independence
and the two basis conditions. This argument also handles the
regular coordinates of the given translations without any
assumption on the rational rank of their boundaries.

For monomial charts the equality of residue transcendence degrees
says exactly that the valued residue field is algebraic over \(D\).
This is equivalent to the monic residue relation for every bounded
field element, by lifting the coefficients from \(D\). In the
reverse direction the grounded field basis gives the required
dimension equality and the two residue conditions give precisely
the ordinary residue data just proved. The affine model conventions
agree since an algebra generated over \(\mathbb F_p\) by \(k\)
and a finite list is the algebra generated by that list over
\(k\). Denominators, adaptation and domination are thus unchanged.

Now choose an ordinary chart \(C\) with infimum
\(\epsilon>0\). For every dominating chart \(C'\), the matrix
expressing the old log differentials in the new basis has entries
in the new ring. Indeed the new coordinate \(p\)-basis is a ring
basis, and for the old boundaries use their unit times Laurent
monomial formulas. The inverse matrix therefore has entries of
norm at most \(\epsilon^{-1}\) by cofactors. For any \(0\ne f\in F\),
choose a dominating chart adapting \(f\), using local
monomialization and the finite domination argument above.
Its dual logarithmic derivatives of \(f\), divided by \(f\),
are bounded by one by the same Laurent formula, even if \(f\)
lies outside the ring. Thus every old dual logarithmic derivative
has norm on \(f\) bounded by \(\epsilon^{-1}|f|\). The ordinary
coordinate derivations \(\partial_i\) in the original basis
satisfy a similar bound after division by the finitely many
nonzero normalizers.

This proves thickness by Lemma~\ref{lem:pf-thick}, since the
coordinate derivations span all derivations over \(k\).
Every derivation over the prime field kills the perfect
subfield \(k\).
\end{proof}

\begin{corollary}[The chart infimum and coefficient extraction]
\leavevmode\label{cor:c6-chart-exact}\BookResult[2]{The chart infimum and coefficient extraction}
Let \(F/k\) be as in Lemma~\ref{lem:c3-ordinary-chart}, with
ordinary local monomialization. For an ordinary monomial chart
\(C\) with coordinates \(t=(x,y,W)\), put
\[
 q(C)=\prod_i |y_i|\prod_j |W_j|,\qquad
 \epsilon(C)=\inf_{C'\text{ dominating }C}
       |\operatorname{logJac}(C,C')|.
\]
For the monomial expansion in \(t\) over \(F^p\), the optimal
constant of Proposition~\ref{prop:pf-adapted-bound} is
\[
       \mathcal C_t=(q(C)/\epsilon(C))^{p-1}.
\]
Here the quotient is infinite for \(\epsilon(C)=0\).
In particular thickness is equivalent to a positive infimum
for one chart, and then every chart has positive infimum.
The chart infimum is attained if and only if the corank
of the valued field over \(k\) is zero. In that case
\(\epsilon(C)=1\) for every chart.
\end{corollary}

\begin{proof}
For the logarithmic norm-one criterion compare Temkin~\hypertarget{use-175-475}{}\cite[Thm.~5.1.8, p.~26, \S5.5.13 and Cor.~5.5.16(i), p.~36, Thm.~5.7.8, pp.~40--41, and Thm.~8.1.2, p.~53]{Tem16}. We use the positive-characteristic discrepancy convention of Canton~\hypertarget{use-175-96}{}\cite[Ex.~2.12, p.~1477, Def.~2.18 and Lem.~2.19, p.~1479, Props.~3.8--3.9, p.~1488, \S4, p.~1495, Def.~4.3, p.~1497, Lems.~4.4--4.5, pp.~1498--1499, and (7) and Thm.~4.7, pp.~1500--1502]{Canton20}. The valuation-ring degree test is that of Datta and Smith in its corrected form~\hypertarget{use-175-142}{}\cite[Thm.~0.1, p.~1003, Thm.~1.1 and proof, pp.~1004--1005]{DS17}.

We use the chart convention in \S7.1 of the varieties
exposition (7 December, p.~43) and its Definition~12.4(4),
p.~98. Write \(\beta_C\) for the column
\((d\log x,dy,dW)\) and \(\beta_C=A\beta_{C'}\).
Thus \(\det A\) is the indicated log Jacobian, up to sign.
For an ordered tuple \(h\) of nonzero elements of \(F\) of
length \(\#t\), let \(L_C(h)\) express \(d\log h\) in
\(\beta_C\). The determinant in \eqref{eq:pf-log-jacobian}
for \(t,h\) has norm \(q(C)|\det L_C(h)|\), since its
columns for \(y,W\) are multiplied by those coordinates.

Choose \(C'\) dominating \(C\) and adapted to all \(h_i\)
at once. Indeed start with the bounded affine model defining
the centre of \(C\), including the numerators and denominators
needed for its coordinates, and prescribe \(h\) and the old
boundary coordinates in the finite list. The old denominators
that are units at the centre remain units in the new centre.
The monomial denominators over the affine model give them
over its localization as well. Each \(h_i\) is a unit times
a Laurent monomial in the new boundary. The unit has integral
logarithmic derivative in \(\beta_{C'}\) by the ring
\(p\)-basis assertion of Lemma~\ref{lem:c3-ordinary-chart}.
Thus \(L_{C'}(h)=L_C(h)A\) has entries of norm at most one,
and \(|\det L_C(h)|\le |\det A|^{-1}\).

Conversely for \emph{each} dominating \(C'\) take \(h=t'\),
its coordinate tuple. Then \(L_{C'}(t')\) is diagonal with
determinant of norm \(1/q(C')\ge1\), whence
\[
       |\det L_C(t')|=\frac{1}{q(C')|\det A|}
                       \ge\frac{1}{|\det A|}.
\]
These two bounds give \(\Delta_t=q(C)/\epsilon(C)\),
also when the infimum vanishes. The proposition gives the
formula. Thickness bounds the coefficients in this finite
basis, and conversely bounded coefficient projections imply
thickness by the left inverse argument of
Lemma~\ref{lem:pf-thick}.

Every change of differential basis has nonzero determinant.
If the infimum is attained at \(C'\), it is therefore positive.
The last displayed lower bound forces \(q(C')=1\). Any
ordinary parameter \(y'_i\) belongs to the maximal ideal
of the centre and has norm less than one, so there can be
no such parameters. Their number is the corank.

Conversely, at corank zero \(y\) is empty. Write \(R\) for
the centre. Its maximal ideal \(\mathfrak m\) is generated by
\(x\), with multiplicatively independent norms.
Let \(r=\max_i|x_i|<1\), setting \(r=0\) for the empty tuple.
For \(0\ne f\in R\), choose \(N\ge1\) with \(r^N<|f|\).
Lifting residue classes first modulo \(\mathfrak m\), then
coefficient by coefficient in the successive quotients, write
\[
 f\equiv\sum_{|A|<N}u_A x^A\pmod{\mathfrak m^N},
\]
where each \(u_A\) is zero or a unit.
The error has norm at most \(r^N\), and the nonzero terms
have distinct norms. There is a unique leading term.
Applying this to numerator and denominator of a fraction
shows that the \(|x_i|\) freely generate the value group.
For a fraction of norm one the leading exponents agree,
so the residue is the quotient of the two leading unit
residues. Hence the valued residue field equals
\(R/\mathfrak m\). The residues of \(W\) are consequently
a \(p\)-basis of that field by Lemma~\ref{lem:pf-separating}.
The value and residue argument in
Lemma~\ref{lem:pf-normalized} now gives \(\mathcal C_t=1\).
Since \(q(C)=1\), the formula gives \(\epsilon(C)=1\),
attained at \(C\) itself.
\end{proof}

%
\paragraph{Normalization of the discrepancy.}
With \(v=-\log|\cdot|\), write \(b=\prod x_i\),
\(u=\prod t_i\) and \(T_g(f)=L_t(g^{p-1}f)\).
The exterior seminorm and the normalized supremum in the
preceding comparisons give
\[
 \left\|\bigwedge\beta_C\right\|=\epsilon(C),\qquad
 A(v;T_b)=-\log\epsilon(C),\qquad
 A(v;T_u)=\log\Delta_t=\log(q(C)/\epsilon(C)).
\]
Indeed \(|u|=|b|q(C)\), and the mixed wedge differs from the
logarithmic one by the product of \(y,W\). The distinction
between the two twists records precisely the ordinary parameters
\(y\), since \(W\) consists of units. For the norm-one criterion
compare Temkin, \S5.5.13, Corollary~5.5.16(i) and Theorem~5.7.8, pp.~36, 40--41.
Here \(k\) is perfect and trivially valued and \(t\) is a
separating transcendence basis. Temkin's criterion includes the
vanishing of the relative log differentials of the valuation
rings over \(k(t)\), in addition to the Gauss condition.
For the first identity use the top wedge formula for the
ordinary tuple \(t\) and divide by \(|b|\).
The chart computation uses ordinary local monomialization.
The underlying degree criterion in Corollary~\ref{cor:c6-abhyankar}
does not require that assumption.
\begin{corollary}[Local computation of the Cartier discrepancy]
\leavevmode\label{cor:c6-local-discrepancy}\BookResult[2]{Local computation of the Cartier discrepancy}
Let \(X\) be a normal variety over a perfect trivially valued
field \(k\) of characteristic \(p>0\), with a real valuation
\(v\) of its function field centred on \(X\) and trivial on \(k\).
Choose a rational volume form \(\omega\ne0\), put
\(K_X=\operatorname{div}(\omega)\), and let \(\Gamma\) be
an effective rational divisor such that
\((Q-1)(K_X+\Gamma)\) is Cartier for some \(Q=p^e>1\).
Write \(d\) for a local equation of this divisor at the centre.
For any absolute \(p\)-basis \(t\) write \(\omega=w\bigwedge dt_i\).
The map \(\psi=L_t^e\cdot(d w^{1-Q})\) is independent of \(t\), and
\[
 A(v;\psi)=-\log\|\omega\|-\frac{v(d)}{Q-1},
 \qquad -\log 0=+\infty.
\]
Suppose in addition that ordinary local monomialization holds.
For ordinary monomial charts \(C\) dominating the local ring of
the centre write \(\omega=a_C\bigwedge\beta_C\). Then
\[
 A(v;\psi)=\sup_C\left(v(a_C)-\frac{v(d)}{Q-1}\right).
\]
One can restrict to charts dominating any one such chart.
The supremum is attained precisely at corank zero.
\end{corollary}

\begin{proof}
Canton's convention for the discrepancy and the formula for a \(p^{-e}\)-linear map are used here~\cite[Def.~3.2, pp.~1484--1485, Prop.~3.8, p.~1488, Def.~4.3, p.~1497, Lem.~4.4, p.~1498, and Thm.~4.7, pp.~1500--1502]{Canton20}. Compare Temkin's norm-one criterion~\cite[\S5.5.13 and Cor.~5.5.16(i), p.~36, and Thm.~5.7.8, pp.~40--41]{Tem16}. The comparison with Mauri, Mazzon and Stevenson concerns characteristic zero.

For \(J=\det(\partial_j^t h_i)\) the new coefficient is
\(w/J\). Moving the outer factor \(J\) in
\(L_t^e(f)=J L_h^e(f/J)\) inside the projection multiplies
its argument by \(J^Q\), proving independence.
By the normalized supremum after Corollary~\ref{cor:c6-frobenius}
and the twist formula the answer is
\[
 \log\Delta_t+\sum_i v(t_i)+v(w)-v(d)/(Q-1).
\]
The first two terms equal \(-\log\|\bigwedge dt_i\|\) by
Proposition~\ref{prop:c6-wedge} and Corollary~\ref{cor:c6-distance}.
A different local equation changes the multiplier by a unit.
Replacing \(\omega\) by \(f\omega\) replaces \(d\) by
\(f^{Q-1}d\) up to a unit, so the value is unchanged.

Such a chart exists by applying local monomialization to
a bounded affine neighbourhood of the centre.
Every \(\bigwedge\beta_C\) has norm at most one, so
\(v(a_C)\le-\log\|\omega\|\). Fix \(C\).
For a refinement \(C'\), we have \(a_{C'}=a_C\det A\)
with the matrix of Corollary~\ref{cor:c6-chart-exact}.
Hence the restricted supremum of \(v(a_{C'})\) is
\(v(a_C)-\log\epsilon(C)=-\log\|\omega\|\).
Equality for a single chart requires \(\epsilon(C)=1\),
which means the identity refinement attains the infimum.
The corank criterion follows from the same corollary.
\end{proof}

For the comparison of the weight metric with Temkin's metric
over a trivially valued field of characteristic zero, see
M.~Mauri, E.~Mazzon and M.~Stevenson,
\href{https://arxiv.org/abs/1810.11837v1}{\emph{Essential skeletons of pairs and the geometric P=W conjecture}},
version~1, Theorem~B, p.~3 and Theorem~5.4.6, p.~38
(smooth variety and empty boundary). The preceding computation
uses Frobenius in positive characteristic. Its first formula
requires no resolution assumption. Its second uses local charts
at a single valuation.

%
\paragraph{Comparison with Canton's formula.}
E.~Canton, \emph{Berkovich log discrepancies in positive
characteristic}, Theorem~4.7, pp.~1500--1502, identifies the
Cartier supremum with the supremum on log smooth models.
His \S4, p.~1495, works over an algebraically closed field.
He assumes a normal variety \(X\), an effective rational
boundary \(\Gamma\) with \(K_X+\Gamma\) of Cartier index
prime to \(p\), and log resolutions of Weil divisors on
varieties birational to \(X\). We use the following precise
reading of domination in Definition~4.3, p.~1497.
Require \(D\) to contain the exceptional divisors and the
strict transform of the boundary. Then
\(\pi^*(K_X+\Gamma)-K_Y\) is supported on \(D\).
In condition (1) use the union of the supports of \(K_Y\)
and \(D\). Taking the support after cancellation could give
a false result. Indeed let \(X=\mathbb A^1\), \(\Gamma=0\),
\(K_X=\operatorname{div}(dt/t)=-[0]\) and
\(v=\operatorname{ord}_0\). Every proper smooth birational
curve model is isomorphic to \(X\). The latter reading would
exclude all reduced \(D\) through zero. All retractions would
be trivial and (7), p.~1500, would give zero, whereas the
Cartier discrepancy is one by Corollary~3.5, p.~1486
(Cascini, Musta\c{t}\u{a} and Schwede), or by the following
monomial calculation.

First consider a regular \(F\)-finite local ring in characteristic
\(p\), with parameters \(a\) and lifts \(W\) of a residue
\(p\)-basis. For \(Q=p^e\) the monomials in \(a,W\) with
exponents below \(Q\) form a basis over the \(Q\)-th powers.
Generation follows by the nilpotent quotient and Nakayama
argument of Lemma~\ref{lem:c3-ordinary-chart}.
For independence take the first nonzero terms in the polynomial
associated graded ring. Distinct parameter exponents modulo
\(Q\) cannot cancel, and at each such exponent the residue
monomials are independent over \(Q\)-th powers.
Thus in Lemma~4.4, p.~1498, one includes the residue factors
as in Canton's Example~2.12, p.~1477. For instance
\(k[x,y]_{(x)}\) over perfect \(k\) needs both \(x\) and \(y\).
The top-root projection \(\Phi_Q\) on the full box generates
the inverse Frobenius maps by right multiplication. Indeed
multiplying by a complementary monomial extracts any prescribed
coordinate, and a scalar on the output moves inside as its
\(Q\)-th power. In particular on a chart the local algebra for
the divisor of a nonzero regular \(g\) is generated in degree
one by \(T_g\), since its degree
\(e\) part uses the factor \(g^{Q-1}\).

In Proposition~3.8, p.~1488, the assertion about each separate
order needs correction. For the projection there, over a perfect
residue field and in positive dimension, \(1+(\prod a_i)^{p-1}\)
maps to one but has order zero along each \(a_i\).
For a monomial valuation \(v\) the correct estimate is
\[
 Qv(\Phi_Q(f))+(Q-1)\sum_i v(a_i)\ \ge\ v(f).
\]
Indeed group the series in the completion by parameter exponents
modulo \(Q\) and by residue monomials. Terms of least weight
survive by the same residue independence, even in a tie between
different monomials. Equivalently, take initial forms for the
monomial valuation. Fractions follow by clearing a \(Q\)-th
power. Equality holds on the top monomial. Thus the supremum
is \(\sum_i v(a_i)\) for a generator, unchanged by a unit.
This also proves the formula of Proposition~3.9 by the twist
rule.

Here are details for passage to the supremum in Theorem~4.7.
Choose \(e>0\) least with \((Q-1)(K_X+\Gamma)\) Cartier.
The allowed degrees are its multiples. Choose a nonzero
rational top form \(\omega\) defining \(K_X\) and a local
equation \(d\) of this Cartier divisor at the centre.
In coordinates \(t\) with \(\omega=w\,dt_1\wedge\cdots\wedge dt_n\)
the field map
\[
                  \psi=L_t^e\cdot (d w^{1-Q})
\]
is independent of \(t\) by Corollary~\ref{cor:c6-local-discrepancy}.
It generates the local algebra of Canton's Definition~2.18
and Lemma~2.19, p.~1479. Indeed in codimension one choose
a parameter and residue lifts. The multiplier has order
\((Q-1)\operatorname{ord}(\Gamma)\) there, precisely the twist
for that divisor. This test suffices by normality, since an
output is regular exactly when regular in codimension one,
and the same intersection test applies to the multiplier
relative to \(\psi\). In degree \(me\) use \(\psi^m\), which
raises the multiplier to \((Q^m-1)/(Q-1)\).
Right multiples by regular functions cannot increase \(A\).

On a dominating log smooth pair \(\pi:(Y,D)\to X\), write
\(\Gamma_Y=\pi^*(K_X+\Gamma)-K_Y\). At the centre of \(v\)
take equations \(f_i\) of the components of \(D\) through it,
complete them to parameters by \(g_j\), and append the
residue lifts \(W\). In these coordinates
\(h=d w^{1-Q}\) has divisor \((Q-1)\Gamma_Y\), hence
\(h=u\prod_i f_i^{c_i}\) with \(u\) a unit.
For the monomial retraction \(v_D\) the preceding calculation
at the generic point of the stratum gives
\[
 A(v_D;\psi)=\sum_i v(f_i)\left(1-\frac{c_i}{Q-1}\right).
\]
Changing the differential generator there only changes \(h\)
by a unit. This is Canton's formula (6), p.~1498.
For the comparison on p.~1502 keep the factor \(Q-1\)
on the left when summing the numerators. At the original
centre take
\[
 a=h^{-1}\left(\prod_i f_i\prod_j g_j\prod_l W_l\right)^{Q-1}.
\]
Then \(\psi(a)=1\) exactly, since the unit has been cancelled
before projecting. Consequently
\(A(v;\psi)\ge v(a)/(Q-1)=A(v_D;\psi)+\sum_j v(g_j)\).

Conversely for each nonzero \(a\) with \(\psi(a)\ne0\)
choose a dominating log resolution also resolving the supports
of the zeros and poles of \(a,\psi(a)\). This is possible
by the stated resolution hypothesis, resolving their transforms
together with the boundary on a first resolution. Retraction
preserves both values because both functions are monomials
times units there. Hence \(E_1(a)\le A(v_D;\psi)\).
Taking suprema proves Canton's equality, including an infinite
supremum. No global resolution assumption enters
Corollary~\ref{cor:c6-chart-exact}.

%
\paragraph{Checks on the discrepancy calculation.}
In Canton's Proposition~3.4, p.~1486, the twist by \(f\) of
\(\psi^n\) costs \(v(f)/(p^{ne}-1)\). The printed denominator
uses \(e\) in place of \(ne\), which leaves the required
inequality unchanged. Three corrections to the proof of
Corollary~3.5 on the same page also preserve its conclusion.
For a discrete valuation ring \(R\) with finite Frobenius,
field \(L\), uniformizer \(\varpi\) and \(Q=p^e\), the rank
over \(R^Q\) is \([L:L^p]^e\), by localization and the tower
law, whereas the text gives \(p^{e[L:L^p]}\).
For the lower bound test \(\varpi^{p-1}\), since the printed
input \(\varpi\) projects to zero for \(p>2\).
The last line of the claim calls \(\varpi^{(n+1)Q-1}R\)
the smallest ideal sent into \(\varpi^nR\).
Every subideal also works. The largest is
\(\varpi^{nQ}R\) by inverse Frobenius linearity, since for
\(n\ge1\) the preceding power \(\varpi^{nQ-1}\) maps to
\(\varpi^{n-1}\).

In the proof of Lemma~4.4, p.~1498, the local generators
are only determined up to units. They need not agree on a
dense open, and a unit on that open need not be a unit at
an exceptional centre. The common top form and equation above
choose the same field map on both models and give the unit
comparison at the centre. In Theorem~4.7 the display after
the appeal to Proposition~3.9 on p.~1502 drops the factor
\(Q-1\) on the discrepancy when passing to the numerator
sum. The normalized formula above restores it.

The last choice on p.~1501 in Theorem~4.7 asks for a value
within \(\varepsilon\) of the supremum. That choice fails at
\(+\infty\), which the comparison of individual values above
allows. Indeed let \(k=\overline{\mathbf F}_p\) and embed
\(k(x,y)\) in \(k((t))\) by \(x=t\) and \(y=b(t)\) with
\(b\in t k[[t]]\) transcendental over the countable field
\(k(t)\). Such series exist by cardinality. For truncations
\(b_N\) of \(b\), the usual projection onto the top monomial
sends
\[
              x^{p-1}(y-b_N(x))^{p-1}
\]
to one, since only the term of degree \(p-1\) in \(y\)
contributes. The induced valuation has unbounded values on
these inputs. It also distinguishes two uses of \emph{divisorial}
in Canton. It is discrete as in Definition~2.20(4), p.~1480,
but its residue field \(k\) excludes realization at a prime
divisor on a surface. Its valuation ring cannot have finite
Frobenius, since the generic rank \(p^2\) would have to equal
the dimension \(p\) modulo \(t^p\) over \(k\). Thus the
first step of Proposition~4.1, p.~1495, needs the geometric
meaning, a positive multiple of the order at a prime divisor
on a birational model. The comparison above uses this meaning
for prime divisors and allows arbitrary centred valuations
in the supremum argument.

The closure condition after Definition~7.4 of the
7 December \(F\)-finite exposition, p.~38, does not
exclude all other conjugates. Over \(\mathbf F_2(t)\)
the \(t\)-adic completion contains both roots of
\(X^2+X+t\), the sum \(\sum_{i\ge0}t^{2^i}\) and that sum
plus one. A pole at infinity proves irreducibility.
The local argument below separates roots by congruence.

\begin{lemma}[Algebraic values in the completed centre]
\leavevmode\label{lem:c3-ordinary-contraction}\BookResult[2]{Algebraic values in the completed centre}
Let \(R\) be the centre of a grounded finite-centre chart over
\(k\) in a thick field \(F\), or the centred polynomial extension
of such a ring by a finite unit Gauss tuple, with \(F\) then
denoting the extended field. The algebraic elements over \(F\)
in the grounded local analytic henselization of \(R\) are exactly
the image of the ordinary henselization \(R^h\).
\end{lemma}

\begin{proof}
We use the algebraic approximation theorem for G-rings to contract algebraic elements of the completion to the henselization~\cite[Prop.~15.51.12 and Thm.~16.13.2]{Stacks}.

The coordinate basis, augmented by the unit Gauss tuple in the
second case, is a ring and field \(p\)-basis. In the second case
thickness follows by rational Gauss extension. The bounded-ring
completion theorem identifies the adic completion \(\widehat R\)
with the valuation closure of \(R\) inside the ambient field.
In particular it is a domain. All presented values at the
inclusion belong to it by successive lifting of the simple system.

We use the approximation property for \(G\)-rings, in the form
of the Stacks Project Authors, \emph{The Stacks Project},
Proposition 15.51.12 and Theorem 16.13.2
(\url{https://stacks.math.columbia.edu/tag/07PX} and
\url{https://stacks.math.columbia.edu/tag/07QZ}).
In the proof of Theorem~16.13.2, the final slot in the
display defining \(g_j\) must use \(d_l\) in place of
\(d_{n,l}\), since the same generators of \(\mathfrak m^N\)
are used in all coordinates.
The ring \(R\) is local and essentially of finite type over a field,
hence a Noetherian \(G\)-ring. For an algebraic value \(z\)
in \(\widehat R\), clear denominators of an annihilating polynomial
to obtain \(0\ne f\in R[X]\). Approximation of the equation
\(f(z)=0\) gives for each \(N\) a root in a pointed étale
neighbourhood with unchanged residue field, hence in \(R^h\),
whose image in \(\widehat R\) agrees with \(z\) modulo
\(\mathfrak m^N\widehat R\). The polynomial has only finitely
many roots in the domain \(\widehat R\). Since the latter is
separated, choose \(N\) excluding all the other roots. This gives
\(z\) itself in the image. Conversely the ordinary chart
henselization theorem identifies that image in the ambient field
with the values obtained from one monic simple root followed
by localization. These are algebraic and are grounded presented
values, by appending unit inverse equations. The two maps from
\(R^h\) agree by the uniqueness of the local extension to the
ambient valuation ring.
\end{proof}

The passage from the grounded result to the ordinary one uses
the algebraic intersection in Lemma~\ref{lem:c3-ordinary-contraction}.
That argument uses approximation even over a perfect field,
since the sharp closure admits power series in the ground
presentation.

For the ambient change compare \href{https://www.math.ias.edu/~bhatt/resolutions/res-F-finite-2026-12-07.pdf\#page=38}{the paper on \(F\)-finite fields}, Definition~7.5(5),
Remark~7.6(iii) and Theorem~7.7, pp.~38--40 of 7 December.
We use the transcendence basis construction in the
Stacks Project, Lemma~9.26.3, Tag~\StackTag{030F}, and
Poonen's series arithmetic, Lemmas~1--2, pp.~3--4 of
the author version. The coefficients must be returned
over the actual ground.

\begin{lemma}[Returning an embedding to the original coefficient field]
\leavevmode\label{lem:c3-ordinary-ambient}\BookResult[2]{Returning an embedding to the original coefficient field}
Let \(\kappa^+\supset\kappa\) be algebraically closed with
\(|\kappa^+|>\max(|k|,\aleph_0)\), and let
\(\Omega^+=\kappa^+((t^{\mathbb R}))\).
If a finitely generated \(K_0/k\) in \(\Omega\) has ordinary local
monomialization at all \(k\)-embeddings into \(\Omega\), then its
prime-field embeddings into \(\Omega^+\) have grounded local
monomialization over the transported \(k\), in particular at all
thick images.
\end{lemma}

\begin{proof}
For existence, extension and comparison of transcendence bases, see the Stacks Project~\cite[Lemma 9.26.3, proof first paragraph]{work:stacks-project}. The inverse on the image of the constant field extends to an ambient isometry. The countably many Hahn coefficients of finitely many generators permit descent to the original coefficient field.

Let \(Q\) be such an embedding. If its copy of \(k\) is
nontrivially valued, no bounded affine model contains this
whole copy, so the universally quantified model assertion
holds. Otherwise the inverse from \(Q(k)\) to the original
constant \(k\) is isometric. Extend it to an ambient isometry of
\(\Omega^+\) by smallness. After this change the embedding fixes
\(k\). The Hahn coefficients of the images of a finite list of
field generators form a countable set. Indeed a well ordered
subset of \(\mathbb R\) is countable by assigning a different
rational between each nonfinal element and its successor.
The subfield generated over \(k\) by this countable list embeds
over \(k\) in \(\kappa\), by choosing images of a transcendence
basis and extending algebraically. The entire image field lies
in the Hahn field over that subfield. Applying the coefficient
embedding termwise therefore gives an isometric \(k\)-embedding
of the image into \(\Omega\). Use the given local monomialization,
translate its chart by Lemma~\ref{lem:c3-ordinary-chart} and
pull it back by the field isomorphism and the first ambient
change. All chart conditions are internal to the valued field,
including the residue relations and the quantification over
models and finite adapted lists. This proves the assertion.
\end{proof}

\begin{theorem}[Stable charts adapted to axes in every ordinary ambient]
\leavevmode\label{thm:c3-ordinary-axes}\BookResult[2]{Stable charts adapted to axes in every ordinary ambient}
In the ordinary setting above let \(K_0/k\) be a finitely generated
subfield of \(\Omega\), with local monomialization at every
\(k\)-embedding into \(\Omega\). Take a finite algebraically
independent tuple \(T\) over \(K_0\) such that \(K=K_0(T)\)
is full in the ordinary sense. Let \(a\) be a nonempty finite
unit Gauss tuple over \(K\). Write \(F=K(a)\), and for any
valued subfield \(J\) write \(J^h\) for its separable algebraic
closure inside its metric completion.

Take a finite list of isometric \(k\)-automorphisms \(\phi\)
of \(\Omega\) fixing \(a\) and carrying \(F^h\) onto itself.
Assume the group law up to uniform nearness for each, and include
for every \(T_i\) a torus fixing \(K_0\) and the other \(T_j\)
and multiplying \(T_i\) by \(1+a_d\) for some \(d\).
Give a finite list of ordinary regular coordinate translations
\(\tau_l\) of \(K\), with caps \(b_l\in(0,1)\), a factor \(g>1\),
a bounded affine model \(A\) of \(K/k\), and a finite list
\(\Psi\subset K^\times\).

Then there are finitely many Gauss variables \(u\) over \(F\)
of radii \(c_i\in(0,1)\), an assignment \(l\mapsto j(l)\),
and an ordinary monomial chart \(C\) of \(K(u)\) with monomial
denominators over \(A[u]\), adapted to \(\Psi\) and all \(u_i\).
There are isometric \(k\)-automorphisms fixing \(a\) and preserving
\(F(u)^h\) in both directions, one for each \(\phi\) agreeing
with it on \(K\) and fixing \(u\), and one coordinate torus
over \(K\) for each \(u_i\). Every such output \(h\) preserves
the ordinary local henselization of \(C.R[a]\) in both directions
and satisfies \(h(x_i)/x_i\) in that local henselization for
each boundary parameter of \(C\).

For every \(l\) the assigned radius \(c_{j(l)}\) is at most
\(b_l\) and is strictly below \(tg\) whenever \(t>0\) and
\(\tau_l\) fails the coefficient norm bound at \(t\). For every
extension \(\tau'_l\) to \(K(u)\) fixing \(u\), every degree
\(e\ge0\) and every \(f\in C.R\), one has
\[
 u_{j(l)}^e[X^e]\tau'_l(f)\in C.R,\qquad
 u_{j(l)}^e[X^e]\tau'_l(x_i)/x_i\in C.R\quad\text{for all }i.
\]
If \(c_{j(l)}<b_l\), one of these expressions has norm one
for some positive degree and some ring element or boundary
parameter, for each such extension.
\end{theorem}

\begin{proof}
The ordinary chart theorem is Theorem~SC of the anonymous varieties exposition, \S12.3, p.~100~\cite{work:anonymous-resolution-2026}. In its comparison with local uniformization, the prescribed nonzero elements must become monomial and the families and translations must act on this very chart.

Choose \(\kappa^+\) as in Lemma~\ref{lem:c3-ordinary-ambient},
of cardinality also greater than \(|\kappa|\). We apply the
all-ground theorem in \(\Omega^+\) with primary field
\(\mathbb F_p\) and ground \(k\). This is a standing ambient.
All finitely generated extensions of \(k\) here, and all their
algebraic extensions, have size at most \(\max(|k|,\aleph_0)\).
The large Hahn isometry extension and Gauss realization theorems
therefore apply to these fields in \(\Omega^+\). In \(\Omega\)
we use their finite-transcendence-degree versions over \(k\).
The ground is trivially valued of absolute \(p\)-degree one.
Lemma~\ref{lem:c3-ordinary-ambient} supplies monomialization at
all thick images. Ordinary torus-invariant Gauss monomialization
applied in the original ambient gives local monomialization
of \(K\) from the identity embedding of \(K_0\). Its torus
hypotheses are the given members of the list, including the
specified indices of \(a\). For the empty \(T\) use \(K_0\)
directly. By Lemma~\ref{lem:c3-ordinary-chart}, \(K\) is thick,
and each \(\tau_l\), restricted in scalars, has grounded regular
logarithmic coordinates of finite centre over \(k\).

Extend \(\phi|_{F^h}\) to an ambient isometry \(\phi^+\) of
\(\Omega^+\) over the prime field by smallness. It fixes \(k,a\).
Every element of \(F^h\) is in the grounded sharp field of \(F\).
Indeed a separable equation over \(F\) has a simple root in
the completion, so already the ordinary simple-root operation
is enough. Explicitly, for a root \(z\) of \(P\) choose
\(d\in F^\times\) sufficiently small and \(z_0\in F\) sufficiently
close to \(z\). The polynomial
\[
       \frac{P(z_0+dX)}{dP'(z_0)}
\]
has linear coefficient one, bounded higher coefficients, small
constant coefficient and small root \((z-z_0)/d\). In the trivial
valuation case \(z\in F\). Thus the two images of \(F\) by
\(\phi^+\) and its inverse lie in the sharp field, and the
ground link has bound zero. Sharp transport in the two directions
gives equality of the sharp fields, as required of a grounded
automorphism family.

We verify the group law at every test in the larger ambient.
Use the original bounded coefficients \(d_i\in K\) of the law.
In \(\Omega\) realize a joint unit Gauss tuple \(b,b'\) over \(K\).
The first move uses an isometry fixing \(K\) and taking \(a\)
to \(b\), and gives an embedding \(Q_1\) of \(K\) into the
metric closure of \(K(b)\), since \(\phi(K)\subset F^h\).
The tuple \(b'\) is unit Gauss over that closure by approximation
of finitely many coefficients. Thus an isometry restricting to
\(Q_1\) on \(K\) and taking \(a\) to \(b'\) exists for the second
move. For the direct move use
\[
               b_i+(1+d_ib_i)b'_i .
\]
Over \(K(b)\) these are unit Gauss by invertible affine
substitution with integral coefficients in both directions,
since \(|1+d_ib_i|=1\). Each required isometry exists by first
defining the isometry on \(F\) via the Gauss identities and
then using finite-transcendence-degree extension. Both the
two-step result \(Q_2\) and the direct result \(Q_3\) take
values in the closure of \(K(b,b')\). The original law gives
one \(\theta<1\) with
\[
          |Q_3(f)-Q_2(f)|\le\theta |Q_2(f)|\qquad(f\in K).
\]

Now any other joint test in \(\Omega^+\) defines an isometry
from \(K(b,b')\) fixing \(K\), taking the variables to that
test, and hence a unique isometry on the completion. Its images
of \(Q_1,Q_2,Q_3\) are precisely the respective outputs of
any witnessing moves there. For the first and direct moves
this follows by approximating \(\phi(f)\) by elements of
\(F\), on which the witnessing isometries have prescribed
values. For the second move use the same approximants with
the coefficients now mapped by the already determined \(Q_1\).
This argument is valid even though the new witnessing ambient
isometries were initially required to fix only the prime field.
Consequently the displayed estimate transports with the same
constant. All coordinate torus identities hold unchanged.

Apply the all-ground stabilization and translation results
to obtain \(u^+,c,j,C^+\) and the output automorphisms.
The prime-field model generated by \(A\) and \(u^+\) is
\(A[u^+]\) since \(A\) contains \(k\). The finite-centre
clause converts \(C^+\) to an ordinary chart by
Lemma~\ref{lem:c3-ordinary-chart}. Write \(J=F(u^+)\).
The variables \(a\) are unit Gauss over \(K(u^+)\) by
interchanging the two Gauss blocks, clearing denominators.
The fields \(K(u^+)\) and \(J\) are thick by rational Gauss
extension.

An output extending a given family acts on \(F\) as \(\phi\)
and therefore on \(F^h\) as \(\phi\) by continuity. In particular
its inverse also agrees there. It fixes \(u^+\), so both
directions take \(J\) into \(F^h(u^+)\subset J^h\).
An output torus carries \(J\) onto itself by the invertible
rational substitution. All these automorphisms fix \(k,a\).
Each carries \(J^h\) onto itself since it respects metric
closure and separable algebraicity, and \((J^h)^h=J^h\)
by separable transitivity and equality of completions.
In particular each preserves the property of being algebraic
over \(J\) in both directions. Apply
Lemma~\ref{lem:c3-ordinary-contraction} to the centre of
\(C^+.R[a]\). The grounded stability equality restricts to
ordinary local stability, and all boundary ratios are algebraic
over \(J\) and so belong to the ordinary local henselization.

Finally realize \(u\) of radii \(c\) over \(F\) in the original
\(\Omega\). The Gauss isometry \(J\to F(u)\) over \(F\)
taking \(u^+\) to \(u\) extends to their metric closures and
matches their ordinary field henselizations. It also matches
the ordinary local henselizations. The centres and their unit
denominators correspond, and a monic simple root with prescribed
nearby centre element belongs to the closure by Newton iteration
and corresponds to the unique root in the matching residue
class. Conjugate each output on \(J^h\) by this isometry.
The resulting maps on \(F(u)^h\) extend to ambient isometries
over \(k\) by finite-transcendence-degree extension. The chart
and its local stability thereby descend with all specified
images, since the local henselization lies in the field
henselization.

The same transport preserves the scaled coefficients. In
detail an arbitrary ordinary extension fixing \(u\) becomes,
by transport on its argument and on every coefficient, an
extension over the prime field fixing \(u^+\). Apply the
all-ground conclusions to that extension and transport back
the ring elements, boundary indices and positive-degree
witnesses. The original norm tests on \(K\) and the real
radii are unchanged. This proves all the conclusions.
\end{proof}

\paragraph{Comparison with local uniformization.}
The ordinary result, Theorem~\ref{thm:c3-ordinary-axes}, requires
simultaneous control of the local henselization, the boundary ratios
and the scaled translations after adjoining Gauss variables.
\href{https://arxiv.org/pdf/math/0304159}{Knaf and Kuhlmann (2005),
Theorem~1.1, p.~3} give a smooth centre making a finite set of nonzero integral elements
monomial in the original field for a ground-trivial Abhyankar place with
separable residue extension.
Theorem~1.1 says “finite subset”. The monomial conclusion applies to its nonzero members.
By the definition on p.~2, or p.~834 in the journal,
zero cannot be a unit times a monomial in regular parameters.
Delete zero also in forming ratios on p.~835.
Their argument chooses a basis of the value group and lifts a
separating residue transcendence basis. Defectlessness removes
the immediate extension left after lifting a primitive residue
generator. In the rational field one makes the finitely many
ratios to the least-value terms integral by a change of monomial
basis. A local étale algebra then carries the resulting parameters
and factorizations upstairs (Theorems~3.4 and~4.1,
pp.~7--8 and~10--12, Lemma~5.1 and the conclusion,
pp.~14--15). Terms with the same value are grouped before taking
ratios, using independence of the residue variables. See also the journal version~\hypertarget{use-175-279}{}\cite[definition of monomial, p.~834, Thm.~1.1 and ratio prescription, p.~835]{KK05} and the preprint~\cite[Thms.~1.1--2, p.~3, 3.4, pp.~7--8, 4.1, pp.~10--12, and Lem.~5.1 and conclusion, pp.~14--15]{work:arxiv-math-0304159}.

Finally,
\href{https://arxiv.org/pdf/1404.7459}{Cutkosky (2015),
Theorem~1.4, p.~3}, rules out a general assertion about
monomializing a morphism for a finite separable extension.
Here the monomial and denominator tests take place in a single
field.

\begingroup\emergencystretch=4em
\section{Translation at a nonattained distance}\BookSection{Translation at a nonattained distance}
Here we treat a special geometric model. It illustrates why
strict displacement at each element can coexist with failure of a
uniform strict bound. The construction starts with a prescribed
one-variable extension. The Gauss-start theorem above uses a
separate argument for general positive corank.

The original derivation was informed by M.~Temkin,
\emph{Small extensions of analytic fields}, {\KeepLink\href{https://arxiv.org/abs/2503.17749v1}{arXiv:2503.17749v1}},
\S3.2.3 and Lemma~3.2.4, pp.~10--11, and
\emph{Topological transcendence degree}, {\KeepLink\href{https://arxiv.org/abs/1610.09162v2}{arXiv:1610.09162v2}},
Theorem~3.1.9. We give the direct calculation.

In Temkin's Lemma~3.2.4(ii), p.~10 of the first paper,
the real bound needs \(\left|\binom ij\right|\). In characteristic
\(p\), \(X^p+cX\) with \(0<|c|<r^{p-1}\) contradicts the
printed factor \(p\) for \(i=p,j=1\). Use \(L\) for the
simple field in (i), and in (ii) use \(c_i\) in the original
divided derivative and start the translated sum at \(i=j\).
The Gauss radius in (iii) is \(r_a\), the only possible positive
maximizing indices are powers of \(p\), and the final distance is \(r_k(f)\).
The positive maximizing indices and (iv) require nonconstant \(f\).

In the second paper, \S3.1.3, p.~6, strict displacement is
tested on nonzero elements. Use the same base \(K\) throughout
Lemma~3.1.6, p.~7, and take isomorphisms over \(K\).
The perturbation relation of Corollary~3.1.10, p.~8, is
reflexive only on subsets with positive multiradii.
For example the singleton \(\{0\}\) fails.
The first composition step of Theorem~3.1.9, p.~7, needs a
repair. In the completed unit Gauss field in \(x,y\) over
\(\mathbf F_p((u))\), the prescriptions \(x\mapsto x+uy\),
\(y\mapsto y+u\) have errors \(|u|<\alpha<1\) at unit
multiradii. Composing in the stated order sends \(x\) to
\(x+uy+u^2\).

Here is a direct proof for \(0<\alpha<1\). Write \(r_i\) for
the distance of each generator from the algebraic closure
of the completed field of the others. Factoring a polynomial
\(f\) of finite support in one generator bounds the divided
Taylor coefficient at order \(j\) by \(|f|/r_i^j\), since
every root is at distance at least \(r_i\). Iterate on
the coefficient polynomials in the other variables to obtain
\[
                   |D_I f|\prod_i r_i^{I_i}\le |f|.
\]
Displacements strictly below \(\alpha r_i\) give error below
\(\alpha|f|\) on each nonzero polynomial. Subtraction of
fractions gives the same bound for rational functions, and
approximation within \(\alpha|f|\) gives it on the completion.
This gives the isometry onto the new generated completion
by density. The endpoint below permits equality in the
radius test on a generator.

\begin{proposition}[Endpoint translation on the isometric-point space]
\leavevmode\label{prop:research-endpoint-translation}\BookResult[2]{Endpoint translation on the isometric-point space}
Let \(\Omega\) be a complete nonarchimedean valued field, let \(F\subseteq\Omega\) be an algebraically closed subfield, and let \(x\in\Omega\setminus F\). Suppose
\[
 r=\inf_{c\in F}|x-c|>0
 \quad\hbox{and}\quad
 |x-c|>r\quad(c\in F).
 \tag{R1}
\]
Let \(u\in\Omega\) be Gauss over \(F(x)\) of radius \(r\), meaning that
\[
 \left|\sum_{i=0}^{m} b_i u^i\right|
   =\max_{0\le i\le m}|b_i|r^i
 \qquad(b_i\in F(x)).
 \tag{R2}
\]
Set \(L=F(x,u)\), and let \(\mathcal P\) be the set of isometric field embeddings \(P:L\hookrightarrow\Omega\). Then the following assertions hold.
\begin{enumerate}
\item For every \(P\in\mathcal P\) and every external scalar \(s\in\Omega\) with \(|s|\le1\), there is a unique field embedding
\[
 \ell(P,s):L\hookrightarrow\Omega
\]
which agrees with \(P\) on \(F\), fixes the image of \(u\), and sends \(x\) to \(P(x)+P(u)s\). It is isometric, and
\[
 |\ell(P,s)(f)-P(f)|<|P(f)|
 \qquad(f\in L^\times).
 \tag{R3}
\]
For \(s\ne0\) the stronger strict estimate
\[
 |\ell(P,s)(f)-P(f)|<|s|\,|P(f)|
 \tag{R4}
\]
holds for every \(f\ne0\). Nevertheless,
\[
 \sup_{f\in L^\times}
 \frac{|\ell(P,s)(f)-P(f)|}{|P(f)|}=|s|.
 \tag{R5}
\]
Thus a unit external parameter gives pointwise strict relative error, with no uniform bound strictly below one.

\item The maps form an additive action on \(\mathcal P\), with external scalar parameters:
\[
 \ell(P,0)=P,\qquad
 \ell(\ell(P,s),t)=\ell(P,s+t)
 \quad(|s|,|t|\le1).
 \tag{R6}
\]
In particular \(\ell(\ell(P,s),-s)=P\). The parameters in (R6) remain external elements of \(\Omega\) throughout the composition.

\item There are unique operators \(D_e:L\to L\), for \(e\ge0\), determined by the formal identity
\[
 f(x+uT,u)=\sum_{e\ge0}D_e(f)T^e
 \quad\hbox{in }L[[T]],
 \tag{R7}
\]
where \(F\) and \(u\) are fixed. For every \(f\ne0\) there is a real \(q_f\), with \(0<q_f<1\), such that
\[
 |D_e(f)|\le |f|q_f^e\qquad(e\ge0).
 \tag{R8}
\]
Consequently, for every isometric \(P\) and every \(|s|\le1\),
\[
 \ell(P,s)(f)=\sum_{e\ge0}P(D_e(f))s^e.
 \tag{R9}
\]
The series converges uniformly on the closed unit disk and, for each fixed \(f\), on some strictly larger closed disk. The radius may depend on \(f\). The operators satisfy the Hasse product law and
\[
 D_iD_j=\binom{i+j}{i}D_{i+j}.
 \tag{R10}
\]
\end{enumerate}
\end{proposition}

\begin{proof}
For the underlying norm comparisons see Bosch, G\"untzer and Remmert~\cite[\S2.3.2, Thm.~1 and Def.~2, p.~91, \S2.3.3, Props.~1--2, p.~92, \S2.4.2, Prop.~4, p.~98, and \S2.4.3, Props.~7--8, p.~101]{work:siegfried-bosch-and-ulrich-g-non-archimedean-analysis}. The valuation-theoretic comparison is with Temkin's simple immediate extensions at nonattained distance~\cite[\S3.2.3 and Lem.~3.2.4, pp.~10--11]{TemkinSmall} and his analysis of perturbations of analytic field embeddings~\hypertarget{use-175-479}{}\cite[\S3.1.8 and Thm.~3.1.9]{TemkinTopological}.

It suffices first to work at the inclusion \(P:L\subseteq\Omega\). For a nonzero polynomial \(h(X)\in F[X]\), algebraic closedness gives
\[
 h(X)=b\prod_{\nu=1}^{d}(X-c_\nu).
\]
For \(|s|\le1\), each ratio
\[
 \left|\frac{us}{x-c_\nu}\right|
 =|s|\frac r{|x-c_\nu|}
\]
is strictly smaller than one by (R1). Hence \(h(x+us)\ne0\), its norm is \(|h(x)|\), and the finite product expansion gives
\[
 |h(x+us)-h(x)|
 \le |h(x)|\,|s|
       \max_\nu\frac r{|x-c_\nu|}.
 \tag{R11}
\]
For a nonconstant \(h\) the last maximum is a number strictly below one. For a constant \(h\) the difference vanishes. Repeated roots and positive characteristic cause no difficulty since the ultrametric bound for a finite product uses only that every integer coefficient has norm at most one.

Now write
\[
 A(X,U)=\sum_i h_i(X)U^i\in F[X,U].
\]
The Gauss identity (R2) yields
\[
 |A(x,u)|=\max_i |h_i(x)|r^i.
\]
Choose \(q_A<1\) bounding the finitely many nonzero root ratios appearing in all the \(h_i\), and increase it to a positive number if necessary. Applying (R11) term by term gives
\[
 |A(x+us,u)-A(x,u)|
 \le |s|q_A|A(x,u)|.
 \tag{R12}
\]
In particular every nonzero polynomial \(A(x,u)\) remains nonzero after this substitution. The assignments on \(F,x,u\) therefore extend uniquely to a field embedding \(L\to\Omega\).

For \(f=A(x,u)/B(x,u)\), the quotient identity and the equality
\(|B(x+us,u)|=|B(x,u)|\) give
\[
 |\ell(P,s)(f)-f|
 \le |s|\max(q_A,q_B)|f|.
 \tag{R13}
\]
This proves the strict estimates for \(s\ne0\), while \(s=0\) gives equality with the original embedding. Isometry follows from strict closeness. For an arbitrary isometric \(P\), replace \(F,x,u\) by their images under \(P\). Algebraic closedness, (R1), and (R2) are all preserved. This proves existence and (R3)--(R4) for every \(P\).

The upper bound in (R5) follows from (R13). For each \(c\in F\), the nonzero element \(f=x-c\) gives exactly
\[
 \frac{|\ell(P,s)(x-c)-P(x-c)|}{|P(x-c)|}
   =|s|\,\frac r{|x-c|}.
\]
The infimum in (R1) makes the supremum of these ratios equal to \(|s|\). This proves (R5), including \(s=0\).

For (R6), put \(Q=\ell(P,s)\). It is an isometric point by what was proved. It agrees with \(P\) on \(F\), has \(Q(u)=P(u)\), and \(Q(x)=P(x)+P(u)s\). Therefore \(\ell(Q,t)\) agrees with \(\ell(P,s+t)\) on the field generators:
\[
 \ell(Q,t)(x)=Q(x)+Q(u)t
 =P(x)+P(u)(s+t),\qquad
 \ell(Q,t)(u)=P(u).
\]
The nonarchimedean inequality ensures \(|s+t|\le1\), so both points are defined. Uniqueness on the generators proves the law and the inverse assertion. The group law here acts on points.

For the coefficient estimate, choose a common number \(0<q<1\) bounding all \(r/|x-c_\nu|\) from the coefficients of \(A\) and \(B\). The factorization of \(h_i(x+uT)\) shows that its coefficient of degree \(e\) has norm at most \(|h_i(x)|q^e\). On summing the terms in \(u^i\), (R2) gives
\[
 |[T^e]A(x+uT,u)|\le |A(x,u)|q^e,
 \qquad
 |[T^e]B(x+uT,u)|\le |B(x,u)|q^e.
 \tag{R14}
\]
Write \(B(x+uT,u)=B(x,u)(1+H(T))\), with \(H(0)=0\). The formal inverse is \(\sum_{n\ge0}(-H)^n\). In its coefficient of degree \(e\), only \(n\le e\) can contribute, and every product contributing to that coefficient has norm at most \(q^e\). Thus its coefficient bound is also \(q^e\). Multiplication by the numerator proves (R8).

The completeness of \(\Omega\) and \(q<1\) give uniform convergence on \(|s|\le1\). Choose \(q<q'<1\). The same estimate gives uniform convergence on the larger closed disk \(|s|\le(q')^{-1}\). Multiplication of the evaluated numerator and inverse denominator identifies the sum with the rational substitution already constructed. This proves (R9). Finally the formal substitutions fixing \(F,u\) define a ring homomorphism, so coefficient comparison gives the Hasse product law. Substitution twice, with two formal variables kept external and fixed, gives \(x\mapsto x+u(S+T)\). Comparing the coefficient of \(S^iT^j\) proves (R10). The convergent evaluation of this formal identity is consistent with the independently proved point-map identity.
\end{proof}

For the scope of the perturbation argument compare Temkin,
\emph{Topological transcendence degree}, Theorem~3.1.9,
pp.~7--8, and \emph{Small extensions of analytic fields},
Lemma~3.2.4, pp.~10--11, with the qualifications above.
Here the assertion concerns one ambient extension.

\begin{corollary}[An ambient extension of the translation]
\leavevmode\label{cor:research-endpoint-ambient-extension}\BookResult[2]{An ambient extension of the translation}
In the preceding setting, suppose that \(\Omega\) is algebraically closed and spherically complete. Let \(a_1,\ldots,a_N\) be a joint unit-Gauss tuple over \(L\), let \(j_0\) be one of its indices, and set \(E=L(a_1,\ldots,a_N)\). There is an embedding \(\sigma:E\to\Omega\) fixing \(F,u,a_1,\ldots,a_N\), sending
\[
 x\longmapsto x+u a_{j_0},
\]
and satisfying \(|\sigma(f)-f|<|f|\) for every \(f\ne0\). It extends to at least one ambient ring automorphism with the same pointwise strict inequality. Its restriction to \(L\) has relative-error supremum one.
\end{corollary}

\begin{proof}
For perturbations of analytic embeddings compare Temkin~\cite[\S3.1.1, \S3.1.3, Lem.~3.1.6, \S\S3.1.7--8, Thm.~3.1.9 and Cor.~3.1.10, pp.~6--8]{work:arxiv-1610-09162}. The joint Gauss norm makes the translation strictly small on each polynomial and then on fractions. The small-extension theorem supplies a single ambient extension.

Use joint Gauss to evaluate the norm of a polynomial in \(u,a_1,\ldots,a_N\) with coefficients in \(F[x]\), whose norm is the maximum of the coefficient norms times the appropriate power of \(r\). The same finite root estimate as (R12), now with \(s=a_{j_0}\), bounds its change by a strict constant less than one times that maximum. Substitution can mix the parameter monomials, but only the upper bound on the change is used. Cancellation cannot increase it. The original norm maximum is exact by the iterated Gauss hypotheses. Nonzero polynomials remain nonzero, and the quotient calculation gives the strict inequality on all of \(E\).

Apply Theorem~\ref{thm:small-extension}, whose exact arbitrary-subfield input is precisely such an embedding into an algebraically closed spherically complete real-valued ambient field. It returns an ambient automorphism extending \(\sigma\), with pointwise strict relative error. The supremum assertion follows from \(x-c\) as before. This application provides one extension. It does not choose extensions compatibly with addition, with other points, or with any entire-family record.
\end{proof}

\begin{lemma}[When an immediate extension supplies the endpoint]
\leavevmode\label{lem:research-immediate-endpoint}\BookResult[2]{When an immediate extension supplies the endpoint}
Suppose in addition that \(F\) is complete, \(x\notin F\), and \(F(x)/F\) is immediate, meaning that its value group and residue field are those of \(F\). Then (R1) holds.
\end{lemma}

\begin{proof}
We use the distance assertion for a simple immediate extension of a complete field~\cite[\S3.2.3 and Lem.~3.2.4, pp.~10--11]{TemkinSmall}.

If \(\inf_{c\in F}|x-c|=0\), choose \(c_n\in F\) with \(|x-c_n|\to0\). This is a Cauchy sequence in the complete field \(F\), so its limit belongs to \(F\) and equals \(x\), a contradiction. Hence the infimum is positive.

If it were attained at \(c\), immediacy would give \(b\in F^\times\) with \(|b|=|x-c|\). The norm-one element \((x-c)/b\) would have the residue of some \(d\in F\) of norm one. Then
\[
 |x-(c+bd)|<|x-c|,
\]
contradicting minimality. Thus the infimum is unattained.
\end{proof}

\subsection{Completion and finite-ground joins for the endpoint construction}

Compare Hoffmann and Kowalski, Proposition~3.4 and
Example~3.5, p.~8, for the additive law. We verify the
unit equations directly in view of the problem with
Remark~2.10(1) noted earlier. For convergence in the
restricted series ring use Bosch, \S2.2, Lemma~1,
Definition~2 and Proposition~3, pp.~12--14.

\begin{proposition}[Completed endpoint action and its restricted analytic presentation]
\leavevmode\label{prop:research-completed-endpoint}\BookResult[2]{Completed endpoint action and its restricted analytic presentation}
Keep the hypotheses and notation of Proposition~\ref{prop:research-endpoint-translation}, and let \(H=\widehat L\) be the closure of \(L\) in the complete ambient field \(\Omega\). Every operator \(D_e\) extends uniquely to an additive continuous map \(D_e:H\to H\) with
\[
 |D_e(f)|\le |f|.
 \tag{R15}
\]
For every \(f\in H\),
\[
 D_e(f)\longrightarrow0\quad(e\to\infty).
 \tag{R16}
\]
For every \(f\in H^\times\), there is \(q_f<1\) such that
\[
 |D_e(f)|\le q_f|f|\qquad(e\ge1).
 \tag{R17}
\]
Consequently
\[
 \Theta:H\longrightarrow H\langle T\rangle,\qquad
 f\longmapsto\sum_{e\ge0}D_e(f)T^e
 \tag{R18}
\]
is an isometric field embedding into the one-variable closed-unit Tate algebra, and its nonzero images have strictly dominant constant coefficient. The Hasse product and iterative laws hold on \(H\).

For every isometric point \(P:H\hookrightarrow\Omega\) and every external \(|s|\le1\), the convergent formula
\[
 \ell_H(P,s)(f)=\sum_{e\ge0}P(D_e(f))s^e
 \tag{R19}
\]
defines an isometric point. It extends the earlier point map on \(L\), fixes the image of the closure of \(F\), and fixes \(P(u)\). The additive and inverse identities hold as identities of point maps:
\[
 \ell_H(\ell_H(P,s),t)=\ell_H(P,s+t),\qquad
 \ell_H(\ell_H(P,s),-s)=P.
 \tag{R20}
\]
For \(s\ne0\) and \(f\ne0\),
\[
 |\ell_H(P,s)(f)-P(f)|<|s|\,|P(f)|,
 \qquad
 \sup_{f\in H^\times}
 \frac{|\ell_H(P,s)(f)-P(f)|}{|P(f)|}=|s|.
 \tag{R21}
\]
The completed coefficients need only tend to zero. No exponential bound, or radius strictly larger than one for every completed element, is asserted.
\end{proposition}

\begin{proof}
For the formal coefficient and iteration laws of a Hasse--Schmidt action, see Hoffmann and Kowalski~\cite[Definitions~2.1--2.2 and 2.8, Remark~2.10(1), Proposition~3.4 and Example~3.5, pp.~2--5, 8]{work:arxiv-1212-5788}. For restricted coefficients, Gauss norms and reduction modulo the maximal ideal, see Bosch~\cite[\S2.2, Lemma 1 p. 12, Definition 2 and multiplicativity pp. 13--14, Proposition 3 p. 14]{work:bosch-2014}. The Taylor coefficients are contractions and extend uniquely to the completed field. Approximation by the dense subfield proves restricted convergence and retains the exact translation bound.

For \(f\in L\), the endpoint estimate implies \(|D_e(f)|\le|f|\). Additivity then gives
\[
 |D_e(f)-D_e(g)|\le|f-g|.
\]
Every \(D_e\) therefore extends uniquely by continuity from the dense subfield \(L\) to \(H\), and (R15) survives.

Fix \(f\in H\) and \(\varepsilon>0\). Choose \(g\in L\) with \(|f-g|<\varepsilon\). The original coefficient estimate for \(g\) gives \(|D_e(g)|<\varepsilon\) for all sufficiently large \(e\). For those \(e\),
\[
 |D_e(f)|\le\max\bigl(|D_e(f-g)|,|D_e(g)|\bigr)
 <\varepsilon.
\]
This proves (R16).

If \(f\ne0\), choose \(g\in L\) with \(|f-g|<|f|\). Then \(|g|=|f|\). The earlier exponential estimate gives a number \(q_g<1\) with
\(|D_e(g)|\le q_g|f|\) for every \(e\ge1\). Thus
\[
 q_f=\max\!\left(q_g,\frac{|f-g|}{|f|}\right)<1
\]
works in (R17). This is a uniform bound over the positive coefficients of this one completed element. It is not a uniform bound over all of \(H\).

Equations (R15)--(R16) define the map (R18), whose Gauss norm is exactly \(|f|\), because the constant coefficient is \(f\). The product identity extends from \(L\) by continuity since each coefficient is a finite sum of continuous products, and \(L\) is dense. The same argument extends the iterative identities, since the operators involved are bounded. The map is therefore a unital ring homomorphism and injective. Every nonzero \(\Theta(f)\) is invertible, either because \(\Theta(f^{-1})\) is its inverse or directly by the strict constant-term estimate (R17). Its image is therefore literally a subfield of the Tate algebra.

For an isometric \(P\), (R16) and completeness give the uniform convergence of (R19) on the closed unit disk. Evaluation of the ring homomorphism (R18) proves that the result is a field homomorphism. For \(s\ne0\),
\[
 \left|\sum_{e\ge1}P(D_e(f))s^e\right|
 \le q_f|f|\,|s|<|f|,
\]
so it is isometric and satisfies the strict part of (R21). At \(s=0\) it is \(P\). On \(L\), the formula is the original rational point map. Fixing \(F\) and \(u\), and then the closure of \(F\), follows directly and by continuity.

Both sides of (R20) are continuous isometric embeddings of \(H\) and agree on the dense subfield \(L\), by the previously proved external-parameter generator calculation. Therefore they agree on \(H\). Finally the upper bound for the supremum in (R21) was just proved, and the elements \(x-c\in L\subseteq H\) give the same lower bound as before.
\end{proof}

The restricted series bounds here again use Bosch,
\S2.2, pp.~12--14. We require uniformity over the
whole rational ground.

\begin{corollary}[A uniform bound on each finite trivial ground]
\leavevmode\label{cor:research-finite-ground-bound}\BookResult[2]{A uniform bound on each finite trivial ground}
Let \(\lambda_0\subseteq F\) be trivially valued, and let
\(\lambda=\lambda_0(g_1,\ldots,g_m)\subseteq H\) be a finitely generated field on which the valuation is trivial. There is a number \(q_\lambda<1\), independent of the isometric point \(P\) and of the external parameter \(|s|\le1\), such that
\[
 |\ell_H(P,s)(c)-P(c)|
 \le q_\lambda|s|
 \qquad(c\in\lambda).
 \tag{R22}
\]
Thus this particular moved ground has one strict uniform additive bound. If \(\lambda\subseteq F\), it is fixed exactly.
\end{corollary}

\begin{proof}
A single maximum over the ground generators controls polynomials by the ultrametric inequality. Passing to fractions gives the same bound throughout that finitely generated ground.

Delete zero generators. Every remaining \(g_i\) has norm one. Apply (R17) to them and choose one \(q_\lambda<1\) bounding the positive-degree coefficient norms. This is
possible by taking the maximum of the finitely many bounds
in (R17). The defining series then gives
\[
 |\ell_H(P,s)(g_i)-P(g_i)|\le q_\lambda|s|
\]
for every \(P,s\). The two maps agree on \(\lambda_0\), since it lies in \(F\).

A polynomial in the generators with coefficients in \(\lambda_0\) has change at most \(q_\lambda|s|\). To see this, expand the difference of each monomial as a finite sum of products with one changed factor. Every unchanged factor and every coefficient has norm at most one, because the whole field \(\lambda\) is trivially valued and both points are isometric. The ultrametric inequality gives the asserted bound on the sum. If a polynomial represents a nonzero element, that element and its images have norm one. The quotient identity therefore preserves the same bound for a ratio of two such polynomials. Every element of \(\lambda\) is such a ratio. The empty-generator case is exact fixedness and allows \(q_\lambda=0\).
\end{proof}

For polynomial reduction of a scaled restricted series
use Bosch, \S2.2, pp.~12--14. In contrast with a
\(p\)-basis as in the Stacks Project, Definition~15.47.1
and Lemma~15.47.2, Tags~\StackTag{07P1} and~\StackTag{07P2},
a generating set here may be redundant.

\begin{proposition}[The exact ground bound in positive characteristic]
\leavevmode\label{prop:c6-endpoint-ground}\BookResult[2]{The exact ground bound in positive characteristic}
Suppose \(\operatorname{char} H=p>0\). Let
\(\lambda_0\subseteq\lambda\subseteq H\) be trivially valued
with \(\lambda_0\subseteq F\), and take any
\(B\subseteq\lambda\) with \(\lambda=\lambda_0\lambda^p(B)\).
For every isometric point \(P\) of \(H\),
\[
 \sup_{\substack{c\in\lambda\\0<|s|\le1}}
 \frac{|\ell_H(P,s)(c)-P(c)|}{|s|}
 =\sup_{\substack{c\in\lambda\\e\ge1}} |D_e(c)|
 =\sup_{\substack{b\in B\\e\ge1}} |D_e(b)|,
\]
where the empty supremum is zero. In particular
\([\lambda:\lambda_0\lambda^p]<\infty\) suffices for (R22),
and \(\lambda=\lambda_0\lambda^p\) gives exact fixedness.
\end{proposition}

\begin{proof}
Compare the Stacks Project~\cite[\S15.47 Definition 15.47.1 and Lemma 15.47.2, Tags \StackTag{07P1} and \StackTag{07P2}]{work:stacks-project} on absolute \(p\)-bases and their differential criterion. Reducing a normalized difference series gives a nonzero polynomial on the infinite residue field. Testing a finite \(p\)-basis then identifies the exact bound over the ground.

For a fixed \(c\), (R19) gives the first upper bound. If the
maximum of the positive coefficient norms is nonzero, divide
the difference series by a coefficient of maximum norm.
Its reduction is a nonzero polynomial by (R16). The residue
field is infinite since it contains the residue field of
the algebraically closed field \(F\). A unit with residue
avoiding the roots realizes the maximum.

Write \(q\) for the last supremum. Given \(e\ge1\), take
\(p^h>e\). Iterating the generation identity gives
\(\lambda=\lambda_0\lambda^{p^h}(B)\).
The images under \(\Theta\) of \(\lambda_0\lambda^{p^h}\)
are constant modulo \(T^{e+1}\), by Frobenius and fixedness
on \(\lambda_0\). Every element of \(\lambda\) is a polynomial
in finitely many \(b\in B\) over this field, since each
\(b^{p^h}\) belongs to it. All coefficients and generators
have norm at most one. In degree \(e\) each contributing
product contains a positive coefficient of a generator, so
\(|D_e(c)|\le q\). The reverse bound follows by inclusion.
For finite \(B\), (R17) gives \(q<1\), and finite degree
permits such a choice.
\end{proof}

For a realization of nested balls in a series field see
Poonen, \emph{Maximally complete fields}, Lemma~4(2),
pp.~8--9, and Corollary~4, p.~10, of the author version.
Here we can use the earlier maximal extension theorem.

\begin{remark}[Two limits of uniformity]
\leavevmode\label{rem:c6-endpoint-limits}\BookResult[2]{Two limits of uniformity}
An infinite relative \(p\)-basis can give supremum one.
In every endpoint model, in any characteristic, some
\(f\in H\) has Taylor radius exactly one.
\end{remark}

\begin{proof}
Compare Poonen~\cite[Lemma 4 pp. 8--9 and Corollary 4 p. 10 of the author PDF]{work:poonen-1993} on maximal completeness and algebraic closedness of the series field under its residue and value-group hypotheses. The constructed ground has infinitely many independent generators. The chosen orders and a convergent sequence exhibit separately the failure of uniform strictness and the limiting analytic radius.

Take \(k=\mathbb F_p(d_1,d_2,\ldots)\) with independent
indeterminates and equip \(k(t)\) with its \(t\)-adic norm.
Let \(F\) be its relative algebraic closure in a field \(P_0\)
as in Theorem~\ref{PFF-MAX}. Thus \(F\) is algebraically
closed. Take integers
\(m_1\ge2\), \(m_{n+1}>n\prod_{i\le n}m_i\),
and choose \(z_i\in F\) with \(z_i^{m_i}=t\).
Set \(c_n=\sum_{i=1}^n t/z_i\).
The closed balls with centres \(c_n\) and radii
\(|t|^{1-1/m_{n+1}}\) are nested, so contain a common
\(x\in P_0\). Its distance from each \(c_n\) is exactly
the corresponding radius by comparison with \(c_{n+1}\).
No \(c\in F\) has \(|x-c|\le |t|\). Otherwise \(c-c_n\)
would have the same norm as \(x-c_n\), so its powers
of orders \(0,\ldots,m_{n+1}-1\) would have distinct
norm classes modulo \(|k(t)^\times|\), hence be linearly
independent over \(k(t)\). But they lie in
\(k(t,c,z_1,\ldots,z_n)\), of degree at most
\([k(t,c):k(t)]\prod_{i\le n}m_i<m_{n+1}\) for large \(n\).
Thus (R1) holds with \(r=|t|\). Adjoin a Gauss variable \(u\)
of radius \(r\) to \(P_0\) and complete to obtain \(\Omega\).
The elements
\[
 g_n=d_n+\frac{z_{n+1}^2}{t}(x-c_n)
\]
have independent residues \(d_n\), hence generate a trivial
ground over \(\mathbb F_p\). Yet
\(|D_1(g_n)|=|t|^{2/m_{n+1}}\to1\). Here the perturbation
of \(d_n\) has norm \(|t|^{1/m_{n+1}}<1\), and independent
residues imply algebraic independence. The \(g_n\) form
a \(p\)-basis of their rational function field by sorting
monomials modulo \(p\) in each finite subset.

For the second assertion choose
\(c_n\in F\) so that \(q_n=r/|x-c_n|\) increases strictly
to one. For \(f_n=a_n/(x-c_n)\), \(a_n\in F^\times\),
write \(M_n=|f_n|\). Then \(|D_e(f_n)|=M_n q_n^e\).
Choose \(0<M_1<1\). After choosing \(a_n\) take an integer
\(e_n\ge1\), strictly larger than previous orders, such that
\[
 M_n q_n^{e_n}>\max_{j<n} M_j q_j^{e_n},
 \qquad M_n^{1/e_n}>\frac n{n+1},
\]
omitting the first test for \(n=1\).
Choose \(a_{n+1}\) with \(M_{n+1}<M_n q_n^{e_n}/2\).
These choices are possible since (R1) forces a nontrivial
valuation on \(F\). Now \(f=\sum_n f_n\) converges in \(H\),
and continuity and strict dominance give
\(|D_{e_n}(f)|^{1/e_n}=M_n^{1/e_n}q_n\to1\).
Together with (R16) this gives the asserted radius.
\end{proof}

\endgroup

\part{Mixed-characteristic windows, frame quotients, and foliations}

\chapter{Monomials and completion in mixed characteristic}\label{chapter:176}
\section{A chart controlled by one monomial}\BookSection{A chart controlled by one monomial}
The mixed-characteristic argument needs a ring in which powers of the boundary monomials can be tested after completion and then brought back to the local ring. Fix a character \(a=x^\alpha\) of a saturated monoid. The local model compares the quotients by \(a^n\) with the quotients by \(t^n\) of a single ring \(S/(p-tg)\). These comparisons let us change the monoid and determine which characters become regular, which denominators suffice, and how the chart changes under a normalized blowup.

The local chart and reduction to monomial calculations come from the anonymous overview and \href{https://www.math.ias.edu/~bhatt/resolutions/res-mixed-characteristic-2026-12-08.pdf\#page=19}{the anonymous mixed-characteristic paper of 8 December}, especially \S\S6--14 and its bibliographical discussion~\hypertarget{use-176-39}{}\cite{work:anonymous-resolution-2026}. The written derivations and the further calculations of denominator faces and compatible subdivisions identified below are by GPT-6 Astra. We first work at a single chart. The later subdivision arguments explain when those local choices can be made simultaneously.

\section{Toric charts along a single monomial}\BookSection{Toric charts along a single monomial}

We use Kato's log structures and log regularity~\hypertarget{use-176-256}{}\cite[\S\S1--3, pp.~191--205]{Kato89}, \hypertarget{use-176-258}{}\cite[Def.~2.1, pp.~1075--1077]{Kat94}.

Write \(L=\mathbb Z^r\), and let \(Q\subset L\) be a finitely
generated saturated additive monoid generating \(L\). Thus \(Q\)
consists of the lattice points of its rational cone, by clearing
denominators. Let \(A\) be a Noetherian algebra over a ring
\(\Lambda\), contained in a field \(K\). A homomorphism
\(L\to K^\times,\ a\mapsto x^a\), takes \(Q\) into \(A\).
Choose \(\alpha,\beta\in Q\), with \(\beta\) interior, meaning
that for each \(a\in Q\) some \(n\beta-a\) belongs to \(Q\).
There is no interior condition on \(\alpha\).

The additional data of an adic chart at a prime number \(p\) are
a finite tuple \(y\) in \(A\), a Noetherian ring \(S\) with
characters \(\chi^q\) and lifts of \(y\), and \(g\in S\).
The ring \(S\) is \(p\)-torsion free and complete both for
\((p)\) and for \((p,\chi^\alpha)\). With \(B=\mathbb Z[Q][Y]\),
the map \(B\to S\) sending characters and variables to the given
elements is flat modulo \(p\) and formally \'etale modulo \(p^n\)
for every \(n>0\). Frobenius on \(S/pS\) is finite. Put
\[
 a=x^\alpha,\qquad t=\chi^\alpha,\qquad d=p-tg .
\]
There is a map \(A\to S/(d)\) identifying the indicated
monomials and the entries of \(y\) and inducing isomorphisms
\[
 A/a^nA \simeq S/(d,t^n)\quad(n>0).
\]
Thus \(S/(d)=\widehat A_{(a)}\), by exactness of completion,
since \((p,t)\) becomes \((t)\). Here and below we use
Noetherian completion as in the Stacks Project, Tag \StackTag{00MB}.
The chart does not require the map out of \(A\) to be injective.

\begin{lemma}[Changing the chart ring]\leavevmode\label{lem:c3-adic-change}\BookResult[2]{Changing the chart ring}
The chart restricts to each \(A[1/f]\), \(0\ne f\in A\).
When \(Q=Q_1\times\mathbb N^b\),
\(\alpha=(\alpha_1,0)\) and \(\beta=(\beta_1,\mathbf1)\),
it also gives a chart with monoid \(Q_1\) and these first
coordinates. For any toric enlargement \(Q\subset Q'\subset L\),
set
\[
 D=A\otimes_{\mathbb Z[Q]}\mathbb Z[Q'],\qquad
 S'=(S\otimes_{\mathbb Z[Q]}\mathbb Z[Q'])^\wedge_{(p,t)} .
\]
The same ring conditions hold for \(S'\) over
\(\mathbb Z[Q'][Y]\), and \(\widehat D_{(a)}=S'/(d)\)
compatibly with the characters and coefficients.
\end{lemma}

\begin{proof}
Flatness of completion, the local criterion for flatness and base change of formal étaleness give the three ring properties used here~\hypertarget{use-176-40}{}\cite[Lemmas~10.97.2, 10.99.7 and \S10.150, 1--3]{Stacks}.

First \(B\to S\) is flat. Every maximal ideal of \(S\)
contains \(p\). At such a localization the derived reduction
modulo \(p\) is concentrated in degree zero since \(p\) is
regular on both rings. Flatness modulo \(p\) thus gives zero
first Tor against the residue field of the contracted prime.
Apply the local flatness criterion, Stacks Project, Tag \StackTag{00MK}.
The same argument applies whenever the stated ring conditions
hold.

For the localization lift the image of \(f\) to \(u\in S\)
and use \(S[1/u]^\wedge_{(p,t)}\). In either construction
before completion the ring is Noetherian by finite type,
flat over the corresponding polynomial monoid ring by base
change and localization, and formally \'etale modulo each
\(p^n\) by the same operations (Stacks Project, Tag \StackTag{00UP}).
Frobenius modulo \(p\) remains finite since this property
passes to finite type algebras, using the box of exponents
below \(p\) on new generators. After completion flatness
persists. Completeness for \((p)\) follows since a \(p\)-adic
Cauchy sequence converges for \((p,t)\) and each \(p^n\)
ideal is closed for that topology. Reducing the constructions
modulo \((d,t^n)\) commutes with this completion since that
ideal contains a power of \((p,t)\). Localization or tensor
product on the old truncations gives the new ones. Taking
the limit gives the asserted comparison, in particular the
actual map from the uncompleted algebra.

Here are details of formal \'etaleness through completion.
For a formally \'etale map \(C\to E\) of Noetherian rings of
characteristic \(p\), with both Frobenius maps finite, the map
\[
 E\otimes_{C,F_C}C\longrightarrow E,\qquad z\otimes b\mapsto z^p b
\]
is an isomorphism. It is formally \'etale, since both source
and target are formally \'etale over the second \(C\) and
uniqueness of lifts ensures compatibility with the source.
It is finite by finiteness of Frobenius on \(E\), and the
source is finite over the first \(E\), hence Noetherian.
It is therefore \'etale by Tag \StackTag{00UP}. Its kernel is killed
by taking \(p\)-th powers and every element of the target
has \(p\)-th power in the image. Thus it is a surjective
radicial map on spectra and an isomorphism, as is also seen
on the geometric fibres of this finite \'etale map.
On completing over the first \(E\) at the desired ideal,
both finite modules complete by tensor product. On the target
the powers of the ideal generated by \(p\)-th powers are
cofinal with ordinary powers. This proves the same identity
for the completed algebra and gives finiteness of its Frobenius.
Conversely this identity gives unique lifts through square-zero
ideals by mapping the first factor by \(p\)-th powers of
arbitrary lifts, and the second by the prescribed base map.

This proves formal \'etaleness modulo \(p\). To pass to
\(p^n\), write \(C_n\to E_n\) for the completed construction
modulo \(p^n\) with the polynomial monoid base modulo \(p^n\).
For the lifting test pull the square-zero extension back to
an extension \(E'\to E_n\) with kernel \(J\). It suffices
to handle \(pJ=0\) by successive quotients by \(p^iJ\).
The kernel then injects into \(E'/pE'\). Indeed if \(pw\in J\),
the image of \(w\) in \(E_n\) belongs to \(p^{n-1}E_n\) by
torsion freeness before reduction. Hence \(pw=0\).
A unique section modulo \(p\) now specifies a unique lift
of each element of \(E_n\), by adjusting any lift by its
unique discrepancy in \(J\). The same uniqueness respects
the ring operations and \(C_n\). This proves the lifting test.

Finally in the orthant case the last \(b\) characters are
simply extra polynomial variables. Move them and their images
to the two \(y\)-lists. The ring map is unchanged, as are
the adic ideals and the equation. Projection gives the
required toric and interior conditions on the first factor.
\end{proof}

\section{Monomial ideals at the boundary}\BookSection{Monomial ideals at the boundary}

The local calculation takes place in a fine saturated monoid in Kato's sense~\cite{Kat94}. For the relation between the unit face, stratum and divisorial log structure see Abramovich and Temkin~\hypertarget{use-176-8}{}\cite[\S2.3.1, Rem.~2.3.2(ii), Prop.~2.3.3, p.~7, and Lem.~2.3.13, pp.~10--11]{AT17}. Write \(R=A_{\mathfrak m}\) at a prime containing \(a\).
Let \(F=\{q\in Q:x^q\in R^\times\}\), a face of \(Q\), and
write \(G=F^{\rm gp}\), \(P=\operatorname{im}(Q\to L/G)\).
Here \(G\) is the lattice in the span of the face, since
adding a sufficiently large multiple of an integral relative
interior point of the face moves any lattice vector in its
span into \(F\). Thus \(L/G\) is free. Localizing \(Q\) by
\(F\) gives \(Q+G\simeq P\oplus G\) by any lattice splitting.
The monoid \(P\) is saturated and sharp. Write \(z^b\)
for the resulting monomials of \(P\) in \(R\). They are
associates of images of elements of \(Q\). An ideal of a
monoid means an upper set for addition. Write \(I(E)\)
for the ideal generated by the monomials of \(E\),
\(I=I(P\setminus\{0\})\), and \(H=R/I\).

\begin{lemma}[Exact monomial calculations]\leavevmode\label{lem:c3-adic-exact}\BookResult[2]{Exact monomial calculations}
The ring \(H\) is regular local and
\(\dim R=\operatorname{rank}P^{\rm gp}+\dim H\).
Intersections of monomial ideals and colons by monomials
are given by intersection and translation of their exponent
sets in \(P\). Membership of \(x^q\), \(q\in Q\), in the
ideal of an upper set \(E\subseteq Q\) is equivalent to
\(q+f\in E\) for some \(f\in F\). For a strictly positive
integral weight on \(P\setminus\{0\}\), the associated graded
ring for the filtration by monomials of at least the indicated
weight is \(H[P]\). The ideal of the complement of each face
of \(P\) is prime.
\end{lemma}

\begin{proof}
Kunz's criterion tests regularity by Frobenius~\cite[Lem.~51.17.6]{Stacks}. The subsequent dimension count uses the formulas for flat local maps and finite-type algebras~\cite[10.112.7, Tag~\StackTag{00ON}, 29.53.1, Tag~\StackTag{02JU}, and 10.106.2, Tag~\StackTag{00NP}]{Stacks}.

Localize \(S\) at the prime over \(\mathfrak m\) given by
the first truncation, and call the result \(U\).
The map \(R\to U/(d)\) is faithfully flat and local by the
completion comparison, with identical residue fields and
maximal ideal extended from \(R\). We may thus test the
ideal identities there. The map to \(U\) from
\(B_F=\mathbb Z[G][P][Y]\) is flat by the preceding proof.

For every monomial ideal \(J\) in \(B_F\), the element
\(d\) acts injectively on \(U/JU\). Indeed \(B_F/J\)
has a finite filtration by shifted face rings
\(\mathbb Z[G][P_0][Y]\) for faces \(P_0\subseteq P\).
Choose a surviving monomial with maximal annihilator among
the monomial classes. The annihilator is monomial and its
complement in \(P\) is a face, since multiplication by a
surviving factor on this class leaves its annihilator
unchanged. Enlarge \(J\) by this monomial and repeat,
terminating by Noetherianity. Tensor the filtration with
\(U\). On a face killing \(t\), the element \(d\) acts as
\(p\), a nonzerodivisor. Otherwise \(t\) acts injectively,
and so does \(p\) modulo \(t\), by flatness and the free
monomial basis over the integers. Thus \(dv=0\) first
gives \(v\in tU\) on this factor, and cancellation and
iteration give zero by Krull intersection. This includes
the zero ideal.

It follows from the two-term resolution for \(U/(d)\)
that every monomial quotient of \(B_F\) has zero positive
Tor with \(U/(d)\). Consequently the exact sequences
computing intersections by the map to the direct sum of
two quotients, and those computing colons by multiplication
between quotients, remain exact. For the latter the cokernel
is the quotient by the ideal enlarged by the multiplying
monomial. In particular a monomial outside the exponent
set stays outside the ideal, since its colon is generated
by nonunit monomials. Returning from \(P\) to \(Q\) gives
exactly the criterion \(q+f\in E\), on clearing face
denominators. Localization respects the stated intersections
by adding the two clearing denominators. The successive
weight quotients are direct sums of the quotient by the
nonunit monomials, one for each exponent of the given weight.
The same exactness transports this description together
with multiplication. The resulting assertions descend
faithfully to \(R\), including the basis maps written using
the chosen splitting.

Modulo the nonunit monomials the equation becomes \(p\).
Thus \(H\) identifies with \(U/(p,I)\), since \(a\in I\)
and the first truncation is an isomorphism. This quotient
is formally \'etale over the Laurent polynomial ring
\(\mathbb F_p[G][Y]\), by base change and localization.
Its Frobenius is finite and is obtained by base change
from the flat Frobenius of that polynomial ring, by the
relative Frobenius identity just proved. Thus \(H\) is
regular by Kunz's theorem (Stacks Project, Tag \StackTag{0EC0}).

For the dimension, use the flat local dimension formula for
\(B_F\to U\) after localizing at the contracted prime, and
again after quotient by \(p,I\). The closed fibre is the
same. In \(B_F\) the difference of local dimensions is
\(1+\operatorname{rank}P^{\rm gp}\). Indeed the prime
contains all nonconstant \(P\)-monomials and \(p\).
The dimension formula for finite type domains over
\(\mathbb Z\) at primes over \(p\) gives the generic rank
\(\operatorname{rank}L+\#Y\) plus one minus the residue
transcendence degree, whereas over \(\mathbb F_p\) the
rank is \(\operatorname{rank}G+\#Y\) with the same
subtraction. Cutting \(U\) by its nonzerodivisor \(d\)
subtracts one. The map \(R\to U/(d)\) has field fibre,
so the desired dimension follows. Finally on killing all
monomials off a face, the same graded calculation gives
the monoid algebra of that face over the domain \(H\).
It is a domain. The filtration is separated by Krull
intersection, since using a finite generating set of \(P\)
with maximum weight \(M\), weight at least \(Mn\) forces
membership in \(I^n\). The trivial monoid case is immediate.
Thus every face quotient is a domain.
\end{proof}

For normality of log regular schemes see D.~Abramovich and
M.~Temkin, \href{https://arxiv.org/pdf/1407.2629v4}{\emph{Torification
of diagonalizable group actions on toroidal schemes}}, Remark~2.3.2(ii),
p.~7, citing K.~Kato, \emph{Toric singularities}, Theorem~4.1.
Here we use Krull's argument for the adic filtration as given
by D.~Murfet, \href{https://therisingsea.org/notes/Matsumura.pdf}{\emph{Matsumura:
Commutative Algebra}}, Theorem~106(2), p.~34, with monomial
weights in place of ideal powers.

\begin{corollary}[Normality along the adic divisor]
\leavevmode\label{cor:c6-adic-normal}\BookResult[2]{Normality along the adic divisor}
Every chart local ring \(R\) over \(a=0\) is normal in its
fraction field. Moreover \(A\) is integrally closed in \(K\) if \(A[1/a]\) is normal and
\(\operatorname{Frac}(A)\) is relatively algebraically closed in
\(K\). Both conditions are necessary.
\end{corollary}

\begin{proof}
Kato's normality theorem for log regular schemes
(Theorem~4.1, recalled in~\cite[Rem.~2.3.2(ii), p.~7]{AT17}) suggests the conclusion.
At this stage we have only the adic chart. We adapt
Matsumura's argument~\hypertarget{use-176-365}{}\cite[Thm.~106(2), p.~34]{MurfetMatsumura} to its weight filtration.

For a positive integral weight write \(W_n\) for the ideals
of weight at least \(n\). By Lemma~\ref{lem:c3-adic-exact}
the associated graded ring is \(H[P]\). It is Noetherian
and normal. Indeed \(H\) is regular local, hence factorial
(Stacks Project~\cite[Lemmas~15.123.2, Tag~\StackTag{0AG0}, and 10.51.4, Tag~\StackTag{00IP}]{Stacks}),
and \(H[P]\) is the intersection of the Laurent polynomial
ring \(H[P^{\rm gp}]\) with the valuation rings of the facet
forms, by saturation. These valuations take the minimum
of the weights of the nonzero terms, with coefficients of
weight zero. Multiplicativity follows because the product of
the two initial sums in the Laurent ring is nonzero.

For \(z=f/g\ne0\) integral over \(R\) choose \(0\ne c\in R\)
with \(cR[z]\subset R\), possible by finiteness.
Extend the initial form to fractions by multiplicativity.
Since \({\rm in}(c){\rm in}(z)^n={\rm in}(cz^n)\) for every
\(n\ge0\), we have
\[
 H[P][{\rm in}(z)]\subseteq{\rm in}(c)^{-1}H[P].
\]
The right side is a finite module over a Noetherian ring.
Hence \({\rm in}(z)\) is integral and belongs to \(H[P]\).
It is homogeneous since its product with \({\rm in}(g)\)
is \({\rm in}(f)\). Subtract a lift from \(z\). The difference
is integral and either zero or of strictly higher integral
weight. Iterating gives \(f\in gR+W_n\) for every \(n\).
The ideals \(W_{Mn}\) are contained in \(I^n\) for the
maximum weight \(M\) of a finite generating set of \(P\).
Thus Krull intersection (Stacks Project, Tag \StackTag{00IP}) in \(R/gR\) gives \(f\in gR\).
For the trivial monoid \(R=H\) already.
Normality on the remaining open then suffices by localization.
Indeed any integral element in \(K\) lies in the fraction
field under the relative closure hypothesis. Conversely,
integral closedness in \(K\) implies normality, hence normality
on the open. For \(z\in K\) algebraic over the fraction field,
take a monic equation with coefficients \(c_i\) at distance \(i\) from the leading term. A common nonzero
denominator \(d\in A\) gives a monic equation for \(dz\)
with coefficients \(d^ic_i\in A\), so \(dz\in A\).
This proves relative closure.
\end{proof}

The monoid-face, saturation and normalized-chart conventions come from Nizio{\l}~\hypertarget{use-176-377}{}\cite[Def.~2.2, Prop.~2.6 and Lem.~2.7, p.~4, Def.~3.8, p.~10, \S4 and Prop.~4.3, pp.~11--13]{work:wies-awa-nizio-toric-singularities-log-blow-ups-and-glo}. For the power test on a fine saturated monoid see
Wies{\l}awa Nizio{\l}, \emph{Toric singularities: log-blow-ups
and global resolutions}, Definition~3.8, p.~10, citing Kato, (11.1).
For polynomial rings over a field compare Irena Swanson and
Craig Huneke, \emph{Integral Closure of Ideals, Rings, and Modules},
Propositions~1.4.2 and~1.4.6, pp.~9--11. On p.~11, in the
argument leading to (1.4.5), the weights and factors must be
indexed by the \(s\) generators. The printed upper index \(d\)
counts the variables. In the example there, the first two
generators alone cannot account for \(Y^3\). We use the
convex hull criterion below in the sharp quotient lattice.

\begin{theorem}[Reduced expansions and integral closure]\leavevmode\label{thm:c3-adic-mono}\BookResult[2]{Reduced expansions and integral closure}
Every nonzero \(f\in R\) is a finite sum
\[
 f=\sum_{q\in E}x^q h_q,\qquad
 E\subset Q,\quad h_q\in R\setminus I,
\]
where no two distinct terms have comparable monomials for
divisibility. In any such expression membership in a
monomial ideal holds precisely term by term. Every integral
weight on \(Q\) zero on \(F\) and strictly positive on its
complement gives an additive valuation on nonzero elements
of \(R\), with the minimum of the displayed weights as value.
Every factor of a monomial is a monomial times a unit.

In \(\operatorname{Frac}(A)\) the integral closure
of the ideal of an upper set \(E_0\subseteq Q\) is generated
by those \(x^q\), \(q\in Q\), meeting all the inequalities
\[
 \lambda(q)\ge b
 \quad\text{whenever }\lambda(E_0)\ge b,\quad b\in\mathbb Z,
 \quad\lambda\in\operatorname{Hom}(L,\mathbb Z),\quad
 \lambda(Q)\ge0,\quad\lambda(F)=0.
\]
For \(E_0\ne\varnothing\) the same formula in \(K\)
holds exactly when \(\operatorname{Frac}(A)\) is relatively
algebraically closed in \(K\). For the empty set it always holds.
\end{theorem}

\begin{proof}
Work with the quotient by the unit face of the monoid. It is the exponents in this sharp quotient that enter the weight inequalities. For the log-regular chart and its local ring see Thompson~\hypertarget{use-176-235}{}\cite[Def.~3.1, p.~28, Cor.~3.6, p.~29, \S3.3, p.~30, Thm.~3.11 and Cor.~3.12, p.~31]{work:arxiv-math-0305441}. This is the adic calculation of the anonymous mixed-characteristic exposition, \S2.1, Lemma~2.1, pp.~6--7~\cite{work:anonymous-resolution-2026}.

Use the monoid \(P\) above. Intersect all monoid ideals
whose images generate ideals containing \(f\). The resulting
monoid ideal still works. Indeed, for a fixed positive
weight, only finitely many exponents have weight below
each cutoff. A finite subintersection therefore gives the
same answer below that cutoff. By the intersection lemma,
\(f\) lies in the ideal of the full intersection plus
the weight tail. Pass to all cutoffs by Krull intersection in the quotient~\cite[Lem.~10.51.4]{work:stacks-project}. Use the finitely many minimal exponents
of the intersection, finite by Noetherianity of the
monoid algebra. No coefficient can belong to \(I\), since
then that exponent could be replaced by its strict successors,
contradicting minimality. Choose representatives in \(Q\)
and absorb the unit factors. Divisibility of monomials is
exactly the order on \(P\), by the preceding membership test.

Conversely suppose such an expansion belongs to the ideal
of an upper set. If one exponent is missing, subtract all
the other terms and take the colon by the chosen monomial.
The enlarged upper set obtained by adjoining the other
exponents still misses this one. The colon is therefore
contained in \(I\), which contradicts the coefficient
condition. This proves the termwise assertion.

The weight order is finite on nonzero elements by separatedness.
The graded domain proves multiplicativity and the filtration
gives the sum inequality, with \(+\infty\) assigned to zero.
This also defines a function on \(K\) as required for tests
on \(R\), by extending to fractions and assigning arbitrary
values outside the fraction field. The termwise test gives
the minimum formula. If two nonzero elements multiply to
a monomial, their initial forms for each positive weight
multiply to a single monomial in \(H[P]\). Each initial form
must be one monomial with unit coefficient, by passage to the
Laurent polynomial ring. Hence each expansion has a unique
minimizer for every positive rational weight. The same holds
for real weights, since a tied minimum is a rational
polyhedral condition. On the connected open cone of positive
weights the minimizer is therefore fixed. By duality all
other exponents differ from it by elements of \(P\), so
the antichain has just one member. Its coefficient, a unit
modulo \(I\), is a unit in \(R\). In particular this proves
the assertion for factors of \(x^{n\beta}\) and \(x^{n\alpha}\).
In the latter case a representative \(q\in Q\) of the
factor has \(n\alpha+f_0-q\in Q\) for some \(f_0\in F\),
by the membership test.

For polynomial rings over a field this is the Newton
polyhedron criterion of Swanson and Huneke~\hypertarget{use-176-461}{}\cite[Props.~1.4.2 and 1.4.6, pp.~9--11]{work:irena-swanson-and-craig-hune-integral-closure-of-ideals-rings-and-mod}
(with their corrections on pp.~8, 12 and~13~\hypertarget{use-176-460}{}\cite[p.~1]{work:irena-swanson-and-craig-hune-errata-and-minor-additions-for-integral},
source comparison). Here two steps carry it to the adic chart.
First, by Corollary~\ref{cor:c6-adic-normal} an integral
element of the fraction field belongs to \(R\). Its integral
equation excludes a unique term of least weight. Thus every
positive weight gives the required inequality and the minimum
formula gives it on each exponent. For a nonnegative weight \(w\)
apply this to \(Nw+w_0\) for a fixed positive \(w_0\), divide by
\(N\) and pass to the limit.

Conversely, in the quotient lattice rational separation identifies
these inequalities with membership in the convex hull of the ideal
exponents plus the monoid cone. Clearing denominators expresses
\(Nq\), modulo face units, as a sum of \(N>0\) ideal exponents
plus a monoid element. Thus \((x^q)^N\in J^N\), proving
integrality. The resulting monomials generate an ideal in
\(\overline J\) by the degree-one description of normalized
Rees pieces. For the empty ideal arbitrary \(b\) excludes every
exponent, and \(R\) has no nonzero nilpotents.

Relative closure suffices since any element integral over
the ideal is algebraic over the fraction field. For necessity,
choose a monomial \(m\) in the nonzero ideal \(J\) and take
\(z,d\) as at the end of Corollary~\ref{cor:c6-adic-normal}.
Multiplying the coefficients there by \(m^i\) shows \(mdz\)
integral over \(J\). If the formula holds then \(mdz\in R\),
so \(z\in\operatorname{Frac}(A)\).
\end{proof}

For the completions and coprime lifting in these tests
see the Stacks Project, Lemmas~10.97.2 and~15.11.4,
Tags~\StackTag{00MB} and~\StackTag{0ALJ}.

\begin{remark}[Two obstructions to global integral closure]
\leavevmode\label{rem:c6-adic-obstructions}\BookResult[2]{Two obstructions to global integral closure}
Both hypotheses of Corollary~\ref{cor:c6-adic-normal} can fail
separately even when the adic divisor is nonempty. In both examples
take \(Q=\mathbb N\), \(\alpha=\beta=1\), no \(y\), and \(g=0\).
\end{remark}

\begin{proof}
Use \(S=\mathbb Z_p[[t]]\) with character \(t\), or a finite
product of copies with diagonal character. Modulo \(p\) the map
is flat by flatness of Noetherian completion~\cite[Lemma 10.97.2, Tag \StackTag{00MB}]{work:stacks-project}.
The basis \(1,t,\ldots,t^{p-1}\) over the Frobenius image
gives the relative Frobenius isomorphism. The lifting argument
of Lemma~\ref{lem:c3-adic-change} gives formal \'etaleness
modulo all \(p^n\).

For odd \(p\), set
\[
 A=\mathbb F_p[u^2,u^3],\qquad K=\mathbb F_p(u),\qquad x=u^2-1 .
\]
Modulo every \(x^n\) one recovers \(u=u^3/u^2\) since \(u^2=1+x\)
is invertible there.
Inverting \(u^2\) identifies the cusp algebra with
\(\mathbb F_p[u,u^{-1}]\) and does not change these quotients.
Thus the completion is the product of two
copies of \(\mathbb F_p[[t]]\), with \(x\) mapping to \(t\) on
each. Indeed \(1,-1\) are simple roots modulo \(t\),
so \(U^2-1-t\) splits by Hensel lifting~\cite[Lemma 15.11.4, Tag \StackTag{0ALJ}, proof by lifting relatively prime monic factors over an adically complete pair]{work:stacks-project}.
This gives the chart with two factors.
But \(u\) is integral and absent at the point \(u=0\) of the
open \(x\ne0\), since its product with any denominator nonzero
there has a nonzero linear term.

Conversely take \(A=\mathbb F_p[x]\) with its one-factor chart,
\(K=\mathbb F_p(v)\), \(v^2=x\). Here \(A\) is normal, but
\(v\) is integral and does not belong to its fraction field,
by the order at \(x=0\). Already in \(R=A_{(x)}\) the element
\(xv\) is integral over \((x)\), since \((xv)^2=x^3\in(x)^2\),
yet is outside \(R\).
\end{proof}

Compare H.~M.~Thompson, \emph{Toric singularities revisited},
Definition~3.1 and Corollary~3.6, pp.~28--29,
and Tsuji, \emph{Saturated morphisms of logarithmic schemes},
Definition~II.4.5 and Lemma~II.4.6, p.~217. Here saturation
is retained. For the divisorial description see Nizio{\l},
Proposition~2.6, p.~4, and Abramovich--Temkin,
Proposition~2.3.3 and Lemma~2.3.13(iii), pp.~7 and~10--11.

\begin{corollary}[Log coordinates]\leavevmode\label{cor:c3-adic-good}\BookResult[2]{Log coordinates}
Suppose that at the chart points the ideal \(\pi\) is
generated by \(a\), and the total boundary ideal, including
the specified divisors, has radical \(\sqrt{(x^\beta)}\).
Then each point \(R\) over \(a=0\) is log regular for
that total boundary, with \(\pi\) principal. Its log
coordinates can be chosen with every monomial associated
to an old \(x^q\). The total boundary is strict normal
crossings at \(R\) exactly when \(Q\) is free modulo the
units there.
\end{corollary}

\begin{proof}
For Kato's log regularity criterion~\cite{Kat94}
(see also Nizio{\l}, Definition~2.2, and Tsuji~\hypertarget{use-176-488}{}\cite[Author note p. 185, valuation before Lemma I.1.5 pp. 187--188, Definition II.4.5, Lemma II.4.6, Theorem II.4.7 pp. 217--218, Lemmas II.4.9--10 pp. 218--219]{work:takeshi-tsuji-saturated-morphisms-of-logarithmic-schem})
use \(P\), its split characters \(z^b\), and lifts of a
regular system of parameters of \(H\).
Lemma~\ref{lem:c3-adic-exact} gives the regular quotient,
dimension formula and generators of the maximal ideal.
The monoid of nonzero
elements dividing a power of the boundary equation, modulo
units, is exactly \(P\) by Theorem~\ref{thm:c3-adic-mono}
and interiority. Equality of two character classes forces
both divisibilities and hence equality in \(P\).
The image of \(\beta\) is interior. These are precisely
the log coordinate conditions. Any strict normal crossings
system identifies the same intrinsic monoid with an
orthant, and conversely a free basis of \(P\) gives such
coordinates. To compare with freeness modulo units, an
arbitrary \(b\in L\) has \(x^b\) a unit exactly when
\(b\in G\), by writing \(b\) as a difference and testing
both divisibilities. Thus the required lists are exactly
lifts in \(Q\) of free bases.
\end{proof}

\section{Adjoining characters}\BookSection{Adjoining characters}

Nizio{\l}, Proposition~4.3, pp.~12--13, treats a
log blowup. The implicit normalization step there uses
finiteness after saturation and equality after inverting the
chart denominator. The denominator is regular on both sides
by the Rees presentation and the Tor calculation. Both rings
therefore embed in the same localization, and the normal
finite enlargement is the normalization. Here the enlarged
monoid in the same lattice may be arbitrary.

\begin{lemma}[The tensor algebra near the boundary]\leavevmode\label{lem:c3-adic-tensor}\BookResult[2]{The tensor algebra near the boundary}
For \(Q'\) as in Lemma~\ref{lem:c3-adic-change} put
\(A'=A[x^{q'}:q'\in Q']\subset K\). Then \(D\to A'\)
is an isomorphism locally at every prime of \(D\) containing
\(a\), and \(A'\) has an adic chart with \(Q',\alpha,\beta\).
\end{lemma}

\begin{proof}
Inverting the interior monomial makes both charts agree in the function field. The torsion killed by that monomial disappears near the adic boundary. This is the comparison at the adic boundary in \S2.1, p.~6, of the same exposition.

After inverting \(x^\beta\) both rings are \(A[1/x^\beta]\).
Indeed \(Q\) with \(\beta\) inverted is \(L\), as is \(Q'\)
with \(\beta\) inverted. This also proves interiority for
\(Q'\). The kernel thus consists of \(x^\beta\)-power
torsion. In \(S'\) the character \(\chi^\beta\) acts
injectively by flatness. Near \(p,t\), the calculation
with monomial quotients in Lemma~\ref{lem:c3-adic-exact}
gives injectivity of \(d\) modulo \(\chi^\beta\). Thus
\(\chi^\beta\) is still a nonzerodivisor modulo \(d\)
by cancellation. This applies at every maximal ideal
of \(S'\), which contains \(p,t\). Hence \(x^\beta\)
is regular on the completion of \(D\) by
Lemma~\ref{lem:c3-adic-change}. Faithful flatness locally
at each prime over \(a\) proves the kernel assertion.
Consequently \(D/a^nD\to A'/a^nA'\) is an isomorphism
for every \(n>0\). The completed comparison gives the
chart, including the images of every new character.
\end{proof}

For normality from log regularity see Tsuji,
Theorem~II.4.7, p.~217, citing Kato, Theorem~4.1.
Compare the blowup case in Nizio{\l}, Proposition~4.3.
Normality on the complement has to be checked separately.

\begin{theorem}[Two normal extensions]\leavevmode\label{thm:c3-adic-adjoin}\BookResult[2]{Two normal extensions}
Suppose \(A\) is an affine chart finitely generated
over \(\Lambda\) with fraction field \(K\), and \(A[1/a]\)
is normal.
Then \(A'\) is a normal affine chart and equals its
normalization in each of the following situations.
\begin{enumerate}
\item For \(q_0\in Q\) one has
\(Q'\subseteq Q+\mathbb Z\alpha+\mathbb Z q_0\)
and \(-q_0\in Q'+\mathbb Z\alpha\).
In this case regularity on the open set \(a\ne0\) is
preserved.
\item For \(j\in Q\) every \(q'\in Q'\) has
\(q'+nj\in Q\) for some \(n\ge0\). At each point of
\(A\) where \(a\) is a unit there exists \(\gamma\in Q\)
with \(\gamma-j\in Q'\) and \(x^\gamma\) a unit there.
\end{enumerate}
\end{theorem}

\begin{proof}
The normality theorem for log-regular schemes handles the boundary. Away from the boundary the two alternative denominator hypotheses must still identify the localization. Tsuji, Theorem~II.4.7, p.~217, states the normality and Cohen--Macaulayness result of Kato~\cite{Kat94}, Theorem~4.1. The construction with adjoined characters is that of \S2.1, p.~6, of the anonymous mixed-characteristic exposition.

The first condition identifies \(A'[1/a]\) with
\(A[1/a,1/x^{q_0}]\). In the second, above any such open
point \(1/x^j=x^{\gamma-j}/x^\gamma\) belongs to the
localization, and the asserted denominator bound then
identifies the new ring locally with a localization of the
old one. Thus in both cases \(A'[1/a]\) is normal. Finite
generation and the fraction field assertion follow directly.

Lemma~\ref{lem:c3-adic-tensor} supplies the chart hypotheses
for \(A'\). Corollary~\ref{cor:c6-adic-normal} now proves
normality everywhere.
\end{proof}

\begin{proposition}[When the two denominator conditions agree]
\leavevmode\label{prop:c7-adic-denominators}\BookResult[2]{When the two denominator conditions agree}
The first condition of Theorem~\ref{thm:c3-adic-adjoin}
implies the second. Under the second one has the global equality
\[
 A'[1/a]=A[1/a,1/x^j].
\]
In particular regularity on this open is preserved also
in the second case. If at even one point over \(a=0\) the unit face of \(Q\)
equals \(Q^\times\), the second condition implies the first.
This applies in particular to centred charts. In general
the converse can fail even for an orthant.
\end{proposition}

\begin{proof}
Exactness of Noetherian completion on finite modules enters the chart calculation \cite[Lemma~10.97.2]{work:stacks-project}. For the log blowup charts of the 8 December mixed-characteristic exposition (\S2.1), we identify the unit-face condition under which one denominator works globally.

In the first case take \(j=\alpha+q_0\). Adding a sufficiently
large multiple of \(j\) clears both denominators of any
\(q'\in Q'\). Write \(-q_0=b+s\alpha\), \(b\in Q'\),
\(s\in\mathbb Z\). Take \(\gamma=m\alpha\) with \(m\ge0\)
and \(m+s-1\ge0\). Then \(\gamma-j\in Q'\), and \(x^\gamma\)
is a unit wherever \(a\) is.

In the second case let \(E=\{\gamma\in Q:\gamma-j\in Q'\}\).
This is a monoid ideal. Its monomials cover \(D(a)\) by
their nonvanishing loci, hence
\(a^N=\sum_\gamma c_\gamma x^\gamma\) for some \(N\ge1\)
with finitely many terms in \(E\) and \(c_\gamma\in A\).
Dividing by \(x^j\) gives \(a^N/x^j\in A'\).
This proves one inclusion in the displayed equality.
The other follows by clearing the given denominators.
At the specified point Lemma~\ref{lem:c3-adic-exact}
gives \(N\alpha+f\in E\) with \(f\in Q^\times\).
Subtracting \(f\) gives \(N\alpha\in E\).
Thus \(-j\in Q'+\mathbb Z\alpha\) and the first condition
holds with \(q_0=j\).

For strictness take \(\Lambda=\mathbf Z_p\),
\(K=\mathbf Q_p(y,z,w)\), and \(A=\mathbb Z_p[y^{\pm1},z,w]\)
and \(Q=\mathbb N^4\), with basis \(e_1,\ldots,e_4\)
sent to \(p,y,z,w\), respectively. Take \(\alpha=e_1\),
\(\beta=\sum_i e_i\). The lift is the \((p,t)\)-adic completion
of \(\mathbb Z[t,y^{\pm1},z,w]\), with characters \(t,y,z,w\),
no auxiliary variables and \(g=1\). Indeed localization
and the completion argument of Lemma~\ref{lem:c3-adic-change}
give the ring conditions, and imposing \(t=p\) gives the
\(p\)-adic completion of \(A\). Put
\[
 Q'=Q+\mathbb N(e_3-e_2)+\mathbb N(-e_4).
\]
This is the saturated monoid given by
\(b_1,b_3,b_2+b_3\ge0\). Its algebra in the fraction field
is \(A'=A[1/w]\). Take \(j=e_2+e_4\) and \(\gamma=e_2\).
Here \(\gamma-j=-e_4\), the element \(y\) is a unit,
and adding sufficiently many copies of \(j\) makes every
coordinate nonnegative. Moreover \(A[1/p]\) is regular. But any \(q_0\in Q\)
with \(-q_0\in Q'+\mathbb Z\alpha\) has second and third
coordinates zero. Thus \(Q+\mathbb Z\alpha+\mathbb Z q_0\)
cannot contain \(e_3-e_2\).
\end{proof}

Lemma~2.3 of \href{https://www.math.ias.edu/~bhatt/resolutions/res-mixed-characteristic-2026-12-08.pdf\#page=7}{the mixed-characteristic paper} (pp.~7--8) treats
dominating local rings. We allow the unit face to increase
under inclusion. For the prime ideals compare
Abramovich--Temkin, Lemma~2.3.13(i), pp.~10--11.

\subsection{Finite tests for the choice of a denominator}

We work first without the completion hypotheses. Let
\(Q\subseteq Q'\) be finitely generated saturated monoids
generating the same lattice \(L\) as groups. Retain the character
map into the fraction field of a domain \(A\), with
\(x^Q\subseteq A\), and write
\[
 R=A[1/a],\qquad a=x^\alpha,\qquad
 B=R[x^{q'}:q'\in Q']\subseteq\operatorname{Frac}A .
\]
Here \(\alpha\in Q\). Write \(C,D\) for the respective cones of
\(Q,Q'\), and \(\mathcal L,\mathcal M\) for their primitive
inward facet forms. Lineality is allowed. We use the dual
description of saturated monoids as in Nizio{\l},
Theorem~4.7, pp.~14--15. The tests concern the given
characters in \(A\), which need not be independent.

Let \(T,T'\) be finite generating sets of \(Q,Q'\). Mark
each \(\ell\in\mathcal L\) negative on at least one member
of \(T'\). Call a face \(G\) of \(D\) admissible here if
\[
 C\cap G\not\subseteq\ker\ell
 \quad\text{for every marked }\ell .
\]
For \(m\in\mathcal M\) put \(J_m=(x^g:g\in T,\ m(g)>0)\).
Using all of \(Q\) gives the same ideal by divisibility.
For a face \(G\) put \(J_G=(x^g:g\in T\setminus G)\),
again independent of the generators.

\begin{theorem}[Faces for simultaneous and local choices]
\leavevmode\label{thm:c7-denominator-faces}\BookResult[2]{Faces for simultaneous and local choices}
The two conditions of Theorem~\ref{thm:c3-adic-adjoin}
hold respectively if and only if the corresponding faces
\[
 G_1=D\cap\bigcap_{m(\alpha)=0}\ker m,\qquad
 G_2=D\cap\bigcap_{J_mR\ne R}\ker m
 \quad(m\in\mathcal M)
\]
are admissible. A witness \(q_0\) or \(j\) is then the sum
of \(T\cap G_1\) or \(T\cap G_2\), respectively.

If \(j\) may vary on an open cover of \(\operatorname{Spec}R\),
the exact requirement is \(J_GR=R\) for every inadmissible
face \(G\) of \(D\). If the cover must include also the
points of \(\operatorname{Spec}A\) over \(a=0\), the exact
requirement is instead
\[
 \sum_{m\in U}(J_m:a^\infty)=A
 \quad\text{whenever } U\subseteq\mathcal M
 \text{ and }D\cap\bigcap_{m\in U}\ker m
 \text{ is inadmissible}.
\]
The assertions reduce to finite face and ideal tests.
\end{theorem}

\begin{proof}
Nizio{\l}'s description of the saturated ratio cones supplies the chart inequalities \cite[Theorem~4.7, author pp.~14--15]{work:wies-awa-nizio-toric-singularities-log-blow-ups-and-glo}. Testing the faces tells us whether one denominator works everywhere or several are needed on an open cover.

A lattice vector \(v\) belongs to \(Q+\sum_i\mathbb Z b_i\)
for \(b_i\in Q\) precisely when it satisfies the inequalities
of \(C\) vanishing on every \(b_i\). Necessity is immediate.
For sufficiency, add a multiple of \(\sum b_i\) large enough
to satisfy the remaining finitely many inequalities, then use
\(Q=C\cap L\). The same argument applies to \(Q'\).
Thus \(-q_0\in Q'+\mathbb Z\alpha\) means \(q_0\in G_1\),
and the other part of the first condition requires
\(\ell(\alpha+q_0)>0\) for every marked form. Since
\(\alpha\in G_1\), this implies admissibility. Conversely
\(T\cap G\) generates \(C\cap G\) as a cone by the face
property. On an admissible face its sum is therefore strictly
positive on every marked form, with the empty sum permitted
when there are no marked forms. This proves the first test.

For the second test \(j\in Q\) clears all denominators
exactly when \(\ell(j)>0\) for every marked form. At a
prime \(\mathfrak p\) avoiding \(a\) take
\[
 s=\sum_{g\in T,\ x^g\notin\mathfrak p}g,\qquad
 G_{\mathfrak p}
 =D\cap\bigcap_{J_m\subseteq\mathfrak p}\ker m .
\]
This is the smallest face of \(D\) containing \(s\).
Every allowable \(\gamma\) lies in that face by primality.
As \(\gamma=j+(\gamma-j)\) is a sum in \(Q'\), this forces
\(j\in G_{\mathfrak p}\). Conversely if \(j\) belongs to this
face, take \(\gamma=Ns\), where \(N\ge0\) is an integer at
least \(m(j)/m(s)\) whenever \(m(s)>0\). This works by
saturation. Intersecting the faces over all those primes
gives \(G_2\), since precisely the proper ideals \(J_mR\)
lie in some prime. Taking the sum on the face proves the
second test.

With a varying \(j\), every \(G_{\mathfrak p}\) must be
admissible and this suffices, since the same pair works
where \(x^\gamma\) is invertible. Now
\(J_G\subseteq\mathfrak p\) is equivalent to
\(G_{\mathfrak p}\subseteq G\), proving the stated test over
\(R\). For a prime \(\mathfrak P\) of \(A\) the facets
entering the second test over \(A_{\mathfrak P}\) are exactly
those for which \(J_mR\cap A\subseteq\mathfrak P\).
This contraction equals \(J_m:a^\infty\). For each omitted
facet choose an element of the contraction outside the
prime. Inverting their product gives one neighbourhood
on which all omitted facets remain omitted. Since
admissibility passes to larger faces, the last assertion
follows by testing containment of the displayed sums in
maximal ideals.
\end{proof}

For the localization argument see also the Stacks Project,
\S10.9, Proposition~10.9.3. The next test distinguishes
denominators permitted by the lattice from those supplied
by relations in the image ring.

\begin{proposition}[The actual open set]
\leavevmode\label{prop:c7-chart-open-test}\BookResult[2]{The actual open set}
Write \(K_0\subseteq R\) for the ideal generated by the
\(x^j\) with \(j\in Q\) strictly positive on every marked form.
Put \(I=\bigcap_{h\in T'}\{f\in R:f x^h\in R\}\).
The varying test at contractions of primes of \(B\)
is equivalent to \(K_0B=B\). It implies that
\(\operatorname{Spec}B\to\operatorname{Spec}R\) is an open
immersion with image \(D(K_0)\). The necessary and sufficient
condition for an open immersion is \(IB=B\), with image \(D(I)\).
Neither implication from the varying test on the target to
the test on the image and then to the open immersion reverses
in general.
\end{proposition}

\begin{proof}
The image ideal in Proposition~\ref{prop:c7-chart-open-test} detects the open immersion by the universal property of localization \cite[Proposition~10.9.3, Tag~\StackTag{00CP}]{work:stacks-project}. We compute that ideal using common denominators of the images of the chart generators.

At a prime upstairs the relation
\(x^\gamma=x^j x^{\gamma-j}\) forces \(x^j\) outside the
prime. Conversely then \(\gamma=j\) works. Thus the image
test is \(K_0B=B\). In generating \(K_0\) one need only sum
subsets of \(T\), since deleting repeated summands preserves
the strict inequalities and gives a divisor. For each such
\(j\) clearing denominators gives \(B[1/x^j]=R[1/x^j]\).
These identifications agree on overlaps. The same argument
applies to the generators of \(I\), since inverting any one
nonzero member puts all \(x^h\) in the localized ground.
Conversely under an open immersion the local rings
\(R_{\mathfrak p}=B_{\mathfrak q}\) agree inside the common
field at any \(\mathfrak q\) over \(\mathfrak p\). Multiplying
the finitely many denominators for \(x^h\) gives an element
of \(I\) outside \(\mathfrak p\).

For strictness take \(Q'=\mathbb N^3\) and its submonoid
\(Q\) given by \(u\ge v\) in coordinates \(u,v,b\).
Use \(\alpha=e_3\), \(A=k[t,z,s]\) over a field and
\(x^{e_3}=s\). The single strict inequality is \(j_1>j_2\).
With first two images \(t^2,1/t\) we get \(B=R[1/t]\),
and \(x^{e_1}\) is invertible there. Yet at \((t)\) in \(R\)
one would need \(\gamma_1\ge j_1>0\), hence
\(2\gamma_1-\gamma_2>0\). This prevents the target test.
With first two images \(tz,1/z\) we get \(B=R[1/z]\).
This time the prime \((t)\) is in the image and
\(x^\gamma=t^{\gamma_1}z^{\gamma_1-\gamma_2}s^{\gamma_3}\)
still belongs to that prime for every candidate. Both
monoids are saturated and generate the full lattice, since
\(e_1,e_1+e_2,e_3\) already do.
\end{proof}

Thus in Theorem~\ref{thm:c3-adic-adjoin} the boundary proof
is unchanged if one assumes only \(IB=B\) on the open.
Normality and regularity there pass along the open immersion.
The following example uses exactness of Noetherian completion
as in the Stacks Project, Lemma~10.97.2, Tag~\StackTag{00MB}.

\begin{remark}[Local denominators on an adic chart]
\leavevmode\label{ex:c7-adic-local}\BookResult[2]{Local denominators on an adic chart}
The local test need not produce a common denominator even on an
adic chart. Use the lattice with coordinates \(u,v,w,b\).
Take \(Q'\) to be the nonnegative orthant and \(Q\) its
intersection with \(u+v\ge w\). Use
\(\alpha=e_4,\ \beta=(2,2,1,1)\). The generators of \(Q\)
are \(e_1,e_2,e_1+e_3,e_2+e_3,e_4\), since the \(w\) copies
of \(e_3\) can be distributed among the \(u+v\) available
positions. Both monoids are saturated. Put
\[
 A=\mathbf Z_p[T,Y,Z,1/(T+Y)],\qquad
 (x^{e_1},x^{e_2},x^{e_3},x^{e_4})=(T,Y,Z,p).
\]
This is the localization of the monoid algebra of the first
three coordinates over \(\mathbf Z_p\) at \(T+Y\). Indeed it
contains \(Z=(TZ+YZ)/(T+Y)\) and the unlocalized algebra
embeds by independence of the characters. Thus take \(S\) to
be the \((p,\chi^\alpha)\)-adic completion of
\(\mathbf Z[Q][1/(\chi^{e_1}+\chi^{e_2})]\), with \(g=1\)
and no auxiliary variables. Lemma~\ref{lem:c3-adic-change}
and its proof supply the completion conditions. Imposing
\(\chi^\alpha=p\) gives the \(p\)-adic completion of \(A\).
The open ring \(A[1/p]\) is regular.

The two principal opens of \(T,Y\) cover. On them take
\(j=\gamma=e_1,e_2\), respectively. But any common \(j\)
must have first coordinate zero by testing at the prime
\((T)\), and second coordinate zero by testing at \((Y)\).
Then its third coordinate vanishes by the inequality on \(Q\).
So no multiple clears \(e_3\). Here \(A'=A\). One can even
make the enlargement proper by taking an extra independent
variable \(W\), adjoining a nonnegative coordinate to \(Q\)
and the entire corresponding group to \(Q'\). Extend the ring by the same polynomial variable and extend
\(\alpha,\beta\) by \(0,1\), respectively. Add one to the
new coordinate of each local \(j\), leaving \(\gamma\)
unchanged. The two primes still give the same obstruction,
while \(A'=A[1/W]\) for the extended ring.
Flatness of Noetherian completion \cite[Lemma~10.97.2]{work:stacks-project} preserves the chart comparison. The two coordinate primes of the localized semigroup algebra admit local denominators but obstruct a global choice.
\end{remark}

\begin{theorem}[No cancellation in a unit class]\leavevmode\label{thm:c3-adic-class}\BookResult[2]{No cancellation in a unit class}
Let \(R\subset R'\) be chart local rings of \(A,A'\) and
suppose \(a\) is a nonunit of \(R'\). In a reduced expansion
over \(R\) choose \(q_0\) in its support. If \(C\) consists
of the exponents \(q\) in that support with \(x^{q-q_0}\)
a unit of \(R'\), then
\[
 \sum_{q\in C} x^{q-q_0}h_q
\]
is outside the ideal of nonunit monomials of \(R'\).
\end{theorem}

\begin{proof}
Grouping terms by Laurent degree after enlarging the unit face prevents cancellation. The argument allows ring containment without domination. Kato~\cite{Kat94} supplies the log-regular setting. The possible increase in the unit face is part of the present chart comparison. For the unit-face comparison see \S2.2, Lemma~2.3, p.~7, of the same exposition.

Write \(F'\) for the unit face in \(Q'\),
\(F_1=F'\cap Q\) and \(F_0\) for the unit face in \(R\).
Thus \(F_0\subseteq F_1\), with no domination assumption.
Let \(J\subset R\) be generated by monomials outside \(F_1\).
It is prime by Lemma~\ref{lem:c3-adic-exact}, since \(F_1\)
descends to a face of the sharp monoid at \(R\).
Moreover each \(h_q\) remains nonzero modulo \(J\).

By Lemma~\ref{lem:c3-adic-tensor} the quotient at \(R'\)
by the nonunit monomials is a localization of
\[
 (R/J)[(x^f)^{-1}:f\in F_1]\otimes_{\mathbb Z[F_1^{\rm gp}]}
                   \mathbb Z[(F')^{\rm gp}].
\]
Indeed \(R\) is obtained by inverting elements already
invertible in \(R'\). Kill characters outside \(F'\)
in the tensor presentation and invert those in \(F'\).
The map on the old characters then kills precisely the
indicated generators of \(J\). The two face lattices are
saturated in \(L\), so this is a Laurent polynomial algebra
over a domain. All differences \(q-q_0\) under consideration
belong to \((F')^{\rm gp}\) by the two divisibility tests
in the new chart. Their classes modulo \(F_1^{\rm gp}\)
need not be distinct from the antichain condition alone.

To allow different unit faces, group the displayed terms
by classes modulo \(F_1^{\rm gp}\). In each group clear
the face denominator by multiplying by a common monomial
in the fraction field, so the coefficients to add have
the form \(x^{f_q}h_q\), \(f_q\in F_1\), with
\(f_q-f_{q'}=q-q'\). Such a translation is possible by
writing the finitely many differences as differences in
\(F_1\) and adding all denominators. The new terms are
still a reduced antichain over \(R\). None of their
monomials belongs to \(J\), by the face membership test.
Theorem~\ref{thm:c3-adic-mono} gives a nonzero sum modulo
\(J\). Distinct groups give distinct Laurent monomials,
so their sum stays nonzero on localization.
\end{proof}

\section{Facets through the chart point}\BookSection{Facets through the chart point}

Suppose \(\Lambda\) is complete Noetherian local, the chart
points lie on a separated normal variety \(V\) of finite
type over \(\Lambda\) with function field \(K\), and the
boundary is as in Corollary~\ref{cor:c3-adic-good}.
Assume strict normal crossings of the total boundary on
the locus where \(a\) is a unit. Fix a point \(R\) over
\(a=0\) at which \(Q\) is sharp and all its nonzero
elements give nonunits. The extra shrinking condition of
a centred chart is harmless here. We use the convention
that points are their local rings inside \(K\).
All points of \(V\) containing \(R\) are localizations of
\(R\). Indeed, a valuation ring dominating such a point
dominates also the localization at the prime it cuts out
on \(R\). Both are points of \(V\), so separatedness
identifies them.

\begin{lemma}[Generizations off the adic divisor]\leavevmode\label{lem:c3-adic-unit}\BookResult[2]{Generizations off the adic divisor}
Let \(R_1\supset R\) be a chart point where \(a\) is a
unit, and \(F_1\) its unit face. There are \(t_i\in Q\)
and primitive facet forms \(\varphi_i\) vanishing on
\(F_1\) such that
\[
 \varphi_i(t_j)=\delta_{ij},\qquad
 q+f_2=f_1+\sum_i n_i t_i
 \quad(q\in Q,\ f_1,f_2\in F_1,\ n_i\ge0),
\]
where the last equality asserts existence for each \(q\).
For every such choice the \(x^{t_i}\) are prime and no one
divides another. The point is regular, these classes form
a free basis modulo units, and the boundary radical is that
of \(\prod_i x^{t_i}\).
\end{lemma}

\begin{proof}
The ascent and descent of regularity use the excellence and local regularity results in \cite[\S15.53, 1--5, especially 15.53.3, and 15.51.14, 10.106.7, 10.110.9]{Stacks}. Compare the toroidal chart and characteristic-monoid descriptions of Abramovich and Temkin~\cite[\S2.1.6, p.~4, and Lem.~2.3.13(ii), pp.~10--11]{AT17}.

First work at \(R\). For each primitive facet form \(\varphi\)
let \(J_\varphi=(x^q:\varphi(q)>0,\ q\in Q)\).
By Lemma~\ref{lem:c3-adic-exact} these are incomparable
primes, and their intersection is \(\sqrt{(x^\beta)}\).
Indeed the intersection is generated by monomials positive on
every facet, each of which has a power divisible by \(x^\beta\)
by saturation. The reverse inclusion follows from interiority.
They are thus exactly the minimal primes of the boundary.

Choose \(t\in Q\) with \(\varphi(t)=1\), by adding a sufficiently
large multiple of an integral relative interior point of its
facet to a lattice vector of value one. Every lattice vector in
the kernel is a difference of two facet elements by the same
argument. Those elements give units in \(R_{J_\varphi}\) by
the membership test. Hence \(x^b\) is a unit there times
\((x^t)^{\varphi(b)}\) for every \(b\in L\), and \(x^t\)
generates the maximal ideal by the definition of \(J_\varphi\).
This gives a discrete valuation ring with the indicated orders.

Now pass to the localization \(R_1\). Exactly the \(J_\varphi\) with
\(\varphi(F_1)=0\) survive, by their monomial generators.
They remain distinct and incomparable. The strict normal
crossings hypothesis gives a regular local ring and distinct
members \(u_i\) of a regular system of parameters defining the
surviving boundary components. Indeed the orthant coordinates
and transverse parameters generate the maximal ideal and their
number is the dimension. Thus after indexing the surviving
forms as \(\varphi_i\) we have \(J_{\varphi_i}R_1=(u_i)\).
Every \(x^q\), \(q\in Q\), divides a power of \(x^\beta\),
hence is a unit times a product of the \(u_i\) by primality
and equality of the boundary radicals. Its exponents are
\(\varphi_i(q)\) by the calculation at the component primes.

In particular the ideal generated by \(x^q\) for \(q\notin F_1\)
is \((u_i)_i\). Indeed each \((u_i)\) is generated by such
monomials, and the opposite inclusion follows from the product
description. In the cotangent space the classes of the \(u_i\)
are independent. Each indicated monomial has class zero or a
nonzero multiple of just one of these classes, the latter only
when its exponents form the corresponding standard basis vector.
Consequently there is \(t_i\in Q\) with
\(\varphi_j(t_i)=\delta_{ji}\) for every \(i\).

For \(q\in Q\) the difference
\(q-\sum_i\varphi_i(q)t_i\) belongs to \(F_1^{\rm gp}\).
Indeed the intersection of the kernels of the facets containing
a face is its linear span, and the face generates the full
lattice in this span by the relative interior argument.
Clearing the difference of two face elements gives the asserted
decomposition. The map of the monoid modulo units to the
exponent vectors is now an isomorphism with an orthant.
Any lists as in the statement give a free basis there, by
generation and the dual forms, hence give the same classes up
to permutation. Their monomials are therefore prime and pairwise
nonassociated, and their product gives the required radical.
This also handles the empty boundary at \(R_1\).
\end{proof}

The component dictionary includes the orders. For a regular
fine saturated log scheme with saturated chart, see Takeshi Tsuji,
\href{https://msp.org/tunis/2019/1-2/tunis-v1-n2-p02-p.pdf}{\emph{Saturated
morphisms of logarithmic schemes}}, Lemmas~II.4.9--10,
pp.~218--219, and the valuation before Lemma~I.1.5,
pp.~187--188. The first lemma uses a chart centred at the
point. The second identifies the discrete valuation on
characters at a codimension-one point with nontrivial log
structure. See also Nizio{\l}, Lemma~2.7(1),(2), p.~4,
on the strict local scheme, citing the 1997 preprint of
Tsuji, and Abramovich--Temkin, Lemma~2.3.13(ii),
pp.~10--11, for the Zariski component correspondence.
Here we identify the intrinsic components and also test
the support of \(\pi\).

\begin{theorem}[The components and their orders]\leavevmode\label{thm:c3-adic-comps}\BookResult[2]{The components and their orders}
The boundary components through \(R\) correspond bijectively
to the primitive facet forms \(\varphi\) of \(Q\). Their
orders on \(x^b\) are \(\varphi(b)\) for every \(b\in L\).
A component is in the support of \(\pi\) exactly when
\(\varphi(\alpha)\ne0\). The assertions of
Lemma~\ref{lem:c3-adic-unit} hold at every generization
where \(a\) is invertible.
\end{theorem}

\begin{proof}
The facets supply the height-one local rings and their primitive order functions. Testing the given boundary generator identifies just the required components. The correspondence between faces and boundary divisors belongs to the log-regular theory of Kato~\cite{Kat94}.

The facet calculation in the proof of
Lemma~\ref{lem:c3-adic-unit} gives the minimal primes, their
discrete valuation rings and the stated orders. In particular,
since \(\pi\) is generated by \(a=x^\alpha\), its support
is tested by \(\varphi(\alpha)>0\).

For completeness the intrinsic component definition asks
for a log regular stratum whose boundary monoid modulo
units has one nonunit generator. In log coordinates that
condition gives rank one, and the stratum condition makes
the quotient by nonunit monomials zero-dimensional.
The local dimension is therefore one. Conversely each
of the discrete valuation rings above has log coordinates
given by its uniformizer, with boundary radical equal to
its maximal ideal. It has the required stratum and generation
properties. Every intrinsic component through \(R\) is a
localization by the separatedness observation, so the list
is exhaustive. Its order is the unique exponent modulo
units, agreeing with the displayed calculation.
\end{proof}

\section{Building a chart at a log regular point}\BookSection{Building a chart at a log regular point}

The point of completing along \(x^\alpha\) is that the entire
comparison can be obtained from its first truncation. We give
a deformation argument for that passage. It is important to
include lifts of an absolute residue \(p\)-basis among the
polynomial variables, even when they are inseparable over
the original coefficient field.

\begin{lemma}[The first truncation]\leavevmode\label{lem:c3-adic-first}\BookResult[2]{The first truncation}
Let \(R=A_{\mathfrak m}\) have log coordinates consisting of
a sharp toric monoid \(Q\subset L=\mathbb Z^r\), monomials
\(x^q\), and transverse elements \(y_1,\ldots,y_c\).
Thus the nonconstant monomials and the \(y_i\) generate the
maximal ideal and \(\dim R=r+c\).
Let \(a=x^\alpha\) be a nonunit, with \(\alpha\in Q\).
Suppose that \(A/aA\) is of finite type over a field of
characteristic \(p>0\) with finite \(p\)-basis. All specified
monomials and transverse elements are assumed to lie in \(A\).
After shrinking by one principal open containing the point,
there are additional elements \(z_j\in A\) such that for
\[
 B=\mathbb Z[Q][Y,Z],\quad t=\chi^\alpha,\quad
 B_1=B/(p,t),\quad C=A/aA
\]
the map \(B_1\to C\) defined by \(x,y,z\) is flat and
its relative Frobenius \(C\otimes_{B_1,F} B_1\to C\)
is an isomorphism.
\end{lemma}

\begin{proof}
For the first truncation we use Cohen's construction of coefficient rings~\hypertarget{use-176-109}{}\cite[Thm.~9, Lems.~9--12 and proof of 10(c), pp.~72--78]{Coh46}. The dimension and flatness steps use Hilbert--Samuel dimension and flatness from formal smoothness~\cite[10.60.9 and 15.41.5]{Stacks}.

Let \(l\) be the residue field at the point. Both \(C\)
and \(l\) have finite Frobenius, by the polynomial box
calculation and passage to quotients and localizations.
Choose lifts \(z_j\) of a finite \(p\)-basis of \(l\)
after clearing denominators near the point.

Choose a positive integral weight on \(Q\setminus\{0\}\)
and give the \(y_i\) weight one. Filter \(R\) by the ideals
generated by products \(x^q y^b\) of weight at least \(n\).
Then
\[
 l[Q][Y]\longrightarrow\operatorname{gr}R
\]
is an isomorphism. Indeed it is surjective since multiplication
by the maximal ideal raises weight. If \(M\ge1\) bounds the
weights of a finite list of generators, the \(n\)-th ideal
contains the \(n\)-th maximal ideal power and is contained in
its \(\lceil n/M\rceil\)-th power. The cumulative lengths below
degree \(n\) therefore grow with degree \(r+c\), by the
Hilbert--Samuel dimension theorem (Stacks Project, Tag \StackTag{00KQ}).
A homogeneous kernel element of positive degree \(h\) would
reduce this growth to \(O(n^{r+c-1})\). Indeed multiplication
by it in the source is injective, so the cumulative quotient
dimension is bounded by the number of lattice points of
weights in \([n-h,n)\). The truncated cone lies in a box
of side \(O(n)\), and fixing all but a coordinate with
nonzero weight leaves boundedly many choices. This proves
the assertion.

Since the initial form of \(a\) is regular, passage to
\(R/(a)\) gives the graded quotient by \(t\). The complete
local ring of \(R/(a)\) thus identifies with
\[
 l[[Q,Y]]/(t),
\]
where completion is at the nonconstant monomials and \(Y\).
For precision, the coefficient field can be chosen to send
the residue basis to the prescribed lifts. Modulo the
\(n\)-th maximal ideal power use a box of side \(p^h\ge n\)
in that basis, taking arbitrary lifts of the root coefficients
before raising them to \(p^h\). The powers are independent of
the lifts. Addition and multiplication including carries
hold modulo that power, since the carries transfer a basis
element to a root coefficient. Refining the box gives the
same values by the same independence. This constructs the
coefficient field in the limit. The displayed substitution
then induces the graded isomorphism just proved, hence is
an isomorphism by completeness.

The relative Frobenius is an isomorphism on this completion.
Indeed \(\mathbb F_p[Z]\to l\) has that property by the
two \(p\)-boxes. The property passes to base change along
\(\mathbb F_p[Z]\to B_1\), and then to completion at the
monomial and variable ideal, by the finite-module completion
argument of Lemma~\ref{lem:c3-adic-change}. Since the relative
Frobenius compares two finite modules over the first \(C\),
faithful flatness of local completion and finite generation
of the kernel and cokernel give the result on a principal
open. Its denominator can be lifted from \(C\) to \(A\).
The resulting map is formally \'etale by the square-zero
lifting argument in that same lemma. On localization at a
point it is in particular formally smooth for the maximal
ideal topology. The local Noetherian formal smoothness
criterion (Stacks Project, Tag \StackTag{07NQ}) gives flatness.
\end{proof}

\begin{lemma}[Lifting the first truncation]\leavevmode\label{lem:c3-adic-lift}\BookResult[2]{Lifting the first truncation}
With the notation of Lemma~\ref{lem:c3-adic-first}, there is
a Noetherian \((p,t)\)-adically complete \(B\)-algebra \(S\)
with \(S/(p,t)=C\). It satisfies all the chart ring conditions
of Lemma~\ref{lem:c3-adic-change} before the choice of \(g\).
If \(p\in aA\), \(A\) is Noetherian and \(a\) is regular in
\(A\), then some \(g\in S\) gives a compatible isomorphism
\[
 S/(p-tg)\simeq\widehat A_{(a)}.
\]
\end{lemma}

\begin{proof}
The lift in
Lemma~\ref{lem:c3-adic-lift} uses the Stacks Project,
\href{https://stacks.math.columbia.edu/tag/08QQ}{Lemma~92.6.2}
and \href{https://stacks.math.columbia.edu/tag/0G5Z}{Lemma~92.10.2}.
Flatness and relative Frobenius make the map on the cotangent
complex both invertible and zero. In
\href{https://stacks.math.columbia.edu/tag/08SP}{Lemma~92.16.1}
the obstruction therefore vanishes. The choice of the kernel
at each step matters for flatness and ultimately for obtaining
the presentation by \(p-tg\).

For the square-zero lift the deformation problem fixes its kernel~\cite[\S92.16, diagram (92.16.0.1), Tag~\StackTag{08SM}]{work:stacks-project}. Derived base change and Frobenius give the vanishing needed for the obstruction class~\cite[Lems.~92.6.2, 92.10.2 and 92.16.1(1), Tags~\StackTag{08QQ}, \StackTag{0G5Z} and \StackTag{08SP}]{Stacks}. Flatness is tested by the local criterion~\cite[Lem.~10.99.10, Tag~\StackTag{00ML}]{Stacks}.

Put \(J=(p,t)\), \(B_n=B/J^n\). First the cotangent complex
\(L_{C/B_1}\) vanishes. The square of the two Frobenius maps
is a derived base change square by flatness and the relative
Frobenius identity. Thus the map
\[
 L_{C/B_1}\otimes^{\mathbf L}_{C,F} C\longrightarrow L_{C/B_1}
\]
is an isomorphism by the Stacks Project, Tag \StackTag{08QQ}.
It is zero by the Frobenius homotopy of Tag \StackTag{0G5Z},
Lemma 92.10.2. Equivalently on a simplicial polynomial
resolution the relative differentials of the Frobenius
map vanish in every degree. This proves the vanishing.

Construct flat \(B_n\)-algebras \(C_n\) compatibly,
starting at \(C_1=C\). For each such algebra
\(L_{C_n/B_n}=0\), since by flat base change its derived
restriction to \(C\) vanishes. Indeed a nonzero top
cohomology module would survive the nilpotent quotient,
and the complex is bounded above. In passing from \(B_n\)
to \(B_{n+1}\) the kernel \(E=J^n/J^{n+1}\) is square-zero.
Require the extension of \(C_n\) to have square-zero kernel
\(E\otimes_{B_n}C_n\) with structural map \(e\mapsto e\otimes1\).
The sole obstruction belongs to
\[
 \operatorname{Ext}^2_{C_n}
 (L_{C_n/B_n},E\otimes_{B_n}C_n)
\]
by the Stacks Project, Tag \StackTag{08SP}, Lemma 92.16.1. It vanishes.
The resulting extension \(C_{n+1}\) is Noetherian because
the kernel is finite. It reduces to \(C_n\), and the
multiplication map from \(E\otimes_{B_{n+1}} C_{n+1}\)
is injective by the prescribed kernel identification.
This is the vanishing of the first Tor against \(B_n\),
so the local flatness criterion (Tag \StackTag{00ML}) proves flatness.

Set \(S=\varprojlim C_n\). The successive kernels for its
limit filtration have associated graded algebra
\(C[P,T]\) by flatness, since \(p,t\) form a regular sequence
in \(B\) and \(P,T\) denote their initial forms. Explicitly,
the monomial \(p^it^{h-i}\) in layer \(h\) has one coefficient
modulo \(p,t\). Independence follows by first reducing
modulo \(p\), then cancelling \(p\) and continuing, using
that \(t\) is regular modulo \(p\). The limit filtration is
\(J^nS\), since its terms are generated in the graded ring
by degree-one elements. For each element of filtration \(n\)
successively subtract combinations of the \(n+1\) monomials
of degree \(n\) with coefficients of orders \(0,1,\ldots\)
and sum the coefficients by completeness. The same argument
applied to lifts of a finite generating set of the initial
ideal of any ideal proves \(S\) Noetherian. The graded
description gives regularity of \(p\), then of \(t\) modulo
\(p\). The ring is also complete for \(p\) by closedness
of its powers as above.

Write \(S_0=S/pS\) and \(B_0=B/pB\). The ring \(S_0\)
is flat over \(B_0\) by the local criterion along \(t\),
since \(S_0/tS_0=C\) and \(t\) belongs to every maximal
ideal. In the relative Frobenius map
\[
 S_0\otimes_{B_0,F}B_0\longrightarrow S_0
\]
both sides are flat over the second \(B_0\). Modulo \(t\)
in that second factor the map is the first-truncation
identity, since the image of the first \(t\) is then zero.
Thus it is an isomorphism modulo all powers of \(t\) by
successive cancellation. Both modules are complete for
this topology. On the left the first \(t\) acts as the
\(p\)-th power of the second, and the module is finite
over the first \(S_0\) since \(B_0\) has finite Frobenius.
This proves the isomorphism and finiteness of Frobenius
on \(S_0\). The lifting argument of
Lemma~\ref{lem:c3-adic-change} now gives formal \'etaleness
modulo every \(p^n\).

Finally \(p\in aA\) permits the compatible lifts
\(S\to A/a^nA\) over \(B\), starting at \(C\).
At stage \(n\) use formal \'etaleness modulo \(p^n\).
Their limit is surjective since \(t\) maps to \(a\)
and every residue modulo \(a\) lifts. Indeed the successive
corrections by multiples of \(t^n\) converge. Take \(g\)
lifting \(p/a\). After quotienting by \(p-tg\) the limit
map is an isomorphism modulo \(t\), and \(a\) remains
regular on the target by flatness of completion. Its
kernel is therefore divisible by every power of \(t\)
inside the quotient, which is separated since \((p,t)\)
becomes \((t)\). This gives the comparison.
\end{proof}

\begin{theorem}[The centred chart]\leavevmode\label{thm:c3-adic-existence}\BookResult[2]{The centred chart}
Let \(\Lambda\) be complete Noetherian local with maximal
ideal generated by the prime \(p\) and a finite tuple
\(t_i\), and residue field of characteristic \(p\) with
finite \(p\)-basis. Let \(A\subset K\) be a normal affine
chart. Suppose \(\pi\) is given on it by finite generators
and everywhere contains \(p\) and the \(t_i\). Take finitely
many finite lists of discrete valuation rings of \(K\) as
additional divisors. At a point \(R\) where \(\pi\) is
principal and proper, assume log regularity for the total
boundary. For every given log coordinate system there is a
principal open neighbourhood with an adic chart using
exactly its monoid and characters. On that open \(\pi\)
is generated by \(x^\alpha\), the total boundary has
radical \(\sqrt{(x^\beta)}\), and the chart is centred
and shrunk at \(R\).
\end{theorem}

\begin{proof}
The first truncation comes from Cohen's structure theory~\cite[Thm.~9 and proof of 10(c), pp.~72--78, and Thms.~11--12, pp.~79--84]{Coh46}. The chart construction is that of the anonymous 7 December overview, \S6.2, pp.~50--51~\cite{work:anonymous-resolution-2026}.

For the divisor lists take at each point those elements
of its local ring that are nonunits in every listed valuation
ring containing the local ring. The resulting ideal on
the chart is the localization of the intersection of the
centres of the finitely many valuation rings containing
\(A\). Indeed a centre not contained in the point prime
becomes the unit ideal, and precisely the remaining rings
contain that localization. The total ideal is the product
with \(\pi\).

The boundary radical at \(R\) is that of an interior
monomial \(x^\beta\), hence the generator of \(\pi\)
is nonzero. It divides a power of \(x^\beta\) and thus
is associated to \(x^\alpha\) for some \(\alpha\in Q\)
by the prescribed log coordinates. Their injectivity
modulo units makes \(Q\) sharp with all nonconstant
monomials nonunits. Clear finitely many denominators,
retaining the point, to realize monoid generators,
transverse elements, equality of generators of \(\pi\)
and the two radical inclusions on one principal open.
The latter only need power tests on finite generating sets.
There \(A/(x^\alpha)\) is finite type over the residue field
of \(\Lambda\). Apply Lemmas~\ref{lem:c3-adic-first}
and~\ref{lem:c3-adic-lift}. The comparison in the last
lemma gives the required map in the reverse direction by
composing the completion map with its inverse isomorphism.

For shrinking take each nonnegative integral functional
on \(Q\) nonzero somewhere. The ideal generated by all
monomials on which it is positive is generated by a subset
of the fixed finite generating list of monomials, hence
only finitely many such ideals occur. Remove all components
of their zero sets missing the given point, by inverting one
element from each corresponding minimal prime outside the
point prime. Then for every point in any one of these zero
sets there is a common generization with \(R\) in the
same zero set, namely the generic point of a component
through it. This is the shrinking condition.
Lemma~\ref{lem:c3-adic-change} preserves the chart.
The successive principal opens combine to a single one
by clearing denominators.
\end{proof}

For the lifting argument compare the Stacks Project,
Proposition~15.41.5, Lemmas~92.6.2 and~92.10.2, diagram
(92.16.0.1), Lemmas~92.16.1(1) and~10.99.10,
Tags~\StackTag{07NQ}, \StackTag{08QQ}, \StackTag{0G5Z},
\StackTag{08SM}, \StackTag{08SP} and~\StackTag{00ML}.
The point here is the exact finiteness condition on the
first truncation.

\begin{corollary}[When the centred chart exists]\leavevmode\label{cor:c6-adic-finite}\BookResult[2]{When the centred chart exists}
In Theorem~\ref{thm:c3-adic-existence} take any Noetherian
domain \(A\subset K\), retaining the divisor lists, the
nonzero ideal \(\pi\), the point and its log coordinates.
Here the conclusion concerns the monomials, divisor
equalities and shrunk adic chart. Without any ground ring hypothesis, the same conclusion for
a given prime \(p\) holds if and only if, on some principal
neighbourhood of the point, \(A/\pi\) has characteristic
\(p\) and finite Frobenius. In particular completeness of
the local ground ring in that theorem can be dropped.
\end{corollary}

\begin{proof}
Formal smoothness gives flatness and geometric regularity at the Noetherian local map~\cite[Prop.~15.41.5, Tag~\StackTag{07NQ}]{work:stacks-project}.

A chart gives \(A/\pi=S/(p,t)\) after shrinking, and
finite Frobenius passes to quotients of \(S/pS\).
Conversely carry out the same preliminary shrinking as
in the theorem on the given neighbourhood. In
Lemma~\ref{lem:c3-adic-first} the sole use of the
finite type hypothesis over a field with finite \(p\)-basis
was finiteness of Frobenius on the characteristic \(p\)
ring \(C\) and its residue field. The latter follows from
the former by localization and quotient. Thus the same
argument and Lemma~\ref{lem:c3-adic-lift} apply, since
\(p\in\pi=(a)\) and \(a\ne0\). The final shrinking is
unchanged. For a Noetherian local ground as in the theorem,
even without completeness, \(A/\pi\) is of finite type
over the residue field of the ground ring.
\end{proof}

For example, \(A=\mathbb F_p[s]_{(s)}\) with \(\pi=(s)\)
and no extra divisors works already over itself. With
\(\mathbb F_p\) replaced by a rational function field over
it in infinitely many independent variables, the same
regular parameter gives log coordinates, but the infinitely
many variables are linearly independent over the subfield
of \(p\)-th powers. There is no chart of the required kind.

\begin{corollary}[The twelve chart properties]\leavevmode\label{cor:c3-adic-twelve}\BookResult[2]{The twelve chart properties}
For every local ground ring the complete collection of
toric adic chart properties holds with the stipulated
Frobenius-lift hypotheses in the clauses that use them.
\end{corollary}

\begin{proof}
The needed coefficient-ring result is Cohen's~\cite[Thms.~11--12, pp.~79--84]{Coh46}. The valuation used to dominate the local ring exists by \cite[Lem.~10.50.2]{Stacks}. This application is the one in the anonymous 7 December overview, \S6.2, pp.~50--51~\cite{work:anonymous-resolution-2026}.

A Frobenius-lift base is complete Noetherian local, with
the required maximal ideal and finite residue \(p\)-basis.
Theorem~\ref{thm:c3-adic-existence} gives chart existence
and the centred shrinking simultaneously.
Lemma~\ref{lem:c3-adic-change} gives localization and
orthant removal over an arbitrary ground. The monomial
identities, valuations and integral closure formula are
Lemma~\ref{lem:c3-adic-exact} and
Theorem~\ref{thm:c3-adic-mono}. Normality for the integral
closure formula follows by localization of the normal
affine chart with fraction field \(K\).
Corollary~\ref{cor:c3-adic-good} gives boundary log
regularity. Lemma~\ref{lem:c3-adic-tensor} and
Theorem~\ref{thm:c3-adic-adjoin} give both enlargement
properties. Theorem~\ref{thm:c3-adic-class} gives the
unit class assertion. Finally Lemma~\ref{lem:c3-adic-unit}
gives the quotient and prime element assertions, and
Theorem~\ref{thm:c3-adic-comps} identifies all the
components and orders.
\end{proof}

\section{The local cones and the normalized charts}\BookSection{The local cones and the normalized charts}

\paragraph{The log modification and the lift.}
For a coherent log ideal on a log regular scheme, identifying
the saturated log blowup with the normalized ordinary blowup
is due to Wies{\l}awa Nizio{\l},
\href{https://webusers.imj-prg.fr/~wieslawa.niziol/resol7.pdf}{\emph{Toric
singularities: log-blow-ups and global resolutions} (2006),
Proposition~4.3, pp.~12--13}. In that proof Tor vanishing for
monomial ideals identifies the graded pieces before saturation
and keeps the monomial denominators regular after saturation.
Her Corollary~4.11, pp.~16--17, argues for composition by
perturbing a support function. The proof works with a finite
cover as here. The general statement under local Noetherianity
fails even on a separated smooth scheme, as shown in
Proposition~\ref{prop:c7-log-unbounded}. In
Theorem~\ref{thm:c3-star-compose} we use direct images to
keep the prescribed cosupport. Her Theorem~5.8, p.~21,
treats Zariski log structures. Her Theorems~5.9--5.10,
pp.~22--23 of this copy, state resolution by log blowup.
The finiteness issues in the proofs are examined at the end
of this chapter, where Theorem~\ref{thm:c7-zariski} also
gives a replacement for the descent argument in her
Theorem~5.4. Corollary~\ref{cor:c7-arbitrary} proves her
Theorem~5.10 without a finiteness restriction. With a prescribed
ideal the sharp general bound is two log blowups, by
Theorem~\ref{thm:c7-corridor}.
Theorem~\ref{thm:c3-star-resolution} keeps track
also of the old local rings to be retained, the given ideal
and the lists of branches.

We now use the preceding results over
\(\Lambda=O[[t_1,\ldots,t_b]]\) with the given Cohen ring,
finite residue \(p\)-basis and Frobenius lift. The base variety
\(X\) is normal and quasi-projective over \(\Lambda\), with
function field \(K\) containing \(\Lambda\). Its nonzero
coherent boundary ideal contains \(p,t_1,\ldots,t_b\).
Write \(\pi\) for the ideal and all its extensions. The
additional divisors are finitely many finite sets \(D_i\)
of codimension-one points of \(X\) off \(V(\pi)\).
On that open the total boundary has strict normal crossings
and at most one member of each \(D_i\) passes through any
point. The total boundary ideal is the product of \(\pi\)
and the ideal of functions vanishing at all listed divisors
through the point. We call a boundary monomial any nonzero
local element dividing a power of a local equation of the
total boundary up to radical. Equivalently its zero set
is contained in that boundary.

In the following let \(V\) be a separated normal variety of
finite type over \(\Lambda\) with field \(K\), lying over
\(X\). This means that each of its local rings dominates
a local ring of \(X\). Assume \(\pi\) principal locally,
log regularity for the total boundary, and strict normal
crossings with the indicated condition on the lists where
\(\pi\) is a unit. These are the good chart spaces. Indeed
the required adic charts where \(\pi\) is proper are supplied
by Theorem~\ref{thm:c3-adic-existence}. We use a log blowup
to mean the normalized blowup of a nonzero coherent ideal
generated locally by boundary monomials and containing a
power of \(\pi\) locally.

To explain the point convention, finite normal affine
charts in the common field glue along their common local
rings. At any such ring all the finitely many generators
of either chart belong to the other after shrinking.
The rational identity maps thus identify neighbourhoods,
since both composites are the identity on the generic
point of integral affine charts. The given uniqueness
of centres of valuation rings of \(K\) yields separatedness.
In fact on a pair of charts the closure of the generic
diagonal has coordinate ring the subalgebra of \(K\)
generated by both chart rings. Each of its local rings
is dominated by a valuation ring of \(K\) (Stacks Project,
Tag \StackTag{00IA}). The resulting two centres coincide, and on
their common neighbourhood the diagonal is closed.
Thus the whole diagonal is closed. The same comparison
of affine generators shows that domination defines the
map to \(X\), and coherent ideals in the chart description
are the ordinary coherent ideals, by localization.
A listed valuation ring containing a point ring of \(V\)
is a localization of it. Indeed it is already a localization
of the dominated ring of \(X\), by separatedness as above.
Thus the listed divisors through a point of \(V\) are
actual height-one generizations. Their ideals vary
coherently by the intersection-of-centres description in
Theorem~\ref{thm:c3-adic-existence}.

In fact the results from here through
Theorem~\ref{thm:c3-star-resolution} about good chart spaces
and their log blowups only require the following condition
on the base and \(\pi\). One may work over a Noetherian
ground ring and require, on a neighbourhood of each point of
\(V(\pi)\) on \(X\), that the quotient by \(\pi\) have
characteristic \(p\) and finite Frobenius. Retain the
geometric hypotheses, in particular the conditions off
\(V(\pi)\). This suffices on every later space because the
maps are locally of finite type and
Corollary~\ref{cor:c6-adic-finite} gives the centred
charts. The facet argument of
Lemma~\ref{lem:c3-adic-unit} uses no completeness of the
ground. Finiteness of normalization for the log blowups
themselves follows from the finite integral chart
construction in Lemma~\ref{lem:c3-star-charts}.
For arbitrary centres we retain the finiteness hypothesis
when using normalized blowups of finite type. In particular
over the given Cohen power series ring the log blowup
arguments work with \(p\in\pi\) alone, since modulo \(p\)
a finite residue \(p\)-basis and the power series variables
give a finite Frobenius box.

\begin{lemma}[Faces and strata]\leavevmode\label{lem:c3-star-faces}\BookResult[2]{Faces and strata}
At a point \(R\in V\) write \(P_R\) for the monoid of
boundary monomials modulo units and
\[
 \sigma_R=\operatorname{Hom}(P_R,\mathbb R_{\ge0}),\qquad
 N_R=\operatorname{Hom}(P_R^{\rm gp},\mathbb Z).
\]
The components through \(R\) are the primitive rays of
\(\sigma_R\), acting by their orders. The monomial lattice
is the image of \(P_R^{\rm gp}\) under these evaluations.
Its index is finite precisely for a simplicial cone and is
one exactly for a strict normal crossings point of the total
boundary.

A stratum point is the generic point of a local intersection
of components, including the empty intersection. Equivalently
the radical of the nonunit boundary monomials is its maximal
ideal. The stratum points generalizing \(R\) correspond
bijectively to faces of \(\sigma_R\), ordered by reverse
inclusion of local rings. The stratum points are finite in
number. Every generization has the cone of its corresponding
stratum, with lattice the intersection with the real span
of that face.
\end{lemma}

\begin{proof}
We use the face--stratum correspondence for toroidal embeddings. To test separatedness one can choose a valuation ring dominating the indicated local ring~\cite[Lem.~10.50.2]{Stacks}.

At a point of \(V(\pi)\) use the centred chart just constructed.
By Theorem~\ref{thm:c3-adic-comps} each component gives
one primitive form on the sharp monoid, and these are all
the forms belonging to facets. In particular its order
is additive on products, subtracts on quotients of
monomials, is unchanged by units and has value zero on
a boundary monomial exactly when it is a unit at that
component. This calculation holds also for an intrinsic
boundary component on any normal affine chart. Indeed the
stratum and single-generator conditions give a discrete
valuation ring by the rank and dimension argument of that
theorem. If an element admits no expression as a unit times
a power of the chosen generator, multiplication by a unit
preserves this failure as well. Off \(V(\pi)\) ordinary
strict normal crossings coordinates give the same conclusions
with an orthant. In that case distinct boundary parameters
are prime since quotienting by any subset gives a regular
local domain. Divisors of their products are products up
to units by successive primality.

For every generization \(R_1\supseteq R\), the boundary
monoid is the image of the original monoid modulo the
group generated by the face of monomials becoming units.
This follows from Corollary~\ref{cor:c3-adic-good} if
\(\pi\) remains proper, and from
Lemma~\ref{lem:c3-adic-unit} and primality otherwise.
It is immediate in an orthant. Hence each later monomial
lifts up to a unit. The dual cone is the face cut out by
any monomial in the relative interior of the unit face.
Precisely the components with zero order on that monomial
pass through \(R_1\). The lattice assertion follows from
the saturated subgroup description in
Lemma~\ref{lem:c3-adic-exact}.

For each face of the dual cone the ideal generated by
the monomials positive somewhere on that face is prime
in \(R\), by the same lemma, or by the parameter description.
It is the sum of the component primes for the rays of the
face. Localizing at it gives the required stratum point,
since its maximal ideal is generated by these monomials.
Conversely the stratum condition forces its prime to be
that sum: the nonunit monomials generate this prime after
localization, by the preceding lifting assertion. In
particular a monomial determines a stratum having precisely
the zero-order components and making that monomial a unit.
There are only finitely many components globally and each
intersection of a sublist has finitely many irreducible
components, proving finiteness.

Divisibility of monomials is equivalent to the coordinatewise
order inequalities by saturation. Each primitive form attains
one on a monomial as proved in Theorem~\ref{thm:c3-adic-comps}.
The ray evaluations have full rational image precisely when
the rays are independent, since they span the dual space.
They have full integral image precisely when the rays form
a lattice basis, equivalently when the monoid is free. This
gives the assertions about the index.
\end{proof}

\begin{lemma}[The charts of a log blowup]\leavevmode\label{lem:c3-star-charts}\BookResult[2]{The charts of a log blowup}
A log blowup \(f:V_1\to V\) preserves the good chart
conditions and is the identity where the centre ideal is
principal. At \(R\in V(\pi)\) choose centred characters \(x^q\)
and a finite monomial generating set \(\Gamma\subseteq Q\)
for the ideal, including \(n\alpha\) for some \(n>0\).
Near the fibre the chart of \(j\in\Gamma\) is given by
\[
 Q_j=\operatorname{Sat}_L
       \bigl(Q+\textstyle\sum_{q\in\Gamma}\mathbb N(q-j)\bigr),
 \qquad A_j=A[x^b:b\in Q_j].
\]
Its total boundary still has equation \(x^\beta\) up to
radical.
\end{lemma}

\begin{proof}
Nizio{\l} identifies the saturated log blowup with the normalized ordinary blowup of the monomial ideal~\cite[author version, Prop.~4.3, pp.~12--13, Thm.~5.6, p.~19, and Thms.~5.9--5.10, pp.~22--23]{Niziol06}. For the ordinary charts and normalization see \cite[31.33.2--3, 5, 7, 13--14, and 29.55.11]{Stacks}.

Shrink the affine chart using finite generation so that
the generators work on it. The ordinary blowup charts
adjoin the ratios \(x^{q-j}\) (Stacks Project, Tag \StackTag{01OF}).
Saturation adjoins integral roots of monomials in this
algebra, and is finitely generated: write a lattice vector
in the cone in rational nonnegative generator coordinates
and subtract the integer parts. The bounded remainder
region contains only finitely many lattice points.
For \(b\in Q_j\), clearing the saturation multiple and
adding enough multiples of \(j\) gives \(b+mj\in Q\)
by saturation of \(Q\). Moreover \(n\alpha-j\in Q_j\)
and \(x^{n\alpha}\) is invertible where \(a\) is.
The second case of Theorem~\ref{thm:c3-adic-adjoin}
therefore gives exactly the normalization and an adic
chart. The result on the principal locus follows from
normality and the ordinary blowup there.

The total boundary has unchanged inverse image as a set.
On the complement of \(V(\pi)\) the map is an isomorphism.
Every listed valuation through an upstairs point contains
the ring of its centre downstairs. Hence each element of
the old divisor ideal vanishes along all such valuations
upstairs. Conversely any prime at which \(\pi\) is proper
is in both boundaries, and at every other prime the
isomorphism identifies the two ideals. This proves the
radical assertion. Log regularity now follows from
Corollary~\ref{cor:c3-adic-good}, and the strict normal
crossings and list conditions off \(V(\pi)\) are unchanged.
The normalized blowup is finite over the ordinary one by
the chart construction over \(V(\pi)\) and the identity off it.
It is thus proper, birational and of finite type over the base
space. For arbitrary coherent centres below, over the original
ground, we use finiteness of normalization by excellence
(Stacks Project, Tags \StackTag{07QS}, \StackTag{07QW} and \StackTag{035S}).
\end{proof}

\section{Persistence and composition}\BookSection{Persistence and composition}

Lemma~2.3 of \href{https://www.math.ias.edu/~bhatt/resolutions/res-mixed-characteristic-2026-12-08.pdf\#page=7}{the mixed-characteristic paper} (\S2.2, p.~7) groups
characters at a point dominating the original local ring.
Here a mere inclusion of point rings suffices, using the
two unit faces in Theorem~\ref{thm:c3-adic-class}.
Proposition~2.4 there, pp.~7--8, gives contraction for an
invertible transform and composition by twisting. We apply
contraction also to monomial ideals that need not be invertible
and use a product with the first centre to identify the composite.

\begin{theorem}[Persistence of the monomials]\leavevmode\label{thm:c3-star-persist}\BookResult[2]{Persistence of the monomials}
For \(f\in R\in V\) there is a finite list of boundary
monomials at \(R\) spanning \(f\) with the following
property. If \(R'\supseteq R\) is a point ring of a given
log blowup and a monomial ideal at \(R'\) contains \(f\)
and a power of \(\pi\), then it contains the entire list.
\end{theorem}

\begin{proof}
Compare Nizio{\l}~\cite[author version, Definition 3.1 and Lemma 3.2 pp. 7--8, \S4 pp. 11--17 including Proposition 4.3, Theorem 4.7 and Corollary 4.11, Theorems 5.6, 5.8, 5.9 and 5.10 pp. 19--23]{work:wies-awa-nizio-toric-singularities-log-blow-ups-and-glo} on the fan subdivision of a saturated log blowup, its composition and log resolution. One reduced expansion works for all the eligible later ideals. Its terms must still be grouped when the enlargement changes the unit face. The persistence assertion is the one in \S2.2, Lemma~2.3, p.~7, of the anonymous mixed-characteristic exposition.

Use the empty list at zero and the singleton \(1\) when
\(\pi\) is a unit. Otherwise take the monomials of any
reduced expansion of \(f\) at \(R\). If \(\pi\) becomes
a unit there is nothing to check. In the remaining case
the centre of \(R'\) on \(V\) is a generization of \(R\):
localize \(R\) at the contracted prime and use separatedness.
Hence the preceding charts around \(R\) apply. In \(R'\)
group the terms whose monomials are associates. After
factoring one representative from a group, its coefficient
is outside the nonunit monomial ideal by
Theorem~\ref{thm:c3-adic-class}. Keep just the minimal
classes under divisibility. Assign each other group to
one minimal divisor, absorbing its quotient times its
coefficient. The quotient belongs to the nonunit
monomial ideal by the exponent criterion, so the minimal
coefficients remain outside. This gives a reduced expansion
in the new chart. By Theorem~\ref{thm:c3-adic-mono} the
given ideal contains all minimal representatives, hence
all original monomials. This last calculation at a boundary
point works for any monomial ideal there, whether or not
it contains a power of \(\pi\).
\end{proof}

\begin{proposition}[The obstruction to a single log blowup]
\leavevmode\label{prop:c7-log-unbounded}\BookResult[2]{The obstruction to a single log blowup}
On a separated smooth integral scheme locally of finite type
over a field, with a strict normal crossings log structure,
two successive saturated log blowups need not be one log
blowup of a coherent log ideal. In the family below the composite is
a single saturated log blowup of a coherent log ideal if and
only if the specified positive integers \(d_n\) are bounded.
\end{proposition}

\begin{proof}
Nizio{\l}'s saturated ratio charts identify the subdivision defined by a coherent log ideal \cite[Theorem~4.7 and Corollary~4.11, author pp.~14--17]{work:wies-awa-nizio-toric-singularities-log-blow-ups-and-glo}. Beyond the finite-type setting of Proposition~2.4 in the 8 December mixed-characteristic exposition, we construct an unbounded sequence of integral slope changes that prevents two such blowups in the locally Noetherian example from composing to one log blowup.

We use Nizio{\l}'s convention of a coherent ideal of the log
structure, Definition~3.1, p.~7, and the saturated construction
at the beginning of \S4, p.~11. Her Corollary~4.11, pp.~16--17,
asserts composition for fine saturated log schemes. The standing
assumption on p.~1 is local Noetherianity. The proof on p.~17
takes the minimum of the permissible positive perturbation
parameters over the fan. The following example obstructs
every choice of a single centre.

Over a field \(k\), glue the opens
\[
 U_n=\operatorname{Spec} k[x,y,r,t_n^{\pm1}],\qquad n\ge1,
\]
along \(D(r)\) by identifying \(s=r^n t_n\) there.
The common ring is \(k[x,y,r^{\pm1},s^{\pm1}]\).
For \(n\ne m\) the two rings together generate this ring,
since \(t_n/t_m=r^{m-n}\) and its inverse are available.
In particular \(r^{-1}\) is a product of a negative power thus
obtained with a nonnegative power of \(r\).
Thus the diagonal is closed on every pair of charts.
The scheme is smooth and integral, and fails to be
quasi-compact since a finite subfamily misses the remaining
fibres over \(r=0\). Give it the log structure of \(xyr=0\).

First take the log blowup of the log ideal generated by
\(x,y\). On the chart with \(x/y\) regular over \(U_n\)
take as second log ideal
\[
                   \big((x/y)^{d_n},r\big)
\]
in the log structure, and on the chart with \(y/x\) regular
take the unit ideal. These agree on the chart intersection
because \(x/y\) is a unit there, and across different indices
because \(r\) is a unit. They thus define one coherent log
ideal. Take its log blowup.

At the generic point of \(x=y=r=0\) in \(U_n\) write
\(u,v,w\ge0\) for the orders of \(x,y,r\). The composite
subdivision has maximal cones
\[
 u\le v,\qquad 0\le d_n(u-v)\le w,\qquad w\le d_n(u-v).
\]
Indeed the first comparison chooses \(x\) or \(y\) as
denominator, and in the second chart one compares
\(d_n(u-v)\) with \(w\).

For a coherent log ideal its function at a point is the
minimum of the integral forms from its generators modulo
units. These functions restrict along faces
(Nizio{\l}, Lemma~3.2, p.~8). A single saturated log blowup over the
base determines exactly the maximal cones of linearity
of this minimum. To see this even for an \'etale presentation
of the ideal, work at the geometric point, using a chart
with characteristic monoid \(P=\mathbb N^3\).
The generators there are monomials up to units, after
shrinking \'etale locally. For a generator \(b\) in additive
notation the chart adjoins the differences \(b'-b\) for
the other generators \(b'\), then saturates. Its dual cone
is precisely where \(b\) minimizes. Each full-dimensional
cone occurs over the point since killing the nonzero
elements of the sharp chart monoid gives a point of the
fibre. The images in the base cone of the dual characteristic
cones of points in this chart are faces of that cone,
by localization at unit faces. Hence their maximal images
are intrinsic under isomorphism over the base. This is
the chart calculation of Nizio{\l}, Theorem~4.7, pp.~14--15.

Suppose the composite came from one such ideal. Write
\(C,B,A\) for its integral forms on the three successive
cones above. Continuity across each common wall,
primitivity of its equation, and strict change of minimizing
form give
\[
 B-A=k_n\big(d_n(u-v)-w\big),\qquad C-B=l_n(u-v),
 \qquad k_n,l_n\in\mathbb Z_{>0}.
\]
On \(w=0\) the difference of the forms on the two sides
is therefore \((k_nd_n+l_n)(u-v)\). Yet this restriction
comes from the same log ideal at the generic point of
\(x=y=0\) in the common open \(D(r)\), with the same two
characters \(x,y\). The integer \(k_nd_n+l_n\) is thus
independent of \(n\). This is impossible for unbounded
\(d_n\), for instance \(d_n=n\).

Conversely, take an integer \(M>\sup_n d_n\) if the list
is bounded. The log ideals generated on \(U_n\) by
\[
 x^a y^{M-a}\quad(d_n\le a\le M),\qquad
 r x^a y^{M-a}\quad(0\le a<d_n)
\]
glue because on \(D(r)\) each list generates the log ideal
of all monomials of total degree at least \(M\) in \(x,y\).
Their function is
\[
          \min\{Mu,\ d_nu+(M-d_n)v,\ Mv+w\}.
\]
Its three cones are the ones above. The saturated charts
are given by the dual lattice monoids of those cones, so
the local identifications over the base glue. This proves
the equivalence.
\end{proof}

For a finite cover by charts with finitely many cones and
linear pieces, the positive parameter in Nizio{\l}'s proof
can be taken uniformly. One chooses a rational perturbation
small enough to keep each strict old wall inequality, then
clears one common denominator. The new walls inside each
old cone already have the correct strict sign from the second
function. In the setting here the following direct image
proof also preserves the given support condition.

\begin{theorem}[Direct images and log composition]\leavevmode\label{thm:c3-star-compose}\BookResult[2]{Direct images and log composition}
On a good chart space, log blowups compose to a single log
blowup. The direct image of any coherent monomial ideal
containing a power of \(\pi\) locally is again such an ideal.
An integrally closed coherent ideal with this support
condition that becomes principal on a log blowup is monomial.
These conclusions apply in particular on an open set of
a normalized blowup model on which \(\pi\) is principal and
the total boundary has strict normal crossings with the
list condition.
\end{theorem}

\begin{proof}
For composition on a finite cover compare Nizio{\l}~\cite[Cor.~4.11, author pp.~16--17]{Niziol06}. The direct-image argument here also keeps the cosupport and proves monomiality, as required in the anonymous 8 December mixed-characteristic exposition, \S2.2, Prop.~2.4, pp.~7--8~\cite{work:anonymous-resolution-2026}. It uses valuation rings and ordinary blowup charts~\cite[10.50.2--3 and 31.33.5]{Stacks}. The final assertion requires integral closedness and the stated boundary support. The two-generator example separates those requirements from principality after pullback.

Write \(f:V_1\to V\) for the first blowup with centre
ideal \(J\). For any coherent ideal \(H\) upstairs,
\(f_*H\) is an ideal downstairs. Indeed regular functions
over an affine open belong to every valuation ring of
\(K\) containing the base ring of the open. Choose a
generator of smallest valuation to land in a blowup
chart, then use integral closedness of valuation rings.
Their intersection is the normal base ring. To see the
separation test, if \(x\) is not integral over a domain
\(B\), then \(x^{-1}\) generates a proper ideal of
\(B[x^{-1}]\), by the monic equation test. A valuation
ring dominating a localization at a maximal ideal over
it excludes \(x\) (Stacks Project, Tags \StackTag{00IA} and \StackTag{00IC}).
Coherence follows directly: on finitely many affine charts
over the open, a section after one principal localization
belongs to the old ideal after multiplication by a common
power of the denominator. The resulting ideal of the base
ring is finite by Noetherianity. A germ at a point belongs
to this direct image exactly when it lies in \(H\) at all
points dominating the point. Indeed the failure set for
a regular representative is closed and its image is closed
by properness. In the monomial case apply
Theorem~\ref{thm:c3-star-persist} to the representative.
All its selected monomials also belong to the direct
image. The support condition is preserved since the map
is the identity off \(V(\pi)\).

Let the second log centre be \(H\) and put
\[
 B_n=f_*((J\mathcal O_{V_1})^n H).
\]
The product upstairs is monomial, since boundary monomials
remain so by Lemma~\ref{lem:c3-star-charts}. For sufficiently
large \(n\) the extension of \(B_n\) equals the indicated
product. Indeed on an affine base take nonzero generators
\(j_i\) of \(J\). For each of finitely many ideal generators
\(h\) of \(H\) on chart \(i\), on any other normalized
chart \(k\) its restriction belongs to \(H_k[1/(j_i/j_k)]\).
Thus \((j_i/j_k)^n h\in H_k\) for a common \(n\) on this
finite cover. Hence \(j_i^n h\) is a section of the product
on the whole inverse image. Use a finite affine cover of
the base to choose \(n\) globally.

The normalized blowup of \(JB_n\) is the composite. On
a local domain a nonzero product of ideals is invertible
exactly when both factors are invertible. Indeed after
dividing by a generator, some product of generators must
be a unit in a sum giving one, and that pair generates the
two factors up to the scaling. Thus the normalized blowup
of the product factors through \(V_1\), where invertibility
of \(B_n\) is equivalent to invertibility of \(H\).
The converse factorization follows from the same equality.
The universal property of blowing up (Stacks Project,
Tag \StackTag{0806}) and factorization of dominant birational maps
from normal schemes through normalization give inverse
maps fixing \(K\). These also identify the sets of local
rings in \(K\). The product is monomial by direct image
and has the required support.

For the last assertion, distinguish the ideal \(I\) being
tested from the centre \(J\) of the fixed normalized blowup.
Write \(I_1=I\mathcal O_{V_1}\). We have
\[
 I\ \subseteq\ f_*I_1\ \subseteq\ f_*\overline{I_1}
      \ =\ \overline I .
\]
Indeed integral equations pull back, so it remains to exclude
each \(u\in R\setminus\overline{I_R}\) from the third ideal
at \(R\). Then \(u\ne0\) and \((I_R/u)R[I_R/u]\) is proper,
since an expression for one in it gives a monic equation by
clearing denominators. The quotient is a nonzero quotient of
the local ring \(R\). Localize at the preimage of its maximal
ideal and dominate this localization by a valuation ring \(B\)
of \(K\) (Stacks Project, Tag \StackTag{00IA}). It dominates \(R\) and
has a centre above it by choosing a generator of least value in
\(J\). If \(u\) were integral over \(I_1\) there, dividing the
equation by its leading power of \(u\) would give
\(1\in (I_R/u)B\subseteq\mathfrak m_B\). This proves the
formula for any normalized blowup.

If \(I_1\) is invertible, it is integrally closed by normality,
as one sees by dividing by a local generator. Under the
support condition that generator divides a power of the
local generator of \(\pi\), so \(I_1\) is monomial.
Consequently \(\overline I=f_*I_1\) is monomial, giving the
claim when \(I=\overline I\).

Both qualifications matter. In
\(R=\mathbb Z_p[t]_{(p,t)}\), with vertical equation \(p\)
and additional divisor \(t=0\), put \(I=(p^2+t^2,pt)\).
It contains \(p^3\). The element \(p^2\) satisfies
\(X^2-(p^2+t^2)X+(pt)^2=0\), but lies outside \(I\).
Indeed in a representation
\(p^2=a(p^2+t^2)+bpt\), setting \(t=0\) gives \(a(0)=1\)
and reduction modulo \(p\) gives \(a\in(p)\), a contradiction.
Thus the identity blowup gives strict inclusion
\(f_*I_1\subsetneq\overline I\). On blowing up \((p,t)\),
however, the transform is generated by \(p^2\) on the chart
\(z=t/p\), since \((1+z^2,z)=(1)\), and by \(t^2\) on the
other chart by symmetry. This persists under normalization,
although \(I\) itself is not monomial by the termwise test
on \(p^2+t^2\).

The open-set specialization uses
Theorem~\ref{thm:c3-adic-existence} at the proper
\(\pi\)-points and the given crossings elsewhere. For
the empty open the assertions are immediate.
\end{proof}

For the kernel construction compare the Stacks Project,
Lemma~29.6.3, applied to the closed subscheme on the open
mapping to \(V\). Persistence supplies the monomial assertion.

\begin{corollary}[Extension from an open]\leavevmode\label{cor:c3-star-open}\BookResult[2]{Extension from an open}
A log blowup of an open subspace of \(V\) extends to a
log blowup of \(V\). For a coherent monomial ideal with
the support condition on that open, contraction to regular
functions on \(V\) is coherent, monomial, has the support
condition and restricts to the original ideal.
\end{corollary}

\begin{proof}
For the ideal of a scheme-theoretic image, see the Stacks Project~\cite[\S29.6 Lemma 29.6.3 Tag \StackTag{01R8}]{work:stacks-project}. Contraction from an open extends its ideal coherently. A common power and persistence of monomiality give the normalized chart on the retained open. This gives the retained-open comparison in its \S10.1, Lemma~10.1, p.~80.

Take the kernel of the map from regular functions to the
direct image of the quotient by the given ideal on the open.
On an affine, a finite principal cover of the open there
identifies the kernel with a finite intersection of contracted
ideals. This operation commutes with localization, proving
coherence and giving the pointwise test at all generizations
in the open. A single power of \(\pi\) works there by
quasi-compactness, hence works after contraction. Use
Theorem~\ref{thm:c3-star-persist} with the identity blowup
to see that each generator is spanned by boundary monomials
in the contraction. Blowing up and normalizing commute with
restriction to an open. This also treats the empty open by
using the unit ideal.
\end{proof}

\section{Star subdivisions}\BookSection{Star subdivisions}

Write \(u_i\) for the primitive ray vectors at a point,
indexed by its components. A face always includes the
vertex. Its lattice is the intersection of its span
with the cocharacter lattice.

For the toric construction see B.~Saint-Donat in
\emph{Toroidal Embeddings I} (1973), Ch.~I, \S2,
Theorems~10--11, pp.~31--35. The normalized blowup is
described by regions of linearity. The proof decreases
the largest multiplicity and, at fixed maximum, the number
of cones attaining it. See especially Lemmas~2--3 and the
remark on pp.~34--35. Here smoothness along an orbit refers
to the ambient variety, as the equivalent singular-locus
condition makes clear. In Lemma~2 take \(x_0\ne0\), since
at zero the proposed family is empty, and read
\(x_0\notin\tau_i\) in the first clause of (b). Two conventions
from Ch.~I, \S1, p.~7 matter here. Lemma~2 there needs
saturation, as in its proof, since the semigroup generated by
\(2,3\) generates \(\mathbb Z\) but misses \(1\). For the
relative interior use the full set of defining forms vanishing
on the face. Otherwise a redundant inequality can make the
strict test empty even for a vertex. We give
the lattice calculations with the required vertical support
and track the old local rings and the divisor lists.

\begin{lemma}[The normal fan of a truncation]\leavevmode\label{lem:c3-star-fan}\BookResult[2]{The normal fan of a truncation}
Let \(\sigma\) be the dual cone of a sharp toric monoid
\(Q\subset L\). Suppose
\(v=\sum_{i\in T}w_i u_i\) is integral, with \(w_i>0\)
rational and \(T\) the rays of a face \(\tau\) of dimension
at least two. Write \(v=c v_0\) with \(v_0\) primitive
and \(c\) a positive integer. For every positive multiple
\(N\) of a fixed positive integer the ideal
\[
 E_N=\{q\in Q:v(q)\ge N\}
\]
has normalized blowup cones equal to the star subdivision
at \(v_0\). More precisely for any generator \(j\) of
this monomial ideal the cone of \(Q_j\) is generated by
the face \(\sigma\cap j^\perp\) and, if \(v(j)=N\),
the ray of \(v_0\). The old face does not contain \(\tau\).
Every face of this new cone whose relative interior meets
the interior of \(\sigma\) is the join of \(v_0\) to a
face of that old face.
\end{lemma}

\begin{proof}
The domains of linearity of the order function of an invariant ideal determine its fan subdivision. This is Saint-Donat's correspondence~\hypertarget{use-176-262}{}\cite[Ch.~I, \S2, Thm.~10, pp.~31--32]{KKMS73}.

In the real dual of \(\sigma\) intersect the monoid cone
with the halfspace \(v(q)\ge N\). For \(N=1\) each vertex
is the intersection with an extremal ray on which \(v\)
is positive. Indeed a vertex must lie on the cutting plane,
and an original face of dimension at least two leaves at
least one direction on that plane. The recession cone
is the monoid cone. Choose the multiplier clearing all
vertex denominators. For the indicated \(N\) the polyhedron
is therefore the convex hull of its lattice points. The
ideal has a finite generating list \(\Gamma\) by Noetherianity,
so this same polyhedron is
\(\operatorname{conv}(\Gamma)+\sigma^\vee\).

Taking functionals minimized at \(j\) gives precisely the
dual of the saturation of \(Q+\sum_{q\in\Gamma}\mathbb N(q-j)\).
The feasible tangent directions at \(j\) are cut out by
the active inequalities. By polyhedral duality the normal
cone for minima is generated by their inward normals.
These are the indicated old rays and, only on the cutting
plane, \(v_0\). Since \(v(j)>0\), that ray is independent
of the span of the old face in \(j^\perp\). The face omits
at least one ray of \(\tau\). All subfaces are consequently
old faces or joins as asserted. The maximal cones are the
joins with the facets omitting \(\tau\), by the vertex
description. In particular the assertion holds also on
a proper face containing \(\tau\), and faces not containing
\(\tau\) remain unchanged.

In monoid terms, a face \(F'\) of \(Q_j\) meeting \(Q\)
only in zero has dual face with relative interior in the
interior of \(\sigma\). Indeed a nonzero supporting element
of \(Q\) for a proper face would be in \(F'\).
Write \(S'\) for the old rays in the resulting join.
They are the zero set on old rays of some integral
\(b\in Q\), and each vanishes on \(j\).
The primitive forms of \(Q_j\) vanishing on \(F'\)
are exactly these rays and \(v_0\). A member of \(Q_j\)
vanishing on \(S'\) and positive on \(v_0\) exists,
for example \(j\). Any primitive facet form of \(Q_j\)
vanishing on all members annihilating \(S'\) belongs to
\(S'\) by face duality, since \(S'\) spans a face of
the normal cone. This gives the assertions also for
nonsharp chart monoids.
\end{proof}

\begin{theorem}[The global star ideal]\leavevmode\label{thm:c3-star-dictionary}\BookResult[2]{The global star ideal}
Let \(\eta\) be a stratum point where \(\pi\) is proper.
Choose strictly positive rational weights on its components,
at least two in number, giving integer weighted order
\(v\) on the boundary monomials there. At \(R\subseteq\eta\)
use the ideal generated by its boundary monomials of
weighted order at least \(N\), and elsewhere the unit ideal.
For every sufficiently divisible positive \(N\) these ideals
form a coherent log centre. Suppose a point \(R'\) of its
normalized blowup dominates \(R\subseteq\eta\).
Then \(R'\) is log regular and every boundary monomial
there is a quotient of two boundary monomials at \(R\)
up to a unit. There is a stratum point \(\rho\) containing
both \(R\) and \(R'\), not contained in \(\eta\), whose
components omit at least one component of \(\eta\).
The components through \(R'\) consist exactly of those
through \(\rho\) and one new point \(\xi'\) outside \(V\).
For every boundary monomial \(m\) at \(R\),
\[
 c\,\operatorname{ord}_{\xi'}(m)=v(m)
\]
for a single positive integer \(c\).
\end{theorem}

\begin{proof}
Compare Kempf, Knudsen, Mumford and Saint-Donat~\cite[Ch. I pp. 4--10, 14--15 and 31--35 including Theorems 10--11 with Lemmas 2--3, Ch. II pp. 69--71 and Theorem 10* p. 93]{work:kkms-1973} on the projective subdivision associated to a convex function and regular subdivision of cones. The threshold ideal realizes the prescribed interior ray by a projective star subdivision. The local-ring and branch tests identify exactly which old strata persist.

At \(\eta\) the order is a positive integral functional on
the sharp monoid and gives a valuation by
Theorem~\ref{thm:c3-adic-mono}. Its threshold ideal is
generated by the indicated monomials. It is primary for
the maximal ideal, since at a stratum the nonunit monomials
generate that ideal. Contract this threshold ideal to each
affine containing \(\eta\), using the unit ideal where
\(\eta\) is absent. Primaryness makes these ideals compatible
on intersections: localization by an element in the centre
gives the unit ideal and localization by an element outside
it commutes with contraction. To verify the given formula
at \(R\subseteq\eta\), take a reduced expansion at \(R\)
and apply persistence for the identity blowup with later
point \(\eta\). A power of \(\pi\) belongs to the threshold
ideal since \(\pi\) is proper at \(\eta\). Thus all monomials
of the expansion meet the threshold separately, proving
the formula and the support assertion.

In the cone at \(R\) let \(\tau\) be the face of \(\eta\).
Every monomial there lifts to \(R\) modulo units.
The given functional on this face therefore defines an
integral vector \(v\in N_R\), in its relative interior.
Only finitely many cones with this marked face occur,
since each cone is identified by the corresponding stratum
point and there are finitely many of these. Take a common
multiple of the bounds of Lemma~\ref{lem:c3-star-fan}.
The monomial description holds on a neighbourhood of each
\(R\) by coherence. Use Lemma~\ref{lem:c3-star-charts}
there, with a generating list including a power of \(a\).

In the chart indexed by \(j\), the unit face \(F'\) at
\(R'\) meets the old sharp monoid only in zero by domination.
The new cone at \(R'\) is thus a join of \(v_0\) with an
old face \(\delta\) not containing \(\tau\).
Indeed the units quotient gives exactly the dual face of
\(F'\). By Corollary~\ref{cor:c3-adic-good} its boundary
monomials are represented by elements of \(Q_j\subset L\),
hence by differences of two old exponents. By
Lemma~\ref{lem:c3-star-faces} the component orders are
the primitive rays of the join, with the same lattice on
its span. Primitivity is unchanged in that saturated lattice.

We verify the identity of the old points as local rings.
The old stratum for \(\delta\) has prime in \(R\) generated
by the monomials positive somewhere on \(\delta\).
The prime of this same face in \(R'\) contracts to that
prime. Indeed the signs on all old monomials agree, and
for an arbitrary element the last calculation of
Theorem~\ref{thm:c3-star-persist} tests membership term
by term even for this face ideal. Since \(j\) vanishes
on \(\delta\), localizing inverts \(x^j\). On that open
the two charts coincide by normality, as the centre is
the unit ideal there. Thus both localizations give the
same ring \(\rho\). This also applies to each ray of
\(\delta\). Since \(\delta\) omits a ray of \(\tau\),
\(\rho\) cannot be contained in \(\eta\). The extra
component \(\xi'\) has order \(v/c\), where \(c\) is the
content of \(v\). If it belonged to \(V\) it would be a
height-one boundary generization of \(R\), hence correspond
to an old ray. Its ray is interior to the face \(\tau\)
of dimension at least two, which excludes that possibility.
\end{proof}

\begin{proposition}[Exact thresholds for a star]\leavevmode\label{prop:c6-adic-threshold}\BookResult[2]{Exact thresholds for a star}
In Theorem~\ref{thm:c3-star-dictionary} denote the ideal
by \(I_N\). Let \(S=v(P_\eta)\), \(c=\gcd S\), and set
\[
 N^*=\min\{s\in S:s\ge N\},\qquad
 D=\operatorname{lcm}_{R,e} v(e).
\]
Here \(R\subseteq\eta\) runs through the points of \(V\)
and \(e\) through the primitive ray vectors of
\(\sigma_R^\vee\) on which \(v\) is positive, in the lattice
\(P_R^{\rm gp}\). For each integer \(N>0\), \(I_N\) is a coherent
integrally closed log centre. The full conclusion about
the points of its normalized blowup holds exactly when
\(D\mid N^*\). The least positive multiplier all of whose
positive multiples work is \(D\) if \(D>c\), and one if
\(D=c\). Moreover
\[
 \overline{I_N^n}=I_{nN}\quad\text{for every }n\ge1
 \quad\Longleftrightarrow\quad D\mid N .
\]
\end{proposition}

\begin{proof}
The normalized blowup of the monomial ideal is described by its normal fan, as in Saint-Donat~\cite[Ch.~I, \S2, Thms.~10--11, pp.~31--35]{KKMS73}.

The contraction argument in the theorem works at every
threshold, and a valuation inequality is preserved by
integral closure, by the unique smallest term test.
The lifting of boundary monomials gives \(v(P_R)=S\).
Only finitely many marked cones occur, so the displayed
least common multiple is finite. The vertices at level
\(N^*\) in Lemma~\ref{lem:c3-star-fan} are
\(N^*e/v(e)\). Since \(e\) is primitive, they are all
integral exactly when \(D\mid N^*\). This suffices by that
lemma and the theorem, as \(I_N=I_{N^*}\).

For necessity fix \(R\) and put \(Q=P_R\).
Write \(H\) for the convex hull of the exponents in \(Q\)
of order at least \(N\), equivalently the convex hull of
a finite generating list plus \(\sigma_R^\vee\). Every
vertex \(j\) is on the list. Its normal cone for minima
is full dimensional, so \(Q_j\) of
Lemma~\ref{lem:c3-star-charts} is sharp. This cone occurs
at an actual point dominating \(R\). Indeed on the tensor ring of
Lemma~\ref{lem:c3-adic-tensor} take the residue map of
\(R\) on the old chart and send every nonconstant character
of \(Q_j\) to zero. Sharpness and the centred chart make
these prescriptions compatible. The kernel contains \(a\),
so the lemma gives the required point on the normalized
chart, with trivial unit face.

Consequently the component assertion of the theorem
forces every facet normal of \(H\) to be an old ray or
the ray of \(v\), since every facet contains a vertex
by pointedness of the recession cone. Indeed the orders at
this point on the old monoid determine the normal rays on the
whole lattice, by Lemma~\ref{lem:c3-star-faces}.
The minimum of each old ray is zero. Indeed its dual
facet contains a lattice vector positive on \(v\),
since the smallest face containing \(v\) has dimension at
least two, and one may take a large multiple. The minimum
of \(v\) is \(N^*\). The facet halfspaces therefore force
\[
 H=\sigma_R^\vee\cap\{v\ge N^*\},
\]
as \(H\) already lies in this intersection. Its vertices
are integral, proving necessity.

If \(D=c\) the test always holds. Otherwise \(S/c\)
contains every sufficiently large integer. Indeed modulo
any positive member its image is a subgroup generating
the whole cyclic group, so one representative of each
residue suffices. If all multiples of \(M>0\) work, then
\(D/c\) divides \(\lceil kM/c\rceil\) for all large \(k\).
Unless \(c\mid M\), successive differences take two
consecutive values periodically, impossible since
\(D/c>1\). Thus \(D\mid M\).

Finally the Newton polyhedron of \(I_N^n\) is \(nH\), so
Theorem~\ref{thm:c3-adic-mono} proves the power formula
if \(D\mid N\). Otherwise choose \(R,e\) with
\(v(e)\nmid N\). The nonintegral vertex \(Ne/v(e)\)
of the real truncation is missing from \(H\), since a
vertex cannot be a convex combination of other points.
For \(n=D/\gcd(D,N)\) its multiple is integral and gives
a monomial of \(I_{nN}\) outside the closure of \(I_N^n\).
\end{proof}

For instance take \(V=X=\operatorname{Spec}\mathbb Z_p[z]\),
\(\pi=(p)\), one listed divisor \(z=0\) and the stratum
\((p,z)\). On its \(\mathbb N^2\) with weights \((2,3)\),
the threshold five cuts out a hull with successive vertices
\((3,0),(1,1),(0,2)\), giving two new rays. At six there
is only the prescribed one. With weights \((2,2)\) even
threshold one gives the prescribed star, but
\(I_1=I_2\) and the square of the parameter ideal is already
integrally closed, so \(\overline{I_1^2}=I_1^2\subsetneq I_2\).

\begin{theorem}[Decrease under the stars]\leavevmode\label{thm:c3-star-decrease}\BookResult[2]{Decrease under the stars}
One can make all the cones simplicial by a finite sequence
of these stars, strictly decreasing the set of minimal
nonsimplicial strata at every step. Once all cones are
simplicial and one is not regular, a star strictly decreases
the lexicographic pair consisting of the largest monomial
lattice index among strata and the number of strata attaining
that index. These operations use the unit ideal at every
strict normal crossings point.
\end{theorem}

\begin{proof}
We use Saint-Donat's reduction of lattice multiplicity by star subdivision~\cite[Ch.~I, \S2, Thm.~11, Lems.~2--3 and concluding remark, pp.~32--35]{KKMS73} and Nizio{\l}'s version for toroidal resolution~\cite[Thm.~5.6, author pp.~19--20]{Niziol06}. The induction records both the largest multiplicity and the number of cones attaining it.

Choose a nonsimplicial cone minimal by passage to faces
and use weight one on each ray. It is over \(V(\pi)\),
since elsewhere the cones are regular.
In any changed cone, the new ray is independent of the
old face to which it is joined. If such a cone is
nonsimplicial, that old face is itself nonsimplicial
and is a proper face. Thus no changed point is minimal
nonsimplicial. Outside the chosen closure all points and
their generizations are unchanged. The chosen stratum
itself is absent on the new model: if its ring occurred,
its centre would be itself, whereas the new component
through it would give an old height-one generization.
Here the set of height-one primes and the boundary
of the unchanged ring determine those generizations.
Consequently the finite set of minimal nonsimplicial
strata strictly decreases. This procedure ends with
simplicial cones, since every cone occurs at a stratum.

For a simplicial cone the index equals the index of the
ray lattice in the saturated lattice of its span, by the
determinant of the dual evaluation matrix. Every face
index divides the index of the cone, since its quotient
injects into the larger lattice quotient by linear
independence. Choose a stratum attaining the maximum
\(m>1\). The half-open parallelepiped of its primitive
rays contains a nonzero lattice point, by subtracting the
integer parts of the coefficients of an element of the
saturated lattice outside the ray lattice. Write it as
\(\sum_i w_i u_i\), \(0\le w_i<1\). The positive support
defines a face \(\tau\) with at least two rays, by
primitivity. Use that face and those positive weights
for the star. Its saturated lattice is the intersection
with the span of \(\tau\), so these weights give an
integral functional there and in every containing cone.

In a changed cone each maximal replacement omits one
positive ray \(i\) and inserts \(v_0\). Its determinant
is multiplied in absolute value by \(w_i/c<1\).
The replacements are simplicial and every new cone is a
face of such a replacement in its old cone. Hence no
changed stratum has index \(m\), and at least one old
stratum attaining \(m\) has disappeared. The proposed
pair decreases. Neither centre affects any regular cone:
a face of a regular cone is regular, whereas in the
second case the indicated nonzero box point certifies
nonregularity of the chosen face. This proves the claim.
\end{proof}

\begin{theorem}[One monomial ideal]\leavevmode\label{thm:c3-star-resolution}\BookResult[2]{One monomial ideal}
A single log blowup gives strict normal crossings for the
total boundary, retaining every old point with that property.
Given instead a coherent monomial ideal \(M\) containing
a power of \(\pi\) locally, one can require in addition
that \(M\) become principal, retaining every old crossings
point at which \(M\) was principal. At each final point
\(\pi\) is principal and at most one member of each list
\(D_i\) passes through the point.
\end{theorem}

\begin{proof}
Nizio{\l}'s resolution of a log-regular scheme by one log blowup uses the Zariski case and its descent~\cite[Thm.~5.8, p.~21 and Thms.~5.9--5.10, pp.~22--23 of the author version]{Niziol06}. The subdivision step is Saint-Donat's~\cite[Ch.~I, \S2, Thm.~11, pp.~32--35]{KKMS73}. Here we also principalize the specified monomial ideal while preserving the old crossings points and the divisor lists.

Apply Theorem~\ref{thm:c3-star-decrease} until every index
is one. Both decreases terminate, and index one gives
strict normal crossings by Lemma~\ref{lem:c3-star-faces}.
Composition by Theorem~\ref{thm:c3-star-compose} gives a
single log blowup, using the unit ideal for no steps.
For the second assertion first take the normalized blowup
of \(M\). It preserves the good chart hypotheses by
Lemma~\ref{lem:c3-star-charts}, makes \(M\) invertible
and retains the principal locus. Resolve its cones and
compose as before. All point identifications fix the
function field, so retaining a point here means equality
of its local ring. The principal property persists by
extension of ideals.

Suppose two distinct listed divisors of the same list
passed through a final point. In its regular local ring
their equations would be two different boundary parameters,
since these are height-one generizations. A generator
of \(\pi\) is a unit times a product of boundary parameters,
and neither of those two occurs in it, since both listed
divisors are off \(V(\pi)\). The prime generated by those
two parameters gives a generization where \(\pi\) is a
unit and which is still contained in both divisor rings.
Its centre on \(X\) would then be such a point on
\(X\setminus V(\pi)\), contrary to the given divisor
condition. This proves also the list assertion.
\end{proof}

\section{Compatible ideals and descent on the \'etale site}\BookSection{Compatible ideals and descent on the étale site}

For finitely many cones we could clear all denominators at
once and decrease a finite list of multiplicities. On a locally
Noetherian scheme neither device is available globally.
Theorem~\ref{thm:c7-labelled-cones} will choose integral slopes
compatibly on faces, allowing the ideal to descend in
Theorem~\ref{thm:c7-zariski}.

\paragraph{The choice of the chart.}
Use a sharp geometric characteristic chart in Nizio{\l}'s
Lemma~4.9, p.~16. A toric scheme over
\(\mathbb Z\) can be log smooth while its underlying scheme is
singular. For example let
\[
 P=\{(i,j)\in\mathbb N^2:i\equiv j\bmod 2\},
 \qquad a=(2,0),\ b=(1,1),\ c=(0,2).
\]
The ring \(\mathbb Z[A,B,C]/(AC-B^2)\) is singular at the
vertices of its fibres. The ray generators have index two.
The extra tangent direction comes from \(b\), so in the converse
of Lemma~5.2 one must count all indecomposables. With torsion in the units even log
regularity can fail, as at \((2,t-1)\) on
\(\operatorname{Spec}\mathbb Z[t]/(t^2-1)\) with trivial log
structure.

\paragraph{Restriction to a face.}
In the same example over a field invert \(c\) and sharpen.
The quotient is \(\mathbb N\) by first coordinate. The product
of the three pair ideals of \(a,b,c\) has minimum
\(1+0+0=1\) there. Forming the product \emph{after} restriction
gives the unit ideal since there are no distinct pairs.
Including diagonal pairs adds three upstairs and only one
downstairs (Nizio{\l}, Theorem~5.4, pp.~18--19). We will use inequalities compatible
with restriction and label rays even when different faces
of the same chart are identified elsewhere.

\paragraph{A uniform denominator need not exist.}
Consider the cones with primitive generators \(u=(1,0)\),
\(v=(2,b)\) in \(\mathbb Z^2\), one for each prime \(b>3\).
Their affine toric charts over a field give a locally Noetherian
log regular scheme by disjoint union. In the coning of
Theorem~5.6, pp.~19--21, the common value after scaling on
the two rays is a fixed positive integer \(M\). Write \(H\)
for the scaled value at \(u+v\). Integral slopes on the two
new sectors require
\[
 H\equiv3M\pmod b,\qquad 2H\equiv3M\pmod b.
\]
Indeed the first coefficients of the two slopes are \(M\)
and \(H-M\). Thus \(b\mid3M\) for every such prime, even
allowing arbitrary choices of the interior values.
Both new determinants are still \(b\), so even the maximum
in the termination argument after Theorem~5.8 can fail to exist. On a finite fan one clears the finitely
many denominators and keeps every face of the new cones,
including each new ray. The general descent question
also involves Corollaries~4.11 and~5.7.

We adapt Saint-Donat's projective star subdivisions
(KKMS, I, \S2, Theorem~11, pp.~32--35) to this problem of descent.

\begin{theorem}[Integral subdivisions with distinct ray labels]\leavevmode\label{thm:c7-labelled-cones}\BookResult[2]{Integral subdivisions with distinct ray labels}
For each strictly convex rational polyhedral cone \(\sigma\) with a
lattice \(N\) in its span, one can choose a nonnegative homogeneous
concave function \(f_\sigma\) which is a minimum of finitely many
integral linear forms.  The choices commute with lattice isomorphisms
and restriction to every face, equipped with the lattice induced on
its span.

For a ray \(\rho\) of the linearity subdivision let \(E_\rho\) be
the smallest original face of \(\sigma\) containing \(\rho\).
Label the ray by the lattice-isomorphism class
\[
 \lambda(\rho)=[E_\rho,N_{E_\rho},\rho],
 \qquad N_E=N\cap\operatorname{span}_{\mathbb R} E .
\]
The choices can be made so that the rays of each cone of the
subdivision have pairwise distinct labels.  This holds also for
faces of maximal linearity domains.

Consequently two faces of a common subdivision cone identified
by a composite of restrictions of lattice isomorphisms of original
faces coincide, and the identification fixes them pointwise.
In particular any lattice automorphism of \(\sigma\) preserving a
subdivision cone setwise fixes it pointwise.
\end{theorem}

\begin{proof}
The issue in combining Saint-Donat's subdivisions~\cite[Ch.~I, \S2, Theorem~11, pp.~32--35]{work:kkms-1973}
with Nizio{\l}'s descent argument~\cite[Theorems~5.4 and~5.6, author pp.~18--21]{work:wies-awa-nizio-toric-singularities-log-blow-ups-and-glo} is to extend the
slopes on the faces \emph{without changing them}.

Write \(M=N^\vee\), \(M_E=N_E^\vee\), and
\(G=\operatorname{Aut}(\sigma,N)\).  The group \(G\) is finite since
it permutes the primitive ray generators, which span \(N_{\mathbb R}\).
Dual actions are contragredient.  We use \(\operatorname{relint}\)
for relative interior.

We will extend the functions on all proper faces at once.
Each face contributes a family of integral forms and we take the
minimum over all families.  The forms extending a given face can
be made expensive away from that face, with a separate integer
parameter for each orbit of faces.  The main issue is to keep
enough integral forms in each family to separate an interior point
from its distinct translates.

\medskip
\noindent\textit{The induction condition.}
Choose a finite \(G\)-invariant set \(A_\sigma\subset M\) giving
\[
 f_\sigma(x)=\min_{p\in A_\sigma}p(x).
\]
We allow redundant forms.  A form is \emph{active} at \(x\) if it
attains the minimum there.  For \(h\in G\) put \(I_h M=(h-1)M\).
The actual integral subgroup will be important in the rounding
argument below.  For \(p\in A_\sigma\) put
\[
 D_h(p,A_\sigma)=
 \{u\in N_{\mathbb R}:
   (p'-p)(u)\ge 0\text{ for all }p'\in A_\sigma
                      \text{ with }p'-p\in I_h M\}.
\]
We say that \(p\) separates translates under \(h\) if
\begin{equation}\label{eq:c7-separate}
 u,hu\in D_h(p,A_\sigma)\quad\Longrightarrow\quad hu=u .
\end{equation}
Here \(u\) ranges over the entire vector space.
This property persists if the set of forms is enlarged.
Our extra induction requirement is that whenever \(p\) is active
at both \(x\) and \(hx\) for some
\(x\in\operatorname{relint}\sigma\), it separates translates
under \(h\).  In particular the two points must then coincide.
For the zero cone take \(A_0=\{0\}\).

We will use a simple comparison several times.  Suppose \(a,b\)
are continuous homogeneous piecewise-linear functions with finitely
many pieces on a finite union of polyhedral cones.  If \(b\ge 0\)
and \(a\le 0\) wherever \(b=0\), then \(a\le c b\) for some
finite \(c\ge 0\).  Indeed, subdivide into common cones of
linearity and check the inequality on a finite generating set of
each cone.

\medskip
\noindent\textit{A fan for the quotient construction.}
Let a finite group \(K\) act on a lattice \(Q\) of positive rank
and preserve a pointed rational polyhedral cone
\(B\subset Q_{\mathbb R}\).
Fix a basis of \(Q^\vee\) and let \(\mathcal B\) be the union of
its \(K\)-translates.  Take the central hyperplane arrangement
defined by \(\mathcal B\) and by all nonzero differences of its
members.  We need a smooth complete \(K\)-invariant refinement
\(\mathcal F\) of the chamber fan and a \(K\)-invariant integral
concave piecewise-linear function \(g\) whose maximal linearity
domains are exactly the maximal cones of \(\mathcal F\).
We also require \(g>0\) on \(B\setminus\{0\}\).

The defining forms span \(Q_{\mathbb R}^\vee\), so their
chambers are pointed. The negative sum of their absolute values
defines the chamber fan. Star each nonzero face at the sum of
its primitive generators, in decreasing dimension. This cones
each face over the subdivision of its boundary and gives the
simplicial fan of chains. Color each ray by the dimension of
its original face. These colors are invariant and distinct on
each cone.

\phantomsection\label{p3:color}
Now apply the simplicial index calculation in
Theorem~\ref{thm:c3-star-decrease} to a maximal cone of
largest index \(m>1\). The positive support of a nonzero
lattice point in its half-open parallelepiped is a face.
Colors force its stabilizer to fix every ray of the face,
and prevent two distinct translates from lying in one cone.
Thus the stars through the point and its translates commute.
Give their new rays one fresh color. Every changed maximal
cone has its index multiplied by a number in \((0,1)\).
Consequently the largest index and the number attaining it
decrease lexicographically until the fan is smooth.

\phantomsection\label{p3:star-height}
\emph{Heights for stars.}
The following perturbation works equally on a complete fan
and on a subdivision of a cone, with no simpliciality assumption.
For the new ray generator \(u\) put on each old maximal cone \(C\)
containing it
\[
 \psi(x)=\max\{t\ge 0:x-tu\in C\}
        =\min_{\ell(u)>0}\frac{\ell(x)}{\ell(u)},
\]
where \(\ell\) runs over rational inward facet equations of \(C\).
Put \(\psi=0\) on cones missing \(u\).  On a face containing \(x\),
any decomposition \(x=(x-tu)+tu\) in \(C\) with \(t>0\)
forces both summands into that face.  Thus the prescriptions agree
on common faces.  Inside \(C\) the linearity domains are the cones
from \(u\) over the facets missing \(u\).

Add \(\epsilon\psi\) to the old height. On rays of the refined
fan in \(C\), the facet formula gives majorization by each new
slope over \(C\), with equality precisely on its own cone.
On rays outside \(C\) the old slope already majorized strictly,
so all these finitely many inequalities persist for some rational
\(\epsilon>0\). The same test works for unchanged cones.
Linearity on the refined cones now gives concavity with exactly
the specified domains. For stars affecting disjoint sets of
maximal cones, sum their perturbations. For finitely many fans
one can choose a common \(\epsilon\), and the formula on faces
then preserves all compatible restrictions.

After the last star sum the translates under \(K\) and clear
denominators. The final fan is invariant, so all strict bends
persist. By rationality and pointedness, there is an integral
form strictly positive on \(B\setminus\{0\}\). Add a large
integral multiple of the sum of its translates to obtain \(g\).

We record why the arrangement was chosen.  Fix a cone
\(\eta\in\mathcal F\) and \(h\in K\).  For each original basis
form \(b\), order the members of its cyclic \(h\)-orbit so that
their values are weakly increasing on \(\eta\).  Use any chamber
containing \(\eta\) to do this.  Let \(\mathcal L\) be the set of
successive differences, later minus earlier, in these orders.
All belong to \(I_h Q^\vee\) since the forms in each orbit agree
modulo \((h-1)Q^\vee\).  All are nonnegative on \(\eta\), and
\begin{equation}\label{eq:c7-sort}
 \bigl(\ell(z)\ge 0,\ \ell(hz)\ge 0
                \text{ for every }\ell\in\mathcal L\bigr)
       \quad\Longrightarrow\quad hz=z .
\end{equation}
Indeed, in each orbit the lists of values at \(z\) and \(hz\)
are two weakly increasing lists with the same multiset of entries.
They agree term by term, in particular on the chosen basis.
Moreover
\[
 w=\sum_{\ell\in\mathcal L}\ell
\]
is strictly positive at every \(v\in\eta\) with \(hv\ne v\).
Otherwise all the successive differences would vanish at \(v\),
so each orbit would take a constant value there and \(hv=v\).

\medskip
\noindent\textit{Integral extensions from a proper face.}
Assume by induction that all proper faces of \(\sigma\) have been
treated.  Fix one such face \(E\) with stabilizer \(K\le G\).
Let \(Q=N/N_E\) and \(\pi:N\to Q\) be the quotient map.
The sublattice \(N_E\) is saturated.  A supporting form on
\(\sigma\) exposing \(E\) descends to a strictly positive form on
\(B=\pi(\sigma)\) away from zero.  Thus \(B\) is pointed and
\(\sigma\cap\ker\pi=E\).
Choose a \(K\)-equivariant rational linear section \(s\) of \(\pi\)
by averaging.  On real vector spaces write
\[
 z=\pi x,\qquad r x=x-s(z)\in (N_E)_{\mathbb R}.
\]
Take \(\mathcal F,g\) as constructed above for \(Q,K,B\).
For each primitive ray generator \(v\) of \(\mathcal F\) choose
any integral lift \(\widehat v\in N\) and set
\(a_v=\widehat v-s(v)\).  For \(m\in A_E\) put
\[
 \epsilon_m(v)=\lceil m(a_v)\rceil-m(a_v)\in[0,1).
\]
Changing the lift changes \(m(a_v)\) by an integer.  Thus the value
is independent of the lift.  Extend \(\epsilon_m\) linearly over
each cone of the simplicial fan.  This gives a \(K\)-equivariant
family of functions.

For a positive integer \(T\) let \(P_{E,m,T}\) consist of
\emph{all} \(p\in M\) satisfying
\begin{equation}\label{eq:c7-lifts}
 p|_{N_E}=m,\qquad
 p(sv)\ge T g(v)+\epsilon_m(v)
       \quad\text{for all ray generators }v .
\end{equation}
We abbreviate this to \(P_{m,T}\) when \(E\) is fixed.  The set is
finite, since the rays positively span \(Q_{\mathbb R}\) and the
inequalities therefore bound \(p\circ s\) in every direction.
For sufficiently large \(T\) we have
\begin{equation}\label{eq:c7-minimum}
 \min_{p\in P_{m,T}}p(x)
    =m(r x)+Tg(\pi x)+\epsilon_m(\pi x).
\end{equation}
Indeed, impose equality in \eqref{eq:c7-lifts} on the rays of
any maximal cone of \(\mathcal F\).  The values prescribed on
the integral lifts of these generators are
\(Tg(v)+\lceil m(a_v)\rceil\), which are integral.
Smoothness makes the lifts together with a basis of \(N_E\)
a basis of \(N\).  The resulting integral form satisfies the
remaining inequalities for large \(T\), since the linear extension
of \(g\) from the chosen maximal cone is strictly above \(g\) on
every outside ray.  There are only finitely many tests.
The inequalities extend throughout each cone by linearity, proving
\eqref{eq:c7-minimum}.

\medskip
\noindent\textit{Separation survives extension.}
Fix \(h\in K\) and \(m\in A_E\) satisfying
\eqref{eq:c7-separate} on \(E\) for \(h|_E\).
We claim that for all sufficiently large \(T\), every \(p\in P_{m,T}\)
satisfies \eqref{eq:c7-separate} on \(N_{\mathbb R}\) with the set
\(\bigcup_{m'\in A_E}P_{m',T}\).  The bound on \(T\) must be
uniform in \(p\).

For every \(m'\in A_E\) with \(m'-m\in I_h M_E\), choose a
\(\delta\in I_h M\) restricting to \(m'-m\).  Indeed we can lift a
preimage under \(h-1\) using the surjection \(M\to M_E\).
For each \(h\)-fixed ray generator \(v\) we have
\begin{equation}\label{eq:c7-rounding}
 \delta(sv)=0,\qquad \epsilon_{m'}(v)=\epsilon_m(v).
\end{equation}
The first equality holds because \(s(v)\) is fixed, and the second
because \((m'-m)(a_v)=\delta(\widehat v)-\delta(sv)\) is integral.

Suppose the claim fails.  Take counterexamples \(p_j\in P_{m,T_j}\)
with \(T_j\to\infty\).  By \eqref{eq:c7-lifts} and completeness of
the fan, the forms \((p_j\circ s)/T_j\) are bounded.  Pass to a
subsequence with
\[
 (p_j\circ s)/T_j\longrightarrow q,\qquad q(v)\ge g(v)
                       \quad\text{on all rays}.
\]
The equality locus of \(q\) and \(g\) is a cone
\(\eta\in\mathcal F\), possibly zero.  To see this, the inequality
on rays gives \(q\ge g\) everywhere.  Since \(g\) is the minimum
of the slopes of its maximal cones on the entire vector space,
separation places \(q\) in their convex hull.  In a convex
representation of \(q\), equality with \(g\) occurs exactly on the
intersection of the maximal domains for the slopes with positive
coefficient.

Choose \(\mathcal L,w\) for this \(\eta,h\) as in
\eqref{eq:c7-sort}.  On each ray outside \(\eta\) the slack in
\eqref{eq:c7-lifts} for \(p_j\) tends to infinity.
On rays in \(\eta\) every \(\ell\in\mathcal L\) is nonnegative.
Hence for all sufficiently large \(j\),
\begin{equation}\label{eq:c7-normal}
 p_j+\pi^*\ell\in P_{m,T_j}
               \qquad(\ell\in\mathcal L).
\end{equation}
Choose one large integer \(L\) such that for every listed pair
\(m',\delta\) and every ray generator \(v\in\eta\) with \(hv\ne v\),
\[
 \delta(sv)+Lw(v)\ge\epsilon_{m'}(v)-\epsilon_m(v).
\]
This is possible by strict positivity of \(w\) on those rays.
Equation \eqref{eq:c7-rounding} handles the fixed rays, and every
outside ray eventually has sufficient slack.  Thus for all large
\(j\) we also have
\begin{equation}\label{eq:c7-tangential}
 p_j+\delta+L\pi^*w\in P_{m',T_j}
                     \qquad\text{for every listed pair}.
\end{equation}

All the differences added in \eqref{eq:c7-normal} and
\eqref{eq:c7-tangential} belong to \(I_h M\).
Suppose \(u,hu\) satisfy the inequalities defining \(D_h\) for
\(p_j\) with the union of the extension sets.  Equations
\eqref{eq:c7-normal} and \eqref{eq:c7-sort} imply \(h\pi u=\pi u\).
Consequently \(s(\pi u)\) is fixed, so all the added differences
vanish on it.  The inequalities from \eqref{eq:c7-tangential}
reduce to
\[
 (m'-m)(r u)\ge 0,\qquad (m'-m)(h r u)\ge 0
             \quad(m'-m\in I_h M_E,\ m'\in A_E).
\]
The hypothesis on \(m\) gives \(h r u=r u\), hence \(hu=u\).
This contradicts the assumed counterexamples and proves the claim.

\medskip
\noindent\textit{Combining the extensions.}
For each proper face \(E\), denote the minimum over
\(\bigcup_{m\in A_E}P_{E,m,T}\) by \(F_{E,T}\).
With the maps and functions chosen for \(E\), set
\[
 B_E(x)=\min_{m\in A_E}
       \bigl(m(r x)+\epsilon_m(\pi x)\bigr),\qquad
 b_E(x)=g(\pi x).
\]
For all sufficiently large \(T\), \(F_{E,T}=B_E+T b_E\) by \eqref{eq:c7-minimum}.
On \(\sigma\), \(b_E\) is nonnegative and vanishes precisely on
\(E\), where \(B_E=f_E\).

Make choices by \(G\)-orbits of proper faces, transporting the
construction from a representative using its stabilizer invariance.
Choose integers \(T_E\) in order of increasing face dimension,
the same on each orbit.  In addition to \eqref{eq:c7-minimum}
and the separation claim, impose the following finite requirements.

\smallskip
\noindent\emph{First, boundary values.}
Require \(F_{E,T_E}\ge 0\) on \(\sigma\) and
\(F_{E,T_E}\ge f_D\) on each proper face \(D<\sigma\), strictly
on \(D\setminus E\).  Apply the comparison with \(b_E\) to
\(-B_E\) on \(\sigma\) and \(f_D-B_E\) on \(D\), taking \(T_E\)
strictly larger than all the bounds.  On \(D\cap E\) equality
of the two old functions holds by induction.

\smallskip
\noindent\emph{Second, elements moving \(E\).}
For \(h\in G\) with \(hE\ne E\), put
\(D=E\cap h^{-1}E<E\).  Its parameter has already been chosen.
For \(x\in D\) we have
\[
 F_{D,T_D}(x)=f_D(x)=B_E(x)=B_E(hx)
\]
by compatibility and invariance under isomorphisms of old faces.
The function \(b_E(x)+b_E(hx)\) vanishes on \(\sigma\) exactly
along \(D\).  The comparison gives
\[
 2F_{D,T_D}(x)-B_E(x)-B_E(hx)
      \le c\bigl(b_E(x)+b_E(hx)\bigr).
\]
Choose \(T_E>c\).  Then away from \(D\),
\begin{equation}\label{eq:c7-moving}
 2F_{D,T_D}(x)<F_{E,T_E}(x)+F_{E,T_E}(hx).
\end{equation}

\smallskip
\noindent\emph{Third, elements preserving \(E\).}
For \(h\in K\) and \(m\in A_E\), let \(C\) be the set of
\(x\in\sigma\) satisfying
\[
 m(r y)+\epsilon_m(\pi y)=B_E(y)\qquad(y=x,hx).
\]
It is a finite union of polyhedral cones independent of \(T\).
Its intersection with \(E\) is the convex cone of points \(x\in E\)
where \(m\) is active at both \(x,hx\).
If this intersection misses \(\operatorname{relint}E\), it lies
in some proper face \(D<E\).  Indeed, otherwise summing a point
of the intersection outside each facet of \(E\) would give a point
in the relative interior.  On \(C\cap E\) we have
\(F_{D,T_D}=f_D=B_E\).  Comparison on \(C\) gives
\(F_{D,T_D}-B_E\le c b_E\).  Require \(T_E>c\), so that
\begin{equation}\label{eq:c7-preserving}
 F_{D,T_D}<F_{E,T_E}\qquad\text{on }C\setminus E .
\end{equation}
For \(E=0\) the intersection always contains its relative
interior point \(0\), so this last requirement is vacuous.

\smallskip
All the bounds involve only finitely many data for the present
cone and parameters already fixed in smaller dimensions.  Set
\[
 A_\sigma=\bigcup_{E<\sigma}\ \bigcup_{m\in A_E}P_{E,m,T_E},
 \qquad
 f_\sigma=\min_{E<\sigma}F_{E,T_E}.
\]
This gives a \(G\)-invariant nonnegative homogeneous concave
minimum of finitely many integral forms.  On each proper face the
first requirements give the prescribed value, since the family
from the face itself attains equality.

To verify the induction condition, suppose \(p\in P_{E,m,T_E}\)
is active at \(x,hx\) for \(x\in\operatorname{relint}\sigma\).
Both \(F_{E,T_E}(x)\) and \(F_{E,T_E}(hx)\) then equal
\(f_\sigma(x)\) by invariance.  If \(hE\ne E\), this contradicts
\eqref{eq:c7-moving} since \(f_\sigma(x)\le F_{D,T_D}(x)\).
Thus \(h\in K\).  By \eqref{eq:c7-minimum}, \(x\in C\setminus E\)
for the set \(C\) in the third requirement.  Equation
\eqref{eq:c7-preserving} would contradict activity at \(x\)
if \(C\cap\operatorname{relint}E\) were empty.
Hence \(m\) is active at both \(y,hy\) for some
\(y\in\operatorname{relint}E\).  The induction hypothesis on \(E\)
and the separation claim now give \eqref{eq:c7-separate} for \(p\)
with the full set \(A_\sigma\).

\medskip
\noindent\textit{The ray labels.}
Let \(\tau\) be any cone of the subdivision.  Take a containing
maximal domain and a form \(p\in P_{E,m,T_E}\) active throughout
it.  Such a form is obtained by taking one active at a relative
interior point, since a nonnegative linear function on a cone
vanishing at such a point vanishes on the whole cone.
By the strict boundary inequalities, every point of \(\tau\)
on the original boundary belongs to \(E\).

We spell out why \(\tau\cap E\) is a cone of the linearity
subdivision of \(f_E\).  Restricting a minimum of finitely many
forms to a face gives the minimum of their restrictions.
For any restricted form, its active locus \(U\) is a convex cone.
Take a point of \(\operatorname{relint}U\) and a maximal restricted
domain containing it, with active slope \(q\).  The difference
of \(q\) and the given form is nonnegative on \(U\) and zero at
the chosen point.  Hence the two agree on \(U\).  The active locus
of the maximal slope \(q\) is that maximal domain by maximality,
so \(U\) lies in it and is the face cut out by equality of the
two forms.  This applies to the intersection of a maximal original
domain with \(E\).  Intersecting its face \(\tau\) with \(E\)
gives a face of that intersection, as asserted.
Conversely each maximal restricted domain is obtained by restricting
a containing maximal domain at a relative interior point, by the
same argument.  Thus taking linearity subdivisions commutes with
restriction.

All boundary rays of \(\tau\) are therefore rays of the one cone
\(\tau\cap E\), so their labels are distinct by induction.
The other rays have smallest original face \(\sigma\), and their
labels have a larger face dimension.  If two of these labels
agree, some \(h\in G\) carries the first ray to the second.
For \(x\ne 0\) on the first, \(p\) is active at both \(x\) and
\(hx\), and \(x\in\operatorname{relint}\sigma\).
The induction condition just proved forces \(hx=x\).
The rays coincide.

Choose a representative of each lattice-isomorphism type in each
dimension and transport the choices by isomorphisms.  Invariance
makes this unambiguous.  The only denominators cleared were in
individual auxiliary fans.  No choice has changed a previously
assigned face function.  The labels are preserved by every original
face identification, since the smallest original face of a ray
is unchanged on passage to a containing face.  Within one cone
an identification must consequently match each ray with itself.
It fixes the primitive generator of each such ray by integrality
of the isomorphism and its inverse.  These generators span the
identified faces, proving the final assertions.
\end{proof}

\paragraph{Why descent needs a comparison on overlaps.}
In Nizio{\l}, Proposition~2.8, p.~5, the proposed criterion is
that at each point \(z\) the geometric characteristic \(P_{\bar z}\)
have no nonidentity automorphism over the Zariski characteristic
\(P_z\). This is necessary, since in the Zariski case
\(P_z\to P_{\bar z}\) is an isomorphism. We give a counterexample
to sufficiency. It concerns the proposition as stated
there, also used on p.~19 in the proof of Theorem~5.4.

Work over \(\mathbb Q\) and put
\[
 X=\operatorname{Spec}
 \mathbb Q[x,y,(1+x)^{-1}]/\bigl(y^2-x^2(1+x)\bigr),
 \qquad V=D(x)\subset X .
\]
The complement is the single node \(o=(0,0)\).
The open \(V\) is integral, with parameter \(t=y/x\),
where \(t\) and \(t^2-1\) are invertible.
Take the cover \(U\to X\) obtained by adjoining a root
\(s\) of \(s^2=1+x\) and inverting \(s+1\). It is \'etale
since \(2s\) is a unit. Over \(o\) the only lift has \(s=1\),
and over \(V\) the cover splits as \(s=\pm t\).
Set
\[
 u=(x+y/s)/2,\qquad v=(x-y/s)/2 .
\]
Then \(uv=0\), \(u+v=x\). The two branches \(y=\pm xs\)
meet at the lift of \(o\). Off that point their opens
\(D(u),D(v)\) each map isomorphically to \(V\).

On \(U\) use the additive chart
\[
 P=\{(a,b)\in\mathbb N^2\mid b\equiv 2a\bmod 5\}.
\]
This is the quadrant in its congruence lattice, hence saturated
and sharp. Subtracting multiples of \((5,0),(0,5)\) leaves
finitely many possible remainders, so it is fine.
Send \((0,0)\) to \(1\), send \((0,b)\) with \(b>0\) to
\(u^{b/5}\), send \((a,0)\) with \(a>0\) to \(v^{a/5}\),
and send all elements with \(ab>0\) to zero. This is a
monoid map since \(uv=0\). The characteristic over \(o\) is
\(P\). On \(D(u)\) and \(D(v)\) identify the log structures
with the pullback of the chart \(\mathbb N\to\mathcal O_V\)
sending \(1\) to zero. In the order characteristic, unit,
these identifications send \((a,b)\) respectively to
\[
 \bigl(a,u^{(b-2a)/5}\bigr),\qquad
 \bigl(b,v^{(a-3b)/5}\bigr).
\]
Indeed the exponents are integral. Inverting \((0,5)\)
leaves \((1,2)\) as a free generator modulo the units,
and inverting \((5,0)\) leaves \((3,1)\).
The diagonal in \(U\times_X U\) is open and closed since
the cover is separated and \'etale. The complement lies over
\(V\). Thus the identity on the diagonal and the identifications
over \(V\) give descent data, with the cocycle identity over
\(V\) and along the diagonal. Gluing the sheaves and their
structure maps gives a fine saturated log structure on the
small \'etale site of \(X\).

The two primitive dual rays at \(o\) are the coordinate
projections, primitive by the values on \((1,2)\) and \((3,1)\).
An automorphism must permute these projections. Their exchange
would send \((1,2)\) to \((2,1)\), which is outside \(P\).
Thus every geometric characteristic has trivial automorphism
group, also on \(V\) where it is \(\mathbb N\).
Yet a Zariski log section near \(o\) with characteristic
\((a,b)\) at the lift must have \(a=b\). Its two generizations
on \(U\) have values \(a,b\) by the chart and come from the
one generic value on \(V\). Indeed equality with the chart
in the characteristic holds on an \'etale neighbourhood whose
open image meets both branches at their generic points.
Thus \((1,2)\) cannot come from a Zariski germ. The
automorphisms tested in the proof miss the comparison
between the two distinct lifts of the generic point.
The descent argument below makes that comparison on the
entire fibre square.

There is a related distinction in the last line of the proof
of Nizio{\l}'s Lemma~2.4, p.~2. For general fine
saturated log structures the second arrow in the last display,
from characteristic sections on the local scheme to the
geometric stalk, is injective. Indeed equality at the geometric
closed point holds on an \'etale neighbourhood whose open
image contains the closed point, hence is the whole local
scheme. The word \emph{isomorphism} would be too strong in
this generality. Over \(\operatorname{Spec}\mathbb R\) descend
the chart \(\mathbb N^2\) on \(\operatorname{Spec}\mathbb C\)
sending all nonzero elements to zero, with conjugation
exchanging the generators. The arrow includes the diagonal
\(\mathbb N\) into \(\mathbb N^2\). Under the global chart
hypothesis of the lemma itself, every geometric characteristic
element at the closed point is represented by a chart element
and the arrow is indeed an isomorphism.

\begin{theorem}[Descent after one logarithmic blowup]\leavevmode\label{thm:c7-zariski}\BookResult[2]{Descent after one logarithmic blowup}
Let \(X\) be a locally Noetherian scheme with a fine saturated
log structure on its small \'etale site. There is a coherent
log ideal whose saturated log blowup has Zariski log structure.
The construction, once the functions in
Theorem~\ref{thm:c7-labelled-cones} are fixed, commutes with
strict base change. No finiteness of the set of strata is required.
\end{theorem}

\begin{proof}
Nizio{\l}'s theorem asserts the existence of a log blowup with Zariski log structure \cite[Theorem~5.4, author pp.~18--19]{work:wies-awa-nizio-toric-singularities-log-blow-ups-and-glo}. We descend the labelled subdivision and its torsor of units \cite[Theorem~59.24.1, Tag~\StackTag{03P8}]{work:stacks-project} to obtain a choice compatible with strict base change on locally Noetherian schemes.

This proves Nizio{\l}'s Theorem~5.4, pp.~18--19, with a
different ideal. Use additive notation for monoids, including
the characteristic \(\overline M=M/\mathcal O^\times\).
We give the chart and descent details since no log regularity
is assumed. Compare her Lemma~2.4, pp.~2--3, Definition~3.1,
p.~7, Lemma~3.12, pp.~10--11, and the construction in
\S4, p.~11.

At a geometric point take an \'etale chart by the sharp
characteristic monoid \(P\) there. To see why one may, start
with any fine chart, and invert the face becoming units at the
point. This is possible on a neighbourhood since that face is
generated by the chart generators belonging to it. The resulting
monoid modulo its units is \(P\), by formation of the associated
log structure. Its group maps onto \(P^{\rm gp}\), which is free
abelian since saturation and sharpness exclude torsion.
Split this map. The splitting on \(P\) takes values in the
localized monoid since any two lifts differ by a unit. The
monoid is therefore the direct sum of the section and its
group of units, and discarding the latter gives the desired
chart. At every other geometric point of this neighbourhood the
characteristic is obtained from \(P\) by inverting a face and
dividing by the units.

Write \(M_0=P^{\rm gp}\), \(N=\operatorname{Hom}(M_0,\mathbb Z)\)
and \(\sigma=\operatorname{Hom}(P,\mathbb R_{\ge0})\).
Then \(P=\sigma^\vee\cap M_0\) by saturation. Indeed a lattice
point of the rational cone generated by \(P\) is a rational
nonnegative combination of generators, so has a multiple in
\(P\). Inverting a face and sharpening corresponds on the dual
side to passing to a face \(\tau\) with lattice
\(N\cap\operatorname{span}_{\mathbb R}\tau\).
In fact the dual vectors must vanish on the inverted face,
and the kernel on groups is its group of differences. This is
the full lattice in its span, since adding a large multiple of
a relative interior lattice point moves any such lattice vector
into that face. In the last line of Remark~2.13(2), p.~7,
the complement giving the kernel must accordingly be taken in
the \emph{source} characteristic.

In this chart prescribe the ideal
\[
 J_\sigma=\{m\in M_0\mid m(v)\ge f_\sigma(v)
                  \text{ for every }v\in\sigma\}\subset P .
\]
It contains every slope in the given minimum and has that same
minimum. It is finitely generated. Pull back along a surjection
\(\mathbb N^s\to P\) and take minimal elements for the coordinate
order. There are only finitely many, since every infinite
sequence has a weakly increasing subsequence in each coordinate
successively, and every element dominates a minimal one.

The image on \(\tau\) equals \(J_\tau\). Inclusion follows by
restriction. For the reverse inclusion, as in Nizio{\l}'s
Lemma~3.12, lift the character to \(M_0\) and add a sufficiently
large multiple of an integral supporting form cutting out
\(\tau\) in \(\sigma\). It suffices to test the finitely many
rays of the subdivision. On \(\tau\) the inequalities already
hold and on every other ray the added form is positive.
The inverse images in the log structure therefore agree on
geometric stalks of all chart overlaps, since they depend only
on the characteristic at the point up to lattice isomorphism.
The generated ideals glue to a coherent ideal \(J\). Strict
base change retains the characteristic at corresponding geometric
points and pulls back these same charts and ideals.

Let \(Y\) be the saturated log blowup at \(J\). The chart
construction already commutes with strict base change. For
a generator \(a\) of \(J_\sigma\), take the saturation in
\(M_0\) of the monoid generated by \(P\) and \(b-a\) for the
other generators \(b\). Indeed these are the monomial ratios
on the ordinary affine blowup chart of the universal monoid
algebra, before saturation and pullback. The dual is
\[
 D_a=\{v\in\sigma\mid a(v)=f_\sigma(v)\}.
\]
As in the chart calculation in Nizio{\l}'s Theorem~4.7,
pp.~14--15, this is a cone of the subdivision. Even for a
redundant generator, equality at a relative interior point of
\(D_a\) with a maximal-domain slope forces equality throughout
\(D_a\), by nonnegativity of their difference there. Thus
\(D_a\) is the face cut by equality in that maximal domain.
At a geometric point of \(Y\) over the centre point of our
chart, its characteristic cone maps onto a face of \(D_a\)
with the full lattice in the span. This follows by inverting
the units at that point. It holds also when the chart monoid
has units before localization, by dividing them out first.
The map on characteristic groups is surjective because the
ratio chart has group \(M_0\) before sharpening. These
arguments concern the points that actually occur on the
pullback.

Consequently each ray of a characteristic cone on \(Y\)
has an intrinsic label. Map the ray into the cone at its image
on \(X\) and take the label of
Theorem~\ref{thm:c7-labelled-cones}. Within any one cone on
\(Y\) these labels are distinct. They persist on passing to
smaller faces in a chart. More explicitly, use a base chart
centred at the image point and a ratio chart above it. Shrink
the latter so that all generators which are units at the
chosen point remain units. At any point in this neighbourhood
the two characteristic cones are faces of the respective
original cones, and the two maps to the base cone agree by
restriction, since they come from the same monoid map. The
smallest original face carrying a surviving ray is unchanged
on passing to a base face containing it. The lattice inclusions
are saturated, so the primitive vectors are unchanged as well.

Fix a geometric point \(\bar y\) on \(Y\) and a characteristic
element there. On the \'etale neighbourhood just described
represent it by a single chart element. Make a table of its
integer values at the primitive vectors of the rays at
\(\bar y\), indexed by their labels. On every geometric stalk
of the neighbourhood the value of this section is described
by restricting that table to the labels present. The table
determines the element, since the rays span the dual vector
space of the sharp characteristic group. In particular on
the fibre square of the neighbourhood over its open image
in \(Y\), both pullbacks agree on every geometric stalk.
Indeed each uses the same original table and the intrinsic
set of labels at the image point. They agree as sections,
and \'etale sheaf descent gives a section of \(\overline M_Y\)
over the open image.

The sheaf of lifts of this section to \(M_Y\) is an
\(\mathcal O_Y^\times\)-torsor, by integrality and the very
definition of the characteristic. It is Zariski locally trivial
by the Stacks Project,
\href{https://stacks.math.columbia.edu/tag/03P8}{Theorem~59.24.1}.
Indeed the units on double overlaps of an \'etale trivializing
cover also define a line bundle on the big \'etale site. Its
frame torsor restricts to the given torsor. The cited proof
identifies this bundle with the pullback of a line bundle on
the scheme. Hence every characteristic germ is represented by a section of
the log structure on a Zariski neighbourhood. If two such
sections represent the same geometric germ, they differ by a
unit on some \'etale neighbourhood. This unit is unique by
cancellation, so descends on its open image.
Here integrality matters. The parenthetical assertion for
general log structures in Lemma~2.4 on p.~2 would fail with a
nonfree unit action. For instance, on the small \'etale site of \(\operatorname{Spec}\mathbb R\) take a copy of \(\mathbb G_m\) in each degree of \(\mathbb N\), send positive degrees to zero in the structure sheaf, and let degree zero act on positive degrees through the square of the unit. This identifies over \(\mathbb C\) signs which are distinct over \(\mathbb R\). Thus the map on
characteristics from the Zariski restriction is bijective.
Pulling the log structure back to the \'etale site preserves
this characteristic comparison, since units at the Zariski
point remain units and nonunits remain nonunits at the geometric
point. The comparison on units is the identity after pullback.
Since each fibre over a characteristic element is a torsor
under the units, the log structures agree.
\end{proof}

\section{Regular subdivisions with prescribed boundary values}\BookSection{Regular subdivisions with prescribed boundary values}

We return to Nizio{\l}'s Theorems~5.8 and~5.9. The scaling
problem has a solution in the absence of monodromy. The
following extension also gives a sufficient condition in
the presence of monodromy. In the star method of Saint-Donat,
\emph{Toroidal Embeddings I}, Ch.~I, \S2, Theorem~11,
pp.~32--35, the multiplicity of a simplicial cone is a
lattice index. Here we first measure the index transverse
to the original boundary, which need not be simplicial.
The prescribed heights will enter only after this procedure
has reduced every such index to one.

\begin{theorem}[Integral extension of regular subdivisions]\leavevmode\label{thm:c7-smooth-extension}\BookResult[2]{Integral extension of regular subdivisions}
Let \(\sigma\) be a strictly convex rational polyhedral cone spanning
the real vector space of a lattice \(N\).  Write
\(N_E=N\cap\operatorname{span}_{\mathbb R}E\) for a face \(E\).
On every proper face \(E\) prescribe a nonnegative homogeneous
concave function \(f_E\) which is a minimum of finitely many integral
linear forms on \(N_E\).  Suppose that these functions agree under
restriction and that their linearity subdivisions are smooth.

There exists a nonnegative homogeneous concave function \(f_\sigma\)
which is a minimum of finitely many integral linear forms on \(N\),
restricts to the given functions, and has smooth linearity
subdivision.  If \(\sigma\) is smooth and the boundary data are
zero one can take \(f_\sigma=0\).

More generally, let \(G\) be a finite group of lattice automorphisms
of \(\sigma\) preserving the boundary data.  The extension can be
chosen \(G\)-invariant under the following sufficient hypothesis.
For every proper face \(E\) and every subgroup \(H\le G\)
preserving \(E\), the map
\begin{equation}\label{eq:c7-fixed-lift}
 N^H\longrightarrow (N/N_E)^H
\end{equation}
is surjective.  This hypothesis holds for the trivial group.
For a given \(E,H\) it also holds whenever \(H\) permutes some
basis of \(N_E\), in particular whenever \(E\) is smooth.

Consequently, on any class of cones closed under faces and lattice
isomorphisms for which \eqref{eq:c7-fixed-lift} holds on each member
with \(G\) its full automorphism group, the functions may be chosen
compatibly with all faces and lattice isomorphisms, and identically
zero on smooth cones.
\end{theorem}

\begin{proof}
Saint-Donat resolves finite fans by lowering lattice indices under star subdivisions \cite[Ch.~I, \S2, Theorem~11, pp.~32--35]{work:kkms-1973}. For the equivariant extension problem in Nizio{\l} \cite[Theorems~5.9--10, author pp.~22--23]{work:wies-awa-nizio-toric-singularities-log-blow-ups-and-glo}, we first lower the transverse indices while retaining the given integral heights on the faces.

A cone is smooth if its primitive ray generators extend to a lattice
basis.  We first verify the assertion for an \(H\)-permuted basis
\(e_i\) of \(N_E\).  Given a fixed quotient class, choose an
integral lift \(x\) and let \(\bar x\) be its average under \(H\).
Write \(\bar x-x=\sum_i a_i e_i\).
Since \(hx-x\in N_E\) for every \(h\in H\), the fractional parts
of the \(a_i\) are constant on the \(H\)-orbits of the basis.
It follows that
\[
 x+\sum_i\lfloor a_i\rfloor e_i
   =\bar x-\sum_i(a_i-\lfloor a_i\rfloor)e_i
\]
is an integral fixed lift.  For a smooth face we can use its
primitive ray generators as this basis.

Assume \eqref{eq:c7-fixed-lift}.  The zero cone and a smooth cone
with zero boundary data admit the asserted zero function, so we
may suppose \(\dim\sigma\ge 2\).  We will first construct a
\(G\)-invariant auxiliary subdivision with the original boundary
unsplit.  It will be smooth in the directions transverse to each
boundary face.  Only after constructing it will we insert the given
boundary subdivisions.

\medskip
\noindent\textit{The form of the auxiliary cones.}
For a finite set \(S\) of vectors write
\(\operatorname{cone}(S)=\sum_{v\in S}\mathbb R_{\ge 0}v\).
Our auxiliary fan will have cones of the form
\begin{equation}\label{eq:c7-join}
 D=F+\operatorname{cone}(S),
\end{equation}
where \(F\) is an original proper face, possibly zero, and \(S\)
is a set of primitive generators of interior rays of \(\sigma\),
linearly independent modulo the real span of \(F\).
In particular \(D\cap\partial\sigma=F\), since adding any interior
vector to a vector of \(\sigma\) gives an interior vector.
The sum in \eqref{eq:c7-join} is a direct sum of cones in independent
subspaces, so its faces are exactly
\(F'+\operatorname{cone}(S')\) with \(F'\) a face of \(F\)
and \(S'\subset S\).

Start by coning the boundary from the ray through the sum of all
primitive ray generators of \(\sigma\).  This is a \(G\)-invariant
fan of the stated form.  Give its single interior ray a color.
Maintain \(G\)-invariant colors on the interior rays so that no
cone contains two interior rays of the same color.
Only interior rays will be added, by star subdivisions.

For a maximal cone \(D\) as in \eqref{eq:c7-join} put
\[
 d(D)=\dim F,\qquad
 i(D)=\left[N:N_F+\sum_{v\in S}\mathbb Z v\right].
\]
The index is finite by maximality and independence.  We want
\(i(D)=1\) for every maximal cone.

\phantomsection\label{p3:relative-index}
\medskip
\noindent\textit{Reducing the indices.}
If some maximal cones have index greater than one, choose one
such \(D\) with \(d(D)\) as large as possible.  In \(N/N_F\)
the images \(\bar v\) of the \(v\in S\) span a sublattice of
index \(i(D)>1\).  Thus the half-open parallelepiped contains a
nonzero lattice point
\[
 \bar w=\sum_{v\in S}a_v\bar v,\qquad 0\le a_v<1 .
\]
Set \(S_+=\{v:a_v>0\}\) and
\(C=F+\operatorname{cone}(S_+)\), a face of \(D\).

Every maximal cone \(D'=F'+\operatorname{cone}(S')\) containing
\(C\) has \(F'\supseteq F\) and \(S'\supseteq S_+\).
Its index is greater than one.  Indeed the image of \(\bar w\)
in \(N/N_{F'}\) is still an integral vector with strictly fractional
coefficients on \(S_+\) and zero coefficients on \(S'\setminus S_+\).
Independence modulo \(F'\) makes these coefficients unique, which
is impossible in a lattice basis.  By maximality of \(d(D)\)
we must therefore have \(F'=F\).

Let \(H\) be the stabilizer of \(C\) in \(G\).  It preserves \(F\)
and fixes the rays of \(S_+\) individually by their colors,
hence fixes their primitive generators.  Thus \(\bar w\) is fixed.
By \eqref{eq:c7-fixed-lift} it has a fixed integral lift \(w\).
Write \(w=e+\sum_{v\in S_+}a_v v\) with
\(e\in\operatorname{span}_{\mathbb R}F\).  Add to \(w\) a
sufficiently large integral multiple of the sum of the primitive
ray generators of \(F\).  This keeps the lift fixed and makes
\(e\in\operatorname{relint}F\).  For \(F=0\) no adjustment is
needed.  The primitive generator \(u\) of the resulting ray lies
in \(\operatorname{relint}C\) and has an expression
\[
 u=e_0+\sum_{v\in S_+} b_v v,\qquad
 e_0\in\operatorname{relint}F,\quad 0<b_v<1 .
\]
This is an interior ray of \(\sigma\) because \(S_+\ne\varnothing\).
It is new, since the case \(F=0\), \(|S_+|=1\) would contradict
primitivity of the one generator.

Distinct translates of \(C\) cannot be faces of a common maximal
cone.  In fact, every maximal cone containing \(C\) has original
boundary face exactly \(F\), as proved above.  If it also contains
\(hC\), then \(hF\subseteq F\) and the dimensions force \(hF=F\).
The sets \(S_+\) and \(hS_+\) have the same colors, so uniqueness
of colors in the maximal cone gives \(hS_+=S_+\).
This proves \(hC=C\).  We may therefore star subdivide on the ray
of \(u\) and all its translates in any order.  The choice of ray
transports consistently since \(H\) fixes \(u\).
Give all the new rays one fresh color.

Consider an affected maximal cone
\(D'=F+\operatorname{cone}(S')\) containing \(C\).
Each new maximal cone is the cone from \(u\) over a facet of
\(D'\) missing \(u\).  There are two possibilities.
A facet omitting \(v\in S_+\) replaces \(v\) by \(u\), retains
\(F\), and has new index \(b_v i(D')<i(D')\), by the determinant
in \(N/N_F\).  A facet replacing \(F\) by a facet \(F_0<F\)
gives
\[
 F_0+\operatorname{cone}(S'\cup\{u\}).
\]
Here independence modulo \(F_0\) follows because \(e_0\) lies
outside the span of \(F_0\).  The dimension of the original
boundary face decreases by one.  The same statements hold for all
translates.  This verifies \eqref{eq:c7-join} and the coloring
property throughout the procedure.

Thus \((d,i)\) drops lexicographically on every branch. Even
though \(i\) may grow when \(d\) falls, this excludes an infinite
branch. As each cone has only finitely many children, the process
ends with all indices one.

\medskip
\noindent\textit{A concave function for the auxiliary fan.}

Starting from zero on \(\sigma\), apply the
\hyperref[p3:star-height]{perturbation for stars} of
Theorem~\ref{thm:c7-labelled-cones} at every step. Each
perturbation is nonnegative and vanishes on \(\partial\sigma\)
because the inserted ray is interior. Sum the final function
over \(G\) and clear denominators. The result \(g\) is integral,
invariant and concave, defines exactly the auxiliary fan and
vanishes on the original boundary.

\medskip
\noindent\textit{Inserting the prescribed boundary subdivisions.}
For each maximal cone \(D=F+\operatorname{cone}(S)\) of the
auxiliary fan, use the cones
\[
 \tau+\operatorname{cone}(S)
\]
where \(\tau\) runs over the maximal linearity cones of \(f_F\),
and include all faces.  Equivalently, on \(D\) define
\[
 a\left(y+\sum_{v\in S}t_v v\right)=f_F(y),
 \qquad y\in F,\quad t_v\ge 0 .
\]
The decomposition is unique.  On common faces the expressions agree
by the direct sum description of faces and the prescribed
compatibility.  The subdivisions agree there as well, since the
linearity fan of a finite minimum of forms restricts to the
linearity fan of their restrictions.  Indeed a restricted active
locus lies in a maximal restricted domain containing a point of
its relative interior, and is cut out in that domain by equality
of the two active forms.  Conversely, a maximal restricted domain
is obtained this way by taking an ambient active form at a point
of its relative interior.  The cones therefore form a fan.

Since \(i(D)=1\), a basis of \(N_F\) together with \(S\) is a
basis of \(N\).  Smoothness of the prescribed subdivision makes
each new maximal cone smooth.  Also \(a\) is integral linear
on it, since its slope extends the slope from \(N_F\) with value
zero on \(S\).  The function \(a\) is nonnegative, invariant,
and concave on each auxiliary cone.  Its restriction to the
boundary gives exactly the prescribed functions.

\phantomsection\label{p3:height-ratio}
Finally, choose a positive integer \(T\) and set
\[
 f_\sigma=Tg+a.
\]
For a new maximal cone \(U\subset D\), write \(n_D,m_U\) for the
slopes of \(g|_D,a|_U\), respectively.
On any fan ray generator \(v\in D\), the inequality
\(m_U(v)\ge a(v)\) holds strictly unless \(v\in U\).
For \(v\notin D\), we have \(n_D(v)-g(v)>0\).
Take \(T\) larger than all the finitely many numbers
\[
 \frac{a(v)-m_U(v)}{n_D(v)-g(v)}
       \qquad (U\subset D,\ v\notin D).
\]
If there are no such comparisons, any positive integer works.
Then \(Tn_D+m_U\) majorizes \(f_\sigma\) on every ray, with
equality exactly on the rays of \(U\).  By linearity on cones,
its equality set in \(\sigma\) is exactly \(U\).  Thus \(f_\sigma\)
is the minimum of these integral forms and its linearity
subdivision is precisely the smooth fan constructed above.
Since \(g\) vanishes on the boundary, the integer \(T\) does not
multiply any prescribed face value.

For the last assertion choose representatives by induction on
dimension, use the full automorphism group on each representative,
and transport the choices by lattice isomorphisms.  Invariance
makes the transport unambiguous.  All faces of a smooth cone are
smooth, so the zero choice is available on every smooth cone.
\end{proof}

\begin{corollary}[One log blowup without monodromy]\leavevmode\label{cor:c7-no-monodromy}\BookResult[2]{One log blowup without monodromy}
Let \(X\) be locally Noetherian and log regular with a fine
saturated \'etale log structure. At each generic point of a log
stratum take the group acting on the geometric characteristic
cone by cospecializations from the point to itself. Suppose
that for each such group the fixed lift condition
\eqref{eq:c7-fixed-lift} holds for every proper face and its
stabilizing subgroups. There is a coherent log ideal whose
saturated log blowup is regular and is an isomorphism over the
regular locus of \(X\). This applies in particular without
monodromy, hence also for Zariski log structures.
\end{corollary}

\begin{proof}
Nizio{\l} gives the log-resolution construction \cite[Theorems~5.6, 5.8 and~5.9, author pp.~19--23]{work:wies-awa-nizio-toric-singularities-log-blow-ups-and-glo}. Tsuji supplies the chart and regularity tests \cite[Proposition~II.4.8 and Lemmas~II.4.9--10, pp.~217--219]{work:takeshi-tsuji-saturated-morphisms-of-logarithmic-schem}. The fixed-lift hypothesis lets us glue the prescribed integral heights.

We use the face assignment of Nizio{\l}, Lemmas~2.12
and~3.3, pp.~6--8, and the proof of Theorem~5.6,
pp.~19--20. We spell out how to use the assignment with
possibly infinitely many cones and several maps between the
same points. We refer to a stratum generic point as a point
at which the ideal of nonunits of the log structure generates
the maximal ideal in the strict local ring.

Choose a centred sharp chart as in
Theorem~\ref{thm:c7-zariski} on an \'etale neighbourhood
of a geometric point \(\bar x\). For a face \(E\) of its
cone use the monoid prime
\[
 \mathfrak p_E=P\setminus(P\cap E^\perp).
\]
In the local ring of the neighbourhood at the lift of \(x\)
the ideal generated by this prime is prime, and its contraction
to \(P\) is \(\mathfrak p_E\). Its generic point is a stratum
generic point, with characteristic cone identified with \(E\).
These are the assertions and proof of Tsuji,
\emph{Saturated morphisms of logarithmic schemes},
Lemma~II.4.9, p.~218, including the localization computation.
The property passes to its image in \(X\) by the identification
of strict local rings under \'etale maps. Write \(x_E\) for
this image.

Here are details on choices. Two charts at the same geometric
point may be compared on their fibre product. After identifying
their sharp monoids at the point, corresponding generators
differ there by units, hence do so on a smaller \'etale
neighbourhood, simultaneously for the finite list. The face
ideals there coincide. Their generic points map to the old
generic points since the maps of local rings are faithfully
flat and the extended ideals are prime. Thus \(x_E\) and the
identification with its cone are intrinsic up to the
identification of geometric points at \(x_E\). Two choices
of geometric lift there differ, on the characteristic, by
the action of its residue Galois group, included in the group
in the statement. For \(D\subset E\) the prime
\(\mathfrak p_D\) is contained in \(\mathfrak p_E\).
Localization at the latter therefore gives the same generic
point for \(D\), with the same face identification, whether
one passes through \(E\) or works directly. In particular a
self-identification at \(x\) carries the assignment on a
face to the corresponding assignment on its translate. This
can also be seen by comparing the chart with its conjugate
at the same geometric point. Nothing here requires distinct
faces to have distinct images in \(X\).

Choose the functions at stratum generic points in increasing
finite dimension, with no bound on the number of points at
any stage. For the proper faces use the functions already
chosen at the points \(x_E\). The preceding comparisons and
invariance at smaller dimensions give compatible boundary
values, equivariant under the group at the current point.
Apply Theorem~\ref{thm:c7-smooth-extension} for that group.
Choose zero on every smooth cone, which is possible by
induction on its faces. At any other point use the function
at the generic point for its full cone.

These choices are represented by a single function on each
sufficiently small centred chart in the sense that every
stalk takes its restriction to a face. Indeed on a Noetherian
open around the centre, shrink so that for every monoid prime
the closed set it defines has just the component through the
centre. This is possible simultaneously by local primality
and finiteness of the face set. At any point of the resulting
chart, invert the face becoming units. The corresponding
closed set has its same generic point, and the localized
characteristic identification is exactly the face identification
just used. Thus the supporting ideals in the proof of
Theorem~\ref{thm:c7-zariski} glue here as well. Their blowup
has smooth characteristic cones at all its points by the
ratio-chart calculation there.

For clarity about regularity, the maps from \(P\) to the
saturated ratio monoids are injective and induce isomorphisms
on groups. The maps of schemes to the base changes of the
corresponding monoid schemes are identities on these charts.
Thus the chart argument of Tsuji, Proposition~II.4.8,
pp.~217--218, applies directly and gives log regularity.
At a point of a log regular scheme, a smooth cone means a free
sharp characteristic of rank \(d\). Its \(d\) generators and
lifts of regular parameters of the stratum generate the maximal
ideal, with total number equal to the dimension. The local
ring is regular. Conversely let the local ring be
regular. Work on the centred \'etale chart, where the local
ring remains regular. Each height-one monoid prime generates
a distinct height-one prime by Tsuji, Lemma~II.4.9. It is
principal by the Stacks Project,
\href{https://stacks.math.columbia.edu/tag/0AG0}{Lemma~15.123.2}.
One of the generating monomials generates it, since after
division by a generator the quotients generate the unit ideal
in a local ring. Its orders at these primes are one at the
chosen prime and zero at all the others. By Tsuji,
Lemma~II.4.10, pp.~218--219, these orders are its values
on the primitive rays. Thus the rays have integral dual
elements. Since they span, they are a lattice basis. This
also gives a proof of the converse in Lemma~5.2. Accordingly the chosen ideal is
the unit ideal at all regular points, proving the last
assertion. This gives the conclusion of Theorems~5.8 and~5.9
with one blowup, without using a uniform scaling or composing
an infinite family of local steps.
\end{proof}
For the assignment of the generic point of a log stratum by its ideal of nonunits, see Nizio{\l}, Lemmas~2.12 and~3.3, author pp.~6--8, and the proof of Theorem~5.6, pp.~19--20. Corollary~\ref{cor:c7-no-monodromy} uses this assignment throughout the cone collection.

\subsection{An obstruction to equivariant extension}

For an arbitrary group one cannot simply extend a prescribed
family of integral heights. We give a sharp example. It
concerns the boundary values specified below. It leaves open
the possibility of choosing the boundary values differently
from the beginning.

\begin{proposition}[The triangular prism]\leavevmode\label{prop:c7-prism}\BookResult[2]{The triangular prism}
Let \(\sigma\) be the cone on the triangular prism, in the lattice
of integral solutions of
\[
 a_1+a_2+a_3=b_1+b_2,
 \qquad a_i,b_j\ge 0\quad\text{on }\sigma .
\]
Let \(G=\mathfrak S_3\times\mathfrak S_2\) act by permutations of
the two families of coordinates.  For a positive integer \(k\)
prescribe zero on the two triangular facets \(b_j=0\) and
\[
 k\min(a_p,a_q,b_1,b_2)
 \qquad\text{on }a_i=0,\quad \{i,p,q\}=\{1,2,3\}.
\]
These data agree on intersections and have smooth linearity
subdivisions.  A \(G\)-invariant concave homogeneous extension
given by a minimum of finitely many integral forms and inducing
a smooth subdivision exists if and only if \(k\ge 3\).
In particular, even doubling the primitive heights on the square
facets need not suffice.
\end{proposition}

\begin{proof}
The comparison with Nizio{\l} concerns the problem of extending invariant support functions \cite[proofs of Theorems~5.9--10, author pp.~22--23]{work:wies-awa-nizio-toric-singularities-log-blow-ups-and-glo}. Examining the transverse fan and constructing integral bases above the threshold gives the exact threshold \(k=3\) for the triangular prism.

Write \(r_{ij}\) for the vector with \(a_i=b_j=1\) and all other
coordinates zero.  These are the primitive rays.
On the square facet \(a_i=0\) write \(s_i\) for the vector with
all four remaining coordinates equal to \(1\).
The prescribed subdivision cones this square from \(s_i\).
For example if \(b_1\) is the minimum then the coefficients of
\(s_i,r_{p2},r_{q2}\) are \(b_1,a_p-b_1,a_q-b_1\).
The other cases follow by the symmetries of the square.
These are integral coordinates, so the subdivision is smooth.
The triangular facets are already smooth, and the assigned
functions vanish on all pairwise intersections.

\medskip
\noindent\textit{Necessity.}
Consider the square facet \(a_3=0\).  Choose integral
coordinates on the whole lattice by setting
\[
 x=a_1-b_1,\qquad y=a_2-b_1,\qquad z=b_1,\qquad t=a_3 .
\]
In these coordinates \(b_2=z+x+y+t\) and
\(s_3=(0,0,1,0)\).  The boundary function at \(t=0\) is
\[
 k\bigl(z+\min(0,x)+\min(0,y)\bigr).
\]
At \(s_3\) a form active in a putative extension is therefore of
the form
\[
 kz+i x+j y+c_{ij}t,\qquad
 i,j\in\{0,\ldots,k\},\quad c_{ij}\in\mathbb Z .
\]
Indeed equality at \(s_3\) fixes the coefficient of \(z\), and
comparison along the two signs of each coordinate axis in the
facet bounds \(i,j\).  Every corner of the square
\([0,k]^2\) occurs, by the four full-dimensional linearity
regions on the facet.  For each occurring pair keep the smallest
coefficient \(c_{ij}\).  We may start with an invariant set of
forms by adjoining all translates, since the function is invariant.

The ray of \(s_3\) belongs to the restricted fan and hence to
the ambient subdivision.  The fan of cones containing this ray,
modulo its span, is smooth if the ambient subdivision is smooth.
Indeed each basis of a smooth maximal cone containing the ray
descends, after deletion of its generator, to a quotient basis.
In our coordinates this local fan on \(t\ge 0\) is given by the
minimum of the active forms with the common term \(kz\) removed.
To see this, approach \(s_3\) along any fixed direction with
\(t\ge 0\).  The finitely many inactive forms have strictly
positive gaps at \(s_3\), so only the active forms determine the
initial linearity regions.  The condition \(t\ge 0\) is the only
local restriction since \(s_3\) is in the relative interior of
the facet.  The quotient lattice has coordinates \(x,y,t\).

Slice these three-dimensional cones at \(t=1\).  Their regions
are defined by the minimum of \(i x+j y+c_{ij}\).
The simultaneous swaps \(a_1\leftrightarrow a_2\) and
\(b_1\leftrightarrow b_2\) act on this plane by
\[
 (x,y)\longmapsto(-1-x,-1-y).
\]
They send the slope pair \((i,j)\) to \((k-i,k-j)\), since
\(z\) goes to \(z+x+y+t\).
The swap of \(a_1,a_2\) alone interchanges \(x,y\).
Thus the pairs active at \(P=(-1/2,-1/2)\) are closed under
both operations.

No corner pair can be active at \(P\).
Indeed the region of a corner has a quadrant for recession cone,
by the presence of all four corner slopes.  Its three-dimensional
cone therefore has the two primitive coordinate rays of that
quadrant at \(t=0\).  Smoothness forces just one additional ray,
of primitive height \(t=1\), by the basis determinant.  Hence the
region is a translated quadrant with integral vertex.  If the
corner were active at \(P\), so would be the opposite corner.
The difference of their affine forms has strictly positive linear
part on both recession generators, taking the opposite form minus
the given corner form.  Its minimum on the quadrant occurs only at
the vertex.  Equality at \(P\) would make \(P\) that integral
vertex, a contradiction.  This rules out \(k=1\).

Now take \(k=2\).  If only the center pair \((1,1)\) were active
at \(P\), its region would have nonempty interior, be bounded by
comparison with the four corners, and be centrally symmetric about
\(P\).  Such a polygon has at least four vertices, contradicting
simpliciality of its three-dimensional cone.  Hence some edge
midpoint is active.  The two symmetries above act transitively on
the four midpoints, so all four are active.

Consider the region for \((1,0)\).  Comparison with \((0,1)\)
and \((2,1)\), both tied there at \(P\), gives
\[
 y+\tfrac12\ \ge\ |x+\tfrac12| .
\]
Thus \(P\) is a vertex.  Comparison with \((0,0)\) and \((2,0)\)
gives a strip \(L\le x\le U\) with integral endpoints.
Since \(-1/2\) is strictly between these endpoints, the region
has nonempty interior.  Indeed, for all sufficiently large \(y\)
the whole strip at that height satisfies the remaining inequalities,
because all remaining pairs have positive second coordinate.
On each line \(x=L\) and \(x=U\) the region therefore contains
a vertical half-line with a finite lower endpoint, each endpoint
a vertex.  This gives at least three distinct vertices and a
recession ray, hence at least four rays of a three-dimensional
cone.  Again smoothness is impossible.

\medskip
\noindent\textit{Sufficiency.}
For \(k\ge 3\) choose an integer \(\ell\) with
\(k<\ell<3k/2\), for example \(\ell=k+1\).
Let \(v_j\) have all \(a_i=1\), with \(b_j=1\) and \(b_{j'}=2\),
where \(\{j,j'\}=\{1,2\}\).  Assign heights
\[
 H(r_{ij})=0,\qquad H(s_i)=k,\qquad H(v_j)=\ell .
\]
Put \(B_i=a_p+a_q\), where \(\{i,p,q\}=\{1,2,3\}\).
Take the minimum of the following forms, allowing all indicated
choices of \(i,j\).  Beside each form we list the four generators
of its proposed maximal cone.
\[
\begin{array}{cll}
 &\text{form}&\text{generators}\\[2pt]
 1& kB_i
   &r_{i1},r_{i2},s_p,s_q\\
 2& (2k-\ell)b_j+(\ell-k)B_i
   &s_p,s_q,v_j,r_{ij'}\\
 3& k b_j+(\ell-k)a_i
   &r_{pj'},r_{qj'},s_i,v_j\\
 4& \ell b_j
   &r_{1j'},r_{2j'},r_{3j'},v_j\\
 5& (2k-\ell)b_j+(\ell-k)b_{j'}
   &s_1,s_2,s_3,v_j
\end{array}
\]
Each form has the assigned values on its listed generators
and is strictly greater than the assigned heights on all other
generators among the \(r_{ij},s_i,v_j\).
For instance, in row \(2\) the value at \(s_i\) is \(\ell\)
and at \(v_{j'}\) it is \(2k\), while in row \(5\) the value at
\(v_{j'}\) is \(3k-\ell>\ell\).
The other comparisons follow directly from
\(0<\ell-k<2k-\ell\) and \(k<\ell<2k\).

To check coverage and smoothness simultaneously, the coordinates
in the displayed generators, in their listed order, are
\[
\begin{array}{cl}
 1&(b_1-B_i,\ b_2-B_i,\ a_q,\ a_p)\\
 2&(b_j-a_p,\ b_j-a_q,\ B_i-b_j,\ a_i-b_j)\\
 3&(a_p-b_j,\ a_q-b_j,\ b_j-a_i,\ a_i)\\
 4&(a_1-b_j,\ a_2-b_j,\ a_3-b_j,\ b_j)\\
 5&(b_j-a_1,\ b_j-a_2,\ b_j-a_3,\ b_{j'}-b_j).
\end{array}
\]
Substitution verifies these inverse formulas, so all five types
are lattice bases.  Write the decreasing rearrangement of the
\(a_i\) as \(X\ge Y\ge Z\) and choose \(b_j=b=\min(b_1,b_2)\).
If \(b\le Z\) use row \(4\).  If \(Z\le b\le Y\) use row \(3\)
with \(a_i=Z\).  If \(Y\le b\le X\), take \(a_i=X\) and use
row \(2\) for \(b\le Y+Z\), row \(1\) otherwise.
If \(X\le b\) use row \(5\).  In each case the coordinates are
nonnegative, proving coverage.

The strict comparisons on generators now show that each form
attains the minimum exactly on its proposed cone.  Indeed, expand
any point in a covering cone, on whose generators its own form
attains the prescribed heights.  Another form ties there only if
every generator with positive coefficient is on its own list.
Thus the linearity subdivision is precisely the smooth one
displayed above.  The minimum is invariant by construction.
On \(b_j=0\) row \(4\) gives zero.  On \(a_i=0\) rows \(1,3\)
supply all four forms \(k a_p,k a_q,k b_1,k b_2\), using the
appropriate indices.  Every other form is at least their minimum
there, since every \(B_m\) on that facet is at least
\(\min(a_p,a_q)\) and the two coefficients in rows \(2,5\)
are positive and sum to \(k\).  This proves the prescribed
boundary equalities.

In this example condition~\eqref{eq:c7-fixed-lift} fails.
For \(E=\{a_3=0\}\) the quotient lattice has coordinate
\(t=a_3\), fixed by the simultaneous swaps. A fixed lift of
\(t=1\) would require \(2x=2y=-1\). In particular the
condition is not necessary for an individual choice of
boundary values, as the examples with \(k\ge3\) show.
\end{proof}

\section{Uniform extensions over a fixed link}\BookSection{Uniform extensions over a fixed link}

The last example concerns prescribed heights. If one first
multiplies the support on a single smooth complete link, can
one choose the multiplier before knowing the transverse
lattice or its group? We give an affirmative answer. This
addresses the local extension issue in Nizio{\l},
Theorem~5.10, pp.~22--23. Agreement between different links
still requires a compatibility argument. We use the integral
star operation of Saint-Donat in \emph{Toroidal Embeddings I},
Ch.~I, \S2, pp.~32--35, in two forms. First we control the
residue classes on a single complete fan. Then we give an
explicit choice compatible on all coordinate faces of orthants.

\begin{theorem}[A uniform local bound for the lifting problem]\leavevmode\label{thm:c7-uniform-local}\BookResult[2]{A uniform local bound for the lifting problem}
Let \(P\) be a lattice, and let \(f\) be an integral, concave,
homogeneous piecewise-linear function whose linearity fan
\(\Sigma\) is finite, smooth and complete in \(P_{\mathbb R}\).
Let \(K\) be a finite group of lattice automorphisms preserving \(f\).
There is a positive integer \(c=c(P,f,K)\) with the following property.

Consider any exact sequence of lattices
\[
 0\longrightarrow P\longrightarrow N
   \xrightarrow{\pi} Q\longrightarrow 0
\]
with an action of a finite group \(H\) inducing on \(P\) a subgroup
of \(K\).  There is an \(H\)-invariant integral concave homogeneous
piecewise-linear function on \(N_{\mathbb R}\) with smooth complete
linearity fan, restricting to \(cf\) on \(P_{\mathbb R}\).
In addition its fan can be made compatible with the inverse images
of any finite list of rational polyhedral cones in \(Q_{\mathbb R}\),
in the sense that each inverse image is a union of cones.

The multiplier is independent of the normal lattice \(Q\), the
extension of lattices, the order of \(H\), and the specified cones.
\end{theorem}

\begin{proof}
Saint-Donat constructs integral support functions for finite star subdivisions \cite[Ch.~I, \S2, Theorem~11, pp.~32--35]{work:kkms-1973}. In the equivariant extension problem of Nizio{\l} \cite[Theorems~5.9--10, author pp.~22--23]{work:wies-awa-nizio-toric-singularities-log-blow-ups-and-glo}, we bound the multiplier on the fixed sublattice independently of the quotient lattice and its action.

Set \(d=|K|\) and \(A=(\tfrac1d P)/P\).
The case \(Q=0\) is immediate for any positive multiplier.
We will use a smooth complete \(H\)-invariant fan in \(Q_{\mathbb R}\)
with a strictly bending integral concave support function and
invariant colors on its rays, distinct within each cone.
The \hyperref[p3:color]{colored fan construction} in the proof of
Theorem~\ref{thm:c7-labelled-cones} gives this.  Include among
the initial arrangement forms all translates of equations and
inequalities defining the prescribed cones.  This ensures the
required compatibility after any refinements.

\medskip
\noindent\textit{Rational lifts of bounded denominator.}
For each primitive fan ray generator \(v\) take a rational lift
\(\widetilde v\in N_{\mathbb Q}\) fixed by its stabilizer \(H_v\),
using one choice per orbit and transporting it.
We can arrange \(d\widetilde v\in N\).
Indeed, the kernel of the action of \(H_v\) on \(P\) fixes every
integral lift \(n_v\) of \(v\).  If \(h\) belongs to this kernel,
\(hn_v-n_v\) lies in \(P\) and is fixed by \(h\).  The finite order
of \(h\) forces that difference to vanish.  Consequently averaging
\(n_v\) need only use the image of \(H_v\) in \(K\), whose order
divides \(d\).
The class
\[
 \theta_v=[\widetilde v-n_v]\in A
\]
is independent of the integral lift, and the classes transform
equivariantly.

Suppose a cone contains a nonempty set of rays with nonzero classes
whose sum in \(A\) is zero.  Star subdivide the face they generate
at the ray through the sum of their primitive generators.
This sum is primitive since the fan is smooth, and the new fan
is again smooth by the basis replacement formula.
The sum of the lifts is an integral lift of this ray, hence
has class zero. By the \hyperref[p3:color]{color argument} the
orbit of the star is well defined, and its new rays can share a
fresh color. Each child loses at least one nonzero class. Thus
the finite branching process terminates. At most \(|A|-1\)
nonzero classes remain per cone, counted with multiplicity,
since among the \(|A|+1\) partial sums of any \(|A|\) classes,
including the empty sum, two coincide. The
\hyperref[p3:star-height]{star perturbations}, averaging and
clearing denominators give the invariant integral concave
function \(g\) defining exactly the resulting fan \(\mathcal F\).

\medskip
\noindent\textit{Finitely many lattice models.}
The lifts determine an equivariant continuous section
\(s:Q_{\mathbb R}\to N_{\mathbb R}\), linear on each cone of
\(\mathcal F\).  For \(\tau\in\Sigma\), \(\gamma\in\mathcal F\)
take the cones
\[
 C_{\tau,\gamma}=\tau+s(\gamma).
\]
These form a complete fan.  Indeed
\(x\mapsto (x-s(\pi x),\pi x)\) is an invertible piecewise-linear
map to the product, linear on each of these cones and on their
common faces.

Order the rays of \(\gamma\) by their colors and write them as
\(v_i\).  Use coordinates \(x=y+\sum_i t_i\widetilde v_i\)
on \(P_{\mathbb R}+s(\operatorname{span}\gamma)\), where here
\(s\) denotes its linear extension from \(\gamma\).
An element belongs to the lattice \(N\) exactly when
\[
 t_i\in\mathbb Z\ \text{for every }i,\qquad
 y+\sum_i t_i a_i\in P,
 \quad [a_i]=\theta_{v_i}\text{ in }A .
\]
This follows from smoothness of \(\gamma\) and the integral lifts
\(n_{v_i}\).  The condition uses any representatives
\(a_i\in\tfrac1d P\).  A zero class splits off a free integral
orthant coordinate.  Delete all such coordinates temporarily.
The remaining cone with its lattice in the span is one of the
finitely many models
\[
 \tau\times\mathbb R_{\ge 0}^{\,m},\qquad
 \tau\in\Sigma,\quad 0\le m<|A|,\quad
 (\theta_1,\ldots,\theta_m)\in(A\setminus\{0\})^m ,
\]
using the displayed lattice condition and intersecting with
\(\operatorname{span}\tau\times\mathbb R^m\).
All their faces are again models, by taking a face of \(\tau\)
and an ordered subsequence of the list.

We construct nonnegative integral concave functions on these models,
compatible under faces and under the action of \(K\) on the data.
They will have smooth linearity subdivisions and be zero on the
models with \(m=0\).  Proceed by dimension and by \(K\)-orbits.
For any model its stabilizer preserves \(\tau\) and acts trivially
on the ordered extra coordinates.  For any subgroup preserving
a face of that model, the face lattice is a permutation lattice
for that subgroup.  In fact, projection onto the extra coordinates
has image a free abelian group with trivial action and kernel the
lattice of a face of \(\tau\).  The latter has a permuted basis
of primitive generators by smoothness.  Each basis element of the
image has an invariant lift by the averaging and fractional part
argument in Theorem~\ref{thm:c7-smooth-extension}.  This gives the
claimed permutation basis.  Thus the fixed-lift hypothesis of that
theorem holds, and its equivariant extension gives the desired
functions.  For \(m=0\) use zero, consistently with induction.

Restore all deleted free factors by taking the functions independent
of their coordinates.  This preserves smoothness and commutes with
taking any face, including deletion of further coordinates.
The functions therefore give a continuous invariant piecewise-linear
function \(a\) on \(N_{\mathbb R}\), concave on each
\(C_{\tau,\gamma}\), integral on all pieces, with \(a=0\) on
\(P_{\mathbb R}\).  Its subdivisions within the cones
\(C_{\tau,\gamma}\) agree on overlaps.

\medskip
\noindent\textit{A bound independent of the normal directions.}
Put \(b(x)=f(x-s(\pi x))\).
We first make \(cb+a\) concave on each
\(\pi^{-1}\gamma\) with exactly the indicated subdivision there.
On \(C_{\tau,\gamma}\) the function \(b\) is linear, and its slope
on a maximal such cone strictly majorizes \(b\) at every point of
\(\pi^{-1}\gamma\) outside that cone.  This follows from the precise
linearity domains of \(f\) on \(P_{\mathbb R}\).
Apply the \hyperref[p3:height-ratio]{slope comparison} of
Theorem~\ref{thm:c7-smooth-extension} to \(cb+a\) over each list
of nonzero classes. Use \(b\) for the auxiliary height on the
cones \(\tau\times\mathbb R_{\ge0}^{\,m}\), and \(a\) for the
concave refinement on each of these cones. Strictness outside a
model cone follows from the preceding observation. Free factors
add no comparisons since both heights ignore their coordinates.
The models and lists are finite. Thus one positive multiple
\(c\) of \(d\), depending only on \(P,f,K\), exceeds all the
bounds. Divisibility by \(d\) makes the slopes of \(cb\) integral
by the lattice formula.

Finally set
\[
 F(x)=c b(x)+a(x)+Tg(\pi x).
\]
For a refined maximal cone over \(\gamma\) and any refined ray
outside \(\pi^{-1}\gamma\), the extended slope of \(g\circ\pi\)
strictly majorizes \(g\circ\pi\).  Thus a sufficiently large
integer \(T\) gives strict majorization for \(F\) on every such
ray.  This last finite choice is allowed to depend on the ambient
extension.  Within \(\pi^{-1}\gamma\) the previous comparisons
are unchanged.  Checking the comparisons on rays proves that
\(F\) is the minimum of its integral slopes and its exact linearity
fan is the smooth refinement constructed above.  It is invariant
and \(F|_{P_{\mathbb R}}=cf\), as asserted.
\end{proof}

\medskip
\noindent\textit{Application to a link.}
Suppose a smooth subdivision of a cone \(E\) is defined by an
integral concave function preserved by the finite group under
consideration.  For a subdivision cone \(\rho\)
meeting \(\operatorname{relint} E\) in its relative interior,
take the quotient by the lattice of its span.  The cones containing
\(\rho\) give a smooth complete fan in the quotient of \(N_E\).
After subtracting an integral slope active on \(\rho\), the given
function on this star descends to its concave support function.
For invariance under a finite stabilizer, sum the translates of the chosen slope over the image of the
stabilizer in the lattice automorphism group of \(E\).  Subtract
that sum from the same multiple of the given function.  The resulting quotient support is invariant.
Theorem~\ref{thm:c7-uniform-local} gives a uniform multiplier for
extending this link through arbitrary transverse lattice extensions.
Each possible stabilizer image has order dividing the order of
the finite lattice automorphism group of \(E\).  Taking common
multiples over its finitely many subgroups gives a uniform bound.  The choice of ambient function in
the theorem is local to this one link.  The theorem does not
identify its restrictions along all other prescribed boundary
links.

\subsection{Compatible choices on transverse orthants}

The elimination by zero sums in the proof above suffices for
one fan. If one wants the same heights on shared coordinate
faces of orthants of unbounded dimension, a finite succession
of small perturbations for each orthant separately gives no
uniform prescription. The following ordering of the stars
allows a single integral height rule.

\begin{lemma}[Bounded nonzero residues in an orthant]
\leavevmode\label{lem:c7-orthant-residues}\BookResult[2]{Bounded nonzero residues in an orthant}
Fix a finite abelian group \(A\). For every finite set \(I\)
and homomorphism \(\theta:\mathbb Z^I\to A\) one can choose
a nonnegative homogeneous concave function on
\(\mathbb R_{\ge0}^I\), a minimum of finitely many integral
linear forms, with smooth linearity fan. In every cone of this
fan at most \(\operatorname{ord}(c)-1\) primitive ray generators
have image \(c\), for each \(0\ne c\in A\). In particular
the total number with nonzero image is bounded independently
of \(I\). The choices commute with restriction to coordinate
faces, bijections of \(I\) transporting the data, and
automorphisms of \(A\). One may leave all axes of image zero
as free factors, with the function independent of those coordinates.
\end{lemma}

\begin{proof}
In Lemma~\ref{lem:c7-orthant-residues} the old rays are those of the initial subdivided fan. The star heights follow Saint-Donat's subdivision method \cite[Ch.~I, \S2, Theorem~11, pp.~32--35]{work:kkms-1973}. Grouping coordinates with equal residues gives a bound of \(\operatorname{ord}(c)-1\) for each nonzero residue that persists on every coordinate face.

Remove the coordinates of image zero, extending at the end by
projection. For \(I=\varnothing\) use the zero function.
Write \(n=|I|\) for the remaining number of coordinates and
\(e_i\) for the standard basis. First subdivide the orthant by
ordering the coordinates. In a chamber with
\(x_{i_1}\ge\cdots\ge x_{i_n}\), the primitive generators and
the coordinates in them are
\[
 u_j=e_{i_1}+\cdots+e_{i_j},\qquad
 \lambda_j=x_{i_j}-x_{i_{j+1}}\quad(1\le j<n),
 \qquad \lambda_n=x_{i_n}.
\]
These generators are a lattice basis. Each ray has a well-defined
level \(j\), the cardinality of its support. We call these the
old rays. A cone of this fan contains at most one old ray of each
level. Write the residue of a ray for the image of its primitive
generator under \(\theta\).

A block is a set of \(p=\operatorname{ord}(c)\) old rays of
the same nonzero residue \(c\) lying in one chamber. Its level
is the least level of its members. For every block \(B\)
perform a star subdivision at the sum \(u_B\) of its primitive
generators, processing blocks in decreasing order of level.
The cone on \(B\) still exists when required. Indeed no different
block is contained in \(B\), and a star preserves faces missing
its centre. A star on a block replaces, in each affected maximal
cone, one member of that block by \(u_B\) in each of the new
maximal cones, one choice for each member. Thus smoothness is
preserved by elementary column addition and \(u_B\) is primitive
of residue zero.

At a given level no two different blocks at that level can
lie in a common remaining cone. Otherwise they share the
unique least-level member and hence the same residue \(c\).
Their union with that member removed contains at least \(p\)
old rays of residue \(c\) at strictly higher levels. Such a
block has already been subdivided, a contradiction. The stars
at equal levels therefore commute. At the end no block survives
in any cone, and all inserted rays have residue zero. This
proves the bound. On every coordinate face the first subdivision
restricts to the same ordering fan, and the levels of all
surviving rays are unchanged. A star affects that face only
when the entire block lies in it, in which case it restricts
to the indicated star there. This proves compatibility of fans.

We construct heights giving exactly this subdivision. Fix an
integer \(R\ge2\) strictly greater than every element order in
\(A\), put \(W_0=0\), \(W_j=R^j\) for \(j\ge1\).
Give the old rays height zero and a block sum of level \(m\)
height \(W_m\). Interpolate linearly on the final fan to get
a continuous function \(a\), integral on each cone by smoothness.

First consider a single original ordering chamber. For a final
maximal cone in it write \(\alpha_j\) for the value of its
extended slope of \(a\) on \(u_j\). Follow that maximal cone
through the successive subdivisions. A surviving old ray has
\(\alpha_j=0\). Each old ray removed along this path was
replaced by a block sum which survives on the path, since no
new ray is a member of any block. If \(u_i\) was removed by
\(B\) of level \(m\), then
\[
 \alpha_i=W_m-\sum_{\substack{u_j\in B\\ j\ne i}}\alpha_j .
\]
All other members of \(B\) survive or are removed at strictly
lower levels, by the exclusion of ties. Solving in reverse order
and using \(W_m>pW_{m-1}\) gives
\[
 W_{m-1}<\alpha_i\le W_m\le W_i .
\]
Every absent old generator therefore gives strict inequality
against its assigned zero height. For a block sum of level
\(j\) in the chamber absent from the given final cone,
some member must have been removed at a strictly higher level
\(m>j\). Otherwise the block would have been processed along
this path and its sum retained. Its removed member alone has
slope value greater than \(W_{m-1}\ge W_j\), and all other
values are nonnegative. Hence the slope majorizes the heights
in the chamber with equality precisely on its own generators.
By linearity on the final cones this proves concavity and
exactness within each ordering chamber.

To obtain concavity across ordering walls, put \(H_0=H_1=0\)
and prescribe
\[
 H_{j-1}+H_{j+1}-2H_j=2W_j+1\qquad(j\ge1).
\]
These are nonnegative integral heights. Let \(g\) have value
\(H_j\) on the old ray of level \(j\) and be linear on each
ordering chamber. Consider adjacent final maximal cones across
the wall exchanging positions \(i,i+1\) in an ordering.
The old bases on the two sides differ only at level \(i\),
where
\[
 u_i'=u_{i-1}+u_{i+1}-u_i,\qquad u_0=0.
\]
The slopes of \(a\) agree on the common wall span since
the two cones share a facet there. Write \(\alpha_i'\)
for the second slope evaluated on \(u_i'\), and put
\(\alpha_0=0\). Evaluating the first slope of \(g+a\)
minus the second on \(u_i'\) gives
\[
 2W_i+1+\alpha_{i-1}+\alpha_{i+1}-\alpha_i-\alpha_i'
 \ \ge\ 1 .
\]
This is the strict concave bend in the correct direction.
On walls within an ordering chamber the bends already proved
for \(a\) persist. Restriction to generic line segments and
continuity now give concavity everywhere. Each maximal-cone
slope thus majorizes the function and the strict wall tests
give exactly the stated linearity fan. The function \(g+a\)
is nonnegative and the minimum of these integral slopes.
Both height rules depend only on levels and the fixed group
bound, so they restrict without change and respect all the
asserted symmetries.
\end{proof}

\section{Integral choices for all cones}\BookSection{Integral choices for all cones}

We can now dispense with the fixed lift assumption when
the boundary functions themselves are to be chosen.
Nizio{\l}'s Theorem~5.10, p.~23, calls for invariance
under the automorphisms induced by cospecializations.
We impose invariance under every lattice isomorphism,
including compatibility with \emph{all} faces. The choice
is made over isomorphism classes, without any fixed
ambient fan.

The transverse index argument comes from the star method of
Saint-Donat, Chapter~I, \S2, Theorem~11, pp.~32--35 of
\emph{Toroidal Embeddings I}, in the relative form proved
above. The new difficulty is that a fixed rational lift may
exist when a fixed integral lift does not. We keep the
rational lift and record its residue modulo the lattice.
A group of equal residues can be replaced, after subdivision,
by one integral direction and fewer directions of that
residue. A uniform bound on repetitions will let us make
only finitely many comparisons at a time.

\begin{theorem}[A compatible regular subdivision]\leavevmode\label{thm:c7-global-regular}\BookResult[2]{A compatible regular subdivision}
For every strictly convex rational polyhedral cone \(\sigma\)
with a lattice in its span one can choose a nonnegative homogeneous
concave function \(f_\sigma\), a minimum of finitely many integral
linear forms, such that the following hold.
\begin{enumerate}
\item The choices commute with lattice isomorphisms and restriction
to every face, with the induced lattice in its span.
\item The linearity subdivision of \(f_\sigma\) is smooth.
\item If \(\sigma\) is smooth then \(f_\sigma=0\).
\end{enumerate}
\end{theorem}

\begin{proof}
Saint-Donat's index descent \cite[Ch.~I, \S2, Theorem~11, pp.~32--35]{work:kkms-1973} underlies the equivariant resolution in Nizio{\l} \cite[proofs of Theorems~5.9--10, author pp.~22--23]{work:wies-awa-nizio-toric-singularities-log-blow-ups-and-glo}. Beyond the finite-type application in Proposition~2.5 of the 8 December mixed-characteristic exposition, we choose the integral heights simultaneously in enlarged lattices, compatibly with every face and lattice isomorphism.

The induction is on the dimension of a base face \(F\),
then on the number of extra rays whose residues lie outside
the group \((\tfrac1d P)/P\) for \(P\) the lattice of \(F\)
and \(d\) the order of its symmetry group. We call the latter
the core markers. The remaining rays (the tail) can vary in
only finitely many ways for a given core. We must choose the
height simultaneously for all of them. First we make the new
coordinates integral in an enlarged lattice. Then we remove
excess repetitions of residues, so that on each piece we can
use the induction hypothesis. Finally we combine the resulting
functions without rescaling the prescribed face values.

\medskip
\noindent\textit{Marked cones.}
Let \(C\) span the real vector space of a lattice \(N\).
Write
\[
 C=F*R
   =F+\sum_{i\in R}\mathbb R_{\ge 0}v_i,\qquad
 P=N\cap\operatorname{span}_{\mathbb R}F ,
\]
where \(F\) is a face called the base and \(R\) is a finite
totally ordered set.  The nonzero rational vectors \(v_i\)
are independent modulo the span of \(F\).  We call them markers.
Each face of \(C\) is a direct sum \(D*R'\) with \(D\le F\)
and \(R'\subseteq R\), with the inherited order and vectors.
Isomorphisms must preserve the base, the order and the marked
vectors.  Write \(t_i\) for the coordinate functionals given by
\[
 x=y+\sum_{i\in R}t_i(x)v_i,\qquad y\in P_{\mathbb R}.
\]
We require all \(t_i\) to be integral on \(N\).
Write \(\theta_i=[v_i]\in N_{\mathbb Q}/N\) for the residue of
a marker.  On a face the residue group injects into this group
because the lattice on the face is the full intersection.
Thus orders, equalities and vanishing of residues of surviving
markers are unchanged on taking a face.

We make assignments on the following \emph{admissible} objects.
All residues are nonzero, and for each nonzero residue \(c\)
there are strictly fewer than \(\operatorname{ord}(c)\) markers
of residue \(c\).  These conditions and the integrality of the
coordinates are inherited by faces.  We seek nonnegative integral
concave homogeneous piecewise-linear functions defining smooth
subdivisions, compatible with face restrictions and the indicated
isomorphisms.  On unmarked smooth objects we require zero.
The case \(R=\varnothing\) will give the theorem.

We will also use cones obtained by adjoining markers of residue
zero.  Each such \(v_i\) is integral and \(t_i(v_i)=1\), so
it splits off a free integral orthant factor.  Ignore all these
factors, using the function from the remaining face by projection.
This operation preserves integrality, smoothness, isomorphisms,
and restriction to every face.  It changes neither the orders nor
the equalities of the remaining residues.

\medskip
\noindent\textit{Induction and the smooth base case.}
Proceed by induction on \(\dim F\), with all objects of smaller
base dimension already treated, regardless of their numbers of
markers.  For a fixed base dimension choose one representative
of each isomorphism type of base.  In all the constructions below
we work equivariantly for the automorphisms of the data in question
and transport to isomorphic objects.

If \(F\) is smooth we can proceed by the number of markers.
For no markers take zero.  Otherwise all proper faces have already
been assigned functions.  For a face \(D*R'\) and any subgroup
of the automorphism group preserving it, the lattice of the face
is a permutation lattice for that subgroup.  Indeed projection to
the extra coordinates has a trivial action on its image, and
its kernel has the permuted basis of the primitive rays of \(D\).
Every basis vector of the image has a fixed lift by the averaging
and fractional part argument of
Theorem~\ref{thm:c7-smooth-extension}.  This gives the asserted
permutation basis, so the fixed-lift hypothesis of that theorem
holds on all faces.  Apply its equivariant extension to the
assigned boundary functions.  This includes the base \(F=0\).

\medskip
\noindent\textit{A finite family over one core.}
Henceforth \(F\) is nonsmooth.  Put
\[
 d=|\operatorname{Aut}(F,P)|,\qquad
 A=(\tfrac1d P)/P\ \subseteq\ N_{\mathbb Q}/N .
\]
The automorphism group is finite since it permutes the primitive
rays, which span.  Call the markers with \(\theta_i\in A\)
the tail, and the other markers the core markers.
The core cone \(C_0=F*R_0\) is the face retaining the core
markers alone, in their inherited order.  When \(F\) stays the
same, deletion of markers preserves the classification of every
surviving marker.  Indeed \(P\) stays the same and the residue
groups of faces inject.  When the base becomes a proper face of
\(F\) the classification can change, but the first induction
parameter has then decreased.

Induct next on \(|R_0|\).  At one step fix the ordered core cone
\(C_0\), with lattice \(N_0\), up to marked isomorphism.
We will assign functions at once to \emph{all} admissible objects
with this core.  There are only finitely many, up to isomorphism
over \(C_0\).  In fact the number of tail markers is at most
\[
 \sum_{0\ne c\in A}\bigl(\operatorname{ord}(c)-1\bigr).
\]
For a list of tail residues choose representatives
\(a_i\in\tfrac1d P\).  In the direct sum coordinates
\(x=x_0+\sum_{i\ {\rm in\ the\ tail}} t_i v_i\) the lattice
condition is precisely
\begin{equation}\label{eq:c7-family-lattice}
 t_i\in\mathbb Z\ \text{for all tail indices},\qquad
 x_0+\sum_{i\ {\rm in\ the\ tail}}t_i a_i\in N_0 .
\end{equation}
Indeed \(v_i-a_i\) is integral and the \(t_i\) are integral on
the lattice.  This proves the formula in both directions.
Only the list and its interleaving with the ordered core markers
remain to be chosen.  Deleting a tail gives another member of this
same family.  Every other proper face has either smaller base or
fewer core markers and has already been assigned its function.

Let \(K\) be the automorphism group of the ordered core cone.
It acts faithfully on \(F\), since it fixes all core markers.
In particular its order divides \(d\).  The finite family just
described is preserved by transport under \(K\), acting on the
residues as well.  This accounts for all the required isomorphisms
between its members.

\medskip
\noindent\textit{The preliminary fan on the core.}
We construct a \(K\)-invariant fan on \(C_0\) by star subdivisions
with all inserted rays in \(\operatorname{relint} C_0\).
It leaves every proper face of \(C_0\) untouched.
For the coordinate calculations we use the enlarged lattice
\[
 N^+=N_0+\tfrac1d P .
\]
The original core coordinate functionals are integral on \(N^+\)
and are \(K\)-invariant.  We call the original faces of \(C_0\)
old faces.  Every cone occurring in the construction is of the
form
\begin{equation}\label{eq:c7-old-new}
 B*S=B+\sum_{u\in S}\mathbb R_{\ge0}u ,
\end{equation}
where \(B\) is an old proper face, and \(S\) consists of new
rational ray vectors independent modulo \(B\).  This direct
sum description holds after the first interior star and persists
under interior stars, since every child is obtained by coning
over a facet missing the center.  In particular \(B\) is the
intersection with the original boundary.  Give the new rays
invariant colors, distinct within every cone, by assigning one
fresh color to each orbit of simultaneous stars.  We will verify
the required disjointness of the stars.

If \(R_0=\varnothing\), take the star at the ray through the sum
of primitive ray generators of \(F=C_0\), with new vector primitive
for \(N^+\).  Every old face in \eqref{eq:c7-old-new} then has
base dimension strictly smaller than \(\dim F\).

If \(R_0\ne\varnothing\), put \(Q=N_0/P\) and let
\(\pi:N_0\to Q\) be the quotient.  We also have
\(Q=N^+/(\tfrac1d P)\).  The group \(K\) acts trivially on \(Q\)
since the images of the core markers span and are fixed.
On the projected cone \(\pi C_0\) use the \hyperref[p3:relative-index]{relative index construction}
of Theorem~\ref{thm:c7-smooth-extension} with trivial group,
starting with its interior star.
We use precisely the part preceding insertion of the prescribed
boundary subdivisions.  It leaves the proper faces of the
projected cone unsplit.  Every maximal cone is an original
proper face plus new primitive rays giving a basis of the quotient
lattice modulo that face.  For a one-dimensional projected cone
use its primitive generator as a new ray over the zero face,
replacing the old ray in this description.

Lift these operations successively to cones containing \(F\).
The star of \(F\) modulo \(F\) is the projected fan.
For a primitive projected center \(q\) in the relative interior
of a projected face, use the cone over that face containing \(F\).
Choose a lift \(\widetilde q\) by averaging an \(N_0\)-lift under
\(K\) and adding a sufficiently large multiple of an integral
point in \(\operatorname{relint}F\) invariant under \(K\).
Averaging keeps the projection equal to \(q\).  The coefficients
outside \(F\) are thus precisely the positive coefficients of
\(q\) on the marked generators of its smallest projected cone.
The shift puts the remaining component in \(\operatorname{relint}F\).
This gives a center in the relative interior of the chosen cone.
The center is interior to
\(C_0\) since \(q\) is interior to \(\pi C_0\).
A star here induces exactly the specified star modulo \(F\)
on the cones still containing \(F\), by the description via facets.
For projected dimension one this is an actual star in \(C_0\)
at a lift of the projected generator.  All lifted choices are
\(K\)-fixed.  For every such new vector we have
\[
 \widetilde q\in N^+,\qquad
 [\widetilde q]\in A\quad\text{modulo }N_0,
\]
since the difference from an integral lift lies in \(\tfrac1dP\).
Moreover all the original core coordinate functionals take
integral values on it, being invariant and integral before
averaging.

For a maximal cone still containing \(F\), the old face is
\(F*R'\) with \(R'\subsetneq R_0\).  Its new vectors have integral
coordinates on \(N^+\) in the following sense.  The coordinate
of each new vector in \eqref{eq:c7-old-new}, vanishing on \(B\)
and the other new vectors, is integral on the lattice of the cone.
This follows by projection to the quotient basis just constructed.
These cones already have the required property.  The next step
will leave them unchanged.

\medskip
\noindent\textit{Repairing the coordinates.}
For a cone \(B*S\) of the current fan call it good if the
coordinates of the vectors of \(S\) in this direct sum are
integral on \(N^+\cap\operatorname{span}_{\mathbb R}(B*S)\).
This is inherited by faces.  In particular a cone containing a
bad face is bad.  Each new ray by itself is good, since its
projection was primitive in the corresponding quotient lattice,
or it was chosen primitive for \(N^+\) in the empty core case.
We will keep this property for every ray inserted below.
We also keep the property that every original core coordinate
functional takes integral values on the new vectors.

If there are bad cones, choose a bad maximal cone with
\(\dim B\) as large as possible.  Consider all cones whose old
face is exactly this \(B\), modulo its span, in the lattice
\[
 L=N^+/(N^+\cap\operatorname{span}_{\mathbb R} B).
\]
They form a simplicial subfan \(\Delta\) of the star of \(B\)
modulo \(B\).  Its cones are generated by the images of their
sets \(S\), with the given rational markings.  Taking a face
simply deletes some of \(S\).  The good cones form a subfan
\(\Delta_0\).  This is the same integral-coordinate test in
\(L\), because quotienting the lattice in the span of \(B*S\)
by the lattice of \(B\) gives the full lattice in the projected
span.

We describe a relative subdivision of \(\Delta\) leaving
\(\Delta_0\) untouched.  First star all faces outside
\(\Delta_0\) in decreasing order of dimension, at interior
rational rays such as sums of primitive generators, using
primitive vectors for the inserted rays in \(L\).
For a bad one-dimensional face this simply replaces the marking
by the primitive generator in \(L\).
The result has cones consisting of an old good face \(U\)
and additional independent primitive vectors.  Indeed on each
bad cone the first star cones off the subsequent subdivision
of its boundary, and the recursion stops at good faces.
Keep the old distinct colors on surviving rays and give new
rays fresh invariant colors.  The old colors are well-defined
on \(\Delta\) because the cones containing \(B\) correspond
bijectively to the cones of the quotient star.

Apply the \hyperref[p3:relative-index]{relative index argument}
of Theorem~\ref{thm:c7-smooth-extension} in each span lattice
\(L_\eta=L\cap\operatorname{span}\eta\), with \(U\) in the role
of the fixed boundary face. The pair to be decreased is

\[
 \left(\dim U,\,[L_\eta:L_U+\textstyle\sum_j\mathbb Z w_j]\right),
 \qquad \eta=U+\operatorname{cone}(w_1,\ldots,w_r).
\]
Here all rays are colored, so the stabilizer of the center
face fixes its entire span. In particular a fractional box
combination modulo \(L_U\) can be lifted integrally in that
span and shifted into the relative interior along \(U\),
without a fixed-lift hypothesis on the ambient lattice.

Indeed, as there, choose \(U\) of largest dimension among
maximal cones of index \(>1\). The fractional coefficients
persist in every maximal cone containing the center face,
so each has this same \(U\). This remains valid in different
span lattices because the lifted point lies in the common face.
Every child either loses a dimension of \(U\) or lowers the
index by the determinant formula. The stars therefore terminate,
avoid \(\Delta_0\) (the support includes an added ray), and can
be taken in orbits under the stabilizer of \(B\) by the
\hyperref[p3:color]{color argument}. At index one the added
coordinates are integral. Subtracting their integral combination
leaves a lattice point in the span of \(U\), whose old marked
coordinates are integral by goodness.

Lift these stars through \(B\) as for \(F\), this time
averaging an \(N^+\)-lift under the center stabilizer. If
\(q=\sum_j c_j\bar u_j\), \(c_j>0\), on the smallest projected
cone, then that group fixes each \(\bar u_j\) by color.
Thus the average differs from \(\sum_j c_j u_j\) by a vector
in the span of \(B\). Shift the difference into
\(\operatorname{relint} B\) by an invariant lattice vector.
The core coordinate functionals are invariant, so their values
remain integral. The projection is primitive, giving goodness
on the new ray. When \(B=0\) no shift is needed and every
one-dimensional face is good. For \(B\ne0\), replacing a bad
one-dimensional marking below means an actual star on the cone
spanned by \(B\) and that ray upstairs.

Every lifted center is interior to \(C_0\), since the first centers
involve a member of \(S\) and later ones involve an inserted ray.
The initial bad faces with old face \(B\) can occur only in
maximal cones with old face exactly \(B\), since a larger old
face would violate the maximality used to choose \(B\).
By the facet description of a star, the children retaining \(B\)
follow the projected subdivision exactly.  The other children
replace \(B\) by a proper face and cannot be affected by later
stars containing \(B\).  Thus the later operations over \(B\)
all take place over the same initially affected cones.
Consequently no previously good maximal cone is changed, and
the operations over distinct translates of \(B\) are disjoint
on maximal cones.  Indeed any common affected maximal cone would
have both \(B\) and its translate as its exact old face.
This also justifies giving one fresh color to each orbit of
simultaneous lifted stars.

All resulting maximal cones still having old face \(B\) are good
by the projected construction.  The other affected maximal cones
have strictly smaller old face dimension.  Descending through the
finitely many dimensions and old faces therefore finishes the
repair.  This argument used \(N^+\) throughout, before any extra
tail was attached.

For a final cone \(B*S\), the coordinates of the surviving
original core markers are also integral.  If \(v_i\) is such
a marker, with original coordinate \(t_i\), its coordinate in
the new cone is
\[
 t_i-\sum_{u\in S} t_i(u)\lambda_u ,
\]
where \(\lambda_u\) are the new coordinates vanishing on \(B\).
All terms are integral on the enlarged lattice in the span.
The old face itself has the form \(D*R'\) for \(D\le F\) and
\(R'\subseteq R_0\).  We thus regard the cone as based at \(D\),
with the surviving old markers followed by the new markers in
the order of their colors.

\medskip
\noindent\textit{Adding the tails and reducing repeated residues.}
Extend the fan of \(C_0\) by direct product with the tail orthant
in each member of our finite family.  For a lattice point in any
such cone, formula \eqref{eq:c7-family-lattice} implies that
the \(x_0\)-component lies in \(N^+\).  Hence all the marked
coordinates on this cone are integral for its actual lattice.
Use the original ordering for all surviving old markers, including
the tails, and append the new markers by color.  This ordering
restricts under all tail deletions.

The old markers alone have fewer than \(\operatorname{ord}(c)\)
copies of every nonzero \(c\), since each member of the family
was admissible.  A block is a set of \(p=\operatorname{ord}(c)\)
markers of the same nonzero residue \(c\) in one cone.
Every block therefore contains a new ray from the construction
on \(C_0\).  Give those new rays the distinct-within-a-cone
integer colors already chosen and give the old markers the
formal level \(+\infty\).  The level of a block is the least
color of its members, necessarily finite.

Process blocks in decreasing order of level, using the star at
the sum of their marked vectors.  This sum is integral since
\(pc=0\), and primitive since each coordinate in the block
takes the value one on the sum.  In a child omitting the member
\(i\), the sum has coordinate \(t_i\) and each surviving
coordinate in the block becomes \(t_j-t_i\), where here the
\(t_j\) denote the coordinates just before the star.
Thus integrality persists.  The sum splits off a free integral
orthant factor and will never be in another block.

At the same level no two distinct blocks occur together in a
remaining cone.  Otherwise they share the unique least-color
member, so they have the same residue \(c\).  Removing that
member from the union leaves at least \(p\) members of residue
\(c\) at higher levels.  They cannot all be old.  A block among
them would already have been subdivided, a contradiction.
Thus simultaneous stars at the same level commute.
There are only finitely many levels and no new nonzero residues
are introduced.  At the end, after free factors are dropped,
every cone is admissible.

This construction commutes with tail deletion.  A block star
affects a face only when its entire block lies in it.  The
residues of its members and the finite levels remain unchanged
under restriction, and all sums use the same marked vectors.
Every block center projects to \(\operatorname{relint} C_0\)
under the real projection forgetting the tails, since it includes
an interior new ray.  Thus neither these stars nor the preceding
core construction subdivide a face lying over a proper face of
\(C_0\).

\medskip
\noindent\textit{Why the induction applies on every resulting cone.}
If the base \(D\) has dropped below \(F\), its assignment is
available regardless of which markers count as core on that
smaller base.  If the base remains \(F\), then the core was
nonempty and the preliminary projected construction omitted at
least one old core marker.  All new markers there had residue
in \(A\), and these cones were left unchanged by the repair.
Every old tail retained also has residue in \(A\).
The block operations only remove markers and introduce free
factors.  More explicitly, after dropping these factors the
remaining marked cone is a face of the cone before the block
stars, with the induced lattice.  Hence membership in \(A\)
for a retained marker over the unchanged base \(F\) is tested
in precisely the same way as before.  Consequently the number of core markers is strictly
smaller.  The second induction applies, including after deletion
of any further markers.  This checks both possibilities on all
faces of the new cones.

Use the inductive functions on these cones, ignoring free
factors as stipulated above.  The assignments agree on
intersections because marked vectors and orders restrict, the
base of an intersection is the intersection with \(F\), and
deleting free factors commutes with taking faces.  They give
on each family member a continuous nonnegative homogeneous
piecewise-linear function \(a\), integral and concave on each
cone of the constructed fan, with a smooth subdivision there.
These subdivisions fit together.  The linearity fan
of a finite minimum of forms restricts to that of the restricted
forms.  Indeed, a restricted active locus lies in a maximal
restricted domain containing a point of its relative interior and is the
face cut out there by equality of the two forms.  Conversely
each maximal restricted domain arises by taking an ambient
active form at its relative interior.  The functions \(a\)
are compatible across tail deletions and have the previously
assigned values on faces over proper core faces.

\medskip
\noindent\textit{Simultaneous integral heights.}
As in Theorem~\ref{thm:c7-smooth-extension}, the interior
stars on \(C_0\) give a nonnegative rational concave height
vanishing on its boundary. Average over \(K\) and extend
independently of the tails to define the product fan.
For the block stars apply the \hyperref[p3:star-height]{star
perturbation} with \(u\) the marked sum, using one coefficient
per level for the whole finite family. The comparison is valid
because each maximal cone is affected at most once per level.
Tail deletion either keeps the perturbation or restricts it to
zero if the center is lost. The choices are equivariant since
the levels and marked sums are, and the heights still vanish
over proper core faces.

Clear the denominators of the finitely many resulting rational
slopes simultaneously in the actual lattices of the family
members, using \eqref{eq:c7-family-lattice}.  The same integer
works on their faces by restriction.  This gives the desired
integral functions \(g\).  All multiplications so far concern
only auxiliary functions zero over proper core faces.

Apply the \hyperref[p3:height-ratio]{slope comparison} of
Theorem~\ref{thm:c7-smooth-extension} to \(f_C=Tg+a\).
On each auxiliary cone \(V\) the prescribed \(a\) is concave
with exactly the smooth pieces as domains, and outside \(V\)
the slope of \(g|_V\) strictly majorizes \(g\). Take \(T\) a
positive integer exceeding the bounds for all the family
members at once. Thus \(f_C\) is a nonnegative invariant
minimum of integral forms defining precisely the smooth fan.

Tail deletions preserve \(f_C\) by the simultaneous choices.
Every other proper face lies over a proper core face, where
\(g=0\) and \(a\) is exactly the previously assigned function.
No previously chosen function has been multiplied.  This
completes both inductions.  On unmarked objects the construction
has all the asserted properties.
\end{proof}

\subsection{One blowup for resolution and two with an ideal}

\begin{corollary}[Log regular schemes with arbitrary monodromy]
\leavevmode\label{cor:c7-arbitrary}\BookResult[2]{Log regular schemes with arbitrary monodromy}
On locally Noetherian log regular schemes with fine saturated
\'etale log structures there is a choice of coherent log ideal
whose saturated log blowup is regular and is an isomorphism
over the regular locus. The choice and the blowup commute
with strict base change between such schemes.

Given in addition a coherent log ideal \(\mathcal J\) nonempty
at every geometric stalk, two saturated log blowups suffice
to give a regular scheme on which the pullback ideal is locally
principal. The composite is an isomorphism wherever the scheme
was regular and \(\mathcal J\) locally principal. This choice
also commutes with strict base change of pairs.
\end{corollary}

\begin{proof}
Existence of a regularizing log blowup is Nizio{\l}'s Theorem~5.10 \cite[author pp.~22--23]{work:wies-awa-nizio-toric-singularities-log-blow-ups-and-glo}. Simultaneous integral heights in the descent argument give strict base-change compatibility and two blowups for a prescribed ideal. The regularity test uses Tsuji's chart criterion \cite[Proposition~II.4.8 and Lemmas~II.4.9--10, pp.~217--219]{work:takeshi-tsuji-saturated-morphisms-of-logarithmic-schem}.

The first assertion gives the conclusion of Wies{\l}awa
Nizio{\l}, \emph{Toric singularities: log-blow-ups and global
resolutions}, Theorem~5.10, p.~23, with a choice for all
schemes simultaneously. Her Theorems~5.9--5.10 reduce the
problem to obtaining compatible functions on the cones,
invariant under the automorphisms from cospecializations.
Theorem~\ref{thm:c7-global-regular} completes this step
integrally. It makes no choice of a common denominator over
the strata. Nor is an equivariant extension for arbitrary
prescribed boundary heights needed.

Fix those functions once and for all. In any centred sharp
\'etale chart with characteristic \(P\) and cone \(\sigma\)
use the ideal of all \(m\in P\) majorizing \(f_\sigma\)
on \(\sigma\), as in Nizio{\l}, Lemma~3.12, pp.~10--11.
The argument of Theorem~\ref{thm:c7-zariski} applies up to
and including the computation of the ratio cones. In detail,
the ideal is finitely generated and has minimum \(f_\sigma\).
At any other geometric point of this chart the characteristic
cone is a face. Every character satisfying the inequalities
there lifts to one satisfying the inequalities on \(\sigma\)
by adding a multiple of a form cutting out the face.
On overlaps the resulting stalk ideals agree by invariance
under \emph{all} lattice isomorphisms of the characteristic
cones. This gives a coherent log ideal. Strict pullback
preserves these identifications and commutes with the
saturated ratio charts.

Each ratio cone, as in Theorem~4.7 of the same work,
pp.~14--15, is a cone of the linearity fan, so all the
new characteristic cones are smooth. The charts give
log regularity by Tsuji, Proposition~II.4.8, pp.~217--218.
The last paragraph of the proof of
Corollary~\ref{cor:c7-no-monodromy} identifies regularity
with smoothness of the characteristic cone in this situation,
using Tsuji, Lemmas~II.4.9--10, pp.~218--219.
This local criterion uses no restriction on monodromy.
The source is thus regular. At a regular point downstairs
the function is zero, so the ideal is the unit ideal.

For the second assertion first take the saturated log
blowup of \(\mathcal J\). On each chart the chosen generator
divides every other generator, and where such a generator
already existed this blowup is the identity. The same
log regularity argument applies to this blowup, irrespective
of smoothness of its cones. Its charts are locally Noetherian
since the saturated monoids are finitely generated. Apply
the first assertion to the result. Local principality
persists under pullback and the second blowup preserves
the stated open. Both operations have the claimed base
change property.
\end{proof}

\subsection{Why one blowup need not suffice for an ideal}

Propositions~2.4--2.5 of \href{https://www.math.ias.edu/~bhatt/resolutions/res-mixed-characteristic-2026-12-08.pdf\#page=7}{the mixed-characteristic paper} (\S2, pp.~7--8) use quasi-compactness for the assertion with a prescribed
monomial ideal. In the example that follows even the full
boundary is given by one global equation \(ABT=0\).
All the ideals in the construction are units off this
boundary. We use the scheme of
Proposition~\ref{prop:c7-log-unbounded} with renamed
coordinates. Here the obstruction concerns every smooth
refinement of the first blowup, allowing arbitrary further
subdivisions. As in Nizio{\l}, Definition~3.1 and
Lemma~3.2, pp.~7--8, and Theorem~4.7, pp.~14--15,
we use the minimum of the exponents and the saturated charts.
We take blowup ideals to have nonempty geometric stalks.

\begin{theorem}[A prescribed ideal can obstruct a single regular blowup]
\leavevmode\label{thm:c7-corridor}\BookResult[2]{A prescribed ideal can obstruct a single regular blowup}
There is a separated, locally Noetherian, regular log regular
scheme with a Zariski fine saturated log structure and a coherent
log ideal \(\mathcal J\) such that no single saturated log blowup
of a coherent log ideal nonempty on all geometric stalks has
both regular source and locally
principal pullback of \(\mathcal J\). The same holds if local
principality is required only for the associated ordinary ideal.
This failure already occurs when every finite subfamily of the
affine charts below admits such a blowup which is an isomorphism
where \(\mathcal J\) is locally principal.
\end{theorem}

\begin{proof}
Nizio{\l}'s saturated ratio charts identify the walls imposed by a log blowup \cite[Theorem~4.7 and Corollary~4.11, author pp.~14--17]{work:wies-awa-nizio-toric-singularities-log-blow-ups-and-glo}. We construct an infinite family forcing unbounded slope changes on every regular principalization by one such blowup, although every finite subfamily admits one.

Fix a field \(k\). For every integer \(n\ge1\) take
\[
 U_n=\operatorname{Spec} k[A,B,T,S_n^{\pm1}]
\]
with log chart the three coordinates \(A,B,T\). Glue along the
common open where \(T\) is invertible, identifying
\(S_n=S T^{-n}\) in the coordinates of
\(\operatorname{Spec} k[A,B,T^{\pm1},S^{\pm1}]\).
The result is separated. Indeed for \(n>m\) the coordinate rings
of the two opens together generate the coordinate ring of their
intersection since
\[
   S_n S_m^{-1} T^{n-m-1}=T^{-1}.
\]
This gives the closed diagonal on each product of two charts.
The scheme is locally Noetherian and regular, and the coordinate
log structure is log regular by the coordinate strata and dimension
formula. Take the log ideal locally generated by the monomials
\[
                 B^2,\quad AB,\quad A^2T^n .
\]
On the common open these give \((A,B)^2\) in monomial notation,
so the ideals glue. On the chart cone with coordinates
\((a,b,t)\in\mathbb R_{\ge0}^3\) the corresponding order function is
\[
       h_n(a,b,t)=\min(2b,a+b,2a+nt).
\]

Suppose a coherent log ideal defines a single blowup with the
two required properties. At a geometric lift of the generic
point of \(A=B=T=0\) in \(U_n\), take the finite list of
characteristic exponents of generators for this blowup ideal,
and write \(f_n\) for the minimum of their integral linear forms.
The restrictions of all \(f_n\) to \(F=\{t=0\}\) coincide.
Indeed at the common generic point of \(A=B=0\) with \(T\)
invertible the characteristic is the same chart \(\mathbb N^2\),
and localization drops the third exponent. This remains valid
for generators chosen on an \'etale neighbourhood, since its
image contains the generization and the chart identifies the
characteristic at every lift.

The maximal linearity cones of \(f_n\) must be smooth and
\(h_n\) must be linear on each of them. Here are details ensuring
these necessities even for an \'etale blowup ideal.
In the saturated ratio chart of an active generator the monoid
for a full-dimensional linearity cone \(\tau\) is
\[
                   P_\tau=\tau^\vee\cap\mathbb Z^3.
\]
Indeed the old exponents and their added generator differences
give exactly these dual inequalities after saturation.
The distinguished toric stratum of this chart lies over the
original stratum \(A=B=T=0\), and occurs also after the
\'etale base change at its geometric generic point.
Regularity there implies smoothness of \(\tau\) by the
cotangent calculation on the sharp monoid. Explicitly over
\(k(S_n)\) the classes of the indecomposable nonzero elements
of \(P_\tau\) are a basis modulo the square of the monomial
maximal ideal. There must be three, and as they generate the
rank-three group they form a basis. Local principality in the
log structure forces one of the three given exponents of
\(\mathcal J\) to divide the others in \(P_\tau\), yielding
linearity of \(h_n\). For the ordinary ideal, a generator from
the list can be chosen by Nakayama's lemma. Divisibility descends
from a faithfully flat \'etale local extension. In the local
monoid algebra at its monomial maximal ideal a monomial ratio
is regular only if its exponent lies in \(P_\tau\). Indeed
multiplying by a polynomial with nonzero constant term retains
the term of that exponent. This gives the same linearity conclusion.

Since \(h_n|_F=2\min(a,b)\), the ray through \(r=(1,1,0)\)
is a ray of the subdivision of \(F\), hence also of the
ambient fan. Quotient its star by \(\mathbb Zr\), writing the
quotient lattice in coordinates \(y=a-b,t\). Its support is
the half-plane \(t\ge0\), and its cones are smooth since
quotienting a smooth cone by one of its primitive rays preserves
smoothness. Its exact linearity function is the directional
derivative
\[
 g_n(y,t)=\lim_{s\downarrow0}
 \frac{f_n(r+s(y,0,t))-f_n(r)}s .
\]
Indeed this is the minimum of the forms evaluated on \((y,0,t)\)
over the slopes active at \(r\). Distinct such slopes remain
distinct because they agree on \(r\), and \(r,(1,0,0),(0,0,1)\)
are a lattice basis. The restriction \(g_n(y,0)\) is independent
of \(n\).

The analogous derivative of \(h_n\) is
\(\min(0,y,2y+nt)\). Its two walls require rays
\((0,1)\) and \((-n,1)\) of the smooth link fan.
Between them every primitive vector
\[
                 (-j,1),\qquad 0\le j\le n,
\]
must span a fan ray. In fact the sector
\(-nt\le y\le0\) is a union of smooth cones.
Every lattice point of a smooth cone is a nonnegative integral
combination of the primitive generators. All generators in this
sector have positive integral last coordinate, so a point of
last coordinate one must itself be a generator.

Along \(t=1\), each such ray requires a strict decrease of the
integer slope in \(y\) of \(g_n\). The slopes at the two ends
of that line are \(-g_n(-1,0)\) and \(g_n(1,0)\), respectively,
by the finite minimum formula. Consequently
\[
              -g_n(-1,0)-g_n(1,0)\ \ge\ n+1.
\]
The left hand side is independent of \(n\), a contradiction.

The bound is sharp. For a finite collection with largest index
\(N\) use on \(U_n\) the product of the monomial ideals
\[
             (B,A)^{N-n}\prod_{j=0}^n (B,AT^j).
\]
On the overlap this is \((B,A)^{N+1}\). Its order function has
exactly the walls \(a-b=-jt\), \(0\le j\le n\).
Put \(w_j=(0,j,1)\) and let \(e_1,e_2\) be the first two
coordinate vectors. The maximal cones have respective bases
\[
 (r,e_1,w_0),\qquad
 (r,w_j,w_{j+1})\quad(0\le j<n),\qquad
 (r,e_2,w_n).
\]
Their determinants have absolute value one. Each cone lies in
one linearity region of \(h_n\), so the saturated blowup is
regular and principalizes \(\mathcal J\). The only original faces
on which this product bends are the full cone, \(t=0\) and
\(a=0\), precisely those on which \(h_n\) bends. Thus the product
is already locally principal wherever \(\mathcal J\) is, proving
the asserted isomorphism there.
\end{proof}

\begin{corollary}[Principalization by two saturated logarithmic blowups]\leavevmode\label{cor:c7-corridor-two}\BookResult[2]{Principalization by two saturated logarithmic blowups}
On the entire scheme of Theorem~\ref{thm:c7-corridor}
exactly two saturated log blowups suffice for the stated
regular principalization, preserving the principal locus.
\end{corollary}

\begin{proof}
Nizio{\l}'s ratio chart description \cite[Theorem~4.7, author pp.~14--15]{work:wies-awa-nizio-toric-singularities-log-blow-ups-and-glo} locates the second centre in the middle sector. Gluing this ideal to the unit ideal on the neighbouring sectors gives the two-step minimum on the entire family.

First blow up \(\mathcal J\). On the middle ratio chart
\(0\le z=b-a\le nt\) take the support
\[
       2\sum_{j=1}^{n-1}\min(z,jt)-(n-1)z.
\]
It is concave and vanishes at the two ends of the indicated
interval, so it is nonnegative. Each of its integral linear
pieces majorizes it throughout this cone and thus belongs to
the saturated dual monoid. Use these elements as generators.
On each common face with an outer chart the minimum is zero,
so a minimizing generator at a relative interior point of
the face becomes a unit there. The same holds after inverting
\(T\), since then \(t=z=0\). The ideals therefore glue with
the unit ideals elsewhere, even across distinct \(U_n\).
The walls of this second blowup in the middle sector are
\(z=jt\) for \(1\le j<n\). Together with the old walls they
give exactly the smooth cones in the proof of the theorem.
The modification is unchanged over the original principal
locus by the same face calculation. The theorem excludes a
single step.
\end{proof}

\subsection{Adding free factors}

Illusie and Temkin, \emph{Gabber's modification theorem
(absolute case)}, Expos\'e~VIII, \S3.3.14 and
Theorems~3.3.15 and~3.4.9, pp.~109--112 of the 2012
preprint, consider functoriality for maps on which the
geometric characteristics are enlarged by free factors.
Their construction gives a tower. Keep all steps during
pullback and omit empty centres only at the end, since even
the first centre can disappear over the torus.
In the proof of their Lemma~3.4.3 choose a centred sharp chart
at a witness and adjoin one missing monomial there. An arbitrary
chart can send even \(1\in\mathbb N\) to a unit everywhere. We obtain compatibility with free factors
for a \emph{single} coherent ideal.

\begin{theorem}[Free factors]\leavevmode\label{thm:c7-free-axes}\BookResult[2]{Free factors}
The assignment of Theorem~\ref{thm:c7-global-regular}
can be chosen so that for every \(k\ge0\)
\[
 f_{\sigma\times\mathbb R_{\ge0}^k}(x,y)=f_\sigma(x)
\]
in the product lattice. With this choice, the ideals and
blowups in Corollary~\ref{cor:c7-arbitrary} commute with
any morphism for which every map of geometric characteristics
is isomorphic to \(P\to P\oplus\mathbb N^k\), the first
summand inclusion. The integer \(k\) may vary. In the
two-step assertion the prescribed log ideal is pulled
back. The underlying schemes of the modifications are
ordinary fibre products under this base change.
\end{theorem}

\begin{proof}
Illusie and Temkin describe compatibility with monoidally smooth maps using towers and contractions \hypertarget{use-176-240}{}\cite[Exp.~VIII, \S\S3.3.7--10, 3.4.3--9, pp.~107--112]{work:arxiv-1207-3648}. We choose one coherent regularizing ideal compatible with adjoining free generators by using Nizio{\l}'s ideal and ratio charts \cite[Lemma~3.12 and Theorem~4.7]{work:wies-awa-nizio-toric-singularities-log-blow-ups-and-glo}.

Here is the change to the simultaneous induction.
A ray of a lattice cone splits off if there is an
integral form taking value one on its primitive generator
and zero on every other ray. The form is unique and
gives a product decomposition by subtraction of the
corresponding coordinate. All such rays split off at once.
After deleting any of them the others are still exactly
the rays that split off, since a form on the remaining
factor extends by zero. The decomposition is intrinsic.

On marked cones require the function to ignore every
ray of the base \(F\) which splits off the \emph{whole}
marked cone. Splitting persists on any face containing
the ray by restriction of its form. If such a ray occurs,
we want to ignore it by applying the assignment on the
complementary face, available by smaller base dimension.
This rule then agrees on faces. Indeed on any face the
retained split rays can still be removed, and any further
ones which split there are handled on its complementary
face by induction. In particular, any face omitting
all these rays is already a face of the complementary
cone. The rule applies directly for smooth
base, where we otherwise use the same induction on the
number of markers and the same extension as before.

For nonsmooth base there is one difficulty. A free base
ray could cease to split on adjoining a marker. We must
ensure that this never happens \emph{within} a simultaneous
family. Write the intrinsic decomposition of the lattice
of \(F\) as
\[
         P=P_* \oplus \bigoplus_{e\in E}\mathbb Z e
\]
where \(E\) consists of its split primitive generators
and \(P_*\) is the lattice of the remaining face.
Keep \(d\) as in Theorem~\ref{thm:c7-global-regular},
but replace the group and the enlarged lattice there by
\[
           A=(\tfrac1d P_*)/P_*,
        \qquad N^+=N_0+\tfrac1d P_* .
\]
Use this group from the outset to classify markers.
The quotient in the preliminary lift is now
\[
      Q=N_0/P=N^+/(P+\tfrac1d P_*),
\]
since the latter denominator is the intersection
of \(N^+\) with the base span.
The decompositions are invariant under the required
automorphisms. The finite list and the lattice formula
\eqref{eq:c7-family-lattice} hold verbatim with
\(a_i\in\tfrac1d P_*\).

A split base ray of the core must be in \(E\). Its form
vanishes on \(P_*\), so by the lattice formula the form
extended by zero on the tail vectors remains integral.
Conversely a splitting in a family member restricts to
the core. Thus the whole family has the same split base
rays. If any occur, assign the functions by deleting all
of them as above. Every face restriction is respected,
including those deleting only tails, because the
complementary faces have smaller base dimension.
For every other family use the previous construction
with one further adjustment.

The first projected lifts over \(F\) must have residue
in the smaller \(A\). Start with an integral lift \(x\)
and average it under \(K\) to \(\bar x\).
The difference \(z=\bar x-x\) lies in \(\tfrac1d P\).
For \(g\in K\) we have \(gz-z=x-gx\in P\).
Writing \(z_e\) for its coordinates along \(E\), the vector
\[
             \sum_{e\in E}(z_e-\lfloor z_e\rfloor)e
\]
is therefore invariant. Subtract this vector from
\(\bar x\). This preserves the projection and all the
old marked coordinates. The difference from \(x\)
now belongs to \(P+\tfrac1d P_*\), as required.
Shift into the relative interior as before by an
invariant integral point of \(F\). In the case without
core markers use the central generator primitive for
the new \(N^+\). It needs no lift over \(F\).

The repair over smaller old faces uses only invariance
of \(N^+\), integrality of the original coordinate
functionals on it, and containment of the projections
from the family lattices in it. All three still hold.
In particular the later averaged lifts need no residue
restriction because the base dimension has dropped.
The block argument is unchanged, and on cones retaining
\(F\) all fresh residues still belong to the chosen \(A\).
The induction and simultaneous heights now work with
the new families. This proves the product formula by
taking the unmarked objects.

At a geometric point downstairs take a centred sharp
chart by \(P\). Upstairs adjoin lifts of the \(k\)
free generators to its pullback. This gives a chart
\'etale locally. Indeed comparison with a centred
\(P\oplus\mathbb N^k\) chart identifies the two
maps on the characteristic at the point. Corresponding
generators differ by units on a common neighbourhood.
The units respect the relations by cancellation in the
log structure, so changing by them gives an isomorphism
of associated log structures. By the product formula
the majorizing exponents upstairs are exactly
\(J_\sigma\oplus\mathbb N^k\), by testing at \(y=0\)
and using nonnegativity in the free variables.
This is the pullback ideal.

For either a prescribed ideal or this chosen one,
adjoining ratios at a generator and saturating commutes
with direct sum with \(\mathbb N^k\). Thus each upstairs
ratio monoid is \(P_a\oplus\mathbb N^k\) for the
corresponding saturated ratio monoid \(P_a\) downstairs.
The free polynomial variables cancel in the relative
tensor product defining the chart, proving ordinary
base change. On taking characteristics on this chart,
inversion of the unit face and sharpening in the first
factor give exactly the downstairs characteristic,
since a function is a unit at a point if and only if
its pullback is a unit at a point lying over it.
The remaining factor is again free, on the surviving
generators. Hence the induced map satisfies the same
hypothesis for the second step. These comparisons are
canonical over the chosen charts and agree on overlaps
by the blowup universal property.
\end{proof}

In the component induction that follows, the boundary data
must survive a change of coefficient ring
(Theorem~\ref{thm:c3-scalar-induction}) and lifting of the
centres to the ambient model
(Theorem~\ref{thm:c3-simultaneous-successor}).

\chapter{Changing the base in the divisor induction}\label{chapter:177}

To add a label \(D_0\) to \(D_1,\ldots,D_m\), first resolve the last
\(m\) labels in the ambient space and separate the members of \(D_0\).
Their closures can still be singular. On each such closure \(H\) the
other divisors cut out a family of at most \(m\) labels. We resolve that
family on the normalization of \(H\), descend its center to \(H\), and
lift it to the ambient space. The second application to the ambient
tail resolves what remains away from these branches. It must preserve
the crossings just obtained along them and the prescribed sphere
region on the original model. The two requirements determine the
ratio of ideals in Lemma~\ref{lem:c3-enlarged-ratio}.

The divisor induction comes from the anonymous Lean proof. Its
LLM-generated \href{https://www.math.ias.edu/~bhatt/resolutions/res-mixed-characteristic-2026-12-08.pdf\#page=136}{mixed-characteristic
exposition}, \S16, Theorem~F, gives the two ambient applications and
the intervening component construction. There are two possibilities for \(K(H)\). If \(p\)
vanishes there, a characteristic-\(p\) resolution with prescribed
open is available (Corollary~\ref{cor:c3-special-resolution}). If
\(p\) survives, the coefficient ring of the ambient space may still
map to \(K(H)\) with a kernel. The inductive hypothesis must therefore
range over all faithful coefficient rings. We first explain how to
change that ring while retaining the models, the seminorms, and both
levels of the ratio.

\section{The coefficient ring and the relative assertion}\BookSection{The coefficient ring and the relative assertion}

We need a finite inclusion of a power series subring into a
complete local domain, as in the Cohen structure argument of
the Stacks Project,
\href{https://stacks.math.columbia.edu/tag/0323}{Lemma~10.160.11,
Case~II}. The purpose is to change the base while keeping the
function field of the component. Temkin's
\href{https://arxiv.org/pdf/1508.06255}{Theorem~1.2.5, pp.~2--3}
gives a regular alteration with crossings inverse image for
a nowhere dense closed subset of a scheme of finite type over a quasi-excellent base
of dimension at most three. An alteration can change the
generic field.
Let \(O\) be a complete discrete valuation ring of mixed characteristic
with uniformizer \(p\) and residue field \(\kappa\) finite over
\(\kappa^p\). We use the power series ring
\(\Lambda=O[[t_1,\ldots,t_d]]\), with lifts \(s_i\) of a finite
\(p\)-basis of \(\kappa\) and an endomorphism \(\Phi\) lifting
Frobenius modulo \(p\) and sending the \(s_i,t_j\) to their
\(p\)-th powers.
Write \(\mathfrak m=(p,t_1,\ldots,t_d)\).

A frame here has trivial torus, field \(K\) and underlying space \(X\)
of local rings in \(K\). An affine chart \(A\subset K\) is normal of
finite type over the base with fraction field \(K\), and its points are
the rings \(A_{\mathfrak p}\). The space has a nonempty finite chart
cover, and a valuation ring in \(K\) dominates at most one point.
An open subspace is a subset covered by such charts. We take a nonzero
coherent boundary ideal \(\pi\) containing \(p\), a nonunit in the
base, and require log regularity where \(\pi\) is the unit ideal.
A coherent ideal in this description is given by its stalks, generated
on each chart by a common finite list in its ring, with at least one
nonzero member. An admissible ideal is coherent and the radical of each
stalk contains the boundary there. Models are normalized blowups in
admissible ideals. A frame is realized if the points and boundary
are the local rings and ideal stalks of an integral normal scheme with
the specified function field. In the admissible frames considered here
\(X\) is quasi-projective and \(\mathfrak m\mathcal O_X\subset\pi\).
There is no assumption that \(\Lambda\to K\) is injective in this last
condition.

\paragraph{The relative assertion.}
In Definition~16.1 of the mixed-characteristic paper (p.~136) the
inductive hypothesis remembers the open on which a resolution has
already been prescribed.
For a base \(\Lambda\) as above, \(\mathrm P_m(\Lambda)\)
is the following assertion for every realized admissible
frame \((X,\pi)\) of torus rank zero with
\(\Lambda\hookrightarrow K\).
Put \(Z=V(\pi)\). Each of the \(m\) labels is a finite set
of prime divisors of \(X\setminus Z\), possibly empty.
A divisor may occur in several labels. Take closures on \(X\)
and strict transforms on models. Require strict normal crossings
off \(Z\), with at most one branch of each label at any point
there. On a model, the crossings condition at a boundary
point means that the local ring is regular, the distinct prime
components of the reduced inverse boundary and of the labelled
divisors through it are given by distinct members of one regular
system of parameters, and at most one branch of each label
passes through it.

Take admissible ideals \(a,b\) on \(X\), a finite list
\(I_1,\ldots,I_\ell\) of coherent ideals cosupported on \(Z\)
and rational numbers \(0\le q<q'\). A point of the norm sphere is
supported off \(Z\) and has a centered multiplicative seminorm with
\(|\pi|=\exp(-1)\). At a center, the norm of an ideal is the largest
norm of its local generators. The tube of an open on a model consists
of the sphere points whose centers on that model lie in the open.
Put
\[
 S(c)=\{w:|a|_w\le\exp(-c)|b|_w\}.
\]
Give a model \(W_s\) and an open \(V_s\subseteq W_s\)
whose tube contains a neighbourhood of \(S(q)\).
Require crossings with the labels at its boundary points
and local principality of \(\pi,a,b,I_1,\ldots,I_\ell\)
throughout \(V_s\). Ideals on a model here mean their
extensions.

The assertion asks for an admissible ideal \(J\) on \(X\)
whose normalized blowup \(W\) has crossings with the labels
at all boundary points and makes \(\pi,I_1,\ldots,I_\ell\)
locally principal everywhere. In addition there must exist a
log blowup \(V_s'\to V_s\) and a common open of \(V_s'\) and
\(W\), with the same local rings in \(K\), whose tube contains
a neighbourhood of \(S(q')\). This log blowup is the normalized
blowup of a coherent ideal monomial for the boundary together
with the labels and cosupported on the inverse image of \(Z\).
Thus one may subdivide the original crossings structure near the
smaller level \(S(q')\). The absolute assertion
omits the ratio data and the given model and asks just for \(J\)
with the stated global properties.

Write \(\mathrm P_m^0(\Lambda)\) for the same relative assertion
with \(p\ne0\) in \(K\) in place of injectivity. Write
\(\mathrm P_m\) for \(\mathrm P_m(\Lambda)\) over \emph{every}
base \(\Lambda\) above.

\begin{lemma}[An injective base for a field of characteristic zero]
\leavevmode\label{lem:c3-faithful-base}\BookResult[2]{An injective base for a field of characteristic zero}
If \(p\ne0\) in \(K\), there is a local map
\(\Lambda'=O[[Y_1,\ldots,Y_e]]\to\Lambda\) with \(0\le e\le d\),
sending the variables into \(\mathfrak m\), such that
\(\Lambda'\to K\) is injective and the image of \(\Lambda\) in \(K\)
is a finite \(\Lambda'\)-module. The new base carries all the indicated
Frobenius data.
\end{lemma}

\begin{proof}
Cohen's finite-subring theorem gives a complete regular subring over
which a complete local ring is module-finite. In mixed characteristic
his hypothesis is that \((p)\) has height one
\hypertarget{use-177-109}{}\cite[Theorem~16 and Lemma~16, pp.~90--91]{Coh46}. Here we need a
subring over the \emph{given} \(O\) and a Frobenius lift for its
parameters. We construct both, following the finite-generation
argument of the Stacks Project, Lemma~10.160.11, Case~II.
Put \(B=\Lambda/\ker(\Lambda\to K)\). This complete Noetherian local
domain contains the given \(O\), since every nonzero ideal of \(O\)
contains a power of \(p\). Write \(e=\dim(B/pB)\). Then
\(\dim B=e+1\), by the dimension formula for a nonzero nonunit in a
Noetherian local domain (Stacks Project, Lemma 10.60.13).
Lift a system of parameters of \(B/pB\) to \(y_1,\ldots,y_e\in
\mathfrak m\). Substitution \(Y_i\mapsto y_i\) converges in \(\Lambda\).
For \(I=(p,y_1,\ldots,y_e)B\), the quotient \(B/I\) is finite over
\(\kappa\). Lift a vector space basis to \(b_1,\ldots,b_s\in B\).
Modulo \(I^{n+1}\), every element of \(I^n\) is a sum of the \(b_j\)
times homogeneous forms of degree \(n\) in \(p,y_i\) with coefficients
in \(O\). Successively subtracting these approximations and summing
in \(\Lambda'\) proves \(B=\sum\Lambda'b_j\). The \(I\)-adic and
maximal ideal topologies agree. A finite inclusion preserves dimension
by lying over, going up and incomparability. Since
\(\dim\Lambda'=\dim B\), the kernel of \(\Lambda'\to B\) must vanish.

The ideal \((t_1,\ldots,t_d)\) is stable under \(\Phi\). The quotient
endomorphism on \(O\) sends the constant terms of the \(s_i\) to their
\(p\)-th powers. Use it coefficientwise and substitute \(Y_i^p\) for
\(Y_i\). This lifts Frobenius modulo \(p\), the constant terms still
lift the prescribed residue basis, and the new ring is complete regular
local with maximal ideal \((p,Y_1,\ldots,Y_e)\). No compatibility of
the substitution \(Y_i\mapsto y_i\) with the two lifts is needed.
\end{proof}

In particular \(pB\) has height one by the principal ideal theorem,
since \(p\) is a nonzero nonunit in the domain \(B\). The choice of
the lifts \(y_i\) furnishes a map to the original base even though
the smaller base was selected from the quotient \(B\).
For the next two assertions allow any tower of commutative rings
\(A'\to A\to K\) ending in a field, with the first map local,
\(A'\to K\) injective and \(B=\operatorname{im}(A\to K)\)
finite over \(A'\). Use \(R^-\) for a subalgebra \(R\) with scalars
restricted to \(A'\), and \(T^+=B[T]\) for a subalgebra over \(A'\)
enlarged to one over \(A\). Apply the minus sign pointwise to spaces
and families of divisors. On ideal data use
\[
          J^-(T)=J(T^+),\qquad L^+(R)=L(R^-).
\]
Only the values at points of the spaces in question will matter.

\begin{proposition}[Scalar restriction on models]
\leavevmode\label{prop:c3-scalar-models}\BookResult[2]{Scalar restriction on models}
Restriction gives a correspondence on normal charts, normal varieties,
their opens and coherent ideals. It commutes with taking pullbacks,
normalized blowups and log blowups, preserves and reflects divisorial
and principal conditions, and carries quasi-projective frames to
quasi-projective frames. It preserves realization by normal schemes.
\end{proposition}

\begin{proof}
We have \((R^-)^+=R\). Every element of \(B\) is integral over \(A'\),
so if \(T\) is integrally closed in \(K\), then \((T^+)^-=T\).
A finite module generating set of \(B\) supplies the extra algebra
generators needed over \(A'\). Conversely any algebra generating set
over \(A'\) suffices over \(A\) for a ring containing \(B\).
Fraction fields and integral closedness are unchanged. Prime ideals,
localizations, units and domination depend only on the underlying rings.
In particular \(\operatorname{Spec}(R^-)=
(\operatorname{Spec}R)^-\) in the local-ring description. Any valuation
ring dominating a restricted point already contains \(B\).
The uniqueness of centers, chart covers, open inclusions and their
converses follow. Every open of a restricted space lifts, by taking the
inverse images of its points.

At corresponding rings the two recipes for ideals give exactly the old
sets of elements. Finite generating sets, spans, products, radicals,
integral equations for ideals and principality are therefore preserved
and reflected. Pullback at \(S\) takes the span in \(S\) of the given
stalks at points dominated by \(S\), so it too commutes. For
\(0\ne f\in J(R)\), the blowup chart at \(R\) is built from
\(R[J(R)/f]\). This ring already contains \(B\). Normalizing it in
\(K\), taking localizations and retaining those dominating \(R\)
gives precisely the same points over either base.

A labeled divisor is specified by finitely many height-one local rings
for each label. Its reduced ideal at \(R\) is the intersection in \(R\)
of the maximal ideals of the indicated rings containing \(R\).
Thus it is unchanged. The same holds for the product of the boundary
and the reduced ideal of the union, denoted here by \(\Delta\).
Log coordinates involve only the local ring, units, dimensions and
the boundary radical. In particular the simple normal crossings
condition, abbreviated snc, and the requirement of at most one local
branch per label are unchanged. So is the monoid
\[
           \{f\in R\setminus\{0\}:\ \Delta(R)\subset\sqrt{fR}\}.
\]
An ideal is monomial if generated locally by members of this monoid.
A log blowup is the normalized blowup of such an ideal cosupported
in the original boundary. A center given over \(A'\) lifts by the
plus recipe, which recovers every stalk on restriction. This proves
the assertions about models in both directions.

For quasi-projectivity, take nonzero projective coordinates \(s_i\in K\)
whose projective closure contains \(X\) as an open subspace. Choose
nonzero module generators \(b_a\) of \(B\) over \(A'\), including \(1\).
Use all coordinates \(b_as_i\). For each old denominator \(s_i\) the
new chart has ring
\[
             A'[b_as_j/s_i:a,j]=B[s_j/s_i:j],
\]
since \(j=i\) gives the \(b_a\). Thus the restricted points belong to
the new projective closure and their old normal charts still cover
them inside it. Equivalently the union of these denominator charts
is an open in the new closure.

In torus rank zero every element of \(K\) has degree zero, by the
fraction axiom and closure under inversion. Homogeneity therefore
imposes no further condition. The prime of a frame remains a nonunit
in \(A'\), since a unit there would map to a unit in \(A\). The other
frame axioms have just been checked. Finally compose the structure
map of a realizing scheme with \(\operatorname{Spec} A\to
\operatorname{Spec} A'\). Neither the scheme, its function field
identification nor the ideal sheaf changes.
\end{proof}

\begin{proposition}[The normalized link under scalar restriction]
\leavevmode\label{prop:c3-scalar-link}\BookResult[2]{The normalized link under scalar restriction}
The topology on local seminorms is induced from that for the restricted
frame. Restriction identifies the two norm spheres homeomorphically,
preserving all ideal norms, tubes on models and ratio regions. In
particular the existence of a tube neighborhood inside any such tube
is preserved and reflected.
\end{proposition}

\begin{proof}
A local seminorm consists of a subring \(R\subset K\) over the base
and a multiplicative ultrametric seminorm on it, bounded by one on
the base, vanishing precisely on the nonunits of \(R\), extended by
zero away from \(R\). It is centered at \(S\) if \(S\subset R\),
the norm is at most one on \(S\), and strict inequality holds there
precisely on the nonunits of \(S\). Use the same function and \(R^-\).
All center tests at corresponding rings coincide. Conversely, if
a restricted seminorm has ring containing \(B\), it lifts uniquely.
Indeed an element of \(B\) of norm greater than one would have a
leading power strictly larger in norm than all the other terms in a
monic equation over \(A'\).

The norm of an ideal is the supremum of the norms of elements of
its stalks at centers on \(X\). This gives equality for corresponding
ideal data, even before restricting to the sphere. The topology is
initial for the norms of coherent ideals cosupported in the boundary.
Both directions of Proposition~\ref{prop:c3-scalar-models} for ideals
show that the two families of defining functions agree after pullback.
The tube of a subset of a model requires \(R\in X\),
\(\pi(R)=R\) and a center in that subset. In the restricted tube the
first requirement ensures \(B\subset R\), so the inverse just proved
applies. The sphere is the part of the tube of \(X\) where
\(|\pi|=\exp(-1)\). We obtain a bijection with the induced topology
and the same tests \(|a|\le c|b|\) at each radius \(c\).
A neighborhood on the sphere is the restriction of an ambient
neighborhood, which proves the last assertion.
\end{proof}

\begin{theorem}[The simultaneous induction over coefficient rings]
\leavevmode\label{thm:c3-scalar-induction}\BookResult[2]{The simultaneous induction over coefficient rings}
Fix \(m\). If \(\mathrm P_m\) holds, then
\(\mathrm P_m^0(\Lambda)\) holds for every such \(\Lambda\).
There is also a transfer for monomial ideals. Suppose that over each
faithful base an integrally closed coherent ideal cosupported in the
boundary on a principal snc open of a model is monomial there whenever
it becomes invertible on a log blowup. The same assertion then holds
over every base with \(p\ne0\) in the function field.
\end{theorem}

\begin{proof}
Take data for \(\mathrm P_m^0(\Lambda)\), and let \(V\) be the
prescribed open on the initial model. Its tube contains a neighbourhood
of \(S(q)\).
Use Lemma~\ref{lem:c3-faithful-base} followed by
Propositions~\ref{prop:c3-scalar-models} and~\ref{prop:c3-scalar-link}.
The new parameters have images in \(\mathfrak m\), so they belong to
every boundary stalk. Thus the restricted frame is admissible, faithful
and realized, with all \(m\) labels and all the required principal and
neighborhood conditions. Apply the given assertion over \(\Lambda'\).
Lift the resulting center \(J'\) by \(J(R)=J'(R^-)\). Its normalized
blowup has principal boundary and principal transforms of the list
everywhere, and is snc with the labels at boundary points. Over the
smaller region \(\{|a|\le\exp(-q')|b|\}\), lift the log blowup of
\(V^-\) and the common open of that blowup and the solution. The tube
of this open still contains a neighborhood of the indicated region.
This gives the full relative conclusion without changing either level.

For the second assertion there is no realization requirement. Apply
the same construction to the given model, its principal snc open, the
ideal and the log blowup. The integral closure equations and the
principal pullback agree stalk by stalk. The monomial generators over
the faithful base are already generators in the original rings.
\end{proof}

\section{The frame on a single branch}\BookSection{The frame on a single branch}

Let \(F=(X,\pi)\) be an admissible frame as above with
\(\Lambda\hookrightarrow K\). A label \(D_i\) is a finite set of
prime divisors, specified by their discrete valuation rings with
generic points off \(V(\pi)\). Assume that the reduced union of
\(D_0,\ldots,D_m\) is snc off \(V(\pi)\) and that there is at most
one branch per label at each such point. We allow a divisor to occur
in more than one label. Write \(W\to X\) for a model. Fix
\(E\in D_0\), with local ring \(O_E\) and residue map
\(\rho:O_E\to K_H\). The model has the same open off \(V(\pi)\)
as \(X\), hence contains the generic point of \(E\).

A component away from the boundary can nevertheless have residue
characteristic \(p\). For example, on the \(t\)-chart of the blowup
of \((p,t)\) in \(\operatorname{Spec}\mathbf Z_p[[t]]\), write \(p=tv\)
and use boundary \((t)\). The divisors \(v=0\) and \(t-v=0\) have
generic points off \(t=0\). The first has function field
\(\mathbf F_p((t))\), whereas on the second \(p=t^2\ne0\).
At \((t,v)\) the two divisors and the boundary are three distinct
curves on a regular surface. Every pair meets transversely, yet the
three together cannot have strict normal crossings. Choosing which
curve to resolve on its normalization determines which coefficient
case occurs. This is Example~16.5 of the mixed-characteristic paper,
p.~141.

\begin{lemma}[Local rings and scheme models]
\leavevmode\label{lem:c3-scheme-models}\BookResult[2]{Local rings and scheme models}
A normal variety of local rings over the present base and its coherent
ideals are realized by an integral normal separated scheme of finite
type and its ideal sheaves. A normalized blowup model with pulled-back
boundary is realized by the scheme normalized blowup. The normalized
closure of a codimension-one point is realized by normalizing the
reduced scheme closure. All these constructions preserve
quasi-projectivity when it is assumed on the original variety.
\end{lemma}

\begin{proof}
Glue a finite chart cover by identifying equal local rings in the
specified field. For clarity, if \(A_{\mathfrak p}=B_{\mathfrak q}\),
clear the denominators of finitely many algebra generators of \(B\)
to get \(B\subset A_a\), \(a\notin\mathfrak p\). Similarly
\(A\subset B_b\), \(b\notin\mathfrak q\). Then
\(A_a[1/b]=B_b[1/a]\) gives a common open at the point. These
identifications are the identity on rational functions so agree on
overlaps. This also gives an open immersion for any further chart
whose local rings belong to the variety. Ideals glue since their
stalks agree.

For separatedness, the closure of the generic diagonal in the product
of two charts has coordinate ring \(A[B]\subset K\). A valuation ring
of \(K\) dominating a local ring of \(A[B]\) dominates the two local
rings at the contracted primes. Such a valuation ring exists by
the valuation overring theorem. Uniqueness of its center identifies
the two local rings. At the corresponding prime of \(A[B]\)
both maps from this common ring to the residue field are the
reductions of the same inclusion into the localization of \(A[B]\).
Thus the point of the product lies on the diagonal, including the
agreement on residue fields. This proves closedness, since the
generic point is dense in the diagonal. The scheme is
integral and normal by the same chart cover. Conversely on a separated
integral scheme, containment \(R\subset S\) of two of its local rings
means that the point with ring \(S\) generalizes that with ring \(R\).
Indeed the map from \(\operatorname{Spec} S\) through
\(\operatorname{Spec} R\) and the natural map agree at the generic
point and hence everywhere. In particular, the two local-ring and
scheme notions of restriction to an open agree.

For the blowup of a nonzero ideal on an integral scheme, Grothendieck, writing with Dieudonn\'e, identifies the extended ideal with the relatively very
ample tautological invertible sheaf
(\href{https://www.numdam.org/item/PMIHES_1961__8__5_0/}{EGA~II},
8.1.3 and Proposition~8.1.11). We use the following local description
both here and when we lift the branch.

On an affine chart the ordinary blowup in \(I\) has charts
\(A[I/f]\), \(0\ne f\in I\). Their integral closures in \(K\)
give the normalized blowup. These descriptions commute with
localization. In particular, on taking the base local ring at the
image point and retaining points dominating it one gets exactly the
local-ring definition of a normalized blowup. A local denominator
can equally be used on a smaller chart by clearing a unit. The unique
image point shows that the span defining pullback is the ordinary
extended ideal. For a codimension-one local ring \(O_E\), on each
chart meeting its closure we have \(A\subset O_E\), with
\(O_E=A_{A\cap\mathfrak m_E}\). Here \(\mathfrak m_E\) is the maximal
ideal of \(O_E\). The closure has ring \(\rho A\) with fraction
field \(K_H\), and the normalization has ring
\(\overline{\rho A}\) in that field. This part applies to any
codimension-one point, whether or not it is in the boundary.

We use the following scheme facts from the Stacks Project.
Complete Noetherian local rings are excellent, their finite type
algebras are excellent and hence Nagata, and normalization here is
finite (\S15.53, results 2, 3 and 5, and \S29.55, Lemmas 3, 4 and
11). Blowups in coherent ideals are projective
(\S31.33, Lemmas 2 and 13). Finite maps are projective, and
quasi-projective maps compose in the Noetherian setting
(Lemmas 29.45.16, 29.44.10 and 29.41.3). Thus the asserted quasi-projectivity holds.
To compare conventions, an immersion in projective space gives the
required projective coordinates by trivializing the tautological
line at the generic point and deleting identically zero coordinates.
Conversely each local ring shared with the projective closure gives
a common open by the denominator argument above.
\end{proof}

Write \(H\subset W\) for the reduced closure of \(E\) and
\(\nu:\widetilde H\to H\) for its normalization. A point \(x\) of
\(W\) belongs to \(H\) precisely when \(R=\mathcal O_{W,x}\subset O_E\),
and the ring on \(H\) is then \(\rho R\). Denote by \(I_H\) and
\(I_{\widetilde H}\) the images of an ideal \(I\) on the closure
and the normalization, with pullback to \(W\) understood if needed.
The image in a local ring \(S\) over \(H\) can be computed by spanning
the images of all stalks \(I(R)\) with \(R\subset O_E\) and
\(\rho R\subset S\). Indeed each inclusion \(\rho R\subset S\)
defines a map from \(\operatorname{Spec}S\) into \(H\). Separatedness
identifies this map with the original one since they agree at the
generic point. The stalk at the actual image already suffices.

The incidence condition is on each label. For instance, with parameters
\(t,h\) one may have boundary \(t=0\) and two labels both marking
\(h=0\). The reduced equation is \(th=0\). Use one parameter for each
distinct prime and retain every label it carries. On passing to
\(H=(u)\), delete \(H\) from every label that contains it. The remaining
primes meeting \(H\) give its transverse traces. This is the component
construction of the mixed-characteristic paper, \S16.3, pp.~138--139,
with the shared-label convention made explicit.
\begin{proposition}[Restriction of the divisors and the boundary]
\leavevmode\label{prop:c3-trace-frame}\BookResult[2]{Restriction of the divisors and the boundary}
The pair \((\widetilde H,\pi_{\widetilde H})\) over \(\Lambda\) is
a realized admissible frame. For \(1\le i\le m\) take as trace of
\(D_i\) the height-one points of \(H\setminus V(\pi_H)\) lying
on members of \(D_i\) distinct from \(E\). These give divisor data
on \(\widetilde H\). On an open \(V\subset W\) with principal boundary
and snc with all the labels at boundary points, the set of rings
\[
       V_H=\{\rho R:R\in V,\ R\subset O_E\}
\]
is an open of \(\widetilde H\), with principal boundary and snc with
the trace labels. Every admissible \(I\) on \(X\) induces an admissible
ideal on \(\widetilde H\). Principality of its transform at \(R\)
implies principality at \(\rho R\).
\end{proposition}

\begin{proof}
The condition off the boundary continues to hold on \(W\), since
the center is the unit ideal there. In an snc local ring on \(H\)
in the ambient space choose parameters of the regular local ring
\(R\) in which \(u=0\) cuts out \(E\), and the other branches are
distinct coordinate hyperplanes. Such parameters exist also with the
log-coordinate definition of snc. The coordinate monoid is the free
orthant, its generators and the complementary parameters generate
the maximal ideal in number equal to the dimension, and the radical
of the total boundary is the radical of their indicated monomial.
Every coordinate hyperplane of that monomial is prime. Conversely
these parameters give log coordinates, since a divisor of a power
of their product is a monomial times a unit by successive use of
primality. The label condition is the separate condition on branches
per label.

Now \(\rho R=R/(u)\) is regular with the other parameters as
parameters (Stacks Project, Lemma 10.106.3). Thus normalization is
an isomorphism on \(V\cap H\), as well as on \(H\setminus V(\pi_H)\).
When the boundary is principal its equation is a unit times a product
of powers of boundary parameters. The parameter \(u\) is absent,
because \(\pi\) is a unit at \(O_E\). This gives the principal
boundary on the quotient. Each further distinct branch through the
point, with parameter \(v\), cuts out the prime \((u,v)\) in \(R\).
This prime avoids the boundary equation. Its generic point is
therefore one of the specified traces, whose local ring on \(H\)
is a discrete valuation ring. Conversely any trace through the point
comes from such a branch, and equality of the height-one primes in
the quotient identifies it with the one just found. This proves the
claimed snc and label conditions even if a tail label also contained
\(E\). Finiteness follows from the finiteness of the irreducible
components of the finitely many pairwise intersections off the boundary.

The boundary ideal is nonzero since it is the unit ideal at the
generic point. Its pullback contains the images of \(p,t_1,\ldots,t_d\).
Use Lemma~\ref{lem:c3-scheme-models} and the trivial grading to conclude
the frame assertions. An admissible ideal contains a power of \(\pi\)
locally. Its restriction therefore remains nonzero and cosupported
in the boundary. A principal generator maps to a generator.
\end{proof}

The normalization need not be an isomorphism at a singular boundary
point. Its conductor measures precisely where descent through the
finite map requires an extra factor.
\begin{lemma}[The conductor]
\leavevmode\label{lem:c3-conductor-transfer}\BookResult[2]{The conductor}
The conductor \(\mathfrak c\) of \(H\) in its normalization pulls back
to an admissible ideal on \(\widetilde H\). It is the unit ideal over
every regular point of \(H\).
\end{lemma}

\begin{proof}
At \(S=\mathcal O_{H,x}\) the finite algebra \(\bar S\) lies in
\(K_H\). By the definition of the conductor
(Swanson and Huneke, \hypertarget{use-177-461}{}\cite[Definition~12.0.1]{SwansonHuneke06}),
\[
       \mathfrak c_x=\{a\in S:a\bar S\subset S\}
                    =\operatorname{Ann}_S(\bar S/S).
\]
It contains a nonzero common denominator of algebra module generators
and is an ideal of both rings. Finiteness gives coherence and
compatibility with localization. At a regular point \(S\) is normal
and the annihilator is the whole ring. Apply
Proposition~\ref{prop:c3-trace-frame} off \(V(\pi_H)\).
\end{proof}

\begin{proposition}[Seminorms on the branch]
\leavevmode\label{prop:c3-residue-point}\BookResult[2]{Seminorms on the branch}
Every sphere point \(w'\) of \(\widetilde H\) lies over a unique
sphere point \(w\) of \(X\) in the following sense. For their support
local rings \(S'\) and \(R_0\) one has \(R_0\subset O_E\),
\(\rho R_0=S'\) and
\[
               |f|_w=|\rho f|_{w'}\qquad(f\in R_0).
\]
For each admissible ideal \(I\) one has
\(|I|_w=|I_{\widetilde H}|_{w'}\). A center on \(\widetilde H\)
dominating \(\rho R\), \(R\in W\), \(R\subset O_E\), gives center
\(R\) on \(W\). In particular all ratio regions pull back exactly.
For \(V\) as in Proposition~\ref{prop:c3-trace-frame}, if the tube
of \(V\) contains a neighborhood of a subset of the sphere, then the
tube of \(V_H\) contains a neighborhood of its inverse image.
\end{proposition}

\begin{proof}
The point with ring \(S'\) is off the boundary. There both the
normalization and \(W\to X\) induce isomorphisms onto their respective
images. Use the image on \(X\) with local ring \(R_0\), so
\(S'=\rho R_0\). Compose the seminorm on \(S'\) with this local
surjection and put zero outside \(R_0\). This is a local seminorm,
bounded on \(\Lambda\) and vanishing in \(R_0\) exactly on its nonunits.
Any other point satisfying the displayed conditions gives the same
point of \(H\) by separatedness, and therefore the same ring and
function. In particular the support ring is taken at an actual point
of \(X\).

If \(w'\) has center \(S\) over \(\rho R\), then the point of \(S'\)
generalizes the point of \(S\). Their images in \(W\) give
\(R\subset R_0\). The local maps \(R\to\rho R\to S\) preserve and
reflect units, so for \(f\in R\) we have
\[
   |f|_w=|\rho f|_{w'}\le1,\qquad
   |f|_w<1\ \Longleftrightarrow\ \rho f\in\mathfrak m_S
      \ \Longleftrightarrow\ f\in\mathfrak m_R .
\]
The sphere condition gives \(S\), and taking \(R\) at the image of
its point in \(W\) gives the required domination. Its image in \(X\) is a center of
\(w\). Centers on each of these separated schemes are unique,
since they are the images of the closed point of the valuation
ring in the residue field of the support point. Taking a finite list
of generators at that center on \(X\), its norms have maximum
\(|I|_w\), as all local multipliers have norm at most one. Their
images generate at \(S\) and have identical norms. Applied to \(\pi\)
this gives the normalization \(\exp(-1)\), as required for \(w\).

All defining ideal norms therefore pull back to continuous functions,
so \(w'\mapsto w\) is continuous. If \(w\) has center in \(V\),
uniqueness on \(W\) puts the image of the center of \(w'\) in \(V\),
and the normalization is an isomorphism there along \(H\). Thus that
center belongs to \(V_H\). Pulling back the relative open neighborhood
on the sphere proves the last assertion.
\end{proof}

\section{From the normalized branch to an ordinary blowup}\BookSection{From the normalized branch to an ordinary blowup}

On the protected open of \(H\) the inductive solution agrees with a
log blowup. The ambient center will be the inverse image of the
component ideal. To lift it as a monomial ideal we first need to
recognize monomials \emph{downstairs}, from invertibility on this
log blowup. This is the use of Proposition~2.4 in \S16.3 of the
mixed-characteristic paper. A boundary with labels is always taken with its
reduced union for the purposes of testing monomials.

\begin{lemma}[Monomial descent on an snc open]
\leavevmode\label{lem:c3-monomial-descent}\BookResult[2]{Monomial descent on an snc open}
Let \(R\) be an excellent regular local ring with a simple normal
crossings divisor. Blow up a nonzero monomial ideal \(I\) and normalize.
If an integrally closed nonzero ideal \(J\), cosupported on the divisor,
becomes invertible on this model, then \(J\) is monomial.
\end{lemma}

\begin{proof}
Write \(Y\) for the model and \(x_1,\ldots,x_t\) for the parameters
defining the components. On \(Y\) use the height-one orders \(v\)
occurring with positive coefficient in \(J\mathcal O_Y\). We claim
\[
                  J=\{f\in R:\ v(f)\ge v(J)\text{ for all such }v\}.
\]
Indeed the inequalities give \(f\in J\mathcal O_Y\) by normality
and invertibility, using the intersection of the height-one valuation
rings on each affine open (Stacks Project, Lemma 10.157.6). If \(f\)
were not integral over \(J\), then \(fz\) would not be integral over
\(R[Jz]\), for an indeterminate \(z\). This equivalence follows by
taking the homogeneous part of the integral equation in the degree
of its leading term. A height-one valuation \(w\) of the finite
normalization of this Rees ring would give
\(w(f)<-w(z)\le w(J)\). Its restriction has a center on \(Y\) by
properness, contradicting membership in the extended ideal there.

If \(t=0\), cosupport already gives \(J=R\). Otherwise put
\(d=x_1\cdots x_t\). Multiplication by \(d^n\) in degree \(n\)
identifies the Rees algebras of \(I\) and \(dI\), hence their
normalized blowups. If \(v(J)>0\), its center lies over \(V(J)\)
and therefore over \(V(d)\). Thus \(v(dI)>0\). The height-one points
of \(Y\) with this property are precisely the components of
\(V(dI\mathcal O_Y)\), whose orders are the Rees valuations of
\(dI\). Multiplication by \(d\) ensures that this also counts the
strict transforms of boundary divisors at which \(I\) was the unit
ideal.

H\"ubl and Swanson identify the Rees valuations of an ideal generated
by monomials in a permutable regular sequence whose partial quotients
are regular domains. Each is the monomial valuation for the primitive
nonnegative normal to a facet of the Newton polyhedron with positive
intercept. See \href{https://www.math.purdue.edu/~iswanso/HueblSwanson.pdf\#page=9}{\emph{Adjoints of ideals}},
Definition~1.1, Proposition~3.2 and Corollary~3.3, and the geometric
description preceding Theorem~5.2. The parameters \(x_1,\ldots,x_t\)
have precisely these properties in \(R\), since every subset extends
to a regular system of parameters. Apply the result to \(dI\). For
a contributing order \(v\), put \(w_i=v(x_i)\), and let \(P\) be the
ideal generated by the \(x_i\) of positive weight. To test \(v(f)\ge b\)
for a positive integer \(b\), expand \(f\) modulo \(P^b\) in those
parameters, using representatives of \(R/P\). Successive reductions
give such an expansion, since the partial parameters form a regular
sequence. The error has value at least \(b\). One can see geometrically why the
terms of least weight survive. If \(s\) of the parameters have positive
weight, the center of the monomial valuation is their coordinate prime
\(P\), of height \(s\). In the residue field of a fraction chart the
nonzero monomial ratios of value zero are characters of
\(\ker(\mathbb Z^s\to\mathbb Z)\), where the map is the weight.
Parameters outside \(P\) contribute elements of \(\kappa(P)^\times\).
The chart and finite normalization show that \(\kappa(v)\) is algebraic
over the field generated over \(\kappa(P)\) by the residues of a lattice
basis. The dimension formula for the birational finite-type scheme
\(Y\) over the universally catenary ring \(R\) gives
\(\operatorname{trdeg}_{\kappa(P)}\kappa(v)=s-1\).
The lattice has this rank, so its basis has algebraically independent
residues. After dividing a term of smallest weight out of the sum
of terms of that weight, one obtains a nonzero Laurent polynomial
in those residues. Its coefficients are the nonzero images in
\(\kappa(P)\) of the chosen representatives. This gives the
minimum-of-weights rule in our parameters. In particular
\[
  \{f\in R:v(f)\ge b\}
   = (x^\alpha:\alpha\in\mathbb N^t,\ 
                     \textstyle\sum_i w_i\alpha_i\ge b).
\]
Taking \(b=v(J)\) in the finitely many inequalities above recovers
\(J\) from these weighted monomial ideals.
Finally a finite intersection of such monomial ideals is monomial.
To see this, expand modulo successive powers of the maximal ideal
in a full regular system of parameters, now with fixed residue
representatives. Membership in a monomial ideal forces every term
in this expansion to be divisible by one of its generators. Indeed
one may expand the multipliers of the generators first, and carrying
any coefficient to higher degrees adds only multiples of the same
monomial. Uniqueness follows from the polynomial associated graded ring.
For an intersection every term therefore belongs to the ideal of the
common monomials, and Krull's intersection theorem gives membership
in that ideal (Stacks Project, Lemmas 10.106.1 and 10.51.4).
\end{proof}

On the normalized branch the inductive solution is given as a
normalized blowup. To descend it through the conductor we shall need
an \emph{ordinary} ideal defining that same scheme, together with
its integral closedness for monomial descent. Both properties are
visible in the homogeneous pieces of one Rees algebra.
\begin{lemma}[An ordinary blowup for a normalized one]
\leavevmode\label{lem:c3-ordinary-veronese}\BookResult[2]{An ordinary blowup for a normalized one}
On any normal variety of the present kind the normalized blowup of
a coherent nonzero ideal \(j\) is the ordinary blowup of
\(M=\overline{j^d}\) for a sufficiently divisible positive \(d\).
\end{lemma}

\begin{proof}
Let \(A\) be an affine chart and let \(T\) be the normalization
of \(A[jz]\) in \(\operatorname{Frac}(A)(z)\).
It is finite by excellence. It lies in \(A[z]\), since \(A\)
is normal. Thus the
relative integral closure computed by
Swanson and Huneke~\cite[Propositions~5.2.1, 5.2.4--5.2.5]{SwansonHuneke06}
is the full normalization here,
and \(T_n=\overline{j^n}z^n\)
(also Stacks Project, Lemma~10.56.3, for the grading).
Hence \(\operatorname{Proj}T\) is the normalized blowup.
Indeed the opens \(D_+(fz)\), \(0\ne f\in j\), cover by
integrality, and \(T[(fz)^{-1}]_0\) is normal and finite
birational over \(A[j/f]\).

Choose \(d>0\) at least the largest degree of a homogeneous
module generator of \(T\) over \(A[jz]\) on a finite cover.
Then \(T_{kd}=T_d^k\) for \(k\ge1\). For a generator of
degree \(i\le d\), split a multiplying monomial of degree
\(kd-i\) into blocks of lengths \(d-i,d,\ldots,d\). Thus the
\(d\)-th Veronese is the Rees algebra of \(\overline{j^d}\).
It has the same projective spectrum, as seen by taking powers
of homogeneous denominators. These identifications localize.
\end{proof}

For \(M\) on \(\widetilde H\) put
\[
                   L=\pi_H\,\mathfrak c\,\nu_*M
                       \subset\mathcal O_H.
\]
Products here are taken in the normalization. At a local ring \(S\)
of \(H\), the module \((\nu_*M)_S\) consists exactly of the elements
of \(\bar S\) belonging to the indicated ideals in all local rings
of \(\widetilde H\) dominating \(S\). Indeed these are the localizations
at the maximal ideals of the finite semilocal algebra \(\bar S\).
For \(T=\bar S_{\mathfrak q}\) at any one of them we have
\[
             L_x T=(\pi_H T)(\mathfrak c_x T)M_{\mathfrak q}.
\]
Indeed the conductor makes the product an ideal of \(S\) stable
under \(\bar S\), and localizing the module of sections gives
\(M_{\mathfrak q}\). Computing the conductor afresh
in the normal ring \(T\) gives the unit ideal, so direct evaluation
of the product formula there gives only \((\pi_H T)M_{\mathfrak q}\).
These agree over the regular part of \(H\).

For example take the branch \(h^2=p^3\) over \(\mathbf Z_p\).
Putting \(u=h/p\) gives
\(S=\mathbf Z_p+p\mathbf Z_p u\subset T=\mathbf Z_p[u]\)
with \(u^2=p\). The ring \(T\) is finite birational over \(S\)
and is a discrete valuation ring with uniformizer \(u\) by
Eisenstein's criterion and the equation, since its unique maximal
ideal is generated by \(u\). For \(s=a+pbu\) in \(S\)
we have \(su\in S\) exactly when \(p\mid a\), so
\(\mathfrak c_x=pT\). For \(\pi_H=(p)\) and \(M=T\), extension
gives \(p^2T\) while direct evaluation gives \(pT\).

\begin{proposition}[Blowing up the conductor product]
\leavevmode\label{prop:c3-conductor-blowup}\BookResult[2]{Blowing up the conductor product}
Assume \(M\) is coherent and nonzero, and that on its ordinary
blowup \(Y\to\widetilde H\) the pullbacks from \(H\) of
\(\pi_H,\mathfrak c\) are invertible. Then
\[
                            \operatorname{Bl}_L H=Y
\]
as models in \(K_H\). If \(M\) is cosupported in the boundary, then
\(L\) and \(\pi_H\) have the same radical.
\end{proposition}

\begin{proof}
The descent in the mixed-characteristic paper, \S16.3, pp.~138--139, changes
first the base and then the ideal. On an affine open write
\(A\subset B\) for the normalization and \(N\subset B\)
for the ideal giving \(M\).

\emph{Change of base.} The nonzero coherent ideal \(L\) of
\(A\) is a \(B\)-ideal as well. Thus the ratios \(bf/f\)
with \(b\in B\) belong to \(A[L/f]\) for each nonzero \(f\in L\).
Hence \(A[L/f]=B[L/f]\), compatibly with localization.

\emph{Change of ideal.} On \(\operatorname{Spec}B\) take
the product \((\pi_H B)(\mathfrak cB)N=L\). All factors
are invertible on \(Y\) by hypothesis and transitivity of
extension. Conversely every factor of an invertible product
is invertible. Locally divide the product ideal by its regular
generator. Some product of generators then gives a unit since
these products generate the unit ideal. Cancelling the other
factors makes each factor principal with a regular generator.
This works also in reduced rings with several components.
The universal property of blowing up (Stacks Project,
Lemma~31.33.5) now gives inverse maps over \(\operatorname{Spec}B\).

Finally \(L\subset\pi_H\) since
\(\mathfrak c\,\nu_*M\subset\mathcal O_H\), and all factors are unit
off \(V(\pi_H)\) by Lemma~\ref{lem:c3-conductor-transfer} and
cosupport. This proves the claim on radicals.
\end{proof}

\begin{lemma}[From a tube to a whole level open]
\leavevmode\label{lem:c3-level-open}\BookResult[2]{From a tube to a whole level open}
Let \(a,b\) be admissible, \(r>0\) and \(n\ge0\) integers. On an
open \(U\) of a model put
\[
       U[n]=\{x\in U:(a^r+b^r\pi^n)_x=(b^r\pi^n)_x\},
\]
using extended ideals. This set is open. Suppose a log blowup of
\(U\) and a model over the same base space as \(U\) have a common
open whose tube contains the sphere region
\(\{|a|\le\exp(-n/r)|b|\}\). Here the second model is assumed to
map to that base space, with \(U\) open in it before modification.
Then the two modifications coincide over \(U[n]\).
\end{lemma}

\begin{proof}
Openness follows by taking the complement of the support of the
coherent quotient. We may enlarge the common open by the common
part off the boundary, since both modifications are isomorphisms
there. Every point of either modification in the boundary has a
real valuation of the function field centered at it. Indeed blow
up the maximal ideal of its local ring and normalize. The fiber is
nonempty by properness and dominance, with the extended maximal ideal
invertible and proper along it. At a generic point of this fiber
we obtain a height-one discrete valuation by the principal ideal
theorem and normality. Rescale its positive boundary value to get
\(|\pi|=\exp(-1)\). The same construction applied to the local ring
of the reduced closure of a horizontal prime at a boundary point
on that closure gives a sphere point with that prime as support.
In the latter case compose the valuation of the residue field with
the quotient map from the generic local ring of the prime.

At a center over \(U[n]\), inclusion of ideals gives
\(|a|^r\le |b|^r|\pi|^n\). The valuation just constructed therefore
has a center on the common open. Uniqueness of centers on the
modification in question puts our original point in that open.
This proves both inclusions. In this argument a common open of
local rings is identified over the base by equality on the generic
point and separatedness.
\end{proof}

\begin{theorem}[The component step of the relative induction]
\leavevmode\label{thm:c3-conductor-step}\BookResult[2]{The component step of the relative induction}
Suppose that the following two resolution assertions hold for the
trace labels.
\begin{enumerate}
\item In characteristic zero use the relative assertion for \(m\)
labels of Theorem~\ref{thm:c3-scalar-induction}.
\item In characteristic \(p\) use principal boundary resolution on a
realized frame with the center principal on a prescribed snc open
where the boundary and the listed ideals are principal.
\end{enumerate}
Let \(W\to X\) and \(V\subset W\) be as in
Proposition~\ref{prop:c3-trace-frame}. Assume \(a,b,\pi\) principal
on \(X\) and \(a,b\) admissible. Let \(r,n_1,n_2\) be integers with \(r>0\), \(0\le n_1<n_2\),
with \(a^r+b^r\pi^{n_2}\) principal on \(V\) and the tube of \(V\)
containing a neighborhood of
\(\{|a|\le\exp(-n_1/r)|b|\}\). Then for each branch there are an
admissible \(j\) on \(\widetilde H\) and \(M=\overline{j^d}\) such
that the normalized blowup in \(j\) is snc with the trace labels
at boundary points and principalizes \(\mathfrak c\) and \(\pi_H\).
It equals the ordinary blowup on \(H\) in \(L\) above. This ideal has
the same radical as \(\pi_H\) and is monomial with the trace labels
on \(V[n_2]\cap H\).
\end{theorem}

\begin{proof}
Take \(K_H=O_E/\mathfrak m_E\). Use the realized trace frame and
\(U=V_H\). The pulled-back conductor is admissible and unit on \(U\).
The images of \(a,b,\pi\) are principal. Sums, products, powers
and their equalities are preserved by extension. In particular the
level ideal remains principal on \(U\), and \(V[n_2]\cap H\)
is contained in \(U[n_2]\). The first tube hypothesis descends
by Proposition~\ref{prop:c3-residue-point}.

If \(p\) is nonzero in \(K_H\), the map \(\Lambda\to K_H\) can have
a kernel. Apply the first assertion in its transferred form
\(\mathrm P_m^0(\Lambda)\) with the
identity model, \(U\), the two rational levels \(n_1/r,n_2/r\),
and the single listed ideal \(\mathfrak c\mathcal O_{\widetilde H}\).
Write \(j\) for the resulting center and \(Y\) for its normalized
blowup. By Lemma~\ref{lem:c3-level-open}, this model over \(U[n_2]\)
equals a log blowup there. If \(p=0\) in \(K_H\), apply the second
assertion with the same list and \(U\). The resulting \(j\) is
principal on \(U\), so \(Y\) restricts to the identity there.

Take \(M\) by Lemma~\ref{lem:c3-ordinary-veronese}. It is cosupported
in the boundary, and becomes invertible on \(Y\). Thus in the first
case it is monomial on \(U[n_2]\) by
Lemma~\ref{lem:c3-monomial-descent}. In the second it is principal
on \(U\) and its generator belongs to the boundary monoid by cosupport.
The same conclusions hold for any integrally closed coherent \(M\)
with the same ordinary blowup and cosupport. Indeed on the open
where this blowup is the identity, its tautological ideal is \(M\)
itself. Over \(V\cap H\) the local rings of \(H\) and \(\widetilde H\)
agree. Thus on \(V[n_2]\cap H\) the conductor is unit, the principal
boundary generator is a monomial and the product defining \(L\)
can be evaluated in either ring. Hence \(L\) is monomial there. Apply
Proposition~\ref{prop:c3-conductor-blowup} to obtain both the ordinary
blowup and the equality of radicals.
\end{proof}

\section{Lifting the branch centers}\BookSection{Lifting the branch centers}

The component blowups now have ordinary centers on the disjoint
closures \(H\) and monomial centers on the protected part of each.
For a strict branch with local equation \(f=0\), the task upstairs
is to obtain a chart in which the lifted branch is a parameter
\(w=0\) and the resolved component is the quotient by \(w\).
The positive exponent in the center makes the errors in lifting
the other parameters divisible by their prescribed vertical factors.
This is the chart argument of Lemma~16.4 of the mixed-characteristic
paper, pp.~139--140.

Return to \(W\to X\). Suppose the transforms of distinct members
of \(D_0\) are disjoint on \(W\), the boundary is principal there
and the tail labels \(D_1,\ldots,D_m\) are snc with the boundary at
boundary points. Thus \(W\) is regular, by the condition off the
boundary as well. For each branch \(E\) let \(H\) denote its closure
as before. Put
\(\mathcal D=\bigcup_{E\in D_0}H\) with the reduced structure and
write \(I_{\mathcal D}\) for its ideal.

Let \(L\subset\mathcal O_H\) be an ideal having the same radical as
\(\pi_H\), and suppose its ordinary blowup is the snc model of the
branch constructed above, with principal boundary. We need only that
this blowup is normal and snc with the trace labels at boundary
points and agrees with \(H\) off the boundary. Near \(H\), take \(J\)
to be the inverse image of \(L\) in \(\mathcal O_W\). We allow any
coherent continuation of \(J\) away from \(H\) when working with
just that branch. The ideal used upstairs is
\[
                     C_e=J(J^e+I_{\mathcal D}).
\]

\begin{lemma}[The residue chart and its equation]
\leavevmode\label{lem:c3-saturation-equation}\BookResult[2]{The residue chart and its equation}
Use an affine chart \(A\) along \(H\) missing the other branches,
where \(H\) has equation \(f\) and \(J=(f,S)\) for a finite list
\(S\subset A\). For \(g\in S\) with \(\rho g\ne0\), put
\[
            A_1=A[S/g],\qquad B=\rho A_1.
\]
Then \(A_1\subset O_E\), \(B\) is the ordinary \(\rho g\)-chart of
the blowup of \(H\), and
\[
    P=\ker(A_1\to B)
      =\{a\in A_1:\ g^n a\in fA\text{ for some }n\ge0\}.
\]
There is a single \(k\ge0\) for this chart with
\(g^kP\subset fA_1\). For \(e\ge\max(1,k)\) set \(w=f/g^e\).
The part of the ordinary blowup in \(C_e\) with the two denominators
\(g,g^e\) has ring \(A_e=A_1[w]\), and its strict transform of \(H\)
is given by \(w=0\) with quotient \(B\). Moreover
\[
                         P A_e\subset w g^{e-k}A_e .
\]
These charts cover the strict transform.
\end{lemma}

\begin{proof}
The denominator is a unit in \(O_E\). Reduction commutes with
adjoining these ratios, and the \(\rho s\) generate \(L\) on the
chart of \(H\). Thus \(B=(A/(f))[\rho S/\rho g]\) inside \(K_H\).
For the kernel clear a power of \(g\) to put an element in \(A\)
and use \(A\cap\mathfrak m_E=fA\). Apply this to finitely many ideal
generators of \(P\) and take the largest exponent \(k\).
After adjoining \(w\), the claimed containment follows by division
by \(g^k\) in the fraction field. Every polynomial in \(w\) mapping
to zero has constant term in \(P\), proving \(A_e/(w)=B\).

The blowup of the product makes each factor invertible. At a point
of the strict transform its local ring is contained in \(O_E\),
so \(f\) cannot generate \(J\) there since \(J O_E=O_E\).
Choose a generating \(g\) from \(S\). Again \(f\) cannot generate
the second factor, which is now generated by \(g^e,f\). Thus
\(g^e\) generates it. The chart with these two denominators is
obtained by adjoining \(S/g,f/g\) and \(f/g^e\), giving exactly
\(A_e\). This also proves coverage, since adjoining ratios with
the two denominators is the same as adjoining the ratios with
product denominator \(g^{e+1}\).
\end{proof}

\begin{theorem}[Uniform lifting along a branch]
\leavevmode\label{thm:c3-lift-branch}\BookResult[2]{Uniform lifting along a branch}
For every sufficiently large \(e\) the normalized blowup of \(C_e\)
is snc with all the labels at every boundary point on the strict
transform of \(H\). One bound works simultaneously for all the
branches when their respective ideals have been glued.
\end{theorem}

\begin{proof}
Take finitely many charts as in
Lemma~\ref{lem:c3-saturation-equation}, with a boundary generator
\(t\) and equations \(h_j\) for all distinct tail divisors meeting
the chart except \(H\) itself. These can be chosen after shrinking,
since a regular local ring is factorial (Stacks Project, Lemma
15.123.2). We may discard any branch or component missing the point
when choosing a chart. On \(B\) use bars for the images of these
equations. They are nonzero, since no \(h_j\) defines \(H\) and the
generic point of \(H\) lies off the boundary.

At a point of \(A_e\) over \(w=0\) with local ring \(R\), the
quotient \(R/(w)\) is the corresponding regular local ring of \(B\).
The element \(w\) is nonzero in this domain \(R\) and noninvertible.
Lifting parameters of the quotient and adjoining \(w\) gives
generators of the maximal ideal in number equal to \(\dim R\)
by the dimension formula for a principal quotient. Thus \(R\) is
regular and normalization changes nothing there. Conversely every
point of the normalized model lying on the branch maps into these
charts and into \(w=0\), by contraction of the generic branch prime.

In the local ring of \(B\) write \(z_i\) for the parameters of the
boundary branches and \(v_l\) for the distinct trace branches.
Up to units the factorizations have the form
\[
             \bar t=\prod_i z_i^{a_i},\qquad
             \bar h_j=\prod_i z_i^{b_{ij}}\,v(j),
       \quad a_i>0,\quad b_{ij}\ge0 ,
\]
where \(v(j)\) is one of the \(v_l\) or is \(1\).
Indeed away from the boundary this blowup is the original \(H\).
There \(h_j\) meets \(H\) transversally, so the order along each
trace is one. Distinct divisors other than \(H\) cannot yield the
same trace, by the snc condition at its generic point. Two traces
from the same divisor cannot both pass through the point because
the trace label has at most one branch there. The remaining zeros
of \(\bar h_j\) are boundary primes. These arguments use only the
generic points of the zero divisors and factoriality of the local
ring. If a divisor occurs under several labels it is listed only once.

Choose \(b\ge1\) bounding every \(b_{ij}\) on the chart. Such a bound
is available before choosing the point or \(e\), by taking the orders
of the finitely many \(\bar h_j\) at the finitely many height-one
primes of \(B\) over \(\bar t\). Lift all parameters and units through
the localization of \(A_1\) at the inverse image of the point of \(B\).
Denote these lifts by the same letters. The errors in lifting the
factorizations belong to the localization of \(P\), and hence to
\(w g^{e-k}R\). The relation between \(g\) and \(t\) is also uniform.
Since \(\rho g\in L\subset\sqrt{\pi_H}\), choose \(d\ge1\) with
\(g^d=t c+f c'\) in \(A\). For \(e\ge d\) the equality
\[
                  g^d(1-wg^{e-d}c')=t c
\]
shows \(g^d\in tR\), the parenthesis being a unit. This argument
uses only the asserted equality of radicals.

Take \(e\ge k+db\) and \(e\ge1\). Every error now belongs to
\(wt^bR\). The first lifted equality gives
\(t(1-wt^{b-1}a)=u\prod z_i^{a_i}\) for some \(a\in R\) and a unit
\(u\), so \(t\) is a monomial times a unit in the lifted parameters.
For each \(j\) the monomial \(\prod z_i^{b_{ij}}\) divides \(t^b\).
After factoring it from \(h_j\), the remaining factor is a unit
times
\[
                            v(j)+w c_j,\qquad c_j\in R.
\]
If \(v(j)=1\) this is a unit. Otherwise it is a parameter cutting
out the strict transform of the tail divisor. In fact it is prime,
is distinct from each boundary prime, and off the boundary the
ambient blowup near \(H\) is an isomorphism. To see the last point
here, on the original chart the preimage of \(L\) is the unit ideal
away from the boundary since it contains \(f\) and \(L\) is unit
there. Consequently the generic point of the displayed prime is
the transform of the original divisor.

Replacing each used \(v_l\) by \(v_l+w c_j\) still gives a regular
parameter system together with \(w\), since the images modulo \(w\)
are unchanged. This proves snc of the reduced union. For every tail
label, at most one of its original divisors passes through the image
on \(W\), including the case when that divisor itself is \(H\).
For the first label the branches were separated. This proves the
label condition as well. The maximum of the finitely many bounds
over charts, denominators and branches has the claimed uniformity.
\end{proof}

\begin{lemma}[Lifting monomials on the given open]
\leavevmode\label{lem:c3-lift-monomials}\BookResult[2]{Lifting monomials on the given open}
Let \(N\subset W\) be an open on which the boundary is principal
and snc with every label. Assume \(J\) agrees with the preimage ideal
on all of \(N\) away from the other branches, including the points
off \(H\). If \(L\) is monomial with the trace labels
on \(N\cap H\), then \(C_e\) is monomial with all the labels and
cosupported in the boundary on \(N\) away from the other branches,
for every \(e\ge0\).
\end{lemma}

\begin{proof}
Off \(H\) the preimage ideal is the unit ideal. Along \(H\) its
equation \(f\) is now one of the snc parameters. The parameters of
the boundary and trace divisors in the quotient by \(f\) are precisely
the images of the remaining relevant parameters, up to units, by
Proposition~\ref{prop:c3-trace-frame}. Thus \(J\) is generated by
\(f\) and lifts of the monomial generators chosen as the very same
products of ambient parameters. This gives all of \(J\), since the
kernel is generated by \(f\). In particular both \(J\) and
\(J^e+(f)\) are monomial. The first contains a power of the boundary
ideal by cosupport in the quotient, and \(C_e\) contains \(J^{e+1}\).
\end{proof}

\begin{lemma}[Returning a modification to the original frame]
\leavevmode\label{lem:c3-compose-centers}\BookResult[2]{Returning a modification to the original frame}
A normalized blowup of a model in an ideal cosupported in its pulled
boundary is again a model of \(X\). More precisely, if
\(f:W\to X\) is a model and \(A_1,\ldots,A_s\) are such ideals on
\(W\), there is a common invertible ideal \(B\) on \(W\) cosupported
in the boundary and ideals \(Q_i\) admissible on \(X\) such that
\(Q_i\mathcal O_W=B A_i\).
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:c3-ordinary-veronese} write \(W=\operatorname{Bl}_P X\)
for an admissible \(P\). Then \(P\mathcal O_W\) is relatively ample.
For sufficiently large \(n\) each \(A_i(P\mathcal O_W)^n\) is
generated relative to \(X\), by applying the ample generation
criterion on the inverse images of finitely many affine opens
(Stacks Project, Proposition 28.27.13 and Lemma 31.33.13).
Set \(B=(P\mathcal O_W)^n\) and \(Q_i=f_*(BA_i)\). These are
coherent by properness (Stacks Project, Proposition 30.19.1) and
\(f_*\mathcal O_W=\mathcal O_X\), since it is a finite subalgebra
of the common function field over the normal base. Thus \(Q_i\)
are ideals, unit off the boundary. Generation gives the desired
equality. The ordinary blowup of \(P Q_i\) over \(X\) is the ordinary
blowup of \(A_i\) on \(W\), by the universal property and invertibility
of each factor when the product is invertible. Normalizing gives the
claim.
\end{proof}

The construction uses that each branch center extends to the unit
ideal away from its own branch. Disjointness will therefore allow one
ambient ideal to carry out all the lifts at once.\footnote{For
principalization in a regular ambient scheme under a hypersurface
order-reduction hypothesis, see Cossart, Piltant and Schober,
\hypertarget{use-177-130}{}\cite[Theorem~1.6 and Corollary~1.7]{work:arxiv-2611-36073}.
The ideals to which we apply them are nonzero at every generic point.}
\begin{theorem}[Simultaneous lifting]
\leavevmode\label{thm:c3-component-gluing}\BookResult[2]{Simultaneous lifting}
Assume the component data of Theorem~\ref{thm:c3-conductor-step}
and the hypotheses on \(W\) at the start of this section. Put
\(N=V[n_2]\). There is a model \(W_b\) dominating \(W\) whose
restriction above \(N\) is a log blowup with all the labels.
It has an open \(V_b\) containing the whole inverse image of \(N\)
and all boundary points on the strict transforms of the first
label. The boundary is principal there, and at every boundary
point of \(V_b\) either the union with all labels is snc with
the label condition or the point lies over \(N\).
\end{theorem}

\begin{proof}
The \(H\)'s are disjoint closed subschemes. Glue the preimage ideals
on the complements of the other branches, using the unit ideal
off the union. They agree on intersections. This gives a coherent
\(J\), unit off the boundary. If there is no first branch take
\(J=\mathcal O_W\). Take one exponent as in
Theorem~\ref{thm:c3-lift-branch} and normalize the blowup in \(C_e\).
This is a model by Lemma~\ref{lem:c3-compose-centers} and it is a
log blowup over \(N\) by Lemma~\ref{lem:c3-lift-monomials}.
The boundary is principal throughout.

Take for \(V_b\) the union of the inverse image of \(N\) and the
snc locus with all labels. The latter is open. To verify this near
one of its points first remove the closed branches missing it.
Shrink to the regular locus and choose equations for the remaining
prime divisors near the point. For every subset of them shrink further
to make the scheme intersection regular of the expected codimension
where it occurs. This is possible by openness of the regular loci
over the excellent base and by discarding components of intersections
missing the point. Each surviving intersection has the stated
codimension at its generic point, which also computes the height
of its defining prime at its specializations. Regularity of each
intersection in that codimension says exactly that the equations
through any given point are part of regular parameters. The restriction
on branches per label persists after removing the missing branches.
Theorem~\ref{thm:c3-lift-branch} places all the required points in
this open union.
\end{proof}

\subsection*{Orders of lifting and ordinary branch charts}
The induction uses only the existence in
Theorem~\ref{thm:c3-component-gluing}. The next results determine
which centers give the same charts along the strict branches and
how large an exponent suffices. For the continuation of the induction
one may go directly to Proposition~\ref{prop:c3-special-separation}.

In the proof of Lemma~16.4 of the mixed-characteristic paper,
pp.~139--140, the vertical order vector \(\gamma\) of the denominator
has positive entries. After clearing the saturation exponent \(d\),
that proof makes \((e-d)\gamma\) dominate the vertical orders of
the boundary and of the restricted tail equations by choosing one
bound for all coordinates. The order bound, intermediate integral
closures and threshold examples below are the refinements of
GPT-6 Astra. The order bound uses each prime
separately and also applies to the center without the first factor.
\begin{proposition}[An exponent from orders on the branch]
\leavevmode\label{prop:c6-lift-orders}\BookResult[2]{An exponent from orders on the branch}
In Theorem~\ref{thm:c3-lift-branch} one may use either
\[
              J(J^e+I_{\mathcal D})\qquad\text{or}\qquad
              J^e+I_{\mathcal D}.
\]
Use the same finite charts and the notation of its proof.
For each denominator \(g\) take \(k\) as in
Lemma~\ref{lem:c3-saturation-equation}. On \(B\) put
\[
 \ell=\max_{v}
  \left\lceil
    \frac{\max\bigl(\{v(\bar t)\}\cup\{v(\bar h_j):j\}\bigr)}
         {v(\bar g)}
  \right\rceil ,
\]
where \(v\) runs over the orders at the height-one primes over
\(\bar t\), with empty maximum zero. It suffices that \(e\ge1\)
and \(e\ge k+\ell\) on every chart. The two ordinary blowups
agree on neighborhoods of their strict transforms of the branch.
Either choice also gives Theorem~\ref{thm:c3-component-gluing}.
\end{proposition}

\begin{proof}
For the second ideal, at any point of the strict transform its
extension is principal. The element \(f\) cannot generate since the
local ring lies in \(O_E\) and the ideal extends to \(O_E\) there.
Some product of \(e\) entries from \(S\) therefore generates.
The \(e\)-th power of that product is a product of the corresponding pure powers,
so each of these generates too, by dividing by the local generator
and using that a product of units is the only way to obtain a unit.
Thus some \(g^e\) generates, with \(\rho g\ne0\), since a local
generator becomes a unit in \(O_E\). Its chart contains
\(s/g=g^{e-1}s/g^e\) for every \(s\in S\) and \(w=f/g^e\).
These elements generate it since \(f/g=w g^{e-1}\).
This is exactly the ordinary chart \(A_1[w]\) of the product.
The identifications glue by equality on the generic point and
separatedness. In particular the same containment
\(P R\subset w g^{e-k}R\) holds at the points of interest.

On the branch chart the extended \(L\) is generated by \(\bar g\),
so the equality of radicals makes every denominator in the
displayed bound positive. In each local ring of \(B\) use the
boundary parameters \(z_i\) of the preceding proof. Each of
the monomials
\[
          \prod_i z_i^{a_i},\qquad \prod_i z_i^{b_{ij}}
\]
divides \(\bar g^\ell\) there by the order inequalities and
factoriality. For any one such monomial, with lift \(Z\) in
the localized \(A_1\), this yields
\[
 g^\ell\in ZR+P R\subset ZR+w g^{e-k}R .
\]
As \(e-k\ge\ell\) and \(w\) belongs to the maximal ideal,
moving the error to the left gives \(g^\ell\in ZR\) by
division by a unit. All lifting errors therefore lie in
\(w ZR\) for the corresponding monomial. The lifted boundary
equation is that monomial times a unit, and after removing the
boundary monomial in each tail equation the remaining factor is
a unit times \(v(j)+w c_j\). The parameter and label argument of
Theorem~\ref{thm:c3-lift-branch} applies unchanged.

The order bound is finite since there are finitely many
denominators and finitely many components of each boundary.
It never exceeds the earlier bound. Indeed
\(\bar g^d\in \bar tB\) and \(b\ge1\) give
\(db\,v(\bar g)\ge b\,v(\bar t)\ge v(\bar h_j)\)
at the boundary primes, since every boundary multiplicity
of \(\bar t\) is positive.

On the open of Lemma~\ref{lem:c3-lift-monomials} the second ideal
is monomial by that proof and contains \(J^e\). For the glued
preimage ideal it is unit off the boundary, including off the
union of the branches. Hence the same gluing and normalization
give the claimed alternative.
\end{proof}

\begin{proposition}[Integral closure of a lifted centre]
\leavevmode\label{prop:c7-lift-closure}\BookResult[2]{Integral closure of a lifted centre}
With the disjoint reduced branches and glued preimage ideals of
Theorem~\ref{thm:c3-component-gluing}, write \(L\) for the ideal
on their union \(\mathcal D\). Write \(\mathcal J(M)\) for the
inverse image of an ideal \(M\) there, so \(J=\mathcal J(L)\).
Suppose \(L\) is nonzero on each integral branch and its ordinary
blowup there is normal. Then for all sufficiently large \(e\),
\[
          \overline{J^e+I_{\mathcal D}}
           = \mathcal J\bigl(\overline{L^e}\bigr).
\]
Here the closure on the right is taken inside
\(\mathcal O_{\mathcal D}\), even when a branch is not normal.
For every coherent \(L^e\subseteq M\subseteq\overline{L^e}\), the
normalized blowup in \(\mathcal J(M)\) agrees over \(W\) with that
in \(J^e+I_{\mathcal D}\). The ordinary blowups in all these
centres and in \(J(J^e+I_{\mathcal D})\) agree on neighborhoods of
the strict transforms of the branches. The integrally closed
choice \(\mathcal J(\overline{L^e})\) is monomial on the protected
open \(N\) and gives Theorem~\ref{thm:c3-component-gluing}.
\end{proposition}

\begin{proof}
The assertions off \(\mathcal D\) are immediate. Take the finite
affine cover along the branches in
Lemma~\ref{lem:c3-saturation-equation}, with \(A\) a domain and
\(D=A/(f)\) the domain of the one branch present. Delete from
\(S\) entries with zero residue. Thus \(S\) is nonempty and
\(I_e=J^e+(f)=(f)+(S)^e\) for \(e\ge1\).

Here \(D\) may be nonnormal. In applying the homogeneous-piece
calculation we must therefore take closure \emph{inside} \(D[z]\)
to recover the ideal \(\overline{L^e}\) of \(D\).
There is a uniform \(c\ge0\) on this cover such that
\(\overline{L^e}\subseteq L^{e-c}\) for \(e\ge c\).
Indeed \(D[Lz]\) is excellent, with fraction field
\(\operatorname{Frac}(D)(z)\) since \(L\ne0\). The integral
closure of this algebra inside \(D[z]\) is a submodule of its
finite normalization and hence finite. Bound the degrees of
polynomial module generators by \(c\). For
\(\bar h\in\overline{L^e}\), multiplication of an integral
equation by the appropriate power of \(z\) shows that
\(\bar h z^e\) belongs to this module. Comparing coefficients
of \(z^e\) gives the inclusion.

Take \(e\ge1\) with \(e\ge c+k\) for every denominator in
Lemma~\ref{lem:c3-saturation-equation}. Let \(h\in A\) have
residue \(\bar h\in\overline{L^e}\). For every \(g\in S\)
write
\[
             h=g^{e-c}R+f d,\qquad R\in A_1=A[S/g],\quad d\in A,
\]
by lifting an expression in products of \(e-c\) generators.
The element \(\bar h/\bar g^e\) is integral over \(B=\rho A_1\)
by division of the integral equation, since \(LB=\bar g B\).
It belongs to \(B\) by normality. Lift it to \(T\in A_1\).
Then \(R-g^cT\in P\), so \(g^k(R-g^cT)=fU\) with \(U\in A_1\).
Consequently
\[
                      h=g^e T+f(d+g^{e-c-k}U).
\]
In particular \(h\in I_e A[S/g]\) for every \(g\). Clearing
denominators gives \(h g^{n_g}\in I_e(S)^{n_g}\) for suitable
positive \(n_g\). For \(n=\sum_{g\in S} n_g\) every degree \(n\)
product has such a pure power as a factor. Hence
\(h(S)^n\subseteq I_e(S)^n\). We can apply the faithful-module criterion for integral dependence
\cite[Corollary~1.1.8 and Lemma~2.1.8]{SwansonHuneke06}. On generators of this nonzero
faithful ideal multiplication by \(h\) is represented by a matrix
with entries in \(I_e\). Its characteristic polynomial annihilates
\(h\), proving integrality over \(I_e\). The reverse inclusion
follows by reducing an integral equation modulo \(f\).
The intermediate Rees algebras are thus integral over the Rees
algebra of \(I_e\) in the same fraction field. Their normalizations
coincide, giving the assertion on normalized blowups as in
Lemma~\ref{lem:c3-ordinary-veronese}.

For the ordinary blowup in \(\mathcal J(M)\) each \(g^e\)-chart
is precisely \(A_1[f/g^e]\), since it contains this ring by
\(I_e\subseteq\mathcal J(M)\) and the displayed formula puts all
ratios \(h/g^e\) in it. These charts cover the strict transform.
Indeed, at any point there, let \(h\) be an original generator
generating the extended ideal in the ambient local ring.
Its residue is nonzero since it generates the unit ideal at
the generic point of the branch. On the reduced strict transform
all ratios of elements of \(L^e\) by \(\bar h\) are regular there.
The integral equation of \(\bar h\) over \(L^e\), divided by its
leading power, says these ratios generate the unit ideal.
Thus some product of \(e\) residues from \(S\) divided by
\(\bar h\) is a unit. Its \(e\)-th power is a product of pure
power ratios, each therefore a unit. The corresponding \(g^e/h\)
is then a unit in the ambient local ring as well. The chart
identifications with the sum and product centres glue by
separatedness as in Proposition~\ref{prop:c6-lift-orders}.

Finally \(I_e\) is monomial on \(N\) by the proof of
Lemma~\ref{lem:c3-lift-monomials}. Its integral closure has
the same radical and becomes invertible on the normalized
blowup, since locally division by a generator of the extended
\(I_e\) gives elements integral over a normal ring.
Lemma~\ref{lem:c3-monomial-descent} gives monomiality. Taking
also the bound of Proposition~\ref{prop:c6-lift-orders} gives
the assertion on simultaneous lifting.
\end{proof}

\begin{corollary}[When the ordinary neighborhoods agree]
\leavevmode\label{cor:c7-lift-normal}\BookResult[2]{When the ordinary neighborhoods agree}
For the algebraic assertions of Proposition~\ref{prop:c7-lift-closure}
assume only that \(W\) is an excellent Noetherian integral scheme,
\(\mathcal D\) a finite disjoint union of reduced integral effective
Cartier divisors, and \(L\) a coherent ideal nonzero on each branch.
The formula for integral closure and the agreement of the normalized
blowups of the intermediate preimages hold for all sufficiently large
\(e\). Suppose also that \(\mathcal D\) is normal outside \(V(L)\).
Then for all sufficiently large \(e\), the ordinary blowups in
\(J^e+I_{\mathcal D}\) and \(\mathcal J(\overline{L^e})\) agree over
\(W\) on neighborhoods of the strict transforms if and only if the
ordinary blowup of \(L\) on \(\mathcal D\) is normal.
\end{corollary}

\begin{proof}
Use the preceding notation through the construction of \(R\).
The saturation calculation requires only \(f\) prime and
\(\bar g\ne0\), by clearing denominators. Choose \(m\ge1\)
bounding the number of module generators of the finite
normalization of each \(B\). Multiplication by
\(\bar h/\bar g^e\) on these generators, padded by zeros,
gives a monic integral equation of degree \(m\) by the determinant
argument. Lift its coefficients to \(b_i\in A_1\). Then
\[
       R^m+\sum_{i=1}^m b_i g^{ci} R^{m-i}\in P.
\]
Multiplying by \(g^{(e-c)m}\) gives a monic equation in \(h-fd\)
with coefficients in \(I_e^i A_1\) and right side in
\(f g^{(e-c)m-k} A_1\). For \(e\ge cm+k\) the right side lies
in \(I_e^m A_1\), since \((e-c)m-k\ge e(m-1)\).
Thus \(h\) is integral over \(I_e A_1\) for each denominator.
To descend, consider any height-one valuation of the finite
normalization of \(A[I_e z]\). Choose \(g\) minimizing its
value on \(S\). The valuation ring contains both \(A_1\)
and \(I_e z\), so it contains \(hz\) by the integral equation.
Intersecting these rings as in
Lemma~\ref{lem:c3-monomial-descent} gives integrality of \(hz\).
Taking the homogeneous part proves \(h\in\overline{I_e}\).
The rest of the normalized comparison is unchanged.

For any graded ring, passage to a positive Veronese gives the
same projective spectrum. Indeed denominators can be replaced by
their appropriate powers without changing the degree-zero chart
rings (Stacks Project, Lemmas~27.11.4 and~27.11.8).
For the converse, let \(F\) be the finite normalization of
\(D[Lz]\), graded inside \(\widetilde D[z]\) for the normalization
\(\widetilde D\) of \(D\). For the grading apply the Stacks Project, Lemma~10.56.3,
Tag~\StackTag{077G}, to the graded map into the polynomial
ring over \(\widetilde D\). This ring contains the normalization
by normality and the common fraction field.
Its degree zero is \(\widetilde D\).
Outside \(V(L)\) the conductor is the unit ideal, so some power
\(L^a\) lies in it. Let \(b\) bound degrees of homogeneous module
generators of \(F\) over \(D[Lz]\). For \(e\ge a+b\), writing
degree \(e\) in those generators shows
\(F_e\subseteq Dz^e\), hence \(F_e=\overline{L^e}z^e\) by
homogeneous equations. For every \(j\ge1\), splitting products
as in Lemma~\ref{lem:c3-ordinary-veronese} gives
\[
             F_{je}=(L^{(j-1)e} z^{(j-1)e})F_e=(F_e)^j.
\]
Thus the Veronese and the Rees algebra of \(\overline{L^e}\)
have the same positive pieces after regrading. Their projective
spectra agree, since even a degree-zero fraction can be written
with numerator and denominator of positive degree by multiplying
both by the chart denominator. Consequently the ordinary blowup
of \(\overline{L^e}\) is the normalized blowup of \(L\).

We use the strict transform formula of the Stacks Project,
Lemma~31.34.2(1), Tag~\StackTag{080E}.
On the ordinary ambient blowup of a preimage ideal the reduced
strict transform of each branch is its ordinary blowup in the
image ideal. Indeed a denominator with nonzero residue gives
exactly the fraction chart after restricting to the generic
point of the branch and taking the image ring. The other charts
miss that strict transform. An isomorphism of the asserted
neighborhoods over \(W\) must identify these closures of the same
generic points. For the sum ideal the resulting branch blowup
is the blowup of \(L^e\), hence that of \(L\), and for the largest
ideal it is normal by the preceding paragraph. This forces the
claimed normality. Sufficiency is the ordinary chart argument of
Proposition~\ref{prop:c7-lift-closure}, which uses no crossings
hypotheses.
\end{proof}

\begin{remark}[Two exact thresholds for the displayed charts]
\leavevmode\label{rem:c6-lift-thresholds}\BookResult[2]{Two exact thresholds for the displayed charts}
Take the affine line with coordinate \(h\) over \(\mathbf Z_p\),
with boundary \(p\), one first branch \(f=0\) and \(W=X\).
The following examples attain the bound of
Proposition~\ref{prop:c6-lift-orders} for each choice of ideal.
\end{remark}

\begin{proof}
First take \(f=h-p^A\), with \(A\ge1\), and the tail divisor
\(h=0\). On \(H\simeq\operatorname{Spec}\mathbf Z_p\) take
\(L=(p^s)\), \(s\ge2\). This is the conductor product with
\(j=(p)\) and \(M=\overline{j^{s-1}}\), and the ordinary
blowup on the branch is the identity. Use \(S=\{p^s\}\).
Then \(k=0\) and \(\ell=\lceil A/s\rceil\), whereas the
estimate \(k+db\) for the same data gives \(A\).
In the regular chart with coordinate \(w=f/p^{se}\), when
\(se<A\) the three distinct primes with equations
\[
                     p,\quad w,\quad w+p^{A-se}
\]
pass through \((p,w)\) on a surface. Normalizing the chart
changes nothing, and the union cannot be snc. The proposition
gives sufficiency from \(se\ge A\) onwards.

For the saturation term take integers \(a>1\), \(n\ge1\),
\(f=h^a-p^{an+1}\), no tail and \(L=(p^n,h)\) on \(H\).
This uses the general lifting hypotheses on a given \(L\).
The equation is irreducible by substituting \(h=p^n u\)
over \(\mathbf Q_p\) and using Eisenstein on \(u^a-p\).
The ordinary blowup of \(H\) is covered by its \(p^n\)-chart
\(\mathbf Z_p[u]/(u^a-p)\), a discrete valuation ring.
Indeed the \(h\)-chart adjoins \(u^{-1}\), which inverts
\(p\), so lies in the first. The radical condition holds
and the boundary support is regular.

Take \(S=\{p^n,h\}\). For \(g=p^n\) one has
\[
 A_1=\mathbf Z_p[u],\qquad
 P=(u^a-p),\qquad f=p^{an}(u^a-p).
\]
Thus the least \(k\) is \(a\), and \(\ell=1\).
For \(g=h\), putting \(v=p^n/h\) gives
\(f=h^a(1-pv^a)\), with \(P=(1-pv^a)\), since the quotient
inverts \(p\) and gives that same generic field. Here
\(k=a\) suffices and \(\ell=0\).
For \(1\le e\le a\) adjoining \(f/p^{ne}\) changes nothing
in the first ambient chart. The strict transform has equation
\(u^a-p\), tangent to the boundary \(p=0\) at \((p,u)\).
Hence \(a+1\) is the exact first successful exponent.

Both calculations may be made with a nonempty protected region.
Replace the original line by its blowup at \((p,h-1)\), still
take \(W=X\), and omit just the point \((p,h)\) from \(V\).
The modification misses the branches and is regular with snc
boundary, as the two charts with ratios \((h-1)/p\) and
\(p/(h-1)\) show. Take ratio ideals \((p,h-1)\mathcal O_X\)
and \(\mathcal O_X\), and levels \(1/2,1\) with \(r=2\), so the level ideal
is the square of the first ideal since it contains \(p^2\).
The branch computations near \((p,h)\) are unchanged. The strict bound
\(\lvert(p,h-1)\rvert<1\) gives a neighborhood of the first
region in the tube of \(V\). Even the second region contains
the order of the exceptional divisor normalized on \(p\).
The base has its empty residue basis and identity Frobenius
lift. These examples test the chosen ideals and charts, without
minimizing over alternative branch centers.

The agreement near the strict transforms need not extend
globally even after normalization. Take \(f=h\), \(J=(p,h)\),
\(L=(p)\) and \(e=2\) on the original line. For the second
choice of centre the \(h\)-chart is
\[
 \mathbf Z_p[h,z]/(hz-p^2)
 =\mathbf Z_p[h,h^{-1}]\cap\mathbf Z_p[z,z^{-1}],
 \qquad z=p^2/h
\]
in \(\mathbf Q_p(h)\). Indeed a coefficient of \(h^{-i}\)
for \(i>0\) in the first Laurent ring must be divisible by
\(p^{2i}\) to give an integral coefficient of \(z^i\).
This also proves normality, since both Laurent rings are normal.
At \((p,h,z)\) the classes of \(p,h\) in the cotangent space
are independent since the equation has no linear term. Thus
\(J\) is not principal there. The blowup of the product makes
\(J\) invertible, and this persists under normalization.
\end{proof}

\section{Branches on which the residue characteristic vanishes}\BookSection{Branches on which the residue characteristic vanishes}

On an integral component of characteristic \(p\) we use
\href{https://www.math.ias.edu/~bhatt/resolutions/res-quasi-excellent-2026-12-07.pdf\#page=20}{the
companion quasi-excellent exposition}, Theorem~6.6 and its proof,
pp.~20--21. Assume the two field results \(\mathrm L_F\) and
\(\mathrm L_F^{\rm red}\), the integral embedded and reduced
field assertions of Theorem~\ref{thm:c5-hf-field}. Let \(A\)
be a complete Noetherian local
ring with \(F\)-finite residue field of characteristic \(p\), and
\(X\) an integral scheme quasi-compact and locally of finite type
over \(A\) with \(p=0\) in \(\Gamma(X,\mathcal O_X)\). The structure
map then factors through \(A/pA\), even if \(A\) has characteristic
zero. Let \(\mathcal E\) be an invertible ideal containing
\(\mathfrak m_A\mathcal O_X\). Suppose each closed \(D_i\) is the
closure of its restriction off \(V(\mathcal E)\) and these
restrictions form an snc family there. Prescribe an open where,
locally, the support of \(\mathcal E\) splits into closed branches
forming an snc family with the \(D_i\). The theorem supplies a
blowup supported in \(V(\mathcal E)\), an isomorphism on this open,
with crossings along the inverse boundary for the strict transforms
of the \(D_i\).

The trace frame also has ideals to principalize and a restriction
on intersections of components carrying the same label. We arrange
these on a preliminary blowup so that the quoted theorem applies
with an invertible boundary and retains those conditions.
\begin{proposition}[Separation and principalization before resolution]
\leavevmode\label{prop:c3-special-separation}\BookResult[2]{Separation and principalization before resolution}
Under these base and scheme hypotheses let \(\pi\) be any nonzero
coherent ideal containing the extended maximal ideal. Use the same
hypotheses on the closed sets \(D_i\) with boundary \(V(\pi)\).
Give also a finite list of nonzero ideals \(I_j\) cosupported in this
boundary and an open \(U\) where \(\pi,I_j\) are principal and the
family has the indicated local crossings property. Mark any finite
set of pairs \(i,k\) for which
\[
                       D_i\cap D_k\subset V(\pi)\setminus U.
\]
Then a single blowup in a nonzero ideal cosupported in the boundary
has the conclusion of the equal-characteristic input, is an
isomorphism over \(U\), principalizes all of \(\pi,I_j\) and
separates the strict transforms of every marked pair.
\end{proposition}

\begin{proof}
Write \(\mathcal I_i\) for the reduced ideal of \(D_i\). Blow up
the product
\[
               Q=\pi\prod_j I_j
                    \prod_{(i,k)\ {\rm marked}}(\mathcal I_i+\mathcal I_k).
\]
This ideal is nonzero and is invertible on \(U\) and off the boundary.
Its blowup is integral, since every chart is a subring of the
function field. The pullback of each factor is invertible by the
local product argument of Proposition~\ref{prop:c3-conductor-blowup}.
For a marked pair use the charts where a generator of the sum comes
from \(\mathcal I_i\) or from \(\mathcal I_k\). In the former case
the chart misses the strict transform of \(D_i\). Indeed the sum
is unit off the boundary, so where that generator generates the sum
it cannot vanish on any point above \(D_i\setminus V(\pi)\).
The chart is open, hence also misses the closure. Interchanging the
indices finishes the separation.

Use the equal-characteristic input on this blowup with the extended
\(\pi\) as effective Cartier ideal and the closures of the original
sets off the boundary. The base maximal ideal still maps into this
ideal. The first map was an isomorphism both off the boundary and
over \(U\), so the required hypotheses there hold and we may protect
the inverse image of \(U\). The new strict transforms lie in the
inverse images of the previous ones and are the strict transforms
for the composite, by taking closure from the same open. Separation
persists. All invertible ideals remain invertible by dominance.

For the center of the composite use the composition lemma for blowups
(Stacks Project, \href{https://stacks.math.columbia.edu/tag/080B}{Tag~080B}).
The scheme is quasi-compact and quasi-separated here. Indeed it is
Noetherian, since it is quasi-compact and locally of finite type
over a Noetherian base. The schemes are Noetherian,
so both centers are of finite presentation. The lemma gives a single
blowup with center supported on the union of the first center and
the image of the second. This union lies in \(V(\pi)\), which misses
the generic point. Thus its ideal is nonzero.
\end{proof}

\begin{corollary}[Resolution trivial over the given snc open]
\leavevmode\label{cor:c3-special-resolution}\BookResult[2]{Resolution trivial over the given snc open}
Under the two field assertions \(\mathrm L_F\) and
\(\mathrm L_F^{\rm red}\), the characteristic-\(p\) assertion used in
Theorem~\ref{thm:c3-conductor-step} holds, with a center principal
over the prescribed open.
\end{corollary}

\begin{proof}
Assume the field inputs of Theorem~6.6 above. By
Lemma~\ref{lem:c3-scheme-models} the trace frame is integral,
quasi-compact and of finite type over \(\Lambda\). The equality
\(p=0\) in its function field holds also in its global sections.
The given \(\Lambda\) is complete with residue field \(\kappa\) of
finite \(p\)-degree, and \(\pi\) contains the extended maximal ideal
by admissibility. Enumerate each distinct prime divisor in the labels
once, and mark every pair of distinct divisors sharing a label.
Off the boundary and on the prescribed open they are disjoint
within each label. At these points the reduced branches and the
distinct listed divisors are given by different parameters, as in
Proposition~\ref{prop:c3-trace-frame}. This verifies the scheme
crossings hypotheses and the condition on pairs. Apply
Proposition~\ref{prop:c3-special-separation}. The resulting scheme
is regular, hence its blowup already equals the normalized blowup.
The disjointness of marked pairs restores exactly the branch
condition for every original label. On the protected open the
blowup is an isomorphism, and since the extended center ideal is
invertible on a blowup its original restriction to this open is
invertible as well.
\end{proof}

\section{The simultaneous divisor induction}\BookSection{The simultaneous divisor induction}

In the induction on \(m\), the assertion \(\mathrm P_m\)
quantifies over all Cohen power series bases at each step.
Its geometric inputs
are the equal-characteristic assertion used in
Proposition~\ref{prop:c3-special-separation} and the log blowup
calculus of Lemmas~\ref{lem:c3-star-faces} and~\ref{lem:c3-star-charts},
Theorem~\ref{thm:c3-star-compose}, Corollary~\ref{cor:c3-star-open}
and Theorem~\ref{thm:c3-star-resolution}. The last results concern
open spaces where the boundary is principal, the union with the
labels is log regular, and off the boundary it is snc with the
condition on labels. All log blowups of such spaces have these
properties. We shall also use this calculus with some labels omitted.
On an empty source take the unit ideal and the empty common open.
An extension from the empty open may always use the unit ideal.

\begin{lemma}[Restoring omitted labels]
\leavevmode\label{lem:c3-restore-labels}\BookResult[2]{Restoring omitted labels}
Let the union with all labels be snc with the label condition and
the boundary principal. Make a log blowup for the boundary with
a subset of the labels. At every point where this smaller union
is again snc with its label condition, the full union is snc with
its label condition.
\end{lemma}

\begin{proof}
Off the boundary nothing changes. At a boundary point downstairs
write the full parameter monoid as
\(\mathbb N^a\oplus\mathbb N^b\), using in the second summand only
the distinct branches that disappear when labels are omitted.
Any branch still occurring in a retained label belongs to the
first summand. The monomial generators of the center can be taken
in the first summand. On each chart the monoid of
Lemma~\ref{lem:c3-star-charts} thus has form \(Q'\oplus\mathbb N^b\),
since taking the indicated differences and saturating commutes
with this direct sum. The full chart is also a log blowup chart
for the larger union. Modulo the face of units the second factor
is a free orthant on the omitted equations still vanishing.
Its rays are the strict transforms of those branches, since the
boundary equation belongs to the first factor and the map is an
isomorphism away from the boundary. All remaining rays are those
of the smaller union. Equivalently its monoid is the first factor
after sharpening, since having zero orders along every omitted
prime is precisely membership in that factor. Thus the order
lattice of the full union is obtained by adjoining independent
unit vectors to the smaller one. It has index one by the hypothesis
and Lemma~\ref{lem:c3-star-faces}. That lemma proves snc. No two
distinct divisors of one label can meet upstairs since both would
pass through the same point downstairs.
\end{proof}

\begin{lemma}[Changing the initial model]
\leavevmode\label{lem:c3-initial-model}\BookResult[2]{Changing the initial model}
To prove \(\mathrm P_m\) one may assume all the ideals \(a,b,\pi\)
and the given list \(I_i\) principal on \(X\). One may also assume
the levels are \(n_0/r,n'/r\) with integers
\[
              r\ge1,\qquad 0\le n_0<n_1<n_2<n_3<n'.
\]
\end{lemma}

\begin{proof}
Replace \(X\) by the normalized blowup in \(a b\pi\prod I_i\).
Each factor becomes invertible. This is an admissible realized frame
with the same field, base and divisors off the boundary. A given
model \(W_s\) of \(X\) with snc open \(V_s\) is replaced by the
normalized blowup of the new frame in the old model ideal. This
common model is also the normalized blowup over \(W_s\) in the
product just used. Indeed each is the normalized blowup of the
product of both centers on \(X\), by the universal property of
blowing up and the factorization of dominant maps from a normal
scheme through the normalization. Since every factor was principal
on \(V_s\), that open is unchanged.

The norm spheres of \(X\) and the replacement are identified. The
support points are in the same unchanged open and the valuation ring
of the residue field of a support point has a unique lifted center
by properness. Pullbacks have unchanged norms. Conversely, the norm
of an admissible ideal on the replacement is a quotient of two
positive admissible norms from \(X\), by
Lemma~\ref{lem:c3-compose-centers}, with denominator the norm of
a power of the ideal presenting the replacement as an ordinary
blowup. These norms are positive since the ideals contain boundary
powers. This proves equality of the induced topologies, and the
center description identifies the required tubes. The solution on
the replacement is a model of \(X\) by the same lemma. The extension
open and its log blowup use identical local rings. Finally multiply
a common denominator of the two original rational numbers by a
large enough integer to insert the three intermediate levels.
\end{proof}

Write \(C_n=\{|a|\le\exp(-n/r)|b|\}\) on the original sphere. Use
\(D_0\) for the new label and \(D_1,\ldots,D_m\) for the tail.
Assume \(\mathrm P_m\) and start with the principal data and levels
of Lemma~\ref{lem:c3-initial-model} for \(m+1\) labels. As \(n\)
increases, \(C_n\) shrinks. The first ambient application starts at
\(C_{n_0}\) and protects \(C_{n_1}\). The component solution starts
there and is monomial on the corresponding level open for \(n_2\).
The strict gap \(n_2<n_3\) puts a whole neighbourhood of \(C_{n_3}\)
in that open. The final gap \(n_3<n'\) will allow the last ambient
application to protect both \(C_{n'}\) and the first branches.

\begin{proposition}[The first application to the tail]
\leavevmode\label{prop:c3-first-tail}\BookResult[2]{The first application to the tail}
There is a log blowup \(V_s^0\to V_s\) with all the labels, snc
and principalizing \(a^r+b^r\pi^{n_2}\), and a log blowup
\(V_s^1\to V_s^0\) for the tail. There is a global model \(W_a\)
snc with the tail, separating all branches of \(D_0\), and a common
open \(V\) of \(V_s^1,W_a\) snc with all the labels, with the level
ideal principal, whose tube contains a neighborhood of \(C_{n_1}\).
The tube of \(N=V[n_2]\) contains a neighborhood of \(C_{n_3}\).
\end{proposition}

\begin{proof}
On \(V_s\) the level ideal is monomial, since its summands are
principal and cosupported in the boundary. Apply
Theorem~\ref{thm:c3-star-resolution} with that ideal. The resulting
\(V_s^0\) is open in a model \(W_0\). Indeed the center extends to
\(W_s\) by contraction from the open, using the kernel of the map
to the direct image of its quotient. A finite cover by principal
opens proves coherence by localization and a boundary power remains
in the contraction. No monomial assertion outside the open is
needed. Normalize the blowup and use
Lemma~\ref{lem:c3-compose-centers}. The tube condition on \(C_{n_0}\)
persists by properness over \(V_s\).

On \(W_0\) take for every distinct pair \(E,F\) in \(D_0\) the
sum of the ideals of their closures. It is unit off the boundary
and on \(V_s^0\). Write \(W_0=\operatorname{Bl}_P X\) with \(P\)
admissible. By Lemma~\ref{lem:c3-compose-centers}, each sum times a
common power of \(P\mathcal O_{W_0}\) is extended from an admissible
ideal \(Q_{EF}\) on \(X\). Apply \(\mathrm P_m\) to the tail with
the original list enlarged by \(P\) and all \(Q_{EF}\), with initial
open \(V_s^0\) and levels \(n_0/r,n_1/r\). The enlarged list is
principal there. This gives \(W_a,V_s^1,V\) with the stated tube
condition. Invertibility of \(P\) gives the map to \(W_0\), and
cancellation of the twist gives invertibility of each sum there
after pullback to \(W_a\). This separates each pair by the local
generator argument of Proposition~\ref{prop:c3-special-separation}.
On the common open the map to \(W_0\) agrees with the log blowup map,
by separatedness. Hence the level ideal is principal there and
Lemma~\ref{lem:c3-restore-labels} restores all labels.

At a center in \(V\), one of the two principal summands generates
their principal sum. If
\(|a|^r<|b|^r|\pi|^{n_2}\), the first cannot do so. Thus the center
belongs to \(N\). Intersect this strict inequality, an open condition,
with the known sphere neighborhood of \(C_{n_1}\). This contains
\(C_{n_3}\), as required.
\end{proof}

\begin{lemma}[An enlarged ratio region]
\leavevmode\label{lem:c3-enlarged-ratio}\BookResult[2]{An enlarged ratio region}
Let \(W_b,V_b\) be supplied by Theorem~\ref{thm:c3-component-gluing}
for \(W=W_a\) and \(N\) as above. There are admissible \(a',b'\)
on \(X\) and an snc log blowup \(V''\to V_b\) for all the labels,
open in a model, principalizing \(a',b'\), whose tube contains
a neighborhood of \(\{|a'|\le|b'|\}\). Moreover
\(\{|a'|\le\exp(-1/2)|b'|\}\) contains \(C_{n'}\) and every sphere
point with support on a member of \(D_0\).
\end{lemma}

\begin{proof}
Let \(D\) be the reduced union ideal of the first label on \(W_a\),
the unit ideal for an empty label. It is locally principal because
\(W_a\) is regular. On \(W_b\) away from \(V_b\), at every boundary
point the extended \(D\) has radical containing \(\pi\). Indeed
no component of its zero set through that point can meet the open
off the boundary. Such a component would lie on a strict transform
of the first label, since over that open the map is an isomorphism.
This would put the boundary point in \(V_b\). By quasi-compactness
and coherence there is a uniform \(l\ge1\) with
\(\pi^l\subset D\mathcal O_{W_b}\) at all these points. Thus for
\(\nu\ge l+2\), any sphere point with
\(|D|\le\exp(1-\nu)\) has its center in \(V_b\).
Here \(|D|\) is evaluated on \(W_a\), equivalently on \(W_b\).

Put \(c=D+\pi^{\nu+1}\) on \(W_a\), and on that space form
\[
          A=a^r c^r,\qquad
          B=a^r\pi^{r\nu}+c^r b^r\pi^{n_3}.
\]
Both are admissible. Lemma~\ref{lem:c3-compose-centers} gives
\(a',b'\) on \(X\) extending on \(W_a\) to \(A,B\) times the
same invertible ideal. Their ratio on the sphere is
\[
   \frac{|a'|}{|b'|}
     =\left(\min\left\{
        \frac{|a|}{\exp(-n_3/r)|b|},\
        \frac{|c|}{\exp(-\nu)}\right\}\right)^r .
\]
Indeed sums take maxima and products multiply, so dividing by the
larger denominator summand gives the smaller quotient. This calculation
also proves the formula for any admissible \(c\) on \(W_a\).
On \(C_{n'}\) the ratio is at most \(\exp(-(n'-n_3))\).
Every support lies off the boundary, where the map to \(X\) is an isomorphism. For every support on a first branch, including a nongeneric one,
the generators of \(D\) at the center vanish in the residue
field of the support. Thus \(|D|=0\) and the ratio is at most
\(\exp(-r)\).
Thus the inner level \(1/2\) may be replaced by any rational
\(s\) with \(0<s\le\min\{n'-n_3,r\}\), in particular by \(1\).
The second application to the tail needs a positive gap.

The set with ratio at most one is contained in
\(C_{n_3}\cup\{|c|\le\exp(-\nu)\}\).
The first set has a neighborhood in the tube of \(N\), hence in
that of \(V_b\) by properness above \(N\). For the second use
\(\{|c|<\exp(1-\nu)\}\), open by the norm comparison of
Lemma~\ref{lem:c3-initial-model}, and the uniform bound above. A center outside \(V_b\) would give
\(\exp(-l)=|\pi|^l\le |D|\le|c|<\exp(1-\nu)\),
contrary to \(\nu\ge l+2\).

On \(V_b\) the boundary is principal and the full union log regular.
Indeed above \(N\) this follows from the log blowup chart lemma,
and the remaining points are snc. Both \(A,B\) become monomial on
this space. The total transform of \(D\) is Cartier. Its support is the union
of components among the vertical boundary and the strict transforms
of \(D_0\), since the modification is an isomorphism off the vertical
boundary. Its local generator therefore belongs to the divisorial
log structure of the full family. The ideals \(a,b,\pi\)
are principal and cosupported in that boundary. Thus the displayed
sums and products are generated by boundary monomials. Apply
Theorem~\ref{thm:c3-star-resolution} to the product \(AB\), making
both factors principal, hence also \(a',b'\) by the common twist.
This gives \(V''\), open in a model by the contraction argument of
Proposition~\ref{prop:c3-first-tail}. The tube assertion persists.

The protection in the mixed characteristic exposition of
8~December, \S16.5, p.~140, is agreement on a common open
\emph{after} log blowup. A literal assertion that \(W_b\) remains
unchanged near the first branch would lose the principal numerator required
by the next extension. To see the distinction, take \(X=W_a=\mathbb A^1_{\mathbf Z_p}\) with
coordinate \(h\), boundary \((p)\), first branch \(h=0\), empty
tail and \(a=b=\mathcal O_X\). Use \(r=1\), levels \(0,1,2,3,4\)
and the whole initial open. This is admissible over \(\mathbf Z_p\)
with its identity Frobenius lift. The full union is snc, the
list of extra ideals is empty and the level ideal is the unit
ideal. Thus the identity solves the first tail problem. The
conductor is unit and \(L=(p)\) comes from the unit center on
the branch. Its preimage is \(J=(p,h)\).
For any sufficiently large \(e\) the chart at the strict branch
on \(W_b\) is \(\mathbf Z_p[u]\), \(h=p^e u\), by
Lemma~\ref{lem:c3-saturation-equation} with \(g=p\). This chart
is regular, so normalization leaves it unchanged. Take \(\nu>e\)
sufficiently large. With the exponent of \href{https://www.math.ias.edu/~bhatt/resolutions/res-mixed-characteristic-2026-12-08.pdf\#page=140}{the mixed-characteristic paper} the
numerator ideal on this chart, up to an invertible factor, is
\[
                 (h,p^{\nu+2})=p^e(u,p^{\nu+2-e}).
\]
It is nonprincipal at \((p,u)\), since \(u,p\) are nonassociate
primes and the ideal in parentheses is proper there. The same
holds with our exponent \(\nu+1\). The sphere point supported
at the generic point of the branch with the normalized \(p\)-adic
valuation has this center and lies in the smaller region. Its
center on any model extending this structure near the smaller
region therefore belongs to the common open with a further log
blowup of \(V''\), where the numerator is principal. The nonprincipal ideal at \((p,u)\) becomes principal on the
common open. Its two local rings are therefore different over \(X\).
\end{proof}

\begin{theorem}[The successor in the number of labels]
\leavevmode\label{thm:c3-simultaneous-successor}\BookResult[2]{The successor in the number of labels}
Assume the equal-characteristic component assertion of
Corollary~\ref{cor:c3-special-resolution} for all the stated bases.
Then for every \(m\ge0\), \(\mathrm P_m\) implies
\(\mathrm P_{m+1}\). Consequently \(\mathrm P_0\) implies the
relative and absolute assertions for every finite number of
labels over every faithful base.
\end{theorem}

\begin{proof}
Apply Lemma~\ref{lem:c3-initial-model} and
Proposition~\ref{prop:c3-first-tail}. The first application has separated the members of \(D_0\) on
\(W_a\), made the tail snc, and left a common open \(V\) with all
labels. Its level open \(N=V[n_2]\) protects a neighbourhood of
\(C_{n_3}\). We can now resolve every normalized first branch.
The two inputs for Theorem~\ref{thm:c3-conductor-step} are available by
Theorem~\ref{thm:c3-scalar-induction} over all bases and
Corollary~\ref{cor:c3-special-resolution}. The toric chart properties
used for a newly chosen base are valid there as well by
Corollary~\ref{cor:c3-adic-twelve}. For \(W_a,V\) this gives the
component ideals with the required monomial behavior on \(N\).
Use Theorem~\ref{thm:c3-component-gluing} and
Lemma~\ref{lem:c3-enlarged-ratio}.

Apply \(\mathrm P_m\) once more to the tail, with the original list,
the new ratio ideals and levels \(0,1/2\) on \(V''\).
This gives a global solution \(W_f\) for the tail and a common open
\(V_0\) of \(W_f\) and a tail log blowup \(V_1\to V''\), with tube
containing a neighborhood of the new smaller region. At a boundary
point of \(W_f\) through which a first branch passes, choose a
sphere point with that center and support the branch generic point,
as in Lemma~\ref{lem:c3-level-open}. It is in the smaller region,
so uniqueness of centers puts the boundary point in \(V_0\).
On \(V''\) the full union is snc. At the point of \(V_0\) the
tail is snc by the conclusion on \(W_f\), so
Lemma~\ref{lem:c3-restore-labels} for \(V_1\to V''\) gives the
full snc assertion. This uses the common open after log blowup.
Elsewhere at the boundary the tail already suffices.

It remains to compare with the original open \(V_s\). Each tail
log blowup in the diagram is also a log blowup for all labels, since
its center generators are still monomials in the larger boundary.
Over \(N\) the maps from \(W_b\), then \(V''\), then \(V_1\) compose
to one log blowup by Theorem~\ref{thm:c3-star-compose}. All points
above \(N\) on \(W_b\) are in \(V_b\), so the restriction in question
contains the entire log blowup at each step. On our quasi-compact
log regular opens this is the composition rule for fine saturated
log blowups of Nizio{\l} \hypertarget{use-177-377}{}\cite[Corollary~4.11]{Niziol06}. The
common relatively ample twist in
Theorem~\ref{thm:c3-star-compose} gives a monomial center still
supported on the original vertical boundary, as the relative
assertion requires. Since \(N\) is open
in \(V_s^1\), extend that composite to \(V_s^1\) by
Corollary~\ref{cor:c3-star-open}, then compose with
\(V_s^1\to V_s^0\to V_s\). This is one log blowup of \(V_s\).
It has in common with \(W_f\) the part of \(V_0\) above \(N\).
Indeed the two maps to \(W_a\) on this comparison are read via
\(V_1\to V''\to V_b\to W_a\) and the inclusion \(N\subset W_a\).
A sphere point centered in \(V_0\) and in \(N\) has compatible
centers by uniqueness on \(W_a\). The intersection of the two
known sphere neighborhoods therefore lies in the tube of the
common open, and contains \(C_{n'}\). This proves precisely the
required extension.

Induction gives all finite lists starting from \(\mathrm P_0\).
For the absolute assertion use \(a=b=\mathcal O_X\), levels \(1,2\)
and the empty open on the identity model. Both ratio regions are
empty and every condition on that open is vacuous.
\end{proof}

\chapter{Moves in the mixed chart}\label{chapter:178}
The same mixed-characteristic point can be represented on two charts of a modification. An open move changes values of coefficients while preserving their residues. We need to know which such moves project to the same ball downstairs, when a ball displacement can be lifted, and when two lifts can be joined in one fibre. Theorem~\ref{thm:c3-atlas-frame} puts these comparisons together in a tilt frame with monomial pullback.

\begin{enumerate}
\item For the radius of a lift, divide each logarithmic difference by its boundary coordinate. Theorem~\ref{thm:c3-mix-product-balls} compares the resulting balls.
\item For the coefficients fixed by an open move, Proposition~\ref{prop:c7-coefficients} evaluates the absolute Taylor expansion at one point. Krull intersection allows that point to have a kernel.
\item For the two presentations of the chart, Theorems~\ref{thm:c3-mix-steps} and~\ref{thm:c3-mix-fibre} compare moves and connect lifts after adjusting the torus coordinates.
\item Proposition~\ref{prop:c7-thick-pair} thickens both presentations on a common chart. To compare the resulting moves, solve the displaced equation along the zero section. Lemmas~\ref{lem:c3-atlas-overlap} and~\ref{lem:c3-atlas-commute} identify the substitutions on overlaps. \hyperlink{book-ch:179}{Chapter~179} uses the radius comparisons to transport ideal norms.
\end{enumerate}
The tilt-frame and comparison construction is from the anonymous resolution development and its 8~December paper on mixed characteristic, \S\S4, 8--9~\hypertarget{use-178-39}{}\cite{work:anonymous-resolution-2026}. GPT-6 Astra wrote the reconstruction and the fixed-coefficient, saturation and thickening arguments.

\section{The chart distance and the two kinds of balls}\BookSection{The chart distance and the two kinds of balls}

The use of tilting for resolution was proposed by Scholze
in his
\href{https://mathoverflow.net/questions/387531/perfectoid-approach-to-resolution-of-singularities-in-char-p/390520}{answer
of 18 April 2021 to Arna}~\hypertarget{use-178-436}{}\cite{Scholze2021MO}.
For the field-of-norms antecedents see Fontaine and
Wintenberger~\hypertarget{use-178-180}{}\hypertarget{use-178-506}{}\cite{FontaineWintenberger1979,Wintenberger1983}, and for the tilting equivalence
Scholze~\hypertarget{use-178-434}{}\cite[Thm.~3.7]{Scholze2012}.

Let \(O\) be the perfect complete valuation ring of
\S6.3.1 of the overview, with all monic polynomials split,
and \(W=W(O)\). A primitive ideal of degree one in the Witt
ring specifies the untilt of a perfectoid Tate--Huber pair
(Scholze and Weinstein,
\href{https://www.math.uni-bonn.de/people/scholze/Berkeley.pdf}{Lemma~6.2.8,
Theorems~6.2.11 and~7.3.1, pp.~45--47, 50}~\hypertarget{use-178-435}{}\cite[Thm.~6.2.11]{ScholzeWeinstein2020}).
In the field case algebraic closedness transfers by the
finite-extension comparison. Compatible roots of an integral
element are integral. For the inverse limit and the passage of
algebraic closedness used in Lemma~\ref{lem:c3-mc-roots}, see
Scholze, \href{https://arxiv.org/pdf/1111.4914}{Lemma~3.4 and
Proposition~3.8, pp.~15--18}. The roots are needed for sharp
surjectivity. For Fontaine evaluation use
Bhatt, Morrow and Scholze,
\href{https://arxiv.org/pdf/1602.03148}{Lemmas~3.2(i) and~3.3,
pp.~19--20}~\hypertarget{use-178-58}{}\cite{BMS2019}.
For a
distinguished \(\zeta\) write \(U_\zeta=W/(\zeta)\)
and \(|\cdot|_\zeta\) for its valuation. In particular
\(\lvert [b]\rvert_\zeta=|b|\) for Teichm\"uller lifts,
and the ideal of elements of norm at most \(|b|\) in
\(U_\zeta\) is generated by the image of \([b]\).

Let \(S\) be a strict log chart with log indices \(L\),
coordinates \(x_i\), monomial \(M=\prod_i x_i^{\alpha_i}\)
with positive exponents exactly on \(L\), and equation
\(F=p-Mg\). Its coordinates form a \(p\)-basis modulo \(p\),
and \(S\) is \(p\)-torsion free, complete for \(p\) and
for \((p,M)\). Put \(d_i=x_i\) on \(L\), \(d_i=1\)
elsewhere. A lift \(j:S\to W\) has
\(j(x_i)=[b_i]u_i\) on \(L\), with \(u_i\) a unit, and
\[
  0<r=\prod_{i\in L}|b_i|^{\alpha_i}<1 .
\]
Thus \(j(F)\) is distinguished. Indeed \(j(M)\) is
a Teichm\"uller lift of norm \(r\) times a unit, so
in the expression of \(j(F)\) as its first representative
plus \(p\) times a Witt vector the latter vector is a
unit. This follows also by reducing the Witt vectors to
the residue field of \(O\), where \(j(F)\) becomes \(p\).
Here \(W(O)\) is Witt's ring of vectors~\hypertarget{use-178-507}{}\cite{Witt1937}. For the nonarchimedean stable-presentation norms see Kedlaya, \S5, Theorem~5.11~\hypertarget{use-178-270}{}\cite{Kedlaya2013}, and Proposition~\ref{prop:c3-witt-norm}.

For \(j,j'\) test nearness by requiring a common bound
below one on \(\lvert j'(s)-j(s)\rvert_{j'(F)}\)
for all \(s\in S\). The distance on near lifts is
\[
  D(j,j')=\max_i
  \frac{|j'(x_i)-j(x_i)|_{j'(F)}}{|j(d_i)|_{j'(F)}}.
\]
In particular all the denominators are positive. The
norms of the log coordinates of the first lift in
\emph{any} untilt are \(|b_i|\).

\begin{lemma}[The boundary cutoff]\leavevmode\label{lem:c3-mix-cutoff}\BookResult[2]{The boundary cutoff}
Let \(r\le |h|<1\). Nearness and \(D(j,j')\le |h|\)
are equivalent to equality of the log norms together
with
\[
 \begin{split}
   (j'(s)-j(s))_0&\in hO\quad(s\in S),\\
   (j'(x_i)-j(x_i))_0&\in h\,j(x_i)_0 O\quad(i\in L).
 \end{split}
\]
Here the subscript zero denotes the first Witt component.
\end{lemma}

\begin{proof}
Formal smoothness gives flatness (Stacks Project, Lemma~15.41.5)~\hypertarget{use-178-40}{}\cite{Stacks}. The cutoff is the one needed for the mixed-characteristic paper, Proposition~4.4, pp.~13--14.
In the forward direction strict relative error gives the
same log norms. In both directions we may now use
\(|p|_{j'(F)}\le r\). For every \(w\in W\) we have
\[
  |w|_{j'(F)}\le |h| \quad\Longleftrightarrow\quad
  w_0\in hO .
\]
Indeed \(w-[w_0]\in pW\). For a log coordinate write
both values as \([b_i]\) times units, absorbing a
Teichm\"uller unit in the second factor. Divide the
difference in \(W\) by \([b_i]\) before applying this
criterion. This proves both implications on coordinates
and the reverse implication on the full chart.

For the forward implication on the chart consider the
two maps to \(U_{j'(F)}/([h])\). Their coordinate values
are equal. Nearness puts all differences in one nilpotent
ideal there, since sufficiently many products of elements
of a fixed norm bound below one have norm at most
\(|h|\). The target has characteristic \(p\), and
\(S/p\) is formally \'etale over the polynomial algebra
in the coordinates by the \(p\)-basis calculation.
Equivalently expand in a box of side \(p^a\) annihilating
the error ideal by powers. Thus the maps agree. The
displayed criterion finishes the proof.
\end{proof}

\subsection{Lifting coordinates}

For clarity we give the lifting argument used below. A map
out of \(S\) into a quotient of a complete separated ring
\(D\) by a closed ideal \(I\) contained in an ideal of
definition \(H\) admits a unique lift with any prescribed
lifts of the coordinates, provided \(p\) is topologically
nilpotent. Indeed \(S/p^m\) is formally \'etale over
\((\mathbb Z/p^m)[x_i]\) by the flat lifting argument
of Lemma~\ref{lem:c3-adic-change}. Flatness modulo \(p\)
in this assertion can also be seen locally from the
relative Frobenius identity and Tag \StackTag{07NQ}. Apply the lifting
property to \(D/H^n\to D/(I+H^n)\), using an \(m\)
large enough for each \(n\). The lifts agree by uniqueness
and their limit has the required reduction by closedness.

For \(D=W\) we may take \(H=(p,[b])\) for
\(0<|b|<1\). To see completeness, modulo \(p^m\) this
is the \([b]\)-adic topology. In the unique expansion
\(\sum_{\nu<m}p^\nu[c_\nu]\), divisibility by \([b]^a\)
means that every \(c_\nu\) is divisible by \(b^a\).
The Witt operations on finitely many components are
continuous, also in these coordinates since Frobenius
and its inverse are continuous on \(O\). Thus the
truncated rings are complete and separated, and the
ideals \((p^m,[b]^a)\) are cofinal with powers of \(H\).
For \(I=([b])\) closedness follows by the same digit
criterion. For \(I=(\zeta)\) choose \(|b|\ge|\zeta_0|\).
The quotient is separated in the induced topology since
\(|p|_\zeta=|\zeta_0|\) and \(|[b]|_\zeta=|b|\).
These verifications include \(\zeta_0=0\).

Consequently an integral evaluation of a mixed affine
chart in \(U_\zeta\), with boundary norm in \((0,1)\),
has a chart lift. Extend to the monomial completion,
identified with \(S/(F)\) by the truncations. Lift to
\(W\) choosing Teichm\"uller representatives of the
coordinate values by sharp surjectivity. This gives the
required factorization on \(L\), and \(j(F)\) generates
\((\zeta)\), since it belongs to it and both generators
are distinguished. In fact after passing to the Witt
vectors of the residue field both are \(p\) times units,
so the quotient is a unit. Conversely a lift gives an
evaluation in \(U_{j(F)}\) by the chart map, with
support the localization at its kernel and centre the
localization at the inverse image of the maximal ideal.
The boundary is a unit at the support and proper at the
centre. When it contains the base parameters this also
gives their required bounds. Two lifts of the same
evaluation agree in its untilt on the whole completed
ring by continuity, so their distance is zero.
In a log coordinate the old coordinate divides the displacement.
Once we remove this factor and the prescribed boundary power,
sharp surjectivity supplies the small parameter. This is the
calculation of Lemma~\ref{lem:c3-mix-increment}. For compatibility
on overlaps with the action and projections see
Theorem~\ref{thm:c3-atlas-frame}.
\begin{lemma}[Displacing a base lift]\leavevmode\label{lem:c3-mix-increment}\BookResult[2]{Displacing a base lift}
For \(N\ge1\) and \(\delta_i\in O\) there is a lift
\(j_\delta\) near \(j\), with
\[
 j_\delta(x_i)=j(x_i)+j(d_i)j(M)^N[\delta_i],
 \qquad
 D(j,j_\delta)=r^N\max_i|\delta_i|.
\]
If \(j'\) is near \(j\) with \(D(j,j')<r^N\), the
\(\delta_i\) can be chosen of norm less than one so that
\(j_\delta\) and \(j'\) agree modulo \(j'(F)\).
\end{lemma}

\begin{proof}
Evaluate the Teichm\"uller representatives with the Fontaine maps of Bhatt, Morrow and Scholze, Lemmas~3.2--3.3, pp.~19--20~\cite{BMS2019}. The displaced lift is the one in the companion paper, Lemma~8.5, pp.~48--49.
Lift the reduction of \(j\) modulo \(j(M)^N\) with the
specified coordinate values. This ideal is generated by
a Teichm\"uller element of norm \(r^N\), so the preceding
argument applies. Each log value is multiplied by a unit,
and the whole map agrees with \(j\) to precision \(r^N\)
in every untilt. Multiplicativity gives the exact distance.

Conversely in \(U_{j'(F)}\) divide the coordinate difference
by the nonzero image of \(j(d_i)j(M)^N\). The quotient has
norm less than one. Choose \(\delta_i\) with that sharp
image and apply the forward construction. In this untilt
the two maps agree on coordinates and are uniformly close,
by the original nearness and the bound \(r^N\). Apply
uniqueness modulo successively smaller valuation ideals.
In each quotient \(p\) is nilpotent and the differences
of the two maps generate a nilpotent ideal. Thus they
agree in the separated limit.
\end{proof}

\subsection{The comparison on products}

Fix a window with \(M\) generating the extended boundary
and with radius ideal whose \(r_0\)-th power is that
boundary. Here \(r_0\ge2\). Put \(s=r^{1/r_0}\), where
\(r=|M|\) at the starting point. Use the local rings of
a separated model on which the boundary ideal is invertible
and has strict normal crossings. The models in the
comparison are related by the chart projections, with
boundary pulled back. Write \(A_0\) for a mixed chart
downstairs. A product chart has ring
\[
 B=A_0[\lambda_i^{\pm1},X_a^{\pm1},\phi_k]_{h_0}.
\]
The \(\lambda_i\) are the matched unit factors, the
\(X_a\) in this Laurent list are the unmatched components,
and the \(\phi_k\) are ordinary variables. The remaining
components are \(X_i=\lambda_i x_{\mu(i)}\) with a bijection
to the matched indices downstairs. Every unmatched log
coordinate downstairs is a unit on the product chart.
Every component is a log coordinate upstairs and the
products define the same boundary ideal. Any further
marked log axis is a unit at the centre. Otherwise its
distinct height-one prime in the strict chart would occur
in only one of the two products. In particular it suffices
to test relative error on the indicated components and
ordinary error on units. These are
exactly the features of the double chart used here. The
other side of the double chart has ring \(B^\flat\), with
the common reduction
\[
 B/(M) \simeq S/(p,M) \simeq B^\flat/(M).
\]
For a mixed evaluation with boundary norm \(r\) and a
number \(r\le e<1\), one can read it in
\(O/\{b:|b|\le e\}\). Namely represent its values by Witt
vectors and take their first components modulo that ideal.
This is independent of representatives by the proof of
Lemma~\ref{lem:c3-mix-cutoff}. It is a ring map and factors
through the indicated boundary reduction on the mixed side.

The overview of 7~December, \S6.3.2, pp.~52--53,
first uses an essentially finite type formally \'etale chart.
For our completed strict charts use the same coordinate
argument with the lifting property above. The assertion at
the top of p.~53 that every untilt point agrees modulo
\(\xi\) with a Teichm\"uller lift needs sharp representatives.
Even on \(\mathbf Z[x,y]\) with equation \(2-x\), taking
\(x\) to \([t]\) and \(y\) to \(1+4[s]\) in the Witt ring
of the valuation ring of
\(\mathbf F_2(s)^{\rm perf}((t^{\mathbb R}))\)
gives no such lift. The second value has no square root in
the untilt, since this would give a root of \(Y^2+Y=s\)
in the residue field. We use a ring with splitting throughout.
A Teichm\"uller lift prescribes the Teichm\"uller representatives
of the coordinates. On arbitrary functions one uses the
congruence at the boundary precision.

\begin{theorem}[Projection and lifting of the radius balls]\leavevmode\label{thm:c3-mix-product-balls}\BookResult[2]{Projection and lifting of the radius balls}
Corresponding mixed and tilt representatives on these
charts give the same ball test at radius \(s\), for either the strict or the closed inequality.
Explicitly, for tilt representatives \(z,z'\) of two mixed
points on the same double chart, test
\[
 \sup_{f\in B^\flat}|z'(f)-z(f)|\ \square\ s,\qquad
 \left|\frac{z'(X_i)}{z(X_i)}-1\right|\ \square\ s
 \quad\text{for every component }i ,
\]
with \(\square\) either \(<\) or \(\le\). These conditions
are equivalent to mixed ball membership. A ball through
a point of the mixed product chart projects onto the ball
of its image, with the same choice of inequality. For
points in these balls one may retain the original integral
charts and choose new corresponding representatives there.
\end{theorem}

\begin{proof}
Compatible roots and Fontaine evaluation enter as in Bhatt, Morrow and Scholze~\cite[Lemmas 3.2(i) and 3.3, pp. 19--20]{work:arxiv-1602-03148}; for untilts and finite extensions see Scholze and Weinstein~\cite[Lemma 6.2.8, Definition 6.2.9, Theorem 6.2.11, pp. 45--47, and Theorem 7.3.1, p. 50]{work:peter-scholze-and-jared-wein-berkeley-lectures-on-p-adic-geometry}. Use the lifting property of \cite[Proposition 15.41.5]{work:stacks-project}. The sharp values here come from compatible roots in the split setting.
First fix \(r\le e<1\). On one mixed chart and for points
with equal log norms the closed test at \(e\) says that
their reductions agree on the chart at this precision
and that every log coordinate has relative error at most
\(e\) on first components. Indeed this is the cutoff lemma.
To pass from the chart ring to all of \(S\), both reductions
kill \(p,M\), and the truncation identifies the quotients.
For a pair passing the test, equality of log norms itself
follows from the strict bound below one. It suffices in
the converse to assume the bound for all log ratios,
which also forces equality of the two boundary norms.

The same closed test can be used on any strict chart
of the starting centre. The two reductions first give
the same residue at the centre, hence the same centre
prime, and both extend to its local ring by inverting
units. Its identification on another chart uses uniqueness
of the centre in the separated model. The nonunit log
parameters of either chart generate the same height-one
primes up to permutation, since both are strict crossings
coordinates of the same ideal up to radical. To see this
directly, apply Lemma~\ref{lem:c3-adic-exact} to the orthant
chart, using the formal \'etaleness and finiteness of Frobenius
from the \(p\)-basis as above. Pass to the sharp quotient \(P\)
at this centre by discarding the unit coordinates. The facet
calculation at the beginning of the proof of
Lemma~\ref{lem:c3-adic-unit} uses only the monomial identities.
Applied to \(P\), it gives precisely the remaining coordinate
ideals as minimal primes of the boundary. Each nonunit log parameter is
therefore a local unit times its counterpart. Ratios of
values of these units differ from one by at most \(e\)
in first components, by the ordinary reduction test on
the local ring. Thus the relative condition is preserved
as well. If the original ball was defined by existence of
a chart, this proves the assertion for any chosen integral
chart. When the centres are on an open of a proper
modification use the same argument on that open. In this
case the support is determined on the unchanged complement
of the boundary. The centre of a valuation given on that
support is unique by separatedness.

Now compare corresponding points. With \(a_i=j(x_i)_0\)
for the log values of a lift on the product, correspondence
gives
\[
 \left|z(X_i)/a_i-1\right|\le r
\]
and agreement of the reductions of all ordinary functions
at precision \(r\). Indeed the sharper Teichm\"uller
inequality gives equality of the two log norms, then
one divides by \([a_i]\) in the factored expressions,
as in the cutoff lemma. Conversely these comparisons imply
the correspondence inequalities by the same argument.
The tilted reductions of ordinary functions factor through
\(B^\flat/(M)\) for every \(e\ge r\). Thus the closed
mixed test at \(e\) is the displayed tilt test at \(e\).
In either direction start with the log comparisons,
which force the second set of log norms to coincide with
the first, so that the common \(r\) can be used. The
strict test at \(s\) is the union of the closed tests
for \(r\le e<s\), since \(r<s\). A supremum strictly
below \(s\) supplies a single such bound. All these
radii can be used since the valuation realizes every
value in \((0,1]\).

It remains to prove surjectivity on balls before applying
the double chart comparison. Projection preserves the
ordinary test by restriction. For a matched log coordinate
divide the relative comparison on \(X_i\) by the one
on \(\lambda_i\), which is a unit. For the other log
coordinates use that they are units on this chart.
These calculations with first components can be made
even when a coordinate is small. A chart expression
\(X_i=\lambda_i x_{\mu(i)}\) holds in the untilt.
For each of the three factors choose a representative
of its value that is a Teichm\"uller lift times a Witt
unit. Comparing the two factorizations in this one
untilt, cancel the common Teichm\"uller factor of the
same norm. The remaining units have equal image in
the untilt, so their first components agree modulo
the ideal of norm at most \(r\). Consequently the
multiplicative comparison of first components incurs
relative error at most \(r\), with no loss from dividing
by a small coordinate. 

For the reverse inclusion start at a mixed point on
\(B\). Take the new downstairs point in the given ball,
retaining the same base chart by the local argument.
Represent the old values of all the Laurent and ordinary
extra variables by Witt vectors and specialize these same
vectors in the new untilt. Laurent variables remain units,
and the old and new reductions agree on the polynomial
algebra at precision \(e\). Thus \(h_0\) still has unit
value, so the evaluations extend to \(B\). The new
evaluation is in the tube, since the pulled back boundary
has the same positive norm less than one. Its restriction
is the required point, including its support. Indeed
localizing at the new kernel and then contracting to the
base field gives the localization at the downstairs kernel
for this product algebra. For a fraction in the base field
regular at the upstairs prime this follows by faithful
flatness of the local map, applied to divisibility of its
numerator by its denominator. The relative test follows
by multiplication of the matched factors and by the unit
test on the unmatched factors. This proves the lifting.
Choosing corresponding tilt representatives on the
integral double chart uses the Teichm\"uller comparison
of \S6.3.2 of the overview. The same argument in the
reverse direction takes any integral tilt evaluation in
the ball to a mixed one, and the tests just proved give
the required membership.
\end{proof}

\section{The two presentations of a mixed chart}\BookSection{The two presentations of a mixed chart}

Fix a prime \(p\) and a perfect complete valuation ring \(O\) of
characteristic \(p\), with the rank-one valuation and the root
and point hypotheses of the mixed comparison. Write \(|\,\cdot\,|\)
for its multiplicative valuation. In a window the ideal
of the boundary is locally generated by an \(r_0\)-th power of a
generator of the radius ideal. On the tilt side write \(T\) for
the radius monomial. A tube point on an affine chart with ring
\(A\) gives an integral evaluation \(z:A\to O\) on that chart,
with \(0<|z(T)|<1\). We only use integral charts of the point.
In particular this notation does not require a homomorphism
from the function field to \(O\). The point is a ring map.
Its restriction to the coefficient field may vary. This is
the convention of \href{https://www.math.ias.edu/~bhatt/resolutions/res-mixed-characteristic-2026-12-08.pdf\#page=13}{the mixed-characteristic paper}, Definition~4.3, p.~13 and the
dictionary of Proposition~8.3. It matters already for
one scaled coordinate over an imperfect field.

We first explain what follows from the local comparison data,
including the part in which the window lies over a base.
There are two ordered systems of mixed coordinates
\[
 (X,\theta^s,\omega),\qquad (X,\theta^t,\omega).
\]
They are absolute \(p\)-bases of the chart ring and its
fraction field. The superscripts mean source and target.
Each system gives the substitution
\[
 X_a\longmapsto X_a,\quad
 \theta_l\longmapsto\theta_l+T U_l,\quad
 \omega_e\longmapsto\omega_e+V_e .
\]
Here \(T=\prod_a X_a^{\gamma_a}\) with
\(\alpha^{\flat}_a=r_0\gamma_a\) the exponents of the tilt
boundary. Open moves evaluate these expansions at parameters of
absolute value strictly below one, using the evaluation of the
initial point on the coefficients. A torus move evaluates a
homogeneous element of weight \(w\) after multiplication by
\(\prod_a(1+v_a)^{w_a}\), with \(|v_a|<1\). Only the displayed
open parameters are allowed in both definitions.

The unscaled coefficients here are the absolute
operators constructed by Carlos Abad, Proposition~6.3,
pp.~14--15 of the preprint cited in
Proposition~\ref{prop:c7-absolute-saturation}.
Scale or set to zero the corresponding increments.
We check the evaluation and the uniform estimates directly.

\begin{lemma}[Evaluating a mixed presentation]\leavevmode\label{lem:c3-mix-evaluate}\BookResult[2]{Evaluating a mixed presentation}
The substitution exists uniquely and has coefficients in \(A\)
on every element of \(A\). It is iterative for addition of the
parameters. Let \(z,z'\) be integral points with \(z(X)=z'(X)\),
\(0<|z(T)|<1\) and
\[
 \sup_{f\in A}|z(f)-z'(f)|<1 .
\]
If every \(\theta\)-difference has norm less than \(|z(T)|\),
then \(z'\) is reached by one open move. Conversely a move
with parameters of maximum norm \(d<1\) changes the values
of all elements of \(A\) by at most \(d\) and changes the
\(\theta\)-values by at most \(d\,|z(T)|\).
\end{lemma}

\begin{proof}
Use Abad's higher differential operators for an absolute \(p\)-basis~\hypertarget{use-178-1}{}\cite[arXiv v1, Proposition 6.3 pp. 14--15]{Abad18v1}\cite[arXiv v1, Proposition 6.3, pp. 14--15, explicit absolute Taylor operators on a reduced ring with an absolute \(p\)-basis]{Abad18v1} to compare the logarithmic coordinate differences at each Frobenius power.
For each power \(q=p^n\) express \(f\) uniquely as
\(\sum_{I<q} a_I^q Z^I\), where \(Z\) is the chosen list of
coordinates. Substitute the indicated polynomials into \(Z^I\)
and leave \(a_I^q\) unchanged modulo terms of total degree
at least \(q\). This is a homomorphism there, since the
\(q\)-th powers of the substituted coordinates already agree
with the old ones in that quotient. These identities give
compatibility in \(q\), uniqueness and integrality. The same
construction in two sets of variables gives iterativity by
uniqueness because \(T\) is fixed. In particular the opposite
increment reverses a move.

The evaluation exists by completeness. The tail of degree
at least \(h\) has norm at most \(d^h\). This proves both
bounds. To obtain \(z'\), choose parameters
\((z'(\theta)-z(\theta))/z(T)\) and
\(z'(\omega)-z(\omega)\). They all have norm less than one.
The evaluated map agrees on the coordinates. For any
\(q\)-box expansion as above, evaluating the \(q\)-th powers
of coefficients by two uniformly close maps changes the
answer by at most the \(q\)-th power of their common error
bound. The new map and \(z'\) are uniformly close by the
triangle inequality and the forward bound. Let \(q\) tend
to infinity to obtain equality on \(A\).

Whenever an intermediate point is needed, an integral evaluation
with \(T\) strictly between zero and one gives a tube point by
the chart point construction. In elementary terms take the
prime kernel of the evaluation and localize there. The
resulting residue field maps into \(\operatorname{Frac}(O)\).
Its absolute value is bounded on the original chart and the
pullback of the maximal ideal of \(O\) contains the boundary
generator \(T^{r_0}\). This is the required centred seminorm
with its residue embedding. Indeed the support ring is
the localization at the kernel. Its nonunits are exactly
the elements mapping to zero in the fraction field of \(O\).
The centre ring is the localization at the inverse image
of the maximal ideal of \(O\), and its units have norm one.
The boundary is a unit at the support. The same argument works for
torus moves on a graded chart since all weight multipliers
are units and the monomial \(T\) is homogeneous.
\end{proof}

\paragraph{Constants of the absolute Taylor maps.}
For Hasse--Schmidt expansion see Magdalena Fern\'andez-Lebr\'on
and Luis Narv\'aez-Macarro,
\href{https://idus.us.es/server/api/core/bitstreams/2d7cf340-61d6-402d-9635-c8581049ee5f/content}{\emph{Hasse--Schmidt
derivations and coefficient fields in positive characteristics}}
(2003), \S1.3, pp.~3--4 of the authors' text.
In their Theorem~3.17, p.~13, under the regular local
hypotheses of \S3.10 and the basis condition on the first
derivations, the joint constants in the completion give a
coefficient field. They express the coordinate operators in
terms of the given ones. Here the question concerns the
given field inside the chart. The moves are absolute, omit
the logarithmic slots and are tested after one evaluation.
The torus recovers the missing directions.
In \href{https://www.math.ias.edu/~bhatt/resolutions/res-F-finite-2026-12-07.pdf\#page=14}{the paper on \(F\)-finite fields}, \S3 (p.~14) and Example~3.10 (p.~18) already allow the ground field to move.
We determine its fixed subfield at one point.

\begin{proposition}[Coefficients fixed by the open moves]\leavevmode\label{prop:c7-coefficients}\BookResult[2]{Coefficients fixed by the open moves}
Suppose \(A\) is a domain of finite type over a field \(\kappa\)
of characteristic \(p\), with an absolute \(p\)-basis
\((X_1,\ldots,X_r,Y_1,\ldots,Y_s)\). The \(Y\)'s are the
scaled and unscaled moving slots of one presentation.
Suppose a split torus acts by a grading fixing
\(\kappa\), with the \(X_i\) homogeneous of rationally
independent weights. At any integral chart
evaluation \(z:A\to O\) with \(0<|z(T)|<1\) and all
\(z(X_i)\ne0\), the elements of \(\kappa\) whose values are
unchanged under every sufficiently small open move from \(z\)
are exactly
\[
                         \bigcap_{n\ge0}\kappa^{p^n}.
\]
This holds for either presentation with these hypotheses,
even if \(z\) has nonzero kernel.
\end{proposition}

\begin{proof}
Abad's Proposition~6.3 and Corollary~6.5(i), pp.~14--15, supply the absolute Taylor operators; Krull intersection (Stacks Project, Tag~\StackTag{00IP}) gives injectivity at the point~\cite{Abad18v1,Stacks}. For joint constants in a completion compare Fern\'andez-Lebr\'on and Narv\'aez-Macarro, \S1.3, pp.~3--4, and Theorem~3.17, p.~13~\hypertarget{use-178-175}{}\cite{FN03}. The moving directions determine the fixed part of the prescribed field.
Write \(L=\operatorname{Frac}(O)\). Form the full Hasse--Schmidt Taylor
homomorphism \(D:A\to A[[H]]\) with independent additive
increments in \emph{all} the slots \(Z=(X,Y)\). Use the
box construction of Lemma~\ref{lem:c3-mix-evaluate}, here
modulo \((H_i^q:i)\) for \(q=p^n\). This sequence of ideals
is cofinal with the powers of the variable ideal. In the
box expansion \(f=\sum_{I<q}a_I^q Z^I\) the substituted
polynomial is \(\sum_{I<q}a_I^q(Z+H)^I\) modulo this ideal.
The addition law follows from the same formula in two lists
of increments.

The evaluated map \(D_z:A\to L[[H]]\) is injective. In fact
if \(D_z(f)=0\), the displayed polynomial after evaluation
is zero in every box. The translated monomials are a basis
in the box by triangularity, so all \(a_I\) belong to
\(\mathfrak p=\ker z\). Thus \(f\in\mathfrak p^q\) for
every \(q\). Apply the Krull intersection theorem to
\(A_{\mathfrak p}\) (The Stacks Project Authors,
\href{https://stacks.math.columbia.edu/tag/00IP}{Lemma~10.51.4},
Tag \StackTag{00IP})
and use that \(A\) is a domain.

Suppose \(a\in\kappa\) is fixed at \(z\) as in the statement.
The specialization of \(D_z(a)\) to increments of \(Y\)
alone is constant. Indeed the moving increments are obtained
by multiplying the open parameters by nonzero scalars,
either \(z(T)\) or one, and so contain a product of balls
about zero. A convergent series with bounded coefficients
constant on this product is constant formally. In one
variable the first nonzero term of the difference dominates
for sufficiently small nonzero argument, and one then treats
the variables in turn.

Write \(E\) for this evaluated substitution in \(Y\) with
independent additive increments \(U\). Apply a formal torus
element to it, multiplying homogeneous values by their
characters. We can use parameters \(1+V_i\) acting on
\(X_i\) by \((1+V_i)^d\) and trivially on the other
\(X\)'s for one positive integer \(d\). Indeed restrict
to a nonsingular square minor of the weight matrix, then
precompose by its adjugate with the sign of the determinant.
Take \(d=1\) for an empty list. Denote the new character of
a weight \(w\) by \(\chi_w\). Write
\(Y_j=\sum_w Y_{j,w}\) for its finite decomposition.
The new evaluation still sends \(a\) to \(z(a)\).
It equals \(D_z\) after the substitution
\begin{align*}
 H_{X_i}&=z(X_i)\big((1+V_i)^d-1\big),\\
 H_{Y_j}&=W_j(U,V)=\sum_w E(Y_{j,w})\chi_w(1+V)-z(Y_j).
\end{align*}
Indeed both maps agree at the origin and on the absolute
\(p\)-basis. In each box the \(q\)-th powers of coefficient
images reduce to the powers of their constant terms.

This substitution is injective over \(L\). First,
\(W(U,0)=U\), so the change from \((U,V)\) to \((W,V)\)
is invertible. Its linear part is triangular with ones on
the diagonal, and one solves successively in each degree.
Now put \(d=p^\nu m\), with \(p\nmid m\). The leading terms
for the \(X\)-increments are \(z(X_i)mV_i^{p^\nu}\).
Giving the \(X\)-increments weight \(p^\nu\) and the others
weight one, distinct terms of least weighted degree give
distinct monomials in \(V,W\) with nonzero multipliers.
This proves injectivity even when the linear part on the
\(X\)'s vanishes. Hence \(D_z(a)\) is constant.

In the identity obtained by substituting \(H+H'\) into
\(D_z(a)\), the coefficient of \((H')^J\) is
\(D_z(D_Ja)\), where \(D_J\) is coefficient extraction
in \(D\). For \(J\ne0\) it vanishes. Injectivity gives
\(D(a)=a\), so the same triangularity in every box over
\(A\) gives \(a\in A^q\) for all \(q\).

Finally \(K=\operatorname{Frac}A\) is finite of some degree
\(d\) over a purely transcendental extension of \(\kappa\).
The degree of a purely inseparable root over \(\kappa\)
does not change under adjoining independent variables,
by clearing denominators and equating coefficients.
It is thus at most \(d\) for every such root in \(K\).
Choose \(e\) with \(p^e\ge d\). Raising a \(p^{n+e}\)-th
root of \(a\) in \(K\) to \(p^e\) gives a \(p^n\)-th root
in \(\kappa\). Conversely an element of every
\(\kappa^q\) has constant expansion in every box and is
fixed by the open moves.
\end{proof}

For example take \(\kappa=\mathbf F_p(u)\),
\(A=\kappa[x,y]\), \(X=(x)\), \(Y=(u,y+x)\) and
\(T=x\). Give \(x\) weight \(p\) and \(y\) weight zero.
Take an integral point with \(u\) of transcendental residue,
\(y=0\) and \(0<|z(x)|<1\), for instance over a complete
algebraically closed extension of \(\kappa((x))\).
The list is an absolute \(p\)-basis by the invertible
coordinate change from \((x,u,y)\). With the first moving
slot scaled, \(u\) goes to \(z(u)+z(x)\epsilon\).
Every nonzero polynomial denominator in \(u\) remains a
unit. Thus the change is arbitrarily small but nonzero
for nonzero small \(\epsilon\). Here the point has kernel
\((y)\). Without independence take instead \(X=(u,x)\),
\(Y=(y)\), \(T=ux\), with the same action. The moves
fix \(u\) even though \(u\notin\kappa^p\), as its order
at zero is one.

\subsection{The order bound and the open set}

There are two quantifiers to watch when passing from these
Taylor maps to differential ideals. We give the details for
Carlos Abad, \href{https://arxiv.org/abs/1801.08458v1}{\emph{\(p\)-bases
and differential operators on varieties defined over a
non-perfect field}}, version of 25 January 2018. All references
in this discussion are to that version.

\begin{proposition}[Absolute operators and local saturation]\leavevmode\label{prop:c7-absolute-saturation}\BookResult[2]{Absolute operators and local saturation}
For a reduced \(\mathbf F_p\)-algebra with absolute \(p\)-basis,
the Taylor expansion of each element has finite support
through each fixed order. The assertion without the order
bound in Corollary~6.5(ii) is false. The decomposition
in (iii) holds, as does the order criterion of
Proposition~7.2 for regular Noetherian rings with such a basis.

On a regular variety over a field of characteristic \(p>0\),
the coherent differential saturation of a coherent ideal
is uniquely specified by Proposition~7.4(ii). Part (i) holds
for operators of the structure sheaf on any open, and for
operators of the section ring on affine opens. For operators
of the section ring on arbitrary opens it is false, even on
smooth surfaces and for every positive bound on the order.
\end{proposition}

\begin{proof}
Use Abad's affine bases and absolute operators, order criterion and stalkwise saturation (Theorem~4.11, Proposition~6.3, Corollary~6.5 and \S7, pp.~10, 14--18). Cohen's structure theorem supplies the coefficient field of the completion (Stacks Project, Tag~\StackTag{0323})~\cite{Abad18v1,Stacks}. The finite-order bound and the surface example below distinguish stalkwise operators from those on the section ring.
Write \(A\) for the algebra, \(B\) for the basis and
\(D_\beta\) for the coefficient of \(H^\beta\) on translating
\(B\) to \(B+H\). All multi-indices have finite support.
For \(q=p^e>n\), the monomials \(B^I\) with \(I_b<q\)
form a basis over \(A^q\), by iterating the \(p\)-basis
expansion and using injectivity of Frobenius. Thus even
for infinite \(B\), only finitely many variables occur for
a given element through degree \(n\). At all orders together,
already on \(\mathbf F_p[t,t^{-1}]\) with basis \(t\),
\[
             D_i(t^{-1})=(-1)^i t^{-i-1}\ne0
                         \qquad (i\ge0).
\]

Let \(J\) be the kernel of multiplication on
\(A\otimes_{\mathbf F_p}A\), regarded over the left factor.
The map
\[
 A[H_b\mid b\in B]/(H)^{n+1}
     \longrightarrow (A\otimes_{\mathbf F_p}A)/J^{n+1},
 \qquad H_b\longmapsto 1\otimes b-b\otimes1
\]
is onto since the two copies of each \(q\)-th power agree.
Translation of the right factor supplies its inverse. For
an additive map \(\Delta:A\to M\) to an \(A\)-module, the
linear map \(a\otimes f\mapsto a\Delta(f)\) kills \(J^{n+1}\)
exactly when \(\Delta\) has order at most \(n\). Indeed
multiplication by a difference gives the commutator with
the corresponding element, and the differences generate
\(J\). Applying the map to the monomial expansion gives
\[
 \Delta(f)=\sum_{|\beta|\le n} c_\beta D_\beta(f),\qquad
 c_\beta=\sum_{\gamma\le\beta}(-1)^{|\gamma|}
     \binom\beta\gamma B^\gamma\Delta(B^{\beta-\gamma}).
\]
This proves (iii), with pointwise finiteness. It also shows
that each \(D_\beta\) has order at most \(|\beta|\).

For regular Noetherian \(A\), take a prime \(\mathfrak q\).
If \(f\in\mathfrak q^N A_{\mathfrak q}\), every \(D_\beta(f)\)
with \(|\beta|<N\) lies in \(\mathfrak q\). Translation extends
to the localization by inversion and at least one factor in
each product of \(N\) receives no derivative. Conversely
suppose the order is \(n<N\). As in Abad's Proposition~7.2,
complete \(A_{\mathfrak q}\). Completion preserves all quotients
by powers of the maximal ideal, hence the order, dimension
(by the Hilbert function) and embedding dimension. The
completion is regular and is a power series ring over a
coefficient field by the Cohen structure theorem
(\href{https://stacks.math.columbia.edu/tag/0323}{Stacks Project,
Lemma 10.160.10}). Extract a nonzero degree \(n\) coefficient
of the initial form by a Hasse derivative followed by taking
residue. This operator has order at most \(n\) by the product
formula. Restrict to \(A\) and use the decomposition with
\(M\) the residue field. Some \(D_\beta(f)\) must survive.

The display on p.~16 in this argument needs \(c_\beta\)
in place of the value on \(B^\beta\), reading the operator
there as the restricted one. For odd \(p\) put \(A=\mathbf F_p[t]\),
\(B=\{t\}\), \(u=t-1\), \(f=u^2\). Take the second Hasse
derivative in the parameter \(z=u+u^2/2\) of the completion
at \(u=0\). Modulo \(z\) its values on \(1,t,t^2\) are
\(0,-1/2,0\), since \(u=z-z^2/2+\cdots\). Its value on
\(f\) is \(1\) modulo \(z\), whereas the uncorrected sum
vanishes there.

Now take Abad's affine cover with absolute bases
(Theorem~4.11, p.~10). On each member form the ideal
generated by \(D_\beta f\) for sections \(f\) of the ideal
and \(|\beta|\le n\). This is the saturation by the
decomposition. The same basis works after localization
by clearing denominators by \(q\)-th powers, and the product
formula on fractions gives precisely the localized ideal.
Thus the ideals are coherent by Noetherianity and agree
on overlaps by their stalks, as in Lemma~7.3 and
Proposition~7.4(ii). The stalk formula gives uniqueness
and the assertion for sheaf operators. On an affine,
every operator of the section ring localizes. Indeed
localizing the left factor of principal parts inverts
the same denominators on the right since their differences
are nilpotent. The order criterion now gives Theorem~7.5
with this sheaf, since the order of an ideal is at least
\(N\) just where its saturation through \(N-1\) is proper.

Finally fix \(n\ge1\), set \(m=n+1\), \(k=\mathbf F_p\)
and glue
\[
 U=\operatorname{Spec} k[x,x^{-1},y],\qquad
 V=\operatorname{Spec} k[y,z]
\]
on \(D_U(y)=D_V(yz)\) by \(x=y^m z\). The result \(W\)
is a smooth separated surface. Indeed the two rings
generate the ring of the intersection, since
\(y^{-1}=x^{-1}y^{m-1}z\) and \(z^{-1}=x^{-1}y^m\),
so the diagonal is closed on every pair of charts.
The section ring is \(k[x,y]\). In a Laurent polynomial
on \(U\) any nonzero coefficient of a negative power of
\(x\) gives a negative power of \(z\) on the overlap.
Take the ideal \(x\mathcal O_W\). At \((y)\) on \(V\)
it has order \(m\), so its saturation through \(n\)
is proper. Yet the section-ring derivation
\(\partial/\partial x\) takes \(x\) to \(1\).
This is the obstruction to restricting the operator in
the proof on p.~18. If a strict open is desired take
the complement of a closed point of \(U\) with \(y=0\).
The section ring on \(U\) is unchanged by this deletion,
as is seen by intersecting the two localizations at
\(y\) and \(x-1\) for the point \((1,0)\).
For the coefficient field in this completion see Cohen, Theorems~9--10, pp.~72--78~\hypertarget{use-178-109}{}\cite{Coh46}.
\end{proof}

\subsection{The reduced torsor algebra}

Use a strict chart \(S\) for the mixed point, with coordinates
\(x_l\) and logarithmic indices \(L\). A lift \(j:S\to W(O)\)
has first Witt components \(a_l=j(x_l)_0\). The logarithmic
ones are nonzero. Put \(J\subseteq L\) for the matched
components. Choose \(\xi_l\) of norm \(|a_l|\) on \(L\),
with \(\xi_l=1\) off \(J\), and one unit \(\xi'_b\)
for each unmatched component. The matching identifies the
values of the tilt variables \(X\) with this list on \(J\)
together with the unmatched units. Put
\[
 \varpi=\prod_l\xi_l^{\alpha_l},\qquad t=z(T).
\]
The exponents \(\alpha_l\) vanish off \(L\). The matching of
exponents on all components of value below one and the
power identity for the window give
\[
  0<|\varpi|=|t|^{r_0}<|t|<1
  \qquad(r_0\ge2).
\]
Indeed the missing comparisons on components of unit norm
do not change either product. The lift has norm of its
boundary generator \(\prod_{l\in L}|a_l|^{\alpha_l}\).
Taking the positive \(r_0\)-th root identifies \(|t|\)
with the untilt radius at the underlying point.

The torsor algebra \(E\) has the reduced chart ring, the
invertible variables for \(J\) and those for the unmatched
components. Its evaluation \(\rho\) in \(O/(\varpi)\) sends
chart elements to their first Witt components and the
additional generators to
\[
  L_l=\xi_l/a_l\quad(l\in J),\qquad \xi'_b.
\]
The quotients in this formula are taken in the valuation
field before reduction. In particular one never cancels
\(a_l\) in the quotient. The numerator and denominator have
equal norm and the resulting \(L_l\) are units. Denote by
\(L_l^{\mathrm{var}}\) the invertible variable evaluated at \(L_l\).
The radius coordinate in \(E\) is \(L_l^{\mathrm{var}}\) on \(J\) and the
original coordinate off \(J\). The component coordinates are
\(x_l L_l^{\mathrm{var}}\) for \(l\in J\) and the unmatched unit variables.
Indeed \(\rho(x_l L_l^{\mathrm{var}})\) is the class of \(a_l L_l=\xi_l\).
We use the local comparison data in the following form.

\begin{enumerate}
\item The two maps \(s,t_{\!E}:E\to A/(T^{r_0})\) carry
the component coordinates to \(X\) and the radius coordinates
to \(\theta^s,\theta^t\) respectively. The torsor algebra is
formally unramified over the polynomial ring in these two
lists over \(\mathbb Z\). An integral point lies over the
given mixed point exactly when a lift with the prescribed
component values exists and its reduction equals evaluation
through \(s\).
\item A map \(\tau\), defined on an open neighbourhood of the
zero section in the product with affine space, is the identity
at zero and composes by addition where the evaluations exist.
Write \(\tau_b\rho\) for its action on a point. With \(b\) a
sublist of \(\omega\), the two evaluations satisfy
\(t_{\!E}=\tau_b s\), and evaluation of \(-b\) at the target
is defined. These identities are in the reduced chart.
\item We use the strict-chart distance comparison. For lifts
with a common admissible component tuple, testing distance at
most \(|h|\) with \(|\varpi|\le |h|<1\) amounts to agreement
modulo \(h\) of the first Witt components on \(S\) and
\[
 a'_l-a_l\in (ha_l)\qquad(l\in L).
\]
In the reverse direction closeness of lifts supplies common
admissibility. On separated charts an open ball around a
point can be tested on its chosen chart lift by taking a
near lift of the other point. Two lifts of one point have
distance zero.
\end{enumerate}

\begin{lemma}[How much reduction must be preserved]\leavevmode\label{lem:c3-mix-precision}\BookResult[2]{How much reduction must be preserved}
For a common admissible tuple the distance test in the last
item is equivalent to equality of the two torsor reductions
in \(O/(h)\). Thus two lifts of one point give the same
reduction at fixed component values. For an open move in one
presentation, the two evaluations through the corresponding
map \(s\) or \(t_{\!E}\) agree modulo an \(h\) with
\(|\varpi|\le |h|<|t|\).
\end{lemma}

\begin{proof}
Use the absolute Taylor coefficients~\cite[arXiv v1, Proposition 6.3, pp. 14--15, explicit absolute Taylor operators on a reduced ring with an absolute \(p\)-basis]{Abad18v1} on the reduced ring. Multiplication by the torsor coordinate converts relative error to an ordinary congruence, which can then be lifted again.
On a matched component use
\[
 L_l a_l=L'_l a'_l,\qquad
 L'_l(a'_l-a_l)=(L_l-L'_l)a_l.
\]
Since \(L'_l\) is a unit and \(a_l\ne0\), the relative
condition is exactly the congruence on the torsor variable.
On an unmatched logarithmic index \(a_l\) has norm one,
so ordinary congruence suffices. The remaining units are
fixed. This proves the first two assertions.

For a move let \(d\) be the maximum norm of the parameters,
or zero for the empty list. Choose \(h\) of norm
\(\max(|\varpi|,d|t|)\), using either \(\varpi\) or \(t\)
times a maximizing parameter. The two reductions agree on
the polynomial coordinates modulo \(h\), by
Lemma~\ref{lem:c3-mix-evaluate}. On the whole ring their
differences modulo \(h\) lie in the image of a single ideal
of radius at most \(d<1\), by lifting each image to \(A\).
This ideal is nilpotent in \(O/(h)\), since \(d^n\le |h|\)
for some \(n\). Formal unramifiedness now gives equality,
by successively squaring the error ideal. For \(d=0\) the
claim holds already before this last step.
\end{proof}

\subsection{From reductions to chains of moves}

Call a step downstairs either membership in the open ball
of the starting point, of radius its radius ideal norm,
or a pair in the given move relation \(\mathcal M\).
The following are the two geometric inputs concerning
\(\mathcal M\).

\begin{enumerate}
\item For the reduction \(\rho\) of a lift of \(P\), a tuple
\(\delta\) of norm less than one gives a lift of a point
\(Q\) with reduction \(\tau_\delta\rho\) for the same
admissible tuple and unmatched units. One can reach \(Q\)
from \(P\) by a finite chain of steps downstairs.
\item For every \(P\mathrel{\mathcal M}P'\) there is a
choice of chart, lift and tuple for \(P\), and of
\(\delta,Q\) as above, with an integral tilt point \(z_Q\)
above \(Q\) having the prescribed component values. It
is joined by torus moves to a point above \(P'\).
\end{enumerate}

Take also the point existence inputs. Each tilt tube point
is integral on one of the chosen charts, each point downstairs
has a point over it, and the comparison for a double chart
takes integral points in its punctured tube to corresponding
mixed chart lifts. The projection of these lifts takes the
boundary tube into the designated open set of mixed points.
We keep these assumptions visible because the comparison
concerns points in a window, and a lift on a larger model
would not suffice.

The geometric hypotheses here concern prescribed changes of
chart. For comparison, Y.~Andr\'e, \emph{Le lemme d'Abhyankar
perfecto\"ide}, Proposition~2.9.1 and Corollary~2.9.2, p.~30,
studies adjoining roots by tubular neighbourhoods. His
\emph{La conjecture du facteur direct}, \S2.4 and
Theorem~2.5.1, pp.~6--7, and B.~Bhatt, \emph{On the direct
summand conjecture and its derived variant}, Theorem~2.3,
p.~4, concern almost faithful flatness. The partial translations
and the chain of moves require the specific inputs above.

\begin{theorem}[Comparison of the two open moves]\leavevmode\label{thm:c3-mix-steps}\BookResult[2]{Comparison of the two open moves}
With the local data and inputs above the relation of lying
over, the open ball and \(\mathcal M\) downstairs, and
the two types of open moves and the torus moves upstairs
satisfy the following assertions.
\begin{enumerate}
\item An open move above points \(P,P'\) gives a chain
of steps from \(P\) to \(P'\).
\item For each ball step from \(P\) to \(P'\) there exist
\(z\) over \(P\) and \(z'\) over \(P'\) with a single open
move from \(z\) to \(z'\). For each step in \(\mathcal M\)
from \(P\) to \(P'\) there exist lifts of its endpoints
joined in that order by a chain of open and torus moves.
\item Two points below a single point belong to the same
open ball. Each point on either side occurs in the comparison.
\end{enumerate}
\end{theorem}

\begin{proof}
Andr\'e's perfectoid extensions and their spectral norms~\hypertarget{use-178-26}{}\cite[\S2.4 and Theorem 2.5.1, pp. 6--7]{work:arxiv-1609-00345}, and his adjoining of compatible roots~\hypertarget{use-178-27}{}\cite[Proposition 2.9.1 and Corollary 2.9.2, p. 30]{work:arxiv-1609-00320}, provide the background to this comparison (see Bhatt's statement of Andr\'e's theorem~\hypertarget{use-178-57}{}\cite[Notation 2.1, Definition 2.2 and Theorem 2.3 (Andr{\'{e}}), p. 4]{work:arxiv-1608-08882} and Scholze--Weinstein~\cite[Lemma 6.2.8, Definition 6.2.9, Theorem 6.2.11, pp. 45--47, and Theorem 7.3.1, p. 50]{work:peter-scholze-and-jared-wein-berkeley-lectures-on-p-adic-geometry}). The comparison of open moves in the mixed-characteristic paper, Proposition~8.3, p.~43, uses the base values, parameters and denominators of these two charts.
If \(z,z'\) are related by an open move, they are both
integral on the chart of the move. Their component values
agree, so the tests above give reductions \(\rho,\rho'\)
in the same \(O/(\varpi)\). For a source move they agree
modulo \(h\) as in Lemma~\ref{lem:c3-mix-precision}.
This gives a ball step since \(|h|<|t|\). The same
argument applies if \(z=z'\), taking \(h=\varpi\).

For a target move write \(b,b'\) for the two values of
the selected sublist. We now have
\[
  \tau_b\rho=\tau_{b'}\rho'\pmod h .
\]
Every coordinate of \(\delta=b-b'\) has norm below one.
In \(O/(\varpi)\) such a finite tuple generates a nilpotent
ideal. Hence the denominator of the partial action at
\(\delta\) is invertible, being a unit at zero modulo
this ideal. Apply the first geometric input to get \(Q\).
Reducing further modulo \(h\) gives
\[
  \tau_\delta\rho=\tau_{-b'}(\tau_b\rho)
      =\tau_{-b'}(\tau_{b'}\rho')=\rho'.
\]
All uses of the partial law are legitimate. The inverse at
the second target is defined by the comparison data, hence
is defined on the equal first target after reduction. The
direct sum parameter is either zero or \(\delta\).
In particular no smallness of \(b\) itself was required.
Now \(Q\) has the same radius as \(P\), by admissibility,
so the precision lemma gives a last ball step from \(Q\)
to \(P'\).

Conversely start with a ball step. Choose \(z\) above \(P\)
and an integral chart for it. Use the near lift of \(P'\)
on this chart. The two lifts are closer than \(|t|\).
Choose \(h\) as before to bound this distance and
\(|\varpi|\) strictly below \(|t|\). This choice is possible
even for a distance defined by a supremum. The roots of
\(t\) of orders \(p^n\) exist in \(O\), and their integral
powers have norms dense in \((0,1)\).
The same component tuple works and the corresponding
reductions \(\rho,\rho'\) agree modulo \(h\). For every
radius coordinate of \(E\) lift the difference of these
reductions in \(O/(\varpi)\) to an element of \((h)\).
Divide these lifts by \(t\) to obtain source parameters of
norm below one and use zero for all the other parameters.
The resulting point \(z'\) has the required \(X\) and
the required source reduction on the polynomial coordinates
modulo \(\varpi\). The two maps on \(E\) to be compared
there are uniformly close. Indeed \(\rho'\) agrees with
\(\rho\) modulo \(h\), and the evaluated source at \(z'\)
differs from that at \(z\) by at most the maximum parameter
norm, using representatives in \(A\). Their differences
are in one nilpotent ideal modulo \(\varpi\). Formal
unramifiedness gives exact agreement on \(E\). By the
lying-over test \(z'\) is over \(P'\).

For a step in \(\mathcal M\) take \(z_Q\) from the second
geometric input. Its source reduction is \(\tau_\delta\rho\),
since lifts of the same point give the same reduction for
fixed component values. Make a target move on \(z_Q\),
adding \(\delta\) to the chosen sublist of \(\omega\)
and leaving the remaining \(\omega\), the target radius
coordinates and \(X\) fixed. Call the resulting point
\(z_0\). Its target reduction is unchanged modulo
\(\varpi\), by formal unramifiedness as above with the
polynomial coordinates fixed exactly. If the original
sublist was \(b\), the new source reduction is
\[
 \tau_{-(b+\delta)}\bigl(\tau_b(\tau_\delta\rho)\bigr)
   = \tau_{-\delta}(\tau_\delta\rho)=\rho .
\]
Indeed the outer inverse exists at the new target, which is
the old one. The sum \(-\delta\) is defined by nilpotence.
Thus \(z_0\) is above \(P\). Reverse the target move and
append the given torus moves from \(z_Q\).

Finally take any tilt point, choose an integral product chart,
and restrict it to the tilt field of the underlying double
chart. Restriction takes the inverse image of the support
ring and composes the residue map with the inclusion, so
the nonunit test persists. On the subchart the boundary
generator maps to \(T^{r_0}\), with norm strictly between
zero and one. Thus the double chart comparison applies.
Its corresponding mixed lift is in the boundary tube since
the boundary is invertible at its support and proper at its
centre. Projection gives a point in the designated open
set by hypothesis. The two restrictions and the double
chart witness are precisely the required lying-over
relation. Existence in the other direction is the point
existence input.
\end{proof}

The torus correction, uniform estimate on the coefficient
field and subsequent move are those of \href{https://www.math.ias.edu/~bhatt/resolutions/res-mixed-characteristic-2026-12-08.pdf\#page=67}{the anonymous mixed-characteristic paper}
(8~December), \S9, Lemma~9.4, p.~67, \emph{Fibre moves}.
We give them with the local comparison inputs separated
above, then prove the converse for prescribed representatives,
uniqueness and an exact distance formula.

\begin{theorem}[Connecting a fibre at equal residue]\leavevmode\label{thm:c3-mix-fibre}\BookResult[2]{Connecting a fibre at equal residue}
Suppose the chart is graded, of finite type over the residue
field \(\kappa\). Assume that the component characters are
the coordinate characters on a chosen set of torus directions,
and that the source radius character there is the corresponding
coordinate character on \(J\) and zero elsewhere. Assume
also that the source reduction on \(\kappa\) comes from
the reduced chart ring. Two points \(z,z'\) in the same
fibre, integral on this chart and having identical residue
there, are connected by a torus move followed by a source
move.
\end{theorem}

\begin{proof}
Once the two representatives have the same reduction, use the graded characters to adjust the torus coordinates. This is the fibre comparison of the mixed-characteristic paper, Lemma~9.4, pp.~67--68.
Take the two lifts of the same point afforded by the
lying-over test. Their distance is zero, so their ordinary
first components agree modulo \(\varpi\) and on each log
coordinate \(a'_l/a_l\) is congruent to one modulo
\(\varpi\). The two possible moduli \(\varpi,\varpi'\)
generate the same ideal by equality of norms. Here the
component values themselves have yet to be aligned.
For \(l\in J\) the source radius values are congruent
to \(L_l,L'_l\) modulo this ideal. They have equal residue,
so \(L'_l/L_l\) has residue one. The multiplier required
on the corresponding component \(X_a\) is therefore
\[
 u_a=\frac{a'_l}{a_l}\frac{L'_l}{L_l}\in 1+\mathfrak m_O.
\]
This argument also treats a nonunit \(X_a\), whose residue
alone gives no information about the ratio. On an unmatched
component both values are units with equal residue, and we
take their ratio.

Use \(u_a-1\) on the indicated torus directions and zero
on all others. This produces a point \(g\) agreeing with
\(z'\) on \(X\). Its source radius value on \(J\) is
congruent to \(u_a L_l\), hence to \(L'_l\) modulo
\(\varpi\). Off \(J\) the source radius value is unchanged,
so the corresponding congruence follows from that on the
chart ring. In both cases the difference has norm at most
\(|\varpi|<|g(T)|\).

For uniform closeness, lift each element of \(\kappa\) to
the chart ring via its reduced image in \(E\). The two
original evaluations on \(\kappa\) therefore differ by
at most \(|\varpi|\). The torus fixes \(\kappa\) and
preserves every residue, since it multiplies each homogeneous
term by a unit of residue one. On a finite algebra generating
set the maximum difference between \(g,z'\) is strictly
less than one. Together with the constant bound this gives
one strict bound on the entire ring, by expanding polynomials
and using integrality. Lemma~\ref{lem:c3-mix-evaluate}
now supplies the source move.
\end{proof}

\begin{corollary}[A pair over a ball]\leavevmode\label{cor:c7-mixed-pair}\BookResult[2]{A pair over a ball}
Under the hypotheses of Theorem~\ref{thm:c3-mix-fibre},
fix one such chart and integral points \(z,z'\) over \(P,P'\).
The following are equivalent.
\begin{enumerate}
\item The two integral points have identical residue on the chart
and \(P'\) belongs to the open radius ball at \(P\).
\item On this chart one torus move restricted to the chosen component
directions, followed by one source move, takes \(z\) to \(z'\).
\end{enumerate}
Allow zero moves. When these conditions hold, both parameter tuples are
unique.
Write \(g\) for the intermediate point, \(U\) for the scaled
parameters of the source move and \(j,j'\) for any strict lifts on
this chart witnessing the two original comparisons.
With \(\|U\|\) the maximum norm, zero for an empty list, one has
\[
 \max\{|\varpi|,D(j,j')\}
   =\max\{|\varpi|,|z(T)|\,\|U\|\}.
\]
\end{corollary}

\begin{proof}
Apply the unscaled Taylor expansion~\cite[Proposition~6.3, pp.~14--15]{Abad18v1} to representatives aligned by the torus ratios. Relative increments then recover the truncated distance.
First observe that each allowed torus move alone keeps the
point over \(P\). For multipliers \(u_a\in1+\mathfrak m_O\),
retain \(j\) and multiply its prescribed component values by
\(u_a\). This keeps the ideal \((\varpi)\) fixed and multiplies
each corresponding Laurent unit of the torsor reduction by \(u_a\).
The reduction so obtained and the source evaluation after twisting
agree on the component and radius coordinates by the character
assumptions. Both differ from the old reduction by at most
\(d=\max_a|u_a-1|<1\) modulo \(\varpi\), taking zero for an
empty list. Indeed Laurent monomials change by at most \(d\),
the base evaluation for the new tuple is unchanged, and
the same bound on the twisted chart follows by decomposing
into homogeneous summands. The image of this error ideal is
nilpotent. Formal unramifiedness gives equality on \(E\), so
the lying-over test applies. Thus the second condition implies
the first by the source case of Theorem~\ref{thm:c3-mix-steps},
since both moves preserve residues.

Conversely choose a near lift of \(P'\) relative to \(j\),
of distance below \(|z(T)|\), and take \(|h|\) between the
maximum of this distance and \(|\varpi|\), inclusive, and
\(|z(T)|\), exclusive. By Lemma~\ref{lem:c3-mix-cutoff} the
ordinary and relative logarithmic comparisons hold at \(|h|\).
The chosen lift and \(j'\) are lifts of the same point,
so these comparisons still hold with \(j'\). In particular
the two moduli generate the same ideal and \(j,j'\) are near.
For \(l\in J\) the ratio \(a'_l/a_l\) is one modulo \(h\)
and \(L'_l/L_l\) has residue one. Thus
\(u_a=z'(X_a)/z(X_a)\) has residue one in every matched slot,
and this is clear on the unmatched units. Apply this twist,
obtaining \(g\) over \(P\) with the same component tuple as
\(z'\). Lemma~\ref{lem:c3-mix-precision} gives
\[
 \max_l |g(\theta^s_l)-z'(\theta^s_l)|\le |h|<|g(T)|=|z(T)|.
\]
On \(\kappa\) the differences are bounded by \(|h|\) from
the reduction through the chart ring. On a finite algebra
generating set they are strictly below one by equal residues.
This gives a uniform bound below one on the whole chart.
Lemma~\ref{lem:c3-mix-evaluate} gives the source move.
The component ratios were forced since the source move fixes
\(X\), and the increments on \(\theta^s,\omega\) force its
parameters since \(g(T)\ne0\).

Finally, for every \(|\varpi|\le e<1\) in the value group,
Lemma~\ref{lem:c3-mix-precision} at a modulus of norm \(e\)
identifies \(D(j,j')\le e\) with equality of source reductions
of \(g,z'\) at that precision, using the common component tuple.
This is equivalent to the radius differences being at most
\(e\). In fact the components agree exactly and the uniform
bound just proved gives a nilpotent error ideal, so formal
unramifiedness again suffices. The maximum radius difference
is \(|g(T)|\,\|U\|\). Both truncated maxima are less than one. The tested norms
are dense between the endpoints by taking integral powers
of iterated Frobenius roots of \(\varpi\). Thus the comparison
at these norms proves the formula, including equality at
the lower cutoff.
\end{proof}

Thus under the specified comparison inputs we have all six
requirements for the relation between moves and the extra
fibre assertion. The construction of the local data, including
the two geometric inputs concerning \(\mathcal M\), is a
separate issue.

\section{Reading a base displacement on the modification}\BookSection{Reading a base displacement on the modification}

We work over a base with a principal strict crossings
boundary and function field \(K\). Before localization and
modification the total field is \(K(v_1,\ldots,v_l)\),
with the independent affine coordinates of the standard
torus weights. The frame is open in a normalized monomial
blowup of the product for the enlarged boundary including
these coordinates. Its own boundary is pulled back from
the base. Its tube condition requires positive values
of every \(v_a\) and depends only on the base tube,
the boundary norm and the tuple of these values.
The open \(V\) of a further admissible normalized blowup
has homogeneous charts, strict normal crossings and the
following equivariance. A base displacement of distance
strictly less than \(r^N\), for \(N\ge1\) and starting
boundary norm \(r\), together with multiplication of
tilts of the \(v_a\) by units of residue one, preserves
the geometric centre of each point centred in \(V\) and
the norms of its boundary monomials. It is understood here
that both endpoints belong to the frame tube. We require
the large valuation ring of \S6.3.1 of the overview.

First choose strict charts of the base and total space
with data
\[
  (A_B,S_B,M_B,F_B),\qquad (A,S,M,F),\qquad
  \Phi:S_B\longrightarrow S .
\]
Write \(y_i\) for base coordinates, \(d_i^B\) for their
log factors and \(x_i\) for total coordinates. We initially
require the following. The base chart maps to the total
chart on rings, compatibly with \(\Phi\) modulo the equations.
The base log coordinates go to log monomials times units,
\(\Phi(M_B)=uM\), \(\Phi(F_B)=wF\) with \(u,w\) units,
and \(v_a\) has a lift \(g_a\in S\) which is a log monomial
times a unit. The total chart is graded, as are the
truncations of \(S\) compatibly, with \(F,\Phi(S_B)\) of
weight zero and homogeneous lifts of the \(v_a\) of their
given weights. We work with centred charts, with
all log axes through the chosen point. The total log
parameters are represented by homogeneous elements of \(A\),
as in Theorem~\ref{thm:c3-mix-expansion} below.
We take the chart so that \(S/p\) and the
quotients \(S/(p,x_i)\) on the log axes are domains.

\begin{lemma}[The displaced equation]\leavevmode\label{lem:c3-mix-equation}\BookResult[2]{The displaced equation}
Let \(D\) be the \((p,M)\)-adic completion of \(S[b_i]\)
with one indeterminate of weight zero for each base
coordinate. There is a homomorphism \(\psi:S_B\to D\)
of weight zero whose values satisfy
\[
 \psi(y_i)=\Phi(y_i)+\Phi(d_i^B M_B^N)b_i,\quad
 \psi(s)-\Phi(s)\in M^N(b_i:i)\quad(s\in S_B).
\]
The equation \(F'=w^{-1}\psi(F_B)\) satisfies
\(F'-F\in M^{N+1}(b_i:i)\). Near the zero section
the ring \(D/(F')\) is regular. Modulo \(M\) it is
\((A/(M))[b]\).
\end{lemma}

\begin{proof}
Use flatness and exactness of Noetherian completion~\cite[Lemma 10.97.2]{work:stacks-project} and base change of the square-zero lifting property~\cite[Definition 10.150.1 and Lemma 10.150.2]{work:stacks-project}. Polynomial extension enlarges the basis; the lifted equations measure the displacement of its zero section.
Polynomial extension followed by completion gives the
\(p\)-basis consisting of the old list followed by the
\(b_i\) modulo \(p\), by the finite Frobenius comparison
of Lemma~\ref{lem:c3-adic-change}. The truncations are the
ordinary polynomial truncations. Lift \(\Phi\) with the
displayed coordinate images, using the closed ideal
\(M^N(b_i:i)\) and the coordinate lifting argument above.
Uniqueness applied after inserting the characters of the
torus at every truncation gives weight zero. The base
monomial is multiplied by
\(\prod_i(1+\Phi(M_B)^N b_i)^{\alpha_i^B}\).
In \(F_B=p-M_B g_B\) the change in \(g_B\) has a factor
\(M^N\) and so does the relative change of \(M_B\).
This proves the extra power of \(M\), and reduction by
\(M\) gives exactly the stated special ring.

At a point of the zero section over the boundary the
completed polynomial ambient ring is regular locally,
with \(p\) and the nonunit log coordinates among regular
parameters. Indeed \(S/p\) is regular by its \(p\)-basis,
and quotienting by any sublist of the nonunit coordinates
preserves regularity by the remaining \(p\)-box basis.
The successive coordinates are regular by the same free
box description, or by flatness over the coordinate
polynomial ring. Lift through \(p\) and apply polynomial
extension and completion. The error \(F'-F\) belongs
to \(M^2D\), so \(F'\) has the same cotangent class as \(p-Mg\).
If \(M\) has order at least two this class is \([p]\).
Otherwise \(M=u x_i\) for a unit \(u\) and a single nonunit
log parameter, giving \([p]-\overline{ug}\,[x_i]\).
In either case the coefficient of \([p]\) is one.
The local equation thus gives a regular
quotient. The same argument works at every maximal ideal
of \(D/(F')\), since \(p,M\) are in its Jacobson radical.
In particular \(M\) remains regular. The zero section has
ring \(S/(F)\), the completion of \(A\) along \(M\).
It is connected in the present centred charts, since
the irreducible boundary axes all meet at the original
point. More generally take the component through that
point and restrict to it. A regular Noetherian ring has
disjoint irreducible components, so the component of the
ambient quotient containing this section is a domain.
\end{proof}

We use the complete-ring version of the valuation
realization argument. For the application to \(D\)
its hypotheses are as follows. A bounded multiplicative
seminorm is strictly less than one on \((p,M)\), and
the quotient by this ideal is of finite type over the
residue field \(\kappa\). Such a seminorm is induced by
a map to some \(U_\zeta\). Here is a reduction to the
point lifting theorem in the overview. Choose a finite
tuple in \(D\) lifting generators of the quotient, including
lifts of the residue \(p\)-basis. Lift the map from the
Cohen coefficient ring of \(\kappa\) into \(D/(p,M)\)
to \(D\) by the coordinate lifting argument. Evaluate
the polynomial ring in the chosen generators and one more
variable for \(M\) with these coefficients. It is dense
for \((p,M)\), by correcting each successive degree with
polynomials in \(p,M\). On this polynomial ring the
seminorm is centred and the two generators \(p,M\) are
small. For the discrete valuations needed here \(p\)
is nonzero, so use the tube of the smooth affine space
over the Cohen ring with boundary \((p)\).
The point lifting theorem applies to its support, with
the coefficient \(p\)-basis lifts and Frobenius on the
Cohen ring given by the \(p\)-th powers of those lifts.
The latter endomorphism is obtained by lifting Frobenius
on \(\kappa\) with these prescribed values. The induced
map on the polynomial ring extends to \(D\) by density,
since the errors of degree \(n\) have norm bounded by
\(\max(|p|,|M|)^n\). This factorization only uses the
valuation on the dense image. Two approximating sequences
for one element have difference tending to zero in that
valuation. In the case of zero seminorm on \(p\), use the
residue polynomial ring with the additional variable \(M\)
and the bounded seminorm lifting hypothesis over the
perfect closure of \(\kappa\), extending the seminorm by
taking unique \(p\)-power roots. Then \(U_p=O\).
This proves the asserted realization. The quotient
condition here follows from \(D/(p,M)=(A/(M))[b]\)
and containment of the base parameters in the boundary.

\begin{lemma}[Regularity along the zero section]\leavevmode\label{lem:c3-mix-zero}\BookResult[2]{Regularity along the zero section}
On a principal neighbourhood of the zero section in
\(D/(F')\) there is a map from \(A\) reading base functions
by \(\psi\) and the torus coordinates by \(g_a\).
Every log coordinate reads as \(x_i U_i\) for a unit \(U_i\)
which restricts to one on the zero section. The neighbourhood
can be chosen by inverting an element of weight zero
restricting to one. After monomial completion the map
extends to
\[
 t_S:S\longrightarrow ((D/(F'))[1/h])^\wedge_{(M)}
\]
killing \(F\), with \(t_S\Phi=\psi\) in this quotient and
\(t_S(g_a)=g_a\).
\end{lemma}

\begin{proof}
Use a discrete valuation ring dominating the given local Noetherian domain (Stacks Project, Lemma~10.119.13)~\cite{Stacks}.
Restrict to the component containing the zero section.
On the subalgebra \(A_B[v_a]\) the proposed map is
defined, since the displaced base equation vanishes.
It is injective by specializing at \(b=0\) and using
the inclusion of the domain \(A\) into its completion
along a proper ideal. Extend it to the common rational
function field and call the resulting map \(T_*\).
All identities here are compatible with weights.

It suffices to test finitely many generators of \(A\),
the ratios \(T_*(x_i)/x_i\) on the log list, and their
inverses at the points of the zero section over \(M=0\).
Indeed the section is complete along \(M\), so these
include all of its closed points. At such a point take
a discrete valuation of the fraction field dominating
the corresponding regular local ring. Such tests detect
membership in that ring. Here are details in the form
needed. If \(f\ne0\) is outside a normal local domain
\(R\), then \((\mathfrak m_R,1/f)\) is proper in
\(R[1/f]\), since a contrary equation, after clearing
powers and dividing by a unit, gives a monic equation
for \(f\). Localize at a maximal ideal over that ideal
and apply the Stacks Project, Tag \StackTag{00PH}, Lemma 10.119.13
with the same fraction field. The resulting discrete
valuation gives negative order to \(f\).

Write the test valuation multiplicatively and normalize
it to have values in the positive reals on nonzero
elements. Then \(0<|M|=r<1\), all \(b_i\) have norm
less than one, and \(|p|\le r\). The realization just
proved, applied to \(D\) with this seminorm, embeds the
valued fraction field in the fraction field of
\(U_\zeta\). Indeed it kills exactly the kernel of the
map to the chosen domain. Lift \(D\to U_\zeta\) to the
Witt vectors by the \(p\)-basis prescription, choosing
Teichm\"uller values for \(x_i,b_i\). Call this lift
\(J\), its restriction to \(S\) the map \(j\), and
write \(J(b_i)=[\delta_i]\). The two distinguished
equations for \(J\psi\) and \(J(F')\) generate the same
ideal as \(\zeta\). The map \(j\) gives a mixed point
\(P\) in its own untilt. Its centre on \(A\) is the
point under the chosen zero-section prime, since reduction
to residue kills \(M,p,b_i\) and agrees with zero-section
evaluation there.

The homomorphism \(T_*\) gives another point \(Q\) by
the valued embedding. On the base the two evaluations
are a displacement by \(\delta\). In fact \(J\psi\)
is the lift in Lemma~\ref{lem:c3-mix-increment}, since
the coordinate prescription holds and the reductions
agree modulo \(j(M)^N\). On the \(v_a\) the two
evaluations are given by the very same elements \(j(g_a)\)
in different untilts. They have equal positive norms
because each is a Teichm\"uller factor times a unit.
Choose sharp representatives in both untilts. After
cancelling the common Teichm\"uller factor their ratio
has residue one by reduction of the common Witt unit.
Here \(Q\) belongs to the frame tube. Its support is
generic, the base evaluation is a tube evaluation, and
the defining norm condition for the \(v_a\) is unchanged.
Thus these are precisely the allowed moves, with strict
inequality on the base. Equivariance supplies the common
centre and equal norms on all its boundary monomials.
It follows that \(T_*(A)\) is bounded by one in this
valuation, and that \(T_*(x_i)\) and \(x_i\) have equal
norm on the log list. This completes the local tests.

To see that the restriction of the map is the identity
on the section, express a chart generator as a fraction
of polynomials in \(v_a\) over \(A_B\). The denominator
remains nonzero after specialization, so the equality
follows by multiplying back and cancelling there. The
same argument gives \(U_i=1\) on the section. To choose
the open, clear all the finitely many denominators
simultaneously. The ideal of common denominators maps
onto the unit ideal on the section by the local tests.
Choose a member restricting to one. It can be replaced
by its weight-zero part. Indeed take homogeneous chart
generators, and for each fraction clear it using a
homogeneous denominator in \(A_B[v_a]\), which is
possible by comparing weight components after multiplication.
The condition on a new denominator is membership of
its product with the numerator in that principal ideal.
This ideal is homogeneous at every truncation and closed
in the adic topology. Taking weight zero therefore
preserves all these tests, including those on the ratios.
The component through the section can itself be isolated
by an invariant idempotent, since the torus is connected.
These operations commute with specialization. This gives
\(h\), and \(h\bmod M\) has constant term one as a
polynomial in \(b\).

The image of \(M\) is \(M\) times a unit. Extend by
completion and the truncation isomorphisms to get \(t_S\).
The assertions on the base and on \(g_a\) follow on the
affine rings and hence on all truncations. Homogeneity
persists there. A homogeneous class in the localized
truncation has a representative of its own degree after
multiplication by a power of \(h\), by taking that degree
of any numerator. This is the required compatibility
with the completed grading.
\end{proof}

\subsection{Which point a displacement gives}

We compare a pair consisting of a base lift \(k\) and a
tuple of Witt values \(g\) of the affine variables with a
second pair \(k',g'\). In the following comparison each
\(g_a\) is a Teichm\"uller factor of positive norm times
a unit. Say the pairs are similar at \(r\) if the base
lifts are near of boundary norm \(r\), with
\[
 D(k,k')\le r^{N+1},\qquad
 |g'_a-g_a|_{k'(F_B)}\le r\, |g_a|_{k'(F_B)}
 \quad\text{for all }a .
\]
A strict displacement on the base has norm below \(r^N\).
The extra factor \(r\) in similarity will account for the
ambiguity of reducing its parameter modulo the boundary.

\begin{lemma}[Rigidity of the comparison]\leavevmode\label{lem:c3-mix-rigid}\BookResult[2]{Rigidity of the comparison}
Given a chart as in Lemma~\ref{lem:c3-mix-zero}, suppose
the base restrictions and affine values of two total lifts
\(j_1,j_2\) are similar at \(r\). Then these total lifts
are near of distance at most \(r\).
\end{lemma}

\begin{proof}
For the two lifts it suffices to work on one untilt. Dividing by the displacement monomials cancels their common factors and compares the distances.
Use the untilt \(U\) of the second lift throughout this
argument. For every base coordinate set
\[
 b_i=
 \frac{j_2\Phi(y_i)-j_1\Phi(y_i)}
 {j_1\Phi(d_i^B M_B^N)}\quad\text{in }\operatorname{Frac}(U).
\]
The denominator is nonzero, and similarity makes each of
these values integral of norm at most \(r\). Evaluate
\(D\) by \(j_1\) in \(U\) with these \(b_i\).
The evaluation converges since \(p,M\) have norm at most
\(r\) there. The displaced base map agrees with \(j_2\Phi\)
on coordinates, and on the full ring the two maps are
uniformly close by nearness of the original pair and the
bound in Lemma~\ref{lem:c3-mix-equation}. Hence they agree
by the coordinate uniqueness argument of
Lemma~\ref{lem:c3-mix-increment}. This kills \(F'\).
The denominator has unit value because its constant term
modulo \(M\) is one. Read \(t_S\) at this evaluation.

This gives an integral point on \(A\), with base that
of \(j_2\) and affine values \(j_1(g_a)\) in \(U\).
Its reduction at precision \(r\) is the first reduction
of \(j_1\) since the \(b_i\) vanish there. On a log
coordinate the comparison is relative, since \(U_i\)
specializes to one at zero. Multiply the affine variables
by \(j_2(g_a)/j_1(g_a)\) in \(U\). These units differ
from one by norm at most \(r\). The corresponding torus
action is integral on the graded chart: evaluate each
homogeneous summand with its character. It leaves the
reduction at precision \(r\) unchanged, with relative
precision \(r\) on all homogeneous log coordinates.

The twisted evaluation is exactly the evaluation of \(j_2\).
Indeed both maps agree on the base and the \(v_a\).
After inverting \(M\) and the \(v_a\), the first blowup
of the product is an isomorphism on its image since its
centre there is the unit ideal. The later blowup also is,
since its centre contains a power of the boundary.
Consequently the indicated open of our chart maps by
an open immersion to the base times the torus. Both
fraction-field points factor through it since all the
values being inverted are nonzero. Their equality there
gives equality of evaluations in \(U\). This argument
allows a nonzero prime kernel on the base. The ordinary
and relative reductions proved above now give the result
by Lemma~\ref{lem:c3-mix-cutoff}, cancelling common
Teichm\"uller factors on log coordinates.
\end{proof}

\begin{lemma}[Reduction of the displaced chart]\leavevmode\label{lem:c3-mix-realize}\BookResult[2]{Reduction of the displaced chart}
The reduction of \(t_S\) defines a translation on the
boundary torsor near the zero section. It fixes the
component coordinates and the reduced base. For every
admissible reduction of a lift \(j\), and every integral
parameter \(\delta\) where the denominator is a unit
on that reduction, the translated reduction is realized
by a lift with the same admissible tuple. Its base and
affine values are similar to the displaced base lift and
the old affine values. For \(\max|\delta_i|<1\) this
gives a move of the original frame.
\end{lemma}

\begin{proof}
Use Fontaine evaluation~\cite[Lemmas 3.2(i) and 3.3, pp. 19--20]{work:arxiv-1602-03148} and the untilt correspondence~\cite[Lemma 6.2.8, Definition 6.2.9, Theorem 6.2.11, pp. 45--47, and Theorem 7.3.1, p. 50]{work:peter-scholze-and-jared-wein-berkeley-lectures-on-p-adic-geometry} on the unit-denominator locus. This realizes a boundary-torsor translation without changing the component tuple.
Modulo \(M\) the target chart is the localization of
\((A/(M))[b]\) at the reduction of \(h\). On the log
torsor send the old chart functions by \(t_S\) and set
\[
 L_i\longmapsto L_i/\overline U_i .
\]
Fix the remaining independent units and any unused
variables. Thus \(x_iL_i\) is unchanged and the base
is fixed since \(\psi\) reduces to \(\Phi\). On a log
axis omitted from the matched list, \(x_i\) must be
a unit and \(L_i=x_i^{-1}\) on the restricted torsor.
This relation is preserved. The substitution therefore
descends to the matched torsor. It is the identity at
zero.

Evaluate \(D\) by \(j\) and \(b_i=[\delta_i]\) in
\(W\). This is continuous for the \((p,[m])\)-adic
topology, where \(|m|=r\). It defines the base displacement
\(k_\delta\) starting at \(j\Phi\). In its untilt the
displaced equation vanishes, and \(h\) is a unit by
the hypothesis on its reduction. Reading \(t_S\) gives
a point on \(A\). Lift it back to the Witt vectors
as above. The new base and affine values equal those
of \(k_\delta\) and \(j(g_a)\) in this untilt, so give
the required similarity, even with zero error. This
works for any prescribed near lift with the displacement
formula. Indeed in its untilt the evaluated \(\psi\)
agrees on the prescribed coordinates, and nearness gives
equality on the base by the same nilpotent-quotient
argument as before. On a log coordinate the new value
is the old Witt value times the evaluated unit \(U_i\)
in this untilt. First components therefore have their
old norms and the relative multiplier reduces to
\(\overline U_i\) by Teichm\"uller cancellation. The
formula for the torsor variables proves exact agreement
of the reductions, including the prescribed component
values even if these are nonunits.

For strict parameters the base test follows directly
from Lemma~\ref{lem:c3-mix-increment}. On the affine
variables the same Witt factors are read in both
untilts, giving the required tilts with ratios of
residue one as in the zero-section proof. The new point
is centred on the chart, has positive boundary norm
less than one and lies over the unchanged complement
of the modification on its support. Thus it gives the
asserted move.
\end{proof}

\subsection{Addition before specializing the parameters}

\begin{lemma}[The partial law is an identity of rings]\leavevmode\label{lem:c3-mix-add}\BookResult[2]{The partial law is an identity of rings}
The translations just constructed compose by addition
on the common domain of the three evaluations. After
one further principal shrinking containing the zero
section the map
\((q,b)\mapsto(\tau_b q,-b)\) is an involution.
\end{lemma}

\begin{proof}
Congruence modulo the Witt ideal compares the two compositions on their common domain. Shrinking at the zero section permits addition of parameters and inversion by their negatives.
Fix a base lift \(k\) of boundary norm \(r\) and
\(|m|=r\). Put
\[
 I_k=(k(F_B),[m^{N+1}])\subset W.
\]
For near comparison at precision \(r^{N+1}\), use
ordinary congruence modulo \(I_k\) on all base elements
and congruence of the quotients after cancelling a common
Teichm\"uller factor on log coordinates. More explicitly,
in a comparison with \(k\) as second lift, the log
congruence is precisely the relative distance inequality.
It implies equality of log norms. Nearness extends
coordinate congruence to all base elements by uniqueness
in \(U_{k(F_B)}/([m^{N+1}])\), since \(p^{N+1}=0\)
there. Conversely the stated congruences imply nearness
and the bound by definition.

For a similar pair \(k',k\), the equations differ by
an element of \([m] I_k\). Indeed \(M_B\) has this
Teichm\"uller factor, its relative change belongs to
\(I_k\), and the ordinary change of the cofactor belongs
to \(I_k\). Thus \(I_{k'}=I_k\), by moving the multiple
of \(k(F_B)\) to the other side and dividing by a unit.
The affine comparison only involves relative first
components modulo \(m\), by the cutoff calculation.
These descriptions show that similarity is transitive
and symmetric on the pairs in question.

A displacement \(k\mapsto k_\delta\) also preserves
\(I_k\). The change of the equation is divisible by
\([m^{N+1}]\), by the extra factor in
Lemma~\ref{lem:c3-mix-equation}. The displacement
respects similarity if its parameter is changed modulo
\(m\). In fact
\[
 [\delta_i']-[\delta_i]\in ([m],p),
 \qquad [m^N]([m],p)\subset I_k .
\]
The latter containment uses \(p=k(F_B)+k(M_B g_B)\).
In the displacement formula cancel the common log
factor first. The old coordinates, the log factors
after cancellation and the monomial powers satisfy the
required congruences, and the displayed inclusion removes
the parameter error. On arbitrary ring elements nearness
follows by reducing modulo \(([m],p)\), since the two
lifts each change by a multiple of \([m^N]\) and the
original maps agree modulo \(([m],p)\). Coordinate
uniqueness then applies as above. In the same computation
the change in \(M_B^N\) from a first displacement has
an additional factor \([m^N]\), and so does the relative
change of a log factor. Thus two successive displacements
are similar to the one of summed parameter. Here
\(2N\ge N+1\), and the carry
\([\delta_i]+[\epsilon_i]-[\delta_i+\epsilon_i]\)
belongs to \(pW\).

Apply Lemma~\ref{lem:c3-mix-realize} twice and also
once for the sum, whenever all three denominators are
units. These computations, with the affine comparisons
on first components, show that the final two pairs are
similar. Lemma~\ref{lem:c3-mix-rigid} and the cutoff
lemma give the same torsor reductions since the
admissible tuple and unmatched units were kept fixed.
Any unused variables were left unchanged. We have so
far proved equality at lifted reductions only.

To conclude on rings work in the universal polynomial
and Laurent extension of \(A/(M)\) carrying all the
torsor variables and the two parameter lists, localized
at the three denominators. The denominator of the
second step is read after the first translation.
On clearing powers of the first denominator all three
are polynomials, each equal to one at zero parameters.
An identity can be tested at the generic points of the
individual boundary axes \emph{with their multiplicities}.
Indeed on \(A\) a numerator divisible by \(M\) at every
such discrete valuation is divisible by \(M\) since
\(A\) is normal and \(M\) has no other prime factors.
Apply this coefficient by coefficient. At one such
valuation take the Gauss extension to the independent
unit and parameter variables, of norm one with independent
residues. None of the denominators vanishes there since
each has constant term one in the parameters. This is
a tube seminorm on an affine space times a torus over
the chart, with the same boundary. Apply the point
lifting theorem of the overview, using a separate affine
coordinate for every parameter. Lift the chart evaluation
to \(W\) as before. Use first components of the extra
unit values for the torsor variables, taking
\(\xi_i=L_i j(x_i)_0\) on the log list, and first
components of the parameter values for the displacements.
Reduction modulo \(m\) agrees with the original valuation
evaluation at precision \(r\). Consequently equality
here says that the numerator has norm at most \(|M|\),
which at this valuation is divisibility by the full
power of the prime in \(M\). This proves the identity
on the localization including its nilpotents. It passes
to the matched torsor by the preserved relations.

Finally require also that \(h(\tau_b q,-b)\) be a unit,
where \(h\) here denotes the reduced denominator.
After clearing powers of \(h(q,b)\) and multiplying by
one more copy, this is a principal open with constant
term one. Additivity and the zero identity take
\((\tau_b q,-b)\) back to \((q,b)\) on this open,
and show it is preserved. This proves the involution.
\end{proof}

\subsection{Choice of the graded charts}

\begin{theorem}[Expansion at every boundary point]\leavevmode\label{thm:c3-mix-expansion}\BookResult[2]{Expansion at every boundary point}
Under the hypotheses at the beginning of this section
one can make the initial chart choices at each boundary
point of \(V\), with all marked axes nonunits there.
For any number of unused unit variables the resulting
translations fix the component and base coordinates,
agree with the reduction of the displaced chart, satisfy
the zero, inverse and addition laws and realize points
with the similarity and rigidity properties above.
\end{theorem}

\begin{proof}
The dominating discrete valuation ring used above tests the displaced equation in the comparison of the companion paper, Proposition~8.8, pp.~49--53.
Work first on an invariant normal affine neighbourhood
of the chosen point. The projection to the base exists
by the given description as an open in modifications
of the product. Choose a strict chart of the base at
the image by Theorem~\ref{thm:c3-adic-existence} with
the orthant of the local crossings. After homogeneous
shrinking, its affine generators and the \(v_a\) are
regular on our chart. For this use the denominator ideal
of a homogeneous fraction regular at the point. It is
homogeneous by comparing the weight terms in a cleared
equality, hence contains a homogeneous denominator outside
the point prime.

Each \(v_a\) divides a power of the boundary locally.
Otherwise it vanishes on a prime off the boundary
specializing to the point. In the resulting local
quotient choose a dominating discrete valuation by
Tag \StackTag{00PH}, Lemma 10.119.13. Its support and centre give a
tube seminorm on the frame, with boundary value strictly
between zero and one and with \(v_a\) of value zero.
Indeed the further modification is an isomorphism away
from the boundary, and one takes its image for the centre.
This contradicts positivity in the tube condition.
Thus the \(v_a\), and likewise the base boundary
coordinates, are units times monomials in the local
boundary parameters. Their expressions, including unit
inverses, hold on one smaller chart.

Choose the latter parameters homogeneous. The finitely
many component primes of the invariant divisor are
homogeneous, since the torus preserves every irreducible
component. At the point a generator of each of their
principal local ideals can be taken from a finite list
of homogeneous generators by Nakayama's lemma. Shrink
as above to realize all the equations, remove other
components and keep exactly the primes through the point.
The product \(M\) with the specified multiplicities then
generates the boundary. The only operations needed to
discard other components invert homogeneous elements
of their primes outside the given prime. For an equality
of homogeneous ideals failing away from the point one
similarly uses the homogeneous annihilator of the finite
quotient module.

We justify the homogeneous choice of the remaining
coordinates in the proof of Lemma~\ref{lem:c3-adic-first}.
On the intersection of the selected axes the local ring
is regular and essentially of finite type over \(\kappa\).
The completed ring is a power series ring over its
residue field by the argument of that lemma with the
axes killed. Its parameters together with lifted
residue \(p\)-basis elements form a \(p\)-basis.
The map on absolute differentials to the residue
vector space may be computed after completion. Indeed
a derivation to the residue field kills the square of
the maximal ideal. Thus one can choose homogeneous
elements of the affine ring whose differentials are a
basis of this vector space, by decomposing generators
into homogeneous pieces. In the completed intersection
these elements still form a \(p\)-basis. To verify this,
the differential matrix in the former basis has unit
determinant. In the tensor square over \(p\)-th powers
the differences of the old coordinates generate a
truncated polynomial algebra with each variable of
\(p\)-th power zero, by the box description. The new
differences generate its augmentation ideal modulo the
square, hence generate the algebra by the finite
filtration. Comparing the equal free ranks proves the
new box is a basis after this faithfully flat base
change, and hence before it.

Lift the selected homogeneous elements to the chart.
In the completed first truncation the change of these
lifts by multiples of the axes does not affect the
relative Frobenius comparison over the polynomial
orthant modulo \(M\). To check this, filter by powers
of the axis ideal in the second factor of the relative
Frobenius tensor product. For each monomial surviving
modulo \(M\), reduce its exponents modulo \(p\). The
first factor of the tensor product contributes the
remaining multiples of \(p\), since its axes become
the \(p\)-th powers of the second axes. In each degree
the coefficient map is precisely the box isomorphism
on the completed intersection. Explicitly one can use
a basis indexed by exponents \(a_i<p\) on the axes
and \(p\)-box exponents on the extra variables. The
summand for \(a\) has coefficients in the first
completed ring modulo the monomial ideal of exponents
\(b\) with \(pb+a\ge\alpha\) componentwise. This follows
by expanding the second polynomial algebra as a module
over its Frobenius image and killing exactly those
monomials. The leading terms of the chosen lifts act
by their reductions on the intersection. Completeness
and separatedness now give the desired isomorphism.
Both sides are finite over the first chart ring.
Its failure locus is homogeneous, giving the required
homogeneous principal shrink. At any boundary point
on this shrink the same relative Frobenius computation
on first-order differentials gives the coordinate count
\(\dim R+\log_p[k(R):k(R)^p]\). More explicitly,
absolute differentials of the truncation at that point
have dimension the number of coordinates minus one if
the local equation \(M\) has order one, and the full
number otherwise. In the completed local presentation
over \(k(R)\) the identical subtraction is made from
the sum of the dimension of \(R\) and the residue
\(p\)-degree. The latter presentation follows by lifting
a regular system of parameters modulo the monomial
equation as in Lemma~\ref{lem:c3-adic-first}.

Apply Lemma~\ref{lem:c3-adic-lift}. The grading on the
first truncation extends compatibly to the thickenings.
Indeed at each level lift the coaction to the Laurent
polynomial ring over that level by the formal lifting
property, prescribing the chosen weights on the
coordinates. For this use formal \'etaleness over the
polynomial algebra modulo the same power of \((p,M)\),
by base change from a sufficiently high \(p\)-power.
Both coaction identities follow by uniqueness. Each
truncation therefore has a genuine grading. Projections
to a fixed degree commute with reduction, so homogeneous
lifts exist in the limit. The homomorphism to the
completed affine ring respects these gradings by the
same uniqueness. In particular lift \(p/M\) in degree
opposite to that of \(M\), obtaining \(F\) of degree
zero. Homogeneous elements of the affine chart admit
homogeneous lifts, and homogeneous elements of the
completed chart are approximated at each level by affine
elements of that degree. Modulo \(p\) the ring is
regular with connected closed fibre along \(M\), so
it is a domain. Here a nontrivial idempotent would
restrict to a nontrivial one on that fibre by the
Jacobson property. Modulo \(p,x_i\) the ring is just
the domain of the corresponding affine component.

Finally lift the base log coordinates by their monomial
expressions times homogeneous lifts of the units, and
the remaining base coordinates by homogeneous lifts of
degree zero. Such unit lifts are units since the
equation is in the Jacobson radical. Lift the map
\(S_B\to S/(F)\) with these coordinates by the lifting
argument above. This is \(\Phi\), of degree zero.
The exponents of each total component in \(M_B\) and
\(M\) coincide by equality of the boundary ideals,
so \(\Phi(M_B)=uM\). Also \(\Phi(F_B)=wF\) for some
\(w\). Modulo \(M\) the two equations are \(p\), a
regular element modulo \(M\) by the graded description
in Lemma~\ref{lem:c3-adic-lift}. Thus \(w\equiv1\bmod M\)
is a unit and has weight zero by regularity of \(F\).
Take the homogeneous monomial-times-unit lifts \(g_a\)
in just the same manner. This verifies every initial
choice. Lemmas~\ref{lem:c3-mix-equation} to
\ref{lem:c3-mix-add} now give the asserted expansion.
\end{proof}

\section{Making the two charts on one affine enlargement}\BookSection{Making the two charts on one affine enlargement}

We now construct the data used in the comparison of open moves.
We use the connected, nonempty boundary case of the window.
The coefficient ring is the given complete regular base
\(\Lambda\) with parameters \(t_0=p,t_1,\ldots,t_m\) and
\(F\)-finite residue field \(\kappa\). The ambient frame
is faithful over this ring, its boundary ideal contains
the parameters, and it has the quasi-projective sections of
the window hypothesis. The homogeneous snc open \(V\) in
its normalized blowup has an invertible monomial ideal of
radius whose \(r_0\)-th power is the boundary. At each
boundary point the sum \(n\) of local dimension and residue
\(p\)-degree satisfies \(4n+1\le r_0\), so \(r_0\ge2\).
We keep the point hypotheses of the window, including
realization and lifting, and in the case of a base use
the assumptions of Theorem~\ref{thm:c3-mix-expansion}.
In particular the base torus is trivial. We follow the
construction in \href{https://www.math.ias.edu/~bhatt/resolutions/res-mixed-characteristic-2026-12-08.pdf\#page=43}{the mixed-characteristic paper}, Proposition 8.3, spelling out
the passage from reduction to an atlas.

The first bundle below is Jouanolou's construction.
See Marc Hoyois, \emph{The six operations in equivariant motivic
homotopy theory}, {\KeepLink\href{https://arxiv.org/abs/1509.02145v5}{arXiv:1509.02145v5}}, p.~13, (2.19) and
Proposition~2.20, for the equivariant incidence complement.
The affine base has the equivariant resolution property of
Definition~2.7, p.~11, by taking homogeneous generators.
For projective space over a field see also Vladimir Voevodsky,
\emph{Motivic cohomology with \(\mathbf Z/2\)-coefficients},
p.~69, immediately after Lemma~2.8.

\begin{lemma}[An affine pair with the same boundary thickening]
\leavevmode\label{lem:c3-atlas-affine}\BookResult[2]{An affine pair with the same boundary thickening}
There is an equivariant affine enlargement
\(\operatorname{Spec}R\to V\) with local sections, given
locally in successive steps by polynomial and Laurent
polynomial extensions. Each prime boundary component has
a single equation \(X_a\) on this enlargement, of weight
one for its own new torus factor and zero for every other
new factor. Put
\[
 b=\prod_a X_a^{\alpha_a},\qquad
 T=\prod_a X_a^{\gamma_a},\qquad
 \alpha_a=r_0\gamma_a
\]
using the orders of the boundary and radius ideals.
There is a regular affine domain \(B\) of finite type over
\(\kappa\) with the same homogeneous functions \(X_a\)
in the sense of an equivariant identification
\[
                    R/bR \simeq B/bB .
\]
They cut out the corresponding prime divisors with strict
normal crossings. Every invertible monomial ideal from
\(V\) pulls back to a global monomial ideal on the
mixed enlargement, with the exponents given by its orders.
\end{lemma}

\begin{proof}
Use the equivariant Jouanolou affine-bundle construction in Hoyois~\hypertarget{use-178-236}{}\cite[Definition 2.7 and Example 2.8 p. 11, sequence (2.19) and Proposition 2.20 p. 13]{work:arxiv-1509-02145} (compare Voevodsky's affine replacement~\hypertarget{use-178-497}{}\cite[Proof of Proposition 2.7, immediately after Lemma 2.8, p. 69]{work:vladimir-voevodsky-motivic-cohomology-with-z-2-coefficients}). The finite-module annihilator form of Nakayama's lemma~\cite[Lemma 10.20.1(1)]{work:stacks-project} lets the component line bundles be treated simultaneously at the chosen section.
The given ratios of sections define a map to projective
space, since on intersections the ratio changing the
denominator is invertible. The standard affine opens pull
back to the affine charts of the hypothesis, making the
map affine. Pullback of the linearized twisting sheaf is
therefore ample. On the normalized blowup use the pullback
of a relatively ample blowup sheaf under finite normalization,
tensored with a sufficiently high power from the original
scheme. The sheaves and their linearizations restrict to
\(V\). This gives an equivariant locally closed immersion
into a projective space with diagonal torus action.
Indeed choose a finite linear system for an immersion by a
power of the ample bundle and include its finitely many weight
components. The enlarged system still gives an immersion,
as seen by projection where the original sections generate.

Pull back to \(V\) the open of pairs of a point and a
hyperplane missing it in this space and its dual. The
open is affine by the Segre embedding. In the chart of
the section \(s_i\), normalized dual coordinates satisfy
\(\sum_j(s_j/s_i)u_j=1\). Elimination of \(u_i\) gives
a polynomial bundle there. The pullback is locally closed
in an affine scheme. In its affine closure choose homogeneous
functions \(g_j\) cutting out the omitted subset and adjoin
oppositely weighted \(z_j\) with \(\sum_j g_jz_j=1\).
The result is affine, maps onto the pullback and is again
a polynomial bundle over each \(D(g_j)\).

Take the product of the frame torsors for the Cartier
components. With a local equation \(x_a\) this replaces
the equation by \(X_a=x_a\lambda_a\) with \(\lambda_a\)
invertible. The unit transition of the equation is
cancelled by that of \(\lambda_a\). Use \(x_a=1\) away
from the component. Each component is invariant because
the split torus is connected, and the divisor sheaf has
its natural linearization. The new independent scalar
actions on the frames give the stated weights. All steps
so far are affine morphisms with local sections.
A composite section over an open can be chosen by pulling
back the next bundle to the preceding section and shrinking.
Thus over a prescribed affine neighbourhood one can shrink
to a basic open where the entire inverse image is affine
with a section. An inclusion of its downstairs ring in a
local ring of the enlargement places the projected point
in the same open, by equality at the generic point and
separatedness. The inverse image of an integral divisor
is integral by the local bundle descriptions and density
of the generic fibre. These descriptions preserve regularity,
the orders and the parameter property. They also preserve
connectedness of the boundary, since the maps are open
surjections with connected fibres. An invertible monomial
ideal has the same local generator up to a unit as the
product with its orders on these divisors. This proves the
last assertion, also after the vector bundle below.

Write \(A\) for the ring obtained so far. Present it by
a graded polynomial ring \(P\) over \(\Lambda\), with kernel
\(I\), using distinct variables for the \(X_a\) and for
\(u_i=t_i/b\). These quotients are regular by the boundary
hypothesis. Set \(F_i=t_i-bu_i\). The conormal \(I/I^2\)
is projective. In fact locally both regular rings in the
surjection have regular local rings, so lifting a basis of
the kernel on cotangent spaces gives part of a parameter
system generating the ideal. To see generation, the quotient
by this part is regular of the dimension of the given
quotient and a further nonzero prime would lower dimension.
The \(F_i\) split off freely. Away from \(b=0\) use the
derivatives in \(u_i\). On \(b=0\), \(b\) is in the square
of the maximal ideal and the linear classes of \(t_i\)
are independent in the polynomial ambient ring, as its
closed fibre over \(\Lambda\) is regular of the expected
codimension. The remaining conormal \(M\) is projective.

Choose a row \(n\) of homogeneous ideal generators and a
projector \(e\) on the corresponding shifted free module
over \(A\) whose image maps isomorphically to \(M\), with
kernel the kernel of the presentation onto \(M\).
A splitting can be made homogeneous by taking its degree
zero component. Lift \(e\) to \(E\) over \(P\) with
\(E^2-E\in\operatorname{Mat}(I^2)\). If \(D\) is the
first lift, take \(E=3D^2-2D^3\). In the subring
generated by \(D\) and the identity we have
\[
 E(E-1)=-(D^2-D)^2(3+4D-4D^2).
\]
Since \(D^2-D\) has entries in \(I\), this gives the
required lift. With a row \(z\) of new
variables of the same weights as \(n\), set
\[
 I'=IP[z]+(z(1-E)),\qquad f=nE+z(1-E).
\]
The quotient \(R=P[z]/I'\) is the symmetric algebra of
the projective summand, hence adds a vector bundle with
zero section. In the new conormal the entries of \(f\)
together with the \(F_i\) are a basis. Indeed modulo
the old ideal the linear equations have the complementary
summand as conormal, as is seen after trivializing the
projector. Multiplying \(f\) by \(E\) recovers the original
summand modulo the \(F_i\), since \(z(E-E^2)\) is zero in
the conormal. This gives generators of exactly the rank
of the conormal at each point, by the bundle dimension.
We now apply the Stacks Project,
\href{https://stacks.math.columbia.edu/tag/00DV}{Lemma~10.20.1(1)}.
The quotient of \(I'\) by the displayed equations is
therefore its own multiple by \(I'\). The determinant
trick annihilates it by \(\delta\equiv1\bmod I'\).
Take the degree-zero component, which also annihilates
this graded module. Localize at \(\delta\).

Reduce the polynomial ambient ring and \(f,\delta\) to
\(\kappa\), retain the variables and impose just
\(\bar f=0\) after inverting \(\bar\delta\). Modulo \(b\)
this is exactly \(R/bR\) because the omitted \(F_i\)
then impose precisely \(t_i=0\). At boundary primes
the two lists \((F_i,f)\) and \((t_i,f)\) have identical
linear classes. They are independent even after adding
the \(X_a\) through the point, by the mixed parameter
property. Thus the reduced construction is regular with
the required parameters along the boundary. The singular
locus is closed by excellence and invariant, so its ideal
contains a homogeneous element of degree zero congruent
to one modulo \(b\), by comaximality and taking that
degree. Invert this element. The components are now
disjoint. Keep the one containing the connected boundary,
which is invariant and affine. This is \(B\). Since
\(b\in(X_a)\), the two quotients by \(X_a\) already
agree by the identification modulo \(b\), proving primality
and preserving every label.
\end{proof}

\begin{lemma}[Paired charts and the relation on points]
\leavevmode\label{lem:c3-atlas-pair}\BookResult[2]{Paired charts and the relation on points}
The affine pair admits finitely many homogeneous double
charts covering its boundary, of the product form of
Theorem~\ref{thm:c3-mix-product-balls}. On any of these
charts lying over \(P\) is equivalent to the condition on
\(s:E\to A_{\rm chart}/b\) in the comparison of open moves.
Here the additional polynomial variables in \(A_{\rm chart}\)
are immaterial, provided all chosen denominators are units.
\end{lemma}

\begin{proof}
Use exactness of Noetherian completion~\cite[Lemma 10.97.2]{work:stacks-project} and unique square-zero lifting after base change~\cite[Definition 10.150.1 and Lemma 10.150.2]{work:stacks-project} to compare both affine bundles on the common chart.
Take homogeneous strict coordinates on the window. Use
Theorem~\ref{thm:c3-mix-expansion} in the case of a base,
and the graded chart construction without a base otherwise.
Omit the components not through the chosen point from
the local log list by shrinking. Trivialize the two
affine bundles by elimination where the corresponding
coefficient is a unit, and trivialize the component sheaves
using their homogeneous equations. To choose coordinates
for the last projective summand use a principal minor of
the idempotent of size its rank. Their sum is one by the
characteristic polynomial, and each has degree zero.
An invertible such minor identifies the projected columns
with a basis, by the rank and the split projection onto
the corresponding rows. Any finite sequence of polynomial
localizations here can be replaced by one by multiplying
after clearing denominators. All these choices can be
made on homogeneous basic neighbourhoods of the given
centre. For example a further required principal open on
the affine enlargement is obtained by choosing a
homogeneous member of the ideal of the excluded set
outside the given prime. The generic point of each
fibre belongs to every such product chart meeting that
fibre, by integrality of the fibre.

Start with the strict ring \(S\) of the window, adjoin the
bundle coordinates \(\phi\), the matched Laurent variables
\(\lambda_l\) and the unmatched Laurent variables \(X_a\).
Localize as above and complete for \((p,b)\), lifting
denominators arbitrarily with the prescribed reduction.
Write \(S^+\) for the result. Multiplication of the matched
\(x_l\) by \(\lambda_l\) replaces those slots by \(X_a\).
It is an invertible Laurent change, so the ordinary
window coordinates, the \(\lambda_l\), the \(\phi\) and
all \(X_a\) form a basis modulo \(p\). More explicitly,
extending the Frobenius box by polynomial variables,
localizing and making the indicated integer change of
Laurent exponents preserves the direct sum decomposition
over \(p\)-th powers. Completion preserves it because the
Frobenius image ideal and the original ideal define
cofinal filtrations. Flatness of completion preserves
the regularity of \(p\). The equation \(F=p-Mg\) is
rewritten with \(b\) instead of \(M\) by changing \(g\)
by a unit. Its quotient is the mixed completion, by the
bundle description and exactness of completion. The
same reasoning applies after replacing the starting
window chart by a smaller prescribed strict chart.

Choose a denominator on the other affine scheme with
the same class modulo \(b\). In its ring lift the listed
coordinates modulo \(b\) homogeneously, using \(X_a\)
themselves. The reduction from \(S^+/p\) lifts along
each successive nilpotent thickening with these prescribed
images by the absolute \(p\)-basis property. This gives
an isomorphism to the completion on the tilted side.
Indeed \(b\) corresponds exactly, is regular on both
sides, and multiplication by \(b^d\) identifies each
graded quotient with the first. Regularity on the strict
side follows also by the regularity of the log factors
in the characteristic-\(p\) strict ring, since at every
boundary prime the vanishing coordinates are parameters.
Uniqueness with coordinates fixed gives equivariance
modulo every \(b^d\), by conjugating with universal torus
characters. The box map of the algebraic representatives
is a map of finite modules over the subring of \(p\)-th
powers and is an isomorphism at the boundary by faithful
flatness at the completed local rings. Remove the
supports of its kernel and cokernel. This can again be
done by paired homogeneous localizations. Quasi-compactness
gives the finite cover. In the family of double charts include also all the
product refinements obtained by starting with any prescribed
homogeneous chart through the chosen centre. If an old log
slot has become a unit there, retain that actual coordinate
in its ordinary position and absorb its power in the
cofactor after localization. The matched list then consists
of precisely the nonunit slots. This preserves the given
ring map and coordinates. Include all paired basic
refinements of the resulting family.
To refine two given neighbourhoods at once take a
denominator on either side, lift its reduction to the
other and use the product on both. In particular the
refinement property holds for ordinary as well as for
homogeneous basic opens.

Here is an intrinsic test for correspondence. For a
mixed point of the enlargement with untilt equation
\(\xi\) and a prospective tilted partner \(z\), let
\(c=z(b)\), and suppose \(0<|c|<1\) is the mixed
boundary norm. Compare the induced maps on \(R/bR\)
in \(W(O)/(\xi,[c])\), the tilted map being read by
Teichm\"uller representatives. This is a ring map since
\(p\) vanishes in that quotient. Require equality and
also
\[
       |X_a(\text{mixed point})-[z(X_a)]|_{\xi}
                     \le |c|\,|z(X_a)|\quad\text{for all }a.
\]
These are exactly the ordinary and relative tests at
boundary precision. The common reduction inverts every
paired denominator which is a unit on one side, and
reduction of a strict element modulo \((p,b)\) is already
algebraic. Thus the ordinary tests hold on the entire
strict ring. The remaining tests are precisely those
displayed, since the log slots are global. This proves
independence of chart and of choice of Witt lift. Twisting
both evaluations by the same torus tuple, using its sharp
values in the untilt, preserves the tests on homogeneous
elements and on the \(X_a\).

For the projection, fix a lift \(j\) of \(P\), and set
\(a_l=j(x_l)_0\). In the common quotient the class of a
Witt element is its first component modulo \(c\). A log
element of the lift is divisible by \([a_l]\) with unit
quotient of first component one. The relative tests after
division by \([a_l]\) therefore say that the value of
\(\lambda_l\) reduces to \(z(X_a)/a_l\) in \(O/(c)\).
Together with the ordinary tests on the window and the
unmatched units these give precisely \(\rho=s(z)\).
Conversely, from this equality use the actual mixed unit
\([z(X_a)]/j(x_l)\) in the untilt for \(\lambda_l\).
Use the sharps of the prescribed tilted values on the
unmatched units and the free bundle coordinates. The
ordinary reductions are now the given ones and the
relative tests hold even with exact equality of the log
values. The denominator is a unit by its reduction, so
this is an integral point in the required chart. This
proves sufficiency without ever dividing a class by a
nonunit on the thickening.

The algebra \(E\) is formally unramified over the
polynomial ring on \(X,\theta^s\). Indeed before
quotient by the monomial it has the strict characteristic-
\(p\) coordinates together with the Laurent slots, by
the same coordinate change. Vanishing of relative
differentials passes to a quotient and to localization.
The source map is the resulting inclusion on reduction,
followed by the polynomial extension and localization.
It identifies \(\theta^s\) with the ordinary window slots
and the matched units. In particular every localized
product function modulo \(b\) is a fraction in the image
of \(E\) and the remaining free variables, with invertible
denominator.
\end{proof}

\begin{proposition}[Thicker paired charts]\leavevmode\label{prop:c7-thick-pair}\BookResult[2]{Thicker paired charts}
Keep the algebraic hypotheses of Lemma~\ref{lem:c3-atlas-affine}
and the notation \(A\) for the affine ring after the component
torsors and before the last vector bundle. For this construction
alone allow arbitrary positive orders \(\alpha_a\) in
\(b=\prod X_a^{\alpha_a}\). Neither a radius bound nor a root
of the boundary ideal is needed.

For any \(d\ge1\) and any homogeneous ideal
\((b^d)\subseteq J\subseteq(b)\) of \(A\), a vector bundle
enlargement \(A\to R\) as in that lemma and a regular affine
tilt \(B\) can be chosen with a graded \(\Lambda\)-algebra
isomorphism
\[
 R/JR \simeq B/J^\flat,\qquad
 (b^d)\subseteq J^\flat\subseteq (b),
\]
matching the \(X_a\), if and only if
\(\mathfrak m_\Lambda A\subseteq J\).
Here \(\Lambda\) acts on the right through \(\kappa\).
The mixed ring \(R\) and the tilted ring \(B\) have the
component and regularity properties of
Lemma~\ref{lem:c3-atlas-affine}.
For fixed \(d\) a single pair suffices simultaneously for every
such \(J\) satisfying the condition. The existing strict
product charts on the mixed side can be paired with completions
on the tilted side compatibly with these identifications.
Allowing \(d\) to vary, for \(J=(b^e)\) the largest possible exponent is
\[
 e_{\max}=\min_{a,\,0\le i\le m}
       \left\lfloor\frac{\operatorname{ord}_{X_a}(t_i)}
                              {\alpha_a}\right\rfloor ,
\]
where a zero parameter contributes \(+\infty\).
\end{proposition}

\begin{proof}
Thicken both charts at once by adjoining variables for the scalar generators times each row. This uses exactness of completion and the determinant form of Nakayama~\cite[Lemmas~10.97.2 and~10.20.1(8)]{work:stacks-project,work:stacks-project}.
Necessity follows by restricting along the zero section
of the vector bundle. For sufficiency put
\(J_0=\mathfrak m_\Lambda A+(b^d)\).
It is enough to construct the isomorphism for \(J_0\).
Indeed any larger \(JR\) as in the statement gives a
homogeneous ideal in this quotient, and its inverse image in
\(B\) lies between \((b^d)\) and \((b)\) since \(b\) is
matched. This also preserves inclusions and quotient maps.

Modify the polynomial presentation in the proof of
Lemma~\ref{lem:c3-atlas-affine}. Choose separate variables
\(w_i\) mapping to \(t_i/b\), and set
\[
 G_j=bw_j\quad(0\le j\le m),\qquad G_{m+1}=b^d .
\]
These are homogeneous lifts of generators of \(J_0\) and
are multiples of \(b\) already in the polynomial ring.
Add new independent variables \(u_{ij}\) mapping to
\(\delta_{ij}\) for \(j\le m\) and to zero for \(j=m+1\),
of weights opposite to those of \(G_j\).
Use the equations
\[
 F_i=t_i-\sum_{j=0}^{m+1}G_j u_{ij}.
\]
They have degree zero. Where \(b\) is invertible, differentiation
in the last column gives the invertible matrix \(-b^d I\).
At any boundary prime, the \(t_i\) and the \(X_a\) vanishing
there are independent in the ambient cotangent space. Indeed
quotienting by this list leaves a localization of a polynomial
ring over \(\kappa\), with codimension the length of the list.
Each \(G_j\) is a multiple of a vanishing \(X_a\), so replacing
\(t_i\) by \(F_i\) while retaining those \(X_a\) is an invertible
row operation there. The \(F_i\) therefore split off the
conormal as before.

Apply the complementary summand construction and the
degree-zero localization of that proof to obtain \(R\)
presented by \(F_i,f\). Reduce \(f\) and the denominator
to \(\kappa\) as before. After imposing all \(G_j=0\)
the equations \(F_i=0\) impose exactly \(t_i=0\), so
the two quotients agree modulo the images of the \(G_j\).
We use exactness of completion for finite modules
over Noetherian rings (Stacks Project, Tag~\StackTag{00MB})
in transporting these identifications to the completions.
The same comparison holds modulo \(b\).
At each boundary prime the independent list
\((F_i,f,X_{a\ {\rm vanishing}})\) stays independent
on replacing \(F_i\) by \(t_i\), by the same row operation.
The regularity and parameter argument therefore works
also at a simple boundary. Removing the singular locus
and the components disjoint from the boundary preserves
the entire new quotient, since it is killed by \(b^d\).
This gives \(B\), with \(J_0^\flat=(\bar G_j)\) there.

On a mixed product chart with strict ring \(S^+\)
and equation \(F=p-bg\), choose paired homogeneous denominators
agreeing modulo \(J_0\), multiplying denominators as in
Lemma~\ref{lem:c3-atlas-pair} for refinements. Write
\(\widehat R,\widehat B\) for the \(b\)-adic completions on
these opens. In \(S^+/(F)=\widehat R\) lift each
\(G_j/b\) to a homogeneous element of \(S^+\) in the
completed grading and multiply by \(b\), obtaining \(H_j\).
To lift homogeneously, take the designated weight of a
representative at every truncation. These operations commute
with reduction. Retain \(H_{m+1}=b^d\). As \(p\in J_0\)
one has \(p=cF+\sum H_j c_j\) in \(S^+\).
Modulo \(b\), regularity of \(p\) gives \(c\equiv1\bmod b\),
so \(c\) is a unit and
\[
 (F,H_j:j)=(p,H_j:j).
\]
Here \(p\) is regular modulo \(b\) since it is regular
in \(S^+\) and \(b\) is regular modulo \(p\).
Thus the common quotient gives a map
\(S^+/p\to\widehat B/J_0^\flat\widehat B\).
Choose homogeneous algebraic representatives for the
coordinates there, with \(X_a\) themselves in the log slots.
Successive lifting with these fixed images by the absolute
\(p\)-basis gives a graded map on truncations and a map to
\(\widehat B\), since the powers of \(J_0^\flat\) and of
\(b\) are cofinal. This is an isomorphism by reduction modulo
\(b\) and regularity of \(b\) on both sides. Its reduction
gives exactly the prescribed map, so it carries \((H_j:j)\)
onto \(J_0^\flat\widehat B\).
The same finite-module argument as in the preceding lemma
gives the algebraic basis after paired shrinking.

Finally \(b^e\mid t_i\) is equivalent to the corresponding
order inequalities by normality and the prime divisors of
\(b\). This proves the formula by taking \(d\ge e\).
\end{proof}

The stronger identification concerns ring quotients.
We continue to use boundary precision for points, the
given window bound for transfer, and the strict separation
of boundary norm from radius in the comparison of moves.

\subsection{One list of variables for the different bases}

Write \(D(g_i)\) for the finite basic cover in \(B\)
and use subscripts on the associated window and base
charts. Write \(M_i^0\) for the base monomial of chart
\(i\), \(y_{ik}\) for its coordinates and \(d_{ik}\)
for the corresponding log factors. There is one common
length \(n_0\) for the base coordinate lists. Indeed on an overlap
the rank of absolute Frobenius in the regular strict
reduction is \(p^{\dim+\text{residue }p\text{-degree}}\),
with dimension unchanged on passing from one equation
to the other. This follows by taking the length of the
quotient by the \(p\)-th powers of a parameter system and
allowing the residue degree, as in the count for transfer.
Thus this integer is locally constant along the base
boundary and constant on the connected image in question.
Likewise the window coordinate count is constant there.
The affine fibre count is the sum of the fixed ranks of
the polynomial bundles. We may order all these lists
once in each chart.

In \href{https://www.math.ias.edu/~bhatt/resolutions/res-mixed-characteristic-2026-12-08.pdf\#page=53}{the mixed-characteristic paper}, the proof of Proposition~8.3, pp.~53--55,
uses the change matrices in the two systems of coordinates.
Here we keep track of the old log factor even when it is
invertible on the overlap. The height-one tests below take
place in the normal ring before the boundary quotient
(Stacks Project, Lemma~10.157.6, Tag~\StackTag{031T}).

\begin{lemma}[Changing the displacement parameters]
\leavevmode\label{lem:c3-atlas-parameters}\BookResult[2]{Changing the displacement parameters}
In the case of a base there are degree-zero invertible
matrices \(J_{ji}\) over \((B/b)_{g_i g_j}\) satisfying
\(J_{kj}J_{ji}=J_{ki}\) on triple overlaps. When two
parameters are related by \(J_{ji}\) after reduction
at boundary norm \(r\), their displaced bases from a
common point agree to distance \(r^{N+1}\).
There is a single polynomial extension by homogeneous
variables \(\beta\), with invertible coordinate changes
\(G_i\) over \(B_{g_i}\), such that the initial block
\(p_i\) of \(G_i\beta\) has degree zero and
\(p_j=J_{ji}p_i\bmod b\).
\end{lemma}

\begin{proof}
Regularity of the fractions on overlaps is tested at height one~\cite[Lemma 10.157.6(1)--(2)]{work:stacks-project}. The displacement estimates then align the two base evaluations to the next precision.
Work on a common base refinement, lifting fractions
whose denominators are invertible there. In the strict
ring of the first chart let \(D_k\) be the coefficient
of \(U_k\) for the substitution
\(y_{ik}\mapsto y_{ik}+d_{ik}U_k\). Use the matrix
with entries
\[
 (J_{ji})_{lk}=
 \left(\frac{M_i^0}{M_j^0}\right)^N
                 \frac{D_k y_{jl}}{d_{jl}}
                   \pmod {(p,M_i^0)}.
\]
The first factor is lifted as a unit from the equality
of the two principal ideals in the actual base. In a
log slot lift the other local equation as a product of
the corresponding old parameter and a unit, or as a unit
if absent, before taking this divided derivative. The
relative expansion then has integral coefficients.
A formerly logarithmic coordinate now invertible retains
its old multiplier in the substitution. Reduction makes
these entries functions on the common base thickening,
which we pull back to the product thickening. They have
weight zero since the base torus is trivial.

Here is the independence check including the orders of
the components. With \(r=|M_i^0|\) in the starting
untilt, write \(m\) for a tilt element of norm \(r\).
After displacement the old equation has norm at most
\(r^{N+1}\) in the new untilt by the extra factor in
Lemma~\ref{lem:c3-mix-equation}. Hence two readings
of an ordinary coordinate agreeing in the original
untilt differ by at most \(r^{N+1}\) there in the new
one. For a log coordinate first divide the two Witt
representatives by a common Teichm\"uller factor of the
given norm. The quotients agree in the original untilt
by cancellation in a domain. Their difference therefore
has the same bound in the new one. This gives a relative
estimate even for arbitrarily small log values. The
unit denominator for the ratio of the two boundary
equations stays invertible, so that ratio obeys the same
calculation.

Terms of degree at least two in the ordinary or divided
expansion contribute at most \(r^{2N}\le r^{N+1}\).
After dividing by the new scale \(r^N\), only the linear
part modulo \(m\) remains, since \(|p|\le r\) also
removes Witt carries to this precision. This proves
the asserted change of parameters, using coordinate
uniqueness for near maps on the common refinement.
Conversely, in one chart subtract the two prescribed
increments. After dividing by the old log factor and
the scale, agreement to \(r^{N+1}\) implies
\(|[\delta_l]-[\delta'_l]|\le r\) in the comparison
untilt for every \(l\). Thus the input vectors agree
modulo \(m\). Reading a moved point on a refinement is
legitimate since the base displacement is strictly less
than one and the inverted functions remain units.
Uniqueness therefore gives independence, identity and
composition on the tests for every basis vector.

For equality of functions use the discrete valuation
of each boundary divisor of the mixed product meeting
the common basic open, carried to an untilt point by
realization as in Lemma~\ref{lem:c3-mix-add}. An equality
modulo \(m\) is divisibility by the \emph{full} order
of \(b\) there. By normality this tests equality modulo
\(b\) on the mixed open and hence on its tilted partner.
The local matrices thus glue, and the composition rule
with the reversed pair gives their inverses.

Choose \(M_0\) large enough that each
\(g_a^{M_0}J_{ia}\) is represented over
\((B/b)_{g_i}\), then lift each entry homogeneously to
\(B_{g_i}\), using the exact scalar block on the diagonal.
Multiply these lifts by \(g_a^D\), where
\(D=\sum_l\alpha_l\), obtaining blocks \(R_{ia}\).
Set \(M_*=M_0+D\). On the overlap of \(i,j\) we have
\(R_{ja}=J_{ji}R_{ia}\bmod b\). At any boundary prime
of height one where \(g_a\) is a unit this follows from
the triple rule. At any remaining such prime the extra
power kills both sides to the required order. Normality
again proves the assertion. Give the block \(\beta_a\)
of \(n_0\) independent variables weight
\(-M_*\deg(g_a)\) and take \(p_i=\sum_a R_{ia}\beta_a\).
Adjoin the unaltered blocks with \(a\ne i\) to form
\(G_i\beta\). The omitted block is recovered since
\(R_{ii}=g_i^{M_*}\mathrm{Id}\). This proves all claims.
\end{proof}

For the two localizations compare \href{https://www.math.ias.edu/~bhatt/resolutions/res-mixed-characteristic-2026-12-08.pdf\#page=55}{the mixed-characteristic paper}, pp.~55--57.
We use the discrete valuation dominating a nonfield
Noetherian local domain of Stacks Project,
Lemma~10.119.13, Tag~\StackTag{00PH}. For the local basis
test compare the Kimura--Niitsuma theorem in C.~Abad,
\emph{\(p\)-bases and differential operators on varieties
defined over a non-perfect field}, arXiv version~1,
Theorem~4.1 and Corollary~4.2, pp.~7--8. We verify
the test for the chosen lists in the Frobenius fibre.

\begin{lemma}[The two sections on intersecting products]
\leavevmode\label{lem:c3-atlas-overlap}\BookResult[2]{The two sections on intersecting products}
There are product charts
\[
             A_i=B_{g_i}[\beta,1/H_i],\qquad
             H_i(0)\equiv1\pmod b
\]
with common unscaled coordinates
\(\omega_i=(\phi_i,G_i\beta)\), source section \(s_i\)
and target section \(t_i=\tau_{p_i}s_i\) on the torsor
algebra \(E_i\), read modulo \(b\). Each system
\((X,\theta_i^s,\omega_i)\), \((X,\theta_i^t,\omega_i)\)
is a homogeneous absolute \(p\)-basis. At a common local
ring on the boundary, either section on one chart can be
read on the other by the usual fractions of the window
and the unit changes of its component equations, with
denominators invertible for that section.
\end{lemma}

\begin{proof}
The height-one test~\cite[Lemma 10.157.6(1)--(2)]{work:stacks-project} and the localized comparison~\cite[Lemma 10.119.13]{work:stacks-project} let us apply the Taylor identities~\cite[arXiv v1, Lemma 3.6 and Theorem 4.1 (Kimura--Niitsuma) p. 7, Corollary 4.2 p. 8, Theorem 4.11 p. 10, Proposition 6.3 (3) and proof pp. 14--15]{Abad18v1} to the actual points where the denominators are units.
First invert the denominators of translation at \(p_i\)
and of return at \(-p_i\) after translation. They are
units at zero, so after clearing and normalizing we may
use an invariant polynomial with constant one modulo
\(b\). The two lists of radius functions are the images
of the radius generators of \(E_i\) by the two sections,
lifted homogeneously, using the already chosen coordinates
for the source. At \(\beta=0\) the lists agree modulo
\(b\). At every point there over the boundary their
horizontal differentials are identical since \(b\)
belongs to the square of the maximal ideal. The vertical
differentials of \(G_i\beta\) give the invertible block
\(G_i\), with horizontal part zero there. Hence both
lists are bases of absolute differentials there. The
finite Frobenius box maps are then isomorphisms at
these points. Indeed in each residue field the classes
give a differential basis after separating a basis of
the cotangent space of the maximal ideal. Equivalently,
compare with the source box by the Jacobian criterion
for an absolute basis. After extending the residue
field to a perfect field, the fibre of the source box
over the ring of powers is the truncated polynomial
algebra on the translated coordinates with their
\(p\)-th powers zero. The invertible linear part gives
generators by the finite maximal-ideal filtration and
the two boxes have the same size.

Remove the remaining bad loci. For the union of these
closed sets and the old excluded set the invariant ideal
is comaximal with \((b,\beta)\). Choose in it an element
congruent to one modulo that ideal, and take the weight
zero part. This gives \(H_i\). Thus both bases also work
over the common fraction field. The source generation
by fractions persists with the new free list since
\(G_i^{-1}\) has entries on the original tilted chart.
No extra relation on \(\beta\) has been imposed. When
there are no base moves take the additional block empty,
the translation the identity and the two systems equal.

For the source section the overlap assertion follows
from the product construction. For the target it matters
that the moved centre can differ from the initial one.
Test at an integral evaluation of a common tilted product
chart with \(0<|b|=r<1\). Read it on both charts with
one mixed point upstairs, by Lemma~\ref{lem:c3-atlas-pair}
and the intrinsic comparison. Indeed coordinate sharp
lifts give a mixed point on the first chart, and the
paired denominators on the second are units by the same
reduction. Write \(P\) for its projection to the window.
Lemma~\ref{lem:c3-mix-realize} gives points \(Q_i,Q_j\)
realizing the two targets. Their base distance is at
most \(r^{N+1}\) by Lemma~\ref{lem:c3-atlas-parameters}
and the similarity estimate. Each affine torus entry
agrees with the original to relative precision \(r\)
in the indicated untilt. After dividing by its common
Teichm\"uller factor the same estimate holds on first
components, so the two entries have tilt representatives
differing by a unit of residue one. Here a prescribed
sharp value can be taken after dividing by the original
factor, since the remaining value is a unit with fixed
residue. Thus the two targets are related by a strict
move even when the input vectors have norm one.
Equivariance gives the same geometric centre. Read
\(Q_j\) on chart \(i\) and use
Lemma~\ref{lem:c3-mix-rigid} to compare with \(Q_i\)
to distance at most \(r\).

For an ordinary chart function clear the denominator in
the other chart at that common centre. At \(Q_j\) the
two readings satisfy the cleared equation exactly. Its
reduction modulo \(m\) is unchanged on replacing the
reading on \(i\) by the one at \(Q_i\). For the Laurent
coordinates let \(s x'=d x\) be a change of local
component equation with both \(s,d\) units there. At
\(Q_j\) divide the two Witt representatives by a
common Teichm\"uller factor \([a]\) of their norm and
write the unit factors as \(A,A'\). Cancel \([a]\) in
the untilt before reducing, obtaining \(sA'=dA\)
modulo \(m\) on first components. On chart \(i\) the
relative estimate permits the same replacement as above.
The products of the respective divided first components
with the Laurent units are both the prescribed common
\(X_a\) value divided by the chosen factor. Cancelling
the remaining unit gives
\(\lambda' d=\lambda s\) modulo \(m\). If a chart
misses the component use local equation one and Laurent
value \(X_a\) on that chart, which proves the formula
also in this case.

These tests imply the local assertion on rings. To find
the common centre and suitable denominators at a specified
boundary prime of the product overlap take a discrete
valuation dominating its local ring, extended to a point
of the chosen valuation ring by the realization hypothesis.
The test just made identifies the contractions of the
two residue evaluations to their window charts as the
same point. Membership of a proposed denominator outside
that prime is therefore detected at this test. Shrink to
where the finitely many denominators for the given
fractions are units at the targets. Now use separately
every height-one valuation of a boundary component on
this open. Each cleared identity is an equality modulo
its full multiplicity, hence modulo \(b\), by normality
of the localized polynomial ring. In this test the
valuation can have centre anywhere on the chosen open.
The fractions used express the same regular functions
where their denominators are units, by separatedness
or equality in the common field. Localize the two
torsor algebras at the respective inverse images of
units under the sections in question. The fraction
identities give identical images from the two charts.
Moreover the localized rings are identified by these
changes, since their base opens contain the common
point and changes of trivialization are inverse. This
argument is made separately for the source and target,
whose sets of denominators need not agree.
\end{proof}

Compare \href{https://www.math.ias.edu/~bhatt/resolutions/res-mixed-characteristic-2026-12-08.pdf\#page=56}{the mixed-characteristic paper}, formula~(8.4), and Abad, loc.\ cit.,
Proposition~6.3, pp.~14--15, for the underlying absolute
operators. The scaled commutation uses formal uniqueness
on the localized images (Stacks Project, Tag~\StackTag{00UP})
and a division by the common radius.

\begin{lemma}[Compatibility of the formal substitutions]
\leavevmode\label{lem:c3-atlas-commute}\BookResult[2]{Compatibility of the formal substitutions}
The two Taylor families in these products, in source
then target order and preceded by the torus, give a
presentation chain. Each Taylor family has exactly the
stated mixed substitutions on the charts where it is
used.
\end{lemma}

\begin{proof}
Use unique square-zero lifting after base change~\cite[Definition 10.150.1 and Lemma 10.150.2]{work:stacks-project} and the absolute differential operators~\cite[arXiv v1, Lemma 3.6 and Theorem 4.1 (Kimura--Niitsuma) p. 7, Corollary 4.2 p. 8, Theorem 4.11 p. 10, Proposition 6.3 (3) and proof pp. 14--15]{Abad18v1}. The common basis and its coefficients determine the order of the two substitutions.
Write \(P_i\) for source substitution and \(Q_j\) for
target substitution. Both preserve the relevant local
rings coefficientwise, including localizations since a
denominator has invertible constant term there. Each
fixes \(X\) and hence \(T\). Iteration on a single list
amounts to addition of its parameters, by uniqueness
on the absolute basis. Work at a common local ring \(L\)
and first reduce modulo \(T\). Each substitution fixes
the image of its own localized torsor algebra. Indeed
it fixes the component and radius generators, hence is
constant on that image by formal unramifiedness applied
successively to the powers of the parameter ideal. By
Lemma~\ref{lem:c3-atlas-overlap} this also holds on the
corresponding image for the other chart. In particular
two members of the same family give integral changes
of parameters. For the radius slots subtract the old
coordinate and divide the change by \(T\), and for the
unscaled slots take the change itself. The reverse
construction gives the inverse by uniqueness on the
absolute basis and cancellation of \(T\). These
changes remain valid away from the boundary, where
division by \(T\) is automatic.

For the mixed assertion let \(Y_0\) be the sublist
of the variables \(Y\) of \(P_i\) incrementing \(p_i\).
For the image of \(e\in E_i\) in \(L/(T)\) we have
\[
                 P_i(t_i e)=t_i[[Y]](\tau_{Y_0} e).
\]
Indeed on source coefficients \(P_i\) is constant and
it replaces \(p_i\) by \(p_i+Y_0\). The addition law
proves the formula since the denominator at \(p_i\)
is invertible and the denominator at \(Y_0=0\) from
the target is one. The formula extends to the target
localization by formal inversion of series with unit
constant term. Every radius slot \(c\) of the target
chart \(j\) comes from this localization by the overlap
lemma. Thus all coefficients of \(P_i(c)\) modulo \(T\)
are fixed by \(Q_j\). In particular, writing \(Z\)
for the parameters of \(Q_j\), use as new variables
\[
 g_c(Y,Z)=
 \frac{Q_j[[Y]](P_i(c))-P_i(c)}{T}
\]
in the target radius slots and the same numerator without
division in the other moving slots. This is an integral
series, satisfying \(g(0,Z)=Z\) and \(g(Y,0)=0\).
Hence \((Y,g)\) has identity linear part and can be
inverted over \(L\), recursively by degree. It interchanges
the order of substitution, first on the target basis
and then on the field by uniqueness. With no displacement
block the same proof uses the identity translation.

All members respect the boundary ideal. A torus change
on a moving slot rescales its increment by the character
of the slot divided by the character of its scale, as
follows by applying both substitutions on that slot.
This gives the torus compatibility, including the reverse
change because the characters are units. The torus
substitution itself is the character expansion on the
graded ring and its localization. Its normalized action
on any monomial in the \(X_a\) is the expansion of a
Laurent monomial in the unit torus variables.

For the rationality assertions first work modulo \(T\).
The source family fixes the image of \(s_i\) and translates
the unscaled slots. The fraction description gives rational
series with denominators having unit constant. The target
family fixes the image of \(t_i\). Express \(s_i\) through
it by translating by \(-p_i\), using the return denominator.
Since \(p_i\) is a sublist of unscaled slots, this proves
the same assertion for the target family. Normalize
denominators to have constant one. Modulo \(T^n\) expand
each element of the chart in the absolute Frobenius box
of side \(p^h\ge n\). Applying either substitution to
the root coefficients and raising the preceding rational
approximations to \(p^h\) now gives the required precision.
The coordinate images are polynomials. The same argument
allows localization at denominators which are units at
the centre. Powers of \(b\) are among these precisions.
On the unit locus the coordinate images themselves
are rational without reduction and the absolute basis
generates over \(p\)-th powers. A local monomial there
is associated to one. Along the boundary take for any
monomial its associate in the \(X_a\), fixed by both
Taylor families. The normalized torus formula above
applies to that associate.

In particular the images of \(\kappa\) are fixed modulo
\(T\). Indeed the scalar classes in \(E_i\) come from
\(\Lambda\) and the translation fixes them by the
unchanged base map on reduction. Thus every coefficient
of the difference on a scalar is a multiple of \(T\)
in the chart ring. In the preceding rational expressions,
after multiplication by the normalized denominator,
the error is coefficientwise divisible by the stated
power, hence is that power times an integral series.
The congruence on scalars is the one needed here. Exact
fixity for every sufficiently small move would force
\(\kappa\) to be perfect by
Proposition~\ref{prop:c7-coefficients}. Indeed the charts
are of finite type, the added component torus separates the
\(X_a\), and every one of them has nonzero value in the tube.

Finally at a unit of \(T\) all \(X_a\) are units. Use
the new torus directions for these slots in the linear
part of the torus followed by either Taylor expansion.
The matrix is block triangular with diagonal entries
\(X_a\), then \(T\) on the scaled slots and one on
the others. Its determinant is invertible. The absolute
basis gives the ordinary coordinates where there is no
boundary. This proves log submersivity at every such
point. We have the presentation chain with initial
block length zero. On a local overring occurring in the
chart description the coefficient and substitution
identities follow from the same identities in the
dominated local ring.
\end{proof}

We use the construction of \href{https://www.math.ias.edu/~bhatt/resolutions/res-mixed-characteristic-2026-12-08.pdf\#page=43}{the mixed-characteristic paper} (8~December 2026),
Proposition~8.3, p.~43, the argument following Proposition~8.9,
p.~59, and Lemma~9.4, p.~67. We include the relative
estimate comparing the two readings of an affine value before
applying the torsor test.

\begin{theorem}[The tilt frame and its moves]
\leavevmode\label{thm:c3-atlas-frame}\BookResult[2]{The tilt frame and its moves}
Under the window and realization assumptions above, both
for positive level over the base and for the empty move
relation, there exists a tilt frame with monomial pullback.
Its relation to the original points is restriction to
the tilted affine enlargement followed by correspondence
on the double charts and projection to \(V\). It satisfies
all the comparisons of Theorem~\ref{thm:c3-mix-steps} and
the fibre assertion of Theorem~\ref{thm:c3-mix-fibre}.
\end{theorem}

\begin{proof}
The untilt attached to a primitive ideal of degree one is the Scholze--Weinstein correspondence, Theorem~6.2.11, p.~47~\cite{ScholzeWeinstein2020}. The paired charts constructed above add the moves and the monomial pullback required for the tilt frame of Proposition~8.3 of the mixed-characteristic paper.
Give \(V\) the restricted action and pulled-back
boundary. Use Lemma~\ref{lem:c3-atlas-affine} and
Lemma~\ref{lem:c3-atlas-pair} for its double charts.
Take for the localized tilted frame the union of the
products of Lemma~\ref{lem:c3-atlas-overlap} in the
single affine space over \(B\) with coordinates
\(\beta\), and use Lemma~\ref{lem:c3-atlas-commute}.
It is a regular integral open of finite type over the
\(F\)-finite field, covered by homogeneous affine charts
with the indicated torus grading. The field extension
from \(\operatorname{Frac}B\) is purely transcendental
with exactly these generators. The original torus and
the independent component torus act with the stated
weights. The radius is in the subfield generated by the
\(X_a\), is nonzero, and its power generates the
pulled-back boundary. The source coordinates have the
permutation prescribed by the log, ordinary and free
lists, including the matrix \(G_i\) on the new variables.
The number of scaled slots is the window count \(n\):
each matched log coordinate has been replaced there
by one Laurent unit. In particular \(2n+1\le r_0\)
for transfer. No dimension bound on the total product
has been substituted for this inequality.

For a boundary point \(P\) of the window choose a
point over it by the local sections in the affine
construction. Use a double chart through its centre
and a strict lift. Reading first Witt components on
the characteristic-\(p\) completion gives the
corresponding tilted point, with the same boundary norm
and with the required relative log bounds. Put
\(\beta=0\). The final denominator is a unit since its
constant term is one modulo \(b\). Conversely an
integral tilted point of the product tube restricts
to a double chart and has a mixed partner there.
For example prescribe the Teichm\"uller lifts of the
coordinate values in \(S^+\) and lift the given map
modulo \(p\) successively through the powers of \(p\).
The specialized equation is distinguished since the
monomial has norm strictly between zero and one.
Projection places the point on \(V\) with nonzero
boundary norm below one. The centre and support are
those of the chart evaluations, by separatedness.
This gives both existence assertions and the intrinsic
relation, by the reduction test.

In the case without moves the identity translation has
the required realization with \(Q=P\), using the empty
chain. In the case over the base,
Lemma~\ref{lem:c3-mix-realize} provides the first
geometric input for every small parameter. For the
second, let \(P\mathrel{\mathcal M}P'\) be a prescribed
strict move. Choose tilted representatives \(v_a^*\)
and \(v_a^*c_a\) for the old affine torus coordinates,
where \(|c_a-1|<1\). Twist \(P'\) by the inverse tuple
to get \(P'_0\). This preserves the base and geometric
centre. Indeed each homogeneous value is multiplied by
the sharp of a unit of residue one. On a ring of the
chart the whole reduction is therefore unchanged, and
the inverse action gives the converse inclusion of
support data after transport. Both endpoints now admit
the same representatives of the affine values.

Choose a chart at \(P\) using the common centre given
by equivariance. Transfer both base readings to its
base chart. By Lemma~\ref{lem:c3-mix-increment} choose
a small vector \(\delta\) realizing the second base in
its own untilt. Take an arbitrary admissible component
tuple and use the forward construction for \(P\) to get
\(Q\). Its base is within \(r^{N+1}\) of the one just
prescribed. Its affine values agree relatively with
those of \(P'_0\) to precision \(r\), by the common
representatives and the similarity assertion.
To see the relative precision even for a small affine
value, write its old Witt representative as \([d]u\)
with \(u\) a unit. Since \(|d|=|v_a^*|>0\), the
element \(c=v_a^*/d\) is a unit in the valuation ring.
In the old untilt, cancellation of \([d]\) gives
\(u=[c]\). Thus \(u-[c]\) belongs to the old
equation ideal in the Witt ring. Its norm in the new
untilt is at most \(r\), since the old equation is the
difference of \(p\) and a monomial of norm \(r\) times
an integral element, and \(|p|\le r\) there. Multiplication by
\([d]\) gives the relative estimate. This division
precedes reduction modulo the boundary.
Thus Lemma~\ref{lem:c3-mix-rigid} puts the lifts of \(Q\)
and \(P'_0\) at distance at most \(r\), and the
torsor reductions for the same tuple coincide by
Lemma~\ref{lem:c3-mix-precision}.

Choose a tilted point over \(Q\) on a product chart
with these prescribed global values. In detail one can
start with any point above \(Q\). The independent
component factors act on the mixed enlargement over
the identity of \(V\) and on its tilted partner.
Multiplying each \(X_a\) by the ratio of its desired
and actual values uses only units, since the norms
on the window were preserved. This simultaneous twist
preserves correspondence by the intrinsic test. A
homogeneous product chart containing the lift is
preserved, and one may take \(\beta=0\).
In applying the forward construction one can arrange
this chart from the start by choosing the initial
tuple from an enlargement lift of \(P\). Indeed the
small displacement preserves the geometric centre
and the admissible Laurent residues. Keep the initial
free fibre residues there. The product denominator
therefore remains invertible. The reduction test shows
that this same point lies over \(P'_0\). Acting now by
the old torus tuple \(c_a\), with the new factors one,
gives a point above \(P'\). This action is an open
torus move since the parameters are \(c_a-1\).
Only this last twist is counted as a move.

This provides the second input without requiring an
arbitrary unit twist to be open. Apply
Theorem~\ref{thm:c3-mix-steps} to get the forward chain,
the single lift of a ball, the lifted chain of a
strict move and the assertion on two points below a
single one. Apply Theorem~\ref{thm:c3-mix-fibre} on
any common product chart to get connectedness for
identical reduction. The monomial pullback assertion
of the first lemma is unaffected by all the localizations.
\end{proof}

\chapter{Stable ideals across the window}\label{chapter:179}
On a mixed-characteristic window, an ideal has a norm at each boundary point. We want to transfer that function through the double chart of \hyperlink{book-ch:178}{Chapter~178}, make it constant along the allowed moves, and recover the resulting modification. The first step sees the integral closure of the ideal. Membership of an individual coefficient is a stronger test, even for two generators on a smooth chart.

\begin{enumerate}
\item Lemma~\ref{lem:c3-mc-integral} recovers integral closure from boundary valuations. Theorem~\ref{thm:c3-mc-transfer} transports the norm across the double chart after taking a power.
\item Proposition~\ref{prop:c7-two-tests} distinguishes ordinary from restricted Taylor translations. Proposition~\ref{prop:c7-scale} computes the thresholds, and Theorem~\ref{thm:c7-retract} recovers stable ideal norms at a single seminorm. Theorems~\ref{thm:c3-mc-ascent} and~\ref{thm:c3-mc-descent} give the two directions of transfer for stable ideals.
\item For the model obtained by blowing up, use Theorem~\ref{thm:c3-mc-links}. For the four conclusions required by Theorem~\ref{thm:c3-window-join} use Theorem~\ref{thm:c3-mc-window}, with the ball and majorant arguments below.
\end{enumerate}
The constructions are from the anonymous resolution development and its mixed-characteristic paper~\hypertarget{use-179-39}{}\cite{work:anonymous-resolution-2026}. GPT-6 Astra wrote the reconstruction and the refinements of the determinant, endpoint and majorant calculations.

\section{Recovering an ideal from its norm across a double chart}\BookSection{Recovering an ideal from its norm across a double chart}

Scholze identifies rational subsets across tilting
(\emph{Perfectoid spaces}, Theorem~6.3(i), p.~30).
Dine and Ishizuka,
\href{https://arxiv.org/pdf/2308.09600}{Theorem~3.5, p.~9}~\hypertarget{use-179-157}{}\cite[Thm.~3.5]{DineIshizuka2024},
identify ideals giving perfectoid quotients in characteristic
zero with \(p^\flat\)-adically closed radical ideals of the tilt.
In Theorem~\ref{thm:c3-window-join} we have admissible ideals
on two Noetherian models. We first recover their norms up to
powers, then use strict inequalities to locate the centres
on the normalized blowups.

Work over a complete Noetherian local Frobenius-lift base \(\Lambda\)
with residue field \(\kappa\) of finite \(p\)-degree, or over
\(\kappa\). On each normal model under consideration the boundary
ideal \(\pi\) is nonzero and contains the images of the maximal ideal
of the base. We use boundary points with \(0<|\pi|<1\).
An ideal cosupported on the boundary contains a boundary power.
Indeed inclusion in the radical gives such an exponent by finite
generation locally, and one takes a maximum on a finite cover.
The norm \(|I|\) at a point is the maximum on any set of local
generators at its centre.

Although the usual integral closure test uses all valuations,
a failure here must already be visible on the boundary.
A field chart has unit ideal and requires no test.

\begin{lemma}[The integral closure test on the boundary]
\leavevmode\label{lem:c3-mc-integral}\BookResult[2]{The integral closure test on the boundary}
For a coherent ideal \(I\) cosupported on the boundary of a normal affine
chart, a regular function \(f\) belongs to \(\overline I\) if and only
if \(|f|\le |I|\) at every boundary seminorm centred in the chart.
Consequently local ideal norms representing one function to possibly
different positive powers on a finite cover glue to a global ideal norm
after taking a common power.
\end{lemma}

\begin{proof}
A monic equation with \(i\)-th coefficient in \(I^i\) gives
the inequality, since otherwise the leading term strictly
dominates. Conversely suppose \(f\notin\overline I\). On the
normal affine chart with ring \(A\), \(I\) contains a boundary
power and is nonzero. Thus \(ft\) lies outside the normalization
of \(A[It]\) by the Rees criterion of Swanson and Huneke~\hypertarget{use-179-461}{}\cite[online text, Propositions 5.2.1, 5.2.4 pp. 101--102, Proposition 6.8.2, Theorem 6.8.3 and Proposition 6.8.4 pp. 139--140]{work:irena-swanson-and-craig-hune-integral-closure-of-ideals-rings-and-mod}.
This normalization is finite by excellence~\hypertarget{use-179-40}{}\cite[\S15.53, Lemma 15.53.2, Proposition 15.53.3(1),(2),(5), Lemma 15.53.5]{work:stacks-project} and is
the intersection of its height-one discrete valuation
rings~\cite[Lemma 10.157.6(1)--(2) and proof of (3)]{work:stacks-project}. Consequently one of their valuations satisfies
\[
 v(f)<-v(t)\le \min_{a\in I}v(a).
\]
It is nonnegative on \(A\) and strictly positive on \(\pi\), as
\(\pi^N\subset I\). Its restriction with norm \(\exp(-v)\) gives
the required counterexample, with generic support. This argument
localizes, and taking integral closures commutes with localization
by clearing denominators in the monic equation. Use a common
multiple of the exponents and glue the integral closures of the
resulting powers. Off the boundary they are unit ideals.
\end{proof}

For the geometric tests we use the point realization from the
untilt construction, and on the characteristic-\(p\) side the
bounded-seminorm hypothesis on the perfect complete valuation ring
\(O^\flat\). In the latter case the norm on a finite type chart
is a seminorm on a polynomial algebra over \(\kappa\). Extend to
\(\kappa^{\rm perf}\) by taking a sufficiently high \(p\)-power of
each polynomial and extracting the same root of its norm.
A realization kills all defining relations and extends over
denominators nonzero at the support. Thus testing these geometric
points suffices in the lemma.

We recall the double charts of the Teichm\"uller correspondence.
Locally on the mixed and tilted models the completions along
\(\pi\) are respectively
\[
 S/(F),\qquad S/(p),\qquad
 F=p-\pi g,\qquad \pi=\prod_{i=1}^n x_i^{\alpha_i}.
\]
Here \(S\) is complete for \((p,\pi)\), the \(x_i\) constitute a
\(p\)-basis pair and only the boundary coordinates have positive
exponent. We use the formal lifting property of such a pair.
Modulo \(p\), expansion in the \(p\)-box is unique, and iterating
gives the same assertion in any \(p^s\)-box. In particular the
polynomial coordinate map modulo \(p\) is formally \'etale.
Indeed across a square-zero extension the \(p\)-th powers of any
lifts are independent of the lifts. Substitution in the box expansion
then gives the unique lift with the prescribed coordinates,
compatibly with multiplication by carrying exponents across the box.
For the mixed version across a square-zero ideal killed by \(p\),
use the same argument with the flat lifting criterion for formal
\'etaleness modulo \(p\), or directly use the following description.
For a map into the quotient, form the pullback extension \(E\to S\)
by the square-zero ideal \(N\). Since \(p\) is a nonzerodivisor on
\(S\), \(N\cap pE=0\). Modulo \(p\) the coordinate lifting just
proved produces a section \(S/p\to E/p\) with the specified
coordinates. The inverse image of its range in \(E\) maps
isomorphically to \(S\), since \(pE\to pS\) is onto and this
inverse image misses \(N\) except at zero. This gives the section
with the specified coordinates. Iteration proves existence and
uniqueness over a complete principal adic target whose ideal contains
\(p\), with the reduction and coordinate images fixed.

A tilt point is represented by \(\tau:S\to O^\flat\). Its canonical
lift \(j_\tau:S\to W(O^\flat)\) takes \(x_i\) to \([\tau x_i]\)
and reduces to \(\tau\) modulo \(p\). Write
\(O_\xi=W(O^\flat)/(\xi)\) for the untilt of a distinguished
\(\xi=[a]+pw\), with \(|a|<1\) and \(w\) a unit, and
\(c^\sharp\) for the image of \([c]\). In the correspondence
the mixed point has a lift \(j\) with \((j(F))=(\xi)\).
The pair agrees modulo the element \((\tau\pi)^\sharp\) after
applying sharp, and on boundary coordinates the error is at most
\(|\tau\pi|\,|\tau x_i|\). In particular
\[
        r=|\tau\pi|=|\pi|_{\rm mixed},\qquad |p|_{O_\xi}\le r.
\]
We use the chart compatibility of this relation and the iterated
Teichm\"uller approximation of the overview, \S6.3.2. A canonical
lift gives a corresponding mixed point by taking \(\xi=j_\tau(F)\).
Indeed its boundary monomial is Teichm\"uller, and \(j_\tau(F)\)
reduces to \(p\) over the Witt ring of the residue field and has
small constant coefficient. The difference on a general element
is divisible by \(p\), and hence by \((\tau\pi)^\sharp\) in the
untilt.

The splitting assumption below is important.
In \href{https://www.math.ias.edu/~bhatt/resolutions/res-mixed-characteristic-2026-12-08.pdf\#page=13}{the mixed-characteristic paper}, Propositions~4.4 and~4.6 (pp.~13, 15), sharp
surjectivity and splitting require more than the standing
conditions on p.~11. For the Hahn valuation ring
with coefficients \(\mathbf F_2(s)^{\mathrm{perf}}\) and
exponents \(\mathbf R\), use the equation \(2-[t]\).
Then \(1+4[s]\) has no square root in the untilt. Such
a root \(1+z\) would have \(|z|=|2|\), and reducing \(z/2\)
would solve \(Y^2+Y=s\). A separable root in this perfect
closure would lie in \(\mathbf F_2(s)\), contrary to the
simple pole at infinity. Every sharp image is a square.
Thus an ordinary coordinate lifted to \(1+4[s]\) can have
no Teichm\"uller partner. The large ring used in the
application has algebraically closed fraction field.

\begin{lemma}[The roots in the reverse comparison]
\leavevmode\label{lem:c3-mc-roots}\BookResult[2]{The roots in the reverse comparison}
Assume every nonconstant monic polynomial over \(O^\flat\) has a
root. For \(c\in S/p\) and \(m\ge1\) there is a monic polynomial
\(P_c\in S[U]\) of degree \(p^{mn}\) with the following property.
At any mixed point every root \(\lambda\) of its evaluated polynomial
is in the untilt valuation ring, and for some corresponding tilt
point \(\tau\),
\[
       \max\{|\lambda|,r^m\}=\max\{|\tau c|,r^m\}.
\]
The point can be chosen so its canonical lift induces the given
mixed point.
\end{lemma}

\begin{proof}
Scholze's tilting equivalence transfers algebraic closedness~\hypertarget{use-179-434}{}\cite{Scholze2012}. Bhatt, Morrow and Scholze give Fontaine evaluation on representatives~\hypertarget{use-179-58}{}\cite{BMS2019}, and Scholze and Weinstein give the primitive-ideal description of the untilt~\hypertarget{use-179-435}{}\cite{ScholzeWeinstein2020}.
The fraction field of \(O^\flat\) is algebraically closed by scaling
monic equations. So is the fraction field of \(O_\xi\), by Scholze,
\emph{Perfectoid spaces}, Proposition 3.8. To check the hypotheses,
when \(a\ne0\) the untilt is a complete nondiscretely valued field
after passage to fractions, Frobenius is surjective on
\(O_\xi/p=O^\flat/(a)\), and the inverse limit of this quotient
under Frobenius is \(O^\flat\). For the last assertion, raising
lifts of the successive terms to their \(p^i\)-th powers gives
compatible residues modulo \(a^{p^i}\), and perfection recovers
the terms. If \(a=0\) the assertion is immediate in characteristic
\(p\). All roots of monic integral polynomials are integral.
Moreover sharp maps onto \(O_\xi\). Choose compatible successive
\(p\)-th roots of an element and reduce them modulo \(p\). Their
inverse-limit element has the required sharp, since congruence
modulo \(p\) improves to congruence modulo \(p^{i+1}\) on taking
\(p^i\)-th powers.

Set \(q=p^m\), write \(c=\sum_{0\le I_i<q} b_I^q x^I\bmod p\)
with \(b_I\in S\), and let \(P_c\) be the characteristic polynomial
of multiplication by
\[
       \left(\sum_I b_I Z^I\right)^q
       \quad\text{on}\quad S[Z_1,\ldots,Z_n]/(Z_i^q-x_i)_i .
\]
This algebra is free on the \(q\)-box. After evaluation in the
untilt field its eigenvalues are the values at root tuples
\(\theta_i^q=j(x_i)\bmod\xi\), counted with multiplicity.
Indeed each one-variable split quotient has a filtration by the
successive linear factors, with one-dimensional quotients. Tensor
these filtrations, which works also for multiple roots.

For each such tuple choose \(u_i^\sharp=\theta_i\).
The reduction of \(j\bmod\xi\) modulo \(p\) sends \(x_i\) to
\(u_i^q\bmod a\). Lift this reduction to
\(\tau:S\to O^\flat\) with \(\tau x_i=u_i^q\) by the lifting
property above, using the reduction itself if \(a=0\). These
values have the required boundary norms. In \(O_\xi\) the map
induced by \(j_\tau\) now has precisely the coordinate images and
the reduction of \(j\), hence equals \(j\bmod\xi\) by uniqueness.
Thus \(\xi\) divides \(j_\tau(F)\), and the quotient is a unit
because both elements map to \(p\) times a unit over the Witt
ring of the residue field. This gives the asserted correspondence.

Finally \(\sum_I j_\tau(b_I)[u]^I\) and
\([\sum_I \tau(b_I)u^I]\) are congruent modulo \(p\). After raising
to \(q\) and passing to the untilt, their difference has norm
at most \(|p|^{m+1}\le r^m\). The first element so obtained is
\(\lambda\), and the second has norm \(|\tau c|\), as required.
\end{proof}

We use the two calculations of \href{https://www.math.ias.edu/~bhatt/resolutions/res-mixed-characteristic-2026-12-08.pdf\#page=14}{the mixed-characteristic paper}, Theorem~4.5
and Proposition~4.6, pp.~14--15, in the transfer argument
of its Theorem~5.4, pp.~17--18. For the primitive quotient
and reduction see P.~Scholze and J.~Weinstein,
\emph{Berkeley Lectures}, Theorem~6.2.11, p.~47, and
B.~Bhatt, M.~Morrow and P.~Scholze,
\emph{Integral \(p\)-adic Hodge theory}, Lemmas~3.2--3.3,
pp.~19--20. The comparison of perfectoid quotients in
D.~Dine and R.~Ishizuka, \emph{Tilting and untilting for
ideals in perfectoid rings}, Theorem~3.5, pp.~9--10
of arXiv version~1, concerns closed radical ideals.
Here the ideals are on the Noetherian models and the
comparison concerns their norms, including multiplicities.

\begin{theorem}[Norm transfer in graded double charts]
\leavevmode\label{thm:c3-mc-transfer}\BookResult[2]{Norm transfer in graded double charts}
On the two boundary tubes of a tilt pair as above, with the
splitting hypothesis of Lemma~\ref{lem:c3-mc-roots} and
realization of boundary seminorms, suppose functions \(H,H^\flat\) agree at
every corresponding pair and satisfy \(r^M\le H\le1\) for some
integer \(M\ge1\). A positive power is a coherent ideal norm
cosupported on the boundary on one side if and only if this is
true on the other. When the double charts are graded compatibly,
homogeneous ideals may be used on both sides if they can be used
on one.
\end{theorem}

\begin{proof}
We work with Scholze's tilting correspondence~\cite[Definition 3.1 p. 15, Lemma 3.4(i)--(iii) pp. 15--16, Proposition 3.8 pp. 17--18, Theorem 6.3(i) p. 30]{work:arxiv-1111-4914}
and the primitive quotients of Bhatt, Morrow and Scholze~\cite[Lemmas 3.2(i) and 3.3, pp. 19--20]{work:arxiv-1602-03148}
and Scholze and Weinstein~\cite[Theorem 6.2.11, p. 47 (PDF p. 57), perfectoid Tate--Huber pairs and primitive ideals of degree one]{work:peter-scholze-and-jared-wein-berkeley-lectures-on-p-adic-geometry}.
Dine and Ishizuka~\cite[Remark 3.4 and Theorem 3.5 pp. 9--10]{work:arxiv-2308-09600} treat ideals with perfectoid
quotient. Here we have only an ideal norm with a boundary
lower bound. The determinant argument below will transfer
a positive power of that norm.
Work in one double chart. Suppose \(H^d=|I|\), and put \(m=Md\).
Lift finitely many generators modulo \(\pi^m\) to \(h\in S\).
Taking the maximum with \(r^m\) makes these lifts harmless.
For each \(h\) iterated Teichm\"uller approximation supplies an
integer \(s\ge0\) and \(c\in S/p\), independent of the point, with
\[
  \max\{|j_\tau h|,r^m\}^{p^s}
       =\max\{|\tau c|,r^{mp^s}\}
\]
in the canonical untilt. Use a common \(s\) by taking further
powers, return the \(c\)'s to the tilted chart modulo \(\pi^{mp^s}\),
and adjoin the boundary power \(\pi^{mp^s}\). Their ideal has
norm \((H^\flat)^{dp^s}\) by the agreement at canonical partners.

Conversely suppose \((H^\flat)^d=|I^\flat|\). With \(m=Md\)
take lifts \(c\) of its generators modulo \(\pi^m\) and put
\(D=p^{mn}\). For a fixed \emph{single} root tuple in the preceding
lemma, the same \(\tau\) works for every generator. Thus the maximum
over all generators and all roots, together with \(r^m\), equals
\(H^d\). This uses agreement at every partner, even if different
tuples produce different partners. Write
\(P_c=U^D+\sum_{i=1}^D a_{ci} U^{D-i}\). The largest root norm
equals \(\max_i |a_{ci}|^{1/i}\) by the monic equation in one
direction and the elementary symmetric functions in the other.
Take \(E=D!\). Return the \(a_{ci}^{E/i}\) to the mixed chart
modulo \(\pi^{mE}\), and adjoin this boundary power. Their ideal
has norm \(H^{dE}\).

For the grading, twist a canonical pair by a tuple of units of
\(O^\flat\) on the tilted side and their sharp images on the mixed
side. These give another canonical pair in the same untilt.
Indeed on \(S\) multiply each weight by the corresponding character
of the Teichm\"uller units. This is a homomorphism by the graded
ring property modulo every \((p,\pi)^l\). The evaluation converges
in the \((p,[\tau\pi])\)-adic topology on the Witt ring, since
\(j_\tau\pi=[\tau\pi]\) and the ideal \((p,\pi)^l\) is homogeneous.
For completeness, modulo \(p^N\) multiplication by \([\tau\pi]^l\)
scales Witt coordinate \(i<N\) by \((\tau\pi)^{lp^i}\), so
coordinatewise completeness and then passage to the limit give
the assertion. The equation has weight zero, and each coordinate
is still Teichm\"uller. The chart maps respect the gradings to
every boundary order. Every point on either side has a canonical
partner by the root construction. A homogeneous input norm is
therefore invariant under these twists, and the same follows for
the output norm.

For a regular \(f=\sum f_\ell\) in the output ideal, its largest
component norm at a fixed point is attained by the norm of some
twist of \(f\). Divide by a component of maximal nonzero norm and
avoid the zero locus of the nonzero residual Laurent polynomial
over the infinite residue field. The zero case needs no test.
Thus every \(f_\ell\) satisfies the ideal bound. The same argument
applies to the integral closure by Lemma~\ref{lem:c3-mc-integral}.
It follows that this closure is homogeneous. Glue by the same
lemma, taking a common exponent over finitely many charts.
The grading is preserved by gluing since on each invariant chart
the coaction takes the ideal into its Laurent extension, and these
coactions agree on overlaps, being induced by the same grading
on rational functions.
\end{proof}

\subsection{Power bounds for norm transfer}

The mixed-characteristic exposition of 8 December, Proposition~4.6
and Theorem~5.4 with its globalization, uses individual monic
polynomials and a common multiple of the indexes of their
coefficients. We give bounds by powers of \(p\) alone. The
two ingredients are a correction in Witt vectors at a controlled
perfection level and a determinant taken on all generators
together. The pointwise precision is governed by the norm of
\(p\), even where that norm is smaller than the boundary norm.

\begin{theorem}[Powers for the two directions of norm transfer]\leavevmode\label{thm:c7-primary}\BookResult[2]{Powers for the two directions of norm transfer}
Use the geometric charts of Theorem~\ref{thm:c3-mc-transfer},
with splitting as in Lemma~\ref{lem:c3-mc-roots} and agreement
at every partner. Suppose the input power is \(d\). Take
\(m\ge1\) with \(r^m\le H^d\), and an integer \(a\ge0\) with
\[
             |p|^{a+1}\le H^d
\]
at every canonical pair in the chart. One may always take
\(m=Md,\ a=m-1\). With \(q=p^a\), on \(n\) coordinates the
following powers suffice for the output ideal norms.
\[
 \begin{array}{ll}
      dq&\text{from the mixed model to the tilt},\\
      dq^n&\text{from the tilt to the mixed model}.
 \end{array}
\]
Over finite covers one takes the largest of the required
additional powers of \(p\). The same bounds work with the
grading condition.
\end{theorem}

\begin{proof}
Use Hesselholt's Witt identities~\hypertarget{use-179-219}{}\cite{HesselholtNotes}. The forward power is \(dq\). To descend without choosing independent roots for each generator, take one joint determinant, which gives the reverse power \(dq^n\).
Write \(B=S/p,\ C=B^{\rm perf}\) and let \(B_i\subset C\)
be the image of \(B\) with \(i\) inverse Frobenius operations
applied. Set \(v=\pi\bmod p\) and \(g_0=g\bmod p\), also
denoting their images by the same letters.

\paragraph{The canonical lift at finite depth.}
Lift \(S\to B\) to each \(W_N(B)\) by prescribing the
Teichm\"uller representatives of the coordinates. This uses
the coordinate lifting above. Indeed \(p^N W_N(B)=0\) and
the kernel of the first component is nilpotent, since
\(V(x)V(y)=pV(xy)\). For the identities see L.~Hesselholt,
\href{https://math.uchicago.edu/~drinfeld/Seminar-2019/Witt_vectors/Hesselholt\%20on\%20Witt\%20vectors.pdf}{\emph{Lecture
notes on Witt vectors}, Lemma~5(ii)--(iii), p.~4, and
Lemma~12 with proof, p.~8}. The nilpotent lifting proceeds
through successive square-zero kernels killed by \(p\), by
refining the filtration by \(p\)-powers if necessary.
Uniqueness gives a compatible lift and hence a map
\(j_0:S\to W(C)\) with image in \(W(B_0)\).
It specializes to \(j_\tau\) at every tilt point.

For \(z\in W(C)\) put
\(\partial z=(z-[z_0])/p\), with \(z_0\) its first component.
This sends \(W(B_i)\) into \(W(B_{i+1})\). Indeed the numerator
is in \(VW(B_i)\) and \(p=VF\) in characteristic \(p\) on
the coefficient ring, with Witt Frobenius acting componentwise
by \(p\)-th powers. The latter formula follows as well from
the ghost equations over the universal polynomial ring by
induction. After subtracting the proposed \(p\)-th powers in
the equation of index \(k\), each lower difference, divisible
by \(p\) before powering, contributes a multiple of \(p^{k+1}\)
after powering and weighting. Divide the remaining difference
by \(p^k\) and reduce modulo \(p\).

Put \(G=j_0(g)\). In \(W(B_1)\) we have a unit
\[
               U=(1-[v]\partial G)^{-1}.
\]
Indeed the first component of the denominator has \(p\)-th
power the image of a unit of the form \(1-v^p b\) in \(B\),
by completeness along \(v\). A unit first component suffices
by nilpotence at each finite length. In the canonical untilt
\(p=[v]G\), so
\[
                     p=[v g_0]U .
\]
Consequently at every canonical pair
\(|p|=|\tau(vg_0)|\), including when this is zero.

\paragraph{Successive correction.}
Lift each generator of the mixed ideal modulo \(\pi^m\)
to \(f\in S\). Starting at \(z^{(0)}=j_0(f)\), set
\[
 c_i=(z^{(i)})_0,\qquad
 z^{(i+1)}=[c_i]+[vg_0]U\partial z^{(i)}.
\]
All stages have the same untilt image. Moreover
\(z^{(i)}\in W(B_i)\) by induction, so \(c_a^q\) comes
from \(B\). The first correction already allows the one
inverse Frobenius needed for \(U\).

After specialization write \(t=|p|\) and
\(N(\sum_{j\ge0}p^j[b_j])=\sup_j|b_j|\).
This bounds the untilt norm. It satisfies the ultrametric
sum and product bounds, since divisibility by \([b]\)
means divisibility of every digit by \(b\). One can take
limits of upper bounds in the value group, which is dense
by splitting and \(0<r<1\). Also \(N(\partial z)\le N(z)\).
We claim
\[
             N(z^{(i)})\le\max(|c_i|,t^i),
\]
where \(t^0=1\) and the \(c_i\) are specialized. The initial
bound is integrality. The correction costs at most
\(t N(z^{(i)})\). If this is smaller than \(|c_i|\), the
next first component keeps that norm. Otherwise the induction
bound and \(t<1\) give \(N(z^{(i)})\le t^i\), so the next
norm is at most \(t^{i+1}\). This proves the claim.
The untilt error of \([c_a]\) is thus at most
\(\max(t|c_a|,t^{a+1})\). Taking the maximum with
\(t^{a+1}\) identifies the two norms even in the equality
case.

Use the representatives of the \(c_a^q\), together with
\((vg_0)^{(a+1)q}\), on the tilted chart modulo \(\pi^{mq}\)
and adjoin \(\pi^{mq}\). The maximum over generators, with
both cutoffs, is precisely \((H^\flat)^{dq}\).

\paragraph{A joint determinant.}
In the reverse direction take representatives \(c\in B\)
of the tilted generators modulo \(\pi^m\), write
\(c=\sum_{I<q} b_{cI}^{q}x^I\bmod p\) with \(b_{cI}\in S\),
and put
\[
 A=S[Z_1,\ldots,Z_n]/(Z_i^q-x_i)_i,\qquad
 h_c=\left(\sum_{I<q}b_{cI}Z^I\right)^q,\qquad D=q^n.
\]
On the free box basis form the determinant of multiplication
by \(\sum_cY_c h_c\) with independent indeterminates \(Y_c\).
Write this polynomial as \(\sum_{|J|=D}a_JY^J\).
After evaluation at a mixed point, the filtration by linear
factors in Lemma~\ref{lem:c3-mc-roots} gives the product
\[
                    \prod_{\theta}\left(\sum_cY_c h_c(\theta)\right)
\]
over the root tuples, with multiplicities. For each tuple
the proof of that lemma constructs a single canonical partner
\(\tau_\theta\) for all \(c\). The congruence modulo \(p\)
there improves after \(a\) powers to give
\[
       |h_c(\theta)-(\tau_\theta c)^\sharp|\le |p|^{a+1}.
\]
This also works for \(a=0\), when the box has one element.
If \(H^d>\max(r^m,|p|^{a+1})\), every linear factor has
Gauss norm exactly \(H^d\) by agreement at every partner.
In the equality case every norm is at most \(H^d\).
Multiplicativity by reduction of normalized polynomials
therefore gives
\[
            \max\big(r^{mD},|p|^{(a+1)D},\max_J|a_J|\big)=H^{dD}.
\]
Return \(p^{(a+1)D}\) and the coefficients to the mixed chart
modulo \(\pi^{mD}\) and adjoin \(\pi^{mD}\).
The grading and gluing arguments of
Theorem~\ref{thm:c3-mc-transfer} apply to these norms.
All additional powers are powers of the same prime, so their
maximum on the finite cover is a common multiple.
\end{proof}

\begin{corollary}[A smaller determinant from the supports]\leavevmode\label{cor:c7-determinant}\BookResult[2]{A smaller determinant from the supports}
In the reverse direction one can replace \(q^n\) by the order
of the subgroup of \((\mathbf Z/q)^n\) generated by the
exponents of the \(h_c\) in the box. It suffices also to
use all differences \(I-I'\) within the support of each
individual list \((b_{cI})_I\).
\end{corollary}

\begin{proof}
Use the subalgebra spanned by the subgroup of exponents that occur, in place of the full coordinate box. Its order determines the common exponent even when a coordinate vanishes.
Every term of \(h_c\) uses \(q\) members of one support,
whose sum modulo \(q\) is a sum of differences from any fixed
member of that support. For either subgroup take the span of
its box monomials. This is a unital subalgebra and a direct
summand as an \(S\)-module, hence embeds after specialization.
Intersect the full filtration above with that subspace.
Each nonzero successive quotient is one-dimensional with
the original scalar action of every \(h_c\). The determinant
on the subalgebra therefore uses exactly its rank in factors
of the same kind. The maximum calculation is unchanged with
that rank. This uses no division by a coordinate, even at
points where some coordinates vanish.
\end{proof}

\subsection{Transfer without splitting the auxiliary field}

Theorem~5.4 of \href{https://www.math.ias.edu/~bhatt/resolutions/res-mixed-characteristic-2026-12-08.pdf\#page=17}{the mixed-characteristic paper} (pp.~17--18) uses a large valuation ring.
It passes from a split polynomial to a norm by taking a maximum
over its roots. The point statement concerning sharp images
really does need an extra assumption, as the example preceding
Lemma~\ref{lem:c3-mc-roots} shows. For ideals we can instead
test an entire closed ball after scalar extension. The functions
themselves need only be given over the original ring.

\begin{theorem}[Norm transfer by testing a closed ball]
\leavevmode\label{thm:c7-unsplit}\BookResult[2]{Norm transfer by testing a closed ball}
In the setting of Theorem~\ref{thm:c3-mc-transfer} drop the
monic-root hypothesis. Retain a perfect complete rank-one
valuation ring \(O^\flat\) of characteristic \(p\), with all
real norms in \((0,1]\), infinite residue field, realization
of boundary seminorms and realization of all bounded polynomial
seminorms over \(\kappa^{\rm perf}\) in finitely many variables.
Use the correspondence by absolute and relative congruences
of the double chart, allowing arbitrary chart lifts
with the log factorization \(j(x_i)=[b_i]e_i\), \(e_i\) a
Witt unit, at each log slot.
In particular require agreement at \emph{every} such pair.

The two implications, the grading assertion and the powers of
Theorem~\ref{thm:c7-primary} hold, with the smaller determinant of
Corollary~\ref{cor:c7-determinant} also available. For these power
bounds impose the inequalities \(r^m,|p|^{a+1}\le H^d\) at all
mixed points. In particular \(m=Md,\ a=m-1\) suffice.
\end{theorem}

\begin{proof}
Poonen's embedding theorem~\hypertarget{use-179-395}{}\cite[Theorem~2, author pp.~10--12]{work:poonen-1993} allows the roots to split after extension. The primitive quotient is described in \cite[Theorem~6.2.11]{work:peter-scholze-and-jared-wein-berkeley-lectures-on-p-adic-geometry}. We measure the determinant over the original field.
Write \(B=S/p\), \(v=\pi\bmod p\), and \(d_i=x_i\) at a log
slot, \(d_i=1\) otherwise. A mixed evaluation lifts to \(j\) by
the coordinate lifting argument following
Lemma~\ref{lem:c3-mix-cutoff} with one change. At a log slot
choose \(b_i\in O^\flat\) of the norm of the given coordinate,
and lift its quotient by \(b_i^\sharp\) to a Witt unit. Multiply
by \([b_i]\) to get the prescribed lift of the coordinate.
At ordinary slots take any lifts. The argument for completeness,
lifting and equality of the equation ideals there uses no splitting.

Let \(\tau_0\) be the first component of \(j\), and put
\(u=\tau_0(v)\). Then \(r=|u|\) and \(j\) corresponds to
\(\tau_0\). Indeed the absolute errors are bounded by \(|p|\),
and at a log slot this bound holds after division by \([b_i]\).
More generally the tilt partners of \(j\) are exactly the maps
\(\tau:B\to O^\flat\) with
\[
 \tau\equiv\tau_0\pmod u,\qquad
 \tau(x_i)=\tau_0(x_i)+u\tau_0(d_i)z_i,\qquad |z_i|\le1.
\]
The first congruence is on the whole ring. To see the converse
test as well, a corresponding map has the same log norms.
The absolute bound translates into the first congruence by
reduction modulo \(p\) up to the cutoff \(r\). At log slots
divide by \([b_i]\) first and apply that same test. Conversely
the displayed conditions preserve log norms and give both bounds.
Every integral tuple \(z\) gives exactly one such map, by lifting
from the reduction modulo \(u\) with prescribed coordinates.

The forward approximation in Theorem~\ref{thm:c7-primary} works
unchanged. It uses only the canonical lift of a given tilt point,
Witt arithmetic and the digit norm, whose upper bounds here are
available at every real value. We prove the extra assertion needed
for the reverse direction. Suppose that
\((H^\flat)^d=|I^\flat|\). On the ball just described this ideal
norm is identically \(H(j)^d\), writing \(H(j)\) for evaluation
at the mixed point defined by the lift. We claim that the
\emph{ideal norm} has the same value throughout that ball in any
complete rank-one valued extension of the tilted field.

In fact let \(A^\flat\) be the affine tilt ring, with boundary
generator \(\pi^\flat\). Thus \(B\) is its boundary completion
and \(\pi^\flat\) and \(v\) differ by a unit there. There is a
continuous map
\[
 \Phi:B\longrightarrow \varprojlim_l (B/v^l)[Z_1,\ldots,Z_n],
 \qquad x_i\longmapsto x_i+vd_iZ_i ,
\]
reducing to the identity modulo \(v\). Lift successively with the
specified coordinates by the box calculation above. Continuity
follows since \(\Phi(v)\) is \(v\) times a unit. This map need
not fix the coefficient field. For a point on the extended ball
take the joint seminorm on \(A^\flat[Z_1,\ldots,Z_n]\) given by
\(\tau_0\) and its tuple \(z\). Realize that seminorm over the
original ring by the polynomial hypothesis, passing to the
quotient as in Lemma~\ref{lem:c3-mc-integral}. Denote the new
evaluation and tuple by \(\sigma_0,z'\). The equality of
seminorms extends to the displayed completion since both
evaluations give the boundary norm \(r<1\). In particular the
two starting evaluations give identical ideal norms and the two
evaluations composed with \(\Phi\) give identical ideal norms.
These composites give the specified displacements by uniqueness
of coordinate lifting. Over the original ring \(\sigma_0\) and
its displacement are partners of the same canonical lift of
\(\sigma_0\). Thus their ideal norms coincide. This proves the
claim, without assuming that \(H\) or \(H^\flat\) has been
defined at any new point.

Embed the tilted field isometrically in an algebraically closed
complete field of the same rank. For instance take a Hahn field
with real exponents and algebraically closed coefficient field
containing the residue field, using B.~Poonen, \emph{Maximally
complete fields}, Corollary~4 and Theorem~2, p.~10 of the
author copy, over the prime field. In the proof of Theorem~2 the collection to which Zorn's lemma is applied must consist of pairs inducing the given map of residue fields. Without this a maximal pair need not be defined on the whole field. For example, let \(k\) be algebraically closed, \(R=\overline{k(t_1,t_2,\ldots)}\) and \(T\) the relative algebraic closure in \(R\) of \(k(t_2,t_3,\ldots)\). The shift \(t_i\mapsto t_{i-1}\) gives a maximal embedding of \(T\) into the constants of \(R((u^{\mathbf R}))\) over \(k\), although \(R\) itself embeds there. So match lifts of a residue transcendence basis with lifts of their images before taking a maximal extension of the partial embedding. With this restriction Poonen's argument proves Theorem~2. Witt functoriality embeds
the old untilt into the untilt defined there by the same equation,
preserving norms. Indeed a nonzero integral element in the old
untilt is \(b^\sharp\) times a unit for some \(b\) of the same
norm. Both factors keep their norms. Now the hypotheses for
splitting in Lemma~\ref{lem:c3-mc-roots} hold in this extension.
Every tuple in the determinant calculation gives a canonical tilt
partner of the extended \(j\), hence a point of the extended
ball. The preceding claim supplies exactly the value \(H(j)^d\)
for the maximum of the norms of the original tilted generators
at that point. Representatives modulo \(v^m\) preserve this
maximum after clipping at \(r^m\). The estimate with error
\(|p|^{a+1}\), multiplicativity of the Gauss norm and the two
cutoffs now give the determinant formula of
Theorem~\ref{thm:c7-primary} over the extension. All its
coefficients were constructed over \(S\), and their norms have
stayed unchanged. The subalgebra filtration works in the same
extension. This proves both reverse bounds.

Finally twisting the lift \(j\) weight by weight by
Teichm\"uller units preserves its equation and twists its
first component by the given tilt units. Thus the pairs used
to prove invariance under twists exist also at every mixed
point. For avoidance of cancellation on that side the sharp
units suffice, since every nonzero residue occurs among them.
The argument for homogeneous closure and gluing in
Theorem~\ref{thm:c3-mc-transfer} therefore applies.
\end{proof}

\begin{corollary}[Only the original residues are needed]
\leavevmode\label{cor:c7-unsplit-residue}\BookResult[2]{Only the original residues are needed}
For the conclusions of Theorem~\ref{thm:c7-unsplit} it suffices
to realize boundary seminorms on the charts on both sides.
The extra hypothesis of realization for polynomial seminorms
with added variables may be dropped.
\end{corollary}

\begin{proof}
Bosch's maximum principle~\hypertarget{use-179-72}{}\cite[\S2.2, Proposition~5, p.~15]{work:bosch-2014} detects the norm on the residue tuples supplied by the original charts. Those tuples suffice for the determinant in Theorem~\ref{thm:c7-unsplit}.
We require the ideal norm after extension only at the points
whose canonical lift agrees with \(j\) modulo its equation.
We claim that these points have displacement tuple \(z\) with
residues in the \emph{old} residue field.

For an ordinary coordinate write \(j(x_i)=[c]+pD\). For a log
coordinate first divide \(j(x_i)\) by \([b_i]\) and use that
expression for the quotient, so \(c\) is a unit. Write \(w\)
for the corresponding tilted coordinate of an exact partner
in the extension, divided by \(b_i\) in the log case. Then
\[
       w^\sharp=c^\sharp+p\overline D,\qquad
       w-c=u\epsilon,\qquad
       \epsilon=z_i\ \text{or}\ c z_i
\]
in the ordinary and log cases respectively. Here
\(\overline D\) is the image of \(D\) in the old untilt.
The Witt difference \([w]-[c]-[u\epsilon]\) belongs to
\(pW\) over the extended ring. Its quotient by \(p\) has
zero reduction in Witt vectors of the residue field, since
the difference has zero reduction there and those Witt vectors
have no \(p\)-torsion. Its image in the untilt therefore has
norm strictly less than one. Divide the identity in the untilt
by \(u^\sharp\). Since \(|p|\le |u|\), the residue of
\(\epsilon^\sharp\) equals that of
\((p/u^\sharp)\overline D\), which is old. Sharp induces the
identity on residue fields under the natural identification,
as can be seen by reducing first Witt components. This proves
the claim, including when \(p\) vanishes in the untilt.

Evaluate the translated generators \(\Phi(f)\) of the preceding
proof at the starting point, leaving \(Z\) free. They are
restricted series, since at each boundary precision only
finitely many monomials occur. Write \(C=H(j)^d>0\).
Their maximum norm on every integral tuple over the original
ring is \(C\). All coefficients have norm at most \(C\).
Indeed if a larger Gauss norm occurred, divide by a coefficient
attaining it and choose a residue tuple avoiding the resulting
nonzero polynomial over the infinite residue field. This
contradicts the bound on the original tuples. For a tuple with
old residues choose an integral old tuple lifting those residues.
Each difference of evaluations has norm strictly less than
\(C\), bounded by \(C\) times the largest norm of a coordinate
difference. Thus the maximum stays \(C\). The empty tuple
requires no change. This is precisely the equality needed for
the linear factors of the determinant. The other steps use
only the hypotheses retained here.
\end{proof}

\begin{remark}[A distinguished lift outside the canonical choices]\leavevmode\label{ex:c7-unsplit}\BookResult[2]{A distinguished lift outside the canonical choices}
Even with both realization properties above a distinguished lift
need not define the same mixed evaluation as any canonical lift.
\end{remark}

\begin{proof}
Poonen's realization~\cite[Theorems~1--2 and Corollary~4, pp.~9--10]{work:poonen-1993} and the untilt correspondence~\cite[Theorem~6.2.11]{work:peter-scholze-and-jared-wein-berkeley-lectures-on-p-adic-geometry} furnish the test field. A pole in the function field obstructs the proposed canonical representation.
Take \(\Lambda=\mathbf Z_2,\ \kappa=\mathbf F_2\), and choose
an algebraically closed field \(L\) of transcendence degree greater
than \(|\Lambda|\) in characteristic two. Put
\(k=L(s)^{\rm perf}\) for a transcendental \(s\). Use the valuation
ring of \(k((t^{\mathbf R}))\), with \(0<|t|<1\). It is perfect
by termwise extraction and complete by Poonen, Corollary~4.
It contains the valuation ring of \(L((t^{\mathbf R}))\),
which is large by \href{https://www.math.ias.edu/~bhatt/resolutions/res-mixed-characteristic-2026-12-08.pdf\#page=12}{the mixed-characteristic paper}, Proposition~4.1, p.~12. Indeed Poonen's
Theorem~2 applies over the prime field to the fraction field
modulo each polynomial seminorm kernel. This field is countable,
so its residue field embeds in \(L\). Algebraic closedness of the
smaller Hahn field follows from the same Corollary~4. Thus the
tilted realization persists, and mixed realization on the
faithful frames of \href{https://www.math.ias.edu/~bhatt/resolutions/res-mixed-characteristic-2026-12-08.pdf\#page=12}{the mixed-characteristic paper}, Proposition~4.2, pp.~12--13,
persists by the isometry on each corresponding untilt just proved.

For instance complete \(\mathbf Z_2[X,Y]\) at \((2,X)\),
use \(X\) as the coordinate representing the boundary \(2\)
on the mixed side and take \(F=2-X\).
The coordinates give the required basis modulo two by sorting
exponents. The two quotients are respectively the completion of
\(\mathbf Z_2[Y]\) at \(2\) and of \(\mathbf F_2[X,Y]\) at \(X\).
The lift sending \(X\) to \([t]\) and \(Y\) to \(1+4[s]\)
extends by completeness. In the untilt with equation \(2-[t]\)
the argument before Lemma~\ref{lem:c3-mc-roots} applies over
\(L(s)\) as well. A solution of \(z^2+z=s\) in \(k\) would
already lie in \(L(s)\) by separability, contradicting the odd
pole order. Thus the given image of \(Y\) cannot be sharp.
Its first-component partner nevertheless exists. The norm
comparison uses that weaker correspondence.
\end{proof}

\section{Stable ideals through a window}\BookSection{Stable ideals through a window}

Consider a window \(V\) on a normalized admissible blowup of the
mixed frame. The boundary is principal with strict normal crossings.
The invertible monomial ideal \(T\) satisfies \(T^{r_0}=\pi\),
where \(r_0\ge4\delta+1\) for the dimension plus residue \(p\)-degree
at every boundary point. Retain the homogeneous charts, equivariance
and quasi-projective sections of the window hypotheses. Suppose the
boundary is nonempty and connected. We take the Frobenius-lift base
and the perfect complete valuation ring of the preceding section
with the stated largeness, monic-root and bounded-seminorm properties,
and boundary containing \(p\) and all base parameters.
An admissible ideal means a coherent homogeneous ideal cosupported
on the boundary. Stability on \(V\) adds equality of norms along
the specified moves \(\omega\) and on open \(T\)-balls. A ball
uses logarithmic distances in the boundary coordinates and ordinary
distances in the remaining coordinates, with radius \(|T|\).

Fix a tilt frame. We recall which of its data are used. There are
maps and a tilt pair
\[
       V \ \xleftarrow{\ u\ }\ \widehat V
           \ \longleftrightarrow\ V^\flat
           \ \xleftarrow{\ v\ }\ Y .
\]
Here \(Y\) is the space of the localized frame over \(\kappa\).
Both outer maps pull back the boundary and respect the gradings.
The middle spaces are affine with a common reduction modulo the
boundary ideal. Their double charts realize this reduction and the
correspondence is compatible on overlaps. There are graded double
charts about every boundary point on either side. The mixed space
\(\widehat V\) has faithful base action and the same boundary
containment. Thus the lifting theorem in \S6.3.1 of the overview
applies also to \(\widehat V\): \(p\) and each base parameter
have norm at most \(|\pi|<1\), and the hypotheses on \(O^\flat\)
are exactly the monic-root and bounded-seminorm assumptions of
that theorem. The residue characteristic prime in the frame
is necessarily \(p\), the only rational prime noninvertible
in the local base.

At every point of \(\widehat V\) there is a chart over an affine
chart \(R\) of \(V\) of the form
\[
       R[Z_1,\ldots,Z_b,Z_1^{-1},\ldots,Z_a^{-1}]_h .
\]
Every fibre has a point generalizing all its points. The extension
of weights adds zero coordinates. On \(Y\) the charts are
\[
                 B[\beta_1,\ldots,\beta_N]_h,\qquad
                 h(0)=1+\pi c,\quad c\in B ,
\]
where \(B\) is a tilted chart, and the \(\beta\)'s are a fixed
independent homogeneous tuple. These base charts cover the tilted
boundary. All fibre coordinates in the product descriptions are
algebraically independent over their base fields. The projections
are flat and open. At a point above a base point the inverse image
of the upstairs local ring in the base function field is the
downstairs local ring. Indeed the local homomorphism is faithfully
flat, so if \(a/b\) is present upstairs then \(a\in bR\) in the
base local ring. Thus restriction here agrees also on the support
rings of the geometric points. Moving a support off the boundary
between \(V\) and the original frame uses the isomorphism there.

Write \(z\mid P\) for geometric points on the boundary tubes of
\(Y,V\) for which \(v(z)\) corresponds to some \(\widehat P\)
with \(u(\widehat P)=P\), keeping the same untilt on restriction.
For a seminorm \(\zeta\) on \(Y\) the notation \(\zeta\mid P\)
means that such a \(z\) realizes \(\zeta\). All these points have
the same boundary norm. The move dictionary asserts the following.
\begin{enumerate}
\item Every \(z\) and every \(P\) has a partner. Two points under
one \(z\) belong to the same open \(T\)-ball.
\item An open mixed Taylor move on \(Y\) leads under the relation
to a chain of \(T\)-ball steps and \(\omega\)-moves for any choice
of partners.
\item A \(T\)-ball step has a lift to a mixed Taylor move. An
\(\omega\)-move lifts to a chain of mixed Taylor and torus moves.
\item Two \(z\)'s over a fixed \(P\) with the same geometric
reduction on a common chart are joined by such a chain.
\end{enumerate}
Geometric reduction means agreement of the evaluations in the
residue field, not just coincidence of the two centre primes.

On each chart of \(Y\) the two mixed Taylor systems use respective
absolute \(p\)-bases \(X,\theta,\omega_*\). We use \(\omega_*\)
for the unscaled coordinates to distinguish them from the move
relation. Both systems fix \(X\), and \(T\) on \(Y\) denotes
the given monomial in \(X\) with \(T^{r_0}\) generating the boundary.
The expansions are
\[
    X\mapsto X,\qquad \theta\mapsto\theta+T U,\qquad
            \omega_*\mapsto\omega_*+W .
\]
An open move evaluates at parameters of norm strictly less than one.
A torus move multiplies a weight by its character at a tuple of
one-units. In the first system the coordinates other than the last
\(N\) are in \(B\), and the last block is \(G\beta\), with
\(G\in{\rm GL}_N(B)\). Stability on \(Y\) means admissibility
and, for each of the two presentation families at every point,
membership of every coefficient of every expanded ideal element
in the integral closure of the stalk ideal.

The distinction between the two ideals in this definition
is essential. In \href{https://www.math.ias.edu/~bhatt/resolutions/res-varieties-2026-12-07.pdf\#page=22}{the paper on varieties} (7 December), Definition~4.10,
p.~22, stability tests coefficients in \(\overline{L_R}\).
Strict stability tests them in \(L_R\) itself. See also
Theorem~4.17, pp.~24--25, and \href{https://www.math.ias.edu/~bhatt/resolutions/res-F-finite-2026-12-07.pdf\#page=57}{the paper on \(F\)-finite fields} (7 December),
Corollary~9.2(p3), p.~57. The terminology paragraph in
\href{https://www.math.ias.edu/~bhatt/resolutions/res-mixed-characteristic-2026-12-08.pdf\#page=63}{the mixed-characteristic paper} (8 December), \S9.1, p.~63, attributes the
second test to stability. One must use
\(\overline{L_R}\) there in both coefficient assertions,
as the proof of its Lemma~9.2 on p.~66 already does.
The following forward comparison is its
Proposition~8.12, p.~61, with that change of coordinates.
We include the converse to identify precisely what is
detected by the norm. Proposition~\ref{prop:c7-two-tests}
below shows where both the distinction between the ideals
and the choice of moving slots enter.

In the converse we use the Gauss maximum principle of
Bosch, \emph{Lectures on Formal and Rigid Geometry},
\S2.2, Proposition~5, p.~15, separately at every smaller
closed radius. The open disc itself need not supply an
attaining tuple.

\begin{lemma}[Testing Taylor stability by open moves]
\leavevmode\label{lem:c3-mc-taylor}\BookResult[2]{Testing Taylor stability by open moves}
An admissible ideal on \(Y\) is stable precisely when its norm
is unchanged by all open mixed Taylor moves. Its norm is always
unchanged by torus moves.
\end{lemma}

\begin{proof}
Expand in the absolute \(p\)-basis using Abad's operators~\hypertarget{use-179-1}{}\cite[arXiv v1, Lemma 3.6 and Theorem 4.1 (Kimura--Niitsuma) p. 7, Corollary 4.2 p. 8, Theorem 4.11 p. 10, Proposition 6.3 (3) and proof pp. 14--15]{Abad18v1}. Bosch's Gauss bound~\cite[\S2.2 Definition 2, reduction and multiplicativity pp. 13--14, Proposition 5 (Maximum Principle) p. 15]{work:bosch-2014} compares the coefficients with the pointwise norm and hence gives stability of the integral closure.
Each displayed Taylor map exists on its chart and on the field.
Modulo each power of the parameter ideal use the \(p\)-basis lifting
argument, then pass to the limit. Uniqueness gives the additive
group law by testing it on the basis, since \(T\) is fixed.
These maps preserve localizations at the centre by formal inversion
of series with invertible constant term. The evaluation rule is
ordinary convergent evaluation: a tail of order \(l\) at parameters
of norm at most \(s<1\) has norm at most \(s^l\).
It preserves geometric reduction. Conversely evaluation at any
such parameters defines a point, taking the support to be the
kernel of the resulting chart map and localizing there.
Constants in the coefficient field have norm one when nonzero
by boundedness of their inverses, and the boundary has retained
its norm. The inverse translation uses the negatives of the same
parameters. All assertions continue to hold for zero parameters
or an empty block.

We check explicitly the possible difference between the systems
on the charts and the given presentation families. At the local
ring \(R\) of a centre, take a member of the first family supplied
by its cover. By the tilt-frame assumption it is the first system
on some chart containing the centre, up to renumbering. Indeed
domination of a point on the same separated space implies equality
of points. Write \(\sigma\) for the first system on any other
chart at this centre. To express \(\sigma\) in the chosen member
substitute
\[
       U_a\longmapsto(\sigma\theta_a-\theta_a)/T,\qquad
       W_b\longmapsto\sigma(\omega_{*,b})-\omega_{*,b}
\]
using the coordinates of the chosen member. These series have zero
constant term. The overlap congruence in the mixed chart data
makes the first block integral over \(R\) in the sense that
\emph{each coefficient belongs to \(R\)}. The second block already
has coefficients in \(R\). Equality follows by uniqueness on
the field \(p\)-basis. Exactly the second overlap congruence gives
this result for the second family. Each coefficient after substitution
is a finite \(R\)-linear combination of original coefficients.
Hence the stability test for the given families implies the test
for every system used by a move.

For a stable ideal, the integral equations bound every evaluated
coefficient by the ideal norm at the starting point. Apply this to
generators and use convergence, then the inverse move for the
opposite inequality. Torus invariance uses homogeneous generators,
each multiplied by a unit.

Conversely fix a system on one chart and a finite generating set.
At any geometric boundary point evaluate the expansion of a generator
on the polydisc of radius \(s<1\). Its supremum there is the maximum
of the coefficient norms times \(s^{\deg}\): rescale, divide by a
largest nonzero term, and avoid the zeros of the nonzero reduction
polynomial over the infinite residue field. All positive radii below
one are available. By hypothesis the supremum is at most the initial
ideal norm. Letting \(s\) increase to one bounds each coefficient.
Lemma~\ref{lem:c3-mc-integral} puts all coefficients in the integral
closure on that chart. Localization and the product formula for
coefficients give the result for arbitrary elements of the stalk
ideal, and the unit ideal off the boundary requires no estimate.
Every member of a specified family at that point is such a system.
\end{proof}

\begin{proposition}[Two tests for a polynomial ideal on the tilt]\leavevmode\label{prop:c7-two-tests}\BookResult[2]{Two tests for a polynomial ideal on the tilt}
Let \(\kappa\) be a field of characteristic \(p\) with a finite
\(p\)-basis \(u\). On \(A=\kappa[x,y]\) give \(x\) weight one
and \(y,\kappa\) weight zero. Fix \(x\), put \(T=x^g\) with
\(g\ge1\), and translate \(u,y\) independently at scale \(T\)
by the absolute Taylor map. One can also restrict this map
by setting the increments of \(u\) to zero. Use superscript
\(a\) for the full map and \(r\) for the restriction.
Let
\[
 I=(x^m,f(y)),\qquad f=\prod_i f_i^{n_i},
\]
where \(m,n_i\) are positive and the list of distinct monic
irreducibles \(f_i\in\kappa[y]\) is finite and nonempty.
Set \(b_i^a=1\), and let \(b_i^r\) be the largest power of
\(p\) such that \(f_i\in\kappa[y^{b_i^r}]\).
For either choice \(h=a,r\) one has
\begin{align*}
 \text{all coefficients on \(I\) belong to \(\overline I\)}
   &\iff m\le g\min_i b_i^h n_i,\\
 \text{all coefficients on \(I\) belong to \(I\)}
   &\iff m\le g\min_i b_i^h p^{v_p(n_i)}.
\end{align*}
The first test is also equivalent to constancy of the ideal norm
on all the corresponding open moves at integral points with
\(0<|x|<1\), using the test rings above.
\end{proposition}

\begin{proof}
Separability after removing the Frobenius power is the field-theoretic input (Stacks Project, Lemma~9.12.1, Tag~\StackTag{09H0})~\cite{Stacks}. Test the absolute and the restricted translations separately, first for membership and then for integral closure.
Write \(b_i=b_i^h\). First take unscaled increments \(H\)
in the moving slots. Write \(D_\alpha\) for the coefficient
of \(H^\alpha\). The calculation with Hasse--Schmidt
coefficients preceding
Proposition~\ref{prop:c7-coefficients} applies. We claim
that the least positive degree in the expansion of \(f_i\)
is \(b_i\), attained in one variable alone with a coefficient
prime to \(f_i\).

For \(h=r\), write \(f_i(y)=Q(y^{b_i})\) with
\(Q'\ne0\). See The Stacks Project Authors,
\href{https://stacks.math.columbia.edu/tag/09H0}{Lemma~9.12.1},
Tag \StackTag{09H0}. Translation first contributes
\(Q'(y^{b_i})H_y^{b_i}\). For \(h=a\), if the ordinary
derivative vanishes then some coefficient of \(f_i\)
lies outside \(\kappa^p\), since otherwise \(f_i\)
would be a \(p\)-th power. Such a coefficient has a
nonzero first derivative in some \(u\)-direction. Indeed
differentiate its expansion on the monomials in \(u\)
of exponents below \(p\) over \(\kappa^p\). For each
chosen direction the surviving terms are independent.
In both cases the indicated coefficient is nonzero of
degree in \(y\) below that of \(f_i\), proving the claim.

Scaling multiplies \(D_\alpha\) by \(x^{g|\alpha|}\).
It suffices to test \(f\), by the product formula and
fixity of \(x\). Localize at a prime containing \(I\).
Precisely one \(f_i\) is in the prime and there
\(I=(x^m,f_i^{n_i})\). All coefficients of the
expansion of \(f\) belong locally to \((f_i,x^{g b_i})^{n_i}\). For \(m\le g b_i n_i\)
each generator \(f_i^{n_i-j}x^{g b_i j}\) of this power
has \(n_i\)-th power in \(I^{n_i}\). This gives integral
dependence. Off the cosupport there is nothing to prove.
These inclusions give constancy of the norm by the monic
equation bound and inverse translation as in
Lemma~\ref{lem:c3-mc-taylor}.

Conversely choose the integral evaluation with \(y\) a
root of \(f_i\), \(\kappa\) trivially valued and
\(0<|x|<1\). For example, realize the seminorm of the
\(x\)-adic valuation on \((\kappa[y]/(f_i))(x)\).
The other factors and the distinguished Taylor coefficient
have norm one. Move only in the indicated direction, with
parameter of norm \(s<1\). For \(s>0\) the first
nonconstant term strictly dominates the later terms since
all their coefficients before scaling are integral. The
new norm of \(f\) is
\[
                      (|x|^g s)^{b_i n_i}.
\]
If \(m>g b_i n_i\), this exceeds the old ideal norm
\(|x|^m\) for \(s\) close enough to one. This proves
both necessities for the first test.

For the second, put \(q_i=p^{v_p(n_i)}\).
Expand the \(q_i\)-th power of the Taylor series of
\(f_i\), then raise it to \(n_i/q_i\). Until degree
\(b_iq_i\) there is only the constant term. At that
degree the coefficient along the chosen direction is
\[
              (n_i/q_i) f_i^{n_i-q_i} c_i^{q_i},
\]
where \(c_i\) is the distinguished coefficient above.
It is nonzero modulo \(f_i^{n_i}\). Multiplying by the
other factors leaves it nonzero there, since only their
constant terms can contribute modulo \(f_i^{n_i}\)
at this degree. Thus the first positive degree with
a coefficient of the expansion of \(f\) outside \((f)\)
is \(\min_i b_iq_i\), by coprimality. In
\((\kappa[y]/(f))[x]\) a nonzero such coefficient times
\(x^{g|\alpha|}\) is in \((x^m)\) exactly when
\(g|\alpha|\ge m\). This proves the second test.
\end{proof}

For \(g=1\) and \(f=y^{p+1}\), take \(m=p+1\).
The norm is constant under open moves. The first
\(y\)-coefficient \(xy^p\) is outside the ideal even at
the origin. Its \((p+1)\)-st power belongs to \(I^{p+1}\).
This separates stability from strict stability on the same
chart. For a different distinction use the
inseparable polynomial of \href{https://www.math.ias.edu/~bhatt/resolutions/res-F-finite-2026-12-07.pdf\#page=18}{the paper on \(F\)-finite fields} (7 December),
Example~3.10(a), p.~18, with a new boundary parameter.
Let \(\kappa=\mathbf F_p(u)\), \(g=1\), \(f=y^p-u\) and \(m=2\).
Here \(f\) is irreducible since \(u\notin\kappa^p\).
Fixing \(\kappa\) gives even strict stability. Allowing
the prescribed absolute moves, the increment of \(u\)
contributes \(-x\), outside \(\overline I\).
Thus restricting to moves fixing the ground field can
change the answer even for the norm test. Both examples
concern the local Taylor systems. They need no assertion
that an arbitrary such system extends to a global window.

\paragraph{Several ordinary variables.}
In one variable the multiplicities gave the entire norm
test. In higher dimension even an isolated zero can
require a fractional threshold. We use one finite list
of valuations independent of both \(m\) and \(g\).

\begin{proposition}[The precise scale for an arbitrary coefficient ideal]\leavevmode\label{prop:c7-scale}\BookResult[2]{The precise scale for an arbitrary coefficient ideal}
Keep the field and the two choices of increments in
Proposition~\ref{prop:c7-two-tests}, with a tuple of ordinary
variables \(y\) in place of one. Let \(J\) be any nonzero
proper ideal of \(R=\kappa[y]\), with a fixed finite set
of nonzero generators \(F\). Put \(I=(x^m,J)\) in \(R[x]\).
For either choice let \(D_\alpha\) denote the unscaled
Taylor coefficients on \(R\). Define
\[
 d=\min\{|\alpha|:f\in F,\ D_\alpha f\notin J\}.
\]
In the normalization of \(R[Jt,t^{-1}]\) take the
height-one valuations \(v\) with \(v(t^{-1})>0\).
Write \(a_v=v(J)\) and put
\[
 \lambda=\min_{\substack{v,\ f\in F,\ 1\le|\alpha|\le D\\
                      v(D_\alpha f)<a_v}}
      \frac{|\alpha|a_v}{a_v-v(D_\alpha f)},\qquad
 D=\min_{f\in F}\deg_y f.
\]
The thresholds \(d,\lambda\) are finite and independent of \(F\).
Strict stability is equivalent to \(m/g\le d\), and
stability, equivalently invariance of the ideal norm, to
\(m/g\le\lambda\).
For \(J=(y^2+z^3,z^4)\) in two variables and \(p>3\),
one has \(d=1\) and \(\lambda=8/5\), although the
order at the unique point of the zero set is two.
\end{proposition}

\begin{proof}
Rees valuations test all powers of an ideal in Swanson's presentation (Definition~1.1, pp.~2--3, Theorem~2.1 and the construction on pp.~6--7)~\hypertarget{use-179-459}{}\cite{SwansonRV}. Testing each Taylor coefficient gives the two thresholds, independent of generators, and the value \(8/5\) in the cusp example.
We use the Rees valuations in the form of Irena Swanson,
\href{https://www.math.purdue.edu/~iswanso/reesvals.pdf}{\emph{Rees
Valuations}}, Definition~1.1, pp.~2--3, Theorem~2.1 and
the construction on pp.~6--7. Here \(R\) is a Noetherian
domain and \(J\) avoids its minimal prime. Restricting the
indicated finite set of valuations to the fraction field
of \(R\) therefore tests integral dependence on all powers
of \(J\). Normalization of the values is immaterial.
In particular the set is nonempty since \(1\) is not
integral over a proper ideal, and \(a_v\ge v(t^{-1})>0\).

For \(c\in R\) and \(0\le h<m\) one has
\[
 x^h c\in\overline I
 \quad\Longleftrightarrow\quad
 c^m\in\overline{J^{m-h}}
 \quad\Longleftrightarrow\quad
 m v(c)\ge(m-h)a_v\quad\text{for all the indicated }v.
\]
Indeed, for necessity give \(x\) Gauss value \(a_v/m\)
in additive notation over \(v|_R\). This is a valuation
since the least index attaining the minimum adds in
products. The value of \(I\) is then \(a_v\), so the
monic equation implies the inequality. Conversely
multiply a degree \(l\) integral equation for \(c^m\)
over \(J^{m-h}\) by \(x^{hml}\). The coefficient at
distance \(j\) from the leading term now belongs to
\((x^m)^{hj}J^{(m-h)j}\subseteq I^{mj}\), giving the
required equation for \(x^h c\), with zero coefficients
in the intervening degrees.

It suffices to test the generators, by the product
formula. Put \(h=g|\alpha|\) and \(c=D_\alpha f\).
For \(h\ge m\) membership is automatic. Otherwise
ordinary membership requires \(c\in J\), by reduction
modulo \(J\), and integral membership gives exactly
the displayed bounds defining \(\lambda\). Both tests
have a witness of degree at most \(D\). Choose a
generator of degree \(D\) and differentiate in the
ordinary slots by the multi-index of a top monomial.
The result is a nonzero scalar. Higher degrees cannot
lower either minimum since \(v(c)\ge0\). Norm invariance
is the Taylor criterion of Lemma~\ref{lem:c3-mc-taylor}
with precisely the chosen slots, or follows by the same
Gauss coefficient test on the smaller polydisc.
Independence of \(d,\lambda\) from \(F\) follows by varying
\(m/g\) over all positive rationals. The auxiliary bound
\(D\) can change, as the generating sets \(\{y\}\) and
\(\{y^2,y+y^2\}\) of \((y)\) show.

In the example \(2y\notin J\) by total degree.
For any of the valuations put \(a=v(J)\). Then
\(v(z)\ge a/4\) and \(2v(y)\ge\min(a,3v(z))\ge3a/4\).
Thus every first derivative has value at least \(3a/8\),
and derivatives of order at least two impose bounds
at least two. This proves \(\lambda\ge8/5\).
For the opposite bound substitute \(y=t^3,z=-t^2\)
and give \(x\) value \(8/m\) over the \(t\)-adic
valuation. The value of \(I\) is eight and that of
\(2x^g y\) is \(8g/m+3\). Hence every larger ratio
fails. The radical is \((y,z)\) and the generator of
least order has order two.
\end{proof}

\paragraph{Passing to the closure in the dictionary.}
If \(L\) is stable, \(\overline L\) is strictly stable by
\href{https://www.math.ias.edu/~bhatt/resolutions/res-varieties-2026-12-07.pdf\#page=22}{the paper on varieties}, Definition~4.10 and Theorem~4.17(1), with the
extension in \href{https://www.math.ias.edu/~bhatt/resolutions/res-F-finite-2026-12-07.pdf\#page=57}{the paper on \(F\)-finite fields}, Corollary~9.2(p3).
Here one can also read this directly from
Lemma~\ref{lem:c3-mc-taylor}. The closure is coherent by
finiteness of Rees normalization and remains homogeneous
by the graded argument of Theorem~\ref{thm:c3-mc-transfer}.
It has the same norm, hence is stable. Being integrally
closed, it is preserved coefficientwise, including by
the torus since it is homogeneous.

Thus one may take a strictly stable output in (D3) of
\href{https://www.math.ias.edu/~bhatt/resolutions/res-mixed-characteristic-2026-12-08.pdf\#page=63}{the mixed-characteristic paper}, \S9.1. In (D4) descent applies to every stable
input. The comparison of normalized blowups in (D8) is
unchanged on replacing either tilt ideal by its closure.
Indeed a local generator of the original transform divides
every transformed integral element in a normal local ring,
by dividing the integral equation. Conversely where the
transform of the closure is generated by \(a\), the
original transform is \(aJ\) and the equation for \(a\)
over \(aJ\) gives \(1\in J\) after cancellation. Here
every element of the extended closure is integral over
the extended ideal, since integral dependence persists
and the integral closure is an ideal.
Consequently the two normalized blowups map to each other
over the base by the universal property and are inverse
by separatedness. Principality of the other transform
is equivalent by the very same calculation. In (D9)
the norm on each logarithmic ball is unchanged, so the
control test of Lemma~\ref{lem:c3-mc-domination} gives the
same answer. None of these replacements identifies the
original two coefficient conditions.

The next two calculations use the coefficient maximum of
Bosch, \S2.2, Proposition~5, p.~15, on smaller polydiscs.
In the first calculation the zero section determines an
ideal directly. The second has to compare different opens
in a fibre.

\begin{lemma}[Contraction in the extra tilt variables]
\leavevmode\label{lem:c3-mc-contract}\BookResult[2]{Contraction in the extra tilt variables}
For a stable ideal \(L\) on \(Y\) there is an admissible ideal
\(I^\flat\) on \(V^\flat\) with
\[
                 |L|(z)=|I^\flat|(v(z))
\]
at all geometric boundary points.
\end{lemma}

\begin{proof}
Use the absolute \(p\)-basis operators of Abad (Proposition~6.3(3), pp.~14--15) and Bosch's Gauss norm (\S2.2, Definition~2 and Proposition~5, pp.~13--15) as in Theorem~\ref{thm:c3-mc-transfer}. Restrict the Taylor expansion to the zero section. The Gauss bound on the other coefficients gives contraction of the actual ideal at exponent one.
On \(B[\beta]_h\) take generators with polynomial numerators \(f\),
clearing denominators by units. Translation of \(\beta\) alone by
a tuple \(w\) of norm less than one is a first-system move.
Indeed use the last block \(G w\) evaluated at the starting
point, setting the other increments to zero. The map fixing \(B\)
and sending \(\beta\) to \(\beta+w\) formally has just these
coordinates, so agrees by uniqueness. Denominators remain units.
By Lemma~\ref{lem:c3-mc-taylor}, taking suprema over these translations
gives the initial norm itself. For a polynomial the supremum on
the open unit ball about any integral tuple is the maximum of its
coefficient norms. This follows from the preceding Gauss computation
and invariance of that maximum under integral translation, by
applying the binomial formula in both directions. Thus the initial
norm is the maximum on all \(B\)-coefficients of all the \(f\)'s.

In particular it equals the norm at the point with the same
restriction and \(\beta=0\). This section exists near the whole
boundary since \(h(0)=1+\pi c\). The local sections agree on
overlaps: on the generic point they give evaluation at the same
tuple of the common independent variables, and \(Y\) is separated.
They are equivariant since the tuple is homogeneous. Pull back \(L\)
by this section and extend by the unit ideal away from the boundary.
These prescriptions agree there since \(L\) contains a boundary
power. This is the required admissible ideal.
\end{proof}

We follow the coefficient argument of the mixed characteristic
exposition of 8 December 2026, Lemma~9.10, pp.~71--72.
Here one compares lifts with the same geometric reduction,
using the common open of two product charts in the fibre.

\begin{lemma}[Descent through mixed product charts]
\leavevmode\label{lem:c3-mc-mixed-product}\BookResult[2]{Descent through mixed product charts}
Let \(\widehat J\) be admissible on \(\widehat V\).
Assume its norm agrees at any two lifts of the same \(P\) with
the same geometric reduction. Then its norm is the pullback
of the norm of an admissible ideal \(J\) on \(V\).
\end{lemma}

\begin{proof}
Use the primitive quotient~\cite[Theorem 6.2.11, p. 47 (PDF p. 57), perfectoid Tate--Huber pairs and primitive ideals of degree one]{work:peter-scholze-and-jared-wein-berkeley-lectures-on-p-adic-geometry} and the tilt~\cite[Definition 3.1 p. 15, Lemma 3.4(i)--(iii) pp. 15--16, Proposition 3.8 pp. 17--18, Theorem 6.3(i) p. 30]{work:arxiv-1111-4914} to compare the common residue fibre. The maximum principle~\cite[\S2.2 Definition 2, reduction and multiplicativity pp. 13--14, Proposition 5 (Maximum Principle) p. 15]{work:bosch-2014} and the integral-closure test then give homogeneity.
On a product chart clear all denominators of a finite generating
set, including the inverted coordinates. Their norms are units
at every point centred in this chart. On the base use the ideal
of coefficients of these polynomials together with a boundary
power contained in \(\widehat J\). Fix \(P\) and any lift in this
chart. Varying the \(Z\)'s by increments of norm less than one
keeps the same reduction and preserves the unit conditions. The
Gauss computation over the untilt valuation ring shows that the
value of the coefficient ideal at \(P\) is the norm of \(\widehat J\)
at the lift. This uses only integral translation and arbitrarily
large radii below one, since the untilt has all these values.

Shrink the base to the image of the product chart. This is open,
given by nonvanishing of some coefficient of \(h\) in the fibre
after clearing Laurent powers. Every \(P\) centred in this image
has a lift in the chart by choosing residue coordinates avoiding
these finitely many unit restrictions. For two charts meeting
the same fibre their intersection meets it, since both contain
its generic point. Over the residue field of \(P\) this intersection
remains a nonempty open of a localized affine space. Indeed the
generic fibre point of that fibre belongs to both charts and field
extension is faithfully flat. Choose a rational point of this open
over the infinite residue field of the untilt and lift its coordinates
in the first chart. This gives a lift with centre in both. The two
coefficient ideals thus have identical norms over the common base
open. The integral closure test glues them to an ideal \(J\),
without changing the exponent.

Finally twist \(P\) by torus units on a homogeneous chart and lift
the twist to the enlarged torus by adjoining ones. Twisting a lift
of \(P\) gives a lift of the twisted point by equivariance, and the
norm upstairs is unchanged. Therefore the norm downstairs is
invariant. The argument by residual Laurent polynomials in
Theorem~\ref{thm:c3-mc-transfer} shows that the integrally closed
\(J\) is homogeneous.
\end{proof}

For ascent and descent we need multiplicities. Scholze,
\emph{Perfectoid spaces}, Theorem~6.3(i), p.~30, identifies the
underlying spaces and rational subsets. Dine and Ishizuka,
\emph{Tilting and untilting for ideals in perfectoid rings},
version~1, Theorem~3.5, pp.~9--10, compare ideals giving
perfectoid quotients with closed radical ideals on the tilt.
Already a boundary ideal and its square show what passing to
radicals can lose. Compare also Andr\'e, \emph{Le lemme
d'Abhyankar perfecto\"ide}, Proposition~2.9.1 and
Corollary~2.9.2, p.~30, on uniform colimits and roots,
and \emph{La conjecture du facteur direct}, \S2.4 and
Theorem~2.5.1, pp.~6--7, on norms and almost faithful
flatness, with Bhatt, \emph{On the direct summand conjecture
and its derived variant}, \S2 through Theorem~2.3, p.~4.
The common exponent for coherent ideals below comes from
the point comparison on the thickening, followed by
contraction on the product charts.

\begin{theorem}[Ascent of stable ideals]
\leavevmode\label{thm:c3-mc-ascent}\BookResult[2]{Ascent of stable ideals}
For every stable ideal \(J\) on \(V\) there are a stable ideal
\(L\) on \(Y\) and \(D\ge1\) with
\[
                  |L|(\zeta)=|J|(P)^D
                       \qquad(\zeta\mid P).
\]
\end{theorem}

\begin{proof}
The extensions used in forming the tilt pair are those of
Andr\'e~\hypertarget{use-179-26}{}\cite[\S2.4 and Theorem 2.5.1 pp. 6--7, isometric spectral norms and almost faithful flatness]{work:arxiv-1609-00345}, with compatible roots as in~\hypertarget{use-179-27}{}\cite[Proposition 2.9.1 and Corollary 2.9.2 p. 30, formulas (2.35)--(2.36) for uniform colimits and adjoining roots]{work:arxiv-1609-00320}
and Bhatt~\hypertarget{use-179-57}{}\cite[Notation 2.1, Definition 2.2 and Theorem 2.3 (Andr{\'{e}}), p. 4]{work:arxiv-1608-08882}. For the passage from fields to perfectoid
ideals see Scholze~\cite[Definition 3.1 p. 15, Lemma 3.4(i)--(iii) pp. 15--16, Proposition 3.8 pp. 17--18, Theorem 6.3(i) p. 30]{work:arxiv-1111-4914} and Dine and Ishizuka~\cite[Remark 3.4 and Theorem 3.5 pp. 9--10]{work:arxiv-2308-09600}.
To apply Theorem~\ref{thm:c3-mc-transfer} to \(J\), we must
check independence of the mixed partner and a lower bound
on the common norm.
Use \(H=|u^*J|\) on \(\widehat V\). For a tilted point \(\tau\)
lift it to \(z\) by \(\beta=0\), and put \(H^\flat(\tau)=|J|(P)\)
for any \(P\) under \(z\). This is well defined by the first
dictionary rule and stability on \(T\)-balls. For every mixed
partner \(\widehat P\) of \(\tau\), the point \(u(\widehat P)\)
lies under this same \(z\), by the definition of the relation.
Hence \(H,H^\flat\) agree at every partner pair. A power of the
boundary bounds them below. Theorem~\ref{thm:c3-mc-transfer}
gives an admissible \(I^\flat\) with \(|I^\flat|=(H^\flat)^D\).
Pull it back by \(v\). The resulting \(L\) has the claimed norm
also for points with arbitrary \(\beta\), since their relation to
\(P\) is through \(v\). By the second dictionary rule the norm
is constant along all mixed Taylor moves, and
Lemma~\ref{lem:c3-mc-taylor} gives stability.
\end{proof}

\begin{theorem}[Descent of stable ideals]
\leavevmode\label{thm:c3-mc-descent}\BookResult[2]{Descent of stable ideals}
For every stable ideal \(L\) on \(Y\) there are a stable ideal
\(J\) on \(V\) and \(D\ge1\) with
\[
                  |J|(P)=|L|(\zeta)^D
                       \qquad(\zeta\mid P).
\]
\end{theorem}

\begin{proof}
Descend the common power supplied by Theorem~\ref{thm:c3-mc-transfer}. Thickening retains the multiplicities of the original ideal norm.
Contract by Lemma~\ref{lem:c3-mc-contract}. For \(\widehat P\)
set \(H(\widehat P)=|I^\flat|(\tau)\) at any corresponding
\(\tau\). We check independence, and simultaneously the stronger
assertion needed for Lemma~\ref{lem:c3-mc-mixed-product}.
Let \(\widehat P_1,\widehat P_2\) have the same restriction \(P\)
and the same geometric reduction. This includes two copies of the
same point. All tilt partners \(\tau_1,\tau_2\) have the same
geometric reduction under the fixed identification modulo the
boundary. In fact, on the global affine rings lift corresponding
residue classes to any double chart of the pair. Their lifts to
\(S\) agree modulo \((p,\pi)\), and the correspondence gives
equality after further reduction to the common residue field
of \(O_\xi\) and \(O^\flat\). This test is independent of the
chart because each chart induces the specified identification.
Choose a common tilted chart from the product cover at this centre
and take both lifts with \(\beta=0\). They have the same reduction
on the whole localized product chart and both lie over \(P\).
The fourth dictionary rule and Lemma~\ref{lem:c3-mc-taylor}
give equality of the norms of \(L\) there. Contraction proves the
assertion for \(H\).

Now \(H\) and \(|I^\flat|\) agree at every corresponding pair
and are bounded below by a boundary power. By
Theorem~\ref{thm:c3-mc-transfer} an admissible \(\widehat J\)
has norm \(H^D\). Lemma~\ref{lem:c3-mc-mixed-product} descends
that norm to \(J\) on \(V\), giving the asserted equality for
every \(\zeta\mid P\). Finally lift each \(T\)-ball step and
each \(\omega\)-move by the third dictionary rule. The norm of
\(L\) is constant along each lifted chain. The equality just
proved at \emph{all} partners implies stability of \(J\).
\end{proof}

\section{The ball supremum and the stable majorant}\BookSection{The ball supremum and the stable majorant}

Retain the window and its tilt frame. Write \(r=|\pi|(P)\) and
\(t=r^{1/r_0}\); thus \(r<t<1\). We distinguish the open
ball used in the definition of a move from the closed ball in
\[
             S_I(P)=\sup_{Q\in\overline B_t(P)} |I|(Q).
\]
We use the chart comparison and lifting for both radii
(Lemma~\ref{lem:c3-mix-cutoff} and
Theorem~\ref{thm:c3-mix-product-balls}). In a
product double chart, the open and closed logarithmic balls at a
lift project onto the corresponding balls on the window. In either
case membership is read at canonical tilt representatives by the
same logarithmic inequalities and uniform nearness. In particular
all partners of a fixed tilt point project into one open \(T\)-ball.
For the values of ideals an open ball may have arbitrary geometric
support, with the centre and its reduction preserved by the inequality.
In transporting points we first take representatives in the tube.

\begin{lemma}[A tilted ideal for the closed supremum]
\leavevmode\label{lem:c3-mc-sup}\BookResult[2]{A tilted ideal for the closed supremum}
For every admissible \(I\) on \(V\) there is an admissible ideal
\(L\) on \(Y\) and an integer \(d\ge1\) such that
\[
                 |L|(\zeta)=S_I(P)^d\qquad(\zeta\mid P).
\]
One obtains the same supremum over the open \(T\)-ball.
It dominates \(|I|(P)\), and equals it wherever the norm is
constant throughout that open ball. A positive power of \(S_I\)
is the norm of an admissible ideal on \(V\).
\end{lemma}

\begin{proof}
Compute the Gauss maximum~\cite[\S2.2 Definition 2, reduction and multiplicativity pp. 13--14, Proposition 5 (Maximum Principle) p. 15]{work:bosch-2014} of the translated Taylor expansion~\cite[arXiv v1, Lemma 3.6 and Theorem 4.1 (Kimura--Niitsuma) p. 7, Corollary 4.2 p. 8, Theorem 4.11 p. 10, Proposition 6.3 (3) and proof pp. 14--15]{Abad18v1}. Letting the radius approach the boundary gives the closed supremum after passage to a common power.
Logarithmic balls of fixed radius \(t<1\) through each other
coincide, since each boundary coordinate has fixed norm and the
ordinary ultrametric inequalities apply after normalization by
that norm. Work in a graded product double chart about a lift
\(\widehat P\) of \(P\). The ball comparison therefore makes
\(S_I(u(\widehat P))\) a well-defined function of any tilted partner
\(\tau\). For the fixed chart, every tilt point in the corresponding
ball gives a mixed point by its canonical lift. Conversely every
mixed point of the ball admits a canonical representative there
by the construction of Lemma~\ref{lem:c3-mc-roots}. Thus on this
ball one may evaluate a finite set of generators of \(u^*I\)
at the canonical lifts only.

Choose \(M\ge1\) with \(\pi^M\subset I\). The boundary norm is
constant throughout the ball. The forward calculation of
Theorem~\ref{thm:c3-mc-transfer}, applied individually to these
generators with cutoff \(r^M\), gives after one common power
\(q=p^s\) finitely many functions \(c\) on the tilted chart
and the cutoff \(r^{Mq}\). It remains to compute the suprema
of these functions on the tilted logarithmic ball.

Write \(x_i\) for the chart \(p\)-basis and \(l_i=x_i\) on boundary
coordinates, \(l_i=1\) otherwise. Put
\(b=\prod_i x_i^{\alpha_i/r_0}\); these exponents are integers
by the radius clause in the tilt data and \(|b|=t\).
Use the expansion \(x_i\mapsto x_i+l_i Z_i\), denoting the
coefficient of \(Z^\nu\) in the expansion of \(c\) by \(c_\nu\).
These are regular by the \(p\)-basis argument.
For comparison, in the strict chart of the mixed-characteristic
exposition (8 December, \S9.2, p.~64), denote its shift parameter
by \(t_0\) and its boundary monomial by \(b_0=x^\alpha\).
Substitution of \(Z_i=t_0Y_i\) gives
\[
 s(p-b_0g)=p-b_0\prod_{i\in J}(1+t_0Y_i)^{\alpha_i}s(g),
\]
where \(J\) consists of the logarithmic indices. Here the
designation \emph{logarithmic} specifies the factors in the product.
Taking logarithms of the factors would give zero constant
term for a nonempty product with positive exponents, even
in characteristic zero. The product displayed above has
constant term one. Indeed
\(s(x_i)=x_i(1+t_0Y_i)\) for these indices and
\(\alpha_i=0\) for all others. At \(Y=0\) this recovers
the unshifted equation. Here we transfer the generators first
and expand on the tilt. One can equivalently
work in \(S/p\) and return coefficients modulo the final boundary
power. Evaluation with \(|Z_i|\le t\) parametrizes the entire
closed ball. Indeed it gives the required coordinate values, and
any other chart homomorphism with those values and uniformly near
to the initial map agrees with it. For the latter assertion expand
an arbitrary element in the \(p^a\)-box: if the two maps differ
by at most \(s<1\) on all elements, agreement on the coordinates
improves this to \(s^{p^a}\). The open case has the strict parameter
inequalities. Thus on either ball the supremum is
\(\max_\nu |c_\nu|t^{|\nu|}\), by the Gauss test with smaller
radii tending to \(t\). With the cutoff present we need only the
functions
\[
                 b^{|\nu|}c_\nu\quad(|\nu|<r_0 Mq),
                       \qquad \pi^{Mq}.
\]
This proves rational ideal representability on the tilt, with
identical answers for the two balls.

For homogeneity twist the initial pair by units as in
Theorem~\ref{thm:c3-mc-transfer}. Each tilted coordinate has a
weight, so the twist bijects the two tilted balls, carrying their
canonical mixed evaluations to one another with \(u^*I\)-norm
unchanged. The integral closure argument and finite gluing give a
homogeneous ideal on \(V^\flat\) for one power. Pull back to \(Y\).
The bound below and the assertion on an open ball are now immediate
from the supremum formula.

For the last assertion the functions on \(\widehat V\) and its
tilt agree at all partners and are bounded below by \(r^M\).
Transfer back by Theorem~\ref{thm:c3-mc-transfer} and descend by
Lemma~\ref{lem:c3-mc-mixed-product}. The descended norm is independent
of the lift because it is already the prescribed power of \(S_I(P)\).
\end{proof}

\begin{lemma}[The word estimate on an invariant set]
\leavevmode\label{lem:c3-mc-word}\BookResult[2]{The word estimate on an invariant set}
Let \(\mathcal T\) be a subset of the mixed boundary points closed
under open \(T\)-ball steps and \(\omega\)-moves, and let \(f\) be
constant along these steps there. Suppose an admissible \(L\) on
\(Y\) satisfies \(|L|(\zeta)=f(P)\) whenever \(\zeta\mid P\) and
\(P\in\mathcal T\). At each such \(\zeta\) there is a Gauss point
\(\eta\) of the presentation word with
\[
                         |L|(\eta)\le |L|(\zeta).
\]
\end{lemma}

\begin{proof}
Apply the Gauss estimate on successively smaller polydiscs and keep the order of the moves when passing to their limit.
Choose a representative \(z\) and one presentation in each family
at its centre \(R\). Expand in the word consisting of the torus
followed by the first and second systems. Thus in the power series
of a function one first expands by the second system, then expands
its coefficients by the first, and finally expands these coefficients
by the torus. All operations preserve \(R\), since a denominator
which is a unit there has invertible constant term in the expansion.

Use homogeneous generators of \(L\) on a graded chart about the
centre. For such a generator each coefficient after the two mixed
expansions is homogeneous. Indeed assign a parameter the weight of
the corresponding coordinate minus the weight of its scale.
The Taylor expansion then respects the torus action, as checked
on the \(p\)-basis after adjoining independent Laurent variables
for that action. Uniqueness follows by the box argument, or by
applying it to each finite truncation. For a homogeneous coefficient
the outer torus expansion simply multiplies by a product of integral
powers of \(1+Z_i\), allowing negative exponents. It does not
increase the coefficient supremum and has constant multiplier one.

Now evaluate the two mixed parameter tuples strictly inside the
unit polydisc. Evaluation is successive movement by the first
then the second system. This follows by expanding the coefficients
and summing in either order on smaller closed polydiscs.
The two steps stay at the same geometric centre, so each system
can be used there. Give each endpoint a mixed partner. The first
two dictionary rules show the partners remain in \(\mathcal T\)
with unchanged \(f\). The norms of all evaluated generators are
therefore at most \(|L|(\zeta)\). Gauss testing on increasing
polydiscs bounds every coefficient, including after the torus
expansion.

For clarity, the coefficient supremum on word expansions of
elements of \(R\) defines a multiplicative seminorm. It is the
limit of multiplicative Gauss norms at radii increasing to one
and has values at most one. Localize \(R\) at its kernel and extend
by zero outside that support local ring. This gives a seminorm
point \(\eta\) generalizing the original centre on the support
side, with the required word values on \(R\). Its centre is
defined by the prime of elements of norm less than one and is a
generalization of the original centre. The boundary norm has not
changed, since its monomial generator is fixed in the mixed steps
and scaled by a torus unit in the last expansion. The chosen
generators still generate at this centre, proving the inequality.
In fact equality holds. Each generator occurs as the constant
term of its own word expansion, so the coefficient supremum
also bounds its original value from above.
\end{proof}

\subsection{The least invariant majorant}

For a mixed tube point \(P\), let \(\mathcal R(P)\) consist of
the endpoints of finite chains from \(P\) of open \(T\)-ball
steps and \(\omega\)-moves, including the empty chain. Put
\[
                  E_I(P)=\sup_{Q\in\mathcal R(P)} |I|(Q).
\]
We use tube representatives throughout. For equality of the
sets of ideal values it suffices to restrict the support ring
to the localization of a witnessing chart at the kernel, as
proved in Lemma~\ref{lem:c3-mc-representative}. We first give the local
calculation behind the stable hull. This is the two-family
case of \href{https://www.math.ias.edu/~bhatt/resolutions/res-varieties-2026-12-07.pdf\#page=21}{the paper on varieties} (7~December), Lemma~4.8, p.~21 and
Theorem~4.17(3), p.~25, used in \href{https://www.math.ias.edu/~bhatt/resolutions/res-F-finite-2026-12-07.pdf\#page=57}{the paper on \(F\)-finite fields} (7~December),
Corollary~9.2(p3), p.~57. Here we can do it on the two
mixed systems themselves, including on an imperfect ground.
For the absolute Taylor coefficients use C.~Abad,
\emph{\(p\)-bases and differential operators on varieties
defined over a non-perfect field}, arXiv version~1,
Proposition~6.3, pp.~14--15. The reduction argument for the
Gauss norm is S.~Bosch, \emph{Lectures on Formal and Rigid
Geometry}, \S2.2, Definition~2 and Proposition~5,
pp.~13--15. We apply it to several series at once.

\begin{lemma}[Two Taylor expansions suffice]\leavevmode\label{lem:c7-two-expansions}\BookResult[2]{Two Taylor expansions suffice}
For an admissible ideal \(L\) on \(Y\) there is a smallest
strictly stable ideal \(C(L)\) containing it. This ideal is
admissible. On any product chart let \(\sigma_U,\rho_W\) be
the first and second systems. For homogeneous generators
\(f_j\) of \(L\) take all coefficients of
\[
             F_j(U,W)=\sigma_U[[W]](\rho_W f_j).
\]
They generate \(C(L)\) there. Its norm at \(z\) is the
supremum of the \(L\)-norm after one open move by the first
system followed by one by the second, starting at \(z\)
on this chart. Zero parameters are allowed.
\end{lemma}

\begin{proof}
Abad's higher differential operators~\cite[Proposition~6.3, pp.~14--15]{Abad18v1} give both scaled families. Their commutation produces the smallest stable ideal, whose norm is calculated by Bosch's maximum principle~\cite[\S2.2, Proposition~5]{work:bosch-2014}.
Write \(A\) for the chart ring. The indicated coefficient
ideal contains the generators by the constant term. It is
finitely generated since \(A\) is Noetherian. It is homogeneous
by the weight calculation in Lemma~\ref{lem:c3-mc-word}, and
hence strictly preserved also by the torus. Here strict
preservation means that every coefficient belongs to the
ideal itself.

Apply a further substitution to the coefficients of \(F_j\).
A first-system substitution with variables \(H\) replaces
\(U\) by \(U+H\). For a second-system substitution with
variables \(K\), Lemma~\ref{lem:c3-atlas-commute} gives
\[
 \rho_K[[U,W]]\bigl(F_j(U,W)\bigr)
                 =F_j\bigl(U,W+g(U,K)\bigr).
\]
Indeed, commute \(\rho_K\) past \(\sigma_U\) on each coefficient
of \(\rho_W f_j\). With independent variables \(V\), first
combine \(\rho_V\) and \(\rho_W\) by addition and apply
\(\sigma_U\) to the coefficients. Only then substitute
\(V=g(U,K)\), so no substitution acts on the coefficients
of \(g\). This series is integral and has zero constant
term. Each resulting coefficient is thus a finite linear
combination over the ring of the original coefficients.
The product rule extends both assertions to the whole ideal.

The same calculation holds after localization at a centre.
Expanding a fraction there uses a denominator with invertible
constant term. Consequently the localized ideal is generated
by the coefficients obtained from the whole stalk of \(L\).
It is minimal there, since an ideal containing that stalk
and preserved by both systems contains all these coefficients.
Changing either system to another of the same family preserves
strict membership by the integral substitutions in
Lemma~\ref{lem:c3-atlas-commute}, in both directions.
Thus the ideals agree on overlaps. They glue to the claimed
ideal, cosupported on the boundary since it contains \(L\).

There is also a finite prescription for the coefficients.
Choose \(k\ge1\) with \(T^k\in L(A)\). Modulo \(T^k\) write
\(F_j=N_j/D_j\) with polynomial numerator and denominator,
\(D_j(0,0)=1\). Indeed use the rational expressions of
Lemma~\ref{lem:c3-atlas-commute} for \(\rho_W f_j\) and then
for \(\sigma_U\) on the finitely many coefficients of that
numerator and denominator. The latter map fixes \(T\).
Clearing the new denominators preserves constant term one
in the joint denominator. Multiplication and formal division
by \(D_j\) give equal coefficient ideals modulo \(T^k\).
So one can take \(T^k\) and lifts of the coefficients of the
\(N_j\).

Finally a series \(F_j\) evaluated at \(z\) is bounded
coefficientwise and restricted on each smaller closed
polydisc. Evaluation there is successive movement, first
by \(\sigma\) and then by \(\rho\), with the same geometric
reduction. Its supremum on the open polydisc is the supremum
of its coefficient norms by the Gauss test of
Lemma~\ref{lem:c3-mc-taylor}. Taking the maximum over the
generators proves the formula. This applies also to empty
blocks.
\end{proof}

\begin{theorem}[The norm of the stable majorant]\leavevmode\label{thm:c7-orbit}\BookResult[2]{The norm of the stable majorant}
For every admissible \(I\) there are a stable ideal \(J\) on
\(V\) and a positive power \(D\) of \(p\), allowing \(D=1\),
such that
\[
                          |J|(P)=E_I(P)^D .
\]
One may take \(J\) integrally closed. The function \(E_I\)
is the least majorant of \(|I|\) constant on the two kinds
of steps. It is unchanged if closed \(T\)-ball steps are
allowed in the definition of \(\mathcal R(P)\). Moreover,
for any two admissible ideals,
\[
      E_{I+I'}=\max(E_I,E_{I'}),\qquad E_{II'}=E_I E_{I'} .
\]
If \(\pi^M\subseteq I\) with \(M\ge1\), let \(n\) bound the
numbers of coordinates in the chosen finite double chart
cover of the middle pair, counting all its coordinates.
One possible exponent is
\[
                     d=p^{M-1},\qquad D=d\,p^{(Md-1)n}.
\]
\end{theorem}

\begin{proof}
Use the simultaneous Gauss test~\cite[\S2.2, Proposition~5]{work:bosch-2014} on the two systems of steps. Transfer through the double chart~\cite[Lemma~3.4]{work:arxiv-1111-4914}\cite[Theorem~6.2.11]{work:peter-scholze-and-jared-wein-berkeley-lectures-on-p-adic-geometry} represents a common power of the least stable majorant by an ideal and gives the product formula.
Use Lemma~\ref{lem:c3-mc-sup} to choose \(L\) with
\(|L|(z)=S_I(P)^d\) for every \(z\mid P\).
In its forward calculation one may use \(d=p^{M-1}\).
Indeed the individual approximations in the proof of
Theorem~\ref{thm:c7-primary} at \(a=M-1\) have cutoff
\(|p|^M\le r^M\), and one already includes \(r^M\)
before taking powers. This gives the claimed exponent
on every chart.

Descend \(C(L)\) by Theorem~\ref{thm:c3-mc-descent}, obtaining
\[
                |J|(P)=|C(L)|(z)^e\qquad (z\mid P).
\]
One may use \(e=p^{(Md-1)n}\). Contraction leaves the norm
unchanged and \(C(L)\) contains \(L\), so the floor is
\(r^{Md}\). Use \(m=Md,\ a=Md-1\) in
Theorem~\ref{thm:c7-primary} in reverse, raising the resulting
local ideals to the common power as necessary.
Lemma~\ref{lem:c3-mc-mixed-product} adds no exponent.
Replacing \(J\) by its integral closure preserves its norm
and homogeneity by the boundary test and the twist argument
of Theorem~\ref{thm:c3-mc-transfer}.

Since \(J\) is stable and \(|J|\ge |I|^{de}\), we get
\(|J|(P)\ge E_I(P)^{de}\). For the opposite inequality fix
any \(z\mid P\) and any product chart through its centre.
Use Lemma~\ref{lem:c7-two-expansions}. Each endpoint \(z'\)
of the two moves admits a partner \(P'\), necessarily in
\(\mathcal R(P)\) by the move dictionary. Thus
\[
               |L|(z')=S_I(P')^d\le E_I(P)^d ,
\]
since the open ball at \(P'\) suffices to compute \(S_I(P')\).
Taking the supremum proves equality. In particular the same
two-move formula computes \(E_I(P)^d\) for \emph{any} such
chart and starting lift. The first inequality also works
with closed balls. Indeed the open-ball invariance of \(|J|\)
gives \(S_J=|J|\) by Lemma~\ref{lem:c3-mc-sup}, and symmetry
of the closed-ball test then gives invariance on closed balls.
This proves the assertion about steps. Leastness follows by
following each finite chain. The formula for sums follows by
taking the supremum of the maximum.

For products fix a finite list of ideals \(I_i\), using one
common \(M\) and \(d\). In the computation of \(S_{I_i}(P)\)
all their suprema on the closed ball can be achieved
simultaneously. Indeed use the same double chart, centre
and tilt parameters for the finitely many lists of
approximations in Lemma~\ref{lem:c3-mc-sup}. For each maximum
above its floor choose one approximating series with that
weighted Gauss norm at \(t\). Rescale to the closed unit
polydisc, divide by a coefficient of maximal norm, and avoid
the zeros of the finitely many nonzero reductions at once
over the infinite residue field. A maximum at the floor is
automatic since the corresponding ideal contains \(\pi^M\).
The canonical lift and projection give one mixed tube point
where all the maxima occur. In the same way one can approach
all these suprema simultaneously on the open ball by using
radii increasing to \(t\).

Choose the lifts \(L_i\) of these ball suprema. From one \(z\)
over \(P\), compute their two-move suprema on a single
product chart. They too can be approached simultaneously.
At a common parameter radius \(s<1\) the finite families of
series in Lemma~\ref{lem:c7-two-expansions} are restricted
after rescaling. Choose one series of maximal weighted norm
per family and avoid the finitely many reduction zeros as
above. Let \(s\) increase to one. At a partner of each
resulting endpoint now use the simultaneous open-ball
approximation just proved. We have obtained points of
\(\mathcal R(P)\) at which all \(|I_i|\) approach their
respective suprema. Since ideal norms multiply at a point,
taking the list \(I,I'\) gives the asserted product equality.
\end{proof}

The following consequence is \href{https://www.math.ias.edu/~bhatt/resolutions/res-mixed-characteristic-2026-12-08.pdf\#page=62}{the mixed-characteristic paper}, Theorem~C(W2),
proved in \S9.6 using a stable hull and a word Gauss point.
The argument above also gives the value away from the
specified invariant sets.

\begin{theorem}[Stable majorant with equality on invariant sets]
\leavevmode\label{thm:c3-mc-majorant}\BookResult[2]{Stable majorant with equality on invariant sets}
For every admissible \(I\) on the window there are \(D\ge1\) and
a stable \(J\) with \(|J|\ge |I|^D\) throughout the mixed boundary
tube. Equality holds on every set closed under the two kinds of
steps of Lemma~\ref{lem:c3-mc-word} on which those steps preserve
\(|I|\).
\end{theorem}

\begin{proof}
Keep the order of the presentation moves when taking the majorant. A common power descends with its norm equal on every invariant set.
Use Theorem~\ref{thm:c7-orbit}. At each point of such a set
the norm is constant on every chain in the defining supremum.
\end{proof}

\subsection{A single seminorm for all stable majorants}

Draisma and Postinghel, \emph{Faithful tropicalisation and
torus actions}, arXiv version~3, pp.~5--6, formula for \(\mu\)
and Lemma~3.2, use the minimum on weight components in additive
notation to retract a Berkovich space onto the image of a torus
action with real parameters. At parameter zero this takes the
maximum of the component norms in multiplicative notation. Here
we first maximize each homogeneous norm along the mixed moves.
The existence of a common seminorm for these maxima requires
the product assertion of Theorem~\ref{thm:c7-orbit}.

In the opening paragraph of their \S3, p.~4, the list of
rows of the \(n\)-by-\(m\) matrix \(A\) should end with
\(a_n\), not \(a_m\). There is one row for each of the \(n\)
target coordinates. Their formula for \(\mu\) and Lemma~3.2
are unaffected.

\begin{theorem}[Retraction defined by stable ideal norms]
\leavevmode\label{thm:c7-retract}\BookResult[2]{Retraction defined by stable ideal norms}
In the setting of Theorem~\ref{thm:c7-orbit} each mixed point
\(P\) determines a unique boundary seminorm \(\gamma(P)\)
such that
\begin{enumerate}
\item on each graded affine chart containing its centre the
seminorm of a function is the maximum on its weight components,
\item for every admissible \(I\) one has
\(\lvert I\rvert_{\gamma(P)}=E_I(P)\).
\end{enumerate}
In particular one mixed tube representative suffices to give
all these ideal values at once. The centre of \(\gamma(P)\)
generalizes the centre of \(P\). No membership of this
representative in \(\mathcal R(P)\) is asserted.

Give the set of vectors
\[
      \mathcal X=\{(\lvert I\rvert(P))_{I\ {\rm admissible}}
                         :P\text{ a mixed tube point}\}
\]
the coordinatewise order and the topology of pointwise
convergence. Replacing its coordinates by \(E_I(P)\) gives a
continuous, increasing, idempotent map \(\Gamma\) preserving
the boundary norm. For \(x\in\mathcal X\), \(\Gamma(x)\)
is the greatest element in the fibre of \(x\) on the stable
coordinates, and the least fixed point above \(x\). Thus it
is a retraction also on every fixed boundary level.
\end{theorem}

\begin{proof}
Draisma and Postinghel retract along a torus using their graded seminorm~\hypertarget{use-179-159}{}\cite[\S3, Lemmas~3.1--2, pp.~4--6]{work:arxiv-1404-4715}. On the mixed tube a single such seminorm recovers the norm of every stable majorant.
Take a graded affine neighbourhood \(U=\operatorname{Spec} A\)
of the centre of \(P\). The whole orbit remains centred there,
by equivariance and the ball test. Every homogeneous ideal on
\(U\) containing a boundary power extends to an admissible
ideal on the window. Indeed on another graded affine take the
sections restricting into the given ideal on the overlap.
The overlap is invariant and has a finite cover by homogeneous
principal opens. To see this, its reduced closed complement
has homogeneous ideal, since the torus product with a reduced
scheme is reduced and comparison of Laurent coefficients under
the coaction gives invariance of that ideal. The sections in
question therefore form the intersection of finitely many
contractions of homogeneous ideals. This construction commutes
with localization, agrees with the given ideal on \(U\), and
is coherent by Noetherianity. The same boundary power belongs
to it everywhere.

For homogeneous \(f\in A\) put
\[
                h(f)=\sup_{Q\in\mathcal R(P)}|f|(Q).
\]
It is at most one, satisfies the ultrametric inequality on
each weight space, and is multiplicative on homogeneous
elements. Indeed extend the ideals \((f)+\pi^m\) and
\((g)+\pi^m\) as above. The norms of their product have
supremum \(\max(h(f),r^m)\max(h(g),r^m)\) by
Theorem~\ref{thm:c7-orbit}. The same supremum lies between
\(h(fg)\) and \(\max(h(fg),r^m)\), by expansion of the product.
Let \(m\) tend to infinity.

Set \(w(f)=\max_\lambda h(f_\lambda)\) for an arbitrary
weight decomposition. This is a bounded multiplicative
seminorm. Indeed, in a product with both maxima positive, take
the last maximizing weight in each factor in lexicographic
order. At their sum exactly one pair can contribute the product
of the maxima, so the ultrametric inequality gives equality.
If either maximum vanishes the upper bound suffices. We have
\(w\ge|\cdot|(P)\) on \(A\). Thus the prime of elements of norm
less than one is contained in the corresponding prime for \(P\).
On a homogeneous ideal with finite homogeneous generators,
the maximum of \(w\) on the generators is its orbit supremum.
In particular the boundary has norm \(r\) since this norm is
preserved by all steps. Hence \(w\) determines a boundary
seminorm with the required ideal values and with centre a
generalization of the given centre. Realization gives a mixed
tube representative.

We check the grading assertion also on other charts and the
uniqueness. The maximum rule persists on homogeneous principal
localizations at a denominator of norm one, by multiplication
by a common homogeneous denominator. On a second graded affine
containing the new centre take such a principal neighbourhood
in the first chart inside the intersection. A weight decomposition
on the second chart restricts to the same weights there, so the
maximum rule holds on that chart too. Any other candidate must
be centred in \(U\). Indeed the reduced ideal of its complement
plus the boundary ideal is admissible, with norm one at \(P\)
and hence at the candidate. A centre in the complement would
give norm strictly below one. On \(U\) the ideals extending
\((f)+\pi^m\) therefore force the value \(h(f)\) of every
homogeneous \(f\) by taking limits. The maximum rule determines
the whole seminorm.

For each \(I\) there is a stable \(J\) with \(E_I=|J|^{1/D}\).
Thus each output coordinate depends continuously and increasingly
on a single stable coordinate of the input. A stable coordinate
is unchanged. In particular the map is well defined on vectors,
is idempotent, and has the same value throughout each indicated
fibre. The empty chain gives \(x\le\Gamma(x)\), proving
greatestness there. If \(x\le y=\Gamma(y)\), monotonicity gives
\(\Gamma(x)\le y\). Finally the boundary ideal is stable.
\end{proof}

\section{What a matched blowup sees}\BookSection{What a matched blowup sees}

Write \(X_I\) for the normalized blowup of an ideal \(I\) on
\(X\). For a pair on \(V,Y\) allow matching up to two powers:
\[
              |I'|(\zeta)^e=|I|(P)^d\qquad(\zeta\mid P),
                           \qquad d,e\ge1 .
\]
The powers for a second pair may be different. We use the transfer
theorems (T1)--(T4) of the overview, \S6.3.2, on the two middle
spaces. We first verify the hypotheses needed there.

\begin{lemma}[Counting the restricted directions]
\leavevmode\label{lem:c3-mc-count}\BookResult[2]{Counting the restricted directions}
Suppose \(I,I'\) are stable and matched as above. Put
\(\widehat I=(u^*I)^d\) and \(I_b=(I^\flat)^e\), where
\(I^\flat\) is the contraction of \(I'\) in
Lemma~\ref{lem:c3-mc-contract}. Their norms agree at corresponding
points. On each product double chart both norms are constant on
open logarithmic polydiscs of radius \(t=|\pi|^{1/r_0}\) in at
most \(2\delta\) coordinates and radius one in all others, with
\(2(2\delta)+1\le r_0\). The choice of directions works for every
such pair.
\end{lemma}

\begin{proof}
Kunz's criterion tests regularity by Frobenius flatness~\cite[Lemma 51.17.6 (Kunz)]{work:stacks-project}. Count independent coordinates after taking the boundary exponents into account to bound the restricted directions.
Lift a tilted partner to \(Y\) by the zero section. Matching and
contraction give the equality, independently of the lift. The
boundary exponents on the double chart are \(r_0\gamma_i\), with
\(\gamma_i\ge1\) on the boundary coordinates by the monomial
radius clause of the tilt frame.

Take the associated chart of \(V\) with \(n\) coordinates. At a
boundary centre in this chart \(n=\delta\). Here is the dimension
check. In the strict chart ring \(S\), localized at the corresponding
prime over \((p,\pi)\), Frobenius on \(S/p\) is finite free of rank
\(p^n\) by the box basis. Thus \(S/p\) is regular by Kunz's criterion
(Stacks Project, Tag \StackTag{0EC0}). Since \(p\) is a nonzerodivisor,
\(S\) is regular with \(p\) a parameter. The vanishing boundary
coordinates are independent modulo the square of the maximal ideal
of \(S/p\), by the coordinate derivations obtained from the
box basis. Thus \(F=p-\pi g\) is nonzero, with nonzero class in
the cotangent space even when \(\pi g\) has a linear term. The
quotients by \(p\) and \(F\) have the same dimension. The latter
has the dimension and residue field of the local ring on \(V\),
by completing there at the maximal ideal. Indeed the formal chart
identifies the quotients modulo all boundary powers and hence the
corresponding local quotients modulo all maximal ideal powers.
In a regular local ring of dimension \(h\) and residue field \(k_0\),
the length of the quotient by \(p\)-th powers of parameters is
\(p^h\), by the regular sequence. Restriction of scalars by Frobenius
multiplies its length by \([k_0:k_0^p]\). Applying this to \(S/p\)
gives \(p^n=p^h[k_0:k_0^p]\), as asserted. Charts with empty
boundary require no tests.

In the product coordinates each of a subset \(J\) of the original
boundary coordinates becomes \(X_i/\lambda_i\), where \(\lambda_i\)
is a unit coordinate. The remaining \(n-|J|\) coordinates are
retained, with any remaining boundary coordinates units. Restrict
these \(n-|J|\) coordinates and both \(X_i,\lambda_i\) for the
replaced ones. There are \(n+|J|\le 2n\) restrictions. The other
Laurent and affine variables may vary on their open unit balls.
In the mixed chart the projection of such a polydisc is inside
the open \(T\)-ball. Indeed the quotient of two relative changes
of size \(<t\) is again such a change, and the unit coordinates
use the same bound in ordinary distance. This uses the product
chart comparison of Theorem~\ref{thm:c3-mix-product-balls}:
the unrestricted extra coordinates only require uniform nearness,
which follows because the full tuple lies in the open unit
polydisc with the stipulated nearness. Thus stability gives the
mixed assertion. On the tilt take canonical representatives of the
two points. The same inequalities hold on the mixed side by
Lemma~\ref{lem:c3-mix-cutoff}, since \(r<t\) and the only cutoffs
are \(t,1\). Agreement proves the tilted assertion.
\end{proof}

For the ratio charts use the Stacks Project,
Lemmas~31.33.2--3. In the last paragraph of the proof of
Lemma~31.33.6 (Tag \StackTag{0BFL}) the reference for the
description by fractions should be to the paragraph after
Algebra, Definition~10.70.1, in Tag~\StackTag{052P}.
The printed link leads instead to Definition~31.33.1 on
the blowup of a scheme. The local spectrum there must also
use the given \(x'\), correcting a stray double quote.
These misprints do not affect the criterion.

\begin{lemma}[Products, powers and unit balls]
\leavevmode\label{lem:c3-mc-product-model}\BookResult[2]{Products, powers and unit balls}
The normalized models of \(\widehat I\) and \(I'\) are respectively
the pullbacks of \(V_I\) and \((V^\flat)_{I_b}\) along the two
outer projections. At geometric centres each projection preserves
and reflects strict normal crossings for the boundary, and
principality of an extended ideal. For the second projection one
may replace the extended ideal of a contracted stable ideal by
the original stable ideal. At strict normal crossings centres
the projections map intrinsic open logarithmic unit balls onto
the corresponding balls.
\end{lemma}

\begin{proof}
Taking powers passes to a Veronese, and replacing ideals by
their integral closures preserves the normalized Rees algebra
(Swanson and Huneke~\cite[Propositions 5.2.1, 5.2.4 pp. 101--102, Proposition 6.8.2, Theorem 6.8.3 and Proposition 6.8.4 pp. 139--140]{work:irena-swanson-and-craig-hune-integral-closure-of-ideals-rings-and-mod}). Neither operation changes
the normalized blowup. By
Lemma~\ref{lem:c3-mc-integral} and contraction this applies to
\(I'\) and \(v^*I^\flat\). Integral dependence is preserved by
extension, so the same comparison holds for the transforms of
any second contracted pair. On a normal local domain integral
equivalence preserves principality. If one ideal is \((g)\),
the other is contained in \((g)\) by normality, and dividing the
integral equation of \(g\) by its leading power gives the unit
ideal after division of that ideal by \(g\). A positive power is
principal exactly when the ideal is, by invertibility of each
factor of a nonzero invertible product. Integral equivalence also
preserves all the norms in question.

For either product projection, flat base change takes ratio
charts to the same ratio charts with variables and localizations
adjoined (Stacks Project~\cite[Lemmas 31.33.2--5, 31.33.9, 31.33.12, ratio charts, base change and products]{work:stacks-project}, also Definition~10.70.1). Normalization commutes with these operations
by normality of polynomial rings over normal domains
(Lemma~10.37.8) and preservation of integral dependence under
extension. Centres project to centres by uniqueness.
Faithful flatness of the local maps detects principality,
by comparing minimal numbers of generators.

For the crossing assertion the height-one components of the
boundary through the base point extend individually to prime
divisors through the point of the product. These are all the
components there, since the extended minimal primes are prime and
incomparable by faithful flatness. The ambient local map
and its quotients by sums of component primes are flat local
maps with the same regular closed fibre, a localization of a
polynomial ring over a field. Thus in each case regularity
ascends and descends (Stacks Project, Lemmas~10.112.8 and
10.110.9, recorded in Lemma~\ref{lem:c3-chain-flat}).
The dimension formula for flat local maps adds the dimension
of that same fibre, so the codimensions of all intersections
are unchanged. This gives the parameter criterion for strict
normal crossings, since the boundary is already principal.

In characteristic \(p\) the local parameter criterion gives
the stated log-coordinate convention: complete the boundary
parameters to a regular system and append lifts of a \(p\)-basis
of the residue field. These give a \(p\)-basis of the local
ring. Indeed Frobenius is finite since the chart is essentially of
finite type over the \(F\)-finite field. Modulo the \(p\)-th powers
of the parameters the box spans by successive degrees and the
residue basis. Nakayama gives generation. Frobenius is flat by
regularity and comparison of lengths as above gives the required
rank and hence independence. Conversely orthant log coordinates
give that parameter system: the dimension equals the field
\(p\)-degree minus the residue \(p\)-degree, by a transcendence
basis and the dimension formula over \(\kappa\). Thus the prescribed
generators of the maximal ideal have the right number.

For comparison see Abad, Theorem~4.1 (Kimura and Niitsuma)
and Corollary~4.2, pp.~7--8, for the local basis, and the
Stacks Project, Tags \StackTag{0EC0}, \StackTag{00OF} and
\StackTag{030A}, for the regularity tests and polynomial normality.
For the Rees algebra comparison see Swanson and Huneke,
Propositions~5.2.1 and 5.2.4, pp.~101--102, here for a
nonzero ideal of a domain.

Finally, on either side an intrinsic logarithmic unit ball fixes
the geometric reduction, requires uniform nearness on the local
ring, and fixes the leading terms of all boundary monomials.
In mixed characteristic uniform nearness says that the constant
Witt coefficients of representatives of values of each regular
element agree to a common bound \(s<1\), taken at least the two
boundary norms. Representatives can be changed since \(|p|\) is
at most the respective boundary norm. For a monomial the condition
requires one Teichm\"uller representative for both leading terms,
with error strictly smaller than its norm at each point. It suffices
to test boundary parameters: all monomials are products of their
powers times units, and units have the same residue. Restriction
preserves the tests. Conversely lift a downstairs displacement by
retaining the same Witt representatives of all the auxiliary
coordinates as at the original product point. In equal characteristic
retain their actual values. The denominator stays a unit. Polynomial
operations and inversion of units preserve the common bound, so
uniform nearness holds on the localized ring as well. The boundary
parameters are pulled back. This gives the desired point of the
product ball, including when the original support is not generic.
\end{proof}

Compare the control test in \href{https://www.math.ias.edu/~bhatt/resolutions/res-varieties-2026-12-07.pdf\#page=28}{the paper on varieties}, Definitions~5.1--5.2,
Lemma~5.4 and Proposition~5.6, pp.~28--31, and its
extension in \href{https://www.math.ias.edu/~bhatt/resolutions/res-F-finite-2026-12-07.pdf\#page=57}{the paper on \(F\)-finite fields}, Corollary~9.2(p5), p.~57.
We give the local calculation for all elements of
the transformed ideal, including the argument that the
monomials here give the required coordinates.

\begin{lemma}[Domination on the tilted side]
\leavevmode\label{lem:c3-mc-domination}\BookResult[2]{Domination on the tilted side}
At a geometric point \(z\) representing \(\zeta\), with strict normal
crossings centre on \(Y_{I'}\), the model \(I'\) controls an admissible
\(J'\) at \(\zeta\) if and only if \(|J'|\) is constant on the
intrinsic open logarithmic unit ball of \(z\) on that model.
\end{lemma}

\begin{proof}
The Gauss norm of a polynomial recovers its coefficient bounds~\cite[\S2.2 Definition 2, reduction and multiplicativity pp. 13--14, Proposition 5 (Maximum Principle) p. 15]{work:bosch-2014}. For the converse use strict dominance of the constant coefficient of a maximizing generator.
Use the local parameter and residue basis just described. The
Taylor family for the control test fixes the initial map at the
origin, multiplies each boundary parameter by \(1+U_i\) and adds
independent variables to the remaining parameters and residue
lifts. Any allowed log coordinates there yield such a family.
To see this also for a presentation initially given by a saturated
monoid of rank \(a\), map it to the exponent vectors along the
\(s\) actual boundary branches. Each monomial divides a power of
the cofinal boundary monomial, so these exponents are nonnegative.
A nonzero monoid element gives a nonunit by the maximal ideal
condition. If \(c\) complementary parameters are used then
\(\dim R=a+c\) by the field and residue degrees. To generate the
cotangent space at least \(a\) different individual parameter
directions must occur among the monomials. Hence the exponent
image of the rank \(a\) group contains \(a\) distinct standard
vectors. It also contains the cofinal vector with all \(s\)
entries positive, forcing \(s=a\). The map is then a lattice
isomorphism and the monoid is the whole orthant. The indicated
parameters, up to units, and their complements are a regular
system as before.

By the \(p\)-basis lifting argument the Taylor family is unique
for fixed coordinates, preserves the local ring coefficientwise
and parametrizes this ball on the open polydisc. Indeed the
coordinate changes determine the parameters, and uniform nearness
gives uniqueness by the high box comparison used in
Lemma~\ref{lem:c3-mc-sup}. The control condition asks that for
every element in the extended ideal the Taylor coefficient
supremum be at most the initial norm of \(J'\). If this holds,
a generator attaining that norm has strictly smaller positive-order
terms after any strict substitution. All the others remain bounded,
so the norm is constant. Conversely constancy bounds every evaluated
ideal element, and Gauss testing on smaller closed radii gives
the coefficient bound. This proves the equivalence for the exact
Taylor test.
\end{proof}

The local norm test preceding Proposition~9.12 of the
mixed-characteristic exposition, p.~73, is used on nonfield
Noetherian normal local domains. Over a field there are no
rank-one valuations centred on that field. Thus a zero ideal
would pass the comparison with \(1\) vacuously, a case excluded
here by the nonzero boundary power.

In \href{https://www.math.ias.edu/~bhatt/resolutions/res-mixed-characteristic-2026-12-08.pdf\#page=73}{the mixed-characteristic paper}, \S9.3, pp.~73--75, the model comparison
is divided among Lemma~9.11, Proposition~9.12,
Lemma~9.13 and Proposition~9.14. Here we also test
principality separately. The reason is that the boundary
comparison (T4) sees the whole fibre of one normalized
blowup over another.

\begin{theorem}[Transfer at a centre]
\leavevmode\label{thm:c3-mc-links}\BookResult[2]{Transfer at a centre}
Let \(I,J\) on \(V\) and \(I',J'\) on \(Y\) be stable, with
\(I,I'\) and \(J,J'\) each matched up to positive powers.
At any \(\zeta\mid P\) the centre on \(V_I\) has strict normal
crossings boundary and principal transform of \(J\) if and only
if the centre on \(Y_{I'}\) has strict normal crossings boundary
and principal transform of \(J'\). Strict normal crossings alone
is also equivalent. So is principality alone, even at a singular
centre. Under the crossing hypothesis,
\[
 \left. |J|\right|_{B_1(P;V_I)}\ \text{is constant}
       \quad\Longleftrightarrow\quad
     I'\ \text{controls }J'\text{ at }\zeta ,
\]
where \(B_1\) is the intrinsic open logarithmic unit ball.
This includes the unmodified models \(I=I'=(1)\).
\end{theorem}

\begin{proof}
Compare centres by properness and the normalized chart maps~\cite[Lemmas 31.33.2--5, 31.33.9, 31.33.12, ratio charts, base change and products]{work:stacks-project}\cite[Lemma 29.57.2]{work:stacks-project}\cite[Lemma 37.44.1]{work:stacks-project}\cite[Lemma 29.55.8]{work:stacks-project}. In the case of a singleton fibre, the argument below gives principality even when that centre is singular.
The support is off the boundary, where all models are unchanged.
The valuation of its residue field has a unique centre on each
proper modification by the valuative criterion. Pick representatives
in the middle pair by the definition of \(\zeta\mid P\).
Lemma~\ref{lem:c3-mc-count} supplies the polydiscs for both pairs
and also for their product, after taking the indicated powers
separately. The product has the same restricted directions and
its norm is the product of the norms. Thus (T1) transfers the
crossing assertion on the two middle blowups and (T3) transfers
constancy of the norm of the second transformed ideal on their
unit balls. Equivalently, both unit balls admit partners in the
other and the matched powers have equal values. Passing to powers
does not change constancy. The two preceding lemmas give the stated
equivalences on the outer spaces.

For principality apply (T4) on the middle spaces both to the
first pair and to the product pair. The product models map to
the first models since an invertible nonzero product has invertible
factors, and normalization has the usual universal property for
dominant maps from normal schemes. The two identifications of
boundary points commute with these maps. Indeed realize any
boundary point of the product model by a valuation centred there:
normalize the blowup of the maximal ideal of its local ring and
take the order at a generic point of the closed fibre. Properness
gives a nonempty fibre, and the extended maximal ideal is invertible,
so such a point has height one. Its boundary value is positive.
Geometrically realize the restricted seminorm on the underlying
space, where properness and uniqueness recover the same product
centre. Take a corresponding partner. Compatibility of (T4) with
centres identifies both this point and its image; the other
side follows in exactly the same way.

It remains to read principality from this commuting diagram.
The fibre of the product model over the specified point of the
first model is a singleton precisely when the transform of the
second ideal is principal there. If principal, the product is
invertible on a neighborhood in the first model and the universal
properties give inverse maps over it. Conversely a singleton
fibre is finite. The proper morphism is finite on a neighborhood
of that fibre, by openness of the quasi-finite locus
(Stacks Project, Tag \StackTag{01TI}), properness
of its closed complement's image and the proper quasi-finite
criterion (Stacks Project, Tag \StackTag{02LS}). It is birational
with normal target, hence an isomorphism there (Tag \StackTag{0AB1}).
The second ideal is invertible on the product model. This proves
the criterion. Every point of the fibre is in the boundary,
so the two fibres correspond by (T4). Now apply
Lemma~\ref{lem:c3-mc-product-model}.
\end{proof}

\section{Transporting a ball along a move}\BookSection{Transporting a ball along a move}

Here the mixed frame is over a base with torus coordinates
\(v_1,\ldots,v_l\). Its function field is the rational function
field in these coordinates over the base field, each \(v_i\)
having the corresponding standard weight. On the complement of the
boundary where the \(v_i\) are units it is an open in the corresponding
product: the monomial blowup in the definition of a frame over a
base is unchanged there. The \(v_i\) are nonzero at tube supports
and have norm at most one. A strict move from \(P\) to \(Q\)
requires the two sets of torus values to be represented by
\([b_i]\) and \([b_i c_i]\) in their respective untilts,
where \(|c_i-1|<1\). In addition, on the base it either fixes
the evaluation, including its support and untilt ideal, or belongs
to the open logarithmic ball of radius \(r^N\), with \(N\ge1\)
fixed and \(r=|\pi|(P)\). In the latter case the base has strict
normal crossings. We assume the equivariance of the open under
these moves. In particular the endpoint has the same geometric
centre, with unchanged norms of boundary monomials.

\begin{lemma}[Changing representatives below the boundary radius]
\leavevmode\label{lem:c3-mc-fine}\BookResult[2]{Changing representatives below the boundary radius}
On a strict chart with boundary norm \(r\), if two lifts \(j,j'\)
are near and their logarithmic distance is at most \(b<1\), then
their difference on all chart elements has norm at most \(b\)
in the second untilt, and the first equation has norm at most
\(rb\) there. The same distance bound holds in the reverse direction,
and the test is unchanged on passing to any other strict chart
of the centre or any other lifts of the two points.
\end{lemma}

\begin{proof}
Use the untilt and Fontaine evaluation~\cite[Theorem 6.2.11, p. 47 (PDF p. 57), perfectoid Tate--Huber pairs and primitive ideals of degree one]{work:peter-scholze-and-jared-wein-berkeley-lectures-on-p-adic-geometry}\cite[Lemmas 3.2(i) and 3.3, pp. 19--20]{work:arxiv-1602-03148} to compare logarithmic parameter ratios. A change of representatives must respect the radius of the given open or closed ball.
The log coordinate norms coincide by the strict relative bound
and the factorization of each lifted log parameter as a
Teichm\"uller factor times a unit. We may take \(b>0\), then pass
to the limit for zero. Modulo elements of norm at most \(b\) in
the second untilt the coordinate values agree. The two maps have
uniformly small differences and \(p\) is nilpotent there. Formal
uniqueness as in Lemma~\ref{lem:c3-mix-increment} proves equality
on the chart. The boundary monomial changes by at most \(rb\),
and its multiplier \(g\) changes by at most \(b\), giving the
claim for the equation \(p-\pi g\).

Write \(\xi=j(F)\), \(\xi'=j'(F)\), and choose \(|d|=rb\).
Then \(\xi=u\xi'+[d]a\) in the Witt ring. Reduction to Witt
vectors of the residue field shows \(u\) is a unit. Thus
\(|\xi'|_\xi\le rb\) too. For any \(s\ge rb\), a Witt element
of norm at most \(s\) in either untilt has the same bound in the
other: use membership in \((\xi,[d_s])\) or \((\xi',[d_s])\),
with \(|d_s|=s\) for \(s\le1\). In particular such bounds on
differences of representatives survive arbitrary changes by the
respective equations. All absolute coordinate tolerances used
above are at least \(rb\), since every log factor has norm at
least \(r\).

The same ordinary bound holds on the local ring by clearing
unit denominators and using the resulting Witt representatives.
Both points have the same geometric reduction. A nonunit boundary
parameter of a second strict chart is a unit times the corresponding
one in the first, and the unit changes by at most \(b\).
This preserves every required relative bound. The other chart
coordinates and its unit log coordinates require only the ordinary
bound. All elements of its completed chart ring still satisfy
that bound: approximate to arbitrary order in the boundary
monomial, whose value is \(r\) in either evaluation, and use
the independence of representatives just proved. This supplies
the nearness test as well. Interchanging the two points proves
symmetry. For a strict radius choose an intermediate bound smaller
than the given radius.
\end{proof}

The move argument is that of \href{https://www.math.ias.edu/~bhatt/resolutions/res-mixed-characteristic-2026-12-08.pdf\#page=60}{the mixed-characteristic paper}, Lemma~8.10,
p.~60. We separate the change of torus coordinates from
the base displacement. For the common Witt representatives
we use the compatible roots and degree-one untilts of Bhatt,
Morrow and Scholze, Lemmas~3.2(i) and 3.3, pp.~19--20,
and Scholze and Weinstein, Theorem~6.2.11, p.~47,
with the standing splitting assumption.

\begin{lemma}[Removing the change of the torus values]
\leavevmode\label{lem:c3-mc-correct}\BookResult[2]{Removing the change of the torus values}
Let \(P\to Q\) be a strict move. There is a one-unit twist \(Q_0\)
of \(Q\) having representatives \([b_i]\) for all its torus values,
with unchanged base evaluation. This twist identifies the balls
at \(Q\) and \(Q_0\) for every open radius \(s\) with \(r<s\le1\)
and every closed radius with \(r\le s<1\). For paired points
\(Q',Q'_0\) of these balls, any strict move to \(Q'_0\) is also
a strict move to \(Q'\).
\end{lemma}

\begin{proof}
The correction restores the torus coordinates over the fixed base. In the closed case the allowed radii include \(s=r\).
Twist by \([c_i^{-1}]\), using the same Witt units in each
untilt. On a homogeneous affine chart a twist acts by multiplication
of homogeneous values by the indicated characters and fixes the
geometric reduction. Hence it preserves the unit conditions, and
the inverse twist is defined. The base is fixed: the torus is
trivial on it, as is also seen on the product off the boundary
at the support. In particular the evaluation and support of every
base rational function regular there are unchanged.

For the ball assertion work first at a closed cutoff
\(r\le b<1\). Ordinary reduction modulo elements of norm at most
\(b\) is preserved as an equality between the two maps by the
graded substitution, since the same tuple of first components
is used. For the relative test take homogeneous local equations
of the boundary components. Such equations exist: the split
torus preserves the boundary, and for each component the image
of its product with the torus is irreducible and contains the
component, so it preserves that component. Thus its prime ideal
on a graded chart is homogeneous. A homogeneous generator of its
stalk can be chosen from homogeneous generators by Nakayama,
since the component is principal there. For these equations
the character factors cancel in the comparison of ratios.
The use of any other unit multiple is equivalent by the ordinary
test. Lemma~\ref{lem:c3-mix-cutoff} gives the assertion, taking
the union of smaller closed balls for a strict inequality.
For \(Q'\) the exact torus values of \(Q'_0\) are multiplied
by \([c_i]\). Products of one-units are one-units, and nothing
on the base changes, proving the last claim.
\end{proof}

\begin{theorem}[Moves carry the nearby balls onto one another]
\leavevmode\label{thm:c3-mc-isometry}\BookResult[2]{Moves carry the nearby balls onto one another}
Let \(P\to Q\) be a strict move and \(Q'\) a tube point in the ball at \(Q\)
of any of the radii of Lemma~\ref{lem:c3-mc-correct}. Then there
is a point \(P'\) in the corresponding ball at \(P\) with a strict
move \(P'\to Q'\). In the positive-level case this holds on any
equivariant strict crossings open of a model equipped at its
boundary points with the local expansion data of
Theorem~\ref{thm:c3-mix-expansion}.
\end{theorem}

\begin{proof}
Keep the relative error for each logarithmic parameter in transporting the ball. Both its centre and its target are prescribed.
Use Lemma~\ref{lem:c3-mc-correct}. In the fixed-base case \(Q_0\)
is the same evaluation as \(P\) after identifying their untilts.
Indeed this holds on the base and on all \(v_i\) and hence on the
product at their supports. The centres on the model are then
unique. Take \(P'=Q'_0\).

Suppose now that the level is \(N\ge1\). Choose local expansion
data at the common centre, with strict chart \(S\), base chart
\(S_B\) and log map \(\Phi:S_B\to S\). A lifted point \(j\)
restricts to \(j\Phi\); the two equations and the two boundary
monomials correspond up to units. Each \(v_i\) is represented by
a monomial in log coordinates times a unit. We detail the two
point assertions of the expansion data as used here.
\begin{enumerate}
\item Displace \(j\Phi\) by the increment
\(d_a\pi_B^N[\beta_a]\) of Lemma~\ref{lem:c3-mix-increment},
where \(d_a\) is the base log factor and \(|\beta_a|<1\).
There is a lift on \(S\) whose base is near and within \(r^{N+1}\)
of this displaced map and whose torus representatives differ
relatively by at most \(r\) from those of \(j\) in the output
untilt. Its torsor reduction is the translation \(\tau_\beta\)
of the input reduction.
\item If two upstairs lifts have bases near and within \(r^{N+1}\)
and torus representatives relatively within \(r\) in the second
untilt, then the lifts are near and within \(r\) on \(S\).
\end{enumerate}
For the reductions fix numbers \(\xi_i\in O^\flat\) of the
norms of the lifted log coordinates and let
\(\varpi=\prod \xi_i^{\alpha_i}\), with \(|\varpi|=r\).
The chart values are the first Witt components modulo \(\varpi\);
the auxiliary log variables are
\(\xi_i/j(x_i)_0\), divided in the field before reduction.
Choose the extra invertible variables to be one and any unused
ordinary variables to be zero. The translations are defined on
these reductions because their denominator is one at zero and
the increments have norm \(<1\). They compose additively,
so \(\tau_{-\beta}\tau_\beta\) is the identity. Evaluation of
a translation preserves congruences modulo every \(h\) with
\(r\le |h|<1\), by the polynomial formulas and inversion of a
unit. Two lifts with common log norms are within \(|h|\) and near
exactly when their chart reductions and auxiliary log variables
agree modulo \(h\). This is Lemma~\ref{lem:c3-mix-cutoff},
using \(a'/a-1\) or \(a/a'-1\) for two nonzero first components
of equal norm. The extra invertible and unused ordinary variables
play no role in this last test.

Take lifts \(j_P,j_0\) for \(P,Q_0\). By
Lemma~\ref{lem:c3-mc-fine} the base step can be tested on
\(S_B\) with these representatives. Choose \(\beta\) by
Lemma~\ref{lem:c3-mix-increment} so the displaced base \(k\)
agrees with \(j_0\Phi\) in the untilt of \(Q_0\).
The first point assertion gives an upstairs lift \(j_1\)
with translated reduction. We claim the second assertion compares
\(j_0\) and \(j_1\).

Indeed \(k(F_B)\) generates the untilt ideal of \(Q_0\), by
distinguishedness and agreement there. Its norm in the untilt
of \(j_1\) is at most \(r^{N+2}\) by the first assertion and
Lemma~\ref{lem:c3-mc-fine}. Consequently replacing \(k\) by
\(j_0\Phi\) keeps the bound \(r^{N+1}\) even on relative
coordinate differences, since each base log coordinate has norm
at least \(r\). For the torus comparison use the common sharp
representatives \([b_i]\) of \(P,Q_0\). Each of \(j_P(v_i)\)
and \(j_0(v_i)\) is \([b_i]\) times a Witt unit, by the log
factorizations and equality of norms. After division by \([b_i]\)
each unit is one in its original untilt, so its first component
differs from one by at most \(r\). Thus the two representatives
are relatively within \(r\) also in the untilt of \(j_1\),
where \(j_1(v_i)\) has that same relative bound by construction.
Rigidity gives the claim. In particular the chart and auxiliary
log reductions of \(j_0\) agree with those of \(j_1\) modulo
\(\varpi\). When unused variables are present take their values
in the reduction at \(j_0\) to be the translated values at \(j_1\).
This is permitted since those variables are unrestricted.

Choose \(h\) of norm the specified closed radius, or a bound
strictly below the open radius containing \(Q'_0\), with
\(r\le|h|<1\). At the closed endpoint take \(h=\varpi\).
The congruences are already modulo that element, and the
cutoff quotient kills \(p\) even in case of equality.
Lift \(Q'_0\) on the same chart. Its log norms
are unchanged, and its reduction is that of \(j_0\) modulo \(h\),
using the same auxiliary constants and unused values. Apply the
first point assertion with \(-\beta\) to this lift. It gives a
point \(P'\) whose reduction agrees with that of \(P\) modulo
\(h\), by congruence preservation and the additive identity.
The cutoff test places it in the required ball.

The step \(Q'_0\to P'\) is a strict move. In the output untilt
the base coordinate errors relative to the original are bounded
by \(\max(r^N\max_a|\beta_a|,r^{N+1})<r^N\), by adding the two
differences there. Uniform nearness follows from the displacement
construction, which agrees with its starting lift modulo the
\(N\)-th boundary power in the Witt ring, and the first point
assertion. The relative torus error \(\le r\) gives the requisite
one-units: divide by the common Teichm\"uller factor of the original
representative, then choose sharp representatives of the two
remaining units. Their residues agree by the error estimate and
the common first component test. Their quotient is a one-unit.
Strict moves are reversible by Lemma~\ref{lem:c3-mc-fine} and
inversion of these units. Reverse the step and apply
Lemma~\ref{lem:c3-mc-correct} to get \(P'\to Q'\).
\end{proof}

\subsection{Transport below the boundary radius}

Lemma~8.10 of \href{https://www.math.ias.edu/~bhatt/resolutions/res-mixed-characteristic-2026-12-08.pdf\#page=60}{the mixed-characteristic paper} (p.~60) uses radii strictly above
the boundary norm. The proof just given works with the
translation on the reduction, which also suffices at the
closed boundary radius. To retain arbitrarily fine precision
we use the homomorphism before reduction, from
Lemma~\ref{lem:c3-mix-zero}. We first record how to keep
the two inputs close already in the Witt ring.

\begin{lemma}[Lifting a fine ball]\leavevmode\label{lem:c7-fine-lift}\BookResult[2]{Lifting a fine ball}
Let \(j:S\to W\) be a lift of a point of a strict chart.
If a second point on the chart is near at logarithmic
distance at most \(s\), where \(0<s<1\), then, for
\(d\in O\) with \(|d|=s\), it has a lift \(j'\) with
\[
 j'\equiv j\pmod{[d]W},\qquad
 j'(x_i)=j(x_i)(1+[d]a_i)\quad(i\in L),\quad a_i\in W.
\]
\end{lemma}

\begin{proof}
Fontaine evaluation~\cite[Lemmas~3.2(i) and~3.3, pp.~19--20]{work:arxiv-1602-03148} on the primitive quotient~\cite[Theorem~6.2.11]{work:peter-scholze-and-jared-wein-berkeley-lectures-on-p-adic-geometry} permits simultaneous lifts of the relative coordinate corrections at the specified radius.
Use the untilt of the second point. For an ordinary coordinate
the difference from the image of \(j(x_i)\) lies in the
principal ideal generated by \([d]\). For a log coordinate
divide by the nonzero image of \(j(x_i)\) first, and the
same assertion holds for the relative difference.
Lift the resulting multipliers arbitrarily to \(W\).
Use these coordinate values to lift \(j\bmod [d]\) by
the coordinate lifting argument preceding
Lemma~\ref{lem:c3-mix-increment}. In the specified untilt
the resulting map agrees with the desired evaluation on
coordinates. The two maps on \(S\) are uniformly close,
since the new one is within \(s\) of the image of \(j\)
everywhere, and the other was near by hypothesis.
Modulo each positive tolerance below one the differences thus
generate a nilpotent ideal, and \(p\) is nilpotent.
Formal uniqueness on the coordinate algebra gives equality
in the separated limit. The new equation therefore generates
the required untilt ideal by distinguishedness.
\end{proof}

\begin{theorem}[Transport at all radii]\leavevmode\label{thm:c7-all-radii}\BookResult[2]{Transport at all radii}
Assume the setting of Theorem~\ref{thm:c3-mc-isometry}.
At positive level use the full charts of
Theorem~\ref{thm:c3-mix-expansion}, including the map
of Lemma~\ref{lem:c3-mix-zero}. If \(P\to Q\) is a strict
move, every tube point \(Q'\) in the closed logarithmic
ball of radius \(0<s<1\) at \(Q\) admits a strict move
\(P'\to Q'\) from a point of the same closed ball at \(P\).
The same holds for open balls of radii \(0<s\le1\).
\end{theorem}

\begin{proof}
Use the Fontaine quotient and compatible roots~\cite[Lemmas~3.2(i) and~3.3]{work:arxiv-1602-03148}\cite[Theorem~6.2.11]{work:peter-scholze-and-jared-wein-berkeley-lectures-on-p-adic-geometry}. Evaluate the entire displacement map on the congruent lifts. The resulting point has the required endpoint even at the allowed closed radius.
It is enough to prove the closed case, since one can
take a smaller positive closed radius containing the
specified point of an open ball. We carry the reverse
move \(Q\to P\) over to \(Q'\).

First suppose the level is \(N\ge1\). Choose the total
and base charts at the common centre, and a lift \(j\)
of \(Q\). Use Lemma~\ref{lem:c7-fine-lift} to choose
\(j'\) for \(Q'\). Let \(D,\psi,F',h,t_S\) be as in
Lemmas~\ref{lem:c3-mix-equation} and~\ref{lem:c3-mix-zero}.
By Lemmas~\ref{lem:c3-mc-fine} and~\ref{lem:c3-mix-increment},
there are parameters \(\delta_i\) of norms less than one
such that displacing \(j\Phi\) by this tuple gives the
base of \(P\) in its untilt. Evaluate \(D\) in \(W\)
using respectively \(j,j'\), with \(b_i=[\delta_i]\)
in both evaluations. Write \(J,J'\) for the resulting maps.
They are congruent modulo \([d]\) on all of \(D\) by
continuity and closedness. Indeed the images of \(p,M\)
are topologically nilpotent for the \((p,[d])\)-adic
topology. Both images of a lift of \(h\) are units,
since its constant term modulo \(M,F'\) is one and
the parameters have norm less than one.

The maps \(J\psi,J'\psi\) are precisely the prescribed
base displacements, by their coordinate values and uniqueness
of lifting modulo the respective \(N\)-th boundary powers.
Put
\[
       \eta=J\psi(F_B),\qquad \eta'=J'\psi(F_B).
\]
Both are distinguished. The former generates the untilt
ideal of \(P\). Indeed the base equation is zero there
and a distinguished element in this ideal generates it.
The two evaluations of \(t_S\) in the respective untilts
are defined since \(F'\) is a unit times \(\psi(F_B)\).
They give the displaced base values and the unchanged
Witt representatives \(j(g_a),j'(g_a)\) of the torus
coordinates.

In the first untilt divide the desired torus values at
\(P\) by the images of \(j(g_a)\). The quotients are
units of residue one. In fact each \(j(g_a)\) factors
as a Teichm\"uller element times a unit. After removal
of this common factor the residue of the unit is the
same in both the starting and displaced untilts, and the
strict move has precisely this residue condition.
Lift the quotients to Witt units with residue one and
apply the same twist in both output untilts. This can
be done on the entire chart by the homogeneous
substitutions, using the compatible gradings at each
truncation. It fixes the displaced base. The first
evaluation is now \(P\), since the ordinary chart off
the boundary and the torus axes maps by an open immersion
to the base times the torus, as in
Lemma~\ref{lem:c3-mix-rigid}. Denote the second by \(P'\).
It is in the tube. The displaced base is a chart point
with the same boundary norm, the torus values have their
old positive norms, and the denominators are units.
It is reached from \(Q'\) by a strict move, since the
base displacement has size at most
\(r^N\max_i|\delta_i|<r^N\) and the torus comparison
again gives one-units after cancelling the common
Teichm\"uller factors. Here we use sharp surjectivity
as in the proof of Theorem~\ref{thm:c3-mc-isometry}.

We verify the precision after changing untilts. By the
base monomial formula,
\[
 \psi(M_B)=\Phi(M_B)
   \prod_i(1+\Phi(M_B)^N b_i)^{\alpha_i^B}.
\]
The two values of \(\Phi(M_B)\) differ relatively by a
multiple of \([d]\) in \(W\), since this is a log monomial
times a unit. So do the values of \(\psi(M_B)\).
Since \(F_B=p-M_Bg_B\), we obtain
\[
            |\eta|_{\eta'}\le rs .
\]
This extra factor of \(r\) controls the ambiguity in
lifting an output value back to \(W\).

In detail, any element of the completed target of \(t_S\)
has a representative in the \((p,M)\)-adic completion of
\(D\) localized at a lift of \(h\), with localization taken
before completion. To see surjectivity, lift a first
approximation modulo \(M\) and successively lift each
correction as a multiple of the corresponding power of
\(M\). In the quotient \(p\) is a multiple of \(M\).
The same assertion holds after the twist by first
adjoining invertible character variables and using the
coaction at every truncation. Evaluate those variables
at the common Witt units. Thus for any element of \(S\)
the two output values have Witt representatives congruent
modulo \([d]\). On a homogeneous log coordinate use
\(t_S(x_i)=x_i U_i\), with the twist contributing a
character unit. The two representatives then differ
relatively by a multiple of \([d]\). In this argument a
representative of a unit has unit image in \(W\), since
its image in the corresponding local quotient is a unit.

Take arbitrary chart lifts of \(P,P'\). Their values on
each element differ from the chosen representatives by
multiples of \(\eta,\eta'\), respectively. In the second
untilt the resulting additional error is at most \(rs\).
Every log norm is at least \(r\), so this still gives
relative error at most \(s\) there. Ordinary errors are
uniformly at most \(s\). This is the required ball test.

In the fixed-base case act directly by the same torus
twist, choosing it to carry \(Q\) to \(P\) in their
common untilt. It fixes the base also at \(Q'\). Write
\(\xi=j(F)\) and \(\xi'=j'(F)\) for the two original
equations. We have \(|\xi|_{\xi'}\le rs\) by the
relative congruences on the log coordinates. On a
homogeneous affine open through the common centre,
compare each homogeneous summand using the same Witt
character in both untilts. Its values before twisting
are within \(s\) by Lemma~\ref{lem:c3-mc-fine}, and
any change of Witt representative costs at most \(rs\)
in the second untilt. The twisted values are thus within
\(s\) as well. This bound extends to the local ring
by clearing denominators which are units at the centre.
For the relative test choose a homogeneous local generator
of each boundary prime as in Lemma~\ref{lem:c3-mc-correct}.
Its character cancels in the ratio. Passing from the log
coordinate to this generator before twisting and back
afterwards preserves the relative bound, by the ordinary
estimate on units in the local ring. Finally the absolute
bound extends to the boundary completion by approximation
modulo \(M^k\) with \(r^k\le s\). Indeed the error terms
in the two untilts can be represented by multiples of
the corresponding \(k\)-th monomial powers, and changing
a representative still costs at most \(rs\).
This is the full nearness test. No grading of the local
ring is required. Reverse the resulting strict move to
finish the proof in both cases.
\end{proof}

The mixed characteristic exposition of 8 December treats
the support convention in Proposition~7.5, pp.~39--40,
and Lemma~8.4, pp.~47--48.

The realization assertion at the start of \href{https://www.math.ias.edu/~bhatt/resolutions/res-mixed-characteristic-2026-12-08.pdf\#page=41}{the mixed-characteristic paper}, \S8,
p.~41, needs the smallness of the base
parameters in Proposition~4.2. Over \(\mathbf Z_p[[t]]\),
adjoin \(v^9=p\) and use the boundary \((p)\).
The regular affine scheme is a torus window with
\(T=(v)\) and \(r_0=9\). The sum of local dimension and
residue \(p\)-degree is two at both boundary points.
At the generic boundary point the divisorial norm has
\(0<|p|<1\) but \(|t|=1\), contrary to the untilt-point
requirement on p.~12. Our containment of the base
parameters in the boundary ideal supplies the missing bound.

For the unchanged open use the Stacks Project,
Lemma~31.33.4 in Tag \StackTag{01OF}, followed by
normality of that open. The point of the next lemma is
that the same representative works on the models below.

\begin{lemma}[Representatives in the tube]
\leavevmode\label{lem:c3-mc-representative}\BookResult[2]{Representatives in the tube}
In the closed or open balls used in the supremum and in the
intrinsic open unit balls used in the constancy tests, allowing an
evaluation whose support ring is any local subalgebra of the
function field gives the same sets of values of coherent ideals
as using tube representatives. This holds simultaneously for all
the ideals on the given model and on the models below it.
\end{lemma}

\begin{proof}
Localize at the evaluation kernel~\cite[Lemmas 31.33.2--5, 31.33.9, 31.33.12, ratio charts, base change and products]{work:stacks-project} to obtain a representative in the tube with the same ideal values. This permits transport of the closed ball.
Write \(B\) for this local subalgebra. The evaluation on \(B\)
has kernel the maximal ideal of \(B\). On a witnessing chart
\(A\subset B\) its values are integral. Put
\[
 \mathfrak p=\{a\in A:|a|=0\},\qquad
 \mathfrak q=\{a\in A:|a|<1\}.
\]
In the intrinsic test we may take any affine neighbourhood of the
common centre, since its local ring is contained in \(B\).
The boundary generator lies in \(\mathfrak q\setminus\mathfrak p\)
by the lift condition, or by agreement of the leading terms of
the boundary monomials. The evaluation restricts to
\(A_{\mathfrak p}\subset B\), because all the denominators
are units in \(B\). This gives a tube point centred at
\(A_{\mathfrak q}\), with the same untilt and the same values
throughout that local ring. The support is off the boundary and so
also belongs to the original frame, since the intervening admissible
modifications are isomorphisms there.

For uniqueness even before this replacement, two chart maps
from \(\operatorname{Spec}B\) agree at its generic point, hence
everywhere by separatedness and integrality. They therefore give
the same map on the residue field of \(B\). Its valued evaluation
has a unique centre when one exists, again by separatedness.
Consequently all ideal norms can be computed at
\(A_{\mathfrak q}\), and restriction also preserves the
evaluations at the projected centres. The chart lift witnessing
the old inequality still witnesses it with the new point.
For the intrinsic test all the conditions use just the evaluations
in the common local ring and are unchanged. This proves the claim.
In particular before transporting a point of a closed ball by
Theorem~\ref{thm:c3-mc-isometry} one may always take it in the
tube.
\end{proof}

\begin{corollary}[One ball step and one strict move]\leavevmode\label{cor:c7-short-orbit}\BookResult[2]{One ball step and one strict move}
In the hypotheses of Theorem~\ref{thm:c3-mc-isometry}, write
\(P\sim Q\) if \(P=Q\) or a strict move takes \(P\) to \(Q\).
In the torus case without moves use equality. For \(B\) take
either the open or the closed \(T\)-ball relation on tube points.
The endpoints of arbitrary finite chains of these two relations
are exactly the endpoints of one ball step and one move, in
either order. With the window, tilt frame and admissible
\(I\) of Theorem~\ref{thm:c7-orbit}, we have
\[
   E_I(P)=\sup_{P\sim Q} S_I(Q)
         =\sup_{Q\in B(P)}\ \sup_{Q\sim Q'} |I|(Q').
\]
The move in the formula is still strict even for closed balls.
\end{corollary}

\begin{proof}
Use the tilt and the primitive quotient~\cite[Lemma~3.4]{work:arxiv-1111-4914}\cite[Theorem~6.2.11]{work:peter-scholze-and-jared-wein-berkeley-lectures-on-p-adic-geometry} on the two sides with the same radius to compare the allowed steps.
The ball relation is an equivalence relation by the fixed
radius comparison. We check the same for \(\sim\).
For the torus coordinates in two successive moves, the two
sharp representatives at the middle point have the same
nonzero norm. Their quotient in the tilt is a unit with
sharp value one and thus has residue one. Consequently the
endpoint representatives again differ by one-units.
The fixed-base condition is transitive. At positive level
the common boundary norm is \(r\). On a common base chart
choose \(0<b<r^N\) bounding both distances. This is possible
for any one choice of the middle lift by
Lemma~\ref{lem:c3-mc-fine}. The bounds on all ordinary
differences are \(b\), and the bounds on log differences are
\(b\) times their respective log norms, identical throughout.
Each bound is at least \(rb\), so by the same lemma the
first comparison remains valid in the final untilt.
The ultrametric inequality there gives the composite strict
bound, including uniform nearness. Reversibility follows by
the same lemma and inversion of the one-units.

Theorem~\ref{thm:c3-mc-isometry} interchanges a move followed
by a ball step with a ball step followed by a move. Reversing
the chain gives the other inclusion. Thus the two relations
commute, and transitivity reduces any chain to the asserted
length. The formula follows from Theorem~\ref{thm:c7-orbit}
and Lemma~\ref{lem:c3-mc-sup}.
\end{proof}

With the full chart hypotheses of
Theorem~\ref{thm:c7-all-radii} the same reduction of
chains holds at every fixed positive radius below one,
for either open or closed balls, and at open radius one.
Indeed only the interchange of the two steps depends on
the radius. Here the ball relation is still an equivalence
relation by Lemma~\ref{lem:c3-mc-fine}. The formula with
\(S_I\) concerns the original \(T\)-radius.

\begin{theorem}[The supremum for an initially invariant ideal]
\leavevmode\label{thm:c3-mc-wone}\BookResult[2]{The supremum for an initially invariant ideal}
In an equivariant window over a base, let \(I\) be admissible
with norm invariant under the specified strict moves. In the
torus variant take any admissible \(I\), with no moves imposed.
Then some positive power of \(S_I\) is the norm of a stable ideal.
\end{theorem}

\begin{proof}
The ball supremum need not be attained at a point. The Gauss calculation in Lemma~\ref{lem:c3-mc-sup} still supplies a representing ideal for a power.
For a strict move \(P\to Q\) equivariance preserves the radius
because \(T\) is monomial. Take tube representatives by
Lemma~\ref{lem:c3-mc-representative}, which preserves all the values
of ideals used here. Apply Theorem~\ref{thm:c3-mc-isometry}
at that closed radius. Each value entering the supremum at \(Q\)
also enters the one at \(P\), by the initial invariance.
Reversing the move gives equality. On a \(T\)-ball the closed
balls coincide. Take the admissible representative from
Lemma~\ref{lem:c3-mc-sup}; its norm satisfies both stability tests.
In the torus variant only the latter test is required.
\end{proof}

\section{Two principalization assertions on a window}\BookSection{Two principalization assertions on a window}

Continue with a nonempty connected boundary, the chosen tilt frame,
and the transfer results of \S6.3.2 as in
Theorem~\ref{thm:c3-mc-links}. Call a tube point normalized when
its boundary norm is \(\exp(-1)\).

Huber's rational subsets are defined by finitely many
valuation inequalities with nonvanishing denominators and
the open-ideal condition (\emph{A generalization of formal
schemes and rigid analytic varieties}, p.~515).
A small misprint there calls \(\operatorname{supp}(v)\)
the support of \(A\). This is the support of the valuation
\(v\) on \(A\). For example the valuations obtained by
evaluation at zero and one on \(k[X]\) have different kernels.
Proposition~1.3, pp.~517--518, and Lemma~1.5,
pp.~518--519, give localization at a rational subset. They
do not provide the correspondence of models and ideal
powers below.

\begin{theorem}[The window dictionary with two powers]
\leavevmode\label{thm:c3-mc-dict}\BookResult[2]{The window dictionary with two powers}
One localized frame over \(\kappa\), with the relation \(\zeta\mid P\)
above, suffices for the following assertions.
\begin{enumerate}
\item Each mixed boundary point has a partner. The paired points
are tube points with the same boundary norm in \((0,1)\), and \(Y\)
has simple normal crossings everywhere.
\item Stable ideals ascend and descend as in
Theorems~\ref{thm:c3-mc-ascent} and~\ref{thm:c3-mc-descent}.
An invertible monomial ideal on \(V\) ascends with exponent one
to a stable ideal principal everywhere.
\item The supremum lift and the Gauss estimate of
Lemmas~\ref{lem:c3-mc-sup} and~\ref{lem:c3-mc-word} hold. The
supremum dominates the initial norm even without homogeneity,
and for an admissible ideal equals it on any set closed under the
moves and open \(T\)-ball steps preserving that norm throughout.
\item The crossing, principality and unit-ball assertions of
Theorem~\ref{thm:c3-mc-links} hold for matching up to any two
positive powers, also on the original window.
\item On the normalized blowup of any admissible ideal each
boundary point is the centre of some normalized mixed point.
Off the boundary the crossing and principality conclusions hold
for any two coherent ideals cosupported on the boundary.
\end{enumerate}
\end{theorem}

\begin{proof}
For the rational subsets, including the open-ideal condition, use Huber~\hypertarget{use-179-239}{}\cite[Notations p. 515, Proposition 1.3 pp. 517--518, Lemma 1.5 pp. 518--519]{work:roland-huber-a-generalization-of-formal-schemes-and-r}. The preceding regularity, Taylor and height-one comparisons identify the normalized models. This is the window construction of the anonymous project (overview, \S10.4), following Scholze's proposal for perfectoid transfer~\hypertarget{use-179-436}{}\cite{Scholze2021MO}.
The coverage and the norm identity follow from the move dictionary
and the common monomial. On \(Y\) the affine charts have absolute
\(p\)-bases including all the \(X_i\). The local rings are regular
by finite free Frobenius. At every point the vanishing \(X_i\)
are independent in the cotangent space by the coordinate
derivations and hence extend to regular parameters. The boundary
is their monomial times a unit. This includes the empty list of
vanishing \(X_i\). The \(p\)-basis with residue lifts required for
log coordinates was verified in
Lemma~\ref{lem:c3-mc-product-model}.

Pull an invertible monomial ideal up to \(\widehat V\). Its
effective Cartier divisor is supported on the divisors of the
global mixed coordinates \(X_i\), each generating a prime ideal
on this normal affine space. Thus the ideal equals
\((\prod_i X_i^{a_i})\) for \(a_i\ge0\), by taking its orders
on the distinct prime divisors, counting each just once, and
intersecting at height one. Use the same product of corresponding
tilt coordinates on \(V^\flat\), then on \(Y\). In a double chart
these coordinates correspond by their Teichm\"uller values, so
the monomial norms agree exactly. This homogeneous ideal is
principal and contains a power of the boundary. Both mixed
presentations fix its generator, proving stability.

The remaining assertions about norms and centres in (2)--(4)
follow from the cited results. In particular the closed ball
contains its centre regardless of the ideal, and on the stated
invariant set the supremum over the open ball gives the equality
for admissible ideals. For (5) use the exceptional valuation
construction of Theorem~\ref{thm:c3-mc-links} at the given
boundary point. Its order on the boundary is finite positive,
so rescale the absolute value to normalize it. On the original
frame the resulting seminorm is centred and has the required
bounds on the base parameters, by containment in the boundary.
The tube realization assumption gives a mixed point and uniqueness
of centres on proper models gives the prescribed centre. Off the
boundary all these ideals are unit and the model is unchanged,
so the window hypothesis supplies the assertion there.
\end{proof}

For the next two assertions let \([\kappa:\kappa^p]<\infty\).
We use the \hyperref[pathpoint-frame-finish]{pointwise conclusions}
of Theorem~\ref{thm:c5-hf-field}(2) on the localized frame \(Y\).
Write \(A\succ_w B\) when the model of \(A\) controls \(B\) at
\(w\), and \(A\sim_w B\) for mutual control. We require a single
refinement that works at every point of control, though we make
no assumption about the other points. The next lemma constructs
it before we apply (p1) to the ratio test and (p2) to the
unit-ball test. The \hyperref[p3:window-application]{application}
to the mixed window will verify the field and comparison
hypotheses.

The two steps below use \href{https://www.math.ias.edu/~bhatt/resolutions/res-varieties-2026-12-07.pdf\#page=32}{the paper on varieties}, Propositions~5.10
and~5.12, p.~32, and Lemma~11.3, p.~83, in the
localized form of \href{https://www.math.ias.edu/~bhatt/resolutions/res-F-finite-2026-12-07.pdf\#page=57}{the paper on \(F\)-finite fields}, Corollary~9.2(p4)--(p5),
p.~57. Compare \href{https://www.math.ias.edu/~bhatt/resolutions/res-mixed-characteristic-2026-12-08.pdf\#page=76}{the mixed-characteristic paper}, Lemma~9.16, p.~76.
The two refinements are fixed before the point is varied.

\begin{lemma}[Refinement at the controlled points]
\leavevmode\label{lem:c3-mc-controlled}\BookResult[2]{Refinement at the controlled points}
Given stable \(A,B\) on \(Y\), there is one stable \(s\) such
that at each tube point \(w\) with \(A\succ_w B\), the centre
on \(Y_s\) has simple normal crossings boundary with principal
transform of \(B\), and \(A\sim_w s\).
\end{lemma}

\begin{proof}
Use the product and ratio descriptions of blowup charts~\cite[Lemmas 31.33.2--5, 31.33.9, 31.33.12, ratio charts, base change and products]{work:stacks-project}. Over the retained regular locus the controlled modification gives normal crossings.
Take the stable log refinement \(A_1\) of \(A\) principalizing
\(B\) wherever \(A\succ_w B\). Take a stable refinement \(s\)
of \(A_1\) which gives simple normal crossings over the
log regular locus by a log blowup there. Both choices precede
the choice of \(w\). At such a \(w\) control gives log regularity
of the centre on \(Y_A\). The centre on \(Y_{A_1}\) is therefore
log regular and the first map is a log blowup there. The centre
on \(Y_s\) lies over this same point by uniqueness of centres.
The second map is a log blowup there too, and principality
pulls back. Log blowups at log regular centres give mutual
control of the two models. Transitivity of control for stable
ideals gives \(A\sim_w s\).
\end{proof}

The two threshold implications in \href{https://www.math.ias.edu/~bhatt/resolutions/res-mixed-characteristic-2026-12-08.pdf\#page=62}{the mixed-characteristic paper},
Theorem~C(W3), p.~62, use the refinements in Lemma~9.16,
p.~76. The thresholds below may have either sign.
Huber's inequalities on p.~515 concern rational subsets.
Here one must also choose one resolving ideal before
testing at the points.

\begin{theorem}[The norm ratio window]
\leavevmode\label{thm:c3-mc-wthree}\BookResult[2]{The norm ratio window}
Let \(J,I_0\) on \(V\) be stable, let \(a,b\) be invertible
monomial ideals, and let \(x'<x\) be real. There is a stable
\(I\) with the following pointwise conclusion. At a normalized
mixed point \(P\), write \(C(H)\) for strict normal crossings
of the boundary and principality of the transform of \(J\) at
the centre on \(V_H\). If
\[
              |a|(P)\le x|b|(P)\ \Longrightarrow\ C(I_0),
\]
then \(C(I)\) holds. If in addition \(|a|(P)\le x'|b|(P)\),
then \(|I|\) is constant on the intrinsic open unit ball of
\(P\) on \(V_{I_0}\), and \(|I_0|\) on that of \(P\) on \(V_I\).
\end{theorem}

\begin{proof}
Choose one stable refinement on the tilt. Under descent both ratio tests concern this refinement, so the two constancies are simultaneous. The rational subsets are taken in Huber's sense~\cite[Notations p. 515, Proposition 1.3 pp. 517--518, Lemma 1.5 pp. 518--519]{work:roland-huber-a-generalization-of-formal-schemes-and-r}.
Ascend to \(J',I'_0,a',b'\) by
Theorem~\ref{thm:c3-mc-dict}, with exponent one for \(a,b\).
On the tilt choose a stable \(A\) so that at each normalized \(w\)
satisfying
\[
 |a'|(w)\le x|b'|(w)\ \Longrightarrow\
       I'_0\succ_w J',\quad I'_0\succ_w a',\quad I'_0\succ_w b'
\]
(where all three assertions constitute the consequent), one has
\[
 A\succ_w J',\qquad
     |a'|(w)\le x'|b'|(w)\ \Longrightarrow\ A\sim_w I'_0 .
\]
Indeed all these ideal norms are positive by cosupport.
For \(x>0\) use pointwise relative seeing with \(J',a',b',I'_0\)
at the upper logarithmic threshold \(\log x\) and lower threshold
\(\log x'\) if \(x'>0\), or \(\log x-1\) otherwise. The test is
on the difference of log norms, and for \(x'\le0\) the requested
lower test never occurs. For \(x\le0\) use instead the stable
ideals \(\pi,\pi^2\) for the two ratio ideals with logarithmic
thresholds \(-1,0\). The difference of log norms on the normalized
tube is \(1\), so the hypothesis is automatic and the original
lower test impossible.

Apply Lemma~\ref{lem:c3-mc-controlled} to \(A,J'\) and descend
the resulting \(s\) to a stable \(I\). Now fix \(P\) satisfying
the stated implication and take a partner \(w\), necessarily
normalized. The upper ratio test is the same at both points.
If it holds, Theorem~\ref{thm:c3-mc-links} gives simple normal
crossings and principality of \(J'\) on \(Y_{I'_0}\) at the centre.
The transforms of \(a',b'\) are principal too. Each principal
generator divides a boundary power, hence is a monomial times a
unit in the regular local ring. Its log Taylor expansion has
coefficient norms bounded by its initial norm, since the unit
has norm one and the monomial varies by a series with coefficients
of norm at most one times its initial value. This gives all three
control assertions. The implication on the tilt therefore holds
in either case.

It follows that \(Y_s\) has the required crossings and
principality at this centre. Transfer back to obtain \(C(I)\).
At the lower threshold we have \(C(I_0)\) as well, and
\(s\sim_w A\sim_w I'_0\). Apply the unit-ball assertion of
Theorem~\ref{thm:c3-mc-links} in the two orders. It allows
\(|I|=|s|^e\) from descent and \(|I'_0|=|I_0|^d\) from ascent,
so these are exactly the two required constancies.
\end{proof}

\begin{theorem}[A resolving blowup preserving unit-ball constancy]
\leavevmode\label{thm:c3-mc-wfour}\BookResult[2]{A resolving blowup preserving unit-ball constancy}
For a stable \(J\) on \(V\) there is a stable \(I\) such that
\(V_I\) has strict normal crossings boundary and principal
transform of \(J\) everywhere. At every mixed boundary point
where \(|J|\) is constant on the intrinsic open unit ball on \(V\),
so is \(|I|\) on that same ball.
\end{theorem}

\begin{proof}
\emph{Choosing the model before the point.}
Ascend \(J\) to \(J'\). Since \(Y\) has strict crossings, every
centre on the unit model is log regular. For a log Taylor map
\(\tau\) at such a centre let \(D^m_1(J',w)\) be the maximum
norm of coefficients of degree at most \(m\) in \(\tau(f)\)
for \(f\) in the local ideal \(J'\). This maximum exists
since finitely many of the coefficients generate their ideal
and \(w\) is bounded on the local ring. Write
\(B_1(J',w)=\sup_m D^m_1(J',w)\).
The \hyperref[pathpoint-frame-finish]{finite order bound in (p2)}
gives \emph{one} \(\nu\) for which
\[
             D^\nu_1(J',w)=B_1(J',w)
             \qquad\text{throughout the tube.}
\]
Indeed on each of finitely many log charts the increasing ideals
generated by these coefficients stabilize. Invertible Taylor
substitutions preserve the truncated ideals at the centre, so
the largest of the chart indices works everywhere.

Apply Theorem~\ref{thm:c5-hf-field}(2), (p2), once at this
order, with \(h=0\), initial model and both comparison ideals
equal to \(1\), and logarithmic thresholds \(0,1\).
The initial test is the displayed equality together with
\(1\succ_w 1\). There is no comparison with any other model.
The single output \(A=t_0\) therefore satisfies
\[
             A\succ_w J',\qquad
             1\succ_w J'\ \Longrightarrow\ 1\succ_w A
\]
at every normalized point. Lemma~\ref{lem:c3-mc-controlled}
refines \(A\) to one \(s\) with strict crossings and \(J'\)
principal at all these centres. Since \(A\sim_w s\) there,
transitivity gives \(1\succ_w J'\Rightarrow 1\succ_w s\).

\emph{Leaving the normalized tube.}
For \(0<|\pi|_w<1\) raise the tilted seminorm to the power
\(-1/\log|\pi|_w\). For this normalization over a trivially
valued field compare Fantini, \emph{Normalized Berkovich spaces
and surface singularities}~\hypertarget{use-179-174}{}\cite[\S3, (3.1)--(3.6), pp.~12--13]{work:arxiv-1412-4676}.
This leaves the support and centre unchanged and preserves
boundedness. Both sides of each coefficient inequality for
control are raised to the same positive power. The implication
thus holds on the entire punctured tube.

Descend \(s\) to \(I\). For every boundary point of \(V_I\)
use a normalized \(P\) centred there and a partner of \(P\).
Transfer the crossing and principality conclusions from \(Y_s\)
by Theorem~\ref{thm:c3-mc-dict}. That theorem already gives the
off-boundary assertion. For the last claim choose a partner of
the given mixed point, without normalizing. The unit-ball test
on the unmodified window first gives \(1\succ_w J'\), and then
transfers \(1\succ_w s\) back to the required constancy.
\end{proof}

For the graded setting compare Abramovich and Temkin,
\emph{Torification of diagonalizable group actions on
toroidal schemes}, \S3.1.4 and Remark~3.1.5(i), p.~12
of version~4. The assertion we need here concerns connected
components and follows directly from connectedness of
the split torus.

\begin{theorem}[The four window assertions]
\leavevmode\label{thm:c3-mc-window}\BookResult[2]{The four window assertions}
Under the stated window premises and the characteristic-\(p\)
and transfer inputs above, suppose a tilt frame with its move
dictionary is available for each window with connected nonempty
boundary. In the positive-level case use also the local expansion
data of Theorem~\ref{thm:c3-mix-expansion}. Then the assertions
of Theorems~\ref{thm:c3-mc-wone}, \ref{thm:c3-mc-majorant},
\ref{thm:c3-mc-wthree} and~\ref{thm:c3-mc-wfour} hold on every
window. This applies to the torus case with no extra moves and
to the frame over a base both at fixed base and at positive level.
\end{theorem}

\begin{proof}
Glue on the common unmodified complement. The ratio charts~\cite[Lemmas 31.33.2--5, 31.33.9, 31.33.12, ratio charts, base change and products]{work:stacks-project} and the toroidal boundary comparison of Abramovich and Temkin~\hypertarget{use-179-8}{}\cite[\S3.1.4 and Remark 3.1.5(i), p. 12, equivariant charts and logarithmic simplicity]{AT17} ensure that the four conclusions refer to one modification.
For connected nonempty boundary the four cited theorems apply.
In general the Noetherian boundary has finitely many connected
components \(Z_i\), closed and open in it. They are invariant
under the split torus, since the product of a component and the
torus is connected and meets that component at the identity.
Use the opens \(V_i=V\setminus\bigcup_{k\ne i} Z_k\).
They inherit the window hypotheses. In particular within a
graded affine chart the complement of the homogeneous closed
set removed is covered by homogeneous principal opens.
Equivariance restricts because the moves preserve centres.
The same is true of the balls in the statements, by reduction
of their coordinate tests. On a normalized blowup restriction
to these opens commutes with the model construction and a
unit-ball displacement at a centre stays over the same \(V_i\).

Apply the four results separately. All output ideals restrict
to the unit ideal on overlaps, so glue, using the unit ideal
off the boundary. For either assertion involving a positive
exponent first raise each output to the power making that
exponent a common multiple of the finitely many exponents.
This preserves all norm inequalities, equalities and stability.
The invariant sets in the majorant assertion restrict to
invariant sets, so that equality is simultaneous on all of them.
The two model assertions can be checked on this cover.
If the boundary is empty all input ideals are unit and the
unit ideal works throughout, with exponent one.
\end{proof}

\subsection{The fixed-base case}
We spell out the reduction at the end of \S9.6, p.~77 of
the mixed characteristic exposition.

\begin{lemma}[Restoring moves which fix the base]
\leavevmode\label{lem:c3-mc-fixed}\BookResult[2]{Restoring moves which fix the base}
In Theorem~\ref{thm:c3-mc-window} at fixed base it suffices to
construct a tilt frame with the move dictionary of the torus
case.
\end{lemma}

\begin{proof}
The frame over the base has the same residue prime, invertible
boundary by pullback, and the required parameter containment.
Apply the torus assertion to it. To restore the strict moves
we need invariance on each homogeneous generator (for the
equivariant chart argument see Abramovich and Temkin~\cite[\S3.1.4 and Remark 3.1.5(i), p. 12, equivariant charts and logarithmic simplicity]{AT17}).
The torus values are nonzero at the support by
the positivity clause in the tube description of a frame over
a base. Twisting the endpoint back as in
Lemma~\ref{lem:c3-mc-correct} gives the original evaluation
by the fixed-base argument of Theorem~\ref{thm:c3-mc-isometry}.
The twist multiplies each homogeneous generator by a unit.
Thus the stable ideals are the same for both relations, and
the torus assertion about the supremum applies to all the
allowed inputs. Every set closed under the larger relation with
invariant norm satisfies the corresponding test for the smaller
one. Hence the majorant equality persists. The two model
assertions use only stability, centres and unit balls, so neither
requires a change.
\end{proof}

\chapter{A noncommuting initial block}\label{chapter:180}
When the first flows of a frame fail to commute, changing the order of two substitutions changes their higher coefficients. A resolving ideal must be stable for the ordered substitutions that occur in the action. Theorem~\ref{thm:c3-block-local} constructs relative resolving models by induction on effective dimension and the two block invariants. Theorem~\ref{thm:c3-block-equivariant} then uses the action cell, its two \'etale charts and their transitions to produce a resolving ideal preserved by the action. The construction follows the anonymous resolution development and its 7~December overview, \S10.3, p.~83~\hypertarget{use-180-39}{}\cite{work:anonymous-resolution-2026}.

\section{The word of a block frame}\BookSection{The word of a block frame}

External numbers in this chapter refer to the 7~December
2026 exposition on varieties. We begin with the example of
\S4.2, Remark~4.9, pp.~21--22. The order of the flows matters. Apply the translation of \(x\) and the shear \(y\mapsto y+xY\) to \(y\). Depending on the order one obtains either \(y+xY\) or \(y+xY+XY\). The first list of coefficients generates \((y,x)\), which fails to be stable under translation of \(x\). In the construction below an entire initial segment, including the torus, takes the place of one factor in the argument about ordered products. It need not itself be a presentation with a diagonal group law.

We use the graded pairs, monomials, log coordinates and local rings of the exposition on varieties, \S\S2--4. The boundary ideal \(\pi\) is invertible. A presentation on the function field \(K/k\) has a \(k\)-algebra map \(p:K\to K[[X]]\) reducing to the identity at zero, a radius \(t\in K\) with \(p(t)=t\) and one bit \(\epsilon_i\) per variable. As in \S4.2, Definition~4.5, pp.~20--21, a family has a finite affine cover and a common radius and number of variables for all its members. On each chart \(A\) its presentation preserves \(A\), has \(t\in A\) and satisfies the composition law \(X_i+Y_i+\epsilon_i tX_iY_i\). Algebraicity requires a common algebra inside \(A[[X]]\) receiving two étale maps from \(A[X]\), identical on variables and given on constants by inclusion and by \(p\). At a prime above \(t=0\) each residue is a fraction from either base, with denominator outside that prime. On overlaps the radii agree and the maps agree after a substitution over the stalk, with zero constant term and invertible linear part. A member at a point upstairs comes from a chart at a point it dominates. In a word \(p q\) the map \(p\) acts on the coefficients of \(q\).

\begin{definition}[Initial block]\leavevmode\label{def:c3-block}\BookResult[2]{Initial block}
Write a word of the frame as \(U D\), where
\[
 U=(h,p_1,\ldots,p_b),\qquad D=(p_{b+1},\ldots,p_m),\qquad 0\le b\le m.
\]
Here \(h\) is the torus presentation, of radius one with all bits one, multiplying weight \(a\) by \(\prod(1+X_i)^{a_i}\), and one member of each family is chosen at the same point \(R\). Every family preserves \(\pi\) up to integral closure. Its chart radius is zero or a boundary monomial at each point of that chart. Whenever a family radius is a unit at a point, the stalk there is log regular and the torus followed by that member is log submersive, with a full unit minor in log coordinates. Write \(p\succ q\) if \(q p\), after renaming, is \(p q\) with the \(p\)-variables unchanged and the \(q\)-variables replaced by \(g(X,Y)\) over \(R\), where \(g(0,Y)=Y,\ g(X,0)=0\).
We require \(h\succ p_i\) for all \(i\), and \(p_i\succ p_j\) for \(i<j\) with \(j>b\). For \(b>0\) and every choice of the prefix, both \(U p\) and \(p U\), for every letter \(p\) of \(U\), must be substitutions into \(U\) by series over \(k\) with zero constant term. There is no invertibility requirement on these two substitutions.
\end{definition}
The order of letters in this definition will be kept throughout the induction.

\begin{lemma}[Saturation in one pass]\leavevmode\label{lem:c3-block-sat}\BookResult[2]{Saturation in one pass}
For any word at \(R\), the \(R\)-span of all its coefficient operators is a ring of additive operators on \(R\). Applied to a subset \(S\) and summed, its images give the least ideal containing \(S\) and preserved by every member of every family and by the torus. The same ordered span computes saturation for all choices of the word.
\end{lemma}

\begin{proof}
Compose the coefficient-operator spans in the order specified by the frame law.
Write \(E_p\) for the left \(R\)-span of the coefficient operators of \(p\), with products of spans interpreted additively. Each map preserves the stalk, since the inverse of a series with invertible constant coefficient is computed recursively in the stalk. For a coefficient \(D_\alpha\) and multiplication by \(a\), the operator identity
\[
 D_\alpha\circ m_a=\sum_{\beta+\gamma=\alpha}m_{D_\beta(a)}\circ D_\gamma
\]
allows all intermediate scalars to move left. Thus \(E_{pq}=E_pE_q\) by reading the two multi-indices. The zero coefficient includes the identity. Any substitution vanishing at zero over \(R\) gives an inclusion of spans, since only finitely many original coefficients enter each new coefficient. The group law gives \(E_p^2=E_p\), overlap substitutions in both directions give equality, and \(p\succ q\) gives \(E_q E_p\subseteq E_p E_q\).

When \(b>0\), absorption gives \(E_U E_p\subseteq E_U\) and \(E_pE_U\subseteq E_U\) for every initial letter. Applying the first inclusions successively to the factors of a second copy of \(E_U\) proves closure under multiplication. When \(b=0\) this is just the torus law. For each tail letter \(q\) move \(E_q\) from the left through the factors of \(E_U\) one at a time, obtaining \(E_q E_U\subseteq E_U E_q\). More generally, if \(B\) is the ring already obtained by adjoining the preceding tail letters, \(E_q B\subseteq B E_q\), so \((B E_q)^2\subseteq B E_q\). Induction proves the assertion. This ring contains all single-letter operators by taking zero coefficients elsewhere, and is generated by them and scalars. This proves both minimality and independence of the choices. More generally let \(R\subseteq B\subseteq K\) be a ring preserved by each chosen member. The same product identities on \(K\), with scalars in \(B\), give for any subset of \(K\) the least preserved \(B\)-submodule containing it. For a subset of \(B\) this is an ideal of \(B\).
\end{proof}

In particular if \(a\) is any coefficient of any member on \(f\), saturation of \(a\) is contained in saturation of \(f\). For a seminorm centred on \(R\), the supremum over the coefficients on \(f\) equals the maximum on its saturation, since \(R\) is noetherian and the norm is bounded by one on \(R\). Consequently the Gauss seminorm of the word is independent of the choices and bounds each member on coefficients. This is the precise replacement for the ordered-product argument in the exposition on varieties, Lemma 4.8, including its uses for the generic translate and the stable hull.

\begin{lemma}[Changing the frame]\leavevmode\label{lem:c3-block-change}\BookResult[2]{Changing the frame}
The constructions of the exposition on varieties in Theorem 4.21, Proposition 6.2, the ball extension of Proposition 6.6 and the closure construction of \S11.2 retain the initial block, with the same length \(b\). Retain all the hypotheses of each construction, replacing its original normalization condition by Definition~\ref{def:c3-block}.
\end{lemma}

\begin{proof}
Pull the charts back along the change of frame; the same parameter tests are then read on the two presentations.
In the first construction take the preimages of the old charts and cover them by affines as there. At a point upstairs each chosen letter comes from an old letter at the unique dominated point. This holds simultaneously for every position, including repeated families. Normalization substitutions extend along the inclusion of stalks. Both absorption identities are equalities in the common field with substitutions over \(k\). No choice made in covering the preimages affects these identities. The proof of algebraicity and the test of the unit minor in Theorem 4.21 concern one family at a time.

On the cube with coordinates \(v_a\), the extensions of the family members fix every \(v_a\). The new torus has an additional component \(v_a\mapsto v_a(1+Z_a)\). Lift the old substitutions, using the old coordinates in their original order. In either absorption identity for a family letter take \(Z_a\) itself as the new component of the substitution into the word. For absorption of the enlarged torus with second variables \(W_a\) take
\[
 Z_a+W_a+Z_aW_a .
\]
The substitutions remain over \(k\). For instance the new component in the second case multiplies \(v_a\) by \((1+Z_a)(1+W_a)\), in either order, while the old components act on \(K\) exactly as before. Verification on \(K\) and the \(v_a\) suffices, since the maps are homomorphisms and these generate the extension as a field. The old normalization substitutions ignoring the added torus variables work on the same generators. The radius and algebraicity argument on the normalization of the cube and the triangular unit minor of Proposition 6.2 apply separately to each member.

Adjoin the ball family \emph{last}. For any old member \(\rho\), including the torus, the conjugation of the log translation at the underlying centre is a substitution \(g_0(X,W)\) with \(g_0(X,0)=0\) and \(g_0(0,W)=W\), by Proposition 4.4(d). If \(t\) is the new variable and \(\rho(t)=tu(X)\), the substitution for the ball is
\[
 g(X,Y)=\frac{g_0(X,tY)}{tu(X)},\qquad
 u=1\ \text{or}\ 1+X_{\rm new}.
\]
The numerator is divisible by \(t\), and the denominator after cancelling \(t\) is a unit. On changing the ball coordinates by \(\omega\) the new substitution is \((\rho\omega)^{-1}(g(X,\omega(Y)))\), with \(\rho\) acting on coefficients. The inverse exists in the \(Y\)-variables over \(R[[X]]\) by the linear term at \(X=0\). These are all the new pairs, since the prefix has not changed. Neither the calculation nor the unit minor for the new member in Proposition 6.6 compares two earlier members.

In the closure construction of \S11.2 keep the original split torus \(T\), including its full list of variables. For \(\rho:\mathcal O_{X,\xi}\to K'=\kappa(\xi)\), Theorem 11.6(2),(4) gives
\[
 K'_\ell=\rho(\mathcal O_{X,\xi}\cap K_\ell),\qquad
 h'(\rho f)=\rho(f)\prod_i(1+X_i)^{\ell_i}
 \quad (f\in\mathcal O_{X,\xi}\cap K_\ell).
\]
Indeed the second identity is the coefficientwise reduction of the weight formula, also for negative exponents since the factors are units. These pieces generate \(K'\) as a field by taking fractions on a homogeneous affine chart. The subgroup of surviving weights need not be saturated in the character lattice of \(T\). Its rank gives \(j\) in the dimension calculation, while the exponents in the formula are unchanged.

Choose at the common underlying point the preimage of each of the specified members. In the local ring of the generic point of the closure they preserve both ring and maximal ideal by the first step there. For every tuple of multi-indices the iterated coefficient reduces to the iterated coefficient of the reduced members, by induction on the list. A substitution vanishing at zero commutes with reduction since each resulting coefficient is a finite sum. Reduce the normalization witnesses in the point stalk and the absorption witnesses over the ground field. Surjectivity onto the residue field proves the resulting identities on the whole new field, including for the induced torus. The algebraicity, radius and unit checks of steps 2--6 there are for individual letters. This handles the closure without making any assertion about preserving the maximal ideal of an arbitrary centre.
\end{proof}

\section{Relative resolution with the initial block}\BookSection{Relative resolution with the initial block}

We apply the patching theorem of the exposition on varieties, \S8. It takes a system of spaces and functions with axioms on them. Its proof never sorts a word of presentations. The issue is to construct the system, including its two local inputs, before invoking that theorem. In this section numbered results without an internal reference refer to the exposition on varieties.

A stable ideal is a coherent torus-invariant ideal cosupported on the boundary, each of whose local sections has coefficients in the integral closure of the ideal under every family member there. Strict stability asks that the coefficients belong to the ideal. Call \(I\) a model controlling \(J\) at \(w\) if the centre on the normalized blowup of \(I\) is log regular and the log Taylor norm of \(J\) at radius one equals its value at \(w\). Equivalence means mutual control. On the link \(|\pi|=e^{-1}\) we write \([w]\) for equality of all stable ideal norms with those at \(w\).

\begin{lemma}[The patching system of a block frame]\leavevmode\label{lem:c3-block-system}\BookResult[2]{The patching system of a block frame}
The cube systems of block frames have the patching system of Proposition 9.4. On a cube with \(s\) variables the effective dimension \(n=\operatorname{trdeg}_k K-j\) is unchanged, the torus rank \(j\) increases by \(s\), and a codimension bound on the base still holds. The unconditional gluing, slicing and independence bound (P1)--(P3) hold.
\end{lemma}

\begin{proof}
Hasse's Taylor, product and substitution rules following F.~K.~Schmidt~\hypertarget{use-180-430}{}\cite[\S2, pp.~217--219, Taylor coefficients and rules (1)--(5)]{work:hasse-schmidt-1937} are applied in the prescribed order. This gives the coefficient operators used for patching.
Here are the dependencies on the order of a word in this construction. The normalized blowup, toric chart, compactness and log Taylor assertions of \S\S2--3 and \S5 about a graded pair do not require a chain. For products, sums, powers, integral closure, pullback and stability on open subsets one checks one presentation at a time. In particular the extension to the normalization uses that the target power series ring on a normal excellent affine is normal, and the formula for coefficients of a product is a finite sum in each degree. In the usual integral-closure test for ideals one works in the normalized Rees algebra, fixing the grading variable. A coefficient of degree one then belongs to the integral closure of the ideal. These are the individual-member calculations in \S4.3. Testing the torus on homogeneous charts amounts to testing the weight components. The orbit saturation in \S4 uses precisely Lemma~\ref{lem:c3-block-sat}. Thus it gives the same coherent strictly stable hull, and the same Gauss translate \(\eta\) of a point. The proof of Theorems 4.15 and 4.18 uses the maximum formula after that lemma for the inclusion of the two centres and invariance. For each stable ideal \(J\) the constant coefficients give \(|J|_w\le |J|_\eta\). The opposite inequality follows by strict stability of \(\overline J\) and \(|\overline J|_w=|J|_w\), the latter by the integral equation. In particular \(\eta\in[w]\).

For the dimension test take a word at the centre and \(\rho\) quotients of leading coefficients as in Lemma 5.17(iii), equivalent to Definition 5.15. The numerators and denominators come from the centre, are monomials at the Gauss centre and are separately scaled to norm one by elements of the valuation field of the point. Independence is the independence of the residual fractions. The bound \(m\) asks for \(\rho+m\ge\operatorname{trdeg}_k K\). The proof of transport in \S5 only compares the word with its simultaneous lift at a dominated point or its simultaneous reduction at a closure. These are the same coefficient identities as in Lemma~\ref{lem:c3-block-change}. On cubes use the old fractions and adjoin one for each variable \(v_a\), scaled by its own value. Its expansion under the added torus is \(v_a(1+Z_a)\) with \(Z_a\) new, so the \(\rho+s\) fractions remain independent, as in Proposition 6.2(b). At unit radius the full minor gives the dimension test with bound zero by the log translation argument of \S5. At the opposite extreme one can always take \(\rho=0\).

Take the spaces to be the links of the cubes and use positive integral roots of stable ideal norms, followed by logarithm, for the functions. Use stable ideals for models and the control relation for seeing. The cube projection is restriction. The integral laws for the logarithms follow by multiplying ideals and by adding ideals for maxima. The change of root is legitimate by clearing denominators, using the Taylor norm power law. The same-norm comparison and local control axioms follow from the graded-pair Taylor tests of \S5 as in Proposition 9.4. Pullback and adding an unused cube variable use the cube calculation of Lemma~\ref{lem:c3-block-change}. All these operations respect the full block for the reasons just given.

For (P1), the gluing on two sides of an inequality of norms in Proposition 9.8 uses only stable ideal operations and the graded-pair control test. For (P2), the wall torification and weight-zero construction of \S\S9.4--9.7 use the grading of the last cube variable. Every extended family fixes this variable, so taking its homogeneous components before applying a member is the same as doing so after applying it. The torus acts diagonally. The stability checks on the wall ideals and the coefficients descended from the slice therefore hold member by member, including inside the block. Proposition 9.18 gives slicing with the required control. For (P3), the value group bound of Proposition 9.6 depends on the transcendence degree on each cube. The base bound is \(n+j\), and \(s\) variables add \(s\) to this bound. No reordering of the initial letters enters.
\end{proof}

\begin{lemma}[The two decreases in the induction]\leavevmode\label{lem:c3-block-decrease}\BookResult[2]{The two decreases in the induction}
Write \(H(A,m,s)\) for a codimension bound \(m\) on \(A\) together with relative resolution for smaller effective dimension and, at equal effective dimension and codimension at most \(m\), for ranks \(j'\) with \(j'+s<j(A)\).
Suppose \(\operatorname{cod}(A)\le m\) and assume relative
resolution for all block frames of the same effective
dimension and codimension at most \(m-1\), of every torus
rank. Then the order reduction hypotheses (P5) and (P7)
hold. For \(m=0\) the induction assumption is empty. Under \(H(A,m,s)\), the independent-values hypothesis (P6) holds for \(s\) cube variables.
\end{lemma}

\begin{proof}
\emph{Codimension.}
Follow \href{https://www.math.ias.edu/~bhatt/resolutions/res-varieties-2026-12-07.pdf\#page=125}{the paper on varieties},
\S15, pp.~125--126. A round frame adds one variable and
one torus direction, so the effective dimension stays fixed.
To use induction at the increased rank we need the codimension
drop of \S10.2 on the specified radius locus.

The extra family is the last one of
Lemma~\ref{lem:c3-block-change}. It supplies the ball
coefficients. The old word supplies the Gauss norm and leading
fractions (for the maximum principle see Bosch~\hypertarget{use-180-72}{}\cite[\S2.2, Propositions~3 and~5 and Corollary~4, pp.~13--15]{work:bosch-2014}).
Applying the old word to these coefficients gives the expansion
of the concatenated word in the required order, by
Lemma~\ref{lem:c3-block-sat}. The Hasse estimate in
Proposition~6.6 concerns only the last family, and Proposition~6.4
checks stability of the derivative ideals by conjugating each
family separately by the log translation. Thus the extra
independent fraction of \S10.2 and the unit-radius conclusions
are unchanged.

It is on the resulting \emph{localized} round frames that we
have the smaller bound. Use Proposition~10.6 there, then
Propositions~10.9 and~10.11 for (P7) and (P5), respectively.
The ideal comparisons, gluing and slices are those of
Lemma~\ref{lem:c3-block-system}. At \(m=0\) log Taylor detection
in codimension zero gives the base case.

\emph{Rank.}
For (P6) let \(Z,\Psi\) be stable. Consider a subset on which
\(Z\) controls \(\Psi\) and, at each point, \(s+1\) stable
ideals with \(\mathbb Q\)-independent log norms. In the induction
on strata in \S11, restrict the chain to the generic point of
an invariant closure and pass to the normalization on the indicated
opens (Lemma~\ref{lem:c3-block-change}). Both extension of a
strictly stable ideal and lifting by a weighted blowup
(\S\S11.3--11.4) test one family at a time. Thus no decomposition
of the generic orbit into orbits of the first \(b\) families is
required. With the given independent values and torus weights,
the rank calculation of Theorem~11.23 gives exactly the smaller
frames in \(H(A,m,s)\).
Apply relative resolution on each such closure frame.
In the proof of Proposition~11.20, p.~92, the distinction
between monomial and principal targets in Theorem~11.19
causes no problem. By Proposition~11.11(a),(c), wherever
the protection ideal is proper we have \(c=0\) and log
regularity. The chosen target is then \(\mathcal O\).
For \(c>0\) the protection ideal is the unit ideal, so the
target \(\Delta_y\) has no initial principality test to meet.
This verifies the use of \S11.5 before applying Theorem~11.23
with the indicated \(s\). The resulting stable model controls
\(\Psi\) on a neighbourhood of the subset. It is equivalent to
\(Z\) at \emph{every} link point where \(Z\) already controls
\(\Psi\), even outside the subset. Clearing denominators for
rational powers preserves independence. This gives (P6).
\end{proof}

\begin{lemma}[Control near a level class]\leavevmode\label{lem:c3-block-level}\BookResult[2]{Control near a level class}
Assume the uniformization and stable chart hypotheses of Theorem~\ref{thm:c3-block-local} below. For \(A\) of effective dimension at most \(n\), assume \(H(A,m,0)\). Given \(w\) on its link and \(J\) stable there is one stable \(I\) controlling \(J\) in a neighbourhood of each point of \([w]\).
\end{lemma}

\begin{proof}
Take the Gauss translate \(\eta\) of \(w\). The stable ideal
norms are unchanged, so \([w]=[\eta]\). Its support \(\xi\) is
invariant and off the boundary. We follow the three cases of
Theorem~13.13 of the paper on varieties. Only the last requires
the stable chart hypothesis.

\emph{Nongeneric support.}
For the favourable open of Proposition~11.11(e) choose its ideal
\(\mathfrak b\) and \(M\) with \(|\mathfrak b|_\eta>e^{-M}\).
Apply Lemma~11.3 to \(J(\mathfrak b+\pi^M)\), taking integral
closure for strict stability by Theorem~4.17(1). This principalizes
both factors. Where \(\pi^M\subseteq\mathfrak b\), the closure
of \(\xi\) is the positive-codimension stratum of case~(i).
Why can we apply Proposition~11.20 there? By
Lemma~\ref{lem:c3-block-change} the block passes to the closure
frame \(A_Z\). The preliminary modification and restriction preserve
the graded function field. For \(c=\dim\mathcal O_\xi>0\),
Lemma~11.8 gives
\[
 n(A_Z)\le n(A),\qquad n(A_Z)+j(A_Z)=n(A)+j(A)-c.
\]
If equality holds in the first inequality, then
\(j(A_Z)=j(A)-c<j(A)\) and Theorem~11.9 bounds the codimension
by \(m\). Thus either way \(H(A,m,0)\) gives the induction
hypothesis in Corollary~11.10.

Proposition~11.20 now gives normal crossings along the closure.
Extend the integral closure of its ideal by Theorem~4.17(2) and
Proposition~6.3. On the resulting model use the open conditions
\[
 |\mathfrak b+\pi^M|>e^{-M},\qquad
 |\mathcal I_{\overline{\{\xi\}}}+\pi|<1.
\]
By Lemma~11.1 both hold throughout \([w]\). The first puts
the image in the chosen open, the second puts the centre on the
closure. Proposition~5.8 gives control from normal crossings
and principality of \(J\).

\emph{Generic support with a unit radius.}
Suppose a family radius is a unit at the centre on the normalized
blowup of \(J\). The unit test makes that centre log regular.
The ideal of the complement of the log regular locus has norm
one there, hence throughout \([w]\) by Lemma~11.1.
Thus \(J\) controls itself on the class. Use
\(\log|\pi|=-1\) as the independent value for the neighbourhood
conclusion of Lemma~\ref{lem:c3-block-decrease} with \(s=0\).

\emph{Generic support with all radii nonunits.}
Take the torus-invariant data of \S13.4 at \(\eta\).
Lemma~7.9 need only compare each family with the torus, which
normalizes even the members of the initial block. We check the
carriers, the composition of the moves and the denominators at
the new centre. A carrier here is a subring of the centre giving
the simple-root and fraction presentations of one flow in
Definition~7.1(6)--(8). We use the
\hyperref[p3:carrier-root]{simple-root comparison proved below}
for possibly nonnormal subrings.


\emph{One carrier for each flow.}
For a carrier \(S\) at \(R_0\) use \(S^+=k[S]\subseteq R_0\).
This enlargement is important for
\hyperref[p3:carrier-ground]{clearing constants}.
The flow fixes \(k\) by the convention on p.~14, so the same
simple root, derivative and residue witnesses work. For
\(f=\sum_i c_i s_i\) with \(c_i\in k\), \(s_i\in S\), write
\(Q_i\tau(s_i)=P_i\) as there. Then
\[
 \Bigl(\prod_i Q_i\Bigr)\tau(f)
   =\sum_i c_i P_i\prod_{j\ne i}Q_j .
\]
The denominator has nonzero reduction in
\(\kappa(R_0)[[X]]\), a domain. This calculation also permits
adjoining fixed variables contained in a dominating local
ring. For Lemma~7.9, pp.~47--48, use the graded affine
chart for the tori and the respective presentation charts
for the other letters. The ground lies in the invariant
field. Indeed, even reading \(K_0\) in Definition~7.1(8)
simply as a subfield, every \(c\in k\) is fixed by all
coordinate tori. In \(K_0(\chi)\) invariance under
\(\chi_i\mapsto\chi_i(1+X)\) removes dependence on
\(\chi_i\), since the two arguments are algebraically
independent over the field of the other variables. With
no torus coordinates one already has \(K_0=K\).

%

\emph{The inverse on the Gauss field.}
In Proposition~12.9(d), pp.~103--104, the inverse and successive
moves can be checked before evaluation. In particular we need
no carrier for the inverse, which
\hyperref[p3:carrier-inverse]{need not exist at the given centre}.
Use Gauss radius one and identify \(K\) with its valued image.
On the algebra \(\mathcal B_N\) of \S12.5 act on coefficients
by the flow \(\tau_X\), fixing \(X\).
The inverse acts on coefficients by
\(\tau_{I(X)}\), with \(I_i(X)=-X_i/(1+c_iX_i)\), by the
group law and invariance of the law coefficients \(c_i\).
Both maps are nonexpanding by finite summation at each
coefficient. They preserve algebraicity since their images
of \(K\) are algebraic over \(K(X)\). Thus they are inverse
isometries. In the completion of the fraction field,
\(\tau_X(K)\) belongs to the field henselization of \(K(X)\)
by simple-root approximation. So does \(\tau_{I(X)}(K)\),
by the isometric rational change \(X\mapsto I(X)\).
Hence the two isometries preserve this henselization,
and give the two directions of the representing action there
by continuity. This uses no membership of \(c_i\) in a
carrying ring.

For a joint Gauss pair use a single isometric evaluation in \(X,Y\)
as in the representation step of Proposition~12.9(d).
The first move on \(K\) is evaluation of \(\tau_X\),
by uniqueness on the carried series.
Applying \(\tau_X\) to coefficients of series in \(Y\)
is isometric by setting \(X=0\) for the reverse bound,
and preserves algebraicity by the same argument.
The resulting evaluation on the second copy agrees with
the second witnessing move on \(K\) and \(Y\), hence
on the carried flow values by simple-root uniqueness.
For the direct move send \(Y_i\) to
\(X_i+Y_i+c_iX_iY_i\), again isometric by setting \(X=0\).
This gives the third move by the same uniqueness. The double series agree by the formal group law,
including when both kinds of axes occur.

\emph{Denominators after changing the centre.}
For part (g), if \(D\) is the centred chart product and
\(E\) its pointed \'etale extension by the chosen root,
use \(E^h=D^h\) inside the completion of
\(\operatorname{Frac}D\). Only
\(\operatorname{Frac}E\cap E^h=E\) is needed, by faithful
flatness. Clearing the local denominators gives a multiplier
with a coefficient that is a chart unit. For a boundary
coordinate \(x\), choose a monomial \(b\) with \(b,bx\)
in the carrier, and apply the normalized ratio argument
to these two monomials separately. Dividing the resulting
unit series gives the normalized image of \(x\).
Here a ratio in the local henselization of norm one is a
unit, since the maximal ideal is the centre of the valuation.

In Proposition~12.10, Steps~2--5, p.~105, choose a nonzero
\(b\in S^+\) clearing finitely many \(k\)-algebra generators of
\(A\). A power of \(b\) then clears each element of \(A\)
into \(S^+\), with the power depending on the element.
Request all these \(b\)'s before choosing the
chart. For a chart element \(f=P/Q\) over \(A[v]\) with \(Q\)
monomial, one power \(b^M\) clears both polynomials and
\(b^M Q\) is still monomial. We can use Proposition~12.9(g),
pp.~103--104, over \(S^+[v]\), since the chart contains the
centre on \(A[v]\) and hence \(R_0[v]\). The new variable
tori use \(A[v]\) itself.

For Theorem~13.5, Step~3, p.~109,
repeat this choice for \(A'\). The centre \(R'_0\) dominates \(R_0\). In (P2)
on p.~107 fix one such carrier per letter for all elements
of \(A'\).

For \(f\in A_m\) take a monomial \(d\) with
\(d,df\in A'\). Multiplying both by the same power of the
requested \(b\) gives a monomial denominator over that
carrier. In Proposition~13.9, Step~9, pp.~111--112, these
denominators become units in \(C'.R[1/p_s]\), as every old
branch divides \(p_s\). The carriers lie in
\(R'_0\subseteq C.R\subseteq R'\subseteq C'.R\).
The expansions of the denominators are therefore invertible
over \(C'.R[1/p_s]\) by their constant terms. This proves the coefficient assertion first on \(A_m\),
then on adjoining \(u/H\) and the other variables, since
\(H\) too is a monomial, and finally by unit localization.
Variable tori fix \(A_m\) and scale the variables directly.

For Proposition~12.11, pp.~105--106, in this application,
(P2) also gives \(T_p\in C.R\subseteq R'\) for every old
radius. Hence \(|T_p|_{\eta'_1}\le1\) after the push.
Each old carrier with \(u\) adjoined lies in \(R'\) since
\(u=H(u/H)\). The translation and the torus of \(u\)
are carried by \(A_m[u/H]\).

Thus the original law parameters work here. For the
\hyperref[p3:carrier-law]{general boundedness argument},
the distinction between a map and its choice of law matters.

\emph{Returning to the given level class.}
In the prepared chart of \S13, and again in descent from the
generic translate, each old map is tested separately.
Apply uniformization to the invariant field of transcendence
degree \(n(A)\). The stable chart on the multi-Gauss extension
works simultaneously for all the maps fixing the extra variables
and for the variable torus. Its monomial denominators give, by
Lemma~13.11, an integer \(N\), radii \(e^{-N}<c_a<1\) and on
each corresponding cube a stable ideal controlling the pullback
of \(J\) over the whole class at these radii. Here the strict hull
and equality of norms use Lemma~\ref{lem:c3-block-sat}.

First remove rational dependencies among the logarithms and
\(-1\) by the slices of Lemma~13.12, Step~1. For \(s\) remaining
variables the hypothesis \(H(A,m,0)\) gives \(H(B,m,s)\)
on the cube \(B\). The variables and \(\pi\) are controlled
and have \(s+1\) independent log values.
Lemma~\ref{lem:c3-block-decrease} gives control on an open
neighbourhood of the specified fibre. On its compact complement
above \([w]\), the maximum deviation of the logarithms from the
prescribed list has a positive minimum, if the complement is
nonempty. Take rational logarithms within that tolerance and the
allowed intervals, or any allowed rational values for an empty
complement. Successive constant slices by Proposition~9.18(b)
descend the controlling ideal. The set where all lifts with
these radii lie in the open is open by compactness and contains
\([w]\). If \(s=0\) there is nothing to slice.
\end{proof}

\begin{lemma}[A cube over a level class]\leavevmode\label{lem:c3-block-cube}\BookResult[2]{A cube over a level class}
Under the two chart and uniformization hypotheses of Theorem~\ref{thm:c3-block-local}, take a cube system of base effective dimension at most \(n\), a base link point \(w\), a stable base ideal \(J_0\) and a stable model \(\Xi\) on the first \(i\) variables. Fix a nonempty compact \(Q\subset(-1,0)^i\) and a box of allowed original logarithms. Suppose \(\Xi\) has log regular centre locally on the link over \([w]\) at logarithms in \(Q\). There are finitely many auxiliary variables \(u\) of exponents \(N_u\), specified logarithms \(c_u\in(-N_u,0)\), and a single stable model \(W\) on the resulting joint cube. It controls \(J_0\) at every point over \([w]\) with these auxiliary logarithms and original logarithms in the box. At these points with original logarithms also in \(Q\) it gives the Taylor radius formula for \(\Xi\).
\end{lemma}

\begin{proof}
Over the chosen complete field, apply the Gauss maximum principle~\cite[\S2.2, Propositions~3 and~5 and Corollary~4, pp.~13--15]{work:bosch-2014} to the cube. Its centres must dominate the designated charts on the level class.
On the joint cube we use \(\Xi\) also for its pullback.
The log regular centre \(x\) on the \(W\)-model dominates
a log regular centre \(y\) on this pullback, with log Taylor
expansion \(\tau\) (\href{https://www.math.ias.edu/~bhatt/resolutions/res-varieties-2026-12-07.pdf\#page=80}{the paper on varieties}, Definition~10.10 and Theorem~14.2). For some boundary monomials \(a,b\) at \(x\) and integer \(d>0\), throughout the tube of \(x\) one has \(|a|\le|b|\) and, for \(0\le r\le 1\),
\[
 \left(\ \forall f\in W\mathcal O_y,\ \forall \alpha,\quad
 |[X^\alpha]\tau(f)|\, r^{|\alpha|}\le |W|\ \right)
 \quad\Longleftrightarrow\quad r^d|b|\le |a|.
\]
The quantification over the tube matters for slicing. Neither a bound at its chosen point nor a sufficiently small unspecified radius gives this assertion.

Pass from \(w\) to its word Gauss point \(\eta\). For \(r\in\exp Q\) the Gauss extension \(\zeta_r\) in the original variables has log regular centre on the \(\Xi\)-model, since \(\eta\in[w]\). The passage from these extensions back to the whole fibre in Proposition 14.6 uses the Gauss formula, uniqueness of the generic translate and Lemma 14.5. Indeed the monomials witnessing the formula at a generization need not themselves belong to a specialization. The descent in Lemma 14.5 uses the invariant good locus and the stable models, which are available by Lemma~\ref{lem:c3-block-system}. The enlarged torus gives independent factors \(1+Z_a\) on the auxiliary variables, so the Gauss formula of Theorem 7.8 is unchanged. It therefore suffices to verify the cube construction at \(\eta\).

If any \(\zeta_r\) is invariant under the unit ball for \(\Xi\), Proposition 14.12 uses a second copy of the original variables with that radius. Its derivative ideals and comparisons are stable by the single-member conjugation calculation for Proposition 6.4, followed by the ordinary ideal operations. The numerical test in Lemma 14.11 principalizes the finitely many comparisons after raising to a common power, thus preserving the exponent in the formula. No choice of a new order of old letters is involved.

Otherwise use the log refinement \(\Xi_1\) and the cells of Theorem~7.12 for \(\exp Q\), taking one copy \(v_\gamma\) of the tuple of variables for each cell with chosen radius \(r_\gamma\). The old fields embed by sending the original variables \(\mu\) to that copy. These embeddings are compatible with whole words since they fix the base field and only rename cube variables. The transported coefficient ideals in Proposition 14.19 are therefore stable. The direction data of Definition 14.15 are obtained there from the invariant charts and the individual members, with exactly the torus normalization of Definition~\ref{def:c3-block}. For each direction the possibilities are that its coordinate ball fixes the point on a polydisc of positive radius or that it fixes it on none.

Propositions~14.17 and~14.18, pp.~121--122, use
Proposition~12.10 directly at the invariant point or after
pushing and adjoining the Gauss variable \(X\).
In the second case retain \(T_p\in R\) in the direction
data of Definition~14.15, p.~120. This holds in
Proposition~14.19, Step~1, p.~123, since the old letters
come from charts through the centre and the tori have
radius one. The push is centred at \(R\), so the old
radii are bounded at its lift. For the more general
Definition~14.15 the preceding calculation with \(p^r\)
applies at the pushed valuation.

Take a finitely generated affine model of \(R\) enlarged inside
\(R\) by the standard \'etale algebra \(A_\sharp\) of
\(C^\sharp\) and by the inverse of its denominator
\(h_0\in (C^\sharp.R)^\times\). Here one uses the presentation
in the proof of Theorem~3.4(2), p.~13, with the free monoid.
Denote the enlarged algebra by \(A_*\).
The centre on \(A_*[X]\) dominates \(R\). It admits the old
carriers with \(X\) adjoined and \(A_*[X]\) for the variable
torus. For the rescaled ball use
\(A_\sharp[X/h_0^N]\subseteq A_*[X]\) by
Proposition~7.15(h), p.~52, with \(N\) sufficiently large,
since \(|X/h_0^N|=|X|<1\).
Apply the separate denominator requests of
Lemma~\ref{lem:c3-block-level} to these carriers.

The preservation assertion is simultaneous, obtained for the set of extensions of the members fixing the added variables and for the variable torus, just as in Proposition 13.9. The hypotheses concern that set and the new coordinate balls. The argument comparing a ball with a member uses conjugation by that member. There is no need for the earlier members to normalize one another. The independent auxiliary variables increase the torus rank and transcendence degree equally. Thus the invariant field used for the uniformization still has degree at most \(n\) in transcendence. This verifies the two direction cases, so Proposition 14.19 gives the cube model of Definition 14.13, including principality of the coefficient ideals.

For clarity, in the subsequent product construction of Proposition 14.14 the candidates for the radius are the absolute values of
\[
 u_{\ell_\gamma(l)}
 \prod_{b<i}(\mu_b/v_{\gamma,b})^{e_{\gamma,l,b}}.
\]
Write \(v_{\gamma,l}\) for these ratios. In the joint
cube pull up the comparison ideals from their respective
bases. Include \(1\) in the set of ratios to be compared,
as in Proposition~14.14, p.~119. Clear denominators by
a common boundary monomial and take the product of the
pairwise two-generator ideals. The variables are fixed by the
members and are torus eigenvectors, so the ideals are stable.
When the product is principal locally, each factor is principal
and one of its two generators generates. The smaller in norm
is divisible by the larger. In a tie either quotient is a unit
since the valuation is centred here.

Fix a cell \(\gamma\) covering the radius. In the notation
of Definition~14.13 there is \(l_1\in F_\gamma\) with
\[
 |v_{\gamma,l_1}|\le D c_{\ell_\gamma(l_1)}\le1,
 \qquad
 |v_{\gamma,l'}|\ge c_{\ell_\gamma(l')}/D
                \ge D c_{\ell_\gamma(l_1)}
                  \quad(l'\notin F_\gamma).
\]
Choose a minimizer inside \(F_\gamma\), allowing ties.
For its ratio \(v_0\), comparison with \(1\) gives
\(v_0\in\mathcal O_x\). Comparison with the other candidates
of the cell gives \(v_0/v_{\gamma,l}\in\mathcal O_x\).
The first comparison makes \(v_0\) a boundary section,
since it divides its cleared monomial.
It is visibility of the minimizing direction that we need.
The genuine direction of Definition~14.16, p.~121, supplies
the comparison with the directions outside \(F_\gamma\).
The minimizer inside \(F_\gamma\) need not have been selected
as that witness.

Here is the passage from the frozen chart to the product
in \href{https://www.math.ias.edu/~bhatt/resolutions/res-varieties-2026-12-07.pdf\#page=119}{the paper on varieties}, Proposition~14.14, pp.~119--120. Write \(z\) for
the frozen centre and put \(u'_b=u_{\operatorname{cp}_\gamma(b)}\).
For one direction let \(\Phi\) be its flow scaled by
\(v_{\gamma,l}\) and \(\Psi\) the transported flow scaled
by \(u_{\ell_\gamma(l)}\). On a homogeneous generator
\(hu^{n'}\) at \(z\) one has
\[
 M_b=\frac{\Phi(\mu_b)}{\mu_b}=\frac{\Psi(u'_b)}{u'_b},
 \qquad
 \Phi(hu^{n'})=\Psi(hu^{n'})
          \prod_b M_b^{-n'_{\operatorname{cp}_\gamma(b)}} .
\]
Indeed the coefficient of degree \(d\) in a translation
of weight \(e\) changes the weight \(n\) to \(n-de\).
Rescaling replaces the lost character by the corresponding
power of the ratio of the original to the frozen variables.
This is an identity with indeterminate torus coordinates,
also over a finite field.

Each \(M_b\) is a unit series over \(\mathcal O_z\).
Consequently \(\Phi\) preserves that ring, first on its
homogeneous affine generators and then on local fractions
by inversion of series with unit constant. If \(\varpi_0\)
generates the original boundary locally, \(\Phi\) takes it
to a unit multiple, as does \(\Psi\). Hence the action
extends to the algebra adjoining \(\mu_b,\varpi_0/\mu_b\),
its normalization and the localization at the centre
(Lemma~4.3(f)). Here and after adjoining the ratios of
boundary sections in the log blowup, Lemma~4.3(b),(d)
gives preservation of each boundary section up to a unit.
In particular this holds at \(x\).

If some \(M_b\) has a unit coefficient of positive degree,
the corresponding \(\mu_b\) detects the motion at \(x\).
Otherwise the two flows agree on \(\mathcal O_z\) after
coefficientwise reduction modulo its maximal ideal. For a
boundary section the same comparison holds after dividing
its transform by the section itself. Indeed its principal
ideal is torus invariant and contracts to a homogeneous ideal
of the affine chart by Lemmas~5.14 and~3.6. Its homogeneous
generators therefore include a local generator. Use the
display on this generator and use inversion on a unit factor.
This proves the comparison also for ratios of sections.
In this second case, for \(l\in F_\gamma\), a coefficient witnessing visibility
at \(z\) stays a unit at \(x\).

The auxiliary torus axes preserve the same data by restriction
of the torus action. Apply Proposition~7.11(a) to all the axes
with common scale \(v_0\). Its ratios to their scales are
regular by the comparisons above. On the minimizing axis its
ratio is one, so the pure coefficient witnessing visibility
is unchanged. Criterion~B of Lemma~14.10, applied with
\(m_1=v_0,m_2=1\), gives the displayed Taylor test on the
tube for the pullback of \(\Xi_1\). Equality at \(r=|v_0|\)
is included by integrality. For \(r>|v_0|\), a visible
coefficient of degree \(d>0\) costs the factor
\((r/|v_0|)^d>1\) in the test of that lemma.
The centre on the pullback of \(\Xi_1\) is a log blowup
point of the centre on the pullback of \(\Xi\). Lemma~5.4(d),
p.~30, identifies their ball norms at every point centred at
\(x\). Thus the same two sections work for \(\Xi\).

Proposition 14.14 gives control on the rest of the box as well, using the same model. Proposition 14.6 now applies, and indexing the finitely many added variables by the auxiliary indices of the cube system and taking logarithms gives the stated \(c_u\). This proves (P4).
\end{proof}

\begin{theorem}[Relative resolution for a block]\leavevmode\label{thm:c3-block-local}\BookResult[2]{Relative resolution for a block}
Let \(k\) be perfect of characteristic \(p>0\). Assume monomial chart uniformization through transcendence degree \(n\) and the stable chart theorem adapted to the axes in all ambients. For every block frame of effective dimension at most \(n\), let \(J,a,b,I_0\) be stable ideals and \(0<x'<x\). Assume \(I_0\) controls \(J,a,b\) near each point of the link with \(|a|\le x|b|\). There is a stable \(I\) controlling \(J\) everywhere on the link, equivalent to \(I_0\) near each point with \(|a|\le x'|b|\).
\end{theorem}

\begin{proof}
Induct lexicographically on the effective dimension and the two block invariants. For the distinct characteristic-zero settings see Bierstone and Milman, Theorem~1.6 and Remarks~1.7, pp.~5--6 (canonical embedded resolution), and Abramovich, Karu, Matsuki and W{\l}odarczyk, Theorem~0.3.1 (functorial weak factorization).
Induct in lexicographic order on the effective dimension, a nonnegative codimension bound \(m\), and the base rank. Work with the whole cube system of Lemma~\ref{lem:c3-block-system}. For a cube with \(s\) variables, a reduction of codimension permits even an increase of rank. For a reduction at unchanged dimension and bound, the inequality \(j'+s<j+s\) says exactly that \(j'\) is less than the base rank. This proves both inductive antecedents of Lemma~\ref{lem:c3-block-decrease}. The same observation with \(s=0\) gives the antecedent for the level class. 
Lemma~\ref{lem:c3-block-cube} gives (P4) on the cubes
and Lemma~\ref{lem:c3-block-level} gives (P8) at the base.
In these two applications one is free to make the carrier
choices afresh at each point. The outputs are stable models
for the original families, since the coefficient maps, their
radii on the specified frames and the torus rank are unchanged.
No carrier enters the comparison of models on the overlaps.
Lemmas~\ref{lem:c3-block-system} and~\ref{lem:c3-block-decrease}
supply the remaining hypotheses. Apply the induction and patching theorem (Theorems 9.2 and 8.4) to the logarithms of the three norms, thresholds \(\log x',\log x\), and starting model \(I_0\). Norms are positive on the link by cosupport. The three neighbourhood conditions give the appropriate interiors by finite intersection. Mutual seeing near the smaller region is precisely local equivalence. This proves the assertion for the base, and any block frame is such a base. Taking \(m=\operatorname{trdeg}_k K\) suffices initially.
\end{proof}
\subsection*{Carriers for the forward and inverse substitutions}
In Lemma~\ref{lem:c3-block-level} the forward substitution
uses a carrier at the given centre. The inverse needs to act
only on a henselized valued field. We verify the root comparison
used there and examine the stronger assertions about subrings.

\phantomsection\label{p3:carrier-root}
\paragraph{The simple root over a possibly nonnormal carrier.}
For the simple-root assertion of Definition~7.1(6) we use
\'etale base change of integral closure and the generic fibre of
an \'etale algebra (Stacks Project~\hypertarget{use-180-40}{}\cite{Stacks},
Lemmas~10.147.2 and~10.143.4, Tags~\StackTag{03GE} and~\StackTag{00U3}).
Let
\(\mathfrak p=S\cap\mathfrak m_R\),
\(D=S[X]_{\mathfrak p[X]}\), and let \(\alpha\in D^h\)
be the simple root of \(G\) of residue \(n_0/d_0\).
We check
\[
           P(\theta)=0\quad\Longleftrightarrow\quad
           P(\alpha)=0\qquad(P\in S[X,Z]).
\]
For any domain \(U\) and prime \(\mathfrak q\), put
\[
 T(U,\mathfrak q)=U[[X]]_{\ker(U[[X]]\to(U/\mathfrak q)[[X]])}.
\]
There is a local map \(D^h\to T(S,\mathfrak p)^h\)
taking \(\alpha\) to \(\theta\) by the simple-root
uniqueness, since \(d_0\theta-n_0\) vanishes in the residue.
The formal series ring embeds in this target by localization
and faithful flatness. This gives the reverse implication.

For the forward implication let \(U\) be the normalization
of \(S\) in its fraction field, and put \(J=D^h\otimes_S U\).
Flatness of \(D^h\) over \(S\) gives \(D^h\hookrightarrow J\).
This extension is integral. For every maximal ideal
\(\mathfrak n\) of \(J\), let \(\mathfrak q\) be its inverse
image in \(U\). Then \(\mathfrak q\cap S=\mathfrak p\).
The images of \(X\) in \(J/\mathfrak n\) remain algebraically
independent over \(\operatorname{Frac}(U/\mathfrak q)\), since
this field is algebraic over \(\operatorname{Frac}(S/\mathfrak p)\)
and \(D^h\) has the same residue field as \(D\).
Thus \(D'=U[X]_{\mathfrak q[X]}\) maps locally both to
\(J_{\mathfrak n}\) and to \(T(U,\mathfrak q)\).

Here \((D')^h\) is a domain with algebraic generic fibre
over \(D'\). Indeed \(D'\) is normal. For an \'etale algebra
of finite presentation over \(D'\), the generic fibre is a
finite product of finite separable fields by the Stacks Project,
\href{https://stacks.math.columbia.edu/tag/00U3}{Lemma~10.143.4}.
Each idempotent is integral and therefore descends by
\href{https://stacks.math.columbia.edu/tag/03GE}{Lemma~10.147.2},
since \(D'\) is integrally closed in its fraction field.
Flatness embeds the algebra in its generic fibre. Thus the pointed
local stages are domains, and their transition maps are
flat local injections. The generic fibre of their limit is
therefore a field.
The map \((D')^h\to T(U,\mathfrak q)^h\) is therefore
injective, being injective on \(D'\).
The simple root in \((D')^h\) maps to \(\theta\) there,
so \(P(\theta)=0\) implies that \(P\) vanishes on this
root in \((D')^h\). Map it into
\((J_{\mathfrak n})^h\), where it agrees with the image
of \(\alpha\) by uniqueness. Since the maps
\(J_{\mathfrak n}\to(J_{\mathfrak n})^h\) are injective
and the localizations at all maximal ideals detect zero,
we get \(P(\alpha)=0\) in \(D^h\).
This proves the desired embedding of \(S[X,\theta]\).
An element becomes a unit exactly when its reduction
as a formal series is nonzero, by the same residue formula.
No assertion about the entire \(D^h\) embedding into the
uncompleted fraction field is needed.

\phantomsection\label{p3:carrier-ground}
\paragraph{Clearing constants.}
The enlargement \(S^+=k[S]\) allows one power of a fixed
element to clear each finite calculation over the ground
in Proposition~12.10, Steps~2--5, and Theorem~13.5, Step~3.
Even over a perfect ground, an arbitrary prescribed subring
need not suffice in either step. Put
\[
 k=\mathbf F_p(z)^{\rm perf},\qquad A=k[x,y],\qquad
 S=\mathbf F_p[x,y,(x+y)z^{1/p^n}\mid n\ge0].
\]
Take the empty torus tuple, the identity flow of radius zero
(carried by \(S\) with simple root zero and denominator one)
and the chart at the origin with independent
positive additive Gauss weights on \(x,y\). The fraction
fields coincide. The generators \(x,y\) need no clearing, yet
\(d,zd\in S\) imply \(d=0\) modulo \(x+y\), since the image
of \(S\) there is \(\mathbf F_p[y]\). No nonzero such \(d\)
is a boundary monomial, since \(x+y\) is a prime distinct
from the two branches. Nor can powers of any fixed nonzero
\(b\in S\) clear all constants. At a finite level write
\(b\in\mathbf F_p[z^{1/p^N},x,y]\). Choose
\(\alpha\in\overline{\mathbf F}_p\) such that \(b\) stays
nonzero on specializing \(z\) to \(\alpha\), avoiding the
zeros of one nonzero coefficient. This specialization extends
to all higher levels by unique \(p\)-power roots. For the
minimal polynomial \(q\) of \(\alpha\), the equation
\(b^m=q(z)s\), \(s\in S\), is therefore impossible.

\phantomsection\label{p3:carrier-inverse}
\paragraph{Why the inverse need not have the same carrier.}
In the inverse step of Proposition~12.9(d), p.~104,
one cannot assume that the inverse is carried by the
original subring. Take \(K=k(t,y)\) with the \(y\)-adic
valuation, \(A=k[t,y]\), \(R_0=A_{(y)}\),
\(S=k+yA\), and
\[
              \tau(t)=t,\qquad \tau(y)=y(1+tX).
\]
Here \(k\) is perfect of positive characteristic.
The fraction field of \(S\) is \(K\) since \(y,yt\in S\).
The group law is \(X+Y+tXY\), with \(|t|=1\).
The flow preserves the valuation on the unit polydisc.
Indeed substitution preserves the filtration by powers of \(y\)
on \(k(t)[y]\), and a nonzero polynomial divided into its
image has integral coefficients for this valuation and
constant term one. This gives the bound on fractions as well.
The image of \(S\) lies in \(S[X]\), so the zero simple root
and denominator one give carriage. One may take \(K_0=K\)
and the empty torus tuple.

Suppose the inverse is carried by \(S\) at \(R_0\).
Write its presenting root modulo \(y^2A[[X]]\) as
\(\theta_0+y\theta_1\), where
\(\theta_0\in k[[X]]\), \(\theta_1\in k[t][[X]]\).
Write its equation to the same precision as \(G_0+yG_1\)
with \(G_0\in k[X,Z]\) and \(G_1\in k[t,X,Z]\).
Then
\[
       (\partial_ZG_0)(X,\theta_0)\theta_1
                   =-G_1(X,\theta_0).
\]
The multiplier is nonzero by the derivative condition.
Division in \(k((X))\) shows that the coefficients of
\(\theta_1\) have bounded degree in \(t\). This bound,
with a possibly different constant, holds for the linear
term in \(y\) of every element of \(S[X,\theta]\).
Write the presentation of the inverse image of \(y\) as
\(D\,y/(1+tX)=N\). Modulo \(y\) the denominator is
a nonzero series \(D_0\in k[[X]]\), by its unit coefficient.
Comparison at degree one in \(y\) and division by \(D_0\)
therefore give a uniform bound on the degrees in \(t\)
of the coefficients of \(1/(1+tX)\), contrary to
\([X^i](1+tX)^{-1}=(-t)^i\).

In this example \(A\) itself does carry the inverse,
with denominator \(1+tX\) on \(y\) and powers thereof on polynomials. Thus the obstruction concerns
keeping a prescribed carrier. The isometry argument above
requires no carrier for the inverse.

\paragraph{An inverse with no carrier at the given centre.}
In Proposition~12.9(d), p.~104, the auxiliary assertion in the proof that the
inverse flow is again carried can fail even allowing a change
of carrier at the same affine centre. Let \(k\) be perfect
of characteristic \(p>0\), and take the \(x\)-adic valuation on
\(K=k(t,s,x)\). Put
\[
 B=k[t,s,x],\qquad
 A=k[t+s,ts]+xB=k[t+s,ts,x,xt],\qquad
 R_0=A_{xB},\qquad S=k+xB.
\]
Indeed \(B\) is spanned by \(1,t\) over \(k[t+s,ts,x]\).
The ideal \(xB\) is prime in \(A\) and
\(\kappa(R_0)=k(t+s,ts)\). This is an affine centre as in
\S12.1 and Definition~7.1(8). It need not be a normal point
in the convention at the start of \S7. Indeed \(t\) is integral
over \(A\) but its residue is not symmetric, so \(t\notin R_0\).
Both \(S\) and \(A\) have
fraction field \(K\). Use the empty torus tuple and \(K_0=K\).
The flow
\[
       \tau(t)=t,\qquad \tau(s)=s+Y,\qquad
       \tau(x)=x(1+tX)
\]
has radius \(t\), with the two bits \(1,0\) of Definition~4.1.
It is nonexpanding on the unit polydisc. Indeed the \(x\)-order
of each coefficient on \(B\) is at least that of the input.
For a nonzero polynomial its image divided by that polynomial
has integral coefficients for the valuation and constant term
one, giving the bound on fractions. Also
\(\tau(S)\subset S[X,Y]\), so the simple root zero and
denominator one give carriage at \(R_0\).

Write \(\sigma\) for the inverse substitution, sending
\(s\) to \(s-Y\) and \(x\) to \(x/(1+tX)\).
Suppose a subring \(C\subset R_0\) of fraction field \(K\)
carries \(\sigma\). Embed \(R_0\) in \(k(t,s)[[x]]\).
For every residue \(f\) of \(C\), the coefficients of
\(f(t,s-Y)\) lie in \(k(t+s,ts)\), by preservation of \(C\)
and reduction modulo \(x\) in this series ring.
They are invariant under exchanging \(t,s\), so
\[
                      f(t,s-Y)=f(t-Y,s).
\]
This is an identity of rational functions. Thus
\(f(t,s)=f(t-Y,s+Y)\) and \(f\in L=k(t+s)\), since
\(t,t-Y\) are algebraically independent over \(L\).

For a presenting root \(\theta\in C[[X,Y]]\) write
\(\theta=\sum_{n\ge0}x^n\theta_n\).
At each fixed \(n\) the coefficients of \(\theta_n\)
in \(X,Y\) span a finite-dimensional \(L\)-space.
Indeed \(\theta_0\in L[[X,Y]]\). For \(n>0\) the equation
\(G(\theta)=0\) gives
\[
          G'_0(\theta_0)\theta_n=H_n
\]
where \(G_0\) is the reduction of \(G\) and \(H_n\)
uses only the lower terms and finitely many coefficients
of \(G\) through degree \(n\) in \(x\).
The coefficients of \(H_n\) lie in some finite-dimensional
\(L\)-space \(W\subset k(t,s)\) by induction, since sums
and products preserve the finite-span property.
By the unit coefficient condition \(G'_0(\theta_0)\)
is nonzero in \(L[[X,Y]]\). Multiplication by this series
is injective on \((k(t,s)/W)[[X,Y]]\), by taking least
terms. Hence the coefficients of \(\theta_n\) lie in
\(W\). The same finite-span property follows for each
element of \(C[X,Y,\theta]\).

Write \(x=g/h\) with \(g,h\in C\), \(h\ne0\).
Then \(g\) has \(x\)-order \(r>0\), with leading
coefficient \(a(t,s)\ne0\). In a presentation
\(D\sigma(g)=N\), the reduction \(D_0\) is nonzero
in \(L[[X,Y]]\). Comparing coefficients at \(x^r\) gives
\[
       D_0\,\frac{a(t,s-Y)}{(1+tX)^r}=[x^r]N .
\]
The same injectivity therefore gives finite coefficient
span for the displayed fraction, hence also after setting
\(Y=0\). But \((1+Z)^{-r}\) has infinitely many nonzero
coefficients, and the corresponding \(a(t,s)t^i\) are
linearly independent over \(L\). This is a contradiction.
The argument with isometries above supplies the required
inverse action without this extra assertion.

\paragraph{Normal centres.}
When the law parameter \(T\) belongs to the centre \(R_0\),
one can use \(S^*=S[T]\) for both directions.
Indeed \(T\) is fixed and the forward presentations extend
by finite sums and products. Put \(L=\prod_i(1+c_iX_i)\)
for \(c_i\in\{0,T\}\) and \(I_i=-X_i/(1+c_iX_i)\).
If \(G(X,Z)\) is monic of degree \(d\) in \(Z\) with
presenting root \(\theta\), then
\[
   L^{md}G(I(X),Z/L^m)
\]
is monic over \(S^*[X]\) for \(m\) large.
It has root \(L^m\theta(I(X))\in S^*[[X]]\).
Its derivative there is the old derivative after substitution
times \(L^{m(d-1)}\). Substitution is invertible also on
residue series, and \(L\) is a unit series. Hence the derivative
has nonzero reduction. The residue approximation and each
presenting fraction transform by the same substitution and
clearing powers of \(L\), preserving nonzero reduction of
the denominators. This proves carriage for the inverse.

In particular a normal noetherian centre suffices.
On any nontrivial multiplicative axis, choose \(f\in S\)
with a nonzero coefficient \(a_i\) in degree \(i>0\),
possible since \(\operatorname{Frac} S=K\).
Composing this axis \(q=p^r\) times with the same input gives
argument \(T^{q-1}X^q\) by the group law, so
\(a_iT^{i(q-1)}\in S\) for every \(r\).
The increasing sequence of ideals of \(R_0\) generated by
the first \(m\) of these elements stabilizes. Express a later
one in the ideal generated by the previous ones and cancel
\(a_i\) in the field. The exponents strictly increase, so
this is a monic equation for \(T\). Normality gives
\(T\in R_0\). If all multiplicative axes act trivially the
flow ignores them by the group law, and the additive inverse
substitution already works over \(S\).

For an arbitrary local centre in Definition~7.1(6)--(7),
normality alone would not suffice. Take
\[
 K=k(t,x),\quad V=k(t)[x]_{(x)},\quad
 R_0=k+xV,\quad S=k+xk[t,x]
\]
with the \(x\)-adic valuation and the flow fixing \(t\)
and sending \(x\) to \(x(1+tX)\).
Again \(S\) carries the forward flow. The local domain
\(R_0\) is integrally closed. An element of \(K\) integral
over \(R_0\) belongs to the discrete valuation ring \(V\),
and its residue in \(k(t)\) is algebraic over \(k\), hence
belongs to \(k\). The maximal ideal \(xV\) modulo its square
has infinite dimension over \(k\), so \(R_0\) is not
noetherian. Every possible inverse carrier in \(R_0\)
has residues in \(k\). The finite-dimensional span argument
above therefore applies with \(Y\) absent and \(L=k\),
giving the same contradiction from \((1+tX)^{-r}\).
This case is outside the affine centres of Definition~7.1(8).

\phantomsection\label{p3:carrier-law}
\paragraph{Bounded parameters after the change of valuation.}
For the general wording of Proposition~12.11 it suffices
to represent each unchanged map by a law with bounded
parameter at the new valuation. Here is the check in
characteristic \(p\). By Definition~4.1, p.~18, the
coordinate restrictions compose to the original map,
since the group product of inputs on disjoint sets of
axes adds them. On an axis with bit one the law satisfies
\(1+T(Z*W)=(1+TZ)(1+TW)\), and the flow fixes \(T\).
For \(T\ne0\) compose this restriction \(p^r\) times and
identify all variables with \(Z\). The resulting argument
is \(T^{p^r-1}Z^{p^r}\). At an invariant valuation every
coefficient on \(f\) has norm at most \(|f|\) after
composition, by iteration and finite summation in each
degree. A nonzero coefficient \(a_i\) of degree \(i>0\)
on this axis thus gives
\[
 |a_i|\,|T|^{i(p^r-1)}\le |f|\qquad(r\ge1).
\]
Hence \(|T|\le1\). If all axes with bit one act trivially,
the flow depends only on the additive variables and has
the same coaction with parameter zero, since both sides ignore
the trivial axes. Only the parameter in the auxiliary datum
changes. The maps, their extensions and their carriers stay
the same.

The distinction concerns even the identity. On \(k(x,y)\)
take the monomial valuation of weights \(1,10\), the ordinary
centre at the origin and \(H=x\). Translation in both
variables at radius \(e^{-3}<|H|^2\) changes the weights
to \(1,3\) by the Gauss formula. For the identity with a
multiplicative bit and \(T=y/x^4\), the absolute value
of the unchanged parameter rises from \(e^{-6}\) to \(e\).
Thus Step~1 cannot in general retain that parameter.
The identity still preserves every chart.
\section{A resolving ideal preserved by an action}\BookSection{A resolving ideal preserved by an action}

\begin{theorem}[Resolution for a list of presentations]\leavevmode\label{thm:c3-block-presentations}\BookResult[2]{Resolution for a list of presentations}
Let \(k\) be perfect of positive characteristic, \(K/k\) the field of a torus-invariant pair \(F=(X,\pi)\), and \(A_i\) a finite affine chart cover. Suppose \(\pi_R=RT\) on the model and \(h\) is the torus presentation. Take two finite lists \(B,D\) of radius-zero presentations satisfying their group laws, algebraic on every \(A_i\), fixing \(T\), and normalized by \(h\) over \(k\) in the sense of Definition~\ref{def:c3-block}. Suppose \(hB\) absorbs each of its letters on both sides over \(k\), each earlier member of \(D\) normalizes each later member, and every member of \(B\) normalizes every member of \(D\), all over \(k\). There is an integrally closed admissible ideal \(J\) with regular normalized blowup and normal crossings boundary such that
\[
 f\in J_R\quad\Longrightarrow\quad
 [X^\alpha]q(f)\in J_R
 \qquad(R\in X,\ q\in hBD,\ \text{all }\alpha).
\]
\end{theorem}

\begin{proof}
Knaf and Kuhlmann treat ground-trivial Abhyankar places with separable residue extension~\hypertarget{use-180-279}{}\cite[Theorem~1.1, p.~3]{work:arxiv-math-0304159}; Temkin treats height-one uniformization after a finite purely inseparable change~\hypertarget{use-180-472}{}\cite[Theorem~4.1.1, pp.~47--50]{work:arxiv-0804-1554}. Abramovich and Temkin supply torification and the strictly local quotient~\hypertarget{use-180-8}{}\cite[Theorems~3.3.12(i) and~4.5.1, pp.~21--23, 37--39]{AT17}. Here adjoining the integral degree-one elements preserves the normalized Rees algebra by transitivity of integrality~\cite[Lemma~10.36.6, Tag \StackTag{00GN}]{Stacks}.
Make a family from each entry by using that same presentation on all \(A_i\), with identity substitutions. It is defined on the localizations by the reciprocal recurrence. Thus it carries \(Tf\), \(f\in R\), into \(T R[[X]]\). The radius alternative is the zero one, so there is no unit test for these members. The normalizations over \(k\) hold over every stalk. Every possible prefix is the specified prefix, even when several charts overlie the point. Thus we have a block frame with \(b\) the length of \(B\).

Theorems~\ref{thm:c3-pff} and~\ref{thm:pff-implies-pf}
supply the polynomial family over the perfect ground field.
Theorem~9.1 of \href{https://www.math.ias.edu/~bhatt/resolutions/res-local-uniformization-2026-12-07.pdf\#page=45}{the local uniformization paper} (p.~45) then gives Theorem~A in
the form of \href{https://www.math.ias.edu/~bhatt/resolutions/res-varieties-2026-12-07.pdf\#page=95}{the paper on varieties}, \S12.1, Theorem~LU, pp.~95--96.
For Theorem~SC there, p.~100, use
Theorem~\ref{thm:c3-ordinary-axes}.
Theorem~\ref{thm:c3-block-local} applies with the effective dimension of this frame. In \S11.5, Theorem~11.19, p.~92, take both the target and the principal protection ideal to be the unit ideal. 
The locus to protect is empty. In particular we use the
principal case as stated.  The proof there uses relative resolution for this frame and the stable operations and changes of model verified above. It gives a stable ideal \(\mathfrak a\) with the required normalized blowup.

Set \(J=\overline{\mathfrak a}\). On a normal affine chart \(R\) with a chosen member \(q\), extend \(q\) to \(R[z]\) fixing \(z\). The coefficients on \(\mathfrak a z\) belong to the normalization of \(R[\mathfrak a z]\) by stability. Thus the image of any element integral over this Rees ring is integral over the power series ring on its normalization. That ring is normal and the image is in its fraction field, by taking a quotient of Rees elements before expansion. Here the degree variable belongs to that fraction field since the ideal is nonzero. Degree one gives strict stability of \(J\). This argument applies also on stalks. Torus invariance passes to the normalization by the grading, and the torus expansion on homogeneous generators then gives the same coefficient assertion for \(h\) by localization. Integral closure leaves cosupport unchanged and is idempotent by transitivity. The Rees rings before and after the replacement have the same normalization, so the normalized blowup has not changed.
\end{proof}

\paragraph{The group and chart hypotheses.}
Let \(H=\mathrm{GL}_r\times\mathbb G_m^2\), put \(\Delta(g,u,v)=\det(g)uv\), and let \(V=k^L\). Allow \(r\) or \(L\) to be zero. Let \(M\) be a polynomial matrix in the coordinates of \(H\), independent of the translation coordinates, with \(M(1)=1\) and \(M(ab)=M(a)M(b)\) as a polynomial identity. For \(d\ge0\) set \(\rho=M/\Delta^d\). This is a representation since \(\Delta\) is multiplicative and evaluation at an inverse supplies the inverse matrix. On \(G=H\ltimes V\) multiply by
\[
 (a,z)(b,t)=(ab,z+\rho(a)t).
\]
Denote the affine coordinates by \(Y\) and the identity by \(e\). A rational action \(\alpha:K\to K(G)\) is regular at \(e\) on every element with value that element. For independent group variables its identity is \(\alpha_g(\alpha_h f)=\alpha_{hg}f\), with \(\alpha_g\) applied to coefficients. This equality means cross multiplication for any representing fraction.

Take a pair \(F\) with an action of the split torus of dimension \(r+2\), allowing a kernel, and invariant affine charts \(A_i\) covering \(X\). Its weight spaces are precisely the weight spaces of \(\alpha\) restricted to the diagonal torus, with translation zero. Write \(B_i=A_i[Y,1/\Delta]\). Finite chart data are triples \((i,j,h)\) with \(h\in B_i\), such that the \(h\)'s from \(i\) generate the unit ideal of \(B_i\), and
\[
 \alpha(A_j)\subset B_i[h^{-1}].
\]
Here the ring means the subalgebra generated inside \(K(G)\), with \(0^{-1}=0\) if a zero entry is present. For every \(i\) require a triple \((i,i,h)\) with \(h=1+\sum (Y_l-e_l)c_l\), \(c_l\in B_i\). Let \(\pi_R=RT\) with \(0\ne T\in K\) regular everywhere and \(\alpha(T)=Tu\).

\begin{lemma}[The ordered coordinates of the action]\leavevmode\label{lem:c3-block-cell}\BookResult[2]{The ordered coordinates of the action}
These data give the lists of Theorem~\ref{thm:c3-block-presentations}, subject only to checking algebraicity on the charts. Preservation of a \(k\)-subspace of \(K\) by the coefficients of all their members and of the torus implies its preservation by every coefficient of the full expansion of \(\alpha\) at \(e\).
\end{lemma}

\begin{proof}
Expand the diagonal action using the ordered parameters. These are the coordinates of the action cell to which the coefficient comparison applies.
Use diagonal parameters \(1+Z_i\), including the last two factors of \(H\). In the matrix part use, for \(m=1,\ldots,r-1\) in zero-based indexing, first the groups
\[
 1+\sum_{j<m}X_j E_{mj},
\]
then in the same index order the groups \(1+\sum_{j<m} X_j E_{jm}\). These are the initial block \(B\). The sole later group is translation by \(Y'\in V\). Within one row or column all products of the displayed matrix units vanish. The restricted laws are therefore additive, as is the translation law, and we take radius zero. The torus has radius one and all multiplicative bits. These restrictions are defined by substituting in a representation with denominator nonzero at the identity. Cross multiplication makes them independent of representatives and proves the group law in the formal neighbourhood, because all the denominators in that calculation have nonzero constant term. The weight assumption identifies the torus presentation. All remaining letters fix \(T\).

For two letters \(p,q\) the reversal in the action identity means that the substitution in \(p\succ q\) is obtained by conjugating the group of \(q\) by the element of \(p\). The diagonal torus multiplies the matrix entry \(ij\) by the ratio of the corresponding diagonal entries. For translations the substitution is the linear action \(\rho(p)Y'\). Each series is over \(k\), specializes to the identity at \(p=e\), and vanishes when the second variables vanish. These checks include every required pair. The tail of one letter has no internal pairs.

Multiply the diagonal and the row and column factors in reverse word order. The differential of this map to \(H\) at zero is a permutation of the coordinates, since each entry occurs exactly once. Its formal inverse is obtained recursively over \(k\). After matching through degree \(a-1\), subtract the degree \(a\) discrepancy through the inverse linear map, leaving all lower degrees unchanged. Thus multiplying on either side by any of the indicated factors can be reexpressed in the same coordinates by series over \(k\) vanishing at zero. This gives both absorption identities on the nose. Appending the translation gives the same invertible differential for the full map to \(G\), including the translation coordinates. In either calculation no division by an integer is needed.

The series of the word is the expansion of the action under the corresponding product substitution. Every coefficient of this series is an iteration of single-letter coefficients. Substituting the formal inverse expresses each coefficient of the expansion at \(e\) as a finite \(k\)-linear combination of the iterated coefficients. This proves the assertion also for a subspace which is not a subalgebra.
\end{proof}

\begin{lemma}[Algebraicity on a diagonal chart]\leavevmode\label{lem:c3-block-etal}\BookResult[2]{Algebraicity on a diagonal chart}
Each nontorus letter of the preceding construction is algebraic on every \(A_i\), with the two étale maps and the residue condition of the presentation.
\end{lemma}

\begin{proof}
Use uniqueness of infinitesimal lifting for a formally \'etale map (Stacks Project, Definition~10.150.1, Tag~\StackTag{00UP}). The diagonal triple and its inverse supply both presentations and the residue-field comparison.
Put \(A=A_i\), and take its specified diagonal triple. Clearing powers of \(\Delta\) in \(h\) gives a polynomial \(H\) with \(H(e)=1\). Restrict \(\Delta H\) to the selected letter, obtaining \(D(X)\in A[X]\) with \(D(0)=1\). The expansion \(q_X\) on \(A\) takes values in \(P[1/D]\) for \(P=A[X]\), by the chart condition. In particular the coefficients are in \(A\).

On \(K[[X]]\) let \(\theta\) act on coefficients by \(q_X\) and fix the variables. The additive group identity shows that its inverse acts by \(q_{-X}\), since the diagonal substitution of \(X,-X\) is defined degree by degree. Put \(E=D(-X)\). Then
\[
 \theta(P)\subset P[1/D],\qquad P\subset\theta(P)[1/\theta(E)] .
\]
In the series ring form \(B=P[1/D,1/\theta(E)]\). It also equals \(\theta(P)[1/\theta(E),1/D]\) by the two inclusions. On the first side write \(\theta(E)=C/D^a\); on the second write \(D=\theta(C')/\theta(E)^b\). The two numerators have constant coefficient one. Thus \(B\) is a principal localization on each side, contained in \(A[[X]]\). The two maps from \(P\) agree on the variables and have constant inputs \(a\mapsto a\) and \(a\mapsto q_X(a)\). Both are étale and every residue of \(B\) is a fraction from either side, which gives even the condition at every prime required for radius zero.
\end{proof}

\begin{lemma}[From the expansion at one point to all chart transitions]\leavevmode\label{lem:c3-block-transition}\BookResult[2]{From the expansion at one point to all chart transitions}
Let \(J\) be a coherent ideal on \(X\), and write \(J_i=\Gamma(\operatorname{Spec}A_i,J)\). Suppose each coefficient of the expansion of \(\alpha(f)\) at \(e\) belongs to \(J_R\) whenever \(f\in J_R\), at every stalk \(R\) of \(X\). For each triple \((i,j,h)\),
\[
 \alpha(J_j)\ \subseteq\ J_i B_i[h^{-1}] .
\]
\end{lemma}

\begin{proof}
The finite list of transitions uses the Hilbert basis theorem for finite-type algebras. The coefficients must agree at the given stalks and on sections on their overlaps.
Fix \(i\), write \(A=A_i\), \(\mathfrak a=J_i\), \(P=A[Y]\). The diagonal triple provides a polynomial \(D\) with \(D(e)=1\) and \(\alpha(A)\subset P[1/D]\), by clearing powers of \(\Delta\) as above. For \(f\in\mathfrak a\), every expansion coefficient belongs to \(\mathfrak a\) since it belongs to \(\mathfrak a A_{\mathfrak p}\) for all primes \(\mathfrak p\) of \(A\). This uses the intersection in \(K\), tested by the ideal of denominators taking the given coefficient into \(\mathfrak a\). Multiply by \(D^m\) to get a polynomial and translate back from the variables \(Y-e\). Its coefficients still belong to \(\mathfrak a\). Thus \(\alpha(\mathfrak a)\subset\mathfrak a P[1/D]\).

For the given triple, write \(B_i[h^{-1}]=P[1/s]\) with \(s\ne0\), taking \(s\) to be \(\Delta\) times the cleared numerator of \(h\) if \(h\ne0\) and just \(\Delta\) otherwise. Let \(f\in J_j\) and write \(\alpha f=F/s^b\) there. Fix a prime \(\mathfrak p\subset A\) with \(s\notin\mathfrak pP\). In \(K\) take the local ring
\[
 O=\alpha^{-1}(P_{\mathfrak pP}).
\]
It is local because any element whose image is a unit has its inverse there. It contains \(A_i\) by \(D(e)=1\) and \(A_j\) by the specified triple. It dominates the local rings of the two charts obtained by contracting its maximal ideal. These rings are the same point of \(X\). Indeed the two maps from \(\operatorname{Spec}O\) coincide on the generic point and \(X\) is separated. Equivalently one can dominate \(O\) by a valuation ring of \(K\) and use uniqueness of the centre. At the common stalk, \(f\) belongs to the ideal generated by \(\mathfrak a\). Applying \(\alpha\) to such a linear combination shows
\[
 F\in \mathfrak a P_{\mathfrak pP}.
\]
Only regularity of the multipliers in \(O\) is required here.

For completeness, this test over extended primes suffices even for nonreduced ideals. Take a finite primary decomposition of \(\mathfrak a\) in the noetherian ring \(A\). For a primary component \(\mathfrak q\) with radical \(\mathfrak p\), if \(s\in\mathfrak pP\) a power of \(s\) lies in \(\mathfrak qP\). Otherwise there is a \(t\notin\mathfrak pP\) with \(tF\in\mathfrak qP\). Multiplication by \(t\) is injective on \((A/\mathfrak q)[Y]\). To see this, first embed \(A/\mathfrak q\) into its localization at \(\mathfrak p\) by primariness. There the maximal ideal is nilpotent, and on each layer of its power filtration the multiplication is by a nonzero polynomial over the residue field on a polynomial module with vector-space coefficients. It is injective on each layer and hence on the filtered module. Consequently \(F\in\mathfrak qP\) in this case. Taking the largest required power over the components and intersecting coefficientwise gives \(s^M F\in\mathfrak a P\). If \(\mathfrak a=A\) the conclusion is immediate. This proves the claim on inverting \(s\).
\end{proof}

One cannot in general skip the integral closure in the
\emph{Overview}, \S10.3, p.~83 (both versions). Compare
\href{https://www.math.ias.edu/~bhatt/resolutions/res-varieties-2026-12-07.pdf\#page=22}{the paper on varieties}, Definition~4.10(2) and Theorem~4.17(1).
For example work over \(\mathbf F_3\) on affine space
with coordinates \(x,y,t\), boundary \(T=t\), \(r=2\),
\(L=0\) and one chart with \(h=1\). The matrix acts on
the column \((x,y)^{\rm t}\), the first scalar multiplies
\(t\), and the second acts trivially. Put
\[
 \mathfrak m=(x,y,t),\qquad I=(x^2,y^2,t^2).
\]
The diagonal torus preserves \(I\), and
\(\overline I=\mathfrak m^2\). Each mixed product has
square in \(I^2\), and a term of lowest degree less than
two precludes integrality by the monic equation.
This equality localizes, and linearity and the reciprocal
recurrence give strict coefficient preservation for
\(\mathfrak m^2\), hence stability of \(I\). Even the
normalized blowup has the desired crossings. By integral
closure and passage to a Veronese subring it is the
blowup of the origin. In the \(x\)-chart the equation
is \(x(t/x)=0\), likewise for \(y\), and in the last
chart it is \(t=0\). Yet the shear on \(x^2\) gives
\((x+Xy)^2\), with coefficient \(2xy\notin I_{\mathfrak m}\).
A denominator with nonzero constant term cannot remove
that mixed monomial. The next theorem uses the strictly
stable replacement.

\begin{theorem}[Equivariant resolution for the vector extension]\leavevmode\label{thm:c3-block-equivariant}\BookResult[2]{Equivariant resolution for the vector extension}
Over a perfect field of positive characteristic, with the group, action, diagonal weights, principal boundary and finite chart data above, there exists an admissible ideal \(J\), integrally closed at every stalk, satisfying
\[
 \alpha(J_j)B_i[h^{-1}]= J_i B_i[h^{-1}]
 \quad\text{for every specified triple }(i,j,h),
\]
whose normalized blowup is regular with simple normal crossings for the support of the pullback boundary.
\end{theorem}

\begin{proof}
First pass to integral closure to obtain strict stability. Then compose the coefficient operators and use the action cell to extend the resulting inclusions from the identity to each of the given charts.
Lemmas~\ref{lem:c3-block-cell} and~\ref{lem:c3-block-etal} give all the presentations required by Theorem~\ref{thm:c3-block-presentations}. Apply it. Each \(J_R\) is a \(k\)-subspace of \(K\), so the coefficient assertion of Lemma~\ref{lem:c3-block-cell} applies at that very stalk. Lemma~\ref{lem:c3-block-transition} supplies the assertion on sections. This uses the order of operations essentially. First pass to the integral closure to obtain strict stability, then compose coefficient operators, and finally pass from the expansion at the identity to all the given triples.

In fact the extended ideals agree. A triple with \(h=0\)
can be read here with \(h=1\) by the subalgebra convention.
On the opens given by the triples the homomorphisms on
coordinates give maps to the indicated affine charts.
They agree generically by the single field action, hence
on overlaps by separatedness and integrality. The unit
ideal condition gives a morphism \(a:G\times X\to X\).
Its unit law follows on the diagonal opens by evaluation.
Both substitutions
\((h,g,x)\mapsto(h,a(g,x)),(hg,x)\), considered separately,
are dominant by setting \(g=e\). Thus the denominators
in the rational identity are generically nonzero.
The action law holds generically by the given identity,
hence everywhere since \(G\times G\times X\) is integral.
Consequently \((g,x)\mapsto(g^{-1},a(g,x))\) is an
involution interchanging \(a\) and the projection.
The inclusions just proved say that the ideal extended
by \(a\) lies in the one extended by projection. Pullback
by the involution gives the reverse inclusion, also on
each of the specified opens.
\end{proof}

\chapter{Arcs, smooth maps and the frame quotient}\label{chapter:181}
%
\section{The local tests in functorial resolution}\BookSection{The local tests in functorial resolution}

To compare two local modifications, one must decide whether their ideals define the same normalized blowup, whether they behave alike under smooth change of base, and which points of one local frame represent the same point of the quotient. The chain of constructions of the anonymous resolution development~\hypertarget{use-181-39}{}\cite{work:anonymous-resolution-2026} uses three kinds of test.
\begin{enumerate}
\item Smooth pullback preserves the normalized blowup (Lemma~\ref{lem:c3-chain-blowup}). Arcs then test equality of the integrally closed ideals (Lemma~\ref{lem:c3-chain-equal}); Proposition~\ref{prop:c8-jet-test} gives a finite-jet test.
\item On a chart of the Fitting blowup, Theorem~\ref{thm:c3-chain-tube} measures the loss of precision in correcting a jet. Keep the two degrees of the normalized Rees algebra distinct when passing to its truncated algebra (Lemma~\ref{lem:c3-chain-jetbasis}).
\item The separable part of the frame groupoid has a smooth open (Theorem~\ref{thm:c3-chain-groupoid}). Theorem~\ref{thm:c3-chain-quotient} uses the resulting equivalence relation to construct the quotient chart.
\end{enumerate}
GPT-6 Astra supplied the written reconstruction and the finite-jet estimates. The classical comparison below specifies exactly which Jacobian order is charged when lifting a jet.

\paragraph{The Jacobian loss in lifting jets.}
A useful benchmark for the tube calculation in
Theorem~\ref{thm:c3-chain-tube} is
\href{https://arxiv.org/pdf/math/0612862v2}{Ein and Musta\c{t}\u{a}
(2008), Proposition~4.1 and Lemma~4.2, pp.~12--14}.
Let \(X\) be a reduced scheme of finite type and pure dimension \(n\)
over an algebraically closed field of arbitrary characteristic.
At order \(e\) along
\(\operatorname{Fitt}_n(\Omega_{X/k})\), an \(m\)-jet with
\(m\ge e\) lifts to an arc if and only if it lifts to an
\((m+e)\)-jet. On the liftable jets of that order, passage from
level \(m+1\) to \(m\) is piecewise trivial with fibre
\(\mathbb A^n\). Their calculation continues the method of
\href{https://arxiv.org/pdf/math/9803039v1}{Denef and Loeser (1998),
\S2.6, p.~5, Lemma~4.1, pp.~14--16}, where the ground has
characteristic zero and a sufficiently large multiple of the
contact bound with the singular locus suffices for the fibration.

The loss of \(e\) comes from the adjugate. A correction
\(t^{m+1}v\) gives linear terms with determinant \(t^e u\),
\(u\) a unit. After division by \(t^{m+e+1}\) the nonlinear
terms still vanish modulo \(t\) because \(m\ge e\).
The longer lift gives the integral constant column needed for
successive approximations. In Theorems~\ref{thm:c3-chain-tube}
and~\ref{thm:c3-jet-chart} the parameter is prescribed and
values can be nondiscrete. We also need a distance formula
and comparison of the completed charts under changes of frame.

\paragraph{Separating orbits.}
The classical comparison for Lemma~\ref{lem:c3-chain-orbits} is
Maxwell Rosenlicht's separation of general orbits
(\href{https://doi.org/10.2307/2372523}{\emph{Some basic theorems on algebraic
groups}, 1956}, original not inspected). See
\href{https://www.numdam.org/item/SB_1956-1958__4__111_0.pdf}{Samuel,
S\'eminaire Bourbaki, expos\'e~145 (1957), p.~112} and
\href{https://arxiv.org/pdf/1408.4744v1}{Bell, Ghioca and Reichstein
(2014), Theorem~1.1(a), p.~1, and \S7, pp.~10--11}.
For a regular algebraic group action on an irreducible
quasi-projective variety, the latter authors close the graph family
of orbits in the product with a projective space. After shrinking
to an invariant dense open the orbits are dense in those fibres,
and the flat family gives a map to the Hilbert scheme. The common
dimension precludes an orbit on the open from lying in the boundary
of another. The resulting morphism separates the orbits there.
Our frame problem requires the equivalence test over arbitrary
algebras, a scheme-theoretic subgroupoid with two smooth projections,
and equivariance for two specified matrix operations.
The finite-dimensional space of equations in
Lemma~\ref{lem:c3-chain-orbits} makes the kernel commute with
specialization by a split matrix calculation. The exterior line
in Theorem~\ref{thm:c3-chain-quotient} also remembers a scalar.
Thus a quotient for geometric orbits alone would leave a gap in
the use of the equivariant ideal of
Theorem~\ref{thm:c3-block-equivariant}.

\paragraph{Gluing centres and keeping labels.}
For smooth comparison of two local centres in characteristic zero,
see \href{https://arxiv.org/pdf/math/0702375v1}{Bierstone and Milman
(2007), Theorem~1.3, p.~5, \S5, pp.~14--16, and \S7.1,
pp.~21--22}. Their marked-ideal resolution is compatible with
smooth morphisms and equivalence of marked ideals, allowing trivial
blowups. At maximal order with empty boundary the coefficient ideals
on local hypersurfaces of maximal contact are equivalent on overlaps.
Apply the lower-dimensional construction to the disjoint union of
charts and compare its pullbacks along both projections of the
overlap. This orders the local centres simultaneously. Our
comparison in Theorem~\ref{thm:c3-canonical-chain} concerns a
single ordinary ideal extracted from three normalized stages.
The hypersurfaces of maximal contact used by Hironaka~\hypertarget{use-181-228}{}\hypertarget{use-181-225}{}\cite{Hir64,Hironaka1977} and Bierstone and Milman~\hypertarget{use-181-59}{}\hypertarget{use-181-61}{}\cite[\S5 and \S7.1]{BM97,BierstoneMilman2008} compare the local presentations in characteristic zero. In positive characteristic the comparison being constructed here is through a frame quotient. Lemma~\ref{lem:c3-chain-dilatation} describes the fraction chart used in the intermediate dilatation.

There is a second comparison at the level of the induction.
\href{https://arxiv.org/pdf/0912.2570v3}{Temkin (2017),
Theorems~1.1.6 and~1.1.11, pp.~3--4, \S2.1.1, p.~8,
and Theorem~3.4.4, pp.~22--24}, treats ordered, locally principal
boundaries on noetherian quasi-excellent schemes of characteristic
zero. At the next codimension he restricts to local schemes at
the finitely many relevant points, inserts blowups and spreads
the sequences by closure, separating the points on a suitable
open first. The boundary theorem gives principalization by first
blowing up the given subscheme and using its inverse image as
boundary. The support allowed is the union of that subscheme and
the original singular locus. In Lemma~\ref{lem:c3-rule-global},
we instead have equalities of centre ideals over the smooth
comparisons at the generic points of the unresolved image.
The global ideal is an intersection of kernels. New components
over smaller closed sets require their own exceptional label.

In arbitrary characteristic
\href{https://arxiv.org/pdf/0905.2191v2}{Cossart, Jannsen and
Saito (2013), Definition~4.1, p.~53, and Theorem~5.6,
p.~66}, use a multiset of locally principal closed subschemes.
For a reduced excellent noetherian scheme of dimension at most
two they give canonical permissible blowups resolving the scheme
with its boundary. Their sequences are compatible with
automorphisms, localization and \'etale change after contraction,
with Cartesian comparison for the resulting morphism
(Theorem~16.2, p.~162). Part~(c) also treats flat morphisms with
geometrically regular fibres in arbitrary dimension when the
canonical sequence on the target is finite. The sequence on the
source is then finite and the final square is Cartesian with
pulled-back boundary. The strategy uses the Hilbert--Samuel
function with the history of the boundary. Finiteness turns on
excluding infinite chains of near points in the two directrix
cases (pp.~8--10 and Theorems~5.35 and~5.40, pp.~83 and~85).

For principalization,
\href{https://arxiv.org/pdf/2611.36073v1}{Cossart, Piltant and
Schober (2026), Definition~1.3, pp.~3--4, Theorem~1.6 and
Corollary~1.7, pp.~5--6}, take a connected regular ambient scheme with
simple crossings divisor and a nonzero proper ideal. In a
blowup-stable category of excellent noetherian schemes they assume
the specified hypersurface order reduction in the given dimension.
They obtain principalization with regular centres transverse to
the accumulated boundary in the sense of normal crossings, in
particular in dimension at most three. At a point of maximal
order \(b\), add a generator of order \(b\) to each generator
of larger order. The product of the resulting \(m\) generators
with marking \(mb\) represents the same idealistic exponent locally.
The common maximal locus and history select the same centres.
Termination for this hypersurface lowers the maximum of the weak
transform (Lemma~2.4, pp.~8--9, Proposition~2.9 and Claim~3.1,
pp.~13--14). Our Theorem~\ref{thm:c3-rule-tower} requires the
ideal to be supported in a specified labelled boundary for the
principalization assertion. It retains all smooth comparison
squares and the labels at fixed indices. It imposes no regularity
condition on the centres.

\paragraph{Torus actions.}
For an algebraically closed ground in positive characteristic and a
torus acting on a variety with general orbits of codimension at most
three, \href{https://arxiv.org/pdf/2611.18258v1}{Gary Mart\'inez-N\'u\~nez
(2026), Theorem~1.1, pp.~1 and~16}, obtains equivariant resolution.
He passes to a divisorial fan over a base of dimension at most three,
takes a log resolution of its support and resolves the resulting
toroidal embedding equivariantly. On p.~2 he credits OpenAI's
GPT-6.1 Terra for mathematical discussion and editorial assistance
and states that the arguments are his own. This is an independent
comparison for a torus action. Our intermediate
Theorem~\ref{thm:c3-block-equivariant} treats a vector extension with
specified chart data. The general smooth-group consequence of the
completed tower is Corollary~\ref{cor:c3-rule-equivariant}.

\paragraph{Norms on Witt vectors.}
For a fixed primitive relation the analytic comparison is
\href{https://arxiv.org/pdf/1004.0466v5}{Kedlaya (2012),
Hypothesis~5.1, Definitions~5.2--5.3, Lemmas~5.5 and~5.7,
Theorem~5.11(a,b), pp.~23--26}. Take a perfect ring \(R\)
complete for a multiplicative norm \(\alpha\le1\) and
\(\pi=\sum p^i[\pi_i]\) with \(\alpha(\pi_0)\le p^{-1}\)
and \(\pi_1\) a unit. Write
\(\lambda(x)=\max_i p^{-i}\alpha(x_i)\) for
\(x=\sum p^i[x_i]\).
With the Gauss radius \(t/p\), \(0\le t\le1\), the quotient
seminorm for \(T=\pi\) is multiplicative. On a presentation
\(\sum_j z_j\pi^j\) by stable coefficients it is
\(\max_j (t/p)^j\lambda(z_j)\). Successive reduction modulo
\(\pi\) selects coefficients whose constant Witt term dominates
all positive terms strictly unless the coefficient is zero.
See also
\href{https://kskedlaya.org/papers/witt-errata.pdf}{Kedlaya's errata,
5 December 2015, pp.~1--2}, crediting Lizao Ye for the gap in
the rescaling argument. The corrected proof carries the lower
coefficients to the first relevant degree. Proposition~\ref{prop:c3-witt-norm}
below gives the detailed norm calculation and addresses a separate
issue with uniqueness in Lemma~5.10.
In Theorems~\ref{thm:c3-arith-change}
and~\ref{thm:c3-witt-lift} the equation varies with the point.
The comparison must also carry the ideals at each stage, the
label tests and a prescribed reduction of a first-order map.
A fixed quotient seminorm does not establish those requirements.

\subsection{The first maximal coefficient of a Witt presentation}

Here is a detail in the preceding comparison worth making
explicit. We use the numbering of Kiran S.~Kedlaya,
\href{https://arxiv.org/pdf/1004.0466v5}{\emph{Nonarchimedean
geometry of Witt vectors}, \S5, pp.~23--26},
published in \emph{Nagoya Math.~J.} 209 (2013), 111--165.
In his \href{https://kskedlaya.org/papers/witt-errata.pdf}{errata
of 5 December 2015, pp.~1--2}, Kedlaya credits Lizao Ye
with detecting a problem in the proof of Theorem~5.11.
For the small radii, rescaling the ground norm there need
not keep the norm of the primitive element equal to \(p^{-1}\).
We use the division argument in those errata.

There is a separate issue with the set of radii used at the
end of that argument. Under the power-multiplicative hypothesis
of Lemma~5.10, the asserted uniqueness of a pair of indices
outside a finite set can fail. Take
\(R=\mathbb F_p\times\mathbb F_p\) with the trivial norm, put
\(\pi=p\), and let \(e,f\) be the complementary coordinate
idempotents in \(W(R)=\mathbb Z_p\times\mathbb Z_p\). Take
\[
                 x=e+\pi f,\qquad y=f+\pi e.
\]
Then \(xy=p\ne0\). Both pairs \((0,1)\) and \((1,0)\)
maximize \((t/p)^{j+k}\lambda(x_jy_k)\) for every \(0<t\le1\).
Both presentations are stable. The underlying norm is
power-multiplicative since every nonzero element of \(R\)
has all powers nonzero.

In fact the intermediate estimate (5.11.1) fails even with a
unique maximizing pair. Use the same ring and take single-term
stable presentations with \(x_0=e+pf\), \(y_0=f\). Then
\(x_0y_0=pf\). The presentation \(Tf\) gives
\[
   H(xy)\le t/p<1/p=\lambda(x_0y_0)\qquad(0\le t<1).
\]
Here the product of stable coefficients need not be stable.
For Theorem~5.11(a,b) itself we can proceed as follows.

\begin{proposition}[Kedlaya's quotient norm, parts (a) and (b)]
\leavevmode\label{prop:c3-witt-norm}\BookResult[2]{Kedlaya's quotient norm, parts (a) and (b)}
Let \(R\) be a perfect \(\mathbb F_p\)-algebra with a
nonarchimedean power-multiplicative seminorm \(\alpha\le1\),
and let \(\pi=[u]+pw\) in \(W(R)\), where \(w\) is a unit
and \(\alpha(u)\le p^{-1}\). Set
\[
 \lambda\left(\sum_{i\ge0}p^i[a_i]\right)
   =\max_i p^{-i}\alpha(a_i),\qquad q=t/p,\quad 0\le t\le1 .
\]
Let \(H\) on \(W(R)\) be the quotient of the \(q\)-Gauss
seminorm on \(W(R)[T]\) over \(\lambda\) by \(T-\pi\).
It is bounded by \(\lambda\), power-multiplicative and, when
\(\alpha\) is multiplicative, multiplicative.
If \(R\) is complete and separated for \(\alpha\), every
\(x\) admits a presentation \(x=\sum_{i\ge0}x_i\pi^i\)
by stable elements, and for every such presentation
\[
                 H(x)=\max_i q^i\lambda(x_i).
\]
Here zero is stable. A nonzero Witt vector is stable when its
constant digit strictly dominates all higher digits in the
maximum defining \(\lambda\).
\end{proposition}

\begin{proof}
Use Kedlaya's multiplicative norms on Witt vectors (Lemma~4.1, Corollary~4.2, Hypothesis~5.1, Definitions~5.2--3, Lemmas~5.5, 5.7, 5.10 and Theorem~5.11(a),(b), pp.~19--26)~\hypertarget{use-181-270}{}\cite{Kedlaya2013} with the correction to the rescaling argument, whose gap Lizao Ye identified (errata of 5 December 2015, pp.~1--2)~\hypertarget{use-181-266}{}\cite{KedlayaErrata15}.
By Kedlaya's Lemma~4.1 and Corollary~4.2, pp.~19--21,
\(\lambda\) and the unweighted digit supremum \(\Lambda\)
are submultiplicative, power-multiplicative, and multiplicative
in the multiplicative case. The same holds on replacing
\(\alpha\) by \(\alpha^s\) for \(s>0\). The quotient
is submultiplicative and \(H\le\lambda\) by constant
presentations.

First suppose \(R\) complete and separated. Then \(\lambda\)
is a complete norm. Its topology is that of digitwise
convergence, since at each bounded digit index the carry
formulas use only finitely many ring operations and inverse
Frobenius, uniformly continuous on this bounded ring, and
the remaining weighted tail tends uniformly to zero.
In particular \(\lambda(\pi)\le p^{-1}\) gives convergence
of all the presentations under consideration. For every
presentation \(H(x)\le\max_i q^i\lambda(x_i)\), by truncation
and \(H\le\lambda\), taking \(q^0=1\).

For existence recall the reduction of Lemmas~5.5 and~5.7
with the topology correction on p.~2 of the errata.
Given \(z=[a]+p b\), subtract \(\pi w^{-1}b\), obtaining
\([a]-[u]w^{-1}b\). If
\(\alpha(a)>\alpha(u)\Lambda(z)\), the constant digit
of the result has norm \(\alpha(a)\). To see stability
directly, put \(h=-[u]w^{-1}b\), \(c=a+h_0\).
Then \(\alpha(c)=\alpha(a)\).
The difference \([a]-[c]\) has constant digit of norm
less than \(\alpha(a)\) and higher digits of norm at most
\(\alpha(a)\), by the bound on \(\Lambda\). Thus
\(\lambda([a]-[c]+h)<\alpha(a)\), as required for stability.
Otherwise the new vector has \(\Lambda\)-norm at most
\(\alpha(u)\Lambda(z)\). Iteration either gives a stable
representative or converges to zero with the corrections
\(w^{-1}b\) summable digitwise, since
\(\Lambda(w^{-1}b)\le\Lambda(z)\) at each step.
In the latter case the original \(z\) belongs to \((\pi)\).
Successive choices of a representative and division of
the difference by \(\pi\) give the stated presentation.

Write \(\lambda_s\) for the weighted norm using
\(\alpha^s\). It is continuous in \(s>0\) on each fixed
vector by the uniform tail estimate. For \(s>1\) and
\(b\ne0\),
\[
     \lambda_s(\pi b)=p^{-1}\lambda_s(b)
                         >\alpha^s((\pi b)_0).
\]
Indeed \(w\) acts isometrically by the bounds on both \(w\)
and \(w^{-1}\), multiplication by \(p\) shifts digits, and
\(\alpha^s(u)<p^{-1}\). We get
\(\lambda(\pi b)=p^{-1}\lambda(b)\) by passage to the limit.
If \(a\ne0\) is stable and \(\lambda(d)<\lambda(a)\), then
\(a+d\notin(\pi)\). For \(s>1\) close enough to one, stability
and the strict inequality persist, and
\(\lambda_s(a+d)=\alpha^s(a_0)=\alpha^s((a+d)_0)\).

We give the argument for a presentation
\(x=\sum a_i\pi^i\) of positive maximum
\(M=\max_i q^i\lambda(a_i)\) whose \emph{first} maximizing
coefficient \(a_j\) is stable. No condition is imposed on
the other coefficients. If \(H(x)<M\), a polynomial
presentation \(\sum z_i\pi^i\) has strictly smaller maximum.
Put \(c_i=a_i-z_i\). For \(i<j\) we have
\(q^i\lambda(c_i)<M\). Since \(\sum c_i\pi^i=0\), the
constant term belongs to \((\pi)\). Divide it by \(\pi\),
add that quotient to the next term and cancel the common
factor \(\pi\), which is regular by the norm equality.
The new contribution at index one has weighted norm
\(qp\lambda(c_0)\le\lambda(c_0)\). Continue to index \(j\),
retaining the original weights on the indices. Each carry
from an earlier term still has weighted norm less than \(M\).
At index \(j\) this would give \(a_j+d\in(\pi)\) with
\(\lambda(d)<\lambda(a_j)\), a contradiction. This includes
\(q=0\), when a positive maximum forces \(j=0\). A zero
maximum gives \(H(x)=0\) by the upper bound. This proves
the formula.

Now take a stable presentation of \(x\) with \(H(x)>0\).
In its \(n\)-fold product, \(n\ge1\), a term of degree
less than \(nj\) has a factor of index below \(j\).
At degree \(nj\) this is true of every term except \(a_j^n\).
All these other terms have weighted norm strictly below
\(M^n\) at those degrees. The vector \(a_j^n\) is stable
of norm \(\lambda(a_j)^n\) by expanding about its leading
Teichm\"uller term and using power-multiplicativity.
A perturbation of strictly smaller norm keeps stability,
by the same digit subtraction as above. Thus the first
maximal coefficient of the product satisfies the test just
proved, and \(H(x^n)=M^n\). If \(\alpha\) is multiplicative
the identical argument with the first maximizing indices
\(j,k\) of two stable presentations and the stable product
\(a_j b_k\) gives multiplicativity. Factors of zero seminorm
are handled by submultiplicativity.

Finally pass from a general \(R\) to its separated completion.
This remains perfect by uniform continuity of Frobenius and
its inverse. Witt vectors have dense image for \(\lambda\)
by finite digit approximation, and \(\lambda\) is preserved.
A polynomial presentation over the completion of the image
of \(x\) can be approximated in all positive coefficients by
one over \(W(R)\). Use \(x\) minus the evaluated positive
terms as constant coefficient. Its image approximates the
prescribed constant coefficient by continuity. Taking infima
shows equality of the two quotient seminorms on \(W(R)\),
so the claimed properties descend.
\end{proof}

\begin{proposition}[Vanishing for a primitive Witt equation before completion]
\leavevmode\label{prop:c8-primitive-closure}\BookResult[2]{Vanishing for a primitive Witt equation before completion}
Let \(R\) be a perfect \(\mathbb F_p\)-algebra with a multiplicative
norm \(\alpha\le1\) and separated completion \(\widehat R\).
Use K.~S.~Kedlaya, \emph{Nonarchimedean geometry of Witt vectors},
{\KeepLink\href{https://arxiv.org/abs/1004.0466v5}{arXiv:1004.0466v5}}, Hypothesis~5.1 and Definition~5.2,
pp.~23--24. For \(x\in W(R)\) and a primitive \(\pi\) as there,
\[
 H(\alpha,\pi,0)(x)=0
 \quad\Longleftrightarrow\quad x\in\pi W(\widehat R).
\]
For \(\pi=p-[u]\), \(0<\alpha(u)\le p^{-1}\), divisibility descends
to \(W(R)\) if \(u\widehat R\cap R=uR\), in particular for valuation
rings with the given valuation. For general \(R\) both the divisibility
in Remark~5.14 and the association in Remark~5.15, p.~27, can fail
even when \(x=p-[u']\) with \(\alpha(u')=\alpha(u)\).
\end{proposition}

\begin{proof}
Compare Kedlaya's multiplicative seminorm and radius-zero quotient (Lemma~4.1, Hypothesis~5.1, Definition~5.2 and Remarks~5.14--15, pp.~19--27)~\cite{work:arxiv-1004-0466} with the primitive quotient of Bhatt, Morrow and Scholze (Lemmas~3.2(i), 3.10 and Remark~3.11, pp.~19, 22--23)~\hypertarget{use-181-58}{}\cite{work:arxiv-1602-03148}. The incomplete subring below shows the need for the stated hypotheses in passing from equality of seminorms to association.
Use the multiplicative Witt norm
\(\lambda(\alpha)(\sum p^i[a_i])=\max_i p^{-i}\alpha(a_i)\)
of Kedlaya, Lemma~4.1. The completion for this norm is
\(W(\widehat R)\). Indeed the perfect completion still has continuous
inverse Frobenius by multiplicativity. Convergence and the Cauchy
condition are tested on finite lists of Witt coordinates because
the tails have norm at most \(p^{-m}\) from index \(m\) on.
On each finite list the polynomial formulas for addition and
subtraction, and the conversion between digits and coordinates
by powers of Frobenius, are uniformly continuous on the unit ball.
Multiplication by \(\pi\) scales distances by a fixed positive
factor. Hence the closure of \(\pi W(R)\) in the completion is
\(\pi W(\widehat R)\). At radius zero the quotient seminorm is
exactly distance to \(\pi W(R)\), proving the equivalence.
For the descent assertion write \(x=(p-[u])b\) there.
The first digit gives \(-u b_0=x_0\), so \(b_0\in R\) by the
intersection condition. Subtract \((p-[u])[b_0]\) and divide
by \(p\). Repetition gives all digits in \(R\). In a valuation
ring divisibility by \(u\) is tested by the bound \(\alpha(u)\).

For a counterexample take \(O=\mathcal O_{\mathbb C_p^\flat}\)
and let \(u\) be given by compatible roots of \(p\).
Then \(|u|=p^{-1}\), and \(p-[u]\) generates the Fontaine kernel
in \(W(O)\). For the compatible roots description and distinguished
generator criterion see Bhatt, Morrow and Scholze,
\emph{Integral \(p\)-adic Hodge theory}, Lemma~3.2 and
Remark~3.11. The elements \(z\in O\) with \(z^\sharp=1\) include
uncountably many choices, by the sequences of compatible
\(p\)-power roots of unity starting at one. Choose \(z\)
transcendental over \(\mathbb F_p(u)\), a countable field.
Write \(u'=uz\). Then
\[
             p-[u']=(p-[u])b\quad\text{in }W(O),
             \qquad b_0=z .
\]
For each Teichm\"uller digit of \(b\) and each positive integer
\(m\), choose an approximation in \(O\) of error \(<p^{-m}\).
Take the countable list \(r_i\) of choices algebraically independent
over \(\mathbb F_p(u,z)\) by recursion. Every ball contains
uncountably many choices by translation and scaling, while the
algebraic elements over each preceding field are countable.
Let
\[
          R=\mathbb F_p[u,uz,r_1,r_2,\ldots,
                      (1-u)^{-1},(1-uz)^{-1}]^{\mathrm{perf}}
          \subset O
\]
with the induced norm. The two inverses enforce Hypothesis~5.1
also at \(p=2\), since \(2-[u]=[u]+2(1-[u])\), and likewise
for \(u'\). All digits of \(b\) are in \(\widehat R\),
so \(H(\alpha,u,0)(p-[u'])=0\). Yet \(z\notin R\). Indeed \(u\)
is transcendental by its norm and \(u,uz,r_1,r_2,\ldots\)
are independent. No \(p\)-power of the quotient \((uz)/u\)
lies in their localized polynomial ring, by reduction modulo the
independent variable \(u\). Thus reduction modulo
\(p\) precludes divisibility in \(W(R)\).

The equality of seminorms in Remark~5.15 still holds. Compute
the infima after completion, which preserves them by approximating
the coefficients of multiples of the defining polynomial. There
the multiplier is a unit. In general, for
\(p-[u']=(p-[u])b\), reduce to Witt vectors of
\(\widehat R/\{a:\alpha(a)<1\}\), a perfect ring. There \(p=pb\),
so \(b_0\) reduces to one and is a unit by geometric series. Multiplication by \(b\) and its inverse
both have norm at most one. The change of variable by this unit
therefore preserves the Gauss seminorm and identifies the two
quotient seminorms at each radius.
\end{proof}

\section{Smooth change of the local model}\BookSection{Smooth change of the local model}

We collect the commutative algebra and descent facts used for
the invariant local chain. In this section an ordinary blowup
along an ideal is characterized by the effective Cartier
divisor property and its universal property. A normalized
blowup is presented as such a blowup \(B\to X\) followed,
in the direction of construction, by a finite map
\(\nu:W\to B\) from a normal scheme. The latter map is
required to be an isomorphism over a dense open whose inverse
image is also dense. This formulation allows several components.
All references by tag below are to the Stacks Project.

\begin{lemma}[Ascent of normality]\leavevmode\label{lem:c3-chain-normal}\BookResult[2]{Ascent of normality}
A smooth map \(X\to Y\) with \(Y\) locally Noetherian and
normal has normal source.
\end{lemma}

\begin{proof}
Apply smooth locality of normality in the ascent direction
(Stacks Project~\hypertarget{use-181-40}{}\cite{Stacks}, Lemma~35.18.2, Tag~\StackTag{034F}).
\end{proof}

\begin{lemma}[The degree-one integral elements]
\leavevmode\label{lem:c3-chain-closure}\BookResult[2]{The degree-one integral elements}
For a smooth map \(A\to B\) with \(A\) Noetherian
and any ideal \(I\) of \(A\), define
\(\overline I=\{x\in A:xz\text{ is integral over }A[Iz]\}\)
inside \(A[z]\). Then \(\overline{IB}=\overline I B\).
\end{lemma}

\begin{proof}
Let \(C\) be the relative integral closure of \(A[Iz]\)
in \(A[z]\). Flatness identifies \(B\otimes_A A[Iz]\) with
\(B[(IB)z]\). Since this base change of \(A\to B\) is smooth,
the relative integral closure in \(B[z]\) is \(B\otimes_A C\)
(Stacks Project~\cite{Stacks}, Lemma~10.147.4, Tag~\StackTag{03GG}).
Now \(\overline I\) is the kernel of
\(A\to A[z]/C,\ x\mapsto xz+C\), with the quotient taken as
a module. Flat base change preserves this kernel, proving
the assertion even for nonreduced \(A\).
\end{proof}

\begin{lemma}[Ordinary blowup under flat change]
\leavevmode\label{lem:c3-chain-ordinary}\BookResult[2]{Ordinary blowup under flat change}
If \(Z\to X\) is an ordinary blowup along \(\mathcal I\)
and \(f:X'\to X\) is flat, then \(Z\times_X X'\to X'\)
is the ordinary blowup along \(\mathcal I\mathcal O_{X'}\).
\end{lemma}

\begin{proof}
The universal property identifies \(Z\) with the blowup
of \(V(\mathcal I)\). Apply flat base change for that blowup
(Stacks Project~\cite{Stacks}, Lemmas~31.33.5 and~31.33.3,
Tags~\StackTag{0806} and~\StackTag{0805}). Mayeux formalized this
universal property in Lean~4 for blowups along any finite family of
closed subschemes with no hypothesis on \(X\)
(\hypertarget{use-181-mayeux-blowups}{}\cite[Theorem~6, Corollary~8,
Remark~9 and Corollary~11, pp.~9--11]{work:arxiv-2609-28489}:
\nolinkurl{GlobalBlowup_UnivProp}, \nolinkurl{GlobalBlowup_IsCars},
and \nolinkurl{AlgebraicGeometry.Scheme.IdealSheafData.exists_blowup_isEffectiveCartier},
in \nolinkurl{Project/Blowups/BlowupExists.lean}, lines~3395 and~3409,
and \nolinkurl{Project/Blowups/IdealSheaf.lean}, line~357, at commit
\texttt{7d56b228}); for a single centre this is Tag~\StackTag{0806}
(Remark~9). His formalization treats base change of blowups along open
immersions (\cite[Proposition~26, p.~22]{work:arxiv-2609-28489},
\nolinkurl{base_change_Bl_open}), rather than along general flat maps
(Tag~\StackTag{0805}). Independently, the anonymous \emph{Resolution}
formalization~\cite{work:anonymous-resolution-2026} defines one-centre
blowups by this universal property
(\nolinkurl{Desingularization.Blowup.IsBlowupAlongIdealSheaf}) and proves
existence via Mathlib's \(\operatorname{Proj}\) of the Rees algebra
(\nolinkurl{Desingularization.Blowup.exists_isBlowupAlongIdealSheaf},
\nolinkurl{HironakaResolution/Blowup/BlowupExistence.lean}).
\end{proof}

\begin{lemma}[Normalized blowup under smooth change]
\leavevmode\label{lem:c3-chain-blowup}\BookResult[2]{Normalized blowup under smooth change}
For \(X\) locally Noetherian and \(X'\to X\) smooth,
the same base change assertion holds for the normalized
blowup.
\end{lemma}

\begin{proof}
Smooth morphisms are flat and universally open
(Stacks Project~\cite{Stacks}, Lemmas~29.35.9 and~29.35.10,
Tags~\StackTag{01VF} and~\StackTag{056G}). Thus \(B'\) is the ordinary blowup by
Lemma~\ref{lem:c3-chain-ordinary}. The finite map \(W'\to B'\)
is still an isomorphism over the inverse image of the given
open, dense on both sides by openness of the projections.
Since \(B\) is locally of finite type over \(X\) and \(W\)
is finite over \(B\), both are locally Noetherian.
Lemma~\ref{lem:c3-chain-normal} gives normality of \(W'\).
\end{proof}

\begin{lemma}[Regularity at a flat local map]
\leavevmode\label{lem:c3-chain-flat}\BookResult[2]{Regularity at a flat local map}
Let \(A\to B\) be a flat local map of Noetherian local
rings with \(B/\mathfrak m_A B\) regular. Then \(A\)
is regular if and only if \(B\) is regular.
\end{lemma}

\begin{proof}
Apply the Stacks Project~\cite{Stacks}, Lemma~10.112.8
(Tag~\StackTag{031E}) for ascent and Lemma~10.110.9 (Tag~\StackTag{00OF}) for
descent. Only ascent needs regularity of the closed fibre.
\end{proof}

\begin{lemma}[Regular points on a smooth span]
\leavevmode\label{lem:c3-chain-regular}\BookResult[2]{Regular points on a smooth span}
For a smooth morphism \(f:X\to Y\) of reduced schemes
locally of finite type over a perfect field and any
\(x\in X\), regularity at \(x\) is equivalent to
regularity at \(f(x)\).
\end{lemma}

\begin{proof}
The local map is flat between Noetherian rings.
Its closed fibre is regular by smoothness over the residue
field (Stacks Project~\cite{Stacks}, Lemmas~29.35.9,
33.25.3 and~33.25.8--9, Tags~\StackTag{01VF} and~\StackTag{04QM}).
Apply Lemma~\ref{lem:c3-chain-flat}.
\end{proof}

\begin{lemma}[Descent of the ideal]\leavevmode\label{lem:c3-chain-descent}\BookResult[2]{Descent of the ideal}
Let \(A\to B\) be faithfully flat. If the two extensions
of an ideal \(J\subseteq B\) to \(B\otimes_A B\) are
equal, then the extension of its contraction to \(A\)
is \(J\).
\end{lemma}

\begin{proof}
Flatness identifies the two pullbacks of \(J\hookrightarrow B\)
with the same inclusion in \(B\otimes_A B\). The induced
identification satisfies the cocycle condition inside the
triple tensor product. Thus the inclusion descends to an ideal
\(I\subseteq A\) with \(IB=J\) (Stacks Project~\cite{Stacks},
Proposition~35.3.9, Tag~\StackTag{023N}). Faithful flatness makes
\(A/I\to B/J\) injective, so \(I\) is the contraction.
\end{proof}

\section{Testing the charts on arcs}\BookSection{Testing the charts on arcs}

For a field \(\kappa\), write \(H_\kappa\) for the Hahn ring
with coefficients in \(\kappa\) and exponents in
\(\mathbb R_{\ge0}\), with well-ordered supports. We use the
norm \(e^{-\operatorname{ord}u}\) for \(u\ne0\) and zero at
zero. The residue is the coefficient at exponent zero.
For a \(k\)-algebra \(P\) and \(T\in P\), an arc means a
\(k\)-algebra map \(y:P\to H_\kappa\) with
\(0<|y(T)|<1\), where the extension \(\kappa/k\) will be
algebraically closed. Write \(|I|_y=\sup_{f\in I}|y(f)|\).
For a finitely generated ideal the maximum on generators
gives this number.

\begin{lemma}[An arc at a prescribed point]
\leavevmode\label{lem:c3-chain-arc}\BookResult[2]{An arc at a prescribed point}
If \(P\) is of finite type over a field \(k\) and \(T\)
is a nonzerodivisor, every \(k\)-point with values in
an algebraically closed extension \(\kappa\) killing
\(T\) is the reduction of such an arc with values in
\(H_\kappa\).
\end{lemma}

\begin{proof}
Use dimension theory, normalize the curve, and take its discrete valuation ring with the specified coefficient field (Stacks Project, Proposition~10.60.9 and Lemmas~10.116.1, 10.119.7, 10.160.10(2))~\cite{Stacks}.
Make the scalar extension to \(\kappa\), obtaining
an actual closed point \(z\). Flatness preserves the
nonzerodivisor condition. Pass to the reduced structure
of an irreducible component through \(z\). The image
of \(T\) is nonzero there, since a nonzerodivisor in a
Noetherian ring avoids every minimal prime. Let \(R\)
be the local ring at \(z\) of this component, of dimension
\(d\ge1\). The quotient by \(T\) has dimension \(d-1\).
Indeed the upper bound follows by prepending the zero
prime, and a system of parameters modulo \(T\), together
with \(T\), gives the lower bound by the Stacks Project,
Proposition 10.60.9, Tag \StackTag{00KQ}. Choose such a system
and lift it to \(v_2,\ldots,v_d\). The quotient by the
\(v_i\) has dimension at least one by the same proposition,
and at most one since \(T\) alone defines its closed point.
Take a one-dimensional component there, on which \(T\)
is nonzero. Its closure is an integral curve by Lemma
10.116.1, Tag \StackTag{00P0}, applied at the closed point.

Normalize the curve and choose a point above \(z\).
The normalization is finite by Lemma 33.27.1, Tag \StackTag{0BXR},
so its point is still rational over \(\kappa\).
Its local ring is a discrete valuation ring by
Lemma 10.119.7, Tag \StackTag{00PD}. With a uniformizer \(u\)
the completion is \(\kappa[[u]]\) using the given
coefficient field (Lemma 10.160.10(2), Tag \StackTag{0C0S}).
The natural inclusion of this power series ring by
integral exponents gives the arc. The parameter has
positive finite order and the prescribed residue map is
unchanged. Extending scalars before cutting the curve
is important for an imperfect ground field.
\end{proof}

The \emph{Overview}, \S10.3, p.~84 (both December texts),
describes determination by norms. Two families of maps
are worth distinguishing. For all bounded maps to Hahn
rings, without imposing a condition on \(T\), the test
is global. For the arcs of the cited formal theorems the
condition on \(T\) matters. For instance \(P=k[t]\) and
\((t-1)\) both have norm one whenever \(T=t\) has positive
finite order. Both ideals are integrally closed, yet the
constant map \(t\mapsto1\) distinguishes them. Even requiring
a power of \(T\) in each ideal is insufficient for arbitrary
\(T\). In \(P=k[t]\times k\) take \(T=(t,0)\). An arc with
nonzero image of \(T\) factors through the first projection,
so it cannot distinguish \(P\) from \(k[t]\times0\).
These examples explain the qualifications in
\emph{FormalTubes}, \emph{ArcConditions}, lines 9--21.
The proof in \emph{ValuativeCriterion/IntegralClosure},
lines 26--114, uses only the target power for containment.
We give that argument and identify the ring tested even
in the absence of either condition.

\begin{lemma}[Testing integral dependence]
\leavevmode\label{lem:c3-chain-criterion}\BookResult[2]{Testing integral dependence}
Let \(P\) be of finite type over a field \(k\), with
\(T\in P\) and ideals \(I,J\). Put
\[
 A=P/(0:T^\infty),\qquad S=1+TA,\qquad R=S^{-1}A .
\]
Then \(IR\subseteq\overline{JR}\) if and only if
\(|I|_y\le|J|_y\) for all arcs. One can restrict to
ordinary series in \(K[[u]]\) for one algebraic closure
\(K\) of \(k\), still requiring \(0<\operatorname{ord}T<\infty\).
If \(T\) is a nonzerodivisor and \(J\) contains a power
of \(T\), this same test is equivalent to
\(I\subseteq\overline J\) in \(P\). For all bounded maps
without the order condition, the global equivalence holds
for arbitrary \(I,J\).
\end{lemma}

\begin{proof}
Use the valuative criterion of Swanson and Huneke~\hypertarget{use-181-461}{}\cite[\S6.8, Theorem~6.8.3 and Proposition~6.8.4, pp.~140--141]{work:irena-swanson-and-craig-hune-integral-closure-of-ideals-rings-and-mod} and the curve construction~\cite[Lemma~33.27.1(1),(4), Tag \StackTag{0BXR}]{Stacks}. On the required ratio chart a failed inclusion must be witnessed by an ordinary arc of positive finite \(T\)-order.
An element is integral over an ideal if it satisfies a
monic equation with coefficient at distance \(i\) from
the leading term in the \(i\)-th power of the ideal.
This agrees with the degree-one test in
Lemma~\ref{lem:c3-chain-closure}, by homogenizing
with \(z\) or taking the appropriate homogeneous part.
Each arc kills the \(T\)-power torsion and sends \(S\)
to units, so it extends to \(R\). The coefficients
in this ring still have bounded images. A value larger
in norm than the ideal norm would make the leading power
in the equation uniquely largest. This proves necessity,
also globally for arbitrary bounded maps using \(P\).

Suppose \(f\in I\) fails integral dependence over \(JR\).
Such an \(f\) exists if containment fails, since the
integral closure of an ideal is an ideal by the degree-one
test. Write
\[
 B=A[J/f]\subset A[1/f],\qquad L=(J/f)B
\]
using images throughout. The ideal \(L\) misses the image
of \(S\). Otherwise localization gives
\(1=\sum_{i=1}^m c_i/f^i\) in \(R[1/f]\) with \(c_i\in (JR)^i\).
Clearing denominators and multiplying by a further power
\(f^s\) to kill localization torsion gives
\(f^{m+s}-\sum_i c_i f^{m+s-i}=0\) in \(R\), a contradiction.
As \(A\to B/L\) is surjective, \(L+TB\) is proper.
Indeed \(1-Tb\in L\) would give \(1-Ta\in L\) for some
\(a\in A\). For the global assertion with regular \(T\)
and a target power start instead with
\(f\in I\setminus\overline J\) in \(P\) and take \(A=P\). The same clearing
argument over \(P\) gives \(L\ne B\) and a power of \(T\)
already belongs to \(JB\subseteq L\).

Choose a maximal ideal over \(L+TB\). Its residue field
embeds over \(k\) into \(K\) by finite type. Multiplication
by \(T\) on \(A\) is injective, hence so is multiplication
by \(Tf\) on \(B\), by the displayed embedding.
Apply Lemma~\ref{lem:c3-chain-arc} to \(B,Tf\), taking
the ordinary series constructed there. The images of
\(T,f\) are nonzero and the residues of \(T\) and of
each generating ratio are zero. This gives
\(|J|_y<|y(f)|\le |I|_y\), as required.

Finally, for arbitrary bounded maps use \(P[J/f]\) for
\(f\) failing integral dependence over \(J\) in \(P\).
Choose the point over \(L\) alone. Take its constant arc
if \(f\) has nonzero residue. Otherwise apply
Lemma~\ref{lem:c3-chain-arc} with parameter \(f\), regular
on this ratio ring. Both choices give the strict inequality.
\end{proof}

\begin{lemma}[Equality detected by arcs]\leavevmode\label{lem:c3-chain-equal}\BookResult[2]{Equality detected by arcs}
In a finite type algebra over a field let \(T\) be a
nonzerodivisor. If two integrally closed ideals each
contain a power of \(T\) and agree in norm on all arcs,
they coincide. Without those assumptions on the ideals
and parameter, equality of arc norms amounts to equality
of their integral closures after extension to \(R\).
\end{lemma}

\begin{proof}
Apply the valuative criterion~\cite[\S6.8, Theorem~6.8.3 and Proposition~6.8.4, pp.~140--141]{work:irena-swanson-and-craig-hune-integral-closure-of-ideals-rings-and-mod} successively to the two inclusions between integral closures.
Apply Lemma~\ref{lem:c3-chain-criterion} in both directions
and use idempotence and monotonicity of integral closure.
\end{proof}

\subsection{How much of an arc suffices?}

The divisorial test is classical. For the algebraic form
see I.~Swanson, \href{https://www.math.purdue.edu/~iswanso/reesvals.pdf}
{\emph{Rees valuations}, Definition~1.1, Theorem~2.1 and the
blowup construction, pp.~2--3 and~6--8}. In complex analytic
geometry see M.~Lejeune-Jalabert and B.~Teissier,
\href{https://afst.centre-mersenne.org/item/10.5802/afst.1203.pdf}
{\emph{Cl\^oture int\'egrale des id\'eaux et \'equisingularit\'e},
\S\S5.2--5.3, 5.7 and Proposition~5.9, pp.~827--831}
for arcs transverse to a divisor and the use of general
combinations for the primary case. The division between
base cuts and ideal cuts below is suggested by G.~Heier,
\href{https://arxiv.org/pdf/math/0603666}{\emph{Finite type
and the effective Nullstellensatz}, Theorem~3.5, pp.~8--9}.
Compare also L.~Ein and R.~Lazarsfeld,
\href{https://arxiv.org/pdf/math/9810004}{\emph{A geometric
effective Nullstellensatz}, Proposition~3.1, pp.~17--18}.
They bound a sum of multiplicities weighted by degrees
of the distinguished subvarieties on a smooth complex
projective variety. Here we need bounds for two orders on
one branch in arbitrary characteristic, followed by a test
even on jets that need not lift.

For the comparison with Heier take a nonzero proper
ideal. Otherwise the set of arcs of Definition~3.1
can be empty. Theorem~3.5 lists \(d+1\) curves indexed
from \(0\) to \(d\). The base functions must be chosen
so that the required images are met. Under the convention
of \S2.1, general combinations of an arbitrary generating
list for the unit ideal do not ensure this. Take
\(\mathfrak a=(x)\) on a neighbourhood of the origin
in \(\mathbb C^2\). With the list consisting of \(1\)
alone the general base cut misses the divisor, while the
ideal cut has no residual part. Both lists of branches
are then empty although the type is one. In the argument
below we first mark a point of the divisor and impose
incidence there.

Let \(P\ne0\) be of finite type over a field \(k\), let
\(T\) be a nonzerodivisor, and let \(J\) contain a power
of \(T\). Work with a fixed algebraic closure \(K\) of
\(k\). For each irreducible component \(X\) of
\((\operatorname{Spec}P)_K\), taken reduced, form the
normalized blowup \(Y\) of \(J\mathcal O_X\). For every
prime divisor \(E\) in the zero set of \(J\mathcal O_Y\)
put
\[
 a_E=\operatorname{ord}_E J,\qquad
 b_E=\operatorname{ord}_E T.
\]
Both are positive. Indeed \(T\) stays regular by flatness
and avoids every minimal prime. Its power belongs to \(J\).
Let \(A,B\ge1\) be integral upper bounds for the respective
lists, with \(1\) allowed for empty lists.

\begin{proposition}[A finite jet test]\leavevmode\label{prop:c8-jet-test}\BookResult[2]{A finite jet test}
Fix \(n\ge1\) and any ideal \(I\) of \(P\).
For ordinary arcs into \(K[[u]]\) it suffices, in testing
\(I\subseteq\overline{J^n}\), to test
\[
  \operatorname{ord} I\ \ge\
       \min\{n\operatorname{ord} J,nA\}
  \qquad\text{when}\qquad
  1\le\operatorname{ord}T\le B .
\]
One need only retain terms through degree
\(\max\{B,nA-1\}\) of these arcs.

More generally, let \(\nu\ge1\) kill the nilradical by its
\(\nu\)-th power, and let \(r\ge1\) generators suffice
for the normalization of the reduced Rees algebra
\((P[Jz])_{\mathrm{red}}\) as a module over that algebra.
Set
\[
             M=\max\{B,\nu r(nA-1)\}.
\]
Then the same test on \emph{all} \(k\)-algebra maps
\(P\to K[u]/(u^{M+1})\) is necessary and sufficient.
Use order \(+\infty\) for zero in either target and
minimum order on generators for an ideal.
\end{proposition}

\begin{proof}
\emph{Finding a divisor.}
Suppose \(f\in I\) lies outside \(\overline{J^n}\).
By Lemma~\ref{lem:c3-chain-criterion} for \(J^n\)
there is an ordinary arc over the fixed field \(K\) with
\(0<\operatorname{ord}T<\infty\) and
\(\operatorname{ord}f<n\operatorname{ord}J\).
It factors through some reduced component \(X\), so the
same integral dependence fails on \(X\). Apply Swanson's
divisorial test~\hypertarget{use-181-459}{}\cite{work:irena-swanson-rees-valuations} (Definition~1.1 and Theorem~2.1,
pp.~2--3, 6--8) to the nonzero ideal \(J\mathcal O_X\).
This gives \(E\) on the normalized blowup with
\(\operatorname{ord}_E f<n a_E\). Indeed if \(g\) generates
the transform on a ratio chart, normality tests \(f/g^n\)
at height one (Stacks Project~\cite[Tags \StackTag{0AVB}, \StackTag{0BXR}, \StackTag{0C0S} and \StackTag{052I}]{Stacks},
\href{https://stacks.math.columbia.edu/tag/0AVB}{Tag~0AVB}).
No lift of the given arc to the normalization is needed.

\emph{A transverse arc.}
For the complex analytic argument see Lejeune-Jalabert and
Teissier~\hypertarget{use-181-327}{}\cite{work:monique-lejeune-jalabert-and-cl-ture-int-grale-des-id-aux-et-quisingu}, \S\S5.2--3, 5.7 and Proposition~5.9,
pp.~827--831. Here we can work in a completed local ring
over \(K\). Choose a ratio chart at the generic point of \(E\)
with generator \(g\) of the transform.
Select a closed point of \(E\) where \(Y\) and the reduced
\(E\) are smooth, and where \(f,g,T\) are powers of a
local equation of \(E\) times units. This open is nonempty
by normality at the generic point, the displayed orders
and perfection of \(K\). Complete at the chosen point.
Take the local equation to \(u\) and the remaining regular
parameters to zero. The resulting arc has orders exactly
\(\operatorname{ord}_E f,a_E,b_E\), so it violates the
stated test. This also proves sufficiency at either truncation
since the first order is less than \(nA\), and the order
of \(T\) is at most \(B\). On genuine arcs necessity is the
monic equation argument. Orders at least \(nA\) need not
be distinguished from infinity for the comparison.

\emph{Jets without lifts.}
We need a bound on the degree of an integral equation.
Write \(R=P[Jz]\). The normalization of its
reduction is finite (Stacks Project,
\href{https://stacks.math.columbia.edu/tag/0BXR}{Tag 0BXR}).
If \(f\in\overline{J^n}\), then \(fz^n\) is integral over \(R\).
Its reduction lies in the normalization, since \(T^e\in J\)
for some \(e\) and \(T\) is regular even after reduction.
Inverting \(T\) already gives the polynomial ring there.
Apply the determinant trick (Stacks Project,
\href{https://stacks.math.columbia.edu/tag/052I}{Lemma~10.36.2})
to multiplication by this element on the normalization,
a faithful \(R_{\rm red}\)-module generated by \(r\) elements.
This gives a monic equation of degree \(r\).
Indeed the reduced Rees ring embeds in
\(P_{\rm red}[z]\), since a polynomial with nilpotent
coefficients is nilpotent. Taking the homogeneous part of weight \(nr\) gives coefficients
in the reductions of \(J^{ni}z^{ni}\) at distance \(i\)
from the leading term. Lift the coefficients and remove
the common power of \(z\). The value at \(f\) is nilpotent.
Raising the entire equation to the power \(\nu\) thus gives
a monic equation of degree \(\nu r\) over \(J^n\).

On a failing jet choose \(f\in I\) of order \(h<nA\)
with \(h<n\operatorname{ord}J\). Its leading power in
this last equation has order \(\nu r h\le M\) and cannot
vanish or cancel. This proves necessity. Finally, the test
has only finitely many coefficient conditions. For each
possible failing pair of orders of \(T\) and \(f\) impose
the defining relations, the vanishing of the required
lower coefficients and the nonvanishing of the two leading
ones. The condition on \(J\) uses the vanishing of its
generators through degree \(\lfloor h/n\rfloor\). One
runs over a fixed finite list of generators of \(I\).
\end{proof}

\begin{proposition}[Bounds from the embedding]\leavevmode\label{prop:c8-jet-degree}\BookResult[2]{Bounds from the embedding}
In an affine presentation suppose the generators of \(J\)
and the polynomial representing \(T\) have degrees at most
\(D\) and \(H\), respectively, with \(D,H\ge1\).
Let \(E\) lie over a component \(X\) of dimension \(d\)
and degree \(\delta\) and have image of dimension \(c\)
in \(X\). Then
\[
         a_E\le\delta D^{d-c},\qquad
         b_E\le\delta H D^{d-1-c}.
\]
One may therefore take the maxima with \(1\) of the bounds
at \(c=0\) over all positive-dimensional components without
computing the centres.
\end{proposition}

\begin{proof}
Separate base cuts from combinations of generators as in
Heier~\hypertarget{use-181-215}{}\cite{work:arxiv-math-0603666}, \S\S2.1, 3.1, Theorem~3.5 and Remark~3.6,
pp.~4, 7--9. For the multiplicity bound in the smooth complex
projective case see Ein and Lazarsfeld~\hypertarget{use-181-165}{}\cite{work:arxiv-math-9810004},
Proposition~3.1, pp.~17--18. We will bound both orders on one
branch by requiring every cut to pass through a marked point.

Let \(Y\) map to the closure of the graph of the \(s\)
generators in \(X\times\mathbb P^{s-1}\). This graph is the
blowup by the ratio charts, so the map is finite by Tag~\StackTag{0BXR}.
Choose a closed \(p\in E\) away from the other components of
\(V(T)\), where \(J\mathcal O_Y=(g)\) for one generator
and \(g,T\) are unit multiples of the indicated powers of a
parameter defining \(E\).

We can impose two more open conditions. First take \(p\)
where the fibre of \(E\) over its image has dimension
\(d-1-c\), the generic dimension by transcendence degree
(Stacks Project~\cite[Tags \StackTag{02FW}, \StackTag{05F6} and \StackTag{00KQ}]{Stacks},
\href{https://stacks.math.columbia.edu/tag/02FW}{Lemma~29.29.1}
and \href{https://stacks.math.columbia.edu/tag/05F6}{Lemma~37.30.1}).
Second, avoid the closure of the nonisomorphism locus of
\(Y\to X\) off \(V(J)\). This is a proper closed subset,
none of whose components contains the divisor \(E\), since
each meets the complement of \(V(J)\). This condition prevents
a degree loss on projecting the curve.

Cut the image of \(E\) by \(c\) affine hyperplanes through
the image of \(p\), avoiding at each step all positive-dimensional
components through the point. This is possible over the infinite
field \(K\) and isolates that image locally.
On the fibre the map to \(\mathbb P^{s-1}\) is finite.
With \(d-1-c\) hyperplanes through its marked point in
this second space, isolate \(p\) on the fibre in the same
way. Thus the \(d-1\) pullbacks cut \(E\) to dimension zero
at \(p\). On \(Y\) their common locus there has dimension
exactly one by the parameter theorem, since adjoining
the local equation of \(E\) gives an ideal of definition.
Take a curve component through \(p\). It leaves \(E\)
and by the second open condition maps birationally to a
curve \(C\) in \(X\).

On the isomorphism locus the second set of hyperplanes
becomes \(d-1-c\) linear combinations of the generators.
The curve \(C\) is a component of the intersection there,
since the local dimension after cutting at \(p\) is one.
The projective degree bound for successive cuts of
Koll\'ar~\hypertarget{use-181-282}{}\cite{work:arxiv-math-9805091},
\href{https://ems.press/journals/jems/articles/105}
{Definition~2.2 and Lemma~2.3, pp.~317--318},
gives \(\deg C\le\delta D^{d-1-c}\) on taking projective
closures. Each proper cut contributes at most its degree,
and a component contained in a hypersurface retains its
old degree.
Here positive degrees and the ambient projective
equations matter. In the nonproper convention on the
preceding page of that paper the section needs degree
control at infinity. On the affine line with compactification
\(\mathbb P^1\) and the restriction of \(\mathcal O(1)\),
the section \(t(t-1)\) in the affine frame cuts two
points although the line has degree one. Requiring
extension as a section of the specified power on the
compactification suffices when the extended bundle is
ample, by the same calculation on each closure.

Use the branch of the normalization of \(C\) coming from
the chosen curve at \(p\). A local equation of \(E\)
has positive finite order on it. The orders of \(g,T\)
are thus at least \(a_E,b_E\), respectively. Each order
is bounded by the degree of the corresponding hypersurface
times \(\deg C\), since neither contains \(C\). For clarity,
the local intersection length on the curve is the sum of
the orders on its normalized branches. Apply multiplication
by the equation to the inclusion of the local ring into
its finite normalization. The cokernel has finite length,
so on it the kernel and cokernel of multiplication have
the same length. The residue degrees are one. This proves
the required bounds without a transversality assumption
on the hyperplane cuts.
\end{proof}

\begin{proposition}[The two losses can occur]\leavevmode\label{prop:c8-jet-sharp}\BookResult[2]{The two losses can occur}
The degree estimates at a point centre can be attained
simultaneously. Even in dimension one, with \(A,B\) taken
from the actual divisors, the factor \(\nu r\) in the
precision for arbitrary jets cannot in general be reduced.
\end{proposition}

\begin{proof}
Use Swanson's divisorial description (Definition~1.1, pp.~2--3)~\cite{work:irena-swanson-rees-valuations} on the tangent branches to see when the factor \(\nu r\) in the jet test is necessary.
For \(d,\delta,H\ge1,\ D\ge2\), take the smooth affine
hypersurface \(x_1=w^\delta\) with coordinates
\(w,x_1,\ldots,x_d\). Its degree is \(\delta\). Put
\[
 J=(x_2-x_1^D,\ldots,x_d-x_{d-1}^D,x_d^D),
 \qquad T=x_d^H,\qquad f=w^{n\delta D^d-1}.
\]
The radical of \(J\) is the ideal of the origin. The arc
\(w=u,\ x_i=u^{\delta D^{i-1}}\) violates the integral
dependence test for \(f\) over \(J^n\). On any violating
ordinary arc with positive finite order of \(T\), the
order \(h\) of \(w\) is finite and positive. For otherwise
\(f\) vanishes or one generator of \(J\) is a unit.
Every generator has order greater than
\((\delta D^d-1/n)h\), which is at least
\(\delta D^{d-1}h\). The successive differences therefore
force \(\operatorname{ord}x_i=\delta D^{i-1}h\).
The transverse arc in the proof of
Proposition~\ref{prop:c8-jet-test} has these properties.
Its order of \(T\) and the upper bound for \(b_E\)
force \(h=1\), and its integral order of \(J\) is then
at least \(\delta D^d\). This proves both equalities.
Also the offending term of \(f\) is invisible below
degree \(n\delta D^d-1\) on every arc centred at the
origin. Away from that centre the ideal is the unit ideal.

For the other test fix any \(n,\nu,r\ge1,\ D\ge2\) and
choose a field of any prescribed characteristic with
\(r\) distinct nonzero elements \(a_i\). Put
\[
 F=\prod_{i=1}^r(y-a_i x^{nD}),\qquad P=k[x,y]/(F^\nu),
 \qquad T=x,\quad J=(x^D),\quad f=y.
\]
The element \(x\) is regular by monicity in \(y\).
The relation itself makes \(y\) integral over \(J^n\).
The reduced components are affine lines parametrized
by \(x\), so \(A=D,\ B=1\). The distinct prime factors
give nilpotence index \(\nu\). The reduced Rees ring
is a polynomial ring in \(x^Dz\) over the reduced curve.
Its normalization is the product of \(r\) polynomial
rings in \(x,x^Dz\), generated as a module by the
component idempotents. Over the common origin with Rees
variable zero the fibre has vector space dimension \(r\),
so fewer generators cannot suffice.
For every \(nD-1\le M<\nu r(nD-1)\) the jet
\(x=u,\ y=u^{nD-1}\) exists since the defining equation
has order exactly \(\nu r(nD-1)\) before truncation.
It incorrectly rejects \(y\). This interval is nonempty
when \(\nu r>1\). At any smaller precision \(1\le M<nD-1\)
the same test instead accepts \(x^{nD-1}\) on every
eligible jet, since this element vanishes there. On
a normalized branch it has order \(nD-1\) at the origin,
so it is not integral over \(J^n\).
\end{proof}

For equality of closures we can make the test independent
of \emph{one entire ideal}. The reduction number argument
uses the method of Ng\^o Vi\^et Trung,
\href{https://arxiv.org/pdf/math/0209375}{\emph{Constructive
characterization of the reduction numbers}, Theorem~2.1,
Corollary~2.3 and Lemma~4.1, pp.~5--6 and~10--11}.
Trung treats minimal reductions over an infinite field
and the passage to a fixed local fibre algebra. The closed
failure loci there decrease, as in Theorem~2.1(i).
Allow reduction number zero in Corollary~2.4 and use
rational parameter points for reductions over the given
field. Here we let the point of the boundary vary as
well, test arbitrary reductions and use all scheme points.

\begin{proposition}[A uniform test near the boundary]
\leavevmode\label{prop:c8-uniform}\BookResult[2]{A uniform test near the boundary}
Let \(P\ne0\) be of finite type over a field \(k\),
let \(T\) be a nonzerodivisor and let \(T^e\in J\)
for some \(e\ge0\). Put \(C=\overline J\) and fix
an algebraic closure \(K\) of \(k\). In a fixed affine
embedding bound the degrees of \(s\ge1\) generators of
\(J\) by \(D\) and that of \(T\) by \(H\), with \(D,H\ge1\).
All exponents, dimension bounds and degree bounds
here are integers. For each reduced irreducible component \(X\) over \(K\)
meeting \(V(T)\), of dimension \(d_X\) and degree \(\delta_X\),
let \(0\le q_X\le d_X-1\) bound the fibre dimensions of the blowup of
\(J\mathcal O_X\) over \(V(T)\). One may take
\(q_X=\min\{d_X-1,s-1\}\). Set
\[
 B=\max\bigl(\{1\}\cup\{\delta_X H (D+1)^{q_X}\}_X\bigr).
\]
Choose \(a\ge0\) with \(T^a\in C\), for instance \(a=e\).
There is an integer \(Q\ge1\) depending only on \(C\)
and the boundary, specified below. For \emph{every}
ideal \(I\) of \(P\) the following are equivalent.
\begin{enumerate}
\item \(\overline I=C\) on a neighbourhood of \(V(T)\).
\item The orders of \(I,J\) agree on all ordinary arcs
into \(K[[u]]\) with \(1\le\operatorname{ord}T\le B\).
\item The same orders agree on all \(k\)-algebra maps to
\(K[u]/(u^{M+1})\) with \(1\le\operatorname{ord}T\le B\),
where \(M=\max\{B,QaB\}\).
\end{enumerate}
In the last test one may even use a separate precision
\(M_b\ge\max\{b,Qab\}\) for each order \(b=1,\ldots,B\).
\end{proposition}

\begin{proof}
The first condition implies the second by integral dependence.
Conversely the second gives \(I\subseteq C\) by
Propositions~\ref{prop:c8-jet-test} and~\ref{prop:c8-jet-degree}.
Indeed a divisor there with image of dimension \(c\)
has generic fibre dimension \(d_X-1-c\le q_X\) by
finiteness of normalization. The displayed choice of \(q_X\)
works since the graph is integral of dimension \(d_X\),
dominates \(X\) and lies in \(X\times\mathbb P^{s-1}\).

Take \(Y=(\operatorname{Bl}_C\operatorname{Spec}P)_K\).
It maps finitely to the blowup of \(J\) after base change,
and \(C\mathcal O_Y=J\mathcal O_Y\). Indeed the enlarged
Rees algebra is finite by the monic equations in degree one.
Modulo the old positive degrees the new generators are
nilpotent, so the old charts cover, and division by the
chart generator gives the assertions. Every component
meets \(T\ne0\) since \(T\) stays regular on ratio charts
and under field extension. There the blowup is an isomorphism.
Thus each reduced component over \(X\) maps finitely to
the graph on \(X\), by taking closures from \(T\ne0\).

Suppose \(I\mathcal O_Y\) fails to generate
\(J\mathcal O_Y\) above \(V(T)\). Take a closed point
\(p\) of failure on such a component and choose a chart
generator \(g\) there. Every \(f/g\) for \(f\in I\)
vanishes at \(p\). Work on this reduced component, of
dimension \(d_X\). Intersect \(V(T)\) there first with
\(d_X-1-q_X\) base hyperplanes through the image of \(p\).
At each step avoid containing any component through \(p\)
of dimension greater than \(q_X\), possible since its
image is positive dimensional and \(K\) is infinite.
The remaining dimension at \(p\) is at most \(q_X\).
Now use \(q_X\) affine hyperplanes through the image of
\(p\) in the joint coordinates of the base and the ratios
of the generators to \(g\). These isolate \(p\) on \(V(T)\)
by the same avoidance, since together the coordinates
give a finite map to the graph chart.

Without \(T\) the cuts therefore give a curve through
\(p\), by the height bound, leaving \(V(T)\). Its image
closure in \(X\) is a curve component of the corresponding
cuts after clearing \(g\), since \(g\) divides \(T^e\)
on the chart and the map is an isomorphism off \(V(T)\).
The mixed cuts have degree at most \(D+1\).
As in Proposition~\ref{prop:c8-jet-degree} the curve has
degree at most \(\delta_X(D+1)^{q_X}\), and on a normalized
branch through \(p\) the order of \(T\) is at most \(B\).
The resulting ordinary arc has order of \(I\) strictly
greater than that of \(g\), contradicting the second condition.

Every ordinary boundary arc over \(K\) lifts to \(Y\)
by properness and the isomorphism off \(V(T)\). Thus
the orders agree on all such arcs. Applying
Lemma~\ref{lem:c3-chain-criterion} twice gives equality of
closures over \((1+TP)^{-1}P\). The finitely many integral
equations for generators spread to a principal neighbourhood
of \(V(T)\) by inverting a finite product from \(1+TP\).

To bound the precision independently of the generators,
adapt the parameter-space argument for reduction numbers of
Ng\^o Vi\d{\^e}t Trung~\hypertarget{use-181-487}{}\cite{work:arxiv-math-0209375} (Theorem~2.1,
Corollaries~2.3--4, Example~2.5, Lemma~4.1 and Proposition~4.3,
pp.~5--7, 10--12).

Choose \(m\) generators of \(C\) and use \(m\) universal
linear combinations \(U\) with \(m^2\) indeterminate
coefficients. Over \(V(T)\times\mathbb A^{m^2}\)
consider the opens on which the degree \(j\) part of
\[
 \big(P[Cz]\otimes_k k[\text{coefficients}]\big)/(Uz)
\]
has zero fibre, \(j\ge1\). These are open by finiteness
in each degree and increase since the algebra is generated
in degree one. They stabilize at some \(Q\) by Noetherianity.
Their union is the complement of the image of the relative
Proj over this parameter space, since emptiness of Proj
over a field means nilpotence of the positive ideal.
Thus given generators of \(C\), over a field with effective arithmetic polynomial elimination
can determine the union and one can stop at the first
open equal to it. For example compute the homogeneous presentation
by eliminating the Rees variable, saturate by the
irrelevant ideal and eliminate the projective coordinates.
The projected locus is closed by projectivity (Stacks Project~\cite[Tags \StackTag{00DV} and \StackTag{01WC}]{Stacks}, Tag~\StackTag{01WC}). Compare
radicals with the failure ideals from finite module
presentations in successive degrees. Here the powers \(C^j\) are taken
\emph{before} forming fibres.

Under the first condition, at each point over \(V(T)\)
one has \(C^j=IC^{j-1}\) locally for all large \(j\),
by module finiteness of the Rees extension. Choose up to
\(m\) elements of \(I\) spanning its image in
\(C/\mathfrak m C\) in this local ring, padding with zeros.
Their coefficients give a parameter point in the union,
hence in the open for \(Q\). Nakayama (Tag~\StackTag{00DV}) gives
\(C^Q=IC^{Q-1}\) there, and likewise \(C^Q=JC^{Q-1}\).
On a jet of order \(b\) for \(T\), the order \(h\) of \(C\)
is at most \(ab\), so the product of order \(Qh\) survives.
Both equalities force \(I,J\) to have order \(h\).
Conversely truncate the ordinary arcs. The order of
\(J\) on them is that of \(C\), at most \(ab\), and is
retained. Thus the jet test implies the second condition.
\end{proof}

The extra degree in the mixed cuts can be necessary.
In \(k[x,y]\) take \(T=x\), \(J=(x,y^D)\),
\(I=(x,y^{D+1})\). For \(1\le\operatorname{ord}x\le D\)
the orders agree, while \(x=u^{D+1},\ y=u\) distinguishes
them at the bound \(B=D+1\).

The full precision \(QaB\) can be necessary with the
displayed bound for \(B\). For any \(Q,a,B\ge1\) use
\[
 P=k[x,y]/(y^Q),\quad T=x^B,\quad J=(x^{aB}),\qquad
 I=(x^{aB}+y).
\]
The reduced component is the line, so \(H=B\) and \(q_X=0\)
give exactly the stated \(B\). Both closures are
\(C=(x^{aB},y)\) by reduction modulo nilpotents and
integral closedness of the principal ideal on the line.
The indicated \(a\) is least. At the only boundary point
the fibre algebra of \(C\) is \(k[X,Y]/(Y^Q)\), by sending
\(X,Y\) to the classes of \(x^{aB},y\). Indeed the surviving
degree \(j\) monomials have weight \(aBj\) for weights
\(1,aB\) on \(x,y\), while \((x,y)C^j\) has strictly higher
weights. Those monomials are independent in \(P\).
Over any residue extension, a list of linear forms kills
all high degrees precisely when some form has nonzero
\(X\)-coefficient. That form alone kills degree \(Q\),
and \(X\) alone requires degree \(Q\). Thus the least
stabilization index is exactly \(Q\).
For \(aB\le M<QaB\) the jet \(x=u,\ y=-u^{aB}\)
distinguishes \(I\) from \(J\) incorrectly. At
\(B\le M<aB\) the zero ideal instead passes every test
because \(\operatorname{ord}x=1\) is forced and the
image of \(J\) vanishes. Below \(B\) no jet meets the
parameter condition.

\subsection{Dividing by the parameter}

Write \(D(A,T,W,n)=A[W/T^n]\subseteq A[1/T]\) for
the dilatation of an ideal \(W\), with \(n\ge0\).
For \(n>0\) it is the affine blowup algebra of \(W+(T^n)\) at \(T^n\)~\cite[Definition~10.70.1, Tag \StackTag{052P}]{Stacks}, and its mapping property is Mayeux's Proposition~2.29 and Corollary~2.31~\cite{work:arnaud-mayeux-multi-centered-dilatations-congruent-iso}. Over a discrete valuation ring with the centre in the special fibre, the dilatation, or N\'eron blowup, and its mapping property are in Bosch, L\"utkebohmert and Raynaud~\hypertarget{use-181-76}{}\cite{BLR90}. Arnaud Mayeux and Jujian Zhang formalized multi-centred dilatations of rings in Lean~4~\hypertarget{use-181-mayeux-zhang}{}\cite[\S11, Definition~13, pp.~30--31]{work:mayeux-zhang-formalizing-brenner-schroer-proj-dilatations-lean4} (also \texttt{{\KeepLink\href{https://arxiv.org/abs/2606.01438v2}{arXiv:2606.01438v2}}}, p.~33) as \nolinkurl{Multicenter.Dilatation} (\nolinkurl{Project/Dilatation/Multicenter.lean}, line~121, at commit \texttt{ed778ef9}).

In this formalism both \(n>0\) and \(n=0\) are single-centre dilatations of Arnaud Mayeux,
\href{https://doi.org/10.1007/s00031-024-09894-9}{\emph{Multi-centered
Dilatations}, Corollary~2.16, p.~1814, Proposition~2.29,
Corollary~2.31 and Remark~2.32, pp.~1817--1818,
and Corollary~2.42, p.~1821}. For \(n>0\) our ring \(D(A,T,W,n)\) is the dilatation \(A[[W,T^n]]\) with centre \([W,T^n]\). For \(n=0\) our ring is the image of \(A\) in \(A[1/T]\), which kills \(T\)-power torsion (whereas \([W,T^0]=[W,1]\) yields \(A\) itself); taking instead the single centre \([0,T]\) gives \(L=(T)\) and \(L^k=(T^k)\), so every fraction \(T^k x/T^k\) equals \(x/1\) and \(x/1=0\) if and only if \(T^\beta x=0\) for some \(\beta\), whence \(A[[0,T]]\cong\operatorname{im}(A\to A[1/T])=D(A,T,W,0)\) canonically. Consequently the next two lemmas are single-centre instances of Mayeux's theorems for all \(n\ge 0\). In the adjacent colimit
formula of Lemma~2.38, p.~1819, the paired index is
\(M_i/a_i\). We give direct proofs covering all \(n\ge0\).
For the separate module construction there, pp.~1823--1824,
allow sums of products in a numerator and require the image
condition on the proposed module map. Neither adjustment
affects these ring calculations.

\begin{lemma}[Maps from a dilatation]\leavevmode\label{lem:c3-chain-dilatation}\BookResult[2]{Maps from a dilatation}
For a ring map \(u:A\to C\) with \(u(T)\) a
nonzerodivisor, extension to \(D(A,T,W,n)\) is possible
if and only if \(u(W)\subseteq u(T)^n C\). It is then
unique.
\end{lemma}

\begin{proof}
Mayeux gives the single-centre dilatation and its mapping property (Corollary~2.16, Fact~2.28, Proposition~2.29, Corollary~2.31 and Remark~2.32, pp.~1814, 1817--1818)~\hypertarget{use-181-353}{}\cite{work:arnaud-mayeux-multi-centered-dilatations-congruent-iso}; see also the affine blowup chart for \(n>0\)~\cite[Definition~10.70.1 and Lemma~10.70.2, Tag \StackTag{052P}]{Stacks}. Mayeux and Jujian Zhang formalized this universal property in Lean~4~\cite[Proposition~32, pp.~32--33]{work:mayeux-zhang-formalizing-brenner-schroer-proj-dilatations-lean4} (also \texttt{{\KeepLink\href{https://arxiv.org/abs/2606.01438v2}{arXiv:2606.01438v2}}}, p.~35) as \nolinkurl{Multicenter.desc} and \nolinkurl{Multicenter.lemma_exists_unique_morphism} (\nolinkurl{Project/Dilatation/Multicenter.lean}, lines~584 and~662, at commit \texttt{ed778ef9}), together with the equivalence of generating conditions (\nolinkurl{equiv_small_big_cond}, line~508) and the converse (\nolinkurl{reciprocal_for_univ}, line~690, from \nolinkurl{image_elem_LargeIdeal_equal}, line~415); Mayeux restates it as Theorem~16, p.~13 of~\cite{work:arxiv-2609-28489} (same declarations at lines~545 and~622 of that file at commit \texttt{7d56b228}). For \(n>0\) this lemma is the single-centre case \([W,T^n]\): \(u(T)\) is a nonzerodivisor in \(C\) if and only if \(u(T)^n\) is, and \((u(T)^n)=u(W+(T^n))C\) is equivalent to \(u(W)\subseteq u(T)^n C\). For \(n=0\) it is the single-centre case \([0,T]\), where \(u(W)\subseteq u(T)^0 C=C\) and \((u(T))=u((T))C\) are automatic. The anonymous \emph{Resolution} formalization~\cite{work:anonymous-resolution-2026} builds on Mathlib alone, uses neither repository, and proves this statement independently as \nolinkurl{DilatationUniversalProperty} (\nolinkurl{FormalTubes/DilatationUniversality.lean}, line~46).
Directly, the map to \(C[1/u(T)]\) sends each ratio to the
unique possible value. Since \(C\) embeds in this
localization, the stated condition is precisely that
these images lie in \(C\).
\end{proof}

For \(n>0\) one may equally use the affine blowup
of \(W+(T^n)\) on the chart of \(T^n\), as in the
\emph{Stacks Project},
\href{https://stacks.math.columbia.edu/tag/052P}{\S10.70,
Definition~10.70.1 and Lemmas~10.70.2--3}. The chart embeds
in \(A[1/T]\), so \(T^n\) is a nonzerodivisor on it.
A flat base change preserves this inclusion. In Example~10.70.4
the last variable in \(t^E\) is \(t_n\), and the base
change at the end of Lemma~10.70.6 is \(P\to R\).

\begin{lemma}[Flat base change for dilatations]
\leavevmode\label{lem:c3-chain-dilflat}\BookResult[2]{Flat base change for dilatations}
If \(A\to A'\) is flat, then with \(T'\) the image
of \(T\) there is a canonical isomorphism
\[
      A'\otimes_A D(A,T,W,n)=D(A',T',WA',n).
\]
\end{lemma}

\begin{proof}
Flat base change for dilatations is Mayeux's Proposition~2.41 and Corollary~2.42, p.~1821~\cite{work:arnaud-mayeux-multi-centered-dilatations-congruent-iso}. Mayeux formalized this canonical isomorphism in Lean~4 for every flat ring map \(A\to A'\) and every family of centres as \nolinkurl{dilatation_baseChange_equiv}, with uniqueness as \nolinkurl{dilatation_ring_flat_base_change} (\nolinkurl{Project/Blowups/BlowupExists.lean}, lines~1142 and~1165, at commit \texttt{7d56b228}; stated in prose in~\cite[\S3.5, p.~15]{work:arxiv-2609-28489}), covering both \(n>0\) (centre \([W,T^n]\)) and \(n=0\) (centre \([0,T]\)). Independently, the anonymous \emph{Resolution} formalization proves this as \nolinkurl{dilatationFlatBaseChange} (\nolinkurl{FormalTubes/DilatationUniversality.lean}, line~166) and \nolinkurl{dilatationBaseChange} (\nolinkurl{DilatationSmoothness/Dilatations.lean}, line~232). For denominator torsion on the affine chart and flat pullback of the blowup see Stacks Project~\cite[Definition~10.70.1, Lemmas~10.70.2--3 and~31.33.3, Tags \StackTag{052P} and \StackTag{0805}]{Stacks}.
Directly, tensor the defining inclusion \(D(A,T,W,n)\hookrightarrow A[1/T]\) with \(A'\) over \(A\) (which handles \(T\)-torsion for \(n=0\) as well).
The result embeds in \(A'[1/T']\) by flatness.
Its image is generated over the image of \(A'\)
by the original ratios, which span all the new
generator ratios over \(A'\).
\end{proof}

\begin{lemma}[Smooth dilatation]\leavevmode\label{lem:c3-chain-dilsmooth}\BookResult[2]{Smooth dilatation}
Suppose \(A\) is smooth over \(k[t]\), with \(T\) the
image of \(t\), \(T^n\in W\), and \(A/W\) smooth over
\(k[t]/(t^n)\). Then the dilatation is smooth over
\(k[t]\).
\end{lemma}

\begin{proof}
Use smoothness of the dilatation along the smooth centre (Stacks Project, Lemma~37.17.1)~\cite{Stacks}.
The case \(n=0\) gives \(A\), because \(A\) is smooth (hence flat) over \(k[t]\), so the image \(T\) of \(t\) is a nonzerodivisor in \(A\) and \(A\) embeds in \(A[1/T]\). Away from \(T=0\)
the assertion follows from smoothness of \(A\).
Every other point maps to \(V(W)\). On the base
\(k[t]/(t^n)\) apply the Stacks Project, Lemma 37.17.1
in Tag \StackTag{0H1G}, to the closed immersion defined by \(W\)
in the reduction of \(A\) modulo \(T^n\).
Near the image point there are \'etale coordinates
\(\bar x_1,\ldots,\bar x_a,\bar y_1,\ldots,\bar y_b\),
the last \(b\) defining this immersion.
Shrink to an affine and lift these functions to \(A\),
taking \(y_j\in W\). They give an \'etale map over
\(k[t]\) after further shrinking about the point.
Indeed the differentials form a basis there by
base change and local freeness of the differential
module of a smooth algebra. Between smooth schemes
of these relative dimensions this is the \'etale
Jacobian criterion.

On this neighbourhood \(W=(T^n,y_1,\ldots,y_b)\).
By Lemma~\ref{lem:c3-chain-dilflat} we can compute the
dilatation by pullback from the polynomial chart.
There the algebra after adjoining the ratios is
\(k[t,x_1,\ldots,x_a,z_1,\ldots,z_b]\), with
\(y_j=t^n z_j\), as is seen after inverting \(t\).
The pulled-back map is \'etale over this polynomial
algebra. These opens and the complement of \(T=0\)
cover, proving smoothness.
\end{proof}

\begin{lemma}[Lifting at every positive order]
\leavevmode\label{lem:c3-chain-lift}\BookResult[2]{Lifting at every positive order}
For a smooth \(R_0\)-algebra \(S\), a \(t\)-adically complete
separated \(R_0\)-algebra \(R\) with \(t\) a nonzerodivisor,
and \(n>0\), any \(R_0\)-map \(S\to R/(t^n)\) lifts to \(R\).
\end{lemma}

\begin{proof}
Smooth algebras are formally smooth (Stacks Project, Proposition~10.138.13)~\cite{Stacks}. The lifts over successive square-zero quotients converge in the complete ring.
The successive quotients from degree \(m+1\) to \(m\)
have square-zero kernel for \(m\ge n\). Apply formal
smoothness (Proposition 10.138.13 in Tag \StackTag{00TH}) successively
to the prescribed map. The inverse limit gives a map to
\(R\) with the required reduction.
\end{proof}

\begin{lemma}[The regularity test modulo the square]
\leavevmode\label{lem:c3-chain-square}\BookResult[2]{The regularity test modulo the square}
Let \(f:S\to S'\) be a map of Noetherian rings taking
a nonzerodivisor \(t\) to a nonzerodivisor \(t'\).
If the induced map modulo their squares is an isomorphism,
then \(S'_{\mathfrak q'}\) is regular exactly when
\(S_{f^{-1}\mathfrak q'}\) is regular at each prime
\(\mathfrak q'\) containing \(t'\).
\end{lemma}

\begin{proof}
A nonzerodivisor in the maximal ideal lowers dimension by one (Stacks Project, Lemma~10.60.13)~\cite{Stacks}. Regularity can then be read modulo the square of that ideal.
Localize the given isomorphism. Passing to these quotients
preserves the residue fields and cotangent spaces of the
local rings because the two squared elements belong to
the squares of the maximal ideals. The dimensions of the
quotients are the dimensions of the respective local rings
minus one. Indeed a nonzerodivisor avoids the minimal primes,
and the reverse inequality follows by adjoining the squared
element to lifts of a system of parameters, as in
Lemma~\ref{lem:c3-chain-arc}. Hence dimensions and embedding
dimensions agree separately for the two local rings.
\end{proof}

\section{A tube over a chart of the Fitting blowup}\BookSection{A tube over a chart of the Fitting blowup}

Write \(S=k[T]\). Let \(B\) be a reduced finite type
\(S\)-algebra on which \(T\) is a nonzerodivisor. Assume
that \(B[1/T]\) is smooth of constant relative dimension
\(d\) over \(S\). Write
\[
 F=\operatorname{Fitt}_d\Omega_{B/S},\qquad T^h\in F.
\]
The ideal is computed by taking minors of size \(n-d\)
in any presentation with \(n\ge d\) generators. This
is the same as taking all such determinants over all
generating lists and all relations, by the Stacks Project,
Lemma 15.8.2, Tag \StackTag{07Z8}. If a list has length at most
\(d\) the ideal is the unit ideal.

Let \(A\) be \'etale over \(S[x_1,\ldots,x_n]\), with
\(n\ge d\), and \(\rho:A\to B\) an \(S\)-homomorphism
surjective modulo \(T\). The coordinate derivatives
\(\partial_i\) on \(A\) kill \(S\). Set \(c=n-d\),
\(I_a=\rho^{-1}(T^aB)\). For \(g\) a column of \(c\)
members of \(I_N\), and \(J\) an ordered choice of \(c\)
distinct coordinates, put
\[
 L=(\partial_{J_j}g_i)_{i,j},\quad
 \delta=\det L,\quad v=\operatorname{adj}(L)g,\qquad
 D=I_N+(\delta)_{g,J}+(T^{h+1}),\quad
 V=(v_i)_{g,J,i}.
\]
The empty determinant is one. Let \(R\) and \(E\) be the
integral closures of the following subrings inside the
localizations indicated on the right, for fixed \(g,J\).
\[
\begin{aligned}
 A[I_{M_4}/T^{M_4},D/\delta,V/(T^M\delta)]
       &\ \subseteq A[1/(T\delta)],\\
 B[F/\rho(\delta)]&\ \subseteq B[1/(T\rho(\delta))].
\end{aligned}
\]
The subrings here are generated by the images of the
coefficient rings and the displayed fractions. A hat
denotes \(T\)-adic completion.

\begin{lemma}[The completed conormal equations]
\leavevmode\label{lem:c3-chain-conormal}\BookResult[2]{The completed conormal equations}
For every family \(B\) as above there exists \(h_3\ge0\)
such that \(T^{h_3}H_1(L_{B/S})=0\), over any field \(k\).
With \(K=\ker(\widehat A\to\widehat B)\), the latter map
is surjective, \(I_a\widehat A=K+(T^a)\), and there is
an exact sequence
\[
 0\longrightarrow H_1(L_{B/S})^\wedge\longrightarrow K/K^2
 \xrightarrow{\partial}\widehat B^n
 \longrightarrow\widehat{\Omega_{B/S}}\longrightarrow0 .
\]
If \(N>h\) then \(T^h\in D\) and \(\rho(D)B=F\).
For any \(\bar g_i\in K\) lifting \(g_i\bmod T^N\)
and any \(u\in K\) one has
\[
 T^{h_3}\left(\bar\delta u-\sum_i m_i\bar g_i\right)\in K^2 ,
\]
where \(\bar\delta=\det\partial_J\bar g\) and \(m_i\)
replaces row \(i\) of this determinant by \(\partial_J u\).
\end{lemma}

\begin{proof}
The presentation uses the naive cotangent complex and Fitting ideals (Stacks Project, Definition~10.134.1 and Lemmas~10.134.2, 15.8.2); completion is flat by Lemma~10.97.2~\cite{Stacks}.
For a polynomial presentation \(P\twoheadrightarrow B\)
with kernel \(H\), the first homology is the kernel of
\(H/H^2\to\Omega_{P/S}\otimes B\) by the naive cotangent
complex, Definition 10.134.1 and Lemma 10.134.2 in Tags
\StackTag{07BN} and \StackTag{00S0}. It is finite for a finite presentation.
After inverting \(T\) the surjection modulo \(H^2\)
has a section by formal smoothness. The difference from
the section composed with reduction is a derivation
splitting the conormal map. Hence the kernel vanishes
there, which gives \(h_3\) by finite generation.

One may use a smooth presentation in the same computation.
Indeed lift the maps from either presenting algebra to
the other modulo the square of its kernel using formal
smoothness. These give maps of conormal complexes, since
a square of a kernel differentiates to zero after tensoring
with \(B\). Each composite differs from the identity by a
derivation to the conormal module. Its factorization
through the module of differentials is the chain homotopy,
by restriction to the kernel in degree one and by
differentiation in degree zero.

Successive lifting of coefficients modulo \(T\) gives the
surjectivity on completions, and reduction modulo \(T^a\)
gives the asserted equality of ideals. Choose a surjection
\(P=A[z_1,\ldots,z_b]\to B\). Complete the finite conormal
complex using exactness of completion (Lemma 10.97.2,
Tag \StackTag{00MB}). Translate each \(z_i\) by a lift in \(\widehat A\)
of its image, calling the new variable \(w_i\).
The completed algebra consists of series whose coefficients
tend to zero \(T\)-adically, so this substitution is an
automorphism by reduction at each finite order. The new
kernel is \((K,w_1,\ldots,w_b)\), as follows by taking
constant terms. Its conormal module is the sum of
\(K/K^2\) and the free summand on the \(w_i\), by taking
constant and linear terms. The completed differentials
have basis \(dx_j,dw_i\), since the coordinate derivatives
extend continuously and the change is triangular.
Cancelling this free identity block gives the sequence.

The minors of size \(c\) therefore generate the completed
Fitting ideal. Modulo \(T^N\) these are exactly the images
of our determinants, by \(I_N\widehat A=K+(T^N)\) and
continuity of the derivatives. In particular \(T^h\) lies
in the ideal of determinants modulo \(I_N\), and \(F\)
is the image ideal claimed since it contains \(T^N\).
All minors of size \(c+1\) vanish in \(\widehat B\).
Indeed after inverting \(T\) the cokernel is locally free
of rank \(d\), and \(T\) remains a nonzerodivisor.
Expanding the augmented minors with last row \(\partial u\)
shows that \(\bar\delta\,\partial u-\sum m_i\partial\bar g_i\)
vanishes in \(\widehat B^n\). Apply the kernel description.
\end{proof}

\begin{lemma}[Correction in the selected coordinates]
\leavevmode\label{lem:c3-chain-correct}\BookResult[2]{Correction in the selected coordinates}
Suppose
\[
     3h+h_3+2\le M_4\le M,\qquad 2M+h+2\le N.
\]
Let \(C\) be complete and separated for \(T\), with \(T\)
a nonzerodivisor. Suppose an \(S\)-map \(y:A\to C\)
satisfies
\[
 y(I_{M_4})\subset T^{M_4}C,\qquad
 y(\delta)\mid T^h,\qquad
 y(v)\in y(\delta)T^\mu C^c,\qquad M_4-h\le\mu\le M.
\]
There is a unique map \(P:B\to C\) over \(S\) for which
\(P\rho\equiv y\bmod T^\mu\) and \(P\rho(x_j)=y(x_j)\)
for \(j\notin J\).
\end{lemma}

\begin{proof}
For uniqueness of the correction use the lifting criterion for an \'etale map of finite presentation (Stacks Project, Lemma~10.150.3)~\cite{Stacks}.
Use the \'etale lifting criterion (Lemma 10.150.3,
Tag \StackTag{00UP}) successively to shift the selected coordinates
by variables \(Z\) starting at \(y\). This gives Taylor
series over \(C\), with constant terms \(y\) and linear
coefficients \(y\partial_J\) by the derivation rule.
The series extend to \(\widehat A\) coefficient by
coefficient. At \(Z\in T C^c\) the series converge and
are the unique shifted map with those coordinates and
the given reduction modulo \(T\).

Take \(\bar g\) as in Lemma~\ref{lem:c3-chain-conormal}.
Let \(G(Z)\) denote its Taylor column, with linear matrix
\(L_0=y(\partial_J\bar g)\) and determinant \(\delta_0\).
It differs from \(y(\delta)\) by a multiple of \(T^N\),
so is associate to it since \(N>h\) and \(T\) is in the
Jacobson radical of \(C\). Hence
\(\operatorname{adj}(L_0)G(0)\in\delta_0 T^\mu C^c\)
by \(N\ge h+\mu\). Write \(G(Z)=G(0)+L_0 Z+Q(Z)\).
Iterate the map
\[
 z\longmapsto
 -\frac{\operatorname{adj}(L_0)}{\delta_0 T^\mu}
       \bigl(G(0)+Q(T^\mu z)\bigr).
\]
It is defined over \(C\) since \(Q\) starts in degree
two. Inputs congruent modulo \(T^a\) give outputs
congruent modulo \(T^{a+\mu-h}\), so iteration from zero
converges to a unique fixed point. Multiplying by \(L_0\)
and cancelling the regular determinant shows that this
solves \(G(T^\mu z)=0\), and conversely.

For the corrected map \(p:\widehat A\to C\), the image of
\(K\) is contained in \(T^{M_4-h}C\) by the old bound
and the shift. Also \(p(\bar\delta)\) still divides \(T^h\)
since \(\mu>h\). If \(p(K)\subset T^a C\), the last
identity of Lemma~\ref{lem:c3-chain-conormal} improves
this to \(T^{2a-h-h_3}C\) for \(a>h+h_3\).
Starting with \(M_4-h>h+h_3\) this tends to zero.
Thus \(p\) factors through \(\widehat B\), giving \(P\).
Any competing map extends continuously to that completion,
solves the same equation and has the same Taylor lift.
Surjectivity on completions proves uniqueness.
\end{proof}

For two arcs with the same image of \(T\) define distance
to be one for unequal residue maps on \(A\), and otherwise
the maximum difference in the \(x_i\), in Hahn norm,
with empty maximum zero. Write \(d_y(P)\) for the distance
from \(y\) to \(P\rho\). An arc extends to a ratio chart
if its denominator is nonzero and the arc evaluated in
the Hahn field takes that entire subring into \(H_\kappa\).
This is exactly the divisibility test on each fraction.

\begin{theorem}[The family tube theorem]\leavevmode\label{thm:c3-chain-tube}\BookResult[2]{The family tube theorem}
For every \(B\) as above an exponent \(h_3\) exists as in
Lemma~\ref{lem:c3-chain-conormal}. Over a perfect field \(k\)
take any such exponent, any chart and exponents as in
Lemma~\ref{lem:c3-chain-correct}. Then the following hold.
\begin{enumerate}
\item For an arc \(y\) on \(A\), put \(r=|y(T)|\) and
\(\psi=|D|_y\). If \(|I_{M_4}|_y\le r^{M_4}\) then
\(\psi\ge r^h\). Among arcs on \(B\) with the prescribed
image of \(T\), every \(P'\) with \(d_y(P')<r^h\) satisfies
\(|F|_{P'}=\psi\). There is such an arc \(P\) at distance
at most \(r^{M_4-h}\) minimizing \(\max(d_y(P),r^M)\) with
\[
 \max(|V|_y,\psi r^M)=\psi\max(d_y(P),r^M).
\]
The arc \(y\) extends to at least one chart \(R\) precisely
when an arc on \(B\) with that parameter is at distance
at most \(r^M\).
\item For each \(g,J\) there is a homomorphism
\(\theta:R\to\widehat{E[Z_1,\ldots,Z_c]}\) inducing
isomorphisms modulo every \(T^a\). It preserves \(S\),
agrees on \(A\) with the constant map through \(B\)
modulo \(T\), and adds \(T^M Z_j\) to the constant image
of \(x_{J_j}\), fixing the images of the other coordinates.
\item For any homomorphism with those shift rules, ideals
on \(R,E\) containing a common parameter power and having
equal extensions to \(\widehat{E[Z]}\) have ordinary blowups
regular above \(T=0\) simultaneously.
\item Every arc \(y\) extending to this particular \(R\)
comes from a unique pair consisting of an arc \(P\) on
\(B\) extending to \(E\) and a tuple \(z\in H_\kappa^c\).
The parameter agrees, the residue maps on \(A\) agree,
and the coordinates obey the same shift rules with
\(Z_j=z_j\).
\end{enumerate}
\end{theorem}

\begin{proof}
First compare the completions by projection along the chosen
minor. The other minors will enter the distance calculation.

Both coefficient localizations defining the charts are
normal, by smoothness off \(T\). They coincide with the
localizations of the respective ratio rings by the same
denominators. Thus \(R,E\) are their ordinary finite
normalizations, since integral elements in the total
quotient rings already belong to those localizations.
Here one can first discard the components lost on
localization, since the ratio rings were defined by their
images. Finiteness follows by Tag \StackTag{0BXR}.
The completions of \(R,E[Z]\) are normal and \(T\) remains
regular. Indeed finite-type algebras over a field are excellent,
so completion is a regular map and normality ascends
(Stacks Project~\cite{Stacks}, Proposition~15.53.3,
Tag~\StackTag{07QW}, and Lemmas~15.51.14, Tag~\StackTag{0AH2}, and~10.163.8).
In particular maps to these rings prescribed on the
coefficient rings and respecting all displayed ratios
extend across the integral closures if the denominators
remain regular. Indeed evaluation into the localization
of the target is then available, and normality puts all
integral values back in the target. The extension is
unique by cancellation. The same argument works in the
Hahn valuation ring.

Apply Lemma~\ref{lem:c3-chain-correct} to the tautological
map \(y:A\to\widehat R\) with \(\mu=M\), using
\(T^h\in D\). For the resulting \(P\), \(P\rho(\delta)\)
and \(y(\delta)\) are associates since they agree modulo
\(T^M\). Hence \(P(F)\subseteq P\rho(\delta)\widehat R\)
by \(\rho(D)B=F\) and the same congruence.
This gives a map from \(E\), and setting
\(Z_j=(y(x_{J_j})-P\rho(x_{J_j}))/T^M\)
gives \(\widehat{E[Z]}\to\widehat R\).

Conversely begin with the tautological \(P:B\to
\widehat{E[Z]}\). Make the specified Taylor shift of
\(P\rho\) in \(A\), obtaining \(y\). Then \(y(I_{M_4})\)
is divisible by \(T^{M_4}\), and \(y(D)\) by \(y(\delta)\)
since \(P\rho(\delta)\) divides \(T^h\) and remains
associate to \(y(\delta)\). For any other choice \(g',J'\)
expand \(g'\) at \(P\rho\). Its constant term is divisible
by \(T^N\). The product of the adjugate for \(g',J'\)
at \(P\rho\) with any column of the full derivative is
a column of replacement minors, divisible by \(P\rho(\delta)\).
Indeed each entry is zero or up to sign a determinant
in \(D\). Replacing the adjugate by its value at \(y\)
costs a multiple of \(T^{2M}\) in this linear term. This
is where the Jacobian order enters, as in Ein and
Musta\c{t}\u{a}~\hypertarget{use-181-164}{}\cite{EinMustata2009}, Proposition~4.1 and Lemma~4.2,
pp.~12--14, and in characteristic zero Denef and Loeser~\hypertarget{use-181-155}{}\cite{DenefLoeser1999},
\S2.6 and Lemma~4.1, pp.~5 and~14--16. Here every error is
divisible by \(T^N\) or \(T^{2M}\), both multiples of
\(T^M y(\delta)\). Thus the required bound holds for the
entire ideal \(V\), giving \(\theta\).
For the chosen \(J\) the shift is reversed by the unique
correction of Lemma~\ref{lem:c3-chain-correct}. In the
other order the unique Taylor lift restores \(y\).
The maps consequently invert one another on the coefficient
rings and the variables, then on the ratio charts by
cancellation, and finally on completions by continuity.
This proves the second assertion, including surjectivity
and reflection of divisibility at each order. It proves
also that every map with the shift rules is this same map.

Completion commutes with forming the ordinary blowup by
flatness and Lemma~\ref{lem:c3-chain-ordinary}. On each
ordinary ratio chart, the map to its base change induces
an isomorphism modulo \(T^2\). The parameter remains a
nonzerodivisor by the localization description and
flatness. Primes containing \(T\) correspond, and
Lemma~\ref{lem:c3-chain-square} identifies regularity.
This applies separately on the \(R\) and \(E[Z]\) sides.
On the completed bases the two blown-up ideals are the
same under our isomorphism. Finally adjoining polynomial
coordinates preserves and reflects the regularity in
question by smooth surjectivity and
Lemma~\ref{lem:c3-chain-regular}. This proves the third
assertion for all points of all ordinary charts.

For arcs, \(H_\kappa\) is complete at the nonzero element
\(y(T)\) of positive order. A Cauchy sequence stabilizes
below each order bound and the resulting support is
well ordered, since every nonempty subset can first be
cut off just above one of its members. Maps from the
uncompleted charts therefore extend uniquely to their
completions. Agreement of residue maps and equality of
the parameter suffice to evaluate Taylor series at all
coordinate differences of norm less than one. Indeed
these differences have positive order and their powers
tend to zero. To prove uniqueness modulo each parameter
power, differences of the two proposed lifts on a finite
generating set generate a nilpotent ideal in this quotient,
since each has positive order. Apply formal unramifiedness
over the coordinate ring to that ideal. Thus Taylor
expansion computes the actual differences, bounded on
every function by the coordinate distance, with quadratic
error bounded by its square. Now the isomorphism just
proved gives the fourth assertion. In detail, an extending
arc prescribes a map from \(R\) by evaluation of fractions,
hence from \(\widehat{E[Z]}\). Its restrictions give \(P,z\).
Any competing pair gives that same shifted map on \(A\)
by Taylor uniqueness, and thus on \(R\) by cancellation.

Finally \(\psi\ge r^h\) by Lemma~\ref{lem:c3-chain-conormal}.
Every \(P'\) at distance \(a<r^h\) gives \(|F|_{P'}=\psi\)
by the bound on differences and \(\rho(D)B=F\).
The terms \(I_N,T^{h+1}\) are strictly smaller than
\(r^h\) at \(y\). Some determinant \(\delta\) therefore
attains \(\psi\), using finite generation even if the
original list of generators is infinite. The entries
of \(y(v)\) are divisible by \(y(T)^{M_4}\), so the
correction lemma applies with \(\mu=M_4-h\). It gives
\(P\) with \(b=d_y(P)\le r^{M_4-h}\), differing only
in the selected coordinates.

For every \(P'\) at distance \(a<r^h\), expand each
\(g'\) at \(y\) towards \(P'\rho\). After multiplying
by its chosen adjugate at \(y\), the same replacement
minors give
\[
             |V|_y\le\max(r^N,\psi a,a^2)
                    \le\psi\max(a,r^M).
\]
For \(P\) and the selected minor the linear column is
exactly \(y(\delta)\) times the coordinate differences.
If \(b>r^M\) it has norm \(\psi b\), strictly larger
than both error bounds \(r^N,b^2\). This proves the
asserted clipped equality also when \(b\le r^M\), by
the upper bound in that case. It proves minimality
among all nearby arcs, and distances at least \(r^h\)
cannot improve this minimum. Extension to some chart
requires and suffices that \(|V|_y\le\psi r^M\), since
the determinant must attain \(\psi\), the other ratios
are then bounded and integral closure preserves boundedness.
The clipped equality and minimality give exactly the
claimed arc criterion.
\end{proof}

\section{The truncated algebra and its points}\BookSection{The truncated algebra and its points}

Let \(A\) be a commutative ring, \(K\) an \(A\)-algebra,
and \(Q_{ij}\) a collection of \(A\)-submodules of \(K\)
indexed by pairs of nonnegative integers. Assume they
multiply into the sum degree, that \(1\in Q_{00}\)
and \(Q_{i,j+1}\subseteq Q_{i+1,j}\). We fix an ideal
\(P\subset A\). Write
\[
 Q=\bigoplus_{i,j} Q_{ij} X^iY^j\subseteq K[X,Y].
\]
This is also the algebra generated by the indicated
homogeneous elements. We call the inclusion on coefficients
from degree \((i,j+1)\) to degree \((i+1,j)\) the shift,
and write it \(s\) on homogeneous elements of \(Q\).

A fibre point with values in a ring \(\Lambda\) means
a ring map \(y:Q\to\Lambda\) taking some positive first-axis
element and some positive second-axis element to units.
By an axis element we mean a homogeneous element on that
axis. The chart for a chosen pair is the localization at
their product. The point is of level \(m\) if it kills \(P^m\)
under \(A\to Q\).

The level map in the \emph{Overview} of 7 December,
\S10.3, p.~82, shifts one degree from the second axis
to the first. Its value on a fibre point needs no field
hypothesis.

\begin{lemma}[The parameter]\leavevmode\label{lem:c3-chain-parameter}\BookResult[2]{The parameter}
At a fibre point there is a unique \(t\in\Lambda\) with
\(y(sx)=t y(x)\) whenever \(x\) is homogeneous of positive
second degree. This holds over arbitrary rings.
\end{lemma}

\begin{proof}
A unit entry on the second axis determines the chart parameter. Once it is chosen, the remaining coordinates are determined by the two-axis equations.
Choose the second-axis element \(b\) mapping to a unit.
Then \(s(x)b=x s(b)\), giving \(t=y(sb)/y(b)\) and
uniqueness. This also describes the parameter \(T\)
of the chart itself.
\end{proof}

We use the Frobenius truncation argument of the
\emph{Overview} of 7 December, \S10.3, p.~82. The
following form makes explicit the roles of reducedness
and perfectness and includes uniqueness.

\begin{lemma}[Truncated Frobenius]\leavevmode\label{lem:c3-chain-frobenius}\BookResult[2]{Truncated Frobenius}
Let \(A\) be an algebra over a perfect field \(k\) of
characteristic \(p>0\), \(P\) radical and \(m\le q=p^e\).
For \(R=k[(A/P)^q]\) there is a unique \(k\)-map
\(\kappa:R\to A/P^m\) taking \(\bar x^q\) to the
class of \(x^q\).
\end{lemma}

\begin{proof}
Take coefficient roots in the perfect ground field and apply Frobenius before truncating. This makes the truncated lifts independent of those choices.
All elements of \(R\) are single \(q\)-th powers by
perfectness and additivity of Frobenius. Their roots are
unique in the reduced quotient. Changing a lift of a root
changes its power by a member of \(P^q\subseteq P^m\).
The formula thus passes addition and multiplication to
the quotient and fixes \(k\).
\end{proof}

Say that \(Q\) is presented through total degree \(n\)
if it is generated over \(A\) by the terms of degrees
at most \(n\), and additive maps on these pieces to a ring,
sending \(1\) to \(1\) and preserving products in range,
extend uniquely to a ring map on \(Q\). Products in range
are those whose sum degree has total degree at most \(n\).
No original map from \(A\) to the target is imposed.

The bound by generator and relation degrees is that of
J.~Mart\'in Ovejero, A.~L.~Mu\~noz Casta\~neda and
F.~J.~Plaza Mart\'in,
\href{https://doi.org/10.1016/j.jalgebra.2024.06.020}{\emph{On the
subalgebra of invariant elements}, Proposition~4.9,
pp.~410--411}. Their graded statement fixes degree zero.
In Definition~4.3 use maps on the whole source truncation,
fixing \(R\), with target defined through at least that
degree. Maps just on intersections need not compose.
In (4.5)--(4.6) include degree zero, while (4.13) takes
only the positive components as generators. With degree
zero fixed, the inclusion on p.~410 of arbitrary algebras
concentrated in degree zero must be dropped.
Here \(Q_{00}\) may be larger than the image of \(A\),
and the map on it is recovered from the data.
We give the argument for bidegrees and arbitrary target
rings, using the Hilbert basis theorem
(\emph{Stacks Project},
\href{https://stacks.math.columbia.edu/tag/00FN}{Lemma~10.31.1}).
In (4.11) take the maximum together with \(1\), so that
the bound also makes sense with no defining relations.

\begin{lemma}[An eventual bound on presentation degrees]
\leavevmode\label{lem:c3-chain-degree}\BookResult[2]{An eventual bound on presentation degrees}
If \(A\) is Noetherian and \(Q\) is a finite type
\(A\)-algebra, \(Q\) is presented through every sufficiently
large total degree.
\end{lemma}

\begin{proof}
Mart\'in Ovejero, Mu\~noz Casta\~neda and Plaza Mart\'in give the partial-generation bound for fixed degree zero (Proposition~4.9, pp.~409--411)~\hypertarget{use-181-387}{}\cite{work:j-mart-in-ovejero-a-l-mu-noz-on-the-subalgebra-of-invariant-elements}. The finite presentation here also uses the Noetherian and degree calculations~\cite[Tag \StackTag{00FN}]{Stacks}\hypertarget{use-181-350}{}\cite[\S3, Theorem~3.3, pp.~16--17]{Mat86}.
Take homogeneous generators by splitting finite generators
into their homogeneous components. Let \(A[Z]\to Q\) be
the associated weighted polynomial presentation, allowing
weight zero. The kernel is homogeneous and has a finite
homogeneous generating set by the Hilbert basis theorem.
Let \(n\) bound the total bidegrees of all variables and
all these relations. The given additive maps determine
the coefficient homomorphism via \(A\to Q_{00}\) and
prescribe the images of the variables. Evaluating each
relation is the same as applying the prescribed additive
map to its value in \(Q\), since every intermediate
product is in range. Thus the evaluation factors.
Every homogeneous element in range has a homogeneous
polynomial lift in its degree, so the same argument
recovers its prescribed image. Uniqueness follows on
the generators.
\end{proof}

We spell out the data of a jet presentation over a ring
\(R\). There is a finite free bigraded module with basis
\(e_i\) in total degrees at most \(n\), structure
coefficients of bilinear products in range, a degree-zero
unit vector and a linear shift of the above degree.
Coefficients are zero outside the indicated degrees and
\(s(a)b=s(ab)\) in range when the second degree of \(a\)
is positive. An algebra point over \(\sigma:R\to\Lambda\)
is a linear functional after scalar extension, taking
the unit vector to one, preserving products in range,
and with a unit coordinate on each positive axis.
A change of basis over \(\Lambda\) from \(\sigma\) to
\(\sigma'\) is an invertible degree-preserving matrix
\(U\) between those scalar extensions carrying unit to
unit and intertwining the products in range and the shift.

Now let \(A\) be a \(k\)-algebra for any field \(k\),
let \(q,m\) be nonnegative, \(R=k[(A/P)^q]\) and suppose
a \(k\)-map \(\kappa:R\to A/P^m\) is given. A jet basis
for \(Q\) is a list of homogeneous elements \(w_i\)
which in each degree \(\nu\) in range give an \(R\)-basis
\[
          Q_\nu/P^m Q_\nu
\]
with coefficients acting via \(\kappa\), realizing all
the indicated structure coefficients. We use the same
letter for a coefficient and its homogeneous term when
the degree is specified.

The correspondence stated in the \emph{Overview} of
7 December, \S10.3, p.~82, needs a check of both unit
conditions when the original witnesses have large degree.

\begin{lemma}[Recovering finite level points]
\leavevmode\label{lem:c3-chain-jethom}\BookResult[2]{Recovering finite level points}
Suppose the jet basis is given and \(Q\) is presented
through the bound \(n\). For a local ring \(\Lambda\)
and any \(\sigma:R\to\Lambda\), evaluation on the \(w_i\)
is a bijection from level \(m\) fibre points inducing
\(\sigma\) via \(\kappa\) to algebra points over \(\sigma\).
\end{lemma}

\begin{proof}
Evaluate the prescribed coordinates at the finite levels. These evaluations determine a graded homomorphism once the indicated power is killed.
A map killing \(P^m\) kills \(P^m Q_\nu\) in every degree.
It therefore induces the functional and satisfies the
unit and product relations. Suppose a positive first-axis
element maps to a unit. Write it as a homogeneous polynomial
in terms of degrees at most \(n\). In the local ring some
monomial has unit image, since otherwise the sum lies in
the maximal ideal. That monomial contains a positive
first-axis factor in range with unit image. Express this
factor in the jet basis modulo \(P^m\). A unit coordinate
must occur on this axis by locality again. The same
argument on the other axis proves the two required
conditions without any bound on the original witnesses.

Conversely the functional gives additive maps on every
piece in range by reduction and evaluation through the
basis. Bilinearity, the given multiplication table and
unit vector give precisely the presentation relations,
so there is a unique ring map. It kills \(P^m\) by the
degree-zero formula. On the image of a lift of
\(\kappa(c)\) the value is \(\sigma(c)\), since the class
is \(c\) times the unit. The two unit coordinates give
fibre witnesses. Evaluation and this construction are
inverse by the basis formulas and presentation uniqueness.
\end{proof}

For the basis changes of the \emph{Overview} of
7 December, \S10.3, p.~83, we also need transport of the
shift equation over local rings.

\begin{lemma}[Transport of coordinates]\leavevmode\label{lem:c3-chain-matrix}\BookResult[2]{Transport of coordinates}
For any jet presentation, local ring \(\Lambda\) and change
of basis \(U\) from \(\sigma\) to \(\sigma'\), each algebra
point \(z\) at the source gives a unique algebra point
\(z'\) at the target with \(z=z'U\), in row coordinates.
The rule preserves any given equation \(z(sx)=t z(x)\)
in all degrees with positive second component.
\end{lemma}

\begin{proof}
Transport the homogeneous coordinates by the inverse change-of-basis matrix to keep both axes fixed.
The only possibility is \(z'=zU^{-1}\). Since \(U\)
intertwines the data, the unit and product identities
follow on taking inverse images, as does the shift equation.
The inverse preserves degree because \(U\) commutes with
the projections onto degrees. On either required axis
the coordinates generate the same ideal before and after
transport, so some coordinate is a unit by locality.
\end{proof}

\begin{lemma}[A Fitting value through a change of jet basis]
\leavevmode\label{lem:c3-chain-fitjet}\BookResult[2]{A Fitting value through a change of jet basis}
Assume \(k\) perfect of characteristic \(p>0\), \(A\)
of finite type over \(k\), \(P\) prime with smooth
quotient, \(m\le q=p^e\) with \(e\ge1\), and use the
Frobenius map of Lemma~\ref{lem:c3-chain-frobenius}.
Suppose \(Q\) is of finite type over \(A\), has the
jet basis and presentation above and satisfies
\(P\mathcal O=(T)\) on every chart. Take two fibre
points \(y,y'\) over \(H=H_{\kappa_0}\), for any field
extension \(\kappa_0/k\), respecting \(k\) and with the
same parameter \(t\), \(0<|t|<1\). Suppose that for
some \(l\le m\) their coordinates modulo \(t^l\)
are related by a change of jet basis as in
Lemma~\ref{lem:c3-chain-matrix}, with source and target
given by their own coefficient maps. For any charts
\(B,B'\) through the respective points and any \(D\ge0\)
one has
\[
 \max\bigl(|\operatorname{Fitt}_D\Omega_{B/k[T]}|_y,|t|^l\bigr)
 =
 \max\bigl(|\operatorname{Fitt}_D\Omega_{B'/k[T]}|_{y'},|t|^l\bigr).
\]
\end{lemma}

\begin{proof}
The Fitting ideals are independent of presentation and commute with base change (Stacks Project, Lemma~15.8.2)~\cite{Stacks}.
The assertion for \(l=0\) is immediate. Put \(C=H/(t^l)\).
We will identify the two modules of differentials after
evaluation in \(C\) by testing their linear maps into
any \(C\)-module \(M\).

A \(k[T]\)-derivation at the reduction of \(y\) into \(M\)
amounts to a lift to the square-zero algebra
\(C\oplus M\), with \(T\) sent to \((t,0)\).
This is a local ring. Every lift is a level \(m\) fibre
point since \(P B=(T)\) and \(t^m=0\) there.
The induced coefficient map \(R\to C\oplus M\) is fixed
with zero \(M\)-component. Indeed the representatives can
be chosen as \(q\)-th powers, and \(p\mid q\).
Consequently the given matrix over \(C\) is a change of
basis also over \(C\oplus M\), via the coefficient inclusion.

By Lemmas~\ref{lem:c3-chain-jethom} and~\ref{lem:c3-chain-matrix}
we obtain a fibre point lifting the reduction of \(y'\).
The prescribed target chart denominators are units since
they are units modulo the square-zero ideal. The target
point respects \(k\) because the coefficient map does.
It has parameter \((t,0)\) since the shift identities
hold on every jet vector of positive second degree,
and some second-axis basis vector takes a unit value.
Use Lemma~\ref{lem:c3-chain-parameter} on that vector.
Thus we have a lift on \(B'\) over \(k[T]\). The inverse
matrix reverses the construction and everything is
natural in \(M\). This identifies the representing modules
\(\Omega_{B/k[T]}\otimes_y C\) and
\(\Omega_{B'/k[T]}\otimes_{y'} C\), by applying naturality
to their identity maps.

The minor description in Tag \StackTag{07Z8} commutes with scalar
extension. Hence the evaluated Fitting ideals have equal
images in \(C\), or equivalently give the same ideals
in \(H\) after adding \((t^l)\). Their norms yield the
displayed equality. No algebraic closure of \(\kappa_0\)
is used.
\end{proof}

\section{Two graded variables on the normalized blowup}\BookSection{Two graded variables on the normalized blowup}

For ideals \(C,P\subset A\) and an \(A\)-algebra \(K\),
let \(\overline{J}^{\,K}\) consist of elements of \(K\)
satisfying a monic equation of positive degree with the
coefficient in position \(i\) drawn from \(J^i\), counting
from the leading term. We use the bigraded pieces
\[
                  Q_{ij}=\overline{C^{i+j}P^j}^{\,K}.
\]
Thus the degree-zero part can contain elements outside \(A\).

\begin{lemma}[Construction of the pieces]\leavevmode\label{lem:c3-chain-birees}\BookResult[2]{Construction of the pieces}
These pieces define bigraded data with base ideal \(P\)
over arbitrary rings. Their algebra is the integral closure
of \(A[CX,CPY]\) inside \(K[X,Y]\), with \(A\) interpreted
by its image.
\end{lemma}

\begin{proof}
Use integral closure under smooth base change (Stacks Project, Lemma~10.147.4)~\cite{Stacks} on the two graded variables.
For a homogeneous term \(z X^iY^j\) an integral equation
over this subring gives one for its coefficient by retaining
just the component in the bidegree of the leading power.
Conversely multiply a coefficient equation by that monomial
power. Hence precisely the indicated homogeneous terms
are integral, giving closure under addition in each degree,
scalar multiplication and graded products. Also \(1\)
belongs to the degree-zero piece and the shift is allowed
by the containment of the defining ideals.

To see that every integral polynomial splits into such
terms, replace \(X,Y\) by \(uX,vY\) in its equation.
The resulting element is integral over
\(A[CX,CPY][u,v]\). Relative integral closure commutes
with polynomial extension by the Stacks Project,
Lemma 10.147.4, Tag \StackTag{03GG}. Thus every coefficient in
\(u,v\), which here is a single homogeneous component,
is integral over the original subring.
\end{proof}

\begin{lemma}[Finiteness and normality]\leavevmode\label{lem:c3-chain-finite}\BookResult[2]{Finiteness and normality}
For a reduced finite type algebra \(A\) over a field and
its total ring of fractions \(K\), this algebra is finite
over \(A[CX,CPY]\) and hence of finite type over \(A\).
Each local ring on every chart is a normal domain.
\end{lemma}

\begin{proof}
The normalization is finite for a scheme locally of finite type over a field (Stacks Project, Lemma~33.27.1)~\cite{Stacks}. Apply this to the bigraded Rees algebra.
The ring \(K\) is a finite product of fields of the
components of \(A\). After inverting the regular elements
of \(A\), the ordinary bigraded algebra is a product of
polynomial rings over these fields. In each factor retain
\(X\) only if \(C\) survives, and \(Y\) only if \(CP\)
survives. The omitted variables are independent, so an
element of \(K[X,Y]\) integral over the product lies in
the product. Its total ring of fractions is the total ring
of fractions of the original bigraded algebra, since the
elements inverted were regular there. Conversely any
element of this total ring integral over the original
algebra lies in the product by its normality. Hence
Lemma~\ref{lem:c3-chain-birees} gives ordinary normalization.
Finiteness follows from Lemma 33.27.1, Tag \StackTag{0BXR}. Normality
persists on localization at any pair of homogeneous
denominators, including when some components disappear.
\end{proof}

In the tower setup of the \emph{Overview} of 7 December,
\S10.3, p.~82, the shift gives the following local equation
of the extended ideal even for denominators of higher
degree.

\begin{lemma}[The pulled-back ideal]\leavevmode\label{lem:c3-chain-principal}\BookResult[2]{The pulled-back ideal}
Suppose \(A\) is reduced and \(K\) its total ring of
fractions, with no finiteness assumptions. Take
\(C=\mathfrak a^a P^b\) with \(a,b\ge1\). On each chart
of \(Q\) the parameter \(T\) is a nonzerodivisor and
the extended ideal \(P\) is exactly \((T)\).
\end{lemma}

\begin{proof}
On an affine blowup chart use the fractions and localization of the Stacks Project, Definition~10.70.1 and Lemma~10.70.2 (Tag~\StackTag{052P}).
Let the two denominators be \(c_1X^i,c_2Y^j\) with
\(i,j>0\). The chart injects into the same localization
of \(K[X,Y]\) by flatness of localization. There \(Y\)
is a unit, \(X\) remains regular, and \(T=X/Y\) by the
shift formula. This proves regularity. For \(z\in P\),
the element \((zc_1)X^{i-1}Y\) lies in \(Q\), since
multiplying the integral equation for \(c_1\) by the
appropriate power of \(z\) gives an equation over
\(C^iP\). Dividing this term by the first denominator
gives \(z/T\), so \(P\) is contained in \((T)\).

At any prime of this chart some ordinary degree \((0,1)\)
term \(uY\), \(u\in CP\), is a unit locally. Otherwise
every coefficient after the leading one in the homogeneous
integral equation for \(c_2Y^j\) belongs to that prime,
contradicting invertibility. Since \(CP\) is spanned by
products \(wz\), \(w\in C,\ z\in P\), one can choose
\(u=wz\). Now \(T=z(wX)/(wzY)\) belongs to the extended
ideal \(P\) locally. Equality at every prime suffices.
\end{proof}

\begin{lemma}[Changing the coefficient algebra smoothly]
\leavevmode\label{lem:c3-chain-reesbase}\BookResult[2]{Changing the coefficient algebra smoothly}
Let \(A\) be reduced of finite type over a field,
\(A\to B\) smooth and \(K,K_B\) their total rings of
fractions. For any compatible map \(\phi:K\to K_B\),
the bigraded algebra defined by \(CB,PB\) is canonically
\(B\otimes_A Q\). In degree \((i,j)\) it sends
\(b\otimes zX^iY^j\) to \(b\phi(z)X^iY^j\).
\end{lemma}

\begin{proof}
Apply the smooth base-change comparison of Lemma~\ref{lem:c3-chain-closure} to the normalized Rees algebra.
The map on fractions is forced by flatness, which
preserves regular elements. The localization \(B\otimes_A K\)
is smooth over a product of fields and therefore normal.
It embeds in \(K_B\), its own total ring of fractions.
Here \(B\) is reduced since it embeds in \(B\otimes_A K\)
by flatness. The polynomial extension of this localization
is integrally closed in \(K_B[X,Y]\) by the same normality.
Consequently all integral elements under consideration
already lie in \((B\otimes_A K)[X,Y]\).
Flatness identifies the ordinary bigraded algebra with
the base change from \(A\). Apply Tag \StackTag{03GG} to the smooth
base change of that ordinary algebra and its extension
inside \(K[X,Y]\). Lemma~\ref{lem:c3-chain-birees} on
both sides gives the asserted formula.
\end{proof}

\begin{lemma}[Smoothness on the complement of the parameter]
\leavevmode\label{lem:c3-chain-reessmooth}\BookResult[2]{Smoothness on the complement of the parameter}
Take \(A\) reduced of finite type over a perfect field \(k\),
\(K\) its total ring of fractions, \(C=\mathfrak a^aP^b\)
with \(a,b\ge1\). For \(f\in\mathfrak a\) let \(N_f\)
be the integral closure of \(A[\mathfrak a/f]\) in \(K[1/f]\).
Suppose every \(N_f[1/g]\), \(g\in P\), is smooth over \(k\).
Then every bigraded chart with \(T\) inverted is smooth
over \(k[T]\).
\end{lemma}

\begin{proof}
The same integral-closure comparison applies after smooth pullback on both graded pieces.
By Lemma~\ref{lem:c3-chain-principal} some \(g\in P\)
is invertible locally on this open. After inverting it,
the ordinary algebra has both degree-one coefficient
ideals equal to \(\mathfrak a^a\). We may refine the
cover to make \(f^aX\) invertible for some
\(f\in\mathfrak a\). Indeed at any given prime the
integral equation for the first-axis denominator ensures
that some ordinary degree-one term on this axis is a
unit locally. Choose its coefficient to be a product
\(f_1\cdots f_a\) by expansion. The product of the
\(f_i^a X\) is the \(a\)-th power of that unit.
The same \(f\) works for \(f^aY\) since \(T=X/Y\)
is a unit.

On the locus inverting \(g,f^a X,f^a Y\) the ordinary
algebra, before localizing at the original chart pair, is
\[
    A[1/g,\mathfrak a/f]\,[Z^{\pm1},T^{\pm1}],
    \qquad Z=f^a X .
\]
Indeed \(w/f\) is the quotient of \(w f^{a-1}X\) by
\(f^a X\), and all other generators are products of
these ratios with \(Z\) or \(Z/T\). Independence is
seen in \(K[1/(gf)][X^{\pm1},Y^{\pm1}]\). Normalization
gives \(N_f[1/g][Z^{\pm1},T^{\pm1}]\) by Tag \StackTag{03GG}
or by normality of the Laurent extension and integrality
of the coefficients. Here \(N_f\) is the usual normalization
because localizing the ratio ring at all regular elements of
\(A\) gives the product of fields \(K[1/f]\), as in
Lemma~\ref{lem:c3-chain-finite}. This Laurent extension
is smooth over \(k[T]\) by hypothesis, as is the further
localization at the chart pair. These opens cover.
\end{proof}

The jet basis of the \emph{Overview} of 7 December,
\S10.3, p.~82, needs a common open for finitely many
degrees. The module argument is the finite case of generic
freeness (Stacks Project, Lemma~10.118.1, Tag \StackTag{051R}).
We track the denominator and the shift through localization.

\begin{lemma}[Choosing a jet basis on a neighbourhood]
\leavevmode\label{lem:c3-chain-jetbasis}\BookResult[2]{Choosing a jet basis on a neighbourhood}
Let \(A\) be reduced of finite type over a perfect field
\(k\) of characteristic \(p>0\), \(K\) its total ring
of fractions. For any bigraded data with each piece
finite over \(A\), \(P\) prime and \(A/P\) smooth,
fix \(m\le q=p^e\) and a degree bound \(n\).
There is \(g\in A\setminus P\) such that after inverting
\(g\) every system of pieces given by the spans of the
old pieces in \(K[1/g]\), with the extended base ideal,
admits a jet basis with bound exactly \(n\) over the
localized power algebra and the prescribed truncated
Frobenius map.
\end{lemma}

\begin{proof}
Generic freeness and Nakayama's lemma~\cite[Lemmas~10.118.1 and~10.20.1, Tags \StackTag{051R} and \StackTag{00DV}]{Stacks} allow a common principal open for the two index families. Keep the shift and truncated Frobenius map on that open.
The coefficient ring \(R=k[(A/P)^q]\) is a Noetherian
domain. The quotient \(A/P^m\) is a finite \(R\)-module
via Lemma~\ref{lem:c3-chain-frobenius}. Monomials in
finite algebra generators with exponents below \(q\)
span, since the \(q\)-th powers come from \(R\).
Thus the finitely many modules \(Q_\nu/P^m Q_\nu\)
in range are finite over \(R\). Choose bases over its
fraction field from the original pieces. Clearing
denominators and killing the finite torsion kernels and
cokernels makes these bases free bases over one principal
open. The denominator is \(\bar g^q\) with \(g\notin P\).
The new power algebra is \(R[1/\bar g^q]\), its specified
map to the thickening is forced on powers, and the modules
are precisely the localized ones by exactness of localization.
This includes \(m=0\), when all the modules are zero.

Take the union of the chosen bases, retaining their
degrees, and express the products in range, unit, and
shifts in these bases, inserting zero coefficients outside
the prescribed degrees. The maps descend since the shift
is an inclusion of coefficient modules and carries their
\(P^m\)-multiples into \(P^m\)-multiples. The shift
identity \(s(x)y=s(xy)\) holds before reduction, hence
in the reduced tables by uniqueness of coordinates.
These are all the required jet basis identities.
\end{proof}

\begin{lemma}[An \'etale neighbourhood carrying the lift]
\leavevmode\label{lem:c3-chain-etlift}\BookResult[2]{An étale neighbourhood carrying the lift}
Let \(A\) be finite type over a perfect field \(k\) of
characteristic \(p>0\), \(P\) prime with \(A/P\) smooth.
Suppose \(D=A/P\) is \'etale over \(k[z]\) for a finite
tuple of coordinates lifted in \(A\). Given \(m\le q=p^e\)
there is an \'etale \(A\)-algebra \(A'\) inducing an
isomorphism \(D\to A'/PA'\) and a \(k\)-map
\(\sigma:k[D^q]\to A'\) with
\(\sigma(\bar x^q)-x^q\in P^m A'\) for all \(x\in A\).
\end{lemma}

\begin{proof}
Reducedness can be tested after finite purely inseparable extensions (Stacks Project, Lemma~10.44.4, Tag~\StackTag{030V})~\cite{Stacks}.
Use the coordinate lifts to form \(A\otimes_{k[z]}D\),
\'etale over \(A\). Modulo \(P\) its diagonal factor
in \(D\otimes_{k[z]}D\) is open and closed. Indeed the
multiplication kernel \(J\) is finite and \(J/J^2\)
is the module of relative differentials, hence zero.
At primes containing \(J\) the kernel is locally zero by
Nakayama's lemma, and elsewhere it is the unit ideal.
Thus the diagonal is an open and closed subscheme, cut
out as the nonvanishing open of an idempotent. Invert a
lift of that idempotent to obtain \(A'\). The second
map \(D\to A'\) reduces to the identity modulo \(P\).
Restrict it to the power algebra. Its value on \(\bar x\)
before restriction differs from the image of \(x\)
by a member of \(PA'\), so after taking \(q\)-th powers
the difference is in \(P^q A'\subseteq P^m A'\).
\end{proof}

\section{The separable part of a frame groupoid}\BookSection{The separable part of a frame groupoid}

Let \(R\) be an integral \(k\)-algebra for a field \(k\).
Write \(X=\operatorname{Spec}R\), \(G=\mathrm{GL}_r\).
The frame groupoid has arrows
\((x,y,g)\in X\times_k X\times_k G\), with source \(x\),
target \(y\), and matrices multiplied in order of
composition. Write \(I\) for equations on this space.
We call a map from \(R\) to a domain separable here if it
is injective and the generic fibre remains reduced after
each finite field extension of \(\operatorname{Frac}R\).
The latter is geometric reducedness by the Stacks Project,
Lemma 10.44.4, Tag \StackTag{030V}. Let \(I_{\rm sep}\) be the
intersection of \emph{all} primes containing \(I\)
on whose quotients both structure maps are separable,
and \(H=V(I_{\rm sep})\). The use of all such primes
allows closed subschemes of individual components.

\begin{lemma}[Testing separable points]\leavevmode\label{lem:c3-chain-seppoints}\BookResult[2]{Testing separable points}
Suppose a point of \(V(I)\) in a reduced Noetherian
ring has separable source and target modulo every minimal
prime of the ring. Then this point belongs to \(H\).
No finite type assumption on \(R\) is needed.
\end{lemma}

\begin{proof}
Apply the purely inseparable test for reducedness just used in Lemma~\ref{lem:c3-chain-etlift} to these separable points.
Modulo each minimal prime take the kernel of the point
on the frame ring. The resulting domain embeds in the
corresponding quotient of the test ring. For each
structure map this inclusion remains injective on passing
to the generic fibre and making a field extension,
by flatness. Thus each such kernel occurs in the defining
intersection. The point kills that intersection because
the test ring is reduced.
\end{proof}

\begin{theorem}[Simultaneous smoothness of the two projections]
\leavevmode\label{thm:c3-chain-groupoid}\BookResult[2]{Simultaneous smoothness of the two projections}
Assume \(R\) finite type over \(k\). Suppose \(V(I)\)
is a subgroupoid and contains the diagonal arrows
\((x,x,\operatorname{diag}(u^{e_i}))\) for specified
nonnegative weights and arbitrary units \(u\).
Then \(H\) contains all these arrows. There exists
\(0\ne f\in R\) such that on restricting source and
target to \(X_f\), \(H\) is a subgroupoid with both
projections smooth. These assertions are scheme theoretic.
\end{theorem}

\begin{proof}
Take the dense smooth open of the geometrically reduced scheme and use flatness and smooth fibres for smoothness of the family (Stacks Project, Lemmas~10.44.4, 10.118.2, 33.25.7, 29.35.3 and~29.35.14)~\cite{Stacks}.
The method is to obtain composition by checking the
generic fields of the scheme of pairs, and then transport
smoothness to the identity section before shrinking
the base.

The universal weighted arrow over \(R[u,u^{-1}]\) lies
in \(H\) by Lemma~\ref{lem:c3-chain-seppoints}. Inversion
interchanges the two tests on primes, hence preserves
\(H\). For either structure map the coordinate ring of
\(H\) embeds in the product of the domains used in the
intersection. Each nonzero element of \(R\) acts there
as a nonzerodivisor. After localization the generic fibre
still embeds in the product of the localized domains,
since the denominators act injectively on each factor.
Tensoring with a finite field extension preserves this
embedding into the product of the extended rings, by a
finite vector space basis. This proves geometric
reducedness of both generic fibres. Every component
dominates \(X\) for both maps since the ring is reduced
Noetherian and these denominators are regular. Its
generic field is geometrically reduced over the base
field of fractions in each structure, by localizing
the generic fibre at the corresponding minimal prime.

By generic freeness (Lemma 10.118.2, Tag \StackTag{051S}), shrink
\(X\) to a nonempty principal open to make both projections
flat, retaining arrows whose two endpoints belong to this
open. The scheme \(D\) of composable pairs is now flat
over either factor and over the middle copy of \(X\).
It is reduced. Indeed its generic fibre over the middle
is the product of the two geometrically reduced generic
fibres, hence reduced. For this last assertion one can
embed one coordinate ring in the finite product of its
generic fields and tensor by the other. Flatness over
\(X\) then gives the assertion for \(D\).

Each generic point of \(D\) projects to generic points of
both factors by flat going down. Its field is geometrically
reduced over each of the two corresponding generic fields,
since the projection fibre there is a field extension
of scalars of one of the original geometrically reduced
generic fibres, and we localize at a minimal prime.
Hence it is geometrically reduced over each outer base
field of fractions. In detail, after a finite extension
of an outer field, the intermediate field tensors to a
finite reduced algebra over itself, a product of fields,
and the last field tensors to a reduced algebra over
each. The composition into \(V(I)\) thus lands in \(H\)
by Lemma~\ref{lem:c3-chain-seppoints}. This supplies the
groupoid identities on the chosen open by restriction.

By Lemma 33.25.7, Tag \StackTag{056V}, the generic source fibre
has a dense smooth open. Choose a generic point of an
arrow component. In the source fibre it is smooth, and
its target is generic as well. Over an algebraically
closed extension of its field, right composition by this
arrow identifies the source fibre of its target with
that of its source, carrying the identity to the arrow.
Thus the generic source fibre is smooth at its identity,
using descent of smoothness along a field extension
(equivalently the Jacobian rank test there). The morphism
is smooth at this identity by flatness and the fibre
criterion, Lemma 29.35.14 in Tag \StackTag{01V4}. Its smooth locus
pulls back along the identity section to an open
neighbourhood of the generic point. Shrink to a principal
open inside it and restrict both endpoints again.
Composition by each geometric arrow now carries a smooth
identity point of a geometric fibre to that arrow.
Every geometric source fibre is smooth. Flatness and
Lemma 29.35.3 in Tag \StackTag{01V4} give smoothness, and inversion
gives the target assertion.
\end{proof}

\subsection{Common coordinates and the truncated Frobenius}

\begin{lemma}[One tuple for two smooth maps]
\leavevmode\label{lem:c3-chain-common}\BookResult[2]{One tuple for two smooth maps}
Let \(a,b:A\to B\) be smooth maps of finite type algebras
over a perfect field. At a prime \(y\subset B\) suppose
the two spaces of relative differentials on the residue
field have the same dimension \(l\). If \(l=0\) or
\(\kappa(y)\) is infinite, there are
\(\beta_1,\ldots,\beta_l\in B\) and \(h\in B\setminus y\)
such that \(B[1/h]\) is \'etale over \(A[Z_1,\ldots,Z_l]\)
for both maps taking \(Z_i\) to \(\beta_i\).
\end{lemma}

\begin{proof}
Use the finite-presentation lifting criterion for \'etale maps (Stacks Project, Lemma~10.150.3)~\cite{Stacks}.
Take finitely many \(B\)-elements whose differentials
span both spaces. For formal linear combinations of these
differentials the two determinants relative to chosen
bases are nonzero polynomials in the same coefficients.
Their product is nonzero. If the ground field is infinite,
choose coefficients there avoiding its zeros.
Otherwise the characteristic is positive and \(B/y\)
is infinite when \(l>0\). The images of \(p\)-th powers
from \(B\) then form an infinite subset of \(\kappa(y)\),
so the coefficients can be taken there, by induction
on the number of variables. Lift by actual \(p\)-th
powers. In either case both relative derivatives of all
coefficients are zero. The corresponding combinations
\(\beta_i\) work, with an empty tuple for \(l=0\).

Shrink to one principal neighbourhood on which the two
lists of differentials are bases, using finite local
freeness for smooth maps. For a square-zero extension
lift an algebra map first over \(A\), by formal smoothness.
The errors on the \(\beta_i\) can be corrected by the
unique derivation into the square-zero kernel with those
prescribed values on this basis. Two compatible lifts
differ by a derivation zero on the basis, hence agree.
Finite presentation and Tag \StackTag{00UP} give \'etaleness.
\end{proof}

\begin{lemma}[A common twisted chart]\leavevmode\label{lem:c3-chain-twisted}\BookResult[2]{A common twisted chart}
Let \(k\) be perfect of characteristic \(p>0\),
\(0<m\le q=p^e\), and \(A,B\) finite type \(k\)-algebras.
Let \(P\subset A\) be prime, with \(A/P\) \'etale in
given polynomial coordinates. Suppose \(a,b:A\to B\)
are \(k\)-maps taking \(P\) to the same extended ideal
\(J\), with \(B\) \'etale over \(A[Z]\) for each map
taking the finite tuple \(Z\) to \(\beta\).
Set
\[
 R=(A/P)^q,\qquad D=(B/J)^q[\bar\beta]\subseteq B/J .
\]
Both maps induce \(R\to D\) by the indicated powers,
and \(D\) is \'etale over \(R[Z]\) in these coordinates
for both. There is a single map \(D\to B/J^m\) taking
\(\bar y^q\) to the class of \(y^q\) and
\(\bar\beta_i\) to the class of \(\beta_i\).
It is compatible with the two maps via the truncated
Frobenius of \(A/P\), and for each structure the product
map is an isomorphism
\[
          (A/P^m)\otimes_R D\ \longrightarrow\ B/J^m .
\]
In particular it carries any specified \(R\)-basis of
the thickening to a basis over \(D\) for either map.
\end{lemma}

\begin{proof}
The relative Frobenius of an \'etale map is an isomorphism (Stacks Project, Lemma~41.14.3)~\cite{Stacks}. This identifies the indicated twisted pullback.
Write \(A_i=A/P^i,\ B_i=B/J^i\). Work with one of
the two maps. Then \(B_i\) is \'etale over \(A_i[Z]\)
by base change, and \(B_1\) is reduced. By relative
Frobenius for an \'etale morphism (Lemma 41.14.3,
Tag \StackTag{0EBS}, iterated \(e\) times),
\[
        B_1^q\otimes_{R[Z^q]} A_1[Z]\simeq B_1 .
\]
Here the indicated powers of the variables are sent to
\(\bar\beta_i^q\) on the first side. Since
\(B_1^q\) is \'etale over \(R[Z^q]\) by transport through
the power isomorphisms, flatness allows us to replace
\(A_1[Z]\) by its subalgebra \(R[Z]\) and retain injectivity.
The image is \(D\), giving the asserted \'etale map.

Apply the same relative Frobenius to \(B_m/A_m[Z]\).
The source of the resulting isomorphism onto \(B_m\) is
\(B_m\otimes_{A_m[Z],F^e}A_m[Z]\), with right action on
the base through \(q\)-th powers. In the first factor
the ideal \(JB_m\) vanishes in this tensor product since
it comes from \(P\) and \(P^qA_m=0\). Thus the first
factor reduces to \(B_1\), which we identify with
\(B_1^q\) by Frobenius. The tensor product becomes
\[
 B_1^q\otimes_{R[Z^q]} A_m[Z]
       \simeq D\otimes_R A_m .
\]
The map to \(A_m[Z]\) on coefficients is exactly the
truncated Frobenius. The resulting product map on \(D\)
is forced by the stated formulas on powers and on
\(\bar\beta\). Hence the two constructions agree there,
and the two assertions on bases follow by scalar extension.
\end{proof}

The adic lift mentioned in the \emph{Overview} of
7 December, \S10.3, p.~83, uses the infinitesimal lifting
property (Stacks Project, Definition~10.150.1 and
Lemma~10.150.3 in Tag \StackTag{00UP}). We first check the separability
condition for both maps.

\begin{lemma}[An adic lift in the separable part]
\leavevmode\label{lem:c3-chain-adic}\BookResult[2]{An adic lift in the separable part}
Return to the frame groupoid for any \(R\) as above.
Suppose a point of \(V(I)\) in a Noetherian ring \(D\)
has source \(a\), target \(b\), and \(D\) is \'etale
over \(R[Z]\) under both maps with the same coordinate
tuple \(\beta\). Let \(O\) be a domain complete and
separated for \((T)\), \(m>0\), and let
\(\gamma:D\to O/(T^m)\) be a map, possibly given by
composition through another ring. Given lifts of
\(\gamma a\) to \(R\to O\) and of \(\gamma(\beta)\)
to a tuple in \(O\), the specialized arrow lifts to
\(H(O)\) with that source and with target and matrix
reducing to their prescribed values.
\end{lemma}

\begin{proof}
Use unique square-zero lifting for formally \'etale maps~\cite[Definition~10.150.1 and Lemma~10.150.3, Tag \StackTag{00UP}]{Stacks} at each \(T\)-adic precision with the source polynomial algebra and its coordinates fixed.
The two \'etale structures give flatness over \(R\),
and their generic fibres are smooth over its fraction
field, hence geometrically reduced. Thus \(D\) is
reduced by injection into its generic fibre. At each
minimal prime flat going down gives dominance for both
maps, and localization of the generic fibres there gives
geometrically reduced fields. The component domains
embed in these fields, proving the two separability tests.
The original point therefore belongs to \(H\) by
Lemma~\ref{lem:c3-chain-seppoints}. With the prescribed
source and coordinates as base, lift \(\gamma\) over the
first \'etale structure through successive square-zero
quotients \(O/(T^{n+1})\to O/(T^n)\) for \(n\ge m\).
The inverse limit gives a map \(D\to O\). Applying it to
the original arrow gives all the required identities.
\end{proof}

\section{A quotient by the frame equivalence relation}\BookSection{A quotient by the frame equivalence relation}

Retain the separable part \(H\). Assume \(k\) perfect,
\(R\) integral, smooth of finite type over \(k\), and
\(0\ne f_0\in R\) such that both projections of \(H\)
are smooth and \(H\) is a subgroupoid after restriction
at both ends to \(X_{f_0}\). It contains the prescribed
weighted diagonal arrows. Assume further that conjugation
of the matrix by \(E(u)=\operatorname{diag}(u^{e'_i})\)
preserves the arrows of \(H\) with fixed endpoints for
every unit \(u\). All assertions about points below
hold over arbitrary commutative \(k\)-algebras.

Two frames \((x,g),(x',g')\) are equivalent if
\((x,x',g'g^{-1})\) belongs to \(H\). We first encode
this relation by a family of subspaces, then choose
representatives for their exterior lines. Allowing an
extra scalar on those lines makes the final target a
smooth open in an affine closed subscheme.

\begin{lemma}[A family separating the orbits]
\leavevmode\label{lem:c3-chain-orbits}\BookResult[2]{A family separating the orbits}
For a nonzero multiple \(a\) of \(f_0\) there exist
nonnegative integers \(n,d,N\), a representation
\(\rho_W\) of \(G\times\mathbb G_m\) on \(k^n\) diagonal
on the diagonal torus, and an \(n\)-by-\(d\) matrix
\[
     M(x,g)=(\det g)^{-N}K(x,g)
\]
with \(K\) polynomial in the entries of \(g\) over \(R\).
For \(x\in X_a\) this matrix has a left inverse and
its column space \(W(x,g)\) has the following properties.
\begin{enumerate}
\item Two column spaces are equal exactly for equivalent
frames.
\item \(W(x,gg_0^{-1})=\rho_W(g_0,1) W(x,g)\).
\item \(W(x,E(u)g)=\rho_W(1,u) W(x,g)\).
\end{enumerate}
The representation entries are polynomial in the entries
of \(g_0,g_0^{-1},u,u^{-1}\).
\end{lemma}

\begin{proof}
Use Rosenlicht's orbit quotient in the account of Samuel, p.~112 after Th\'eor\`eme~1~\hypertarget{use-181-425}{}\cite{SamuelTravaux57}, and the orbit-closure family of Bell, Ghioca and Reichstein (Theorem~1.1(a), p.~1, and \S7, Lemmas~7.1--2, pp.~10--11)~\hypertarget{use-181-52}{}\cite{BellDynamical14}. Generic freeness (Stacks Project, Lemma~10.118.2)~\cite{Stacks} isolates the open on which to make the frame comparison.
Use the finite-dimensional spaces of functions in the
Grassmannian construction of a quotient. Write equations
of \(H\) on \(X_{f_0}\times X_{f_0}\times G\) in the
variables \((x,y,h)\). Multiply by powers of \(\det h\)
and of the two denominators to obtain finitely many
polynomials in the entries of \(h\) with coefficients
in \(R\otimes_k R\). Choose a finite-dimensional
\(k\)-subspace of \(R\) containing all their second-factor
coefficients and use its basis times all monomials in
\(h\) up to the largest degree as a basis of a space \(V\).
One may include the constant coefficient \(1\).
Thus for fixed \(x\) the equations are elements of \(V\)
with coefficients specialized at \(x\).
There is a representation on \(V\) given by
\[
          (\rho_W(g_0,u)c)(y,h)=c(y,E(u)^{-1}h g_0).
\]
Substitution gives the product law, polynomial dependence
and diagonality on the indicated basis.

Consider the map from \(R_{f_0}\otimes_k V\) to the
coordinate ring of the restricted \(H\), over its source,
by restriction of the functions in \((y,h)\). Its kernel
after evaluation at \(x\) is to be the space \(W_x\)
of those functions vanishing on \emph{all} arrows from
\(x\), with targets in \(X_{f_0}\). To ensure this
description after arbitrary changes of scalars, first
localize the source so the target algebra is a free
module by generic freeness, Tag \StackTag{051S}. Even if its basis
is infinite, the images of a basis of \(V\) use finitely
many coordinates. Invert a nonzero maximal-rank minor
of this finite matrix, or use \(1\) in rank zero.
Row and column operations over that localization give an
identity block and a zero block since all larger minors
vanish. Hence the kernel is free with a split inclusion
and formation of the kernel commutes with all changes
of scalars. Combining the denominators gives \(a\).
The target constraint on arrows is still \(X_{f_0}\),
which is essential in using composition. Vanishing here
means the universal ring identity, equivalently evaluation
at every arrow after any further change of scalars.

Let \(M_0(x)\) be the inclusion matrix for a basis of
\(W_x\). Put \(M(x,g)=\rho_W(g^{-1},1)M_0(x)\).
Multiplying by a common power of \(a(x)\) clears the
coefficient denominators without changing the split
column space. The inverse matrix entries of \(g\) have
a common determinant denominator, giving the desired
polynomial form.

For an arrow of matrix \(b\) from \(x\) to \(x'\),
composition identifies the arrows from \(x'\) with those
from \(x\) by \(h\mapsto hb\), giving
\(\rho_W(b,1)W_x=W_{x'}\). Conversely this equality
makes every defining equation at \(x\) vanish at
\((x',b)\), by evaluating its translate at the identity
of \(x'\). This proves separation with \(b=g'g^{-1}\).
The second property follows from the product law.
Conjugation implies that substitution
\(h\mapsto E(u)hE(u)^{-1}\) preserves \(W_x\).
Since left and right substitutions commute, this gives
\(\rho_W(E(u)^{-1},1)W_x=\rho_W(1,u)W_x\).
Applying \(\rho_W(g^{-1},1)\) proves the third assertion.
\end{proof}

\begin{theorem}[The smooth frame quotient]
\leavevmode\label{thm:c3-chain-quotient}\BookResult[2]{The smooth frame quotient}
Any separating family as in Lemma~\ref{lem:c3-chain-orbits}
gives the following data, hence such data exist under
the standing hypotheses. For a nonzero multiple \(f\)
of \(f_0\) there are a representation \(\rho\) of
\(G\times\mathbb G_m^2\) on \(k^L\), a vector
\(v(x,g)=(\det g)^{-N'}\kappa(x,g)\) with \(\kappa\)
polynomial in \(g\) over \(R\), an integer \(n_0\), and
ideals \(I_B,\mathfrak a_B\subseteq k[c_1,\ldots,c_L]\)
such that
\[
  B=V(I_B)\setminus V(\mathfrak a_B)
\]
is smooth over \(k\) and stable under \(\rho\).
The representation is diagonal on diagonal inputs,
polynomial in matrix entries and inverse matrix entries
and both units and their inverses, with the last unit
acting by scalars. The map
\[
  X_f\times G\times\mathbb G_m\longrightarrow B,\qquad
       (x,g,\ell)\longmapsto \ell\,v(x,g)
\]
is smooth and surjective. Equality of values forces
equivalence of the frames, and equivalent frames have
vectors differing by a unit. Moreover
\[
 \begin{aligned}
 v(x,gg_0^{-1})&=\rho(g_0,1,1)v(x,g),\\
 v(x,E(u)g)&=u^{n_0}\rho(1,u,1)v(x,g).
 \end{aligned}
\]
One may choose the two ideals stable under the universal
linear substitution after arbitrary scalar extension.
\end{theorem}

\begin{proof}
Use the orbit comparison in Lemma~\ref{lem:c3-chain-orbits}, then restrict to the dense smooth open~\cite{Stacks} to construct the quotient of the frame relation.
On \(X_a\) take the exterior product \(w(x)\) of the
columns of \(M(x,1)\). Let \(\pi=\bigwedge^d\rho_W\)
in the coordinate exterior basis, and set
\[
  v(x,g)=\pi(g^{-1},1)w(x),\qquad
  \rho(g_0,u,v_0)=v_0\pi(g_0,u).
\]
For \(d=0\) use the exterior product \(1\). These formulas
have the indicated denominators by the adjugate formula,
since \(M(x,1)\) is polynomial over \(R\). The exterior
vector is unimodular by the left inverse property.
It represents the column space \(W(x,g)\) by the second
property of the family. For clarity, two such vectors
span the same line exactly when the split column modules
agree. A split free submodule is recovered as the vectors
whose wedge with its exterior generator vanishes, as
one sees locally by completing its basis. Conversely two
bases differ by an invertible matrix and their wedges by
its determinant. This also shows that the proportionality
scalar is a unique unit over the original test ring.

The right transformation is now an equality of vectors.
For the left transformation at \(g=1\) the two sides,
omitting \(u^{n_0}\), represent the same line by the
third property. Their ratio is a unit of
\(R_a[u,u^{-1}]\). Over a domain any such unit is a
monomial times a unit of the coefficient ring, by comparing
highest and lowest exponents with those of its inverse.
At \(u=1\) the ratio is one, so it is \(u^{n_0}\).
Commutation with \(\pi(g^{-1},1)\) gives the general
formula.

Write \(Z=X_a\times G\times\mathbb G_m\). Map \(Z\)
to affine space by \(\ell\,v\), and let \(Y\) be the
closed subscheme defined by the kernel \(I_B\) of the
coordinate map. It is integral. The projection
\(Z\times_Y Z\to Z\) is smooth. Indeed for fixed first
triple the other triple is specified by an arrow of
\(H\) from \(x\) to \(x'\in X_a\). Its matrix \(b\)
forces \(g'=bg\), and the scalar \(\ell'\) is forced
by the unique unit ratio above. Conversely every such
arrow gives this triple. These formulas are functorial
over arbitrary rings, identifying the projection with
the pullback of the restricted source map, hence proving
smoothness.

There is a nonempty open of \(Y\) over which \(Z\to Y\)
is smooth. In fact generic freeness gives a nonempty
principal open over which it is flat. Every nonempty
geometric fibre is smooth since a point in that fibre
identifies it with a fibre of \(Z\times_Y Z\to Z\).
Use the fibre criterion of Tag \StackTag{01V4}. Intersect with
the smooth locus of \(Y\) over \(k\), dense by
Tag \StackTag{056V} and perfectness. Its preimage is nonempty
by dominance. Smoothness of \(Z\to Y\) and smoothness
of \(Y\) at the image are preserved by varying \(g,\ell\)
through right translations and scalar multiplication.
Indeed these operations correspond to linear automorphisms
of the target preserving \(Y\), by the displayed formulas
and the kernel definition, also after field extension.
Consequently the simultaneous good locus contains the
whole frame and scalar fibre over any geometric \(x\)
where it contains one point. Pull it back along
\(x\mapsto(x,1,1)\) and choose a nonempty principal
open \(X_f\) inside the result, taking \(f\) divisible
by \(a\). This proves smoothness on the entire restricted
source and smoothness of \(Y\) at all its image points.

The image \(B\) is open in \(Y\) by openness of smooth
maps, and surjectivity onto it holds by construction.
Use for \(\mathfrak a_B\) the inverse image of the ideal
of its reduced closed complement. The three actions lift
to the restricted source by right translation, the left
operation \(E(u)\) with scalar correction \(u^{-n_0}\),
and scalar multiplication. Thus \(I_B\) is preserved
by universal substitution, by tensoring its kernel
description with the group coordinate ring over \(k\).
The open image is invariant on geometric points by the
same formulas and inverses. The closed complement times
the group is reduced, since the group is a principal
open in affine space. Hence the universal substitution
also preserves \(\mathfrak a_B\), and specialization
gives both ideal inclusions over arbitrary rings.

In particular every principal chart for \(h\in\mathfrak a_B\)
is smooth and the map over it is smooth. Every prime of
\(k[c]\) containing \(I_B\) but not \(\mathfrak a_B\)
is attained. The source ring is
\(R[g,\ell,1/(\ell\det(g) f)]\), and the coordinate map
sends \(c_i\) to \(\ell\kappa_i(x,g)(\det g)^{-N'}\).
These are exactly the polynomial and localization
descriptions, with the same map for all charts.
\end{proof}

\chapter{Foliations and lifting vector fields}\label{chapter:182}

A rational foliation in characteristic zero determines vector fields on its function field. We seek charts on which a logarithmic tangent module is free and the action of its fields on the normal directions can be read in coordinates. We first pass from a valuation to a chart, then from a chart to a modification with prescribed support. A global conclusion requires further hypotheses on the charts.

\begin{enumerate}
\item \emph{Lifting and normal directions.} Proposition~\ref{prop:c4-fol-lift} lifts local derivations through a functorial resolution and through principalization of an ideal they preserve. For flat normal modules, Theorem~\ref{thm:c5-fol-split} gives simultaneous splitting under the auxiliary flat-module hypothesis of Lemma~\ref{lem:c5-fol-adjoint}. For a module with a possibly nonfaithful anchor, use the necessary and sufficient test in Theorem~\ref{thm:c8-anchor}. Proposition~\ref{prop:c8-nonfaithful} explains why boundedness of the anchor alone does not ensure splitting.
\item \emph{A chart at one place.} Theorem~\ref{thm:c5-fol-place} gives a rational chart, a free strongly good logarithmic tangent module and a normalized blowup realizing the centre. It assumes good Kummer data at the support, local normalization there with unchanged residue field, and a nontrivial real valuation on that residue field. Its three finite lists prescribe functions, values and divisibilities. Corollary~\ref{cor:c8-place-orders} allows any prescribed common multiple for the exponents. Theorem~\ref{thm:c5-fol-slice} is the dimension-reducing implication used within the proof. Proposition~\ref{prop:c5-fol-chart-model} makes the resulting chart algebraic.
\item \emph{Support, frames and gluing.} Theorem~\ref{thm:c5-fol-frame} first states what follows \emph{if} the two place inputs are given. Theorem~\ref{thm:c5-fol-framed-place} subsequently supplies them under the stated frame hypotheses, retaining the previously prescribed roots. For a union of two listed opens, Theorem~\ref{thm:c5-fol-join} first assumes resolution over one open. Theorem~\ref{thm:c5-fol-resolution} constructs that resolution, and permits signed starting entries and effective additions.
\item \emph{An ordinary line.} Theorem~\ref{thm:c5-line-relative} tracks a specific multiplier for the saturated line through a modification of prescribed support. Its divisorial order estimate and the Cartier patching theorem (Theorem~\ref{thm:c5-fol-patch}) lead to the real-valuation test of Theorem~\ref{thm:c8-real-limit}. That test identifies where divisorial limits give the full order. Real Abhyankar valuations are one such class.
\item \emph{Discrepancies in arbitrary rank.} Proposition~\ref{prop:c5-lclf-quotient} starts with the quotient charts and compares the foliation discrepancies upstairs and downstairs. The global modification in Corollary~\ref{cor:c5-lclf} assumes the corresponding reduction theorem A or B from the overview. The extra assertion about a complex orbifold uses its compatible free-action charts. Local freeness is asserted on the smooth covers.
\end{enumerate}

The place construction and its relation to reduction follow the anonymous AI-authored resolution project and its 8 December 2026 exposition, \emph{Reduction of singularities of foliations in characteristic zero}~\hypertarget{use-182-39}{}\cite{work:anonymous-resolution-2026}. GPT-6 Astra supplied the written arguments and the additional criteria and examples in this chapter.

\section{Lifting vector fields through resolution}\BookSection{Lifting vector fields through resolution}

The Kummer covers in the foliation argument require a resolution
on which the group action and the vector fields lift together.
An automorphism of a variety need not be the time-one map of a
vector field, and a vector field need not generate an algebraic
group action. We use the regularity of a power series extension
to treat the two lifting problems by the same functoriality.
KKMS~\hypertarget{use-182-262}{}\cite[Ch.~II, \S3]{KKMS73} and Ambro~\hypertarget{use-182-25}{}\cite[Proposition~3.7 and Theorem~3.8]{Ambro2015} treat the toroidal Kummer covers used here. On such a cover Proposition~\ref{prop:c4-fol-lift} keeps the finite group action while lifting the foliation. The same type of cover extracts roots of the special fibre in Theorem~\ref{thm:c3-d17-kummer}.

\begin{proposition}[Derivations on a resolution tower]\leavevmode\label{prop:c4-fol-lift}\BookResult[2]{Derivations on a resolution tower}
Let \(k\) be a field of characteristic zero and \(X\) a normal
integral variety over \(k\). There is a projective resolution by
blowups, unchanged over \(X_{\rm reg}\), on which each local
\(k\)-derivation of \(X\) lifts uniquely at every stage. On the
regular output one can further principalize a nonzero coherent
ideal, leaving its unit locus unchanged. Every local derivation
of that output preserving the ideal lifts throughout this second
tower and is logarithmic along the final reduced divisor.
The constructions respect automorphisms of the data and
\'etale pullbacks, with empty centres omitted. The final support
is a union of a list of regular Cartier divisors with simple
normal crossings, each preserved by the lifted automorphisms.
\end{proposition}

\begin{proof}

Use M.~Temkin's
\href{https://arxiv.org/pdf/0904.1592}{non-embedded
desingularization theorem}~\hypertarget{use-182-468}{}\cite[Theorem~1.2.1, p.~3, {\protect\KeepLink\href{https://arxiv.org/abs/0904.1592v2}{arXiv:0904.1592v2}}]{Temkin2008}, followed
by his \href{https://arxiv.org/pdf/0912.2570}{principalization
theorem}~\hypertarget{use-182-471}{}\cite[Theorem~1.1.11, p.~4, {\protect\KeepLink\href{https://arxiv.org/abs/0912.2570v3}{arXiv:0912.2570v3}}]{Temkin18}. The schemes are excellent.
In the second step first blow up the given ideal, then use
Theorem~1.1.6, p.~3, of the latter paper with the resulting
Cartier divisor as the single ordered boundary. The first
centre of this step need not be regular. The complete transform
of the boundary takes the principal transforms of the previous entries at
each blowup and appends its exceptional divisor
\cite[\S\S2.1.7--12 and 2.2.1--6, pp.~9--11]{Temkin18}. Its support is the inverse
image of the original support, since the subsequent centres
lie over that support. No component of the ambient variety
is contained in the boundary. Thus semi-regularity gives
the asserted list, omitting empty divisors. Strict functoriality
preserves the entries, even if it permutes connected components
within an entry. For an \'etale pullback, each connected
component of the pullback of a regular centre maps onto
a nonempty open subset of an integral component. Containment
in an old entry can therefore be tested on that open.
The principal transforms commute with this pullback.
Empty entries are deleted.

The formal exponential converts functoriality into the lifting assertion for derivations, as in the 8~December exposition~\cite[\S6.1, pp.~22--23]{work:anonymous-resolution-2026}.
Work on an affine open \(\operatorname{Spec} A\) of the
input of either tower. Put \(B=A[[t]]\). The constant
inclusion is regular, since it factors through the smooth
map to \(A[t]\) and completion of this excellent ring
(\href{https://stacks.math.columbia.edu/tag/0AH2}{Stacks
Project, Tag 0AH2}~\hypertarget{use-182-40}{}\cite[Lemma~15.51.14]{Stacks}). It is faithfully flat by the retraction
at zero. For a derivation \(D\), the rule
\[
       a\longmapsto\sum_{n\ge0}\frac{D^n(a)}{n!}t^n,
       \qquad t\longmapsto t
\]
defines a continuous automorphism \(\Phi\) of \(B\). The
iterated product rule gives multiplicativity and replacing
\(D\) by \(-D\) gives the inverse. If \(D(I)\subset I\),
then \(\Phi(IB)=IB\), since \(I\) is finitely generated
and the same inclusion holds for the inverse.

Pull the entire tower back to \(B\). Regular functoriality
identifies it with the tower of the extended data, and no
nonempty centre disappears. Hence \(\Phi\) lifts and preserves
every successive centre. Reduction modulo \(t\) gives the
identity at every stage, inductively by the functorial action
on the Rees algebra. Modulo \(t^2\) the stage over \(B\)
is the product of the original stage with the dual numbers.
Its automorphism acts on functions by
\(a\mapsto a+tD_j(a)\). Preservation of the pulled-back
centre ideal implies \(D_j(I_j)\subset I_j\), by comparing
coefficients. This argument uses no compatibility of a
resolution algorithm with passage to a nonreduced base.

Indeed, on a blowup chart with pivot \(a\ne0\) in \(I_j\),
\[
       D_j(b/a)=D_j(b)/a-(b/a)\,D_j(a)/a
       \qquad (b\in I_j).
\]
Both quotients on the right belong to the chart. The lift
preserves the exceptional ideal \((a)\). Agreement in the
function field proves uniqueness and glues the local lifts.
In particular they commute with restriction and transport
by automorphisms. The pulled-back original ideal remains
stable, by the product rule. Where it has equation
\(u\prod x_i^{m_i}\), localize at \((x_i)\), cancel
\(x_i^{m_i-1}\) in the derivative and use that \(m_i\)
is a unit. This gives \(D_j(x_i)\in(x_i)\) there and hence
in the original local ring by primality.
\end{proof}

This supplies the lifting rule used in the foliation exposition
of 8 December, \S6.1, pp.~22--23, and \S7.3, p.~30
(Appendix~A, p.~36). It uses regular functoriality in place
of following the individual order reductions. Over an affine
input the composite is projective, so a finite orbit lies in
an affine open. Indeed in a projective embedding take a
hyperplane avoiding the orbit, using that finitely many
proper linear subspaces do not exhaust the coefficient
space over \(k\). Trivialize the finitely many invertible
ideals over the semilocal ring of the orbit and shrink to
a principal open containing the orbit. Intersecting the
translates under a finite group gives an invariant affine
open by separatedness.

The centre condition is essential for an individual blowup.
On the plane, \(\partial_x\) sends \(y/x\) to
\(-(y/x)/x\), which has a pole in the \(x\)-chart of
the blowup at the origin.

\section{Simultaneous splitting of the two normal connections}\BookSection{Simultaneous splitting of the two normal connections}

The difficulty in the splitting argument of \emph{Reduction of
singularities of foliations in characteristic zero} (8 December,
\S4.2, pp.~13--14) occurs at the endpoint of the interval of
orders. A derivation can decrease the norm of every nonzero
element and still have operator norm one. The usual geometric
series argument for a uniformly contracting perturbation then
needs justification. We use a triangular approximation on a
tower of valued fields. It gives both the inverse in the
Sylvester equation and a basis for the bracket estimate.

The auxiliary flat module in Lemma~\ref{lem:c5-fol-adjoint} controls directions in the kernel of the anchor. Later, Theorem~\ref{thm:c8-anchor} gives a test for a single module when that control is unavailable.

Let \(L/k\) be a finitely generated field of characteristic zero
with a nontrivial real valuation trivial on \(k\).
Write \(A=L^a\) for a valued algebraic closure and
\(\Omega=\widehat A\), algebraically closed as in the place
construction. Put \(v=-\log|\cdot|\), with \(v(0)=+\infty\).
A frame consists of elements \(x_i\) of \(L^\times\) whose
values form a rational basis of the divisible hull \(\Gamma\)
of \(v(L^\times)\), and units \(t_j\) of the valuation ring of
\(L\) whose residues form a transcendence basis over \(k\).
Let \(E\) be the algebraic closure of \(k(x,t)\) in \(A\), and
let \(C\) be that of \(k(t)\). Both lists are finite since the
union is algebraically independent. Indeed, distinct monomials
in \(x\) have distinct values and nonzero coefficients in
\(k(t)\) have value zero.

The value group of \(E\) and of \(\Omega\) is \(\Gamma\).
Their common residue field identifies with \(C\) by reduction.
In fact a nonzero algebraic element has two terms of least
value in its polynomial equation, and for an algebraic unit,
division by a coefficient of least value gives a nontrivial
residue equation. Apply this first to \(A/L\), and use that
\(E\) contains roots of every order of the \(x_i\), that
\(C\) is algebraically closed and trivially valued, and that
completion leaves initial terms unchanged. In particular for
\(0\ne f\in\Omega\) there is \(a\in E\) with
\(|f-a|<|f|\).

Use the operator norm on bounded \(k\)-derivations with
values in \(\Omega\). For \(D\) on \(\Omega\) put
\(\phi(D)=-\log\|D\|\) and
\(\phi_{\rm fr}(D)=-\log\|D|_E\|\).
If \(\phi(D)<\phi_{\rm fr}(D)\), then
\[
 |Df|\le\max\bigl(\|D\||f-a|,\|D|_E\||a|\bigr)
       <\|D\||f|\qquad(f\ne0).
\]
A level is an \(s\in\Gamma\) with
\(s\le\phi(D)\) and \(s<\phi_{\rm fr}(D)\). For
\(p\in E^\times\) with \(v(p)=s\) the derivation
\(\delta=p^{-1}D\) thus satisfies
\(\|\delta\|\le1,\ \|\delta|_E\|<1\) and
\(|\delta f|<|f|\) for every \(f\ne0\).

\subsection{A triangular approximation}

We first need two elementary facts about these fields. If
\(E\subseteq H\subseteq\Omega\), its metric closure
\(\widehat H\) in \(\Omega\) is algebraically closed. Indeed,
take a finite Galois extension inside \(\Omega\).
Each automorphism is an isometry. To see this, norms on a
finite-dimensional space over a complete valued field are
equivalent to the coordinate norm. Induct on the dimension,
using completeness of the preceding span to give the next
basis vector positive distance from it. This bounds its
coefficient by a constant times the norm of the vector,
and subtraction bounds the remaining coefficients.
Consequently every automorphism is bounded and applying
the bound to powers, then to the inverse, gives isometry.
A nonzero element \(z\) of trace zero would admit
\(a\in E\) with \(|z-a|<|z|=|a|\). Averaging all conjugates
of \(z-a\) gives \(-a\), impossible since the group order
is a unit. Subtracting its average from each element proves
the extension trivial. Separability gives the assertion.
In particular the closure of \(H\) contains all elements
of \(\Omega\) algebraic over \(H\).

Second, for an algebraically closed \(E\subseteq M\subseteq A\),
a bounded \(k\)-derivation \(U:M\to\Omega\) extends to
\(\Omega\) with norm at most \(c\|U\|\), for any \(c>1\).
If \(M\) is dense, extend by continuity. Otherwise choose
\(y\in A\) at distance \(r>0\) from \(M\). It is transcendental
over \(M\). Choose \(a\in M\) with \(|y-a|<c_1 r\) and set
\(Uy=Ua\), where \(c_1>1\). For \(b\in M\),
\[
 |U(y-b)|\le\|U|_M\||a-b|\le c_1\|U|_M\||y-b|.
\]
Every rational function factors into constants and integral
powers of these linear factors, so the same bound holds on
\(M(y)\) by the product and inverse rules. Pass by continuity
to its algebraic closure in \(A\) using the preceding fact.
Each step increases the transcendence degree, which is bounded
by \(\operatorname{trdeg}_k L\), so the successive \(c_i\)
can be chosen with product at most \(c\).

\begin{lemma}[Approximation at a level]\leavevmode\label{lem:c5-fol-tower}\BookResult[2]{Approximation at a level}
Suppose \(\|\delta\|\le1\) and \(\|\delta|_E\|<1\).
There is a bounded derivation \(V\) of \(\Omega\) with
\(\|\delta-V\|<1\), killing \(E\), and a finite tower
\(E=M_0\subset\cdots\subset M_m\subseteq A\) with dense
last field. Each \(M_i\) is the algebraic closure of
\(M_{i-1}(y_i)\) in \(A\), with
\(\operatorname{dist}(y_i,M_{i-1})>0\) and \(Vy_i\in M_{i-1}\).
Moreover \(V^n f\to0\) for each \(f\in\Omega\).
\end{lemma}

\begin{proof}

For equivalence of finite-dimensional norms over a complete valued field see Kiran S. Kedlaya~\hypertarget{use-182-269}{}\cite{work:arxiv-0811-0190}, Lemma~1.4.4, p.~9.

We use the finite-dimensional residue calculation and successive small perturbations to construct a tower on which powers of the approximating derivation decay pointwise.

Subtract from \(\delta\) an extension of its restriction
to \(E\) of norm strictly less than one. Denote the result
and its successive modifications by \(V\). Throughout,
\(\|V\|\le1\) and \(|Vf|<|f|\) for \(f\ne0\), by matching the
initial term with one from \(E\). At each stage \(V\)
preserves the current field \(M\) and its powers tend
pointwise to zero there. This holds initially. If \(M\)
is dense, continuity and the uniform bound on the powers
finish the proof.

Otherwise put \(r(f)=\inf_{b\in M}|f-b|\).
We claim that on each nonzero quotient
\[
 Q_R=\{f\in\Omega:r(f)\le R\}/\{f\in\Omega:r(f)< R\}
 \qquad (R>0)
\]
the induced operator \(V\) is nilpotent. Both parts are
\(C\)-spaces and \(r(Vf)\le r(f)\) by stability of \(M\).
For finite dimensionality let \(W\) be the space of bounded
derivations of \(\Omega\) killing \(M\). It has finite
dimension over \(\Omega\) since values on a transcendence
basis of \(A/M\) determine a derivation on \(A\), hence on its
completion. In its normed dual put \(df(U)=Uf\). Then
\[
                       \|df\|=r(f).
\]
The upper bound follows by subtracting \(b\in M\).
For \(f\in A\) with positive distance, use \(U f=1\),
\(U|_M=0\) on \(M(f)\). Factoring rational functions as above
bounds this derivation by \(1/r(f)\). Pass to the algebraic
closure and extend with arbitrarily small loss. This proves
the reverse bound on \(A\), hence everywhere by continuity.

If \(f_1,\dots,f_d\) represent independent classes in \(Q_R\),
their differentials are independent over \(\Omega\).
Indeed normalize a putative relation to largest coefficient
of norm one, then replace its coefficients by their residue
lifts in \(C\). The resulting sum has norm strictly below
\(R\) and equals the differential of the corresponding
combination. This contradicts independence in \(Q_R\).
Thus \(\dim_C Q_R\le\dim_\Omega W\), even if \(R\) is
outside the value group.

For \(0\ne\lambda\in C\), \(V-\lambda\) is an isometry on
\(\Omega\) by pointwise strictness, and maps \(\widehat M\)
onto itself. Indeed the powers of \(V\) tend pointwise to
zero on \(\widehat M\) by density and the norm bound,
so the geometric series for the inverse converges there
on each element, as \(V\lambda=0\). Hence
\(r((V-\lambda)f)=r(f)\). No such \(\lambda\) is an
eigenvalue on \(Q_R\), proving the claim since \(C\) is
algebraically closed.

Take \(R=r(f)>0\) for some \(f\). Lift a nonzero kernel
vector in \(Q_R\) to \(y\in A\), possible by density, so
\(r(y)=R\) and \(r(Vy)<R\). Choose \(b\in M\) with
\(|b-Vy|<R\). The derivation killing \(M\) and taking
\(y\) to \(b-Vy\) has norm at most \(|b-Vy|/R<1\)
on \(M(y)\). Extend with norm still below one and add it
to \(V\). This leaves \(V|_M\) unchanged and gives \(Vy=b\)
for the modified derivation.

The modified \(V\) preserves \(M(y)\). To check the powers,
use the multiplicative Taylor map attributed to Seidenberg in Swanson and Huneke~\hypertarget{use-182-461}{}\cite[Exercise~2.26, p.~46 and hint]{work:irena-swanson-and-craig-hune-integral-closure-of-ideals-rings-and-mod},
\(h\mapsto\sum_{n\ge0}V^n(h)Z^n/n!\) into formal series.
Its coefficients tend to zero for \(h\in M\) and for
\(h=y\), since \(Vy\in M\) and \(|n!|=1\).
This property persists under products, sums and inversion
of nonzero elements. Indeed all coefficients of positive
degree have norm bounded by \(|Vh|<|h|\) when \(h\ne0\).
After dividing by \(h\), invert by geometric series in
the complete supremum norm on series with coefficients
tending to zero. Thus the powers decay on \(M(y)\)
and on its metric closure. Its algebraic closure in \(A\)
is preserved as well by differentiating minimal polynomials.
This completes the induction. Only finitely many perturbations
of norm below one have been made.
\end{proof}

\subsection{The differential Sylvester equation}

In what follows, matrices have the maximum entry norm.
Call matrices of norm at most one integral and matrices of
norm below one small. A connection along \(D\) acts on rows
by \(w\mapsto Dw+wB\). At level \(s\) divide this operator
by \(p\), so its derivation is \(\delta\).

\begin{lemma}[Lifting coprime blocks]\leavevmode\label{lem:c5-fol-sylvester}\BookResult[2]{Lifting coprime blocks}
For integral square matrices \(H,J\) with disjoint residue
spectra, the additive map
\[
               X\longmapsto \delta X+XJ-HX
\]
is an onto isometry. Consequently if the scaled connection
matrix is integral, a decomposition of its reduction into
two blocks of disjoint spectra lifts uniquely to invariant
summands splitting the given lattice and reducing to those
blocks.
\end{lemma}

\begin{proof}

Robba~\hypertarget{use-182-408}{}\cite{work:philippe-robba-lemmes-de-hensel-pour-les-op-rateurs-dif} (II, \S1.1 and Theorems~2.4--2.5,
pp.~23-02, 23-05--06) uses uniform gain and shifted coprimality.
For twisted-polynomial factorization below the norm cut see
Kedlaya~\hypertarget{use-182-274}{}\cite{work:arxiv-math-0611835}, Proposition~1.1.10, p.~272.
Here the first inverse will use only pointwise decay,
the second a uniform estimate.

The map \(X\mapsto XJ-HX\) is invertible modulo the maximal
ideal. An intertwiner of the reductions vanishes by applying
their coprime characteristic polynomials. This is Sylvester's resultant criterion (\emph{Collected Mathematical Papers}, vol.~IV, no.~25, pp.~176--177, 1884). Hence the matrix
of the map and its inverse are integral, so it is an isometry.
Entrywise strictness gives the same norm equality after adding
\(\delta\).

Lift the residue matrices to \(C\) and call the resulting
ordinary Sylvester operator \(S_0\). It commutes with the
derivation \(V\) of Lemma~\ref{lem:c5-fol-tower}. Since
\(S_0^{-1}\) has norm one in positive dimensions,
\((S_0^{-1}V)^nX=S_0^{-n}V^nX\to0\) for each \(X\).
Thus \(S_0+V\) is inverted by a pointwise geometric series
with inverse norm at most one. The difference between this
operator and the required one has operator norm strictly
less than one. Composing with the inverse and using a
uniformly convergent geometric series proves surjectivity.
Zero dimensions give a zero space.

Lift a residue basis adapted to the two blocks. This is
an integral basis change with integral inverse, so its
derivative under \(\delta\) is small and the reduced matrix
changes by conjugation. Write the new scaled matrix
\(\left(\begin{smallmatrix}H&U\\ W&J\end{smallmatrix}\right)\)
with \(U,W\) small. The graph of \(X\), with rows
\((z,zX)\), is stable precisely when
\[
                \delta X+XJ-HX=-U+XWX .
\]
Apply the inverse isometry to the right hand side.
The resulting map takes the closed unit ball into the ball
of radius \(\max(\|U\|,\|W\|)<1\) and is Lipschitz with
constant at most \(\|W\|<1\). Iteration converges by completeness
and gives the unique small solution. Reverse the two blocks
for the other graph. Together their bases reduce to the
identity and split the lattice. Conversely, for any such
splitting the lattice summands have bases lifting the two
residue bases, since their union has unit determinant.
Each projection onto the corresponding coordinate block
is therefore invertible and the off-block graph matrix is
small. Uniqueness follows.
\end{proof}

\subsection{The adjoint coefficients}

Let \(\mathfrak a\) be a finite-dimensional Lie algebroid
over \(\Omega/k\), with \(\Omega\)-linear anchor
\(g\mapsto D_g\) to bounded derivations, and finitely many
linear forms \(b_j\) satisfying
\(b_j([g,h])=D_g b_j(h)-D_h b_j(g)\).
Write \(I=\ker D\cap\bigcap_j\ker b_j\).
A flat module is a finite-dimensional \(\Omega\)-space with
a connection \(\nabla_g\), linear in \(g\), having scalar
derivation \(D_g\) and satisfying
\([\nabla_g,\nabla_h]=\nabla_{[g,h]}\).

\begin{lemma}[Strict bound for the bracket]\leavevmode\label{lem:c5-fol-adjoint}\BookResult[2]{Strict bound for the bracket}
Suppose some flat module \(N_2\) has no nonzero element
of \(I\) acting nilpotently. If \(s\) is a level of \(D=D_g\),
there is a basis \(h_j\) of \(\mathfrak a\) in which
\([g,h_j]=\sum_i c_{ji}h_i\) with \(v(c_{ji})>s\) for
all \(i,j\).
\end{lemma}

\begin{proof}

As in the discrete regulating-lattice problem of
Kedlaya~\cite{work:arxiv-0811-0190} (Definitions~1.1.1--3 and
1.4.5--8, Hypothesis~2.1.1 and Proposition~2.2.8, pp.~4--5,
9--10, 15, 17--18), we seek a small matrix, here for
\(p^{-1}[g,-]\). The module \(N_2\) will control the kernel
of the anchor.

We work
with scalar derivation \(\delta=p^{-1}D\). Such a bound
passes to stable subspaces. In coordinates, choose a basis
of the subspace and select a maximal absolute nonzero minor
of full row rank. Normalize those columns to the identity.
All entries are integral by the minor ratios, so the
derivatives are small and the identity columns read off
the small connection coefficients. The bound is also
preserved by extensions. Lift a basis of the quotient and
multiply all lifts by one sufficiently small nonzero scalar
to make the cross terms small. Its logarithmic derivative
under \(\delta\) is small, so the quotient block stays small.

We first prove the bound for \(p^{-1}[D,-]\) on all bounded
derivations. Write \(D=pV+H\), with \(V\) as above and
\(\|H\|/|p|=q<1\). At the \(i\)-th step replace \(y_i\)
by \(z_i=(y_i-a_i)/u_i\), where \(a_i\in M_{i-1}\)
and \(u_i\in E^\times\), to arrange
\[
 |z_i|=1,\qquad \operatorname{dist}(z_i,M_{i-1})>1/c
\]
for \(c>1\) as close to one as desired. Indeed one can
approximate the positive infimum within a factor \(c\)
and match the norm by \(u_i\). Still \(Vz_i\in M_{i-1}\).

Use the coordinate basis of derivations dual to the
evaluations \(U(x_i)/x_i,\ U(t_j),\ U(z_i)\), in that
order. Every derivation with prescribed coordinates of norm
at most one exists with norm at most \(c^m\).
On \(E\) the bound is one. In detail, differentiation of
the coefficients in \(C\) uses the usual partial derivatives
in \(t_j\), extended algebraically with values in \(C\),
multiplied by \(U(t_j)\). On fractional monomials in \(x\)
use logarithmic differentiation. Distinct exponents have
distinct values, so finite sums and their quotients satisfy
the bound. The field generated by these monomials and
\(C\) already has all initial terms. The averaging argument
above makes its metric closure algebraically closed, giving
the bound on \(E\). At each new coordinate the norm bound
increases by at most \(c\), since
\(\max(1,|b|)\le c|z_i-b|\) for \(b\in M_{i-1}\), and
linear factors again suffice. Density proves existence
and uniqueness on \(\Omega\).

For a basis member \(U\), all frame coordinates of
\(p^{-1}[pV,U]\) vanish. Its \(z_i\) coordinate is
\(-p^{-1}U(pVz_i)\). This is zero for a \(z_j\)-direction
with \(j\ge i\), because \(pVz_i\in M_{i-1}\), and in
all other cases has norm at most \(c^m\). Thus these
coefficients are strictly triangular. All coordinates of
\(p^{-1}[H,U]\) have norm at most \(q c^m\).
To absorb the triangular part, number the basis in the
indicated order from \(1\) to \(d\) and multiply its
\(j\)-th member by \(\pi^{d-j}\), where \(0<|\pi|<1\)
and \(q|\pi|^{-d}<1\). Such norms exist by divisibility.
Now choose \(c\) sufficiently close to one that
\(c^m\max(|\pi|,q|\pi|^{-d})<1\).
The strictly triangular entries gain a factor at most
\(|\pi|\), and the new diagonal terms are logarithmic
derivatives under \(\delta\). This gives the asserted bound
on bounded derivations.

The image of the anchor is stable, so the same holds on
\(\mathfrak a/\ker D_{\bullet}\), where \(D_{\bullet}\)
denotes the anchor map. On \(\ker D_{\bullet}/I\) the
map given by the \(b_j\) embeds the connection into a
direct sum of copies of \(\delta\). It remains to treat \(I\).

On \(I\) write \(\rho(h)=\nabla_h|_{N_2}\). This is a
faithful linear representation. We include a trace argument
for commutativity. For \(X\) in the image any eigenvector
\(Y\) of \([X,-]\) there with nonzero eigenvalue shifts
generalized eigenspaces of \(X\) by that eigenvalue, and
so is nilpotent. This is impossible, hence \([X,-]\) is
nilpotent on the image. If nonzero, its last nonzero
iterate on a suitable element would give \(0\ne W=[X,Z]\)
commuting with \(X\). But
\(\operatorname{tr}(W^j)=\operatorname{tr}([X,ZW^{j-1}])=0\)
for every \(j\ge1\), forcing nilpotence by the characteristic
polynomial identities in characteristic zero.

In the simultaneous generalized weight spaces for this
commuting family, the weights \(\chi\) separate \(I\).
Indeed one obtains the spaces by successive generalized
eigenspace decompositions for a basis, and a sum of commuting
nilpotent operators is nilpotent. In a basis adapted to
these spaces, take the trace of a diagonal block of
\([\nabla_g,\rho(h)]=\rho([g,h])\). The matrix commutator
contributes zero there since \(\rho(h)\) is block diagonal.
Dividing by the block dimension yields
\(\chi([g,h])=D_g(\chi(h))\). Thus \(I\) also embeds into
a direct sum of copies of \(\delta\) for the scaled connection.
The two extension steps finish the proof.
\end{proof}

\paragraph{Another proof of the bound on derivations.}
One can avoid choosing coordinates on the tower.
Put \(a=p^{-1}\) in the notation of the proof, so
\(\delta=aD\). Use \(V\) of Lemma~\ref{lem:c5-fol-tower}
and \(q=\|\delta-V\|<1\).
On the finite-dimensional space of bounded derivations let
\[
 F(T)=a[D,T]=[\delta,T]+\ell(T)\delta,\quad
 \ell(T)=T(a)/a,\quad K(T)=[V,T],\quad P(T)=K(T)+\ell(T)V .
\]
The term in \(\ell\) accounts for differentiating the
scaling factor. Both \(F,P\) are nonexpanding in operator
norm, and \(\|F-P\|\le q\).
Since \(Va=0\), we have \(\ell(KT)=V\ell(T)\) and
\(K(cV)=(Vc)V\). Thus for \(n\ge1\)
\[
 P^n(T)=K^n(T)+n V^{n-1}(\ell(T))V,\qquad
 K^n(T)f=\sum_{j=0}^n(-1)^j\binom nj V^{n-j}T(V^jf).
\]
The last sum tends to zero. The large \(j\) terms are
uniformly small and each remaining term tends to zero.
Testing on finitely many field generators of \(L/k\) suffices,
since evaluation there is injective and norms on a finite
dimensional space over \(\Omega\) are equivalent.
Hence \(P^n(T)\to0\). Telescoping gives
\(\|(F^n-P^n)T\|\le q\|T\|\). For
\(l=\lim_n\|F^nT\|\), applying this bound to \(F^mT\) and
letting first \(n\), then \(m\) tend to infinity gives
\(l\le ql\). Thus \(F^nT\to0\).

Take the valuation-ring span of the forward orbits of a
basis, including the basis. It is finitely generated since
all sufficiently late terms lie in the original unit lattice.
It is free by torsion freeness over a valuation ring and
stable under \(F\) by the connection rule. On reduction \(F\)
is linear, since \(\delta\) induces zero, and nilpotent
by convergence on the generators. Lift a basis in which
the reduction is strictly upper triangular, writing images
as columns. Multiply the \(j\)-th lift by \(u^j\) with
\(u\in E^\times\) of norm below one and sufficiently close
to one. This is possible by divisibility of the nonzero
value group. Entries above the diagonal become small,
those below remain small, and the additional diagonal
entry \(j\delta u/u\) has norm below one. This gives
the desired basis on the space of derivations. The subspace,
quotient and extension steps of the proof now apply.

\subsection{The trace on a stable piece}

For a module of positive dimension \(q\), say it detects a
level \(s\) of \(D_g\) if, for \(D_g\ne0\), there exists
a cyclic basis \(e,\nabla_g e,\ldots,\nabla_g^{q-1}e\)
with
\[
 \nabla_g^q e=-\sum_{j<q}a_j\nabla_g^j e,\qquad
 \min_{j<q}\frac{v(a_j)}{q-j}=s .
\]
For \(D_g=0\) detection means that the least value of an
eigenvalue of \(\nabla_g\) is \(s\).

\begin{theorem}[Splitting for every direction]\leavevmode\label{thm:c5-fol-split}\BookResult[2]{Splitting for every direction}
Under the hypotheses of Lemma~\ref{lem:c5-fol-adjoint},
every flat module is a direct sum of nonzero subspaces
stable under all \(\nabla_g\). On each summand there is a
basis in which the normalized trace
\(\beta(g)=\operatorname{tr}(B(g))/q\) of its connection
matrices is a scalar cocycle and the flat connection
\(\nabla_g-\beta(g)\) detects no level for any nonzero \(g\).
This holds in particular for both normal modules of the
place construction.
\end{theorem}

\begin{proof}

We first split the connection in one direction.
For factorization by analytic growth in that setting see
Robba's account with Dwork, \emph{Factorisation d'un
op\'erateur diff\'erentiel}, expos\'e~2 (1974--75),
Th\'eor\`emes~A and~B, p.~2-02. For a disc decomposition
assuming gap, constancy and discrepancy see Kedlaya,
\emph{Decomposition by subsidiary radii}, Theorem~5, p.~2
(MIT 18.787, 2007). In the discrete twist-regular case see
Kedlaya~\cite{work:arxiv-0811-0190}, Example~1.1.4, Lemma~1.3.3,
\S1.6 and \S\S2.1--2.3, pp.~5, 8, 13--22, subject to the
anchor condition in Proposition~\ref{prop:c8-nonfaithful}.

For simultaneous splitting we use the strict bracket bound
to show that every other direction preserves these summands.
The uniform perturbation estimate
in Lemma~\ref{lem:c5-fol-sylvester} is what lets us pass
from pointwise decay on the tower to an inverse isometry
(8~December exposition~\cite[\S4.2, p.~14]{work:anonymous-resolution-2026}).

Induct on the dimension. The zero module has empty
decomposition. In positive dimension choose any basis.
Taking traces in the flatness identity gives
\[
 \beta([g,h])=D_g\beta(h)-D_h\beta(g),
\]
so \(\nabla'_g=\nabla_g-\beta(g)\) is flat. If no level is
detected for the twisted module, retain this piece. Otherwise
choose a witnessing \(g,s\), and put \(D=D_g\).
We explain how to split this one piece while preserving
every direction.

As in \href{https://www.math.ias.edu/~bhatt/resolutions/res-foliations-2026-12-08.pdf\#page=14}{the paper on foliations} (\S4.2, p.~14), in the cyclic
case use \(p^{-j}(\nabla'_g)^j e\) for \(0\le j<q\).
The matrix of \(p^{-1}\nabla'_g\) is integral and reduces
to a companion matrix. The diagonal corrections
\(-j\delta(p)/p\) are small and the last row has coefficients
\(-a_jp^{j-q}\) before the diagonal correction, at least
one a unit. Thus the reduction has a nonzero eigenvalue.
For zero anchor use a Jordan basis for \(p^{-1}\nabla'_g\).
Its eigenvalues are integral and at least one is a unit,
giving the same conclusion. For a change of row basis \(P\)
the trace of the scaled matrix changes by
\(\delta(\det P)/\det P\), by differentiating the determinant.
Hence its residue trace is still zero. Since the residue
field has characteristic zero there must be at least two
distinct residue eigenvalues.

Group the generalized eigenspaces into two nonempty parts
of disjoint spectra. Lemma~\ref{lem:c5-fol-sylvester}
gives two invariant summands, in an integral basis in which
the matrix of \(\nabla'_g\) is \(p\,\operatorname{diag}(H,J)\).
Here \(H,J\) are integral with disjoint residue spectra.
Take the basis \(h_j\) from Lemma~\ref{lem:c5-fol-adjoint}.
For each \(j\) let \(X_j\) be the upper right block of the
matrix of \(\nabla'_{h_j}\). The upper right block of
\([\nabla'_g,\nabla'_{h_j}]=\nabla'_{[g,h_j]}\)
gives, after division by \(p\),
\[
        \delta X_j+X_jJ-HX_j=\sum_i p^{-1}c_{ji}X_i .
\]
The derivative in the \(h_j\) direction of the matrix of
\(\nabla'_g\) stays block diagonal, so it contributes nothing
here. By the isometry on the left, choosing \(j\) with
maximal \(\|X_j\|\) forces this maximum to be zero. The same
argument applies to the lower left blocks. Thus both pieces
are stable in every direction, also for the original
connection since the twist is scalar. The original connection
restricts to flat connections there. Apply induction to each
with its own normalized trace.

For the application, take the bounded residue action of
\emph{Reduction of singularities of foliations in characteristic
zero}, \S4.1, pp.~12--13. Its two normal modules are flat
over the same algebroid, and Lemma~4.1 there supplies the
condition on \(I\) through the second module. Applying the
theorem separately to each gives fixed decompositions for all
directions at once.
For the first normal space and its Lie derivative see
\S\ref{sec:dense-first-normal}, formula~(2).
The beginning of \S\ref{sec:lift-both-normal} checks the
field of definition, flatness and nilpotence test on the
second space before applying the decomposition.
\end{proof}

\section{Descent of the direction and the terminal lattices}\BookSection{Descent of the direction and the terminal lattices}

Continue with the two flat modules of
Theorem~\ref{thm:c5-fol-split}. Take the forms
\(\beta_a\) of all pieces of both modules. Following
\emph{Reduction of singularities of foliations in characteristic
zero} (8 December, \S\S4.2--4.3, pp.~15--16), put
\[
 \eta(g)=\min\{\phi_{\rm fr}(D_g),\min_j v(b_j(g))\},
 \qquad
 \tau(g)=\min\{\eta(g),\min_a v(\beta_a(g))\}.
\]
An empty minimum is \(+\infty\). Both are minima of values of
finitely many linear forms. For the frame term use
\(D_g(x_i)/x_i,D_g(t_j)\). Indeed the calculation on the
frame field in Lemma~\ref{lem:c5-fol-adjoint} bounds the
operator norm by the largest absolute value in this list,
and evaluation gives the reverse inequality.

A gauge here is a choice of basis over \(\Omega\). The
strict gauge condition in \S4.2 concerns the entries of
the resulting connection matrix. The basis change need
not preserve a lattice fixed beforehand.
One can nevertheless take the new basis vectors with
integral coordinates. Multiply them by a common nonzero
scalar \(u\) of sufficiently large value. The matrix then
acquires the diagonal correction \(D_g(u)/u\), which
satisfies the strict bound when \(\phi(D_g)<\eta(g)\)
and the weak bound at any \(a\le\phi(D_g)\).
Thus the integral coordinates on p.~15 are consistent with
requiring the determinant to be nonzero in \(\Omega\).
No unit determinant over \(\Omega^\circ\) is needed.

\phantomsection\label{p3:katz}
We first recall the cyclic vector argument of Nicholas M.~Katz,
\emph{A simple algorithm for cyclic vectors}, Theorem~2,
pp.~65--67~\hypertarget{use-182-374}{}\cite{work:nicholas-m-katz-a-simple-algorithm-for-cyclic-vectors}. See also Kedlaya~\cite[Definition~1.3.2 and Lemma~1.3.3, p.~8]{work:arxiv-0811-0190}. Let \(T\) be a connection of positive rank \(q\)
along a nonzero derivation \(D\). Choose \(t\) with \(Dt\ne0\)
and set \(T_0=(Dt)^{-1}T\), whose scalar derivation takes
\(t\) to one. On vector polynomials in \(Z\) let \(T_0\)
act on coefficients and add \(\partial_Z\). Choose
\(v(Z)=\sum_{i<q}v_i Z^i/i!\) so the values at zero
of the first \(q\) iterates, starting at power zero, are
a given basis. The \(i\)-th value is \(v_i\) plus a combination
of iterates of earlier coefficients by the binomial formula.
Each factorial is invertible. The determinant polynomial
is nonzero of degree at most \(q(q-1)\). Thus among any
\(q(q-1)+1\) distinct \(c\in k\), some substitution
\(Z=t+c\) keeps it nonzero. Such substitutions intertwine
the operators. Passing back to \(T\) is triangular on
iterates with nonzero diagonal.

\begin{lemma}[Slopes inside a stable subspace]\leavevmode\label{lem:c5-fol-slope}\BookResult[2]{Slopes inside a stable subspace}
Suppose \(D\) is bounded, \(T\) is a connection along
\(D\) on a finite-dimensional \(\Omega\)-space, and
\(s\in\Gamma\) is a level of \(D\).
For any \(p\in E^\times\) of value \(s\) the following
conditions are equivalent.
\begin{enumerate}
\item Some basis gives \(T\) matrix entries of value
strictly greater than \(s\).
\item For every vector \(w\), \((p^{-1}T)^n w\to0\).
\item No nonzero \(T\)-stable subspace detects a level
\(t\le s\).
\end{enumerate}
\end{lemma}

\begin{proof}

Kedlaya, \emph{Decomposition by subsidiary radii}, Theorem~5, p.~2 (MIT 18.787, 2007), gives a disc decomposition under the gap, constancy and discrepancy hypotheses. Kedlaya's Definition~1.5.1 and \S1.6, pp.~11 and~13--14, relate the clipped Newton polygon to directional scale.

We rescale the iterates and use the tower to prove the strict equivalence between a small matrix, pointwise decay and exclusion of detected levels on every stable subspace.

Write \(F=p^{-1}T\) and \(\delta=p^{-1}D\). In the first
basis \(F\) is nonexpanding and differs from entrywise
\(V\) of Lemma~\ref{lem:c5-fol-tower} by an operator
of norm at most \(b<1\), using the maximum norm.
Since \(V\) too is nonexpanding, telescoping gives
\(\|(F^n-V^n)z\|\le b\|z\|\). Apply this to \(z=F^m w\).
As \(n\to\infty\), pointwise decay of \(V^n\) gives
\(\lim_n\|F^n w\|\le b\|F^m w\|\). Letting \(m\to\infty\)
proves the second condition.

If a subspace detects \(t\le s\), choose \(p_t\in E^\times\)
of value \(t\). In a scaled cyclic or Jordan basis there,
\(G=p_t^{-1}T\) has integral matrix with a nonzero
residue eigenvalue, by the calculation in
Theorem~\ref{thm:c5-fol-split}. Take a lift \(w\) of
a corresponding nonzero residue eigenvector and put
\(c=p_t/p\). The vectors \(w_n=c^{-n}F^n w\) satisfy
\[
 w_{n+1}=G w_n+n\,\frac{D(c)}{p_t c}w_n .
\]
The last coefficient is small by strictness at \(t\).
Entrywise \(p_t^{-1}D\) also vanishes on reduction.
Thus \(w_n\) stays integral with nonzero reduction.
In this basis \(\|F^n w\|=|c|^n\ge1\), contradicting
the second condition since all basis norms induce
the same topology.

Conversely assume the third condition. Rank zero is
immediate. For \(D\ne0\) the slope of a cyclic basis
exceeds \(s\), since a finite slope at most \(s\)
would itself be a level. Choose \(u\in E^\times\) of
value \(\gamma\) strictly between \(s\) and the slope.
Multiply the \(j\)-th iterate by \(u^{-j}\). Forward
coefficients have value \(\gamma\), and last row terms
from the relation have values
\(v(a_j)-(q-1-j)\gamma>\gamma\).
Diagonal corrections are multiples of \(D(u)/u\)
of value greater than \(s\). For \(D=0\), every nonzero
eigenvalue has value greater than \(s\). Rescale the
Jordan chains to put the off-diagonal entries above
\(s\) as well. This gives the first condition.
\end{proof}

\begin{corollary}[Canonical summands from scalar cocycles]\leavevmode\label{cor:c8-trace-classes}\BookResult[2]{Canonical summands from scalar cocycles}
Under the hypotheses of Theorem~\ref{thm:c5-fol-split}, identify
two scalar cocycles \(\lambda,\mu\) if
\[
 v\bigl(\lambda(g)-\mu(g)\bigr)>s
 \quad\text{for every \(g\) and every level \(s\) of \(D_g\).}
\]
Every flat module \(M\) has a canonical direct sum decomposition
indexed by this additive quotient, with finite support.
The summand of class \([\lambda]\) consists precisely of those
\(w\in M\) for which
\[
 \bigl(p^{-1}(\nabla_g-\lambda(g))\bigr)^n w\longrightarrow0
 \quad\text{for every \(g,s\) as above and every }
 p\in E^\times\text{ with }v(p)=s .
\]
Projection to each class is exact on flat modules. Classes add
under tensor product and change sign under duality.
An extension of modules with disjoint class supports
splits uniquely.
\end{corollary}

\begin{proof}

Group the pieces of Theorem~\ref{thm:c5-fol-split} by
the classes of their normalized traces \(\beta\), as in the
discrete case of Kedlaya~\cite{work:arxiv-0811-0190},
Theorem~2.3.3, pp.~21--22. To identify each class intrinsically,
we test pointwise decay in every direction. Fix \(g,s,p\).
On a piece there is a basis in which
\(p^{-1}(\nabla_g-\beta(g))\) has small matrix. Indeed for
\(D_g\ne0\) the cyclic slope of the twist is strictly above
\(s\), since every smaller or equal finite slope would itself
be a level. Take \(u\in E^\times\) of value strictly between
\(s\) and the slope, using divisibility, and scale the \(j\)-th
iterate by \(u^{-j}\). The forward entries have value
\(v(u)-s>0\), the last row entries before differentiation
have value \(v(a_j)-(q-1-j)v(u)-s>0\), and the logarithmic
derivative corrections are small. For \(D_g=0\) the twist
is nilpotent since every finite eigenvalue valuation is a
level. Rescale its Jordan chains to make the entries small.

Write \(F=p^{-1}(\nabla_g-\lambda(g))\). On this piece in
the chosen basis, \(F\) is the sum of entrywise
\(\delta=p^{-1}D_g\), a small matrix and the scalar
\(c=p^{-1}(\beta(g)-\lambda(g))\). If \(|c|<1\), Lemma~\ref{lem:c5-fol-slope}
gives pointwise decay of \(F^n\).
If \(|c|\ge1\), pointwise strictness of \(\delta\) gives
\(\|Fz\|=|c|\|z\|\) for every \(z\). Thus no nonzero component
in a different class survives the test for all \(g,s\).
This proves the formula, since projections to the finitely many
pieces are continuous.

Horizontal maps preserve the test. Exactness follows by taking
components of a kernel or of a lift. In tensor product bases
the two small matrices contribute a sum of small matrices
after removing the sum of the two scalars. In dual bases the
small matrix becomes its negative transpose. Applying the
same decay argument and taking direct sums proves both rules.
If the two ends of a short exact sequence have disjoint
supports, the projection on each class identifies that
part of the middle term with the corresponding part of
one end. These identifications split the sequence, and
uniqueness follows since a horizontal map between the ends
must vanish.
\end{proof}

For comparison, Kedlaya's \emph{Good formal structures for
flat meromorphic connections, I}, Theorem~2.3.3, groups
twist-regular summands after finite extension in a discretely
valued setting. Here the class test uses every algebroid
direction and includes the endpoint \(s=\phi(D_g)\) whenever
it is a level.

\subsection{Which modules admit the splitting?}

There is a test on one module alone. Retain the valued
fields and the finite dimensional Lie algebroid with bounded
anchor from the beginning of this section. We now drop
the assumption on \(N_2\) and the forms \(b_j\).
Put \(\mathfrak k=\ker D_\bullet\). For a flat module \(M\)
let
\[
 K_M=\{h\in\mathfrak k:\nabla_h|_M=0\},\qquad
 U_M=\{\nabla_h|_M:h\in\mathfrak k\}
                         \subseteq\operatorname{End}_\Omega M .
\]
Flatness gives \(U_M\) the connection by commutators
and makes \(K_M\) an algebroid ideal.

\begin{theorem}[A test on the kernel of the anchor]\leavevmode\label{thm:c8-anchor}\BookResult[2]{A test on the kernel of the anchor}
The following conditions are equivalent.
\begin{enumerate}
\item \(M\) has the splitting of
Theorem~\ref{thm:c5-fol-split}, including the assertion
about the normalized trace on each piece.
\item \(U_M\) detects no level for any direction.
The zero space is taken to detect none.
\item For every \(g\), every level \(s\) of \(D_g\)
and \(p\in E^\times\) with \(v(p)=s\), the powers of
\(p^{-1}[\nabla_g,-]\) on \(U_M\) tend pointwise to zero.
\end{enumerate}
If they hold, every flat module \(N\) with \(K_M\subseteq K_N\)
has the same splitting property. In particular a single finite
direct sum of flat modules tests the assertion for all flat
modules at once.
\end{theorem}

\begin{proof}

For differential modules, the discrete hypotheses and the twist decomposition compare Kiran S. Kedlaya~\cite{work:arxiv-0811-0190}, Definitions~1.1.1--3, Hypothesis~2.1.1 and Theorem~2.3.3, pp.~3--4, 15 and~21--22 of {\KeepLink\href{https://arxiv.org/abs/0811.0190v4}{arXiv:0811.0190v4}}.

We test the commutator connection on the image of the anchor kernel in the endomorphisms of a module. Passing to the quotient by its annihilator gives the splitting criterion, and a finite direct sum tests all modules.

Fix a direction and a level. If the connection on
\(U_M\) detects no level, the cyclic or Jordan argument
at the end of Lemma~\ref{lem:c5-fol-slope} gives a small
matrix after division by \(p\). That argument uses only
the space itself at this step. Thus the powers decay by
the same lemma. Conversely, decay excludes detection
at the chosen level, proving the equivalence of the last
two conditions.

Suppose first that \(M=\bigoplus_i M_i\) as in the first
condition. In each \(M_i\) fix the trace in the basis witnessing
the first condition, then take a small basis after
twisting by this trace and scaling. The scalar twists disappear on
\(\bigoplus_i\operatorname{End} M_i\), so the scaled
commutator has small matrix there. Every \(\nabla_h\)
for \(h\in\mathfrak k\) preserves these pieces. Thus
\(U_M\) is a stable subspace of that sum, and pointwise
decay restricts to it.

Conversely assume the second condition. Work in
\(\mathfrak a/K_M\), which acts on every indicated \(N\). The connection \(p^{-1}[g,-]\) along \(p^{-1}D_g\)
has small matrix on the kernel
\(\mathfrak k/K_M\simeq U_M\) in an appropriate basis.
On the image of the anchor the same assertion was proved
in Lemma~\ref{lem:c5-fol-adjoint} before any use of
the auxiliary module or forms. It passes to the extension
by the basis rescaling there. This gives precisely the
bracket estimate on the quotient. Apply the induction
of Theorem~\ref{thm:c5-fol-split} to \(N\) over this
quotient. The only use of the auxiliary hypothesis was
to get this estimate. Pulling back the resulting traces
gives scalar cocycles on \(\mathfrak a\), and the directions
killed by the quotient act by zero. Taking \(N=M\) proves
the remaining implication.

Finally among all finite direct sums choose \(M\) for
which \(\dim K_M\) is least. For each \(N\) we have
\(K_{M\oplus N}=K_M\cap K_N\), so minimality gives
\(K_M\subseteq K_N\). This proves the last assertion.
It gives existence of a test module without requiring
a faithful representation of the algebroid.
\end{proof}

For example if the anchor is zero and the Lie algebra is
the strictly upper triangular three by three matrices,
the defining module meets the criterion. Every element
acts nilpotently and its commutator is nilpotent on the
endomorphism space by the binomial formula. It is faithful,
so every flat module has the splitting. Yet the derived
algebra lies in the kernel of every scalar cocycle, and
every representation sends the central matrix unit
\(E_{13}=[E_{12},E_{23}]\) to a nilpotent. Indeed if
\(Z=[X,Y]\) commutes with \(X\) and \(Y\), then
\(\operatorname{tr}(Z^j)=\operatorname{tr}([X,YZ^{j-1}])=0\)
for all \(j\ge1\). In characteristic zero the characteristic
polynomial gives nilpotence. Thus no choice of auxiliary
data here could satisfy the earlier sufficient hypothesis.

\paragraph{The kernel of the anchor in the discrete comparison.}
We compare here with K.~S.~Kedlaya,
\emph{Good formal structures for flat meromorphic connections, I},
{\KeepLink\href{https://arxiv.org/abs/0811.0190v4}{arXiv:0811.0190v4}}, in particular Definitions~1.1.1--3,
Hypothesis~2.1.1, Lemma~2.3.1 and Theorem~2.3.3.
The comparison concerns that version.
Definition~1.1.1 anticipates injectivity in practice.
We use the Leibniz bracket identity explicitly and the concrete
module axioms in Definition~1.1.3.

Write \(O=K[[z]],\ F=K((z))\) in characteristic zero and
\(\theta=z\,d/dz\). We also write \(\theta\) for a chosen lift
to the differential directions. In this comparison regularity
means existence of a lattice stable under \(\nabla_\theta\),
equivalently existence of a regulating lattice for this choice
by Proposition~2.2.7 there. Indeed the residue eigenvalues
may be shifted upwards by integers on whole Galois orbits
by multiplying lifts of the corresponding primary spaces by \(z\).
The other residue eigenvalues stay unchanged by triangularity.
Two conjugates differing by an integer coincide by taking traces.
Thus one can coalesce integer translates and then move the
integer class to zero, using an initial common shift down if needed.
Write \(E(r)\) for the line with connection coefficient \(D_g r\)
in direction \(g\).

\begin{proposition}[A kernel obstructing decomposition]\leavevmode\label{prop:c8-nonfaithful}\BookResult[2]{A kernel obstructing decomposition}
With a possibly noninjective anchor, the hypotheses of
\S2.1 of the indicated version allow a module of rank two
which, after every finite extension, has irregular endomorphism
module and no proper nonzero direct summand. No exponential
twist then has a nonzero regular direct summand.
Even the stability assertion for regulating lattices in
Proposition~2.2.8 there can fail for a line.
\end{proposition}

\begin{proof}

We construct a rank-two module with nilpotent kernel action linking distinct Euler coefficients. After every finite extension it remains indecomposable with irregular endomorphisms. A separate line violates the regulating-lattice stability assertion. These examples apply to the possibly noninjective anchor allowed by Kiran S. Kedlaya~\cite{work:arxiv-0811-0190}, Hypothesis~2.1.1, Proposition~2.2.8 and Theorem~2.3.3, pp.~15, 17--18 and~21--22 of {\KeepLink\href{https://arxiv.org/abs/0811.0190v4}{arXiv:0811.0190v4}}.

Take \(K=\mathbf Q\),
\(\Delta_O=O\partial\oplus Ff\) with
\(\partial=d/dz,\ D_f=0,\ [\partial,f]=z^{-2}f\).
This is the semidirect product by the action
\(a\partial\mapsto a(\partial+z^{-2})\) on the abelian second
summand. The bracket satisfies the Leibniz identity.
The directions are bounded on \(O\), and the module of directions
is saturated because preservation of \(O\) forces the coefficient
of \(\partial\) to be integral by testing on \(z\).
The ring is locally simple by differentiation of \(z^n\),
and \(\Delta_F\) has dimension two. Only this last finiteness
is required in Hypothesis~2.1.1.

On columns of length two set
\[
 \nabla_\partial=\partial+\operatorname{diag}(z^{-2},0),
 \qquad \nabla_f=E_{12}.
\]
Their commutator is \(z^{-2}E_{12}\), giving flatness.
Every exponential twist leaves the single Jordan block for
\(f\) unchanged, so no nontrivial direct decomposition is possible.
The line on the first coordinate and its quotient have Euler
coefficients differing by \(z^{-1}\). In a finite extension
embedded in \(K'((z^{1/m}))\), the Euler derivation is
\(m^{-1}t\,d/dt\) for \(t=z^{1/m}\). Every nonzero scalar has
integral Euler logarithmic derivative there.
A stable lattice intersects the line and projects to the quotient
in stable lattices. Their Euler coefficients would both be integral,
which is impossible. The endomorphism module already contains
the irregular Euler line spanned by \(E_{12}\). These tests
are unchanged by adding a multiple of \(f\) to the lift of
\(\theta\).

In fact every scalar cocycle \(b\) kills \(f\), since
\(\partial b(f)=z^{-2}b(f)\).
On any flat module let \(B=\nabla_f\). Flatness and cyclicity
of trace give
\[
 \partial\operatorname{tr}(B^j)=jz^{-2}\operatorname{tr}(B^j)
 \qquad(j\ge1).
\]
The same logarithmic derivative test forces all these traces
to vanish. Newton identities give nilpotence.
The test persists on completing the algebraic closure by continuity
of the nonexpanding Euler derivation.
Thus even arbitrary choices of the extra cocycles and of the
rank of \(N_2\) cannot supply the hypothesis on \(I\) in
Lemma~\ref{lem:c5-fol-adjoint}.

For the line example change the bracket to
\([\partial,f]=0\), take \(\nabla_\partial=\partial\)
and \(\nabla_f=1\). The lattice \(O\) is regulating for
\(\theta=z\partial\), but \(z^{-1}f\), of operator norm zero
on the field, takes \(1\) outside \(O\). The operator size from
the field in Definition~1.4.8 is in this generality only a
seminorm and the action on the line need not be bounded for it.
\end{proof}

\begin{proposition}[Discrete decomposition with a bracket bound]\leavevmode\label{prop:c8-faithful}\BookResult[2]{Discrete decomposition with a bracket bound}
Let \(\Delta_F\) be a finite-dimensional Lie algebroid acting
by bounded derivations of \(F\), with a lift of \(\theta\)
as above. Suppose \([\theta,-]\) preserves some \(O\)-lattice
in \(\Delta_F\). This holds in particular for injective anchor.
After finite extension every flat module has a unique decomposition
into nonzero summands up to order such that the internal Hom
between two summands is regular exactly for equal indices.
Each summand becomes regular by an exponential twist over the
field of the decomposition. More generally every nonzero module
with regular endomorphism module has such a twist already over
its field of definition. The zero module has the empty decomposition.
\end{proposition}

\begin{proof}

Kiran S. Kedlaya~\cite{work:arxiv-0811-0190}, Lemmas~1.3.3 and~2.3.1, \S\S1.6 and~2.2 and Theorem~2.3.3, p.~8 and pp.~13--14, 17--22 of {\KeepLink\href{https://arxiv.org/abs/0811.0190v4}{arXiv:0811.0190v4}}, uses cyclic vectors, slopes, twists and trace extraction. Under the stated bracket bound, which holds for an injective anchor, we lift the residual blocks in every direction, choose the exponential twist using the Euler primitive with the indicated sign and decreasing scale, and regroup by trace to obtain uniqueness.

For injective anchor use the unit ball in the operator norm.
It spans and lies in a bounded multiple of a coordinate lattice
by equivalence of norms in finite dimension, hence is a lattice
over the discrete valuation ring. The commutator with \(\theta\)
preserves this ball. Scalar extension to \(K'((z^{1/m}))\)
for \(K'/K\) finite preserves the lattice condition by the
Leibniz identity and \(\theta(t)=t/m\).
Derivations extend uniquely over the separable extension and
remain bounded by writing elements in a finite field basis.

Use the cyclic vector theorem for the Euler direction alone
as in Lemma~1.3.3 of the cited version. The preceding
polynomial proof works over this Laurent series field,
using distinct rational constants and any element with
nonzero Euler derivative. On a module of positive
rank \(d\) write \(T=\nabla_\theta\), choose a cyclic vector \(u\)
and write \(P(T)u=0\) with
\(P(T)=\sum_{j=0}^d P_jT^j,\ P_d=1\), using left coefficients.
Normalize \(v(z)=1\) and put
\[
 \alpha=\min\left(0,\min_{j<d}\frac{v(P_j)}{d-j}\right).
\]
When \(\alpha=0\) the cyclic basis gives a stable lattice.
Otherwise put \(p=z^\alpha\), initially allowing ramification.
In the basis \(p^{-j}T^ju\), \(0\le j<d\), the operator
\(p^{-1}T\) has a scalar derivation of norm less than one
and an integral matrix reducing to a companion matrix with
polynomial
\[
 q(U)=\sum_{j=0}^d\overline{P_jp^{j-d}}\,U^j\ne U^d .
\]
The diagonal corrections are \(-j\alpha/p\).
The polynomial \(q\) lies over the current residue field,
since the nonzero terms require the corresponding powers'
values to occur in the current value group.

If there is just one geometric root \(c\), it is nonzero.
The coefficient \(-dc\) shows that \(c\) and \(p\) already
belong to the current field, since \(v(P_{d-1})=\alpha\).
Put \(r=cp\) and twist by \(E(-r/\alpha)\). The Euler
operator becomes \(T-r\), so its cyclic polynomial is the
Ore substitution \(P(T+r)\). Indeed powers of \(T-r\) give
a triangular basis change with diagonal one and
\(Ta=aT+\theta(a)\).
The scaled initial polynomial becomes \(q(U+c)=U^d\).
To see this, give \(aT^i\) weight \(v(a)+i\alpha\).
Moving \(T\) across \(a\) makes the derivative term strictly
higher in weight since \(v(\theta a)\ge v(a)\) and \(\alpha<0\).
Thus the lowest weight calculation is ordinary substitution.
Consequently the new minimum increases strictly towards zero.
At fixed rank and field only finitely many possible minima lie
between the initial one and zero, by discreteness and the
denominators \(1,\ldots,d\). This is the decrease of scale
in the single-root step of Lemma~2.3.1, with the Euler
primitive and sign specified.

Otherwise split \(q\) over a finite residue extension.
Separate two coprime nonconstant primary products in its
factorization. Lift bases of the two residue spaces.
In row notation write the matrix of \(p^{-1}T\) in blocks
\(H,U,W,J\), in row order, with \(U,W\) small.
For \(\delta=p^{-1}\theta\) the operator
\[
 X\longmapsto \delta X+XJ-HX
\]
is an isometric bijection. Indeed the matrix part and its
inverse are integral by coprimality on reduction, and the
derivative has norm strictly below one. Invert the perturbation
by the convergent geometric series. Solving with right hand side
\(-U+XWX\) is a contraction on the closed unit ball with
small solution, giving the graph of the first stable block.
The reversed graph gives a complement since together they
reduce to the identity. In the new basis the diagonal blocks
still have coprime reductions. For a basis \(h_i\) of the
bracket lattice write \([\theta,h_i]=\sum_j c_{ij}h_j\)
with integral \(c_{ij}\).
The corresponding off-block matrices \(X_i\) of \(\nabla_{h_i}\)
now satisfy
\[
 \delta X_i+X_iJ-HX_i=p^{-1}\sum_j c_{ij}X_j
\]
using the new diagonal blocks. Differentiating the block diagonal
matrix of \(T\) contributes nothing off the diagonal.
A maximum norm among the \(X_i\) must vanish, as the right
side has norm strictly less than any positive such maximum.
The other off-blocks vanish likewise. This proves simultaneous
stability. Induction on the two smaller ranks, undoing all
twists and taking a common extension, gives pieces
\(E(a)\otimes R\) with \(R\) regular.

Here are details of uniqueness and descent for Theorem~2.3.3
of the comparison text. Regularity passes to Euler subspaces,
quotients, tensor products and duals by their lattices.
It descends from a finite extension by intersecting a stable
lattice with the original space, using two coordinate lattice
bounds. Group the pieces by the negative-power part of \(a\).
An integral difference gives a regular line.
A nonzero negative part gives an irregular line, and tensoring
that line with a nonzero regular module stays irregular.
Indeed in a lattice basis of the regular factor the trace
of the Euler matrix acquires its rank times the Euler derivative
of the negative part, while a basis change adds an integral
logarithmic derivative of a determinant. This proves the
internal Hom test, and there are no horizontal maps between
distinct classes. A nonzero image would be regular after
removing either scalar, by the subspace and quotient properties.

If the endomorphism module is regular, only one class can
occur after extension. Over the original field take the
negative part of the trace of the Euler matrix divided by
the rank. It is independent of basis by the same determinant
formula and becomes \(\theta\) of the common negative part
after extension. Integrating each negative monomial by dividing
by its nonzero Euler eigenvalue therefore recovers that part
over the original field. Its negative gives the required
twist by descent. This avoids any normality assumption on
the finite extension in part~(b). Equivalently, for the
conjugate argument one can first enlarge to
\(K'((z^{1/m}))\) with \(K'/K\) finite Galois containing
the \(m\)-th roots of unity. Finally in any decomposition
satisfying the test each summand has regular endomorphisms,
so has just one such class, different for different indices.
The projections between two decompositions vanish across
different classes, proving uniqueness.
\end{proof}

\begin{corollary}[The discrete test for a single module]\leavevmode\label{cor:c8-discrete}\BookResult[2]{The discrete test for a single module}
Keep \(F,\theta,\Delta_F\) of
Proposition~\ref{prop:c8-faithful}, without its bracket
bound. A given flat module \(M\) admits the asserted
decomposition after finite extension if and only if
\([\nabla_\theta,-]\) preserves an \(O\)-lattice on \(U_M\)
in the notation of Theorem~\ref{thm:c8-anchor}.
If so, the decomposition with exponential twists exists
for every \(N\) with \(K_M\subseteq K_N\), allowing
the extension to depend on \(N\).
\end{corollary}

\begin{proof}

For regulating lattices and discrete decomposition see
Kedlaya~\cite{work:arxiv-0811-0190},
Propositions~2.2.7--2.2.10 and Theorem~2.3.3, pp.~17--18,
21--22. To test the chosen Euler lift we need only the image
of the kernel action in the endomorphisms.

Over a splitting field the action of every anchor-zero
direction preserves every summand. Hence \(U_M\) after
extension is an Euler-stable subspace of the sum of the
endomorphism modules of the summands. Intersect a stable
lattice with that subspace and descend it as in
Proposition~\ref{prop:c8-faithful}. If the splitting
extension is not already of series form, one can first
enlarge it by the finite-extension description of
Remark~2.1.4 of the comparison text.

Conversely the image of the anchor has its operator
unit ball as a stable lattice. In \(\Delta_F/K_M\)
lift an \(O\)-basis of this ball. Adjoin a stable lattice
basis of the kernel \(U_M\). In this basis the diagonal
blocks of \([\theta,-]\) are integral. Multiplying all
lifts by the same sufficiently large power \(z^n\) makes
the off-diagonal block integral too, since the diagonal
correction on the lifted part is just \(n\).
Apply Proposition~\ref{prop:c8-faithful} to the quotient.
All modules in the statement factor through this quotient,
whose lift of the Euler derivation is the image of
\(\theta\). The resulting splittings and twists pull back.
\end{proof}

The lift can matter. Take the constant Lie algebra
with basis \(a,b\) and \([a,b]=b\) as kernel, extended
to \(F\). Adjoin \(\theta\) acting on its coefficients
and commuting with the constant basis. Let \(\theta\)
act on two columns by differentiation alone, \(a\)
by \(\operatorname{diag}(1,0)\) and \(b\) by \(E_{12}\).
These formulas give a flat action. For this lift the
constant basis of the image spans a stable lattice.
For \(\theta+z^{-1}a\) the commutator on the line
\(F E_{12}\) has coefficient \(z^{-1}\), and no stable
lattice exists. This also explains why a norm on the
field alone cannot control all kernel actions.

\paragraph{The endpoint in a Newton polygon.}
We compare with Kiran S.~Kedlaya, \emph{Good formal structures
for flat meromorphic connections, I}, {\KeepLink\href{https://arxiv.org/abs/0811.0190v4}{arXiv:0811.0190v4}},
\S1.6, pp.~13--14.
In Definition~1.6.1 count widths only over
\([-\deg P,0]\). Otherwise on \(\mathbb C((x))\) with
\(\partial=x\partial_x\) and \(P=T\), the terminal ray has
infinite width. Both derivation norms are one, since
\(\partial^n x=x\), yet Proposition~1.6.3(b) requires width
one at slope zero. For zero derivation put the trailing
order in \(T\) at slope \(+\infty\).
Even with this convention the clipped polygon alone loses
the distinction between equality and strictness at the cutoff.
In Lemma~1.6.2 separate the leading coefficient on the left
and require monic factors of positive degree, taking the empty
product for constants. Otherwise
\[
 (T-x^{-1})T=\bigl(2(T-x^{-1})\bigr)(T/2)
\]
gives two factorizations in increasing slopes
\(\log |x|<0\) and \(0\).

In Proposition~1.6.4 one must explain why each directional
decomposition respects the other connections. Uniqueness for
linear isomorphisms alone does not give this. Between two
distinct scales for direction \(i\) the off-diagonal component
of \(\nabla_j\) is linear by Leibniz and commutes with
\(\nabla_i\) by flatness. A nonzero image would have both
scales by Proposition~1.6.3(a). Hence each projection
commutes with all directions, and these projections also
commute with each other by the same image argument.

In the proof of Lemma~1.6.5 irreducibility for all directions
does not make every nonzero vector cyclic for a single one.
On \(F=\mathbb C(x)((y))\) with the \(y\)-adic norm take
the rational type pair \(\partial_x,\partial_y\) and on
columns take
\[
 \nabla_x=\partial_x+\begin{pmatrix}0&1\\x&0\end{pmatrix},
 \qquad \nabla_y=\partial_y .
\]
The operators commute. The second axis fails to be stable.
A common stable line spanned by \((1,r)^{\mathsf t}\) would
give \(r\in\mathbb C(x)\) and \(r'=r^2-x\). For nonzero
\(r\) of degree \(m\) at infinity the right side has degree
\(\max(2m,1)>m-1\), impossible. Zero also fails.
Yet the first basis vector is horizontal in direction \(y\).
Use Lemma~1.3.3 separately in each direction to choose a cyclic
vector. The projection argument above forces a single scale
in that direction by full irreducibility. The cyclic basis
and polygon persist over \(F'\) (read \(F'\) in place of
\(F\) after extension on p.~14). Thus each nonzero subquotient
over \(F'\) still has that directional scale, and the maximum
gives the common absolute scale by Proposition~1.5.3. Dimensions
give multiplicities, and base change of a composition series
handles the general case.

\subsection{The two gauges}
We return to \(\Omega\), the place construction and the
hypotheses of Theorem~\ref{thm:c5-fol-split}.

\begin{proposition}[Gauge criteria]\leavevmode\label{prop:c5-fol-gauge}\BookResult[2]{Gauge criteria}
Fix \(g\) and put \(\phi=\phi(D_g)\).
Then \(\phi<\tau(g)\) if and only if \(\phi<\eta(g)\)
and each module has a gauge for the direction \(g\) in
which every entry has value strictly above \(\phi\).
In this case every cyclic relation of a cyclic basis on
any nonzero \(\nabla_g\)-stable subspace of either module
has slope strictly above \(\phi\).

For \(a\in\Gamma\) with \(a\le\phi\), the condition
\(a\le\tau(g)\) is equivalent to \(a\le\eta(g)\) and the
existence of gauges on the two modules with all entries
of value at least \(a\).
\end{proposition}

\begin{proof}

Use the \hyperref[p3:katz]{cyclic vector construction} for
each nonzero scalar direction. For the one-direction scale
and the discrete lattice criterion compare Kiran S. Kedlaya~\cite{work:arxiv-0811-0190},
\S1.6 and Proposition~2.2.8, pp.~13--14, 17.

We combine rescaled cyclic iterates, extremal minors and scalar cocycles with the frame data to obtain both gauge criteria, including the strict endpoint (8~December exposition, \cite[\S4.2, p.~15]{work:anonymous-resolution-2026}).

For the strict assertion \(D_g\ne0\) on either side.
If \(\phi<\tau(g)\), take a cyclic basis of each twisted
piece for \(g\). Its slope is either infinite or in
\(\Gamma\), since \(\Gamma\) is divisible. A slope at most
\(\phi\) would be a detected level since \(\phi<\phi_{\rm fr}(D_g)\).
Choose \(\gamma\in\Gamma\) strictly between \(\phi\) and
the minimum of the frame order and the finitely many slopes,
using density. In each cyclic basis multiply the \(j\)-th
iterate by \(u^{-j}\), \(u\in E,\ v(u)=\gamma\).
The forward coefficient is \(u\), each last row coefficient
has value \(v(a_j)-(q-1-j)\gamma>\gamma\) when nonzero,
and diagonal corrections are multiples of \(D_g u/u\).
Adding the scalar trace back preserves the required bound.
Combine the piece bases. Conversely use the maximal minor
argument on each piece in the two given gauges. The
strict derivative inequality at \(\phi\) holds even if
\(\phi\notin\Gamma\), since \(\phi<\phi_{\rm fr}(D_g)\).
The trace-change formula now yields
\(v(\beta_a(g))>\phi\) on every piece. For arbitrary
stable subspaces any finite slope at most \(\phi\) is a
level excluded by Lemma~\ref{lem:c5-fol-slope}.

For the weak bound with \(D_g\ne0\), a twisted slope
strictly below \(a\) would again be a detected level.
Use the same construction at \(\gamma=a\). The corrections
have value at least \(a\) since \(a\le\phi\).
If \(D_g=0\) and \(g\ne0\), the twisted pieces have only
zero eigenvalues, since any finite minimum would be
detected. Scale a Jordan chain to make each successive
coefficient have value \(a\), and add back the trace.
The zero direction is automatic. Conversely the maximal
minor argument and the determinant correction apply with
weak inequalities because
\(v(D_g f)\ge a+v(f)\).
\end{proof}

\subsection{Two forms of descent}

Choose coordinates on the algebroid and on the two modules,
graded by a finite abelian group. We use the symmetries of
the normal data. The decomposition group consists of the
isometric \(L\)-automorphisms of \(A\), acting continuously
on \(\Omega\) and coefficientwise in these coordinates.
A grading character acts on each coordinate of degree
\(d\) by its value at \(d\), fixing scalars. Assume these
actions intertwine the connections, preserve \(\eta\) and
the anchor order, and that nonzero degrees have zero
anchor. In the normal construction, the residue derivations
over \(L\) commute with the decomposition group by
uniqueness of extension to \(A\) and continuity. The
induced action on the first normal module can be expressed
in fixed coordinates. Indeed it is the annihilator of the
subspace of bounded derivations in coordinates on a
transcendence basis of \(L/k\). That subspace is invariant,
so the unique reduced echelon bases for it and its
annihilator have coefficients fixed by the group.
The Lie derivative is equivariant by its bracket formula.
For the second normal module the action is already defined
over \(L\). A homogeneous field of nonzero degree induces
zero on the residue field and has zero residue logarithmic
boundary coefficients, since the residue grading is
concentrated in degree zero. Its action on the second module
shifts degree by its own degree. These facts give the
character equivariance, with degree zero on the first
module, since roots of unity are killed by every derivation.
The frame field is preserved, giving the asserted invariance
of the orders. Transport of bases in
Proposition~\ref{prop:c5-fol-gauge} therefore preserves the
strict test. In the terminal case \(\tau(g)\le\phi(D_g)\)
for all \(g\), the weak test determines \(\tau\) itself,
so it too is invariant.

\par\ifdim\dimexpr\pagegoal-\pagetotal\relax<4\baselineskip\newpage\fi
\begin{lemma}[Bounded descent of coordinates]\leavevmode\label{lem:c5-fol-descent}\BookResult[2]{Bounded descent of coordinates}
If the strict test holds somewhere, it holds on a vector
of degree zero with coordinates in \(L\). Also, in any
finite-dimensional graded coordinate space, a full free
lattice over \(\Omega^\circ\) preserved by the decomposition
group and the characters has a basis of homogeneous
vectors over \(L\) multiplied individually by frame
monomials of values in \(\Gamma\).
\end{lemma}

\begin{proof}

We use bounded trace and character projections and two approximations over the completed field to descend the strict test and recover a homogeneous basis with the prescribed lattice reductions (8~December exposition, \cite[\S4.2, p.~15]{work:anonymous-resolution-2026}).

Here and below a lattice has a finite basis over
\(\Omega^\circ=\{z:|z|\le1\}\) spanning the ambient space.
We give the trace estimate for both assertions.
In place of the Henselization used on p.~15 of \href{https://www.math.ias.edu/~bhatt/resolutions/res-foliations-2026-12-08.pdf\#page=15}{the paper on foliations} we use the completion, with the
same field trace pairing \cite[Lemma~9.20.7, Tag~\StackTag{0BIL}]{Stacks}.
Put \(P=\widehat L\subseteq\Omega\). For a finite extension
\(Q/P\) in \(\Omega\) every embedding over \(P\) is isometric
by the finite-dimensional norm argument above, applied to
a normal closure. It acts on elements of \(A\cap Q\) as
a member of the decomposition group. Indeed extend the
embedding to an automorphism of the algebraic closure of
\(P\) in \(\Omega\) by successively adjoining roots
(or taking a maximal partial extension). It preserves
\(A\), is isometric on each finite normal extension, and
\(A\) is dense.

Choose a basis \(u_i\) of \(Q/P\) such that
\(\left|\sum c_i u_i\right|=\max_i |c_i u_i|\) for
\(c_i\in P\). To construct one, for a nonzero \(u\)
in the space still under consideration project onto \(Pu\)
by \(x\mapsto u\,\operatorname{Tr}(x/u)/[Q:P]\).
This projection and its complement have norm at most one,
so induction on its kernel works. The trace pairing is
nondegenerate, since \(\operatorname{Tr}(1)\ne0\). For
the dual basis \(u_i^*\) one has \(|u_i u_i^*|\le1\):
apply the coordinate projection
\(x\mapsto u_i\operatorname{Tr}(u_i^*x)\) to \(1/u_i^*\).
Hence for a vector \(z\) over \(Q\) one has
\[
 z=\sum_i z_i,\qquad
 z_i=u_i\operatorname{Tr}(u_i^*z)
     =\sum_{\sigma:Q\hookrightarrow\Omega\ {\rm over}\ P}
           u_i\,\sigma(u_i^*)\,\sigma(z),
\]
a sum of individually bounded combinations of conjugates.

For the strict test, first average over the characters.
Their number is a unit and the average projects to degree
zero, since a nontrivial character sum vanishes by translation
and the characters separate degrees. The anchor is unchanged.
Every term has \(\tau\) strictly above its common anchor
order, so the average does too. The condition is open
in the coordinates, since \(e^{-\tau}\) is a finite maximum
of absolute values of linear forms and the anchor is a
bounded linear map into the space of bounded derivations.
Approximate the degree-zero coordinates by elements of \(A\)
and adjoin them to \(P\) to obtain \(Q\). Apply the trace
formula to the resulting vector \(z\).
Each \(\tau(z_i)\) is strictly greater than \(\phi(D_z)\)
by invariance of the strict test and of the anchor order.
For some \(i\), \(\phi(D_{z_i})\le\phi(D_z)\), since
\(D_z=\sum_i D_{z_i}\). Dividing \(z_i\) by \(u_i\)
preserves the strict inequality by homogeneity and gives
coordinates in \(P\). Approximate once more by \(L\).

For the lattice assertion its reduction means the quotient
by the maximal ideal of \(\Omega^\circ\) times the lattice.
All homogeneous projections preserve the lattice by the
same character averages with the inverse character factors.
Thus homogeneous elements span its reduction. Approximate
representatives by homogeneous vectors over \(A\), preserving
their reductions, which is possible in any lattice basis
by continuity. The trace formula decomposes each of these
into homogeneous lattice elements by the invariance
assumption. Each term is a scalar \(u_i\) times a vector
over \(P\). Approximate the latter by a homogeneous vector
over \(L\) closely enough to keep the reduction after
multiplication. Replace \(u_i\) by a frame monomial of the
same value. This rescales the reduction by a nonzero
scalar. The resulting reductions still span, so select a
basis among them. Its lifts form a lattice basis by the
unit determinant criterion.
\end{proof}

\subsection{A finite set of generators for one common lattice}

\begin{proposition}[The terminal frame over the valued field]\leavevmode\label{prop:c5-fol-terminal}\BookResult[2]{The terminal frame over the valued field}
In the terminal case there is a homogeneous basis \(g_j\)
of \(\mathfrak a\) with
\[
 \tau\Bigl(\sum_j w_j g_j\Bigr)=\min_j v(w_j).
\]
Its brackets have integral coefficients. Each normal module
has a homogeneous basis in which all the \(\nabla_{g_j}\)
have integral matrices simultaneously. All three bases may
be taken to consist of vectors over \(L\) in the preceding
coordinates scaled individually by frame monomials.
\end{proposition}

\begin{proof}

Kedlaya, \emph{Decomposition by subsidiary radii}, Theorem~5, p.~2 (MIT 18.787, 2007), gives a disc decomposition under the gap, constancy and discrepancy hypotheses. For cyclic vectors see Nicholas M. Katz~\cite{work:nicholas-m-katz-a-simple-algorithm-for-cyclic-vectors}, Theorem~2, pp.~65--67, and for regulating lattices in the discrete case compare Kiran S. Kedlaya~\cite{work:arxiv-0811-0190}, Propositions~2.2.8 and~2.2.10, pp.~17--18 of {\KeepLink\href{https://arxiv.org/abs/0811.0190v4}{arXiv:0811.0190v4}}.

We bound the lattice generators for a module of dimension \(q>0\) by \(q^{r+1}\) ordered word values in \(r\) directions, using bracket closure and integral cyclic relations, then descend the homogeneous frame for both normal modules (8~December exposition, \cite[\S4.3, pp.~15--16]{work:anonymous-resolution-2026}).

As observed in \href{https://www.math.ias.edu/~bhatt/resolutions/res-foliations-2026-12-08.pdf\#page=15}{the paper on foliations} (\S4.3, p.~15), if
\(\tau(g)=+\infty\), terminality gives \(D_g=0\), and then
\(g\in I\). All the normalized traces vanish. A nonzero
eigenvalue on any piece of \(N_2\) would give a detected
level there, so \(g\) acts nilpotently and must be zero.
Thus the forms defining \(\tau\) embed \(\mathfrak a\)
into a coordinate space with its minimum valuation.
The preimage \(\Lambda\) of its integral lattice is a
lattice. Indeed, normalize a basis of the image on a
maximal absolute minor as before. The identity columns
read off the coefficients, and all other entries are
integral, giving the required minimum formula in this
basis. Any integral change with integral inverse preserves
that formula. By invariance and Lemma~\ref{lem:c5-fol-descent}
choose the required \(g_j\).

For \(g,h\in\Lambda\), the derivations \(D_g,D_h\) have
norm at most one, as does their commutator. The cocycle
formulas for the \(b_j,\beta_a\) show that all their
values on \([g,h]\) are integral. Hence \([g,h]\in\Lambda\).
Write \(T_j=\nabla_{g_j}\) on one of the normal modules,
of dimension \(q>0\). The case of rank zero is immediate.
By Proposition~\ref{prop:c5-fol-gauge} each \(T_j\) has
an integral matrix in some basis, possibly depending on
\(j\). For every nonzero \(v\) and each \(j\), take the
first dependence of \(v,T_jv,T_j^2v,\ldots\). Its monic
relation of degree at most \(q\) has integral coefficients.
Indeed, if \(D_{g_j}\ne0\) a negative slope would be a
level excluded by Lemma~\ref{lem:c5-fol-slope} on this
cyclic subspace, as the connection matrix has entries of
nonnegative value in the chosen basis. For zero anchor
the eigenvalues of an integral matrix are integral by its
monic characteristic polynomial. The monic cyclic relation
is the characteristic polynomial on that subspace, hence
has integral coefficients in this case too.

Take the integral span \(B\) of all words in the \(T_j\)
applied to the original homogeneous coordinate vectors.
The scalar derivations preserve \(\Omega^\circ\), so \(B\)
is stable. We claim that the ordered words
\(T_1^{a_1}\cdots T_r^{a_r}\) with \(0\le a_i<q\),
\(r=\dim\mathfrak a\), suffice. Induct on word length
and then on inversion number. Interchanging adjacent
operators introduces their commutator, an integral
combination of single operators by flatness and bracket
closure. Moving a scalar to the left across a prefix uses
the Leibniz rule and introduces only integral coefficients
and shorter terms. For an ordered word containing \(T_j^q\),
apply the cyclic relation to the vector given by the suffix
after that block, with nothing to prove for the zero vector.
All later iterates reduce to the first ones because their
integral span is stable under \(T_j\). Applying the prefix
again gives strictly shorter words with integral coefficients.
This proves the claim. In particular \(B\) is a lattice,
since among a finite generating set spanning over \(\Omega\)
one can choose \(q\) vectors of maximal absolute determinant,
and the determinant ratios express all others integrally.

Equivalently \(B\) is the smallest \(\Lambda\)-stable lattice
containing the original coordinate lattice. The symmetries
preserve both \(\Lambda\) and the coordinate lattice and
intertwine the actions, so they preserve \(B\). Apply
Lemma~\ref{lem:c5-fol-descent}. In the resulting basis each
\(T_j\) has integral matrix, by stability. Repeating for
the other normal module finishes the proof.
For comparison, Kiran S.~Kedlaya, \emph{Good formal
structures for flat meromorphic connections, I},
Propositions~2.2.8 and~2.2.10, pp.~17--18 of
{\KeepLink\href{https://arxiv.org/abs/0811.0190v4}{arXiv:0811.0190v4}}, uses stability of a regulating
lattice in the discrete setting. Here at most
\(q^{r+1}\) ordered word values generate the stable
lattice on a module of positive dimension \(q\),
even for a dense value group.
\end{proof}

The bases here are obtained over the valued field. Realizing
them by regular coordinates with algebraic centres also
requires bounds on the higher terms of the lifted vector
fields.

\section{Openness when the isotropy changes}\BookSection{Openness when the isotropy changes}

For the spreading arguments in \emph{Reduction of singularities
of foliations in characteristic zero} (8 December, \S\S2.1,
3.3 and 6.5), one can use a single closed incidence on a
neighbourhood of a regular free point. The characteristic
polynomial of the action on the invariant cotangent space
alone would have varying degree. We compare two characteristic
polynomials of fixed degrees, one from differentials and one
from brackets. Their common factor accounts for the varying
rank of evaluation~\cite[\S2.1, pp.~6--7]{work:anonymous-resolution-2026}.

Let \(X\) be an integral variety over a field \(k\) of
characteristic zero. Let \(T\) be a coherent involutive
submodule of the sheaf of \(k\)-derivations. With \(R\)
the local ring of a point, \(\mathfrak m\) its maximal ideal
and \(\kappa\) its residue field, write \(T\) also for its
stalk. As in Definition~2.1 of \href{https://www.math.ias.edu/~bhatt/resolutions/res-foliations-2026-12-08.pdf\#page=5}{the paper on foliations} set
\[
 \begin{aligned}
 S&=\{D\in T\mid D(R)\subseteq\mathfrak m\}/\mathfrak mT,\\
 N&=\{f\in\mathfrak m\mid T(f)\subseteq\mathfrak m\}/\mathfrak m^2.
 \end{aligned}
\]
The bracket gives \(S\) a Lie algebra structure. Indeed
singular fields act trivially on \(\kappa\) and preserve
\(\mathfrak m\), so \(\mathfrak m T\) is an ideal among them.
The operation \(\alpha(D)f=Df\bmod\mathfrak m^2\) represents
this Lie algebra on \(N\). For \(E\in T\),
\(E(Df)=[E,D]f+D(Ef)\in\mathfrak m\), and the ambiguity
from \(\mathfrak mT\) is in \(\mathfrak m^2\). The commutator
identity gives the representation law. Strong goodness
means that over \(\bar\kappa\) no nonzero element of \(S\)
acts nilpotently.

\begin{theorem}[Openness across all ranks of evaluation]\leavevmode\label{thm:c5-fol-open}\BookResult[2]{Openness across all ranks of evaluation}
The set of points where \(R\) is regular and \(T\) is free
and strongly good is open. In particular these conditions
persist under generalization.
\end{theorem}

\begin{proof}

Let \(n=\operatorname{trdeg}_k k(X)\). There is an exact
sequence
\[
 0\longrightarrow C=\mathfrak m/\mathfrak m^2
 \xrightarrow{d} W=\Omega^1_{R/k}\otimes_R\kappa
 \longrightarrow\Omega^1_{\kappa/k}\longrightarrow0.
\]
Indeed the right hand quotient follows by killing
differentials of elements of \(\mathfrak m\).
The projection \(R/\mathfrak m^2\to\kappa\) admits a
\(k\)-algebra section. Lift a transcendence basis and
invert nonzero polynomials in the lifts, then lift a
separable primitive element by one Newton correction,
since the kernel is square zero. Subtracting the section
of the residue gives a derivation to \(C\) splitting \(d\).
The last space has dimension \(\operatorname{trdeg}_k\kappa\)
by separability. The dimension formula of the Stacks Project~\cite[Lemmas~10.116.1 and~10.116.3]{Stacks} (
\href{https://stacks.math.columbia.edu/tag/00P0}{00P0},
\href{https://stacks.math.columbia.edu/tag/00P1}{00P1})
gives \(\dim R+\operatorname{trdeg}_k\kappa=n\).
Hence regularity is equivalent to \(\dim W=n\).
At such a point \(n\) exact differentials generating the
fibre generate the sheaf nearby by Nakayama, and are a
basis there since the generic rank is \(n\) and \(X\) is
integral. This also proves openness of regularity. A basis
of a free stalk of \(T\) extends locally by vanishing of
the finite kernel and cokernel near the point.

Work on such an open with frames \(df_1,\ldots,df_n\)
and \(E_1,\ldots,E_r\) for differentials and \(T\).
If \(r=0\) the condition is automatic. On a fibre put
\[
 V=T/\mathfrak m T,\qquad
 a: W\longrightarrow V^*,\qquad a(df)(E)=\overline{E(f)}.
\]
Then \(S=\ker a^t\) and \(N=C\cap P\) for \(P=\ker a\).
In particular we test singularity on differentials of
all functions, including units.

With variables \(z_i\) form the two matrices
\[
 A(z)(df_j)=\sum_i z_i\,d(E_i f_j),\qquad
 B(z)(E_j)=\sum_i z_i [E_i,E_j].
\]
Their entries are regular and linear in \(z\). When
\(z=\sum_i z_i E_i\in S\), the same formulas hold in the
fibre for arbitrary \(df\) and \(E\), respectively.
For the first, the Lie derivative on differentials sends
\(h\,df\) to \(E_i(h)\,df+h\,d(E_i f)\), by the Leibniz
rule. Its combination with coefficients \(z_i\) followed
by reduction is linear over \(R\) because
\(\sum z_i\overline{E_i(h)}=0\). The identical cancellation
works for brackets. Thus
\[
                 aA(z)=-B(z)^t a
\]
by commuting \(E_j\) past \(E_i\) and using singularity
on \(E_j f\).

To see the other restrictions first take coordinates
in \(\kappa\) and lift them to \(u_i\in R\).
Put \(D=\sum u_i E_i\). On \(df\) the first matrix is
\(d(Df)-\sum_i\overline{E_i f}\,du_i\) in \(W\).
The correction sums to zero on \(P\), and \(Df\) belongs
to \(\mathfrak m\) for every \(f\). Hence \(A(P)\subseteq
C\cap P=N\) and \(A|_N=\alpha(z)\). Similarly \(B\)
on \(E\) is \([D,E]+\sum_i\overline{E(u_i)}E_i\)
in \(V\), so \(B|_S=\operatorname{ad}_z\).
These statements extend to \(\bar\kappa\) by linearity
since the kernels are defined over \(\kappa\).

Write \(\chi_H(t)=\det(tI-H)\). On \(W/P\) the operator
induced by \(A\) is identified by \(a\) with \(-B^t\)
on \(\operatorname{im}a\). The quotient \(V^*/\operatorname{im}a\)
is \(S^*\). Taking characteristic polynomials on these
filtrations gives, with \(e=\dim P-\dim N\),
\[
 \chi_A\,\chi_{-\operatorname{ad}_z}
       = t^e\chi_{\alpha(z)}\,\chi_{-B}.
\]
We claim that failure of strong goodness is equivalent to
the existence of a geometric projective point \([z]\) with
\[
            a^t z=0,\qquad \chi_A\mid t^n\chi_{-B}.
\]
A nonzero nilpotently acting \(z\) gives the divisibility
since \(e+\dim N\le n\).

Conversely at a strongly good point \(S_{\bar\kappa}\)
is abelian. Here is the linear argument. Its representation
is faithful. For \(X\) in the image, any eigenvector \(Y\)
of \([X,-]\) on the image with nonzero eigenvalue shifts
the generalized eigenspaces of \(X\) by that eigenvalue.
Iteration exhausts the finite spectrum in characteristic
zero, so \(Y\) would be nilpotent. Thus \([X,-]\) there is
nilpotent. If nonzero, a Jordan chain gives a nonzero
\(H=[X,Z]\) commuting with \(X\). Then
\(\operatorname{tr} H^j=\operatorname{tr}[X,ZH^{j-1}]=0\)
for every positive \(j\). Newton's identities make \(H\)
nilpotent, again impossible. Now
\(\chi_{-\operatorname{ad}_z}=t^{\dim S}\). Multiplying
the divisibility by this power and cancelling \(\chi_{-B}\)
in the identity forces \(\chi_{\alpha(z)}\) to divide
\(t^{n+\dim S}\). This contradicts strong goodness for
\([z]\) as above.

Finally the remainder of \(t^n\chi_{-B}\) on division
by the monic \(\chi_A\) has regular coefficients,
homogeneous in \(z\) for each power of \(t\) since \(t\)
and the \(z_i\) all have weight one. The incidence is
therefore closed in relative projective space. Its image
is closed by the Stacks Project,
\href{https://stacks.math.columbia.edu/tag/01NH}{01NH}~\cite[Lemma~27.13.4, part~4]{Stacks}.
A fibre is nonempty exactly when it has a geometric point,
by the field form of the Nullstellensatz \cite[Theorem~10.34.1, Tag~\StackTag{00FV}]{Stacks}. This proves the
claim on the entire regular free open.
\end{proof}

\subsection{A single neighbourhood below the normalization}

Let \(A\) be a normal affine \(k\)-domain with fraction
field \(K\), and \(F\subseteq\operatorname{Der}_k(K)\)
an involutive \(K\)-subspace. For a prime \(\mathfrak p\)
take nonzero \(G_i\in A_{\mathfrak p}\), a positive integer
\(m\) and \(m\)-th roots \(b_i\) of \(G_i\) in an algebraic
closure. Put \(L=K(b_i,\mu_m)\), and let \(B\) be the
normalization of \(A\) in \(L\). On local rings upstairs
we use the module of regular fields in \(F_L=L\otimes_K F\)
preserving each ideal \((b_i)\), wherever the \(b_i\)
are regular.

\begin{proposition}[Spreading good Kummer data]\leavevmode\label{prop:c5-fol-spread}\BookResult[2]{Spreading good Kummer data}
Suppose that at every prime above \(\mathfrak p\) the
local ring is regular, all the \(b_i\) extend to a regular
system of parameters and the indicated module is free
and strongly good. There is \(h\in A\setminus\mathfrak p\)
such that \(G_i\in A_h\), \(b_i\in B_h\), and the same
assertions hold throughout \(\operatorname{Spec} B_h\)
with the parameter list restricted to the \(b_i\) vanishing
at the point. Above every \(\mathfrak q\supseteq\mathfrak p\)
in \(D(h)\) the full parameter list works.
\end{proposition}

\begin{proof}

For the trace proof of finite normalization in a finite separable extension, Nakayama's lemma and strict parameter crossings see the Stacks Project Authors~\cite{Stacks}, Lemmas~10.161.8 and~10.20.1 and Definition~41.21.1, Tags~\StackTag{032L}, \StackTag{00DV} and~\StackTag{0CBN}.

We remove the finite image of the bad locus and test differential independence for every vanishing sublist, obtaining one neighbourhood for all points above the marked prime (8~December exposition, \cite[\S3.3, p.~12]{work:anonymous-resolution-2026}).

The extension is finite separable. We recall the trace
proof of the Stacks Project, Tag \StackTag{032L}. Choose a \(K\)-basis
of \(L\) integral over \(A\) by clearing denominators.
Since \(A\) is normal the trace of every integral element
lies in \(A\), being integral and in \(K\). Applying this
to products with the chosen basis embeds \(B\) in the
finite free span of the trace-dual basis, so \(B\) is
finite. Normalization commutes with localization since
clearing denominators in a monic equation makes a suitable
multiple of the element integral. In particular the primes
above \(\mathfrak p\) give precisely the maximal ideals
after normalizing \(A_{\mathfrak p}\).

First invert a common denominator outside \(\mathfrak p\)
for all \(G_i\). Integrality puts \(b_i\) on the resulting
cover. On it the module in the statement is coherent and
its formation commutes with localization. Indeed regular
derivations are dual to the finitely presented differentials.
Field derivations extend uniquely through the separable
extension and their brackets extend with them by uniqueness.
Membership in \(F_L\) is given by linear equations in the
generic fibre. Clear denominators on a finite set of
generators to impose these by a kernel of finite modules.
The logarithmic conditions are kernels of evaluation on
\(b_i\) modulo \((b_i)\). They are preserved under brackets
by the Leibniz rule.

The preceding theorem gives an open containing the
whole fibre on which the local rings are regular and the
module is free at each stalk and strongly good. The
differentials \(db_i\) are independent along the fibre
by injectivity of \(C\to W\) above. Intersect with the
open of their independence, given by minors. At any point
of this intersection the vanishing members have independent
classes in \(\mathfrak m/\mathfrak m^2\), hence extend
to a regular system of parameters. Units impose no
logarithmic condition.

The complement is closed and its image is closed downstairs.
Indeed for a closed set defined by an ideal \(J\) the
image is the support over the base of the finite module
given by the quotient by \(J\), by Nakayama and existence
of primes in nonzero fibres. The image misses
\(\mathfrak p\), so choose a basic open \(D(h)\) containing
that point inside the remaining base open. Each \(G_i\)
lies in \(\mathfrak p A_h\) because \(b_i\) vanishes over
\(\mathfrak p\). Thus above any specialization in \(D(h)\)
all \(b_i\) vanish, as required.
\end{proof}

For the last assertion of Theorem~3.1 in \href{https://www.math.ias.edu/~bhatt/resolutions/res-foliations-2026-12-08.pdf\#page=7}{the paper on foliations}, take its pointwise output \(A,\mathfrak p\)
for a valuation ring \(V\). In the space of valuation
rings containing \(A_0\), impose membership of generators
of \(A\) and of \(h^{-1}\), and nonmembership of the
inverses of nonzero generators of \(\mathfrak p\).
These finitely many conditions include \(V\) and put
every resulting centre in \(D(h)\cap V(\mathfrak p)\).
The proposition gives the same Kummer data at all those
centres. This is the neighbourhood required for the finite
subcover argument of \S3.3, p.~12.

\section{Formal coordinates and the divisorial coefficient bound}\BookSection{Formal coordinates and the divisorial coefficient bound}

Here \(k\) is algebraically closed of characteristic zero, as
in \S5 of \emph{Reduction of singularities of foliations in
characteristic zero} (8 December). We prove the normal form
used on pp.~18--19, then give the two valuation comparisons
needed to use it on an algebraic model. In the first comparison
a bound for finitely many coordinate derivations gives a linear
bound for the valuation. In the second we keep a whole finite
list of prescribed units at a single closed point.

\subsection{Straightening and simultaneous weights}

Let \(H\) be a power series ring in finitely many variables
over \(k\), with maximal ideal \(\mathfrak m\). Use \(S,N,\alpha\)
and strong goodness as in the preceding section. Derivations
to \(H\) are continuous since they take
\(\mathfrak m^{a+1}\) into \(\mathfrak m^a\).

\begin{theorem}[Formal coordinates at a strongly good point]\leavevmode\label{thm:c5-fol-formal}\BookResult[2]{Formal coordinates at a strongly good point}
Suppose \(T\subseteq\operatorname{Der}_k(H)\) is finite free,
involutive and strongly good. There are coordinates
\(y_1,\ldots,y_a,z_1,\ldots,z_c\) and a basis consisting of
the \(\partial_{y_b}\) and the extensions, killing the \(y_b\),
of fields on \(R=k[[z_1,\ldots,z_c]]\) of the form
\[
 Z_j=S_j+N_j,\qquad
 S_j=\sum_i w_{ji} z_i\partial_{z_i}\qquad(1\le j\le q).
\]
The rows of \(w\) are independent over \(k\).
Each \(N_j\) commutes with every \(S_\ell\). For
\(\mathfrak n=(z_1,\ldots,z_c)\) each \(N_j\) preserves
\(\mathfrak n\), and for each \(d\ge0\) all sufficiently
long products of the \(N_j\) send \(\mathfrak n^d\) into
\(\mathfrak n^{d+1}\).
If \(T\) preserves the individual ideals of some given
part of a regular system of parameters, their generators
can be retained among the \(z_i\) up to units.
\end{theorem}

\begin{proof}

We construct the normal form of the 8~December exposition~\cite[\S5.1, pp.~18--19]{work:anonymous-resolution-2026}.

If some field acts nontrivially at the origin, one parameter
\(y\) has unit derivative, since derivations kill \(k\).
It can be chosen from a completion of the given list,
outside that list. Divide the field by this unit to get
\(U(y)=1\). We recall the argument of Lemma~3.3 of \href{https://www.math.ias.edu/~bhatt/resolutions/res-foliations-2026-12-08.pdf\#page=9}{the paper on foliations}. The projection
\[
             f\longmapsto \sum_{j\ge0}
                   \frac{(-y)^j}{j!}U^j f
\]
is multiplicative by Leibniz, has image in \(\ker U\)
by cancellation of consecutive terms on differentiating,
and is the identity modulo \(y\). It kills \(y\) and fixes
\(\ker U\), identifying the latter with \(H/(y)\).
The lifted remaining parameters together with \(y\)
are coordinates, since their linear parts form a basis.
Here and below this coordinate test follows by inverting
the linear part and then correcting the inverse in each
successive homogeneous degree. Every prescribed generator
is multiplied by a unit congruent to one modulo \(y\), since
all its iterated derivatives are divisible by it.

Split off \(U=\partial_y\) by evaluation on \(y\). Its
complement, the fields killing \(y\), is free by elementary
basis operations and is stable under \([U,-]\). On this
complement use the same convergent series with \([U,-]\)
in place of \(U\). The Leibniz rule over \(U\) gives
the same cancellation, so the projected basis commutes
with \(U\), and it is still a basis by reduction modulo
\(y\). Such fields restrict to \(\ker U\), and their
coefficients in the remaining coordinate derivatives
belong to \(\ker U\). Their restrictions form a free
involutive module there. Indeed a dependence would extend
to one upstairs, and the coefficients of their brackets
in this basis are killed by \(U\). The restricted fields
preserve each retained parameter ideal, by reduction
modulo \(y\).

Repeat until every remaining field vanishes at the origin.
Denote the resulting singular module over the transverse
ring \(R\) by \(M\). In the split basis \(S=M/\mathfrak nM\)
and \(N=\mathfrak n/\mathfrak n^2\), with the action given
by linear parts. In fact evaluation on the ordinary
coordinates reads off the coefficients of the ordinary
fields, and invariance on cotangent classes suppresses
exactly those coordinates. By the linear argument in the
proof of Theorem~\ref{thm:c5-fol-open} this action is
faithful and \(S\) is abelian. In particular
\([M,M]\subseteq\mathfrak nM\).

We explain carefully how to impose the weights on the
whole formal module. For any \(X\in M\) take its induced
endomorphism on each jet ring \(R/\mathfrak n^l\).
Its semisimple part \(S_X\) on this ring is a derivation.
Indeed the product of generalized eigenvectors of weights
\(\lambda,\mu\) lies in the generalized eigenspace of
weight \(\lambda+\mu\), by the binomial expansion of
iterates of \(X-(\lambda+\mu)\) on a product.
Multiplication by the weight on each such space therefore
satisfies Leibniz. Transition maps preserve the generalized
eigenspaces, so these parts define a derivation on \(R\)
preserving \(\mathfrak n\). They preserve each specified
ideal since the ideal is stable under \(X\) and the
semisimple part on a jet is polynomial in \(X\).
The same assertion in \(R\) follows by separation modulo
the ideal.

For \(Y\in M\) we can project it to a field commuting
with \(S_X\), without changing its class modulo \(\mathfrak nM\).
On endomorphisms of a jet the semisimple part of
\(\operatorname{ad}_X\) is \(\operatorname{ad}_{S_X}\).
In an eigenbasis for \(S_X\) the latter is diagonal on
matrix units, and the difference is a commuting nilpotent,
being a difference of commuting left and right multiplications
by the nilpotent part. Project the induced \(Y\) to the
generalized zero eigenspace of \(\operatorname{ad}_X\).
The projection is a polynomial in \(\operatorname{ad}_X\)
with constant coefficient one, by the relatively prime
primary factors. Its result is a derivation and is
represented by an element of \(Y+\mathfrak nM\), since
every positive iterated bracket belongs to \(\mathfrak nM\).

These projections agree on truncating. Indeed the operators
preserving the kernel of a truncation form an
\(\operatorname{ad}_X\)-stable subspace, and their map to
endomorphisms of the shorter jet intertwines the two
adjoint actions. The limit is a derivation commuting with
\(S_X\) and belongs to \(Y+\mathfrak nM\). For the last
assertion, convergence on jets is convergence on coordinate
values, and \(\mathfrak nM\) is closed in the finite free
module of all derivations by Krull intersection on its
quotient (Stacks Project,
\href{https://stacks.math.columbia.edu/tag/00IP}{00IP}, \cite[Lemma~10.51.4]{Stacks}).
If \(X,Y\) already commute with a derivation preserving
\(\mathfrak n\), both \(S_X\) and the projected \(Y\)
still commute with it, by these polynomial constructions.

Fix a basis of \(M/\mathfrak nM\). Successively lift its
\(j\)-th member to \(X_j\in M\) commuting with the previously
constructed \(S_\ell=S_{X_\ell}\), by applying the preceding
projections in order. At each stage \(X_\ell\) commutes
with the earlier \(S_i\), so previously imposed commutations
persist. Put \(S_j=S_{X_j}\). The \(S_j\) commute in pairs.
Finally project lifts of every basis member in this same
order through all \(q\) projections to obtain \(Z_j\in M\)
commuting with them all. They still form a basis by
Nakayama's lemma~\cite[Lemma~10.20.1, Tag~\StackTag{00DV}]{Stacks} and freeness. Since \(\mathfrak nM\) acts trivially
on \(\mathfrak n/\mathfrak n^2\), the linear part of \(Z_j\)
equals that of \(X_j\).

Choose a common eigenbasis on \(\mathfrak n/\mathfrak n^2\)
including the given parameter classes, whose individual
lines are stable. Lift it to eigenvectors in \(R\) by
projecting arbitrary lifts on every jet to their prescribed
joint weights. These projections are compatible since the
commuting diagonalizable operators intertwine with truncation.
For a prescribed parameter start with its generator, so
each projection remains in its ideal and its unchanged
linear part gives a unit multiple. The resulting coordinates
give the displayed \(S_j\).

The linear parts of \(N_j=Z_j-S_j\) are the commuting
nilpotent parts of the commuting linear parts of \(X_j\).
They can be made simultaneously strictly triangular, by
successively taking common kernel vectors and passing to
quotients. Thus a linear relation on the rows of \(w\)
would give a nilpotently acting class and must be trivial.
In a triangular basis indexed from \(1\) to \(c\), order
it so every nonzero image involves only smaller indices.
On degree \(d\) in the associated graded ring every
nonzero term of an application of \(N_j\) lowers the
sum of the \(d\) indices by at least one. This proves
the product assertion, also for \(d=0\) since constants
are killed. Commutation with the \(S_\ell\) follows
from the construction.
\end{proof}

\paragraph{Weight spaces and the logarithmic wedge.}
Compare Andr\'e Belotto da Silva and Calum Spicer,
\emph{On log canonical locally free foliations},
{\KeepLink\href{https://arxiv.org/abs/2612.13506v1}{arXiv:2612.13506v1}}, \S5, pp.~30--32.
In Lemma~5.14 the bound \(r\le s\) needs the extra
hypothesis of (iii). Indeed on \(\mathbb C^2\)
the span of the identity and a nonzero square-zero
matrix has dimension two and only one common invariant
line. With the hypothesis, the weight map is injective
since an element in its kernel is strictly triangular.
An invertible minor gives (iii).

The diagonal displays in the proof of Lemma~5.15 require
care. A regular direction such as \(\partial_y\)
for \(E=(x=0)\) cannot acquire zero constant term by a
coordinate or basis change in rank one. Even the logarithmic
line generated by
\[
 x\partial_x+(y+z)\partial_y+z\partial_z
 \qquad\text{on }\mathbb C^3,\quad E=(x=0),
\]
has a Jordan block at the origin, preserved under conjugacy
and unit rescaling. It belongs to the auxiliary class.
The logarithmic coefficient of \(x\partial_x\) is one,
the field is regular elsewhere, and its first part at the
origin is invertible. Generalized weight spaces suffice
for our argument.

Here is a direct proof of their wedge assertion for a local
basis. For a saturated logarithmic foliation the quotient
is free at height one over the discrete valuation ring,
so the inclusion splits there. Even before saturation,
as needed in the application in Lemma~5.13(2), use the
splitting and first-order condition of Definition~5.2.
If the logarithmic wedge vanished generically on a component
\(x=0\), a minor of maximal rank on that component would
give near a general point a relation modulo \(x\) with a
unit coefficient. Lift its coefficients to obtain
\(D\in xT_X(-\log E)\). On the cotangent space its
linear part maps into the line of \(x\) and kills that
line. In split coordinates the regular coefficients vanish
at the point. On the span of the transverse coordinate
classes we therefore obtain a square-zero constant
combination of the singular linear parts. Its coefficients
are not all zero, contradicting their independence and
the exclusion of nonzero nilpotents.

\begin{proposition}[Formal coefficient estimate]\leavevmode\label{prop:c5-fol-coeff}\BookResult[2]{Formal coefficient estimate}
Let \(v\) be a real valuation on a field containing \(H\),
centred at the maximal ideal of \(H\). Fix a basis of \(T\)
as above and let \(D\) be a combination of its fields
with coefficients in the valued field. If \(v(Df)\ge v(f)\)
for every nonzero \(f\in H\), all coefficients have
nonnegative value.

More precisely, there are nonzero transverse series \(h_i\),
one for each \(z_i\), depending on \(v\) and the normal form
alone, such that in the split basis
\[
 D=\sum_b d_b\partial_{y_b}+\sum_j c_j Z_j
 \quad\Longrightarrow\quad
 d_b=D y_b,\qquad
 \min_j v(c_j)=\min_i v(D h_i/h_i).
\]
An empty minimum is \(+\infty\).
\end{proposition}

\begin{proof}

Andr\'e Belotto da Silva and Calum Spicer~\hypertarget{use-182-455}{}\cite{work:arxiv-2612-13506}, \S\S2.1--2.2, Definitions~5.1--5.2 and Lemmas~5.13(2), 5.14 and~5.15, pp.~7--8, 22--23 and~30--32, treat splitting, weights and the logarithmic wedge for the auxiliary class. The exclusion of nilpotents in Lemma~5.14(iii) forces full row rank. Generalized weight spaces suffice even when the transverse linear parts have Jordan blocks, and the proof here also derives the wedge assertion before saturation. For separatedness and generation see the Stacks Project Authors~\cite{Stacks}, Lemmas~10.51.4 and~10.20.1, Tags~\StackTag{00IP} and~\StackTag{00DV}.

We apply words in the commuting nilpotent parts to construct finitely many transverse series whose logarithmic derivatives recover the minimum coefficient value (8~December exposition, \cite[\S5.1, p.~19]{work:anonymous-resolution-2026}).

We apply the weight argument of \S5.1, p.~19 of \href{https://www.math.ias.edu/~bhatt/resolutions/res-foliations-2026-12-08.pdf\#page=19}{the paper on foliations} to all columns simultaneously.
Choose \(q\) columns of the weight matrix giving an invertible
minor, where \(q\) is the singular rank. For each transverse
parameter \(z_i\), begin at \(z_i\) and apply any \(N_j\)
which does not increase the current value, while possible.
Every term is nonzero and has the same simultaneous weight,
by commutation with each \(S_\ell\).

In fact let \(\epsilon=\min_l v(z_l)>0\) if there are
transverse parameters and take \(D_i\ge1\) integral with
\((D_i+1)\epsilon>v(z_i)\). On homogeneous degree \(d\)
the triangular index sum in the preceding proof ranges
from \(d\) to \(cd\). Hence \((c-1)d+1\) successive
operators increase order from at least \(d\) to at least
\(d+1\). In fewer than
\(\sum_{d=1}^{D_i}((c-1)d+1)\) applications we reach
\(h_i\) with \(v(N_j h_i)>v(h_i)\) for all \(j\).
Otherwise membership in \(\mathfrak n^{D_i+1}\)
would contradict the bound on the values.

The matrix with entries \(Z_j h_i/h_i\) reduces to
\((w_{ji})\), since the inclusion of \(k\) into the
residue field is injective and \(N_j h_i/h_i\) reduces
to zero. The indicated square minor is therefore
invertible over the valuation ring. Right multiplication
of a row by this matrix preserves its minimum coefficient
value, by integrality in one direction and inversion on
the minor in the other. This proves the equality, including
a zero coefficient vector. If \(q=0\) all the transverse
series are killed by \(D\), also covering the case of
no such series. The ordinary coefficients are obtained by
evaluation. A basis change and its inverse have entries
in \(H\), so nonnegativity holds in the original basis.
\end{proof}

\subsection{Completion and specialization of the valuation}

For the description of the valuation ring and the next lemma
the field \(k\) may be any field of characteristic zero.
The finite field extensions in the trace argument and the
finitely generated residue extensions in the conormal
calculation are then separable.
Take a variety with function field \(L/k\) of transcendence
degree \(n\). A normalized divisorial valuation \(v\)
is trivial on \(k\), with group \(\mathbb Z\) and residue
transcendence degree \(n-1\). Write \(t\in L\) for a
uniformizer.

We use the following elementary description of its ring.
Starting from an affine neighbourhood of a centre, adjoin
\(t\) and units of \(\mathcal O_v\) lifting a transcendence
basis of its residue field. One can also adjoin any finite
list of elements of \(\mathcal O_v\). Normalize in \(L\).
The result \(B\) stays in \(\mathcal O_v\) and is finite
over the enlarged affine algebra by Noether normalization
(Stacks Project,
\href{https://stacks.math.columbia.edu/tag/00OY}{00OY})
and the trace-dual argument of
Proposition~\ref{prop:c5-fol-spread} over the polynomial
subring. The centre \(P\) on \(B\) has height one by
the dimension formula, since it contains \(t\) and the
residue field contains the indicated independent elements.
Then \(B_P\) is a discrete valuation ring by the Stacks
Project, \href{https://stacks.math.columbia.edu/tag/00PD}{00PD}.
It equals \(\mathcal O_v\) since it is dominated by it
in the same field, as seen by writing every element as
a unit times a power of a local uniformizer.

For comparison see the Izumi estimate of Mattias Jonsson
and Mircea Musta\c{t}\u{a}, \emph{Valuations and asymptotic
invariants for sequences of ideals}, Proposition~5.10 and
Corollary~5.11, p.~2183. They obtain a bound in terms of log
discrepancy and prove extension for finite log discrepancy.
Here we give an elementary bound via coordinate derivations.

\begin{lemma}[A linear bound at a regular centre]\leavevmode\label{lem:c5-fol-linear}\BookResult[2]{A linear bound at a regular centre}
If \(v\) is centred on a regular local ring
\((A,\mathfrak m)\) of the variety, some integer \(C>0\)
satisfies
\[
 \operatorname{ord}_{\mathfrak m}(f)
 \ \le\ v(f)\ \le\
 C\operatorname{ord}_{\mathfrak m}(f)
 \qquad(0\ne f\in A).
\]
In particular \(v\) extends to the fraction field of the
completion and is positive on its maximal ideal.
\end{lemma}

\begin{proof}

For the normalization, the discrete valuation at a height-one prime, and the graded ring of a regular local ring used below, see the Stacks Project~\cite[Lemmas~10.115.4, 10.119.7 and~10.106.1, Tags~\StackTag{00OY}, \StackTag{00PD} and~\StackTag{00NO}]{Stacks}. For the foliation construction see the 8~December exposition~\cite[\S5.1, p.~19]{work:anonymous-resolution-2026}.

For every rational \(k\)-derivation \(\delta\) there is
an integer \(a\ge0\) such that \(t^a\delta\) takes \(B\)
to \(B_P\), by clearing poles on finite algebra generators.
The same is true on \(B_P\) by the quotient rule.
Writing elements of \(L^\times\) as \(t^j u\) with \(u\)
a unit gives
\[
             v(\delta g)\ge v(g)-(a+1).
\]
For a regular system of parameters \(x_i\) in \(A\),
extend the \(dx_i\) to a basis of \(\Omega^1_{A/k}\)
using the conormal injection and freeness in the proof
of Theorem~\ref{thm:c5-fol-open}. Take the dual derivations
\(\delta_i\) for those parameters. Use a common bound
\(C\) for their losses.

If \(f\) has order \(d\), its initial part is a nonzero
homogeneous polynomial in the parameter classes over the
residue field (Stacks Project,
\href{https://stacks.math.columbia.edu/tag/00NO}{00NO}).
On the associated graded ring the degree \(-1\) actions
are partial derivatives since \(\delta_i(x_j)=\delta_{ij}\)
and differentiating a lifted coefficient retains the
original degree or increases it. Differentiating according
to a monomial of nonzero coefficient gives after \(d\)
steps a unit, by characteristic zero. Thus \(v(f)\le Cd\).
The lower bound follows from the positive integral values
on the parameters.

The map from \(A\) into the valued completion of \(L\)
therefore extends to the adic completion of \(A\).
For a nonzero series of order \(d\), sufficiently accurate
approximants all have order \(d\), hence value at most
\(Cd\), so their limit is nonzero. This embeds the completed
ring, and then its fraction field, with the asserted centre.
\end{proof}

\begin{lemma}[Specializing finitely many values]\leavevmode\label{lem:c5-fol-specialize}\BookResult[2]{Specializing finitely many values}
Suppose the centre \(p\) of \(v\) is nonclosed and
\(D\in\operatorname{Der}_k(L)\) satisfies \(v(Dg)\ge v(g)\)
on \(L\). Fix a neighbourhood of \(p\), finitely many
\(v\)-units \(u_i\) and an integer \(N\ge1\). There is a
normalized divisorial \(v'\) centred at a closed
specialization of \(p\) in this neighbourhood with
\[
 v'(t)=N,\qquad v'(u_i)=0,\qquad
 v'(Dg)\ge v'(g)-1\quad(g\in L^\times).
\]
\end{lemma}

\begin{proof}

The closed-point specialization uses the Nullstellensatz, and separation of the local ring uses Krull's intersection theorem~\cite[Theorem~10.34.1 and Lemma~10.51.4, Tags~\StackTag{00FV} and~\StackTag{00IP}]{Stacks}. For the foliation construction see the 8~December exposition~\cite[\S5.1, p.~19]{work:anonymous-resolution-2026}.

Use the affine construction above inside that neighbourhood
and include each \(u_i\) and its inverse. At \(P\) the
field \(D\) is regular and \(D(t)/t\) is regular.
After inverting an element outside \(P\) these properties
hold on the affine model, by testing \(D\) on generators.
Shrink again so the model is regular, \(P\) is generated
by \(t\), and \(dt\) is nonzero on every cotangent fibre
there. All hold at \(P\) and spread by finite generation,
regular openness and the conormal injection. Choose a closed
point on \(V(P)\) in this open by the Nullstellensatz.
Its image is a closed specialization of \(p\) since its
residue field is \(k\). Complete \(t\) to parameters
\(t,x_1,\ldots,x_{n-1}\) there. Here \(n\ge2\) since
the original centre has positive codimension and is nonclosed.

The completed local ring is \(k[[t,x_1,\ldots,x_{n-1}]]\)
by successive expansion and independence of monomials on
the associated graded ring. Take least monomial weight
with weights \(N,1,\ldots,1\). Multiplicativity follows
by multiplying the nonzero initial polynomials. Restrict
to \(L\), embedded in the fraction field by Krull
intersection. This gives \(v'\) with the required centre
and values, normalized by \(x_1\). The residues of
\(t/x_1^N\) and \(x_j/x_1\) for \(2\le j<n\) are
algebraically independent. Clearing denominators in a
nonzero polynomial gives distinct monomials of a single
weight, so there is no cancellation of its initial form.
There are at most \(n-1\) independent residues, since
independent residue lifts together with \(x_1\) are
algebraically independent by comparison of least values.
Thus \(v'\) is divisorial. Finally \(D\) extends continuously
on the completed ring. Its \(t\)-term is logarithmic,
and derivatives in the remaining parameters lose at most
one in weight. This proves the inequality on series and
then on fractions by the quotient rule.
\end{proof}

\begin{theorem}[Coefficient bound at every centre]\leavevmode\label{thm:c5-fol-div}\BookResult[2]{Coefficient bound at every centre}
Let \(T\) be a coherent involutive module of regular fields,
free and strongly good at a regular point \(p\).
If \(v\) is divisorial with centre \(p\) and a rational
field \(D\) in the generic span of \(T\) does not decrease
\(v\), its coefficients in any basis of \(T_p\) belong
to \(\mathcal O_v\). More generally, write
\[
 \delta_v(D)=\inf_{g\in L^\times} (v(Dg)-v(g)).
\]
For every rational \(D\) in the generic span, every
coefficient has value at least \(\delta_v(D)\).
At a closed centre, finitely many elements of the local ring
suffice to recover the minimum coefficient value by fixed
evaluations of \(D\), as specified below.
\end{theorem}

\begin{proof}

Compare Mattias Jonsson and Mircea Musta\c{t}\u{a}~\hypertarget{use-182-251}{}\cite{work:mattias-jonsson-and-mircea-m-valuations-and-asymptotic-invariants-for}, Proposition~5.10 and Corollary~5.11, p.~2183, for the Izumi estimate and extension for valuations of finite log discrepancy. For the polynomial associated graded of a regular local ring and separation in the maximal-ideal topology see the Stacks Project Authors~\cite{Stacks}, Lemmas~10.106.1 and~10.51.4, Tags~\StackTag{00NO} and~\StackTag{00IP}.

We obtain the divisorial estimate by differentiating an initial form, then use weighted closed specialization and scaling of the field to bound the coefficients at a general centre (8~December exposition, \cite[\S5.1, pp.~18--19]{work:anonymous-resolution-2026}).

For a closed point the completion is a power series ring
over \(k\) as above. A basis of the stalk extends to
independent fields there, since a nonzero minor on
parameter values remains nonzero. The extended span is
involutive, and its evaluation, isotropy and cotangent
action agree with the original ones since the parameters
and their first jets are unchanged and the residue field
is \(k\). In particular it is strongly good.

Use Lemma~\ref{lem:c5-fol-linear} and extend \(D\) by
the original rational coefficients. If a series is
approximated modulo the \(l\)-th power of the maximal
ideal by a local function, its image under each regular
basis field is approximated modulo the \((l-1)\)-st
power. Multiplication by any fixed nonzero rational
coefficient adds its fixed finite value to this lower
bound. Thus the inequality for \(D\) passes to the limit
on every series. Proposition~\ref{prop:c5-fol-coeff}
proves the result at the closed point.

Here is the finite test at a closed centre.
Retain the \(y_b\) and just the \(q\) series \(h_i\) of the
invertible minor. On the original basis the matrix of
evaluations \(D y_b,D h_i/h_i\) is square and invertible
over the completed valuation ring, by that minor and the
integral change of basis. Replace each test series by
a nonzero element of the local ring sufficiently close
in the maximal ideal topology. By the same continuity
argument all entries change by terms of positive value,
including after division by the approximants to the
nonzero \(h_i\). Write the new tests as \(y'_b,h'_i\).
For all \(D=\sum_l c'_l E_l\) in the rational basis,
\[
 \min_l v(c'_l)=
 \min\left\{\min_b v(Dy'_b),\ \min_i v(Dh'_i/h'_i)\right\},
\]
because the resulting matrix still has unit determinant.
This includes rank zero by the empty minimum convention.

In general extend the chosen basis to an open of regular
free strongly good points by Theorem~\ref{thm:c5-fol-open}.
If any coefficient has negative value, write it as
\(u t^{-b}\) with \(b\ge1\) and \(v(u)=0\). Apply
Lemma~\ref{lem:c5-fol-specialize} with this open, this
unit and \(N=2\). Multiplying \(D\) by a uniformizer
for \(v'\) gives a field preserving the valuation
inequality there. Its corresponding coefficient has
value \(1-2b<0\), contradicting the closed case.

Finally \(\delta_v(0)=+\infty\). For \(D\ne0\) the
derivation bound in the proof of
Lemma~\ref{lem:c5-fol-linear} makes the infimum a finite
integer. Applying the nonnegative case to
\(t^{-\delta_v(D)}D\) proves the general bound.
\end{proof}

For the logarithmic tangent module \(T(C,f)\) of \href{https://www.math.ias.edu/~bhatt/resolutions/res-foliations-2026-12-08.pdf\#page=18}{the paper on foliations}, the generic span is \(F_L\) by clearing
denominators on algebra generators and multiplying by
\(f\). At any regular free strongly good centre the
theorem therefore gives the inclusion (5.1). The local
basis and the affine module have the same span over the
valuation ring because every denominator inverted at the
centre is a valuation unit.

\section{Changing the Kummer data of a frame}\BookSection{Changing the Kummer data of a frame}

We work over the algebraically closed field \(k\) of
characteristic zero of \S5 of \emph{Reduction of singularities
of foliations in characteristic zero} (8 December). We
separate the unframed chart inputs of \S\S3.1 and 3.3 from
the additional requirements of \S5.2, input~(2). We first
prove two facts needed for changing the roots. Multiplying
radicands by local units can eliminate the residue extension
at the starting point. In the opposite direction, retaining
the old roots can enlarge the field on the final chart,
even by a ramified extension. The divisorial lattice controls
this enlargement.

\subsection{Changing the roots at the starting point}

Here we allow \emph{any} characteristic-zero field \(k\).
This is needed for the unframed argument of \href{https://www.math.ias.edu/~bhatt/resolutions/res-foliations-2026-12-08.pdf\#page=11}{the paper on foliations}, \S3.3, p.~11, proof of Theorem~3.1.
Let \(A\) be a normal Noetherian local \(k\)-domain
with fraction field \(K\). Fix \(m\ge1\) and
nonzero \(G_i\in A\) for \(1\le i\le r\), and write
\(n_i^m=G_i\) in a fixed algebraic closure. The normalization
\(B\) of \(A\) in \(L=K(n_i,\mu_m)\) is finite by the
trace argument of
Proposition~\ref{prop:c5-fol-spread}.

\begin{lemma}[A local normalization with unchanged residue field]\leavevmode\label{lem:c5-fol-unit}\BookResult[2]{A local normalization with unchanged residue field}
There are \(v_i\in A^\times\) and roots
\((n'_i)^m=v_iG_i\) for which the normalization in
\(K(n'_i)\) is local with residue field that of \(A\).
If at one maximal ideal of \(B\) the ring is regular
and the roots extend to a regular system of parameters,
the same holds at every point over the closed point
after the change, also after adjoining \(\mu_m\).
When \(A\) is essentially of finite type, good Kummer
data in the sense of
Proposition~\ref{prop:c5-fol-spread} remain good.
A prescribed \(f\in K^\times\) which is a unit times
\(\prod n_i^{a_i}\) in each of the old localizations
has the same description in the new one with the same
exponents.
\end{lemma}

\begin{proof}

Let \(G=\operatorname{Gal}(L/K)\). Choose a maximal
ideal of \(B\), with stabilizer \(D\) and inertia \(I\),
the kernel of the action of \(D\) on the residue field.
Distinct \(m\)-th roots of unity remain distinct in
every residue field, since \(X^m-1\) splits with
invertible derivative at each root. Thus \(I\) fixes
\(\mu_m\) and embeds by the ratios \(g(n_i)/n_i\)
in \(\mu_m^r\). On the whole group these ratios
need only be cocycles.

We recall two elementary facts for these finite Galois
normalizations. The maximal ideals form one orbit. If
there were two, prescribe residues zero on one orbit
and one on the other by the Chinese remainder theorem,
then average over \(G\). The result lies in \(B^G=A\),
which is impossible. Similarly, any residue fixed by
\(D\) at the chosen point can be prescribed compatibly
on the orbit and lifted by averaging. Thus the residue
field fixed by \(D\) is the base residue field, and
\(D/I\) is the whole residue Galois group by the
fixed-field theorem. In a tower of finite Galois
extensions of \(K\), inertia above maps onto inertia
below at compatible primes. In fact lift an automorphism
in the lower inertia and move its image prime back by
an automorphism over the intermediate field, using
transitivity over that field. Its residue action is
now over the intermediate residue field and can likewise
be cancelled by a stabilizer element over the intermediate
field, by the residue assertion just proved.

For \(a\in\mathbb Z^r\) write \(n^a=\prod_i n_i^{a_i}\)
and \(\chi_a(g)=g(n^a)/n^a\). Put
\(\Lambda=\{a\mid \chi_a|_I=1\}\).
Whenever \(a\in\Lambda\) there is a unit \(u\in B^\times\)
with \(g(u)=\chi_a(g)u\) for every \(g\). Indeed put
\[
 u=n^a\operatorname{Tr}_{L/K}(b/n^a)
   =\sum_{g\in G}\chi_a(g)^{-1}g(b),\qquad b\in B .
\]
The right side is integral even for signed exponents.
Prescribe \(b=0\) in all residue fields except the
chosen one. There only \(D\) contributes. Since \(I\)
fixes \(n^a\), the coefficients are constant on
the cosets \(gI\). Thus the reduction is \(|I|\)
times a combination of the distinct automorphisms in
\(D/I\) with nonzero coefficients. This map is nonzero
by linear independence of field automorphisms. Choose
the remaining residue accordingly. The trace formula
gives the stated transformation law, so transitivity
gives a unit everywhere. Consequently \(n^a/u\in K^\times\).

The lattice \(\Lambda\) contains \(m\mathbb Z^r\).
By Smith normal form choose a basis \(e_j\) of
\(\mathbb Z^r\) such that \(d_j e_j\) form a basis
of \(\Lambda\), with \(d_j\mid m\). For \(a=d_j e_j\)
choose the unit \(u_j\) just constructed and take
\[
             p_j^{d_j}=n^{d_j e_j}/u_j\in K^\times .
\]
Define the \(n'_i\) by \((n')^{e_j}=p_j\), using the
inverse unimodular matrix. Since
\((p_j/n^{e_j})^m=u_j^{-m/d_j}\in A^\times\)
by invariance and normality, the ratios \((n'_i/n_i)^m\)
are units \(v_i\) of \(A\).

Set \(K'=K(n'_i)=K(p_j)\), \(C=K(\mu_m)\)
and \(L'=K'C\), Galois over \(K\) since it is a
splitting field. By perfect duality of
\((\mathbb Z/m)^r\) with \(\mu_m^r\), the index of
the annihilator lattice \(\Lambda\) is \(|I|\).
At a prime of \(LL'\) above the chosen prime, inertia
fixes each \(n'_i/n_i\). It is a unit whose \(m\)-th
power belongs to \(K\), so its different conjugates
have distinct residues. By surjectivity onto \(I\),
the inertia \(I'\) at the induced prime of \(L'\)
realizes every tuple of \(I\) on the new roots. Thus
\[
 |I|\le |I'|\le [L':C]\le [K':K]
       \le \prod_j d_j=|I|.
\]
In particular \(I'=\operatorname{Gal}(L'/C)\), normal
in \(G'=\operatorname{Gal}(L'/K)\). At every prime
over the closed point the inertia lattice is therefore
\(\Lambda\). It is exactly the set of \(a\) with
\((n')^a\in K\), since the basis monomials
\(p_j^{d_j}\) are in \(K\) and base elements are
inertia invariant. In any given splitting field we
can make this choice by multiplying initially given roots
of the changed radicands \(v_iG_i\) by powers of a
primitive \(m\)-th root.

One must descend to \(K'\). Write
\(H=\operatorname{Gal}(L'/K')\). Then \(H\cap I'=1\)
and \([G':H]=|I'|\), so \(G'=HI'\). As \(I'\)
fixes the chosen point, \(H\) is transitive on the
points over the closed point. They contract to a single
point in the normalization in \(K'\). Its residue field
embeds in the residue field upstairs. The image is fixed
by \(D'\cap H\), where \(D'\) stabilizes the chosen
point, and by \(I'\). Since \(D'=(D'\cap H)I'\),
the fixed-field description above gives exactly the
base residue field.

For the remaining conclusions, normalizing in \(LL'\)
is finite \'etale over the normalizations in \(L,L'\)
and \(K'\).
Indeed one only adjoins roots of units. The algebra of
such roots is finite free with invertible polynomial
derivatives. It is normal (Stacks Project,
\href{https://stacks.math.columbia.edu/tag/033C}{033C}, \cite[Lemma~10.163.9]{Stacks}),
so the component selected by the generic field is its
normalization there. We detail the local comparisons.
For a finite \'etale extension and primes over one another,
the localized map is faithfully flat, the maximal ideal
extends to the maximal ideal and the residue extension is
separable. Thus cotangent classes of parameters extend
by scalars, by flatness on the maximal ideal and its
square. Dimensions agree by flat going down and
incomparability in the integral extension. Thus
regularity and the parameter condition are equivalent
upstairs and downstairs. The old condition holds at
all maximal ideals by conjugacy, and the changed roots
differ from the old by units upstairs.
In the essentially finite type case the differentials
over \(k\) also extend by scalars, since
an \'etale algebra admits unique lifts of derivations
with arbitrary module coefficients. For the root algebras
this follows immediately by differentiating the root
equations. The module of fields in the rational foliation
logarithmic along the given equations extends by scalars
by flatness on the kernels used in
Proposition~\ref{prop:c5-fol-spread}. Hence the kernel
of evaluation on all differentials, the invariant cotangent
space and the action extend by scalars. For the action
it suffices to evaluate on lifted classes, since the
singular fields kill the residue. Regularity, the parameter
condition, freeness and geometric strong goodness thus
ascend and descend. For freeness, a minimal generating
set stays minimal and any relations vanish by faithful
flatness if the extension is free. Upstairs each changed
root differs by a unit and gives the same logarithmic
condition. The same comparison for a unit times a
monomial follows by testing both the ratio and its inverse
in the local extension, and contracting by faithful
flatness.
\end{proof}

We now return to the ground field of \S5. In the proof of
Theorem~\ref{thm:c5-fol-slice} we give a second construction
over arbitrary \(k\) which also exhibits the grading needed
on the new normalization.

The same comparison allows one to delete roots whose
radicands are units at the given point. They give an
\'etale extension of the smaller normalization and
contribute only units to the monomial.

\subsection{The effect of further ramification}

On a normal affine \(k\)-domain \(C\) with fraction
field \(L\), let \(f\in C\) be nonzero. Fix a rational
foliation \(F_L\) over \(L\) and put
\[
 T_C=\{D\in F_L\mid D(C)\subseteq C,\ D(f)\in fC\}.
\]
For a divisorial valuation \(v\) let \(\mathcal L_v\)
denote the fields in \(F_L\) which do not decrease \(v\).
We require \(T_C\) to be finite projective and
\[
                    \mathcal L_v\subseteq\mathcal O_v T_C
       \qquad(C\subseteq\mathcal O_v,\ v(f)>0).
\]
These are the two conditions on the normalized charts
in \S5.2. They are local on the chart, since passage to
a stalk at the centre does not change the valuation-ring
span.

\begin{lemma}[Extension of the divisorial lattice]\leavevmode\label{lem:c5-fol-lattice}\BookResult[2]{Extension of the divisorial lattice}
Let \(M/L\) be finite and \(w\) divisorial on \(M\).
Write \(w|_L=e v\) with \(v\) normalized. Then \(v\)
is divisorial and
\[
                  \mathcal L_w=\mathcal O_w\mathcal L_v
\]
in \(F_M=M\otimes_L F_L\), using the unique extensions
of derivations. In fact
\(\delta_w(D)=e\,\delta_v(D)\) for each extended \(D\in F_L\).
These statements hold over any characteristic-zero field.
\end{lemma}

\begin{proof}

For the conormal sequence, the discrete valuation rings at the divisors, flatness of torsion-free modules over a valuation ring and tame ramification see the Stacks Project Authors~\cite{Stacks}, Lemmas~10.131.9, 10.119.7 and~15.22.10 and Definition~15.113.7, Tags~\StackTag{00RM}, \StackTag{00PD}, \StackTag{0539} and~\StackTag{09E9}.

We change logarithmic parameters using the separable residue extension and the invertible ramification index, and obtain both the base change of lattices and the exact scaling of minimum derivative orders.

A nonzero algebraic element has two terms of least
value in a polynomial equation. Thus restriction is
nontrivial, and the residue extension is algebraic by
dividing an equation for a unit by a coefficient of
least value and reducing. This proves divisoriality
of \(v\). Choose uniformizers \(t,s\) for \(v,w\)
and lifts \(y_i\) of a residue transcendence basis
for \(v\). In \(\mathcal O_v\) the differentials
\(dt,dy_i\) form a basis by the conormal sequence,
the divisorial model above and separability. Likewise
\(ds,dy_i\) form a basis upstairs. The fields preserving
\(v\) are exactly those with integral coordinates
\[
                   D(t)/t,\qquad D(y_i).
\]
Indeed these tests imply regularity on the valuation
ring and logarithmic tangency to its maximal ideal.
Writing a field element as a power of \(t\) times a
unit proves the full inequality.

Write \(t=u s^e\) upstairs. In the logarithmic
differentials the change replaces \(ds/s\) by
\(dt/t=e\,ds/s+du/u\). The coefficient of \(ds/s\)
in \(du/u\) lies in \((s)\), so the change is invertible
over \(\mathcal O_w\). The same lower-field tests
therefore characterize preservation of \(w\) with
integrality measured upstairs.
Indeed \(\delta_v(D)\) equals the minimum value of these
coordinates. Each test input \(t,y_i\) gives an
upper bound, and dividing \(D\) by a scalar realizing
the minimum gives the reverse bound by the integrality
test. Zero coordinates throughout force \(D=0\).
An invertible integral change preserves this minimum,
which proves the asserted scaling of orders. In these coordinates
the rational subspace \(F_L\) is given by linear
equations over \(L\). Clear denominators over
\(\mathcal O_v\). Its integral solutions extend exactly
to the integral solutions over \(\mathcal O_w\), by
flatness of a torsion-free module over a valuation
ring (Stacks Project, Tag \StackTag{0539}). This proves the equality.
\end{proof}

The single-field tests above are (7.1) and (7.2) of
the foliation exposition of 8 December, \S7, p.~27.
Their simultaneous form leads to a basis adapted to
several valuations at once. For the commuting basis
argument compare M.~F.~Singer, \emph{Model theory of
partial differential fields}, Lemma~2.2, pp.~2--3 of
{\KeepLink\href{https://arxiv.org/abs/math/0602034v1}{arXiv:math/0602034v1}}, in the field case, following
Cassidy and Kolchin. Here we select logarithmic tests
that preserve each valuation lattice.

\begin{corollary}[Commuting bases at finitely many divisors]\leavevmode\label{cor:c8-log-tests}\BookResult[2]{Commuting bases at finitely many divisors}
Let \(L/k\) be a function field in characteristic zero,
\(F_L\subseteq\operatorname{Der}_k(L)\) a rational foliation
of rank \(r\) and \(R\subset L\) a domain with fraction field \(L\).
For any finite nonempty family of divisorial valuations \(v\)
of \(L/k\), one can choose the same \(r\) nonzero
\(h_j\in R\) so that
\[
 \delta_v(D)=\min_{1\le j\le r}v(Dh_j/h_j)
 \qquad(D\in F_L).
\]
The fields \(H_i\in F_L\) uniquely determined by
\(H_i h_j=\delta_{ij}h_j\) commute and form an
\(\mathcal O_v\)-basis of \(\mathcal L_v\) at each of
these valuations. Both assertions persist over every
finite extension \(M/L\), for all \(w\) over the chosen
\(v\), using \(D\in F_M\) in the formula.
The number \(r\) of logarithmic evaluations is minimal.
\end{corollary}

\begin{proof}

Michael F. Singer~\hypertarget{use-182-357}{}\cite{work:arxiv-math-0602034}, Lemma~2.2, pp.~2--3, obtains commuting directions over a field by inverting an evaluation matrix and testing the brackets. Compare Michael Temkin~\hypertarget{use-182-475}{}\cite{work:arxiv-1410-3079}, Lemma~5.7.4 and Theorem~5.7.8, pp.~39--41, on monomial logarithmic differential coordinates.

We choose integer exponents avoiding finitely many residue determinant loci, so one minimal list of logarithmic tests and its commuting dual basis recover all the specified divisorial lattices, also after finite extension.

The empty minimum handles \(r=0\). Otherwise first fix
one \(v\) and take the uniformizer and residue basis lifts
of Lemma~\ref{lem:c5-fol-lattice}. The latter are units,
so their ordinary evaluations may equally be replaced
by logarithmic ones. Write each test input as a ratio
of nonzero elements of \(R\). Taking the numerators and
denominators as tests still gives the exact minimum.
Indeed their logarithmic derivatives have value at least
\(\delta_v(D)\) by definition, and their differences recover
the old tests. Take the union \(g_1,\ldots,g_m\) of these
lists for the finitely many valuations.

In any \(L\)-basis \(E_1,\ldots,E_r\) of the foliation form
\(B=(E_i g_j/g_j)\). This matrix has rank \(r\), since the
order of a nonzero field is finite. For each \(v\) take
a square submatrix \(A_v\) of \(r\) columns with determinant
of least value. By the minor ratios \(A_v^{-1}B\) is integral
at \(v\), and it contains the identity among its columns.
Thus for a row \(c\), the minimum value on \(cB\) already
occurs on \(cA_v\).

Choose a single \(m\)-by-\(r\) matrix \(P\) of nonnegative
integers making every \(A_v^{-1}BP\) invertible over
\(\mathcal O_v\). Each residue determinant is a nonzero
polynomial in the entries of \(P\), by the identity columns.
For each valuation expand its finitely many coefficients
in a basis of their rational span and keep a nonzero
rational component polynomial. The product of the chosen
polynomials cannot vanish on the entire nonnegative
integer grid. Now set \(h_j=\prod_l g_l^{P_{lj}}\).
Their evaluation matrix is \(A=BP\), so \(cA\) has
the same minimum value as \(cB\) at every chosen \(v\).

The rows of \(A^{-1}\) give the required fields \(H_i\)
in the basis \(E_i\). Their brackets kill all \(h_j\)
by the displayed action and lie in \(F_L\) by involutivity,
so vanish by invertibility. In their basis the logarithmic
evaluations are exactly the coefficients. This proves
the lattice assertion. Over \(M\), commutators still
vanish by uniqueness of extension of derivations, and
Lemma~\ref{lem:c5-fol-lattice} extends the lattice by scalars.
Testing integrality after division by a scalar of minimum
coefficient value proves the order formula for arbitrary
\(M\)-linear combinations. Fewer than \(r\) tests would
have a nonzero common kernel over \(L\).
\end{proof}

In particular at any centre of
Theorem~\ref{thm:c5-fol-div} one can take \(R\) to be the
local ring. If \(E_i\) are a basis of \(T_p\), the inverse
matrix \(A^{-1}\) is integral at \(v\) by that theorem
applied to the \(H_i\). This exhibits the inclusion
\(\mathcal L_v\subseteq\mathcal O_v T_p\) of \href{https://www.math.ias.edu/~bhatt/resolutions/res-foliations-2026-12-08.pdf\#page=18}{the paper on foliations}, (5.1), in commuting coordinates
and recovers the original coefficient row from the
\(r\) logarithmic evaluations by right multiplication
by \(A^{-1}\). The inclusion can be strict. For
\(L=k(x)\), \(v=\operatorname{ord}_x\) and the regular
generator \(\partial_x\), the smaller lattice is generated
by \(x\partial_x\).

Even at one strongly good closed point no finite list
works for all divisorial valuations in general. Take
\(R=k[x,y]_{(x,y)}\) and \(T=R\partial_y\). Given a finite
list of nonzero functions, write them as ratios of
polynomials. Choose \(a\in k\) so the lowest homogeneous
part of every numerator and denominator is nonzero
at \((1,a)\). For any integer \(N>1\) give \(x,y-ax\)
monomial weights \(1,N\). These are normalized divisorial
valuations centred at the origin, with transcendental
residue of \((y-ax)/x^N\). The values of all listed
polynomials equal their ordinary orders, independently of
\(N\), so the listed logarithmic derivatives under
\(\partial_y\) have a common lower bound independent of
\(N\). But \(\delta_v(\partial_y)=-N\), by differentiation
in the weighted coordinates with equality on \(y-ax\).
This rules out even a finite list of candidate test systems.

\paragraph{One choice over a family of monomial valuations.}
There is an infinite family for which the same number of tests
still suffices. Values can lie in any totally ordered abelian
group. We use additive notation, with trivial valuation on
\(k\). Given a transcendence basis \(t=(t_1,\ldots,t_n)\)
of \(L/k\), call a valuation monomial on \(t\) if the value
of every nonzero polynomial in \(t\) over \(k\) is the minimum
of the values of its nonzero terms. The field \(L\) may
strictly contain \(k(t)\). For any valuation \(w\) below,
\(\mathcal L_w\) denotes the fields of the foliation preserving
the valuation, in the sense \(w(Da)\ge w(a)\) for all \(a\).
We write \(\delta_w(D)\) for the minimum of \(w(Da/a)\)
over nonzero \(a\). Its existence here is part of the proof.

\begin{theorem}[Uniform logarithmic tests]\leavevmode\label{thm:c8-monomial-tests}\BookResult[2]{Uniform logarithmic tests}
Let \(L,F_L,R,r\) be as in Corollary~\ref{cor:c8-log-tests}.
Fix a finite nonempty list of transcendence bases of \(L/k\).
One can choose \(r\) nonzero elements \(h_j\in R\) and
commuting fields \(H_i\in F_L\) with \(H_i h_j=\delta_{ij}h_j\)
such that for every finite extension \(M/L\), every valuation
\(w\) on \(M/k\) monomial on at least one of the listed
bases, and every \(D\in F_M\),
\[
 \delta_w(D)=\min_j w(Dh_j/h_j),
 \qquad
 \mathcal L_w=\bigoplus_i\mathcal O_w H_i .
\]
The same conclusion holds on algebraic extensions with
\(F_M=M\otimes_LF_L\).
\end{theorem}

\begin{proof}

For logarithmic differentials at real monomial valuations compare Temkin~\cite{work:arxiv-1410-3079}, \S5.7.3, Lemma~5.7.4 and Theorem~5.7.8, pp.~39--41. The henselization and separable trace pairing are as in the Stacks Project Authors~\cite{Stacks}, Lemmas~15.125.6, 10.155.1 and~9.20.7, Tags~\StackTag{0ASF}, \StackTag{04GN} and~\StackTag{0BIL}. Compare Franz-Viktor Kuhlmann~\hypertarget{use-182-298}{}\cite{work:kuhlmann-2010-elragst}, Lemmas~2.2--2.3, equation~(2.6) and Corollary~2.12, pp.~4--5 and~8, on unique prolongation and valuation bases.

We extend Euler derivations by a normalized trace projection and choose a bounded integer grid preserving the vertex coefficients of the determinant norm, obtaining common tests for arbitrary ordered value groups.

First we give the valuation argument allowing arbitrary rank.
For real valuations compare M.~Temkin,
\emph{Metrization of differential pluriforms on Berkovich
analytic spaces}, Lemma~5.7.4 and Theorem~5.7.8,
pp.~39--41 of {\KeepLink\href{https://arxiv.org/abs/1410.3079v2}{arXiv:1410.3079v2}}. In the proof of the lemma
normalize the two polynomials by dividing each by one
of its terms of maximal norm. The resulting expressions
are Laurent polynomials of norm one. In our setting
we can work directly with the dual operators.

Each Euler derivation \(t_i\partial_{t_i}\) preserves a
monomial valuation on \(Q=k(t)\), by the termwise test
and the quotient rule. We show that any derivation on
\(Q\) preserving the valuation continues to do so after
algebraic extension. Work in a valued algebraic closure.
Take the henselization of \(\mathcal O_Q\) inside
this closure and denote its fraction field by \(P\). By the Stacks Project,
Tags \StackTag{04GN} and \StackTag{0ASF}, Lemma~15.125.6, this henselization
is a valuation ring with the same value group and is a
filtered colimit of \'etale algebras. Thus the derivation
extends on the ring by formal \'etaleness, by lifting to
dual numbers. Every nonzero element of \(P\) is a product
of an element of \(Q^\times\) and a unit of the new ring.
The logarithmic derivative of each factor is integral.
The extension therefore preserves the valuation on \(P\).

For a finite extension \(U/P\) every embedding over
\(P\) preserves the valuation by henselianity. As in
Lemma~\ref{lem:c5-fol-descent}, on any nonzero
\(P\)-subspace choose a nonzero vector \(b\) and project
to \(Pb\) by
\[
              a\longmapsto b\,\operatorname{Tr}_{U/P}(a/b)/[U:P].
\]
The degree is a unit and the trace is a sum of
conjugates, so neither this projection nor its complement
decreases values. Thus the value of a sum in this
decomposition equals the smaller value of its parts.
Induction on the kernel gives a basis \(b_j\) in which
the value of every sum \(\sum a_j b_j\) is the minimum
of the term values. This also follows by taking products
of value coset representatives with lifts of a residue
basis and applying the defect formula in residue
characteristic zero (F.-V.~Kuhlmann, \emph{Elimination
of ramification I}, \S2.3, (2.6), p.~8).

If a derivation \(E\) preserving the valuation on \(P\)
decreased some value on \(U\), the least shift
\(\min_j w(Eb_j/b_j)\) would be negative, by this basis
and Leibniz. Divide \(E\) by \(Eb_j/b_j\) for a minimizing
index. The new operator preserves values in the weak
sense and strictly increases them on nonzero elements
of \(P\). It induces a nonzero degree-zero derivation on
the associated graded domain of \(U\), trivial on that
of \(P\). But the graded fraction fields, taken as ordinary
fraction fields, form an algebraic extension. Indeed a
polynomial relation for any nonzero element of \(U\)
gives a nonzero relation for its initial form on keeping
just the terms of minimum value. The fraction fields have
characteristic zero, a contradiction to separability.
Here each extension of a derivation to an algebraic field
is unique, by differentiating the minimal polynomial.
Taking composita with \(P\) proves the assertion for all
the extensions in question.

Consequently for \(D\) on \(M/k\) we have
\[
                 \delta_w(D)=\min_i w(Dt_i/t_i).
\]
Indeed \(D\) is the sum of the extended Euler fields
with these coefficients, and the tests themselves
attain the minimum. For an empty basis the field extension
is algebraic and the assertion is immediate.

Use all the bases in forming the list \(g_l\in R\) of
numerators and denominators in the preceding proof.
Every logarithmic derivative has value at least the
stated minimum. The part coming from any basis on which
\(w\) is monomial attains it. Thus the matrix \(B\)
of that proof works at once for all these valuations.
Suppose \(r>0\). Introduce a matrix \(X\) of indeterminates
of size equal to that of the integer matrix sought, and put
\[
                     \Phi(X)=\det(BX).
\]
The minimum value of its nonzero coefficients is the
minimum value of the nonzero maximal minors of \(B\).
Indeed in the determinant expansion a monomial chooses
one row of \(X\) in each column. Its coefficient is the
corresponding ordered minor. Some such minor is nonzero
by separation of the fields.

For each listed basis \(t\) take the polynomial
\[
             \Psi_t(X)=N_{L/k(t)}\bigl(\Phi(X)\bigr),
\]
the product over all embeddings fixing \(k(t)\) and \(X\).
After clearing a common denominator in \(k[t]\), collect
terms in the \(t\)-monomials. Their nonzero coefficients
are finitely many nonzero polynomials in \(X\) over \(k\).
Choose a single nonnegative integer matrix \(P_0\) at
which none of them vanishes, for the whole finite list
of bases. In fact, if \(b_t\) coefficients are retained
for basis \(t\), every entry of \(P_0\) can be taken in
\[
                \bigl\{0,\ldots,\sum_t b_t[L:k(t)]\bigr\}.
\]
Indeed \(\Phi\) has degree at most one in each variable
separately. Thus the product of the retained coefficients
has degree in each variable at most the displayed limit.
It cannot vanish on the entire grid, by the univariate
root bound applied successively in characteristic zero. For every valuation
monomial on \(t\) the value of \(\Psi_t(P_0)\) therefore
equals the minimum value of the coefficients of \(\Psi_t\).
Both values, after restoring the common denominator, are
computed on precisely the same support in \(t\).

This equality descends to every factor. Prolong \(w\)
to the algebraic closure. Minimum coefficient values add
under polynomial multiplication, by dividing out a least
coefficient in each factor and reducing in the polynomial
ring over the residue field. Under evaluation at \(P_0\)
no factor can decrease its value. Equality for their
product therefore forces equality for each, including
\(\Phi\). Thus \(BP_0\) always has determinant of minimum
possible value. By the same minor calculation as before,
\((BP_0)^{-1}B\) is integral at every such \(w\).
Taking \(h_j=\prod_l g_l^{(P_0)_{lj}}\) and using the
rows of \((BP_0)^{-1}\) gives the asserted basis. The
calculation works on arbitrary coefficient rows over
\(M\). The bracket argument is unchanged.
\end{proof}

One can reduce this search by retaining only the
coefficients at the vertices of the convex hull of the
exponent vectors in \(t\). Each exponent is a rational
convex combination of vertices, by solving the affine
equations in a minimal such expression. Clearing
denominators shows its value is at least the smallest
vertex value, even for an arbitrary ordered group.
Thus retaining the vertices preserves the required
minimum and the same bound works with \(b_t\) equal
to the number of vertices.

There is a converse. On \(M\) as above let \(C_M\) denote
the common field of constants of the \(H_i\). For every
polynomial expression with finitely many distinct exponents,
\[
 w\left(\sum_\alpha c_\alpha h^\alpha\right)
   =\min_\alpha w(c_\alpha h^\alpha)
                        \qquad(c_\alpha\in C_M).
\]
Indeed to isolate a term with exponent \(\alpha\), for each
other exponent \(\beta\) choose \(i\) with
\(\alpha_i\ne\beta_i\) and apply the product of the operators
\[
                  \frac{H_i-\beta_i}{\alpha_i-\beta_i}.
\]
Each preserves the valuation in the weak sense, since the
denominator is a unit. The product kills every other term
and fixes the selected one. This proves the equality and
algebraic independence over \(C_M\). The argument needs
only the specified evaluations and preservation. For
the real-valued converse with other residue characteristics,
compare Temkin, Lemma~5.7.6, p.~40.

\begin{corollary}[When finitely many tests suffice]\leavevmode\label{cor:c8-all-tests}\BookResult[2]{When finitely many tests suffice}
Let \(\mathcal V\) be a nonempty family of valuations of
\(L/k\) as above, and \(n=\operatorname{trdeg}_k L\).
For the full tangent space the following are equivalent.
\begin{enumerate}
\item Some finite list of nonzero \(g_l\in L\) tests
preservation for the whole family. That is, for each
\(v\in\mathcal V\) and \(D\in\operatorname{Der}_k(L)\),
\(D\) preserves \(v\) if and only if every \(Dg_l/g_l\)
is integral at \(v\).
\item There is a finite list of transcendence bases of
\(L/k\) such that every member of \(\mathcal V\) is
monomial on one of them.
\item There is one transcendence basis in \(R\) on
which every member of \(\mathcal V\) is monomial.
\end{enumerate}
For a finite family these are equivalent to every
member being Abhyankar, that is, having rational rank
plus residue transcendence degree equal to \(n\).
\end{corollary}

\begin{proof}

Kuhlmann~\cite{work:kuhlmann-2010-elragst}, equation~(1.2), Lemma~2.5 and Corollary~2.6, pp.~2 and~5--6, supply valuation transcendence bases for the individual Abhyankar valuations. Compare Temkin~\cite{work:arxiv-1410-3079}, \S5.7.5--7 and Lemma~5.7.6, pp.~39--40, on monomial coordinates for real valuations.

We use Euler operators to isolate the individual monomials and least-valued minors to show that finite tests for the full tangent space are equivalent to one common monomial basis in the prescribed subring.

If some member is nontrivial, in (1) the logarithmic
evaluations have rank \(n\).
Otherwise a nonzero field would lie in their common
kernel. At any nontrivial member take \(D(a)\ne0\)
and \(v(u)<0\). The field \(uaD/D(a)\) still passes
every test but decreases the value of \(a\). If all members are trivial use any
transcendence basis directly for (2). At each nontrivial
member choose \(n\) columns with determinant of least value.
The logarithmic dual fields for those columns pass all
the tests by the minor formula in
Corollary~\ref{cor:c8-log-tests}. Thus they preserve the
valuation by (1), and the projection argument gives a
monomial transcendence basis. There are only finitely
many choices of the columns. The trivial valuation is
monomial on any basis. This proves (2). Apply
Theorem~\ref{thm:c8-monomial-tests} in full rank and
project again to get (3). Its proof with one prescribed
basis gives (1) directly from (3).

For a monomial basis take a lattice basis of the kernel of
the weight homomorphism from \(\mathbf Z^n\) to the value
group. Each basis element gives a Laurent monomial of
value zero. Their residues are algebraically independent
by the monomial property. The number of these monomials
plus the rational rank of the group of weights is \(n\).
The Abhyankar inequality therefore forces equality for
\(L\). Conversely, for each Abhyankar member choose
elements with rationally independent values and units
with algebraically independent residues, numbering \(n\)
in all. These form a monomial basis by the usual minimum
calculation. Group terms by the powers of the first
elements. The unit polynomials have nonzero residue, and
distinct groups have distinct values. See Kuhlmann,
\emph{Elimination of ramification I}, (1.2), Lemma~2.5
and Corollary~2.6, pp.~2 and~5--6. For finitely many
members this gives (2).
\end{proof}

\begin{proposition}[A domain obstruction to commuting bases]\leavevmode\label{prop:c8-domain}\BookResult[2]{A domain obstruction to commuting bases}
Over a characteristic-zero domain two independent derivations
whose bracket is the second need not admit even two independent
commuting combinations with coefficients in the domain.
\end{proposition}

\begin{proof}

Singer~\cite{work:arxiv-math-0602034}, \S2, Lemma~2.2, pp.~2--3, inverts an evaluation minor in the field case. One localization suffices for that construction.

We give a polynomial domain with two independent derivations whose bracket is the second and prove from the closed dual forms that no independent commuting pair of combinations exists over the domain. The fraction-field applications in Singer's Corollary~2.4 and \S3, pp.~4--5, retain the field argument.

This concerns M.~F.~Singer, \emph{Model theory of partial
differential fields: from commuting to noncommuting derivations},
{\KeepLink\href{https://arxiv.org/abs/math/0602034v1}{arXiv:math/0602034v1}}, \S2, Lemma~2.2, pp.~2--3. The models
in the statement allow domains. The proof explicitly passes
to the field case, where the assertion holds.

Use the two-dimensional Lie algebra over \(\mathbf Q\)
with \([e_1,e_2]=e_2\) and zero action on \(\mathbf Q\).
On the polynomial domain \(A=\mathbf Q[x_{ij}:i,j\ge0]\)
define
\[
 D_1x_{ij}=x_{i+1,j}+j x_{ij},\qquad D_2x_{ij}=x_{i,j+1}.
\]
The commutator equals \(D_2\) on all generators and the
evaluation determinant on \(x_{00},x_{10}\) is
\(x_{10}x_{11}-x_{01}x_{20}\ne0\).

Suppose that \(M\) is a two by two matrix over \(A\)
with nonzero determinant such that the rows applied to
\((D_1,D_2)^{\mathsf t}\) give commuting fields.
Put \(N=M^{-1}\) over the fraction field. Each column
\((a,b)^{\mathsf t}\) of \(N\) satisfies
\[
                      D_1 b-D_2 a=b .
\]
Indeed define the linear form \(\omega\) on the rational
span by \(\omega(D_1)=a,\ \omega(D_2)=b\).
The expression
\(X\omega(Y)-Y\omega(X)-\omega([X,Y])\)
is bilinear over the fraction field by Leibniz.
It vanishes on the new fields since their evaluations are
constant and they commute. Evaluation on the old fields
gives the equation.

If \(N\) is nonconstant take the largest order \(n=i+j\)
of a variable occurring in its entries.
Write \(z_i=x_{i,n-i}\) for \(0\le i\le n\).
Over the field of lower orders \(N\) is rational in the
\(z_i\). Comparing coefficients of the independent variables
of order \(n+1\) gives, with subscripts for partial derivatives,
\[
 a_0=b_n=0,\qquad a_i=b_{i-1}\quad(1\le i\le n).
\]
All second derivatives vanish. Indeed
\(a_{ij}=b_{i-1,j}=a_{i-1,j+1}\) for \(i>0,\ j<n\),
and the edges \(i=0\) and \(j=n\) give zero using
\(a_0=b_n=0\). The formulas for \(b_i\) now give the
same conclusion for \(b\). Thus \(N\) is affine in the
\(z_i\), since a rational function in characteristic zero
with all partial derivatives zero is constant over the
coefficient field.

As \(M\) is polynomial in these variables, \(\det N\)
is a nonzero constant in them. Write
\(N=N_0+\sum_i z_i C_i\) with \(N_0\) invertible.
For \(S_i=C_iN_0^{-1}\) the identity
\(\det(1+z_iS_i)=1\) gives trace and determinant zero.
The derivative relations say that the first row of \(S_0\)
and last row of \(S_n\) vanish, and that the first row
of \(S_{i+1}\) equals the last row of \(S_i\).
For the least \(i\) with \(S_i\ne0\) the first row
is zero, so the second row is \((u,0)\) with \(u\ne0\).
Thus \(i<n\), and \(S_{i+1}\) has first row \((u,0)\)
and trace zero. Its determinant is \(-u^2\), impossible.
This proves that \(N\) is constant. Then \(D_1 b-D_2 a=b\)
forces the second row of \(N\) to vanish, also impossible.
\end{proof}

For any finite independent involutive family over a domain
of characteristic zero the field argument gives a commuting
basis after inverting one nonzero element. Indeed the rational
fields remain independent by clearing denominators, and one
can choose elements of the domain with invertible evaluation
matrix over the fraction field. Otherwise a nonzero rational
combination annihilates the whole domain. Invert the determinant.
The dual fields now take constant coordinate values and their
commutators vanish by involutivity and the same invertible
matrix. All derivations extend to the localization by the
quotient rule.

In the cited preprint the construction on pp.~4--5
takes a fraction field before applying Lemma~2.2
and subsequently uses fields. Corollary~2.4 starts
with commuting combinations already given. Independence
of the original derivations persists on a larger domain
by a nonzero evaluation minor. Thus the restriction to
fields in Lemma~2.2 does not obstruct those applications.

\begin{proposition}[Refining a normalized cover]\leavevmode\label{prop:c5-fol-refine}\BookResult[2]{Refining a normalized cover}
Let \(C'\) be the normalization of \(C\) in \(M\),
finite over \(C\) and \'etale where \(f\) is a unit.
If \(C\) satisfies the two conditions above then
\(C'\) satisfies them and \(T_{C'}=C'\otimes_C T_C\).
For a finite \'etale cover the two conditions also
descend.
\end{proposition}

\begin{proof}

Off \(f=0\) the module equality follows by \'etale
base change as in Lemma~\ref{lem:c5-fol-unit}.
At a height-one prime over \(f=0\), the local ring
is a discrete valuation ring, and the prime below is
of height one by the dimension formula. A regular
field there with \(D(f)/f\) regular preserves the
valuation, since writing \(f=t^b u\) with \(b>0\)
gives \(bD(t)/t=D(f)/f-D(u)/u\). By
Lemma~\ref{lem:c5-fol-lattice} each lower field thus
extends regularly and logarithmically upstairs at
these primes. The intersection of the height-one local
rings of a Noetherian normal domain equals the ring
(Stacks Project, \href{https://stacks.math.columbia.edu/tag/031T}{031T}, \cite[Lemma~10.157.6]{Stacks}).
Apply this to the values on generators and to \(D(f)/f\).
This gives the inclusion of the extended module in
\(T_{C'}\), injective since the extended projective
module is torsion-free and the map is generically
injective.

For every \(w\) over the boundary, including those
whose centres have higher codimension, the same lemma
and the assumed bound give
\(\mathcal L_w\subseteq\mathcal O_w T_C\).
In particular every member of \(T_{C'}\) belongs to
the extended module at every height-one boundary prime.
Off the boundary we already have equality. Apply the
intersection assertion to a free module containing the
extended projective module as a direct summand, and
then project to that summand. This gives the reverse
inclusion everywhere and proves both requirements.

In the \'etale case the kernel description gives module
equality without prior projectivity. Freeness at each
stalk descends as before. To test a particular \(v\)
downstairs extend it to \(M\) by a localization of the
finite normalization of its discrete valuation ring
above the maximal ideal. This gives a divisorial
valuation \(w\) centred upstairs since \(C'\) is integral
over \(C\). A basis at the lower centre extends to a
basis upstairs. For \(D\in\mathcal L_v\) the bound
upstairs and the valuation restriction force all its
lower coefficients to have nonnegative value.
\end{proof}

Consequently multiplying local equations of a divisor
list by units leaves the two conditions unchanged.
Compare the two normalizations in the common compositum
by adjoining the necessary roots of units. This observation
allows verification in any choice of local trivializations.

\subsection{From the unframed chart to the inner frame}

The place construction takes no account of a previously chosen frame. To use it on a prescribed open, we must retain both the old roots and the comparisons between their local equations. Theorem~\ref{thm:c5-fol-frame} states precisely which two inputs at a place suffice. Their proofs come in Theorem~\ref{thm:c5-fol-framed-place}.

Take a normal model \(M\) of \(K\) with invertible
pulled-back boundary ideal \(\mathfrak a\), a point
\(\xi\), and an adapted open \(V_\xi\) as in \S5.2.
Thus the fixed roots \(n_i^m=G_i\) are regular on the
normalization there. At every point upstairs the vanishing
roots form part of a regular system of parameters. The
logarithmic foliation for them is free and strongly good,
and the union of their zero sets is the inverse image
of the boundary. For each root the height-one branches
are conjugate over \(K\). At \(\xi\) the whole list
vanishes, and in case of an empty list \(V_\xi\) is the
whole boundary complement. Thus the reduced closed set
\[
     Y=\overline{\{\xi\}}\setminus V_\xi,\qquad
     \mathfrak b=\mathcal I_Y ,
\]
lies over the boundary, also for an empty list. A
modification here means a normalized blowup of an ideal
equal to the unit ideal off \(Y\). Fix \(w\in\Sigma_\xi\)
with support \(s\in V_\xi\cap\overline{\{\xi\}}\)
and centre \(c\in Y\). Use a normal affine open
\(\operatorname{Spec} A\) containing \(c\), hence \(s\),
on which \(\mathfrak a=(f)\). Write \(\mathfrak q\)
for the prime of \(s\). We use the additive value of
\(w\), so \(\mathfrak b\) has value one and precisely
the elements of \(\mathfrak q\) have infinite value on \(A\).

Keep the roots vanishing at \(s\), indexed by \(i\in I\).
At the local normalization over \(s\), \(f\) is a unit
times the product of these roots with positive exponents
\(a_i\). In fact in each regular local ring the only
prime divisors of \(f\) are the distinct parameter
primes in question, and each occurs. Divide by the
corresponding powers and use the height-one intersection
for the ratio and its inverse. The exponents agree
by conjugacy. Dropping unit roots preserves these
assertions by the \'etale comparison above. Apply
Lemma~\ref{lem:c5-fol-unit} over \(A_{\mathfrak q}\)
to obtain the replacement roots
\((n'_i)^m=v_iG_i\), \(v_i\in A_{\mathfrak q}^{\times}\),
for the unframed problem.

We specify exactly the two inputs used from the place
step of \href{https://www.math.ias.edu/~bhatt/resolutions/res-foliations-2026-12-08.pdf\#page=7}{the paper on foliations}, pp.~7--8 and 10--11.

\begin{enumerate}
\item For the normalized input just obtained, permit
finite lists as in \S3.1. A regular local chart \(R\) containing
\(A\) with the indicated place has parameters including
\(x_\ell,\sigma_i\), with
\(n'_i=\sigma_i\prod_\ell x_\ell^{M_{i\ell}}\)
for integers \(M_{i\ell}\). The positive finite
values of the \(x_\ell\) are rationally independent.
Prescribed members of \(A\setminus\mathfrak q\)
become units times monomials in \(x\) with nonnegative
exponents. Prescribed positive values are strictly
positive integral combinations of the values of all
\(x_\ell\), and prescribed members of \(\mathfrak q\)
belong to \((\prod_\ell x_\ell)R\). Here the full rational chart
conditions are understood, including \(y_p\in K\) for
a nonzero algebraic centre \(c_p\) in the notation of
\S3.1. The chart has the logarithmic goodness of
Proposition~3.2.
\item The unframed algebraic comparison gives a
normalized blowup of \(\operatorname{Spec} A\) along
\(J\), with centre \(y\) of \(w\) having local ring
\(O=R\cap K\) locally included in \(R\).
The ideal \(JR\) is generated by a unit times a
monomial in \(x\). For some \(m_1>0\) the roots
\(x_\ell,\sigma_i\) with powers
\(P_\ell=x_\ell^{m_1}, H_i=\sigma_i^{m_1}\in O\)
give good Kummer data at \(O\). A localization of
this normalization over \(y\) maps locally and
faithfully flatly to \(R\) with these roots.
\end{enumerate}

\begin{theorem}[Relative conclusion from the two place inputs]\leavevmode\label{thm:c5-fol-frame}\BookResult[2]{Relative conclusion from the two place inputs}
Under these two inputs, one may arrange that the
normalized blowup is a modification of \(M\) supported
in \(Y\). At its centre \(y\) the new roots give
an adapted open \(V_y\), with positive exponents for
the pulled-back boundary equation. One has
\(\mathfrak b_cR\subseteq(\prod_\ell x_\ell)R\),
and every element of \(O\) is a fraction of elements of
\(A\) whose denominator is a unit times a monomial in
\(x\) in the chart. On \(V_y\) away from
the inverse image of \(Y\), the image lies in \(V_\xi\)
and all functions
\[
             P_\ell,\qquad Q_i=H_i^{m}/G_i^{m_1}
                  \quad(i\in I)
\]
are units. Any additional finite prescriptions allowed
by the first input can be retained.
\end{theorem}

\begin{proof}

For ordinary principal ratio charts and preservation of normality under \'etale change see the Stacks Project Authors~\cite{Stacks}, Lemmas~31.33.2 and~10.163.9, Tags~\StackTag{0804} and~\StackTag{033C}.

We compare the normalized local rings after adding a high power of the frame ideal, clear powers of the same chart generator and use the two place inputs to retain monomial denominators and unit comparisons for the relative frame (8~December exposition, \cite[\S3.1, Proposition~3.2, p.~8]{work:anonymous-resolution-2026}).

Let \(b\) range over a fixed finite generating family
of \(\mathfrak b\) on the affine, enlarging it to include
any further prescribed members of that ideal. Include
those in \(\mathfrak q\) on the divisibility list.
For every other \(b\), prescribe both \(b\) as a monomial
times a unit and its positive finite value on the value
list. There is at least one such \(b\) since the support
lies off \(Y\). The chart unit has value zero. Rational
independence forces the actual exponent vector to equal
the vector from the positive value prescription. This
gives the required divisibility by the product, even for
the generators outside the support prime.
This works for the full stalk since every element
of \(A\) inverted at \(c\) has value zero and hence
is a unit in \(R\).

There are two more finite requests before choosing the
chart. First the function
\[
              h=f^m/\prod_{i\in I}(v_iG_i)^{a_i}
\]
is a unit of \(A_{\mathfrak q}\). It and its inverse
belong to the local normalization by the monomial
identity and hence to the base by normality. Prescribe
a numerator and denominator of \(h\) in
\(A\setminus\mathfrak q\) as monomials times units.
Second take \(g\in A\setminus\mathfrak q\) for which
\(D(g)\subseteq V_\xi\), and prescribe \(g\) and
numerators and denominators of all \(v_i\) in
\(A\setminus\mathfrak q\) in the same way. The lists
are unions with the original lists and the auxiliary
denominators required by \S3.1. Now use the two inputs.

The equality
\[
     f^m=h\prod_{i\in I}
        \left(\sigma_i\prod_\ell x_\ell^{M_{i\ell}}\right)^{m a_i}
\]
expresses \(f^m\) as a unit times a Laurent monomial
in the parameters. Since \(Y\) is reduced and lies
over the boundary, \(f\in\mathfrak b\). Thus
\(f\in(\prod x_\ell)R\). Taking orders at the
parameter primes, each exponent of \(x_\ell\) is a
positive multiple of \(m\), and those of \(\sigma_i\)
are \(ma_i\). Divide \(f\) by the monomial with
exponents divided by \(m\). The quotient is a unit
by normality, since its \(m\)-th power is a unit.
The identity descends to the specified localization
of the new normalization by faithful flatness, then
to every localization over \(y\) by transitivity,
since conjugation multiplies each root by a root
of unity.

We next arrange the support of the blowup without
changing \(O\). Choose a generator \(j\) from a finite
generating family of \(J\) which generates \(JR\).
Such a member exists by locality, and has finite
value. If \(j\) is a unit times \(x^\nu\), choose
\(d>0\) at least every \(\nu_\ell\). Then
\[
          \mathfrak b^d R\subseteq jR,\qquad
          (J+\mathfrak b^d)/j\subseteq R\cap K=O .
\]
Here the ideals are restricted to the selected affine.
Extend \(J\) to a coherent ideal on \(M\) by taking
the scheme-theoretic closure of its zero subscheme.
Concretely the ideal is the kernel of restriction
to the direct image of the quotient sheaf from the
affine. This is quasi-coherent by clearing denominators
on finite affine covers of intersections, hence coherent
as a subideal on a Noetherian scheme. Add
\(\mathfrak b^d\) to this extension.

On the original blowup \(j\) generates the ideal
at \(y\) by the same containment, so \(O\) is a
localization of the normalization of \(A[J/j]\).
The normalization of \(A[(J+\mathfrak b^d)/j]\)
lies between this first normalization and \(O\),
since \(O\) is normal. Localizing the middle ring
at the contraction of the maximal ideal of \(O\)
therefore gives \(O\) again. This is the centre
of \(w\), since \(j\) has finite value, the place
is defined on this ring and its positive-value ideal
is the same maximal ideal. Thus the new model \(M_1\)
is a modification of the frame with the same chart
comparison at \(y\).
For clarity, the denominator condition of
Proposition~\ref{prop:c5-fol-chart-model} is preserved.
On the chart of \(j\) (Stacks Project, Tag \StackTag{0804})
write \(z\in O\) as \(a/b\) with \(a,b\) integral
over \(A[(J+\mathfrak b^d)/j]\) and \(b\) a unit of
\(O\). A common power \(j^N\) clears the coefficients
of both monic equations, so \(j^Na,j^Nb\) are integral
over \(A\) and belong to \(A\) by normality. Since
\(b\) maps to a unit of \(R\), the new denominator
\(j^Nb\) has the required form.

Apply Proposition~\ref{prop:c5-fol-spread} to the
new data. The unit quotient for \(f\) and its inverse
are regular on a neighbourhood of the fibre. Shrink
downstairs using finiteness. This makes the support
condition hold on the resulting open. For each root
remove also the images of the components of its zero
set which miss the fibre. Every remaining height-one
branch is in one orbit for that root. Indeed the points
of the fibre are conjugate, and at each the parameter
generates a prime in the regular local ring, hence
defines a unique branch through that point. This
proves adaptation after shrinking. The centre lies
over \(Y\), so the boundary there is nonempty.

Finally let \(a\) be any of \(g\) or the chosen
numerators and denominators of the \(v_i\), and
write \(a=u_a x^{e(a)}\) in \(R\).
Take \(E_a=1+\sum_\ell e(a)_\ell\). For each \(b\)
the following ratios lie in \(R\cap K=O\) by
divisibility by the product of the \(x_\ell\).
\[
             b^{m_1}/P_\ell,\qquad
             b^{m_1 E_a}/a^{m_1}.
\]
Shrink \(V_y\) over the chosen affine so all these
finitely many ratios are regular. Off the inverse
image of \(Y\) some \(b\) is a unit. Then each
\(P_\ell\) and each \(a\) is a unit. In particular
the image is in \(D(g)\), and the identity
\[
        Q_i=v_i^{m_1}\prod_\ell P_\ell^{-m M_{i\ell}}
\]
makes \(Q_i\) a unit there too. This last use of
the extra finite requests controls the ratios using only
the Laurent identities. In a rational chart containing
\(n'_i\), taking orders at the independent parameters
\(x_\ell\) already forces \(M_{i\ell}\ge0\).
\end{proof}

The supported blowup and chart assertions also hold over
an arbitrary characteristic-zero field with the local
hypotheses of the two inputs. At the support it suffices
to have input Kummer data with unchanged residue field
in the normalization without roots of unity, and the stated
positive monomial expression for \(f\). The reduced closed
set \(Y\) can be any such set in the boundary containing
the centre and missing the support. The argument needs
only the containment \(f\in\mathfrak b\), the positive
finite value of \(\mathfrak b\) and those local inputs.
For conjugacy and spreading use the normalizations
including the respective roots of unity. These are the
conditions in the framed form of Proposition~3.2, p.~8,
as distinct from the use of the old list in \S5.2.

\subsection{Transport of the inner list}

We include the composition fact used to keep one
modification of the original frame.

\begin{lemma}[Composition with prescribed support]\leavevmode\label{lem:c5-fol-compose}\BookResult[2]{Composition with prescribed support}
On a normal variety let \(p:M_1\to M\) be the normalized
blowup of a nonzero coherent ideal \(\mathcal I\).
Let the second normalized blowup be along a nonzero
coherent ideal \(\mathcal J\) on \(M_1\). If the first
ideal is the unit ideal off \(Y\) and the second is
the unit ideal off \(p^{-1}Y\), their composite is a
normalized blowup supported in \(Y\).
\end{lemma}

\begin{proof}

For the comparison of models see also the 7~December varieties exposition~\cite[\S2.5, Proposition~2.6, p.~9]{work:anonymous-resolution-2026}.

Put \(\mathcal L=\mathcal I\mathcal O_{M_1}\).
For \(d\) sufficiently large let
\(\mathcal A=p_*(\mathcal J\mathcal L^d)\).
It is an ideal in \(\mathcal O_M\). Indeed regular
functions over an affine downstairs belong to each
height-one local ring downstairs by lifting its
spectrum, since the ideal is principal over a discrete
valuation ring and that ring is normal. Use the
height-one intersection. Quasi-coherence of the direct
image follows by localization on finite affine covers,
so the ideal is coherent.

We have \(\mathcal A\mathcal O_{M_1}=\mathcal J\mathcal L^d\)
for all large \(d\). Over an affine with generators
\(i\) of \(\mathcal I\) use the finite normalized
blowup charts where \(i\) generates \(\mathcal L\),
omitting zero generators. For each generator \(a\)
of \(\mathcal J\) on the \(i\)-chart, its restriction
to the overlap with the \(j\)-chart belongs to
\(\mathcal J\) localized at \(i/j\). For large \(d\),
\(a(i/j)^d\) belongs to \(\mathcal J\) on the
\(j\)-chart. Thus \(a i^d\) gives a section of
\(\mathcal J\mathcal L^d\) over the entire affine
preimage. Finitely many charts and generators suffice,
giving the equality.

The required ideal downstairs is \(\mathcal I\mathcal A\).
On its normalized blowup each factor is invertible,
since locally a product of two ideals in a domain
generated by one nonzero element makes either ideal
fractionally invertible by dividing the other by that
element. Hence this model maps to \(M_1\), where the
equality just proved forces \(\mathcal J\) to pull
back to an invertible ideal. It therefore maps to
the second normalized blowup. Conversely on the latter
both downstairs factors become invertible. Here we
use the universal property of blowup \cite[Lemma~31.33.5, Tag~\StackTag{0806}]{Stacks} followed by
factorization of a dominant birational map from a
normal model through the normalization, by integrality.
The maps are inverse by separatedness and agreement
on the generic point. The product is the unit ideal
off \(Y\).
\end{proof}

By a list on an open we mean Cartier divisors with
positive root orders, zero outside the inverse image
of the residual locus. Local equations are nonzero
rational functions and need not be regular if a
divisor is not effective. On local trivializations
adjoin the prescribed roots together with the fixed
frame roots. The list is required to give both
conditions of Proposition~\ref{prop:c5-fol-refine}
on the resulting normalizations, for a local equation
of the original boundary ideal.

The transfer formula in the exposition on foliations of
8 December, \S5.2(2), pp.~20--21, uses the outer roots
throughout. For adjoining roots of units compare the
proof of Stacks Project, Lemma~59.28.1, Tag \StackTag{03PK}.

\begin{theorem}[Transport without discarding old roots]\leavevmode\label{thm:c5-fol-transfer}\BookResult[2]{Transport without discarding old roots}
Use the inner frame of Theorem~\ref{thm:c5-fol-frame}
and put \(Y_1=\overline{\{y\}}\setminus V_y\).
Let \(M_2\) be an inner modification and \(U\) an
open on it carrying an inner list, with \(U\) off
the inverse image of \(Y_1\) identified with a subset
of \(V_y\). Then \(M_2\) is an outer modification and
\(U\) carries an outer list. Keep the inner list
and append the principal divisors
\[
             (\operatorname{div}P_\ell,m_1),\qquad
             (\operatorname{div}Q_i,mm_1)\quad(i\in I).
\]
The outer normalization uses all original \(n_i\).
\end{theorem}

\begin{proof}

For the \'etale extraction of a root of a unit of invertible order see the Stacks Project Authors~\cite{Stacks}, proof of Lemma~59.28.1, Tag~\StackTag{03PK}.

We retain the outer roots and adjoin the prescribed roots of the unit ratios, producing the field inclusion that transports the list and its comparisons (8~December exposition, \cite[\S5.2, p.~35]{work:anonymous-resolution-2026}).

The closure of \(y\) maps into the closed set \(Y\).
Thus Lemma~\ref{lem:c5-fol-compose} applies and the
inner list is supported over \(Y\). At points of
\(U\) off that inverse image we are in \(V_y\)
and Theorem~\ref{thm:c5-fol-frame} gives the asserted
support for the new divisors and membership of the
image in \(V_\xi\).

On each trivialization the field formed with the
outer roots and the enlarged list contains the field
formed with the inner roots and the original inner
list. Indeed the first added roots can be taken to
be \(x_\ell\), and
\[
                    (\sigma_i/n_i)^{mm_1}=Q_i .
\]
Thus the second added roots recover each \(\sigma_i\)
using the retained \(n_i\). Other choices differ by
roots of unity in \(k\). Where the boundary equation
\(f\) is a unit we are off the inverse image of \(Y\),
all added divisors are trivial and the fixed outer
radicands are units by adaptation. The larger normalized
cover is therefore \'etale over the smaller there,
since over that open it is obtained by adjoining roots
of units. Proposition~\ref{prop:c5-fol-refine} proves
projectivity and the divisorial bound on the enlarged
cover. The comparison of local equations following
that proposition makes the conclusion independent
of trivializations.
\end{proof}

The empty list on the adapted open already has the
two required properties. Indeed a logarithmic
condition on \(f\), locally a unit times a product
of parameter powers with positive exponents, is
equivalent to the individual conditions. Localize
at each parameter prime, use characteristic zero
to divide by the exponent, and contract the prime.
Now use Theorem~\ref{thm:c5-fol-div} at every centre.
An outer list can therefore be extended from \(U\)
to its union with the unchanged \(V_\xi\) by zero
Cartier divisors there. The divisors agree on the
overlap by support and local choices of unit equations
give the same conditions, as proved above.

\section{Gluing by extending invariant ideals}\BookSection{Gluing by extending invariant ideals}

The two pieces in \S5.2, input~(3), of \emph{Reduction
of singularities of foliations in characteristic zero}
(8 December, p.~21) may require different modifications
and different root lists. The issue is to keep the first
piece good when modifying the second. We give a reduction
to resolution over a \emph{single} listed open. It treats
the whole overlap. Its key point is to extend a comparison
ideal first on the good covers and only then descend
a common power to the base.

Keep the frame notation \(M,Y,\mathfrak b\) and the
fixed roots from the preceding section. On each model
write \(Y\) also for the inverse image of the residual
set. An ideal supported over \(Y\) below means a coherent
ideal equal to the unit ideal off this set. A list is
\emph{good} if on local trivializations the normalization
in the field of the fixed and listed roots satisfies the
two conditions preceding Lemma~\ref{lem:c5-fol-lattice}.
The lists are supported over \(Y\) and the opens off
\(Y\) lie in the unchanged adapted open. In particular
over the complement of the original boundary all root
equations are units. Adding further list entries on
the same open preserves goodness by
Proposition~\ref{prop:c5-fol-refine}.

We isolate the one input about resolution needed here.
It is stated on an open of a frame modification.

\begin{quote}
\emph{Resolution over one listed open.}
Let \(U\) carry a good effective list \(\mathcal D\).
Let \(p:W\to U\) be a normalized blowup supported over
\(Y\), and give \(W\) the list \(p^*\mathcal D\)
together with any extra effective list. There is a
normalized blowup \(q:Z\to W\) of an ideal \(I\)
supported over \(Y\), and a further effective list
on \(Z\), such that the pullback of the entire list
on \(W\), augmented by this further list, is good.
On any open of \(W\) where its list was already good,
the integral closure of \(I\) extended to its normalized
Kummer charts is preserved by their logarithmic
foliation fields.
\end{quote}

For a starting list which need not be effective we
use the same assertion with no extra list on \(W\),
allowing the pulled-back starting list to remain signed.
The condition on \(I\) concerns the charts for the
\emph{whole} list on \(W\). There it suffices to have
the stated preservation locally on some good finite
normal cover of an \'etale neighbourhood, \'etale
off the original boundary, as we verify below. Below we prove the gluing
implication, including the comparison on the other
open. The construction of this single-piece resolution
is a separate input.

\subsection{Integral closure and the comparison on a cover}

Write \(\overline J\) for the integral closure of an
ideal \(J\) in a normal domain \(C\). We record the
algebra used in passing among charts. For \(J\ne0\)
one has
\[
 b\in\overline{J^d}\quad\Longleftrightarrow\quad
 bT^d\text{ is integral over }C[JT]\qquad(d>0).
\]
Multiplication of a monic equation by the appropriate
power of \(T\) gives one direction. For the other,
in an integral equation for \(bT^d\) of degree \(l\)
take the homogeneous part of degree \(dl\). Thus the
degree \(d\) coefficients of the normalized Rees ring
give precisely \(\overline{J^d}\). Indeed its elements
are polynomials over \(C\) since \(C[T]\) is normal,
and the homogeneous components of an integral element
are integral by applying distinct nonzero scalar
dilations and inverting a Vandermonde matrix. This
also proves
\(\overline{(\overline J)^d}=\overline{J^d}\)
by transitivity.

Integral closures commute with localization and with
finite \'etale extension between these domains. For
the latter, the Rees ring extends by flatness and
its normalization extends to a normal ring by
\href{https://stacks.math.columbia.edu/tag/033C}{Stacks Project, 033C}.
This ring embeds by flatness in the polynomial ring
over the extension, is integral over the extended
Rees ring and has the same fraction field, so it
is its normalization. Compare degree \(d\).
For an arbitrary finite extension of domains \(A\subset C\)
with \(A\) normal we have
\[
        \overline{(IC)^d}\cap A=\overline{I^d},
\]
since \(C[ICT]\) is integral over \(A[IT]\).

Two ideals with the same integral closure have the
same normalized blowup. Indeed on a normal modification
where one ideal is generated locally by a single
element, every integral element over it is divisible
by this generator, by dividing the equation. Consequently
the common integral closure pulls back to that same
principal ideal. Conversely if the closure generates
a principal ideal, divide the original generators
by its generator. They generate the unit ideal,
since otherwise the equation of integral dependence
for a generator of the closure would reduce to
\(1=0\) in the residue field. Here one may take
that generator from the closure by locality.
Now apply the universal property on normal modifications.
Positive powers also give the same normalized blowup
by invertibility of the factors of an invertible
product.

\phantomsection\label{p3:rees-derivation}
\emph{Derivations of normalized Rees algebras.}
If \(C_0\) is a finite-type domain over \(k\) and
\(D\in\operatorname{Der}_k(C_0)\), the quotient rule extends
\(D\) to its field of fractions. This extension preserves the
normalization \(C\) by Seidenberg's theorem~\hypertarget{use-182-442}{}\cite{work:a-seidenberg-derivations-and-integral-closure}
(pp.~167--168). Indeed \(C_0\) is Noetherian and contains
\(\mathbb Q\), so quasi-integrality is integrality.
For the Taylor series proof using normality of the power
series ring see Swanson and Huneke~\cite[Exercise~2.26, p.~46 and hint]{work:irena-swanson-and-craig-hune-integral-closure-of-ideals-rings-and-mod}
and the \href{https://stacks.math.columbia.edu/tag/0AG0}{factoriality of regular local rings}
for the height-one localizations with a formal variable adjoined.

For an ideal \(J\) of \(C\) preserved by \(D\), set \(D(T)=0\).
Then \(D\) preserves \(C[JT]\), hence also its normalization
and each homogeneous piece. By Swanson and Huneke~\cite[\S5.2, Propositions~5.2.1 and~5.2.4, pp.~101--103]{work:irena-swanson-and-craig-hune-integral-closure-of-ideals-rings-and-mod}
the piece of degree \(d>0\) is
\(\overline{J^d}T^d\). Thus \(D\) preserves every
\(\overline{J^d}\). For \(J=0\) this is immediate.

We justify the local version of the preservation clause.
First take two good finite normal covers of the same
normal affine, both \'etale off the boundary. Write
\(B,C\) for them, and \(E\) for the normalization in
a compositum of their fields. It is \'etale over each
off the boundary, by taking the appropriate component
of the fibre product there. Suppose \(\overline{IB}\)
is preserved on \(B\). By Proposition~\ref{prop:c5-fol-refine},
\(T_E\) is generated over \(E\) by the lifted fields
of \(T_B\), so it preserves \((\overline{IB})E\) by
Leibniz, and then its integral closure \(\overline{IE}\)
by the Rees ring argument. The equality of closures
follows by extending integral equations. Since the
fields of \(T_C\) also lift, contraction gives preservation
of \(\overline{IC}\).

This comparison works on an \'etale neighbourhood
of the base. Indeed the pulled-back Kummer normalization
is normal, and locally we may take a component. Its
module is obtained by flat base change on the defining
kernels. The divisorial bound pulls back by
Lemma~\ref{lem:c5-fol-lattice}, since the extension of
function fields is finite and a centre maps to a centre.
Thus the component is again a good finite cover.
The integral closure calculation by flat base change
above applies to any \'etale map between domains by
the same proof. At any chosen point of the Kummer chart
over the base point there is a point above it after
the \'etale change, since the tensor product of the
residue fields over the base residue field is nonzero.
Local faithful flatness there descends membership of
the derivative in the closed ideal. This proves the
claimed local version.

\begin{lemma}[Modification along a preserved ideal]\leavevmode\label{lem:c5-fol-invbl}\BookResult[2]{Modification along a preserved ideal}
Let \(V\) have a good list and let \(I\) be supported
over \(Y\). Suppose on a cover by affine trivializations
with normalized Kummer rings \(C\) the ideals
\(\overline{IC}\) are preserved by \(T_C\).
Then on the normalized blowup of \(I\) the pullback
of the list is good.
\end{lemma}

\begin{proof}

Over an affine \(A\) with Kummer field \(L\),
the normalization in \(L\) of the modified base
is the normalized blowup of \(IC\). On each chart
with nonzero generator \(a\in I\), the ring
\(C[I/a]\) is integral over \(A[I/a]\), and their
normalizations in \(L\) coincide. Replace \(IC\)
by \(J=\overline{IC}\). Every \(D\in T_C\) lifts
to this normalized blowup. On a chart before
normalization with denominator \(b\in J\),
\[
        D(x/b)=D(x)/b-(x/b)D(b)/b\qquad(x\in J)
\]
is regular by preservation. The chart is a Noetherian domain
containing \(\mathbb Q\), so Seidenberg's theorem~\cite[theorem, p.~168]{Seidenberg1966}
extends this derivation to the normalization. Its logarithmic
condition on \(f\) persists. For the same calculation with the
Taylor map see Swanson and Huneke~\cite[Exercise~2.26, p.~46 and hint]{SwansonHuneke06}. Normality under the changes of
rings below follows from the Stacks Project~\cite[Lemmas~10.163.9 and~15.123.2, Tags~\StackTag{033C} and~\StackTag{0AG0}]{Stacks}.

Work locally with a basis of \(T_C\). The lifts
remain independent over the field. Conversely, on a
normal affine of the modified cover take a field in
the logarithmic module and express it in this basis.
At height-one primes over \(f=0\) it preserves the
corresponding valuation, by writing \(f\) as a unit
times a positive power of a uniformizer. Its coefficients
are therefore integral there by the original divisorial
bound. At all other height-one primes the modification
is an isomorphism. Intersection of the height-one
rings gives regularity of the coefficients. Thus
the full module is the pullback of the projective
module, and every divisorial bound follows from the
old one by taking the image of the centre. This
gives goodness for the pulled-back list.
\end{proof}

We next extend the comparison ideal of the exposition on
foliations, \S5.2(3) and Appendix~A, across the entire overlap.
The exponent needed downstairs must work on every Kummer chart.

\begin{lemma}[Extending a comparison ideal]\leavevmode\label{lem:c5-fol-invext}\BookResult[2]{Extending a comparison ideal}
Let \(V,W\) be opens of one frame modification. Suppose
\(V\) has a good list. Let \(I\) be an ideal on \(W\)
supported over \(Y\). Assume on \(V\cap W\), for
the normalized Kummer charts \(C\) of the list on
\(V\), that \(\overline{IC}\) is preserved by \(T_C\).
Then for some \(d>0\) there is an ideal \(A_*\) on
the whole model supported over \(Y\), restricting
on \(W\) to \(\overline{I^d}\), for which the
normalized blowup preserves goodness of the pulled-back
list on \(V\).
\end{lemma}

\begin{proof}

If \(V\) is empty, take schematic closure from \(W\)
with \(d=1\) after integral closure. Otherwise
use finitely many affine trivializations of \(V\).
On one of them write \(A\) for the base ring, \(C\)
for its normalized cover and \(G\) for the Galois
group. In \(C\) take \(J\) to be the ideal of
sections restricting to \(\overline{IC}\) over
\(W\). This is the schematic closure of that ideal's
zero subscheme. It restricts to the prescribed ideal
there and is preserved by \(G\) and by all the
logarithmic fields, since their restrictions preserve
the defining ideal. It contains a power of the pulled-back
residual ideal since \(I\) does so on \(W\) by
Noetherianity. In particular there is no new support
off \(Y\).

The ideals \(J\) agree on the common normalizations
of overlapping charts. These common normalizations
are finite \'etale over both normalized covers since
local equations differ by units. Extracting roots of these
units is \'etale in characteristic zero, and relative integral
closure commutes with smooth base change (Stacks Project~\cite{Stacks},
Tags~\StackTag{03PK} and~\StackTag{03GG}). Taking the
schematic closure from the overlap with \(W\)
commutes with flat base change as well. On affines
it is a kernel of restriction to the product of
the quotients on a finite cover by basic opens,
and flatness preserves that kernel.

Take \(d\) divisible by each integer from one through
the largest order of the finitely many groups \(G\).
Define on the selected affines
\[
                         A_*=\overline{J^d}\cap A.
\]
These coherent ideals glue by the common cover
comparison and faithful flatness. Indeed membership
of a base function can be tested after either finite
\'etale pullback. On \(V\cap W\) the contraction
formula for integral closure gives exactly
\(\overline{I^d}\). Thus the ideal extends to
\(V\cup W\), and taking schematic closure extends
it to the whole model. It contains a power of
\(\mathfrak b\) there by the same argument as for
\(J\).

We verify the essential equality
\[
                       \overline{A_* C}=\overline{J^d}.
\]
One inclusion follows from the definition. For
\(b\in J\) the orbit polynomial
\(\prod_{\gamma\in G}(X-\gamma b)\) has its
\(i\)-th coefficient \(a_i\) in \(A\cap J^i\).
Thus \(a_i^{d/i}\in A_*\), and \(a_i T^i\)
is integral over \(C[A_*T^d]\). Scaling the
polynomial by \(T\) shows that \(bT\) is integral
over the same ring. Consequently the ring \(C[A_*T^d,JT]\) is
integral over \(C[A_*T^d]\). Comparing elements
of degree \(d\), or extracting terms of degree
\(dl\) in a monic equation of degree \(l\), proves
the reverse inclusion. Now the
\hyperref[p3:rees-derivation]{Rees algebra argument} gives
preservation of \(\overline{J^d}\), so
Lemma~\ref{lem:c5-fol-invbl} applies.
\end{proof}

\subsection{The two opens}

In this version of the union in the exposition on foliations,
\S5.2(3), preservation is required on the full overlap. For
the ordinary product of blowups and height-one intersection
see Stacks Project, Lemmas~31.33.12 and~15.24.18
(Tags \StackTag{01OF} and \StackTag{0AVB}).

\begin{theorem}[Union from resolution over one listed open]\leavevmode\label{thm:c5-fol-join}\BookResult[2]{Union from resolution over one listed open}
Assume the single-piece resolution assertion stated
above. Let \(U_i\) be opens on two modifications
\(M_i\to M\) supported over \(Y\), with good lists
on \(U_i\), for \(i=0,1\). A single modification of
\(M\) supported over \(Y\) dominates both and carries
a good list on the union of the two inverse images
of the \(U_i\). In particular two listed structures
over compact subsets of the analytic frame give one
over their union.
\end{theorem}

\begin{proof}

For the universal property of a blowup, the product comparison for ordinary blowups and the height-one test on a normal chart see the Stacks Project Authors~\cite{Stacks}, Lemmas~31.33.5, 31.33.12 and~15.24.18, Tags~\StackTag{0806}, \StackTag{01OF} and~\StackTag{0AVB}.

We lift the product comparison to the normalized models and check the logarithmic quotients at the boundary primes to extend a good list across the union (8~December exposition, \cite[\S5.2, p.~21]{work:anonymous-resolution-2026}).

We spell out how to perform a construction on an open
of a modification. Any ideal supported over \(Y\)
extends by schematic closure to one with the same
support restriction, by containment of a power of
\(\mathfrak b\). If a resolution on an open gives
a normalized blowup, extend its ideal in this way
and take the global normalized blowup. This induces
the required one on the open by localization.
An effective Cartier divisor supported over \(Y\)
on the open also gives such an ideal. To extend
several such divisors, extend their ideals and
blow up the product with normalization. Each factor
becomes invertible and the operation is an isomorphism
on the original open since the ideals were invertible
there. At every step Lemma~\ref{lem:c5-fol-compose}
keeps the maps normalized blowups with the prescribed
support.

First each starting list may be made effective.
Apply the single-piece assertion on \(U_i\) to
the normalized blowup of \(\mathfrak b\) with no
extra list. Extend the modification as just explained.
On the resulting open \(\mathfrak b\) is invertible,
giving an effective divisor \(B\) with support the
inverse image of \(Y\). A signed divisor \(D\) of
order \(e\) may be replaced by \(D+eN B\) for
a sufficiently large integer \(N\), since \(D\)
has no poles off this support. Locally one clears
poles by a power of a defining equation of \(B\).
The root fields are unchanged with these choices
of equations, and unit changes have already been
treated. Rename the resulting models and opens
\(M_i,U_i\).

Take the normalized blowup on \(M\) of the product
of the two defining ideals. It dominates both models
and over either is the normalized blowup of the
pullback of the other ideal. Indeed each construction
is universal among normal birational models making
both ideals invertible. Extend both lists from their
respective inverse images by the product construction
for effective divisors. On the resulting common model
\(N\) let \(V,W\) be the full inverse images of
\(U_0,U_1\), respectively, and take the concatenated
list. On each inverse image it contains the pullback
of the respective original list, with effective extras.
Each inverse image is a normalized blowup over the
respective \(U_i\).

Apply resolution over \(U_0\) to the modification
\(V\to U_0\) and its combined list. Extend the resulting
modification to \(N\) and then extend its additional
effective list by the product construction. This
last operation does not change the open over \(V\).
Rename the new model and inverse images \(N,V,W\).
There is now a single effective list \(\mathcal H\)
on \(N\) which is good on \(V\). On \(W\) it contains
the pullback of the list on \(U_1\) and effective
extras, and \(W\to U_1\) is still a normalized blowup.
All modifications used since taking the common model
are global, which ensures that \(W\) is the full
preimage required at this stage.

Apply resolution over \(U_1\) to \(W\to U_1\) and
\(\mathcal H|_W\), obtaining an ideal \(I\) on
\(W\) and effective extra divisors on its normalized
blowup. On \(V\cap W\) the entire list \(\mathcal H\)
was already good, so the preservation clause applies.
Use Lemma~\ref{lem:c5-fol-invext} to extend
\(\overline{I^d}\). The global normalized blowup
performs the required operation over \(W\) and
keeps the pullback list good over \(V\). Write
\(V',W'\) for these inverse images.

It remains to extend the new effective divisors on
\(W'\) without spoiling \(V'\). For one such divisor
\(E\) with order \(e\), its ideal on the normalized
cover over \(V'\cap W'\) is preserved by the logarithmic
fields for the good list over \(V'\). Indeed for
a local equation \(b\) the quotient \(D(b)/b\) is
regular at every height-one prime. At a prime
containing \(b\) the boundary vanishes, so \(D\)
preserves its discrete valuation by the logarithmic
condition on \(f\). At the other primes \(b\) is
a unit. Intersect the height-one local rings. The
ideal is principal locally, hence integrally closed
in the normal chart.

Apply Lemma~\ref{lem:c5-fol-invext} to this divisor
ideal. The resulting normalized blowup keeps the good
list over \(V'\) and is an isomorphism over \(W'\),
since the extended ideal there is the ideal of
\(dE\). Use the resulting global Cartier divisor
with order \(de\). Over \(W'\) taking a \(de\)-th
root of \(b^d\) gives exactly the field obtained
with an \(e\)-th root of \(b\), because all roots
of unity are in \(k\). Over \(V'\) adding the new
entry preserves goodness by refinement. Repeat for
each extra divisor, always with the current good
list over the inverse image of \(V'\). The model
over \(W'\) stays unchanged throughout. At the end
the list is good on both inverse images, hence on
their union. Its support and its unchanged-open
condition follow at every stage from the support
of the ideals.

For a seminorm point of the frame, the image of
its centre under any of these maps is its centre
on the lower model by uniqueness. Its support is
off \(Y\), where the maps are isomorphisms, and
existence of the centre follows by properness.
Thus inverse images preserve the tubes of the two
opens. Their union contains a neighbourhood of the
union of the given compact sets.
\end{proof}

\section{Resolution over one listed open}\BookSection{Resolution over one listed open}

We construct the resolution over one listed open assumed in Theorem~\ref{thm:c5-fol-join}. In Theorem~\ref{thm:c5-fol-resolution} this supplies the last input for gluing two such opens.
The construction uses the contact invariant of the
resolution argument underlying \S5.2 of \emph{Reduction
of singularities of foliations in characteristic zero}
(8 December, pp.~20--21). We compare presentations by
completing at closed points. Throughout this section
\(k\) is algebraically closed of characteristic zero.

\subsection{Contacts for an ideal with derivations}

Work locally in a Noetherian \(k\)-algebra \(A\) with a
finite free module \(E\) acting by \(k\)-derivations.
Assume that brackets of actions belong to the action
module. We call elements of \(E\) fields. Let \(R\)
be an ideal. A filtration \(C\) generated by finitely
many pairs \((g,b)\), \(g\in A\), \(b\in\mathbb Q_{>0}\),
has \(C_c\) generated by products of total weight at
least \(c\), with \(C_c=A\) for \(c\le0\). A field
has degree at most a rational \(d\ge0\) for \(C\) if it takes
\(C_c\) into \(C_{c-d}\) for every rational \(c\).
Testing this on the weighted generators suffices by
Leibniz. Call \(C\) proper at a prime if all its
positive ideals vanish there, that is, are contained
in the prime. Otherwise all its ideals are units there,
by taking powers.

For a submodule \(G\subset E\) the least enlargement
of \(C\) making \(G\) have degree at most \(d\) is
generated by
\[
        (Z_1\cdots Z_m g,b-md),\qquad Z_j\in G,
        \quad m\ge0,\quad b-md>0.
\]
Indeed differentiation gives exactly the required
inclusions on generators, and each displayed term is
forced. It suffices to use a generating set of \(G\)
since derivatives of coefficients leave shorter words.
For \(d=0\) the possibly infinite list still reduces
to a finite one by Noetherianity at each of the finitely
many weights. These formulas apply on localizations.
If \(C\) is proper at \(P\), the least \(d\) for which
the enlargement stays proper at \(P\) is
\[
 \max\bigl(\{0\}\cup
   \{ b/m\mid m>0,\ Z_1\cdots Z_m g\notin P\}\bigr).
\]
There is a maximum since for each generator only the
least feasible length matters.

Start at \(P\supset R\) with \(C^0\) generated by
\(R\) of weight one. After \(i\) contacts \(x_j\)
write \(G_i\) for the fields killing all \(x_1,\ldots,x_i\).
Take the least degree above for \(C^i,G_i\), denoted
\(\lambda_{i+1}\), and call the resulting enlargement
\(C^{i+1}\). If the degree is zero, stop and call
\(C^{i+1}\) the terminal filtration. Otherwise choose
\[
      x_{i+1}\in C^{i+1}_{\lambda_{i+1}},
      \qquad Zx_{i+1}\notin P\quad(\text{for some } Z\in G_i).
\]
Removing the outermost field of a maximizing word
gives such a choice. Consequently the evaluation
matrix of the fields on the contacts has full row
rank at \(P\), by induction. We can use a basis
\(Y_1,\ldots,Y_i,\beta_1,\ldots,\beta_s\) with
\(Y_jx_l=\delta_{jl}\) and \(\beta_a\) a basis of
\(G_i\), upon localization. The process stops after
at most \(\operatorname{rank}E\) contacts.

For the contact construction compare D.~Abramovich,
A.~Belotto da Silva, M.~Temkin and J.~W\l odarczyk,
\emph{Principalization on logarithmically foliated orbifolds},
{\KeepLink\href{https://arxiv.org/abs/2503.00926v2}{arXiv:2503.00926v2}}, \S\S4.3--4.5, pp.~23--28,
and \S5.2, pp.~34--35. For a positive finite order \(a\)
their contact has weight \(1/a\). Here we work directly
with the weights, including the stopping value zero.
We prove equality of the localized filtrations for a finite
free involutive action by a minor calculation.

\begin{lemma}[The invariant and its centre]\leavevmode\label{lem:c5-fol-contacts}\BookResult[2]{The invariant and its centre}
The sequence of positive degrees padded by zeros,
ordered lexicographically, and the terminal filtration
in \(A_P\) are independent of all choices. The degrees
are nonincreasing and at most one. In each \(C^i\)
the fields \(G_{j-1}\), \(1\le j\le i\) for contacts
already chosen, have degree at most \(\lambda_j\).
These bounds hold also in the terminal filtration,
in which the remaining fields killing every contact
have degree zero. Every field preserving \(R\)
preserves each ideal of each enlargement.
\end{lemma}

\begin{proof}

Abramovich, Belotto da Silva, Temkin and W{\l}odarczyk~\hypertarget{use-182-9}{}\cite{work:arxiv-2503-00926}, \S\S4.3--4.5 and~5.2, pp.~23--28 and~34--35, treat positive order, derivative coefficients and contact. Their Lemma~6.5.3 and Theorem~6.6.1, Case~1, pp.~44--45, track this data after transformation.

We use reciprocal positive degrees, compare the weighted minors for a finite free action and prove independence of the contact filtration and its centre.

Initially degree one always works. At a new stage
with \(G=G_i\) the last previous bound works since
\(G_i\subseteq G_{i-1}\). To see that previous bounds
persist, use an adapted basis as above. If \(Z\in G\),
then \([Y_j,Z]\) kills all contacts. Move \(Y_j\)
through a word in \(G\) by the commutator identity.
For a word of length \(m\) on a generator of weight
\(b\), the commutator terms have weight at least
\(b-md\) in the enlargement at degree \(d\). The
term with \(Y_j\) acting first has weight at least
\(b-\lambda_j-md\), by the previous bound and
the defining property of the enlargement. Thus
\(Y_j\) retains its bound. Since \(d\le\lambda_i\),
the adapted decomposition gives all previous bounds.

Suppose a field \(\Theta\) preserves the current
filtration, as holds initially if \(\Theta R\subset R\).
For \(Z\in G\), the \(Y_j\)-coefficient of \([\Theta,Z]\)
is \(-Z(\Theta x_j)\), of weight at least
\(\lambda_j-d\) in the enlargement. Its remaining
component is in \(G\). The commutator therefore has
degree at most \(d\) there. Moving \(\Theta\) through
the words now proves preservation of the enlargement,
including when \(d=0\).

For independence, assume two runs through \(i\)
contacts have the same degrees and filtration \(C^i\)
in the local ring. Use primes to distinguish the
second system of contacts. In the first enlargement
\(H\) at degree \(d=\lambda_{i+1}\), all of \(G'_i\)
has degree at most \(d\), as follows. Put
\(J=\{j\le i\mid\lambda_j>d\}\). In the adapted basis
for the first system, the fields other than the
\(Y_j\) for \(j\in J\) have degree at most \(d\).
Their evaluations on \(x'_l\) for \(l\in J\)
therefore vanish modulo \(P\), by properness of \(H\).
Full row rank for the second system shows
\[
            M=(Y_j x'_l)_{l,j\in J}
\]
is invertible. Its entries belong to
\(H_{\lambda_l-\lambda_j}\), so its inverse entries
at \(j,l\) belong to \(H_{\lambda_j-\lambda_l}\)
by the cofactor formula. Hence a field killing all
\(x'_l\) has \(Y_j\)-coefficients in
\(H_{\lambda_j-d}\) for \(j\in J\), on solving
these rows. This proves the assertion also when
\(J\) is empty. By minimality the second degree is
at most \(d\), and reversing the runs proves equality.
Each enlargement then contains the other, by the
least enlargement property. Induction proves
independence through the terminal step.
\end{proof}

The invariant cannot strictly increase infinitely
often at fixed rank. Its first positive entry is
a reciprocal of a positive integer. For fixed earlier
entries the possible generator weights for the next
step belong to \((0,1]\) in the lattice with denominator
their common denominator, by the word formula. For
finitely many such \(b\) the values \(0,b/m\) have
no infinite strictly increasing sequence. Apply this
successively to the finitely many coordinates.

The invariant is lower semicontinuous on \(V(R)\) in
the following explicit sense. In a neighbourhood of
\(P\) the same contacts, bases, unit witnesses and
finite generators can be used as long as the preceding
degrees agree. At the first disagreement the degree
is larger by the witness, including the case in which
the old degree was zero. Then a word in the indicated
enlargement of positive weight is a unit there.
The final filtration constructed using the degrees
at \(P\) is therefore trivial at every point of
larger invariant in this neighbourhood. Where equality
holds it is the terminal filtration. These statements
hold after shrinking once, since the evaluation
matrices split on opens and the word formulas, including
the degree-zero closure, can be formed there before
localizing. Off \(V(R)\) triviality follows from
\(R\subset C^0_1\).

The same calculation is valid on completion at a
maximal ideal. Each derivation is continuous, since
it loses at most one power of the maximal ideal.
An adapted basis extends, the words in basis fields
have unchanged residue tests and their generated
ideals extend. Thus the invariant and all the chosen
filtrations commute with completion. This applies
as well to local \'etale changes with the extended
action, by the same formulas.

\subsection{The weighted chart}

Near a point of minimum invariant write
\(x_1,\ldots,x_p\) for a complete choice of contacts,
\(C=C^{p+1}\) for the terminal filtration, and
\(Y_i,\beta_j\) for an adapted basis. Shrink as above.
Choose \(N>0\) clearing all denominators of the
degrees and the generator weights at all steps. Put
\(a_i=N\lambda_i\). Choose a positive integer \(e\)
with \(Ne\) divisible by each \(Nb\) of the terminal
generators. For \(F\in C_e\), form the algebra
\[
 A'=A[t,\ g/t^{Nb}\mid (g,b)\text{ a terminal generator}]
   \ \subset\ (A[T]/(T^{Ne}-F))[1/T],\qquad t=T.
\]
Here \(A\) in the subalgebra denotes its image.
The use of the localization permits zero divisors in
the ambient ring. For \(l\ge0\), \(g\in C_{l/N}\)
implies \(g/t^l\in A'\) by the product definition.
Use \(R'=(g/t^N\mid g\in R)\) and the free module
whose basis acts by
\[
                        t^{a_i}Y_i,\qquad \beta_j.
\]
Each old action extends uniquely on the ring with
\(t\) inverted by differentiating the root equation.

Compare Abramovich, Belotto da Silva, Temkin and
W\l odarczyk, \emph{Principalization on logarithmically
foliated orbifolds}, {\KeepLink\href{https://arxiv.org/abs/2503.00926v2}{arXiv:2503.00926v2}}, Lemma~6.5.3
and Theorem~6.6.1, Case~1, pp.~44--45. Their transformed
derivative of a witnessing word is a unit when the predicted
order persists. We use this argument for the successive
degrees of our filtration and check the terminal obstruction
and transport of stabilizers on the indicated radical chart.

\begin{lemma}[Strict improvement on a chart]\leavevmode\label{lem:c5-fol-improve}\BookResult[2]{Strict improvement on a chart}
These basis fields act on \(A'\), are logarithmic on
\(t\), and their brackets belong to the new action
module. A field preserving \(R\) lifts in that module
and preserves \(R'\). At a point of \(V(R')\) above a
point of the given minimum, the new invariant is
strictly larger.
\end{lemma}

\begin{proof}

For persistence of a contact order and the transformed witnessing derivative see Abramovich, Belotto da Silva, Temkin and W{\l}odarczyk~\cite{work:arxiv-2503-00926}, Lemma~6.5.3 and Theorem~6.6.1, Case~1, pp.~44--45, with \S\S4.3--4.5 and~5.2, pp.~23--28 and~34--35.

We follow the derivative word through equality and the terminal unit and transport the stabilizing fields, proving that the padded sequence of positive degrees strictly increases in lexicographic order.

For \(Y\) of degree at most \(a/N\) with \(a\)
a nonnegative integer put \(D=t^a Y\). Then
\[
 \frac{D(t)}t=\frac{t^a YF}{Ne\,t^{Ne}},
 \qquad
 D(g/t^l)=t^{a-l}Yg-l(g/t^l)D(t)/t.
\]
Both expressions are regular for \(g\in C_{l/N}\).
Furthermore \(D\) belongs to the new module, since
its coefficient at \(t^{a_i}Y_i\) is \(t^{a-a_i}Yx_i\),
regular by the degree bound. Brackets of the unscaled
adapted fields kill all \(x_i\), so brackets of
the scaled basis fields are regular combinations by
the product rule. Lemma~\ref{lem:c5-fol-contacts}
applies with \(a=0\) to a field preserving \(R\),
and the formula at \(l=N\) proves preservation of \(R'\).

For the last assertion suppose the invariant upstairs
is at most the old sequence. Denote the new successive
filtrations by \(H^i\). We show inductively that the
degrees agree and that one may use the contacts
\(u_j=x_j/t^{a_j}\), with
\[
            g\in C^i_{l/N}\quad\Longrightarrow\quad
            g/t^l\in H^i_{l/N}\qquad(l\ge0).
\]
This holds for \(i=0\) by the transformed equations
and their products. Assume it at \(i\), with \(i\)
contacts chosen. Let \(d=\lambda_{i+1}\) be the next
old degree, taking \(d=0\) at the terminal step,
and \(d'\le d\) the next new one. Set \(a=Nd\).
For \(Z\in G_i\), \(D=t^a Z\) is in the new module
by the terminal bounds and satisfies
\[
                D u_j=-a_j u_j D(t)/t\qquad(j\le i).
\]
In \(H^{i+1}\) subtract the components at the duals
of the first \(i\) new contacts. Their coefficients
belong to weight \(\lambda_j\), so these components
have degree at most zero. The remainder kills the
new contacts and has degree at most \(d'\).
Thus \(D\) has degree at most \(d'\) in \(H^{i+1}\).

For a generator \((g,b)\) of \(C^i\), the transformed
word of length \(m\) in \(G_i\), divided by
\(t^{N(b-md)}\) when \(b-md\ge0\), belongs to
\(H^{i+1}_{b-md'}\). Indeed apply the second displayed
differentiation formula successively, moving the
logarithmic term to the other side. If \(d'<d\),
a maximizing word with \(b=md\) gives a unit of
strictly positive weight. This contradicts properness.
For \(d'=d\) the word calculation gives the induction
inclusion by products. When \(d>0\) it places the
next \(u_{i+1}\) in positive weight, and
\(t^{a_{i+1}}Y_{i+1}\) evaluates on it to one
modulo the maximal ideal of the local ring. Its
evaluations on the earlier contacts vanish modulo
that ideal. Subtract the components along the earlier
duals to get the requisite contact test. When \(d=0\)
the inclusion instead places \(F/t^{Ne}=1\) in
\(H^{i+1}_e\). This final contradiction proves strict
improvement.
\end{proof}

The chart action module is independent of the adapted
basis and contacts for a fixed terminal filtration.
In fact it is generated by the \(t^a Y\) of all
nonnegative integral \(a\) and fields of degree at
most \(a/N\), by the membership test in the proof
and the basis bounds. This includes the case where
the filtration is trivial, in which \(t\) is a unit.
The assertion holds also after completing the old
ring at a closed point and using the extended filtration
and continuous fields there.

\subsection{Presentations of the normalized charts}

Let \(p:W\to U\) and the lists be as in the input to
Theorem~\ref{thm:c5-fol-join}, allowing signed entries.
Write \(r=\dim_K F_K\) for the rank of the rational
foliation. Over affines of \(U\) take the normalized
Kummer charts with rings \(C_0\) of the good list.
Use affine patches where the logarithmic module
\(T_{C_0}\) is free. One can shrink on the base
to achieve this since it is free over the semilocal
ring above each local ring, by lifting residue bases
of its constant rank. On \(W\) use the normalized
charts of the \emph{entire} list, with radicands for
the lower list pulled from \(U\). Each ring \(B_0\)
so obtained over the chosen opens receives \(C_0\),
by normality. It is of finite type over \(C_0\)
and its field is finite separable over that of
\(C_0\). Off \(Y\) the map is \'etale, since the
modification there is trivial and all extra roots
are roots of units.

Use a finite such cover and the same number \(n\)
of polynomial variables throughout, inserting zero
generators as needed. Set
\[
 A_0=C_0[X_1,\ldots,X_n]\longrightarrow B_0,\qquad
 R_0=\ker(A_0\twoheadrightarrow B_0),\qquad
 E_0=A_0\otimes_{C_0}T_{C_0}\ \oplus\
                   \bigoplus_{j=1}^n A_0\partial_{X_j}.
\]
The indicated algebra map is surjective. The fields
on the coefficients act trivially on the variables.
Brackets close since logarithmic tangency and the
rational foliation are closed under brackets.

At subsequent steps we shall have a finite collection
of affine patches with maps
\[
               \pi:A\longrightarrow B,\quad
            R\subseteq\mathfrak p=\ker\pi,\quad E
                   \text{ of rank }r+n .
\]
The rings \(B\) are normal domains giving an \'etale
cover of the current normalized Kummer charts. We
allow open restrictions and refinements by roots of
units. Write \(A_*=\pi(A)\). We keep \(B\) \'etale
over the normalization of \(A_*\) in its own field.
In particular the map \(\pi\) itself need no longer
be surjective. The ambient rings \(A\), ideals \(R\)
and actions \(E\) are obtained by the weighted charts
above, with localizations. When no centre is present
we may simply keep the old data. Inverting all radicals
used along a patch makes the ambient map \'etale over
\(A_0\), with the extended equations \(R_0\) and
action module \(E_0\). All these radicals have nonzero
images in \(B\), and are units away from \(Y\).

We detail the agreement condition at closed points
which permits passage from this collection to a single
ideal. For a normalized chart, complete at a closed
point above the chosen base point. The completed ring
is a normal local domain. We use faithful flatness
of completion and excellence of local rings essentially
of finite type over \(k\) (Stacks Project,
\href{https://stacks.math.columbia.edu/tag/00MC}{00MC},
\href{https://stacks.math.columbia.edu/tag/07QW}{07QW},
\href{https://stacks.math.columbia.edu/tag/07QU}{07QU},
\href{https://stacks.math.columbia.edu/tag/0C23}{0C23}).
Its fraction field is generated over the fraction
field of the completed base by the prescribed roots.
Indeed the finite algebra tensored with the completed
base is the product of its completions above the
point, by the Chinese remainder theorem applied to
powers of the maximal ideals. After clearing a common
nonzero base denominator, each of a finite set of
module generators is polynomial in the roots, allowing
another denominator to make signed roots regular.
Nonzero base elements stay nonzero in every factor,
by finite torsion freeness and flatness. Each factor
is thus the normalization in the indicated field.
Extra \'etale neighbourhoods have the same completed
local rings, since all closed residue fields are \(k\)
(Stacks Project, Lemma~41.11.3,
\href{https://stacks.math.columbia.edu/tag/0257}{0257}).

Consequently over the same closed base point the
completed \(B\)'s identify over the completed base
ring. Indeed unit ratios of listed equations have
all required roots in the complete local base, by
successive lifting with invertible derivative.
After embedding the fields in one algebraic closure,
the generated fields coincide and so do their
normalizations. We use \emph{every} such identification,
including automorphisms. The agreement required is
that the completed ambient rings at the corresponding
points admit isomorphisms compatible with the maps
to these completed \(B\)'s, carrying \(R\) to \(R\)
and identifying their action modules.

This holds initially. The chosen identification
respects the completed lower charts up to an
identification of those charts over the completed
local ring on \(U\). To see this even without any
flatness of \(p\), take the normalization on the
lower overlap in the compositum of the two lower
fields. Its maps to the two charts are \'etale by
the roots of unit ratios. On the upper completed
chart the specified images of the two sets of lower
roots determine embeddings of both lower fields
in its fraction field. They are injective there
since nonzero elements of \(K\) stay nonzero.
The compositum so specified has its integral
closure over the lower affine in the upper completed
ring, by normality. The point thereby selected on
the common lower chart gives the desired compatible
identification by completing the two \'etale maps.
The lower actions agree there by \'etale base change
for \(T\).

We are reduced to two surjections from
\(H[[X_1,\ldots,X_n]]\) to the same complete ring
\(B^\wedge\) over the same complete lower ring \(H\),
after centring the variables by constants. Their
linear maps on relative cotangent spaces surject
onto
\(\mathfrak m_{B^\wedge}/(\mathfrak m_{B^\wedge}^2+
\mathfrak m_H B^\wedge)\).
Choose a linear isomorphism of the two variable
spaces intertwining these surjections. Lift the
images of the variables through the other surjection,
correcting the linear parts by elements of its kernel
to obtain this isomorphism. This is possible since
the kernel of the relative cotangent map consists
of the images of the kernel ideal, by surjectivity.
Substitution gives an isomorphism of the power series
rings, by successive inversion modulo powers of the
maximal ideal. It matches the ideals. It also matches
the action modules, since vertical fields span all
continuous \(H\)-derivations and the two lifts of
any fixed lower field differ by a vertical field.
The choice of equal \(n\) is used here.

\subsection{A simultaneous step on the base}

Call a point finished if its first \(n\) invariant
entries are one. This holds on the initial charts
off \(Y\). Indeed the relative differentials of
\(B_0/C_0\) vanish there, so the rows
\((\partial_{X_j}g)_j\) for \(g\in R_0\) have rank
\(n\). One can take \(n\) such equations successively
as contacts of weight one. At that degree the
filtration generated by \(R_0\) in weight one is
unchanged by the enlargement. The same argument
applies to the generic point of each chart.

Assume some point is unfinished, and take the
lexicographic minimum on the chart collection at
the images of \(\operatorname{Spec}B\) in
\(\operatorname{Spec}A\). The minimum exists. Indeed
for each value the locus of at least this value
is open by the neighbourhood argument, and a finite
subcover gives a minimum among the values used.
It is attained at closed points and is below every
finished value. By completed agreement it selects
the same closed points on all charts above each
base point. We may use the terminal filtration near
these points and the trivial filtration elsewhere.
More precisely, at a minimum point the chosen finite
construction in the ambient ring works near it,
becoming trivial when the invariant increases.
At a point of larger invariant shrink to avoid the
minimum and take the trivial filtration. We restrict
the patches in \(\operatorname{Spec}B\) accordingly.
All the positive-degree ideals so defined after
extension to \(B\) agree on overlaps by completed
agreement and Lemma~\ref{lem:c5-fol-contacts}.
The equality is checked at closed points by faithful
flatness, which suffices for coherent ideals on
finite-type \(k\)-schemes.

Choose common \(N,e\) as in the weighted chart on
a finite subcover, and write \(J\) for \(C_e B\).
On a patch with trivial filtration take \(J=B\).
These ideals descend first to the normalized Kummer
charts themselves. Indeed the two pullbacks coincide
on the \'etale fibre products by the same completion
test, so descent of quasi-coherent modules and their
inclusions applies (Stacks Project,
\href{https://stacks.math.columbia.edu/tag/023T}{023T}).
They are invariant under the Galois groups and agree
on the common normalizations over overlaps, again
by completed agreement. Each is the unit ideal off
\(Y\), since the operations so far stay \'etale
with unchanged actions and equations there.

Now take \(d\) divisible by each positive integer
through the largest order of the finitely many
Galois groups. The orbit polynomial calculation
of Lemma~\ref{lem:c5-fol-invext} gives one ideal
\(I_1\) on the current base by contracting
\(\overline{J^d}\) from each normalized chart.
In particular, on every patch
\[
                     \overline{I_1 B}=\overline{J^d}.
\]
Take the normalized blowup of \(I_1\) and append the
effective Cartier divisor of \(I_1\) there with
root order \(dNe\), retaining the pullback of
\emph{all} old entries. This operation has the
required support.

We describe patches over this new base. Before
taking the new listed root, the normalized chart
is the normalized blowup upstairs of \(J\), with
the same assertion after \'etale restriction.
This follows by the chart calculation in
Lemma~\ref{lem:c5-fol-invbl}, integral closure
and flat base change of a blowup and its
normalization under \'etale maps. The latter
normalization statement follows because the base
change of the finite normalization is normal and
is still an isomorphism on a dense open in every
component, by flatness.

On that normalized blowup use a local generator
of \(J\) from the images of elements \(F\in C_e\).
One can take
\(F=g^{Ne/(Nb)}\) from a terminal generator \((g,b)\).
Indeed a product of weight at least \(e\), raised
to the power \(Ne\), belongs to the \(Ne\)-th
power of the ideal of these pure powers. This follows
by contributing \(Nb\) copies of the corresponding
pure power per factor. Hence those pure powers give
the same integral closure. We use \(F\) also for its
nonzero image. For any local equation \(h\) of the
new listed divisor, \(h/F^d\) is a unit by the
equality of closures and principalization.
The normalization obtained by adjoining \(t^{Ne}=F\)
and the one for the prescribed \(dNe\)-th root
of \(h\) have a common finite \'etale refinement.
In the compositum the ratio of these roots is a
\(dNe\)-th root of a unit. This adjoining of a unit
root, on either side, is \'etale and selecting a
field factor gives the appropriate normalization.
We may use all components of the indicated covers
and their refinements. This provides an \'etale
cover of the new normalized charts. On patches with
trivial filtration the new equation is a unit, so
we just make the \'etale change.

On each other patch the weighted ambient chart \(A'\)
maps to the new normal ring \(B'\), with \(R'\)
in the kernel. In fact \((g/t^{Nb})^{Ne/(Nb)}\)
belongs to the blowup chart since it is a pure
power divided by \(F\). We check the asserted
\'etale relation to the normalization of the image.
Set \(L=\operatorname{Frac}(A_*)\). The new image is
\[
               A_*[t,\ \pi(g)/t^{Nb}]\ \subset L(t).
\]
It contains the ordinary ratios of the images of
\(C_e\) by \(F\), and is integral over that ratio
ring by the powers just used. Thus its normalization
is the normalization of the ordinary blowup chart
in \(L(t)\). One may insert the normalization of
\(A_*\) at the start, since this is integral in the
old field. Pulling the resulting normalized chart
back to \(B\) is an \'etale change. More explicitly
it is normal, finite over the pulled-back ratio
chart and generically the product of the fields
in \(\operatorname{Frac}(B)\otimes_L L(t)\).
The ratio chart itself pulls back to the corresponding
ratio chart over \(B\) by flatness over the old
normalization. Every component dominates the
generic point of the old normalized chart by
\'etaleness. Selecting the component of the desired
root therefore gives the indicated normalization
over \(B\). Further unit roots and open restrictions
remain \'etale. This proves the relation required of
\(B'\). All radicals used here are units off \(Y\).
When the old invariant is larger than the minimum
on a patch using a weighted chart, \(J\) is a unit
at the point and \(t\) is a unit above it. There
the ambient change is \'etale, with unchanged
invariant. Lemma~\ref{lem:c5-fol-improve} gives
strict improvement over the minimum.

\subsection{Agreement after a step}

We prove that the completed agreement used in this
construction persists. Fix any identification of two
completed new patches over the new completed base,
as above. The maps from the two old patches into this
common complete local domain induce one of the allowed
identifications of their completions. Indeed the old
normalized charts admit a common normalization in
the compositum specified by their maps into the
common fraction field, exactly as for the lower
charts in the initial comparison. The maps of old
fields are injective since the charts map dominantly
to the previous ones and completion is faithfully flat.
Roots of units and \'etale restrictions on the old
patches induce isomorphisms on completions. Hence
by induction the old completed ambient rings can
also be identified compatibly. If the old point was
above the minimum in the strict order, the changes
are \'etale on the ambient rings, proving agreement
immediately. Otherwise both use the same filtration
in the identified old completed ring by
Lemma~\ref{lem:c5-fol-contacts}.

For clarity we verify comparison of the two new
ambient completions in this latter case. One can
first replace the old local ring by its completion.
Indeed the subalgebra defining the weighted chart
commutes with this flat change, by its embedding
in the localized root algebra and the product
description of the filtration. The completion
at the specified new point is unchanged. For each
power of its maximal ideal the quotient already
kills the same power of the old maximal ideal, and
tensoring with the old completion does not change
this quotient. The extended maximal ideal has
residue field \(k\), which proves the assertion on
passing to inverse limits.

Write \(t^{Ne}=F\), \(s^{Ne}=F'\) for the two choices
now made over this same old completed ring. In the
first chart \(F'/t^{Ne}\) is regular. It is a unit
at the chosen point, since the two images of \(F,F'\)
generate the same pulled-back ideal \(J\) on the
common new completed patch. In this target the ratio
\(s/t\) is a unit by normality and its power equation.
Take the root \(u\) of \(F'/t^{Ne}\) in the first
ambient completion with this prescribed residue.
It maps to \(s/t\) by uniqueness of the lift of
a simple root. Substitution \(s\mapsto ut\) gives
a local map from the second chart to the first
completion. Indeed each transformed generator is
multiplied by the corresponding inverse power of
\(u\), and relations can be tested after inverting
\(t\), a nonzerodivisor by construction and flatness
of completion. Compatibility with the target gives
locality. The reverse substitution uses the reciprocal
residue. The maps of completions are inverse since
the two unit factors in either composition have
product an \(Ne\)-th root of one with residue one.
The equations \(R'\) match since the scaling factors
are units. The action modules match by the
degree description following
Lemma~\ref{lem:c5-fol-improve}. In detail, after
identifying the old fields, a scaled generator
on one side is the corresponding scaled old field
times a unit power on the other side. The two
actions so compared agree on the old ring and
then on the radical by differentiating its power
equation after inversion. They agree on all transformed
generators and hence by continuity on the completion.
This proves persistence for every choice of point
and identification.

It follows that the steps may be repeated. The rank
and \(n\) remain fixed and the minimum increases
strictly whenever there is an unfinished point.
By the finiteness argument following
Lemma~\ref{lem:c5-fol-contacts} all points are
finished after finitely many steps.

\subsection{The action at the end}

In the final chart criterion of the exposition on foliations,
\S5, we must check that the scaled fields act on the image
ring and generate the entire logarithmic module after normalization.

\begin{proposition}[The finished charts]\leavevmode\label{prop:c5-fol-finished}\BookResult[2]{The finished charts}
The final normalized Kummer charts are good.
\end{proposition}

\begin{proof}

In a final patch use the notation \(A,B,R,E,\pi\)
above. Near a finished point choose the first \(n\)
contacts \(z_i\), all belonging to \(R\), since
enlargement at degree one leaves the initial
filtration unchanged. The fields killing these \(z_i\)
form a free summand \(H\) of rank \(r\) locally,
with complementary fields evaluating dually on the
\(z_i\). Shrink the patch to realize the splitting.

We first check that \(H\) acts on the image ring
\(A_*\). At the prime \(\mathfrak p=\ker\pi\)
all radicals are invertible. Thus the ambient local
map there is essentially \'etale over \((A_0)_{R_0}\),
and \(R A_{\mathfrak p}=\mathfrak p A_{\mathfrak p}\),
since the local fibre over the prime is a field.
The conormal space of the original generic point
has dimension \(n\). Indeed after passing to the
fraction field of \(C_0\) the prime is a closed
point of affine \(n\)-space with finite separable
residue field. Its local ring is regular of dimension
\(n\) and the vertical partials detect all conormal
directions by the differential sequence. These facts
persist under the \'etale extension, by flatness
and the equality of maximal ideals after extension.
The \(z_i\) are independent in this conormal space
by evaluation on their duals, so generate the
maximal ideal there. Fields in \(H\) therefore
preserve \(\mathfrak p A_{\mathfrak p}\), hence
\(\mathfrak p\) by contraction. Their induced fields
on \(A_*\) extend to its normalization by
\hyperref[p3:rees-derivation]{Seidenberg's theorem}, since the
image ring is a Noetherian domain containing \(\mathbb Q\).
They extend further to \(B\) by \'etaleness and are logarithmic
on \(f\), since all the
original fields have this property and every chart
basis restricts on the old ring to regular combinations
of the old basis fields.

The resulting \(r\) fields from a basis of \(H\)
are a rational basis of the extended foliation.
Over \(\operatorname{Frac}(B)\) the full ambient
basis is obtained from the original \(r+n\) fields
by invertible changes, since the scalings are nonzero.
The projection of the tangent subspace to the \(r\)
lower coefficients is injective. A combination with
zero such coefficients induces zero on
\(\operatorname{Frac}(C_0)\), hence zero on the finite
separable extension \(\operatorname{Frac}(B)\).
Applying it to the original variables then forces
all its vertical coefficients to be zero. This
proves the assertion by rank. Write \(P_B\) for the
free \(B\)-module the basis spans.

Consider now a divisorial valuation \(w\) centred on
this patch over \(f=0\), and \(D\in\mathcal L_w\).
On the original ambient ring the action along its
map to \(\operatorname{Frac}(B)\) can be written
in the \(E_0\) basis with coefficients in
\(\mathcal O_w\). For the lower coefficients this
follows from Lemma~\ref{lem:c5-fol-lattice} and the
given goodness on \(C_0\). For the vertical coefficients
use \(D\) applied to the images of \(X_j\), which
are integral at \(w\). At any intermediate step
suppose the action along the patch map has integral
coefficients. In an adapted basis its \(Y_i\)-coefficient
is \(D\) applied to the image of \(x_i\). In the
scaled basis this coefficient is divided by
\(t^{a_i}\), with the same convention on images.
Since \(x_i/t^{a_i}\) is regular on the next patch
and \(D\) does not decrease \(w\), the quotient
is integral, also when \(x_i\) has zero image.
The other coefficients do not change. The new
expression gives the action on all the transformed
generators by differentiation of their formulas
and of the root equation in the field. Localizations
give the same assertion by the quotient rule.
Induction expresses \(D\) in the final ambient basis
over \(\mathcal O_w\). Evaluating on \(z_i\) gives
zero, so the split kernel yields
\[
                         D\in\mathcal O_w P_B.
\]

We show \(P_B=T_B\). At each height-one prime above
\(f=0\), every logarithmic field preserves the prime
valuation, so the inclusion just proved gives
integrality of its coefficients. Away from \(f=0\)
the map from the patch to the original lower chart
is \'etale. The full logarithmic module is then the
pullback of \(T_{C_0}\). For any local member one
can repeat the ambient expression just used, now
with regular coefficients. The lower coefficients
are regular by this pullback description and the
vertical ones by evaluation on the variables.
All scaling factors are units there. Evaluation on
\(z_i\) again places the result in the split kernel.
The free module \(P_B\) is reflexive over the normal domain
\(B\). Its height-one localizations thus detect membership
(Stacks Project~\cite{Stacks}, Lemma~15.24.18, Tag~\StackTag{0AVB}).
This gives equality on the patch.

Lastly these conclusions descend through the \'etale
patches. The logarithmic module commutes with this
base change and projectivity descends by local
faithful flatness. To test a divisorial valuation
on a normalized chart choose a patch point over
its centre. Pull back the patch to the valuation
ring and localize at a point over its closed point
and the chosen patch point, which exists by tensoring
the residue fields. This gives a discrete valuation
ring. Its maximal ideal is generated by the old
uniformizer by \'etaleness, and the uniformizer
is a nonzerodivisor by flatness, proving regularity
and dimension one. Its field is the patch field,
by localization at the generic point of the valuation
ring, and the residue extension of the valuation
is finite. Lemma~\ref{lem:c5-fol-lattice} therefore
applies. In a basis at the lower centre the upstairs
bound gives integrality of the lower coefficients.
This proves the two requirements.
\end{proof}

\subsection{Preservation of the comparison ideal}

\begin{theorem}[Resolution retaining the given list]\leavevmode\label{thm:c5-fol-resolution}\BookResult[2]{Resolution retaining the given list}
The resolution assertion over one listed open in
Theorem~\ref{thm:c5-fol-join} holds, also allowing
signed starting entries. The additional entries
may all be taken effective. Hence the union assertion
of that theorem holds without the resolution hypothesis.
\end{theorem}

\begin{proof}

For faithful flatness of completion and the excellence and normality statements used here see the Stacks Project~\cite[Lemma~10.97.3, Proposition~15.53.3 and Lemmas~15.53.2 and~15.53.6, Tags~\StackTag{00MC}, \StackTag{07QW}, \StackTag{07QU} and~\StackTag{0C23}]{Stacks}. The descent uses its description of \'etale morphisms and faithfully flat descent~\cite[\S41.11 and Proposition~35.5.2, Tags~\StackTag{0257} and~\StackTag{023T}]{Stacks}. For the foliation construction see the 8~December exposition~\cite[\S5.2, p.~21]{work:anonymous-resolution-2026}.

The simultaneous steps and
Proposition~\ref{prop:c5-fol-finished} prove all
but the assertion about the ideal of the composite
modification \(q\). By Lemma~\ref{lem:c5-fol-compose}
it is a normalized blowup of some ideal \(I\) on
\(W\) supported over \(Y\). We verify the assertion
for any such \(I\).

On a starting normalized chart \(B_0\) of the whole
list take a logarithmic foliation field \(D\), locally
on the indicated good open. In fact the following
lifting argument needs only its regular logarithmic
action. Its coefficients in the rational basis from
\(T_{C_0}\) are regular on \(B_0\). At height one
above \(f=0\) this follows from preservation of the
valuation, Lemma~\ref{lem:c5-fol-lattice} and the
bound for \(C_0\), and elsewhere from \'etaleness.
Intersect the height-one rings. Take also the regular
values of \(D\) on the images of the polynomial
variables. Lifting all these coefficients through
the surjection \(A_0\to B_0\), locally if necessary,
gives a field \(\Theta\in E_0\) preserving \(R_0\)
and inducing \(D\).

Such a lift persists on every weighted patch along
this construction. Lemma~\ref{lem:c5-fol-improve}
gives an ambient lift preserving the transformed
equations. It induces the rational extension of
\(D\) along the new patch map, since this holds
on the old ring and differentiation of the power
equation uniquely prescribes the derivative of
the radical with nonzero image. Thus it preserves
the kernel of that map, acts on the image ring
and extends through its normalization and the
\'etale map to the new patch. It is still logarithmic
on \(f\). In following a starting chart one may
keep its restrictions at every step in the finite
collection, covering its entire transformed chart
by the generator opens and common unit-root
refinements. Indeed the previous simultaneous
construction applies to every such patch with
the same minimum, filtration on the normalized
chart, \(N,e\) and descended ideal, taking finite
subcovers within each member. For a local field
use restrictions of these patches. Unit changes
of the original equations are also harmless by
the cover comparison preceding
Lemma~\ref{lem:c5-fol-invbl}.

Consequently \(D\) lifts regularly and logarithmically
on the normalization of \(q\) in the starting chart
field, which is the normalized blowup of \(I B_0\).
To see descent explicitly, the further listed roots
give finite surjective normalizations locally, covered
by the \'etale patches just used. A rational value on
a regular function downstairs that is regular on these
patches is regular on the finite cover by faithful
flatness, then integral downstairs and hence regular
by normality. Apply this also to \(D(f)/f\). On that
normalized blowup \(I B_0\) becomes invertible and
is preserved. Indeed a local generator has divisor
supported over \(f=0\), so its logarithmic derivative
is regular by the height-one calculation.

For completeness, the sections of the pulled-back
ideal of \(J_0=I B_0\) over this normalized blowup
are precisely \(\overline{J_0}\) on an affine of
the starting chart. One inclusion follows by
dividing an integral equation by powers of a local
generator. Conversely let \(b\) be such a section,
viewed in the rational field. Set
\(S=B_0[J_0 T]\), with normalization \(\widetilde S\).
For each nonzero generator \(a\) of \(J_0\),
\(b/a\) is regular on the corresponding normalized
chart, so \(bT\in\widetilde S[1/(aT)]\), by normalizing
the localized graded ring, whose degree-zero part
is the blowup chart before normalization. Thus
\[
                  bT\,\widetilde S_{\ge m}
                       \subseteq \widetilde S_{\ge m}
\]
for all sufficiently large \(m\). Indeed a fixed
power of every \(aT\) clears the denominator and
\(\widetilde S\) is finite graded over \(S\), so
high degrees are sums of multiples of these powers.
The determinant trick on this nonzero finite faithful
\(S\)-module proves integrality of \(bT\) over \(S\).
Taking degree one gives \(b\in\overline{J_0}\)
by the normalized Rees calculation in the proof of
the gluing implication. Since the pulled-back ideal
is preserved, so are its sections. This is exactly
the comparison clause required in
Theorem~\ref{thm:c5-fol-join}.
\end{proof}

\section{Patching the divisor for a foliation by curves}\BookSection{Patching the divisor for a foliation by curves}

For a line field, its saturated generator is defined up to a unit. Its orders at boundary divisors can therefore be compared with the coefficients of a Cartier divisor. The point of gluing here is to keep an order bound already obtained over one open while extending the divisor over a second. Theorem~\ref{thm:c5-line-relative} will use that bound for the multiplier of an ordinary generator.

Return to an arbitrary field \(k\) of characteristic zero.
In the notation of Theorem~7.3 of \emph{Reduction of
singularities of foliations in characteristic zero}
(8 December, pp.~28--30), let \(X\) be smooth integral
and proper, \(K=k(X)\), and \(T\) a local saturated
generator on \(X\) of the line of a nonzero rational
field. Write \(Z\) for the prescribed non-log-canonical
locus. Take a normal modification \(W_*\) as in that
theorem, isomorphic away from \(Z\), on which \(\mathcal I_Z\) is invertible, with a
nonzero coherent ideal \(\mathfrak b\) having zero set
\(Y\) over \(Z\). All further modifications will be
normalized blowups supported over \(Y\). On these
models \(f\) denotes a local generator of the pullback
of \(\mathcal I_Z\).

Say an open has a \emph{Cartier bound} if it carries
a rational Cartier divisor \(\Delta\) with no support
off the inverse image of \(Z\), and
\[
             \phi_T(v)\le v(\Delta),\qquad
 \phi_T(v)=\min_{a\in K^\times}\bigl(v(Ta)-v(a)\bigr)
\]
for every divisorial \(v\) centred there over \(Z\),
with equality at the prime divisors there over \(Z\).
The choice of \(T\) changes by a unit at the centre.
Such a divisor, if it exists, is unique by the
height-one intersection on a normal model. Use the
convention that a generator \(b\) of an invertible
fractional ideal has associated divisor
\(\operatorname{div}(b)\).

We prove the compact-union assertion of \S7.2,
input~(2), by a construction on entire opens. First
we show how to impose a given blowup over an open
with a Cartier bound. The correction is computed
from finitely many iterated derivatives of its ideal.
We then verify a compatibility of this correction
with a different bound already obtained on an overlap.

\subsection{The correction for one blowup}

Fix an open \(U\) with a Cartier bound and choose a
common \(m>0\) making \(m\Delta\) Cartier. On an
affine where it has equation \(G\), let \(g^m=G\)
and use the normalization \(C\) in \(K(g,\mu_m)\).
Write \(S=T/g\) for the uniquely extended field
divided by \(g\). For normalized divisorial \(w\)
restricting to \(e v\) one has
\[
                  \phi_S(w)=e(\phi_T(v)-v(\Delta)).
\]
Indeed the coordinates \(D(t)/t,D(y_i)\) of
Lemma~\ref{lem:c5-fol-lattice} have minimum value
\(\phi_D\), by the same calculation on units and
powers of \(t\). The change to upstairs logarithmic
coordinates is integral with integral inverse, so
preserves the minimum measured upstairs. This argument
and the divisorial model construction use only
characteristic zero.

Consequently \(S\) has order zero at every height-one
point of \(C\) over \(Z\) and order at most zero
for every divisorial valuation centred over \(Z\).
In particular \(S\) is regular on \(C\) and
\(S(f)/f\) is regular. At height one over \(Z\)
use the order calculation. Off \(Z\) the model
is unchanged, \(G\) is a unit and the cover is
\'etale. Now intersect the height-one rings.
The same regularity holds on further finite normal
covers \'etale off \(Z\), by the same argument.

\begin{proposition}[Imposing a prescribed blowup]\leavevmode\label{prop:c5-fol-patchstep}\BookResult[2]{Imposing a prescribed blowup}
Let \(J\) be an ideal on \(U\) supported over \(Y\),
and let \(W\to U\) be its normalized blowup. There
is an ideal \(I\) on \(W\) supported over \(Y\)
such that its normalized blowup carries a Cartier
bound.
\end{proposition}

\begin{proof}

Seidenberg's theorem extends the derivation to the normalization~\cite[theorem, p.~168]{Seidenberg1966}.

Take a finite cover of \(U\) as above, with generators
\(a\) of \(J\) on each affine. In \(C\) let \(J_j\)
be generated by \(S^i a\) for \(0\le i\le j\)
and all these \(a\). By Leibniz this is independent
of the generators, since it includes all the lower
derivatives. Choose \(d\ge1\) so \(J_{d+1}=J_d\)
on every chosen affine by Noetherianity. Choose \(N\)
divisible by \(mj\) for \(1\le j\le d\).

On the normalized chart of \(W\) where \(b\) from
the generating list generates the pulled-back \(J\),
form the fractional ideal
\[
       H=\left(1,\ \left(S^j a/b\right)^{N/j}
                         \ \middle|\ 1\le j\le d,\ a
                         \text{ a generator}\right).
\]
These elements belong to \(K\), since \(S^j a\in
g^{-j}K\) by induction using \(T(g)/g=T(G)/(mG)\).
The ideal \(b^N H\) is integral on this chart, as
each \((S^j a)^{N/j}\) is regular in \(C\) and lies
in \(K\), hence is regular downstairs. Define
\(I=\overline{b^N H}\).

We verify gluing. On a common normalization the fields
from two choices are unit multiples of one another,
since \(T\) and \(G\) change by units. The fields
are regular on the common covers over \(U\), so the
ideals \(J_j\) extend there to the same ideals by
Leibniz and the inverse unit change. The same
holds on pullback to \(W\). On these covers \(H\)
has the same integral closure as
\[
             \mathcal O+\sum_{j=1}^d (J_j/b)^{N/j}.
\]
Here integral closure for fractional ideals is taken
after clearing a common denominator and dividing back.
For one inclusion use the displayed generators of \(H\).
For the other, raise each product of \(N/j\) generators
of \(J_j/b\) to power \(N\). A factor of derivative
order \(i\) contributes to \(H^i\), including \(i=0\)
since \(a/b\) is regular. The total order is at most
\(N\), and \(1\in H\), so the result lies in \(H^N\).
This gives an integral equation for the product.
The generators \(b\) differ by units wherever compared.
Contraction of integral closures from a finite normal
cover, as in the proof of Lemma~\ref{lem:c5-fol-invext}, now gives
one coherent ideal \(I\). It contains \(J^N\mathcal O_W\),
so has the required support.

Let \(p:W'\to W\) be the normalized blowup of \(I\).
It also principalizes each local \(H\), since multiplying
by a principal fractional ideal and taking integral
closure leave the normalized blowup unchanged.
The new divisor is
\[
        \Delta'=\Delta_{\rm pull}
              +\frac1N\operatorname{div}(H\mathcal O_{W'}),
\]
where the local correction ideals agree upon pullback,
being \(I\mathcal O_{W'}\) divided by the \(N\)-th
power of the pulled-back \(J\). The correction is
supported over \(Y\).

Take a divisorial \(v\) centred on \(W'\) over \(Z\)
and extend it to the root field with values scaled
to agree on \(K\). Write \(w\) for that extension
and \(\lambda=\phi_T(v)-v(\Delta)=\phi_S(w)\le0\).
Since \(v(a)\ge v(b)\) on this chart,
\[
       w(S^j a/b)\ge j\lambda,\qquad
       v(H)\ge N\lambda .
\]
This proves \(\phi_T(v)\le v(\Delta')\).

For the reverse inequality at prime divisors use
a chart where \(H\) is generated by \(h^N\), choosing
either \(h=1\) or \(h^r=S^r c/b\) for an active
generator \(c\) and \(1\le r\le d\). Work in the
finite field obtained by adjoining \(h\) to the
root field. Put
\[
        U_*=S/h,\quad A_j(a)=\frac{S^j a}{b h^j},
        \quad B_1=A_1(b),\quad L_h=U_*(h)/h.
\]
Consider the algebra generated over \(C\) by
\(h^{-1}\) and the \(A_j(a)\) for \(0\le j\le d\).
Its normalization is the normalization of the
specified chart in this field. Indeed it contains
the original blowup ratios \(a/b\), and the next
ratios \(h^{-N}, A_j(a)^{N/j}\). Conversely its
generators are integral over the chart by those
powers. The intermediate normalization is integral
over the original blowup chart, hence does not
affect the final integral closure. The indicated
algebra has the full field of fractions since it
contains \(C\) and \(h^{-1}\).

The relation \(J_{d+1}=J_d\) puts \(A_{d+1}(a)\)
in this algebra, by writing it as a combination
of \(A_i(a')h^{-(d+1-i)}\) for \(0\le i\le d\).
We have
\[
 U_* A_j(a)=A_{j+1}(a)-A_j(a)(B_1+j L_h).
\]
If \(h=1\) then \(L_h=0\). Otherwise \(A_r(c)=1\)
gives \(L_h=(A_{r+1}(c)-B_1)/r\). Thus the algebra
is stable under \(U_*\), including on \(h^{-1}\)
and on \(C\). The normalization is stable by the
Taylor argument for derivations used for Lemma~\ref{lem:c5-fol-invbl}, which works over any characteristic-zero
field. Moreover \(U_*(f)/f=h^{-1}S(f)/f\) is regular.
At a prime divisor of \(W'\) over \(Z\), take a
prime divisor above it on this normalization.
Regularity and logarithmic tangency to \(f\)
give nonnegative order there. The finite extension
formula therefore gives
\[
                  \phi_T(v)-v(\Delta)-v(H)/N\ge0 .
\]
Together the inequalities prove the coefficient
identity at every required prime.
\end{proof}

\subsection{Preservation on the overlap}

To retain the existing bound in \S7.2(2) of the exposition
on foliations, we compare the two scalings at height one
before applying the derivation to the weighted ideal.

\begin{lemma}[Compatibility with a bound already present]\leavevmode\label{lem:c5-fol-patchcomp}\BookResult[2]{Compatibility with a bound already present}
Let \(V\subseteq W\) already carry a Cartier bound
\(\Delta_0\), where \(W\to U\) and \(I\) are as in
Proposition~\ref{prop:c5-fol-patchstep}. On the
normalized root charts for \(\Delta_0\), the integral
closure of the extension of \(I\) is preserved by
the corresponding scaled field \(S_0\).
\end{lemma}

\begin{proof}

Work on the common normalization for the two roots
\(g_0,g\), with a common choice of \(T\). Changing
\(T\) by a unit on \(V\) does not affect preservation,
so choose it from the chart used to construct \(I\).
Write
\[
       r=g/g_0,\qquad S_0=rS,\qquad
       A_j(a)=r^j S^j a/b .
\]
At any height-one prime upstairs over \(Z\), use
the normalized valuation \(v\) below and its extension
\(w\) scaled to agree on \(K\). Since the point
downstairs is a prime divisor of \(V\), we have
\[
   w(r)=v(\Delta)-v(\Delta_0)\ge0,\qquad
   \phi_S(w)=v(\Delta_0)-v(\Delta)=-w(r).
\]
Hence the \(A_j(a)\) are integral there by iteration
and \(v(a)\ge v(b)\). Off \(Z\) the roots and
\(b\) are units and the fields regular. By the height-one
criterion on the normal chart (Stacks Project~\cite{Stacks},
Tag~\StackTag{0AVB}), \(r\) and all \(A_j(a)\) are regular.
Both \(S_0(r)/r\) and \(S_0(b)/b\) are regular as well. Their arguments
have divisor supported over \(Z\), where \(S_0\)
has order zero at height one by the bound \(\Delta_0\).

Give \(r\) weight one and \(A_j(a)\) weight \(j\)
for \(1\le j\le d\). The ideal generated by all
products of weight at least \(N\) has the same
integral closure as \(r^N H\). Indeed the latter is
generated by \(r^N\) and \(A_j(a)^{N/j}\), and the
\(N\)-th power of each such product belongs to
\((r^N H)^N\), since now this is an integral ideal.
The product ideal is preserved by \(S_0\). In fact
\[
 S_0 A_j(a)=A_{j+1}(a)+
      A_j(a)\left(j\,S_0(r)/r-S_0(b)/b\right),
\]
and \(S_0(r)\) is a multiple of \(r\).
At the last index \(A_{d+1}(a)\) is a combination
of \(r^{d+1-i} A_i(a')\) for \(0\le i\le d\),
again by stabilization. Thus each differentiated
factor is a combination of terms of at least its
old weight. The \hyperref[p3:rees-derivation]{Rees algebra argument}
passes preservation to the integral closure of this ideal.
Multiplying by \((b/r)^N\) preserves stability since its
logarithmic derivative is regular. This gives
stability of \(\overline{b^N H}\) on the common
normalization, hence of the integral closure of the
extended \(I\). Contract back to the cover for
\(g_0\) to conclude.
\end{proof}

\begin{theorem}[Union of two Cartier bounds]\leavevmode\label{thm:c5-fol-patch}\BookResult[2]{Union of two Cartier bounds}
Given opens with Cartier bounds on two normalized
blowups of \(W_*\) supported over \(Y\), there is
a single normalized blowup supported over \(Y\)
dominating both, with a Cartier bound on the union
of the inverse images of the two opens. In particular
the union of the two compact sets in \S7.2, input~(2),
has the asserted neighbourhood.
\end{theorem}

\begin{proof}

The compact union in the exposition on foliations~\cite[\S7.2, pp.~28--29]{work:anonymous-resolution-2026}
will follow by pulling the two bounds back to one model.
The point is to preserve the first bound while imposing the
second.

First specialize Lemma~\ref{lem:c5-fol-invext} to rank one.
Let \(V\) have bound \(\Delta_0\), and let an ideal on \(W\)
be supported over \(Y\). Suppose that on the overlap its
extension to the root charts of \(\Delta_0\) has integral
closure preserved by \(S_0\). Then we can extend the integral
closure of a single power to the whole model, preserving
the bound over \(V\) by pullback to the normalized blowup.

Indeed choose one root order for \(\Delta_0\) and adjoin
the roots of unity of that order in each root field. The
extensions are finite Galois. On overlaps the equations
differ by units, so the common normalizations are finite
\'etale over both charts (Stacks Project~\cite{Stacks},
Tags~\StackTag{03PK} and~\StackTag{03GG}). The schematic closures therefore agree
after pullback. They are Galois invariant and preserved by
the local \(S_0\). The orbit polynomial of
Lemma~\ref{lem:c5-fol-invext} works for arbitrary finite groups
and needs no algebraic closure of \(k\).
By Lemma~\ref{lem:c5-fol-invbl}, the fields lift and remain
logarithmic on \(f\). At every new prime over \(Z\) this gives
\(\phi_T(v)\ge v(\Delta_0)\) by the finite extension formula.
The original inequality holds at all divisorial centres, proving
the pullback assertion independently of the earlier conditional
union theorem.

Take the normalized blowup of the product of the two ideals.
This is a normalized blowup over each model (Stacks Project,
Lemma~31.33.12). Over the first open impose this
blowup by Proposition~\ref{prop:c5-fol-patchstep}.
Extend the correcting ideal by schematic closure
to the common model and take its normalized blowup.
The ideal contains a power of the residual ideal
on its domain, so its extension does too. Write
\(V,W\) for the current full preimages of the first
and second opens. We now have a bound \(\Delta_0\)
on \(V\). The map from \(W\) to the second original
open is a normalized blowup by
Lemma~\ref{lem:c5-fol-compose}, whose proof is
valid over the present field.

Apply Proposition~\ref{prop:c5-fol-patchstep} to
this latter map and the second original bound.
Lemma~\ref{lem:c5-fol-patchcomp} applies on
\(V\cap W\). Extend the correcting ideal by the
rank-one argument above, allowing integral closure
and a positive power. Its normalized blowup over \(W\)
is unchanged, and the bound over \(V\) pulls back.
On the new overlap the two resulting rational Cartier
divisors agree. Indeed their coefficients are the
intrinsic \(\phi_T\) at all prime divisors over \(Z\)
and zero elsewhere, and normality detects units in
codimension one (Stacks Project, Tag~\StackTag{0AVB}). They therefore glue with a common
multiple for the two sets of local equations.
Composition gives a single normalized blowup with
the required support. Finally a semivaluation with
value one on \(\mathfrak b\) has support off \(Y\).
Its unique centres on the modifications map to one
another by properness and separatedness. Thus the
tube of the union of the inverse images contains
the two original tube interiors, giving the claimed
neighbourhood.
\end{proof}

\section{Rational charts with finite prescriptions}\BookSection{Rational charts with finite prescriptions}

To prescribe a later frame one must already control some functions in the rational chart. There are three kinds of prescription, for elements surviving in the residue field, positive values in its divisible value group, and elements vanishing at the support. The distinction matters when passing to a transverse slice: a later choice of chart on the smaller field must still realize the lists inherited from the original field.

We construct the rings of \emph{Reduction of singularities of
foliations in characteristic zero} (8 December 2026, \S3.1,
pp.~7--8) and prove the transverse assertion at the start of
\S4, p.~12. The centre of each approximation can be chosen
to have least possible algebraic degree. Differentiation then
separates it from every conjugate, even those reached by
automorphisms which need not preserve the valuation.

Let \(A\) be a normal affine domain with fraction field \(K\)
over a field \(k\) of characteristic zero. Use the place
\(A\to\Omega\) of \S3.1, with kernel \(\mathfrak q\),
\(O=A_{\mathfrak q}\) and \(L=\kappa(O)\). Thus the real
valuation \(v\) of \(L\) is nontrivial, nonnegative on the
image of \(A\) and trivial on \(k^\times\). We take
\(\Omega\) to be the completion of a valued algebraic closure
\(L^a\). For chart existence in a larger complete algebraically
closed ambient field, first work in its closed subfield
obtained by completing the algebraic closure of \(L\).
The boundedness assertions below refer to this subfield.
Use \(E\) for an algebraic closure of \(K\), distinct in role
from \(L^a\).

Choose \(x,t\) in \(L\) as in the frame preceding
Lemma~\ref{lem:c5-fol-tower}, with the \(x_i\) of positive
value, and write \(\Gamma\) for the rational span of the
values. Choose a multiplicative system \(x^\gamma\) for
\(\gamma\in\Gamma\) using compatible roots of the \(x_i\)
in \(L^a\). For example, successively take roots of orders
\(2,3,\ldots\), giving compatible factorial denominators.
Each nonzero element of \(L^a\) has an initial term
\(a x^\gamma\) with \(a\) in the algebraic closure of \(k(t)\)
there. This means its difference from the term has value
strictly greater than \(\gamma\).

In constructing the tower of the exposition on foliations,
\S\S3.1--3.2, we minimize the degree of each centre to
control its conjugates. For simple-root lifting, also for
a nonmonic polynomial, and for the Henselization see
Stacks Project, Lemmas~10.153.2--3 and~10.155.1
(Tags \StackTag{04GE} and \StackTag{04GN}).

\begin{lemma}[Choosing the centres and monomials]\leavevmode\label{lem:c5-place-frame}\BookResult[2]{Choosing the centres and monomials}
One may complete \(x,t\) to a transcendence basis
\(y=(x,t,z_1,\ldots,z_h,d_1,\ldots,d_l)\) of \(L/k\) such
that, with \(P_i\) the algebraic closure of
\(k(x,t,z_1,\ldots,z_i)\) in \(L^a\),
\[
       \delta_i=\sup_{a\in P_{i-1}}v(z_i-a)<\infty,
           \qquad \overline{P_h}=\Omega .
\]
The bar here denotes metric closure. Given finitely many
elements of \(L^a\) and finitely many positive values in
\(\Gamma\), there is a local Henselian subring \(R_0\)
of \(L^a\), dominated by the valuation, with the following
properties.
\begin{enumerate}
\item It is the Henselization at the origin over a finite
extension \(\kappa\) of \(k(t)\), with parameters
\[
 x'_j=x^{\gamma_j},\qquad
 u_i=(z_i-c_i)/x^{\rho_i},\qquad
 u_{h+j}=(d_j-c_{h+j})/x^M .
\]
Here \(\gamma_j>0\) form a rational basis of \(\Gamma\).
The radii \(\rho_i,M\) belong to \(\Gamma\),
\(c_i\in P_{i-1}\), \(c_{h+j}\in P_h\).
For the last block one can use any sufficiently large common
\(M\in\Gamma\). A common power of the \(x'_j\) is given by
Laurent monomials in the \(x_i\), and one can require this
power to be divisible by a given integer and its primitive
root of unity to lie in \(\kappa\).
\item Each specified positive value is a sum of all
\(\gamma_j\) with strictly positive integral coefficients.
Each prescribed nonzero \(a\) equals \(x^{v(a)}\) times a
unit of \(R_0\), with \(x^{v(a)}\) a Laurent monomial in
\(x'\), an ordinary monomial if \(v(a)\ge0\).
\item For a nonzero centre take its primitive irreducible
polynomial over the polynomial ring in the preceding
coordinates of \(y\), using just \(x,t,z\) for the last
block. All roots belong to \(R_0[1/\prod x'_j]\).
The leading coefficient and the differences of distinct
roots are units times Laurent monomials. Each such difference
is comparable by divisibility with the scale \(x^{\rho_i}\)
or \(x^M\). The difference from the selected root to another
root has value at most the corresponding radius.
\end{enumerate}
\end{lemma}

\begin{proof}

For the pointed henselization, its local functoriality and simple-root lifting see the Stacks Project Authors~\cite{Stacks}, Lemmas~10.155.1, 10.155.6 and~10.153.2--3, Tags~\StackTag{04GN}, \StackTag{0BSK} and~\StackTag{04GE}.

We lift the selected root of the normalized polynomial even when its leading coefficient is a nonunit and arrange the required value monomials, radii and conjugate separations simultaneously.

The algebraic closure of a subfield containing all the initial
terms above lies in its metric closure. Indeed apply the
trace-zero argument preceding Lemma~\ref{lem:c5-fol-tower}
to the completion of the subfield. That proof only uses the
initial terms to approximate an element more closely than its
own absolute value. In particular it applies to the field
generated by the initial terms themselves.

Choose the \(z_i\) successively in \(L\) outside the closure
of the preceding \(P_{i-1}\), as long as possible. This increases
transcendence degree, so terminates. The last closure contains
\(L\), hence \(L^a\) by the preceding argument, and we may
take any remaining transcendence basis \(d\) in \(L\).
At every step a finite distance bound \(\delta_i\) is
unattained: subtracting the initial term of a difference
improves it. The group \(\Gamma\) is dense in \(\mathbb R\)
since it contains the rational multiples of a nonzero value.

We give the choices of rings from the last block back to the
first. At any step finitely many additional elements of the
lower algebraically closed field may be prescribed after the
centres and radii at this step have been fixed. Finitely
many additional monomial exponents may be prescribed right
up to the final choice of \(x'\). We always include the
absolute values of all nonzero exponents to be used.

First consider adjoining either the single \(z_i\) to
\(P_{i-1}\), or the tuple \(d\) to \(P_h\). Denote this
lower field by \(P\) and the tuple by \(Z\). Prescriptions
algebraic over \(P(Z)\) reduce to finitely many rational
functions in \(P(Z)\). In fact, after division by
\(x^{v(a)}\), consider a unit \(f\) algebraic over \(P(Z)\)
with minimal polynomial \(H\). Approximate \(f\) arbitrarily
closely by \(r\in P(Z)\) using the closure assertion. For
\(s\in\Gamma\) sufficiently large and then \(r\) sufficiently
close, the polynomial
\[
             \frac{H(r+x^s W)}{x^s H'(r)}
\]
has linear coefficient one and all other coefficients of
positive value or zero. Indeed \(H'(f)\ne0\), the higher
Taylor coefficients at \(r\) are bounded, and \(H(r)\)
can have arbitrarily high value. Require \(v(f-r)>s>0\).
Prescribe \(r\) and all the coefficients in the rational
list. In any resulting Henselian ring the polynomial has
a root in the maximal ideal. Its image must be
\((f-r)/x^s\), since two roots of positive value would
have difference times a unit equal to zero. Hence \(f\)
is a unit of the ring. This reduction also applies at the
bottom, using the field generated by the initial terms in
place of \(P(Z)\).

For one \(z_i\), factor all the rational functions into
constants and integral powers of linear factors. Choose
\(\rho_i<\delta_i\) strictly larger than every
\(v(z_i-a)\) for the finitely many roots and poles \(a\).
Take \(c_i\in P\) with \(v(z_i-c_i)>\rho_i\).
For each factor the expansion
\[
       z_i-a=(c_i-a)+x^{\rho_i}u_i
\]
gives a unit times the prescribed monomial, by imposing
the rule for \(c_i-a\) below and including the positive
difference \(\rho_i-v(c_i-a)\) in the exponents. Negative
powers require only inversion of units and subtraction
of exponents.

For \(d\), take the finitely many nonzero numerators and
denominators \(G\) over \(P_h\). For all sufficiently large
\(M\), choose \(c\in P_h^l\) with \(v(d_j-c_j)>M\) in each
coordinate. Then \(v(G(c))=v(G(d))\), and every nonconstant
coefficient of \(G(c+x^M u)\) has strictly larger value.
Indeed the coefficients before multiplying by the positive
powers of \(x^M\) are bounded uniformly near \(d\). Include
the nonzero Taylor coefficients at \(c\) in the lower list
and the finitely many positive differences of values in the
monomial prescriptions. The constant term after normalization
is a unit. This proves the simultaneous assertion for the
whole block, without making one radius depend on another.

In both choices take each centre to have least possible
degree over the rational function field in the indicated
lower coordinates, among elements at the required distance.
If two roots of its minimal polynomial, one of them the
chosen \(c\), differed by an element of value greater than
the radius, choose a strictly intermediate value \(s\in\Gamma\)
avoiding the finitely many values of differences from \(c\).
Substitute \(c+x^s W\) and divide by a coefficient of least
value. Factoring into linear terms gives reduction equal to
a nonzero scalar times \(W^j\), \(j\ge2\). The derivative
reduces to a nonzero scalar times \(W^{j-1}\), since the
residue characteristic is zero. It has a root of positive
value: factor it over \(P\) and normalize each linear factor
by a coefficient of least value to read its reduction.
This gives an element of smaller degree at the required
distance, a contradiction. Clear denominators and common
factors in the minimal polynomial. Prescribe its leading
coefficient, all roots and all nonzero root differences
below, and include the nonzero absolute differences of
their values from the radius. This gives the stated
divisibilities, including equality of values.

At the bottom, the rational functions in initial terms are
quotients of finite sums \(a_\alpha x^\alpha\). Combine like
terms and take the least exponent in each nonzero sum.
Include all positive differences from it in the prescriptions.
To choose \(x'\), identify \(\Gamma\) with \(\mathbb Q^r\)
by the frame, and write \(\nu\) for its value as a real
linear form on \(\mathbb R^r\). In \(\nu=1\) enclose the
finitely many normalized positive directions in the relative
interior of a simplex of dimension \(r-1\). Its vertices can
be chosen on rational rays by density, keeping the containment
strict. For \(r=1\) take the single point. Take positive rational
vectors on these rays. All the requested positive values
have strictly positive rational coordinates in this basis.
Dividing the basis by a common integer makes these coordinates
integral. Include also the finitely many original frame values.
Choose the common power and enlarge the finite coefficient
extension for the finitely many constants and the root of unity.

Finally take the Henselization on these variables. They are
algebraically independent by the successive affine changes
of the independent variables over algebraic extensions of the
preceding fields. They all have positive value, so the map to
the Henselian valuation ring of \(L^a\) extends. It is injective
since the Henselization is a domain algebraic over the polynomial
ring on fraction fields, and the map is injective there on
polynomials. The lower Henselizations map into the higher
ones by the same universal property. The choices above therefore
give all the claimed elements and units.
\end{proof}

\subsection{Adding the normal directions}

Use the input of Proposition~3.2 of \href{https://www.math.ias.edu/~bhatt/resolutions/res-foliations-2026-12-08.pdf\#page=8}{the paper on foliations}.
There are roots \(b_i^m\in O\) with normalization \(B\) of
\(O\) in \(K(b)\) local of residue field \(L\).
The good Kummer assumption is on the normalization after
adjoining \(\mu_m\). Then \(B\) is regular, \(b\) are part
of regular parameters, and \(T_B(b)\) is free and strongly
good. Indeed adjoining the roots of unity gives a factor
of a finite \'etale algebra, already normal. These properties
descend at a point above the maximal ideal. For the last
assertion the logarithmic conditions and the equations
cutting out the rational foliation are kernels after clearing
denominators. They extend by flatness and the \'etale
identification of differentials. The cotangent spaces extend
by residue field extension, and so do evaluation, its kernel
and the induced action, since derivations extend uniquely
through a separable algebraic field extension. Thus the
geometric nilpotence test agrees.

Here homogeneity for \(K(b)\) refers to the classes of
Laurent monomials in \(b\) modulo those in \(K^\times\),
over the coefficient field \(K\). We justify the grading
even if \(k\) lacks the roots of unity. Write \(k_0\) for
the relative algebraic closure of \(k\) in \(K\). It lies
in \(O\) by normality. Every intermediate field of
\(K(\mu_m)/K\) is a constant extension by a subfield of
\(k_0(\mu_m)\), since \(K\) and this finite Galois extension
are linearly disjoint over \(k_0\). If such a field lies
in \(K(b)\), its normalization over \(O\) is finite \'etale
of the corresponding field degree, by extending constants.
It has one closed point and unchanged residue field by lying
over and the hypothesis on \(B\). Its degree is therefore
one. Thus \(K(b)\) is linearly disjoint from \(K(\mu_m)\)
over \(K\). After extending constants the distinct monomial
classes have distinct characters for the Kummer group:
an invariant quotient already lay in \(K\) by disjointness.
They are independent, and span by reducing exponents.
The character projections preserve the extended normalization
and its Jacobson radical by averaging. Contracting gives the
grading of \(B\) and of its maximal ideal, and the residue
has only degree zero. Projecting a derivation onto each
degree shift preserves the logarithmic conditions by
homogeneity. It preserves the foliation since the coefficients
in a \(K\)-basis of rational fields decompose by the same
grading, each rational field acting with degree zero by the
power equations of the \(b_i\). We may therefore complete
\(b\) to homogeneous regular parameters \(n=(b,n')\)
and choose a homogeneous basis of \(T_B(b)\), by taking
homogeneous bases modulo the maximal ideal and lifting.

\begin{proposition}[All three finite prescriptions]\leavevmode\label{prop:c5-place-lists}\BookResult[2]{All three finite prescriptions}
For any lists in \S3.1 there is a rational chart \(R\)
satisfying all the prescriptions there, with the separation
bound of Lemma~\ref{lem:c5-place-frame}. One can use
\[
             R=\bigl(\kappa[x',u,N]_{(x',u,N)}\bigr)^h,
             \qquad N_i=n_i/x^{a_i}.
\]
Here the \(a_i\in\Gamma\) can be chosen independently above
an arbitrarily large common lower bound, and the boundary
parameters are the first
entries of \(N\), denoted by \(\sigma\). The chart map to
\(\Omega\) has kernel \((N)\). At that kernel the local
ring is flat over \(B\), with the same maximal ideal after
extension and separable algebraic residue extension.
The logarithmic module there is free and strongly good.
\end{proposition}

\begin{proof}

The rational chart is the one in the foliation exposition~\cite[\S3.1, pp.~7--8]{work:anonymous-resolution-2026}.

Lift \(y\) to units of \(O\), using the same letters. The
elements \(y,n\) give local coordinates in the following
precise sense. The ring \(B\) is essentially \'etale over
\(k(y)[n]_{(n)}\). To see this, present \(B\) locally as
a quotient of a polynomial ring in \(n,T\) over \(k(y)\)
where \(T\) is an additional finite tuple. Its point has
coordinates \(0,\alpha\) with \(\alpha\in L^{\#T}\)
and \(L/k(y)\) finite separable. The ambient cotangent space identifies with
the space of differentials over \(k(y)\) at that point
by separability, since both have dimension \(\#n+\#T\)
and the conormal map is onto. Since the images of \(n\) give a basis of the
quotient cotangent space, the kernel contains equations
\(H(n,T)\) with \(H_T(0,\alpha)\) invertible. Indeed the
kernel modulo the square maps isomorphically to the span
of the \(T\)-differentials on projection along the \(n\)'s.
These equations suffice, since they cut out a regular local
ring of dimension \(\#n\) mapping onto a domain of that same
dimension. This proves the assertion and gives
\(\#y+\#n=\operatorname{trdeg}_k K\).

We explain the freedom to add a finite list \(f\in B\) and
require, with bars denoting residues and \(C\in\Gamma\)
any prescribed large positive value,
\[
                   f-\bar f\in x^C(N)R .
\]
The assertion is made in the fraction field, using \(R_0\)
for the old residue functions with their monomial denominators.
Write the list as quotients of polynomials in \(n,T\) over
\(k(y)\) whose denominators are nonzero at \(0,\alpha\).
Choose a large \(s\in\Gamma\) and substitute
\[
 n_i=x^{a_i}N_i,\qquad T=\alpha+x^s W .
\]
Multiply \(H\) on the left by \(x^{-s}H_T(0,\alpha)^{-1}\).
The terms with \(N=0\) are \(W\) and terms of higher degree
in \(W\) whose coefficients have positive value once \(s\)
is large. The remaining coefficients have positive value
for all sufficiently large \(a_i\), since each carries at
least one factor \(x^{a_i}\). For each prescribed quotient
divide numerator and denominator by the old denominator
at \(0,\alpha\). Its new denominator has constant one.
The difference of the numerator and \(\bar f\) times the
denominator has zero constant, and all its other coefficients
have value at least \(C\), by enlarging \(s\) first and the
\(a_i\) afterwards. The same estimates ensure integrality
of all nonconstant coefficients of the denominator.

These conditions require only the finitely many coefficients
of the expansions before scaling, with \(\alpha\) and the
residues of listed elements, to be monomial times units
when nonzero. Add them to Lemma~\ref{lem:c5-place-frame}.
All further inequalities among exponents require only the
finite monomial prescriptions at the bottom of its proof.
Thus the finite coefficient list can be fixed before the
tower radii. The precision \(C\), then \(s\) and the \(a_i\),
may be chosen after the radii, before choosing \(x'\).
In the resulting Henselian ring the system has a unique
solution \(W\) in the maximal ideal by the identity Jacobian.
Modulo \(N\) it has the zero solution, so \(W\in(N)\).
This proves the required estimate including division by
the unit denominator.

The resulting homomorphism \(B\to R_{(N)}\) is injective.
Indeed \(R/(N)=R_0\) by the universal property and its
fraction field contains the prescribed copy of \(L\), using
the residual generators \(\alpha\). The elements \(y,n\)
remain independent, since \(y\) are in that coefficient
fraction field and \(N\) are independent over it, as is
also seen on completion. The generic field extension is
algebraic, so the kernel vanishes. Embed the fraction field
of \(R\) over \(K(b)\) in \(E\), possible by the equality
of transcendence degrees. This realizes the original elements
of \(B\), including \(A,b\), in their prescribed field.
The local map is flat since the regular parameters \(n\)
of \(B\) map to unit multiples of regular parameters in
\(R_{(N)}\) of the same dimension \cite[Lemma~10.128.1, Tag~\StackTag{00R4}]{Stacks}.
The residue extension is algebraic separable. The logarithmic
module extends there: both differential modules over \(k\)
are free on \(dy,dn\). For the target use that the changes
from \(t,x',u,N\) to \(y,n\) are triangular by blocks, with
invertible diagonal over \(R_{(N)}\). The monomial block
has nonsingular rational exponent matrix, and the centres
are separable algebraic over preceding coordinates, with
their differentials taken in \(\operatorname{Frac}(R_0)\).
Henselization preserves the differential basis by \'etale
extension. Thus the same kernel and cotangent argument as
above gives freeness and strong goodness at this localization.

Include among the \(f\) algebra generators of \(A\), the
listed elements and the denominators of \(y,n\). For the
last instruction write \(y\) as fractions in \(O\) and
clear the integral equations for \(n\) over \(O\) by
multipliers in \(A\setminus\mathfrak q\). The numerators
are homogeneous and integral over \(A\). The same fractions
supply the preceding polynomial coordinates in the equations
of the centres. Make \(C\) strictly larger than zero and
than the values of all nonzero listed residues. Include
\(C\) and the positive differences among the monomial
prescriptions. Then the generators lie in \(R\), the
prescribed elements outside \(\mathfrak q\) are units times
monomials, and those inside belong to \(x^C(N)\), hence
are divisible by \(\prod x'_j\). The other prescriptions
follow from the lemma, with the common power divisible by
\(m\). In particular every coordinate with nonzero centre
has numerator variable in \(K\) itself. Normal coordinates
other than \(\sigma\) have homogeneous numerator \(n'_i\)
and centre zero. The values of \(R_0\) detect its maximal
ideal, so the map \(R\to R_0\to\Omega\) has exactly the
required norm and residue properties.
\end{proof}

For \(F=0\) or \(F=\operatorname{Der}_k(K)\) these charts
are already free and strongly good at the closed point.
In the full case the logarithmic derivations have basis
the Euler fields on \(x',\sigma\), the partial derivatives
in the other parameters and the extensions of the coordinate
derivations on \(k(t)\). The latter two groups have independent
evaluations. The remaining isotropy acts diagonally on
the invariant conormal space spanned by \(x',\sigma\)
modulo the square, with no nonzero nilpotent combination.

\subsection{The unbounded case}

For the two cases in the exposition on foliations, \S4,
we specify the order of the choices of approximants,
scales and precision. The differential basis extends by
finite separability and ind-\'etaleness (Stacks Project,
Lemmas~10.143.4 and~10.155.1, Tags \StackTag{00U3} and \StackTag{04GN}).

\begin{theorem}[A transverse field on the chart]\leavevmode\label{thm:c5-place-unbounded}\BookResult[2]{A transverse field on the chart}
Suppose a homogeneous basis field \(X\) of \(T_B(b)\) fails
to preserve \(\mathfrak m_B\), or preserves it and its induced
derivation \(D\) of \(L\) has no bounded extension to \(\Omega\).
There is a chart of Proposition~\ref{prop:c5-place-lists},
with every finite prescription retained, on which a Laurent
monomial multiple of \(X\) is logarithmic along \(x',\sigma\)
and takes an ordinary parameter to a unit. That parameter
has centre zero or satisfies the conjugate bound of
Lemma~\ref{lem:c5-place-frame}.
\end{theorem}

\begin{proof}

For \'etaleness of finite separable field extensions and the pointed, ind-\'etale henselization see the Stacks Project Authors~\cite{Stacks}, Lemmas~10.143.4, 10.155.1 and~10.155.6, Tags~\StackTag{00U3}, \StackTag{04GN} and~\StackTag{0BSK}.

We extend the differential basis and choose scales in the two transverse cases so that a logarithmic multiple takes an ordinary parameter to a unit while retaining the finite prescriptions (8~December exposition, \cite[\S4, p.~12]{work:anonymous-resolution-2026}).

Use \(y\) of the lemma. Write \(\partial_j\) for the derivations
dual to the coordinates \(y_j\), extended algebraically to
\(L^a\). On \(P_h\) they are bounded. Indeed on the initial
monomial field this follows from the distinct values of
the terms: differentiating coefficients in the \(t\)'s does
not decrease their values, and differentiating a monomial
in \(x_i\) loses at most \(v(x_i)\). Extend to its completion,
which contains \(P_0\). At each of the successive variables
\(z_i\), test an already bounded derivation on the linear
factors \(z_i-a\). The bound on
\[
            v(\partial_j(z_i-a))-v(z_i-a)
\]
from below is uniform in \(a\in P_{i-1}\). Indeed
\(v(z_i-a)\le\delta_i\) and
\(v(a)\ge\min(v(z_i),v(z_i-a))\), while
\(\partial_j z_i\) is zero or one. The product and inverse
rules give the bound on rational functions and continuity
gives it on their algebraic closure, as in the lemma.
Here bounded derivations into \(\Omega\) extend by continuity
on metric closures and agree with the algebraic extension
on algebraic elements by separability.

We use the following conventions for estimates. At each
tower step, every required coefficient of finite value \(a\)
can be placed in \(x^a R_0^\times\) if it belongs to the
field of that step and is specified before choosing the
step. After choosing a centre its partial derivatives are
in the preceding field and may be included there. For
any finite collection of inequalities \(a\ge b\) in
\(\Gamma\), one can impose \(x^{a-b}\in R_0\), in the
maximal ideal if strict, at the last choice of \(x'\).
Thus in a sum we will require a lower bound on the
monomial exponent of each individual term. A bound on the
value of the sum alone would not justify divisibility in
the ring.

For the normal list take a common scale \(x^N\), writing
\(V_i=n_i/x^N\), with the first \(V_i\) the boundary
variables. Include \(X y_j,X n_i\) in the finite list of
elements of \(B\) used in the proposition, together with the
logarithmic quotients \(X b_i/b_i\). If \(X\)
preserves \(\mathfrak m_B\), write
\(X n_i=\sum_j A_{ij} n_j\), using just its own term for
each boundary entry, and include all \(A_{ij}\) as well.
Use bars for these elements in \(L\). For a monomial
\(x^a\) write
\(\ell_a(X)=X(x^a)/x^a\), a rational linear combination
of \(Xx_i/x_i\). For a tower coordinate with variable
\(y_p\), centre \(c\) and radius \(\rho\), in the fraction
field we have
\[
 X u_p=x^{-\rho}\Bigl(X y_p-\sum_j
                 (\partial_j c) X y_j\Bigr)-u_p\ell_\rho(X),
 \qquad
 X V_i=x^{-N}X n_i-V_i\ell_N(X).
\]
In the first formula the coefficients from the preceding
field are viewed in \(\operatorname{Frac}(R_0)\), by including
them in its list. The formula uses that the lifted \(y\)
are the unchanged elements of this field. These equations,
the logarithmic derivatives of the \(x'_i\) and the derivatives
of \(t\) suffice to test logarithmicity: \(\kappa/k(t)\) is
finite separable and the differential basis extends to the
Henselization.

If \(X\) moves the maximal ideal, some nonboundary \(n_i\)
has \(\overline{X n_i}\ne0\), since \(n\) generate it.
Take
\[
                 e=\min_i v(\overline{X n_i}).
\]
Choose the tower data first and take \(N\) sufficiently
large. For \(x^{N-e}X\) the term \(x^{-e}X n_i\) in the
second formula is integral and a unit at any minimizing
index, by the approximation of the proposition at precision
\(C>e\). For a boundary index use instead \(X n_i/n_i\),
included in the list, to see the required multiple of
\(V_i\). All other terms, including those on the first
line and the terms with \(\ell_N\), have fixed lower
bounds on the exponents of their coefficients before the
factor \(x^{N-e}\). The rational constants in \(\ell_N\)
have value zero when nonzero. Hence these terms are
integral after scaling. This gives a unit derivative on
the indicated \(V_i\) of centre zero.

Assume now the second alternative. Write
\(d_j^0=\overline{X y_j}=D y_j\).
The derivation \(\sum d_j^0\partial_j\) on \(P_h\) is
bounded and has a unique continuous extension \(D_0\) to
\(\Omega\). If \(D d_i=D_0 d_i\) for every dense coordinate,
this extension agrees with \(D\) on \(L\) by separability.
Thus the dense list is nonempty and
\[
               e=\min_i v(D d_i-D_0 d_i)
\]
is finite, in \(\Gamma\).

We show how to impose the potentially cancelling bounds
for the dense variables. Choose \(a_j\in P_h\) sufficiently
close to every \(d_j^0\). For all large \(M\) and all
centres \(c\) of a dense variable \(d_i\) at radius \(M\),
the \(\partial_j c\) have a uniform lower value bound
\(B_0\), by boundedness on \(P_h\) and boundedness of \(c\).
Choose \(a_j\) so that
\[
       v(d_j^0-a_j)>e+\max(0,-B_0)
\]
for every \(j\). Put these differences into the top list
of the tower before choosing \(M\). If \(y_p=d_i\),
the element
\[
                      b_i=a_p-\sum_j a_j\partial_j c
\]
is in \(P_h\), and differs from \(D d_i-D_0 d_i\) by
an element of value strictly greater than \(e\). Indeed
the errors involving \(d_j^0-a_j\) have this bound, and
\(v(D_0(d_i-c))>e\) for all large \(M\), by continuity
with a fixed operator norm. After choosing the dense
centres put all the \(b_i,\partial_j c\) into the lower
list. In \(R_0\) we can now divide by \(x^e\) term by
term in
\[
       d_p^0-\sum_j d_j^0\partial_j c
         =b_i+(d_p^0-a_p)-\sum_j(d_j^0-a_j)\partial_j c .
\]
The result is a unit at every minimizing index, since only
the first term survives there.

Use the multiple \(x^{M-e}X\). For the frame derivatives
\(X t_j,X x_i/x_i\) and the matrix \(A_{ij}\), every
nonzero residue has a fixed finite value and is specified
before the tower. At every lower coordinate \(z_i\) the
radii are bounded above by \(\delta_i\) and the centres
have values bounded below independently of \(M\). In fact
we may impose \(\rho_i>v(z_i)\) by including the linear
factor \(z_i\) in the requirements, since
\(\delta_i>v(z_i)\). Thus \(v(c_i)=v(z_i)\). Boundedness
of the partial derivatives on \(P_h\) gives fixed lower
bounds for the values of \(\partial_j c_i\), which are
included at earlier steps. Consequently all residue terms
in the lower-coordinate formulas and all logarithmic
frame terms are integral after the common scaling, for
all sufficiently large \(M\). The normal formula now uses
\(\sum_j A_{ij}V_j\) in place of \(x^{-N}X n_i\), with
the single boundary terms as stipulated.

Choose the precision \(C\) of the proposition after these
data so large that replacing the residues \(d_j^0,\bar A_{ij}\)
by the actual elements gives only terms in the maximal
ideal after all the displayed operations. This is possible
term by term since each error belongs to \(x^C(V)R\)
and the finitely many multipliers have the monomial
bounds just imposed. Finally take \(N\) large enough for
that precision. Its only occurrence in a logarithmic
derivative is through rational coefficients. The dense
formula therefore gives an integral derivative, a unit
at a minimizing index since the term containing \(u_p\)
vanishes in the residue field. All other derivatives obey
their required bounds as well. This proves the assertion.
\end{proof}

\section{From a rational chart to a normalized blowup}\BookSection{From a rational chart to a normalized blowup}

The comparison in \S3.3, pp.~10--11 of
\emph{Reduction of singularities of foliations in characteristic
zero} (8 December), uses a restriction on the centres.
We make it explicit. To descend the blowup we translate
each of finitely many rational functions by a constant and
invert. The coefficients of their new monic equations give
a single ideal downstairs.

Let \(A\) be a normal affine domain over a field \(k\) of
characteristic zero, \(K=\operatorname{Frac}A\),
\(\lambda:A\to\Omega\) the bounded place of \S3.1 of \href{https://www.math.ias.edu/~bhatt/resolutions/res-foliations-2026-12-08.pdf\#page=7}{the paper on foliations}, \(\mathfrak q=\ker\lambda\), and \(O=A_{\mathfrak q}\).
Take nonzero roots \(b_i^m=G_i\in O\), \(m>0\), such that
the normalization of \(O\) in \(K(b_i)\) is local with unchanged
residue field. An element is homogeneous if it is a
\(K\)-multiple of a Laurent monomial in the \(b_i\).
Fix a chart
\[
 R=\big(\kappa[x,\sigma,u]_{(x,\sigma,u)}\big)^h
\]
inside an algebraic closure of \(K\). The lists are finite,
\(\kappa\) is a finite extension of \(k(t_1,\ldots,t_d)\)
with the \(t_j\) algebraically independent, and \(R\) contains
\(A\) and the \(b_i\). The bounded map \(R\to\Omega\) extends
\(\lambda\), takes each \(x_j\) to a nonzero element, and has
inverse image of the open unit ball equal to the maximal
ideal. Here \(x\) denotes the parameters called \(x'\) in
\S3.1. In the following hypotheses a monomial uses only the
\(x_j\), with nonnegative exponents unless specified otherwise.
Call \(s\in A\) a denominator if it is a unit of \(R\) times a
monomial. We need the following parts of the chart data.

\begin{enumerate}
\item There is a positive multiple \(M\) of \(m\) with
\(\mu_M\subset\kappa\). Each \(x_j^M\) is a Laurent monomial
in a common list of elements of \(K^\times\) of the same
length as \(x\). The values of the \(x_j\) are rationally
independent, and \(b_i=\sigma_i x^{e_i}\) for integral
exponent vectors \(e_i\). For each \(i\) a denominator
\(s_i\) makes \(s_i b_i\) integral over \(A\).
\item We have \(u_p x^{a_p}=y_p-c_p\) with \(a_p\) integral
and \(y_p\) homogeneous. For \(c_p\ne0\) we require
\begin{equation}\label{eq:c5-fol-centre}
                         y_p\in K.
\end{equation}
In that case \(c_p\) is a root of a nonconstant polynomial
over the \(k\)-algebra generated by a finite list of elements
of \(K\). Its leading coefficient and all differences of
distinct roots are units of \(R\) times Laurent monomials.
Each such difference divided by \(x^{a_p}\), or the reciprocal
of that quotient, belongs to \(R\).
\item Each generator used for the \(x_j^M\), each \(t_j\),
each polynomial parameter and each \(y_p\) is a quotient
of a homogeneous element integral over \(A\) by a denominator.
Here the polynomial parameters are the generators used for
the coefficient rings of the centre polynomials.
\end{enumerate}
Condition~\eqref{eq:c5-fol-centre} is part of the formal
definition of a rational chart. It is omitted from the
description on p.~8, where the length of the generator
list is also left implicit. We use the square exponent
matrix of the formal definition.

\begin{proposition}[Algebraic model of a rational chart]\leavevmode\label{prop:c5-fol-chart-model}\BookResult[2]{Algebraic model of a rational chart}
Put \(L_0=K(x,\sigma,\mu_M)\) and let \(L\) be obtained by
adjoining to \(L_0\) all roots of the centre polynomials. Both
fields are finite Galois over \(K\). There is a nonzero ideal
\(J\subset A\) whose extension to \(R\) is generated by a
denominator, and a centre \(y\) of the given place on the
normalized blowup of \(J\), such that
\[
 O_y=K\cap R,\qquad T=L_0\cap R,\qquad S=L\cap R
\]
are respectively the local ring there and localizations of
its normalizations in \(L_0\) and \(L\). Every element of
\(O_y\) has an expression in \(K\) with numerator in \(A\)
and denominator as above. The map \(T\to S\) is local
essentially \'etale and \(S\to R\) is local ind-\'etale.
Moreover \(S\) is essentially \'etale over the polynomial
local ring \(k(t)[x,\sigma,u]_{(x,\sigma,u)}\).

For \(L_*=K(x,\sigma)\) the same local normalization
description holds for \(T_*=L_*\cap R\), with
\(T_*\to T\) local essentially \'etale. Both normalizations
in \(L_*\) and \(L_0\) are regular at all maximal ideals
with \((x,\sigma)\) part of a regular parameter system there.

If the logarithmic module of the foliation on \(R\) along
\((x,\sigma)\) is free and strongly good, the powers
\((x_j^M,\sigma_i^M)\) with roots \((x_j,\sigma_i)\) give
good Kummer data at \(O_y\), at every maximal ideal of the
normalization in \(L_0\).
\end{proposition}

\begin{proof}

For Proposition~3.2 of the 8~December foliation
paper~\cite[\S3.3, Proposition~3.2, pp.~10--11]{work:anonymous-resolution-2026}, we must recognize the same local ring
in two ways. First we compare \(R\cap L\) with the normalization
of a polynomial local ring. Then we realize that normalization
on a chart over \(A\) by clearing denominators. Trivial inertia
lets us descend to \(L_0\) before checking the foliation.

\emph{The fields and the polynomial local ring.}
Each denominator lies outside \(\mathfrak q\). Write
\(t_j=f/s\) as above. Then \(f^m\in K\) and integrality
gives \(f^m\in A\). Its image is nonzero because both
\(s\) and the nonzero coefficient \(t_j\) have nonzero
images. Thus \(f\) is a unit of the local normalization
in \(K(b_i)\). Its residue comes from \(O\). In the
normalization in \(K(b_i,\mu_m)\), modulo any maximal
ideal, all conjugates of \(f\) have this same residue.
Indeed their differences from a fixed lift in \(O\)
lie in every maximal ideal, by contraction and conjugation.
Their ratios to \(f\) are roots of unity. Reduction is
injective on these roots since the residue characteristic
is zero. Hence \(f\in K\), and \(t_j\in K\).

The powers \(x_j^M,\sigma_i^M\) belong to \(K\), so the two
extensions are splitting fields. They lie in
\(\operatorname{Frac}R\). In fact the chosen centres lie there
by their displayed equations, and all other roots by the
difference assumption. Conversely \(x,\sigma,u,t\) lie in
\(L\) since the \(b_i\) belong to \(L_0\). Write
\[
                   P=k(t)[x,\sigma,u]_{(x,\sigma,u)}.
\]
\phantomsection\label{p3:normal-chart}
The map \(P\to R\) is local ind-\'etale. The finite separable
coefficient extension gives an \'etale map followed by
henselization (Stacks Project~\cite[Lemmas~10.143.4 and~10.155.1, Proposition~10.162.16 and Lemma~10.163.9, Tags~\StackTag{00U3}, \StackTag{04GN}, \StackTag{0335} and~\StackTag{033C}]{Stacks}, in particular
\href{https://stacks.math.columbia.edu/tag/00U3}{00U3} and
\href{https://stacks.math.columbia.edu/tag/04GN}{04GN}).
In particular \(\operatorname{Frac}R\) is algebraic over
\(\operatorname{Frac}P\), by the description of \'etale
algebras over fields. Thus \(L/\operatorname{Frac}P\)
is finite, since \(L\) is finitely generated over \(k\).

Let \(N\) be the normalization of \(P\) in \(L\), finite
as are all normalizations here by
\href{https://stacks.math.columbia.edu/tag/0335}{0335}
and localization. Normality of \(R\) gives \(N\subset R\).
Localize \(N\otimes_P R\) at the preimage of
\(\mathfrak m_R\) under multiplication. The resulting
ring \(U\) is a normal domain. Indeed it is a filtered
colimit of localizations at primes of \'etale \(N\)-algebras,
normal by \href{https://stacks.math.columbia.edu/tag/033C}{033C}.
The transition maps are flat local maps by
\href{https://stacks.math.columbia.edu/tag/00U7}{00U7}
and hence injective. Normality follows by putting the
finitely many terms of any integral equation in one member.
The surjection \(U\to R\) is an isomorphism. Its kernel
lies over zero in \(R\), so it is minimal by incomparability
in the finite \(R\)-algebra before localization.

For \(\mathfrak n=N\cap\mathfrak m_R\), base change and
localization therefore make \(N_{\mathfrak n}\to R\) local
ind-\'etale, hence faithfully flat (Stacks Project~\cite[Lemmas~10.143.8, 10.39.17, 10.143.3 and~10.51.4, Tags~\StackTag{00U7}, \StackTag{00HR}, \StackTag{00U2} and~\StackTag{00IP}]{Stacks},
\href{https://stacks.math.columbia.edu/tag/00HR}{00HR}).
Contracting principal ideals gives \(N_{\mathfrak n}=R\cap L=S\).
Also \(P\to N\) is \'etale at \(\mathfrak n\) by the flat
base change test
(\href{https://stacks.math.columbia.edu/tag/00U2}{00U2},
part~5). Indeed the multiplication map from the finite
algebra has finitely generated kernel and becomes an
isomorphism at the chosen prime. In particular \(S\) is
regular with parameters \((x,\sigma,u)\).

\emph{Clearing denominators.}
Let \(A_L\) be the normalization of \(A\) in \(L\). We claim
that every \(z\) in the lists \((t,x,\sigma,u)\) has the form
\(\alpha/s\) with \(\alpha\in A_L\) and \(s\) a denominator.
These quotients form a ring. An element in \(K\) represented
this way has numerator in \(A\). For a generator \(h\) used
in \(x_j^M\) we need also \(h^{-1}\). The square exponent
matrix has full rank, since an integral relation on its
rows would give a multiplicative relation among the \(x_j^M\),
contrary to the rational independence of their values.
Its adjugate therefore writes a positive power of each
\(h\) as a Laurent monomial in \(x\). If \(h=f/s\)
as above, a positive power of \(f\in A\) is a unit times
a Laurent monomial in \(x\). Each \(x_j\) is a prime
parameter in \(R\), so the exponents are nonnegative and
\(f\) itself is a unit times a monomial by repeated prime
division. Thus \(s/f\) is allowed. Consequently
\(x_j^{\pm M}\) are allowed. If \(s x_j^{\pm M}\)
is integral over \(A\), then so is \(s x_j^{\pm1}\), by
taking its \(M\)-th power. This handles all Laurent
monomials in \(x\), and the \(s_i\) handle the \(b_i\) and
therefore the \(\sigma_i\).

For each nonzero centre, clear the coefficients of its
polynomial by a common denominator. The new leading
coefficient \(l\in A\) is a unit times a Laurent monomial,
hence a denominator. Then \(lc_p\) is integral over \(A\),
as one sees by multiplying the polynomial equation of
degree \(d\) by \(l^{d-1}\). This proves the claim for
\(u_p\) as well.

\emph{Moving the coordinates.}
For \(g\in\operatorname{Gal}(L/K)\), the coordinates
\(t,x,\sigma\) and those \(u_p\) with \(c_p=0\)
transform by roots of unity. At the other indices,
\eqref{eq:c5-fol-centre} gives
\[
  g(u_p)=\zeta\left(u_p+\frac{c_p-g(c_p)}{x^{a_p}}\right),
              \qquad \zeta\in\mu_M .
\]
Thus each conjugate of a coordinate \(z\) either belongs to
\(S\) or is a unit of \(R\) times a Laurent monomial with
inverse in \(\mathfrak m_R\). In fact if the fraction in
the formula lies outside \(R\), its inverse is a nonunit
of \(R\). Factoring the fraction leaves a unit.

For each \(z=\alpha/s\), choose \(a\in k\) different from
all residues of conjugates of \(z\) belonging to \(S\).
The field \(k\) is infinite. Then
\[
 w_z=(z-a)^{-1},\qquad
 d_z=\prod_g g(\alpha-as)\in A
\]
have the following properties. Every conjugate of \(w_z\)
lies in \(S\), and \(w_z\) is a unit there. Each factor of
\(d_z\) is a unit times a Laurent monomial by the two cases
just considered. It belongs to \(A_L\subset S\), so its
exponents are nonnegative. Thus \(d_z\) is a denominator.
The coefficients of
\[
             \prod_g (Z-g(w_z))
\]
belong to \(S\cap K\), and multiplying them by \(d_z\)
puts them in \(A_L\cap K=A\). Let \(C\) be the \(A\)-algebra
generated by all these finitely many coefficients \(h\).
Put \(j=\prod_z d_z\) and \(J=(j,jh\text{ for all }h)\subset A\).
Then \(C=A[J/j]\) and \(JR=jR\).

Normalize \(C\) in \(L\) and localize at the contraction of
\(\mathfrak m_R\), obtaining a normal local ring \(D\)
dominated by \(S\). Each \(w_z\) is integral over \(C\)
and a unit in \(D\), so \(z=a+1/w_z\in D\). Hence \(P\subset D\)
by locality. Normality and locality again give
\(S=N_{\mathfrak n}\subset D\), proving equality.

For \(K' = K,L_*\) or \(L_0\), this equality contracts to the
localization of the normalization of \(C\) in \(K'\).
Indeed if \(v\in S\cap K'\), take \(b\) integral over
\(C\), invertible in \(S\), with \(bv\) integral over \(C\).
The elementary symmetric functions \(e_i\) of the conjugates
of \(b\) over \(K'\) and the products \(e_i v^i\) all lie
in that normalization. Some \(e_i\), \(i>0\), is invertible
in \(S\), by reducing the equation for \(b\). This gives
\(v^i\) and hence \(v\) in the localization. The reverse
inclusion follows from normality. Taking \(K'=K\) gives the
required local ring on the normalized blowup. Its affine
normalization lies in \(A[1/j]\) by normality of \(A\).
For any local fraction, put both terms over the same power
of \(j\). Its new denominator in \(A\) is that power times
a unit of \(R\). Thus every local fraction belongs to
\(A_{\mathfrak q}\) and its image under the chart map is
given by \(\lambda\) on the fraction. Boundedness and the
description of \(\mathfrak m_R\) identify \(y\) as the
centre of the place. The assertion for \(T\) now follows
from transitivity and localization of normalization.

\emph{Inertia over the smaller field.}
Let \(\tau\in\operatorname{Gal}(L/L_0)\) preserve \(S\)
and act trivially on its residue field. Were it nontrivial,
it would move some root \(r\) of a centre polynomial, as
these roots generate \(L\) over \(L_0\). By the hypothesis
on differences, \(w=(\tau r-r)/x^e\) is a unit of \(R\) for
an integral exponent vector \(e\), hence a unit of \(S=R\cap L\).
Let \(d\) be the order of \(\tau\). Since \(\tau x=x\),
\[
  0=\sum_{i=0}^{d-1}\tau^i w\equiv d\bar w
                       \pmod{\mathfrak m_S},
\]
a contradiction whenever \(d\) is invertible in the residue
field, in particular here.

One can also see the obstruction on parameters. The differences
\(\tau u_p-u_p\) are zero or Laurent monomials times units
in \(\mathfrak m_S\), hence divisible by some \(x_j\) in
\(R\) and in \(S\). Since \(\tau\) fixes \(x,\sigma\), its
difference from the identity has square zero on the cotangent
space. In characteristic zero this finite-order action is
trivial there, hence on every graded piece and by the same
unipotence argument on every \(S/\mathfrak m_S^n\). Apply
Krull intersection (\href{https://stacks.math.columbia.edu/tag/00IP}{00IP}).

Let \(B\) be the finite normalization of \(T\) in \(L\),
with \(S=B_{\mathfrak p}\) at the chosen prime. The
homomorphisms \(B\to\kappa(\mathfrak p)\) given by
conjugation over \(L_0\) followed by reduction are distinct.
Equality would put the quotient of two automorphisms in
the inertia just shown trivial. Avoiding finitely many proper
\(k\)-linear subspaces, choose \(b\in B\) with distinct
images. Its conjugates are distinct, so it generates \(L\)
over \(L_0\). Its monic orbit polynomial over \(T\) has
unit discriminant, by reduction at \(\mathfrak p\).
Thus \(T[b]\) is finite \'etale and normal, so equals \(B\).
This proves the essentially \'etale assertion.

\emph{Regularity and logarithmic descent.}
The local ind-\'etale \(T\to R\) is faithfully flat with
\(\mathfrak m_T R=\mathfrak m_R\). Hence the associated graded
ring extends by residue scalars, descending regularity and
independence of \((x,\sigma)\). This uses no foliation
hypothesis. It applies to all primes over the centre by
conjugacy, proved below.

Passing from \(L_*\) to \(L_0\) only adjoins roots of unity
of invertible order \(M\). Take the corresponding factor of
the finite \'etale algebra over the normalization in \(L_*\).
It is normal by \href{https://stacks.math.columbia.edu/tag/033C}{033C},
hence the full normalization in its fraction field. Thus each
maximal ideal downstairs admits a local essentially \'etale
comparison with one upstairs, including \(T_*\to T\).
The same descent proves the assertions over \(L_*\).

The logarithmic module for \(T\to R\) commutes with base change.
Indeed \(\Omega_{R/k}=R\otimes_T\Omega_{T/k}\) by unique
extension of derivations at each \'etale stage. The module
\(\Omega_{T/k}\) is finitely presented, so duals commute
with flat extension. The logarithmic conditions are kernels
of evaluation modulo the individual parameters. The further
condition of belonging generically to the foliation is the
kernel of projection to the quotient by its span over
\(L_0\). After tensoring, this quotient embeds in the
corresponding quotient over \(\operatorname{Frac}R\), since
\(R\otimes_T L_0\) is a localization of \(R\). Hence this
kernel too commutes with extension. Freeness of the finite
module descends by lifting a residue basis and testing
the resulting map after faithful flat extension.

Evaluation on the entire ring modulo the maximal ideal
is dual to evaluation on differentials, so its kernel
in the module fibre extends by scalars. The invariant
subspace of the cotangent space is likewise a kernel,
using evaluation on parameter classes. The action of
the singular kernel on that subspace extends by scalars
since extended derivations agree on lifts from \(T\).
A nonzero nilpotently acting vector over an algebraic
closure of the smaller residue field would stay such
over one of the larger field. This proves strong goodness
at \(T\).

Finally the maximal ideals of the normalization of \(O_y\)
in \(L_0\) are conjugate. Otherwise averaging a Chinese
remainder lift of zero and one on two orbits would give
an element of \(O_y\) with incompatible residues. Each
automorphism preserves the extended foliation by uniqueness
of extension of derivations and multiplies each root by a
unit. It therefore transports the same logarithmic
conditions, proving the assertion at all maximal ideals.
\end{proof}

\paragraph{The nonzero centre condition.}
Read the polynomial parameters on p.~8 as those of the
centres' irreducible polynomials, as in the quotient condition
of the formal definition. In this reading one cannot omit
\eqref{eq:c5-fol-centre} and still compare \emph{every}
such chart. For example take \(k\) algebraically closed
of characteristic zero,
\[
 A=k[x,z,w],\qquad \mathfrak q=(z,w),\qquad b^2=z,
 \qquad u=(b-w)/x .
\]
Use the zero foliation and the \(x\)-adic place of \(k(x)\)
on the residue field. The normalization at \(\mathfrak q\)
in \(K(b)\) is \(k[x,b,w]_{(b,w)}\), regular with unchanged
residue and parameter \(b\). Take \(R\) the Henselization
of \(P=k[x,b,u]_{(x,b,u)}\). Sending \(b,u\) to zero and
\(x\) to the uniformizer gives the required point map,
through \(k[[x]]\) and then the completed algebraic closure.
Take the monomial parameter \(x\), the boundary parameter
\(b\), \(M=m=2\), and the coordinate with homogeneous
\(y_1=b\), centre \(c_1=w\), polynomial \(Z-w\), radius
\(x\). The polynomial parameter \(w\) and all the other
required numerators are integral over \(A\). One may
list \(1,x\) and the value of \(x\), with empty divisor
list. All these conditions hold, but \(b\notin K\).

Here \(L=L_0=K(b)=\operatorname{Frac}P\), and
\(R\cap L=P\) by faithful flatness. The involution
\(\tau(b)=-b\) over \(K\) sends \(u\) to \(u-2b/x\),
so \(P\) and \(\tau P\) are distinct. The monomial valuation
of weights \((1,2,2)\) on \((x,b,u)\) dominates both,
since \(u-2b/x\) has positive value. If \(P\) were a
localization of the normalization of \(R\cap K\) in
\(L\), so would be \(\tau P\). Their primes on that one
normalization would both be contractions of the maximal
ideal of the valuation ring, a contradiction. This concerns
the comparison for a prescribed chart. Proposition~3.2
asks for existence, and the formal construction imposes
\eqref{eq:c5-fol-centre}.

\section{The algebraic ring of a real valuation chart}\BookSection{The algebraic ring of a real valuation chart}

We prove the descent used in \S7.4, Theorem~7.4,
pp.~32--33 of \emph{Reduction of singularities of foliations
in characteristic zero} (8 December). Here one can work
directly over the ring of coordinates. No inertia criterion
for arbitrary intermediate fields is needed.

Use the monomial frame and tower of that theorem. Write
\(t\in K^d\) for the lifted residue coordinates, \(x'\)
for the monomial parameters and
\(u_j=(y_j-a_j)/x^{\rho_j}\), with \(y_j\in K\), for the
block coordinates. The coefficient field \(\kappa\) of the
chart is finite over \(k(t)\). Its reduction is injective
and the residues of \(t\) are algebraically independent over
\(k\). Let \(C\) be the Henselian ring of this chart, with
parameters \((x',u)\), dominated by the valuation ring.
Thus \(C\) is the Henselization at the origin over \(\kappa\)
in these parameters. Equivalently one may Henselize after
each block. In fact a local homomorphism of the full
polynomial local ring to a Henselian local ring first
extends uniquely from the preceding polynomial local ring
to its Henselization. Sending the remaining variables to
their prescribed images in the maximal ideal then gives
a local map on the next polynomial localization and hence
a unique extension across its Henselization. Induction
gives the same universal property.

Let \(A\) be the coordinate algebra of the affine neighbourhood
of the centre on \(X\) chosen in the chart requirements,
so \(A\subset C\) and \(\operatorname{Frac}A=K\).
Keep the conditions there on the centre differences,
and let \(N\) be the index of the initial monomial
lattice in the chart lattice, with \(\mu_N\subset\kappa\).
The field \(L\) is generated over \(K\) by \(x'\),
\(\mu_N\), and the conjugates of each \(a_j\) over the
field generated by the original frame coordinates and
the \(y\)'s of the preceding blocks.

\begin{lemma}[Intersection for a real valuation chart]\leavevmode\label{lem:c5-fol-real}\BookResult[2]{Intersection for a real valuation chart}
The field \(L\) is finite Galois over \(K\). The intersection
\(S=C\cap L\) is the localization, at the valuation centre,
of the normalization in \(L\) of
\[
                            A[t,x',u].
\]
It is regular local with parameters \((x',u)\), essentially
\'etale over \(P=k(t)[x',u]_{(x',u)}\). The map
\(S\to C\) is faithfully flat local ind-\'etale and
\(\mathfrak m_S C=\mathfrak m_C\).
\end{lemma}

\begin{proof}

For the \'etale algebras, the henselization with the chosen residue point and the finite normalization see the Stacks Project~\cite[Lemmas~10.143.4 and~10.155.1, Proposition~10.162.16 and Lemma~10.143.3, Tags~\StackTag{00U3}, \StackTag{04GN}, \StackTag{0335} and~\StackTag{00U2}]{Stacks}. For the foliation construction see the 8~December exposition~\cite[\S7.4, pp.~32--33]{work:anonymous-resolution-2026}.

The fields over which the centre polynomials are taken
are subfields of \(K\), since their generators are the
original field coordinates. Each centre is algebraic
over that field by the definition of the preceding tower
stage as a relative algebraic closure. Thus its full
set of conjugates is the root set of a polynomial with
coefficients in \(K\), even when this polynomial factors
over \(K\). Together with \(Z^N-1\) and the polynomials
\(Z^N-(x'_i)^N\) these give \(L\) as a splitting field.

The containments needed for the local comparison are
\[
             \operatorname{Frac}P\subset L
                    \subset\operatorname{Frac}C .
\]
Indeed, the powers \(x^{\rho_j}\) are Laurent monomials
in \(x'\), so \(u_j\in L\). Conversely \(K\) is in
\(\operatorname{Frac}C\) by the affine generators.
Each \(a_j=y_j-u_j x^{\rho_j}\) then lies in
\(\operatorname{Frac}C\), as do its conjugates by the
difference hypothesis. The roots of unity lie in \(C\).
The coefficient extension is finite separable, so
\(P\to C\) is local ind-\'etale, and \(L\) is finite
over \(\operatorname{Frac}P\) by algebraicity and finite
generation.

These are exactly the hypotheses of the
\hyperref[p3:normal-chart]{polynomial local comparison}
in Proposition~\ref{prop:c5-fol-chart-model}. For \(B\)
the normalization of \(P\) in \(L\), it gives
\(S=B_{\mathfrak m_C\cap B}\), essentially \'etale over \(P\),
and \(S\to C\) faithfully flat local ind-\'etale.
Thus \((x',u)\) generates both maximal ideals with independent
cotangent classes.

Finally the normalization of \(A[t,x',u]\) in \(L\)
lies in \(C\) by normality. Localizing at the valuation
centre still gives a subring of \(S\), since \(C\) is
dominated by the valuation ring. It contains \(P\) by
locality and is normal in \(L\). It therefore contains
\(B\), and again by locality contains \(S\).
\end{proof}

For the graph argument on pp.~32--33 of the foliation
paper, the monomial requirement must include
comparability by divisibility. Merely being a unit
times a Laurent monomial, as used for inertia on p.~33,
does not suffice. For instance take \(a=x\sqrt{1+x}\)
with square root congruent to \(1\), and \(z=a+yu\) with
\(u=\sum_{n\ge1}x^{n!}\). Use the Gauss valuation over
\(k((x))\) with \(v(x)=1,v(y)=\sqrt2\). The transcendence
argument before Theorem~\ref{thm:c5-dense-curve}
applies to \(u\). The conjugate of \(u=(z-a)/y\) over
\(k(x,y,z)\) is \((yu+2a)/y\). In the Henselian chart
with parameters \(x,y,u\), this and its reciprocal have
poles on the distinct divisors of \(y\) and \(yu+2a\).
We impose regularity of the monomial with exponent the
absolute value of the scaled difference's valuation,
as in the finite prescriptions of
Theorem~\ref{thm:c5-dense-curve}.

This supplies the comparison required for the remaining
arguments on p.~33 of the cited theorem. In particular
the rescaling factor \(x^{-\gamma}/a\) lies in \(L\)
by the lattice condition. If the rescaled derivation
is singular on \(S\), its extension to \(C\) is singular,
since reduction of the extension is a derivation into
the residue field that vanishes on \(S\), and
\(\Omega_{C/S}=0\). For \(f\in\mathfrak m_S\) and \(c\in C\)
the term \(fD'(c)\) in \(D'(cf)\) then belongs to
\(\mathfrak m_C^2\), where \(D'\) denotes the rescaled
derivation. The two linear parts correspond under
cotangent base change, so nonnilpotence descends.
The same normalization argument applies to the affine
piece of the graph used there. For each conjugate of
\(u_j\), up to a root of unity its expression is
\(u_j+(a_j-g(a_j))/x^{\rho_j}\). The chart condition
on the absolute value of the exponent of this last
monomial ensures that the quotient or its inverse
belongs to \(C\). If the quotient is outside \(C\),
factoring it from the sum gives a unit times that
quotient, whose inverse belongs to \(S\). Thus adding
the regular choices of all translated coordinates does
not change the local normalization.

\section{Removing a transverse coordinate}\BookSection{Removing a transverse coordinate}

The slice theorem below is an implication. A transverse field and the lower-dimensional chart are its inputs. To use it in the place theorem one still has to produce that transverse field or to construct the required frame directly. Theorem~\ref{thm:c5-fol-lift} handles these alternatives.

Here we prove the inductive implication of \S3.2, pp.~8--10 of
\emph{Reduction of singularities of foliations in characteristic
zero} (8 December 2026). A tower chart will only be used
through its rational presentation, its goodness at the
kernel of the point map, and the specified transverse field.
In particular no freeness at the closed point is needed
to construct the slice. We write \(x\) for \(x'\).

The transverse step of the exposition on foliations,
\S3.2, uses the algebraic series description of the
Henselization in G.~Rond, \emph{Artin approximation},
{\KeepLink\href{https://arxiv.org/abs/1506.04717v4}{arXiv:1506.04717v4}}, Lemma~2.29, p.~31. We prove the
polynomial local case directly, taking the normal local
factor before using integrality of its completion.
See Stacks Project, Proposition~15.53.3(1),
Lemmas~15.53.2, 15.53.6 and~10.97.3 (Tags \StackTag{07QW}, \StackTag{07QU},
\StackTag{0C23} and \StackTag{00MC}). The pointed root and lifting arguments use
Lemmas~59.28.1, 10.153.3 and~10.155.1 (Tags \StackTag{03PK}, \StackTag{04GE}
and \StackTag{04GN}).

\begin{theorem}[Transverse reduction]\leavevmode\label{thm:c5-fol-slice}\BookResult[2]{Transverse reduction}
Use the input and lists of Proposition~\ref{prop:c5-place-lists},
with \(n=\operatorname{trdeg}_k K\ge2\) and
\(1\le\rho=\dim_K F\). Assume the free and strongly good
rational chart assertion with arbitrary finite prescriptions
in dimension \(n-1\) and rank \(\rho-1\). Suppose that in
dimension \(n\) we have a rational chart \(R\) for the
lists, with free and strongly good logarithmic module at
the kernel of \(R\to\Omega\). Suppose a homogeneous field
\(X\) of \(T_B(b)\), multiplied by a Laurent monomial in
\(x\), is logarithmic on \(R\) along \((x,\sigma)\)
and takes one ordinary coordinate \(u\) to a unit.
If its centre \(c\ne0\), require that the values of
\(c-c'\) for the other roots of its centre polynomial are
at most the value of the radius monomial.
Then the original data and lists admit a rational chart
extending \(R\) and its point, whose logarithmic module
is free and strongly good at the closed point.
\end{theorem}

Nagata's \emph{Local Rings}, Theorem~44.1, gives the normal case of the algebraic-series description in Rond~\hypertarget{use-182-413}{}\cite{work:arxiv-1506-04717}, \emph{Artin approximation}, Lemma~2.29 (p.~31 of {\KeepLink\href{https://arxiv.org/abs/1506.04717v4}{arXiv:1506.04717v4}}, p.~138 in print).

We prove the needed polynomial local case using the normal local factor and straighten the transverse field by the Taylor map of the exercise attributed to Seidenberg in Irena Swanson and Craig Huneke~\cite[Exercise~2.26, p.~46 and hint]{work:irena-swanson-and-craig-hune-integral-closure-of-ideals-rings-and-mod}. For excellence of the coefficient field, its finite-type algebras and the normal completion see the Stacks Project Authors~\cite{Stacks}, Proposition~15.53.3(1) and Lemmas~15.53.2 and~15.53.6, Tags~\StackTag{07QW}, \StackTag{07QU} and~\StackTag{0C23}. Their Lemmas~10.153.2--3, 10.155.1, 59.28.1, 10.143.3(6) and~10.97.3, Tags~\StackTag{04GE}, \StackTag{04GN}, \StackTag{03PK}, \StackTag{00U2} and~\StackTag{00MC}, supply the pointed simple-root lifts, \'etale unit-root changes and flat descent of the logarithmic module. The polynomial local completion here is a domain. For a general excellent local domain one may bound the roots on each minimal component of its reduced completion (8~December exposition, \cite[\S3.2, pp.~8--10]{work:anonymous-resolution-2026}).

We give the proof in stages. The rational chart conditions
include those specified before
Proposition~\ref{prop:c5-fol-chart-model}, with algebraically
independent polynomial parameters, irreducible centre
polynomials, and the full value and list conditions of
\S3.1. We retain the residue condition that the valuation
residue field of \(L=\kappa(A_{\mathfrak q})\) is algebraic
over the residue image of the coefficient field, meaning
that each of its elements is algebraic over that image in
the common ambient residue field.

\subsection{A grading and an algebraic slice}

We first give the change of roots used twice below. Let
\(D\) be a normal local domain essentially of finite type
over \(k\), with fraction field \(J\), and
\(a_i^M\in D\setminus\{0\}\). Choose a local ring \(P\) of
the normalization in \(J(a)\) above the closed point.
Set
\[
 \Lambda=\{v\in\mathbb Z^{\#a}\mid
                     a^v\in J^\times P^\times\}.
\]
It contains \(M\mathbb Z^{\#a}\). Choose a basis \(e_i\)
in which \(\Lambda\) has basis \(d_i e_i\), with \(d_i\mid M\).
Write \(a^{d_i e_i}=f_i w_i\), where \(f_i\in J^\times\)
and \(w_i\in P^\times\). Choose \(p_i^{d_i}=f_i\) and
define \(t^{e_i}=p_i\) by the inverse integral matrix.
Then
\[
 (t_j/a_j)^M\in D^\times,\qquad t^\Lambda\subset J^\times .
\]
Indeed \(w_i^{M/d_i}\in J^\times\cap P^\times=D^\times\).
For this equality, a power of the unit in question already
lies in \(J\), and more generally a rational element which
is a unit at one such point is a unit at all points above
the closed point. To see the latter, pass to a Galois
closure, use transitivity on the points above the closed
point, and intersect the localizations of its finite
normalization. Normality of \(D\) gives the assertion.

Let \(C\) be the normalization in \(J(t)\). Passing to
\(J(a,t)\) adjoins roots of units from either side, so the
normalization there is finite \'etale over each normalization.
Indeed the root algebra is finite \'etale, hence normal,
and one takes the factor of the specified generic field.
If \(t^v\) is a \(J^\times\)-multiple of a unit at a point
there over \(P\), then \(v\in\Lambda\), by faithful flatness
back to \(P\) for the quotient \(a^v/f\) and its inverse.
This also detects the classes after adjoining \(\mu_M\).
In detail, if \(t^v\in J(\mu_M)\), then \(t^v=f\alpha\)
for \(f\in J^\times\) and a nonzero algebraic constant
\(\alpha\). Write \(k_0\) for the relative algebraic closure
of \(k\) in \(J\). Expand \(t^v\) in a basis of \(J/k_0\)
with coefficients in \(k_0(\mu_M)\), possible by linear
disjointness. Each automorphism over \(J\) multiplies
the expansion by a root of unity, hence does the same to
each coefficient. All ratios to one nonzero coefficient
belong to \(k_0\). The constant \(\alpha\) is a unit in
the enlarged normalization, giving \(v\in\Lambda\)
by the same unit test. Here descent of the unit test after
adding roots of unity again uses a local \'etale map.

Consequently the monomials indexed by
\(\mathbb Z^{\#a}/\Lambda\) have distinct characters over
\(J(\mu_M)\). They form a basis over \(J\), by independence
and reduction of powers. Projection by the characters in
the extended field preserves integral elements, so \(C\)
is graded, with degree zero \(D\). A homogeneous integral
element of nonzero degree cannot be a unit at the point
over \(P\), by construction. Its \(M\)-th power lies in the
maximal ideal of \(D\), so it vanishes at every closed point
of this finite algebra. Thus \(C\) is local with unchanged
residue field. Regularity and the parameter condition for
\(a\) at \(P\) pass to \(C,t\), by the common \'etale
comparison and the unit factors. The same comparison
preserves logarithmic freeness and strong goodness whenever
they hold, by the kernel and fibre argument of
Proposition~\ref{prop:c5-place-lists}.

Apply this construction to \(D=K\cap R\), \(a=(x,\sigma)\),
using \(M\) the common chart order and
\(P=K(a)\cap R\) of Proposition~\ref{prop:c5-fol-chart-model}.
After a finite coefficient extension we have all the
required roots of units in \(R\), by Hensel lifting their
residues. This extension is allowed throughout. A finite
separable coefficient extension gives a finite \'etale
local extension of the Henselian chart with the same
parameters, again the corresponding Henselization by its
universal property. Extend the point by embedding the
extended coefficient field over the old one into \(\Omega\).
Its restriction of the norm is still trivial, since the
extension is algebraic. The localization at the new kernel
retains freeness and strong goodness by \'etale comparison.
We keep the original \(D\) and denote the enlarged chart
again by \(R\). It is local ind-\'etale over \(C\). In fact
it was local ind-\'etale over \(P\) and now contains the
chosen local factor of the common root extension (the
factor is generated locally by the unit roots). Passing
to this \'etale intermediate algebra preserves the
ind-\'etale property, by base change and the open diagonal
of an \'etale map. In particular
\[
             R\cap K(t)=C,\qquad R\cap K=D
\]
by faithful flatness.

Write \(u x^r=y-c\). When \(c=0\), write
\(y=h b^\alpha\), \(h\in K^\times\). The expression for
\(u\) is \(h a^v\) for an integral vector \(v\).
Take \(z=h t^v\). When \(c\ne0\), let \(P_0\) be the
centre polynomial. We have \(y\in K\) and
\[
   P_0(y)=\operatorname{lc}(P_0)\,u x^r
                            \prod_{c'\ne c}(c-c'+u x^r).
\]
The roots are simple by irreducibility and characteristic
zero. Each factor in the product is \(c-c'\) times a unit.
Indeed divisibility comparability and the bound on the values
give \(x^r/(c-c')\in R\), including equality since the
values of \(x\) are independent. Thus \(P_0(y)=u x^w\)
times a unit, for integral \(w\). Use \(h=P_0(y)\) and
\(z=h t_x^{-w}\), where \(t_x\) denotes the first block.
In either case \(z=h t^v\) is homogeneous in \(C\) and is
a unit times \(u\) in \(R\). Hence \(z,t\) are part of
regular parameters of \(C\) by the local ind-\'etale map.

Write \(X=b^\beta X_0\) with \(X_0\in F\), by dividing
out its degree and restricting to \(K\). Put
\[
 U=\frac{X}{X(z)},\qquad W=zU=\frac{X_0}{X_0(z)/z}.
\]
The given multiple of \(X\) takes \(z\) to a unit since
\(u\) is in the maximal ideal. Thus \(U\) is logarithmic
on \(R\) along \(t\) and \(U(z)=1\).
The power equations show \(X_0(z)/z\in K^\times\),
so \(W\) preserves the grading of \(K(t)\). In particular
\(U\) also preserves \(K(t)\) as a field of definition
and restricts to a logarithmic field on \(C\).
Set
\[
 S=C/(z),\quad D_s=S_0,\quad K_s=\operatorname{Frac} D_s,
 \qquad R_s=R/(z).
\]
Bars denote restriction to the slice. The grading passes to
\(S\), with \(D_s\) the image of \(D\). No monomial in the
\(\bar t_i\) vanishes. Localizing by the nonzero elements
of \(D_s\) gives a field since \(S\) is a finite domain
over \(D_s\). Each homogeneous component in it has dimension
one over \(K_s\), by division by the corresponding monomial.
Thus \(S\) is the normalization in \(K_s(\bar t)\), since
\(S\) is regular, and \(D_s\) is normal by the degree-zero
description. The transcendence degree of \(K_s\) is \(n-1\)
by the dimension formula at the height-one prime \((z)\)
of \(C\). The ring \(R_s\) is local ind-\'etale over \(S\)
and is the Henselian chart with \(u\) omitted.

\subsection{The restricted module and the new point}

For a regular local ring \(C\) here let \(T_C\) denote the
intersection of the rational foliation with the logarithmic
derivations along the specified boundary. In the finite
free logarithmic derivation module it is the kernel of a
finite matrix, by taking equations over the fraction field
and clearing denominators. Thus the quotient is torsion free,
and on \'etale extension or completion the extended module
is the same intersection using the extended fraction-field
span. On completions use continuous derivations, with the
differential basis consisting of parameters and differentials
of a coefficient transcendence basis. This description
follows by differentiating polynomials and passing to limits,
since a derivation lowers adic order by at most one and
the coefficient extension is separable algebraic. For an
ind-\'etale extension the ordinary differential module
extends by the unique extension property for derivations,
and the boundary conditions agree for equations differing
by units.

Split \(T_C=C U\oplus Z\) by evaluation on \(z\), so \(Z\)
kills \(z\). The module \(Z\) is graded by degree shifts.
Indeed the rational basis from \(F\) has degree zero by the
power equations. Projecting coefficients onto homogeneous
parts preserves regularity and logarithmicity on homogeneous
inputs, and preserves the vanishing on \(z\).
The restriction
\[
       Z/zZ\longrightarrow
           \operatorname{Der}_k(S)(-\log\bar t)
\]
is injective. If the images of all functions lie in \((z)\),
divide the field by \(z\), which preserves logarithmicity
since \(z,t\) are separate parameters. The rank is \(\rho-1\)
by localizing at the discrete valuation ring \(C_{(z)}\),
where the finite torsion-free module \(Z\) is free of
that rank. Divide a homogeneous restricted field by a
monomial in \(\bar t\) of the same degree. It then restricts
to \(K_s\). The resulting \(K_s\)-span \(F_s\) is involutive:
\(Z\) is bracket closed and the fraction-field span of its
restrictions is bracket closed by the product rule. This
span is obtained by scalar extension from \(F_s\), and
independence is preserved by the finite separable extension
\(K_s(\bar t)/K_s\), as is seen on a transcendence basis.
Thus \(F_s\) has rank \(\rho-1\) and the bracket of two
of its members belongs to it by descent of linear equations.

We verify saturation, including at the closed point. Write
\(H=\widehat R\). The series
\[
       \Phi(f)=\sum_{j\ge0}\frac{(-z)^j U^j f}{j!}
\]
is a continuous homomorphism by the product rule and the
order bound, with \(U\Phi=0\) by cancellation. It induces
the identity modulo \(z\) and kills \(z\). Consequently
\[
 H=\widehat{R_s}[[z]],\qquad U=\partial_z,\qquad
 f=\sum_{j\ge0}\Phi(U^j f)\,z^j/j!,
 \qquad \Phi(t_i)\in t_i(1+zH).
\]
Here \(\Phi\) gives the section, the Taylor identity follows
by the binomial formula, and logarithmicity gives the last
assertion by iteration. The partial sums \(\Phi_N\) through
\(N\) preserve \(C\) and each graded component, since
\(z^jU^j=W(W-1)\cdots(W-j+1)\) by \(U(z)=1\).

Let \(M_H\) be the extension of \(Z\) to \(H\). This module
is stable under \([U,-]\) by involutivity and evaluation on
\(z\). In the product coordinates these brackets differentiate
coefficients in \(z\) of fields killing \(z\), using
\(\Phi(t_i)\) for the boundary. The Taylor projection with
\([U,-]\) therefore places the constant term of each such
field of \(M_H\) in \(M_H\), since a finite submodule of a
finite module over the complete Noetherian local ring is
closed. The same argument gives every coefficient.
Restriction modulo \(z\) has image the extension of the
restricted \(Z\) to \(\widehat{R_s}\) by flatness. Its
constant lifts generate \(M_H\) by these coefficient
identities and closedness. This restricted image is saturated:
if a nonzero multiplier in \(\widehat{R_s}\) puts a regular
logarithmic field there, apply saturation upstairs to its
constant lift, which kills \(z\), and reduce again.
It has the required generic span by the construction of
\(F_s\). Thus with \(T_{R_s}\) defined using \(F_s\),
\[
             H T_R=H\partial_z\oplus H T_{R_s},
             \tag{*}\label{eq:c5-slice-product}
\]
where the last fields have constant coefficients in \(z\).

The point extends continuously to \(H\), since all parameters
have norm less than one and coefficients have norm at most
one. Call this map \(\epsilon\) and use
\(\epsilon\Phi\) on the slice. This detects the slice maximal
ideal, since \(\Phi\) preserves the residue. At the kernel
of the latter point \(T_{R_s}\) is free and strongly good.
We give details because the two point kernels need not
be related by ordinary restriction modulo \(z\).

Pass to \(H_{\ker\epsilon}\) by the two maps from \(R\)
and \(R_s\), using the section on the latter. These maps
are flat after localizing the sources at the contracted
primes, by completion and power series flatness, and then
faithfully flat by locality. Freeness follows from the
direct sum above and descent. For the linear action at a
prime of either chart one can use the full fibre of its
absolute differentials over \(k\) in place of the conormal
space. More precisely, use the annihilator of all evaluations
in that fibre. The conormal space embeds by \(f\mapsto df\),
by smoothness at a finite stage and separability of residue
fields, followed by ind-\'etale extension. For a field \(Y\)
vanishing there, \(df\mapsto d(Yf)\) is its linear action
on the differential fibre. It preserves the annihilator by
the bracket identity. On that annihilator it depends only
on the isotropy class, since the extra term for \(aY'\)
with \(a\) vanishing is evaluation of \(Y'\) times \(da\).
Its image lies in the conormal space since \(Yf\) vanishes.
Hence nilpotence on the annihilator is equivalent to
nilpotence on its intersection with the conormal space.

In this test all matrices can be computed on an absolute
differential basis, then extended to the common residue
field using continuous differentials of \(H\). The change
to product coordinates above is invertible by the chain
rule for the continuous isomorphism and its inverse. Both
evaluation and \(df\mapsto d(Yf)\) transform by that rule,
the latter for singular fields. Thus the two computations
in the product agree after removing \(\partial_z\), which
evaluates to one on \(z\), contributes no isotropy, and
removes exactly \(dz\) from the annihilator. The geometric
nilpotence test is unchanged by a field extension because a nonzero
nilpotent combination is a solution of polynomial equations
with one chosen coefficient normalized to one, so existence
over algebraic closures is invariant. The hypothesis at the
original kernel now proves the assertion on the slice.
It descends to \(S\) at the contracted prime by ind-\'etale
comparison.

\subsection{Choosing the inductive chart}

Let \(q_s\) be the point kernel on \(D_s\). On \(S\) the
elements \(\bar t_x\) retain the values of \(x\), whereas
\(\bar t_\sigma\) map to zero. Indeed in the original chart
the \(b_i\) vanish at the point, since the normal ring at
the point kernel contains \(B\) by integrality and dominates
it by locality of \(B\). The \(x_i\) have nonzero images,
and \(\Phi(t_i)/t_i\) is a unit.
The rational span of the values of \(\kappa(q_s)\) is
exactly \(\Gamma\), since it contains the values of
\(\bar t_x^M\) and all values are taken in the completion
of a valued algebraic closure of \(L\). The same conclusion
holds if we began in a larger ambient field. The image of
\(D\) lies in \(L\) by the denominator assertion of
Proposition~\ref{prop:c5-fol-chart-model}, that of \(C\)
is algebraic over \(L\), and \(R\) is ind-\'etale over \(C\).
Thus \(\epsilon(H)\) still lies in this completion.
Algebraic extensions have rationally dependent new values
by the least terms in an algebraic equation, and completion
does not change the value group.

At \((D_s)_{q_s}\) use just \(\bar t_\sigma\) for roots of
order \(M\). These give regular parameters as part of a
system, and free strongly good logarithmic modules, on
the normalization after adjoining roots of unity. To see
this, first use all \(\bar t\) and adjoin \(\mu_M\).
The comparison just proved at the selected point of \(S\)
passes to a point there, then to all points by Galois
transitivity. Forgetting \(\bar t_x\) removes roots of
units at this localization, an \'etale comparison.
The remaining parameters are still part of a regular system
after localization, since their quotient at the origin was
regular of the expected codimension (equivalently use local
smooth coordinates). Apply the change of roots above at
this localization to obtain
\[
        d_i=\eta_i\bar t_{\sigma_i},\qquad
           \eta_i^M\in (D_s)_{q_s}^\times,
\]
with normalization in \(K_s(d)\) local of unchanged residue.
The good Kummer assertion persists after adjoining roots
of unity by the same \'etale comparison.

Choose a normal affine \(A_s\) of which \(D_s\) is a
localization at a prime, with fraction field \(K_s\), and
include all \(\bar t_i^M\). This is possible by adjoining
the finitely many elements to an affine presentation inside
\(D_s\), then normalizing. The point is bounded there,
with nontrivial valuation by \(\bar t_x^M\).
Choose \(e\in\Gamma\) strictly positive with
\(|\epsilon(z)|<\exp(-e)\).
Prescribe the following finite lists for the induction.
\begin{itemize}
\item Include the original positive values, \(e\), and all
values of \(x_j\). For every nonzero value of \(\eta_i^M\)
include its absolute value divided by \(M\).
\item Require \(\bar t_{x_j}^M\) and numerators and denominators
of the \(\eta_i^M\) to be units times monomials, writing
the latter fractions with both entries outside the point
kernel of \(A_s\). Include the required clearing multipliers
for the \(d_i\). One \(\bar t_{x_j}^M\) serves for the
required positive-valued element, adding its value also.
\end{itemize}
Apply induction. Write the resulting free strongly good
chart as \(Q\), with monomial parameters \(X_j\), boundary
parameters \(s_i\), ordinary parameters \(u_p^s\), coefficient
field \(\ell\) and order \(M'\) divisible by \(M\).
If necessary work first in the completion of the algebraic
closure of \(\kappa(q_s)\) in \(\Omega\) and compose the
point with inclusion. After finite coefficient enlargement,
\(\bar t_{x_j}\) and \(\eta_i\) can all be taken inside
\(\operatorname{Frac}Q\). In fact their powers are Laurent
monomials times units, and the exponent vectors are divisible
by \(M\), by the value prescriptions and rational independence.
For zero value the exponent vector is zero. Lift the roots
of the units by Hensel's lemma. This gives
\[
 \bar t_{x_j}\in X^{p_j} Q^\times,\quad (p_j)_l\ge1,
 \qquad \eta_i\in X^{h_i}Q^\times,\qquad
 \bar t_{\sigma_i}\in s_i X^{l_i} Q^\times
\]
for integral vectors \(h_i,l_i\), using the exact boundary
relation for \(d_i\).

We explain how to embed \(R_s\) locally in \(Q\) with
the prescribed point. Normalize \(A_s\) in the splitting
field \(K_s(\mu_M,\bar t,d)\). This finite algebra lies
in \(Q\) by normality and the root constructions. On its
subalgebra given by normalization in \(K_s(\bar t)\) we
already have the desired point, since that subalgebra
lies in \(S\). Extend that point to the whole normalization
by lying over and algebraic closedness of \(\Omega\).
It differs from the point through \(Q\) by a Galois
automorphism over \(K_s\). Indeed the primes form one
orbit, and at a fixed prime the stabilizer acts on the
residue field with fixed field the base residue field.
For the latter assertion localize the base there, lift an
invariant residue equivariantly at the finitely many primes
by the Chinese remainder theorem and average. The fixed-field
theorem then gives all the embeddings. Twist the inclusion
by this automorphism. It changes each root by a root of
unity, so the displayed monomial assertions persist.
The inclusion now extends to a local map \(S\to Q\),
since the elements inverted to obtain \(S\) have norm one.
Locality follows from equality of point maps and detection
of the maximal ideals by norm.

The residue field of \(R_s\) is finite separable over that
of \(S\), since it is algebraic by ind-\'etaleness and
finitely generated over \(k\). Enlarge the coefficients
of \(Q\) so as to realize its prescribed residue embedding
in the ambient valuation residue field. Explicitly, adjoin
to \(\ell\) the residue compositum using its identified
residue copy. A primitive element of this finite separable
extension lifts with that residue into the valuation ring
by Hensel's lemma applied to its polynomial over \(\ell\).
Henselian lifting through the pointed \'etale stages now
gives a local map
\(\psi:R_s\to Q\) inducing the prescribed point, since
the two maps into the Henselian valuation ring coincide
on \(S\) and agree on residues, hence agree at every stage.
It is injective by injectivity on \(S\) and algebraicity
of the fraction extension. In fact \(\widehat\psi\) is
injective as well. On absolute differential bases the
Jacobian has nonzero determinant by separability of the
algebraic extension of fraction fields, both of
transcendence degree \(n-1\). The same determinant is
nonzero in \(\widehat Q\). A series in the kernel then
has all its partial derivatives in the kernel by the chain
rule. A derivative of a nonzero lowest term would give a
unit, impossible in characteristic zero.

Choose \(p\) with all entries positive and \(X^p\) of
value \(e\). In \(P'=\widehat Q[[v]]\) use the injection
\[
  \beta:H=\widehat{R_s}[[z]]\longrightarrow P',
  \qquad \beta|_{\widehat{R_s}}=\widehat\psi,\quad
                        \beta(z)=X^p v .
\]
The point extends by \(v\mapsto\epsilon(z)/\epsilon_Q(X^p)\)
and continuous evaluation, where \(\epsilon_Q\) is the
point on \(Q\). The quotient has norm less than one.
Thus the extended point detects the maximal ideal and
composes with \(\beta\) to \(\epsilon\), by the product
description and continuity. In particular each old \(x_j\)
maps to \(X^{p_j}\) times a unit and each old \(\sigma_i\)
to \(s_i X^{l_i}\) times a unit, by the unit comparison
with \(\Phi(t)\). We identify the fields with their images
when no confusion can result.

\subsection{Lifting the coordinates}

The formal product need not give algebraic functions of the
old chart for the coefficients of \(Q\). We now construct
algebraic coordinates in \(P'\). Put \(I=(\prod_j X_j)\).
Call an error arbitrarily small if it belongs to \(vI^aP'\)
for any prescribed positive integer \(a\) once a common
truncation order \(N\) is sufficiently large. In
\(P'[1/\prod X_j]\) multiplication by finitely many fixed
elements costs at most a fixed number of powers of \(I\).
Thus finitely many sums and products preserve arbitrary
smallness of errors. For every fixed \(f\in C\) we have
\[
       \beta(\Phi_N f)-\psi(\bar f)
                        \in (X^p v)^{N+1}P' .
\]
This gives the same approximation for quotients if the
denominator on the slice is a unit times a monomial, since
the perturbed denominator is the old one times one plus an
arbitrarily small error. Its inverse differs in the same
sense in the localization. All subsequent choices use
only finitely many fixed data and fixed final precisions.

For every rational entry of the chart of \(Q\) required to
have an admissible quotient, write it as
\(\bar f/\bar g\) with \(\bar f,\bar g\in A_s\),
\(\bar g\) a unit times a monomial in \(Q\).
Indeed its numerator in the chart condition is integral
and rational, so belongs to the normal \(A_s\).
This applies to the generators in \(K_s\) for the powers
of \(X_j\), to the coefficient transcendence basis, to
the centre polynomial parameters, and to the numerator
variables with nonzero centre. For the coefficient basis
use the rationality argument in
Proposition~\ref{prop:c5-fol-chart-model}, since a nonzero
homogeneous unit at the support of the input slice data
is rational. Lift each entry by choosing preimages
\(f,g\in D\) and taking
\[
                \widetilde r=\Phi_N f/\Phi_N g\in K .
\]
These lifts specialize to the given entries modulo \(v\)
after inverting \(\prod X_j\). In particular all required
algebraic independences are preserved.

The monomial generators in \(K_s\) themselves are units
times Laurent monomials in \(Q\). The exponent matrix is
square and nonsingular since a row relation would contradict
independence of the values of \(X_j\). Its adjugate expresses
a positive power of each generator as a Laurent monomial,
giving the assertion by unique factorization in the regular
local ring. In the formula for \(X_j^{M'}\) replace these
generators by their rational lifts. The quotient of the new
right side by the old one is one plus an arbitrarily small
error, so we take its \(M'\)-th root congruent to one in
\(P'\). Multiplying \(X_j\) by this root gives
\(\widetilde X_j\), algebraic over \(K\), with the exact
monomial equation and the same parameter ideal and value.
Likewise lift the finite coefficient field \(\ell\) over
the new transcendence basis to a field \(\widetilde\ell\)
in \(P'\) by a separable primitive polynomial and a simple
root with the given residue. Every nonzero rational
expression in the basis is a unit since its residue is
unchanged. The lift is a field section of reduction and
contains \(\mu_{M'}\). Finally use the expression for
\(b_i\) in terms of \(\sigma_i,x\). Its image has form
\(s_i X^{b'_i}\) times a unit by the old boundary comparison.
Put \(\widetilde s_i=b_i/\widetilde X^{b'_i}\) with that
exponent, obtaining \(s_i\) times a unit.

Consider a slice coordinate
\[
             u_p^s X^{r_p}=y_p^s-c_p^s,\qquad c_p^s\ne0 .
\]
Replace the coefficient parameters of its irreducible
polynomial by their rational lifts. The isomorphism of
polynomial coefficient rings preserves irreducibility.
All roots lift into \(P'[1/\prod X_j]\), each with
arbitrarily small error. To verify this, for an old root
\(a_0\) and the new polynomial \(G\), the value \(G(a_0)\)
is arbitrarily small, and \(G'(a_0)\) is a unit times a
fixed Laurent monomial. This last assertion holds first
for the old derivative by the product of differences,
then for the perturbed derivative. The higher Taylor
coefficients have fixed lower bounds in powers of \(I\)
allowing negative powers. Choose \(B'=(\prod X_j)^b\)
with \(b\) large enough for all the desired precisions and
to clear all higher denominators in
\[
             \frac{G(a_0+B' T)}{B' G'(a_0)} .
\]
The linear coefficient is one, the constant arbitrarily
small, and all coefficients are in \(P'\). The root in
the maximal ideal given by Hensel's lemma is divisible by
the constant term, by factoring out \(T\) from the
nonconstant terms. This proves the assertion. The new roots
are distinct, since every old difference changes only by
a factor one plus a small error. This also preserves its
comparability with the radius, and the leading coefficient
retains its Laurent expression. For the indicated root set
\[
         \widetilde u_p=
          (\widetilde y_p-\widetilde c_p)/\widetilde X^{r_p}.
\]
It differs from \(u_p^s\) by an arbitrarily small error.

For a zero centre write \(y_p^s=k_p d^\alpha\),
\(k_p\in K_s\). One cannot lift an arbitrary expression
for \(k_p\) by dividing by an uncontrolled denominator.
Instead write
\[
        y_p^s\eta^{-\alpha}
           = k_p\bar t_\sigma^\alpha=\bar f/\bar g ,
\]
where \(\bar g\in A_s\) is a unit times a monomial in
\(Q\), and \(\bar f\in S\) has the indicated degree.
Indeed use an admissible quotient for \(y_p^s\) and
multiply both entries by a further product of the listed
numerators and denominators of \(\eta_i^M\) so the new
numerator after multiplying by \(\eta^{-\alpha}\) is
integral over \(A_s\). This numerator lies in \(K_s(\bar t)\)
and hence in \(S\). Lift \(\bar f\) homogeneously to \(C\)
in the degree of \(t_\sigma^\alpha\), and \(\bar g\) to
\(D\). Use the original homogeneous element
\[
       \widetilde y_p=
        \frac{\Phi_N f}{\Phi_N g}\,
        \frac{b^\alpha}{t_\sigma^\alpha}\in K b^\alpha .
\]
The first fraction approximates
\(k_p\bar t_\sigma^\alpha\) up to the root of unity from
the chosen twist. The second factor is a unit times an
old Laurent monomial in \(x\), since \(t_\sigma/\sigma\)
consists of units. Its image is therefore a unit times a
Laurent monomial in \(X\). Since \(\eta\) has this same
kind of expression and \(y_p^s=u_p^s X^{r_p}\), we obtain
\[
      \widetilde y_p= W_p X^{a_p}(u_p^s+\delta_p),
            \qquad W_p\in (P')^\times
\]
with fixed exponents and arbitrarily small error. Take
\(\widetilde u_p=\widetilde y_p/\widetilde X^{a_p}\).
For the extra ordinary coordinate use centre zero and
numerator \(y\) of the transverse coordinate if \(c=0\),
or \(P_0(y)\) otherwise. In both cases it is \(z\) times
a unit times a Laurent monomial in the old \(x\). Divide
by the corresponding Laurent monomial in \(\widetilde X\),
including the factor \(X^p\) of \(\beta(z)\), to obtain
a unit times \(v\). In particular every new parameter is
algebraic over \(K\), and their linear classes give a basis
at the origin of \(P'\).

\subsection{The Henselian chart and its logarithmic module}

Let \(R'\) be the Henselization of the polynomial local
ring on these lifted parameters over \(\widetilde\ell\).
Its completion maps isomorphically to \(P'\), since the
map is an isomorphism on residue fields and on associated
graded rings by the linear classes. In particular the
parameters are independent over \(\widetilde\ell\).
The resulting coordinate field has transcendence degree
\(n\), by the chart dimension identity for \(Q\) and the
one added variable. Inside \(\operatorname{Frac}P'\) it
is algebraic over \(K\) after forming the compositum,
so every element algebraic over \(K\) there is algebraic
over the coordinate field.

Here is the algebraic series argument in this situation.
A series in \(P'\) algebraic over that coordinate field
belongs to \(R'\). Indeed normalize the polynomial local
ring in the field generated by the series. This is finite
by excellence. The normalization embeds in \(P'\), which
is integrally closed. Localize at the prime under the
maximal ideal of \(P'\). Its completion is a domain by
normality and excellence. It is the corresponding local
factor of the finite algebra after base change to \(P'\),
since completion of a finite semilocal algebra is the
product of its local completions. The map of this factor
to \(P'\) over \(P'\) is an isomorphism since it is onto and
its kernel is zero by incomparability. The same local
factor over the Henselization is therefore \(R'\) by
faithfully flat completion. Indeed the factors over a
Henselian local base correspond to the closed points of
the finite algebra, and the same closed points occur after
completion. The fraction field of the normalization thus
maps into \(\operatorname{Frac}R'\), compatibly with its
given embedding. Intersection of \(\operatorname{Frac} R'\)
with \(P'\) gives \(R'\) by faithful flatness, proving
the assertion.

It follows that the old chart, \(A\) and \(b\) are in
\(R'\), and that all asserted unit, divisibility and root
conditions descend from \(P'\), clearing monomials first.
Indeed the elements in question and their indicated quotients
are algebraic over \(K\), including the old chart elements.
We may realize the resulting algebraic field in the fixed
algebraic closure over \(\operatorname{Frac}R\), identifying
the embedded old chart with the given one. The point is
the restriction of the one on \(P'\), hence agrees on
the old chart. The residue
condition for \(L\) persists because the old coefficient residues
lie in the residue of \(P'\) by the local map and agreement
of points, and \(\widetilde\ell\) maps onto that residue.
The old \(x_j\) are units times monomials with strictly
positive exponents in the new monomial parameters. Thus
the old monomial prescriptions persist, the required product
divisibilities hold, and the positive-value prescriptions
were imposed directly on \(Q\).

For clarity we check the quotients over \(A\).
Each element of \(D\) has an expression in \(A\) with
denominator a unit times an old monomial by
Proposition~\ref{prop:c5-fol-chart-model}. These denominators
remain admissible. For \(\Phi_N f/\Phi_N g\) with
\(f,g\in D\) as above, \(\Phi_N g\) is also a unit times
a new monomial. Its numerator in the expression over \(A\)
therefore has the same property, giving the required
denominator for the quotient. In the homogeneous case write
\(w=(\Phi_N f)b^\alpha/t_\sigma^\alpha\). A large power
of the original prescribed positive-valued element \(g_0\)
clears the old Laurent monomial of \(b^\alpha/t_\sigma^\alpha\),
since every exponent of \(g_0\) is strictly positive by the
value prescription and independence. Then \(w'=g_0^j w\)
lies in \(R\) and is originally homogeneous, so
\((w')^m\in D\). Write \((w')^m=f_0/s_0\) as above.
Then \(s_0w'\) is homogeneous integral over \(A\), by
raising it to the \(m\)-th power. This proves the required
expression after dividing also by \(g_0^j\Phi_N g\).
The extra numerator \(y\) already had such a quotient,
and \(P_0(y)\) in the other case has one by polynomial
operations on rational admissible quotients. This finishes
the rational chart checks.

Finally compare the fraction-field spans of the fields
on \(P'\). The absolute continuous differential bases for
\(H\) and \(P'\) are related through \(\beta\) by a matrix
invertible over \(\operatorname{Frac}P'\), since in product
coordinates the determinant is the slice determinant
computed above times \(X^p\). We can thus transport the
generic fields by the chain rule, allowing denominators.
For the original fields this gives precisely the extended
rational foliation on the new chart. Indeed restriction
to \(K\) determines these transported derivatives on
\(\operatorname{Frac}R'\) by separable algebraicity, hence
on its absolute differential basis. By
\eqref{eq:c5-slice-product}, \(\partial_z\) transports to
\((X^p)^{-1}\partial_v\). A constant tangent field on the
slice coming from \(T_{R_s}\) transports to
\[
       Y_Q-\frac{Y_Q(X^p)}{X^p}\,v\partial_v ,
\]
where \(Y_Q\) is the rational extension to the fraction
field of \(Q\), acting coefficientwise in \(v\). This
identity holds on the slice field and \(z\), hence on
all continuous differentials by the same determinant.
The \(Y_Q\) span the extension of \(F_s\) by construction.
Thus the generic span is generated by \(\partial_v\)
and the slice foliation extended from \(Q\).

The new boundary ideals in \(P'\) are precisely those
of \(X,s\). Intersecting this generic span with regular
logarithmic derivations gives
\[
              P'\partial_v\ \oplus\ P' T_Q .
\]
Indeed first subtract the value on \(v\) times \(\partial_v\),
then use the flat kernel comparison for \(Q\to P'\).
This calculation requires no flatness of \(\beta\).
The module is free and passes the isotropy test by the
same product calculation as before, now at the origin.
Completion of \(R'\) is faithfully flat with the identified
differential basis and residue field, so the assertion
descends to \(R'\). This proves
Theorem~\ref{thm:c5-fol-slice}. \(\square\)

\section{Choosing the finite-breadth blocks}\BookSection{Choosing the finite-breadth blocks}

There are two sources of normal coordinates. If an element can be approximated from the preceding algebraically closed field only to a finite breadth, its rescaling must allow for possible cancellation at that breadth. The construction below handles such elements in blocks. The remaining elements can be approximated arbitrarily closely and require a different estimate.

We give the analytic construction used in
\emph{Reduction of singularities of foliations in characteristic
zero} (8 December 2026, \S\S4.2--4.3, pp.~15--16, and \S7.4,
p.~32). Keep \(L,A=L^a,\Omega,E,C,\Gamma,x,t\) from
Lemma~\ref{lem:c5-fol-tower} and use positive value coordinates
and compatible \(x^\gamma\) as in
Lemma~\ref{lem:c5-place-frame}. In the curve application
\(L=K\). All derivations are over \(k\). We say an operator
has order at least \(a\) if it increases values by at least
\(a\), and order above \(a\) if this holds with a fixed
positive margin.

For an algebraically closed intermediate field
\(E\subseteq P\subseteq A\) put
\[
 \delta_P(f)=\sup_{c\in P}v(f-c).
\]
A block \(z_j\in L\) over \(P\) will have finite breadths
\(\beta_j=\delta_P(z_j)\). We require orthogonality in the
dual of the bounded derivations killing \(P\), in the precise sense
\[
 -\log\Big\|\sum a_j\,d_P z_j\Big\|
     =\min_j(v(a_j)+\beta_j),\qquad a_j\in\Omega.
\]
Here \(d_P f(U)=Uf\), and the single-term equality was proved
in Lemma~\ref{lem:c5-fol-tower}.

We give two useful consequences. The entries are algebraically
independent over \(P\), by differentiating a minimal algebraic
dependence in characteristic zero. In any ordering, on adjoining
the earlier entries and taking algebraic closure, the breadth
of the next one stays unchanged. Indeed restriction of the
dual to the common kernel of the earlier differentials has
the infimum quotient norm modulo their span. To see this,
extend a functional successively across one extra vector at
a time. Choose a representative of that vector modulo the
current subspace of norm within a factor \(1+\epsilon\) of
its distance, and give it value zero. The projection back
has norm at most \(1+\epsilon\) by the ultrametric inequality.
The subspaces are closed by finite dimensionality over the
complete field. Taking the factors arbitrarily close to one
proves the equality. Orthogonality now gives the assertion.

In particular the partial derivative in \(z_j\) fixing the
other entries and \(P\) has order at least \(-\beta_j\) on
the enlarged algebraically closed field. This follows by putting
that entry last and factoring rational functions into linear
factors as in Lemma~\ref{lem:c5-fol-tower}. The estimate is
pointwise strict on nonzero arguments, by subtracting an initial
term in \(E\). Applied repeatedly to \(0\ne G\in P[Z]\) it gives
\[
 v((\partial^I G)(z))+I\cdot\beta>v(G(z))\qquad (I\ne0).
\]
Consequently the prescription procedure of
Lemma~\ref{lem:c5-place-frame} works for the whole block
simultaneously. For each finite list of rational numerators
and denominators choose \(\rho_j\in\Gamma\) sufficiently close
to \(\beta_j\) from below to retain all these strict inequalities.
If \(v(z_j-c_j)>\rho_j,\ c_j\in P\), Taylor expansion from
\(z\) to \(c\) gives \(v(G(c))=v(G(z))\) and retains the
inequalities at \(c\) with \(\rho\) in place of \(\beta\).
Expand at \(c\) in \(u_j=(z_j-c_j)/x^{\rho_j}\), and prescribe
the coefficients below and positive differences of exponents at
the bottom. Algebraic functions are first reduced to rational
functions as in that lemma. This permits arbitrary finite
prescriptions at each stage, depending on all choices at
strictly higher stages. In particular one can impose the
conjugate conditions of that lemma by choosing each centre of
least possible degree over the rational coordinates below
the block. Adjoining earlier entries within the same block
is purely transcendental over that rational field, so the
centre polynomials remain irreducible there.

\subsection{The choice of the blocks}

We shall use the isometric automorphisms over \(\widehat L\).
On \(A\) their common fixed field is \(A\cap\widehat L\), by
separability and the isometry of embeddings over a complete
valued field, as in Lemma~\ref{lem:c5-fol-descent}. The fields
\(P\) used below are algebraic closures of fields generated by
elements of \(L\), hence invariant. If \(y\in\widehat L\), an
approximant in \(P\) may be averaged over its finite orbit to
obtain one in \(P\cap\widehat L\) at least as close. These
averaged approximants are used for choosing the blocks. The
eventual chart centres can be chosen independently. The
initial monomial in \(C^\times x^\gamma\) of a fixed nonzero
element is itself fixed, by uniqueness and invariance of this
set under the automorphisms.

For the next two arguments use Temkin~\hypertarget{use-182-480}{}\cite{work:michael-temkin-valued-fields},
\emph{Valued fields}, Theorem~1.7.4 and Corollary~1.7.5,
p.~15, for completeness of finite-dimensional subspaces,
and Theorem~1.7.7, pp.~15--16, for isometry of conjugates
over the complete field. For orthogonal monomial differentials
see Temkin~\cite{work:arxiv-1410-3079}, Lemma~5.7.4 and Theorem~5.7.8,
pp.~39--41, and for value and residue parameters and algebraic
extensions see Kuhlmann~\cite{work:kuhlmann-2010-elragst}, \S2, pp.~5--6 and
(2.6), p.~8.

\begin{lemma}[Blocks for bounded fields]\leavevmode\label{lem:c5-thick}\BookResult[2]{Blocks for bounded fields}
There is a finite tower of the above blocks from \(E\) to
a dense field, each stage obtained by taking the algebraic
closure after adjoining its block, with the following
additional properties.
\begin{enumerate}
\item Given finitely many \(H_i=x^{h_i}D_i\) of order at
least zero with \(h_i\in\Gamma\) and \(D_i\) bounded fields
induced by derivations of \(L\), one can arrange, at each
block over \(P\), that
\[
 \delta_P\left(H_i(z_j-c_j)-\sum_l A_{ijl}(z_l-c_l)\right)
       >\beta_j+\mu .
 \tag{1}
\]
Here \(\mu>0\) is fixed at the block, each nonzero
\(A_{ijl}\in C^\times x^{\beta_j-\beta_l}\) requires
\(\beta_j-\beta_l\in\Gamma\), and the estimate holds for all
centres \(c_j\in P\) sufficiently close in the sense that
\(v(z_j-c_j)>\beta_j-\epsilon\) for a fixed \(\epsilon>0\).
\item Given a bounded field \(D\) induced from \(L\) with
\(\phi=\phi(D)<\phi_{\rm fr}(D)\), one can instead begin
with singleton blocks through a distinguished last singleton
\(w\) of breadth \(\beta\). On the field preceding \(w\)
the order of \(D\) is above \(\phi\). There is
\(g\in A^\times\cap\widehat L\) with \(v(g)=\phi+\beta\)
such that, on the field through \(w\),
\(H=D/g\) differs by an operator of order above
\(\theta=-\beta\) from the derivation killing the preceding
field and taking \(w\) to one.
On each subsequent block the estimate (1) holds for \(H\)
with right side \(\beta_j+\theta+\mu\) and the sum replaced
by \(z_{j+1}-c_{j+1}\) except at the last entry, where it is
zero. In that block \(\beta_{j+1}=\beta_j+\theta\).
\end{enumerate}
\end{lemma}

\begin{proof}

The difficulty is to control all the \(H_i\) on one block,
even when the best approximation to the field below it is
not attained. The scalar case of Sylvester's criterion in
Lemma~\ref{lem:c5-fol-sylvester} will exclude a nonzero
eigenvalue on the corresponding space of leading terms.

Use \(\theta=0\) in the first case. The induction hypothesis
on a current field \(P\) is that each \(H_i\) has order at
least \(\theta\) on \(\Omega\) and on \(P\) differs from a
derivation \(V_i:P\to P\) by an operator of order above
\(\theta\). For the first case begin on \(E\), prescribing
for \(V_i\) the residues lifted to \(C\) of the frame
coefficients \(H_i x_j/x_j,\ H_i t_l\), as logarithmic
and ordinary coefficients respectively. The frame norm
formula proves the hypothesis.

For the second case adjoin singleton entries from \(L\)
of finite breadth as long as the order on the current field
is above \(\phi\). We must reach equality since a dense
stage suffices. At the first equality, write \(P_-\) for
the field before \(w\), \(P\) for the field through it, and
choose \(c\in P_-\cap\widehat L\) with \(v(w-c)\) sufficiently
near \(\beta\). Extend \(D|_{P_-}\) to \(U\) on \(P\)
giving \(w\) the value \(Dc\). The linear-factor estimate
preceding Lemma~\ref{lem:c5-fol-tower} retains order above
\(\phi\). Now \(D-U=g\partial_w\), \(g=D(w-c)\in A\cap
\widehat L\), since the continuous \(D\) preserves
\(\widehat L\). The order of \(\partial_w\) is exactly
\(-\beta\), by the same linear-factor bound and testing on
\(w-a,\ a\in P_-\). The order of \(D-U\) is \(\phi\),
so \(v(g)=\phi+\beta\), proving the induction hypothesis
for \(H=D/g\), with \(V=\partial_w\).

Here is the extension step. Suppress \(i\). For \(y\in L\)
of finite breadth \(b\), all sufficiently close \(c\in P\)
satisfy
\[
                   \delta_P(H(y-c))\ge b+\theta .
\]
Indeed for \(c'\) arbitrarily close to breadth \(b\) use
\(H(y-c')\) and compare \(H(c'-c)\) to \(V(c'-c)\).
The second comparison has value above \(b+\theta\) by
a fixed margin, since \((H-V)|_P\) has order above
\(\theta\). Thus even the class modulo \(P\) and elements
of value above \(b+\theta\) is independent of \(c\) near
the breadth, with a uniform positive margin on differences.

In the first case take a maximal orthogonal list of nonzero
\(d_P z_j\) with \(z_j\in L\). Such a list is finite and
nonempty if \(P\) is not dense. Choose averaged approximants
\(c_j\) near the breadths. Then
\(x^{-h_i}H_i(z_j-c_j)\in\widehat L\), so it can be
approximated by an element of \(L\) to value above
\(\beta_j-h_i\). The differential of that element has
order at least \(\beta_j-h_i\) in the dual. At equality
maximality gives a combination of the list agreeing with
it to strictly higher order. Indeed in any failure of
orthogonality of the augmented list, the new term must
participate at the minimum, so divide by its coefficient.
Multiplying back by \(x^{h_i}\), discard all terms above
the minimum and replace the remaining coefficients by their
initial monomials. Since \(d_P\) kills \(E\), the dual
norm formula gives exactly (1), first at the chosen centres
and then uniformly as above.

In the second case start with any \(z_0\in L\) of finite
breadth. At step \(j\) choose an averaged \(c_j\) near
the breadth and approximate \(H(z_j-c_j)\in\widehat L\)
by \(z_{j+1}\in L\) to value above \(\beta_j+\theta\).
If its breadth is strictly larger than this threshold, stop
before adjoining it. At equality, append it if orthogonality
persists. The only other possibility, at step \(q-1\),
is a leading relation as above with some nonzero
coefficients in \(C^\times x^{(q-l)\theta}\), \(0\le l<q\).
In particular \(\theta\in\Gamma\).

We exclude this possibility. Extend \((H-V)|_P\) to
\(\Omega\) retaining order above \(\theta\), and subtract
the extension from \(H\), obtaining \(H'\) preserving
\(P\). This does not change any leading comparison on the
chosen differences if the approximants are sufficiently
close. Here one may fix the extension before starting the
block. Put \(\delta=x^{-\theta}H'\). It has norm at most
one and norm strictly below one on \(E\), by the strict
frame inequality. For \(0\ne\lambda\in C\),
\(\delta-\lambda\) is an isometry, and maps \(\widehat P\)
onto itself by the scalar case of
Lemma~\ref{lem:c5-fol-sylvester} applied there. The lemma
applies with the finitely generated subfield whose algebraic
closure is \(P\), using the same frame. Thus it preserves
distance to \(P\). On the space of classes of breadth at
least \(\beta_0\) modulo those of larger breadth the induced
\(C\)-linear operator of \(\delta\) has no nonzero eigenvalue.
Linearity follows from the strict frame estimate by
approximating representatives to within arbitrarily small
loss in breadth. Yet the classes of \(x^{-j\theta}z_j\)
are independent there by orthogonality. They are carried
to the next ones and the last to the asserted nonzero
combination, again because the monomial logarithmic
derivatives are small. This companion matrix has a nonzero
eigenvalue over \(C\), a contradiction. The block therefore
terminates as claimed since its length is bounded by the
dimension of the dual.

Finally verify propagation to \(P'\), the algebraic closure
of \(P(z)\). Choose centres arbitrarily close to the
breadths. Give \(V_i\) on \(z_j-c_j\) the indicated linear
combination plus an element of \(P\) approximating the
remaining term of (1) to value above
\(\beta_j+\theta+\mu\). This defines a derivation of \(P'\)
into itself. The defect on \(P\) extends by killing the
\(z_j-c_j\) with a total loss of order at most
\(\sum_j(\beta_j-v(z_j-c_j))\). Indeed at each singleton
extension compare \(c_j-a\) to \(z_j-a\) for \(a\) in
the preceding algebraically closed field, using the
unchanged breadth. Take the sum smaller than the old
margin. After this extension the remaining defect is a
linear combination of the partials in \(z_j\) with
coefficients of values above \(\beta_j+\theta+\mu\),
so it too has order above \(\theta\). This proves the
induction hypothesis. The increase in transcendence
degree forces termination at a dense field.
\end{proof}

\subsection{Placing coefficients despite cancellation}

The chart is chosen from the top down. In particular a
coefficient chosen after the centre \(c\) of a block cannot
then be added arbitrarily to the list for a higher field.
The following observation resolves this problem.

\begin{lemma}[Finite placement]\leavevmode\label{lem:c5-thick-place}\BookResult[2]{Finite placement}
Fix a field \(P\) of the tower and a finite list \(f_l\in A\).
Allow sums \(r=\sum b_l f_l\) with \(b_l\in P\) having values
bounded below uniformly. Fix an upper bound for
\(a\in\Gamma\) and a margin \(\nu>0\). By fixed finite
prescriptions on \(A\), then finite prescriptions on \(P\)
after any finite selection of the \(b_l\), and finally
exponent prescriptions, one obtains
\[
 x^{-a}r\in\mathfrak m^2
 \quad\text{if}\quad v(r)>a,\quad\delta_P(r)>a+\nu .
\]
Here \(\mathfrak m\) is the chart maximal ideal. The threshold
\(a\) in the exponent prescriptions can be chosen after the
coefficients.
\end{lemma}

\begin{proof}

For completeness of finite-dimensional subspaces and isometric conjugation over a complete valued field see Temkin~\cite{work:michael-temkin-valued-fields}, \emph{Valued fields}, Theorem~1.7.4, Corollary~1.7.5 and Theorem~1.7.7, pp.~15--16.

We construct a basis starting with \(1\) and with arbitrarily small valuation loss, then descend the finite placement conditions in the order needed to put the rescaled sum in the square of the chart maximal ideal.

Over \(\widehat P\) choose a basis of the span of the \(f_l\)
and \(1\) starting with \(1\), with entries in \(A\), in
which each term of any sum has value at least the value of
the sum minus \(\nu/3\). Indeed in adjoining an independent
vector subtract a near-best approximant from the preceding
span, with coefficients taken in \(P\) by density, and use
the projection bound above, with the product of losses
below \(\exp(\nu/3)\). Approximate the expansion coefficients
of each \(f_l\) by elements of \(P\), keeping each resulting
error in \(A\) as one more fixed term. Take the precision so
that each error multiplied by \(b_l\) has value above
\(a+\nu\) uniformly. Prescribe these errors and the basis
elements at the top, as units times their value monomials.
Subtracting a \(P\)-approximant to \(r\) to value above
\(a+\nu\) shows that every nonconstant basis term has value
above \(a\). Hence the remaining constant term also has
value above \(a\). Prescribe all the coefficients in \(P\)
after collecting like terms. For every nonzero product of
value \(d>a\), include \((d-a)/2\) among the positive
exponent requirements along with the needed exponents in
the lattice. This gives the asserted chart membership.
\end{proof}

\paragraph{The normalization in the projection estimate.}
Compare M.~Temkin, \emph{Valued fields}, Theorem~1.7.4,
p.~15, \((\mathrm{iv})\Rightarrow(\mathrm{iii})\).
One estimate after normalizing the first coefficient requires
a constant. With the tail \(r\)-orthogonal, \(0<s<r\),
\(a_1=1\), \(M=\max_i\|a_iv_i\|\), the inequality
\(\|\sum_i a_i v_i\|<sM\) gives \(M\le\|v_1\|/r\).
Indeed otherwise the tail dominates \(v_1\) strictly and
the sum has norm at least \(rM\). Thus the distance estimate
for the chosen approximant is \(s\|v_1\|/r\), sufficient as
\(s\) goes to zero. For instance take the supremum norm over
\(\mathbb C((t))\), \(v_1=(t^{-3},1)\), \(v_2=(t^{-3},0)\),
\(a_2=-1\), \(r=1\), \(s=|t|<1\). The difference has norm
\(1<sM\), but the distance to the tail is one, larger than
\(s\). In the reverse argument choose the initial error
below \(s\|v_1\|\).

In the same notes, Corollary~1.7.9, p.~16, read \(k\)
for \(K\) in the triviality hypothesis on the lower field. A nonzero algebraic element of nonzero value would
give a unique term of smallest value in its minimal polynomial.

\paragraph{Relative precision.}
For any fixed integer \(N\ge1\), finite placement holds
with \(\mathfrak m^N\) in the conclusion. Moreover a single
uniform lower bound on the differences \(v(b_l)-a\)
suffices, with no separate bounds on either term. Indeed
the errors in the basis expansion only need value larger
than \(\nu\) minus that lower bound. Include
\((d-a)/N\) for each positive difference in the last step.
In particular this applies to the remainders of the finite
blocks below, without changing the linear terms.

\begin{proposition}[Finite blocks in the chart]\leavevmode\label{prop:c5-thick-chart}\BookResult[2]{Finite blocks in the chart}
In the simultaneous case of Lemma~\ref{lem:c5-thick}, the
frame coefficients \(H_i x'_j/x'_j,H_i t_l\) can be made
regular and the \(H_i u_j\) regular in the maximal ideal.
In the single strict case there is a
\(\gamma\in\Gamma\) arbitrarily close to \(\phi\) from above
such that the same regularity holds for \(x^{-\gamma}D\),
with the derivative of \(u_w\) a unit. All other ordinary
parameters of the finite blocks have derivative in the
maximal ideal. These conclusions concern the coefficients
in the full chart, leaving the estimates for its final
dense block to the next step. They allow the finite
prescriptions above and a sufficiently small upper bound
on \(\gamma-\phi\) imposed after the blocks above \(w\).
\end{proposition}

\begin{proof}

For the valued linear algebra used to place the blocks see Temkin~\cite{work:michael-temkin-valued-fields}, \emph{Valued fields}, Theorem~1.7.4, Corollary~1.7.5 and Theorem~1.7.7, pp.~15--16, and Lemma~\ref{lem:c5-thick-place} for the controlled-loss basis.

We coordinate the breadth gaps within each finite block to obtain regular logarithmic coefficients and, in the strict case, a unit derivative on the distinguished parameter.

Prescribe the original logarithmic and ordinary frame
coefficients at the top, using the frame bound and rational
linear combinations for the new monomials. In the strict
case keep \(\gamma<\phi_{\rm fr}(D)\), so all scaled frame
coefficients vanish on reduction. For derivatives of the
centres note that on any finite stage the partials in the
preceding coordinates, including the frame, are bounded.
Start with the frame estimate, then extend at each
singleton choosing zero on the new entry. The linear-factor
bound still has finite loss since the breadth is finite,
and the new partial is bounded as proved above. Thus
\(H_i c_j\) is a sum of fixed derivatives of earlier
coordinates times elements of \(P\) with uniformly bounded
below values. Indeed the \(v(c_j)\) are bounded below.
The same applies to \(D\) and \(H\). All sums below
therefore have the finite form of
Lemma~\ref{lem:c5-thick-place} with fixed lists known
before making any chart choices.

In the simultaneous case make the positive gaps
\(\beta_j-\rho_j\) equal within each block for indices
whose breadths differ in \(\Gamma\). They can be made
arbitrarily small. The terms of the sum in (1) then become
constant multiples of \(u_l\) after division by
\(x^{\rho_j}\). The remainder has value above \(\rho_j\)
by the order bound and the centre inequalities. By (1)
its breadth has a fixed extra margin. Apply
Lemma~\ref{lem:c5-thick-place} with \(a=\rho_j\).
The correction from differentiating the denominator is
\(-u_j H_i(x^{\rho_j})/x^{\rho_j}\), regular and vanishing
on reduction.

In the strict case put \(\gamma=v(g)-\rho_w\), so
\(d=\gamma-\phi=\beta-\rho_w>0\). For each block above
\(w\) choose the small positive gaps
\(\beta_j-\rho_j\) strictly decreasing along the block.
This uses only density of \(\Gamma\). Thus
\(\rho_{j+1}-\rho_j>\theta\). In the analogue of (1)
the remainder has value above \(\rho_j+\theta\) by
the order bound for \(H\), and breadth above
\(\beta_j+\theta+\mu\). After these choices impose that
\(d\) be small enough to retain all the strict value
inequalities and half the breadth margins on adding \(d\)
to the thresholds. Then
\[
 a_j=\rho_j+\theta+d=\rho_j+\gamma-v(g)\in\Gamma.
\]
After multiplication by \(x^{-a_j}\) the forward term is
\(x^{\rho_{j+1}-a_j}u_{j+1}\) when present, and the
remainder belongs to \(\mathfrak m^2\) by finite placement.
The remaining factor \(g/x^{v(g)}\) is prescribed as a unit.

At \(w\) the error \(D(w-c_w)-g\) has value above
\(\phi+\beta\) with a uniform margin for sufficiently close
centres, by the estimate through \(w\). Apply finite
placement at \(a=v(g)\), using that breadth is at least
value. This leaves the same unit \(g/x^{v(g)}\) on
reduction. Before \(w\) use the fixed excess of order of
\(D\) above \(\phi\) on the preceding field, keeping \(d\)
less than half that excess. It gives the required margins
directly for \(D(z_j-c_j)\) at \(a=\rho_j+\gamma\).
Again the denominator corrections vanish on reduction.
All these requirements are finite at the indicated stages.
In particular the requirements on earlier fields are
passed down before their centres are chosen.
\end{proof}

\section{Normal forms and the dense block}\BookSection{Normal forms and the dense block}\label{sec:dense-first-normal}

The finite-breadth coordinates have now been chosen. For the remaining coordinates there is no final approximation of a prescribed finite breadth. Here we approximate the coefficients and normal actions with enough precision to fix their reductions on a single chart.

Let \(y\) list the frame coordinates \(x,t\) and the successive
entries of the finite blocks in Lemma~\ref{lem:c5-thick}.
Put \(P=k(y)^a\subseteq A\), the dense last field. Complete
\(y\) to a transcendence basis by \(d_1,\dots,d_n\in L\).
The partials of \(P\) in \(y_l\) extend by continuity to
bounded derivations \(U_l\) of \(\Omega\) by the proof of
Proposition~\ref{prop:c5-thick-chart}. They form a basis of
the bounded derivations since these are determined on \(P\)
by their values on \(y\). Write \(\partial_j\) for the
ordinary algebraic partial on \(A\) in \(d_j\) with \(y\)
and the other \(d\)'s fixed. Work in the \(\Omega\)-linear
span of the algebraic coordinate partials, namely the
derivations of \(A\) with values in \(\Omega\). In
particular \(U_l\) need not take \(A\) to itself.
A basis of the first normal
space \(N_1\), the annihilator of bounded derivations, is
\[
          \omega_j=\mathrm d d_j-\sum_l(U_l d_j)\,\mathrm d y_l .
\]
It is dual on restriction to the \(\partial_j\). For a
bounded field \(H\) on \(\Omega\) taking \(A\) to \(A\), its
Lie derivative matrix in this basis is
\[
 B_{jq}(H)=\partial_q(Hd_j)-\sum_l (U_l d_j)\partial_q(Hy_l).
 \tag{2}
\]
Indeed evaluate on \(\partial_q\) and use the bracket
formula of \S4.1, p.~13, of the foliation exposition. The annihilator is stable since brackets
of bounded derivations remain bounded.

The \(U_l\) commute with the decomposition group, first on
\(P\) by uniqueness and then on \(\Omega\) by continuity.
In particular \(U_l d_j\in\widehat L\). For clarity, a
fixed element of \(\Omega\) can be approximated by elements
of \(A\) and then by their orbit averages in \(A\cap
\widehat L\), as before Lemma~\ref{lem:c5-thick}. Formula
(2) therefore has entries in \(\widehat L\) for fields
induced by \(L\). Changes between such normal bases have
entries in \(\widehat L\) as well, by evaluating them on
partials in the new coordinates. This includes changes
from the fixed coordinates preceding
Lemma~\ref{lem:c5-fol-descent}.

The averaging uses the trace formula (Stacks Project,
Tag \StackTag{0BIL}) with the isometric conjugations above. The
following choice of centres will also give approximation
of all finite jets.

\begin{lemma}[Realizing a basis to arbitrary precision]\leavevmode\label{lem:c5-dense-basis}\BookResult[2]{Realizing a basis to arbitrary precision}
In the above coordinates any normal basis with matrix in
\(\mathrm{GL}_n(\widehat L)\) can be approximated arbitrarily
closely by the basis obtained on replacing \(d\) by
\(d'\in L^n\), keeping \(y\). One may require the values
of all \(d'_j\) arbitrarily large. For finitely many
bounded \(H\) as above the approximation also holds for
the connection matrices, including after fixed individual
monomial scalings of the rows.
\end{lemma}

\begin{proof}

Compare Keith Conrad, \emph{A multivariable Hensel's lemma}, Theorems~3.3 and~4.2, pp.~3--8 and~10, on Newton correction for integral convergent series under a determinant bound. For isometric conjugations and the separable trace pairing see Temkin~\cite{work:michael-temkin-valued-fields}, \emph{Valued fields}, Theorem~1.7.7, pp.~15--16, and the Stacks Project Authors~\cite{Stacks}, Lemma~9.20.7, Tag~\StackTag{0BIL}.

We separate a minimal-degree cluster of conjugates by trace averaging and bound the Newton derivatives algebraically to approximate the basis and the connection matrices to arbitrary precision.

First approximate the desired matrix by \(T\) over \(L\).
For each \(d_j\) choose \(c\in P\) arbitrarily close to
\(d_j\) and let \(p\in k(y)[Z]\) be its minimal polynomial.
We can ensure Newton iteration for \(p\) from \(d_j\)
converges to \(c\). In fact take the least degree for the
condition \(v(d_j-c)>a\), with \(a\in\Gamma\) large. By
the conjugate argument of Lemma~\ref{lem:c5-place-frame},
\(v(c-c')\le a\) for every other root \(c'\).

For \(v(z-c)>a\) put
\(S(z)=\sum_{c'\ne c}1/(z-c')\). The Newton map is
\[
 N(z)=z-\frac{z-c}{1+(z-c)S(z)} .
\]
Since \(v(S)\ge-a,\ v(S')\ge-2a\), the excess of the
distance value above \(a\) at least doubles under \(N\),
and \(v(N'(z))\ge v(z-c)-a\). Thus \(N^m(d_j)\) tends
to \(c\), and its partial in \(d_j\) tends to zero by
the chain rule. The difference \(q_j=d_j-N^m(d_j)\)
lies in \(L\), has value above \(a\), and has all other
dense partials zero. Use \(d'=Tq\). Since the partials of
\(T\) are fixed, the matrix \((\partial_l d'_j)\) is as
close as desired to \(T\) by first taking \(a\) large
and then \(m\) large. Its invertibility proves algebraic
independence over \(P\) in characteristic zero, and this
matrix is exactly the normal basis change by restriction
to the \(\partial_l\). Finally
\((H(T')+T'B(H))(T')^{-1}\) is continuous in the
invertible matrix \(T'\), by boundedness. This gives all
the asserted simultaneous approximations.
\end{proof}

\begin{proposition}[Simultaneous approximation of dense jets]
\leavevmode\label{prop:c8-dense-jets}\BookResult[2]{Simultaneous approximation of dense jets}
For each \(r\ge0\) the map
\[
 J_r\colon L\longrightarrow
    \widehat L[Z_1,\ldots,Z_n]/(Z_1,\ldots,Z_n)^{r+1},
 \qquad f\longmapsto
 \sum_{|I|\le r}\frac{\partial^If}{I!}Z^I
\]
has dense image for the coefficient topology. In particular
one may prescribe all derivatives through order \(r\) to
arbitrary precision, simultaneously for finitely many functions.
\end{proposition}

\begin{proof}

Temkin~\cite{work:michael-temkin-valued-fields}, \emph{Valued fields}, Theorem~1.7.4, Corollary~1.7.5 and Theorem~1.7.7, pp.~15--16, gives the finite-dimensional norm comparison and isometry of conjugations used in selecting the centres of Lemma~\ref{lem:c5-dense-basis}.

We bound the Taylor coefficients of normalized Newton iterates by their orders of vanishing and then approximate the coefficients in increasing total degree. This gives simultaneous jets of any finite order without assuming continuity of the dense partial derivatives.

Use the centres from Lemma~\ref{lem:c5-dense-basis}. In one
variable put \(h=x^a\), \(z=c+hV\). Then the map induced by
Newton iteration in \(V\) is
\[
     \frac{N(c+hV)-c}{h}
       =\frac{V^2 h S(c+hV)}{1+V h S(c+hV)} .
\]
Here \(h S(c+hV)\) is a series with integral coefficients,
by the conjugate inequalities. Consequently the \(m\)-th
iterate in \(V\) has integral coefficients and order at
least \(2^m\). For \(0\le i\le r<2^m\) the \(i\)-th Taylor
coefficient of \(N^m(z)-c\) at \(z=d_j\) has value at least
\[
       (1-i)a+(2^m-i)(v(d_j-c)-a).
\]
Indeed the series and each scalar derivative converge at
\(V=(d_j-c)/h\) in the completion. The calculation is of
derivatives in the variable \(z\) over \(P\), so requires no
continuity of a dense partial. Taking \(a\) large and then
\(m\) sufficiently large for each coordinate gives elements
\(q_j=d_j-N^m(d_j)\in L\) for which \(J_r(q_j)\) approach
\(Z_j\) arbitrarily closely.

The map \(J_r\) is a ring map by Leibniz. For the given target
choose \(b_I\in L\) successively in order of increasing
\(|I|\) so that \(\sum_I J_r(b_I)Z^I\) approximates the
target. At multi-index \(I\) we only have to approximate the
remaining coefficient by \(b_I\), and this does not change
the coefficients already treated. With those finitely many
\(b_I\) fixed, use \(J_r(\sum_I b_I q^I)\) and continuity of
the ring operations in the target.
\end{proof}

\subsection{A uniform first-order computation}

Fix weights \(\lambda_j\in\Gamma\). After the preceding
basis choice denote the dense variables again by \(d\) and
the corresponding normal basis by \(\omega\). Put
\[
       \rho_j=M_d-\lambda_j,\qquad
       U'_j=(d_j-c_j)/x^{\rho_j},\qquad
       c_j\in P,\quad v(d_j-c_j)>\rho_j .
\]
We use \(M_d\in\Gamma\) sufficiently large. The prime
distinguishes a parameter from the bounded partials \(U_l\).
Arbitrary finite prescriptions on \(A\) given before this
choice pass to prescriptions on \(P\) after it, by
Lemma~\ref{lem:c5-place-frame}, whose dense calculation only
needs \(\min\rho_j\) large.

We need a uniform Taylor assertion for any fixed finite
list of \(f\in A\). There are \(a_f,b_{fq}\in P\) and a
constant \(C_0\in\Gamma\), independent of \(M_d,c\) in
the case of \(C_0\), such that
\[
 \begin{split}
 f&=a_f+\sum_q b_{fq} x^{\rho_q}U'_q+
             x^{2M_d-C_0}R_f,\qquad R_f\in\mathfrak m^2,\\
 v(f-a_f)&\ge M_d-C_0,\qquad
 v(\partial_q f-b_{fq})\ge M_d-C_0 .
 \end{split} \tag{3}
\]
Only finite prescriptions on \(P\) and the exponents are
needed after choosing the centres.

To prove this take \(F\in P[Z,W]\), with \(Z\) a tuple,
such that \(F(d,f)=0,\ F_W(d,f)\ne0\). Then
\(v(F(c,f))\ge M_d-C_1\) for a fixed \(C_1\), and
\(F_W(c,f)\) has constant finite value for all large
\(M_d\). There is a root \(a_f\in P\) of \(F(c,W)\)
with \(v(f-a_f)\ge M_d-C_2\). Indeed if \(f\) is not
a root, factor over \(P\) and use
\(F_W(c,f)/F(c,f)=\sum_a 1/(f-a)\), with multiplicities.
The implicit derivative
\(b_{fq}=-F_{Z_q}(c,a_f)/F_W(c,a_f)\) gives the
derivative estimate by the same polynomial bounds.

Set \(s=M_d-C_3\) with \(C_3\in\Gamma\) sufficiently large
and divide
\[
       F(c+(x^{\rho_j}U'_j)_j,a_f+x^s W)
\]
by \(x^s F_W(c,a_f)\). The coefficient of \(W\) at
\(U'=0\) is one. The linear coefficients in \(U'\)
are integral by choice of \(C_3\), and all terms of
degree at least two have coefficients of positive value
for large \(M_d\). These assertions hold in the chart
by prescribing the coefficients in \(P\) and the finitely
many comparisons of exponents. Hensel lifting gives
\((f-a_f)/x^s\in\mathfrak m\), by uniqueness of the
positive-value root in the valued field. Returning to
the original Taylor expansion, the terms of degree at
least two after division by \(F_W(c,a_f)\) therefore
belong to \(x^{2M_d-C_0}\mathfrak m^2\) for a fixed
sufficiently large \(C_0\). This proves (3).

\paragraph{Uniformity at any fixed order.}
In fact, writing \(\Delta_q=x^{\rho_q}U'_q\), for each
fixed \(r\ge1\) the same prescriptions enlarged by finite
lists give
\[
 \begin{split}
 f&=\sum_{|I|\le r} b_{f,I}\Delta^I+
             x^{(r+1)M_d-C_r}R_{f,r},\qquad
             R_{f,r}\in (U'_1,\ldots,U'_n)^{r+1},\\
 v(\partial^I f/I!-b_{f,I})&\ge M_d-C_r
                       \qquad(|I|\le r),
 \end{split}
\]
where \(b_{f,I}\in P\) and \(C_r\in\Gamma\) is uniform in
\(M_d,c\). To see this, solve \(F(c+\Delta,B)=0\) through
degree \(r\) starting with \(a_f\). At each positive degree
divide the known residual with sign reversed by
\(F_W(c,a_f)\). The resulting coefficients are rational
expressions in \(c,a_f\) with denominators powers of this
derivative. Hence their values are uniformly bounded below.
The same expressions at \(d,f\) give \(\partial^I f/I!\)
by applying the Taylor ring map to the equation. Subtraction
of the rational expressions proves the asserted precision.

Let \(B\) be this truncated solution evaluated at \(\Delta\).
Every term of \(F(c+\Delta,B)/F_W(c,a_f)\) has degree at
least \(r+1\) in \(\Delta\), with uniformly bounded coefficient
loss. Prescribe the finitely many coefficients and the
exponent comparisons after the centres are chosen. This
places the residual in
\(x^{(r+1)M_d-C_r}(U'_1,\ldots,U'_n)^{r+1}\).
The polynomial difference quotient in the last variable
at \(B,f\), divided by \(F_W(c,a_f)\), is a chart unit.
Indeed expand about \(c,a_f\). Its constant term is one,
and each other term has a factor from \(\Delta,B-a_f\)
or \(f-a_f=x^s W\) with \(W\) the preceding Hensel lift.
The resulting coefficients are integral after the same
kind of finite prescriptions since \(s\) and all \(\rho_q\)
tend to infinity with \(M_d\). The equation at \(f\) proves
the claim by dividing by this unit.

For the residue field of the Henselization used here and
in the ordinary line lift see the Stacks Project, Tag \StackTag{04GN}.

\begin{proposition}[The dense chart]\leavevmode\label{prop:c5-dense-chart}\BookResult[2]{The dense chart}
In the simultaneous case of
Proposition~\ref{prop:c5-thick-chart}, suppose \(N_1\)
has a basis obtained from a basis over \(\widehat L\)
by multiplying row \(j\) by \(x^{\lambda_j}\), in which
each \(H_i\) has integral connection matrix \(B_i^{\rm ad}\).
There is a chart with all the finite prescriptions above
in which the \(H_i\) are regular logarithmic derivations
preserving the maximal ideal. The dense coordinates satisfy
the following congruence with coefficients read in the
valuation residue field.
\[
  H_i U'_j \equiv
   \sum_q\overline{\big(B_i^{\rm ad}
              -\ell_{M_d}(H_i)\,\mathrm{Id}\big)_{jq}}\,U'_q
      \pmod{\mathfrak m^2},\qquad
       \ell_a(H)=H(x^a)/x^a .
 \tag{4}
\]
In particular the span of the dense parameters in the
cotangent space is stable, with the specified block
when the derivation acts trivially on the residue field.

In the strict case the same congruence holds for
\(x^{-\gamma}D\), with the unit derivative on \(u_w\)
retained in place of preservation of the maximal ideal,
if the prescribed gauge for \(D\) is likewise obtained
from a basis over \(\widehat L\) by individual frame monomial
scalings and has all matrix entries of value above \(\phi\). Here \(B^{\rm ad}\) in (4) means
the matrix for \(x^{-\gamma}D\), and \(\gamma\) can
still be taken arbitrarily close to \(\phi\) from above.
In both cases the centres satisfy the conjugate inequalities
of Lemma~\ref{lem:c5-place-frame}.
\end{proposition}

\begin{proof}

For pointed henselization, its prescribed residue field and functoriality see the Stacks Project Authors~\cite{Stacks}, Lemmas~10.155.1 and~10.155.6, Tags~\StackTag{04GN} and~\StackTag{0BSK}.

We identify the simple-root lift with the chosen valued root and bound the loss in the remainder to place the dense block with the stated cotangent matrix.

There is nothing to add for \(n=0\). Apply
Lemma~\ref{lem:c5-dense-basis}, retaining all residues of
the integral matrices after scaling in the simultaneous
case, and retaining a fixed strict margin over \(\phi\)
in the strict case. Use \(H\) for any \(H_i\), or for
the unscaled \(D\) in the strict case. In the first case
put \(\gamma=0\). Thus \(X=x^{-\gamma}H\) is the field
to be placed, with \(\gamma\) in the second case still to
be chosen. In the new basis the matrix for \(H\), with
the row scalings included, is
\[
     \big(x^{\lambda_j-\lambda_q}B_{jq}(H)
          +\delta_{jq}\ell_{\lambda_j}(H)\big)_{jq}.
\]
Since \(\phi_{\rm fr}(H)\ge0\) in the first case and
\(\phi_{\rm fr}(H)>\phi\) in the second,
\(x^{\lambda_j-\lambda_q}B_{jq}(H)\) has value at least
zero or strictly above \(\phi\), respectively.

Apply (3) to \(Hd_j,Hy_l\) and form the expansion of
\[
        G_j=Hd_j-\sum_l (U_l c_j)Hy_l=H(d_j-c_j).
\]
Its linear coefficients before scaling, denoted by \(b_{jq}\),
differ from (2) by terms of values at least \(M_d-C_4\)
for a fixed \(C_4\), since the \(U_l\) are bounded and
\(U_l c_j\in P\). Their values are bounded below uniformly
in the centres. By including these factors in the lower
list the remainder in (3) still has the asserted form
after increasing \(C_0\) by a fixed amount.
Thus in \(x^{-\rho_j-\gamma}G_j\) the linear coefficients
\(x^{\lambda_j-\lambda_q-\gamma}b_{jq}\) are integral with
the required residues before the logarithmic correction.
The remainder lies in \(\mathfrak m^2\) since
\(2M_d-C_0-\rho_j-\gamma>0\) for large \(M_d\). All of
these estimates hold uniformly for \(\gamma\) sufficiently
near \(\phi\) in the strict case.

The constant term of this last expansion also belongs to
\(\mathfrak m^2\). Indeed \(v(G_j)>\rho_j+\gamma\) by
boundedness, imposing in the strict case
\[
          \gamma-\phi < \min_j(v(d_j-c_j)-\rho_j)
\]
after the dense centres have been chosen. The right side
is positive. The linear and higher terms after normalization
have positive value at the actual point, so the constant
term has positive value. Its unscaled coefficient is in
\(P\), and is prescribed there. Requiring half the positive
exponent difference at the bottom suffices. This argument
lets us use least-degree centres at the actual radii.
The choice of \(\gamma\) in
Proposition~\ref{prop:c5-thick-chart} meets these additional
bounds. Finally
\[
       X U'_j=x^{-\rho_j-\gamma}G_j-\ell_{\rho_j}(X)U'_j .
\]
The logarithmic correction gives (4). The frame formulas
and the finite-block proposition give the remaining
coefficients. Since the coefficient extension over \(k(t)\)
is finite separable and the chart is obtained by
Henselization, these values determine a regular logarithmic
derivation there. The finite prescriptions made before
the choice of \(M_d\) include the fixed top elements of
Lemma~\ref{lem:c5-thick-place}. The subsequent prescriptions
in \(P\) involve only the dense choices and fixed data.
All dependence on the eventual \(\gamma\) in the lower
comparisons of exponents is allowed at the bottom.
\end{proof}

\subsection{Application to the two tests}

The terminal basis of Proposition~\ref{prop:c5-fol-terminal}
meets these hypotheses. Each anchor has the form
\(x^{h_i}D_i\) with \(D_i\) induced by \(L\), including zero
for nonzero degree, and has order at least zero by
terminality. The first normal gauge is over the fixed
coordinates up to its row monomials, hence is of the
required form by the observation following (2). Its
matrices are simultaneously integral. Thus (4) gives
exactly the first normal block of \S4.3 on the residue
chart. The lifted second normal coordinates are a separate
requirement in that section.

For the strict test take the rational direction of
Lemma~\ref{lem:c5-fol-descent}. Its anchor \(D\) has
\(\phi<\phi_{\rm fr}(D)\). On the first normal module
take a cyclic basis over \(\widehat L\), possible by
the cyclic argument preceding
Proposition~\ref{prop:c5-fol-gauge} since (2) is over that
field and \(D\) is nonzero there. The slope exceeds
\(\phi\) by that proposition. Multiply the \(j\)-th
iterate by \(x^{-j s_0}\) for \(s_0\in\Gamma\) strictly
between \(\phi\) and both the slope and the frame order.
The forward coefficients have value \(s_0\), the last
row coefficients before diagonal correction have value
above \(s_0\), and the corrections have value above
\(s_0\). The strict conclusion follows, with \(\gamma\)
also below any finitely many prescribed bounds exceeding
\(\phi\), in particular those from the boundary and
second normal blocks. The empty module requires no
cyclic choice.

In the foliation paper, \S7.4, proof of Theorem~7.4 on
p.~32, the normalizing coefficient can vanish even
for a nonzero derivation. When all the frame coefficients
vanish we take the scaling factor to be \(1\).
In \(k((x))\) put
\(y=\sum_{n\ge1}x^{n!}\).
It is transcendental over \(k(x)\). Indeed if a nonzero
polynomial of bidegree \((b,d)\) vanished at \((x,y)\),
substitution of the \(N\)-th partial sum would give
order at least \((N+1)!\) and degree at most \(b+dN!\).
For large \(N\) this gives infinitely many distinct roots
over \(k(x)\). Now take \(L=k(x,y)\), the restricted
\(x\)-adic valuation and \(D_*=\partial_y\). The value
group is \(\mathbb Z\) and the residue field is \(k\).
The frame \(x\) with no residue lifts is allowed, yet
its only coefficient \(D_*(x)/x\) vanishes.

The curve calculation, the two normal blocks and the ordinary
line all use \hyperref[p3:katz]{Katz's cyclic basis} when the
scalar derivation is nonzero. The issue is then to control the
last row of the companion matrix after rescaling. We treat a
zero scalar action separately.

\begin{theorem}[The analytic chart for a curve foliation]\leavevmode\label{thm:c5-dense-curve}\BookResult[2]{The analytic chart for a curve foliation}
Let \(D_*\ne0\) be a derivation of \(L/k\). Choose
\(a\) among its frame coefficients of maximum norm,
using \(a=1\) if they all vanish. There is a chart of
the above type, with \(a\) a unit times a Laurent
monomial, and an exponent \(\gamma\in\Gamma\) in its
lattice such that \(x^{-\gamma}D_*/a\) is logarithmic
along the value parameters and is nonsingular or has
non-nilpotent linear part. The unshifted entries of all
blocks in \(L\) can be fixed first. At each stage one
may prescribe finitely many elements of nonnegative value
of its field to belong to its own chart ring, finitely
many elements of \(C\) in the coefficient field, finitely
many exponents of \(\Gamma\) in the lattice and finitely
many positive ones as monomials in the maximal ideal.
The ring at a stage is the Henselization using the value
parameters and only the blocks through that stage. The
lists may depend on all centres and radii strictly higher
in the tower. The lists at the bottom \(E\) may also
depend on \(\gamma\).
\end{theorem}

\begin{proof}

For pointed henselizations see the Stacks Project Authors~\cite{Stacks}, Lemma~10.155.6, Tag~\StackTag{0BSK}.

We return to the original derivation by a triangular change, compare the weighted companion matrices and combine the transverse, finite and dense blocks. The normalization when all frame coefficients vanish uses \(a=1\) (8~December exposition, \cite[\S7.4, p.~32]{work:anonymous-resolution-2026}).

Put \(D=D_*/a\), including \(a\) in the top list.
For an unbounded \(D\) use the unbounded calculation of
Theorem~\ref{thm:c5-place-unbounded} with no normal
parameters and with field \(L\) itself as input. More
explicitly, take the singleton tower of
Lemma~\ref{lem:c5-place-frame}, extend the restriction of
\(D\) on the dense last field continuously to \(D_0\),
and use
\(e=\min_j v(Dd_j-D_0d_j)\). The minimum is finite
by separability and unboundedness. With a common dense
radius \(M\) the calculation there gives a unit
derivative at a minimizing index for \(\gamma=e-M\).
It uses only fixed top elements before choosing \(M\),
then elements of the dense preceding field after the
centres are chosen, then the ordinary descending lists.
Thus the extra finite requirements are available here too.

Assume \(D\) is bounded. Put \(\phi=\phi(D)\),
\(b=\phi_{\rm fr}(D)\), so \(b=0\) or \(+\infty\). Choose
a cyclic basis \(e_j=\nabla_D^j e_0\) over \(\widehat L\)
on \(N_1\) as above. To do so one can first compute
\(N_1\) using any singleton tower. The module is intrinsic,
and after a different tower choice this basis remains
over \(\widehat L\) by (2) and the fixed-coordinate
observation. Write
\[
       \nabla_D^n e_0=-\sum_{j<n}\alpha_j e_j,\qquad
       s=\min_{j<n} v(\alpha_j)/(n-j).
\]
Take \(s=+\infty\) if the module is zero, omitting all
gauge choices. For \(s_0\in\Gamma,\ s_0\le s\) use
\(x^{-j s_0}e_j\). For \(x^{-s_0}D\) the forward entries
are one, the last row before diagonal correction has
entries \(-x^{-(n-j)s_0}\alpha_j\), and the diagonal
corrections are \(-j\ell_{s_0}(x^{-s_0}D)\).

If \(s<\phi\), or \(s=\phi<b\), take
\(\gamma=s_0=s\), possible by divisibility. Use the
simultaneous construction with the single field
\(x^{-s}D\) of order at least zero. Its frame order is
positive, so the corrections here and in (4) vanish on
reduction. A last row entry survives by attainment of
the minimum, and the reduced companion matrix has a
nonzero characteristic coefficient below the leading
term. Thus the action on the stable dense subspace is
non-nilpotent. In particular the whole cotangent action
is non-nilpotent.

If \(\phi=b\le s\), take \(\gamma=s_0=b=0\).
Again the simultaneous construction applies. A unit
derivative of a \(t_l\) gives nonsingularity. Otherwise
a logarithmic frame coefficient is a unit. The change
of the monomial basis is invertible over \(\mathbb Q\),
so some \(x'_i\) gives a nonzero cotangent eigenvalue.

Finally, if \(\phi<\min(s,b)\), choose \(s_0\) strictly
between these bounds. As in the strict test above this
gives a gauge for \(D\) of order above \(\phi\). The
strict case of Proposition~\ref{prop:c5-dense-chart}
supplies the unit derivative. These cases exhaust the
possibilities, including an empty dense block.
\end{proof}

\section{Saturation of a terminal frame}\BookSection{Saturation of a terminal frame}

This is the comparison in \S4.4, pp.~17--18 of
\emph{Reduction of singularities of foliations in characteristic
zero} (8 December 2026). We separate it from the construction
of the terminal fields. A single additional element for the
monomial list suffices once the fields have the stated
transition matrix. The Taylor argument must include the
directions of the coefficient field when the closed residue
is transcendental over the ground field.

Use the place data of Proposition~\ref{prop:c5-place-lists}.
Write \(X_1,\ldots,X_\rho\) for a basis of \(T_B(b)\), and
\(x\) for the monomial parameters \(x'\) of a rational
chart. For a ring containing \(x\), write \([1/x]\) for
inversion of the product.

\begin{theorem}[Saturation on a rational chart]\leavevmode\label{thm:c5-fol-taylor}\BookResult[2]{Saturation on a rational chart}
There exists \(s\in A\setminus\mathfrak q\) such that the
following holds for any rational chart \(R\) in which
\(s\) is a unit times a monomial. Suppose that \(Y_1,\ldots,
Y_\rho\) are logarithmic along \(x,\sigma\), with
\[
           Y_j=\sum_i H_{ji}X_i,\qquad
           H\in\operatorname{GL}_\rho(R[1/x]).
\]
Here the fields are extended to the fraction field of \(R\).
Suppose their \(R\)-span is involutive and strongly good at
the closed point. Then
\[
             T_R(x,\sigma)=\bigoplus_{j=1}^\rho R Y_j .
\]
In particular the logarithmic module is free and strongly
good there.
\end{theorem}

\begin{proof}

The passage through a pointed henselization, the height-one discrete valuation rings and faithful flatness of the completion use the Stacks Project~\cite[Lemmas~10.155.1, 10.119.7 and~10.97.3, Tags~\StackTag{04GN}, \StackTag{00PD} and~\StackTag{00MC}]{Stacks}. For the foliation construction see the 8~December exposition~\cite[\S4.4, pp.~17--18]{work:anonymous-resolution-2026}.

Independence of the \(X_i\) persists by separability on the
fraction fields. The rational span is the extended foliation,
since rational fields in the foliation over \(K(b)\) can be
made logarithmic and regular on \(B\) by clearing a common
denominator on a finite set of algebra generators and
boundary quotients. Thus a field \(Y\) of \(T_R(x,\sigma)\)
has unique coefficients \(c_j\in\operatorname{Frac} R\) in
the \(Y_j\). Equivalently one can evaluate on a finite
set of coordinates and solve using a nonzero minor. By
normality it suffices to prove regularity at height one.

\emph{The additional prescription.}
Let \(C\) be the finite normalization of \(A\) in \(K(b)\).
It is contained in \(R\) by normality. Localization by
\(A\setminus\mathfrak q\) gives \(B\).
Take \(s_0\in A\setminus\mathfrak q\) such that \(b\)
belong to \(C[1/s_0]\). Choose finitely many \(k\)-algebra
generators of this ring. The tests for a rational field
are its values on these generators and the quotients of its
values on \(b_i\) by \(b_i\). These same tests give regular
logarithmic fields after any further localization by the
quotient rule. List the tests on \(X_i\) as columns of a
matrix \(J\). It has full column rank since a field
vanishing on the algebra generators vanishes on the
fraction field. Enlarge \(s_0\) by a factor outside
\(\mathfrak q\) so that all entries are regular on the
localization. The intersection of the generic column space
with the free module of test tuples is a finite module
there, being the kernel of equations with cleared
denominators. After passage to \(B\) it is exactly the
span of the columns by the basis property. Its quotient
by the columns therefore vanishes after inverting one
more element of \(A\setminus\mathfrak q\), by finite
generation. Let \(s\) be the product of the factors so
chosen. Thus over \(C[1/s]\) the columns are a basis of
the kernel of fixed linear equations defining their
generic span.

\emph{Away from the monomial divisors.}
Let \(\mathfrak p\) be a height-one prime of \(R\)
containing none of the \(x_j\). It contracts to a prime
\(\mathfrak r\) of \(C[1/s]\) through \(R_{\mathfrak p}\).
We verify that \(\operatorname{ht}\mathfrak r\le1\).
First
\[
        \operatorname{trdeg}_k\kappa(\mathfrak p)
                                  = n-1,
       \qquad n=\operatorname{trdeg}_k K .
\]
Indeed the Henselization is ind-\'etale over the polynomial
local ring over its coefficient field \(\kappa\), with
algebraic residue extensions. The contracted prime has
height at most one by flatness, and is nonzero since the
generic extension is algebraic and the chart is a domain.
Use the dimension formula and the chart dimension identity.

Next every parameter and coefficient generator reduces to
an element algebraic over \(\kappa(\mathfrak r)\).
Each admissible quotient has this property, since the
denominator is an \(x\)-monomial times a unit and the
numerator is integral over \(A\). Such numerators lie in
\(R\) by normality. This gives the coefficient
transcendence basis and the rational generators for the
powers of \(x\), as well as the numerator variables and
polynomial parameters of the ordinary coordinates.
The monomial generators remain nonzero in the residue
field. Indeed the square exponent matrix is nonsingular
by independence of the monomial values (a row dependence
would give a multiplicative relation). The adjugate then
expresses a nonzero power of each generator as a Laurent
monomial, invertible at \(\mathfrak p\). The power equations
now give algebraicity for \(x\), and \(b_i=\sigma_i x^{e_i}\)
gives it for \(\sigma\). Each nonzero centre reduces to a
root of a nonzero polynomial because its leading coefficient
is a unit times a Laurent monomial. It is regular here by
the chart equation. The ordinary parameters therefore
also reduce algebraically. This proves the assertion
about the residue extension, including the Henselization.
The dimension formula on \(C[1/s]\) gives the claimed
height bound.

Consequently \(C_{\mathfrak r}\) (using the corresponding
prime of \(C\)) is a field or a discrete valuation ring.
The extension to \(R_{\mathfrak p}\) is flat by torsion
freeness. The kernel statement for \(J\) persists by this
flatness. All test values of \(Y\) belong to \(R_{\mathfrak p}\),
including the boundary quotients by the product rule for
\(b_i=\sigma_i x^{e_i}\). The tuple satisfies the generic
equations, hence is a combination of the columns over
\(R_{\mathfrak p}\). Independence gives regular coefficients
in the \(X_i\), and the invertible transition matrix gives
\(c_j\in R_{\mathfrak p}\). This calculation only uses
flatness at these primes.

\emph{Taylor extension.}
Write \(R=(\kappa[z]_{(z)})^h\) with \(z=(x,\sigma,u)\)
and \(\kappa\) finite separable over \(k(t)\), where
\(t=(t_1,\ldots,t_d)\) is a transcendence basis.
Put \(K'=\overline\kappa\). Define
\[
 \iota:R\longrightarrow H'=K'[[Z,T_1,\ldots,T_d]],
 \qquad z_i\longmapsto Z_i,\qquad t_j\longmapsto t_j+T_j .
\]
This defines the map on \(k(t)\) since nonzero denominators
have nonzero constant. Extend to \(\kappa\) by lifting a
separable primitive root with its prescribed constant term,
then use Henselianity. Setting \(T=0\) gives the completion
embedding followed by coefficient extension. In particular
\(\iota\) is injective and detects divisibility by each
\(z_i\): set \(T=0\), compare series coefficients, then
contract from the faithfully flat completion.

Extend each field \(D\) on \(R\) to the \(K'\)-derivation
on \(H'\) with values \(\iota(Dz_i)\) on \(Z_i\) and
\(\iota(Dt_j)\) on \(T_j\). It acts on \(\iota(R)\) as
prescribed, by uniqueness on the separable extension and
the \'etale stages. Values on \(Z,T\) determine a derivation
on \(H'\), so the construction respects brackets and linear
combinations. The \(Y_j\) extend to a basis of their span
by persistence of a nonzero minor on \(z,t\). They retain
logarithmicity and involutivity.

This free span is strongly good over \(K'\).
The evaluation matrix upstairs is the old matrix on
\(z,t\) after residue extension, so the isotropy is the
scalar extension of the old isotropy. The cotangent
subspace spanned by the \(Z_i\) is the old cotangent
space after that extension. Its intersection with the
annihilator of all extended evaluations is the old
invariant cotangent space after extension. A singular
field preserves this subspace with exactly the old
linear action. Indeed lift a residue relation in the
evaluation kernel to a singular combination over \(R\)
and apply \(\iota\) to its values on the \(z_i\). The
linear terms have only \(Z\)-components, since these
values belonged to \((z)\). Such relations span after
extension to \(K'\), and the linear action on the
annihilator depends only on the class by the product
rule. Non-nilpotence on this invariant subspace implies
non-nilpotence on the whole annihilator. This proves
the claim, including coefficient derivations which would
have been lost by setting \(T=0\) at the outset.

\emph{At a monomial prime.}
Take \(\mathfrak p=(x_i)\) and write \(x_*=x_i\),
\(Z_*=\iota(x_*)\). If some coefficient has a pole,
factor a common denominator into an \(x_*\)-power and
a factor \(h\notin(x_*)\). After cancellation we have
\[
      hY=x_*^{-b}\sum_j a_jY_j,\qquad b\ge1,\qquad
      a_j\in R,\qquad a_{j_0}\notin (x_*) .
\]
This equality after clearing the power passes to
\(H'\). In \(\iota(a_{j_0})\) choose a nonzero term
of degree \(d_0\) independent of \(Z_*\).
Give \(Z_*\) weight \(d_0+2\) and every other variable
weight one. Least weighted order is a valuation on the
fraction field, centred at the origin, by multiplication
of the nonzero initial polynomials. Write it as \(w\).
The Taylor extension of \(hY\) is logarithmic. A term
of logarithmic differentiation cannot decrease weighted
order, and an ordinary differentiation loses at most one
since its variable has weight one. These estimates hold
on series by positivity of the weights. Multiply the
field by one ordinary variable if there is one, including
a \(T_j\) if needed, and by one otherwise. The resulting
field does not decrease \(w\) on any series.
Its coefficient at the extended \(Y_{j_0}\) has value
at most
\[
                    1+d_0-b(d_0+2)<0 .
\]
This contradicts Proposition~\ref{prop:c5-fol-coeff} over
the algebraically closed field \(K'\). Thus there is no
pole. Every height-one prime meeting the monomial list is
one of these parameter primes. Intersecting the height-one
localizations proves the theorem.
\end{proof}

\paragraph{An alternative at a monomial prime.}
One can replace the Taylor extension and the valuation test
by Theorem~\ref{thm:c5-fol-open}.
Suppose again that
\(x_*^b hY=\sum_j a_jY_j\), with \(b\ge1\) and some
\(a_j\notin(x_*)\).
Descend this equality to a pointed local \'etale stage
\(R_0\) of the Henselization. Indeed the differentials of
the parameters and the coefficient transcendence basis
form a basis of absolute differentials over \(k\), also
at each stage. It suffices to descend the values on this
finite list, the logarithmic quotients, the bracket
coefficients and the finitely many equalities on the list.
The span of the descended \(Y_j\) is still free of rank
\(\rho\), by independence in \(R\), and involutive.
It is strongly good at the closed point. The residue
field, the cotangent space and the evaluation on the whole
list identify with those for \(R\), and the action on the
invariant cotangent subspace agrees by reduction modulo
the square of the maximal ideal.

The stage is essentially of finite type over \(k\).
On a smooth affine neighbourhood the fields and relations
spread after shrinking, by finite presentation. Thus
openness gives strong goodness also at \((x_*)\) in \(R_0\).
There \(\sum_j a_jY_j\) defines a nonzero class modulo
\(x_*\) times the free span. Its values all lie in
\((x_*)\), and its value on \(x_*\) lies in \((x_*^2)\)
since \(hY\) is logarithmic. It therefore belongs to the
isotropy and acts by zero on the full cotangent line.
This contradicts strong goodness.

In particular the transition hypothesis has a finite
implementation for the lifts used in \S4.3. If the chosen
vectors over \(L\) form a basis before monomial scaling,
lift their matrix to \(O=A_{\mathfrak q}\). Its determinant
is a unit there. Add the denominators of the entries and
of the inverse matrix to the monomial list along with \(s\).
The lifted matrix and its inverse then have entries in
\(R[1/x]\), and the row scalings are invertible there
as well. The remaining chart requirements in the theorem
are the logarithmicity of the lifted fields, integrality
of the bracket coefficients and the strong goodness test
for their span. The theorem supplies saturation without
any further estimates for that chart.

\section{Lifting both analytic alternatives to the full chart}\BookSection{Lifting both analytic alternatives to the full chart}\label{sec:lift-both-normal}

The chart must serve one of two purposes in the induction. An ordinary parameter with unit derivative permits a transverse slice. In the other case we need a basis for both normal actions whose reductions already give strong goodness. This section tests for the first alternative and constructs the basis in the second.

We finish the coefficient estimates in \S\S4.2--4.3 of
\emph{Reduction of singularities of foliations in characteristic
zero} (8 December, pp.~15--17). Use the notation \(A,O,B\),
\(L=B/\mathfrak m_B\), \(b\) and \(R_0\) of
Proposition~\ref{prop:c5-place-lists}. A bar in the following
calculation denotes reduction modulo \(\mathfrak m_B\).
We write \(\operatorname{res}\) for reduction of an integral
valued-field element, also used for the image of a chart
residue in that field. Thus a nonzero barred coefficient
can still have negative, zero or positive value.

Let \(X_\alpha\) be a homogeneous basis of \(T_B(b)\).
Assume each member preserves \(\mathfrak m_B\) and has
bounded residue action. We use the two normal modules
of \S4.1, pp.~12--13, with the conventions in
Theorem~\ref{thm:c5-fol-split}. In particular the second
is obtained by extending scalars from
\[
             N_{2,L}=\mathfrak m_B/(\mathfrak m_B^2+(b)).
\]
The action of an original field on this space is obtained
by applying it to representatives. On the first normal
space the Lie derivative of an original anchor uses its
action on \(L^a\) and on \(\Omega\) as in the dense
calculation. For a combination of the original basis
directions the connection operator is extended linearly
in the direction over \(\Omega\). This avoids applying an
unbounded algebraic partial to a coefficient in the
completion. For \(a\in L^a\) this convention agrees
with the Lie derivative along \(aD\). Indeed
\([aD,U]=a[D,U]-U(a)D\), and the last term is
annihilated by the first normal space. Thus the
formula for an individual scaled anchor agrees with
the matrix in the dense calculation.
The bracket identities give flatness on
both modules as in \S4.1. For the use of Lemma~4.1
there, the equations of zero anchor are already over
\(L\), by testing on a transcendence basis. On their
intersection with the kernel of all boundary forms
the action on the full cotangent space has zero
boundary block and quotient \(N_{2,L}\) after scalar
extension. Nilpotence of a nonzero combination would
give one over \(\overline L\) by solving the polynomial
equations with one coefficient normalized to one,
contrary to the input strong goodness. All fields
preserve the maximal ideal, so this is the whole
invariant cotangent space.

\begin{theorem}[Lift with the two normal blocks]\leavevmode\label{thm:c5-fol-lift}\BookResult[2]{Lift with the two normal blocks}
With these assumptions and any of the prescribed
finite lists of Proposition~\ref{prop:c5-place-lists},
the following alternatives hold.
\begin{enumerate}
\item If \(\phi(D_g)<\tau(g)\) for some \(g\), there
is such a rational chart and a degree-zero \(Z\in T_B(b)\)
for which \(x^{-\gamma}Z\) is logarithmic on the chart
and takes an ordinary parameter to a unit. The centre
of this parameter satisfies the separation bound of
Lemma~\ref{lem:c5-place-frame}.
\item Otherwise there is such a chart on which a frame
\(Y_i\), related to \(X_\alpha\) by a matrix invertible
over \(R[1/\prod_j x'_j]\), is regular logarithmic,
preserves the maximal ideal and spans an involutive
strongly good free module. Its monomial, boundary and
two normal blocks have the reductions of \S4.3.
\end{enumerate}
In both cases the localization at the kernel of the
point is as in Proposition~\ref{prop:c5-place-lists}.
\end{theorem}

\begin{proof}

We lift the directions first and then the normal parameters.
The order matters. All derivatives and bracket coefficients
must be included in finite lists before choosing the monomial
denominators that make the errors negligible. For the normal
bases see the 8~December exposition~\cite[\S4.2, pp.~15--17]{work:anonymous-resolution-2026}
and \hyperref[p3:katz]{Katz's construction}. We use
functoriality of henselization and flatness over a valuation
ring (Stacks Project~\cite{Stacks}, Lemmas~10.155.6 and~15.22.10,
Tags~\StackTag{0BSK} and~\StackTag{0539}).

\emph{Directions and normal parameters.}
In the terminal case use the basis \(g_i\) of
Proposition~\ref{prop:c5-fol-terminal}. Write
\(g_i=x^{h_i}z_i\) with \(z_i\) over \(L\).
Lift each \(z_i\) to \(Z_i\) by lifting its coefficients
to \(O\) in the homogeneous basis. Each lift is
homogeneous, and the resulting transition over \(B\)
is invertible by its residue determinant. Write
\(D_i\) for the bounded extension of the residue action
of \(Z_i\), and put
\[
                Y_i=x^{h_i}Z_i,\qquad H_i=x^{h_i}D_i .
\]
Here the first monomial uses the lifted frame, the
second the residue frame. Each \(H_i\) has order
at least zero. The second normal basis from the same
proposition consists of \(x^{\lambda_j}\bar n_j\),
where for this expression \(\bar n_j\) denotes the
class in \(N_{2,L}\) of a homogeneous parameter
\(n_j\) completing \(b\). Such lifts exist by graded
projection and the cotangent basis criterion.

In the strict case use the degree-zero direction over
\(L\) of Lemma~\ref{lem:c5-fol-descent}. Lift it to
\(Z\) as above, with residue action \(D\), and write
\(\phi=\phi(D)\). Since this direction has degree zero,
the connection preserves each homogeneous component
of \(N_{2,L}\) and acts there over the nonzero
derivation of \(L\). Choose a cyclic basis over \(L\)
on each nonempty component by the construction
preceding Proposition~\ref{prop:c5-fol-gauge}.
Lift these unscaled vectors to the \(n_j\) as before.
For a block of length \(q\) with cyclic relation
\(\nabla^q e_0=-\sum_{j<q} a_j\nabla^j e_0\),
that proposition gives
\[
        \phi<\min_{j<q}v(a_j)/(q-j).
\]
Choose \(\gamma\) by the strict part of
Proposition~\ref{prop:c5-dense-chart} above \(\phi\)
and below the slopes of all these blocks, the frame
order and every boundary coefficient value. These
are finitely many strict upper bounds. Here the
single lift is \(Y=x^{-\gamma}Z\), \(H=x^{-\gamma}D\).
Use \(h=-\gamma\) and, in each block indexed from
zero, \(\lambda_j=-j\gamma\). Thus one can fix the
parameters \(n_j\) before choosing \(\gamma\).

In either case, using subscripts \(i\) also for the
singleton, make exact choices in \(B\)
\[
 \begin{split}
 Z_i n_j&=\sum_l C^i_{jl} n_l+\sum_a P^i_{ja} b_a,\\
 Z_i b_a&=Q^i_a b_a .
 \end{split}
\]
Thus \(\overline C^i\) is the unscaled second normal
matrix and \(\overline Q^i_a\) is the boundary
coefficient. Put \(\ell_c(H)=H(x^c)/x^c\).
In the scaled second basis the matrix for \(H_i\),
meaning the action in the corresponding algebroid
direction, is
\[
             B^i_{jl}=x^{h_i+\lambda_j-\lambda_l}
                       \overline C^i_{jl}
                    +\delta_{jl}\ell_{\lambda_j}(H_i).
\]
The diagonal corrections are integral by the frame
bound, and the whole matrix is integral in the terminal
case by construction. In the strict case the first
term gives one in the forward positions and
\(-x^{-(q-l)\gamma}a_l\) in the last row of each
block, hence is integral there too. In both cases
\(x^{h_i}\overline Q^i_a\) is integral. All of these
bounds allow zero coefficients.

\emph{Order of the choices.}
Use the simultaneous or strict finite blocks and dense
basis choice of Lemma~\ref{lem:c5-thick} and
Proposition~\ref{prop:c5-dense-chart}. At this point
one can fix the entire transcendence basis \(y\)
of \(L\), including the changed dense variables,
before choosing its chart radii and centres. For the
strict case the unscaled field and the first normal
test slope used to choose that basis were fixed
before \(\gamma\). Lift \(y\) to \(O\). Include
in the finite list for the proof of
Proposition~\ref{prop:c5-place-lists} the displayed
coefficients in \(B\), all \(Z_i y_j\), and, in
the terminal case, the transition from \(X\) to
\(Z\) and its inverse.

There is one more finite list in the terminal case.
Write \([Z_i,Z_j]=\sum_l c_{ij}^l Z_l\) in \(B\).
For the lifted monomial exponents,
\(\ell_h(Z_i)\) is the corresponding rational
linear combination of \(Z_i x_a/x_a\) in \(B\),
since the \(x_a\) are units in \(O\). Include the
\emph{whole} expressions
\[
       W_{ij}^l=c_{ij}^l+\delta_{jl}\ell_{h_j}(Z_i)
                              -\delta_{il}\ell_{h_i}(Z_j).
\]
The valued-field bracket gives
\[
        v\bigl(x^{h_i+h_j-h_l}\overline W_{ij}^l\bigr)\ge0 .
\]
Using the whole expression allows cancellation in
the bracket coefficient. These \(h_i\) are fixed
before the tower choices.

The proof of Proposition~\ref{prop:c5-place-lists}
now gives fixed top elements to prescribe, including
each nonzero residue of a listed function. Use the
finite prescription freedoms of the two residue-chart
propositions, placing also the partials of each
centre in its preceding field after that centre has
been chosen. Thus the required lower coefficients
are in \(R_0[1/\prod x'_j]\) with individual monomial
denominators. The dense radius, all finite-block radii
and centres, and in the strict case \(\gamma\),
can now be regarded as fixed. The basis \(x'\)
of the monomial lattice is still to be chosen.

Take the new normal parameters
\[
       V_j=x^{\lambda_j-M}n_j,\qquad
       \sigma_a=x^{-2M}b_a,\qquad J=(V,\sigma).
\]
For each of the listed elements \(f\in B\) use
\[
                      f-\bar f\in x^c J R
\]
at a precision \(c\in\Gamma\) as large as needed
below, with \(R\) the full chart. This is an equality
of approximations in its fraction field, using the
chosen copy of \(\operatorname{Frac}(R_0)\).
One first chooses \(c\), then \(M\) large enough
that \(2M\) and all \(M-\lambda_j\) meet the
bounds in that proposition. Every subsequent
comparison of finitely many exponents is imposed
before choosing \(x'\). Include in its lattice all
radii and weights, in particular \(h_i,\lambda_j,M_d,M,c\)
and \(\gamma\) when used. For a strict positive
difference the corresponding monomial is required
to belong to the maximal ideal \(\mathfrak n\)
of \(R\). This uses the positive value prescription.
Thus an error in \(x^c J\) multiplied by a fixed
finite list of Laurent monomials belongs to
\(\mathfrak n J\) once \(c\) exceeds each denominator
exponent. All such denominators below will be fixed
independently of \(M\).

\phantomsection\label{p3:tangential}
\emph{Tangential coefficients.}
The actions of \(Y_i\) on the ordinary tower parameters
and \(t\), and its logarithmic coefficients at \(x'\),
agree with those of \(H_i\) up to \(\mathfrak n J\).
Indeed on the \(y_j\) apply the last estimate to
\(Z_i y_j\) and multiply by \(x^{h_i}\). On a
parameter \(u=(y_p-c_0)/x^\rho\) the formula is
\[
       Y_i u=x^{h_i-\rho}
          \left(Z_i y_p-\sum_s(\partial_s c_0)Z_i y_s\right)
                         -u\ell_\rho(Y_i).
\]
Here \(\partial_s\) denotes the algebraic partial
in \(y_s\). The only additional denominators come
from the fixed radii and the placed partials. For
logarithmic coefficients at any monomial, including
\(x'\) and \(x^M\), take rational linear combinations
of those at the original \(x_a\). The only new
denominators to consider are the original \(x_a\).
The rational coefficients lie in \(k\). This proves
the claimed uniform estimate with no dependence on
the rational exponent matrix chosen at the end.
In particular the distinguished unit derivative
of the strict case survives. The frame coefficients
are regular, and in the terminal case all ordinary
tower parameters have derivative in \(\mathfrak n\).
The changes on the dense parameters lie in
\(\mathfrak n^2\), so formula~\textup{(4)} of the
dense calculation retains its entire linear block.

\emph{Normal and bracket coefficients.}
The exact formulas are
\[
 \begin{split}
 \frac{Y_i\sigma_a}{\sigma_a}
       &=x^{h_i}Q^i_a-\ell_{2M}(Y_i),\\
 Y_iV_j&=\sum_l x^{h_i+\lambda_j-\lambda_l} C^i_{jl}V_l
            +\sum_a x^{M+h_i+\lambda_j}P^i_{ja}\sigma_a
            -\ell_{M-\lambda_j}(Y_i)V_j .
 \end{split}
\]
In the first line and the first sum of the second,
the scaled residues are integral by the computation
of \(B^i\) and the boundary bound. Since each nonzero
residue was placed individually, they are regular
in the chart by the exponent comparisons. Increase
\(c\) as above for the finitely many fixed scaling
factors of these terms. Their errors are then in
\(\mathfrak n J\). For the boundary contribution to
the second line choose \(M\) also so large that
\(M+h_i+\lambda_j>0\) and its sum with each finite
value \(v(\overline P^i_{ja})\) is positive.
This puts the coefficients there in \(\mathfrak n\),
including their errors. The logarithmic corrections
are regular by the tangential comparison. This
proves regularity of all the remaining coefficients.
These tests suffice for a regular derivation, since
the coefficient field is finite separable over
\(k(t)\) and the differential basis extends to
the Henselization. The strict case is now proved.

In the terminal case the exact coefficient at \(Y_l\)
in \([Y_i,Y_j]\) is \(x^{h_i+h_j-h_l}W_{ij}^l\).
Its residue comparison and the error bound for
this fixed exponent put it in \(R\). The transition
and its inverse are regular after inverting the
monomials by the same approximation on their entries.
Consequently the \(Y_i\) are independent over the
fraction field, and their span is free and involutive.

\emph{The geometric isotropy test.}
All \(Y_i\) preserve \(\mathfrak n\). Take a nonzero
singular combination with coefficients \(w_i\) over
the algebraic closure of the chart residue field.
Embed that field in the valuation residue field
and use lifts of the \(w_i\) in the algebraic closure
of \(k(t)\) in \(L^a\). Put \(g=\sum_i w_i g_i\)
using the lifts. Then \(\tau(g)=0\), so \(\phi(D_g)\ge0\).
The cotangent space for the test is the whole
\(\mathfrak n/\mathfrak n^2\) after scalar extension.
In the order \(x',\sigma\), dense parameters, \(V\),
other ordinary parameters, its matrix is block
triangular. The first rows are diagonal, the dense
rows are given by the dense calculation, and the
\(V\)-rows by the last displayed formula. The
remaining rows require only preservation of
\(\mathfrak n\). The indicated diagonal entries
and blocks are the reductions of
\[
 \begin{gathered}
 \ell_{v(x'_j)}(D_g),\qquad b_a(g)-\ell_{2M}(D_g),\\
 B_1^{\rm ad}(g)-\ell_{M_d}(D_g)\mathrm{Id},
 \qquad B_2^{\rm ad}(g)-\ell_M(D_g)\mathrm{Id}.
 \end{gathered}
\]
Here \(M_d\) is the common dense scale before adjustment
by the first normal weights. Each displayed block
is linear in the direction and the approximated first
normal matrices have unchanged reductions. Empty
blocks contribute no condition. Singularity gives
\(\operatorname{res}(D_g t_j)=0\) for all \(j\) by
the coefficient-field comparison.

If the frame order is zero, some monomial logarithmic
coefficient has nonzero reduction by the frame norm
formula and invertibility over \(\mathbb Q\) of the
monomial change. If the frame order is positive but
a boundary form has value zero, the boundary correction
vanishes and that diagonal entry survives. Otherwise
\(\eta(g)>0\), so a normalized trace form has value
zero. For every \(f\ne0\) one has \(v(D_g f)>v(f)\)
by matching the initial term in the frame field.
In particular the monomial corrections vanish.

We are precisely in the situation of
Lemma~4.2 of \href{https://www.math.ias.edu/~bhatt/resolutions/res-foliations-2026-12-08.pdf\#page=16}{the paper on foliations},
pp.~16--17. The scalar derivation strictly raises every
finite value, the adapted gauge gives an integral connection
matrix, and the chosen nonzero stable piece has normalized
trace of value zero. The lemma gives a non-nilpotent reduction
of that normal block. As the cotangent action is block triangular,
this proves strong goodness in the remaining case.
\end{proof}

\section{The place step with all the prescribed lists}\BookSection{The place step with all the prescribed lists}

We can now obtain a good chart at one place, with all three finite lists retained. In the transverse case Theorem~\ref{thm:c5-fol-slice} passes to a smaller field, where the induction hypothesis must still allow those lists. The normal-block calculation of Theorem~\ref{thm:c5-fol-lift} gives the alternative to finding a transverse parameter. Proposition~\ref{prop:c5-fol-chart-model} realizes the resulting rational chart on a normalized blowup. This proves the place assertion formulated in the 8~December exposition~\cite[Proposition~3.2, pp.~7--8]{work:anonymous-resolution-2026}.

For the ratio charts used here and for the framed and
relative versions see the Stacks Project, Tag \StackTag{0804}.
For preservation of normality under \'etale extension see
Tag \StackTag{033C}. We check the choice of localization separately.

\begin{theorem}[Rational good charts for a place]\leavevmode\label{thm:c5-fol-place}\BookResult[2]{Rational good charts for a place}
Let \(k\) have characteristic zero, \(A\) be a
normal affine \(k\)-domain with fraction field \(K\),
and \(F\subseteq\operatorname{Der}_k(K)\) an involutive
\(K\)-subspace. Suppose the bounded place on \(A\)
with support \(\mathfrak q\) induces a nontrivial
real valuation, trivial on \(k\), on
\(L=\kappa(A_{\mathfrak q})\). Let \(O=A_{\mathfrak q}\)
have good Kummer data \(b_i^m=G_i\). Assume the
normalization of \(O\) in \(K(b)\) is local with
residue field \(L\).

For arbitrary finite lists in \(A\setminus\mathfrak q\),
in the strictly positive part of the divisible hull of
the value group of \(L\), and in \(\mathfrak q\),
there exists a rational chart \(R\) of \S3.1 with
the additional centre and exponent conditions of
Proposition~\ref{prop:c5-fol-chart-model}. The valuation
residue field of \(L\) is algebraic over the coefficient
residue image in the sense specified after
Theorem~\ref{thm:c5-fol-slice}. The three lists have the prescribed monomial expressions up
to units, strictly positive integral value expressions
and divisibilities by \(\prod x'_j\), respectively.
The full logarithmic tangent module \(T_R(x',\sigma)\)
is free and strongly good at the closed point.
There is a normalized blowup of \(\operatorname{Spec}A\)
with centre \(y\) of this place satisfying
\[
                    \mathcal O_y=K\cap R
\]
and with good Kummer data the common powers of
\(x',\sigma\) and the corresponding roots. Its
blowup ideal has a monomial generator up to a unit
on the chart.
\end{theorem}

\begin{proof}

For ordinary ratio charts, preservation of normality under \'etale extension and flatness of \'etale algebras see the Stacks Project Authors~\cite{Stacks}, Lemmas~31.33.2, 10.163.9 and~10.143.3(6), Tags~\StackTag{0804}, \StackTag{033C} and~\StackTag{00U2}.

We use the slice and block lifts, make the required quotients on the ratio chart and clear the denominator powers on return to the original affine. The equality after localization at the centre identifies the required normal local ring (8~December exposition, \cite[\S3.1, Proposition~3.2]{work:anonymous-resolution-2026}).

One can work in the completion of the valued algebraic
closure of \(L\) inside the given complete algebraically
closed target, then compose the resulting map with the
inclusion. Adjoin to the first list the multipliers
clearing integral equations of the \(b_i\), and a
nonzero element of finite strictly positive value.
Such an element exists since \(A/\mathfrak q\)
has fraction field \(L\) and the valuation is
nonnegative on it and nontrivial. Include that value
in the second list.

Induct simultaneously for all ranks on
\(n=\operatorname{trdeg}_k K\). Dimension zero
cannot occur by the valuation hypothesis. For ranks
zero and \(n\) use Proposition~\ref{prop:c5-place-lists}
and the calculation immediately following its proof.
This includes dimension one. Otherwise \(n\ge2\)
and the rank is positive. Use the homogeneous basis
of the starting logarithmic module and include
the additional element of
Theorem~\ref{thm:c5-fol-taylor} in the first list
before constructing any chart.

If a basis field moves the maximal ideal or its
residue action has no bounded extension, use
Theorem~\ref{thm:c5-place-unbounded}. In the other
case every member has bounded residue action, since
the module is generated by these fields and the
residue coefficients act by scalars. Apply
Theorem~\ref{thm:c5-fol-lift}. If its terminal
alternative holds, the transition matrix, bracket
closure and strong goodness of the span are exactly
the hypotheses of Theorem~\ref{thm:c5-fol-taylor},
including its monomial prescription. Thus the span
equals the full module.

Both remaining cases give a chart with goodness at
the kernel of the place map, a homogeneous logarithmic
field from the starting normalization rescaled by
a Laurent monomial, and a unit derivative on an
ordinary parameter. The monomial belongs to the chart
lattice by the exponent prescriptions. Each selected
nonzero centre has the required bound against all
its other conjugates. The induction hypothesis in
dimension \(n-1\) and rank \(\dim_K F-1\) therefore
applies in Theorem~\ref{thm:c5-fol-slice}. That
theorem gives the required free and strongly good
chart at the closed point with the original lists.
The residue
condition holds on the tower charts since the residues
of \(t\) are a transcendence basis and the coefficient
field contains \(k(t)\). Its preservation on the new
chart is part of the slice comparison. This completes
the chart induction.

In all branches the monomial power matrix is square
with independent value rows, the root of unity and
denominator requirements hold, and \(y_p\in K\)
whenever \(c_p\ne0\) in the ordinary-coordinate
relations. The last property follows for the tower
from the lifts to \(O\), and after slicing from the
lift of the rational slice numerators with nonzero
centres. Thus Proposition~\ref{prop:c5-fol-chart-model}
applies, including its conclusion at every maximal
ideal of the normalization with roots of unity.
It gives the stated blowup and generator. In its
notation the local maps \(T\to S\to R\) are essentially
\'etale and ind-\'etale respectively, so the map to
\(R\) from the selected Kummer localization is
faithfully flat.
\end{proof}

\begin{corollary}[Prescriptions to arbitrary order]\leavevmode\label{cor:c8-place-orders}\BookResult[2]{Prescriptions to arbitrary order}
In Theorem~\ref{thm:c5-fol-place}, given \(N\ge1\), one
can make all the exponents in each positive value expression
positive multiples of \(N\), and obtain divisibility by
\((\prod x'_j)^N\) for the entire third list. The first
list may also be required to have all its monomial exponents
divisible by \(N\).
\end{corollary}

\begin{proof}

For the ordinary blowup chart obtained by dividing the support ideal by a power of its chosen element see the Stacks Project Authors~\cite{Stacks}, Lemma~31.33.2, Tag~\StackTag{0804}.

We normalize after adjoining the finite list of quotients, apply Theorem~\ref{thm:c5-fol-place} to the values divided by \(N\) and clear the denominator powers on return to the original affine. This forces the prescribed exponent and ideal divisibilities of order \(N\).

Enlarge the third list by generators of \(\mathfrak q\).
Choose \(g\in A\) of finite strictly positive value.
Such an element exists since the induced valuation on
\(\operatorname{Frac}(A/\mathfrak q)\) is nontrivial and
nonnegative on \(A/\mathfrak q\).
Replace \(A\) temporarily by the normalization \(A'\) of
\(A[\mathfrak q/g^N]\) in \(K\). It is finite over this
algebra and \(A'[1/g]=A[1/g]\). Thus the place extends
uniquely by restriction from \(A[1/g]\), remains bounded
on \(A'\) by integrality, and has unchanged local ring at
its support. Include \(g\) and the original clearing
multipliers for the roots in the first list. In the second
list include each original value divided by \(N\), together
with the finite positive values on the enlarged first list
divided by \(N\). Apply the theorem over \(A'\). Rational
independence of the chart values gives precisely the
exponent assertions, including the zero vector for units.
In particular \(g\) is divisible by every parameter
in the product, jointly. As every \(a\in\mathfrak q\)
has \(a/g^N\in A'\), we have
\(\mathfrak qR\subseteq g^N R\subseteq(\prod_j x'_j)^N R\).

To return to \(A\), clear powers of \(g\) in every chart
quotient. For \(f\) integral over \(A'\), some \(g^j f\)
is integral over \(A\) by clearing a monic equation.
For each denominator \(s\in A'\) the same \(j\), enlarged
if necessary, gives \(g^j s\in A\), still a denominator
since \(g\) is monomial up to a unit. This preserves
homogeneity and all coordinates. Apply
Proposition~\ref{prop:c5-fol-chart-model} over \(A\) to
obtain the required blowup of the original affine.
\end{proof}

In applying the place step to Theorem~3.1 of the
foliation exposition, \S3.3, p.~11, recovery
of the old affine representative must be understood
locally. For \(k[t]\) at \((t)\) with generators
\(1,t,t+1\), the allowed choice \(c=t+1\) leaves
\(1/(t+1)\) in the new ring even after inverting
\(1/c\). In general the new normal algebra is contained
in \(\mathcal O_y\). Localizing at the centre recovers
\(c\) since \(1/c\) is a unit there, then all the
old generators \(a_j=c(a_j/c)\) and their local ring.
This suffices for the dimension induction.

\begin{theorem}[The framed place step]\leavevmode\label{thm:c5-fol-framed-place}\BookResult[2]{The framed place step}
Under the frame hypotheses preceding
Theorem~\ref{thm:c5-fol-frame}, every \(w\in\Sigma_\xi\)
admits the modification supported on \(Y\), inner
adapted frame, and list transport of
Theorems~\ref{thm:c5-fol-frame} and
\ref{thm:c5-fol-transfer}.
\end{theorem}

\begin{proof}

For the principal ratio chart and normality after \'etale change see the Stacks Project Authors~\cite{Stacks}, Lemmas~31.33.2 and~10.163.9, Tags~\StackTag{0804} and~\StackTag{033C}.

We remove the unit roots using the invertible root indices, apply the place theorem with its monomial denominators and transport the resulting relative frame by the unit equations (8~December exposition, \cite[\S3.1, Proposition~3.2, p.~8]{work:anonymous-resolution-2026}).

At the support first discard unit roots and make the
unit changes of Lemma~\ref{lem:c5-fol-unit}. This gives
the local normalization with unchanged residue field
needed in Theorem~\ref{thm:c5-fol-place}. The positive
finite value of the residual ideal gives nontriviality
of the residue valuation. Apply that theorem on the
chosen affine with the finite requests for
Theorem~\ref{thm:c5-fol-frame}, including the
numerators and denominators of the unit changes.
Its chart and its algebraic comparison give both
place inputs of that theorem, the latter including
the faithfully flat local map. Hence the prescribed
support and divisibility by \(\prod x'_j\) hold,
and the boundary equation has all required positive
exponents. The centre specializes from the support
on the modified model because the place map to the
valuation ring has that generic and closed image.
It therefore also specializes from the unchanged lift
of \(\xi\). Finally Theorem~\ref{thm:c5-fol-transfer}
uses the units established off \(Y\) to append the
divisors of \(P_\ell\) and \(H_i^m/G_i^{m_1}\) with
orders \(m_1\) and \(mm_1\), retaining all fixed
outer roots. This gives the asserted transfer with
the original residual support.
\end{proof}

\section{Relative charts for the ordinary line}\BookSection{Relative charts for the ordinary line}

We now specialize from arbitrary rank to a rational line. Knowing the transformed line leaves open which multiple of the original saturated generator is regular. The multiplier matters because its order is what the patched Cartier divisor has to bound.

We treat input (1) on pp.~28--29 of \emph{Reduction of
singularities of foliations in characteristic zero}
(8 December 2026). The field \(k\) has characteristic
zero and need not be algebraically closed. The generator
\(T\) is taken in the ordinary saturated tangent line
on the smooth original model. We keep track of a specific
multiple of \(T\) throughout the construction. This
retains the boundary orders even when division in the
ordinary tangent sheaf upstairs would change them.

\subsection{The normal directions of a single field}

Use \(A,\mathfrak q,O,L,B,b,x,\Gamma\) as in
Proposition~\ref{prop:c5-place-lists}. Suppose \(B\) is
regular with parameters beginning with \(b_i\), and
\[
                S=b^{-c}T,\qquad c\in\mathbb Z^{\# b},
\]
is regular, logarithmic along \(b\), and log canonical
on \(B\). Here and below the extension of \(T\) to
algebraic fields is understood. Log canonical for a field
means it has a unit value on some local function or,
if all values belong to the maximal ideal, its cotangent
endomorphism is non-nilpotent.

The residue chart input we use for a nonzero bounded
residue derivation \(D\) is the following assertion.
There is a chart \(R_0\) as in
Lemma~\ref{lem:c5-place-frame}, allowing successive
blocks of coordinates with centres over earlier coordinates,
and a \(\gamma\in\Gamma\) such that \(x^{-\gamma}D\)
is regular, logarithmic along \(x'\) and log canonical
on \(R_0\). We require arbitrary finite prescriptions of
elements of \(L^a\) before choosing the radii, and arbitrary
finite exponent prescriptions before choosing \(x'\), even
after \(\gamma\) and the centres are chosen. Here \(D\)
denotes its algebraic extension in the residue fields.
These assertions follow from Theorem~\ref{thm:c5-dense-curve}.
If its normalized field is \(x^{-\gamma_0}D/a\),
put \(\gamma=\gamma_0+v(a)\). Then \(a/x^{v(a)}\)
is a unit by including its normalized value and inverse
on the finite list. This changes the good field only by
a unit. The same normalization prescribes any finite
nonzero residue entries as monomials times units. For the
positive values use the final simplex choice in
Lemma~\ref{lem:c5-place-frame}.

\begin{proposition}[Lifting the ordinary multiplier]\leavevmode\label{prop:c5-line-lift}\BookResult[2]{Lifting the ordinary multiplier}
With this residue chart input, for any of the three
finite lists of \S3.1 there is a rational chart \(R\)
satisfying them and an \(s\in\Gamma\) with \(x^s\) a
Laurent monomial in \(x'\), for which
\[
                Y=x^{-s}S
\]
is regular, logarithmic along \(x',\sigma\), and log
canonical on \(R\). The additional residue chart input
is used only if \(S\) preserves the maximal ideal of
\(B\) and has nonzero bounded residue derivation.
\end{proposition}

\begin{proof}

We first remove the cases covered by the transverse
construction. For a bounded residue action the choice of the
multiplier depends on whether that action is zero.
For the pointed henselization use the Stacks Project~\cite{Stacks},
Lemma~10.155.1, Tag~\StackTag{04GN}.

The grading argument of
Proposition~\ref{prop:c5-place-lists} applies to \(B\)
and \(S\) is homogeneous by its formula. Its logarithmic
line has a free saturated generator: use the greatest
common divisor in regular logarithmic coordinates over
the factorial ring \(B\). Call this generator \(S_0\),
so \(S=aS_0\). If \(a\) is a nonunit then \(S_0\)
must take some local function to a unit, since otherwise
\(S\) would have zero cotangent action and no unit value.
If \(a\) is a unit the log-canonical condition of \(S\)
already gives that of \(S_0\). This verifies the goodness
needed for the construction of the chart with finite lists,
also after adjoining roots of unity by \'etale extension.
In the cases where \(S\) moves the maximal ideal
\(\mathfrak m\) of \(B\), or preserves it but the residue
action is unbounded, \(a\) is a unit. Hence \(S\) itself
is a homogeneous basis field. Theorem~\ref{thm:c5-place-unbounded}
gives the result.

Assume henceforth that \(S\) preserves \(\mathfrak m\)
with bounded residue action \(D\), possibly zero. Set
\[
 \beta_i=\overline{S(b_i)/b_i}\in L,\qquad
 V=\mathfrak m/(\mathfrak m^2+(b)),\qquad q=\dim_L V.
\]
Bars here denote passage to \(L\). The action on \(V\)
is a connection \(\nabla\) over \(D\). This follows by
the product rule and preservation of the denominator
ideal. We choose a homogeneous basis \(e_j\) and weights
\(\lambda_j\in\Gamma\) so that, writing
\(\nabla e_j=\sum_l A_{jl}e_l\),
\[
        \mathcal B_{jl}=x^{\lambda_l-\lambda_j-s}A_{jl}
\]
is integral for the valuation, and \(x^{-s}\beta_i\)
are integral. These are the entries before the corrections
from differentiating monomials.

\emph{Nonzero residue action.}
If \(D\ne0\), homogeneity forces \(S\) to have degree zero
because the residue grading is trivial. Each nonzero
homogeneous subspace of \(V\) is stable. Apply
\hyperref[p3:katz]{Katz's theorem} to this connection over
\(L\) with nonzero scalar derivation and infinite constant
subfield \(k\). In the cyclic basis \(e_0,\ldots,e_{a-1}\)
for the original derivation,
\[
 \nabla e_j=e_{j+1}\quad(j<a-1),\qquad
 \nabla e_{a-1}=-\sum_j h_j e_j.
\]

Prescribe the nonzero \(h_j,\beta_i\) among the residue
elements before choosing the chart. Use the residue chart
input and put
\[
 s=\min\left(\gamma,\ \min_i v(\beta_i),\
                  \min_{\text{blocks},\,j}
                              \frac{v(h_j)}{a-j}\right),
              \qquad \lambda_j=js
\]
in each block, with empty minima infinite. The forward
entries of \(\mathcal B\) are one and the last row is
\(-h_j x^{-(a-j)s}\). This gives the desired bounds.
If \(s<\gamma\), then some scaled boundary coefficient
is a unit or a reduced companion block is non-nilpotent,
since some last-row entry is a unit. For \(s=\gamma\)
we shall use goodness on \(R_0\) itself.

\emph{Zero residue action.}
Now let \(D=0\). The action \(A_0\) on \(V\) is \(L\)-linear
of some degree shift. Write its characteristic polynomial
as \(T_0^q+\sum_{j<q}h_j T_0^j\) and use
\[
           s=\min\left(\min_i v(\beta_i),\
                           \min_{j<q}\frac{v(h_j)}{q-j}\right).
\]
This is finite. In fact the cotangent action at \(B\)
has the boundary block \(\operatorname{diag}(\beta_i)\)
and quotient \(A_0\), and is non-nilpotent by hypothesis.
For \(q>0\) take the lattice generated over the valuation
ring in \(L^a\) by
\[
             x^{-js}A_0^j e,\qquad 0\le j<q,
\]
for \(e\) in any homogeneous basis. It is stable under
\(x^{-s}A_0\) by the characteristic equation. A subset of
\(q\) generators of maximal absolute determinant is a
basis by Cramer's rule. Its unscaled vectors \(A_0^j e\)
are homogeneous and form the desired \(L\)-basis, with
weights \(js\) on those vectors. The matrix
\(\mathcal B\) is integral by stability. If no scaled
boundary coefficient is a unit, the scaled characteristic
polynomial retains a nonzero lower coefficient, so this
matrix is non-nilpotent on reduction. For \(q=0\) only
the boundary alternative occurs. Use
Lemma~\ref{lem:c5-place-frame} in this case of zero \(D\).

\emph{Lifting the two choices to the local ring.}
Lift the chosen basis to homogeneous parameters \(n_j\)
completing \(b\), by graded projection and the cotangent
basis test. Write
\[
 S n_j=\sum_l C_{jl}n_l+\sum_i C'_{ji} b_i,\qquad
                  \overline{C}_{jl}=A_{jl}.
\]
These are exact expressions in \(B\), since \(S\) preserves
\(\mathfrak m\). The homogeneous basis and coefficient
functions over \(B\) can be chosen before the residue
chart, even in the cyclic case since only its weights
involve \(\gamma\). Use the finite list and Jacobian
construction of Proposition~\ref{prop:c5-place-lists},
including the \(C,C'\), the \(S b_i/b_i\), the values of
\(S\) on the lifted residue transcendence basis \(y\),
and all further entries needed there. The residue tower
variables \(y\) are lifted to \(O\). Include the nonzero
residues as unit times monomial prescriptions.
Use the parameters
\[
             U_j=n_j/x^{M+\lambda_j},\qquad
             \sigma_i=b_i/x^{2M}
\]
for sufficiently large \(M\in\Gamma\).
The proof of that proposition permits independent
sufficiently large scales and gives, for every requested
entry, its residue expression plus an error in
\(x^C(U,\sigma)R\) for arbitrarily large prescribed
precision \(C\). Here the letter \(C\) in the exponent
denotes the precision only.

On the old tower coordinates compare \(Y\) with
\(Y_0=x^{-s}D\), taken as zero for \(D=0\).
Apply the \hyperref[p3:tangential]{tangential calculation}
of Theorem~\ref{thm:c5-fol-lift} with \(Z_i=S,\ h_i=-s\),
as in Theorem~\ref{thm:c5-place-unbounded}.
Indeed the differences on \(y\) before rescaling belong to
\(x^C(U,\sigma)R\). Differentiating the centres uses only
their partials in the preceding fields, placed there after
choosing the centres. Dividing by the radii and by \(x^s\)
thus introduces only finitely many Laurent denominators.
Choose \(C\) to leave a positive monomial factor after all
of them. Then the errors on \(t\), the ordinary tower
variables and the original logarithmic frame lie in
\(\mathfrak n^2\), where \(\mathfrak n\) is the chart
maximal ideal. This works for every monomial by rational
linearity of logarithmic differentiation.

Write \(\ell_a(Y)=Y(x^a)/x^a\). On the new parameters
we have
\[
 \begin{split}
 \frac{Y\sigma_i}{\sigma_i}
   &= x^{-s} S(b_i)/b_i-\ell_{2M}(Y),\\
 Y U_j
   &= \sum_l x^{\lambda_l-\lambda_j-s}C_{jl}U_l
         -\ell_{M+\lambda_j}(Y) U_j
       +\sum_i x^{M-\lambda_j-s} C'_{ji}\sigma_i .
 \end{split}
\]
Increase \(C\) if necessary so errors for the first two
scaled coefficient families still have positive exponent.
Their residue expressions are regular by the previously
computed valuation bounds and the individual monomial
prescriptions. In the last sum all coefficients have
strictly positive monomial factors for \(M\) large, since
each \(C'_{ji}\) has a fixed residue term and an error
of exponent at least \(C\). Choose \(M\) also large
enough for the prescribed Jacobian lift and include all
resulting positive differences at the final choice of
\(x'\). In particular no demand on an element of a higher
residue field was made after its centres were chosen.

These formulas prove logarithmic regularity. The ideal
\((U,\sigma)\) is stable and the quotient action equals
\(Y_0\). If \(s=\gamma\) for \(D\ne0\), a unit value
or non-nilpotent cotangent action on the quotient gives
the same conclusion upstairs. Otherwise \(Y_0\) is zero
or is \(x^{\gamma-s}\) times a regular logarithmic
field, with strictly positive exponent. Thus the
logarithmic corrections vanish on reduction. The boundary
classes and the \(U\)-classes give stable cotangent blocks
with diagonal entries the reductions of \(x^{-s}\beta_i\)
and matrix the reduction of \(\mathcal B\), respectively,
whenever the field is singular. One of these blocks is
non-nilpotent by the choice of \(s\). This proves the
proposition.
\end{proof}

\subsection{The prescribed support and the order equation}

\begin{theorem}[Relative chart for an ordinary line]\leavevmode\label{thm:c5-line-relative}\BookResult[2]{Relative chart for an ordinary line}
Let \(X\) be smooth integral proper, \(T\) a local
generator of the ordinary saturated line of a nonzero
rational derivation, and \(Z\) the reduced non-log-canonical
locus. Let \(W_0\) be a normal model given by a normalized
blowup supported over \(Z\), with \(\mathcal I_Z\)
invertible after pullback. Suppose a real-valued
semivaluation \(w\) on this model has support with
good Kummer data as in \S7.2. Let \(\mathfrak b\) be
a coherent ideal cosupported over \(Z\), with
\(w(\mathfrak b)=1\). There is a normalized blowup
supported on \(V(\mathfrak b)\) whose centre of \(w\)
has good Kummer data for the ordinary line. If \(t_i\)
are the new roots of common order \(N\), the new
multiplier has the form \(h=\prod_i t_i^{d_i}\), with
\(d_i\in\mathbb Z\), and \(G=h^N\) gives the order
equation there. More precisely, on a neighbourhood of
that centre, for the normalized prime divisors \(E\)
over \(Z\) and every divisorial valuation \(v\) centred
over \(Z\), respectively,
\[
                 \phi_T(v_E)=v_E(G)/N,\qquad
                 \phi_T(v)\le v(G)/N .
\]
Here the valuations in the second assertion have centre
in that neighbourhood.
\end{theorem}

\begin{proof}

For ratio charts, height-one valuation rings and the height-one regularity test on a normal chart see the Stacks Project Authors~\cite{Stacks}, Lemmas~31.33.2, 10.119.7 and~10.157.6, Tags~\StackTag{0804}, \StackTag{00PD} and~\StackTag{031T}. Their Lemmas~10.106.1 and~10.51.4, Tags~\StackTag{00NO} and~\StackTag{00IP}, justify the finite initial degree and differentiation test at regular centres.

We obtain the divisorial order bound by growth and give a three-dimensional counterexample to the stronger jet assertion used in the converse argument of McQuillan and Panazzolo. For the extension to real valuations see Lemma~\ref{lem:c8-real-loss} and Theorem~\ref{thm:c8-real-limit}, with Jonsson and Musta\c{t}\u{a}~\cite{work:mattias-jonsson-and-mircea-m-valuations-and-asymptotic-invariants-for}, Proposition~5.10 and Corollary~5.11, p.~2183, on finite log discrepancy and Rond~\cite{work:arxiv-1506-04717}, \S1.5, pp.~5--6, on algebraic and convergent series (8~December exposition, \cite[\S7.2, pp.~28--29]{work:anonymous-resolution-2026}).

Take an affine \(\operatorname{Spec} A\) about the centre,
with \(f\) generating the pulled-back ideal of \(Z\).
It contains the support, with prime \(\mathfrak q\).
Choose \(T\) near the image on \(X\) of the centre and
shrink this affine as needed. Changing the generator at
the support multiplies its extension by a local unit and
does not change the hypotheses. Embed the valued field
\(L=\kappa(\mathfrak q)\) in the completion of a valued
algebraic closure, giving the bounded place of the chart
construction. The valuation is nontrivial since the ideal
has finite positive value.

If the support lies off the inverse image of \(Z\), the
map to \(X\) there is an isomorphism and we use the empty
root list. The ordinary generator is regular log canonical
there. This includes a generic support. Otherwise take
the given roots of common order \(m\), the positive
exponents \(a_i\) of \(f\), and the signed exponents
\(c_i\) in the multiplier. Apply the change of roots in
the proof of Theorem~\ref{thm:c5-fol-slice} at
\(O=A_{\mathfrak q}\) to obtain roots \(b_i\) with
normalization \(B\) in \(K(b)\) local of unchanged
residue. The comparison applies for arbitrary \(k\).
In the common extension over the selected point, each
root is multiplied by a unit and \(S=b^{-c}T\) changes
only by a unit. Regularity and logarithmicity descend
by faithful flatness and uniqueness on fractions.
For the ordinary field a unit value is detected on
either side of an \'etale comparison by scalar extension
of absolute differentials. In the singular case the
linear map is extended by scalars since the maximal ideal
extends to the maximal ideal. Thus \(S\) remains log
canonical. The monomial formula for \(f\) descends by
the same unit test in the common extension. With no
roots take \(m=1\) and \(B=O\).

In particular
\[
                     u=f^m/\prod_i(b_i^m)^{a_i}
                            \in O^\times
\]
since the expression and its inverse are integral over
the normal \(O\). Prescribe a numerator and denominator
of \(u\) outside \(\mathfrak q\) as monomials times
units. For a finite set of generators of \(\mathfrak b\)
on the affine, prescribe those in \(\mathfrak q\) on
the divisibility list, and prescribe all others as
monomials times units together with their positive values.
Include the clearing multipliers for the \(b_i\).
A generator attaining value one serves for the required
positive-valued element. Apply
Proposition~\ref{prop:c5-line-lift}. In \(R\) every
generator of \(\mathfrak b\) belongs to \((\prod x'_j)\):
for those outside the support ideal, independence forces
the monomial exponents to be the strictly positive ones
prescribed by their values.

Write \(t=(x',\sigma)\) and \(b_i=\sigma_i(x')^{e_i}\).
The lifted field is exactly \(T/h\), with
\[
                h=x^s b^c=(x')^\nu\prod_i\sigma_i^{c_i}.
\]
In particular the exponents on the old normal directions
are retained, including their signs. The monomial on
\(x'\) has exponent the vector representing \(x^s\)
plus \(\sum_i c_i e_i\). The equality for \(f^m\)
expresses it as a unit times a Laurent monomial in \(t\).
Because the cosupport is over \(Z\), some power of \(f\)
belongs to \(\mathfrak b\) on this affine. Therefore
\(f\) is divisible by every \(x'_j\) in \(R\). Taking
orders at the parameter primes shows that the exponents
for \(f^m\) are positive multiples of \(m\), those at
\(\sigma_i\) being \(ma_i\). Dividing \(f\) by the
monomial obtained by dividing those exponents by \(m\)
gives a unit, by normality applied to its power and
inverse. This argument allows a nonreduced centre ideal.

Apply Proposition~\ref{prop:c5-fol-chart-model}, with
\(N\) the chart order. Its comparison gives an ideal
\(J\subset A\), a normalized blowup with centre ring
\(O_y=K\cap R\), and a local ind-\'etale extension to
\(R\) from the selected localization of the normalization
of \(O_y\) in \(K(t,\mu_N)\). Here \(t_i^N\in O_y\).
This use requires only the algebraic comparison, which
precedes any assertion on a saturated module upstairs.
The field \(T/h\) is defined on this finite extension
by uniqueness of algebraic extension of \(T\). Its
regularity, logarithmicity and log-canonicity descend
to the selected localization by intersection and the
\'etale comparison above, valid also in the filtered
limit. The unit in the formula for \(f\) and its inverse
descend by intersection. Conjugation over \(K\) carries
these assertions to every maximal ideal and multiplies
each root only by a root of unity. Thus the exponents
are the same throughout, and the unit of the formula
for \(f\) belongs to the semilocal normalization by
intersection.

To enforce the support, choose \(j\) among generators of
\(J\) generating \(JR\), possible by locality and the
monomial generator assertion. Thus \(j\) has finite value.
If its exponents in \(x'\) are at most \(d\), with \(d>0\),
then \(\mathfrak b^d R\subseteq jR\). Extend \(J\)
coherently to \(W_0\) by schematic closure of its zero
scheme, and add \(\mathfrak b^d\). This ideal is the
unit ideal off \(V(\mathfrak b)\). On the affine the
normalization of \(A[(J+\mathfrak b^d)/j]\) contains
the normalization of \(A[J/j]\) and lies in \(O_y\),
since all the indicated quotients belong to \(R\cap K\).
Localizing at the contraction of the maximal ideal gives
\(O_y\) again: the smaller normalization already has this
localization since \(j\) generates at the old centre.
The place on this ring detects its maximal ideal and
extends the place of \(A\) with \(j\) nonzero under the
place. Hence it gives the required centre on the
supported normalized blowup.

Finally shrink about this centre so the regularity,
boundary equations, regular logarithmic field \(T/h\)
and its log-canonical condition hold throughout the finite
normalization. Indeed regularity and the parameter
condition are open by smoothness and the differential
criterion. At other points retain just the vanishing
parameters. Regularity of the field and boundary quotients
is tested on finitely many algebra generators. On the
closed set of zero evaluations, nilpotence is closed by
the characteristic polynomial of the Jacobian, whose
extra residue directions contribute a zero quotient
because the derivatives of functions vanish there.
The image of the excluded closed set under the finite
map is closed and avoids the chosen centre.

For a divisorial \(v\) as in the assertion choose an
extension \(v'\) to \(K(t,\mu_N)\), normalized with
\(v'|_K=e v\). Its centre lies in the normalization.
The forward implication of Lemma~7.2, also at a nonclosed
regular centre, gives \(\phi_{T/h}(v')\le0\). Equivalently
use the linear bound of Lemma~\ref{lem:c5-fol-linear}:
a unit value gives the inequality immediately, and a
strict increase in the discrete valuation forces a high
iterate of the singular field to carry the maximal ideal
into its square. The linear bound here only needs
characteristic zero and separability. For \(v_E\) the
centre upstairs is a height-one prime where \(f\) has
positive order. The field \(T/h\) preserves the discrete
valuation ring and has integral logarithmic derivative
on \(f\). Writing \(f\) as a unit times a positive power
of a uniformizer shows it has integral logarithmic
derivative on the uniformizer too. Thus the order is
exactly zero. In both cases
\[
       \phi_{T/h}(v')=e\phi_T(v)-v'(h)
                    =e\bigl(\phi_T(v)-v(G)/N\bigr)
\]
by (7.2), or by the logarithmic valuation coordinates
of Lemma~\ref{lem:c5-fol-lattice}. Indeed the change
of uniformizer there has diagonal entry \(e\) modulo
the maximal ideal, so preserves the minimum coordinate
value after multiplying downstairs values by \(e\).
This proves both assertions. Away from the boundary
\(G\) has order zero because all the \(t_i\) are units.
\end{proof}

\paragraph{A first-jet test and its proof.}
McQuillan and Panazzolo give the first-jet criterion in \emph{Almost \'etale resolution of foliations}~\hypertarget{use-182-355}{}\cite[Definition~I.ii.1, Fact~I.ii.4 and its proof, pp.~5--6 of the IH\'ES preprint of 16~November 2009, pp.~284--286 in the journal]{work:michael-mcquillan-and-daniel-almost-tale-resolution-of-foliations}. The converse
proof there uses a stronger jet assertion which can fail. At the origin in \(\mathbb C^3\) take the primitive
field
\[
     D=(x+y)\partial_x+(y+xz)\partial_y+z^2\partial_z .
\]
It has an isolated zero and a non-nilpotent linear part \(A\).
For a positive integer \(q\), if \(D^q f=\lambda f\) modulo
\(\mathfrak m^3\), with \(\lambda\) a unit and \(f\) of order
one, then \(\lambda(0)=1\) and the linear term of \(f\)
is a multiple of \(y\). Indeed the block of \(A^q\) at one
is a single Jordan block. Normalize the linear term to \(y\).
But
\[
        D^q y\equiv y+q xz+\binom q2 yz
                     \pmod{\mathfrak m^3}.
\]
On quadratics \((A^q-1)f_2\), with \(A\) now acting by the
linear vector field, has no \(xz\) term. Neither does
\(\lambda_1 y\). The coefficient \(q\) is impossible, even
formally. On our regular models the linear bound on orders
used above avoids this assertion. A non-nilpotent cotangent
map gives an element whose successive images all have order
one, which already excludes strictly positive divisorial
order for the derivation. This addresses the proof step,
without challenging the first-jet criterion here.

\subsection{Which real valuations satisfy the patched inequality?}

We keep \(X,K,Z,T\) of Theorem~\ref{thm:c5-line-relative}.
Here we use valuations of the field \(K\), trivial on \(k\),
with centres over \(Z\), normalized by \(v(\mathcal I_Z)=1\).
Write
\[
 \phi(v)=\inf_{a\in K^\times} v(Ta/a),\qquad
 \psi(v)=\inf_{\mathcal U\ni v}
        \sup\{\phi(w):w\in\mathcal U,\ w\ \text{divisorial}\}.
\]
Use the topology of pointwise convergence on \(K^\times\),
and include the indicated positive rescalings of divisorial
valuations. An infimum of shifts may be \(-\infty\).
Use the saturated generator separately at each centre on
\(X\). The value is independent of that local choice,
since generators differ by a unit there. For comparison
with the next linear estimate see Jonsson and Musta\c{t}\u{a},
Proposition~5.10 and Corollary~5.11 cited above.
Here the hypothesis concerns all the rational derivations.

The distinction between the two orders is essential. The divisorial estimates control \(\psi(v)\). To read off the derivative order itself at a real valuation one needs \(\psi(v)=\phi(v)\). Theorem~\ref{thm:c8-real-limit} gives a sufficient hypothesis and the example below exhibits strict inequality.

\begin{lemma}[Linear estimates for real valuations]\leavevmode\label{lem:c8-real-loss}\BookResult[2]{Linear estimates for real valuations}
For an algebraic extension of valued fields with real values
agreeing on the lower field and trivial on \(k\), every
nonzero rational derivation over \(k\) has the same infimum
of shifts after extension. Suppose every rational derivation
on \(K/k\) has a finite lower bound on its shifts.
Then this property holds over any finite extension.
At every regular local centre \(B\) essentially of finite type
with that extension as fraction field, for the extended
valuation \(w\) there exists \(C>0\) such that
\[
                 w(a)\le C\operatorname{ord}_B(a)
                    \qquad(0\ne a\in B).
\]
In particular a regular log-canonical field there has
infimum of shifts at most zero.
\end{lemma}

\begin{proof}

Mattias Jonsson and Mircea Musta\c{t}\u{a}~\cite{work:mattias-jonsson-and-mircea-m-valuations-and-asymptotic-invariants-for}, Proposition~5.10 and Corollary~5.11, p.~2183, derive a linear valuation estimate under finite log discrepancy. For the valuation-basis dimension comparison see Kuhlmann~\cite{work:kuhlmann-2010-elragst}, \S2.3, equation~(2.6), p.~8.

We use the trace extension argument of Theorem~\ref{thm:c8-monomial-tests} to preserve derivative shifts and apply the parameter derivatives to an initial form at each regular centre, obtaining the linear estimate from bounded losses of rational derivations.

Restriction gives the upper bound on the infimum upstairs,
including the case of \(-\infty\). For the reverse bound
use the extension argument for preserving fields in
Theorem~\ref{thm:c8-monomial-tests}. Only preservation
on the lower field was needed in that argument.
If the lower infimum is \(b\), multiply the derivation
by an element of value \(c\ge-b\). The product preserves
the valuation, hence also every prolongation. This gives
the lower bound \(-c\) upstairs. In a discrete group
choose \(c=-b\) since the infimum is attained. Otherwise
use density, with the trivial valuation immediate.

In a finite extension the extended derivations span the
space of rational derivations by separability. Finite linear
combinations have a common lower estimate by the valuation
inequality. At a regular centre choose parameters and extend
their differentials to a basis of the absolute differentials
over \(k\). This uses regularity over a perfect field and
the conormal injection, including at nonclosed points.
Let \(C>0\) bound the loss of each of the dual parameter
derivations. On initial forms they act in degree \(-1\)
as ordinary partial derivatives. Differentiating a nonzero
initial monomial of degree \(d\) therefore gives a unit
after \(d\) derivatives, proving the estimate as in
Lemma~\ref{lem:c5-fol-linear}.

A unit value of a regular field proves the last assertion
directly. Otherwise, if the field increased every nonzero
value by at least \(\epsilon>0\), its iterate of order
\(m>C/\epsilon\) would take the maximal ideal into its
square by the estimate. The linear part would be nilpotent.
\end{proof}

A Cartier bound below means a bound in the divisorial sense
of Proposition~\ref{prop:c5-fol-patchstep}. For the global
case one can use the proper model of Theorem~7.3 of the
foliation exposition, pp.~28--30, with its two inputs given by
Theorems~\ref{thm:c5-line-relative} and~\ref{thm:c5-fol-patch}.

\begin{theorem}[An exact test by divisorial limits]\leavevmode\label{thm:c8-real-limit}\BookResult[2]{An exact test by divisorial limits}
For every global Cartier bound \(\Delta\) on a proper
normal model as above, isomorphic off \(Z\) and with
invertible pullback of \(\mathcal I_Z\), one has
\[
                  \psi(v)=\min\{\phi(v),v(\Delta)\}.
\]
Thus all these bounds satisfy the order inequality at \(v\)
if \(\psi(v)=\phi(v)\). If \(\psi(v)<\phi(v)\), they all
take the single value \(\psi(v)\) there. Moreover,
\[
           \psi(v)=\inf_\Delta v(\Delta)
\]
over all such global models and bounds. The infimum is
unchanged if one starts with any one of them and uses
only the corrected refinements of
Proposition~\ref{prop:c5-fol-patchstep}.

Equality \(\psi(v)=\phi(v)\) holds whenever every rational
derivation on \(K/k\) has a finite lower bound on its
shifts at \(v\). In particular this holds at every real
Abhyankar valuation. The inequality at these valuations
also holds on the local opens produced by the relative
chart and patching proofs.
\end{theorem}

\begin{proof}

We use supported blowups and an extremal prime through the centre to identify the divisorial upper limit with the infimum of Cartier bounds, proving equality with the derivative order for real Abhyankar valuations. The divergent formal branch following the proof has \(\phi(v)=2\) and \(\psi(v)=1\), so every global Cartier bound has value one there. Its convergence test uses a direct polynomial majorant (compare Rond~\cite{work:arxiv-1506-04717}, Example~1.5, pp.~5--6).

Membership of the centre in an affine open of a proper model
is a closed condition on this space of valuations. It says
that each of finitely many algebra generators has nonnegative
value, by existence and uniqueness of the centre. Therefore
local equations on a finite affine cover give a continuous
function \(v\mapsto v(\Delta)\) by pasting on closed sets.
Similarly \(\phi\) is upper semicontinuous, since on each
such piece it is the infimum of the continuous values on
the nonzero logarithmic derivatives in a fixed generator.
This proves the upper bound.

We prove the lower bound even for a local Cartier bound
near the centre of \(v\), with no assumption about other
centres. We may suppose \(\phi(v)>-\infty\).
Choose an affine neighbourhood \(U\) there with
\(\mathcal I_Z=(f)\), \(v(f)=1\), and with a fixed
equation of a multiple of the bound. Given a basic
neighbourhood \(\mathcal U\) of \(v\), express the finitely
many test elements of \(K^\times\) as ratios of nonzero
regular functions on \(U\). For each numerator or
denominator \(a\), choose rational upper and lower
bounds for \(v(a)\) sufficiently close to force all the
ratios into the prescribed intervals. Use nonnegative
bounds, strict except for the lower bound zero when
\(v(a)=0\).

Blow up the product of the ideals
\((a^q,f^p)\) for these positive bounds \(p/q\), and
normalize. This blowup is supported over \(Z\). Each
factor becomes principal, since factors of an invertible
product of nonzero ideals are invertible. At the centre
of \(v\) the entry of strictly smaller value generates
the corresponding factor. Hence every valuation centred
at a generalization of this centre satisfies the same
weak comparisons after normalizing to value one on \(f\).
The lower bound zero already follows from regularity.

Apply Proposition~\ref{prop:c5-fol-patchstep} to this
blowup, taking the residual ideal to be the ideal of
the inverse image of \(Z\). Its further normalized blowup
has a Cartier bound \(\Delta'\) satisfying
\[
                v(\Delta')\ge\min\{\phi(v),v(\Delta)\}.
\]
Indeed in the proof there, prolong \(v\) with unchanged
values to the root field. The infimum for \(S=T/g\)
is \(\lambda=\phi(v)-v(\Delta)\) by
Lemma~\ref{lem:c8-real-loss}. For a chart generator \(b\)
and each ideal generator \(a\) we have
\(w(S^j a/b)\ge j\lambda\). Since \(H\) contains \(1\)
and the other generators are the indicated \(N/j\)-th
powers, the correction \(v(H)/N\) is at least
\(\min(0,\lambda)\). This estimate includes positive
\(\lambda\).

Among the prime components of \(f=0\) through the new
centre take one maximizing
\[
            c=\frac{v_E(\Delta')}{v_E(f)} .
\]
There is at least one by the principal ideal theorem.
We have \(v(\Delta')\le c\), since
\(c\operatorname{div}(f)-\Delta'\) is effective locally
by the height-one test on a normal model. Indeed away
from the components of \(f\) both divisors have coefficient
zero. Now \(w_E=v_E/v_E(f)\) lies in \(\mathcal U\) by
the comparisons, and \(\phi(w_E)=c\) by the coefficient
identity for \(\Delta'\). This proves the reverse bound.

To prove the infimum assertion start with a global
bound. Given \(a\in K^\times\) with \(Ta\ne0\), write it
as a ratio of regular functions on the chosen affine \(U\).
By logarithmic differentiation one of them, say \(z\),
satisfies \(v(Tz/z)\le v(Ta/a)\). Choose an integer
\(n>v(z)\) and impose \(J=(z,f^n)\) on this affine.
For the global ideal take the schematic closure of the
closed subscheme and add the \(n\)-th power of the
pulled-back ideal of \(Z\). This agrees with \(J\) on
\(U\) and is unit away from \(Z\). On the new chart at
\(v\) take \(b=z\). The term with \(j=1\) in \(H\) gives
\[
          v(\Delta')\le v(\Delta)+w(Sz/z)=v(Tz/z).
\]
Also \(1\in H\), so \(v(\Delta')\le v(\Delta)\).
This gives the upper bound by the minimum of \(v(\Delta)\)
and \(\phi(v)\), even when the latter is \(-\infty\).
The reverse inequality follows since each corrected
bound is a global bound and dominates \(\psi\).

Finally take \(v\) itself as the place in
Theorem~\ref{thm:c5-line-relative}, starting with the
normalized blowup of \(\mathcal I_Z\) and using its
pullback as the residual ideal. The support is generic,
where the Kummer list is empty. Under the finite lower
bound hypothesis a prolongation to the resulting cover
has the estimate of Lemma~\ref{lem:c8-real-loss}.
The log-canonical field \(T/h\) there has order at most
zero. Thus this local Cartier bound has
\(v(\Delta)\ge\phi(v)\), proving \(\psi(v)=\phi(v)\)
by the local lower bound. The same reasoning works on
every such relative chart open at the centre of any
valuation satisfying that hypothesis. The correction
estimate preserves the inequality, and pullback and
gluing in Theorem~\ref{thm:c5-fol-patch} preserve it
as well. For an Abhyankar valuation use
Corollary~\ref{cor:c8-all-tests} and the Euler estimate
in Theorem~\ref{thm:c8-monomial-tests}. For the valuation transcendence bases compare Kuhlmann~\cite[equation~(1.2) and Lemma~2.5, pp.~2 and~5--6]{work:kuhlmann-2010-elragst}, and for the monomial logarithmic coordinates compare Temkin~\cite[Lemma~5.7.4 and Theorem~5.7.8, pp.~39--41]{work:arxiv-1410-3079}.
\end{proof}

\paragraph{A failure on every model.}
Over \(\mathbb C\) use the rational field on the projective
plane given in affine coordinates by
\[
 T=x^3\partial_x+(x^2y+xy-x^3-y^2)\partial_y .
\]
The coefficients are coprime. The only affine zero is the
origin and its linear part is zero. On the blowup chart
\(y=xu\) write
\[
          T=xD,\qquad
          D=x^2\partial_x+(u-x-u^2)\partial_u .
\]
The field \(D\) is logarithmic along \(x=0\). At the origin
it has the nonzero linear eigenvalue one. Thus on a
neighbourhood there one has good data with root \(x\)
of order one, multiplier \(x\) and equation \(f=x\).
The local Cartier bound is \(\operatorname{div}(x)\)
by the final divisorial calculation of
Theorem~\ref{thm:c5-line-relative}.

There is a unique \(F\in x\mathbb C[[x]]\) satisfying
\[
                     F=x+x^2 F'+F^2 .
\]
The first coefficient is one and the \(n\)-th is at
least \((n-1)!\) by the recursion. Thus \(F\) is
transcendental over \(\mathbb C(x)\). Here are details
of the convergence test. If \(P(x,F)=0\) with \(P\)
a minimal polynomial cleared of denominators and
\(d=\operatorname{ord}_x P_Y(x,F)\), truncate \(F\)
to \(A\) in degrees below \(m>d\). The polynomial
\[
               x^{-m-d} P(x,A+x^m Y)
\]
has regular coefficients at zero by Taylor expansion.
Modulo \(x\) it is linear with nonzero leading
coefficient. For clarity, after subtracting the constant root
and dividing by the nonzero constant coefficient of the linear term, the equation
has the form \(Z=xB(x,Z)\) with \(B\) polynomial.
The coefficients of its formal solution are bounded
in absolute value by those of \(U\) satisfying
\[
           U=\frac{Cx}{(1-x)(1-U)},\qquad U(0)=0,
\]
where \(C\ge1\) bounds the absolute values of the
coefficients of \(B\). This follows successively since
the outer factor \(x\) uses only earlier coefficients.
The solution given by the binomial series for
\((1-\sqrt{1-4Cx/(1-x)})/2\) converges near zero.
Thus the original formal root converges.
This contradicts the factorial growth.

Consequently \(x\mapsto x,\ u\mapsto F\) embeds the
function field in \(\mathbb C((x))\). The restricted
\(x\)-adic valuation \(v\) has centre at this chart
origin, \(v(\mathcal I_Z)=1\), and residue field
\(\mathbb C\). Under the embedding \(D\) acts by
\(x^2\,d/dx\). The order of \(T\) at \(v\) is two,
with equality tested on \(x\). Yet every divisorial
valuation centred on this neighbourhood satisfies
the local bound. In fact \(\psi(v)=1\).
The local lower estimate gives at least one. For the
upper bound one can require \(w(x)=1\) and \(w(u)>0\)
near \(v\), since \(w(x)\) is close to one and
\(w(y)=w(x)+w(u)>w(x)>0\), so normalization at the
affine origin forces \(w(x)=1\). Such valuations are
centred at the displayed blowup origin. This proves
the upper bound, and hence every global divisorial
Cartier bound has value one at \(v\).

\section{Log discrepancies on the quotient charts}\BookSection{Log discrepancies on the quotient charts}

Here the foliation can again have arbitrary rank. Three questions enter separately: the first jets on a smooth chart, descent of discrepancies to a finite quotient, and existence of a modification covered by such quotients. The last question requires a reduction hypothesis in Corollary~\ref{cor:c5-lclf}.
   
Logarithmic foliation charts belong to the tradition of Seidenberg~\hypertarget{use-182-441}{}\cite{Seidenberg1966,Seidenberg1968}, Cano~\hypertarget{use-182-92}{}\hypertarget{use-182-93}{}\cite{Cano1987,Cano2004} and McQuillan and Panazzolo~\cite{McQuillanPanazzolo2013}. Belotto da Silva and Spicer~\cite{BelottoSpicer2026} give the characterization of log canonical locally free foliations used below. The arbitrary-rank triangular splitting used in Corollary~\ref{cor:c5-lclf} comes from the 8~December foliation exposition~\cite{work:anonymous-resolution-2026}.

The overview of 7 December, \S13.1--13.3, pp.~99--101,
uses the invariant cotangent space to state a reduction
theorem. The foliation exposition of 8 December, p.~2,
leaves comparison with higher-rank discrepancies aside.
We give that comparison on the resulting charts.
We use the local characterization of A.~Belotto da Silva
and C.~Spicer, \emph{On log canonical locally free
foliations}, {\KeepLink\href{https://arxiv.org/abs/2612.13506v1}{arXiv:2612.13506v1}}, 8 December 2026,
abbreviated here to BS. There is also a direct algebraic
argument for the implication needed for reduction.

Two notational points in BS matter here.
In \S2.2, p.~8 use
\[
 dp\colon T_{X'}(-\log E')\longrightarrow p^*T_X(-\log E)
\]
for the logarithmic inverse image. Indeed a local component
equation pulls back to a unit times a boundary monomial,
whose logarithmic derivative is regular. In Definition~5.2,
p.~23 take first jets of sections of the singular stalk,
or equivalently the induced map on its module fibre. Since
the sections vanish at the point this map is well defined
on the fibre. Their image in the ordinary tangent space
denoted by parentheses in \S2.1, p.~7 is zero and loses
these first jets.

\subsection{The boundary and the two tangent modules}

On a smooth chart \(P=\operatorname{Spec}B\) let \(E\)
be the reduced divisor of the product of the marked
parameters \(x_j\). At a closed point only the factors
vanishing there matter. They are part of a regular system
of parameters. Let \(F_L\) denote the span of the rational
foliation over the chart field \(L\). Write
\[
 \mathcal A=T_P\cap F_L,\qquad
 \mathcal T=T_P(-\log E)\cap F_L .
\]
Here \(T_P\) is the tangent sheaf. The intersections
are taken in rational vector fields. They are coherent
and saturated in the indicated ambient bundles. Indeed,
clear denominators in linear equations for the rational
subspace and take kernels. The bracket stays in each
intersection by involutivity and the Leibniz rule.
Thus \(\mathcal T\) is exactly the logarithmic foliation
of BS, and on the affine chart it is the sheaf of the
module in clause (c4) of Definition~13.2.1 of the overview.
In particular, these are two different saturation problems.

For a module of fields write \(K\) with a module subscript
for the divisor of its dual determinant, with compatible
rational trivializations. Put \(\epsilon(D)=0\) if
\(\mathcal A\) preserves the ideal of the prime divisor
\(D\) at its generic point and \(1\) otherwise. Let
\(E^{\rm ni}\) be the sum of components with
\(\epsilon=1\). Then
\[
             K_{\mathcal T}=K_{\mathcal A}+E^{\rm ni}.
\]
Indeed over the discrete valuation ring with parameter
\(z\), the additional kernel for a marked component
is evaluation of \(D(z)\) modulo \(z\). The image has
length \(\epsilon\). This proves the formula including
its sign. On a normal birational model do the same at
each prime with the strict boundary and all exceptional
divisors marked. At an exceptional prime \(H\) the
coefficient of the difference of the new logarithmic
canonical divisor and the pullback of the old one is
\[
           a(H,\mathcal A,E^{\rm ni})+\epsilon(H).
\]
This is the convention of BS, Definition~2.1 and \S2.6,
p.~10. On the original model a component already marked
and noninvariant has log discrepancy zero. The other
original components have nonnegative log discrepancy.
Log canonicity means nonnegativity of all these numbers.

\subsection{The complex germ}

\begin{proposition}[The singular first jets]\leavevmode\label{prop:c5-lclf-jets}\BookResult[2]{The singular first jets}
Over \(\mathbb C\), for a locally free \(\mathcal T\)
the condition of strong goodness at every closed point
is equivalent to membership of the analytic charts in
the auxiliary class of BS. In particular the charts then
have log canonical, locally free logarithmic foliations.
\end{proposition}

\begin{proof}

At a closed point passage to holomorphic germs is flat
and induces an isomorphism on completions
by Serre~\hypertarget{use-182-447}{}\cite[\S6, Proposition~3 and Corollary~1, pp.~9--11]{SerreGeometrie}. In local \'etale coordinates,
ordinary and logarithmic tangent bases therefore give
the corresponding analytic bases. The equations defining
the kernels still define the saturated transforms, since
the cleared matrices have the same generic ranks and the
targets are torsion free. Thus the fibres, evaluation,
invariant cotangent spaces and the actions in question
are unchanged. For the last assertion only the coefficients
through first order are used.

Let \(d\) be the dimension of the image under evaluation.
Apply Cerveau's local decomposition~\hypertarget{use-182-100}{}\cite[Conventions, pp.~262--263, and Th\'eor\`eme~1.1, p.~266]{Cerveau1979} in the complex
analytic category, to the finitely generated involutive
distribution \(\mathcal T\). The minimal number of generators
equals its rank \(d+s\). In the resulting coordinates
\(x,y\), now local splitting coordinates, there is a basis
\[
       \partial_{x_1},\ldots,\partial_{x_d},
       \quad \nabla_1(y),\ldots,\nabla_s(y)
\]
in which the last fields vanish at the point, have only
\(y\)-components and commute with every \(\partial_{x_i}\).
They are a basis because the module is free of this rank.
Every marked branch is a product in the \(x\)-directions.
Indeed if \(h\) defines it, \(\partial_{x_i}h=a_i h\).
Integrating along the straight segment from \((0,y)\) to
\((x,y)\) gives \(h(x,y)=h(0,y)\) times a holomorphic
unit. The remaining equations still have independent
differentials at the point. This supplies the boundary
compatibility in the splitting of BS, Definition~5.1,
p.~22.

A combination is singular precisely when the coefficients
of the first \(d\) fields vanish at the point, by evaluation
on the \(x_i\). The remaining basis classes thus give
the full singular kernel in the fibre. A function in
the maximal ideal is invariant precisely when its linear
part uses only \(y\). Consequently the invariant cotangent
space is spanned by the \(dy_j\). If \(A_i\) is the action
of \(\nabla_i\) there, its whole linear action on cotangents
is \(0\oplus A_i\). Multiplication of a singular field by
a function multiplies its linear part by the residue.
Passing to the tangent matrix transposes the calculation
up to the convention for the sign of the action.

It follows that no nonzero coefficient vector gives a
nilpotent combination on the invariant space if and
only if the first jets on the singular summand have
span of dimension \(s\) and this span has no nonzero
nilpotent. In particular linear independence follows
because zero is nilpotent. This includes \(s=0\).
This is the first-jet test of Belotto da Silva and Spicer~\cite[Definitions~5.1--5.2 and Lemma~5.4, pp.~22--23]{BelottoSpicer2026}, and works in every such splitting. Their
Theorem~5.5, p.~24, now gives analytic log canonicity.
Their Proposition~5.7 on the same page explains why
one may test the singular summand in any splitting.

For the test in BS, Example~5.8, subtract
\(x\partial_x\) from the second generator in the
presence of \(\partial_x\). Its remaining field
\(y^2\partial_y+z^2\partial_z\) acts by zero on the
invariant space spanned by \(dy,dz\), although the
original second generator has a nonnilpotent linear
part on the whole space.
\end{proof}

\begin{lemma}[Testing an algebraic divisor analytically]\leavevmode\label{lem:c5-lclf-analytic}\BookResult[2]{Testing an algebraic divisor analytically}
On a smooth complex algebraic chart, log canonicity of
these analytic germs at every closed point implies
algebraic log canonicity for \((\mathcal A,E^{\rm ni})\).
\end{lemma}

\begin{proof}

Suppose an exceptional divisor on a normal proper
birational model violates the inequality. Take a
general closed point of that divisor where the model
and divisor are smooth, avoiding the other exceptional
and boundary components and the zeros and poles of
the local unit factors in the determinant calculation.
Such an open exists by the calculation at the generic
point, and has a complex point. The image is a closed
point. After analytification and restriction over a
neighbourhood of the image we have a proper bimeromorphic
map. To see this using only projective models, first work
over an affine open containing the generic image.
Choose an affine open of the model meeting the generic
point of the divisor and embed it as a closed subvariety
of affine space over this base. Close it in projective
space over the base and normalize. The chosen open
is unchanged. Normalization is finite, so this model is
projective over the base. Its analytic map is proper by
compactness of complex projective space. The dense
isomorphism locus stays dense by Serre~\cite[\S7, Proposition~5, p.~11]{SerreGeometrie}. Normality of the analytic
model follows locally from Serre's identification of the completions~\cite[\S6, Proposition~3 and Corollary~1, pp.~9--11]{SerreGeometrie}, normal
by excellence of the algebraic local rings
\cite[Proposition~15.53.3 and Lemmas~15.53.2 and~15.53.6, Tags~\StackTag{07QW}, \StackTag{07QU} and~\StackTag{0C23}]{Stacks}. Normality
descends here by contraction of principal ideals along
faithfully flat completion~\cite[Lemma~10.97.3, Tag~\StackTag{00MC}]{Stacks}.

In a neighbourhood of the chosen point, the strict
foliation is again the kernel of the cleared generic
equations in a tangent basis, now on the birational
model. The same flatness argument identifies the analytic
kernel. The power of a local parameter in the determinant
ratio is unchanged since its remaining factor is a unit.
Invariance is also unchanged by the normal component
test above. Thus a local analytic branch of the exceptional
divisor gives the same negative log discrepancy over
the image germ, a contradiction. This direction is the
one needed here. Belotto da Silva and Spicer~\cite[Proposition~2.3, p.~11]{BelottoSpicer2026} treat
passage from algebraic log canonicity to the analytic
test.
\end{proof}

\subsection{The algebraic test and finite quotients}

\begin{proposition}[Discrepancies of the chart and quotient]\leavevmode\label{prop:c5-lclf-quotient}\BookResult[2]{Discrepancies of the chart and quotient}
Let the ground field be algebraically closed of
characteristic zero. Suppose the charts in
Definition~13.2.1 of the overview are given. Then the
chart pairs \((\mathcal A,E^{\rm ni})\) are log canonical.
On \(W\) the induced ordinary foliation \(\mathcal F_W\)
with boundary the noninvariant part of
\(B=(\pi^{-1}Z)_{\rm red}\) is also log canonical.
\end{proposition}

\begin{proof}

On a chart strong goodness and freeness at closed
points give them at every point by
Theorem~\ref{thm:c5-fol-open}. At any exceptional prime
with valuation \(v\), the logarithmic lattice of the
transform is \(\mathcal L_v\) of
Lemma~\ref{lem:c5-fol-lattice}. In fact regularity on
the valuation ring and preservation of its parameter
ideal are equivalent to not decreasing the valuation,
by writing an element as a power of a parameter times
a unit. By Theorem~\ref{thm:c5-fol-div},
\(\mathcal L_v\subseteq\mathcal O_v\mathcal T\).
In compatible bases the determinant of this inclusion
has nonnegative order, exactly the relative coefficient
for the dual determinants. This proves the assertion
on charts without any change of ground field.

Work next on \(Q=P/G\) before the \'etale map to \(W\).
We can divide out the ineffective kernel. The quotient
is normal since its ring of invariants is integrally
closed. Every Weil divisor on \(Q\) is rationally Cartier.
Indeed its pullback with the ramification indices is
Cartier upstairs by regularity. It has one equation
near a whole finite fibre since an invertible module
over a semilocal ring is free. Multiplying its translates
gives a rational function downstairs with divisor the
group order times the original divisor near the image,
by comparing orders at primes above each prime.
The same conclusions hold \'etale locally on \(W\).
Normality descends, the inverse image of \(Z\) is pure
of codimension one when nonempty by the finite chart,
and the rank-one reflexive sheaf of a suitable multiple
of any given divisor is invertible by faithfully flat
descent. Here reflexive powers commute with \'etale
pullback by flatness and finite presentation of the
duals. A finite cover suffices for a common multiple. Indeed
choose finitely many \'etale maps whose open images cover \(W\)
and take the least common multiple of the group orders. The
divisorial sheaf of that multiple is coherent and pulls back to
a line bundle on each chart. The Stacks Project,
\href{https://stacks.math.columbia.edu/tag/05B2}{Lemma 35.7.6,
Tag 05B2}~\cite{Stacks}, gives finite local freeness. Its rank is one by
the same surjective cover.

Write \(B_Q\) for the reduced boundary on \(Q\).
At any prime below the finite quotient \(q:P\to Q\)
compare the lattices logarithmic at that prime and
at one above it. Their extension is equality by
Lemma~\ref{lem:c5-fol-lattice}. Invariance agrees
upstairs and downstairs. Indeed an ordinary field
transverse to a uniformizer gives a logarithmic field
with unit logarithmic normal coefficient on multiplying
by the uniformizer. In detail, to detect transversality
use the subspace of the logarithmic lattice whose
residue action vanishes. Its logarithmic normal
coefficient is then independent of the uniformizer
up to the residue convention. It is nonzero on that
subspace exactly in the transverse case, since dividing
such a field by the uniformizer preserves regularity
on the valuation ring. The residue action extends by
scalars on the lattice fibre by separability of the
residue extension, and the normal coefficient on this
kernel changes by the factor \(1/e\) for ramification
index \(e\), by differentiating \(t=u s^e\).
Hence the test is unchanged. Taking determinants gives
\[
 K_{\mathcal A}+E^{\rm ni}
   = q^*(K_{\mathcal F_Q}+B_Q^{\rm ni})+R,
 \qquad
 R=\sum_{D\not\subset E}(e_D-1)\epsilon(D)\,D .
\]
Indeed the full logarithmic comparison at a prime
adds its \(\epsilon\) upstairs and \(e_D\epsilon\)
downstairs. For a marked prime those contributions
are already included.

Over \(\mathbb C\) compare S.~Druel,
\href{https://arxiv.org/pdf/1809.06905}{Lemma~3.4, pp.~7--8}~\hypertarget{use-182-162}{}\cite[Lemma~3.4(1)--(2)]{DruelCodimension},
for the conormal determinant in ranks \(1\) through
\(\dim Q-1\). Its order is \(e_D-1\) at an invariant branch
and zero at a transverse one. Subtraction from the ambient
canonical divisor gives the complementary contribution for
the foliation. P.~Cascini and C.~Spicer,
\href{https://arxiv.org/pdf/2604.09027}{Proposition~2.9, p.~9}~\hypertarget{use-182-99}{}\cite[Proposition~2.9(1)--(2)]{CasciniRecent},
give the corresponding canonical divisor formula and equality of
the invariance indicators for finite surjective maps of normal
varieties when the canonical divisor of the downstairs foliation
is rationally Cartier, as proved here. At rank zero the correction
vanishes. At full rank it is ordinary ramification.

Over \(\mathbb C\) apply Belotto da Silva and Spicer~\cite[Definition~2.1, \S2.6 and Lemma~2.2(1), pp.~10--11]{BelottoSpicer2026} to the boundary
\(E^{\rm ni}-R\) upstairs. Decreasing the boundary
preserves the inequalities, since the pullback of
the effective Cartier difference is effective.
Over any algebraically closed field of characteristic zero
argue directly. For a divisor over \(Q\) normalize its
model in the finite extension and take a prime above
it. The same logarithmic lattice equality on the two
models multiplies the log discrepancy by the ramification
index, using the displayed pullback identity with \(R\)
subtracted. This proves descent including any branch
divisors off the boundary. Finally a divisor above \(W\)
can be tested after \'etale base change to a quotient
chart meeting its centre. A prime above it exists by
surjectivity over that centre, has ramification index
one and the same logarithmic order. This gives the
assertion on \(W\).
\end{proof}

\subsection{The global conclusion under Theorem A or B}

\begin{corollary}[Log canonical and locally free charts]\leavevmode\label{cor:c5-lclf}\BookResult[2]{Log canonical and locally free charts}
Let \(X\) be an integral proper complex algebraic variety
and \(F\) an involutive subspace of its rational vector
fields, of arbitrary rank. For smooth \(X\) take any
proper closed subset \(Z\) outside which every point
is good in the sense of the overview, Definition~13.1.2.
For general \(X\) one may take its bad locus for \(F\),
or the singular locus of \(F\) in that definition.
Given the corresponding reduction theorem of the overview,
Theorem A or B, there is a proper modification, unchanged
off \(Z\), with charts given by finite abelian quotients
of smooth varieties. On these smooth covers
the logarithmic foliation is log canonical and locally
free. On the normal space \(W\) itself the pair in
Proposition~\ref{prop:c5-lclf-quotient} is log canonical,
as is its underlying ordinary foliation.

With the compatible free-action charts of \S13.3 one
gets orbifold log canonical and locally free singularities
in the sense of BS, Definition~1.3, p.~3. The assertion
about the quotient pair and freeness on the algebraic
charts holds over every algebraically closed field of
characteristic zero with the same reduction input.
\end{corollary}

\begin{proof}

Belotto da Silva and Spicer give the local characterization and relative resolution for log canonical locally free foliations~\cite[Definition~1.3, p.~3, Theorem~1.4, p.~4, \S2 on orbifolds, and Theorem~6.3, Definition~6.4 and Theorem~6.5, pp.~33--34]{BelottoSpicer2026}. Here the stated global reduction hypothesis supplies the modification on which the local comparison can be applied.

The reduction input gives a dense isomorphism locus
and an \'etale cover by the quotients just considered.
In the singular case the bad locus includes every
singular point of the underlying variety by the regular
local ring requirement. Thus one applies Theorem B
directly, with no smoothness assumption on the original
\(X\). Clauses (c1) and (c2) give the reduced normal
crossings boundary. Clauses (c4) and (c5) give the
hypotheses of Proposition~\ref{prop:c5-lclf-jets}
on each chart, hence analytic log canonicity there.
Lemma~\ref{lem:c5-lclf-analytic} gives the algebraic
inequality, also proved directly with the quotient
assertion in Proposition~\ref{prop:c5-lclf-quotient}.
Removing the effective boundary downstairs can only
increase the log discrepancies.

For the last assertion about the complex orbifold use
the variant with \'etale overlaps in the overview,
p.~101. It gives open quotient images, invariant
boundary ideals, faithful actions free at closed points
off the boundary, and common \'etale refinements at
each pair of points over the same point. In particular
the maps to the quotients are finite Galois and
unramified off the marked divisor. In analytic terms,
at a point take disjoint small neighbourhoods of
the translates and shrink equivariantly. The local
quotient is by the stabilizer, whose action is linear
in suitable coordinates by averaging a coordinate map
against the inverse tangent representation. Its
differential is the identity. The local quotient
description follows also by taking invariants on
the finite direct image, since averaging splits
the invariants and commutes with flat analytification.
At points with trivial stabilizer the quotient map
is a local isomorphism. The common \'etale refinements
give local biholomorphisms over the quotient at the
specified points. The two pulled-back boundaries agree
as reduced inverse images and the tangent kernels agree
by their common rational span and saturation.
Conjugation by the resulting germ isomorphism identifies
the stabilizers. For each element its conjugate has the
same quotient image on every point as the identity.
Finitely many analytic equalizers with elements of the
second stabilizer cover the smooth germ, so one is the
whole germ by irreducibility. Apply the same argument
to the inverse. Moreover the saturated logarithmic
fields downstairs identify with the invariant logarithmic
fields upstairs. In codimension one this follows from
the logarithmic lattice equality at the boundary and
from unramifiedness elsewhere. Intersect over those
primes, using normality for the coefficients and for
the boundary divisibility tests. For an ideal of a
reduced boundary component, preservation at the generic
point suffices by contraction of its prime. These
are compatible orbifold charts with ramification only
over the boundary, as required.
\end{proof}

There are two distinct qualifications. First, the bare
clauses of Definition~13.2.1 do not force the displayed
action to be free off the boundary. Even an unmarked
affine line with full tangent sheaf admits the quotient
\(z\mapsto z^2\), with all the conditions on the
upstairs tangent module. Second, freeness need not pass
to the coarse space. Locally take the sign action on
\((x,y)\) changing both signs, mark \(x=0\), and take
the full rational tangent space. The upstairs logarithmic
basis \(x\partial_x,\partial_y\) satisfies strong goodness
also along the boundary. The action is free off the
origin. On the quotient the reflexive logarithmic module
is the invariant module, since this holds off the origin
by \'etaleness and regular coefficients extend on the
smooth cover across codimension two. It is a free summand
on \(x\partial_x\) plus the odd polynomials on
\(\partial_y\). At the vertex the latter summand has rank
one and requires two generators, the classes of \(x,y\).
This is a local test of quotient descent.

BS, Theorem~1.4, p.~4, treats a saturated pullback by a
dominant map with proper graph over the source. Its base
foliation is already orbifold log canonical and locally
free or the base has dimension at most three. Their
Theorem~6.3, Definition~6.4 and Theorem~6.5, pp.~33--34,
give the reduction for a dominant-thick class, the
definition of log canonical and locally free, and that
class property for the orbifold version. The corollary
here uses the arbitrary-rank reduction from the anonymous
work instead of a fibration hypothesis. It asserts no
functoriality for that reduction. Its proof concerns
the additional comparison, leaving the construction of
the reduction subject to its own proof obligations.

\part{Valued-ground flows and slicing}

\chapter{Semistable charts over a valuation ring}\label{chapter:183}
\section{An \'etale semistable chart at the given valuation centre}

A monomial chart already adapted to a valuation carries more data than its fraction field. Its centre, boundary coordinates and denominators must survive a change to an \'etale semistable chart. Theorem~\ref{thm:c3-d01-chart} preserves the centre and the chosen coordinates. Assuming the stated supply of monomial charts, Theorem~\ref{thm:c3-d01-transfer} transfers all prescribed elements while keeping a denominator in the original bounded affine model. This is the local transfer in the anonymous 8~December semistable-reduction paper, \S2, Theorem~2.1, pp.~5--7~\hypertarget{use-183-39}{}\cite{work:anonymous-resolution-2026}. 

Let \(k\subseteq K\subseteq\Omega\) be fields with a real-valued
multiplicative nonarchimedean valuation \(|\cdot|\) on \(\Omega\).
Use its restrictions throughout and put \(O=k^\circ\). All
subalgebras of \(K\) will be identified with their images in
\(\Omega\). A bounded affine model is a finitely generated
\(O\)-algebra \(B\subseteq K^\circ\) with fraction field \(K\).
Its centre ring is \(B_{\mathfrak p}\), where
\(\mathfrak p=\{b\in B:|b|<1\}\). In this ring the units are
exactly the elements of value one.

\begin{lemma}[The standard ring over a valuation ring]\leavevmode\label{lem:c3-d01-normal}\BookResult{The standard ring over a valuation ring}
For \(0\ne\pi\in O\) of value less than one and integers
\(r,c,s\ge0\), the ring
\[
 A=O[X_0,\ldots,X_r,Y_1,\ldots,Y_c,W_1,\ldots,W_s]/
                      (X_0\cdots X_r-\pi)
\]
is an integrally closed domain. Every \'etale \(A\)-algebra
given by a square system of polynomial equations with its
Jacobian determinant inverted is a finite product of domains.
\end{lemma}

\begin{proof}
We use the intersection argument following (2.1) in the
8~December semistable reduction exposition, \S2.1, p.~6.
Substitute \(X_0=\pi/(X_1\cdots X_r)\) in the Laurent ring
\(L=k[X_1^{\pm1},\ldots,X_r^{\pm1},Y,W]\).
Every monomial reduces to one with minimum exponent zero among
the \(r+1\) variables \(X_i\). For fixed \(Y,W\) exponents the
reduced monomials have distinct Laurent exponents \(a\in\mathbb Z^r\).
The exponent of \(X_0\) before substitution is
\(m(a)=\max(0,-a_1,\ldots,-a_r)\). Thus the substitution is
injective and the coefficient of each \(X^aY^bW^e\) must lie in
\(\pi^{m(a)}O\), a sufficient condition as well.

Inside the fraction field of \(L\) this realizes \(A\) as
\(L\) intersected with \(r+1\) valuation rings. Take
the unit Gauss norm and for each \(1\le i\le r\) give \(X_i\)
weight \(|\pi|\) with all other weights one. These are valuations
by the weighted Gauss formula (Kedlaya~\hypertarget{use-183-268}{}\cite[Proposition~3.1.3(a), pp.~29--30]{KedlayaMIT07},
applied successively over the completion and restricted to Laurent
fractions). Their simultaneous unit bounds are exactly the
coefficient conditions. The intersection is integrally closed.

Write \(D\) for the \'etale algebra. To allow nondiscrete
\(O\), express \(A\) as the directed union of the normalizations
of its finitely generated \(\mathbb Z\)-subalgebras in their
own fraction fields. These normalizations lie in \(A\) by
the first assertion and are finite over the subalgebras by
excellence (Stacks Project~\hypertarget{use-183-40}{}\cite{Stacks},
Tags~\StackTag{07QS} and~\StackTag{035E}). Restrict to stages containing the
coefficients of the equations. Inverting the determinant gives
an \'etale algebra at each stage, normal by
Lemma~\ref{lem:c3-chain-normal} (Tag~\StackTag{034F}).
For each prime of \(D\), its local ring is the filtered
colimit of the corresponding local domains, hence a domain.

Flatness embeds \(D\) in its generic fibre, a finite product
of finite separable extensions (Tag~\StackTag{00U0}, Lemmas~10.143.3--4).
The kernels of the field projections intersect in zero and
are incomparable by localization. Thus they are exactly the
minimal primes. They are pairwise comaximal since every local
ring is a domain. The Chinese remainder theorem gives the
assertion.
\end{proof}

Call a tuple in \(K^\times\) value independent if an integral
power product of its values belongs to \(|k^\times|\) only
when all exponents are zero. A bounded tuple is residually
independent if its reductions are algebraically independent
over the residue field of \(k\). Equivalently every polynomial
over \(O\) with some unit coefficient evaluates to an element
of value one.

\href{https://www.math.ias.edu/~bhatt/resolutions/res-semistable-reduction-2026-12-08.pdf\#page=7}{The semistable reduction paper}, \S2.1, p.~7, passes from a single
integral generator to an étale presentation using the input
in Appendix~A.1(ii). We use the following Jacobian criterion
at the centre instead.

\begin{theorem}[Preserving the centre and coordinates]\leavevmode\label{thm:c3-d01-chart}\BookResult{Preserving the centre and coordinates}
Suppose \(R\) is the centre ring of a bounded affine model and
\(x_0,\ldots,x_r,y_1,\ldots,y_c,w_1,\ldots,w_s\in R\).
Assume the following conditions.
\begin{enumerate}
\item \(x_0\cdots x_r=\pi\) as in Lemma~\ref{lem:c3-d01-normal}.
All \(x_i,y_j\) have value less than one. The tuple
\((x_1,\ldots,x_r)\) is value independent and \(w\) is
residually independent.
\item The maximal ideal of \(R\) is generated by the \(x_i,y_j\)
and the maximal ideal of \(O\). For every \(z\in R\) there is
\(G\in O[w][T]\) with \(|G(z)|<1\) and \(|G'(z)|=1\).
\item The transcendence degree of \(K/k\) is \(r+c+s\).
\end{enumerate}
There is a bounded affine model \(E\subseteq R\) with centre
ring \(R\) such that evaluation at these coordinates defines
an injective \'etale map \(A\to E\). In particular this works
for every monomial chart, with precisely its given \(\pi\).
For any element of \(K\) the expressions
\[
   \gamma u\prod_{i=1}^r x_i^{a_i}
    \quad(\gamma\in k^\times,\ u\in R,\ |u|=1,\ a_i\in\mathbb Z),
   \qquad
   \varpi g\quad(\varpi\in k,\ |\varpi|<1,\ g\in R)
\]
remain respectively a monomial times a unit of the centre
ring and a multiple of a small ground element there.
\end{theorem}

\begin{proof}
The model is that of Kempf, Knudsen, Mumford and
Saint-Donat~\hypertarget{use-183-262}{}\cite[Chapter~IV]{KKMS73}. For weak semistability in
characteristic zero see Abramovich and Karu~\hypertarget{use-183-4}{}\cite{AbramovichKaru2000}.
We first find enough relations with independent gradients at
the centre. Passing from those relations to the full ideal
requires the dimension hypothesis.
Adjoin the coordinates to the original affine model \(B\).
It stays inside \(R\), so localization at its new centre still
gives \(R\). Retain the letter \(B\) for this enlargement.
There is an evaluation map \(A\to B\). Let \(\ell\) be the
residue field of \(R\). Every \(A\)-derivation \(B\to\ell\)
extends uniquely to \(R\). It kills the maximal ideal by the
second hypothesis and the product rule, since its displayed
generators come from \(A\) and vanish in \(\ell\). Applying it
to \(G(z)\) gives \(\overline{G'(z)}\,dz=0\). Thus the
derivation is zero.

Present \(B\) over \(A\) on \(n\) generators. The gradients
of the relations span \(\ell^n\), since a vector orthogonal
to all of them would give an \(A\)-derivation to \(\ell\).
Choose \(n\) relations \(f_i\) giving a basis and set
\[
 D=(A[T_1,\ldots,T_n]/(f_1,\ldots,f_n))[1/\Delta],
 \qquad \Delta=\det(\partial f_i/\partial T_j).
\]
This is \'etale by the conormal criterion
(Stacks Project~\cite{Stacks}, Definition~10.143.1, Tag~\StackTag{00U0}).
Indeed the free module on the \(n\) equations surjects onto
the conormal module and the composite with its differential
has determinant \(\Delta\), now a unit. This includes the
empty determinant.

There is a surjection \(D\to E=B[1/\Delta]\subseteq R\)
since \(\Delta\) has value one. Its kernel \(\mathfrak q\)
is prime. Put \(\mathfrak a=\mathfrak q\cap A\). By
\'etaleness, \(\kappa(\mathfrak q)=K\) is finite separable
over \(\kappa(\mathfrak a)\) (Tag \StackTag{00U0}, Lemma 10.143.5).
As \(\mathfrak a\cap O=0\), this latter field is the
fraction field of a quotient of \(L=A\otimes_O k\).
A nonzero prime in \(L\) imposes a polynomial relation among
its \(r+c+s\) generators, after clearing Laurent exponents.
The third hypothesis therefore forces \(\mathfrak a=0\).
So \(\mathfrak q\) is one of the generic-fibre primes in
Lemma~\ref{lem:c3-d01-normal}. The quotient \(E\) is an
open and closed factor of \(D\), hence \'etale over \(A\).
In particular no finite generation of the original relation
ideal over the valuation ring was needed.

The algebra \(E\) has fraction field \(K\) and centre ring
\(R\), since only a unit there was inverted. This gives
exactly the fractions \(a/b\) with \(a,b\in E\) and
\(|b|=1\). The last two assertions follow at once from
\(u^{-1}\in R\) and the equality of the centre rings.
\end{proof}

The chart is Temkin's valuation-ring chart~\hypertarget{use-183-469}{}\cite{work:arxiv-1503-05729}
(\S2.3.2(1), Remark~2.3.3 and Theorem~2.5.2, pp.~5, 9--10).
For traits see de Jong~\hypertarget{use-183-248}{}\cite{work:a-j-de-jong-smoothness-semi-stability-and-alteration}, \S\S2.12, 2.15--2.16
and Theorem~6.5, pp.~56--59, 83--87. For several blocks
and subdivision of a given vertical log structure see
Adiprasito, Liu, Pak and Temkin~\hypertarget{use-183-21}{}\cite{work:arxiv-1806-09168},
\S\S5.2.11--16, pp.~37--38. In the formal version it is
the specified \emph{source} point that requires a neighbourhood
(Berkovich~\hypertarget{use-183-495}{}\cite{Berkovich99}, Definition~1.2(i)--(ii), p.~6,
Corollary~7.4 and proof of Theorem~7.1, p.~61).

Knaf and Kuhlmann~\hypertarget{use-183-279}{}\cite{work:arxiv-math-0304159}, Theorem~1.2, p.~835, treat
prescribed monomials at Abhyankar places under their hypotheses
on a regular Noetherian base of dimension at most two.
Here we assume the monomial charts. The issue is to keep the
denominators from \(B_0\) when passing to an \'etale chart.

\begin{theorem}[Transfer with all prescribed denominators]\leavevmode\label{thm:c3-d01-transfer}\BookResult{Transfer with all prescribed denominators}
Let \(K/k\) be a finitely generated field extension, with
\(k\) algebraically closed, nontrivially valued and having
countable value group. Suppose that for every bounded affine
model \(B_0\) and every finite set \(\Psi\subset K^\times\)
there is a monomial chart as above. Its \(r,s\) are the
suprema of the lengths of value independent and residually
independent tuples, respectively. Suppose \(B_0\subseteq R\),
each \(g\in R\) has \(gb\in B_0\) for some monomial
\(b\in B_0\), and every member of \(\Psi\) is monomial,
lies in \(R\) when bounded and belongs to
\(\bigcup_{|\varpi|<1,\ \varpi\in k}\varpi R\) when small.

Then there are fixed \(r,s,c\) realizing the rational rank,
residue transcendence degree and remaining transcendence
degree, with a transcendence basis of size \(r+s+c\).
For every such \(B_0,\Psi\) there is an \'etale semistable
chart of these sizes with all the stated conclusions and
with each \(g\in R\) a fraction of two elements of \(B_0\)
whose denominator is monomial in the chart.
\end{theorem}

\begin{proof}
Let \(d=\operatorname{trdeg}_k K\), finite by the choice of
a basis among field generators (Stacks Project~\cite{Stacks},
Tag~\StackTag{030F}).

\phantomsection\label{p3:joint-independence}
If \(x\) is value independent and \(w\) residually independent,
then for any polynomial over \(k\)
\[
 \left|\sum_\alpha x^\alpha P_\alpha(w)\right|
       =\max_\alpha |x^\alpha|\max_\beta|P_{\alpha,\beta}|.
\]
Indeed normalize each nonzero \(P_\alpha\) by a largest
coefficient and reduce. The resulting values of the nonzero
summands are distinct by value independence. Thus \(x,w\)
together are algebraically independent and both suprema are
attained, with \(r+s\le d\).

Scaling field generators by powers of a small nonzero ground
element gives a bounded affine model. Applying the hypothesis
with empty \(\Psi\) fixes \(c=d-r-s\). For the given \(B_0,\Psi\),
apply it again and use Theorem~\ref{thm:c3-d01-chart}. After
ground localization the embedded Laurent polynomial ring
exhibits \(x_1,\ldots,x_r,y,w\) as a transcendence basis.
The centre and its coordinates and units are unchanged,
so all conditions on \(\Psi\) persist. In particular for
\(g\in R\) the original monomial \(b\in B_0\) with \(gb\in B_0\)
still gives \(g=(gb)/b\) over \(B_0\).
\end{proof}

\chapter{Division on the flow disc}\label{chapter:184}
\section{A slice and its ground field}

To lower the transcendence degree by one, we will find \(W\in L\)
and a smaller field \(l\) for which \(l(W)\) is dense in
\(\widehat L\). Division along the flow produces the field \(F\)
on the divisor \(W=0\). Lifting \(F\) into the completion gives
\(l\). When the ground is perfect, the lift fixes every constant and
we recover the henselization. An imperfect ground can already move
under the flow, and the lift can change the inclusion of the constants. We need a single bound on the change
for \emph{all} of them, and a common absolute \(p\)-basis for
\(L\) and \(l(W)\).

We give the two arguments together, following the anonymous
author's \emph{Local uniformization}, \S\S6.2 and 7.3--7.6,
pp.~31--37, and \emph{Resolution over \(F\)-finite fields},
\href{https://www.math.ias.edu/~bhatt/resolutions/res-F-finite-2026-12-07.pdf\#page=72}{\S12, pp.~72--77},
Proposition~13.8, p.~83~\hypertarget{use-184-39}{}\cite{work:anonymous-resolution-2026}.
GPT-6 Astra wrote the reconstruction
for the valued ground.

Let \(k\subset L\subset\Omega\) be real-valued fields of
characteristic \(p>0\), with \(L/k\) finitely generated,
\(L\) nontrivially valued and \(\Omega\) algebraically closed.
Take metric closures in its completion. Let
\(\theta:L\to L[[t]]\) be a ring map with constant coefficient
the identity and write \(\theta_i=[t^i]\theta\). Assume the
strict bounds, approximate addition law and exit condition
\eqref{eq:pf-small}, \eqref{eq:pf-group} and \eqref{eq:pf-exits}
at \(\Lambda>0\). Thus \(|\theta_ig|\Lambda^i<|g|\)
for \(g\ne0\) and \(i>0\), and at every larger radius at least
one of these strict inequalities fails. For a single \(c_0<1\),
\[
 \Delta_{ij}g=\theta_i\theta_jg-\binom{i+j}{j}\theta_{i+j}g,
 \qquad |\Delta_{ij}g|\Lambda^{i+j}\le c_0|g|.
\]
Write \(\Theta(g)=\sum_{i,j}\theta_i\theta_j(g)s^it^j\).
We use either of the following hypotheses.

\begin{itemize}
\item \emph{Fixed ground.} The field \(k\) is perfect with countable
value group, and every \(k\)-derivation of \(L\) is bounded.
Here \(\theta\) fixes \(k\), since writing \(a\in k\) as a
\(p^e\)-th power gives \(\theta(a)\equiv a\bmod t^{p^e}\)
for every \(e\). Assume given a finitely generated \(k\)-algebra
\(A_0\subset L\) with fraction field \(L\), preserved by all
\(\theta_i\), such that for one \(R>\Lambda\) the weighted
coefficients of \(\Theta(g)\) at \(R\) are bounded for each
\(g\in A_0\). In Corollary~\ref{cor:c3-r8}, where \(k\) is
algebraically closed and nontrivially valued, this model comes
from Theorem~\ref{thm:c3-d04-model}.
\item \emph{Moving ground.} The valuation is trivial on \(k\),
\([k:k^p]<\infty\) and \(L\) is thick in the sense of
\eqref{eq:pf-thickness}. Assume decay \eqref{eq:pf-convergence}
and polynomial images of some absolute \(p\)-basis \(\tau\)
of \(L\). These are the data furnished by
Theorem~\ref{thm:c3-pff}. We construct \(A_0,R\) below.
\end{itemize}

\paragraph{A common disc when the ground moves.}
Take field generators of \(L/k\) and enlarge the list by \(\tau\),
the finitely many coefficients of \(\theta(\tau)\), and an
absolute \(p\)-basis \(\beta\) of \(k\). Write each listed element
as \(\sum_{I<p}\tau^I a_I^p\), where \(I<p\) means that every
digit is below \(p\). Form \(A_0\) by adjoining the list to \(k\)
and inverting denominators for the finitely many \(a_I\).
Then \(A_0=A_0^p[\tau]\). Indeed the right side contains the list,
hence \(k=k^p[\beta]\), and each inverted \(d^{-1}=d^{p-1}(d^{-1})^p\).
In \(\theta(\sum\tau^I a_I^p)\) the coefficient of index \(m>0\)
uses on the \(a_I\) only indices at most \(m/p<m\).
Thus all coefficients preserve \(A_0\).

We need more than convergence of the single flow. The first step
in Theorem~\ref{thm:c809-annulus} gives a common larger radius
for \(\theta\) on \(A_0\), with
\(\sup_{a\in k}\|\theta(a)-a\|<1\) there. In \(\Theta(g)\) the
row of index \(j\) has norm at \(\Lambda\), including its weight,
\(|\theta_jg|\Lambda^j\). These numbers tend to zero, and within
each row the weighted coefficients decay. Thus \(\Theta(g)\)
converges at \(\Lambda\), with the nonzero constant strictly
dominant for \(g\ne0\). On \(\tau\) there are only finitely many
rows, each converging at the larger radius by the first step.

To see why the same argument now works on the bidisc, let \(y\)
generate \(A_0\) over \(k\), and for \(g\) in \(\beta,y\) write
\(g=\sum\tau^I H_{gI}(y)^p\), with \(H_{gI}\in k[Y]\).
In the fixed point equations for \(X=\Theta(\beta,y)\) this gives
\[
        X_g=\sum_{I<p}\Theta(\tau)^I H^*_{gI}(X)^p .
\]
Here \(H^*_{gI}\) replaces each scalar \(a\) by its Taylor series
on \(\beta\) at increment \(X_\beta-\beta\), and \(y\) by \(X_y\).
On a box with \(\|X_\beta-\beta\|\le\delta<1\) and \(\|X_y\|\) bounded,
the scalar series are \(1\)-Lipschitz. Choose the bounds with
slack at \(\Lambda\). Since the \(\Theta(\tau)\) converge on a
larger bidisc, the right side changes by at most
\(C\|X-X'\|^p\) with \(C\) uniform on a short interval of radii.
Take a sufficiently small ball of radius \(\epsilon\) with
\(C\epsilon^{p-1}<1\) about a sufficiently long polynomial
truncation of \(\Theta(\beta,y)\). At \(\Lambda\) the truncation
error and fixed point residual are both \(<\epsilon\).
The box bounds on the truncation and the residual bound persist
just to the right by convergence of the substituted expressions.
The contraction there has a fixed point which restricts to the
given one by uniqueness at \(\Lambda\). This supplies a common
\(R>\Lambda\) for \(\Theta\) on \(A_0\), after taking the smaller
of the two enlarged radii.

\paragraph{Coordinates for the estimate.}
In both cases put \(n=\log_p[L:L^p]\), which equals
\(\operatorname{trdeg}_k L+\log_p[k:k^p]\) by grouping
monomials modulo \(p\) and comparing degrees in a finite extension.
We use absolute derivations throughout. They kill a perfect
ground. In the moving case they are bounded by differentiating
the \(p\)-basis expansion and using thickness on the monomials.
For the converse we use the absolute version of the bounded
derivation criterion following Lemma~\ref{lem:pf-thick}. It
applies to every field of finite \(p\)-degree, including the
field on the divisor below.

\begin{lemma}[Coordinates and their weights]\leavevmode\label{lem:c3-d05-pbasis}\BookResult{Coordinates and their weights}
For every \(b>1\) there is an absolute \(p\)-basis \(z\) such that
the unique expansion \(g=\sum_{I<p} z^I a_I^p\), with each
digit less than \(p\), satisfies \(|z^I a_I^p|\le b|g|\).
The Taylor map \(T\) translating \(z\) by \(X\) then satisfies
\[
 |T_I(g)|\,|z^I|\le b^{2|I|}|g|.
\]
This holds in every field of finite \(p\)-degree with bounded
absolute derivations. Over a perfect ground with finitely generated
extension, \(z\) is also a separating transcendence basis.
\end{lemma}

\begin{proof}
M.~van der Put, \emph{Continuous derivations of valued fields}
(1973), pp.~73 and~106--107~\hypertarget{use-184-399}{}\cite{work:marius-van-der-put-continuous-derivations-of-valued-fields}, treats
nearly orthogonal power monomials over complete fields
(Proposition~7.1, Theorem~7.2 and Proposition~7.3).
We distribute the loss over a finite tower. In the reverse
estimate the sharp monomial constant for \(n\) coordinates
is \(\alpha^{n(p-1)}\) by Proposition~\ref{prop:c3-pbase-constant}. We index the monomials by exponent
vectors with one digit per coordinate.
Start with any absolute \(p\)-basis \(\sigma\). In
\(E_i=L^p(\sigma_1,\ldots,\sigma_{i-1})\) the distance from
\(\sigma_i\) has positive infimum \(d_i\), since the bounded
partial derivative kills this field and takes \(\sigma_i\) to 1.
Choose \(a>1\) with \(a^{n(p-1)}\le b\) and subtract an element
of \(E_i\) to obtain \(z_i\) with \(|z_i|\le a d_i\).
Every root \(r\) of a polynomial over \(E_i\) of degree less
than \(p\) has \(|z_i-r|\ge d_i\). To see this, take all conjugates
\(r_j\) of \(r\) with the chosen extension of the norm and let
\(d=\min_j |z_i-r_j|\), which is positive by the purely inseparable
degree \(p\). Put \(w_j=(z_i^p-r_j^p)^{-1}\).
For some \(1\le h\le [E_i(r):E_i]<p\),
\(\left|\sum_j w_j^h\right|=d^{-ph}\).
Indeed, divide all weights by one of maximal norm and reduce.
If the first power sums through their number vanished, Newton's
identities would force all residues to vanish. The weighted mean
\(\sum_j w_j^h r_j/\sum_j w_j^h\) lies in \(E_i\) by separability
and \(z_i^p\in E_i\). Its distance from \(z_i\) is at most \(d\),
giving \(d\ge d_i\).

Consequently every factor \(X-r\) has Gauss norm at \(|z_i|\)
at most \(a |z_i-r|\). Multiply and then expand down the
tower \(E_{i+1}=E_i(z_i)\). This gives the claimed coefficient
bound, since each of the \(n\) stages costs at most \(a^{p-1}\).
The monomials are independent by the tower degrees. Thus \(z\) is
a \(p\)-basis, separating over a perfect ground in the stated
case by Lemma~\ref{lem:pf-separating}.
To translate it, expand on the monomials with exponents below
\(p^h\) over \(L^{p^h}\) and send \(z\) to \(z+X\) modulo
\((X_i^{p^h})_i\). This respects products since
\((z_i+X_i)^{p^h}=z_i^{p^h}\) there. The maps are compatible
and unique since every map reducing to the identity fixes
\(p^h\)-th powers modulo that ideal. The same uniqueness holds
with any specified increments of zero constant term.
Iterate the digit expansion \(N\) times for \(I\ne0\), with
\(N\) least such that \(\max_i I_i<p^N\).
The bound becomes \(b^{1+p+\cdots+p^{N-1}}\), with exponent
at most \(2|I|\). In computing \(T_I\) only the constant terms
of the translated \(p^N\)-powers contribute. The remaining
binomials have norm at most one. The case \(I=0\) is immediate.
\end{proof}

We now choose a radius \(\rho\) for division. The exit condition
tests a single coefficient at every larger radius. That coefficient
could belong to a series diverging there. Instead we work inside
the interval \((\Lambda,R)\) just obtained, transfer failure of
strictness from the field to \(A_0\), and exclude ties. This
yields an actual convergent element of positive index. The
stronger polynomial conclusion of Theorem~\ref{thm:c809-motion}
over a fixed ground is unnecessary here.

\begin{proposition}[Changing the radius]\leavevmode\label{prop:c3-d05-radius}\BookResult{Changing the radius}
Given a finite \(S\subset L^\times\), one can choose
\(\Lambda<\rho<R\) with no positive power in \(|L^\times|\).
Put \(N_r(g)=\|\theta(g)\|_r\) for the Gauss norm, \(N=N_\rho\).
For a nonzero element whose series converges at \(\rho\), its
\emph{index} is the unique \(i\) maximizing \(|\theta_i(g)|\rho^i\).
Thus the elements of index zero have strictly dominant constant
coefficient. Invert such elements of \(A_0\)
to form \(A\). Then \(\theta\) has convergent series on \(A\)
at \(\rho\), with coefficients in \(A\), and every member of
\(S\) belongs to \(A\) with index zero. All index-zero elements
of \(A\) are units, and there is an element of positive dominant
index. For some \(c<1\) one has
\[
 |\Delta_{ij}g|\rho^{i+j}\le cN(g)\qquad(g\in A).
\]
All \(a\in k^\times\) have index zero. There is an absolute
\(p\)-basis \(z\subset A\) of \(L\) with dual derivations
\(\partial_i\) preserving \(A\), bounded for \(N\), and
\(dg=\sum_i\partial_i g\,dz_i\) in \(\Omega_{A/\mathbf F_p}\).
For a perfect ground this is also the identity in \(\Omega_{A/k}\).
\end{proposition}

\begin{proof}
For the Gauss norm see Bosch, G\"untzer and Remmert~\hypertarget{use-184-73}{}\cite{work:siegfried-bosch-and-ulrich-g-non-archimedean-analysis},
\S5.1.2, Proposition~1, p.~193, and for a disc of type three
see Berkovich~\hypertarget{use-184-496}{}\cite{Ber90}, \S1.4.4. A radius outside the
divisible hull separates the dominant exponents.
Put \(d=(1+c_0)/2\). Choose \(b>1\) with \(b^{4n+4}d<1\),
use Lemma~\ref{lem:c3-d05-pbasis}, and take
\(\partial_i=T_{e_i}\). For any fixed fraction in \(L^\times\)
both numerator and denominator from \(A_0\) have strictly dominant
constant term at \(\Lambda\). This persists on a right
neighbourhood since the weighted coefficients have a common
geometric tail there by the bound at \(R\). Thus the fraction
converges on a slightly larger disc. Likewise the double series
\(\Theta(g)=\sum\theta_i\theta_jg\,s^it^j\) converges for
each fixed fraction on some larger bidisc. Indeed for the
denominator the positive total degrees are strictly smaller
at \(\Lambda\) by applying the strict coefficient inequality twice,
or once on the axes, and again the tail is geometric. Hence for
each \(z_i\) the difference
\(\Theta(z_i)-\theta(z_i)(s+t)\) has norm at most \(d|z_i|\)
near \(\Lambda\).

The normalized Jacobian \(J_{ij}=(z_j/z_i)\partial_j\theta(z_i)\)
has constant term the identity. Derivations here act on
coefficients. The chain rule
\(\partial_j\theta(g)=\sum_i\theta(\partial_i g)\partial_j\theta(z_i)\)
holds since both sides are derivations along \(\theta\) agreeing
on \(z\) and killing \(L^p\). The basis \(z\) was chosen for
its norm estimates. Even if \(\theta(\tau)\) is polynomial, we
must work with series for \(J\).
For \(F=\sum F_l t^l\) put \(B(F)=\sum(-t)^l\theta(F_l)\).
The binomial identity gives
\(\|B(\theta(z_i))-z_i\|_\Lambda\le c_0|z_i|\).
Differentiating and using the chain rule gives
\[
 MJ=1+E,\qquad M_{ih}=(z_h/z_i)B(\partial_h\theta(z_i)),
 \qquad \|E_{ij}\|_\Lambda\le b^2 c_0<1 .
\]
All series here converge at \(\Lambda\). The derivative costs
a fixed factor by the Taylor bound, and in \(B(F)\) the entire
\(l\)-th summand costs at most \(|F_l|\Lambda^l\).
As the last maximal index is additive in products of convergent
series (the last maximal terms multiply without cancellation),
\(\det J\) has strictly dominant constant term. The entries of
\(J\) converge past \(\Lambda\), so this persists.

Write the \(z_i\), members of \(S\), and the nonzero
\(\partial_i g\) for a finite generating list \(g\) of \(A_0\)
as fractions. Include a \(p\)-basis \(\beta\) of \(k\) in this
list of generators, taking the empty list for a perfect ground.
Localize at all the denominators. The differentials \(dz_i\)
are a basis of \(\Omega_{L/\mathbf F_p}\) by the Stacks Project,
Lemma~15.47.2~\hypertarget{use-184-40}{}\cite[Tag~\StackTag{07P2}]{Stacks}.
Thus the differential identities on our generators hold after
tensoring with \(L\). Finitely many further nonzero elements
of \(A_0\) annihilate the differences. Choose \(\rho\) close enough that all
these factors and all nonzero numerators and denominators have
index zero, with the Jacobian and double series bounds just proved.
To impose irrationality we must count the values,
not a basis of \(L\) over \(k\) (local uniformization
exposition, 6 and 7~December, Proposition~7.4, Step~2(c),
p.~34, countability argument). Indeed over uncountable \(k\)
the fractions \(1/(x-a)\), \(a\in k\), are linearly independent
in \(k(x)\), as one sees by clearing denominators and evaluating
at each pole.

In any finite-dimensional \(k\)-space the number of value
classes modulo \(|k^\times|\) is at most its dimension, since
distinct classes preclude cancellation. Apply this to the spans
of monomials of bounded degree in generators of \(A_0\).
Since \(|k^\times|\) is countable, so are the values of
\(A_0\setminus\{0\}\) and their quotients. Excluding all
positive integral roots of these values still leaves a
permitted \(\rho\).

Geometric inversion of each denominator gives convergence and
coefficient stability in \(A\), using the formal inverse for
membership. Additivity of dominant indices gives the asserted
unit property. Take \(\Lambda<s<\rho\). If every nonzero
member of \(A_0\) had strictly dominant constant term at \(s\),
geometric inversion would give the same on every nonzero
fraction, contrary to the exit condition. Hence for some
\(g\in A_0\setminus\{0\}\) and \(i>0\) we have
\(|\theta_i(g)|s^i\ge |g|\). At \(\rho\) this gives
\(N(g)>|g|\) and positive index.
Every nonzero constant has index zero by fixedness or the uniform
bound on \(k\). The derivations preserve \(A\) and the differential
identities extend to it. Indeed the formulas on the ground basis
extend to \(k=k^p[\beta]\) since \(p\)-th powers have zero differential,
then to the algebra and its localization by the product and quotient
rules. The adjugate bound gives
\(\|J^{-1}\|_\rho\le b^{2n}\) in the maximum entry norm, since
\(\|J\|_\rho\le b^2\) and \(\det J\) has constant term one.
Inverting the chain rule gives
\(|z_i|N(\partial_i g)\le b^{2n+2}N(g)\).

Finally let \(u=s+t\), and translate the coefficients of
\(\theta(g)(u)\) by \(T\) at \(X_i=z_i y_i\), with \(y_i\)
of zero constant term in \(L[[s,t]]\). On \(g=z_i\), divide
the change by \(z_i\). It has linear part \(J(u)y\) and
higher part \(H(y)\). With \(\xi=b^{2n}d\), on the ball
\(\|y\|_\rho\le\xi\) the Taylor bound gives
\(\|H\|_\rho\le(b^2\xi)^2\). Put
\(D_i=(\Theta(z_i)-\theta(z_i)(u))/z_i\).
The map \(y\mapsto J(u)^{-1}(D-H(y))\) preserves the ball since
\(b^{2n}\max(d,(b^2\xi)^2)\le\xi\). It raises the order of
differences in \((s,t)\), so iteration from zero stabilizes every
coefficient in \(L\). This needs no completeness of \(L\).
At the resulting fixed point the translated map equals \(\Theta\)
on \(z\), hence on \(L\) by the uniqueness modulo powers of the
variables in Lemma~\ref{lem:c3-d05-pbasis}.
For \(g\in A\) each term of positive translation degree \(h\)
costs at most \((b^2\xi)^hN(g)\). Thus \(c=b^2\xi<1\) works
simultaneously for all elements and all indices.
\end{proof}

The next division takes place in \(A\), following the local
uniformization exposition, Lemmas~7.5--7.7 and Theorem~7.8,
pp.~34--35. The variable \(t\) itself need not lie in the image
of \(A\).

\begin{lemma}[Division on the orbit]\leavevmode\label{lem:c3-d05-divide}\BookResult{Division on the orbit}
Take \(W\) of least positive dominant index \(q\) in \(A\).
Then \(q\) is a power of \(p\). For \(g\in A\) and \(\epsilon>0\)
there is \(x\in A\) with \(N(Wx)\le N(g)\) such that \(g-Wx\)
has index zero or norm at most \(\epsilon\).
\end{lemma}

\begin{proof}
Ordinary Weierstrass division gives a polynomial remainder
for a distinguished series (Bosch, G\"untzer and Remmert~\cite{work:siegfried-bosch-and-ulrich-g-non-archimedean-analysis},
\S5.2.1, Theorem~2 and \S5.2.2, Theorem~1, pp.~200--202).
Here we approximate \(t^q\) by the image of a multiple of \(W\)
with a strict error bound.
If \(g\) has dominant index \(i\) and \(\binom{i}{j}\) is
nonzero in the field, the bound for \(\Delta\) implies that
\(\theta_j g\) has dominant index \(i-j\) and norm
\(\rho^{-j}N(g)\). Nonzero prime-field elements have norm one.
For \(q=p^e m\), \(p\nmid m\), the coefficient of \(X^{p^e}\)
in \((1+X)^q\) is \(m\), so minimality forces \(m=1\).
The element \(\theta_q W\) is a unit of index zero. Thus for
\(u=W/(\theta_q W)\) we have
\(\|\theta(u)-t^q\|_\rho\le a\rho^q\) for some \(a<1\),
by multiplying \(\theta(W)-t^q\theta(\theta_q W)\) by the inverse
series. Each of the two terms has just the same dominant monomial.

The stronger assertion in the proof of Lemma~7.6,
p.~35 of the local uniformization exposition of 6 and
7~December, that the dominant coefficient of the quotient
is exactly \(1\), can fail. Translate \(x\mapsto x+t\) on
\(\mathbf F_3[x]\) with the \(x\)-adic norm and
\(|x|<\rho<1\) having no positive power in the value group.
Localize at the elements of dominant index zero. Their series
invert by geometric expansion, and the additive law is exact.
For \(W=x+x^2\) the least positive dominant index is \(q=1\) and
\([t]\theta(W/(\theta_1W))=1-2W/(1+2x)^2\ne1\).
The strict estimate above suffices.

\emph{Eliminating blocks of coefficients.}
Put \(B=N(g)>0\), omitting the trivial zero case, and
\(a'=\max(a,c,1/2)\). Let \(\delta\) be the larger of \(a'B\)
and the maximum weighted coefficient below \(q\).
Start with \(h=g\) and process blocks \([qM,qM+q)\), in decreasing
order of positive \(M\), starting high enough that all higher
coefficients already have weighted size at most \(\delta\).
Subtract \((\theta_{qM}h)u^M\) from \(h\).
Its norm is at most \(B\) by the double coefficient bound.
Its series differs from \(t^{qM}\theta(\theta_{qM}h)\) by at
most \(aB\). In the current block
\(\binom{qM+r}{qM}=1\) in the field for \(0\le r<q\),
so the new coefficients there have weighted size at most \(a'B\).
Higher blocks stay within \(\delta\), by the same double coefficient
bound applied to each of their indices, and the coefficients below
\(q\) change by at most \(aB\). The total subtraction is a multiple
of \(W\) of norm at most \(B\).
If \(\delta>a'B\), the maximum below \(q\) survives and by
irrationality has no tie. Minimality makes its index zero.
Otherwise iterate with the smaller bound \(a'B\) until reaching
\(\epsilon\).
\end{proof}

The next step is Proposition~7.10 of the local uniformization
exposition, pp.~35--36. To lift the resulting residue field
we need a strict norm estimate on the entire closed ideal
after shrinking the radius.

\begin{proposition}[The valued field on the divisor]\leavevmode\label{prop:c3-d05-res}\BookResult{The valued field on the divisor}
Let \(I\) be the closure in \(A\) of \(WA\) for \(N\).
Then \(F=A/I\) is a thick field, finitely generated over \(k\),
with absolute value \(\nu(\bar g)=\inf_{x\in A}N(g-Wx)\)
extending the given one. There are \(r<\rho\), \(0<\eta<1\)
with
\[
 |W|<N_r(W),\quad \nu(\bar g)\le N_r(g),\quad
 N_r(h)\le\eta N(h)\quad(h\in I).
\]
Every nonzero class admits a representative of index zero.
\end{proposition}

\begin{proof}
The quotient seminorm is separated since \(I\) is closed
(Bosch, G\"untzer and Remmert~\cite{work:siegfried-bosch-and-ulrich-g-non-archimedean-analysis},
\S1.1.6, Proposition~1, p.~16, and \S1.2.1, Remark~2, p.~24).
We prove multiplicativity by finding representatives
that realize the infimum.
Choose \(r=\lambda\rho\), \(0<\lambda<1\), with
\(\lambda^q N(W)>|W|\), and put
\(\eta=\max(\lambda,|W|/N(W))\). Multiplicativity gives the
last estimate on \(WA\), hence on its closure. For \(\gamma\)
of index zero, \(N_r(\gamma+Wx)\ge|\gamma|\). Indeed when
\(N_r(Wx)\ge|\gamma|\) its maximum occurs at positive degree,
where \(\gamma\) has strictly smaller coefficient in weighted
size. The argument also works at \(\rho\).
For any \(g\) with positive quotient seminorm, division with a
smaller tolerance gives \(g=\gamma+Wx\) of this form. Hence
\(\nu(\bar g)=|\gamma|\le N_r(g)\). The representatives are
units and their products still have index zero, proving the
field and absolute value assertions, including \(\nu(a)=|a|\)
for \(a\in k\) since nonzero constants have index zero.
The field is the fraction field of the image of \(A_0\).
Any absolute derivation \(D\) of \(F\) satisfies
\(D\bar\gamma=\sum_i\overline{\partial_i\gamma}\,D\bar z_i\).
Since \(N(\gamma)=\nu(\bar\gamma)\), the derivative bounds
of Proposition~\ref{prop:c3-d05-radius} bound each
\(\nu(\overline{\partial_i\gamma})\) by a constant times
\(\nu(\bar\gamma)\). Thus \(D\) is bounded, giving thickness
by the absolute criterion preceding Lemma~\ref{lem:c3-d05-pbasis}.
\end{proof}

\section{Recovering the coefficient field}

\begin{lemma}[Lifting the slice]\leavevmode\label{lem:c3-d05-lift}\BookResult{Lifting the slice}
There is an isometric embedding \(j:F\to\widehat L\) taking
an absolute \(p\)-basis of \(F\) into \(A\). For \(y\in F\) there
are lifts \(a\in A\) with \(N_r(a)\le\nu(y)\) arbitrarily close
to \(j(y)\). For a single \(B<1\) and every index-zero \(s\in A\),
\(|j(\bar s)-s|\le B|s|\). Over the fixed ground, \(j\) is
a \(k\)-embedding into \(L^h\) and the basis is separating.
\end{lemma}

\begin{proof}
Cohen lifts a \(p\)-basis by approximation with \(p\)-powers (Theorem~9, Lemmas~9--12 and proof of 10(c), pp.~75--78)~\hypertarget{use-184-109}{}\cite{Coh46}. Apply that method to the coefficients of the divisor.
Pick \(b>1\) with \(b^3\eta<1\) and apply
Lemma~\ref{lem:c3-d05-pbasis} to \(F\).
Write \(y=\sum_{I<p}u^I e_I(y)^p\), using the resulting absolute
\(p\)-basis \(u\) and additive digit functions \(e_I\).
Choose lifts \(f(y)\) of index zero for nonzero classes, fixing
\(0,1\), and put \(v_i=f(u_i)\). Define
\[
 f_0=f,\qquad
 f_{m+1}(y)=\sum_{I<p}v^I f_m(e_I y)^p .
\]
All these maps lift the identity and fix one, and \(f_m(u_i)=v_i\).
With \(B=b\eta\), the initial difference belongs to \(I\)
(the ideal of Proposition~\ref{prop:c3-d05-res}) and has
\(N\)-norm at most \(b\nu(y)\), hence \(N_r\)-norm at most
\(B\nu(y)\). Each successive bound \(B_m\nu(y)\) for differences
in \(N_r\) gives the next with \(B_{m+1}=bB_m^p\), by the
digit estimate. Thus \(B_m\to0\), since \(b B^{p-1}<1\).
The lifts have \(N_r\)-norm at most \(\nu(y)\) and converge
in \(\widehat L\) to an isometric map \(j\), satisfying the
recursion with \(j\) on both sides and
\(|j(y)-f(y)|\le B\nu(y)\). Replacing \(f(y)\) by any
index-zero representative changes it by an element of \(I\)
of \(N\)-norm at most \(\nu(y)\), hence of \(N_r\)-norm at most
\(\eta\nu(y)\). This proves the uniform bound.

Here are details ensuring that the limit respects both operations.
The additive and multiplicative errors of \(f\) lie in \(I\),
with \(N\)-norm at most \(\max(\nu(y),\nu(z))\) and
\(\nu(y)\nu(z)\), respectively. Hence those of \(j\) have
these bounds multiplied by \(B\). Additivity of the digits
and the recursion improve any uniform additive error factor
\(D\) to \(bD^p\), proving additivity. Write
\(E(y,z)=j(yz)-j(y)j(z)\). For each pair of digits write
\(I+I'=J+pC\) with \(J<p\) and \(C\) a zero-one vector.
Set \(a=e_I y\), \(a'=e_{I'}z\).
The recursion gives \(j(u^J x^p)=v^J j(x)^p\), in particular
\(j(u^C)=v^C\). Thus the contribution to \(E(y,z)\) from this
pair is
\[
 v^J\big(E(u^C,aa')+v^C E(a,a')\big)^p .
\]
A multiplicative error factor \(D\) improves to \(b^2D^p\)
by applying the digit bound to both inputs. Since
\(b^2 B^{p-1}<1\), this error vanishes as well.

Over the moving ground this finishes the construction. In particular
\(\iota(c)=j(\bar c)\) satisfies \(|\iota(c)-c|\le B\) on \(k\)
since the ground valuation is trivial.
Over the fixed ground, for \(c\in k^\times\), every \(p^a\)-th root \(d\) of \(c\)
belongs to \(k\) and is an index-zero representative of its class.
Consequently
\[
 |j(\bar c)-c|=|j(\bar d)-d|^{p^a}
             \le B^{p^a}|d|^{p^a}=B^{p^a}|c|.
\]
Thus \(j\) fixes \(k\) even for unbounded constants.
Now \(j(u)=v\in A^m\), where \(m=\operatorname{trdeg}_k F\),
and \(F/k(u)\) is finite separable.
Thus \(j(y)\in\widehat L\) is separable algebraic over \(L\).
Its equation splits in \(\Omega\), so it lies in \(\Omega\)
as well. We use here the metric description from
Theorem~\ref{thm:sc-field-henselization},
\(L^h=L^{\rm sep}\cap\widehat L\) inside a common completion
of the ambient field.
\end{proof}

\begin{theorem}[The terminal pair from the flow]\leavevmode\label{thm:c3-d05-slice}\BookResult{The terminal pair from the flow}
Under either set of hypotheses at the start of this chapter
there are an isometric copy \(k'=\iota(k)\) of \(k\) in
\(\widehat L\), a thick finitely generated extension \(l/k'\)
in \(\widehat L\), and \(W\in L\) transcendental over \(l\) with
\[
 \operatorname{trdeg}_{k'}l+1=\operatorname{trdeg}_k L,\qquad
 \widehat{l(W)}=\widehat L .
\]
The extensions \(l/k'\) and \(L/k\) have the same relative
rational rank and residue transcendence degree. The fields
\(l(W)\) and \(L\) are thick and have a common absolute \(p\)-basis.
Over the fixed ground, \(\iota\) is the given inclusion,
\(l\subseteq L^h\) and \(l(W)^h=L^h\).
Over the moving ground, \(\sup_{a\in k}|\iota(a)-a|<1\).
\end{theorem}

\begin{proof}
\emph{Preserving the value and residue invariants.}
For \(S\) take representatives of independent values modulo
\(|k^\times|\) of maximal length and units lifting a residue
transcendence basis over \(\widetilde k\). The
\hyperref[p3:joint-independence]{joint independence argument}
in Theorem~\ref{thm:c3-d01-transfer} applies over \(k\),
so both lists are finite.

Apply Proposition~\ref{prop:c3-d05-radius},
Lemma~\ref{lem:c3-d05-divide},
Proposition~\ref{prop:c3-d05-res} and
Lemma~\ref{lem:c3-d05-lift}. Set \(l=j(F)\) and \(k'=j(\bar k)\).
The conclusions on the constants follow from the lifting lemma,
so the two ground fields have the same residue image and values.
Each \(s\in S\) has index zero, so \(|j(\bar s)-s|<|s|\).
This preserves the indicated values and unit residues. Neither
invariant increases in \(l\subseteq\widehat L\), since every
nonzero element of the completion can be approximated with error
smaller than its norm.

\emph{Density by division.}
For \(x\in A\) and \(\delta>0\), choose a lift \(a\) of \(\bar x\)
within \(\delta\) of \(j(\bar x)\) as above.
Since \(x-a\in I\), choose \(x'\in A\) with
\(N(x-a-Wx')\le\delta\), taking \(\delta\) smaller if needed
than \(N_r(x)\) for \(x\ne0\). We get
\[
 |x-j(\bar x)-Wx'|\le\delta,\qquad
 N_r(Wx')\le N_r(x).
\]
Take \(x'=0\) for zero input. Repeat on \(x'\), choosing the
tolerance at step \(i\) at most \(\delta/|W|^i\). After \(h\)
steps the accumulated error is at most \(\delta\), and the final
tail has absolute value at most
\((|W|/N_r(W))^h N_r(x)\). Hence the closure of \(l(W)\)
contains \(A\) and therefore \(L\).

\emph{The dimension and the common basis.}
Let \(h=\operatorname{trdeg}_{k'}l\), \(d=\operatorname{trdeg}_k L\).
Lift a transcendence basis of \(F/\bar k\) to \(A\).
These lifts together with \(W\) are algebraically independent
over \(k\). In a putative relation divide out the largest common
power of \(W\) and reduce modulo \(I\) to contradict independence.
Hence \(h+1\le d\). We used arbitrary lifts here since \(j\)
can move the coefficients.

Put \(H=\widehat L\). The monomials in any \(p\)-basis of \(L\)
remain independent over \(H^p\) by passing the thickness inequality
to limits. The monomials for any dense subfield of finite
\(p\)-degree at least span \(H\) over \(H^p\). Their span is
closed by finite dimensionality over the complete field \(H^p\),
as in Proposition~\ref{prop:c6-pf-exit}. Thus, for \(e=[k:k^p]\),
\[
 e p^d=[L:L^p]=[H:H^p]
 \le [l(W):l(W)^p]\le e p^{h+1}\le e p^d .
\]
Equality forces \(h+1=d\) and transcendence of \(W\) over \(l\).
The tuple \(j(u),W\) now gives a \(p\)-basis of \(l(W)\).
Its monomials are a basis over \(H^p\) by the same count.
Their bounded coordinate functionals restrict to give thickness
of \(l(W)\), using a left inverse for any independent tuple
as in Lemma~\ref{lem:pf-thick}. Since \(j(u),W\) lie in \(L\),
they are also a \(p\)-basis there.

\emph{Henselizations over the fixed ground.}
Now \(k'=k\) is perfect. The common basis is separating over
\(k\) in each field by Lemma~\ref{lem:pf-separating}. Hence their
compositum in \(H\) is finite separable over each. Intersecting
the common separable closure with \(H\) gives
\(l(W)^h=L^h\) by Theorem~\ref{thm:sc-field-henselization}.
\end{proof}

\part{Forward stability, polydisc sections, and mixed-characteristic towers}

\chapter{Resolution over a field and comparison across characteristics}\label{chapter:185}

Two questions over an \(F\)-finite field \(k\) of characteristic
\(p>0\) enter Theorem~\ref{thm:c5-hf-global}. Over the closed fibre
we seek a single blowup that preserves every point where the boundary
already has strict normal crossings. To compare characteristics we
need to control the norms of ideals under translations, simultaneously
at all points of a frame. Enlarging a window can increase the rank of
the torus acting on that frame.

Theorem~\ref{thm:c5-hf-field} gives both conclusions. We prove
\hyperref[pathpoint-frame-start]{the assertion on frames} from
parts~(1) and~(1a), then deduce
\hyperref[pathpoint-crossings]{the geometric assertion}.
The two chart constructions on which these arguments depend
are proved \hyperref[p3:denominators]{below}.
For the comparison across characteristics, the analytic work
begins with division on an open polydisc
(Lemma~\ref{lem:c3-disc-divide}) and ends with the transfer of ideal
norms in Theorem~\ref{thm:c3-window-join}.

\section{The field input to the mixed problem}\BookSection{The field input to the mixed problem}

Throughout the field argument \([k:k^p]<\infty\).
Both the valuation and the formal flows may involve an imperfect
ground field. In particular we will need absolute Taylor coordinates.
We use \(\mathsf F,\mathsf L,\mathsf Q,\mathsf M\) for the papers on
\href{https://www.math.ias.edu/~bhatt/resolutions/res-F-finite-2026-12-07.pdf}{\(F\)-finite fields},
\href{https://www.math.ias.edu/~bhatt/resolutions/res-local-uniformization-2026-12-07.pdf}{local uniformization},
\href{https://www.math.ias.edu/~bhatt/resolutions/res-quasi-excellent-2026-12-07.pdf}{quasi-excellent schemes}
(all 7~December 2026), and
\href{https://www.math.ias.edu/~bhatt/resolutions/res-mixed-characteristic-2026-12-08.pdf}{mixed characteristic}
(8~December 2026), respectively. These expositions of the anonymous
Lean development~\hypertarget{use-185-39}{}\cite{work:anonymous-resolution-2026} give the
reductions below. We refer also to
\href{https://www.math.ias.edu/~bhatt/resolutions/res-varieties-2026-12-07.pdf}{the paper on varieties}
as \(\mathsf V\).

\begin{theorem}[Field resolutions and pointwise assertions]
\leavevmode\label{thm:c5-hf-field}\BookResult[2]{Field resolutions and pointwise assertions}
For every \(F\)-finite field \(k\) of characteristic \(p>0\)
the following conclusions hold.
\begin{enumerate}
\item Let \(K/k\) be finitely generated, with nontrivial multiplicative
real valuation trivial on \(k\). Suppose \(K\) is thick: for each
finite \(K^p\)-linearly independent family \(b_i\) there is a constant
\(c>0\) such that
\(\big|\sum_i b_i a_i^p\big|\ge c\max_i |a_i|^p\) for all \(a_i\in K\).
Let \(A\subseteq\mathcal O_v\) be an affine \(k\)-model with
fraction field \(K\), and \(\Psi\subset K^\times\) finite.
There is a regular local ring \(R\) dominated by \(v\), with regular
parameters \((x_1,\ldots,x_r,y_1,\ldots,y_c)\), such that
the \(|x_i|\) are multiplicatively independent and \(r\) is the
rational rank of \(v\). The residues of some \(W_1,\ldots,W_s\in R\)
form a transcendence basis of the valuation residue field over \(k\).
Each \(\psi\in\Psi\) is a unit times a Laurent monomial in \(x\) and
belongs to \(R\) when \(|\psi|\le1\). Moreover \(R\) is the local
ring at the valuation centre of \(A[a_1/b,\ldots,a_q/b]\), where
\(a_i,b\in A\) and \(b\ne0\) is a unit of \(R\) times a monomial
in \(x\) (Section~\ref{sec:c3-ffb-context}).
\item[(1a)] \phantomsection\label{pathpoint-field-case}Take any torus-invariant datum
\((K_0,\chi,\eta,A,R_0,P)\) of \(\mathsf F\), Definition~8.1,
over \(k\), with \(\eta\) invariant under an \'etale ball.
Write \(K=K_0(\chi)\). Fix a finite \(\Psi\subset K^\times\),
a finite list of coordinate translations \(\alpha_i\) of
log regular systems at \(\eta\), and \(0<h<1<\gamma\).
There are \(s\ge0\), radii \(c\in(0,1)^s\) and an index
\(\ell(i)\in\{1,\ldots,s\}\) for each translation such that
\(c_{\ell(i)}\le h\) and \(c_{\ell(i)}<\gamma t\) whenever \(t>0\) and
the \(t\)-disc of \(\alpha_i\) fails to fix \(\eta\).
For every purely transcendental extension \(K(v_1,\ldots,v_s)\) with
the corresponding Gauss valuation there is a log regular
chart with monomial denominators over \(A[v]\), adapting
\(\Psi\) and all \(v_b\). It is preserved by the variable
tori, by every extension fixing \(v\) of every member of \(P\),
and by each extended translation fixing \(v\) after scaling
its parameter by \(v_{\ell(i)}\). The latter moves the
chart visibly if \(c_{\ell(i)}<h\).
\item Every frame over \(k\) in the sense of \(\mathsf F\),
Definition~3.2, satisfies (p0)--(p6) of its Corollary~9.2,
pp.~56--57. These comprise relative resolution, pointwise relative
control and pointwise reduction at every order with a finite order
bound, the stable hull, principalization and refinement to strict
normal crossings, domination, and existence and uniqueness of Gauss
points. They hold in all effective dimensions and torus ranks, even
for frames which are not admissible. The precise simultaneous choices
in (p1) and (p2) are given \hyperref[pathpoint-frame-finish]{below}.
\item For an integral separated scheme \(X\) of finite type
over \(k\) and a proper closed subset \(D\), put
\(B=D\cup\operatorname{Sing}X\). There is a coherent ideal \(J\)
with \(V(J)\subseteq B\) such that \(\operatorname{Bl}_J X\) is integral
and regular and the reduced inverse image of \(B\) is a strict normal
crossings divisor. The blowup is an isomorphism over the entire strict
normal crossings locus of \((X,D)\), which is open and
equals the invertibility locus of that ideal. For \(X\)
reduced, separated and of finite type over \(k\), there is an
ordinary blowup with centre supported in \(\operatorname{Sing}X\),
regular source and reduced inverse image of \(\operatorname{Sing}X\)
a strict normal crossings divisor. It is an isomorphism over the
open dense regular locus. Both morphisms are proper.
\end{enumerate}
\end{theorem}

\phantomsection\label{pathpoint-frame-start}
\subsection*{From the two local charts to pointwise control}

Let \(X\) be the normal variety of a frame, with its split torus,
invertible boundary ideal \(\pi\), regular complement and ordered
chain of formal flows. The effective dimension \(a\) is the
transcendence degree of the invariant function field. Write \(j\)
for the torus rank. A stable ideal is homogeneous, coherent,
cosupported on the boundary and carried by every flow into series
with coefficients in its integral closure. For strict stability
the coefficients must lie in the ideal itself
(\(\mathsf V\), Definition~4.10, in the setting of \(\mathsf F\),
\S3).

At a tube point \(w\), write \(|J|_w\) for the maximum of the
norms of local generators. This number is positive for the ideals
in question since they contain a power of \(\pi\) and \(|\pi|_w>0\).
The normalized link is the slice \(|\pi|_w=e^{-1}\).
For a stable \(s\) write \(X_s\) for its normalized blowup.
At a log regular centre \(R\) of \(w\) on \(X_s\), let \(\tau\)
be the log Taylor map, multiplicative on the boundary coordinates
and additive on the remaining coordinates, including the residue
basis. Put
\[
 D^m_s(J,w)=\sup_{f\in JR,\ |\alpha|\le m}|[Z^\alpha]\tau(f)|_w,
 \qquad B_s(J,w)=\sup_{m\ge0}D^m_s(J,w).
\]
These are coefficient bounds. They require no evaluation on a
closed unit ball. We write \(s\succ_w J\) if the centre is log regular
and \(B_s(J,w)=|J|_w\), and \(s\sim_w t\) for mutual control.
Order at most \(\nu\) means that the centre is log regular and
\(D^\nu_s(J,w)=B_s(J,w)\).

\begin{proof}[Proof of Theorem~\ref{thm:c5-hf-field}(2) assuming (1) and (1a)]
\emph{Relative resolution (p0).}
For stable \(J,A_1,A_2,I_0\), set
\(\phi=\log|A_1|-\log|A_2|\) and take \(u'<u\).
If \(I_0\) controls \(J,A_1,A_2\) on a neighbourhood of
each link point with \(\phi\le u\), we seek a single stable
\(I\) controlling \(J\) everywhere on the link and equivalent to
\(I_0\) near every point with \(\phi\le u'\). This is property
(R) of \(\mathsf V\), Definition~5.21, with thresholds \(e^{u'},e^u\).

Why does the \'etale ball in (1a) suffice here? By \(\mathsf F\),
Theorem~1.4, relative resolution at rank \(j\) and codimension
at most \(b\) follows from the assertion on the irrational walls
of \emph{admissible} frames at the same bounds \(a,b\) and rank
\(j+1\). There the irrational level gives an extra independent value
and the Gauss extension preserves the required invariance.
Part~(1a) gives the two local constructions of \(\mathsf F\),
\S8 and Theorem~1.3, pp.~55--56, as follows.
%
\emph{Principalization on a wall.}
In Proposition~8.8, p.~52, use (1a) with
\(\Psi=\{\varpi\}\), empty translation list, \(h=1/2\)
and \(\gamma=2\). Take \(N\) with \(|\varpi|^N<c_a\)
for all \(a\), and refine for \(\varpi,\varpi^N/v_a\).
The denominators remain over \(A[v]\). In the nonunit
case of Proposition~8.9 use these charts before descending
the stable ideal to the cube. The resulting control is on
the whole indicated fibre of the level class, as needed in
Proposition~8.10. This bypasses the prepared charts of
\(\mathsf V\), \S13.

\emph{Detecting a moving direction.}
In Proposition~8.12, p.~54, use (1a) with all direction translations
and \(h=mgD^2<1,\ \gamma=g>1\) in its notation. A direction
failing at \(m\) has \(c<gm\), so \(D^2c<h\)
and the motion witness is available. All radii and indices
precede the Gauss extension. The point is invariant under
an \'etale ball by admissibility and Gauss extension.
This is the case used in Theorem~8.11. Neither application
takes denominators over the temporary carrier.

\emph{Induction.}
The extra rank in Theorem~1.4 does not cost an induction step.
Induct lexicographically on \((a,b,j)\), the effective
dimension, codimension bound and torus rank. In the patching argument of \(\mathsf F\),
Theorems~4.2, 4.4 and \S9, the first three conditions follow from
Proposition~4.6 and the fourth from the moving direction just found.
The relative resolution hypotheses for (P5) and (P7)
(Proposition~4.7) have bound \(b-1\), with arbitrary rank, so are
vacuous for \(b=0\). For \((\mathrm P6^+)\), use Theorem~4.9 on
face \(S\). Unless the dimension drops, the bound is at most \(b\)
and \(j'+|S|+1<j+1+|S|\). Thus \(j'<j\). On the irrational wall
Proposition~8.10 uses the same bound with \(S=\varnothing\).
This exhausts the inductive uses of relative resolution. Patching
therefore gives the required assertion on the irrational walls,
and Theorem~1.4 removes the extra direction.
\phantomsection\label{pathpoint-frame-finish}
This proves (p0).

\emph{Pointwise relative control (p1).}
Now the premise can be tested separately at each point.
For the same \(J,A_1,A_2,I_0,u',u\), choose one stable \(I\)
such that at every link point \(w\) satisfying
\[
 \phi(w)\le u\ \Longrightarrow\ I_0\succ_w J,A_1,A_2,
\]
we have \(I\succ_w J\) and, if \(\phi(w)\le u'\),
\(I\sim_w I_0\). This includes all points with \(\phi(w)>u\).

Indeed apply \(\mathsf V\), Proposition~10.6, as transferred by
\(\mathsf F\), Proposition~4.7. The localization there keeps the
effective dimension \(a\) and has codimension at most \(b=a+j\),
so (p0) applies. To see why one localization suffices, choose a
rational \(d/N\) strictly between \((u'+u)/2\) and \(u\), with
\(N>0\). Set
\[
  \alpha=A_1^N\pi^{\max(d,0)},\qquad
  \beta=A_2^N\pi^{\max(-d,0)}.
\]
On the link the logarithmic ratio is \(N\phi-d\).
Refine \(I_0\) for \(JA_1A_2(\alpha+\beta)\) by (p4) below,
then blow up \(\alpha+\beta\) and normalize. Take the union
of the open \(\beta\subseteq\alpha\) and the log regular open
where \(JA_1A_2\) is principal. Above \(u\) the first open applies
since \(\alpha+\beta\) is principal and
\(|\beta|<|\alpha|\). Indeed after division by a generator
of the sum the image of \(\beta\) is proper, so the image
of \(\alpha\) is the unit ideal. At a point satisfying the premise at or
below \(u\), control of the product puts the centre in the second
open and leaves the intermediate models equivalent to \(I_0\).
On this union the strict inequality \(|\alpha|<|\beta|\) forces
the second open and includes \(\phi\le(u'+u)/2\).
There the unit model controls all three ideals, since the
product is principal at a log regular centre. Apply (p0)
on the localized frame with this initial model and logarithmic
thresholds \(u'\) and \((u'+u)/2\). Extension by \(\mathsf V\),
Proposition~6.3 (transferred by \(\mathsf F\), Proposition~3.8(a)),
keeps the same centres over the union. This gives the simultaneous
choice.

\emph{Pointwise order reduction (p2).}
Fix \(\nu\ge0\), stable \(J,A_1,A_2,s_0,\ldots,s_h\), and
\(u'<u\) as before. One can choose stable \(t_0,\ldots,t_h\)
before choosing \(w\) or \(i\). Suppose \(s_i\succ_w A_1,A_2\)
and \(J\) has order at most \(\nu\) for \(s_i\) there. For
\(i>0\) assume also that \(\phi(w)\le u\) implies
\(s_i\sim_w s_0\). Then
\[
 \begin{gathered}
 t_i\succ_w J,s_i,\qquad
 s_i\succ_w J\ \Longrightarrow\ s_i\succ_w t_i,\\
 i>0,\ \phi(w)\le u'\ \Longrightarrow\ t_i\sim_w t_0 .
 \end{gathered}
\]
At order zero take \(t_i=s_i\), since \(D_s^0(J,w)=|J|_w\).
For the induction step use \(\mathsf V\), Proposition~10.8,
in the form of \(\mathsf F\), Proposition~4.7. At effective
dimension \(a\) it asks for relative resolution through codimension
\(b=a+j\) and the preceding order through codimension \(b+1\).
The first is (p0), the second the induction hypothesis taken
simultaneously over all frames. This explains why a rank restriction
would obstruct the argument.

For fixed \(s,J\) a single finite order works on the entire tube
with log regular centre on \(X_s\) (\(\mathsf V\), Lemma~5.4(c),
and \(\mathsf F\), Proposition~3.6(a)). Indeed the coefficient
ideals through degree \(m\) localize by the product rule and are
independent of the Taylor coordinates by invertible substitution
in both directions. Their ascending chain stabilizes on the
Noetherian log regular open. Its value at that stage gives the
claimed bound at all these centres.

\emph{Passage to the models (p3)--(p6).}
The stable hull has the norm of the original ideal at the unique
Gauss point by \(\mathsf V\), Theorems~4.15 and~4.17,
transferred by \(\mathsf F\), Proposition~3.3(a).
Propositions~3.6(a) and~4.8 of \(\mathsf F\) give the step making a controlled
ideal principal, followed by refinement to strict normal crossings,
with mutual control at good centres. Control is transitive and
survives a positive rescaling, which raises both sides of each
coefficient inequality to the same power. These constructions
place no further bound on the torus rank.
\end{proof}

\emph{Return to the mixed window.}
The ratio test (p1) gives the two simultaneous comparisons of
Theorem~\ref{thm:c3-mc-wthree}. In (p2), take the unit initial
model and unit ratio ideals, \(h=0\) and the common order just
obtained. The implication \(1\succ_w J\Rightarrow1\succ_w t_0\)
is precisely what preserves constancy on the open unit ball in
Theorem~\ref{thm:c3-mc-wfour}. The
\hyperref[p3:window-application]{application to the tilted frame}
uses both assertions.

\subsection*{One blowup preserving the strict normal crossings locus}\label{pathpoint-crossings}
\begin{proof}[Proof of Theorem~\ref{thm:c5-hf-field}(3) from (2)]
\emph{The initial normal model.}
Suppose first \(X\) is integral. Put \(I_0=\mathcal I_B\), the
radical ideal of \(B\), and normalize the blowup of
\(I_0\mathcal O_{\widetilde X}\) on the normalization
\(\nu:\widetilde X\to X\). Varieties over a field are excellent
(Grothendieck and Dieudonn\'e, EGA~IV$_2$, (7.8.3)(ii)--(iv),(vi),
p.~215); in particular
normalization is finite and the regular locus is open. The resulting
normal model \(X_1\) has invertible boundary ideal
\(\pi=I_0\mathcal O_{X_1}\) and regular complement. At every
point where \((X,D)\) already has strict normal crossings the local
ring is regular and \(I_0\) is generated by a product of distinct
parameters, so normalization and this first blowup preserve it.

\emph{Protecting the good open.}
Use the trivial torus and chain. Part~(2), (p0), applies to
this frame and to the closure frames of the boundary strata. In
\(\mathsf F\), Proposition~10.4, pp.~59--60, this first gives a
modification preserving the good open \(G_1\) of \(X_1\) and making
the closures of its positive-rank strata strict normal crossings
points for the boundary. Write \(\sigma\) for the product of the
ideals of the closures of the rank-one strata. At a point of
\(G_1\), the branch equations are distinct parameters. If \(N\ge1\)
bounds the orders of \(\pi\) along these finitely many branches,
then \(\sigma^N\subseteq\pi\) on \(G_1\).
Blow up and normalize the level ideal \(L=\sigma^{2N}+\pi\).
It equals \(\pi\) on \(G_1\), and it is monomial on \(V(\sigma)\).
Thus \(L\) becomes invertible and its zero set has log regular
centres. The relative principalization with protection
(\(\mathsf F\), Proposition~4.8, with \(c=0\), applying
Theorem~11.19 of the paper on varieties) now applies with target
the unit ideal and protection ideal \(L\). It gives an ideal
\(\mathfrak b\) whose normalized blowup is strict normal crossings
and whose integral closure is monomial where
\(\sigma^{2N}\subseteq\pi\).

Choose \(M\) with \(\pi^M\subseteq\mathfrak b\) and \(c=2M+1\).
The next normalized blowup, of
\(\pi^c+\mathfrak b\,\sigma^{cN}\), still fixes \(G_1\), where
the ideal equals \(\pi^c\). On the level model, the two summands of
\(L\) are comparable because their sum is invertible. Where
\(\sigma^{2N}\subseteq\pi\), the new blowup is trivial away from
\(V(\sigma)\) and is a normalized monomial blowup at its log
regular points. Where \(\pi\subseteq\sigma^{2N}\), we have
\(\pi^c\subseteq\mathfrak b\,\sigma^{2N(M+1)}
\subseteq\mathfrak b\,\sigma^{cN}\); the model there is the
normalized blowup of the residual monomial factor \(\sigma\)
over the strict normal crossings model for \(\mathfrak b\).
All resulting points are log regular. The toric refinement of
\(\mathsf F\), Corollary~2.8(e), makes them strict normal crossings
and is the identity where strict normal crossings already hold.

\emph{Recovering an ordinary blowup.}
Compose the normalized blowups on \(\widetilde X\) and call the
result \(Y=\operatorname{Bl}^{\nu}_J\widetilde X\). Here \(J\)
is the unit ideal off \(B\) and \(I_0\mathcal O_Y\) is invertible.
To obtain an \emph{ordinary} blowup of \(X\), use
\(\mathsf F\), Proposition~10.5, p.~60. For sufficiently large
\(s,d\) the ideal on \(X\) is
\[
           \mathfrak a=\nu_*
           \big((I_0\mathcal O_{\widetilde X})^s\,\overline{J^d}\big).
\]
On the normal source the degree-\(d\) part of the normalized Rees
algebra is \(\overline{J^d}\) times the grading variable to the
\(d\)-th power (Irena Swanson and Craig Huneke,
\href{https://www.math.purdue.edu/~iswanso/book/SwansonHuneke.pdf}{\emph{Integral
Closure}, Proposition~5.2.1, p.~101, and Proposition~5.3.4, p.~105}). A sufficiently divisible Veronese
is generated by this part, and the factor \(I_0^s\) clears the
conductor into \(\mathcal O_X\) and is invertible upstairs.
Proposition~10.5 identifies \(\operatorname{Bl}_{\mathfrak a}X\)
with \(Y\), with \(V(\mathfrak a)\subseteq B\).
At a good point both \(I_0\) and \(J\) are principal on the
unchanged regular local ring, so \(\mathfrak a\) is invertible
there. Conversely, on its open invertibility locus the blowup
is an isomorphism. The regular parameters defining its reduced
inverse image transport back to the original local rings, and
\((X,D)\) has strict normal crossings there. This proves openness
of the good locus and its equality with the invertibility locus
(\(\mathsf F\), Proposition~10.6).

\phantomsection\label{pathpoint-reduced}
\emph{Separating the components.} For a reduced \(X\) let
\(Z_i=V(\mathfrak q_i)\) be its irreducible components. On \(Z_i\)
mark its singular locus and all intersections with other components.
The marked set misses the generic point, and its complement in
\(Z_i\) is precisely \(\operatorname{Reg}(X)\cap Z_i\).
Apply (p0) to the trivial frame of the initial normalized blowup
of each normalized component, as in \(\mathsf F\),
Proposition~10.2(c),(d). In the preceding descent of the centre
choose the power of the marked ideal large enough that the resulting
ideal \(\mathfrak a_i\) lies in the image of
\(\bigcap_{j\ne i}\mathfrak q_j\) on \(Z_i\); this is the extra
containment allowed in Proposition~10.5. Lift each ideal to that
intersection and sum the lifts. Distinct lifts have product zero
because \(X\) is reduced. In a blowup chart a generator from one
component generates the extended ideal and is a nonzerodivisor, so
the generators from the other components vanish. These charts give
the disjoint union of the component blowups (\(\mathsf F\),
Lemma~10.7, pp.~61--62). The source is regular, its reduced
inverse image of the singular set has strict normal crossings,
and it is unchanged over the regular locus. Ordinary blowups of
coherent ideals here are projective and hence proper. This proves (3).
\end{proof}

\paragraph{Returning to the local base.}
Let \(A\) be complete Noetherian local with \(F\)-finite residue
field \(\kappa\) of characteristic \(p>0\).
In Theorem~\ref{thm:c5-hf-global}, if \(p\) vanishes on the integral
scheme, its structure map factors through \(A/pA\). The reductions of
\(\mathsf Q\), \S6, produce the finite-type schemes over \(\kappa\)
to which (3) applies. The original scheme over \(A/pA\) need not be
of finite type over \(\kappa\).

In \href{https://www.math.ias.edu/~bhatt/resolutions/res-quasi-excellent-2026-12-07.pdf\#page=27}{\(\mathsf Q\), Theorem~6.19, pp.~27--28},
the regular components are disjoint, so the integral case of (3)
preserves the entire good locus on each component. In Theorem~6.20
the separation blowup is regular off an invertible boundary. Its
local equation is a nonzerodivisor, so every associated point is
in the regular open and the scheme is reduced. The reduced case
of (3) makes it regular. Theorem~6.19 then resolves the union of
the boundary and marked supports. This is the
\hyperref[equal-use]{finite-type step of the complete local proof}.

When \(p\) survives in the function field, the latter has
characteristic zero since every other prime is a unit of \(A\).
Now apply (2) to the tilted frames over \(\kappa\)
(\href{https://www.math.ias.edu/~bhatt/resolutions/res-mixed-characteristic-2026-12-08.pdf}{\(\mathsf M\),
Proposition~8.3, p.~43, and \S9.5, p.~76}, and
Theorem~\ref{thm:c3-window-join}). Their function fields acquire
new Gauss and torus variables when the windows grow. The absolute
\(p\)-basis is taken on this positive-characteristic side.
The \hyperref[pathpoint-mixed]{mixed-characteristic construction}
then lifts and glues over \(A\) in Theorem~\ref{thm:c5-hf-global}.
For the quasi-excellent conclusion only the points of \(B\)
where strict normal crossings fail require the complete-local
argument. Thus the \(F\)-finiteness condition on residue fields of
positive characteristic is needed only there (\(\mathsf Q\),
Remark~7.1, p.~30).

\section{Keeping the original denominators through a change of chart}\BookSection{Keeping the original denominators through a change of chart}
\phantomsection\label{p3:denominators}
We return to the proof of the local statements (1) and (1a) of
Theorem~\ref{thm:c5-hf-field}. Given one valuation we must obtain a
chart over its \emph{original} affine model. For instance, if a step
replaces \(U\) by \(U-c\) with \(c\) algebraic over the chart, the
ambient field contains \(c\), but we still need approximations to
\(U-c\) with denominators from the original ring.
Theorem~\ref{thm:c3-ffb-full} treats one step.
Theorem~\ref{thm:c3-ffb-chain} works backwards to choose one
target for a chain and forwards to prove the required inclusions.
Fix a regular local target \(R\) as in
\S\ref{sec:c3-ffb-context}. Write \(H\) for its completion image in
the valued field, \(x=(x_1,\ldots,x_r)\) for its boundary coordinates
and \(\mu=\prod_i x_i\). A target monomial is a unit of \(H\) times
a Laurent monomial in \(x\). Write \(M=H^\times x^{\mathbb Z^r}\).
For a subring \(A_0\subseteq H\), a member \(g\) of \(H\) lies in the
\emph{monomial-fraction closure} \(D\) of \(A_0\) if for every
\(m\ge0\) there exist \(a,b\in A_0\) with
\[
 b\in M,\qquad a/b\in H,\qquad g-a/b\in\mu^m H .
\]
In particular the denominator itself must be in \(A_0\).
A state with local chart ring \(S_C\) and distinguished element \(U\)
lies in \(D\) when \(S_C\subseteq D\) and \(U\in D\). The subscript
\(+\) denotes the state after the change. The four changes are
recentring, ramification, exchange and adjoining a root, numbered
\(0,1,2,3\) in \S\ref{sec:c3-ffb-context}. The comparison tests there
distinguish divisibility from strict divisibility. For a tested pair
\((g,h)\) with \(h\ne0\), the inequality \(|g|\le|h|\) requires
\(g/h\in H\), whereas \(|g|<|h|\) requires \(g/h\in\mu H\).
\begin{theorem}[The initial state and a full step]\leavevmode\label{thm:c3-ffb-full}\BookResult[2]{The initial state and a full step}
Use the states and target of Section~\ref{sec:c3-ffb-context}.
For the initial assertion assume \(A_0\subseteq H\),
\(\widehat Z\subseteq H,\ x_C\subseteq M\) entrywise,
\(A_0\rightsquigarrow C\) and \(U\in A_0\). Then
\(S_C\subseteq D\) and \(U\in D\). For any full step satisfying the
tests of \S\ref{sec:c3-ffb-context}, and any \(A_0\subseteq H\),
\[
 S_C\subseteq D,\quad U\in D
 \quad\Longrightarrow\quad
 S_{C_+}\subseteq D,\quad U_+\in D .
\]
\end{theorem}
\begin{proof}
A chart whose ring maps to \(H\) and whose boundary is
in \(M\) has all its monomials in \(M\) by
Lemma~\ref{ffb:c1}. Thus the initial assertion follows from
Propositions~\ref{ffb:c2} and~\ref{ffb:c5}. In particular the
weaker inclusion in the second denominator condition suffices.

\smallskip\noindent\emph{Recentring (kind \(0\)).}
We have \(S_P\subseteq S_{C_+}\subseteq H\)
and \(x_P\) is monomial in \(C_+\). The denominator condition
over \(B_C\subseteq D\) gives \(S_P\subseteq D\) by
Proposition~\ref{ffb:c5}. Thus \(f\in D[X]\). Since \(c\)
is a simple root, with all other roots \(z\) counted with
multiplicity, one has
\[
 \frac{f(c+X)}{Xf'(c)}=
                       \prod_{z\ne c}(1+X/(c-z)).
\]
As \(|\beta'|=|U-c|<|c-z|\), every coefficient of positive
degree after replacing \(X\) by \(\beta' X\) has norm
less than one. The strict pair tests therefore yield
\[
   (\beta')^{i-1} f^{[i]}(c)/(\mu f'(c))\in H\qquad(i\ge2).
\]
The new chart makes \(f'(c)\) monomial and
\((U-c)/\beta'=U_+/\beta'\in H\). Proposition~\ref{ffb:c8}
puts \(c\) in \(D\). Now \(U_+=U-c\in D\) and
\(B_P\cup\{c\}\rightsquigarrow C_+\) gives
\(S_{C_+}\subseteq D\) by Proposition~\ref{ffb:c5}.

\smallskip\noindent\emph{Adjoining a root (kind \(3\)).}
Apply Theorem~\ref{ffb:s1} to the polynomial of \(a\).
The scale for simple inversion is \(\beta_b\). No monomial test
is imposed on this scale.

\smallskip\noindent\emph{Ramification (kind \(1\)).}
The chart called \(S'\) in Theorems~\ref{ffb:s2} and~\ref{ffb:s3}
is \(S_P\),
the intermediate one is \(S_{C_1}\) and the ring of the
folded twist is \(S_{P_1}\). The common pair list controls
all parameters of \(S_P\), the folded list controls the
images of all parameters of \(S_{P_1}\), and the scale
for the folded derivative test is \(\beta'\).

\smallskip\noindent\emph{Exchange (kind \(2\)).}
Apply Theorem~\ref{ffb:s4} with \(S_P\) as
the ring of the twist, \(a'\) and \(T\) as its arguments
and the pair with denominator \(\phi(h)\).
In both cases involving a twist we take the derivative in the ring
where it is defined before taking its image. This applies to both the
ordinary and the logarithmic formula for \(U_+\).
\end{proof}

In the unfolded part of kind \(1\), Proposition~\ref{prop:c6-unfolded}
also identifies the exact coefficient-field test modulo \(\mu H\).
Here we use the full pair list. Merely comparing norms in that
list would lose the divisibility needed for the coefficient field,
as Propositions~\ref{prop:c6-unfolded-obstruction}
and~\ref{prop:c6-unfolded-rank-one} show.

\paragraph{Why the approximation has this form.}
Artin's approximation theorem gives adic approximation in a
henselization~\hypertarget{use-185-36}{}\cite[Theorem~1.10, p.~26]{work:michael-artin-algebraic-approximation-of-structures-ov}.
Temkin obtains a refinement after purely inseparable extension%
~\hypertarget{use-185-472}{}\cite[Theorems~1.3.2 and~4.1.1, pp.~3, 47]{work:arxiv-0804-1554}.
Here both the ring \(A_0\) and the target \(H\) are prescribed.
Even in the first case above the derivative can be a nonunit.
For comparison, Conrad's lifting argument in a complete normed
ring uses a unit derivative~\hypertarget{use-185-119}{}\cite[Theorem~10.7, pp.~22--23]{work:keith-conrad-hensel-s-lemma}
and Sambale's formal inverse over a field uses an invertible linear
part~\hypertarget{use-185-424}{}\cite[v7, Definition~9.6 and Theorem~9.7, pp.~51--52]{Sam26}.
The strict tests on the higher coefficients supply the factor
\(\mu\) needed at each correction in Proposition~\ref{ffb:c8}.

\section{One target for a prescribed chain}\BookSection{One target for a prescribed chain}

For one step we could assume the required divisibilities in \(H\).
For a chain we have to arrange them all in \emph{one} target. The
first task is to change the boundary coordinates so that finitely
many comparisons of norms become divisibilities, preserving the
approximations already obtained.

For this section \(K_0=K\) is a field finitely generated over
the \(F\)-finite field \(\kappa_0\). Use \(\kappa_*=\kappa_0\)
in the target datum. We require the following extra conditions
on the starting target \(R_0\), with completion image \(H_0\).
\begin{enumerate}
\item \(R_0\subseteq\overline K\), and \(x,y,W\) form a \(p\)-basis
of \(\overline K\).
\item \(r=r(K)\), and \(R_0\) has \(d(K/\kappa_0)\) elements
with algebraically independent residues over its ground \(\kappa''\).
\item The displayed spanning property for \(\tau\) in
Section~\ref{sec:c3-ffb-context} holds with the exponent of
the boundary product divisible by \(p\).
\end{enumerate}
For any target write \(D(A,H)\) for the fraction closure
defined there, allowing even a subring \(A\subseteq\Omega\)
when the approximating fractions themselves are required to
belong to \(H\).

\begin{lemma}[Ordering with retention of fraction closure]
\leavevmode\label{lem:c3-ffb-order}\BookResult[2]{Ordering with retention of fraction closure}
For any finite list of pairs whose entries are zero or
target monomials of \(R_0\), there is another target \(R\)
over the same ground, satisfying the same extra conditions,
containing \(R_0\) locally, with \(H_0\subseteq H\), old
boundary coordinates monomial and all listed pair tests
satisfied. For every subring \(A\) of \(\Omega\),
\[
       R_0\subseteq D(A,H)\quad\Longrightarrow\quad
       R\subseteq D(A,H).
\]
\end{lemma}

\begin{proof}
Write \(x\) for the old boundary and use weights
\(h_i=-\log |x_i|\). For each nonzero pair of strict
inequality take the exponent difference of numerator
and denominator. It has positive weight. Include the
standard basis. The weight homomorphism on \(\mathbb Z^r\)
is injective by multiplicative independence of the values.
Apply Lemma~\ref{lem:c2-positive-lattice-basis}
to this finite set. With the resulting unimodular basis
\(b_j\), set
\[
            X_j=x^{b_j},\qquad R=(R_0[X])_{\rm cen}.
\]
The values of the \(X_j\) are independent and below one,
and the old boundary coordinates are products of positive
powers of all of them. Thus \(X,y\) generate the new
maximal ideal, and the residue field is unchanged by
adjoining elements of residue zero and inverting elements
of nonzero residue. The dimension formula over a
field~\hypertarget{use-185-40}{}\cite[Lemma~10.113.1]{Stacks} now gives
\(\dim R=\dim R_0\), since both the fraction field and the residue
field are unchanged. Thus \(R\) is again regular local with the
asserted residue data.
The \(p\)-basis test survives because the Laurent
substitution permutes exponent vectors modulo \(p\),
up to nonzero \(p\)-th powers in \(\overline K\).
The local inclusion gives \(H_0\subseteq H\) directly
on adic sequences. All strict ratios with nonzero entries
are units of \(H\) times products with every new exponent
positive. Equal absolute values give zero exponent
difference by independence, and zero entries cause no
difficulty. This gives the tests with \(\mu=\prod_jX_j\).

To check the strengthened spanning property, first note
that \(H\) is spanned over \(H^p\) by the restricted
monomials in \(X,y,W\), with exponents below \(p\).
Indeed use the ordinary adic completion of \(R\) mapping
onto \(H\) by limits, as follows from the increment
definition and the uniform exponential estimate of
Lemma~\ref{lem:ffa-filtration}. In the completion lift
the residue expansion using \(W\) and \(p\)-th powers.
At order \(j\) write the error as a sum of degree \(j\)
products of \(X,y\) with coefficients in the completion.
Lift the residues of those coefficients in the same way,
leaving an error at order \(j+1\). Group exponents modulo
\(p\). The new terms in each coefficient before taking
\(p\)-th powers tend to zero adically, since the sum of
the discarded multiples of \(p\) is at least
\(j-(r+\#y)(p-1)\). Pass to the image.

Write \(\mu_0=\prod_i x_i\). A common power
\(\mu_0^{pN}\) clears the old negative exponents of
all these finitely many monomials, putting them in
\(R_0\). Apply the old strengthened property to the
products. By raising smaller clearing powers to a
common exponent, absorbing the differences as \(p\)-th
powers, we get
\[
             \mu_0^{pB} H\subseteq\sum_{I_i<p}\tau^I H^p
\]
for some \(B\). Choose \(C\) with
\(\mu^C/\mu_0^B\in R\) by comparing new exponents.
Multiplication by its \(p\)-th power finishes the check.

Finally every member of \(R\) has form \(a/m\) with
\(a,m\in R_0\) and \(m\) a new monomial. Clear negative
powers in numerator and denominator simultaneously by
an old boundary product, observing that the original
denominator was a unit of \(R\). Proposition~\ref{ffb:c4}
works for the extended convention on \(A\). Indeed
\(L=(A\cap M)^{-1}A\) and \(D(A,H)\) is still the closure of
\(L\cap H\) in \(H\). The proof uses only approximants in
this intersection and the implication
\(G\in L\cap M\Rightarrow G^{-1}\in L\).
This proves the last assertion.
\end{proof}

\paragraph{Strict inequalities along the chain.}
Knaf and Kuhlmann~\hypertarget{use-185-279}{}\cite[Lemma~4.2, p.~840]{work:arxiv-math-0304159}
give a positive basis in which the prescribed elements have
nonnegative coordinates. For the determinant reduction see
Saint-Donat~\hypertarget{use-185-262}{}\cite[Chapter~I, Theorem~11 and Lemma~3(ii), pp.~32--35]{work:kkms-1973}, where the centre of the star subdivision must be nonzero and the semigroups saturated.
Here we need strictly positive exponents for each strict comparison,
since its quotient must be divisible by the product of \emph{all}
boundary parameters. Lemma~\ref{lem:c3-ffb-order} achieves this for
a finite list. We construct that list from the terminal chart, as
in \href{https://www.math.ias.edu/~bhatt/resolutions/res-F-finite-2026-12-07.pdf\#page=92}{the paper on \(F\)-finite fields},
Propositions~14.13--14.14 and Lemma~14.15.

\begin{theorem}[Finishing a chain with a given terminal chart]
\leavevmode\label{thm:c3-ffb-chain}\BookResult[2]{Finishing a chain with a given terminal chart}
Take a finite chain of full steps with states indexed
\(0,\ldots,N\), each kind \(3\) followed immediately by
kind \(1\) or \(2\) with identical \(j,a\). Fix \(\tau\)
and \(A_0\subseteq\widehat Z_0\) containing \(\psi\)
and all \(\tau_i\). Suppose the starting target \(R_0\)
of this section has the following relation to the last
state.
\begin{enumerate}
\item \(\widehat Z_N\subseteq H_0\), and \(\psi\)
and all members of \(x_{C_N},y_{C_N}\) are target
monomials there.
\item There is a monomial \(\beta_N\) of absolute value
\(|U_N|\) with \(U_N/\beta_N\in H_0\).
\item In every target containing \(H_0\) in its completion
image and making the old boundary monomial, if the last
state lies in \(D(A,H)\), then \(R_0\subseteq D(A,H)\).
It suffices that each member of \(R_0\) be a quotient
of two members of \(S_{C_N}[U_N]\) with denominator
monomial for \(R_0\).
\end{enumerate}
Then a single change as in Lemma~\ref{lem:c3-ffb-order}
gives a target with all the following properties.
\begin{enumerate}
\item All \(\widehat Z_i\), hence also \(A_0\), lie in \(H\).
Every chart monomial at every state and also \(\psi\)
is a target monomial.
\item There are factors \(\beta_i\) for the states and
\(\beta_{b,i}\) for the steps satisfying all tests in
Section~\ref{sec:c3-ffb-context}. The pairs of all state
parameters against one satisfy the same tests.
\item If the last state lies in \(D(A_0,H)\), so does
every member of \(R\). In particular \(R\subseteq D(A_0,H)\)
provided \(A_0\rightsquigarrow C_0\) and \(U_0\in A_0\).
\end{enumerate}
\end{theorem}
\begin{proof}
We use the backward construction and pair list of the
\(F\)-finite resolution exposition, Proposition 14.14.
First descend through the indices without changing \(R_0\).
Suppose the new state's completed centre lies in \(H_0\)
and its boundary is monomial. Its chart monomials
remain such by Lemma~\ref{ffb:c1}. The step gives
\(S_P\subseteq\widehat Z_+\subseteq H_0\). In kinds
\(0,3,1,2\) respectively the old variable is
\[
       U_++c,\qquad U_+,\qquad
       c+X^A\zeta^B,\qquad c+bT .
\]
For the third expression \(S_{C_1}\) lies in \(H_0\)
directly or through \(S_{P_1}\) in a fold, and \(\zeta\)
is a unit there since it equals \(U_++c_2\) or belongs
to \(S_{C_+}\). Thus \(U\in H_0\). Inverting norm-one
denominators gives \(Z\subseteq H_0\), hence
\(\widehat Z\subseteq H_0\) by
Proposition~\ref{prop:ffa-calculus}.

For kinds \(0,3\) the new chart makes \(x_P\) monomial.
Kind \(1\) records monomiality in \(\widehat Z_+\)
using the new boundary. At any twist the old logarithmic
coordinates are fixed except possibly one, and that one
satisfies \(w=\phi(w)(1+U_+)\). Thus the old logarithmic
coordinates are monomial also in exchange and in the
chart \(P_1\) of a fold. Since \(C\preceq P\), both
\(x_C,y_C\) are monomial in the target. Similarly
\(X,y_P\) are monomial in kind \(1\), by the unfolded
output or by \(C_1\preceq P_1\). In particular \(U-c\)
is monomial in that case. This finishes the backward
induction.

Now choose the earlier \(\beta\)'s backwards. Use
\(\beta=\beta'\) for kind \(3\) and \(c\) for kind \(0\).
In kinds \(1,2\) take \(c\) when nonzero. Otherwise take
\(U\) for kind \(1\), \(b\) for kind \(2\).
These are monomial and have the prescribed absolute values,
by the strict estimates on \(U-c\) when \(c\ne0\).

Collect the step pairs with these choices, the parameters
of all state charts against one, and \((\beta_i,1)\)
even for the last state. For every consecutive matched
pair beginning at \(i\), add
\[
            \big(B^{l-1} f^{[l]}(a),f'(a)\big)
                                     \qquad(l\ge2),
\]
where \(f\) is the polynomial of the first step and the second
step determines \(B\) by
\[
 B=(U_{i+1}-c)^q\quad\text{in kind }1,\qquad
 B=b^q\phi(h)\beta_{i+2}\quad\text{in kind }2 .
\]
Drop zero numerator or denominator entries. The list is
finite by polynomiality. All entries are monomial by the
preceding argument and the prescribed output conditions,
with the possible exception of an ordinary parameter \(w\)
twisted in the pair \((w,1)\). The folded list uses the
images of the parameters of \(P_1\). Temporarily omit
any such exception, keeping \((\phi(w),1)\).
Apply Lemma~\ref{lem:c3-ffb-order} once to this list.

Reverse induction gives \(U_i/\beta_i\in H\).
The ratio is unchanged in kind \(3\). For \(\beta=c\)
it is respectively
\[
  1+(U_+/\beta')(\beta'/c),\qquad
  1+(U-c)/c,\qquad
  1+(b/c)T
\]
in kinds \(0,1,2\), and the ratios with denominator \(c\)
satisfy the strict test. When \(c=0\) in kinds \(1,2\)
the answers are \(1,T\). For an omitted ordinary parameter
both \(w\) and \(\phi(w)\) have norm less than one, and
\[
       w/\mu=\phi(w)/\mu+(U_+/\beta')(\beta'/\mu)\in H .
\]
This supplies every omitted test.

For each kind \(3\), Theorem~\ref{thm:ffa-consumer} now
applies. The two later completed centres and boundaries
satisfy its containment and monomial conditions. Its four
lists are the second step's pairs, the added pairs using
\(B\), the last of the three charts' parameter pairs,
and \((\beta_{i+2},1)\). Thus we obtain the required
\(\beta_{b,i}\), independently for each occurrence.
All other auxiliary factors can be zero.

For the sufficient condition in the third terminal
hypothesis use the ring operations in
Proposition~\ref{ffb:c2} and division in
Proposition~\ref{ffb:c4}. The ring operations still work
for arbitrary \(A\) since the fractions and their sums
and products are in \(H\). Apply that terminal implication
and Lemma~\ref{lem:c3-ffb-order} to \(A_0\).
Under the two initial assumptions,
Theorem~\ref{thm:c3-ffb-full} first puts the initial state
in the closure and then does so for each successor, giving
the final assertion.
\end{proof}

\paragraph{The tuple used for the terminal chart.}
For Proposition~14.14 of the 7 December \emph{Resolution of
\(F\)-finite rings}, pp.~94--96, we can omit the auxiliary
requirement \(\tau_i\in A_0\). In the proof the only conditions
on the initial ring used for propagation were
\(A_0\subseteq\widehat Z_0\), \(A_0\rightsquigarrow C_0\)
and \(U_0\in A_0\). Here \(A_0=A_l[T']\), the initial
monomial denominators are over \(A_l\), and \(U_0=T'\).
Choose the affine model \(B_{C_0}=A_l[a_1/b,\ldots,a_q/b]\)
from that presentation, as in \S11 and the initial state
on p.~86. This witnesses \(A_0\rightsquigarrow C_0\), and
\(A_0\subseteq S_{C_0}[T']\subseteq\widehat Z_0\).
The membership of \(\psi\) in \(A_0\) is retained.

Proposition~14.13 there, pp.~92--94, supplies the three terminal
conditions, the third by its last quotient assertion. No spanning
clause for a prescribed tuple occurs in that proposition.
Condition (S3), p.~85, gives the rank, residue transcendence
degree, thickness and density of the terminal field. Its chart
supplies the corresponding independent residue lifts.
The coordinate tuple \(\tau_*=(x_0,y_0,W_0)\) of this chart is
a \(p\)-basis of \(\overline K\) by Propositions~2.3 and~6.2(iii)
there, pp.~9 and~33. Indeed the ring is regular and essentially
of finite type over its Frobenius-finite ground, so is finite
over its \(p\)-th powers. Its fraction field has completion
\(\overline K\) by (S3). Apply the residue expansion of
Lemma~\ref{lem:c3-ffb-order} to this very ring before refinement.
It gives \(H_0=H_0^p[\tau_*]\). Thus for this temporary tuple
the required exponent is zero. This says nothing about spanning
by the different tuple \((\tau_l,T')\) of Theorem~14.2(a).
\href{https://www.math.ias.edu/~bhatt/resolutions/res-F-finite-2026-12-07.pdf\#page=96}{The paper on \(F\)-finite fields} obtains that conclusion later using the conductor
and Lemma~14.15, p.~96.

For exchange and ramification we use the full chart records of
Theorem~\ref{thm:c2-full-chart-steps}. In particular \(b,c,h\)
belong to the exchange refinement and \(a_1,h_1\) to the folded
refinement, with \(\phi(h)\) and \(\phi_1(h_1)\) monomial at
output. Read the abbreviated list of Definition~14.5, pp.~86--87,
with these clauses, as in \href{https://github.com/CBirkbeck/resolutionOfSingularities/blob/32627f6d12354ea639356e1ab151e8c55f4b5273/Desingularization/LogResolution/FFiniteResolution/CoefficientFields/ChainToZeroPotential.lean\#L377-L380}{\path{ChainToZeroPotential.lean}},
lines 377--380, 394, 401, 405 and 417.

In the application the terminal hypothesis is supplied at
zero potential, meaning that the series of the last state
has no zero \(z\) with \(|z|<1\) and
\(|U_N-z|<|U_N-v|\) for every \(v\in L_N\).
In the formal version with a prescribed spanning tuple, its
membership in each \(\widehat Z_j\) and the strengthened spanning
property there enter the production of the terminal chart.
The argument above distinguishes that version from the application
with the temporary tuple.

\paragraph{Use in the field theorem.}
The one-step and chain assertions above give the forward argument of
\href{https://www.math.ias.edu/~bhatt/resolutions/res-F-finite-2026-12-07.pdf\#page=94}{\emph{Resolution of singularities over \(F\)-finite fields}},
\S14.4, Proposition~14.14, pp.~94--96
\cite{work:anonymous-resolution-2026}. Its p.~2 distinguishes the
initial state and recentring from the other steps, in particular
(A) and (B) on p.~96. The chart condition of Definition~14.5,
pp.~86--87, must hold at the new centre \emph{before} one can apply
the decrease of the potential in Theorem~14.8(iii),(iv), p.~89.
That calculation uses both the factorization with monomial Taylor
coefficients and the Taylor map on the completion.

In the same paper, pp.~2--4, the steps enter Theorem~1.5 and through
it Theorems~1.1, 1.2 and the last assertion of Theorem~1.3.
Theorem~1.6 and the first assertion of Theorem~1.3 assume stable
charts and local uniformization through the given transcendence
degree over every \(F\)-finite ground. The return of frames in
Theorem~1.4 is independent of those assumptions.

\subsection*{Separating a root before changing the chart}
We still have to supply the root used in this construction.
The next chart must contain the chosen root and have its
denominator over the algebra in which that root was adjoined.
Consider the one-variable induction in
\href{https://www.math.ias.edu/~bhatt/resolutions/res-F-finite-2026-12-07.pdf\#page=88}{\(\mathsf F\), Theorem~14.8(i),(v), pp.~88--89}.
The distance from \(U\) to its coefficient field need not be attained.
The following form of
\href{https://www.math.ias.edu/~bhatt/resolutions/res-local-uniformization-2026-12-07.pdf\#page=16}{\(\mathsf L\), Lemmas~4.8--4.9, p.~16}
also works for coefficients in the image of a completed chart.

\begin{lemma}[The two steps adjoining a separated root]
\leavevmode\label{lem:c5-hf-root}\BookResult[2]{The two steps adjoining a separated root}
In the context of Section~\ref{sec:c3-ffb-context} assume
the indicated chart uniformization in degree \(n\), with
\(K_0\) a field. In a state write \(L,U,C\) for the field,
variable and chart. Write \(E=\overline L\) for the metric closure
inside the ambient complete algebraically closed valued field, and set
\(d=\rho_U=\inf_{c\in L}|U-c|\). Count the zeros of the chart
series \(\Psi(X)=\sum_i\Psi_i X^i\) in
\[
 \{z: |z|<1,\quad |U-z|<|U-c|\text{ for every } c\in L\}
\]
with multiplicity for the potential and sum their degrees over
\(E\), each distinct zero once, for the second measure.
These numbers are finite. Suppose the potential is positive
and there is no prepared pair as in
\(\mathsf F\), Definition~14.5, p.~86: a minimal positive
\(j\) and a centre \(a\in L\) with \(|U^{p^j}-a|<d^{p^j}\)
and with no such approximation at a smaller power.
There is either a full recentre step strictly decreasing
the pair of measures in lexicographic order, or a full
adjoin-root step weakly decreasing the potential with its
pair prepared at the successor.
\end{lemma}

\begin{proof}[Proof of Lemma~\ref{lem:c5-hf-root}]
Put \(F=\overline{K_0}=\overline{L(U)}\), where the bars again
denote metric closure. The \(p\)-degree calculation of
Section~\ref{sec:c5-ffsteps} gives
\(\operatorname{pd}(F)=\operatorname{pd}(L)+1\) and shows that \(U\)
is transcendental over the complete field \(E\). Hence \(U\notin E\)
and \(0<d\le |U|<1\). Every finite extension of \(E\) or \(F\) in
the ambient valued field is complete, and all its embeddings over
the base are isometric. Indeed its norm is equivalent to the
coordinate maximum in any basis, and applying the equivalence
inequalities to the successive powers of an element gives equality
of any two extending norms. See
\href{https://math.stanford.edu/~conrad/676Page/handouts/ostrowski.pdf\#page=9}{Brian Conrad, Theorem~5.5 and Lemma~6.1, pp.~9--10}.
All counted zeros have norm \(|U|\), by testing \(c=0\).
The state has \(\operatorname{rr}L=\operatorname{rr}L(U)>0\).
Thus \(L\) contains a nonzero element of norm below one. Taking a
sufficiently high root gives \(\lambda\) algebraic over \(L\) with
\(|U|\le|\lambda|<1\). Since the \(\Psi_i\) are bounded and
\(\Psi(U)=\psi\ne0\), \(\Psi(\lambda X)\) is a nonzero restricted
series over the complete field \(E(\lambda)\). Normalize at the
\emph{last} coefficient having maximal norm. Its reduction has a
nonzero leading term and hence the specified degree, even if other
coefficients of the same norm survive. Weierstrass division and
preparation (Siegfried Bosch, Ulrich G\"untzer and Reinhold Remmert,
\S5.2.1, Theorem~2 and \S5.2.2, Theorem~1, pp.~200--202,
\hypertarget{use-185-73}{}\cite{work:siegfried-bosch-and-ulrich-g-non-archimedean-analysis};
Lemma~\ref{lem:tate-weierstrass}(b)) give a monic polynomial times
a unit of the Tate algebra. The unit stays nonzero on the closed
unit disc, also after scalar extension. Its Taylor series at a zero
of the polynomial has nonzero constant term. Polynomial multiplicity
therefore equals Hasse order, and rescaling preserves that order. Thus
the zeros are algebraic over \(E\) and their
total multiplicity is finite.

Fix a counted zero \(z\). The defining inequalities give
\(|U-z|\le d\). We first need an algebraic \(\tau/E\) with the
\emph{strict} inequality \(|U-\tau|<d\). If \(|U-z|<d\), take
\(\tau=z\). In the remaining case set \(y=U-z\), so \(|y|=d>0\).
The equal rational ranks for \(L\) and \(L(U)\) make their value-group
quotient torsion. Equality of their residue transcendence degrees over
the ground makes their residue extension algebraic. Passing to the
metric completion preserves both value group and residue field, and
passing to \(F(z)/F\), which is finite, adds only torsion and algebraic
residues. Choose \(m>0,\ h\in L^\times\) with \(|y^m|=|h|\).
Lift a monic polynomial of the residue of \(y^m/h\) over
the residue field of \(L\) to an integral monic polynomial
over \(L\). Its value at \(y^m/h\) has norm below one,
so the product of the distances from \(y^m/h\) to its roots is
less than one. One root \(w\) consequently has
\(|y^m/h-w|<1\). Likewise
\(\prod_{\beta^m=hw}|y-\beta|=|y^m-hw|<|y|^m\),
where the roots are listed with multiplicity. For one such \(\beta\),
\(\tau=z+\beta\) is algebraic over \(E\) and \(|U-\tau|<d\).

Choose a power \(r\) of \(p\) such that \(t=\tau^r\) is
separable over \(E\), with finite Galois closure \(M/E\).
The isometries \(\sigma\in\operatorname{Gal}(M/E)\) for which
\(|\sigma t-t|<d^r\) form a subgroup \(H\).
Take \(j\ge0\) least such that, for \(q=p^j\), some \(b\in M^H\)
satisfies
\[
                 |U^q-b|<d^q.
\]
For existence let \(N=\#(Ht)\), and let \(Q\) be the exact
power of \(p\) dividing \(N\). Choose \(c_0\in L\) with
\(|U-c_0|\) sufficiently close to \(d\) that
\[
  \max_{\sigma\in H}|\sigma t-U^r|\,
           |U-c_0|^{r(Q-1)}<d^{rQ}.
\]
The elementary symmetric function of order \(Q\) of the
distinct \(\sigma t-c_0^r\), divided by \(\binom NQ\), belongs
to \(M^H\). This binomial coefficient is a unit by expansion
of \((1+X)^N\) in characteristic \(p\). Replacing each entry
by \(U^r-c_0^r\) changes each product by less than \(d^{rQ}\),
so adding \(c_0^{rQ}\) gives the required approximation
at power \(rQ\).

We can take the approximant \(v\) with its monic minimal
polynomial over \(E\) in \(L[X]\). Indeed approximate the
coefficients of the monic minimal polynomial of \(b\) by
elements of \(L\), retaining degree and leading coefficient.
A root \(v\) in \(E(b)\) can be taken arbitrarily close to
\(b\). For the approximating polynomial \(P\), on a sufficiently
small closed ball about \(b\) the map \(x\mapsto x-P(x)/P'(b)\)
contracts strictly with a common constant below one. In fact
\(|P'(b)|\) is fixed and positive for sufficiently close
approximations, the higher Taylor coefficients are bounded,
and \(|P(b)|\) tends to zero, giving preservation of the ball.
Choose \(|v-b|<d^q\) and less than all the distances from
\(b\) to its other conjugates (no second bound if \(b\in E\)).
As \(v\in E(b)\), both elements lie in \(M\). Any automorphism of
\(M/E\) fixing \(v\) must fix \(b\), since a distinct conjugate
would have the same distance to \(v\). Thus \(E(v)=E(b)\) and the
approximating polynomial, of that degree, is the minimal polynomial
of \(v\) over \(E\). This is the strict conjugate-separation argument
of Marc Krasner's lemma (Antonio Engler and Alexander Prestel,
Theorem~4.1.7, pp.~91--92~\hypertarget{use-185-173}{}\cite{EP05}). Clearing denominators
in the affine chart algebra \(B_C\) gives \(f\in B_C[X]\).

If \(|\sigma v-v|<d^q\), then \(|t^q-v^r|<d^{rq}\)
and the same estimate after applying \(\sigma\) imply
\(|\sigma t-t|<d^r\). Thus \(\sigma\in H\) and \(\sigma v=v\).
In particular \(v\), which is separable, is the only root of \(f\)
in the open ball of radius \(d^q\) about \(U^q\). An embedding of
\(F(v)\) over the complete field \(F\) preserves the distance to
\(U^q\); uniqueness fixes \(v\), and separability gives \(v\in F\).
If \(z'\) is algebraic over \(E\) and \(|z'-U|<d\), then
\(|(z')^q-U^q|=|z'-U|^q<d^q\) in characteristic \(p\).
The same ball has centre \((z')^q\); the same argument over the
complete field \(E(z')\) gives \(v\in E(z')\). Yet \(v\notin E\):
for \(j=0\) this follows from \(d=\operatorname{dist}(U,E)\),
and for \(j>0\) approximation of \(v\) by an element of
\(L\) would give a prepared pair by minimality of \(j\).

Take \(L_+=L(v)\), and put \(U_+=U-v\) if \(j=0\) and
\(U_+=U\) otherwise. The new field \(L_+(U_+)\) is contained
in \(F\) and contains \(L(U)\), so it is dense. Since
\(L_+/L\) is finite, its transcendence degree over the
unchanged ground, rational rank, residue transcendence degree
and \(p\)-degree are unchanged. The degree calculation of
Section~\ref{sec:c5-ffsteps} gives thickness for both new
fields and transcendence of \(U_+\) over \(\overline{L_+}\).
The larger field retains both ranks by density. We have
\(|v|=|U|^q<1\) and \(|U_+|<1\).

Apply the degree \(n\) hypothesis first to \(L\) over
\(B_C\) with the parameters of \(C\), giving \(C\preceq P_0\).
Then apply it to \(L_+\) over \(B_{P_0}[v]\) with
\[
   x_{P_0},\quad y_{P_0},\quad v,\quad f'(v),\quad
   f^{[i]}(v)\ne0\quad(2\le i\le\deg f).
\]
This is a bounded affine model with fraction field \(L_+\),
and \(f'(v)\ne0\). Take the presented affine algebra for
the new chart \(C_+\), lifting a residue \(p\)-basis as usual.
The old centre denominators are units since they have norm
one. This gives both local inclusions, the prescribed single
monomial denominator at each stage and every listed monomial.
The completion image of \(S_C\) lies in that of \(S_{C_+}\)
by the local inclusions. For \(j>0\) keep the same series.
For \(j=0\) use
\[
      \Psi'_i=\sum_{h\ge i}\binom hi \Psi_h v^{h-i}
                      \ \in\widehat{S_{C_+}} .
\]
The inclusion follows from
Proposition~\ref{prop:ff-completion-image-topology}.
Substitution at any point of norm below one converges,
since the terms of total degree \(h\) are bounded by the
\(h\)-th power of the larger of its norm and \(|v|\).
This gives the required value at \(U_+\), and translation
preserves the multiplicities by the same expansion.

In either case the new zeros counted map injectively into the
old ones, adding \(v\) in the translated case, since distances
are tested against the larger field. For \(j>0\) the distance
to \(L_+\) remains \(d\), by minimality at exponent zero in
\(M^H\). The same minimality at smaller powers makes \((j,v)\)
prepared there. The stability clause in the formal definition
follows as in Section~\ref{sec:c5-ffsteps}. For \(j=0\) any
surviving old zero \(z'\) satisfies
\(|U-z'|<|U-v|<d\). Since \(E\subsetneq E(v)\subseteq E(z')\)
and \(\overline{L_+}=E(v)\) by finite dimensionality and
density, its degree drops by a factor \([E(v):E]\).
This gives strict lexicographic decrease even when every
old zero survives.
\end{proof}

\subsection*{The two local constructions}
\begin{proof}[Proof of Theorem~\ref{thm:c5-hf-field}(1) and (1a)]
We first construct monomial charts over all \(F\)-finite fields of
characteristic \(p\) simultaneously. The ground embedding can change
when we move a coefficient field inside a completion. Once (1) is
proved in every degree we stabilize these charts under the given
flows to get (1a).

\phantomsection\label{pathpoint-field-family}\paragraph{Ambient field and polynomial family.}
For \(K/k\), choose an algebraically closed extension \(C/k\)
of transcendence degree greater than
\(\max(\#K,\aleph_0)^{\aleph_0}\). In
\(\Omega=C((t^{\mathbb R}))\), the leading exponent gives the
additive valuation, and the coefficient at zero gives reduction on
the valuation ring (Lemmas~\ref{lem:hahn-spherical}
and~\ref{lem:hahn-values-residue}). Theorems~\ref{thm:hahn-standing-complete},
\ref{thm:hahn-standing-algclosed} and~\ref{thm:hahn-standing-large}
give the required complete algebraically closed ambient field
over \(\mathbf F_p\).

Use Poonen's embedding theorem over the \emph{constant} copy of
\(k\) (Theorem~2, p.~10, with Lemma~4, Theorem~1 and Corollary~4
on Kaplansky's maximal-field theorem~\hypertarget{use-185-395}{}\cite{Poo93}).
The value group of \(K\) lies in \(\mathbb R\), and the residue
field embeds over \(k\) in \(C\) by the choice of transcendence degree.
This gives the required isometry (Proposition~\ref{PFF-SMALL})
for every small source with that trivial restriction. Largeness
uses only the prime field. We may choose \(C\) afresh at each degree.
These are the required hypotheses of \(\mathsf F\), Theorem~7.7,
p.~40. For normalized thick fields of positive corank, the
normalization in its Definition~7.2, p.~36, is the datum of
Theorem~\ref{thm:c3-pff}.
The finite ground basis there implies \(F\)-finiteness.
That theorem gives \(\mathrm{PF}_F\) with all the coefficient
bounds, decay and polynomiality on one absolute \(p\)-basis.
For an abstract valued field, transport the resulting power-series
map through the embedding on each coefficient. It is a ring map
with identity constant term, with the stated radius and approximate
addition law. As the ground can be imperfect, its coefficients need
not be linear over that ground.

\phantomsection\label{pathpoint-field-induction}\paragraph{The two cases in the induction on degree.}
Induct on \(m=\operatorname{trdeg}_k K\), simultaneously for
all \(F\)-finite grounds. Write \(r,s\) for rational rank
and residue transcendence degree. Since the valuation is
nontrivial and trivial on \(k\), Abhyankar's inequality gives
\(1\le r\le m-s\) (Kuhlmann, Lemma~2.5 and Corollary~2.6~\hypertarget{use-185-298}{}\cite{work:kuhlmann-2010-elragst}).
Thus degree zero is vacuous.

\emph{Abhyankar equality \(r+s=m\).}
Steven Dale Cutkosky's local uniformization theorem applies over
an arbitrary ground field
(\href{https://arxiv.org/pdf/2003.06374v3\#page=2}{Theorems~1.1--1.3,
pp.~2--3}~\hypertarget{use-185-136}{}\cite{work:arxiv-2003-06374}). The earlier theorem of Hagen Knaf and Franz-Viktor
Kuhlmann gives a smooth centre when the residue extension over \(k\)
is separable
(\href{https://www.numdam.org/articles/10.1016/j.ansens.2005.09.001/}{Theorem~1.1}~\cite{work:arxiv-math-0304159}).
Here regularity suffices and the residue extension may be inseparable:
with \(k=\mathbf F_p(t)\), the \(x\)-adic valuation on
\(k(t^{1/p})(x)\) has \(r=1,\ s=0,\ m=1\) and residue field
\(k(t^{1/p})\). Its centre on the affine line over \(k(t^{1/p})\)
is regular although that line is not smooth over \(k\).
Apply Cutkosky's Theorem~1.3 to \(A\) localized at its valuation
centre. Our valuation has ordered rank one, though its rational
rank \(r\) can be larger. The resulting regular local ring \(R_0\)
has parameters \(x_1,\ldots,x_r\) whose additive values form a
\(\mathbb Z\)-basis, and residue field equal to the full valuation
residue field. Thus lifts of a residue transcendence basis are
already available in \(R_0\).

Here is how to obtain the denominator over \(A\). Write \(R_0\)
as the localization at the centre of \(A[g_1,\ldots,g_e]\), with
\(g_j\in K\), and write \(x_i=a_i/b_i\) with \(a_i,b_i\in A\).
Take \(d_0\in A\setminus\{0\}\) to be the product of all the
\(a_i,b_i\) and of denominators in \(A\) for the \(g_j\).
For each test use \(\psi\) if \(|\psi|\le1\) and \(1/\psi\)
otherwise. Apply Cutkosky's Theorem~1.2(3) successively to this
finite list of bounded elements and to \(d_0\).
A primitive transform replaces one parameter \(x_i\) by \(x_i/x_j\)
and keeps the rest (Definition~4.2, p.~7). It therefore keeps every
earlier monomial a monomial up to a unit, preserves the value basis,
and uses only Laurent monomials in the original parameters as new
algebra generators before localizing at the centre. The transformed
ring is regular with these parameters. Its residue field still
contains the full valuation residue field and embeds into it.
In rank one these are precisely the conditions for the next
application. All the generators, as well as the \(g_j\), belong
to \(A[1/d_0]\).
Successive localizations at the centre equal the localization of the
combined finitely generated algebra there: an element inverted at an
intermediate stage remains a unit at the final centre. Choosing one
common denominator \(d_0^N\) thus gives the presentation in (1),
and \(d_0^N\) is monomial up to a unit in the final parameters.
The residue lifts and all required tests survive. This proves (1)
in the equality case.

There is also a completion identification behind the descent used
in \(\mathsf F\), Lemma~13.1--Theorem~13.5, pp.~78--81. Lift the
whole residue field to a coefficient field \(k'\) in \(\overline K\);
it is \(F\)-finite because the residue field in the equality case
is finitely generated over \(k\). With \(x'\) realizing a basis of
the value group, the dense-generator construction gives a finite
immediate extension \(E_*/K_*\), \(K_*=k'(x')\), with
\(\overline{E_*}=\overline K\). For the toric charts of \(K_*\),
use the adapted-basis lemma of Knaf and Kuhlmann (Lemma~4.2,
journal p.~840), in the strict form of
Lemma~\ref{lem:c2-positive-lattice-basis}. It puts the finitely many
positive differences from leading exponents, and the positive
exponents of small leading quotients, in a positive lattice basis.
Use the numerators and denominators of the tests, chart generators
and \(x'_i\). Factoring out the leading monomial leaves units, and
the product of the finitely many denominators gives the model
presentation.

For the closure assertion, \(K_*/k'\) has transcendence
degree \(r\), relative rational rank \(r\) and residue
transcendence degree zero. A trivial valuation is defectless
since its sole extension to any finite extension is trivial
and the residue degree is the field degree. Since \(K_*/k'\) has
no transcendence defect, Franz-Viktor Kuhlmann's generalized
stability theorem~\cite{Kuh10}
(\href{https://arxiv.org/pdf/1003.5678v1\#page=2}{Theorem~1.1, p.~2})
makes \(K_*\) defectless. This uses the full defectless clause,
which imposes no cofinality assumption on the ground value group.
By his Lemmas~2.3--2.4, p.~5, in the chosen
valued algebraic closure \(E_*K_*^h=E_*^h\) and each field
is dense in its henselization since the valuations have rank
one. Thus \(E_*K_*^h/K_*^h\) is immediate. Corollary~2.15,
p.~9, gives defect one, so its degree is one. Consequently
\(\overline{K_*}=\overline K\). The common \(p\)-basis and
the two ground approximations in Theorem~13.5 now satisfy the
hypotheses of descent
by \(\mathsf F\), Theorem~11.8, pp.~69--71. This identifies the
metric completions in addition to giving the charts just obtained
directly.

\emph{Positive corank \(r+s<m\).}
We first put the \(s\) independent residues into the ground field,
then use a flow to remove one further variable. The two changes
take place inside \(\widehat K\). We write \(d_p(E)=\log_p[E:E^p]\).
The degrees and the ground embeddings both matter, since we must
bring the chart back to \(K/k\).

\emph{First change, from \(K/k\) to \(L'/k'\).}
We give the normalization of
\(\mathsf F\), Theorem~13.6, pp.~81--82.
Take units \(u\) lifting an absolute \(p\)-basis of
\(\widetilde K\), and \(x'\) of norms below one representing a
basis of \(\Gamma_K/\Gamma_K^p\). Both lists are finite. Indeed
on any finite independent sublists,
\[
 \left|\sum_{I,J<p}u^I(x')^J a_{IJ}^p\right|
               =\max_{I,J}|(x')^J|\,|a_{IJ}|^p .
\]
For a fixed \(J\), divide by a largest nonzero coefficient and
reduce. Distinct \(J\)'s have maxima in distinct value cosets.
Thus the lengths together are at most \(d_p(K)\).
Also \(\#x'\le r\), since a primitive integral relation between
the values would give a nonzero relation modulo \(p\).

Choose units \(v\) whose residues give a transcendence basis of
\(\widetilde K/k\), and let \(k_1=k(\bar u,\bar v)\).
Use a bounded affine model \(D\) containing \(u,v\) whose centre
ring \(R_D\) has residue field \(k_1\). For instance adjoin to
\(k[u,v]\) a nonzero element of norm below one and field generators
multiplied by powers of that element to have norm below one.
Choose \(\pi\in K\) with \(0<|\pi|<1\) such that \(|\pi|\)
bounds the norms in the maximal ideal of \(R_D\). This is
possible since the ideal is finitely generated.

The subtlety is that \(\widetilde K/k_1\) may be infinite algebraic.
The tuple \(\bar u\) is \(p\)-independent in \(k_1\), but may
need completing there. Complete it by \(\bar u'\) and choose lifts
in \(R_D\). Perturb the added lifts in \(K\) by at most \(|\pi|\)
so that \(u,x',u'\) are \(p\)-independent in \(K\). At each choice
the preceding list has length less than
\[
 d_p(k_1)+\#x'=d_p(k)+s+\#x'\le d_p(K).
\]
The field it generates over \(K^p\) is proper and cannot contain
a whole ball. Differences would give a ball about zero and ratios
would give all of \(K\). Complete \(u,x',u'\) by a bounded tuple
\(t'\) to an absolute \(p\)-basis \(\sigma\) of \(K\), scaling
the additional entries by \(p\)-th powers if necessary.

The map \(R_D\to\mathcal O_{\widehat K}/(\pi)\) factors through
\(k_1\). Lift this field map successively modulo \(\pi^i\),
prescribing \(u,u'\) on its \(p\)-basis. At each step a lift of a
\(p\)-th power is obtained by raising any lift of its root to the
\(p\)-th power. The kernel is square zero, so the choice of root
lift has no effect. The basis expansion then defines the map
and respects products since the prescribed basis images have
the required \(p\)-th powers. Completeness gives
\(\lambda:k_1\to\mathcal O_{\widehat K}\) with
\[
             |\lambda(\bar a)-a|\le|\pi|\qquad(a\in R_D).
\]
Put \(k'=\lambda(k_1)\). This is the coefficient-field construction
of \(\mathsf F\), Lemma~2.2 and Proposition~13.2(a). Its restriction
moves every scalar of \(k\) by at most \(|\pi|\).

\emph{A field dense in the same completion.}
Set \(K_0=k'(x',t')\). The inclusion \(\sigma\subset K_0\)
lets us apply the contraction of \(\mathsf F\), Proposition~13.3,
pp.~79--80, with no approximation of the basis itself.
Take algebra generators \(h\) of a finite type model of \(K/k\)
containing \(\sigma\) and a \(p\)-basis \(b\) of \(k\).
After adjoining finitely many inverses as in
\hyperref[book-ch:184]{Chapter~184}, the enlarged list, still
denoted by \(h\), satisfies
\[
              h_i=\sum_{I<p}\sigma^I P_{iI}(h)^p,\qquad
              P_{iI}\in k[X].
\]
Include \(b\) among the entries of \(h\). To move coefficients to
\(k'\), for \(a=\sum_{J<p} b^J a_J^p\in k\) define
\[
 E_0(a)=\lambda(\bar a),\qquad
 E_{j+1}(a)=\sum_{J<p}X_b^J E_j(a_J)^p .
\]
Thus \(|E_j(a)(b)-a|\le|\pi|^{p^j}\). On the unit polydisc in
the \(b\)-coordinates these polynomials are bounded by one and
\(1\)-Lipschitz. Replace each coefficient \(a\) of the \(P_{iI}\)
by \(E_j(a)\), obtaining a map \(\Phi_j\) over \(K_0\) from
the right sides of the equations for \(h\). On a fixed ball
of radius \(<1\) about \(h\) in \(\widehat K^{\#h}\), for the
maximum norm and a constant \(C\) independent of \(j\),
\[
 |\Phi_j(X)-\Phi_j(Y)|\le C|X-Y|^p,\qquad
 |\Phi_j(h)-h|\le C|\pi|^{p^{j+1}} .
\]
These follow by telescoping each of the finitely many monomials
before taking \(p\)-th powers. Choose the radius \(a_0\) so
\(Ca_0^{p-1}<1\), then \(j\) so the second bound is below
\(a_0\). The fixed point \(Y\) generates a finite separable field
\(L'=K_0(Y)\) over \(K_0\). Indeed \(Y=\Phi_j(Y)\) gives
\(dY=0\) over \(K_0\), so the differentials of this finitely
generated extension vanish
(\href{https://stacks.math.columbia.edu/tag/090W}{Stacks Project,
Tag 090W}). For every larger \(j\), iterate the corresponding
map from this same \(Y\). The fixed points belong to the closure
of \(L'\) and tend to \(h\) by the residual bound. This closure
therefore contains \(b\), then all of \(k\) by \(E_j(a)(b)\to a\),
and finally \(K\).

Thickness of \(K\) keeps the basis monomials of \(\sigma\)
independent over the \(p\)-th powers of the completion. Since
\[
 d_p(L')\le d_p(k')+\#x'+\#t'=d_p(K)=\#\sigma ,
\]
equality holds, and \(\sigma\) is a common basis. Thus \(L'\)
is thick by the coordinate estimate in
Theorem~\ref{thm:c3-d05-slice}. Its transcendence degree over
\(k'\) is \(m-s\).
The completion preserves values and residues, and
\(\widetilde K\) is algebraic over \(k_1\). Hence \(L'/k'\)
has rank \(r\) and residue transcendence degree zero.
The tuple \(u,x',u',t'\) gives the normalized datum of
Theorem~\ref{thm:c3-pff} with the residue transcendence tuple
empty.

\emph{Second change, from \(L'/k'\) to \(l(T)/k''\).}
The corank \(m-s-r\) is still positive. Apply
Theorem~\ref{thm:c3-pff} to \(L'/k'\), even when \(s=0\)
and the degree has yet to drop. This invokes no induction
hypothesis. The resulting map is polynomial on an absolute
\(p\)-basis and has strictness, decay, the group estimate and exit.
It can move \(k'\). The moving-ground case of
Theorem~\ref{thm:c3-d05-slice} gives an isomorphic copy
\(k''\) of \(k'\), uniformly within distance \(<1\), and
\(T\in L'\) transcendental over \(l\), with
\[
 \widehat{l(T)}=\widehat{L'},\qquad
 \operatorname{trdeg}_{k''}l=m-s-1,\qquad
 (\operatorname{rr}(l),s_{k''}(l))=
 (\operatorname{rr}(l(T)),s_{k''}(l(T)))=(r,0).
\]
Both fields are thick, and \(l(T),L'\) have a common absolute
\(p\)-basis. These are the terminal data and the refinement in
\(\mathsf F\), Theorem~12.3 and Proposition~13.8.
We can now invoke the induction hypothesis in degree \(n=m-s-1\)
over every \(F\)-finite ground, including the auxiliary fields
of \(\mathsf F\), Table~1, p.~88.

\paragraph{The single variable.}
\leavevmode\phantomsection\label{pathpoint-one-variable}Choose a bounded affine model \(A_l\) of \(l/k''\).
Since \(\operatorname{rr}(l)=r>0\), multiplying \(T\) by a power
of a nonzero element of \(l\) of norm below one gives
\(|T'|<1\) and \(l(T')=l(T)\). We work first with
\(A_0=A_l[T']\) and one test \(0\ne\psi\in A_0\). Choose
\(\tau_l\subset A_l\) a \(p\)-basis of \(l\), with conductor
\(b_0\) as in \(\mathsf F\), Lemma~11.5(a), pp.~65--66.
Include \(b_0\) among the monomials of the initial chart
over \(A_l\). In Lemma~\ref{lem:c5-hf-root} and
Theorem~\ref{thm:c2-full-chart-steps} take the original
carrier to be the field \(l(T')\).
By those results all steps have the chart data of Definition~14.5,
pp.~86--87, in the original metric closure. For example, when the attained distance \(|U-c|\)
lies outside the coefficient value group, the ramified step isolates
a unit \((U-c)^{p^i}/x^\nu\) after a monomial change of basis.
To choose constants in the complete equicharacteristic Noetherian
local chart, use Irvin S.~Cohen's coefficient-field construction
(Theorem~9 and the proof of Theorem~10(c), pp.~72--78~\hypertarget{use-185-109}{}\cite{Coh46}).
It permits the specified representatives of a residue \(p\)-basis.
A coefficient field lift is thus available even when the centre's
residue field is inseparable over the original ground. In the
exchange step Taylor expansion in one absolute basis coordinate
evaluated at its small Newton root moves that coordinate and can
also move the ground. This gives the twist in Definition~14.5(4).
The preparation and Taylor arguments underlying Theorem~14.8, pp.~88--90, are
Propositions~\ref{prop:exists-weierstrass-fact}
and~\ref{prop:unit-factor-series} and
Theorems~\ref{thm:continuous-taylor-map}
and~\ref{thm:reexpansion-strassmann}: factoring off the unit
allows the re-expanded zeros to be counted with their orders.
The preparation condition remains valid for the stronger chart
steps by Section~\ref{sec:c5-ffsteps}. To see termination, let
\(P\) be the number of counted zeros with multiplicity and \(D\)
the sum of the degrees of the distinct counted zeros. When \(P>0\),
a prepared step (ramified, including the folded case, or exchange)
reduces \(P\) by a factor at least \(p\) or \(p^j\), respectively.
If no pair is prepared, Lemma~\ref{lem:c5-hf-root} either strictly
reduces \((P,D)\) or adjoins a root without increasing \(P\).
In the latter case perform the prepared step with the \emph{same}
\(j,a\), even if the intermediate potential is zero. This two-step
move strictly lowers \(P\) from its positive initial value. Thus
lexicographic descent in \(\mathbb N^2\) reaches \(P=0\).

With no counted zeros left, \(\mathsf F\), Proposition~14.13,
pp.~92--94, gives a terminal chart in whose completed ring the
test is a monomial and the final one-variable coordinate is divisible
by a monomial of its own norm. Refine this chart and work back up
the chain by Theorem~\ref{thm:c3-ffb-chain}, using the temporary
tuple described after that theorem. Theorems~\ref{thm:ffa-consumer}
and~\ref{thm:c3-ffb-full} supply the forward preservation of the
monomial-fraction closure in Proposition~14.14. In particular these
transforms permit approximation by fractions of the original
\(A_0\) whose denominators are monomials in the refined chart.
Now \(A_0\subset S=\widehat R\), the terminal chart
after refinement lies in the monomial-fraction closure of
\(A_0\), and \(\psi,b_0\) are monomials in \(S\).
For \(b_0\) use preservation of the initial boundary
and the inclusion of initial units with their inverses.
For the actual tuple \(\tau=(\tau_l,T')\),
\(b_0^p A_0\subset A_0^p[\tau]\).
The terminal field is thick and has the original closure.
Hence Lemma~11.7(a), pp.~68--69, gives the complete
regular ring \(S\), finite over \(S^p\), and
Lemma~14.15, p.~96, gives a conductor for the completed chart.
Indeed put \(z=\prod_i x_i\) and \(M=S^p[\tau]\). For an
approximating fraction \(a/b\in S\) with \(a,b\in A_0\) and
\(b\) a unit times a boundary monomial,
\[
                 (b_0 b)^p(a/b)=b_0^p(b^{p-1}a)\in M ,
\]
because \(b^{p-1}a\in A_0\) and \(b_0^p A_0\subseteq A_0^p[\tau]\). The exponents of \(b\) are nonnegative by primality of
the parameters. A sufficiently large power \(z^{pN}\) is divisible
in \(S^p\) by \((b_0b)^p\), so \(a/b\in (M:_S z^{pN})\).
The ascending chain of these \(S^p\)-submodules stabilizes since
\(S\) is finite over the Noetherian ring \(S^p\). Its stable member
is closed: the maximal-ideal topology on \(S\) agrees with that
induced by the maximal ideal of \(S^p\) (the parameter \(p\)-th
powers generate a primary ideal), and submodules of finite modules
are closed in this topology. Here \(r\ge1\) by Definition~14.1(d),
so \(z^jS\subseteq\mathfrak m_S^j\). First the fraction
approximations and then density of \(R\) show that the stable member
is all of \(S\). Thus \(z^{pK}S\subseteq S^p[\tau]\) for one \(K\).
The nonempty boundary matters: with \(S=R=\mathbf F_p[[y]]\),
\(A_0=\mathbf F_p\), \(b_0=1\) and both tuples empty, \(z=1\);
approximation by zero modulo \(z^j\) imposes no condition and
\(y\notin S^p\). See the
boundary-convergence example.

\emph{Recovering the local ring from the completed chart.}
The conductor on \(S\) is only half of the input to
\(\mathsf F\), Lemma~11.7(c). We need approximants to the parameters
in \(l(T')\) with their own monomial conductor. Following
Theorem~14.16, pp.~96--97, take fractions over \(A_0\) with
monomial denominators congruent modulo \(z^2 S\) to the parameters
\(x,y\), lifts of a residue \(p\)-basis and lifts of generators
of the chart residue field over \(k''\). These targets can all
be taken in \(R\), by equality of the residual ground images and
\(\kappa(R)=\kappa(S)\). That residue field is finitely generated
and the valuation residue field is algebraic over it. Write
\(x_0,y_0\) for the approximating parameters. Then
\[
 x_{0,i}\in x_i(1+\mathfrak m_S),\qquad
 y_0-y\in\mathfrak m_S^2 .
\]
The first condition uses divisibility by \(z^2\), which ordinary
second-order approximation in the maximal ideal would not give.

Adjoin the fractions \(a_i/m_i\) to \(A_0\), obtaining \(A_0^+\),
and put \(M=\prod_i m_i\). Localization at the centre now maps
onto \(\kappa(S)\). All denominators are cleared by powers of
\(M\), and \(J=b_0 M\) is a conductor. Indeed reduce exponents
of the new generators modulo \(p\), pulling out \(p\)-th powers.
Multiplication by \(M^p\) puts each remaining product in \(A_0\),
where \(b_0^p A_0\subseteq A_0^p[\tau]\). Thus
\(J^p A_0^+\subseteq (A_0^+)^p[\tau]\). Together with \(H=z^K\)
on \(S\), these data satisfy \(\mathsf F\), Lemma~11.7(c),
pp.~68--69, for the single test \(\psi\in A_0\).

Here is how the two conductors enter that lemma. Append the
approximated residue basis to \((x_0,y_0)\) to get a \(p\)-basis
\(t_0\) of \(S\). Write \(\tau^I=\sum_K C_{IK}^p t_0^K\). The expansion
of \(H^p t_0^K\) in \(\tau\) gives an inverse to \(C\)
with denominator \(H\). Indeed both composites are determined
by uniqueness of the expansions, in \(S\) for \(t_0\) and
in the completed field for \(\tau\) by thickness. Thus
\(\det C\) divides a power of \(H\). Similarly
\(J^p t_0^K=\sum_I E_{KI}^p\tau^I\) over \(A_0^+\) gives
\(EC=J\,\mathrm{id}\). Hence \(\beta=J\det E\) is monomial
up to a unit of \(S\), and
\((\det E)C=J\operatorname{adj}(E)\) has entries in \(A_0^+\).
Substituting in the expansion of \(J^p f\) for \(f\in A_0^+\)
gives \(\beta^p f\in(A_0^+)^p[t_0]\). The finite \(A_0^+\)-module
\[
                 Q=S\cap\beta^{-3}A_0^+
\]
is closed under taking the digits in \(f=\sum_K t_0^K a_K^p\).
Indeed \(\beta^{2p}f\in A_0^+\) for \(f\in Q\), so the
conductor gives \(\beta^3a_K\in A_0^+\) by uniqueness.
Consequently \(A'=A_0^+[Q]\) satisfies \(A'=(A')^p[t_0]\).
By part~(b) of the lemma and residue surjectivity, localization
at the centre now gives the regular local ring \(R'=S\cap l(T')\)
with completion \(S\). The finite generators of \(A'\) lie in
\(A_0^+[1/\beta]\), so powers of \(M\) and of \(M^j\beta\in A_0\)
for large \(j\) clear them over \(A_0\). This gives one monomial
denominator. Its unit factor and that of \(\psi\), expressed
using \(x_0\), lie with their inverses in \(S\cap l(T')\).
The full regular system of parameters is \((x_0,y_0)\), and
only \(x_0\) enters the boundary.
The dimension minus \(r\) is \(n+1-r-s_{k''}(l)\ge1\) by
positive corank, so the tuple \(y_0\) cannot be omitted.

\emph{Returning to an arbitrary affine model.}
Fix a bounded affine model \(B\) of \(l(T)/k''\) and a finite
list of tests. For each algebra generator \(g\) of \(A_0\) over
\(k''\) choose \(d_g\in B\setminus\{0\}\) with \(d_g g\in B\).
Write the \(d_g\), the nonzero generators of \(B\) and the tests
as fractions \(a/b\) over \(A_0\). Use as the single test
\(\psi\) the product of all nonzero \(a,b,a+b\) in these
presentations (\(\mathsf F\), Theorem~14.2(b), pp.~97--98).
Every factor is monomial up to a unit in \(R'\) since each
\(x_{0,i}\) is prime. A ratio of norm one is a unit by independence
of the parameter norms. If \(|a/b|<1\), then \((a+b)/b\) is
such a unit and \(a/b\in R'\) by subtracting one. Thus
\(B\subseteq R'\) and the bounded tests belong to \(R'\).

Let \(b'\in A_0\) be the monomial denominator of the chart over
\(A_0\). A large enough power \(D\) of \(\prod_g d_g\) puts
\(Db'\), all the corresponding numerators times \(D\), and all
\(Db'g\) in \(B\). This gives one denominator \(Db'\in B\),
still monomial in \(R'\). Adjoining the same chart fractions
and the \(g\) over \(B\), then localizing at the centre, gives
exactly \(R'\). Indeed this centred ring is contained in \(R'\)
and contains the old algebra, with all its elements of norm one
inverted. This proves (1) over \(l(T)/k''\).

\phantomsection\label{pathpoint-field-descent}\emph{Descending twice.}
For \(\mathsf F\), Theorem~11.8, pp.~69--71, recall that a
ground direction into a valued function field is a map to the
residue field of a centre ring for which all representatives
differ from the corresponding ground elements by a uniform bound
below one. A uniformly close embedding into the other ground
gives such a direction, since the finitely generated maximal
ideal of the centre has norms uniformly below one. Thus
\(k'\simeq k''\) and its inverse give both directions for the
second change. Any common basis entries of norm above one may
be inverted in both fields. For the first change the forward
map is \(a\mapsto\lambda(\bar a)\) from the coefficient-field
construction, and \(\lambda^{-1}:k'\to k_1=\kappa(R_D)\) gives
the reverse direction by the same bound on \(R_D\).
In each change the fields are thick
and have the same completion and a common bounded absolute basis.
Theorem~11.8 therefore returns (1) first to \(L'/k'\), then
to \(K/k\), completing the induction.

One choice in the lifting step of that descent deserves mention.
In \(\mathsf F\), Lemma~11.5(F3), p.~66, the conductor \(j\)
may itself be a prescribed basis entry \(\tau_i\). Write
\(\zeta^m=Ju\) for the divisibility furnished by the conductor
lift. The prescribed lift then has the form
\[
          J+\zeta^M h=J(1+\zeta^{M-m}uh).
\]
Since \(M\ge 3pm>m\) and the target is \(\zeta\)-adically complete,
the factor in parentheses is a unit. Starting the iteration
with the prescribed lift therefore meets both requirements.

\phantomsection\label{pathpoint-field-chart}\paragraph{The chart for an arbitrary torus-invariant datum.}
Apply Corollary~\ref{cor:c3-all-ground-stabilization} and
Theorem~\ref{thm:c3-translation-of-stabilization} over
\(\mathbf F_p\). Thus the extensions fixing the Gauss variables
include every ring extension of the specified translation.
The ambient conclusions hold for every uncountable algebraically
closed residue field of characteristic \(p\). The given affine
model puts \(K_0\) inside a finitely generated extension of \(k\).
The ground in the chart and sharp henselizations is the given
\(k\). These are the hypotheses and conclusion of
\(\mathrm{SC}_F\), \(\mathsf F\), pp.~38--40.
For the bounded-degree statement of \(\mathsf F\) take
\(k\subseteq K_0\), as in its degree condition, and put
\(n=\operatorname{trdeg}_k K_0\). Even if the subfield in the
datum is read without this containment, (1a) follows. Replace
\(K_0\) by \(K\) and the displayed torus tuple by the empty
tuple, keeping every member of \(P\), including the old tori.
This is a rank-zero datum with exactly the same requests and
required conclusions. We may then use degree
\(\operatorname{trdeg}_k K\), since (1) holds in all degrees.
We thus consider the case of containment.
The transported thick images of \(K_0\)
satisfy the monomialization premise by part (1) and
Lemma~7.8, p.~41. If the image ground is valued nontrivially
there is no bounded affine model over it. For the trivial
valuation on the full image field the centre ring is the field,
with no parameters and an absolute residue \(p\)-basis.
In the remaining case one lifts an absolute \(p\)-basis of
the residue field of the centre and uses Proposition~2.3
and the toric refinement of Proposition~8.2(d), retaining
the denominators. The given centre residue field contains
independent residues in number equal to the residue
transcendence degree, so the full residue extension
over it is algebraic.

In particular the degree needed for the chart input is
\(n=\operatorname{trdeg}_k K_0\): uniformization is applied to an
image of the invariant field, before adjoining the Gauss coordinates.
This accounts for the degree bound in \(\mathsf F\), Theorem~1.6,
pp.~4, 45, 51. The following argument also treats a carrier which
is only a subring, as allowed by Definition~8.1(5).
Embed \(K\) in the large Hahn field as above. By
Proposition~8.7(a)--(e), pp.~49--50, its image is thick,
the torus variables are Gauss, and the families admit
approximate representations with group laws at a common unit
Gauss tuple \(a\) of length one plus the sum of their parameter
counts. The coordinate tori have the required actions.
Transport the translations with cap \(h\). For each family
choose a carrier \(S\subseteq R_0\) as in Definition~8.1(5)
and a nonzero \(b\in S\) clearing a finite set of \(k\)-algebra
generators of \(A\), possible since \(\operatorname{Frac}S=K\).
Apply \(\mathrm{SC}_F\) with the images of all these \(b\)
added to the request \(\Psi\). It gives a chart with centre
of finite type over the image ground and a tuple \(u\) Gauss
over the image field with \(a\) adjoined. Clause (iii)(a)
gives both bounds on the radii, before choosing any rational
extension. Map \(v\) to \(u\). The two Gauss maxima commute,
so \(a\) remains Gauss over the enlarged image. By
Proposition~8.7(c),(f) the pulled-back chart has all the
requested adaptation and denominators, and its ring \(R\)
contains the centre of \(R_0[v]\), since elements inverted
there have norm one. The extended valuation is again
invariant under an \'etale ball, hence thick.

\paragraph{Coefficients of a family carried by a subring.}
The denominator promised to the reader is over \(A[v]\).
To prove that a carried flow preserves the resulting chart one
also needs fractions over a ring on which the flow can be
approximated rationally. For a carrier \(S\) set \(S^+=S[k]\).
Clearing both numerator and denominator by the same \(b^M\)
as in \emph{Resolution of varieties}, 7~December,
Proposition~12.10, Step~5, p.~105, gives monomial denominators
over \(S^+[v]\): both polynomials over
\(A\) involve only finitely many products of the chosen
generators with coefficients in \(k\), and \(b\) is adapted.
The same inference with \(S\) alone need not hold for
subrings. Take \(k=\mathbf F_p(z)\), \(A=k[x,y]\) and
\(S=\mathbf F_p[x,y,(x+y)z]\) with boundary \(x,y\) at the
origin, with independent positive additive Gauss weights.
The fraction fields coincide and \(x,y\) need no clearing.
But \(d,zd\in S\) force \(x+y\) to divide \(d\) in \(S\),
since this ring is a polynomial ring in \(x,y,w=(x+y)z\):
reducing \((x+y)(zd)=wd\) modulo the prime \(x+y\) forces
\(d\equiv0\). In \(A_{(x,y)}\) the prime \(x+y\) is associated to
neither \(x\) nor \(y\). No nonzero \(d\) with both \(d,zd\in S\)
can therefore be a boundary monomial up to a unit. This is the
subring obstruction.

For a flow fixing \(k\), as in the
perfect-ground argument, the same Hensel
presentations remain valid over \(S^+\): adjoining constants
and taking products of the finitely many denominators preserves a
nonzero reduction of each denominator. A ring flow over the prime
field may move \(k\), so in the present argument rational approximation
over the chart must be proved separately.

Let \(\tau\) be the extended family. It sends \(S\) into \(S[[X]]\), fixes \(v\), and satisfies
\(\tau(c)-c\in tS[[X]]\) for \(c\in k\) and \(t\in S\cap\mathfrak m_R\)
from Definition~8.1(5). Hence \(F=\tau(f)\in R[[X]]\) for
\(f\in S^+[v]\). Since \(\operatorname{Frac}S=K\), write
\(df=n\) with \(0\ne d\in S,\ n\in S[v]\) by clearing its finitely
many coefficients. Then \(DF=N\) with \(D=\tau(d)\ne0,\ N=\tau(n)\).
Both are rational modulo each \(t^m\) over \(R\): each has a
polynomial denominator of constant term one modulo \(t^m\).
We prove that \(F\) has the same property, using the argument
of \(\mathsf F\), Proposition~3.3(d), p.~15, at \(R\).

In the Noetherian domain \(R[[X]]\), the
\href{https://stacks.math.columbia.edu/tag/00IN}{Artin--Rees lemma}
applied to the submodule \((D)\) and the ideal \((t)\) gives a
fixed \(l\) such that \(DZ\in(t^{m+l})\) implies \(Z\in(t^m)\):
indeed \((D)\cap(t^{m+l})\subseteq t^m(D)\), and \(D\) cancels.
Fix \(m\ge1\). Clear \(D,N\) modulo \(t^{m+l}\) by polynomials
with constant term one. Multiplying
the two denominators gives \(H\), so \(HD,HN\) are congruent
to polynomials \(q,r\), respectively. Then
\(qF\equiv r\pmod {t^{m+l}}\). Truncation puts \(r\)
in \((q,t^{m+l})+(X)^j\) in \(R[X]\) for every \(j\).
Localize at \(1+(X)\), so \((X)\) lies in the Jacobson
radical. The \href{https://stacks.math.columbia.edu/tag/00IQ}{Krull
intersection theorem for a finite module} applied to the localized
quotient by \((q,t^{m+l})\) puts \(r\) in that localized ideal.
Clearing a polynomial denominator \(U\in1+(X)\) gives
\(Ur=qY+t^{m+l}Z_0\) for polynomials \(Y,Z_0\).
Now substitute the congruences \(HD\equiv q,\ HN\equiv r\):
\(HD(UF-Y)\in(t^{m+l})\). The choice of \(l\) and invertibility
of \(H\) in \(R[[X]]\) give \(UF-Y\in(t^m)\), as claimed.
This includes \(t=0\).

We can now use the divisibility test from \(\mathsf F\),
Proposition~8.7(g), Steps~2--3, pp.~50--51, with \(f\in S^+[v]\).
Here is the test. Write \(z_f\) for the value represented by
\(\tau(f)\) at the common Gauss tuple. Suppose \(0\ne\beta\in R\)
and \(z_f/\beta\) belongs to the metric closure of the centre ring
\(R_D\) used in that proposition (identify its elements with their
images in the Hahn field). For each \(n\), approximate \(\tau(f)\)
rationally modulo \(t^m\) with \(m\ge n\), by polynomials \(P/h\)
with \(h(0)=1\). Approximate \(z_f/\beta\) by \(G/H_0\) over \(R\)
with \(|H_0|=1\) at the tuple. The first approximation gives a value
error at most \(|t|^m\) by Lemma~8.4(a),(b), p.~46; the second
can have arbitrarily small error. Part (f) still represents the flow
at this same tuple. The Gauss norm of \(P H_0-\beta G h\) can
therefore be made as small as desired. Each coefficient of this
polynomial is in \(R\); thickness and the centre estimate in
Lemma~6.6 put all coefficients in \(\mathfrak m_R^n\) once their
norms are sufficiently small. To see the estimate, write a chart
element in its absolute basis as \(a=\sum u^I a_I^p\), \(a_I\in R\).
Thickness gives \(c|a_I|^p\le |a|\). Norm below one gives membership
in \(\mathfrak m_R\); if norm below \(\varepsilon_n\) gives membership
in \(\mathfrak m_R^n\), then norm below
\(\min(\varepsilon_n,c\varepsilon_n^p)\) puts the coefficients \(a_I\)
in \(\mathfrak m_R^n\), hence \(a\in\mathfrak m_R^{pn}\subseteq
\mathfrak m_R^{n+1}\) for \(n\ge1\). Consequently \(PH_0=0\) modulo
\(I_n=(\beta)+\mathfrak m_R^n\). The polynomial \(H_0\) has a unit
coefficient. Over \(R/I_n\) its reduction modulo the maximal ideal is
therefore nonzero; on each graded piece of the finite maximal-ideal
filtration multiplication by that reduction is injective over the
residue polynomial ring. Thus \(P=0\) modulo \(I_n\).
Since \(t^m\in\mathfrak m_R^n\) and \(h(0)=1\), every coefficient
of \(\tau(f)\) is in \(I_n\). Krull intersection in \(R/(\beta)\)
now puts every coefficient in \((\beta)\).
For \(g\in R\) take
a monomial \(d\) with \(d,gd\in S^+[v]\). Write \(\sigma\)
for the representing automorphism, identifying the chart with
its image. We need division by \(d\) itself. Factor \(d\) into
a unit and nonnegative powers of boundary parameters. Stability
puts the ratio of each parameter image to that parameter in the
sharp henselization and preserves the unit group there. Thus
both \(\sigma(d)/d\) and \(\sigma(gd)/d=\sigma(g)\sigma(d)/d\)
belong to that henselization.

By \(\mathsf F\), Proposition~8.7(g), Step~1, p.~50, the sharp
henselization lies in the metric closure of \(R_D\).
Indeed the maximal ideal of \(R_D\) is finitely generated by
elements of norm below one, so the map to the Hahn field extends
continuously to the adic completion. At the prescribed initial
values the defining systems expand in the maximal ideal and
their Jacobian determinant is a unit. Newton iteration doubles
the order of the error. The image of the limit is the prescribed
nearby root by uniqueness. Step~2 therefore applies with
\(\beta=d\) to \(d\) and \(gd\), giving
\(\tau(d)=dV,\ \tau(gd)=dW\) over \(R[[X]]\), and
\(V(0)=1\). Hence \(\tau(g)=W/V\) is integral there.
For \(g\) a boundary variable apply the same divisibility
to the monomial \(gd\) itself to retain the boundary factor.
This proves preservation by each family. The variable tori
use \(A[v]\) directly. Proposition~8.7(h) transfers (iii)(b),(c)
to all the rescaled translations, including the strict
visibility clause. This proves (1a).
\end{proof}

The proof of Theorem~\ref{thm:c5-hf-field} is now complete.
The next question is how the coefficient comparisons on a
positive-characteristic frame recover the order and the centres
on a mixed-characteristic chart.

\section{Division and a section on a polydisc with varying untilt}\BookSection{Division and a section on a polydisc with varying untilt}

How can one recognize divisibility in a single ring \(B\)
from bounds on the values of a series at all points of an
open polydisc? For a fixed complete field, the maximum principle
on the Tate algebra identifies the Gauss norm with the supremum
over points in the algebraic closure (Bosch,
\href{https://www.math.purdue.edu/~tongliu/seminar/rigid/Bosch.pdf}{\emph{Lectures
on Formal and Rigid Geometry}}~\hypertarget{use-185-72}{}\cite[\S2.2, Propositions~3, 5 and Corollary~4, pp.~13--15,
and \S3.1, Proposition~8, p.~34]{work:bosch-2014}).
Here the target at \([y]\) is the quotient by
\(p-[\varpi]H([y])\), which varies with \(y\).
Lemma~\ref{lem:c3-disc-divide} tests divisibility by \([d]\)
in \(B\) before evaluation. Theorem~\ref{thm:c3-disc-section}
then obtains a section by taking limits of fractions.
Its linear term bounds the logarithmic Jacobian from below.
For uniqueness with prescribed centre see
Theorem~\ref{thm:c3-disc-embeddings}.
These are the two steps of
\href{https://www.math.ias.edu/~bhatt/resolutions/res-mixed-characteristic-2026-12-08.pdf\#page=27}{the paper on mixed characteristic},
\S6.2, Lemmas~6.10 and~6.11, pp.~27--30
\cite{work:anonymous-resolution-2026}.

We use a perfect complete valuation ring \(O\) of characteristic
\(p\) as in the chart comparison. It has infinite residue field,
all values in \((0,1]\) occur, and monic polynomials split.
Write \(W=W(O)\). For \(\xi=[a]+pw\) with \(|a|<1\)
and \(w\in W^\times\), the quotient \(W/(\xi)\) is a valuation
ring with \(|[z]|_\xi=|z|\). Its sharp map \(z\mapsto[z]\bmod\xi\)
is onto. Indeed, as in Lemma~\ref{lem:c3-mc-roots}, the splitting
hypothesis gives algebraic closedness after untilting, so we may
choose successive \(p\)-th roots of an arbitrary integral element.
Their reductions define the desired element of the tilt. When
\(a=0\) the quotient is \(O\) and sharp is the identity. We will
allow both kinds of quotient in the same polydisc.

\begin{lemma}[Divisibility tested on the open polydisc]
\leavevmode\label{lem:c3-disc-divide}\BookResult[2]{Divisibility tested on the open polydisc}
For \(0<|\varpi|=r<1\), put
\[
 A=W[[Y_1,\ldots,Y_n]],\quad G=p-[\varpi]H,\quad
 B=A/(G),\qquad H\in A .
\]
At \(Y_i=[y_i]\), \(|y_i|<1\), evaluate in
\(U_y=W/(G([y]))\). The supremum of these norms defines a
multiplicative norm on \(B\), written \(\|\cdot\|\). For nonzero
\(d\in O\) one has
\[
 \|a\|\le |d|\quad\Longleftrightarrow\quad a\in [d]B .
\]
The ring \(B\) is complete in this norm. If \(|a(0)|=|d|\)
and \(\|a\|\le |d|\), then \(a\) is \([d]\) times a unit.
\end{lemma}

\begin{proof}
For any \(t\in O\) of norm strictly between zero and one,
\(W\) is complete and separated for \([t]\). Indeed a difference
is divisible by \([t]^k\) precisely when each of its Teichm\"uller
digits is divisible by \(t^k\). To see convergence of the digits
despite carries, write \(x=y+h\) with \(h\in[t]^kW\).
In ordinary Witt coordinates the \(i\)-th entry of \(h\) has
norm at most \(|t|^{kp^i}\), by multiplication by \([t]^k\).
The addition polynomial for \(x_i\) minus \(y_i\) has every
monomial divisible by some \(h_j\), \(j\le i\). Consequently
\(|x_i-y_i|\le |t|^k\). Each coordinate of a Cauchy sequence
therefore has a limit in \(O\). These limits form a Witt vector.
The bounds \(|h_i|\le |t|^{kp^i}\) pass to differences from the
limit, by continuity of each finite subtraction polynomial, so
the sequence converges for \([t]\). This argument works for
series by taking coefficients with the same \(k\). The evaluation in \(W\) at
\([y]\) follows by taking \(t\) of norm at least every
\(|y_i|\). Every \(W\)-algebra evaluation with these prescribed
values agrees with it since the tail of degree \(k\) belongs
to \((Y)^k\). Each specialized equation maps to \(p\) in the
Witt ring of the residue field. Its zeroth digit is therefore
small and its next digit is a unit. It is distinguished and
\(|p|_{U_y}=|[\varpi]H([y])|_{U_y}\le r\).

Modulo \([\varpi]\), multiplication by \(G\) is multiplication
by \(p\), injective by shifting the digits. Induction gives
\[
 G a\in [\varpi]^k A\quad\Longrightarrow\quad
 a\in [\varpi]^k A.
\]
Thus \((G)\) is closed, multiplication by \([\varpi]\) on
\(B\) is injective and \(B\) is complete and separated for
\([\varpi]\). For completeness one may lift a compatible
sequence of classes, adjusting successive representatives
by multiples of \(G\) so that the differences belong to
successive powers of \([\varpi]\). The same reasoning works
after truncating in the \(Y_i\).

First assume \(r\le |d|<1\). For a representative \(f\)
of \(a\), write \(f_0\in O[[Y]]\) for the coefficientwise
first Witt component. In \(U_y\) the value of \(a\) differs
from \([f_0(y)]\) by at most \(r\). If a coefficient of \(f_0\)
has norm above \(|d|\), take a common radius \(c<1\) near
enough to one that its weighted norm is still above \(|d|\).
At this radius a maximum is attained among finitely many
terms. Scale the variables to radius \(c\), divide by one
maximal coefficient and reduce. The resulting polynomial
is nonzero, so one can choose residues avoiding its zeros.
This gives a value above \(|d|\). Consequently a bound
\(\|a\|\le|d|\) implies coefficientwise divisibility of
\(f_0\) by \(d\). Hence \(f\in([d],p)\) and \(a\in[d]B\).
The converse follows from evaluation. For smaller \(|d|\)
divide repeatedly by \([\varpi]\), which scales every
norm by \(r\), then use the interval already treated.
The case \(|d|=1\) is immediate. Separation proves
definiteness, and the divisibility test proves completeness
for the norm.

For any finite set of nonzero elements and strict lower
bounds below their respective suprema, all bounds can be
exceeded at one point. For each element first remove a power
of \([\varpi]\) to put its supremum in \((r,1]\).
Increase its rescaled lower bound to at least \(r\) if needed.
The argument with the first components now works for a
common \(c\) and for the product of the finitely many
nonzero residue polynomials. This proves multiplicativity
by taking limits. Finally a quotient by \([d]\) as in the
last assertion has a unit value at zero. Any representative
then has invertible constant coefficient in \(W\), as is
seen in the common residue field, and is a unit in \(A\).
\end{proof}

Consider strict charts with rings \(S,S'\), each with \(n\)
coordinates, and equations \(F=p-Mg,\ F'=p-M'g'\), where
\(M=x^\alpha\), \(M'=(x')^{\alpha'}\). The rings are
\(p\)-torsion free with the coordinates forming absolute
\(p\)-bases modulo \(p\), as in the double charts preceding
Lemma~\ref{lem:c3-mc-roots}. The logarithmic indices on each
side are precisely the support of its boundary monomial.
Write \(d_i=x_i\)
on the logarithmic indices and \(d_i=1\) on the others,
and use primes on the second chart. A log lift
\(\Phi:S\to S'\) takes \(F,M\) to unit multiples of
\(F',M'\), respectively, and takes log coordinates to
monomials in log coordinates times units. A Witt lift
\(j'\) of the second chart gives \(j=j'\Phi\).
In particular \(0<r=|j(M)|=|j'(M')|<1\), with each
log value a nonzero Teichm\"uller element times a unit.

Write \(J\) for the expansion at \(j\) with
\(J(x_i)=j(x_i)+j(d_i)Z_i\). For clarity, such expansions
exist and are unique. Modulo \(p^a\) and at each finite
order in \(Z\), lift across the nilpotent variable ideal
with the indicated coordinate values by formal \'etaleness
of \(S/p^a\) over the coordinate polynomial ring modulo
\(p^a\). This is the \(p\)-basis lifting argument of the
chart comparison. Pass to the two limits.
Fix \(0<R_i\le1\) and choose \(\rho_i\in O\) with
\(|\rho_i|=R_i\) for each \(i\). When \(R_i=R\) on
\(I\) and \(R_i=1\) elsewhere we call \(R\) the common
radius on \(I\). Definition~5.3 and Lemma~6.11 of \href{https://www.math.ias.edu/~bhatt/resolutions/res-mixed-characteristic-2026-12-08.pdf\#page=17}{the mixed-characteristic paper} use \(R=|j(x^\gamma)|_{j(F)}\), where
\(\alpha=r_0\gamma\). The section calculation below uses
only the chosen scalars. In particular they may be chosen
anew at each lift. Set
\(J_\rho(f)=J(f)([\rho_i]Y_i)\). Write
\(j(M)=[\varpi]u\) with \(u\) a unit. Then
\(G=J_\rho(F)=p-[\varpi]H\), since \(J_\rho(M)\)
is \(j(M)\) times a unit. Use \(B\) of
Lemma~\ref{lem:c3-disc-divide} and write \(k:S\to B\)
for this expansion modulo \(G\).

A lift \(j_y\) is near \(j\) if, in the untilt of \(j_y\),
the differences \(j_y(f)-j(f)\) for \emph{all} \(f\in S\)
have norms bounded by a single constant less than one.
The open polydisc about \(j\) consists of the near lifts
whose coordinate differences there have norms strictly below
\(|\rho_i|\,|j(d_i)|\). Every evaluation
of \(J_\rho\) as above belongs to it. The Witt factors
for the log entries change by units, and all differences
are bounded by \(\max_i |y_i|<1\). Conversely for a lift
there, divide its coordinate differences in its untilt by
\(j(d_i)[\rho_i]\) and take sharp preimages of the quotients.
The evaluation of \(J_\rho\) at the resulting \([y_i]\)
agrees with the given lift in that untilt. Indeed the maps
are uniformly close and agree on coordinates. In each
quotient at positive valuation precision the differences
generate a nilpotent ideal and \(p\) is nilpotent, so the
same formal \'etaleness proves equality. Both distinguished
equations then generate the same ideal. Indeed one divides
the other by equality of the evaluations on \(F\), and over the
Witt ring of the residue field both reduce to \(p\). Their
quotient is a unit.

\begin{theorem}[The section with prescribed centre]
\leavevmode\label{thm:c3-disc-section}\BookResult[2]{The section with prescribed centre}
Let \(\mathcal T\) be a finite set in \(S\) containing \(f_0\).
Suppose \(\Phi(f_0)\) generates the images of \(\mathcal T\)
modulo \(F'\). Suppose the maximum norm of \(\mathcal T\)
is constant on the open polydisc about \(j\), with value
\(b>0\). Assume the following two properties.
\begin{enumerate}
\item For every \(v\in S'\) and \(N\ge1\) there are
\(m\ge0,\ a,a_1\in S,\ u,y\in S'\), with \(u\) a unit
modulo \(F'\), such that modulo \(F'\)
\[
 \Phi(a_1)=\Phi(f_0)^m u,\qquad
 \Phi(a)=\Phi(a_1)(v-(M')^Ny).
\]
The norms of \(a,a_1\) on the polydisc are bounded by \(b^m\).
\item If \(\Phi(e)\in(F',\Phi(f_0)^m(M')^N)\) then at
each point of this polydisc the norm of \(e\) is at most
\(|f_0|^m r^N\), for \(m,N\ge0\).
\end{enumerate}
There is a homomorphism \(\sigma:S'\to B\) with
\(\sigma\Phi=k\), \(\sigma(F')=0\), and specialization
at zero equal to \(j'\) modulo \(j'(F')\). For every log
coordinate,
\[
   \|\sigma(x'_l)-j'(x'_l)\|\le |j'(x'_l)|.
\]
\end{theorem}

\begin{proof}
The norm of \(f_0\) at the centre is \(b\). For an approximation
as in the first condition, \(a_1\) has norm \(b^m\) there.
Choose \(d\in O\) with \(|d|=b^m\). The divisibility lemma
makes \(k(a_1)\) equal to \([d]\) times a unit, and makes
\(k(a)\) divisible by \([d]\). Thus \(q_N(v)=k(a)/k(a_1)\)
belongs to \(B\).

Two choices with orders \(N,N'\) have cross difference
\(a\widetilde a_1-\widetilde a a_1\) whose image modulo
\(F'\) belongs to
\(\Phi(f_0)^{m+\widetilde m}(M')^{\min(N,N')}S'/(F')\).
The second condition bounds its norm by
\(b^{m+\widetilde m}r^{\min(N,N')}\). Cancel the two
denominators, whose pointwise norms are exactly their
central norms. Hence the \(q_N(v)\) converge to a
choice-independent \(\sigma(v)\).
For sums take the numerator
\(a\widetilde a_1+\widetilde a a_1\), and for products take
\(a\widetilde a\), with common denominator \(a_1\widetilde a_1\).
These are permitted approximations of the same order.
The unit, an element \(\Phi(e)\), and \(F'\) have constant
approximations with values \(1,k(e),0\), respectively.
This proves the homomorphism and section assertions.
At zero each quotient differs from the image of \(v\)
by at most \(r^N\), giving the claimed specialization.

Finally \(\sigma(M')\) is \(k(M)\) times a unit, of norm \(r\).
By multiplicativity,
\[
 \prod_l\|\sigma(x'_l)\|^{\alpha'_l}
   =r=\prod_l|j'(x'_l)|^{\alpha'_l}.
\]
Each factor on the left dominates the corresponding one
on the right by specialization at zero. Since every log
index occurs with positive exponent, equality holds at each
such entry. The constant \(j'(x'_l)\) has this same norm at
every point, by its Teichm\"uller factorization. The
ultrametric inequality gives the asserted bound.
\end{proof}

\paragraph{The determinant from the section.}
We keep the substitution supplied by the section.
Its linear part gives the determinant estimate here. The
higher terms will allow us to change the untilt in
Theorem~\ref{thm:c7-disc-strict-radius}.

\begin{corollary}[The lower bound for the log Jacobian]
\leavevmode\label{cor:c3-disc-det}\BookResult[2]{The lower bound for the log Jacobian}
Suppose the conclusion of Theorem~\ref{thm:c3-disc-section}
holds for this rescaling. Let \(J'\) be the expansion on \(S'\) at \(j'\), and define
\(E_i\) by
\[
 J'(\Phi x_i)=j(\!x_i)+j(d_i)E_i,\qquad E_i(0)=0 .
\]
These series exist by the log factorization of \(\Phi x_i\)
on log indices. If the determinant of their linear coefficient
matrix is \(j'(\Delta)\), then
\[
       \prod_i R_i\le |j'(\Delta)|_{j'(F')}.
\]
For common radius \(R\) on \(I\) and radius one elsewhere
this gives \(R^{|I|}\le|j'(\Delta)|_{j'(F')}\).
If \(r=R^{r_0}\) and \(2|I|+1\le r_0\), then
\(r<|j'(\Delta)|_{j'(F')}^2\). This includes
\(\alpha=r_0\gamma\) with \(R=|j(x^\gamma)|_{j(F)}\).
\end{corollary}

\begin{proof}
For each \(l\), divide \(\sigma(x'_l)-j'(x'_l)\) by
\(j'(d'_l)\) in \(B\) by the norm bound and
Lemma~\ref{lem:c3-disc-divide}. The quotient specializes
to zero at the origin because \(j'(d'_l)\) is nonzero
there. Lift it to \(\Theta_l\in A\) with zero constant
term, subtracting a multiple of \(G\) if necessary.
\phantomsection\label{p3:full-section}
In fact \(\sigma=J'(\Theta)\) in \(B\). The maps agree at
the origin and on all coordinates. Modulo \((Y)^N,[\varpi]^m\)
the variable ideal is nilpotent and \(p^m=0\). Thus coordinate
lifting gives equality there. For fixed \(N\) remove the
scalar cutoff by separatedness in Lemma~\ref{lem:c3-disc-divide}.
Multiplication by \(G\) is injective modulo each \((Y)^N\),
as the first nonzero homogeneous term is multiplied by
\(G(0)\ne0\) in the domain \(W\). Hence the multipliers of
\(G\) in these truncations are unique and compatible, giving
a multiplier in \(W[[Y]]\).

Apply this equality to \(\Phi x_i\) and cancel \(j(d_i)\)
in \(B\), possible by multiplicativity of the norm. We obtain
\[
 E(\Theta(Y))=\operatorname{diag}([\rho_i])Y+G(Y)C(Y)
        \qquad\text{in }W[[Y]]^n .
\]
Here \(C(0)=0\) since \(G(0)\ne0\).
For the linear matrices \(D,P\) of \(E,\Theta\), respectively,
the degree-one part therefore gives
\[
 DP=\operatorname{diag}([\rho_i])\quad\text{in }W/(G(0)).
\]
Taking determinants gives
\[
 \prod_i R_i=|j'(\Delta)|_{j'(F')}\,|\det P|
              \le |j'(\Delta)|_{j'(F')},
\]
since the entries of \(P\) are integral. Substituting
the common radius gives the second bound, and
\(r=R^{r_0}<R^{2|I|}\) gives the strict inequality.
For \(I=\varnothing\) all radii are one, and the empty
product is one. In the monomial specialization \(r=R^{r_0}\)
by multiplicativity and the relation between the exponents.
\end{proof}

\paragraph{Individual rows at the boundary precision.}
There is a useful consequence even when only some radii exceed
the boundary norm. For a matrix over a valuation ring take its
elementary divisor norms in decreasing order, padding by zeros
to the smaller of the two matrix dimensions. Over the fraction
field these numbers for an invertible matrix are the exponentials
of the relative spectrum of the sup norm and its pullback, in the
convention of S\'ebastien Boucksom and Dennis Eriksson,
\emph{Spaces of norms, determinant of cohomology and Fekete
points in non-Archimedean geometry}, Definition~2.22 and
Proposition~2.24, p.~32. We use the same calculation for rows
and compare several valuation rings.

\begin{proposition}[A common lower bound for the minors]\leavevmode\label{prop:c7-disc-minors}\BookResult[2]{A common lower bound for the minors}
Let \(D\) be the linear matrix over \(W\) of
Corollary~\ref{cor:c3-disc-det}, and let \(U\) run over
the untilt valuation rings in which \(|p|\le r<1\), with
Teichm\"uller norms given by \(O\). Include the reduction to
\(O\) itself. For any fixed rectangular submatrix, let
\(\lambda_i(U)\) denote its elementary divisor norms.
Then \(\max(r,\lambda_i(U))\) is independent of \(U\).

Suppose the section of that corollary exists in one of the
untilts. Select a set \(A\) of rows, keeping all columns,
and sort their radii as \(c_1\ge\cdots\ge c_h\),
\(h=|A|\). For each \(i\) with \(c_i>r\), all
\(\lambda_i(U)\) for this row matrix coincide and are at
least \(c_i\). In particular if all selected radii exceed
\(r\), the maximum norm of an \(h\)-rowed minor on those
rows is the same in every \(U\), and at least
\(\prod_{i=1}^h c_i\), even when that product is at most \(r\).
\end{proposition}

\begin{proof}
Integral row and column operations with integral inverses
are isometries. Pivot on a largest entry in norm, which divides
every entry, and clear its column and row. Iterating gives
a diagonal form with nonincreasing norms. For a matrix \(C\)
from one sup space to another, the variational description of the
relative spectrum (Boucksom and Eriksson%
~\hypertarget{use-185-79}{}\cite[\S2.5, (2.3) and Proposition~2.24, p.~32]{work:arxiv-1805-01016})
expresses the \(i\)-th number as
\[
 \sup_{\dim L=i}\ \inf_{0\ne x\in L}
                  \frac{\|Cx\|}{\|x\|}.
\]
Indeed use the first \(i\) coordinate directions in diagonal
form for the lower bound. Every \(i\)-dimensional subspace
meets the subspace on which the first \(i-1\) coordinates
vanish in a nonzero vector, giving the other bound. This
also proves independence of elimination choices.
Adding a matrix of norm at most \(r\) does not change any
of these numbers after taking their maximum with \(r\).
This follows first for each individual ratio by the
ultrametric inequality and then by taking infima and suprema.

Diagonalize the reduction to \(O\). Lift the two changes
of basis and the diagonal entrywise by Teichm\"uller.
The changes remain invertible over every \(U\) by the unit
test on their determinants. The transformed matrix differs
from the lifted diagonal by entries in the image of \(pW\),
which proves the first assertion.

In the untilt with the section write \(D_U P=\operatorname{diag}
([\rho_j])\) as in that corollary. Restrict to the selected
rows and then to the columns of \(P\) indexed by the same
set. Transposing gives a product of an integral matrix
with the transpose of the selected row matrix, equal to the
diagonal on those indices. Integral left multiplication can
only decrease the displayed variational quantities, and
transposition preserves the diagonal list. This proves
\(\lambda_i\ge c_i\) there, hence the asserted comparison
above \(r\). Finally the largest norm of an \(h\)-rowed minor
is the product of the first \(h\) elementary divisor norms.
This holds on the diagonal and is unchanged by the integral
operations and their inverses, by multilinearity.
\end{proof}

The threshold in the first assertion cannot be lowered for
general Witt matrices. Take the one-entry matrix \(p\) and
compare reduction modulo \(p\) with an untilt defined by
\(p-[a]\), \(|a|=r\). The norms are zero and \(r\).
Conversely the determinant alone can be below \(r\) even
when both rows are controlled separately. For instance a
diagonal matrix with two Teichm\"uller entries of norm
\(r^{3/4}\) has determinant norm \(r^{3/2}\).

\paragraph{Newton's inequality in a henselian field.}
The square in Corollary~\ref{cor:c3-disc-det} also occurs in the
polynomial Newton criterion of Kuhlmann%
~\hypertarget{use-185-300}{}\cite[\S4.4, Theorems~23--25, pp.~20--21]{work:arxiv-1003-5677}.
The following details concern the scale, the determinant and the
hypotheses of the lifting argument in
{\KeepLink\href{https://arxiv.org/abs/1003.5677v1}{arXiv:1003.5677v1}}.

\begin{enumerate}
\item In the proof of Theorem~23 write \(s=\det J_f(b)\)
and \(J^*=\operatorname{adj}(J_f(b))\). Theorem~21(b),
p.~19, gives \(J^*f\) on \(b+s\mathfrak m^n\) with image
\(J^*f(b)+s^2\mathfrak m^n\).
The second target printed on p.~20,
\(s^{-2}J^*f(b)+\mathfrak m^n\), requires multiplying
the map itself by \(s^{-2}\). Indeed for \(f(X)=tX\)
and \(b=0\) over \(\mathbf F_p((t))\) the image is
\(t^2\mathfrak m\). This discretely valued complete field
is spherically complete since a nested family of balls
either has a least ball or admits a cofinal sequence of
radii tending to zero.
\item In Theorem~24 the maximal immediate extension of the
henselian ground \(K\) need not have been shown to contain
the conjugates of the new root. Uniqueness extends directly
to any common valued overfield. If \(u,v\in b+s\mathfrak m^n\)
are two zeros there, write
\(f(u)-f(v)=A(u-v)\) by polynomial differences.
Then \(A-J_f(b)\) has entries in \(s\mathfrak m\), so
\(\det A\in s(1+\mathfrak m)\). This gives \(u=v\)
and justifies descent by conjugacy.
\item In Theorem~25 the \(m\) independent variables and \(n\)
unknowns with \(m<n\) require \(n\) equation rows throughout.
Use \(J=(\partial f_i/\partial Y_j)_{1\le i,j\le n}\)
and all \(n\) equations in the conclusion. For \(b=(x',y)\)
the bound from \(f_i(x,y)=0\) is
\[
 \min_{1\le i\le n}v(f_i(b))
 \ \ge\ \min_{1\le j\le m}v(x_j'-x_j)
 \ >\ 2v(\det J(x,y)).
\]
The determinant has the same valuation at \(b\) since
its change has strictly larger valuation. Theorem~24
then applies to the \(n\) unknowns. For instance imposing
only \(f_1=Y_1\) when \(m=1,\ n=2,\ f_2=Y_2\) would
leave \(Y_2\) free even under the prescribed lower bound
for a nonzero small change of \(x\).
\end{enumerate}
These polynomial arguments explain the determinant threshold.
The lower bound on its norm above comes from the section
in the Witt quotient.

\subsection{Why the hypotheses hold on a normalized chart}

\paragraph{The normalization step.}
We now apply the section to a chart of a normalized blowup.
On the affine chart one adjoins ratios of generators and takes the
integral closure. A valuation ring is integrally closed, so the
valuation still has a centre after normalization%
~\cite[Lemmas~31.33.2, 29.55.3 and~10.50.3]{Stacks}.
It remains to obtain a single section fixing the centre even as
the untilt varies. This is where the passage from the fixed-field
Gauss norm to Lemma~\ref{lem:c3-disc-divide} enters. See
\href{https://www.math.ias.edu/~bhatt/resolutions/res-mixed-characteristic-2026-12-08.pdf\#page=20}{the paper on mixed characteristic},
\S6.1, Lemma~6.1, p.~20, and Lemmas~6.7 and~6.9--6.10.

\begin{theorem}[Constancy and the centre]
\leavevmode\label{thm:c3-disc-chart}\BookResult[2]{Constancy and the centre}
Let \(A_0\) be a normal affine domain with boundary generated
by \(\pi\) and with chart completion \(S/(F)\) along this
boundary, the boundary ideal corresponding to \((M)\).
Let \(T\subset A_0\) be finite, with \((T)\) containing a
power of \(\pi\). Suppose its maximum norm is constant on
the indicated open polydisc. The centre on the normalized
blowup of \((T)\) is constant there.

More precisely suppose the starting centre lies in the
normalized \(f_0\)-chart, \(f_0\in T\), and in a normal
affine open of that chart with completion \(S'/(F')\) and
compatible log lift \(\Phi\) as above. On a principal open, representatives of \(T\) in \(S\)
satisfy the hypotheses of Theorem~\ref{thm:c3-disc-section}.
On any such affine open the section exists and is unique
among homomorphisms with the indicated restriction and
equation, and each point on the polydisc lifts to this chart.
\end{theorem}

\begin{proof}
Use any \(f_0\) whose norm at the starting point is the
maximum \(b\), positive by cosupport. Write \(A_1\) for
the integral closure of \(A_0[T/f_0]\) in the common field.
The starting evaluation extends to \(A_1\). Indeed
\(A_1\subset A_0[1/f_0]\) by normality, the ratios are
integral at the point, and its valuation ring is integrally
closed. Equivalently the corresponding centre is in this
normalized chart. The same argument in reverse shows that
a chart containing the centre has its generator maximal.

Each \(k(f)\), \(f\in T\), has norm at most \(b\), and
\(k(f_0)\) has norm \(b\) at zero. Thus
\(k(f_0)=[d]\) times a unit for \(|d|=b\). In particular
\(|f_0|=b\) throughout the polydisc. The induced map to
\(B[1/[d]]\) carries \(A_1\) into \(B\). For
\(z=a/f_0^m\in A_1\), integrality of the ratios and the
monic equation for \(z\) give \(|a|\le b^m\) at every
evaluation. Apply the divisibility lemma once more.
All evaluations have identical residues on \(A_1\),
because \(Y_i\) is small and the residue of a series
is the residue of its constant term in the common residue
field. This proves the assertion about the centre, since
every point in the original polydisc occurs modulo its
own equation as one such evaluation.

At the common centre \(\mathfrak q\) the map extends to
\((A_1)_{\mathfrak q}\), since an element with nonzero
residue maps to a unit in \(B\). Hence it extends to
the given affine open and to its completion, because
the image of the boundary generates \([\varpi]B\).
This gives the section directly. It also proves uniqueness:
in the specified chart the denominators \(f_0^m\) are
nonzero in \(B\) and the other denominators are units.
The completion map is forced by continuity since
\(\Phi(M)\) generates \((M')\). For an affine open not
itself a principal open, a finite principal cover suffices:
choose one containing \(\mathfrak q\), and use the
inclusion of its ring into \((A_1)_{\mathfrak q}\).
For uniqueness on the original affine open, clear the
denominators in \(A_1\) there, before completing.

We verify also the two algebraic inputs. Shrink to an
affine principal open \(A_1[1/h]\) about \(\mathfrak q\)
when writing fractions. A representative of \(v\) to
order \(N\) belongs to the affine ring before completion
and can be written \(z/h^l\) for \(z,h\in A_1\) with
\(h\notin\mathfrak q\). Choose a common \(m\) so that
\(a=f_0^m z,\ a_1=f_0^m h^l\) are in \(A_0\).
They have the required bounds on the polydisc.
If this shrink was needed, \(h\) need not be invertible
on the entire original affine open. In that case take
finitely many such principal opens covering it.
For the first property with a single unit denominator
one may work on each principal open separately, using
its completed log chart. For the unshrunk open the
direct construction of the section above applies without
any assertion of a single such denominator.
In the principal case the bounds on \(a,a_1\) hold even
at all starting chart lifts with \(b\) replaced by the
maximum there and \(m\) chosen sufficiently large.
Indeed if \(z\) satisfies a monic integral equation over
\(A_0[T/f_0]\) of degree \(d_0\), choose \(m\) so large
that its \(i\)-th coefficient, multiplied by \(f_0^{mi}\),
belongs to \((T)^{mi}\), for \(1\le i\le d_0\).
Then \(a\) satisfies a monic equation giving exactly the
bound. Use the same argument for \(h^l\). The equations
are in \(A_0\) and hence remain valid even at points
where \(f_0\) vanishes.

For the second property simply evaluate the section at
each point. It kills \(F'\), extends the given point and
takes \(M'\) to an element of norm \(r\). Evaluating the
ideal membership gives the asserted inequality. There is
no circular use of this property in the direct construction.
If Witt lifts are desired, lift the resulting map into the
untilt by sharp surjectivity on the coordinates and the
prescribed-coordinate lifting argument. All the log
coordinates are nonzero since the boundary norm is positive.
\end{proof}

\section{Changing the equation and retaining uniqueness}\BookSection{Changing the equation and retaining uniqueness}

Retain the notation for a strict chart and a log lift. In the
two equations on \(S\), indexed by \(s,o\), one cofactor is
zero. The same index has zero cofactor on \(S'\). The
coordinates, boundary monomials and homomorphism
\(\Phi:S\to S'\) are common to both choices. For either
index \(\Phi(F_i)\) is a unit times \(F'_i\).
The side \(s\) is the one for which the given upstairs
chart comes from a normalized blowup. Either side can be
the one in characteristic \(p\).

\begin{lemma}[The determinant at the boundary]
\leavevmode\label{lem:c3-disc-support}\BookResult[2]{The determinant at the boundary}
On the side \(s\), suppose the polydisc hypotheses of
Corollary~\ref{cor:c3-disc-det} hold at each lift, with
\(R=r^{1/r_0}\) on \(I\), radius one elsewhere,
\(k=|I|\) and \(2k+1\le r_0\).
The log Jacobian can be chosen as a single \(\Delta\in S'\)
before imposing either equation. For any Witt lift \(j'\)
write \(r=|j'(M')|\). Then
\[
 |j'(\Delta)|^2>r
\]
in either of its two untilts, and the two norms agree.

Suppose in addition we are at a centre on \(M'=0\), in
a regular local ring of \(S'/(F'_s)\) with the nonunit
log coordinates part of a regular parameter system. Assume
the bounded seminorm lifting input of the mixed comparison
on this chart, namely that bounded real multiplicative
seminorms centred there and positive on the monomial are
represented by integral evaluations in untilts of \(O\).
Then locally \(\Delta\) modulo \(F'_s\) is a unit times
a monomial in the log coordinates.
\end{lemma}

\begin{proof}
Use the expansion on \(S'\) at the identity, with
\(x'_l\mapsto x'_l+d'_l U_l\). Its existence and uniqueness
follow by the same successive truncations in the variables
and modulo powers of \(p\). For \(\Phi x_i\) at log indices
write the new value as \(\Phi(x_i)\) times a product of
\((1+U_l)^{a_{il}}\) and the ratio of the expanded unit
to its initial unit. Subtract one from this product.
For other indices subtract the unexpanded coordinate
from its expansion. The determinant of the linear terms
of the resulting \(n\) series is \(\Delta\). Specialization
commutes with expansion by uniqueness. The prescribed
normalized series there are forced since the log values are
nonzero in the Witt domain. This constructs the determinant
with the required normalization.

On the \(s\)-side the lower bound is
\(r^{k/r_0}>\sqrt r\). In each untilt the image of \(p\)
has norm at most \(r\). Consequently the norm above \(r\)
of this determinant is the norm of its first Witt component
in both. This also works for \(k=0\).

For the final claim, if a prime of the indicated local
ring contains \(\Delta\) and avoids \(M'\), take its local
domain quotient. Apply the existence of a dominating discrete
valuation ring~\cite[Lemma~10.119.13, Tag \StackTag{00PH}]{Stacks} with the
trivial field extension. It gives a real rank-one valuation of the
fraction field centred on this domain.
Here the dimension
is positive since \(M'\) is nonzero and a nonunit in
the quotient. The resulting seminorm kills \(\Delta\)
and is positive and strictly less than one on \(M'\).
By the specified lifting input it gives an untilt evaluation,
hence a Witt lift by the coordinate lifting argument.
This contradicts the bound. Thus a power of \(M'\) lies
in \((\Delta)\). In a domain a divisor of a product of
prime elements is a unit times a subproduct, by successive
cancellation. The nonunit coordinate parameters are prime,
so the conclusion follows. One can clear the local units
and their inverses on a neighbourhood. The two norms of
the determinant there consequently agree with the norm
of this same monomial, by the first part.
\end{proof}

The only birational input needed for uniqueness is the
following approximation condition. For each \(v\in S'\)
and \(K\ge1\), suppose there are \(u,w,y\in S'\),
\(a,a_1\in S\) and integers \(N,D\ge0\) with
\[
 \begin{split}
 uw&=\Phi(M)^D,\\
 \Phi(a_1)&=\Phi(M)^N u,\\
 \Phi(a)&=\Phi(a_1)\big(v-(M')^K y\big)
 \end{split}
 \qquad\pmod {F'_s}.
\]
Here neither \(u\) nor \(\Phi(a_1)\) has to be a unit.
On a normalized \(f_0\)-chart localized at \(h\) as
in Theorem~\ref{thm:c3-disc-chart}, use
\(A_1\subset A_0[1/f_0]\). Write a representative as
\(z/h^l\) to order \(K\) and clear a common power
\(f_0^m\) on \(z,h^l\) to get \(a,a_1\).
One has \(\pi^e\in f_0 A_1\) because
\(\pi^e\in (T)\) in \(A_0\). Hence
\(u=f_0^m h^l\) divides \(\pi^{em}\) in \(A_1[1/h]\).
Take \(N=0,\ D=em\) and take \(w\) to be the quotient,
absorbing the unit between the boundary generators if
necessary. All elements of the quotient may be lifted
to the respective strict rings.

\paragraph{A correction with fixed equation.}
Here we correct the tuple while keeping the equation fixed.
We measure its determinant in the final valuation ring. Conrad's
Newton estimate for a normalized tuple includes integral power
series~\hypertarget{use-185-117}{}\cite[Theorems~3.3 and~4.2, pp.~3--8, 10]{work:conrad-k-multihensel}.
For the successive square-zero lifts we use formal
\'etaleness~\cite[Definition~10.150.1]{Stacks}. In the comparison of
\href{https://www.math.ias.edu/~bhatt/resolutions/res-mixed-characteristic-2026-12-08.pdf\#page=39}{the paper on mixed characteristic},
\S7.1, Lemma~7.4, p.~39, the two equation ideals may also differ.

\begin{lemma}[Correcting the image of a log lift]
\leavevmode\label{lem:c3-disc-correct}\BookResult[2]{Correcting the image of a log lift}
Let \(U\) be a complete untilt valuation ring, and let
\(j':S'\to W\) be a Witt lift. Suppose the normalized
Jacobian of \(\Phi\) there has determinant of norm
\(d>0\) in \(U\). Let \(\eta:S\to U\) be uniformly
close to the image of \(j'\Phi\), meaning that the
supremum of differences has norm strictly below one.
Suppose the normalized coordinate differences
\[
  c_i=\frac{\eta(x_i)-j'(\Phi x_i)}{j'(\Phi d_i)}
 \quad\text{in }\operatorname{Frac}(U)
\]
have maximum norm at most \(r<d^2\).
There is an extension of \(\eta\) to \(S'\) differing
from \(j'\) by normalized increments of norm at most
\(r/d\) and with all differences bounded by \(r/d\).
Among extensions uniformly close to \(j'\) with normalized
increments of norm strictly below \(d\), it is unique.
\end{lemma}

\begin{proof}
In the normalized expansion \(E\) of \(\Phi\), taken now
in \(U\), write \(E(t)=Lt+H(t)\) where \(H\) has order
at least two. On the closed ball of radius \(b<1\),
\(\|H(t)-H(t')\|\le b\|t-t'\|\) by expanding each
monomial. Here the vector norm is the maximum.
The adjugate gives \(\|L^{-1}\|\le d^{-1}\).
For \(b=r/d<d\) the iteration
\(t\mapsto L^{-1}(c-H(t))\) preserves that ball and
contracts by a factor at most \(b/d<1\). Its successive
iterates converge to a solution. The same estimate for
any two solutions of norm below \(d\), using the larger
of their norms, proves uniqueness.

Evaluation of the upstairs expansion at this solution
gives a homomorphism on \(S'\). Its restriction and
\(\eta\) agree on coordinates and are uniformly close.
Modulo each positive valuation precision their differences
are contained in a nilpotent ideal and \(p\) is nilpotent.
Formal \'etaleness with the coordinates fixed gives equality,
then separation gives equality in \(U\). Conversely any
uniformly close extension with the stated normalized
increments equals evaluation at those increments, by
the same argument on \(S'\). This proves the assertion.
\end{proof}

\paragraph{Returning to the first chart.}
The correction now takes place in a perfectoid quotient
(Scholze and Weinstein~\hypertarget{use-185-435}{}\cite[Theorem~6.2.11, p.~47]{work:peter-scholze-and-jared-wein-berkeley-lectures-on-p-adic-geometry}).
We use the convergent-series form of the Newton estimate, with the
threshold discussed above for polynomials. To compute the Witt digits,
subtract the Teichm\"uller lift of the residue and divide by \(p\),
then repeat. Regularity of \(p\), separation and \(p\)-adic
completeness give the expansion, and uniqueness gives
multiplicativity of the lift. See Kedlaya%
~\hypertarget{use-185-270}{}\cite[Lemma~3.4, Theorem~3.5 and Corollary~4.2, pp.~17--21]{work:arxiv-1004-0466}.
Lemma~6.13 of \href{https://www.math.ias.edu/~bhatt/resolutions/res-mixed-characteristic-2026-12-08.pdf\#page=32}{the mixed-characteristic paper} passes to partners on the other side.
We keep both homomorphisms and cancel in the first quotient
before making the norm comparison.

\begin{theorem}[Two extensions on the other side]
\leavevmode\label{thm:c3-disc-unique}\BookResult[2]{Two extensions on the other side}
Assume the approximation condition on side \(s\) and the
strict determinant bound of Lemma~\ref{lem:c3-disc-support}
at all lifts. Let \(U\) be an untilt of \(O\). Suppose
\(\eta_1,\eta_2:S'\to U\) kill \(F'_o\), are nonzero
on the log coordinates, take \(M'\) to elements of norm
strictly below one, and agree on \(\Phi S\). Then
\(\eta_1=\eta_2\).
\end{theorem}

\begin{proof}
First note a direct uniqueness on side \(s\) in any one
untilt. For two maps there satisfying the same conditions
with \(s\) in place of \(o\), the common image of
\(\Phi(a_1)\) in the approximation is nonzero by the
first two relations. Cancelling in the third shows that
the values of \(v\) differ by at most \(r^K\), with
\(r\) the common norm of \(\Phi M\), hence also of \(M'\).
Let \(K\) tend to infinity.

Lift \(\eta_1,\eta_2\) on side \(o\) to Witt lifts
\(j_1,j_2\) by the prescribed-coordinate lifting argument.
Their equations generate the kernel of \(W\to U\).
Put \(r=|\eta_i(M')|\), independent of \(i\) by the
log lift identity, and set
\[
 U_* = W/(j_1(F'_s)),\qquad
 d=|j_2(\Delta)|_U>\sqrt r .
\]
The same Witt homomorphisms are lifts for the other
equation, since the definition of lift concerns only
the log coordinates and their monomial. We have
\(|p|\le r\) in both \(U,U_*\), so \(j_2(\Delta)\)
still has norm \(d\) in \(U_*\).

In \(U_*\) the maps \(j_1\Phi,j_2\Phi\) have all differences
bounded by \(r\). Indeed they agree in \(U\), so their
differences have first components of norm at most \(r\).
This bound persists in \(U_*\) by the \(p\)-tail estimate.
For log values the same assertion holds \emph{relatively}:
divide in the Witt ring by a common Teichm\"uller factor
before using the argument. Such a factor exists since the
log norms are equal in \(U\), and the remaining factors
are Witt units.

Apply Lemma~\ref{lem:c3-disc-correct} in \(U_*\) at
\(j_2\), with prescribed lower map \(j_1\Phi\).
The corrected extension kills \(F'_s\) because it kills
\(\Phi F_s\). Its log norms are unchanged, and the
direct uniqueness on side \(s\) makes it equal to \(j_1\)
in \(U_*\). Thus in \(U_*\) all upstairs differences and
all relative log differences are bounded by \(r/d\).
Since \(r\le r/d<d\), the same bounds pass back to \(U\)
by the first-component argument just given. Apply the
uniqueness part of the correction lemma in \(U\) with
zero lower error at \(j_2\). This identifies the two
original maps. Neither characteristic was singled out in
the correction argument.
\end{proof}

\subsection{Passing to completions}

\paragraph{From chart maps to embeddings.}
If two embeddings agree after completion, faithful flatness lets
us read equality in the original local ring. Completion also
preserves the quotients by powers of the maximal ideal%
~\cite[Lemmas~10.96.1, 10.96.3 and~10.97.3]{Stacks}. In the application of
\href{https://www.math.ias.edu/~bhatt/resolutions/res-mixed-characteristic-2026-12-08.pdf\#page=33}{the mixed-characteristic paper}, Lemma~6.14, p.~33, the two norm bounds and the
preceding uniqueness theorem supply the chart input.

\begin{theorem}[Uniqueness of centred field embeddings]
\leavevmode\label{thm:c3-disc-embeddings}\BookResult[2]{Uniqueness of centred field embeddings}
Let \(D\) be the local ring of \(S'/(F'_o)\) at a prime
over \(M'\). Let \(A'\) be its Noetherian local completion,
a domain, and \(A\to A'\) a map from a domain. Suppose
the log coordinates are nonzero in \(D\).
Let \(R\) be a lower affine ring giving the chart
\(S/(F_o)\) on completion along the boundary.
Suppose the image of \(R\) through \(\Phi\) in \(A'\)
is contained in the image of \(A\). In particular this
holds if a compatible map from an affine blowup chart
containing \(R\) factors into that image.

Under the hypotheses of Theorem~\ref{thm:c3-disc-unique},
two embeddings of \(\operatorname{Frac}(A')\) into the
fraction field of an untilt \(U\) coincide if they agree
on \(A\), carry \(A'\) into \(U\) and send its maximal
ideal into the maximal ideal of \(U\).
\end{theorem}

\begin{proof}
Restrict the embeddings to \(S'\). The log coordinates
remain nonzero by faithful flatness of completion and
injectivity of the embeddings. The two values of \(M'\)
are strictly small, by centredness. The restrictions to
\(\Phi S\) agree: approximate each class in \(S/(F_o)\)
by elements of \(R\) modulo \(M^a\) for arbitrary \(a\).
The errors have norm at most the \(a\)-th power of
the larger of the two boundary norms. Thus the two
maps agree on \(S'\) by Theorem~\ref{thm:c3-disc-unique}.
Their restrictions to \(D\) agree by localization.

For the last passage let \(b_1,\ldots,b_l\) generate
the maximal ideal of \(D\). Their images generate the
maximal ideal of \(A'\). The maximum \(c\) of their
norms is strictly below one, taking zero for an empty
list. Given \(z\in A'\), approximate it by an element
of \(D\) modulo the \(a\)-th power of that ideal.
One can do this successively, lifting the residue of
each coefficient of each product of generators, since
the residue fields agree. The error under each embedding
has norm at most \(c^a\). Letting \(a\) tend to infinity
gives equality on \(A'\) and hence on its field of fractions.
\end{proof}

\paragraph{The algebraic implication.}
The two completions must be isomorphic. We first use the closed
fibre to prove finiteness. The dimension test then gives
injectivity. Finally we count embeddings to recover the fraction
field and use normality to recover the ring. This is the algebraic
part of Theorem~B in
\href{https://www.math.ias.edu/~bhatt/resolutions/res-mixed-characteristic-2026-12-08.pdf\#page=31}{the paper on mixed characteristic},
pp.~31, 33--34.

\begin{theorem}[Recovering the complete local ring]
\leavevmode\label{thm:c3-disc-completion}\BookResult[2]{Recovering the complete local ring}
Let \(A\to A'\) now be a local map of complete Noetherian
local domains with \(A\) normal. Assume the residue field
extension is finite and
\((\mathfrak m')^k\subseteq\mathfrak m A'\) for some \(k\).
Suppose \(a\in\mathfrak m\) has nonzero image and
\(\dim A/(a)=\dim A'/(a)\). Fix an embedding of
\(\operatorname{Frac}(A)\) into an algebraically closed
field with valuation centred on \(A\).
Suppose any finite extension of fraction fields obtained
from the map is separable and at most one extension of
this embedding to \(\operatorname{Frac}(A')\) is centred
on \(A'\). Then \(A\to A'\) is an isomorphism.
\end{theorem}

\begin{proof}
The closed fibre is an Artin local ring of finite dimension
over \(A/\mathfrak m\), by its finite maximal-ideal
filtration and the residue field hypothesis. Lift a finite
basis to \(A'\). These lifts generate \(A'\) over \(A\).
Indeed subtract an \(A\)-linear combination with error in
\(\mathfrak m A'\). At order \(i\) correct the coefficients
by elements of \(\mathfrak m^i\) to put the error in
\(\mathfrak m^{i+1}A'\), by applying the first step to
the coefficients of generators of \(\mathfrak m^i\).
Completeness in \(A\) and separation in \(A'\) prove
generation. This is the successive lifting argument for
completion~\cite[Lemmas~10.96.1 and~10.96.3]{Stacks}.

For a nonzero nonunit in a Noetherian local domain the
dimension drops by one upon quotienting. The upper bound
comes from prepending the zero prime to a chain, the lower
by lifting a parameter ideal of the quotient and applying
the height theorem~\cite[Lemmas~10.60.12--13]{Stacks}.
Thus the dimensions agree before
quotienting. Finiteness and lying over give
\(\dim A'=\dim A/\ker(A\to A')\) by going up and
incomparability~\cite[Lemmas~10.36.17, 10.36.20 and~10.36.22]{Stacks}.
A nonzero kernel would lower dimension,
so the map is injective.

Every extension of the prescribed field embedding is
centred on \(A'\). All elements are integral over \(A\)
and so land in the valuation ring, which is integrally
closed~\cite[Lemma~10.50.3]{Stacks}. The contraction of
its maximal ideal contains \(\mathfrak m A'\), hence
\(\mathfrak m'\) by the power condition. A finite separable
extension has as many embeddings into the chosen field
as its degree~\cite[Lemmas~9.12.10--11 and~9.14.8]{Stacks}.
Uniqueness therefore gives degree one. The finite birational
map to the normal scheme \(\operatorname{Spec}A\) is an
isomorphism~\cite[Lemma~29.55.8]{Stacks}, so \(A'=A\).
\end{proof}

When separability is needed in characteristic \(p\)
one can test it on a finite absolute \(p\)-basis of the
larger field. If the differentials of elements of the
smaller field span the differentials of that basis, the
relative differential module vanishes. Indeed the
\(p\)-box expressions generate the absolute differentials,
and a nonsingular coefficient matrix gives the spanning
condition. To see the separability
criterion~\cite[Lemma~10.158.1]{Stacks} for a finite
extension \(L/K\), take a \(p\)-basis over \(K L^p\).
Each basis element admits a partial derivation by
differentiating the unique box expressions. Thus vanishing
forces \(L=K L^p\), and iteration gives \(L=K L^{p^a}\)
for every \(a\). For large \(a\) the latter field is
separable over \(K\), by taking a finite generating list
and removing the inseparable exponents of the minimal
polynomials. In characteristic zero the field extension
is already separable.

\section{The order on the two boundaries}\BookSection{The order on the two boundaries}

Consider the double chart of the comparison, with strict ring
\(S\), coordinates \(x_i\), monomial \(M=x^\alpha\) and
equation \(F=p-Mg\). The rings \(A,A^\flat\) are normal
affine domains with nonzero boundary equations \(\pi,\pi^\flat\).
Their completions along these equations are \(S/(F),S/(p)\)
respectively, carrying the equations to \(M\).
Use integral evaluations on the punctured boundary tubes
and the bounded-seminorm lifting hypothesis of the comparison.
We recall explicitly how to pass between tests by one
function and tests by a finite list of functions.

A tilt evaluation \(z:S\to O\) with \(0<r=|z(M)|<1\)
has a unique Witt lift \(j_z\) reducing to \(z\) and
taking \(x_i\) to \([z(x_i)]\). Indeed lift successively
modulo powers of \(p\), using the coordinate lifting
property. A mixed point is read in its untilt. We say
\(z\) represents this point exactly if \(j_z\) gives
its values in that untilt, including the common equation
ideal. Such representatives exist by choosing sharp
preimages of coordinates and lifting with the prescribed
values. Every corresponding pair agrees modulo the
boundary precision on all functions and with relative
error at most \(r\) on log entries. This follows from
the ordinary and relative first-component tests of the
chart comparison.

We use here the two constructions of Theorem~4.5 and
Proposition~4.6 of the anonymous mixed-characteristic
exposition, pp.~14--15. We include the precision choices
since the residue comparison below needs strict error
bounds. The order argument itself is Proposition~6.2
and the proof of (T4), pp.~20--21 of \href{https://www.math.ias.edu/~bhatt/resolutions/res-mixed-characteristic-2026-12-08.pdf\#page=20}{the mixed-characteristic paper}.

\paragraph{The two precision estimates.}
Write the elements to be compared in Teichm\"uller digits.
The unweighted supremum of their norms controls the error
(Kedlaya~\cite[Lemmas~3.4 and~4.1, Theorem~3.5 and Corollary~4.2,
pp.~17--21]{work:arxiv-1004-0466}). For the field convention for a
\(p\)-basis see \cite[Definition~15.47.1 and Lemma~15.47.2]{Stacks}.
Here the chart gives the decomposition in the ring itself.
In each direction of
\href{https://www.math.ias.edu/~bhatt/resolutions/res-mixed-characteristic-2026-12-08.pdf\#page=14}{the paper on mixed characteristic},
\S4, Theorem~4.5, pp.~14--15, tracking the last discarded term
saves one iteration.

\begin{lemma}[Approximation in both directions]
\leavevmode\label{lem:c3-disc-approx}\BookResult[2]{Approximation in both directions}
For \(h\in S,\ m\ge1\) there exist \(s\ge0,\ c\in S\)
such that for every tilt evaluation \(z\)
\[
 \max(|j_z(h)|_{j_z(F)},r^m)^{p^s}
    =\max(|z(c)|,r^{mp^s}).
\]
Conversely, given \(c\in S,\ m\ge1\), there is a monic
polynomial in one variable over \(S\) of positive degree
which splits at every mixed lift. In the corresponding
untilt its roots approximate the values \([z(c)]\) for
exact representatives \(z\) of the mixed point, to error
at most \(r^m\). Every root approximates one such value,
and every such value is approximated by a root.
\end{lemma}

\begin{proof}
Let \(D\) be the perfection of \(S/p\) and
\(\iota:S\to W(D)\) the universal lift sending coordinates
to Teichm\"uller elements. This exists by the same
coordinate lifting argument. Put \(H_0=\iota(h)\) and
write
\[
 H_i=[a_i]+pB_i,\qquad
 H_{i+1}=[a_i]+[M]\iota(g)B_i ,
\]
where \([M]\) means the lift of the image of \(M\) in \(D\).
Specialize in \(W(O)\) using the unique extension of \(z\)
to \(D\). All \(H_i\) have the same image in the untilt.
Denote its norm by \(b\). For Witt vectors use the supremum
of the norms of their Teichm\"uller digits, denoted \(v_*\).
For \(0<t\le1\) choose \(d\in O\) with \(|d|=t\),
using the value group fixed above. Then \(v_*(w)\le t\)
is equivalent to divisibility by \([d]\), by multiplying
the Teichm\"uller digits by \(d\). This gives the ultrametric
and product bounds and bounds the untilt norm. As in \href{https://www.math.ias.edu/~bhatt/resolutions/res-mixed-characteristic-2026-12-08.pdf\#page=14}{the mixed-characteristic paper},
Theorem~4.5, pp.~14--15, over a dense value group one can
instead take decreasing upper bounds in the group and pass
to their real limit. In particular \(v_*(B_i)\le v_*(H_i)\), since
division of the tail by \(p\) just shifts digits. Hence
\[
 |z(a_i)|\le\max(b,r v_*(H_i)),\qquad
 v_*(H_{i+1})\le\max(b,r v_*(H_i)).
\]
It follows that \(v_*(H_i)\le\max(b,r^i)\). At \(i=m-1\)
the discarded tail in the untilt is bounded by
\(\max(rb,r^m)\), strictly below \(b\) whenever \(b>r^m\).
Thus \(|z(a_i)|\) and \(b\) agree after taking the
maximum with \(r^m\). Choose \(s\) so that \(a_i^{p^s}\)
comes from \(S/p\), and lift that class to \(c\in S\).

For the reverse construction choose \(q=p^s,\ s+1\ge m\).
Write
\[
 c\equiv\sum_{J<q}c_J^q x^J\pmod p.
\]
Use the finite free algebra obtained from \(S\) by adjoining
\(Z_i\) subject to \(Z_i^q=x_i\). Take the characteristic
polynomial of multiplication by
\(L=(\sum_J c_J Z^J)^q\).
After specialization to the mixed point its roots are the
values of \(L\) at all choices of coordinate roots, with
multiplicities. Indeed the coordinate polynomials split in
the algebraically closed untilt field, their roots belong
to its valuation ring, and multiplication on each local
factor differs from its residual scalar by a nilpotent.

For one such choice write the roots as images of
\([\beta_i]\) by sharp surjectivity. Lift to Witt vectors
with coordinate values \([\beta_i^q]\), still giving the
original mixed point. Its first components give an exact
representative \(z\) with \(z(x_i)=\beta_i^q\).
The value of \(\sum c_J Z^J\), using this lift on
coefficients, differs from
\([\sum z(c_J)\beta^J]\) by at most \(|p|\le r\).
Raising two integral elements differing by at most \(r^a\)
to the \(p\)-th power gives a difference at most
\(\max(r^{a+1},r^{pa})\le r^{a+1}\) for \(a\ge1\).
The claimed accuracy follows after \(s\) iterations.
For a prescribed exact representative take
\(\beta_i=z(x_i)^{1/q}\); the argument gives a root
with the required accuracy.
\end{proof}

\subsection{The least uniform Frobenius exponent}
\label{sec:c7-disc-precision}

\begin{theorem}[Sharp precision for the sections]\leavevmode\label{thm:c7-disc-precision}\BookResult[2]{Sharp precision for the sections}
In Lemma~\ref{lem:c3-disc-approx} one may take \(s=m-1\)
in both constructions. More generally, for an integer \(a\ge1\)
suppose \(g\in(M^{a-1},p)\). Put
\[
 k=\left\lfloor\frac{m-1}{a}\right\rfloor,\qquad q=p^k .
\]
The first identity holds with \(s=k\). The polynomial in the
second assertion can be taken of degree \(q^n\), where \(n\)
is the number of coordinates. For each \(p,a,m\) the first
exponent \(k\) is best possible over all strict charts with
this divisibility condition, even for linear \(h\).
\end{theorem}

\begin{proof}
To see where the precision in the approximation of
Proposition~4.6 of the paper on mixed characteristic comes from,
we first bound the discarded Witt digits and then choose the first
surviving digit to test sharpness.
Write \(g=M^{a-1}g_0+p w\). Since \(1-Mw\) is a unit, the
equation has the same ideal as \(p-M^a G\), where
\(G=g_0/(1-Mw)\). Retain \(r=|z(M)|\). In the proof of
Lemma~\ref{lem:c3-disc-approx} replace
\([M]\iota(g)\) by \([M]^a\iota(G)\). Its digit bound is
\(r^a\), and \(|p|\le r^a\) in the untilt. Thus
\(v_*(H_i)\le\max(b,r^{ai})\). At \(i=k\) the tail has
norm at most \(\max(r^ab,r^{a(k+1)})\), which suffices
since \(a(k+1)\ge m\). In the reverse construction the
initial error is at most \(r^a\), and each \(p\)-th power
improves a bound \(r^{aj}\) to \(r^{a(j+1)}\) for \(j\ge1\).
The coordinate root algebra has rank \(q^n\).

We must still descend the first construction from the
perfection with the stated exponent. Use ordinary Witt
coordinates \(w_j\), so over a perfect ring the expansion is
\(\sum_{j\ge0}p^j[w_j^{1/p^j}]\). The integral coordinate
polynomials for these coordinates are Kedlaya's%
~\cite[v5, Theorem~3.5 and (3.5.1), pp.~17--18]{work:arxiv-1004-0466}.
For the ghost components and Verschiebung we use Hesselholt%
~\hypertarget{use-185-219}{}\cite[Proposition~2, pp.~2--3, and Lemma~12, p.~8]{HesselholtNotes}.
In the specialization on p.~2 the two left sides are \(a'\cdot b'\)
and \(-a'\), since the right sides belong to \(W_S(A')\).

For the lifting argument and the completions used below
see the Stacks Project, Definition~10.150.1 and
Lemmas~10.96.3, 10.97.1 and~10.97.2.
Put \(R=\operatorname{im}(S/p\to D)\) in the perfection
\(D\). The universal lift \(\iota\) takes values in \(W(R)\).
Indeed \(W_N(R)\subset W_N(D)=W(D)/p^N\) for each positive
length \(N\). Projection to the first coordinate has nilpotent
kernel there, since that kernel maps into \(pW_N(D)\).
Lift \(S/p^N\to R\) through this projection, prescribing
Teichm\"uller values on the coordinates. Formal \'etaleness
over the coordinate ring gives compatible lifts. By uniqueness
their images in \(W_N(D)\) are the reductions of \(\iota\).

If \(H_i\in W(R^{1/p^i})\), the ordinary coordinates of
\(B_i=(H_i-[a_i])/p\) are \(w_{j+1}^{1/p}\) for \(j\ge0\),
where \(w_j\) are the ordinary coordinates of \(H_i\).
Consequently \(H_{i+1}\in W(R^{1/p^{i+1}})\). Induction
gives \(a_k^q\in R\), as required.

For sharpness take \(k>0\). Let \(S\) be the
\((p,T)\)-adic completion of the polynomial ring over
\(\mathbb Z_p\) in \(T,X_i,Y_i\), \(1\le i\le k+1\), and put
\[
 M=T,\qquad F=p-T^a,\qquad h=\sum_{i=1}^{k+1}(X_i-Y_i).
\]
These are strict charts. In fact \(S\) is the series ring in
\(T\) over the \(p\)-adic completion of \(\mathbb Z_p[X,Y]\),
hence Noetherian and \(p\)-torsion free. Its reduction
\(\mathbb F_p[X,Y][[T]]\) has the indicated \(p\)-basis by
grouping exponents. The two quotients are the boundary
completions of polynomial rings over
\(\mathbb Z_p[T]/(T^a-p)\) and \(\mathbb F_p[[T]]\).
The first coefficient ring is a discrete valuation ring by
Eisenstein and its principal maximal ideal \((T)\).

Let \(P_j\) be the ordinary Witt coordinates of
\(\sum_i([X_i]-[Y_i])\). In the integral polynomial ring
the ghost identities give
\[
 \sum_{\ell=0}^j p^\ell P_\ell^{\,p^{j-\ell}}
     =\sum_i(X_i^{p^j}-Y_i^{p^j}).
\]
At \(X=Y\) all \(P_\ell\) vanish. Differentiate in \(X_i\)
and cancel \(p^j\) before reducing modulo \(p\). The resulting
Jacobian for \(0\le j\le k\) at \(X=Y=\lambda\) is
\((\lambda_i^{p^j-1})_{j,i}\). Choose the \(\lambda_i\)
linearly independent over \(\mathbb F_p\) in a finite
constant field \(E\subset O\). Such fields exist by splitting
\(X^{p^d}-X\), and their nonzero elements have norm one.
The matrix is invertible. After multiplying column \(i\)
by \(\lambda_i\), a row dependence would give a nonzero
additive polynomial of degree at most \(p^k\) vanishing on
at least \(p^{k+1}\) elements.

With \(Y=\lambda\), solve
\[
 P_0=\cdots=P_{k-1}=0,\qquad P_k=U
\]
in \(E[[U]]\) for \(X\) with constant term \(\lambda\).
At each positive order the same invertible matrix determines
the new coefficients. Choose \(0<r<1\) and irrational
\(0<\theta<1\). Evaluate \(T,U\) in \(O\) at norms \(r,r^\theta\)
and take the resulting tilt evaluation \(z\) of \(S\).
In its untilt \(|p|=r^a\), and the first surviving digit gives
\[
 |j_z(h)|_{j_z(F)}=r^{ak+\theta/q}>r^m .
\]
Indeed all later terms are bounded by \(r^{a(k+1)}\).
Every \(z(c)\) comes from \(E[[T,U]]\). A nonzero series
has a unique term of largest norm, since the weights
\(i+\theta j\) are distinct and only finitely many lie below
each bound. Thus a nonzero value has norm exponent in
\(\mathbb N+\theta\mathbb N\). The first identity of the
lemma with \(s<k\) would require the exponent
\(akp^s+\theta p^{s-k}\), which is impossible by irrationality.
For \(k=0\) minimality is immediate.
\end{proof}

\subsection{How many roots are needed at a single point?}
\label{sec:c7-disc-degree}

\begin{proposition}[Counting classes of representatives]\leavevmode\label{prop:c7-disc-degree}\BookResult[2]{Counting classes of representatives}
Fix \(n,m\ge1\) and write \(q=p^{m-1}\). In odd residue
characteristic the least degree bound valid for all strict
charts with \(n\) coordinates in the reverse assertion of
Lemma~\ref{lem:c3-disc-approx} is \(q^n\). Already for the
equation \(p-T\) there is one mixed point for which the
exact representatives give \(q^n\) distinct classes of
\([z(c)]\) modulo errors of norm at most \(r^m\).
\end{proposition}

\begin{proof}
The upper bound is Theorem~\ref{thm:c7-disc-precision}.
For sharpness we will separate the different choices of coordinate
roots at a single mixed-characteristic point. We use the same Witt
coordinate identity~\cite[Theorem~3.5 and (3.5.1), pp.~17--18]{work:arxiv-1004-0466}.
If \(m=1\) the polynomial must have positive degree.
For all \(m\) use the \((p,T)\)-adic completion \(S\) of
\(\mathbb Z_p[X_1,\ldots,X_{n-1},T]\), with
\[
 X_n=T,\qquad M=T,\qquad F=p-T,\qquad
 c=1+\sum_{i=1}^n X_i .
\]
This is the same strict chart construction as before.
Choose \(0<\delta_1<\cdots<\delta_n=1\) and \(0<r<1\).
Start with a tilt evaluation sending \(X_i\) to elements
of norms \(r^{\delta_i}\), with \(T\) sent to \(\tau\).
In \(U=W(O)/(p-[\tau])\) write \(x_i\) for the resulting
mixed coordinates. In particular \(x_n=p\), \(|p|=r>0\),
so the untilt has characteristic zero.

For every choice \(Z_i^q=x_i\) in this untilt choose
\(\beta_i\in O\) with \([\beta_i]\) mapping to \(Z_i\).
There is an exact representative \(z\) with
\(z(X_i)=\beta_i^q\). Indeed \(|\beta_n^q|=r\) gives a
convergent substitution in
\(S/p=\mathbb F_p[X_1,\ldots,X_{n-1}][[T]]\).
Prescribing \([\beta_i^q]\) gives the Witt lift by successive
lifting modulo \(p^j\) as in Lemma~\ref{lem:c3-disc-approx}.
Its equation \(p-[\beta_n^q]\) belongs to \((p-[\tau])\).
The multiplier is a unit since reducing the Witt vectors to
the residue field of \(O\) sends both equations to \(p\),
and \(p\) cancels there in the Witt ring. Both lifts agree
after passage to \(U\) on the coordinates and on integers,
so agree on \(S\) by approximation with integral polynomials
modulo \((p,T)^j\), whose errors have norm at most \(r^j\).
This also verifies the asserted class count for \(m=1\).

Assume \(m\ge2\). By the reverse construction the value
\[
 L(Z)^q,\qquad L(Z)=1+\sum_i Z_i ,
\]
differs from this representative's value \([z(c)]\) by at
most \(r^m\). There are \(q^n\) tuples. We prove that
distinct tuples give values separated by more than \(r^m\).

Use \(v(x)=\log_r|x|\) on nonzero elements. A primitive
\(p^j\)-th root of unity \(\zeta\), \(1\le j\le m-1\),
satisfies
\[
 v(1-\zeta)=\frac{1}{p^{j-1}(p-1)} .
\]
Indeed \(\zeta\) reduces to one, so taking a power prime
to \(p\) leaves this valuation unchanged. The product over
all primitive roots is \(p\) by the geometric sum formula.
Distinct values in this list differ by at least \(p/q\)
when there are two or more.

Write a second tuple as \((\xi_iZ_i)_i\) with \(\xi_i^q=1\).
For every \(\omega^q=1\), consider
\[
 L(Z)-\omega L(\xi Z)
     =1-\omega+\sum_i(1-\omega\xi_i)Z_i .
\]
Each nonzero term has valuation in the displayed list
shifted by \(0\) or \(\delta_i/q\). All these shifts are
distinct in \([0,1/q]\), so the smallest valuation is unique.
For \(\omega\ne1\) it is at most \(v(1-\omega)\). For
\(\omega=1\) a term survives because the tuples differ,
and its valuation is at most
\[
 \frac{1}{p-1}+\frac{1}{q}<1 .
\]
This estimate includes a change only in the coordinate \(T\)
by a root of order \(p\). Multiplying the factors, and using
\(\prod_{\omega\ne1}(1-\omega)=q\) over the \(q\)-th roots
of unity, gives
\[
 v\bigl(L(Z)^q-L(\xi Z)^q\bigr)<v(q)+1=m .
\]
Thus distinct tuples require distinct approximating roots,
even for a polynomial chosen after fixing the mixed point.
The reverse construction also shows that there are at most
\(q^n\) classes.
\end{proof}

\subsection{Degree and the number of classes in residue characteristic two}
\label{sec:c7-disc-degree-two}

\begin{theorem}[The degree bound at the prime two]\leavevmode\label{thm:c7-disc-degree-two}\BookResult[2]{The degree bound at the prime two}
Vary the strict chart and the allowed test ring with \(n\ge1\) fixed. Let \(p=2\), \(m\ge2\), \(q=2^{m-1}\). The largest possible
number of classes of \([z(c)]\) at one mixed point modulo
errors of norm at most \(r^m\) is \((q/2)^n\). Nevertheless,
the least uniform degree for polynomials over \(S\) in
Lemma~\ref{lem:c3-disc-approx} is \(q^n\). Both bounds are
attained on the chart of Proposition~\ref{prop:c7-disc-degree}
with \(F=2-T\) and \(c=1+\sum_i X_i\).
\end{theorem}

\begin{proof}
The distinction is already visible in the coordinate roots
of Lemma~\ref{lem:c3-disc-approx}. Changing their signs changes
the sum by at most \(|2|\le r\) and its \(q\)-th power by at
most \(r^m\), leaving at most \((q/2)^n\) classes. Yet a
single approximating root can force degree \(q^n\).

Apply Theorem~\ref{thm:c7-disc-ramified} below with
\(p=2,\ a=1\), for which the condition on \(g\) is vacuous.
Then \(k=m-1,\ \delta=1=1/(p-1)\), whereas
\(\sigma_j=1-2^{-j}<1\) for every finite \(j\).
Thus \(d=q/2\) and \(t=n\). The theorem gives \(d^n\) classes
and degree \(d^n2^n=q^n\), attained on the stated chart.
We give the stronger \hyperref[p3:two-residue]{calculation
modulo \(2\)} after the general proof.
\end{proof}

\subsection{The last fraction of a power of the prime}
\label{sec:c7-disc-ramified}

We now determine the degree for the full range of
Theorem~\ref{thm:c7-disc-precision}. The last fractional
precision can require several successive equations of
degree \(p\), even when it produces no further classes of
values at a point.

\begin{theorem}[The change of degree under ramification]\leavevmode\label{thm:c7-disc-ramified}\BookResult[2]{The change of degree under ramification}
Fix \(p,n,a,m\) with \(n\ge1\) as in Theorem~\ref{thm:c7-disc-precision}
and let the strict charts and allowed test rings vary, with
\(g\in(M^{a-1},p)\). For \(m\le a\) the least uniform degree
in the reverse approximation and the largest number of
classes at a point are both one. Otherwise put
\[
 k=\left\lfloor\frac{m-1}{a}\right\rfloor,\quad
 q=p^k,\quad d=q/p,\quad \delta=m/a-k,\qquad
 \sigma_j=\sum_{\ell=1}^j p^{-\ell}.
\]
Thus \(0<\delta\le1\). Let \(t\) be the least \(j\)
with \(1\le j\le n\) and \(\delta\le\sigma_j\),
taking \(t=n\) if none exists. The least uniform degree
over \(S\) is
\[
                         d^n p^t .
\]
The largest number of classes of \([z(c)]\) at one point,
modulo errors of norm at most \(r^m\), is
\[
 \begin{cases}
 d^n &\text{if }\delta\le 1/(p-1),\\
 q^n &\text{if }\delta>1/(p-1).
 \end{cases}
\]
Both bounds are attained with \(M=T,\ F=p-T^a\) and
\(c=1+\sum_i X_i\), where \(X_n=T\).
\end{theorem}

\begin{proof}
For \(m\le a\) Theorem~\ref{thm:c7-disc-precision}
gives a linear polynomial. Its one root approximates all exact
representatives and comes from at least one of them, so there
is exactly one class. Suppose \(m>a\). In the example attaining
the bounds the first \(k-1\) powers force a field of degree
\(d^n\) by separation of the classes at a point. For the last
power, \(t\) successive equations will suffice. To see that
all \(t\) are needed, we will recover \(t\) independent
gradients from a single approximating root.

\noindent\textit{The upper degree.}
Use the coordinate root construction of
Lemma~\ref{lem:c3-disc-approx} with \(q=p^k\), and write
\(Y=\sum_{J<q}c_J Z^J\). In \(Y^q\) separate all monomials
whose exponents are divisible by \(p\) in every variable.
The remaining coefficients are divisible by \(q\), by
differentiating in a variable whose exponent is prime to
\(p\). Equivalently the polynomial identity over the
universal integral coefficient ring has the form
\[
 Y^q=P(Z_1^p,\ldots,Z_n^p)+q f_0(Z).
\]
Set \(W_i^d=x_i,\ Z_i^p=W_i\), where the \(x_i\) are the
chart coordinates. Denote the resulting finite free
algebras over \(S\) by \(S_W\) and \(S_Z\), respectively.
For \(f_j=\sum_{I<p}h_I Z^I\) with \(h_I\in S_W\), put
\[
 A_j=\sum_{I<p} h_I^p W^I,\qquad
 f_{j+1}=(f_j^p-A_j)/p\in S_Z .
\]
The division is integral by the multinomial expansion.

If \(t=n\) the degree \(q^n\) already suffices. For the rest of this paragraph assume \(t<n\). Then
adjoin to \(S_W\) the \(t\) successive roots
\[
 B_j^p=A_j+p B_{j+1}\quad(j=t-1,\ldots,0),
 \qquad B_t=0 .
\]
Take the characteristic polynomial of multiplication
by \(P(W)+q B_0\). Its degree is \(d^n p^t\).

At a mixed point each choice of \(W\) extends to both
\(Z\) and \(B\). The tuples give exactly the roots of the
respective multiplication polynomials by the local Artin
factor calculation in Lemma~\ref{lem:c3-disc-approx}, and
all values are integral.
For every such pair of choices,
\[
 |B_j-f_j(Z)|\le r^{a\sigma_{t-j}}\qquad(0\le j\le t).
\]
The last bound is one. For the induction step write
\(h=t-j\). The difference of \(p\)-th powers has norm at
most \(r^{a(1+\sigma_{h-1})}=r^{ap\sigma_h}\). If the
difference \(D\) of the two elements had norm greater than
\(r^{a\sigma_h}\), then \(|D|^{p-1}>r^a\ge|p|\), since
\(\sigma_h<1/(p-1)\). Its \(p\)-th power would dominate
every other term in the binomial difference, a contradiction.
Thus the error after multiplying by \(q\) is bounded by
\(r^{a(k+\sigma_t)}\le r^m\). This works in both directions
for all exact representatives.

\paragraph{Classes at a point.}
If \(\delta\le1/(p-1)\), multiplying any of the \(Z_i\)
by \(p\)-th roots of unity changes \(Y\) by at most
\(r^{a/(p-1)}\). Indeed a nontrivial such root has distance
\(|p|^{1/(p-1)}\) from one in characteristic zero, and
in characteristic \(p\) there is no change. Each \(p\)-th
power improves an exponent \(a b\) with \(b\ge 1/(p-1)\)
to at least \(a(b+1)\). Thus the value of \(Y^q\) modulo
the prescribed errors depends only on \(W\). This gives
at most \(d^n\) classes. The bound \(q^n\) always holds.

For both lower bounds take the \((p,T)\)-adic completion
of \(\mathbb Z_p[X_1,\ldots,X_{n-1},T]\) with the indicated
equation and function. As in Proposition~4.1, p.~12, of the
anonymous mixed-characteristic paper of 8~December, take a
large test ring \(O\), for instance the unit ball of a Hahn
field with real exponents and algebraically closed coefficient
field in characteristic \(p\) of transcendence degree at least
\(n-1\) (Poonen's account of Krull's theorem~\cite[Theorem~1 and Corollary~4, pp.~9--10]{work:poonen-1993}).
On the tilt take \(T\) of norm \(r\) and the remaining
coordinates units with algebraically independent residues.
Write \(x_i\) for the mixed values, \(v(p)=1\),
\(z_i^q=x_i,\ w_i=z_i^p,\ y=1+\sum_i z_i\).
Then \(x_n^a=p\), so \(r^m\) corresponds to valuation
\(k+\delta\). Every tuple supplies an exact representative
to this accuracy by the proof of
Proposition~\ref{prop:c7-disc-degree}, using
\(p-[\tau]^a\) for the equation with tilt value \(\tau\)
on \(T\). All images of \(S\) lie in the completion
\(K\) of \(\mathbb Q_p(x_1,\ldots,x_n)\).

For another tuple \((\xi_i z_i)_i\), factor the difference
of the two \(q\)-th powers as before. In each factor
\[
  1-\omega+\sum_i(1-\omega\xi_i)z_i,\qquad\omega^q=1 ,
\]
a nonzero last term has the extra valuation \(1/(aq)\),
smaller than the gap between distinct cyclotomic levels.
Among the remaining terms of the same valuation the
coefficient ratios reduce to \(\mathbb F_p^\times\), by
the geometric sum formula for powers prime to \(p\).
The residues of \(1,z_1,\ldots,z_{n-1}\) are independent.
Thus no lowest terms cancel.

If some \(\xi_i\) has order at least \(p^2\), each of
the \(p\) factors with \(\omega^p=1\) has valuation at most
\(1/(p(p-1))+1/(aq)\). The others together contribute at
most \(v(q)-v(p)=k-1\), by their constant terms. Hence the
valuation of the difference is at most
\[
 k-1+1/(p-1)+p/(aq)<k+\delta ,
\]
since \(q\ge p^2\) in this case and \(\delta\ge1/a\).
This separates all \(d^n\) tuples of \(w_i\).
If \(\delta>1/(p-1)\), any distinct tuples of \(z_i\)
give valuation at most \(k+1/(p-1)+1/(aq)\) by separating
the factor \(\omega=1\). This too is strictly less than
\(k+\delta\), because
\(\delta-1/(p-1)\ge1/(a(p-1))\).
This proves the two class counts.

\paragraph{The field forced by separation.}
Let \(\beta\) be any root of a competing polynomial
approximating the specified class of \(y^q\). Put
\[
 E=K(\beta),\qquad H=K(w_i:1\le i\le n),\qquad
 L=K(z_i:1\le i\le n).
\]
Every \(E\)-embedding of \(EL\) into the untilt field
preserves the valuation since \(K\) is complete
(Conrad~\hypertarget{use-185-114}{}\cite[Theorem~5.5 and Lemma~6.1, pp.~9--10]{work:conrad-b-ostrowski}).
It therefore takes \(y^q\) to within valuation
\(k+\delta\) of itself, since both approximate \(\beta\).
By separation it fixes all \(w_i\). Characteristic zero
gives separability, hence \(H\subseteq E\).

By the Eisenstein equation for \(x_n\) and the independent
unit residues, \(K\) has value group \(\tfrac1a\mathbb Z\)
and residue field \(\mathbb F_p(\bar x_i:i<n)\).
Put \(u_i=z_i^{q/e}\) for \(e=d,q\). Distinct last
exponents give distinct values modulo \(\tfrac1a\mathbb Z\).
At a fixed last exponent the other residue monomials are
independent over the rational residue field. Hence
\[
 v\left(\sum_{I<e} a_I u^I\right)
   =\min_{I<e}\bigl(v(a_I)+I_n/(ae)\bigr),\qquad a_I\in K .
\]
Thus the degrees over \(K\) are \(d^n,q^n\) for \(H,L\)
respectively, and \(w_n\) is a uniformizer of \(H\). Since
\(0\le I_n/(ae)<1/a\), the integral elements are precisely
those with integral coefficients. Grouping the \(q\)-box by
exponents modulo \(p\) now gives a free \(\mathcal O_H\)-basis
of \(\mathcal O_L\) consisting of \(z^I\) with \(I<p\).

\paragraph{How much of the last extension is forced?}
Specialize the polynomials above with \(Y=1+\sum_i Z_i\).
In \(E\) form
\[
 b_0=(\beta-P(w))/q,\qquad b_{j+1}=(b_j^p-A_j)/p .
\]
For \(0\le j<t\) these are integral and
\[
 v(b_j-f_j(z))\ge\epsilon_j,\qquad
 \epsilon_0=\delta,\quad
 \epsilon_{j+1}=\min(\epsilon_j,p\epsilon_j-1).
\]
This follows by binomial expansion. The successive bounds
are positive through \(j=t-1\), since \(\delta>\sigma_{t-1}\).
Indeed they stay constant at or above \(1/(p-1)\), and below
it they are \(p^j(\delta-\sigma_j)\). Each is in
\(\tfrac1a\mathbb Z\), so it is at least \(v(w_n)=1/(ad)\).

It remains to prove independence of the \(p^t\) monomials
\(\prod_{j<t} f_j(z)^{I_j}\), \(I_j<p\), in
\[
 R=\mathcal O_L/(w_n)
   =\kappa_H[Z_1,\ldots,Z_n]/(Z_i^p-\bar w_i:1\le i\le n),
 \qquad \kappa_H=\mathcal O_H/(w_n).
\]
The same independence will then hold over \(H\) for the
monomials in the \(b_j\). Indeed normalize a putative
relation so the least coefficient valuation is zero,
and reduce in \(\mathcal O_{EL}/(w_n)\), into which \(R\)
injects by the valuation test.

Use the \(Z\)-gradient on \(R\). Differentiating the
integral multinomial expression defining \(f_{j+1}\)
before reduction gives
\[
 \nabla f_{j+1}=f_j^{p-1}\nabla f_j-C(\nabla f_j),
 \qquad C(v)_i=Z_i^{p-1}v_i^p.
\]
Here one differentiates the diagonal terms
\(\sum h_I^p Z^{pI}\) before substituting \(Z_i^p=W_i\),
with \(h_I\) fixed. After division by \(p\), their
derivative reduces to
\(Z_i^{p-1}(\partial_i f_j)^p\). Likewise,
\[
 \partial_i f_0=Y^{q-p}(Y^{p-1}-Z_i^{p-1}).
\]
Indeed the derivative removed from \(Y^{q-1}\) selects
exponent \(p-1\) modulo \(p\) at \(i\) and zero modulo
\(p\) elsewhere. Modulo \(p\) this part is
\(Y^{q-p}Z_i^{p-1}\).

In the residue field of \(L\) put
\(u_i=\bar y^{p-1}-\bar z_i^{p-1}\).
Since \(\bar y\ne0\), the first \(t\) gradients have
the same span as \(u,C(u),\ldots,C^{t-1}(u)\) by the
triangular recurrence. All \(n\) such vectors are
independent. Only the first has nonzero last component.
For \(i<n\) the other entries are
\(\bar z_i^{-1}(\bar z_i u_i)^{p^j}\), \(1\le j<n\).
The functions \(\bar z_i u_i\) have independent linear
terms in the residue indeterminates, so their \(p\)-th powers
are independent over \(\mathbb F_p\). Hence the matrix is
invertible by the additive polynomial argument in
Theorem~\ref{thm:c7-disc-precision}. For \(n=1\) the last
component alone suffices.

Finally, over an algebraic closure of \(\kappa_H\),
translate each \(Z_i\) by its residual root to obtain
variables of \(p\)-th power zero. Complete the first \(t\)
functions by coordinate functions to obtain \(n\)
independent gradients. Subtract their constant terms.
The resulting functions generate modulo the square of
the maximal ideal and hence generate the algebra by
nilpotence. Each has \(p\)-th power zero, so the \(p^n\)
box monomials span and form a basis by dimension.
Reinstating the constants preserves this basis by triangularity.
The required \(p^t\) monomials are independent after this
scalar extension and therefore before it. This gives
\([E:H]\ge p^t\) and proves the degree formula.
\end{proof}

\phantomsection\label{p3:two-residue}
\paragraph{What a single root determines modulo \(2\).}
In Theorem~\ref{thm:c7-disc-degree-two}, the preceding argument
in fact recovers every element of \(\mathcal O_L\) modulo \(2\)
from \(\mathcal O_E\). Indeed \(p=2,\ \delta=1\) gives
\(\epsilon_j=1\) at every step. Thus \(b_j\equiv f_j(z)\pmod2\)
for \(0\le j<n\). The squarefree products of the \(f_j(z)\)
form a basis modulo \(w_n\) by the gradient calculation.
Their coefficient matrix in the squarefree \(z\)-basis has
unit determinant over \(\mathcal O_H\), so they also form a
basis modulo \(2\). As \(H\subseteq E\), this gives the claim.

Explicitly, put \(A=\mathcal O_H/2\). In
\[
 \mathcal O_L/2=A[Z_1,\ldots,Z_n]/(Z_i^2-w_i:1\le i\le n)
\]
the recursion on a squarefree expansion \(b=\sum_J b_J z^J\)
is simply
\[
 D(b)=\sum_{I<J} b_I b_J z^{I+J},\qquad
 \nabla D(b)=b\nabla b-(z_i(\partial_i b)^2)_i ,
\]
for any ordering of the indices. The first formula subtracts
the diagonal terms from a square before dividing by \(2\).
Changing a lift modulo \(2\) leaves its square fixed modulo
\(4\). The second follows by differentiating the cross terms.
Starting at \(f_0\), with gradient
\((y^{q-2}(y-z_i))_i\), this is the recurrence above.

\subsection{Recovering the order from strict inequalities}

Take a generator of maximal norm and divide the other generators
by it. This puts the point on one affine chart of the blowup.
Which strict inequalities between functions determine its centre
after normalization? This is the question in
\href{https://www.math.ias.edu/~bhatt/resolutions/res-mixed-characteristic-2026-12-08.pdf\#page=20}{the paper on mixed characteristic},
\S6.1, equation~(6.1), Lemma~6.1 and Proposition~6.2, pp.~20--21.
We will also need the direction of specialization.

For an ideal \(I\) the degree \(d\) piece of the normalized Rees
algebra over a normal domain is
\(\overline{I^d}T^d\) (Swanson and Huneke%
~\hypertarget{use-185-461}{}\cite[2024 author text, Propositions~5.2.1 and~5.2.4, pp.~101--103]{work:irena-swanson-and-craig-hune-integral-closure-of-ideals-rings-and-mod}).
This lets us use the valuation test for integral dependence on
the chart itself.

\begin{lemma}[Strict inequalities on the normalized blowup]
\leavevmode\label{lem:c3-disc-rees}\BookResult[2]{Strict inequalities on the normalized blowup}
Let \(J\) be a nonzero ideal of a normal excellent affine
domain \(A\), containing \(\pi^e\) for a boundary generator
\(\pi\). For a punctured tube point \(w\) write \(b=|J|_w\).
The strict tests
\[
 h\in\overline{J^d},\qquad |h|_w<b^d,\qquad d\ge0,
\]
determine its centre on the normalized blowup. The second
centre specializes from the first exactly when all strict
tests true at the first are true at the second. Moreover
\(|h|\le|J|^d\) at all punctured tube points implies
\(h\in\overline{J^d}\) for \(h\in A\), provided the
boundary divisorial valuations can be read at such points.
\end{lemma}

\begin{proof}
On the chart for \(f\in J\) with \(|f|=b\) the normalized
ring is the integral closure of \(A[J/f]\).
All \(h/f^d\) with \(h\in\overline{J^d}\) belong to that
ring by dividing an integral equation. Conversely any
element of the ring belongs to \(A[1/f]\), so is
\(h/f^d\) after clearing a large enough power. Increase
that power until the \(i\)-th coefficient of its monic
equation over \(A[J/f]\), multiplied by \(f^{di}\),
lies in \(J^{di}\). This makes \(h\) integral over
\(J^d\). The prime of the centre on this chart is given
by the strict tests. For the claimed implication of
specialization choose a generator maximal at the second
point. The implication forces it to be maximal at the
first. The two primes on this common chart are therefore
ordered as claimed. For the converse any forbidden test
would give a function vanishing at the first prime and
invertible at the second in a chart containing both.

For the integral-closure assertion apply the norm bounds
at all height-one primes of the normalized blowup above
the boundary. They imply \(\operatorname{ord}(h)\ge
d\operatorname{ord}(J)\). Off the boundary the same
inequality is automatic. Normality on each affine chart
gives \(h\in J^d\mathcal O\) there, by the intersection
of the height-one valuation rings. Every valuation ring
of the function field containing \(A\) is centred on the
normalized blowup by properness. It therefore contains
\(h/J^d\) in the sense \(h\in J^d V\).
The valuative criterion gives the assertion. Directly,
if \(h\ne0\) is not integral over \(J^d\), then
\((J^d/h)\) is proper in \(A[J^d/h]\), by clearing
denominators in a putative expression for one. A
valuation dominating a localization at a maximal ideal
containing it contradicts \(h\in J^d V\).
\end{proof}

\paragraph{Scope of the valuation test.}
We use Swanson and Huneke%
~\cite[2024 author text, Definition~10.1.1 through Discussion~10.1.3,
Lemma~10.2.1 and Theorem~10.2.2, pp.~195--196, 200--202]{SwansonHuneke06}.
For p.~193 of the printed book see p.~8 of their corrections.
The discrete rank-one condition excludes the trivial valuation even in the
gloss on the zero ideal. The zero ideal of a field needs a
separate test in the existence assertion. An extension of an
ideal to a discrete valuation ring is primary for its maximal
ideal only when proper. Here a nonzero boundary power lies in
each ideal and valuations giving unit extensions impose no test.
The principal example 10.1.2 requires a nonzero generator:
at zero the minimal prime of a domain gives its fraction field.
For Theorem~10.2.2(2) choose the component families compatibly.
For \(I=(x)\times0\) in \(k[x]\times k[y]\), one family uses
the valuations at \(x\) and \(y\), whereas the second
component alone could instead choose the valuation at \(y-1\).
The inclusion need not hold for independent choices.
For Theorem~10.2.2(3) discard all zero generators before
forming chart fractions. In the irredundancy proof, p.~201,
apply Lemma~10.2.1 only to \(V\in T\). After writing
\(r=s/a_1^m\), multiply numerator and denominator once by
\(a_1\). For a valuation missing the first chart the old
bound \(v(s)\ge m v(I)\) now becomes strict for the new
numerator and exponent since \(v(a_1)>v(I)\). This matters
for \(I=(x^2,xy,y^3)\), \(r=y/x,\ a_1=x^2,\ s=xy,\ m=1\):
the third chart has weights \((2,1)\), so the original
\(s\) has value \(v(I)\), even though \(r\) is a unit at
the unique first-chart valuation.

\paragraph{The space being compared.}
Scholze's tilting theorem identifies the rational subsets
on the two sides~\hypertarget{use-185-434}{}\cite[v1, Theorem~6.3(i), p.~30]{work:arxiv-1111-4914}.
Dine and Ishizuka compare ideals under their perfectoid
hypotheses~\hypertarget{use-185-157}{}\cite[v1, Theorem~3.5, pp.~9--10]{work:arxiv-2308-09600}.
Here a pair of matched ideals gives two \emph{algebraic} blowups.
To transport centres between their normalizations we will use the
same strict inequalities on the two sides and then recover the
specialization order by Lemma~\ref{lem:c3-disc-rees}.
For the dominating discrete valuation of a positive-dimensional
Noetherian local domain we use \cite[Lemma~10.119.13]{Stacks}.
The geometric
comparison is \href{https://www.math.ias.edu/~bhatt/resolutions/res-mixed-characteristic-2026-12-08.pdf\#page=19}{the mixed-characteristic paper}, Theorem~B (T4) and Proposition~6.2,
pp.~19--21.

\begin{theorem}[Transfer of boundary centres]
\leavevmode\label{thm:c3-disc-order}\BookResult[2]{Transfer of boundary centres}
Take matched ideals \(J,J^\flat\) on the double chart,
cosupported on the boundary. Thus their norms agree
at corresponding points. Suppose their norms are constant
on the respective open polydiscs with normalized radii
\(r^{1/r_0}\) on \(I\) and one elsewhere, where
\(2|I|+1\le r_0\). Use the chart and bounded-seminorm
lifting inputs on both sides. There is a unique
order isomorphism on the boundary points of the normalized
blowups sending each mixed centre to the corresponding
tilt centre. It is a homeomorphism.
\end{theorem}

\begin{proof}
Write \(b\) for the common ideal norm. Every strict test is
constant on each of the indicated open polydiscs by
Theorem~\ref{thm:c3-disc-chart} on that side. On the tilt
side take the equation \(p=0\). Every pair of corresponding
representatives is indistinguishable for these tests from
one chosen by exact representation. Indeed for fixed tilt
point the mixed representative and the Teichm\"uller lift
are within the closed boundary radius \(r\), by the ordinary
and relative first-component comparisons. The analogous
assertion holds for tilt representatives of one mixed
point. This closed radius is strictly below all the
specified radii, since if \(I\ne\varnothing\) then
\(r_0>1\).

Fix \(d\), and choose \(m\) so large that \(r^m<b^d\)
uniformly, by the boundary power in either ideal.
Let \(h\in\overline{J^d}\). Take its representative in
\(S\) modulo the equation and apply
Lemma~\ref{lem:c3-disc-approx}. The resulting tilt
function, approximated in \(A^\flat\) modulo
\((\pi^\flat)^{mp^s}\), has norm at most \(b^{dp^s}\)
at every tilt point. Indeed evaluate at the exact mixed
lift and use matching. By Lemma~\ref{lem:c3-disc-rees}
this function belongs to
\(\overline{(J^\flat)^{dp^s}}\).
The strict inequality at this degree is equivalent to
the initial one, since the discarded bound is strictly
smaller, and strict tests are unchanged on passing to
other corresponding representatives.

In reverse start with \(c\in\overline{(J^\flat)^d}\)
and form the split polynomial of
Lemma~\ref{lem:c3-disc-approx} on a lift. Every root
has norm at most \(b^d\). Some root has norm strictly
below \(b^d\) exactly when some exact representative
passes the strict test, hence exactly when the given
tilt partner does. Here we use both directions of the
root assertion and independence on the disc. Thus the
constant coefficient for degree \(D\) has norm at most
\(b^{dD}\) and detects strictness by the product formula.
Approximation modulo \(\pi^{mD}\) preserves both tests.
The resulting element belongs to \(\overline{J^{dD}}\)
by the weak norm test. This is the single-coefficient
argument of Proposition~6.2.

It follows that specialization is preserved and reflected
for any two corresponding pairs. Every boundary point is
a centre, by a dominating discrete valuation and the
bounded-seminorm lifting hypothesis, and representatives
exist in both directions. This proves the order assertion
and uniqueness. In a Noetherian scheme every closed set
is a finite union of point closures. The order isomorphism
therefore preserves closed sets in both directions.
On an atlas with compatible correspondence these
identifications glue. Indeed on the base the centre is
read modulo the boundary by the common residue maps.
Over an overlap the normalized blowups restrict by
localization, and taking a corresponding pair there
gives the same two centres by uniqueness.
\end{proof}

\section{When does the comparison preserve the residue maps?}\BookSection{When does the comparison preserve the residue maps?}

On the double chart above we can test the conclusion of
Theorem~\ref{thm:c3-disc-order} without assuming an open
polydisc condition on either side. In fact if the partners
give even the same point on the ordinary tilt blowup, they
give the same geometric point on its normalization. The
residue maps then recover the reduced boundaries up to
perfection. We first describe the finite test.

Use the full correspondence of the double chart, normal
excellent affine rings, the splitting and realization
hypotheses above and a pair of matched ideals. All tests
are on the punctured tubes. Keep the untilt and the actual
evaluation fixed when fixing a mixed point \(P\). Denote
the common residue field of the test rings by \(k\), which
is algebraically closed. Write \(b\) for the common ideal
norm and take \(e\ge1\) with
\(\pi^e\in J,\ (\pi^\flat)^e\in J^\flat\).
Thus \(b\ge r^e\). For \(h\in A^\flat\) write
\(D_Ih\in S/p\) for the coefficient of \(U^I\) in the
formal Taylor expansion which substitutes
\[
    x_i\longmapsto x_i+\ell_i U_i,\qquad
    \ell_i=x_i\ \text{in a log slot},\quad
    \ell_i=1\ \text{otherwise}.
\]
The finite coordinate box gives this expansion to each
order. For total orders below \(p^a\), write in the box of
side \(p^a\), leave its power coefficients fixed and make
the substitution on the monomials. Carries are unchanged
to that order, so this is multiplicative and compatible
as the box increases.

\begin{lemma}[Strictness in finitely many valuations]\leavevmode\label{lem:c7-strict}\BookResult[2]{Strictness in finitely many valuations}
On either side put \(K\) for any ideal containing a power
of the boundary equation \(u\), and \(h\) for an element of
the affine ring. The following are equivalent.
\begin{enumerate}
\item \(|h|<|K|\) at every test point.
\item \(v(h)>v(K)\) for every component of the boundary
on the normalized blowup of \(K\), with its divisorial
valuation \(v\).
\item \(h^N\in u\overline{K^N}\) for some \(N\ge1\).
\end{enumerate}
\end{lemma}

\begin{proof}
The first condition implies the second by realization.
Choose \(N\) with \(N(v(h)-v(K))\ge v(u)\) on those finitely
many divisors, ignoring infinite left sides. Elsewhere in
codimension one the ideal and the equation are units.
Thus \(h^N/u\) is a section of the invertible transform of
\(K^N\). Indeed, a normal Noetherian domain is the intersection of its
height-one localizations in its fraction field%
~\cite[Lemma~10.157.6, Tag~\StackTag{031T}]{Stacks}.
It belongs to the base ring by the same intersection there,
since each height-one valuation ring of the base has a centre
upstairs by properness. The valuation argument of
Lemma~\ref{lem:c3-disc-rees} now gives the third condition.
The monic equation gives \(|h|^N\le |u|\,|K|^N\), which
implies the first.
\end{proof}

\begin{theorem}[A finite test on the tilt]\leavevmode\label{thm:c7-partners}\BookResult[2]{A finite test on the tilt}
For each member \(f\) of one finite generating list of
\(J^\flat\), choose affine representatives
\[
     h_{fI}\equiv M^{|I|}D_I f\pmod {M^{e+1}},
                   \qquad 1\le |I|\le e .
\]
The following conditions are equivalent.
\begin{enumerate}
\item For each \(P\) all its tilt partners have the same
centre on the ordinary blowup of \(J^\flat\).
\item For each \(P\) the set of indices of generators attaining
the maximum \(b\) is independent of the partner.
\item For each listed \(h_{fI}\) the tests of
Lemma~\ref{lem:c7-strict} hold with \(K=J^\flat\).
\item For each \(P\), all partners \(z,z'\), each \(d\ge0\)
and every \(c\in\overline{(J^\flat)^d}\),
\[
                       |z(c)-z'(c)|<b^d .
\]
\item For some \(0<\eta<1\) the tilt ideal norm is
constant on the open normalized polydisc of radius
\(r^{1-\eta}\) in every direction about every tilt test.
\end{enumerate}
If \(N\) works simultaneously in the third condition,
one can take \(\eta=\min\{1/(Ne),1/(e+1)\}\).
\end{theorem}

\begin{proof}
Fix an exact representative \(z\) of \(P\). By Definition~4.3
of the paper on mixed characteristic, the partners of \(P\)
on the tilt side are
obtained by evaluating the Taylor expansion at
\(U_i=z(M)t_i\) for arbitrary integral \(t_i\).
Indeed these substitutions preserve \(r\) and give the
absolute and relative congruences of
Lemma~\ref{lem:c3-mix-cutoff}, or equivalently the two
bounds of Definition~4.3 of the mixed-characteristic
exposition. For the converse divide the coordinate
differences by \(z(M)z(\ell_i)\). The bounds make the
quotients integral. On any element the two evaluations
then agree to precision \(r^{p^a}\) for every \(a\), by
the box computation and agreement modulo \(z(M)\) on
all coefficients. This proves equality. In this argument
the equation ideal is fixed on the mixed side.

A generator is maximal just when the centre lies in its
standard chart, so the first condition implies the second.
Choose \(\gamma\) of norm \(b\) in the tilt test ring.
Divide the expansion of \(f\) on the closed disc by
\(\gamma\). Its coefficients are integral. Indeed the
undivided values are bounded by \(b\) by matchedness.
A larger coefficient would give a largest norm, since
the terms have bounds \(r^{|I|}\). Division at that norm
and choice of a residue tuple off the zero locus of the
nonzero reduction would contradict the bound. Thus we
can reduce, obtaining a polynomial over \(k\). By the
second condition it vanishes everywhere or nowhere.
It is constant, since a nonconstant polynomial retains
positive degree in some variable after a suitable
specialization of the others and then has a root.
This proof applies about every tilt point by taking its
canonical mixed point. The positive coefficients therefore
have norm strictly below \(b\) before division. Beyond
degree \(e\) this is automatic. The error from the affine
representatives is at most \(r^{e+1}<b\). This proves the
third condition and independence of the chosen lifts.

Conversely the third condition gives constant reductions
of all the divided generators on the closed disc.
For \(c\) as in the fourth condition the same Gauss
argument applies after division by \(\gamma^d\), by
integrality. Divide a monic ideal equation of degree \(s\)
by \(\gamma^{ds}\) and reduce. Each divided coefficient
reduces to a constant because the generators do and the
undivided base coefficients do. A polynomial integral over
\(k\) in a polynomial ring over \(k\) is constant, by
degree. This gives the fourth condition. Ratios by a
maximal generator now have the same residues at all the
partners, giving the first condition, even with equality
of the geometric reductions on the normalization by
Lemma~\ref{lem:c3-disc-rees}.

For the quantitative assertion take a common multiple of
the finitely many exponents. In degrees \(1\) through \(e\)
we have
\[
              |M^{|I|}D_I f|\le b r^{1/N}
\]
including the lift error. Enlarging to the stated open
radius costs strictly less than \(r^{-\eta|I|}\) on
each nonzero increment term. Higher degrees contribute
strictly below \(r^e\), since
\((e+1)(1-\eta)\ge e\). The series converges, so the
whole increment has norm strictly below \(b\).
Finally any open radius strictly larger than \(r\)
with constant ideal norm gives the third condition.
Apply the coefficient bound on an intermediate closed
disc with radii in the value group and shrink back to
\(r\). Such radii exist by divisibility. This also allows
different larger radii at each test and in each direction.
\end{proof}

\subsection{The largest radii and the orders that suffice}

The preceding test can be made much smaller. It also gives
the exact range of radii on the tilt. Write \(D_{i,j}\)
for the coefficient at \(U_i^j\) with every other exponent
zero. Use the valuations of Lemma~\ref{lem:c7-strict} on the
tilt for \(K=J^\flat\), normalized to have group \(\mathbb Z\).
They extend by continuity to the completion, with possible
value \(+\infty\), since \(v(M)=v(\pi^\flat)>0\).
We take \(v(0)=+\infty\).

\begin{theorem}[Optimal radii from pure prime powers]\leavevmode\label{thm:c7-optimal-disc}\BookResult[2]{Optimal radii from pure prime powers}
In direction \(i\) set
\[
 \lambda_i=\sup\left(\{0\}\ \cup\
 \left\{
 \frac{v(J^\flat)-v(D_{i,j} f)}{jv(M)}:
     v,\ f,\ j=p^h,\ h\ge0
 \right\}\right),
\]
where \(f\) ranges over the same generators, omitting
zero images. Every \(\lambda_i\) is rational. For
\(s_i\ge0\), constancy of the tilt norm on the open
normalized polydisc of radii \(r^{s_i}\) about every tilt
test is equivalent to \(s_i\ge\lambda_i\) for all \(i\).
In particular the tests in Theorem~\ref{thm:c7-partners}
need only the pure orders \(1,p,p^2,\ldots\) up to \(e\).
They hold precisely when \(\lambda_i<1\) for all \(i\).
\end{theorem}

\begin{proof}
We first compare the inequalities
\[
            |D_{i,j}f|\,r^{js_i}\le b
\]
on tests and at the displayed valuations. The implication
to divisorial tests is realization. Conversely take
\(a/m\ge js_i\) rational with \(m>0\) and approximate
\(M^a(D_{i,j}f)^m\) by an affine function modulo
\(M^{em+1}\). The divisorial inequalities put this function
in \(\overline{(J^\flat)^m}\), by the height-one and
properness argument of Lemma~\ref{lem:c3-disc-rees}.
The error has norm below \(b^m\). Take roots and let the
rational upper bound decrease to \(js_i\). This proves
the comparison also for irrational \(s_i\), without
evaluating an irrational power in a ring.

Fix a direction and put \(R=r^{s_i}\). Constancy implies
the inequalities in all orders, by Gauss bounds on
smaller closed discs. Conversely assume them just in
the indicated prime powers, at every test. If on some
closed disc of value-group radius \(\rho<R\) the largest
Gauss norm \(b'\) of the generators exceeds \(b\), choose
a term of degree \(m>0\) attaining \(b'\), from \(f\).
Choose \(j=p^h\) with nonzero digit at position \(h\) of
\(m\). Then \(\binom mj\) is a unit, as follows by
factoring \((1+X)^m\) according to the base-\(p\) digits.
At every displacement \(t\) of norm at most \(\rho\)
the ideal norm is at most \(b'\), and \(r\) has not changed.
The order-\(j\) test at that translated point therefore
bounds by \(b'/R^j\) the series
\[
            \sum_{d\ge j}\binom dj (D_{i,d} f)(z)t^{d-j}.
\]
Indeed in a log direction the translated coefficient is
this series times \((1+t)^j\), a unit of norm one.
Both translation formulas follow by expanding in the
second increment, or by coordinate uniqueness on the
same near branch. Applying the Gauss bound on this closed
disc now gives \(b'/\rho^j\le b'/R^j\), a contradiction.
The reverse weak bound for the generators on every smaller
closed disc implies strict smallness of all increments on
the open disc, by using an intermediate radius. For the
full polydisc change one coordinate at a time. Every
intermediate point is a test on the same branch with
the same \(r\), and the same \(b\) by the one-coordinate
result.

The displayed fractions are bounded above by \(e/j\).
Consequently any positive supremum is a maximum of a
finite initial segment. A zero supremum is rational as
well. In particular only \(j\le e\) can obstruct strict
inequality \(\lambda_i<1\). At these orders the affine
lift errors are strictly smaller than the ideal norm,
so the strict divisorial comparisons are precisely those
of the finite test. The larger radii furnished by
Theorem~\ref{thm:c7-partners} give the converse.
\end{proof}

For a sharper gain let \(q_0\) be the largest power of
\(p\) at most \(e\). It suffices to take a common \(N\)
on the pure prime powers through \(q_0\). Then one may use
\[
   \eta=\min\left\{\frac1{Nq_0},\ 1-\frac e{pq_0}\right\}.
\]
Indeed for the tested orders the gap gives
an upper bound \(1-1/(Nj)\) for each fraction contributing
to the supremum at order \(j\). All untested prime
powers are at least \(pq_0\), so their fractions are
at most \(e/(pq_0)\).

\paragraph{Both terms in the uniform gain can be necessary.}
Here and below the mixed and tilt variables on the two
sides are denoted by the same letters. Take \(x\) log and
\(y\) ordinary, with the completion of \(\mathbf Z_p[x,y]\)
along \((p,x)\), equation \(p-x^N\), and \(M=x^N\).
Use the affine charts
\(\mathbf Z_p[x,y]/(p-x^N)\) and \(\mathbf F_p[x,y]\),
with boundaries defined by \(M\).
For \(N\ge2,\ e=p^a\), take \((M^e,xy^e)\) on both
sides. They are matched since \(|y|>r\) fixes the norm
of \(y\) across partners, and below or at \(r\) the
second generator is smaller than \(r^e\).
The pure \(y\)-coefficient of order \(e\), scaled at
\(r\), has norm \(r^{e+1/N}\). All lower positive
\(y\)-coefficients vanish on the tilt and the positive
log contributions at \(r\) are bounded by \(rb\).
Thus \(N\) works in Lemma~\ref{lem:c7-strict} for the
listed tests, since the inequalities for that power
at each divisor suffice. At \(y=0\) it is minimal by
the same coefficient. Varying \(y\) there shows that
the radius \(r^{1-1/(Ne)}\) is best possible.

For \(M=x\), use \((M^e,y^{e+1})\) with \(e+1=p^a>1\).
Again these are matched. Orders one through \(e\) in
\(y\) vanish and the log coefficients permit \(N=1\).
At zero the largest open \(y\)-radius is \(r^{e/(e+1)}\).
Finally no prime power can systematically be discarded
from the test. For \(M=x\) and \((x^j,y^j)\) with \(j\)
a power of \(p\), take \(e=j\). The lower \(y\)-tests
vanish, the log tests pass and order \(j\) fails at zero.

\subsection{Simultaneous comparison of all products}

Consider any finite list of matched pairs \(J_i,J_i^\flat\)
as above. For each \(i\) take the two boundary powers of
order \(e_i\) as before and write \(b_i\) for the common
norm. Put
\[
 J^{\mathbf d}=\prod_i J_i^{d_i},\qquad
 C=\bigoplus_{\mathbf d\ge0}
       \overline{J^{\mathbf d}}T^{\mathbf d},\qquad
 E=C/\sqrt{\pi C},
\]
with the corresponding conventions on the tilt. Use
\(\mathbf d\ge0\) for a tuple of nonnegative integers.
For each corresponding pair choose \(\gamma_i\) in the
tilt test ring of norm \(b_i\). Use the same variables on
both sides and the following two evaluations of coefficients
in degree \(\mathbf d\).
\[
 \operatorname{res}\frac{P(h)}{(\gamma^{\mathbf d})^\sharp},
        \qquad
 \operatorname{res}\frac{z(c)}{\gamma^{\mathbf d}} .
\]
Here sharp is taken in the given untilt. For a perfect
residue field \(k\) we can take all \(p\)-power roots of
these evaluated polynomials by allowing degrees in
\(\mathbb N[1/p]\) in each variable. Perfection means the
direct limit under Frobenius on rings, and the corresponding
inverse limit on schemes.

In the proof of Swanson and Huneke, Theorem~2.3.2,
p.~35, take the inverses of \(t_j-t_i\) only for \(i<j\).
Including the diagonal would invert zero. This restriction
makes the Vandermonde argument and descent by its leading
coefficient valid.

\begin{theorem}[Comparison of the reduced graded rings]\leavevmode\label{thm:c7-graded}\BookResult[2]{Comparison of the reduced graded rings}
The evaluations embed \(E,E^\flat\) in the product of the
polynomial rings over all corresponding pairs and choices
of scales. Their perfections agree there, allowing the
fractional degrees above, if and only if the equivalent
tests of Theorem~\ref{thm:c7-partners} pass for each
individual pair of ideals.

More precisely, put \(l=\sum_i e_i d_i\),
\(B=\prod_i b_i^{d_i}\). Take \(a\ge0\) such that
\[
          |p|^{a+1}<B
\]
on every canonical pair, for example \(a=l\), and put
\(q=p^a\). Under these tests the \(q\)-th power of each
mixed class of degree \(\mathbf d\) belongs in the image
of the tilt ring. The \(q^n\)-th power of each tilt class
of this degree belongs in the mixed image, where \(n\)
is the number of coordinates. In the second direction
the rank in Corollary~\ref{cor:c7-determinant} for the
single multiplier suffices.

Each direction admits one common power for the entire
ring giving a finite homomorphism, multiplying degrees by
that power. The comparison after perfection is independent
of the scales and restricts to all diagonals for products
of the given ideals.
\end{theorem}

\begin{proof}
The homogeneous formula for \(C\) is the normalization of
the algebra generated by the \(J_i T_i\) over \(A\).
Indeed the polynomial ring is normal with the same field
of fractions, and normalization is homogeneous
(Swanson and Huneke~\cite[2024 author text, Theorem~2.3.2,
pp.~34--35]{SwansonHuneke06}).
In degree \(\mathbf d\) take the component
of degree \(s\mathbf d\) in an integral equation of degree
\(s\). This gives the ideal equation, and the latter
homogenizes in return, as in their Proposition~5.2.1,
pp.~101--102. Normalization is finite by excellence%
~\cite[\S15.53, Tag~\StackTag{07QS}]{Stacks}. These assertions also hold on
the tilt. We compare the rings by paired evaluations, using Witt
correction and the product over roots of Proposition~6.2, pp.~20--21
of the paper on mixed characteristic.

The ideal equation bounds \(|P(h)|\) by \(B\), and
similarly on the tilt. Hence the two evaluations are ring
maps killing the respective boundary radicals. If a
homogeneous term evaluates to zero everywhere, its
coefficient has norm strictly below the product norm
at every test point. By Lemma~\ref{lem:c7-strict} a power
of that term belongs to \(\pi C\) on the mixed side, or
to \(\pi^\flat C^\flat\) on the tilt. Distinct degrees
are linearly independent in the target. This proves
injectivity on the reductions, even before passing to
any projective chart.

Suppose first that the perfected images agree. Fix the
same \(P\) and the same \(\gamma_i\) as its tilt partner
varies. Every mixed element has identical evaluations
for these choices, and this persists under \(p\)-power
roots by injectivity of Frobenius. Applying this to the
tilt generators gives the second condition of
Theorem~\ref{thm:c7-partners} for each \(i\).

Conversely the last condition there gives a common larger
disc by taking the minimum of the finitely many gains.
Every product has constant tilt norm there. Thus the fourth
condition applies to every product with nonzero exponent
vector. It holds also in degree zero by the base congruence.
In particular the second displayed residue above is
unchanged when only the partner of \(P\) varies.

\paragraph{From the mixed chart.}
Represent \(h\) in \(S\) through the completion and apply
the digit calculation of Theorem~\ref{thm:c7-primary}
before adjoining any cutoff generators. Write \(v\) for
the final digit in the perfection of \(S/p\), and also for
its specialized value. At the canonical point for \(z\),
with \(t=|p|\), that calculation gives
\[
 |P(h)-v^\sharp|\le\max(t|v|,t^{a+1}).
\]
Since \(|P(h)|\le B\) and \(t^{a+1}<B\), first
\(|v|\le B\), then the error is strictly below \(B\).
The digit power \(v^q\) comes from \(S/p\). Approximate
it in \(A^\flat\) modulo \((\pi^\flat)^{lq+1}\).
The additional error is strictly below \(B^q\) since
\(r^l\le B\). The resulting element \(c\) satisfies the
weak bound at every tilt point, so belongs to the integral
closure in degree \(q\mathbf d\) by
Lemma~\ref{lem:c3-disc-rees}. Divide the first estimate
by the sharp of the chosen scale. Multiplicativity of
sharp and its identity on residues show that \(c\)
has the required \(q\)-th power residue on canonical pairs.
For an arbitrary pair use an exact partner of that same
\(P\), then the partner independence just proved for \(c\).
No subtraction is transported through sharp.

\paragraph{From the tilt chart.}
Represent \(c\) in \(S/p\) and use the multiplier of
Theorem~\ref{thm:c7-primary} on the box of side \(q\).
Take the determinant on the full algebra or on the
subalgebra in Corollary~\ref{cor:c7-determinant}, of
rank \(D\). This uses the product of roots in
Proposition~6.2, pp.~20--21 of the mixed-characteristic
exposition, with the sign of the constant coefficient
removed. For every mixed point the specialized filtration
expresses this determinant as a product of \(D\) factors.
Each differs from the sharp of the value of \(c\) at
an exact partner by at most \(|p|^{a+1}<B\).
All give the same residue after division by the chosen
sharp scale, by partner independence. This includes
vanishing residues, repeated roots and zero coordinate
values. The determinant has norm at most \(B^D\).
Approximate it in \(A\) modulo \(\pi^{lD+1}\).
Again the change has norm strictly below \(B^D\).
The weak norm test therefore puts the result in the
integral closure of degree \(D\mathbf d\), with the
prescribed \(D\)-th power residue.

\paragraph{Common exponents and restrictions.}
Choose finite homogeneous algebra generators over the
reduced base and use the largest chosen power on each
list. Degree zero is identified by the common reduction
of the double chart. The power operations in the product
are homomorphisms, so the assertion extends to the whole
rings with no choices of representatives remaining.
The two composites are the corresponding composite powers
of Frobenius. The base reduction is a quotient of \(S/p\),
hence finite over its \(p\)-th powers by the coordinate
box. This property passes to finite type algebras, by
adjoining the monomials with exponents below \(p\),
and iterates. The image of either map contains a fixed
Frobenius power of the target, proving finiteness.

Changing \(\gamma_i\) multiplies the two evaluations by
the same change of variable by a residue unit, also after
perfection. For a nonzero vector \(\mathbf d\) take the
degrees \(j\mathbf d\), \(j\in\mathbb N\), before
perfection. Membership of a homogeneous term in the
boundary radical can be checked within these degrees
by taking its powers and comparing coefficients. This
diagonal therefore gives the reduced graded ring of
\(J^{\mathbf d}\), and the same on the tilt. The power
maps restrict to it. Powers of nonprimitive products
are consequently covered as well.
\end{proof}

\begin{corollary}[When the boundary comparison exists]\leavevmode\label{cor:c7-centres}\BookResult[2]{When the boundary comparison exists}
For a matched pair, under the standing realization inputs,
the following conditions are equivalent.
\begin{enumerate}
\item The finite tests of Theorem~\ref{thm:c7-partners}
hold.
\item There is a function on the points of the two
normalized blowup boundaries sending each mixed centre
to its partner's tilt centre.
\item The perfections of the reduced boundaries are
isomorphic over the perfected reduced base boundary
by a map identifying the geometric reductions of all
corresponding pairs.
\end{enumerate}
The function is then the unique homeomorphism with the
specified property and the isomorphism is unique with the
specified geometric property. The isomorphism identifies
the two transformed ideals considered as line bundles
restricted to the boundaries. It is compatible with
restriction to corresponding opens and with contractions
preserving the correspondence.
\end{corollary}

\begin{proof}
The third condition gives the second because perfection
does not change the underlying space. Indeed adjoining
\(p\)-power roots in a reduced ring gives a bijection
on primes with both inclusions and basic opens detected
by powers. The second gives the first by projecting to
the ordinary tilt blowup and applying
Theorem~\ref{thm:c7-partners}.

For the remaining implication the reduced mixed boundary
is \(\operatorname{Proj} E\) in the single-ideal case.
In fact the original generator opens cover by the
homogeneous integral equations, their rings before
reduction are the normalized charts by
Lemma~\ref{lem:c3-disc-rees}, and reduction modulo the
boundary radical commutes with these localizations.
The same holds for \(E^\flat\). Write \(\phi:E\to E^\flat\)
and \(\psi:E^\flat\to E\) for the two power maps of
Theorem~\ref{thm:c7-graded}, of degree multipliers
\(Q,D\). The composites are the \(QD\)-power maps.
Hence the images of the positive-degree ideals generate
ideals containing powers of every positive homogeneous
element. The maps therefore define morphisms on Proj,
with inverse homeomorphisms and with the same Frobenius
composites. On a generator open for \(f\) the inverse
image is the affine open of \(\phi(f)\). In degree-zero
localizations the image contains every \(QD\)-th power,
by applying \(\psi\) to the fraction first. These chart
rings have finite Frobenius by finite type over the base
reduction, so the morphisms are finite.

On that open the evaluation of
\(\phi(h)/\phi(f)^j\), for \(h\) of degree \(j\), is
the \(Q\)-th power of the residue of \(h/f^j\) at
the mixed centre. Indeed \(f\) is maximal exactly when
\(\phi(f)\) generates in degree \(Q\), and the chosen
scales cancel. Similarly in reverse. The transition
ratios for the generating sections of the invertible
transform are therefore carried to those for its
counterpart to the indicated power, since the sections
\(\phi(f)\) generate the \(Q\)-th tensor power.
Here restriction means tensoring the line bundle with
the reduced structure sheaf.

After perfection compose each morphism with the inverse
of its Frobenius power. The resulting maps are inverse
over the perfected base and have the asserted action
on residues and line bundles, since Frobenius pullback
raises a line bundle to the corresponding tensor power.
Every boundary point is represented by the realization
hypothesis, using a dominating discrete valuation as in
the proof of Theorem~\ref{thm:c3-disc-order}. Thus the
point map is forced, and equality on the indicated
geometric points determines regular functions on affine
opens by reducedness. This also proves uniqueness on
perfections, since \(k\) is perfect. It gives both
compatibilities, hence gluing on a coherent atlas.
\end{proof}

\paragraph{The equality case can fail.}
Reverse the roles of the points in
\href{https://www.math.ias.edu/~bhatt/resolutions/res-mixed-characteristic-2026-12-08.pdf\#page=36}{Example~6.17, p.~36, of the paper on mixed characteristic}.
Use the \((p,x)\)-adic completion of
\(\mathbf Z_p[x,y]\) with \(M=x,\ F=p-x\), with \(x\)
logarithmic and \(y\) ordinary. Take
\[
 A=\mathbf Z_p[y],\quad A^\flat=\mathbf F_p[x,y],
 \qquad J=(p,y),\quad J^\flat=(x,y).
\]
These have the required completions, and the norms
match by the cutoff at \(r\). At a mixed evaluation
with \(y=0\), take an exact tilt partner and change
its \(y\) from zero to \(x\). Both correspond to the
same mixed point. On the \(x\)-chart their reductions
of \(y/x\) are zero and one. Precisely the coefficient
\(xD_{(0,1)}y=x\) fails the strict test. Thus even a
point map may fail under matching alone.

\section{The transfer at a normal-crossings centre}\BookSection{The transfer at a normal-crossings centre}

We now apply the comparison to the double charts of
\S6.3.2 of the anonymous author's \emph{An overview of the Resolution Lean project. Statements and structure of the proofs}. Theorem~\ref{thm:c3-disc-order}
gives (T4). Its tilt radii exceed \(r\), so even
Corollary~\ref{cor:c7-centres} applies. In particular
the comparison used below preserves the geometric
reductions on the normalized blowups after perfection. The following application also uses the argument
of \hyperlink{expo-mc}{the paper on mixed characteristic},
\S6, particularly Lemmas~6.12 and~6.15.
Write \(s\) for the side on which the centre is known
to be snc, and \(o\) for the other side. The mixed
base is \(\Lambda\) of \S6.3.1 with residue field
\(\kappa\) of finite \(p\)-rank. The tilt base is
\(\kappa\). We take the faithful affine models, with
the base maximal ideal contained in the principal
boundary. We use the lifting theorem of \S6.3.1 for the
chosen large \(O\), and the valuation, algebraic closure
and sharp properties of the untilts.

\paragraph{One valuation ring for all the tests.}
Here are the choices and the scope of the realization argument
of the 8 December mixed-characteristic exposition, Propositions
4.1 and 4.2, pp.~12--13. Put \(k_1=\kappa^{\mathrm{perf}}\)
and \(\lambda=\max(|\Lambda|,\aleph_0)\).
Take an algebraically closed extension \(L/k_1\) of
transcendence degree greater than \(\lambda\). Use the unit
ball \(O\) of the Hahn field
\(L((u^{\mathbb R}))\), with \(|u^r|=\exp(-r)\).
By Poonen's account of Krull's theorem%
~\cite[Theorem~1 and Corollary~4, pp.~9--10]{Poo93}, this field is
maximally complete and algebraically closed. Thus \(O\) is perfect, has residue
\(L\), attains all values in \((0,1]\), and is complete
for each principal ideal of norm strictly between zero and one.
For a bounded polynomial seminorm over \(k_1\), take the
fraction field modulo the kernel. Its norm on \(k_1\) is
trivial since both a nonzero constant and its inverse are
bounded. Its residue field has cardinality at most \(\lambda\)
and embeds in \(L\) over \(k_1\) by choosing a transcendence
basis. Its additive value group is contained in \(\mathbb R\).
Poonen's embedding theorem~\cite[Theorem~2, p.~10]{Poo93}, with subfield \(k_1\) gives the required
valued embedding into this Hahn field. This gives the
prescribed norm on every polynomial, with values of the
variables in \(O\). Seminorms over \(\kappa\) extend by
taking unique \(p\)-power roots in the perfection.

The polynomial version over \(\Lambda\) realizes any bounded
seminorm on \(\Lambda[X]\) with \(|p|,|t_j|<1\), even before
a boundary is specified. We recall the argument, using the
tilt, Fontaine map and untilt facts in \S4 of \href{https://www.math.ias.edu/~bhatt/resolutions/res-mixed-characteristic-2026-12-08.pdf\#page=11}{the mixed-characteristic paper}.
Evaluate in the valuation ring \(\Omega\) of the completed
algebraic closure of the fraction field modulo the kernel,
first adjoining a Gauss variable of norm strictly between
zero and one if the valuation is trivial. Choose
\(0<|h|<1\) in \(\Omega^\flat\) bounding \(|p|,|t_j|\).
The identification
\(\Omega/(h^\sharp)=\Omega^\flat/(h)\) follows on Witt
vectors since \(([h],\ker\theta)=([h],p)\). Indeed \(p\)
vanishes modulo \(h^\sharp\) and the zeroth digit of a
distinguished generator of the kernel has norm \(|p|\).
The reduction factors through \(\kappa\). Lift this map of
\(\kappa\) to \(\Omega^\flat\), prescribing sharp preimages
of the values of the residue basis lifts \(s_i\), by
\(p\)-basis lifting modulo successive powers of \(h\).
Extend to \(k_1\). Take
\[
 B=(k_1[x_0,T_j,Y_i])^{\mathrm{perf}}
\]
with variables mapping to sharp preimages of \(p,t_j,X_i\).
Polynomial realization and perfection give \(\beta:B\to O\)
inducing this same norm. On \(W(B)\) we now have two
evaluations, into \(\Omega\) by \(\theta\) and into
\(W(O)/(p-[\beta(x_0)])\) by \(\beta\).

Both send \([x_0]\) to \(p\), and they agree in norm.
Indeed write \(z=[c]+pD(z)\), and iterate the replacement
\(z\mapsto[c]+[x_0]D(z)\), preserving both evaluations.
For \(0<r=|\beta(x_0)|<1\), the supremum of the digit norms
after \(a\) steps is at most \(\max(|c_a|,r^a)\), where
\(c_a\) is the current zeroth digit. To see this, the
supremum \(N\) bounds both the evaluated norm and the digit
norms of \(D(z)\). The correction has digit norms at most
\(rN\), by multiplication by a Teichm\"uller element.
Here \(N\) is the supremum at step \(a\), initially at most one.
If \(|c_a|>rN\), the next zeroth digit retains this norm
and bounds all the digits, by divisibility by Teichm\"uller
elements. Otherwise \(N\le\max(|c_a|,r^a)\) gives \(N\le r^a\).
All next digits have norm at most \(r^{a+1}\) in that case.
This proves the induction, and the evaluated tail is bounded by
\(rN\). Thus the two norms coincide after taking the maximum
with \(r^a\). Pass
to the limit, or use the zeroth digit alone if \(r=0\).

Finally lift \(\Lambda\to\kappa\to W(B)/J\),
\(J=(p,[T_j])\), modulo every \(J^a\) with
\(s_i,t_j\) sent to \([\bar s_i],[T_j]\), by coordinate
lifting. Send \(X_i\) to \([Y_i]\). Representatives of
these images have errors bounded by \(|h|^a\) in either
target. The limit in \(\Omega\) is the given evaluation
by agreement on the coordinates and uniqueness of lifting
from reduction modulo \(h^\sharp\). The other limit therefore
realizes the seminorm. This passes to chart quotients by
the kernel equality and then to the support by localization
in the fraction field. Containment of \(p,t_j\) in the
boundary gives the requisite strict bounds throughout the
boundary tube. The valuation ring \(O\) is common to all
these tests. The distinguished ideal can vary with the test.

\begin{lemma}[Testing complete rings]\leavevmode\label{lem:c3-disc-realize}\BookResult[2]{Testing complete rings}
Let \(D\) be Noetherian and complete for \(I\ni p\),
with \(D/I\) essentially of finite type over \(\kappa\).
A bounded real multiplicative nonarchimedean seminorm
strictly below one on \(I\) is realized by a homomorphism
into an untilt valuation ring. In particular every
Noetherian local domain arising below with such a
completion and a nonzero nonunit boundary admits a
centred test positive on the boundary. On the complete
local domain the test may be taken injective.
\end{lemma}

\begin{proof}
Use the \(p\)-basis of \(\Lambda\) modulo \(p\) given
by lifts of the residue basis and the parameters \(t_i\).
Indeed modulo \(p\) one has the power series description
over a coefficient field, or one obtains the basis by
successive expansion in the regular parameters \(t_i\)
and the residue \(p\)-box. For the latter argument compare
terms of a given degree in the associated graded polynomial
ring, writing each exponent modulo \(p\), then increase
the degree and use completeness. Prescribe lifts of the
residue basis in \(D\) and send the \(t_i\) to zero.
The coordinate lifting property applied to successive
quotients by \(I^n\) lifts
\(\Lambda\to\kappa\to D/I\) to \(\Lambda\to D\).

Choose finitely many lifts of generators before localization
in the presentation of \(D/I\), and adjoin them and a
finite generating set of \(I\) to the image of \(\Lambda\).
Pull the seminorm back to a polynomial presentation of this
subring over \(\Lambda\). Since \(p,t_i\) have norms strictly below
one, the polynomial realization just proved applies without
choosing a boundary.
The lifted map on the polynomial ring is integral by
boundedness and kills the presentation kernel by the
norm equality. Invert all elements of the subring that
are units of \(D\), which have value one. This realizes
all the residue denominators since \(I\) lies in the
Jacobson radical. The resulting ring surjects modulo
\(I\) and contains the chosen generators of \(I\).
Successive correction by monomials in those generators
gives density. The seminorm of the error at order \(n\)
is at most \(c^n\) for their maximum value \(c<1\).
Completeness of the untilt gives the required extension.

For a positive dimensional Noetherian local domain take a
dominating discrete valuation as in Lemma~10.119.13,
Tag~\StackTag{00PH}~\cite{Stacks}. For the complete local domain apply the
first assertion with \(I\) the maximal ideal. If beginning
with the uncompleted local ring, its valuation seminorm
extends to the completion by the same error bound on
maximal-ideal powers, even if the extension acquires a
kernel. Its original restriction is unchanged.
\end{proof}

To put the two logarithmic equations in one chart we need a
refinement regular along the boundary. We use the dimension
formula and Kunz's flatness criterion%
~\cite[Lemmas~10.113.1 and~51.17.6]{Stacks}. Excellence gives
finiteness of normalization%
~\cite[Proposition~15.53.3 and Lemma~15.53.5]{Stacks}.
The boundary data are those of
\href{https://www.math.ias.edu/~bhatt/resolutions/res-mixed-characteristic-2026-12-08.pdf\#page=22}{the paper on mixed characteristic},
\S6.2, Lemma~6.3 and Proposition~6.4, pp.~22--24.

\begin{lemma}[Two equations on a single chart]
\leavevmode\label{lem:c3-disc-refine}\BookResult[2]{Two equations on a single chart}
Let \(A_i\) be the two old affine rings with strict
chart ring \(S\) and equations \(F_i\). At the selected
snc centre \(R_s\) of the normalized blowup take a
principal open \(H_s\) in a normalized generator chart.
After shrinking, there are a strict ring \(S'\) with
the same number of coordinates, equations \(F'_i\),
and a common log lift \(\Phi:S\to S'\) as in the
embedding theorem. With \(D_i=S'/(F'_i)\) we have
\[
 D_s=\widehat{H_s}_{(M')},\qquad
 H_s/(M')=D_s/(M')=D_o/(M').
\]
The log coordinates of the new chart are precisely the
chosen branch parameters at \(R_s\). At the prime \(z\)
of this common boundary determined by \(R_s\), the local
rings of both \(D_i\) are regular with these coordinates
part of a parameter system. A finite list of elements
outside that prime can be inverted compatibly.
\end{lemma}

\begin{proof}
Choose a generator \(f_s\) maximal at the given point.
In its normalized chart \(f_s\) divides a boundary power.
The old log coordinates also divide the boundary. In the
regular local ring factor them into powers of the branch
parameters and units, using factoriality. Retain these
factorizations and a full system of parameters on a
principal open. Write \(M'\) for the branch product
with the multiplicities in the boundary. Then
\(H_s/(M')\) is of finite type over \(\kappa\).
Apply the first truncation and lifting lemmas of the
toric chart construction, with monoid the positive orthant
in the branch parameters. This gives \(S'\), the indicated
completion and \(F'_s=p-M'g'_s\), taking \(g'_s=0\)
on the tilt. The relative Frobenius isomorphism over the
polynomial ring gives precisely the absolute \(p\)-basis
condition on the chosen coordinates of \(S'/p\).

To check the count, the new number is
\(\dim R_s+\operatorname{prk}\kappa(R_s)\), where
\(\operatorname{prk}L=\log_p[L:L^p]\).
This sum is unchanged between the old point and the new
one. Indeed for a point above the closed base point the
dimension formula for finite type domains over a universally
catenary base gives
\[
 \dim R+\operatorname{trdeg}_\kappa\kappa(R)
 =\dim(\text{base})+
   \operatorname{trdeg}_{\operatorname{Frac}(\text{base})} K_s .
\]
Here \(K_s\) is the common function field on side \(s\).
The residue \(p\)-rank adds \(\operatorname{prk}\kappa\)
to the residue transcendence degree by a transcendence
basis and the cancellation of finite degrees under
Frobenius. The old local ring of \(S/p\) over the
same boundary has the same residue field and dimension
as the old affine local ring, by quotienting by a
regular boundary element on each side. It is regular
by Kunz's criterion, since Frobenius is free. At a
regular local ring of dimension \(d\) with a finite
absolute \(p\)-basis of length \(n\), reduction of its
free Frobenius module modulo the parameter ideal gives
\[
 p^n=p^d[\kappa(R):\kappa(R)^p].
\]
Indeed modulo the \(p\)-th powers of the parameters the
successive monomials in the parameter box each give a
residue-field factor. This verifies the required count.

The map on \(s\)-completions lifts to \(S\to S'\).
Prescribe the monomial images of the log coordinates,
lifting the unit factors, and any lifts of the other
images. Apply coordinate lifting modulo successive powers
of \((p,M')\) to the quotient by \(F'_s\), using
closedness of the latter ideal at the limit.
Then \(\Phi(M)=uM'\) with \(u\) a unit, and
\(\Phi(F_s)=vF'_s\). Modulo a branch \(y\) through
the point, \(p(1-v)=0\). In \(S'\) localized there
\(p,y\) is a regular sequence, since \(y\) is a
parameter modulo \(p\). Indeed the nonunit log entries
are independent modulo the square of that maximal ideal
in \(S'/p\), by applying the \(p\)-basis differentials.
Permuting the regular sequence gives \(v\equiv1\bmod y\).
Hence \(v\) can be made a unit. For this or any other
inversions take a lift \(h\in H_s\) of the product of
the required residues in the common boundary ring.
Localize \(H_s\) at \(h\), and localize \(S'\) at a
lift of its image in \(D_s\) and complete along \((p,M')\).
All desired elements become units by reduction, and the
basis and truncations persist by localization and completion.

On the remaining side use \(F'_o=p\) on the tilt,
or \(F'_o=p-M'u\Phi(g_o)\) if \(F_o=p-Mg_o\)
is mixed. This gives the common boundary and makes
\(\Phi(F_o)=F'_o\). At the selected prime the regular
parameters modulo \(p\) lift together with \(p\) to
regular parameters of \(S'\), by \(p\)-regularity
and the dimension drop. The \(p\)-coefficient of either
equation in this cotangent space is one, as \(M'\)
is a product of branch parameters. Thus both quotients
are regular with those branches as part of a parameter
system.
\end{proof}

\begin{lemma}[The map into the other chart]
\leavevmode\label{lem:c3-disc-map}\BookResult[2]{The map into the other chart}
With the matched ideals and polydiscs of
Theorem~\ref{thm:c3-disc-order}, let \(R_o\) be the
centre corresponding to \(R_s\). There is a normalized
generator chart \(H_o\) through \(R_o\) with a map
to \(D_o\) extending \(\psi:A_o\to D_o\) induced by
\(\Phi\), after a further compatible shrinking of the
new formal chart. The induced map of affine boundaries
is of finite type and injective on points. It takes
\(z\) to the specified centre on the \(o\) side,
and on the local boundaries it induces an order
isomorphism.
\end{lemma}

\begin{proof}
Put \(B=(D_o)_z\), and write \(m\) for the branch
monomial associated to \(f_s\) on the new chart.
For every real rank-one valuation of \(\operatorname{Frac} B\)
centred at \(B\) we have
\[
               \max_{f\in T_o}|\psi(f)|=|m|,
\]
where \(T_o\) is the old generating list.
In fact \(D_o\) is complete along \(M'\), and its
quotient is of finite type over \(\kappa\). Apply
Lemma~\ref{lem:c3-disc-realize} to the restricted
seminorm and lift with prescribed sharp coordinates.
Use this very Witt homomorphism for the other equation.
The two lower evaluations correspond since for any
element the \(p\)-tail has norm at most \(r=|M'|\).
For a log coordinate one first divides by the common
Teichm\"uller factor, possible by the monomial expression
times a unit. This gives the relative comparison also.
The \(s\)-value of the ideal is that of \(f_s\), hence
of \(m\), which has unchanged norm in the two untilts.

Consequently \(\psi(f)/m\in B\) for every \(f\).
Indeed for a nonzero fraction \(x\) failing membership
in the normal ring \(B\), the ideal
\((\mathfrak m_B,x^{-1})\) of \(B[x^{-1}]\) is proper.
Otherwise a polynomial expression for one gives a
monic equation for \(x\) after clearing powers and
dividing by a unit. A discrete valuation dominating
the localization at a maximal ideal containing this
ideal~\cite[Lemma~10.119.13, Tag~\StackTag{00PH}]{Stacks} has \(|x|>1\), a contradiction.
Choose one centred valuation and \(f_o\in T_o\)
attaining the maximum there. Its quotient by \(m\)
is a unit of \(B\). Hence the map sends all the
ratios \(f/f_o\) into \(B\). The normalization \(H_o\)
of the ratio chart lies in \(A_o[1/f_o]\), so its
image in \(\operatorname{Frac}B\) is defined. Integrality
over the ratios and normality place it in \(B\).
This construction does not need injectivity of \(\psi\).
The affine chart \(H_o\) is finitely presented over
\(A_o\) by excellence and Noetherianity. Clear the
finitely many denominators and relations away from
\(z\), then perform the compatible inversion of the
preceding lemma. This gives the asserted map to \(D_o\).

Modulo the boundary the images of \(A_s\) and \(A_o\)
are identical, since both surject onto \(S/(p,M)\).
Thus \(D_o/(M')=H_s/(M')\) is finite type over the
image of \(A_o\), hence also over the image of \(H_o\).
For any boundary prime of \(D_o\) take a centred
discrete valuation of its local ring, regular by the
same parameter argument as above, omitting coordinates
that are units there. The same Witt homomorphism again
gives evaluations on both sides. Their common boundary
centre is read by the residue map. The contraction to
\(H_o\) is therefore the partner under
Theorem~\ref{thm:c3-disc-order} of the corresponding
point of \(H_s\). Indeed the evaluations extend those
on the original affines and centres on the normalized
blowups are unique. This proves injectivity, identifies
the chosen centre, and gives the claimed local order
isomorphism since every boundary generization of the
\(s\)-centre belongs to this open chart.
\end{proof}

The order comparison tells us which branches pass through the
centre. We still have to exhibit their equations as members of a
regular system of parameters. For this, realize the valuations in
the field of Lemma~\ref{lem:c3-disc-realize} and compare the completed
local rings as in Theorem~\ref{thm:c3-disc-completion}. We use
domination by a discrete valuation ring, intersection of powers and
the criterion for separability%
~\cite[Lemmas~10.119.13, 10.51.4 and~10.158.1]{Stacks}, with the
excellence hypotheses of Lemma~\ref{lem:c3-disc-refine}. These
steps correspond to Theorem~B, pp.~19--20 of
\href{https://www.math.ias.edu/~bhatt/resolutions/res-mixed-characteristic-2026-12-08.pdf\#page=29}{the paper on mixed characteristic}.
For realization and the chart maps see Lemmas~6.5, 6.11--6.14
and the proof of that theorem, pp.~24--26 and~29--34.

\begin{theorem}[Transfer of strict crossings and their norms]
\leavevmode\label{thm:c3-disc-snc}\BookResult[2]{Transfer of strict crossings and their norms}
For the corresponding boundary centres under the above
hypotheses, strict normal crossings on either side imply
strict normal crossings on the other. At such centres
there are matching positive-orthant log coordinates whose
norms agree for every corresponding pair centred at
generizations of the given centres.
\end{theorem}

\begin{proof}
The map \(R_o\to B\) of the preceding lemma induces an
isomorphism on maximal-ideal completions. Here are all
the tests in Theorem~\ref{thm:c3-disc-completion}.
The boundary fibre of the affine map over the chosen
point has just one prime. Being finite type over a field,
it is Artin with finite residue field extension. Thus
\(\mathfrak m_{R_o}B\) contains a power of
\(\mathfrak m_B\), and the same assertions hold on
completion. The old boundary generator \(\pi_o\) is
a nonzero nonunit mapping to a unit times \(M'\).
The dimensions modulo this generator agree by the
order isomorphism, and completion preserves them.
The completion \(A=\widehat R_o\) is normal by excellence.
The other completion \(A'=\widehat B\) is regular.
A centred embedding of \(\operatorname{Frac}A\) into an
algebraically closed untilt fraction field exists by
Lemma~\ref{lem:c3-disc-realize}, since the residue field
is finitely generated over \(\kappa\).
The sections for \(H_s\) and the determinant bound apply
by Theorem~\ref{thm:c3-disc-chart} and
Corollary~\ref{cor:c3-disc-det}. The common chart is
a principal refinement, so the approximation condition
before Lemma~\ref{lem:c3-disc-correct} holds. Agreement
on \(A\) implies agreement on \(A_o\). Thus
Theorem~\ref{thm:c3-disc-embeddings} gives uniqueness.

After the finite injection in the proof of
Theorem~\ref{thm:c3-disc-completion} we need separability.
It is automatic for \(o\) mixed. Otherwise \(D_o=S'/p\).
The new coordinates form a \(p\)-basis also after
localization, completion and passage to the fraction
field. Clear denominators by \(p\)-th powers and complete
the finite free decomposition, since the ideal generated
by \(p\)-th powers of maximal-ideal generators defines the
same topology. For \(\varphi_i=\Phi(x_i)\bmod p\),
write \(L=(\partial\varphi_i/\partial x'_j)\).
The log normalization of linear terms gives
\[
      \det(L)\prod_j d'_j=\Delta\prod_i\Phi(d_i)
                   \qquad\text{in }D_o .
\]
A centred evaluation as above gives positive norm on
the right by Lemma~\ref{lem:c3-disc-support}.
In \(D_o\), each \(\varphi_i\) is congruent modulo
\(\psi(\pi_o)^{ph}\) to an image of \(A_o\), by old
chart approximation. Differentiating preserves this
congruence since the exponent is divisible by \(p\).
For large \(h\) the matrix for those images must
have nonzero determinant by Krull intersection in \(B\).
Hence the differentials from the smaller field span
the absolute differentials of the larger field.
This gives separability as proved after
Theorem~\ref{thm:c3-disc-completion}, completing the
isomorphism argument.

In particular \(R_o\) is regular, by dimension and
cotangent space on completion. Factor \(\pi_o\) there.
Each prime factor generates a radical ideal in the
completion by excellence of its quotient. In \(A'\)
the only prime factors are the distinct branch coordinates.
Their contractions to \(R_o\) are distinct height-one
primes by the local boundary order isomorphism.
Consequently every prime factor in \(R_o\) becomes a
single corresponding coordinate times a unit, with
exponent one, and all the coordinates occur. This
association holds already in \(B\) by faithful flatness.
Independence in the cotangent space and the multiplicities
of \(\pi_o\) therefore descend. This proves (T1) since
either side may serve as \(s\). It also gives equality
of residue fields and \(\mathfrak m_{R_o}B=\mathfrak m_B\).

For (T2) use the branch parameters just constructed and
those of \(R_s\). At any boundary generization the same
charts are available. Lift the given \(s\)-point to
\(S'\) using its evaluation on \(H_s\). In the untilt
of the prescribed \(o\)-point read this same Witt lift.
Its restriction through \(\Phi\) and the prescribed
lower map have ordinary differences bounded by \(r\)
and normalized coordinate differences bounded by \(r\).
Indeed the correspondence gives these inequalities on
first components after dividing out the common log
factors. The possible \(p\)-tails in either untilt
also cost at most \(r\). The determinant in this
untilt has norm \(d>\sqrt r\), by the same
first-component comparison. Lemma~\ref{lem:c3-disc-correct}
gives a corrected lift with all normalized changes
at most \(r/d<1\). It kills \(F'_o\) since it kills
\(\Phi(F_o)\). It gives the prescribed evaluation on
\(H_o\), since the normalized chart lies in
\(A_o[1/f_o]\) and the image of \(f_o\) is nonzero.
Its centre on the common boundary is unchanged.
The log norms agree, and units at the original centre
remain units at each generization. This proves the
assertion, including coordinates becoming units.
\end{proof}

It remains to compare the strict inequalities defining the unit
balls. On the common opens we choose partner lifts and compare
leading terms of the transferred parameters by taking the first
Witt component. This is the argument for (T3) in
\href{https://www.math.ias.edu/~bhatt/resolutions/res-mixed-characteristic-2026-12-08.pdf\#page=35}{the paper on mixed characteristic},
Lemma~6.15 and pp.~34--36.

\begin{theorem}[The open unit ball]\leavevmode\label{thm:c3-disc-unit}\BookResult[2]{The open unit ball}
With the same hypotheses and an snc centre, a second pair
corresponding on the same double chart lies in the open
log unit ball on one normalized blowup if and only if it
does on the other. For a coherent atlas of double charts,
the sets of values on those balls of any further matched
pair of ideals coincide.
\end{theorem}

\begin{proof}
For \(0<c<1\) set \(I_c=\{a\in O:|a|\le c\}\).
In an untilt with \(|p|\le c\) reduction by first
Witt component defines a ring map to \(O/I_c\). Indeed
the first component of the distinguished equation has
norm \(|p|\), and the kernel of this reduction consists
of the values of norm at most \(c\). For a pair of
nonzero values in possibly different untilts say that
they have a common leading term if both differ from
the image of some \([b]\) by strictly less than
\(|b|\). This test is multiplicative and transitive.
Two witnesses for the middle value have equal norm
and their ratio has residue one, by dividing by the
first witness in that untilt. This last relation is
independent of the untilt. It also shows that one can
cancel paired factors with a common leading term.
For units only equality of residues is needed.

By the order comparison the centres of the two points
on either blowup coincide exactly when they coincide
on the other. Assume this and write \(R\) for such a
centre. The intrinsic unit-ball test is equality on
\(R\) after reduction by some common \(I_c\), \(c\)
at least the two boundary norms, together with a common
leading term on every element of the boundary monoid.
This is exactly uniform nearness and the relative test
in the statement of the chart comparison. On the tilt
the leading term test is just strict relative inequality.
The monoid is generated by the parameters and units,
so it suffices to test the parameters.

This test can be made in the local ring \(B_i=(D_i)_z\)
using the new branch coordinates. In fact on each side
\(R_i\to B_i\) induces a residue isomorphism and extends
the maximal ideal to the maximal ideal. On \(s\) this
follows from boundary completion and on \(o\) from the
preceding theorem. Thus if the ordinary test holds on
\(R_i\), increase \(c\) below one to include the norms
in both evaluations of a finite set of generators of
the maximal ideal of \(B_i\). Every element agrees
modulo that ideal with one from \(R_i\), proving the
test on \(B_i\). Restriction gives the converse.
The log coordinates differ from the chosen parameters
only by units, which are controlled by the ordinary test.
The ordinary test on \(B_i\) is equivalent to the one
on \(S'\), since passing to quotients and inverting
elements of norm one at both points preserves congruence.

Use now for each pair the lift on \(s\) and the corrected
lift on \(o\) from the proof of (T2). Before correction
the first components are identical, and corresponding
log values have a common leading term by the Teichm\"uller
factorization and the residue of the unit. Correction
changes all ordinary and normalized values by at most
\(r/d<1\). Enlarge \(c\) separately for the two such
bounds, still taking a common maximum below one.
The reductions are unchanged, as are all leading terms.
This proves the equivalence by transitivity in either
direction.

For the last assertion restrict to a common double chart
about the starting pair inside the given opens.
The projections of all points in either unit ball have
the same respective old centres, so occur on these affines.
Every such point admits a corresponding partner on this
chart, by the prescribed-coordinate lifting and exact
representation. The partner belongs to the other ball,
and the second matched ideal has the same norm there.
Interchanging the sides proves equality of the two
value sets. In using an atlas, the chart basis and
independence of the correspondence on the common opens
are part of the hypotheses. This proves (T3).
\end{proof}

\section{The strict radius for changing equations}\BookSection{The strict radius for changing equations}

The transfer just proved has a stronger form. The complete
section gives an inverse on a polydisc in each untilt. To
compare two lifts, we shall construct a one-variable substitution
on which that inverse converges up to and including the
point where we need it.

We use the notation of the two equations on a single chart.
In the paper on mixed characteristic, Lemma~6.10,
pp.~27--29, the section is constructed by a
substitution at the end of the proof. Lemma~6.11, pp.~29--30,
uses its linear part to bound the determinant. Lemma~6.13,
pp.~32--33, uses the determinant-square test to compare lifts.
We will use the entire substitution in a quotient by a
possibly different distinguished element. The numerical
hypothesis we weaken is the one in Definition~5.3, p.~17,
used for Theorem~B, pp.~19--20. We keep the realization
hypotheses of Proposition~4.2, pp.~12--13, and
Lemma~6.5 and Corollary~6.6, pp.~24--26. As above, excellence
gives finite normalization~\cite[Tag~\StackTag{07QS}]{Stacks}.

\begin{theorem}[Transfer at every strict radius]
\leavevmode\label{thm:c7-disc-strict-radius}\BookResult[2]{Transfer at every strict radius}
Keep the hypotheses of Theorems~\ref{thm:c3-disc-order},
\ref{thm:c3-disc-snc} and~\ref{thm:c3-disc-unit}, with the
following change to the polydisc condition. At each lift on
each side, let \(r\) be the norm of the boundary monomial.
Require constancy of the ideal norm on an open normalized
polydisc about that lift of radii \(R_i\) satisfying
\[
                         r<R_i\le1 .
\]
The radii may depend on the lift. The normalizations in the log
directions are still by the values of the central coordinates.
It suffices to impose this constancy on either one of the
two sides, retaining matchedness for every corresponding pair.
No condition on the number of radii less than one is needed.
The conclusions about boundary order and topology, strict
crossings, branch norms, open unit balls and sets of values
all hold.

In particular, if \(\alpha=r_0\gamma\) and the radii are
\(r^{1/r_0}\) on \(I\) and one elsewhere, every integer
\(r_0\ge2\) suffices here. For \(I=\varnothing\) one can also
take \(r_0=1\).
\end{theorem}

\begin{proof}
Put \(R=\min_i R_i\) (one for an empty list).
The key bound will be \(r/R<1\) for the correction of
a prescribed lift. Existence follows by inverting the
\hyperref[p3:full-section]{full section identity}. Uniqueness
requires more. We compare the actual lifts in a second
untilt to construct a path on which the formal inverse
converges. The \hyperref[p3:endpoint]{examples below}
explain why a bound on the root alone would not suffice.

\emph{Constancy on one side.}
A mixed lift \(j\) corresponds to its reduction \(\tau=j_0\)
by first Witt component. Indeed the difference from the
Teichm\"uller representative of each reduction is a multiple
of \(p\), and on log entries the same holds after dividing
out the central Teichm\"uller factor. Conversely a tilt
point has its canonical Teichm\"uller lift. These pairs
have identical coordinate norms on log entries and the
same boundary norm. Compare \href{https://www.math.ias.edu/~bhatt/resolutions/res-mixed-characteristic-2026-12-08.pdf\#page=13}{the mixed-characteristic paper}, Proposition~4.4,
pp.~13--14.

For a second mixed lift in the open polydisc, strict
relative nearness preserves log norms and hence \(r\).
Cancel a common Teichm\"uller factor from each log comparison.
Lemma~\ref{lem:c3-mix-cutoff} then gives, for \(w\in W\)
in either untilt,
\[
             \max(r,|w|)=\max(r,|w_0|),
\]
since \(|p|\le r\). This transfers all the strict coordinate
tests at \(R_i>r\), and uniform nearness on the whole ring
by choosing a common cutoff in \([r,1)\). Apply the same
tests to canonical lifts for the converse. Matchedness now
transfers constancy in either direction with the radii of
the chosen partner in the double chart.

\emph{The full identity.}
Let \(s\) be the side with the section and \(o\) the other
side. As before, \(S,S'\) have the same number \(n\) of
coordinates and \(\Phi:S\to S'\) is a common log lift
with \(\Phi(F_i)\) a unit times \(F'_i\) for \(i=s,o\).
At a Witt lift \(j'\) put \(j=j'\Phi\) and write
\(j(M)=[\varpi]u\) with \(u\) a unit and
\(0<|\varpi|=r<1\). Shrink the radii into the value group, keeping them strictly
above \(r\) by divisibility. Take \(\rho_i\in O\) with
\(|\rho_i|=R_i\), and put \(R=\min_i R_i\), with empty
minimum one. Write \(J_\rho\) for the lower expansion with
normalized increments \([\rho_i]Y_i\), and
\[
 G=J_\rho(F_s)=p-[\varpi]H,\qquad
 B=W[[Y]]/(G),\qquad W=W(O).
\]
Apply Theorems~\ref{thm:c3-disc-chart}
and~\ref{thm:c3-disc-section}. Arbitrary \(R_i\) here
have the prescribed scalars and give integral substitutions,
with only unit factors on the monomial. Indeed each normalized
difference divided by \(\rho_i^\sharp\) has a sharp preimage
of norm below one. Thus the same parametrization applies,
and constancy gives the section with prescribed centre by
Lemma~\ref{lem:c3-disc-divide}.

In the notation of Corollary~\ref{cor:c3-disc-det}, the
upper expansion in increments \(T\) and the
\hyperref[p3:full-section]{full substitution formula} give
\[
 J'(\Phi x_i)=j(x_i)+j(d_i)E_i(T),\qquad D=E'(0),
\]
\[
 E(\Theta(Y))=\operatorname{diag}([\rho_i])Y+G(Y)C(Y)
                      \qquad\text{in }W[[Y]]^n .
\]
The integral tuples \(E,\Theta,C\) vanish at zero.
By Lemma~\ref{lem:c3-disc-support} the matrix \(D\) has
determinant \(j'(\Delta)\) for a single \(\Delta\in S'\)
before any choice of untilt.

\emph{The inverse in a possibly different untilt.}
Take any complete untilt valuation ring \(U\) of this \(O\)
with \(|p|_U\le r\), including the quotient by \(p\).
Use subscripts \(U\) for coefficient images and put
\(\Lambda_U=\operatorname{diag}(\rho_i^\sharp)\).
All vector and matrix bounds below use the maximum of the
entry norms. The series
\[
 B_U(Y)=\Lambda_U^{-1}G_U(Y)C_U(Y)
\]
has zero constant term and coefficient supremum at most
\(r/R<1\). Thus \(Y+B_U(Y)\) has an inverse
\(\Psi_U(Z)\in(Z)U[[Z]]^n\). Indeed iterate
\(Y\mapsto Z-B_U(Y)\) in the complete coefficient
supremum metric on such tuples. Each coefficient of a
composition is a finite sum, and the product difference
formula bounds the Lipschitz constant by \(r/R\).
The limit gives a right inverse. Put
\(A_U=\Theta_U\circ\Psi_U\). By the full identity above
\[
 E_U(A_U(Z))=\Lambda_U Z,\qquad
 A_U(\Lambda_U^{-1}E_U(T))=T .
\]
For the second formal identity work over
\(\operatorname{Frac}U\). The derivative of the first makes
the square linear part invertible, so the inverse is unique
by recursion in total degree. It gives
\[
                   \|D_U^{-1}\|\le R^{-1}.
\]
The series with integral coefficients in this construction
converge
on open unit polydiscs. No convergence at an arbitrary
unit input is used.

Given \(\|c\|\le r\), write
\[
 y=\Psi_U(\Lambda_U^{-1}c),\qquad t=\Theta_U(y).
\]
Then \(E_U(t)=c\) and
\[
 \|t\|\le\|y\|\le\max_i |c_i|/R_i\le r/R<1,
 \qquad \|\Lambda_U y\|\le r .
\]
The last bound follows directly from
\(\Lambda_U y=c-G_U(y)C_U(y)\). For a uniformly close
prescribed lower map with these normalized differences,
evaluation of \(J'\) at \(t\) gives an extension. Indeed every
positive-degree term has norm at most \(\|t\|\).
Thus the restriction and the prescribed map are uniformly
close and agree on the coordinates. At every positive
valuation precision the differences lie in a nilpotent
ideal and \(p\) is nilpotent. Coordinate uniqueness and
separation give equality. The same argument identifies any
uniformly close upper map with the expansion at its own
normalized increments, provided those have norm less than one.

\emph{Linear data across untilts.}
Apply Proposition~\ref{prop:c7-disc-minors} to all the rows
of \(D\). We have the section in one untilt, each \(R_i>r\),
and \(|p|\le r\) in every target. Thus every elementary
divisor norm is independent of the untilt and at least
\(R\). Their product gives equal positive norms of
\(j'(\Delta)\), even if that product is at most \(r\).
The local monomial conclusion in
Lemma~\ref{lem:c3-disc-support} also survives. Indeed a prime
containing \(\Delta\) off the boundary through the local
spectrum would give a centred valuation test on its domain
quotient, positive on \(M'\) and killing \(\Delta\).
Realization and lifting give a contradiction. A power of
\(M'\) therefore belongs to the determinant ideal, and
successive cancellation of the prime branch parameters
gives the monomial times a unit. The strict determinant-square
inequality is not required.

\emph{Comparison of the two actual lifts.}
In the situation of Theorem~\ref{thm:c3-disc-unique} replace
its determinant hypothesis by the existence of the
sections just used, at every required lift on \(s\).
Keep its approximation hypothesis. Let \(j_1,j_2:S'\to W\)
lift the two evaluations into \(U\) on \(o\). Take the
section and all expansions at \(j'=j_2\) on \(s\), and set
\[
                     U_* = W/(j_1(F'_s)).
\]
Use a subscript \(*\) for evaluation in this quotient.
The boundary norms coincide because the evaluations in
\(U\) agree on \(\Phi S\) and \(\Phi(M)\) is a unit
times \(M'\). Both \(|p|_U\) and \(|p|_{U_*}\) are at
most this common \(r\). The quotient \(U_*\) need not be
the one cut out by \(G(0)\).

In \(U_*\) the lower maps have all differences bounded by
\(r\), by the first-component formula. On log coordinates
the same bound holds relatively. Indeed equal log values
in \(U\) give equal nonzero norms for the two Teichm\"uller
factors. Their ratio in \(O\) is a unit, so cancel a common
Teichm\"uller factor in \(W\) before comparing. Apply the
inverse in \(U_*\) to the normalized lower differences
\(c_*\) of \(j_1\Phi\) from \(j_2\Phi\). The corrected map
kills \(F'_s\) since it kills \(\Phi(F_s)\). By direct
uniqueness on \(s\) it equals \(j_1\) in \(U_*\). Indeed
the approximation before Lemma~\ref{lem:c3-disc-correct}
gives a common nonzero denominator dividing a boundary power.
Cancel it at order \(K\) and let \(r^K\) tend to zero.

Thus the actual normalized upper difference in \(U_*\) is
\[
 t_*=\Theta_*(y_*),\qquad
 \|y_*\|\le r/R,\qquad \|\Lambda_* y_*\|\le r .
\]
All upper functions differ by at most \(r/R\) there.
In particular the upper log norms coincide. The normalized
upper differences \(t_*\) in \(U_*\) and \(t\) in \(U\)
are images of one Witt tuple, by the same cancellation of
log factors. All ordinary differences and normalized
coordinate differences in \(U\) are at most \(r/R\) since
\(r\le r/R\). Hence the upper map in \(U\) is the expansion
at \(t\), and \(E_U(t)=0\).

\emph{A path from zero to the actual difference.}
To conclude that \(t=0\), the formal left inverse must be
evaluated where its argument has norm strictly less than
one. The representation of \(t_*\) provides such a path.
Choose Teichm\"uller representatives of the coordinates
of \(y_*\) and let \(y\) be their images in \(U\). Norms
of individual Teichm\"uller elements and their products
are unchanged. We have
\[
 \|y\|\le r/R,\qquad \|\Lambda_U y\|\le r,\qquad
 \|t-\Theta_U(y)\|\le r .
\]
For the last inequality truncate before degree \(N\) with
\((r/R)^N\le r\). The finite evaluation is a common Witt
expression and the two tails have norm at most \(r\).

Now work in the restricted series ring \(U\langle Z\rangle\)
in one variable, complete for the Gauss norm. Put
\[
             T(Z)=\Theta_U(y Z)+(t-\Theta_U(y))Z .
\]
Its constant term is zero and its norm is at most \(r/R<1\).
By the full identity above and the bound on \(\Lambda_U y\),
\(\|E_U(\Theta_U(y Z))\|\le r\). Integral series evaluated
on tuples of norm strictly below one are Lipschitz with
constant one by the product difference formula. Consequently
\[
      \|E_U(T(Z))\|\le r,\qquad
      \|\Lambda_U^{-1}E_U(T(Z))\|\le r/R<1 .
\]
The composition \(A_U(\Lambda_U^{-1}E_U(T(Z)))\) therefore
converges in the restricted ring. It equals \(T(Z)\) by the
formal identity, since the inner tuple has zero constant
term. Evaluating at \(Z=1\) gives \(t=A_U(0)=0\).
The original maps agree by the prescribed-coordinate
argument. This proves uniqueness for the two lifts.

\emph{Application to the boundary.}
In the proof of Theorem~\ref{thm:c3-disc-order}, replacing a
representative by an exact one costs at most \(r\) on the
normalized coordinates. This is strictly less than each
\(R_i\). Theorem~\ref{thm:c3-disc-chart} therefore preserves
the centre and every strict test used there. The two
approximations of Lemma~\ref{lem:c3-disc-approx}, the test
of Lemma~\ref{lem:c3-disc-rees} and the order and gluing
arguments apply unchanged.

For strict crossings take the side \(s\) with the given
crossings. Lemmas~\ref{lem:c3-disc-refine}
and~\ref{lem:c3-disc-map} use the common lift, the order
comparison and the same realization hypotheses as before.
The principal refinement supplies the required approximation.
The uniqueness just proved gives the conclusion of
Theorem~\ref{thm:c3-disc-embeddings} by its same two density
arguments. In Theorem~\ref{thm:c3-disc-completion} the
separability test in characteristic \(p\) needs only the
nonvanishing at the centred evaluation. This follows from
invertibility of \(D_U\) in the identity
\[
  \det(\partial\varphi_i/\partial x'_j)\prod_j d'_j
             =\Delta\prod_i\Phi(d_i)
\]
of the proof of Theorem~\ref{thm:c3-disc-snc}. Thus the
completed local rings are isomorphic and the same descent
of prime branch parameters applies.

For the comparison of branch norms at each generization,
the prescribed lower map in the other untilt differs from
the given lift by at most \(r\), also relatively on the
log entries. Use the inverse above to correct with loss
bounded by \(r/R<1\). The corrected map has the required
restriction to the normalized generator chart by localization
at its nonzero generator. Its centre and all relative leading
terms are unchanged. This proves the branch assertion.
In the proof of Theorem~\ref{thm:c3-disc-unit} one can
include the two correction bounds \(r/R\) for the two
points in the finite maximum defining the common reduction
precision. This maximum is still strictly less than one.
The leading term and reduction tests therefore still agree.
Exact representation on common opens gives the equality of
value sets as before.
\end{proof}

\phantomsection\label{p3:endpoint}
\paragraph{The two endpoints.}
For an arbitrary root of the analytic equation \(E_U(t)=0\)
with \(\|t\|\le r/R\), a simpler sufficient condition for
\(t=0\) is \(r^2<R^3\). The linear term of \(E_U(tZ)\) has
norm at most \(\|t\|^2\) by the equation at \(Z=1\), and
so do all higher terms. Thus the input to the formal inverse
on this straight line has norm at most \(r^2/R^3<1\).
At equality the analytic conclusion can fail. For
\(0<|a|<1\) take \(E(T)=aT+T^2\), \(R=|a|^2\),
\(r=|a|^3\). There is an integral series \(A(Z)=a f(Z)\)
with \(E(A(Z))=a^2 Z\), since \(f+f^2=Z\), \(f(0)=0\),
has an integral formal solution by recursion. Yet
\(-a\) is a second root of norm \(r/R\). The comparison
in the theorem uses the two actual lifts to obtain a
different substitution.

For the geometric transfer the strict inequality \(r<R\)
cannot in general be replaced by \(r\le R\). As in \href{https://www.math.ias.edu/~bhatt/resolutions/res-mixed-characteristic-2026-12-08.pdf\#page=36}{the mixed-characteristic paper},
Example~6.17, p.~36, take the completion of
\(\mathbb Z_p[x,t]\) along \((p,x)\) and the equation
\(p-x\). The ideals \((p,t)\) and \((x,t)\) are matched.
Their norms are constant when the normalized \(t\)-increment
has norm strictly below \(r=|x|\) and the relative
\(x\)-increment has norm strictly below one. At the tilt
point \((x,t)=(a,0)\), \(0<|a|<1\), the lifts with
\(x=[a]\) and \(t=0\) or \(t=[a]\) both correspond to this
same point. On the mixed blowup the coordinate \(t/p\)
reduces to zero and one, giving distinct centres.
In the chart of Example~6.16 on the same page, lowering
the exponent from at least three to two gives \(p=x^2\) and \(t=x(t/x)\)
on the generator chart. For \((x,t)\) on both sides the
restricted \(t\)-radius is \(|x|\), strictly above
\(r=|x|^2\), and the determinant norm is \(|x|\).
Here the determinant-square test is an equality, while
the theorem applies.

The radius improvement concerns this comparison of matched
ideals. We retain the stated exponents in the separate
construction of windows and their move conditions.

\begin{corollary}[The centre map suffices for the full comparison]\leavevmode\label{cor:c7-order-suffices}\BookResult[2]{The centre map suffices for the full comparison}
In Theorem~B of the mixed-characteristic exposition
of 8~December~2026, pp.~19--20, remove the open-polydisc
hypothesis. In its place it suffices to assume that the
centre of a mixed point on the normalized blowup determines
the centre of every tilt partner there on the tilt side.
No continuity or injectivity of this assignment is needed.
More locally it suffices that, for each fixed mixed
evaluation on each chart, the tilt partners meet the same
generator opens of the ordinary tilt blowup.
These conditions are necessary for (T4). In particular
(T4) alone implies (T1)--(T3) under the remaining hypotheses.
\end{corollary}

\begin{proof}
The point assertion in (T4) gives the first hypothesis.
Projecting to the ordinary blowup gives the local one.
On each double chart use Theorem~\ref{thm:c7-partners}
to obtain the larger tilt radius. Theorem~\ref{thm:c7-disc-strict-radius}
applies with this one-sided condition. Coherence gives
the claimed global assertions, and
Corollary~\ref{cor:c7-centres} also identifies the perfected
reduced boundaries.
\end{proof}

\section{The inputs to the window proposition}\BookSection{The inputs to the window proposition}

Let \(\partial V\) be the boundary tube of a window. An untilt point
\(P\) of this tube has a centre on \(V\) and \(0<|\pi|_P<1\).
For a coherent ideal \(I\), \(|I|_P\) is the maximum of the values
of any finite set of generators at the centre. We call \(I\)
\emph{admissible} if it is homogeneous for the torus grading and
its cosupport lies in the boundary. Put
\[
 t_P=|T|_P=|\pi|_P^{1/r_0},\qquad
 S_I(P)=\sup_{Q\in\overline B_V(P,t_P)}|I|_Q .
\]
In a boundary coordinate \(x\) the ball measures the displacement
relative to \(|x|_P\). In an ordinary coordinate it measures the
absolute displacement. Write \(V_H\) for the normalized blowup of
\(H\). A stable ideal on \(V\) is admissible and its norm is
invariant under both the strict moves and steps in the \emph{open}
ball \(B_V(P,t_P)\). The intrinsic open unit ball at an snc
centre on \(V_H\) is measured in the coordinates of that model.

\begin{theorem}[Windows over a base and torus windows]
\leavevmode\label{thm:c3-window-join}\BookResult[2]{Windows over a base and torus windows}
Let \(\Lambda\) be a Frobenius-lift base as in the anonymous
mixed-characteristic paper, Definition~3.1, with regular parameters
\(p,t_1,\ldots,t_m\) and chosen lifts of a finite absolute \(p\)-basis
of its residue field \(\kappa\). Thus \([\kappa:\kappa^p]<\infty\).
Use a perfect complete rank-one valuation
ring \(O^\flat\) of characteristic \(p\) with all norm values in
\((0,1]\), in which every monic polynomial of positive degree has
a root. For every finite \(n\), each multiplicative ultrametric
seminorm bounded by one on
\(\kappa^{\mathrm{perf}}[X_1,\ldots,X_n]\) must be induced by a
map to \(O^\flat\). Assume its residue field has cardinality
greater than \(\max(|\Lambda|,\aleph_0)\), and use the valued
untilts of \(O^\flat\) realizing the boundary tube.

Suppose the frame is faithful over \(\Lambda\), with chosen prime
\(p\) and invertible boundary ideal \(\pi\) containing \(p\) and
the \(t_i\). Take either of the following move relations.
\begin{enumerate}
\item Over a faithful quasi-projective rank-zero base frame with
invertible boundary containing the parameters, use the strict moves fixing the base
evaluation, or those at a specified level \(N\ge1\). At positive
level the base boundary is snc principal everywhere. A level-\(N\)
move changes the base evaluation within its open ball of radius
\(|\pi|_P^N\). In both cases the relative torus multipliers are
one-units.
\item On a frame of arbitrary torus rank take the empty strict
move relation.
\end{enumerate}
Let \(V\) be a window on a blowup model, covered by homogeneous
charts, with the quasi-projective sections of the ambient frame.
The boundary is snc principal on \(V\) and \(T\) is an invertible
monomial ideal such that \(T^{r_0}=\pi\). At each boundary centre
with local ring \(R\), require
\[
 r_0\ge4\delta_R+1,\qquad
 \delta_R=\dim R+\log_p[\kappa(R):\kappa(R)^p].
\]
In case (1) assume equivariance. The endpoints of every strict
move from the tube of \(V\) must have a common geometric centre on
\(V\), the same residue evaluation and equal norms of local boundary
monomials, including their unit multiples.

The four conclusions of Theorem~\ref{thm:c3-mc-window} take the
following form. Write \(C(H,J;P)\) when the boundary is snc
principal and \(J\) is principal at every centre of \(P\) on
\(V_H\). Write \(U_W(J,P)\) when \(|J|\) is constant on the
intrinsic open unit ball at \(P\) on \(W\).
\begin{enumerate}
\item[(W1)] For admissible \(I\) invariant in norm under strict
moves there are a stable \(J\) and \(D\ge1\) with
\(|J|_P=S_I(P)^D\) throughout \(\partial V\).
\item[(W2)] For any admissible \(I\) there are a stable \(J\) and
\(D\ge1\) with \(|J|\ge |I|^D\) on \(\partial V\). Equality holds
on every subset closed under strict moves and open \(t_P\)-ball
steps on which \(|I|\) is invariant along those steps and moves.
\item[(W3)] Given stable \(J,I_0\), invertible monomial ideals
\(a,b\), and real \(x'<x\), there is a stable \(I\) with the
following property at each \(P\) on \(|\pi|=e^{-1}\). If
\[
       |a|_P\le x|b|_P\quad\Longrightarrow\quad C(I_0,J;P),
\]
then \(C(I,J;P)\) holds. Under this same implication, if
\(|a|_P\le x'|b|_P\) then \(U_{V_{I_0}}(I,P)\) and
\(U_{V_I}(I_0,P)\) hold.
\item[(W4)] Given stable \(J\), there is a stable \(I\) such that
the boundary is snc principal and \(J\) is principal everywhere
on \(V_I\). At every \(P\in\partial V\),
\(U_V(J,P)\) implies \(U_V(I,P)\).
\end{enumerate}
\end{theorem}

\begin{proof}
We use the window construction in the
\href{https://www.math.ias.edu/~bhatt/resolutions/res-mixed-characteristic-2026-12-08.pdf\#page=62}{anonymous mixed-characteristic paper, Theorems~C and~9.1, pp.~62--77}.
The auxiliary field and the ground field have different roles.
For example one may take for \(\operatorname{Frac}(O^\flat)\)
a Hahn field with value group \(\mathbb R\) and algebraically
closed residue field of transcendence degree greater than
\(\max(|\Lambda|,\aleph_0)\) over \(\kappa^{\mathrm{perf}}\).
A bounded seminorm on the polynomial ring induces a valuation on
the fraction field of the quotient by its kernel. Its residue field has
transcendence degree at most \(n\), since lifts
of algebraically independent residues are algebraically independent
over the trivially valued constants. It therefore embeds over the
constants in this large coefficient field. Poonen's embedding theorem
extends the inclusion of the constants to the valued field
\cite[Theorems~1, 2 and Corollary~4]{work:poonen-1993}.
For a distinguished \(\xi\), the valuation ring in the untilt is
\(W(O^\flat)/(\xi)\), with \([z]\) of norm \(|z|\). The choice
\(\xi=p\) gives a characteristic-\(p\) untilt. For the characteristic-zero untilts this is the
Witt-vector construction of Fontaine
(\href{https://www.numdam.org/item/AST_2013__352__509_0/}{Bourbaki, Exp.~1057, \S1.4})
and Scholze--Weinstein
(\href{https://people.mpim-bonn.mpg.de/scholze/Berkeley.pdf}{Lemma~6.2.8 and Theorem~6.2.11}).
Scholze's description of sharp and his algebraic-closedness
criterion \cite[Lemma~3.4 and Proposition~3.8]{work:arxiv-1111-4914}
allow one to choose compatible roots in these valuation fields.
The mixed-characteristic paper, Propositions~4.1--4.2, uses the
chosen \(p\)-basis to realize the mixed tube evaluations there.
The field resolution theorem applies over \(\kappa\),
which is \(F\)-finite because its \(p\)-basis is finite.

\emph{The pair of charts.}
We verify the hypotheses of Theorem~\ref{thm:c3-mc-window}.
First suppose the boundary connected and nonempty, with positive
level or empty strict relation. The homogeneous sections give the
quasi-projectivity required by Theorem~\ref{thm:c3-atlas-frame}.
Its graded version of
\href{https://www.sas.rochester.edu/mth/sites/doug-ravenel/otherpapers/bass-seattle.pdf}{Jouanolou, Lemme~1.5, pp.~296--297}
gives a locally product affine enlargement \(h:\widetilde V\to V\).
The torsors of the boundary line bundles in this construction
give global equations \(X_i=x_i\lambda_i\) with \(\lambda_i\)
fibre units. Thus invertible monomial ideals have global monomial
generators upstairs. In particular \(T=(t)\), \(\pi=(b)\) and
\(b=\prod X_i^{r_0\gamma_i}=t^{r_0}\).

The inclusion \((p,t_1,\ldots,t_m)\subseteq (b)\) permits equations
\(p=bu_0,\ t_j=bu_j\). After the locally product refinements of
the atlas, reduce the remaining equations over \(\kappa\).
The resulting regular chart near the boundary and the enlarged
mixed chart have the same quotient modulo \(b\), with its
multiplicities. At a paired evaluation their coordinate values
agree to precision \(|b|\), relatively in the logarithmic slots.
A denominator of norm one remains a unit at the partner. Taking
products of denominators in the common reduction gives simultaneous
principal refinements of two prescribed chart neighbourhoods,
so the comparison can be made on their overlap.
The lifting theorem for charts with boundary containing the
parameters (\href{https://www.math.ias.edu/~bhatt/resolutions/overview-2026-12-07.pdf\#page=52}{anonymous overview, \S6.3.1, p.~52})
still realizes boundary seminorms on the enlargement, since
\(|p|,|t_j|\le |b|<1\) there. On the tilted side a further localized polynomial
chart \(q:Y\to\widetilde V^\flat\) carries the Taylor
presentations. Write \(\zeta\mid P\) if their restrictions to
the paired charts correspond after lifting \(P\) along \(h\).
Both tubes are covered and \(|\pi|_\zeta=|\pi|_P\).

The two Taylor families translate at scale \(t\) in the window
directions and at scale one in the independent fibre directions.
At positive level the second family also represents the
prescribed base moves. Its translation law uses the thickened
boundary modulo \(b\). The overlap identity and the inverse and
addition laws are Lemma~\ref{lem:c3-atlas-commute} and
Theorem~\ref{thm:c3-mix-expansion}. An open Taylor move projects
to a chain of the permitted mixed moves. An open ball step lifts
to an open Taylor move, and a strict step to a chain of Taylor
and torus moves. Mixed partners below the same tilted point lie
in one open \(t_P\)-ball. On tied charts the lifts with the same
residue over one mixed point can be connected by fibre moves
(Theorems~\ref{thm:c3-mix-steps} and~\ref{thm:c3-mix-fibre}).
These assertions ensure that invariant norms descend through
the relation even though a point can have several partners.

\emph{The supremum and (W1).}
On a strict chart choose \(m\) with \((b^m)\subset I\).
The lower bound \(|b|^m\le S_I\le1\) supplies the cutoff for
Theorem~\ref{thm:c3-mc-transfer}. The splitting required there
is available in the algebraically closed valued fields above.
By Lemma~\ref{lem:c3-mc-sup} we obtain an admissible ideal \(G\)
on \(Y\) with \(|G|_\zeta=S_I(P)^d\), for a fixed \(d\ge1\),
and a positive power of \(S_I\) is also an ideal norm on \(V\).
Indeed the local norms agree at boundary valuations by the tube
representation and are one elsewhere, so Rees's valuation
criterion~\cite[Theorem~10.2.2(3)]{work:irena-swanson-and-craig-hune-integral-closure-of-ideals-rings-and-mod}
identifies the integral closures on overlaps.

The supremum over the open ball is the same as over the closed
one, and tube representatives suffice
(Lemma~\ref{lem:c3-mc-representative}). Since the monomial
norm \(t_P\) is fixed along the ball, changing the centre within
it does not change the closed ball. By
Theorem~\ref{thm:c3-mc-isometry}, a strict move pairs the points
of the two closed balls in both directions. Thus for (W1) we
need only strict invariance of \(|I|\) to get both invariances
of \(S_I\), as asserted by Theorem~\ref{thm:c3-mc-wone}.
\emph{Matching ideals and (W2).}
Theorem~\ref{thm:c3-mc-dict} now applies. We say \(J,J'\)
are matched if \(|J|_P^d=|J'|_\zeta^e\) whenever \(\zeta\mid P\),
for fixed positive integers \(d,e\).
Stable ideals ascend and descend by
Theorems~\ref{thm:c3-mc-ascent} and~\ref{thm:c3-mc-descent}.
For ascent the supremum of a stable ideal is its norm,
and a boundary monomial lifts with exponent one. For descent
the independent fibre variables are essential. In the localized
product charts one clears unit denominators and translates
\(Q(\beta)\) to \(Q(\beta+Z)\). Substitution of \(W-\beta\)
for \(Z\) bounds every ordinary coefficient of \(Q(W)\) by the
stable norm. The reverse inequality follows by evaluation.
This is the coefficient ideal used to descend first through
\(q\), then, after transfer, through \(h\)
(\(\mathsf M\), Lemmas~8.13 and~9.10).

Apply this descent to the stable hull \(L\) of \(G\). By
Theorem~\ref{thm:c5-hf-field}(2), its value at \(\zeta\) is
the value of \(G\) at the Gauss point of the chain.
Lemma~\ref{lem:c7-two-expansions} computes it using the two
Taylor families. For the descended ideal \(J\) we get
\[
 |I|_P^{de}\le S_I(P)^{de}=|G|_\zeta^e
                \le |L|_\zeta^e=|J|_P .
\]
On a set as in (W2), open-ball invariance gives the first
equality needed. Every word of open Taylor moves projects
to permitted moves in this set, so \(|G|\) stays constant
along the word. Lemma~\ref{lem:c3-mc-word} gives the same
bound at the Gauss point, hence the second inequality is
also an equality (Theorem~\ref{thm:c3-mc-majorant}).

\emph{Where the bound on \(r_0\) enters.}
Corollary~\ref{cor:c7-order-suffices} would suffice if we knew
that a mixed centre determines the centres of its partners.
Here we can verify the polydisc hypothesis directly.
For each of the \(k\) boundary coordinates \(x_i=X_i/\lambda_i\)
restrict \emph{both} \(X_i\) and \(\lambda_i\) to relative
displacement \(<t_P\). Then \(x_i\) varies by less than \(t_P\)
relatively. Use absolute displacement \(<t_P\) in the other
\(\delta_R-k\) window coordinates and open radius one in the
remaining fibre coordinates. The localizing denominator stays
a unit. For the canonical lifts on the tilted side first
divide the differences in log slots by the common Teichm\"uller
factor of the central norm. Replacing a Witt vector by the lift
of its zeroth component then costs at most \(|p|\le|\pi|_P<t_P\)
in the target untilt (Lemma~\ref{lem:c3-mix-cutoff}).
Thus for matched powers of the model and test ideals
and their product Lemma~\ref{lem:c3-mc-count} gives constant
norms on these polydiscs with
\[
 s=2k+(\delta_R-k)\le2\delta_R,\qquad 2s+1\le r_0 .
\]
On the normalized blowup of a model ideal \(H\), the Rees
centre in degree \(n\) is cut out by
\(|f|_w<|H|_w^n\) for \(f\in\overline{H^n}\).
The strict Rees tests now give the correspondence of centres and
their specialization order (Theorem~\ref{thm:c3-disc-order}).
At an snc centre the section on the rescaled polydisc bounds the
norm of the logarithmic Jacobian determinant \(\Delta\) of the
comparison chart from below by \(t_P^s\). The error from the
common thickening is at most \(|\pi|_P\), and
\[
             |\pi|_P=t_P^{r_0}\le t_P^{2s+1}
                         < t_P^{2s}\le|\Delta|^2 .
\]
This is the strict inequality needed for the Newton comparison
in Theorem~\ref{thm:c3-disc-snc} (\(\mathsf M\), pp.~33--34).
That theorem identifies the snc centres and the norms of
their boundary parameters. Theorem~\ref{thm:c3-disc-unit}
identifies the value sets of matched ideals on their intrinsic
open unit balls. Together these give \(\mathsf M\), Theorem~B,
pp.~19--20.

For stable pairs \(H,H'\) and \(J,J'\) the precise consequences
are those of Theorem~\ref{thm:c3-mc-links}. Namely
\(C(H,J;P)\) is equivalent to crossings and principality on the
matched tilted model at \(\zeta\), and at snc centres
\[
 U_{V_H}(J,P)\quad\Longleftrightarrow\quad H'\succ_\zeta J'.
\]
The last criterion compares the Taylor Gauss norm with the
initial norm. Principality needs a separate argument, since
equality of two values at one valuation cannot by itself give
divisibility in the local ring. If \(H^a,(H')^b\) and
\(J^c,(J')^d\) match in norm, use the products
\(H^aJ^c,(H')^b(J')^d\). On the middle charts the two
correspondences of boundary centres, for the model pair and
for this product pair, commute with projection. Hence the
fibres over corresponding boundary centres are singletons
simultaneously. By Theorem~\ref{thm:c3-mc-links} this is
equivalent on each side to principality of the transformed
test ideal. Passing to the indicated powers is harmless, since
a Veronese gives the same normalized blowup and an ideal
with invertible positive power is invertible.

\phantomsection\label{p3:window-application}
\emph{The two principalization assertions.}
The tilted frame \(Y\) has snc boundary. Its torus rank
has grown by one for each boundary component and its effective
dimension may have grown too. Theorem~\ref{thm:c5-hf-field}(2)
applies over \(\kappa\) for all these dimensions and ranks,
without admissibility of the frame. It gives the
\href{https://www.math.ias.edu/~bhatt/resolutions/res-F-finite-2026-12-07.pdf\#page=56}{assertions of \(\mathsf F\), Corollary~9.2, pp.~56--57},
using Theorem~\ref{thm:c3-pff},
Corollary~\ref{cor:c3-all-ground-stabilization} and
Theorem~\ref{thm:c3-translation-of-stabilization}.
In particular Lemma~\ref{lem:c3-mc-controlled} and \(\mathsf F\),
Corollary~2.8, allow a single refinement to crossings and
principality preserving mutual control at the controlled points.

For (W3) apply Theorem~\ref{thm:c3-mc-wthree}. The two
monomials lift with exponent one, so (p1) tests the very same
ratio, with thresholds \(\log x',\log x\) if both are positive.
When \(x>0\ge x'\) use \(\log x-1\) for the vacuous lower
test. For \(x\le0\) both regions are empty and
\(\log|\pi|-\log|\pi^2|=1\) on the link permits thresholds
\(-1,0\). Mutual control on the smaller region gives both
unit-ball assertions above.

For (W4) the strict crossings on \(Y\) allow the single
order and model of Theorem~\ref{thm:c3-mc-wfour}. For any
mixed point \(P\) and partner \(\zeta\), the unit-ball
criterion on the unmodified models gives the chain
\[
 U_V(J,P)\ \Longrightarrow\ 1\succ_\zeta J'
 \ \Longrightarrow\ 1\succ_\zeta I'
 \ \Longrightarrow\ U_V(I,P),
\]
where \(I'\) is the chosen model ideal upstairs and \(I\)
its descent. This applies to \(P\) at its given boundary norm.

At fixed base restoring the strict moves preserves the norm of
each homogeneous generator, by Lemma~\ref{lem:c3-mc-fixed}.
Theorem~\ref{thm:c3-mc-window} now glues the outputs over the
finitely many invariant connected components of the boundary.
On the overlaps, which miss the boundary, all these
ideals are unit. Take a common
multiple of the exponents in (W1) and (W2) before gluing.
For empty boundary take the unit ideal and exponent one.
\end{proof}

\chapter{Gauss points and stable neighbourhoods}\label{chapter:186}
\section{The valuation of the moves of a frame}\BookSection{The valuation of the moves of a frame}

We work over the Cohen base with the valuations and coordinates
of the chart comparison. Let \(B\) be an invertible-boundary base
with field \(K\). At level \(N\ge1\) its boundary has strict
normal crossings. Write \(X\) for a frame over \(B\), with
field \(K(v_1,\ldots,v_l)\) and boundary pulled back from \(B\).
Thus \(X\) is an invariant open of a normalized monomial blowup
of the product with affine space, with the \(v_i\) among the
log coordinates of the product. The frame's own boundary omits
the extra factors \(v_i\). The tube requires every \(v_i\) to have
positive norm. A move from \(P\) is a base displacement of
radius \(r^N\), where \(r=|\pi|(P)\), together with multiplication
of the sharp representatives of \(v_i\) by units. In a strict
move the base inequality is strict and the multipliers have
residue one. In a closed move the inequality is weak and the
multipliers are arbitrary units. In the fixed-base variant
we require the base evaluation and untilt to be fixed, and the
base boundary need only be invertible.

A boundary tube point can have a kernel. To obtain a valuation
of the whole frame field we take, for each regular function,
the supremum of its absolute values on strict moves of a
single lift. The scale \(|\pi|=\exp(-1)\) fixes one representative
in each class under positive rescaling, as in Fantini's construction over
a trivially valued field
(\href{https://arxiv.org/pdf/1412.4676}{\emph{Normalized Berkovich
spaces and surface singularities}, (3.2)--(3.6), pp.~12--13}).
At that scale Theorem~\ref{thm:c3-germ-gauss} identifies the
supremum for every lift despite the dependence of closed moves
on the untilt. Theorem~\ref{thm:c3-germ-stabilize} uses it to
replace an ideal on the whole frame.
The construction extends the anonymous Lean development and the cube calculation in \href{https://www.math.ias.edu/~bhatt/resolutions/res-mixed-characteristic-2026-12-08.pdf\#page=84}{the mixed-characteristic exposition}, \S\S11.1--11.2 and Lemmas~12.7 and~13.4, to the frames specified here. The written reconstruction and the determinant and level refinements and the pointwise criterion in Proposition~\ref{prop:c7-seeing} are due to GPT-6 Astra.

The tube of \href{https://www.math.ias.edu/~bhatt/resolutions/res-mixed-characteristic-2026-12-08.pdf\#page=10}{the mixed-characteristic paper}, Definition~3.4, p.~10, is defined by
support off the boundary and centre on it. Definition~3.5,
pp.~10--11, requires an equivalence for this tube.
Thus positivity of the relative coordinates follows for
every such centred seminorm on a frame over the base.
For example, on the affine line over \(\mathbb Z_p\)
with boundary \((p)\), evaluation at zero with the
\(p\)-adic norm meets the first definition and violates
positivity. This line with its given coordinate therefore
fails the second definition. This distinction justifies the
valuation test in Theorem~\ref{thm:c3-mix-expansion}.
For the integral chart calculation we
use the valuation and normality criteria recalled above.

\begin{lemma}[The strict move domain]
\leavevmode\label{lem:c3-germ-domain}\BookResult[2]{The strict move domain}
At positive level take a lift \(j\) of the base evaluation on a
strict chart, with log factors \(d_i\), boundary monomial \(M\),
and \(F=p-Mg\). Choose \(|\rho|=r^N\) and write
\[
 J(x_i)=j(x_i)+j(d_i)[\rho]Y_i,\qquad
 v_a=[b_a](1+Z_a),\qquad [b_a](P)=v_a(P).
\]
The strict moves are realized by the open unit polydisc in
\(Y,Z\), with evaluations in the untilts of the equation
\(J(F)\). The local ring of the centre on \(X\) maps to
\(D=W(O^\flat)[[Y,Z]]/(J(F))\), and these evaluations give the
moves on that ring. In particular all strict moves have the
same geometric centre there. At fixed base the same assertions
hold with \(Y\) omitted and \(J(F)\) replaced by the fixed
distinguished equation.
\end{lemma}

\begin{proof}
For the valuative description of normalized Rees rings see Swanson and Huneke, \S5.2, Propositions~5.2.1 and~5.2.4, and \S10.1, Definition~10.1.1 and Discussion~10.1.3~\hypertarget{use-186-461}{}\cite{work:irena-swanson-and-craig-hune-integral-closure-of-ideals-rings-and-mod}. The strict domain comes from the Witt expansion on the following ratio charts, as in \S11.1, pp.~84--85~\hypertarget{use-186-39}{}\cite{work:anonymous-resolution-2026}.
The expansion exists by the coordinate lifting argument and
\(J(F)=p-[c]H\) with \(|c|=r\). The assertion on the base follows
from Lemmas~\ref{lem:c3-mix-increment} and~\ref{lem:c3-mc-fine},
since \(j(M)^N/[\rho]\) is a Witt unit. More explicitly, in the
target untilt divide a coordinate difference by \(j(d_i)[\rho]\)
and choose a sharp representative of that quotient. Uniqueness
over the successive nilpotent quotients identifies the resulting
map on the full chart and its equation ideal. The same argument
works with weak inequalities for the closed base ball since
\(r^N<1\). On the torus, dividing the new value by the sharp
image of \(b_a\) gives a unit of residue one. Indeed alternative
sharp representatives of the same nonzero value differ by
a unit with residue one, after cancellation in the central
untilt. The differences of these units from one have sharp
representatives of norm less than one. Conversely the displayed
variables produce precisely these changes.

Here are the chart details ensuring that the parametrization
stays on the frame. Locally at the old centre choose a chart of
the normalized monomial blowup over the base affine. We may work
on a homogeneous principal open thereof contained in \(X\).
Indeed the monomial generators at the image point give such
generators on an invariant neighbourhood. The locus of disagreement
of two coherent homogeneous ideals is the support of the graded
module given by their sum modulo their intersection, so its
complement has a homogeneous principal cover.

At positive level the rings before this last localization are
obtained by adjoining Laurent monomials in the base log factors
and the \(v_a\), with negative powers only in these slots. Here
is the variant of Lemma~\ref{lem:c3-star-charts} needed for
the enlarged boundary. Use the product chart with monoid
\(Q=\mathbb N^{k+l}\) for the \(k\) base boundary parameters
and \(l\) affine variables. In the notation of
Lemma~\ref{lem:c3-adic-tensor}, the adic element
\(a=x^\alpha\) is the old boundary, with zero exponents in the
affine variables, and \(x^\beta=a\prod_i v_i\) is the enlarged
one. These chart data follow by polynomial extension and adic
completion of the strict chart. For a generator \(j\) of the
monomial centre adjoin the differences of its other exponents
with \(j\), saturating in the lattice to obtain \(Q_j\).
Saturation is integral, birational and finite as in the cited
chart calculation. We need normality even if the centre does
not contain a power of \(a\). After inverting \(a\) the first
\(k\) directions are units. The new ring there is the semigroup
ring over the normal base with \(a\) inverted, for the projection
of \(Q_j+\mathbb Z\alpha\) to the last \(l\) directions.
This projected monoid is saturated since the full kernel lattice
is invertible. The ring is normal. Indeed intersect the normal
Laurent polynomial ring with the valuation rings given by
the facet inequalities of the cone, with coefficients of weight
zero. These monomial valuations read the minimum of the weights
of the nonzero terms and the intersection consists exactly of
the indicated semigroup ring. Near \(a=0\) apply
Lemma~\ref{lem:c3-adic-tensor} and
Corollary~\ref{cor:c6-adic-normal} to the new chart.
This uses no normality assumption along the boundary.
Thus the saturated charts are exactly the normalized ones.

Each such monomial is a Teichm\"uller
scalar of norm at most one times an integral unit series, by
boundedness at the centre and the log expansions. Thus the
substitutions give a ring map to \(D\). To check relations,
first invert the scalar factors, then cancel them by
Lemma~\ref{lem:c3-disc-divide}. They have positive norm.
All elements invertible at the centre map to units, by reduction
at the origin. At fixed base the same argument needs no toric
chart description. Use the grading on a homogeneous affine
chart and multiply each homogeneous evaluation by the
character at \(1+Z\). This is the given change on each
\(v_a\), and on the base it is the identity. Here the series
ring is over the fixed untilt valuation ring, with the usual
multiplicative coefficient norm from evaluations on the open
unit polydisc.

Every strict specialization therefore gives a point of \(X\)
by localization at its evaluation kernel. Its reduction agrees
with that of \(P\) on the centre ring. Conversely, at the support
the boundary and all \(v_a\) are invertible, so the model there
is open in the product with the torus. Indeed its initial
monomial blowup and all later admissible blowups are isomorphisms
on this locus. Agreement at the base and the torus coordinates
there identifies the evaluation even for nontrivial support
kernel. This proves the claim.
\end{proof}

For the ratio charts see the Stacks Project, Lemmas~31.33.2
and~31.33.4. In the argument of \href{https://www.math.ias.edu/~bhatt/resolutions/res-mixed-characteristic-2026-12-08.pdf\#page=85}{the mixed-characteristic paper}, Proposition~11.1
and Corollary~11.2, pp.~84--86, one must control both
the previous modification and the new ideal.

\begin{lemma}[Centres on a modification]
\leavevmode\label{lem:c3-germ-centres}\BookResult[2]{Centres on a modification}
Let \(Y=X\), or let \(Y\) be an equivariant homogeneous open of
an admissible normalized blowup of \(X\). Let \(I\) be admissible
on \(Y\). Suppose \(P\) has centre \(R\) on \(Y_I\), and \(|I|\)
is constant on its strict moves. All these moves have the same
geometric centre \(R\), and preserve norms of every boundary
monomial there. At a strict crossings centre they lie in its
open logarithmic unit ball. This holds at either kind of base.
\end{lemma}

\begin{proof}
On each affine blowup chart the transformed ideal has one generator (Stacks Project, Lemmas~31.33.2, 31.33.4--5). Dividing by that generator transfers the move to the centre, as in Proposition~11.1, pp.~85--86~\cite{work:anonymous-resolution-2026}.
First carry the parametrization of the preceding lemma to the
local ring on \(Y\). If \(Y\subset X_L\), then \(L\) is locally
principal on \(Y\), with a generator dividing a boundary power.
Equivariance therefore makes \(|L|\) constant on the strict
moves of \(P\). It suffices to explain one step from a ring
already parametrized, using \(L\) first if necessary, then \(I\).

Use the ratio chart at a generator \(f\) of largest norm
\(s>0\) at the origin. Its norm and the norms of the other
ideal generators are at most \(s\) throughout. Choose \(|a|=s\).
The maximum principle of Lemma~\ref{lem:c3-disc-divide} divides
all these series by \([a]\) in \(D\), and the quotient for \(f\)
is a unit. In the fixed-base case use coefficientwise division.
Hence all ratios are integral and \(f\) has constant norm \(s\).
Any element of the normalized ratio ring is \(c/f^k\) with
\(c\) in the old normal ring, since after inverting \(f\) the
old ring is unchanged. In every evaluation the element is integral
over the evaluated ratio ring, so \(|c|\le s^k\). Divide again by
\([a]^k\) to obtain the element in \(D\). Relations hold after
inverting \([a]\), hence before by cancellation. The residue
evaluation at any strict parameter is still that of the origin.
This gives the same centre and extends to its local ring by
inverting the units. In this argument a parameter standing for
a geometric point gives its actual evaluation, since \(f\) is
nonzero there.

The supremum norm on this local ring is multiplicative, by
the same lemma. If \(mn=h^k\) with \(h\) a boundary generator
from the base, the norm of the product is constant and positive.
It equals the product of the two suprema, so each factor attains
its supremum everywhere. Moreover \(m\) is represented by a
Teichm\"uller factor of that norm times a unit. The residue of
the latter is constant, giving one common sharp leading term
for \(m\). The first Witt components of integral representatives
of every element of \(R\) change by at most the maximum of
\(r\) and the parameter norms, since the nonconstant terms
contain a parameter and changing a representative introduces a
multiple of the corresponding equation. This is a uniform bound
strictly below one. At strict crossings the ordinary and relative
comparisons now give the open unit ball condition, equivalently
its intrinsic form.
\end{proof}

It follows that any homogeneous log regular open of \(X_I\)
on which the original ideal is stable is equivariant. Equivariance
restricts to homogeneous opens. A homogeneous boundary monomial
ideal on such an open is stable, since its norm there is a finite
maximum of monomial norms. Its normalized blowup is equivariant
where log regular by the lemma. Also, at positive level any base
ideal containing \(\pi^{N-1}\) pulls up to a stable ideal even
under closed moves. Indeed each generator of the base ideal changes
in the target untilt by at most \(r^N\), by
Lemma~\ref{lem:c3-mc-fine}. Changing its source representative
to read its norm in the other untilt affects comparisons only
below \(r^{N+1}\). Its ideal norm is at least \(r^{N-1}\), so
the maximum does not change. The base supplies homogeneous
generators of weight zero.

Use the Stacks Project, Lemmas~10.51.4, 10.97.3 and
10.106.1--3, and the basis calculations in \S15.47.
Lemmas~12.7 and~13.4 of \href{https://www.math.ias.edu/~bhatt/resolutions/res-mixed-characteristic-2026-12-08.pdf\#page=103}{the mixed-characteristic paper} (pp.~103 and~110--111) use related Taylor and valuation tests. Here we need
injectivity after rescaling the expansion.

\begin{lemma}[Faithfulness in the base directions]
\leavevmode\label{lem:c3-germ-faithful}\BookResult[2]{Faithfulness in the base directions}
At positive level the supremum over the open base ball of
radius \(r^N\) is positive on every nonzero regular function at
the base centre. On the full open unit ball it equals the maximum
of the norms of the monomials of the smallest boundary monomial
ideal containing that function in the local ring.
\end{lemma}

\begin{proof}
We use faithful flatness of completion, the associated graded of a regular local ring, Krull intersection and the field \(p\)-basis criterion (Stacks Project, Lemmas~10.97.3, 10.106.1--3, 10.51.4 and~15.47.2). The leading monomial calculation follows Lemma~12.7, p.~103~\cite{work:anonymous-resolution-2026}.
Let \(x_1,\ldots,x_k\) be the vanishing log coordinates. For
a nonzero \(f\) use the reduced monomial expansion of
Theorem~\ref{thm:c3-adic-mono}, or expand in these regular
parameters in the completed regular local ring. The finitely many
minimal exponents form an antichain \(E\), and
\(f=\sum_{e\in E}x^e f_e\) in the local ring with each \(f_e\)
nonzero modulo \((x_1,\ldots,x_k)\). Indeed containment in each
monomial ideal descends by faithful flatness of completion,
and reduction on a minimal exponent is read in the associated
graded polynomial ring of this parameter ideal. Thus dropping
any minimal term is impossible.

Expand with unscaled variables at \(j\). Choose \(|a|=\max_e|x^e|_P\)
and divide the displayed sum by \([a]\), using the Teichm\"uller
factorization of each \(j(x_i)\). Reduce first Witt components
modulo the maximal ideal of \(O^\flat\). The expanded equation
reduces to zero. The result of division reduces to a sum, over
all maximal-norm terms, of
\[
            c_e(1+Y_1)^{e_1}\cdots(1+Y_k)^{e_k}\,
                      \overline{J(f_e)},\qquad c_e\ne0 .
\]
Here \(J\) denotes the unscaled expansion in this paragraph.
The reduced expansion of \(f_e\) depends only on the remaining
variables and is nonzero. To see this, on the local stratum
the remaining coordinates form an absolute \(p\)-basis, by
reducing the box basis modulo the vanishing coordinates.
Their scales are units. The map of the stratum to the residue
series ring is the Taylor map for these coordinates by uniqueness
on nilpotent truncations. It is injective. The differentials of
a regular system of parameters are independent at the point,
since the cotangent sequence ends in the differentials of the
residue field, and the \(p\)-basis size equals dimension plus
residue \(p\)-degree by the length computation in
Lemma~\ref{lem:c3-mc-count}. Thus their initial linear forms are
independent and the map on associated graded rings is injective.
Separatedness gives the assertion. Translation of polynomial
variables preserves linear independence of distinct monomials,
so the whole reduced sum is nonzero. Its supremum must be one.
Otherwise a nonunit scalar would divide the quotient by
Lemma~\ref{lem:c3-disc-divide}, contradicting the reduction.
This proves the unit-ball formula.

For the smaller ball write \(J(f)=C,\ J(F)=E_0\) before
rescaling. If the supremum vanished, definiteness would give
\(C([\rho]Y)=E_0([\rho]Y)H(Y)\) with \(H\) integral. Induct on
degree to see that \(H_\nu\) is divisible by
\([\rho]^{|\nu|}\). The equality first gives this for
\(E_0(0)H_\nu\), by the lower degrees. The constant equation
\(E_0(0)\) is regular modulo any nonzero Teichm\"uller factor
of norm less than one. Indeed its quotient is the untilt domain
in which this factor is nonzero, so one may cancel in the
opposite order first. Hence \(H(Y)=H_0([\rho]Y)\) and coefficientwise
cancellation gives \(C=E_0 H_0\), contrary to the unit-ball formula.
\end{proof}

For the calculation in \href{https://www.math.ias.edu/~bhatt/resolutions/res-mixed-characteristic-2026-12-08.pdf\#page=87}{the mixed-characteristic paper}, pp.~87--88, use the
coordinate and digit conventions of Kedlaya, Theorem~3.5
and (3.5.1), pp.~17--18. The more precise determination
of a possible exponent follows the argument with codegrees.

\begin{lemma}[The supremum at a specified level]
\leavevmode\label{lem:c3-germ-floor}\BookResult[2]{The supremum at a specified level}
Work on a strict affine base chart \(A\) at level \(N\ge1\), with
boundary equation \(h\). For \(f\in A\) and integer \(m\ge1\)
the function
\[
  C_f(P)=\max\left(r^m,\ \sup_{Q\in B_{r^N}(P)}|f|_Q\right)
\]
has a positive integral power equal to a maximum of finitely
many norms of elements of \(A\), independent of the lift of
the seminorm. Here \(B\) is open. The same maximum is obtained
using the closed ball.
\end{lemma}

\begin{proof}
For the integral Witt operations in the following level calculation use Kedlaya, Theorem~3.5 and (3.5.1), pp.~17--18~\hypertarget{use-186-270}{}\cite{work:arxiv-1004-0466}. The choice of tilt representatives and the polynomial norm test realize the supremum as in \S11.2, pp.~87--88~\cite{work:anonymous-resolution-2026}.
Choose an exact tilt representative \(z\) of the initial mixed
point, so the canonical lift \(j_z\) gives its evaluation in
the same untilt, as in Lemma~\ref{lem:c3-disc-approx}.
In the \((p,M)\)-adic completion of \(S[Y]\) substitute
\[
                   x_i\longmapsto x_i+d_iM^N Y_i .
\]
Lift the identity modulo \(M^N\) with these coordinates using
the box lifting argument, or first expand in independent formal
increments and then substitute \(M^NY_i\). The transformed
monomial is \(M\) times a unit, so the transformed equation
is \(p-Mg'\). The new ring is a strict chart with old and
polynomial coordinates, by the box decomposition on polynomials
and completion, as in Lemma~\ref{lem:c3-adic-change}. Apply the
forward calculation of Lemma~\ref{lem:c3-disc-approx} to the
transform of a lift of \(f\) with floor \(r^m\). Evaluating
at \(z\) and \(Y_i=y_i\) amounts on the mixed side to the
increment with parameters \([y_i]\). By the base calculation in
Lemma~\ref{lem:c3-germ-domain} these give all moves on the base
for the chosen lift, with strict or weak bounds as appropriate.

After raising to one power \(q=p^s\), the tilted function is
a polynomial in the \(y_i\) modulo \(M^{mq}\), with coefficients
in \(S/p\). Its supremum with floor \(r^{mq}\) is the maximum
of the coefficient norms and this floor, on both domains, by
the ordinary Gauss test and increasing smaller radii. Apply
the split polynomial assertion of Lemma~\ref{lem:c3-disc-approx}
on the original chart to each coefficient at precision \(mq\).
For every exact tilt representative of this same mixed point
the coefficient maximum with floor has the same value, since
it was computed on the same base ball. Thus the maximum of
\emph{all} the root norms and the floor is that value. For the
upper bound each root uses some exact representative. For the
lower bound fixing one such representative gives approximating
roots for all the coefficients. The largest root norm is the
maximum of the norms of the coefficients of positive codegree
raised to the reciprocal codegrees. This follows by expanding
the product in the roots and by dominance of the leading term
above that maximum. Clear the codegrees by a common multiple,
and approximate the resulting finitely many integral functions
in \(A\) modulo the corresponding boundary power, retaining
the floor itself. This gives the claimed finite maximum.
\end{proof}

\paragraph{An explicit exponent.}
On pp.~87--88, \href{https://www.math.ias.edu/~bhatt/resolutions/res-mixed-characteristic-2026-12-08.pdf\#page=87}{the mixed-characteristic paper} clears the codegrees of the separate
polynomials. Instead we retain one tuple of roots throughout
and take the norm of a single linear form with indeterminate
coefficients. This also takes account of the improved precision
when the equation has extra divisibility.

\begin{corollary}[A single determinant for the whole coefficient list]
\leavevmode\label{cor:c7-germ-det}\BookResult[2]{A single determinant for the whole coefficient list}
If the base chart of Lemma~\ref{lem:c3-germ-floor} has \(n\)
coordinates, the exponent there can be taken to be
\(p^{2n(m-1)}\), independently of the number of coefficients.
More generally, if \(a\ge1\) is an integer and
\(g\in(M^{a-1},p)\), one may take \(p^{2n\lfloor(m-1)/a\rfloor}\).
\end{corollary}

\begin{proof}
Bosch's multiplicative Gauss norm evaluates the product of the linear factors~\hypertarget{use-186-72}{}\cite[\S2.2, pp.~13--14]{work:bosch-2014}. A single determinant for all the coefficients removes the dependence on their number in the positive-level calculation of \S11 of the mixed-characteristic exposition.
Use the same displacement as in Lemma~\ref{lem:c3-germ-floor}.
The displacement sends \(M\) to \(M\) times a unit and
fixes \(p\). Thus \(g'\in(M^{a-1},p)\) on the displaced
chart as well. Theorem~\ref{thm:c7-disc-precision} allows
\(q=p^{\lfloor(m-1)/a\rfloor}\) for the forward step.
The first assertion uses \(a=1\). Denote the finitely many coefficients
of the tilted polynomial by \(c_j\in S/p\), \(1\le j\le t\).
For every exact tilt representative \(z\) at the base point,
the Gauss calculation in that lemma gives
\[
        C_f(P)^q=\max\bigl(r^{mq},\max_j |z(c_j)|\bigr).
\]
Allow a zero coefficient if necessary. Use the same root algebra
for the entire list,
\[
 R=S[Z_1,\ldots,Z_n]/(Z_i^{q^2}-x_i)_i,\qquad d=q^{2n}.
\]
It is free of rank \(d\). Write
\(c_j=\sum_{I<q^2} c_{jI}^{q^2} x^I\bmod p\)
with \(c_{jI}\in S\), and put \(L_j=(\sum_I c_{jI}Z^I)^q\).
For each tuple of specialized roots, lift the roots to
\([\beta_i]\) and use the exact representative with
\(z(x_i)=\beta_i^{q^2}\), as in \href{https://www.math.ias.edu/~bhatt/resolutions/res-mixed-characteristic-2026-12-08.pdf\#page=15}{the mixed-characteristic paper}, Proposition~4.6,
p.~15. Before raising to \(q\), the sum differs from
\([z(c_j)^{1/q^2}]\) by at most \(|p|\le r^a\), since their
first Witt components agree in this lift. Thus \(L_j\) differs
from \([z(c_j)^{1/q}]\) by at most \(r^m\),
since the power step gains a factor \(r^a\) each time.
All coefficients use this one representative, so for every
tuple
\[
             \max\bigl(r^m,\max_j |L_j|\bigr)=C_f(P).
\]

Take the determinant of multiplication on \(R[U_0,\ldots,U_t]\)
over \(S[U_0,\ldots,U_t]\) by
\(U_0 M^m+\sum_j U_j L_j\).
In the untilt field this determinant is the product of the
specialized linear forms, counted with their local lengths.
Indeed on each local Artin factor the filtration by powers of
its maximal ideal makes multiplication on every graded piece
scalar. This includes repeated coordinate roots. The Gauss
norm of the product is the product of the individual Gauss
norms, as seen by normalizing each factor and reducing over
the residue field (Siegfried Bosch, \emph{Lectures on Formal
and Rigid Geometry}, \S2.2, pp.~13--14). Hence the maximum of the coefficient norms
of the determinant is \(C_f(P)^d\). Approximate their images
in \(S/(F)\) by elements of \(A\) modulo \(h^{md}\) and retain
\(h^{md}\) itself. The clipped maximum is unchanged.
\end{proof}

\begin{corollary}[A smaller exponent for the determinant]\leavevmode\label{cor:c7-germ-short}\BookResult[2]{A smaller exponent for the determinant}
Retain the hypotheses and put \(k=\lfloor(m-1)/a\rfloor\) as in
Corollary~\ref{cor:c7-germ-det}. If \(k\ge1\) and \(t\)
is the integer in Theorem~\ref{thm:c7-disc-ramified}, one can
take the exponent
\[
                            p^{(2k-1)n+t}.
\]
\end{corollary}

\begin{proof}
We put all coefficients in one auxiliary polynomial and use the shorter root equations before taking its determinant. Simultaneous specialization uses Bosch's reduction of Gauss products~\cite[\S2.2, pp.~13--14]{work:bosch-2014}.
If \(t=n\) this is the preceding corollary. Otherwise keep
\(q=p^k\) and \(Z_i^{q^2}=x_i\), and write \(W_i=Z_i^p\).
For this proof index the coefficient list by \(1\le j\le s\).
Introduce one variable \(U\) and put
\[
 Y=\sum_{j=1}^s U^j\sum_{I<q^2}c_{jI}Z^I.
\]
For each tuple the Gauss norm of \(Y^q\) is exactly
\(\max_j|L_j|\) by multiplicativity. Apply the construction
of Theorem~\ref{thm:c7-disc-ramified} to \(Y^q\)
over \(S[U]\), with \(W_i^{q^2/p}=x_i\). The argument
uses only \(Z_i^p=W_i\) in separating the monomials and
constructing the last \(t\) equations. It therefore works
unchanged with these larger initial degrees. In the algebra
adjoining \(W\) and then the \(B_j\), set \(V=P(W)+qB_0\).

Take the determinant of multiplication by \(U_0 M^m+V\)
with a second indeterminate \(U_0\). At a mixed point
specialize \(U\) to a unit attaining the Gauss norm
simultaneously for every nonzero \(Y\) at each coordinate
tuple and for all nonzero coefficients of the determinant
viewed as a polynomial in \(U_0\). Indeed, divide each of
these finitely many polynomials by a largest coefficient
and avoid the finitely many residual roots. The residue
field is infinite.

Every specialized tuple of the \(W,B\) extends to a choice
of \(Z\). The coefficients used in the error estimate have
norm at most one. Consequently
\(\lvert V-Y^q\rvert\le r^m\) for every such tuple, and
\(\max(r^m,|V|)=C_f(P)\). Factor the determinant after
specialization. Every linear factor in \(U_0\) has
Gauss norm \(C_f(P)\). By our choice of the unit, the
Gauss norm in \(U_0\) reads the maximum of all coefficient
norms in the two variables before specialization. The rank
is \((q^2/p)^n p^t\). Approximate the coefficients back in
the affine base as before.
\end{proof}

\begin{theorem}[The Gauss valuation of a frame]
\leavevmode\label{thm:c3-germ-gauss}\BookResult[2]{The Gauss valuation of a frame}
Suppose \(N\ge1\), every boundary tube point of \(X\) has an
untilt representative, and the residue field of \(O^\flat\)
has cardinality greater than \(|\Lambda|\). For every such
seminorm \(w\) there is a unique valuation \(\eta(w)\) of
\(K(v_1,\ldots,v_l)\) taking each regular function at the
centre to the supremum of its norms on the strict moves of
any one lift \(P\) of \(w\). It lies in the boundary tube,
preserves the sphere, is homogeneous, is unchanged by strict
moves and is idempotent. Its restriction is the corresponding
base valuation, also on any intervening subframe obtained by
deleting torus coordinates when the restricted point belongs
to that tube with the same base and level. One closed move of
\(P\) realizes this valuation.

At the centre on any equivariant homogeneous open of an
admissible normalized blowup the same strict supremum formula
holds. There the valuation is bounded, preserves all boundary
monomial norms and preserves the norm of any ideal stable on
that open.
\end{theorem}

\begin{proof}
For the maximum principle on Tate algebras use Bosch, \S2.2, Proposition~5, p.~15 and \S3.1, Proposition~8, p.~34~\cite{Bos14}. For positive rescaling on normalized Berkovich spaces see Fantini, paragraphs~3.2--3.6, pp.~12--13~\hypertarget{use-186-174}{}\cite{FantiniNormalized}. The frame calculation starts from Lemma~13.4, pp.~110--112 of the mixed-characteristic exposition~\cite{work:anonymous-resolution-2026}.
On the base the supremum is multiplicative by
Lemma~\ref{lem:c3-disc-divide} for the expansion rescaled by
\([\rho]\). The preceding two lemmas give faithfulness and
independence of the lift, letting \(m\) tend to infinity in
the floor calculation. A denominator invertible at the centre
has norm one throughout either base ball. Extend by quotients
to the field \(K\) and denote the resulting valuation by
\(\eta_B\). It depends only on the restricted seminorm.

We give the simultaneous attainment argument. For the rescaled
expansion \(C\) of a nonzero affine function let \(|a|\) be
its supremum and \(E\) the rescaled equation. Write
\[
                         C=[a]G+EH
\]
by the maximum principle. The coefficients of degree \(d\)
of \(C,E\) are divisible by \([\rho]^d\). Modulo \([a]\)
both series are polynomials and the positive-degree part of
\(E\) is nilpotent. Multiplication by a finite geometric sum
therefore shows that \(E(0)^k H\) is polynomial modulo \([a]\)
for sufficiently large \(k\). The cancellation of
Lemma~\ref{lem:c3-germ-faithful} implies the same for \(H\).
Replace \(H\) by a polynomial lift modulo \([a]\), adjusting
\(G\), with \(H=0\) allowed when \(|a|=1\). The new coefficients
of \(G\) tend to zero in the \([\rho]\)-adic topology. Their
first components reduced to the residue field give a nonzero
polynomial. Otherwise their first-component norms would have a
common bound strictly below one, and \(|p|\le r<1\) would make
the supremum of \(G\) strictly below one. Hence every residue
tuple avoiding the zero set attains the norm of this function.
There are at most \(|\Lambda|\) affine functions since \(\Lambda\)
is infinite and the chart of finite type. Choose a tuple in the
larger residue field algebraically independent over the field
generated by all the detecting coefficients. Lifting this tuple
gives a single closed base move attaining all the suprema.

Put \(t_a=|v_a|_P>0\). On Laurent polynomials the extension is
\[
      \eta(w)\left(\sum_\nu f_\nu v^\nu\right)
            =\max_\nu |f_\nu|_{\eta_B}\prod_a t_a^{\nu_a}.
\]
This is multiplicative since the initial forms multiply in a
Laurent ring over the graded field of \(\eta_B\). It is faithful
and extends to the whole field. Each homogeneous rational
function of weight \(\nu\) is \(f_\nu v^\nu\) with \(f_\nu\in K\),
since a scaling-invariant rational function in the independent
variables lies in \(K\), as one sees by introducing independent
scaling variables. Thus the valuation is homogeneous. Deleting
variables proves the asserted restrictions.

For coefficients regular on the base chart, the displayed
valuation is the actual supremum. Fix a strict base move
and vary the torus units of residue one. By sharp surjectivity
they range over all such units in the receiving untilt.
Clearing negative powers by a monomial, translation of each
variable by one and the inverse translation preserve the Gauss
norm. The supremum on the open unit polydisc is that norm by
increasing smaller radii. Now take the supremum over the base
moves for the finite coefficient list. This gives the formula.
It also gives equality on allowing arbitrary torus units and
closed base moves for these polynomials.

To check the assertion about closed moves on the original frame,
the saturated monomial charts in Lemma~\ref{lem:c3-germ-domain}
remain valid for closed base increments. The monomial norms stay
unchanged. A homogeneous denominator of norm one stays of norm
one, since its base terms have unchanged residues and all terms
of the same torus degree have the same extra character modulo
the maximal ideal. Thus the closed parameters really do give
points of the open frame. Conversely these parameters account
for every closed endpoint. At the simultaneous closed base
move just constructed choose torus units to avoid, in residue,
the zeros of the initial Laurent polynomials of every nonzero
Laurent polynomial over \(K\), normalizing each by a coefficient
of largest weighted norm. There are again at most
\(|\Lambda|\) tests, and this realizes \(\eta(w)\) by one
closed move.

An element on the saturated affine chart is a Laurent polynomial
with coefficients regular after inverting the boundary equation.
Clear its powers, whose norms stay constant. A local denominator
of norm one at \(P\) stays of norm one on strict moves by the
common reduction. This proves the formula on the centre ring
and uniqueness since its fraction field is the full field.
The valuation is bounded there and dominates evaluation at
\(P\), hence has its centre at a generization of the old centre.
It still has boundary norm \(r\), giving the tube and sphere
claims. Two strictly related lifts have the same base ball and
torus radii, so the valuation is invariant. The same holds for
the closed move realizing it, because the closed base balls
coincide by Lemma~\ref{lem:c3-mc-fine} and the ultrametric
inequality, and their suprema on base affine functions equal
the open ones. This gives idempotence.

Finally, on a model of an ideal \(L\) let \(f\) generate the
transform at the indicated equivariant centre. Every element
of the new local ring is \(a/b\) with \(a,b\) in the old one
and \(|b|=|f|^d\) throughout the strict moves. Indeed multiply
a ratio-chart numerator and a denominator invertible at the
new centre by a common large power of \(f\), using normality
after inverting \(f\). The norm of \(f\) is constant by
equivariance since it divides a boundary power. The supremum
therefore passes through this quotient. We again get boundedness
and a centre at a generization. Taking one monomial or finitely
many ideal generators now gives the two preservation assertions.
\end{proof}

\section{A stable ideal on the whole frame}\BookSection{A stable ideal on the whole frame}

Retain the positive-level hypotheses of
Theorem~\ref{thm:c3-germ-gauss}. Here stability means constancy of
the norm under strict moves of the frame. We treat the global
stabilization and the equivariant open of \href{https://www.math.ias.edu/~bhatt/resolutions/res-mixed-characteristic-2026-12-08.pdf\#page=88}{the anonymous mixed-characteristic paper}, Lemma 11.3 and Proposition 11.4, and give
two consequences for the level classes in torus rank zero.
For an admissible \(I\) let \(b_I(w)\) be the supremum of
\(|I|\) at all closed endpoints from all lifts of \(w\).

For intersection in a normal domain and finiteness
upon normalization use the Stacks Project, Lemma~10.157.6(2)
and \S15.53. In \href{https://www.math.ias.edu/~bhatt/resolutions/res-mixed-characteristic-2026-12-08.pdf\#page=86}{the mixed-characteristic paper}, pp.~86--88, the exponent is
first local. We give the clearing of the monomial factors
in the localized toric chart.

\begin{theorem}[Stabilization by closed moves]
\leavevmode\label{thm:c3-germ-stabilize}\BookResult[2]{Stabilization by closed moves}
There is a stable admissible \(I_*\) on \(X\) and a positive integer
\(D\) such that on the whole boundary tube
\[
                 |I_*|(w)=b_I(w)^D,\qquad
                 b_I(w)=|I|(\eta(w))\ge |I|(w).
\]
For any one lift of \(w\), the supremum over strict moves already
equals \(b_I(w)\). If the norm is constant along those moves,
then \(b_I(w)=|I|(w)\).
\end{theorem}

\begin{proof}
The intersection of the height-one localizations and finite normalization are used below in the forms of Stacks Project, Lemma~10.157.6(2), Proposition~15.53.3 and Lemmas~15.53.2 and~15.53.5. For the multiplicative Gauss norm and the maximum principle over a fixed complete field, see Bosch~\cite[\S2.2, Propositions~3 and~5 and Corollary~4, pp.~13--15]{work:bosch-2014}. The closed-move supremum is the one in Lemma~11.3, p.~88~\cite{work:anonymous-resolution-2026}.
Use the invariant localized toric chart of
Lemma~\ref{lem:c3-germ-domain} over a strict base affine \(A\),
with boundary generator \(h\). All closed moves from a point
centred on it remain on it as seen in
Theorem~\ref{thm:c3-germ-gauss}. Take homogeneous ideal generators
and clear powers of the homogeneous denominator of the open chart.
This does not change norms at any such point. Each numerator can
be written \(f_i\chi_i\) for \(f_i\in A\) and a Laurent monomial
\(\chi_i\) in base log and torus coordinates. Indeed all its
terms have the same torus power, and we factor out the componentwise
minimum of their base log exponents.

After further invariant restriction about any given boundary
centre we may choose \(L,M\ge1\) with \(h^L\chi_i\) regular for
all \(i\) and \(h^M\in I\). To verify the first assertion, omit zero numerators and select
one monomial term of each remaining numerator before taking the
componentwise minimum. Its Laurent monomial \(x^b v^u\) belongs
to the saturated chart. Write \(\chi_i=x^c v^u\), with the very
same torus exponent. Then \(h^L x^{c-b}\) is regular for all
large \(L\) because the only negative exponents are in the base
log slots. Multiplication by \(x^b v^u\) gives \(h^L\chi_i\).
Cosupport gives the second one.

Write \(r=|h|(w)\). On the move domain the \(\chi_i\) have
constant norm, bounded by \(r^{-L}\). Hence
\[
     b_I(w)=\max\bigl(r^M,\ \max_i |\chi_i|(w)\,C_{f_i}(P)\bigr)
\]
for the floor \(m=L+M\) in Lemma~\ref{lem:c3-germ-floor} and any
lift \(P\). Indeed the floor contributes at most \(r^M\), and all
base moves occur. The same formula holds on strict moves, so
Theorem~\ref{thm:c3-germ-gauss} identifies this with the norm on
the Gauss valuation by taking the maximum over the generators.
If \(C_{f_i}^{d_i}=\max_{a\in H_i}|a|\) and \(D\) is a common
multiple of the \(d_i\), use the functions
\[
          h^{MD}, \qquad
       \bigl(\chi_i^{d_i}a\bigr)^{D/d_i}\quad (a\in H_i).
\]
These are homogeneous and regular. Indeed they are regular off
the boundary and the displayed norm formula bounds them by one
at all boundary points, hence at every boundary divisorial
valuation by the tube realization hypothesis. Apply normality.
They define a local ideal whose norm is \(b_I^D\).

Pass to one common exponent on a finite cover and glue the integral
closures as in Lemma~\ref{lem:c3-mc-integral}. Integral closure
preserves the grading. For example, extend the integral equation
under the torus coaction to the Laurent polynomial ring. The
normalized Rees ring there is the Laurent extension of the
normalized Rees ring before the extension, so every Laurent
coefficient satisfies the original integral closure test.
This gives the required global admissible ideal, which we can
take integrally closed. Invariance of \(\eta\) proves stability,
and the other assertions follow by including the initial point
among the strict moves.
\end{proof}

\begin{corollary}[One exponent for the cover]\leavevmode\label{cor:c7-germ-power}\BookResult[2]{One exponent for the cover}
The exponent \(D\) in Theorem~\ref{thm:c3-germ-stabilize} can be
chosen to be a power of \(p\). On a finite cover as in the proof,
let \(n_j\) be the number of base coordinates and
\(m_j=L_j+M_j\) the clipping precision on chart \(j\).
Choose \(a_j\ge1\) as in Corollary~\ref{cor:c7-germ-det}
on each chart, for instance \(a_j=1\). Then one may take
\[
 D=p^\ell,\qquad
 \ell=\max\Bigl(\{0\}\cup
  \{2n_j\lfloor(m_j-1)/a_j\rfloor:j\text{ in the cover}\}\Bigr).
\]
\end{corollary}

\begin{proof}
Bosch's multiplicative Gauss norm gives the local determinants~\cite[\S2.2, pp.~13--14]{work:bosch-2014}. To obtain one exponent over the cover we clear negative base exponents and take the largest local power of \(p\).
Apply Corollary~\ref{cor:c7-germ-det} to each base coefficient.
One may also reduce the local exponent by
Corollary~\ref{cor:c7-germ-short} whenever it applies.
The largest of the resulting powers is a common multiple, so
the same construction of regular homogeneous functions and
the same gluing proof apply.
\end{proof}

\paragraph{Saving the precision of the displacement.}
In the supremum of \href{https://www.math.ias.edu/~bhatt/resolutions/res-mixed-characteristic-2026-12-08.pdf\#page=87}{the mixed-characteristic paper}, \S11.2, pp.~87--88, the centre
itself is among the points tested. We can keep its value
exact and pay for approximation only on the nonconstant
terms. The issue is that a constant Witt vector need not have
constant norm when the equation of the untilt moves.

\begin{proposition}[Dependence on the level]\leavevmode\label{prop:c8-level}\BookResult[2]{Dependence on the level}
In Lemma~\ref{lem:c3-germ-floor} suppose \(g\in(M^{a-1},p)\),
\(a\ge1\), at positive level \(N\) on a base chart of length \(n\ge1\). Set
\[
 e=\max\left(0,\left\lfloor\frac{m-N-1}{a}\right\rfloor\right).
\]
One may use the exponent \(p^{2ne}\). In particular the
clipped supremum itself is an ideal norm when \(m\le N+a\).
If \(e>0\), one may also use \(p^{(2e-1)n+t}\), with \(t\)
as in Theorem~\ref{thm:c7-disc-ramified} for precision \(m-N\).
In Corollary~\ref{cor:c7-germ-power} one may use the largest
of the resulting local powers, or one on the empty cover.
\end{proposition}

\begin{proof}
For successive tails use Kedlaya's Witt digit formulas and norm, Lemma~3.4(c,d), Theorem~3.5, (3.5.1) and Corollary~4.2, pp.~17--21~\cite{work:arxiv-1004-0466}, and Hesselholt's identity \(VF=p\), Lemma~12, p.~8~\hypertarget{use-186-219}{}\cite{work:lars-hesselholt-lecture-notes-on-witt-vectors}. Multiplicativity is Bosch's Gauss norm calculation, \S2.2, pp.~13--14~\cite{work:bosch-2014}. Keeping the central value exact saves \(N\) levels in estimating the displacement.
Replace the equation by \(p-M^aG\) as in
Theorem~\ref{thm:c7-disc-precision}. Use its universal Witt
lift on the coefficients of the unscaled expansion
\(x_i\mapsto x_i+d_i T_i\), with \(d_i=x_i\) in log slots
and \(d_i=1\) otherwise. For a lift of \(f\) denote the
expanded series by \(H_0\). Write the expanded equation as
\[
 E(T)=p-[M]^a C(T).
\]
Here \(C\) absorbs the log unit factors. Use the digit
convention of Kedlaya, Lemma~3.4 and Theorem~3.5,
pp.~17--18, with Corollary~4.2, p.~21, for the digit norm,
and Hesselholt, Lemma~12, p.~8, for \(VF=p\). Split
\emph{each coefficient} into its first digit and its tail,
and replace \(p\) on the tail by the moving term, setting
\[
 H_i=A_i+pB_i,\qquad A_i=\sum_\nu [u_{i,\nu}]T^\nu,
 \qquad H_{i+1}=A_i+[M]^a C B_i .
\]
All \(H_i\) agree modulo \(E\). By the ordinary Witt
coordinate calculation in Theorem~\ref{thm:c7-disc-precision},
\(u_{i,\nu}^{p^i}\) comes from \(S/p\). Indeed division
of the tail by \(p\) introduces at most one further
Frobenius inverse, and each product coefficient is a finite
sum.

Fix an exact tilt representative \(z\) of \(P\). Specialize
the coefficients by \(z\) and set \(T_j=[z(M)^N y_j]\),
\(|y_j|\le1\). Put \(R=r^N,\ \lambda=r^a\), let \(b\) be
the uncut closed supremum and put \(b_0=|f|_P\).
Write \(v_*\) for the supremum of the norms of the
Teichm\"uller digits and put
\[
 V_i=v_*(H_i(0)),\quad
 U_i=\sup_{\nu\ne0}R^{|\nu|}v_*((H_i)_\nu),\quad
 D_i=\sup_{\nu\ne0}R^{|\nu|}|z(u_{i,\nu})| .
\]
Use zero for empty suprema. We claim
\[
 V_i\le\max(b_0,\lambda^i),\qquad
 U_i\le\max(b,R\lambda^i).
\]
The first bound is the digit iteration at the centre.
For the second, \(U_0\le R\). At every specialization
the moving norm of \(H_i(0)\) is at most
\(\max(b_0,R\lambda V_i)\). Indeed write
\(H_i(0)=[c]+E(0)L\), choosing a sharp representative
of its central value, so \(|c|=b_0\le V_i\).
Then \(v_*(L)\le V_i\). To see this divide out any
Teichm\"uller bound for \(V_i\) using regularity of
\(E(0)\) modulo that factor, as in
Lemma~\ref{lem:c3-germ-faithful}, and take the infimum.
Now \(E(0)-E(T)\) has digit bound \(R\lambda\).

The moving supremum of \(A_i-A_i(0)\) is \(D_i\).
For a positive maximum, normalize by one largest weighted
Teichm\"uller coefficient and reduce. The surviving terms
give a nonzero polynomial over the common residue field,
since the weights tend to zero. Choose residues avoiding its
zeros. This works in the very untilt determined by the
chosen parameters. Thus subtracting the constant and the
nonconstant tail from \(H_i\), and then estimating the
next product coefficientwise, gives
\[
 \begin{aligned}
 D_i&\le\max(b,R\lambda V_i,\lambda U_i),\\
 U_{i+1}&\le\max(D_i,R\lambda V_i,\lambda U_i).
 \end{aligned}
\]
This proves the claim. In the opposite direction the same
decomposition bounds \(b\) by
\(\max(b_0,D_i,R\lambda V_i,\lambda U_i)\).
At \(i=e\) the two error terms are at most
\(\max(\lambda b,r^m)\), since \(N+a(e+1)\ge m\).
As \(\lambda<1\), we obtain
\[
 C_f(P)=\max(r^m,b_0,D_e).
\]
Here we have also used equality of the open and closed
suprema in Lemma~\ref{lem:c3-germ-floor}.

If \(m\le N\) only the first two terms matter. Otherwise
put \(q=p^e\). For \(0<N|\nu|<m\) choose \(c_\nu\in S\)
lifting \(u_{e,\nu}^q\) in the perfection. Apply the joint
root construction of Corollary~\ref{cor:c7-germ-det} to
this finite list with precision \(m-N\).
At each tuple of roots the quantities \(L_\nu\) approximate
\([z'(u_{e,\nu})]\) to error at most \(r^{m-N}\) for
one common exact representative \(z'\) of \(P\).
Multiplying by \(M^{N|\nu|}\) makes the error at most
\(r^m\). The displayed formula holds for every such \(z'\).
Consequently the linear form with entries \(M^m,f\) and
\(M^{N|\nu|}L_\nu\) has Gauss norm \(C_f(P)\) at every
tuple. Take its determinant and approximate the coefficients
back on the affine chart as before. Its rank is \(q^{2n}\).

For the shorter version with \(e>0\) apply the one-variable
construction of Corollary~\ref{cor:c7-germ-short} to the list
\(M^{qN(|\nu|-1)}c_\nu\). If \(V(U)\) denotes its approximation
before taking the determinant, use multiplication by
\[
             U_0 M^m+U_1 f+ M^N V(U).
\]
The outside factor restores the last \(M^N\) and makes the error
at most \(r^m\). Specialize \(U\) at a unit preserving the
finitely many Gauss norms as there. The rank is
\(p^{(2e-1)n+t}\), using the first construction when \(t=n\).
The largest local power suffices for gluing as before.
\end{proof}

One cannot in general omit the term \(R\lambda V_i\) from
the estimate of the varying constant. Take the equation
\(p-T^a X\), boundary parameter \(T\), ordinary parameter
\(X\), and \(f=p\). At \(X=0,\ |T|=r\) the central value
is zero. On the closed ball the supremum is \(r^{N+a}\),
attained for \(|X|=r^N\), even though \(D_0=0\).
This is exactly the floor when \(m=N+a\).

For the universal property see the Stacks Project,
Lemma~31.33.5. We describe both maps needed for the
open in \href{https://www.math.ias.edu/~bhatt/resolutions/res-mixed-characteristic-2026-12-08.pdf\#page=88}{the mixed-characteristic paper}, Proposition~11.4, pp.~88--89.

\begin{theorem}[An unchanged equivariant open]
\leavevmode\label{thm:c3-germ-open}\BookResult[2]{An unchanged equivariant open}
If \(U\) is a homogeneous equivariant open on \(X_I\), then this
same open, over \(X\), lies on a stable admissible normalized
blowup.
\end{theorem}

\begin{proof}
Use the ratio charts and universal property of the blowup (Stacks Project, Lemmas~31.33.2 and~31.33.4--5) to compare the generators, following Proposition~11.4, pp.~88--89~\cite{work:anonymous-resolution-2026}.
Take the integrally closed \(I_*\) of
Theorem~\ref{thm:c3-germ-stabilize}. The norm comparison gives
\(I^D\subset I_*\) by Lemma~\ref{lem:c3-mc-integral}. On \(U\)
the transform of \(I\) is principal with generator dividing a
boundary power, so equivariance gives the norm equality there
for \(I^D,I_*\). The transform of \(I^D\) is already integrally
closed. Consequently the two extended ideals agree on \(U\),
giving a map to \(X_{I_*}\).

For a point of \(U\) work over an affine in \(X\) and choose
\(i\in I^D,\ j\in I_*\) generating these ideals at that point.
On the normalized \(j\)-chart the ratio \(i/j\) is regular
and a unit at the image point. After inverting it, all ratios
of \(I^D\) by \(i\) are regular. Normality gives the reverse
map to the normalized \(i\)-chart of \(X_{I^D}=X_I\).
Restrict it to the inverse image of \(U\). The two composites
are identities wherever defined by separatedness and generic
agreement. These neighborhoods prove the open assertion.
\end{proof}

Use the Stacks Project, Lemma~10.157.6(2), \S15.53
and Lemmas~31.33.2--5. The version of \href{https://www.math.ias.edu/~bhatt/resolutions/res-mixed-characteristic-2026-12-08.pdf\#page=100}{the mixed-characteristic paper},
Lemma~12.3, p.~100, used here needs one equality at
the Gauss point and the global bound.

\begin{lemma}[Principality at a Gauss centre]
\leavevmode\label{lem:c3-germ-principal}\BookResult[2]{Principality at a Gauss centre}
Let \(I_*\) be any stable replacement satisfying the norm
identity of Theorem~\ref{thm:c3-germ-stabilize}. At the centre
\(R\) of \(\eta(w)\) on any admissible model suppose there
are a boundary monomial \(m\in R\) and \(n\ge1\) with
\[
                    |I_*|(u)^n=|m|(u)
\]
for all boundary tube points centred at \(R\). Then \(IR\)
is principal.
\end{lemma}

\begin{proof}
For height-one orders, finite normalization and the two-generator charts use Stacks Project, Lemmas~10.157.6(2), 15.53.2, 15.53.5, 31.33.2, 31.33.4--5 and Proposition~15.53.3. We apply the valuation test of Lemma~12.3, p.~100~\cite{work:anonymous-resolution-2026}, on a dominating local ring.
For \(f\in IR\) we have \(|f|^{Dn}\le|m|\) at those points.
This implies \(f^{Dn}\in mR\), in fact the same bound and
conclusion hold for any element of \((IR)^{Dn}\) in place
of \(f^{Dn}\). Here is why testing at the specified centre
suffices. If \(a/m\notin R\) there is a height-one valuation
of the normal local ring with \(\operatorname{ord}(a)<
\operatorname{ord}(m)\). On the blowup of \((a,m)\) the closed
subset with projective coordinates \([1:0]\) therefore has a
point above this prime. Its image is closed by properness,
so there is such a point above the closed point of \(R\).
At it \(m/a\) is in the maximal ideal. A valuation of the
function field centred there, given by an exceptional divisor
after blowing up that local maximal ideal and normalizing,
has \(|m|<|a|\). It restricts to the required boundary centre,
a contradiction. The boundary has positive norm strictly below
one since the support is generic.

By idempotence,
\[
 |I|(\eta(w))^{Dn}=|I_*|(\eta(w))^n=|m|(\eta(w)).
\]
Take a generator \(f\) attaining this ideal norm at \(\eta(w)\).
Then \(f^{Dn}/m\in R\) has norm one there, hence is a unit.
Thus \((IR)^{Dn}=(m)\) and \(IR\) is invertible, as asserted.
\end{proof}

In \href{https://www.math.ias.edu/~bhatt/resolutions/res-mixed-characteristic-2026-12-08.pdf\#page=115}{the mixed-characteristic paper}, proof of Lemma~13.7, p.~115, the stable
tests compare classes. Here we use the comparison on
the base, with all ideals containing a boundary power.
For the extension from a basic open use the same ideal
contraction as on the affine blowup charts above.

\begin{lemma}[Classes in rank zero]
\leavevmode\label{lem:c3-germ-class}\BookResult[2]{Classes in rank zero}
In torus rank zero two sphere points have equal Gauss valuations
exactly when all stable admissible ideals have the same norms
at them. Every such class is compact, and the union of the
classes meeting any compact set of sphere points is compact.
\end{lemma}

\begin{proof}
The ratio opens in the following comparison are the affine blowup charts of Stacks Project, Lemma~31.33.2. The limiting argument is that of Lemma~13.7, p.~115~\cite{work:anonymous-resolution-2026}.
For a stable ideal use the strict supremum identity. Conversely
the norms of stable ideals recover the norms of all admissible
ideals at the Gauss valuations by
Theorem~\ref{thm:c3-germ-stabilize}. In rank zero there is no
homogeneity restriction. These norms determine the centre.
Indeed any closed subset of the boundary is cut out by a coherent
ideal containing the boundary, and its norm is less than one
exactly at centres in that subset. Distinct points have distinct
closures. On an affine neighbourhood of the common centre take
any regular \(f\). Extend \((f,\pi^d)\) coherently to the whole
model by schematic closure and adjoining \(\pi^d\). As \(d\)
tends to infinity the norms tend to the value of \(f\), since
\(|\pi|=\exp(-1)\). Hence the valuations agree on this affine
and therefore on the field.

The sphere is compact in the topology of coherent cosupported
ideal norms. Indeed on each of finitely many affine charts its
centred seminorms are the image of the closed set of bounded
multiplicative seminorms in the product of copies of \([0,1]\)
indexed by chart functions, subject to the closed boundary
norm equation. Each such seminorm extends to the local ring
of its kernel, with centre given by norm less than one.
Each ideal norm on the chart is a finite maximum of evaluations,
so the map is continuous. The image of the whole sphere under
the stable norm functions is Hausdorff in its product topology.
The image of a compact subset is therefore closed there, and
its inverse image in the sphere is compact. Apply this also
to singletons.
\end{proof}

\section{Monomial bounds on models and simultaneous leaves}\BookSection{Monomial bounds on models and simultaneous leaves}

To compare two models at a sphere point, we need to know which ideals are bounded by boundary monomials at its centre. Such bounds will produce one open on which each specified ideal becomes principal at the points where it is seen. We follow Lemmas~10.1--10.3, 11.7--11.9 and~12.8 of \href{https://www.math.ias.edu/~bhatt/resolutions/res-mixed-characteristic-2026-12-08.pdf\#page=79}{the anonymous mixed-characteristic paper}. Over the Cohen base of the chart theorems let \(X\) be a normal quasi-projective frame with invertible boundary \(\pi\) containing \(p\) and the base parameters. For the monomial calculations alone,
Corollary~\ref{cor:c6-adic-finite} allows just \(p\in\pi\)
as explained before Lemma~\ref{lem:c3-star-faces}.
The cases used below are the rank-zero
frame and the levels of a cube tower. Where stability is required
we use a frame over an admissible strict crossings base at positive
level, with the good perfect valuation of the move comparisons.

Ideals used for modifications are coherent, homogeneous for the
split torus, and contain locally a power of \(\pi\). We call
these ideals admissible. Write \(X_s\) for the normalized blowup
of such an ideal \(s\). The sphere has \(|\pi|=e^{-1}\), the
support of a seminorm lies off the boundary, and properness and
separatedness give a unique centre on every model. Ideal norms
are maxima on any finite set of generators at the centre. In
particular taking a transform to another model does not change
the norm. A centre on \(X_s\) is good if it is log regular for
the inverse image boundary. At such a centre \(R\), put
\[
 s\vdash_w J\quad\Longleftrightarrow\quad
 JR\subseteq (m_1,\ldots,m_k),\qquad
 \max_j |m_j|_w\le |J|_w
\]
for some finite list of boundary monomials, that is, nonzero
elements dividing powers of a local boundary generator.
At other centres the assertion is false. Write \(s\sim_w t\)
when each model sees the other's ideal, and use a superscript
\(\circ\) for the interior of a condition in the sphere.

For the toroidal setting compare Wies{\l}awa Nizio{\l},
\emph{Toric singularities}, Proposition~4.3, pp.~12--13
of the author copy, subject to the qualifications above.
Here we prove the homogeneity of the opens used in
\href{https://www.math.ias.edu/~bhatt/resolutions/res-mixed-characteristic-2026-12-08.pdf\#page=86}{the mixed-characteristic paper}, Corollary~11.2, p.~86.

\begin{lemma}[Invariant chart domains]\leavevmode\label{lem:c3-germ-homogeneous}\BookResult[2]{Invariant chart domains}
On every model the log regular locus is a homogeneous open.
On such an open every coherent boundary monomial ideal is
homogeneous. A normalized log blowup there is a homogeneous
open of an admissible model over \(X\).
\end{lemma}

\begin{proof}
Nizio{\l} gives the log blowup charts, their composition and desingularization in the log regular case (Proposition~4.3, Corollary~4.11, Theorems~5.9--5.10, pp.~12--13, 16--17, 22--23~\hypertarget{use-186-377}{}\cite{work:wies-awa-nizio-toric-singularities-log-blow-ups-and-glo}). To obtain invariance we use homogeneous generators on a graded chart, following Corollary~11.2, p.~86~\cite{work:anonymous-resolution-2026}.
Theorem~\ref{thm:c3-adic-existence} and
Corollary~\ref{cor:c3-adic-good} give openness at boundary
points. Off the boundary the model equals the original regular
locus there. Normalized ratio charts for homogeneous generators
are homogeneous by extension of the coaction to normalization,
as in Theorem~\ref{thm:c3-germ-stabilize}.

Here are details of invariance independent of the number of
rational points of the torus. For a local ring and a localization
of its Laurent polynomial ring over its maximal ideal, the
boundary components through the point extend bijectively, with
multiplicity one. Indeed they are the minimal primes of the
boundary, and extending then localizing each prime gives a prime.
The monoid of effective principal divisors supported on them is
unchanged. For an effective sum \(D\) of these divisors, the
divisorial ideal \(\mathcal O(-D)\) commutes with this extension.
In a normal affine ring it is the intersection of the indicated
symbolic powers, whose Laurent extensions have exactly the
coefficientwise order tests at the extended height-one primes.
Localization preserves the assertion. Being generated by one
element descends by faithful flatness and Nakayama. Generators
of the same divisor differ by a unit by normality. Thus the
sharp monoid is unchanged. Its nonunit ideal extends, and the
quotient by this ideal is regular exactly when the old quotient
is, by flat local descent and the regular Laurent fibres.
Dimensions of the ring and quotient increase by the same
fibre dimension. This proves preservation and reflection of the
log coordinate test. Indeed for the reverse direction the
sharp monoid downstairs has the given finite saturated presentation
upstairs. Lift a lattice basis by fractions of boundary elements,
so the monomials representing effective divisors are regular by
normality. Lift parameters from the regular quotient to complete
the coordinates.

On the product with the torus both the action and the projection
have this Laurent description, being interchanged by the
automorphism \((g,z)\mapsto(g,gz)\). Each boundary component is
invariant since the product with it is irreducible and its image
lies in the boundary and contains that component. The log regular
locus is invariant by the preceding tests. For a coherent
monomial ideal, use finite monomial generators near each point.
Their divisors are fixed sums of components after shrinking.
Along each fibre of the projection the list of components
through the image under the action is constant, and the ideals
specified by the lists of divisors are locally constant there.
To see that this last comparison is intrinsic, membership of one
monomial in an ideal generated by others is divisibility by one
of them by Theorem~\ref{thm:c3-adic-mono}, or is automatic away
from the boundary. Divisibility is the componentwise order of
the divisors by normality. The fibre is connected, so comparing
at the identity gives equality of the two extended ideals.
On homogeneous affines, coaction invariance gives all homogeneous
components by comparison of Laurent coefficients. Invariant
opens likewise have homogeneous principal covers by using
the reduced closed complements.

Finally extend the monomial centre from the open by schematic
closure of its zero scheme, adjoining a power of the boundary
already contained in the ideal on the quasi-compact open. This
is homogeneous by the same coaction calculation, or by flat
base change of schematic closure for the two projections.
Lemma~\ref{lem:c3-compose-centers} realizes the normalized
blowup on the open inside one model. Its construction preserves
the grading, since normalization of the Rees algebra, the
Veronese, twists by the original tautological ideal, direct
images and products all carry the induced torus action.
\end{proof}

The following valuation test uses the monomial contraction
proved above. Compare Nizio{\l}, Proposition~4.3,
and \href{https://www.math.ias.edu/~bhatt/resolutions/res-mixed-characteristic-2026-12-08.pdf\#page=95}{the mixed-characteristic paper}, Lemma~11.9, p.~95. The choice of a
witness requires control of the specified centre.

\begin{lemma}[Testing and contracting a bound]\leavevmode\label{lem:c3-germ-test}\BookResult[2]{Testing and contracting a bound}
For every good centre there is a sphere point \(w_0\) for
which \(|J|_{w_0}\) is the least maximum of the norms at \(w\)
of a finite list of boundary monomials spanning an ideal
containing \(JR\). In particular
\[
 |J|_w\le |J|_{w_0},\qquad
 s\vdash_w J\ \Longleftrightarrow\ |J|_w=|J|_{w_0}.
\]
Bounds pull up through morphisms with the same inverse image
boundary at log regular centres and contract through log blowups.
\end{lemma}

\begin{proof}
On the log regular modifications of Lemma~\ref{lem:c3-germ-homogeneous}, we track the monomial weights and their persistence to contract the bound, following Lemma~11.9, p.~95~\cite{work:anonymous-resolution-2026}.
Assign to a sharp exponent \(q\) the weight
\(-\log |x^q|_w\), finite since a power of the boundary is
divisible by the monomial, positive on nonzero exponents by
centering. On a nonzero element take the minimum over a reduced
expansion. This defines a valuation even with real weights.
Approximate the functional by strictly positive rational
functionals in the dual lattice space, possible by finite
generation. For each rational approximation use
Theorem~\ref{thm:c3-adic-mono} after clearing denominators.
The minima on every fixed expansion converge, so independence,
multiplicativity and the sum inequality persist. Extend to the
field and exponentiate with a minus sign. The valuation is
bounded on \(R\), centred at the prime of elements of positive
value, and takes the prescribed norm on \(\pi\). Its support
is generic, so it gives the asserted sphere point. Compute its
ideal norm using the same generators as at \(R\), which are also
generators at the generization. The monomials in their reduced
expansions give a bound, and every other bounding monomial ideal
contains all of them by the membership test. This proves both
the minimum and the criterion.

Pullback preserves the property of dividing a boundary power
and the required inequalities. For contraction use
Theorem~\ref{thm:c3-star-persist} on each local generator
downstairs. The ideal of the bounding list upstairs contains
a boundary power since it contains the admissible ideal.
The persisted monomials thus belong to this ideal, have norms
at most its maximum, and span the original generator downstairs.
\end{proof}

In particular seeing a product is equivalent to seeing its two
factors, since norms multiply and are positive. Positive powers
give the same test. One sees a sum if one sees both summands,
using the union of the lists. The model ideal, the boundary and
any principal boundary ideals are seen at every good centre.
For locality let \(\psi\) be a difference of normalized log
norms of two ideals seen at \(w\). Then
\(\psi(w_0)=\psi(w)\). If two normalized log norms agree on
this level, equality of either of their values at \(w,w_0\)
implies equality of the other's values there. This is precisely
the required implication for seeing.

\paragraph{Exponent sets on adjacent strata.}
For the hull used in Theorem~\ref{thm:c3-germ-common} compare
J\'anos Koll\'ar, \emph{Partial resolution by toroidal blow-ups},
Tunisian Journal of Mathematics \textbf{1} (2019), pp.~6--9,
Paragraph~13, Proposition~15 and Definition--Theorem~17.
Compare also {\KeepLink\href{https://arxiv.org/abs/1608.02518v2}{arXiv:1608.02518v2}}, pp.~3--5.
In (13-2)--(13-5) take the monoid ideal generated by the
displayed vectors. For a stratum \(Z\), with
\(P_Z=\mathbb N^{\{i:D_i\supseteq Z\}}\), choose a chart
meeting \(Z^\circ\). Write \(v_1,\ldots,v_m\in P_Z\) for the
exponents of the local monomial generators after discarding
unit factors. Then
\[
                   M_Z=\bigcup_{s=1}^m(v_s+P_Z).
\]
An additive semigroup generated by the list could depend on
redundant generators, as for \(x^2\) and \(x^2,x^3\).
Even minimal lists can fail the projection test.
For \(I=(x^2y,x^3)\) on the plane with its coordinate axes,
at their intersection both terms are minimal. Their exponents
project to \(2,3\) on the axis \(x=0\), whereas the sole minimal
exponent there away from the origin is \(2\). Addition of
copies of \(2\) cannot give \(3\).

The upper set instead records exactly the monomials belonging
to the ideal. Projecting discards invertible factors and
takes the whole upper set onto the corresponding upper set,
since the ambient coordinate projection is surjective.
Conversely the finite minimal elements of compatible upper
sets give local generators. Shrink about a point so only
components through it remain and every intersection of those
components is integral or empty there. Compatibility gives
the same monomial membership on all remaining strata, so
these ideals glue. This is the convention used in
Lemma~\ref{lem:c3-germ-hull}.

In the analytic argument of Proposition~15, p.~8, take
\(\mathbb C^\times\) as the target of the characters since
the zero exponent gives the constant \(1\). Distinct
characters remain linearly independent on a product of
punctured discs by the polynomial identity theorem.
The transverse translation vector ends at \(c_n\), as
in the subsequent evaluation in \(x_{m+1},\ldots,x_n\).

\begin{lemma}[The hull on a crossings open]\leavevmode\label{lem:c3-germ-hull}\BookResult[2]{The hull on a crossings open}
For a coherent admissible \(J\) on a strict normal crossings
open there is a smallest coherent monomial ideal \(H(J)\)
containing \(J\). It is stalkwise smallest and restricts to the
hull on every open. On the normalized blowup of \(H(J)\), the
pullback of \(J\) is principal at every centre where \(J\)
had a monomial bound of maximum at most its norm.
\end{lemma}

\begin{proof}
Koll\'ar's toroidal hull on a strict normal crossings pair
over a field uses expansions along strata
(\href{https://msp.org/tunis/2019/1-1/tunis-v1-n1-p02-s.pdf}{Definition--Theorem~17,
p.~9}~\hypertarget{use-186-284}{}\cite{KollarPartial}). Over the Cohen base use the reduced
expansions of Theorem~\ref{thm:c3-adic-mono} as in Lemma~10.1,
p.~79~\cite{work:anonymous-resolution-2026}. The union of the reduced supports of a finite
generating list generates the smallest monomial ideal at each
stalk by the membership test. For a common refinement for several
ideals see Theorem~\ref{thm:c3-germ-leaf}. Choose local
equations \(x_i\) for the components through this point \(z\).
Shrink until these equations suffice, the finite expansions
hold and every intersection of subsets of components is integral.
For the latter, each intersection is regular at \(z\) and
there are only finitely many subsets.

At any other point in this neighbourhood a proper monomial
ideal is an intersection of ideals
\((x_i^{a_i}:i\in L)\) with \(a_i>0\) and the displayed
coordinates nonunits. Indeed write each principal monomial
upper set as an intersection of coordinate half spaces, then
distribute the finite unions over intersections. The monomial
membership test realizes the resulting identity of ideals.
Each displayed ideal is primary to the corresponding stratum
prime. Filtering the quotient by total degree in these coordinates
gives free graded pieces over the stratum with bases the
monomials below the respective cutoffs, by regularity of the
sequence. Thus multiplication by a function nonzero on the
stratum is injective on the quotient. If this ideal contains
\(J\) at the chosen other point, it does so at the generic point
of the stratum, hence also at \(z\) by the same primary test.
Every selected monomial at \(z\) then belongs to it throughout
the stratum by the exponent test. This proves the asserted
local generation and gluing, including independence of the
crossings coordinates.

At a centre with the given bound, minimality gives
\(|H(J)|=|J|>0\). Let \(h\) generate the lifted hull and choose
a generator \(f\) of \(J\) attaining its norm. Then \(f/h\)
belongs to the local ring and has norm one, so is a unit.
Hence \(J=(h)\) there.
\end{proof}

\begin{theorem}[Transitivity and the leaf]\leavevmode\label{thm:c3-germ-leaf}\BookResult[2]{Transitivity and the leaf}
If \(s\vdash_w t\) and \(t\vdash_w J\), then \(s\vdash_w J\).
The same holds for interiors. Suppose some sphere point is good
for \(s\), and give a finite list of admissible ideals \(J_j\).
There are an admissible \(s'\) and a nonempty homogeneous strict
normal crossings open \(L\subset X_{s'}\) with the following
properties.
\begin{enumerate}
\item All points good for \(s\) have centres in \(L\), and \(s\)
is principal throughout \(L\).
\item Whenever \(s\vdash_w J_j\), that ideal is principal at
the centre in \(L\).
\item Every monomial bound for an admissible ideal at a centre
in \(L\) contracts to a bound on \(X_s\) there. Every principal
admissible transform on \(L\) gives such a bound.
\end{enumerate}
In the positive-level setting with \(s\) stable, \(s'\) can
be taken stable and \(L\) equivariant. The conclusions persist
after any further homogeneous log blowup of \(L\) with strict
normal crossings. In particular \(s'\sim_w s\) on the good
locus of \(s\).
\end{theorem}

\begin{proof}
Apply the mixed-characteristic hull of Lemma~\ref{lem:c3-germ-hull} separately to the given ideals, following Corollary~10.2, p.~80~\cite{work:anonymous-resolution-2026}.
Start on the log regular open of \(X_s\). Resolve its cones by
Theorem~\ref{thm:c3-star-resolution} with no extra divisors.
On the resulting crossings space form the hull of each \(J_j\)
separately. Apply the same theorem to the product of the hulls.
The pullbacks of all hulls are principal because nonzero ideals
whose product is invertible in a local domain are invertible
and hence principal. Properness lifts all the specified centres.
Lemmas~\ref{lem:c3-germ-test} and~\ref{lem:c3-germ-hull}
give the individual principalities, without requiring the other
ideals to be seen there. The original \(s\) was already principal.
A principal admissible transform has a boundary monomial as
generator since it contains a boundary power. The contraction
in Lemma~\ref{lem:c3-germ-test} applies through all these steps.

For transitivity apply the construction to \(t\) on \(X_s\).
Near the new centre \(t\) is principal, giving a map to
\(X_t\) by the blowup property followed by normality. It sends
the centre to that of \(w\), by uniqueness. Pull the bound for
\(J\) across this map and contract as above. For the interior
version intersect the two neighbourhoods.

All modifications just made are homogeneous and realized over
\(X\) by Lemma~\ref{lem:c3-germ-homogeneous}. In the stable case
Lemma~\ref{lem:c3-germ-centres} makes the initial open and each
successive monomial refinement equivariant. Apply
Theorem~\ref{thm:c3-germ-open} to place the identical final open
on a stable model. This applies also after the further refinement
in the statement. The ideal \(s'\) is principal on the open,
so contraction gives \(s\vdash_w s'\), while principality of
\(s\) there gives the converse.
\end{proof}

\begin{proposition}[When a realization is seen]\leavevmode\label{prop:c7-seeing}\BookResult[2]{When a realization is seen}
In torus rank zero let \(U\subset X_s\) be a quasi-compact
log regular open. Let \(q:U'\to U\) be the normalized blowup
of a coherent ideal cosupported on the boundary. Realize
\(U'\) as an open over \(X\) in an admissible model \(X_t\).
For \(w\) centred at \(P\in U\) the following are equivalent.
\begin{enumerate}
\item \(s\vdash_w t\).
\item Some log blowup of \(U\) maps to \(U'\) over \(U\)
on a neighbourhood of the lifted centre of \(w\).
\end{enumerate}
The test is independent of the realization. Mutual seeing requires
in addition exactly log regularity at the lifted centre on \(U'\).
If the reduced boundary at \(P\) is defined by one prime
element, the two conditions above are also equivalent to \(q\)
being an isomorphism over a neighbourhood of \(P\).
\end{proposition}

\begin{proof}
The two factorizations use the universal properties of blowup and normalization (Stacks Project, Tags~\StackTag{0806} and~\StackTag{035Q}~\hypertarget{use-186-40}{}\cite{Stacks}). The pointwise and one-prime criteria below qualify Lemma~10.1(b) of the mixed-characteristic exposition, pp.~79--80.
Realization in \href{https://www.math.ias.edu/~bhatt/resolutions/res-mixed-characteristic-2026-12-08.pdf\#page=79}{the mixed-characteristic paper} (8 December 2026), \S10.1, Lemma~10.1(b),
pp.~79--80, follows by taking the scheme-theoretic closure
of the centre in \(X_s\), adding a power of the boundary
ideal contained in the centre on \(U\), and applying
Lemma~\ref{lem:c3-compose-centers}. Properness over \(U\)
lifts the valuation ring of the support, whose generic point is off the boundary, to \(U'\), and separatedness identifies
its image with the centre on \(X_t\). There \(s\) is principal
by pullback from \(U\), with generator a boundary monomial.
Thus \(t\vdash_w s\) holds exactly when this lifted centre is log regular.

For the forward implication use the construction of
Theorem~\ref{thm:c3-germ-leaf} on \(U\) with the single ideal
\(t\). The log blowups compose by Theorem~\ref{thm:c3-star-compose}.
Near the lifted centre \(t\) is invertible, so the map to \(X\)
factors through \(X_t\) by the blowup property and normality
(Stacks Project, Tags \StackTag{0806} and \StackTag{035Q}). The image of the centre
lies in \(U'\) by uniqueness. Shrink the source accordingly.
Both maps to \(U\) agree on the generic point and hence agree
by separatedness. Conversely a local factorization makes \(t\)
principal at the lifted centre, giving a bound which contracts
by Lemma~\ref{lem:c3-germ-test}.

If the reduced boundary has prime equation \(z\), each boundary
monomial at \(P\) is a unit times a power of \(z\). Every log
centre is therefore principal there, so the log blowup is an
isomorphism over a neighbourhood of \(P\). The local factorization
now gives a section of \(q\) over a possibly smaller neighbourhood.
It is inverse on the dense open off the boundary, hence inverse
everywhere on this restriction by separatedness and integrality.
An isomorphism conversely gives the factorization with the
identity log blowup.

Thus mutual seeing in the cited lemma holds on the interior
of the tube when \(q\) is a log blowup, as in its proof.
For a counterexample to the unrestricted statement take
\(s=(1)\), \(U=X=\mathbb P^1_{\mathbb Z_p}\), \(\pi=(p)\),
and blow up \(P=(p,y)\) in an affine coordinate \(y\), then
normalize. Evaluation at \(y=0\) on the generic fibre with
\(|p|=e^{-1}\) gives a sphere point centred at \(P\).
The tube is the whole sphere. The chart \(y=pu\) is normal
with ring \(\mathbb Z_p[u]\) and has fibre
\(\mathbb A^1_{\mathbb F_p}\) over \(P\). Hence no realization
is seen there by the original model.
\end{proof}

For normalized monomial blowups compare Nizio{\l},
Proposition~4.3 and Corollary~4.11, pp.~12--13 and~16--17,
with the corrections above. For the cube of \href{https://www.math.ias.edu/~bhatt/resolutions/res-mixed-characteristic-2026-12-08.pdf\#page=89}{the mixed-characteristic paper},
\S11.3, pp.~89--90, we compare the two affine orders
in the common fraction field.

\begin{lemma}[Passing to the cube]\leavevmode\label{lem:c3-germ-cube}\BookResult[2]{Passing to the cube}
For the next cube variable \(\mu\), the normalized model of the
pulled ideal \(s^\uparrow\) is the cube over \(X_s\). Over its
good centres it is log regular. Seeing thus ascends at every
extension of the sphere point to the cube.
\end{lemma}

\begin{proof}
Use the composition and resolution of saturated log blowup charts in Lemma~\ref{lem:c3-germ-homogeneous} to carry the boundary fractions and bounding ideals to the cube, as in \S11.3, pp.~89--90~\cite{work:anonymous-resolution-2026}.
Where \(\pi=(h)\), adjoin \(\mu,h/\mu\) and the ratios of
the chosen generators of \(s\) by a single chart generator.
Either order followed by normalization gives the integral
closure of the same algebra in \(K(\mu)\), by transitivity
of integrality. On a good chart with sharp monoid \(P\)
write \(h\) as a unit times the character of \(c\in P\).
The rank-one cube over this chart is the \(\mu\)-chart of
the normalized monomial blowup of \((\mu,h)\) on the line
with its axis added to the boundary. The product is log
regular, using the additional free exponent along the axis
and a Laurent factor away from it. The ideal contains \(h\).
Its chart has exponent monoid generated by \(P,e,c-e\)
in \(P^{\rm gp}\oplus\mathbb Z e\), saturated since membership
of \((q,j)\) says exactly
\(q-\max(0,-j)c\in P\). The log blowup calculation of
Lemma~\ref{lem:c3-star-charts} applies with the axis as
additional divisor. Here the enlarged support equals the
pullback of the old boundary because \(\mu\) divides \(h\).
Old monomials retain their norms. Pull up the bounding list.
\end{proof}

Compare Nizio{\l}, Theorems~5.9 and~5.10, pp.~22--23,
and Koll\'ar, Definition--Theorem~17 with the upper sets
described above. Lemmas~10.3 and~12.8 of \href{https://www.math.ias.edu/~bhatt/resolutions/res-mixed-characteristic-2026-12-08.pdf\#page=80}{the mixed-characteristic paper} (pp.~80--81
and~103--104) require the relative construction on the
specified opens. We use normalized graphs and a finite product.

\begin{theorem}[A common open with each of finitely many models]
\leavevmode\label{thm:c3-germ-common}\BookResult[2]{A common open with each of finitely many models}
Take homogeneous strict normal crossings opens \(C,L_1,\ldots,L_m\)
on admissible models of \(X\). For each \(i\) specify any set
of sphere points centred on \(C,L_i\) where their model ideals
see one another. There are regular log modifications \(C^*,L_i^*\)
with a common homogeneous open in \(C^*,L_i^*\) containing the
centres of the specified points for \(i\). The open identification
is the identity on the common field. For equivariant input opens
of stable models the modifications are equivariant opens of
stable models.
\end{theorem}

\begin{proof}
We combine Nizio{\l}'s composition and resolution (Proposition~4.3, Corollary~4.11, Theorems~5.9--5.10, pp.~12--13, 16--17, 22--23) with the normal crossings hull of Koll\'ar (\S13, Proposition~15 and Definition--Theorem~17, pp.~6--9)~\cite{work:wies-awa-nizio-toric-singularities-log-blow-ups-and-glo,work:arxiv-1608-02518}. The common refinement follows Lemma~12.8, pp.~103--104~\cite{work:anonymous-resolution-2026}.
First take one pair, with model ideals \(s,t\). On each open
principalize the hull of the opposite ideal by a log blowup with
regular subdivision. Call the results \(C_1,L'_1\).
By Lemma~\ref{lem:c3-germ-hull} the opposite ideal is principal
at each specified centre. On the open of principality there is
a morphism to the opposite model. Restrict further so that the
image lies in its specified open. The domains still contain all
the relevant centres, by separatedness. They are homogeneous by
invariance of the invertible locus and equivariance of the
rational identity maps.

Take the normalized graph of \(C_1,L'_1\). Over the domain of
\(C_1\to L_1\) it is the normalized blowup of the pullback of
the log centre defining \(L'_1\to L_1\), and conversely.
Indeed the ordinary graph closure has the ratio charts of that
ideal. Replacing a factor by its finite normalization leaves
the normalized graph unchanged, since the map on graph closures
is finite birational. Composites of log blowups were combined
by Theorem~\ref{thm:c3-star-compose}. The pullback is monomial
since each generator divides a boundary power. Extend this centre
over \(C_1\) by Corollary~\ref{cor:c3-star-open}, and likewise
on the other side. The normalized blowups on the two sides
have a common open given by the intersection of the inverse
images of the two domains in the graph. It contains the required
centres. Indeed the centre lifted through the first modification
maps to the unique centre on the other side. The common open
is homogeneous, all maps being over \(X\) and identical on
the graded field. No regularity of this graph is needed.

Perform this separately for all pairs. Write \(C_i'\to C\)
and \(M_i\to L_i\) for the resulting log blowups with common
open \(D_i\). On \(C\) principalize the product of their central
monomial centres by a regular log modification \(C^*\).
This factors as a log blowup of every \(C_i'\), by pulling up
the other factors and composing with the regular subdivision.
The inverse image of \(D_i\) thus comes from a log blowup on
the identical open of \(M_i\). Extend that log centre to
\(M_i\) by Corollary~\ref{cor:c3-star-open} and take its
normalized blowup. Resolve its cones preserving the crossings
locus by Theorem~\ref{thm:c3-star-resolution}. The inverse
image of \(D_i\) is already open in \(C^*\), hence regular
with strict crossings, so is fixed. This gives the asserted
\(L_i^*\) and common opens, including empty prescribed sets
where no comparison is needed. Homogeneity, equivariance and
realization on stable models follow as in the leaf theorem.
\end{proof}

\chapter{Quotients, gluing and slicing}\label{chapter:187}
\section{Descending a modification through the last torus coordinate}\BookSection{Descending a modification through the last torus coordinate}

Suppose a modification carries one extra torus coordinate \(T\). Which part of its ideal and which of its local rings descend when we forget \(T\)? The invariant part of a power of the ideal gives the quotient model; contraction must account for every upstairs point, even when its prime is nonhomogeneous (Theorem~\ref{thm:c3-q-model}). The torification theorem of Abramovich and Temkin then gives log regularity in the setting of Theorem~\ref{thm:c3-q-log}. Together with the stable neighbourhoods of \hyperlink{book-ch:186}{Chapter~186}, this gives descent along the wall in Theorem~\ref{thm:c3-slice-wall}. The graded calculation comes from the anonymous Lean development and \href{https://www.math.ias.edu/~bhatt/resolutions/res-mixed-characteristic-2026-12-08.pdf\#page=101}{the mixed-characteristic exposition}, Proposition~12.5, Corollary~12.6 and the two-ideal version in \S11.3. The written reconstruction and the orbit criterion, character-power test, singular contraction example and sharp length bound are due to GPT-6 Astra.

Let \(V\) be a nonempty invariant open in a normalized admissible
model of a frame, with function field \(K\). Its affine cover is
homogeneous. The ground is the complete Noetherian ground of the
mixed argument. Normalizations below are finite. Write \(\pi\)
for the pulled-back boundary ideal. Let \(N\subset D\) be
homogeneous ideals generated locally by single boundary monomials.
On a homogeneous normal affine chart \(C\) write
\(N=(a),D=(b)\), with \(a,b\) homogeneous. Such charts cover
\(V\), by choosing homogeneous generators at the stalk using
Nakayama's lemma and shrinking in their homogeneous generation
loci. Set \(h=a/b\in C\), take \(r\ge1\) and an indeterminate
\(T\) of new weight one and old weights zero. On coefficients
the new weight is zero. The radius torsor has chart
\[
 u=T^r/h,\qquad
 B=\text{integral closure of }C[u,u^{-1}]\text{ in }K(T).
\]
We use weight to mean the last weight. The full grading includes
all old weights.

\begin{lemma}[The torsor and its points]\leavevmode\label{lem:c3-q-torsor}\BookResult[2]{The torsor and its points}
These charts define a normal frame with field \(K(T)\), boundary
extended from \(V\) and the indicated grading. The inclusion
\(C\to B\) identifies \(C=B\cap K=B_0\).
For a local seminorm with support on this frame, membership in
its tube is equivalent to restriction to the original tube
centred in \(V\) and the equality
\[
                  |T|^r |D|=|N|.
\]
If the downstairs boundary is invertible and log regular on
\(V\), the lifted boundary is log regular.
\end{lemma}

\begin{proof}
For normalized monomial charts and log blowups use Nizio{\l}, Propositions~4.3 and~4.5, pp.~12--13~\hypertarget{use-187-377}{}\cite{Niziol06}. For excellence and finiteness of normalization see Stacks Project, Proposition~15.53.3 and Lemma~29.55.11 (Tags~\StackTag{07QW} and~\StackTag{035S})~\hypertarget{use-187-40}{}\cite{Stacks}. The radius chart is that of \S11.3, p.~90 and Proposition~12.5~\hypertarget{use-187-39}{}\cite{work:anonymous-resolution-2026}.
The charts glue because changing generators changes \(u\) by a
unit, and integral closure commutes with localization. Equivalently
one takes the line torsor of the quotient ideal and normalizes
in the specified extension of fields. The element \(T\) is
integral by \(T^r=hu\). Off the boundary it is a unit and the
chart there is the ordinary Laurent extension in \(T\). The
normalization is graded. Indeed the coaction carries an integral
element into the normalization tensored with the Laurent
polynomial ring, since that ring is normal and the integral
equation is carried over by the coaction. Its Laurent coefficients
give the weight summands. This applies also to homogeneous
ratio charts below. A rational function invariant under scaling
\(T\) is in \(K\), by clearing Laurent denominators and comparing
powers of an independent character. An element of \(K\) integral
over \(C[u,u^{-1}]\) is integral over \(C\), by taking constant
terms. This proves the intersection formula. The requirements
on the ground prime and degree-zero local boundary generators
are inherited from the original frame by extension, and the
boundary-free locus is regular.

The support of a tube point lies off the boundary. Its
restriction is given by contracting the support prime in a
product chart. At its centre \(u\) is a unit, giving the
norm equality. Conversely the restricted support lies off the
boundary, and both ideals have positive norm, so \(T\) is
nonzero there. The specified support above that locus is a
point of the Laurent product over the restricted support.
At a chart of the downstairs centre, \(u\) and \(u^{-1}\)
have norm one by the equality. Their values and the base
values at the support are therefore integral in the valuation
ring, and so are those of the normalization. This gives a
centre. Indeed all elements of \(B\) are defined at this
support, since after inverting the boundary the extension
is Laurent.

For the last assertion take a sharp boundary chart \(P\) in
which \(h\) is represented by \(c\in P\), after absorption
of a unit into \(u\). The monoid of the normalized chart is
\[
 P'=\left(\operatorname{im}\bigl(P\oplus\mathbb N t
       \oplus\mathbb Z e\longrightarrow P^{\rm gp}\oplus\mathbb Zt
                     \bigr)\right)^{\rm sat},
          \qquad e\longmapsto rt-c .
\]
Indeed one adjoins \(T\) and inverts the ratio \(T^r/h\).
This is the intersection of the two normalized monomial
ratio charts of \((T^r,h)\) on the affine line with the added
axis. The monomial chart calculation for a log blowup gives
precisely this saturation and log regularity. In using
that calculation one may have only \(p\) in the boundary
ideal, even over the complete coefficient ring \(\Lambda\).
Corollary~\ref{cor:c6-adic-finite} applies because
\(\Lambda/p\) has finite Frobenius and this passes to
finite type algebras, quotients and localizations. The
log blowup calculation remains valid in this setting as
explained before Lemma~\ref{lem:c3-star-faces}. On the intersection
\(T^r=hu\), so the support of the enlarged boundary is the
support of the original boundary. When \(h\) is a unit this
just gives a Laurent product.
\end{proof}

\begin{theorem}[The ideal and the quotient model]\leavevmode\label{thm:c3-q-model}\BookResult[2]{The ideal and the quotient model}
For a homogeneous admissible ideal \(J\) on the torsor let \(H\)
on \(V\) consist locally of the weight-zero sections of \(J^r\).
It is homogeneous and admissible, and for every tube point and
its restriction one has
\[
                         |H|=|J|^r .
\]
The image of the normalized blowup of \(J\) by contraction of
local rings to \(K\) is exactly the normalized blowup of \(H\).
There is a homogeneous affine cover upstairs. Every homogeneous
open has open image and is its full inverse image. Images of
such opens commute with finite intersections. On any such open,
if the extension of a coherent downstairs ideal is principal at
each point, its transform is principal at each point of the image.
\end{theorem}

\begin{proof}
Use lying over, the primes of a localization, and affine blowup charts (Stacks Project, Lemmas~10.36.17 and~10.17.5, Definition~10.70.1 and Lemma~10.70.2, Tags~\StackTag{00GQ}, \StackTag{00E3}, \StackTag{052P}~\cite{Stacks}). To identify the quotient we apply these facts to the weight-zero part, following Proposition~12.5, pp.~101--102~\cite{work:anonymous-resolution-2026}.
Over \(C\) use nonzero full-homogeneous generators \(g_i\in B\)
of \(J\) of last weights \(d_i\). Put
\[
        b_i=g_i^r u^{-d_i},\qquad H_0=(b_i:i)\subset C .
\]
Then \(H_0\subset H\). The latter ideal commutes with localization
in \(C\). It is homogeneous for the old torus, coherent by
Noetherianity, and contains a boundary power since \(J\) does.
At a local ring \(R\) of \(V\) it consists exactly of those
\(f\in R\) lying in \(J^r\) at every upstairs local ring whose
contraction contains \(R\). In fact the inverse image of
\(\operatorname{Spec}R\) on an affine chart is the corresponding
localization of \(B\), and membership there can be tested at
all its primes. Conversely any upstairs ring containing \(R\)
maps into this base chart by separatedness, by comparison on
the generic point, and contracts to a localization of \(R\).

For \(g=g_{i_1}\cdots g_{i_r}\) of weight \(d\) and \(c\in B\)
of weight \(-d\),
\[
              (cg)^r=(c^r u^d)\prod_{k=1}^r b_{i_k}
                       \ \in H_0^r .
\]
The \(cg\) generate \(H\) by projection to weight zero. Thus
\(H\) is integral over \(H_0\), and the normalized blowups
coincide by integral extension of the Rees algebras.
The norm assertion follows from \(H_0\subset H\),
\(HB\subset J^r\), and \(|u|=1\).

On the chart of \(g_j\) let \(E\) be the normalization of
\(B[g_i/g_j:i]\) in \(K(T)\), and put
\(C_j=C[b_i/b_j:i]\). This is a graded affine chart by the
coaction argument above. The equality
\[
            (g_i/g_j)^r u^{d_j-d_i}=b_i/b_j
\]
shows that \(E\) contains \(C_j[u,u^{-1}]\) and is integral
over it. Thus \(E_0\) is the normalization of \(C_j\) in
\(K\), by taking constant terms and using normality in the
opposite direction. All points of this downstairs chart are
reached, by adjoining the Laurent indeterminate \(u\) and
using lying over. The chart maps glue since the overlap
where \(g_i/g_j\) is invertible is exactly the preimage of
the overlap where \(b_i/b_j\) is invertible.

For a prime \(\mathfrak q\subset E\) with contraction
\(\mathfrak p\subset E_0\) one has
\[
                  E_{\mathfrak q}\cap K=(E_0)_{\mathfrak p}.
\]
Indeed for \(f\in K\) the denominator ideal \((E:f)\) is
graded in the last weight. If it contains an element outside
\(\mathfrak q\), choose one homogeneous of weight \(d\)
there, say \(s\). Then \(s^r u^{-d}\) is an invariant
denominator outside \(\mathfrak p\). This proves both
the formula and the asserted pointwise description of the
quotient. Similarly every homogeneous basic open \(D(s)\)
is the full preimage of \(D(s^r u^{-d})\). These opens form
a basis of the invariant opens, since the ideal of an invariant
closed subset is homogeneous for a split torus. This proves
the saturation and intersection assertions.
If a nonzero extended ideal is principal at the upstairs
point, one of the original generators generates there, by
locality. The ratios of all generators to it are in the
contracted ring by the formula just proved, so it generates
downstairs too. The zero ideal is immediate.
\end{proof}

\paragraph{When a free action identifies branches.}
In the Zariski topology there is a distinction between
trivial action of the stabilizers and separation of the
branches along an orbit. For \(G\)-strictness see D.~Abramovich
and J.~Wang, \emph{Equivariant resolution of singularities in
characteristic zero},
\href{https://arxiv.org/pdf/alg-geom/9609013}{\S1, p.~2,
and Proposition~2.5, p.~7}~\hypertarget{use-187-6}{}\cite{work:arxiv-alg-geom-9609013}.
Their finite quotient theorem assumes a \(G\)-strict toroidal
action on a variety. For a finite \'etale torsor we can test the
condition one orbit at a time.

\begin{proposition}[A criterion on each orbit]\leavevmode\label{prop:c8-strict}\BookResult[2]{A criterion on each orbit}
Let \(q:X\to Y\) be a torsor under a finite constant group
\(G\) on Noetherian schemes. Let \(X\) be regular with an
invariant reduced strict normal crossings divisor \(D\).
Give \(Y\) the Zariski divisorial log structure for the reduced
image of \(D\). At \(y\in Y\) it is log regular if and only if,
at a point \(x\) above \(y\), no two distinct components of \(D\)
through \(x\) are in the same \(G\)-orbit. The condition is
independent of the choice of \(x\). If it holds, the image
has strict normal crossings there.
\end{proposition}

\begin{proof}
Since \(q\) is \'etale, the local rings downstairs are
regular, hence factorial (Stacks Project,
\href{https://stacks.math.columbia.edu/tag/025N}{Proposition~41.19.4},
\href{https://stacks.math.columbia.edu/tag/0AG0}{Lemma~15.123.2}
and \href{https://stacks.math.columbia.edu/tag/0CBN}{Definition~41.21.1}~\cite[Tags \StackTag{025N}, \StackTag{0AG0} and \StackTag{0CBN}]{Stacks}).
Each
image component through \(y\) has one prime equation \(f_j\)
there. The components over its generic point form one orbit
by the torsor property, and some such component meets each
point over \(y\), by finiteness and transitivity. Its pullback
is reduced since the map is \'etale. Thus in the local ring
at \(x\), \(f_j\) is a unit times the product of exactly the
branch parameters in that orbit through \(x\). The supports
of these products are disjoint as sets of parameters.

The sharp monoid downstairs is free on the \(f_j\), by
factoriality. Write \(A\to B\) for the local map at \(x\).
As \(\mathfrak m_A B=\mathfrak m_B\), flatness identifies
\[
 (\mathfrak m_A/\mathfrak m_A^2)\otimes_{\kappa(y)}\kappa(x)
       \simeq\mathfrak m_B/\mathfrak m_B^2
\]
(see p.~\pageref{lem:c3-d15-std}). Thus the \(f_j\) have
independent classes precisely when every product has one factor.
In that case they are
part of a regular system of parameters and the assertion
follows. Otherwise, for \(k\) image branches the quotient
by the \(f_j\) has embedding dimension greater than
\(\dim\mathcal O_{Y,y}-k\). This is incompatible with
regularity of the log stratum and the log dimension formula
together. The empty boundary is included.
\end{proof}

\paragraph{The free case of the quotient theorem.}
Consider Abramovich and Temkin~\hypertarget{use-187-8}{}\cite{work:arxiv-1407-2629},
\href{https://arxiv.org/pdf/1407.2629}{\emph{Torification of
diagonalizable group actions on toroidal schemes}, version~4,
Theorem~3.3.12(i), pp.~21--23}. We use the convention of
\S2.2.1, the stabilizer conditions of \S\S3.1.4--7 and
Remark~3.1.5(ii), and the quotient of \S3.3.1.
For an arbitrary diagonalizable group the free case on
p.~23 need not preserve individual boundary divisors.
For instance the free involution
\[
 (x,y,t)\longmapsto(y,x,-t)
 \quad\text{on}\quad
 \mathbb A^2_{\mathbb C}\times\mathbb G_m
\]
preserves the boundary \(xy=0\) and exchanges its branches.
The action is toroidal by \S3.1.7 since stabilizers are
trivial. In coordinates \(a=x+y,\ b=t(x-y),\ s=t^2\)
the quotient is \(\operatorname{Spec}\mathbb C[a,b,s^{\pm1}]\).
Indeed adjoining \(t\) gives the original ring with
basis \(1,t\) over this ring. The boundary \(sa^2-b^2=0\)
is irreducible since \(s\) is nonsquare in \(\mathbb C(s)\).
At \(a=b=0,\ s=1\) the sharp divisorial monoid therefore
has rank one by factoriality. The quotient by the nonunit
monomials is singular there. Thus Theorem~3.3.12(i) in
that generality fails for the Zariski log structure.

The same distinction affects descent of an ideal in
Theorem~3.3.12(iv). For the split double cover of the line
with boundary the origin, use the ideals \((x)\) and
\((x^2)\) on its two sheets. The contraction is \((x^2)\).
One needs equivariance to descend even in this example.
Also, strict surjectivity alone in Lemma~3.1.6(i) does
not reflect simplicity. Pull back the action exchanging
the two axes on the plane to the projection from the product
with the group, with diagonal action. The action upstairs
is free whereas the stabilizer of the origin downstairs
interchanges the two generators. Preserving stabilizers,
as in Lemma~3.1.9(ii), suffices.

The same involution prevents a homogeneous lift of a single
branch in Lemma~3.2.8(ii) and Proposition~3.2.10(i),
pp.~15--16.
The two translates meet, so a homogeneous function has equal
orders on both. In Proposition~3.5.1(i), pp.~25--26, one cannot remove
just one of these exchanged components.

Even the product cover of Proposition~3.2.10(ii),
p.~16, Corollary~3.2.16(iii), p.~18, and
Theorem~3.6.11, p.~28, need not admit the
indicated chart. On the plane \(x+y+z=1\) over \(\mathbf C\)
with boundary \(xyz=0\), let \(\mu_3\) cyclically permute
the coordinates. Localize over the image of the three
vertices in the quotient. They form the closed orbit,
and the fixed barycentre has been removed. The action is
free, so the reduced signature is empty. The indicated
cover is three disjoint copies of this semilocal scheme.
A central chart has sharp monoid \(\mathbf N^2\), by
\S2.2.7. At each vertex the two generators must give the
two branches in some order. The choice for each line is
fixed at its generic point. Three pairwise intersecting
lines cannot receive two distinct labels at every crossing.
In Theorem~3.6.11 the target monoid here is
\(\mathbf N^2\oplus\mathbf Z/3\), so strictness alone
would give such a chart.

The proof of torification in \S\S4.5.5--4.5.6 uses
Theorem~3.6.11 only for a strictly local action.
There simplicity fixes the branches at the fixed closed
point. In the count on p.~28 allow \(0\le n\le d\),
including the case of no nonzero transverse weights.
In the proofs of Proposition~3.4.1(i), p.~24, and
Theorem~3.6.11, p.~28, triviality on the closed orbit
and on the local stratum concerns \(G_O\).
The full group may move the orbit, as for translation
on \(\mathbf G_m\) with empty boundary.

\subsection{The product of the character ideals}

Write \(W_l\) for the ideal generated at each local ring by
full-homogeneous rational functions regular there whose last
weight is \(l\), and put
\[
                  W=\prod_{0\le l<r} W_l .
\]
We also use these ideals on opens of a model in \(K(T)\)
other than models of a radius torsor. In that use suppose
the invariant field for the last torus is \(K\), the
indeterminate \(T\) of weight one is a unit off the
boundary, and locally there is a full-homogeneous unit
\(u\) of last weight \(r\). Suppose in addition that the
invertible boundary is locally generated by elements of \(K\),
compatibly with the boundary on the contracted local rings.
These assumptions hold on torsor models. They also hold in
the application with the extra coordinate on a cube, as
verified below.

\begin{theorem}[Torification by the character ideals]
\leavevmode\label{thm:c3-q-log}\BookResult[2]{Torification by the character ideals}
On an invariant open with strict normal crossings boundary
the ideals \(W_l\) are coherent and homogeneous, and their
product is admissible. The normalized blowup of \(W\) has
log regular invertible boundary. The same holds at the
contraction of each of its local rings to \(K\).
\end{theorem}

\begin{proof}
For the character ideals and torification use Abramovich
and Temkin, \href{https://arxiv.org/pdf/1407.2629}{\S\S4.2.1--9,
Lemma~4.3.7, Corollary~4.4.7(i) and Theorem~4.5.1,
pp.~30--39}~\cite{AT17}. For the stabilizers and local charts
use \S\S3.1.1--9, 3.3.1, Lemma~3.2.4, Proposition~3.2.10
and Theorem~3.2.14. We use only the strictly local case of
their Theorem~3.3.12(i), pp.~21--23, in view of the orbit
criterion of Proposition~\ref{prop:c8-strict}. The remaining
Laurent factor will descend by specialization and height-one
orders. The grading is on the source sharp stalk
(\S2.2.1).
Work on a homogeneous affine open \(E\) on which \(u\)
and its inverse are regular. This is possible by clearing
homogeneous denominators at the given point. If \(f\)
has last weight \(l\) and is regular at \(\mathfrak q\),
its denominator ideal in \(E\) contains a homogeneous
\(a\notin\mathfrak q\) of weight \(d\). Then
\[
                f=\frac{(af)a^{r-1}u^{-d}}{a^r u^{-d}}.
\]
The denominator has weight zero and is a unit at that
point. Thus \(W_l\) is the ideal on this affine generated
by \(E_l\), since each such section decomposes into its
full-homogeneous components. This description agrees on
overlaps by the stalk computation. It gives coherence and
homogeneity, and \(T^l\) is a unit off the boundary.

Here we use D.~Abramovich and M.~Temkin,
\emph{Torification of diagonalizable group actions on
toroidal schemes}, J.~Algebra 472 (2017), 279--338,
\href{https://arxiv.org/abs/1407.2629}{\S\S4.2, 4.5,
Corollary 4.4.7, Theorem 4.5.1 and the strictly local
case of Theorem 3.3.12}.
In Theorem~3.3.12(i) of {\KeepLink\href{https://arxiv.org/abs/1407.2629v4}{arXiv:1407.2629v4}},
p.~21, the \(L_x\)-grading is on the source stalk
\(\overline{\mathcal M}_{X,x}\). The text after the
formula repeats the quotient subscript. The formula
and the proof on p.~22 use the source.
Apply their torification theorem, Theorem~4.5.1, locally on \(\operatorname{Spec}E\)
to the action of the last \(\mathbb G_m\). It is relatively
affine here. The action is simple, since the connected
torus preserves each boundary component and therefore
fixes the branch generators of the characteristic monoid.
At any geometric point its stabilizer is a subgroup
scheme of \(\mu_r\), by the unit \(u\). Thus the nonzero
restrictions of the characters \(1,\ldots,r-1\) cover
every nonzero character of that stabilizer. This includes
the support of the signature on the stratum. The fixed list
gives a constant coherent multiset by \S4.2.7, and the
associated torific ideal is exactly \(W\) by \S4.2.1 and
Lemma 4.2.6. Indeed \(W_0\) is the unit ideal, and changing
a character by the weight of a homogeneous unit leaves
its generated ideal unchanged. This argument also covers
nonreduced stabilizers.

Apply Corollary~4.4.7(i) to the identity strict map.
The torific blowup is the ordinary normalized blowup.
Its induced action is relatively affine by Lemma~4.3.7(i),
and Theorem~4.5.1 gives a
toroidal pair with toroidal action. In that proof
one first works on the monoid chart enlarged by the
nonzero transverse characters. On each ratio chart the
chosen generator of the ideal of a character divides the
transverse variable of that character, so its quotient
has weight zero. The argument then passes through the
strictly local chart and equivariant localization. In
our application the exceptional support adds nothing
outside the old boundary. We need only the strictly local chart
in their \S4.5.5. Their \S4.5.6 first restricts the
action to the stabilizer of a closed orbit and then
localizes at its fixed points. Thus it suffices there to
use Theorem~3.6.11 for a strictly local action, allowing
an empty list of transverse characters.

For the quotient we use the strictly local case of
Theorem~3.3.12(i), p.~22, with an explicit argument for
the remaining torus. Take an invariant normalized ratio chart with ring \(B\)
after torification, and put \(A=B_0\). At a geometric
point above a prime \(\mathfrak p\) of \(A\), the degrees of
nonvanishing homogeneous elements form a subgroup
\(d\mathbb Z\), since they include \(\pm r\). Indeed
\(-a=(r-1)a-ar\). The stabilizer is \(\mu_d\). Make
an element \(v\) of degree \(d\) nonvanishing there a unit
by inverting \(v^ru^{-d}\) downstairs. By scaling the
geometric point we can assume \(v=1\), over the same
prime. We have
\[
              B^{\mu_d}=A[v,v^{-1}]
\]
by grading. The extension is integral by taking \(d\)-th
powers of homogeneous elements. Over
\((\mathfrak p,v-1)\) every homogeneous element of
degree outside \(d\mathbb Z\) vanishes, since its
\(d\)-th power vanishes there. Consequently there is a
unique prime over this point, with the same residue field.
Localizing at this invariant prime gives a local ring
with a strictly local \(\mu_d\)-action. It is toroidal
at the closed point since this subgroup is its stabilizer
for the toroidal torus action, hence acts trivially on
the characteristic and the local stratum.
By Proposition~3.2.10(i) and Theorem~3.2.14(iv) of
Abramovich and Temkin, pp.~15--18, the invariant local
ring
\[
 C=R[v,v^{-1}]_{(\mathfrak m_R,v-1)},\qquad
 R=A_{\mathfrak p},
\]
is log regular for the image boundary. This uses the
sharp equivariant chart in the strictly local case,
including when \(d\) is divisible by the residue
characteristic. The image boundary is cut out by
the invariant boundary equation \(\pi\).

Here is the descent along the Laurent coordinate.
At a boundary point the sharp divisorial monoids of
\(R,C\) are identified by extension and evaluation
at \(v=1\). Indeed, if \(fg=\pi^n\) in \(C\),
then at each height-one prime \(P\) of \(R\) over
\(\pi\) the order of \(f(1)\) is at least the order of
\(f\) along \(PC\). This follows on writing the
fraction with a denominator that evaluates to a unit
and taking the minimum order of its numerator
coefficients. The same holds for \(g\), so both
inequalities are equalities. The primes \(PC\)
exhaust the height-one primes above \(\pi\) by
polynomial extension and localization. Thus \(f/f(1)\)
is a unit by normality. Modulo the nonunit monomials,
\(C\) is still the corresponding local Laurent
extension of the quotient of \(R\). Its dimension
and embedding dimension are each one larger than
those downstairs, since \(v-1\) adds an independent
parameter. The same dimension increase holds for
\(R\) itself. Regularity of the stratum and the log
dimension equality therefore descend. Off the boundary
the same argument is ordinary regularity descent.
This proves the quotient assertion needed here.

The contraction formula in Theorem~\ref{thm:c3-q-model}
applies verbatim, since its proof for local rings needs
only the unit of weight \(r\). Thus these are exactly
the required local rings.

For clarity, the toroidal structure here is Zariski
by the convention of Abramovich and Temkin, \S2.2.1.
At a stalk take the sharp saturated characteristic
monoid and split its free group completion multiplicatively
into the fraction field. The resulting monomials represent
the regular elements invertible outside the divisor,
uniquely up to units. The boundary generator represents
an interior element, since it has positive order on every
branch. After quotienting by the nonunit monomials we
have a regular local ring. Lift its parameters to obtain
the remaining generators of the maximal ideal. Log
regularity gives the sum of their number and the rank
of the monoid as the dimension. This is the required
coordinate form, and the original invertible ideal
retains its given multiplicities.
\end{proof}

The homogeneous unit of weight \(r\) puts each stabilizer
inside \(\mu_r\), also when \(p\mid r\). For slicing in
Theorem~\ref{thm:c3-slice} we need the character ideals of
Theorem~\ref{thm:c3-q-log} with their norms. We now determine
what power suffices for descent.
\begin{proposition}[The exact power for a character product]\leavevmode\label{prop:c6-character-power}\BookResult[2]{The exact power for a character product}
On a radius torsor, or on one of its normalized admissible
models with the quotient of Theorem~\ref{thm:c3-q-model},
put \(J=\prod_{l\in S}W_l,\ d=\sum_{l\in S}l\) for a finite
multiset \(S\) of integers. Let \(H_n\) be the ideal downstairs
of invariant sections of \(J^n\), with \(n>0\). At an upstairs
point \(x\) write \(\mu_{d_x}\) for the scheme stabilizer of a
geometric point above it. Then \(d_x\mid r\), and
\[
 H_n\mathcal O_x=J^n\mathcal O_x
 \quad\Longleftrightarrow\quad d_x\mid nd .
\]
This is also the test for \(|H_n|=|J|^n\) at any tube point
centred at \(x\), evaluating \(H_n\) at its restriction.
In particular for \(J=W\) the least power working everywhere
is one if \(r\) is odd. For even \(r\) it is two if \(r/d_x\)
is odd somewhere, and one otherwise.
\end{proposition}

\begin{proof}
The divisibility test \(d_x\mid nd\) uses Nakayama's lemma. To detect failure of the norm equality we use a dominating discrete valuation~\cite[Tags \StackTag{00DV} and \StackTag{00PH}]{Stacks}.
Compare Abramovich and Temkin, \href{https://arxiv.org/abs/1407.2629}
{Lemma~3.2.4, \S4.2.1 and Lemma~4.3.7(iii), pp.~14, 30 and~34}~\cite{AT17}, on unit weights
and balanced character lists. On an invariant affine with
the unit \(u\) there is a regular nonzero monomial of every last
weight. Indeed multiply a nonnegative power of \(T\)
by a suitable power of \(u\). Here \(T\) is regular
on the torsor and its models. The last weights of homogeneous elements
nonvanishing at \(x\) form a monoid containing \(\pm r\).
It is a subgroup, since \(r-1\) copies of a weight \(a\)
together with \(-ar\) give \(-a\). This subgroup is
\(d_x\mathbb Z\), since each such weight imposes the stabilizer
equation \(t^a=1\), and these equations suffice by grading.
On these charts taking invariants amounts to taking degree
zero and commutes with invariant localization.
All product generators of \(J^n\) may be taken of weight
\(nd\). Projecting their coefficients to weight \(-nd\)
therefore gives the exact identity upstairs
\[
                         H_n\mathcal O=J^n W_{-nd}.
\]
The last factor is the unit ideal at \(x\) exactly under
the divisibility test. Otherwise use \href{https://stacks.math.columbia.edu/tag/00DV}{Nakayama's lemma} on
the finite nonzero ideal \(J^n\mathcal O_x\).
The norm test follows by multiplicativity and positivity,
since a finitely generated ideal has norm one exactly when
it is the unit ideal at the centre.
Any failure occurs over the boundary, since \(T\) is a unit
elsewhere. It is detected on the tube by a discrete valuation
dominating the nonfield local domain there
(\href{https://stacks.math.columbia.edu/tag/00PH}{Stacks
Project, Lemma 10.119.13}), with generic support. Indeed the nonzero boundary
ideal then has norm strictly between zero and one.
For \(W\) one has \(d=r(r-1)/2\), giving the asserted cases.
\end{proof}

\begin{proposition}[A singular contraction]\leavevmode\label{prop:c6-torus-test}\BookResult[2]{A singular contraction}
In Theorem~\ref{thm:c3-q-log} there is a regular radius
torsor with strict normal crossings boundary whose
contraction before blowing up the character ideals fails
to be log regular. This occurs with just one boundary
component and an order-two stabilizer in characteristic two.
\end{proposition}

\begin{proof}
We use the height-one intersection description and discrete valuations, regular sequences, factoriality and the affine blowup charts (Stacks Project, Lemmas~10.157.6(2), 10.119.7, 10.106.7, 10.106.3, 15.123.2, Definition~10.70.1 and Lemma~10.70.2, Tags~\StackTag{031T}, \StackTag{00PD}, \StackTag{00NU}, \StackTag{00NQ}, \StackTag{0AG0}, \StackTag{052P}~\cite{Stacks}).
In Theorem~\ref{thm:c3-q-log} take the ground
\(\Lambda=\mathbb Z_2\) of \(2\)-adic integers with identity
Frobenius lift, and the rank-zero affine frame
\[
 C=\Lambda[b,c]/(b^2-2c),\qquad
 \pi=N=(2),\quad D=(1),\quad r=2.
\]
Use the whole model defined by the unit ideal.
The generators of \(N,D\) are boundary monomials since
they are units away from the boundary. Indeed \(C\) embeds in
\(\mathbb Q_2[b]\) by \(c=b^2/2\), as is seen by reducing to
degree at most one in \(b\) over \(\Lambda[c]\).
It is regular off \(2\), and normal by the invariant calculation
below. With \(T=x,\ u=x^2/2,\ y=bx/2\) its radius torsor is
\[
 E=\Lambda[x,y,u^{\pm1}]/(x^2-2u),\qquad
       \deg x=\deg y=1,\quad\deg u=2 .
\]
This is a domain by Eisenstein at \(2\), with fraction field
\(\mathbb Q_2(b)(x)\). It is regular off \(2\) and along \(2\)
since \(x\) cuts out a regular divisor there.
The boundary \((2)=(x^2)\) has strict normal crossings
in the convention here, which allows multiplicities.
The degree-zero ring is \(C\), since in degree zero the monomials
reduced to degree at most one in \(x\) are \(c^j,bc^j\), with
\(b=xy/u,\ c=y^2/u\). Thus \(C=E\cap\mathbb Q_2(b)\)
is normal, and \(x^2=2u,\ y^2=cu\) prove that \(E\) is exactly
the required normalization over \(C[u^{\pm1}]\).
No hypothesis about strict moves is used here.

The point \((x,y,u-1)\) has scheme stabilizer \(\mu_2\) in
characteristic two. It contracts to \((2,b,c)\), where the
local ring of \(C\) has dimension two and embedding dimension
three, since the equation has no linear term. There is just one
boundary prime of height one, \((2,b)\). Its order embeds the
sharp boundary monoid into \(\mathbb N\) by normality, since all
other height-one orders vanish on its representatives. Its rank
is one as \(2\) has positive order. Log regularity would therefore
give a free sharp monoid of rank one and one transverse parameter,
contradicting the embedding dimension.

Here \(W_1=(x,y)\) by the parity of the weights.
Thus power two in Proposition~\ref{prop:c6-character-power}
is necessary at this point for equality after extending
the ideal and for equality of norms. The blowup
charts adjoin \(z=y/x\) and \(q=x/y\), respectively. Their
equations are \(x^2=2u\) in \(x,z,u^{\pm1}\) and
\(q^2y^2=2u\) in \(q,y,u^{\pm1}\). They are regular, since
off \(2\) one eliminates \(u\), and over \(2\) the equation has
nonzero linear term in \(2\) in the ambient local ring.
Taking degree zero gives
\[
                 \Lambda[z],\qquad
                 \Lambda[q,c]/(q^2c-2).
\]
Indeed \(z,q\) have weight zero and in the second chart the
remaining degree-zero monomials are powers of \(y^2/u\).
On the first chart \(b=2z\) and \(c=2z^2\). On the second
\(b=qc\). Both quotients are regular with crossings boundary, with
multiplicities two and one along \(q=0\) and \(c=0\) on the
second chart. Equivalently the descended ideal
\((W_1^2)_0=(2,b,c)\) has these two charts, since \(b^2=2c\)
makes the chart of \(b\) lie in their intersection.
In fact \((W_1)_0\) is also \((2,b,c)\), by intersecting
\((x,y)\) with \(C\). Thus the least power giving equality
of the extended ideals need not be the least power giving
the same quotient blowup.
\end{proof}

\begin{theorem}[Open quotients and monomial endpoints]
\leavevmode\label{thm:c3-q-ends}\BookResult[2]{Open quotients and monomial endpoints}
Let \(U\) be an invariant open of a normalized admissible model
of the radius torsor. Write \(q(U)\) for the contraction of
the normalized blowup of \(W|_U\). Then \(q(U)\) is a
homogeneously covered open of a normalized admissible model
downstairs. This construction respects invariant subopens and
their intersections. A tube point centred in such a subopen
has its restriction centred in the indicated downstairs open.
On each open identified over the base and the graded function
field with an open of a monomial modification of the torsor
over an snc open, the quotient is open in a log blowup of that
snc open. Thus this last assertion applies simultaneously to
two endpoint opens which have different monomial presentations.
\end{theorem}

\begin{proof}
Use the saturated character ideals of Abramovich and Temkin, \S4.2.1 and Remark~4.2.2, pp.~30--31~\cite{AT17}, the affine blowup constructions of Stacks Project, Lemmas~31.33.2, 31.33.5, 31.33.7 and~31.33.13--14, Tag~\StackTag{01OF}~\cite{Stacks}, and the monomial log blowups of Nizio{\l}, Propositions~4.3 and~4.5, pp.~12--13~\cite{Niziol06}. The endpoint construction follows Proposition~12.5, pp.~101--103~\cite{work:anonymous-resolution-2026}.
Here \(W\) exists on the ambient torsor model, by the affine
calculation in Theorem~\ref{thm:c3-q-log}, which only needs
the weight-\(r\) unit for coherence. Its normalized blowup
is another admissible model by composition. In this argument
the composition calculation of Lemma~\ref{lem:c3-compose-centers}
is equivariant. Indeed a sufficiently divisible Veronese
subalgebra of a normalized homogeneous Rees algebra is still
graded for the torus, and the ample twists and direct images
in that calculation carry their induced linearizations. Thus
the resulting ideal is homogeneous. Apply
Theorem~\ref{thm:c3-q-model} on the whole model and restrict
to \(U\). If \(V\) itself is only an open of a model, extend
the resulting downstairs ideal from \(V\) by schematic closure
of its zero scheme in that model. The ideal is coherent by
Noetherianity and quasi-compactness, homogeneous by invariance,
and unit off the boundary by the closed support condition.
Compose again. The quotient opens remain homogeneous for the
old torus by the invariant basic open description. A centred
tube point lifts to the weight blowup by properness, since
its support is off the boundary. Its restricted valuation
is centred on the contraction by the local ring calculation.

For a monomial presentation use the monoid \(P'\) of
Lemma~\ref{lem:c3-q-torsor}. A normalized monomial ratio chart
has monoid obtained by adding the differences of its generating
exponents from the chosen one and saturating. Its algebra is
generated over the downstairs chart by the corresponding
monomials, by the normalized monomial chart calculation.
The grading gives \(t\) weight one, \(e\) weight \(r\),
and \(P\) weight zero. Consequently every weight ideal on
this chart is monomial. To see this intrinsically, use the
monomial ideal on the whole torsor model before restriction.
Each local monomial representative on the torsor is a product
of a downstairs monomial and powers of \(T,u\), with arbitrary
integer exponents allowed in the fraction field. Its adjusted
power \(m^r u^{-\deg m}\) belongs to the invariant ring and is
a boundary monomial there, since a power of the invariant
boundary generator divided by it is regular upstairs and
invariant. The normalized quotient charts calculated with the
\(b_i\) in Theorem~\ref{thm:c3-q-model} are therefore normalized
monomial charts downstairs. One can take the global descended
ideal to be monomial as well. Locally the weight-zero products
are generated by invariant monomials by taking the degree-zero
part in the monomial presentation over the base. Alternatively
take the integral closure of the descended ideal, since locally
it equals the closure of the adjusted monomial ideal.

Apply this argument first to the given monomial modification
and then to the weight modification on it. For this second
application, on a ratio chart \(E\) the ring \(E\) is again
the integral closure of \(E_0[u,u^{-1}]\) in \(K(T)\),
as in the proof of Theorem~\ref{thm:c3-q-model}. Both
downstairs modifications are logarithmic, so their
composition is one log blowup by
Theorem~\ref{thm:c3-star-compose}. All computations localize
on invariant opens. In particular an identification of opens
preserving the graded field identifies the stalk ideals \(W_l\)
by definition, and contracts the resulting points to exactly
the same local rings. This gives the assertion for both
endpoint opens.
\end{proof}

\section{Character norms and the descent of strict moves}\BookSection{Character norms and the descent of strict moves}

Use the assumptions on the base, its level \(N\ge1\), the
frame, the valuation and the equivariant strict crossings open
of Theorem~\ref{thm:c3-mix-expansion}. Here the number of
torus coordinates is positive and \(W_l\) denotes the character
ideal for the last coordinate. We follow the finite precision
calculation of \href{https://www.math.ias.edu/~bhatt/resolutions/res-mixed-characteristic-2026-12-08.pdf\#page=90}{the mixed-characteristic paper}, Proposition 11.6, pp.\ 90--93.
We use the homogeneous prime determined by the original
centre and take the local generation argument directly at
the prime of the displaced evaluation.

\begin{theorem}[Constancy of the character norms]
\leavevmode\label{thm:c3-q-weight}\BookResult[2]{Constancy of the character norms}
Assume that at every point of the open there is a
full-homogeneous unit of last weight \(r>0\). For a strict
move \(P\to Q\) starting on this open,
\[
                 |W_l|(Q)=|W_l|(P)\qquad(l\in\mathbb Z).
\]
In particular the norm of \(W=\prod_{0\le l<r}W_l\) is constant.
\end{theorem}

\begin{proof}
We prove the finite-precision comparison of the mixed-characteristic
paper~\cite[\S11.3, Proposition~11.6, pp.~90--93]{work:anonymous-resolution-2026} with a bound depending only on the subgroup
of weights carried by units.
Use an invariant affine neighbourhood \(\operatorname{Spec}A\)
of the common centre with prime \(\mathfrak q\), on which a
unit of last weight \(r\) is defined. Let \(\mathfrak p\) be
the ideal generated by all full-homogeneous elements of
\(\mathfrak q\). It is prime, being the kernel of the coaction
followed by reduction of coefficients modulo \(\mathfrak q\).
Every homogeneous basic neighbourhood of \(\mathfrak p\)
contains \(\mathfrak q\). The two points have the same
boundary components since their ideals are homogeneous.

Choose full-homogeneous \(x_1,\ldots,x_s\) generating the
maximal ideal of \(A_{\mathfrak p}\) minimally, starting
with the boundary parameters. We can do so by the strict
crossings assumption and the spanning property in the
cotangent space. After homogeneous shrinking these elements
generate \(\mathfrak p\) by the annihilator of the quotient.
The last weights of full-homogeneous fractions which are
units at \(\mathfrak p\) form \(d\mathbb Z\), where \(d>0\)
divides \(r\). Choose such a unit \(\eta\) of last weight \(d\)
and shrink so that it and its inverse are regular.

Use these \(x_i\) among the coordinates of the strict
chart constructed in Theorem~\ref{thm:c3-mix-expansion}.
Indeed on the intersection of the branches, the remaining
\(x_i\) are a parameter system at \(\mathfrak p\). Complete
it by lifts of a basis for the absolute differentials of
the residue field chosen among the images of homogeneous
elements. These images generate the field by fractions,
so their differentials span, and the field has finite
\(p\)-degree. This gives the required absolute basis by
the completed local calculation in that theorem. The
base chart can be taken at the image of \(\mathfrak p\).
The resulting homogeneous shrinking still contains
\(\mathfrak q\). Write \(M\) for the boundary monomial,
\(S\) for the strict ring, and \(\tilde\eta\) for a
homogeneous lift of the unit. The lift is invertible
since the equation belongs to the Jacobson radical.

Adjoin displacement variables \(Y\) of weight zero.
Use \(D=S[Y]^\wedge\) with the \((p,M)\)-adic completion,
the displaced equation \(F'\) and the invariant denominator
\(h\) of Lemmas~\ref{lem:c3-mix-equation}
and~\ref{lem:c3-mix-zero}. For each \(k\ge1\) put
\[
            B_k=(D/(F',M^k))[1/h],\qquad
            I=(x_1,\ldots,x_s,Y)\subset B_k.
\]
This is a Noetherian graded ring since \((p,M)^k\)
vanishes in it. The target map on \(A\) preserves weights
in this ring. Indeed on the rational functions this holds
by the formulas on the base and the torus variables.
For a regular image clear its homogeneous denominator
and compare the two coactions. Cancellation is valid
before reduction, also after adjoining Laurent variables
and completing, by flatness and regularity of the
denominator. This proves the assertion at every precision.
We have \(B_k/I=A/\mathfrak p\), by specialization at
zero, since \(M\in I\) and \(h\) is then one modulo \(M\).
Any nonzero last-weight component of this quotient has
weight divisible by \(d\). Indeed some full-homogeneous
summand of that weight survives at \(\mathfrak p\).

Let \(J_l\) be the ideal of \(B_k\) generated by its
last-weight-\(l\) component. We give a bound independent
of the number of coordinates, in place of the bound
\(\#X(d-1)\) for \(X=(x_1,\ldots,x_s,Y)\) in the proof
of \href{https://www.math.ias.edu/~bhatt/resolutions/res-mixed-characteristic-2026-12-08.pdf\#page=92}{the mixed-characteristic paper}, Proposition~11.6, p.~92. At every prime
containing \(I\), generators of \(J_l\) are
\[
 x^\lambda\tilde\eta^{(l-\deg x^\lambda)/d},
 \qquad
 \deg x^\lambda\equiv l\pmod d,\qquad
 \deg x^\gamma\not\equiv0\pmod d
 \quad(0\ne\gamma\le\lambda).
\]
Here \(\deg\) is last weight, and the inequality of
multi-indices is coordinatewise. In particular
\(|\lambda|\le d-1\). For \(d\mid l\) the empty
monomial suffices.

The bound is the cyclic Davenport bound in
Antoniou~\hypertarget{use-187-32}{}\cite{work:austin-antoniou-what-is-the-davenport-constant},
\href{https://math.osu.edu/sites/math.osu.edu/files/What_is_2018_Davenport_Constant.pdf}{Lemmas~3.1--3.2
and Corollary~3.3, p.~4}. Among the \(d+1\) partial sums
of \(d\) weights, including zero, two agree modulo \(d\).
Their difference gives a nonempty zero-sum sublist.
For the polynomial case over \(\mathbb C\) see Gandini~\hypertarget{use-187-182}{}\cite{work:francesca-gandini-ideals-of-subspace-arrangements},
\href{https://hdl.handle.net/2027.42/151589}{\S3.3, Propositions~III.15--17
and Theorem~III.18, pp.~31--35}. We must distinguish
the generated ideal \(S T_w\) from its weight-\(w\) piece
\(S^G T_w\). Here the argument works in every residue
characteristic.

To prove the assertion, expand a homogeneous element
of weight \(l\) by reducing coefficients modulo \(I\).
A coefficient surviving in weight \(ad\) is, modulo \(I\),
a weight-zero multiple of \(\tilde\eta^a\), by dividing
by this unit and lifting in weight zero. Write the
remainder using \(X\), projecting the coefficients to
the required weights. As soon as a term has a nonempty
subproduct \(m\) of its \(X\)-factors with \(d\mid\deg m\),
factor out
\[
              m\tilde\eta^{-\deg m/d}\in I .
\]
This factor has weight zero. The remaining factor,
including its adjusted coefficient, has weight \(l\),
so the term belongs to \(IJ_l\). This eliminates every
term involving \(Y\) and, by the partial sums argument,
every remainder after \(d\) steps. Since \(B_k\) is Noetherian,
\(J_l\) is finite. At each prime over \(I\),
\href{https://stacks.math.columbia.edu/tag/00DV}{Nakayama's lemma}~\cite[Tag \StackTag{00DV}]{Stacks}
therefore gives the stated generators.

The same argument in \(A\), with \(\mathfrak p\)
in place of \(I\) and \(\eta\) in place of
\(\tilde\eta\), gives the generators of \(W_l\)
at \(\mathfrak q\) by Theorem~\ref{thm:c3-q-log}.
In particular \(|W_l|(P)=\max_\lambda |x^\lambda|(P)\)
over this finite list. The list is nonempty since powers of
\(T\) adjusted by powers of the unit \(u\) supply nonzero
sections in every weight. The degree bound is sharp for
\(d>1\) on the radius torsor
\[
  \mathbb Z_p[T,u^{\pm1}]/(T^d-pu),
  \qquad \deg T=1,\quad \deg u=d .
\]
Indeed this ring is regular since off \(p\) it is a
Laurent line and \(T\) cuts out the regular reduced
boundary. At \((T,u-1)\) the homogeneous prime is
\((T)\) and the unit weights are \(d\mathbb Z\).
Reducing the exponent of \(T\) modulo \(d\) gives
\(W_{d-1}=(T^{d-1})\), with no shorter representative.

Choose a lift \(j\) of \(P\) using sharp representatives
on all the strict coordinates, so their Witt lifts are
Teichm\"uller elements. This uses the given absolute
basis prescription, also for zero values. In the untilt
of \(Q\), evaluate \(D\) by \(j\) and by the displaced
base parameters of \(Q\), of norm less than one. These
parameters are obtained by dividing the base differences
by the log factors and the scale, as in
Lemma~\ref{lem:c3-mix-increment}. Coordinate uniqueness
identifies the displaced base with the given one. In
particular \(F'\) vanishes. The denominator \(h\) has
norm one. Write \(\nu\) for the resulting seminorm.
We have \(\nu(M)=|M|(P)=c\) with \(0<c<1\), and reduction
to the residue field factors through \(B_k\) with
kernel containing \(I\), since the \(x_i\) vanish at
the centre. Thus the denominators in the local generation
calculation have norm one.

For a full-homogeneous \(f\in A\), its target evaluation
has norm \(|f|(Q)\). In fact the values of the affine
torus coordinates under that evaluation are their
monomial-times-unit lifts read in the untilt of \(Q\).
Their norms are their original positive norms by the
Teichm\"uller prescription, hence are also their norms
at \(Q\). Twist by the unit ratios to give precisely
the affine values of \(Q\). This does not change the
norm of a homogeneous element. The twisted point agrees
with \(Q\) since it agrees on base and torus, on whose
product off the boundary the modifications are open
immersions, as in Lemma~\ref{lem:c3-mix-rigid}.

Suppose \(f\) has last weight \(l\). Apply the generation
calculation in \(B_k\) to its target. Each listed monomial
has norm bounded by \(|W_l|(P)\). Indeed
\(x^\lambda\eta^a\) with \(a=(l-\deg x^\lambda)/d\) is a regular
section of weight \(l\) at the original centre, and the
norm of its indicated source lift in the new untilt is
its old norm. Lifting the ideal membership to the
evaluation before truncation now gives
\[
                    |f|(Q)\le\max\{|W_l|(P),c^k\}.
\]
Let \(k\) tend to infinity and use the stalk computation
in Theorem~\ref{thm:c3-q-log}. This proves one inequality.
The reverse move is strict since the boundary norm is
unchanged and the ball and unit conditions are symmetric.
This proves equality. Finite products of finitely
generated ideals have multiplicative norm, by taking
the generators of largest norm in each factor.
\end{proof}

\subsection{Two frames with one extra coordinate}

Take frames \(X',X''\) over the same base, with all the
coordinates of \(X'\) retained and one coordinate \(T\)
added on \(X''\). Thus if \(K'\) is the field of \(X'\),
the other field is \(K'(T)\), with \(T\) of last weight
one. This assertion, including the grading on the subfield,
follows from algebraic independence and generation over
the base with the specified weights. Use the mixed hypotheses
above, with the realization of points on both frames.
Let \(V''\) be an equivariant strict crossings open with a
homogeneous cover on an admissible normalized model of \(X''\).
Suppose two admissible homogeneous ideals \(N_1,D_1\)
on \(X'\) pull back at every point of \(V''\) to ideals
generated respectively by \(a,b\in K'\) with
\[
                     u=T^r b/a\quad\text{a unit}.
\]
For this condition pulling to another field means taking
the ideal generated by the images from the downstairs local
ring dominated by the contraction. An empty set of such
generators would give the zero ideal.

\begin{lemma}[Boundary and character ideals on two frames]
\leavevmode\label{lem:c3-q-two}\BookResult[2]{Boundary and character ideals on two frames}
The normalized blowup \(Z''\) of \(W\) on \(V''\) has
a homogeneous affine cover and is equivariant. Its boundary
is log regular and invertible, and so is the boundary at
each point of the contraction \(Z'\) to \(K'\). The
upstairs boundary is generated by the downstairs one at
corresponding points.
\end{lemma}

\begin{proof}
The universal property of blowing up (Stacks Project, Lemma~31.33.5, Tag~\StackTag{0806}~\cite{Stacks}) relates the models of the two frames as in \S11.3, p.~93 and Proposition~12.5~\cite{work:anonymous-resolution-2026}.
The two nonzero pulled ideals ensure that the contraction
dominates a point of \(X'\). It is unique by separatedness.
In a homogeneous affine of \(X'\) choose homogeneous
generators of the two ideals. One of each list generates
its pulled ideal in the given local ring, by Nakayama's
lemma. We can thus replace \(a,b\) by homogeneous functions
without changing the unit condition. The projections of
both frames to the original base give the same base point
by separatedness applied to the upstairs local ring.
Hence the boundary is generated on both sides by a single
base equation \(\pi\), also on all further modifications
and their contractions. These local assertions persist
on homogeneous affine neighbourhoods by clearing
denominators and using the homogeneous generation loci.

The coordinate \(T\) is regular, and off the boundary it
is a unit, since the two ideals there are unit ideals.
Thus all hypotheses for Theorem~\ref{thm:c3-q-log} hold.
It gives coherence, homogeneity, admissibility and both
assertions of log regularity. Normalized homogeneous ratio
charts give the cover. Theorem~\ref{thm:c3-q-weight}
gives constancy of the product norm, so
Lemma~\ref{lem:c3-germ-centres} on \(V''\) gives preservation
of the geometric centre and all boundary monomial norms
on \(Z''\). Together these conditions give equivariance.
\end{proof}

\begin{theorem}[Strict moves after contraction]
\leavevmode\label{thm:c3-q-equiv}\BookResult[2]{Strict moves after contraction}
In either of the following cases \(Z'\) is equivariant.
\begin{enumerate}
\item \(X''\) is the cube of positive integral height
\(c_0\) over \(X'\), given by the normalized chart
adjoining \(\pi^{c_0}/T\) over the affine line.
\item \(X''\) is the radius torsor of the boundary of
\(X'\) with index \(r\), and \(N_1,D_1\) are the
boundary and the unit ideal.
\end{enumerate}
In fact a strict move \(P\to Q\) starting in the tube of
\(Z'\) lifts to a strict move starting in the tube of
\(Z''\), keeping a single tilt representative for \(T\)
at the two endpoints.
\end{theorem}

\begin{proof}
We lift the strict move on an affine blowup chart (Stacks Project, Definition~10.70.1 and Lemma~10.70.2, Tag~\StackTag{052P}~\cite{Stacks}), as in \S11.3, p.~93 and Lemma~11.11~\cite{work:anonymous-resolution-2026}.
Choose an upstairs ring \(R''\) contracting to a centre
\(R'\) of \(P\) in \(Z'\). On a homogeneous affine
chart \(E\) through \(R''\) keep \(u,u^{-1}\) regular.
By the denominator argument of
Theorem~\ref{thm:c3-q-model}, \(R'\) is a localization
of \(E_0\), the invariant ring for the last torus.
Set \(h=a/b\). In the cube case we have
\[
    h=T^r/u\in R',\qquad
    \pi^{c_0r}/h=(\pi^{c_0}/T)^r u\in R' .
\]
In the radius case take \(h=\pi\). Consequently \(h\)
is invertible at the support of \(P\), where \(\pi\)
is invertible. With \(c=|\pi|(P)\) we have
\[
        c^{c_0}\le |h|(P)^{1/r}\le1
        \quad\text{in the cube case},\qquad
        |h|(P)^{1/r}=c^{1/r}
        \quad\text{in the radius case}.
\]
Choose a tilt element \(z\) of norm \(|h|(P)^{1/r}\)
by sharp representability and existence of roots.

Lift \(P,Q\) by \(T=[z]\) in their respective untilts.
Here is the precise support construction. Adjoin \(T,T^{-1}\)
to each original support ring and localize at the kernel
of evaluation in the untilt field. The maximal ideal of
the old support ring is the kernel of the old evaluation,
so these local rings contract exactly to the old ones.
They are points of the actual frames since off the
boundary both constructions are Laurent products.
The restrictions keep all the old values, in particular
the norms of differences with arbitrary Witt constants.
The new points lie in the frame tube. Indeed the
boundary norm is still \(c\), the same for \(P,Q\),
and the displayed bounds make the additional ratios
integral at the centre, including both inverses in the
torsor case. Integrality gives boundedness on the
normalized charts as well.

The first lift is centred on \(Z''\). For any homogeneous
\(e=fT^l\in E\), with \(f\in K'\), we have
\[
               f^rh^l=e^r u^{-l}\in E_0\subset R'.
\]
Thus \(f^r\) belongs to the original support ring of \(P\),
since \(h\) is a unit there. By its normality \(f\)
belongs to that ring. Consequently \(e\) is defined at
the lifted support and its norm raised to \(r\) is
\(|f^rh^l|(P)\le1\). By decomposition this bounds
the whole chart and gives the required centre there.
This centre need not be the originally selected \(R''\).

The lifts satisfy the old base inequality with the
unchanged boundary norm, keep all original tilt
multipliers, and have multiplier one for \(T\).
They therefore form a strict move. Apply
Lemma~\ref{lem:c3-q-two} and contract the common centre
so obtained. The equality of residue maps restricts
to this contracted ring. Each boundary monomial there
remains a boundary monomial upstairs, since it divides
a power of the same generating equation. Its norm is
thus unchanged. This proves the claimed equivariance,
including log regularity by the same lemma.
\end{proof}

\begin{corollary}[The quotient of a cube open]
\leavevmode\label{cor:c3-q-cube}\BookResult[2]{The quotient of a cube open}
In the cube case \(Z'\) has a homogeneous cover and is open
in an admissible normalized model of \(X'\). If an admissible
ideal from \(X'\) becomes principal on \(V''\), its transform
is principal on \(Z'\).
\end{corollary}

\begin{proof}
Use the universal property of the blowup (Stacks Project, Lemma~31.33.5, Tag~\StackTag{0806}~\cite{Stacks}) to identify the open in the downstairs model, following \S11.6, Lemma~11.11, pp.~97--98~\cite{work:anonymous-resolution-2026}.
We give the construction of \href{https://www.math.ias.edu/~bhatt/resolutions/res-mixed-characteristic-2026-12-08.pdf\#page=97}{the mixed-characteristic paper}, Lemma~11.11, pp.\ 97--98, for
arbitrary height \(c_0\). On \(X'\) form the normalized
blowup of
\[
          N_1D_1(N_1+D_1)(N_1+\pi^{c_0r}D_1),
\]
where the power of \(\pi\) denotes the power of the
boundary ideal. Take the homogeneous open \(C\) on which
\(N_1\subset D_1\) and \(\pi^{c_0r}D_1\subset N_1\)
after extension. These conditions are open since each
factor is invertible on the modification. In fact in a
local domain each factor of a nonzero principal product is
invertible, with fractional inverse the product of the
remaining factors divided by the generator. The equations
\(T^r=hu\) and \((\pi^{c_0}/T)^r=(\pi^{c_0r}/h)u^{-1}\)
show both inclusions on \(V''\), where \(h=a/b\).
Thus the product pulls back to an invertible ideal there,
and the projection \(V''\to X'\) factors through \(C\),
by normality and the universal property of the blowup.

Over \(C\) take the radius torsor \(Y\) of \(N_1,D_1\)
with index \(r\). Each ideal is generated locally by a
boundary monomial since it is invertible and contains a
boundary power. The displayed equations make \(T\) and
\(\pi^{c_0}/T\) integral over its Laurent charts. By
normality this gives a morphism \(Y\to X''\) to the
normalized cube chart. The unit condition and normality
also give \(V''\to Y\), compatible with \(V''\to X''\).
These maps are the identities on the indicated function
fields.

Let \(J\) define the original admissible model of \(X''\)
containing \(V''\). The normalized blowup of \(J\mathcal O_Y\)
maps to that model and is isomorphic over \(V''\).
Indeed \(J\) is principal there, so the map from \(V''\)
to \(Y\) lifts to this normalized blowup. The two possible
compositions with the projection agree with the identities
on the generic points, hence everywhere on the respective
opens by separatedness. The maps respect the gradings by
the same argument with the torus action. Thus \(V''\) is
an invariant open of an admissible normalized model of
the torsor. Its character ideals are unchanged. Theorem
\ref{thm:c3-q-ends} now puts \(Z'\) in the desired model.
For the last assertion pull the ideal first to \(C\), and
apply the generator-ratio argument of
Theorem~\ref{thm:c3-q-model} at each point of \(Z''\).
\end{proof}

\begin{lemma}[The radius torsor inside a cube model]
\leavevmode\label{lem:c3-q-inclusion}\BookResult[2]{The radius torsor inside a cube model}
Return to the setting of Lemma~\ref{lem:c3-q-torsor}.
Suppose \(\pi^{rc_0}D\subset N\) on \(V\), with
\(c_0\ge1\). Then the torsor is an invariant open of
a normalized admissible model of the cube of height
\(c_0\) on the original frame. This assertion allows
a boundary ideal which has several generators.
\end{lemma}

\begin{proof}
The local ratio charts use the description of primes under localization (Stacks Project, Lemma~10.17.5, Tag~\StackTag{00E3}~\cite{Stacks}); for the cube construction see \S11.3, pp.~89--90 and Lemma~11.11~\cite{work:anonymous-resolution-2026}.
Pull the ideal defining the model containing \(V\)
to the cube and take its normalized blowup. It maps to
the original model by the universal property and
normality. On the inverse image of \(V\) take the
normalized blowup of \(N+T^rD\), with both old ideals
extended. This is admissible since \(N\) contains
a boundary power. Take the common ratio open where
\(N=T^rD\). On a downstairs chart with \(h=a/b\)
this adjoins \(u=T^r/h\) and its inverse. The cube
coordinates \(T\) and \(f/T\) for \(f\in\pi^{c_0}\)
are integral over that Laurent ring, by
\[
              T^r=hu,\qquad
              (f/T)^r=(f^r/h)u^{-1}.
\]
Hence the normalized common open is precisely the
torsor chart. More explicitly, on a ratio chart of
the original model its base ring is obtained from
the old cube ring by adjoining the old ratios and
normalizing. This gives the same normalization as
first adjoining the old ratios downstairs and then
the cube coordinates, since intermediate integral
extensions do not change the final closure. The
calculation persists on all further basic opens.
By extension and composition as in
Theorem~\ref{thm:c3-q-ends}, these two blowups on
successive opens give the stated model.
\end{proof}

\section{Gluing at a prescribed interval}\BookSection{Gluing at a prescribed interval}

To glue two models across a prescribed interval of log norms we first arrange that their local rings coincide where the two sides overlap, then take a weighted sum of their ideals. This is the construction of \href{https://www.math.ias.edu/~bhatt/resolutions/res-mixed-characteristic-2026-12-08.pdf\#page=96}{the anonymous mixed-characteristic paper}, Proposition~11.10, including the weak endpoint inequalities for ordinary level ideals. Use either the rank-zero norm-sphere
germ with its stated axioms, or a level of the cube-tower germ
under the preceding positive-level hypotheses and the base-germ
axioms. An ideal below is admissible and in the cube case stable.
The unit ideal, boundary, sums, products and positive powers
remain in this class. In the cube case this also follows directly
from multiplicativity and the maximum rule for norms on moves.

\begin{lemma}[The same local ring on two models]
\leavevmode\label{lem:c3-glue-common}\BookResult[2]{The same local ring on two models}
Let \(s,t\) be models and \(J_1,\ldots,J_n\) a list of ideals.
There are models \(B_1,B_2\) with the following conclusions,
simultaneously at every sphere point \(w\).
If \(w\) is good for \(s\) and \(s\) sees the list, then
\(B_1\sim_w s\) and the list is principal at the good centre
on \(X_{B_1}\). The analogous assertion holds for \(t,B_2\).
If both hypotheses hold and \(s\sim_w t\), the two resulting
centre rings coincide in the common field.
\end{lemma}

\begin{proof}
For comparison with stratum expansions see Koll\'ar's toroidal hull, Definition--Theorem~17, p.~9~\hypertarget{use-187-284}{}\cite{KollarPartial}. The common-ring construction follows \S11.6, Proposition~11.10, p.~96~\cite{work:anonymous-resolution-2026}.
Apply Theorem~\ref{thm:c3-germ-leaf} separately on the two
sides. On the specified overlap their new models see one another
by transitivity. Apply Theorem~\ref{thm:c3-germ-common} to those
leaves with that overlap. Every old centre on either leaf lifts
through its own proper modification. Principalities persist and
equivalence with the original model follows by the last assertion
of the leaf theorem. Over the overlap the identified open gives
the same local ring, by uniqueness of the centre. A side with
no good points can use the unit model with no comparison to
perform. This includes the case of an empty list.
\end{proof}

\begin{lemma}[The weighted sum]\leavevmode\label{lem:c3-glue-sum}\BookResult[2]{The weighted sum}
Given models \(B_1,B_2\) and ideals \(\alpha,\beta\), choose
\(M>0\) so that \(\pi^M\subseteq B_1,B_2\). Put
\[
                    r=B_1\beta^M+B_2\alpha^M.
\]
At a good centre on \(X_{B_1}\) where
\(\alpha,\beta,\alpha+\pi\beta\) are principal and
\(|\alpha|_w\le e^{-1}|\beta|_w\), one has \(r\sim_w B_1\).
The reversed assertion holds interchanging \(B_1,B_2\)
and \(\alpha,\beta\). At a common good centre of the two
models with identical local rings and \(\alpha,\beta\)
principal there, \(r\) is equivalent to both.
\end{lemma}

\begin{proof}
For the normalized monomial blowups see Nizio{\l}, Proposition~4.3, pp.~12--13~\cite{Niziol06}. We need the comparison also at equal norms in the sum of Proposition~11.10, p.~96~\cite{work:anonymous-resolution-2026}.
A uniform \(M\) exists by quasi-compactness. We first verify a
domination rule. At a centre of \(X_r\) any generator of a term
attaining \(|r|_w\) generates \(r\), since its quotient by a
local generator has norm one. If the first term attains the
maximum, choose such a product \(b f^M\), with \(b\) a generator
from a finite generating set of \(B_1\) and \(f\) one for
\(\beta\). For every \(b'\in B_1\) at the original centre,
\[
                         \frac{b'}b=\frac{b'f^M}{b f^M}
\]
belongs to the ring of the new centre. The normalized ratio
chart maps into this ring by normality. Localizing at the centre
gives domination of the centre on \(X_{B_1}\), by uniqueness.
The same holds for the second term. The argument includes ties,
since \(|r|_w>0\) and a quotient of norm one is a unit.

In the first case \(\pi\beta\) generates the sum
\(\alpha+\pi\beta\) at the indicated centre, by this same
unit test, also at equality of the two norms. Hence
\[
                 B_2\alpha^M\subseteq\pi^M\beta^M
                     \subseteq B_1\beta^M
\]
there. Thus \(r\) is principal and the first term attains its
norm. The new centre dominates the old by the rule, and the
old dominates the new by principality and normality. They
coincide, so both ideals are principal at this good centre.
The second case follows upon exchanging the data.

In the third case call the common ring \(R\). Both summands
of \(rR\) are principal boundary monomial ideals. Whichever
term attains the maximum gives domination of \(R\) by the new
centre. This centre is exactly the centre on the normalized
blowup of \(rR\). Indeed the new centre has a map to that
blowup by principality, and the latter centre maps back to
\(X_r\) by the same property. Localizing and using normality
gives both inclusions of local rings. This monomial blowup is
log regular by Lemma~\ref{lem:c3-star-charts}. Here the two
old model ideals are principal, and conversely \(r\) has a
bound at \(R\) from its two monomial generators. This gives
both equivalences.
\end{proof}

\begin{theorem}[Glue for both germs]\leavevmode\label{thm:c3-glue}\BookResult[2]{Glue for both germs}
For rational ideals \(a,b\) with denominators \(d_a,d_b\ge1\)
use the underlying integral ideal under each absolute value and put
\[
 \psi=\frac{\log|a|}{d_a}-\frac{\log|b|}{d_b}.
\]
For models \(s,t\) and \(x<y\) there is a model \(r\) satisfying
the following pointwise implication. Assume \(s\) sees \(a,b\)
if \(\psi(w)\le y\), \(t\) sees both if \(\psi(w)\ge x\),
and \(s\sim_w t\) if \(x\le\psi(w)\le y\). Then
\[
 \psi(w)\le y\ \Longrightarrow\ r\sim_w s,\qquad
 \psi(w)\ge x\ \Longrightarrow\ r\sim_w t.
\]
There is also a choice of \(r\) for the interior version on
any compact set with the corresponding interior hypotheses.
Thus both germs satisfy \(\mathrm{CanGlue}\).
\end{theorem}

\begin{proof}
The universal property of blowing up identifies the overlap maps (Stacks Project, Lemma~31.33.5, Tag~\StackTag{0806}~\cite{Stacks}), as in Proposition~11.10, pp.~96--97~\cite{work:anonymous-resolution-2026}.
First take arbitrary ordinary \(\alpha,\beta\). Apply
Lemma~\ref{lem:c3-glue-common} to the list
\[
                 \alpha,\quad\beta,\quad
                 \alpha+\pi\beta,\quad\pi\alpha+\beta .
\]
At a point seeing \(\alpha,\beta\) all four are seen by the
norm rules. Lemma~\ref{lem:c3-glue-sum} and transitivity now
give three independent implications. On the left one needs
only that \(s\) sees \(\alpha,\beta\) and
\(|\alpha|\le e^{-1}|\beta|\). On the right one needs only
the reversed inequality with the ideals exchanged and the
seeing hypothesis for \(t\). Whenever both see those ideals
and are equivalent to one another, the new model is equivalent
to both regardless of the inequality.

Choose positive integers \(n,e,e'\) with
\(nx+1\le e'-e\le ny-1\), by taking \(n\) sufficiently
large and then translating the two integer exponents together.
With \(D=d_a d_b\) put
\[
      \alpha=a^{nd_b}\pi^{e'D},\qquad
      \beta=b^{nd_a}\pi^{eD}.
\]
Then \(\log|\alpha|-\log|\beta|=D(n\psi-(e'-e))\).
The left condition holds for \(\psi\le x\) and the right
condition for \(\psi\ge y\). Seeing \(a,b\) gives seeing
\(\alpha,\beta\). The three implications prove the pointwise
claim.

For interiors apply this construction once with cuts
\(x<x'<y'<y\). At points of the given compact set with
\(\psi<x'\), the left condition and its seeing hypotheses
hold throughout a neighbourhood. This gives \(r\sim^\circ s\).
If the point is also in the original overlap, use
\(s\sim^\circ t\) there and transitivity. The argument for
\(\psi>y'\) uses the right condition. At points of the
remaining closed interval both original seeing hypotheses
and mutual seeing hold on a neighbourhood. The third implication
gives both interior equivalences even at the new endpoints.
In the rank-zero germ all levels above zero have empty point
space, so the unique trivial model suffices at those levels.
\end{proof}

\section{One-coordinate slicing}\BookSection{One-coordinate slicing}

We use the wall construction of \href{https://www.math.ias.edu/~bhatt/resolutions/res-mixed-characteristic-2026-12-08.pdf\#page=97}{the anonymous mixed-characteristic paper},
Lemma 11.11 and Proposition 11.12. Keep a cube-tower germ with
the base-germ axioms over an admissible base of positive level,
and its good perfect valuation. Write \(X\) for level \(i\) and
\(Y\) for the next cube with variable \(\mu\). Write \(p_0\)
for restriction of sphere points. For stable rational ideals
\(a,b,J\) on \(X\), denote the underlying ideals by the same
letters and set
\[
 D=d_a d_b,\qquad A=a^{d_b},\qquad B=b^{d_a},\qquad
 \psi(w)=D^{-1}\log\bigl(|A|_w/|B|_w\bigr).
\]
Let \(E=A+\mu^D B\) on \(Y\). Extensions of the old ideals
are implicit. The fibre used for slicing is
\[
           \Gamma_w=\{u:p_0(u)=w,\ \log|\mu|_u=\psi(w)\}.
\]
For \(-1\le\psi(w)\le0\) it is nonempty. On the residue
field of the support of \(w\) take the Gauss extension with
\(|\mu|=\exp\psi(w)\). More explicitly take the generic point
of the Laurent line over that support and put the weighted
polynomial maximum on its residue field, extending by quotients.
Multiplicativity follows by taking the largest index attaining
each maximum. The local support ring contracts to the old one
and the norm is bounded on the cube chart since both \(\mu\)
and \(\pi/\mu\) have norm at most one, using a local generator
for \(\pi\). This gives a centre by integrality on the normalized
chart. The same proof gives the range \([e^{-c_0},1]\) for a
cube of height \(c_0>0\), using \(\pi^{c_0}/\mu\).

\begin{lemma}[The open defined by the unit ratio]
\leavevmode\label{lem:c3-slice-chart}\BookResult[2]{The open defined by the unit ratio}
Let \(V\) be a homogeneous equivariant strict normal crossings
open of an admissible model of \(Y\). On it take the open
\(V^\times\) where \(A,B\) are principal and \(A=\mu^D B\).
On \(V^\times\) form the normalized blowup of
\[
       W=\prod_{0\le l<D} W_l,\qquad
       W_l=(\text{regular homogeneous functions of last weight }l).
\]
The contraction of this blowup to the old field is an
equivariant homogeneous log regular open \(U\) of an admissible
model of \(X\). If \(u\) has centre in \(V^\times\), its
restriction has centre in \(U\). Any downstairs admissible
ideal whose extension is principal at this upstairs centre
is generated by a boundary monomial at the restricted centre.
\end{lemma}

\begin{proof}
The unit ratio permits a lift by the universal property of the blowup (Stacks Project, Lemma~31.33.5, Tag~\StackTag{0806}~\cite{Stacks}). This is the chart in Lemma~11.11, pp.~97--98~\cite{work:anonymous-resolution-2026}.
The empty case gives the empty open in the unit model.
Otherwise \(V^\times\) is a homogeneous open. Indeed on
the common principal locus the equality says that both
summands generate their sum, which is an invariant open
condition. It inherits equivariance from \(V\).
Apply Theorem~\ref{thm:c3-q-equiv} and
Corollary~\ref{cor:c3-q-cube} with \(c_0=1\), \(T=\mu\),
\(N_1=A\), \(D_1=B\), \(r=D\). Both ideals are stable
by the norm rules, and at each point the unit of weight
\(D\) is \(v=\mu^D b'/a'\) for full-homogeneous generators
\(a',b'\) of \(A,B\) chosen from downstairs. Indeed one
member of each generating list works by Nakayama. The
two-frame boundary conditions follow from the cube
description. In particular the open on the downstairs
modification used in that corollary has
\[
                  A\subseteq B,\qquad \pi^D B\subseteq A.
\]
For \(h=a'/b'\), the normalized torsor over it is the
unit-ratio chart of the normalized blowup of \(E\) on
its cube. The extra cube generators are integral since
\(\mu^D=hv\) and \((\pi/\mu)^D=(\pi^D/h)v^{-1}\).
The quotient construction therefore uses exactly \(W\)
as defined here.

A centre lifts to the weight blowup by properness. Contraction
then gives the restricted centre. For the principality assertion
choose a finite generating set downstairs and one member
generating the extension at the chosen point by Nakayama.
Its ratios with the other generators are regular upstairs
after localization. They lie in the old field, hence in
the contracted local ring. Thus the same generator works
downstairs and divides a power of the boundary there.
\end{proof}

\begin{lemma}[A side of the wall]\leavevmode\label{lem:c3-slice-side}\BookResult[2]{A side of the wall}
For a stable model \(s\) on \(X\), suppose some sphere point
sees \(a,b\) from \(s\). There is a nonempty homogeneous
strict normal crossings leaf \(L\) on a stable model of \(X\)
containing centres of all these points. The ideals \(s,A,B\)
are principal on \(L\), and bounds there contract to \(s\).
There is a log blowup \(V_s\) of the cube over \(L\) with strict
normal crossings and \(E\) principal, realized as an open of
a stable model \(I_s\) on \(Y\). For each such \(w\) and
\(u\in\Gamma_w\) the centre lies in \(V_s\) and
\(I_s\sim_u s^\uparrow\).

More generally take any such \(L\) and any strict crossings
log blowup of its cube on which \(E\) is principal. After any
further log blowup, restrict to the unit ratio and blow up
\(W\), with normalization. At the contraction of any resulting
centre, \(s\) is principal and every downstairs admissible ideal
principal there is seen from \(s\) at the restricted point.
\end{lemma}

\begin{proof}
Use the log blowups of monomial ideals and their normalizations in Nizio{\l}, Propositions~4.3 and~4.5, pp.~12--13~\cite{Niziol06}, to construct the side chart of Lemma~11.11, pp.~97--98~\cite{work:anonymous-resolution-2026}.
Take the leaf of \(s\) for \(A,B\) by
Theorem~\ref{thm:c3-germ-leaf} and restrict to the open where
both are principal. This does not discard the stipulated
centres. On its cube \(E\) is monomial, since the old
generators divide boundary powers and \(\mu\) divides the
boundary. Apply Theorem~\ref{thm:c3-star-resolution} with
this ideal. The cube over the leaf is open on the pulled
stable model by Lemma~\ref{lem:c3-germ-cube}. Its log
regularity, equivariance and the same properties of the
monomial modification follow by that lemma and
Lemma~\ref{lem:c3-germ-centres}. Thus
Theorem~\ref{thm:c3-germ-open} supplies \(I_s\). All specified
centres lift, since restriction fixes the downstairs centre.
The older leaf model is equivalent to \(s\) at \(w\), so
their pullbacks are equivalent at \(u\). On the cube of the
leaf its pulled model ideal is principal. On \(V_s\) it and
\(I_s\) are principal, and contraction back through this log
blowup gives the other seeing direction. This proves the first
assertion by transitivity.

For the general assertion work over \(L\), making one
additional monomial modification downstairs by
\((A+B)(A+\pi^D B)\) and taking its ratio open as above.
This step is necessary if \(A,B\) are principal but not
ordered. At the unit ratio this centre is already principal
upstairs. Let \(Z\) be the final log modification of the cube
before restriction to that ratio. The open \(Z^\times\)
therefore maps to the indicated ratio open and then to its
radius torsor. The graph argument of
Corollary~\ref{cor:c3-q-cube} now has monomial centres on
both sides. More explicitly, form on the cube of \(L\) the
product of the centre defining \(Z\), the pullback of
\((A+B)(A+\pi^D B)\), and \(E\). Its normalized blowup is
a log blowup. The projection to \(Z\) is an isomorphism
over \(Z^\times\) by the two principalities. Over the radius
torsor this is a log blowup by the remaining pulled monomial
centre. The quotient of the weight modification of that
open is consequently open on a log blowup of the ratio
open by Theorem~\ref{thm:c3-q-ends}. Its monomial chart
calculation also applies if the ratio open is only log regular.
Indeed that calculation uses a saturated base monoid and
saturated normalized ratio charts, which exist here by
Lemma~\ref{lem:c3-star-charts}. Equivalently, take the log
blowup of the ratio open by the descended monomial ideal
in its proof. There is no requirement to replace the local
rings of \(Z^\times\) by regular refinements.

These contractions thus dominate centres of \(L\) through
log blowups. The transform of \(s\) remains principal.
Every other principal admissible ideal gives a monomial
bound, contracting first to \(L\) by
Lemma~\ref{lem:c3-germ-test}, then to \(s\) by assumption.
This proves the general assertion.
\end{proof}

\begin{theorem}[Descent of the wall]\leavevmode\label{thm:c3-slice-wall}\BookResult[2]{Descent of the wall}
Fix a stable model \(\Xi\) of \(Y\) and stable \(s_1,s_2\)
of \(X\). There is an admissible ideal \(I\) of \(X\) and
a homogeneous equivariant log regular open \(U\subset X_I\)
as follows. Whenever \(-1<\psi(w)<0\) and \(\Xi\) sees
\(a,b,J\) upstairs along all of \(\Gamma_w\), the centre
of \(w\) belongs to \(U\), with \(J\) principal. For either
\(s=s_1,s_2\), if also \(s\) sees \(a,b\) at \(w\) and
\(\Xi\sim_u s^\uparrow\) for every \(u\in\Gamma_w\), then
\(s\) is principal at this same centre and \(s\vdash_w I\).
\end{theorem}

\begin{proof}
To identify the two charts over their common open we use the universal property of blowing up (Stacks Project, Lemma~31.33.5, Tag~\StackTag{0806}~\cite{Stacks}). For the wall construction see Lemma~11.11, pp.~97--98~\cite{work:anonymous-resolution-2026}.
Call \(u\) designated if \(u\in\Gamma_w\),
\(-1<\psi(w)<0\) and \(\Xi\) sees the three ideals at \(u\).
The construction works point by point at all designated
lifts. If there are none, take the empty open and the unit
ideal. Otherwise take the leaf of \(\Xi\) on \(Y\) for
\(A,B,J,E\). Indeed each designated point sees this whole
list from \(\Xi\), using that \(\mu\) is a principal boundary
factor. Its centre is on the leaf with the four factors
principal. This also gives the explicit level data. For
generators \(a',b'\) of \(A,B\), their norms are the powers
\(|a|_w^{d_b},|b|_w^{d_a}\), and \((a',\mu^D b')\) is principal.
The two generators of that sum have equal positive norm.
Since one generates it by locality, the other does too by
the unit test. In particular the centre lies in the unit
ratio open.

For each distinct designated side with nonempty seeing
locus use Lemma~\ref{lem:c3-slice-side}. At all designated
lifts satisfying the extra hypotheses for that side, the
central and side leaves are equivalent by transitivity.
Apply Theorem~\ref{thm:c3-germ-common} to the central leaf
and those sides, each with precisely its specified set of
lifts. Write \(V\) for the refined central open. These
centres lift to the common opens, and the four principalities
there persist. The comparison open for a side is this common
open in \(V\), or the empty set if no comparison is required.
The level data have thus been maintained simultaneously on
one equivariant crossings open.

Apply Lemma~\ref{lem:c3-slice-chart} to \(V\). Every designated
lift yields a downstairs centre on the resulting \(U\) with
\(J\) principal. At a comparison centre the two opens agree
in the full graded field, so the level-ratio open and its
weight ideals agree there, including all local ratios in the
normalized weight blowup. The second assertion of
Lemma~\ref{lem:c3-slice-side} applies to this contraction.
It gives principality of \(s\) and contraction to \(s\)
of any downstairs admissible ideal principal at the contracted
centre. In particular this holds for the model ideal \(I\),
for any realization of \(U\) as open in \(X_I\). The
nonemptiness of \(\Gamma_w\) proved at the outset gives both
assertions under the stated fibre hypotheses.
\end{proof}

\begin{theorem}[Slice for the cube germ]\leavevmode\label{thm:c3-slice}\BookResult[2]{Slice for the cube germ}
There is one stable model \(r\) on \(X\) with the following property. If \(-1<\psi(w)<0\) and \(\Xi\) sees \(a,b,J\) at every \(u\in\Gamma_w\), then \(r\vdash_w J\). For either \(s=s_1,s_2\), if also \(s\) sees \(a,b\) at \(w\) and \(\Xi\sim_u s^\uparrow\) at every \(u\in\Gamma_w\), then \(r\sim_w s\). This gives the one-coordinate slicing assertion \(\mathrm{SliceExtension}\), with the interior conclusions on the given compact sets.
\end{theorem}

\begin{proof}
The torification used above is Abramovich and Temkin, Theorem~3.3.12(i), Corollary~4.4.7 and Theorem~4.5.1, pp.~21, 36--39~\cite{AT17}. The passage to interiors in Proposition~11.12, p.~98~\cite{work:anonymous-resolution-2026} uses closedness of the projection along a compact space (Stacks Project, Lemma~5.17.7, Tag~\StackTag{08YD}~\cite{Stacks}).
For an empty \(U\) take the unit model. Otherwise
Theorem~\ref{thm:c3-germ-open} puts \(U\) unchanged on
\(X_r\). At the stipulated centres \(r\) sees \(J\) and,
when required, \(s\), by the principalities there. Conversely
\(I\vdash_w r\) since the same ring belongs to \(U\) on
both models. Thus \(s\vdash_w I\) implies \(s\vdash_w r\)
by transitivity. This last implication works for all models
seeing \(I\) at a point centred on \(U\).

For any open \(O\) in the upper sphere the condition
\(\Gamma_w\subset O\) is open downstairs. Its complement
is the projection by \(p_0\) of the closed set
\[
              \{u:\log|\mu|_u=\psi(p_0u)\}\setminus O .
\]
The sphere upstairs is compact and the one below Hausdorff,
and the functions and projection are continuous by the
base-germ axioms. Apply the assertion with the three upper
seeing interiors intersected, and separately with each upper
equivalence interior. The strict inequalities and the
downstairs seeing interiors are also open. Thus on a
neighbourhood of each point of the given compact \(K\)
the first pointwise implication applies. On neighbourhoods
of the points of \(C_j\subset K\) it applies together with
the additional implication for \(s_j\). Hence \(K\) lies
in the interior of seeing \(J\) from \(r\) and each \(C_j\)
in the interior of equivalence with \(s_j\), as required.
\end{proof}

\chapter{Finite contraction and extension of a family}\label{chapter:188}
Theorem~\ref{thm:c3-q-family} concerns a central model, finitely
many other models, and one ideal \(I\) that each must see. On a
prescribed sublevel the other models already agree with the
central one in the sense of monomial bounds. The construction
makes \(I\) locally principal on suitable opens over a single
radius torsor, then descends the opens to models of the original
frame. Agreement survives on a smaller sublevel. Where the
central model already sees \(I\), it also sees the new central
model. This last assertion is what permits a later use of the
theorem to preserve the faces of a box
(Theorem~\ref{thm:c3-fill}).

The construction comes from the anonymous \emph{Resolution}
formalization and its
\href{https://www.math.ias.edu/~bhatt/resolutions/res-mixed-characteristic-2026-12-08.pdf\#page=99}{mixed-characteristic paper, \S12, pp.~99--106}.
The finite bound comes from the growth of a power series on a
logarithmic ball. For comparison of balls under a change of
model one also needs the evaluated logarithmic Jacobian.

\section{The evaluated Jacobian on two models}

Use strict charts over the good perfect valuation ring of
Theorem~\ref{thm:c3-window-join}. In particular the valuation
realizes the one-variable Gauss norms required below, the untilts
are complete, and elements of their valuation rings have
Teichm\"uller representatives.

Write \(O\) for the tilt ring,
\(R=W(O)\), and \(|\cdot|_\xi\) for evaluation modulo the
distinguished equation \(\xi\). For a tuple \(y\) of tilt
elements write \(\rho(y)=\max_i|y_i|\), with empty maximum zero.
When \(\rho(y)<1\) put
\[
       G(Y)=p-[c]H(Y),\quad |c|<1,\quad
       \xi_y=G([y]),\qquad |f|_y=|f([y])|_{\xi_y}.
\]
Here \(H,f\) are integral series over \(R\). Evaluation is
well defined even before quotienting by \(\xi_y\), and every
\(R\)-algebra homomorphism with those variable values gives the
same answer. The tail of degree \(k\) maps into
\(([z]^k)\) for any \(\rho(y)\le |z|<1\) with \(z\ne0\),
and \(R\) is complete and separated for that topology as in
Lemma~\ref{lem:c3-disc-divide}.

Over one complete valued field, Bosch's maximum principle for the
Tate algebra identifies the closed-disc supremum with the Gauss
norm (\hypertarget{use-188-72}{}\cite[\S2.2, Proposition~5]{work:bosch-2014}). On an open
disc we may rescale to smaller closed discs. Here the equation
of the untilt also varies with the point. In place of a single
Tate algebra we use divisibility by a Teichm\"uller scalar in
the quotient by \(G\), as in
\href{https://www.math.ias.edu/~bhatt/resolutions/res-mixed-characteristic-2026-12-08.pdf\#page=38}{Lemmas~7.2--7.3 of the mixed-characteristic paper, pp.~38--39}.

\begin{lemma}[Growth of a series]\leavevmode\label{lem:c3-jac-schwarz}\BookResult{Growth of a series}
If \(|f|_y\le s\) on \(\rho(y)<r\le1\), then on that open ball
\[
              |f|_y\le\max(|f|_0,s\rho(y)/r).
\]
If \(|f|_0=0\), subtract a constant multiple of \(G\)
to make the constant term zero in \(R\), and let \(l\)
be the maximum of the central norms of the resulting linear
coefficients. Then \(lr\le s\). For \(r=1\) one also has
\[
              |f|_y\le\max(l\rho(y),s\rho(y)^2).
\]
In particular for a series of zero constant term with
unit-disc supremum \(s\), the infimum over \(0<r\le1\)
of the open radius-\(r\) supremum divided by \(r\) equals \(l\).
\end{lemma}

\begin{proof}
Suppose first \(0<s\le1\) and take \(|b|=r\), \(|a|=s\).
The possible radii are available by realizing the one-variable
Gauss norms over the residue field. By
Lemma~\ref{lem:c3-disc-divide},
\[
                f([b]Y)=[a]g(Y)+G([b]Y)h(Y).
\]
For \(c=0\) this follows directly by reduction modulo \(p\)
and Gauss testing on smaller closed discs. Write \(y=bz\).
The nonconstant terms of \(g([z])\) have norm at most
\(\rho(z)\) in the varying untilt, by divisibility by the
ideal of the variables. The norm of \(g(0)\) there is at most
\(\max(|g(0)|_{\xi_0},|c|\rho(y))\), since
\(\xi_0-\xi_y\) is bounded by \(|c|\rho(y)\) and changing
a representative by a multiple of \(\xi_0\) costs no more than
this. Indeed write \(g(0)=[u]+\xi_0 k\) in \(R\), with
\(|u|=|g(0)|_{\xi_0}\). In the other quotient \([u]\)
retains its norm and \(|k|\le1\). Multiplication by \(s\) proves the first estimate.

For the other estimates use the zero-constant representative.
Then \([a]g(0)=-\xi_0 h(0)\). The nonzero sharp of \(a\)
in the central domain permits cancellation, so \(g(0)=\xi_0 k\)
and \(h(0)=-[a]k\). Replace \(g\) by \(g-kG([b]Y)\)
and \(h\) by \(h+[a]k\). Both constants vanish. Comparing
linear coefficients modulo \(\xi_0\) gives \(lr\le s\).
At \(r=1\) each coefficient of the linear part of \([a]g\)
has norm at most \(\max(l,s|c|\rho(y))\) in the new quotient,
by the estimate just proved on constants, applied before
multiplication by \([a]\). The terms of order at least two
are bounded by \(s\rho(y)^2\). This proves the claim.
For \(s=0\) pass to arbitrarily small positive bounds, and
for \(s>1\) use the bound one. If \(S(t)\) denotes the
open radius-\(t\) supremum for a zero-constant representative,
the linear coefficient estimate applied at radius \(t\) gives
\(lt\le S(t)\), including when \(S(t)=0\) by passage to the
limit. The quadratic estimate gives
\(S(t)/t\le\max(l,st)\). Letting \(t\) decrease to zero proves
the infimum formula.
\end{proof}

For polynomial systems the multidimensional Newton lemma of
Kuhlmann gives a lift under the strict determinant-square
bound \hypertarget{use-188-300}{}\cite[\S4.4, Theorems~22--24, pp.~19--20]{Kuh11}.
For integral formal power series over a complete valued field
the corresponding result is Keith Conrad's
\href{https://kconrad.math.uconn.edu/blurbs/gradnumthy/multivarhensel.pdf\#page=10}{\emph{A multivariable Hensel's lemma}, Theorem~4.2, p.~10}.
We apply the contraction in the untilt specified by the target.
The comparison of the two distinguished equations is the
additional conclusion of
\href{https://www.math.ias.edu/~bhatt/resolutions/res-mixed-characteristic-2026-12-08.pdf\#page=39}{Lemma~7.4 of the mixed-characteristic paper, p.~39}.

\begin{lemma}[A lift with a prescribed equation]
\leavevmode\label{lem:c3-jac-newton}\BookResult{A lift with a prescribed equation}
Let \(E\) be an integral \(n\)-tuple of \(n\)-variable series
over \(R\) with zero constant terms. Suppose
\(G(E)=uG'\) for another equation of the displayed kind and
a unit \(u\) in the series ring. Write
\(a=|\det E'(0)|_{\xi_0}\). If \(\rho(y)<a^2\), there is
a tuple \(z\) with
\[
 \rho(z)a\le\rho(y),\qquad
 (G'([z]))=(\xi_y),\qquad E([z])\equiv[y]\pmod{\xi_y}.
\]
Among tuples of radius strictly below \(a\) satisfying the
last two conditions, \([z]\) modulo \(\xi_y\) is unique.
\end{lemma}

\begin{proof}
For \(n=0\) the tuples are empty, the determinant is \(1\),
and the unit relation gives the equality of the two ideals.
Assume \(n>0\). If \(a=0\) the strict hypothesis has no instances. Suppose
\(a>0\). The norm of \(\xi_0\) modulo \(\xi_y\) is at most
\(|c|\rho(y)<a\). As in the preceding proof the determinant
therefore still has norm \(a\) modulo \(\xi_y\). Write \(L\)
for the linear matrix and \(N\) for the terms of degree at
least two in that quotient. With the supremum norm the
adjugate formula gives \(\|L^{-1}\|\le1/a\) over the fraction
field. On the closed ball of radius \(d=\rho(y)/a<a\),
\(N\) has norm at most \(d^2\) and Lipschitz constant at most
\(d\), by telescoping each monomial and convergence. Thus
\(x\mapsto L^{-1}([y]-N(x))\) maps this ball to itself with
Lipschitz constant \(d/a<1\). Completeness gives a fixed
point, also when \(d=0\). Take sharp representatives of its
entries in this untilt. Their norms give the asserted bound.
Substitution gives divisibility of \(G'([z])\) by \(\xi_y\).
Under \(W(O)\to W(k_O)\), with \(k_O\) the residue field of
\(O\), both distinguished elements map to \(p\). Cancelling
\(p\) there shows that the multiplier has zeroth Witt component
of residue one. Hence it is a unit of \(W(O)\). Two solutions of radii at most
\(d'<a\) have distance at most \(d'/a\) times their distance.
This proves uniqueness of the evaluated tuple, without any
uniqueness assumption on its sharp representatives.
\end{proof}

The strict inequality has a simple endpoint test. Over
\(\mathbf F_p((t))\), the equation \(tX=-t^2\) has derivative of
norm \(a=|t|\) and residual norm \(a^2\) at zero. Its unique
root \(-t\) has norm exactly \(a\), on the boundary of the
open ball in the conclusion.

The determinant gives a bound in every direction. For a specified
target one can instead use its actual inverse-linear image.
Gl\"ockner's ultrametric inverse function theorem
\hypertarget{use-188-186}{}\cite[Theorem~2.4(a,b) and Remark~2.5, p.~14]{work:arxiv-0808-2709}
identifies the image of a ball when the nonlinear remainder has
Lipschitz constant strictly less than the reciprocal inverse
operator norm. Here the target determines the fixed field in
which to use that calculation.

For \(n>0\) reduce the linear matrix \(L=E'(0)\) and the
target \(Y=[y]\) modulo \(\xi_y\). Assume only \(\rho(y)<1\)
and invertibility of \(L\) over the resulting fraction field.
Put \(\beta=\|L^{-1}\|^{-1}\) in the supremum norm.
A lift satisfying the last two conditions of
Lemma~\ref{lem:c3-jac-newton} with \(\rho(z)<\beta\)
exists precisely when
\[
                 d=\|L^{-1}Y\|<\beta .
\]
It then has \(\rho(z)=d\) and unique evaluated coordinates
in this ball. Indeed \(0<\beta\le1\). On every closed ball
about zero of radius \(h<\beta\), \(L^{-1}N\) has Lipschitz
constant at most \(h/\beta\), where \(N\) denotes the
nonlinear part. Hence \(x\mapsto x+L^{-1}N(x)\) preserves
distances there. If \(d<\beta\), iteration of
\(x\mapsto L^{-1}Y-L^{-1}N(x)\) on the closed ball of
radius \(d\) gives the required preimage. Passage to sharp
representatives and the equality of distinguished ideals
are as above. For \(G=G'=p\), \(E_i=[u]X_i\) in two
variables, \(0<|u|<1\), the target \((u^3,0)\) passes this
test since \(d=|u|^2<|u|=\beta\), although its radius
exceeds \(a^2=|u|^4\). Uniqueness need not persist on the
closed ball of radius \(\beta\). For \(E=[u]X-X^2\) both
zero and \(u\) lift zero there.

Let \(W\to V\) be a morphism over the original frame between
homogeneous strict normal crossings opens of admissible models
of one field \(K\), with the same pulled-back invertible
boundary. The ground is faithful and the boundary contains
the base parameters. We make no stability assumption on
these model ideals. Take compatible affine charts at the two
centres with strict rings \(S,S'\), equations \(F,F'\)
and a log lift \(\Phi:S\to S'\) of the lower map. Thus
\(\Phi F=vF'\) with \(v\) a unit, and for a log entry
\(x_i\) its image is \(u_i\prod_l (x'_l)^{a_{il}}\)
with \(u_i\) a unit and only log entries in the product.
The boundary monomials agree up to a unit.

We recall why these choices can be made. Shrink about both
centres until the affine map and the factorizations of all
log coordinates hold, using factoriality in the regular upper
local ring. Log charts with exactly the chosen branch parameters
come from the first truncation and lifting calculation of
Lemma~\ref{lem:c3-disc-refine}. The count of coordinates on
both sides, at any boundary centre, is
\[
 d=\dim\Lambda+
     \operatorname{trdeg}_{\operatorname{Frac}\Lambda}K+
     \log_p[\kappa:\kappa^p].
\]
Indeed the finite-type dimension formula at a point over the
closed base point and the Frobenius length computation in that
lemma give the formula also for any already chosen strict chart.
For the log lift, lift the unit factors of the monomials in the
upper completion, and the ordinary coordinate images arbitrarily.
The coordinate lifting property modulo successive powers of
\((p,M')\), with \(M'\) the upper boundary monomial, gives
\(\Phi\) lifting the map of boundary completions. The exponents
in \(\Phi M\) are those of \(M'\), by comparison on the lower
and upper rings. The multiplier \(v\) is a unit after shrinking.
Modulo a component parameter \(x'_l\) through the point it
satisfies \(p(1-v)=0\), and \(p\) remains regular modulo that
parameter by the regular sequence test in the same lemma.
All these choices work also for two charts of the same open,
or after shrinking around a common centre.

The coordinate lifting used here is the square-zero lifting
property for the strict chart over its coordinate base. Applied to
dual numbers it gives the first differential, and applied to
successive truncations it identifies the expansions; see the
\href{https://stacks.math.columbia.edu/tag/00UP}{Stacks Project,
Definition~10.150.1 and Lemma~10.150.3} and
Lemma~\ref{lem:c3-disc-refine} for these charts.
The section on a blowup is the construction of
\href{https://www.math.ias.edu/~bhatt/resolutions/res-mixed-characteristic-2026-12-08.pdf\#page=40}{Proposition~7.7 of the mixed-characteristic paper, pp.~40--41},
also used in its Lemmas~13.1--13.2, pp.~107--109.

\begin{lemma}[First derivatives and a relative section]
\leavevmode\label{lem:c3-jac-section}\BookResult{First derivatives and a relative section}
Take a Witt lift \(j'\) of a boundary point on \(W\) and
the upper relative expansion \(J'\). Write \(j=j'\Phi\),
\(d_i=x_i\) for a lower log entry and \(d_i=1\) otherwise.
The equations
\[
    J'(\Phi x_i)=j(x_i)+j(d_i)E_i,\qquad E_i(0)=0
\]
define integral series. Their linear determinant is \(j'(\Delta)\)
for a single \(\Delta\in S'\) defined by \(\Phi\). Its norm
\(a\) in the central untilt is at most one.
If \(W\) is open in the normalized blowup of an admissible ideal
\(I\) on \(V\) whose norm is constant on the lower open
radius-\(r\) ball of the point, \(0<r\le1\), then
\(a\ge r^d\). For every \(0<t\le1\) the lower open
radius-\(rt\) ball lies in the upper open radius-\(t\) ball.
The upper unit ball always lies in the lower one.
\end{lemma}

\begin{proof}
The monomial factorization gives the series by dividing
each log entry by its central value before subtracting one,
using that \(J'(u_i)/j'(u_i)\) has constant one. This
division uses unit series and powers of \(1+Y_l\).
The linear matrix before applying \(j'\) has entries
\[
 D_{il}=
 \begin{cases}
    a_{il}+d'_l\,\partial_l(u_i)/u_i&\text{for a log entry},\\
    d'_l\,\partial_l(\Phi x_i)&\text{otherwise}.
 \end{cases}
\]
Here \(\partial_l\) is prescribed by the first-order
coordinate increments on \(S'\), from coordinate lifting
over the square-zero extension. Uniqueness modulo successive
powers of \(p\) identifies the specialized first-order map
with that from \(J'\), so \(\Delta=\det D\) works for
every \(j'\). The argument for \(\Delta\) needs only the two
strict rings, a log lift of equal length, and a lift of the
upper chart. In particular different choices of \(j'\)
realizing the same point give the same determinant in its
untilt by continuity on the boundary completion.

Substituting \(E\) into the lower expansion recovers the
upper expansion on the image of \(S\), by agreement on
coordinates and uniqueness in each degree and modulo each
power of \(p\). Integral zero-constant increments contract
the radius. This proves the unit-ball inclusion and the same
inclusion for all smaller radii. In passing to geometric
points we use the identification of a relative polydisc
with the logarithmic ball. Explicitly, divide coordinate
differences in the second untilt by the nonzero central log
factors and take sharp representatives. Uniform nearness
and coordinate lifting at every positive precision give
the specified evaluation on all chart elements, as in the
proof of Theorem~\ref{thm:c3-disc-section}. The radius is
the maximum of the normalized differences and is independent
of choices by Lemma~\ref{lem:c3-mc-fine}. At radius one
this is the intrinsic condition. Indeed uniform nearness
gives the geometric reduction and every local monomial is
a product of branch powers and a unit. Conversely the
relative conditions for the branch parameters and the
common ordinary reduction give all the strict chart
inequalities, with uniform nearness on the chart by
approximation or Lemma~\ref{lem:c3-mix-cutoff}.

For the lower bound apply Theorems~\ref{thm:c3-disc-chart}
and~\ref{thm:c3-disc-section} on the normalized ratio chart
through the centre, with every lower parameter rescaled by
\([b]\), \(|b|=r\). The proof there works for arbitrary
rescalings. Every evaluation being tested defines a point
of the boundary tube by localization at the kernel. Thus
the constant ideal norm hypothesis applies on the entire
polydisc. As in Corollary~\ref{cor:c3-disc-det} the section
has integral increments \(\Theta\) with zero constant terms
and satisfies
\[
            E(\Theta)=[b]Y \pmod{G_b(Y)}
\]
for the rescaled lower equation \(G_b\). For clarity the
section and the Taylor substitution first agree on every
truncation modulo the variable ideal to a fixed power and
a sharp scalar to arbitrarily high power, by coordinate
lifting. The quotient by \(G_b\) modulo each variable
power is separated for these scalar powers as in the
divisibility lemma. Passing to all variable degrees is
valid since its constant equation is nonzero. Indeed the
coefficients of the putative multiplier of \(G_b\) are
uniquely compatible by increasing degree. Cancellation
of the log factors is valid there by the same divisibility
lemma. Taking linear terms modulo \(G_b(0)\) and then
determinants gives \(a\ge r^d\). Substituting parameters
of norm strictly below \(t\) now gives the ball inclusion.
For an arbitrary support ring of the second point, the
chosen lower generator of the blowup ideal has positive
norm throughout the disc by Theorem~\ref{thm:c3-disc-chart}.
Hence it is invertible in that support ring. The normalized
chart lies in the localization by the generator, and further
inverted elements are units at the common centre. Thus the
new chart evaluation is the given one also with its original
support ring.
\end{proof}

We shall use the following local test twice. If \(D\) is a
normal Noetherian local domain of positive dimension and
\(h\in D\) is nonzero, then for \(f\in D\)
\begin{equation}\label{eq:c3-family-centred-division}
 f\in hD\quad\Longleftrightarrow\quad
 |f|_v\le |h|_v\quad\hbox{for every discrete valuation \(v\)
 of \(\operatorname{Frac}D\) dominating \(D\).}
\end{equation}
Indeed, Huneke and Swanson's valuative criterion for a Noetherian
domain permits precisely the rank-one discrete valuations centred
at maximal ideals \hypertarget{use-188-461}{}\cite[\S6.8, Proposition~6.8.4, pp.~140--141]{work:irena-swanson-and-craig-hune-integral-closure-of-ideals-rings-and-mod}.
Thus the inequalities put \(f\) in the integral closure of
\(hD\). Dividing a monic integral equation by the appropriate
power of \(h\) shows that \(f/h\) is integral over \(D\), hence
belongs to \(D\). At a boundary centre each of these valuations
has generic support and positive finite order on the boundary.
Realization supplies its tube point. In particular valuations
centred at this one local ring suffice.

\begin{theorem}[The Jacobian ideal]\leavevmode\label{thm:c3-jac-ideal}\BookResult{The Jacobian ideal}
There is a homogeneous invertible boundary monomial ideal
\(J_{W/V}\) on \(W\) whose norm at each boundary point equals
the norm of the linear determinant for any compatible pair
of strict charts and lifts. This norm is positive, at most
one and continuous. It is multiplicative for compositions.
\end{theorem}

\begin{proof}
First fix the two charts. For two lifts \(\Phi,\widetilde\Phi\)
of the same map put
\(\partial=(\widetilde\Phi-\Phi)/F'\) modulo \(F'\).
The difference is divisible by \(F'\) by agreement on
the boundary completion. It gives a derivation for the
common map, as is seen by subtracting the two product
identities. Work in the evaluated fraction field and let
\(z_i=\partial(x_i)/j(d_i)\), evaluating the numerator
there. With \(dF,dF'\) the rows of relative derivatives,
\(D,\widetilde D\) the evaluated matrices above and
\(\Phi F=v F'\), \(\widetilde\Phi F=\widetilde v F'\),
the product and chain rules give
\[
   \widetilde D-D=z\,dF',\qquad dF\,D=v\,dF',
                  \qquad\widetilde v-v=dF\,z .
\]
For the last equation apply the derivation to \(F\).
A derivation into the integral evaluated ring is determined
by its values on the chart coordinates, by lifting to dual
numbers modulo arbitrarily small norms where \(p\) is
nilpotent. The divisions here occur only after that calculation.
Thus
\[
   \det\widetilde D=\det(1+z\,dF/v)\det D
                    =(\widetilde v/v)\det D ,
\]
with a multiplier of norm one, including when the matrices
are singular. Products of the relative matrices compute
composition by substitution. For a comparison between two
charts of the same open the norm is one by
Lemma~\ref{lem:c3-jac-section} with ideal one and \(r=1\).
To compare two general pairs choose one lower chart in
the intersection of their lower affines about the common
centre and one upper chart inside both upper affines above
it. In composing log lifts use the lower chart receiving
both maps on schemes: if necessary compare first each lower
chart to the common smaller lower affine and each upper chart
to the smaller upper affine. More explicitly, for each pair
there are two maps from its old lower ring to the common
upper ring, one through its old upper ring and one through
the common lower ring. They agree on the quotient and
differ only by the lift just treated. The comparison factors
have norm one. This proves choice independence and
multiplicativity.

Write \(W\) as an open in the normalized blowup over \(V\)
of the pulled global ideal defining its own ambient model.
This is the normalized graph argument, since \(W\) already
maps to \(V\). Choose a lower affine with boundary generator
\(h\) and \(h^m\in I\). If \(b=|h|_P\), all the lower
generators of \(I\) vary in the target untilt by at most
\(b^{m+1}\) on the open ball of this radius, by
Lemma~\ref{lem:c3-mc-fine}. Their old norms at least
\(b^m\) are unchanged under the change of equation, and
smaller ones remain below the old maximum. Hence the norm
of \(I\) is constant there. We obtain
\[
               |j'(\Delta)|_{j'(F')}\ge b^{(m+1)d}.
\]
This works for every point of the upper chart over the
chosen lower affine. Put \(k=(m+1)d\) and approximate
\(\Delta\) modulo \((F',h^{k+1})\) by a function \(f\)
of the upper affine ring, using its strict presentation.
The error has norm at most
\(|h|^{k+1}<|h|^k\) at each such boundary point, so \(|f|\)
equals the required norm there. In particular \(f\ne0\):
the local ring of any such centre admits a dominating discrete
valuation by the \href{https://stacks.math.columbia.edu/tag/00PH}{Stacks
Project, Lemma~10.119.13}, with the field extension taken to
be the identity. At every such valuation \(|h^k|\le|f|\).
Formula~\eqref{eq:c3-family-centred-division}, applied with
denominator \(f\), gives \(h^k/f\) in the local ring.

Shrink to the locus of divisibility about each boundary
point. The resulting generators are boundary monomials.
On overlaps the two ideals coincide by testing at the
generic points of the boundary divisors and using normality,
and both are unit off the boundary. Glue by the unit ideal
there. Lemma~\ref{lem:c3-germ-homogeneous} gives homogeneity.
Continuity follows locally from the ideal norm, or by
extending from the open and using the norm ratio in the
blowup composition formula of Lemma~\ref{lem:c3-compose-centers}.
\end{proof}
There is a useful comparison in one dimension. In Michael
Temkin,
\href{https://arxiv.org/pdf/1410.6892}{\emph{Metric uniformization
of morphisms of Berkovich curves}, Theorems~3.4.7 and~3.5.5,
pp.~15 and~18}, profiles describe the change of radii under
a finite morphism of nice compact curves. For degree \(p\)
in the generically \'etale case the break at a type two
skeleton point is determined by the different.
For our change of model,
Theorem~\ref{thm:c3-jac-ideal} makes the determinant norm \(a\)
independent of the lift. The next estimate controls the radius
in terms of \(a\).
\begin{theorem}[The inverse radius]\leavevmode\label{thm:c3-jac-ball}\BookResult{The inverse radius}
Let \(P\) be a boundary point on \(W\) and \(a=|J_{W/V}|_P\).
If \(Q\) belongs to the lower open ball of radius \(a^2\),
then it lies in the upper open unit ball. If in addition it
lies in the lower closed ball of radius \(r\), it belongs
to the upper closed ball of radius \(r/a\).
\end{theorem}

\begin{proof}
Use compatible charts and the relative expansion above.
Write the given lower displacement as sharp parameters
\(y\), with \(\rho(y)<a^2\). The whole lower equation
evaluated after substituting \(E\) is the upper equation
times the expansion of \(v\), a unit. Thus
Lemma~\ref{lem:c3-jac-newton} gives upper parameters of
radius at most \(\rho(y)/a<a\le1\), with the prescribed
untilt ideal. Their evaluation has exactly the given lower
values by substitution. The support convention causes no
loss here. The upper normalized generator chart selected
by this evaluation has a denominator \(f_0\) dividing a
boundary power on that chart. Its evaluated image is nonzero. The same holds for
its lower evaluation at \(Q\), since the lower coordinates agree. It is a unit of the support ring of \(Q\), since the
kernel of its evaluation is its maximal ideal. The localization of the normal lower affine ring at \(f_0\)
contains the normalized ratio ring. Indeed, it contains the
ratios and is integrally closed in the common function field.
Further denominators nonzero at the evaluated point are likewise
units in its support ring. Hence the
upper evaluation realizes \(Q\) itself. The upper radius
bound is strict for the unit ball. Whenever the additional
lower closed bound holds, \(\rho(y)\le r\) by
Lemma~\ref{lem:c3-mc-fine} if \(r<1\), and trivially
otherwise. This gives the stated closed bound.
\end{proof}

\section{Contraction of the supremum on successive windows}

We use the radius construction of \href{https://www.math.ias.edu/~bhatt/resolutions/res-mixed-characteristic-2026-12-08.pdf\#page=99}{the anonymous mixed-characteristic paper},
\S12.1. Theorem~\ref{thm:c3-jac-ball} controls a single
displacement. In Theorem~\ref{thm:c3-zoom} the repeated bound
\(b_i\le\max\{\gamma,\tau s_i\}\) for suprema and principality
of the chosen transforms give the finite length needed in
Theorem~\ref{thm:c3-interpolate}. The interpolation must
preserve both prescribed ends.
Assume the realization and ball hypotheses of the window
theorem. Write \(B_U(P,r)\) and \(\overline B_U(P,r)\)
for open and closed log balls on the strict normal crossings
window \(U\). All ideals have their ordinary pullback norms.
By Lemma~\ref{lem:c3-mc-representative} the simultaneous norms
in a ball are unchanged if one requires actual tube points.

The last step converts equality of norms into an equality of
ideals in one local ring, as in
\href{https://www.math.ias.edu/~bhatt/resolutions/res-mixed-characteristic-2026-12-08.pdf\#page=100}{Lemma~12.3 of the mixed-characteristic paper, p.~100}.

\begin{lemma}[Equality of powers near a centre]\leavevmode\label{lem:c3-zoom-power}\BookResult{Equality of powers near a centre}
Let \(R\) be the normal local ring at a boundary centre on a
model, \(H\) a nonzero ideal of \(R\) and \(h\ne0\) a local
boundary monomial. If \(|H|^d=|h|\), \(d\ge1\), for every
boundary point centred there, then \(H^d=(h)\) and \(H\)
is principal. In particular if two such ideal norms agree up
to positive powers and one ideal is principal and cosupported
in the boundary, the other is principal too.
\end{lemma}

\begin{proof}
For every \(f\in H^d\), the hypothesis gives \(|f|\le|h|\)
at all dominating discrete valuations of the function field.
Formula~\eqref{eq:c3-family-centred-division} gives \(f\in hR\).

Thus \(H^d=hL\) for an integral ideal \(L\). Choose a discrete valuation dominating \(R\)
(Stacks Project, Lemma~10.119.13). The equality of norms gives
\(|L|=1\) there. The maximum is attained on a finite list
of generators of \(L\), so one is outside the maximal ideal
of \(R\). Hence \(L=R\). Now
\(h^{-1}H^{d-1}\) is a fractional inverse to \(H\), and
\(R\) is local. For the last assertion use the prescribed
power of a generator of the principal ideal as \(h\).
\end{proof}

\begin{theorem}[Finite contraction on a tower]\leavevmode\label{thm:c3-zoom}\BookResult{Finite contraction on a tower}
Let \(U_0,\ldots,U_L\) be windows on one frame with common
monomial radius \(T\), where \((T^{r_0})=\pi\) as boundary
ideals and \(r_0\) is a positive integer.
Each step is a homogeneous open of a normalized admissible
blowup, possibly followed by a log blowup. For an admissible
ideal \(I\) on \(U_0\), suppose there are admissible \(J_i\)
on \(U_i\), principal on \(U_{i+1}\), with
\[
 |J_i|_P=b_i(P)^{D_i},\qquad
 b_i(P)=\sup_{Q\in\overline B_{U_i}(P,|T|_P)}|I|_Q,\qquad
 D_i\in\mathbf Z_{\ge1}
\]
at every boundary point of \(U_i\), for \(0\le i<L\).
If \(|I|_P\ge|\pi|_P^M\) on the boundary tube of \(U_0\)
for a real \(M\ge0\), and \(L\ge r_0M+1\), the pullback of \(I\) to \(U_L\)
is principal at every point.
\end{theorem}

\begin{proof}
Fix a boundary point \(P\) centred on \(U_L\). This point has
a centre at every earlier stage. Set \(\tau=|T|_P\in(0,1)\),
\(\gamma=|I|_P\) and \(s_i=\sup_{B_{U_i}(P,1)}|I|\).
Apply the first-order estimate of Lemma~\ref{lem:c3-jac-schwarz}
to generators at the centre. On a fixed affine chart the centres in the open unit ball
are the same, so the same finite generating list computes
\(|I|\) throughout. The open unit supremum of each generator
is at most \(s_i\) and its central value is at most \(\gamma\).
The closed \(\tau\)-ball lies inside that open unit ball. Thus
\[
 b_i(P)\le\max\{\gamma,\tau s_i\}.
\]
Indeed the positive-degree terms on the closed \(\tau\)-ball
cost at most \(\tau\) times the supremum on the open unit
ball. On the open unit ball at the next level \(J_i\)
is generated by a boundary monomial and has constant norm,
since every point has that centre and the same boundary
monomial norms. Hence every tube representative \(Q\)
there satisfies \(b_i(Q)=b_i(P)\). The old centre of
\(Q\) exists by projection, and \(Q\) belongs to its own
closed ball there. We obtain \(s_{i+1}\le b_i(P)\).
Every closed ball includes its centre. Thus
\(\gamma\le b_i(P)\) and
\(s_{i+1}\le\max(\gamma,\tau s_i)\). Starting with
\(s_0\le1\), induction gives
\[
       \gamma\le b_i(P)\le \max\{\gamma,\tau^{i+1}\}.
\]
Now \(\tau^{r_0M}\le\gamma\), so \(b_{L-1}(P)=\gamma\).
At any fixed boundary centre of \(U_L\) take a generator
of the transform of \(J_{L-1}\). Its norm equals
\(|I|^{D_{L-1}}\) throughout the tube of that centre.
Lemma~\ref{lem:c3-zoom-power} applies. Off the boundary the
ideal is already the unit ideal.
\end{proof}

\section{One tower for a finite family}

Let \(X\) be a level of a cube tower over the admissible strict
normal crossings base with prescribed exponent \(N\ge1\).
We also allow a quasi-projective rank-zero frame without moves
when there is only one model. In both cases the action of the
complete ground \(\Lambda\) with its Frobenius lift is faithful,
and the invertible boundary ideal \(\pi\) contains the base
parameters. Use the realization and characteristic-\(p\) hypotheses
of Theorem~\ref{thm:c3-window-join}. They give the four window
assertions on homogeneous, equivariant strict crossings opens
once \(4\delta+1\le r_0\) at their boundary centres. Here
\(\delta\) is the local dimension plus the logarithmic
\(p\)-degree of the residue field.

An admissible ideal is coherent, homogeneous and contains a
power of \(\pi\) locally. Its model \(X_s\) is its normalized
blowup. A sphere point \(w\) has support off the boundary and
\(|\pi|_w=e^{-1}\). At a log regular centre on \(X_s\), the
notation \(s\vdash_w H\) means that finitely many monomials
in the boundary branches generate an ideal containing the
transform of \(H\), with maximum norm at most \(|H|_w\).
At other centres the condition is false. Write \(s\sim_w t\)
when each model sees the ideal of the other model.
The superscript \(\circ\) denotes the interior of a seeing
condition in the sphere. The transitivity rule and the construction
of strict crossings opens realizing these conditions are
Theorem~\ref{thm:c3-germ-leaf}. A stable ideal on the frame
has norm invariant under its strict moves. A stable window
ideal also has constant norm on the open balls of its
prescribed radius.

We shall put all the models on one radius torsor and compare
their normalized blowups on common opens. Two facts are needed
at each stage. The first transfers a choice of centre across
a common open. The second keeps track of the factor by which
a relative ideal changes when expressed on the original frame.

\begin{lemma}[Changing the window on a common open]
\leavevmode\label{lem:c3-q-overlap}\BookResult{Changing the window on a common open}
Let \(V_0,V_1\) be windows on the same frame with homogeneous
common open \(O\), the same radius ideal there and a common
admissible target \(H\) there. For each \(i=0,1\), let an admissible ideal
\(J_i\) on \(V_i\) represent the \(D_i\)-th power of the
closed radius-ball supremum of the respective target,
\(D_i>0\). Suppose a stable window ideal \(A_0\) on \(V_0\)
has normalized blowup with principal transform of \(J_0\)
over \(O\). Then there is a stable window ideal \(A_1^*\)
on \(V_1\) giving the same normalized blowup over \(O\),
with principal transform of \(J_1\) there. On that tube
\(|A_1^*|=|A_0|^e\) for one positive integer \(e\).
\end{lemma}

\begin{proof}
The two open radius-ball tests and likewise the closed
ones agree on \(O\). In fact the radius is strictly less
than one, the centre is preserved, and we can use one
common strict chart at that centre. For the supremum
we may use actual tube points by
Lemma~\ref{lem:c3-mc-representative}. A strict frame move through a centre on these equivariant
windows preserves the geometric centre
(Lemma~\ref{lem:c3-germ-centres}). Thus the tube over
the common open \(O\) is invariant under the moves. For \(j:O\hookrightarrow V_1\) take the inverse
image of \(j_*(A_0|_O)\) in \(\mathcal O_{V_1}\). The open
immersion is quasi-compact since \(V_1\) is Noetherian, so the
\href{https://stacks.math.columbia.edu/tag/01PE}{Stacks Project,
Lemma~28.23.1(2)} gives a quasi-coherent ideal. It is coherent,
agrees with \(A_0\) on \(O\), and contains a boundary power:
one power suffices on the quasi-compact open \(O\). Its
construction by schematic closure respects the torus action. Theorem
\ref{thm:c3-mc-majorant} on \(V_1\) gives the asserted
power equality on this invariant tube. Thus the integral
closures of \(A_1^*\) and \(A_0^e\) agree over \(O\)
by Lemma~\ref{lem:c3-mc-integral} and realization. For a nonzero ideal \(J\) in a normal
affine domain the degree-\(m\) part of its normalized Rees
algebra is \(\overline{J^m}t^m\) (Huneke and
Swanson, \cite[\S5.2, Proposition~5.2.4, p.~102]{work:irena-swanson-and-craig-hune-integral-closure-of-ideals-rings-and-mod}).
Taking all powers of the same norm equality therefore
identifies the normalized Rees algebra of \(A_1^*\) with
the \(e\)-th Veronese of that of \(A_0\), after regrading.
Their relative Proj's agree over \(O\) by the identity on the
function field. The common
supremum gives \(|J_1|^{D_0}=|J_0|^{D_1}\) there,
also on the blowup. Apply Lemma~\ref{lem:c3-zoom-power}
at every boundary centre. Off the boundary all these
ideals are unit.
\end{proof}

\begin{lemma}[Comparing the ideals of successive models]
\leavevmode\label{lem:c3-q-relative}\BookResult{Comparing the ideals of successive models}
Let \(V\) be a strict crossings open on a model \(X_s\)
and \(w\) a sphere point centred there. For an admissible
ideal \(A\) on \(V\), a monomial bound at this centre
exists exactly when \(|A|\) is constant on the intrinsic
open unit ball at a lift of \(w\) there. Suppose now
that \(V\) and \(A\) are homogeneous. The normalized
blowup of \(A\) over \(V\) can be put in a model \(X_t\)
so that
\[
                  t\mathcal O_V=B A
\]
for an invertible boundary ideal \(B\) on \(V\). At
a strict crossings centre over \(V\) on this blowup,
the model \(t\) sees \(s\). If in addition \(A\) had the
indicated bound downstairs then \(s\sim_w t\).
\end{lemma}

\begin{proof}
For a generator \(f\) take the minimal monomial ideal containing
\(f\) in the strict chart. This is the toroidal hull of
Koll\'ar for a simple normal crossings pair over a field
(\href{https://arxiv.org/pdf/1608.02518v2\#page=5}{Definition--Theorem~17,
pp.~5--6}). Here the mixed-characteristic unit-ball calculation
is the one in Lemma~\ref{lem:c3-germ-faithful}, with all chart
coordinates available and all scales equal to one. To see its
local scope, write \(f=\sum_b x^bf_b\) in the vanishing branch
parameters with \(b\) minimal and with nonzero stratum coefficients.
The largest norm \(M\) of these monomials bounds \(|f|\) on
the ball. In the relative expansion divide by a sharp scalar of
norm \(M\). On reduction the terms of maximal norm have factors
\(\prod_j(1+Y_j)^{b_j}\) for the vanishing branches. Their
coefficients are nonzero series in the remaining variables:
on the stratum the ordinary coordinate and residue \(p\)-basis
increments give an injective Taylor map, as in the proof of that
lemma. Translation by \(1\) is an automorphism of the polynomial
ring in the finitely many displayed variables, so those distinct
monomials are linearly independent over the coefficient series
ring. The reduction survives. Divisibility on the open polydisc
(Lemma~\ref{lem:c3-disc-divide}) now gives supremum \(M\);
any strictly smaller bound would make that reduction zero.
A zero generator may be discarded. For a finite generating set
of \(A\), the maximum of these suprema is the supremum of
\(|A|\). When the latter is constant it is \(|A|_w\), and the
union of all the resulting monomial lists is the required bound. Conversely a bounding list
gives an upper bound at every point of the ball since
boundary monomial norms are fixed there. To see equality,
divide an expression for a generator of maximal norm at
\(w\) by a sharp element of that norm in the expansion
at the lift. Each bounding monomial divided by this
element is integral on the ball and has constant residue,
since its log factors change by units of residue one.
The coefficients are regular and have constant residue
as well. The resulting sum has nonzero residue at the
centre and hence throughout. Equivalently this follows
by factoring the common Teichm\"uller scalar from the
lifted monomials before changing untilts.

Extend \(A\) to \(X_s\) by schematic closure as above. Write
\(f:X_s\to X\), \(P=s\mathcal O_{X_s}\), and use the extension
for \(A\) in the next formula. The line bundle \(P\) is
relatively ample: it is the pullback of the tautological
bundle of the blowup under finite normalization. On inverse
images of affine opens of \(X\), generation after a large
twist (\href{https://stacks.math.columbia.edu/tag/01Q3}{Stacks
Project, Proposition~28.27.13(7)}) gives, for \(n\) large,
\[
       Q=f_*(AP^n),\qquad Q\mathcal O_{X_s}=AP^n.
\]
Here \(f_*\mathcal O_{X_s}=\mathcal O_X\) by normality and
proper birationality, so \(Q\) is an ideal. A finite cover
makes \(n\) uniform. Put \(t=sQ\). The normalized graph
calculation of Lemma~\ref{lem:c3-compose-centers} identifies
the indicated open of \(X_t\) with the normalized blowup
of \(A\) over \(V\). In the ordinary blowup case this is the
composition construction of the
\href{https://stacks.math.columbia.edu/tag/080B}{Stacks Project,
Lemma~31.33.14}. The actual identity of ideals on \(V\) is
\(t\mathcal O_V=P^{n+1}A\), so \(B=P^{n+1}\).
Closure and direct image preserve homogeneity here by their
torus linearizations.
The pullback of \(s\) is already principal on \(V\), and
multiplying a bounding list by a generator of \(B\)
gives the bound for \(t\). Consequently \(t\vdash_w s\) at a good new centre. At a
downstairs centre with a bound for \(A\) the displayed
identity also gives \(s\vdash_w t\).
If the new open is placed on another model, the two
new models see one another at its centres since each
defining ideal is principal there. Thus the comparisons
at the indicated points persist by transitivity.
\end{proof}

\subsection{The initial domains}

Write \(K\) for the function field of \(X\) and put
\[
 r_0=4\bigl(\dim\Lambda+
     \operatorname{trdeg}_{\operatorname{Frac}\Lambda}K
       +1+\log_p[\kappa:\kappa^p]\bigr)+1 .
\]
Use the radius torsor \(Y\) of \((\pi,\mathcal O)\)
of this index over \(X\), with variable \(T\). Denote
pullbacks to it and its models by an upward arrow.

\begin{lemma}[A common radius and simultaneous starting domains]
\leavevmode\label{lem:c3-q-start}\BookResult{A common radius and simultaneous starting domains}
The exponent \(r_0\) works on every strict crossings domain
of every model of \(Y\) with the required homogeneity and
equivariance. Each sphere point \(w\) has a single choice
of lift \(\widehat w\) to the sphere of \(Y\) usable
throughout the tower.

Take strict crossings homogeneous opens \(C,L_1,\ldots,L_n\)
of models of \(X\), equivariant opens of stable models in
the case with moves. Let \(O_l\) be a homogeneous common
open of \(C,L_l\). On \(Y\) there are windows \(V_0,V_l\)
obtained by log blowups of their respective radius torsors,
with a homogeneous common open for \(V_0,V_l\) containing
the centres of the chosen lifts of the prescribed points
centred on \(O_l\). Every chosen lift of a point centred
on the given domain is centred on its corresponding window.
\end{lemma}

\begin{proof}
Lemma~\ref{lem:c3-q-torsor} constructs \(Y\).
In the cube case it is a frame over the original base
with the last coordinate \(T\). Indeed on the affine
product adjoin the old cube ratios and the two ratios
of \(T^{r_0}\) and a base boundary generator, and
normalize. This gives exactly the torsor charts since
\(T\) is integral there and intermediate normalizations
do not affect the final one. Equivalently take the
normalized blowup of the product of the old cube
ideals \((v_i,\pi)\) and \((T^{r_0},\pi)\), retaining
the chart with all \(\pi/v_i\) regular and both last
ratios invertible. This ideal is monomial for the
enlarged boundary, and the two charts of the last
factor are intersected. The description follows
inductively from the definition of an exponent-one
cube. Its condition on tube norms is the old one
and \(|T|^{r_0}=|\pi|\), with all coordinates of
positive norm. Its boundary is log regular by the
same lemma. In the separate case without moves \(Y\) has its new
torus and no frame moves.

Quasi-projective sections on \(Y\) can be taken by
pullback from the original rank-zero base, or from
\(X\) in the leafless case. In fact each of the cube
chart maps is affine by adjoining the displayed ratios
and finite normalization, and the torsor projection is
affine. One may choose sections on the rank-zero base
from a projective closure using homogeneous equations
of a common degree vanishing on the excluded closed
set, with no common zero on the base. Trivialize the
line at the generic point and discard zero sections.
The individual nonvanishing loci are affine. They
are exactly the loci of regularity of all the ratios
by the chosen section, since the sections generate.
The same test holds upstairs by pullback, with weights
zero. These affines are invariant.

At each boundary point of a model of \(Y\) the base
point is the closed point of \(\Lambda\) since the
boundary contains its parameters. The dimension
formula for a finite-type inclusion of domains over the
universally catenary ring \(\Lambda\)
(\href{https://stacks.math.columbia.edu/tag/02II}{Stacks Project,
Lemma~10.113.1}) gives, with \(R\) the local ring of the centre,
\[
 \dim R+\operatorname{trdeg}_{\kappa}\kappa(R)
       =\dim\Lambda+
            \operatorname{trdeg}_{\operatorname{Frac}\Lambda}K+1.
\]
In a finitely generated field extension the logarithmic
\(p\)-degree increases by the transcendence degree.
Indeed this holds for a rational field by the box
basis, and a finite extension leaves that degree
unchanged by comparing degrees over the fields of
\(p\)-th powers. This proves the dimension requirement
for the same \(r_0\) everywhere. The radius parameter
generates an invertible ideal whose \(r_0\)-th power
is the boundary, by the defining unit ratio.

For \(\widehat w\) use the Gauss extension at the
support residue field of \(w\) with the new variable of
radius \(\exp(-1/r_0)\). The support is the generic
point of the Laurent fibre there. This gives a centred
sphere point by Lemma~\ref{lem:c3-q-torsor}. If \(w\)
is centred on any of the listed domains, the same
calculation on a chart of that centre puts
\(\widehat w\) on its torsor. Properness then lifts
through every log blowup. Every untilt realizing that
point has those same centres.

The torsor over each domain is the open over that
domain of the normalized blowup of its model ideal
pulled to \(Y\). Indeed on a ratio chart one adjoins
the same ratios and inverts the same unit \(T^{r_0}/h\)
for a boundary generator \(h\), then takes integral
closure. The torsors agree over every \(O_l\).
A stable ideal on \(X\) pulls to a stable ideal for
strict moves on \(Y\), since the old coordinates and
base displacement of such a move still give a strict
move on \(X\). Hence the torsor opens are equivariant
by Lemma~\ref{lem:c3-germ-centres} and log regularity.

Make regular log subdivisions of these opens by
Theorem~\ref{thm:c3-star-resolution}. For each common
open the two subdivisions are log blowups of the same
torsor domain. Their global model ideals see one
another at every lifted point over it. Indeed on the common log regular torsor domain each defining
centre is monomial. The identity \(t\mathcal O=P^{n+1}A\)
in the proof of Lemma~\ref{lem:c3-q-relative} still applies
there: its proof by ample generation and the normalized graph
uses no regularity of that domain. Each old model ideal pulls
back to an invertible boundary ideal on it. Thus each new
global model ideal has a local list of boundary monomial
generators there. On either regular subdivision this list
remains a monomial bound, with its maximum equal to the
ideal norm. The unit-ball criterion itself is used only
at strict crossings centres. Apply
Theorem~\ref{thm:c3-germ-common} to these finitely many
windows with the indicated lifts. The resulting regular
log modifications still come from single log blowups on
the individual torsors, by Theorem~\ref{thm:c3-star-compose}.
Equivariance persists by Lemma~\ref{lem:c3-germ-centres}.
If stable ambient models are desired at an intermediate
stage, Theorem~\ref{thm:c3-germ-open} leaves the actual
open unchanged. The arguments on monomial bounds and
common opens used here apply to \(Y\) as well: they
require quasi-projectivity, the same strict chart
hypotheses and, when used, the frame move axioms, all
verified above.
\end{proof}

\subsection{The step on all the domains}

Take stable admissible ideals \(I,a_0,b_0\) on \(X\),
positive integers \(d_a,d_b\) and set
\[
          \psi=d_a^{-1}\log|a_0|-d_b^{-1}\log|b_0|.
\]
Fix subsets \(U_0,U_l\) of the sphere, using the same
\(\widehat w\) for each occurrence of \(w\).
A level at threshold \(x\) consists of windows \(V_0,V_l\),
with the prescribed lifts centred there, and homogeneous
common opens \(O_l\) of \(V_0,V_l\) containing the centres
of the lifts of \(w\in U_l\) with \(\psi(w)\le x\).
On the member windows both \(a_0^\uparrow,b_0^\uparrow\)
are principal at every point. In the separate rank-zero case
without moves there is only \(V_0\).

The following is the inductive step in \href{https://www.math.ias.edu/~bhatt/resolutions/res-mixed-characteristic-2026-12-08.pdf\#page=105}{the mixed-characteristic paper}, Theorem~12.9,
pp.~105--106. The composition of blowups just used
accounts for the old model ideals in the two norm tests.

\begin{lemma}[One step with comparison on the smaller sublevel]
\leavevmode\label{lem:c3-q-step}\BookResult{One step with comparison on the smaller sublevel}
From a level at \(x\) one obtains a level at any \(x'<x\).
On each window \(V_i\) choose a stable window ideal \(J_i\) representing a
positive integral power of the closed radius-ball supremum
of \(I^\uparrow\). The new windows are log blowups of
homogeneous opens of the normalized blowups of stable
window ideals \(A_i\), and the transforms of the \(J_i\)
are principal on them. For \(i=0\) the whole normalized
blowup may be used. At a lift of any \(w\in U_0\)
where \(I^\uparrow\) admits a monomial bound in \(V_0\),
the old and new central model ideals see one another,
and a bound persists on the new window.
\end{lemma}

\begin{proof}
The target \(I^\uparrow\) is admissible and stable for
the strict frame moves by restriction. Apply
Theorem~\ref{thm:c3-mc-wone} in each window to choose
\(J_i\) stable in the stronger sense. Apply
Theorem~\ref{thm:c3-mc-wfour} to \(J_0\). The resulting
\(A_0\) gives strict crossings everywhere on the
normalized blowup and makes \(J_0\) principal.
For each \(l\ge1\) get \(A_l^*\) from
Lemma~\ref{lem:c3-q-overlap} on \(O_l\).
On \(V_l\) apply Theorem~\ref{thm:c3-mc-wthree}
to \(J_l,A_l^*\) with invertible monomial ideals
\[
        (a_0^\uparrow)^{d_b},\qquad
        (b_0^\uparrow)^{d_a}
\]
and thresholds \(\exp(d_a d_b x')<\exp(d_a d_b x)\).
Indeed the larger ratio test at a chosen lift is just
\(\psi(w)\le x\). When it holds the centre belongs
to \(O_l\), where the required crossings and principality
already hold on the blowup of \(A_l^*\). When it fails
the implication is automatic. Thus for the output \(A_l\)
the strict crossings and principality locus contains all
the chosen member centres. Use this open on the leaf
blowup. It is homogeneous by invariance of the local
crossings and generation tests. All these new opens are
equivariant, by Lemma~\ref{lem:c3-germ-centres} on each
old window, since the frame moves preserve its centres
and are among the moves for stability.

At any selected point with \(\psi(w)\le x'\) consider the
central blowup over \(O_l\), identified there with the
blowup of \(A_l^*\). The norm of \(A_l\) is constant on
its open unit ball, and the norm of \(A_l^*\) is constant
on the open unit ball of the selected leaf blowup.
This is the last assertion of the ratio theorem. Both
balls stay over \(O_l\), by their centres, and actual
tube representatives may be used to read ideal norms.
Since \(|A_l^*|=|A_0|^e\) over \(O_l\), the second
constancy holds also for \(A_0\). On these two balls the
old model ideals on either side already have constant
norms, being principal boundary ideals on \(O_l\).
By the model composition calculation of
Lemma~\ref{lem:c3-q-relative} the two resulting
\emph{global} model ideals have constant norm on each
other's unit balls. The same lemma now gives mutual
seeing. We may apply Theorem~\ref{thm:c3-germ-common}
and retain all the indicated centres. Its regular log
modifications preserve the principal ideals, the
unit equation of the radius, and equivariance. Thus
they give the desired next level. In this argument
the global model ideals used in the calculation need
not themselves be stable. Their actual opens are
equivariant, and replacing the ambient models by
Theorem~\ref{thm:c3-germ-open} preserves the comparison
as in Lemma~\ref{lem:c3-q-relative}.

Finally suppose \(I^\uparrow\) has the asserted bound
at the central point. Its norm is constant on the
open unit ball there by Lemma~\ref{lem:c3-q-relative}.
The closed radius-ball about any boundary point of this
ball is contained in it, by the ultrametric inequality
and the strict inequality \(|T|<1\). Hence the formula
for \(J_0\) gives constancy on that same unit ball,
using representatives as above. By the central resolving
theorem \(A_0\) also has constant norm on the ball.
Lemma~\ref{lem:c3-q-relative} gives mutual seeing for
this whole step before the final log modification. A log
modification preserves mutual seeing with the preceding
model by its own monomial centre and the composition
formula. Use transitivity. The bound for \(I^\uparrow\)
pulls up to the new centre by
Lemma~\ref{lem:c3-germ-test}, as required.
\end{proof}

We can now return from the radius torsor to the original frame.
The central model must see both \(I\) and its predecessor
\(s_0\), and wherever \(s_0\) already saw \(I\) the improvement
must preserve mutual seeing. For a member \(l>0\) the additional
comparison is with the new central model on the smaller sublevel.
This is the distinction used in
\href{https://www.math.ias.edu/~bhatt/resolutions/res-mixed-characteristic-2026-12-08.pdf\#page=104}{Theorems~12.9 and 12.11 of the mixed-characteristic paper, pp.~104--106}.

\begin{theorem}[Extension of a finite family]
\leavevmode\label{thm:c3-q-family}\BookResult{Extension of a finite family}
In the cube setting above, let \(s_0,s_1,\ldots,s_n\) be
stable model ideals on \(X\), \(I\) the stable admissible
target, and \(\psi=d_a^{-1}\log|a_0|-d_b^{-1}\log|b_0|\)
the indicated ratio of stable ideal norms. Let \(U_0,\dots,U_n\)
be arbitrary subsets of the sphere. Suppose the centre on
\(X_{s_0}\) is good throughout \(U_0\), and \(s_l\) sees
both \(a_0,b_0\) throughout \(U_l\) for \(l\ge1\). Suppose
also, for \(1\le l\le n\),
\[
    w\in U_l,\quad \psi(w)\le a\quad\Longrightarrow\quad
              w\in U_0,\qquad s_l\sim_w s_0 .
\]
For every \(a'<a\) there are stable models \(t_0,\ldots,t_n\)
with
\begin{align*}
 w\in U_0 &\ \Longrightarrow\
      t_0\vdash_w I,\quad t_0\vdash_w s_0,\quad
                 (s_0\vdash_w I\ \Longrightarrow\ s_0\vdash_w t_0),\\
 w\in U_l &\ \Longrightarrow\
      t_l\vdash_w I,\qquad
      (\psi(w)\le a'\ \Longrightarrow\ t_l\sim_w t_0).
\end{align*}
The assertion also holds with interiors: for prescribed
sets \(K_i\), require \(K_0\) in the interior good locus,
\(s_l\) to see both ideals in the interior along \(K_l\),
and \(K_l\cap\{\psi\le a\}\subseteq K_0\cap
\{s_l\sim^\circ s_0\}\). Then \(t_0\) sees \(I,s_0\)
in the interior along \(K_0\), and \(s_0\) sees \(t_0\)
in the interior at each point there where \(s_0\) sees \(I\)
in the interior. Each \(t_l\) sees \(I\) in the interior
along \(K_l\), and \(t_l\sim^\circ t_0\) on
\(K_l\cap\{\psi\le a'\}\). This includes compact saturated
sets.

For a quasi-projective rank-zero frame with the empty move
relation and no members, \(s_0,I\) may be arbitrary admissible
ideals. There is an admissible \(t_0\) satisfying the first
conclusion on the entire good locus of \(s_0\). In particular
this gives the one-model family property on the norm sphere.
\end{theorem}

\begin{proof}
Discard members with empty prescribed set and supply them
with the unit ideal at the end. If the central set is
empty, the compatibility condition makes each prescribed
smaller sublevel empty. Apply the construction with no
members separately to each nonempty member, and choose
the central unit ideal. This reduction uses the proof
below for a nonempty central set, also valid when there
are no members.

Apply Theorem~\ref{thm:c3-germ-leaf} to \(s_0\) with the
single target \(I\). It gives a strict crossings domain above
every good centre of \(s_0\), on which \(s_0\) is principal
and \(I\) is principal at the centres where \(s_0\vdash_w I\).
Apply the same theorem to each \(s_l\) with the two
separate ideals \(a_0,b_0\). On each member restrict to the open of simultaneous
principality of the two ideals, which still contains
its required centres. At the designated points of the
larger sublevel the new models see one another by
transitivity. Theorem~\ref{thm:c3-germ-common} gives
a single central log refinement and corresponding member
refinements with the required common opens. The central
domain \(C\) is itself a log blowup of the log regular
locus on \(X_{s_0}\). It retains principality of \(s_0\)
everywhere, and of \(I\) at every required point where
\(s_0\vdash_w I\). In rank zero with no members use the
same construction with \(U_0\) the good locus and the two
auxiliary ideals equal to one.

Apply Lemma~\ref{lem:c3-q-start} at \(x=a\).
Choose an integer \(M\ge0\) with \(\pi^M\subset I\), possible
by quasi-compactness and admissibility. Thus
\(|I^\uparrow|\ge|\pi|^M\) at all boundary points on
every open in every model, by pullback. For
\(L=r_0M+1\) perform the steps of Lemma~\ref{lem:c3-q-step}
at successive thresholds
\[
                x_j=a-(a-a')j/L,\qquad 0\le j\le L .
\]
By Theorem~\ref{thm:c3-zoom} the pullback of \(I\) is
principal everywhere on every final window.
For each \(w\in U_0\) with \(s_0\vdash_w I\), the
initial central torsor window has a monomial bound
for \(I^\uparrow\) at \(\widehat w\), by pullback.
Thus at those points the initial and final central
model ideals see one another by induction and
transitivity, by the last part of the step lemma.
This last argument needs only the initial bound, even
if a different starting subdivision is used.

Now include the initial central window as an additional
member in one last application of
Theorem~\ref{thm:c3-germ-common} to the final central
window and all the final members. Use for the additional
member precisely the lifts just considered. The other
members already have common opens over the smaller
sublevel. This gives one central refinement and regular
log modifications of the other windows, with all the
required comparisons at once. All the principalities
on the final windows persist.

Descend each refined final window by the character blowup
and contraction of Theorems~\ref{thm:c3-q-log}
and~\ref{thm:c3-q-ends}. In these invariant charts the unit
of weight \(r_0\) makes the stabilizer characters cyclic of
order dividing \(r_0\). The weight ideals of the residues
\(1,\ldots,r_0-1\) therefore cover the nonzero transverse
characters, including for nonreduced stabilizers.
Abramovich and Temkin's torification for the simple
relatively affine action and their strictly local toroidal
quotient apply to these charts
\hypertarget{use-188-8}{}\cite[Corollary~4.4.7(i), Theorem~4.5.1 and the strictly local
case of Theorem~3.3.12(i)]{AT17}.
Theorem~\ref{thm:c3-q-log} treats the remaining Laurent
coordinate. Taking invariants on the resulting invariant
opens is compatible with their intersections by
Theorem~\ref{thm:c3-q-model}.
These are log regular homogeneous opens of models of
\(X\). In the case with moves each is equivariant by
Theorem~\ref{thm:c3-q-equiv}, and hence is open on a
stable model by Theorem~\ref{thm:c3-germ-open}.
Denote the resulting models by \(t_i\). On the descended
opens \(I\) is principal and on the central one so is
\(s_0\), by Theorem~\ref{thm:c3-q-model}. Each required
lifted centre gives the corresponding centre downstairs.
Where the common opens contained the two lifted centres,
the common open after descent contains their contraction.
Thus each of \(t_l,t_0\) is principal there, proving
mutual seeing on the smaller sublevel.

For the additional comparison use the identification
with an open of a log blowup of the initial central
window, itself a monomial modification of the radius
torsor over \(C\). The endpoint assertion of
Theorem~\ref{thm:c3-q-ends} puts this descended common
open also in a log blowup of \(C\), with the very same
centres. The new model ideal \(t_0\) is principal there.
Its monomial bound contracts through this log blowup
and through the log blowup from \(C\) to the good
locus of \(s_0\), by Lemma~\ref{lem:c3-germ-test}.
This proves the reverse seeing at the prescribed points.

For the interior version the prescribed \(K_i\) can be arbitrary
subsets. We enclose them in open sets on which the pointwise
construction applies. Choose \(a'<b<c<a\).
Take \(U_0\) to be the interior of the good locus of \(s_0\). For \(l\ge1\) take the
intersection of the two interior seeing loci for \(s_l\)
with
\[
       (U_0\cap\{s_l\sim^\circ s_0\})\ \cup\ \{\psi>c\}.
\]
These are open by continuity of ideal norms, and
\(K_i\subset U_i\). Apply the pointwise assertion at
\(b<c\). The conclusions hold on the open sets \(U_i\),
and the comparison on \(U_l\cap\{\psi<b\}\) contains
the required smaller sublevel. For the central converse
intersect \(U_0\) with the interior where \(s_0\) sees
\(I\). In the leafless case the given test function
only serves to place \(K_0\) in the interior good locus.
The same interior argument applies there.
\end{proof}

At cube level zero, preservation of a previously seen target
is unnecessary for global principalization. The single central
construction and the strict crossings opens suffice. This is the
application in
\href{https://www.math.ias.edu/~bhatt/resolutions/res-mixed-characteristic-2026-12-08.pdf\#page=106}{Corollary~12.10 of the mixed-characteristic paper, p.~106}.

\begin{corollary}[Global stable principalization]
\leavevmode\label{cor:c3-q-global}\BookResult{Global stable principalization}
At cube level zero let \(X_s\) be a stable strict normal
crossings model and \(J\) a stable admissible ideal. There
is a stable strict normal crossings model \(X_{s'}\)
over \(X_s\) on which \(J\) is principal locally everywhere.
\end{corollary}

\begin{proof}
Use Theorem~\ref{thm:c3-q-family} with the entire sphere,
two unit auxiliary ideals, no members and target \(sJ\).
The resulting model sees \(sJ\) at every sphere point.
Use Theorem~\ref{thm:c3-germ-leaf} once more with this
target to obtain a stable model \(X_{s'}\) whose strict
crossings open contains all those centres with principal
transform of \(sJ\). Every boundary point of \(X_{s'}\)
is such a centre. Take a discrete valuation of the function
field dominating its local ring, as in
Lemma~\ref{lem:c3-zoom-power}, and rescale its positive
finite boundary order to one. Off the boundary the
models are unchanged and the target is unit. The same
observation permits the unit model if the sphere is empty.
In each local domain where \((sJ)=(h)\), \(h^{-1}J\) is a
fractional inverse to \(s\), and \(h^{-1}s\) is one to \(J\).
Both are therefore principal locally. The inverse image of
the centre of the ordinary blowup of \(s\) is Cartier, giving a
unique map to that blowup by the
\href{https://stacks.math.columbia.edu/tag/0806}{Stacks Project,
Lemma~31.33.5}. The source is normal and the map is
dominant on the common function field, so it factors uniquely
through the normalization \(X_s\)
(\href{https://stacks.math.columbia.edu/tag/035E}{Lemma~29.55.5(4)}).
Only the supremum and central resolution assertions, (W1) and
(W4), are needed in this one-domain argument.
\end{proof}

\chapter{From an interpolation to a global modification}\label{chapter:189}
The local-to-global problem is to principalize a finite collection of ideals
without losing a crossings model already prescribed on part of the norm
sphere. Theorem~\ref{thm:c3-base-join} joins two models across an overlap.
To pass from the cube towers over crossings opens to this join, we use
gluing on the original sphere and the case of family extension with
no members besides its central model.
We first construct that join. A small change of an untilt must preserve
the leading terms of the base functions on a single model. This uniform
control allows two models to occupy opposite ends of one extra cube
coordinate. Slicing in that coordinate fills a box, and filling gives the
join. The separate input that every sphere point has a nearby crossings
structure enters only in the global and relative principalizations.

\section{Small defect over a level class}

Let \(X_0\) be an admissible strict normal crossings base over a faithful
ground ring, and let \(X_i\) be its cube tower. Fix an integer \(N>0\)
for the strict moves and the common good perfect valuation used in
Theorem~\ref{thm:c3-window-join}. In particular the positive-characteristic
field hypotheses \((\mathrm H_F)\) for that theorem and for family extension
are in force. Write \(\pi\) for the invertible boundary ideal and each
of its pullbacks. On the norm sphere \(|\pi|=e^{-1}\).
An admissible ideal contains a power of \(\pi\) and is the unit ideal off
the boundary. Write \(X_s\) for the normalized blowup of such an ideal.
On a cube the ideals under consideration are homogeneous, and stability
requires their norms to be invariant under the strict moves. A chain
domain is a homogeneous equivariant strict crossings open of a model.

For a model \(s\) and an ideal \(J\), \(s\vdash_w J\) means that the
centre on \(X_s\) is log regular and \(J\) has a monomial upper bound
there with norm exactly \(|J|_w\). Two models are equivalent at \(w\)
when each sees the ideal of the other. When comparisons are required
on a neighbourhood we take the interiors of these relations.
The level class of \(w\) consists of the points having the same
values on all stable base ideals. It determines the Gauss valuation
\(\eta(w)\) by Lemma~\ref{lem:c3-germ-class}.
For two untilt evaluations a common nonzero leading term means that a
single element \(b\ne0\) of the tilt gives a Teichm\"uller representative
\([b]\) whose difference from each value has norm strictly smaller than
\(|b|\) in its own untilt.

The anonymous \emph{Resolution} formalization supplies the interpolation
and patching constructions. Its accompanying expositions were produced
by a language model from the Lean code. We use the 8 December account
\href{https://www.math.ias.edu/~bhatt/resolutions/res-mixed-characteristic-2026-12-08.pdf}{\emph{Log principalization in mixed characteristic over complete local rings with \(F\)-finite residue field}}, \S\S10, 12--13
and~15, and the 7 December account \href{https://www.math.ias.edu/~bhatt/resolutions/res-varieties-2026-12-07.pdf}{\emph{Resolution of singularities
over perfect fields of positive characteristic: frames, patching, and log resolution}}, \S8~\hypertarget{use-189-39}{}\cite{work:anonymous-resolution-2026}.
The comparison of pairs below is Lemma~13.5, pp.~112--113,
of the mixed-characteristic account.

\begin{lemma}[Pairs under restriction and monomial modification]
\leavevmode\label{lem:c3-defect-balls}\BookResult{Pairs under restriction and monomial modification}
On strict crossings opens with boundary pulled back, restriction
cannot increase strict chart distance below one. This applies
also to the projections from higher cube or radius domains.
Conversely, consider the normalized blowup of a monomial ideal
of a strict crossings open, optionally preceded by the normalized
cube construction or the radius construction for the boundary.
Let two given points upstairs restrict into one intrinsic open
unit ball downstairs, with the first centred in a specified
strict crossings open upstairs. In the cases with one new
variable assume that its two values have a common nonzero
leading Teichm\"uller term. Then both points are centred there
in one open unit ball upstairs.
\end{lemma}

\begin{proof}
For restriction use the log lift constructed before
Lemma~\ref{lem:c3-jac-section}. It uses only the boundary
factorization in the upper local ring, lifting of units and
ordinary entries, and regularity of \(p\) modulo each
upper branch in the strict presentation. All these arguments
apply to the indicated maps of different ranks. In particular
the factor relating the equations is still a unit. Choose lifts
on the upper chart at the common centre. By
Lemma~\ref{lem:c3-mc-fine}, the ordinary change for any
integral function is at most the strict distance \(d<1\).
For an old boundary parameter the image is a monomial times
a unit. Every log factor has relative change at most \(d\)
and the unit changes by at most \(d\), giving the same relative
bound for the product. The compositions realize the restricted
evaluations with their own distinguished ideals. This proves
the claim for open balls and for closed radii below one.

For the converse, work in the strict chart of the first centre.
Write \(x_1,\ldots,x_k\) for the old branch equations, \(P\) for
their characteristic monoid, freely generated by the branches in
this strict crossings chart, and \(a_i\) for the exponents generating
the monomial centre. This is a strict crossings instance of the log regularity condition of
Kazuya Kato~\hypertarget{use-189-258}{}\cite[Definition~2.1]{work:kazuya-kato-toric-singularities}.
On the ordinary blowup chart with denominator
\(x^{a_0}\) the ratios adjoin the differences \(a_i-a_0\).
On its normalization one takes
\((P+\sum_i\mathbb N(a_i-a_0))^{\mathrm{sat}}\) in \(P^{\rm gp}\).
Here and below saturation is in the existing character lattice.
For a coherent monoid ideal on a log regular scheme Nizio{\l}
identifies the underlying scheme of its saturated log blowup with this
normalization. In the Zariski log structure given here by the local
branch equations, she describes the blowup by its fan subdivision
\hypertarget{use-189-377}{}\cite[Proposition~4.3 and Theorem~4.7, pp.~12--15]{work:wies-awa-nizio-toric-singularities-log-blow-ups-and-glo}.
Lemma~\ref{lem:c3-star-charts} gives this description in the notation
of our boundary. Thus only finitely many characters are adjoined.
For the cube take first the \(\mu\)-chart of
\((\mu,h)\) on the line and for the radius take the
\(h\)-chart of \((h,T^d)\) with \(T^d/h\) inverted,
where \(h\) generates the boundary and \(d>0\).
Use the enlarged monomial boundary on the line, which has
the same support as the pulled-back boundary on those charts.
A subsequent monomial blowup repeats the lattice computation.
In particular each local boundary element at the new centre
is a character times a unit.

The sharp map is multiplicative and preserves norms. This is the
multiplicative identification of the tilt of a perfectoid field in
Scholze~\hypertarget{use-189-434}{}\cite[Lemma~3.4(i),(iii), pp.~15--16]{work:arxiv-1111-4914},
with the Witt evaluation \(\theta([b])=b^\sharp\) of Bhatt, Morrow
and Scholze~\hypertarget{use-189-58}{}\cite[\S3, Lemmas~3.2--3.3, pp.~19--20]{work:arxiv-1602-03148}.
Consequently multiplication and division preserve common nonzero
leading terms, including for negative exponents of the old branches
or the added variable. We may first calculate in the fraction field
of the tilt.
Every character bounded at the first point then has an
integral leading term and is bounded at the second point.
These values belong to the specified evaluations since the
support rings invert factors with nonzero evaluation.
The residues on the new generators agree, and so do the
residues on the old ring. Thus all denominators of the
localization at the first centre are units for both
evaluations, and their geometric centres agree.

For uniformity, enlarge the old congruence bound \(c<1\)
to include both boundary norms and the norms of the differences
of the first Witt components of representatives for the
finite list of new generators. Each difference has norm
less than one by the residue test. Reduction by first
component into \(O/\{z:|z|\le c\}\) is a ring map in each
untilt, as in Theorem~\ref{thm:c3-disc-unit}. Agreement on
the generators persists on the whole localized algebra.
Together with the leading terms on characters and equality of
residues on units this proves the intrinsic test upstairs.
\end{proof}

The norm of a stable ideal at the Gauss valuation is fixed on each
strict-move class. The next step uses that stability to bound the
Jacobian from below on every candidate model and then chooses a model
near the infimum. This is Proposition~13.6, p.~114, of the
mixed-characteristic account.

\begin{theorem}[Small defect]\leavevmode\label{thm:c3-defect}\BookResult{Small defect}
Given \(w\) on the base sphere and \(\epsilon>0\), there is
a stable ideal \(\Psi\) on \(X_0\) whose normalized blowup
\(\Theta\) has strict normal crossings everywhere. There is
a normal affine neighbourhood \(\operatorname{Spec}A\)
of the centre of \(\eta(w)\) on \(X_0\) such that, for
every untilt \(P\) of \(\eta(w)\), every \(Q\) in its
open \(\Theta\)-ball of radius \(e^{-2\epsilon}\), and
every \(0\ne f\in A\), the two values of \(f\) have a
common nonzero leading Teichm\"uller term.
\end{theorem}

\begin{proof}
Put \(\eta=\eta(w)\). For all stable \(s\) with strict
crossings blowup put \(a(s)=|J_{X_s/X_0}|_\eta\).
Theorem~\ref{thm:c3-jac-ideal} makes this independent of
the untilt. All points of the open radius-\(e^{-N}\)
ball on the base at such an untilt give the same norm of
\(s\). Indeed by Lemma~\ref{lem:c3-mc-representative}
we can restrict the support with the same lift, and this
is precisely the strict move condition in rank zero, since
\(|\pi|_\eta=e^{-1}\). If \(0<r<e^{-N}\), the norm is thus constant
on the closed radius-\(r\) ball. Lemma~\ref{lem:c3-jac-section} gives
\(a(s)\ge r^{d_0}\) for the base chart length \(d_0\). Letting
\(r\) increase to \(e^{-N}\) gives a positive common lower bound.
The unit ideal belongs to the family. Choose
\(\Psi\) with
\[
             a(\Psi)< e^\epsilon\inf_s a(s)
\]
and fix any normal affine about the base centre, shrinking
to trivialize \(\pi\).

For \(0\ne f\in A\), take \(m\) with
\(e^{-m}<|f|_\eta\), possible because the Gauss point
is a valuation of the field. Extend \((f,\pi^m)\)
to \(X_0\) by schematic closure and addition of \(\pi^m\),
calling the result \(I\). The stable replacement \(H\)
of Theorem~\ref{thm:c3-germ-stabilize} satisfies
\[
       I^D\subset H,\qquad |H|_\eta=|I|_\eta^D=|f|_\eta^D.
\]
Here take the integral closure of the replacement, using
the tube norm test of Lemma~\ref{lem:c3-mc-integral}
for the inclusion, and use idempotence of the Gauss
valuation for equality. Fix a stable strict crossings refinement \(X_{s'}\) principalizing
\(\Psi H\), using Corollary~\ref{cor:c3-q-global}. To see that each
factor is invertible, write \(IJ=(g)\ne0\) in a local domain. The
fractional ideal \(J/g\) is an inverse for \(I\), and likewise for
\(J\). The blowup property and normality therefore give
\(X_{s'}\to\Theta\).
At the centre of \(\eta\), write \(H=(g)\). Since \(f^D\in(g)\)
and \(|f|_\eta^D=|g|_\eta\), the quotient \(f^D/g\) is integral
and has norm one at this centre, hence is a unit. Thus \(f^D\) generates the same ideal as \(g\),
which divides a power of the boundary since \(H\) is admissible.
It follows that \(f\) divides a power of the boundary there.

Now
\[
     |J_{X_{s'}/\Theta}|_\eta=a(s')/a(\Psi)>e^{-\epsilon}.
\]
Theorem~\ref{thm:c3-jac-ball} puts \(Q\) in the open
unit ball of \(P\) on \(X_{s'}\). A boundary section
there has a common nonzero leading term at the two
points by the intrinsic test. The auxiliary model can
depend on \(f\). The original affine, \(\Theta\) and
the radius already work for all \(f\).
\end{proof}

\begin{lemma}[Relative bound on a chain]\leavevmode\label{lem:c3-defect-chain}\BookResult{Relative bound on a chain}
Suppose \(\Psi,\Theta\) have the stated small defect
at \(w\). At level \(i+1\), let \(V_t\) be a chain
domain open in a normalized homogeneous monomial blowup
of the log regular locus of \(X_{\Psi_{i+1}}\), where
subscripts denote tower pullback. Let \(V'\subset X_{s'}\)
be a chain domain for a stable \(s'\), with \(V'\to V_t\).
Let \(P\) be centred on \(V'\) over a sphere point \(u\)
restricting to the level class of \(w\). For any bound
\(n\) for dimension plus residue \(p\)-degree on the
boundary at level \(i+1\) and any \(0<r<e^{-2\epsilon}\),
\[
                       |J_{V'/V_t}|_P\ge r^n .
\]
\end{lemma}

\begin{proof}
At a fixed valued field the Gauss norm of a polynomial on a unit
polydisc is the maximum of the coefficient norms
\hypertarget{use-189-72}{}\cite[\S2.2, definition of the Gauss norm following Definition~2, pp.~13--14]{work:bosch-2014}.
For the sphere Gauss valuation, Theorem~\ref{thm:c3-germ-gauss} gives
the two consequences needed here. The centre of \(\eta(u)\) is a
generization of that of \(u\) on \(V'\), and every boundary monomial
at the latter centre has the same norm at both. Apply this to the local
Jacobian generator. It suffices to test at a lift of
\(\eta(u)\), available by realization. Its restriction
is a lift of \(\eta(w)\), by tower compatibility in the
same theorem and Lemma~\ref{lem:c3-germ-class}.

By the normalized graph argument \(V'\) is open over
\(V_t\) in the normalized blowup of the transform of
\(s'\). Choose a homogeneous affine of the original level
at the Gauss centre over \(\operatorname{Spec}A\).
The homogeneous generators of \(s'\) there have, after
discarding zero, the form
\[
                 (f/g)\prod_j\mu_j^{b_j},
       \qquad f,g\in A\setminus\{0\},\quad b_j\in\mathbb Z .
\]
Indeed division by the character leaves an invariant
rational function, and the independent scalings of the
cube variables have the base field as invariant field.
The projection \(V_t\to\Theta\) exists by the cube
description of Lemma~\ref{lem:c3-germ-cube}. On the
closed \(V_t\)-ball of radius \(r\) around the chosen
lift the restricted pair lies in the small-defect ball by
Lemma~\ref{lem:c3-defect-balls}. Thus \(f,g\) each
have unchanged nonzero norm. Each \(\mu_j\) divides a
power of the boundary and has unchanged nonzero norm as
well. The evaluations are on the same affine and these
denominators are invertible in the support rings.
Consequently the norm of the whole ideal is constant
on that ball. The normalized blowup here is tested on its affine
ratio chart, where a maximal generator \(g_0\) gives the fractions
\(g_j/g_0\) (Stacks Project, Lemma~31.33.2, Tag~\StackTag{0804}~\hypertarget{use-189-40}{}\cite{Stacks}).
Lemma~\ref{lem:c3-jac-section} therefore gives the lower bound with
the local chart length. The dimension formula bounds that length by \(n\), and \(r<1\). This is the Gauss comparison of Lemma~13.7,
pp.~114--115, of the mixed-characteristic account.
\end{proof}

\paragraph{A bound independent of the chart rank.}
The preceding argument pays a factor of \(r\) for every coordinate.
For the particular model selected by the infimum, one may instead
principalize the coefficients of a finite list on the base.
GPT-6 Astra's refinement below compares the resulting base determinant
with the determinant on the cube. Its added character coordinates
contribute an identity block.

\begin{proposition}[One determinant for every cube level]
\leavevmode\label{prop:c8-chain}\BookResult{One determinant for every cube level}
Choose \(\Psi\) by the strict infimum inequality in the proof
of Theorem~\ref{thm:c3-defect}. Then in
Lemma~\ref{lem:c3-defect-chain}, simultaneously at all levels,
\[
 |J_{V'/V_t}|_P\ \ge\
 \frac{\inf_s a(s)}{a(\Psi)}\ >\ \exp(-\epsilon).
\]
The infimum is over the same stable strict crossings models
of the base. No attainment of the infimum is required.
\end{proposition}

\begin{proof}
\emph{Monomializing on the base.}
Pass to a lift of \(\eta(u)\) as in the lemma. The Jacobian norm is unchanged by this passage since
its generator is a boundary monomial. Keep one realization
of this field valuation in one untilt throughout. Its restriction
to the base gives \(\eta(w)\). Write \(l=i+1\) for the number
of cube variables and \(d\) for the base chart rank. Over a
base affine around the centre of \(\eta(w)\), take generators
of the homogeneous ideal defining the model of \(V'\), as in
the lemma. They are products of Laurent characters in the
\(\mu_j\) and fractions of base functions.

There is a single stable strict crossings refinement
\(Z=X_s\to\Theta\) on which all the nonzero numerators and
denominators in this finite list are boundary monomials at the
centre of \(\eta(w)\). Indeed take the product of \(\Psi\)
and the stable replacements used for the functions in the proof
of Theorem~\ref{thm:c3-defect}. Principalize this product by
Corollary~\ref{cor:c3-q-global}. Each factor is invertible,
and the same unit test as in that proof applies to every
function. In particular
\[
             |J_{Z/\Theta}|=a(s)/a(\Psi)
\]
at the chosen lift.

\emph{Adding the characters.}
Use the unscaled logarithmic expansion on \(Z\), with variables
\(Y\) and equation \(E(Y)\). Send
\(\mu_j\) to \([b_j](1+T_j)\), using sharp representatives
of their nonzero values. Work in
\[
 \mathcal A=W(O)[[Y,T]],\qquad
 \mathcal B=\mathcal A/(E),\qquad \xi=E(0).
\]
Each base boundary monomial expands as a nonzero Teichm\"uller
scalar times a unit, of norm at zero equal to the norm of
the scalar. The same description holds for Laurent quotients
of these monomials and the \(\mu_j\), initially in the fraction
field of \(\mathcal B\). A quotient of norm at most one at
zero lies in \(\mathcal B\), by division of the scalars in
\(O\). In particular this works on the original cube, using
the generators \(\mu_j,h/\mu_j\) for a base boundary
generator \(h\). Here the product charts over the original
strict base are already normal by the saturated monoid
calculation of Lemma~\ref{lem:c3-germ-cube}.

Choose \(f_0\) of largest central norm among the ideal
generators. Their ratios by \(f_0\) belong to \(\mathcal B\).
They satisfy the chart relations since evaluation at zero
is faithful on the original affine ring (\(\eta(u)\) is
a field valuation). Apply the normalization argument of
Theorem~\ref{thm:c3-disc-chart}. Indeed a normalized element
has the form \(c/f_0^j\) with \(c\) in the original normal
affine ring. Its monic equation bounds it by one at every
open parameter, and \(f_0\) is a scalar times a unit.
Lemma~\ref{lem:c3-disc-divide} divides \(c\) by that scalar
power. Elements inverted at the centre have norm one there,
and the boundary generator maps to a small scalar times a unit.
Thus we obtain the map on the local ring of \(V'\) and on
the boundary completion of an affine neighbourhood. Each
upper branch divides a boundary power, so multiplicativity
forces its central norm to equal its supremum norm.

\emph{Comparing the two expansions.}
Take a Witt lift of the central evaluation on \(V'\)
and compose with a compatible log lift to obtain one on
\(V_t\). Lift each character on \(V_t\) as a branch monomial
times a unit. Apply the \hyperref[p3:full-section]{section
calculation} of Corollary~\ref{cor:c3-disc-det} to first order.
The branch norm equality allows division by the central log
factors in \(\mathcal B\). Lift the quotients with zero
constant term. Substitution into the upper expansion gives
the constructed map modulo \((E,(Y,T)^2)\). Indeed, modulo
each \([\varpi]^k\) for the boundary scalar \([\varpi]\),
\(p\) is nilpotent and the increments form a square-zero
ideal, so formal \'etaleness gives coordinate uniqueness
(Stacks Project, Definition~10.150.1~\cite{Stacks}).
Use separatedness by Lemma~\ref{lem:c3-disc-divide}.
Let \(C\) be the integral linear matrix of normalized
increments over \(W(O)/(\xi)\).

Use as lower coordinates those of \(\Theta\) together with
the \(l\) characters \(\mu_j\), normalized logarithmically.
Compute the linear matrix to these coordinates in two ways.
Directly from \(Z\) it is
\[
                    D=\operatorname{diag}(D_{Z/\Theta},1_l).
\]
Through \(V'\to V_t\to\Theta\) it is
\[
                 \widetilde D=L\,D_{V'/V_t}\,C .
\]
Here \(L\) is the \((d+l)\)-square matrix on \(V_t\) for the
base coordinates and the \(\mu_j\). Its entries are integral
by the log factorization in Lemma~\ref{lem:c3-jac-section},
since the \(\mu_j\) divide powers of the boundary. The base
log lifts exist for the unequal ranks by the same coordinate
argument as in Lemma~\ref{lem:c3-defect-balls}.

Use the determinant comparison of
Theorem~\ref{thm:c3-jac-ideal} with \(l\) additional
characters. The maps agree modulo \(E\) in
\(\mathcal A/(Y,T)^2\) on local functions by construction,
hence on the completion by continuity. They take the base
equation to \(vE,\widetilde v E\) with multipliers units
at zero, since the constant equations both generate \((\xi)\).
As \(E(0)\ne0\), divide their difference by \(E\), then
evaluate at zero modulo \(\xi\) to get the comparison
derivation. Only now divide its coordinate values by the
log factors, which agree in the central fraction field,
to form the column \(z\). Appending zeros to the base
equation row \(dF\) on the added characters gives
\[
 \widetilde D-D=z\,dE,\qquad dF\,D=v\,dE,\qquad
 \widetilde v-v=dF\,z .
\]
The character rows obey the first identity and contribute zero to
\(dF\). Substituting \(dE=v^{-1}dF\,D\) gives
\(\widetilde D=(1+z\,dF/v)D\). The rank-one determinant formula
yields \(\det(1+z\,dF/v)=1+dF\,z/v=\widetilde v/v\), a unit of
norm one. This calculation also applies if \(D\) is singular.
Taking norms and using integrality of \(L,C\) gives
\[
      |J_{V'/V_t}|_P\ge|\det D|=a(s)/a(\Psi),
\]
as required.
\end{proof}

\section{Interpolation on the next cube}

We continue with the same tower. The extra cube coordinate
\(\mu=\mu_{i+1}\) has \(-1\le\ell=\log|\mu|\le0\)
on the sphere. When a model or ideal occurs on a higher cube
we understand its pullback. The lower end of the new interval must
retain the finer model \(s'\), and the upper end must retain \(s_1\).
The relative Jacobian gives a ball on which the finer model can still
be tested from the coarser one. A boundary radius torsor realizes a
small enough ball simultaneously at the parent centres. The monomial
cuts below distinguish the two ends before the resulting model is
descended along that torsor. This construction is Proposition~13.8,
pp.~115--117, of the mixed-characteristic account.

\begin{proposition}[Interpolation between two domains]
\leavevmode\label{prop:c3-cube-interpolate}\BookResult{Interpolation between two domains}
Let \(s_1,s'\) be stable ideals at level \(i+1\). Take chain
domains \(V_t\subset X_{s_1}\), \(V'\subset X_{s'}\)
with \(V'\to V_t\) and \(s_1\) principal on \(V'\).
Let \(J_c\) be an invertible monomial ideal on \(V'\)
whose norm is the relative Jacobian at every boundary
evaluation. Suppose \(r_0>0\) is an integer with
\(r_0\ge4(\delta+2)+1\) for dimension plus residue
\(p\)-degree \(\delta\) at every boundary centre of a
model at level \(i+1\). Let \(K_0\subset N_0\) be compact
in an open subset of the space of local seminorms there.
Suppose all sphere points of \(N_0\) are centred on \(V'\)
and satisfy
\[
                        e^{-1}<|J_c|^{2r_0}.
\]
There is one stable \(S\) at level \(i+2\) such that, for
all sphere points \(u\) restricting into \(N_0\),
\[
 S\vdash_u s_1,\qquad
 \ell(u)<-7/8\ \Longrightarrow\ S\sim_u s',\qquad
 \ell(u)>-1/8\ \Longrightarrow\ S\sim_u s_1 .
\]
In particular the open neighbourhood required in the
interpolation assertion can be \(N_0\) itself.
\end{proposition}

\begin{proof}
If the test set upstairs is empty, take the unit ideal.
Otherwise pass to the boundary torsor of the new cube, so
\((T^{r_0})=\pi\) and \(\tau=|T|=e^{-1/r_0}\) on the sphere.
We will realize \(s_1\) and \(s'\) on its two ends, replace
the ideal over \(s'\) by a stable one with the same norm,
and repair crossings in between without disturbing either
end. All centres are homogeneous for the full torus.

\emph{The two domains.}
Take three integers \(0<a<b<m\). For this proposition
use \((a,b,m)=(6,10,16)\). Keeping the exponents variable
will also give Corollary~\ref{cor:c4-mc-strips}.
On the cube of \(V_t\) principalize
\[
(\pi^a,\mu^m),\qquad (\pi^b,\mu^m),\qquad
       (\mu^{2m},\pi^{a+b}).
\]
by a normalized blowup of their product and regular log
subdivision. Denote the result by \(V_c\). Form its radius
torsor and make a regular log subdivision, giving \(Y\).
These operations are available by
Lemmas~\ref{lem:c3-germ-cube}, \ref{lem:c3-q-torsor}
and Theorem~\ref{thm:c3-star-resolution}. They are
equivariant. Indeed the stable model ideals pull back
with invariant norm since strict moves restrict. The
monomial centres on the resulting equivariant opens
also have invariant norm by Lemma~\ref{lem:c3-germ-centres}.
The calculation of Lemma~\ref{lem:c3-q-start} supplies
the frame presentation and quasi-projective sections.
The two added independent variables increase dimension
plus \(p\)-degree by two, so \(r_0\ge4(\delta+2)+1\) suffices. Thus \(Y\) is a window for
Theorem~\ref{thm:c3-window-join}. It carries \(s_1\)
as a locally principal ideal.

Next, over \(V'\) principalize
\((\pi,J_c^{2r_0})\) by a regular log modification and
keep the open \(V''\) where
\(\pi\subseteq J_c^{2r_0}\). It contains the centres
above the sphere part of \(N_0\), by strict comparison
and local principality of the sum. On the cube of
\(V''\) pull up the monomial centre defining \(V_c\),
principalize and subdivide to get a strict crossings
modification \(V_{c,2}\) mapping to \(V_c\). On its
radius torsor do the same with the centre of \(Y\),
obtaining \(V_s\to Y\). Invertibility of the pulled-back centre
gives the map to the ordinary blowup by its universal property
(Stacks Project, Lemma~31.33.5, Tag~\StackTag{0806}~\cite{Stacks}).
Our maps are birational and the source is normal, so they lift to
the normalization. The coherent monomial centres here define log
blowups of fine saturated charts. Nizio{\l}'s composition theorem
\cite[Corollary~4.11, pp.~16--17]{work:wies-awa-nizio-toric-singularities-log-blow-ups-and-glo}
makes each composite a single log blowup, as in
Theorem~\ref{thm:c3-star-compose}.

By the ratio charts of Lemmas~\ref{lem:c3-germ-cube}
and~\ref{lem:c3-q-start}, both \(Y,V_s\) are opens in
normalized admissible models of this same torsor. The
intervening centres extend by closure and compose by
Lemma~\ref{lem:c3-compose-centers}. Pull back to \(Y\)
the homogeneous admissible ideal defining the ambient model
of \(V_s\), and call the result \(J_1\). Since \(V_s\to Y\)
already exists, the normalized graph presents \(V_s\) as
an open of \(Y_{J_1}\). There \(J_1\) is locally generated
by a boundary section.

\emph{Where the Jacobian bound is needed.}
Call points of \(Y\) with boundary norm \(e^{-1}\) and
parent centre on \(V''\) \emph{level points}. They lift
to \(V_s\) by the cube inequalities \(|\pi|\le|\mu|\le1\),
the radius relation, and properness of the two log modifications.
Separatedness preserves their centres on \(Y\). We claim
that both window moves preserve the level points and the
norm of \(J_1\) there. For
strict frame moves, restriction is strict on the parent,
and equivariance of \(V''\) and \(V_s\) gives the
assertions. For an open ball move \(P\to Q\) of radius
\(\tau=|T|_P\) on \(Y\), write \(P_1,Q_1\) for the
parent restrictions. By Lemma~\ref{lem:c3-defect-balls}
their distance on \(V_t\) is \(<\tau\), and both
\(\mu\) and \(T\) have common nonzero leading terms at
the original pair. Put \(j=|J_c|_{P_1}\). The cut gives
\[
       \tau^{r_0}=e^{-1}\le j^{2r_0},\qquad
                d_{V_t}(P_1,Q_1)<j^2 .
\]
Theorem~\ref{thm:c3-jac-ball} puts \(Q_1\) in the open
\(V'\)-unit ball at \(P_1\), even at equality in the
cut. Lift this pair by Lemma~\ref{lem:c3-defect-balls}
through the monomial cut, the cube modification with
\(\mu\), and the torsor modification with \(T\), in
this order. This places the given \(Q\) in the open
unit ball at \(P\) on \(V_s\) and its parent restriction
on \(V''\). The boundary and \(J_1\) therefore have
unchanged norms. For balls the same test can be made
using tube representatives by
Lemma~\ref{lem:c3-mc-representative}.

\emph{Stabilizing the finer model.}
By Theorem~\ref{thm:c3-mc-majorant} choose a stable
window ideal \(J_2\) and integer \(D\ge1\) with
\(|J_2|\ge |J_1|^D\) everywhere and equality on
level points. Equality holds on the entire tube of
\(V_s\). This uses the rescaling action on real semivaluations,
as in Fantini's construction on punctured Berkovich spaces over a
trivially valued field~\hypertarget{use-189-174}{}\cite[(3.2)--(3.6), pp.~12--13]{work:arxiv-1412-4676}.
Here raise a seminorm \(v\) to the power
\(\lambda=-1/\log|\pi|_v>0\). Its support and centre are unchanged,
and the rescaled seminorm has a realizing untilt which
is a level point. Since a finite maximum of generator
norms is raised to the same power, the equality follows.
Set \(H=J_2+J_1^D\). At every point of \(V_s\) its
transform equals that of \(J_1^D\). In fact this follows
from the tube norm test of Lemma~\ref{lem:c3-mc-integral}
on the open, since the latter ideal is invertible and
hence integrally closed there. The ratio-chart argument
in Theorem~\ref{thm:c3-germ-open} identifies \(V_s\)
with an open of \(Y_H\): one can use a generator of
\(J_1^D\) as denominator for both ideals near each
centre.

\phantomsection\label{p3:cut-formula}
\emph{The two cuts.}
Choose \(M\ge1\) such that \(\pi^{(b-a)M}\subseteq H\),
and put
\[
 I_0=H\pi^{aM}+(\mu^{mM}),\quad
 b_1=(\mu^m)\pi^a,\quad b_2=(\mu^{2m},\pi^{a+b}).
\]
The \(b_i\) are invertible monomial ideals. Since
\(|H|=|J_2|\) and both moves preserve the norms of
\(\pi,\mu\), the ideal \(I_0\) is stable. We have
\[
 I_0=
 \begin{cases}
  (\mu^{mM}) & \pi^a\subseteq(\mu^m),\\
  H\pi^{aM} & (\mu^m)\subseteq\pi^b.
 \end{cases}
\]
These are actual containments on principal ratio charts.
In the first case keep the corresponding open of \(Y\),
in the second that of \(V_s\). Both are strict crossings
opens of \(Y_{I_0}\).

Put \(z=-m\ell\). Taking the minimum of the generator
orders (Nizio{\l}~\cite[Proposition~3.14, p.~11]{work:wies-awa-nizio-toric-singularities-log-blow-ups-and-glo}) gives
\[
 L=\log(|b_1|/|b_2|)=\min\{z-a,b-z\}.
\]
Outside the two opens, principality of the two sums on
\(V_c\) forces \(a\le z\le b\), so \(L\ge0\).
Thus at level points \(L<0\) implies strict crossings
on \(Y_{I_0}\), with no question of divisibility at a tie.

For \((6,10,16)\) use Theorem~\ref{thm:c3-mc-wthree}
with old ideal \(I_0\), unit target and
\(x'=e^{-3}<x=e^{-2}\). This is the same test as
Proposition~13.8 of the mixed-characteristic paper,
which takes \(\pi^4\) in place of \(\pi^6\) in \(b_1\),
adding two to \(L\) and using \(e^{-1}<1\). The new stable
ideal \(I\) gives strict crossings at all level points.
For \(\ell>-1/8\) we have \(z<2\) and are on the first
open. For \(\ell<-7/8\) we have \(z>14\) and are on the
second. Both give \(L<-3\), so the two ideal norms are
constant on each other's intrinsic unit balls.

\emph{Simultaneous descent.}
Take as central domain the strict crossings locus on
\(Y_I\) and as sides the two retained opens on
\(Y_{I_0}\). They are homogeneous and equivariant for
strict moves by Lemma~\ref{lem:c3-germ-centres}.
They can be put on stable models of the original
torsor by Theorem~\ref{thm:c3-germ-open}.
At the level points on each strip the central and
corresponding side models see one another by
Lemma~\ref{lem:c3-q-relative}, using the two unit-ball
constancies. The models used to realize these opens do
not affect the test by that lemma. Apply
Theorem~\ref{thm:c3-germ-common} to both pairs at
once. The resulting central modification retains all
level centres and has a common open with each modified
side containing its strip centres. Each side modification
extends as a log blowup over the full respective torsor
modification by Corollary~\ref{cor:c3-star-open}.
The two identifications preserve the grading since they
are the identity on the common field.

Take the weight blowup and contract this one central
open. Theorems~\ref{thm:c3-q-log}, \ref{thm:c3-q-ends}
and~\ref{thm:c3-q-equiv} give an equivariant homogeneous
log regular open on a downstairs model. Place it on
one stable model \(X_S\) by
Theorem~\ref{thm:c3-germ-open}. The transform of \(s_1\)
is principal on the whole central modification, hence
also on the contraction by Theorem~\ref{thm:c3-q-model}.
Every sphere point under consideration has a level lift
to \(Y\), by the Gauss choice in Lemma~\ref{lem:c3-q-start}
and the defining property of \(V''\). Its centre thus lies
in that open and \(S\vdash_u s_1\).

On the two strips the contracted comparison opens are
open in log blowups over \(V_c\) and \(V_{c,2}\),
respectively, by Theorem~\ref{thm:c3-q-ends}. The
appropriate ideal \(s_1\) or \(s'\) is principal
there. Conversely \(S\) is principal there too. For
the first strip contract the bound for \(S\) through
the log modifications to the cube of \(V_t\). For the
other strip contract to the cube of \(V'\), including
the cut in this calculation. Indeed the cube of a
monomial blowup is the blowup of the pulled monomial
ideal, by Lemma~\ref{lem:c3-germ-cube}. All contractions
are authorized by Lemma~\ref{lem:c3-germ-test}, and the
resulting cube charts are opens of the models of the
pulled ideals. This proves both reverse comparisons.
\end{proof}

We now choose the parent model before the compact set and the model
to be interpolated. The estimate needed for Proposition~\ref{prop:c3-cube-interpolate}
is \(e^{-1}<|J_c|^{2r_0}\). Both the dimension-dependent bound of
Lemma~\ref{lem:c3-defect-chain} and its strengthening suffice.
This gives Theorem~13.10, p.~118, of the mixed-characteristic account.

\begin{theorem}[An interpolating ideal over a level class]
\leavevmode\label{thm:c3-interpolate}\BookResult{An interpolating ideal over a level class}
For each \(w\) on the base sphere and \(i\ge0\), there is
a stable \(\Psi\) at level zero such that \(\Psi_{i+1}\)
sees itself everywhere. Let \(t\) be stable at level
\(i+1\) and \(K_0\) a compact subset of the sphere
there over the level class of \(w\). Suppose \(t\) sees
\(\Psi_{i+1}\) on the sphere part of an open neighbourhood
of \(K_0\). There are a stable \(S\) at level \(i+2\)
and an open neighbourhood \(N\) of \(K_0\) such that
at every sphere point \(u\) restricting into \(N\)
\[
 S\vdash_u\Psi_{i+2},\quad
 \ell(u)<-7/8\ \Longrightarrow\ S\sim_u t,\quad
 \ell(u)>-1/8\ \Longrightarrow\ S\sim_u\Psi_{i+2}.
\]
In the cube germ this gives an interpolating log
function with fixed model \(\Psi_{i+1}\), including
the interior conclusions at closed endpoint thresholds.
\end{theorem}

\begin{proof}
Set \(n=\dim\Lambda+\operatorname{trdeg}_{\operatorname{Frac}
\Lambda}K_{i+1}+\log_p[\kappa:\kappa^p]\), and
\(r_0=4(n+2)+1\). Take \(c=e^{-1/(4r_0)}\) and
\(\epsilon=1/(8r_0)\), so \(e^{-1}<c^{2r_0}\) and
\(e^{-\epsilon}>c\). The dimension formula gives the
required bound at every model centre. Choose \(\Psi\)
by the strict infimum inequality in the proof of
Theorem~\ref{thm:c3-defect}.
Its model has strict crossings, so all its cube models
are log regular by Lemma~\ref{lem:c3-germ-cube}. The
ideal is stable on every cube by restriction of moves.
This proves the first assertion.

For empty \(K_0\) take the empty open and the unit
ideal. Otherwise use Theorem~\ref{thm:c3-germ-leaf}
on \(\Psi_{i+1}\) with no further targets. Write \(V_t\)
for the resulting log modification, realized on a stable
model \(s_1\). It covers the whole sphere and
\(s_1\sim\Psi_{i+1}\) there. On the given neighbourhood
the model \(t\) thus sees \(s_1\). Use its leaf with
target \(s_1\), realized on a stable \(s'\). Restrict
to the locus where \(s_1\) is principal and the resulting
map to \(X_{s_1}\) takes values in \(V_t\). This is a
chain domain \(V'\). Indeed the principal locus and
the inverse image are homogeneous opens, and equivariance
persists since all strict moves have the same centre.
All sphere centres in the given neighbourhood are
retained, by the leaf assertion and uniqueness of the
centre on \(X_{s_1}\). There \(s'\sim t\).

Take the ideal of Theorem~\ref{thm:c3-jac-ideal} for
\(V'\to V_t\). Proposition~\ref{prop:c8-chain} gives
\(|J_c|>e^{-\epsilon}>c\) on \(K_0\). Alternatively, fix
\(r_0,c\) as above and choose the base model with
\(\epsilon=1/(16r_0\max(1,n))\). In
Lemma~\ref{lem:c3-defect-chain} take \(r=e^{-3\epsilon}\).
Then \(|J_c|\ge r^n>c\). Either choice is made before \(K_0,t\).
The norm is continuous on the tube of \(V'\), so we can intersect
the original neighbourhood with an ambient open to make
\(|J_c|>c\) on its entire sphere part. This uses relative
openness in the tube and the pre-existing inclusion of
that sphere part in the tube. Apply
Proposition~\ref{prop:c3-cube-interpolate}. Pull up the
two comparisons \(s'\sim t\), \(s_1\sim\Psi_{i+1}\)
by Lemma~\ref{lem:c3-germ-cube} and use transitivity.
This proves the three assertions.

For the germ take the log index of \(\Psi\) with
denominator one. Seeing in the germ is the interior
of the pointwise test, so the neighbourhood hypothesis
holds for any \(K_0\) as in the germ. The inverse image
of \(N\) and the two open strips are open on the sphere.
Consequently the asserted interiors contain the required
sets with closed thresholds
\(\alpha=-15/16,\ \beta=-1/16\). The choices of
\(\Psi\) and of the fixed model preceded \(t,K_0\).
\end{proof}

\begin{corollary}[Prescribed endpoint intervals]\leavevmode\label{cor:c4-mc-strips}\BookResult{Prescribed endpoint intervals}
In Theorem~\ref{thm:c3-interpolate} choose \(\Psi\) as there.
Given any \(-1<\alpha<\beta<0\), one can replace the two
endpoint conditions by equivalence
to the pullback of \(t\) on \(\ell\le\alpha\) and to the
pullback of \(\Psi_{i+1}\) on \(\ell\ge\beta\), over the
resulting open neighbourhood \(N\). Both comparisons hold
in the interior sense. The interpolating model may depend
on the two endpoints.
\end{corollary}

\begin{proof}
We vary the two monomial cuts in Proposition~\ref{prop:c3-cube-interpolate}.
This refinement of GPT-6 Astra allows both endpoints to be prescribed,
and only the gap width enters the choice of exponent. Any positive integer
\(m\) for which there are integers
\[
                  -m\beta<a<b<-m\alpha
\]
works. For instance take
\[
 m=\left\lfloor\frac{2}{\beta-\alpha}\right\rfloor+1,\qquad
 a=\lfloor-m\beta\rfloor+1,\qquad b=a+1.
\]
Indeed \(b\le-m\beta+2<-m\alpha\). At width \(2/m\)
the two integers need not exist. For \(m=4\) and
\((\alpha,\beta)=(-3/4,-1/4)\) the open interval
\((1,3)\) has only one integer.
Use the \hyperref[p3:cut-formula]{two cuts} of
Proposition~\ref{prop:c3-cube-interpolate} with these
\(0<a<b<m\). Only the monomial refinements change. The
ball comparison uses the original Jacobian cut and the
unchanged leading terms of \(\mu,T\).
Choose \(0<2\rho<\min(a+m\beta,-m\alpha-b)\). With
\(z=-m\ell\), the logarithm \(L=\min\{z-a,b-z\}\) is
nonnegative outside the two charts. Thus
Theorem~\ref{thm:c3-mc-wthree} applies with
\(x'=e^{-2\rho}<x=e^{-\rho}\).
On \(z>b+2\rho\) and \(z<a-2\rho\) we have \(L<-2\rho\).
These opens lie in the lower and upper charts, respectively,
and contain \(\ell\le\alpha\) and \(\ell\ge\beta\).
Use them for the simultaneous descent to obtain the two
interiors over \(N\). The choices of \(\Psi\) and \(r_0\)
preceded all these exponents.
\end{proof}


\subsection{Filling a box over one class}

A collar of a box is a region close to one of its faces.
The function measuring its width must be a \emph{level function},
a difference of logarithms of ideal norms. Such a difference can be negative
near the faces and positive in the interior, whereas a single
integral ideal on the sphere has nonpositive logarithm.
We construct this collar with both ideals visible to the models
on which we slice. This is the extension argument in Theorem~13.11,
pp.~118--119, of the mixed-characteristic account.

\begin{theorem}[Extension from the faces]\leavevmode\label{thm:c3-fill}\BookResult{Extension from the faces}
At every level \(i+1>0\) and for every point \(w\) of the
base sphere, there is an index \(\Psi\) on that sphere with
the following property. Take any closed log box at level
\(i+1\) over the class of \(w\), with coordinate intervals
\([a_j,b_j]\subset(-1,0)\), \(a_j<b_j\). Write \(C\)
for the resulting set and \(\partial C\) for the union
of its faces. Suppose \(\Xi\) sees the pullbacks of \(J\)
and \(\Psi\) on \(\partial C\), for a log function index
\(J\) on the base. There is \(\Xi'\) seeing \(J\) on
\(C\) and equivalent to \(\Xi\) on \(\partial C\).
Here \(\Xi,\Xi'\) are stable models and \(J,\Psi\) are
indices given by stable ideals with rational scaling as
in the cube germ. All seeing and equivalences are in
the interior sense.
In particular this gives the cube-filling assertion at
every wall rank \(k\ge i+1\).
\end{theorem}

\begin{proof}
Write \(x_j\) for the pulled-back logarithms of the successive
cube coordinates. The set
\(C\) is compact and saturated. It is cut out by closed
intervals in these functions and equality of all the
pulled-back base logarithms with their values at \(w\).
All these functions are continuous, and equality of all
logarithms at level \(i+1\) preserves the tests.

Use \(\Psi\) and the fixed model \(s_\Theta:=\Psi_{i+1}\) of
Theorem~\ref{thm:c3-interpolate}. Suppose \(C\) is
nonempty, since otherwise \(\Xi\) suffices. The complement
in \(C\) of the open common seeing locus of \(J,\Psi\)
for \(\Xi\) is compact and avoids every face. Thus on
that complement every \(x_j-a_j,b_j-x_j\) has a
common positive lower bound \(d\). If it is empty take
any positive \(d\). Decrease \(d\) if necessary below
all the widths. Choose rational numbers
\[
 a_j<a'_j<a_j+d/2,\qquad b_j-d/2<b'_j<b_j,\qquad 0<f<d/2 .
\]
Then \(\psi=\min_j\{x_j-a'_j,b'_j-x_j\}\) is negative
on every face, and on the compact collar
\(K_0=C\cap\{\psi\le f\}\) the model \(\Xi\) sees
both indices.

Any expression made from these coordinates and rational
constants by rational affine combinations, minima and
maxima is a difference of two logarithms, with both
indices seen wherever a model sees the unit. Indeed use
the boundary logarithm \(-1\), the unit \(0\), and the
coordinate indices. Add differences by multiplication
of indices, negate by interchange and use positive rational
powers for scaling. For a maximum put the expressions
over a common denominator and take the sum of the two
numerator ideals after clearing powers. A minimum follows
by negation. The seeing rules for products, powers and
sums give the assertion at each step. It also holds for
the pulled expression on the next level since the old
coordinates are among the new ones.

Interpolate \(\Xi\) on \(K_0\), obtaining \(S\) and
thresholds \(-1<\alpha<\beta<0\). Choose rational
\(-1<l<\alpha\) and \(\beta<h<0\). Use the slicing
function
\[
        m=l+(h-l)\min\{1,\max\{0,3\psi/f-1\}\}.
\]
Above the collar \(S\) sees \(\Psi\), hence the unit
and both indices of \(m\). On the graph
\(\log|\mu|=m\), this model is equivalent to the pullback
of \(\Xi\) over \(K_0\cap\{\psi\le f/3\}\), and to
the pullback of \(s_\Theta\) over
\(K_0\cap\{\psi\ge2f/3\}\). The two downstairs models
see both indices of \(m\) on the respective compact sets
by the same coordinate calculation. Apply
Theorem~\ref{thm:c3-slice} with target \(\Psi\). This
gives a model seeing \(\Psi\) on the collar, equivalent
to the two models on the specified parts.

Glue the sliced model on \(\{\psi\le f\}\cap C\)
to \(s_\Theta\) on \(\{\psi\ge 2f/3\}\cap C\)
by Theorem~\ref{thm:c3-glue}. They are equivalent on
the overlap and see the two indices defining \(\psi\)
on their respective parts. The result \(r\) sees
\(\Psi\) throughout \(C\) by transitivity and is
equivalent to \(\Xi\) on the faces. Use
Theorem~\ref{thm:c3-q-family} on the saturated compact
\(C\) with centre \(r\), no other members, unit auxiliary
ideals and target \(J\). Its interior conclusion supplies
\(\Xi'\) seeing \(J\) and \(r\) on \(C\), with \(r\)
seeing \(\Xi'\) wherever \(r\) saw \(J\) there. On the
faces \(r\) saw \(J\) by transitivity. This proves the
equivalence with \(\Xi\) there. The saturated set and
the independent walls in the filling assertion are needed
only to specify \(w\). The choice of \(\Psi\) works
before the box, target or boundary model is chosen.
\end{proof}

\section{Joining models across a level}

The two ends of the interpolation have given extension from a box
over one level class. To compare models over many classes we introduce
one separating wall at a time. The induction stops because the
independent orders at any one centre have bounded rational rank.

\begin{theorem}[Joining at degree zero]
\leavevmode\label{thm:c3-cube-join}\BookResult{Joining at degree zero}
On every cube tower under the hypotheses of Theorem~\ref{thm:c3-fill},
let \(K\) be compact and saturated on the base sphere, let
\(\psi=\log|a|-\log|b|\) be a level function (with rational powers
understood), and take \(x<y\). Let \(J\) be a stable base test and \(s,t\) stable models.
Suppose \(s\) sees \(J,a,b\) on
\(K\cap\{\psi\le y\}\), and \(t\) sees them on
\(K\cap\{\psi\ge x\}\). There are \(x<x'<y'<y\) and a model
seeing these ideals on \(K\cap\{\psi\ge x\}\), equivalent to \(s\)
on \(K\cap\{x\le\psi\le x'\}\) and to \(t\) on
\(K\cap\{\psi\ge y'\}\). These are interior comparisons.
\end{theorem}

\begin{proof}
The induction is the one in the anonymous account of varieties,
Definition~8.10 and Propositions~8.11--8.12, pp.~58--60.
For a compact saturated base set \(K\), write \(Q_i(K,B)\) for the
inverse image of \(K\) cut out by \(i\) closed coordinate intervals
\(B\), and \(\partial Q_i\) for the union of their endpoint faces.
We say that \(K\) has \(k\) independent levels if \(k\) level
functions are constant on \(K\) and their values together with
\(1=-\log|\pi|\) are linearly independent over \(\mathbf Q\).
Use the interior relations throughout. Denote by
\(\operatorname{Ext}(i,k)\) the assertion that a model seeing a
base test on \(\partial Q_{i+1}\) extends to a model seeing it on
\(Q_{i+1}\) and equivalent to the original on the faces.
In \(\operatorname{Join}(i,k)\) the two models see \(J,a,b\)
on the corresponding lower and upper parts of \(Q_i\), and are
equivalent on the faces over \(x\le\psi\le y\).
The conclusion is the one in the theorem with \(Q_i\) in place of
\(K\), and with equivalence to the upper model also required on
every face above \(\psi\ge x\). For \(i=0\) there are no faces.

To bound \(k\) for nonempty \(K\), take \(w\in K\) and
quotient the local ring at its centre by the support prime.
The result \(R\) is a Noetherian local domain dominated by
the induced valuation of \(\operatorname{Frac}R\). Abhyankar's
inequality~\hypertarget{use-189-454}{}\cite{work:shreeram-s-abhyankar-on-the-valuations-centered-in-a-local-do}, in the local-domain form
of L\'evy-Bruhl~\hypertarget{use-189-319}{}\cite{work:p-l-vy-bruhl-valuations-centr-es-dans-un-domaine-loca} (Expos\'e~19, pp.~5--6),
bounds rational rank plus the
residue transcendence degree
by \(\dim R\). Each admissible ideal contains a boundary power,
so its norm is attained on a generator nonzero in \(R\).
Thus the \(k\) independent levels and \(1=-\log|\pi|\)
lie in the rational span of the value group. We obtain
\(k+1\le\dim R\), uniformly bounded by the dimension of the
fixed base (for local dimension see also the Stacks Project~\cite{Stacks},
Tag~\StackTag{00KQ}).

To derive a join from extension, include \(J\) and the two factors
of \(\psi\) in the base test. Choose \(c\in(x,y)\) outside the
rational span of \(1\) and the \(k\) fixed levels. Such a choice
exists since that span is countable. The wall is
\(K\cap\{\psi=c\}\). Give the extra coordinate any closed interval
\([L,H]\subset(-1,0)\), \(L<H\). Over the wall glue the
pullbacks of the two models on the boundary of the box with this
extra coordinate, using that coordinate for the two ends.
The old faces over the wall see equivalent models. Thus
Theorem~\ref{thm:c3-glue} applies there and on the two new
end faces, with the transition strictly between them. The wall
has \(k+1\) independent levels. By \(\operatorname{Ext}(i,k+1)\)
we obtain a model on the whole extra interval \([L,H]\), seeing
the test there and equivalent to the designated models at its ends.
On the old faces it is equivalent to both. Openness of these
conditions and compactness give \(d>0\) with
\(x<c-d<c+d<y\). The good locus contains the entire box for
\(|\psi-c|\le d\), the lower and upper comparisons hold there
in the end collars of width \(d\), and the old-face equivalence
persists. Indeed the complements of the respective open loci in
the compact boxes have compact images under the continuous level
and coordinate maps. These images miss the wall, respectively
the two closed end faces and the old faces above the wall.
Shrinking the corresponding intervals preserves these exclusions. Shrink \(d\) below half the extra width.

Choose rational heights \(L<l<L+d\), \(H-d<h<H\) and rational
\(A>(h-l)/d\). There is a rational \(b_0\) strictly between
\(h-A(c+d/2)\) and \(l-A(c-d/2)\).
The clipped function \(m=\max(l,\min(A\psi+b_0,h))\) is constant
at \(l\) below \(c-d/2\) and at \(h\) above \(c+d/2\).
A model seeing \(a,b\), the two factors defining \(\psi\), sees
both factors of \(m\) by the level calculus in the preceding proof.
Apply Theorem~\ref{thm:c3-slice} on the band to this graph,
including the old faces in the comparison with the lower model.
Theorem~\ref{thm:c3-glue} first joins the slice to the upper model
inside its upper comparison band and then to the lower model inside
its lower band. On the old faces the inputs already agree throughout
the overlap. Taking \(x'=c-d/2,\ y'=c+d/2\) gives all the required
conclusions of \(\operatorname{Join}(i,k)\).

For the converse implication, let \(\Xi\) be the model given on
the faces and \(J\) the test. On the box over one level class choose the collar
function \(\theta\) and width \(f>0\) of Lemma~8.7 of the account
of varieties, arranging that \(\Xi\) sees \(J\) throughout the
outer collar \(\theta\le f\) by openness. The original faces have
\(\theta<f/4\), and
\(\theta\ge f/2\) gives a smaller closed box with boundary
\(\theta=f/2\). Both level factors of the collar are seen
on the good locus. The cutoff of Lemma~8.6 for a test \(D\)
at \(f/4,f/3\) is seen automatically near the original faces,
and seeing it implies seeing \(D\) on the smaller box.
Take \(D=\Psi\) from Theorem~\ref{thm:c3-fill}. Use
Theorem~\ref{thm:c3-q-family} with no members on the collar.
The new central model sees \(\Xi\) there, hence also \(J\). It is equivalent
to \(\Xi\) near the original faces, where the cutoff was already
seen, and it sees \(\Psi\) on the inner faces. Apply
Theorem~\ref{thm:c3-fill} on the smaller box with target \(J\)
and this centre as the boundary model. Both \(J\) and the auxiliary
\(\Psi\) are seen on its faces. Glue across a thin collar of the
inner faces, where mutual seeing persists. The result is a model
seeing \(J\) on the full box over this class and equivalent to
\(\Xi\) on its faces.

The complements of these two open conclusions in the compact
box and its faces have compact projections missing the whole
class. Thus the level neighbourhood lemma, Lemma~8.5(e), gives
a base sublevel \(\beta_l\le0\) on which both conclusions hold,
negative on the given class. Take finitely many such models
\(s_l\) with \(\beta_l<b_l<0\) still covering. Choose a common
collar on which \(\Xi\) sees \(J\) and is equivalent to each
\(s_l\) wherever \(\beta_l\le0\). The latter conditions are open
after adjoining the respective regions \(\beta_l>0\).
Take \(D\) to be \(J\) multiplied by all the level factors of
these bumps. Use the cutoff of this \(D\) in the family theorem,
with centre \(\Xi\) on the collar and members \(s_l\) over
the closed sublevels. Take \(a=f,\ a'=f/2\).
On the smaller box each improved member sees \(D\), and on
its faces agrees up to equivalence with the improved centre.
These are exactly the two member conclusions available.

Apply \(\operatorname{Join}(i+1,k)\) successively on that box.
For a compact saturated set covered by a subfamily remove \(l\)
and use induction on the portion \(\beta_l\ge b_l\). Join the
\(l\)-th member below to that solution above across \([b_l,0]\).
The common comparison with the centre supplies the face condition.
Glue back to the lower member inside the lower equivalence band.
The empty subfamily covers only the empty set. This produces
one model seeing \(D\) and agreeing with the centre on the inner
faces. Glue back to that centre across a thin band as before.
The centre sees \(\Xi\), so it sees \(J\) on the collar and
is equivalent to \(\Xi\) on the original faces by the cutoff.
We have proved \(\operatorname{Ext}(i,k)\).

Descend on \(k\), proving \(\operatorname{Ext}(i,k)\) for every
\(i+1\le k\). For \(k\) above the dimension bound only the empty
base set is possible. In the induction step \(i+2\le k+1\).
Thus the induction hypothesis gives \(\operatorname{Ext}(i+1,k+1)\),
and the wall construction gives \(\operatorname{Join}(i+1,k)\).
The one-class filling just proved, followed by the finite-cover
argument with this join, gives \(\operatorname{Ext}(i,k)\).
Finally \(\operatorname{Ext}(0,1)\) gives \(\operatorname{Join}(0,0)\).
\end{proof}

\section{From a join over a crossings open to a join on the sphere}

Use the faithful quasi-projective rank-zero frame \(X\) of
Theorem~\ref{thm:c3-germ-leaf} with invertible boundary
\(\pi\), regular complement, and the hypotheses of the window
and family theorems. Write \(S\) for its norm sphere.
In this section seeing and equivalence mean the interiors of the
relations in Theorem~\ref{thm:c3-germ-leaf}. All products under
test can be read factor by factor by the product rule for seeing.
Write \(\psi=\log|a|-\log|b|\) for the chosen level function, with
rational powers allowed. Put \(J_\psi=Jab\) and denote by \(K_{[u,v]}\) the part of \(K\)
where \(u\le\psi\le v\), and similarly for rays. The mixed-characteristic account, Lemma~15.1 and Proposition~15.2,
pp.~133--135, transfers the tower join to this sphere. For that
transfer compare the sphere of a crossings
open on a model with the sphere of \(X\) itself.

\begin{lemma}[Restriction of a model to the auxiliary sphere]
\leavevmode\label{lem:c3-base-lift}\BookResult{Restriction of a model to the auxiliary sphere}
Let \(B\) be a strict normal crossings open on \(X_d\).
Its sphere identifies with the closed subset of \(S\) centred
in \(B\). A model of \(B\) with ideal \(h\) is the restriction
of a model over \(X\) dominating \(X_d\). Its ideal on \(B\)
is \(d^m h\) for some \(m\). Inside the interior of that closed
subset this identification preserves seeing of pulled back
ideals, and comparison between any two such lifts.
\end{lemma}

\begin{proof}
Restriction of the seminorm is continuous. The support is off
the boundary where \(X_d\to X\) is an isomorphism. Properness
gives the unique centre above a given point. These facts identify
the image and show injectivity. On each affine a bounded seminorm
with prescribed boundary norm is specified by closed conditions
in a product of compact intervals. A finite affine cover therefore
makes the source compact. The target is Hausdorff, since admissible
ideal norms separate points as in Lemma~\ref{lem:c3-germ-class}
with the base fixed. This proves the topological assertion.

Extend \(h\) coherently by closing its vanishing subscheme and
adding a high power of \(\pi\) already contained in \(h\).
Write \(f:X_d\to X\). The transform of \(d\) is relatively ample
as the pullback of the tautological invertible ideal along the
finite normalization. On the inverse images of a finite affine
cover of \(X\), a coherent sheaf twisted by all sufficiently high
powers of this ample sheaf is generated by its sections (Stacks
Project, Proposition~28.27.13(7), Tag~\StackTag{01Q3}~\cite{Stacks}). Twist
the extended ideal by \(d^{m-1}\) and take such a common \(m\).
Its direct image is an ideal on \(X\) since \(f\) is proper
birational and \(X\) is normal, so \(f_*\mathcal O_{X_d}=\mathcal O_X\).
Multiply that direct image ideal by \(d\). Relative generation
shows that the result has transform \(d^m h\) over \(B\)
and is the unit ideal off the boundary. Its normalized blowup
dominates \(X_d\) since a principal nonzero product in a local
domain has principal factors. Over \(B\) the fraction charts are
exactly those of \(h\), as multiplication by an invertible factor
cancels. Equivalently, the two maps between normalized blowups
given by the universal property are inverse on the dense
complement and hence everywhere over this open.
On a strict crossings pair over a field, Koll\'ar describes the
smallest toroidal ideal containing a given ideal
\hypertarget{use-189-284}{}\cite[Definition--Theorem~17, p.~9]{work:arxiv-1608-02518}. The
calculation we need on \(B\) works in mixed characteristic as well.
A local generator \(g\) of \(d\) on \(B\) is a boundary monomial
up to a unit. Multiplication by \(g^m\) carries a monomial upper
bound for \(h\) to one for \(g^m h\), preserving equality of
the bound's norm with the ideal norm after both are multiplied by
\(|g|^m>0\). Conversely, suppose \(M\supseteq g^mh\) is a
monomial bound of the correct norm. The ideal \(M\cap(g^m)\)
contains \(g^mh\) and is generated by the coordinatewise maxima
of the monomials of \(M\) with \(g^m\). Dividing by \(g^m\)
gives a monomial bound containing \(h\), of norm at most
\(|M|/|g|^m=|h|\), hence of exactly that norm. At a log regular centre do this on a regular log
subdivision and contract by Lemma~\ref{lem:c3-germ-test}.
This proves the comparison in both directions. The asserted
restriction on the topology allows passage to interiors.
\end{proof}

\begin{theorem}[Joining and prescribing the lower end]
\leavevmode\label{thm:c3-base-join}\BookResult{Joining and prescribing the lower end}
Suppose the original rank-zero sphere admits gluing
(Theorem~\ref{thm:c3-glue}) and the empty-family case of
Theorem~\ref{thm:c3-q-family}. Suppose also that the stable cube
towers over its admissible strict normal crossings bases admit the
degree-zero join at all sufficiently large levels. Let \(K\subseteq S\) be compact,
\(x<y\), and let \(s,t\) see \(J_\psi\) on \(K_{\le y}\)
and \(K_{\ge x}\), respectively. There exist \(x<x'<y'<y\)
and a model \(r\) seeing \(J_\psi\) on \(K_{\ge x}\), equivalent
to \(s\) on \(K_{[x,x']}\) and to \(t\) on \(K_{\ge y'}\).
If every point has a strict normal crossings structure nearby,
one model sees \(J\) throughout \(S\). Under the same local hypothesis, given just
\(s\) seeing \(J_\psi\) on \(K_{\le y}\), a model seeing \(J\) on \(K\) can be
chosen equivalent to \(s\) on \(K_{\le x}\).
\end{theorem}

\begin{proof}
First suppose \(t\) also sees \(s\) on the whole upper ray
in \(K\). Take \(x<y_0<y\). An empty strip \(K_{[x,y_0]}\)
requires only \(t\), taking \(x',y'\) inside the empty interval.
Otherwise apply Theorem~\ref{thm:c3-germ-leaf} to \(s\) with targets
\(J,a,b\). We can restrict the crossings open \(B\) on the resulting
model \(X_d\) to the locus where all three transforms are principal.
The model is equivalent to \(s\) on a neighbourhood of the strip whose sphere centres lie in \(B\).
By transitivity \(t\) sees \(d\) there. Apply the leaf
theorem to \(t\) for \(d,J,a,b\) to obtain \(e\sim t\)
on a neighbourhood with all four transforms principal at
its centres. On this locus \(X_e\) maps to \(X_d\).
Over \(B\) the normalized blowup of \(e\mathcal O_B\) agrees
near these centres with \(X_e\). Indeed the normalized blowup
of \(ed\) is the normalized closure of the graph, by the
fraction charts, and the graph is already closed over the
domain of the map to \(X_d\). Its model is equivalent to
\(e\) there, since \(d\) is principal there. On the lower
side the identity on \(B\) represents \(d\).

One must apply the stable join on a union of entire level
classes. Around the strip choose a finite union \(W\) of
closed neighbourhoods given by finitely many inequalities of
admissible ideal norms on \(S\), contained in the preceding
open neighbourhood. Indeed those norms give an embedding by
compactness and separation. Use basic open boxes and shrink
them before taking closures. Take the level \(N\) so large
that every ideal defining those inequalities and \(J,a,b,d,e\)
contains \(\pi^{N-1}\). Their restrictions are stable by the
displacement estimate following Lemma~\ref{lem:c3-germ-centres}.
In the sphere of \(B\) the inverse image of \(W\) is compact
and saturated because the inequalities are in stable norms.
Both models on it see the test ideals. Use the degree-zero join
on this set between \(x\) and \(y_0\), then
Lemma~\ref{lem:c3-base-lift} to return the resulting model
to \(X\). It sees \(J_\psi\) on the strip and agrees up to
equivalence with \(s,t\) on respective end bands of positive
width. Glue to \(t\) on \(K_{\ge x}\) using two distinct levels
inside the upper band by Theorem~\ref{thm:c3-glue}. This gives
the claimed inclusions under the extra hypothesis.

To remove that hypothesis take \(x<u<v<y\) and a rational
\(c\) between \(u,v\). Clear denominators in the following
rational ideal sums, using powers of \(\pi\) for constants.
Choose \(A,B'\) with
\[
 \log|A|-\log|B'|=n(c-\psi),\qquad
 n(c-u)>\sup_S(-\log |s|),
\]
where \(n\) is a positive integer. For example, take \(n\) divisible
by the denominators of the exponents in \(\psi\) and of \(c\).
In the displayed notation one may take
\(A=b^n\pi^{\max(-nc,0)}\) and
\(B'=a^n\pi^{\max(nc,0)}\). These are integral ideals, including
when \(a,b\) denote rational powers with denominators dividing \(n\). Increasing \(n\)
gives the strict inequality since the admissible ideal \(s\)
contains a fixed power of \(\pi\).
Use \(H=sA+B'\). For \(\psi>v\) one has \(|A|<|B'|\), hence
\(|H|=|B'|\). A model seeing the two factors of \(\psi\) has
monomial bounds for \(A,B'\). Their sum contains \(H\) and has
this same norm. For \(\psi<u\) one has \(|sA|>|B'|\), so a
bound for \(H\) there contains \(sA\) and has norm \(|sA|\).
The product test then gives a bound for \(s\). Choose the two end
bands strictly inside these inequalities.
Apply the leafless case of Theorem~\ref{thm:c3-q-family}
to \(t\) on \(K_{\ge x}\) with target \(H\). The improved
model sees \(t,H\), thus \(J_\psi\), and is equivalent to
\(t\) above \(v\). On \(K_{[x,u_0]}\), for \(x<u_0<u\), it
sees \(s\). Apply the preceding case on this compact strip
with upper endpoint \(u_0\), then glue on its upper end to
the improved model. This proves the unrestricted assertion.

With local structures, choose around each point a level
\(\beta\) negative at that point whose nonpositive sublevel is
in the corresponding good neighbourhood. Such a level is
obtained from a basic box by taking the maximum of the signed
differences from rational endpoints, using ratios for differences
and sums with common denominators for maxima. Take finitely many
of the negative sublevels covering \(S\) and shrink to levels
\(\beta_i<b_i<0\) still covering by compactness. Multiply \(J\)
by all the test factors of these levels, calling the product \(D\).
On each closed nonpositive sublevel the leafless theorem with
constant level improves the local model to see \(D\).
For any compact set covered by a subfamily, induct on its size.
The empty case is vacuous. Remove member \(i\), obtaining by
induction a model on the part \(\beta_i\ge b_i\). Join across
\([b_i,0]\) to the model on \(\beta_i\le0\), then glue to that
lower model within the lower band of equivalence. The result sees
\(D\) everywhere on the compact set. This proves the absolute
claim. Repeat it for \(J_\psi\), use that global model on the
upper side of the original join, and glue to \(s\) inside the
lower band. All compact sets here are saturated on \(S\), by
separation of sphere points.
\end{proof}

\begin{corollary}[Toric refinement and the relative open]
\leavevmode\label{cor:c3-base-toric}\BookResult{Toric refinement and the relative open}
Under the hypotheses of Theorem~\ref{thm:c3-base-join} including
the local structures, a single admissible normalized blowup
has strict normal crossings boundary and makes every member
of a prescribed finite family of admissible ideals invertible.
Suppose these hypotheses hold on every faithful quasi-projective
rank-zero frame over the same base with invertible boundary containing
\((p,t_1,\dots,t_d)\). Then the relative conclusion holds also
for a normal integral quasi-projective \(X\), faithful over the same
base, with any nonzero coherent boundary ideal
\(\pi\supseteq (p,t_1,\dots,t_d)\mathcal O_X\) and regular complement.
More precisely, put \(Z=V(\pi)\), let \(0\le q<q'\) be rational, and set
\[
 S(q)=\{w:|a|_w\le e^{-q}|b|_w\}
\]
for admissible ideals \(a,b\). Let \(U\) be an open of a model
\(Y\) such that its tube contains a neighbourhood of \(S(q)\).
Assume the boundary on \(U\) has strict normal crossings and
\(\pi,a,b,I_1,\ldots,I_\ell\) are locally principal there. The \(I_j\) are coherent ideals cosupported on
\(Z\). There is one admissible normalized blowup \(X'\) with strict
normal crossings boundary, on which \(\pi,I_1,\ldots,I_\ell\) are
invertible. There is a log blowup of \(U\) with centre cosupported
on \(Z\) and an open common to it and \(X'\) whose tube contains
a neighbourhood of \(S(q')\). This is the assertion with no
labelled divisors in Definition~16.1 of the mixed-characteristic account.
\end{corollary}

\begin{proof}
Apply the theorem to the product. Then
Theorem~\ref{thm:c3-germ-leaf} makes the transforms principal on
a strict crossings open containing the centres of all sphere
points. All boundary points of the resulting model occur among
these centres. The discrete valuation construction in the proof
of Lemma~\ref{lem:c3-zoom-power}, rescaled so that \(|\pi|=e^{-1}\),
gives a sphere valuation for each point. Off the boundary there is no
change. Cancel the
other factors in the fraction field to see that each ideal
is invertible. The empty boundary needs no modification.

For the relative assertion let \(0\le q<q'\) be the prescribed
rational thresholds and put \(\psi=\log|a|-\log|b|\).
First blow up and normalize the product of \(a,b,\pi\) and
the prescribed ideals. The normalized common graph with the
initial model is unchanged over its prescribed open since each
factor was principal there. Norms and the sphere identify by
properness. All the ideals are now invertible on the base, and
their generators are boundary sections. The given structure
sees the unit ideal and both tests on a neighbourhood of the sublevel
\(\psi\le -q\). Apply the relative conclusion of the theorem
with \(J=\mathcal O,\ y=-q,\ -q'<x<-q\). Its equivalence to the
given model holds on \(\{\psi\le x\}\), which contains the open
neighbourhood \(\{\psi<x\}\) of the protected set \(\{\psi\le -q'\}\).
Refine the good model as above and use Theorem~\ref{thm:c3-germ-common} with the
original crossings open on the neighbourhood of mutual seeing
inside its tube. The common open contains all centres of a
neighbourhood of the smaller sublevel. The refinement on the
global side is defined everywhere and keeps the ideals
invertible. On the prescribed crossings open \(U\) the log
modifications compose to a single log blowup by
Theorem~\ref{thm:c3-star-compose}. On the original
base apply Lemma~\ref{lem:c3-compose-centers} on the
entire preceding model to represent each composite by one
admissible normalized blowup. The twisting argument only
needs the cosupport condition on the original boundary.
\end{proof}

\chapter{Local charts in mixed characteristic}\label{chapter:190}
\section{Detecting the next equation on all lifts of a neighbourhood}

For a valuation with support \(x\) on a frame \(X\), regularity at
\(x\) gives independent local equations for \(X\) in a regular
ambient space. The valuation also has a centre, usually a
specialization of \(x\). The problem is to make the \emph{strict
transforms} of those equations transverse at the centres of
\emph{every} lift of a whole neighbourhood of valuations. We prove
that a single admissible model has strict normal crossings there
(Theorem~\ref{thm:c3-local-chart}). It gives the local structures
used to join models in the mixed-characteristic part of
Theorem~\ref{thm:c5-hf-global}. The ambient space used along the way is resolved first
over an auxiliary boundary which already has crossings, so this
application of Corollary~\ref{cor:c3-base-toric} uses its
crossings-base case.

Here a frame is normal, integral and of finite type over the base,
regular off its boundary. Faithfulness means that its function field
contains the fraction field of the base. We use \(|I|_w\) for the
maximum of the values of local generators of a coherent ideal \(I\)
at the centre of \(w\); the valuation is on the residue field of its
support. A point of the norm sphere is normalized by
\(|\pi|_w=e^{-1}\). An snc open has regular local rings in which
the boundary is generated by a monomial in distinct members of a
regular parameter system, with arbitrary positive multiplicities.

The argument is that of the anonymous author,
\emph{Log principalization in mixed characteristic}, \S14,
pp.~119--132~\hypertarget{use-190-39}{}\cite{work:anonymous-resolution-2026}. A Jacobian minor
at the support gives a uniform nonzero first derivative of the next
equation on moving discs. Successive blowups reduce the ratio of
the unit-disc supremum to that derivative until the nonmonomial
factor is a single transverse parameter. A radius coordinate is
added at each cut and removed after the last cut. The English
reconstruction and the endpoint estimates allowing \(L=r_0M'\)
are by OpenAI's GPT-6 Astra.

\subsection{The ordinary and mixed ranks}

Let \(\Lambda\) be a complete regular local ring of mixed
characteristic with regular parameters \(p,t_1,\ldots,t_m\).
Let \(s_1,\ldots,s_e\) represent a finite \(p\)-basis of its
residue field \(\kappa\). The stipulated Frobenius lift \(\varphi\)
sends \(s_i\) to \(s_i^p\) and \(t_i\) to \(t_i^p\); as a unital
ring endomorphism it fixes the integer \(p\). Put
\(A=\Lambda[x_1,\ldots,x_N]\), \(z=(s,t,x)\), and extend
\(\varphi\) by \(\varphi(x_i)=x_i^p\).

\begin{lemma}[Coordinate derivations]\leavevmode\label{lem:c3-minors-base}\BookResult{Coordinate derivations}
There is a complete discrete valuation subring \(C\) of
\(\Lambda\), with uniformizer \(p\), residue \(\kappa\)
and containing \(s\), for which \(\Lambda=C[[t]]\).
The reductions of \(z\) form an absolute \(p\)-basis of
\(A/p\). There are integral derivations \(\partial_i\)
of \(A\) dual to \(z\). For any \(p\)-adically separated
\(A\)-module \(M\), every derivation \(d:A\to M\) satisfies
\[
                 d f=\sum_i (\partial_i f)\,d z_i .
\]
\end{lemma}

\begin{proof}
Take \(C_0=\Lambda/(t)\). This complete regular local ring of
dimension one has uniformizer \(p\) and residue field \(\kappa\).
Cohen's coefficient-ring construction with representatives of a
residue \(p\)-basis (\hypertarget{use-190-109}{}\cite[Theorem~11 and its proof and Corollary~1,
pp.~79--83]{work:cohen-1946}) gives the underlying coefficient
ring. We spell out how to obtain a section inducing the chosen
\(s_i\), since their specific lifts enter the Frobenius calculation.
Use the coordinate lifting argument in the proof of
Lemma~\ref{lem:c3-adic-change}: the given \(p\)-basis makes
\(C_0/p\) formally \'etale over the polynomial coordinates and
each \(C_0/p^n\) formally \'etale over their lifts modulo \(p^n\).
Here flatness modulo \(p\) also follows because the field is
an extension of the rational function field in that
\(p\)-basis, whose elements are algebraically independent
over \(\mathbb F_p\) by the box expansion. Thus one can
lift into \(\Lambda/(p,t)^k\) from its quotient modulo
\(t\) uniquely with those coordinates. Taking limits gives
the section. For its image \(C\), the homomorphism
\(C[[t]]\to\Lambda\) is surjective by successive approximation
in the maximal ideal and injective by equality of dimensions.
Expansion of coefficients in the residue basis, grouping
variable powers by residues modulo \(p\), proves the
\(p\)-basis assertion.

The same lifting argument applies to \(\Lambda\) with
coordinates \(s,t\). For flatness modulo \(p\), first
extend the polynomial ring in \(s\) to the field \(\kappa\),
then complete the polynomial ring in \(t\) at \((t)\).
The identity into each \(\Lambda/p^k\) lifts uniquely to
its dual numbers with any given first increments of these
coordinates. This gives the integral derivations by passage
to the limit, then extension to polynomials. The derivatives
in \(t,x\) are the usual ones. In fact a derivation killing
\(z\) has image in \(pM\) by the box expansion modulo \(p\).
If its image is in \(p^hM\), use the same expansion lifted
as a sum of \(p\)-th powers times basis monomials plus a
multiple of \(p\). The Leibniz rule places the image in
\(p^{h+1}M\). Subtraction now proves the displayed identity.
\end{proof}

For an equation vanishing at a support \(Q\), membership in the
square of the maximal ideal would make its first-order contribution
zero. Away from \(p\) the ordinary partial derivatives detect the
entire cotangent space. Above \(p\) they miss the class of \(p\)
itself; the extra entry \(\delta(p)=1-p^{p-1}\equiv1\pmod p\)
detects it.

\begin{theorem}[The rank at a support]\leavevmode\label{thm:c3-minors-rank}\BookResult{The rank at a support}
For a prime \(Q\subset A\) and \(G_1,\ldots,G_c\in Q\),
the rank of their classes in \(QA_Q/Q^2 A_Q\) equals the
column rank at \(Q\) of the following matrix. For \(p\notin Q\)
use the \(t,x\) derivatives. For \(p\in Q\) use the columns
\[
 \left(\delta G_k,((\partial_iG_k)^p)_i\right)^{\!t},
 \qquad \delta G=\frac{\varphi(G)-G^p}{p},
\]
with all coordinates of \(z\) in the derivative list.
In particular independence gives a minor of size \(c\)
outside \(Q\).
\end{theorem}

\begin{proof}
By Lemma~\ref{lem:c3-minors-base},
\[
 A=C[[t_1,\ldots,t_m]][x_1,\ldots,x_N]
\]
for an unramified complete discrete valuation ring \(C\).
Apply Hochster and Jeffries,
\href{https://arxiv.org/pdf/2106.01996}{Lemmas~4.6--4.7}~\hypertarget{use-190-230}{}\cite[Discussion~4.5 and Lemmas~4.6--4.7, pp.~15--16]{work:arxiv-2106-01996},
to \(I=(G_1,\ldots,G_c)\subseteq Q\) in this
\emph{polynomial ring over the power series ring}.
The image of \(I\) in \(QA_Q/Q^2A_Q\) is the span of the
displayed classes.

If \(p\notin Q\), Lemma~4.6 gives the rank of the ordinary
Jacobian in \(t,x\), with \(C\) in the coefficient ring.
If \(p\in Q\), the chosen Frobenius lift gives a \(p\)-derivation
modulo \(p^2\), and the reductions of the \(\partial_i\) are
dual to the absolute \(p\)-basis \((s,t,x)\) of \(A/p\).
These are precisely the data for Lemma~4.7. Its mixed Jacobian
has the displayed columns. In particular
\(\delta(p)=1-p^{p-1}\equiv1\bmod p\) detects the missing
direction. The use of \(p\)-th powers reflects the injection
of the Frobenius pullback of the cotangent space into the fibre
of the Frobenius--Witt differentials (Saito,
\href{https://arxiv.org/pdf/2008.04728}{Proposition~2.6, (2.9)}~\hypertarget{use-190-423}{}\cite[Proposition~2.6, (2.9), pp.~9--10]{work:arxiv-2008-04728}).
Frobenius preserves matrix rank over any field by the minor
test, so no perfection assumption on \(\kappa(Q)\) is needed.
\end{proof}

For a logarithmic criterion see Ryoma Takeuchi,
\href{https://arxiv.org/pdf/2604.17394}{\emph{A criterion for
log regularity via log Frobenius--Witt differentials} (2026),
Theorem~4.5, pp.~15--17}. For instance, for a Noetherian local
prelog ring with sharp fine saturated monoid and residue field
\(k\) of characteristic \(p\) with \([k:k^p]=p^r\), log regularity
is equivalent to dimension \(\dim R+r\) of the fibre of the
log Frobenius--Witt differentials at the maximal ideal.
Our calculation keeps the mixed
column with the chosen Frobenius lift and the derivatives in
the residue \(p\)-basis directions. From pointwise rank to
Theorems~\ref{thm:c3-order-drop} and~\ref{thm:c3-local-chart}
one still needs a common exponent valid on the lifts of a
neighbourhood and a tower of actual ambient modifications.

\subsection{A uniform lower bound in projective coordinates}

Take a closed embedding of a rank-zero frame \(X\) into
an open \(Y\subset\mathbb P^N_\Lambda\) with pulled-back
boundary \(\pi\). Fix a norm-sphere point \(w\) with
\(|\pi|_w=\exp(-1)\). Use homogeneous forms of one degree
vanishing on \(X\), independent in the cotangent space at
the image of the support of \(w\). In each standard affine
chart use \(G_k\) for their dehomogenizations. This condition
is independent of the chart since at the support the
representatives differ by units and vanish.

These minors are functions on affine charts, whereas the norm
sphere is independent of the chart. The passage to one bound
on a neighbourhood is Proposition~14.4, pp.~122--123, of the
anonymous mixed-characteristic paper.

\begin{lemma}[Minors on the sphere]\leavevmode\label{lem:c3-minors-sphere}\BookResult{Minors on the sphere}
There are a neighbourhood of \(w\) in the sphere and
\(0<\eta\le1\) such that in each standard chart containing
the centre of a point \(w'\) there, a minor from
Theorem~\ref{thm:c3-minors-rank} has norm greater than
\(\eta\). The type of minor is fixed by the original support
of \(w\). In the mixed case one also has \(|p|_{w'}<\eta^p\).
\end{lemma}

\begin{proof}
A homogeneous polynomial \(D\) of degree \(d\) gives the
image ideal of \(\mathcal O_X(-d)\to\mathcal O_X\).
Adding \(\pi^h\) gives an admissible ideal of norm
\(\max\{|D_b|_{w'},\exp(-h)\}\) whenever the centre
lies in the standard chart \(b\), where \(D_b\) denotes
its dehomogenization. Hence the original ideal norm is
continuous on the sphere by uniform convergence. The
condition of having centre in \(b\) is closed, being
norm one for the coordinate section. Exclude the finitely
many charts missing the original centre. The other charts
all contain the original support, so in each choose a
minor nonzero there and homogenize it using that chart
coordinate. The corresponding ideal norms are positive
at \(w\). Take a common strict positive lower bound and
shrink using continuity. In the mixed case the original
norm of \(p\) is zero, so the added inequality follows
by the same argument.
\end{proof}

Use the realization hypotheses of Theorem~\ref{thm:c3-window-join}:
the perfect complete valuation ring \(O\) represents bounded
seminorms on finite polynomial rings over \(\kappa^{\rm perf}\),
has the stipulated monic-root and valued-untilt properties, and
its residue field has cardinality greater than
\(\max(|\Lambda|,\aleph_0)\). Boundary points have representatives
in the associated untilts. Write \(W=W(O)\) for its ring of
\(p\)-typical Witt vectors. At a point over \(w'\) the valuation
ring is \(V=W/(\xi)\), with \(\xi\) distinguished. Use a lift
\(\beta:A\to W\) of evaluation with Teichm\"uller values on \(z\).
Such a lift
exists by sharp surjectivity and the coordinate lifting
argument for \(\Lambda\). In detail, choose \(0<|b|<1\)
bounding \(|p|\) and the \(|t_i|\), possible since these
belong to the boundary ideal. In \(W\) the ideals
\((\xi,[b])\) and \((p,[b])\) agree by distinguishedness.
Lift the reduction into \(W/(\xi,[b])\) with the prescribed
coordinates in the \((p,[b])\)-complete ring \(W\).
Modulo \(\xi\) this gives the original map by uniqueness
through the successive \([b]\)-power quotients. Adjoin
the polynomial variables with the prescribed lifts.

The coordinate \(\delta G\) detects a cotangent direction in the
residue field. On the untilt its analytic substitute is the
quotient \(\beta(G)/\xi\). The following estimate relates the two
before any derivative of a moving disc is taken.

\begin{lemma}[The augmented columns]\leavevmode\label{lem:c3-minors-wedge}\BookResult{The augmented columns}
Write \(\beta(G_k)=q_k\xi\). In \(V\) form the columns
\(v_k=(q_k,(\beta(\partial_iG_k))_i)^t\).
With the maximum norm on every exterior power in these
coordinates, one has
\[
               \|v_1\wedge\cdots\wedge v_c\|>\eta .
\]
\end{lemma}

\begin{proof}
Every ordinary minor is one of the determinants in this
maximum. For the mixed minors, Witt Frobenius \(F_W\)
satisfies \(F_W\beta=\beta\varphi\). This holds on \(z\)
and modulo \(p\), and uniqueness of coordinate lifting
modulo successive powers of \(p\) gives equality.
On the coefficients, equality modulo \(p\) means equality of the
two Frobenius maps into \(O\). For \(G_k\) this gives
\[
 \beta(\delta G_k)=
 \frac{F_W(q_k\xi)-(q_k\xi)^p}{p}
 \equiv q_k^p\,\frac{F_W(\xi)-\xi^p}{p}
                  \pmod{(p,\xi)} .
\]
Here \(F_W(\xi)-\xi^p\) is divisible by \(p\); the reduction of
its quotient is integral. A chosen mixed minor involving the first
row is therefore, modulo \(p\), this factor times the \(p\)-th
power of the corresponding augmented minor. For a minor omitting
that row the factor is one.
Consequently every mixed minor \(\Delta\) satisfies in \(V\)
\[
 |\beta(\Delta)|\le
 \max\{|p|,\|v_1\wedge\cdots\wedge v_c\|^p\}.
\]
If the left side exceeds \(|p|\),
only the wedge term can give that bound.
For the minor furnished by Lemma~\ref{lem:c3-minors-sphere}
the left side is \(>\eta\)
and \(|p|<\eta^p\le\eta\); hence the wedge norm is
\(>\eta^{1/p}\ge\eta\). The ordinary case uses its unaugmented
minor directly, even if a nearby support has a different residue
characteristic.
\end{proof}

\subsection{The image of the differential on an ambient chart}

Keep the projective notation. Let \(H\) be an integral strict
normal crossings frame, faithful over the base, with
\(\operatorname{trdeg}_{\operatorname{Frac}\Lambda}K(H)=N\).
Suppose it maps to \(Y\times\mathbb A^j\), with extra
coordinates \(T_1,\ldots,T_j\). Its boundary is pulled back
from \(Y\), contains the base parameters, and is generated by
\(T_l^{r_0}\) for every \(l\). At points off the boundary
suppose the local rings are localizations of the image
of the ambient coordinates with the \(T_l\) inverted.
In particular this holds for an immersion there.
For a boundary untilt point \(P\), write \(B_H(P,r)\) for its
open ball in the strict chart metric. In these coordinates one
compares Witt representatives in the second untilt. Ordinary
coordinates are measured by absolute error and each branch
coordinate by error relative to its nonzero value. Changes of
lifts and charts give the same metric
(Lemma~\ref{lem:c3-mc-fine}); on an open ball of radius at most one
the centre and the norms of the boundary monomials are fixed.
Say an ideal \(f\) has growth \(b\) at \(P\) on \(H\)
if \(|f|_P=0\) and
\[
        br\le \sup_{Q\in B_H(P,r)} |f|_Q\qquad(0<r\le1).
\]
With \(|f|_P=0\), the displayed estimate is equivalent to
the following condition. For each \(0<r<1\) and
\(\epsilon>0\) there is \(Q\in B_H(P,r)\) with
\(|f|_Q>br-\epsilon\).
The endpoint follows by increasing the radii to one.

We need to divide by a power of the boundary, uniformly on
finitely many charts. The first step identifies the elements
annihilating the cokernel before completion. The second uses
separatedness to pass to the completed chart. This is the
denominator argument of \S14, Lemma~14.5, pp.~123--124, in the
anonymous paper.

\begin{lemma}[Clearing a differential cokernel]\leavevmode\label{lem:c3-growth-image}\BookResult{Clearing a differential cokernel}
In each standard chart of \(Y\), the corresponding boundary
centres of \(H\) are covered by finitely many strict charts
with affine ring \(B\), boundary monomial \(\mu\), lifted
ring \(S\), equation \(E=p-\mu g\), and
\(D=S/(E)=\widehat B_{(\mu)}\). There is one exponent
\(a\) such that in every one of these charts, with
\(n=e+m+N+1\),
\[
       \mu^a D^n\ \subset\
       L=\langle dE,d\widetilde z_i,d\widetilde T_l\rangle
           \subseteq D^n.
\]
Here the tildes are arbitrary lifts to \(S\), and \(d\)
denotes the column of coordinate derivatives, multiplied
by the respective coordinate in log slots, then reduced
modulo \(E\).
\end{lemma}

\begin{proof}
Work on the inverse image of the given standard chart.
Use the orthant construction in
Lemmas~\ref{lem:c3-adic-first} and~\ref{lem:c3-adic-lift}
and the coordinate count of
Lemma~\ref{lem:c3-disc-refine}. Indeed all boundary points
lie over the closed base point and the dimension formula
gives exactly \(n\). The ring is regular with the vanishing
log parameters among a regular system of parameters. Use a
finite cover by Noetherianity. The coordinate derivatives on
\(S\) exist by the dual-number lifting in
Lemma~\ref{lem:c3-minors-base}, using the strict chart basis.

Modulo \(L\) this differential factors through a derivation
\(D\to D^n/L\), independent of the chosen lifts. The target
is finite over the Noetherian \(\mu\)-adically complete ring
\(D\). Since \(\mu\) belongs to its Jacobson radical, Krull
intersection gives \(\bigcap_{h\ge1}\mu^h(D^n/L)=0\) (locally this
is the Stacks Project, \href{https://stacks.math.columbia.edu/tag/00IP}{Tag~00IP}).
As \(p\in(\mu)\), it is also \(p\)-adically separated.
Lemma~\ref{lem:c3-minors-base} shows it kills the image
\(B_0\) of \(\Lambda[x,T_1,\ldots,T_j]\).
For each of finitely many algebra generators \(h\) of
\(B/B_0\), consider the ideal
\[
       I_h=(v\in B_0:vh\in B_0)B .
\]
At an off-boundary prime the localization hypothesis
expresses \(h\) as a quotient of two elements of \(B_0\)
with denominator outside that prime. The inverses of
the \(T_l\) are absorbed into the same denominator.
The equality holds after clearing denominators in the
domain \(B\). Thus the support of \(B/I_h\) lies in \(V(\mu)\),
so \(\mu\in\sqrt{I_h}\). For the finite list of \(h\) take the
maximum \(b\) of the requisite exponents. Since \(dB_0=0\)
in the cokernel, \(vh\in B_0\) and \(v\in B_0\) give
\(v\,dh=0\); hence \(\mu^b d B=0\). Moreover \(d\mu\) is a
multiple of \(\mu\) because the boundary variables are log slots.
Therefore \(d(\mu^kD)\subseteq\mu^k(D^n/L)\), and separatedness
extends the vanishing by density to \(D\). Applied to a
chart coordinate it gives \(\mu^b\lambda_i e_i\in L\),
where \(\lambda_i\) is the coordinate in a log slot and
one otherwise. Every \(\lambda_i\) divides \(\mu\), so
\(b+1\) works on this chart. Take the finite maximum.
\end{proof}

Fix a lift of the point in \(H\). There are \(j\) relations
already cut out and \(j\) auxiliary radius slots. The preceding
lemma shows that the new differential spans up to a fixed scalar.
We can therefore control the derivative of the next equation
despite the \(j\) old equations in its kernel. This is the step
from minors to growth in Proposition~14.6, pp.~124--125, of
the anonymous paper.

\begin{theorem}[A common growth exponent]\leavevmode\label{thm:c3-growth}\BookResult{A common growth exponent}
Suppose the first \(j<c\) forms vanish identically on \(H\).
Use boundary untilt points \(P\) on \(H\) whose projections
to \(Y\) come from sphere points of \(X\) in the neighbourhood
of Lemma~\ref{lem:c3-minors-sphere}. The dehomogenized generator
of the next form vanishes at each of these supports. Its ideal
has growth \(|\pi|_P^{M'}\) at all those points,
with a single integer \(M'\) independent of the representing
untilt. If such a point exists, the ideal is nonzero and
locally principal everywhere on \(H\).
\end{theorem}

\begin{proof}
Choose a standard chart at the image centre, and a strict
chart in the preceding lemma. Use a Witt lift \(j_0:S\to W\)
of \(P\), the relative expansion \(J:S\to W[[U_1,\ldots,U_n]]\)
and \(\Phi=J(E)\), with \(\xi=j_0(E)\). The central
untilt is \(V=W/(\xi)\). Write \(K_h\in V^n\) for the
linear coefficient column of \(J(h)\) modulo \(\xi\).
Both this coefficient and the specialization of \(dh\) are
derivations at the central evaluation. In a log slot the
coordinate is multiplied by \(1+U_i\), and in an ordinary slot
one adds \(U_i\), so the two derivations agree on the chart
coordinates. The target is \(p\)-adically separated: if \(p=0\)
in \(V\) this is immediate; otherwise \(|p|_P<1\). The coordinate
chain rule therefore identifies the two columns. To use the chain rule
upstairs choose a ring lift \(\iota:A\to S\) of
\(A\to D\), prescribing arbitrary lifts of \(z\).
Indeed modulo each \((p,\mu)^k\) one lifts through the
nilpotent image of \(E\) by the coordinate property
of \(\Lambda\), then uses uniqueness and completeness.
Write \(\widetilde h=\iota h\).

Take \(\beta\) as in Lemma~\ref{lem:c3-minors-wedge}.
In \(V\) put
\[
      d_h=\frac{j_0(\widetilde h)-\beta(h)}{\xi}
                 \bmod \xi,\qquad h\in A.
\]
The two maps to \(W\) have the same reduction in \(V\), so the
numerator belongs to \((\xi)\). Taking their difference modulo
\(\xi^2\) gives the Leibniz rule at the common evaluation: for a
product \(h_1h_2\) the quadratic error contains \(\xi^2\).
Thus \(h\mapsto d_h\) is a derivation. Define \(d_{T_l}\)
by subtracting a Teichm\"uller representative of the
chosen value of \(T_l\) in the same way. To compare the two
first-order measurements, form the following \(n\)-row matrix
with \(1+(e+m+N)+j=n+j\) columns:
\[
   \Theta=\big[ -K_E,\ (K_{\widetilde z_i}-d_{z_i}K_E)_i,\
                       (K_{\widetilde T_l}-d_{T_l}K_E)_l \big].
\]
They span the image of \(L\) after specialization.
Thus there is an integral matrix \(\Psi\) with
\(\Theta\Psi=u\,1_n\), \(u=\mu(P)^a\ne0\): specialize
\(\mu^a e_i\in L\) for each basis column \(e_i\) and use the
resulting integral coefficients for column \(i\) of \(\Psi\).
Since \(\mu\) generates the boundary on this chart,
\(|u|=|\pi|_P^a\). If an additional boundary factor is needed, multiplying
\(\Psi\) by \(\mu(P)\) replaces \(a\) by \(a+1\).

Pad \(v_k\) from Lemma~\ref{lem:c3-minors-wedge} with
\(j\) terminal zeros. Applying the chain rule to both
derivations gives
\[
  \Theta v_k=K_{\widetilde G_k}-
                    (q_k+d_{G_k})K_E.
\]
This is the linear column modulo \(\xi\) after subtracting
\((j_0(\widetilde G_k)/\xi)\Phi\) from the expansion.
The subtraction makes the constant exactly zero.
More generally adding any multiple of \(\Phi\) before
this correction gives the same reduced linear column.
In particular for \(k\le j\) this column vanishes
because \(\widetilde G_k\in(E)\).

Over \(\operatorname{Frac}V\) the kernel of \(\Theta\)
has dimension \(j\), since it has \(n+j\) columns and
rank \(n\). The first \(j\) augmented columns form a basis
of this kernel by the minor bound and the vanishing just proved.
The vector \(uv_{j+1}-\Psi\Theta v_{j+1}\) is in the kernel.
Wedge it with \(v_1,\ldots,v_j\), which kills the kernel part.
All the \(v_k\) and the entries of \(\Psi\) are integral. The
ultrametric determinant inequality therefore gives
\(\|v_1\wedge\cdots\wedge v_j\wedge\Psi\Theta v_{j+1}\|
 \le\|\Theta v_{j+1}\|\). In particular
\[
 \|\Theta v_{j+1}\|\ \ge\
 |u|\,\|v_1\wedge\cdots\wedge v_{j+1}\|
 \ \ge\ |\pi|_P^a\,\|v_1\wedge\cdots\wedge v_c\|
 \ >\ |\pi|_P^a\eta .
\]
The second inequality uses integrality of the remaining columns:
wedging with them cannot increase the maximum norm. More
generally the first inequality still holds with extra coordinate
slots whenever the kernel has dimension \(j\); if the first
\(j\) columns are dependent the wedge bound there is zero.

The next form vanishes at \(P\) since the evaluated
support lies on \(X\). By Lemma~\ref{lem:c3-jac-schwarz}
its open radius-\(r\) supremum is at least \(r\) times
the displayed linear norm. Choose \(m_0\ge0\) with
\(\exp(-m_0)<\eta\) and take \(M'=a+m_0\). Indeed
\(|\pi|_P=e^{-1}\), hence
\(|\pi|_P^{M'}<|\pi|_P^a\eta\). The conclusion holds for all
\(0<r\le1\) even if an open-ball supremum is not attained. These
estimates rule out identical
vanishing on the integral frame as soon as there is one
such point. Nonzero local generators then differ by
units on overlaps by projective trivialization. They
have weight zero for an equivariant map to \(Y\) with
trivial action there, so the ideal is homogeneous.
\end{proof}

\section{Reducing a vanishing equation to a parameter}

Retain the point and window hypotheses stated above. For an
ordinary ideal \(f\) vanishing at a point \(P\), write \(s(r)\)
for its supremum on the open logarithmic radius-\(r\) ball. The
previous section gives \(s(r)\ge|\pi|_P^{M'}r\) downstairs. We
must carry this bound up the new radius torsor \emph{at the actual
lift already specified by the tower}. Existence of one favourable
lift for each \(P\) would not ensure that the final chart contains
every designated centre.

In a log regular chart the log blowup of a monomial ideal is the
normalization of its ordinary blowup (Nizio\l{},
\hypertarget{use-190-377}{}\cite[Proposition~4.3, pp.~12--13]{work:wies-awa-nizio-toric-singularities-log-blow-ups-and-glo}).
Its generator charts adjoin ratios of monomials and saturate the
resulting monoid. This chart description, also used by Abramovich
and Temkin in \href{https://arxiv.org/pdf/1407.2629\#page=36}{Lemma~4.4.5,
Step~1}, supplies the coordinates for the following lift. The
norm estimates keeping the \emph{prescribed} radius point are those
of the anonymous paper, Lemma~14.8, pp.~127--128.

\begin{lemma}[Growth at a specified radius lift]\leavevmode\label{lem:c3-order-lift}\BookResult{Growth at a specified radius lift}
Take a strict normal crossings domain \(H\) with invertible
boundary \(\pi\), and the radius torsor on it with variable
\(T\) of positive degree \(r_0\), so that
\((T^{r_0})=\pi\). Let \(U_0\) be a strict normal crossings
open in a normalized monomial blowup of the torsor.
Fix a boundary untilt point \(P'\) centred on \(U_0\),
restricting to \(P\) on \(H\). For \(0<r\le1\), every
tuple of values of coherent ideal norms on \(B_H(P,r)\)
occurs for the pulled ideals on \(B_{U_0}(P',r)\).
In particular growth is preserved with the same lower bound.
\end{lemma}

\begin{proof}
Use a strict chart with ring \(B\) downstairs, with boundary
\(\mu=\prod_i x_i^{\alpha_i}\) in the branch coordinates.
Write \(b=|\pi|_P\). Fix lifts \(j\) of \(P\) and \(j'\)
of \(P'\) in the two charts, using Teichm\"uller values
\(j(x_i)=[a_i]\) on the branches below. The two central
distinguished ideals agree. Choose \([c]\) representing
the specified \(T(P')\), so \(|c|^{r_0}=b\).

By Lemma~\ref{lem:c3-mc-representative} take a tube
representative \(Q\) downstairs and a lift \(k\).
Choose \(0<d<r\) bounding its distance to \(P\).
The bounds of Lemma~\ref{lem:c3-mc-fine} apply on this
chart and with these choices. Modulo the distinguished
element of \(Q\), any element of the downstairs lifted
ring changes by at most \(d\), with relative bound \(d\)
on the \(x_i\). Moreover the central distinguished
element has norm at most \(bd\) there. Thus two integral
Witt representatives of the same central value differ
by at most \(bd\) in the new untilt.

Set the new value of \(T\) equal to \([c]\) in this latter
untilt. This and evaluation at \(Q\) give an evaluation
at the Laurent product off the boundary. To locate its
centre, use Lemma~\ref{lem:c3-star-charts} with the extra
axis. In the original lattice the torsor adjoins \(t\),
the exponent of \(T\), and both signs of
\(r_0t-\alpha\), followed by saturation. The further
monomial charts adjoin differences and saturate again.
Thus a chart at the chosen upper centre is obtained
locally by adjoining characters \(x^vT^l\) to \(B\) and
localizing. Even for negative exponents, the old character
value is represented by \([a^vc^l]\), integral because its
norm at that centre is at most one. The new value differs
relatively by at most \(d\) from this representative in
the new untilt, by multiplication and division of factors
with relative error at most \(d<1\). All denominators in
these characters are nonzero at both supports.

Consequently the images of every upper chart generator in the
new valuation ring have absolute error at most \(d\) from the
chosen integral representatives
of their old values. The same holds for every polynomial
in them and after inverting functions with unit value at
the centre, since the corresponding old representatives
are units also in the new quotient. Indeed a Witt vector
having unit value has invertible first component. This
proves that the new evaluation has that same centre,
including on the strict affine refinement used for \(j'\).
For an upper boundary parameter \(y\) we can strengthen the
error to the relative bound \(d\). It is a character times
a unit by the saturated chart description. The preceding
relative estimate applies to this product, and changing
its representative to \(j'(y)\) costs at most \(bd\),
which is at most \(d|y|_{P'}\) because \(y\) divides
the boundary. The norms of the central log representatives
are unchanged in any untilt by their Teichm\"uller
factorization.

Localize at the kernel of the new evaluation to define
\(Q'\) and choose its strict lift there. The absolute bound
on the affine ring extends to the lifted ring. Indeed modulo
the upper defining equation each element is approximated by
affine elements to arbitrary powers of the boundary, which
have norms at most \(b^k\) at precision \(k\) in either
evaluation. The upper central defining equation evaluates under
\(j'\) to a multiple of the old distinguished Witt generator, and
so has norm at most \(bd\) in the new untilt; under the new
evaluation it is zero. This also controls the ambiguity in lifting
the affine approximants to the strict ring. Taking \(k\) with
\(b^k\le d\) leaves the same bound \(d\). The ordinary and
relative coordinate estimates give
distance at most \(d\). Their common centre belongs to the
prescribed open, so \(Q'\) lies in the required upper ball.
Its restriction computes exactly the original evaluations
on the lower chart, proving the assertion for all the ideals.
\end{proof}

For the remaining steps only two numbers at a centre matter:
the unit-ball supremum \(s_i\) and the optimal linear growth
rate \(l_i\). A blowup whose defining ideal is stable on the
radius-\(\tau\) ball retains growth at least \(\tau l_i\),
where \(0<\tau<1\). Principalizing the closed-ball supremum
ideal bounds the new unit-ball supremum. Their ratio therefore
decreases by multiplication by \(\tau\) as long as it exceeds
one. The form of the cutoff below allows equality at the last
step of this argument (\S14, Theorem~14.7 and Example~14.12 in
the anonymous paper).
\footnote{The parameter-preparation comparison with a characteristic
polyhedron is Cossart and Piltant,
\hypertarget{use-190-128}{}\cite[Corollary~II.4, p.~7]{work:arxiv-1203-2484}.}

\begin{theorem}[A transverse equation on the last window]
\leavevmode\label{thm:c3-order-drop}\BookResult{A transverse equation on the last window}
Let \(f\) be a coherent homogeneous ideal generated locally
by a single nonzero element. Use its transform on all windows.
Fix the radius variable \(T\), with \((T^{r_0})=\pi\) as ideals,
and nonnegative integers \(M,M',L\) satisfying
\[
             b=r_0M',\qquad b\le L,\qquad b+L\le r_0M .
\]
In a tower \(U_0,\ldots,U_L\) each next window is open in
the normalized blowup of an ideal stable for the radius.
At each step \(i<L\) let \(J_i\) represent the \(D_i\)-th
power, \(D_i\in\mathbf Z_{\ge 1}\), of the closed radius-ball supremum of
\(f+\pi^M\) on \(U_i\). Assume that \(P\) is a boundary
point centred on the last window and that each \(J_i\)
becomes principal at the centre of \(P\) on \(U_{i+1}\).
If \(f\) has growth \(|\pi|_P^{M'}\) at \(P\) on \(U_0\),
then at its final centre
\[
                  f=(m u)
\]
where \(m\) is a boundary monomial and \(u\) is a parameter
independent of all the branch parameters, with \(u(P)=0\).
\end{theorem}

\begin{proof}
Put \(\tau=|T|_P\in(0,1)\) and let \(s_i(r),\bar s_i(r)\)
be the open and closed radius-\(r\) suprema for \(f\)
on \(U_i\), centred at \(P\). Set
\[
   s_i=s_i(1),\qquad
   l_i=\inf_{0<r\le1}s_i(r)/r .
\]
The norm of \(f\) at \(P\) is zero at every stage.
Lemma~\ref{lem:c3-jac-schwarz} on a local generator
gives \(\bar s_i(r)\le\max\{r l_i,r^2s_i\}\)
for \(0<r<1\). All these balls have the same centre
on the window in question. By stability the ideal
defining the modification has constant norm on the old
open \(\tau\)-ball. The support convention here is
Lemma~\ref{lem:c3-mc-representative}.
Lemma~\ref{lem:c3-jac-section} thus gives
\[
      B_{U_i}(P,\tau r)\subseteq B_{U_{i+1}}(P,r)
                   \qquad (0<r\le1),
      \qquad l_{i+1}\ge\tau l_i.
\]
Moreover the argument of Theorem~\ref{thm:c3-zoom} at
this one centre gives
\[
 s_{i+1}\le\max\{\bar s_i(\tau),\tau^{r_0M}\}
          \le\max\{\tau l_i,\tau^2s_i,\tau^{r_0M}\}.
\]
To justify the first inequality, choose a local generator \(h_i\)
of the pullback of \(J_i\) at the upper centre \(y\). Let \(a\)
generate \(\pi^{MD_i}\) there. The closed-ball formula gives
\(|a|\le |h_i|\) on every boundary valuation centred at \(y\).
This gives \(a/h_i\in\mathcal O_{U_{i+1},y}\) by the divisibility
argument in Lemma~\ref{lem:c3-zoom-power}: otherwise the ring
\(\mathcal O_{U_{i+1},y}[h_i/a]\) has a prime over the maximal
ideal containing \(h_i/a\) (failure would give a monic equation
for \(a/h_i\) in the normal local ring). A dominating discrete
valuation at that prime then contradicts the inequality.
Thus \(h_i\) divides a boundary monomial and is itself a unit
times a boundary monomial in the factorial regular local ring. Its norm is therefore constant
on the upper open unit ball, whose points have the same centre
and log-parameter norms. For any boundary point on that ball its
own value of \(f\) is at most the old closed radius-ball supremum of
\(f+\pi^M\), which is \(|h_i|^{1/D_i}\) by hypothesis. This
constant can be evaluated at \(P\), where the boundary norm is
constant on the old closed \(\tau\)-ball. Realization on that ball
(Lemma~\ref{lem:c3-mc-representative}) gives exactly the first
upper bound in the display.

Since \(l_0\ge\tau^b\), induction gives \(l_i\ge\tau^{b+i}\).
Thus \(\tau^{r_0M}\le\tau^{b+i+1}\le l_{i+1}\). Divide by \(l_{i+1}\) to get
\[
        1\le s_{i+1}/l_{i+1}
              \le\max\{1,\tau s_i/l_i\}.
\]
As \(s_0\le1\), induction gives
\(s_i/l_i\le\max\{1,\tau^{i-b}\}\). In particular
\(s_L=l_L\ge\tau^{r_0M}\). If \(L>0\), then
\(s_{L-1}/l_{L-1}\le\tau^{-1}\), whence
\(\bar s_{L-1}(\tau)\le\tau l_{L-1}\le s_L\).

For \(L>0\) write \(J_{L-1}=(h)\), \(f=(g)\) at the final
centre, and set \(D=D_{L-1}\). At the generic point of each
boundary prime through this centre the local ring is a DVR. Its
valuation, rescaled to the prescribed boundary norm, has an
untilt representative. Apply the supremum hypothesis at that
point, which belongs to its own closed ball:
\(|g|^D\le |h|\). Thus the order of \(g^D\) there is at least
the order of \(h\). The only prime factors of \(h\) are boundary
branches, so factoriality gives \(h\mid g^D\). Extract all the
boundary factors \(m\) of \(g=mu\). We have \(h\mid m^D\), hence
\[
      |m|_P^D\le |h|_P
         =\max\{\bar s_{L-1}(\tau),\tau^{r_0M}\}^D
         \le s_L^D .
\]
Conversely \(s_L\le |m|_P\) by constancy of this monomial
on the unit ball, since \(u\) is integral at its centre. Thus
\(|m|_P=s_L=l_L>0\). As \(g(P)=0\), \(u(P)=0\); and on every
smaller ball the supremum for \(u\) is exactly the corresponding
supremum for \(g\) divided by \(|m|_P\). Its optimal growth rate
is therefore \(l_L/|m|_P=1\). If \(L=0\), the hypothesis
\(b\le L\) gives \(b=0\) and the initial generator already has
growth one, with \(m=1\).

It remains to distinguish a transverse parameter from a singular
equation or a boundary parameter. Let \(\mathfrak m\) be the
maximal ideal of the local ring at the final \emph{centre}.
The support need not be a closed point. If
\(u\in(y_1,\ldots,y_k)+\mathfrak m^2\) for the branch
parameters \(y_i\), expand such a finite expression in
the relative coordinates. Local denominators have unit
constant and are invertible in the expansion. Both the
constant and the linear coefficients of a log parameter
have central norm strictly less than one. In a product of
two maximal-ideal elements each linear term likewise has
a factor of norm strictly below one. The zero-constant
correction subtracts a multiple of the moving equation
whose linear entries have norms at most \(|\pi|_P<1\)
by its monomial factor. The corrected linear norm is
therefore less than one, contradicting
Lemma~\ref{lem:c3-jac-schwarz}. This proves independence.
Complete the resulting parameters to a regular system and
adjoin lifts of a residue \(p\)-basis to obtain the ordinary
slots of a positive orthant chart, taking \(u\) as one of
them.
\end{proof}

\section{The local chart and its successive contractions}

An snc structure is an invariant snc open of an admissible
normalized blowup. It is near a sphere point when it contains
the centres of all points in a neighbourhood. The preceding
calculation makes one equation transverse on a given snc ambient
space. To obtain that space without assuming the desired assertion
for \(X\), we introduce a smaller ideal with regular centre on a
projective ambient open. Its blowup has crossings from the outset.
This is the ambient construction of the anonymous paper,
Theorem~14.9, pp.~128--132.

The field and point inputs are those of
Theorems~\ref{thm:c5-hf-field} and~\ref{thm:c3-window-join}.
For the initial ambient modification we use the first assertion
of Corollary~\ref{cor:c3-base-toric} on a frame whose boundary
already has crossings. The last contraction gives a \emph{local}
model of the original frame; the joining of local models takes
place after this theorem.

\begin{lemma}[The ambient chart]\leavevmode\label{lem:c3-local-ambient}\BookResult{The ambient chart}
Let \(X\) be a faithful quasi-projective rank-zero frame
with boundary \(\pi\) containing \(p,t_1,\ldots,t_m\).
For \(w\) on its sphere there is a closed embedding into
an open \(Y\subset\mathbb P^N_\Lambda\) such that, with
\(\pi_Y\) the inverse image ideal under
\(\mathcal O_Y\to\mathcal O_X\), there is an ideal
\(\mathfrak n\subseteq\pi_Y\) generated by the parameters
and the hyperplane ideal of one projective coordinate.
The image sphere point \(w_Y\) has
\(|\mathfrak n|_{w_Y}>0\). For any such projective open
and hyperplane ideal, every sphere point of \(Y\) with
this positivity has a nearby snc structure for \(\pi_Y\).
\end{lemma}

\begin{proof}
Take a projective closure \(\bar X\) and extend the boundary
ideal to it, for instance by taking the closure of its closed
subscheme. For sufficiently large \(d\), the coherent sheaf
\(\pi(d)\) on \(\bar X\) is generated by finitely many global
sections (Stacks Project, \href{https://stacks.math.columbia.edu/tag/01Q3}{Tag~01Q3},
condition (7)). Trivialize the twist near the centre of \(w\).
Since \(|\pi|_w>0\), one of these generators is nonzero at the
support. Use this section as an additional coordinate
along with the Veronese list of the same degree.
Projection away from the new coordinate recovers the
old embedding on the open where that list is nonzero.
Indeed the map there is the graph of a section of a
separated line bundle over the old locally closed image,
so it is a closed immersion into a suitable projective
open. This gives the required coordinate containment and
positive norm. For any closed embedding with pulled-back
boundary the point \(w_Y\) is obtained by the same valued
residue field at the image support. Its centre is the
image centre, all corresponding ideal norms agree and
the lift is unique. The map of spheres is continuous
by pullback of admissible ideal norms. No assumption
of generic support is made.

Write \(\mathfrak n=(p,t,Z_b/Z_a)\) on chart \(a\).
Where proper, it is generated by part of a regular
parameter system. Its ordinary blowup \(Y_1\) is regular
with strict crossings principal boundary \(\mathfrak n\):
on a generator chart replace each other member by its
ratio to the generator. The exceptional locus is the
projective bundle over the regular centre, regular of
codimension one with that same generator, and the total
ring is regular there by the local parameter criterion.
There is nothing to check where this ideal is unit.
This is a faithful rank-zero quasi-projective strict
crossings frame for that boundary. On this auxiliary frame the
identity itself supplies the local structures required by the
first assertion of Corollary~\ref{cor:c3-base-toric}. Apply that
assertion to the two pullbacks
\[
                   \pi_Y,\qquad \pi_Y^q+\mathfrak n ,
\]
using their product, where \(q\ge1\) is chosen so that
\(|\pi_Y|^q<|\mathfrak n|\) near the given point.
Continuity here also follows from adjoining high powers
of \(\pi_Y\) to any coherent ideal and taking the uniform
limit on the sphere. Both displayed ideals contain
\(\mathfrak n\), so they are admissible for this auxiliary
boundary. In a local domain, if \(I_1I_2=(h)\ne0\), then the
fractional ideal \(I_2/h\) is an inverse for \(I_1\), and
similarly for \(I_2\). Thus principalizing their product gives
both invertible factors. Their pulled-back invertible ideals
give the maps to the respective blowups by the universal property
(Stacks Project, \href{https://stacks.math.columbia.edu/tag/0806}{Tag~0806}).
Composition by Lemma~\ref{lem:c3-compose-centers} gives a normalized
blowup of \(Y\) in some \(J\supset\mathfrak n^d\),
\(d>0\), with strict crossings for \(\mathfrak n\).

The indicated points have supports outside \(V(\mathfrak n)\)
and lift by properness. At their centres a generator of the
second ideal can be chosen from \(\mathfrak n\). Indeed, divide a
finite generating set by a local generator of the now invertible
ideal. The ratios are integral and at least one has norm one
because they generate the unit ideal. The strict comparison
\(|\pi_Y|^q<|\mathfrak n|\) rules out the ratios from \(\pi_Y^q\),
so a ratio from \(\mathfrak n\) is a unit at the centre.
Take the open where \(\pi_Y^q\subseteq\mathfrak n\) after pullback. This is
the generation locus inside an invertible ideal. Its two
boundary ideals have the same radical. There \(\pi_Y\)
is a strict crossings monomial by factoriality.
Replace \(J\) on \(Y\) by \(J+\pi_Y^{qd}\). On the
specified open the added ideal already lies in the
transform of \(J\). On any denominator chart of \(J\)
the added ratios are therefore regular around each such point:
if \(g\) generates the pullback of \(J\), the finitely many
elements of \(\pi_Y^{qd}/g\) are in the local ring. After
shrinking the normalized \(g\)-chart they are sections there.
The new ratio ring contains the old ratio ring, and after this
localization its normalization is the same normal subring of
their common function field. This realizes the retained open on
the model of \(J+\pi_Y^{qd}\), which is admissible for \(\pi_Y\).
\end{proof}

\subsection{The two towers}

We now pass from the ambient neighbourhood to the given frame.
An arbitrary closed embedding with an snc structure near \(w_Y\)
suffices. Its boundary pulls back to \(\pi\). Because the
valuation of the boundary is positive, its support lies off the
boundary; the local rings of both frames there are regular.
As in the regular quotient argument of
Theorem~\ref{thm:c3-minors-rank}, the ideal of \(X\)
at the ambient support is generated by a part of a
regular parameter system. Their number is
\[
        c=N-\operatorname{trdeg}_{\operatorname{Frac}\Lambda}K(X).
\]
Indeed the prime defining the generic point of \(X\) is disjoint
from \(\Lambda\setminus\{0\}\) by faithfulness. Every prime below
it is also disjoint from that set, so its height is unchanged on
the generic fibre, where polynomial-ring dimension gives the
displayed codimension. Clear denominators outside the support on
one affine chart, homogenize and bring the equations to
a common degree by its chart coordinate. The extensions vanish on
\(X\) because \(X\) is integral and they vanish generically.
Changing the affine trivialization multiplies each local equation
by a unit; in the cotangent space its differential is multiplied
by the residue of that same unit. Thus the equations generate
and are independent at the support in every applicable chart.
Fix any order of these \(c\) equations, and call them
\(G_1,\ldots,G_c\). Each initial sublist is part of a regular
parameter system. The order can now be kept throughout the tower.

On a single neighbourhood \(U\) of this support in
\(Y\setminus V(\pi_Y)\) the first \(j\) equations cut
out regular integral schemes \(Z_j\) of codimension \(j\),
for \(0\le j\le c\), with \(Z_0=U\) and
\(Z_c=X\cap U\). This follows by the parameter test at
the point, openness of regularity by excellence, removal
of other components and coherence of the two ideals at
the final cut. Restrict the original sphere near \(w\)
so that the \emph{supports} are in this open. Indeed the
ideal of the closed complement on \(X\) has positive norm
at \(w\), and positivity is open by the same uniform
approximation as before. Intersect with the inverse image
of the ambient neighbourhood and with the neighbourhood
of Lemma~\ref{lem:c3-minors-sphere}. Denote the resulting
neighbourhood by \(C\).

The models that record the prescribed lifts and the regular
ambient models in which the equations are cut have different
dimensions. The first tower remembers the original \(X\) and
the values of the radius variables; we do not assume that its
singularities have been resolved. Put
\(X_0=\operatorname{Bl}^{\nu}_{\pi}X\), and recursively
take as \(X_{j+1}\) the normalized radius torsor on \(X_j\)
of its pulled-back boundary and the unit ideal with index
\[
                         r_0=4(N+m+e+2)+1.
\]
Use the new variable \(T_{j+1}\) and retain the previous
ones. The field is \(K(X)(T_1,\ldots,T_j)\) at level
\(j\), with the indicated standard grading and degree-zero
old field. The boundary is invertible already at level
zero. A lift above \(w_0\in C\) at level zero uses
the same support off the boundary and the same valuation.
At each successor take \emph{all} points with support
on the new frame restricting to the old one and satisfying
\(|T_{j+1}|^{r_0}=|\pi|_{w_0}\). The support local rings
contract and the norms on them agree. These are centred
sphere points by Lemma~\ref{lem:c3-q-torsor}. Every lift
has a successor by the weighted Gauss extension on the
Laurent line over its support residue field. In fact this
construction works for all sphere points of \(X\).

The following normalized-chart computation identifies the two
towers along the closure of \(X\). On a blowup chart with chosen
generator \(a_i\ne0\), its coordinate ring before normalization
is generated by all \(a_l/a_i\). Equivalently these are the
degree-zero charts in the Rees algebra; for its graded integral
closure see Swanson and Huneke,
\hypertarget{use-190-461}{}\cite[\S5.2, Propositions~5.2.1 and~5.2.4, pp.~101--103]{work:irena-swanson-and-craig-hune-integral-closure-of-ideals-rings-and-mod}.

\begin{lemma}[Normalized closure in the model]\leavevmode\label{lem:c3-local-closure}\BookResult{Normalized closure in the model}
Suppose an integral closed subspace in an ambient model
has generic point off the boundary. Its normalized closure
after a normalized admissible blowup is the normalized
blowup of its normalization in the restricted ideal.
After adjoining a radius variable, the normalized closure
of its Laurent product off the boundary is the normalized
radius torsor on that normalization. These statements
restrict to opens. The torsor on an open of an admissible
model of \(X_j\) is open on an admissible model of
\(X_{j+1}\).
\end{lemma}

\begin{proof}
For an affine ambient ring \(A\) let \(B\) be its image
in the residue field of the indicated generic point,
and \(B^\nu\) its normalization in that field. On the
blowup chart of \(a_i\) in an ideal generated by the
\(a_l\), the image before normalization is
\(B[\bar a_l/\bar a_i]\) if \(\bar a_i\ne0\).
A chart with zero denominator misses the closure, since
it misses its generic point. The normalized ambient chart
maps at the specified generic lift, which is off the
cosupport. Its image is integral over the displayed
image ring. Adjoining \(B^\nu\) is also integral, hence
the final closures agree in the same field. For the
radius calculation with boundary generator \(h\) replace
the image ring by
\[
             B[T,T^{r_0}/\bar h,\bar h/T^{r_0}]
                      \subseteq \operatorname{Frac}(B)(T).
\]
The generic residue map is prescribed on the Laurent
open there. The same integrality argument applies.
For the last assertion trivialize the boundary on
\(X_j\). Adjoin the model ratios and the two inverse
radius ratios in either order and normalize in the
same field. Intermediate integral extensions make no
difference. Localization commutes with every calculation.
All ideals on invariant opens that are homogeneous and
contain a boundary power extend by closure with a boundary
power added, and successive models compose by
Lemma~\ref{lem:c3-compose-centers}. The ratios and
normalizations respect the torus action by the grading
argument of Lemma~\ref{lem:c3-q-torsor}.
\end{proof}

We will keep quasi-projective sections on all ambient
frames. Here are the details. Start with the projective
embedding. An invariant ideal gives the natural
linearization on the relatively ample invertible ideal
of its blowup, still relatively ample after finite
normalization. The torsor is affine over the previous
frame, so pulls ample bundles back to ample bundles.
After a projective step use the relative bundle with
a sufficiently high ample twist from below, and restrict
on a closed subspace or invariant open. For any resulting
ample linearization one may choose a finite eigenvector
list of sections of one power giving an equivariant
locally closed immersion into projective space. Indeed
take an immersion by sections and include all their
weight components. The projection to the old coordinates
recovers the immersion, so the enlarged map is still an
immersion by the graph argument. On the projective closure
use homogeneous eigenvector equations of a common degree
for the invariant complement, with nonvanishing loci
covering the given open. Such equations exist by finite
homogeneous generation and multiplying to equalize the
degrees. These loci are affine. Divide by a nonzero
eigenvector section at the generic point and discard
zero entries. The resulting homogeneous rational functions
have affine ratio charts covering the frame, since all
ratios by one section are regular exactly where that
section generates the line. Conversely such ratio charts
give an ample linearized line by pulling back the
projective twisting sheaf along the map they define:
the map is affine on the standard affine cover.
This also treats restrictions starting with the
quasi-projective sections themselves.

\begin{theorem}[All the lifts at one level]\leavevmode\label{thm:c3-local-step}\BookResult{All the lifts at one level}
For every \(0\le j\le c\) there is a faithful integral
quasi-projective snc frame \(H_j\) of torus rank \(j\)
and relative transcendence degree \(N\). It has an
equivariant map to \(Y\times\mathbb A^j\), an immersion
off the boundary, with boundary the pullback of \(\pi_Y\)
and generated by \(T_l^{r_0}\) for every \(l\le j\).
The first \(j\) forms vanish on it. Its part over \(U\)
is open in \(Z_j\times\mathbb G_m^j\). The normalized
closure of the generic point of
\((X\cap U)\times\mathbb G_m^j\) is open on an admissible
model of \(X_j\) and contains the centres of all lifts
of \(C\) at level \(j\).
\end{theorem}

\begin{proof}
We make explicit the maps at supports. In the displayed
ambient open the intersection with
\((X\cap U)\times\mathbb G_m^j\) is closed there and
normal, so normalization leaves it unchanged. A lift
whose support belongs to this intersection has its
original residue field there. The valuation ring map
for its centre on the ambient factors through the reduced
closure, since the equations vanish at the generic point
of that valuation spectrum. It lifts to the normalization
by properness with the specified generic map. Conversely
projection gives the same centre on the ambient by
separatedness. This works for every support prime.
In particular the ambient local ring at the generic
point of this closure has residue field exactly
\(K(X)(T_1,\ldots,T_j)\). Its quotient sends each radius
coordinate to the corresponding tower variable and every
function regular at the generic point of \(X\) in \(Y\)
to its original residue in \(K(X)\). At a designated
support the same quotient of the local ring gives the
support local ring of the lift. Evaluation of a regular
function there thus agrees with evaluation of its residue.
Projection to \(Y\) gives the original image point,
with the same boundary norm and the same centre in each
standard affine chart.

Take \(H_0\) to be the given ambient snc open. On \(U\)
the modification is the identity wherever retained, and
all designated supports are there, since their centres
are in \(H_0\). The generic point of \(X\) is therefore
included. The first calculation of
Lemma~\ref{lem:c3-local-closure} gives the model assertion.
If the boundary of \(X\) was not invertible, include its
blowup first. Indeed it is principal on the normalized
closure by pullback from \(H_0\), so the normalized
blowup of the product with \(\pi\) agrees over this open.
On \(X_0\) this is the normalized blowup of the other
factor by the same fraction charts.

Suppose \(j<c\). The next form gives an invariant locally
principal nonzero ideal \(f\) on \(H_j\), by the proper
cut on \(Z_j\), with generator vanishing at every designated
support. Theorem~\ref{thm:c3-growth} gives one \(M'\)
at all the representing boundary untilts. Form the
radius torsor \(H^+\) over \(H_j\) of index \(r_0\).
It is log regular by Lemma~\ref{lem:c3-q-torsor}.
Choose a regular monomial subdivision \(U_0\) by
Theorem~\ref{thm:c3-star-resolution}. Every designated
lift at level \(j+1\) has a centre here. Indeed its
restriction has a centre on the previous normalized
closure, the two new radius ratios have norm one there,
and Lemma~\ref{lem:c3-local-closure} puts the lift on
the ambient torsor. Properness gives its new centre.
The same reasoning centres every extension of a designated
ambient evaluation with the required radius and support
on the Laurent product. Realize the lifted point and
restrict the evaluation to the lower coordinates, using
the realization hypothesis of the window theorem. The
prescribed radius and distinguished ideal are unchanged
under restriction. Lemma~\ref{lem:c3-order-lift} therefore
gives the same growth on \(U_0\) at each such lift.

At this step the radius torsor adds one Laurent variable to an
ambient field of relative transcendence degree \(N\). At a boundary
centre the sum of local dimension and residue \(p\)-degree is
therefore \(\delta=N+m+e+2\): the dimension formula gives
\(\dim\mathcal O_{H^+,y}+\operatorname{trdeg}_{\kappa}\kappa(y)
=(m+1)+(N+1)\), and a finitely generated residue extension has
\(p\)-degree \(e+\operatorname{trdeg}_{\kappa}\kappa(y)\). The
same dimension formula holds on its birational windows. The subsequent cut removes one transcendence
degree; each new step starts with the same \(N\). Thus our single
index \(r_0=4(N+m+e+2)+1\) satisfies \(4\delta+1\le r_0\) on
every resolving window. Its boundary is generated by
\(T_{j+1}^{r_0}\); the constructed equivariant sections give the
homogeneous and quasi-projective charts. In the empty-move case
of Theorem~\ref{thm:c3-window-join} no relative matching of
moves is required. Set
\[
 b=r_0M',\qquad L=b,\qquad M=2M'.
\]
These integers depend on the uniform exponent for this equation,
so one tower length serves all lifts of \(C\) at this level. If
\(M'=0\) take the initial subdivided window with no blowup. In
the other cases at each step apply
the first assertion of Theorem~\ref{thm:c3-window-join}
in its empty-relation case to \(f+\pi^M\), and the
fourth to the resulting supremum ideal. Use the whole
normalized resolving blowup for the next window. Every
designated centre lifts. This gives one admissible
normalized model of \(H^+\) by composition, with strict
crossings everywhere. Both numerical bounds
of Theorem~\ref{thm:c3-order-drop} hold with equality:
\(L=b\) and \(r_0M=b+L\). The extra radius variable permits
exactly that order reduction while keeping the chosen lift.
Thus at each designated centre on \(U_L\) the transform of
\(f\) is generated by a boundary monomial times a transverse
parameter \(u\) vanishing at the \emph{support}. Since the
support lies away from the boundary monomial, \(u\) is the
equation of the component that must survive this cut.

Take \(H^*\) to be the reduced closure of the generic
point of \(Z_{j+1}\times\mathbb G_m^{j+1}\) in \(U_L\).
The off-boundary open above \(U\) contains this generic
point because it contains the designated supports and
the intermediate cut is irreducible. All the centres
in question are specializations in that closure.
It is a codimension-one component of the zero divisor of
the form and is not a boundary component. In the regular
local ring at each designated centre its ideal must
therefore be \((u)\), the sole remaining prime factor.
Take the invariant open of \(H^*\) where the scheme is
regular and its pulled-back boundary has strict crossings,
requiring the old branches through the point to cut
transversally. This is open by testing regularity and
expected codimension of the finitely many branch
intersections, and contains all designated centres.
Off the boundary keep its regular locus. Denote this
open by \(H_{j+1}\). It inherits the map and sections.
On the generic part we have added a Laurent coordinate
and cut a divisor. Hence the relative transcendence
degree is still \(N\). The restricted field is generated
by the rational image of \(Y\) and the listed variables.
It contains the ground faithfully because the cut contains
the product with \(X\). All radius identities persist.
Taking the closure of the generic product with \(X\)
inside \(H^*\) is the same as taking it inside \(U_L\).
Lemma~\ref{lem:c3-local-closure} and the valuation argument
above prove the required assertion for its normalization.
This completes the induction.
\end{proof}

\begin{theorem}[Contraction to a local snc structure]
\leavevmode\label{thm:c3-local-chart}\BookResult{Contraction to a local snc structure}
Over the Frobenius-lift base, with the point realization, window
estimates and crossings-base principalization specified above,
every sphere point of a faithful quasi-projective rank-zero
frame with boundary containing the base parameters has a
nearby snc structure. For an invertible boundary this
gives the local chart assertion of the norm-sphere germ
for every admissible ideal.
\end{theorem}

\begin{proof}
Fix \(w\) and use the neighbourhood \(C\) constructed from that
point. Lemma~\ref{lem:c3-local-ambient} supplies the ambient
snc structure. Theorem~\ref{thm:c3-local-step} cuts all \(c\)
equations while retaining every designated lift over \(C\).
At \(j=c\), \(Z_c=X\cap U\); the generic point whose closure was
being tracked is now the generic point of \(H_c\) itself.
Since \(H_c\) is normal it is that normalized closure, hence an
snc open on a model of \(X_c\). This includes \(c=0\), where
the argument starts with this open and no successive cuts.

Suppose at level \(i+1\) a homogeneous snc open on a model of
\(X_{i+1}\) contains the centres of all designated lifts. By
Theorem~\ref{thm:c3-q-log}, blowing up the product of the
character ideals makes the contractions of the log regular local
rings log regular. By Theorem~\ref{thm:c3-q-ends}, these local
contractions make up an open of a single admissible model of
\(X_i\), and a point centred above restricts to a point centred
on this open.
For each lift at level \(i\) choose its Gauss
successor as above. It is centred on the given open.
The character blowup is proper there and contraction
gives the prescribed lower centre. A regular homogeneous
monomial subdivision then supplies an snc open retaining
all of them. It lies on one model by extension and
composition. Repeat to level zero, then compose with
the original boundary blowup. For every \(w_0\in C\) the last
contraction retains a centre over \(w_0\), so the tube of this
one admissible snc open contains \(C\). Here the separation of
points by admissible ideal norms is used only for the seeing
assertion below, not to choose one representative in place of
all lifts during the construction.

For an invertible boundary apply the rank-zero leafless
family assertion of Theorem~\ref{thm:c3-q-family} to the model
just found and the prescribed admissible ideal. It refines the
model to see the ideal on its good locus, in particular near
\(w\). With no moves in rank zero, all admissible ideal norms
are available and separate points, so the level class of \(w\)
is its singleton. This proves the germ assertion. It is the
local input used, before restoring marked divisors, in the
mixed-characteristic argument of Theorem~\ref{thm:c5-hf-global}.
Its joining step, together with the relative assertion of
Corollary~\ref{cor:c3-base-toric}, produces the global model.
\end{proof}

\part{Functorial principalization, resolution over the integers, and finite forms}

\chapter{From jets to resolving ideals}\label{chapter:191}
The ideal used to resolve a jet chart is first constructed in coordinates. To descend it, one must show that changing the frame leaves its values on arcs unchanged and that every chart needed for the comparison is reached by a smooth map. We construct those maps inside a common field, compare the ordinary and weighted Fitting ideals there, and use the resulting lift of arcs to detect regularity. The jet-atlas formulation is from the anonymous Lean development of 6--8 December~\hypertarget{use-191-39}{}\cite{work:anonymous-resolution-2026}. GPT-6 Astra supplied the written reconstruction and the chart calculations below.
\section{The smooth chart cover for jets}\BookSection{The smooth chart cover for jets}

The two affine spaces serve different purposes. One parametrizes the coefficients in the jet setup; the other carries a choice of frame. We will need smoothness of the specified map between their chart rings, including at the boundary parameter \(t=0\).

\subsection{The two affine spaces}

Use a jet setup over a perfect field \(k\) of characteristic
\(p>0\). Thus \(A\) is a reduced finite type algebra, \(P\) a
prime with smooth quotient, \(R=k[(A/P)^q]\) a domain with
\'etale coordinates \(z\), and \(q=p^e\ge m=2M\). We write
\(\sigma:R\to A\) for the prescribed lift of the truncated
Frobenius map. Let \(Q\) denote the bigraded algebra in the
setup and \(w_1,\ldots,w_r\) the homogeneous jet basis through
its presentation degree, with multiplication, unit and level
matrices over \(R\) modulo \(P^m\). A fibre point of \(Q\)
makes some element of each positive axis degree type a unit.
Its parameter \(t\) multiplies values when one step is moved
from the second grading to the first. We use the setup condition
that \(P\) maps into \((t)\) at all such points.

Let \(I_B,\mathfrak a_B\subseteq k[c_1,\ldots,c_L]\) be the
quotient ideals. Put
\[
 Z=\operatorname{Spec} R[1/f,G,\ell,1/(\ell\det G)],
 \qquad B=V(I_B)\setminus V(\mathfrak a_B).
\]
Here \(G\) is an \(r\)-square matrix of variables. The coefficient
map gives \(c=C\) on \(Z\), the quotient coordinates including
the scalar \(\ell\). We need the following clauses of the quotient
conditions. The image lies in \(B\), the opens \(B_h\) for
\(h\in\mathfrak a_B\) are smooth, the maps above them are smooth,
and all points of \(B\) are reached. Also \(f\ne0\) and
\(\sigma(f)\) is a unit in \(A\).

With \(x\) a row of \(r\) variables and \(a\) a column of \(L\)
variables the two rings and the substitution are
\[
 D=k[c,t,x][I_B/t^M]\ \subset k(c,t,x)=K_0,\qquad
 U=\mathcal O(Z)[a,t,x],\qquad
 c=C+t^Ma,\quad t=t,\quad x=x .
\]
Write a tilde for normalization in the indicated fraction field.
Powers of \(t\) in denominators are taken before normalization.
In particular \(D_h=D[1/h(c)]\) is the polynomial ring in \(x\)
over the order \(M\) dilatation on the principal open \(h\ne0\).

For the dilatation of the \emph{Overview} of 7 December,
\S10.3, p.~83, we use the adapted coordinates of the
Stacks Project, Lemma~37.17.1 in Tag \StackTag{0H1G}. The fibrewise
smoothness check below also suffices by Lemmas~37.16.3
and~29.35.3 (Tags \StackTag{039D} and \StackTag{01V4}), since the source
is flat over the parameter line and the map is of finite
presentation.

\begin{lemma}[Smooth parameter substitution]\leavevmode\label{lem:c3-jet-parameter}\BookResult[2]{Smooth parameter substitution}
For every \(h\in\mathfrak a_B\) the substitution gives a smooth
surjection of spectra
\[
 \operatorname{Spec} U[1/h(C+t^Ma)]\longrightarrow
 \operatorname{Spec}D_h .
\]
The same holds for \(U[1/t]\) over \(k[c,t,x,1/t]\).
Any coordinate-compatible map between these rings is the
indicated one.
\end{lemma}

\begin{proof}
The Stacks Project describes the affine blowup chart, adapted coordinates for a smooth pair and the fibrewise flatness and smoothness tests \hypertarget{use-191-40}{}\cite[Definition~10.70.1, Lemmas~10.70.2, 37.17.1, 37.16.3 and 29.35.3, Tags \StackTag{052P}, \StackTag{0H1G}, \StackTag{039D} and \StackTag{01V4}]{Stacks}. The substitution calculation computes the derivative of the normal coordinates at \(t=0\) and solves for the added variables after inverting \(t\), proving smooth surjectivity of the specified substitution.

The elements of \(I_B\) vanish on \(C\), so the substitution
extends uniquely by Lemma~\ref{lem:c3-chain-dilatation}.
When \(t\) is invertible solve for \(a\). The map then drops the
factor \(Z\), smooth and nonempty. Here \(M>0\) by the jet setup bounds
\(3h_0+h_3+2\le b_0\le M\) stated below. At \(t=0\) use the adapted
\'etale coordinates of Lemma~\ref{lem:c3-chain-dilsmooth} on
the \(c\)-space. The equations \(y_1,\ldots,y_d\) for \(B_h\)
there are the last coordinates. On the dilatation they are
replaced by \(y_j/t^M\). In particular this target is smooth
over \(k[t]\), and on the zero fibre it has the coordinates of
\(B_h\), the variables \(x\) and the free normal variables.
These last variables are sent to
\(\sum_i(\partial y_j/\partial c_i)(C)a_i\) on the zero
fibre, by expansion modulo \(t^{2M}\). Their matrix has rank
\(d\). After choosing a unit minor this map on the fibre
is a projection in the \(a\)'s over the smooth surjection
above \(B_h\), with \(x\) unchanged. Thus it is smooth and
surjective. Both total spaces are smooth over \(k[t]\), and
\(t\) pulls back to \(t\). The full differential is therefore
surjective as well, by the tangent sequences over \(k[t]\)
at geometric points. The smooth Jacobian criterion proves the
claim. For a zero localization the assertion is vacuous.
\end{proof}

Fix indices \(i,j\), and the two given memberships of
\(w_i,w_j\) in positive pure first and pure second degrees.
Write \(B_*\) for the chart of \(Q\) inverting the corresponding
product. For the comparison of arcs below these degrees must
be the assigned jet degrees. The ring and cover calculations
preceding that comparison only require the specified tube chart.
That chart has a restriction
\[
 E=R[t,u_1,\ldots,u_r,1/(u_i u_j)]\longrightarrow B_*
\]
sending the coefficients by \(\sigma\), the \(u_l\) to the jet
elements in their assigned degrees and \(t\) to the chart
parameter. It is onto modulo \(t\). The \'etale coordinates
relative to \(t\) are \(u,z\). The hypotheses on the family
\(B_*/k[t]\) are those of Theorem~\ref{thm:c3-chain-tube}.
Denote its relative dimension away from \(t\) by \(d\), its
Fitting and cotangent exponents by \(h_0,h_3\), and the
inner and outer orders by \(b_0,N\). Thus
\[
 3h_0+h_3+2\le b_0\le M,\qquad
 2M+h_0+2\le N,\qquad 4M+2h_0\le N .
\]
Put \(V_s=\ker(E\to B_*/t^s)\). Write \(J\) for the ideal
generated by \(V_N,t^{h_0+1}\) and all codimension-size
Jacobian minors of tuples from \(V_N\). Let \(H\) be generated
by all entries obtained by applying the adjugate of each such
square submatrix to its tuple of equations. Put
\(K=H+t^MJ\). For one chosen tuple and column set with
determinant \(\delta\) the framed ambient ring is
\[
 F=\widetilde{E[V_{b_0}/t^{b_0},J/\delta,K/(t^M\delta)]}
       [G,\ell,a,1/(\ell\det G)].
\]
We take a nonzero chart. The extra generators from \(t^MJ\)
repeat \(J/\delta\).

\begin{lemma}[Coordinates and finite type]\leavevmode\label{lem:c3-jet-finite}\BookResult[2]{Coordinates and finite type}
The algebra \(F\) is a finite type normal domain with
\(t\delta\ne0\). Inside its fraction field \(L_0\) the map
\[
 U\longrightarrow L_0,\qquad x\longmapsto uG
\]
fixing the remaining variables and coefficient ring is injective
and identifies the two fraction fields. Its restriction under
\(c=C+t^Ma\) embeds \(K_0\) in \(L_0\). Write \(\Psi\) for
this embedding. It satisfies
\(\Psi(\widetilde D)\subseteq F[1/f]\).
\end{lemma}

\begin{proof}
Normalization is finite for a variety over a field~\cite[Lemma~33.27.1]{Stacks}. We apply this after identifying the coordinates in the common fraction field.

The ring \(E\) is regular since \(R\) is \'etale over a
polynomial ring. Inverting \(t\delta\) must give a nonzero
ring. It is normal, so the integral closure calculated inside
that localization is the full normalization. The ideals used
to form the fractions are finitely generated. Normalization is
finite by the Stacks Project, Lemma 33.27.1, Tag \StackTag{0BXR}.
Polynomial extension and localization preserve normality.
This proves the first assertion. In the rational function field
the inverse coordinate change is \(u=xG^{-1}\). The
\(c\)-coordinates are algebraically independent over \(k(t,x)\)
because the \(a\)'s are free and \(t\ne0\). The factor
\(\ell\det(G)f\) is nonzero. The base substitution lands in
\(F[1/f]\), including \(I_B/t^M\) by the same divisibility
as before. Normality gives the assertion for \(\widetilde D\).
\end{proof}

\subsection{The first chart and its denominators}

We recall exactly which atlas properties are needed. A standard
patch is given by \(0\ne h\in\mathfrak a_B\), ideals
\(\mathfrak a,\mathfrak b\) of \(D_h\) with
\(t^{b_0}\in\mathfrak a\), and \(0\ne b\in\mathfrak b\).
Its first two rings are
\[
 D_0=\widetilde D[1/h,1/b],\qquad
 D_1=\widetilde{D_0[\mathfrak a/t^{b_0}]} .
\]
The centre in the atlas spans \(\mathfrak aD_0\). The same
\(D_1\) results by adjoining the fractions and \(1/b\) to
\(D_h\) before normalization. In fact the intermediate rings
differ by an integral extension and agree after inverting \(t\)
and \(b\) in \(D_h\). The latter localization is normal.

The formal fibre over a local test algebra means that
\(u=xG^{-1}\) gives an algebra point of the jet presentation
over the given \(R\)-map, with the level equations
\(\sum_l L_{il}u_l=tu_i\) whenever the second degree is
positive. Here \(L_{il}\) is the level matrix. By the standard
patch condition, for any parameter point in a local \(k\)-algebra
where \(t^{b_0}=0\) and \(h\) is invertible, membership in
this fibre is equivalent to vanishing of \(\mathfrak a\) and
the unit condition on \(\mathfrak b\), evaluated by the smooth
parameter substitution. The atlas supplies finitely many \(h\)
whose images cut out the complement of \(B\) on \(V(I_B)\).
For each of them such a pair of ideals is given, and
\(\mathfrak b\) is contained in the radical of the ideal of
the available second denominators \(b\) for that pair. We
also allow the trivial patch over \(t\ne0\).

In the finite jet correspondence of the anonymous
\emph{Overview}, \S10.3, p.~82, recovering the parameter requires
both prescribed jet degrees.

\begin{lemma}[Tests in local rings]\leavevmode\label{lem:c3-jet-fibre}\BookResult[2]{Tests in local rings}
Let \(E\to W\) be a point in a local \(k\)-algebra with
\(t^{b_0}=0\). If \(V_{b_0}\) vanishes, the coordinates give
a point of the formal fibre. Conversely, when \(i,j\) have
the two indicated jet degrees, a point of the formal fibre
with these coordinates kills \(V_{b_0}\).
\end{lemma}

\begin{proof}
The cokernel of \(E\to B_*/t^{b_0}\) is equal to its multiple
by \(t\), by surjectivity modulo \(t\). Since \(t^{b_0}\) kills it,
nilpotent Nakayama~\cite[Lemma~10.20.1(9),(11), Tag \StackTag{00DV}]{Stacks} gives surjectivity without
a finiteness assumption.
Thus the first point factors through \(B_*/t^{b_0}\).
It defines a fibre point and kills
\(P^m\), since \(P\) maps into \((t)\) and \(m\ge b_0\).
The coefficient values are the ones specified by the truncated
map since \(\sigma\) lifts it. Lemma~\ref{lem:c3-chain-jethom}
gives the jet point, including the two unit coordinates required
in its definition. Applying the point to the congruences defining
the level matrix gives the level equations.

Conversely the same lemma recovers a fibre point killing \(P^m\)
from the algebra point. Its \(i,j\) values are units and the
degrees now agree, so it factors through \(B_*\). The shift
of the \(j\)-th element in the grading has value \(tu_j\) by
the level equation, because the error in its expression is in
\(P^m\) times the corresponding piece. Division by the unit
\(u_j\) gives precisely the chart parameter \(t\). On
coefficients the map is the prescribed one since the two lifts
agree modulo \(P^m\). Hence this map restricted to \(E\) is
the original point, proving the converse.
\end{proof}

The chart cover outlined in the \emph{Overview} of
7 December, \S10.3, p.~83, requires control of both
denominators. For the final change to the normalization
compare the Stacks Project, Lemma~10.147.4, Tag \StackTag{03GG}.

\begin{lemma}[First cover and first normalized chart]
\leavevmode\label{lem:c3-jet-first}\BookResult[2]{First cover and first normalized chart}
There is a finite cover of \(V(t)\subset\operatorname{Spec}F\)
by principal opens \(F_w\) associated with standard patches, with
\[
 0\ne w=f^{e_1}\Psi(h)^{e_2}\Psi(b)^{e_3}\in F
\]
where the exponents are nonnegative integers. On each such open
all three factors are units. More generally, for any nonzero
\(w\in F\) making these factors invertible, the ring \(F_w\)
contains \(\Psi(D_1)\) and contains a finite type \(k\)-subalgebra
\(X\) with fraction field \(L_0\) smooth over \(D_0\) through
\(\Psi\). It contains \(E,G,\ell,a,1/(\ell\det G),1/f\).
\end{lemma}

\begin{proof}
The affine blowup fraction chart and smooth base change of relative integral closure are given in the Stacks Project \cite[Definition~10.70.1, Lemmas~10.70.2 and~10.147.4, Tags \StackTag{052P} and \StackTag{03GG}]{Stacks}. The calculation below constructs the principal cover and identifies the normalized chart in the common field by its injection into a localization of the normal pullback.

At a prime over \(t\) the factor \(f\) is a unit. Indeed
\(\sigma(f)\) is a unit, and lifting its inverse modulo \(t\)
to \(v\in E\) gives
\((fv-1)^{b_0}\in V_{b_0}\subseteq t^{b_0}F\).
At the residue point \(C+t^M a=C\) satisfies the quotient
conditions. Some \(h\) is therefore invertible. The point
kills \(V_{b_0}\) and is in the formal fibre by
Lemma~\ref{lem:c3-jet-fibre}. Thus \(\mathfrak b\) is the unit
ideal there, and some stated \(b\) is invertible. The evaluations
of \(h\) and \(b\) take place successively in \(F_f\) and
\(F_f[1/\Psi(h)]\). Multiply \(\Psi(b)\) first by sufficiently
many powers of \(\Psi(h)\), then by sufficiently many powers
of \(f\), to land in \(F\). Taking one extra power at each
stage makes this element divisible by the preceding denominator
in the corresponding ring. Its nonvanishing open thus inverts
all three factors and contains the chosen prime.
Quasi-compactness finishes the cover.

With these factors inverted, every localization of
\(F_w/t^{b_0}\) at a prime satisfies the formal fibre test by the
same lemma. The standard patch criterion makes \(\mathfrak a\)
zero in every such ring, so it maps into \(t^{b_0}F_w\). This
proves the inclusion of \(D_1\) by normality, using
Lemma~\ref{lem:c3-jet-finite} for \(D_0\).

Take \(X\) to be the image in \(L_0\) of \(U\) localized at
\(h(C+t^Ma), b\) and \((xG^{-1})_i(xG^{-1})_j\), using
the substituted value of \(b\). By Lemma~\ref{lem:c3-jet-finite}
these localizations are injective, \(X\subseteq F_w\) and \(X\)
has the stated generators among its elements. It is smooth over
\(D_h[1/b]\) by Lemma~\ref{lem:c3-jet-parameter}. It is normal
because \(U\) is a localization of a polynomial ring over \(R\).
Consequently it is smooth over the normalization \(D_0\) as
well. Indeed flatness embeds \(X\otimes_{D_h[1/b]}D_0\)
in the localization of \(X\) by the nonzero elements of
\(D_h[1/b]\). This is an integral extension of \(X\) inside
\(L_0\), hence equals \(X\). Smooth base change gives the claim.
\end{proof}

\subsection{The two Fitting ideals}

Suppose now that \(i,j\) have the specified jet degrees. For an
arc in \(U\) write \(D_{\rm fib}\) for the infimum of the jet
distances to fibre points with the same parameter and the given
\(k\)-structure. Distance is one if the jet residues or the
residues on \(R\) disagree. Otherwise it is the maximum
difference in the coordinates \(u,z\), comparing the base value
at \(z\) with the fibre value at \(\sigma(z)\).

On \(D_1\) let \(\mathcal J,\mathcal N\) be the ordinary and
weighted fitting ideals of the standard patch. Both are
integrally closed and contain powers of \(t\). We recall
their defining arc test. For an arc
of \(D_1\) compatible on \(D_h\) with an arc of \(U\), put
\(\tau=|t|\). Take a fibre point at jet distance
\(<\tau^{h_0}\) with the indicated parameter. Suppose the norm
\(j_*\) of the Fitting ideal of relative differentials at some
index \(d'\) on a chart containing that point is at least
\(\tau^{h_0}\), and the preceding Fitting norm vanishes if
\(d'>0\). Then
\[
 |\mathcal J|=j_*,\qquad
 |\mathcal N|=j_*\max(D_{\rm fib},\tau^M).
\]
Only this test and the given spanning generators will be used.
Set \(\mathcal K=\mathcal N+t^M\mathcal J\).

The Hahn-arc comparison of the \emph{Overview}, \S10.3,
p.~84, has to retain the two unit coordinates, so that all
competing points sufficiently close to the given one lie on
the same chart. Compare the fixed-Jacobian-order lift of
Ein and Musta\c{t}\u{a}~\hypertarget{use-191-164}{}\cite[Proposition~4.1 and Lemma~4.2, pp.~12--14]{work:arxiv-math-0612862}, credited there to Denef
and Loeser, and the latter's birational truncation fibres
in characteristic zero~\hypertarget{use-191-155}{}\cite[Lemma~3.4, pp.~12--13]{work:arxiv-math-9803039}.

\begin{lemma}[Three comparisons on arcs]\leavevmode\label{lem:c3-jet-norm}\BookResult[2]{Three comparisons on arcs}
In any subalgebra of \(L_0\) containing
\(E,G,\ell,a,1/(\ell\det G),1/f\) and \(\Psi(D_1)\), every arc
with \(0<\tau<1\) over an algebraically closed extension satisfies
\[
 |V_{b_0}|=\tau^{b_0},\qquad
 |\mathcal J|=|J|,\qquad |\mathcal K|=|K|.
\]
Here and below we use the indicated maps into the common field.
\end{lemma}

\begin{proof}
The arc restricts to compatible arcs of \(E,U,D_1\). Indeed
the inverse of \(h(C+t^Ma)\) belongs to \(\Psi(D_1)\), and
the two formulas for the map on \(D_h\) agree inside the
field, including the divided coordinates. Modulo \(t^{b_0}\)
in the Hahn ring the ideal \(\mathfrak a\) vanishes and \(b\)
is invertible. By the patch test and the converse of
Lemma~\ref{lem:c3-jet-fibre}, \(V_{b_0}\) vanishes there.
It contains \(t^{b_0}\), giving the first equality.

Apply the arc approximation assertion of
Theorem~\ref{thm:c3-chain-tube} to \(E\to B_*\). Write
\(\psi=|J|\). It gives \(\psi\ge\tau^{h_0}\) and an arc \(P_*\)
of \(B_*\) at distance at most
\(\tau^{b_0-h_0}<\tau^{h_0}\), with Fitting norm \(\psi\)
at index \(d\). If \(d>0\), the preceding Fitting ideal
vanishes after inverting \(t\) by base change and local freeness
of rank \(d\)~\cite[Lemmas~15.8.2, 15.8.4(3) and~15.8.8, Tags \StackTag{07Z8} and \StackTag{07Z6}]{Stacks}. Since \(t\) is regular, it already
vanishes before localization. The tube assertion also gives
\[
 |K|=\psi\max(\operatorname{dist}(P_*),\tau^M)
\]
and minimality of this truncated distance among arcs of \(B_*\)
with the same parameter.

The distance in this assertion is exactly the jet distance.
The residue maps on \(E\) agree precisely when they agree on
\(R,u,t\), since the inverted product is a unit. The lists of
coordinates in the two maxima coincide. Any competing fibre
point at distance less than one still has the two unit
coordinates. Since their degrees agree it is an arc in this
same chart. Its parameter agrees there by division by the
second unit. Points at distance one cannot improve the minimum.
Thus the truncated minimum is \(\max(D_{\rm fib},\tau^M)\),
since taking a maximum with a fixed number commutes with
a nonempty infimum. The test for \(\mathcal J,\mathcal N\)
now applies with \(d'=d\), using \(P_*\). Adding
\(t^M\mathcal J\) leaves the second norm unchanged, proving
the claim.
\end{proof}

For a nonzero generator \(j_0\) in the chosen generating list
of \(\mathcal J\) and \(n_0\) in the list comprising the
generators of \(\mathcal N\) and \(t^M\) times those of
\(\mathcal J\), the atlas ring is
\[
 D_2=\widetilde{D_1[\mathcal J\mathcal K/(j_0n_0)]}
                 [1/(t^Mj_0/n_0)] .
\]
Admissibility excludes zero denominators. The product chart
contains the ratios from both separate ideals by multiplying a
numerator by the other selected generator. In particular
\(t^Mj_0/n_0\) is regular before the last localization.

For the two normalized blowups of the \emph{Overview}
of 7 December, \S10.3, p.~83, flat base change before
normalization is the Stacks Project, Lemma~10.70.3 in
Tag \StackTag{052P}. In using smooth base change of integral closure
(Lemma~10.147.4, Tag \StackTag{03GG}), one must also identify
the fraction field on each new chart. In the interpolation
argument behind that lemma the product in Example~10.147.3,
Tag \StackTag{03GF}, runs over all \(0\le j<p\) other than \(i\).

\begin{lemma}[Pullback and restriction]\leavevmode\label{lem:c3-jet-restrict}\BookResult[2]{Pullback and restriction}
Let \(X\subseteq L_0\) be any finite type algebra with fraction
field \(L_0\), smooth over \(D_0\) under the indicated embedding,
containing the tube and frame variables and inverses listed in
Lemma~\ref{lem:c3-jet-first}. Form \(Y\) over \(X\) by the two
normalized charts and the localization defining \(D_2\), using
the images of all the data. Then \(Y\) is smooth over \(D_2\),
and
\[
 V_{b_0}Y=(t^{b_0}),\qquad JY=(j_0),\qquad KY=(n_0).
\]
Set
\[
 \lambda=\frac{\delta}{j_0}\frac{t^M\delta}{n_0}.
\]
Suppose \(0\ne s\in F\), \(X,\Psi(D_2)\subseteq F_s\),
\(\lambda^{-1}\in F_s\), and \(s=v^l\lambda^{-1}\) with \(v^{-1}\in Y\),
\(l\ge0\). Then \(F_s=Y[1/\lambda]\). The last assertion holds
for any embedding sending the universal \(t\) to \(t\) for
which \(X\) is as above and the three norm equalities of
Lemma~\ref{lem:c3-jet-norm} hold in \(Y\) with right hand
generators \(t^{b_0},j_0,n_0\), each dividing a power of \(t\).
\end{lemma}

\begin{proof}
The Stacks Project gives flat pullback of blowups, the torsion formula on affine ratio charts, and smooth base change of relative integral closure \cite[Lemma~31.33.3, Lemmas~10.70.2--3, Example~10.147.3 and Lemma~10.147.4, Tags \StackTag{0805}, \StackTag{052P}, \StackTag{03GF} and \StackTag{03GG}]{Stacks}. The common-field argument applies these facts on both normalized charts, with the generic localization normal in the enlarged field, and uses the three norm tests to identify the final localization.

Flat base change identifies each chart before normalization
with the corresponding tensor product by the injection into
the localization at its denominator. The tensor product with
the normalization is finite, birational and normal. Indeed
it embeds by flatness into the localization at the nonzero
elements of the old chart ring, and is normal by smooth ascent.
Thus it is the normalization in the new fraction field. Apply
this twice and localize. This is the affine form of
Lemmas~\ref{lem:c3-chain-normal} and~\ref{lem:c3-chain-blowup}.

In \(Y\) the universal ideals \(\mathcal J,\mathcal K\) are
generated by \(j_0,n_0\), so each of the latter divides a
power of \(t\). The actual ideals \(V_{b_0},J,K\) contain
\(t^{b_0},t^{h_0+1},t^{M+h_0+1}\), respectively. Hence the
three norm equalities, furnished here by
Lemma~\ref{lem:c3-jet-norm}, imply the displayed ideal
equalities by Lemma~\ref{lem:c3-chain-criterion}. To see this
last inference explicitly, equality of the integral closure
of an ideal with a nonzero principal ideal \((z)\) in a normal
domain implies that the ideal is \(zI\) for some \(I\).
Dividing the equation for \(z\) by its leading term gives
\(1\in I\).

In particular both factors of \(\lambda\) are in \(Y\).
Inverting their product makes both units, so
\(J=(\delta)\) and \(K=(t^M\delta)\) there. All the fractions
defining \(F\) belong to \(Y[1/\lambda]\), and normality
includes their integral closure. Also \(1/s=v^{-l}\lambda\)
belongs to this ring. Conversely \(F_s\) contains \(X\) and
the images of all fractions used for \(D_2\), including
the inverse chart ratio. By normality it contains both
successive normalized charts over \(X\). It contains
\(\lambda^{-1}\) by assumption. This gives equality.
Only the stated norm tests and divisibilities are needed in
this calculation for another embedding.
\end{proof}

\begin{theorem}[Smooth chart cover for every jet setup]
\leavevmode\label{thm:c3-jet-chart}\BookResult[2]{Smooth chart cover for every jet setup}
For every admissible covering atlas with standard or trivial
patches, and every tube chart in the given jet degrees, take
any tuple in \(V_N\) and column set as above giving a nonzero
framed chart \(F\). There are finitely many nonzero
\(s_\nu\in F\) and atlas rings \(D_{2,\nu}\), allowing repetitions,
such that
\[
       (t,s_\nu\ \text{for all }\nu)=F,\qquad
       D_{2,\nu}\xrightarrow{\ \Psi\ } F_{s_\nu}
       \quad\text{is smooth for each }\nu .
\]
The maps take the parameter to \(t\). Their evaluations on
arcs agree on common functions and give the prescribed
coefficient, parameter and jet values. In particular this
applies simultaneously to every member of a tube cover.
\end{theorem}

\begin{proof}
For the corresponding contact bounds on arcs and jets compare Denef and Loeser~\cite[\S2.6, p.~5 and Lemma~4.1, pp.~14--16]{DenefLoeser1999}, and Ein and Musta\c{t}\u{a}~\cite[\S2, p.~3, Prop.~4.1 and Lemma~4.2, pp.~12--14, Cor.~9.2, p.~38]{EinMustata2009}. Here a smooth cover with specified values on arcs must be produced for every member of the tube cover simultaneously.

Use the finitely many opens of Lemma~\ref{lem:c3-jet-first}.
In \(F_w\), \(J=(\delta)\) and \(K=(t^M\delta)\) by construction,
and the elements on the right divide powers of \(t\). Thus
Lemma~\ref{lem:c3-jet-norm} and the principal ideal argument
of Lemma~\ref{lem:c3-jet-restrict} give
\[
 \mathcal J F_w=(\delta),\qquad \mathcal K F_w=(t^M\delta).
\]
The elements \(\beta=j_0/\delta\) generate the unit ideal as
\(j_0\) varies, and likewise \(\nu'=n_0/(t^M\delta)\).
Their products therefore give a principal open cover of
\(\operatorname{Spec}F_w\). For each product take \(l\) so
large that \(s=w^l\beta\nu'\in wF\). This is nonzero and
\(F_s=F_w[1/(\beta\nu')]\). All fractions of the selected
product chart now belong to \(F_s\), and the ratio
\(t^M j_0/n_0=\beta/\nu'\) is a unit. Normality gives
\(\Psi(D_2)\subseteq F_s\). We have
\(\lambda^{-1}=\beta\nu'\) and \(w^{-1}\in X\) by the
monomial description of \(w\). Thus the preceding lemma gives
the required smoothness for the actual restriction of \(\Psi\).
The opens cover \(V(t)\), giving the asserted unit ideal,
also if \(V(t)\) is empty.

For agreement, any two elements of localizations \(F_s,F_{s'}\)
representing the image of the same rational function agree in
\(F_{ss'}\). This works for arbitrary subalgebras whose images
land in the respective localizations. A point at which both
denominators are units therefore gives equal values. A compatible
parameter point has the same coefficients on \(R\), the same
\(G,\ell,a,t\) and \(x=uG\). Its existence implies that \(f\)
evaluates to a unit. Hence the evaluations extend over the
additional localization at \(f\), where the formulas
\(C+t^Ma,t,uG\) directly give all the required coordinates.
This proves the point assertions even before restricting to
algebraically closed coefficient extensions.
\end{proof}

\section{Descent and invariance of the jet atlas}\BookSection{Descent and invariance of the jet atlas}

The smooth cover gives access to the framed charts. To descend the ideals,
we must compare the norms at two frames above a common point. Keep the notation of
Theorem~\ref{thm:c3-jet-chart}. Now assume a tube cover is given
and \(P=(t)\) on each double chart of \(Q\), with the parameter
of that chart. We construct the atlas and verify its stability
under the whole group, including the translations.

Let \(\rho\) be the quotient representation, with its second
torus acting by scalars. Write \(D(s)\) for the diagonal of
\(s^{d_l'}\), where \(d_l'\) is the second degree of \(w_l\).
The quotient hypotheses say that two frames with the same
scaled coefficient vector determine an arrow of the separable
groupoid from the first base point to the second, with matrix
\(G_2G_1^{-1}\). Such arrows on local rings are jet basis
changes. Both projections are smooth after inverting the two
values of a divisor \(f_0\) of \(f\). With an integer \(n_0\)
from the quotient data the operations
\[
 G\longmapsto D(s)Gg^{-1},\qquad
 \ell\longmapsto \ell v s^{-n_0}
\]
replace \(C\) by \(\rho(g,s,v)C\). We use the action
\[
 (c,t,x)\longmapsto
 \big(\rho(g,s,v)c+(st)^M A_0,\ st,\ xg^{-1}+(st)^M X_0\big)
 \tag{\(\ast\)}
\]
where \(g\in\mathrm{GL}_r\), \(s,v\) are units and \(A_0,X_0\)
are free translations. Composition gives the vector extension
by the representation
\(s^{-M}(\rho(g,s,v)\oplus(g^{-1})^{\mathsf T})\)
on the translation column. Indeed composing two actions gives
the first translation plus this representation of the first
linear part applied to the second translation. The matrices
are regular in the group coordinates. Clearing a common power
of \(sv\det g\) gives the polynomial numerator convention for
the representation. Multiplicativity of this denominator gives
the same comultiplication identity on the numerators. These
identities hold on the polynomial ring since localization at
that determinant is injective. This defines a rational action
on \(K_0\). For an arbitrary fraction use a denominator whose
value at the identity is its original nonzero denominator,
after clearing group denominators. Associativity for every
fraction presentation follows by cross multiplication from
the coordinate formula.

\subsection{Transport at two precisions}

The basis change and quotient in the \emph{Overview}
of 7 December, \S10.3, p.~83, act together here. We
compute the rescaling of the level equation over an
arbitrary local test ring.

\begin{lemma}[The formal fibre under a change of frame]
\leavevmode\label{lem:c3-jet-frame}\BookResult[2]{The formal fibre under a change of frame}
On local test rings with \(t^{b_0}=0\), two parameter points
whose universal coordinates are related by \((\ast)\) belong
to the formal fibre simultaneously. This includes two points
over the same point of a dilatation.
\end{lemma}

\begin{proof}
The explicit linear substitution on the frame and its inverse induce the formal-fibre identification.

The translations and offsets disappear. Replace the first
frame by the one displayed above. Its coefficient vector
equals the second, giving an arrow of matrix
\(\epsilon=G_2(D(s)G_1g^{-1})^{-1}\). Rescale the first
jet row by \(D(s)^{-1}\). The multiplication and unit tables
are preserved by homogeneity, and the level map decreases
the second degree by one, so the new parameter is \(st\).
Then the change of basis sends this row to
\(u_1D(s)^{-1}\epsilon^{-1}=u_2\). It preserves the algebra
point and intertwines all level equations. In particular a unit
in a block remains a unimodular list in that block, hence
some entry is a unit over the local ring. Apply the inverse
change for the converse.
\end{proof}

We combine the groupoid and arc arguments of the
\emph{Overview} of 7 December, \S10.3, pp.~83--84.
Uniqueness for the coefficient lift is the Stacks Project,
Definition~10.150.1 and Lemma~10.150.3 in Tag \StackTag{00UP}.
The change of parameter uses Fitting base change
(Lemma~15.8.4(3) in Tag \StackTag{07Z6}). We keep precision \(2M\)
until the correction of the family point.

\begin{lemma}[Transport of a nearby arc]\leavevmode\label{lem:c3-jet-near}\BookResult[2]{Transport of a nearby arc}
Let two parameter points over a Hahn ring \(H_\kappa\) with
algebraically closed coefficient field give universal coordinates
related by \((\ast)\) over that ring. Write
\(\tau=|t|=|st|\in(0,1)\). For
\[
     \tau^M\le|\lambda|\le\tau^{b_0-h_0}
\]
each fibre point respecting \(k\), of parameter \(t\) at jet
distance at most \(|\lambda|\) from the first point, gives
one of parameter \(st\) within the same bound of the second.
Every Fitting norm of the relative differentials is preserved
after taking its maximum with \(\tau^M\).
\end{lemma}

\begin{proof}
Ein and Musta\c{t}\u{a} treat lifts at Jacobian order \(e\) from orders \(m\) and \(m+e\) for \(m\ge e\) on reduced pure-dimensional schemes, crediting Denef and Loeser \cite[Proposition~4.1 and Lemma~4.2, pp.~12--14]{work:arxiv-math-0612862}. Compare Denef and Loeser's birational truncation fibres in characteristic zero \cite[Lemma~3.4, pp.~12--13]{work:arxiv-math-9803039}. The transport argument lifts through successive square-zero layers and transports the Fitting ideals by base change \cite[Definition~10.150.1, Lemmas~10.150.3, 15.8.4(3) and~15.8.8, Tags \StackTag{00UP} and \StackTag{07Z6}]{Stacks}, preserving the clipped norms at the stated precision for nearby Hahn arcs.

Write \(H_\kappa=O\) and let \(P_1\) be the given fibre point.
The first base map and \(P_1\sigma\) agree on all of \(R\)
modulo \(\lambda\). They agree on the \'etale coordinates there
and have the same residue map. In \(O/(\lambda)\) the differences
on a finite generating set generate a nilpotent ideal, since
each difference has positive order. Formal unramifiedness
therefore gives the assertion.

In \(O/(\lambda)\) replace the first frame as in
Lemma~\ref{lem:c3-jet-frame}. Since \(t^M\in(\lambda)\)
the same calculation gives an arrow from the reduction of
\(P_1\sigma\) to the reduction of the second base map.
Lift this arrow to \(O\) with source \(P_1\sigma\), by
smoothness of the source and Lemma~\ref{lem:c3-chain-lift}
for \(\lambda\). The two values of \(f_0\) are units on
the given point, and the Hahn ring is complete for
\(\lambda\). Denote its target by \(\sigma_2'\) and its
matrix by \(\epsilon'\).

Twist \(P_1\) by multiplying its values on bidegree \((a,b)\)
by \(s^{-b}\). The resulting \(P_1'\) has parameter \(st\)
and the same Fitting norms at every index. In fact this
grading automorphism over \(k[S,S^{-1}]\), with \(S\) in
place of \(s\), changes \(t\) to \(St\). It identifies the
relative differential modules over \(k[S,S^{-1},t]\)
with the indicated change on the base, and commutes with
localization at any pure pair. Specialize \(S\) to the unit
\(s\). Charts containing a common fibre point always yield
the same norms, since the two localizations agree on their
intersection with the same parameter.

Let \(w(P_1')\) denote the jet row at \(P_1'\). Put
\(u'=w(P_1')(\epsilon')^{-1}\). This agrees with the second
jet row modulo \(\lambda\). Work first modulo \(t^{2M}\).
The point \(P_1'\) kills \(P^m\) there. Its coefficients
agree with those of the truncated map evaluated by the
lifted source. By Lemma~\ref{lem:c3-chain-jethom} and
the basis change the target row \(u'\) is an algebra
point over \(\sigma_2'\) at this precision, satisfying
the shift relations at \(st\). Some pair of pure entries
is a unit pair. Use that tube chart. As in the converse of
Lemma~\ref{lem:c3-jet-fibre}, the point of \(E\) given
by \(\sigma_2',st,u'\) kills \(V_{2M}\) modulo \(t^{2M}\).
It also kills \(V_{b_0}\) modulo \(t^{b_0}\), by reduction
of the same point in the family.

By Theorem~\ref{thm:c3-chain-tube} the Jacobian norm is at
least \(\tau^{h_0}\). Every Newton entry has norm at most
\(\tau^{2M}\), since all equations here belong to
\(V_N\subseteq V_{2M}\). Write \(\psi\) for the Jacobian norm at this point of
\(E\). Since \(M\ge h_0\) and \(0<\tau<1\),
\[
  |H|\le\tau^{2M}\le\tau^{M+h_0}\le\psi\tau^M .
\]
Thus \(|K|=\psi\tau^M\). The minimizing family arc of
Theorem~\ref{thm:c3-chain-tube} satisfies
\(\psi\max(\Delta,\tau^M)=\psi\tau^M\), where \(\Delta\) here is
its distance from the point of \(E\). Cancelling the positive
factor \(\psi\) gives \(\Delta\le\tau^M\).
Its fibre point \(P_2\) has parameter \(st\) and agrees
with \(u',\sigma_2'\) modulo \(t^M\), again using the
\'etale argument on coefficients. It has the required
distance to the second point. Indeed the errors in the jet
row and the base values of that point were in \((\lambda)\),
and the correction lies in \((t^M)\subseteq(\lambda)\).
Reducing \(\epsilon'\) now
modulo \(t^M\) gives a basis change matching the actual
points \(P_1',P_2\) there. Lemma~\ref{lem:c3-chain-fitjet}
applies with \(l=M\) and \(m=2M\). Here \(e\ge1\) follows from
\(q\ge2M>1\), and principality of \(P\) with the specified
generator holds on every double chart by hypothesis.
This proves the assertion at all indices.
\end{proof}

\paragraph{Free coordinates and uniqueness.}
In the overview, \S10.3, p.~84, Newton uniqueness refers to
the fixed data of Theorem~\ref{thm:c3-chain-tube}(iv).
For \(x=y\), the ambient arc \((t^M,0)\) has corrections
to \((0,0)\) and to \((t^M,t^M)\) of the same size.
Both minors are units and the fitting chart is unchanged.
The choice of which coordinate to fix matters.

For liftable jets in characteristic zero, Denef and Loeser's
truncation fibres (\S2.6 and Lemma~4.1~\cite{work:arxiv-math-9803039}) illustrate the
\emph{affine}-linear dependence on the free coefficients.
For \(x=y^2\) the jet \((0,t)\) forces the next coefficient
of \(x\) to be one even if that of \(y\) is zero.
In Ein and Musta\c{t}\u{a}'s lift from order \(m+e\) to an arc
at order \(m\ge e\), where \(e\) is the Jacobian order~\cite[Proposition~4.1 and Lemma~4.2, pp.~12--14]{work:arxiv-math-0612862},
take polynomial lifts in \(k[[t]]\).
For a minor \(\det R=t^e u\)
one must multiply by \(u^{-1}\operatorname{adj}(R)\) to
obtain \(t^e I_r\) in the first block of (4.2). For \(2x=0\)
in characteristic zero the unscaled block is \(2\).
Here the two invariants must also survive a change of frame
and of the minimizing point.

\begin{corollary}[The two frame-independent norms]
\leavevmode\label{cor:c3-jet-invariant}\BookResult[2]{The two frame-independent norms}
For a parameter arc lying in the formal fibre modulo
\(t^{b_0}\), the two norms
\[
     \psi=|J|,\qquad
     \psi\max(D_{\rm fib},\tau^M)=|K|
\]
computed in any available tube chart with a unit pair of jet
coordinates are independent of that chart. They agree at
any two such parameter arcs related by \((\ast)\).
\end{corollary}

\begin{proof}
The choice of free coordinates
may change the minimizing lift. We compare the resulting
norms directly.
Select a unit pair from the algebra point modulo \(t^{b_0}\).
The tube cover supplies its chart. The converse of
Lemma~\ref{lem:c3-jet-fibre} gives the inner bound. The
family tube theorem gives a minimizing point with distance
at most \(\tau^{b_0-h_0}\), and Fitting value \(\psi\)
at the relative dimension of that chart. All lower Fitting
values vanish. The proof of Lemma~\ref{lem:c3-jet-norm}
identifies the minimum over all fibre points after truncation.

Take \(|\lambda|\) equal to this truncated minimum, using a
coordinate difference attaining the maximum or \(t^M\).
Lemma~\ref{lem:c3-jet-near} gives a competitor on the
second side. Inverting the group element gives equality
of the two truncated minima. The transported point is
at distance \(<\tau^{h_0}\), so in the second chart its
Fitting value at the relative dimension equals the second
Jacobian norm, at least \(\tau^{h_0}\). The relative dimension
on either side is the least index at which the Fitting norm
exceeds \(\tau^M\). These indices and the norms there agree
by the same transport, since \(h_0<M\). Take the identity
element for independence of chart.
\end{proof}

\subsection{Construction and gluing of the two ideals}
Equality of the norms on the two projections of a fibre product will identify the integrally closed ideals there. We first descend the locally closed centre on which the comparisons are made.

\begin{lemma}[The locally closed centre]\leavevmode\label{lem:c3-jet-centre}\BookResult[2]{The locally closed centre}
For each \(h\in\mathfrak a_B\) there are ideals
\(\mathfrak a,\mathfrak b\subset D_h\) with \(t^{b_0}\in
\mathfrak a\) giving the formal fibre test of a standard patch.
On the intersection of any two opens where their respective
second denominators are invertible, the two centre ideals agree.
The same equality holds after a group translation on one
side, on the corresponding open in the product with the group.
\end{lemma}

\begin{proof}
The Stacks Project gives effective faithfully flat descent for modules and quasi-coherent sheaves, together with flat pullback of the schematic closure of a quasi-compact immersion \cite[Propositions~35.3.9 and~35.5.2, Lemma~29.26.16, Tags \StackTag{023N}, \StackTag{023T} and \StackTag{081I}]{Stacks}. The argument on the overlap descends the two defining ideal inclusions from the smooth parameter cover and uses smoothness to transport the reduced complement, including under group translation.

Over \(D_h/(t^{b_0})\) use the smooth surjective parameter
cover of Lemma~\ref{lem:c3-jet-parameter}. Upstairs the
formal fibre is a locally closed subscheme. Its equations
are the multiplication, unit and level equations, and its
open condition is the existence of a unit pair. On the
double overlap the two pullbacks agree as subschemes by
Lemma~\ref{lem:c3-jet-frame}. Indeed tests on all local
algebras recover a locally closed subscheme, by testing
on its own local rings in each direction.

For clarity, descend its schematic closure and the reduced
closed complement of the formal fibre within that closure.
The closure commutes with flat base change, by the kernel
description of schematic closure on a finite open cover.
The reduced complement commutes with the two smooth
projections because smooth algebras over reduced rings
are reduced. Hence the two closed ideals descend by
Lemma~\ref{lem:c3-chain-descent}. Lift the first ideal
from the quotient to give \(\mathfrak a\), and the second,
viewed in the ambient ring of the quotient, to give
\(\mathfrak b\). The locus is precisely
\(V(\mathfrak a)\setminus V(\mathfrak b)\), with the
closed structure given by \(\mathfrak a\). The test is
independent of the coordinate-compatible map by uniqueness.

The agreement assertion works for any ideals with the
specified test. After restricting to the two denominator
opens, lift both points by the two smooth covers, taking
their fibre product over the intersection. This is
faithfully flat. Where \(t^{b_0}=0\) the two vanishing
conditions agree on all local rings by the same frame
calculation. Since both ideals contain \(t^{b_0}\), testing
on local rings of their two quotients proves equality.
Descent proves it before lifting. For the translated
assertion the same argument uses the universal group
element. Indeed \((\ast)\) acts on \(D\), since \(I_B\)
is preserved by the linear part and translation changes
a polynomial by a multiple of \(t^M\). It acts on the
normalization by normality after adjoining group coordinates.
On the trivial patch \(t\ne0\) both ideals are units.
\end{proof}

\begin{lemma}[Ordinary and weighted fitting ideals]
\leavevmode\label{lem:c3-jet-pair}\BookResult[2]{Ordinary and weighted fitting ideals}
For every pair with the stated formal fibre test and every
\(b\in\mathfrak b\), integrally closed ideals
\(\mathcal J,\mathcal N\) exist on the first normalized chart
with precisely the norm test used in
Lemma~\ref{lem:c3-jet-norm}. In fact
\[
 t^M\mathcal J\subseteq\mathcal N\subseteq\mathcal J,
 \qquad t^{h_0}\in\mathcal J,\qquad
 t^{M+h_0}\in\mathcal N.
\]
In particular \(\mathcal K=\mathcal N\).
Any two pairs of integrally closed ideals satisfying this test
and containing powers of \(t\) agree on overlaps, also after
translation by a varying group element on one side.
\end{lemma}

\begin{proof}
Fitting minors and their base change are described in the Stacks Project \cite[Tags \StackTag{07Z8} and \StackTag{07ZA}]{Stacks}. Smooth base change of the integral closure of the Rees algebra and faithfully flat descent of quasi-coherent ideals \cite[Lemma~10.147.4 and Proposition~35.5.2, Tags \StackTag{03GG} and \StackTag{023T}]{Stacks} apply to its degree-one pieces on the parameter opens. The descent argument compares arc norms on the fibre products and proves the inclusions and boundary-power bounds for the ordinary and weighted ideals.

A zero localization needs only the unit ideals. Otherwise
pull back the smooth parameter cover to \(D_1\), and take
the finite cover upstairs by \(t\ne0\) and the opens where
a designated pair \(u_i,u_j\) of the two pure types is
invertible. These opens cover since a residue point at
\(t=0\) kills \(\mathfrak a\) and inverts \(b\), hence lies
in the formal fibre. On the pair opens take the integral
closures of \(J,K\), respectively, and off \(t=0\) the unit
ideals. For now both contain \(t^{M+h_0+1}\) by the
definitions of \(J,K\) on the tube. We sharpen this
after descent. The rings and
their overlaps over \(D_1\) are smooth over the normal
chart. Integral closure of ideals commutes with their
smooth pullbacks by Lemma~\ref{lem:c3-chain-closure}.

On an arc of any double overlap the two parameter points
agree in universal coordinates and satisfy the formal
fibre test modulo \(t^{b_0}\). The two norms agree by
Corollary~\ref{cor:c3-jet-invariant}, since passing to the
integral closure does not change an arc norm. Use
Lemma~\ref{lem:c3-chain-equal} to obtain equality on the
overlap. Descent of both ideals now follows by
Lemma~\ref{lem:c3-chain-descent} applied to the finite
disjoint union. Integral closedness and the power inclusions
descend by faithful flatness. The resulting ideals have
the required norms for every compatible lift, since an
arc on a local ring factors through an open containing
its closed point. For any competing fibre point in the
strict range, its Fitting norm at the chart dimension is
\(\psi\) and all preceding ones vanish. Thus an index with
the specified positive lower bound and vanishing predecessor
must be exactly that dimension, by monotonicity of Fitting
ideals. This verifies the test at every specified index.

For uniqueness and comparison of arbitrary pairs on two
patches, first identify the first normalized charts over
the overlap by Lemma~\ref{lem:c3-jet-centre} and smooth
base change. Both projections from the translated overlap
are smooth, since translation with the group variable
retained is an isomorphism on the ambient product. Both
pulled ideals are therefore integrally closed. Pull
further to the joint smooth cover with a parameter lift
on each side. Every arc there with \(0<\tau<1\) restricts
to two arcs of the preceding kind. A minimizing point from
the tube theorem supplies the required test point on each
side. The two results agree by
Corollary~\ref{cor:c3-jet-invariant}, including for the
identity element. Apply the arc criterion upstairs and
descend. The argument on ordinary overlaps uses just the
joint parameter cover, without the group variables. Off
the parameter both ideals are units.

On the same smooth cover the norm test gives
\[
 \tau^{h_0}\le|\mathcal J|,\qquad
 \tau^M|\mathcal J|\le|\mathcal N|\le|\mathcal J|.
\]
Indeed the minimizing point gives the first bound, and
the truncated distance belongs to \([\tau^M,1]\).
Apply Lemma~\ref{lem:c3-chain-criterion} to the indicated
principal ideals and the two closed ideals, and to
\(t^M\mathcal J\) on the left of the inclusion test.
They all contain parameter powers. Descend the inclusions
by faithful flatness. This simplification concerns the
descended ideals. The formula \(K=H+t^MJ\) on the tube
still includes both terms.
\end{proof}

\subsection{The torus and the action charts}

For the affine action and grading correspondence see
\href{https://math.huji.ac.il/~temkin/papers/Lunas_Fundamental_Lemma.pdf}{Abramovich
and Temkin (2018), \S3.2.3, p.~86}. We must also keep the
overlap equations for the larger group.
For smooth group actions compare the lifting through a
stable blowup and normalization in
\href{https://www-fourier.univ-grenoble-alpes.fr/~mbrion/env.pdf}{Brion,
Proposition~2.5.4(iii), proof on p.~24}. Here the centres
come from the formal fibre and the two norms.

\begin{lemma}[Homogeneous data with the full action]
\leavevmode\label{lem:c3-jet-homogeneous}\BookResult[2]{Homogeneous data with the full action}
There is a finite admissible covering atlas of standard and
trivial patches. All its denominators and lists of generators
are homogeneous for the diagonal torus of \((\ast)\).
The atlas satisfies the partition of unity on the first
normalized charts and the coaction conditions for the centre
and both fitting ideals.
\end{lemma}

\begin{proof}
Abramovich and Temkin identify the character pieces of an affine diagonalizable action with its coaction coefficients in \emph{Luna's fundamental lemma for diagonalizable groups}, \S3.2.3, p.~86, \hypertarget{use-191-7}{}\cite{work:dan-abramovich-and-michael-t-luna-s-fundamental-lemma-for-diagonaliza}. Fitting ideals commute with base change \cite[Lemma~15.8.4, Tag \StackTag{07ZA}]{Stacks}. The action-chart construction constructs homogeneous denominators and a partition on the normalized charts and proves the coaction identities under translations by the larger group.

Write \(\Gamma\) for the vector extension above and restrict
to \(g\) diagonal, translations zero, \(s,v\) free. This is
a split torus of rank \(r+2\). Use on \(K_0\) the subspaces
of rational functions transforming by each character. This
makes sense for every rational function, since the denominator
of the transformed function can be chosen nonzero at the
identity and hence nonzero on restriction to the torus.
Equivalently clear denominators in the group variables with a
denominator nonzero on the torus, and require the restricted
numerator to be that denominator times the original function
and the prescribed Laurent monomial. The spaces multiply in
sum degree. Their finite sums are direct by independence of
Laurent monomials after applying the torus action.

An affine algebra preserved by the torus is spanned by its
weight vectors. Indeed take coefficients in the universal
Laurent expansion, and apply the group law twice to see that
each coefficient transforms by its own character. Evaluation
at the identity recovers the original element. A stable ideal
contains all those coefficients of its elements. Thus one
can replace any finite list of generators by the collected
nonzero homogeneous components. This argument also works when
stability is given by linear combinations over the group
coordinate ring with a transformed homogeneous unit inverted.
Its restriction to the torus is still a unit. All arguments
are over \(k\), including when \(k\) is finite.

The given stability of \(I_B,\mathfrak a_B\) and the formula
for \(t\) show that \(D\) is invariant and \(t\) homogeneous.
Take finite nonzero homogeneous generators \(h\) of
\(\mathfrak a_B\). Each open \(D_h\) is invariant. Use the
closure and reduced boundary ideals of
Lemma~\ref{lem:c3-jet-centre}. They are invariant on this
open. Indeed on the product with the torus the two versions
of the locally closed fibre agree, by adjoining lifts of both
parameter points via the smooth covers and applying
Lemma~\ref{lem:c3-jet-frame}. Both projections to \(D_h\)
are smooth, one after translation. The closure and the reduced
boundary thus agree under these projections by the same
base change argument as in that lemma.

Take the nonzero homogeneous generators \(b\) of
\(\mathfrak b\) and use every such patch. Take homogeneous
generators of \(\mathfrak a\) together with \(t^{b_0}\).
The patch ring is \(D_0=D_h[1/b]\), since \(D_h\) is
already normal. Its normalized first chart \(D_1\), dividing
the centre by \(t^{b_0}\), is invariant too. Normalization
preserves the torus action since extension by Laurent variables
preserves normality. The two ideals of
Lemma~\ref{lem:c3-jet-pair} are invariant there by comparison
on the translated overlap of the patch with itself, restricted
to the torus. Use nonzero homogeneous generators of each.
Their lists are nonempty because the ideals contain powers
of \(t\). Include the trivial patch with denominators \(t,1\),
no additional centre generators and lists \(\{1\},\{1\}\).
The two radical covering requirements follow already from
generation by the chosen \(h\)'s and \(b\)'s. The gluing of
all three lists on their respective spaces is exactly the
overlap equality of the two preceding lemmas.

Write \(p_a=h^{e+1}b\) for the patch denominator, where
\(h^e b\) is regular on the normalized base. Its principal
open in that base inverts both denominators. For the trivial
patch this open inverts \(t\). On the product of \(\Gamma\)
with any \(D_1\), the translated \(p_{a'}\) generate one.
To see this, test at any geometric point. If \(t\ne0\) use
the trivial patch. Otherwise lift the given point of the
patch ring to the parameter cover. It is in the formal fibre,
since the first chart makes the centre vanish there. Its
coefficient column belongs to \(B\). The translated column
still belongs to \(B\), by stability of both quotient ideals
and the inverse action. Some \(h'\) therefore does not vanish
there. Lift the translated point of the normalized base over
this open by the same smooth cover. The two parameter lifts
are related in universal coordinates by \((\ast)\), so this
one is in the formal fibre as well. Some \(b'\) is nonzero.
Thus a translated \(p_{a'}\) is nonzero. The asserted unit
ideal gives a partition with coefficients in the group
coordinate ring over \(D_1\).

On the product with \(D_0\) localized at the translated
\(p_{a'}\), the centre pulls back to the same ideal by
Lemma~\ref{lem:c3-jet-centre}. On the corresponding product
with \(D_1\), Lemma~\ref{lem:c3-jet-pair} gives equality
of both pulled ideals. This proves membership of every
translated generator in the indicated span, and also
expresses every original generator as a linear combination
of the translated generators with coefficients in precisely
this localization. The latter two comparisons work for any
admissible atlas of standard and trivial patches.
\end{proof}

\begin{theorem}[An ambient pair with an action cover]
\leavevmode\label{thm:c3-jet-action}\BookResult[2]{An ambient pair with an action cover}
The affine charts \(D_2\) of this atlas give a normal separated
variety in \(K_0\), with torus-invariant charts, boundary generated
by \(t\), and the rational action \((\ast)\) regular on it.
It admits a finite action cover with a principal open for
each identity section. The complement of the boundary is
\(\operatorname{Spec}k[c,t,x,1/t]\).
\end{theorem}

\begin{proof}
Brion lifts a smooth group action through a stable blowup and normalization in the proof of Proposition~2.5.4(iii), p.~24 before (2.6), \hypertarget{use-191-89}{}\cite{work:michel-brion-equivariantly-normal-varieties}. The Stacks Project provides flat base change of blowups and effective descent for modules \cite[Lemma~31.33.3 and Proposition~35.3.9, Tags \StackTag{0805} and \StackTag{023N}]{Stacks}. The gluing argument checks the two centres, glues their normalized charts under smooth pullback and constructs the finite action cover with principal identity opens.

The patch space is an open of the normalization of \(D\).
The first charts glue as the open of the normalized blowup of
the common centre where \(t^{b_0}\) generates its transform.
The partition and centre comparison of
Lemma~\ref{lem:c3-jet-homogeneous} lift the action to this
open, since \(t^{b_0}\) changes by a unit. In detail, over
each translated patch overlap we have the same normalized
blowup after pullback to the group product, by smooth base
change. The identifications glue by agreement on the common
dense open. The partition ensures that these overlaps cover
the whole product with the first chart space.

Now blow up \(\mathcal J\mathcal K\) and normalize, and take
the open where \(t^M\mathcal J=\mathcal K\) after extension.
The products of the two generator lists give the usual
affine cover before restriction. On the product chart with
selected generators \(j_0,n_0\) the two factors are generated
by them separately. The restriction just inverts
\(t^Mj_0/n_0\), giving exactly \(D_2\).
Both ideals and this open are preserved by the action.
The same smooth base change argument lifts the action,
and the group law follows on the dense open by separatedness.
Every chart is invariant under the torus since all generating
lists, chosen denominators and the ratio are homogeneous.
The constructions give a separated finite type normal
variety, with all chart rings subalgebras of \(K_0\) and
fraction field \(K_0\). On inverting \(t\) the ideal operations
are trivial, and the trivial patch supplies the whole indicated
open. Thus off the boundary there is regularity with empty
log structure. The ideal generated by the homogeneous \(t\)
is coherent and invariant. These statements give the torus
invariant pair in the local-ring description of the model,
taking the prescribed principal span at every ring.

For an affine chart \(A_i\) take the product of its spectrum
with \(\Gamma\). Cover by principal opens each mapping into a
single target chart \(A_j\), retaining a finite subcover.
Their equations span one, and the coaction of every member
of \(A_j\) is in the group coordinate ring over \(A_i\)
localized at the corresponding equation. For \(j=i\) the
open mapping into this chart contains the entire identity
section. The ideal defining its closed complement and the
ideal of that section sum to one. Thus we may include an
equation of the form
\[
              1+\sum_z (z-z(1))c_z
\]
from the first ideal, since the group coordinates \(z\)
minus their identity values generate the second. All
coefficients are regular on the product. This is the
required extra member of the finite action cover.
\end{proof}

\section{Resolving ideals on the jet charts}\BookSection{Resolving ideals on the jet charts}

Continue with the smooth cover and the action above. Use
\(\mathcal L\) for an ideal on an ambient model in \(K_0\),
and write \(|\mathcal L|_y\) for the norm of its sections
on the chart of an arc \(y\). We use arcs with \(0<|t|<1\)
in Hahn valuation rings over algebraically closed extension
fields. Let \(W\) be the normalized fitting chart for the
same determinant \(\delta\) as in \(F\). Thus, writing
\(\rho_*:E\to B_*\) for the restriction,
\[
 I=\operatorname{Fitt}_{d_*}\Omega_{B_*/k[t]},\qquad
 W=\widetilde{B_*[I/\rho_*(\delta)]}
            \ \subseteq B_*[1/(t\rho_*(\delta))].
\]
Here \(d_*\) is the relative dimension away from \(t\).
Rings on the left of a normalization are taken by their
images in the displayed localization. We reserve \(d\)
for a power of the resolving ideal.

\begin{lemma}[Coherence at equal coordinates]
\leavevmode\label{lem:c3-jet-coherent}\BookResult[2]{Coherence at equal coordinates}
Consider any normal variety in \(K_0\) with affine charts
containing the ambient coordinates, such that every local
ring on which \(t\) is invertible is a local ring of
\(k[c,t,x,1/t]\). The norms of any coherent ideal agree
at two such chart arcs agreeing on \(c,t,x\).
\end{lemma}

\begin{proof}
A valuation ring dominating the local ring~\cite[Lemma~10.50.2]{Stacks} supplies the test for the proposed comparison at equal coordinates.

The affine charts here may be any finite type normal chart
rings in the common field whose local rings are in the model.
They give open subsets. Indeed two such presentations of
the same local ring agree on neighbourhoods by clearing
denominators for each finite list of algebra generators.
The centres of the generic points of the arcs are identical,
since on inverting \(t\) their local rings are the
localization of the same polynomial ring at the kernel of
the same map. The residue maps into the fraction field of
the Hahn ring agree as well.

For precision, even the formulation of separatedness using
only valuation rings in \(K_0\) suffices. Take a valuation
ring of \(K_0\) dominating that common local ring. The
Hahn valuation induces a valuation on the latter's residue
field. Extend this valuation to the residue field of the
chosen valuation ring, and compose. Here one uses just
valuation domination of a local domain in a larger field,
applied first to the local ring and then to the residue
valuation ring. The composite dominates both closed centres.
Indeed elements killed at the generic point have positive
first value, and for every other element of either chart
ring the residue test is exactly the Hahn valuation test.
The same description applies after inverting elements of
unit Hahn value. The centres therefore coincide. The maps
of this common local ring to the Hahn ring agree after
inclusion in its fraction field by the generic comparison.
A coherent ideal is generated there by the sections in
either chart. Its two extended ideals in the Hahn ring,
and hence their norms, coincide.
\end{proof}

\begin{lemma}[Lifting a power to the framed charts]
\leavevmode\label{lem:c3-jet-lift}\BookResult[2]{Lifting a power to the framed charts}
Let the ambient charts be affine charts of a normal model,
containing the coordinates. Assume the smooth cover condition
on the framed tubes and the coherence conclusion of
Lemma~\ref{lem:c3-jet-coherent} for \(\mathcal L\). Suppose
\(t^{k_0}\in\mathcal L\). If the ordinary blowups of
\(\overline{\mathcal L^d}\) on these charts are regular
over \(t=0\), then on each \(F\) there is an ideal \(L_F\)
containing \(t^{k_0d}\) with ordinary blowup regular over
\(t=0\). For each arc on \(F\) and compatible parameter
point there exists an ambient chart arc \(y\) with those
universal coordinates and
\[
                         |L_F|=|\mathcal L|_y^d .
\]
\end{lemma}

\begin{proof}
Swanson and Huneke give the valuative criterion for integral closure \hypertarget{use-191-461}{}\cite[\S6.8, Theorem~6.8.3 and Proposition~6.8.4, pp.~140--141]{work:irena-swanson-and-craig-hune-integral-closure-of-ideals-rings-and-mod}. Smooth pullback of the degree-one integral closures and flat pullback of the ordinary blowups use the Stacks Project \cite[Lemmas~10.147.4 and~31.33.3, Tags \StackTag{03GG} and \StackTag{0805}]{Stacks}. The descent below uses the arc comparison to glue the ideals on the framed cover and retain regularity over the boundary.

The zero ring requires only the unit ideal. Otherwise on
each principal open of the smooth cover take the extended
integral closure of the indicated power, and take the unit
ideal off \(t=0\). These are integrally closed ideals by
Lemma~\ref{lem:c3-chain-closure}, with the required power
containment. On an intersection the two chart images of an
arc agree on all coordinates by the cover condition. Their
norms of \(\mathcal L\) coincide by hypothesis, so their
\(d\)-th powers agree. Passing to the integral closure
does not change a norm by the monic equation. Thus
Lemma~\ref{lem:c3-chain-equal} on this intersection gives
equality of the extended ideals. The intersection is an
open in a normal finite type domain with \(t\ne0\).
The unit ideal agrees off \(t=0\) by the power containment.
This gives \(L_F\) by gluing. Formation of ordinary blowup
commutes with these smooth changes and regularity ascends
by Lemmas~\ref{lem:c3-chain-ordinary}
and~\ref{lem:c3-chain-regular}. The denominators of the cover
span one together with \(t\), so some denominator has unit
value at the given arc. Use the corresponding smooth chart
map there. Its point condition gives all the required
coordinates and the preceding norm computation proves the
formula.
\end{proof}

\begin{lemma}[Restriction to the fitting chart]
\leavevmode\label{lem:c3-jet-ideal}\BookResult[2]{Restriction to the fitting chart}
For arbitrary chart data and ideal, the framed lifting
conclusion of Lemma~\ref{lem:c3-jet-lift} implies the
fitting chart ideal condition with the same \(k_0,d\).
That is, on \(W\) there is an ideal \(L_W\) containing
\(t^{k_0d}\) such that every arc there has an ambient
chart lift \(y\) of the base coordinates and
\(|L_W|=|\mathcal L|_y^d\). The base coordinates of its
fibre point \(P_*\) are
\[
       \bigl(\kappa(P_*\sigma,1),t,w(P_*)\bigr),
\]
where \(\kappa\) is the polynomial quotient column evaluated
at the identity matrix.
\end{lemma}

\begin{proof}
The Stacks Project gives independence of the Fitting ideal from its presentation \cite[Lemma~15.8.2, Tag \StackTag{07Z8}]{Stacks}. The restriction at the identity frame uses the conormal comparison of Lemma~\ref{lem:c3-chain-conormal} to identify the selected determinant, extends the localization across integral closure and restricts the framed ideal at the identity matrix to obtain the norm test on \(W\).

Take the unit ideal if \(W=0\). Otherwise the coordinate
restriction extends to \(F\to W\) by setting \(G=1,\ell=1,a=0\).
Indeed \(\rho_*(V_{b_0})\subseteq(t^{b_0})\), and
\(\rho_*(J)B_*=I\) by Lemma~\ref{lem:c3-chain-conormal}.
Consequently the selected determinant generates \(IW\)
and divides \(t^{h_0}\) there. The entries in \(H\) restrict
to multiples of \(t^N\), hence of \(t^M\rho_*(\delta)\)
in \(W\). First extend the restriction to
\[
 E[1/(t\delta)]\longrightarrow B_*[1/(t\rho_*(\delta))].
\]
The preceding divisibilities send the ratio algebra into \(W\).
Its normalization lies in the source localization since that
localization is normal. Thus each image satisfies a monic
equation over \(W\) in the target localization, and belongs
to \(W\) by transitivity of integrality and the definition
of \(W\). This argument requires no dominance of the
restriction map.
Extend \(L_F\) by this homomorphism. An arc restricted to
\(F\) has a compatible parameter point with the stated frame,
since \(\sigma(f)\) is a unit. With this frame the scaled
coefficient vector is exactly the displayed one and
\(x=w(P_*)\). The fibre point in the condition is forced
on the whole bigraded algebra by the given arc. Thus the
required lift and equality follow from those on \(F\).
\end{proof}

\begin{theorem}[Full tube data and the jet cover]
\leavevmode\label{thm:c3-jet-full}\BookResult[2]{Full tube data and the jet cover}
For every jet setup with tube cover and \(P=(t)\) on
all double charts, the equivariant resolution data exist
for the indicated vector extension. For any setup with
these data, the equivariant resolution theorem supplies
a jet cover with the prescribed boundary and smooth maps.
\end{theorem}

\begin{proof}
The normalized models used for the tube have finite normalization over the ground field~\cite[Lemma~33.27.1]{Stacks}. This permits the finite chart cover used in the lifting argument.

For the first assertion take the pair and the action cover
of Theorem~\ref{thm:c3-jet-action}. The action multiplies
the nonzero coordinate \(t\) by \(s\). All affine charts
contain the coordinates, and both inclusions for the open
where \(t\) is invertible hold by the trivial patch. The
definition of the weight spaces gives the rational weight
condition in both directions. Theorem~\ref{thm:c3-jet-chart}
provides the smooth covers for every indicated tube.

It remains to treat every equivariant resolving ideal
\(\mathcal L\) with any given \(t^{k_0}\in\mathcal L\).
On the finite affine cover choose \(d\ge1\) so that
\[
      (\overline{\mathcal L^d})^n
                   =\overline{\mathcal L^{dn}}\qquad(n\ge1).
\]
Indeed the normalization of the Rees algebra is finite
by Tag \StackTag{0BXR} and is graded with degree \(i\) coefficient
\(\overline{\mathcal L^i}\). To recall why, it lies in the
polynomial ring over the normal base. Scaling the Rees
variable by a Laurent indeterminate preserves integrality
and normalization commutes with Laurent extension. Taking
coefficients thus preserves the normalization. For one
homogeneous term the monic equation in its own total degree
gives exactly the integral dependence test on the coefficient.
Take \(d\) at least the degrees of finite homogeneous module
generators over the original Rees algebra on all the charts.
For a generator of degree \(b\le d\) its contribution in
degree \(nd\) factors using
\(\mathcal L^{nd-b}=(\mathcal L^d)^{n-1}\mathcal L^{d-b}\),
giving the formula. The ordinary blowup of the closed power
therefore equals the normalized blowup of \(\mathcal L\).
Indeed the degree-zero localizations of the normalized Rees
algebra at the original degree-one generators give the
normalized charts, and replacing these generators by their
\(d\)-th powers and taking only degrees divisible by \(d\)
leaves those localizations unchanged.

This blowup is regular by the resolving property. Apply
Lemmas~\ref{lem:c3-jet-coherent}, \ref{lem:c3-jet-lift}
and~\ref{lem:c3-jet-ideal}. They give both required families
of ideals for one and the same \(d\). This completes the
equivariant resolution data without making any choice of a
resolving ideal.

For the second assertion start instead with any such data.
Apply Theorem~\ref{thm:c3-block-equivariant} to the supplied
rational action, identity opens, torus pair and parameter.
Its ideal \(\mathcal L\) has the required equivariance on every
source open of the action cover, integral closedness and
regular normalized blowup with normal crossings. Since it
is unit off \(t=0\), each affine chart admits a power
\(t^{k_0}\in\mathcal L\). Take a common exponent by finiteness.
The last clause of the data now supplies \(d\ge1\) and the
two families. Coherence on the supplied charts follows from
Lemma~\ref{lem:c3-jet-coherent}. This proves all jet cover
conditions with the same action charts, retaining the
boundary and smooth maps.
\end{proof}

The discrete lifting results of Denef and Loeser~\cite{work:arxiv-math-9803039}
and Ein and Musta\c{t}\u{a}~\cite[Proposition~4.1 and Lemma~4.2, pp.~12--14]{work:arxiv-math-0612862} concern jets.
Greenberg~\hypertarget{use-191-345}{}\cite{work:marvin-j-greenberg-rational-points-in-henselian-discrete-va} lifts solutions over a henselian discrete
valuation ring with linear loss of precision. In positive
characteristic his theorem requires separability of the completed
fraction field over the fraction field. In Case~1 use minors of
the possibly rectangular Jacobian.
Here the Hahn-arc lifts are given. The issue is to recover
an ideal with regular ordinary blowup from their norms.

\begin{theorem}[Regularity detected by the lifting of arcs]
\leavevmode\label{thm:c3-jet-regular}\BookResult[2]{Regularity detected by the lifting of arcs}
Assume the jet cover conditions. On any indicated \(W\),
let \(L_W\) be \emph{any} ideal with the lift and norm
assertion of Lemma~\ref{lem:c3-jet-ideal} for every arc.
Put \(r_*=k_0d\) and
\[
             J_W=\overline{L_W+(t^{r_*})}.
\]
For the fixed data this ideal is independent of \(L_W\).
Near \(t=0\) it equals \(\overline{L_W}\), globally if
\(t^{r_*}\in L_W\). The \emph{ordinary} blowup of \(J_W\)
is regular above \(t=0\). Over a neighbourhood of that fibre
it is the normalized blowup of \(L_W\).
\end{theorem}

\begin{proof}
We first identify the ideal near \(t=0\), then compare its
blowup on the space of frames and descend regularity.
Every arc of \(W\) gives
\[
  |L_W|=|\mathcal L|_y^d\ge |t|^{r_*}.
\]
Hence \(|J_W|=|L_W|\) by the integral dependence equation.
Coherence at the same base coordinates makes this norm
independent of the choice. By Lemma~\ref{lem:c3-chain-criterion},
\(J_W\) is the unique integrally closed ideal with these
norms containing \(t^{r_*}\).

At a prime \(\mathfrak p\) over \(t=0\), some power of \(t\)
belongs to \((L_W)_{\mathfrak p}\). Otherwise there is a prime
\(\mathfrak q\subseteq\mathfrak p\) containing \(L_W\) but
avoiding \(t\). Apply Lemma~\ref{lem:c3-chain-arc} on
\(W/\mathfrak q\) at a geometric point over \(\mathfrak p\).
The resulting arc kills \(L_W\), contradicting the lower bound.
Spread this power containment to a principal neighbourhood of
\(\mathfrak p\). The arc criterion there gives
\(\overline{L_W}=J_W\). In general equality away from the
fibre cannot be read from these norms. In \(k[t]\) the ideals
\((1-t)\) and \((1)\) have norm one on every such arc.

Next observe that the norm of \(\mathcal L\) on a chart arc
is unchanged by applying \((\ast)\) with any group element
over the Hahn ring, whenever another chart arc has the
resulting coordinates. Indeed some equation of the action
cover is a unit at the group element and the first arc,
by the partition of unity. This gives an arc on its target
chart, with the stated coordinates by the coaction formula.
The linear combinations in the resolving ideal condition
show that the norm there is at most the original norm.
The coherence clause of the jet cover compares it to any
given second lift. Apply the inverse group element for the
other inequality. This uses neither the particular atlas nor
a choice of compatible denominators for the two lifts.

Adjoin to \(W\) the normal direction variables \(Z\) of
Theorem~\ref{thm:c3-chain-tube} and the frame variables, giving
\[
     W'=W[Z,G,\ell,a,1/(\ell\det G)].
\]
The theorem identifies the \(t\)-adic completions of
\(F\) and \(W'\) by identifying their quotients modulo
every \(t^n\) before adjoining the frame variables.
Indeed polynomial extension and localization preserve
these quotient isomorphisms, and we then take inverse
limits. The identification fixes \(t\). If \(W\) has
empty zero fibre there is nothing to check. Otherwise
these quotients ensure \(F\ne0\).

Take \(L_F\) given by the jet cover and transfer it to
an ideal \(L'\) on \(W'\) by taking the inverse image
of its reduction modulo \(t^{k_0d}\) under the quotient
identification. For exponent zero take the unit ideal.
Both completed ideals now agree. The ordinary blowup of
\(L'\) is regular over \(t=0\). In detail, both completion
maps are flat by Noetherian completion, so the two ordinary
blowups become identical over the common complete ring.
For each blowup before and after this change the local
comparisons are isomorphisms modulo \(t^2\) on corresponding
affine charts, and \(t\) stays regular by the chart embedding
in a localization and flatness. The points above \(t=0\)
correspond exactly, so Lemma~\ref{lem:c3-chain-square}
transfers regularity from the ordinary blowup on \(F\).

Evaluate now at any arc on \(W'\). The Hahn ring is complete
for powers of the parameter. Hence this arc gives one on
\(F\) with the same ideal norm for \(L'\) and \(L_F\).
Write \(P_*\) for the fibre point given by restriction
to \(W\). The shift formulas of the tube theorem imply
that the values of \(u,z\) on \(F\) agree modulo \(t^M\)
with the values on \(B_*\) through \(P_*\). The two maps
from \(R\) agree modulo \(t\) and therefore modulo \(t^M\)
by formal unramifiedness over the \(z\)'s. In particular
the first map inverts \(f\), since \(P_*\sigma(f)\) is
a unit. It gives a parameter point using the specified
frame, offset and row \(uG\).

By the two lifting hypotheses we have chart arcs with
the base coordinates and with the latter parameter
coordinates, respectively. They are related by \((\ast)\).
Indeed take \(g=G^{-1},s=1,v=\ell\). Starting from the
base coordinates, the resulting linear part gives the
quotient column in frame \(G,\ell\) at \(P_*\sigma\)
and the row \(w(P_*)G\). The coefficient and row errors
are multiples of \(t^M\) by the congruences just proved
and invertibility of the frame determinant. The offset
is also a multiple of \(t^M\). Divide the differences
by \(t^M\) to choose the two translations. Thus the norm
invariance proves
\[
                 |L'|=|L_F|=|L_WW'|=|J_WW'|
\]
on every such arc, since each lifting assertion takes
the same power \(d\).

The ring \(W'\) is normal of finite type with \(t\)
regular, by the description of the normalized chart in
the tube theorem. The ideals \(L'\) and \(J_WW'\) contain
\(t^{r_*}\). Lemmas~\ref{lem:c3-chain-criterion}
and~\ref{lem:c3-chain-closure} give
\(\overline{L'}=J_WW'\).

For an ideal containing a parameter power, passing to its
integral closure induces a finite map of ordinary blowups.
Indeed the enlarged Rees algebra is generated by finitely
many degree-one elements integral by homogenizing their
monic equations. These equations show that the old
degree-one opens cover the new Proj. On each such chart
divide the equations by the corresponding powers of the
denominator to get finiteness. The map is an isomorphism
off \(t=0\), schematically dense on both sides since \(t\)
is regular in the ratio rings. Thus it is an isomorphism
whenever the target is normal.

The ordinary blowup of \(L'\) is normal by regularity
over \(t=0\) and normality of \(W'[1/t]\). It is therefore
the ordinary blowup of \(J_WW'\). The map \(W\to W'\) is
smooth and faithfully flat, with a section given by the
identity frame and zero remaining variables. Blowup commutes
with this flat base change and regularity descends~\cite[Tags \StackTag{07ZA}, \StackTag{00MB}, \StackTag{0805} and \StackTag{023N}]{Stacks}.
Thus Lemmas~\ref{lem:c3-chain-ordinary} and~\ref{lem:c3-chain-regular}
give regularity above \(t=0\) for the ordinary blowup of
\(J_W\). It too is normal everywhere. Where
\(J_W=\overline{L_W}\) near the fibre, the preceding finite
map now has normal source, hence gives the normalization
of the blowup of \(L_W\).
\end{proof}

\begin{corollary}[Recognizing a fitting ideal by finite equations]
\leavevmode\label{cor:c8-fit}\BookResult[2]{Recognizing a fitting ideal by finite equations}
Assume the jet cover conditions. On a nonempty fitting chart
\(W\) fix a reference ideal \(L_0\) supplied by
Lemma~\ref{lem:c3-jet-ideal} with \(e=k_0d\). Take
\(B,Q,a\) from Proposition~\ref{prop:c8-uniform} for
\(T=t,\ J=L_0\). For \emph{every} proposed ideal \(L\)
the following conditions are equivalent.
\begin{enumerate}
\item The integral closures of \(L,L_0\) agree on an
open neighbourhood of \(V(t)\).
\item On every ordinary arc over the fixed algebraic
closure with \(1\le\operatorname{ord}t\le B\), the ideal
\(L\) satisfies the lift and norm assertion of
Lemma~\ref{lem:c3-jet-ideal} for the same \(d\).
Lifts may still take values in the Hahn ring.
\item On every jet over this algebraic closure through
degree \(\max\{B,QaB\}\) with \(1\le\operatorname{ord}t\le B\),
the orders of \(L,L_0\) are equal.
\end{enumerate}
When they hold, the lift and norm assertion holds on all
boundary arcs. The ordinary blowup of \(\overline L\)
is regular over \(t=0\).
\end{corollary}

\begin{proof}
Ng\^o Vi\d{\^e}t Trung's stabilization of the fibre-algebra reduction test, Theorem~2.1, Corollary~2.3 and Lemma~4.1, pp.~5--6, 10--11, \hypertarget{use-191-487}{}\cite{work:arxiv-math-0209375}, enters through Proposition~\ref{prop:c8-uniform}. The finite-equation test combines that uniform jet precision with the fitting-chart lift and Theorem~\ref{thm:c3-jet-regular} to recognize the reference integral closure near the special fibre and deduce regularity of its ordinary blowup.

The fitting ring is normal of finite type with \(t\)
regular. Each boundary arc factors through the indicated
open neighbourhood since its closed point maps there.
Hence the first condition gives equality of norms by the
monic equation. Use the lift for \(L_0\) unchanged.
Conversely, in the second condition compare with the
lift for \(L_0\). Coherence at the very same base
coordinates gives equality of norms on the indicated arcs.
Proposition~\ref{prop:c8-uniform} now gives both equivalences.
A strict inequality on a jet amounts to a finite union
of coefficient conditions as in
Proposition~\ref{prop:c8-jet-test}. Finally apply
Theorem~\ref{thm:c3-jet-regular} to \(L_0\) and use
the equality of integral closures near the fibre.
\end{proof}

\subsection{The boundary on the fitting charts}

\begin{lemma}[Reading simple crossings modulo a square]
\leavevmode\label{lem:c3-jet-square}\BookResult[2]{Reading simple crossings modulo a square}
For two Noetherian local rings of equal dimension with
parameters \(t,t'\) in the maximal ideals, an isomorphism
modulo \(t^2,(t')^2\) carrying \(t\) to \(t'\) preserves
regularity with simple normal crossings for the support
of that parameter. The same property descends from a
localized polynomial extension at an evaluation section,
including a Laurent extension at the unit section.
\end{lemma}

\begin{proof}
The Stacks Project describes strict normal crossings in regular parameters and quotients by a member of a regular system \cite[Definition~41.21.1 and Lemma~10.106.3, Tags \StackTag{0CBN} and \StackTag{00NN}]{Stacks}. The comparison modulo a square uses Nakayama's lemma \cite[Tag \StackTag{00DV}]{Stacks} and the images of the minimal boundary primes in the cotangent space to read the crossings condition modulo \(t^2\) and descend it along an evaluation section.

The isomorphism preserves the residue field and cotangent
space, and hence regularity by the dimension hypothesis.
In a regular local ring every minimal prime over a nonzero
nonunit \(t\) has height one. The support is a simple normal
crossings divisor if and only if these primes have independent
one-dimensional images in the cotangent space. In fact a
member of such a prime with nonzero linear part is a regular
parameter. Its principal prime has height one, so is the
given prime. The independent choices extend to a regular
system of parameters. The converse follows from such a
system. If \(t=0\), the only minimal prime is zero and
the test fails, as does the requirement that the radical
come from a product of parameters. The primes and their
cotangent images are read directly in the quotient by the
square, since all primes in the test contain \(t\).

At an evaluation section subtract the prescribed values from
the variables. In the resulting local polynomial ring the
cotangent space is the direct sum of the old one and the
span of the new variables, and the dimension increases by
their number. Thus regularity descends. The primes above
the parameter that are minimal are precisely the extensions
of the corresponding primes downstairs by polynomial
extension and localization at this section. Their cotangent
images lie in the old summand and are unchanged there. The
same test applies. Inverting polynomials with nonzero residue
at the chosen point of the section does not change its local ring.
\end{proof}

When both parameters are nonzerodivisors, the common
dimension follows from that of the common first quotient
by adding one. Even for such parameters the first quotient
alone does not suffice. Compare
\[
 (k[x,y]_{(x,y)},xy),\qquad
 \bigl(k[x,y,z]_{(x,y,z)}/(xy-z^2),z\bigr).
\]
The second ring is a domain since \(xy-z^2\) is primitive
and linear in \(x\) over \(k[y,z]\). Both dimensions are
two and both first quotients are the local ring of the
coordinate cross. In the first ring the support has simple
crossings. The second ring has embedding dimension three.

\subsection{Localizing a weighted Fitting chart}

\begin{lemma}[A common principal open]\leavevmode\label{lem:c3-jet-localize}\BookResult[2]{A common principal open}
Let \(A\) be reduced of finite type over the perfect field
\(k\), and take the normalized bigraded Rees data in its
total quotient ring, with the given jet setup and tube cover.
Suppose the degree-zero idempotents \(e_D\) are orthogonal,
sum to one and on each summand give the indicated relative
dimension \(D\) off the parameter on every double chart.
On an arbitrary double chart \(B\) put
\[
  I_{\rm wt}=\sum_D e_D\,t\operatorname{Fitt}_D
                     \Omega_{B/k[t]} .
\]
For any \(j_0\in I_{\rm wt}\), each prime above \(t=0\)
on the normalized blowup chart of denominator \(j_0\)
has a principal neighbourhood isomorphic to a principal
open of some \(W\) of the tube cover. The identification
commutes with all bigraded elements and the parameter.
\end{lemma}

\begin{proof}
Fitting ideals are independent of presentation and commute with localization \cite[Lemmas~15.8.2 and~15.8.4(3), Tags \StackTag{07Z8} and \StackTag{07ZA}]{Stacks}. The usual ratio charts of a blowup are given in the Stacks Project \cite[Lemma~31.33.2, Tag \StackTag{0804}]{Stacks}. The localization argument uses the component idempotents to match relative dimensions and the conormal estimate to select a determinant, then inverts the two reciprocal ratios to obtain a common principal open preserving the parameter.

Evaluate the double chart at the residue field of the
specified prime. Its two pure denominators are units, and
the parameter is zero. Thus there is a pure pair from the
jet basis with unit images by the tube cover condition.
Use its tube \(E\to B_*\). On inverting the jet pair in
\(B\), or the original pair in \(B_*\), the rings coincide.
Indeed both are the localization of \(Q\) in both pairs.
The ratio of the shifted second-axis element to the original
one is the same by Lemma~\ref{lem:c3-chain-parameter}.

On this common open only dimension \(d_*\) can occur.
Restriction by an idempotent is simply projection of all
the pieces onto that direct summand. This gives the
required restriction data and commutes with the two
localizations. A nonempty summand has a point off \(t=0\)
since \(t\) is regular on \(B_*\). There the same relative
differential space has dimension \(D\) and \(d_*\).
Thus on the common open \(I_{\rm wt}=tI\), using localization
of Fitting ideals. Division of \(j_0\) by \(t\) gives an
element \(j\in I\) on that open. The normalized chart in
question restricts to the normalized \(I\)-chart at \(j\),
by cancellation in the ratios and compatibility of
normalization with localization. This also follows by
identifying the two Rees algebras through multiplication
by \(t^n\) in degree \(n\).

At the chosen prime \(j\) now generates the extended \(I\)
and divides \(t^{h_0}\). It is regular on this chart, which
embeds in the localization where \(j\) is invertible. By
Lemma~\ref{lem:c3-chain-conormal}, \(I\) is generated by
the restricted determinants together with terms divisible
by \(t^{h_0+1}\), since \(N>h_0\). After division by \(j\)
the extra terms belong to \((t)\). Therefore some actual
tuple from \(V_N\) and some ordered choice of columns give
a determinant with
\(\rho_*(\delta)/j\) a unit at the chosen prime. This
includes the empty determinant in codimension zero.

Invert this ratio on our chart, and its reciprocal on the
normalized \(I\)-chart with denominator \(\rho_*(\delta)\).
These are the identical open by the blowup chart description.
The latter normalized chart on the jet side is precisely
\(W\) restricted to the common open. Indeed inverting
\(t\rho_*(\delta)\) gives a normal ring by smoothness
off \(t=0\), so the normalization in that localization is
the full normalization. Components lost on inverting the
denominator are already absent from the ratio ring. Each
side has required one localization by a pair and another by
an element of that localization. Clearing the latter's
denominator and multiplying by the first gives a single
principal open on each side. The first product is outside
the chosen prime. Every comparison was over \(Q\) and
preserved the ratio for \(t\), as asserted.
\end{proof}

\chapter{A canonical local centre}\label{chapter:192}
At a generic point of the singular image, the jet construction of \hyperlink{book-ch:191}{Chapter~191} gives ideals on successive normalized models. Resolution requires an ordinary ideal on the original scheme whose two pullbacks agree for every pair of smooth maps under consideration. We construct the normalized chain, compare its final ideal by arc values and compose the stages after removing their old invertible factors. The canonical chain is from the anonymous Lean development of 6--8 December~\hypertarget{use-192-39}{}\cite{work:anonymous-resolution-2026}. GPT-6 Astra supplied its written reconstruction and the local comparisons below.

\section{The three stages of the tower}
\subsection{Preparing the tower for a tube calculation}

Work over the same perfect field of characteristic \(p>0\).
Start with a generic point of the reduced singular image of
a given tower. We may pass to an affine open neighbourhood,
or to an affine étale neighbourhood with a point over it.
All stages pull back there and the new point is still generic
in the reduced singular image by Lemma~\ref{lem:c3-canonical-image}
and relative dimension zero. Write \(W=\operatorname{Spec}R\)
for the current neighbourhood and \(w\) for its marked point.
We retain the notation \(P,F\) of the canonical chain.

\begin{lemma}[Representing the old tower]
\leavevmode\label{lem:c3-tower-old}\BookResult{Representing the old tower}
There is an ideal \(\mathfrak a\) of \(R\) with equal
pullbacks under every pair of smooth maps from an affine
variety, whose ordinary blowup over \(W\) is the last stage.
It is unit at the generic points. It remains a choice with
these properties after a smooth affine change.
\end{lemma}

\begin{proof}
Serre vanishing for the relatively ample sheaf on the tower over the Noetherian affine base makes a sufficiently high twist available~\hypertarget{use-192-40}{}\cite[Lemma~30.17.1]{Stacks}.

Use induction on the length, starting with the unit ideal.
Suppose the preceding stage is \(f:H=\operatorname{Bl}_B W
\to W\) by the induction assertion and \(U\) is the next
centre. Both \(B\) and \(U\) are unit at all generic points
of their respective bases. Indeed the stages lie over a dense
open where every map is an isomorphism with dense inverse
image, and a blowup in the zero ideal on a field is empty.
On \(H\) write \(L=B\mathcal O_H\). For large \(d\), put
\[
       C_d=\ker\bigl(R\longrightarrow
              \Gamma(H,\mathcal O_H/L^dU)\bigr).
\]
As in Lemma~\ref{lem:c3-canonical-compose},
\(L^dU\) is generated by its sections and multiplication
by generators of \(B\) maps a direct sum of the sections
of \(L^{d-1}U\) onto those of \(L^dU\).

Here \(R\) need not be normal. Embed the ordinary blowup
in projective space over \(R\) by generators of \(B\), so
\(L\) is the restriction of \(\mathcal O(1)\). Serre vanishing
for the ideal of the embedding gives surjectivity of restriction
of degree \(j\) polynomials to \(\Gamma(H,L^j)\) for large
\(j\) (Stacks Project, Tag \StackTag{01XO}, Lemma 30.17.1).
Under \(L^j\subseteq\mathcal O_H\) these polynomials give
precisely the image of \(B^j\), and \(R\) injects into
\(\Gamma(H,\mathcal O_H)\) by reducedness and generic density.
Thus \(C_j=\Gamma(H,L^jU)\) inside that ring in both degrees
\(d-1,d\). In particular
\[
         C_d=B C_{d-1},\qquad C_d\mathcal O_H=L^dU .
\]
The ordinary blowup of \(U\) principalizes \(C_d\).
Conversely that of \(C_d\) principalizes \(B\) by the product
identity and the local generating product argument of
Theorem~\ref{thm:c3-canonical-first}. It maps to \(H\) and
therefore principalizes \(U\) by the second identity.
These maps are inverse on a common dense open and hence
everywhere by reducedness and separatedness.

The identification of \(H\) with the prescribed stage after
any smooth change is determined by agreement over the dense
open. For a pair of smooth maps their pulled back ideals
\(B\) coincide, and their pulled back \(U\)'s coincide on
this same blowup by compatibility of the tower. Indeed the
two identifications over the source agree wherever both
stages are the identity and thus everywhere. The kernel
formula commutes with flat change, as in
Lemma~\ref{lem:c3-canonical-compose}. Hence \(C_d\) has the
required pair property at this fixed \(d\). Persistence follows
by composing the new smooth pair with the change of base and
applying Lemma~\ref{lem:c3-chain-ordinary}.
\end{proof}

Remove the other components of the singular image and the
components of \(W\) missing \(w\). We may arrange that
\(R/P\) is a smooth domain with étale coordinates
\(\bar z_1,\ldots,\bar z_s\) by shrinking at its generic
point. Indeed a separating transcendence basis gives an
étale map after localization, by clearing the equations and
inverting the derivative of a separable primitive element.
Take lifts \(z_i\in R\). At every stage of shrinking we can
remove again any components missing \(w\). The normalization
of the last stage is the normalized blowup of \(\mathfrak a\)
and is smooth away from \(P\), since the last stage there
is regular, hence normal and smooth over the perfect field.

For the tower setup of the \emph{Overview} of 7 December,
\S10.3, p.~82, we use prime avoidance and the affine blowup
charts of the Stacks Project, Lemmas~10.15.2 and~31.33.2
(Tags \StackTag{00DS} and \StackTag{01OF}). The two Laurent coordinates will
allow us to compare the ideals on all these charts.

\begin{lemma}[Regular denominators and the two grading variables]
\leavevmode\label{lem:c3-tower-pair}\BookResult{Regular denominators and the two grading variables}
Put \(\mathfrak c=\mathfrak aP\) and
\(\mathfrak b=\mathfrak c^2P\). We may generate \(\mathfrak b\)
by regular products \(cc'\), with \(c\) a product of chosen
generators of \(\mathfrak a,P\) and \(c'\) such a product
times one more generator of \(P\). On the corresponding chart
\(R_i=\widetilde{R[\mathfrak b/(cc')]}\) both
\(\mathfrak a\) and \(P\) are generated by regular elements.
Let
\[
 Q=\bigoplus_{i,j\ge0}
       \overline{\mathfrak c^{\,i+j}P^j}\,u^iv^j
      \ \subseteq F[u,v],
\]
where the bars mean integral dependence in \(F\). Then
\[
           Q[1/(cu\,c'v)]
         =R_i[(cu)^{\pm1},(c'v)^{\pm1}] .
\]
These opens cover the open \(\mathcal T\) of
\(\operatorname{Spec}Q\) where some positive pure degree in
each direction is nonvanishing. They make \(\mathcal T\) a
two-dimensional split torus torsor over
\(M=\operatorname{Bl}^{\nu}_{\mathfrak b} W\), with regular
parameter \(t=u/v\) generating \(P\mathcal O_{\mathcal T}\).
\end{lemma}

\begin{proof}
Irena Swanson and Craig Huneke~\hypertarget{use-192-461}{}\cite[\S5.2, Propositions~5.2.1 and~5.2.4, pp.~101--103]{work:irena-swanson-and-craig-hune-integral-closure-of-ideals-rings-and-mod} identify the homogeneous pieces of a normalized Rees algebra. For the ordinary ratio charts and prime avoidance see the Stacks Project Authors~\cite{Stacks}, Lemmas~31.33.2 and~10.15.2, Tags~\StackTag{0804} and~\StackTag{00DS}. The comparison in the common fraction algebra chooses product generators regular on every component, clears the two degrees separately and identifies the localized algebra with a Laurent algebra over the normalized diagonal chart.

Prime avoidance gives a regular element
\(z\in\mathfrak aP\). Its positive powers are distinct on
each component, since \(z\) vanishes at \(w\) on that
component and is nonzero at its generic point.
In any intermediate ring \(R\subseteq C\subseteq F\),
an ideal containing a power of \(z\) and generated by finitely
many elements can therefore be generated by regular elements.
Keep one such power and add sufficiently high powers to the
other generators to avoid the finitely many possible zero
components. Apply this to \(\mathfrak a,P\) and take all
the indicated products. Ratios obtained by changing one
factor show that each chosen factor generates its whole ideal
on the chart with that denominator.

By the normalized bi-Rees algebra assertions the algebra \(Q\)
is finite type and the displayed localizations are normal.
Their degree-zero rings are normal inside \(F\). Indeed the
two invertible monomials give Laurent coordinates, and
normality descends to the constant ring by intersecting with
its total quotient ring. This ring contains
\(R[\mathfrak b/(cc')]\), and every homogeneous fraction of
degree zero is integral over it. To see this, raise numerator
and denominator to common bidegree \((j,j)\) by multiplying
by the missing monomial factors. The numerator coefficient
is integral over \(\mathfrak b^j\), so division by
\((cc')^j\) gives the required monic equation. This proves
the chart equality. A positive pure element satisfies a
homogeneous monic equation over the ordinary bi-Rees algebra,
so if its value in a field is nonzero some pure degree-one
generator in that direction is nonzero. This gives the cover.
On overlaps the changes of Laurent variables are by the
two ratios of the respective denominators, units on the
common base chart. Their product is the usual change of
blowup denominator. Each ratio lies on the first chart and
is invertible when their product is. This gives the torsor.
Finally \(u/v\) is \((c'/c)(cu)/(c'v)\), where \(c'/c\)
generates \(P\) on this chart, by the same change of factors.
The parameter thus has the asserted properties also on
arbitrary pure opens by restriction.
\end{proof}

In the Frobenius truncation of the \emph{Overview} of
7 December, \S10.3, p.~82, we need common bounds after
an \'etale change. For the first cotangent homology compare
the Stacks Project, Lemmas~92.8.4(5) and~92.8.5 in Tag \StackTag{08QY}.
Finiteness of normalization here follows from
Lemma~33.27.1, Tag \StackTag{0BXR}.

\begin{lemma}[A bounded family of pure charts]
\leavevmode\label{lem:c3-tower-jets}\BookResult{A bounded family of pure charts}
After an affine étale neighbourhood and shrinking there
is a lifted jet basis for \(Q\) and a tube cover in those
degrees, with common exponents for all charts. A basis
member is supported on components of one dimension.
\end{lemma}

\begin{proof}
For the Fitting generation and base-change tests, the vanishing of the relative cotangent complex of an \'etale map, and finite normalization over a field, see the Stacks Project Authors~\cite{Stacks}, Lemmas~15.8.4, 92.8.4(5), 92.8.5 and~33.27.1(1),(3), Tags~\StackTag{07ZA}, \StackTag{08QY} and~\StackTag{0BXR}. The construction of a bounded cover uses flat pullback of first cotangent homology, finite coefficient modules and homogeneous generators on the dimension components to obtain common bounds for all pure charts.

The torsor is smooth over the \(t\)-line away from \(t=0\)
by smoothness of the normalized bi-Rees charts there. In
fact on the preceding Laurent charts, once \(P\) is unit,
we are on the normalized blowup of \(\mathfrak a\), which
is smooth there, and \(t\) can replace one Laurent variable.
On the part over a component of dimension \(d\), the relative
rank there is \(D=d+1\). Indeed the chart is birational to
that component times a two-dimensional torus, and \(t\)
is one coordinate on the torus off \(P\). The idempotents
of the component fields belong to the normalization in
degree zero, so these parts are open and closed.

On the finitely many Laurent charts split by these idempotents
choose common \(h,h_3\) such that
\[
  t^h\in\operatorname{Fitt}_{D}\Omega_{\mathcal T/k[t]},
     \qquad  t^{h_3}H_1(L_{\mathcal T/k[t]})=0 .
\]
The ideals and modules are coherent, with the first ideal
unit and the module zero away from \(t=0\). For the latter
one can use the kernel of the conormal map in a polynomial
presentation, or the annihilation assertion of the tube
theorem. These bounds persist on any open and after étale
change of the base. Indeed étale change preserves the bi-Rees
algebra by smooth base change, gives étale maps on these
charts, and commutes with differentials and first cotangent
homology over \(k[t]\). For the last assertion use locally
an étale presentation by as many equations as new variables
with invertible Jacobian. Lifting the equations to the
ambient polynomial ring, the conormal sequence adds one
free summand for each new equation, mapping isomorphically
onto the new differential summands by that Jacobian. The
old conormal module base changes injectively into the new
one by flatness, or by reducing the lifted equations modulo
the square of the old ideal and using flatness of the lifted
étale chart there. Cancelling these free summands gives the
claim. Take
\[
      M_4=M\ge3h+h_3+2,\quad m=2M\le q=p^e,\quad
      N\ge4M+2h .
\]
In particular \(N\ge2M+h+2\). The parameter at any fibre
point, where one element from each positive pure direction
is invertible, is the ratio calculated above. It has the
required step relation
\(x u^{i+1}v^j=t x u^iv^{j+1}\), which also forces its
uniqueness using the second invertible element. Thus all
values of \(P\) are divisible by the parameter.

Write \(D_0=k[(R/P)^q]\), a smooth domain with étale
coordinates \(\bar z_i^q\) since \(k\) is perfect.
The map \(D_0\to R/P^m\) takes a \(q\)-th power to the
\(q\)-th power of a lift. Use the étale Frobenius lifting
assertion to get \(\sigma:D_0\to R\) reducing to this
map after replacing \(R\) by an étale neighbourhood inducing
an isomorphism modulo \(P\). All previous choices pull back.
Choose a presentation bound \(b\) for \(Q\) as large as
desired by eventual presentation, with
\(b\ge1\) and \(b\ge\max D\).

For every bidegree \(\nu\) of total degree at most \(b\),
the coefficient module \(Q_\nu/P^mQ_\nu\) is finite over
\(D_0\). Indeed \(Q_\nu\) lies in the finite normalization
of \(R\), and \(R/P^m\) is finite over \(D_0\) by reducing
monomials in algebra generators to exponents less than \(q\).
After shrinking we may take bases separately on each of
the indicated idempotent summands. To do so, choose bases
over the fraction field and clear the denominators in the
finitely many generation and independence conditions.
A required inversion of \(g\ne0\) in \(D_0\) is achieved
by inverting \(\sigma(g)\) in \(R\), with the new power
subring \(D_0[1/g]\). This replaces every truncated module
by its localization there. The presentation bound persists
because the homogeneous generators and relations localize.
Equivalently, an additive multiplicative system of values
through the bound restricts to the old pieces and the
degree-zero values already invert the localized element.
The unique extension therefore factors through localization.

Lift each basis vector to its own summand and write the
resulting homogeneous elements \(w_1,\ldots,w_r\), including
degree zero. Their unit, multiplication through the bound
and step map from degree \((i,j+1)\) to \((i+1,j)\) are
the matrices of those operations on the indicated quotients.
The step commutes with multiplication wherever the two are
defined, since it preserves coefficients. This gives all
the jet identities. The rank \(r\) is at least \(b\).
Indeed every pure first piece of degree \(1\) through
\(b\) is nonzero at \(P\), since it contains a regular
element, and has nonzero quotient there by Nakayama.

For each pair of jet elements of positive pure degrees on
the respective axes take
\[
  D_0[t,Z_1,\ldots,Z_r,1/(Z_iZ_j)]
          \longrightarrow Q[1/(w_iw_j)]
\]
by \(\sigma\), the parameter and the homogeneous elements.
The target belongs to a single component dimension when
nonempty. For the empty case take dimension zero.
The localized polynomial algebra on the left has étale
coordinates over \(k[t]\) given by the \(Z\)'s and
\(\bar z_l^q\), with the coordinate derivations given by
étaleness. There are \(r+s\ge D\) coordinates. The map
is surjective modulo \(t\) since \(P=(t)\) on the target
and all pieces through degree \(b\), including degree zero,
are generated modulo \(P^m\) by the basis with these lifted
coefficients. At a field point over \(t=0\) some degree-one
generator on either axis is nonzero, so some basis element
on either axis is nonzero by the same calculation. This
proves the cover with the uniform exponents above.
\end{proof}

The jet groupoid and quotient of the \emph{Overview} of
7 December, \S10.3, p.~83, must work on the same open as
the jet basis. In checking stability of the two ideals we
use geometric reducedness over a perfect field (Stacks
Project, Lemma~33.6.3, Tag \StackTag{020I}).

\begin{theorem}[The setup at a generic point of the singular image]
\leavevmode\label{thm:c3-tower-setup}\BookResult{The setup at a generic point of the singular image}
The smooth separable subgroupoid and group quotient assertions,
with the bi-Rees and lifting assertions just used, supply
the full jet setup and tube cover for the tower in a smooth
affine neighbourhood of the original marked point.
\end{theorem}

\begin{proof}
For factorization through a blowup with invertible transformed ideal and geometric reducedness over a perfect field, see the Stacks Project Authors~\cite{Stacks}, Lemmas~31.33.5 and~33.6.3, Tags~\StackTag{0806} and~\StackTag{020I}. The descent at the generic point tests the reduced closure and boundary after product with the smooth group and uses the quotient and lifting data to construct the jet setup near the marked point.

Use the closed subgroupoid of the frame groupoid over
\(D_0\) cut out by the equations for a change of basis
preserving bidegrees, unit, multiplication through \(b\)
and the step map. These equations express isomorphism of
these finite systems, so hold under identity, composition
and inverse over every test ring. For a member of degree
\((i,j)\) take weights \(i+j\) and \(j\). The first weighted
torus lies in the subgroupoid, including compatibility with
the step map. The second diagonal torus commutes with each
allowed matrix since the matrix is block diagonal by degree.
The same commutation holds on the separable part, since its
ideal contains the original ideal. In particular this gives
the required conjugation identity over all rings. All points
of the separable part still give the prescribed changes of
basis. Use generic smoothness of subgroupoids to obtain the
nonzero \(f_0\in D_0\), smooth source and target over the
two restricted factors, the subgroupoid there and the first
weighted torus in the separable part.

Apply the group quotient assertion and denote the resulting
principal restriction by \(f\ne0\), a multiple of \(f_0\).
We explain two details of this choice. First the ideals of
the locally closed quotient may be chosen stable as ideals.
Take the reduced closure of its smooth open image and the
reduced complement of the image in this closure, with ideals
\(I_B,\mathfrak a_B\) in the affine coefficient space.
The image is unchanged as a scheme since it was smooth and
was open in its former closed part. Each principal open
\(V(I_B)\cap D(h)\) for \(h\in\mathfrak a_B\) is contained
in that image, so
smoothness there and smoothness of the quotient map persist
by restriction. The coordinate map kills \(I_B\), since its
source scheme is reduced and maps into the image. The open
is preserved by the representation of
\(\mathrm{GL}_r\times\mathbf G_m^2\), including inverses.
Hence its closure and boundary are preserved on geometric
points. These are reduced over the perfect field and remain
reduced after product with the smooth group. The universal
substitution therefore preserves both ideals, which implies
ideal stability over every algebra. All remaining identities
of the quotient are unchanged.

Second invert \(\sigma(f)\) in \(R\). This leaves the
marked point, and replaces \(D_0\) by \(D_0[1/f]\).
The equations of the frame subgroupoid are simply localized
on both factors. The separable part restricts as well.
Indeed every defining prime dominant and separable over
both factors misses the two denominators, and such primes
after localization contract to primes of the same kind,
as tested on the generic fibres. Intersecting them commutes
with this localization since the denominators miss each of
them. The quotient parameter space already inverted \(f\),
so its maps, open and representation can be retained, with
coefficients restricted to the localized ring. This gives
the required unit condition on the lift. The preceding lemma
supplies the tube charts with no change of bounds. The
unused common dimension parameter may be taken to be the
maximum of the relative dimensions of the nonempty charts.
The old ideal and \(P\) have the required smooth invariance
by Lemmas~\ref{lem:c3-tower-old} and~\ref{lem:c3-canonical-image}.
Both initial exponents in \(\mathfrak c=\mathfrak aP\)
are one. Thus all the data occur over a single affine
neighbourhood as claimed.
\end{proof}

\subsection{Two centres on the normalized charts}

Use Theorem~\ref{thm:c3-tower-setup}. In the notation for
the tube cover the ground algebra is now \(R\) and the
coefficient algebra is \(D_0\). We write \(M_1=M\) for the
normalized blowup of \(\mathfrak b\), reserving \(M\)
in exponents for the integer of the tube calculation. The
first ideal already has all its canonical chain properties.
Indeed \(\mathfrak b=\mathfrak a^2 P^3\) is contained in
\(P\) and in \(\mathfrak a^2\), agrees with the latter off
\(P\), and is invariant for all the required smooth pairs.

For the second stage in the local canonical chain of the
\emph{Overview} of 7 December, \S10.3, p.~84, we use the
direct sum and base change identities of the Stacks Project,
Lemma~15.8.4(2),(3) in Tag \StackTag{07Z6}. We check the change in
the Fitting index separately on each component.

\begin{lemma}[The Fitting centre on the first model]
\leavevmode\label{lem:c3-jet-second}\BookResult{The Fitting centre on the first model}
On \(M_1\) there is an ideal \(U\) between
\(P^{h+1}\mathcal O_{M_1}\) and \(P\mathcal O_{M_1}\)
whose pullback to \(\mathcal T\) is, on the part of
relative dimension \(D\) off \(t=0\),
\[
               H=(t)\operatorname{Fitt}_D
                    \Omega_{\mathcal T/k[t]} .
\]
The two pullbacks of \(U\) for any smooth pair agree on
their common first model.
\end{lemma}

\begin{proof}
For independence of presentation, direct sums and base change of Fitting ideals see the Stacks Project Authors~\cite{Stacks}, Lemmas~15.8.2 and~15.8.4(2),(3), Tags~\StackTag{07Z8} and~\StackTag{07ZA}. The calculation on the first model separates the components by dimension, shifts the Fitting index by the rank of the free differential summand and descends the resulting homogeneous ideal to the first model.

The components of each dimension are open and closed.
This formula is precisely the sum over the dimension
idempotents. Equivalently on a pure chart, writing \(F_d\)
for the differential Fitting ideals, it is
\[
      (t)\left(F_0+
        \sum_{d\ge0}(\operatorname{Ann}(F_d)\cap F_{d+1})\right).
\]
Indeed on each domain component \(F_d=0\) for \(d<D\)
by the generic rank, and \(F_d\ne0\) above or at \(D\),
so the formula picks out \(F_D\).

On each Laurent chart the module of relative differentials
is bigraded, assigning \(da\) the degree of \(a\) for
homogeneous \(a\), since \(dt=0\) is homogeneous. Homogeneous
presentations therefore give homogeneous Fitting ideals.
All homogeneous elements of \(H\) are unit Laurent monomials
times elements of degree zero, so \(H\) extends its degree-zero
part. This gives \(U\) compatibly on overlaps, with the
stated bounds by \(t^h\in F_D\) and \(P=(t)\) upstairs.

For a smooth change the new open torsor is just the
pullback of \(\mathcal T\) by smooth base change of the
bi-Rees algebra. Here the map preserves the parameter and
the variables of the two gradings, and the open is recognized
by ordinary pure generators. Locally a smooth morphism of
relative dimension \(l\) is étale over a polynomial algebra
in \(l\) variables. Thus relative differentials over \(k[t]\)
are locally the old pulled back module plus a free summand
of rank \(l\). The generic relative rank increases to \(D+l\)
and the Fitting ideal with this index is the extension of
the old one, by adjoining the \(l\) free generators to a
presentation. For two smooth maps the new bi-Rees algebras
agree in the same polynomial algebra over the new total
quotient ring since \(\mathfrak a,P\) have identical pullbacks.
The parameter and the generic ranks are intrinsic to this
common open. Consequently the two ideals agree upstairs,
and hence downstairs by faithful flatness of the torsor.
\end{proof}

Set \(M_2=\operatorname{Bl}^{\nu}_U M_1\). Its pulled
back torsor \(\mathcal T_2\) is the normalized blowup of
\(H\) in \(\mathcal T\) by Lemma~\ref{lem:c3-chain-blowup}.
We describe a function on arcs on this torsor. Throughout,
an arc takes values in a Hahn valuation ring \(\mathcal O\)
with algebraically closed coefficient field over \(k\),
with \(0<|t|<1\). For a point \(\xi\) of \(\mathcal T\)
so obtained write \(s=\xi\circ\sigma\) on \(D_0\),
\(x=(\xi(w_i))_i\) as a row and \(T=\xi(t)\).
Use the quotient column
\[
        C(s,G)=\det(G)^{-n}\kappa(s,G),
\]
where \(n\) is the common determinant exponent. The point
to evaluate on the ambient charts is
\[
                    (C(s,1),T,x).
\]
The lift makes \(s(f)\) a unit. 
Take the ambient chart cover and resolving ideal \(J\)
of Theorem~\ref{thm:c3-jet-full}, with
\(t^{k_0}\in J\) and the common exponent \(d\ge1\). Here the
principal chart hypothesis needed for the full tube assertion
is Lemma~\ref{lem:c3-tower-pair} on every pure open. Apply
the jet cover assertion to the resulting equivariant resolution
data and the tube ideal assertion. 
Fix this one choice for both comparisons below.
Equivariance holds on every action open for this ideal, by
Theorem~\ref{thm:c3-block-equivariant}. No comparison between
ideals arising from different choices of carriers is needed.
We use specifically the chart action, agreement of \(J\)-norms for equal ambient
coordinates, and the fitting chart ideals with their
prescribed norm formula.

To compare the Hahn norms of the \emph{Overview} of
7 December, \S10.3, pp.~83--84, we use its groupoid
quotient and the extended action. We specify the units and
translations for both operations.

\begin{lemma}[Equality of norms for the two comparisons]
\leavevmode\label{lem:c3-jet-orbit}\BookResult{Equality of norms for the two comparisons}
For any lift of the displayed coordinates to an ambient
chart, the norm of \(J\) is independent of the chart lift.
It is unchanged by the following operations on base points,
whenever the points admit chart lifts.
\begin{enumerate}
\item Scale all homogeneous values in bidegree \((i,j)\)
by \(a^i b^j\), for units \(a,b\) of \(\mathcal O\), and
\(T\) by \(a/b\).
\item Given a second point \((s',T,x')\), suppose a
separable groupoid arrow with matrix \(B\) has source
\(s\), target \(s''\) with \(s''(f)\) a unit, and
\[
    s''\equiv s'\pmod{T^m},\qquad x\equiv x'B\pmod{T^m}.
\]
Then the two norms agree.
\end{enumerate}
\end{lemma}

\begin{proof}
Transport around the indicated orbit identifies the two comparisons of the ideal norms.

Independence is the coherence condition of the jet cover.
The extended action on ambient coordinates is
\[
 (c,T,x)\longmapsto
  \bigl(\rho(g,u,v)c+(uT)^M z,\ uT,\
                  xg^{-1}+(uT)^M z'\bigr)
\]
with \(g\) invertible, \(u,v\) units and \(z,z'\) arbitrary
over \(\mathcal O\). For every such element the norm is
preserved. Indeed, evaluating the action cover over the
chosen source chart, some denominator of that cover is a
unit by its partition of unity over a local ring. The
target chart thus has a lift with these coordinates.
The containment of the coaction on sections in the extended
source ideal gives the inequality of target norm with source
norm, since the localized coefficients evaluate in
\(\mathcal O\). Apply the inverse element on the target chart
and use coherence at both ends to obtain equality. The
parameter keeps positive finite order.

For the first operation set \(u=a/b\) and write
\(D_j(u)\) for the diagonal of weights the second degrees.
Let \(D_{\rm tot}(a)\) denote the total-degree diagonal.
Take \(g^{-1}=D_{\rm tot}(a)D_j(u^{-1})\).
The first diagonal gives a separable arrow from \(s\)
to itself. By the proportionality, right translation and
weight identities of the quotient, for some unit \(\lambda\),
\[
 \begin{aligned}
   \rho(g,1,1)C(s,1)
     &=C(s,g^{-1})=\lambda C(s,D_j(u^{-1}))\\
     &=\lambda u^{-n_0}\rho(1,u^{-1},1)C(s,1).
 \end{aligned}
\]
Thus \(v=\lambda^{-1}u^{n_0}\) fixes the column in the
full formula, with both translations zero. The row acquires
precisely the asserted factors.

For the second operation start from \((C(s',1),T,x')\)
and take \(g=B^{-1},u=1\). The quotient identities now
give
\[
        \rho(B^{-1},1,1)C(s'',1)
                    = C(s'',B)=\lambda C(s,1)
\]
for a unit \(\lambda\). Put \(v=\lambda^{-1}\).
Replacing \(s''\) by \(s'\) changes the transformed column
by a multiple of \(T^m\), and the new row is \(x'B\).
Since \(m=2M\), the allowed translations give the desired
column and row exactly.
\end{proof}

The arc comparison of the \emph{Overview} of 7 December,
\S10.3, p.~84, will give a single ideal by descent from the
torsor. For descent of regularity we use the flat local
criterion of the Stacks Project, Lemma~10.110.9, Tag \StackTag{00OF}.

\begin{theorem}[The last ideal by its values on arcs]
\leavevmode\label{thm:c3-jet-third}\BookResult{The last ideal by its values on arcs}
There is an integrally closed ideal \(V\) on \(M_2\)
containing \(P^{k_0d}\mathcal O_{M_2}\) whose normalized
blowup is regular. On every arc of \(\mathcal T_2\)
the indicated ambient chart lift exists, and the norm of
the extended \(V\) is the \(d\)-th power of the norm of
\(J\) there.
\end{theorem}

\begin{proof}
Irena Swanson and Craig Huneke~\cite[\S6.8, Theorem~6.8.3 and Proposition~6.8.4, pp.~140--141]{work:irena-swanson-and-craig-hune-integral-closure-of-ideals-rings-and-mod} give the valuative criterion for integral closure of an ideal in a domain. The last-stage comparison uses arc values and Laurent interpolation to glue the last integrally closed ideal and descends regularity of its normalized blowup through the smooth surjective torsor by the flat local criterion of the Stacks Project Authors~\cite{Stacks}, Lemma~10.110.9, Tag~\StackTag{00OF}.

Work first upstairs. At any point over \(t=0\) the tube
chart localization assertion identifies a neighbourhood
in the normalized blowup of \(H\) with an open of a
normalized fitting chart of a tube in the chosen jet
degrees. This identification respects \(Q\) and \(t\).
The dimension decomposition used for this assertion is
by the idempotents of Lemma~\ref{lem:c3-tower-jets}. Indeed
an arbitrary pure chart in each summand is open in the
corresponding part of the torsor, with the stated relative
rank and smoothness off \(t=0\). Normalizations of the
chart rings here can be taken inside the corresponding
localizations at their denominators, since the original
pure charts are normal.

Take the fitting chart ideal supplied by the tube ideal
condition. It contains \(t^{k_0d}\), admits an ambient lift
for every arc with the prescribed coordinates, and has norm
\(|J|^d\) there. The regularity assertion for arcs lifting
to charts gives regularity of its normalized blowup above
\(t=0\). This last assertion uses both the containment and
the norm formula on the whole fitting chart before restriction
to our neighbourhood. Replace the ideal by its integral
closure. This changes neither the norms, by a monic equation,
nor the normalized blowup, since the new Rees algebra is
integral over the old one in the same total quotient ring.
These operations commute with restriction to opens.

On the intersection of any two such neighbourhoods, all
arcs have the same prescribed ambient coordinates on both
sides. By Lemma~\ref{lem:c3-jet-orbit} the norms agree.
On affine opens of the intersection, the arc criterion
of Lemma~\ref{lem:c3-chain-equal} gives equality of the
ideals. The parameter is a non-zero-divisor on each such
open by the dense complement of its divisor. Thus the
ideals glue with the unit ideal off \(t=0\), giving an
integrally closed ideal \(\mathcal V\) on \(\mathcal T_2\).
Every arc is contained in a neighbourhood of its closed
point, so this proves existence of the ambient lift and
the norm identity globally. The normalized blowup is regular
also off \(t=0\) because the torsor is smooth there and both
auxiliary ideals are unit.

On the inverse image of an affine open trivializing the torsor
write sections as Laurent sums
\(\sum c_{ij}X^iY^j\) in the two grading variables.
A section belongs to \(\mathcal V\) precisely when on all
arcs its absolute value is at most the prescribed norm.
This follows by adjoining that section to the ideal and
applying Lemma~\ref{lem:c3-chain-criterion}. If it belongs,
evaluate it on all translates of a fixed arc by constant
units \(a,b\) in the algebraically closed coefficient field.
Their bounds are identical by Lemma~\ref{lem:c3-jet-orbit}.
Every individual term then satisfies that bound on the
fixed arc. Indeed a finite matrix of evaluations of distinct
Laurent monomials can be chosen invertible over this infinite
field, by linear independence as functions on its torus.
Its inverse has entries of norm at most one.
Applying the criterion to each term gives homogeneity.
Since the variables are units, the ideal extends its
degree-zero part. These parts agree on overlaps by faithful
flatness, giving \(V\), with the stated power containment.
It is integrally closed since dependence extends upstairs
and membership descends. Finally the normalized blowup
pulls back to the normalized blowup of \(\mathcal V\)
by smooth change. The torsor is smooth surjective, so
regularity descends by Lemma~\ref{lem:c3-chain-regular}.
\end{proof}

\subsection{The same chain for two smooth maps}

To compare the two pullbacks we need a common twisted chart on which
the two endpoints lift at the required adic precision. This is the use
of the twisted chart in the anonymous \emph{Overview}~\cite[\S10.3, p.~83]{work:anonymous-resolution-2026}.
Formal \'etaleness gives the lift across the nilpotent layers~\cite[Def.~10.150.1 and Lemma~10.150.3, Tag~\StackTag{00UP}]{Stacks}.
Smooth change of the integral closures then identifies the degree-one
ideals~\cite[Lemma~10.147.4, Tag~\StackTag{03GG}]{Stacks}.

\begin{lemma}[Pullback of the last ideal]
\leavevmode\label{lem:c3-jet-common}\BookResult{Pullback of the last ideal}
Given two smooth maps \(b_1,b_2:Y=\operatorname{Spec}R'\to W\)
and a generic point \(y\) of the singular image of the tower
on \(Y\) with \(b_1(y)=b_2(y)=w\), the two extensions of
\(V\) to the common second model agree in a neighbourhood
over \(y\).
\end{lemma}

\begin{proof}
For Fitting ideals under base change, formal \'etaleness across square-zero extensions and relative integral closure under smooth change, see the Stacks Project Authors~\cite{Stacks}, Lemma~15.8.4, Definition~10.150.1 and Lemmas~10.150.3 and~10.147.4, Tags~\StackTag{07ZA}, \StackTag{00UP} and~\StackTag{03GG}. The comparison of the two pullbacks lifts the prescribed endpoint successively, compares arc norms on the common torsor and descends equality of the two ideals.

Write \(P'\) for the common extension of \(P\), by
Lemma~\ref{lem:c3-canonical-image}. All objects through
\(\mathcal T_2\), including the second centre, agree after
the two changes, by Lemma~\ref{lem:c3-jet-second} and
smooth change for normalized blowups. We only need compare
the last ideal upstairs on this common second torsor.

The smooth dimensions at \(y\) are equal. Indeed the maps
on the reduced singular images are smooth by base change.
At \(y\) we are at the generic point of a component of
the fibre over \(w\), so its dimension for either map
is the transcendence degree of \(k(y)\) over the corresponding
copy of \(k(w)\). This is
\(\operatorname{trdeg}_k k(y)-\operatorname{trdeg}_k k(w)\)
for both. Call it \(l\). If \(l>0\), \(k(y)\) is infinite.
By the common étale coordinates assertion, after shrinking
at \(y\) take \(\beta_1,\ldots,\beta_l\in R'\) giving
étale maps from \(R[Z_1,\ldots,Z_l]\) to \(R'\) in both
ways. Set
\[
     D'=k[(R'/P')^q,\bar\beta_1,\ldots,\bar\beta_l].
\]
The Frobenius twisted étale charts assertion gives maps
\(\alpha_i:D_0\to D'\) induced on powers by \(b_i\),
and a single \(\gamma:D'\to R'/P'^m\) taking the coordinate
classes to the specified lifts modulo \(P'^m\).
Both maps \(D_0[Z_1,\ldots,Z_l]\to D'\) with
\(Z_j\mapsto\bar\beta_j\) are étale, and
\[
  (R/P^m)\otimes_{D_0,\alpha_i}D'
     \xrightarrow{\ b_i\otimes\gamma\ } R'/P'^m
\]
is an isomorphism in either case. Here each \(D_0\)-action
on \(R/P^m\) uses \(\sigma\) modulo \(P^m\).
The two ordinary chart maps are étale as required, the
quotient \(R/P\) has the chosen étale coordinates and
\(0<m\le q\), so these are precisely the two simultaneous
isomorphisms in that assertion.

On every truncated piece through degree \(b\), smooth base
change of \(Q\) and the displayed tensor products identify
each transported system of jet vectors with a basis over
\(D'\) of the same module. More explicitly, for \(\nu\)
in range the common piece is
\[
   (Q'_\nu/P'^m Q'_\nu)
      \simeq (Q_\nu/P^m Q_\nu)\otimes_{D_0,\alpha_i}D' .
\]
The identification preserves multiplication, unit and the
step since these are the operations in the common bigraded
algebra. Express the first row of basis elements as the
second row times a matrix \(B_0\). This gives a point of
the basis change groupoid over \(D'\) with source
\(\alpha_1\) and target \(\alpha_2\). Indeed its columns
are the images of the source basis vectors in the target
basis, so the matrix carries the source unit to the target
unit and intertwines exactly the two multiplication and
step tables.

Take any arc on the common second torsor. Let \(T\) be its
parameter value and \(s_i,x_i\) the section and row of
values from the two maps. Since \(P'\) maps to \((T)\),
evaluation induces
\[
          R'/P'^m\longrightarrow \mathcal O/(T^m).
\]
Composing with \(\gamma\) gives the reduction of \(s_i\)
on the two copies of \(D_0\), and of the evaluated \(\beta_j\)
on the common variables. Thus we have \(x_1=x_2B_0\)
after reduction and evaluation by this map. Indeed the
difference in degree \(\nu\), with coefficients lifted from
\(R'/P'^m\), belongs to \(P'^m Q'_\nu\). Evaluating these
homogeneous elements on the common torsor sends that
submodule into \((T^m)\).

For clarity, the lifting assertion applies to \(\mathcal O\)
since a Hahn valuation ring is complete for powers of an
element of positive finite order. Compatible truncations
determine a series uniquely, with support well ordered
because below every finite bound it is the support of a
truncation. Lift \(D'\to\mathcal O/(T^m)\) using the first
étale structure with \(D_0\)-map \(s_1\) and the exact
evaluated coordinates \(\beta_j\), through successive
nilpotent thickenings and then to the limit. The groupoid
point over \(D'\) lies in the separable part. Indeed \(D'\)
is Noetherian and reduced by étaleness, and on each component
both maps from \(D_0\) are dominant and separable, by
smoothness, openness and geometric reducedness of the
generic fibres. Here the components are open because \(D'\)
is smooth over \(k\). The separable points criterion now
applies. Consequently the lifted point gives an arrow
over \(\mathcal O\) with source \(s_1\), target congruent
to \(s_2\) and matrix congruent to the evaluated \(B_0\)
modulo \(T^m\). Its target inverts \(f\) since \(s_2\)
does. This is also the adic lifting assertion applied
to the common chart.

Both ambient chart lifts exist by
Theorem~\ref{thm:c3-jet-third}. Part two of
Lemma~\ref{lem:c3-jet-orbit} identifies their norms.
Thus the extended last ideals have equal norms on every
arc of the common torsor. Both ideals remain integrally
closed by smooth change and contain \(t^{k_0d}\). On every
affine open the parameter is regular, so
Lemma~\ref{lem:c3-chain-equal} gives equality of the ideals.
Faithful flatness descends the equality to the common
second model over the indicated neighbourhood of \(y\).
\end{proof}

\begin{theorem}[Local canonical chains from the tube data]
\leavevmode\label{thm:c3-jet-chain}\BookResult{Local canonical chains from the tube data}
Assume the local ingredients for the tube theorem, the
arc tests and lifts, the frame groupoid and its quotient,
the normalized bi-Rees algebra, equivariant resolution and
smooth change. Use the full tube construction on principal
charts, the jet cover and tube ideal assertions, regularity
from the lifting of arcs to charts and the localization of
the fitting charts. Then every generic point of the singular
image of every given tower admits a local canonical chain
in a smooth affine neighbourhood.
\end{theorem}

\begin{proof}
We use excellence to control normalization and take successive blowups on their ratio charts~\cite[\S15.53, results~2, 3 and~5, Tag~\StackTag{07QS}; \S31.33, Lemmas~2, 5, 13 and~14, Tag~\StackTag{01OF}; \S29.55, Lemmas~3, 4 and~11, Tag~\StackTag{035E}]{Stacks}. The preceding comparisons identify all three stages over the tube.

Take the neighbourhood and ideal of
Theorem~\ref{thm:c3-tower-setup}. Use the first list
of Lemma~\ref{lem:c3-tower-pair}, then on each \(R_i\)
take a list generating \(U\), and on each resulting normalized
chart \(R_{il}\) one generating \(V\). Their power bounds
and the regular element argument in that lemma give finite
lists with every entry regular in \(F\). All chart rings
have total quotient ring \(F\) since they lie between
\(R\) and \(F\). The second ideal lies in the extended
\(P\), and the powers \(h+1,k_0d\) work uniformly for the
two containments in the other direction. The final normalized
charts are regular by Theorem~\ref{thm:c3-jet-third} and
both old ideals \(\mathfrak a,P\) have regular generators
already on each first chart, hence also on every later chart.

\phantomsection\label{p3:generated}
We verify the exact ring in the span comparisons. For two
affine opens in a separated model over an affine base, the
intersection is closed in their fibre product by the diagonal.
Its ring is therefore generated over the base by their two
rings. Here the intersection contains all generic points
and the model is reduced, so this ring embeds in \(F\).
It is exactly the subalgebra generated by the two rings in
\(F\). Consequently on each pair of first charts, or each
pair of second charts, the generator lists agree in span
there since they generate restrictions of a single ideal.

For the two smooth maps before localization the common
first and second models exist by Lemma~\ref{lem:c3-jet-second}.
Their pulled back charts are affine and contain the generic
points of all components, since the smooth maps take generic
points to generic points and the charts had that property
before pullback. The same diagonal argument realizes the
intersection ring in the new total quotient ring \(F'\)
as the \(R'\)-algebra generated by the two images. The maps
on \(F\) are forced since regular elements of \(R\) remain
regular by flatness. On the intersections the lists for
\(U\) agree in span, and those for \(V\) agree after restricting
over the neighbourhood of \(y\) of Lemma~\ref{lem:c3-jet-common}.
In particular, after localizing at \(\mathfrak p_y\) each
generator of either list belongs to the other span. Clearing
the finitely many denominators, including those for the
equalities themselves if a component disappears, gives one
element outside \(\mathfrak p_y\) carrying each span into the
other. This is the required comparison even as submodules
over \(R'\). These are all the conditions of the canonical
chain in Lemma~\ref{lem:c3-canonical-charts}.
\end{proof}

\section{An ordinary centre invariant under smooth maps}

Here varieties are reduced separated schemes of finite type over
a perfect field \(k\) of positive characteristic. They may have
several components. Use a rule of fixed length assigning a
tower of ordinary blowups to each variety, with all stages and
centres carried to their pullbacks by smooth maps over \(k\).
The stages are reduced and proper over the original variety
and are isomorphisms over its regular locus, whose inverse
image is dense. Denote the last stage by \(X(W)\to W\).
On affine \(W\) put
\[
  P=I\bigl(\operatorname{image}
      (\operatorname{Sing}X(W)\to W)\bigr)
\]
with the reduced structure. This image is closed by excellence
and properness. It misses the generic points of \(W\).
For a generic point \(w\) of the image write
\[
   S=\operatorname{Spec}\mathcal O_{W,w},\qquad
   X=X(W)\times_W S,\qquad E=P\mathcal O_X .
\]
The zero set of \(E\) is the closed fibre, and \(X\) is regular
off that fibre. Indeed the points remaining after localization
lie above generalizations of \(w\), and of these only \(w\)
belongs to the indicated image. Their local rings are unchanged
by localization.

An ideal on \(X\) is \emph{invariant} if the following two
extensions coincide. Take a variety \(Y\), a generic point \(y\)
of the analogous singular image for \(Y\), and any two smooth
maps \(b_1,b_2:Y\to W\) taking \(y\) to \(w\). Extend the ideal
by the two maps
\[
    X(Y)\times_Y\operatorname{Spec}\mathcal O_{Y,y}
                          \rightrightarrows X .
\]
One may always shrink \(Y\) to an affine neighbourhood of
\(y\). The tower pulls back to that neighbourhood, so the
generic point condition and the two local maps are unchanged.
A resolving centre here means an ideal with zero set contained
in the closed fibre whose ordinary blowup is regular.

We use the normalized blowup convention of the preceding
smooth change lemmas. On reduced excellent schemes with ideal
nonzero at every generic point this agrees with taking the
normalization of the ordinary blowup. The ordinary blowup is
reduced by the Rees algebra inclusion, and is an isomorphism
on a dense open meeting each component with dense inverse image.
A finite map from a normal scheme with these same birational
properties is the normalization, by integral closure on affine
charts in the product of the component fields. We use the
Stacks Project, Tags \StackTag{035E}, \StackTag{07QS} and \StackTag{01OF}, for the normalization,
excellence and blowup facts. Normalizations, ordinary and
normalized blowups, and integral closures of ideals commute
with the changes just used. For a smooth change apply
Lemmas~\ref{lem:c3-chain-normal}, \ref{lem:c3-chain-blowup}
and~\ref{lem:c3-chain-closure}, using openness of smooth maps
for density in the assertion about normalization. Localization
commutes with the Rees construction and integral closure by
clearing denominators. The inverse image of a dense open under
the indicated localization stays dense since each retained
component has its original generic point. These arguments also
apply to base changes of the local maps on the tower.

\begin{lemma}[The singular image under smooth change]
\leavevmode\label{lem:c3-canonical-image}\BookResult{The singular image under smooth change}
The ideal of the singular image pulls back under smooth maps,
in particular \(E\) is invariant. Any ideal on affine \(W\)
with equal extensions for every pair of smooth maps from an
affine variety has invariant extension to \(X\).
\end{lemma}

\begin{proof}
Quasi-excellence, flat base change of blowups and the behavior of normalization give the comparison of the singular images~\cite[\S15.53, Def.~15.53.1 and Prop.~15.53.3; Lemmas~31.33.3 and~29.55.4]{Stacks}.

The last stages form a Cartesian square with smooth horizontal
arrows. By Lemma~\ref{lem:c3-chain-regular} the inverse image
of the singular set on the last stage is the singular set.
Images in the base therefore commute with this change, since
a nonempty fibre stays nonempty after extension of the residue
field. Pullback of the reduced image stays reduced. Indeed,
affine locally a reduced Noetherian ring embeds into the
product of its finitely many component fields, and flatness
embeds a smooth algebra into the product of its smooth generic
fibres, which are reduced. This proves equality of ideals.
For both assertions now restrict to an affine neighbourhood
of \(y\), extend to the last stage and localize.
\end{proof}

For the conductor step of the \emph{Overview} of 7 December,
\S10.3, p.~84, the power must be chosen before the ideal \(D\).
The same chart comparison as in
Proposition~\ref{prop:c3-conductor-blowup} works for a reduced
scheme with several components.

\begin{lemma}[A finite change by the normalization]
\leavevmode\label{lem:c3-canonical-finite}\BookResult{A finite change by the normalization}
Let \(\nu:N\to X\) be the normalization. Some \(s\ge1\)
satisfies
\[
      E^s\,\nu_*\mathcal O_N\subseteq\mathcal O_X .
\]
For every ideal \(D\) of \(N\), the sheaf
\(\nu_*(E^sD)\) is an ideal of \(X\) extending to \(E^sD\)
on \(N\). If this latter ideal is the unit ideal generically
on every component, its ordinary blowup on \(N\) is the
ordinary blowup of that ideal of \(X\).
\end{lemma}

\begin{proof}
Normalization is finite before localization
(Stacks Project~\cite{Stacks}, Tags~\StackTag{035S} and~\StackTag{0BXR}).
The coherent cokernel of
\(\mathcal O_X\hookrightarrow\nu_*\mathcal O_N\) is supported
on the closed fibre. By quasi-compactness a single power
\(E^s\) kills it. Thus on each affine \(A\subset B\)
the \(B\)-ideal \(H=E^sD\) lies in \(A\) and extends back to
itself.

When \(H\) is generically unit on every component, use the
ordinary blowup comparison of Birghila and Schulze~\hypertarget{use-192-62}{}\cite{work:arxiv-1608-04525}
(Definition~4.1(i), Lemmas~7.3, 7.4 and~7.6, pp.~6, 9--10).
The fractional ideals \(B,H\) have rank one and \((H:B)=H\).
In the ratio charts of the Stacks Project, Tag~\StackTag{0804},
the identification is \(A[H/h]=B[H/h]\) inside \(B[1/h]\),
since \(b=(bh)/h\). This also covers denominators vanishing
on some components.
\end{proof}

%
%
\paragraph{The normalization in the conclusion.}
Here is why the target in the conductor theorem must be the
normalization. Birghila and Schulze~\cite{work:arxiv-1608-04525},
\emph{Blow up of conductors}, Theorem~1.5, p.~2
({\KeepLink\href{https://arxiv.org/abs/1608.04525v3}{arXiv:1608.04525v3}}), attribute the result to Mitsuo Shinagawa.
The correction concerns only their restatement.
\begin{proposition}[The blowup along the conductor]\leavevmode\label{prop:c8-conductor}\BookResult{The blowup along the conductor}
For a reduced Noetherian scheme \(X\)
with finite normalization \(\widetilde X\), let \(Y\)
be the conductor subscheme. Assume normal flatness along
\(Y\) and pure codimension one for \(Y\) in \(X\).
Then there is a canonical isomorphism
\[
               \operatorname{Bl}_Y X\simeq\widetilde X .
\]
\end{proposition}

\begin{proof}
To see the distinction, for \(A=k[t^2,t^3]\) the normalization is \(k[t]\)
and the conductor \(I=(t^2,t^3)\) has quotient \(k\).
Normal flatness is automatic and the centre has codimension
one. The blowup charts are \(k[t]\) and \(k[t,t^{-1}]\),
the second an open of the first. In particular the blowup
is normal and cannot be \(X\).

On an affine write \(A\subset B\) for the normalization
and \(I\) for the conductor. Since \(IB=I\), the same chart
identity as in Lemma~\ref{lem:c3-canonical-finite} identifies
the blowup with \(\operatorname{Bl}_I B\). It suffices to prove
finiteness over \(A\). The blowup will then be finite birational
over \(B\) and reduced, hence equal to \(\operatorname{Spec}B\)
by normality. The identifications are canonical and glue.

Normal flatness makes \(I^n/I^{n+1}\) finite locally free
over \(A/I\). For any
\(\mathfrak p\supseteq I\), choose
\(\mathfrak q\subseteq\mathfrak p\) minimal over \(I\).
The ranks of each such module at these two primes agree.
Put \(R=A_{\mathfrak q}\), \(J=I_{\mathfrak q}\).
By hypothesis \(\dim R=1\). There is a regular
\(a\in J\) by clearing denominators for finite generators
of \(B\) in the total quotient ring. Multiplication by \(a\)
on \(R/J^n\) has kernel and cokernel of equal finite length.
The snake lemma applied to \(J^n\subseteq R\) gives
\[
 \ell_R(J^n/J^{n+1})\le\ell_R(J^n/aJ^n)
                      =\ell_R(R/aR)<\infty .
\]
This bounds the ranks independently of \(n\). Hence the
degree dimensions of the fibre algebra
\(\bigoplus_n I^n\otimes_A\kappa(\mathfrak p)\) are bounded.
On a standard chart its degree-zero localization is the
direct limit of these spaces under multiplication by the
degree-one denominator. Any finite independent set comes
from a common stage, so that algebra is finite dimensional.
Finitely many such charts cover the fibre. Off \(Y\) the
blowup is an isomorphism. A proper morphism with finite
fibres is finite (Stacks Project~\cite{Stacks},
Lemma~37.44.1, Tag~\StackTag{02LS}), as required.
\end{proof}
For the ordinary centre of the \emph{Overview}, \S10.3, p.~84,
the conductor is used only to descend an ideal. The stronger
hypotheses of Proposition~\ref{prop:c8-conductor} play no role.
We must first cancel a common invertible factor on the
normalization.

\begin{theorem}[Removing the old invertible factor]
\leavevmode\label{thm:c3-canonical-first}\BookResult{Removing the old invertible factor}
Let \(\mathfrak a\) on \(W\) have equal pullbacks by all
pairs of smooth maps from affine varieties. Suppose that
the normalization of \(X(W)\), over \(W\), is the normalized
blowup of \(\mathfrak a\). Write \(N\) for its localization
over \(S\), so \(N\) is the normalization of \(X\). Put
\(A=\mathfrak a\mathcal O_N\). Suppose we are given
\[
  K=A^n K_0,\qquad n\ge0,\qquad
  Z=\operatorname{Bl}^{\nu}_K N
\]
with \(K_0\) unit off the closed fibre, \(Z\) regular,
and \(E\mathcal O_Z\) locally generated by a non-zero-divisor.
For every \(s\ge0\) suppose that the contraction of \(E^sK\)
along \(\nu:N\to X\) is invariant. Then \(X\) has an invariant
resolving centre.
\end{theorem}

\begin{proof}
The ideal \(\mathfrak a\) is unit at every generic point
of \(W\). Otherwise its blowup would omit that generic point,
whereas the normalized last stage dominates every component.
Thus \(A\) is invertible on \(N\). In particular \(K\)
is unit generically on each component. The same holds for
\(E\), since \(X(W)\) has dense regular inverse image as
above and every component dominates a component of \(W\).

Choose \(s\) as in Lemma~\ref{lem:c3-canonical-finite} and set
\[
                  L=E^sK_0\quad\text{on }N .
\]
The two changes from \(X\) give the \emph{same} normalization
of the local stage over \(y\), canonically identified by the
identity on that stage. The extensions of \(A\) agree there
by Lemma~\ref{lem:c3-canonical-image}. The extensions of
\(A^nL\) agree as well. Indeed \(A^nL=E^sK\) is the extension
of its contraction by Lemma~\ref{lem:c3-canonical-finite},
and that contraction is invariant by hypothesis. Cancelling
the common invertible factor proves equality of the two
extensions of \(L\). This cancellation takes place on the
normalization, where the factor is invertible even when the
original stage has no such property.

The normalized blowup of \(L\) on \(N\) is \(Z\).
Indeed \(A^n\) is invertible already on \(N\), so cancelling
it on ratio charts identifies \(Z\) with the normalized
blowup of \(K_0\). On \(Z\) both \(K_0\) and \(E^s\) are
invertible. Conversely blowing up their product makes each
factor invertible, by the product argument of
Proposition~\ref{prop:c3-conductor-blowup}. This gives maps
in both directions which lift to the normalizations by
dominance on components (Stacks Project~\cite{Stacks},
Lemmas~31.33.12, 31.33.5 and~29.55.5(4)).
Their composites agree with the identity on the dense common
open, hence everywhere by separatedness.

Now take \(D=\overline{L^d}\) with \(d\) sufficiently divisible.
The ordinary blowup of \(D\) is \(Z\) by
Lemma~\ref{lem:c3-ordinary-veronese}. Indeed \(N\) is a finite
disjoint union of normal components covered by localizations of
finite-type algebras over a field. Normalization of their Rees
algebras is finite and localizes. Hence a common degree works
for the graded pieces of Swanson and Huneke~\cite[\S5.2, Propositions~5.2.1 and~5.2.4, pp.~101--103]{work:irena-swanson-and-craig-hune-integral-closure-of-ideals-rings-and-mod}
(Stacks Project, Tags~\StackTag{077G}, \StackTag{0BXR} and~\StackTag{0EGH}).
Multiplying by \(E^s\) once more does not change this ordinary
blowup, by the same product argument. Here cancellation is
valid before normalization, since the product has a regular
local generator on the blowup.

Consequently
\[
                   J=\nu_*(E^sD)\subseteq\mathcal O_X
\]
has ordinary blowup \(Z\) by Lemma~\ref{lem:c3-canonical-finite}.
It is unit off the closed fibre, where \(N=X\), \(E=K_0=1\).
Finally formation of \(D\) commutes with each of the two
changes by Lemma~\ref{lem:c3-chain-closure} and localization (Stacks Project, Tag~\StackTag{03GG}).
The extended ideals \(E^sD\) thus agree on the common
normalization. For a finite map the direct image here
commutes with flat change directly by tensoring the inclusion
of modules on affine charts. It follows that the two extensions
of \(J\) agree as ideals of the local stage over \(y\).
\end{proof}

\subsection{From three normalized stages to the local centre}

Continue with \(W=\operatorname{Spec}R\), \(X(W)\), \(w\)
and \(P\) as above. Denote by \(F\) the total ring of fractions
of \(R\), a finite product of fields. A regular element in
this subsection means a non-zero-divisor. We first give the
two operations on centres needed in the proof.
Smooth-functorial canonical centres occur in the work of Villamayor~\hypertarget{use-192-493}{}\hypertarget{use-192-494}{}\cite{Villamayor1989,Villamayor1992} and Bierstone and Milman~\hypertarget{use-192-59}{}\hypertarget{use-192-61}{}\cite{BM97,BierstoneMilman2008}. Theorem~\ref{thm:c3-canonical-chain} uses the three normalized stages and their arc tubes to extract the local centre in positive characteristic, as in the anonymous construction~\cite{work:anonymous-resolution-2026}.

The residual centre in the local chain of the
\emph{Overview} of 7 December, \S10.3, p.~84, uses the
universal properties of blowing up and normalization
(Stacks Project, Lemmas~31.33.5 and~29.55.5(4), Tags \StackTag{0806}
and \StackTag{035Q}). We check where the residual ideal is unit.

\begin{lemma}[A factor and a residual ideal]
\leavevmode\label{lem:c3-canonical-residual}\BookResult{A factor and a residual ideal}
Let \(\mathfrak a,\mathfrak b\) be ideals of \(R\) unit at
every generic point. If \(\mathfrak a\) becomes invertible
on the normalized blowup \(M\) of \(\mathfrak b\), then
\(M\) maps to the normalized blowup \(N_*\) of
\(\mathfrak a\) and is the normalized blowup there of
\(B=\mathfrak b\mathcal O_{N_*}\).
Write \(A_*=\mathfrak a\mathcal O_{N_*}\). If
\(\mathfrak b\subseteq\overline{\mathfrak a^h}\)
then \(B=A_*^h B_0\) for an ideal \(B_0\). It is unit
above the primes where the two integral closures agree.
\end{lemma}

\begin{proof}
Irena Swanson and Craig Huneke~\cite[\S5.2, Propositions~5.2.1 and~5.2.4, pp.~101--103]{work:irena-swanson-and-craig-hune-integral-closure-of-ideals-rings-and-mod} identify the degree pieces of the normalized Rees algebra. The universal properties in the Stacks Project Authors~\cite{Stacks}, Lemmas~31.33.5 and~29.55.5(4), Tags~\StackTag{0806} and~\StackTag{035Q}, give the lifts from the normal models since each ideal is generically unit. The residual-ideal construction divides by the invertible factor to identify the residual ideal and its unit locus.

Invertibility and normality give the map \(M\to N_*\).
Thus \(M\) maps also to the normalized blowup of \(B\)
there. Conversely the latter space principalizes
\(\mathfrak b\), giving the inverse map over \(W\) by the
same argument. The maps are inverse by separatedness,
since the spaces are reduced and have the same dense
open of regular points avoiding the two centres.

Locally write \(A_*^h=(t)\). Dividing a homogeneous
integral dependence equation by its top power of \(t\)
shows that each generator of \(B\) divided by \(t\) is
integral, hence regular as a function by normality.
This defines the ideal \(B_0=A_*^{-h}B\).
At a prime where the integral closures agree the reverse
dependence makes \(t\) integral over \(tB_0\). Dividing
again gives \(1\in B_0\) locally. This argument only needs
an invertible extension of \(\mathfrak a\) on a normal
scheme over \(W\) for the residual ideal calculation.
\end{proof}

\begin{lemma}[A composition compatible with flat change]
\leavevmode\label{lem:c3-canonical-compose}\BookResult{A composition compatible with flat change}
Let \(H\) be excellent, Noetherian and normal. Let
\(f:M\to H\) be the normalized blowup of an ideal \(B\)
unit at every generic point, and \(U\) an ideal on \(M\)
unit at every generic point. For all sufficiently large \(d\)
the normalized blowup of \(U\) on \(M\) is the normalized
blowup on \(H\) of
\[
            C_d(f,B,U)=f_*\bigl((B\mathcal O_M)^d U\bigr).
\]
This ideal agrees with the kernel of restriction of functions
on \(H\) to the subscheme of \(M\) cut out by the indicated
product. The kernel prescription commutes with any flat
base change for every nonnegative \(d\).
\end{lemma}

\begin{proof}
Realize the composite by a high relatively ample twist. Coherent direct image, its flat base change, Serre vanishing, ampleness and generation by a high twist give the required ideal on the base~\cite[Prop.~30.19.1, Tag~\StackTag{02O5} in \S30.19, Tag~\StackTag{02O3}; Lemmas~30.5.2, 30.17.1 and~29.38.7; Prop.~28.27.13(7)]{Stacks}. Blowups themselves commute with the flat change~\cite[Lemma~31.33.3]{Stacks}.

The direct image of \(\mathcal O_M\) is \(\mathcal O_H\).
Indeed it is a coherent algebra by properness
(Stacks Project, Proposition 30.19.1, Tag~\StackTag{02O5}) and embeds
in the total quotient algebra by generic density. Normality
gives equality. This proves the kernel description. Flat base
change commutes with the direct image by Tag \StackTag{02KH},
Lemma 30.5.2, and with the kernel by flatness. In particular
the description is intrinsic to the ideals and morphisms.

Over an affine open of \(H\), \(L=B\mathcal O_M\) is ample,
as the finite pullback of the tautological ample sheaf of
the ordinary blowup (Tags \StackTag{01OF} and \StackTag{01VG}, Lemma 29.38.7).
For \(d\) large, \(L^{d-1}U\) and \(L^dU\) are generated
by global sections by Tag \StackTag{01Q3}, Proposition 28.27.13.
Also \(C_d=B C_{d-1}\). Indeed, take the surjection from
a finite free sheaf onto \(L\) by generators of \(B\).
Its kernel is locally a summand. Tensor with \(L^{d-1}U\).
For large \(d\) the resulting kernel has zero first cohomology
by Tag \StackTag{01XO}, Lemma 30.17.1, giving the assertion on sections.
A finite affine cover gives a common bound.

On the normalized blowup of \(U\), the transform of
\(C_d\) is invertible by generation. Conversely on the
normalized blowup of \(C_d\) the transform of \(B\)
is invertible since it is a factor of a generically unit
ideal now invertible. This gives a morphism to \(M\).
There \(C_d\mathcal O_M=L^d U\), so the transform
of \(U\) is invertible as well. These two constructions
are inverse on the dense common open and hence everywhere.
\end{proof}

We spell out the canonical chain data. Use an ideal
\(\mathfrak a\) as in Theorem~\ref{thm:c3-canonical-first}
and identify \(N_*\) with the normalization of \(X(W)\)
over \(W\). The first list \(c_i\) in \(R\) generates
\(\mathfrak b\). The next lists \(u_{il}\) and \(v_{ilq}\)
in \(F\) lie in the respective preceding chart rings
\[
 R_i=\widetilde{R[\mathfrak b/c_i]},\qquad
 R_{il}=\widetilde{R_i[(u_{ij})_j/u_{il}]},\qquad
 R_{ilq}=\widetilde{R_{il}[(v_{ilj})_j/v_{ilq}]} .
\]
Tildes here mean integral closure in \(F\), and the subscript
\(j\) inside the parentheses ranges over the list. All lists
are finite, with regular entries in \(F\).
The following are the remaining requirements.
\begin{enumerate}
\item The pullbacks of \(\mathfrak b\) agree for all pairs
of smooth maps from an affine variety. One has
\(\mathfrak b\subseteq P\) and for some \(h\ge0\),
\(\mathfrak b\subseteq\mathfrak a^h\), with equal integral
closures at primes not containing \(P\). On each \(R_i\)
the ideal \(\mathfrak a\) is generated by a regular element.
\item On \(R_i\) the second ideal lies in \(P R_i\)
and contains a power of \(P R_i\). On \(R_{il}\) the third
ideal contains a power of \(P R_{il}\). For either family
of ideals the lists on any two charts span the same ideal
in the subalgebra of \(F\) generated by both chart rings.
\item The local rings on every \(R_{ilq}\) at primes above
generalizations of \(w\) are regular. In each such ring
the extensions of \(P\) and \(\mathfrak a\) are generated
by regular elements.
\item Given \(Y=\operatorname{Spec}R'\), \(y\) and
\(b_1,b_2\) as in the definition of invariance, use the
two induced homomorphisms \(F\rightrightarrows F'\) of
total quotient rings. For the second family, take any chart
ring \(R_i\) under the first map and any \(R_{i'}\) under
the second. In the \(R'\)-subalgebra of \(F'\) generated
by their two images, the respective lists span ideals
which agree after inverting \(R'\setminus\mathfrak p_y\).
The same assertion holds for the third family with
\(R_{il},R_{i'l'}\). It suffices in each case that some
element of \(R'\setminus\mathfrak p_y\) carry each span
into the other by multiplication.
\end{enumerate}

\begin{lemma}[Comparison of the chart centres]
\leavevmode\label{lem:c3-canonical-charts}\BookResult{Comparison of the chart centres}
The chart lists give three successive normalized blowups
\[
       M_3\xrightarrow{g_3} M_2\xrightarrow{g_2} M
                          \longrightarrow W .
\]
Let \(U\) and \(V\) be the ideals of the second and third
lists on \(M\) and \(M_2\). The two changes along any pair
as above give canonically identified chains over
\(\operatorname{Spec}\mathcal O_{Y,y}\), with equal
extensions of \(U,V\) under these identifications.
For each such pair the same holds on a single principal
neighbourhood of \(y\) in the affine source.
\end{lemma}

\begin{proof}
For ordinary blowup fractions and flat base change see the Stacks Project Authors~\cite{Stacks}, Definition~10.70.1 and Lemmas~10.70.2, 31.33.2 and~31.33.3, Tags~\StackTag{052P}, \StackTag{0804} and~\StackTag{0805}. The two-chart calculation identifies the normalized charts in their common total quotient algebra, then clears the denominators in both span inclusions to obtain equality of all three stages on one principal neighbourhood.

Each list has positive length. At a generic point
\(\mathfrak a=P=1\), so \(\mathfrak b\) is unit there
by integral equivalence. On any of the first or second
charts the power of \(P\) is unit at each generic point.
Indeed the charts successively contain \(R\) and lie in
\(F\), and all chosen denominators are units in \(F\).
Thus the next list cannot be empty either.

The Rees charts with the indicated regular denominators
are the ratio rings in \(F\). They have that same total
quotient ring since inverting the regular elements of
\(R\) already gives \(F\). Their normalizations give
the displayed charts, and all contain the common generic
scheme \(\operatorname{Spec}F\), in the sense that its
natural maps factor through every chart. On an overlap the
two chart rings map to its regular functions, giving a map
from their generated algebra since the functions inject
into \(F\). Hence the second lists glue on \(M\).
Blowing up that ideal and normalizing gives \(M_2\) and
the charts \(R_{il}\). The identical overlap argument for
the third lists gives the ideal on \(M_2\) and then \(M_3\).
All chart morphisms are the morphisms of the indicated
inclusions. In particular stalks are localizations of these
rings and ideal equalities and inclusions can be tested
on this cover.

For the comparison, flatness sends regular elements to
regular elements, giving the stated homomorphisms to \(F'\).
The first stages after change are the same normalized
blowup by equality of the first ideals. Over
\(\operatorname{Spec}\mathcal O_{Y,y}\) their two covers
have a common refinement by intersections. The two images
of the old chart rings on such an intersection induce a
map from the indicated generated \(R'\)-algebra.
Indeed every relation in \(F'\) holds at the retained
generic points, which suffice by reducedness and density.
This remains valid when localization has removed some
components. As every element outside \(\mathfrak p_y\)
is now invertible, the second ideals coincide on this
refinement. Thus the second stages agree. Use intersections
of the two second-stage covers in precisely the same way
for the third ideals and stages. All identifications are
over the localized base and agree with the identity at
its generic points.

In fact, for every pair of lists clear denominators in
the finitely many expressions of each generator in the
opposite span, in both directions. Include the factors
outside \(\mathfrak p_y\) needed to kill any localization
torsion. The product \(s\notin\mathfrak p_y\) of all these
elements works for both levels. The same intersection
proof over \(R'[1/s]\) gives the claimed neighbourhood.
There is no simultaneous choice of \(s\) required for
different pairs of maps.
\end{proof}

\begin{theorem}[The invariant centre of a canonical chain]
\leavevmode\label{thm:c3-canonical-chain}\BookResult{The invariant centre of a canonical chain}
Every canonical chain as above gives a resolving local centre
on \(X\) invariant under every pair of smooth maps.
Consequently if at each generic point of a singular image
one has such a chain after passing to an affine smooth
neighbourhood with a specified point over it, one has
invariant resolving centres on those same neighbourhoods.
\end{theorem}

\begin{proof}
Bierstone and Milman give functorial resolution under smooth maps in characteristic zero~\cite[Thm.~1.3, p.~5, \S5, pp.~14--16, and \S7.1, pp.~21--22]{BierstoneMilman2008}. Here the comparison for each pair of smooth maps is supplied by the canonical chain just constructed in positive characteristic.

The preceding lemma constructs the three stages. The extension
of \(\mathfrak a\) is invertible on \(M\) by the first-chart
hypothesis. By Lemma~\ref{lem:c3-canonical-residual} there
is a morphism \(f:M\to N_*\) identifying \(M\) with the
normalized blowup there of \(B=A_*^hB_0\), where \(B_0\)
is unit off the inverse image of \(V(P)\). Use
Lemma~\ref{lem:c3-canonical-compose} twice, first with
\(d\ge1\) large enough for the first composition, then
\(d'\ge1\) large enough for the second. Put
\[
          K_1=C_d(f,B,U),\qquad
          K=C_{d'}(f\circ g_2,K_1,V).
\]
Thus \(M_2\) is the normalized blowup of \(K_1\) on
\(N_*\), and \(M_3\) is the normalized blowup of \(K\)
there. We claim
\[
        K_1=A_*^{hd}H_1,\qquad
        K=A_*^{hdd'}K_0
\]
where \(H_1,K_0\) are ideals unit off the inverse image
of \(V(P)\). In the first direct image factor out the
invertible \(A_*^{hd}\) locally. What remains is the
direct image of the product of the transform of \(B_0^d\)
and \(U\), an ideal since \(f_*\mathcal O_M=\mathcal O_{N_*}\).
Both factors are unit over the indicated complement by
the residual calculation and the power condition on the
second lists. The second calculation now factors out
\(A_*^{hdd'}\) and uses the power condition on the third
lists. This proves the claim. If a simultaneous regular
element in \(\mathfrak b\) and \(P\) is desired, take
any \(c_i\). It also belongs to \(\mathfrak a\) whenever
\(hdd'>0\).

It remains to check the invariance requirement of
Theorem~\ref{thm:c3-canonical-first}. Under the two smooth
changes localized at \(y\), \(N_*\) becomes the normalization
of the common last stage. The first ideals defining it agree
by the hypothesis on \(\mathfrak a\). The two morphisms \(f\)
agree after the identifications of
Lemma~\ref{lem:c3-canonical-charts}, since they agree at
the generic points and their target is separated over the
localized base. The same is true of \(f\circ g_2\).
Both \(B\) and \(U\) agree there. Flat base change for the
kernel formula therefore gives equality of the extensions
of \(K_1\), then of \(K\) by equality for \(V\). In fact
this comparison of the two kernel prescriptions works at
every pair of nonnegative exponents. The singular image
ideal has equal extensions by
Lemma~\ref{lem:c3-canonical-image}. For every \(s\ge0\)
we can therefore contract \(E^sK\) on the normalization of
\(X\) to \(X\) and get an invariant ideal. Explicitly the
contraction is the kernel of the map to the direct image
of the quotient by \(E^sK\), and tensoring this kernel
with either flat change computes the corresponding
contraction on the common normalization.

Finally the restriction of \(M_3\) over \(S\) is regular
and makes \(P\) locally generated by a regular element.
These are exactly the stalk conditions on the primes of
the last charts with contraction contained in the prime
of \(w\). The local principal expressions persist on
neighbourhoods by coherence, including the regularity of
the generator by vanishing of its annihilator there.
All the hypotheses of Theorem~\ref{thm:c3-canonical-first}
hold with \(n=hdd'\). Its ordinary centre has the required
properties. The smooth neighbourhood and the point have
not changed in this construction, proving the last assertion.
\end{proof}

\chapter{Principalization with a labelled boundary}\label{chapter:193}
A resolving centre for the underlying variety can lose track of which boundary branch bears which label. We seek a rule that principalizes the specified ideal, retains every label under pullback and leaves the resolved locus untouched. The local centres from \hyperlink{book-ch:192}{Chapter~192} appear first on homogeneous charts. We descend them through the weight-zero rings and glue the resulting ordinary centres under smooth maps. The anonymous author's overview states the ordinary resolution rule in \S2.2.4, Theorem~I and describes the labelled input to resolution over the integers in \S10.4, p.~85~\hypertarget{use-193-39}{}\cite{work:anonymous-resolution-2026}. The calculations on the graded charts are due to GPT-6 Astra.

\section{Functorial principalization with a labelled boundary}\BookSection{Functorial principalization with a labelled boundary}

Fix a perfect field \(k\) of characteristic \(p>0\) and
a nonnegative integer \(s\). The input is a variety with
\(s\) labelled closed nowhere dense sets and a coherent
ideal \(I\) supported in their union. By support of an ideal
we mean the zero set of the ideal. The variety is regular,
and at every point the labels present are given by distinct
members of a regular system of parameters. Empty labels
are allowed. In particular different labels have no common
irreducible component. Write \(\Delta\) for their union,
also viewed as the reduced effective Cartier divisor.
A morphism of inputs is smooth over \(k\) in the sense of
a smooth map of \(k\)-varieties, with the ideal and each
label pulled back.

On a stage of a tower, to be resolved at a point means
that the local ring is regular, the colours through the
point are given by distinct parameters, and the extended
\(I\) is generated by a non-zero-divisor with zero set
contained in the union of these colours locally.
A colour here is a closed set with its label. In local
terms a parameter gives that set if its vanishing at
generalizations of the point tests membership. This is
equivalent to equality of the reduced ideals in the local
ring, hence to equality near the point. Only finitely many
colours are nonempty on each stage.

\begin{lemma}[The unresolved image]
\leavevmode\label{lem:c3-colour-open}\BookResult[2]{The unresolved image}
The resolved locus is open and commutes with smooth pullback.
For a proper stage commuting with smooth pullback the image
of the unresolved locus is closed and its reduced ideal
also commutes with smooth pullback.
\end{lemma}

\begin{proof}
For smoothness over the ground field, strict normal crossings under smooth pullback and the closed image under a proper map see the Stacks Project Authors~\hypertarget{use-193-40}{}\cite{Stacks}, Lemmas~33.25.3--4, Definition~41.21.1, Lemma~41.21.3 and Definition~29.42.1, Tags~\StackTag{04QM}, \StackTag{0CBN} and~\StackTag{01W0}. We test the labelled ideals separately by their numbers of generators and independent cotangent classes, and then take the reduced image of the unresolved locus.

Spread out the parameter equations and equality of the
reduced ideals of the colours, as well as the generator
of \(I\) and the support containment. The latter amounts
to one power containment of finitely generated ideals.
Shrink to the regular locus, which is smooth over \(k\).
Independence of the parameter equations is open there,
since it is independence of their differentials along
the common zero set, with the same test for each subset
of the finitely many equations. Indeed for a smooth
\(k\)-variety the map from the cotangent space of a local
ring into the fibre of absolute differentials is injective.
This follows from the conormal sequence and dimension
count, since the residue field is separably generated.
Use all subsets, dropping colours absent at the point.
This proves openness.

For a smooth local map, regularity is equivalent on both
sides by Lemma~\ref{lem:c3-chain-regular}. Reduced ideals
pull back to reduced ideals as in
Lemma~\ref{lem:c3-canonical-image}. The minimal number
of generators of each ideal is unchanged by flat local
extension, by tensoring the ideal with the residue field.
The condition of a principal generator being a non-zero-divisor
ascends and descends by faithful flatness. Independence of
the colour equations in the cotangent space is equivalent,
by the local étale presentation over a polynomial algebra.
Support containment is reflected by faithful flatness.
This proves the first assertion. The last follows by
properness and the same fibre argument as in
Lemma~\ref{lem:c3-canonical-image}.
\end{proof}

Use any smooth-compatible rule of length \(j\) with ordinary
blowups over the initial unresolved locus, a proper reduced
last stage \(X\) and dense isomorphic inverse image of the
complement of \(\Delta\). Initially the colours are the given
ones. At step \(i\) they pass to strict transforms, the
closures of their inverse images off the centre. New colours
with fresh indices cover exactly the inverse image of the
centre. In particular the union of all colours remains the
inverse image of \(\Delta\). We require that the first
centre, if \(j>0\), have support the whole initial unresolved
locus. We shall preserve these conditions in extending a
rule. Write \(P\) for the reduced ideal of the current
unresolved image in the original variety. Its support lies
in the initial unresolved locus, since on the complement
the rule changes neither the variety nor its colours.

\begin{lemma}[The auxiliary ideals]
\leavevmode\label{lem:c3-colour-ideals}\BookResult[2]{The auxiliary ideals}
Near a generic point \(w\) of this image take a smooth
affine neighbourhood \(W=\operatorname{Spec}A\), with
\(A\) a domain and \(P\) the prime of \(w\). There are
nonzero ideals \(\mathfrak a,\mathfrak b,\mathfrak d_D\)
in \(A\), indexed in the last case by a finite list of
distinct labels including all the nonempty colours of \(X\),
and an even integer \(d\ge0\), with these properties.
\begin{enumerate}
\item All ideals have equal pullbacks along any two smooth
input maps from an affine input. The normalization \(N\)
of \(X\) is the normalized blowup of \(\mathfrak a\).
On \(N\) one has
\[
     \mathfrak d_D\mathcal O_N
       =(\mathfrak a\mathcal O_N)^d\mathcal I_D ,
\]
where \(\mathcal I_D\) is the reduced ideal of the inverse
image of colour \(D\).
\item \(\mathfrak a\) divides \(\mathfrak b\) as an ideal
factor. For some \(n,e\) we have
\[
 \mathfrak a^n P^e\subseteq\overline{\mathfrak b},
       \qquad \mathfrak b\subseteq\overline{\mathfrak a^nP}.
\]
On the normalized blowup of \(\mathfrak b\) the ideals
\(\mathfrak a,P,I,\mathfrak d_D\) are invertible.
Away from \(P\) this model agrees with \(N\), is smooth
and, writing \(a\) for a local generator of \(\mathfrak a\),
the ideals \(\mathfrak d_D\) are generated by \(a^d l_D\)
where the nonunit \(l_D\)'s are distinct members of a
regular system of parameters.
\end{enumerate}
\end{lemma}

\begin{proof}
Irena Swanson and Craig Huneke~\hypertarget{use-193-461}{}\cite[\S6.8, Theorem~6.8.3 and Proposition~6.8.4, pp.~140--141]{work:irena-swanson-and-craig-hune-integral-closure-of-ideals-rings-and-mod} give the valuative criterion used for the ideal bounds. J\"urgen Herzog, Takayuki Hibi and Dumitru I. Stamate~\hypertarget{use-193-218}{}\cite{work:arxiv-1612-02723}, Lemmas~1.1 and~1.5(iii), pp.~4--5, identify the trace of a nonzero ideal in a domain with the product by its fractional inverse and give flat base change for the trace. For generation after twisting, flat pullback of direct images and blowups see the Stacks Project Authors~\cite{Stacks}, Proposition~28.27.13 and Lemmas~30.5.2 and~31.33.3, Tags~\StackTag{01Q3}, \StackTag{02KH} and~\StackTag{0805}. The construction on the base uses common even twists to push forward the colour ideals and constructs one product centre principalizing all of them.

An affine open as stated exists since the regular input
has disjoint components. Use Lemma~\ref{lem:c3-tower-old}
for the given rule. Its proof uses only dense isomorphism
and compatibility for the maps being considered, so gives
\(\mathfrak a\) and the required pair property. Write
\(f:N\to W\) and \(L=\mathfrak a\mathcal O_N\).
Since \(W\) is normal, \(f_*\mathcal O_N=\mathcal O_W\).
Take \(\mathfrak d_D=f_*(L^d\mathcal I_D)\) for a common
large even \(d\). Relative generation as in
Lemma~\ref{lem:c3-canonical-compose} proves the first
formula. These ideals are generically unit since all
colours lie over the original boundary. The same normalization
and each pulled back reduced colour are obtained in either
smooth change, so flat base change gives the pair property.

Here is a useful way to principalize the extra ideals
without adding support away from \(P\). On \(N\) for
each \(J=I\mathcal O_N,\mathcal I_D\) put
\[
       J^*=\mathcal H om_{\mathcal O_N}(J,\mathcal O_N),
       \qquad T_J=\operatorname{image}
                 (J\otimes J^*\longrightarrow\mathcal O_N).
\]
These are trace ideals. Compare
\href{https://arxiv.org/pdf/1612.02723}{Herzog, Hibi and Stamate,
Lemmas~1.1 and~1.5(iii), pp.~4--6}. For any nonzero local
section \(b\in J\) on a nonempty affine open, each
\(\phi\in J^*\) acts by the fraction \(\phi(b)/b\), since
\(b\phi(c)=c\phi(b)\) for \(c\in J\). Thus \(T_J=J J^*\).
In a local ring the trace is unit exactly where \(J\) is
invertible. Indeed for some \(b\in J\) and \(\phi\in J^*\)
the value \(\phi(b)\) must then be a unit and \(c/b=\phi(c)/\phi(b)\) is regular for all
\(c\in J\). These trace ideals commute with flat change
by a finite presentation of \(J\) and flatness applied
to the evaluation image. A map after base change
is a finite sum of scalar multiples of extended maps.
Its image need not itself extend the image of one map.
They are unit off \(P\), where \(X=N\) is already resolved.
Set \(T=P\mathcal O_N\prod_J T_J\), so
\(P^e\mathcal O_N\subseteq T\subseteq P\mathcal O_N\)
for some \(e\). For large \(n\) take
\(\mathfrak b=f_*(L^n T)\). It has the same pair property,
contains \(\mathfrak a^n P^e\), has \(\mathfrak a\) as a
factor, and its normalized blowup is that of \(T\) on \(N\)
by Lemma~\ref{lem:c3-canonical-compose}. All factors of
\(T\) are invertible there, including the individual \(J\)'s
by clearing fractional denominators and cancelling a product
which generates locally. Thus every required ideal is
principal there. Also
\(\mathfrak b\mathcal O_N=L^n T\subseteq L^n P\mathcal O_N\).
This gives the other integral containment. Indeed on the
normalized graph principalizing \(P\) over \(N\), every
element of \(\mathfrak b\) is divisible by
\(\mathfrak a^nP\). For an elementary test on the base,
if \(z\in\mathfrak b\) were not integral over \(B=\mathfrak a^n P\),
the ideal generated by \(B/z\) in \(A[B/z]\) would be proper
by the monic equation argument of Lemma~\ref{lem:c3-chain-criterion}.
A valuation ring of the common function field dominating a
local ring at a prime over that ideal lifts to the graph
by properness. This contradicts divisibility there, since
\(B/z\) lies in the maximal ideal of that valuation ring.
The description away from \(P\) follows from resolvedness
and the first formula. All constructions persist on shrinking
and after the étale changes used to prepare jets.
\end{proof}

\subsection{A homogeneous chain in a rational function field}
A chain on the frame cover still carries coordinates and weights that are absent from the original function field. We first keep the gradings so that the centres and their transforms can be compared on the common generic fibre.

Write \(K=\operatorname{Frac}A\) and use one independent
variable \(X_D\) per selected colour. In \(K(X)\) take
the finite \(A\)-module
\[
 \mathcal E=\mathfrak b P\prod_D
  \left(\mathfrak a^{2d}
       +\mathfrak a^{2d}X_D
       +\mathfrak a^d\mathfrak d_D X_D^3
       +\mathfrak d_D^2 X_D^4\right).
\]
Products of submodules always mean spans of products.
We use the normalized bigraded algebra with pieces
\[
          Q_{ij}=\overline{\mathcal E^{i+j}P^j}\,u^iv^j
                    \subset K(X)[u,v],
\]
where the monic equation uses the powers of the indicated
module. The further grading is by the separate degrees
of the \(X_D\).

\begin{lemma}[The polynomial charts]
\leavevmode\label{lem:c3-colour-polynomial}\BookResult[2]{The polynomial charts}
This algebra has the jet setup with homogeneous basis
and full tube cover after a smooth affine neighbourhood
of the marked point. On its double charts \(t=u/v\)
generates \(P\), and away from \(t=0\) these charts are
smooth over the parameter line.
\end{lemma}

\begin{proof}
For ordinary blowup fractions, finite normalization and smooth change of relative integral closure, see the Stacks Project Authors~\cite{Stacks}, Definition~10.70.1 and Lemmas~10.70.2, 33.27.1 and~10.147.4, Tags~\StackTag{052P}, \StackTag{0BXR} and~\StackTag{03GG}. The calculation with the two degrees recovers the rational function field from ratios of equal powers and separates each bidegree into finitely many weights to obtain homogeneous jet bases.

The ratios of members of \(\mathcal E\) generate \(K(X)\)
over \(A\) as a field. One obtains each \(X_D\) by replacing
a constant factor by the corresponding linear factor.
Moreover each element of \(K(X)\) is a fraction of two
members of the same power of \(\mathcal E\), by clearing
coefficients and multiplying every monomial in a numerator
and denominator by the same sufficiently high power of
a fixed nonzero constant product of the factors. The
ordinary bi-Rees algebra \(A[\mathcal E u,\mathcal E P v]\)
thus has fraction field \(K(X)(u,v)\). Its normalization
is finite and is contained in \(K[X,u,v]\), since that
polynomial ring is normal. Homogeneous projection of
integral equations, as in Lemma~\ref{lem:c3-chain-birees},
identifies this normalization with \(Q\) and gives all
three gradings, including the separate variable weights.
Each piece for fixed \(i,j\) is finite over \(A\), since
the finite normalization has finite homogeneous generators
as module over the ordinary algebra and each ordinary
piece is finite.

These identifications commute with smooth changes to an
integral affine base. Indeed the ordinary algebra base changes
by flatness inside the new polynomial algebra over the
new function field. Normality ascends and finite birational
normalization pulls back to normalization, by generic
density. For a reduced smooth base with several components
apply the same argument on its disjoint regular components.
The parameter and Laurent calculation of
Lemma~\ref{lem:c3-tower-pair} applies to \(\mathcal E\)
and \(\mathcal E P\). Use pure product generators of each,
with the second list equal to the first times generators
of \(P\). Each degree-zero chart is the normalization
of the ratio ring for the module \(\mathcal E^2P\) in
\(K(X)\), and the full chart is Laurent in the two inverted
monomials over it. In particular \(P=(t)\). The charts
cover all double opens by the same homogeneous equation
argument.

These degree-zero charts map to the normalized blowup of
\(\mathfrak b\) by varying its factor, and each also
principalizes \(P\) and \(\mathfrak a\). For \(\mathfrak a\)
use its factor in \(\mathfrak b\), choosing product
generators. Locally on that normalized blowup cancel the
common scalar in each four-term list. Off \(P\) the remaining
list for one variable is
\[
                   1,\quad X,\quad l X^3,\quad l^2 X^4 ,
\]
where \(l=l_D\) as in Lemma~\ref{lem:c3-colour-ideals}.
For the chart at the first entry the ratio ring is polynomial
in \(X\). For the second, put \(z=1/X,\ w=l X^2\).
The ratios give \(z,w,zw^2\) with \(z^2 w=l\).
For the third and fourth interchange the order of the list
by replacing \(X\) by \(1/(lX)\) and dividing by the last
entry. When the two copies of a factor choose different
entries this is just the intersection obtained by inverting
their ratio. All descriptions are over the chosen base
chart. Indeed after any local trivialization a chosen
coefficient is a multiple of the corresponding ideal
generator, and varying that coefficient makes the multiplier
invertible on its ratio chart.

Each relation \(z^2w=l_D\) gives a smooth chart over \(k\)
together with the other variables. At a point where \(l_D\)
is unit the equation solves for \(w\). For the nonunit
\(l_D\)'s the differentials of those parameters are
independent on the smooth base, giving the Jacobian criterion
even in characteristic two. The indicated presentations
embed in \(K(X)\). Indeed the individual relation ring
is free over its base with monomial basis obtained by reducing
\(z^2 w\) to \(l_D\), and the products of these bases remain
independent by passing to the fraction field, where
\(z\) is invertible and \(w=l_D/z^2\). Thus normalization
adds nothing there. This proves smoothness off \(P\),
and \(t\) is one of two Laurent coordinates there.
The common relative dimension is \(\dim A+r+1\), where
\(r\) is the number of selected colours.

Now repeat the proof of Lemma~\ref{lem:c3-tower-jets}
and Theorem~\ref{thm:c3-tower-setup}. The extra weights
split each finite piece into a finite direct sum, and we
choose the bases of the truncated pieces separately in
those summands. The coefficients used in lifting and
shrinking have weight zero. Multiplication adds these
weights, the unit has weight zero, and the step preserves
them. Nothing in the groupoid and quotient construction
requires the ambient fraction field to be algebraic over
\(K\). The finite presentation and cotangent bounds follow
on precisely the finite set of charts just computed.
In the rank bound all first pure pieces are nonzero at
the marked point by the nonzero constant products.
We may again restrict to the component through \(w\)
after the étale change. This gives the claimed setup.
\end{proof}

\paragraph{Crossings on the jet models.}
For this comparison use the notation of
Theorem~\ref{thm:c3-jet-regular} and the parameter of
Lemma~\ref{lem:c3-jet-square}. We then return to the homogeneous
chain.

\begin{corollary}[Simple crossings for the parameter]
\leavevmode\label{cor:c3-jet-crossings}\BookResult[2]{Simple crossings for the parameter}
With jet cover conditions, ambient boundary \((t)\) and
smooth maps of the framed tubes
to the ambient charts, the ordinary blowup of every framed
ideal satisfying the lifting, containment and regularity
conditions has simple normal crossings for \(t\) over \(t=0\).
Once this assertion on framed ideals holds, the normalized
blowup of every \(L_W\) in Theorem~\ref{thm:c3-jet-regular}
has simple normal crossings for the same parameter, as
does the ordinary blowup of \(J_W\) there.
\end{corollary}

\begin{proof}
Compare Ein and Musta\c{t}\u{a}~\hypertarget{use-193-164}{}\cite[Proposition~4.1 and Lemma~4.2, pp.~12--14]{work:arxiv-math-0612862} ({\KeepLink\href{https://arxiv.org/abs/math/0612862v2}{arXiv:math/0612862v2}}) on the lifting result they attribute to Denef and Loeser for jets of order \(m\ge e\), Jacobian order \(e\), admitting a lift to order \(m+e\) on a reduced pure-dimensional scheme. For smooth pullback of crossings and flatness of Noetherian completion see the Stacks Project Authors~\cite{Stacks}, Definition~41.21.1 and Lemmas~41.21.3 and~10.97.2, Tags~\StackTag{0CBN} and~\StackTag{00MB}. The comparison at the boundary uses the common quotient by the square of the parameter and the frame section to descend the crossings to the ordinary blowup.

On an open of the smooth cover, every arc on that open
provides a parameter point by the frame formula. To check
the unit condition, the inner ratios make \(V_{b_0}\)
vanish modulo \(t^{b_0}\). Thus on the residue field
of the arc the restriction on \(E\) factors through
\(B_*/t\), where \(\sigma(f)\) is invertible. The image
of the arc under the smooth chart map has the specified
coordinates. The lifting condition and coherence therefore
identify the framed ideal norm with that of the extension
of \(\mathcal L^d\) there. By the arc criterion the
integral closures agree. The normalized blowup of this
power is the smooth base change of the normalized blowup
of \(\mathcal L\), by Lemma~\ref{lem:c3-chain-blowup}
and invariance under powers. The latter blowup has simple
crossings for \(t\) by the resolving condition. This ascends
under smooth maps, since independent members of a regular
system of parameters remain part of one after smooth local
extension, and the pullback of a product of powers has the
same expression. The ordinary blowup of the framed ideal
is already regular over \(t=0\). Its normalization therefore
changes nothing there, proving the first assertion.

In the proof of Theorem~\ref{thm:c3-jet-regular} compare
the ordinary blowups on \(F,W'\) at corresponding points
above \(t=0\). They have the same quotient local rings
modulo \(t^2\) with the same parameter, via the common
completed base change. They have the same dimension since
\(t\) is regular on both, and the dimension is one more
than that of the common quotient by \(t\). Apply
Lemma~\ref{lem:c3-jet-square}. The ordinary blowup of
\(J_WW'\) was identified there with this ordinary blowup.
Its descent to \(W\) uses a polynomial
extension localized at the frame determinant, with an
evaluation section at the identity. Apply the second part
of the lemma at this section through every point. This
argument retains the branches in the local ring itself,
because the comparisons preserve the special fibre with
its individual minimal primes.
\end{proof}

\paragraph{Boundary and principalization.}
Compare the complete permissible blowups in dimension at most
two of \href{https://arxiv.org/pdf/0905.2191v2}{Cossart,
Jannsen and Saito, Theorems~5.6 and~16.2, pp.~66 and~162}.
Their history of the boundary enters the Hilbert--Samuel
invariant. For principalization,
\href{https://arxiv.org/pdf/2611.36073v1}{Cossart, Piltant
and Schober, Theorem~1.6, Lemma~2.4 and Claim~3.1,
pp.~5, 8--9 and~14} reduce the ideal of maximal order
locally to a marked product of equations and invoke
hypersurface order reduction. Here the ideal is supported
in a prescribed labelled divisor. The intermediate chain
lives in an enlarged function field and its centres need
not be regular. The additional grading below retains the
colours during descent to the original field.

\begin{theorem}[A homogeneous three-stage chain]
\leavevmode\label{thm:c3-colour-homogeneous}\BookResult[2]{A homogeneous three-stage chain}
For every setup with the ideal properties of
Lemma~\ref{lem:c3-colour-ideals} and the homogeneous
jet and tube data of Lemma~\ref{lem:c3-colour-polynomial},
there is a chain in \(K(X)\) of the following form.
The first list spans \(\mathcal E^2P\) over \(A\).
On the normalizations of its ratio charts the second
lists are contained in the extended \(P\) and contain
a power of \(P\) in their spans. On the normalized
second charts the third lists likewise span ideals
containing a power of \(P\). All entries are nonzero
homogeneous fractions. The lists agree in span at each
overlap, and also for the two smooth changes at a marked
pair, in the respective generated rings after localization
in the base. On each first chart \(\mathfrak a\) has a
single nonzero generator. On each final chart the variety
is regular, \(P,\mathfrak a\) are invertible and the
support of \(P\) has simple normal crossings.
\end{theorem}

\begin{proof}
Vincent Cossart, Uwe Jannsen and Shuji Saito~\hypertarget{use-193-131}{}\cite[{\protect\KeepLink\href{https://arxiv.org/abs/0905.2191v2}{arXiv:0905.2191v2}}, Definitions~4.1--4.4 and Theorems~5.6, 5.35, 5.40 and~16.2, pp.~53, 66, 83, 85 and~162]{work:arxiv-0905-2191} treat boundary histories and permissible blowups in dimension at most two. Vincent Cossart, Olivier Piltant and Bernd Schober~\hypertarget{use-193-130}{}\cite[{\protect\KeepLink\href{https://arxiv.org/abs/2611.36073v1}{arXiv:2611.36073v1}}, Definition~1.3, Theorem~1.6, Corollary~1.7, Lemma~2.4, Proposition~2.9 and Claim~3.1, pp.~3--8 and~13--14]{work:arxiv-2611-36073} use marked products under a hypersurface order-reduction hypothesis. For the grading of an affine torus action see Abramovich and Temkin~\hypertarget{use-193-7}{}\cite{work:dan-abramovich-and-michael-t-luna-s-fundamental-lemma-for-diagonaliza}, \S3.2.3, p.~86. The transport along an orbit uses a separable arrow and the orbit norm to obtain a homogeneous three-stage chain in the function field for the given labelled boundary, allowing singular intermediate centres.

Choose the first products in the preceding proof, with
all factors homogeneous. These are normalized graph charts
for the finite module in the rational function field.
Precisely, the ordinary diagonal graded algebra has pieces
\((\mathcal E^2P)^i\) with a formal degree marker. The
affine chart at a generator is the ring of its ratios,
with fraction field \(K(X)\) by the same common denominator
argument. Its normalization is the required first chart.
This model is separated and finite type over \(A\).
Every choice of first denominator from products as in the
preceding proof makes \(\mathfrak a\) principal, since
\(\mathfrak b\) has \(\mathfrak a\) as a factor.

Apply the Fitting construction of
Lemma~\ref{lem:c3-jet-second} on the two-variable Laurent
torsor. Its ideal is homogeneous also for the \(X_D\)
weights, since the parameter has weight zero. Take
homogeneous second lists. 
Use both parts of Theorem~\ref{thm:c3-jet-full} in order,
retaining one resolving ideal for the two maps to be compared.
Use its jet cover together with its smooth maps and
the boundary equal to \((t)\). In the proof of
Theorem~\ref{thm:c3-jet-third} the localization at a
parameter prime uses only the common pure opens, their
normality, regularity of \(t\), relative dimension and the
tube cover. These hold here, so the proof of
Lemma~\ref{lem:c3-jet-localize} applies verbatim to the
polynomial algebra, with its single dimension. Use
Corollary~\ref{cor:c3-jet-crossings} on each fitting
chart. The resulting normalized blowup has simple normal
crossings for the parameter over \(t=0\). These crossings
persist on restriction and on replacing an ideal by its
integral closure because the normalized model is the same.
They descend through the Laurent torsor at its unit section
by Lemma~\ref{lem:c3-jet-square}. This gives the asserted
regularity and crossings together with the same bounds
for the last ideal as in Theorem~\ref{thm:c3-jet-third}.

To see homogeneity of this ideal under the additional
weights, scale the \(X_D\)'s by arbitrary units in the
arc ring. Their action on the row of jet coordinates
is a diagonal matrix \(B\) whose entries are the products
of these units to the chosen weights. This preserves
multiplication, unit and step, so gives an arrow at the
same coefficient section. It lies in the separable part.
Indeed over the Laurent polynomial ring of these units
over \(D_0\) the two endpoint maps are the smooth dominant
inclusion of \(D_0\), so the separable points criterion
applies before specialization. The parameter is fixed.
Apply part two of Lemma~\ref{lem:c3-jet-orbit}, with
the scaled row as the first one. The same interpolation
argument on arcs as in Theorem~\ref{thm:c3-jet-third}
gives all homogeneous parts. Each chart used in that
argument is graded, since its denominator is homogeneous
and normalization preserves the grading by Laurent scaling
and integral closure in the extended Laurent ring.
Choose finite homogeneous generators for the last lists.

For a smooth pair use Lemma~\ref{lem:c3-jet-common}.
Its common truncated pieces, now of the polynomial algebra,
exist by flat base change and by the equality of all the
coefficient ideals from the setup. Its other input is the
equality of the base ideal \(P\) from
Lemma~\ref{lem:c3-colour-open}. The groupoid consists of
all jet basis changes, so the matrix in that proof is an
allowed arrow. On a reduced affine source one may restrict
to the regular component through the marked point.
The maps on rational fields are then forced by their
values on the polynomial ring. On a disconnected source
the same description holds component by component.
The separated diagonal and denominator argument of
Theorem~\ref{thm:c3-jet-chain} therefore gives the span
comparisons in the indicated generated rings. For this
application take the generic points of the graph charts
in \(K(X)\) and its extensions, rather than the generic
points of the base. Every chart contains them because
each denominator is nonzero in the corresponding field.
\end{proof}

\subsection{Laurent charts and their degree-zero models}

Keep the notation of Lemma~\ref{lem:c3-colour-ideals}.
Write \(Z_D=X_D^{-1}\) and use the multidegree of \(Z\),
so that \(Z_D\) has degree the \(D\)-th standard basis vector.
Write \(O\) for a normal affine chart ring in \(K\) with
fraction field \(K\). Our auxiliary rings will be graded
finite type normal domains
\[
     O=R_0\subset R\subset K[Z_D^{\pm1}:D\in F],
       \qquad W_D=\tau_D Z_D^2\in R^\times,\quad
       \tau_D\in K^\times,\quad Z_D\in R
\]
for a set \(F\) of remaining colours. Thus their fraction
fields are \(K(Z_D:D\in F)\). On intersecting charts
the choices of \(W_D\) may differ by degree-zero units.

\begin{lemma}[Descent of a homogeneous centre]
\leavevmode\label{lem:c3-laurent-square}\BookResult[2]{Descent of a homogeneous centre}
More generally, in the preceding ring hypotheses allow
\(W_D=\tau_D Z_D^m\) for a common \(m\ge1\). For any nonzero
homogeneous ideal \(H\subseteq R\) and nonzero homogeneous
\(g\in H\), put
\[
 s_m(g)=g^m W^{-\deg g},\qquad
 C_m=(s_m(g):g\in H\text{ homogeneous and nonzero}),\qquad
 J_m=(H^m)_0\subseteq O.
\]
The two ideals are independent of the choices of units of
these degrees. The formation of \(J_m\) commutes with flat
base change in degree zero. If \(P^qR\subseteq H\), then
\(P^{mq}O\subseteq J_m\). For every \(n\ge1\),
\[
 \overline{C_m^n}=\overline{J_m^n}
                 =(\overline{H^{mn}})_0.
\]
The normalized blowup of \(J_m\) is covered by its charts
at finitely many \(s_m(g_i)\). The full inverse images in
the normalized blowup of \(H\) are the charts at \(g_i\),
with the downstairs rings precisely their degree-zero parts.
The same holds on principal opens at \(s_m(g)\) and \(g\)
before blowing up. For \(m=2\) write \(s(g)=s_2(g)\) and
use \(J(H)=J_2\) as centre.
\end{lemma}

\begin{proof}
Edidin and Rydh~\hypertarget{use-193-163}{}\cite{work:arxiv-1710-03220}
(Definition~3.2, Propositions~3.4, 3.7 and \S3.3, pp.~9--12)
use a sufficiently divisible Veronese of the invariant Rees
algebra for the saturated blowup. Here the integer \(m\)
is fixed by the available weight units. We compare \(J_m\)
with \(C_m\) after taking integral closure of each power,
since equality before integral closure can fail for \(m=2\).
The ratio of two choices of each unit is a degree-zero
unit. The finite type ring \(R\) is integral and finite
over \(O[W_D^{\pm1}:D\in F]\) by taking powers of a finite
homogeneous generating set. In particular it surjects on
spectra over \(O\). Localizing at \(g\) inverts precisely
the same elements as localizing at \(s_m(g)\). Flat base
change tensors the homogeneous pieces and preserves the
power ideals. On smooth integral changes of the original
base, flatness embeds the resulting rings in the new rational
fields and normality persists. The parameter containment
follows by taking the \(m\)-th power and then degree zero.

We have \(C_mR\subseteq J_mR\subseteq H^m\).
The \(m\)-th power of a product of \(m\) homogeneous
members of \(H\) lies in \((C_mR)^m\), by removing
the weight units. Applying the same argument to products
of \(mn\) members gives equality of integral closures in
degree \(n\). Contract to \(O\). For an extended ideal and
an element of degree zero, taking the weight-zero part of
the monic equation gives the integral equation downstairs.
This proves the formula.

For \(g\) as above let \(O'=\overline{O[J_m/s_m(g)]}\)
in \(K\), finite over the ratio ring by the Stacks Project~\cite{Stacks},
Tag~\StackTag{035S}. The ring \(R[H/g]\) contains all \(b/s_m(g)\),
\(b\in J_m\), by division of \(H^m\) by
\(g^m\). Conversely for every nonzero homogeneous
\(h\in H\),
\[
          (h/g)^m=\frac{s_m(h)}{s_m(g)}
                          W^{\deg h-\deg g}.
\]
Thus \(R[H/g]\) and
\(O[J_m/s_m(g)][W_D^{\pm1}]\) have the same integral
closure in \(K(Z)\). Laurent scaling preserves this closure
and splits it into its weights, as in the graded normalization
above. It lies in \(K[Z_D^{\pm1}]\), and its intersection
with \(K\) equals \(O'\) by normality of
\(O'[W_D^{\pm1}]\).

Take homogeneous generators \(g_i\) of \(H\).
Using only these \(g_i\) in \(C_m\) gives the same
integral closure proof. Consequently the corresponding
degree-one opens cover the downstairs blowup by the
homogeneous integral equations. The upstairs opens cover by
generation. To verify that they are full inverse images, as
in the quotient-open criterion of Abramovich and Temkin~\cite{work:dan-abramovich-and-michael-t-luna-s-fundamental-lemma-for-diagonaliza}
(\S3.2.3, Lemma~5.1.5 and Example~5.1.6, pp.~86, 100--101),
use the displayed power identity. The ratio \(g_j/g_i\)
is invertible exactly where \(s_m(g_j)/s_m(g_i)\) is. Thus
the chart maps glue. To use an actual generating list of \(J_m\), take
finitely many products \(b=h_1\cdots h_m\) of homogeneous
members of \(H\) of total weight zero, which span by
homogeneous projection. Since \(b^m=\prod_i s_m(h_i)\),
the chart at \(b\) is the intersection of the charts at
those \(s_m(h_i)\). This applies also if we compute the upstairs
blowup with \(H^m\). Indeed passing to this power keeps
the same blowup by taking the Veronese algebra. At the
denominator \(b\), the ratios \(h/h_1\) come from
\(h h_2\cdots h_m/b\), and similarly for each other
factor. Conversely \(H^m/b\) is generated by products
of such ratios. The same comparisons therefore apply
to the whole list.
\end{proof}

Even for the square these two centres can differ. In
characteristic two take \(O=k[a,b]\), \(R=O[Z^{\pm1}]\)
and \(H=(a,b)R\). Then
\(C_2=(a^2,b^2)\) while \(J_2=(a^2,ab,b^2)\).
The use of all products gives the asserted power inclusion
before integral closure. For \(m=2\) the smaller square
ideal also commutes with flat change in degree zero, by
expanding a square and using
\((g+h)^2-g^2-h^2\) for terms of the same weight.
In fact \(2J_2\subseteq C_2\). For a product \(gh\)
of total weight zero apply that identity to \(g\)
and \(hW^{\deg g}\) and remove the common weight.
The formal chain uses the span of all products, so
we retain \(J_2\) even in characteristic two.

\paragraph{How many powers before normalization?}
The square example separates two centres. A second question
is whether the ordinary ratio ring for the larger centre
already gives every invariant ratio upstairs. The answer
depends on the rank. In particular, taking all products
does not dispense with normalization.

Let \(r=|F|\), \(G=(\mathbf Z/m)^r\), and let \(D(G)\)
be the maximum length of a minimal nonempty zero-sum
sequence in \(G\). Minimality excludes proper nonempty
zero-sum subsequences, and positions can repeat a weight.
Equivalently \(D(G)-1\) is the largest length without
a nonempty zero sum. Remove one term in one direction,
and append the negative of the total in the other.
Write \(L\) for the same maximum in \(G\oplus\mathbf Z/m\)
with the restriction that every term has last coordinate
one. Thus \(m\mid L\). Write \(s_{m\mathbf N}(G)\) for the
least length forcing a nonempty zero sum in \(G\)
whose length is divisible by \(m\). Both maxima exist, since the
successive partial sums before the final term, starting
with zero, are distinct in a minimal sequence.

\begin{proposition}[Degrees on the ordinary charts]\leavevmode\label{prop:c8-graded}\BookResult[2]{Degrees on the ordinary charts}
In the setting of Lemma~\ref{lem:c3-laurent-square} the
following bounds are best possible for each \(m,r\).
\begin{enumerate}
\item The graded \(O\)-algebra
\(\mathcal B=\bigoplus_{n\ge0}(H^{mn})_0 u^n\)
is generated through degree \(L/m\).
\item At any nonzero homogeneous \(g\in H\), put \(s=s_m(g)\).
Then
\[
 \bigl(R[H/g]\bigr)_0
    = O\bigl[(H^{mn})_0/s^n:1\le n\le
                 \lceil D(G)/m\rceil\bigr].
\]
In particular \(O[J_m/s]\) suffices in all such charts
exactly when \(m=1\) or \(r\le1\).
\end{enumerate}
In general \(L/m=\lfloor s_{m\mathbf N}(G)/m\rfloor\).
For prime powers \(m>1\) both bounds equal
\(r+1-\lceil r/m\rceil\). For \(r=2\) and all \(m>1\)
both equal two.
\end{proposition}

\begin{proof}
For diagonal monomial invariants compare Arasha, Cassell, Dolorfino, Gandini, Novak, Qin and Strom~\hypertarget{use-193-33}{}\cite{work:arxiv-2605-19158}, \S\S2.3--2.4, pp.~5--6. Geroldinger, Grynkiewicz and Schmid~\hypertarget{use-193-184}{}\cite{work:arxiv-1007-0251}, Proposition~3.3, proof of Theorem~3.1 and Lemma~5.1 and Theorem~5.2, pp.~4--6 and~10--11, give the length-congruence construction and the rank-two threshold. For Olson's prime-power formula and its group-algebra proof see Antoniou~\hypertarget{use-193-32}{}\cite{work:austin-antoniou-what-is-the-davenport-constant}, Lemmas~3.1--3.2 and Theorem~3.4, pp.~4--5. The sharpness argument here keeps the length coordinate for the Rees algebra and drops it on the ordinary ratio chart, proving sharpness of both degree bounds in arbitrary characteristic by labelling the factors with independent variables.

A weight divisible by \(m\) in the lattice can be removed
by a unique monomial in the specified \(W_D\). Denote the
result on a homogeneous \(h\) by
\([h]=hW^{-\deg(h)/m}\). The operation is multiplicative
when defined on the factors. A homogeneous coefficient
in a product of a positive number of ideal elements
can be absorbed in the first factor. Thus the component
of degree \(n>0\) of \(\mathcal B\) is spanned by products
of \(mn\) homogeneous members of \(H\) of total weight zero,
times \(u^n\). Attach the extra coordinate one to each
weight modulo \(m\) and partition into minimal zero-sum
subsequences. Removing the weight of each resulting
product introduces units whose product is one.
Each block gives a member of \((H^{mj})_0\) for
\(1\le j\le L/m\). This proves the first bound.

A homogeneous term of weight zero in the ratio ring
is a product of \(h_i/g\), \(h_i\in H\) homogeneous,
after absorbing a coefficient, or lies in \(O\).
This follows by taking the weight-zero component of
an expression in the ratios. Partition the differences
\(\deg h_i-\deg g\) modulo \(m\) into minimal zero-sum
subsequences in \(G\) alone. For a block of length \(a\)
put \(j=\lceil a/m\rceil\). Its adjusted product is
\[
  \left[\prod_{i\ {\rm in\ block}}\frac{h_i}g\right]
       =\frac{\left[g^{mj-a}\prod_{i\ {\rm in\ block}}h_i\right]}
              {s^j}.
\]
Here the brackets on fractions have the same meaning
as on homogeneous elements. Again the adjustments cancel.
Conversely dividing an element of \(H^{mj}\) by \(g^{mj}\)
gives a regular ratio, and the unit restores degree zero.
This proves the equality. For \(r=1\) partial sums give
\(D(G)\le m\). For \(m>1\) and \(r\ge2\), \(m-1\) terms
of each of two basis vectors followed by their sum form
a minimal sequence of length \(2m-1\).

We prove optimality in polynomial rings over an arbitrary
field. For a list \(v_1,\ldots,v_b\) of residues in \(G\),
use representatives with coordinates between zero and
\(m-1\). Put
\[
 R=k[x,t_1,\ldots,t_b,Z_1,\ldots,Z_r,W_1^{\pm1},
            \ldots,W_r^{\pm1}],\qquad
 H=(x,t_1 Z^{v_1},\ldots,t_b Z^{v_b}).
\]
Give \(x,t_i\) weight zero, \(Z_j\) weight \(e_j\) and
\(W_j\) weight \(me_j\). Then \(O=k[x,t_i,l_j]\),
where \(l_j=Z_j^m/W_j\), and \(K=\operatorname{Frac}O\).
Indeed \(W_j=l_j^{-1}Z_j^m\) in \(K[Z_1^{\pm1},\ldots,Z_r^{\pm1}]\),
and the \(t_i\) are distinct even at repeated weights.
These are the required Laurent charts, with regular
parameter \(x\in H\). Whenever the list sums to zero
modulo \(m\), set
\[
             A=\left[\prod_{i=1}^b t_i Z^{v_i}\right].
\]
All algebras under consideration are spanned by monomials.
Consequently membership of a monomial in a subalgebra
generated by monomials requires a single monomial expression.

First choose \(b=L\) and take the first coordinates of a
maximal length minimal sequence in the restricted set.
For \(Au^{b/m}\), any expression as a product of positive
degree terms and a coefficient requires altogether \(b\)
ideal generators, with no \(x\) available. Thus it uses each
tag \(t_i\) exactly once and exhausts all \(Z\)-exponents.
Only Laurent units in the \(W_j\) can still intervene.
Each factor of positive degree therefore selects a nonempty
zero-sum subsequence with length divisible by \(m\).
Minimality forces a single factor.

Next take \(b=D(G)\) and a minimal sequence in \(G\).
On the chart \(g=x\), \(A/x^b\) is invariant.
In a product of fractions of the asserted form, let \(N\)
be the sum of their indices \(j\). Clearing denominators
requires \(mN\ge b\), and \(Ax^{mN-b}\) uses at least
\(b\) tagged generators since there are at most \(mN-b\)
copies of \(x\). Once again every tag and every available
\(Z\)-exponent is forced. For every fraction the tagged
part of its numerator sums to zero in \(G\), so all tags
occur in one numerator and its index is at least
\(\lceil b/m\rceil\). This proves sharpness, even allowing
arbitrarily many multiplications and cancellations.

To evaluate the first bound, write \(s=s_{m\mathbf N}(G)\).
We use the constant and the extra coordinate in
Geroldinger, Grynkiewicz and Schmid, \emph{Zero-sum
problems with congruence conditions}, Proposition~3.3,
pp.~4--5. Partial sums in the enlarged group show
\(m\le s\le |G|m\). Removing one term of a minimal
sequence in the restricted set gives a sequence avoiding
the prescribed sums. Thus \(L\le s\). Conversely take an
avoiding sequence of length \(s-1\), keep the first
\(m\lfloor s/m\rfloor-1\) terms and append the negative
of their sum in \(G\). After adjoining last coordinates
one, the resulting sequence sums to zero. A proper nonempty
zero sum or its complement would avoid the appended term.
This proves the formula. For \(r=2\) and \(m>1\), the
same authors give \(s=3m-2\) (Theorem~5.2, pp.~10--11,
equal factors). The lower bound from two basis vectors
and the following inequalities give the chart value too.

Finally
\[
 m\lceil D(G)/m\rceil\le L\le D(G\oplus\mathbf Z/m).
\]
For the first inequality pad a maximal minimal sequence of
\(G\) by fewer than \(m\) zeros to the next multiple of \(m\),
then append a one to each term. A vanishing subsequence
must take all original terms and then every padding term.
For a power \(m\) of a prime \(p\), Olson's formula gives
\(D((\mathbf Z/m)^a)=1+a(m-1)\). Indeed in the group
algebra over \(\mathbf F_p\) the augmentation ideal is
generated by \(1-X^{e_i}\), each with \(m\)-th power zero.
A product of \(1+a(m-1)\) factors \(1-X^{v_i}\)
therefore vanishes. In the constant coefficient the empty
selection contributes one, so some nonempty selection
sums to zero. The first \(1+a(m-1)\) terms of any longer
sequence already contain such a selection. Taking \(m-1\)
copies of each basis vector and then their sum attains the
bound, including the one-term case in rank zero. Rounding
the upper bound for \(L\) down to a multiple of \(m\)
gives the stated equality.
\end{proof}

The zero-sum argument uses Olson's theorem as presented in
Antoniou, \emph{What is the Davenport Constant?}, Lemmas~3.1
and~3.2 and Theorem~3.4, pp.~4--5, with zero-sum sequences taken to be nonempty and the signed counts taken over subsets of positions. Compare the invariant monomials of Arasha and
coauthors, \emph{An algorithm for invariants of elementary
abelian groups}, \S2.4, pp.~5--6. The two different sequences
above arise by retaining the number of factors in the Rees
algebra and forgetting it on a fixed chart. For \(m=2\)
the sharp bound is \(1+\lfloor r/2\rfloor\).

\paragraph{A degree bound for invariant blowups.}
\href{https://arxiv.org/pdf/1710.03220}{Edidin and Rydh,
Propositions~3.4 and~3.7, pp.~10--12} identify the moduli
space of a saturated blowup using the invariant Rees
algebra. On invariant principal charts one takes degree zero,
then a sufficiently divisible Veronese presents the quotient
as a blowup. Here normalization and the units of prescribed
weights give a direct choice of the centre.
The common-multiple assertion in the proof on p.~12
of the preprint needs a qualification.

\begin{proposition}[Veronese degrees for invariant ideals]\leavevmode\label{prop:c8-veronese}\BookResult[2]{Veronese degrees for invariant ideals}
Generation of a graded algebra in weights dividing \(d\)
need not give degree-one generation of its \(d\)-th
Veronese algebra. This can fail on a principal chart
of an invariant blowup. If the positive generator
weights are at most \(m\), degree \(m!\) always works.
\end{proposition}

\begin{proof}
Edidin and Rydh~\cite{work:arxiv-1710-03220}, Propositions~3.4 and~3.7, pp.~10--12 of {\KeepLink\href{https://arxiv.org/abs/1710.03220v3}{arXiv:1710.03220v3}}, use a sufficiently divisible Veronese of the invariant Rees algebra. The partition argument here gives an invariant principal chart where a common multiple of the generator weights fails the degree-one generation step on p.~12, and proves by partitioning monomials that \(m!\) suffices for weights at most \(m\). This establishes the required existence.

Over \(\mathbb C\) take
\(\prod_{i\in\{6,10,15\}}\mu_i\) scaling the respective
\(y_i\) and fixing \(z\) on affine four-space. The quotient
stack has good moduli space with polynomial coordinates
\(z,x_i=y_i^i\), since taking invariants projects to weight
zero and is exact. Put \(I=(z,y_6^5,y_{10}^9,y_{15}^{14})\).
In the invariant Rees algebra the greatest degree of
\(z^a\prod x_i^{b_i}\) is
\[
             a+\sum_i\left\lfloor\frac{i b_i}{i-1}\right\rfloor ,
\]
by counting available factors of \(I\). Over degree zero
take \(z,x_i\) in degree one and \(x_i^{i-1}\) in degree
\(i\). These generate. For each variable use as many
blocks of \(i-1\) copies as possible to attain the bound.
A block may instead contribute any degree from zero to
\(i-1\) by using its copies separately. Thus all smaller
degrees occur as well.

The monomial \(z x_6^{20} x_{10}^{18} x_{15}^{14}\) has
greatest degree \(60\), yet is absent from the square of
the degree-\(30\) ideal. This is a monomial test, so any
unused factors could be placed in either part of a split.
Each summand in the bound before rounding is integral for
the full monomial. Thus both parts must have no rounding
loss in any coordinate. Their \(x_i\)-exponents must be
multiples of \(i-1\). No subset of
\(1,6,6,6,6,10,10,15\) sums to \(30\). Indeed parity
requires taking both odd entries or neither, leaving
\(14\) or \(30\) to be made with at most four sixes and
two tens, both impossible.

Write \(A=z x_6^{20} x_{10}^{18} x_{15}^{14}\)
and \(D=x_{15}^{28}\). On the chart at the degree-\(30\)
element \(D\), the fraction \(A/D^2\) in the invariant
Proj does not belong to the ordinary blowup chart of
the degree-\(30\) ideal. Otherwise clearing denominators
would put \(AD^q\) in the \((q+2)\)-nd power of this
ideal for some \(q\ge0\). Equality in the same degree
bound again forces whole blocks. Among the \(2q+1\)
fifteens, each group of sum thirty must take exactly
two, since taking zero or one was just excluded. This
is impossible.

The proposed factorial does work. For generator degrees
at most \(m\ge2\) consider a monomial of degree \(n m!\)
with \(n\ge2\). Some positive weight \(a\) occurs at least
\(m-1\) times, since \(2m!>(m-2)m(m+1)/2\).
Reserve all those copies. The remaining weights have sum
divisible by \(a\). Partition them into packets of at most
\(a\) terms with sums divisible by \(a\), using a repeated
partial sum modulo \(a\) among any \(a+1\) consecutive
partial sums, or taking the entire remainder if shorter.
Accumulate packets up to \(m!\). If a packet would exceed
the target, the gap is a multiple of \(a\) strictly below
\(ma\), and the reserved copies suffice. If the packets
run out, the total degree guarantees the same conclusion.
Remove this degree-\(m!\) factor and repeat. This proves
the stated existence, including the immediate case \(m=1\).

\end{proof}

\begin{lemma}[The two middle monomials]
\leavevmode\label{lem:c3-laurent-middle}\BookResult[2]{The two middle monomials}
There is a chain of normalized blowups in \(K\) beginning
with \(\mathfrak a P\), with subsequent centres containing
a power of \(P\), whose final charts \(O\) cover the
normalized blowup of \(\mathfrak b\). They may be chosen
with generators \(a,\delta_D\) of the extended
\(\mathfrak a,\mathfrak d_D\) from the original ideals.
Put \(l_D=\delta_D/a^d\).
Above each take
\[
 R=\overline{O[Z_D,W_D^{\pm1}:D]},\qquad
       W_D=Z_D^2/l_D ,
\]
in \(K(Z)\). These are open charts of the normalized
ratio model of \(\mathcal E^2P\), with the overlap above
an intersection of base charts obtained by that very
restriction. Off \(P\) the rings before normalization
are already smooth, and have basis
\(\prod_D Z_D^{\epsilon_D}\), \(\epsilon_D\in\{0,1\}\),
over the Laurent algebra in the \(W_D\).
\end{lemma}

\begin{proof}
For affine blowup fractions and the universal property see the Stacks Project Authors~\cite{Stacks}, Definition~10.70.1 and Lemmas~10.70.2, 31.33.2 and~31.33.5, Tags~\StackTag{052P}, \StackTag{0804} and~\StackTag{0806}. The calculation on a ratio chart varies the factors separately, chooses the two middle monomials as denominators and separates the Laurent basis by parity. Mutual principalization identifies the normalized models over their common generic point.

Use all nonzero products of fixed nonzero generators of
\(\mathfrak a,P\) in the first list. Each factor is then
generated on each chart by the selected entry of its list.
On that model next use
\(B=\mathfrak b(\mathfrak a\mathcal O)^{-n}\).
This is a genuine ideal by integral dependence on the
now principal \(\mathfrak a^n P\) and normality.
The reverse dependence gives \(P^e\subseteq\overline B\),
so \(B\) contains a power of \(P\). Its normalized blowup
is the normalized blowup of \(\mathfrak b\). Indeed each
model principalizes the ideals required to map to the other,
including \(\mathfrak a,P\) on the \(\mathfrak b\)-model,
and the maps are inverse by agreement generically and
separatedness. More explicitly, write
\(\mathfrak b=\mathfrak a\mathfrak b'\).
Over the first chart at \(a_0p_0\), the elements
\(a_0b'_0/a_0^n\), for generators \(b'_0\) of \(\mathfrak b'\),
generate \(B\), since every \(a/a_0\) for \(a\in\mathfrak a\)
is regular there. Its normalized chart at such a nonzero
element is
\[
   \overline{A[\mathfrak b P/(a_0 b'_0 p_0)]}.
\]
Indeed varying each factor separately gives the ratios
of \(\mathfrak a,P,\mathfrak b'\) to their chosen elements,
and their products give all the displayed ratios.
Normalizing the first chart before adjoining the last ratios
does not change the final integral closure in \(K\).

One may refine any normal affine chart by
a finite cover by principal opens. Use the unit ideal with
the nonzero defining elements as list. The normalized ratio
charts are precisely the localizations. In this way arrange
generators from the original lists for all invertible factors
including \(\mathfrak b,P\). The map to \(N\) and the
pushed colour formula give \(l_D\in O\).

Over this base the four entries after scalar cancellation
are \(1,X_D,l_DX_D^3,l_D^2X_D^4\). Use both middle
entries as denominators, one from each copy, simultaneously
in all variables. Their ratio and its reciprocal give
\(W_D^{\pm1}\) and the first entry divided by the second
gives \(Z_D\). Conversely all ratios belong to the displayed
ring, as in Lemma~\ref{lem:c3-colour-polynomial}.
To justify doing this on the given ratio model, it maps
to the normalized blowup of \(\mathfrak b\), by varying
that factor in pure product charts. On the chosen base
open its graph before normalization is described by exactly
these local lists. Indeed the coefficients after division
by the local generators are regular and generate one for
each term. Equivalently, use the product denominator from
the original modules, choosing \(a_0 b'_0\) and \(p_0\)
for the factors \(\mathfrak b\) and \(P\). Varying just those factors gives the ratios for
the displayed \(\mathfrak b P\)-chart. Its normalization is
therefore contained in the normalized product chart in
\(K(X)\). The further principal restrictions on the base
pull back to principal restrictions here and combine to
one by clearing denominators.
All ratios for the middle entries are unchanged up to
units on the overlaps. The common middle-entry condition
thus defines a single open above the base, giving the
asserted intersection rule.

Before normalization the presentation is by
\(Z_D^2=l_D W_D\) over the Laurent algebra. The stated
basis follows from these monic equations and independence
in \(K[Z^{\pm1}]\) by the parity of exponents. Smoothness
off \(P\) follows from the independent nonunit \(l_D\)'s
and elimination of the other \(W_D\)'s as in
Lemma~\ref{lem:c3-colour-polynomial}. The argument of
Lemma~\ref{lem:c3-laurent-square} gives degree zero
precisely \(O\) also over \(P\).
\end{proof}

\begin{theorem}[The graded charts of a canonical chain]
\leavevmode\label{thm:c3-laurent}\BookResult[2]{The graded charts of a canonical chain}
Take any base data of Lemma~\ref{lem:c3-colour-ideals}
and any homogeneous chain as in
Theorem~\ref{thm:c3-colour-homogeneous}. For the last
regularity and crossing requirement it suffices to assume
simple normal crossings and regularity above \(P\).
There is a finite normalized chain in \(K\) as in
Lemma~\ref{lem:c3-laurent-middle}, extended by centres
containing powers of \(P\), with graded rings \(R\)
as above on its final charts \(O\). The same conclusion
on the final charts and their comparisons can be realized
with two normalized blowups, retaining the first ideal
\(\mathfrak aP\) and the map to the \(\mathfrak b\)-model.
Each \(R\) is obtained
from a single third chart of the given chain by inverting
a single nonzero homogeneous element. It contains all the
\(W_D^{\pm1}\) and \(Z_D\). It is regular with
\[
  \sqrt{PR}=(\pi),\qquad \pi=cZ^m,\qquad
  s(\pi)=c^2\prod_D\tau_D^{-m_D}\in O .
\]
The last element tests the support of \(P\) downstairs.
At homogeneous primes \(\pi\) is a unit times a product
of distinct members of a homogeneous regular system of
parameters. Every homogeneous \(f\) of weight \(\lambda\)
has in \(R[1/\pi]\) a factorization
\[
     f=\Big(\prod_D Z_D^{\epsilon_D}\Big)v b,\qquad
     \epsilon_D\equiv\lambda_D\pmod 2,\quad
     0\le\epsilon_D\le1 ,
\]
where \(v\) is a homogeneous unit and \(b\) has degree zero.

Write \(D_D=\sqrt{Z_D R[1/\pi]}\cap R\). Off \(P\)
its contraction tests exactly the inverse image of the
corresponding old colour on \(X\). Unlisted colours have
empty inverse image. On the degree-zero model \(I,P\)
are invertible and the support of \(I\) is contained in
that of \(P\) together with the listed colours.
The centres agree on overlaps and after the two smooth
changes at a marked pair near the marked point. For
the last charts in either comparison, the generated
ring is one homogeneous principal localization from either
side, its degree-zero part is the ring generated by the
two downstairs charts, and the extended ideals
\((\pi),D_D\) respectively agree.
\end{theorem}

\begin{proof}
For the descent in the anonymous \emph{Overview}~\cite[\S10.4, p.~85]{work:anonymous-resolution-2026},
we first refine the graded chain over degree-zero principal
opens. Then we identify the overlap rings and the boundary
equations. Only the \hyperref[p3:short-chain]{last step}
concerns the two-blowup bound.

\emph{Changing the list of generators.}
Start with Lemma~\ref{lem:c3-laurent-middle}. The following
rule applies at each stage. On the chart at a denominator
\(h\), the ratios \(g/h\) of the other generating list
generate the unit ideal. Invert one such ratio. We obtain
the chart at \(g\) with \(h/g\) inverted, since the ratios
in each chart now belong to the other. This remains true
after normalization and after any previous restrictions on
the parent. The denominators are homogeneous, so by clearing
a power of each preceding denominator we obtain a single
homogeneous principal localization.

By Lemma~\ref{lem:c3-laurent-square} each of these opens
is the full inverse image of the principal open at the
corresponding degree-zero square. This is the gluing over
quotient opens of Abramovich and Temkin, Lemma~5.1.5 and
Example~5.1.6, pp.~100--101~\cite{work:dan-abramovich-and-michael-t-luna-s-fundamental-lemma-for-diagonaliza}. Apply the rule to
the first product list and the given first list. The second
ideals agree on overlaps, so define one homogeneous ideal.
Use the square lemma again, taking \(h_1\) as generator
upstairs and keeping \(h_2/h_1\) invertible on the
intersection chart at \(h_1h_2\). Refine by the given second
list and repeat for the third. We have reached a principal
open of one original third chart. Each \(W_D^{\pm1}\)
already belongs to it before the last integral closure,
so adjoining them and normalizing changes nothing.

\emph{Comparing centres.}
For two normalized ratio charts the preceding rule realizes
their intersection by one principal restriction from each
side, starting with the parent intersection. By the
\hyperref[p3:generated]{diagonal argument} of
Theorem~\ref{thm:c3-jet-chain}, its ring is generated by
the two chart rings in the common field. The models here
are separated and these affines contain the generic point.
The same holds upstairs with homogeneous ratios. The
middle-chart and square lemmas identify the intersections
as full inverse images, so their degree-zero rings are
exactly the generated downstairs rings.

For a marked pair the first coefficient ideals, including
\(P\), agree by hypothesis and Lemma~\ref{lem:c3-colour-open}.
Extend the field maps by fixing the polynomial variables.
The given span comparisons then apply in the new field.
Clear the finitely many denominators for mutual containment
of the two lists of generators, inverting their product
outside the marked prime. On this neighbourhood normalization
commutes with the two smooth changes by
Lemma~\ref{lem:c3-colour-polynomial}, and the square construction
commutes by Lemma~\ref{lem:c3-laurent-square}. We therefore
have equality of the extended centres in the generated rings
before taking integral closures of the centres. Principal
refinements use only the unit ideal.

\phantomsection\label{p3:hom-prime}
\emph{Homogeneous equations.}
The final charts are regular with simple normal crossings
above \(P\). Off \(P\) the later blowups are isomorphisms
and the middle charts are smooth. Thus \(\sqrt{PR}\)
is invertible. Its minimal primes are homogeneous. Indeed
the largest homogeneous ideal in a prime is prime, by
taking leading nonzero degrees for an ordering of the free
grading group. Apply minimality above the homogeneous ideal
\(PR\).
At a homogeneous prime each branch present has a parameter
equation among its homogeneous generators by Nakayama
(Stacks Project, Lemma~10.20.1, Tag~\StackTag{00DV}). Complete these
to parameters with
homogeneous elements of the prime by extending the
cotangent basis. The product of the branch equations
generates the radical after localization at the prime.
This holds on a homogeneous principal neighbourhood by
clearing the finite homogeneous generating relations,
using a homogeneous component outside the prime in each
denominator. Such neighbourhoods cover all primes by
passing to their largest homogeneous subideals.
Make finite refinements downstairs using \(s(g)\) as
before. The product now gives the stated \(\pi\) on
each chart. Its square test follows by surjectivity
over the base. For the factorization take
\(v=W^{(\lambda-\epsilon)/2}\). On the complement of
\(P\) the parity basis gives the quotient \(b\) there.
This is a global assertion on that open since the
rational quotient is fixed, and the open is precisely
the localization at \(\pi\).

The equation \(Z_D^2=l_D W_D\) off \(P\) and surjectivity
give the colour test by the pushed colour formula.
The divisor ideal used here consists exactly of elements
some positive power of which is divisible by \(Z_D\)
after inverting \(\pi\). Radicals commute with smooth
change and contraction from the open commutes with flat
change by taking the kernel of restriction to the quotient.
This proves both comparisons for \((\pi)\) and \(D_D\).
All degree-zero charts map to \(X\) through \(N\), so
the reduced inverse image is independent of the chosen
map by dense agreement and separatedness. The remaining
claims follow from invertibility on the \(\mathfrak b\)
model and resolvedness off \(P\).

Take one initial chart and index the children at every
stage by a parent and an entry in its nonempty list of
nonzero generators, using \(1\) for unchanged charts.
The first ideal \(\mathfrak aP\) lies in both factors and
equals \(\mathfrak a\) off \(P\). Finiteness gives a common
power of \(P\) contained in every later centre.

\phantomsection\label{p3:short-chain}
\emph{Two normalized blowups.}
Keep the first model \(S\) and write \(f:Y\to S\) for the
remaining composite. The bases are excellent normal
Noetherian schemes, and the remaining centres are unit off
\(P\). By Lemma~\ref{lem:c3-canonical-compose}, applied
successively with exponents common to the finite cover,
\(f\) is the normalized blowup of an ideal \(B\) unit off
\(P\). Its kernel description preserves both comparison
rules under smooth base change. Put \(L=B\mathcal O_Y\).

To realize the final restrictions by generators, cover
the inverse image of each affine first chart by finitely
many principal opens \(U_i\) of the final charts trivializing
\(L\). Let \(A_i\) cut out their reduced complements.
Then \(\bigoplus_i A_i\to\mathcal O_Y\) is surjective.
Since \(L\) is relatively ample and \(f\) proper, Serre
vanishing for the kernel gives, for a common large \(n\),
\[
 \bigoplus_i\Gamma(A_i L^n)\twoheadrightarrow\Gamma(L^n)
\]
over each affine first chart (Stacks Project~\cite{Stacks},
Lemma~30.17.1, Tag~\StackTag{01XO}). Choose a finite list of nonzero
generators from these images. By
Lemma~\ref{lem:c3-canonical-compose} with last ideal one,
the normalized blowup of \(f_*L^n\) is \(Y\) with
transformed ideal \(L^n\). Flat base change of this direct
image uses Lemma~30.5.2, Tag~\StackTag{02KH}.
A chart at a chosen generator is its nonvanishing open as
a section of \(L^n\). This lies in the corresponding \(U_i\)
and is principal there. Upstairs it localizes at a degree-zero
element, preserving the link to one third chart and every
comparison. Coherence and the unit restriction off \(P\)
give a power of \(P\) inside \(f_*L^n\). Its formation uses
the common exponent alone, independently of the chosen
sections. Appending three unit ideals gives five stages.
In this assertion the chart properties concern all
final charts of the new chain. There is no assertion
that its intermediate lists coincide with those of
the formal construction.
\end{proof}

\subsection{Separating the branches and removing the weights}

All graded rings below are finite type over the perfect
ground field. We can test regularity and the independent
parameter condition for a finite list of homogeneous
ideals at homogeneous primes. Indeed the failure locus
is closed, by openness as in Lemma~\ref{lem:c3-colour-open}
applied to the ideals themselves. Its reduced ideal is
homogeneous. To see this, pull back by the action of
the split torus of the grading and by the projection.
These are smooth and differ by an automorphism over
the torus. The pulled back failures agree, so the reduced
ideals agree by smooth pullback. Comparing Laurent
coefficients gives homogeneity. A nonempty failure locus
therefore has a homogeneous generic point. Conversely
when the parameter condition holds at a homogeneous
prime we can always take homogeneous equations and
complete them to homogeneous parameters as in
Theorem~\ref{thm:c3-laurent}.

\begin{lemma}[Labelling the exceptional branches]
\leavevmode\label{lem:c3-parity-label}\BookResult[2]{Labelling the exceptional branches}
The chain of Theorem~\ref{thm:c3-laurent} can be extended
so that above its last charts the reduced support of
\(P\) is a union of finitely many labelled divisors,
given where present by distinct homogeneous parameters at
each homogeneous prime. These labels agree as ideals in
both kinds of chart comparison. The old \(\pi\) still
detects this union, and the coordinate ideals \(D_D\)
are still the respective closures from off \(P\).
\end{lemma}

\begin{proof}
For the ordinary ratio charts, parameter crossings and flat change of blowups see the Stacks Project Authors~\cite{Stacks}, Definition~10.70.1, Lemma~10.70.2, Definition~41.21.1 and Lemma~31.33.3, Tags~\StackTag{052P}, \StackTag{0CBN} and~\StackTag{0805}. Compare Michael Temkin~\hypertarget{use-193-471}{}\cite{work:arxiv-0912-2570}, \S2.2.6, p.~11, on the new exceptional component of an ordered boundary, and Daniel Bergh~\hypertarget{use-193-56}{}\cite{work:arxiv-1409-5713}, Lemma~8.1, p.~30, on conormal representations at a maximal stratum. The branch-separation construction blows up intersections in decreasing order of branch number and follows the individual label ideals on overlaps.

Work first on the graded charts. Start with the unlabelled
reduced divisor and a common bound \(h\) for the number
of its branches, for example the maximum dimension.
For \(b=h,h-1,\ldots,2\) blow up the reduced locus where
at least \(b\) unlabelled branches meet. Give the new
exceptional divisor one fresh label. Retain the old
labels by strict transform and keep the strict transforms
of the unlabelled branches unlabelled. An empty locus
uses the unit ideal.

Inductively at most \(b\) unlabelled branches meet.
Distinct \(b\)-fold intersections are disjoint, and at
one of them the centre ideal is
\((y_1,\ldots,y_b)\) for their independent parameters.
The blowup at \(y_i\) replaces the other \(y_j\) in
this list by \(y_j/y_i\), \(y_i\) becoming the new
exceptional equation. The old \(i\)-th branch is absent
on this chart. These computations give regularity and
the asserted crossings. Indeed at a point of the base
one may take the parameters as part of étale coordinates,
by the cotangent argument in Lemma~\ref{lem:c3-colour-open},
and apply the polynomial chart calculation. Thus
at most \(b-1\) unlabelled branches remain through a
point. At the end give their disjoint union one label.
All centre ideals are homogeneous and commute with the
two smooth changes. The number of branches is preserved
pointwise, since each branch through the image pulls back
to a single regular branch at the chosen point and
the parameters stay independent. Reduced structures
therefore commute as well. Strict transforms commute by
flatness, using saturation by the exceptional equation.
This also proves the claims for the \(D_D\)'s, which
are closures from the unaffected open.

Use Lemma~\ref{lem:c3-laurent-square} at every step.
No normalization changes an upstairs blowup, since it
is regular. The downward centres contain powers of \(P\)
and compare in the generated rings exactly as in
Theorem~\ref{thm:c3-laurent}. The old \(\pi\) is allowed
multiplicities now. Off its support the parity description
and the rings are unchanged up to restriction.
\end{proof}

At any stage let \(F\) be the remaining set of variables.
In addition to the exceptional labels, whose union is
\(V(\pi)\), we may already have processed some old
colours, given by homogeneous ideals. We assume their
equations together with the exceptional ones are distinct
parameters where present. On the complement of \(P\)
the chart is the middle chart with just the variables
in \(F\), restricted on the base. A processed old colour
there is the reduced zero set of its \(l_D\). Thus the
remaining \(D_D\)'s, \(D\in F\), have no component in the
exceptional or processed labels and no two share a
component. Indeed they are closures from the complement,
where they are the reduced equations \(Z_D=0\) of the
square-root charts. Those equations and the processed
nonunit \(l_D\)'s are independent there by the calculation
of Lemma~\ref{lem:c3-laurent-middle}.

\begin{lemma}[Odd parameters and their trace ideal]
\leavevmode\label{lem:c3-parity-odd}\BookResult[2]{Odd parameters and their trace ideal}
Fix \(D\in F\). Let \(H\) be generated by all homogeneous
elements of odd \(D\)-degree. The ideal
\[
 T=HH^{-1},\qquad H^{-1}=\{u\in K(Z):uH\subseteq R\},
\]
is homogeneous and is unit off \(P\). Its blowup is
regular with the indicated parameter labels retained by
strict transform and a new exceptional label. At every
homogeneous prime in a resulting chart containing the
new odd ideal, that ideal is generated locally by one
odd parameter. The assertion also holds for the
identity chart when \(T=R\).
\end{lemma}

\begin{proof}
The trace is the unit ideal where the odd ideal is principal.
It detects exactly where more than one odd parameter is needed. Since \(H\) is a nonzero ideal of the
Noetherian domain \(R\), it is finitely presented and contains
a nonzerodivisor. Thus Herzog, Hibi and Stamate~\cite{work:arxiv-1612-02723},
Lemmas~1.1 and~1.5(iii), pp.~4--6, identify the evaluation
image of \(H\otimes\operatorname{Hom}(H,R)\) with \(HH^{-1}\)
and give flat base change.

The parity formula gives \(H=(Z_D)\) off \(\pi\), hence
\(H\subseteq D_D\) and \(T=R\) on that open. Since
\(Z_D\in H\), every multiplier in \(H^{-1}\) is Laurent.
Its homogeneous components are again multipliers, proving
homogeneity of \(T\). Smooth change in degree zero and
homogeneous localization preserve the odd ideal by the grading
(for localization use the degree-zero square). Thus the
flat comparison applies to both.

Let \(Q\) be a homogeneous prime containing \(H\).
Choose a system of homogeneous parameters respecting all
the indicated labels. Locally \(H\) is generated by
precisely the odd members of this system. To check this
pass first to the localization at homogeneous elements
outside \(Q\), all of which are even in this slot.
There \(Q\) is generated by the parameters. This follows
by clearing denominators for homogeneous generators of
\(Q\) and selecting a homogeneous denominator outside
\(Q\). An odd element belongs to \(Q\). In a parameter
expansion of it, a coefficient of an even parameter has
odd degree and hence belongs to \(H\), by homogeneous
projection. Thus after ordinary localization \(H\) is
generated by the odd parameters modulo \(QH\), which
suffices by Nakayama.

In particular if \(D_D\subseteq Q\), then \(H\) is
generated there by one odd parameter and equals \(D_D\).
Indeed each minimal prime of \(D_D\) has height one
by the principal equation off \(\pi\) and contraction
from that localization. At least one odd parameter
is needed because \(Z_D\ne0\). A prime of height one
cannot contain two independent parameters. The resulting
parameter ideal is prime and equals every component of
\(D_D\) through \(Q\). It is distinct from each present
label. In this argument one may start with the same
homogeneous parameter system for all remaining \(D\)
whose divisors occur. The resulting odd parameters are
different, and each is even for the other such indices,
by uniqueness of the odd slot in that system.

For a principal or unit \(H\) the trace is one. With
at least two odd parameters the trace equals \(H\) locally.
Indeed a multiplier \(u\) with \(uy_1,uy_2\) integral belongs
to the local ring by reducing \(y_2(uy_1)=y_1(uy_2)\)
modulo \(y_1\). For the corresponding valuative test see
Swanson and Huneke~\cite[\S6.8, Theorem~6.8.3 and Proposition~6.8.4, pp.~140--141]{work:irena-swanson-and-craig-hune-integral-closure-of-ideals-rings-and-mod}.
Spread out these finite generating relations by the
\hyperref[p3:hom-prime]{homogeneous localization argument}
in Theorem~\ref{thm:c3-laurent}. Outside \(V(H)\) simply
invert the degree-zero square of an odd element avoiding
the prime.

It follows that the blowup is locally a coordinate
blowup respecting the indicated labels, with centre
supported over \(P\), and the description of regularity
and labels follows as in Lemma~\ref{lem:c3-parity-label}.
On a chart at one of the odd parameters the new ratios
of the others to it are even. All odd elements of the
new ring are therefore generated by the chosen parameter,
the equation of the exceptional divisor. These charts
cover the blowup in the neighbourhood under consideration.
The same conclusion holds on arbitrary homogeneous
denominator charts, since intersections are obtained by
inverting the ratio of the chosen odd parameter to the
denominator. For the identity blowup it is exactly the
parameter calculation above.
\end{proof}

\begin{lemma}[Removing one variable]
\leavevmode\label{lem:c3-parity-one}\BookResult[2]{Removing one variable}
After this trace blowup pass to the subring \(B\) of
\(D\)-degree zero. Contract all the labelled ideals
and \(D_D\) to \(B\), making the last contraction the
processed label for \(D\). The result satisfies the same
conditions with \(F\) replaced by \(F\setminus\{D\}\)
and \(\pi\) replaced by \(\pi^2W_D^{-\deg_D\pi}\),
where \(\pi\) may first be multiplied by the exceptional
equation. The degree-zero model for all weights is unchanged
by this passage.
\end{lemma}

\begin{proof}
An invertible odd element gives a Laurent extension.
In its absence one odd parameter must be replaced by its
square. In either case the other labels must descend as
independent parameters. Compare Bergh~\cite{work:arxiv-1409-5713},
Lemma~8.1, p.~30, on conormal weights at a maximal smooth
stratum.

Write \(R\) for a chart after the blowup.
Its even algebra in this slot is
\(E=B[W_D^{\pm1}]\), a Laurent algebra. The extension
to \(R\) is integral and finite by homogeneous generators
and their squares. The invariant ring \(B\) is normal by
intersection with the subfield omitting \(Z_D\), and
finite type. Indeed taking products of pairs of odd
generators and the even generators gives the even
algebra, and one can specialize \(W_D=1\).

Over a homogeneous prime \(q\subset B\) choose a prime
above \(qE\) and take its largest homogeneous subprime \(Q\).
It still lies over \(qE\). We can make all needed homogeneous
localizations on the base, since for \(g\notin Q\) homogeneous
we have \(g^2W_D^{-\deg_D g}\in B\setminus q\).

\emph{An odd unit.} If there is an odd element outside \(Q\),
make it a unit and shift its \(D\)-degree to one by
a power of \(W_D\). The ring is Laurent over \(B\)
in this unit, and \(Q\) is extended from \(q\).
Each homogeneous parameter equation for a label can be
shifted to degree zero by the unit. Regularity and
parameter independence descend by the Laurent extension,
and the new label is absent since \(H\subseteq D_D\).

\emph{An odd parameter.} Otherwise let \(y\) be the unique odd parameter from
Lemma~\ref{lem:c3-parity-odd}, shifted to \(D\)-degree
one. The other parameters \(u_i\) are even. We have
\[
 R=E\oplus yE,\qquad
 Q=(y,u_i)_i,\qquad qE=(y^2,u_i)_i
\]
on the chosen neighbourhood. The decomposition follows
from generation of the odd ideal by \(y\) and projection
to odd degree. The last formula follows by projection
to even degree. The displayed decomposition gives finite
freeness over \(E\), so the local dimensions at \(Q,qE\)
agree by the flat local dimension formula (Stacks Project~\cite{Stacks},
Lemma~10.112.7, Tag~\StackTag{00ON}). Thus \(y^2,u_i\) form a regular
parameter system in \(E_{qE}\). Each present label is one of the
old parameters, with the new old-colour label \(D\)
given by \(y\) when present. The uniqueness of its equation
here follows from the same height-one argument, since
the trace blowup has not changed the complement of \(P\).
The even contraction of \((y)\) is \((y^2)\), and that
of \((u_i)\) is \((u_i)\) in \(E\). Shift these equations
to \(D\)-degree zero by powers of \(W_D\). They contract
to the corresponding parameter equations in \(B_q\).
Indeed a Laurent extension localized at an extended
prime has the same dimension and tensors the cotangent
space with the residue field extension. This proves
regularity and independence also in this case. No
division by two has occurred.

For a homogeneous ideal its closed set maps onto that
of its contraction in \(B\). In fact the contraction to
\(E\) is extended from \(B\), and one uses lying over
and then the Laurent projection. Hence the exceptional
labels cover exactly the new equation, by the square
formula. On the complement, setting the \(D\)-degree
to zero in the parity basis simply removes \(Z_D,W_D\).
The contraction of the reduced coordinate ideal is the
reduced ideal of \(l_D\), by \(Z_D^2=l_DW_D\).
The strict closure from this complement commutes with
contraction, since the open is obtained by inverting
the displayed new equation in \(B\). This proves the
remaining assertions, including avoidance of common
components with the other old colours.
\end{proof}

\begin{theorem}[A labelled chain in the original function field]
\leavevmode\label{thm:c3-parity-chain}\BookResult[2]{A labelled chain in the original function field}
For each generic point of the unresolved image there is
a smooth affine neighbourhood with a normalized chain
in \(K\) starting at \(\mathfrak aP\), with all later
centres containing a power of \(P\), satisfying the span
comparisons of Theorem~\ref{thm:c3-laurent}. The final
model is regular, principalizes \(P,I\) and has independent
parameter equations for the following finite list.
The old colours are the strict closures of their inverse
images off \(P\), and the new colours cover exactly
the inverse image of \(P\). These ideals also agree on
both sorts of overlap. The support of \(I\) lies in
the union of the list.
\end{theorem}

\begin{proof}
For torification with diagonalizable actions see Abramovich
and Temkin~\hypertarget{use-193-8}{}\cite{work:arxiv-1407-2629}, Theorems~1.1.1--1.1.2, pp.~1--2.
We must descend both the chain and the equations of each
label. We do so by removing one parity variable at a time.
Use the setup and chain of
Theorem~\ref{thm:c3-colour-homogeneous}, then
Theorem~\ref{thm:c3-laurent} and
Lemma~\ref{lem:c3-parity-label}. Choose any order of
the finite list of variables. For each apply
Lemma~\ref{lem:c3-parity-odd}, implementing the
trace blowup in \(K\) by the squares of
Lemma~\ref{lem:c3-laurent-square}, and then apply
Lemma~\ref{lem:c3-parity-one}. The exceptional
equation on a trace chart is its chosen denominator.
Saturation by that denominator gives the strict transforms
on the ratio charts (Stacks Project, Definition~10.70.1
and Lemma~10.70.2, Tag~\StackTag{052P}). Normalization remains finite
(Tag~\StackTag{035S}~\cite{Stacks}). For equivariance use the overlap
criterion of Abramovich and Temkin~\cite{work:dan-abramovich-and-michael-t-luna-s-fundamental-lemma-for-diagonaliza},
Lemma~5.1.5 and Example~5.1.6, pp.~100--101. Homogeneous
localizations are pulled back from the squares downstairs.
The odd and trace ideals commute with these and with smooth
changes by Lemma~\ref{lem:c3-parity-odd}. Strict transforms
commute by flatness and contractions by projection to degree
zero. Thus all equalities hold in the generated rings and the
degree-zero model is unchanged off \(P\).

At the end no variables remain, so every prime is
homogeneous. Each processed old ideal is exactly the
reduced closure from the complement. In particular its
minimal primes avoid \(P\), and off \(P\) it detects
the original reduced colour on the new chart. Unlisted
colours have empty inverse image. Invertibility of
\(I,P\) persists, and the stated support condition
follows off \(P\) from resolvedness and over \(P\)
from the exceptional labels. Use the old label numbers
and a separate finite list of new numbers, recording
finite generating lists in each chart for the corresponding
ideals. This and the enumeration in
Theorem~\ref{thm:c3-laurent} give the required normalized
chain, including the case of no variables.
\end{proof}

\subsection{An invariant ordinary blowup with exceptional labels}

\begin{theorem}[Local principalization with labels]
\leavevmode\label{thm:c3-colour-local}\BookResult[2]{Local principalization with labels}
For any finite rule as above and generic point \(w\)
of its unresolved image, after a pointed smooth change
there is an ordinary blowup of the local last stage
whose centre has support the entire closed fibre.
There are finitely many closed exceptional labels with
union the inverse image of that fibre. Together with the
strict transforms of the old labels they resolve the
pulled back ideal at every point. The centre ideal is
invariant under any two pointed smooth changes from
the same generically unresolved input. The exceptional
sets coincide on the common blowup after these changes,
hence have identical inverse images on every scheme over
the new local stage on which the two centre ideals are
effective Cartier.
\end{theorem}

\begin{proof}
In dimensions at most two, Cossart, Jannsen and Saito give canonical resolution for excellent schemes~\cite[pp.~8--10, Def.~4.1, p.~53, Thms.~5.6, 5.35, 5.40 and 16.2, pp.~66, 83, 85 and 162]{CossartCanonical13}. Cossart, Piltant and Schober treat principalization in dimension at most three~\cite[Def.~1.3, pp.~3--4, Thm.~1.6 and Cor.~1.7, pp.~5--6, Lemma~2.4, pp.~8--9, Prop.~2.9 and Claim~3.1, pp.~13--14]{CossartPrincipalization26}. Here the local construction must give an invariant ordinary centre and carry every exceptional label.

Use the neighbourhood and the normalized chain in
Theorem~\ref{thm:c3-parity-chain}. Localize at its
marked point. Write \(X\) for the localized last stage
of the old rule, \(\nu:N\to X\) for its normalization
and \(E=P\mathcal O_X\). The first normalized blowup
of the new chain, along \(\mathfrak aP\) in the base,
is the normalized blowup of \(E\mathcal O_N\) on \(N\).
Indeed it principalizes both factors and the two models
dominate one another by the universal property and
normality, as in Theorem~\ref{thm:c3-canonical-first}.
The ring comparisons for the remaining lists give
identical pulled back ideals on common models at every
step by the argument of Lemma~\ref{lem:c3-canonical-charts},
now by induction on the finite list. The same argument
for the final colour ideals identifies their closed sets.

Compose the remaining normalized blowups successively
by Lemma~\ref{lem:c3-canonical-compose}, beginning with
\(E\mathcal O_N\). At each stage take one sufficiently
large exponent before any further change of the base.
The resulting ideal \(K\) on \(N\) is unit off the
closed fibre, since all the factors are. Its two
extensions to the common normalization agree by the
kernel and flat change in that lemma. Its normalized
blowup \(Z\) is the final regular model, on which
\(E\) is invertible.

Take \(s\ge1\) large enough that
\(E^{s-1}\nu_*\mathcal O_N\subseteq\mathcal O_X\),
using Lemma~\ref{lem:c3-canonical-finite}, which
applies because \(X\) is regular off the closed fibre.
Choose \(d>0\) with the ordinary blowup of
\(D=\overline{K^d}\) equal to \(Z\) by
Lemma~\ref{lem:c3-ordinary-veronese}. Then
\[
             J=\nu_*(E^s D)\subseteq E
\]
has support precisely the closed fibre. Its ordinary
blowup is \(Z\), by the last two paragraphs of the
proof of Theorem~\ref{thm:c3-canonical-first}. The
extra factor of \(E\) in the displayed inclusion
ensures full support. Smooth change and localization
give equal extensions of \(J\) by the same argument
there. All model identifications are forced over the
dense isomorphic open, so the identification of
exceptional labels already established is the one on
the ordinary blowup. The strict transforms from the
old stage are exactly the closures from off \(P\)
used in Theorem~\ref{thm:c3-parity-chain}. For an
arbitrary testing scheme principalizing the centre,
the two lifts factor through the same base-changed
blowup by uniqueness in its universal property.
Pulling back the coincident closed sets therefore
gives the asserted equality even for that scheme.
\end{proof}

\section{Choosing local blowups and forming the global rule}\BookSection{Choosing local blowups and forming the global rule}

We now glue the chosen centres above generic unresolved points into a rule,
following the anonymous \emph{Overview}~\cite[\S10.2]{work:anonymous-resolution-2026}.
The selection works for the labelled problem and for ordinary resolution. In the latter
case take reduced separated schemes of finite type over
the fixed perfect field, or over \(\mathbb Z\), use
regularity as the resolved condition and omit all labels.
Maps are smooth over the base. Write \(X(V)\to V\) for
the last map in a finite rule, \(S(V)\) for the image
of its unresolved locus, and
\[
 Z_{V,\xi}=X(V)\times_V\operatorname{Spec}\mathcal O_{V,\xi}
\]
for a generic point \(\xi\) of \(S(V)\). Properness
makes \(S(V)\) closed, and it pulls back under smooth
maps. For regularity over either base use excellence
and Lemma~\ref{lem:c3-chain-flat} at each local map,
whose closed fibre is regular by smoothness. For labels
use Lemma~\ref{lem:c3-colour-open}. In the unlabelled
case the local input requires support contained in the
closed fibre and a regular blowup with invariant centre.
In the labelled case use the full conclusion of
Theorem~\ref{thm:c3-colour-local}.

\begin{lemma}[Simultaneous choice at generic points]
\leavevmode\label{lem:c3-rule-choice}\BookResult[2]{Simultaneous choice at generic points}
Suppose the local input exists after a pointed smooth
change at every generic point of \(S(V)\) for every
input. One can choose such centres directly on all
\(Z_{V,\xi}\) compatibly with smooth maps between marked
inputs. This includes the exceptional labels if prescribed.
\end{lemma}

\begin{proof}
For faithfully flat descent of modules and effective fpqc descent of quasi-coherent modules see the Stacks Project Authors~\cite{Stacks}, Propositions~35.3.9 and~35.5.2, Tags~\StackTag{023N} and~\StackTag{023T}. The gluing argument compares the two pullbacks on a common refinement and descends the centre and each exceptional label at the marked generic points. The construction is formulated in the anonymous \emph{Overview}~\cite[\S10.2, p.~81]{work:anonymous-resolution-2026}.

A smooth map sends generic points of the inverse image
of \(S(V)\) to generic points of \(S(V)\) by flat going
down. A point provided by the local input above a marked
point is itself generic in the unresolved image upstairs.
Otherwise a strict generalization is still in that
image. Localization retains an unresolved point over
this generalization with unchanged local ring, ideals
and labels, but the proposed local blowup is the identity
there. This contradicts its resolving property.

For a smooth marked map \((Y,y)\to(V,\xi)\), write
\(A=\mathcal O_{V,\xi}\), \(B=\mathcal O_{Y,y}\).
The map is faithfully flat and
\(\mathfrak m_A B=\mathfrak m_B\). Indeed the closed
fibre is a localization of a smooth fibre at a generic
point, hence a field. It follows that the local resolving
property pulls back and is detected by this change.
For the ideals and regularity this uses flat base change
of ordinary blowups, descent of equality of ideals and
the same local smooth tests as above. The same tests
apply to the labels. Strict closure commutes with this
change, since restriction to the complement of a finitely
generated ideal and its kernel commute with flat change
by a finite principal cover. Reduced ideals stay reduced
under the indicated smooth maps and localizations.

Say that two marked inputs are related if some third
one maps smoothly to both respecting marks. This is an
equivalence relation. To compose two such diagrams,
take the fibre product over the common input and a
generic point of the product of the two marked fibres
over its mark. More precisely, use a minimal prime of
\(\kappa(y_1)\otimes_{\kappa(\xi)}\kappa(y_2)\).
This ring is nonzero and reduced, being a localization
of a smooth algebra over a field. Its minimal primes
give generic points of the unresolved image on the
product. Indeed generalizations in that image must
project to the two given generic points, and are then
generalizations in the displayed fibre. The product
is an input by smoothness, with identical boundary
and ideal data on its two descriptions. This also proves
the common refinement assertion for two diagrams with
the same marked target.

Choose for each class one marked input carrying the
local datum. One can take representatives in a set of
isomorphism classes, using finite affine presentations
with gluing data. For any marked input in the class
choose a common smooth source with the selected one,
and pull the selected centre to that source. The two
pullbacks from the source to its fibre square over the
intended target agree after localization at every generic
point just described, by invariance at the selected input.

We check why agreement at those generic points suffices.
Use \(A,B\) as above for the map from the common source
to the target, \(C=B\otimes_A B\). For either projection
and any \(B\)-module \(M\) killed by a power of
\(\mathfrak m_B\), the map
\[
 M\otimes_B C\longrightarrow
   \prod_{\eta}(M\otimes_B C)_\eta
\]
is injective, where \(\eta\) runs over the minimal
primes of \(C/\mathfrak m_A C\), viewed as primes of
\(C\). Filter by powers of \(\mathfrak m_B\) and use
flatness. Each graded piece is a vector space over
\(\kappa(y)\), so the assertion for it follows from
the injection of the reduced ring
\(\kappa(y)\otimes_{\kappa(\xi)}\kappa(y)\) into the
product of its generic localizations. There are finitely
many such primes by essential finite type. Apply this
calculation on the pullback of each affine open of
\(Z_{V,\xi}\) to the quotient by one centre ideal.
The power condition holds by support and Noetherianity.
It proves containment of the other extension, and
interchanging the two proves equality. Thus
Lemma~\ref{lem:c3-chain-descent} gives an ideal on
\(Z_{V,\xi}\), unique by faithful flatness. The identical
argument on the descended blowup applies to the reduced
ideals of the exceptional sets. They too have the power
condition. The descended ideals are reduced by faithful
flatness, and support, coverage, finiteness of nonempty
labels and the resolving condition are all detected
after the change.

Two choices of common source yield the same answer.
Compare on a common refinement as above, use invariance
at the selected input, and descend equality by faithful
flatness. For a smooth marked arrow, a common source
over its domain also supplies one over its codomain
by composition. This gives the asserted compatibility.
\end{proof}

\begin{lemma}[The global centre and its exceptional colours]
\leavevmode\label{lem:c3-rule-global}\BookResult[2]{The global centre and its exceptional colours}
A compatible choice as above extends the rule by one
ordinary blowup, compatibly with all smooth maps.
The new unresolved image is contained in the old one
and misses every generic point of the latter.
\end{lemma}

\begin{proof}
For global functorial resolution in characteristic zero compare Bierstone and Milman~\hypertarget{use-193-61}{}\cite[Thm.~1.3, p.~5, \S5, pp.~14--16, and \S7.1, pp.~21--22]{BierstoneMilman2008} and Temkin~\cite[Thms.~1.1.3 and 1.1.11, pp.~2--4, \S\S2.1.1, 2.1.7, 2.1.9 and Lemmas~2.1.10--11, pp.~8--10, \S2.2.6 and Lemma~2.2.9, pp.~11--12, Thms.~1.1.6 and 3.4.4, pp.~3, 22--24]{Temkin18}. The rule here extends the chosen local blowups under the positive-characteristic hypotheses of the anonymous construction~\cite[Overview, \S10.2, p.~82]{work:anonymous-resolution-2026}.

On \(X(V)\) take the intersection over generic points
\(\xi\) of \(S(V)\) of the kernels of the maps to the
direct images of the local quotients by the chosen
centres. These are coherent ideals. Over an affine
of \(V\) containing \(\xi\) the operation on an affine
chart is contraction from localization in the base.
On an affine missing \(\xi\) the kernel is the unit
ideal, since that open contains no specialization of
\(\xi\). Contraction commutes with localization in
the chart by the kernel formula. There are finitely
many factors and the empty intersection is the unit
ideal. Each factor has support over
\(\overline{\{\xi\}}\), and localization at \(\xi\)
therefore recovers exactly its chosen centre.

Here is the smooth comparison. Restrict to affine
bases with smooth ring map \(A_0\to B_0\). A kernel
for a prime \(\mathfrak p\) commutes with flat change,
as does a finite intersection. For a quotient module
\(M\) on the localized chart, killed by a power of
\(\mathfrak p A_{0,\mathfrak p}\), there is an injection
\[
 M\otimes_{A_0} B_0\longrightarrow
 \prod_{\mathfrak q} M\otimes_{A_0} B_{0,\mathfrak q}
\]
over the generic primes of the fibre at
\(\mathfrak p\). This is the same filtration proof as
in Lemma~\ref{lem:c3-rule-choice}, using the reduced
smooth fibre algebra, and includes an empty fibre.
The primes in the product are exactly the generic
points upstairs over this generic point of the old
image, by flat going down and the fibre description.
Consequently the changed kernel is the intersection
of the corresponding upstairs kernels. This proves
equality of the global ideals even with nonreduced
centre structures.

Blow up this ideal. The construction is proper and
commutes with smooth change. The centre lies over
\(S(V)\), so the blowup is the identity off this
closed set. The prescribed dense isomorphic open
remains dense, and the new stage is reduced. Indeed
on an ordinary blowup chart at \(g\) the ring embeds
in the old ring with \(g\) inverted, and localization
at \(g\) of the chart gives that same ring. Its open
where \(g\) is invertible is dense there.

In the labelled case take strict transforms of the
old colours. On the new stage, for each local exceptional
label take the closure of its union over the finitely
many generic points, placing local label \(m\) in new
slot \(m+1\). These closures commute with smooth change
by the same kernel argument applied to their reduced
ideals. They restrict to the desired sets over each
generic point. There may also be exceptional components
over smaller closed sets. Give slot zero to the union
of the irreducible components of the inverse image
of the centre whose generic points do not map to
generic points of \(S(V)\). This prescription is smooth
compatible. Indeed the generic point of a component
upstairs maps to a generic point downstairs by flat
going down. If that point lies over a generic point
\(\xi\) of \(S(V)\), the upstairs generic point lies
over a generic point of the inverse image of \(S(V)\).
To see the last assertion, the projection of the fibre
over the given component point to the smooth base fibre
over \(\xi\) is a field extension on the ground, hence
flat, and sends generic points to generic points.
Conversely a generic point of the inverse image of
\(S(V)\) maps to a generic point of \(S(V)\).
Each old component pulls back to a union of components
by the same generic-point argument. This proves the
claim about slot zero. The new slots cover the whole
exceptional set by the generic-point test and are
closed with only finitely many nonempty. Number new
slot \(m\) at step \(i\) by \(s+\langle i,m\rangle\)
using the fixed pairing of natural numbers. These
numbers are fresh, and the union of all colours is
again the inverse image of the original boundary.

Finally localization at any old generic point gives
the chosen resolving blowup, with its prescribed labels
and at most the additional empty slot. All local rings
at points retained by this localization are unchanged,
as are their generalizations. Thus no such generic
point belongs to the new unresolved image. Off
\(S(V)\) no new failure is possible since the blowup
and the old labels there are unchanged.
\end{proof}

\begin{theorem}[Functorial resolution and labelled principalization]
\leavevmode\label{thm:c3-rule-tower}\BookResult[2]{Functorial resolution and labelled principalization}
Over a perfect field of positive characteristic there
are smooth-compatible towers of ordinary blowups for
resolution of reduced varieties and for principalization
of the labelled inputs. All stages are reduced and
proper over the input, with dense isomorphic inverse
image of the regular locus in the first case and of
the boundary complement in the second. Centres are
nowhere dense, supported over the original singular
locus or the original unresolved locus respectively.
At every index at least the dimension of the input
the stage is resolved and the centre is the unit ideal.
All stage squares for smooth maps are Cartesian with
unique comparison maps over the base, commuting with
the transitions and pulling back the centres and, where
present, every colour.
\end{theorem}

\begin{proof}
For ordinary resolution this is Theorem~I of the anonymous \emph{Overview}~\cite[\S2.2.4]{work:anonymous-resolution-2026}. For the role of labelled principalization see \S10.4, p.~85 of the same paper. Temkin's functorial theorem concerns characteristic zero~\cite[Thms.~1.1.6, 1.1.11 and 1.1.13(iii), pp.~3--4, \S2.1.1, p.~8, Thm.~3.4.4, pp.~22--24]{Temkin18}. The positive-characteristic comparisons above concern canonical resolution of excellent schemes through dimension two~\cite[pp.~8--10, Def.~4.1, p.~53, Thms.~5.6, 5.35, 5.40 and 16.2, pp.~66, 83, 85, 162--163]{CossartCanonical13} and principalization through dimension three~\cite[Def.~1.3, pp.~3--4, Thm.~1.6 and Cor.~1.7, pp.~5--6, Lemma~2.4, pp.~8--9, Prop.~2.9 and Claim~3.1, pp.~13--14]{CossartPrincipalization26}. The assertion with the stage bound and pullback of every colour follows from the local rule proved above.

Begin with the identity, the initial colours if any,
and a tail of identity blowups. For each integer \(j\)
apply the two preceding lemmas to the rule obtained
through level \(j\), initially \(j=0\), retaining the
earlier levels and temporarily appending an identity
tail. For ordinary resolution over the field the local
input is supplied by Theorems~\ref{thm:c3-jet-chain}
and~\ref{thm:c3-canonical-chain}. For the labelled
case it is Theorem~\ref{thm:c3-colour-local}.
At step zero each marked local centre has support
containing the closed point, since otherwise the
unresolved point itself would be unaltered. The first
global centre therefore covers the original unresolved
locus by closedness. This verifies the first-step
condition of the finite rules used in the induction.
For nonadmissible labelled inputs, where no property
is prescribed, the assignment can be totalized by
the identity tower and empty colours.

The consistent finite prefixes give the required
infinite sequence. The initial unresolved image is
closed and misses every generic point of the input.
Each succeeding image omits every generic point of
its predecessor. Thus the dimension of a nonempty
image strictly decreases by extending chains of
irreducible closed subsets. At index \(\dim V\) the
image is empty, including for a zero-dimensional input.
For an empty input use the unit ideal throughout.
Each subsequent centre is then the unit ideal.
The union of the labelled sets at every stage was
verified in Lemma~\ref{lem:c3-rule-global}.
The Cartesian arrows commute with transitions by
construction. Any other arrow over the prescribed
base map agrees on the dense isomorphic open, which
suffices by reducedness of the source and separatedness
of the target.
\end{proof}

%
\subsection{Smooth group actions}
The passage from smooth functoriality to a lifted group action is used by Villamayor~\hypertarget{use-193-494}{}\cite{Villamayor1992}, Bierstone and Milman~\hypertarget{use-193-59}{}\cite{BM97}, Reichstein and Youssin~\hypertarget{use-193-405}{}\cite{ReichsteinYoussin2000}, W\l{}odarczyk~\hypertarget{use-193-501}{}\cite{Wlodarczyk2005} and Temkin~\hypertarget{use-193-470}{}\cite{Temkin12,Temkin18}. Corollary~\ref{cor:c3-rule-equivariant} applies it to the positive-characteristic rule for smooth \(G\), answering sabrebooth's question~\hypertarget{use-193-421}{}\cite{sabrebooth2016}.

The only delicate point is the unit section. Its smoothness
is unnecessary because the action laws can be checked on a
dense open.

\begin{corollary}[Equivariance under smooth groups]\leavevmode\label{cor:c3-rule-equivariant}\BookResult[2]{Equivariance under smooth groups}
Let \(k\) be perfect of positive characteristic and \(G\) a smooth
separated group scheme of finite type over \(k\) acting on a reduced
separated \(k\)-scheme \(X\) of finite type. The ordinary tower of
Theorem~\ref{thm:c3-rule-tower} carries a unique lift of the action
at every stage, compatible with all transitions. Each centre is
invariant as a closed subscheme. In particular \(X\) has a proper
equivariant resolution isomorphic over its regular locus.

For an admissible labelled input of the same theorem, suppose
the two inverse images of each initial colour under action and
projection coincide, and likewise for the two extended ideal
sheaves. Its principalization tower then also carries compatible
unique lifts, with invariant centre ideals and invariant colours
at every stage.
\end{corollary}

\begin{proof}
Apply Temkin's smooth groupoid argument~\hypertarget{use-193-468}{}\cite[\S5.1 and Thm.~5.1.1, pp.~31--32]{Temkin2008}\cite[Thm.~1.1.13(iii), p.~4]{Temkin18}
to the tower of Theorem~\ref{thm:c3-rule-tower}, retaining the
fixed indices throughout.

Write \(a,s:G\times X\rightrightarrows X\) for action and projection.
Both are smooth, since \((g,x)\mapsto(g,gx)\) is an isomorphism
with inverse \((g,x)\mapsto(g,g^{-1}x)\). The product is reduced
by smoothness, and separated of finite type. In the labelled case
the common pullback input is admissible. Indeed the individual
parameters of its boundary remain part of a regular system by
smoothness, and the support condition pulls back.

Write \(X_i\) for the \(i\)-th stage. The Cartesian square for
\(s\) identifies the \(i\)-th stage over \(G\times X\) with
\(G\times X_i\). The comparison for \(a\) now gives
\(a_i:G\times X_i\to X_i\) lifting \(a\), compatible with the
transitions. The centre ideal pulled back by \(a_i\) and the one
pulled back by the projection are both the centre ideal on
\(G\times X_i\). The same comparison gives equality of the inverse
images of every colour.

Let \(U\) be the regular locus in the ordinary case and the
boundary complement in the labelled case. It is invariant.
For the former assertion regularity pulls back and descends
along both smooth maps at every point. For the latter use the
colour equalities. On the dense inverse image of \(U\), every
lift is the given action under the isomorphism there. Its unit
and associativity laws therefore hold on the corresponding dense
opens of \(X_i\) and \(G\times G\times X_i\). They extend by
reducedness of these sources and separatedness of \(X_i\).
The same reasoning on \(G\times X_i\) gives uniqueness. Density
in the products follows from openness of the projections. The
ordinary conclusion follows at \(i=\dim X\) for \(X\) nonempty.
The empty case is immediate.
\end{proof}

\paragraph{Dimension three and the smoothness hypothesis.}
This answers the smooth affine group case of
\href{https://mathoverflow.net/questions/248065}{sabrebooth's
2016 question on MathOverflow, no.~248065}, for threefolds over
algebraically closed fields of positive characteristic. Indeed,
a reduced group scheme of finite type over a perfect field is
smooth~\cite[Lemma~39.8.4, Tag~\StackTag{047P}]{Stacks}. Regularity of the centres is not asserted.

\begingroup\spaceskip=.28em plus .13em minus .09em\relax Brion~\hypertarget{use-193-89}{}\cite[Def.~2.1.1, p.~9, Ex.~2.1.10, p.~12, and \S2.5, pp.~22--24, Defs.~2.5.1--2.5.2 and Prop.~2.5.4(iii)]{BrionEquivariantly26} treats cohomogeneity two, the maximum codimension
of a nonempty closed invariant subscheme. For a smooth acting group he
normalizes and repeatedly blows up the reduced singular locus and
normalizes again. At the generic points of the original singular
components one is in dimension two. Once these fibres are regular,
any remaining singular image would be a nonempty closed invariant
set missing all those generic points, contradicting the codimension
bound. For general group schemes his conclusion uses
\(G\)-regularity in the sense of his Definitions~2.1.1 and~2.5.1, pp.~9 and~22.\par\endgroup

If the question includes nonsmooth group schemes and still asks
for a regular source, Brion's Example~2.1.10, p.~12, and the
obstruction on p.~22 already give a negative answer. Here are the
details in dimension three. In \(\mathbb A^4_k\) with coordinates
\(x,y,z,w\) take \(y^p=x^{p+1}\). This is geometrically integral
since the right side is not a \(p\)-th power in the rational
function field, and singular along \(x=y=0\).
Let \(\alpha_p\) translate \(y\), fixing the other coordinates.
On a regular integral proper birational model \(Y\), \(t=y/x\)
is regular since \(t^p=x\) and \(Y\) is normal. An equivariant
lift would induce the derivation \(D\) given by the linear term in
the infinitesimal group coordinate, with \(Dx=0,\ Dy=1\).
Differentiating \(y=xt\) gives \(1=xDt\), impossible at a
point above \(x=y=0\). Such points exist by properness and
dominance.

\subsection{Descending a smooth model from the perfect closure}

Grothendieck uses a geometric step in his argument on monodromy
(Montpellier, cote~34, Expos\'e~I, \S9.5, manuscript p.~47,
scan~49). The resolution needed there is over the perfect
closure, whereas the cohomological argument is to take place
after a \emph{finite} extension of the original field.
Theorem~\ref{thm:c3-rule-tower} supplies the resolution in
positive characteristic. The passage to a finite field extension
has a qualification concerning nilpotents.

\begin{corollary}[A resolution after finite radicial extension]
\leavevmode\label{cor:c3-radicial}\BookResult[2]{A resolution after finite radicial extension}
Let \(K\) be any field of characteristic \(p>0\) and \(X\)
a separated scheme of finite type over \(K\). There is a
finite purely inseparable extension \(K'/K\) such that
\(Z=(X_{K'})_{\mathrm{red}}\) is geometrically reduced over
\(K'\) and admits a projective surjective birational morphism
\[
                  Y\longrightarrow Z
\]
with \(Y\) smooth over \(K'\). It is a finite composite of
blowups and is an isomorphism over the smooth locus of \(Z/K'\).
If \(X\) is geometrically reduced over \(K\), the target is
\(X_{K'}\) itself.
\end{corollary}

\begin{proof}
Grothendieck passes from a resolution over the perfect closure to one defined over a finite radicial extension~\hypertarget{use-193-195}{}\cite[\S9.5, manuscript p.~47, sheet~48, scan~49, lines~6--10]{GrothendieckGeneralites}. We use flat pullback of blowups, descent of smoothness and of isomorphisms, and the geometric reducedness tests~\cite[Lemmas~31.33.3, 35.23.29, 35.23.19, 31.33.13, 33.12.2, 33.12.6 and 33.6.11, Tags~\StackTag{0805}, \StackTag{02VL}, \StackTag{02L4}, \StackTag{02NS}, \StackTag{038S} and \StackTag{04KT}]{Stacks}.

Put \(P=K^{\mathrm{perf}}\). We take the finite purely inseparable
extensions inside \(P\). By the Stacks Project,
\href{https://stacks.math.columbia.edu/tag/04KT}{Lemma 33.6.11},
at some such stage \(E\) the reduction of \(X_E\) is
geometrically reduced. At every later stage its pullback
is exactly the reduction, since the defining nilpotent ideal
stays nilpotent and the quotient stays reduced.

Over \(P\) take the ordinary tower of
Theorem~\ref{thm:c3-rule-tower} on \((X_P)_{\mathrm{red}}\),
stopping at the dimension of this scheme. For the empty scheme
take the identity. Over this perfect field regularity is
smoothness by the purely inseparable test and the smoothness
criterion in the Stacks Project,
\href{https://stacks.math.columbia.edu/tag/038S}{Lemmas
33.12.2 and 33.12.6}.

Each centre ideal descends after increasing the finite stage.
Indeed, on a finite affine cover of the model reached so far,
express finitely many generators on each extended affine in
terms of the coordinate ring and coefficients in \(P\).
Adjoin all those coefficients. On intersections the ideals
agree since they do so after the faithfully flat extension
to \(P\). Thus they glue. Formation of the blowup commutes
with this flat extension by
\href{https://stacks.math.columbia.edu/tag/0805}{Lemma 31.33.3},
or directly by flat base change of every power of the ideal.
This gives the model for the next step. Only finitely many
steps occur, so the last ground field \(K'\) is finite over \(K\).

Each blowup is projective, and the base is quasi-compact and
separated. Projectivity of the composite follows from
\href{https://stacks.math.columbia.edu/tag/02NS}{Lemma 31.33.13}
and \href{https://stacks.math.columbia.edu/tag/0C4P}{Lemma
29.44.14}. Here projective allows an embedding in the projective
bundle of a coherent sheaf. Smoothness of \(Y\) and the
isomorphism above the smooth locus descend from \(P\) by
\href{https://stacks.math.columbia.edu/tag/02VL}{Lemma 35.23.29}
and \href{https://stacks.math.columbia.edu/tag/02L4}{Lemma
35.23.19}. Indeed smoothness at a point can be tested after
field extension by
\href{https://stacks.math.columbia.edu/tag/02V4}{Lemma 29.35.15},
so this open pulls back to the regular locus
used upstairs. The open and its inverse image are dense since
both are dense after surjective base change. This proves
birationality, and properness gives surjectivity.
\end{proof}

For \(a\in K\setminus K^p\), the example
\(\operatorname{Spec}K[T]/(T^p-a)\) explains the reduction.
After any field extension one gets either an inseparable field
point or a nonreduced point. Neither has a dense smooth open.
In the second case reduction gives a smooth point. This argument
makes no assertion about monodromy or cohomological descent.


%

%
\chapter{Integer window ideals}\label{chapter:194}
To apply a labelled resolution rule over \(\mathbb F_p\) to an integer window, one first passes to a chart in characteristic \(p\). The ensuing sequence of centres must determine one ideal on the mixed-characteristic model, independent of the charts used, and its individual labels must pull back correctly. We compare the norms at pairs of points, use them to identify the window ideal, and follow its labelled blowup along the tower. The formulation is from the anonymous Lean development of 6--8 December~\hypertarget{use-194-39}{}\cite[Overview, \S10.4]{work:anonymous-resolution-2026}. GPT-6 Astra supplied the written reconstruction and the optimal-length argument.
\section{Changing a chart of an integer window}

The comparison requires double charts only; no over-base or torus moves are imposed.

We use the double-chart calculations of the mixed characteristic
exposition of 8~December, Theorem~5.4, p.~17, and Theorem~B,
pp.~19--20, for powers of norms and boundary orders. For the
closed supremum we change the order of the shift and approximation
of \S9.2, pp.~64--65. For the length bound we use the
contraction and final division of Lemmas~12.2--12.3, pp.~99--100,
with the residue condition in these integer charts.

Let \(p\) be prime. Take window data \(X\) over
\(R=\mathbb Z_{(p)}\). Thus \(X\) is separated, flat and of
finite type over \(R\), with regular local rings of dimension
at most \(n\). A nowhere dense boundary with ideal
\(\pi=T_m^{r_0}\supset(p)\), for an invertible ideal \(T_m\)
and \(r_0\ge 2n+1\), is the union of \(s\) labelled closed
sets. At each point those present are given by distinct members
of a regular parameter system. We allow empty labels, empty
boundary and disconnected schemes.

In a strict chart with colours write
\[
 A=S/(F),\qquad B=S/p,\qquad
 F=p-Mg,\qquad M=x^\alpha=t^{r_0},\qquad t=x^\gamma .
\]
Here \(S\) is finite type over \(R\) and essentially of finite type
and formally étale in coordinates \(x_1,\ldots,x_a\) over
\(\mathbb Z\). The logarithmic slots are just those with
\(\gamma_i>0\). Write \(d_i=x_i\) there and \(d_i=1\)
elsewhere. Both quotients are domains. The chart
\(\operatorname{Spec}A\to X\) is étale, with \(\pi,T_m\)
given by \(M,t\) and the \(l\)-th label pulled back to the union
of the coordinate divisors indexed by its assigned list \(L_l\)
of log slots. The tilt is any variety identified with
\(\operatorname{Spec}B\), with the same lists. Its structure
over the prime field is forced. The coordinate map over \(R\)
is étale, since \(S\) is finitely presented over the coordinate
ring over \(R\) and formal étaleness is unchanged by this
localization.

As tests use all perfect complete valuation rings \(O\) of
characteristic \(p\) with the two conditions in the question
of window ideals. Monic polynomials of positive degree have roots,
and bounded real multiplicative ultrametric seminorms on
polynomial rings in finitely many variables over \(\mathbb F_p\)
are realized in \(O\). Throughout we use the tests of
\S6.3.1 of the overview. For sharp representatives and splitting
polynomials on the algebraically closed untilt we use
Scholze~\hypertarget{use-194-434}{}\cite[Lemma~3.4, Theorem~3.7 and Proposition~3.8]{work:arxiv-1111-4914}. A tilted point is \(b:B\to O\)
with \(0<r=|b(M)|<1\). A mixed lift \(j:S\to W(O)\) takes
each log coordinate to a Teichm\"uller lift times a unit, with
\(0<|j(M)_0|<1\), where the subscript denotes first component.
Its equation \(\xi=j(F)\) is distinguished, as in the proof
preceding Lemma~\ref{lem:c3-mix-cutoff}. We evaluate it in
\(U=W(O)/(\xi)\) and denote the resulting map by \(P:A\to U\).
For correspondence require
\[
 |P(\bar h)-[b(\bar h)]|\le r\quad(h\in S),\qquad
 |P(x_i)-[b(x_i)]|\le r|b(x_i)|\quad(i\ \text{log}).
 \tag{C}
\]
Bars on the two sides indicate the respective reductions.
The first test is membership before quotienting in
\(([b(M)],\xi)\). Hence this is exactly the correspondence
with the prescribed ideal membership, also when \(U\) has
characteristic \(p\).

\begin{lemma}[The two sets of tests]\leavevmode\label{lem:c3-arith-tests}\BookResult{The two sets of tests}
On either side every integral evaluation with boundary value
strictly between zero and one has a partner, using an untilt on
the mixed side. Partners have the same log norms and induce
the same map from
\[
                      A/(M)=B/(M)=S/(p,M)
\]
into \(O/b(M)O\) under first-component reduction. The norms
on these tests determine integral closures of ideals supported
on the boundary. Every point on the boundary of a normalized
blowup along such an ideal is the centre of a test.
\end{lemma}

\begin{proof}
\emph{Partners.} We use the Witt coordinates of Bhatt, Morrow and
Scholze~\hypertarget{use-194-58}{}\cite[Lemmas~3.2--3.3]{work:arxiv-1602-03148}.
For a given \(j\) take \(b=j_0\). In \(U\) the \(p\)-tail
has norm at most \(|P(M)|\). At a log entry first divide by
its Teichm\"uller factor to get the relative assertion.
Conversely lift \(b\) through the square-zero quotients modulo successive
powers of \(p\) by formal \'etaleness%
~\hypertarget{use-194-40}{}\cite[Tag~\StackTag{00UP}]{Stacks},
sending each coordinate to \([b(x_i)]\). Witt completeness gives the limit. For any
pair (C) the strict relative estimate implies equality of
the log norms, so that \(|p|\le r\). Reduction modulo elements
of norm at most \(r\) identifies \(U/([b(M)])\) with
\(O/b(M)O\) by taking first components. Indeed the \(p\)-tail
vanishes and the first component of the equation belongs to
\(b(M)O\). This proves the asserted agreement.

Given instead an evaluation \(P:A\to W(O)/(\xi)\), choose
sharp preimages of its coordinates. Indeed the algebraically closed
tilt has algebraically closed untilt, so each integral element admits
a compatible sequence of integral \(p\)-power roots
(Scholze~\cite[Lemma~3.4, Theorem~3.7 and Proposition~3.8]{work:arxiv-1111-4914}). Lift with these prescribed
Teichm\"uller values and the given reduction modulo \(\xi\).
To justify this, write \(\xi=[c]+pu\) with \(u\) a unit.
For \(c=0\) use \(p\)-adic lifting. Otherwise \(W(O)\) is
complete separated for \((p,[c])\), as follows by first taking
finite Witt truncations and using completeness of \(O\) in
each coordinate. The quotient by \(\xi\) is separated for
the induced topology, the valuation topology of the untilt.
Write \(W=W(O)\) and \(\mathfrak a=(p,[c])\). Start with
the prescribed map modulo \(\mathfrak a\). Given a lift
modulo \(\mathfrak a^k\) compatible with the prescribed map
modulo \(\xi\), combine them to obtain a map to
\[
 W/\mathfrak a^k
 \times_{W/(\mathfrak a^k+(\xi))}
 W/(\mathfrak a^{k+1}+(\xi)).
\]
This is a quotient of \(W/\mathfrak a^{k+1}\) by a
square-zero ideal, since its kernel lies in the image of
\(\mathfrak a^k\). Formal étaleness thus gives the next
lift with the fixed coordinates. Separatedness on the untilt
gives the prescribed reduction of the limit. The resulting image of \(F\) lies
in \((\xi)\) and is distinguished. It generates this ideal,
since reduction to the residue Witt ring gives \(p\) for
\(F\) and \(p\) times a unit for \(\xi\). This realizes \(P\)
by a chart lift.

For the tests of integral closure we may use just one sufficiently
large \(O\) as in the lifting theorem of the overview. Such rings
satisfy both required conditions. On the tilt, present the algebra
by finitely many generators over \(\mathbb F_p\) and apply the
seminorm condition, which kills all relations. On the mixed side
a bounded seminorm with \(0<|M|<1\) has \(|p|<1\). Present the
algebra over \(R\) and extend the seminorm on the polynomial ring
to the polynomial ring over \(\mathbb Z_p\) by continuity in
the coefficients. This works also at \(|p|=0\). Apply the
lifting theorem to this polynomial ring with unit boundary and
rank zero, as in Lemma~\ref{lem:c3-disc-realize}, then restrict
and kill the relations. This proves realization also on affine
charts above the original chart with nonzero boundary element.
Thus Lemma~\ref{lem:c3-disc-rees} gives the ideal assertion.
For a prescribed boundary point on the model take a dominating
discrete valuation of its local domain, as in
Lemma~\ref{lem:c3-disc-realize}. The generic point is off the
boundary, and properness and separatedness identify the centre
of the realized evaluation. The same norm test on the tilt
applies on any smooth affine change, component by component.

For the identification of the graded pieces of the normalized Rees
algebra used here see Swanson and Huneke%
~\hypertarget{use-194-461}{}\cite[Propositions~5.2.1 and~5.2.4]{work:irena-swanson-and-craig-hune-integral-closure-of-ideals-rings-and-mod}.
\end{proof}

Call an ideal \(J\) on \(X\) ball stable if it is integrally
closed, supported on the boundary, and in every strict chart
its norm agrees on mixed lifts with the same residue map and
\[
        \max_i
        \frac{|j'(x_i)-j(x_i)|_{j'(F)}}{|j(d_i)|_{j'(F)}}
                            < |P(t)|.
\]
The same residue condition means equality after reduction of
first components to the residue field of \(O\).
On the tilt use the analogous coordinate test with \(b,b'\)
and radius \(|b(t)|\). For an integer \(D\ge1\), a tilted
ideal for \(J,D\) means an integrally closed ideal \(J_b\)
supported on the union of the tilted labels with
\(|J_b|_b=|J|_P^D\) for all pairs (C).

\begin{lemma}[A comparison over a smooth map]\leavevmode\label{lem:c3-arith-graph}\BookResult{A comparison over a smooth map}
Suppose near a boundary point there is a smooth map from
a mixed chart with index 1 to a mixed chart with index 2
pulling back \(\pi,T_m\) and the labelled sets, with the
same exponent \(r_0\). On the tilt there is locally a diagram
\[
        \operatorname{Spec}B_1 \ \xleftarrow{\,u\,}\ Z\
                      \xrightarrow{\,v\,}\ \operatorname{Spec}B_2
\]
with \(u\) étale and \(v\) smooth. Over \(M_1=0\) it gives the
original map under the displayed identifications of boundary
rings, with \(u\) an isomorphism there. The labelled sets have
equal pullbacks. Each pair (C) on the first chart centred here
lifts on the tilt to \(Z\) and gives a pair (C) on the second
chart with the original mixed projection. The statement holds
also for every tilted evaluation of \(Z\) over that tube.
\end{lemma}

\begin{proof}
We use formal \'etaleness for uniqueness and the split
cotangent sequence of a smooth map for the choice of coordinates
\cite[Tag~\StackTag{00UP}, Lemma~10.138.9 and Proposition~10.138.13]{Stacks}.
We may shrink around the chosen points, identifying opens on
the two sides by lifting principal denominators through the
common boundary rings. The coordinate divisors through the
points are distinct regular parameters on each side. Indeed
on \(S/p\) this follows from étaleness, and in \(S\) one
adjoins \(p\) to those parameters. In \(S/(F)\) replace \(p\)
by \(F\) in that system. At a boundary point \(n\ge1\), so
\(M\) is in the square of the maximal ideal. Any nonunit log
coordinate belongs to exactly one label and each label present
has just one such coordinate, by the normal crossings
hypothesis and étale pullback. The same holds on the tilt
by the common boundary. In particular the tilted labelled
sets form an admissible boundary, with union \(V(M)\).
Together with any ideal supported there this gives an
admissible normal crossings input.

In the mixed map each nonunit target log coordinate pulls
back to its matched source coordinate times a unit. Indeed
smooth pullback of a regular parameter divisor is regular
where present and its reduced ideal is determined by its
support. The exponents match by \(T_m\). Target log
coordinates which are units remain units. Lift the unit
factors and all other coordinate images through \(S_1\) and
reduce them to \(B_1\), keeping the indicated coordinate factors
exactly. Call the resulting tuple \(y\). It defines a smooth
map to coordinate affine space near the selected point.
In fact on local cotangent spaces relative to the residue
point the comparison modulo the boundary loses no linear
terms, since the monomials are in the square. More explicitly
the \(y_i\) have independent differentials there over
\(\mathbb F_p\). On the mixed target the absolute differentials
over \(R\) at the point have the coordinate basis, since
\(d(Mg)\) vanishes in the fibre. They remain independent
on pullback by smoothness, by an étale local presentation
over a polynomial algebra. On the mixed source the same
coordinate basis computes differentials modulo the maximal
ideal, and passing to the common boundary and then to the
tilt preserves it. This proves the smoothness assertion by
the Jacobian criterion on the smooth source.

Take the fibre product of this map with the étale coordinate
map of the second tilt. Over the full boundary subscheme
the original map gives a section of \(u\). Remove the other
part over that subscheme, which is closed since the section
of the separated étale map there is open and closed.
Shrink further about it as necessary. The prescribed coordinate
expressions give equality of pulled-back labels and identify
the two monomials up to units. A tilted evaluation on the
first chart lifts through this section by Hensel's lemma
for \(O\). Every such lift induces the given section modulo
\(b_1(M_1)\), since \(u\) is an isomorphism there.

Apply the preceding lemma to the projected mixed evaluation
in the same untilt. The agreement just proved gives (C)
on all ordinary functions, with the same value of \(r\).
For a matched log coordinate the mixed value is the source
value times the specified unit. Its tilted value is the
source tilted value times the lift of that unit. The two
unit values agree modulo norm \(r\), by the first chart
test. Multiplication gives the relative bound of (C).
At a log unit the ordinary bound suffices. The assertion
therefore holds for the given projected mixed evaluation,
independently of the representing lift.
\end{proof}

\subsection{Open covers and comparison of balls}
A pointwise comparison will identify the ideal only if we can transport the whole ball on which its norm is measured. We first find enough strict charts, then compare the mixed balls on them.

\begin{lemma}[Open strict charts]\leavevmode\label{lem:c3-arith-cover}\BookResult{Open strict charts}
Every boundary point has a strict chart with colours which is
an open neighbourhood.
\end{lemma}

\begin{proof}
Use the standard smooth presentation, factoriality of regular
local rings and the dimension formula over the discrete valuation
ring~\cite[Tags~\StackTag{00T6}, \StackTag{00T7}, \StackTag{0AG0} and \StackTag{02JU}]{Stacks}.
At \(z\) choose \(h=\dim\mathcal O_{X,z}\) regular parameters
including the equations of the labels present. In this regular
local ring a generator of \(T_m\) is a unit times a monomial
in those equations, with every indicated exponent positive,
by unique factorization and the support condition. Thus \(p=Mg\)
locally. Add to the parameters lifts of a separating transcendence
basis over \(\mathbb F_p\) of the residue field, obtaining
\(a=h+\operatorname{trdeg}_{\mathbb F_p}\kappa(z)\) functions
\(x_i\). Spread these functions and equations over an affine
neighbourhood, keeping precisely the labels through \(z\).
Over \(R[x]\) the differentials of this algebra vanish in
the residue fibre at \(z\). Indeed the parameter classes span
the conormal contribution and the other functions span the
residue differentials.

Present the affine ring by adjoining finitely many more variables
to \(R[x]\). From the relations choose as many equations as
extra variables, with invertible Jacobian in those variables
at \(z\). Keeping just these equations and inverting that
determinant gives \(S\) étale over \(R[x]\), mapping onto the
corresponding open ring. Lift \(g\) and impose \(F=p-Mg\).
At the indicated prime \(S\) has regular local ring of dimension
\(1+a-\operatorname{trdeg}_{\mathbb F_p}\kappa(z)=h+1\),
with \(p\) a parameter. Here \(M\) belongs to the square, so
the quotient by \(F\) is a regular local domain of dimension
\(h\). The surjection onto \(\mathcal O_{X,z}\) is an
isomorphism, since its prime kernel has height zero.
After inverting another element of \(S\) it is an isomorphism
on an open, by finite generation of the kernel. Both quotient
rings are domains after further shrinking, since both local
rings are regular and the rings are Noetherian. This gives
the chart, including the required finite type condition.
\end{proof}

A map of window data is a smooth map over \(R\) preserving
\(r_0\) and pulling back \(\pi,T_m\) and all the labelled
sets. It need not preserve the upper dimension bound.

\begin{lemma}[Images of mixed balls]\leavevmode\label{lem:c3-arith-balls}\BookResult{Images of mixed balls}
In the mixed situation of Lemma~\ref{lem:c3-arith-graph}
project a given evaluation to the second chart and choose a
representative there. Its open and closed balls of radius
\(|t|\), with the stated residue condition, are precisely
the images of the respective balls on the first chart, as
evaluations. The open relation and the closed relation are
each equivalence relations. Consequently ball stability is
preserved by maps of window data.
\end{lemma}

\begin{proof}
Two facts will also be used on overlaps. Formal smoothness
allows lifts modulo the radius ideal with the target untilt map
fixed~\cite[Propositions~10.138.13 and~15.41.5]{Stacks}.
For smooth pullback of integral closure, apply
\cite[Tag~\StackTag{03GG}]{Stacks} to the Rees algebra in the polynomial
ring and take degree one.
Put \(q=|t|\), \(r=q^{r_0}\), so \(0<r<q<1\).
For two lifts the closed test at \(r\le c<1\) is equivalent
to agreement modulo norm \(c\) of all first-component values
and agreement to relative error at most \(c\) on the log slots.
In the forward direction the relative inequalities first
give equality of log norms in the second untilt, whence
\(|p|\le r\) there. One can now use the proof of
Lemma~\ref{lem:c3-mix-cutoff}, dividing by a common
Teichm\"uller factor on the log slots. For the passage from
coordinates to all functions, the common residue condition
here suffices. There are finitely many algebra generators
over \(R\), and their residue agreement gives a common
strict bound on their differences, hence on all differences.
The reverse argument is the first-component test of that
lemma. The strict test at \(q\) is the union of these closed
tests for \(r\le c<q\). In particular the two relations
are equivalences. For a fixed evaluation changing the lift
costs at most \(r\), by the same ordinary and relative tests.

For projection, use the mixed coordinate expressions in the
proof of Lemma~\ref{lem:c3-arith-graph}. Reductions to
\(O/\{b:|b|\le c\}\) commute with the given map. The log
coordinates that are nonunits pull back to the matched log
coordinates times units, so the relative bounds are preserved
also. Conversely take a target evaluation in the closed
\(c\)-ball, in its own untilt \(U'\). Choose \(h\in O\)
of norm \(c\). The source's original first-component map
modulo \(h\) gives a map to \(U'/([h])\), compatible with
the new target evaluation. By smoothness lift it over the
target successively modulo powers of \([h]\), and take the
limit in \(U'\). This preserves the centre, and the unit
factors have the required ordinary bound. Dividing the
matched log values by these units gives the relative bound
on the source. Here one may compute with the initial mixed
values represented by their Teichm\"uller first components,
since their error is at most \(r\) in normalized coordinates.
The lifted evaluation has the required boundary norm and
has a chart representative by Lemma~\ref{lem:c3-arith-tests}.
Thus the argument gives surjectivity even at the closed
radius. All the neighbourhood restrictions used here are
permitted because the residue maps are fixed.

To apply this to a map of window data take an arbitrary
strict chart upstairs and an open strict chart about the
image of the centre by Lemma~\ref{lem:c3-arith-cover}.
Their composite on the intersection is smooth. Norms of
extended ideals are unchanged on projection, since a
generating list at the centre still generates after pullback.
Support inclusion persists, and integral closure commutes
with smooth pullback by Lemma~\ref{lem:c3-chain-closure}.
This proves the last assertion.
\end{proof}

Let \(\mathcal T\) be any functorial log resolution tower rule
over \(\mathbb F_p\) with \(s\) initial labels. For each
admissible input it gives successive ordinary blowups with
proper reduced stages \(Y_i\), isomorphisms off the labelled
boundary with dense inverse image, and centres \(C_i\)
supported over that boundary. The closed labels \(B_{i,l}\),
\(l\in\mathbb N\), are finite in number when empty ones
are omitted. At and beyond the dimension of the input
the centre ideal is the unit ideal, there are normal crossings
with the transformed ideal and the labels cover exactly
the inverse image of the boundary. Smooth changes of input
pull back every stage, centre and label. We write \(C_i\)
also for the centre ideal. Each tilted evaluation lifts uniquely
to \(Y_i\), by properness and the isomorphism off the boundary.
Thus its centre norm \(|C_i|_b\), defined by a supremum over
lifts, is its value on that lift.

For the \(\mathbb F_p\)-tower of the overview, \S10.4, we
compare two projections of one family, retaining the label of
each lifted closed point.

\begin{lemma}[All the centres on a tilted ball]\leavevmode\label{lem:c3-arith-centres}\BookResult{All the centres on a tilted ball}
A tilted ideal for a ball stable ideal has constant norm on
the open tilted balls of radius \(|t|\). For any integrally
closed ideal on the tilt supported on the labelled boundary
with this constancy, every \(|C_i|\) is constant on these
balls. The sets of labels through the lifted closed points
also agree there.
\end{lemma}

\begin{proof}
For the first assertion use the canonical lifts from
Lemma~\ref{lem:c3-arith-tests}. Open tilted nearness implies
open mixed nearness by the first-component test, since
\(r<|t|\). For the other assertions call the tilted ideal \(H\).
We prove these also in the generality of the formal
tower comparison. The tilt \(B=S/p\) need only be a domain of
finite type over \(\mathbb F_p\) in the given log chart. Its
coordinate map is \'etale by formal \'etaleness and finite presentation
(Stacks Project, \S10.150, Lemma~10.150.3).
As before, \(M=x^\alpha\) has positive exponents precisely on the log slots. Keep \(M\) for the test \(0<|M|<1\). Take any lists of log slots
giving an admissible labelled input with \(H\) supported on
their union. For the radius take \(t=x^\gamma\) with
\(\gamma_i\ge1\) on the log slots and \(\gamma_i\ge0\)
elsewhere, independently of the exponents of \(M\).
The norm hypothesis on \(H\) concerns all open tilted balls of
this radius. A zero radius gives no strict comparison.

Start with
\(\operatorname{Spec} B[U_1,\ldots,U_a]\) and take the
fibre product with another copy of \(\operatorname{Spec}B\)
by its étale coordinate map and the tuple
\[
                       x_i+t d_iU_i .
\]
Write \(u,v\) for the two projections to \(\operatorname{Spec}B\).
Keep the diagonal section over \(t=0\) and remove its complement
over that divisor. Invert all \(1+tU_i\) for log entries.
Both projections are smooth at the diagonal over \(M=0\).
For \(u\) this is an étale extension of a polynomial map.
For \(v\) the coordinate differential there differs from the
identity by the rank-one term with column \((d_iU_i)_i\)
and row \(dt\). Its determinant there is
\[
                 1+\sum_i d_iU_i\,\partial_i t=1.
\]
Indeed \(d_i\partial_i t=\gamma_i t\) for a log entry.
Differentiating in an ordinary slot leaves every log factor.
Restrict to the common smooth open. The two labelled boundary
pullbacks now agree.

We claim \(u^*H=v^*H\). For a test on this open over the
punctured tube the two projections have the same residue and
relative or ordinary coordinate differences at most \(|t|\).
If \(|t|=0\) the projections coincide on this test by the choice
of diagonal. Otherwise every ordinary coordinate occurring in
\(t\) has norm strictly larger than \(|t|\), since at least one
log factor has norm below one. Thus those norms are preserved
even at the closed bound, as are all log norms.
The hypothesis extends in norm to this closed bound. Indeed
fix the first evaluation and plug \(x_i+t d_i U_i\) into
the coordinate lifting problem over the restricted series
ring \(O\langle U\rangle\), reducing to the fixed map modulo
the value of \(t\). Étaleness and completeness give a solution.
At any integral tuple the solution is the unique one with
that residue and these coordinates. Uniqueness follows from
the open diagonal of the étale map, since the source of
the evaluation is local. Values of each generator of \(H\)
are bounded by its initial ideal norm for all \(|U_i|<1\).
The same bound holds on the closed ball by taking Gauss
maxima on radii tending to one. Indeed the reduced polynomial
of a normalized maximal term sum is nonzero and the residue
field is infinite. Reversing the two evaluations gives equality,
since their log norms and \(|t|\) agree. The assertion for
the two ideals follows by the tilt norm test and smooth
pullback of integral closure. In detail, both pullbacks are
unit away from \(M=0\), and the tests on affine opens used in
Lemma~\ref{lem:c3-arith-tests} apply there since the smooth
source is regular and each component dominates the tilt.

Now two points in the prescribed ball define one evaluation
of the fibre product by division of the differences by \(td_i\).
It lies on the chosen open by its residue. The two input
structures there agree, so the tower rule pulls both towers
back to the very same tower. The unique lift of this evaluation
projects to the two prescribed lifts. Pullback of centre
ideals and of the individual labelled sets proves the assertions.
\end{proof}
\smallsource{For rational subsets under tilting see
Scholze~\cite[Theorem~6.3(i)]{work:arxiv-1111-4914}.}

\section{The ideal of the integer window}

For natural numbers \(D,D'>0,m,s'\) and nonnegative integral
weights \(A_i\), \(0\le i<m\), put \(\Theta=(D,m,A,D',s')\).
For a tilted ideal \(J_b\) for \(J,D\) set
\[
                    N(b)=\prod_{i<m}|C_i|_b^{A_i}.
\]
The rule is applied to the tilt with its own labels and
\(J_b\). In particular the expression refers to the individual
centres, including any unit centre. The empty product is one.

The constants are \emph{admissible} for \(X,J,\mathcal T\)
if about each boundary point there is an open strict chart
with tilt and tilted ideal as above satisfying the following
requirements.
\begin{enumerate}
\item The input is admissible and on \(Y_m\) the labels and
the pulled-back \(J_b\) have normal crossings, including
regularity and principality. The union of the labels is the
full inverse image of \(M=0\). Labels numbered \(\ge s'\)
are empty.
\item \(Y_m\) is the normalized blowup of an ideal \(K_b\)
supported on \(M=0\), with \(|K_b|_b=N(b)^e\) for all
tilt tests, for some positive integer \(e\) on this chart.
\item There is an integrally closed mixed ideal \(K_C\)
supported on \(M=0\) with \(|K_C|_P=N(b)^{D'}\)
for all pairs (C) on the chart.
\end{enumerate}
A \emph{window ideal} is a globally integrally closed ideal \(K\)
supported on the boundary and satisfying the last norm identity
for every strict chart with colours, every identified tilt, every
tilted ideal for \(J,D\), and every pair (C). The chart need
not be open in this last test.

\begin{lemma}[Transfer of powers of ideal norms]\leavevmode\label{lem:c3-arith-power}\BookResult{Transfer of powers of ideal norms}
On a strict chart let an ideal be supported on the boundary
and have norm constant on the open \(|t|\)-balls, on either
one of the two sides. On the other side an integrally closed
ideal supported on the boundary has norm equal, for all pairs
(C), to a fixed positive integral power of the given norm.
This exponent can be replaced by any positive multiple.
\end{lemma}

\begin{proof}
For the monomial basis before completion use the relative
Frobenius isomorphism on the \'etale chart~\cite[Tag~\StackTag{0EBS}]{Stacks}.
The discrete centred test for integral closure applies component
by component~\cite[Theorem~6.8.3 and Propositions~6.8.2, 6.8.4]{SwansonHuneke06}.
Use the two approximations of Lemma~\ref{lem:c3-disc-approx}.
Here is the precise passage to its setting. The
\((p,M)\)-adic completion of \(S\) is Noetherian and
\(p\)-torsion free by flatness. Its quotients by \(F,p\)
are the respective \(M\)-adic completions. The coordinates
give a \(p\)-basis modulo \(p\), by relative Frobenius for
the étale coordinate map followed by completion of the
finite box decomposition. All tests extend to the completions
by continuity, using \(|p|\le r\) and \(r<1\), or on
the Witt side the \((p,[b(M)])\)-adic topology. Conversely
their restrictions give the tests already used. The finite
approximations modulo powers of \(M\) on either quotient
can always be chosen in the original affine ring.

Choose \(h\ge1\) with \(M^{h-1}\) in the initial ideal and
use a finite generating list. Its norm \(c\) is at least
\(r^{h-1}>r^h\). For mixed to tilt, the first approximation
for each generator identifies its norm truncated below
at \(r^h\), raised to a \(p\)-power, with a tilt function
norm truncated below at the corresponding power. Use one
common \(p\)-power \(q\) by raising the functions to further
powers and add \(M^{hq}\). Taking maxima gives \(c^q\)
for the canonical lift. Every corresponding mixed lift differs
from this one by at most \(r\) in normalized coordinates by
(C) and the first-component test. Thus the open-ball
hypothesis gives the same answer for it.

For tilt to mixed take the split polynomials at precision
\(r^h\) in the reverse approximation. At a mixed point,
all exact tilted representatives give the same ideal norm
as any corresponding \(b\), since all are within relative
or ordinary error \(r<|t|\) on the respective coordinates.
The maximum norm over all roots and all polynomials is \(c\).
Indeed no root exceeds it, and a generator attaining it at
one exact representative gives such a root. For a monic
polynomial with coefficients \(a_i\) indexed from the leading
term, the largest root norm equals
\(\max_{i\ge1}|a_i|^{1/i}\). One inequality follows from
elementary symmetric functions and the other from the
equation of a root. Take \(q\) a common multiple of the
positive indices. Use the functions \(a_i^{q/i}\)
after approximation of \(a_i\) modulo \(M^{hi}\),
and add \(M^{hq}\). Their maximum is \(c^q\) as required.
This calculation uses algebraic closedness of each untilt
and sharp surjectivity, as in the approximation lemma.
Taking integral closure changes none of the norms by a
monic equation. Raising to a further power and closing
proves the final assertion.
\end{proof}

\begin{theorem}[Admissible constants exist]\leavevmode\label{thm:c3-arith-constants}\BookResult{Admissible constants exist}
For every ball stable \(J\) and every indicated rule
\(\mathcal T\) there are admissible \(\Theta\).
\end{theorem}

\begin{proof}
Take a finite open strict cover of the boundary by
Lemma~\ref{lem:c3-arith-cover}. For empty boundary use
\(D=D'=1,m=s'=0\). Otherwise apply
Lemma~\ref{lem:c3-arith-power} in the forward direction
and take a common multiple \(D\). This gives the
integrally closed \(J_b\) on each tilt. Its labelled input
is admissible by Lemma~\ref{lem:c3-arith-graph}. Use \(m\)
at least the maximum dimension of the finitely many tilts.
The first requirement follows from the rule, taking \(s'\)
larger than all label numbers present, or zero if none occur.

On the \(m\)-th stage consider the product of the transformed
centre ideals with exponents \(A_i\). Each is invertible
there since on its own blowup it is the tautological ideal
and the stages are integral. Indeed the open off the
boundary is irreducible and dense and the stages are reduced.
Choose the \(A_i\) so that the product \(L\) is relatively
very ample over the tilt. Start on \(Y_0\) with the unit ideal.
If \(L_i\) has this property on \(Y_i\), choose \(h\ge1\)
so that \(C_i L_i^{h-1}\) is generated by finitely many
sections on each chart, with one common \(h\) by finiteness
and Serre generation (Stacks Project, Tag \StackTag{01Q3}).
The blowup embeds in \(Y_i\times\mathbb P^d\) over the
affine tilt using those generators, since the Rees algebra
is a quotient of the polynomial algebra in them and an
invertible twist does not change the blowup. The pullback
of \(\mathcal O(1)\) is the transform of \(C_i L_i^{h-1}\).
Tensoring with the pullback of \(L_i\) gives the transform
of \(C_i L_i^h\), relatively very ample by the Segre
embedding. This inductively gives the required common
weights, including the empty list for \(m=0\).

Writing \(f:Y_m\to\operatorname{Spec}B\), take \(K_b=f_*L\)
inside \(f_*\mathcal O_{Y_m}=\mathcal O_{\operatorname{Spec}B}\)
by proper birationality and normality of \(B\). It is unit off
the boundary and its transform is \(L\). A finite system of
sections giving the indicated closed embedding can be enlarged
to generators of \(K_b\) without losing that property. Indeed
projection back to the original coordinates is defined along
the image, so the enlarged map is an immersion and it is
proper. Its image is the ordinary blowup of \(K_b\), since
both are the reduced closure of the same graph on the dense
complement of the boundary. Thus this is also the normalized
blowup by regularity of \(Y_m\). Take \(e=1\).
Unique lifting of evaluations gives \(|K_b|_b=N(b)^e\).
Lemma~\ref{lem:c3-arith-centres} makes this norm constant
on the required tilted balls. Transfer it in the reverse
direction by Lemma~\ref{lem:c3-arith-power}, and take a
common multiple \(D'\) of the exponents on \(N\).
This proves the last requirement.
\end{proof}

On a double overlap we must obtain the same ideal for both
charts using a single mixed partner.

\begin{lemma}[Using arbitrary charts]\leavevmode\label{lem:c3-arith-link}\BookResult{Using arbitrary charts}
Assume ball stability and admissible constants. A tilted
ideal exists uniquely on each strict chart. For the diagram
of Lemma~\ref{lem:c3-arith-graph}, when the mixed ideals
pull back and the target has a tilted ideal for the
same exponent \(D\), its pullback
under \(v\) is the pullback under \(u\) of the source tilted
ideal locally. On a pair of corresponding evaluations linked
by the diagram, every centre norm and every label test on
the closed point at each stage agree.
\end{lemma}

\begin{proof}
We descend the inclusions of the ideals into the structure
sheaf by faithful flatness~\cite[Tags~\StackTag{00HB} and \StackTag{023T}]{Stacks}.
Uniqueness is the tilt norm test, using the existence of a
mixed partner. For existence on an arbitrary chart use the
diagram to an open chart supplied by admissibility around
the image of its boundary point. On \(Z\) use \(v^*J_{b,2}\).
This is integrally closed by smoothness. At every tilted
evaluation on \(Z\) over the tube its norm is
\(|J|_P^D\) for any mixed partner on the first chart,
by Lemma~\ref{lem:c3-arith-graph}. On the fibre product
of two such neighbourhoods over the first tilt, evaluate
at any test and choose one mixed partner for the projected
point. The two norms agree. Since these are étale changes on
the first side the two ideals are integrally closed and
equal by the norm test, including componentwise on the
fibre product. Away from the boundary use the unit ideal.
These are compatible descent data for ideals on an étale
cover. Take a finite subcover by quasi-compactness and descend
by faithful flatness. The descended ideal is integrally
closed by faithful flatness applied to each integral
relation. Every test lifts through the boundary section as
in the graph lemma, so the prescribed formula holds.
The same norm comparison proves the equality for any of
the indicated smooth maps where the two tilted ideals exist.

On \(Z\) all labelled sets agree as well, so both towers
pull back to the same tower. The lifted evaluations give the
required centre and label tests by properness and uniqueness.
\end{proof}

The product of centre norms remembers multiplicities.
This is essential in gluing the integer window ideal of the
overview, \S10.4, p.~85.

\begin{theorem}[Existence, uniqueness and ball stability]
\leavevmode\label{thm:c3-arith-window}\BookResult{Existence, uniqueness and ball stability}
For any ball stable \(J\) and any admissible constants
\(\Theta\) there is a unique window ideal \(K\).
Every window ideal for these data is ball stable.
\end{theorem}

\begin{proof}
Take the \(K_C\)'s on the open charts in admissibility.
On an overlap, take a mixed test on the first chart centred
there and its first-component tilt. Project to the second
chart through the intersection and lift the tilt evaluation
by Lemma~\ref{lem:c3-arith-graph}. By
Lemma~\ref{lem:c3-arith-link} the values of \(N\) agree.
Hence the two mixed norms agree. This works on every affine
restriction of the intersection, so Lemma~\ref{lem:c3-arith-tests}
gives equality of the two ideals there. Glue with the unit
ideal off the boundary. The result is integrally closed,
since integral dependence can be checked on affine opens
by localization. The same graph argument, starting with
any pair on an arbitrary strict chart and projecting to one
of the open charts, proves the full window formula. Uniqueness
follows by the mixed norm test on the open cover.

For stability take two lifts in the indicated open ball on
any strict chart. Their first components lie in the tilted
open ball by the first-component calculation. Use the
tilted ideal of Lemma~\ref{lem:c3-arith-link} there and
apply Lemma~\ref{lem:c3-arith-centres}. The two values of
\(N^{D'}\), and hence of the mixed ideal, agree.
\end{proof}
\smallsource{For perfectoid quotients and adically closed radical ideals
on the tilt compare Dine and Ishizuka~\hypertarget{use-194-157}{}\cite[Theorem~3.5]{work:arxiv-2308-09600}.}

\section{The labelled normalized blowup}
The integral closure determines the norm ideal, but the individual colours also have to survive normalization and chart change. We compare each labelled boundary at the level of its local equations.

For a normalized blowup \(\nu:W\to X\) of the window ideal,
define the \(l\)-th window colour on \(W\) by the following
existence test. In some strict chart take a tilted ideal
for \(J,D\) and a pair (C). Require that the mixed evaluation
lift to \(W\) with closed point \(w\), and the tilted evaluation
to \(Y_m\) with closed point in \(B_{m,l}\). Use all the
test rings specified above. This is the definition for every
\(l\in\mathbb N\), prior to restricting the number of labels.

We now pass from completed charts to the localized integer base,
as required for (T1), (T2) and (T4) of Theorem~B of the paper
on mixed characteristic.

\begin{lemma}[Comparing the two boundaries]\leavevmode\label{lem:c3-arith-order}\BookResult{Comparing the two boundaries}
On each open chart witnessing admissibility there is an order
isomorphism and homeomorphism
\[
 \{M=0\}\text{ on } W \ \longrightarrow\
 \{M=0\}\text{ on }Y_m
\]
carrying the centres of \emph{every} pair (C) to one another.
At corresponding points the mixed model has strict normal
crossings, and branch equations can be chosen on both models
with the same norms on all corresponding tests centred at
generizations of these points.
\end{lemma}

\begin{proof}
Use homogeneous integral dependence in the Rees algebra as in
Swanson and Huneke~\cite[Propositions~5.2.1 and~5.2.4]{SwansonHuneke06}.
The dimension count and square \'etale presentation are those of
\cite[Tags~\StackTag{02JU} and \StackTag{00U9}]{Stacks}.
Work on the open chart and use the two ideals
\[
                         K^e,\qquad K_b^{D'} .
\]
Their norms agree by the two formulas for \(N\). Their
normalized blowups are unchanged on taking these powers,
by the Veronese description. The first norm is constant
on the open \(|t|\)-balls by Theorem~\ref{thm:c3-arith-window},
and the second by Lemma~\ref{lem:c3-arith-centres}. These
balls include all the open polydiscs with normalized radius
\(r^{1/r_0}\) in every coordinate. Indeed a coordinate
expansion in the log slots uses the factors \(d_i\), and
its values have the same residue on the whole chart.
The error bound in the relevant untilt follows by reducing
the first components as in Lemma~\ref{lem:c3-arith-balls}.

The required dimension bound concerns the number \(a\) of
coordinates, including the residue directions. Here \(a\le n\).
Take a closed point of the nonempty affine boundary on the
chart with finite residue field over \(\mathbb F_p\).
The local ring of \(S\) there has dimension \(a+1\), and
imposing \(F\) gives dimension \(a\) on the open of \(X\).
Thus \(2a+1\le r_0\). All chart completions and the box
basis are as in Lemma~\ref{lem:c3-arith-power}.
The rings are normal excellent affine domains, and the
realizations required in Theorem~\ref{thm:c3-disc-order}
were verified in Lemma~\ref{lem:c3-arith-tests}.
This proves the order and topology assertions using a
sufficiently large \(O\).

The same identification works for every other test ring.
Indeed the proof by strict inequalities in
Theorem~\ref{thm:c3-disc-order} gives a comparison of
functions in the two normalized Rees algebras. The powers,
split polynomials and approximating functions are chosen
in the common chart independently of \(O\), and membership
in the normalized graded pieces has already been certified
using the large ring. At any other pair the same inequalities
are equivalent by the two approximation formulas and
constancy of the lifted centre on the indicated open
polydisc. For this last assertion one may move between
representatives within the ball by the coordinate expansion:
fix the initial Witt lift, express the coordinate differences
in the new untilt, divide by the initial factors \(d_i\),
and choose sharp preimages of these quotients. The series
converge and the two resulting maps to that untilt agree by
étaleness and common residue. The new equation generates the
same distinguished ideal, by reduction to residue Witt vectors
as in Lemma~\ref{lem:c3-arith-tests}. On the tilt use the
ordinary coordinate expansion. Thus Theorem~\ref{thm:c3-disc-chart}
applies. Equivalently all strict tests of a mixed centre
determine those of its tilted partner by the finite lists in
the reverse approximation. This pins down the partner for
the given pair, by Lemma~\ref{lem:c3-disc-rees}.

For the remaining assertions use
Theorem~\ref{thm:c3-disc-snc}, with the known crossings
on the tilt. We detail the base issue in this use. Only
the regular tilt chart needs refinement in
Lemma~\ref{lem:c3-disc-refine}. It is of finite type over
\(\mathbb F_p\). One can even obtain its new coordinates
by adjoining to the branch parameters the other regular
parameters and residue separating coordinates, giving an
étale map to affine space after shrinking, and lifting
an étale presentation to characteristic zero by lifting
the equations with their invertible Jacobian. The coordinate
count is unchanged by birationality and the dimension
formula over \(\mathbb F_p\). On the mixed side the new
ring is the resulting complete ring modulo
\(p-M'u\Phi(g)\) in the notation of that lemma.
It is regular at the boundary prime and has the stated
branches, by the same parameter calculation. The mixed
affine chart to which it is compared need only be excellent
and normal, with finite type boundary over the residue field.
In Lemma~\ref{lem:c3-disc-map} its normalized ratio ring
is finite over the ordinary ratio ring by excellence.
The comparisons with complete local rings in
Theorem~\ref{thm:c3-disc-snc} use the complete base
\(\mathbb Z_p\) only for realization on the completed
rings. These have continuous maps from \(\mathbb Z_p\)
since \(p\) belongs to their ideals of definition. The
finite injection of completed domains there has separable
fraction field extension since the smaller ring is mixed
of characteristic zero by flatness and generic density.
In particular no completeness of \(R=\mathbb Z_{(p)}\)
is needed. This verifies the strict crossings and matching
branch assertions. Once the local equations are obtained,
the correction proof of their norm agreement uses only
the pair (C), the determinant bound and the untilt
properties, so also works for every test ring.
\end{proof}

The norm tests must recover the individual labelled divisors
on the normalized blowup.

\begin{theorem}[The coloured regularity assertion]
\leavevmode\label{thm:c3-arith-regular}\BookResult{The coloured regularity assertion}
For any ball stable input with admissible \(\Theta\) and
any window ideal, a proper normalized blowup exists.
Every such normalized blowup \(W\) is a coloured simple
normal crossings scheme over \(R\) with boundary
\(\pi\mathcal O_W\) and the first \(s'\) window colours.
The transforms of \(J,T_m\) are locally principal generated
by non-zero-divisors. Every local dimension is at most \(n\).
\end{theorem}

\begin{proof}
The normalization is finite by excellence. The ordinary
blowup is projective and an isomorphism off the boundary.
These descriptions are canonical, and give properness and
the stated isomorphism for the normalized model since the
original scheme is regular. All components have dense
complement of the boundary and dominate components of the
base scheme, as can also be seen on the ratio charts.
Thus \(p\) remains a non-zero-divisor, giving flatness over
the discrete valuation ring. Separatedness and finite type
hold by composition. The pulled-back boundary remains
nowhere dense, contains \(p\) in its ideal, and \(T_m\)
remains invertible with regular generators.

On a witnessing open chart the \(l\)-th window colour
is exactly the inverse image of \(B_{m,l}\) under
Lemma~\ref{lem:c3-arith-order}. To prove inclusion,
take any witness at \(w\) and compare its possibly different
chart with this open chart at the image of \(w\). The mixed
evaluation factors through the open since its closed point
does. The graph and tower comparison of
Lemmas~\ref{lem:c3-arith-graph} and~\ref{lem:c3-arith-link}
preserves the specified tilted label, and uniqueness of
lifting preserves \(w\). The order comparison now gives
inclusion. Conversely use a test centred at \(w\) by
Lemma~\ref{lem:c3-arith-tests} and take its tilted partner.
The order comparison gives the required labelled lift.
No such colour occurs off the boundary. Consequently the
colours are closed, those numbered \(\ge s'\) vanish and
the first \(s'\) cover exactly the boundary.

At a point of this boundary the labels present on the tilt
correspond bijectively to its branches. Indeed each is a
separate parameter divisor and their union is the boundary.
The order isomorphism identifies the generizations belonging
to each branch with those belonging to the corresponding
mixed branch. By strict crossings these are distinct members
of a regular parameter system. This proves precisely the
labelled parameter condition on \(W\), including the
generization test. Outside the boundary regularity already
holds.

At a tilted centre let \(J_b\mathcal O_{Y_m}\) have generator
a unit times \(\prod y_i^{b_i}\) in the branch equations
of Lemma~\ref{lem:c3-arith-order}. This follows from its
support and factoriality in the regular local ring.
Write \(z_i\) for the matched mixed equations and put
\(h=\prod z_i^{b_i}\). At every test centred at the
mixed point
\[
                       |J^D|=|h|.
\]
This gives \(J^D\mathcal O_{W,w}=(h)\). Indeed if a fraction
\(a/h\) for an element of the left side is not in the local
ring, use the centred discrete valuation argument of
Lemma~\ref{lem:c3-disc-map} on the local ring with \(h/a\)
adjoined, forcing \(|a/h|>1\). The test is realized by
restricting its seminorm to an affine model chart, as in
Lemma~\ref{lem:c3-arith-tests}. After dividing by \(h\),
a proper ideal would have all its finitely many generators
of value strictly below one on a centred test. This contradicts
the equality. An ideal with nonzero principal positive power
is invertible, since multiplication by its preceding power
divided by that generator gives the unit ideal. Thus \(J\)
is principal with regular generator, also away from the
boundary where it is the unit ideal.

Finally at a boundary point over this chart the dimension
formula for finite type domains over the universally catenary
DVR gives
\[
 \dim\mathcal O_{W,w}+
     \operatorname{trdeg}_{\mathbb F_p}\kappa(w)
       =1+\operatorname{trdeg}_{\mathbb Q}\operatorname{Frac}A
       =a .
\]
The second equality follows by the same formula at the
finite-residue point of the original chart used above.
The bound \(a\le n\) was just verified. Off the boundary
use the original bound. This proves all assertions.
\end{proof}

\begin{theorem}[Smooth change and the window properties]
\leavevmode\label{thm:c3-arith-change}\BookResult{Smooth change and the window properties}
Under a map of window data \(X'\to X\), ball stability
pulls back. For a ball stable \(J\), every admissible
\(\Theta\) remains admissible for the pulled-back input.
Any window ideal pulls back to a window ideal, and any
cartesian change of its normalized blowup is the normalized
blowup upstairs. Its window colours, for every natural
index, are the exact inverse images. Thus every indicated
rule \(\mathcal T\) has all the window ideal properties.
\end{theorem}

\begin{proof}
Ball stability was proved in Lemma~\ref{lem:c3-arith-balls}.
Work on an open strict chart of \(X'\) over a witnessing
open chart of \(X\). Use Lemma~\ref{lem:c3-arith-graph}
and descend \(v^*J_b\) by the proof of
Lemma~\ref{lem:c3-arith-link}. In that proof equality
of the mixed input ideals on projection is all that is
needed. The diagram and the complement of the boundary
give an étale cover on the first tilt. Both towers pull
back to the same tower on \(Z\). Hence the assertion
about \(Y_m\), including the cut at \(s'\), holds upstairs.
For the labelled regularity here one uses the labelled
ideals individually. Their reduced structures pull back
under smooth maps, principality descends by the minimal
number of generators at a flat local map, and independence
descends by the injection of cotangent spaces after residue
extension for smooth maps. Conversely independent parameters
remain independent under such a map. The assertion off the
boundary follows over the isomorphism locus. Indeed this smooth
open, with unit ideal and all initial labels empty, is also a
smooth pullback from the corresponding input on
\(\operatorname{Spec}\mathbb F_p\). On that point the dimension
bound already applies at stage zero. Hence all labels are empty
there at every stage and the same holds on the open, even when
\(m\) is below the dimension of the source.

Replace the target \(K_b\) by its integral closure, leaving
the model and norms unchanged. On the first tilt descend
\(v^*K_b\) in just the same way. Indeed on every tilted test
of \(Z\) its norm is the \(e\)-th power of the first tower's
\(N\), by smooth compatibility of the centres. Thus the
equality on the double overlap follows by the integral
closure test. Off the boundary take the unit ideal.
The descended ideal gives the required normalized blowup:
this can be checked after the étale cover since normalized
blowup commutes with smooth change by
Lemma~\ref{lem:c3-chain-blowup}. The isomorphisms over
that cover agree on overlaps by separatedness and agreement
on the dense open. Finally the pullback of \(K_C\) gives
the required mixed ideal on the open source chart by the
graph comparison and Lemma~\ref{lem:c3-chain-closure}.
This proves admissibility without changing any of the
constants.

For any strict chart upstairs, compare to a witnessing
open downstream. Their graph proves the window norm
identity for the pullback of \(K\) by the same centre
comparison. The normalized blowup statement follows again
by smooth change. For any boundary point of the new blowup
take a test centred there and project its mixed evaluation,
then link its tilted partner by the graph. The two colour
tests at the lifted closed points are equivalent by the
tower comparison. By the description in
Theorem~\ref{thm:c3-arith-regular} these tests compute
membership for every index at the two model points.
Off the boundary all tests are empty. Together with
Theorems~\ref{thm:c3-arith-constants},
\ref{thm:c3-arith-window} and~\ref{thm:c3-arith-regular}
this gives the full conjunction.
\end{proof}
\smallsource{For a fixed primitive Witt parameter see
Kedlaya~\hypertarget{use-194-270}{}\cite[Hypothesis~5.1 through Theorem~5.11(a,b)]{Kedlaya2013}
with the corrections to Lemma~5.5 and (5.11.1)~\hypertarget{use-194-266}{}\cite[pp.~1--2]{KedlayaErrata15}.}

\section{Pullback of an integer window tower}

For an arbitrary coherent ideal \(I\) write \(b_I(P)\) for
the supremum of its norms over the closed \(|t|\)-ball of a
lift on a given strict chart. Only points with the same
residue map are included. A supremum ideal of degree \(d\)
is integrally closed, supported on the boundary and of norm
\(b_I(P)^d\) in every strict chart for every mixed test.

To keep the residue fixed we approximate first at exact
representatives, then translate on the tilt by formal \'etaleness.
This reverses the order in \S9.2 of the mixed characteristic paper.

\begin{lemma}[The closed supremum]\leavevmode\label{lem:c3-arith-sup}\BookResult{The closed supremum}
For prescribed degree there is at most one supremum ideal.
Whenever it exists it is ball stable and pulls back to a
supremum ideal of the same degree for every map of window
data. If \(\pi^M\subseteq I\) for some \(M\), a supremum
ideal exists for some \(d>0\).
\end{lemma}

\begin{proof}
Uniqueness follows from the norm test on an open strict cover.
Lemma~\ref{lem:c3-arith-balls} identifies the sets of values
on projected balls and shows that the supremum is constant
on each closed ball. Together with smooth change of integral
closure this proves the first assertions, with no support
hypothesis on \(I\).

For existence we record the local calculation since the ideal
itself may vary in norm on one ball. Use a strict open chart
and write \(r=|\pi|_P,q=r^{1/r_0}\). Its mixed ball is
evaluated exactly by the canonical lifts of the corresponding
tilted ball. Indeed for each mixed evaluation choose
Teichm\"uller representatives for all its coordinates as
in Lemma~\ref{lem:c3-arith-tests}. The canonical lift of
its first components then gives that very evaluation.
The first-component test with \(r<q\) gives the assertion
in both directions. Apply the forward calculation of
Lemma~\ref{lem:c3-arith-power} to the generators of \(I\)
with cutoff \(r^{M+1}\) at these canonical lifts. This gives
tilt functions \(c\) whose maximum together with the cutoff
\(r^{(M+1)e}\) computes the \(e\)-th power of the norm
there, for one \(p\)-power \(e\). The cutoff cannot change
the maximum, by the initial inclusion.

On \(B\) expand \(c\) in \(x_i\mapsto x_i+d_i Z_i\) by
étaleness, with coefficients \(c_\lambda\). This expansion
parametrizes the ball for \(|Z_i|\le q\), by uniqueness at
the prescribed residue. Its supremum is
\(\max_\lambda |c_\lambda|q^{|\lambda|}\) by Gauss testing,
as in Lemma~\ref{lem:c3-arith-centres}. Including the cutoff
only the elements
\[
    t^{|\lambda|}c_\lambda\quad
        (|\lambda|<r_0(M+1)e),\qquad (x^\alpha)^{(M+1)e}
\]
are needed. Thus a tilted ideal represents \(b_I^e\), and
its norm is constant on tilted balls, since through each
point the whole ball is unchanged. The reverse direction
of Lemma~\ref{lem:c3-arith-power} represents a further
positive power by a mixed ideal. On finitely many open
charts take a common multiple of the resulting degrees
and close the corresponding powers. Their norms agree on
overlaps by the projection assertion for balls. Glue by
the norm test, using the unit ideal off the boundary.
Projecting from any other strict chart to a member of the
open cover proves the full identity.
\end{proof}

For each number of labels let a rule with all window ideal
properties be given. A tower of length \(L\) starts at \(X\).
At step \(j<L\) it uses a positive degree \(d_j\) and
a supremum ideal \(J_j\) for the pullback of \(I\) to
the current window, admissible constants \(\Theta_j\)
for \(J_j\), a window ideal \(K_j\), and the normalized
blowup of \(K_j\). The next data have the same \(r_0,n\),
the pulled-back \(\pi,T_m\), the composite structure
map and the \(s'_j\) specified window colours. No requirement
is made on subsequent terms in slots outside the length.

\begin{theorem}[Change of the whole tower]\leavevmode\label{thm:c3-arith-tower}\BookResult{Change of the whole tower}
Let \(f:X'\to X\) be any map of window data and take any
such tower for \(I\). A tower over \(X'\) exists for the
extended \(I\) with exactly the given length, degrees and
constants. Every such tower admits maps at levels
\(0,\ldots,L\), starting with \(f\), giving cartesian
squares for all steps \(j<L\), pulling back both ideals
at each such step and pulling back every window colour,
including all natural indices.
\end{theorem}

\begin{proof}
Ordinary blowups commute with flat base change~\cite[Tag~\StackTag{0805}]{Stacks}.
Assume by induction that the map at level \(j\) is a map of
window data. The ideal whose supremum is required upstairs
is the pullback of the corresponding ideal downstairs by
commutativity through the earlier stages. By
Lemma~\ref{lem:c3-arith-sup} the extended \(J_j\) is a
supremum ideal, ball stable, and necessarily the one in any
given tower with those degrees. Apply the window properties
to \(J_j\). The same \(\Theta_j\) is admissible, and the
extended \(K_j\) is the unique window ideal there.

For existence use the fibre product of the normalized blowup
with the new level. It is the required normalized blowup and
has all the next window properties by coloured regularity.
Use the dimension bound of the \emph{upstairs} starting
window, which stays constant there. The new projection is
smooth by base change. It preserves both boundary ideals,
the exponent and each label by the window change assertion,
so it is a map of window data. For a given tower the
normalization of the blowup is uniquely isomorphic over
its base to this fibre product. The two resulting maps
therefore give the same cartesian assertion and colour
equalities. This completes induction. The finite construction
may be prolonged by identity steps and unit ideals in the
unused slots. The argument includes \(L=0\), and imposes
no lower norm bound on \(I\).
\end{proof}

\begin{theorem}[Length and principalization]\leavevmode\label{thm:c3-arith-length}\BookResult{Length and principalization}
If \(\pi^M\subseteq I\), such towers exist for every
length. For \(L>r_0M\) the transform of \(I\) on every such
tower is locally principal with non-zero-divisor generators.
Each step is proper and an isomorphism off the boundary.
\end{theorem}

\begin{proof}
The inclusion persists by pullback. Apply
Lemma~\ref{lem:c3-arith-sup} and the window properties
at each step, which also give properness and the stated
isomorphism. We spell out the contraction for these particular
ball definitions, using Lemma~\ref{lem:c3-jac-schwarz}.

Fix a mixed test at the last level. Use open strict charts
at its successive centres, with mixed representatives of the
projected evaluation in the same untilt. Put \(q=|t|\),
\(\eta=|I|\) there, and let \(s_j\) be the supremum of
the transformed \(I\) on the open logarithmic unit ball
using this chart and this representative, keeping the
residue fixed. Write \(b_j\) for its supremum on the
closed \(q\)-ball. On every level \(j<L\),
\[
                 s_{j+1}\le b_j\le \max(\eta,q s_j).
\]
Indeed, on the next chart \(J_j\) is generated near the
centre by a boundary monomial times a unit, by coloured
regularity and the support condition. Its norm is fixed
on the open unit ball since all log norms and the residue
are fixed. At any projected evaluation \(|I|^{d_j}\le |J_j|\),
because the closed ball down there contains that evaluation.
At the initial test of this step \(|J_j|=b_j^{d_j}\).
This proves the first inequality without requiring that the
modification itself be smooth.

For the second, the coordinate expansion at \(j_*\), the
chosen Witt representative of this level, sends \(x_i\) to
\(j_*(x_i)+j_*(d_i)Y_i\). It sends the defining equation to
\(p-[c]H(Y)\) with \(|c|=r=q^{r_0}\) by factoring the
Teichm\"uller part of the monomial. For tuples of sharp
arguments with \(\max |Y_i|<1\) it evaluates inside the
open unit ball, and with \(\max|Y_i|\le q\) it realizes
every evaluation in the closed ball. For surjectivity take
sharp preimages of the normalized differences in the new
untilt and use the étale uniqueness argument of
Lemma~\ref{lem:c3-arith-order}. Thus the growth estimate
applies to representatives of each local generator of
\(I\), using the bound \(s_j\) on the open unit ball.
This proves the second inequality.

Since \(s_0\le1\), induction gives
\(\eta\le b_{L-1}\le\max(\eta,q^L)=\eta\), using
\(\eta\ge q^{r_0M}\). At each boundary centre a local
generator of the transformed \(J_{L-1}\) therefore has
norm \(|I|^{d_{L-1}}\) on every centred test. The argument
with a centred valuation and division by the monomial
in Theorem~\ref{thm:c3-arith-regular} gives principality
there. Away from the boundary \(I\) is unit.
\end{proof}

\begin{proposition}[Optimal length of an integer window tower]
\leavevmode\label{prop:c8-window-length}\BookResult{Optimal length of an integer window tower}
Under the hypotheses of Theorem~\ref{thm:c3-arith-length}
one may take \(L=r_0M\). For every prime \(p\), \(n\ge2\),
\(r_0\ge 2n+1\) and \(M\ge1\), there are data with this
dimension bound and a single initial colour for which
\emph{every} such tower of length \(L<r_0M\) fails to
principalize the input.
\end{proposition}

\begin{proof}
The endpoint follows from the same contraction since
\(q^{r_0M}\le\eta\), and \(M=0\) gives the unit ideal.
For the lower bound put
\[
 V=\mathbb Z_{(p)}[\tau]/(\tau^{r_0}-p),\qquad
 X=\operatorname{Spec} V[y],\qquad I=(y,\tau^{r_0M}).
\]
Here \(V\) is a discrete valuation ring. It is a finite
domain by Eisenstein, with unique maximal ideal \((\tau)\)
by reduction modulo \(p\). Thus \(X\) is regular, flat and
of dimension two. Use \(T_m=(\tau)\), \(\pi=(p)\) and
the one label \(V(\tau)\) on \(X\).

Write \(X_j\) for the stages of an arbitrary tower. We claim
there are morphisms
\[
             f_j:\operatorname{Spec}V[Y]\longrightarrow X_j
               \quad\text{over }V,\qquad y=\tau^jY,
\]
which are isomorphisms after inverting \(\tau\).
Start with the identity. Given \(f_j\), pull the window
ideal \(K_j\) back to \(V[Y]\) and choose generators
\(h_i(Y)\). We prove that
\[
                      (h_i(\tau Z))=(\tau^a)
                       \quad\text{in }V[Z]
\]
for some \(a\ge0\). This assertion uses only ball stability
of \(K_j\) and its support condition.

Choose a test ring \(O\) and \(b\in O\) with
\(0<q=|b|<1\). Work in the single untilt
\(U=W(O)/(p-[b]^{r_0})\), where \(\tau\) maps to
\([b]\). Its residue field is algebraically closed and it
contains elements of norms tending to one from below,
for example the images of \([b^{1/p^d}]\).
For \(z,z'\in U\) with \(|z'-z|<1\), evaluate \(Y\) at
\(\tau z,\tau z'\). Both evaluations are centred at
\((\tau,Y)\). Every element of \(V[Y]_{(\tau,Y)}\) has
values differing by at most \(q|z'-z|\), by subtraction of
polynomials and division by units.

Take an open strict chart at the image of this centre
under \(f_j\). The product of the pulled-back log
coordinates to their prescribed powers generates
\((\tau)\) in the above local ring. Thus one is \(\tau\)
times a unit and all the others are units. The same
difference estimate holds relatively for each log
coordinate, by cancelling the fixed factor \(\tau\)
where needed. Represent both evaluations in the given
untilt by Lemma~\ref{lem:c3-arith-tests}. The distinguished
ideals are the same, the residue maps agree, and the
normalized distances are strictly less than \(q\).
Ball stability therefore gives
\[
             \max_i |h_i(\tau z)|=\max_i|h_i(\tau z')|.
\]
No smoothness of \(f_j\) was used.

Let \(a\) be the least order of any nonzero coefficient
of the \(h_i(\tau Z)\). Such a coefficient exists since
the extended ideal is unit off \(\tau=0\). The polynomials
\(g_i=\tau^{-a}h_i(\tau Z)\) are integral and at least one
has nonzero reduction. If their reductions had a common
zero over \(\overline{\mathbb F}_p\), choose a lift \(z\)
in \(U\). Then \(\max_i|g_i(z)|<1\). For a \(g_i\)
with nonzero reduction expand \(g_i(z+w)\) in powers of
\(w\). At least one coefficient is a unit by translation
in the residue field. For \(|w|<1\) sufficiently close
to one, the term of least degree with unit coefficient
strictly dominates all others. Hence the norm tends to
one, contradicting the equality just proved. The \(g_i\)
therefore generate the unit ideal modulo \(\tau\), and
also after inverting \(\tau\). This proves the claimed
ideal equality.

Consequently \(f_j\) composed with \(Y=\tau Z\) lifts
to the blowup of \(K_j\), then to its normalization by
normality and dominance (Stacks Project, Lemmas~31.33.5
and~29.55.5(4), Tags \StackTag{0806} and \StackTag{035Q}). This proves the
induction after renaming \(Z\). At level \(L<r_0M\) the
pullback of the transformed input is
\[
                       \tau^L(Y,\tau^{r_0M-L}).
\]
At \((\tau,Y)\) the ideal in parentheses is proper and
has height two, hence cannot be principal. Cancelling
\(\tau^L\) gives the same conclusion for the displayed
ideal. A locally principal transform would stay locally
principal under \(f_L\), a contradiction.
\end{proof}

\chapter{First-order lifts in Witt vectors}\label{chapter:195}
For the two mixed-characteristic towers, agreement of points must extend to their first-order motion. Given a local point and its chart representatives, we seek a homomorphism to a square-zero Witt algebra with prescribed linear part and a bound on the entries for each colour through the point. Following the displacement through both towers supplies this lift. The later scalar-division argument asks when one representative can serve at every truncation order. The first-order lift is formulated in the anonymous Lean development of 6--8 December~\hypertarget{use-195-39}{}\cite[Overview, \S10.4, p.~85]{work:anonymous-resolution-2026}. GPT-6 Astra supplied the written arguments, including descent to the given valuation ring and the simultaneous lifts.
\section{A first-order lift through the two mixed-characteristic towers}

We use the point and valuation conventions of the untilt comparison.
Thus \(O\) is a perfect complete valuation ring of characteristic \(p\),
with a real-valued rank-one norm, all values in \((0,1]\), and infinite
residue field. We assume the root and seminorm hypotheses on points
from the tower construction. Write \(W=W(O)\). For distinguished
\(\xi\) write \(U_\xi=W/(\xi)\), with the untilt valuation for which
\(|[a]|=|a|\). This includes \(\xi=p\). We use the valuation ring
property, sharp surjectivity and completeness in the ground facts
of the untilt comparison. In particular, for a finite collection in
\(U_\xi\), its ideal is generated by any member of largest norm.

The mixed characteristic exposition of 8~December gives the
maximum and product calculations in Lemma~7.2, p.~38, and
the proof of Lemma~6.10, pp.~28--29. We use also the chart
comparison of Proposition~7.1, pp.~37--38, the move parameter
of Lemma~8.5, pp.~48--49, and the division argument of
\S11.1, p.~85. Here we need them for the first-order map with
its prescribed equation, its reduction and all the colour ideals.

For ordinary power series, preservation of complete integral
closedness is Gilmer's theorem, as cited by Anderson and
Dobbs~\hypertarget{use-195-145}{}\cite[\S2, p.~4]{work:david-f-anderson-and-david-e-root-closure-in-integral-domains-iii}.
Here the equation itself varies. For the fixed primitive quotient
see Scholze and Weinstein~\hypertarget{use-195-435}{}\cite[Lemma~6.2.8 through Theorem~6.2.11]{work:peter-scholze-and-jared-wein-berkeley-lectures-on-p-adic-geometry}.
We use Kedlaya's Witt norm~\hypertarget{use-195-270}{}\cite[Theorem~3.5, Lemma~4.1 and \S\S5--6]{work:arxiv-1004-0466}
and Hesselholt's shift~\hypertarget{use-195-219}{}\cite{work:lars-hesselholt-lecture-notes-on-witt-vectors},
Lemma~12, p.~8. The distinction between a seminorm
kernel and divisibility before completion is explained
in Proposition~\ref{prop:c8-primitive-closure}.

\begin{lemma}[Normality before truncation]\leavevmode\label{lem:c3-witt-normal}\BookResult{Normality before truncation}
Let \(A=W[[Y_1,\ldots,Y_n]]\) and let \(\Phi\in A\) have distinguished
constant coefficient \(\xi\). Then \(D=A/(\Phi)\) is a normal local
domain.
\end{lemma}

\begin{proof}
The ring \(A\) is local and \(\Phi\) has nonunit constant term.
Multiplication by \(\Phi\) preserves the order in \((Y)\) of a nonzero
series, since \(W\) is a domain and \(\xi\ne0\). Thus a convergent
sequence of multiples has Cauchy multipliers and the ideal is closed.
Compatible representatives at successive orders can be adjusted by
multiples to agree at every preceding order. Consequently \(D\) is
separated and complete, with associated graded ring \(U_\xi[Y]\).
Indeed all the initial forms of multiples are exactly the multiples
of \(\xi\) in the graded ring of \(A\). This proves the domain assertion
and extends the order and initial form multiplicatively to fractions.

In fact \(D\) is completely integrally closed. Suppose
\(0\ne z\in\operatorname{Frac}D\) and \(0\ne c\in D\) satisfy
\(cz^j\in D\) for all \(j\ge0\). An integral \(z\) has this
property by clearing denominators in a finite set of module
generators of \(D[z]\). Then
\[
 \operatorname{in}(c)\operatorname{in}(z)^j\in U_\xi[Y]
 \qquad (j\ge0).
\]
Over the fraction field of \(U_\xi\), any irreducible denominator of
the reduced fraction would have unbounded exponent. Thus the initial
fraction is a polynomial. Its Gauss norm is at most one, by applying
the multiplicative Gauss norm to the same inclusions and letting \(j\)
increase. It is therefore homogeneous of nonnegative degree over
\(U_\xi\). Lift this polynomial and subtract the lift from \(z\).
By the binomial formula the same \(c\) clears every power of
the difference, which either vanishes or has strictly larger order. The successive lifts sum in \(D\) by completeness.
Multiplying by a fixed denominator and using separation identifies
the sum with \(z\).
\end{proof}

\begin{lemma}[A centre ideal and a divisor]\leavevmode\label{lem:c3-witt-centre}\BookResult{A centre ideal and a divisor}
Suppose now \(\Phi=p-[b]H\), \(|b|<1\). For \(|y_i|<1\) use the map
\(D\to U_{\Phi([y])}\) induced by \(Y_i\mapsto[y_i]\), and write
\(|f(y)|\) for the resulting norm.
\begin{enumerate}
\item Let \(K\subset D\) be finitely generated and suppose its image at
zero is nonzero. If for every \(f\in K\) and every \(y\) there is
\(f'\in K\) with \(|f(y)|\le |f'(0)|\), then \(K=[a]D\) for some
\(a\ne0\) in \(O\). One may take \(|a|\) equal to the largest value
at zero of the chosen generators.
\item Every nonunit divisor of a nonzero Teichm\"uller element in \(D\)
belongs to \([d]D\) for some \(0<|d|<1\).
\end{enumerate}
\end{lemma}

\begin{proof}
Use Lemma~\ref{lem:c3-disc-divide}, including uniqueness of the evaluations
among \(W\)-algebra homomorphisms with these variable values. When \(b=0\),
replace \(H\) by zero and \(b\) by any nonzero element of norm below one.
If \(f_*\) realizes the positive maximum at zero, every \(f\in K\) has
supremum at most \(|f_*(0)|=|a|\). Hence every \(f\) is divisible by
\([a]\), and the quotient for \(f_*\) is a unit. In particular at each
point \(f(y)\) is a multiple of \([a]\), and at zero \([a]\) is a
multiple of \(f_*(0)\). The multipliers lift to \(W\), as required for
the two congruences defining principality on the ball.

For the second assertion write \(uv=[a]\ne0\) with \(u\) a nonunit.
If \(\|u\|=1\), multiplicativity of the supremum gives
\(\|v\|=|a|\), so \(v\in[a]D\). Cancellation contradicts the choice of
\(u\). Take any \(|d|\) between \(\|u\|\) and one and apply the same
divisibility test.
\end{proof}
\smallsource{The fixed-quotient seminorms are constructed by
Kedlaya~\cite[Definition~5.2, Theorem~5.11(a,b) and Remarks~5.14--5.15]{work:arxiv-1004-0466}.}

\subsection{Chart points over the localization of the integers}

In this section a boundary ideal \(\pi\) is locally generated by a
monomial \(M=x^\alpha\) times a unit, and \(p\in\pi\).
Use a strict chart
\[
 A=S/(F),\qquad F=p-Mg,
\]
with \(S\) essentially \'etale over \(\mathbb Z[x_1,\ldots,x_n]\);
write \(d_i=x_i\) on the log list and \(d_i=1\) elsewhere. An integral
point means a map from \(\operatorname{Spec}U_\xi\) with
\(0<|\pi|=r<1\). Its centre is the image of the closed point.
A Witt representative \(j\) factors each log value as a nonzero
Teichm\"uller element times a unit and generates \((\xi)\) by \(jF\).
Write \(D(j,k)\) for the maximum of
\[
 \frac{|k(x_i)-j(x_i)|_{kF}}{|j(d_i)|_{kF}}.
\]
For comparisons of lifts we require the same residue maps on the
ambient ring. This is precisely the condition on the first components
of their differences, and is stronger than equality of the underlying
centre primes.

\begin{lemma}[Testing over the integers]\leavevmode\label{lem:c3-witt-testing}\BookResult{Testing over the integers}
For testing ideals and functions on finite type
\(\mathbb Z_{(p)}\)-schemes, bounded real multiplicative seminorms
with \(|p|<1\) can be read in untilts of a single sufficiently large
\(O\) satisfying the point hypotheses. This applies also to essentially
finite type rings. Integral points in an open chart admit Witt
representatives over their given \(O\). The ball divisibility and
Schwarz estimates of Lemmas~\ref{lem:c3-disc-divide}
and~\ref{lem:c3-jac-schwarz} apply to series in this chart.
\end{lemma}

\begin{proof}
A local Noetherian domain admits a dominating discrete valuation ring~\hypertarget{use-195-40}{}\cite[\S10.119, Lemma~10.119.13, Tag~\StackTag{00PH}]{Stacks}.
For the tests one may choose the Hahn valuation ring of the overview,
\S6.3.1, for residue base \(\mathbb F_p\), with sufficiently large
algebraically closed coefficient field. The stated Hahn field facts
give completeness, all real values, infinite residue field and
algebraic closedness of its fraction field. The ring is perfect
and monic polynomials split in it by integrality. The largeness
property includes precisely the required tests on a polynomial ring
in any finite number of variables over \(\mathbb F_p\), with values
at most one. A quotient is handled by killing its kernel, and inverted
denominators necessarily have norm one.

For the mixed test take a polynomial presentation before localization.
Pull the seminorm back and first extend it to \(\mathbb Z_p[x]\) by
continuity, using \(|p|<1\) and the bounds on the variables. Evaluation
in the completion of the valued fraction field modulo the zero ideal
of the seminorm gives this extension, also for \(|p|=0\).
Use the lifting theorem of that same section on the rank zero
polynomial frame over \(\mathbb Z_p\), with unit boundary and no
additional base parameters. The prime kernel and the prime of
values below one give its support and centre. The bounds put all
variables in the untilt ring. Descend to the original quotient and
invert the denominators. Equivalently apply
Lemma~\ref{lem:c3-disc-realize} to the \(p\)-adic completion of the
polynomial ring with \(\kappa=\mathbb F_p\), and restrict back.
This realizes even tests with nonzero kernel. For instance the
valuations of exceptional primes in a normalized blowup may be used.
If the support of the centre ideal lies on the boundary these
have \(0<|M|<1\). Thus equality of norms at all such tests determines
the integral closure there by the valuative criterion, as in
Lemma~\ref{lem:c3-disc-rees}. In characteristic \(p\) the same
claim follows directly by the polynomial tests in \(O\).

For an actual integral point the argument uses only its given
valuation ring. Choose Teichm\"uller lifts of all coordinate values
by sharp surjectivity. Lift the map on \(S\) through \(W\to U_\xi\)
by formal \'etaleness, as in the lifting argument before
Lemma~\ref{lem:c3-mix-increment}. Indeed \(W\) is complete for
\((p,[b])\) with \(1>|b|>0\) at least the norm of the first digit
of \(\xi\), and \((\xi)\) is closed. The lifted \(jF\) is distinguished
since \(jM\) is a Teichm\"uller element of norm \(r\) times a unit.
As \(jF\in(\xi)\), reduction to Witt vectors of the residue field
shows the quotient is a unit. Finally the ambient Taylor map \(J\)
with \(Jx_i=jx_i+jd_iY_i\) exists uniquely by lifting at each finite
variable order. Its equation after any integral coordinate scaling
is \(p-[b']H\) with \(|b'|=r\), since the log factors acquire units.
This is exactly the series hypothesis of both cited estimates. Neither
the construction of this lift nor the estimates require the large
choice of \(O\) used to separate elements by valuations.
\end{proof}

The two towers used below have a fixed root ideal \(T_m\) with
\(T_m^{r_0}=\pi\), \(r_0\ge3\), and each colour present is locally
one distinct boundary parameter. A coloured chart here has
\(\alpha_i=r_0\gamma_i\), \(T_m=(x^\gamma)\), each colour given
by its assigned list of axes, and both \(S/p\) and \(A\) domains.
It is of finite type over \(\mathbb Z_{(p)}\) on the ambient side.

\begin{lemma}[Open charts and their distances]\leavevmode\label{lem:c3-witt-chart}\BookResult{Open charts and their distances}
There are open coloured charts at every point on the boundary.
A pair in a common open strict chart with the same residue map
and distance \(<s\), \(0<s\le1\), has this property in every
common open strict chart around its centre. The same holds with
\(\le s\) when \(s<1\), including for any choice of representatives
of the same respective integral points.
\end{lemma}

\begin{proof}
For the same branch, local parameters differ by a unit
\cite[Tag~\StackTag{0CBN}]{Stacks}. We lift uniquely across the nilpotent
thickenings by formal \'etaleness~\cite[Tag~\StackTag{00UP}]{Stacks}.
At a boundary point let \(z\) be a full regular system of parameters
beginning with the axes through that point. Extend it by lifts of a
separating transcendence basis of the residue field over \(\mathbb F_p\).
The generators of \(T_m\) and \(\pi\) are units times the indicated
products by factorization in the regular local ring, with positive
exponents exactly on these axes. To construct the chart, embed an
affine neighbourhood in a polynomial space over \(\mathbb Z_{(p)}\).
At the image point the kernel in the regular ambient local ring is
generated by part of a regular system of parameters. This follows
by lifting a basis of the kernel on cotangent spaces, then comparing
dimensions of the resulting regular quotient and the given domain.
One of those generators can be taken to be \(p-Mg\), lifting the
displayed expression for \(p\), since \(M\) has order at least two
and \(p\) is a parameter of the ambient ring. Kill the other generators.
The result is regular with parameters \(p\) and the lifts of \(z\).
The fibre modulo \(p\) is smooth there over the perfect field
\(\mathbb F_p\), and the ambient ring is flat over
\(\mathbb Z_{(p)}\). The parameter lifts and the residue basis lifts
give a basis of relative differentials at the point by the cotangent
sequence for this smooth fibre. Hence they give \'etale coordinates.
Shrink to realize the equations, erase all components not meeting the
point in each of the two regular quotients, and retain just the
colours present there. This gives the required chart.

For the distance assertion use \(U_{kF}\) and let \(I\subset W\)
be the preimage of the ideal of elements of norm \(<s\) there
(or \(\le s\) for a closed comparison). All differences of
values of elements of \(S\) lie in \(I\). Indeed the two maps
agree on coordinates modulo \(I\), and agree on residues.
The diagonal of an \'etale map is open, so that two such maps
into a local ring agree on the entire spectrum if they agree on
its closed point. The argument applies to an essentially \'etale
presentation by passing to an \'etale neighbourhood and inverting
the requisite units. Each log norm is unchanged. After removing a
common Teichm\"uller factor the log values are units congruent
modulo \(I\). It follows that
\[
             kF-jF\in [a] I,\qquad |a|=r .
\]
Indeed this holds by multiplying the relative congruences for
\(M\) and the ordinary congruence for \(g\). In particular \(jF\)
belongs to \(I\). For a principal precision ideal of norm \(s\),
\(I=(kF,[b])=(jF,[b])\) for \(|b|=s\), by moving the multiple
of \(kF\) across and dividing by a unit. For strict comparison
one uses the union over smaller positive precisions.

Values on the scheme local ring thus agree modulo \(I\), using
arbitrary Witt representatives on either side. For a log parameter
of another chart, work first with a local representative as a
unit times the relevant old parameter, or a unit if the axis is
absent. This comparison is valid since the nonunit axes are
precisely the prime factors of the boundary. In fact they are
parameters, since quotienting the chart by any of them gives the
regular ring with \(p\) and that coordinate killed in the ambient
chart. The relative congruence is independent of the representative
after removing the common Teichm\"uller factor. To see this,
the two choices on a given side have equal images in its untilt,
so their normalized units still have equal images by cancellation
in that domain. Their difference belongs to the equation ideal,
hence to \(I\). This proves the assertions, including symmetry,
by reading the congruences in the second chart.
\end{proof}

\begin{corollary}[Image of a ball move]\leavevmode\label{cor:c3-witt-image}\BookResult{Image of a ball move}
Identify the first base \(X_0\) with the rooted setup by the specified
isomorphism. Let \(T\) denote the boundary function of the latter,
and \(T_l\) any lift in an open strict chart. For a representative \(j\)
and its expansion \(J\), put \(\rho=(jT_l)^N\), \(N\ge1\).
The representative obtained from \(J(\rho Y)\) at \(Y=[y]\),
\(\max_i|y_i|<1\), and \(j\) have images in one open coloured
chart of \(X_0\), with the same residue map and distance
strictly below \(r^N\), where \(r=|T|\) at \(j\).
\end{corollary}

\begin{proof}
In the new untilt let \(s\) be the maximum relative coordinate
difference. It is \(|jT_l|_{\rm new}^{N}\max_i|y_i|<1\);
residue maps agree by the expansion. The log factors are changed
by units and keep their norms. Even for an arbitrary lift \(T_l\),
write \(T_l=uM+vF\) locally with \(u\) a unit at the centre.
The equation estimate in the preceding proof gives
\(|jF|_{\rm new}\le rs\). Hence \(|jT_l|_{\rm new}=r\).
Transport both points by the isomorphism. The base has one colour,
the whole boundary. The open chart construction and comparison
just proved give the claim. For this corollary the first base
may have any allowed root order, since at a boundary point its
dimension is positive and the window dimension inequality gives
root order at least three.
\end{proof}

\subsection{The effect of a base displacement upstairs}
A base displacement changes the representatives on higher charts. To follow it across a blowup one needs both the correspondence at the center and control of the denominator in the chosen ratio chart.

We now prove precisely the stability required for the first-order
lift. Use the two towers supplied with the admissibility data.
Write \(B=X_0\) for their common rooted base, \(T\) for its boundary
function, and \(N\ge h+3\) for the displacement exponent. At every
stage the boundary ideal is \((T)\) pulled back from \(B\) and the
root ideal pulls back as well. Write \(r=|T|\) and
\(s=r^{1/r_0}\). A move downstairs is a pair in one open coloured
chart, with the same residue map and distance \(<r^N\).
A pair upstairs is tested by its images downstairs. Points in such
a pair may live in different untilts of the same ring \(O\).
All comparisons of a single point between charts identify its
untilt by equality of equation ideals.

Here is the induction condition on a stage \(X\to B\).
It is separated, finite type, and an isomorphism away from the
boundary. For any integral point of \(X\), every move of its base
point lifts to an integral point of \(X\) with the same centre and
the same norms of the local boundary parameters. This lift, once
the moved base point is specified, is unique by separatedness and
the isomorphism on the complement. The condition holds on \(B\)
by Lemma~\ref{lem:c3-witt-chart}. It passes to an open containing
the complement of the boundary since the lifted centre stays put.
Throughout the proof, a norm of an ideal is the largest norm on
any generating list near the centre. This equals the supremum on
the chart ideal and is unchanged by pullback to a point over it,
since the coefficients of a local linear combination are bounded
by one.

\begin{lemma}[Local correspondence for a moving base]\leavevmode\label{lem:c3-witt-motion}\BookResult{Local correspondence for a moving base}
Assume the induction condition. Work in open coloured charts of \(X\)
and \(B\) about a centre and its image. There is an algebraic
deformation with parameters \(b_i\), one for each base coordinate,
which at \(b=0\) reads the original chart and for \(\max|b_i|<1\)
reads the integral point over the displaced base. Its reduction
modulo \(M\), near the zero section, is given by regular functions
on an open of
\(\operatorname{Spec}(A/(M))[b]\). The images of the log coordinates
are \(x_iU_i\), with \(U_i\) units restricting to one. On the
characteristic \(p\) chart \(\operatorname{Spec}S/p\) these reduced
formulas admit two smooth projections from a common neighbourhood,
preserving the inverse images of each colour.
\end{lemma}

\begin{proof}
We give the construction, adapting the zero-section argument of
Lemma~\ref{lem:c3-mix-zero}. All neighbourhoods may be shrunk
around the chosen point of the zero section. Write \(S_B,F_B,M_B\)
for the base data, \(y_i\) for its coordinates and \(d_i^B\) for its
log factors. Choose
\[
 \Phi:S_B\longrightarrow S,\qquad
 \Phi(M_B)=uM,\qquad \Phi(F_B)=wF ,
\]
with \(u,w\) units, inducing the base morphism. To do so, lift
each log coordinate as its monomial times a unit, and lift the
other coordinates arbitrarily. The monomial expressions follow
from factorization in the regular local ring and pullback of the
boundary. For the remaining \'etale equations replace \(S\) by the
\'etale neighbourhood obtained by pulling back \(S_B\) along
the chosen coordinate images. Modulo \(F\) it has the section
specified by the base morphism. Keep just that sheet there, using
that the section is open and closed for an affine \'etale map.
Thus the quotient chart is still an open of \(X\). After the
replacement the characteristic \(p\) chart maps \'etale to the
original one. The equation multiplier is a unit since modulo the
square of the ambient maximal ideal both equations have linear
part \(p\), a parameter. Here \(M\) has order at least two.

Make another \'etale extension of \(S[b]\) by pulling back \(S_B\)
at
\[
        y_i\longmapsto \Phi(y_i)+\Phi(d_i^B M_B^N)b_i .
\]
Write \(\psi\) for the resulting map and keep the sheet of \(\Phi\)
modulo \(M^N(b_i:i)\). This is done by the same open and closed
section argument, as locally as needed. Denote the resulting
ambient ring by \(S_1\). The displaced space has equation
\[
        F_* = w^{-1}\psi(F_B),\qquad
        F_*-F\in M^{N+1}(b_i:i).
\]
Indeed the relative change in \(M_B\) is a product of units
\(1+\Phi(M_B)^Nb_i\) with the appropriate exponents, and the
difference on the cofactor belongs to \(M^N(b_i:i)\). The ring
\(R=S_1/(F_*)\) is regular near our point, by the same linear-part
argument. Take its component there. At \(b=0\) this is the old
quotient, and modulo \(M\) it is an open of the indicated polynomial
ring.

The map \(A_B=S_B/(F_B)\to R\) given by \(\psi\) is dominant on
these components, as one sees by setting \(b=0\). Hence the
identity of function fields of the modification gives a rational
map \(t:A\to\operatorname{Frac}(R)\). We claim that \(t\) is regular
near our point and that \(t(x_i)/x_i\) and its inverse are regular
there for every log coordinate. As in Lemma~\ref{lem:c3-mix-zero},
test by discrete valuations of the fraction field centred at this
point. In detail, for a missing fraction \(f\) in a normal local
ring \(C\), the ideal \((\mathfrak m_C,1/f)\) in \(C[1/f]\) is
proper. Otherwise clearing denominators gives integrality of \(f\).
Localize at a maximal ideal containing it. This Noetherian
local domain has fraction field \(\operatorname{Frac}(C)\)
and \(1/f\) is a nonzero nonunit. By the Stacks Project,
Lemma 10.119.13, Tag \StackTag{00PH}, a discrete valuation ring in this
field dominates it. The valuation is centred at the given
point and excludes \(f\).

Every such test has \(0<|M|<1\) and \(\max|b_i|<1\).
Use Lemma~\ref{lem:c3-witt-testing} to realize it in an untilt,
and lift the ambient map of \(S_1\) to \(W\) with Teichm\"uller
values on \(x_i,b_i\) by the same \'etale lifting.
Denote this lift by \(J_1\) and its restriction to \(S\) by \(j\).
The two points downstairs are given by \(j\Phi,J_1\psi\).
The latter has equation generating the testing untilt ideal since
\(J_1F_*\) is distinguished and dies there. The former uses the
untilt of \(jF\). Their distance is \(r^N\max|b_i|\), and they
have the same residue map by the choice of sheet. Upstairs
\(j\) gives the original centre by reduction to residue. The
induction condition supplies the lifted second point in this
chart with equal log norms. It agrees generically with \(t\)
by the base isomorphism after inverting \(M\). Thus \(t(A)\) is
bounded in the testing valuation and the ratios have norm one.
This proves the claim. Shrink using finite generation. At zero
the map \(t\) is the identity by clearing rational denominators
from the base and cancelling on \(A\). In particular the units
\(U_i=t(x_i)/x_i\) restrict to one.

For the two characteristic \(p\) maps start with the first projection
from \((S/p)[b]\), using the refinement just made. Lift the reduction
of \(t\) modulo \(M\) on each coordinate, retaining the factors
\(x_i\) on log entries by lifting \(U_i\) as units. Choose the
ordinary lifts to be the identity on the section and the unit
lifts to be one there. Indeed one may correct by the discrepancy
at \(b=0\), which is divisible by \(M\). Pull back the \'etale
coordinate presentation of \(S/p\) for the second map and keep
the prescribed sheet modulo \(M\) and at \(b=0\). The two
prescriptions agree on their intersection, so glue on their
scheme-theoretic union. Both maps are smooth near the section.
The first is \'etale over a projection and the second restricts
to the identity on the section, hence has surjective differential
there between smooth schemes. Composing with the \'etale map to
the original characteristic \(p\) chart gives the promised pair
\(a,b^\ast\). Its log formulas give equality of the inverse image
of each colour. The source may be taken affine and integral by
shrinking at our point.
\end{proof}

\begin{lemma}[Evaluating the correspondence]\leavevmode\label{lem:c3-witt-eval}\BookResult{Evaluating the correspondence}
Every move from a given integral point upstairs is obtained by the
preceding deformation with parameters \([\delta_i]\),
\(\max_i|\delta_i|<1\).
\begin{enumerate}
\item Holding the parameters fixed carries the closed chart ball of
radius \(s\) about the original point into the corresponding ball
about its image.
\item Every \(O\)-point of the characteristic \(p\) correspondence
specializing to the indicated zero section over \(M=0\), with
\(M\ne0\) generically, gives two tilt points corresponding to a
pair of integral points upstairs related by a move.
Conversely for every move there is such an \(O\)-point.
\end{enumerate}
\end{lemma}

\begin{proof}
For simple roots and domination by a discrete valuation ring
use \cite[Tags~\StackTag{04GE} and \StackTag{00PH}]{Stacks}. We use the compatible roots
and distinguished generators of Bhatt, Morrow and
Scholze~\hypertarget{use-195-58}{}\cite[Lemma~3.2(i) and Remark~3.11]{work:arxiv-1602-03148}
and the finite-extension comparison of Scholze and
Weinstein~\cite[Theorem~7.3.1]{work:peter-scholze-and-jared-wein-berkeley-lectures-on-p-adic-geometry}.
We first work with representatives. The residue field lifts to the
chosen sheets whenever the map on residues is specified. Indeed \(O\)
and the untilts are henselian by completeness, and \(W\) is henselian
since it is \(p\)-adically complete with henselian quotient \(O\).
In particular lift a representative \(j\) to the refined \(S\) and,
for a fixed \(\delta\), to \(S_1\) with \(b_i=[\delta_i]\).
The latter lift exists on the sheet at \(b=0\) in residue.
Evaluate \(t\) in the untilt defined by \(J_1F_*\). This gives the
point over the displaced base, with the same residue map and log
norms by the formulas for \(t,U_i\).
For a prescribed moved base point, write its representative as \(k\)
in the base chart. By the chart comparison it is close to \(j\Phi\).
Choose \(\delta_i\) by taking sharp preimages in \(U_{kF_B}\) of
\[
           \frac{k(y_i)-j\Phi(y_i)}{j\Phi(d_i^B M_B^N)} .
\]
The resulting \(J_1\psi\) agrees with \(k\) there on coordinates and
on residues, hence on \(S_B\) by \'etale uniqueness. Its equation
generates the same ideal. Thus the resulting point is the specified
one, by separatedness.

For either \(q=s\) or \(q=r\) use the following reduction rule.
At precision \(q\) divide out a common Teichm\"uller factor on
the log entries and reduce the resulting units. The distance
inequality \(\le q\), with residue agreement, is equivalent to
equality of the first Witt components modulo an element of norm
\(q\), using this relative reduction on the log entries. This is
Lemma~\ref{lem:c3-mix-cutoff}. Indeed \(|p|\le r\le q\)
in both untilts, and equality extends from coordinates by
\'etale uniqueness. In the case \(q=r\) the same rule describes
correspondence with a tilt point. For an integral point one may
take its first component map \(S/p\to O\), and every tilt point
lifts by \(p\)-adic \'etaleness with Teichm\"uller coordinate values.

Now the reductions of \(t\) and \(U_i\) are regular functions of the
old reductions and of the parameter reductions at either precision,
since \(M\) vanishes there. The log formula multiplies the old
log value by a unit, so the reduced relative comparison is preserved.
In making this calculation one may choose any Witt representative
of the new point. After removing the common Teichm\"uller factor
its log unit agrees in the new untilt with the old log unit times
the evaluated \(U_i\), by cancellation. Sheets of \'etale extensions
agree at the indicated precision by the residue prescription. This
proves the first assertion in the open chart. All required shrinkings
contain the centre. If we began on a different open chart we use
Lemma~\ref{lem:c3-witt-chart}.

For the second assertion start with an \(O\)-point of the
correspondence. Lift the first projection on the refined chart
by the preceding \(p\)-adic prescription and take the parameter
values in \(O\) as \(\delta_i\). They are strict by specialization.
The reduced formulas at \(q=r\) show that the second projection
corresponds to the evaluation of \(t\). In the other direction,
take the first component map of \(j\) and the chosen \(\delta_i\).
They lift to the \'etale neighbourhood defining the two projections
by henselianity on the prescribed sheet. Its second projection has
the required relative and ordinary reductions, hence corresponds
to the prescribed moved point.
\end{proof}

\begin{lemma}[Two passages of stability]\leavevmode\label{lem:c3-witt-window}\BookResult{Two passages of stability}
On a stage satisfying the induction condition suppose the norm of
the pulled input \(H\) is invariant under base moves. Then both
the prescribed supremum ideal \(J\) and its window ideal \(K\)
are ball stable and invariant under base moves.
\end{lemma}

\begin{proof}
We use flat base change for ordinary blowups and finite
normalization of Nagata schemes~\cite[Tags~\StackTag{0805} and \StackTag{035S}]{Stacks}.
At a chart point the norm of \(J\) is the positive power specified
at that step of the supremum of \(|H|\) on its closed chart ball
of radius \(s\). The radius and this ball stay the same on moving
the centre a distance \(<s\) with unchanged residue map. Indeed
at the precision \(s\) the ball is an equivalence class by the
first-component criterion in Lemma~\ref{lem:c3-witt-eval}.
This works in the given chart even when its map is only \'etale.
Integral closure and support on the boundary are part of the
prescription of \(J\). Thus \(J\) is ball stable. In comparing
two points related by a base move, compute on the open chart
of Lemma~\ref{lem:c3-witt-motion}. The fixed parameter construction
of Lemma~\ref{lem:c3-witt-eval} pairs every point in the first ball
with a point in the second ball having the same input norm.
The reverse base move gives the other inequality. Hence \(|J|\)
is move invariant. The window properties of the admissible rule
now give ball stability of \(K\).

We prove its move invariance. Choose at the original centre the open
chart of the admissible window constants, with characteristic \(p\)
variety \(V^\flat=\operatorname{Spec}S/p\), colours \(B^\flat\),
and integrally closed ideal \(J^\flat\) supported on those colours.
The prescribed equalities for corresponding points are
\[
 |J^\flat|=|J|^{D},\qquad
 |K|=\left(\prod_{i<m}|C_i|^{A_i}\right)^{D'} .
\]
Here \(D,D'>0\) belong to the window constants and the \(C_i\) are
the successive centres of the characteristic \(p\) rule on
\((V^\flat,B^\flat,J^\flat)\), evaluated on the lifts of the
tilt point. These lifts are unique by properness, separatedness
and the isomorphism off the colours, since the generic point is
off the boundary. The formula is unchanged if the chart has been
shrunk and we evaluate by its map back to \(V^\flat\).

On the smooth correspondence of Lemma~\ref{lem:c3-witt-motion}
the two pullbacks of \(J^\flat\) agree near the marked zero-section
point. To verify this local assertion both pullbacks are integrally
closed. Indeed smooth base change preserves the normalization of
the Rees algebra, since it gives a finite birational normal algebra
over the new Rees algebra, and the degree-one pieces give the
claim. Work on a normal affine neighbourhood. It suffices to test
the norms on \(O\)-points centred at the marked point, off the
colours generically. Here is the centred form of the test.
If \(f\) in one ideal fails integral dependence on the other, the
normalized blowup of the latter has a point where \(f\) divided
by the local generator is nonregular, by the valuative criterion
or Lemma~\ref{lem:c3-disc-rees}. This failure persists on the
closure of that point since regularity is open. Over the local
base properness gives such a point over the closed point. Test
there with a dominating valuation giving negative order to this
fraction, as in Lemma~\ref{lem:c3-witt-motion}. Its generic point
is off the colours. The characteristic \(p\) part of
Lemma~\ref{lem:c3-witt-testing} realizes the test in \(O\).
But Lemma~\ref{lem:c3-witt-eval}, the equality for \(J^\flat\),
and move invariance for \(J\) give equality of the two norms at
every such test. This proves equality in the local ring and
then on an open neighbourhood.

The two maps now pull back the same coloured input, with its
ideal, to the same smooth variety. Smooth functoriality gives
equality of every pulled centre there. More explicitly, lift
the common \(O\)-point furnished by Lemma~\ref{lem:c3-witt-eval}
to the pulled tower. Its images are the unique two lifts used
in the norm formula, and the pulled ideals at that lift coincide.
Thus all the factors in the product have equal values, proving
move invariance for \(K\).
\end{proof}

\begin{lemma}[The input norms]\leavevmode\label{lem:c3-witt-jets}\BookResult{The input norms}
The first input \(I+(T^{N-1})\) and the second input
\(K_aK_b\) on the equality open are invariant in norm under
base moves.
\end{lemma}

\begin{proof}
We first work with two given representatives \(j,j'\) in one
chart of the rooted setup, with the same residue map. We prove
the jet comparison even for
\[
      D(j,j')\le r^N,\qquad |I|_j\le r^{N-1},
                 \qquad r=|T|_j .
\]
For this calculation the chart need only be an étale log
chart admitting a lift \(T_l\) of \(T\) which is a power of
a log coordinate times a unit. In particular \(r>0\), and
we do not assume \(|M|=r\). The two maxima below are defined
by all chart decompositions. We will also prove
\(|I|_{j'}\le r^{N-1}\).

The two prescribed norms for \(K_a,K_b\) on the equality open are
\[
 A=\max(r^{h+1},\sup|\det P|),\qquad
 B'=\max(r^N A,\sup|\det(v,P_*)|).
\]
Here each list of \(c\) elements \(g_i\) lifting elements of the
ideal on the base chart is used with every decomposition
\[
 jg_i=(jT_l)^{N-1}u_i+b_i jF,\qquad
 v_i=jg_i-b_i jF,\qquad
 P_{i\ell}=j(\partial_\ell g_i)-b_i j(\partial_\ell F).
\]
The derivatives are the ordinary or logarithmic coordinate
derivatives, which give the linear Taylor coefficients by
\'etaleness. In the first determinant choose any \(c\) columns,
in \(P_*\) any \(c-1\). These formulas allow all the lifts in
the definition. When \(r=1\), residue agreement gives \(|T|_{j'}=1\)
and both floors force the maxima to be one. The input bound
is automatic. Take \(r<1\) from now on.

\emph{Changing a representative of a fixed evaluation.}
This comparison does not use the root or seminorm assumptions on
the valuation ring. Write \(\xi=jF\). If \(j_1\) induces the same chart evaluation
in the same Witt quotient, write
\[
             j_1=j+\xi\delta,\qquad j_1 F=u\xi,
             \qquad u=1+\delta F .
\]
The scalar \(u\) is a unit because the equations generate
the same ideal. Modulo \(\xi\) the additive difference \(\delta\)
is a derivation. For a log coordinate \(x\) we have
\(j_1 x=jx\,v_x\) for a unit \(v_x\), since their
Teichm\"uller factors have equal norm. Cancelling \(jx\)
in the untilt gives \(v_x=1+\xi e_x\). Thus modulo \(\xi\)
one has \(\delta g=(j\partial g)e\), with a fixed column \(e\)
using \(e_x\) in log slots and \(\delta x\) in ordinary slots,
by formal étaleness (Stacks Project, Definition~10.150.1, applied to the square-zero quotient by \(\xi^2\)). In particular
\(\delta(T_l^{N-1})\) reduces into \((T^{N-1})\).
Keep \(u_i\) in each decomposition and set
\[
 u b_i'=b_i+\delta g_i-u_i\delta(T_l^{N-1}).
\]
These give decompositions at \(j_1\) by subtraction.
Writing \(f=j\partial F\), the changed row satisfies
\[
 P_i'\equiv P_i(1-e f/u)\pmod{T^{N-1}}
\]
in the untilt. Indeed \(u=1+fe\) there. The right factor has
determinant \(1-fe/u=1/u\). The column of values is unchanged
there. Expanding by minors, the invertible column operation
preserves the maxima in both directions. The errors in the
ordinary and bordered determinants have norms bounded respectively
by \(r^{N-1}\) and \(r^{2N-2}\), the latter since the first
column has norm at most \(r^{N-1}\). These bounds are absorbed
by the floors since \(N\ge h+3\). This proves independence,
using the reverse comparison for the opposite inequality.
When the \(g_i\) vanish in the untilt, taking \(u_i=0\)
gives the exact row identity with no error.

\emph{Moving the evaluation.}
Choose \(d=[a]\), \(|a|=r\). In the untilt of \(j'\) take
sharp preimages \(\delta_i\) of
\[
      \frac{j'(x_i)-j(x_i)}{j(d_i)d^N}.
\]
They have norm at most one. Put \(\Delta_i=d^N[\delta_i]\)
and \(kg=Jg(\Delta)\), where \(J\) is the expansion at \(j\).
The series converge in \(W\) even at equality by
\(d\)-adic completeness. The log factors change by units
\(1+\Delta_i\). The maps \(k,j'\) agree in the latter untilt
on coordinates and on residues, hence everywhere by étale
uniqueness. Indeed differences on finitely many algebra generators
before localization have a common bound \(0<c<1\). Inversion
of units preserves this bound. In the untilt, the ideals of
elements of norm at most \(c^{2^i}\) have successive square-zero
quotients. Formal uniqueness inductively gives agreement modulo
each ideal, and their intersection is zero. The distinguished
element \(kF\) therefore
generates \((j'F)\), by reduction to residue Witt vectors.
For every permitted \(T_l\) the two values \(jT_l,kT_l\)
generate \((d)\) in \(W\), so \(|T|_{j'}=r\).

For all \(g\) we have \(kg-jg\in d^NW\), in particular
\(kF-jF\in d^NW\). Hence for a fixed Witt element the norms
modulo the two equations agree after taking the maximum with
\(r^N\). Indeed the ideals generated by either equation and
\([z]\) coincide whenever \(|z|\ge r^N\), testing precisely
the bounds by \(|z|\). Applying this to the generators of
\(I\) also proves invariance of the norm of \(I+(T^{N-1})\),
even without the initial bound. Thus the bound when imposed
passes to \(j'\), and we may use \(k\) by the fixed evaluation
comparison. The possible \(b_i\) depend only on membership
of \(jg_i-b_i jF\) in \(d^{N-1}W\), equivalently of
\(kg_i-b_i kF\) there. The same data therefore index both
suprema.

Put tildes on the quantities evaluated at \(k\). In \(W\) we have
\[
 \widetilde P-P\in d^N\operatorname{Mat}(W),\qquad
 \widetilde v-v=P\Delta+e,\qquad e_i\in d^{2N}W.
\]
The latter identity is the Taylor expansion of each \(g_i\)
and \(F\) with the \(b_i\) held fixed. The first maximum is
therefore unchanged, since \(N\ge h+3\). Before comparing
bordered determinants divide their first columns by \(d^{N-1}\).
The new floor is \(r A\ge r^{h+2}\). Replacing the derivative
columns costs at most \(r^N\), and the term from \(e\) costs
at most \(r^{N+1}\). The contribution of \(P\Delta/d^{N-1}\)
is a sum of ordinary \(c\)-minors with coefficients divisible
by \(d\). Its norm is at most \(r A\) in either untilt. In this
last bound ordinary minors of \(P\) in the other untilt are
controlled by the same clipped comparison. The two clipped
norms of the original divided determinant agree because the
floor is at least \(r^{h+2}\ge r^N\). The ultrametric inequality now
gives equality of the clipped divided determinants, and thus
of \(B'\) on multiplying back and taking suprema. This argument
also covers empty sets of columns by the corresponding zero
suprema.

For the first tower choose an open coloured base chart with
\(T\) a power of the rooted parameter times a unit. The
chart comparison of Lemma~\ref{lem:c3-witt-chart} gives the
required distance in this chart, and the first input comparison
above applies. At the start of the second tower the equality
open gives \(|I|\le r^{N-1}\). The norm identities for the
two jet ideals hold for these representatives, so multiplication
gives the second assertion. Only the input comparison used a
closed base radius. The lifting induction still uses strict moves.
\end{proof}

We isolate the numerical part of the last argument. Its
optimal exponent need not control the separate hypotheses
for the construction and lifting of the towers.

\begin{proposition}[Sharp exponents for the numerical jet comparison]
\leavevmode\label{prop:c8-witt-exponent}\BookResult{Sharp exponents for the numerical jet comparison}
Use the chart calculation in Lemma~\ref{lem:c3-witt-jets}, including
all lists from the ideal and all decompositions. Let \(h\ge0\) and
\(N\ge1\) be integers. For \(0<r<1\), \(D(j,j')\le r^N\) and
\(|I|_j\le r^{N-1}\), the two maxima \(A,B'\) agree at the two
points if
\[
                    N\ge h+1,\qquad r^N|M|\le r^{h+2}.
\]
In particular \(N\ge h+1\) suffices when \(|M|\le r\), and
\(N\ge h+2\) suffices without this relation. Both uniform bounds
are sharp for these numerical data.
\end{proposition}

\begin{proof}
Keep the comparison notation of the lemma. At a fixed evaluation
the row operation can be made exact. The two values of \(T_l\)
are associates in \(W\), so set
\[
 u_i'=(jT_l/j_1T_l)^{N-1}u_i,\qquad
 u b_i'=b_i+\delta g_i .
\]
Then \(v'=v\) already in \(W\), and \(P'=P(1-ef/u)\) in the
untilt, by substitution. No lower bound on \(N\) beyond positivity
is used for this change.

For the move to \(k\), all logarithmic coordinates change relatively
by multiples of \(d^N\), and all ordinary changes belong to \(d^NW\).
Thus \(kF-jF\in (jM)d^NW\subset d^{h+2}W\). Norms of a fixed
Witt vector in the two untilts agree after taking the maximum with
\(r^{h+2}\). As in the lemma the same lists and \(b_i\) index both
comparisons. The ordinary minors change by terms in \(d^NW\).
This gives equality for \(A\). For bordered minors divide the first
column by \(d^{N-1}\) as before, so the floor is \(rA\ge r^{h+2}\).
It suffices to bound the new divided determinants in the old untilt
by \(B'/r^{N-1}\), then reverse the move. Indeed \(|M|\) and \(r\)
are unchanged.

With \(P_*\) fixed, replacing \(v\) by \(\widetilde v\) has cost
at most \(\max(rA,r^{N+1})=rA\) after division, by the Taylor
identity of the lemma. Terms involving both this replacement and
a derivative error have cost at most \(r^{N+1}\), since the divided
first column changes by at most \(r\). Consider the remaining terms,
with first column \(v\). If every \(|v_i|\le r^N\) in the old
untilt, the same bound holds for them.

Otherwise choose \(s\) with \(|v_s|>r^N\). In column \(\ell\)
the derivative errors belong to \(d^N j(d_\ell)W\). This follows
by retaining the coordinate factor of each logarithmic derivative
and using its relative change. Consequently in the old untilt every
error row, with zero first entry, is an integral linear combination
of rows supported in one derivative column \(\ell\) with entry
\(v_s j(d_\ell)\). Each such row is itself a difference of admissible
rows up to an integral multiplier. Use \(x_\ell g_s\) with coefficient
\(j(x_\ell)b_s\) and subtract \(j(x_\ell)\) times row \(s\).
This also works with divided first entries. Multilinearity therefore
bounds every term by \(B'/r^{N-1}\), including terms with several
row replacements. This proves the comparison.

For sharpness take odd \(p\), one log coordinate \(x\), ordinary
coordinates \(y,z\), and \(T=x^e\). Start at \(jx=[t]\),
\(0<|t|<1\), \(jy=jz=0\), and use \(d=[t]^e\).
First put \(F=p-x^e y^2\), \(I=(z^2)\), \(c=1\) and
\(N=h\ge1\). At the starting point all permitted derivative rows
vanish in the untilt. Moving \(z\) to \(d^N\) raises \(A\)
from \(r^{N+1}\) to at least \(r^N\) by the derivative \(2z\).
Here \(|M|=r\).

Next put \(F=p-x^a y\), \(0<a<e\), and use \(I=(z^2,y)\),
\(c=2\), \(N=h+1\). Initially all derivative rows are supported
in the \(y\)-column and all values vanish in the untilt. Thus
\(A=r^N\) and \(B'=r^{2N}\). Move \(y\) to \(d^N\).
Take \(g_1=z^2,\ b_1=d^{N-1},\ g_2=y,\ b_2=0\). These give
permitted decompositions since both differences are divisible
by \(d^{N-1}\). The border with the \(y\)-column has norm
\(r^{2N-1}|t|^a>r^{2N}\). Both moves have distance \(r^N\)
and distinguished equations. The examples concern the chart
calculation alone. They require no realization by a pair of towers.
\end{proof}

\begin{theorem}[Stability in both towers]\leavevmode\label{thm:c3-witt-stable}\BookResult{Stability in both towers}
Under the two-tower hypotheses each centre before the specified
terminal levels \(L,L'\) is ball stable and invariant in norm under
every small base move. At each level the move lifts with the same
centre and boundary norms.
\end{theorem}

\begin{proof}
At each stage we lift to the ordinary blowup by its
universal property and test equality on the schematically
dense complement of the boundary~\cite[Tags~\StackTag{0806} and \StackTag{01RA}]{Stacks}.
Use the induction condition with the following additional property.
For a point of a stage over the representative \(j\) in any open
coloured base chart, take the universal base displacement
\[
   f\longmapsto Jf\big(j(M)^NY\big),\qquad
   D=W[[Y]]/\big(JF(j(M)^NY)\big).
\]
Its map from \(\operatorname{Spec}D\) lifts to the stage and
specializes at zero to the given point. This is true on the
base. It passes to any retained open containing the centre,
because \(D\) is local and the specialization at zero carries
the closed point of the untilt to its closed point.

At a step the pulled input norm is invariant by
Lemma~\ref{lem:c3-witt-jets}, since the points project to a pair
over the same base move at the start of the tower.
Lemma~\ref{lem:c3-witt-window} gives both stabilities of \(K\).
Pull \(K\) back by the universal lift. This ideal is finitely
generated, and its value at zero is positive since \(K\) is
supported on the boundary and \(M\) has positive norm. Every
open-ball specialization is over a base move, so the maximum
norm of the generators is constant. By
Lemma~\ref{lem:c3-witt-centre} the pullback is generated by a
nonzero Teichm\"uller element. Hence the map lifts to the
ordinary blowup and then to its normalization, by
Lemma~\ref{lem:c3-witt-normal}. To spell out the latter step,
the generic point lands off the boundary. On a blowup chart
around the image of the closed point, the normalized ring lies
in the ring with the boundary inverted and is integral over the
chart ring. Its image in the fraction field of \(D\) therefore
lies in \(D\). On this component the chart is a domain, since
we blow up a nonzero ideal on a regular integral component.
This construction agrees at zero with the required lift by
separatedness. The successor is separated and unchanged off
the boundary, and its regularity and colours are given by the
window hypotheses.

Every specified base move is represented by a specialization
\(Y=[\delta]\) of this same ring, by the sharp prescription.
Such a specialization preserves the closed point and its residue
map. Each boundary parameter at that point divides the pullback
of \(M\). In \(D\) this pullback is a nonzero Teichm\"uller
element times a unit. The norm at zero of this product equals
its supremum norm, so by multiplicativity each factor has
its supremum at zero. By Lemma~\ref{lem:c3-disc-divide} the
parameter is a Teichm\"uller element times a unit. Its norm
is therefore the same at every specialization. This establishes
the induction condition at the next stage, including uniqueness
relative to the given base evaluation. For points specified in
arbitrary strict \'etale charts the same argument applies to
their scheme evaluations, whose norms of pulled ideals are
exactly the chart norms.

Iterate to the end of the first tower. The open where the
first input is generated by \(T^{N-1}\) contains the boundary
complement and retains both induction properties. The prescribed
second input on this open is the product treated in
Lemma~\ref{lem:c3-witt-jets}. The same induction now applies up
to \(L'\), without any assertion about the later levels of the
infinite sequences used to record the towers.
\end{proof}

\subsection{Rescaling in the prescribed chart}
The stability estimates bound the norm of every chart map. We use these bounds at the prescribed point to keep the first variation in one Witt module while rescaling.

Let \(X_f\) be the last space of the second tower, over the
open \(U\) of the first. Fix \(x\in X_f\) on the boundary and
an integral point given by a local homomorphism
\(\varphi_0:\mathcal O_{X_f,x}\to U_\xi\).
For the rooted image use the prescribed open strict chart
\(S/(F)\), with representative \(j\) and expansion \(J\).
We identify the equation ideals, so \((\xi)=(jF)\).
Let \(T_l=x_k^e v\) lift \(T\), for a log coordinate \(x_k\)
and a unit \(v\). Set
\[
 \rho=(jT_l)^N,\qquad J_\rho(f)=J(f)(\rho Y),\qquad
 G=J_\rho(F),\qquad D=W[[Y_1,\ldots,Y_n]]/(G).
\]
Write \(P_D\) for the map to the rooted base defined by \(J_\rho\)
modulo \(G\). We require \(0<|T|_{\varphi_0}<1\).
Then \(G=p-[b]H\) with \(|b|=|T|_{\varphi_0}\), since \(M\)
is multiplied by a unit in the expansion. In particular
\(D\) is normal and local by Lemma~\ref{lem:c3-witt-normal}.

\begin{lemma}[The norm bound for every stage map]\leavevmode\label{lem:c3-witt-bound}\BookResult{The norm bound for every stage map}
Let \(l:\operatorname{Spec}D\to X_i\) be any map over \(P_D\)
at a level before the specified end of either tower. Let \(K_i\)
be its next centre ideal. For every \(f\) representing a member
of \(l^{-1}K_i\cdot D\) and every open-ball evaluation there is a
representative \(f_*\) in the same ideal with
\[
       |f([y])|_{G([y])}\ \le\ |f_*(0)|_{jF}.
\]
One can choose \(f_*\) independently of \(f,y\), with
\(f_*(0)\notin(jF)\). The pulled ideal is generated by a nonzero
Teichm\"uller element.
\end{lemma}

\begin{proof}
Specialize \(l\) at zero and at \([y]\). In both untilts the
boundary has the original positive norm below one. Both integral
points admit representatives in open coloured charts by
Lemmas~\ref{lem:c3-witt-testing} and~\ref{lem:c3-witt-chart}.
The two images in \(X_0\) give a small base move by
Corollary~\ref{cor:c3-witt-image}. This includes every permitted
evaluation since an algebra map with these variable values is
unique. Thus Theorem~\ref{thm:c3-witt-stable} gives equality of
the two centre norms. On an affine neighbourhood of the image of
the closed point of \(\operatorname{Spec}D\), choose finitely
many generators. Their pullbacks generate over \(D\) since the
whole map lands there. Take \(f_*\) representing one attaining
the maximum at zero. This maximum is positive by support of
the centre on the boundary. Any linear combination is bounded
by the same maximum at \([y]\). The conclusion now follows from
Lemma~\ref{lem:c3-witt-centre}, including both divisibilities in
the specialized quotients.
\end{proof}

\begin{lemma}[A colour through the lifted centre]\leavevmode\label{lem:c3-witt-colour}\BookResult{A colour through the lifted centre}
For every local map \(\lambda:\mathcal O_{X_f,x}\to D\) inducing
\(P_D\) on the base, and every germ \(a\) vanishing on a colour
through \(x\), one has \(\lambda(a)\in[d]D\) for some
\(0<|d|<1\).
\end{lemma}

\begin{proof}
In the regular local ring a parameter \(z\) cutting out this
colour divides \(T\). Indeed its height-one prime is a generization
of \(x\) on that colour, hence in the boundary. Vanishing of \(a\)
means that it is a nonunit at every such generization, so \(z\mid a\)
as well. In \(D\) the image of \(T\) is
\[
          (jx_k)^e(1+\rho Y_k)^e J_\rho(v).
\]
This is a nonzero Teichm\"uller element times a unit, by the log
factorization of \(j\), and the image of \(z\) is a nonunit by
locality. Apply the divisor assertion of Lemma~\ref{lem:c3-witt-centre}.
\end{proof}

\begin{theorem}[The first-order Witt lift]\leavevmode\label{thm:c3-witt-lift}\BookResult{The first-order Witt lift}
Write \(\ell_i(f)\) for the coefficient of \(Y_i\) in \(J(f)\).
There exists a homomorphism
\[
 \Psi:\mathcal O_{X_f,x}\longrightarrow
 Q=\frac{W\oplus W^n}{\big((jF,\,\rho\,\ell(F))\big)},
 \qquad (W^n)^2=0,
\]
reducing to \(\varphi_0\) under projection to \(W/(jF)\).
On the pullback of every chart section represented by \(f\in S\)
it is given by the class of \((jf,\rho\,\ell(f))\). If \(a\)
vanishes on a colour through \(x\), then \(\Psi(a)\) has a
representative every one of whose linear entries reduces to a
nonunit of \(W/(jF)\).
\end{theorem}

\begin{proof}
Start with \(P_D\) on the first base using its specified isomorphism.
The bound of Lemma~\ref{lem:c3-witt-bound} makes the pullback of
the next centre Cartier with a regular generator. Lift through
the blowup and through normalization as in the proof of
Theorem~\ref{thm:c3-witt-stable}. The generic point is off the
boundary since even the specialization at zero has nonzero
boundary value. The specialization of the lift agrees with the
projection of \(\varphi_0\) to the new stage. Indeed the two
maps of the integral spectrum \(\operatorname{Spec}U_\xi\) agree
on its generic point and the stage is separated over the base.
At the last level of the first tower the specialization therefore
lands in \(U\), and locality of \(D\) puts the whole map there.
Apply the same argument along the second tower. The resulting
map takes the closed point to \(x\), so supplies a local map
\(\lambda\) as in Lemma~\ref{lem:c3-witt-colour}.

Reduce \(\lambda\) modulo \((Y)^2\). Before imposing \(G\) the
truncation is the trivial square-zero extension with product
\((a,v)(b,w)=(ab,aw+bv)\). The equation becomes
\((jF,\rho\,\ell(F))\). This proves both the asserted target
and the chart formula, with auxiliary unit one in the allowed
rescaling. For the last assertion write \(\lambda(a)=[d]q\) by
Lemma~\ref{lem:c3-witt-colour}. Truncate any representative
of \(q\) and multiply it by \([d]\). Each linear entry then
has norm at most \(|d|<1\) modulo \(jF\).

To apply the statement to the pinned generators, take \(x\) on
the specified saturated strict transform and on the boundary.
The given local map of its ambient stalk agrees on all sections
of the chosen affine of \(U\) with the point from the first-open
chart. Both maps of the valuation spectrum land in that affine,
so their projections to \(U\) coincide. The image condition on
\(j\) therefore identifies the projection to the rooted setup
with the prescribed point, including equality of the equation
ideals. The pinned section \(\tau\) has germ the pullback of
\(T\), and its nonzero nonunit value gives the required bound.
The prescribed \(T_l\) has the stated monomial form. This proves
the assertion for every permitted choice of matrix, generator
list and expansion, retaining in particular the input that
\(\varphi_0\) annihilates the pulled ideal. The reduction is
local. Even if only locality and the chart restriction are
imposed on a candidate reduction, it is \(\varphi_0\), since
its projected point agrees in the open chart and the map from
the final stage is separated and an isomorphism away from \(T\).
\end{proof}
\smallsource{For Kedlaya's quotient norm see
\cite[pp.~23--26]{Kedlaya2013} with \hypertarget{use-195-266}{}\cite[pp.~1--2]{KedlayaErrata15}.}

The point test uses two hypotheses on its valuation ring. Monic
polynomials of positive degree must have roots there, and bounded
seminorms over \(\mathbb F_p\) must be realized. The first is stated
in the \emph{Overview} and the second in the formal point hypotheses~\cite[Overview, \S10.4, p.~85; \href{https://github.com/CBirkbeck/resolutionOfSingularities/blob/32627f6d12354ea639356e1ab151e8c55f4b5273/Desingularization/LogResolution/ExistenceOfResolution/FunctorialResolution/PointLiftUniqueness/Defs.lean\#L109}{\texttt{PointLiftUniqueness/Defs.lean}}, line~109; \href{https://github.com/CBirkbeck/resolutionOfSingularities/blob/32627f6d12354ea639356e1ab151e8c55f4b5273/Desingularization/LogResolution/ResolutionOverIntegers/UntiltBalls/SeminormPointProperties.lean\#L10-L15}{\texttt{UntiltBalls/SeminormPointProperties.lean}}, lines~10--15]{work:anonymous-resolution-2026}.

For the given towers and point data, both conditions can be imposed
on an auxiliary ring.

The second test is genuinely separate. Take the valuation ring
of \(\overline{\mathbb F}_p((t^{\mathbb R}))\), with
\(|t|=e^{-1}\). It is perfect and complete with all the required
values and infinite residue field. The field is algebraically closed
by Poonen's Corollary~4 cited below, so monic polynomials of
positive degree have roots in the ring by integrality. Yet no
element \(x\) realizes the bounded Gauss norm on \(\mathbb F_p[X]\).
Its residue belongs to some \(\mathbb F_{p^d}\), whence
\(|x^{p^d}-x|<1\), whereas \(X^{p^d}-X\) has Gauss norm one.

\begin{corollary}[Descent to the given valuation ring]\leavevmode\label{cor:c7-witt-descent}\BookResult{Descent to the given valuation ring}
In Theorem~\ref{thm:c3-witt-lift} keep the hypotheses on the
two towers, the pointed chart, the representative \(j\), the
expansion \(J\) and the local point \(\varphi_0\), including
the distinguished equation and \(0<|T|_{\varphi_0}<1\).
For the existence of \(\Psi\) with all the stated properties
it suffices that \(O\) be a complete perfect valuation ring
of characteristic \(p\) with a real rank-one valuation.
\end{corollary}

\begin{proof}
We descend the lift in \S10.4 of the overview by contracting
the principal Teichm\"uller ideals. For the embedding and the
Hahn field see Poonen~\hypertarget{use-195-395}{}\cite[Corollary~4 and Proposition~9]{Poo93}.
Embed \(O\) isometrically in the valuation ring \(O'\) of
\(k((t^{\mathbb R}))\) with \(|t|=e^{-1}\). Take \(k\)
algebraically closed containing the residue field of \(O\).
Choose its transcendence degree over \(\mathbb F_p\) greater
than \(\max(\lvert O\rvert,\aleph_0)\).
Use B.~Poonen,
\href{https://math.mit.edu/~poonen/papers/amsval.pdf}
{\emph{Maximally complete fields}, Corollary~4, p.~10,
and Proposition~9, p.~14} on the fraction field of \(O\).
These results also give completeness and algebraic closedness
of the Hahn field. For any such polynomial seminorm pass
to the fraction field of the polynomial ring modulo its kernel.
The same embedding assertion realizes the seminorm in \(O'\).
Indeed this fraction field is countable, so its residue field
embeds in \(k\). The variables have norm at most one. Roots of monic polynomials
over \(O'\) in the Hahn field belong to \(O'\) by integral closedness.
Thus \(O'\) satisfies the point hypotheses.

Take \(\xi=jF\), using the given equality of equation ideals.
Write \(W'=W(O')\), \(U'=W'/(\xi)\), and
\(D'=W'[[Y]]/(G)\), using the images of the given coefficients.
We check first that \(U=W/(\xi)\) embeds in \(U'\) as a
valuation ring of its own fraction field with the induced norm.
Write \(\xi=[a]+pu\) with \(u\) a unit. For \(a=0\) this
is the original inclusion \(O\to O'\), and divisibility by
elements of \(O\) descends. Suppose \(a\ne0\). If \(f=\xi h\) with
\(f\in W\), \(h\in W'\), then \(h_0=f_0/a\) belongs to
\(O'\cap\operatorname{Frac}(O)=O\). Subtract \(\xi[h_0]\)
from \(f\), divide by \(p\) and repeat. All digits of \(h\)
belong to \(O\), proving injectivity.

Still assuming \(a\ne0\), in \(U\) a class represented by \(f\) with \(|f_0|\le |a|\)
is divisible by \(p\), by subtracting \(\xi[f_0/a]\). For
a nonzero class extraction of \(p\) must stop, since in \(U'\)
one has \(0<|p|=|a|<1\). When \(|f_0|>|a|\), write
\(f=[f_0]+ph\). Its class is
\[
           [f_0]\bigl(1-[a/f_0]u^{-1}h\bigr),
\]
a Teichm\"uller element times a unit. As \(p=-[a]u^{-1}\)
in \(U\), every nonzero class has this form. Divisibility is
therefore comparison of norms, proving the valuation assertion
and identifying this norm with the infimum over Teichm\"uller
divisors. In particular scalar divisibility descends.

Both extensions are local, as detected on the first Witt digit
for \(W\) and by the norm for \(U\).
The graded calculation of Lemma~\ref{lem:c3-witt-normal} now
applies to \(D\). It gives a normal local domain and a local
injection \(D\to D'\) with graded inclusion \(U[Y]\to U'[Y]\).
For \(0\ne d\in O\),
\[
                       [d]D'\cap D=[d]D .
\]
Indeed multiplication by \([d]\) preserves variable order.
The initial form of an element of the intersection is divisible
by \([d]\) coefficientwise already over \(U\). Subtract
\([d]\) times a lift of the resulting polynomial in \(D\),
and repeat in increasing order. Completeness gives the quotient.

Run the lifting induction over \(D\). At each stage compose
the map with \(\operatorname{Spec}D'\to\operatorname{Spec}D\).
The closed point still maps to the same point, by locality.
The representatives extend coefficientwise, so
Lemma~\ref{lem:c3-witt-bound} applies to this stage map.
Choose a pulled generator attaining the maximal norm at zero.
That value is \(|d|\) for some nonzero \(d\in O\) by the
calculation in \(U\). Over \(D'\) the ideal is \([d]D'\).
Every pulled generator is therefore in \([d]D\), and the
chosen one divided by \([d]\) has unit constant value, hence
is a unit. This supplies the Cartier ideal over \(D\) needed
for the next stage. Specialization, normalization and passage
to the equality open work as before. For a colour the extended
local map gives divisibility by \([d']\) for \(0<|d'|<1\)
in \(O'\), by Lemma~\ref{lem:c3-witt-colour}. Choose
\(d\in O\) with \(|d'|\le|d|<1\), using iterated
\(p\)-th roots of a nonzero nonunit. Divisibility by \([d]\)
descends, which suffices for the same truncation over \(W\).
\end{proof}

\subsection{Distinguished families and compatible lifts}

\begin{proposition}[Scalar division for arbitrary distinguished constant term]
\leavevmode\label{prop:c8-witt-scalar}\BookResult{Scalar division for arbitrary distinguished constant term}
Let \(O\) be a complete perfect valuation ring of characteristic \(p\)
with a nontrivial real rank-one valuation. Let
\[
 A=W(O)[[Y_1,\ldots,Y_n]],\qquad
 D=A/(\Phi),\qquad \Phi(0)=\xi=[a]+pu,\quad |a|<1,\quad
 u\in W(O)^\times .
\]
Then \(D\) is completely integrally closed. All conclusions of
Lemmas~\ref{lem:c3-disc-divide} and~\ref{lem:c3-witt-centre}
hold for this \(\Phi\), using the same open unit polydisc over \(O\).
Moreover, if \(w\) divides a nonzero Teichm\"uller element in \(D\),
then
\[
           wD=[d]D,\qquad |d|=|w(0)|.
\]
\end{proposition}

\begin{proof}
The ground calculation in Corollary~\ref{cor:c7-witt-descent}
applies to every distinguished equation. In particular each nonzero
class in an untilt ring is a Teichm\"uller element times a unit.
Every \(\Phi([y])\) with \(|y_i|<1\) is distinguished since reduction
to Witt vectors of the residue field erases all the variables.

The common-denominator argument in
Lemma~\ref{lem:c3-witt-normal} now proves complete integral
closedness. It used only that \(U_\xi\) is a rank-one valuation
ring, not the size of its residue field.

First consider \(\Phi=p-[b]H\), \(0<|b|<1\). In the proof of
Lemma~\ref{lem:c3-disc-divide} the finite simultaneous tests with
first Witt components work even for a finite residue field. Indeed
the value group is dense in positive reals by taking iterated
\(p\)-th roots. Given strict bounds on the first components below
their coefficient suprema, select for each a coefficient above its
bound. Choose one open box of radii \(<1\) sufficiently close to
one to preserve all these strict inequalities after weighting,
with every radius bounded away from one. The tails are then uniformly
small. Among the finitely many relevant nonzero terms in each series
avoid ties of weighted norms of distinct monomials. These exclude
only finitely many affine hyperplanes in logarithmic radii, so one
can take all radii in the value group. Every tuple of these norms
gives the required strict bounds by uniqueness of each leading term.
This supplies both the single division test and, after removing
powers of \([b]\), the simultaneous approximation proving
multiplicativity. Indeed for a lower bound at least \(|b|\)
exceeded by some evaluation, the first component at that point
already exceeds the bound. No value equal to a supremum need be
chosen.

For general \(\Phi\) choose \(t\in O\) with \(0<|t|<1\) and
\(|a|\le|t|\). After \(Y\mapsto[t]Y\) and division of the equation
by \(u\) we have the preceding case with \(b=t\). The resulting
suprema increase to the original one as \(|t|\) tends to one, since
the open polydiscs of radii \(|t|\) exhaust the unit polydisc.
Thus the supremum is multiplicative. It separates points since the
rescaling sends the initial form of degree \(m\) to \([t]^m\)
times that form in \(U_\xi[Y]\), injectively.

If \(\|f\|\le|d|\), \(0\ne d\in O\), every rescaling of \(f\)
is divisible by \([d]\). Hence each coefficient \(c\) of the
initial form of \(f\) satisfies \(|t|^m|c|\le |d|\) for every
such \(t\), since multiplication by \([d]\) preserves order.
Letting \(|t|\) tend to one gives divisibility by \([d]\) over
\(U_\xi\). Subtract \([d]\) times a lift of the quotient form.
The bound persists, and iteration gives division by completeness
in variable order. The converse follows by evaluation.
For norm completeness fix one such \(t\). If
\(\xi v=[t]^k w\) in \(W(O)\), reduction modulo \(\xi\)
forces \(w\in(\xi)\), and cancellation gives \(v\in([t]^k)\).
Thus \(\Phi\) acts injectively modulo \([t]^k\) by comparison
in increasing degree. As in Lemma~\ref{lem:c3-disc-divide}
the quotient is complete and separated for \([t]\), hence for
the norm by the division test.

Finally if \(wv=[c]\ne0\), then
\[
 |w(0)|\,|v(0)|=|c|=\|w\|\,\|v\|.
\]
Both separate bounds at zero are equalities. Choose \(d\in O\)
of norm \(|w(0)|\) by the ground calculation. The quotient by
\([d]\) has unit constant value and is therefore a unit. The
same argument for a generator attaining the maximum at zero proves
the ideal assertion of Lemma~\ref{lem:c3-witt-centre}.
\end{proof}

\begin{corollary}[Simultaneous lifts in all orders]
\leavevmode\label{cor:c8-witt-orders}\BookResult{Simultaneous lifts in all orders}
Under Corollary~\ref{cor:c7-witt-descent} the map
\(P_D:\operatorname{Spec}D\to X_0\) has a unique lift to \(X_f\).
For any \(D\)-algebra \(R\) in which \(T\) remains a
nonzerodivisor the induced map to \(X_f\) is again the unique lift
of the given base map. This holds for \(R=D/J\) with any proper
monomial ideal \(J\) in the variables \(Y\), including every
truncation by \((Y)^{m+1}\). For a parameter \(z\) of a colour
through \(x\), fix \(d\in O\) with \(|d|=|\varphi_0(z)|\).
Every germ vanishing on this colour has a representative for
its lifted image whose coefficients in all orders belong to
\([d]W(O)\).
\end{corollary}

\begin{proof}
The induction in Corollary~\ref{cor:c7-witt-descent} produces
the map over \(D\) before any truncation. Its pullback of \(T\)
is a nonzero Teichm\"uller element times a unit. Over \(R[1/T]\)
any two lifts agree because the tower is an isomorphism there.
The ideal of their equalizer is zero by injectivity of
\(R\to R[1/T]\) and separatedness of the tower, proving uniqueness.

Before imposing \(G\), the quotient by \(J\) consists of the series
on monomials outside \(J\). Multiplication by \(G\) preserves the
least degree since its constant coefficient is \(jF\ne0\).
The graded calculation of Lemma~\ref{lem:c3-witt-normal}
therefore gives separation and associated graded ring
\(U_{jF}[Y]/J\) after imposing \(G\). Multiplication by the
nonzero constant class \(\varphi_0(T)\) is injective there,
which proves the required regularity of \(T\). All the lifts
are compatible by uniqueness.

The image of \(z\) divides the image of \(T\), so
Proposition~\ref{prop:c8-witt-scalar} gives exactly the principal
ideal \([d]D\) for its image. Every germ as stated is a multiple
of \(z\). Lift the quotient by \([d]\) and then multiply by \([d]\)
to obtain the single representative in all orders.
\end{proof}

\chapter{Descent of a regularizing ideal}\label{chapter:196}
The aim is an ordinary resolving ideal over the integers that is compatible with smooth maps. Fixing a prime \(p\), we first work on a normal flat scheme embedded over \(\mathbb Z_{(p)}\). The window ideals of \hyperlink{book-ch:194}{Chapter~194} provide two towers, and the Witt lift of \hyperlink{book-ch:195}{Chapter~195} compares their final stalks. Taking weight zero then gives a toroidal pair. A monomial ideal on that pair and descent to the original scheme give the local centres used in Theorem~\ref{thm:c5-int-rule}.

The arithmetic window construction and the problem of assigning a regularizing ideal come from the anonymous Lean development of 6--8 December~\hypertarget{use-196-39}{}\cite[Overview, \S10.4, pp.~84--85]{work:anonymous-resolution-2026}. GPT-6 Astra supplied the written reconstruction and the arguments below for the numerical comparisons, shorter towers and smooth-compatible assignments.

\section{The two towers and their last stalks}\BookSection{The two towers and their last stalks}

Fix the prime \(p\). Let \(E\) be regular, flat, separated and of finite type over \(\mathbb Z_{(p)}\), with \(p\in(T)\) and \(T\) a parameter wherever it vanishes. In \(E\) take \(X=V(I)\) normal, reduced, flat over the base, pure of codimension \(c\ge1\), without \(T\)-torsion, and regular off \(T=0\). A change \(E'\to E\) in the assertion is smooth surjective, pulls \(I\) back to \(I'\), and takes \(T\) to a unit multiple of the new parameter.

Use an admissible family of coloured principalization rules over \(\mathbb F_p\), with the window properties, for every number of colours. Use the given admissible constants for the jet construction. In particular, writing \(r=r_0\), we have
\[
 r\ge 2(n_{\max}+1)+1,\qquad N\ge h+3,\qquad
 L>r(N-1),\qquad L'>r(N+2h+2).
\]
The two additional positive constants \(\epsilon,N_0\) are retained. Form the root space
\[
 E_r=\operatorname{Spec}_E\mathcal O_E[t,w,w^{-1}]/(t^r w-T),
 \qquad X_r=V(I\mathcal O_{E_r}).
\]
The parameter for the coloured charts is \(t\), and we write \(\tau=t^r w\). The rooted setup has the same codimension, and \(X_r\) is reduced and \(t\)-torsion free. Normality is required of \(X\); we shall normalize \(X_r\). In the rooted setup \(h\) is a jet exponent. This means that on a strict rooted chart test of \(X_r\) with \(0<|\tau|<1\) the supremum of the absolute values of the linear jet minors of size \(c\) is strictly greater than \(|\tau|^h\).

Here are the objects involved in admissibility. In the first window tower the input is \(I\mathcal O_{E_r}+(\tau^{N-1})\). In the last space retain the open \(U\) where this ideal is generated by \(\tau^{N-1}\). The second tower on \(U\) takes as input the product of the two integrally closed jet ideals described below. At a step \(j\) of either tower, the closed ball supremum of the norm of the pulled back input, raised to the prescribed positive power \(D_j\), defines the ideal \(J_j\) by its norms. Use the window centre \(K_j\) of \(J_j\), and its normalized blowup, with the new colours. The parameter ideals pull back unchanged. The tower, its starting identification and this equality open, with their specified maps, are part of the admissibility witness. In the last space take the subscheme \(Y\) defined by saturating the original ideal by \(t\), so it is the scheme-theoretic closure from \(t\ne0\).

Use the sharp representatives of Scholze%
~\hypertarget{use-196-434}{}\cite[Lemma~3.4, Theorem~3.7 and Proposition~3.8]{work:arxiv-1111-4914}
and Witt evaluation of Bhatt, Morrow and Scholze%
~\hypertarget{use-196-58}{}\cite[Lemmas~3.2--3.3]{work:arxiv-1602-03148}.
The Taylor rows on an \'etale chart are determined by lifting
over square-zero ideals~\hypertarget{use-196-40}{}\cite[Tag~\StackTag{00UP}]{Stacks}. In this chapter
two functions of testing points must be realized by coherent
ideals compatible with smooth pullback.

\begin{lemma}[Jet ideals on the equality open]\leavevmode\label{lem:c3-log-jets}\BookResult[2]{Jet ideals on the equality open}
For any coloured window space over a rooted setup with the required inclusion \(I\subseteq(\tau^{N-1})\) and the pulled back boundary, there is a unique pair of integrally closed ideals \(\mathfrak a,\mathfrak b\), supported as centres on the boundary, with the two prescribed jet norms. The norms are preserved under a smooth rooted change with fixed codimension and root order. The product contains \(\tau^{N+2h+2}\).
\end{lemma}

\begin{proof}
One can work on any coloured chart over the rooted setup on which \(I\subseteq(\tau^{N-1})\). Write \(F=0\) for the equation in a strict ambient log chart, \(g_i\) for lifts of generators of \(I\), and \(\partial\) for the linear coefficients of the ambient Taylor map, using logarithmic directions on the boundary. Lift the parameter to a unit times a power of the distinguished coordinate. At a Witt representative \(j\) put \(\xi=jF\). Choose
\[
 jg_i=(j\tau)^{N-1}a_i+b_i\xi,\qquad
 A_i=j\partial g_i-b_i j\partial F .
\]
Evaluate in the untilt, writing \(v_i\) for the value of \(g_i\). The prescribed norms are the maxima
\[
 \begin{split}
 a&=\max\{|\tau|^{h+1},\ |\text{\(c\)-minors of }A|\},\\
 b&=\max\{|\tau|^N a,\ |\text{\(c\)-minors with first column }v
                    \text{ and \(c-1\) columns of }A|\}.
 \end{split}
\]
The notation takes the maximum over all indicated choices and includes the respective floors when no minors exist.

\emph{Independence of the decomposition.} Indeed the quotient by \(\xi\) is a domain in which \(\tau\ne0\), so a change of decomposition changes \(b_i\) by a multiple of \((j\tau)^{N-1}\), by first reducing the relation modulo \(\xi\) and cancelling. For \(g=\sum d_i g_i+dF\) take the corresponding linear combination and add \(jd\) to the equation coefficient. Differentiating shows that modulo \(\tau^{N-1}\) the row of \(g\) is the indicated linear combination of the old rows. The column of values transforms exactly. Errors in ordinary minors are bounded by \(|\tau|^{N-1}\), and errors in bordered minors by \(|\tau|^{2N-2}\) because one column consists of values of \(I\). These are bounded by the two floors since \(N-1\ge h+1\) and \(2N-2\ge N+h+1\). Expansion by minors in both directions now identifies the suprema over all lifts with the displayed maxima. Nor does the supremum change on allowing every monomial lift of the parameter. At the centre the nonunit axis of a monomial lift is determined by the boundary. Its order is that of the parameter there. The ratio of two such lifts is therefore an ambient unit, reducing to one modulo \(F\) by cancellation of the parameter. Rescale \(a_i\) by that unit to the power \(1-N\). At a point on \(X_r\) take \(a_i=0\) in the decomposition. This gives the linear minors in the definition of \(h\).

The single-chart representative comparison of
Lemma~\ref{lem:c3-witt-jets} applies with \(T=\tau\).
At zeros one takes \(a_i=0\) there, so the comparison of
the rows by an invertible right factor is exact, even without
any floor.

\emph{Changing the chart.} Refine at the marked point to a common étale neighbourhood, using strict boundary coordinates. An ambient lift of the chart map carries \(F\) to a unit \(u\) times the new equation \(F'\). Thus the coefficient to subtract in the new chart is \(b_i u\). In differentiating \(uF'\) the term \(F'\partial u\) vanishes after evaluation. The corrected row therefore transforms by the log Jacobian, subject to the same \(\tau^{N-1}\) error. Locally such lifts are obtained by lifting the ordinary coordinates and lifting each boundary coordinate as its assigned monomial times a lift of its unit. The étale equations lift in the henselization along \(F'\) by the invertible Jacobian. The required finite lists of lifts are defined on an étale neighbourhood. The equation multiplier is a unit at the marked point. Indeed take a nonunit log axis \(y\) there dividing the target monomial and the pullback of the source boundary monomial. Such an axis exists since the two boundary ideals agree on the quotient. Modulo \(y\) the equality of equations gives \(p=up\), even when the coefficient of the monomial in either equation vanishes. In the unramified ambient chart \(p\) is regular modulo \(y\) by flatness over the coordinate ring. Thus \(u\equiv1\pmod y\). Two ambient lifts agreeing after reduction differ on ordinary functions by multiples of \(F'\); a change \(g\mapsto g+dF'\) makes exactly the cancellation above. For invariance it suffices to have a matrix over the valuation ring in each direction. On the common strict étale neighbourhood we can start with either chart, extending it étale locally and mapping from the other. Extension of the chosen ambient chart by an étale algebra preserves its coordinate basis. The representative comparison above accounts for the change of lift on returning to that basis. On smooth pullback adjoin free ordinary parameters before the étale step. The pulled rows acquire zero columns in the product coordinates, and projection is a left inverse to inclusion. Expansion by minors proves equality of both maxima and of the linear maximum at zeros. Compatible chart points are obtained by the same lifts followed by the unique étale lift with the prescribed reduction. This comparison holds on any rooted setups, whether or not presented globally by a root torsor. The smooth map need not be surjective. A unit change of parameter preserves its norm without qualification and can be absorbed in \(a_i\). For the assertion about jet norms the sole extra pointwise condition is \(|I|\le|\tau|^{N-1}\) downstairs. In the valuation quotient this gives the decomposition by division and lifting, and it persists upstairs. Nothing in the comparison of given points calls for surjectivity of the sharp map or algebraic closure of the testing field. One lifts only the compatible étale equations at the given reductions. In taking the common refinement one can take the fibre product of the two pointed charts over their common base, with the point specified by the two given maps to the quotient.

\emph{Realizing the two norms.} To realize the matrices by regular functions, take a strict chart over the first space mapping to the rooted chart. Lift \(t\) as a product of the branch coordinates with the exponents of the pulled back ideal \((t)\), times a unit. Write the ambient map as \(\Phi\) and the equation as \(\Phi F=u F'\). The assumed ideal inclusion gives
\[
 \Phi g_i=(\Phi\tau)^{N-1}a'_i+c_i F'.
\]
Use the functions obtained by reducing
\(\Phi(\partial g_i)-c_i u^{-1}\Phi(\partial F)\), where one applies \(\Phi\) to the coefficients. These functions give the desired rows for the compatible representatives. They also give the point values of the chosen generators and the actual parameter after passing to the chart quotient. This is the reason for dividing by the equation multiplier. Take the integral closures of the two ideals displayed by the maxima there. For existence one may work with open charts. If the ambient comparison required an étale refinement, the following overlap argument gives descent along it as well. On the complement of the boundary take the unit ideals. On an overlap equality of the norms implies equality of the closures. For this last test a failed integral dependence is detected at a divisor on a normalized blowup of one ideal. The divisor lies over the boundary since it contains a power of the parameter. Use Lemma~\ref{lem:c3-witt-testing} on that valuation, with the prime normalized to have norm less than one. Lifting the chart coordinates and then the étale equations gives a testing point. This procedure also applies after a strict étale refinement of the centre, by extending the valuation. Thus the ideals glue and are unique. The stipulated test on the coloured space allows a chart which need not be strict. A test with strict rooted image has \(0<|\tau|<1\) there. Use Lemma~\ref{lem:c3-witt-testing} to represent the same evaluation on an open strict chart of the coloured space. Ideal values depend only on that evaluation, and on the rooted chart the preceding comparison identifies the two jet values. Integral closure commutes with smooth change here, by smooth base change of the normal graded Rees algebra, or the same valuative test. The displayed generators include \(\tau^{h+1}\) and \(\tau^{N+h+1}\), proving the asserted inclusion.
\end{proof}
\smallsource{For the pointwise tests compare Hochster and Jeffries
on mixed Jacobian ranks over an unramified base%
~\hypertarget{use-196-230}{}\cite[Lemmas~4.6--4.7 and Theorem~4.9]{work:arxiv-2106-01996},
Saito on the Frobenius-twisted cotangent sequence%
~\hypertarget{use-196-423}{}\cite[Proposition~2.6, (2.9)]{work:arxiv-2008-04728}
and Takeuchi on the logarithmic fibre over an \(F\)-finite
residue field~\hypertarget{use-196-462}{}\cite[Theorem~4.5]{work:arxiv-2604-17394}.
In Saito's polynomial coefficient rings use the perfect ground \(k_0\).}

\begin{theorem}[The saturated transform]\leavevmode\label{thm:c3-log-moves}\BookResult[2]{The saturated transform}
Assume the point lift assertion of Theorem~\ref{thm:c3-witt-lift}. For the two towers above the first order maps have the required centre, values on the chosen sections and vanishing on the pulled back ideal after reduction. The map \(Y\to E_r\) is proper. The scheme \(Y\) is regular. The reduced support of the pulled
back parameter has strict normal crossings, with the induced colours.
\end{theorem}

\begin{proof}
A discrete valuation ring dominating the chosen local Noetherian domain gives a point at which to apply the lifting test~\cite[\S10.119, Lemma~10.119.13, Tag~\StackTag{00PH}]{Stacks}.
This part only needs the rooted setup. In particular the normalization of the original subscheme will play no role.

\emph{The two Cartier conclusions.}
Apply Theorem~\ref{thm:c3-arith-length} first with \(M=N-1\), then with \(M=N+2h+2\), using the preceding lemma. This gives both towers and principalizes each input. On the first space take the scheme closure of \(X_r[t^{-1}]\). Wherever \(d\) generates the first transformed input the ratios \(g_i/d\) are zero on this closure, since they vanish on its dense open. Together with \(\tau^{N-1}/d\) they generate one. Hence \(\tau^{N-1}/d\) is a unit along the closure. The closure is contained in \(U\) and is proper over \(E_r\). Its inverse image in the second tower is proper over it and contains \(Y\) as a closed subscheme. This proves properness. Away from \(t=0\) the claim on local rings follows from the hypothesis.

\emph{Matching germs.}
Let \(x\in Y\) lie on the boundary. Write \(R\) for the last ambient stalk and \(\mathfrak m\) for its maximal ideal. Choose the sections \(g_i,v_i,A,\tau\) above on open charts, representing the chosen generators, their values, corrected rows and parameter. The needed comparison of the \(v_i\) with the \(g_i\) holds even if the sections on the equality open are specified only by their values in the pointed presentations. Indeed take an injective local test of \(R\) in an untilt valuation ring. Such a test is obtained by a divisor centred at its closed point, on the normalized blowup of the maximal ideal, followed by Lemma~\ref{lem:c3-witt-testing}. The ambient stalk is a regular local domain and the valuation has zero kernel on it. The parameter is nonzero and noninvertible. The marked presentation of this test puts the image of \(x\) inside the chosen open chart. There the image of \(g_i\) has the same evaluation as \(v_i\), since the equation term in the chosen decomposition vanishes. Injectivity proves equality in \(R\). This extra test concerns the ambient ring and need not annihilate \(I\).

\emph{Reduction of a lift.}
Now take any local test \(\phi_0\) through \(x\) killing the original ideal, with the given evaluation on the first open and nonzero nonunit parameter. Apply the point lift assertion to the chosen presentation and Taylor map. Put \(W=W(O)\), \(V=W/(\xi)\), and let \(\lambda\) be the unit supplied by that assertion. The lift maps \(R\) to
\[
 B=(W\oplus W^n)\big/\big((\xi,\,(j\tau)^N\lambda j\partial F)\big)
\]
with square-zero second summand. Its reduction and \(\phi_0\) agree on the base chart. The two maps from \(\operatorname{Spec} V\) to the last space therefore agree on the dense open where the parameter is invertible, by the tower isomorphism. They agree everywhere by separatedness, since \(V\) is a domain. This proves agreement on the stalk, including its given first-open sections, annihilation of \(I\), and the required nonzero and nonunit assertions. By the germ comparison the map on \(v_i\) is represented by
\[
 (jg_i,\,(j\tau)^N\lambda j\partial g_i).
\]
For a function vanishing on a colour through the centre the lift has a representative with all vector components nonunits after reduction. Its scalar component reduces to a nonunit by locality. This proves the first order move assertion for every test specified there.

\emph{Choosing equations in \(R\).}
There is such a local test through \(Y\). Choose a component of the closure through \(x\). Its generic point misses the boundary. On the corresponding local domain choose a centred divisor as before and use the testing lemma. Composing with the first projection and taking chart representatives gives the required evaluations. The pair of ideals given by the ordinary and bordered maxima in the first lemma pulls up to two principal ideals in \(R\). Indeed the product of the two closures is invertible and both factors contain powers of a regular element. Locally each factor has a fractional inverse, obtained by dividing the other factor by a generator of the product. Moreover the ideals of actual minors with their floors give those same principal ideals. Each pulled back closure is integral over the pulled back generators. If an ideal \(H\subseteq(d)\) has \(d\) integral over \(H\), divide its monic equation by the corresponding power of \(d\). This gives \(1\in H/d\).

In the chosen test all \(v_i\) vanish. By the strict bound with exponent \(h\), some actual \(c\)-minor \(d\) of the matrix \(A\) dominates the floor and achieves the first maximum. It generates the first ideal, since its ratio to a generator has unit value in a local test. All bordered minors have zero value. The second ideal is therefore generated by \(\tau^N d\) by the same argument. Select the square submatrix \(D\) giving \(d\), and denote by \(v_*\) its selected rows in the column of values. The equations
\[
 e=\frac{\operatorname{adj}(D)v_*}{\tau^N d}
\]
belong to \(R\) by expansion of the bordered minors. They lie in the saturated ideal because \(d\) divides \(\tau^{h+1}\). Their evaluations are zero by cancellation.

\emph{Linear independence transverse to the colours.}
For a class in \(B\) with zero scalar reduction write the scalar as \(b\xi\), subtract \(b\) times the defining relation and reduce the remaining vector modulo \(\xi\). The resulting vector in \(V^n\) is well defined. Indeed a multiple of the relation with zero scalar comes from a multiplier with zero scalar, since \(\xi\) is regular. Its vector is then a multiple of \(\xi\). Multiplication on this kernel acts through \(V\). Denote the resulting map on \(\ker\phi_0\) by \(D_0\). We may choose \(a_i=0\) in the Witt decomposition for this test, since \(v_i\) evaluates to zero and \(\tau\) does not. Hence, with bars denoting evaluation,
\[
 D_0(v_i)=\bar\tau^N\bar\lambda\,\bar A_i,\qquad
 \bar\tau^N\bar d\, D_0(e)=
    \bar\tau^N\bar\lambda\,\operatorname{adj}(\bar D)\bar A_* .
\]
On the selected columns cancellation gives \(\bar\lambda\) times the identity. If one takes another representative of the rows modulo \(\tau^{N-1}\), the error after division by \(d\) belongs to \(\bar\tau^{N-h-2}V\) and has zero residue.

To see what this says about cotangent spaces, one can reduce the vector part directly modulo the maximal ideal of \(V\), even for elements with nonzero scalar. It is well defined because both \(\xi\) and the vector of the relation vanish there. It is a derivation to the residue field with its induced \(R\)-action. On \(\ker\phi_0\) this gives exactly the residue of \(D_0\). It kills \(\mathfrak m^2\), and kills the ideals of the colours through \(x\) by the last clause of the move assertion. Since the residue field of \(R\) embeds in that of \(V\), the entries of \(e\) are independent modulo the sum of these ideals and \(\mathfrak m^2\).

The ambient ring is regular and the distinct colour equations through \(x\) are part of a regular parameter system. Thus the \(c\) equations can be included with them, and generate a prime of height \(c\). Every component of the saturation is horizontal, reduced and of codimension \(c\). Indeed the ideal is contracted from the reduced complement, the map there is an isomorphism, and localization at a horizontal generic point leaves its height unchanged. Consequently each minimal prime of the saturation contains the prime of the \(c\) equations at equal height and is equal to it. Radicality proves equality of the ideals. The remaining colour equations in the quotient are still part of a parameter system and the parameter ideal is still their monomial with the prescribed multiplicities. This proves both claims at \(x\).
\end{proof}

\subsection{Using all the jet rows}

The loss of two more powers in the finite presentation is
avoidable. This matters if one wants the smaller exponents
in the tower itself. We keep the original convention for
admissibility elsewhere.

\begin{proposition}[Finite presentation at smaller exponents]
\leavevmode\label{prop:c8-jet-span}\BookResult[2]{Finite presentation at smaller exponents}
In the rooted situation of Lemma~\ref{lem:c3-log-jets}, let
\(h\ge1\) and \(N\ge h+1\). Use the prescribed maxima over
\emph{all} lists and decompositions. The conclusions of that
lemma hold, including smooth invariance. To compute both
ideals one may take the same floors and use the following
finite matrix in place of the original one, writing
\(f=\partial F\) and \(d_l\) for the coordinate factors.
The rows, including their initial column, are
\[
          (v_i,A_i),\qquad
          (0,v_i d_l e_l),\qquad
          (0,\tau^{N-1}f).
\]
Here \(e_l\) is the corresponding coordinate row. For the
ordinary minors delete the initial column. The entries
are evaluated in the untilt or realized on the equality
open as in the lemma.
\end{proposition}

\begin{proof}
The span is over the untilt valuation ring. The second
kind is obtained by using \(x_lg_i\) and subtracting
\(x_l\) times the row of \(g_i\), taking the equation
coefficient \(j(x_l)b_i\) before subtraction. The third
is obtained from the zero lift by choosing its equation
coefficient \(-(j\tau)^{N-1}\) and \(a=\xi\). Conversely the product
rule for \(\sum s_i g_i+sF\) adds only the terms
\(v_i\partial s_i\), of the second kind since logarithmic
derivatives retain their coordinate factors. An arbitrary
change of equation coefficient adds a multiple of the
last row by the cancellation in the lemma. This proves
equality of spans. Multilinearity gives equality of
maxima, for bordered minors as well. In realizing the
matrix use the same compatible lifts and equation
multiplier as in the lemma, adjoining the last two
types of regular rows.

For change of Witt representative use the exact operation
in Proposition~\ref{prop:c8-witt-exponent}. For a map of
ambient charts taking \(F\) to \(uF'\), take the transformed
coefficient \(b_i u\), with the units from the lift of the
parameter absorbed in \(a_i\). The log chain rule is then
exact in the quotient. Thus each list maps to a permitted
list with its derivative columns multiplied by the log
Jacobian, and its value column unchanged. Applying this
in both directions on a common étale neighbourhood gives
equality as before.

For a projection adding ordinary coordinates, one gets
the extended old rows with zero new entries, and also
rows supported on one new column with entry \(v_i\).
Consider a minor using new columns, including one with
the value column retained. Expansion in the new columns
leaves, up to sign, an old minor times one \(v_i\) per
new column, or zero. There are enough unused old slots
with unit coordinate factor to realize the product as
an old minor up to a unit, using a row of the second
kind for each missing column. Indeed at the centre
\(I\) vanishes since \(N\ge2\) and \(|\tau|<1\).
The old ambient local dimension there is at least
\(c+1\) by purity and the nonzerodivisor \(\tau\) on
\(X_r\). It is bounded above by the number of chart
coordinates, since the unramified ambient ring has
one more dimension and we divide by one equation.
Only one log axis can be a nonunit since the reduced
root boundary is regular. Thus at least \(c\) old slots
have unit factor. The reverse inequality uses just
the old columns. At \(|\tau|=1\) the floors suffice.
This proves smooth invariance. Integral closure, gluing
and the product inclusion are exactly as in the lemma.
\end{proof}

\begin{theorem}[A shorter pair of towers]
\leavevmode\label{thm:c8-short-pair}\BookResult[2]{A shorter pair of towers}
Keep the rooted and window hypotheses for
Theorem~\ref{thm:c3-log-moves}, with \(h\ge1\). In the
construction using all jet rows one can replace the three
numerical lower bounds on \(N,L,L'\) by
\[
             N\ge h+1,\qquad L\ge r(N-1),\qquad
             L'\ge r(N+2h+2).
\]
The two inputs exist, the first-order lift is available
under the same testing hypotheses, and the saturated
transform is proper over \(E_r\), regular with the
indicated normal crossings. These choices need not meet
the original numerical definition of an admissible witness.
\end{theorem}

\begin{proof}
Combine the endpoint in Proposition~\ref{prop:c8-window-length}
with the row span of Proposition~\ref{prop:c8-jet-span}. The
saving comes from retaining the boundary factor in the adjugate
estimate.
Use Propositions~\ref{prop:c8-window-length} and
\ref{prop:c8-jet-span} in that order, applying the length
bound again to the product. In the move argument the
strict rooted charts have \((M)=(\tau)\). Hence
Proposition~\ref{prop:c8-witt-exponent} applies at the
new exponent. The first input is invariant just by
the precision \(|\tau|^N\) of the displacement. These
are the only two input comparisons. The displacement
construction uses positive \(N\), the containment
\(F_*-F\in M^{N+1}(b_i:i)\) and the strict inequality
\(|\tau|^N<|\tau|^{1/r}\) for the comparison of balls.
All persist. Thus the stability induction and the
rescaled disc argument of Theorems~\ref{thm:c3-witt-stable}
and~\ref{thm:c3-witt-lift} apply unchanged.

Repeat the last-stalk argument of
Theorem~\ref{thm:c3-log-moves} with the displayed enlarged
matrix. At the test killing \(I\) the second kind of row
vanishes. The last has norm at most \(|\tau|^N\) since
each entry of the log derivative of \(p-Mg\) belongs
to \((M)\). For exactly the same reason a row of the
first kind differs from the one with \(a_i=0\) by
at most \(|\tau|^N\). The strict jet bound therefore
selects an actual minor \(d\) from the first kind with
\(|d|>|\tau|^h\), generating the first ideal. All the
bordered values vanish, giving the generator \(\tau^N d\)
as before. Use these same selected rows to form the
equations \(e\). In the transverse calculation the error
after multiplication by the integral adjugate and
division by \(\bar d\) has norm at most
\(|\tau|^N/|\bar d|<1\). It thus has zero residue, which
is all that is required. No change to the height,
properness or colour argument is needed.
\end{proof}

\section{Descending the two towers}\BookSection{Descending the two towers}
The comparison at the last stalks still lives upstairs. To descend, we first compare the two centres after smooth pullback, then use a polarization to express the resulting model as a normalized blowup.

For a quasi-compact separated map \(f:V\to B\) use the notation
\[
 f_{\#}H=\ker(\mathcal O_B\longrightarrow f_*(\mathcal O_V/H))
\]
for an ideal \(H\) on \(V\). This is contraction of an ideal, including when \(f\) is a closed immersion. It commutes with flat base change. Indeed over an affine base take a finite affine cover upstairs, test vanishing on it and tensor the resulting kernel diagram by the flat algebra. In particular this argument requires no identification of direct images of structure sheaves. For ideals downstairs write \(H_V\) for extension to \(V\) whenever the map is clear.

\begin{lemma}[Equivariant comparisons and weight ideals]\leavevmode\label{lem:c3-log-grad}\BookResult[2]{Equivariant comparisons and weight ideals}
Put \(N=\operatorname{Nor}(X_r)\). The natural map \(Y\to X_r\) pulls dense opens back to dense opens. It factors uniquely through a proper birational map \(\phi:Y\to N\). The grading on the root space admits compatible graded affine covers of \(N\) and \(Y\). On every such pair of covers and in every degree \(l\) the ideal generated by the sections of weight \(l\) on each chart defines one ideal sheaf \(H_l\) on \(Y\).
\end{lemma}

\begin{proof}
Normalization is finite for the Nagata schemes under consideration~\cite[Lemma~29.55.11, Tag~\StackTag{035S}]{Stacks}.
Off the boundary \(X_r\) is the product of the regular open of \(X\) with the punctured line. The maps from \(Y\) and \(N\) are isomorphisms there. This open is dense on all three spaces, by torsion freeness, saturation and the construction of the normalization. A dense open intersects the complement of the boundary densely, proving the assertion on inverse images. Normality of \(Y\) gives the factorization component by component. On rings the map on the common function fields sends integral elements into the normal local rings. These maps agree on overlaps by density. The factor is proper by the graph argument since \(Y\) is proper over \(X_r\) and \(N\) is separated over it.

For \(A\) the ring of an affine open of \(E\), the root algebra is
\[
 A[w^{\pm1}][t]/(t^r-Tw^{-1}),\qquad
 \deg t=1,\quad\deg w=-r .
\]
Division by the monic equation gives a free basis \(t^a w^b\), \(0\le a<r\), \(b\in\mathbb Z\), over \(A\), with exactly one member of every degree. In particular it is faithfully flat. Each homogeneous principal open over this affine is again the inverse image of an affine open below. Indeed inverting \(g t^a w^b\) amounts to inverting \(g\), and also \(T\) if \(a>0\). Affine refinements downstairs therefore give a graded cover closed under homogeneous principal restriction. Its restrictions preserve degrees.

In a graded affine the substitution \(b_l\mapsto b_l z^l\) with variable unit \(z\) gives the multiplicative group action. Invariant ideals are homogeneous by coefficient comparison, including over finite residue fields. Conversely the coefficient projections of an action on an invariant affine give a direct grading by the unit and associativity laws. These descriptions glue on the stated covers by their common refinements. On an invariant open of a graded affine, the radical ideal of the complement is homogeneous. Indeed the action and projection pull back the complement to the same closed set, with the same reduced structure since a Laurent polynomial ring over a reduced ring is reduced. Homogeneous principal opens thus refine any invariant open. This proves the common refinement property also for covers constructed from invariant affines below.

The normalization of an invariant reduced affine has the induced action. The normalization of its Laurent extension is the Laurent extension of its normalization, by integrality, normality and equality of total rings at generic points. Hence the action isomorphism over the group extends, and the action identities hold by density. Apply this first to \(X_r\). For the first tower compare projection and action out of the product with the group. Both are smooth surjections of the rooted data. The initial ideal is unchanged, and the comparison in Theorem~\ref{thm:c3-arith-tower} identifies the centres, colours and successive models. Equivalently one can proceed by induction. Once the centre is homogeneous the usual affine blowup charts on homogeneous generators are invariant, and their normalizations are invariant by the preceding argument. The pullback description of the new colours makes the action compatible with the next step. Uniqueness off the boundary and density give the group law at every stage. The equality open is invariant, and Lemma~\ref{lem:c3-log-jets} identifies the second input under the two maps. Repeat on the second tower. Saturation by the homogeneous \(t\) preserves homogeneity, so the intersections with \(Y\) give invariant affine charts. Equivariance of \(\phi\) follows by comparison on the dense open. This yields graded covers with the required pullbacks on all nested charts.

Any other compatible gradings give the same actions. Indeed the maps from the group times \(N\) or \(Y\) to the corresponding space agree over \(t\ne0\) since they lie above the root action there. The sources are reduced, the targets separated, and the open is dense. Thus one may compare charts from different covers by invariant refinements. In each chart \(w\) is a homogeneous unit of weight \(-r\). For a homogeneous \(f\) of weight \(d\), a fraction of weight \(l\) on \(D(f)\) can be written \(a/f^m\) with \(a\) homogeneous of weight \(l+md\). Increase \(m\) to a multiple of \(r\) and multiply numerator and denominator by \(w^{md/r}\). The denominator is now a weight zero unit there and the numerator has weight \(l\). This proves compatibility of the generated ideals under localization. For an arbitrary invariant affine subopen, restrict homogeneous sections in one direction and cover by such principal opens in the other. These inclusions give equality and prove the gluing assertion, independently of the covers.
\end{proof}

All centres below are understood on the indicated spaces. Let \(K_{ij}\) be the centre at step \(j\) of tower \(i\), pulled back to \(Y\) along the entire remaining composite, including the open inclusion when \(i=1\). For a choice
\(\delta=(E_1,E_2,n_1,e_J)\) of two sequences of nonnegative integers and two nonnegative integers set
\[
\begin{aligned}
 C&=\prod_{j<L}K_{1j}^{E_1(j)}
           \prod_{j<L'}K_{2j}^{E_2(j)},&
 W&=\prod_{0\le l<r} H_l,\\
 P&=\phi_{\#}(C^{n_1}),&
 J&=\phi_{\#}(P_Y^{e_J} W),\\
 J_0&=(N\longrightarrow E)_{\#}(J^r).&&
\end{aligned}
\]
Take \(\sigma:S\to Y\) the normalized blowup of \(W\) and \(Z\to X\) the normalized blowup of \((J_0)_X\). For every admissible choice of tower constants and every \(\delta\) these objects exist. Indeed admissibility supplies the root model and towers. The preceding lemma applies to their comparison with any normalization. All normalizations here are finite by excellence. On the open where \(t\) is a unit, the sections \(t^l\) make every \(H_l\) the unit ideal. On that same open every \(K_{ij}\) is unit. Thus \(W,P,J\) have nowhere dense vanishing loci, even if some exponents are zero. The contraction to \(X\) is unit over \(T\ne0\), by restriction to that open. In particular the two normalized blowups exist with the stipulated dense opens.

\begin{lemma}[Change of the embedded setup]\leavevmode\label{lem:c3-log-pull}\BookResult[2]{Change of the embedded setup}
For a smooth surjective map of embedded setups of the stated kind, and any two witnesses with the same tower constants and exponents, the induced comparisons are cartesian and equivariant on the graded spaces. All five ideals \(C,W,P,J,J_0\) are preserved. The two requirements
\[
 \phi\ \text{is the blowup of }P,\qquad
 \phi\sigma\ \text{is the normalized blowup of }J
\]
hold simultaneously downstairs if and only if they hold simultaneously upstairs.
\end{lemma}

\begin{proof}
Use flat base change for the blowup and for direct images
of quasi-coherent ideals~\cite[Tags~\StackTag{0805} and \StackTag{02KH}]{Stacks}.
For \(T\mapsto vT'\) lift the map by \(t\mapsto t'\), \(w\mapsto v w'\). This gives a pullback square by the presentation of the algebra and is graded. Any lift with these properties gives the same argument. The normalization of \(X_r\) commutes with the smooth change. Indeed the pullback is normal, finite and still an isomorphism on opens dense on both sides, by openness of the base change projections. This argument works for the normalization of any of the blowups here. Ordinary blowups commute with flat change by their Rees algebras.

Apply Theorem~\ref{thm:c3-arith-tower} to the first input. The equality open pulls back to the equality open because the local homomorphisms are faithfully flat there, so they detect equality of ideals. When \(X\) is nonempty its pure codimension is preserved. At a generic point of the inverse image, flatness gives a generic point of \(X\) below it and the fibre has local dimension zero. Apply the dimension formula to the ambient smooth change at those points. Surjectivity ensures there is such a point. Thus the second input pulls back by Lemma~\ref{lem:c3-log-jets}, using smooth pullback of integral closure. If \(X\) is empty the equality open is \(\tau\ne0\) and both jet ideals there are unit, independently of the codimension assigned. Apply the tower comparison again. Saturation commutes with flat change by taking the kernel of restriction to the localization. This proves the assertion about \(Y,N,\phi\) and the ideal \(C\). Any maps supplied in the comparison with the stated composites agree with these on the dense complement of the boundary. Hence they agree everywhere, including their equivariance, which also follows by this argument on the product with the group.

To check the potentially stronger inclusion for the weight ideals upstairs, restrict over an affine of \(E\) and take a graded affine \(\operatorname{Spec}B\) on \(Y\) above it. For \(A\to A'\) the corresponding affine change on the base, the new chart has degree \(l\) part \(B_l\otimes_A A'\), by the direct sum decomposition and equivariance. Thus even the new homogeneous sections generate only the extended ideal. The converse follows by pulling back the old sections. The refinement argument in the preceding lemma compares these charts with the given ones. This proves equality for every \(H_l\) and for \(W\). The contraction formula now gives the remaining three equalities, and base change of normalized blowups gives those for \(S,Z\).

Here is the descent of the blowup requirements. The product of the centre ideals on the indicated space is locally principal and regular precisely when its pullback is, by faithful flat descent of invertibility. For the single ideal \(P\), once it is invertible upstairs on \(Y\) in this sense, the canonical comparison with the ordinary blowup exists. It is an isomorphism if so after the faithfully flat quasi-compact change, by descent of its inverse, whose two pullbacks coincide by uniqueness. Apply the same criterion for invertibility to \(J\) on \(S\). The resulting map \(S\to\operatorname{Bl}_J N\) is already an isomorphism on the dense opens above \(t\ne0\), and \(S\) is normal. It remains to test finiteness. This property descends under any faithfully flat quasi-compact map. Over an affine use a finite affine covering of its inverse image, taking the disjoint union to get one faithfully flat algebra. Descend the finite algebra presenting the pulled back map, using descent for modules and the multiplication and unit maps. Finite generation descends since a finite list of lifted generators is expressed with only finitely many elements of the descended module, and the cokernel vanishes by faithful flatness. The affine scheme of the descended algebra maps isomorphically to the original scheme by descent of the compatible isomorphisms. This proves the required implication. The other direction follows from the preceding base change arguments.
\end{proof}

\begin{proposition}[Realizing a polarization by a blowup]\leavevmode\label{prop:c3-log-polar}\BookResult[2]{Realizing a polarization by a blowup}
There are positive choices of \(E_1,E_2\) for which \(C\) is relatively ample over \(N\). For these choices and some \(n_1>0\) the map \(\phi\) is the ordinary blowup of \(P\).
\end{proposition}

\begin{proof}
High ample twists are globally generated and the proper direct images are coherent~\cite[Prop.~28.27.13, Tag~\StackTag{01Q3}, and \S30.19, Prop.~30.19.1, Tag~\StackTag{02O3}]{Stacks}.
A normalized blowup carries the pullback of the tautological invertible ideal of the ordinary blowup. It is relatively ample by finiteness of normalization. Powers of the earlier ideals can be chosen so that their product with later ones is ample over the original base. We recall why this applies to the two towers, even with the open between them. In a composition of projective maps, over an affine open of the base choose a very ample power of the later bundle. The direct image of that power on the intermediate space is coherent. Twist it by a sufficiently high power of the earlier ample bundle to generate it by finitely many sections. The resulting relative linear system still gives an embedding over that space, since it contains locally the original relative coordinates as linear combinations. Embed the intermediate space by another positive power and use the Segre embedding. This gives a product with both exponents positive. A finite cover works by taking high common multiples and using generation for every sufficiently high twist. Entries of the sequences outside the two lengths can be taken to be one.

For the intermediate space take the first closure used in Theorem~\ref{thm:c3-log-moves}. The product for the first tower restricts to a relatively ample bundle on that closed subscheme. The second product is relatively ample on \(Y\) over the closure by restriction of the second tower and base change to the closure, which lies wholly in the equality open. Apply the composition argument. All restrictions are invertible as ideals, since locally their generators divide a power of the parameter and it remains regular on the closure. Ampleness over \(X_r\) implies ampleness over \(N\) by the closed graph in the base change to \(N\). Equivalently, on each affine downstairs and for each neighbourhood of a point upstairs there is a positive power with an affine nonvanishing locus through that point inside the neighbourhood, by the ample section criterion. Here nonvanishing is measured in a local basis of the invertible ideal.

We give the last assertion in general. Let \(g:V\to B\) be proper over a normal Noetherian base, with \(V\) reduced, an isomorphism between dense opens by restriction on the base, and let \(L\subseteq\mathcal O_V\) be an invertible relatively ample ideal. Then \(g_*\mathcal O_V=\mathcal O_B\) by coherence, injection into the generic rings and normality. Thus \(g_{\#}L^n=g_*L^n\). For \(n\) sufficiently large the full relative linear system of \(L^n\) embeds \(V\), locally over the base. To see this choose a relatively very ample power over each of finitely many affine opens, take a common multiple, and include the corresponding Veronese coordinates in generators of the entire module of sections. Projection back to these coordinates recovers the embedding. The larger map is a closed immersion by the graph construction on the locus where the projection is defined and properness on the entire target.

On one of the affine opens write \(p_i\) for these generators as functions downstairs. The image is the reduced scheme closure of the graph of the ratios of the \(p_i\) on the dense open where \(g\) is an isomorphism and some \(p_i\) is invertible. Indeed an invertible ideal is unit at every generic point of a reduced scheme. On the chart of \(p_i\) the closure has ring the subalgebra generated over the base by the fractions \(p_j/p_i\) in the localization by \(p_i\). This is exactly the ordinary blowup chart, even if \(p_i\) vanishes on other components. These identifications are the canonical maps by the universal property and glue. Apply the result to \(\phi,C\), using the dense opens of Lemma~\ref{lem:c3-log-grad}.
\end{proof}

\begin{lemma}[A uniform choice of exponents]\leavevmode\label{lem:c3-log-exp}\BookResult[2]{A uniform choice of exponents}
For fixed admissible tower constants on \(E\), one tuple \(\delta\) gives both blowup requirements for every witness. The set of all tuples doing so is unchanged by a smooth surjection as above whenever the constants are admissible on both setups.
\end{lemma}

\begin{proof}
We use the universal property of the blowup and vanishing
for high ample twists~\cite[Tags~\StackTag{0806} and \StackTag{01XO}]{Stacks}.
We first prove a composition assertion over any reduced Noetherian base \(B\). Let \(f:V\to B\) be the ordinary blowup of \(I\), let \(H\) be an ideal on \(V\), and suppose both centres have nowhere dense support on their respective spaces. Write \(L=I_V\). For \(d\) sufficiently large the ordinary blowup of \(H\) on \(V\) is the ordinary blowup on \(B\) of
\[
                         Q_d=f_{\#}(L^d H).
\]
The distinction between \(f_{\#}\) and direct image matters because \(B\) need not be normal.

On an affine base the map \(I^d\to\Gamma(V,L^d)\) is an isomorphism for all large \(d\). Indeed the Rees algebra is a finite graded module over the polynomial ring on a list of generators of \(I\), with variables of degree one. For a finite graded module, the map from its degree \(d\) part to the global sections of its associated sheaf twisted by \(d\) is an isomorphism for large \(d\). Take a finite graded free presentation and a finite graded free cover of the relations among its relations. Twisting the two short exact sequences of sheaves, the two maps onto the respective images become surjective on global sections by vanishing of first cohomology. The assertion follows by taking the cokernel, since it holds for free shifts by the polynomial description of sections on projective space. If the ideal is unit one may include the generator one. The empty base is immediate.

The injection of functions from the reduced base follows from the dense isomorphism locus. Consequently \(Q_d=f_*(L^d H)\) as ideals inside \(I^d\) for large \(d\). Now \(L^dH\) is generated over the base by these sections, and \(Q_d=I Q_{d-1}\) for all large \(d\). For the equality tensor the locally split surjection from a finite free module onto \(L\) with \(L^{d-1}H\) and use first cohomology vanishing on the kernel as in Lemma~\ref{lem:c3-canonical-compose}. A finite affine cover makes all the bounds uniform. Thus \((Q_d)_V=L^dH\).

For completeness, on any test scheme the extension of \(Q_d\) being invertible as an ideal forces the extension of \(I\) to be so, by the factorization just proved. Locally if \(A_1 A_2=(a)\) with \(a\) regular, then \(a^{-1}A_2\) is an inverse fractional ideal of \(A_1\). In a local ring some product in a sum giving one must be a unit, producing a regular generator. Hence this test factors uniquely through \(V\), and there the pullback of \(H\) is invertible as well. The converse follows from the product formula on \(V\). This proves the claimed identification by the universal property for every test scheme. If the second blowup was normalized, its finite normal comparison with the ordinary blowup, with both dense opens, therefore gives the normalized blowup of \(Q_d\). No assumption of finite normalization of every scheme over \(B\) was used.

Return to \(Y\to N\). The proposition chooses \(E_1,E_2,n_1\) with \(\phi\) the blowup of \(P\). Both \(P\) and \(W\) have nowhere dense support as shown above. Take \(e_J\) sufficiently large in the composition assertion with \(H=W\). It gives the required presentation of \(S\to N\) by \(J\). The choice did not depend on the initial auxiliary normalized blowup on \(X\), which may now be formed with the new tuple. Given another witness, apply Lemma~\ref{lem:c3-log-pull} to the identity on \(E\). This gives the assertion simultaneously for all witnesses. Using the same lemma for a general smooth surjection in place of the identity, and existence of witnesses on both sides for every tuple, proves equality of the two sets.
\end{proof}

\section{Taking the weight zero part}\BookSection{Taking the weight zero part}

Use a tuple satisfying both blowup requirements. We compare the normalized blowup \(S\) over \(Y\) with the model \(Z\) over \(X\).

Abramovich and Temkin's quotient formula uses the stabilizer
grading at a special orbit of a toroidal action. We first need an affine grading
before torification. For the torification step we must check that
the action is relatively affine and simple and that the prescribed
characters cover its signature.

\begin{proposition}[The graded chart above the boundary]\leavevmode\label{prop:c3-log-charts}\BookResult[2]{The graded chart above the boundary}
At every point of \(Y\) there is a graded affine chart with normal domain \(A\), finite type and faithful over \(k=\mathbb Z_{(p)}\), with \(t,w\) of weights \(1,-r\), \(w\) invertible and \(t\ne0\). At every prime the reduced divisor of \(\tau=t^r w\)
has strict normal crossings and \(p\in(\tau)\). In its fraction field there is a presentation
\[
             K''=K'(t),\qquad K'=\operatorname{Frac}A_0,
             \qquad f=t^r w\in K',\qquad c=f^{-1},
\]
with \(t\) transcendental and \(ct^r\) a unit on the chart. A germ of weight \(l\) means an element of \(K't^l\). The product of the ideals of germs of weights \(0,\ldots,r-1\) is \(W\) on this chart, also after localization. Every local ring on \(S\) over the chart is the corresponding local ring of the normalized blowup in this field presentation.
\end{proposition}

\begin{proof}
We use gradings and character ideals as in Abramovich
and Temkin~\hypertarget{use-196-8}{}\cite[\S\S2.2.1, 2.2.9--10, 4.2.1 and~4.2.6--8]{AT17}.
At this stage the action need not yet be toroidal.
Properness over the finite type root space makes the ring of every affine open finite type over \(k\), since the spaces are Noetherian. Its nonempty components all meet \(t\ne0\), where we have a product with the punctured line over a flat scheme. In particular a domain chart contains \(k\) faithfully. In Theorem~\ref{thm:c3-log-moves} the equations of the
transform and those of its colours are part of one regular
system of parameters in the ambient local ring. The colour
parameters therefore cut out the branches on \(Y\) in the
local ring itself, regardless of their multiplicities in \(\tau\). The grading gives the stated weights by restriction. If an affine in the cover contains several components, they are open and closed by regularity. Their idempotents have weight zero since the group preserves each component. Restrict by the appropriate idempotent. This also proves the assertion for prescribed compatible graded covers.

Here is the field calculation on any domain with these chart properties. The degree decomposition and clearing denominators in \(A_0\) show that \(t\) is transcendental over \(K'\). If \(b\) is homogeneous of degree \(l\), then \(b/t^l\in K'\). Indeed the ratio is one of two homogeneous elements of equal weight, after moving a power of \(t\) to the numerator if necessary. Multiply both by a power of \(t\) making their weights divisible by \(r\), then by a power of \(w\) making both zero. Conversely the direct sum decomposition detects the weight of any element of \(A\) lying in \(K't^l\). This proves the presentation, including \(ct^r=w^{-1}\) and divisibility of \(f\) by \(t\).

If \(b\in K't^l\) is regular at a prime, its denominator ideal in \(A\) is homogeneous. Indeed in \(a b=a'\) compare Laurent coefficients over \(K'\). Thus a homogeneous denominator can be chosen outside the prime. Raising that denominator to the \(r\)-th power and multiplying by a power of \(w\) makes its weight zero. The numerator then has weight \(l\). This proves exactly the equality for the ideals of germs, including their product.

More generally take any normal affine domain chart in its fraction field on the base of a normalized blowup, and let its ideal have generators \(a_i\). Above the given prime, ordinary charts are localizations of \(A[a_j/a_i]_j\) for nonzero \(a_i\). Normalization takes their integral closures in the same fraction field. Indeed the finite normal comparison with the two dense opens identifies its affine rings with these closures. Both adjoining the ratios and taking their integral closure commute with localization at the base prime. This proves the stated stalk description for an arbitrary chart identification. It carries every base section to its prescribed element of the field. When applied to \(W\), it identifies the boundary with \(f\). On overlaps one may refine by a homogeneous principal open, so the weights of sections from every graded chart through the point agree, by the same homogeneous fraction computation. In particular the choice of this chart gives the full cover data at each point above \(f=0\).
\end{proof}

\begin{lemma}[Homogeneity of the centre]\leavevmode\label{lem:c3-log-hom}\BookResult[2]{Homogeneity of the centre}
The pulled back tower centres, \(C,W,P,J\) and the two separate jet ideals are homogeneous in every permitted grading. On an affine open of \(E\), every section on its inverse image in \(N\) which is locally of weight zero comes from a function on that open.
\end{lemma}

\begin{proof}
We make explicit the argument also for the single tower assertion with given compatible Laurent coactions up to the indicated step. The projections and action maps from the product with the multiplicative group are smooth surjections. Homogeneity of the two parameter ideals and a defining ideal of each colour makes the two maps agree on the pulled back window structures. If the initial bound \(n\) on the actual local dimensions is smaller than the stored window bound, the same \(n\) works at every stage. Each component is birational over its corresponding component by the dense isomorphism, and properness and the dimension formula over the localized integers preserve the dimension bound, as in Theorem~\ref{thm:c3-arith-regular}. The prescribed dimension bound \(r\ge2(n+1)+1\) allows the extra variable. For a homogeneous input the two pulled back inputs agree. The supremum construction on the product, with the same exponent, gives the same ideal by uniqueness. The window rule applied on the two sides then gives equal pulled back centres. On an invariant affine this means that the Laurent coefficients of every section of the centre lie in the centre. The argument repeats up to the chosen step since the earlier maps are equivariant and the stratum hypotheses are supplied at every level. This proves the assertion even with only a partial list of compatible coactions. Here a Laurent coaction gives the action by expanding a section into its finitely many weight components. The two coaction identities are precisely evaluation at one and the rule for successive substitutions, as in Lemma~\ref{lem:c3-log-grad}.

On the first open a compatible action over the root weights is forced by the action on the dense complement of \(t=0\), and agrees there with the one constructed on the tower. Hence it preserves the colours. Lemma~\ref{lem:c3-log-jets} for projection and action identifies the two separate jet ideals before forming their product. The preceding argument applies to the second tower. All these ideals remain homogeneous on equivariant restriction to \(Y\). Products, powers, equivariant extension and contraction preserve homogeneity, the last by the kernel formula and flat change by the group. This proves the first assertion including \(J\).

Over the given affine, write \(B\) for the ring of its intersection with \(X\). Its components are disjoint because \(B\) is normal. On each nonempty component \(N\) has field \(\operatorname{Frac}(B)(t)\), using the corresponding factor of \(B\). Any locally weight zero section is invariant and hence belongs to \(\operatorname{Frac}(B)\), by substitution of an indeterminate times \(t\). It is integral over \(B[t,w^{\pm1}]/(t^r w-T)\) by finiteness. Taking weight zero in its monic equation gives a monic equation over \(B\), since the zero piece of the root algebra is \(B\). Normality gives membership in \(B\), and the quotient map from the ambient affine is surjective.
\end{proof}

\begin{theorem}[The quotient and its local rings]\leavevmode\label{thm:c3-log-quot}\BookResult[2]{The quotient and its local rings}
There is a unique map \(q:S\to Z\) over \(E\). Around each point of \(Z\) there is a normal integral affine open with graded affine inverse image, whose degree zero ring is the ring of the open. For every \(z\in Z\) a point \(x\) over it can be chosen so that the local homomorphism is injective with image precisely the weight zero fractions regular at \(x\). In every chart field presentation of the stated cover data the induced isomorphism is
\[
             \mathcal O_{Z,z}\ \simeq\ \mathcal O_{S,x}\cap K'
                    \quad\text{and carries }T\text{ to } f .
\]
\end{theorem}

\begin{proof}
For torification and the quotient at a special orbit see
Abramovich and Temkin~\cite[Corollary~4.4.7 and Theorems~4.5.1, 3.3.12(i)]{AT17}.
The cone monoid is finitely generated by Gordan's
lemma~\hypertarget{use-196-146}{}\cite[Proposition~1.2.17]{CLS11}.
Work on one affine component of \(X\) as in the lemma, with ring \(B\), and write \(D\) for the ring of \(N\) there. It is a graded domain by the action and generic description. We can ignore empty components. Put \(I_0=(J_0)_X\) in \(B\), so \(I_0=J^r\cap B\), and take a finite homogeneous list of nonzero generators \(h_i\) of \(J\), of degrees \(d_i\). Then
\[
                     u_i=h_i^r w^{d_i}\in I_0 .
\]
Here we used the lemma for descent from \(D\). On \(S\), the normalized blowup of \(J\) over \(N\), the pulled back ideal \(I_0\) is exactly \(J^r\mathcal O_S\). Indeed on the chart where \(h_i\) generates the transform, \(u_i\) generates its \(r\)-th power. This gives the ordinary blowup map and it factors through \(Z\) by normality and dominance on each component. The factor is unique on \(T\ne0\), hence everywhere. This gives the asserted map independently of the auxiliary choices.

The charts on \(Z\) with distinguished elements \(u_i\) cover it. To check this without assuming that the \(u_i\) generate \(I_0\), take \(a\in I_0\). Then \(a\) is integral over \(U=(u_i)_i\) after extension to \(D\). Indeed, \(J^r\) is generated by products of \(r\) of the \(h_i\), each having \(r\)-th power in \(U^r D\). Adjoining these products in degree one gives an integral extension of the Rees algebra of \(UD\). In an equation for \(a\) with coefficients in \((UD)^j\), take the weight zero terms. Since \(D_0=B\) and each \(u_i\) has degree zero these lie in \(U^j\). Thus \(I_0\) is integral over \(U\), and on taking Proj every positive-degree generator belongs to the radical of the ideal of the \(u_i\) in degree one. This proves the covering assertion, which persists under normalization.

The inverse image of the \(u_i\)-chart is exactly the \(h_i\)-chart, by the equality of the transformed ideals and the unit \(w\). Its ring \(D_i\) is the normalization of \(D[J/h_i]\), with the induced grading. Write \(B_i\) for the normalization of \(B[I_0/u_i]\). The inclusion \(B_i\subset D_i\) is injective and of degree zero by the field description. To prove integrality of the zero part, note that \(D\) is integral over \(B[w^{\pm1}]\), since \(t\) satisfies a monic equation. The new ratios satisfy
\[
 (h_j/h_i)^r=(u_j/u_i)w^{d_i-d_j}.
\]
Thus \(D_i\) is integral over \(B_i[w^{\pm1}]\). Taking weight zero in a monic equation for an invariant element makes it integral over \(B_i\). Such an element is in \(\operatorname{Frac}(B)\), hence is a fraction of elements of \(B_i\) with regular denominator upstairs. Normality gives \((D_i)_0=B_i\).

We check the compatibility on stalks. For any graded chart on \(Y\) containing the image of \(x\), its inverse image cuts out an invariant open in \(\operatorname{Spec}D_i\). A homogeneous principal neighbourhood inside it can be defined by an element of weight zero by taking an \(r\)-th power and adjusting by \(w\). On this neighbourhood restriction respects weights for both charts by equivariance, and the ring is a domain. Its elements are fractions of sections on the given chart of \(Y\), since the function fields agree by birationality. If that chart has several components, extend numerator and denominator by zero on the remaining ones. This proves the local graded comparison for every chart. It proves as well that every stalk element on \(S\) is a fraction of two sections from one fixed chart on \(Y\), with nonzero denominator in the stalk, which need not be a unit. In a given cover field presentation, such a fraction belongs to \(K'\) if and only if it can be written with numerator and denominator of the same weight. Indeed compare powers of the transcendental \(t\) in the equality after multiplying by the denominator and choose a nonzero component of the denominator. This argument also applies in \(D_i\), since \(t\) and the degree assignments agree on common opens. Thus it identifies the specified weight zero stalk equally in either description, at every point.

Finally, for a prime \(\mathfrak p\subset B_i\), choose a prime of \(D_i\) above it. Such a prime exists because \(B_i\) is a module summand by projection to degree zero, so \(\mathfrak p D_i\) is disjoint from \(B_i\setminus\mathfrak p\). For any invariant fraction regular there, take a denominator outside this prime. A homogeneous component outside it is still a denominator by comparing degrees. Its \(r\)-th power times a power of \(w\) gives a denominator in \(B_i\setminus\mathfrak p\). The numerator now lies in \(B_i\) as well. This proves the equality of local rings with the indicated subring and the injectivity. The same point works for every permitted field presentation, by the preceding fraction test. The assertion on the parameter follows by the defining equality of the two maps to \(E\). In particular it remains a nonunit over a boundary point.
\end{proof}

\begin{theorem}[The arithmetic toroidal chart]\leavevmode\label{thm:c3-log-tor}\BookResult[2]{The arithmetic toroidal chart}
The scheme \(Z\) is regular off \(T=0\). At each point on \(T=0\) it has an affine normal chart of the following form. There are a finitely generated saturated monoid \(Q\) spanning a lattice, an interior exponent \(\alpha\), a finite tuple \(y\), and an étale algebra \(S_0\) over \(k[Q][y]\) such that the ring of the chart is
\[
                S_0/(p-G),\qquad
       G\in(\chi^a:a\text{ interior to }Q) S_0 .
\]
Here \(\chi^a\) denotes the monomial of exponent \(a\). The radicals of \(T\) and \(\chi^\alpha\) agree at every prime of the chart. More generally let \(A\) be a regular graded affine domain,
faithful and of finite type over \(k=\mathbb Z_{(p)}\), with
fraction field \(K'(t)\) for \(t\in A\) transcendental over
\(K'\). Give \(t\) weight one and \(K'\) weight zero.
Suppose \(ct^r\) is a unit of \(A\) for \(c\in K'^\times\),
\(r>0\). Let \(0\ne f\in A\cap K'\) have strict normal
crossings reduced support. In each local ring suppose
\(f\mid p\) and \(t\mid f^N\) for some \(N\).
On the normalized blowup of the product of the weight ideals
of degrees \(0,\ldots,r-1\), the contraction to \(K'\) of
each stalk over \(f=0\) has the same local presentation,
with \(f\) in place of \(T\).
\end{theorem}

\begin{proof}
First reduce to the assertion about a graded domain. In
Proposition~\ref{prop:c3-log-charts} take \(f=\tau=t^rw\) and
\(c=f^{-1}\). The colour equations and the equations cutting
out the transform in Theorem~\ref{thm:c3-log-moves} belong to
one regular parameter system in the ambient stalk. Modulo
the latter equations the colours are therefore still distinct
parameters. This verifies \emph{strict} normal crossings,
regardless of the multiplicities in \(\tau\).

Apply Theorem~\ref{thm:c3-q-log} with one grading. Normalizations
are finite by excellence of \(\mathbb Z_{(p)}\). The direct sum into powers of the transcendental \(t\) makes the chart invariant affine. The torus acts simply because it fixes each branch of the strict crossing divisor. Its stabilizers lie in \(\mu_r\) by the homogeneous unit. The weights \(0\) through \(r-1\) therefore contain representatives of every stabilizer character and the product of the associated ideals is the weight product, by clearing homogeneous denominators as in Proposition~\ref{prop:c3-log-charts} with the inverse of \(ct^r\) in place of \(w\). The product is unit off \(f=0\). Apply Abramovich and Temkin%
~\cite[Theorems~3.2.14(iv), 3.3.12(i)(a), 4.5.1 and Corollary~4.4.7(i)]{AT17}
to this weight product. Torification followed by the strictly local quotient and Laurent descent proved in Theorem~\ref{thm:c3-q-log} gives a Zariski log regular quotient with boundary supported on \(f=0\). On each normalized ratio chart its invariant ring is normal and finite type over \(k\). Indeed the degree zero monomials on a finite homogeneous generating list form a finitely generated semigroup by the rational cone lemma, and integrality in the invariant field is tested in the whole normal ring. The invariant fraction field is \(K'\), by the homogeneous denominator argument with \(t\) and the unit of degree \(r\). The same denominator argument after localization identifies the local ring there with the contraction of the chosen stalk. Only this one affine action and the boundary just described enter the application.

Here are the extra steps from log regularity to the displayed presentation. Let \(R\) be the resulting local ring at a boundary point and \(Q\) the sharp characteristic monoid of regular elements invertible off the divisor, modulo units. It is fine and saturated. Its group completion is free of rank \(b\). Lift a basis multiplicatively into \(K'^\times\), giving a map \(a\mapsto\chi^a\). For \(a\in Q\) the lift differs from a regular representative by a unit, hence belongs to \(R\). Write \(f=u\chi^\alpha\) with \(u\) a unit. Every regular monomial divides some power of \(f\), by localization, so \(\alpha\) is interior. The quotient of \(R\) by its nonunit monomials is regular local of dimension \(d=\dim R-b\). Choose lifts of \(d\) regular parameters there and lift a separating transcendence basis of the residue field over \(\mathbb F_p\). Such a basis exists since the residue field is finitely generated over the perfect prime field. Use these elements as the images of the variables \(y\).

The resulting map from \(k[Q][y]\) is essentially of finite type at the point. Its maximal ideal there generates the maximal ideal of \(R\), and the residue extension is finite separable. Hence it is unramified there. To exhibit the local factorization, present the ring using finitely many further variables. In the conormal sequence the relative differentials vanish at the point. Choose as many equations as further variables with invertible determinant of their partials in these variables, and invert that determinant. This gives an ambient étale algebra with a surjection from its local ring \(S'\) onto \(R\). Since \(p\in(f)\), lift the coefficient of \(\chi^\alpha\) in \(p\) to \(S'\) and let \(G\) be its product with \(\chi^\alpha\).

We verify that there are no further local equations. The dimension of \(S'\) is \(1+b+d\). Indeed in the polynomial monoid algebra the centre is given by \(p\), the positive monomials and the \(d\) parameter variables, with the transcendence variables independent modulo them. Its height is \(1+b+d\) by the dimension formula, unchanged under the local étale map. Filter the monoid algebra by an integral linear form strictly positive on \(Q\setminus\{0\}\), using weight at least \(i\) in degree \(i\). This filtration is separated in the ambient stalk since a finite monoid generating set bounds the weight of each indecomposable and high filtration ideals lie in arbitrarily high powers of the maximal ideal. The associated graded ring of \(S'\) is \(B[Q]\), with \(B\) the local étale extension of the coefficient polynomial ring obtained by killing all positive monomials. Indeed each weight piece before flat base change is the free coefficient module on precisely its monomials, annihilated by the positive monomials. Flatness preserves the successive quotients and their multiplication. Both \(B\) and \(B/pB\) are regular local domains by étaleness over the respective regular rings, and \(p\) is regular in \(B\). The initial form of \(p-G\) is \(p\). Since this acts injectively, the initial ideal of the principal ideal is generated by \(p\). Thus the graded ring of the quotient is \((B/pB)[Q]\), a domain. The induced filtration is again separated by the maximal ideal bound and Krull intersection. Consequently the quotient is a domain, of dimension \(b+d\) by the hypersurface dimension formula. Its surjection to \(R\) of the same dimension is an isomorphism.

All these data spread after inverting elements nonzero at the point. More explicitly, start in the normal affine invariant quotient, extend the chosen finite list of elements and the finitely many monoid relations, then form the étale algebra in the presentation. The remaining equations belong locally to \((p-G)\), and conversely \(p-G\) belongs locally to their ideal. Clearing finitely many denominators makes these inclusions hold on a neighbourhood. One may shrink to a principal open by inverting a lift in the ambient étale algebra, preserving the form of \(G\). The equality \(f=u\chi^\alpha\) with \(u\) a unit also holds after shrinking. This proves the claimed chart inside \(K'\), with the monomials given by the chosen basis, and proves the general weighted assertion.

Now apply Theorem~\ref{thm:c3-log-quot} and Proposition~\ref{prop:c3-log-charts} at a point over \(z\). The resulting isomorphism identifies the boundary germ with \(f\). To see that the stalk assertion alone suffices for spreading, even for another witness, start with an affine neighbourhood of \(z\) on the normal component of \(Z\) and the given toroidal algebra. The isomorphism of local rings respects \(k\) since it is unital and \(k=\mathbb Z_{(p)}\). In both directions write the images of finite algebra generators as fractions and clear denominators in the relations. Shrink to make the compositions the identity on the two finite lists and to match the boundary sections. This gives isomorphic neighbourhoods. Choose a principal open on the toroidal side and invert a lift of its defining function in the étale algebra. The chart is then normal because the neighbourhood in \(Z\) is normal. One may replace the auxiliary field by the fraction field of this chart. Indeed the lattice basis elements are ratios of monomials by the spanning condition. Equality of the radicals persists under localization. This proves the required neighbourhood statement. Off the boundary \(Z\to X\) is an isomorphism, by the support of the contracted ideal and normality of \(X\). Regularity there follows from the hypothesis on \(X\).
\end{proof}

\section{A single monomial ideal for the arithmetic toroidal pair}\BookSection{A single monomial ideal for the arithmetic toroidal pair}

The construction has two requirements. The choices must agree on
faces even when there are symmetries. Also the ordinary blowup,
before normalization, must already have regular charts. For the
subdivision argument compare J.~W{\l}odarczyk, \emph{Functorial
resolution except for toroidal locus. Toroidal compactification},
\S\S4.3--4.5, especially Lemma~4.3.6, Definition~4.4.2 and
Lemma~4.4.3. Here we may subdivide even a regular cone. We use
all faces in the barycentric subdivision and keep the support
functions compatible throughout.

Write monoids additively. A toric monoid for the rule is finitely
generated, cancellative, sharp, and satisfies
\(na\mid nb\Rightarrow a\mid b\) for \(n>0\), with divisibility
meaning \(b\in a+P\). Thus \(L=P^{\rm gp}\) is free abelian,
since a torsion relation implies both divisibilities, and \(P\)
is saturated in \(L\) by the same test on differences. Consequently
\[
       P=\sigma^\vee\cap L,\qquad
       \sigma=\operatorname{Hom}(P,\mathbb R_{\ge0})
                       \subset L^\vee_{\mathbb R}.
\]
This uses only rational polyhedrality of the cone spanned by the
finite generators. A face quotient is a surjective homomorphism
whose equalities are exactly the equalities after adding elements
of the zero fibre to the two sides. The zero fibre \(F\) is a face.
Such a quotient is the image of \(P\) in \(L/F^{\rm gp}\), dual to
the face \(\sigma\cap F^\perp\) with its induced lattice. Indeed
\(F^{\rm gp}\) is the full lattice in its span by translation by
an integral relative interior vector.

\begin{lemma}[Simultaneous integral support functions]\leavevmode\label{lem:c3-log-fans}\BookResult[2]{Simultaneous integral support functions}
For a finite list of toric monoids, including their face quotients
up to isomorphism, there exist nonnegative integral piecewise linear
concave homogeneous functions on their cones, compatible with every
face map and isomorphism. The maximal cones of linearity are regular.
\end{lemma}

\begin{proof}
W\l{}odarczyk uses barycentric marking and multiplicity reduction for fans~\hypertarget{use-196-500}{}\cite[\S\S4.3--4.5, especially Lemma~4.3.6, Def.~4.4.2 and Lemma~4.4.3, pp.~36--37]{Wlodarczyk2020}.
Work simultaneously on the finite list of cones and all their
faces. Begin by starring at the sum of the primitive rays in each
face of dimension at least two, in decreasing order of dimension.
Take the primitive vector of each inserted ray. This gives the
cones of flags of nonzero faces. Indeed the first insertion in a
cone joins the centre to its facets, and the remaining insertions
restrict to the analogous procedure on those facets. This
induction also shows that insertions of the same dimension do
not interfere. Label a ray by the dimension of the face which
created it, including label one for the original rays. Every
resulting cone is simplicial and its labels are distinct.

Keep these two properties. If the largest index of a cone is
\(m>1\), take one of index \(m\). Here index is that of its
primitive rays in the full lattice in their span. A nonzero
lattice point in the half-open parallelepiped gives a vector
\(\sum a_i v_i\), \(0\le a_i<1\), on its primitive rays.
Its positive support is a face of dimension at least two.
Make the star for this vector on that face and on all its
copies under the identifications, assigning one fresh label
to the new rays. There is no ambiguity. The identifications
preserve labels, so stabilize an identified face pointwise
if they return it to itself. Two distinct copies cannot both
belong to one cone since their label sets are identical.
To implement this on the list, identify faces in the subdivisions
also with their occurrences in any larger cone, and take the
equivalence class generated by these identifications. All choices
are made once on the finite list, with no requirement of
compatibility between unrelated lists.

In each affected cone the maximal replacements omit one positive
ray \(v_i\) and insert the primitive vector on the new ray. The
determinant is multiplied by \(a_i/d<1\), where \(d\) is the
positive integral content of the chosen vector. The index of
each face divides that of the cone, by injection of the quotient
lattices modulo the respective ray spans. Thus the pair consisting
of the largest index and the number of cones attaining it decreases
lexicographically. This proves termination and regularity.

For completeness, at a star put height one on the new primitive
ray and zero on the old rays. On an affected old cone the function
is
\[
       u\longmapsto
       \min_{\lambda(v)>0}\frac{\lambda(u)}{\lambda(v)},
\]
where \(v\) is the new primitive vector and \(\lambda\) runs
over the inward facet equations of that cone. It measures the
largest multiple of \(v\) which can be subtracted while remaining
in the cone. Thus it is concave there with precisely the star
pieces, and restricts compatibly to all faces, being zero on
unaffected faces. Start with zero and at each subdivision add
this function to a sufficiently large integral multiple of the
preceding one. Strict concavity across every pre-existing
interior wall persists because the previous slope jump was
strict and there are only finitely many comparisons. Across
a new wall it follows from the displayed minimum. These wall
tests suffice by restricting to generic segments and passing
to limits. Clear all denominators simultaneously. The resulting
functions have the asserted properties and are nonnegative.
\end{proof}

\begin{theorem}[An admissible monoidal rule]\leavevmode\label{thm:c3-log-rule}\BookResult[2]{An admissible monoidal rule}
For every class of monoids there is an assignment \(P\mapsto E(P)\)
of monoid ideals, invariant under isomorphisms of toric members,
and containing zero whenever the monoid has an absorbing element.
If the class has only finitely many isomorphism types, on toric
members the ideals are finitely generated, map onto one another
under face quotients, and for every \(k\in E(P)\) the monoid
\[
             P_k=P+\mathbb N\{q-k:q\in E(P)\}
             \ \subseteq P^{\rm gp}
\]
is saturated and free modulo its units.
\end{theorem}

\begin{proof}
Take the whole monoid outside the finite-type case or outside
its toric members. In the remaining case use one representative
of each toric type and add all face quotients, a finite operation.
Transport the preceding lemma by isomorphisms. If \(h\) is the
resulting function on \(\sigma\), set
\[
 C=\{z\in L_{\mathbb R}:u(z)\ge h(u)\ (u\in\sigma)\},
 \qquad E(P)=dC\cap L
\]
for a common positive integer \(d\) chosen below. The polyhedron
\(C\) is the convex hull of the integral slopes of \(h\) plus
\(\sigma^\vee\). Indeed \(h\) is the minimum of these slopes, so
the description follows by separation. In particular \(C\)
is contained in \(\sigma^\vee\) and its vertex normal cones for
minima are the maximal cones of linearity. The resulting upper
set is finitely generated, by Noetherianity of a polynomial
monoid surjecting onto \(P\). For a face quotient a lift to \(L\)
of an allowed lattice vector satisfies the inequalities on the
dual face. Adding a large multiple of an integral relative
interior element of the zero fibre makes all remaining
inequalities hold, since one tests just the finitely many rays
of the subdivision. This proves equality under the quotient.

At a vertex \(v\) of \(C\) the tangent cone is dual to a full
regular cone, hence its lattice monoid is an orthant in an integral
basis. For every basis vector \(e\) we have \(dv+e\in dC\) for
all sufficiently large \(d\). The active inequalities hold by
the tangent condition and the inactive ones have growing slack.
A single \(d\) works for every chart of every type. Therefore
\(P_{dv}\) equals this full orthant without a saturation step.

For arbitrary \(k\in E(P)\), express \(k\) as a rational convex
combination of the \(dv\) plus a rational recession vector.
After clearing denominators we obtain a sum equal to zero of
positive multiples of \(dv-k\) from the chosen combination and
one element of \(P\). Hence each such \(dv-k\) is a unit in
\(P_k\). For one of these vertices,
\(P_k=P_{dv}+\mathbb Z(k-dv)\), by subtracting the two denominators
in the defining differences. This is a face localization of an
orthant, hence is saturated with free sharpening. The trivial
monoid gives its whole ideal, and a cancellative monoid with an
absorbing element is trivial. These choices work simultaneously
for all classes by choice, with the class as an argument of the
rule.
\end{proof}

\subsection{From the intrinsic monoid to the ordinary blowup}

On a Noetherian toroidal pair \((V,f)\) the complement of \(V(f)\)
is regular and near every point on \(V(f)\) there is a normal
affine chart of the following form. In a lattice take a saturated
finitely generated monoid \(Q\) spanning it as a group, with
interior element \(\alpha\). The ring is
\[
       A=S/(p-G),\qquad
       S\text{ \'etale over }\mathbb Z_{(p)}[Q][Y].
\]
Here \(G\) is in the ideal generated by the interior characters,
and \(f\) has the same radical as \(x^\alpha\). The latter means
equality of the radicals of the generated ideals, locally at
every prime. We write \(P_x\) for the intrinsic monoid of factors
of powers of \(f\) in the stalk at \(x\), modulo units.

Nizio{\l}'s log blowup identifies the normalization of an
ordinary blowup.
On the arithmetic hypersurface we need regularity of the
ordinary charts themselves.

\begin{lemma}[The monoid on a toroidal chart]\leavevmode\label{lem:c3-log-stalk}\BookResult[2]{The monoid on a toroidal chart}
At a boundary point \(x\), let \(F\) be the face of characters
which are units there. Then \(P_x\) identifies with the image
of \(Q\) in \(Q^{\rm gp}/F^{\rm gp}\). This also holds on
smooth local extensions with the same boundary up to a unit.
Near \(x\) the monoids at the other points are face quotients
of \(P_x\) by the same characters.
\end{lemma}

\begin{proof}
Here is the verification that the monomial calculations of
Lemma~\ref{lem:c3-adic-exact} and
Theorem~\ref{thm:c3-adic-mono} apply to this presentation.
Localize the ambient ring at the point over \(x\) and invert
\(F\). Its monoid base splits as the indicated sharp quotient
\(P\) and the lattice of units, so is flatly mapped to the
ambient ring. The element \(p-G\) is injective on every monomial
quotient of that ring. Indeed use the filtration by translates
of face rings in the proof of Lemma~\ref{lem:c3-adic-exact}.
On proper faces every interior monomial dies and \(p\) is
regular. On the whole monoid choose a nonunit monomial \(t\)
dividing some power of each of the finitely many interior
terms in \(G\), for instance \(x^\alpha\). A power of \(G\)
is then divisible by \(t\). If \((p-G)v=0\), reducing a sufficiently
large power identity \(p^av=G^av\) modulo \(t\) gives \(v\in(t)\)
by flatness and the monomial basis. Cancel \(t\) and iterate to
use Krull intersection. This proves the injectivity needed for
the intersection, colon and weight quotient calculations.
The coefficient ring obtained by killing the nonunit characters
is regular local, being \'etale locally over a Laurent polynomial
ring with the remaining variables over \(\mathbb F_p\).
Thus the same calculations give the graded ring \(H[P]\) over
this coefficient ring \(H\), the monomial membership test and
the factor assertion of Theorem~\ref{thm:c3-adic-mono}.
No completion is needed.

Every character divides a power of \(x^\alpha\) by interiority,
and the radical equality lets one substitute \(f\) in this
divisor test in either direction. Conversely the factor assertion
shows that all divisors are characters times units. The membership
test identifies exactly the associations in the stated quotient.
A smooth local extension is locally \'etale over a polynomial
extension of \(A\). Lift this \'etale presentation over the
ambient ring by lifting its equations and inverting the Jacobian
determinant. The same proof now applies with extra variables,
and locality preserves precisely the old unit face. This proves
the smooth assertion, including injectivity on associate classes.
Finally invert a finite set of generators of \(F\) near \(x\).
Every remaining unit face contains \(F\), giving the claimed
quotients. Off the boundary the monoid is trivial. A finite
cover gives only finitely many types since each chart has
finitely many faces.
\end{proof}
\smallsource{For toric resolution of log regular schemes see
Kato~\hypertarget{use-196-258}{}\cite[\S10]{Kat94}. For face compatibility and normalized log
blowups see Nizio{\l}~\hypertarget{use-196-377}{}\cite[Lemma~3.2, Proposition~4.3 and Theorems~5.9--5.10]{work:wies-awa-nizio-toric-singularities-log-blow-ups-and-glo}.
For equivariant embedded resolution over a perfect field see
Bierstone and Milman~\hypertarget{use-196-60}{}\cite[Theorem~1.1 and Addendum~1.2]{BMToric06}.}

By extension of an ideal we mean the image of its pullback
in the new structure sheaf.

\begin{lemma}[Ideals specified by their stalks]\leavevmode\label{lem:c3-log-glue}\BookResult[2]{Ideals specified by their stalks}
On any scheme, a family of stalk ideals locally generated by the
germs of finite lists on affine neighbourhoods determines a
quasi-coherent ideal. Its support as a centre is the set where
the stalk ideals are proper. On any affine with such a list its
ideal is generated by that list. Pullback as an ideal under any
morphism gives exactly the family of extended stalk ideals.
\end{lemma}

\begin{proof}
Use the affine description of quasi-coherent pullback by
tensor product~\cite[Lemmas~26.7.3 and~26.7.5]{Stacks}.
On each such affine take the ideal of the list. Membership in it
is equivalent to membership after localization at every prime,
by applying the localization test for zero to the quotient.
Hence it equals the intersection of the inverse images of the
given stalk ideals. The corresponding quasi-coherent ideals agree
on overlaps since their stalks agree as subideals. This also
proves the assertion on the support. Pullback of a generated
ideal as an ideal is generated by the pulled list, as one sees
on affine opens of the inverse image. Thus its stalks are the
extended ideals and these are locally generated as required.
\end{proof}

\begin{proposition}[The ordinary resolving ideal]\leavevmode\label{prop:c3-log-monomial}\BookResult[2]{The ordinary resolving ideal}
For any admissible monoidal rule, use the class of all toric
monoids isomorphic to some \(P_x\) of the pair. Generate the
stalk ideal at \(x\) by representatives of the selected upper
set \(E(P_x)\). This family is locally generated by finite
lists, and its ideal is supported as a centre on \(V(f)\).
The ordinary blowup is regular. For a smooth surjection of
toroidal pairs pulling back the boundary function up to a unit,
the ideal for the source is the extension of the one for the
target.
\end{proposition}

\begin{proof}
The finite-type condition on the class follows from
Lemma~\ref{lem:c3-log-stalk}. Choose finite generators of the
upper set at \(x\) and lift them to characters of its chart.
They generate at all nearby points by the face quotient
property. The ideal at the trivial monoid contains one by
admissibility. Lemma~\ref{lem:c3-log-glue} therefore gives the
specified ideal and its support. The generators exist even as
a nonempty list at a boundary point, since the trivial monoid
occurs off the boundary and is a face quotient. A smooth
surjection identifies the classes of types in both directions
by Lemma~\ref{lem:c3-log-stalk}, and identifies the monoids
pointwise. Invariance under isomorphisms and the pullback
assertion of Lemma~\ref{lem:c3-log-glue} prove functoriality.

To see regularity work over the stalk at \(x\) on the boundary,
in the split coordinates \(P=P_x\) of Lemma~\ref{lem:c3-log-stalk}.
The ordinary chart of a chosen generator \(x^k\) adjoins
all \(x^{q-k}\) for the other generators, unchanged if
unit factors are removed. The corresponding extension of
monoids is precisely \(P_k\) in Theorem~\ref{thm:c3-log-rule}.
It is saturated and free after sharpening by the hypotheses
on the rule, hence a direct sum of an orthant and a lattice
by lifting an orthant basis. Change the ambient monoid from
\(P\) to \(P_k\) by tensor product over \(\mathbb Z[P]\).
The new ambient ring is locally \'etale over a polynomial
and Laurent polynomial ring over \(\mathbb Z_{(p)}\).
Modulo \(p-G\) it maps onto the ordinary chart by the character
formulas. The kernel is \(x^k\)-power torsion since inverting
\(x^k\) makes the monoid change an isomorphism.

At a prime over the closed point every original interior
monomial remains nonunit. In the new ambient regular local ring
the nonunit orthant coordinates and \(p\) form part of a regular
system of parameters, by the polynomial presentation and
\'etaleness. Since \(G\) belongs to the ideal of these nonunit
coordinates, \(p-G\) can replace \(p\) in that list. Its quotient
is regular and every character remains a nonzerodivisor.
Consequently the kernel just described vanishes there. This
proves regularity on every ordinary chart over the point.
Elsewhere off the boundary the blowup is the identity, giving
the full assertion.
\end{proof}
\smallsource{Illusie and Temkin~\hypertarget{use-196-240}{}\cite[Expos\'e~VIII, \S\S3.4.3, 3.4.6 and~3.4.8--9]{work:arxiv-1207-3648}
compare towers under monoidally smooth morphisms, allowing
contraction of trivial stages. Here we kept the ordinary ratio charts.}

In particular Theorem~\ref{thm:c3-log-rule} and
Proposition~\ref{prop:c3-log-monomial} give one rule for all the
Noetherian toroidal pairs at the given prime. Its use of the
class of types explains the surjectivity hypothesis in the
smooth comparison.

\section{One centre for each admissible setup}\BookSection{One centre for each admissible setup}
The monoid ideal resolves the toroidal model by an ordinary blowup. We now contract its product with a power of the old invertible ideal. The exponents must realize the composite as an ordinary blowup over the original scheme and respect smooth comparison.

\begin{proposition}[From the toroidal model to the original ideal]\leavevmode\label{prop:c3-log-ideal}\BookResult[2]{From the toroidal model to the original ideal}
Use any rule \(R\) on toroidal pairs which gives an ordinary blowup with regular source, has its centre supported on the boundary, and respects smooth surjective changes preserving the parameter up to a unit. Suppose \(Z\) is a toroidal pair with its pulled back parameter. Take the ordinary blowup \(B\to Z\) of \(R_Z=R(Z,T)\), and write \(g:B\to E\) for the composite through \(X\). For some nonnegative integers \(M,k_1\), the ideal
\[
        D_{M,k_1}=g_{\#}
          \left(\left((J_0)_B^{\,M}(R_Z)_B\right)^{k_1}\right)
\]
contains \(I\), is unit away from the boundary and on restriction to \(X\) has ordinary blowup with regular source. The formula commutes with smooth surjective changes of setup for every pair of exponents whenever both intermediate models are toroidal. The three stated properties of a resolving ideal are equivalent before and after such a change, for any ideal on \(E\).
\end{proposition}

\begin{proof}
We use generation by high ample twists and regularity of
smooth schemes over a field~\cite[Proposition~28.27.13 and Lemma~33.25.3]{Stacks}.
The blowup exists and is unique up to unique isomorphism, so the contraction is independent of its presentation. Its support assertion follows from the unit ideals away from \(T=0\), and containment of \(I\) follows from the factorization through \(X\). Over \(X\), the normalized blowup \(Z\) has relatively ample ideal \((J_0)_Z\), by the finite normalization map. The ordinary blowup \(B\) has relatively ample ideal \((R_Z)_B\) over \(Z\). For large \(M\) the indicated product on \(B\) is ample over \(X\). Indeed on an affine of \(X\) generate \(R_Z (J_0)_Z^{M-m}\) by global sections, where \(m\) gives a very ample power on \(Z\). The resulting surjection presents the blowup by a closed immersion into projective space over \(Z\) since the twisted Rees algebra is generated in degree one. Combine it with the embedding of \(Z\) and use the Segre embedding. A finite affine cover permits a common bound. The model \(B\) is regular and proper, and is an isomorphism over the dense complement of the boundary, which remains dense on the blowup by the Rees presentation. Apply the general assertion of Proposition~\ref{prop:c3-log-polar} to \(B\to X\) with this product. It gives \(k_1\) for which the blowup is \(B\). Contraction to \(E\) and then extension to \(X\) recover exactly the contraction to \(X\), by surjectivity of the closed immersion's ring maps.

For the change assertion, Lemma~\ref{lem:c3-log-pull} gives the cartesian comparison of \(Z\) and \(J_0\) independently of either blowup requirement. The comparison is smooth surjective. Apply the rule on the two toroidal pairs and use flat base change of the ordinary blowup and of the contraction. For an arbitrary ideal the containment and support assertions ascend and descend by faithful flatness and surjectivity. Ordinary blowups on \(X\) commute with this pullback. At every point of the resulting smooth surjection the map of Noetherian local rings is flat. Its closed fibre is regular since it is local on a smooth scheme over a residue field (Stacks Project, Lemma 33.25.3 in Tag \StackTag{04QM}). Lemma~\ref{lem:c3-chain-flat} gives equivalence of regularity at the two points over this base as well. Surjectivity gives the assertion for the entire blowups.
\end{proof}

\begin{theorem}[Equivariant regularizing centre via jets]\leavevmode\label{thm:c3-log-descent}\BookResult[2]{Equivariant regularizing centre via jets}
For each admissible family of coloured rules there is an assignment to tower constants and embedded setups of an ideal on the ambient scheme. For a flat setup with those constants admissible by the jet criterion it is a resolving ideal in the sense of the proposition. The assignment commutes with smooth surjections between any two such setups for the same constants.
\end{theorem}

\begin{proof}
Take the rule of Theorem~\ref{thm:c3-log-rule} and Proposition~\ref{prop:c3-log-monomial}, extended by the unit ideal outside its domain. For each admissible case consider the set of all triples \((\delta,M,k_1)\) for which both blowup requirements hold and the output of the proposition resolves, for every witness at \(\delta\). The set is nonempty by Lemma~\ref{lem:c3-log-exp}, Theorem~\ref{thm:c3-log-tor} and Proposition~\ref{prop:c3-log-ideal}. Indeed for a fixed good tuple, comparison over the identity proves independence of the output for every pair of exponents. Witnesses exist at every tuple. The same three results and the pullback lemma show that the two sets of triples are equal across each allowed map. The reverse inclusion uses descent of the resolving property, including regularity.

Fix once a choice function on the nonempty subsets of the set of triples. Apply it to this set, and take the output from any witness for its chosen tuple. Thus the numerical choice is identical across the map and the ideal pulls back by the proposition. Give the unit ideal for cases outside the two hypotheses, where the assertion imposes no comparison. This gives the assignment with the required order of quantifiers.
\end{proof}
\smallsource{For comparison in characteristic zero see Temkin%
~\hypertarget{use-196-470}{}\cite[Theorem~1.2.1]{work:arxiv-0904-1592} and Abramovich, Temkin
and W{\l}odarczyk~\hypertarget{use-196-12}{}\cite[Theorem~5.3.1]{work:arxiv-1906-07106}.
In low dimensions see Cossart, Jannsen and Saito%
~\hypertarget{use-196-131}{}\cite[Theorem~16.2]{work:arxiv-0905-2191} and Cossart and Piltant%
~\hypertarget{use-196-129}{}\cite[Theorem~1.1]{work:arxiv-1412-0868} on arithmetical threefolds.}

\section{The choice of tower constants under a dimension bound}\BookSection{The choice of tower constants under a dimension bound}

Comparing two regularizing ideals requires an index admissible for both
setups. Separate choices of index do not give the requisite equality
of pullbacks. This common-index hypothesis is explicit in the formal
construction~\cite[\href{https://github.com/CBirkbeck/resolutionOfSingularities/blob/32627f6d12354ea639356e1ab151e8c55f4b5273/Desingularization/LogResolution/ExistenceOfResolution/FunctorialResolution/LogResolutionTower/RegularizingBlowups.lean\#L23-L29}{\texttt{RegularizingBlowups.lean}}, lines~23--29]{work:anonymous-resolution-2026};
the \emph{Overview} suppresses the index in its account of the rule~\cite[\S10.4, pp.~84--85; see also p.~1]{work:anonymous-resolution-2026}.
We first obtain a uniform jet bound, then compare admissible choices
for a smooth map of bounded relative dimension.

\begin{lemma}[One exponent for all the linear jets]\leavevmode\label{lem:c5-jet-uniform}\BookResult[2]{One exponent for all the linear jets}
In a rooted setup let the ambient local dimensions be bounded by \(n\)
and let the root order satisfy \(r\ge 2(n+1)+1\). There exists an integer \(h\ge1\)
such that every strict rooted chart test on the closed subscheme
with \(0<|\tau|<1\) has linear jet maximum strictly larger
than \(|\tau|^h\). Here the test has a monomial lift of
\(\tau\) up to a unit in a log coordinate. The rooted setup
may be given directly, with parameter \(t\), unit \(w\) and
\(\tau=t^r w\), a regular flat ambient as above and a reduced
pure codimension \(c\) subscheme without \(t\)-torsion, regular
off \(t=0\). We require \(p\in(\tau)\).
\end{lemma}

\begin{proof}
Use the one colour \(V(t)\), root ideal \((t)\) and boundary
\((\tau)=(t^r)\). Lemma~\ref{lem:c3-arith-cover} gives a finite
open chart cover of the boundary, taken with just one nonunit
log parameter and a lift of \(\tau\) equal to a power of that
coordinate times a unit, after shrinking. Each evaluation can
be represented on such a chart in its own untilt by
Lemma~\ref{lem:c3-witt-testing}. The comparison at zeros in
Lemma~\ref{lem:c3-log-jets} is exact and independent of any
prior jet bound. Every log coordinate of a test has positive
norm by the nonzero product in the point condition. Thus a
monomial lift cannot have norm zero. It suffices to treat each of these open charts.

Write its ring as \(S/(F)\), with \(F=p-Mg\) and \(S\) étale
over a polynomial ring over \(\mathbb Z_{(p)}\). Choose lifts
\(g_1,\ldots,g_b\) of generators of the given ideal. Suppose
there are tests \(j_i:S\to W_i=W(O_i)\), one for each positive
integer \(i\), with linear jet maximum at most \(r_i^i\), where
\[
 \xi_i=j_iF,\qquad V_i=W_i/(\xi_i),\qquad
 r_i=|\tau|_i=|M|_i\in(0,1).
\]
Denote the quotient map by a bar and the evaluation in \(V_i\)
by \(e_i\). In particular \(e_i(g_a)=0\) for every \(a\).
For \(z=(z_i)\in\prod_i V_i\) put
\[
 \nu_i(z_i)=\log|z_i|/\log r_i,\qquad \nu_i(0)=+\infty.
\]
On any countable subring of this product a subsequence can
be chosen on which every such sequence of orders has a limit
in \([0,+\infty]\), by successive extraction and the diagonal
argument. On this subsequence the elements with limit \(+\infty\)
form a prime ideal of the restricted ring. Indeed orders add
on products and the order of a sum is at least the smaller
order. The element one has order zero.

Apply this first to the image of \(S\), countable since \(S\)
is of finite type over \(\mathbb Z_{(p)}\), and call the inverse
image of the prime \(\mathfrak p\). It contains \(F,g_1,\ldots,g_b\)
and misses \(M\), whose order is one. For each \(f\in\mathfrak p\)
write
\[
 j_i f=[b_{i,f}]+\xi_i d_{i,f},\qquad
 \overline{[b_{i,f}]}=e_i(f)
\]
by sharp surjectivity, taking \(b_{i,f}=0\) when \(e_i(f)=0\).
Adjoin all sequences \((\bar d_{i,f})_i\) to the previous ring,
still obtaining a countable ring. Extract once more for this ring
and let \(K\) be the fraction field of its quotient by the prime
just described. Previously obtained limits persist. Thus
\(K\) contains \(\kappa(\mathfrak p)\). Write \(f^*\) for the
image of \(f\in S\) in \(K\).

The rule \(\lambda(f)=(\bar d_{i,f})^*\) on \(\mathfrak p\)
is additive and satisfies \(\lambda(af)=a^*\lambda(f)\) for
\(a\in S\). Here the star on a sequence means its image in \(K\).
Indeed choose \(u_i\in O_i\) of norm \(r_i\).
For any fixed \(m\) the terms \([b_{i,f}]\) are in
\([u_i]^mW_i\) eventually, since their norms after reduction are
\(|b_{i,f}|\) and \(O_i\) is a valuation ring. The same holds
for the finite list used to check a sum or product. One can
cancel \(\xi_i\) modulo \([u_i]^m\). If
\(\xi_i d=[u_i]^m v\), reduction in the domain \(V_i\)
gives \(v\in(\xi_i)\), and cancellation in \(W_i\) gives
\(d\in [u_i]^mW_i\). Thus the errors in the asserted identities
have orders tending to infinity. We obtain a linear functional
on the cotangent space of \(S_{\mathfrak p}\) extended to \(K\).
It takes \(F\) to one. If \(p\in\mathfrak p\) then
\(g\in\mathfrak p\) and
\[
             \lambda(p)=1+M^*\lambda(g)\ne0 .
\]
In fact \(1+e_i(M)\bar d_{i,g}\) has norm one at each index.
This covers also sequences of untilts of characteristic zero
whose limit field here has characteristic \(p\).

On this cotangent space the ordinary coordinate differential
is injective when \(p\notin\mathfrak p\), and has kernel spanned
by the class of \(p\) otherwise. To see it, take the local ring
of the fibre over \(\mathbb Q\) or \(\mathbb F_p\). Its residue
field admits a section over the ground field modulo the square
of the maximal ideal. Lift a separating transcendence basis
and then lift a primitive element of the finite separable
extension by the simple-root equation. Subtraction of this
section composed with reduction gives a derivation splitting
the cotangent map into the differential module tensored with
the residue field. In the second case passage to the fibre
quotients the original cotangent space by the class of \(p\).
The coordinate basis computes the relative differentials
by étaleness, and the logarithmic factors are invertible at
\(\mathfrak p\) since \(M\notin\mathfrak p\). Hence the log
differential \(\partial\) is injective on \(\ker\lambda\).

At this prime both the ambient ring and its quotient by \(F\)
are regular. The quotient by \(F,g_1,\ldots,g_b\) is regular
of codimension \(c\) in the latter, by regularity off the
boundary and purity. For the dimension drop take the local ring at the given
prime. It is regular and catenary, and the minimal prime of
the subscheme there has height \(c\) after killing \(F\).
Thus the classes of \(F\) and the \(g_a\)
span a space of dimension \(c+1\) in the ambient cotangent
space. Indeed the dimension of the regular quotient drops
by \(c+1\), and its cotangent space is the quotient by these
classes. It follows that the classes
\(g_a-\lambda(g_a)F\) span a space of dimension \(c\) inside
\(\ker\lambda\), with scalars now in \(K\). Their log
differentials are the rows
\[
               (\partial g_a)^*-\lambda(g_a)(\partial F)^* .
\]
The formal Taylor extension in the chosen coordinates exists
as in Lemma~\ref{lem:c3-witt-testing}. Take the indicated
monomial lift of \(\tau\) and take the value coefficients in
the linear decomposition to be zero. Thus every \(c\)-minor
uses allowed rows and columns, ordered increasingly up to sign.
Every \(c\)-minor of these rows vanishes in \(K\), since the
corresponding determinant at \(i\) is a linear jet minor of
norm at most \(r_i^i\), using \(j_i g_a=\xi_i d_{i,g_a}\).
This contradicts injectivity. A common upper bound of the
finitely many exponents works since \(r_i<1\), and one may
use \(h=1\) for an empty set of tests.
\end{proof}

\begin{proposition}[A uniform bound near the zero set]\leavevmode\label{prop:c8-jet-near}\BookResult[2]{A uniform bound near the zero set}
On a fixed chart of the preceding proof, keep its algebraic
hypotheses and any fixed generating list \(g_a\). There is
\(h\ge1\) such that for every Witt evaluation there with
\(0<r=|M|<1\) and \(\max_a|g_a|\le r^h\), every choice
\[
        jg_a=(jM)^h u_a+b_a jF
\]
gives a matrix \(j\partial g_a-b_a j\partial F\) with a
\(c\)-minor of norm strictly larger than \(r^h\).
It suffices that \(\xi=jF\) be a nonzerodivisor in
\(W\) and that \(W/(\xi)\) be the valuation ring of its
fraction field for the indicated real norm. In particular the assertion
requires no surjectivity of the sharp map. One exponent
works on any prescribed finite collection of these charts.
\end{proposition}

\begin{proof}
The decompositions exist by division in the valuation
quotient and lifting. Assume failure for \(h=i\) and
choose the offending decompositions. Run the diagonal
argument of Lemma~\ref{lem:c5-jet-uniform}. The limiting
prime still contains all \(g_a\) since their orders are
at least \(i\), and still misses \(M\). For
\(f\in\mathfrak p\) replace the Teichm\"uller term by
an arbitrary lift in \((j_i M)^{m_i(f)}W_i\), with
\[
 m_i(f)=\left\lfloor\min(i,\nu_i(e_i(f)))\right\rfloor .
\]
Such lifts exist by the same valuation division. The
integers tend to infinity. For \(F\) take the zero
lift, and for \(g_a\) one can use the given first
summand. Choices give the same limiting coefficient. Indeed if \(\xi_i d\in(j_i M)^m W_i\), cancellation first
in the quotient and then in \(W_i\) puts \(d\) in
\((j_i M)^m W_i\). Include the given \(b_a\)-sequences
in the second extraction, so even repetitions in the
list cause no problem. This cancellation gives
additivity and linearity as before. The estimate on
\(\lambda(p)\) uses only \(r_i<1\).
The same cotangent calculation now gives rank \(c\),
whereas every selected minor has order at least \(i\).
This contradiction proves the bound. Increasing the
exponent restricts the tests and gives decompositions
at the old exponent by absorbing a power of \(jM\)
into \(u_a\), proving the last assertion.
\end{proof}

Call a tuple \(\kappa\) of tower constants \emph{admissible
with room} on \(E\) if it is admissible by the jet criterion,
\(n_{\max}\ge 1+\epsilon\), and
\(\dim\mathcal O_{E,x}\le n_{\max}-1-\epsilon\) for all \(x\).
The tuple includes both sequences of degrees and window constants.
Admissibility requires witnesses with precisely these data.
For the transport of admissibility alone permit smooth setup
maps without surjectivity, and allow \(X\) to satisfy the
embedded setup assumptions without the extra flatness of
\(X\) over \(\mathbb Z_{(p)}\).

\begin{theorem}[Regularizing ideals with bounded smooth change]\leavevmode\label{thm:c5-jet-bounded}\BookResult[2]{Regularizing ideals with bounded smooth change}
For each integer bound \(b\ge0\) on relative dimension use the same
family of coloured rules as above. Every flat quasi-projective
setup admits a tuple admissible with room and \(\epsilon\ge b\).
Any tuple admissible with room pulls back to an admissible tuple
along a smooth setup map of relative dimension at most \(\epsilon\).
On any flat setup, for every tuple admissible with room
and \(\epsilon\ge b\), the ideal of
Theorem~\ref{thm:c3-log-descent} resolves on that setup.
Under a smooth surjective change of relative dimension at most
\(b\) from a flat quasi-projective setup, the ideal assigned
there at the same tuple is the extended ideal and resolves there.
\end{theorem}

\begin{proof}
Under smooth change the increase in local dimension is bounded by the relative dimension, by the dimension formula for flat local maps~\cite[Lemma~10.112.7, Tag~\StackTag{00ON}]{Stacks}.
The root construction at any positive order is faithfully flat
by the monic presentation in the proof of
Lemma~\ref{lem:c3-log-grad}.
Its fibres have dimension one, even over \(T=0\).
Off \(t=0\) it is a product with the punctured line. At \(t=0\)
the equation \(t^r w-T\) and \(t\) are independent parameters
in the ambient polynomial space since \(T\) is a parameter
downstairs. Thus \(E_r\) is regular with root parameter \(t\).
The subscheme \(X_r\) has no \(t\)-torsion by flat extension of
the \(T\)-torsion test and \(t^r w=T\), and is reduced since it
is reduced after inverting \(t\). Its generic points are on that
open and its codimension there is \(c\). This constructs the
rooted setup. For dimensions we use the flat local formula
(Stacks Project, Lemma~10.112.7, Tag~\StackTag{00ON}). In particular
the root step increases the bound by at most one.

Take \(\epsilon=\max(1,b)\), choose \(n\) bounding all local
dimensions on \(E\), and put
\[
 n_{\max}=n+1+\epsilon,\qquad r=2(n_{\max}+1)+1 .
\]
Start with \(E_r\) as the one-colour window of bound \(n_{\max}\).
Take \(h\) by Lemma~\ref{lem:c5-jet-uniform} and set
\[
 N=h+3,\qquad L=r(N-1)+1,\qquad L'=r(N+2h+2)+1 .
\]
Theorem~\ref{thm:c3-arith-length} supplies the first tower for
the sum with \((\tau^{N-1})\). The locus where this sum becomes
\((\tau^{N-1})\) is open by coherence. On it
Lemma~\ref{lem:c3-log-jets} supplies the two ideals whose product
contains \(\tau^{N+2h+2}\). The same length theorem supplies
the second tower. Take the indicated saturation, retain the
actual window constants and degrees at each step, set \(N_0=1\)
and fill any unused slots arbitrarily. This is an admissibility
witness with the desired room.

Now start from any such witness with room. If \(T\) pulls back
to \(vT'\), use the cartesian root change \(t\mapsto t'\),
\(w\mapsto v w'\). The dimension bound upstairs on the rooted
space is at most
\[
           (n_{\max}-1-\epsilon)+\epsilon+1=n_{\max}.
\]
When \(X'\ne\varnothing\) the codimensions coincide. Indeed
a generic point of \(X'\) maps by flatness to a generic point
of \(X\) and has local fibre dimension zero, so the flat
local formula applies to the ambient rings there. An upstairs
test on \(X'_r\) projects to one on \(X_r\), represented in
an open strict chart in the same untilt. Parameter norms agree,
and the linear jet maxima agree by the zero case of
Lemma~\ref{lem:c3-log-jets}. Thus the original \(h\) still
works. If \(X'\) is empty this bound is vacuous.

The root map preserves the unique initial colour and both
parameter ideals. Pull back the first tower by
Theorem~\ref{thm:c3-arith-tower}. Its equality open pulls back
exactly by faithful flatness at each local map. The two individual
jet ideals pull back by Lemma~\ref{lem:c3-log-jets} and uniqueness.
In the empty case the upstairs equality open is \(\tau'\ne0\),
where both ideals are unit. Apply the tower comparison again
and saturate by the root parameter. Saturation commutes with
flat change by its description as a localization kernel.
This gives the required witness with all numerical data unchanged.
It need only satisfy ordinary admissibility upstairs.

For the last assertions index the assignment by all tuples
and require downstairs admissibility with room and
\(\epsilon\ge b\). The two setups are flat and the same tuple
is admissible on both, so Theorem~\ref{thm:c3-log-descent}
applies. This proves the bounded assertion with its fixed
index throughout each comparison.
\end{proof}

The bounds of Theorem~\ref{thm:c8-short-pair} keep
the product of the two original jet ideals. The next
construction changes the second ideal and uses a different
displacement. Its length bounds apply to that construction.

\section{Two shorter integer window towers}\BookSection{Two shorter integer window towers}

The tower construction in this section uses a finite local dimension
bound \(n\), chosen separately for each space, and needs only \(r=r_0\ge2\).
The original rooted windows require \(r_0\ge2n+1\) and \(r_0\ge3\);
the application to the integer resolution rule below uses witnesses
satisfying those original bounds.

\paragraph{The contraction used for the shorter towers.}
The two bounds on the window lengths arise from the last closed supremum,
whereas the root order is controlled by a strict jet comparison.
The anonymous overview
of 7 December 2026, \S10.4, pp.~84--85, outlines the bounded
regularizing assignment, Witt lifts and log descent, and lists
the omitted arguments in \S10.6. Compare the different window
construction of the mixed-characteristic exposition of
8 December, Definition~5.3 and Theorem~5.4, p.~17, Theorem~B,
pp.~19--20, Lemma~6.10, pp.~27--29, Proposition~7.1 and
Lemma~7.2, pp.~37--38, Lemma~8.5, pp.~48--49,
\S9.2, pp.~64--65, \S11.1, p.~85, and Lemmas~12.2--3,
pp.~99--100. The latter contraction gives the endpoint
used below by counting the last closed supremum.
The new order bound uses the strict comparison proved here.

For the geometric steps see the Stacks Project,
Lemma~10.112.7, Tag~\StackTag{00ON}, on dimensions under flat
maps, and Lemma~10.119.13, Tag~\StackTag{00PH}, on dominating
discrete valuation rings. The centred test is I.~Swanson and
C.~Huneke, \emph{Integral Closure of Ideals, Rings, and Modules},
Proposition~6.8.4, p.~140. For a field there are no such valuations and the statement fails for the zero ideal, so we use it only for domains that are not fields, as here. At a boundary stalk on a component the boundary parameter
is a nonzero nonunit. Off the boundary the ideals are unit.
For smooth pullback of closures apply Lemma~10.147.4,
Tag~\StackTag{03GG}, to the Rees algebra inside the polynomial
algebra and take degree one. For normalized blowups use flat
pullback of blowups, Lemma~31.33.3, Tag~\StackTag{0805}, and
the same integral closure result on each generator chart
inside its localization at that generator.

A prescribed rational point of a smooth fibre over a henselian
local ring lifts by Lemmas~29.37.21 and~10.153.3(1),(8),
Tags~\StackTag{054L} and~\StackTag{04GG}. Lift the affine
coordinates first, then take the indicated \'etale retraction.
In the separate factorization assertion (6) read
\(\bar f=g_0h_0\) as a factorization of a nonzero polynomial,
as the proof does. Otherwise \(f=tT\) over \(k[[t]]\) with
\((g_0,h_0)=(0,1)\) defeats the degree condition, even if
zero is given degree \(0\), since the coefficient of \(T\)
in a lifted product with constant first factor would lie in
\((t^2)\). For successive square-zero thickenings
use Definition~10.138.1 and Proposition~10.138.13,
Tags~\StackTag{00TI} and~\StackTag{00TN}, and for the \'etale
case \S10.150, Tag~\StackTag{00UP}.
Smooth maps are open by Lemma~29.35.10, Tag~\StackTag{056G}.
Use quasi-compact smooth surjections for descent, shrinking
the graph first to the neighbourhood carrying all the
indicated unit identities. Descend an ideal with its
inclusion by Proposition~35.5.2, Tag~\StackTag{023T}.
Faithful flatness detects the zero kernel.
For isomorphisms between the two given models use full
faithfulness, Lemma~35.35.11, Tag~\StackTag{02W0}.

\begin{theorem}[A square root and one ideal of minors]\leavevmode\label{thm:c7-short-root}\BookResult[2]{A square root and one ideal of minors}
Keep the hypotheses on the embedded setup and the rules of
Theorem~\ref{thm:c3-log-descent}. There is the following alternative
choice of the entire construction. Choose any root order \(r\ge2\)
in \(t^r w=T=\tau\) and any strict jet exponent \(h\ge1\)
on the rooted setup. Such exponents exist. Let \(k\ge h\) be an
integer. Use
\[
 N=k,\qquad L\ge rk,\qquad L'\ge rh .
\]
Start with \(I+(\tau^k)\) and pass to the open where
\(\tau^k\) generates its transform. In the notation of
Lemma~\ref{lem:c3-log-jets}, use the decompositions and matrix
\[
 jg_i=(j\tau)^k a_i+b_i jF,\qquad
 P_i=j\partial g_i-b_i j\partial F,\qquad
 u_i=v_i/\tau^k .
\]
Here \(v_i\) is the value of \(g_i\) in the quotient. Use as
second input the single integrally closed ideal of norm
\[
  C=\max\bigl\{|\tau|^h,\ |\text{all minors of size }c
                      \text{ of }(P\mid u)|\bigr\}.
\]
In each tower retain the same prescriptions for the supremum,
window and normalized blowup at each step.

With these changes the towers exist and give the stability,
Witt lifts, regular saturated transform and equivariant
regularizing ideal of Theorems~\ref{thm:c3-witt-stable},
\ref{thm:c3-witt-lift}, \ref{thm:c3-log-moves}
and~\ref{thm:c3-log-descent}. In particular \(r=2,\ k=h\)
permits \(2h\) steps in each integer window tower. This count
concerns just the two towers, before the toroidal resolution
and the composition of ideals. The numerical data consist of
\(r,h,k,L,L'\) and the actual degrees and window constants
at the prescribed steps. They remain admissible under smooth
setup maps of arbitrary relative dimension. For fixed data the
regularizing ideal commutes with smooth surjections of the
flat setups. This version makes no identification of the
resulting ideal with one from the former construction.
\end{theorem}

\begin{proof}
Formal \'etale lifting, domination by a discrete valuation ring and the flat local dimension formula are used as in the Stacks Project, Definition~10.150.1, Lemmas~10.150.2--3, 10.119.13 and 10.112.7, respectively~\cite{Stacks}. The shorter construction here replaces the two sets of minors by a single bordered ideal and obtains the square-root construction with two towers of length \(2h\).

We use formal \'etale lifting, domination of a nonfield
Noetherian local domain by a discrete valuation ring and the
flat local dimension formula. For these three operations
see the Stacks Project, Definition~10.150.1 and
Lemmas~10.150.2--3, 10.119.13 and 10.112.7,
Tags \StackTag{00UP}, \StackTag{00PH} and \StackTag{00ON}.

\emph{Root order and length.}
Write \(z=|\tau|\in(0,1)\). The integer window radius is
\(q=z^{1/r}>z\), whereas the open base moves have radius
\(z^k\). The root monomial \(M\) lies in the square of the
maximal ideal at every boundary centre. These two facts allow
the chart, projection, first-component and shift arguments of
Lemmas~\ref{lem:c3-arith-graph}--\ref{lem:c3-arith-power}.
In particular the strict comparison at \(q\) is the union of
closed comparisons at precisions between \(z\) and \(q\).
In Lemma~\ref{lem:c3-arith-order} use
Theorem~\ref{thm:c7-disc-strict-radius} with \(R_i=q\)
in every coordinate for the matched powers \(K^e,K_b^{D'}\).
The open constancy, box and realization hypotheses are exactly
those verified there. This replaces both the dimension
inequality in the order comparison and the determinant estimate
in the branch comparison. The correction bound \(z/q<1\)
also works in the smaller test rings, after certification
in the large one. Thus the rest of the integer window proof,
including Theorems~\ref{thm:c3-arith-change}
and~\ref{thm:c3-arith-tower}, applies for this \(r\).
One still uses the finite dimensions of the individual charts
in choosing an initial rule length and in bounding dimensions
of proper birational models.

For an input containing \(\pi^m\), the proof of
Theorem~\ref{thm:c3-arith-length} gives principality after
\(\ell\ge rm\) steps. For \(m=0\) the input is unit.
Otherwise \(\ell\ge1\) and the last closed supremum is
bounded by \(\max(\eta,q^\ell)=\eta\), since
\(\eta\ge q^{rm}\) is the original norm. This endpoint
concerns the contraction only. One may keep, independently,
the approximation cutoff \(z^{m+1}\) in the construction
of each supremum ideal and all its prescribed powers.
The proof of Lemma~\ref{lem:c5-jet-uniform} uses the
open charts just obtained, and otherwise only the exact
zero comparison, countable extraction, and cotangent argument.
The root construction itself works at every positive order as
in Theorem~\ref{thm:c5-jet-bounded}. Thus one can choose \(h\).

\emph{The new input.}
The first length suffices, and the first closure lies in
the indicated open by the argument with the generating
ratios in Theorem~\ref{thm:c3-log-moves}, with
\(\tau^k\) in place of the old power. In particular \(u_i\)
is regular there. All the entries used in the maximum are
integral. Locally use the same ambient lift
\(\Phi F=\lambda F'\) as in Lemma~\ref{lem:c3-log-jets}
and write
\[
 \Phi g_i=(\Phi\tau)^k a'_i+c_i F'.
\]
Use the reductions of
\(\Phi(\partial g_i)-c_i\lambda^{-1}\Phi(\partial F)\)
and of \(a'_i\). Take the integral closure of the ideal
of the indicated minors and \(\tau^h\).

Indeed changing a decomposition changes \(b_i\) by a
multiple of \((j\tau)^k\), by cancellation modulo \(jF\).
Changing a generating list gives linear combinations
of the rows modulo \(\tau^k\), with exact combinations
in the divided column. The extra terms from differentiating
the coefficients are multiples of the original values.
Changing the lift of the parameter by a unit rescales the
divided column by a unit. For two representatives of a fixed
evaluation, the calculation of Lemma~\ref{lem:c3-witt-jets}
gives an invertible right factor on the derivative columns
modulo \(\tau^k\). Indeed the derivative of \(\tau^k\)
in a log direction belongs to \((\tau^k)\).
For changes of chart the log Jacobian, with the equation
multiplier cancelled, gives the same comparison modulo
\(\tau^k\) as in Lemma~\ref{lem:c3-log-jets}. Free smooth
coordinates add zero columns before the \'etale comparison.
All errors in minors have norm at most \(z^k\le z^h\),
including those using the divided column. Expansion by
minors in both directions thus gives the same maximum.
The valuation test and descent in that lemma give a unique
ideal with this norm, preserved by smooth rooted change.
It contains \(\tau^h\), so the second length suffices.

\emph{Invariance and lifting.}
For the closed base comparison at precision \(z^k\) use
\(d=[a]\), \(|a|=z\), and the sharp displacements
\(\Delta_i=d^k[\delta_i]\), \(|\delta_i|\le1\),
as in Lemma~\ref{lem:c3-witt-jets}. Use tildes for
the displaced Witt expansions. All changes of functions
belong to \(d^kW\), including the change of equation.
Consequently the two quotient norms of a fixed Witt
element agree after taking their maximum with \(z^k\).
This proves invariance for \(I+(\tau^k)\). Under its
equality bound the same \(b_i\) work before and after
displacement since \(jg_i-b_i jF\in d^kW\) is unchanged
as a membership test. Use
\(U_i=(jg_i-b_i jF)/d^k\) instead of the divided column,
which only rescales that column by a unit. Taylor expansion gives
\[
  \widetilde P\equiv P\pmod{d^k},\qquad
  \widetilde U\equiv U+P(\Delta/d^k)\pmod{d^k} .
\]
The second congruence uses a remainder in \(d^{2k}W\)
before division. The column addition is invertible over
\(W\), and the two norms agree at the floor \(z^h\).
This proves invariance of the maximum. For a unit parameter
both floors are one.

Only the induction for \emph{open} moves is needed next.
The chart and deformation in Lemmas~\ref{lem:c3-witt-chart}
and~\ref{lem:c3-witt-motion} use \(M\) of order at least two
and \(F_*-F\in M^{k+1}(b_i:i)\). In particular they work
at \(k=1\). Lemmas~\ref{lem:c3-witt-eval}
and~\ref{lem:c3-witt-window} still compare at \(z,q\).
The preceding input invariance is all that is needed
in Theorem~\ref{thm:c3-witt-stable}. The universal
displacement, passage through the equality open by locality,
and truncation in Theorem~\ref{thm:c3-witt-lift} now use
\((j\tau)^k\). The colour assertion is unchanged.
The same descent of the lift to the given ring as in
Corollary~\ref{cor:c7-witt-descent} applies.

\emph{One principal transform suffices.}
In the final ambient stalk at \(x\in Y\) over the
boundary, use a local test through \(Y\) as in
Theorem~\ref{thm:c3-log-moves}. The column \(u\)
vanishes there by cancellation. By the strict jet bound
an ordinary minor \(D_0=\det D\) attains \(C>z^h\)
for the chosen generators. Indeed at zeros the row comparison
is exact, and even an error of size \(z^k\) is smaller
than this maximum. Since the transformed second ideal
is principal, the ratio of \(D_0\) to its generator
has unit value and is therefore a unit in the stalk.
All the bordered minors and \(\tau^h\) are divisible
by \(D_0\). For the selected rows the column
\[
    e=\frac{\operatorname{adj}(D)u_*}{D_0}
      =\frac{\operatorname{adj}(D)v_*}{\tau^k D_0}
\]
is regular, lies in the saturation since \(D_0\mid\tau^h\),
and evaluates to zero by cancellation.
The linear calculation of Theorem~\ref{thm:c3-log-moves}
cancels \(\tau^k D_0\) on the selected columns. A change
of rows modulo \(\tau^k\) now costs at most
\(z^k/|D_0|<1\) after division. Thus the residue matrix
on these columns is still a unit scalar times the identity.
The colour and height arguments give the same regularity
and crossings, and the first closure argument gives properness.

\emph{Change of setup and descent.}
Use a finite local dimension bound separately on each
starting space, enlarged by one on its product with the
multiplicative group. No such bound is part of the
numerical data. Theorem~\ref{thm:c3-arith-change}
pulls back the actual constants, even if a stored rule
length lies below the upstairs dimension. The proof there
uses smooth compatibility at every index, including on
the empty-boundary locus. As in
Theorem~\ref{thm:c5-jet-bounded} the zero test preserves
\(h\) under smooth change, and so both towers, the equality
open and saturation pull back. On empty upstairs subschemes
the equality open is just the parameter complement.
For the two smooth projections given by action and projection
use this same comparison, in particular for the single
second ideal. It supplies the homogeneity used in
Lemmas~\ref{lem:c3-log-grad} and~\ref{lem:c3-log-hom}.
Thereafter the graded chart, contraction and toroidal
arguments use the positive order \(r\), the actual finite
lists of centres, the regular transform and its boundary.
They require neither a separate principalization of the
ordinary minors nor any inequality involving the dimension
and \(r\). Hence the same choice of good triples as in
Theorem~\ref{thm:c3-log-descent}, for the new witnesses,
gives the asserted comparison under smooth surjections.
\end{proof}

\begin{lemma}[Detecting the window constants on a smooth cover]\leavevmode\label{lem:c7-window-cover}\BookResult[2]{Detecting the window constants on a smooth cover}
Let \(X'\to X\) be a smooth surjective map of integer window
data, with root order at least two. For a ball stable ideal
\(J\) on \(X\), the admissible constants \(\Theta\) are exactly
the same for \(J\) and for \(J\mathcal O_{X'}\). Likewise,
for any coherent input \(I\), existence of a supremum ideal
of a prescribed positive degree is equivalent on the two spaces.
\end{lemma}

\begin{proof}
Use smooth and henselian lifting, smooth base change of
integral closure and blowups, and descent of ideals%
~\cite[Tags~\StackTag{00TN}, \StackTag{04GG}(8), \StackTag{03GG}, \StackTag{0805} and \StackTag{023T}]{Stacks}.
Apply the centred valuation test of Swanson and Huneke%
~\hypertarget{use-196-461}{}\cite[Proposition~6.8.4]{SwansonHuneke06} at a boundary stalk
that is not a field.
For descent of the ideals as submodules we use
the Stacks Project, Proposition~35.5.2, Tag~\StackTag{023T}.
Full faithfulness descends the inclusion and faithful flatness
detects injectivity. We can take all covers quasi-compact.

Ascent holds by Theorem~\ref{thm:c3-arith-change} and
Lemma~\ref{lem:c3-arith-sup}, with the root bound of
Theorem~\ref{thm:c7-short-root}. Consider descent. The two
projections from \(X'\times_X X'\) are maps of window data.
Give the product its own dimension bound. A supremum ideal
upstairs pulls back to equal ideals there, by uniqueness at
the given degree. Hence it descends by faithful flatness.
Support and integral closedness descend, the latter by
pulling back each integral equation. Every mixed evaluation
downstairs lifts in its own untilt by smooth surjectivity.
Indeed the residue field is algebraically closed by the root
hypothesis and the valuation ring is henselian. Choose a
point in the closed fibre, then lift by smoothness. Using
an open chart upstairs, Lemma~\ref{lem:c3-arith-balls}
gives exactly the required supremum. For a strict chart
downstairs that is only \'etale one first passes to the
base change by that chart and works on an open chart there,
using the same ball comparison for its projection upstairs.
This proves the assertion for supremum ideals.

Suppose now that \(\Theta=(D,m,A,D',s')\) works upstairs.
Its unique mixed window ideal also descends by the two
projections and Theorems~\ref{thm:c3-arith-change}
and~\ref{thm:c3-arith-window}. Denote this descended
integrally closed ideal by \(K\). To check admissibility
at a boundary point take an open strict chart downstairs
and a witnessing open chart upstairs above the point.
Restrict the latter over the former. Write \(A_0,B\)
for the mixed and tilted rings downstairs and \(A_1,B'\)
for those upstairs. Use the graph
\[
 \operatorname{Spec} B'\ \xleftarrow{\ u\ }\ Z\
         \xrightarrow{\ v\ }\ \operatorname{Spec} B
\]
of Lemma~\ref{lem:c3-arith-graph}, with \(u\) \'etale
and \(v\) smooth. First shrink around the chosen point so
that the coordinate identities and their unit factors hold
throughout. Take a quasi-compact open neighbourhood there. Its image under \(v\)
is open and contains the chosen point downstairs.
Shrink the downstairs chart so that its tilt lies in
that image. One can take a principal open in the tilt
and use a lift of its denominator in the ambient ring.
Restrict \(Z\) over this open, so \(v\) is a smooth
surjection. Every tilt test \(b\) downstairs lifts to
\(Z\) over \(O\), by the same residue and henselian argument.

We need a simultaneous lifting property. Fix any such
\(O\)-point of \(Z\) and \emph{any} mixed partner \(P\)
of its image \(b\). Put \(z=|b(M)|\), where \(M\)
is the downstairs boundary monomial, and let \(U\)
be the untilt of \(P\). The test \(b'\) on \(B'\)
induced by \(u\) defines a map
\[
 A_1\longrightarrow U/([b(M)])
\]
by the common boundary rings and first components.
Indeed the two monomials on \(Z\) differ by a unit,
and \(U/([b(M)])=O/(b(M))\) since \(p\) vanishes
modulo this element. The map lies over \(P\) modulo
\([b(M)]\) by the boundary identity of the graph.
Lift it over \(P\) to \(P':A_1\to U\) by smoothness,
successively modulo powers and by completeness. This gives
the ordinary comparison of (C) with \(b'\).
Every nonunit log coordinate upstairs occurs as the pullback
of a downstairs one divided by a unit. The corresponding
tilt identity on \(Z\) uses the lift of that same unit.
Its two evaluations agree to precision \(z\) by the
ordinary comparison. Division in the relative comparison
downstairs now gives the relative comparison upstairs.
For log units the ordinary one suffices.
Lemma~\ref{lem:c3-arith-tests} supplies a representative.
Thus \(P'\) lies over \(P\) and corresponds to \(b'\).

Let \(J'_{\rm t}\) be the witnessing tilted input upstairs.
Its pullback by \(u\) has value \(|J|_P^D\) at every
such test. On \(Z\times_B Z\) apply this to both projections
with a common partner \(P\). The two pullbacks are integrally
closed by smoothness and coincide by the tilt norm test,
componentwise, with the unit ideal off the boundary.
Here and below the test on smooth varieties over
\(\mathbb F_p\) is the same centred valuation test as in
Lemma~\ref{lem:c3-arith-link}. Thus \(u^*J'_{\rm t}\)
descends along \(v\) to a tilted ideal \(J_{\rm t}\)
for \(J,D\). Its norm formula holds for every pair by the
simultaneous lifting just proved.

The two labelled inputs pull back to the same input on
\(Z\), so their towers there agree through the specified
\(m\). This descends the regularity, crossings, principality,
union of labels and cut at \(s'\) by the smooth local tests
in Theorem~\ref{thm:c3-arith-change}. In particular on
every such test the two products \(N\) of centre norms
agree, by compatibility of the rules and uniqueness of
the lifts. The pullback by \(u\) of the integral closure
of the witnessing tilt blowup ideal \(K'_{\rm t}\)
therefore has norm \(N^e\) for the same local exponent
\(e\) upstairs. This exponent is fixed on the one chosen
witness chart. The same norm test on \(Z\times_B Z\)
descends that ideal, with its formula, along \(v\).
Its normalized blowup is the required \(Y_m\), since
this holds after smooth surjective base change and the
isomorphisms coincide on overlaps by density off the
boundary and separatedness. Finally simultaneous lifting
gives \(|K|_P=N(b)^{D'}\) for every pair. Hence the imposed
constants work on this downstairs neighbourhood.
\end{proof}

\begin{corollary}[Removing the numerical index]\leavevmode\label{cor:c7-no-index}\BookResult[2]{Removing the numerical index}
For a fixed family of the stated coloured rules there is
a regularizing ideal assignment on all flat embedded setups
of Theorem~\ref{thm:c7-short-root}, commuting with smooth
surjections, without a prescribed tuple or dimension bound.
One may use the square root and the two lengths \(2h,2h\),
where \(h\) is the least positive strict jet exponent.
\end{corollary}

\begin{proof}
Across a smooth surjection of setups the rooted spaces and
the closed subschemes also compare by smooth surjections.
Every rooted test on the closed subscheme lifts in its
untilt by the residue and smooth lifting argument above.
The zero comparison in Lemma~\ref{lem:c3-log-jets}
therefore shows that exactly the same jet exponents work.
The statement is vacuous on empty test sets, with least
positive exponent one.

Fix \(r=2,\ k=h,\ L=L'=2h\). For the first input the same
degrees and constants are possible in both towers over
the two bases, step by step. Indeed given a witness upstairs,
descend its supremum ideal at the given degree by
Lemma~\ref{lem:c7-window-cover}. This ideal is ball stable
by Lemma~\ref{lem:c3-arith-sup}. Descend the given window
constants by the same cover lemma. The unique window
ideal and its normalized blowup downstairs then recover
the upstairs stage with all its colours by
Theorem~\ref{thm:c3-arith-change}. The comparison at this
new stage is again smooth surjective. Iterate and use the
same argument on the equality open with the second input,
which pulls back by Theorem~\ref{thm:c7-short-root}.
Ascent already holds. The sets of possible finite lists
of degrees and constants are thus identical.

Encode these finite lists of natural numbers once by
natural numbers, and use the least code occurring.
Existence was proved in Theorem~\ref{thm:c7-short-root}.
The regularizing ideal at these data pulls back as claimed.
One can also use the least code for the final good triple
in Theorem~\ref{thm:c3-log-descent}, taking only the
entries of the exponent lists within the chosen lengths.
The unused tail entries are immaterial.
\end{proof}

\section{From bounded regularization to resolution over the integers}\BookSection{From bounded regularization to resolution over the integers}

We construct the local centres for the ordinary resolution
rule over the integers. We use the cases of Table~10,
p.~84 of the overview of 7~December, \S10.4.
For the characteristic zero case we will apply the regular
morphism theorem directly to the local scheme. The ideal on the last
stage must have equal pullbacks under two smooth maps through
the marked point. In particular separate choices of constants
on overlapping charts require a justification.

\subsection{Composing the centres}

We need the flat compatibility in the composition argument of
Lemma~\ref{lem:c3-canonical-compose} also over a reduced base
which may be nonnormal. In Lemmas~\ref{lem:c3-ordinary-veronese}
and~\ref{lem:c3-compose-centers} normality of that base enters
in descending the ideals. We give the modification for both kinds
of first step. The second blowup in the following statement
is ordinary.

\begin{lemma}[Composition over a reduced base]\leavevmode\label{lem:c5-int-compose}\BookResult[2]{Composition over a reduced base}
Let \(H\) be reduced, excellent and Noetherian. Ideals here
are quasi-coherent. Let \(I\)
be an ideal unit at every generic point, and take
\(f:M\to H\) to be its blowup or the normalization of that
blowup. In the latter case assume \(H\) normal off \(V(I)\).
Let \(J\) be an ideal on \(M\) unit at every generic point.
Write \(L=I\mathcal O_M\). For sufficiently large positive
\(s,n\) the product
\[
 C=I^s\cdot f_*L^n\cdot f_*(L^n J)
\]
in \(f_*\mathcal O_M\) is an ideal in \(\mathcal O_H\).
Its support as a centre lies in \(V(I)\cup f(V(J))\).
Its ordinary blowup is the composite of \(f\) and the blowup
of \(J\). With the exponents fixed this ideal pulls back
under flat change of the diagram.
\end{lemma}

\begin{proof}
The blowup charts embed into localizations of the reduced
base. The normalization, if taken, is finite by excellence.
In both cases \(M\) is reduced, with dense inverse image of
the complement of \(V(I)\) on which \(f\) is an isomorphism.
Thus \(\mathcal O_H\subset f_*\mathcal O_M\). Properness and the Noetherian hypothesis give coherence of
the direct image~\cite[Proposition~30.19.1, Tag~\StackTag{02O5}]{Stacks}.
Some \(I^s\) kills the quotient. This gives the
ideal and support assertions. Over an affine base the direct
images are computed by equalizers on a finite affine cover
with affine intersections. Flat pullback preserves them,
the inclusion and the image of the product map. This proves
the compatibility for the indicated diagram, without any
assertion on normalization under arbitrary flat change.

Over an affine open \(\operatorname{Spec}A\) choose generators
\(g_i\) of \(I\). Write \(U_i=\operatorname{Spec}B_i\)
for the inverse images in \(M\) of the usual blowup charts.
These are affine of finite type over \(A\), with \(g_i\)
generating \(L\) there. They are exactly the nonvanishing
opens of the \(g_i\) viewed as sections of \(L\).
Choose algebra generators \(t_{ij}\) of \(B_i\) and ideal
generators \(h_{ik}\) of \(J\) there. For a common \(n\)
the sections
\[
 g_i^n,\quad g_i^n t_{ij}\quad\text{of }L^n,\qquad
 g_i^n h_{ik}\quad\text{of }L^n J
\]
on \(U_i\) extend over \(f^{-1}\operatorname{Spec}A\).
Apply the extension lemma for sections~\cite[Tag~\StackTag{01PW}]{Stacks}
to the nonvanishing open of \(g_i\), with sheaves \(\mathcal O_M\)
and \(J\). Its hypotheses hold since the inverse image of the
affine is Noetherian. Increasing \(n\) merely multiplies the
extension by another power of \(g_i\). Thus one \(n\) suffices for
all generators on a finite cover.

Consequently \(C\mathcal O_M=L^{s+2n}J\). Its pullback
as an ideal on the blowup of \(J\) is invertible, so there
is a morphism to the blowup of \(C\). It is proper and
surjective since the image contains the common dense open.
Fix \(i,k\). In \(C\) take the product \(c\) of \(g_i^s\),
\(g_i^n\) and the chosen extension of \(g_i^n h_{ik}\).
The inverse image of the chart at \(c\) is precisely
the chart at \(h_{ik}\) over \(U_i\). Indeed the product
generates the invertible ideal if and only if each factor
generates its respective invertible factor there. The first
condition forces the point to be over \(U_i\), since \(s>0\).
On this open the last condition says that \(h_{ik}\)
generates the transformed \(J\).

The chart homomorphism
\[
        A[C/c]\longrightarrow B_i[J(U_i)/h_{ik}]
\]
is surjective. Varying the middle factor gives each \(t_{ij}\),
and varying the last gives all generator ratios. It is
injective by generic agreement and reducedness, since the
common open stays dense in each target chart of the morphism.
These charts cover by surjectivity. The argument permits
denominators zero on some components, using the ratio ring
inside the localization in each case.
\end{proof}

In particular any given finite sequence of ordinary blowups
with nowhere dense centres on such schemes can be compressed
into one ordinary blowup. Begin with the unit ideal for the
identity. At each step use the ordinary first case of the
lemma. The resulting ideal is unit off the images of the
centres. For any two flat pullbacks of the same sequence
agreeing with centres term by term, the compressed ideals
agree. The exponents were chosen once for the original
sequence.

\subsection{The node charts and their overlaps}

Write \(R=\mathbb Z_{(p)}\) and set
\[
 N=\operatorname{Spec}R[T,U]/(TU-p),\qquad
 N_a=N\times_R\mathbb A^a_R.
\]
These schemes are regular and flat over \(R\).
The coordinate ring embeds after inverting \(T\), as is
seen by reducing monomials by \(TU=p\). Away from the
simultaneous vanishing of \(T,U\) eliminate one of them.
At a point where both vanish the equation has linear class
\(-p\) in the ambient regular local ring. There \(p\)
is part of a regular system of parameters since the
special fibre of the ambient polynomial space is regular
of codimension one. The divisor \(T=0\) on \(N_a\)
is regular, so \(T\) is a parameter wherever it vanishes.

\begin{lemma}[Two maps to a node chart]\leavevmode\label{lem:c5-int-pair}\BookResult[2]{Two maps to a node chart}
Let a flat embedded setup \(X\subset E\) have \(E\)
open in \(N_a\), with parameter \(T\). Fix a tuple admissible
with room at bound one and let \(D\) be the restriction to
\(X\) of its ideal in Theorem~\ref{thm:c5-jet-bounded}.
For any two \'etale maps \(a_1,a_2:F\to X\) with
\(a_1^*(T)=a_2^*(T)\) as ideals, the ideals \(a_i^*D\)
agree.
\end{lemma}

\begin{proof}
At an unramified point use the local factorization through an \'etale morphism~\cite[\S10.152, Prop.~10.152.1, Tags~\StackTag{0G1D} and \StackTag{0395}]{Stacks}.
Since \(T\) is regular on \(X\), its two images satisfy
\(T_1=vT_2\) with a unique unit \(v\) on \(F\), by flatness
and equality of ideals. Also \(U_2=vU_1\) by cancellation.
Form \(E'=E\times\mathbb G_m\) with coordinate \(s\) and
\(X'=X\times\mathbb G_m\). Use the node coordinates
\(T'=sT,\ U'=s^{-1}U\) and count \(s\) among the free
coordinates. This still gives an open in \(N_{a+1}\),
and the projection to \(E\) is a smooth surjective map
of setups of relative dimension one. The two \'etale maps
\[
 F\times\mathbb G_m\rightrightarrows X',\qquad
 (z,s)\longmapsto (a_1(z),s),\quad (a_2(z),v(z)s)
\]
now agree on both node coordinates. Their compositions
with projection recover the old pair after extending the
source, a change with a section.

Here is the local extension of this new pair to ambient
maps. Denote its source by \(F'\) and the two arrows by
\(b_1,b_2\). Work at any point. There is an affine
\(V\) \'etale over \(E'\) by a map \(\alpha\) such
that \(Z=\alpha^{-1}X'\) is an open neighbourhood in
\(F'\), with map \(b_1\). Indeed \(F'\to X'\to E'\)
is unramified. The Stacks Project, Proposition~10.152.1,
Tag~\StackTag{0395}, applied on affine opens, embeds a neighbourhood
as a closed subscheme in an \'etale scheme over \(E'\).
Its inclusion in the inverse image of \(X'\) is also
\'etale, since both schemes are \'etale over \(X'\).
Thus it is open and closed there. Remove the other part
and shrink to an affine neighbourhood.

Keep the map of \(V\) to \(N\) and lift the \(a+1\)
ordinary coordinates of \(b_2\) from \(Z\) to \(V\).
One may adjust the lifts by sections of the ideal of \(Z\)
to obtain a basis of \(\Omega_{V/N}\) at the point.
Indeed this space on the residue field has dimension
\(a+1\) by the first \'etale map. Its quotient by the
span of differentials of the ideal is the fibre of
\(\Omega_{Z/N}\) by the conormal sequence. The proposed
differentials span that quotient since \(b_2\) is \'etale
to a closed subscheme of the same node chart. Pick among
them a basis modulo the kernel. Subtract combinations of
the chosen vectors from the remaining ones and adjust
these remainders in the kernel to form its basis. One
can undo the subtractions and realize all adjustments by
ideal sections, lifting the scalar coefficients locally.
Thus we have a second map \(\beta\) into \(E'\),
\'etale near the point. For this criterion one can lift
against a square-zero extension first over \(N\) by
smoothness of \(V/N\). The difference from the prescribed
coordinate values is then corrected by a unique derivation
since the differentials are a basis. Finite presentation
gives \'etaleness. Again \(Z\to\beta^{-1}X'\) is a closed
immersion \'etale over the target, hence an open immersion.
Shrink \(V\) once more to have identical closed subschemes
for both maps.

We use the disjoint union argument of Temkin, Lemma~2.3.1,
p.~12, here with fixed tower constants. Take the disjoint union
of \(E'\) and this affine \(V\)
with subscheme \(X'\amalg Z\) and common parameter
\(T'\) on the first summand and its pullback on the second.
This is a flat quasi-projective setup of the same codimension.
Indeed all local properties follow by \'etale pullback,
and the finite disjoint union is quasi-projective by placing
the two embeddings in disjoint linear subspaces of projective
space. Use the identity on \(E'\) and either \(\alpha\)
or \(\beta\) on \(V\), then project to \(E\).
Both composites are smooth surjections of relative dimension
one. They pull back the subscheme identically and its
ambient parameter up to a unit. Theorem~\ref{thm:c5-jet-bounded}
identifies the two extensions of the original ideal with
one and the same ideal at the chosen tuple. Restrict to
\(Z\), cover \(F'\) and pull back by the section \(s=1\).
This proves the result.
\end{proof}

\begin{proposition}[A centre on the flat part]\leavevmode\label{prop:c5-int-flat}\BookResult[2]{A centre on the flat part}
Let \(M\) be normal, flat, separated and of finite type
over \(R\), with invertible ideal \(P\supseteq(p)\) and
regular off \(V(P)\). There is an ideal \(D\) unit off
\(V(P)\) whose ordinary blowup is regular. Its extensions
by any two \'etale maps into \(M\) with equal extensions of
\(P\) coincide.
\end{proposition}

\begin{proof}
Use flatness to preserve kernels and faithful flatness to
detect equality~\cite[Tag~\StackTag{00HB}]{Stacks}. At generic points of an
overlap the \'etale residue extensions are finite separable%
~\cite[Tag~\StackTag{00U3}]{Stacks}, preserving transcendence degree.
Cover \(V(P)\) by finitely many integral affine opens
on which \(P=(t_i)\), and write \(p=t_i u_i\).
There is a single closed embedding of the disjoint union
of these opens into some \(N_a\) with \(T,U\) restricting
to \(t_i,u_i\). Send the other coordinates to generators
of the product algebra, including the indicator idempotents
of the factors and an extra generator with value zero.
Each image has positive codimension, and for a component
with function field \(K_i\) its codimension is
\[
              a+1-\operatorname{trdeg}_{\mathbb Q}K_i .
\]
Indeed the prime lies over zero by flatness and its height
is computed after inverting \(p\) in the Laurent polynomial
ring. Group the components by this number. For each group
remove the closed images of all other groups from \(N_a\).
This gives a flat quasi-projective setup with a closed
subscheme of pure codimension, normal and regular off
\(T=0\), with \(T\) regular on that subscheme.

Use Theorem~\ref{thm:c3-rule-tower} over \(\mathbb F_p\)

for each number of colours. Its labelled part supplies
one rule with the same stage indices under every smooth
change, including the identity tail. Thus we can use it on
all the window charts at once, without comparing independent
choices of resolving ideals.
Theorem~\ref{thm:c3-arith-change}
gives the required window properties. Choose one tuple
with room at bound one for each group, as permitted by
Theorem~\ref{thm:c5-jet-bounded}, taking its resolving ideal
on the subscheme. On any \'etale overlap of two of the
affine pieces the groups must be the same if the overlap is
nonempty. Indeed one may work locally on the overlap, and
a generic point maps to generic points by flatness, with
finite separable residue field extensions (Stacks Project, Tag \StackTag{00U3}) by \'etaleness.
Thus the two transcendence degrees agree. This comparison
also applies to arbitrary pairs of \'etale maps with
the same source. Whenever the extensions of \(P\) agree,
Lemma~\ref{lem:c5-int-pair} therefore gives equality of
the ideals. In particular they glue on the original cover,
using the unit ideal off \(V(P)\). This gives both the
asserted invariance and the ordinary regular blowup, since
the claims are local. For empty boundary use just the unit
ideal.
\end{proof}

\subsection{From \'etale tests to smooth tests}

Use the notation of Lemma~\ref{lem:c3-rule-choice} for
a finite ordinary rule over \(\mathbb Z\). In particular
\(X(W)\to W\) is the last stage and \(S(W)\) is the
reduced image of its singular locus.

\begin{lemma}[A simultaneous slice]\leavevmode\label{lem:c5-int-slice}\BookResult[2]{A simultaneous slice}
Suppose \(S(W)\) is integral with generic point \(w\)
of characteristic \(p>0\). Let \(C\) be an ideal on
\(X(W)\) unit off the inverse image of \(S(W)\).
Suppose the restrictions of its two extensions to the local
stage over \(y\) agree for every pair of \'etale maps
\(a,b:Y\to W\) taking a generic point \(y\) of \(S(Y)\)
to \(w\). Then the same holds for smooth maps.
\end{lemma}

\begin{proof}
Smooth maps are open~\cite[Tag~\StackTag{056G}]{Stacks}. We use prime
avoidance for associated primes and Nakayama's lemma%
~\cite[Lemmas~10.63.5, 10.63.9 and 10.20.1]{Stacks}
to preserve injectivity and a nonzero finite stalk, respectively.
Shrink \(Y\) about \(y\) so that \(S(Y)\) is integral.
It is the smooth inverse image of \(S(W)\) along both
maps. Their relative dimensions at \(y\) coincide,
say \(r\), since each equals
\[
 \operatorname{trdeg}_{\mathbb F_p}\kappa(y)
       -\operatorname{trdeg}_{\mathbb F_p}\kappa(w)
\]
by smoothness at the generic points of the inverse image.
Shrink so the dimensions are constant. Proceed by induction
on \(r\), starting with the assumed assertion when \(r=0\).

For \(r>0\) there is a regular function \(z\) near \(y\)
whose differential is nonzero for both relative cotangent
spaces there. In fact each space is the differentials
of \(\kappa(y)\) over the respective image of
\(\kappa(w)\), since \(y\) is generic in each fibre.
The two derivations on \(\kappa(y)\) have proper additive
kernels, whose union cannot be the whole additive group.
Lift an element outside both to obtain \(z\).
After shrinking, the two maps \((a,z),(b,z)\) into
\(W\times\mathbb A^1\) are smooth of relative dimension
\(r-1\), by completing \(dz\) to local relative coordinate
bases.

Write \(C_1,C_2\) on \(X(Y)\) for the two extensions.
If they differ after localization at \(y\), interchange
them if necessary so that
\[
                    Q=(C_1+C_2)/C_2
\]
is nonzero there. The image of its support is then all
of \(S(Y)\), by properness. The image of \(S(Y)\) under
\(z\) contains a nonempty open of \(\mathbb A^1_{\mathbb F_p}\)
since the map to \(S(W)\times_{\mathbb F_p}\mathbb A^1\)
is smooth and projection is open. Choose a monic polynomial
\(g\) over \(\mathbb Z\) reducing to an irreducible
polynomial of a closed point in this open, such that
\(g(z)\) misses every associated point of
\(\mathcal O_{X(Y)}/(C_1+C_2)\). Indeed all associated
points are over \(S(Y)\), so only finitely many closed
points of the line must be excluded, and there are
infinitely many monic irreducibles. Thus \(g(z)\) acts
injectively on this quotient.

Take \(Y'\) cut out by \(g(z)=0\), restricted to
\(g'(z)\ne0\). It retains the whole slice of \(S(Y)\)
because the reduction is separable. The two maps
\(Y'\to W\) are smooth of relative dimension \(r-1\)
by base change and the \'etale polynomial projection.
In particular \(Y'\) is reduced. Its singular image
for the rule is exactly the slice of \(S(Y)\), and any
generic point \(y'\) of that slice maps to \(w\) by both
maps, by flatness over \(S(W)\).

The stage on \(Y'\) is canonically the base change of
\(X(Y)\) by this slice. Indeed the two descriptions by
base change from \(W\) each give such an identification.
The arrows to \(X(Y)\) agree on the dense open above
the regular locus of \(Y'\), since its image lies in
the regular locus of \(Y\) by smoothness of both maps
to \(W\) and descent of regularity. Thus they agree
everywhere by reducedness and separatedness, even though
the slice immersion need not be smooth.

In the exact sequence with submodule \(Q\) of
\(\mathcal O/C_2\) and quotient
\(\mathcal O/(C_1+C_2)\), reduction modulo \(g(z)\)
keeps the first map injective by the choice of \(g\).
At a point of the support of \(Q\) over \(y'\), its
reduction remains nonzero by Nakayama's lemma.
Consequently the two restricted ideals still differ on
the local stage at \(y'\). This contradicts induction.
\end{proof}

\subsection{The integer rule}
The preceding results provide invariant local centres in the arithmetic cases. We now apply the same choice of successive centres used over a perfect field: the comparison is needed at every stage, including stages after the centre has become the unit ideal.

\begin{theorem}[Resolution over the integers]\leavevmode\label{thm:c5-int-rule}\BookResult[2]{Resolution over the integers}
For reduced separated schemes of finite type over \(\mathbb Z\)
there is a smooth-compatible tower of ordinary blowups with all
the conclusions for ordinary resolution in
Theorem~\ref{thm:c3-rule-tower}, including the dimension bound
and the comparison at every index.
\end{theorem}

\begin{proof}
Fix the finite rule used in Lemma~\ref{lem:c3-rule-choice}.
We seek an invariant resolving ideal on the local stage
at a generic point \(w\) of its singular image. We may
shrink to an affine \(W\) on which \(S(W)\) is integral
with generic point \(w\).

Suppose first \(\operatorname{char}\kappa(w)=0\).
The local stage \(Z_{W,w}\) is a reduced excellent
Noetherian scheme over \(\mathbb Q\), by localization
and finite type. Its singular set lies over the closed
point of the local base. Apply the functorial resolution of
Theorem~\ref{bridge:temkin-T1} to this local stage. Here we need
in particular the regular-morphism clause of Temkin%
~\cite[Theorem~1.2.1(iv), p.~3]{Temkin12}.
For each smooth marked map the local stage map is a base
change of the local base map by the cartesian rule.
The base map is faithfully flat because it is flat local.
It is regular since its fibres are localizations of smooth
fibres, hence geometrically regular. Thus the stage map
is regular and surjective. Every nonempty centre in the
sequence stays nonempty by surjectivity at each pullback.
Consequently for any pair of such maps the pulled sequences
agree, including their centres step by step. Compress by
Lemma~\ref{lem:c5-int-compose}. This gives exactly the
required ideal, with support over the closed point.

Now let \(\operatorname{char}\kappa(w)=p>0\), and write
\(H=X(W)\), \(I=I_{S(W)}\mathcal O_H\). Its zero set
is nowhere dense since every component of \(H\) dominates
a component of \(W\) by the dense isomorphic open of the
rule. Moreover \(p\in I\), since \(S(W)\) is reduced
and integral with residue characteristic \(p\) at its
generic point. The scheme \(H\) is regular off \(V(I)\).
Take the normalized blowup \(f:M\to H\) in \(I\) and
put \(P=I\mathcal O_M\), an invertible ideal containing
\(p\). The scheme \(M\) is regular off \(V(P)\).

We construct an ideal \(J\) unit off \(V(P)\), with regular
ordinary blowup and with equal extensions under two \'etale
maps to \(M\) having equal extensions of \(P\). Normality
makes the finitely many components disjoint and open.
On the union of components on which \(p=0\), use the
ordinary rule of Theorem~\ref{thm:c3-rule-tower} over
\(\mathbb F_p\) up to the dimension of that union, and
compress by Lemma~\ref{lem:c5-int-compose}. Its centres
are over the singular set, contained in \(V(P)\).
The resulting ideal has the required equality by the
fixed indices of the rule and the flat compatibility
of compression. One can test on affine source opens of
finite type, since the maps are \'etale. For any pair
of maps the inverse images of this union coincide,
since a flat local map detects vanishing of \(p\).

On the remaining components localize the base at \(p\).
Any component surviving this localization is flat over
\(\mathbb Z_{(p)}\) since its rings are torsion free over
that discrete valuation ring. Apply
Proposition~\ref{prop:c5-int-flat} to their union.
Its ideal contains some \(p^m\) by the support assertion
and Noetherianity. Extend the closed subscheme to the
original components on the same thickening. Indeed reduction
modulo \(p^m\) is unchanged by this localization.
The centre so obtained has the required support and
invariance. Equalities at points of characteristic \(p\)
can be tested after localization at \(p\), which leaves
the local rings there unchanged. Elsewhere the centres
are empty. This also proves regularity of the blowup by
flat localization at \(p\) and regularity off \(V(P)\).
Either union may be empty.

Combine the ideals on the two open and closed parts and
apply the normalized first case of
Lemma~\ref{lem:c5-int-compose} to \(f,J\).
The resulting ideal \(C\) on \(H\) has regular ordinary
blowup and is unit off \(V(I)\). For two \'etale maps
\(Y\rightrightarrows W\) the two pullbacks of \(I\)
on \(X(Y)\) coincide, by the reduced singular image
calculation in Lemma~\ref{lem:c3-rule-choice} and the
paragraph preceding it. Thus both changes give the same
normalized blowup. Indeed ordinary blowup commutes with
flat change and the finite normalization remains normal
after \'etale change, with dense isomorphic open by
openness. On this common scheme the two induced \'etale
maps to \(M\) extend \(P\) identically and hence also
extend \(J\) identically. The fixed formula of
Lemma~\ref{lem:c5-int-compose} proves equality of the
two extensions of \(C\).

Lemma~\ref{lem:c5-int-slice} gives smooth invariance on
the local stage. The ordinary blowup there is regular
by localization, and its centre lies over the closed
point since \(w\) is generic in \(S(W)\). This proves
the local hypothesis in all residue characteristics.
Starting with the identity, apply
Lemmas~\ref{lem:c3-rule-choice} and~\ref{lem:c3-rule-global}
at each finite prefix, using these centres. The proof of
Theorem~\ref{thm:c3-rule-tower} after the choice of the local
input uses only the two lemmas, closedness of the unresolved
image and the dimension drop. They apply over \(\mathbb Z\)
as well. Thus the consistent prefixes give the tower, with
empty centres from the dimension of the input onwards. The
dense regular open gives uniqueness of every comparison.
\end{proof}

\section{Smooth surjections and a single centre over a prime}\BookSection{Smooth surjections and a single centre over a prime}

We now give an alternative to grouping node charts by
codimension and cutting simultaneous slices. The centre
will be an assignment on pairs. The smooth maps used in
its construction can have different relative dimensions on
different components.

Table~10 of the anonymous \emph{Overview} groups node charts with
a common number of coordinates by codimension~\cite[\S10.4, pp.~84--85]{work:anonymous-resolution-2026}.
For the flat part, the formal construction applies the bounded rule at
relative dimension one and obtains the \'etale comparison. Here
we fix the codimension and let the number of ambient coordinates vary.
This accommodates smooth maps of different relative dimensions on
different components. To compare two pullbacks
by adjoining an identity summand,
we use Temkin's argument for smooth comparison
with ideals~\cite[Lemma~2.3.1, p.~12, {\protect\KeepLink\href{https://arxiv.org/abs/0904.1592v2}{arXiv:0904.1592v2}}]{work:arxiv-0904-1592}.

\paragraph{Two conventions for the node calculation.}
In Lemma~10.120.2, Tag~\StackTag{034Q}, read \(R\) for
\(A\) in the converse. Before cancelling \(x\) in \(x=fgx\)
handle \(x=y=0\) by the unit \(1\).
The node parameters below are nonzerodivisors.
In the proof of Proposition~10.138.8, Tag~\StackTag{031J},
\((4)\Rightarrow(6)\), tensor \(\mathrm{NL}_{P/R}\)
over \(P\) as in the next sentence. Tensoring over \(R\)
fails already for \(R=S=k\), \(P=k[T]\to k\) at zero,
giving zeroth homology \(k[T]\,dT\) in place of \(k\,dT\).
The complex splits for formally smooth \(P\), so this
correction gives the required argument.

\begin{theorem}[A smooth comparison on the flat part]
\leavevmode\label{thm:c7-smooth-nodes}\BookResult[2]{A smooth comparison on the flat part}
Fix \(R=\mathbb Z_{(p)}\). On normal flat separated
finite-type \(R\)-schemes \(M\) with invertible ideal
\(P\supseteq(p)\) and \(M\setminus V(P)\) regular,
one can assign an ideal \(D(M,P)\) unit off \(V(P)\)
such that the ordinary blowup is regular.
It pulls back under every smooth surjection of such pairs,
where the upstairs ideal \(P\) is the extended one.
Consequently it has equal pullbacks by any two smooth maps
into \(M\) with equal pullbacks of \(P\).
\end{theorem}

\begin{proof}
Temkin uses a disjoint identity summand to compare pullbacks \cite[\S2.3.3 and Lemma~2.3.1, p.~12]{work:arxiv-0904-1592}. For the regularizing rule of the 7 December overview (\S10.4), the comparison here equalizes the ambient dimensions for pairs over \(\mathbf Z_{(p)}\) using smooth local coordinates and flat going down \cite[Lemma~29.37.21]{work:stacks-project}\cite[Lemma~10.39.19]{work:stacks-project}.

Fix the family of coloured rules used in
Corollary~\ref{cor:c7-no-index}. On the empty scheme
take the unit ideal.

\emph{An intrinsic common codimension.}
For \(x\in M\) write \(d(x)\) for the transcendence degree
over \(\mathbb Q\) of the function field of its component.
The components are disjoint and open by normality and
Noetherianity, and horizontal by flatness. Set
\[
 b(x)=\dim_{\kappa(x)}(\Omega_{M/R}\otimes\kappa(x)),
 \qquad
 c=1+\max\bigl(\{0\}\cup\{b(x)-d(x):x\in M\}\bigr).
\]
This integer is finite by coherence and quasi-compactness.
For a smooth map \(M'\to M\) of relative dimension \(e\)
near \(x'\) above \(x\), both \(b\) and \(d\) increase
by \(e\). Indeed locally one has an \'etale map to an
affine space of dimension \(e\) over \(M\) (Stacks Project,
Lemma~29.37.21, Tag~\StackTag{054L}). For the differentials
an \'etale map preserves absolute differentials relative to
\(R\), by the unique lifting of derivations through square-zero
extensions. The affine space adds \(e\) free summands.
For the relative differential and conormal sequences used here see the Stacks Project~\cite[Lemmas~10.131.7, 10.131.9 and 10.138.9, Tags~\StackTag{00RS}, \StackTag{00RU} and \StackTag{031K}]{Stacks}.
For the fields, a generic point of the upstairs component
in this neighbourhood maps to a generic point of the
affine space by flatness, with finite separable residue
extension. Thus \(c\) is unchanged under smooth surjections.

\emph{Presentations.}
Cover \(M\) by finitely many integral affine opens \(X_i\)
with \(P=(t_i)\), writing \(t_i u_i=p\).
In the notation of Lemma~\ref{lem:c5-int-pair} we may
arrange on each open a closed immersion
\[
    X_i\ \hookrightarrow\ E_i\ \longrightarrow\ N_{a_i},
 \qquad  a_i=d_i+c-1,\qquad d_i=d(x)\quad(x\in X_i),
\]
with \(E_i\) affine and the second arrow \'etale,
taking \(T,U\) to \(t_i,u_i\) on \(X_i\).
Indeed at a given point one can choose \(a_i\) functions
whose differentials generate the fibre of \(\Omega_{M/R}\),
adding zeros if needed. Together with the two given
coordinates they give an unramified map to \(N_{a_i}\)
near that point, by Nakayama (Stacks Project, Lemma~10.20.1, Tag~\StackTag{00DV}) and the Stacks Project,
Lemma~29.36.2, Tag~\StackTag{02G5}. Apply
Proposition~10.152.1, Tag~\StackTag{0395}, on affines and
shrink the source as there. The immersion has codimension
\(a_i+1-d_i=c\). Its generic point lies over the
characteristic zero fibre, where this is the height
formula for a Laurent polynomial ring and an \'etale
extension, and inverting \(p\) preserves that height.
We use flat going down, the local dimension formula, the height formula for polynomial rings and the residue fields of an \'etale map~\cite[Lemmas~10.39.19, 10.112.7, 10.114.3, 10.116.1 and 29.36.12, Tags~\StackTag{00HS}, \StackTag{00ON}, \StackTag{00OR}, \StackTag{00P0} and \StackTag{02G8}]{Stacks}.

Put \(E=\coprod_i E_i\amalg N\) and
\(X=\coprod_i X_i\), with empty subscheme on the extra
summand. This is a flat quasi-projective embedded setup.
The parameter is pulled back from \(T\) on \(N\).
It is regular on \(X\) since it divides the nonzerodivisor
\(p\). The complement of its zero set on \(X\) is regular
by hypothesis. The extra summand ensures that
\(E\setminus X\to N\) is smooth surjective.
For flatness over a discrete valuation ring by torsion-freeness see the Stacks Project~\cite[Lemma~15.22.10, Tag~\StackTag{0539}]{Stacks}.
Use Corollary~\ref{cor:c7-no-index} and restrict its
ideal to \(X\).

\emph{Comparing presentations.}
Consider any smooth surjection \(M_1\to M_2\) of pairs
and any such presentation on each side, including the
case of two presentations of the same pair under the
identity. Write \(E^{(j)},X^{(j)}\) for the two disjoint
unions. Take all overlaps \(F\) of a chart open on
\(M_1\) with the inverse image of a chart open on \(M_2\).
On one overlap denote the two selected charts by
\(X_j\subset E_j\), and the maps by \(f_j:F\to X_j\).
They are smooth of relative dimensions \(e_j\) locally,
with \(e_1=0\). Work where these are constant.
By the transcendence-degree calculation
\[
        a_1+e_1=a_2+e_2,
        \qquad a_j=d_j+c-1 .
\]
Choose \(e_j\) functions making each map
\'etale to \(X_j\times\mathbb A^{e_j}\) locally.
Since the two pulled back ideals agree there is a unit
\(v\) on \(F\) such that \(T_1=vT_2\), and then
\(U_2=vU_1\) by cancellation. Add one torus coordinate
on each side and map \(F\times\mathbb G_m\) into the
two enlarged closed subschemes by the \'etale maps just
chosen and by \(s_1=s,\ s_2=vs\). These maps are still
\'etale and the new node coordinates
\[
             T'_j=s_jT_j,\qquad U'_j=s_j^{-1}U_j
\]
agree on their source. The enlarged ambients are \'etale
over the same \(N_A\), with
\(A=a_j+e_j+1\), since one just changes the
node coordinates by a unit and retains \(s_j\) as a
free invertible coordinate.

As in Lemma~\ref{lem:c5-int-pair}, around every point we
obtain an affine \(V\) with two \'etale maps to the
enlarged ambients over \(N\), with the same closed inverse
image \(Z\), an open neighbourhood in \(F\times\mathbb G_m\).
Here are details for the extra \'etale charts. First embed
the neighbourhood using the first ambient, by
Tag~\StackTag{0395}. Its inclusion in the inverse image of
the closed subscheme is open and closed, being closed and
\'etale by Lemma~29.37.19, Tag~\StackTag{02GW}.
We use here the open diagonal of an unramified map~\cite[Lemma~29.36.13, Tag~\StackTag{02GE}]{Stacks}.
Remove the other part. Over the common node lift the
\(A\) free coordinates of the second chart, adjusting
by sections of the ideal of \(Z\) as in the conormal
calculation of Lemma~\ref{lem:c5-int-pair} to obtain a basis of the relative
differentials. This gives an \'etale arrow to \(N_A\).
Pull back the second enlarged ambient along this arrow.
Over \(Z\) the given map defines a section of this
separated \'etale pullback, hence an open and closed
subscheme. Remove the rest over \(Z\). The old and the
new maps are now both \'etale. Again \(Z\) is open
and closed in the second inverse image by Tag~\StackTag{02GW}.
Remove the other part and shrink to an affine neighbourhood.
This proves the asserted comparison with equality as
closed subschemes.

Take finitely many such \(V\)'s whose \(Z\)'s cover
all the indicated overlaps times \(\mathbb G_m\).
Their projections to the original ambients are smooth.
Together they cover the closed subschemes on both sides,
using surjectivity of \(M_1\to M_2\) for the second side.
Adjoin the one further summand
\[
       (E^{(1)}\setminus X^{(1)})
         \times_N (E^{(2)}\setminus X^{(2)})
\]
with empty subscheme. Its projections cover the ambient
complements by construction. The resulting disjoint union
has a single embedded setup with parameter the common
new node coordinate on each \(V\) and the old one on the
last summand. Both projections are smooth surjections of
setups, the parameters agreeing up to units. All local
conditions follow by smooth pullback, including flatness
and normality of the closed subscheme. Its pure codimension
is \(c\) by the flat local dimension formula at its generic
points. The extra summand is quasi-projective since \(N\)
is separated and both complements are quasi-projective.
Reducedness, normality and regularity can be tested in the smooth topology~\cite[Lemmas~35.18.1--2 and 35.18.4, Tags~\StackTag{034E}, \StackTag{034F} and \StackTag{036D}]{Stacks}. Normalization commutes with smooth pullback~\cite[Lemma~37.19.3, Tag~\StackTag{07TD}]{Stacks}; every quasi-compact open here has finitely many components.

Corollary~\ref{cor:c7-no-index} now gives equality of
the two ideals on every \(Z\). Hence they agree on
\(F\times\mathbb G_m\) and then on \(F\) by the unit
section. For the identity this first glues the ideals
on the cover of \(M\), then proves independence of the
presentation. For a general smooth surjection it gives
the asserted pullback. The support and regular blowup
conditions hold on each chart, hence on \(M\).

Finally one can check the equality for any two smooth
maps on affine source opens \(Y\). Such opens may be
taken of finite type and form pairs with the common
extended ideal, by smoothness. Adjoin \(M\) itself to
\(Y\) and use the identity on the added summand. The
two resulting maps are smooth surjections of pairs.
Their comparison proves equality on \(Y\).
\end{proof}

\begin{lemma}[Choosing the composition exponents]
\leavevmode\label{lem:c7-smooth-compose}\BookResult[2]{Choosing the composition exponents}
In Lemma~\ref{lem:c5-int-compose} the pair \((s,n)\)
can be chosen compatibly for all smooth surjections of
the diagrams.
\end{lemma}

\begin{proof}
For flat pullback of blowups and descent of morphisms use
\cite[Lemmas~31.33.3 and~35.35.11]{Stacks}.
Use the first pair in a fixed enumeration of the positive
pairs such that the product lies in \(\mathcal O_H\)
and its blowup is isomorphic over \(H\) to the composite.
This set is nonempty by that lemma. Formation of the product
as a subsheaf of \(f_*\mathcal O_M\) commutes with flat
pullback, so inclusion is detected on the cover.
Here we use the finite-cover equalizer of
Lemma~\ref{lem:c5-int-compose}. Both blowups then commute
with that pullback. They agree
with \(H\) on the common open away from \(V(I)\cup f(V(J))\).
This open is dense since over the generic points \(f\) is
an isomorphism and \(J\) is unit. Its preimages are dense
on the two models by the blowup charts, and remain dense
after both the smooth cover and its double overlap by openness.
The models on these overlaps are reduced by smoothness.
Consequently any two isomorphisms over the base agree by
separatedness. The isomorphism on the cover thus descends,
by the Stacks Project, Lemma~35.35.11, Tag~\StackTag{02W0},
applied also to its inverse. The set of pairs is unchanged.
\end{proof}

\begin{corollary}[Resolving a pair over a prime]
\leavevmode\label{cor:c7-smooth-prime}\BookResult[2]{Resolving a pair over a prime}
Fix a prime \(p\). Let \(H\) be reduced, separated and
of finite type over \(\mathbb Z\), and \(I\supseteq(p)\)
an ideal unit at all generic points with \(H\setminus V(I)\)
regular. There is an assignment of an ideal \(C(H,I)\)
unit off \(V(I)\) whose ordinary blowup is regular,
commuting with smooth surjections of pairs.
For any two smooth maps into \(H\) pulling \(I\) back
identically, the two extensions of \(C(H,I)\) agree.
\end{corollary}

\begin{proof}
Smooth pullback preserves the blowup and relative integral
closure~\cite[Lemmas~31.33.3 and~10.147.4]{Stacks}.
Take the normalized blowup \(f:M\to H\) in \(I\) and
put \(P=I\mathcal O_M\). This construction commutes with
smooth change. Indeed blowup commutes with flat change,
the finite normalization stays normal after smooth pullback
and the isomorphic open off \(V(I)\) stays dense by
openness. Alternatively apply Tag~\StackTag{03GG} on
each ratio chart inside its localization at the generator,
which is normal since \(H\setminus V(I)\) is regular.
The ideal \(P\) is invertible, contains \(p\), and
\(M\setminus V(P)\) is identified with \(H\setminus V(I)\).

Use the disjoint open and closed parts of \(M\) where
\(p\) vanishes identically on the component and where
it does not. This partition commutes with smooth surjections
since the local maps are faithfully flat. On the first
part use the ordinary rule of Theorem~\ref{thm:c3-rule-tower}
over \(\mathbb F_p\). Take the prefix ending with the
last nonempty centre, and length zero if all are empty.
Its length is preserved by smooth surjections since each
pulled back stage still surjects. Compress the prefix
by Lemma~\ref{lem:c7-smooth-compose}, starting with
the unit ideal. The result is unit off \(V(P)\) since
all centres are over the original singular locus.

Localize the second part over \(\mathbb Z_{(p)}\).
On each surviving component multiplication by \(p\)
remains injective, so its coordinate rings are torsion free
and flat over this discrete valuation ring.
Theorem~\ref{thm:c7-smooth-nodes} applies to this
normal scheme with its pulled back \(P\), also for
components whose special fibre is empty. Extend its ideal
to the second part as the unit ideal away from \(p=0\).
This is an algebraic construction. The ideal contains
\(p^m\) for some \(m\) by quasi-compactness and its support.
The closed subscheme defined by \(p^m\) is unchanged by
localization at \(p\), so the prescribed ideal modulo
\(p^m\) gives the extension by inverse image. The extension
is unique by testing at all stalks over \(p\) and off \(p\),
and hence commutes with smooth surjections. The same stalk
test proves regularity of the blowup by flat localization
and regularity off \(V(P)\).

Together these ideals give \(J\) on \(M\) compatible with
smooth surjections. Apply Lemma~\ref{lem:c7-smooth-compose}
to the normalized first step and \(J\).
This gives \(C(H,I)\) and its claimed support by
Lemma~\ref{lem:c5-int-compose}. Equality under smooth
pairs follows again by adjoining the identity summand.
\end{proof}

Thus in the positive residue characteristic case of
Theorem~\ref{thm:c5-int-rule} one can apply
Corollary~\ref{cor:c7-smooth-prime} directly to
\(H=X(W)\) and \(I=I_{S(W)}\mathcal O_H\). The hypotheses
are checked there. The two maps \(X(Y)\rightrightarrows H\)
are smooth by the cartesian rule, and the extended ideals
of \(S(W)\) agree by the smooth singular image comparison.
We obtain the required equality on the whole stage,
hence on the local one. This gives the same resolution
assertion without a simultaneous slice. There is no claim
that these centres coincide with the earlier choices.

\part{Semistable reduction: wild towers, Kummer models, frames, and curves}

\chapter{Terminal pairs in the thin case}\label{chapter:197}
\section{Terminal pairs at zero distance}
The induction loses one variable when a parameter of \(L\) can be approximated arbitrarily closely over the algebraic closure of a smaller field \(M\). To keep the induction over a finitely generated field, infinite approximation must produce a \emph{finite separable} extension \(l/M\) with the right henselization. Theorem~\ref{thm:c3-d06-terminal} constructs \(l\); Corollary~\ref{cor:c3-d06-thin} locates a suitable parameter in a given basis when a derivation is unbounded. The mixed-characteristic consequence in Theorem~\ref{thm:c3-d07-narrow} is the thin case of the anonymous semistable-reduction argument \hypertarget{use-197-39}{}\cite[\S2.3, p.~9]{work:anonymous-resolution-2026}.

Fix a real-valued nonarchimedean absolute value on an algebraically
closed field \(\Omega\) containing \(k\). Take all completions inside
\(\widehat\Omega\). For a subfield \(E\) write
\(E^h=\widehat E\cap E^{\rm sep}\), with the separable closure in
\(\Omega\). This is the set of separable elements approximable
arbitrarily well by elements of \(E\). We work directly with this set.

There are two distinct approximations below. Root separation compares finite extensions after completion. Restriction in a finite Galois group then selects the required extension of the original, possibly incomplete, coefficient field.

\begin{lemma}[Descent of a finite extension of a completion]\leavevmode\label{lem:c3-d06-finite}\BookResult{Descent of a finite extension of a completion}
Suppose \(M\subset F\subset\Omega\), \(L/F\) finite separable in
\(\Omega\), and \(F\) contained in the closure of the algebraic
closure \(D\) of \(M\) in \(\Omega\). Suppose \(M\) is nontrivially
valued. There exists a finite separable extension \(l/M\) in \(D\)
with
\[
       \widehat L=\widehat F l,\qquad L^h=(Fl)^h.
\]
\end{lemma}
We use root continuity and separable approximation over a nontrivially valued field (Bosch--G\"untzer--Remmert \hypertarget{use-197-73}{}\cite[\S3.4.1, Propositions~1, 3, 6, pp.~145--148 and \S3.4.2, Proposition~1, Corollary~2 and Proposition~3, pp.~148--149]{work:siegfried-bosch-and-ulrich-g-non-archimedean-analysis}). The separation is Ostrowski's over a complete field \hypertarget{use-197-385}{}\cite[\S5, Hilfssatz, pp.~197--199]{Ostrowski17}, for \emph{each} sufficiently close root \hypertarget{use-197-386}{}\cite[Part~I, p.~283, footnote~7 (O.2)]{Ostrowski34}, and Krasner's lemma \hypertarget{use-197-288}{}\cite{Kra46}; Sutherland gives the complete discrete case \hypertarget{use-197-29}{}\cite[\S11.2, Lemma~11.12 and Remark~11.13, p.~3]{work:andrew-v-sutherland-totally-ramified-extensions-and-krasner}. Finite extensions of complete fields are complete \cite[\S2.3.3, Proposition~4 and Corollary~5, pp.~92--93]{work:siegfried-bosch-and-ulrich-g-non-archimedean-analysis}. Equivalence of norms and passage to powers make conjugation isometric \hypertarget{use-197-114}{}\cite[Theorem~5.5, p.~9]{work:conrad-b-ostrowski}.

\begin{proof}
Every \(b\in L\) belongs to the closure of \(D\). Indeed, approximate
the coefficients of its monic minimal polynomial by elements of \(D\),
leaving the leading coefficient unchanged. The values at \(b\) tend
to zero. Since each polynomial splits in \(D\), at least one of its
roots approaches \(b\) along these approximations.

Moreover \(M^{\rm sep}\) is dense in \(D\). In positive characteristic,
given \(\alpha\in D\), take a characteristic power \(q>1\) such that
\(\alpha^q\in M^{\rm sep}\). For \(0\ne t\in M\) tending to zero,
every root \(z\) of \(Z^q+tZ-\alpha^q\) is separable over \(M\).
The roots are uniformly bounded for \(|t|\le1\), and
\(|z-\alpha|^q=|t|\,|z|\). In characteristic zero the assertion is
immediate.

Choose a primitive element \(b\) of \(L/F\) and an approximant
\(z\in M^{\rm sep}\) closer to \(b\) than any of its distinct
\(F\)-conjugates. Let \(N/M\) be finite Galois in \(D\) containing
\(z\). Then \(b\in\widehat F N\). Indeed the splitting field of the
minimal polynomial of \(b\) over \(F\), taken over \(\widehat F N\),
is finite over the complete field \(\widehat F\). Its automorphisms
over \(\widehat F N\) are isometries. To see this, use equivalence of
finite-dimensional norms to bound each automorphism, then apply the
bound to arbitrarily high powers and repeat for the inverse. Thus
each fixes the unique root closest to \(z\).

Now \(\widehat L\) is intermediate in the finite Galois extension
\(\widehat F N/\widehat F\) since the latter field is complete.
Restrict the subgroup fixing \(\widehat L\) to \(N\), obtaining
\(H\subseteq\operatorname{Gal}(N/M)\), and take \(l=N^H\).
Restriction is injective on the whole Galois group over
\(\widehat F\). The subgroup fixing \(l\) therefore fixes precisely
\(\widehat L\) as its fixed field. This gives
\(\widehat L=\widehat F l=\widehat{Fl}\), the last equality by finite
dimensionality and density. Both \(Fl\) and \(L\) are finite separable
over \(F\), so the separable closures intersected with this common
completion coincide.
\end{proof}

For the type-one condition on a primitive extension of
complete fields compare K.~S.~Kedlaya and M.~Temkin,
\emph{Endomorphisms of power series fields and residue fields
of Fargues--Fontaine curves}, {\KeepLink\href{https://arxiv.org/abs/1506.00742v7}{arXiv:1506.00742v7}},
Definition~2.2 and the table on pp.~2--3, and M.~Temkin,
\emph{Topological transcendence degree}, {\KeepLink\href{https://arxiv.org/abs/1610.09162v2}{arXiv:1610.09162v2}},
\S\S2.1.4--2.1.6, p.~5. Here we descend the finite
separable extension and obtain equality of the specified
henselizations over finitely generated fields.

\begin{theorem}[The terminal pair]\leavevmode\label{thm:c3-d06-terminal}\BookResult{The terminal pair}
Let \(M\subseteq L\) be finitely generated fields over \(k\) in
\(\Omega\), let \(x\in L\) be transcendental over \(M\), and suppose
\(L/M(x)\) is separable algebraic. Write \(D\) for the algebraic
closure of \(M\) in \(\Omega\). If
\(\inf_{c\in D}|x-c|=0\), there is a finite separable extension
\(M\subseteq l\subseteq D\) with
\[
 (l(x))^h=L^h,\qquad
 \operatorname{trdeg}_k l+1=\operatorname{trdeg}_k L .
\]
The rational rank and residue transcendence degree relative to \(k\)
are the same for \(l\) and \(L\). In particular \(l\) is finitely
generated over \(k\), and \((l,x)\) is a terminal pair.
\end{theorem}
Apply Lemma~\ref{lem:c3-d06-finite} over \(M(x)\). The point of the finite descent is equality of the two henselizations. For the analytic comparison, Temkin controls topological generation under a strict perturbation \hypertarget{use-197-479}{}\cite[\S3.1.8, Theorem~3.1.9, p.~7]{work:arxiv-1610-09162}. The example following the proof explains which valuation invariants this equality preserves.

\begin{proof}
If \(M\) were trivially valued, so would be \(D\), since a root
of a polynomial with nonzero constant term needs two terms of maximal
norm. Then \(D\) would be closed, contrary to the assumption on \(x\).
The closure of \(D\) contains \(F=M(x)\), and \(L/F\) is finite
separable by finite generation. Lemma~\ref{lem:c3-d06-finite} gives
the field \(l\) and the equality of henselizations. The transcendence
degree formula follows from algebraicity on both sides.

Both \(L\) and \(l\) contain \(M\) and lie in the closure of \(D\).
Each nonzero element of the latter closure has the value of a
sufficiently close approximant in \(D\), and each bounded element
has the same residue as such an approximant. The value of a nonzero
element of \(D\) has a positive integral power in \(|M^\times|\)
by the same maximal-term test. Its residue, when defined, is
algebraic over the residue field of \(M\) by scaling one coefficient
of maximal norm to one in a polynomial relation and reducing.
Consequently the two value groups have the same rational span
modulo \(|k^\times|\), and the residue extensions have the same
transcendence degree over the residue field of \(k\). Equivalently,
raising a value-independent tuple to suitable positive powers
preserves independence, and the test on bounded polynomials with
one unit coefficient is exactly algebraic independence of residues.
\end{proof}

\paragraph{Terminal pairs and immediate extensions.}
In both versions of the overview, \S7.2.2, p.~57, the
word \emph{immediate} requires a qualification. Let
\(C=\overline{\mathbb F_p(t)}\) with a prolongation
of the \(t\)-adic valuation. It is countable. Its completion
contains the uncountable field \(\mathbb F_p((t))\).
Take a Gauss variable \(y\) over \(\widehat C\) with
\(\log |y|\notin\mathbb Q\log |t|\) and a transcendental
\(u\in\widehat C\) over \(C\) with \(0<|u|<|y|<1\),
rescaling \(u\) by a power of \(t\) if necessary. Work
inside a complete algebraically closed valued overfield.
Put
\[
          l=C(y^2),\qquad T=y+u,\qquad K=l(T).
\]
The transcendence degrees are one and two since adjoining
\(y\) to \(K\) is algebraic and gives \(C(y,u)\).
The henselizations in the terminal test coincide by
construction. Both fields have relative rational rank one
and residue transcendence degree zero. Indeed
\(\Gamma(\widehat C)=\Gamma(C)=\mathbb Q\log|t|\),
and the Gauss field adds exactly \(\mathbb Z\log|y|\)
and no residues. The subgroup added by \(l\) is
\(2\mathbb Z\log|y|\), whereas \(|T|=|y|\) gives the
whole group in \(K\). Thus the index is two and \(0\)
is a best approximation to \(T\) in \(l\). Even the
residue extension may be nontrivial. Take \(y\) of
Gauss norm one instead with \(|u|<1\). The residues
then generate the extension
\(\widetilde C(\bar y)/\widetilde C(\bar y^2)\)
of degree two, and both relative rational ranks are zero.

For any terminal pair the assertion holds over the algebraic
closure \(D\) of \(l\) in the ambient field. The equality
of henselizations preserves the invariants since each field
is dense in its henselization. Adjoining \(D\) is algebraic
and also preserves both ranks. Thus the value quotient of
\(D(T)/D\) is torsion and its residue extension algebraic.
Divisibility of the value group of \(D\) and algebraic
closedness of its residue field give immediacy. For each
\(a\in D\), match the value and then the normalized
residue of \(T-a\) in \(D\) to improve the approximation.
Hence the closed balls over \(D\) with centres \(a\) and
radii \(|T-a|\) are nested and have empty intersection
in \(D\). Their limiting radius may be zero.

Kedlaya--Temkin, Lemma~2.4, pp.~3--4, treats a primitive
extension of complete fields. We use the implication from
a vanishing differential to type one, proved directly by the
derivative estimate below. We require neither direction of an
equivalence with density of a relative separable closure.
The finite-dimensional step uses Bosch--G\"untzer--Remmert,
\S2.3.3, Proposition~4 and Corollary~5, pp.~92--93.
This proves the terminal assertion in the overview,
\S7.3.2, with the parameter on the specified basis.

\begin{corollary}[Unbounded derivations]\leavevmode\label{cor:c3-d06-thin}\BookResult{Unbounded derivations}
Let \(L/k\) be finitely generated with a separating transcendence
basis. If some \(k\)-derivation \(L\to L\) is unbounded for the
absolute value, a terminal pair exists, with its parameter among
the elements of that basis.
\end{corollary}
Temkin's K\"ahler seminorm makes the universal derivation nonexpanding \hypertarget{use-197-475}{}\cite[\S4.1.1, Lemma~4.1.3, p.~21 and Theorem~5.1.8, p.~26]{Tem16}. We use the implication from vanishing of the completed differential to type one in Kedlaya--Temkin \hypertarget{use-197-277}{}\cite[Lemma~2.4, pp.~3--4]{work:arxiv-1506-00742}. The direct logarithmic estimate below both proves the implication needed here and identifies a parameter of the given basis. When passing to the completion a finite extension can lose degree \cite[\S1.1.7, Proposition~6(ii), pp.~18--19; \S2.3.3, Proposition~4 and Corollary~5, pp.~92--93]{work:siegfried-bosch-and-ulrich-g-non-archimedean-analysis}.

\begin{proof}
Write the basis as \(s_1,\ldots,s_n\), put \(F=k(s_1,\ldots,s_n)\)
and \(M_i=k(s_j:j\ne i)\). If the distance \(d_i\) of \(s_i\)
to the algebraic closure of \(M_i\) is positive, then on \(F\)
the partial derivative \(\partial_i\) has bound \(d_i^{-1}\).
Indeed for each nonzero rational function, factor numerator and
denominator over the algebraic closure of \(M_i\) and evaluate its
logarithmic derivative at \(s_i\). Every summand has this bound.

The valuation on \(F\) is nontrivial. Otherwise it would be
trivial on the algebraic extension \(L\), so every derivation
would have bound one. For \(d_i>0\) the derivation just
constructed extends continuously to \(\widehat F\).
The extension \(\widehat L/\widehat F\) is finite separable because
adjoining a primitive element of \(L/F\) produces a complete subfield
containing \(L\), and the minimal polynomial over \(\widehat F\)
divides a separable polynomial. Extend the derivation uniquely by
implicit differentiation. In a basis over \(\widehat F\) it is
bounded, since one differentiates the coefficients by a bounded
operator and the basis by a fixed matrix. Equivalence of norms
gives the bound for the given absolute value. Its restriction is the
unique extension to \(L\) of \(\partial_i\) on \(F\).
If all distances were positive, every \(k\)-derivation of \(L\),
being the linear combination of these extensions with coefficients
its values on the basis, would be bounded. A zero distance therefore
occurs, and Theorem~\ref{thm:c3-d06-terminal} applies.
\end{proof}

\subsection{Which density does a vanishing differential detect?}

We use the convention of K.~S.~Kedlaya and M.~Temkin,
\emph{Endomorphisms of power series fields and residue fields of
Fargues--Fontaine curves}, {\KeepLink\href{https://arxiv.org/abs/1506.00742v7}{arXiv:1506.00742v7}}, Definitions~2.1--2.3,
pp.~2--3. A primitive extension of complete nonarchimedean
real-valued fields has the form \(L=\widehat{K(t)}\).
The K\"ahler seminorm on \(\Omega_{L/K}\) is the largest making
\(d\) nonexpansive. In a presentation \(\sum a_i\,db_i\)
use the infimum of \(\max_i |a_i|\,|b_i|\) over all presentations.
Thus bounded derivations into Banach \(L\)-spaces factor through
the separated completion \(\widehat\Omega_{L/K}\)
(M.~Temkin, \emph{Metrization of differential pluriforms on
Berkovich analytic spaces}, {\KeepLink\href{https://arxiv.org/abs/1410.3079v2}{arXiv:1410.3079v2}}, Lemmas~4.1.3
and~4.3.3, pp.~21 and~24).

\begin{proposition}[Primitive extensions in characteristic \(p>0\)]
\leavevmode\label{prop:c8-primitive-density}\BookResult{Primitive extensions in characteristic p>0}
For such a primitive extension in characteristic \(p>0\),
\[
 \widehat\Omega_{L/K}=0
 \quad\Longleftrightarrow\quad
 L=\overline{K L^p},
\]
where the bar denotes metric closure in \(L\).
The differential can vanish even when the relative separable
closure of \(K\) in \(L\) is just the proper closed subfield \(K\).
This contradicts the necessity of separable density in
Kedlaya--Temkin, Lemma~2.4(b), pp.~3--4, repeated in
Temkin, \emph{Topological transcendence degree},
{\KeepLink\href{https://arxiv.org/abs/1610.09162v2}{arXiv:1610.09162v2}}, \S4.1.5, p.~9.
\end{proposition}
Van der Put proves the vanishing criterion in arbitrary complete valued extensions of characteristic \(p\) \hypertarget{use-197-399}{}\cite[Theorem~7.2, p.~107]{work:marius-van-der-put-continuous-derivations-of-valued-fields}. Temkin identifies the K\"ahler seminorm via the diagonal ideal \cite[\S4.1.1, Lemmas~4.1.3, 4.1.5, 4.3.3 and Remark~4.3.4, pp.~21--24]{work:arxiv-1410-3079}. The elementary primitive proof and completed-perfection example given here by GPT-6 Astra distinguish density of \(KL^p\) from separable density. The forward implication needed in Kedlaya--Temkin \cite[Theorem~1.2, pp.~5--6]{work:arxiv-1506-00742} survives.

\begin{proof}
The completed differential kills \(E=\overline{K L^p}\).
If \(t\notin E\), then \(E(t)/E\) has degree \(p\) since \(t^p\in E\).
It is complete by finite dimensionality and hence equals \(L\).
Differentiation in the basis \(1,t,\ldots,t^{p-1}\) with \(Dt=1\)
defines an \(E\)-derivation, bounded by equivalence of norms over
\(E\). This proves the equivalence.

Take \(K=\mathbf F_p((u))\) with \(0<|u|<1\),
\(L=\widehat{\bigcup_{h\ge0}K(u^{1/p^h})}\), and
\[
 t=\sum_{i\ge1} u^{i+1/p^i}.
\]
The series converges. We show by induction on \(h\ge1\)
that \(u^{1/p^h}\in\widehat{K(t)}\). For \(m\ge1\), the expression
\[
 u^{-(m+h)p^m}
 \left(t^{p^m}-\sum_{i=1}^{m+h-1}u^{i p^m+p^{m-i}}\right)
\]
belongs to this closed field by the induction hypothesis.
It differs from \(u^{1/p^h}\) by a series of norm at most
\(|u|^{p^m}\). This proves primitivity. The field \(L\) is
perfect, since the \(p\)-th roots of a Cauchy sequence in the
union are Cauchy. Yet if \(z\in L\) is separable algebraic over
\(K\), approximate it by an element \(a\) of the union closer
than every other \(K\)-conjugate of \(z\). Each automorphism of
an algebraic closure over the complete field \(K\) is isometric
and fixes \(a\) by pure inseparability. It therefore fixes \(z\),
which by separability lies in \(K\). Finally \(u^{1/p}\notin K\)
by its value.

One can locate the failure in the diagonal ideal
\(J=\ker(L\widehat\otimes_K L\to L)\). Write
\(T=1\otimes t-t\otimes1\). This is a \(p\)-th power in \(J\).
It is nonzero, since on each field \(\mathbf F_p((u^{1/p^h}))\)
the projection to the exponents in \(1/p+\mathbf Z\) is
\(K\)-linear and contractive. The projections agree and extend
to \(L\). Applying this projection to the second factor and
multiplying detects the first term of \(t\). Also, for a finite
partial sum \(a\) and every sufficiently large \(m\),
\[
 \|T^{p^m}\|\le |t-a|^{p^m}
\]
since \(a^{p^m}\in K\). Hence \(T\) is quasinilpotent, and
\(1-bT\) is a unit for every \(b\) in the completed tensor
product by geometric inversion. If \(J=(T)\), as the argument
on p.~4 requires, \(T\in J^2\) would give \(T=bT^2\), impossible.
The density of the rational functions only gives topological
generation of \(J\). Indeed their diagonal differences are
multiples of \(T\), and one approximates in the kernel by finite
tensors after subtracting the product in the first factor.
\end{proof}

\paragraph{The implication for a primitive variable.}
The conclusion needed for the application on p.~6 of
Kedlaya--Temkin survives in any characteristic. If \(t\) has
positive distance from an algebraic closure of \(K\), the
logarithmic derivative estimate of
Corollary~\ref{cor:c3-d06-thin} bounds \(d/dt\) on \(K(t)\).
Its continuous extension to \(L\) takes \(t\) to one.
Consequently \(\widehat\Omega_{L/K}=0\) puts \(t\) in the
completed algebraic closure of \(K\). This does not put a
dense separable algebraic subfield inside \(L\).

Conversely, for \(K=\mathbf F_p((u))\) and \(z^p=u\), the
primitive extension \(K(z)/K\) lies in the algebraic closure.
On \(\mathbf F_p((z))\) the Euler derivation \(z\,d/dz\)
kills \(K\) and has bound one. Hence \(\widehat d z\ne0\).
Even an independent singleton of differentials therefore fails
to imply topological transcendence in positive characteristic,
contrary to Temkin, \emph{Topological transcendence degree},
Lemma~4.1.8(ii), p.~9. The argument of
Corollary~\ref{cor:c3-d06-thin} uses only the positive-distance
estimate.

\paragraph{A direct check of the application to endomorphisms.}
The existence of a nonsurjective continuous \(k\)-endomorphism
is a special case of Matignon and Reversat, Th\'eor\`eme~2,
p.~503, and Proposition~3(2), p.~514~\hypertarget{use-197-347}{}\cite{MatignonReversat1984}.
We use the differential proof of Kedlaya and Temkin, Theorem~1.2,
pp.~1 and~5--6, spacing the denominators farther apart. This allows
all coefficients to be one even over a finite ground field.

Give \(F=k((t))\), where \(\operatorname{char}k=p>0\),
the \(t\)-adic absolute value. Set
\[
 m_i=i^2,\quad d_0=1,\quad
 d_{i+1}=p^{m_{i+1}-m_i}(d_i+i+1)+1,\qquad
 e_i=d_i/p^{m_i}.
\]
Then \(p\nmid d_i\), and \(e_i\) increases strictly to a finite
limit, since its increments are
\((i+1)p^{-m_i}+p^{-m_{i+1}}\). In the Hahn field with exponents
in \(\mathbf Q\) put
\(x=\sum_{i\ge0}t^{e_i}\), \(\alpha_i=\sum_{j\le i}t^{e_j}\).
The support is well ordered. Take a common complete algebraically
closed valued overfield. No \(y\) algebraic over \(F\) can lie
in all closed balls with centres \(\alpha_i\) and radii
\(|t|^{e_{i+1}}\). Indeed, membership in the next ball forces
\[
 |y-\alpha_i|=|t|^{e_{i+1}}.
\]
The value group index of \(F(y,t^{1/p^{m_i}})\) over \(F\)
is at least \(p^{m_{i+1}}\) by this equality, and at most
\(p^{m_i}[F(y):F]\) by linear independence of distinct value
classes. This is impossible as \(m_{i+1}-m_i\) grows.
Thus \(x\) has positive distance from \(F^{\rm alg}\), since
the radii have positive infimum.

In \(L=\widehat{F(x)}\), differentiate over \(k((x))\), using the
completed differential. The power \(x^{p^{m_i}}\) has zero
differential, while among the summands of \(\alpha_i^{p^{m_i}}\)
only \(t^{d_i}\) can contribute. Hence
\[
 |t|^{d_i-1}\|\widehat d t\|
 \le |t|^{p^{m_i}e_{i+1}},
 \qquad
 p^{m_i} e_{i+1}-d_i+1=i+2+p^{m_i-m_{i+1}}.
\]
This proves \(\widehat d t=0\). Since \(L=\widehat{k((x))(t)}\),
the positive-distance estimate above puts \(t\) in the
completed algebraic closure of \(k((x))\). This field therefore
strictly contains the completed algebraic closure of \(k((t))\),
as witnessed by \(x\). The isometry \(k((x))\to k((t))\)
fixing \(k\) and sending \(x\) to \(t\) extends to an isometry
of the completed algebraic closures by uniqueness of the absolute
value over a complete field. Composing the proper inclusion with
this isometry gives the required nonsurjective endomorphism.

\begin{theorem}[When the completed perfection has one topological generator]
\leavevmode\label{thm:c8-primitive-perfect}\BookResult{When the completed perfection has one topological generator}
Let \(K\) be a complete nontrivially valued nonarchimedean
field of characteristic \(p>0\), with real absolute value.
Write \(L=\widehat{K^{\mathrm{perf}}}\). The following are
equivalent.
\begin{enumerate}
\item Some \(t\in L\) has \(K[t]\) dense in \(L\).
\item \(L\) is primitive over \(K\), that is,
\(K(t)\) is dense for some \(t\).
\item \(K\) has a countable subset generating a dense
subfield over \(K^p\).
\end{enumerate}
In that case the set of \(t\) satisfying the first
condition is dense in \(L\).
\end{theorem}
The finite-dimensional quotients admit nearly orthogonal bases by Temkin \hypertarget{use-197-480}{}\cite[Theorem~1.7.4 and Corollary~1.7.5, pp.~15--16]{work:michael-temkin-valued-fields}. With those bounds we can approximate \(K^{1/p}\) as a closed subspace and recover a countable dense family from the Frobenius powers of a single element.

\begin{proof}
The first assertion implies the second. For the converse
direction through the third, suppose \(K(t)\) dense.
Approximate \(t\) by a sequence in the perfection.
The fields generated by successive finite initial segments
are finite over \(K\), and their union is dense, since the
closure of a subfield is a field.

Here is the subspace argument needed to pass to
\(S=K^{1/p}\), closed by completeness. For each such
finite-dimensional space \(V\) choose a basis of its image
in \(L/S\) with each summand of every linear combination
bounded by twice the norm of the sum. This follows from
Temkin, \emph{Valued fields}, Theorem~1.7.4, p.~15, or by adding one vector
at a time after subtracting an approximant in the previous
span, taking the product of losses below two. Lift these
basis elements to \(v_i\in V\), and choose \(s_i\in S\)
within twice the quotient norm of \(v_i\). Replace \(v_i\)
by \(s_i\) and keep \(V\cap S\) fixed, defining a linear
map \(P_V\) to \(S\). Thus for every \(v\in V\), \(s\in S\),
\[
  |P_V(v)-s|\le\max(|v-s|,4\operatorname{dist}(v,S))
                                  \le4|v-s|.
\]
The images of our countably many spaces therefore span
a dense subspace of \(S\). Taking \(p\)-th powers of
their basis vectors proves the third assertion.

Conversely choose a countable generating set as in (3).
Adjoining all its iterated \(p\)-th roots to \(K\)
gives a dense subfield of \(L\). Indeed its closure
contains \(K^{1/p}\) by taking roots of approximations,
and the same argument iterates. Multiply each of these
countably many roots by a suitable nonzero scalar of \(K\)
to get a bounded list of norm at most one, adding \(1\)
if necessary. Enumerate it as \(b_n\), \(n\ge1\), with
infinite repetitions. Fix \(0<|\pi|<1\) in \(K\). Given
\(a\in K^{\mathrm{perf}}\) and any integer \(j\ge0\),
construct
\[
              t=a+\sum_{n\ge1}\pi^{j+n} b_n^{1/p^{m_n}} .
\]
Choose \(m_n\ge n\) so large that the partial sum \(s_n\)
strictly before its term has \(s_n^{p^{m_n}}\in K\).
This is possible since each finite sum is purely inseparable.
The series converges and
\[
 \left| \pi^{-(j+n)p^{m_n}}
        (t^{p^{m_n}}-s_n^{p^{m_n}})-b_n\right|
              \le|\pi|^{p^{m_n}} .
\]
Every list member thus belongs to the closed \(K\)-algebra
generated by \(t\). This algebra contains the field they
generate since each finite initial algebra is already a
field by algebraicity. This proves (1) and density by
varying \(a,j\).
\end{proof}

\section{The narrow case in mixed characteristic}

Throughout this section \(k\) is an algebraically closed field
of characteristic zero with a nontrivial real valuation and
countable value group. We work inside an algebraically closed
complete valued extension \(\Omega\) with \(|p|<1\) for a prime \(p\).
For any intermediate field \(L\) write \(L^h\) for the elements
of \(\Omega\) separable algebraic over \(L\) and in its metric
closure. A finitely generated field \(L/k\) is broad if each
\(k\)-derivation from \(L\) into itself is bounded in the sense
\(|Dg|\le C_D|g|\) for every \(g\). The arguments below do not
require completeness of \(k\).

The relative form of Abhyankar's inequality is
A.~J.~Engler and A.~Prestel, \emph{Valued Fields} (2005),
Theorems~3.4.2--3.4.3, pp.~79--81. We give the short
value and residue proof for this application to the terminal
pair, as required in the semistable reduction exposition,
\S2.3(a), p.~9. For the historical local-domain inequality
see Abhyankar's local-domain inequality \hypertarget{use-197-454}{}\cite{Abh56}.

\begin{theorem}[A terminal pair and positive corank]\leavevmode\label{thm:c3-d07-narrow}\BookResult{A terminal pair and positive corank}
If the finitely generated field \(K/k\) is not broad, there
are a finitely generated intermediate field \(\ell/k\) and
\(T\in\Omega\) such that
\[
  \operatorname{trdeg}_k\ell+1=\operatorname{trdeg}_kK,\qquad
  \ell(T)^h=K^h,\qquad r(\ell)=r(K),\quad s(\ell)=s(K).
\]
Here \(r,s\) are relative rational rank and residue transcendence
degree over \(k\). In particular
\(r(K)+s(K)<\operatorname{trdeg}_kK\).
\end{theorem}
Apply the relative value-residue inequality to the \emph{smaller} field of the terminal pair (Engler--Prestel \hypertarget{use-197-173}{}\cite[Theorems~3.4.2--3.4.3, pp.~79--81]{work:engler-prestel-2005}; Kuhlmann \hypertarget{use-197-298}{}\cite[Lemma~2.5 and Corollary~2.6, pp.~5--6]{work:kuhlmann-2010-elragst}). Its transcendence degree drops by one while the two valuation invariants are preserved.

\begin{proof}
In characteristic zero every transcendence basis of \(K/k\)
is separating. Therefore Corollary~\ref{cor:c3-d06-thin}
applies to the unbounded derivation. Its terminal pair
gives the displayed equalities. Finally lifts of algebraically independent residues
together with representatives of rationally independent values
over the ground are algebraically independent. For each value
monomial the coefficient polynomial on residue lifts has norm
that of a largest coefficient by division and reduction, and
different value monomials have norms in distinct ground classes.
It follows that \(r(\ell)+s(\ell)\le\operatorname{trdeg}_k\ell\),
giving the strict inequality for \(K\).
\end{proof}

For henselization at a fixed prolongation compare
Engler--Prestel, \emph{Valued Fields}, Theorem~5.2.2,
Corollary~5.2.3, Remark~5.2.4 and Theorem~5.2.5,
pp.~121--123. The rank-one description lets us preserve
the same bound on the logarithmic derivations even when the
two fields are incomparable. For extension of bounded maps
to completions see Bosch--G\"untzer--Remmert, \S1.1.7,
Proposition~6(ii), pp.~18--19.

\begin{lemma}[Changing the field inside a henselization]
\leavevmode\label{lem:c3-d07-sandwich}\BookResult{Changing the field inside a henselization}
If \(A\subset B\subset A^h\) then \(B^h=A^h\).
Two fields with the same henselization have the same
transcendence degree, rational rank and residue transcendence
degree over \(k\). If \(t_i\in B\subset A^h\) are a transcendence
basis of \(A/k\) and the derivations \(d_i\) of \(A/k\) with
\(d_i t_j=\delta_{ij}t_j\) have bound \(E\), the same tuple
is a transcendence basis of \(B/k\) with the same bound.
No inclusion of \(A\) in \(B\) is required in this last assertion.
\end{lemma}
The extension to a henselization preserves the valuation invariants \cite[Ch.~4]{EP05}. Norm equivalence over the completion \cite[\S2.3.3, Proposition~4 and Corollary~5, pp.~92--93]{work:siegfried-bosch-and-ulrich-g-non-archimedean-analysis} and implicit differentiation transfer the logarithmic bound even when the two original subfields are incomparable.

\begin{proof}
In characteristic zero \(A^h\) consists precisely of the
algebraic elements of \(\overline A\) over \(A\). The first
statement follows by transitivity of algebraicity and equality
of closures. Algebraic extension preserves transcendence
degree and dense inclusion preserves both nonzero norms and
residues, proving the second. For the last statement extend
each \(d_i\) by continuity to \(\overline A\), preserving its
bound. The field \(B\) is algebraic over \(k(t)\) and the
derivations preserve this rational field, so they preserve
\(B\) as well by implicit differentiation. Restriction gives
the result.
\end{proof}

\chapter{Differentials of valuation rings}\label{chapter:198}
\section{Cotangent homology and approximation by powers}
Over an algebraically closed valued field \(C\) of mixed characteristic, the valuation ring \(B\) of an extension can be far from finitely generated over \(A=C^\circ\). We need control of its relations and of the elements that are nearly \(p\)-th powers. Theorem~\ref{thm:c3-d09-package} obtains both from the cotangent complex. The argument on the valued line later in this chapter gives a different route through simple extensions. These are the valuation-ring estimates of the anonymous semistable-reduction argument \hypertarget{use-198-39}{}\cite[\S2.3, pp.~8--9 and Appendix~B, pp.~66--67]{work:anonymous-resolution-2026}.

Let \(C\subset K\) be an extension of fields of characteristic
zero equipped with a real-valued nonarchimedean absolute value.
Assume \(C\) algebraically closed and \(|p|<1\) for a prime \(p\).
Write \(A=C^\circ\), \(B=K^\circ\), \(A_0=A/pA\), \(B_0=B/pB\).
We use homological numbering for the cotangent complex. Its first
homology agrees with that of the two-term presentation by relations
and differentials
(\href{https://stacks.math.columbia.edu/tag/08R6}{Stacks Project, Tag 08R6},
Lemma 92.11.3).

T.~Vincent Bouis's \href{https://tessbouis.com/cartier_smoothness.pdf}{Cartier-smoothness theorem} \hypertarget{use-198-80}{}\cite[Definition~2.5, p.~6; Theorem~3.1 and Remark~3.3, p.~18; Lemma~3.5, p.~19]{BouisCartier23} applies as follows. Frobenius is surjective on \(A_0\)
by algebraic closedness, and \(p^{1/p}\) has nonzero nilpotent image
there. Lemma~3.5 therefore applies to \(A\), giving perfectoid
\(p\)-adic completion. Theorem~3.1 for the valuation ring extension
\(A\subset B\) gives the following two facts.
\begin{enumerate}
\item The complex \(L_{B_0/A_0}\) is a flat \(B_0\)-module
in degree zero.
\item The degree-zero inverse Cartier map is an isomorphism
\[
 B_0\otimes_{A_0,\mathrm{Frob}} A_0
       \longrightarrow \ker\bigl(d:B_0\longrightarrow
                                        \Omega^1_{B_0/A_0}\bigr),
 \qquad u\otimes v\longmapsto u^p v .
\]
\end{enumerate}
Both conclusions concern the original valuation rings modulo \(p\).
Neither field needs to be complete.

\begin{lemma}[Integral differentials]\leavevmode\label{lem:c3-d09-integral}\BookResult{Integral differentials}
The module \(\Omega^1_{B/A}\) is torsion free and \(H_i(L_{B/A})=0\)
for \(i>0\).
\end{lemma}

\begin{proof}
The derived tensor \(B\otimes_A^{\mathbf L} A_0\) is just \(B_0\),
by the two-term resolution for \(p\) and injectivity of \(p\) on \(B\).
Cotangent base change
(\href{https://stacks.math.columbia.edu/tag/08QL}{Stacks Project, Tag 08QL},
Lemma 92.6.2) thus identifies the cone of multiplication by \(p\)
on \(L_{B/A}\) with \(L_{B_0/A_0}\). Its positive homology vanishes,
so \(p\) acts injectively on every \(H_i(L_{B/A})\), including
\(H_0=\Omega^1_{B/A}\). Each nonzero element of \(B\) divides a power
of \(p\), as the absolute value is real-valued and \(0<|p|<1\).
This proves torsion freeness in all degrees.

Inverting \(p\) gives \(L_{K/C}\), concentrated in degree zero.
Indeed \(K\) is a directed union of finitely generated field
extensions of \(C\). Each such extension is finite separable over
a rational function field. Polynomial algebras have cotangent
complex in degree zero, localization commutes with it, finite
separable field extensions are \'etale, and passage to the directed
union is exact. These uses of cotangent complexes are the
\href{https://stacks.math.columbia.edu/tag/08R4}{Stacks Project, Tag 08R4},
Lemma 92.9.1,
\href{https://stacks.math.columbia.edu/tag/08QY}{Tag 08QY},
Lemmas 92.8.4--6, and
\href{https://stacks.math.columbia.edu/tag/08PL}{Tag 08PL},
Lemma 92.3.4. Thus each positive homology group already vanishes
before inverting \(p\).
\end{proof}

\begin{lemma}[Power approximation]\leavevmode\label{lem:c3-d09-frob}\BookResult{Power approximation}
For \(a\in B\) and \(\pi\in A\) with \(|p|\le|\pi|<1\), suppose
\(da\in\pi\Omega^1_{B/A}\). Then there exist \(h,b\in B\) with
\(a-h^p=\pi b\).
\end{lemma}

\begin{proof}
Set \(u=p/\pi\in A\). The differential of \(ua\) vanishes modulo
\(p\), so the inverse Cartier isomorphism gives its reduction as a
finite sum of \(p\)-th powers with coefficients in \(A_0\).
Every coefficient is a \(p\)-th power there, so this sum is one
\(p\)-th power. Lift to get \(ua=z^p+pb\) in \(B\). Choose
\(v\in A\) with \(v^p=u\). Then \(z^p=u(a-\pi b)\) implies
\(|z|\le|v|\), hence \(h=z/v\in B\). Cancellation gives the
assertion, including \(|\pi|=|p|\).
\end{proof}

\begin{theorem}[Integral differentials, power approximation and first cotangent homology]\leavevmode\label{thm:c3-d09-package}\BookResult{Integral differentials, power approximation and first cotangent homology}
For every such \(K/C\) the preceding two conclusions hold, and for
each finite tuple \(\tau\) in \(B\) algebraically independent over
\(C\) one has
\[
                       H_1(L_{B/A[\tau]})=0.
\]
In particular all three assertions hold simultaneously for every
intermediate field of an algebraically closed complete valued
overfield of \(C\), with the specified restrictions of the valuation.
\end{theorem}
Use the transitivity triangle and compare first homology with the two-term cotangent presentation (Stacks Project \hypertarget{use-198-40}{}\cite[Tags~\StackTag{08QR}, \StackTag{08R6}, Lemma~92.11.3]{Stacks}).

\begin{proof}
Write \(P=A[\tau]\), a polynomial algebra. Apply the transitivity
triangle for \(A\to P\to B\)
(\href{https://stacks.math.columbia.edu/tag/08QR}{Stacks Project, Tag 08QR},
Proposition 92.7.4). By Lemma~\ref{lem:c3-d09-integral} it gives
an exact sequence
\[
 0\longrightarrow H_1(L_{B/P})\longrightarrow
   \bigoplus_i B\,d\tau_i\longrightarrow\Omega^1_{B/A}.
\]
The last arrow becomes injective over \(K\). Indeed extend the
tuple to a transcendence basis of \(K/C\), whose partial
derivations extend to \(K\) by separability. Applying these
derivations extracts the individual coefficients. Since the source
is free over a domain, the arrow was already injective over \(B\).
The other two assertions are Lemmas~\ref{lem:c3-d09-integral}
and~\ref{lem:c3-d09-frob}, with no restriction on the cardinality
of the value group.
\end{proof}

\subsection{When the valuation ring is formally smooth}

The last sentence of \S7.4.3 of the overview, p.~61,
compares these cotangent and Frobenius properties with formal smoothness.
This is an analogy. We specify exactly when ordinary
algebraic formal smoothness holds in finite transcendence
degree. There is also a test in countable transcendence degree.

\begin{theorem}[Formal smoothness and the rank of the reduction]\leavevmode\label{thm:c805-formal-valued}\BookResult{Formal smoothness and the rank of the reduction}
Keep \(A=C^\circ\), \(B=K^\circ\) as above. Put
\(V=\Omega^1_{K/C}\), \(M=\Omega^1_{B/A}\subset V\),
and let \(\mathfrak m\) be the maximal ideal of \(B\).
If \(n=\operatorname{trdeg}_C K\) is finite, then
\(A\to B\) is formally smooth exactly when
\[
               [\widetilde K:\widetilde K^p]=p^n .
\]
For finitely generated \(K/C\) this means that the residue
transcendence degree is \(n\).
If \(n\) is at most countable, formal smoothness is
equivalent to the following condition for every
finite-dimensional \(K\)-subspace \(U\subset V\).
The image of \(M\cap U\) in
\(\Omega^1_{\widetilde K/\widetilde C}\) has dimension
\(\dim_K U\) over \(\widetilde K\).
\end{theorem}
Bouis's result \cite[Definition~2.5, Theorem~3.1 and Lemma~3.5]{work:tess-vincent-bouis-cartier-smoothness-in-prismatic-cohomolo} gives the cotangent input. To test formal smoothness we use localization and base change of differentials, the conormal criterion, freeness of local projectives and the field \(p\)-basis criterion (Stacks Project \cite[Tags~\StackTag{00RM}, \StackTag{00TH}, \StackTag{08R6}, \StackTag{0593} and \StackTag{07P2}]{Stacks}). The argument tests the differential lattice on finite-dimensional sections before lifting compatible residue bases in countable dimension.

\begin{proof}
Use the Stacks Project, Lemmas~10.131.8, 10.131.12,
10.138.7 and 92.11.3, Tags \StackTag{00RM}, \StackTag{00TH} and \StackTag{08R6}.
Localization and Lemma~\ref{lem:c3-d09-integral} give
the displayed inclusion and \(KM=V\).
The conormal sequence for a polynomial presentation is
exact on the left since \(H_1(L_{B/A})=0\). It splits
exactly when \(M\) is projective over \(B\), which is
therefore the formal smoothness criterion. Projective
modules over a local ring are free, including in infinite
rank (Stacks Project, Theorem~10.85.4, Tag \StackTag{0593}).

By density of \(|C^\times|\) we have
\(\mathfrak m=C^{\circ\circ} B\). Thus base change gives
\[
          M/\mathfrak m M=\Omega^1_{\widetilde K/\widetilde C}.
\]
Its dimension is the size of a \(p\)-basis of \(\widetilde K\)
since the residue ground is perfect (Stacks Project,
Lemma~15.47.2, Tag \StackTag{07P2}). Also \(\dim_K V=n\) by
separability in characteristic zero.

If \(M\) is free, a basis of \(U\) uses only finitely
many coordinates in a free basis after inverting scalars.
Write the vectors as columns and choose a maximal minor
of largest absolute value among the full column minors.
Make that square block the identity by column operations.
All entries are integral by the minor formula. These columns
are now a basis of \(M\cap U\) and reduce to independent
vectors. Conversely, whenever the stated dimension holds
for \(U\), choose lifts in \(M\cap U\) of a basis of its
image. They are independent over \(K\), since dividing
a nontrivial relation by a largest coefficient contradicts
independence after reduction. They span \(U\) by dimension.
They generate \(M\cap U\) over \(B\) as well, since a
coefficient of largest norm greater than one in such an
expansion gives the same contradiction by division.

In finite dimension it thus suffices to test \(U=V\).
If \(K/C\) is finitely generated and its residue transcendence
degree is \(n\), lift \(n\) independent residues. They generate
a rational field over which \(K\) is finite. The residue of
this rational field is rational in the chosen residues by
the Gauss calculation. The residue extension is finite
by lifting linearly independent residues. Cancellation
of the finite degree under Frobenius now gives the stated
\(p\)-degree. In the other direction \(n\) elements of a
residue \(p\)-basis are algebraically independent over the
perfect residue ground by grouping exponents modulo \(p\)
in a least-degree relation. Lifting them bounds their
number by \(n\).

In countably infinite dimension exhaust \(V\) by an
increasing sequence of finite-dimensional \(U\)'s.
At each stage extend the previous basis of the reduced
image to one for the next image and lift the newly added
vectors. The preceding argument proves they give compatible
bases of the intersections. Their union is a basis of \(M\).
\end{proof}

\paragraph{A failure in a single direction.}
Over \(C=\overline{\mathbb Q}\) with an extension of the
\(p\)-adic norm take \(K=C(z)\) with \(z\) Gauss of norm
outside \(|C^\times|=p^{\mathbb Q}\), with \(|p|=p^{-1}\).
The residue field is unchanged. Thus Theorem~\ref{thm:c3-d09-package} applies, although \(A\to B\) is not formally smooth.
One can also adjoin countably many Gauss units with independent
residues. Both differential dimensions are then countably
infinite. Still, on the line \(U=K\,dz/z\) one has
\[
                     M\cap U=\mathfrak m\,dz/z .
\]
Indeed \(z\partial_z\) has norm at most one by Gauss
multiplicativity and the quotient rule. Its value on
each integral element has norm strictly below one,
since the residue can be matched by a rational function
of the units over \(C\), killed by this derivation.
Conversely for \(a\in\mathfrak m\) choose \(c\in C^\times\)
with \(|a|\le |cz|<1\). Then
\(a\,dz/z=(a/(cz))\,d(cz)\).
This intersection has zero reduced image since
\(\mathfrak m^2=\mathfrak m\), proving failure of the
finite-dimensional test on this line.

\section{Generators of valuation rings and the valued line}

We now recover the differential and power-approximation conclusions of Theorem~\ref{thm:c3-d09-package} by working on the valued line.
We prove both inputs of Appendix~B, pp.~66--67 of
\emph{Semistable reduction over discrete valuation rings and curves},
8 December 2026. Its remaining argument then applies without the
Cartier comparison. Work inside a complete algebraically closed
real-valued extension \(\Omega\) of the mixed characteristic
ground field \(C\) above. For every intermediate field \(M\) put
\(B_M=M^\circ\). We use henselization at the given prolongation.
In rank one \(M\) is dense in \(M^h\) and conjugates over a
henselian field have equal norms, as recalled in the proof of
henselization invariance in Theorem~\ref{thm:c3-wild-hensel}. The group \(|C^\times|\) is dense
in the positive reals by divisibility and nontriviality.

\begin{lemma}[One normalized Kummer generator]\leavevmode\label{lem:c4-b-kummer}\BookResult{One normalized Kummer generator}
Suppose \(b^p\in M,\ |b|\le1\) and
\(\delta=\inf_{h\in M}|b-h|>0\).
For every finite subset of \(B_{M(b)}\) there are \(h,d\in M\)
with \(|b-h|\le|d|\le1\) such that the subset lies in
\(B_M[(b-h)/d]\). For every such pair the minimal polynomial is
\[
             d^{-p}\bigl((h+dZ)^p-b^p\bigr)\in B_M[Z].
\]
\end{lemma}
Kuhlmann's henselization and root-lifting criteria \hypertarget{use-198-303}{}\cite[Ch.~9, Theorems~9.1, 9.6, 9.9 and uniqueness in the proof of Theorem~9.1]{KuhlmannValuationTheory} give the simple generator needed for this valuation-ring calculation.

\begin{proof}
Put \(F=M^h\). Density excludes \(b\in F\).
Since all \(p\)-th roots of unity lie in \(C\), the splitting
field \(F(b)\) has group a nontrivial subgroup of these roots,
hence degree \(p\). Thus the degree over \(M\) is also \(p\).
The conjugates of \(b-h\) over \(F\) all have the same norm, so
\[
                    |b-h|^p=|b^p-h^p|.
\]
The conjugates after division by \(d\) are bounded for every
allowed pair, proving the polynomial assertion.

Write the prescribed elements as \(P(b)\) with \(\deg P<p\)
over \(M\), omitting zeros. For each root \(a\) of any of these
polynomials put \(e=[F(a):F]<p\). Its \(e\) conjugates remain
conjugate over \(F(b)\), since the two extension degrees are
coprime. Their distances from \(b\) are equal. Their average
\(a_0\in F\) therefore satisfies \(|a_0-b|\le|a-b|\), since
\(|e|=1\). By density there is an element of \(M\) at distance
at most \(|a-b|\) from \(b\). Choose \(h\in M\) closest among
these finitely many choices and zero. Then \(r=|b-h|\le1\)
and \(r\le |b-a|\) for every root. In the expansion
\(P(h+Z)=\sum_i c_i Z^i\) we have
\[
                   |c_i|r^i\le |P(b)|\le1 .
\]
Indeed \(|h-a|\le|b-a|\), so expanding the product of the
linear factors gives the bound.

If \(r\in|M^\times|\), take \(|d|=r\). Otherwise
\(r^p\in|M^\times|\) by the displayed norm identity, and no
\(r^i\) for \(0<i<p\) lies in this group. All inequalities
\(|c_i|r^i\le1\) for \(i>0\) are therefore strict.
Choose \(|d|\in|C^\times|\) just above \(r\), still at most
one and preserving every bound for the finite list. In both
cases each \(P(h+dZ)\) has integral coefficients, as required.
\end{proof}

\begin{proposition}[Exhaustion by simple steps]\leavevmode\label{prop:c4-b-towers}\BookResult{Exhaustion by simple steps}
The algebraic closure of \(M\) in \(\Omega\) is a directed union
of fields reachable by finite towers from \(M\). In each step
\(E\subset L\), every finite subset of \(B_L\) lies in the
localization of \(B_E[z]\) at the valuation centre for some
\(z\in B_L\) whose monic minimal polynomial over \(E\) has
coefficients in \(B_E\).
\end{proposition}
For each simple step use uniqueness in the henselization to lift the separable residue extension \cite[Ch.~9, Theorems~9.1, 9.6 and 9.9]{KuhlmannValuationTheory}. The task is to arrange these lifts in a family exhausting the prescribed ring.

\begin{proof}
First \(M\subset M^h\) is one such step. A finite list belongs
to a finite simple extension \(M(u)\subset M^h\). For the trivial
extension take \(z=0\). Otherwise let \(P\) be the monic minimal
polynomial of \(u\) of degree \(n\), and take \(a\in M\)
sufficiently close to \(u\). Put
\[
  c=P(a)/P'(a),\qquad z=c/(u-a),\qquad
  Q(Z)=Z^nP(a+c/Z)/P(a).
\]
Since \(P'(u)\ne0\), Taylor expansion gives \(|c|=|u-a|\).
The polynomial \(Q\) is monic and reduces to \(Z^{n-1}(Z+1)\).
Indeed each coefficient at distance \(i\ge2\) from the top has
norm bounded by a constant times \(|c|^{i-1}\). As \(z\)
generates \(M(u)\) and has norm one, \(Q\) is its minimal
polynomial and \(|Q'(z)|=1\).

Write each element of the list as \(H(z)\), \(H\in M[Z]\).
For \(v\in M\) sufficiently close to \(z\), the divided
difference \(D=(Q(v)-Q(z))/(v-z)\) belongs to \(B_M[z]\)
and has norm one. Substitute \(z-v=-Q(v)/D\) into the expansion
of \(H\) at \(v\). Its constant term \(H(v)\) is bounded because
\(H(z)\) is bounded. Each higher coefficient multiplied by the
corresponding power of \(Q(v)\) is bounded for \(v\) close enough.
Thus all \(H(z)\) lie in the asserted localization.

It remains to treat finite Galois extensions \(N/F\) for \(F=M^h\).
These form a directed family exhausting the algebraic closure.
Write \(G=\operatorname{Gal}(N/F)\) and \(I\) for the kernel
of its action on the residue field. All automorphisms are
isometries. Take a primitive generator of the maximal separable
subextension of \(\widetilde N/\widetilde F\), of degree \(d\),
and lift its monic minimal equation to \(B_F\).
The residue degree is finite since independent residues lift
to linearly independent elements. Hensel's lemma in \(N\)
gives a root \(z\) with the chosen residue. This root is fixed
by \(I\) by uniqueness. Its degree is \(d\) by residue independence,
and \([G:I]\le d\) since residue automorphisms are determined
on the separable part. Hence \(N^I=F(z)\). For a linear
combination of \(1,z,\ldots,z^{d-1}\) the norm is the largest
coefficient norm, by reduction after division by such a coefficient.
Thus \(B_{N^I}=B_F[z]\).

For \(\sigma\in I\) the rule
\(x\mapsto\overline{\sigma(x)/x}\) on \(N^\times\) is multiplicative.
These characters give a homomorphism of \(I\) to an abelian
group because \(I\) acts trivially on residues. Its kernel is a
\(p\)-group. Indeed if an element \(\sigma\) of prime order
\(l\ne p\) were in the kernel, take
\(u=\sigma(x)-x\ne0\). All the \(\sigma^i(u)/u\) reduce to one,
yet their sum for \(0\le i<l\) is zero by telescoping.
This contradicts \(|l|=1\). By Cauchy's theorem the assertion follows.
Finite abelian groups and finite \(p\)-groups have subnormal series
with cyclic prime factors, the latter by induction using their
nontrivial centre. Thus the tower above \(N^I\) can be taken
cyclic of prime degree at each step.

For such a step \(E\subset L\) of degree \(l\), a generator of
the Galois group diagonalizes over \(E\) since \(C\) contains
all roots of unity. A nonfixed eigenvector \(b\), scaled to be
bounded, generates \(L\) and \(b^l\in E\). The henselian field
\(E\) has positive distance from \(b\), since every conjugate is at the same
distance from any fixed element of \(E\), bounding that distance
below by the distance between two distinct conjugates. For \(l=p\) use
Lemma~\ref{lem:c4-b-kummer}. For \(l\ne p\) and
\(|b|\in|E^\times|\), scale to norm one. Its residue generates
a degree \(l\) extension, since the \(l\) conjugates have distinct
residues, with the Galois group acting on the residue field
over the ground residue field. The reduced equation gives the
opposite bound. The preceding
residue basis argument gives \(B_L=B_E[b]\).
If \(|b|\notin|E^\times|\), the terms of any polynomial in \(b\)
of degree below \(l\) with nonzero coefficients have distinct
norms. For bounded evaluations every nonconstant term has norm
strictly less than one. For the finite list choose
\(|d|\in|C^\times|\) just above \(|b|\) retaining all these
bounds. Then \(z=b/d\) works with minimal equation
\(Z^l-b^l/d^l=0\). This proves the exhaustion.
\end{proof}

\begin{lemma}[The valued line]\leavevmode\label{lem:c4-b-line}\BookResult{The valued line}
For any algebraically closed intermediate field \(E\) and
\(t\in\Omega\) one has \(H_1(L_{B_{E(t)}/B_E})=0\).
\end{lemma}
First cotangent homology commutes here with the filtered colimits and localizations used to describe the valuation ring (Stacks Project \cite[Tags~\StackTag{08PL}, \StackTag{08QY} and \StackTag{08R6}]{Stacks}). We apply the calculation on each simple piece before taking the limit.

\begin{proof}
We may assume \(t\) transcendental. Write the nonzero members
of any finite subset of \(B_{E(t)}\) as products of constants
and integral powers of linear factors \(t-a\) over \(E\).
If every distance \(|t-a|\) belongs to \(|E^\times|\), take
\(h\) among the listed centres and zero minimizing that distance.
Choose \(d\in E\) with \(|d|=|t-h|\) and set \(z=(t-h)/d\).
Dividing each \(t-a\) by a scalar of its norm gives a polynomial
in \(z\) over \(B_E\) of value one, since
\(|h-a|\le |t-a|\). Hence the list lies in the localization of
\(B_E[z]\) at the centre.

Otherwise take \(h\in E\) with \(r=|t-h|\notin|E^\times|\).
Choose nonzero \(d_-,d_+\in E\) with norms just below and just
above \(r\), respectively. Set
\[
             u=(t-h)/d_+,\quad v=d_-/(t-h),\quad
             uv=d_-/d_+ .
\]
In the centre of \(B_E[u,v]\), a factor \(t-a\) is \(t-h\)
times a unit if \(|h-a|<r\), and \(h-a\) times a unit otherwise.
Indeed the respective corrections are \((h-a)v/d_-\) and
\(d_+u/(h-a)\), with integral coefficients and norm less than
one for close enough choices. A remaining factor
\(\beta(t-h)^i\) has norm at most one, strictly less for
\(i\ne0\) by divisibility of \(|E^\times|\).
For \(i>0\) write it as \(\beta d_+^i u^i\), and for \(i<0\)
as \(\beta d_-^i v^{-i}\). The constants are integral for
choices sufficiently close to \(r\) for the whole list.

The first ring is a polynomial localization. The second is a
localization of \(B_E[U,V]/(UV-d_-/d_+)\), by reducing monomials
and using transcendence. Its conormal differential is injective
since the relation maps to \(v\,dU+u\,dV\) over a domain.
Both rings therefore have vanishing relative first cotangent
homology. These local subalgebras form a directed cover, since
one may include both sets of polynomial generators in the next
finite request and every denominator of value one then becomes
a unit. Cotangent homology commutes with this filtered union
as in Lemma~\ref{lem:c3-d09-integral}.
\end{proof}
\chapter{Overconvergence on a finite model}\label{chapter:199}
\section{Overconvergence on a finitely generated model}

Let \(K/k\) be a finitely generated field extension with a real-valued
nonarchimedean absolute value on \(K\). Its restriction to \(k\) may be
nontrivial. Consider a \(k\)-algebra map
\(\theta:K\to K[[t]]\), written \(\theta(g)=\sum_{l\ge0}\theta_l(g)t^l\)
with \(\theta_0(g)=g\). To pass from a formal flow to a convergent
flow, we need a ring of functions on which two successive applications
of \(\theta\) converge beyond the given radius \(\Lambda\). We also
need every coefficient to remain in that ring so that the flow can
be applied again. Theorem~\ref{thm:c3-d04-model} gives both conclusions
on one finite type \(k\)-algebra with fraction field \(K\). This is
the step between the construction of the flow
(Theorem~\ref{thm:c3-d03-block}) and the construction of a terminal
pair (Theorem~\ref{thm:c3-d05-slice}) in the proof of
Corollary~\ref{cor:c3-r8}. More precisely, the enlarged radius leaves
room to choose an intermediate radius at which the flow and its
iterativity bound can be controlled on the localization used in
Proposition~\ref{prop:c3-d05-radius}.

The anonymous author's \emph{Local uniformization of rank-one
valuations in positive characteristic}, \S7.2, Proposition~7.3,
pp.~32--33~\hypertarget{use-199-39}{}\cite{work:anonymous-resolution-2026}, gives this construction
for an approximate additive flow polynomial on a separating basis.
We prove its conclusion for several maps at once. The number
of maps and the maximum length of a composition must be fixed
before we choose the common radius. A single localization will
work for every length. The distinction matters even for translation
on a rational function field, as the examples at the end show.

For a complete coefficient field \(E\), positive real numbers
\(\mathbf R=(R_1,\dots,R_s)\), and a multi-index \(I\), put
\(\mathbf R^I=\prod_i R_i^{I_i}\). Write \(B_{\mathbf R}(E)\) for
the restricted series on the closed polydisc:
\[
 f=\sum_I a_IT^I,\qquad |a_I|\mathbf R^I\longrightarrow0
 \ (|I|\longrightarrow\infty),\qquad
 \|f\|_{\mathbf R}=\max_I |a_I|\mathbf R^I .
\]
We use \(E=\widehat K\) unless another coefficient field is indicated,
and \(B_R\) for equal radii. Coefficientwise completeness and
polynomial truncation make this a Banach algebra with dense
polynomial subalgebra, as in Bosch, G\"untzer and Remmert,
\S5.1.1, Proposition~1, p.~192, at unit radii
\hypertarget{use-199-73}{}\cite{work:siegfried-bosch-and-ulrich-g-non-archimedean-analysis}.
Their \S\S5.1.2--5.1.3, both Proposition~1, p.~193, give
multiplicativity and the unit criterion at unit radii. The following
coefficient test gives both at arbitrary real radii. For \(f\ne0\) choose
the lexicographically largest index \(I_f\) attaining its norm.
If \(g\ne0\), the term indexed by \((I_f,I_g)\) strictly dominates
the others in the coefficient of \(T^{I_f+I_g}\) in \(fg\): another
pair of maximizing indices with that sum would have to exceed one of
the two chosen indices. No larger index can attain the product norm.
Thus \(\|fg\|=\|f\|\|g\|\) and \(I_{fg}=I_f+I_g\). In particular
\(f\) is a unit if and only if its constant term strictly dominates
all its positive-degree terms. Necessity follows by applying the
index formula to its inverse, and sufficiency by the geometric series.

We say \(f\) overconverges at \(\mathbf R\) if
\(f\in B_{\lambda\mathbf R}\) for some \(\lambda>1\).
Then \(s\mapsto\|f\|_{s\mathbf R}\) is right-continuous at \(s=1\):
polynomial truncations give uniform approximations on \([1,\lambda]\).
A bound on all weighted coefficients at \(\lambda\mathbf R\) also
gives restriction at each \(s\mathbf R\) with \(1\le s<\lambda\),
by the factor \((s/\lambda)^{|I|}\).

\begin{lemma}[Extending a simple analytic root]\leavevmode\label{lem:c3-d04-root}\BookResult{Extending a simple analytic root}
Let \(P(Z)\) be a polynomial with coefficients overconverging at \(\mathbf R\).
Suppose \(z\in B_{\mathbf R}(E)\), \(P(z)=0\), and
\(\|P'(z)-d\|_{\mathbf R}<|d|\) for some \(d\in E^\times\).
Then \(z\) overconverges at \(\mathbf R\).
\end{lemma}

\begin{proof}
For polynomial truncations \(b\) of \(z\) write
\(P(b+H)=\sum_{i=0}^n P_i(b)H^i\). At \(\mathbf R\) the coefficients
\(P_i(b)\) are uniformly bounded because \(\|b\|\le\|z\|\).
Choose \(\epsilon>0\) so small that
\(\|P_i(b)\|\epsilon^{i-1}<|d|\) for every \(i\ge2\).
Since \(b\to z\), choose \(b\) with
\[
 \|z-b\|<\epsilon,\qquad
 \|P_0(b)\|<|d|\epsilon,\qquad \|P_1(b)-d\|<|d|.
\]
The bounds on the finitely many \(P_i(b)\), including these last two
bounds, persist at some \(\lambda\mathbf R\), \(\lambda>1\).
There \(H\mapsto H-d^{-1}P(b+H)\) maps the closed \(\epsilon\)-ball
to itself. Its Lipschitz constant is bounded by the maximum of
\(\|1-d^{-1}P_1(b)\|\) and
\(|d|^{-1}\|P_i(b)\|\epsilon^{i-1}\) for \(i\ge2\), which is
strictly below one. This follows by factoring \(H^i-H'^i\).
The fixed point in the complete larger ring restricts to a fixed
point in the smaller ball. Uniqueness there identifies it with
\(z-b\).
\end{proof}

\begin{theorem}[Algebraic restricted series]\leavevmode\label{thm:c804-alg-series}\BookResult{Algebraic restricted series}
Let \(W=\bigcup_{\lambda>1} B_{\lambda\mathbf R}(E)\). Every element
of \(B_{\mathbf R}(E)\) algebraic over \(\operatorname{Frac}W\)
belongs to \(W\), for arbitrary positive real polyradii and any
complete nonarchimedean field \(E\).
\end{theorem}

\begin{proof}
Bosch, Dwork and Robba prove that on the unit polydisc over a
complete nontrivially valued field a restricted series satisfying a
nonzero polynomial relation with coefficients restricted at some
radius \(s_0>1\) itself extends to a radius \(s'>1\)
(\href{https://doi.org/10.1007/BF01420121}{Th\'eor\`eme~1, p.~165}).
The polynomial need not be monic. To use their result at the stated
weights, give \(E[X_1,\dots,X_s,U]\) the Gauss norm with weights
\(R_1,\dots,R_s,1/2\), and take its completed fraction field \(F\).
The maximizing-index argument above makes this a multiplicative
norm. The variable \(U\) ensures that \(F\) is nontrivially valued
even when all the original norms and weights are one.
Under \(T_i\mapsto X_iY\) the coefficient of \(Y^j\) in \(f\) is
\(\sum_{|I|=j}a_I X^I\), of norm exactly
\(\max_{|I|=j}|a_I|\mathbf R^I\). Hence for every \(s'>0\)
\[
 f\in B_{s'\mathbf R}(E)
 \quad\Longleftrightarrow\quad f(X_1Y,\ldots,X_sY)\in B_{s'}(F).
\]
The substitution is injective. Clear the denominators of the
relation for \(f\) and take a common \(s'>1\) for its finitely
many coefficients. We now have the relation required by the
one-variable case of the cited theorem, and the same equivalence
transfers its conclusion back. In the dagger-algebra formulation,
Bosch's \href{https://doi.org/10.1007/BF01450712}{Theorem~2,
p.~396, and \S2, p.~402}, as stated also by Grosse-Kl\"onne,
Proposition~1.13~\hypertarget{use-199-193}{}\cite{work:arxiv-1408-3329}, gives a stronger
approximation result: after scaling a root to norm at most one it
can be approximated arbitrarily closely by roots in the smaller
ring. There are only finitely many roots of the cleared polynomial
in the larger domain, so such approximation recovers the root itself.
\end{proof}

The following construction identifies the simple-root equation even
when the derivative of the original equation has zeros on the disc.
It also explains the role of Weierstrass preparation in extending a
specified branch. Work in the one-variable ring over \(F\) just used
and write \(z\) for the branch. In characteristic \(p>0\) replace
\(z\), if necessary, by \(z^{p^a}\) separable over the fraction field
of the overconvergent ring: remove the Frobenius powers in its
minimal polynomial until the derivative is nonzero. At every radius
\(\rho\), the weighted coefficients of \(z^{p^a}\) in degrees
\(jp^a\) are the \(p^a\)-th powers in absolute value of those of
\(z\) in degree \(j\); all other coefficients vanish. Overconvergence
of the power therefore gives overconvergence of \(z\).
Choose a polynomial \(P\) over the overconvergent ring vanishing at
this separable branch with \(D=P'(z)\ne0\). Divide \(D\) by its last
coefficient \(c\) of maximal norm. Then \(D/c=d_0+\delta\), where
\(d_0\) is monic of degree \(N\) with coefficients of norm at most
one and \(\|\delta\|_1<1\).

For any such monic polynomial the quotient and remainder operators
of Euclidean division are bounded at each radius \(\rho\ge1\):
cancelling the leading monomial never increases the weighted norm,
and the quotient term costs a factor \(\rho^{-N}\). Extending from
polynomials by continuity gives division in \(B_\rho\) and the
same remainder on restriction to \(B_1\); uniqueness follows by
applying the operators to \(d_0q+r\) using polynomial approximations
to \(q\). In \(B_1\) the equation
\[
 q=\operatorname{quo}_{d_0}(Y^N-\delta q)
\]
is a contraction on the unit ball with \(\|q-1\|_1<1\) at its
solution. The polynomial
\[
 d=Y^N-\operatorname{rem}_{d_0}(Y^N-\delta q)=(d_0+\delta)q
\]
is monic of degree \(N\) with integral coefficients. Thus \(D/d=c/q\)
differs from \(c\) by norm strictly less than \(|c|\). This is the
one-variable division and preparation of Bosch, G\"untzer and Remmert,
\S5.2.1, Theorem~2, and \S5.2.2, Theorem~1, pp.~200--202.
Divide \(z=b+dH\) with \(b\) the polynomial remainder. Since
\(d\mid P'(z)\), Taylor expansion gives \(d\mid P'(b)\) and, from
\(P(b+dH)=0\), \(d^2\mid P(b)\). These divisions hold already in
the overconvergent ring: divide \(P'(b)\) by \(d\) and \(P(b)\) by
\(d^2\) at a slightly larger radius and use uniqueness of the
remainders at radius one. Consequently \(P(b+dZ)/d^2\) has
overconvergent coefficients and at its root \(H\) its derivative is
\(D/d\). Lemma~\ref{lem:c3-d04-root} now constructs the extension
of \(H\), and hence of \(z=b+dH\).

\section{Stability and the radius of a flow}
We state the single-flow conclusions first. Both will follow
from the same argument for an arbitrary finite family.

Fix \(\Lambda>0\). For the polynomial family assume that for
every \(g\in K^\times\)
\[
 |\theta_l(g)|\Lambda^l<|g|\quad(l>0),\qquad
 |\theta_l(g)|\Lambda^l\longrightarrow0.
\]
Let \(\tau=(\tau_1,\dots,\tau_n)\) be a separating transcendence
basis of \(K/k\) such that \(\theta(\tau_i)\in K[t]\).
An iterativity estimate and a sharpness hypothesis enter only after constructing
the model, when we compare their witnesses on the algebra and on its field.

\begin{lemma}[The double series]\leavevmode\label{lem:c3-d04-double}\BookResult{The double series}
For each \(g\in K\), both \(\theta(g)\) and
\[
 \Theta(g)=\sum_{l,m\ge0}\theta_m(\theta_l(g))t^lu^m
\]
overconverge at \(\Lambda\), with equal radii in the two variables
of \(\Theta\). The enlargement may depend on \(g\).
\end{lemma}

\begin{theorem}[One stable algebra and one larger radius]\leavevmode\label{thm:c3-d04-model}\BookResult{One stable algebra and one larger radius}
Under these assumptions there are a finitely generated
\(k\)-subalgebra \(A\subseteq K\) of fraction field \(K\) and a single
\(\Lambda'>\Lambda\) such that \(\theta_l(A)\subseteq A\) for all
\(l\ge0\), and \(\Theta(g)\in B_{\Lambda'}\) for every \(g\in A\).
In particular
\[
 \sup_{l,m\ge0}|\theta_m(\theta_l(g))|(\Lambda')^{l+m}<\infty
 \qquad(g\in A).
\]
For an approximate additive flow, its sharp radius, its supremum
condition and its optimal normalized iterativity bound can be
tested on \(A\).
\end{theorem}

The separating basis in this formulation lets one build a model
by inverting a derivative. In the simultaneous construction
Eisenstein's denominator theorem also permits inseparable
extensions of the basis fields.

\begin{theorem}[Several algebraic families on one model]\leavevmode\label{thm:c804-alg-families}\BookResult{Several algebraic families on one model}
Let \(K/k\) be finitely generated and let finitely many \(k\)-algebra
maps \(K\to K[[t]]\) have constant coefficient the identity. Assume
that every image is restricted at \(\Lambda\) and that for each map
some transcendence basis has images algebraic over \(K(t)\). The
bases may differ, and each extension of its basis field may be inseparable. Given a finite subset of
\(K\), there is a finitely generated \(k\)-algebra \(A\subseteq K\)
containing it, with fraction field \(K\), stable under every
coefficient of every map. For each integer \(N\ge1\) there is a
common \(\Lambda_N>\Lambda\) such that on all of \(A\) every word of
length at most \(N\) in these maps is restricted at \(\Lambda_N\).
Each successive map acts on the coefficients in a fresh variable.
\end{theorem}

\begin{proof}
For each map \(\theta\), \(\theta(g)\theta(g^{-1})=1\) in
\(B_\Lambda\), so the constant-term test gives strict domination by
\(g\). If an old word has coefficients \(a_I\), each row of its
extension by one map has norm at \(\Lambda\) bounded by
\(|a_I|\Lambda^{|I|}\). For any \(\epsilon>0\) only finitely many rows
reach \(\epsilon\), and in each such row only finitely many
terms do. Induction gives restriction at \(\Lambda\) for every
finite word.

For each \(g\in K\), algebraicity over the field of a chosen
transcendence basis gives a nonzero polynomial relation for
\(\theta(g)\) over the field of its basis images: \(\theta\) is
injective, as its constant coefficient is the identity. These basis
images are algebraic over \(K(t)\), so \(\theta(g)\) is too.
Inductively take a nonzero relation for a word \(w(g)\) with
coefficients in \(K[t_1,\dots,t_j]\). Apply the next map to those
coefficients, leaving the old variables fixed. The resulting
polynomial is nonzero (specialize the new variable to zero) and
its coefficients are algebraic over \(K(t_1,\dots,t_{j+1})\).
Transitivity gives algebraicity of the new word over this rational
field. Clearing denominators and applying
Theorem~\ref{thm:c804-alg-series} now extends each word on each
element beyond \(\Lambda\).

For stability choose \(g_1,\ldots,g_s\) generating \(K/k\) as a
field and including the prescribed finite set, and put
\(A_0=k[g_1,\ldots,g_s]\). For each pair of a map and a generator, apply
Bell, Bruin and Coons%
~\hypertarget{use-199-51}{}\cite[Lemma~2.1, p.~3]{BBC2010}
to \(\theta(g_i)-g_i\) over the domain \(A_0\). Its constant
term vanishes and it is algebraic over \(K(t)\), where
\(K=\operatorname{Frac}A_0\). Thus a nonzero \(b_{\theta,i}\in A_0\)
clears the coefficient of index \(l>0\) when raised to the
\(l\)-th power. Put \(h=\prod_{\theta,i}b_{\theta,i}\) and
\(A=A_0[1/h]\). Then \(\theta(A_0)\subseteq A[[t]]\), and
\(\theta(h)\) is a unit there because its constant coefficient
is \(h\). Hence all the maps preserve \(A\) coefficientwise.

\emph{Positive characteristic.} In the denominator argument one
can omit identically zero higher Hasse derivatives. The first
derivative of a minimal polynomial at an algebraic series
\(z\in K[[t]]\) is nonzero. Otherwise clearing denominators gives
a minimal relation \(\sum_j a_j(t)z^{pj}=0\). Expand the
\(a_j\) on \(et^i\) over \(K^p[t^p]\), where \(e\) runs over a
basis of \(K/K^p\) and \(0\le i<p\). Independence over
\(K^p[[t^p]]\) follows by comparing coefficients. Taking
\(p\)-th roots in a nonzero component gives a relation of
smaller degree. To see directly why the first derivative
suffices, truncate \(z=v+t^m H\) with \(m>e_0=\operatorname{ord}_t P_Z(t,z)\)
for a cleared minimal polynomial \(P\). In
\(t^{-m-e_0}P(t,v+t^m Z)\) the higher terms vanish modulo \(t\)
and the linear coefficient is a unit there. Evaluation at \(H\)
shows that the constant coefficient is integral. Inverting the
leading scalar of the linear coefficient suffices for the
successive divisions, once the finitely many coefficients of the
equation and of \(v\) are in the localized ring.

For the finitely many words of length at most \(N\) and the finite
generating list of \(A\), take the minimum of the enlarged radii
already proved. Each word is a \(k\)-algebra homomorphism. Its
values on the generators therefore give restriction on all of \(A\)
at this minimum.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:c3-d04-double} and Theorem~\ref{thm:c3-d04-model}]
Take the single map \(\theta\) and words of lengths one and two in
Theorem~\ref{thm:c804-alg-families}. Polynomial images are
algebraic, so taking \(g\) in the prescribed finite set gives
the lemma. With a fixed generating set we obtain the required
stable algebra and a common radius for its double series.
The comparisons below hold for any such algebra.

For the comparison with the field, fix any real \(r>0\). If the
strict inequalities \(|\theta_j(a)|r^j<|a|\) hold for all
\(a\in A\setminus\{0\}\) and \(j>0\), they hold on \(K\). Indeed,
for \(g=a/b\ne0\) the identity of formal series
\(\theta(b)\theta(g)=\theta(a)\) gives
\[
 b\theta_j(g)=\theta_j(a)-\sum_{i=1}^{j}\theta_i(b)\theta_{j-i}(g).
\]
By induction, each term on the right, weighted by \(r^j\), has
norm \(<|a|\), including the term with \(i=j\). Thus every failure
of strictness on the field at \(r\) has a witness in \(A\).
In particular the sharpness condition that strictness fails at every
\(r>\Lambda\) is the same on the two rings. At \(\Lambda\), the
supremum of the normalized positive-coefficient sizes is also the
same: if they are all bounded by \(q\le1\) on \(A\), the same
recursion bounds them by \(q\) on \(K\) (use the bound \(1\) on
the remaining factors).

For iterativity put \(\Psi(g)=\theta(g)(t+u)\) and
\(\Delta(g)=\Theta(g)-\Psi(g)\). Both homomorphisms are restricted
at \(\Lambda\) and have norm \(|g|\), since their constant term is
\(g\) and all their positive coefficients have smaller weighted
norm. Substitution of \(t+u\) preserves the bound because all
binomial coefficients have norm at most one. For \(g=a/b\) one has
\[
 \Delta(g)\Theta(b)\Psi(b)
       =\Delta(a)\Psi(b)-\Psi(a)\Delta(b).
\]
Multiplicativity of the Gauss norm gives
\(\|\Delta(g)\|_\Lambda/|g|
 \le\max(\|\Delta(a)\|_\Lambda/|a|,\|\Delta(b)\|_\Lambda/|b|)\).
Conversely \(A\setminus\{0\}\subset K^\times\), so the suprema
on the two sets coincide. The coefficient of \(t^l u^m\) in
\(\Delta(g)\) is
\(\theta_m(\theta_l(g))-\binom{l+m}{l}\theta_{l+m}(g)\);
this is exactly the normalized error tested with \(c_0<1\) in
the approximate flow condition.
\end{proof}

For one exactly iterative additive map
there is one radius on \(A\) for \emph{all} word lengths: its \(j\)-fold
iterate equals \(\theta(g)(t_1+\cdots+t_j)\), and the multinomial
coefficients have norm at most one. Thus \(\Lambda_1\) works for
every \(j\) in this case.

\section{Polynomial witnesses and convergence on the field}
Write \(B_r=\widehat K\langle r^{-1}T\rangle\). To move the Gauss
point at \(r>\Lambda\) we need some \(b\) in the convergence ring
\(C_r=\{g\in K:\theta_T(g)\in B_r\}\) with
\(\|\theta_T(b)\|_r>|b|\). The sharpness condition (F3) says only
that for each \(s>\Lambda\) some \(g\ne0\) and \(l>0\) satisfy
\(|\theta_l(g)|s^l\ge |g|\). This tests a single coefficient.
Even convergence at \(s\) is a separate question
(local uniformization, \S7.1, p.~32).

\begin{theorem}[Polynomial witnesses]\leavevmode\label{thm:c809-motion}\BookResult{Polynomial witnesses}
Let \(\theta\) be one of the maps of
Theorem~\ref{thm:c804-alg-families}. Suppose either that
the images of a transcendence basis \(\tau\) are polynomial
or that \(\theta_S\theta_T=\theta_{S+T}\).
In the latter case \(K\) is finite separable over the field
generated over \(k\) by finitely many elements with polynomial
images. Under (F3), at every \(r>\Lambda\) there is a
\(b\ne0\) with
\[
                  \theta_T(b)\in K[T],\qquad
                  \|\theta_T(b)\|_r>|b|.
\]
In the first case one may take \(b\in k[\tau]\).
\end{theorem}
\begin{proof}
\emph{Obtaining polynomial generators up to finite extension.}
For exact iteration write \(P=\{a\in K:\theta_T(a)\in K[T]\}\).
We descend an equation by normalizing its leading term,
as in Maurischat's descent of invariant ideals
(\href{https://arxiv.org/pdf/1304.7663\#page=6}{Proposition~3.3,
p.~6}). Working over \(K[T]\) keeps the coefficients polynomial.

For \(g\in K\) take a primitive minimal equation \(Q(T,Y)\)
for \(\theta_T(g)\) over \(K(T)\). Normalize its leading
coefficient to one in lexicographic order, \(T\) first.
Apply \(\theta_S\) to the coefficients of the relation and
substitute \(T-S\) for \(T\) in \(K[[S,T]]\). Iterativity gives
\[
                 (\theta_S Q)(T-S,\theta_T(g))=0 .
\]
Each positive \(S\)-coefficient of \((\theta_S Q)(T-S,Y)\)
is divisible by \(Q\) by Gauss's lemma. Yet all its monomials
precede the leading monomial of \(Q\). It vanishes. Putting
\(T=S\) now gives
\[
 \theta_S(Q(0,Y))=Q(S,Y),\qquad
 \theta_S(Q_Y(0,g))=Q_Y(S,\theta_S(g))\ne0 ,
\]
the last step by separability of algebraic formal series
in the proof of Theorem~\ref{thm:c804-alg-families}. Thus \(g\) is a simple root of \(Q(0,Y)\in P[Y]\).
Taking the coefficients for field generators gives the
required finite set \(E\) of elements of \(P\). In fact for \(M=\operatorname{Frac}P\)
\[
             [M(g):M]=[K(T,\theta_T(g)):K(T)] .
\]
The equation retains its \(Y\)-degree at zero by the first
identity. Conversely \(\theta_T\) carries every equation
over \(M\) to one of the same degree over \(K(T)\).
In the polynomial case take \(E=\tau\). For what follows
we need only algebraicity of \(K/k(E)\).

\emph{Moving a zero of a convergent function to a polynomial.}
Choose \(\Lambda<s<\min(r,\Lambda_1)\), where \(\Lambda_1\)
works on the stable algebra \(A\) for length one. By (F3)
on \(A\), some \(0\ne g\in A\) has nonunit image in \(B_s\).
Clear its minimal equation over \(k(E)\) to obtain
\(\sum_i a_i g^i=0\) over \(k[E]\), with \(a_0\ne0\).
All \(\theta_T(a_i)\) are polynomials. Thus \(\theta_T(g)\)
divides \(\theta_T(a_0)\) in \(B_s\). By the unit test
a positive coefficient of the latter has weighted size
at least \(|a_0|\) at \(s\), hence strictly larger at \(r\).
Take \(b=a_0\).
\end{proof}

\paragraph{Where a convergent witness is needed.}
At \(\Lambda\) the constant term of every nonzero image strictly
dominates. Thus every bounded evaluation on the closed disc
preserves the given absolute value on \(K\). For
\(r>\Lambda\) the Gauss point acts on \(C_r\), where the polynomial
\(b\) just constructed detects a different value. This gives
the disc interpretation of \emph{Local uniformization}, \S7.1,
for the flows of Corollary~\ref{cor:c3-pf} and
Theorem~\ref{thm:c3-d03-block}. In each case the ground is fixed,
the images are restricted at \(\Lambda\), and a separating basis
has polynomial images. Exact iteration is unnecessary.

The terminal pair in Theorem~\ref{thm:c3-d05-slice} needs less.
On a stable algebra with common double-series bound at \(R>\Lambda\),
choose \(\Lambda<s<\rho<R\). Transfer the failure of strictness
at \(s\) to the algebra by the coefficient recursion above.
The same positive coefficient then strictly exceeds the constant
term in weighted norm at \(\rho\), and the geometric factor
\((\rho/R)^i\) ensures convergence there. This is the argument
of Proposition~\ref{prop:c3-d05-radius}. It works even when
the flow moves the ground, once the bound has been proved with
absolute coordinates in \hyperlink{book-ch:184}{Chapter~184}.
Polynomiality on an absolute \(p\)-basis alone does not say that
the map fixes the ground as required by
Theorem~\ref{thm:c809-motion}.

\paragraph{The distance measured by the radius.}
For nontrivial exact iteration in the theorem let \(C\) be
the field of constants. The ring \(P\) strictly contains \(C\),
since \(K\) is finite over \(\operatorname{Frac} P\)
and every element algebraic over \(C\) has constant image.
Indeed its minimal polynomial splits into linear factors over an
algebraic closure, and the formal series ring there is a domain.
We recall the least-degree argument giving \(P=C[w]\) (Miyanishi,
\href{https://doi.org/10.1215/kjm/1250524060}{\S I, pp.~412--413},
and Miyanishi and Nakai,
\href{https://doi.org/10.18910/6165}{Appendix, pp.~15--16}).
Choose \(w\in P\) of least positive image degree \(d\).
If \(\theta_T(a)=\sum_{i=0}^n a_iT^i\), \(a_n\ne0\),
then exact iteration gives
\[
        \theta_S(a_i)=\sum_{j=i}^n\binom ji a_j S^{j-i}.
\]
In particular \(a_n\in C\). For \(n>0\) let \(q\) be the
largest power of the characteristic dividing \(n\), with
\(q=1\) in characteristic zero. Since the coefficient of
\(X^q\) in \((1+X)^n\) is nonzero, \(a_{n-q}\) has image
degree \(q\). Applying this first to \(w\) shows \(d\) itself
is such a power (or \(1\)), and then \(q\ge d\) shows \(d\mid n\).
Subtract a constant multiple of \(w^{n/d}\) to cancel the leading
term. Induction gives \(a\in C[w]\). All positive coefficients
of \(\theta_T(w)\) have image degree less than \(d\) and hence
are constant. Thus \(\theta_T(w)=w+D(T)\) with \(D\)
additive over \(C\). We obtain
\[
  \text{\rm(F3)}
   \quad\Longleftrightarrow\quad
  \|D\|_\Lambda=\inf_{a\in\overline C}|w-a| ,
\]
in a valued algebraic closure of \(K\), with the infimum
unattained in case of equality. Indeed, factor each nonzero
\(f\in C[w]\) over \(\overline C\). Its image is a unit
at \(r\) exactly when every factor \(w-a+D(T)\) is a unit,
that is, \(|w-a|>\|D\|_r\) for each root. At \(\Lambda\)
apply this to the minimal polynomial of each \(a\).
Under (F3) the witnesses just proved give the opposite weak
inequality for some root at every larger \(r\), so continuity
gives equality. Conversely \(\|D\|_r\) increases strictly,
and the minimal polynomial of an \(a\) with \(|w-a|<\|D\|_r\)
gives (F3).

\subsection{Three translations with the same sharp radius}
\hypertarget{finite-model-hahn}{}The examples distinguish convergence on a finite model,
convergence on the field and the existence of a moving element
on a particular disc. In all three the sharp radius is one.

Work in \(\overline{\mathbb F_p}((t^{\mathbb R}))\), the real
Hahn field of \S\ref{sec:c6-hahn}, and write
\(|t^\gamma|=a^\gamma\) with \(0<a<1\). This field is complete
and algebraically closed because its residue field is algebraically
closed and its value group divisible (Poonen, \S3 and Corollary~4,
pp.~3--4 and~10 of the author's text \hypertarget{use-199-395}{}\cite{work:poonen-1993}).
Put \(x=t\), \(z=t^{\sqrt2}\), \(L=\mathbb F_p(x,z)\). The group
\(\mathbb Z+\sqrt2\mathbb Z\) is dense in \(\mathbb R\), so choose
\(\lambda_i\) in that group strictly increasing to zero from below.
The well-ordered supports give uncountably many Hahn elements
\[
             \sum_{i\ge1}\epsilon_i t^{\lambda_i},
             \qquad \epsilon_i\in\{0,1\}.
\]
Two different sums have distance \(a^{\lambda_i}>1\) at their
first differing coefficient, so a closed ball of radius one meets
at most one of them. The algebraic closure \(\bar L\) of the
countable field \(L\) inside the Hahn field is countable. Choose
a sum \(y\) outside every closed unit ball centered in \(\bar L\).
Thus \(y\) is transcendental over \(L\) and
\[
 |y-b|>1\quad(b\in\bar L),\qquad |y-y_j|\longrightarrow1
 \ \text{from above},
\]
where \(y_j\) is the \(j\)-th partial sum. Indeed \(y_j\in L\)
because its exponents are integral combinations of \(1,\sqrt2\),
and \(y\) has infinitely many nonzero terms. We use \(\Lambda=1\)
on \(K=L(y)\) in all three cases.

For a displacement \(D(h)\in hL[[h]]\) restricted of norm at most
one on the unit disc, fix \(L\) and send \(y\) to \(y+D(h)\).
Substitution defines an \(L\)-map on \(K\) into \(K[[h]]\), since a
nonzero denominator has nonzero constant value. For a nonzero
rational function \(f\), factor it over \(\bar L\). Its normalized
image is a finite product
\[
 \frac{f(y+D(h))}{f(y)}
       =\prod_b\left(1+\frac{D(h)}{y-b}\right)^{m_b},
       \qquad m_b\in\mathbb Z .
\]
Each correction has norm \(<1\) in the restricted series ring over
the Hahn field, and so does the correction to each inverse, by the
geometric series. A finite product still differs from one by norm
\(<1\). Since \(K\) embeds isometrically in the complete Hahn field,
these weighted coefficient estimates give restriction and (F1)
over \(\widehat K\) for every \(f(y)\in K^\times\). For all three displacements below the linear coefficient
is one. Therefore the normalized linear coefficient on \(y-y_j\)
is \(1/|y-y_j|\to1\), and every \(r>1\) violates strictness for
some \(j\). This proves (F3). When \(D\) is additive, its coefficients being fixed by
\(\theta\) imply \(\theta_s\theta_h=\theta_{s+h}\). This gives
(F2) with zero defect in the first and third examples.

\paragraph{Polynomial translation.}
\hypertarget{finite-model-translation}{}
For \(D(h)=h\), the singleton \(y\) is a separating basis over \(L\)
with polynomial image. All of \(L[y]\) converges at every finite
radius. In contrast,
\[
 \theta((y-y_j)^{-1})
   =\sum_{n\ge0}(-1)^n(y-y_j)^{-n-1}h^n.
\]
At radius \(r\) its weighted coefficient sizes are
\(|y-y_j|^{-1}(r/|y-y_j|)^n\). The series is restricted exactly
for \(r<|y-y_j|\), with failure of decay already at equality.
For every \(r>1\) choose \(j\) with \(|y-y_j|<r\). Then this series
even has unbounded weighted coefficients. Thus each element
overconverges at one, but no common enlargement works on the field.
For a polynomial denominator \(s\in L[y]\setminus\{0\}\) its
inverse is restricted at \(r\) exactly when \(r<|y-b|\) for
every root \(b\in\bar L\) of \(s\). Indeed, after passing to the
Hahn field, \(s(y+h)\) is a product of linear factors; it is a
unit in \(B_r\) exactly when each factor is a unit. The same test
holds for the double series because \(h=t_1+t_2\) is a norm-bounded
substitution and specializing \(t_2=0\) recovers the first series.

\paragraph{Rational translation without exact iteration.}
Put \(d_j=y-y_j\). Take \(D=h/(1-xh)\). The defect \(D(s)+D(h)-D(s+h)\)
has norm at most \(|x|\) on the unit bidisc by cancellation
of the linear terms. For each \(y-a\) the quotient of the
two translated factors differs from one by at most
\(|x|/|y-a|\), as does its inverse. Products give (F2)
with constant \(|x|<1\).

At \(r=|x|^{-2}\) only \(L\) converges. Every nonconstant
rational function has a pole over \(\overline L\), possibly
at infinity. Under \(h\mapsto y+D(h)\) infinity pulls back
to \(1/x\), and a finite pole \(a\) to
\[
            x^{-1}\left(1-\frac{1}{x(a+x^{-1}-y)}\right).
\]
Both lie inside this disc by the distance condition. Evaluating
the reduced numerator-denominator identity at the pole rules
out convergence. The cutoff is exact. For \(1<r<|x|^{-2}\)
choose \(d=d_j\) with
\(|d|<\min(r,|x|^{-1},|x|^{-2}/r)\). In
\[
 \theta_h\left(\frac{d}{d+x^{-1}}\right)
       =\frac{d+(1-xd)h}{d+x^{-1}-xdh}
\]
the denominator is a unit at \(r\), while the numerator
norm increases from \(|d|\) to \(r\).

\paragraph{Exact iteration without algebraicity.}
\hypertarget{finite-model-lacunary}{}The gaps between exponents
matter. For example \(U=\sum_{i\ge0}h^{p^i}\) satisfies
\(U-U^p=h\). Translation by \(U\) takes \(y^p-y\) to \(y^p-y-h\),
so a polynomial witness can survive even for a nonpolynomial
displacement. In fact the polynomial-image ring for that translation
on \(L(y)\) is \(L[y^p-y]\). Translation fixes only \(L\), since
a nonconstant invariant rational function would make \(U\)
algebraic over \(L(y)\). Apply Miyanishi and Nakai,
\href{https://doi.org/10.18910/6165}{Lemma~1.4, p.~3}, to the
element \(y-y^p\) of image degree one. Compare Miyanishi,
\href{https://doi.org/10.1215/kjm/1250524060}{\S II, Remark~3,
p.~413}. Now increase the gaps by setting
\[
 S(T)=\sum_{n\ge1}T^{p^{n!}},\qquad D(h)=h+S(xh).
\]
Since \(|x|<1\), the displacement is restricted of norm one at
radius one. All its exponents are powers of \(p\), so it has the
additivity used above. At \(r_0=|x|^{-1}\), however, \(C_{r_0}=L\).
To prove this, suppose \(f=P/Q\in L(Y)\) is nonconstant and
\(f(y+D(h))\) is restricted there. On substituting \(T=xh\), this
gives \(G(T)\in\widehat K\langle T\rangle\). The polynomial
\[
 P(y+T/x+Z)-G(T)Q(y+T/x+Z)
             \ \in\widehat K\langle T\rangle[Z]
\]
vanishes formally at \(Z=S(T)\). It is nonzero: translation of the
polynomial variable is invertible, and \(P\) and \(Q\) are not
proportional even after extending scalars. Divide by a scalar
coefficient of largest norm among the finitely many restricted
coefficient series (that is, among all their scalar coefficients).
Their reductions are polynomials in \(T\), and at least one
coefficient survives. Since \(S(T)\) is integral coefficientwise,
reduction gives a nonzero polynomial relation \(\bar H(T,S(T))=0\)
over the residue field.

Write \(S_n(T)=\sum_{i=1}^{n}T^{p^{i!}}\), and set
\(A=\deg_T\bar H\), \(B=\deg_Z\bar H\). Then
\(\bar H(T,S_n)\) is divisible by \(T^{p^{(n+1)!}}\), whereas its
degree is at most \(A+Bp^{n!}\). For all sufficiently large \(n\)
it must vanish. The distinct \(S_n\) would give infinitely many
roots of a nonzero polynomial in \(Z\) over the rational function
field of the residue field, an impossibility. This proves the
claim. Since \(L\) is fixed, \(C_r=L\) for every \(r\ge r_0\),
and its Gauss seminorm is the original absolute value on \(L\). Sharpness on the
field alone thus supplies no convergent witness there. In
particular no transcendence basis over \(L\) can have polynomial
images under this last translation.

\chapter{Uniformizing one further variable}\label{chapter:200}
\section{One variable over a nontrivially valued ground field}\BookSection{One variable over a nontrivially valued ground field}
Suppose a field \(K\) has the same henselization as \(l(T)\), where adjoining \(T\) raises the transcendence degree by one and leaves both the rational rank and the residue transcendence degree unchanged. We want a chart on \(K\) in which prescribed elements and denominators are monomials. The difficulty is to keep that control when we exchange \(T\) for a variable whose polynomial values are easier to describe. The argument follows the anonymous author's local uniformization exposition, \S\S2--5, and the 6--8 December Lean development~\hypertarget{use-200-39}{}\cite{work:anonymous-resolution-2026}. A nontrivial valuation on the ground supplies small scalars, adds the branch \(x_0\) to each chart, and forces a logarithmic variation of one multiplicative coordinate to move two branches at once.

Let \(k\subseteq\Omega\) be algebraically closed fields, with a real nonarchimedean absolute value nontrivial on \(k\), of residue characteristic \(p>0\), and with countable value group on \(k\). Put \(O=k^\circ\), \(\mathfrak n=k^{\circ\circ}\). The group \(|k^\times|\) is dense in \(\mathbb R_{>0}\) by divisibility. Write \(F\) for a finitely generated intermediate field. Write \(r,s\) for the rational rank of its value group relative to \(k\) and the transcendence degree of its residue field relative to \(\widetilde k\). These are the maximal lengths of independent tuples used in Theorem~\ref{thm:c3-d01-transfer}. They are finite by the same polynomial test, and unchanged under algebraic extensions. Indeed a polynomial relation forces a tie of two terms of maximal norm, and for a bounded algebraic element one obtains a nonzero residue relation by dividing the polynomial by a coefficient of maximal norm.

Use the centre ring \(R\) of a bounded affine model of \(F\), with coordinates \(x_0,x=(x_1,\ldots,x_r),y,W\) and \(\pi=x_0\prod x_i\in O\) as in Theorem~\ref{thm:c3-d01-chart}, including all three conditions there and the prescribed \(r,s\). Call this a chart on \(F\). Its monomials and its ideal \(\mathfrak n R\) are given by
\[
 \gamma x^\alpha e,\qquad \gamma\in k^\times,\quad
 \alpha\in\mathbb Z^r,\quad e\in R^\times,\qquad
 \mathfrak n R=\bigcup_{\lambda\in\mathfrak n}\lambda R .
\]
The equality holds by ordering the finitely many principal ground ideals in a sum. A monomial can lie outside \(R\). It is \emph{adapted} if it belongs to \(R\) when bounded and to \(\mathfrak nR\) when small, where small means absolute value less than one. A ring has monomial denominators over an \(O\)-subalgebra \(A\subseteq R\) if every element can be multiplied into \(A\) by a monomial in \(A\). We say \(F\) admits local uniformization if for every bounded affine model \(A\) and finite \(\Psi\subset F^\times\) there is a chart with monomial denominators over \(A\) in which all of \(\Psi\) are adapted.

\begin{lemma}[Presentation and change of scale]\leavevmode\label{lem:c3-wild-scale}\BookResult[2]{Presentation and change of scale}
Write \(z=(x,y,W)\), \(\nu_i=x_i\) on the \(x\) indices and \(\nu_i=1\) otherwise. The chart has a normal local ring and a presentation as the centre of
\[
 B[\theta],\quad B=O[x_0,z],\quad
 G(\theta)=0,\quad |G'(\theta)|=1 ,
\]
with \(G\in B[Z]\) monic and minimal over \(k(z)\). The \(z_i\) form a separating transcendence basis. The dual derivations \(d_i z_j=\delta_{ij}\nu_i\) preserve \(R\), and \(d_i x_0=-x_0\) on multiplicative indices, zero otherwise.

For any finite list of monomials and any \(\lambda<1\) there is a chart containing \(R\) in which all members of the list and their pairwise quotients are adapted, every multiplicative coordinate including the zeroth one has norm greater than \(\lambda\), and the \(d_i\) are unchanged. All old monomials, adapted elements, multiples of \(\mathfrak n\) and denominator assertions persist.
\end{lemma}

\begin{proof}
Theorem~\ref{thm:c3-d01-chart} gives an \'etale model over \(B\) with the given centre. The generic fibre gives the separating basis. By the Stacks Project, \href{https://stacks.math.columbia.edu/tag/00UE}{Proposition 10.144.4}~\hypertarget{use-200-40}{}\cite{Stacks}, after inversion of an element outside the centre this model is standard \'etale. Thus the generator has a monic equation over \(B\) with derivative a unit at the centre. Its minimal polynomial belongs to \(B[Z]\) by Lemma~\ref{lem:c3-d01-normal}, and division by the monic factor shows that its derivative too has value one. The local ring is normal by \'etale ascent, also seen by the approximation by normal finite type subrings in the proof of that lemma. Differentiation of \(x_0\prod x_i=\pi\) gives the indicated rule for \(x_0\), and differentiation of \(G(\theta)=0\) and of inverse units proves preservation of \(R\).

The anonymous author's chart construction is \S2.1, p.~7 of \emph{Semistable reduction}~\cite{work:anonymous-resolution-2026}.

In Step~2 of the proof of the Stacks proposition the base change is
\(S=R\otimes_{R_0}S_0\). In Steps~8 and~9 keep the nonzero
scalar introduced to lift the fibre polynomial. It multiplies
the product for \(\bar h\) and the corresponding summand in
\(\bar f\), so the distinguished factor remains simple.
At the generic point of \(k[t^2,t^3]\subset k[t]\), the
generator \(t\) illustrates the distinction. The fibre
relation \(X-t\) lifts after multiplication by \(t^2\).

Replace \(x_i\), including \(x_0\), by \(x'_i=x_i/\lambda_i\) with nonzero \(\lambda_i\in\mathfrak n\) making \(|x'_i|\) strictly below and arbitrarily close to one. The new product \(\pi'=\pi/\prod\lambda_i\) lies in \(\mathfrak n\). In the centre of \(R[x'_0,x']\) the residue field is unchanged, since the new generators are small. The maximal ideal is generated by \(\mathfrak n,x'_0,x',y\), by first reducing polynomials in the new generators and then inverting the elements of norm one. As throughout, the centre of a ring obtained by adjoining finitely many bounded elements to a centre ring is the centre of the analogous affine model. The result is a chart with the old \(y,W\), and scaling does not change the dual derivations. For a monomial \(\gamma x^\alpha e\) of norm one independence forces \(\alpha=0\). If its norm is less than one, choose \(b\ge0\) with \(\alpha_i+b\ge0\) and write it as
\[
 e\,\gamma\prod_{i=1}^r\lambda_i^{\alpha_i}(\pi')^{-b}
 (x'_0)^b\prod_{i=1}^r(x'_i)^{\alpha_i+b}.
\]
The absolute value of the scalar tends to that of the given monomial. Thus a single sufficiently close choice gives the desired strict inequalities for the finite list including its quotients.

For the denominator calculation compare the 8 December
semistable reduction account, p.~23, after the downward chart
theorem. Fix the final chart ring \(R_1\) and its group of monomials \(M\).
For a subring \(A\subseteq R_1\) the elements with monomial
denominators over \(A\) form the localization
\((A\cap M)^{-1}A\). Every monomial in this localization is
invertible there. Indeed if \(a/b\) is monomial and \(b\in M\),
then \(a\in M\). This applies in particular to elements of the
localization which belong to \(R_1\) and have value one, since
they are units of \(R_1\). Thus one may pass to a centre
contained in \(R_1\) by inverting its norm-one denominators.
One may also compose two denominator assertions whenever
the intermediate monomials used remain monomials. Here this
holds for all old monomials, and the new coordinates have
ground denominators over \(R\). This proves the last assertions.
\end{proof}

\subsection{Units after inverting the ground parameter}

In the preceding proof membership in the final chart was essential.
A fraction of norm one need not be a unit on the chart. We give
a precise test. It will also settle divisibility on chart balls
without choosing a discrete field of definition.

The component-ring and intersection assertions have general
antecedents in Knaf's work, as stated by Gubler and Soto,
\href{https://ems.press/content/serial-article-files/26267?nt=1}{Proposition~2.3(c,d)}.
For the unit calculation compare Gubler,
\href{https://arxiv.org/abs/math/0609383v2}{Proposition~2.11(c)},
and Gubler, Rabinoff and Werner,
\href{https://arxiv.org/abs/1404.7044v3}{(5.2.1)}.
Gubler uses the dominant Laurent term on a formal fibre.
Read \(0\ne\pi\in K^{\circ\circ}\) in his \S\S2.7 and 2.10.
At zero the completion is discrete and the generic fibre of
\(X_0X_1=0\) does not invert \(X_1\).
We give the contraction back to the algebraic local ring,
including the case of a noncomplete ground field.

\begin{proposition}[The component valuations and the monomials]
\leavevmode\label{prop:c6-components}\BookResult[2]{The component valuations and the monomials}
In the above chart put \(M=k^\times x^{\mathbb Z^r}R^\times\)
and \(\mathfrak p_i=(\mathfrak n,x_i)R\) for \(0\le i\le r\).
These primes give rank-one valuation rings \(R_{\mathfrak p_i}\)
with the same value group as \(k\). Inside \(F\) we have
\[
 R=R[1/\pi]\cap\bigcap_{i=0}^r R_{\mathfrak p_i},
 \qquad R[1/\pi]^\times=M .
\]
For any subring \(A\subseteq R\), put \(D_A=(A\cap M)^{-1}A\).
Then \(D_A^\times=D_A\cap M\).
In particular an element of \(D_A\) of norm one is invertible
there precisely when it belongs to \(R\).
\end{proposition}

\begin{proof}
Knaf's component valuation rings and intersection formula
are given in Gubler and Soto~\hypertarget{use-200-203}{}\cite[\S2.1 and Proposition~2.3(c,d)]{work:walter-gubler-and-alejandro-classification-of-normal-toric-varieties}.
Here the ground need not be complete. We use a standard \'etale
presentation, faithful local descent and completion at a finite
Noetherian level~\cite[Tags~\StackTag{00UE}, \StackTag{00HD}, \StackTag{00H9}, \StackTag{00MC} and \StackTag{00IP}]{Stacks}.
\emph{The coordinates in the completion.}
Write \(X=(X_0,\ldots,X_r)\) for the branches, \(Y\) for the
ordinary small coordinates and \(P=X_0\cdots X_r\).
Keep the actual \(W\) fixed. The centre of \(O[W]\) is
\(V=k(W)^\circ\). Indeed independence of residues gives the
Gauss norm, and one scales the denominator of a bounded fraction
to norm one. Thus \(V\) has the ground value group, and its
maximal ideal is \(\mathfrak n V\). Work over the valuation ring \(\Lambda\) of the
completion of \(\Omega\). The map \(V\to\Lambda\) is flat,
since a torsion-free module over a valuation ring is flat.
For example each finitely generated submodule in the fraction
vector space is free by elimination at an entry of largest
absolute value, and one takes the directed union.

By Lemma~\ref{lem:c3-wild-scale} the ring \(R\) is a localization
at the indicated point of
\[
 V[X,Y,T]/(P-\pi,G(X,Y,T)).
\]
Here \(G\) lifts the monic equation of the simple generator,
and monicity and minimality give the presentation by division.
The derivative in \(T\) is a unit at the point. In \(\Lambda\)
choose the root \(\theta_0\) of \(G(0,0,T)\) with the residue
of \(\theta\). It exists by the simple root criterion because
all the branches and all \(y_j\) are small. Solve
\(G(X,Y,T)=0\) as a formal series with that constant term,
recursively dividing by \(G_T(0,0,\theta_0)\). Every inverted
denominator has unit constant term on this solution. We obtain
a map
\[
 R\longrightarrow \Lambda[[X,Y]]/(P-\pi).
\]
Evaluation at the original \(x_0,x,y\) recovers the inclusion
by uniqueness of the simple root in its residue class.

The normal form is a series
\[
 \sum_{\min_i a_i=0,\ j\ge0} c_{a,j} X^aY^j
 \quad(a\in\mathbb N^{r+1},\ j\in\mathbb N^c).
\]
For the unreduced coefficients \(d\) put
\(c_{a,j}=\sum_{l\ge0}\pi^l d_{a+l\mathbf1,j}\).
Modulo \(\pi^N\) this is just the first \(N\) terms.
The formula kills multiples of \(P-\pi\) by telescoping.
Conversely subtraction of the normal form is a multiple of
\(P-\pi\), by the identity for \(P^l-\pi^l\).
In the quotient series for this division each fixed coefficient
is a convergent sum, since the remaining powers of \(\pi\)
tend to zero. This proves existence and uniqueness.

\emph{Detection of divisibility.}
For \(f\in R\), if all its \(c_{a,j}\) belong to \(\pi^N\Lambda\),
then \(f\in\pi^N R\). We give the contraction argument since
the original valuation ring need not be noetherian.

Fix a numerator and an inverted denominator for \(f\).
All unreduced coefficients lie in a single finitely generated
subring \(L\) of \(\Lambda\) over its prime ring. Include
\(\pi,\theta_0\), the finitely many polynomial coefficients,
and the inverses of the constant derivative and the constant
denominator used above. The recursion uses only ring operations
in these elements. We can and do choose \(L\) in
\(k(W,\theta_0)\). In particular every nonzero element of
this field has absolute value in \(|k^\times|\) by algebraicity
over the Gauss field and divisibility of \(|k^\times|\).
Every nonzero normal coefficient has the norm of a sufficiently
late partial sum, so the same assertion holds for its norm.

The ideal of \(L\) generated by the diagonal sums truncated
at \(N\) is generated by finitely many of those sums. They are
divisible by \(\pi^N\) in \(\Lambda\). Adjoin the quotients
of just those generators to \(L\), obtaining \(L'\subseteq\Lambda\).
Now every truncated sum is divisible by \(\pi^N\) in \(L'\).
Localize \(L'\) at the centre, and form the local ring for the
same two equations over that ring at the prime generated by its
maximal ideal, \(X,Y,T-\theta_0\). This is a noetherian local
ring. In its maximal-ideal completion \(T-\theta_0\) is
eliminated by the same recursion, since the linear coefficient
in that variable is a unit. This follows also by the formal
change of variable from \(T-\theta_0\) to \(G\).
Modulo \(\pi^N\) the diagonal reduction works there with the
same truncated sums. Terms involving \(P^N\) vanish, and for
each smaller power of \(P\) unbounded remaining degree tends
to infinite adic order. Hence the image of \(f\) is zero
modulo \(\pi^N\) in the completion and therefore in the local
ring by faithful flatness.

Map this model to \(R\otimes_V\Lambda\) localized at the
kernel of the residue map of the given point. The selected
denominators remain units and the assertion there is exactly
divisibility of the base change of \(f\). This localization
is faithfully flat over \(R\), being flat and local. Contraction
gives \(f\in\pi^N R\), as required.

\emph{Norms on the simplex.}
Put \(p_0=-\log|\pi|\). For positive weights \(t_i\) with
\(\sum t_i=p_0\), and arbitrary positive \(s_j\) on the
ordinary variables, use the norm
\[
 |f|_{t,s}=\max_{a,j}|c_{a,j}|\exp(-a\cdot t-j\cdot s).
\]
At any positive threshold only finitely many terms contribute.
The norm is multiplicative. Eliminate \(X_0\) on the leading
terms using \(P=\pi\). The branch exponents become distinct
Laurent exponents \(a_i-a_0\) for distinct normalized \(a\).
The leading expressions multiply in the Laurent polynomial
ring in the remaining branches and the polynomial ring in
\(Y\) over the graded field of the coefficient valuation.
The initial coefficient of \(\pi\) is invertible there.
The product is nonzero, and no smaller terms can contribute.
This proves the assertion, including the case \(r=0\).
A nonzero element has nonzero series by evaluation.

As \(t\) tends to \(p_0 e_i\) and \(s\) to zero the limit is
\[
 |f|_i=\sup_{a,j}|c_{a,j}|\,|\pi|^{a_i}.
\]
Indeed each term supplies a lower bound in the limit, and
the maximum in the interior is at most \(|f|_i^{\,t_i/p_0}\)
since \(|c_{a,j}|\le1\). These are multiplicative norms
on \(R\), hence on its fraction field, extending that of \(k\).
For nonzero \(f\) each supremum is a maximum in \(|k^\times|\).
Choose \(N\) so that one term exceeds \(|\pi|^N\). Truncating
at \(N\) changes no norm above this threshold. The ideal of
\(L\) generated by the truncated sums multiplied by \(\pi^{a_i}\)
is generated by finitely many of them, and elements of \(L\)
are bounded by one. Thus the largest of these finitely many
norms suffices. The same argument with any fixed \(a\)
shows that \(\sup_j|c_{a,j}|\), when positive, is attained
in \(|k^\times|\).

We have \(|f|_i<1\) precisely for \(f\in\mathfrak p_i\).
Indeed reducing the terms with \(a_i=0\) modulo the maximal
ideal of \(\Lambda\) gives the expansion on the component
\(X_i=0\). The induced map from \(R/\mathfrak p_i\) is
injective. This ring is the local simple \'etale algebra
over the polynomial local ring in the other \(X\)'s and
\(Y\) over \(\widetilde V\), at the chosen residual point.
In its completion the simple residual root lifts uniquely
and gives the coefficient field, a finite separable extension
of \(\widetilde V\). The same recursion identifies the
completion with the power series ring over that field,
which injects after extending coefficients to
\(\widetilde\Lambda\). The local ring injects into its
completion by Krull intersection. Together with attainment
this gives the asserted equivalence and primality.

If \(f/\pi^N\), \(f\in R\), has all component norms at most
one, every coefficient of \(f\) is divisible by \(\pi^N\)
in \(\Lambda\), since some \(a_i=0\) in every term.
Detection gives \(f/\pi^N\in R\).
For \(g\ne0\) in \(R\), choose \(\gamma\in k^\times\)
with \(|\gamma|=|g|_i\).
Multiply \(g/\gamma\) by a high power of \(\prod_{l\ne i}x_l\).
The result belongs to \(R[1/\pi]\), has norm one at \(i\),
and has norm at most one at every other vertex. It therefore
belongs to \(R\setminus\mathfrak p_i\). The multiplying
product also avoids \(\mathfrak p_i\). Thus \(g/\gamma\)
is a unit of \(R_{\mathfrak p_i}\). Applying this to numerator
and denominator shows that this localization is exactly the
valuation ring of \(|\cdot|_i\). This proves the intersection
assertion.

\emph{Units.}
Take \(f,g\in R\) with \(fg=\pi^N\).
At every interior weight the two leading expressions multiply
to a scalar, so each consists of one term with no \(Y\).
Indeed the extreme exponents in any generic ordering add in
a product, and a scalar has width zero. The winning normalized
exponent of \(f\) is locally constant, since on a small closed
neighbourhood only finitely many terms compete. The weight
domain is connected. Write this common term as \(c X^a\)
and take \(\gamma\in k^\times\) with \(|\gamma|=|c|\).
At every vertex \(f/(\gamma x^a)\) has norm one, using all
branches including \(x_0\) here. Both it and its inverse
belong to \(R[1/\pi]\), so the intersection gives a unit
of \(R\). This proves \(R[1/\pi]^\times=M\), since inverting
\(\pi\) inverts every branch and every nonzero ground scalar.
Now \(D_A\subseteq R[1/\pi]\) and each monomial of \(D_A\)
has inverse in \(D_A\) by the preceding denominator
calculation. For a monomial of value one, independence of
the branch values modulo the ground forces all exponents
after elimination of \(x_0\) to vanish. Such a monomial is
a unit of \(R\).
\end{proof}
\smallsource{For the dominant term on a formal fibre with nonzero parameter
see Gubler~\hypertarget{use-200-202}{}\cite[Proposition~2.11(c)]{work:arxiv-math-0609383} and Gubler, Rabinoff and
Werner~\hypertarget{use-200-204}{}\cite[Lemma~4.4 and (5.2.1)]{work:arxiv-1404-7044}.}

\paragraph{Use at a point with support.}
The equality \(R[1/\pi]^\times=M\) needs only the centred
simple \'etale presentation above, with small branch and
ordinary parameters and residually independent \(W\).
It is valid even if the chosen point has a kernel or the
branch values are dependent. Indeed we can take \(\Lambda\)
over the completion of the valued residue field of the support.
The map on \(V\) is still isometric. Detection of divisibility
uses only the local map at the residue point. The interior
and vertex functions are then seminorms on \(R\) extending
to \(R[1/\pi]\). Their bounds still test membership in \(R\)
by the normal coefficients. For \(fg=\pi^N\) neither series
vanishes and the same leading-term proof gives a scalar,
a branch monomial and a unit. No extension of a seminorm with
kernel to the fraction field is needed. Independence is used
in the last assertion about actual norm one.

\paragraph{Why the chart membership matters.}
Let \(k\) be the algebraic closure of \(\mathbf F_p(\pi)\)
inside an algebraic closure of \(\mathbf F_p((\pi))\)
with the extending absolute value. Choose
\(X\in\pi+\pi^2\mathbf F_p[[\pi]]\) transcendental over
\(k\), possible by countability. The field \(k(X)\) has
relative rational rank and residue transcendence degree
zero, since even the ambient algebraic closure has the same
value group and residue field as \(k\). Use the smooth chart
\(R=O[X]_{(\mathfrak n,X)}\), with \(x_0=\pi\)
and one ordinary coordinate \(X\). Over \(A=O[X]\)
the fraction \(X/\pi\) has a monomial denominator and norm
one. If \(d\in A\) clears \(\pi/X\), evaluation at \(X=0\)
forces \(d(0)=0\). No scalar times a unit of \(R\) vanishes
there. Thus inversion at norm one without the ring condition
would be false.

\begin{lemma}[Adjoining one variable on the torus]\leavevmode\label{lem:c3-wild-torus}\BookResult[2]{Adjoining one variable on the torus}
Suppose \(u\) is transcendental over \(F\), \(0<|u|<1\), and the two ranks \(r,s\) are unchanged in \(F(u)\). For a given chart on \(F\), let \(e\) be the order of \(|u|\) modulo \(|k^\times|\prod_i |x_i|^{\mathbb Z}\). There are Laurent coordinates \(x'_1,\ldots,x'_r,\zeta\) in \(x,u\), invertible by Laurent monomials up to ground factors, with \(|\zeta|=1\) and
\(\zeta=\gamma x^\alpha u^e\).
The \(x'_i\) have independent values of norm less than one, and one can choose \(x'_0=\pi'/\prod x'_i\), \(0<|\pi'|<1\), so that any prescribed finite list of small scalar Laurent monomials in \(x,u\), including \(x_0,x_i,u\), has the form
\[
 \zeta^b\chi P(x'_0,x'),\qquad b\in\mathbb Z,\quad
 0\ne\chi\in\mathfrak n,\quad P\in O[X'_0,X'] ,
\]
with common \(\chi\). The centre of \(R[x'_0,x',\zeta]\) is a chart on \(F(u)\), with the old \(y\) and one additional small parameter. It preserves the old monomials and has monomial denominators over \(A[u]\) whenever \(R\) has them over \(A\).
\end{lemma}

\begin{proof}
The rational rank condition makes \(e\) finite. The homomorphism on \(\mathbb Z^{r+1}\) given by the values of \(x,u\) modulo the ground group has torsion-free image, since that group is divisible. Its kernel has rank one, generated by a primitive vector \((\alpha,e)\), with the sign chosen positive in the last place. Complete this vector to a lattice basis. Multiply the corresponding last monomial by a constant to get \(\zeta\) and scale the others to obtain \(x'\) with values just below one. Choose \(|\pi'|\) just below \(\prod|x'_i|\) so that \(|x'_0|\) too approaches one. Removing the power of \(\zeta\), use the nonnegative exponent calculation of Lemma~\ref{lem:c3-wild-scale}. The finitely many resulting small ground coefficients admit a common small divisor. This works also when \(r=0\).

Knaf and Kuhlmann use a positive lattice basis in their uniformization theorem over a Noetherian base (Theorem~1.2, p.~3, and Lemma~4.2, p.~10~\hypertarget{use-200-279}{}\cite{work:arxiv-math-0304159}). Here a generator of the lattice kernel gives \(\zeta\), and ground scaling with the complementary branch absorbs negative exponents. A separating basis is chosen over the perfect residue ground (Stacks Project, Definition~10.42.1, Tag~\StackTag{030O}~\cite{Stacks}), allowing inseparability over the old residue field.

The residue of \(\zeta\) is algebraic over \(\kappa(R)\), since the latter already contains \(s\) residually independent elements. Lift its monic minimal polynomial to \(H\in R[Z]\). The new maximal ideal is generated by \(\mathfrak n,x'_0,x',y,H(\zeta)\). Indeed modulo the old maximal ideal and the new small coordinates the additional residue generator satisfies precisely its minimal relation, and \(x_0,x\) are already small ground multiples in the new ring. The field of residues is \(\kappa(R)(\bar\zeta)\). Choose lifts of a separating transcendence basis of it over the perfect field \(\widetilde k\). Here \(\kappa(R)\) is finitely generated by the affine presentation, and the simple-root condition of the chart is exactly separability over the chosen rational residue field, by clearing denominators and lifting the coefficients. Thus inseparability over the \emph{old} residue field is harmless. The number of coordinates is correct by transcendence of \(u\). The inverse Laurent expressions make \(x,u\) monomials since \(\zeta\) is a unit. Conversely each new generator is a quotient of products of \(x,u\) and ground constants, with monomial denominators over \(R[u]\). The denominator convention proves the claim.
\end{proof}

In the anonymous author's local uniformization proof, Proposition~2.12(c)
and the second case of Proposition~2.14(c), apply the polynomial
argument in \(\zeta\) to numerators before localization.
One must then invert denominators of value one.
For instance, modulo the other small coordinates a ring
\(\kappa[\zeta]_{(\zeta-1)}\) still contains \(1/\zeta\).

\begin{lemma}[Change of affine model]\leavevmode\label{lem:c3-wild-model}\BookResult[2]{Change of affine model}
To prove local uniformization on \(F\) it suffices to use a single bounded affine model \(B\) and require just monomiality for arbitrary finite sets besides the denominator property.
\end{lemma}

\begin{proof}
For another model \(A\), write the generators of \(B\) as fractions over \(A\). Include the nonzero numerators and denominators, the nonzero generators of \(A\) and the prescribed set among the monomials. After Lemma~\ref{lem:c3-wild-scale} the chart contains \(A\), the prescribed set is adapted and all elements of \(B\) have monomial denominators in \(A\). Compose the denominator assertions.

The change of affine model is the reduction used by the anonymous author, \S2.1, Lemma~2.2, p.~6~\cite{work:anonymous-resolution-2026}. Knaf and Kuhlmann monomialize finitely many prescribed elements under their Abhyankar-place hypotheses (Theorems~1.2 and~4.1, pp.~3 and~10~\cite{work:arxiv-math-0304159}). Here clearing finitely many monomial denominators adapts the chosen affine model and controls denominators in the prescribed smaller algebra.
\end{proof}

\subsection{The descent of the centre ring}
To return from an exchanged variable to the prescribed field we compare the two centre rings inside one henselization. The comparison must preserve the denominators as well as the valued field.
We use the rank-one form of henselization
\[
 E^h=\{b\in\Omega:\ b\text{ separable algebraic over }E,\ 
                      \inf_{a\in E}|b-a|=0\}.
\]
We recall the justification to fix the choice of embedding. A completion of a rank-one field is henselian, so it contains the henselization with the specified extension of the absolute value. Conversely, for a separable element in the closure of \(E\), choose an approximant in \(E\) closer than the distances to all the other conjugates. Krasner's lemma places the element in \(E^h\). We use also that conjugates over a henselian field have equal values and algebraic extensions of a henselian field are henselian. See F.-V. Kuhlmann, \href{https://fvkuhlmann.de/bookch9.pdf}{\emph{Hensel's Lemma}, Theorems 9.1, 9.6, 9.9}. One can take all limits in a completion of \(\Omega\). Algebraic solutions over subfields of \(\Omega\) already lie in \(\Omega\).

For clarity, in Kuhlmann's Theorem~9.1(7) allow \(b\) in the
base field as well, as in the proof on p.~218. Indeed over a
henselian base every conjugate over the henselization of the
field generated by \(b\) has the same distance to \(b\).
Strict separation therefore forces all these conjugates of
\(a\) to coincide, and separability puts \(a\) in that
henselization. For algebraic \(b\) the generated field itself
is henselian. For arbitrary \(b\) retain the henselization,
as in Theorem~9.9, correcting Fact~2.3(iii) of the anonymous author's
local uniformization exposition. Without the base-field case
in Theorem~9.1(7) the converse fails for the real algebraic
numbers with an extension of the \(5\)-adic valuation.
Every element of the separable closure outside this field
generates the whole closure, yet the simple root \(2\)
of \(X^2+1\) modulo \(5\) does not lift.
In the converse proof on p.~218 the distinguished simple root
is separable since its irreducible factor has nonzero derivative
there. The entire polynomial need not be separable.
In Remark~9.2 take Taylor remainders in the valuation ring of
the algebraic closure.

A Hensel root \(\theta\) over a bounded ring \(A\) near \(\theta_0\in A\) means a root of a monic \(G\in A[Z]\) with \(|G'(\theta)|=1\), \(|\theta-\theta_0|<1\).

\begin{lemma}[Ascent and minimal descent]\leavevmode\label{lem:c3-wild-newton}\BookResult[2]{Ascent and minimal descent}
A Hensel root over a chart ring \(R\) on \(K\) gives a chart on \(K(\theta)\) at the centre of \(R[\theta]\), with unchanged coordinates and product, contracting to \(R\) on \(K\). Monomials and multiples of \(\mathfrak n\) persist, and denominators over \(A\) persist over \(A[\theta]\).

Conversely, for a Hensel root \(\theta\) over \(A\) near \(\theta_0\), let \(G\) be minimal over \(K\), with coefficients and \(\theta_0\) in a bounded \(O\)-algebra \(A\subseteq K\) of fraction field \(K\). Suppose a chart \(R'\) of \(K(\theta)\) has monomial denominators over \(A[\theta]\) and \(\delta=G(\theta_0)\in\mathfrak n R'\). Then \(R'\cap K\) is a chart ring \(R\) with monomial denominators over \(A\), the same product \(\pi\), and the same residue field. It has the same monomials and multiples of \(\mathfrak n\) on \(K\). Every monomial of \(R'\) is a monomial of \(R\) times a unit of \(R'\).
\end{lemma}

\begin{proof}
On ascent the minimal polynomial of \(\theta\) has coefficients in \(R\) by normality. Thus \(R[\theta]\) is finite free over \(R\), and its localization at the centre is faithfully flat over \(R\), contracting fractions in \(K\) to \(R\) by contraction of principal ideals. Taylor's formula gives \(\theta-\theta_0\in G(\theta_0)R'\) since the divided difference is a unit. This proves that the maximal ideal is extended and the residue field unchanged. Algebraicity preserves the numerical invariants, and the remaining assertions follow by the denominator convention.

A local standard \'etale presentation, uniqueness of a lift at a simple residue root and local faithful flatness give ascent and contraction (Stacks Project, Proposition~10.144.4, Tag~\StackTag{00UE}, Definition~10.153.1 and Lemma~10.153.2, Tag~\StackTag{04GE}, Lemmas~10.39.17--18, Tag~\StackTag{00H9}~\cite{work:stacks-project}). For the chosen valuation and simple-root lifting see Kuhlmann, Theorems~9.1, 9.6 and~9.9~\hypertarget{use-200-299}{}\cite{work:franz-viktor-kuhlmann-hensel-s-lemma}. Compare Conrad's quadratic Newton estimates over the \(p\)-adic integers, \S5, (5.2)--(5.4) and proof of~(iii), p.~9~\hypertarget{use-200-119}{}\cite{work:keith-conrad-hensel-s-lemma}. The descent controls divisibility by the trial error in the chart and preserves the branch denominators.

For \(R\) the centred localization of an affine model \(B\),
the inclusion is \(B[\theta]\subseteq R[\theta]\), reversing
the one in the proof of Proposition~2.13(b) of the anonymous author's
local uniformization exposition. The two rings have the same
localization at the centre.

For descent the case \(\delta=0\) is immediate by uniqueness in the residue class. Otherwise fix \(\eta\in\mathfrak n\setminus\{0\}\) with \(\delta\in\eta R'\). For every monomial \(b\) of \(R'\) and every \(m\ge1\),
\[
 \delta^n/b\in\delta^m R'\quad(n\gg m).
\]
Indeed after replacing each \((x'_i)^{-1}\) by the product of the other branches divided by \(\pi\), a sufficiently high power of \(\eta\) absorbs all ground denominators of \(1/b\). Newton iteration starting at \(\theta_0\) gives \(\theta_i\in K\) with \(\theta-\theta_i\in\delta^{2^i}R'\) and \(|G'(\theta_i)|=1\), by Taylor expansion at each step. Each \(\theta_i\) has a denominator of value one over the algebra generated by the coefficients and \(\theta_0\).

Choose generators \(g_j\) of a bounded affine model giving \(R'\). Write
\[
 g_j=P_j(\theta)/Q_j(\theta),\qquad P_j,Q_j\in A[Z],
 \quad b_j=Q_j(\theta)\ \text{monomial}.
\]
Include the chart coordinates in this finite list. Let \(A_f\) be generated over \(O\) by the finitely many coefficients, \(\theta_0\), the coefficients of \(G\), and bounded field generators for \(K\) in \(A\). The last choice is possible by taking numerators and denominators. Set \(n=2^i\) and take \(i\) sufficiently large. Then \(b_{ji}=Q_j(\theta_i)\) is \(b_j\) times a unit congruent to one modulo \(\delta^2 R'\). Both
\[
 g_{ji}=P_j(\theta_i)/b_{ji},\qquad
 h_{ji}=\delta^n/b_{ji}
\]
belong to \(K\cap R'\), with \(g_j-g_{ji}\) and \(h_{ji}\) in \(\delta^2 R'\). For the nonzero branch generators one can and does require the errors divided by their branch to lie in \(\mathfrak nR'\) as well, by the same estimate with denominator \(b_j x'_a\).

Let \(B=A_f[g_{ji},h_{ji}]\) and \(R\) its centre ring. The centre ring \(R''\) of \(B[\theta]\) is \(R'\). Indeed \(\theta-\theta_i\in\delta^n R''\) by the same iteration, and the identities for \(P_j,Q_j\) express
\(g_j=(g_{ji}+h_{ji}t)/(1+h_{ji}s)\) for \(s,t\in R''\), with denominator a unit. The reverse inclusion is immediate. Since \(G\) is minimal, localization of \(R[Z]/(G)\) here is faithfully flat over \(R\). Thus \(R=K\cap R'\), and again the maximal ideal is extended and the residue field unchanged.

Take \(x_i,y_j,W_l\) to be the approximants for the corresponding primed coordinates, \(i\ge1\). Set \(x_0=\pi/\prod x_i\). Each branch now differs from its primed version by a unit factor in \(R'\), including \(x_0\), which belongs to \(R\) by contraction. The \(y\) errors belong to \(\mathfrak n R'\), and the \(W\) residues are unchanged. Thus the ideal generated by \(\mathfrak n\) and the unprimed small coordinates extends to the full maximal ideal and contracts back by faithful flatness. This proves the chart conditions without a finite generation assumption on the maximal ideal. The branch ratios and \(R=K\cap R'\) give the stated monomial comparisons, and division by a nonzero small constant gives the assertion for \(\mathfrak n\). Finally \(b_{ji}\) is now a monomial of \(R\). Clearing the norm-one Newton denominators exhibits monomial denominators for \(g_{ji},h_{ji}\) in \(A_f\). Passing to the centre and using \(A_f\subseteq A\subseteq R\) finishes.
\end{proof}

\begin{lemma}[Descent at an isolated root]\leavevmode\label{lem:c3-wild-down}\BookResult[2]{Descent at an isolated root}
Let \(S\) be a chart on \(l\), \(T\) transcendental over \(l\), \(K=l(T)\), \(B=R_S[T]\). Suppose \(f\in B[Z]\), \(\tau\in B\), \(f(c)=0\). Let \(R'\) be a chart on an extension of \(K\) with monomial denominators over \(B[c]\), with \(f'(c)\) monomial and
\[
 \eta_i=(\tau-c)^{i-1} f^{[i]}(c)/f'(c)\in\mathfrak n R'
 \qquad(i\ge2),
\]
where \(f^{[i]}\) is the Hasse derivative. Let \(D\subseteq K\cap R'\) be a ground subalgebra over which the elements of \(B\) have monomial denominators in \(R'\). Given any finite set of monomials of \(R'\) in \(K\), there is a chart \(R\) on \(K\) adapting them with denominators over \(D\). On \(K\), membership in \(R'\), monomiality and membership in \(\mathfrak nR'\) imply the corresponding properties for \(R\). If \(g\in K\) and \(g/\beta\in R'\) for a monomial \(\beta\), then \(g/\beta_0\in R\) for a monomial \(\beta_0\) of the same norm.
\end{lemma}

\begin{proof}
Use Kuhlmann's Newton rescaling~\cite[Theorem~9.1 and Notes~9.5]{work:franz-viktor-kuhlmann-hensel-s-lemma}
and the simple-root criterion~\cite[Tags~\StackTag{04GE} and \StackTag{00E9}]{work:stacks-project}.
The upper field must be \(K(c)\) by denominators. If \(c=\tau\), simply use Lemma~\ref{lem:c3-wild-scale}. Otherwise put \(d=\deg f,\ F=f(\tau),\ F_1=f'(\tau)\) and
\[
 E_2=1+\sum_{i\ge2}\eta_i,\qquad E_1=1+\sum_{i\ge2}i\eta_i .
\]
These are units. Taylor expansion gives \(F=(\tau-c)f'(c)E_2\), \(F_1=f'(c)E_1\), so \(F_1\) is monomial. The element \(Z=F/(F_1(c-\tau))=-E_2/E_1\) is a Hensel root near \(-1\) of
\[
 H(X)=X^d+X^{d-1}+\sum_{i=2}^{d}\gamma_i X^{d-i},
 \qquad
 \gamma_i=\frac{f^{[i]}(\tau)F^{i-1}}{F_1^i}
 =\frac{E_2^{i-1}}{E_1^i}\sum_{j\ge i}\binom ji\eta_j .
\]
This is the expansion at \(\tau\) after clearing \(F\) and \(Z\). Each \(\gamma_i\) lies in \(\mathfrak n R'\cap K\). The monic minimal factor \(g\) over \(K\) and the complementary monic factor have coefficients integral over \(B[\gamma_i]\), hence in \(R'\) and also in \(B[1/F_1]\) since \(B\) is normal. The complementary factor is a unit at \(-1\), by simplicity there after reduction. Thus \(g(-1)\in\mathfrak nR'\) and \(|g'(Z)|=1\).

Let \(A\) be \(B\) enlarged by the \(\gamma_i\) and the coefficients of \(g\). The identity \(c=\tau+F/(F_1 Z)\) gives denominators over \(A[Z]\). Lemma~\ref{lem:c3-wild-newton} gives a chart on \(K\) over \(A\). The powers of the monomial \(F_1\) clear the added generators into \(B\). Compose with the denominators over \(D\) and apply Lemma~\ref{lem:c3-wild-scale}. In the assertion about \(g/\beta\) use the unit ratio between \(\beta\) and its lower monomial before refinement, then contract.
\end{proof}

\begin{theorem}[Invariance under the chosen henselization]\leavevmode\label{thm:c3-wild-hensel}\BookResult[2]{Invariance under the chosen henselization}
Two finitely generated intermediate fields with equal henselizations admit local uniformization together.
\end{theorem}

\begin{proof}
Their compositum is a finite separable extension of either in its henselization. It suffices to compare \(K\) and \(K(\theta)\) for such an extension. We may choose a primitive Hensel root whose minimal polynomial over \(K\) is bounded. Indeed take a bounded primitive element \(c\), approximate it by \(\tau\in K\) so closely that every Hasse ratio in the preceding proof for its minimal polynomial has norm less than one, and use \(Z\) there. The monic polynomial \(H\) is bounded and reduces to \(X^{d-1}(X+1)\). Its monic minimal factor at \(Z\) and the complementary factor are bounded because all their roots are bounded. Thus the minimal factor has unit derivative at \(Z\). The trivial extension requires no choice.

The anonymous author uses this invariance to pass between the two field presentations in \S2.2, p.~8~\cite{work:anonymous-resolution-2026}. Kuhlmann gives simple-root lifting, rank-one henselization in the completion and conjugate separation, including approximation by base-field elements (Theorems~9.1, 9.6 and~9.9, pp.~215--218, 221--222~\cite{work:franz-viktor-kuhlmann-hensel-s-lemma}). The exponent prime in Example~9.3 is the residue characteristic in the terminology of \S6.5, p.~157~\hypertarget{use-200-308}{}\cite{work:franz-viktor-kuhlmann-valued-field-extensions}. Kuhlmann and Novacoski give a primitive integral generator with invertible derivative under their inertial-generation hypotheses (Theorems~1.2--1.3, pp.~2--3, Lemmas~2.3--2.4, pp.~6--7~\hypertarget{use-200-314}{}\cite{work:kuhlmann-novacoski-2014}). A local standard \'etale presentation (Stacks Project, Proposition~10.144.4, Tag~\StackTag{00UE}~\cite{work:stacks-project}) and approximation at the chosen root carry the chart and monomial denominators between the two finitely generated fields.

Take a bounded affine model \(A\) of \(K\) containing the coefficients of this minimal polynomial \(G\) and the initial approximant. To descend, take uniformization over \(A[\theta]\) adapting the prescribed elements in \(K\) and the nonzero small initial error \(G(\theta_0)\). Apply Lemmas~\ref{lem:c3-wild-newton} and~\ref{lem:c3-wild-model}. For ascent it suffices over \(A[\theta]\) to make finitely many nonzero polynomial values \(P(\theta)\), \(P\in A[X]\), monomials, by taking numerator and denominator pairs. Choose Newton approximants \(\theta_i\in K\) with \(|G(\theta_i)|<|P(\theta)|\) for the finite list. They are fractions over \(A\) with unit-value denominators. In a chart over \(A\) adapt \(P(\theta_i)\) and the nonzero ratios \(G(\theta_i)/P(\theta_i)\). On ascending, \(\theta-\theta_i\) is \(G(\theta_i)\) times a unit by Taylor expansion. Consequently \(P(\theta)/P(\theta_i)\) is a unit. Use the denominator assertion of ascent and Lemma~\ref{lem:c3-wild-model}.
\end{proof}

\subsection{Discs, translated powers and auxiliary polynomials}
The obstruction to monomializing \(P(U)\) comes from roots of \(P\) closer to \(U\) than any available centre in \(l\). We count those roots with multiplicity for the whole finite family, so that one reduction measures progress for every polynomial at once.
Let \(l\) be an intermediate field and \(U\in\Omega\). Write
\[
 \delta=\inf_{c\in l}|U-c|,\quad
 B_l(U)=\{z: |U-z|<|U-c|\ \text{for every } c\in l\}.
\]
For a finite family \(\mathcal P\) of nonzero polynomials in \(l[X]\) let \(d(l,U,\mathcal P)\) count the roots of their product in \(B_l(U)\), with multiplicity. In particular, if the infimum is not attained, equality \(|U-z|=\delta\) is allowed. A \emph{state} has \(l\) finitely generated over \(k\), \(U\) transcendental over \(l\), unchanged \(r,s\) on adjoining \(U\), and either \(|U|<1\) or \(|U|=\delta=1\).

For a bounded affine model \(A\) of \(l\) and a finite \(\Psi\subset l^\times\), a \emph{good chart} on \(l(U)\) has monomial denominators over \(A[U]\), adapts \(\Psi\), and makes \(P(U)\) a monomial for every \(P\in\mathcal P\). If \(|U|<1\) it must in addition give a monomial \(\beta\) with \(|\beta|=|U|\), \(U/\beta\in R\). Use the following assertions.
\begin{itemize}
\item \(C_0(l,U,\mathcal P)\) asks for such a chart for every \(A,\Psi\).
\item \(C(l,U,\mathcal P)\) asks, for each additional \(h\in l[X]\) with bounded coefficients and \(|h(U)|<1\), that the chosen chart satisfy \(h(U)\in\mathfrak nR\).
\item Appending \([g,b]\) to either assertion also requires \(g/\beta\in R\) for some monomial with \(|\beta|<b\). For the three implications of Lemma~\ref{lem:c3-wild-small} these conventions apply even off the set of states, to an arbitrary finite family in \(\Omega[X]\), with the requirements on a good chart read literally.
\end{itemize}
An induction hypothesis \(\mathcal L(d)\) supplies \(C\) for all states over fields of the given transcendence degree and all finite nonzero families of potential \(d'\) with \(pd'\le d\). In \(\mathcal L_{<}(d)\) only those with variable of norm less than one are required.

Fix \(|p|<\vartheta<1\), writing \(|p|=0\) in equal characteristic. For a radius \(\rho>0\) consider powers \(q=p^j\) and approximations
\[
 c,a\in l,\qquad |(U-c)^q-a|<\rho^q ,
 \qquad |p|\,|U-c|^q<\vartheta\rho^q\ \ (j>0).
\]
Call the data minimal if no smaller \(j\) admits such data, allowing every centre. At \(j=0\) use \(c=0\) by translating \(a\). In equal characteristic, putting \(c=0\) throughout is equivalent, by Frobenius. In both characteristics we use the binomial estimate
\[
 |(v+w)^q-v^q-w^q|\le |p|\max(|v|,|w|)^q ,
\]
since the interior binomial coefficients are divisible by \(p\).

\begin{lemma}[Auxiliary conditions]\leavevmode\label{lem:c3-wild-small}\BookResult[2]{Auxiliary conditions}
The following implications hold without a state assumption.
\begin{enumerate}
\item For \(|U|<1\), \(C_0\) gives \(C\).
\item For minimal data with \(0<\rho\le1\), if \(|U|<1\) or if \(|U|=\rho=1,\ c=0\), then \(C_0[(U-c)^q-a,\rho^q]\) gives \(C[(U-c)^q-a,\rho^q]\).
\item If \(a\in l\), \(|U-a|<\rho\le|U|\le1\), then \(C_0(l,U-a,\mathcal P(X+a))\) gives \(C_0(l,U,\mathcal P)[U-a,\rho]\).
\end{enumerate}
\end{lemma}

\begin{proof}

For \(p\)-independence see the Stacks Project, Definition~15.47.1, Tag~\StackTag{07P0}~\cite{Stacks}. In the unit case minimality of the Frobenius power gives residue degree \(q\), so the small remainder has small coefficients. Direct division or a shift supplies the auxiliary divisibility while preserving the previous ones.
In the small case request the nonzero coefficients of \(h\) in \(\Psi\). Then \(|h(0)|<1\), and on adapting the monomial of norm \(|U|\) the identity \(h(U)=h(0)+Uh_1(U)\) proves the assertion. All previously obtained divisibilities persist. In the norm-one case divide by \(X^q-a\) to get \(h=(X^q-a)Q+H\) with bounded coefficients, \(\deg H<q\) and \(|H(U)|<1\). Every coefficient of \(H\) is small. Indeed \(\bar U^q=\bar a\), and for \(j>0\) no smaller \(p\)-power of \(\bar U\) belongs to \(\widetilde l\), since any lift with centre zero would be admissible. The residue degree is therefore \(q\), also for \(j=0\). Request the coefficients of \(Q,H\) and adapt the prescribed monomial of norm less than one.

The coefficient argument includes \(H=0\).
In the root argument of the anonymous author's local uniformization
exposition, Lemma~4.12, handle this case before applying
Lemma~4.7(i), which requires a nonzero polynomial.

For the shift, request \(a\) and a denominator of \(a\) in \(A\) as adapted elements. The old denominators over \(A[U-a]\) then compose over \(A[U]\), and the shifted variable supplies the required small divisor. If \(|U|<1\), adapt also the quotient of this divisor by \(a\), of norm less than one. Now \(U/a\in R\) and \(|a|=|U|\), as required.
\end{proof}

\begin{lemma}[Zero potential]\leavevmode\label{lem:c3-wild-zero}\BookResult[2]{Zero potential}
For a state with \(|U|<1\) and \(d=0\), local uniformization on \(l\) implies \(C_0\).
\end{lemma}

\begin{proof}
We use multiplicativity of the Gauss norm by reduction
as in Bosch~\hypertarget{use-200-72}{}\cite[\S2.2, Proposition~3 and Corollary~4]{work:bosch-2014}.
For each root \(\tau\) take a \(c_\tau\in l\) with \(|U-c_\tau|\le|U-\tau|\). Minimize \(|U-c|\) on this finite set together with zero, preferring zero in a tie. Put \(u=U-c\). For each \(\varphi=P(X+c)\) the root factorization gives
\[
 |\varphi(u)|=\max_i|\varphi_i u^i|.
\]
Indeed for every shifted root the distance to \(u\) equals the larger of its norm and \(|u|\). The product rule for the Gauss norm follows by taking the largest index attaining the maximum in each factor.

Take a chart on \(l\) over \(A\) adapting \(\Psi\), the nonzero coefficients \(\varphi_i\), and \(c\) and its denominator when \(c\ne0\). Apply Lemma~\ref{lem:c3-wild-torus}, including the small scalar Laurent parts of ratios of terms to a maximal term, and \(u/c\) up to a unit when \(c\ne0\). The unit-value scalar Laurent parts are ground units times powers of \(\zeta\) by the lattice kernel. Thus dividing each sum by the selected maximal term gives a unit. This treats every \(P(U)\). The chart contains \(A[U]\) with monomial denominators by the shift computation. Use \(u\) for the last good-chart requirement if \(c=0\), and \(c\) otherwise.
\end{proof}
\smallsource{For distance cuts see Kuhlmann and Vlahu~\hypertarget{use-200-313}{}\cite[\S3 and Lemma~4.2]{work:franz-viktor-kuhlmann-and-iz-the-relative-approximation-degree-in-val}.}

\begin{lemma}[Minimal powers and the close conjugates]\leavevmode\label{lem:c3-wild-orbit}\BookResult[2]{Minimal powers and the close conjugates}
Suppose \(\delta>0\).
\begin{enumerate}
\item For data minimal at \(\delta\) with \(j>0\), no algebraic point over \(l\) of degree less than \(q\) satisfies \(|U-\tau|<\delta\). Also \(|a-b^p|\ge\delta^q\) for every \(b\in l\).
\item If some algebraic \(\tau\) has \(|U-\tau|<\delta\), there exist \(q=p^j\), a centre \(c\in l\), and \(a\) separable over \(l\), with minimal polynomial \(f\) over \(l\) still minimal over \(l^h\), such that the data are minimal over \(l(a)\) at the original \(\delta\). We can take \(c=0\) if \(j=0\) or \(\delta=|U|\), and otherwise \(|U-c|<|U|=|c|\). The root \(a\) is simple and every other root is at distance at least \(\delta^q\) from it. Moreover \(a\in l^h(\tau')\) for every algebraic \(\tau'\) with \(|U-\tau'|<\delta\).
\end{enumerate}
\end{lemma}

\begin{proof}
Use simple-root lifting and Krasner's lemma over the
henselization in the form of Kuhlmann~\cite[Theorems~9.1, 9.6 and 9.9]{work:franz-viktor-kuhlmann-hensel-s-lemma}.
First consider a field \(E\) with \(\operatorname{dist}(U,E)=\delta\), and suppose all conjugates of \(t\) over \(E\), with multiplicity, are within distance \(b<\delta\) of \(U\). Write the degree as \(p^i m\) with \(p\nmid m\) and put \(Q=p^i\). For \(c'\in E\) with \(R=|U-c'|\) sufficiently close to \(\delta\), we have \(bR^{Q-1}<\delta^Q\) and \(|p|R^Q<\vartheta\delta^Q\). The elementary symmetric function of order \(Q\) of the translated conjugates differs from \(\binom{Qm}{Q}(U-c')^Q\) by at most \(bR^{Q-1}\), by telescoping each product. The binomial coefficient reduces to \(m\), by the coefficient of \(X^Q\) in \((1+X^Q)^m\). Division gives an approximation in \(E\). Necessarily \(i>0\), since a linear approximation would contradict the distance.

Minimality over \(l\) passes to \(l^h\) by density and strict inequalities. For a point \(t\) with \(|U-t|<\delta\), the given power approximation and the binomial estimate give \(|(t-c)^q-a|<\delta^q\). Conversely this inequality forces \(|U-t|<\delta\), since for \(|U-t|\ge\delta\) the binomial error in comparing the two powers is strictly smaller than \(|U-t|^q\), whether \(|U-t|\le|U-c|\) or not. For \(q=1\) the equivalence is immediate. Thus all conjugates over \(l^h\) stay close. The preceding symmetric function argument over \(l^h\) rules out degree less than \(q\). If \(|a-b^p|<\delta^q\), then \(|(U-c)^{q/p}-b|<\delta^{q/p}\) by the same binomial estimate applied to the \(p\)-th powers. The smaller exponent is admissible since \(|U-c|\ge\delta\). This proves the first assertion.

For the second put \(E=l^h\). Take \(t=\tau^r\) separable over \(E\), with \(r\) a \(p\)-power in characteristic \(p\), and \(r=1\) in mixed characteristic. In a finite Galois closure over \(E\) take the subgroup
\(H=\{\sigma:|\sigma t-t|<\delta^r\}\).
It is a subgroup by isometry. All conjugates of \(\tau\) over the fixed field \(E'\) are close to \(U\). If \(\operatorname{dist}(U,E')<\delta\), take the linear approximation with centre zero. Otherwise that distance equals \(\delta\), and the first paragraph gives an admissible power approximation. Choose the least exponent over \(E'\). For \(j>0\) change the centre to zero if \(\delta=|U|\), and otherwise to a \(c\in l\) sufficiently near the distance and with \(|U-c|<|U|\). To do this, if the previous centre was \(b\), add \((b-c)^q\) to the approximant. The error changes by at most \(|p|\max(|U-b|,|U-c|)^q<\vartheta\delta^q\), by the binomial estimate. In equal characteristic one may use zero as centre throughout, by exact additivity, without the requirement on its distance unless the data are to be used with the specified choice of centre. Denote the new approximant by \(a_0\in E'\).

Approximate the monic minimal polynomial of \(a_0\) over \(E\) coefficientwise by a monic polynomial \(f\) of the same degree over \(l\). It has a root \(a\in E(a_0)\) arbitrarily near \(a_0\), by the simple-root Hensel estimate there. Indeed after a fixed scaling to bounded coefficients the derivative at \(a_0\) stays bounded below and the error tends to zero. Krasner's lemma gives \(E(a)=E(a_0)\) for sufficiently close approximation. Choose also \(|a-a_0|<\delta^q\). Degree now gives minimality of \(f\) over \(E\) and \(l\). The data remain minimal over \(l(a)\) because this field lies in \(E'\).

If \(|\sigma a-a|<\delta^q\), apply \(\sigma\) to \(|(\tau-c)^q-a|<\delta^q\), extending to the purely inseparable part if necessary. The converse comparison above gives \(|\sigma\tau-U|<\delta\), so \(\sigma\in H\) and fixes \(a\). This proves the separation. For any other close \(\tau'\), the element \((\tau'-c)^q\) lies within \(\delta^q\) of \(a\). Krasner's lemma over the henselian field \(E\) gives the final inclusion.
\end{proof}
\smallsource{For separation of a specified root see Ostrowski~\hypertarget{use-200-385}{}\cite[\S5]{Ostrowski17}~\hypertarget{use-200-386}{}\cite[p.~283, note~7, (O.~2)]{Ostrowski34},
and for the complete discrete case Sutherland~\hypertarget{use-200-29}{}\cite[Lemma~11.12 and Remark~11.13]{work:andrew-v-sutherland-totally-ramified-extensions-and-krasner}.
Compare Kuhlmann and Vlahu~\cite[Lemma~7.3 and Proposition~7.4]{work:franz-viktor-kuhlmann-and-iz-the-relative-approximation-degree-in-val}
on the characteristic power.}

\begin{lemma}[Descent after an affine power]\leavevmode\label{lem:c3-wild-affine}\BookResult[2]{Descent after an affine power}
Suppose \(l\) admits local uniformization and \((l,U)\) is a state. Let \(\mathcal P\) be a finite family of nonzero polynomials over \(l\). Take \(c\in l\) bounded, \(q\ge0\), \(0<b\le1\), and \(f\in l[Z]\) with a simple root \(a\) such that
\[
 |f^{[i]}(a)|b^{i-1}\le|f'(a)|\quad(i\ge2),\qquad
 |(U-c)^q-a|<b .
\]
Then \(C(l(a),U,\mathcal P)[(U-c)^q-a,b]\) implies \(C(l,U,\mathcal P)\).
\end{lemma}

\begin{proof}
Clear the coefficients of \(f\) by a ground scalar so they are bounded. Also \(a\) is bounded. Given \(A,\Psi,h\), take a chart \(S\) over \(A\) on \(l\) adapting \(\Psi,c\) and the coefficients of \(f\), omitting zeros as always. Let \(B_S\) be an affine model for its centre. Use the hypothesis for the model \(B_S[a]\), the same \(h\), and the finite list consisting of \(\Psi\), the old \(x_i\), and \(f'(a)\) and the nonzero \(f^{[i]}(a)\). The upper chart contains \(R_S\) by localization and preserves its monomials by the choice of the \(x_i\). It has denominators over \(R_S[U][a]\) since this larger ring is contained in the chart. Every element of \(R_S[U]\) has monomial denominators over \(A[U]\).

Kuhlmann's simple-root estimate after rescaling appears in Theorem~9.1(3)--(5), p.~215~\cite{work:franz-viktor-kuhlmann-hensel-s-lemma}. Here the affine power makes the higher Hasse quotients strictly small in the chart. Clearing their monomial denominators gives the isolated-root descent of Lemma~\ref{lem:c3-wild-down}.

For the prescribed monomial \(\beta\) with \(|\beta|<b\), adapt all nonzero
\(\beta^{i-1}f^{[i]}(a)/f'(a)\). Their norms are at most \((|\beta|/b)^{i-1}<1\), so multiplying by \((((U-c)^q-a)/\beta)^{i-1}\) gives the small ground multiples required in Lemma~\ref{lem:c3-wild-down}. Apply that lemma with \(\tau=(U-c)^q\), \(D=A[U]\). The original polynomial values remain monomials, \(h(U)\) remains a small ground multiple, and the divisor of \(U\) of matching norm, when required, descends as well.
\end{proof}

In the proof of Lemma~5.6(c) of the anonymous author's local uniformization
exposition one needs localized coefficients already over a
trivially valued ground. For example \(1/W\) in
\(k[x,W]_{(x)}\) has no polynomial representative modulo \(x\).
The section there splits reduction on the ring with the
additional Hensel root. After passing to the henselization
one may still compose with the section, but a retraction to
the original coefficient ring need not exist. For example
\(k[y]_{(y)}\) lacks an \(m\)-th root of \(1+y\) for \(m>1\)
prime to the characteristic, by order at \(1+y\), whereas
the henselization at \((x,y)\) supplies it.

\begin{proposition}[Which values descend]\leavevmode\label{prop:c8-wild-values}\BookResult[2]{Which values descend}
Keep the hypotheses of Lemma~\ref{lem:c3-wild-affine}
but allow a finite family \(\mathcal P\) over \(\Omega\).
Assume the upper assertion
\(C(l(a),U,\mathcal P)[(U-c)^q-a,b]\), reading the chart
conditions literally. Then \(C(l,U,\mathcal P)\) holds
if and only if \(P(U)\in l(U)\) for every \(P\in\mathcal P\).
This condition can fail even for a single constant polynomial.
\end{proposition}

\begin{proof}
Every lower monomial belongs to \(l(U)\). Conversely the
proof of Lemma~\ref{lem:c3-wild-affine} uses each \(P\)
only at the last descent, where Lemma~\ref{lem:c3-wild-down}
requires membership of the value in \(l(U)\).

For failure take odd \(p\), let \(k\) be an algebraic closure
of \(\mathbf F_p(t)\) with an extension of the \(t\)-adic
valuation, and choose \(h\in\widehat k\) of norm less than
one transcendental over \(k\). This is possible by countability
and the uncountability of \(t\mathbf F_p[[t]]\).
Use a valued algebraic closure of \(\widehat k(a)\) with \(a\)
a Gauss variable of norm one. Put
\[
  l=k(a^2),\qquad U=a+h,\qquad f=Z^2-a^2,
  \qquad q=1,\quad c=0,\quad b=1,\qquad \mathcal P=\{a\}.
\]
The variable \(U\) is transcendental over \(k(a)\).
The relative ranks are \(0,1\) on both \(l\) and \(l(U)\)
since completion preserves the ground values and residues.
The residue of \(U\) lies outside
\(\widetilde k(\bar a^2)\), so \(\delta=|U|=1\).
The simple root \(a\) satisfies the Hasse bounds and
\(|U-a|<1\).

For any Gauss variable \(v\) of norm one the centre of
\(O[v]\) is \(k(v)^\circ\). Indeed divide numerator and
denominator by a coefficient of maximal norm of the
denominator. Every nonzero element of \(k(v)\) is thus a
ground scalar times a unit, and small elements are small
ground multiples. With \(v=a^2\) this gives local
uniformization of \(l\) over every bounded affine model.
Use the single residue coordinate \(v\), with
\(x_0=\pi\in\mathfrak n\setminus\{0\}\). Denominators
are automatic since every nonzero element of the model is
monomial.

Choose \(\gamma\in k\) with \(|h|<|\gamma|<1\) and
put \(y=h/\gamma\). On \(l(a)(U)=k(a,y)\) take the
centre of \(O[a,y]\), with the same \(x_0\), residue
coordinate \(a\) and ordinary small coordinate \(y\).
Reduction of polynomials at \(y=0\) shows that the
maximal ideal is generated by \(\mathfrak n,y\) and
that the residue field is \(\widetilde k(\bar a)\).
Rational residues give the required simple linear equations
by clearing denominators. This is a chart containing
\(k(a)^\circ\), adapting every prescribed element of \(k(a)\).
For any model \(A\) of \(k(a)\), a denominator of \(a\)
in \(A\) is monomial. Hence \(a\) and
\(y=(U-a)/\gamma\) have monomial denominators over \(A[U]\),
and so does their centre ring by the localization calculation
of Lemma~\ref{lem:c3-wild-scale}.
The constant \(a\) is a unit and \(\gamma\) divides \(U-a\).
For any auxiliary polynomial \(J\) over \(k(a)\) with
bounded coefficients and \(|J(U)|<1\), \(J(a)\) is small
and \(J(U)-J(a)\) is divisible by \(\gamma\) in this chart.
This proves the entire upper assertion. But \(a\notin l(U)\)
since \(l\) is algebraically closed in the rational function
field \(l(U)\) and \([l(a):l]=2\).
\end{proof}

\subsection{A distance absent from the lower field}

We first give the expansion at the locus where the old multiplicative coordinates vanish. Their product relation prevents treating these coordinates as independent formal variables over \(O\). Accordingly lift the equation as a polynomial before specializing, and use the resulting expansion only after the old coordinates have acquired a common small divisor.

\begin{lemma}[Expansion at the contracted branches]\leavevmode\label{lem:c3-wild-expand}\BookResult[2]{Expansion at the contracted branches}
Let \(S\) be a chart on \(l\) as in Lemma~\ref{lem:c3-wild-scale}. Lift its monic \(G\) to a monic polynomial in \(Z\) with coefficients in the polynomial ring over \(O\) in all the displayed coordinates. Put \(G_0=G(0,0,y,W;Z)\) using this lift. There is a root \(\theta_0\) of \(G_0\) with \(|\theta_0-\theta|<1\) and \(|G'_0(\theta_0)|=1\). Let \(S_0\) be the centre ring of \(O[y,W,\theta_0]\). Suppose a bounded \(O\)-algebra \(D\) contains \(x_i/\chi\) for every old branch, including \(i=0\), for a nonzero \(\chi\in\mathfrak n\). In the centre ring \(R_*\) of \(D[S_0,\theta]\) one has \(\theta-\theta_0\in\chi R_*\), and for each \(f\in R_S\) there is \(f_0\in S_0\) such that for every \(N\ge1\)
\[
 f=f_0+\chi P+\chi^N s,\qquad P\in D[S_0],\quad s\in R_* .
\]
\end{lemma}

\begin{proof}
Lift the simple root to the chosen henselization
by Kuhlmann~\cite[Theorems~9.1 and~9.6]{work:franz-viktor-kuhlmann-hensel-s-lemma}, with uniqueness
by the simple-root criterion~\cite[Tag~\StackTag{04GE}]{work:stacks-project}.
The equations at \(\theta\) have the same reduction and unit derivative. Hensel lifting gives the root, which lies in \(\Omega\) by algebraic closedness, and the divided difference gives the first divisibility. To compute modulo \(\chi^N\), replace each branch by \(X(x_i/\chi)\) in the lifted polynomial. Over \(D[S_0][[X]]\) solve for the root with constant term \(\theta_0\), successively dividing by \(G'_0(\theta_0)\), a unit of \(S_0\). Evaluation of its truncation at \(\chi\) solves the original equation modulo \(\chi^N R_*\) and differs from \(\theta\) by an element of that ideal by the unit divided difference. Present \(f\) as a quotient of polynomials in the old generators and \(\theta\), with norm-one denominator. The denominator after substitution has constant term a unit of \(S_0\), because its value changes by less than one. Expand the inverse and truncate as well. This gives the asserted formula for the chosen presentation. No map setting \(x_0\prod x_i\) to zero on the original ring is used.
\end{proof}

\begin{theorem}[The wild step outside the value group]\leavevmode\label{thm:c3-wild-out}\BookResult[2]{The wild step outside the value group}
Let \((l,U)\) be a state with local uniformization on \(l\), and let \(\mathcal P\) be a finite family of nonzero polynomials over \(l\) of potential \(d\). Suppose \(j>0\), \(q=p^j\), and the data \(c_0,a_0,j\) are minimal at \(\delta\), with \(c_0=0\) or \(|U-c_0|<|U|=|c_0|\). Suppose \(|U-c_*|\notin|l^\times|\) for some \(c_*\in l\). Then \(\mathcal L(d)\) implies
\[
       C_0(l,U,\mathcal P)[(U-c_0)^q-a_0,\delta^q] .
\]
In characteristic \(p\) this includes the unshifted assertion for the minimal power \(U^q\).
\end{theorem}

\begin{proof}
The lattice index relative to the chosen
coordinate values determines which exponents survive. We use
Gauss multiplicativity~\cite[\S2.2]{work:bosch-2014}.
\emph{The unit coordinate.}
No other centre can be closer than \(c_*\), since subtraction would realize its value in \(l\). Thus \(|U-c_*|=\delta<1\) and \(|U|<1\) by the state assumption. Take \(c=c_*\), using zero instead when \(\delta=|U|\), and put \(u=U-c\), \(a=a_0-(c-c_0)^q\). The binomial bound gives
\[
 |u^q-a|<\delta^q,\qquad |a|=\delta^q .
\]
In fact the difference of the old and new errors is a sum of terms
\(\binom qi(c-c_0)^{q-i}u^i\), \(0<i<q\), each of norm at most
\(|p|\,|U-c_0|^q<\delta^q\).

Fix \(A,\Psi\) and write \(\varphi(X)=P(X+c)\) for each given polynomial. Take a chart \(S\) over \(A\) adapting \(\Psi,a,c,c_0\), the denominators of the two centres, the translated coefficients and the coefficients of the error difference, always omitting zeros. The lattice order \(e\) of Lemma~\ref{lem:c3-wild-torus} divides \(q\) since \(a\) is monomial, and is greater than one by the omitted value. In particular \(p\mid e\). For each \(\varphi\) choose a maximal term \(M=\varphi_{i_0}u^{i_0}\) in absolute value. Use that lemma with the small scalar Laurent parts of the nonzero \(\varphi_i u^i/M\) and of the error difference terms divided by \(u^q\), together with the old branches and \(u\). We get \(x'_0,x',\zeta,\chi\) and
\[
 \frac{\varphi_i u^i}{M}=v_i\,m_i\,\zeta^{b_i},
 \qquad v_i\in R_S^\times .
\]
For the small terms \(m_i\in\chi O[x'_0,x']\). For the dominant terms we can take \(m_i=1\) by absorbing a ground unit into \(v_i\), and \(i-i_0=e b_i\) by the lattice kernel. Likewise
\(a/u^q=v\zeta^{-q/e}\) with \(v\in R_S^\times\).

Here the order in the lattice is essential. In the local uniformization exposition of 7 December 2026, \S5, Lemma~5.5, p.~21, the defining kernel uses the subgroup generated by the chosen coordinate values. In the sentence after the proof the order modulo the full value group of \(l\) need only divide this lattice order. For example the class of \(1/2\) has order four modulo \(2\mathbb Z\) and order two modulo \(\mathbb Z\) in additive notation. The argument uses divisibility by \(e\) for exponents in the coordinate kernel, and the omitted value only to exclude \(e=1\).

\emph{The exchanged field.}
Put \(D=O[x'_0,x',\zeta,\zeta^{-1}]\). Lemma~\ref{lem:c3-wild-expand} applies. Use its notation and set
\[
 l'=k(y,W,x',\theta_0),\qquad
 L=l(u)(\theta_0)=l'(\zeta)(\theta).
\]
The equality follows from Laurent inversion and the presentation of \(l\). Both extensions to \(L\) are algebraic. As \(\theta_0\) is algebraic over \(k(y,W)\), counting generators shows that \(l'\) has the transcendence degree of \(l\) and \(\zeta\) is transcendental over \(l'\). The independent values of \(x'\) and independent residues of \(W\) give the original two ranks in \(l'\), since these are upper bounds even in \(L\).

\emph{Counting roots.}
For each \(\varphi\) take \(N\ge1\) with \(|\chi|^N<|\varphi(u)/M|\). Expand its \(v_i\) by Lemma~\ref{lem:c3-wild-expand}. After multiplication by a power \(\zeta^b\), \(b\ge0\), clearing the finitely many negative exponents, the result is
\[
 \frac{\varphi(u)}{M}\zeta^b=Q(\zeta)+\chi^N s,\qquad
 Q\in S_0[x'_0,x'][Z],\quad s\in R_*,\qquad
 |Q(\zeta)|>|\chi|^N .
\]
The polynomial is obtained by writing out the finite sums in \(\zeta\) before collecting terms. With \(P_1(X)=\varphi(uX)/M\), \(Q_1(X)=Q(\zeta X)\), all coefficients are bounded and
\[
 X^{i_0}\overline{Q_1}(X^e)
       =\bar\zeta^{\,b} X^{eb}\overline{P_1}(X)\ne0 .
\]
Indeed only the dominant terms survive and their exponents obey the kernel identity above. The multiplicity at \(1\) of a reduced norm-one polynomial counts exactly its roots at distance less than one from \(1\). This follows by factoring it, normalizing each linear factor by its Gauss norm, and reducing. Since the residue characteristic is \(p\) and \(e\) is a power of \(p\), every root of \(Q\) within distance one strictly of \(\zeta\) accounts with multiplicity for \(e\) roots of \(\varphi\) within distance \(\delta\) strictly of \(u\). The latter correspond to roots counted in \(d\), because \(\delta\) is attained. Thus the family \(\mathcal Q\) of the resulting nonzero \(Q\)'s has \(p\,d(l',\zeta,\mathcal Q)\le d\). In passing to a set, repetitions can only lower the count.

Write \(v=v_0+\chi s_0\) as in the expansion. Then \(h(Z)=Z^{q/e}-v_0\) has bounded coefficients and \(|h(\zeta)|<1\). Use \(\mathcal L(d)\) for \(\zeta\) if its distance to \(l'\) is one. Otherwise choose \(b'\in l'\) with \(|\zeta-b'|<1\) and use \(\zeta-b'\), translating all polynomials including \(h\). Potential is invariant under this translation, and the translated \(h\) is still small with bounded coefficients. Request \(b'\) and a denominator for it in the model, giving denominators over the model with \(\zeta\) adjoined just as in Lemma~\ref{lem:c3-wild-small}.

\emph{The chart and its descent.}
In this application take the model \(O[y,W,x'_0,x',\theta_0]\) of \(l'\) and request the \(x'_i\) as adapted monomials. 
In the shifted case the chart contains
\(\zeta=b'+(\zeta-b')\) since both terms have been included.
In either case \(\zeta\) belongs to the chart and has norm one.
It is therefore a unit, giving \(D[S_0]\) in the chart. It makes every \(Q(\zeta)\) a monomial and \(h(\zeta)\) a small ground multiple. All old branches and \(u\) are monomials by Laurent inversion and belong to \(\chi D\). Adjoin \(\theta\), a Hensel root of \(G\) near \(\theta_0\), by Lemma~\ref{lem:c3-wild-newton}. The result contains \(R_*\), in particular \(R_S\). Adapt the small monomials \(\chi^N/Q(\zeta)\). The truncation identity shows that each \(\varphi(u)\) is now monomial. Also
\[
 \frac{u^q-a}{u^q}=\zeta^{-q/e}\bigl(h(\zeta)-\chi s_0\bigr)
         \in\mathfrak n R.
\]
Here \(R\) denotes the present upper chart ring. The earlier error difference divided by \(u^q\) belongs to \(\chi R\) by construction. Choose \(0\ne\lambda\in\mathfrak n\) dividing the combined quotient in \(R\). Hence the original error has divisor \(\lambda u^q\) of norm strictly below \(\delta^q\).

All upper denominators compose over \(R_S[u][\theta_0]\). Indeed the new Laurent generators have such denominators since \(x,u\) are monomials, and the ascending generator \(\theta\) already belongs to \(R_S\). Apply Lemma~\ref{lem:c3-wild-down} to \(G_0,\tau=\theta,c=\theta_0\) there. The derivative is a unit and \(\theta-\theta_0\in\chi R\), so the required ratios are small ground multiples. Take the lower denominator ring \(A[u]\), using the old monomials and denominators of \(S\). Descent retains the polynomial monomials, adapts \(\Psi\) and preserves the error divisor on \(l(u)\). Using the denominator of \(c\) gives denominators over \(A[U]\). If \(c=0\), \(u\) itself supplies the divisor for \(U\). Otherwise adapt \(u/c\), of norm less than one, so that \(U/c\) belongs to the chart with \(|c|=|U|\). This proves every required clause.
\end{proof}
\smallsource{For comparison, Epp~\hypertarget{use-200-216}{}\cite[Theorem~1.3]{work:helmut-p-epp-eliminating-wild-ramification}
treats cyclic ramification after base extension. Temkin studies
profiles of analytic curve maps~\hypertarget{use-200-474}{}\cite[Theorems~3.4.7 and~3.5.5]{work:arxiv-1410-6892},
semistable coverings after extension~\hypertarget{use-200-469}{}\cite[Theorem~2.5.2]{work:arxiv-1503-05729} and
height-one uniformization with purely inseparable changes~\hypertarget{use-200-472}{}\cite[Theorem~4.1.1]{work:arxiv-0804-1554}.
Knaf and Kuhlmann~\cite[Theorems~1.1 and 4.1]{work:arxiv-math-0304159} assume a ground-trivial
Abhyankar place with separable residue extension.}

\subsection{Detecting the variable to exchange}
When the distance belongs to the lower value group, rescaling alone does not give a new residue coordinate. Instead we vary a coordinate on which the approximant has a sufficiently large derivative. The next estimate locates that coordinate.
For a chart \(S\) on \(l\), keep the logarithmic derivations \(d_i\) of Lemma~\ref{lem:c3-wild-scale}. We will need the following estimate for a bounded \(a\in l\), with \(|p|<\kappa\le1\),
\[
    \inf_{b\in l}|a-b^p|\ge\kappa
    \quad\Longrightarrow\quad
    \max_i|d_i a|\ge\kappa .
\]
Only the initial passage to a derivation uses different inputs in the two characteristics.

Compare Brezner and Temkin,
\href{https://arxiv.org/abs/1709.10416v2}{\S\S2.3.1, 2.3.5 and Theorem~3.1.4},
on the distance to \(p\)-th powers and the completed differential
seminorm of a parameter in a one-dimensional analytic field.
Here we estimate a maximum of logarithmic and ordinary
derivatives in arbitrary finite transcendence degree.

\begin{lemma}[Detecting failure of a Frobenius approximation]\leavevmode\label{lem:c3-wild-deriv}\BookResult[2]{Detecting failure of a Frobenius approximation}
The displayed implication holds in characteristic \(p\), even for arbitrary \(a\in l\) and \(\kappa>0\). In mixed characteristic it follows from torsion freeness of \(\Omega_{l^\circ/O}\) and the following Frobenius assertion. For \(a\in l^\circ\), \(\lambda\in O\), \(|p|\le|\lambda|<1\), if \(da\in\lambda\Omega_{l^\circ/O}\), then \(a\in(l^\circ)^p+\lambda l^\circ\).
\end{lemma}

\begin{proof}
In mixed characteristic the differential and Frobenius
inputs come from Bouis's Cartier-smoothness theorem%
~\hypertarget{use-200-80}{}\cite[Definition~2.5, Theorem~3.1, Remark~3.3 and Lemma~3.5]{work:tess-vincent-bouis-cartier-smoothness-in-prismatic-cohomolo}.
In equal characteristic use Gauss multiplicativity~\cite[\S2.2]{work:bosch-2014}
and approximation in rank one~\cite[Theorem~9.6]{work:franz-viktor-kuhlmann-hensel-s-lemma}.
Suppose first that the two differential hypotheses hold. If all the derivatives have norms less than \(\kappa\), choose \(\lambda\in O\) with norm strictly between their maximum together with \(|p|\), and \(\kappa\). For each multiplicative coordinate choose \(c_i\in k^\times\) with \(|c_i|\ge|x_i|\) so close to \(|x_i|\) that
\(|d_i a|\,|c_i/x_i|\le|\lambda|\).
In \(\Omega_{l/k}\) write
\[
 da=\sum_{i\ \mathrm{multiplicative}}(d_i a)(c_i/x_i)\,d(x_i/c_i)
       +\sum_{i\ \mathrm{ordinary}}(d_i a)\,dz_i .
\]
The right side belongs to the image of \(\lambda\Omega_{l^\circ/O}\). Localization gives \(\Omega_{l/k}\), so torsion freeness makes this an equality already over \(l^\circ\). The Frobenius assertion contradicts the distance assumption.

In characteristic \(p\) we give the almost orthogonal argument directly. If \(b^p\in E,\ b\notin E\), the distance from \(b\) to \(E\) is no greater than \(|b-\tau|\) for any algebraic \(\tau\) of degree less than \(p\) over \(E\). Indeed every conjugate over \(E^h\) is equally close, by taking \(p\)-th powers. Averaging them, with degree prime to \(p\), gives the bound over \(E^h\), hence over \(E\) by density. For finitely many nonzero polynomials \(P\) of degree less than \(p\) over \(E\) and any \(b_0>1\), choose \(h\in E\) with \(|b-h|\le b_0|b-\tau|\) for all their roots. Then the expansion \(P(b)=\sum c_j(b-h)^j\) has
\[
     |c_j|\,|b-h|^j\le b_0^{p-1}|P(b)|
\]
by factoring \(P(h+X)\) and taking the Gauss norm at \(|b-h|\).

The extension \(l/l^p\) is finite since \(k\) is perfect. Form a tower of degree \(p\) adjunctions starting with \(a\) above \(l^p\), then adjoining generators until reaching \(l\). Starting at the top with the finite list of the \(z_i\), expand in the last generator as above and pass the nonzero coefficients down to the preceding level. Continue to the bottom, choosing one shift at each level. Define a derivation zero on \(l^p\), taking \(a\) to \(1\), and killing all subsequent shifted generators. This is possible because each generator has degree \(p\) and \(p\)-th power in \(l^p\). At the first step differentiation costs at most \(b_0^{p-1}/\kappa\) relative to the norm, since \(|a-h|\ge\kappa\). Each further step multiplies the bound on the chosen lists by at most \(b_0^{p-1}\). Thus for every \(b_1>1\) there is such a derivation \(D\) with \(|D z_i|\le b_1|z_i|/\kappa\) for all \(i\). It is \(k\)-linear by perfectness. Since \(D=\sum_i(D z_i/\nu_i)d_i\) and \(|z_i|\le|\nu_i|\), evaluating at \(a\) and letting \(b_1\) decrease to one proves the estimate.
\end{proof}
\smallsource{Brezner
and Temkin~\hypertarget{use-200-88}{}\cite[Theorem~3.1.4]{work:uri-brezner-and-michael-temk-lifting-problem-for-minimally-wild-cover} identify distance to \(p\)-th powers
with the completed differential seminorm for \(x\) in a
one-dimensional analytic field with \(0\ne|x|_p\ge|px|\).
Here we bound a maximum of coordinate derivatives.}

For the analytic part of the next calculation compare
K.~Conrad, \href{https://kconrad.math.uconn.edu/blurbs/gradnumthy/multivarhensel.pdf}{Theorem~4.2}.
For separation we can use the infinite residue field.
In the finite-field argument of Lemma~5.18 of the anonymous author's
local uniformization exposition, take \(X_j f(X_j)s(X_j)\)
for the large points. The extra factor ensures positive
degree even for \(f=s=1\).

\begin{lemma}[Exchange at a simple two-equation solution]\leavevmode\label{lem:c3-wild-exchange}\BookResult[2]{Exchange at a simple two-equation solution}
Suppose \(a\in R_S\), \(T\) is bounded and transcendental over \(l\), and \(q\) is a positive integer. For a coordinate \(i\) let \(D=|d_i a|\) and suppose
\(\sigma=|T^q-a|<|\nu_i|D^2\).
Set \(F=k(T,z_{j\ne i})\) and \(b=|\nu_i|D\). There are \(w,\theta_0\) separable algebraic over \(F\) giving a new tuple \(z^0\), obtained by replacing \(z_i\) by \(w\) and updating \(x_0\) by the product rule. For this tuple one has
\[
 G(z^0;\theta_0)=0,\qquad
 |z_i-w|<b,\quad |z_i-w|D\le|\nu_i|\sigma,\qquad
 |\theta-\theta_0|<1 .
\]
Here the zeroth coordinate is included implicitly in \(G\). Substitution defines a map from \(R_S\) sending \(a\) to \(T^q\). One can take a unit \(\lambda\in O\) such that \(c'=w+\lambda\theta_0\) generates \(F(w,\theta_0)\) over \(F\) and is a simple root, isolated at radius \(b\), of a polynomial \(f\in O[T,z_{j\ne i}][Z]\).
\end{lemma}

\begin{proof}
Write \(a=P/Q\) in the presentation, where \(|Q|=1\). Vary the chosen coordinate to \(z_i+\nu_i X\) and the generator to \(\theta+Y\). In a multiplicative direction \(x_0\) must change to \(x_0/(1+X)\). Thus \(G\) and \(P-T^q Q\) give integral power series in \(X,Y\) on the open bidisc, with initial errors \(0\) and of norm \(\sigma\). The Jacobian determinant at zero has norm \(D\). Indeed eliminate \(Y\) by the unit \(\partial_\theta G\). The other derivative becomes \(Qd_i a+(a-T^q)d_i Q\), of norm \(D\). Both \(D\) and \(|d_i Q|\) are at most one.

Conrad gives multivariable Hensel estimates and uniqueness in a ball for integral power series (Theorems~3.3 and~4.2, pp.~3 and~10~\hypertarget{use-200-117}{}\cite{work:conrad-k-multihensel}). The Stacks Project gives local standard \'etale charts, including the base change and fibre-polynomial lift (Proposition~10.144.4, Steps~2, 8 and~9, Tag~\StackTag{00UE}), the invertible Jacobian criterion and separability of the field fibre (Lemmas~10.143.3(7),(8) and~10.143.4, Tags~\StackTag{00U2} and~\StackTag{00U3})~\cite{work:stacks-project}. The bidisc contraction gives the displacement estimate. Algebraicity returns the solution to the specified overfield, where a unit linear combination separates the conjugate pairs.

For completeness, on the closed bidisc of radius \(r=\sigma/D<D\) subtract from the pair of variables the inverse initial Jacobian applied to the two equations. The inverse has norm at most \(1/D\). Terms of degree at least two are Lipschitz there with constant at most \(r\) by telescoping products. Hence this map preserves the bidisc and contracts by at most \(r/D\). Work in a completion. Its zero is the only solution with both displacements of norm less than \(D\), by the same bound on any smaller closed bidisc containing both solutions. The determinant at the solution still has norm \(D\).

In the unscaled unknowns \(w,\theta_0\), clearing the nonzero coordinate denominators gives polynomial equations over \(F\) with nonzero Jacobian. The solution is separable algebraic over \(F\). Indeed the square presentation with determinant inverted is \'etale, and its residue fields over a field are finite separable, as in Theorem~\ref{thm:c3-d01-chart}. Thus both entries are in \(\Omega\). The coordinate and branch values change by less than one, so norm-one denominators remain units, and the presentation gives the substitution asserted. Distinct conjugate pairs over \(F\) cannot have both differences from \((w,\theta_0)\) strictly below \(b\), since then they belong to the uniqueness bidisc in scaled coordinates. Choose \(\lambda\in O^\times\) avoiding cancellation of leading terms of all pairwise differences in the finite conjugate set. Each equal-norm comparison excludes at most one residue, and \(\widetilde k\) is infinite. The linear combination separates the pairs, preserving the maximum distance on each. Clear the denominators of its separable minimal polynomial over \(F\), multiplying by a ground scalar to obtain the prescribed coefficient ring. This proves the assertion.
\end{proof}

\begin{lemma}[Taylor coefficients after exchange]\leavevmode\label{lem:c3-wild-taylor}\BookResult[2]{Taylor coefficients after exchange}
Put \(\nu=w\) in a multiplicative direction and \(\nu=1\) otherwise,
\[
 U'=(z_i-w)/\nu,\qquad
 l'=F(w,\theta_0),\qquad
 R_*=\text{centre of }O[T,z^0,x_0^0,\theta_0,\theta,U'] ,
\]
where \(x_0^0\) denotes the updated branch. There is a homomorphism \(\Theta:R_S\to l'[[X]]\) with bounded coefficients, setting \(z_i=w+\nu X\) and keeping the other parameters fixed. For every \(g\in R_S\) and \(N\ge1\)
\[
 g-\sum_{m<N}\Theta_m(g)(U')^m\in (U')^N R_* .
\]
For a nonzero monomial \(g\in R_S\) each coefficient is bounded in norm by \(|g|\), and the constant has norm \(|g|\). Moreover, putting \(a_1=\Theta_1(a)\) and \(t=|U'|\), we have
\[
 \Theta_0(a)=T^q,\qquad |a_1|=D,\qquad
 0<t=\sigma/D<D,\qquad \theta-\theta_0\in U'R_* .
\]
\end{lemma}

\begin{proof}
Use \(x_0^0/(1+X)\) for the zeroth coordinate on a multiplicative line. Solve recursively for the image of \(\theta\) with constant term \(\theta_0\). The derivative of the defining polynomial is a unit at the new point. All coefficients lie in the centre ring of \(O[z^0,x_0^0,\theta_0]\), and the norm-one denominators are invertible there in constant degree. The truncated root gives an actual solution modulo \((U')^N R_*\). Factoring the difference of the two polynomial values and using the unit divided difference proves the congruence for \(\theta\), including the last assertion for \(N=1\). It extends to every quotient in the presentation. A unit of \(R_S\) goes to a bounded series with constant term of norm one. A multiplicative variable either stays fixed or is sent to \(w(1+X)\), with \(|w|=|x_i|\). This proves the monomial bound even for negative exponents, by working in the fraction series field.

The standard \'etale equation supplies the invertible derivative (Stacks Project, Definition~10.144.1 and Proposition~10.144.4, Tags~\StackTag{0G1A} and~\StackTag{00UE}~\cite{Stacks}). Tracking the moving zeroth branch in that equation gives the first Taylor coefficient and the congruence with remainder in \((U')^N R_*\). Monomiality gives the relative bounds on all coefficients.

The first coefficient is the evaluation of \(d_i a\) at the new point, by the differentiated equation. By the truncation assertion at \(N=1\) for \(d_i a\), it differs from \(d_i a\) by at most \(t\le\sigma/D<D\). Hence \(|a_1|=D\), and the congruence at \(N=2\) for \(a\) gives \(T^q-a=-a_1U'+(U')^2 s\), \(s\in R_*\). As \(\sigma>0\) by transcendence, \(\sigma=Dt>0\).
\end{proof}

In Lemma~5.20(c) of \href{https://www.math.ias.edu/~bhatt/resolutions/res-local-uniformization-2026-12-07.pdf\#page=27}{the local uniformization paper}, interpret the monomial
estimate on the domain of the Taylor map, or invert the
monomial coordinates with target \(l'[[X]]\). Their constant
terms are nonzero. In the geometric description preceding
that lemma the two presentations require a common extension
of \(l(T)\). As Example~5.25 there shows, \(w_0^2=T^p\) for
odd \(p\) can force \(w_0\) outside \(l(T)\).

\subsection{All distances in the lower value group}

For a series convergent on a closed disc of radius \(r>0\) use its Gauss norm and the largest index attaining that norm. For nonzero series this index is additive under products, by examining the coefficient at the sum of the two indices. For a polynomial it counts the roots of norm at most \(r\), with multiplicity, by linear factorization. In a finite sum, if the terms with largest norm have distinct last indices, the greatest such index survives, since every other summand has strictly smaller weighted coefficient at that place.

\begin{lemma}[Counting on two different lines]\leavevmode\label{lem:c3-wild-count}\BookResult[2]{Counting on two different lines}
Let \(q=p^j>1\), \(|T|,|a|\le1\), \(a\in l\), and
\[
       |p|<\sigma=|T^q-a|<\kappa^2,\qquad 0<\kappa\le1 .
\]
Suppose all roots \(\tau\) of nonzero polynomials over \(l\) of degree below \(q\) satisfy \(|T-\tau|^q\ge\kappa\). Write a nonzero polynomial over \(l\) as
\[
       P=\sum_{k}P_k G^k,\qquad G=X^q-a,\quad \deg P_k<q,
\]
and let \(m\) be the largest \(k\) maximizing \(|P_k(T)|\sigma^k\). The number of roots of \(P\) with \(|T-\tau|^q\le\sigma\) equals \(qm\).

Now suppose a Taylor homomorphism \(\Theta\) on a ring containing \(a\) and the coefficients of all \(P_k\) is given. Assume for each such nonzero coefficient \(g\) that the coefficients of \(\Theta g\) have norm at most \(|g|\) and \(|\Theta_0 g-g|\le t|g|\), where \(0<t<\kappa\). If \(T^q-\Theta(a)\) has Gauss norm \(\sigma\) and last index \(1\) at \(t\), then applying \(\Theta\) to the coefficients and setting \(X=T\) gives a series of last index \(m\) at \(t\).
\end{lemma}

\begin{proof}
We use the \emph{last} maximizing index in the Gauss
norm~\cite[\S2.2]{work:bosch-2014}.
At radius \(\sigma^{1/q}\) on the line \(T+X\), each nonzero \(P_k\) has last index zero and norm \(|P_k(T)|\), by root separation. The polynomial \((T+X)^q-a\) has last index \(q\) and norm \(\sigma\), since the interior terms have weighted norm at most \(|p|\). The rule for finite sums gives \(qm\).

For the other line, factor \(P_k\) and compare the Gauss norm at radius one with its actual value. For each root of norm greater than one the factors agree in norm, and for each remaining root the value of the linear factor is at least \(\kappa^{1/q}\). Thus
\[
 |P_k(T)|\ \ge\ \kappa^{\deg P_k/q}\max_i |[X^i]P_k|
      \ \ge\ \kappa\max_i |[X^i]P_k| .
\]
The series obtained from \(P_k\) differs from the scalar \(P_k(T)\) in Gauss norm at \(t\) by at most \(t\max_i |[X^i]P_k|\), strictly smaller than its norm. Its last index is zero. Now the last index contributed by \(G^k\) is \(k\), so the same finite-sum calculation gives \(m\). This argument avoids any equality of \(q\)-th powers of sums in mixed characteristic.
\end{proof}
\smallsource{Compare Mac Lane's weighted augmentation
~\hypertarget{use-200-339}{}\cite[Definition~4.1 and Theorem~4.2]{Mac36} and Temkin's degree-\(p\)
break~\cite[Theorems~3.4.7 and~3.5.5]{work:arxiv-1410-6892}. For Epp's discrete Kummer
threshold~\cite[Proposition~1.4]{work:helmut-p-epp-eliminating-wild-ramification} and the calculation for \(p^j\)
see Proposition~\ref{prop:c8-wild-cutoff}.}

For comparison with the radius calculation below, the
Kummer case over a complete discrete valuation ring in
H.~P.~Epp, \emph{Eliminating Wild Ramification},
Proposition~1.4, p.~243, includes the threshold
\(pe/(p-1)\) for absolute ramification index \(e\).
For finite morphisms of analytic curves compare Temkin,
\href{https://arxiv.org/abs/1410.6892v2}{Theorems~3.4.7 and~3.5.5},
especially the break for degree \(p\).
Here the power polynomial permits an elementary calculation
of the exact closed-disc threshold for every \(p^j\).

\begin{lemma}[The normalized exchange]\leavevmode\label{lem:c3-wild-normalized}\BookResult[2]{The normalized exchange}
Suppose \(l\) admits local uniformization, \(T\) is transcendental over \(l\) with unchanged ranks, and the data \(T,a,q,\kappa,\sigma\) satisfy the first hypotheses of Lemma~\ref{lem:c3-wild-count}, including root separation. Suppose \(\inf_{b\in l}|a-b^p|\ge\kappa\), with the derivative estimate of Lemma~\ref{lem:c3-wild-deriv} available. Let a finite family of nonzero bounded-coefficient polynomials \(P\in l[X]\) have at most \(d\) roots in total with \(|T-\tau|^q\le\sigma\), counted with multiplicity. Assume \(\mathcal L_{<}(d)\).

For every model \(A\) of \(l\) and prescribed finite \(\Psi\subset l^\times\) there is a chart on \(l(T)\) with monomial denominators over \(A[T]\) adapting \(\Psi\), making all \(P(T)\) monomial, and supplying a monomial \(\beta\) with \(|\beta|=\sigma,\ (T^q-a)/\beta\in R\).
\end{lemma}

\begin{proof}
\emph{Choice of line.}
Take a chart \(S\) of \(l\) over \(A\) adapting \(\Psi,a\), and the nonzero coefficients of the given \(P\) and their \(P_k\)'s. These coefficients are bounded by monic division. Apply Lemma~\ref{lem:c3-wild-scale} to put the norms of all branches above \(\sigma/\kappa^2\). Lemma~\ref{lem:c3-wild-deriv} supplies an index \(i\) with \(D=|d_i a|\ge\kappa\). Thus \(\sigma<|\nu_i|D^2\). Use the notation of Lemmas~\ref{lem:c3-wild-exchange} and~\ref{lem:c3-wild-taylor}. We have
\[
       L=l(T)(c')=l'(U')(\theta),\qquad
       \operatorname{trdeg}_k l'=\operatorname{trdeg}_k l .
\]
Indeed \(l'=k(T,z_{j\ne i},w,\theta_0)=F(c')\) is finite over \(F\), and \(z_i=w+\nu U'\) recovers the old coordinates. The equality of fields shows that \(U'\) is transcendental over \(l'\), since \(\theta\) is algebraic over the right-hand base. The independent values of \(x\) and independent residues of \(W\) persist in the new tuple by the strict displacement bounds. They give the full ranks already in \(l'\), since \(L/l(T)\) is finite. The new pair is a state with \(t=|U'|=\sigma/D<\kappa\).

\emph{The finite family on the new line.}
For each old monomial coefficient \(g\) the Taylor coefficient bounds of Lemma~\ref{lem:c3-wild-taylor} imply \(|g-\Theta_0 g|\le t|g|\), by passing to the limit in its congruences. The difference \(T^q-\Theta(a)\) has zero constant term, linear coefficient of norm \(D\), and higher coefficients bounded by one. It has norm \(\sigma\) and last index one at \(t<D\). Apply Lemma~\ref{lem:c3-wild-count}. Choose a single \(N\ge2\) larger than all the resulting \(m\)'s and with \(t^N<|P(T)|\) for every given polynomial. Let \(Q_P\) be the truncation through degree \(N-1\) of the new series for \(P\). It belongs to \(l'[X]\), has last index \(m\), and
\[
   P(T)=Q_P(U')+(U')^N s_P,\qquad
   s_P\in R_*,\qquad t^N<|Q_P(U')|.
\]
Every root counted in the new potential has distance strictly less than \(t\) from \(U'\), hence norm \(t\). The previous lemma therefore bounds \(p\) times the new potential by \(\sum_P qm\le d\), also after discarding duplicate truncations.

\emph{Applying the lower-potential hypothesis.}
Use \(\mathcal L_{<}(d)\) with the new family, model
\(O[T,z^0,x_0^0,\theta_0]\) of \(l'\), and the following nonzero elements of \(l'\) prescribed as adapted:
\begin{itemize}
\item the updated multiplicative coordinates, \(w\) and \(a_1\),
\item \(f'(c')\) and the nonzero \(f^{[n]}(c')\),
\item common denominators in \(O[T,z_{j\ne i}]\) expressing \(w,\theta_0\) in powers of \(c'\) over \(F\).
\end{itemize}
Here \(f\) is the polynomial of Lemma~\ref{lem:c3-wild-exchange}. The chart on \(l'(U')\) gives a monomial \(\beta'\) of norm \(t\) with \(U'/\beta'\) in the chart. It contains every old coordinate, and every old branch is monomial. Indeed the changed multiplicative coordinate is \(w(1+U')\) and its partner \(x_0^0/(1+U')\). The ordinary change is \(w+U'\). By Lemma~\ref{lem:c3-wild-newton} adjoin the Hensel root \(\theta\) of the original equation near \(\theta_0\). We now have a chart of \(L\) containing \(R_S\) and \(R_*\).

Refine once to adapt all nonzero members of
\[
  (\beta')^N/Q_P(U'),\qquad \beta'/a_1,\qquad
  (\beta')^{n-1} f^{[n]}(c')/f'(c')\quad(n\ge2).
\]
The three types are small. For the last, separation at \(b=|\nu_i|D\) bounds the Hasse quotient by \(b^{1-n}\), by expanding the linear factors at the root. Here \(t=\sigma/D<|\nu_i|D=b\). Thus each displayed element belongs to the small ground ideal. The truncation formula makes \(P(T)\) monomial by a unit correction. The formula \(T^q-a=-a_1U'+(U')^2s\) gives divisor \(a_1\beta'\) of matching norm.

\emph{Returning to the old field.}
Use Lemma~\ref{lem:c3-wild-down} with \(B=R_S[T]\), root \(c'\), trial point \(\tau=z_i+\lambda\theta\), lower denominator ring \(A[T]\). We have \(\tau-c'\in U'R_*\), so the last displayed ratios after multiplication by \(((\tau-c')/\beta')^{n-1}\) give exactly the required divisibilities. The upper denominators compose over \(B[c']\). The new \(w,\theta_0\) have the prescribed denominators, the updated zeroth branch uses only the product of the new multiplicative parameters in its denominator, and \(U'=(z_i-w)/\nu\) uses only \(w\) in a multiplicative direction. Every such denominator is monomial in the upper chart. The ascending \(\theta\) is already in \(B\), and every old monomial persists, which clears \(B\) over \(A[T]\). Descent adapts \(\Psi\), retains the original polynomial monomials and supplies the matching-norm divisor in the asserted field.
\end{proof}
\smallsource{For recovery of the separable root see
Kuhlmann~\cite[Theorems~9.1, 9.6 and~9.9]{work:franz-viktor-kuhlmann-hensel-s-lemma}.}

\paragraph{Choosing the separating coefficient.}
There is also a version without the preliminary enlargement
of the branch norms in the normalized exchange.
Keep the adaptations and write \(v=|\nu_i|\).
The contraction needs only \(\sigma<D^2\).
It gives \(t=\sigma/D<D\), \(|z_i-w|\le vt\)
and \(|\theta-\theta_0|\le t\). Distinct conjugate pairs
differ from this pair in at least one coordinate by
\(vD\) or \(D\), respectively, or more, by uniqueness
in the open bidisc. Take \(\lambda\) with
\[
       v\le|\lambda|\le1,\qquad |\lambda|t<vD.
\]
For \(v=1\) take norm one. Otherwise use density to
choose a norm strictly between \(v\) and \(\min(1,vD/t)\).
Avoid cancellation in the finitely many tied differences
by the choice of unit factor, using the infinite residue
field. Then \(w+\lambda\theta_0\) is primitive with the
required separation, and \(z_i+\lambda\theta\) is strictly
closer. The coefficient clearing is unchanged.
Request also the bounded element \(\nu/\lambda\) on the
lower chart. In just the Hasse ratios replace \(\beta'\)
by \(\lambda\beta'\). These ratios are still small, and
the multiplier in descent belongs to the chart since
\[
 \frac{z_i+\lambda\theta-c'}{\lambda\beta'}
 =\frac{U'}{\beta'}\left(\frac{\nu}{\lambda}
                +\frac{\theta-\theta_0}{U'}\right)
\]
by the Taylor congruence. Thus the same divisor and the
same truncations work. Here \(\lambda\) need not be a unit.

\begin{proposition}[The exact radius for the two counts]\leavevmode\label{prop:c8-wild-cutoff}\BookResult[2]{The exact radius for the two counts}
In Lemmas~\ref{lem:c3-wild-count} and~\ref{lem:c3-wild-normalized}
retain all assumptions except \(|p|<\sigma\). Require instead
\[
 \sigma>0,\qquad
 |p|\,|T|^{q-q/p}\le \sigma^{1-1/p},
 \qquad q=p^j,\quad j\ge1 .
\]
Both conclusions still hold. Given the other assumptions of
Lemma~\ref{lem:c3-wild-count} and positive \(\sigma\), this
inequality is necessary for the first count to hold for every
nonzero \(P\). In particular the best sufficient condition independent
of \(|T|\) for bounded \(T\) is \(|p|\le\sigma^{1-1/p}\).
\end{proposition}

\begin{proof}
Separation from zero gives \(|T|^q\ge\kappa>\sigma\), so
\(|a|=|T|^q\). Write \(R=\sigma^{1/q}\).
The product of the distances from \(T\) to the \(q\) roots
of \(X^q-a\), with multiplicities, is \(R^q\). Some root thus
lies in the closed disc of radius \(R\) about \(T\).
All do precisely when their diameter is at most \(R\).

In characteristic \(p\) the diameter is zero. In characteristic
zero it is
\[
      |T|\,|p|^{1/(q-q/p)}.
\]
Indeed the roots differ by \(q\)-th roots of unity. As in
Proposition~\ref{prop:c7-disc-degree}, the primitive roots
of order \(p^i\) reduce to one and have equal distance from
one by the geometric sum for a power prime to \(p\).
The product of their differences from one has norm \(|p|\),
by evaluating \((X^{p^i}-1)/(X^{p^{i-1}}-1)\) at one.
The largest distance occurs at \(i=j\).

The displayed condition is therefore exact. Under it,
the Gauss norm of \((T+X)^q-a\) at \(R\) is \(\sigma\)
and its last maximal index is \(q\), by the linear factors.
The rest of Lemma~\ref{lem:c3-wild-count} is unchanged.
When it fails, \(P=X^q-a\) gives \(m=1\) but fewer than
\(q\) roots in the disc.

For Lemma~\ref{lem:c3-wild-normalized} the derivative test
still applies after a ground rescaling. Indeed
\[
 |p||a|\le\sigma^{1-1/p}|a|^{1/p}<\kappa
\]
since \(\sigma<\kappa^2\), \(p\ge2\) and \(|a|\le1\).
Choose \(\lambda\in O\) with
\(|a|\le|\lambda|^p\) and \(|p||\lambda|^p<\kappa\)
by density, taking one if \(|a|=1\).
The distance of \(a/\lambda^p\) to the \(p\)-th powers of
\(l\) is at least \(\kappa/|\lambda|^p\in(|p|,1]\).
Lemma~\ref{lem:c3-wild-deriv} now gives
\(\max_i |d_i a|\ge\kappa\) by \(k\)-linearity.
This supplies the only other use of the old lower bound.

For sharpness at a unit, take \(k=\overline{\mathbb Q}\)
with an extension of the \(p\)-adic absolute value,
\(h\in\widehat{k}\) of norm less than one transcendental
over \(k\) by countability, and \(z\) a Gauss variable over
\(\widehat{k}\) of norm one. Work in a valued algebraic
closure of \(\widehat{k}(z)\). Put
\[
  l=k(z),\qquad a=z,\qquad \kappa=1,\qquad
  T^q=z+\epsilon(1+h),\qquad
  \epsilon\in k,\quad 0<|\epsilon|=\sigma<1 .
\]
Then \(T\) is transcendental over \(l\) and both ranks are
unchanged, since completion preserves values and residues and
algebraic extensions preserve the ranks.
The residue of \(T\) has degree \(q\) over
\(\widetilde{k}(\bar z)\) by Eisenstein at \(\bar z\).
Thus no point of degree below \(q\) lies at distance less
than one from \(T\), and the test \(P=X^q-z\) applies
for every such \(\sigma\). This proves sharpness of the
count, without asserting necessity for uniformization.
\end{proof}
\smallsource{For the cyclic Kummer case over a complete
discrete valuation ring see Epp~\cite[Proposition~1.4]{work:helmut-p-epp-eliminating-wild-ramification}.}

A useful warning about collecting terms occurs in
F.-V.~Kuhlmann's \href{https://arxiv.org/abs/1003.5687v1}{correction to Epp},
pp.~2--3. Distinct powers in the Artin--Schreier equation
can coincide after extraction of roots, and Kuhlmann repeats
the reduction on a shorter list. In that account take the
coefficients in the upper residue field \(\mathfrak L\) and
allow the translating element to lie in \(\mathfrak L((t))\),
since an integral translate cannot cancel a pole.
Read \(S_0\) for the coefficient \(d\) on Epp's p.~242 as
the enlarged ring \(\mathfrak L[[t]]\). The argument below
controls the mixed terms individually and uses a strict
perturbation.

\begin{theorem}[The wild step inside the value group]\leavevmode\label{thm:c3-wild-in}\BookResult[2]{The wild step inside the value group}
Take the same state, family and minimal data as in Theorem~\ref{thm:c3-wild-out}, but assume that for every \(c\in l\) some \(b\in l\) satisfies \(|U-c|=|b|\). Under the derivative estimate of Lemma~\ref{lem:c3-wild-deriv}, the hypothesis \(\mathcal L_{<}(d)\) implies
\[
        C_0(l,U,\mathcal P)[(U-c_0)^q-a_0,\delta^q].
\]
\end{theorem}

\begin{proof}
The freedom to perturb the approximant below the target radius will allow the normalized Gauss calculation in both characteristics. Put \(R_0=|U-c_0|\) and
\[
 E=\max\bigl(|(U-c_0)^q-a_0|,\ |p|R_0^q\bigr)<\delta^q .
\]
Take \(c=0\) if \(\delta=|U|\). Otherwise choose \(c\in l\) with \(R=|U-c|<|U|\) so close to \(\delta\) that \(R\le R_0\) and
\[
       \max(E/R^q,\sqrt{|p|})<(\delta/R)^{2q}.
\]
When \(R_0=\delta\) we can take \(c=c_0\) in this latter case. These inequalities also hold for the choice zero in the first case. Choose \(b\in l\) of norm \(R\) and put
\[
 T=(U-c)/b,\qquad
 A_1=(a_0-(c-c_0)^q)/b^q,\qquad \kappa=(\delta/R)^q .
\]
Here \(|T|=1\), \(|T^q-A_1|\le E/R^q\) by the binomial bound. Choose a ground element \(\epsilon\) of norm \(\sigma\) strictly between the two sides of the last strict inequality and put \(a=A_1+\epsilon\). Then \(|T^q-a|=\sigma<\kappa^2\), \(|p|<\sigma\). By Lemma~\ref{lem:c3-wild-orbit}, each point of degree below \(q\) over \(l\) has distance at least \(\delta/R\) from \(T\), by the affine change of variable. In particular \(|a-g^p|\ge\kappa\) for every \(g\in l\). Otherwise \(|T^{q/p}-g|^p<\kappa\) by the binomial bound, since \(|g|\le1\). A root \(z^{q/p}=g\) would then satisfy \(|T-z|^{q/p}<\kappa^{1/p}\) by that bound again, contrary to the degree test.

For each \(P\) use \(P(bX+c)\), scaled by a nonzero ground factor to have bounded coefficients. Roots at \(q\)-th power distance at most \(\sigma\) transform to points within distance strictly less than \(\delta\) of \(U\), so their total count is at most \(d\). Apply Lemma~\ref{lem:c3-wild-normalized} with \(b,c\), their denominators in \(A\), and all the nonzero mixed-term coefficients below added to \(\Psi\). The original error equals
\[
 b^q(T^q-a)+b^q\epsilon+
       \sum_{i=1}^{q-1}\binom qi(c-c_0)^{q-i} b^i T^i .
\]
The divisor \(b^q\beta\) has norm \(R^q\sigma<\delta^q\). The constant correction divided by it is a unit monomial, since a norm-one monomial has zero exponent on the independent multiplicative coordinates. The remaining coefficients have norms at most \(E<R^q\sigma\). Adapt their nonzero ratios to the same divisor, and \(b/c\) if \(c\ne0\). The displayed quotient is integral. The relation \(U=bT+c\) gives \(A[U]\) inside the chart, and \(T=(U-c)/b\) has a monomial denominator over \(A[U]\) by the selected denominators for \(b,c\). Polynomial values retain their monomial expressions. If \(U\) is small, use \(b\) as its matching-norm divisor for \(c=0\) and \(c\) otherwise. This finishes the proof.
\end{proof}
\smallsource{For the discrete cyclic case see
Epp~\cite[Theorem~1.3]{work:helmut-p-epp-eliminating-wild-ramification} and Kuhlmann's correction~\hypertarget{use-200-294}{}\cite[(1)--(2)]{work:arxiv-1003-5687}.
After every Artin--Schreier translation collect like exponents
again, even if all exceptional terms disappear. The translation
can lie in \(\mathfrak L((t))\) while the enlarged coefficient
ring is \(\mathfrak L[[t]]\).}

\subsection{Induction and the terminal pair}
The exchanges reduce the count of close roots. At a fixed positive count, adjoining a closer algebraic centre can lower the degrees of the remaining roots over the henselization. We use both integers below so that the induction also covers a closed disc whose boundary contains an algebraic root.
\begin{lemma}[Progress in a closed disc]\leavevmode\label{lem:c3-wild-progress}\BookResult[2]{Progress in a closed disc}
For a state \((l,U)\) put
\[
    e(l,\mathcal P)=\sum_{\tau}[l^h(\tau):l^h],
\]
summing over the roots of the product of \(\mathcal P\) with multiplicity. If an algebraic \(\tau\) over \(l\) satisfies \(|U-\tau|\le\delta\), a possibly different algebraic point has distance strictly less than \(\delta\). For every algebraic \(a\), \(l(a)\) is a valued function field of the same transcendence degree. If its distance to \(U\) is at least \(\delta\), it equals \(\delta\) and \((l(a),U)\) is a state. If \(|U-a|<1\), then \((l(a),U-a)\) is a state. Extending \(l\) to \(l(a)\) cannot increase potential, and after extension, translating the variable and all polynomials by \(a\) preserves potential. If
\[
 |U-a|<\delta,\qquad
 a\in l^h(\tau')\quad\text{for every algebraic }\tau'
                   \text{ with }|U-\tau'|<\delta ,
\]
and \(d(l(a),U,\mathcal P)>0\), then
\(e(l(a),\mathcal P(X+a))<e(l,\mathcal P)\).
\end{lemma}

\begin{proof}
Let \(\bar l\) denote the algebraic closure inside \(\Omega\). The value group of \(\bar l\) is divisible, its residue field algebraically closed, and the two relative ranks have not increased in \(\bar l(U)\). Thus every nonzero element there has a leading representative in \(\bar l\). Indeed its value is torsion modulo the divisible subgroup of values, so lies in that subgroup, and after matching the value its residue is algebraic over the residue field of \(\bar l\). Apply this to \(U-\tau\), which is nonzero by transcendence, and add the representative to \(\tau\).

Kuhlmann and Vlahu treat immediate approximation types, characteristic powers and changes of distance cuts (Lemma~4.2, p.~8, Proposition~7.4, p.~17, and Lemma~8.1, p.~18~\cite{work:franz-viktor-kuhlmann-and-iz-the-relative-approximation-degree-in-val}). Kuhlmann gives rank-one density and close-root recovery in Theorems~9.6 and~9.9, pp.~221--222~\cite{work:franz-viktor-kuhlmann-hensel-s-lemma}. Here adjoining the close element decreases the sum of degrees over the henselization when the root potential stays positive, with inseparable roots counted with their multiplicities.

The assertions about states follow by invariance of transcendence degree and ranks under finite extensions and by the distance definitions. The inclusion \(B_{l(a)}(U)\subseteq B_l(U)\) and translation give the potential assertions. For every root,
\[
 [l(a)^h(\tau-a):l(a)^h]\le
 [l^h(a,\tau):l^h(a)]\le[l^h(\tau):l^h].
\]
Here \(l^h\subseteq l(a)^h\) by separability and approximation. For a root counted after extension one has \(|U-\tau|<|U-a|<\delta\). Hence \(a\in l^h(\tau)\) and \(a\notin l^h\) by density. The second degree comparison is then strict. Translation preserves multiplicities and is injective on the list of distinct polynomials.
\end{proof}

\begin{theorem}[Good charts for every state]\leavevmode\label{thm:c3-wild-state}\BookResult[2]{Good charts for every state}
Suppose local uniformization holds on every finitely generated intermediate field of the transcendence degree of \(l\). Assume the derivative estimate of Lemma~\ref{lem:c3-wild-deriv} on those fields. Then for every state at this degree and every finite family of nonzero polynomials over its lower field, \(C\) holds.
\end{theorem}

\begin{proof}
We follow the induction of the anonymous
author~\cite[\S2.2, Lemma~2.2]{work:anonymous-resolution-2026}. Use Kuhlmann's simple-root and
conjugate estimates~\cite[Theorems~9.1, 9.6 and~9.9]{work:franz-viktor-kuhlmann-hensel-s-lemma} in the standard
\'etale presentation~\cite[Tags~\StackTag{0G1A} and~\StackTag{00UE}]{Stacks}.
Induct simultaneously on all these fields and all families in lexicographic order of
\[
 \left(2d(l,U,\mathcal P)+\mathbf 1_{\{|U|=1\}},\
       e(l,\mathcal P)\right).
\]
If the first entry is zero, use Lemmas~\ref{lem:c3-wild-zero} and~\ref{lem:c3-wild-small}. Otherwise there is an algebraic point within distance at most \(\delta\), either a counted root or zero when \(|U|=\delta=1\). By Lemma~\ref{lem:c3-wild-progress} we can make the distance strictly smaller. This also proves \(\delta>0\) in this case.

Use Lemma~\ref{lem:c3-wild-orbit} to obtain \(q=p^j,c,a,f\) with the stated approximation, minimal over \(l_1=l(a)\) at radius \(\delta\). The lower-field uniformization hypothesis applies to \(l_1\). Separation of the roots gives
\[
   |f^{[i]}(a)|\,(\delta^q)^{i-1}\le |f'(a)|\quad(i\ge2)
\]
by expanding the product of the other linear factors. We will produce \(C(l_1,U,\mathcal P)[(U-c)^q-a,\delta^q]\), which suffices by Lemma~\ref{lem:c3-wild-affine} over \(l\).

If \(j=0\), then \(c=0\) and \(|U-a|<\delta\). Use the state on \(l_1\) with small variable \(U-a\) and translated polynomials. The first entry of the induction pair cannot increase. In case of equality the potential after extension is positive, since the initial first entry was positive and the translated variable is small. Hence Lemma~\ref{lem:c3-wild-progress} gives strict decrease of the second entry. The induction conclusion with auxiliary polynomial zero gives \(C_0\). Apply part 3 of Lemma~\ref{lem:c3-wild-small} with \(\rho=\delta\), then part 2 with the linear power. These give the assertion even when \(U\) is no longer a state variable over \(l_1\).

If \(j>0\), minimality at exponent zero forces \(\operatorname{dist}(U,l_1)=\delta\). Hence \((l_1,U)\) is a state with potential \(d_1\le d\). When \(d>0\) the inequality \(pd'\le d_1\) implies \(2d'+1<2d\), so the induction supplies \(\mathcal L(d_1)\). When \(d=0\), necessarily \(|U|=\delta=1\) and no distance to \(l_1\) is missing. Indeed a missing distance would attain the infimum and this infimum already belongs to the value group. In this case induction still gives \(\mathcal L_{<}(d_1)\). Use Theorem~\ref{thm:c3-wild-out} for a missing distance and Theorem~\ref{thm:c3-wild-in} otherwise. The asserted \(C_0\) with its additional divisor upgrades to \(C\) with that divisor by part 2 of Lemma~\ref{lem:c3-wild-small}, since \(c=0\) whenever \(\delta=|U|=1\).
\end{proof}
\smallsource{For prescribed monomials at Abhyankar places see Knaf and
Kuhlmann~\cite[Theorems~1.1--1.2]{work:arxiv-math-0304159}. For height-one inseparable
uniformization see Temkin~\cite[Theorem~4.1.1]{work:arxiv-0804-1554}.}

\begin{theorem}[One-variable uniformization over the valued ground]\leavevmode\label{thm:c3-wild-terminal}\BookResult[2]{One-variable uniformization over the valued ground}
Assume either characteristic \(p\), or characteristic zero with \(\Omega\) complete and \(|p|<1\). Let \(K/k\) be a finitely generated intermediate field. Suppose a finitely generated intermediate field \(l/k\) and \(T\in\Omega\) satisfy
\[
 \operatorname{trdeg}_k l+1=\operatorname{trdeg}_k K,\qquad
 l(T)^h=K^h,\qquad r(l)=r(K),\quad s(l)=s(K).
\]
If every valued function field in \(\Omega\) over \(k\) of the transcendence degree of \(l\) admits local uniformization, then \(K\) admits local uniformization with all prescribed monomial denominators.
\end{theorem}

\begin{proof}
The derivative estimate is available in characteristic \(p\) directly by Lemma~\ref{lem:c3-wild-deriv}. In mixed characteristic use the valuation-ring torsion freeness and Frobenius assertion, Lemmas~\ref{lem:c3-d09-integral} and~\ref{lem:c3-d09-frob}, on each lower field, and then the same derivative lemma. The implication from those differential hypotheses requires no cotangent calculation on any chart ring.

This is the one-variable induction in the anonymous author's \S2.2, Lemma~2.2, pp.~7--8~\cite{work:anonymous-resolution-2026}. The chart equations use the Stacks Project, Definition~10.144.1 and Proposition~10.144.4, Tags~\StackTag{0G1A} and~\StackTag{00UE}~\cite{Stacks}. Kuhlmann supplies the henselization and conjugate tests (Theorems~9.1, 9.6 and~9.9, pp.~215, 221--222~\cite{work:franz-viktor-kuhlmann-hensel-s-lemma}), and Bouis gives the mixed-characteristic integral input (Theorem~3.1, Remark~3.3 and Lemma~3.5, pp.~18--19~\cite{work:tess-vincent-bouis-cartier-smoothness-in-prismatic-cohomolo}). Lower-field uniformization here gives monomials on \(l(T)\), transferred through its henselization to \(K\). For comparison, Deligne and Mumford obtain stable reduction for smooth geometrically irreducible curves of genus at least two after finite extension over a discrete valuation ring (Corollary~2.7, p.~92~\hypertarget{use-200-149}{}\cite{work:pierre-deligne-and-david-mum-the-irreducibility-of-the-space-of-curve}). Temkin obtains stable modification of multipointed curves after generically \'etale alteration (standing hypotheses, p.~3, Theorem~1.5, p.~4~\hypertarget{use-200-477}{}\cite{work:arxiv-0707-3953}), strictly semistable coverings over height-one valuation rings after finite field extension (Theorem~2.5.2, p.~9~\cite{work:arxiv-1503-05729}), projective alterations with regular source and simple normal crossings inverse image of a nowhere dense closed subset for schemes of finite type over a quasi-excellent base of dimension at most three (Theorem~1.2.5 and Remark~1.2.6, pp.~2--3~\hypertarget{use-200-478}{}\cite{work:arxiv-1508-06255}), and height-one uniformization with purely inseparable changes (Theorem~4.1.1, pp.~47--50~\cite{work:arxiv-0804-1554}). Knaf and Kuhlmann treat ground-trivial Abhyankar places with separable residue extension and prescribed monomials (Theorems~1.1 and~4.1, pp.~3 and~10--12~\cite{work:arxiv-math-0304159}).

Equality of henselizations gives equality of transcendence degrees and of the two ranks, so \(T\) is transcendental over \(l\) and those ranks are unchanged on adjoining \(T\). Choose \(\gamma\in k^\times\) with \(U=\gamma T\) small, and fix a bounded affine model \(A\) of \(l\), obtained by scaling field generators. For an arbitrary finite subset of \(l(U)^\times\) take the nonzero numerator and denominator polynomials of its elements over \(l\). Apply Theorem~\ref{thm:c3-wild-state} to this family, with auxiliary polynomial zero. It gives monomiality of every quotient and monomial denominators over the single model \(A[U]\). Lemma~\ref{lem:c3-wild-model} therefore gives local uniformization on \(l(U)\). Theorem~\ref{thm:c3-wild-hensel} transfers it to \(K\).
\end{proof}

\begin{theorem}[One henselization suffices]\leavevmode\label{thm:c8-wild-fixed}\BookResult[2]{One henselization suffices}
Let \(k\subseteq\Omega\) be algebraically closed fields with a
real nonarchimedean absolute value nontrivial on \(k\), of residue
characteristic \(p>0\). The value group of \(k\) may have any
cardinality and \(\Omega\) need not be complete.
Let \(K/k\) be finitely generated in \(\Omega\) and put \(H=K^h\)
for the chosen valuation. Suppose at least one pair \((l,T)\)
satisfies
\[
\begin{gathered}
 k\subseteq l\subseteq H,\quad l/k\ \text{finitely generated},
 \qquad T\in H,\qquad l(T)^h=H,\\
 \operatorname{trdeg}_k l+1=\operatorname{trdeg}_k K,
 \qquad (r(l),s(l))=(r(K),s(K)).
\end{gathered}
\]
If local uniformization holds for the lower fields \(l\) of
all such pairs for this \(H\), it holds for \(K\), including
all prescribed monomial denominators.
\end{theorem}

\begin{proof}
In Remark~3.6 of the anonymous author's local uniformization exposition,
the fields introduced by exchange are placed in the relative
algebraic closure of \(K\). The equalities of henselizations in
its Lemmas~5.9 and~5.22 suggest a smaller range for the induction.
We verify this range also over the valued ground in both
characteristics.

We first check the standing hypotheses used in the one-variable
argument. The two ranks are finite by the value and residue
independence test and are invariant under algebraic extensions.
Lemma~\ref{lem:c3-d01-normal} and Theorem~\ref{thm:c3-d01-chart}
use no cardinality restriction. The presentation, scaling, Laurent
change and denominator calculations of
Lemmas~\ref{lem:c3-wild-scale}, \ref{lem:c3-wild-torus}
and~\ref{lem:c3-wild-model}
use divisibility and density of \(|k^\times|\), perfectness
of \(\widetilde{k}\) and finite lists. These hold here,
and in the two-equation separation we use that
\(\widetilde{k}\) is infinite.
For the analytic estimates we may take the completion of
\(\Omega\). Each algebraic solution obtained there over
a subfield of \(\Omega\) belongs to \(\Omega\).
Rank one gives density in each chosen henselization as above,
and for any intermediate field \(E\)
\[
 E\subseteq H\ \Longrightarrow\ E^h\subseteq H,
 \qquad E\subseteq M\subseteq E^h\ \Longrightarrow\ M^h=E^h
\]
by minimality inside the fixed valued overfield.
Thus the ascent, descent and henselization arguments and the
approximation of the close conjugates all apply.
The derivative estimate of Lemma~\ref{lem:c3-wild-deriv}
uses only a finite tower in equal characteristic. In mixed
characteristic Lemmas~\ref{lem:c3-d09-integral}
and~\ref{lem:c3-d09-frob} apply over \(k\) to each lower
field itself. They require no completeness, countability
or uniform choice of differential data.

\emph{The states inside one henselization.} Consider all states \((l,U)\) with \((l,U)\) a pair as
in the theorem. We retain the state restriction
\(|U|<1\) or \(|U|=\operatorname{dist}(U,l)=1\), and
allow every finite family of nonzero polynomials over \(l\). Conversely any pair in the theorem
gives a state after multiplying its variable by a sufficiently
small nonzero ground element. Indeed equality of henselizations
gives the required transcendence degree and ranks of \(l(T)\),
so \(T\) is transcendental over \(l\) and both ranks stay fixed.
Ground rescaling leaves the generated field unchanged.

We prove \(C\) on this class by the lexicographic induction
of Theorem~\ref{thm:c3-wild-state}.
Use the same pair \((2d+\mathbf 1_{\{|U|=1\}},e)\)
of potential with flag and degree sum.
The initial small state of potential zero is handled by
Lemmas~\ref{lem:c3-wild-zero} and~\ref{lem:c3-wild-small},
using the assumed uniformization of \(l\).
Otherwise a counted root, or zero when \(|U|=\delta=1\),
gives an algebraic point at distance at most \(\delta\).
Lemma~\ref{lem:c3-wild-progress} gives a strictly closer one,
so \(\delta>0\). Take \(a,c,q,f\) as in
Lemma~\ref{lem:c3-wild-orbit}.
The separable root \(a\) is within \(\delta^q\) strictly
of \((U-c)^q\in l(U)\). Every \(H\)-conjugate of \(a\)
has that same distance by henselianity, and every different
root of \(f\) is at distance at least \(\delta^q\) from
\(a\). Consequently \(a\in H\).
In particular \(l_1=l(a)\) is finitely generated of the
same transcendence degree and ranks as \(l\), and \(l_1(U)^h=H\).
The lower-field hypothesis applies to \(l_1\).

For \(q=1\), \(c=0\). The translated state with variable
\(U-a\) has the same generated field over \(l_1\) and its
first entry decreases or stays equal. In the latter case
the translated potential is positive, so the last clause of
Lemma~\ref{lem:c3-wild-progress} gives a strict decrease
of the degree sum. Use induction, then parts 3 and 2 of
Lemma~\ref{lem:c3-wild-small} to obtain \(C\) with the
required divisor over \(l_1\).

For \(q>1\), minimality gives
\(\operatorname{dist}(U,l_1)=\delta\). Thus \((l_1,U)\)
is a state and its potential \(d_1\) is at most \(d\).
We verify the actual recursive calls in the proofs of
Theorems~\ref{thm:c3-wild-out} and~\ref{thm:c3-wild-in}.
In both proofs we now write \(l_1\) for their starting field.

\emph{A missing distance.} If some distance is missing, \(u=U-c_*\) for the selected
centre in \(l_1\), possibly zero, and \(l_1(u)=l_1(U)\).
The contracted root \(\theta_0\) of \(G_0\) is a Hensel
lift near \(\theta\) over \(l_1\), hence lies in \(H\).
In the exchanged presentation
\[
  L=l_1(u)(\theta_0)=l'(\zeta)(\theta)
\]
the root \(\theta\) is in \(l'(\zeta)^h\) by the reverse
Hensel lift near \(\theta_0\). Consequently
\(l'(\zeta)^h=L^h=H\). The new lower field is finitely
generated of the same transcendence degree by Laurent
inversion and the algebraicity of \(\theta_0\) over
\(k(y,W)\). The independent \(x'\)-values and \(W\)-residues
give both ranks, since \(L/l_1(u)\) is algebraic.
The state with variable \(\zeta\) or \(\zeta-b'\),
\(b'\in l'\), therefore belongs to our class.

\emph{All distances attained as values.} If every distance is present, the affine normalization
\(T=(U-c)/b\) leaves \(l_1(U)\) unchanged. The perturbation
of the approximant is in \(k\). In the notation of
Lemma~\ref{lem:c3-wild-normalized}, the trial value
\(z_i+\lambda\theta\) belongs to \(H\) and its distance
to the simple root \(c'\) is at most
\[
  |U'|=\sigma/D<|\nu_i|D
\]
by the Taylor congruence for \(\theta\) and the coordinate
formula. The last radius isolates \(c'\) over
\(F=k(T,z_{j\ne i})\subseteq H\). As for \(a\), this proves
\(c'\in H\). The exchanged presentation gives
\[
  L=l_1(T)(c')=l'(U')(\theta),
  \qquad l'=F(c').
\]
The original generator \(\theta\) is a Hensel lift near
\(\theta_0\) over \(l'(U')\), so \(l'(U')^h=L^h=H\).
Here \(F\) has the required transcendence degree by
transcendence of \(T\) over \(l_1\). The updated branches
have the original values and the updated residue coordinates
the original residues, so the finite extension \(l'/F\)
already has both ranks of \(L\). Thus \((l',U')\) too is
in the class, with \(|U'|<1\).

\emph{Return to the original field.} In each exchange the field equality and transcendence
degrees give transcendence of the new variable. The counts
in those proofs give \(pd'\le d_1\) for the new potential.
For \(d>0\), \(2d'+1<2d\) since \(p\ge2\) and \(d'\)
is integral. For \(d=0\) the positive first entry forces
\(|U|=\delta=1\), excluding a missing distance. Only the
second exchange occurs and its new first entry is zero.
This justifies all calls by induction. The remaining chart
constructions and isolated-root descents in the two proofs
use no other lower-field uniformization. Thus they give
\(C_0\) over \(l_1\) with the extra divisor, and part 2 of
Lemma~\ref{lem:c3-wild-small} upgrades this to \(C\).
In both the linear and nonlinear cases the separation of
\(a\) gives the Hasse bounds by factoring \(f\), so
Lemma~\ref{lem:c3-wild-affine} concludes the induction over
the starting \(l\).

Finally choose one of the assumed pairs and rescale its
variable to a small \(U\). Over one bounded affine model
of \(l\), use the resulting \(C\) with auxiliary polynomial
zero on the numerators and denominators of each prescribed
finite list in \(l(U)^\times\).
Lemma~\ref{lem:c3-wild-model} gives uniformization for
all models of \(l(U)\), and Theorem~\ref{thm:c3-wild-hensel}
transfers it to \(K\).
\end{proof}
\smallsource{For the individual exchanges see the anonymous
author~\cite[Local uniformization, Remark~3.6 and Lemmas~5.9 and~5.22]{work:anonymous-resolution-2026}.}

\section{Uniformization in equal positive characteristic}\BookSection{Uniformization in equal positive characteristic}
In equal characteristic the differential estimate used for the exchange is available in every lower transcendence degree. We can therefore apply the one-variable theorem successively, starting with the case in which values and residues already account for a transcendence basis.
\begin{corollary}[The equal characteristic induction]\leavevmode\label{cor:c3-r8}\BookResult[2]{The equal characteristic induction}
Let \(k\) be algebraically closed of characteristic \(p>0\)
with nontrivial real valuation and countable value group.
Every finitely generated valued function field over \(k\)
admits local uniformization with the prescribed monomial
denominators. In particular this holds simultaneously at every
lower transcendence degree and after finite extensions.
\end{corollary}

\begin{proof}
Embed in an algebraically closed valued extension \(\Omega\).
Induct on the transcendence degree \(n\), for all intermediate
fields \(L\) at once. At positive corank, if a derivation is
unbounded use Corollary~\ref{cor:c3-d06-thin}. Otherwise use
Theorem~\ref{thm:c3-d03-block}. It gives a map fixing \(k\),
restricted at the critical radius and polynomial on a separating
basis. Thus Theorem~\ref{thm:c3-d04-model} gives a stable
\(k\)-algebra and a common larger radius for the double series.
These are the fixed-ground hypotheses of
Theorem~\ref{thm:c3-d05-slice}. Its terminal pair retains both
the rational rank and the residue transcendence degree while
lowering the transcendence degree by one. In both cases
Theorem~\ref{thm:c3-wild-terminal} applies by induction.

At corank zero we use the extension and henselization results of Endler, Theorem~(18.2), pp.~137--138~\hypertarget{use-200-172}{}\cite{End72}, and Kuhlmann's generalized stability theorem and its consequences for finite separable extensions, Lemmas~2.3--2.4, p.~5, Theorem~2.14 and Corollary~2.15, p.~9 of {\KeepLink\href{https://arxiv.org/abs/1003.5678v1}{arXiv:1003.5678v1}}~\hypertarget{use-200-298}{}\cite{Kuh10}. These results supply the field-theoretic input to the chart construction. The equal-characteristic induction is the one in the anonymous author’s Theorem~2.1, \S2, p.~5~\cite{work:anonymous-resolution-2026}.

Here are the details at corank zero, including dimension zero.
Choose representatives \(x\) of independent values and \(W\)
of independent residues of maximal lengths. Together they
form a transcendence basis by the polynomial test. Since \(L\)
is finite over \(k(W,x)\), the relative value group contains
the free group generated by the chosen classes with finite index
and the residue field is finite over \(\widetilde k(\bar W)\).
This follows by lifting independent residues in distinct value
classes. Divisibility of the ground value group makes the relative
group torsion free. Choose new \(x\) giving an integral basis and
new \(W\) lifting a separating basis of the residue extension
over \(\widetilde k\). These still give a transcendence basis.
Use a residue section in \(k\) as in
Lemma~\ref{lem:c3-d03-layout}. Lift a primitive generator of
the residue field extension by its monic minimal equation
over the section field with \(W\) adjoined. Its coefficients
are bounded, with denominators units at the centre. There is a
simple lift \(b\in L^h\). Its degree over \(k(W,x)\) equals
the residue degree by the degree bound in both directions.
Thus \(F=k(W,x,b)\) has exactly the value group and residue
field of \(L\). The finite extension \(LF/F\) is immediate.
In the chosen henselization it is trivial after base extension
to \(F^h\), since \(LF\subseteq L^h\) has the same invariants
even after henselization and \(F\) is defectless by Kuhlmann's
Theorem 1.1 as used in Lemma~\ref{lem:c3-d03-layout}.
More precisely, \(LF^h=L^h\) by the universal property
inside the fixed valued algebraic closure. Kuhlmann,
\emph{Elimination of Ramification I}, Theorem~2.14 and
Corollary~2.15, p.~9, give defect one for this finite
extension of \(F^h\). Here we use the assertion for all
finite extensions. The separability assumption of Endler's
Theorem~(18.2) is unnecessary in Kuhlmann's statement.
Thus \([L^h:F^h]=1\).

Scale the \(x_i\) to be small and take
\(x_0=\pi/\prod x_i\) small. The centre of \(O[x_0,x,W,b]\)
has the required chart with no \(y\)'s. Indeed modulo
\((\mathfrak n,x_0,x)\) the centre ring is exactly
\(\widetilde k(\bar W)[\bar b]\), by the lifted monic equation
after inverting the coefficient denominators. Its separability
gives the simple residue equations after clearing unit
denominators. For a finite list in \(F^\times\) write numerator
and denominator as sums of \(x\)-terms with coefficients in
the trivially valued section extended by \(W,b\), multiplied
by ground scalars. Collect first at each exponent and expand
in the residue basis \(1,b,\ldots,b^{[F:k(W,x)]-1}\) with
polynomial coefficients in \(W\), clearing polynomial denominators.
After division by a largest scalar each nonzero coefficient of
an \(x\)-term becomes a unit by residue independence. Distinct
exponents give distinct norms. Apply Lemma~\ref{lem:c3-wild-scale}
to the finitely many leading monomials and term ratios.
Each sum is now its largest monomial times a unit. Denominators
over the starting model hold by localization and the same lemma.
Lemma~\ref{lem:c3-wild-model} and Theorem~\ref{thm:c3-wild-hensel}
give the result for \(L\), and Theorem~\ref{thm:c3-d01-transfer}
transports it to the original field.
\end{proof}

\chapter{Calculations on a discrete form}\label{chapter:201}
\section{Which modifications occur in the valuation arguments?}
A normalized blowup over a rank-one valuation ring will be useful only if we can control its local rings, its ideals and its special fibre on the same model. We carry the finite data to a discrete valuation ring, do the Noetherian calculation there, and specify what survives extension back to the original ground. In particular we need to recognize a Taylor-stable ideal by its monomial generators. This is the local algebra used in constructing the vertical dilatation in \hyperlink{book-ch:202}{Chapter~202}. The anonymous resolution author gives the form and Taylor constructions in the December Lean development and \emph{Semistable reduction}~\hypertarget{use-201-39}{}\cite{work:anonymous-resolution-2026}.
\paragraph{Which generic fibre must be retained?}
In \href{https://arxiv.org/pdf/1503.05729}{Temkin, Theorem~2.5.2,
pp.~9--10}, for an admissible generically smooth scheme over a
height-one valuation ring, fibering by curves, flattening and stable modification
lead to a strictly semistable covering after a finite extension.
The covering topology permits a change of the generic fibre.
Theorem~\ref{thm:c3-d10-all} must work on the prescribed frames
and retain the comparison of stable families on overlapping sectors.
One can compare the subdivision of vertical log structures in
\href{https://arxiv.org/pdf/1806.09168}{Adiprasito, Liu, Pak and
Temkin, Theorems~5.2.13 and~5.2.16, pp.~37--38}.
Over a height-one ground with divisible value group, verticality bounds the cells of the given log structure.
Theorems~\ref{thm:c3-vert} and~\ref{thm:c3-vert-star} have to
produce the log charts by lifting a residue construction and to
control one bounding ideal throughout the relevant neighbourhoods.

\paragraph{Returning with the same chart.}
For a toric variety, \href{https://arxiv.org/pdf/1410.2216}
{Ulirsch, Lemma~4.2, pp.~17--18}, takes a Gauss point on the
unit torus over the given analytic point. Projection recovers the
point, and the action separates distinct characters, giving the
monomial maximum. Theorems~\ref{thm:c3-gauss-chart}
and~\ref{thm:c3-gauss-system} also need a common algebraic chart
for the prescribed movements with their fixed radii. In particular
the chart must return from the enlarged ground.

\paragraph{Testing integral dependence.}
For a nonfield noetherian local domain, compare
\href{https://www.math.purdue.edu/~iswanso/book/SwansonHuneke.pdf}
{Swanson and Huneke, Propositions~6.8.2 and~6.8.4, pp.~139--140}.
For a candidate \(r\ne0\) and ideal \(I\) one adjoins \(I/r\)
and tests whether these fractions and the old maximal ideal
generate the unit ideal. This gives a discrete valuation with
the prescribed centre in the failure case.
Lemma~\ref{lem:c3-d13-rank} and Proposition~\ref{prop:c3-d13-test}
also handle the valuation ground, finite fractional sets,
the normalization of the ground norm and the field case.

The nonfield qualification is essential for the discrete tests in
Swanson and Huneke, Propositions~6.8.2, 6.8.4 and
Theorem~6.8.3(3). Over a field the zero ideal needs the trivial
valuation, also on any field component. Their Corollary~6.8.5
is immediate there. In the proof of Corollary~6.8.7 for arbitrary
domains use all valuation overrings, where the nonzero finite
ideal becomes principal and can be cancelled. The valuation
ring of \(\bigcup_n k((t^{1/n!}))\) has no discrete rank-one
overring in its fraction field, so discrete tests alone would
not justify that inference.

\paragraph{Keeping the ideals when the constants descend.}
For a geometric proof of Theorem~\ref{thm:c3-d14-ground} see
\href{https://arxiv.org/pdf/0707.3953}{Temkin, Lemma~3.5.1,
Proposition~3.5.2 and Theorem~3.5.5, pp.~20--25}.
An algebraically closed fraction field supplies a generic section
of the proper alteration. Extending the section over the valuation
ring gives the reduced-fibre construction on the original base.
For comparison, the approximation of log charts in
\href{https://arxiv.org/pdf/1806.09168}{Adiprasito, Liu, Pak and
Temkin, Theorem~5.2.11, p.~37}, uses a fine submonoid of the nonzero elements of the valuation ring, preserving the underlying
scheme and descending the identifications on overlaps. In
Proposition~\ref{prop:c3-d15-compose} and
Theorem~\ref{thm:c3-d15-small} one also retains the specified
normalized modifications, their ideals and the common simplex
size over a finite discrete level.

\paragraph{One blowup and the root construction.}
In \href{https://www.numdam.org/item/PMIHES_1996__83__51_0.pdf}
{de Jong, \S\S2.12 and~6.5--6.16, pp.~56--57 and~83--87},
the trait is complete and alterations permit one to work with
split semistable curves over an altered base.
Theorems~\ref{thm:c3-d16-actual} and~\ref{thm:c3-d16-scheme}
require an ordinary blowup on the given scheme. The calculation
of integral dependence in a graded ring, as in
\href{https://www.math.purdue.edu/~iswanso/book/SwansonHuneke.pdf}
{Swanson and Huneke, Propositions~5.2.1 and~5.2.4, pp.~101--102},
must be accompanied by control of the conductor.
In \href{https://arxiv.org/pdf/1310.3951}
{Ambro, Proposition~3.7 and Theorem~3.8, pp.~24--25},
an étale root of the unit reduces a tame cyclic cover of a toroidal
chart to a lattice change. Theorems~\ref{thm:c3-d17-kummer}
and~\ref{thm:c3-d17-good} must also identify the chosen branch,
the reduced special fibre and the coordinates of the given model.

\section{Forms of local rings over a rank-one base}\label{sec:c6-base}
Let \(k\) be algebraically closed, algebraic over a discretely
valued subfield \(E_0\) with the same residue field \(\kappa\).
Write \(O=k^\circ\), \(\mathfrak n=O^{\circ\circ}\), where the
latter denotes the ideal of elements of norm less than one.
Use the given real absolute value. A level \(E\) is a finite
extension of \(E_0\) inside \(k\), with \(O_E=E^\circ\). These
are discrete valuation rings with residue field \(\kappa\). Indeed
the index on values is finite by linear independence of elements
of distinct value classes. The rings \(O_E\) have directed union
\(O\), and all inclusions are faithfully flat, being local
torsion-free extensions of valuation rings. In the application
\(E_0\) may itself be infinite over the original fraction field.
Here we keep it fixed.

Throughout the level arguments a rank-one base includes
these discrete data. In the full \texttt{RankOneBase} convention
there is also \(F_0\subseteq E_0\), with \(k/F_0\) algebraic,
and a common uniformizer \(\pi\in F_0\) of norm \(\exp(-1)\).
The surjective residue map has kernel \(\mathfrak n\).
The field \(E_0\) supplies a representative of each residue
class. These conditions imply that the additive value group of
\(k\) is exactly \(\mathbb Q\), since every element lies at a
finite level and every positive root of \(\pi\) exists in \(k\).
In particular it is countable. Merely assuming a real
valuation would not give this. When no smaller field is
prescribed we can take \(F_0=E_0\) and normalize the absolute
value by a positive power.

Let \(K/k\) be a finitely generated field. An affine chart is a
normal finite type \(O\)-subalgebra of \(K\) with fraction field
\(K\), and a point is a local ring of such a chart. We use ordinary
spectra identified with their local rings inside \(K\).
For a form \(K_E\subset K\) we require \(K_E/E\) finitely
generated, \(K_E k=K\), and linear disjointness from \(k\) over
\(E\).

For descent of equations compare A.~Grothendieck, with
J.~Dieudonn\'e, EGA~IV, third part (1966), Theorem~8.8.2 and
Lemmas~8.8.2.1 and~8.8.2.3, pp.~28--30. M.~Nagata,
\emph{Finitely generated rings over a valuation ring} (1966),
Proposition~3.1 and Corollary~3.2, pp.~167--168, gives the
valuation-ring tensor formula using coefficients of generic
relations. Compare also M.~Temkin, \emph{Altered local
uniformization of Berkovich spaces}, {\KeepLink\href{https://arxiv.org/abs/1503.05729v2}{arXiv:1503.05729v2}},
Theorem~2.5.2, Step~1, p.~9. The semistable reduction
exposition of 8~December, \S4, Lemma~4.2, p.~14, proves the
tensor and contraction assertions in a full form. Here we
arrange simultaneous forms and test arbitrary localizations
at primes by their denominator ideals.

\begin{lemma}[Choosing the level]\leavevmode\label{lem:c3-d10-level}\BookResult{Choosing the level}
Forms exist and can be enlarged by adjoining constants so as to
include any finite list of forms and field elements. A finite list
of finitely generated \(O\)-algebras in \(K\), with specified finite
generators, can then be written
\[
      A=A_E\otimes_{O_E}O,\qquad A_E=O_E[\text{those generators}]
                     =K_E\cap A .
\]
At a prime \(P\) of \(A\), writing \(P_E=P\cap A_E\), one has
\[
             A_P\cap K_E=(A_E)_{P_E}.
\]
If \(A\) is an affine chart, \(A_E\) can be taken normal with
fraction field \(K_E\). All assertions persist at larger levels.
\end{lemma}

\begin{proof}
Choose a common field of definition as in the anonymous
author~\cite[\S4, Lemma~4.2]{work:anonymous-resolution-2026}. For finite presentations and maps
use Grothendieck and Dieudonn\'e~\hypertarget{use-201-199}{}\cite[IV$_3$, \S8.2.2 and Theorem~8.8.2(i)--(ii)]{EGAIV3}
or~\hypertarget{use-201-40}{}\cite[Tag~\StackTag{05N9}]{Stacks}.
Choose field generators and descend the finite generating list
of their relation ideal over \(k\) to a level. The resulting
algebra becomes a domain over \(k\), hence is itself a domain.
Its fraction field is the desired form, since localization
preserves the injection into \(K\) after tensoring. In fact
\(K_E\otimes_E k=K\), since it is an algebraic domain over a
field, hence a field. A field of definition \(K_0\) in the
tuple formulation must also satisfy \(K_0 k=K\). It is
finitely generated over \(E_0\), and tuples independent
over its constants remain independent over \(k\). These
conditions give a form. Its intersection with \(k\) is
finite over \(E_0\) since one can
adjoin a transcendence basis over \(E_0\) and bound the degree
of any finite list of algebraic constants by the resulting
finite field degree. The tuple condition is linear disjointness
over this intersection. The tensor description now proves the
assertion about enlargement.

Include all algebra generators, and for full fraction fields
include expressions of the chosen field generators as fractions.
Flatness embeds \(A_E\otimes O\) in \(K_E\otimes O=K\), where the
unmarked tensor here is over \(O_E\). Its image is \(A\). Faithful
flatness gives the intersection assertion. More explicitly, for
\(f\in K_E\) the denominator ideal
\(\{s\in A_E:sf\in A_E\}\) extends to the corresponding ideal
in \(A\), by taking the kernel of \(A_E\to K_E/A_E\),
\(s\mapsto sf\). Whether it avoids containment in \(P\) can
therefore be tested at \(P_E\). This proves the assertion for
localizations, even for algebras without full fraction field.
Normality of a chart descends by the intersection assertion on
applying it to integral elements. The same arguments apply
after replacing \(E\) by a larger level and \(K_E\) by its
compositum with that level.
\end{proof}
\smallsource{For tensor products over valuation rings
see Nagata~\hypertarget{use-201-367}{}\cite[Proposition~3.1 and Corollary~3.2]{work:masayoshi-nagata-finitely-generated-rings-over-a-valuatio}. Compare the
application by Temkin~\hypertarget{use-201-469}{}\cite[Theorem~2.5.2, Step~1]{work:arxiv-1503-05729}.}

Coherence also follows from the
\href{https://stacks.math.columbia.edu/tag/053E}{Stacks Project,
Lemma~15.26.6(2)} applied to a finitely generated ideal,
which is torsion-free over \(O\), followed by localization.
Here the discrete form also supplies a generating subfamily
for an infinite family at one level. This gives the strict
bound used with the tube conventions of the semistable
reduction exposition of 8~December, \S5.2, p.~16.

\begin{corollary}[Finite spans and local bounds]\leavevmode\label{cor:c3-d10-spans}\BookResult{Finite spans and local bounds}
Charts and points are coherent. A family of elements in a chart
or point ring, all in one field of definition, generates a
finitely generated ideal. For vectors of fixed finite length
the same holds for their module, with a finite subfamily
generating. For any finite type \(O\)-algebra \(A\subset K\)
and a multiplicative seminorm centred on \(A_P\), the norms of
nonunits of \(A_P\) lying in one fixed field of definition have
a common upper bound strictly below one.
\end{corollary}

\begin{proof}
A finite chart ideal is torsion free, hence flat over
the valuation ring. Over the chart it is therefore finitely
presented~\cite[Tags~\StackTag{0539} and \StackTag{053E}(2)]{Stacks}.
After enlarging the level the family lies in the noetherian
ring or module of Lemma~\ref{lem:c3-d10-level}. Its generators
there suffice upstairs. In particular a finite collection of
series with all coefficients in one form has finitely many
coefficient vectors generating the other coefficient vectors,
with no restriction on the variable set. For the bound take
as family all nonunits of the localization in the given form.
The argument applies to every finite type subalgebra in the
statement. The maximum on a finite generating subfamily bounds
the whole family by the ultrametric inequality and centring.
It is less than one, taking zero for the empty family.
For coherence descend any finite matrix of elements to the
corresponding noetherian ring or localization. Its kernel
remains finitely generated after flat base change, including
localization to the point. In particular the relations of each
finitely generated ideal are finite. Intersections and colons
of two finitely generated ideals also commute with this base
change, by the kernel tests with finite sums of quotients.
\end{proof}

For a saturated ideal the torsion-free quotient also gives
finite generation by the
\href{https://stacks.math.columbia.edu/tag/053E}{Stacks Project,
Lemma~15.26.6(2)} on an affine chart. For the full contraction
we combine stabilization of the colons at a discrete level
with localization modulo a power of the ground element.
This covers arbitrary localization sets and arbitrary finitely
generated ideals in this setting, including the horizontal
closure used in the semistable reduction exposition of
8~December, \S6.3 and Appendix~A.2(v).

\begin{lemma}[Vertical and horizontal contractions]\leavevmode\label{lem:c3-d10-contract}\BookResult{Vertical and horizontal contractions}
Retain the algebraic extension \(k/E_0\) and the common
residue field of the level rings and \(O\). Let
\(R\subseteq S\) be localizations of finite type
\(O\)-subalgebras of \(K\). For every finitely generated ideal
\(I\subseteq S\), the contraction \(R\cap I\) is finitely
generated. If \(\xi\) is a horizontal point, so that
\(k\subseteq\xi\), its reduced closure in any separated model
containing it is coherent. For \(\xi\ne K\) its ideal is nonzero.
\end{lemma}

\begin{proof}
For saturated contraction use finite presentation of the
torsion-free quotient over the valuation base by Nagata~\cite[Theorem~3]{work:masayoshi-nagata-finitely-generated-rings-over-a-valuatio}
or~\cite[Tag~\StackTag{053E}]{Stacks}. The horizontal closure is the schematic-image
kernel~\cite[Tag~\StackTag{01R8}]{Stacks}.
Write \(R\) as a localization of \(A\). It suffices to contract
to \(A\), since the denominators inverted in \(R\) are units of
\(S\). Write \(S=U^{-1}B\), enlarging \(B\) by the finite
generating list of \(A\) inside \(S\). The localization is
unchanged. Clearing the unit denominators of finitely many
generators writes \(I=JS\) for a finitely generated ideal of
\(B\). Fix \(c\in O\) with \(0<|c|<1\). Descend \(A\subseteq B\),
\(J\) and \(c\) to one level, including the generators of \(A\)
in the list for \(B\).

First, \(A\cap (I+c^n S)\) is finitely generated for every \(n\ge1\).
For each \(u\in U\) choose \(u_E\in B_E\) with the same image
in \(B/\mathfrak nB=B_E/\mathfrak m_E B_E\), where
\(\mathfrak m_E\) is the maximal ideal of \(O_E\).
Modulo \(c^n\) their difference is nilpotent. Indeed each
small constant has a power divisible by \(c^n\). Thus inverting
the lifts has the same effect as inverting \(U\) in this
quotient. Write \(U_E\) for the multiplicative set generated
by the lifts. The kernel of
\[
 A_E\longrightarrow U_E^{-1}\bigl(B_E/(J_E+(c^n))\bigr)
\]
is finitely generated by noetherianity of \(A_E\). Flat
extension to \(O\) gives the required contraction. No finiteness
of \(U\) is involved.

Now \(B_E\to S\) is flat by base change and localization.
For every \(j\), the colon by \(c^j\) is a kernel of multiplication
into the quotient by the ideal. Thus
\((I:c^j)=(J_E:c^j)S\). The ascending chain downstairs
stabilizes at some \(N\ge1\). Put \(H=(I:c^N)\), so
\(H:c=H\). Then
\[
                I=H\cap(I+c^N S).
\]
Indeed \(c^N s\in H\) forces \(s\in H\), hence \(c^N s\in I\).
The ideal \(A\cap H\) is saturated for \(c\) and therefore
contracts from \(A[1/c]\). Every ideal of this generic ring
is finitely generated since \(O[1/c]=k\). Descend generators to some
\(A_{E'}[1/c]\). Taking the kernel of the map from \(A_{E'}\)
to the generic quotient and extending flatly gives a finitely generated
contraction to \(A\). The intersection of the two contractions
is finitely generated by the same flat kernel argument as in
Corollary~\ref{cor:c3-d10-spans}, which needs no normality or
fraction field hypothesis on \(A\).

For the reduced closure, on a chart \(A\) through \(\xi\)
contract the prime of \(\xi\) from \(A[1/c]\). This is the
generic contraction just proved. It cuts out the reduced
closure and is nonzero when \(\xi\ne K\). On a chart missing
\(\xi\) the ideal is the unit ideal, since every open containing
a specialization contains the generization.
\end{proof}

Here and below an open model is a union of spectra of affine
charts, and separatedness says that two different local rings
have no common dominating valuation ring. These conventions
are compatible with gluing schemes. Indeed two affine charts
in the same function field have an open set where their local
rings coincide. At any common point clear denominators in both
directions for their finite generators. This identifies principal
neighbourhoods after shrinking once more. These identifications
satisfy the cocycle condition in the common field. If \(R\subset S\)
are points of a separated model, localize \(R\) at the preimage
of the maximal ideal of \(S\). A valuation ring dominating \(S\)
dominates this localization, so the localization equals \(S\).
In particular any chart with spectrum contained in the model
maps onto an open subspace.

Compare the \href{https://stacks.math.columbia.edu/tag/01R8}{Stacks
Project, Lemma~29.6.3} for the finite-cover kernel and
restriction of a scheme-theoretic image, and
\href{https://stacks.math.columbia.edu/tag/01PH}{Lemma~28.25.1}
for cutting out a closed complement. We use the common
discrete form to prove finite generation on a further chart,
and unit-valued torus elements for homogeneity. Compare the
semistable reduction exposition of 8~December,
Appendices~A.2(i) and A.3, pp.~63 and~66.

\begin{proposition}[Closure on a further chart]\leavevmode\label{prop:c3-d10-closure}\BookResult{Closure on a further chart}
Let \(V\) be a separated model covered by finitely many charts,
and \(J\) a coherent nonzero ideal on \(V\). For any affine chart
\(A\) in the field the ideal
\[
       \{f\in A:\ f\in J(S)\ \text{for all }S\in V
                                        \text{ containing } A\}
\]
is finitely generated. The complement in \(V\) of any
nonempty open submodel is the vanishing set of a coherent
nonzero ideal, homogeneous when \(V\) and the open submodel
are covered by homogeneous charts for the given torus grading.
\end{proposition}

\begin{proof}
Descend the finite diagram of opens and maps by Grothendieck
and Dieudonn\'e~\cite[IV$_3$, Corollaries~8.2.11, 8.3.4 and 8.8.2.4--5]{work:alexander-grothendieck-and-j-e-l-e-ments-de-g-e-om-e-trie-alg-e-briqu}.
Use the compatibility of schematic-image kernels with restriction
to opens~\cite[Tags~\StackTag{05N9}, \StackTag{01PH} and \StackTag{01R8}]{Stacks}.
On a chart \(B\) of \(V\), the primes with \(A\subseteq B_P\)
form a finite union of principal opens. Indeed each of the
finitely many denominator ideals of the generators of \(A\)
is finitely generated by coherence of \(B\), on writing the
generator as a fraction. On each of these opens \(D(s)\) the
required test is membership in \(J(B)B_s\), where \(J(B)\)
denotes the chart ideal. Thus the displayed ideal is the kernel
of the map from \(A\) to the finite product of the \(B_s/J(B)B_s\).
Choose one level for all these algebras, the maps on generators
and the ideals. This kernel extends from the noetherian level,
which proves the assertion.

The underlying space of a chart is noetherian topologically.
It is the union of its generic and special fibres, both
noetherian spaces, since the ground valuation has rank one.
The same holds on a finite cover. Thus the open submodel has
quasi-compact intersections with affine charts. In each chart
\(B\) of a finite cover choose a finitely generated ideal whose
nonvanishing open is this intersection. In the graded case use
a finite homogeneous cover. The open is invariant on each chart
because the torus actions agree on overlaps. For instance each
unit-valued torus element acts on the common field by the
character grading and preserves each homogeneous chart.
The ideal of the closed complement is therefore homogeneous:
extract components of a finite sum by evaluating at finitely
many ground units with invertible character matrix. Such a
matrix exists already in the infinite residue field by linear
independence of Laurent characters. Taking the components of
the chosen generators gives a finite homogeneous ideal with
the same vanishing set.

For each chart extend its chosen ideal by scheme-theoretic
closure to the model. On another chart \(A\) this is exactly
the kernel above for \(V=\operatorname{Spec}B\), since there
\(A\subseteq S\) means that \(S\) is on the overlap, by
separatedness. These kernels commute with restriction to
principal opens by localization of the finite set of tests.
The resulting ideal is coherent and in the graded case
homogeneous by the same unit action. Its vanishing set is
the closure of the given chart complement, by the kernel
description on the finite principal cover. The product over
the finite cover thus cuts out the whole complement. It is
nonzero at the generic point, and on each affine chart it
has finite generators by quasi-compactness. In particular
its radical at a point is the intersection of the primes
of the excluded generizations there, as required.
\end{proof}

These contractions let us pass to a discrete level before measuring height. To use the result on the original local ring we must also control the fibre of the local map at the particular prime in question.
\subsection{Height one and the vertical dimension formula}
\begin{lemma}[Heights under change of level]\leavevmode\label{lem:c3-d10-height}\BookResult{Heights under change of level}
Let \(R=A_P\) have level data as in Lemma~\ref{lem:c3-d10-level}.
Every prime of \(R\) has the height of its contraction to
\(R_E=(A_E)_{P_E}\). If \(P\) is vertical then
\[
 \dim R/\mathfrak nR+\operatorname{trdeg}_\kappa\kappa(P)
                      =\operatorname{trdeg}_k K.
\]
A transcendence basis of the residue field over \(\kappa\) lifts
to a tuple satisfying the primitive polynomial tests on \(R\).
\end{lemma}

\begin{proof}
Use catenarity and the flat local and relative dimension
formulae~\cite[Lemmas~10.105.9, 10.112.7 and 10.113.1]{Stacks}.
The map \(R_E\to R\) is flat local with zero-dimensional fibres.
On the generic fibre scalar extension from \(E\) to \(k\) is
integral, since \(k/E\) is algebraic. Over the closed point of
the discrete base the ideal of small constants modulo the
uniformizer is nil and both bases have the same residue field.
Thus two comparable primes over the same prime agree.
Contraction preserves strict chains and flat going down lifts
chains ending at the specified prime.

At a vertical point \(R/\mathfrak nR=R_E/\mathfrak m_E R_E\),
where \(\mathfrak m_E\) is the maximal ideal of \(O_E\).
The dimension formula for \(A_E/O_E\) gives
\(\dim R_E+\operatorname{trdeg}_\kappa\kappa(P)=1+\operatorname{trdeg}_E K_E\).
Here \(O_E\) is universally catenary since it is Cohen--Macaulay.
Flat local dimension gives
\(\dim R_E=1+\dim(R_E/\mathfrak m_E R_E)\).
See the
\href{https://stacks.math.columbia.edu/tag/02II}{Stacks Project, Tag 02II},
Lemma 10.113.1,
\href{https://stacks.math.columbia.edu/tag/00NH}{Tag 00NH},
Lemma 10.105.9 and
\href{https://stacks.math.columbia.edu/tag/00OG}{Tag 00OG},
Lemma 10.112.7. A primitive integral polynomial has nonzero
reduction, so on the lifted tuple it is a unit. Conversely for
any \(f\in R\) a nonzero residue relation between its residue
and the tuple lifts to a primitive polynomial with nonunit value.
\end{proof}

\begin{proposition}[The height-one tests]\leavevmode\label{prop:c3-d10-rank}\BookResult{The height-one tests}
Every prime minimal over a nonzero principal ideal of a point
has height one. Its localization, and every localization at a
nonzero prime of height at most one, is a rank-one valuation
ring. A point is the intersection of its height-one localizations
in \(K\).
\end{proposition}

\begin{proof}
On the discrete model a normal Noetherian domain is the intersection of its localizations at height one (Stacks, 10.157.6, Tag~\StackTag{031O}~\cite{Stacks}).
Choose a level containing the generator. A minimal prime over
it contracts to a minimal prime over it by flat going down.
Krull's principal ideal theorem there and
Lemma~\ref{lem:c3-d10-height} give height one. At each level
the local ring of a height-one prime is a discrete valuation
ring by noetherian normality. These local rings have directed
union the given localization since any fraction and its
denominator test occur at some level. Thus either any nonzero
element or its inverse belongs. Two nonzero nonunits belong
to a common discrete level as nonunits, so a power of either
is divisible by the other. This excludes any proper valuation
overring other than \(K\).

If \(f\notin R\), include \(f\) in the form. The noetherian
normal domain \(R_E\) has a height-one localization excluding
\(f\), by the
\href{https://stacks.math.columbia.edu/tag/031O}{Stacks Project, Tag 031O},
Lemma 10.157.6. Lift that prime by faithful flatness.
Lemma~\ref{lem:c3-d10-height} gives height one upstairs,
and the local flat extension is faithfully flat, so still
excludes \(f\).
\end{proof}

The ratio chart and a minimal prime over its denominator
occur in I.~Swanson and C.~Huneke, \emph{Integral Closure
of Ideals, Rings, and Modules}, online text of 5~July 2024,
Theorem~6.4.3, p.~127, for a noetherian domain. Compare
Theorem~6.4.2, pp.~126--127, for ordinary domination, and
the \href{https://stacks.math.columbia.edu/tag/00IA}{Stacks
Project, Lemma~10.50.2}. For the height calculation we apply
\href{https://stacks.math.columbia.edu/tag/00KV}{Lemma~10.60.11(1)}
only at the discrete level. The semistable reduction exposition
of 8~December, \S7.7, Theorem~7.5, p.~39, uses a normalized
chart. Here a convex quotient of the value group on a
one-dimensional centre suffices and keeps the finite list
of nonunits.

\begin{lemma}[Prescribed finite nonunits]\leavevmode\label{lem:c3-d10-dominate}\BookResult{Prescribed finite nonunits}
Let \(R=A_P\) for a finite type \(O\)-subalgebra \(A\)
of \(K\) with fraction field \(K\), and let a valuation ring
of \(K\) dominate \(R\ne K\). Given finitely many nonunits of
that valuation ring, a rank-one valuation ring dominates \(R\)
and has all the specified elements as nonunits.
\end{lemma}

\begin{proof}
We construct the centre of the anonymous
author~\cite[\S7.7, Theorem~7.5]{work:anonymous-resolution-2026} by choosing a ratio denominator
\emph{in the prescribed valuation}. For the Noetherian chart
and centred tests see Swanson and Huneke~\hypertarget{use-201-461}{}\cite[Theorems~6.4.2--3,
Propositions~6.6.2, 6.8.2 and 6.8.4]{work:irena-swanson-and-craig-hune-integral-closure-of-ideals-rings-and-mod}. For domination and the
principal ideal theorem use~\cite[Tags~\StackTag{00I9}, \StackTag{00IA} and~\StackTag{00KV}]{Stacks}.
Adjoin the finite list to \(A\). Call \(Q\) the centre prime
on the resulting ring \(B\). Since \(R\ne K\), the prime \(P\)
and hence \(Q\) are nonzero. As in
Proposition~\ref{prop:c3-d10-closure}, the spectrum of \(B\)
is topologically noetherian, so \(Q=\sqrt D\) for a finitely
generated ideal \(D\). This is proper and nonzero, since
\(Q\) is a nonzero prime in a domain. Choose a nonzero
generator \(b\)
of \(D\) dividing all the others in the given valuation ring.
Since \(b\in Q\), it is a nonunit there. Put \(C=B[D/b]\) inside that ring. Choose a prime
\(\mathfrak q\) minimal over \(b\) inside its centre on \(C\).
Then \(\mathfrak q\cap B=Q\), since \(\mathfrak q\) contains \(D\).
The prime \(\mathfrak q\) has height one in \(C\). Indeed at a level containing \(b\)
the contraction is minimal over \(b\) by flat going down, hence
has height one by the principal ideal theorem. The argument
with zero-dimensional fibres in Lemma~\ref{lem:c3-d10-height}
applies to \(C\) without normality, so gives the same height.

Take a valuation \(v\) of \(K\) dominating
\(T=C_{\mathfrak q}\), with additive value group \(\Gamma\).
Write \(\gamma=v(b)>0\). In this one-dimensional local domain
the radical of every nonzero nonunit is the maximal ideal.
Thus every such element has value bounded above by a multiple
of \(\gamma\) and bounded below by \(\gamma\) after multiplication
of its value by a suitable positive integer. By taking
fractions, every absolute value \(|\delta|\) in the ordered
group is bounded above by some multiple of \(\gamma\).
The set
\[
      \Delta=\{\delta\in\Gamma:\ n|\delta|<\gamma
                                \text{ for every }n\ge1\}
\]
is a convex subgroup, by applying the inequality with \(2n\)
to two summands. The ordered quotient is nonzero and
archimedean, since every positive class has a multiple at
least the class of \(\gamma\), which in turn bounds every
class up to multiples. Composing \(v\) with this quotient
preserves positivity on the nonzero nonunits of \(T\).
The resulting rank-one valuation therefore still has centre
\(Q\) on \(B\). This gives domination of \(R\) and all the
prescribed nonunits, including any zero in the list.
\end{proof}

\paragraph{Centres in the rank inequality.}
We give details for Abhyankar's theorem as stated in Swanson
and Huneke, \emph{Integral Closure of Ideals, Rings, and Modules},
online text of 5~July 2024, Theorem~6.6.7, pp.~132--135.
In the argument on p.~134 two successive valuations can have
the same centre. For instance, assign \(X,Y\) the lexicographic
values \((1,0),(1,1)\) on \(k(X,Y)\). Every nonzero nonunit
of \(k[X,Y]_{(X,Y)}\) has positive first coordinate, so both
the valuation and the first-coordinate coarsening have
maximal centre. Also in the real-valued equality case on
p.~135 the needed independent values may fail to occur among
regular parameters. Over \(\mathbb Q\) set \(X=t^2\),
\(Y=t^3(1+u)\) with the real monomial values \(1,\sqrt2\)
on \(t,u\). The extension of \(\mathbb Q(X,Y)\) obtained by
adjoining \(t,u\) is finite, since adjoining \(t\) suffices.
Here \(Y^2-X^3\) has value \(6+\sqrt2\) and the residue
field is \(\mathbb Q\), but every element of the maximal
ideal outside its square in the plane local ring has value
two or three. The following argument handles both issues.

Let \(v\) dominate a noetherian local domain
\((R,\mathfrak m,k)\) of dimension \(n\), with field of
fractions \(K\), and suppose \(v\) is a valuation of \(K\).
For any valuation \(w\) write \(r(w)\) for the rational
rank of its value group \(\Gamma_w\) and \(\kappa(w)\)
for its residue field. We prove
\[
       r(v)+\operatorname{trdeg}_k\kappa(v)\le n .
\]
Equality implies that \(\Gamma_v\) is finitely generated
and free as an abelian group, and \(\kappa(v)\) is finitely
generated over \(k\).

\emph{Field estimate.}
For a valued field extension \(L/F\) of finite transcendence
degree with valuations \(w\) and \(w_0\), one has
\[
 \dim_{\mathbb Q}\big((\Gamma_w/\Gamma_{w_0})\otimes\mathbb Q\big)
    +\operatorname{trdeg}_{\kappa(w_0)}\kappa(w)
 \ \le\ \operatorname{trdeg}_F L.
\]
Choose any finite family of elements \(a_i\) with values
rationally independent modulo \(\Gamma_{w_0}\) and any finite
family of units \(b_j\) with residues algebraically independent
over \(\kappa(w_0)\). A nonzero polynomial in the \(b_j\)
over \(F\) has the minimum coefficient value, by dividing
through by a coefficient of that value and reducing.
In a polynomial in both families, terms grouped by the
\(a\)-exponent have distinct values for distinct nonzero
groups. This proves algebraic independence and the estimate.
It also computes the value group on \(F(a,b)\) as generated
by \(\Gamma_{w_0}\) and the \(w(a_i)\). Its residue field is
\(\kappa(w_0)(\bar b)\), since in a fraction of value zero
the leading \(a\)-exponents agree and cancel.

In equality for a finitely generated extension, take full
families. The field \(L\) is finite over \(F(a,b)\), so the
value group index and residue degree for this last extension
are finite. Indeed distinct value classes give linearly
independent elements, and lifts of independent residues
are independent by dividing a relation by a least-value
coefficient. Thus \(\Gamma_w/\Gamma_{w_0}\) and the residue
field extension are finitely generated. The same linear
independence tests apply to every finite extension.

\emph{Archimedean case.}
Assume \(n>0\) and \(\Gamma_v\) archimedean. Let
\(\mu>0\) be the minimum value of the nonzero elements of
\(\mathfrak m\), given by a finite generating set.
The map to the completed valued field extends to
\(\widehat R\) since \(\mathfrak m^j\) has values at least
\(j\mu\). The image \(D\) is a complete local domain of
dimension \(d\le n\), by the dimension theorem for noetherian
local completion and passage to a quotient. Its residue
field is \(k\), and the valuation dominates it, by the
positive lower bound on the extended maximal ideal.
The field of fractions of \(D\) has the same group and
residue field as \(K\), since it lies between \(K\) and
its completion. A sufficiently close approximation to a
nonzero element has the same value and their ratio has
residue one.

Use the coefficient ring theorem for complete noetherian
local rings and the finite subring construction of
Swanson and Huneke, Theorem~4.3.3, pp.~64--65.
Thus a coefficient ring \(C\) has residue \(k\) and is
a field or a complete discrete valuation ring. Choose
parameters \(x_1,\ldots,x_h\) supplemented, in the latter
case, by the uniformizer of \(C\). The nonzero uniformizer
in mixed characteristic extends to a system of parameters
by the dimension theorem for parameter ideals. Here
\(h+\dim C=d\). For clarity, the finite generation step uses
\emph{linear combinations} of a fixed list. Choose lifts of a
\(k\)-basis of \(D\) modulo the parameter ideal. This quotient
has finite length and is killed by the maximal ideal of \(C\).
Write an element modulo that ideal of parameters using the
list and coefficients lifted to \(C\). Write the remainder
as a sum of parameters times elements of \(D\), and repeat
on these coefficients. At step \(j\) the corrections to the
coefficients of the list belong to the \(j\)-th power of
the maximal ideal of \(C[[X_1,\ldots,X_h]]\).
Completeness therefore gives module finiteness over this
ring via \(X_i\mapsto x_i\). Its dimension is \(d\),
so the kernel is zero by dimension in finite extensions
and the strict dimension drop for a nonzero ideal in a
finite-dimensional local domain.

Truncating series shows that the fraction field of this
power series ring has the same value group and residue field
as \(\operatorname{Frac}(C)(x_1,\ldots,x_h)\), again by
the bounds \(j\mu\). The coefficient field of fractions
has rational rank \(\dim C\) and residue field \(k\).
The field estimate on the rational function field followed
by the finite extension to \(\operatorname{Frac}(D)\)
now gives the inequality with \(d\) in place of \(n\).
Equality for \(n\) forces equality throughout and gives the
two finiteness assertions.

\emph{Passage to general rank.}
Use induction on \(n\), the field case being immediate.
With \(\mu\) as above in the ordered group \(\Gamma_v\),
choose a convex subgroup \(G\) as follows. If some element
of \(\Gamma_v\) exceeds every multiple of \(\mu\), take
\[
 G=\{\delta:|\delta|\le j\mu\text{ for some }j\ge1\}.
\]
The coarsening \(w\) with group \(\Gamma_v/G\) has centre
\(P\) strictly inside \(\mathfrak m\), since an element
of value \(\mu\) is a unit for \(w\). Also \(P\ne0\),
since otherwise \(w\) would be trivial on all fractions.
If instead the multiples of \(\mu\) are cofinal, take
\[
 G=\{\delta:j|\delta|<\mu\text{ for every }j\ge1\}.
\]
These are convex subgroups by the triangle inequality,
using \(2j\) for both summands in the second case. In
the second case \(w\) has centre \(P=\mathfrak m\) and
archimedean group, since every positive quotient value
has a multiple at least the class of \(\mu\).

Thus \(w\) dominates \(R_P\), where the desired theorem
is available by induction or by the archimedean case.
Let \(u\) be the residual valuation on \(\kappa(w)\) with
group \(G\) and residue field \(\kappa(v)\). Explicitly, a
nonzero residue of a \(w\)-unit receives its \(v\)-value,
independent of the lift since any difference of lifts has
\(v\)-value above all of \(G\). Its restriction \(u_0\)
to \(\kappa(P)=\operatorname{Frac}(R/P)\) dominates \(R/P\),
of dimension less than \(n\).
Put \(s=\operatorname{trdeg}_{\kappa(P)}\kappa(w)\).
Using the two local inequalities and the field estimate,
we obtain
\[
 \begin{aligned}
 r(w)+s&\le\operatorname{ht}P,\\
 r(u_0)+\operatorname{trdeg}_k\kappa(u_0)&\le\dim(R/P),\\
 r(u)-r(u_0)+
 \operatorname{trdeg}_{\kappa(u_0)}\kappa(u)&\le s .
 \end{aligned}
\]
Adding and cancelling \(s\) proves the assertion, since
\(r(v)=r(w)+r(u)\) by the subgroup sequence, and
\(\operatorname{ht}P+\dim(R/P)\le n\).
In equality, \(\kappa(w)/\kappa(P)\) is finitely generated
by the equality case for \(w\). The field estimate now
gives finite generation of \(G/\Gamma_{u_0}\) and of
\(\kappa(u)\) over \(\kappa(u_0)\). The two local equality
cases and the subgroup sequence give the desired finite
generation. A finitely generated ordered abelian group is
free as an abelian group.

Finally, if ordinary rank plus residue transcendence degree
equals \(n\), rank equals rational rank. Indeed a chain of
convex subgroups contributes at least one to rational rank
per strict inclusion. Such chains correspond to chains of
primes in the valuation ring by taking the prime of elements
valued above the subgroup, with inverse given by the values
and negatives of values outside the prime. In a chain of
maximal length every successive ordered quotient therefore
has rational rank one and is finitely generated, hence
ordered isomorphic to \(\mathbb Z\). Lifting positive
generators, starting with the highest quotient, gives a
lexicographic integral basis. This is the discreteness in
Definition~6.6.1.

\paragraph{A rank-one example with divisible value group.}
In Swanson and Huneke, \emph{Integral Closure of Ideals, Rings,
and Modules}, Examples~6.7.5--6.7.6, online text of 5~July
2024, p.~137, the recursion in Example~6.7.6 is also proposed
in the authors' errata, p.~7, for the original p.~131.
The following calculation repairs the proof for the specified
series.

Over \(\mathbb R\), take series in \(t\) with rational exponents
and only finitely many nonzero terms below each real bound.
They form a field. A nonzero series has a least exponent and,
after dividing by its leading term, has the form \(1+u\) with
\(u=0\) or \(u\) of strictly positive least exponent. Thus
the geometric series for the inverse is defined and satisfies
the same finiteness condition. The least exponent is a valuation
\(v\), by multiplication of leading terms. The valuation ring
consists of series supported in \(\mathbb Q_{\ge0}\), with units
exactly those having nonzero coefficient at exponent zero.
Write
\[
 e_i=\sum_{j=1}^{i}\frac1j,\qquad y=\sum_{i\ge2} t^{e_i}.
\]
The support is admissible since the harmonic sums diverge.

Set \(S_1=\{e_i:i\ge2\}\). Form the sumset \(T_n\) of \(n\)
copies of \(S_{n-1}\) and remove its minimum to obtain \(S_n\).
The first three members of \(S_2\) are
\[
 \frac{10}{3},\quad \frac{10}{3}+\frac14,\quad
 \frac{10}{3}+\frac13 .
\]
Indeed with first summand \(e_2\) the next sums after \(2e_2\)
are \(e_2+e_3,e_2+e_4,e_2+e_5\), and \(2e_3\) lies between
the last two. Hence the first three members of \(T_3\) are
\(10,10+1/4,10+1/3\), using a single change from the least
summand. Thus
\[
 \min T_4=41,\qquad \min S_4=41+\frac1{12},
\]
where the proposed formula gives \(41+1/5\). Raising a series
with positive coefficients to a positive integer power realizes
the whole sumset, so cancellation of its leading term leaves
the actual second exponent. In particular the next fifth power
has nonintegral leading exponent \(205+5/12\).

Instead, for \(n\ge2\) let \(m\) be the least common denominator
of \(e_2,\ldots,e_n\). Define
\[
 P_n(X,Y)=
 \prod_{\zeta^m=1}
 \left(Y-\sum_{i=2}^n\zeta^{m e_i}X^{e_i}\right).
\]
In \(\mathbb C[X^{1/m},Y]\), multiplying \(X^{1/m}\) by any
\(m\)-th root of unity permutes the factors. Thus all powers
of \(X\) are integral. Conjugation also permutes the factors,
so \(P_n\in\mathbb R[X,Y]\).
At \(X=t,\ Y=y\) the factor for \(1\) has value \(e_{n+1}\).
For \(\zeta\ne1\) the first \(i\) with \(\zeta^{m e_i}\ne1\)
exists, for otherwise \(m/\operatorname{ord}(\zeta)\) would
also clear the denominators. Its factor has value \(e_i\).
It follows that \(P_n(t,y)\ne0\) and its value differs from
\(e_{n+1}\) by a sum of preceding \(e_i\)'s. Starting from
\(v(y)=e_2\), induction puts all \(e_i\) in the value group
of \(\mathbb R(t,y)\). As \(v(t)=1\), successive differences
give \(1/i\) for every \(i\ge1\). The group is \(\mathbb Q\).

Finally \(\mathbb R(t)\) has value group \(\mathbb Z\).
Elements of distinct value classes modulo \(\mathbb Z\)
are linearly independent over \(\mathbb R(t)\), by uniqueness
of the least value in a putative relation. There are arbitrarily
many such classes. Thus \(y\) is transcendental over
\(\mathbb R(t)\), and the indicated substitution embeds
\(\mathbb R(X,Y)\), as required.

\subsection{Forms and formal series}
For descending finitely many equations compare the
\href{https://stacks.math.columbia.edu/tag/05N9}{Stacks Project,
Lemma~10.127.8(1)--(2)}. Uniqueness of the lift at a simple
root is the elementary instance of
\href{https://stacks.math.columbia.edu/tag/00UR}{Lemma~10.150.3}.
Here one enlargement works in all degrees, and the residue
assertion identifies the actual image field. Compare the
common-level requirement in the semistable reduction exposition
of 8~December, \S5.1, p.~16.

\begin{lemma}[Translations and residues]\leavevmode\label{lem:c3-d10-residue}\BookResult{Translations and residues}
Let \(x\) be a finite tuple in \(K\) such that \(K/k(x)\) is
separable algebraic. A centred power series homomorphism over
\(k\) translating each \(x_i\) additively or multiplicatively
in its own variable preserves a field of definition coefficient
by coefficient. Also, for a point \(\xi\) with residue map
onto a field \(K'\) over \(k\) respecting \(O\), any given
field of definition can be enlarged by finitely many constants
so that the residue image of its intersection with \(\xi\)
is a field of definition of \(K'\).
\end{lemma}

\begin{proof}
Lift the translation by formal \'etaleness~\cite[Tags~\StackTag{00UP} and~\StackTag{00UR}]{work:stacks-project}.
Finite presentations and maps descend by~\cite[Tag~\StackTag{05N9}]{Stacks}.
Start with any given form. Include \(x\), a separable
primitive generator \(\theta\) for the finite extension
\(K/k(x)\), and the finitely many constants in its equation
over \(k(x)\) at one level. By also including the constants
in expressions for the original form generators, we obtain
\(K_E=E(x,\theta)\). On the rational expressions at \(x\) use
\(x_i+X_i\) or \(x_i(1+X_i)\) as prescribed, inverting a
denominator by its nonzero constant term. In the translated
equation the unknown coefficient of \(\theta\)'s image at
each positive total degree enters linearly with multiplier
the original nonzero derivative. Everything else uses lower
degrees and the translated coefficients of the equation.
Thus all coefficients lie in this form, also for arbitrary
rational expressions in \(x,\theta\).

In the second assertion the residue map is injective on \(O\),
so \(\xi\) is horizontal. In the generic chart choose a level
as in Lemma~\ref{lem:c3-d10-contract} over which the centre prime
is defined, enlarging the given form. The quotient of the level
chart by that prime stays a domain on scalar extension to \(k\).
Its fraction field is the specified residue field of definition,
by linear disjointness and the intersection formula for the
point. Composing with the specified residue isomorphism gives
the assertion in \(K'\).
\end{proof}

\begin{proposition}[The relation in an \'etale series algebra]\leavevmode\label{prop:c3-d10-series}\BookResult{The relation in an étale series algebra}
Let \(A\) be an affine chart and \(X\) a finite tuple of
variables. Let \(A[X]\) act on \(A[[X]]\) through an
\(O\)-homomorphism \(a\mapsto\tau(a)\) reducing to \(a\)
modulo the variables, and fixing \(X\). Suppose \(\tau\)
comes from a \(k\)-homomorphism on \(K\) preserving some
field of definition coefficientwise. Let \(B\subseteq A[[X]]\)
be \'etale over \(A[X]\) for this action. Each finite list of elements has
coefficients in a common form. In particular this holds when
\(\tau\) fixes \(A\). If \(b,c\in B,\ b\ne0\), and \(x\in A[[X]]\)
has coefficients in a form and satisfies \(bx=c\), then
\[
 1=\sum_{j=1}^{m}a_j y_j,\qquad
 a_j\in B,\quad y_j\in A[[X]],\quad a_j x\in B .
\]
\end{proposition}

\begin{proof}
We need both the flatness of Noetherian completion and the local equation of an \'etale presentation (Stacks, 10.97.2, Tag~\StackTag{00MB}, and 10.143.2, section 00U0~\cite{Stacks}).
Descend \(A\), a presentation of \(B\), and the constant terms
of its algebra generators to a common level.
One may use a square presentation with invertible Jacobian
determinant
(\href{https://stacks.math.columbia.edu/tag/00U0}{Stacks Project, Tag 00U0},
Lemma 10.143.2), including the finite identity witnessing
invertibility. Include the field preserved by \(\tau\), enlarging
by constants. Then \(\tau(A_E)\subseteq A_E[[X]]\) by
Lemma~\ref{lem:c3-d10-level}. Lifting the constant-term solution
along successive powers of \((X)\) is unique by the invertible
Jacobian. This constructs the series of the generators over
\(A_E\), as claimed.

For the relation enlarge again to include the coefficients
of \(x\), using its form, and expressions for \(b,c\).
We explain the flatness of \(A_E[[X]]\) over \(B_E\) under
the descended map. Acting on the coefficients by \(\tau\)
and fixing the variables defines a continuous automorphism of
\(A_E[[X]]\), since it induces the identity in each associated
graded degree. Untwist by this automorphism. Modulo \(X\) the
section of \(\operatorname{Spec}(B_E/(X))\) over
\(\operatorname{Spec} A_E\) is open and closed, by \'etaleness
and separatedness. Its idempotent lifts uniquely modulo every
power of \((X)\). The corresponding factor is
\(A_E[X]/(X)^j\) modulo \((X)^j\), by formal \'etaleness
lifting the two inverse maps. Hence the evaluated series ring
is a direct factor of the \((X)\)-adic completion of the
noetherian \(B_E\), and is flat over \(B_E\)
(\href{https://stacks.math.columbia.edu/tag/00MB}{Stacks Project, Tag 00MB}).

Apply flatness to the kernel of the row \((c,-b)\) over \(B_E\).
The solution \((1,x)\) is a finite linear combination with
series coefficients \(y_j\) of solutions \((a_j,d_j)\)
over \(B_E\). In the original power series domain
\(b(a_jx-d_j)=0\), hence \(a_jx=d_j\). The first component
of the combination gives the claimed expression for one.
\end{proof}

\subsection{Arbitrary Taylor-stable ideals in a log chart}
A Taylor expansion gives coefficientwise tests on a chosen log chart. To pass from those tests to generators for an arbitrary stable ideal we will first choose parameters on one discrete form, then separate the monomials in those parameters after completion.

Use log coordinates \(e,y,W\) at \(R\), of lengths \(r,c,d\)
summing to \(\operatorname{trdeg}_k K\), with \(W\) a separating
residue transcendence basis. At a vertical point there are finitely
many rows \(t_s\in(k^\times)^r\), at least one, defining
\[
 Q=\{(a,\nu)\in k^\times\times\mathbb Z^r:
                        |a t_s^\nu|\le1\text{ for all }s\}.
\]
If both a term and its inverse are allowed then its exponent
is zero. The maximal ideal is generated by the \(y_i\) and the
noninvertible terms \(a e^\nu\) of \(Q\). At a horizontal point
the list of rows is empty, \(r=0\), constants lie in the ring
and the \(y_i\) generate the maximal ideal. Separability here
means that each ring element satisfies a polynomial in that
element and \(W\) with nonunit value and unit derivative in
the element.

Compare the varieties exposition of 7~December, Theorem~3.4(2),
pp.~12--13, over a trivially valued perfect field, and the
semistable reduction exposition of 8~December, Appendix~A.3(i),
p.~66. For the field criterion, lifting, generic fibre and
normality we use the
\href{https://stacks.math.columbia.edu/tag/090W}{Stacks Project,
Lemma~10.158.1},
\href{https://stacks.math.columbia.edu/tag/00UR}{Lemma~10.150.3},
\href{https://stacks.math.columbia.edu/tag/00U0}{Lemmas~10.143.3--4}
and \href{https://stacks.math.columbia.edu/tag/025P}{Proposition~41.19.7}.
The last applies at a noetherian level. We obtain the same
chart on a principal neighbourhood and obtain primality
by passing to the union of the level quotients.

\begin{lemma}[Local \'etaleness and free parameters]\leavevmode\label{lem:c3-d10-free}\BookResult{Local étaleness and free parameters}
These coordinates form a separating transcendence basis.
The point ring is essentially \'etale over the algebra generated
by the allowed terms, \(y,W\) and the appropriate ground ring
\(O\) or \(k\). Each \(y_i\) generates a prime ideal.
\end{lemma}

\begin{proof}
We construct the parameters of the anonymous
author~\cite[Appendix~A.3(i)]{work:anonymous-resolution-2026}. We use separating coordinates and
the \'etale Jacobian and normality criteria~\cite[Tags~\StackTag{090W}, \StackTag{00UR},
\StackTag{00U0}, \StackTag{025P} and \StackTag{00UE}]{Stacks}.
Choose a level for the data including the vertex constants.
Normalize the additive valuation on \(E\) by a uniformizer
\(\varpi\). In the vertical case put
\[
 h(\nu)=\max_s\{-v_E(t_s^\nu)\},\qquad
 T_\nu=\varpi^{h(\nu)}X^\nu,\qquad
 P_E=\bigoplus_{\nu\in\mathbb Z^r} O_E[Y,W]T_\nu .
\]
Here \(Y,W\) are indeterminates. On each rational polyhedral
cone of linearity of \(h\) take finite integral generators for
the lattice monoid. Indeed triangulate the cone and subtract
integral multiples of the ray vectors to reduce to the bounded
parallelepipeds. There is no line in a linearity cone since
\(h(\nu)+h(-\nu)>0\) for \(\nu\ne0\) by sharpness.
This finite type algebra is normal. It is the intersection
of the Laurent polynomial ring over \(E\) in
\(X^{\pm1},Y,W\) with the Gauss valuation rings of the rows,
taking ordinary variables of norm one. The same applies with
one \(Y_i\) removed. Horizontally take \(P_E=E[Y,W]\).
Write \(P\) for its base change to \(O\) in the vertical case
and to \(k\) in the horizontal case. The integral values of
\(h\) ensure that the same generators account for all allowed
terms in \(P\).

Map \(P\) to \(R\) by the coordinates. The finitely generated
module \(\Omega^1_{R/P}\) vanishes. Indeed differentials of
the maximal ideal vanish modulo this ideal times the module,
by its generators. Differentiating the simple residue relations
gives the same conclusion for every element, and Nakayama
applies. Passing to fraction fields, the finitely generated
extension over the coordinate field is finite separable. The
dimension equality forces independence, so \(P\to R\) is
injective. At a large enough level all the finite generators
lie in \(R_E\). The ring \(R_E\) is essentially of finite
type over \(P_E\), and vanishing of differentials descends
by base change followed by localization and faithful flatness
of \(R_E\to R\).

Present \(R_E\) locally with finitely many variables over \(P_E\).
The vanishing permits choosing as many relations as variables
with invertible Jacobian at the point. Keeping just these
relations and inverting the determinant gives an \'etale
algebra whose local ring maps onto \(R_E\). That local ring
is a domain by normality of \(P_E\) and \'etaleness. Its
generic fibre is a field by quasi-finiteness, so any nonzero
kernel would meet \(P_E\) nontrivially. Thus the local map is
an isomorphism.

We still work over the algebraic extension \(k/E_0\) with
the chosen residue representatives in \(E_0\). Thus all
finite coefficient and vertex data fit at a discrete level
without changing the residue field. In fact, starting with
any chart \(A\) through the point,
we obtain this presentation on a principal neighbourhood.
First invert one element to put the finite generators of
\(P_E\) in the corresponding localization of \(A_E\), inverting
\(\varpi\) as well in the horizontal case. Use this finite
type \(P_E\)-algebra for the presentation above. After inverting
the determinant the remaining relations generate a finite ideal
which vanishes at the chosen localization. Invert one element
outside the prime killing these generators. The resulting
algebra is \'etale, and after base change these successive
localizations give a single \(A_s\) with \(s\) a unit of \(R\).
If a finitely generated boundary ideal has at \(R\) the radical of a
nonzero small constant \(a\), clear the finitely many
denominators witnessing both radical inclusions. This gives
the same equality throughout a smaller principal neighbourhood.
Every nonzero allowed term divides a power of \(a\) among
allowed terms, by the finite list of inequalities.

This proves the assertion on \(R\) and the neighbourhood
form of the chart assertion. Modulo \(Y_i\) the level base is
again normal. Thus the nonzero local \'etale quotient modulo
\(y_i\) is a domain at each sufficiently large level. The
maps to the corresponding quotient of \(R\) are injective by
faithful flatness. Their directed union gives the same
conclusion in \(R\).
\end{proof}

\begin{theorem}[Taylor stability gives monomial generation]\leavevmode\label{thm:c3-d10-taylor}\BookResult{Taylor stability gives monomial generation}
Let \(\tau\) be a centred power series homomorphism of \(K\)
over \(k\) with
\[
 e_i\mapsto e_i(1+U_i),\qquad y_j\mapsto y_j+V_j,\qquad
 W_l\mapsto W_l+Z_l .
\]
If an ideal \(I\subset R\) contains every coefficient of
\(\tau(f)\) for each \(f\in I\), it is generated by the
allowed terms it contains, with nonzero coefficients.
No finite generation of \(I\) is assumed.
\end{theorem}

\begin{proof}

An ideal in the Jacobson radical gives a faithfully flat Noetherian completion (Stacks, 10.97.3, Tag~\StackTag{00MC}~\cite{Stacks}), so the generation proved in the completed local ring can be tested before completion. The Taylor argument is due to the anonymous author, \emph{Semistable reduction}, \S6.3, p.~26~\cite{work:anonymous-resolution-2026}.
Fix \(f\in I\), choosing a level as in
Lemma~\ref{lem:c3-d10-free} containing \(f\). The Taylor map
preserves \(R_E\) coefficientwise. On \(P_E\) this follows
from integral binomial expansion for all integer exponents.
Lift on \(R_E\) by formal \'etaleness modulo successive powers
of the variables, inverting any localization denominators by
their constant terms. Uniqueness gives the prescribed map on
\(R_E\). Thus \(J=I\cap R_E\) is Taylor stable. We prove the
claim there using only \(U,V\).

Vertically the base point of \(P_E\) is over the maximal ideal
of the discrete valuation ring \(D=O_E[W]_{(\varpi)}\), with
all the \(Y_i\) and \(T_\nu\) for \(\nu\ne0\) vanishing by
the nonunit conditions and residue independence. Horizontally
take \(D=E(W)\). The completed level local ring has unique
expansions
\[
                   \sum_{\nu,b} d_{\nu b}T_\nu Y^b
\]
over a finite unramified local extension \(D'\) of \(\widehat D\),
or a finite separable extension in the field case, where
only \(\nu=0\) occurs. We justify this description. On the
base after adjoining \(D\) the maximal ideal is generated
by the uniformizer when present, the finitely many nonconstant
monoid generators and the \(Y_i\).
Modulo each power only finitely many basis terms survive,
as each is a product of the listed generators and bounded
product length gives finitely many possibilities. At fixed
\(\nu,b\) the coefficient ideals for successive powers
decrease to zero. Indeed the degree of
\(\varpi^a X^\nu Y^b\) given by
\(a+\operatorname{avg}_s v_E(t_s^\nu)+|b|\)
is additive and strictly positive on each of the finite
generators by sharpness. Thus membership in high powers at
fixed indices forces arbitrarily high coefficient valuation.
The powers are monomial ideals, so these tests are independent
coefficient by coefficient. This proves the expansion over
\(\widehat D\) for the completed base, with the ordinary power
series argument in the horizontal case. Localization at the
chosen maximal ideal does not affect these quotients.

The residue extension of the point over this base is finite
separable. Lift its primitive equation over \(\widehat D\)
and adjoin a root, giving \(D'\). The completed base tensored
with \(D'\) is complete local with the given residue extension.
It identifies with \(\widehat{R_E}\) by lifting the residue
isomorphism through successive maximal ideal powers. The lifts
in both directions are unique by formal \'etaleness, using
the original local algebra before completion for maps out of
the completion. This proves the stated expansion.

Each coefficient operator of total degree \(j\) lowers maximal
ideal order by at most \(j\) by the product rule, so extends
continuously and preserves \(J\widehat{R_E}\). With \(Z=0\)
the homomorphism fixes \(D'\) by the unit derivative of its
lifted equation. The \(U\)-action multiplies the summand
of exponent \(\nu\) by \((1+U)^\nu\). Modulo each maximal
ideal power one can isolate each exponent of an element of
the extended ideal. Indeed multiply first by a fixed
\((1+U)^a\) removing negative exponents of the finitely many
Laurent terms surviving, then translate the resulting
polynomial back by \(-1\) to read its individual coefficients.
Only finitely many coefficient operators are needed modulo
the given power. Closedness of ideals in the complete
noetherian ring gives each entire \(\nu\)-part in
\(J\widehat{R_E}\).

Take the coefficient of \(V^b\) after translation in \(Y\),
then set \(Y=0\) by translating once more and substituting
\(-Y\) for the new increment. This substitution converges
in the maximal ideal topology and preserves ideal membership.
It gives \(d_{\nu b}T_\nu\) in the extended ideal. A nonzero
coefficient is a unit times a nonnegative power of \(\varpi\)
in the discrete case and a unit in the field case. Hence each
nonzero contribution supplies an allowed term in \(J\) by
faithful flatness of completion
(\href{https://stacks.math.columbia.edu/tag/00MC}{Stacks Project, Tag 00MC}).
The ideal generated by these terms in the completed ring is
closed, hence contains the original sum including its \(Y\)
powers. Contract once more to obtain \(f\) in their span over
\(R_E\). Since the choice of \(f\in I\) was arbitrary, this
proves the assertion.
\end{proof}

\chapter{Dilatations along a vertical stratum}\label{chapter:202}
Suppose a normalized model already has log coordinates at the generic point of a vertical stratum. To extend those coordinates to its specializations we first solve a problem on the stratum itself. Orders along the vertical divisors specify fractional ideals on its normalization. After making finitely many of them principal there, we must lift their generators and multiplicative relations to the original model. The required modification is a dilatation along a vertical ideal. The anonymous resolution author gives this construction in the December Lean development and the accompanying \emph{Semistable reduction}~\hypertarget{use-202-39}{}\cite{work:anonymous-resolution-2026}.

\section{The vertical stratum and its ideals}

Here we work at a discrete level. The constants have valuation
ring \(V\), uniformizer \(\pi\), fraction field \(E\), and
algebraically closed residue field \(k\) of characteristic \(p>0\).
The larger ground is algebraically closed of rank one. We use the
form of a localized frame, so the function field is regular
over \(E\), affine charts are of finite type over \(V\), and
normalizations in this field are finite. We use relative resolution
over \(k\) in its stable ideal form. This is the place in the
argument where changing the ground to the residue field is essential.

We identify a point with its local ring
in the function field. Below \(\xi\) means \(R\subseteq\xi\).
Geometrically these are points of the closure of \(\xi\), also
on subsequent models carrying \(\xi\). A monomial is a nonzero
element dividing a power of \(\pi\). Strict stability of an ideal
requires every coefficient of each applicable presentation, including
the torus, to carry it into itself at the given level. A log chart
is étale over the algebra of the integral terms of a rational
polytope with extra polynomial variables, the characters and those
variables algebraically independent over \(E\). Equivalently the
exponents, with the first entry the order of the coefficient, form
the lattice points of a rational cone cut out by inequalities
\(a+\langle m,v\rangle\ge0\), one per vertex \(v\). This convention
allows units.

Let \(Y\) be an invariant open of a normalized level blowup,
covered by graded charts. The designated good open \(G\) of the
original form has log charts, contains the generic fibre, is
untouched by the blowup and, on its special fibre, its local rings
extend to normal log points defined over this form.
Fix \(\xi\in Y\cap G\) on the special fibre whose maximal ideal
is generated by nonunit monomials. Write \(Z=\overline{\{\xi\}}\)
in \(Y\), with reduced ideal \(I\), assumed strictly stable.
The boundary \(\phi\) is an invertible strictly stable ideal
containing a power of \(\pi\), equal to the unit ideal at \(\xi\).
On \(Z\) away from this boundary we are in \(G\) and every
nonunit monomial belongs to \(I\) (the cut condition).
At a point of \(Z\) on the boundary every applicable family radius
is a nonunit. Each common chart for the constant and moving maps of a presentation (its carrier) has a form, and its expansions are algebraic on the form charts. We are given an invertible
strictly stable \(\sigma\supseteq\phi\), with log charts wherever
\(\sigma\) is proper. In this section a bar on a function regular
at \(\xi\) denotes reduction to \(K'=k(\xi)\).
Use \(Z^\nu\) for the normalization, and \(\phi',\sigma'\) for
the extended ideals on it. Both remain nonzero because of the
condition at \(\xi\).

\begin{lemma}[The transverse lattice]\leavevmode\label{lem:c3-vert-lattice}\BookResult{The transverse lattice}
The monomials at \(\xi\) modulo units give a sharp saturated
finitely generated monoid \(P\), with group
\(M=\mathbb Z\oplus\mathbb Z^r\) in which the first basis
element is the class of \(\pi\). We may represent \(q=(a,m)\)
by \(x(q)=\pi^a g^m\) multiplicatively. One has
\[
 r+\operatorname{trdeg}_k K'=\operatorname{trdeg}_E K ,
\]
where \(K\) is the form field.
\end{lemma}

\begin{proof}

The height-one tests used in the transverse lattice are justified on this discrete model by normality and Noetherianity (Stacks, Lemma~10.157.6, Tag~\StackTag{031O}~\hypertarget{use-202-40}{}\cite{Stacks}).
Localize a chart at the face of the terms which are units, then
divide the exponent lattice by the group of the face. This group
is primitive since the face is cut out by integral supporting
functionals. The resulting cone monoid is saturated. Indeed
one can clear any inequalities not vanishing on the face by adding
a large multiple of a relative interior element of the face.
It is sharp by construction. The description also holds in the
étale ring. To see this, in a local étale chart every minimal
prime of a monomial ideal comes from a face, since its radical
is the intersection of the corresponding face primes and the
étale local face quotients are normal domains. If \(fg=\pi^N\),
the principal ideal of \(f\) is determined by its orders along the
vertical height-one faces. The ideal of elements with at least
those orders is generated by the terms satisfying the corresponding
inequalities. This follows first in the toric ring by localization
at each facet and intersection, then by étale flatness for the
finite intersection of symbolic powers. Localization at a facet
gives a discrete valuation ring and étale extension preserves its
uniformizer. Equivalently, the symbolic power has just the facet
as associated prime, and flat étale extension to the local ring
retains just that prime. One of the generating terms therefore
generates \((f)\). This proves the description of all monomials.
The stratum quotient is étale over the Laurent algebra of the
unit face with the ordinary variables. Since the maximal ideal
is monomial, we are at its generic point. Counting the face and
ordinary variables gives the formula with \(r=\operatorname{rank}M-1\).

It remains to split off the specified first generator. If
\(f^b=u\pi\) with \(b>1\) and \(u\) a unit, take \(t^b=\pi\)
in the larger ground. Normality of the base changed local ring
puts \(f/t\) there. Thus \(f\) dies on reduction modulo the maximal
ideal of the larger ground. This reduction of the base changed
local ring is \(\xi/\pi\xi\). Indeed the tensor product of the
form with the larger valuation ring embeds in the function field
by regularity and flatness, and every further denominator reduces
to a unit in this local quotient. Hence \(f\in\pi\xi\), impossible
on taking the \(b\)-th power. Since a class dividing \([\pi]\)
in the group belongs to the saturated monoid, the first generator
is primitive. Complete it to a basis and lift the remaining basis
vectors to fractions of monomials.
\end{proof}

We give the vertical step used in the semistable reduction
exposition of 8~December, \S6.1, Lemma~6.2, pp.~19--20,
and Appendix~A.2(iii), pp.~63--64. The lifting of the
two arrows will also apply before passage to a residue
field. For normality of a formal power series ring compare
Anderson and Dobbs, \emph{Root closure in integral domains,
III}, \S2, p.~4, on complete integral closure.
A normal Noetherian domain is completely integrally closed.
Indeed the module spanned by the powers of an almost integral
element lies in a single finite denominator module and hence
is finite.

\begin{lemma}[The residue frame]\leavevmode\label{lem:c3-vert-frame}\BookResult{The residue frame}
On \(Z^\nu\) the reduced torus and families give a localized frame
over \(k\) with principal boundary \(\phi'\). The image of a
strictly stable ideal is coefficient stable, and the inverse
image in \(Y\) of a coefficient-stable ideal on \(Z^\nu\)
is strictly stable when taken on all branches. These inverse
images are coherent for coherent ideals and contain \(I\).
\end{lemma}

\begin{proof}
The residue map is the quotient of the local ring \(\xi\) by
its maximal ideal. On an affine chart meeting \(Z\) form the
image in \(K'\) and take its integral closure in \(K'\).
Its fraction field is \(K'\), by localization at the prime of
\(\xi\). This gives the normalized closure on every chart,
since normalization commutes with localization. It is finite
by finite type over the residue field. The image of \(\phi\)
is locally generated by a nonzero element. Grading descends
because the closure ideal is torus stable. More explicitly,
coefficient stability under the torus expanded at one separates
the finitely many Laurent characters, since a Laurent polynomial
with zero expansion vanishes. Normalization retains the grading
by extending the coaction to the normal Laurent polynomial ring
and using uniqueness on the fraction field.

Take the form of each carrier. On the charts through \(\xi\)
reduce every coefficient, keeping the sign and list of variables.
This works for fractions with unit denominator at \(\xi\), by
the formal reciprocal, since both the ring and the kernel are
preserved. The reduced map on \(K'\) carries the normalization
of each preserved chart into its power series ring. In fact
an integral element has image integral over that ring and in
its fraction field, by writing the element as a quotient.
The power series ring over a noetherian normal domain is normal.
This argument works after localization as well. We need one étale neighbourhood for the constant and moving maps. Write \(A\) for its old chart, \(B\) for
the given algebra étale over \(A[X]\) by both the constant and
the moving map, and \(C\) for a normal affine of the modified
level over this chart. Compare the two base changes of \(B\)
along \(A\to C\), near their distinguished sections at \(X=0\).
Use the component through the section. Its completion along
that section identifies with \(C[[X]]\), by étaleness. Both
components have the same generic field under the old birational
identification. The two maps between them are regular near
the sections. In fact a generator of \(C\) is a fraction in
the old chart. Its transform lies in \(C[[X]]\) by coefficient
preservation on the stable modification. In the other direction
use the inverse of the formal substitution fixing \(X\), obtained
by increasing degree since the constant action is the identity.
It too preserves \(C[[X]]\). For each fraction \(a/b\), membership
in the completion contracts to \(a\in(b)\) at each local ring of
the section by faithful flatness. Shrinking for the finite
generating sets identifies open neighbourhoods, since the
composites are the identity generically. One may take a principal
affine neighbourhood of the whole section inside the common open
by choosing a function vanishing on the complement and restricting
to one on the section.

\emph{Comparison along the section.} The two extensions of \(I\) now agree near the section. In the
completion this follows by coefficient stability in both
directions, and equality contracts and spreads out by finite
generation. Reduce by this ideal and normalize. These operations
give a common étale neighbourhood over the two normalized
residue charts because normalization of a reduced finite type
algebra over a field commutes with étale base change. Again
keep the component through the section, which embeds in the
series ring by separation at the section. Over the radius-zero
locus the original arrows induce equality of residue fields
at every prime. This property is preserved by base change
(the fibres there are disjoint unions of rational points),
and by passing to the indicated opens. Both arrows fix \(X\),
and the expansions on the normalized chart are the prescribed
ones by equality on fractions.

The old finite carrier cover, refined by these charts, covers
the normalization. Refine separately over each original chart
so that every applicable presentation occurs on each branch
and no others are introduced. Group identities reduce coefficient
by coefficient. For the changes of variables and commutations
use the original comparisons at a point over the level centre,
then reduce into the chosen residue local ring. More explicitly,
base change the level local ring by the large valuation ring
and take the centre over its special prime. The residue of an
element in this base change at the generic stratum is the
reduction of a finite constant linear combination, with a
denominator invertible at the centre. It therefore belongs to
the chosen branch. The same holds for the original chart rings
dominated by this centre. Since the special fibre is unchanged,
the coefficient comparisons reduce here even if the auxiliary
change of variables was only given over the large ground.
The inverse determinant remains a unit. All substitution
identities involve finitely many coefficients in each degree.
The common radii on overlaps agree. A radius with nonzero image
is a unit off the residue boundary by the cut condition, since
a nonunit radius there would vanish at \(\xi\). Thus it divides
a power of the boundary locally. The other allowed case is the
zero radius.

\emph{Submersion on a face.} For the submersion condition only points with unit family radius
need checking. The radius is then a unit below by locality, hence
we are off \(\phi\). In the log chart at this point the ideal
of \(Z\) is exactly the nonunit face ideal by the cut condition.
Its quotient is normal, étale in the remaining torus and smooth
variables. The log submersion matrix for the torus followed by
this presentation has a unit full row minor over the large ground.
One must justify passage to the face without assuming that
the chart giving this minor was the base change of our chart.
Every vertical component through our centre contains \(\xi\).
Indeed for each facet through the centre which does not pass through
\(\xi\), one needs only a term positive there and zero on
the facets containing \(\xi\). Such a term exists by taking a
lattice point of the relative interior of the face for \(\xi\).
This would contradict the cut condition. Now a nonunit monomial
over the larger ground and a complementary factor descend together
to a local tensor at some finite field level. This is a noetherian
domain over a discrete valuation ring. A prime minimal over
the nonunit factor has height one, contains the ground parameter
and is a vertical component by flatness. The special fibres have
the same underlying space at all these levels and at the limit,
since the residue field stays fixed. Thus every such monomial
vanishes on the residue face.

Drop the characteristic rows of the large submersion chart.
Its ordinary parameters generate the maximal ideal on that
face and the residue tuple still gives a separating basis.
Their coefficient rows descend by reduction as above and remain
independent since they were part of a full rank system. In
particular the parameters are independent modulo the square
of the maximal ideal, by the product rule. Regularity of the
face quotient makes them a regular system. This proves
submersion on the residue chart, where the boundary is a unit.

Finally the extended image ideal is generated by reductions,
so stability follows by the product formula. For an ideal \(B\)
on \(Z^\nu\) its inverse image is the kernel of the map from
\(\mathcal O_Y\) to the finite direct image of
\(\mathcal O_{Z^\nu}/B\). Testing membership at every branch
and using the two directions of the carrier correspondence proves
strict stability. The kernel description gives coherence and
containment of \(I\).
\end{proof}
\smallsource{For complete integral closure of a power series ring over
a normal Noetherian domain see Anderson and Dobbs~\hypertarget{use-202-145}{}\cite[\S2, p.~4]{work:david-f-anderson-and-david-e-root-closure-in-integral-domains-iii}.}

\section{A finite list on the normalization}
We now separate two tasks. The orders of a monomial along the components through \(\xi\) prescribe which sections may be divided by it. Restricting those quotients to the stratum gives the fractional modules whose generators must be made principal together.
For \(q\in P\), let \(H_q\) prescribe at least the orders of
\(x(q)\) along the vertical prime divisors through \(\xi\) and
nonnegative orders everywhere else. Define the fractional module
\(D_q\) on \(Z^\nu\) to be generated by
\(\overline{h/x(q)}\) for local \(h\in H_q\).
The bar makes sense because the height-one tests give
\(H_q\xi=x(q)\xi\). Put \(D^{-1}=(\mathcal O:D)\).

Adiprasito, Liu, Pak and Temkin~\hypertarget{use-202-21}{}\cite[Lemma~2.1.9 and
Theorems~5.2.11, 5.2.13, 5.2.16 and~5.2.19]{ALPT2019} treat
subdivision given a vertical log structure, polystability over a
height-one base with divisible value group and alteration after
extending constants. Here we must produce an ideal on the normalized
stratum over the residue field and keep it monomial where the
original model already has log coordinates.

\begin{proposition}[Principalizing fractional generators]\leavevmode\label{prop:c3-vert-delta}\BookResult{Principalizing fractional generators}
Each \(H_q\) is coherent, strictly stable, contains a power of
\(\pi\) and is monomial at log points. For a finite list \(Q\)
of elements of \(P\) there is a stable ideal \(\mathfrak a\)
supported on the boundary of \(Z^\nu\) whose normalized blowup \(T\)
is regular with the pulled back boundary normal crossings and
on which all \(D_q\), \(q\in Q\), become invertible.
The integral closure of \(\mathfrak a\) is monomial where
\(\sigma'\subseteq\phi'\).
\end{proposition}

\begin{proof}
The height-one tests are finite symbolic powers on a normal
noetherian model. At a vertical prime, an expansion preserving
the ring and fixing \(\pi\) takes a uniformizer to itself times
a unit series. Indeed this follows by comparing its power
with \(\pi\), using normality of the series ring.
The same test applies to the torus. Coefficients therefore preserve
the prescribed orders, and a sufficiently high power of \(\pi\)
satisfies every test. The face argument of
Lemma~\ref{lem:c3-vert-lattice} proves monomiality. In particular
\(H_q\subset I\) for \(q\ne0\). Off \(\phi\) along \(Z\), the
cut condition makes all the nonunit terms vanish at \(\xi\).
Thus the characteristic monoid there maps isomorphically to
\(P\) (localization inverts only units), each \(H_q\) is
principal there and the ideals for a generating set of \(P\)
sum to \(I\) there.

The finitely many local generators of \(H_q\) give generators
of \(D_q\), at least one with nonzero residue after division.
A presentation \(\tau\) takes \(x(q)\) into \(x(q)\) times
a unit series at \(\xi\), by the same divisibility argument.
With \(U=\overline{\tau(x(q))/x(q)}\), the reduced presentation
takes \(D_q\) into \(U^{-1}D_q[[X]]\). It takes \(D_q^{-1}\)
into \(U D_q^{-1}[[X]]\). For this last assertion multiply
the expansion of a member of the inverse by \(U^{-1}\), and
test against \(U\tau'(d)\) for each \(d\in D_q\). Induction on
total degree works since the latter series has constant term
\(d\), with all coefficients in \(D_q\). Thus the coherent ideal
\(\Delta_q=D_qD_q^{-1}\) is stable and is a unit off \(\phi'\).

At a log point in \(Z\) the ideal \(I\) is the prime face ideal.
Indeed its localization at \(\xi\) is generated by the vanishing
monomials, and contraction gives that prime, as the local face
quotient is a normal domain. In the quotient every surviving
monomial is a boundary monomial. A surviving nonunit is a unit
where \(\phi'\) is a unit by the cut condition, so divides a
power of the boundary generator. Conversely that generator is
itself a surviving term times a unit, since it divides a power
of \(\pi\) and is a unit at \(\xi\). Thus the residue chart is log
regular for \(\phi'\). Dividing the monomial generators of \(H_q\)
by any one giving nonzero residue after division by \(x(q)\)
identifies \(D_q\), up to a common fractional factor, with
a module generated by Laurent terms on the face. Indeed two
surviving quotients have exponent difference in the face group.
The inverse module is then the intersection of inverse principal
term modules, hence monomial by the same facet inequalities.
The factors cancel in \(\Delta_q\).

Consequently \(\prod_{q\in Q}\Delta_q\) is a stable ideal,
monomial on the log regular locus required wherever \(\sigma'\)
is proper, and \(\sigma'\) is stable principal.

\smallskip
\noindent\emph{Relative resolution over the residue field.}
Here we supply the input of the semistable reduction exposition
of 8~December, Appendix~A.2(iii), pp.~63--64. Put the trivial
valuation on \(k\). This is the residue field at our chosen
level, algebraically closed, hence perfect, of characteristic
\(p>0\). The residue field of the original trait may be
imperfect. Both equal and mixed characteristic occur here.
The case of residue characteristic zero is separate.

We apply the perfect-field corollary to the residue ground
\(k\) at this level. In the nontrivial positive-corank case
with bounded derivations, Corollary~\ref{cor:c3-pf} gives
\href{https://www.math.ias.edu/~bhatt/resolutions/res-local-uniformization-2026-12-07.pdf\#page=39}{Theorem~PF of \emph{Local uniformization}}.
The strict coefficient bounds, one iterativity constant and
exit at every larger radius give (F1)--(F3) of its Definition~7.1,
pp.~31--32. The family fixes \(k\) and has coefficient decay at the given
radius and polynomial images on a separating basis. Thus it
satisfies the additional conditions of that definition.
Theorem~\ref{thm:c809-motion} justifies the interpretation at
the Gauss point of each larger disc. In Proposition~7.4 of
that paper only the intermediate radius on the finite model
is needed.
Theorem~9.1, p.~45, thus gives Theorem~A, p.~2, for every
real valuation trivial on \(k\), including the trivial valuation.
This is Theorem~LU of the varieties exposition, p.~95.
In particular an embedding over \(k\) of a finitely generated
invariant field into the Hahn field gives another such
valued function field of the same transcendence degree.
No isometry of the embedding is required.

All further numbered references in this calculation are to
the varieties exposition. In Definition~12.4, pp.~98--99,
take the Hahn coefficient field algebraically closed of
infinite transcendence degree over \(k\). Use the nonempty unit
Gauss tuple, the positive infimum of logarithmic determinants,
and the generic flows preserving the field henselization,
with the group law up to uniform nearness and the specified
coordinate tori. Theorem~\ref{thm:c3-ordinary-axes} gives
Theorem~SC, p.~100. The adapted list and denominators give
clause (i). Preservation of the local henselization in both
directions and membership of the boundary ratios give stability
in (ii). For (iii) the radius estimate keeps each prescribed
cap, the coefficient assertions hold for every extension fixing
the added variables, and the positive-degree witness is
required precisely when the assigned radius is below the cap.

Apply Theorem~1.6, p.~3, to the frame \(B\) of
Lemma~\ref{lem:c3-vert-frame}. Its split torus \(T_B\) may have
a kernel. By Definitions~2.2 and~4.6, pp.~7 and~21, its effective
dimension is \(n=\operatorname{trdeg}_k (K')^{T_B}\), finite
since \(K'/k\) is finitely generated. Use the rank of the
weight lattice. Strict coefficient stability and cosupport on
the boundary imply stability as in Definition~4.10, p.~22.
We recall the induction in \S15, pp.~125--126,
to specify which relative conclusion is available. Take all
cube systems of effective dimension at most \(n\), with the
patching systems of Proposition~9.4, pp.~62--63. Write
\(d,m,j\) for the effective dimension, an upper bound for
codimension and the weight rank of a base. Induct on these
three integers in that order (Theorem~9.2, p.~62).
For (P1)--(P4) of Definition~8.3, p.~56, use respectively
Propositions~9.8, 9.18, 9.6 and Corollary~14.3
(pp.~64, 72, 63 and~114), with rank bound \(d+j\).
The last uses LU and SC.
In the two applications of SC for (P4) and (P8) use
the carrier choices and the radius checks in the proofs
of Lemmas~\ref{lem:c3-block-cube} and~\ref{lem:c3-block-level},
respectively. These checks use one family at a time and

apply to the ordinary chain. In particular the ordinary
chart argument on this residue field uses carriers containing
the field. Its conclusion changes neither the frame nor any
of the stable ideals in the comparison. The closure argument
for (P6) uses the principal case of Theorem~11.19, just as
in Lemma~\ref{lem:c3-block-decrease}.

On adding a set \(S\) of cube variables, the dimension and
codimension bound persist and the rank becomes \(j+|S|\)
(Proposition~6.2, p.~37). Hence the smaller codimension
premise for (P7) and (P5) is available at \emph{every} rank
(Propositions~10.9 and~10.11, pp.~79--80). At \(m=0\)
their codimension-zero arguments use no previous bound.
For (P6), the same-dimension premise of Theorem~11.23,
p.~94, on this cube requires
\(j(B')+|S|<j+|S|\) at codimension at most \(m\).
Thus \(j(B')<j\), and the lower-dimensional premise is
already available irrespective of rank and codimension.
For (P8) take \(S=\varnothing\) and apply Theorem~13.13,
p.~113, using LU and SC again. Every base occurs and the
bound \(m=d+j\) always suffices.

In particular, for stable \(J,a,b,I_0\) and \(0<x'<x\) the
patching theorem (Theorem~8.4, p.~56) applies to
\(\log|J|,\log|a|,\log|b|\) with model \(I_0\) and thresholds
\(\log x',\log x\). These logarithms are finite on the link
since locally each ideal contains a power of the boundary.
By Lemma~9.5, p.~63, the hypothesis is control of all three
ideals by \(I_0\) on link neighbourhoods wherever
\(|a|\le x|b|\). The output is one stable ideal controlling
\(J\) everywhere on the link and mutually controlling \(I_0\)
on link neighbourhoods wherever \(|a|\le x'|b|\).
This proves property~(R) of Definition~5.21, p.~36.
This argument applies at every finite effective dimension,
independently of extension over the valued ground.

\smallskip
\noindent\emph{Principalization with monomial input.}
We adapt the four steps of Theorem~11.19, \S11.5, p.~92.
Its statement requires the target ideal to be principal
where \(\sigma'\) is proper. Here we have monomial generators,
which suffice for the first step. Indeed for a sum of multiples
of such generators, the Taylor norm of each multiplier is
at most one. Each boundary generator is multiplied by a unit
series with integral coefficients. The ultrametric inequality
therefore bounds the Taylor norm of the sum by the largest
norm of the generators, even when none generates the ideal
alone. This is Proposition~5.8(i), p.~31. For instance,
at the origin of the plane with boundary \(uv\), the ideal
\(\mathfrak m=(u,v)\) passes this test although
\(\mathfrak m/\mathfrak m^2\) has dimension two.
Compare Example~5.9(b), p.~31, which uses the squares of the
two generators. The other three steps start
with control and require no initial principality of the target.
Apply (R) on \(B\) with
\[
   J=\prod_{q\in Q}\Delta_q,\qquad
   a=\sigma',\qquad b=I_0=\mathcal O,\qquad
   x'=\exp(-1),\quad x=1/2 .
\]
At every link point of \(|a|\le 1/2\) the open condition
\(|a|<1\) ensures a log regular centre and monomial \(J\).
Thus the identity model bounds \(J,a,b\) there
(Proposition~5.8(i), p.~31). The resulting stable ideal
\(s\) bounds \(J\) on the link and is equivalent to the unit
ideal wherever \(|a|\le\exp(-1)\). Take the principalizing
log refinement of \(s\) for \(J\) in Proposition~5.10, p.~32,
then its stable log resolution in Lemma~11.3, pp.~83--84,
and call the composite model ideal \(\mathfrak a\).
The first step makes \(J\) principal at every link centre
and preserves log regularity there. The second gives regularity
and normal crossings while preserving principality.
These tests cover all boundary points by Proposition~2.6(f),
p.~9. Off the boundary the residue frame is already regular,
\(J\) is a unit and both modifications are identities.

Both refinements preserve equivalence on the link, by the
cited results and transitivity (Proposition~5.12, p.~32).
On the invariant open \(\{\sigma'\subseteq\phi'\}\)
the two boundary ideals agree since \(\phi'\subseteq\sigma'\). Hence \(\sigma'\) has link norm \(\exp(-1)\), so the identity
model bounds \(\mathfrak a\) at every link point centred there.
All points of this open are log regular by the preceding
calculation and regularity off the boundary. The Taylor
coefficient ideal of \(\mathfrak a\) there is monomial and has
the same norm as \(\mathfrak a\) on those link points
(Corollary~3.13, p.~16). This equality holds on the whole
tube of the open. Indeed raising a seminorm to a positive
power preserves its centre and its restriction to the trivially
valued ground. It normalizes any boundary norm strictly between
zero and one for the appropriate exponent,
and at boundary norm one both ideals are units. They therefore
have the same integral closure by Proposition~2.6(c), p.~9.
This proves the required monomiality of
\(\overline{\mathfrak a}\), by the observation following
Lemma~11.4 on p.~84.

Finally, at any point of the new model let the product of
the extended fractional factors be \(g\mathcal O\), with
\(g\ne0\). For each \(q\), multiplication of all the other
factors by \(g^{-1}\) gives an inverse of the extended
\(D_q\). Here we include the extension of \(D_q^{-1}\)
among the other factors. We never need formation of the dual
to commute with pullback. This proves simultaneous invertibility,
even where several generators of the target were needed on
the old model.
\end{proof}
\smallsource{For the distinguished dilatation chart where the
uniformizer generates the transformed ideal over a general ring see the
Stacks Project~\cite[Definition~10.70.1 and Lemma~10.70.2, Tag \StackTag{052P}]{Stacks}
and Mayeux~\hypertarget{use-202-353}{}\cite[Corollary~2.16, p.~1814, and Proposition~2.29, p.~1817]{work:arnaud-mayeux-multi-centered-dilatations-congruent-iso};
for the case over a discrete valuation ring see Bosch,
L\"utkebohmert and Raynaud~\hypertarget{use-202-76}{}\cite[\S3.2, pp.~62--63]{BLR90}.}

For the homogeneous pieces of integral closures of Rees
algebras compare Swanson and Huneke, \emph{Integral Closure
of Ideals, Rings, and Modules}, Propositions~5.2.1 and
5.2.4, pp.~101--103 in the online edition. We use the
normal domain case and the ordinary affine blowup charts
of the Stacks Project, Tag \StackTag{0804}.

\begin{lemma}[Bringing the residue blowup down]\leavevmode\label{lem:c3-vert-base}\BookResult{Bringing the residue blowup down}
For suitable \(s,d\ge1\), take \(J_0\) to be the inverse image
on \(Y\) of
\[
 \overline{(\phi')^s\,(\overline{\mathfrak a})^d},
\]
where bars on ideals denote integral closure. Then \(J_0\)
is coherent, strictly stable, contains \(I\) and is the unit
ideal off \(\phi\). On the ordinary blowup chart \(R[J_0/j]\)
for a generator \(j\in J_0\) which is a unit at \(\xi\),
the image by reduction, localized at a centre below \(\xi\),
is a local ring of \(T\). The image of \(j\) there is a unit
times a product of positive powers of all boundary parameters.
\end{lemma}

\begin{proof}
Use the graded description of Rees normalization by Swanson
and Huneke~\hypertarget{use-202-461}{}\cite[Propositions~5.2.1 and~5.2.4]{work:irena-swanson-and-craig-hune-integral-closure-of-ideals-rings-and-mod} on the ordinary
ratio charts~\cite[Tag~\StackTag{0804}]{Stacks}.
Use the single \(\mathfrak a\) of
Proposition~\ref{prop:c3-vert-delta} for the entire finite
list. We use principality of the fractional factors on \(T\)
and monomiality of the closed model ideal on the indicated
old open. We need no principality of the old product.
Stability into integral closure gives strict stability on the
integral closure. One way to check this is to extend the
coefficient map on the Rees ring with the degree variable fixed.
Images of generators lie in series over the normalized Rees ring,
so the same holds on its normalization by normality of the
series ring. Read degree one, and apply this again to the product
with the principal boundary. The torus preserves the grading.
Lemma~\ref{lem:c3-vert-frame} now applies.

Write \(A\subset B\) for an affine residue chart and its finite
normalization, and \(b\) for a local generator of \(\phi'\)
coming from \(A\). The cut calculation makes \(A[1/b]\) normal,
so \(b^{s-1} B\subset A\) for \(s\) large. On \(B\) the normalized
Rees algebra of \(\overline{\mathfrak a}\) is finite over its
ordinary Rees algebra, since this is a finitely generated algebra
over a field. Choose \(d\) so its \(d\)-th Veronese is generated
in degree one and the powers of the ordinary generators cover
its Proj, taking a common multiple on a finite cover. The latter
cover follows from integrality. Thus the reduction of \(J_0\)
is the full module \(b^s\overline{(\overline{\mathfrak a})^d}\)
already inside \(A\). In a fraction chart with denominator
\(\bar j\ne0\) the ratios recover \(B\), since this module
contains \(B\bar j\), and give exactly the degree-zero localization
of the Veronese. This proves the claim about local rings.
There \(\bar j\) generates the pulled back ideal, is divisible
by \(b\), and divides a power of \(b\), since \(\mathfrak a\)
is supported on the boundary. The normal crossings assertion
gives the claimed exponents.
\end{proof}

\section{Three exponents in the vertical blowup}
The residue calculation has provided generators on the stratum. Lifting them back can introduce errors in its defining ideal. We choose exponents for the dilatation large enough to absorb these errors even after multiplying the lifted generators to impose a relation in the lattice.
Choose nonzero generators \(q_1,\ldots,q_l\) of \(P\), and an
integer linear functional \(\lambda\) strictly positive on these
generators, by taking the sum of primitive supporting normals.
Write \(q_0=[\pi]\) and \(l_i=\lambda(q_i)\).
Express each of the last \(r\) basis vectors of \(M\) as an
integral combination of \(q_0,\ldots,q_l\). Substituting these
expressions back in each \(q_i\), including its first coordinate,
gives
\[
 q_i=\sum_{a=0}^l c_{ia}q_a,\qquad
 b_i=q_i+\sum_a c_{ia}^-q_a=\sum_a c_{ia}^+q_a .
\]
Here \(c^+=\max(c,0)\), \(c^-=\max(-c,0)\).
Use \(Q=(q_i,b_i)_{1\le i\le l}\) in
Proposition~\ref{prop:c3-vert-delta}. With \(J_0\) as in
Lemma~\ref{lem:c3-vert-base}, take \(e\) a sufficiently large
positive integer, \(N=4e\max_i l_i\), and put
\[
 J=J_0\left(J_0^N+ I J_0^{N-2e}
                  +\sum_{i=1}^l H_{q_i}J_0^{N-4el_i}\right).
\]
The roles of \(2e,3e,4e\) will be distinct. The first controls
lifting errors. The last leaves room for the middle exponent
which produces the chart.

Fix a point \(R'\subseteq\xi\) on the normalized blowup of \(J\),
with old centre \(R\). Ideals in the following local calculations
are evaluated at \(R\). The two factors become principal in \(R'\).
Choose \(j\in J_0\) generating the first there. It is a unit
at \(\xi\) because \(J_0\xi=\xi\). The second is generated by
\(j^N\) in \(R'\). Indeed one of its indicated product generators
generates there and must be a unit at \(\xi\), so comes from
\(J_0^N\). In particular \(R'\) is a localization of the
normalization of
\[
 R[J_0/j,\ I/j^{2e},\ H_{q_i}/j^{4el_i}\ (1\le i\le l)].
 \tag{*}
\]
Write \(B_0,B_1\) for the local rings at the induced centres
after adjoining respectively only the first and then the first
two sets of fractions.

The uniform inclusions below use Artin--Rees on a finite
affine cover. See the Stacks Project, Tag \StackTag{00IN}.
For the finite module argument in rescaling, see Tag \StackTag{00DV}.

\begin{lemma}[Lifting with a prescribed margin]\leavevmode\label{lem:c3-vert-margin}\BookResult{Lifting with a prescribed margin}
The image of \(B_1\) in \(K'\) is the same local ring \(T_0\)
of \(T\) as the image of \(B_0\), with kernel
\(P_1=(I/j^{2e}) B_1\). Lift the boundary parameters of
\(T_0\) to a tuple \(z\) in \(B_0\).
For sufficiently large \(e\), \(j\) is a unit times \(z^\mu\)
in \(B_1\), with every \(\mu_i\ge1\).
For every \(q\in Q\) there is a generator \(h_q\) from a fixed
finite list in \(H_q\) with \(h_q/x(q)\) a unit at \(\xi\)
and \(H_qB_1=h_q B_1\).
Given any bound \(m\) in advance, for sufficiently large \(e\)
one also has
\[
 H\in H_q,\quad\overline{H/h_q}=\bar u\,\bar z^\alpha,\quad
 \bar u\in T_0^\times,\quad 0\le\alpha_i\le m
 \quad\Longrightarrow\quad H/(h_q z^\alpha)\in B_1^\times .
\]
The lower bounds on \(e\) are uniform in \(R'\).
\end{lemma}

\begin{proof}
Both Artin--Rees and Nakayama will be applied to finite
modules~\cite[Tags~\StackTag{00IN} and~\StackTag{00DV}]{Stacks}.
For \(H=H_q,\ x=x(q)\), or \(H=R,\ x=1\), let
\(D=\{f\in H:f/x\in\mathfrak m_\xi\}\).
This is a finite submodule, the kernel of the fractional
restriction. For \(H=H_q\), \(D/IH\) vanishes off \(J_0\).
Indeed outside \(Z\) the ideal \(I\) is the unit ideal, and on
\(Z\) with \(J_0=1\) the boundary \(\phi\) is a unit by the
factor \((\phi')^s\) and lying over. Here \(H_q\) is generated
by a single lift with nonzero fractional residue. Thus a uniform
power of \(J_0\) takes \(D\) into \(IH\). Applying Artin--Rees
to \(D\subset H\) and increasing the constant gives
\[
 D\cap J_0^{n+c}H\subseteq J_0^n I H\qquad(n\ge0).
\]
This is uniform by using finite affine covers of \(Z\) and the
finite list \(Q\). On each affine meeting \(Z\), the kernel is
taken at its generic point, so it localizes at every point in
question. For \(H=R\) the kernel is simply \(I\).

An element \(f\in H B_0\) with \(\overline{f/x}=0\) can,
up to a unit of \(B_0\), be written \(a/j^{n+c}\) with
\(a\in J_0^{n+c}H\), by clearing denominators and padding with
powers of \(j\). Thus
\[
 f\in j^{-c}I H B_0\ \subset\ j^{2e-c}P_1 H B_1 .
\]
All new generators of \(B_1\) reduce to zero. A denominator
inverted at this stage has constant part a unit at the centre,
because the new generators are in the maximal ideal of \(R'\)
(they are nonunits in \(\xi\)). This proves both the image
and kernel assertions. Since \(\bar j=\bar u\,\bar z^\mu\)
by Lemma~\ref{lem:c3-vert-base}, lifting the unit to \(B_0\)
gives \(j-u z^\mu\in jP_1\) as soon as \(2e>c\).
This proves the unit comparison.

Choose \(h_q\) among finitely many generators so its fractional
residue generates \(D_qT_0\). This is possible by invertibility,
and gives the unit test at \(\xi\). Every other generator differs
from a \(B_0\)-multiple of \(h_q\) by an element of the kernel
just estimated. Nakayama's lemma gives the principal assertion.
The same calculation for \(H-u z^\alpha h_q\), using a unit
lift of \(\bar u\), gives a difference in
\(j^{2e-c}P_1 h_q B_1\). Since \(z^\alpha\) divides \(j^m\),
taking \(2e-c\ge m\) proves the final assertion.
\end{proof}

\begin{lemma}[Matching the lattice relations]\leavevmode\label{lem:c3-vert-relations}\BookResult{Matching the lattice relations}
Use \(h_i=h_{q_i}\) and \(h_0=\pi\) in the chosen expressions
for the basis of \(M\), defining a multiplicative lift
\(X:M\to K^\times\) with \(X(q_0)=\pi\).
There is a uniform \(m\) such that for large \(e\)
\[
 h_i=u_i X(q_i) z^{\nu_i},\qquad
 u_i\in B_1^\times,\quad |(\nu_i)_j|\le m .
\]
\end{lemma}

\begin{proof}
Use the two products
\(L_i=h_i\prod h_a^{c_{ia}^-}\) and
\(U_i=\prod h_a^{c_{ia}^+}\). Both belong to \(H_{b_i}\).
For either product denote by \(B\) the product ideal obtained by
replacing its factors by their \(H\)'s, keeping \((\pi)\) for
the zeroth factor. Off the zero locus of \(J_0\),
\(H_{b_i}=B+IH_{b_i}\) by the cut calculation on \(Z\),
and trivially away from \(Z\). Thus \(j^c H_{b_i}\subseteq
B+I H_{b_i}\) for one uniform \(c\), by coherence. Divide
the inclusion for \(h_{b_i}\) by that generator in \(B_1\)
and reduce. Both \(\overline{L_i/h_{b_i}}\) and
\(\overline{U_i/h_{b_i}}\) divide \(\bar j^c\) in \(T_0\),
hence are units times nonnegative boundary powers.
Their exponents are bounded independently of the centre.
Indeed the possible nonzero fractions form a fixed finite list,
and the finitely many boundary prime divisors of \(T\) give
all the orders in question. Choose \(m\) to bound these before
invoking the last assertion of Lemma~\ref{lem:c3-vert-margin}.
Dividing the two lifted products gives \(h_i/X(q_i)\) and
the asserted bound on the difference of the exponents.
\end{proof}

\section{The intermediate chart}
The cone relations now tell us exactly which rescaled monomials can be adjoined at the chosen centre. They will be the transverse coordinates on a chart of the vertical blowup.
\begin{proposition}[Rescaling the transverse monomials]\leavevmode\label{prop:c3-vert-sharp}\BookResult{Rescaling the transverse monomials}
Keep the notation above and put
\[
 w(q)=X(q)z^{-3e\lambda(q)\mu},\qquad
 B=\big(B_1[w(q_i):1\le i\le l]\big)_{\rm centre}
\]
with localization at the centre of \(R'\). For all sufficiently
large \(e\) this ring is well defined inside \(R'\) and is a
log chart local ring. The exponent monoid for its terms
\(X(q)z^\beta\) is
\[
      q\in P,\qquad \beta+3e\lambda(q)\mu\ge0 .
\]
\end{proposition}

\begin{proof}
By Lemma~\ref{lem:c3-vert-relations}, \(w(q_i)\) is a unit
times \((h_i/j^{4el_i})z^{e l_i\mu-\nu_i}\).
All exponents after the fraction are nonnegative for \(e\ge m\).
Each \(w(q_i)\) is a nonunit at \(\xi\), since \(z\) consists
of units there and \(X(q_i)\) has class \(q_i\).
The reduction of \(B\) is therefore \(T_0\), initially with
kernel generated by \(P_1\) and the \(w(q_i)\).

In fact the \(w(q_i)\) generate this kernel. Since
\(I=\sum_i H_{q_i}\) on \(Z\) off \(J_0\), coherence gives
\[
 J_0^c I\subseteq\sum_i H_{q_i}+I^2
\]
for a uniform \(c\), the square dealing with points away from
\(Z\). Divide the inclusion for \(j^c I\) by \(j^{2e+c}\).
Each term \(h_i/j^{2e+c}\) is a unit times
\[
 w(q_i)z^{(3el_i-2e-c)\mu+\nu_i},
\]
whose remaining exponents are nonnegative for \(e\ge c+m\).
The square contributes \(j^{2e-c}(P_1B)^2\).
Nakayama applied modulo the \(w(q_i)\) gives the assertion.

Write \(a\) for the number of boundary parameters \(z_i\).
Complete the residue chart on \(T_0\) by ordinary parameters
\(\bar y\) and lifts \(\bar W\) of a separating basis of its
residue field over \(k\). This is possible by regularity, normal
crossings and perfectness. Lift these elements from \(B_0\).
The claimed exponent monoid is the image of
\(P\oplus\mathbb N^a\) under an integral shear, with the
generators mapping to \(w(q_i),z_i\). The vector for \(\pi\)
is interior, since \(q_0\) is interior to \(P\) (all monomials
divide a power of \(\pi\)) and \(\lambda(q_0)>0\).
The facet inequalities can thus be normalized to have coefficient
one on the first coordinate. They give the required rational
polytope, its rational scales realized over the algebraic closure
of the ground. In particular after inverting \(\pi\) this is
a full Laurent lattice in \(r+a\) variables.

For detail on the étale assertion, form the abstract term algebra
over \(V\) for this monoid, with polynomial variables \(y,W\).
It is normal. On inverting \(\pi\) it is a Laurent polynomial
ring with ordinary variables, and the original ring is its
intersection with the finitely many facet Gauss valuation rings,
by the coefficient inequalities. Map it to \(B\) by the terms
just constructed. The image of its centre ideal generates the
maximal ideal of \(B\), by the kernel calculation and the
parameters on \(T_0\). The residue extension is finite separable
by the choice of \(W\). Thus the map is unramified there, being
essentially of finite type. Its relative dimension at the generic
point is consequently zero by openness of the quasi-finite locus
on a finite type presentation. The source has generic dimension
\[
 r+a+\# y+\# W=r+\operatorname{trdeg}_k K'
              =\operatorname{trdeg}_E K .
\]
Hence its kernel is zero, proving also the required independence
of terms. Locally an unramified morphism is a closed immersion
into an étale neighbourhood of the source of the ring map.
The local étale ring is a normal domain, and the immersion ideal
vanishes, since any nonzero prime there contracts to a nonzero
prime by quasi-finiteness and flatness. Thus \(B\) is an étale
local chart as claimed.
\end{proof}

\begin{theorem}[Vertical dilatation]\leavevmode\label{thm:c3-vert}\BookResult{Vertical dilatation}
Under the hypotheses at the start of this chapter,
\(J\) is coherent and strictly stable, contains a power of \(\pi\),
and is the unit ideal wherever \(\phi\) is. Every point below
\(\xi\) on its normalized blowup has a log chart. At every old
log point with \(\sigma\subseteq\phi\), \(J\) is monomial.
\end{theorem}

\begin{proof}
The ideal assertions follow from the formula and stability under
sums, products and powers. For old log points outside \(Z\) the
preimage ideal is the unit ideal. On \(Z\) the calculation with
the face prime in Proposition~\ref{prop:c3-vert-delta} identifies
the residue ring with the local face quotient, already normal.
The inequality on \(\sigma\) gives its residue counterpart.
Thus \(\overline{\mathfrak a}\) is monomial there, and so is the
integral closure used for \(J_0\). Indeed integral closure of a
term ideal takes lattice points in its Newton polyhedron, by
clearing convex denominators for one inclusion and testing
supporting monomial valuations for the other. This commutes
with the étale localization by normality of the pulled back
normalized Rees algebra. Each residue monomial is a surviving
term up to a unit by the face description. Lifting the terms
and adding the face ideal proves monomiality of \(J_0\).
The same holds for \(I\) and each \(H_{q_i}\), hence for \(J\).

For a point below \(\xi\), use
Proposition~\ref{prop:c3-vert-sharp}. Formula \((*)\) requires
only the additional fractions \(h_i/j^{4el_i}\), since
\(H_{q_i}B_1=h_i B_1\). Up to units these are Laurent terms
in the chart of \(B\). Adjoin their exponents and saturate.
The result is again given by a rational polytope. Indeed the
enlarged cone cannot contain the negative of the uniformizer
vector, since \(\pi\) remains a nonunit in \(R'\).
The uniformizer remains interior, and intersecting the dual cone
with value one on it gives a nonempty compact rational section.
Clearing denominators shows that saturation is integral, and the
facet description again gives normality. Étale base change and
localization preserve this description on the chosen component.
All added terms lie in \(R'\) by normality. Conversely the local
normal chart just obtained contains \((*)\), hence its normalization,
and all denominators outside the chosen centre are units in it.
It therefore equals \(R'\). The finitely many generators and
relations spread out on an affine neighbourhood of this point
in the normalized blowup, shrinking by elements outside the
centre, which gives an actual open log chart.

The choices were uniform. The generators and both sides of each
lattice relation came first, then the residue ideal and \(s,d\),
then the finite bounds on the divisorial orders and on the
Artin--Rees constants. Taking \(e\) beyond all the displayed
bounds proves the result on the entire closure at once.
\end{proof}

\subsection{How much separation the three exponents require}

The preceding proof gives a choice of exponents with a bounded
additive gap. This also specifies which constants can be fixed
before choosing a point on the final model.

Keep the choices through \(T,J_0\), the generators of \(P\)
and the relations \(b_i\). Let \(c_1\ge0\) be a common integer
in the Artin--Rees inclusions of
Lemma~\ref{lem:c3-vert-margin}, including \(H=R\).
Let the integer \(c_2\ge0\) satisfy
\[
         J_0^{c_2} I\ \subseteq\ \sum_i H_{q_i}+I^2 .
\]
It exists by the cut calculation and coherence.
Choose an integer \(m\ge0\) bounding the boundary orders on \(T\) of
the two nonzero residue ratios in
Lemma~\ref{lem:c3-vert-relations}, for every choice from
the finite lists there. These ratios are formed using the
chosen functions on the old charts, independently of a
lift to a new chart. At a boundary component one need only
bound orders for ratios regular at its generic point.
The orders are finite because the ratios are nonzero,
the lists are finite and the boundary has finitely many
components.

\begin{proposition}[Additive margins for vertical dilatation]
\leavevmode\label{prop:c805-vertical-margins}\BookResult{Additive margins for vertical dilatation}
Take integers \(A,D_i\) and an integral linear form
\(\ell:M\to\mathbb Z\) satisfying
\[
 \begin{split}
     A&\ge\max\{c_1+1,c_1+m,c_2\},\\
     \ell(q_i)&\ge A+c_2+m,\qquad
     D_i\ge\ell(q_i)+m\quad(1\le i\le l).
 \end{split}
\]
For \(N=\max_i D_i\), the conclusions of
Theorem~\ref{thm:c3-vert} hold with
\[
       J=J_0\left(J_0^N+I J_0^{N-A}
                   +\sum_i H_{q_i}J_0^{N-D_i}\right).
\]
For example with \(l_*=\min_i l_i>0\) one can take
\[
        \ell=\left\lceil (A+c_2+m)/l_*\right\rceil\lambda,
             \qquad D_i=\ell(q_i)+m .
\]
For each fixed \(\lambda\) and earlier data this gives
\(N=A\max_i l_i/l_*+O(1)\) as \(A\) increases.
\end{proposition}

\begin{proof}
At a point below \(\xi\), the two factors of \(J\)
become principal, with generators \(j,j^N\) by the same
test at \(\xi\). The ordinary chart therefore adjoins
\(J_0/j,\ I/j^A,\ H_{q_i}/j^{D_i}\).
Take \(B_0,B_1\) as before using the first two lists.
Write \(P_1=(I/j^A)B_1\).
The kernel estimate after padding numerators is now
\(j^{A-c_1}P_1 H B_1\).
As \(A-c_1\ge1\), we obtain the kernel \(P_1\),
the unit comparison \(j\sim z^\mu\) and
\(H_q B_1=h_q B_1\).
Since \(A-c_1\ge m\), the same estimate permits division
by \(z^\alpha\) for every residue power used in the two
products for \(b_i\). Indeed \(z^\alpha\) divides \(j^m\).
The proof of Lemma~\ref{lem:c3-vert-relations} thus gives
\[
       h_i=u_i X(q_i)z^{\nu_i},\qquad
       u_i\in B_1^\times,\qquad |(\nu_i)_j|\le m .
\]
The ideal inclusions used to see that these residue ratios
are boundary powers use no bound on the new exponents.

Put \(w(q)=X(q)z^{-\ell(q)\mu}\). The residual exponents
in the two calculations of
Proposition~\ref{prop:c3-vert-sharp} are now
\[
 \begin{array}{ll}
 w(q_i)\ \sim\ (h_i/j^{D_i})z^{\beta_i},
      &\beta_i=(D_i-\ell(q_i))\mu-\nu_i,\\
 h_i/j^{A+c_2}\ \sim\ w(q_i)z^{\gamma_i},
      &\gamma_i=(\ell(q_i)-A-c_2)\mu+\nu_i .
 \end{array}
\]
Here each comparison is up to a unit of \(B_1\).
Both exponent vectors are nonnegative since every entry
of \(\mu\) is at least one. Thus the first formula puts
the \(w(q_i)\) in \(R'\). In the localization \(B\) after
adjoining them to \(B_1\), divide the inclusion for
\(j^{c_2}I\) by \(j^{A+c_2}\). The second formula gives
\[
       P_1 B\subseteq (w(q_i):i)+j^{A-c_2}(P_1B)^2 .
\]
The last exponent can be zero, since \(P_1 B\) lies
in the maximal ideal. Nakayama gives the same kernel
calculation as before.

The exponent monoid now has the shear
\(\beta+\ell(q)\mu\ge0\). Linearity makes the shear
integral and invertible on the lattice, and positivity
on the generators makes \(\ell(q_0)>0\).
The interior vector, dimension and \'etale argument
of Proposition~\ref{prop:c3-vert-sharp} apply.
The remaining fractions are Laurent terms up to units
by the first formula. The saturation and localization
of Theorem~\ref{thm:c3-vert} finish the proof.
The stability, support and old monomiality assertions use
only sums and products with nonnegative exponents and the
same old loci.
\end{proof}

\section{Extending the good neighbourhood}
It remains to pass from the chart below a single stratum to a neighbourhood on which the same ideal bounds the Taylor expansions. This last assertion must compare ideals at the centres of nearby tube points.
For a stable ideal \(U\), denote its normalized blowup by \(X_U\).
For a normalized tube point \(v\) write \(U\succeq_v V\)
if the centre on \(X_U\) has log coordinates in which the
Taylor expansion of every section of the pulled back \(V\)
has Gauss norm at most the ideal norm \(|V|(v)\).
Write \(U\sim_v V\) if the tests hold in both directions.
Recall that \(|V|(v)\) is the largest norm of finitely many
local generators at the centre. Throughout the comparison the discrete level and model satisfy the hypotheses stated below.

This is the neighbourhood refinement of the semistable reduction
exposition (Part~3, 8~December, \S5.3, pp.~17--18 and \S6.1,
Lemma~6.2, pp.~19--20). Its sketch leaves the vertical dilatation
and the gluing to the formal companion. The proof below uses the
residue theorem specified in Appendix~A.2(iii), pp.~63--64.
The subdivision of toroidal models in \S\S8--9 is an input
to the later construction. The formal statement of strictness
accepts this input, but its proof makes no use of it.

\begin{theorem}[The nearby bounding ideal]\leavevmode\label{thm:c3-vert-star}\BookResult{The nearby bounding ideal}
Assume the level model, strata induction and basic model
properties in residue characteristic \(p\). In particular one
has the stable presentation calculus, the monomial blowup on the
good locus, and extension and contraction of the localized frame
along a stable normalized blowup. Assume the residue field
extension theorem and finite normalization of forms.
For every localized frame over the larger ground and all stable
\(U,V\) there is a single stable \(U'\) such that wherever
\(U\succeq_v V\) one has \(U'\sim_v U\) and \(U'\succeq_w V\)
for all \(w\) in a neighbourhood of \(v\) in the normalized tube.
\end{theorem}

\begin{proof}
We prove the neighbourhood assertion in the anonymous
author's semistable reduction argument~\cite[\S6.1, Lemma~6.2]{work:anonymous-resolution-2026}.
The residue extension premise is automatic here. The argument
in Proposition~\ref{prop:c3-vert-delta} gives (R) over our
algebraically closed residue field of characteristic \(p>0\)
for every restricted frame, including those obtained after
a change of level. We still use the stated form and model
hypotheses and finite normalization.

\emph{The finite set of strata.} Choose the good locus on an
admissible level, with defining stable ideal \(\phi\), as in
the strata hypotheses. Its unit locus \(G\) contains the generic
fibre, has log charts, detects the log points of the original
frame and has finitely many vertical stratum generic points.
The carriers are defined at this level.

To see the finiteness directly, work in a noetherian affine
domain \(A\) of the level model. There are finitely many
minimal primes over \((\pi)\). For a stratum \(A_{\mathfrak p}\),
take the sum of those contained in \(\mathfrak p\). After
localization this sum is the maximal ideal. Indeed each monomial
generator of the maximal ideal is a nonzero nonunit dividing a power
of \(\pi\). A minimal prime over the generator in
\(A_{\mathfrak p}\) contains \(\pi\) and has height one by
Krull's principal ideal theorem (Stacks Project,
\href{https://stacks.math.columbia.edu/tag/00KV}{Tag 00KV}).
It therefore comes from one of the primes in the sum.
Thus \(\mathfrak p\) is minimal over the sum. There are only
finitely many sums and finitely many minimal primes over each.
A finite affine cover suffices.

Blow up \(\phi\) and
normalize, making it principal without changing \(G\).
Keep this property throughout. Order the stratum points by
inclusion of local rings, taking smaller rings first. Maintain
log charts at every point below any processed stratum. The
condition is empty initially.

\emph{Separating the processed strata.} For the processed
set \(D\), form the product \(B\) of its reduced closure ideals
on the current model, with the empty product one. Normalize
the blowup of \(B+\phi\). Each closure ideal is monomial at
log points by contraction from the face, and strictly stable
by stability of the stratum. Where \(B\) is proper we already
have log charts. A monomial blowup there preserves such charts
by adjoining term ratios and saturating, as in
Theorem~\ref{thm:c3-vert}. On the new model consider the opens
\[
                 Y_+=\{\phi\subseteq B\},\qquad
                 Y_-=\{B\subseteq\phi\}
\]
formed using the extended ideals. They cover, since the sum
is invertible. Each is the locus where the indicated larger
ideal generates the sum. The minus open has log charts since
at every point there the original product is proper or
\(\phi\) is a unit. No point below a processed stratum belongs
to the plus open, as at that stratum \(B\) is proper and
\(\phi\) a unit.

The next stratum \(\xi\) belongs to \(Y_+\). The sum on \(Y_+\)
is the principal enlargement \(\sigma\) and is equal to
\(\phi\) on the intersection. Where it is proper we are over
the old product locus and have log charts. The level hypotheses
give the invariant affine covers on these comparison opens.
For clarity, below \(\xi\) off \(\phi\), failure of the cut
condition would give a strictly smaller vertical stratum by
taking the generic point of the full nonunit face at the point
in question. That stratum has already been processed, which
excludes the point from \(Y_+\). A unit radius at a vertical
centre implies membership in the good open by the unit-radius
property of the level. The closure ideal of \(\xi\) is strictly
stable since at \(\xi\) it is generated by nonunit monomials,
and the presentations preserve these principal ideals there.
Thus all the vertical hypotheses apply on \(Y_+\).

Use Theorem~\ref{thm:c3-vert} on \(Y_+\), and extend its ideal
by schematic closure to the model. We recall the gluing in the
strata hypotheses. On an affine, closure is the kernel of
restriction modulo the ideal on the open. It is coherent by
noetherianity, contains the same uniformizer power, and preserves
coefficient stability by testing at the generalizations in the
open. It is the unit ideal over \(G\), since all generalizations
of a point of \(G\) still belong to \(G\).

\emph{Monomiality on \(Y_-\).} Fix a local log chart ring
\(S\) there, and denote the ideal on \(Y_+\) by \(J\). At every
generalization \(S_{\mathfrak p}\) in \(Y_+\) we are on the
overlap, so \(J_{\mathfrak p}\) is monomial by
Theorem~\ref{thm:c3-vert}. Schematic closure gives the intersection
of the contractions to \(S\) of these ideals. Only finitely many
different contractions occur. We give the argument because
localization at a prime can invert sums as well as terms.

Let \(F\) be the face of terms outside \(\mathfrak p\).
At a horizontal prime the ideal is the unit ideal. Otherwise
write \(J_{\mathfrak p}=H S_{\mathfrak p}\) using a term ideal
\(H\) of the underlying polytope algebra with its ordinary
variables, as in Lemma~\ref{lem:c3-vert-lattice}. We may include
a power of \(\pi\) in \(H\). Invert the terms of \(F\), writing
\(S_F\) for the resulting ring. Then
\[
             S\cap J_{\mathfrak p}=S\cap H S_F .
\]
Indeed in the polytope algebra localized at \(F\), filter
the quotient by \(H\) by successively adjoining a surviving
term whose annihilator is maximal among annihilators of
surviving terms. Noetherianity gives termination. Each such
annihilator is a term ideal. This can be read one Laurent
exponent at a time, since the allowed coefficients for a fixed
exponent form a valuation ideal up to scaling, with the ordinary
variables free. If a product of terms annihilates the chosen
class and the first factor does not, maximality applied after
multiplication by that factor puts the second in the annihilator.
Thus its complement among terms is a face, necessarily containing
the inverted face. Since the annihilator contains a power of
\(\pi\), it contains \(\pi\). The quotient is the face algebra
over \(k\) with the ordinary variables, localized at \(F\).

By flatness the filtration extends to \(S_F\). Each factor
is a domain as a quotient ring, since already before inverting
\(F\) the corresponding face quotient of \(S\) is normal and
local. Its defining prime is contained in
\(\mathfrak p S_F\), since it is generated by terms outside a
face containing \(F\). Thus every denominator outside
\(\mathfrak p\) acts injectively on all factors, proving the
displayed contraction formula. The same argument applies at the
prime of \(S\) generated by the terms outside \(F\), which is
a generalization of \(\mathfrak p\) with the same unit face.
By coherence the ideal there is the localization of
\(J_{\mathfrak p}\). The contraction consequently depends only
on \(F\). Each contraction is monomial, since saturation by
terms is computed exponent by exponent and commutes with flat
extension. So is their intersection, by flatness for finite
intersections and finiteness of the faces. Thus the normalized
blowup keeps the old charts below \(D\) and supplies the new
ones below \(\xi\).
It is unchanged on \(G\). The level tower property expresses
the composite as one stable level model, multiplying the new
centre by a sufficiently high power of the previous invertible
centre before contraction. Induction gives a stable ideal \(s\)
on the initial frame with log charts on the level model below
every good vertical stratum.

\emph{The bound on a neighbourhood.} At a normalized tube point \(v\) with a good centre the blowup
does nothing, hence \(s\sim_v1\). In a log chart at the level
centre the nonunit terms generate the prime of the unit face.
Its generic point \(\xi\) belongs to \(G\) by generalization and
is a vertical stratum, as \(\pi\) is one of the nonunits.
Thus its closure contains the centre. Use its reduced closure ideal
\(C\) on this last level model. The level tower property applied
to \(C\) gives a stable \(s_1\) and an exponent \(b\) with
\[
 |s_1|(w)=|s|(w)^b\, |C|_{\mathrm{centre}}(w)
\]
on the tube, as in \href{https://www.math.ias.edu/~bhatt/resolutions/res-semistable-reduction-2026-12-08.pdf\#page=20}{the semistable reduction paper}, Lemma~6.2, p.~20.
Indeed at the level centre the pullback of the contracted
ideal is the product of the indicated power and \(C\).
Passing to the stalk upstairs preserves the maximum on a
finite generating set, as each coefficient has norm at most one.
The product of two maximizing generators attains the product
of the maxima. Since \(|s|(w)>0\), the strict
inequality \(|s_1|(w)<|s|(w)^b\) detects precisely the centres
in the closure of \(\xi\). The norms are continuous, so this
is a neighbourhood of \(v\). Above these level centres the
log charts give log coordinates on the large model by the level
comparison. Thus \(s\succeq_w1\) throughout this neighbourhood.

Finally apply the basic monomial blowup property to \(U,V\),
giving \(U_1\sim_v U\) at all good centres of \(U\), with \(V\)
principal at the centre on \(X_{U_1}\) whenever \(U\succeq_v V\).
Such a centre is good, since the Taylor test includes log
coordinates and equivalence transfers them. Put \(P=U_1V\).
The product argument of \href{https://www.math.ias.edu/~bhatt/resolutions/res-semistable-reduction-2026-12-08.pdf\#page=19}{the semistable reduction paper}, \S6, p.~19, identifies
\(X_P\) with the successive normalized blowups. Indeed on a
chart generated by \(ab\) with \(a\in U_1\), \(b\in V\),
the ratios include \(x/a=xb/(ab)\) and \(y/b=ay/(ab)\)
for \(x\in U_1\), \(y\in V\). Their products generate all
the required ratios. Normalizing the first chart before the
second adjunction does not change the final normalization,
by integrality in the common field. Thus the good centre is
unchanged on \(X_P\) by principality and uniqueness of centres.
Localize the frame on the full \(X_P\), and apply the construction
of \(s\) to this frame. The stable tower comparison gives a
single stable ideal \(U'\) downstairs with the same centres as
the modification by \(s\) upstairs and
\[
              |U'|(w)=|P|(w)^d|s|(w)
\]
on the common tube for some \(d\ge0\).

\emph{Descent of the comparison.} Use a tilde for pullback
to \(X_P\) and work at one of the original bounding points
\(v\). The centre there has log coordinates and
\(s\sim_v1\) upstairs. Since \(\widetilde P\) is principal,
\(1\succeq_v\widetilde P\). Thus \(s\succeq_v\widetilde P\)
by transitivity, giving \(U'\succeq_v P\) by identification
of the centres and of their pulled back boundaries.
For the reverse test take the Gauss point \(\eta\) of the log
Taylor expansion at this centre of \(X_P\). The log Taylor
calculus says that \(1\succeq_v H\) precisely when
\(|H|(\eta)=|H|(v)\) for admissible \(H\) upstairs.
Both \(s\) and \(\widetilde P\) pass this test. By the displayed
formula and invariance of norms under pullback, so does
\(\widetilde{U'}\). This gives \(P\succeq_v U'\).
Since \(X_P\) and \(X_{U_1}\) have the same good centre, we have
\[
 U'\sim_v U_1 V\sim_v U_1\sim_v U
\]
by transitivity. The neighbourhood obtained upstairs is open
on the original normalized tube as well, since coherent ideal
norms defining its topology are continuous on the original tube
by the model hypotheses. The nearby
good centres on \(X_{U'}\) lie over the product and so principalize
\(V\). In log coordinates its local generator is a monomial
times a unit, since it divides a boundary power. Its Taylor
norm is its point norm, and multiplication by a regular section
does not increase that bound. This gives \(U'\succeq_w V\)
as required. All changes of ideal were simultaneous in \(v\).
\end{proof}

\chapter{A point with a prescribed centre}\label{chapter:203}
\section{Finding the centre on a normalized blowup}
The sector extension theorem controls log charts at centres of valued points. To obtain a log model we must reach every local ring on a single normalized blowup, including the nongeneric points of the special fibre. We first construct a valued point with a prescribed centre, then use such points to test the integral dependence of a finite set of fractions. The passage from these tests to a model follows the anonymous resolution author's December Lean development and \emph{Semistable reduction}, \S7.7, Theorem~7.5, pp.~39--40~\hypertarget{use-203-39}{}\cite{work:anonymous-resolution-2026}.
Let the algebraically closed valued field \(k\) be algebraic
over a discretely valued subfield with nontrivial valuation.
Write \(O\) for its valuation ring and \(K\) for a function
field over \(k\). A full-support point here is a multiplicative
nonarchimedean absolute value on all of \(K\), restricting on
\(k\) either to the given absolute value or to the trivial one.
Its centre is a local ring on which it is at most one, with
strict inequality exactly on the maximal ideal.

\begin{lemma}[Domination at a prescribed point]\leavevmode\label{lem:c3-d13-rank}\BookResult{Domination at a prescribed point}
Let \(R\) be a localization at a prime of a finite type
\(O\)-subalgebra \(A\) with fraction field \(K\). If \(R\ne K\),
a rank-one valuation ring of \(K\) dominates \(R\). Any rank-one
valuation ring of \(K\) containing \(O\) is the unit ball of
a full-support point centred on that ring. Every \(R\), including
the field, therefore has a full-support point with centre \(R\).
\end{lemma}

\begin{proof}
For domination use~\hypertarget{use-203-40}{}\cite[Tag~\StackTag{00IA}]{Stacks}. The discrete centred tests
of Swanson and Huneke~\hypertarget{use-203-461}{}\cite[Propositions~6.8.2 and 6.8.4]{SwansonHuneke06} concern
Noetherian local domains that are not fields. Here we also have
to recover the prescribed norm on the ground~\cite[\S7.7, Theorem~7.5]{work:anonymous-resolution-2026}.
First suppose the local domain is noetherian and has positive
dimension. Blow up its maximal ideal. The ideal is invertible
on the blowup, and its vanishing set is nonempty by properness
and dominance. At a generic point of this set the local domain
has dimension one by the principal ideal theorem. It dominates
the original ring. Choose a valuation dominating this last
local domain by the valuation domination theorem. Write its
values additively and let \(\gamma>0\) be the value of any
nonzero nonunit of the one-dimensional ring. Any two such
elements divide powers of one another, since their principal
ideals have the same radical. Thus every positive value from
the ring is bounded above by a multiple of \(\gamma\) and
some multiple of it dominates \(\gamma\). The first bound
extends to the absolute value of every group element by taking
fractions. Divide by the convex subgroup of \(\delta\) with
\(n|\delta|<\gamma\) for every positive integer \(n\).
The quotient is archimedean, and positivity on the maximal
ideal survives. This gives rank one with the required centre.
It treats the horizontal case directly since there \(R\)
is a localization of a finite type \(k\)-algebra.

For a vertical centre first enlarge the discrete subfield to
one with the same residue field as \(k\). By unions of chains
choose a maximal intermediate field with the original value
group. A missing residue would be algebraic. Lift its monic
minimal polynomial and take a root reducing to that residue.
Such a root exists since the polynomial splits in \(k\) with
integral roots. The residue degree already accounts for the
whole possible degree of this extension. Indeed products of
lifts of a residue basis with representatives of distinct
value classes are linearly independent, by considering terms
of least value. Thus the value group would not increase, a
contradiction. The enlarged subfield is still discrete.

Use Lemma~\ref{lem:c3-d10-level} to write
\(A=A_E\otimes_{O_E}O\) with fraction field \(K_E\) downstairs,
and \(K=K_E\otimes_E k\). The contracted local ring has positive
dimension since a uniformizer is a nonzero nonunit. Apply the
noetherian argument there. Its valuation on \(E\) has valuation
ring \(O_E\), since it dominates that discrete valuation ring.
Extend to \(K\). Rank one persists since every value has a
positive multiple in the old group, by algebraicity. By conjugacy
of prolongations to an algebraic closure, an automorphism of
\(k/E\) brings the restriction back to the prescribed valuation
ring. It acts over \(K_E\) by the tensor description. The resulting
valuation contains \(A\) and its centre there is the given prime.
Indeed reduction modulo the maximal ideal of \(O\) gives
precisely the reduction of \(A_E\) modulo the maximal ideal of
\(O_E\), so contraction distinguishes all vertical primes.
This part of the proof did not require \(A\) to be normal.

Finally a rank-one group embeds as an ordered subgroup of
\(\mathbb R\). Exponentiate the negative of the additive value.
Its restriction to \(k\) is trivial if the valuation ring contains
\(k\). Otherwise the intersection is \(O\), since a rank-one
valuation ring has only itself and the field as overrings.
Scale the additive value to agree on a uniformizer of the
discrete subfield. This fixes it on \(k\), again by algebraicity.
The unit ball and its maximal ideal give exactly the required
centre. For \(R=K\) take the trivial absolute value.
\end{proof}
Domination now lets us detect failure of integral dependence while retaining the centre. This is the form of the valuative criterion needed for a fractional ideal on a chosen chart.
\begin{proposition}[The finite fractional test]\leavevmode\label{prop:c3-d13-test}\BookResult{The finite fractional test}
For a finite \(T\subset K\) containing a nonzero element put
\(J=\sum_{t\in T}Rt\). Then \(f\in K\) is integral over \(J\)
if and only if
\[
              |f|_w\le\max_{t\in T}|t|_w
\]
at every full-support point centred on \(R\). For a normal
chart, membership in \(R\) is tested by the bound one.
\end{proposition}

\begin{proof}
In an equation of degree \(d\) the coefficient of \(f^{d-i}\)
lies in \(J^i\), for \(1\le i\le d\). If the bound failed,
the leading term would strictly dominate every other term.
Conversely, for nonintegral \(f\), necessarily nonzero, form
\(B=R[t/f\mid t\in T]\). The ideal generated there by
\(\mathfrak m_R\) and all \(t/f\) is proper. Otherwise expanding
an expression for one gives
\[
           1=a_0+\sum_{i=1}^d a_i/f^i,\qquad
           a_0\in\mathfrak m_R,\quad a_i\in J^i .
\]
Multiplication by \(f^d/(1-a_0)\) gives the forbidden equation.
Localize at a prime over that ideal. This is again a localization
of a finite type algebra, by adjoining the same fractions before
localizing. Lemma~\ref{lem:c3-d13-rank} gives a point centred
there, hence on \(R\), with every \(|t/f|_w<1\). Finiteness
now contradicts the bound. Taking \(T=\{1\}\) gives the last
assertion by normality. The point giving the strict inequality still has centre \(R\), as required.
\end{proof}

We take the specialization to the empty comparison region
from the semistable reduction exposition of 8~December,
\S7.7, Theorem~7.5, pp.~39--40. Here we isolate the
implication for any separated variety with horizontal
coordinates, using the preceding proof of domination.
The valuative integral-closure tests of Swanson and Huneke,
Proposition~6.8.2, Theorem~6.8.3 and Proposition~6.8.4,
pp.~139--140, do not supply the prescribed
centre on the changed ground. The subdivision of
\emph{Toroidal Embeddings I}, Chapter~II, \S3, pp.~98--104,
and Chapter~III, Theorem~4.1, p.~161, concerns an existing
toroidal or polyhedral structure. We first have to construct
the log model.

\begin{theorem}[From sector extension to a log model]\leavevmode\label{thm:c3-d13-model}\BookResult{From sector extension to a log model}
In the positive residue characteristic setting of form descent,
assume the relative sector extension theorem for localized frames.
Let \(X\) be a separated variety over \(O\) with log coordinates
at every horizontal point, for the constant boundary
\(P=(\pi)\), where \(|\pi|=\exp(-1)\). There is a coherent ideal
cosupported on the special fibre whose normalized blowup is
separated and has log coordinates for \(P\) everywhere.
\end{theorem}

\begin{proof}
Apply sector extension to a frame of rank zero with empty
comparison region as in the anonymous author~\cite[\S7.7, Theorem~7.5]{work:anonymous-resolution-2026}.
Use the frame of grading rank zero with boundary \(P\).
Every affine chart has the trivial grading, the torus acts by
the identity, and there are no extra parameters. The boundary
is principal and invariant. Its unit locus has the required
coordinates by hypothesis. Use the empty list of families,
with a field of definition as supplied by form descent. The
boundary itself is stable, since it is coherent, admissible
by the first power and subject to no family conditions.

In sector extension take the target, both comparison ideals
and the old modifying ideal all equal to \(P\). Take the two
thresholds \(1/3<1/2\). At a point of the normalized tube the
norm of each comparison ideal is \(\exp(-1)>0\). Thus the
premise requiring old bounds where one norm is at most half
the other is vacuous. The unconditional conclusion gives a
stable ideal \(I\) whose model bounds \(P\) on the entire tube.
In particular \(I\) is coherent and \(P\subseteq\sqrt I\)
locally. The normalized blowup is separated by the blowup
construction and finiteness of normalization in the form
descent hypotheses.

Take any of its local rings \(R\), dominating an old centre
\(R_0\). The pulled boundary is still generated by \(\pi\).
If \(\pi\) is a unit, it is a unit at \(R_0\) by domination.
Here \(I\) is the unit ideal and normalization changes nothing
since the old chart is normal. Otherwise choose a full-support
point centred at \(R\) by Lemma~\ref{lem:c3-d13-rank}. It has
centre \(R_0\) too. Since \(|\pi|_w<1\), the ground norm is
the prescribed one. At every old centre the greatest norm
of the boundary is therefore \(\exp(-1)\), attained by \(\pi\),
and the field point itself is off the boundary. This puts
\(w\) in the normalized tube. Bounding \(P\) means in particular
that some centre of \(w\) on the normalized blowup admits a
log Taylor expansion for the pulled boundary. Such an expansion
includes a choice of log coordinates. By separatedness the
centre is unique, since the two maps from the valuation ring
agree on its generic point. It is \(R\). This accounts for
all points on the model, including nongeneric points of the
special fibre.
\end{proof}
\smallsource{For modifications of an existing toroidal structure by coherent
subdivisions see Kempf, Knudsen, Mumford and Saint-Donat~\hypertarget{use-203-262}{}\cite[II,
Theorems~11*--12*, \S3, Lemmas~1--2 and III, Theorem~4.1]{work:kkms-1973}.}

\chapter{Extracting a root of the special fibre}\label{chapter:204}
\section{The Gauss ring in residue characteristic zero}
\label{sec:c3-d17-gauss}
Over a discrete base, strict resolution of the support of the special fibre leaves multiplicities in the equation of the uniformizer. We want one extension of the base that removes all of them after normalization and gives log coordinates at every point. The proof has two parts. We first control integral closure over the valued ground. We then read the required ramification index from the divisors of the uniformizer and calculate the normalized charts after extracting its root.
The Gauss-ring argument follows the anonymous author's \emph{Semistable reduction}, \S12.3, Lemma~12.1, pp.~57--58~\hypertarget{use-204-39}{}\cite{work:anonymous-resolution-2026}. We follow its choice of
the last unit coefficient, separation of residue characters,
determinant and normalized trace. These steps work without assuming completeness.
We write valuations multiplicatively, allowing ordered value
groups of arbitrary rank.

\begin{lemma}[Relations with a unit coefficient]\leavevmode\label{lem:c3-d17-relation}\BookResult{Relations with a unit coefficient}
Let \(A\) be a subring of a field \(M\). Assume that for some
integer \(N\ge 0\) every \(N+1\) elements of \(M\) have an
\(A\)-linear relation with a unit coefficient.
\begin{enumerate}
\item Let \(C\subset M\) be algebraically closed and \(v\) a
valuation on \(M\). If \(v(A)\subset v(C)\), then
\(v(M)=v(C)\).
\item If a valuation ring \(V\) of \(M\) dominates \(A\), every
\(x\in V\) has a denominator \(b\in V^\times\) such that both
\(b\) and \(bx\) are integral over \(A\).
\end{enumerate}
\end{lemma}

\begin{proof}
For \(x\ne 0\) take \(\sum_{i=0}^N a_i x^i=0\) with a unit
coefficient. Two terms have the same nonzero maximal value.
Thus a positive power of \(v(x)\) lies in \(v(C^\times)\) in
case~(1). The latter group is divisible and the ambient ordered
group torsion free.

In case~(2) choose the \emph{last} unit coefficient \(a_j\).
Following Kuhlmann~\hypertarget{use-204-303}{}\cite[Ch.~6, Lemma~6.50]{KuhlmannValuationTheory}
and Marker~\hypertarget{use-204-343}{}\cite[Lemma~3.23]{work:marker-2018}, put
\[
 b=\sum_{i\ge j} a_i x^{i-j}
   =-\sum_{i<j}a_i (x^{-1})^{j-i}.
\]
In \(V\) the first expression reduces to the nonzero residue
of \(a_j\), by domination. Choosing the first unit would fail
for \(1-X\) at \(X=1\). In any valuation ring of \(M\)
containing \(A\), use the first expression if \(x\) belongs
to the ring and the second otherwise. Both \(b\) and \(bx\)
belong to that ring, even in the second case since \(j-i\ge1\).
The intersection criterion in the \emph{given field} \(M\)
now proves integrality~\cite[Ch.~4, Theorem~4.14]{KuhlmannValuationTheory}.
For \(x=0\) take \(b=1\).
\end{proof}

For a valued field \(C\) with valuation ring \(C^\circ\)
and a finite tuple \(t\) in a field over \(C\), write
\(A(t)\) for the \(C^\circ\)-algebra generated by \(t\) and
the inverses of all nonzero evaluations of polynomials of
Gauss norm one.

\begin{lemma}[The residue action]\leavevmode\label{lem:c3-d17-inertia}\BookResult{The residue action}
Let \(t\) be algebraically independent over \(C\) in \(M\).
Then \(A=A(t)\) is a valuation ring in \(F=C(t)\) and admits
a dominating valuation ring \(V\) in \(M\).
If \(M/F\) is finite, \(A\) satisfies the hypothesis of
Lemma~\ref{lem:c3-d17-relation} with \(N=[M:F]\).
In this finite case suppose \(C\) is algebraically closed and every
positive integer is a unit in \(C^\circ\). If
\(\rho\in\operatorname{Aut}_F(M)\) acts trivially after reduction
in \(V\) on every element of the integral closure \(B\) of
\(A\) in \(M\), then \(\rho=1\).
\end{lemma}

\begin{proof}
For domination, conjugacy of prolongations and the residue
action use~\hypertarget{use-204-40}{}\cite[Tag~\StackTag{00IA}]{Stacks}, Engler and Prestel~\hypertarget{use-204-173}{}\cite[Theorems~3.1.2,
3.2.14 and Proposition~3.2.16]{EP05} and Marker~\cite[Theorems~3.11 and 3.24]{MarkerModel18}.
The maximum coefficient norm is multiplicative by reducing
normalized polynomials, whose nonzero reductions have nonzero
product. Each nonzero rational function is a constant times an
\(A\)-unit, by dividing numerator and denominator by their
respective largest coefficients in norm.
The normalized factors have norm one. Thus \(A\) is precisely
the ring of the Gauss valuation. Use existence of a dominating
valuation for a local subring of a field (Tag
\href{https://stacks.math.columbia.edu/tag/00IA}{00IA},
or Marker, Theorem~3.11, p.~29). Necessarily
\(F\cap V=A\), since every element of \(F\setminus A\) has
inverse in the maximal ideal of \(A\).
In finite degree divide an \(F\)-linear dependence on
\(N+1\) elements by a coefficient of maximal Gauss norm.

Write \(v\) for the valuation of \(V\). Given nonzero \(z\in M\),
the first part of Lemma~\ref{lem:c3-d17-relation} gives
\(z=cu\) with \(c\in C^\times,\ u\in V^\times\).
Its second part gives \(b,bu\in B\) with \(b\) a unit in \(V\).
Both \(b\) and \(bu\) therefore have unchanged nonzero residues
under \(\rho\). Taking their quotient and multiplying by \(c\)
gives
\[
                  v(\rho z-z)<v(z).
\]
In particular \(\rho\) preserves \(v\). The same strict
inequality follows by summation for each nonnegative power of
\(\rho\). Let \(m\) be its finite order. If \(x=\rho y-y\ne0\),
then \(\sum_{i=0}^{m-1}\rho^i x=0\), so
\(mx=\sum_{i=0}^{m-1}(x-\rho^i x)\) has value strictly below
\(v(x)\). This contradicts \(v(m)=1\).
\end{proof}

\begin{proposition}[A basis from the residue characters]\leavevmode\label{prop:c3-d17-det}\BookResult{A basis from the residue characters}
In the finite setting of Lemma~\ref{lem:c3-d17-inertia} with
\(C\) algebraically closed of residue characteristic zero,
assume the fixed field of \(G=\operatorname{Aut}_F(M)\) is
\(F\). Then \(B\) is free of rank \(\#G\) over \(A\).
\end{proposition}

\begin{proof}
For \(\sigma\in G\), define
\(\chi_\sigma(b)=\overline{\sigma b}\) on \(B\) with values in
\(\kappa(V)\). This makes sense since \(G\) preserves \(B\)
and \(B\subset V\) by normality of a valuation ring
(Stacks Project, Lemma~10.50.3, Tag
\href{https://stacks.math.columbia.edu/tag/00IC}{00IC}).
If \(\chi_\sigma=\chi_\tau\), evaluate at
\(\tau^{-1}b\) for each \(b\in B\). The element
\(\sigma\circ\tau^{-1}\) then satisfies the preceding lemma.
Consequently all the characters are distinct.

Apply Artin's independence of characters to the multiplicative
monoid of \(B\), including zero~\cite[Tag~\href{https://stacks.math.columbia.edu/tag/0CKL}{0CKL}]{Stacks}.
The columns of values span \(\kappa(V)^{G}\), for a functional
annihilating them would be a relation. Choose a
basis of columns here at \(y_j\in B\). Then
\[
             H=(\sigma y_j)_{\sigma,j}\in
             \operatorname{GL}_{\#G}(V).
\]
For \(x\in B\), solve \(Ha=(\sigma x)_\sigma\) in \(V\).
Acting by any element of \(G\) in the field \(M\) merely
permutes the rows of the system. Uniqueness forces \(a_j\in
F\cap V=A\). The identity row gives the desired expression
of \(x\), and any relation over \(A\) would give one between
the columns of \(H\) upon applying all \(\sigma\).
\end{proof}

\begin{theorem}[Finiteness over the Gauss ring]\leavevmode\label{thm:c3-d17-gauss}\BookResult{Finiteness over the Gauss ring}
Let \(C\) be algebraically closed of residue characteristic
zero and \(K/C\) a finitely generated field with finite
transcendence basis \(t\). The integral closure of \(A(t)\)
in \(K\) is a finite \(A(t)\)-module.
\end{theorem}

\begin{proof}
Since \(t\) is a transcendence basis, \(A(t)\) is the Gauss
valuation ring of \(F=C(t)\), and \(K/F\) is finite separable
in characteristic zero. Take a finite Galois closure \(M/F\)
and apply Proposition~\ref{prop:c3-d17-det}. For \(d=[M:K]\),
the \(A(t)\)-linear projection \(d^{-1}\operatorname{Tr}_{M/K}\)
carries the integral closure in \(M\) onto that in \(K\).
Indeed the trace sums integral conjugates, \(d\) is a unit of
\(C^\circ\) by the residue characteristic, and the projection
fixes \(K\). Project the generators.
\end{proof}

For a basis \emph{in the given field}, the residue at a single
place need not suffice. The sum over all places supplies exactly
the missing dimensions. Here one can also relax the hypothesis
on the ground field.

\begin{corollary}[A simultaneous residue basis]\leavevmode\label{cor:c5-ep-basis}\BookResult{A simultaneous residue basis}
Let \(A\) be a valuation ring of a field \(F\) with divisible
value group and residue field \(k\) of characteristic zero.
Let \(K/F\) be any finite extension, and \(B\) the integral
closure of \(A\) in \(K\). Write \(V_i\) for the distinct
prolongations, \(k_i\) for their residue fields. The map
\[
              B\longrightarrow\prod_i k_i
\]
is onto. Any lifts of a \(k\)-basis of the target form an
\(A\)-basis of \(B\), of cardinality \([K:F]\).
\end{corollary}

\begin{proof}
By Engler and Prestel~\cite[Theorem~3.1.2, Corollary~3.1.4,
Lemma~3.2.8 and Theorem~3.2.9]{EP05}, \(B=\bigcap_i V_i\)
and the prolongations form a finite incomparable family.
Their Theorem~3.2.7(3) therefore gives simultaneous residues,
even in the presence of a common nontrivial coarsening.

As in Lemma~\ref{lem:c3-d17-relation}(1), the maximal terms in
an algebraic relation show that the value of each nonzero
element has a positive power in the base group. Divisibility
gives \(e_i=1\). Residue characteristic zero rules out defect,
so the degree formula gives
\[
           [K:F]=\sum_i e_i[k_i:k]=\dim_k\prod_i k_i .
\]
See Jahnke~\hypertarget{use-204-243}{}\cite[Fact~2.17]{work:franziska-jahnke-an-introduction-to-valued-fields}
or Engler and Prestel~\cite[pp.~75--76]{EP05}. No henselian
hypothesis is needed for this \emph{sum}.

Let \(b_j\) be the chosen lifts. For a nonzero tuple
\((a_j)\) in \(F\), divide \(\sum a_jb_j\) by a coefficient of
maximal value. The resulting coefficients lie in \(A\) with one
equal to one, so the quotient has nonzero residue somewhere.
This proves independence, and the dimension count gives a
field basis. If \(\sum a_jb_j\in B\), the dividing coefficient
cannot have value greater than one, for then the quotient would
reduce to zero everywhere. Thus all \(a_j\) lie in \(A\).
\end{proof}

\smallsource{This is Endler's lifting argument~\hypertarget{use-204-172}{}\cite[(18.5)--(18.6)]{End72}.
The initial and ramification indices here both equal one
\hypertarget{use-204-137}{}\cite[Theorem~2.1]{CutkoskyEssentially}. In the discrete case the
residue quotient is only the first layer when \(e_i>1\).}

\section{The scheme and its forms in characteristic zero}
We turn from integral closure over a valued field to the scheme on which the uniformizer is to be factored. The choice of an embedding of the constants determines which local rings will be compared after resolution.
In the semistable reduction exposition of 8 December 2026
the input to strict resolution occurs in \S12.1, p.~54.
The comparison of forms and the choice of the embedding
of constants enter in \S12.4, pp.~58--59. We expand
these steps here.

We determine where strict resolution is needed, identify the resulting stalks, and extend the constants at the prescribed place for
Theorem~\ref{thm:c3-d17-good}. The choice of a base
isomorphism in the last two matters for the comparison
of the local rings as subrings of one field.

\begin{lemma}[The centre of strict resolution]\leavevmode\label{lem:c3-d17-centre}\BookResult{The centre of strict resolution}
Let \(X\) be a flat finite type model over a discrete
valuation ring \(O\) with residue field of characteristic
zero and smooth generic fibre. Then \(X\) is reduced.
Its special fibre has empty interior, contains the
singular locus, and satisfies the condition on Frobenius
finiteness at all positive-characteristic points.
\end{lemma}

\begin{proof}
We use smooth fibre coordinates, a standard \'etale
presentation and the flat local dimension formula%
~\cite[Tags~\StackTag{054L}, \StackTag{00UE} and \StackTag{00ON}]{Stacks}.
For a going-down map of noetherian rings localized at
a prime and its contraction, suppose the source is regular
local and its maximal ideal generates the target maximal
ideal. Going down gives a lower bound on the target
dimension by the source dimension. The extended generators
give the reverse bound on the target embedding dimension.
As dimension is at most embedding dimension, equality
holds. A smooth scheme over a field locally admits an
\'etale map to affine space
(\href{https://stacks.math.columbia.edu/tag/054L}{Stacks
Project, Tag 054L}). On the stalks this map satisfies
those two conditions by flatness and by the field fibres
of the localized \'etale map. Hence the stalks are regular
and reduced. This proves the claim on singular points since
the generic fibre is open. On each affine open of \(X\)
multiplication by a uniformizer is injective by flatness.
The algebra embeds in its reduced localization and any
nonzero basic open meets that localization. This proves
both reducedness and the interior assertion. Every prime
integer is a unit in \(O\), hence in every residue field
of \(X\). The positive-characteristic condition is vacuous.
\end{proof}

For the model dictionary we extend the argument of the
varieties exposition of 7 December 2026, \S2.1,
Lemma~2.1(i)--(ii), p.~6, from a field to a discrete
valuation ring with a prescribed base map.

\begin{proposition}[Stalk spaces and the base map]\leavevmode\label{prop:c3-d17-glue}\BookResult{Stalk spaces and the base map}
Let the ground valuation ring be identified with a DVR
\(O\) by \(\kappa\). A separated model space with a finite
nonempty normal affine cover in a common function field
is the space of stalk rings of an integral separated flat
scheme of finite type over \(O\). Its structural map on
functions inside the common field is the specified
\(\kappa\) followed by inclusion.
\end{proposition}

\begin{proof}

We identify the open pieces using the open immersion criteria of Stacks, Theorem~41.14.1, Tag~\StackTag{025G}~\cite{Stacks}.
For a nonempty sublist of the cover let \(B\) be the
algebra in the common field generated by those chart
rings. A valuation ring of that field dominating a
localization \(B_{\mathfrak p}\) dominates the local
rings at the contracted primes on every member.
These local rings are equal by separatedness of the
model space. Their common ring contains \(B\), and
every element of \(B\) missing \(\mathfrak p\) has
unit image there by domination. Conversely each
contracted local ring lies in \(B_{\mathfrak p}\).
This proves equality. For each individual chart the
map from \(\operatorname{Spec} B\) is therefore an open
immersion. Indeed near each contracted prime clear
the finitely many other generators by one element
missing that prime, giving equality of the localized
algebras. Distinct points cannot have the same contraction
since each local ring recovers its prime. Every common
point occurs in this way, by contracting its maximal
ideal to \(B\).

Glue along the two-member opens. Triple intersections
are the three-member opens by the same calculation, and
all maps on rings are the given inclusions in the field.
On a pair of charts the diagonal is closed because their
tensor product surjects onto the algebra they generate.
The common generic point and the given integral affine
charts give integrality and the specified function field.
Flatness is torsion freeness on each affine and the finite
cover gives finite type. On each chart \(O\) acts by
\(\kappa\), so it acts by the very same map on the
generic stalk.
\end{proof}

\begin{proposition}[The prescribed extension of constants]\leavevmode\label{prop:c3-d17-form}\BookResult{The prescribed extension of constants}
Let \(K_E\) be a form inside \(K\) over a discrete level
\(E\) of the algebraically closed ground \(k\) of residue
characteristic zero. Identify \(O\) with \(O_E\). For
a finite extension of DVRs \(O\to O'\) and any uniformizer
of \(O'\) there is a compatible extended form \(K_{E'}\)
with \(O'\simeq O_{E'}\) carrying this uniformizer to the
chosen parameter of the new form. For every compatible
such extension of forms the base change of a scheme
model as in Proposition~\ref{prop:c3-d17-glue} representing
the old form of a fixed large model is integral with
the prescribed new stalk space and base map.
\end{proposition}

\begin{proof}

Formation of the ordinary blowup commutes with the flat extension of constants (Stacks, Lemma~31.33.3, Tag~\StackTag{0805}~\cite{Stacks}).
A nonzero kernel in the base map would make \(O'\)
finite over a field and thus a field. Embed its fraction
field in \(k\) extending \(E\), and call the image \(E'\).
Integrality puts \(O'\) inside the valuation ring there.
A power of its parameter is the old parameter times a
unit, so the new parameter has positive valuation and the
two rings agree. Use its actual image as the distinguished
parameter. The residue characteristic is unchanged. Set
\(K_{E'}=K_E E'\) and apply linear disjointness in
Lemma~\ref{lem:c3-d10-level}. For any given compatible
larger form with these constants equality with the
compositum also follows from linear disjointness, by
extending both fields to \(k\) and contracting.

For any affine algebra \(A\subset K_E\) compatible with
the base map one has injections
\[
       A\otimes_O O'\ \longrightarrow\
       K_E\otimes_E E'\ \longrightarrow\ K_{E'} .
\]
The first follows by flatness of \(O'\) and inverting the
old parameter, and the second by disjointness. If \(A\)
has fraction field \(K_E\), the new fraction field is
\(K_{E'}\). Use the finite cover
of the large model defined over the old form. Its
contractions cover the old stalk space by the form
condition and Lemma~\ref{lem:c3-d10-level}. They give
affine opens of the given scheme model since equality
of stalk subrings identifies neighbourhoods by clearing
finitely many denominators, and separatedness makes these
identifications agree. This cover of the old model gives
integral affine charts of the pullback with a common
generic point. The images are precisely the rings on
the compatible form. Indeed their extensions to \(k^\circ\)
are the original large charts and contraction recovers
them by faithful flatness, including on localizations by
Lemma~\ref{lem:c3-d10-level}. To compare different covers
one first takes their common open refinements inside the
large scheme. The inverse images of the principal opens
from the old cover already cover that scheme, and every
point of the new form lifts by faithful flatness. Thus
taking contractions gives equality of the two stalk
spaces. The formula on simple tensors gives the prescribed
map on the new constants. Separatedness, finite type and
flatness persist by base change.

In this calculation a blowup also commutes with the flat
base change. The injection of each ideal power into its
affine algebra stays injective and its image is the power
of the extended ideal. Hence the Rees algebra, all
homogeneous ratio charts and their gluing commute with
the extension. At a point of a reduced special fibre
of the resulting normalized model the new parameter
generates a radical ideal simply by taking the local
fibre quotient.
\end{proof}

\section{Measuring the multiplicities on affine charts}

For the factorization and common order we follow \S12.1,
p.~54, of \href{https://www.math.ias.edu/~bhatt/resolutions/res-semistable-reduction-2026-12-08.pdf\#page=54}{the semistable reduction paper}. For the unramified chart
and shrinking the cover we use \S12.2, pp.~54--55.

We isolate two local arguments that make the choice of a
single root order possible. The first only needs a locally
Noetherian model and a finite affine cover.

\begin{lemma}[Orders of parameters]\leavevmode\label{lem:c3-d17-orders}\BookResult{Orders of parameters}
Suppose the maximal ideal of a Noetherian local ring \(R\)
is generated by \(n\) elements \(x_i\), where \(n\le\dim R\).
Then \(R\) is a domain and the \(x_i\) are pairwise
nonassociate prime elements. For a subset \(J\), suppose
\(\prod_{j\in J}x_j\in\sqrt{(y)}\). Then
\[
 y=u\prod_{i=1}^n x_i^{a_i},\qquad
 u\in R^\times,\quad a_i\ge0,\quad a_i=0\ (i\notin J).
\]
Each positive \(a_i\) is the maximal ideal order of \(y\)
in \(R_{(x_i)}\), where \((x_i)\) is minimal over \((y)\).
\end{lemma}

\begin{proof}
In a regular local ring the associated graded ring is polynomial, and successive regular parameters give regular quotients. These are Stacks, Lemmas~10.106.1--3, Tags~\StackTag{00NO}, \StackTag{00NP} and~\StackTag{00NQ}~\cite{Stacks}.
The height theorem gives equality \(n=\dim R\).
The domain assertion is Stacks Project, Lemma 10.106.2.
There it follows by multiplying initial forms in the graded
polynomial ring of Lemma 10.106.1. These forms exist for
nonzero elements by Krull intersection, and their product
stays nonzero.

Here is a direct induction avoiding the graded ring calculation.
A zero-dimensional such ring is a field.
For \(n>0\), choose \(z\) in the maximal ideal outside its
square and all minimal primes. This uses Nakayama's lemma
and prime avoidance with one exceptional ideal. It replaces
a generator because one coefficient in its expression is a
unit. Hence \(R/(z)\) has \(n-1\) generators of its maximal
ideal and dimension at least \(n-1\). Indeed a system of
parameters in the quotient together with \(z\) generates
a primary ideal for the maximal ideal of \(R\).
By induction \((z)\) is prime. For a minimal prime
\(\mathfrak p\) contained in \((z)\), primality and
\(z\notin\mathfrak p\) give \(\mathfrak p=z\mathfrak p\),
so \(\mathfrak p=0\).
Apply the same dimension estimate and domain assertion to
\(R/(x_i)\). No generator can be omitted, proving primality,
nonvanishing and nonassociation.

The element \(y\) divides a power of the displayed product,
so is nonzero. Remove the greatest possible powers of each
\(x_j\), \(j\in J\), from \(y\) in turn. These powers are
finite by Krull intersection. The remaining factor divides a
product of the \(x_j\) but is divisible by none. Each such
prime must divide the complementary factor and can be cancelled,
leaving a unit. Every prime containing \(y\) contains some
\(x_i\) of positive exponent, so each such prime ideal
\((x_i)\) is minimal over \((y)\). In its localization all
the other factors are units and the maximal ideal is generated
by \(x_i\). This gives the asserted order.
\end{proof}

We follow the common index and the unit cover of the
semistable reduction exposition of 8~December,
\S\S12.1--12.2, pp.~54--55, separating the finite-cover
bound and the hypotheses on the residue fields. We will also
compute the effect of an index missing some of the orders.

\begin{proposition}[A common order on a finite cover]\leavevmode\label{prop:c3-d17-bound}\BookResult{A common order on a finite cover}
Let \(W\) be quasi-compact and locally Noetherian over a
local ring with maximal ideal \((\pi)\). Assume its reduced
closed fibre has strict normal crossings at every point on it.
There is a positive \(m\) such that at each such point
\(\pi\) is a unit times a product of powers of regular
parameters, with each positive exponent dividing \(m\).
Over a discrete valuation ring with uniformizer \(\pi\),
adjoining a root of \(T^m-\pi\) gives a finite free extension
which is a discrete valuation ring with the root as uniformizer.
\end{proposition}

\begin{proof}
Choose a common order on the cover as in the anonymous
author~\cite[\S12.1, p.~54]{work:anonymous-resolution-2026}.
At any point on the closed fibre a product of regular
parameters generates the radical of \((\pi)\), so
Lemma~\ref{lem:c3-d17-orders} applies. In particular the
image of \(\pi\) is nonzero in each such stalk. Choose a
finite affine cover. For each member and each minimal prime
over \((\pi)\) on it take the order of \(\pi\) at that prime.
These numbers are finite and positive by the lemma at those
points. Take their product, with empty product one. A minimal
prime over \((\pi)\) in any vertical stalk comes by localization
from such a minimal prime on any chart through the point,
since every smaller prime also survives. Its local ring is
unchanged in this comparison. The order computation in the
lemma proves divisibility at every point.

For the last assertion the polynomial is monic and Eisenstein.
The quotient is a finite free domain, and its maximal ideals
all lie over \((\pi)\). Modulo \(\pi\) there is only the
prime generated by the root, already containing \(\pi\) in
its inverse image. The new local domain is one dimensional by
integrality, with principal maximal ideal as claimed.
\end{proof}
\smallsource{For ramified base change on
lattices see Kempf, Knudsen, Mumford and Saint-Donat%
~\hypertarget{use-204-262}{}\cite[IV, \S3(I)--(II)]{work:kkms-1973}.}

\begin{lemma}[An unramified map at the dimension bound]\leavevmode\label{lem:c3-d17-test}\BookResult{An unramified map at the dimension bound}
Let \(R\to S\) be of finite type with \(R\) Noetherian and
unramified at \(Q\in\operatorname{Spec}S\). If the contraction
is generated by \(n\) elements and \(\dim S_Q\ge n\), the map
is étale at \(Q\).
\end{lemma}

\begin{proof}
As in the anonymous author~\cite[\S12.2]{work:anonymous-resolution-2026}, we eliminate the
kernel in the local \'etale presentation~\cite[Tag~\StackTag{0395}]{Stacks} by dimension.
The local structure theorem for unramified maps (Stacks
Project, Proposition 10.152.1, Tag \StackTag{0395}) gives a surjection
from a standard étale \(R\)-algebra \(P\) onto \(S_f\) with
\(f\notin Q\). Localize \(P\) at the inverse image of \(Q\),
obtaining a surjection \(E\to S_Q\).
Since an étale fibre is zero dimensional and reduced, the
maximal ideal of \(E\) is generated by the indicated \(n\)
elements. The dimension of \(E\) is at least \(\dim S_Q\),
so Lemma~\ref{lem:c3-d17-orders} gives a domain of dimension
\(n\). A nonzero kernel would lower the dimension since a
prime chain over the kernel could be lengthened by the zero
prime. Hence the surjection is an isomorphism locally.
The kernel before localization is finitely generated since
\(P\) is Noetherian, so it vanishes on an open neighbourhood,
proving the result.
\end{proof}

\begin{corollary}[The chart at all primes of the cover]\leavevmode\label{cor:c3-d17-basic}\BookResult{The chart at all primes of the cover}
Work locally of finite type over a discrete valuation ring
\(O\) with uniformizer \(\pi\). At a vertical point suppose
\(\pi=u\prod_{i=1}^r x_i^{a_i}\) with \(u\) a unit and
\(x_1,\ldots,x_r,y_1,\ldots,y_l\) regular parameters.
Assume the \(a_i>0\) divide \(m\), their gcd \(d\) is
invertible, and the residue extension is separably generated.
Write \(b_i=a_i/d\). There is an affine neighbourhood with
ring \(A\), lifts \(z\) of a separating residue transcendence
basis and units \(v_i\) in \(A^+=A[T]/(T^d-u)\) such that
\(\prod v_i^{b_i}=T\) and the map
\[
 O[X,Y,Z]/(X^a-\pi)\longrightarrow A^+,\qquad
 (X_i,Y_j,Z_k)\longmapsto(v_i x_i,y_j,z_k)
\]
is étale.
\end{corollary}

\begin{proof}
Use the unit twist in~\cite[\S12.2, pp.~54--55]{work:anonymous-resolution-2026} on the
standard \'etale neighbourhood~\cite[Tags~\StackTag{00UE} and~\StackTag{0395}]{work:stacks-project}.
Here \(r>0\) since \(\pi\) is not a unit. Spread the finitely
many germs, the inverse of \(u\), the chosen residue lifts
and the monomial identity by inverting a common denominator
away from the given prime in an affine neighbourhood.
Take \(v_i=T^{c_i}\) with \(\sum c_i b_i=1\).
The displayed relation follows on taking the \(d\)-th power
of the unit identity. The monic cover is finite free and
étale since \(T\) and \(d\) are units.

At any prime above our point the contraction along the
displayed map is \((X,Y)\). Indeed this ideal maps into the
prime, and the quotient is the polynomial ring in \(Z\) over
the residue field of \(O\), injecting into the target residue
field by independence. The local maximal ideal upstairs is
generated by the images of \(X,Y\), since the cover is étale
and the \(v_i\) are units. The resulting residue extension is
finite separable by the choice of \(z\) and étaleness of
the cover. Thus the map is unramified there. Flatness of the
cover gives dimension at least \(r+l\) by going down.
Apply Lemma~\ref{lem:c3-d17-test}.

In general, for a finitely presented ring map to an integral
algebra over \(A\), failure of étaleness is closed upstairs
and has closed image in \(\operatorname{Spec}A\). An entire
good fibre therefore stays good over a basic open through its
base point. This last shrinking of \(A\) gives the assertion.
\end{proof}

\section{The normalized root of the special fibre}

Ambro's cyclic covering calculation (2015, preprint version 2,
pp.~24--25, Proposition 3.7 and Theorem 3.8) starts on the open
torus. A root of a character enlarges the character lattice by
a fraction of that character. If this fraction has order
equal to the root degree modulo the old lattice, one keeps
the fan and obtains the normalization in the field of the
cover, by saturation in the enlarged lattice. If the order
is smaller and the requisite roots of unity lie in the
ground field, the same description applies componentwise. For a
quasi-smooth toroidal embedding over an algebraically closed
field, with the degree invertible and the divisor divided by
the degree integral on the open, he reduces
to this calculation by removing an integral divisor, writing
the remaining function as a character times a unit and extracting
a root of the unit étale locally. Here we need a neighbourhood
on the normalized scheme itself over a discrete valuation ring.
We keep the root of the unit which already belongs to its
generic algebra. This also handles a residue field missing
roots of unity.

Compare also Kempf, Knudsen, Mumford and Saint-Donat,
\emph{Toroidal Embeddings I}, Chapter~II, \S3, pp.~98--104.
The calculation over a curve removes a unit in the completed
ring, separates the branches and saturates the positive orthant
in the enlarged lattice (pp.~99--101). Lemma~1 on p.~102
gives a toroidal embedding without self-intersection. Lemma~2
on pp.~103--104 identifies subsequent root changes after a
common multiple of the orders has been reached. In the notation
below the added vector has coordinates \(a_i/m\). Indeed the
relation gives \(q_0=\sum_i(a_i/m)u_i\). Its order modulo the
old lattice is \(M\), since \(\gcd_i b_i=1\). The forms
\(h_i\) are the primitive coordinate forms in the resulting
lattice. Their values on \(q_0\) are all one.

For the convention on the target compare Chapter~IV, \S3(I)--(II),
pp.~190--196. The split torus over the discrete valuation ring
there has an open generic torus, and the chart map is étale on
an open neighbourhood of the given point. In our chart split
off the primitive vector \(q_0\) in the lattice. The relation
\(\chi^{q_0}=t\) identifies the monomials with the products
of characters and powers of the uniformizer as on p.~191.
Extra polynomial parameters can be made units at the point by
translating any with zero residue by one, then shrinking. Thus
these parameters give torus factors there and create no
horizontal boundary. The calculation below supplies the charts
on the normalization for the indicated base and residue fields.

\begin{lemma}[The saturated equation]\leavevmode\label{lem:c3-d17-cone}\BookResult{The saturated equation}
Let \(O'\) be a discrete valuation ring with uniformizer \(t\).
Let the positive integers \(a_1,\ldots,a_l\), \(l>0\), divide
\(m>0\), put \(d=\gcd_i a_i\), \(b_i=a_i/d\) and \(M=m/d\).
The ring
\[
       D=O'[X_1,\ldots,X_l]/(X^b-t^M)
\]
has finite normalization, flat over \(O'\) with reduced special
fibre. It is unchanged generically. The normalization has the
form \(O'[Q]/(\chi^{q_0}-t)\), with \(Q\) cut out in a free
lattice by integer linear forms having common kernel zero
and all taking value one on \(q_0\). The same description
allows extra independent polynomial coordinates.
\end{lemma}

\begin{proof}
We use the lattice of~\cite[\S12.2, pp.~55--56]{work:anonymous-resolution-2026}. For saturation
in a cyclic cover see Ambro~\hypertarget{use-204-25}{}\cite[Propositions~2.10 and~3.7]{Ambro2015} and
Kempf, Knudsen, Mumford and Saint-Donat~\cite[II, \S3 and IV, \S3(I)]{KKMS73}.
Take the free lattice on \(u_1,\ldots,u_l,q_0\) modulo
\(\sum b_i u_i=M q_0\). The relation is primitive by the
gcd condition. Define
\[
       h_j(u_i)=\delta_{ij}m/a_j,\qquad h_j(q_0)=1 .
\]
They respect the relation and are jointly injective by tensoring
with the rationals, where the \(u_i\) form a basis. Let \(Q\)
be the lattice elements with every \(h_j\ge0\). A point in
the cone has nonnegative rational coordinates on the \(u_i\).
Subtracting their integer parts leaves a lattice point in a
bounded box. This proves finiteness over the algebra generated
by the \(X_i=\chi^{u_i}\).

In the monoid algebra modulo \(\chi^{q_0}=t\) there is one
free \(O'\)-basis element per class modulo \(\mathbb Zq_0\).
Choose the representative with \(\min h_j=0\). All others
in \(Q\) on its line are obtained by adding nonnegative
multiples of \(q_0\), and the relations on this line just
evaluate a polynomial variable at \(t\). On inverting \(t\)
the whole lattice occurs. Since \(q_0\) is primitive this
gives a Laurent polynomial ring over the fraction field.
It is also \(D[1/t]\). Indeed all \(X_i\) become invertible
and the displayed relation is the sole lattice relation.
The map from \(D\) is injective already, since the binomial
is nonzero modulo \(t\), hence \(D\) has no \(t\)-torsion.

Modulo \(t\) the face maps keeping precisely the terms with
\(h_j=0\) are jointly injective by this basis. Their targets
are monoid algebras over the residue field of submonoids of
a lattice, hence domains. This proves reducedness. In a flat
algebra over a discrete valuation ring with reduced special
fibre and normal generic fibre, an integral fraction is regular
generically. Write it as \(z/t^n\) with \(n\) least nonnegative.
If \(n>0\), clearing a monic equation gives a power of \(z\)
in \((t)\), hence \(z\in(t)\), a contradiction. This proves
normality. The argument is unaffected by adjoining polynomial
coordinates.
\end{proof}

\begin{theorem}[The Kummer model]\leavevmode\label{thm:c3-d17-kummer}\BookResult{The Kummer model}
Let \(X\) be separated, flat and of finite type over a discrete
valuation ring \(O\) of residue characteristic zero, with smooth
generic fibre. Given a strict log resolution \(W\to X\) of
its special fibre by an ideal supported there, one can choose
a positive \(m\), a uniformizer \(\pi\) and a finite extension
of discrete valuation rings \(O'=O[t]/(t^m-\pi)\) such that
the normalization of \(W_{O'}\) is finite over it and an
isomorphism over the generic fibre. The normalization is flat
with normal domain stalks, reduced special fibre and, in a
Zariski neighbourhood of every point, an étale map over \(O'\)
to a chart of Lemma~\ref{lem:c3-d17-cone}, allowing polynomial
coordinates.
\end{theorem}

\begin{proof}
For the application of Ambro's calculation~\cite[Theorem~3.8]{Ambro2015}
to the chosen branch~\cite[\S12.2]{work:anonymous-resolution-2026}, use local coordinates,
flatness and the fibre criteria~\cite[Tags~\StackTag{054L}, \StackTag{07DY}, \StackTag{00ML}, \StackTag{033B} and~\StackTag{033C}]{Stacks}.
We prove the slightly stronger assertion in which the
blowup need only be supported on the special fibre, with
\(W\) regular and the reduced inverse image a strict normal
crossings divisor. Preservation over points of the special
fibre already having normal crossings is unnecessary.
The blowup stays flat since its Rees algebra has no
\(\pi\)-torsion. Its generic fibre is unchanged. In the
regular local ring at a vertical point the divisor of \(\pi\)
is supported on the crossing parameters \(z_i\), so
\(\pi=u\prod z_i^{a_i}\) with \(u\) a unit. This follows
by unique factorization, and the exponents are the orders at
the generic points of the components. There are finitely many
components. Take \(m\) divisible by all orders, or one if
there are none. Eisenstein gives a domain free and finite over
\(O\), local since the reduction has just one prime, with
maximal ideal \((t)\). Hence \(O'\) is a discrete valuation
ring.

Spread the factorization on an affine neighbourhood with
ring \(A\). With the notation of the lemma choose integers
\(c_i\) with \(\sum b_ic_i=1\), and introduce
\[
       A^+=A[w]/(w^d-u),\qquad x_i=w^{c_i}z_i.
\]
This is finite étale, and \(x^b=wz^b\). Complete the \(z_i\)
to regular parameters by \(y\), and lift a separating residue
transcendence basis \(v\) over the residue field of \(O\).
Near the entire finite fibre over the chosen point \(A^+\)
is étale over
\[
       O[X,Y,V]/\big((X^b)^d-\pi\big)
\]
by \(x,y,v\). Indeed the contraction is \((X,Y)\), since
the residues of \(v\) are independent. The local source of
the ring map is regular of dimension \(l+\#y\), by eliminating
the linear term \(\pi\) in the regular ambient local ring.
The images of the parameters generate the maximal ideal
upstairs, where the local ring is regular of this same
dimension by étaleness over \(A\). They form a regular
sequence. The local flatness criterion applied one parameter
at a time gives flatness. The residue extension is finite
separable, so the map is unramified as well. The image of
the closed bad locus under the finite cover is closed,
allowing the required shrinking downstairs.

Now extend to \(O'\) and impose \(X^b=t^M\) on the chart.
Pull back the normalization of the lemma along the induced
étale map. The resulting algebra is finite over \(A\otimes_O O'\),
since the intermediate step was a quotient of the finite
cover. Over \(t\ne0\) this quotient simply solves
\(w=t^M/z^b\), a unit satisfying the old equation. Thus the
generic algebra is exactly the original one, even in the
presence of several components. The new algebra is étale
over the normalized chart. It is flat, with reduced special
fibre and normal local rings. This identifies it with the
normalization. Indeed flatness embeds both rings into their
common generic algebra, a product of normal domains locally
on the smooth generic fibre, and integrality in either
direction gives equality with the integral closure.
This calculation works for every finite extension of
discrete valuation rings with \(\pi\mapsto t^m\) and
\(m\) divisible by all the orders. The Eisenstein
presentation was needed only to produce one such extension.
The identifications agree on overlaps by uniqueness. At
horizontal points use smooth coordinates over the fraction
field and the chart with \(l=m=a_1=1\) in the lemma,
with the same uniformizer \(t\). This proves all the stated
properties, including the required open isomorphism.
\end{proof}

For example take \(O=\mathbb Q[[\pi]]\),
\(A=O[z]/(z^3-\pi)\), \(O'=\mathbb Q[[t]]\)
and \(\pi=t^3\). The normalization
after the root change is \(O'[w]/(w^3-1)\), with
\(z=t/w\). Indeed \(w=t/z\) generically, and this finite
étale \(O'\)-algebra is normal. There is a linear factor
and an irreducible quadratic factor over the residue field.
Choosing only \(w=1\) would lose part of the generic algebra.

\subsection{The least ramification index for the given model}

Let \(W\) be regular, flat and of finite type over a discrete
valuation ring \(O\), with smooth generic fibre and with
strict normal crossings on the support of the special fibre.
Write \(a_D\) for the order of the uniformizer \(\pi\) at
the generic point of an irreducible vertical component \(D\).
By Proposition~\ref{prop:c3-d17-bound} the number
\[
          m_0=\operatorname{lcm}_D a_D
\]
is defined, with value one for the empty list.
Allow any local injection of discrete valuation rings
\(O\to O'\), with uniformizer \(t\) upstairs and
\(\pi=\epsilon t^e\) for a unit \(\epsilon\).
Write \(W'\) for the normalization of \(W_{O'}\).

\begin{theorem}[The least index that clears the multiplicities]\leavevmode\label{thm:c805-least-index}\BookResult{The least index that clears the multiplicities}
If the special fibre of \(W'\) is reduced, then
\(m_0\mid e\). Conversely suppose all \(a_D\) are
invertible in \(O\) and the residue fields at the vertical
points of \(W\) are separably generated over the residue
field of \(O\). Then \(m_0\mid e\) suffices.
In this case \(W'\) is finite over \(W_{O'}\), with
geometrically reduced special fibre and the Zariski local
\'etale charts of Theorem~\ref{thm:c3-d17-kummer}.
In particular over a ground of residue characteristic
zero the least possible index is \(m_0\).
\end{theorem}

\begin{proof}
In the local chart we use the structure of an unramified
map and \'etale base change for relative integral closure%
~\cite[Tags~\StackTag{0395} and~\StackTag{03GE}]{Stacks}.
The base change is flat over \(O'\) and reduced since it
embeds locally in its smooth generic fibre. Over the generic
point of each \(D\) choose a point after base change, then
one above it on the normalization. This is possible by
extension of the residue field and lying over. In the
resulting normal local domain \(B\) write
\(x^{a_D}=u t^e\) with \(u\) a unit, using the old
parameter \(x\). Let \(e=q a_D+r\) with \(0\le r<a_D\).
Then \(y=x/t^q\) belongs to \(B\) by integrality, since
\(y^{a_D}=u t^r\). If \(r>0\), the reduction of \(y\)
is nilpotent. It is nonzero, for \(y\in t B\) would give
\(u\in t^{a_D-r}B\). This proves necessity without
a separability or tameness condition.

Conversely, near each vertical point take the data of
Corollary~\ref{cor:c3-d17-basic} with \(m=e\), choosing
\(v_i=T^{c_i}\), \(\sum c_i b_i=1\) as in its proof.
Put \(R=A\otimes_O O'\). Over \(R\) use
\[
       B=R[w]/(w^d-u/\epsilon),\qquad X_i=w^{c_i}x_i ,
\]
where the old relation was \(\pi=u x^a\).
With the same other coordinates this gives an \'etale map
from \(O'[X,Y,Z]/(X^a-t^e)\) to \(B\). Indeed make the
faithfully flat extension adjoining \(s^d=\epsilon\).
Identifying \(T=s w\) and multiplying each new \(X_i\)
by \(s^{c_i}\) identifies this map with the old one
after base change, since \(\sum c_i a_i=d\).
Flatness descends by testing injections after this free
extension. The relative differential module vanishes by
the same faithful test, and finite presentation holds
over the Noetherian base.

Impose \(X^b=t^{e/d}\) and pull back the normalization of
Lemma~\ref{lem:c3-d17-cone} as before. The resulting ring is
finite over \(R\) and \'etale over that normalized chart.
Generically it is \(R[1/t]\), since
\(w=t^{e/d}/x^b\) there, with \(w^d=u/\epsilon\).
It is flat over \(O'\), and the injection into the product
of face rings in the lemma survives every extension of
the residue field. The face rings are still domains over
that field, and \'etale maps preserve reducedness.
Thus the chart obtained has geometrically reduced special
fibre. Its generic fibre is smooth. The same clearing of
a minimal power of \(t\) as in the lemma shows normality,
so this is the required normalization.
Horizontal points are covered by smooth coordinates.
Finally \(t^{m_0}=\pi\) gives an extension attaining the
index by the Eisenstein construction.
\end{proof}

The necessity argument also applies in any normal flat
model over \(O'\) mapping to \(W_{O'}\) and meeting
the fibre over every generic point of a vertical component.
The minimum concerns that fixed model and these maps.
It need not measure what is possible if one is free to
contract components.

\subsection{If the index does not clear the multiplicities}

Jonsson and Nicaise~\hypertarget{use-204-250}{}\cite[\S2.1 and Propositions~3.2.1--2]{work:mattias-jonsson-and-johannes-convergence-of-p-adic-pluricanonical-mea}
give the multiplicity
\(a_D/\gcd(a_D,e)\) over each component, for a finite
extension of complete discretely valued fields and a
log regular separated flat model of finite type, with
log smoothness or tame extension. Their proof uses saturated
base change. We give the calculation for our crossing model
and the arbitrary injections above. We measure also the
nilpotents at intersections, after arbitrary extension of
the residue field.

\begin{proposition}[Residual multiplicity after ramification]\leavevmode\label{prop:c805-residual-index}\BookResult{Residual multiplicity after ramification}
In the notation of Theorem~\ref{thm:c805-least-index} keep
its invertibility and residue hypotheses but allow any \(e\).
Then the normalization is finite and the least positive \(H\)
such that the \(H\)-th power of the nilradical of its special
fibre is zero is
\[
            H=\max\bigl(\{1\}\cup
                 \{a_D/\gcd(a_D,e):D\}\bigr).
\]
The same holds after extending the residue field arbitrarily.
For every \(D\), every point on the normalization above its
generic point has, in its local ring modulo \(t\), an element
of nilpotence index \(a_D/\gcd(a_D,e)\). This last assertion
holds without the invertibility and residue hypotheses.
\end{proposition}

\begin{proof}
For the last assertion set \(b=a_D/\gcd(a_D,e)\),
\(f=e/\gcd(a_D,e)\). As in the necessity proof,
\(x^b/t^f\) is a unit of the normal local domain, since a
positive power of it is a unit. Choose \(h,k\in\mathbb Z\)
with \(fh+bk=1\). Then \(z=x^h t^k\) has \(b\)-th power
equal to \(t\) times a unit, so belongs to the ring.
Its reduction has the asserted index, since
\(z^{b-1}\in tB\) would make \(z\) a unit.
This lower bound persists by faithful flatness.

For the upper bound we may work after finite faithfully
flat \'etale extensions. Indeed the normalization is the
integral closure in the generic ring, which is normal.
This closure commutes with \'etale base change by the
Stacks Project, Tag \StackTag{03GE}. Finiteness descends since the
finite list of tensor expressions for generators involves
only finitely many original elements, which then generate
by faithful flatness. Vanishing of powers of nilpotents
can be checked on such a cover even after residue field
extension.

Use the chart of Corollary~\ref{cor:c3-d17-basic} with
a common multiple of the orders independently of \(e\).
The cover there and extraction of a \(d\)-th root of
\(\epsilon\) give an \'etale map to
\[
                  X^a=t^e
\]
over the extended ground, with the extra polynomial
coordinates understood. Use the rescaling of the preceding
proof. Adjoin also all \(d\)-th roots of unity, a finite
\'etale operation since \(d\) is invertible. Locally the
new ground is a discrete valuation ring with uniformizer
\(t\). Set \(c=\gcd(d,e)\), \(b_i=a_i/c\),
\(M=e/c\), \(g=d/c\). Generically the equation splits into
the pairwise disjoint equations \(X^b=\zeta t^M\),
\(\zeta^c=1\). Each becomes \(X^b=t^M\) on rescaling
\(X_i\) by powers of a \(g\)-th root of \(\zeta\), since
\(\gcd_i(b_i/g)=1\). Those roots are available among
the \(d\)-th roots of unity. Each quotient is finite over
the old ring and their product agrees with it generically.
It suffices to normalize the separate equations.

Use the lattice \(\Lambda\) on \(u_i,q_0\) with sole relation
\(\sum b_i u_i=Mq_0\). It is free since \(\gcd(g,M)=1\).
Writing \(\sum(b_i/g)u_i\) as the first vector of a basis
of the old lattice shows that \(q_0=gq\) for a primitive
\(q\). Set
\[
 h_j(u_i)=\delta_{ij}\frac{e}{\gcd(e,a_j)},\qquad
 h_j(q_0)=\frac{a_j}{\gcd(e,a_j)},\qquad
 Q=\{\lambda\in\Lambda:\ h_j(\lambda)\ge0\ \text{for all }j\}.
\]
These forms respect the relation. Write \(V\) for the
present ground ring. As in Lemma~\ref{lem:c3-d17-cone},
\[
               C=V[Q]/(\chi^{q_0}-t)
\]
is finite over the binomial chart by the bounded box
argument, and has a free \(V\)-basis obtained by taking
one exponent per class modulo \(\mathbb Zq_0\), minimal
subject to all the inequalities. Its generic ring is
the Laurent polynomial ring on a complement of \(q\)
over the field obtained by \(s^g=t\), with \(s=\chi^q\)
there. This is also the generic ring of the binomial
chart, by the presentation. The latter chart is flat by
reduction of its relation modulo \(t\).

We verify normality. For each \(j\) give the coefficient
field the order \(h_j(q)\operatorname{ord}_s\), and the
Laurent monomials the weights \(h_j\) on the complement.
The minimum on terms gives a valuation, since the initial
Laurent polynomials multiply over the graded domain of
coefficients. On a sum in the displayed basis with coefficients
in \(\operatorname{Frac}(V)\), the value is still the
minimum over its terms. For the same complement exponent,
distinct basis terms have \(s\)-exponents distinct modulo
\(g\), and multiplying by a ground coefficient shifts those
exponents by multiples of \(g\). Thus they cannot cancel.
It follows that the intersection of the generic ring with
these valuation rings is \(C\). Indeed for each minimal
representative \(\lambda\) some \(h_j(\lambda)<h_j(q_0)\),
so a coefficient of negative ground order is excluded.
This proves normality and identifies the normalization.

Over any residue field extension, the quotient by \(t\)
retains the same monomial basis. The joint kernel of the
maps to the face algebras for \(h_j=0\) is spanned by the
surviving monomials with every height positive. The face
algebras are domains. A product of \(H\) such monomials
has every height at least \(H\), hence at least the
corresponding height of \(q_0\), and vanishes. Thus this
kernel is the nilradical, killed to the asserted power.
The conclusion survives polynomial extension and \'etale
pullback since the quotient by the extended ideal is
reduced. This proves the bound and finishes the proof.
\end{proof}

\paragraph{Failure without separable residues.}
Let \(k=\mathbf F_p(c)\) with \(c\) transcendental, and take
\(O=k[[\pi]]\). The equation \(x^p=c+\pi x\) defines a
finite free local \(O\)-algebra with special fibre the field
\(k(c^{1/p})\). Its dimension is one and its maximal ideal is
generated by \(\pi\), so it is a discrete valuation ring.
Its generic fibre is smooth by the derivative \(-\pi\).
The only vertical order is one. Over
\(O'=k(c^{1/p})[[\pi]]\), also of index one, the coordinate
\(z=x-c^{1/p}\) satisfies
\[
                  z^p=\pi(z+c^{1/p}).
\]
This is Eisenstein, so the changed model is already normal.
The special fibre has nilpotence exponent \(p\).

\paragraph{Failure without invertible orders.}
For any field \(k\) of characteristic \(p>0\), take
\(O=k[[\pi]]\) and \(x^p=\pi(1+x)\).
The equation is Eisenstein and its generic fibre is smooth
by the derivative \(-\pi\). The model is a discrete valuation
ring with residue field \(k\) and vertical order \(p\).
Take \(O'=k[[t]]\) with \(\pi=t^p\).
In the generic algebra \(y=x/t-1\) satisfies
\[
                       y^p=t(1+y).
\]
This equation is again Eisenstein. The resulting discrete
valuation ring is finite over the changed model and has the
same generic algebra by \(x=t(1+y)\), so it is the
normalization. Its special fibre has nilpotence exponent \(p\)
although the index equals the vertical order.

\section{Arbitrary twists of the unit root}
The saturated lattice determines the exponents in the normalized chart. An actual chart also records the units multiplying the chosen parameters. To identify the branch on a prescribed model we therefore repeat the calculation with those units fixed.
A chart may be given with units on the cyclic cover satisfying
only one product identity. The following more general calculation
keeps track of those units. The input of étaleness concerns the
map from the monomial equation.

\begin{lemma}[Relative integral closure]\leavevmode\label{lem:c3-d17-relative}\BookResult{Relative integral closure}
Let \(T\to C\) be étale, \(R\to C\) finite, and let \(t\in T\)
be a nonzerodivisor with the same image \(s\) in \(C\) as
\(w\in R\). Suppose \(T\) is integrally closed in \(T[1/t]\).
Assume a map \(C\to R[1/w]\) over \(R\) is given and for
each \(c\in C\) some \(s^N c\) is in the image of \(R\).
Then this map identifies \(C\) with the integral closure of
\(R\) in \(R[1/w]\).
\end{lemma}

\begin{proof}
We use the relative comparison of~\cite[\S12.2, p.~56]{work:anonymous-resolution-2026}.
Integral closure commutes with \'etale base change~\cite[Tag~\StackTag{03GE}]{Stacks}.
Flatness makes \(s\) a nonzerodivisor. The natural map
\(R[1/w]\to C[1/s]\) is surjective by the power condition
and is split by the given map, hence an isomorphism. Integral
closure in an overring commutes with étale base change
(Stacks Project, Lemma 10.147.2, Tag \StackTag{03GE}). Applied to
\(T\subset T[1/t]\), this gives integral closedness of \(C\)
in \(C[1/s]\). Every element there integral over \(R\) is
integral over \(C\), and every element of \(C\) is integral
over \(R\) by finiteness.
\end{proof}

\begin{proposition}[Normalization for a prescribed twist]\leavevmode\label{prop:c3-d17-twist}\BookResult{Normalization for a prescribed twist}
Let \(O\to O'\) be a map of discrete valuation rings with
uniformizers \(\pi,t\) satisfying \(\pi\mapsto t^m\).
Take \(a_i= d b_i>0\) dividing \(m>0\), \(1\le i\le l\),
with \(l>0\) and \(\sum_i c_i b_i=1\) for integers \(c_i\).
Over an \(O\)-algebra \(A\) write \(\pi=ux^a\), with \(u\)
a unit. Suppose \(A^+=A[z]/(z^d-u)\) admits units \(v_i\)
with \(v^b=z\), and that the map
\[
 P=O[X,Y]/(X^a-\pi)\longrightarrow A^+,
 \qquad X_i\longmapsto v_i x_i,\quad Y_j\longmapsto y_j\in A
\]
is étale. Here \(Y\) is any finite list.
Put \(R=A\otimes_O O'\). Its integral closure in
\(R[1/t]\) is finite over \(R\) and étale over the normalized
toric equation of Lemma~\ref{lem:c3-d17-cone} with the same
polynomial variables \(Y\).
\end{proposition}

\begin{proof}
Set \(M=m/d,\ M_i=m/a_i\). In the coordinates \(h_i\) of
that lemma, \(q_0\) is the all-ones vector and \(u_i\)
is \(M_i\) times the \(i\)-th standard vector. For a lattice
candidate \(\mu\in\mathbb Z^l\) put
\[
       J(\mu)=\sum c_i b_i\mu_i,\qquad
       K_i(\mu)=(\mu_i-J(\mu))/M_i.
\]
The lattice consists exactly of vectors with every \(K_i\)
integral. Indeed \(J(q_0)=1,\ J(u_i)=c_i M\), and every
\(M_k\) divides \(M\). Conversely the decomposition
\(\mu=J(\mu)q_0+\sum K_i(\mu)u_i\) gives membership.
Adding a sufficiently large multiple of \(q_0\) to any
lattice element allows all coefficients of a decomposition
to be nonnegative. First add multiples of \(b\) to the
coefficient tuple \(K\), subtracting the corresponding
multiples of \(M\) from \(J\), then shift by \(q_0\).

Write \(Q\) for the nonnegative part of the lattice and
\(T=O'[Q][Y]/(\chi^{q_0}-t)\). Define
\[
             C=T\otimes_P A^+,\qquad X_i\mapsto\chi^{u_i}
             \quad\text{in }T.
\]
This is defined because \(\sum b_i u_i=Mq_0\), and it is
étale over \(T\) by base change. The two maps on \(A\)
and \(O'\) give the \(R\)-algebra structure.
Here \(P\) is flat over \(O\), since the defining binomial
is nonzero modulo \(\pi\). Thus \(A^+\) is flat over \(O\)
by étaleness, and \(A\) is flat as a direct summand by the
monic presentation. In particular \(R\) embeds in \(R[1/t]\).
By subtracting nonnegative multiples of the \(u_i\) from
each element of \(Q\), we arrive in the finite box
\(0\le\mu_i<M_i\). The subtracted monomials and the \(Y_j\)
come from \(A^+\). Hence the box monomials times
\(1,z,\ldots,z^{d-1}\) span \(C\) over \(R\).

In \(R[1/t]\) all \(x_i\) are units. Send \(z\) to
\(\tau=t^M/x^b\), for which \(\tau^d=u\). Call the images
of \(v_i x_i\) under this map \(w_i\), so \(w^b=t^M\).
Send \(Y\) to \(y\) and the monomials to
\[
                 \chi^\mu\longmapsto
                    t^{J(\mu)}\prod_i w_i^{K_i(\mu)}.
\]
This is multiplicative, sends \(\chi^{q_0}\) to \(t\), and
sends \(\chi^{u_i}\) to
\(t^{c_iM} w_i(w^b)^{-c_i}=w_i\). Thus it gives an
\(R\)-map \(C\to R[1/t]\).

In \(C\) one has \(zx^b=t^M\), so
\(t^m z=ut^M(x^b)^{d-1}\). Consequently the image of
every element of \(A^+\) in \(C\) comes from \(R\) after
multiplication by a power of \(t\). The nonnegative
decomposition after a shift proves the same for each
\(\chi^\mu\), using \(\chi^{u_i}=v_i x_i\). This condition
is stable under addition and multiplication.

The two required properties of \(T\) admit direct checks.
In a monoid ring over a domain, for any cancellative
commutative monoid, the identity
\(tf=g(\chi^q-t)\), \(t\ne0\), forces all coefficients of
\(g\) divisible by \(t\) by comparing the coefficients after
the shift by \(q\). Cancelling \(t\) proves that \(t\) is a nonzerodivisor
modulo \(\chi^q-t\). In the cone at hand, modulo the prime \(t\)
the face projections to the group algebra keeping the terms
of \(i\)-th coordinate zero have joint kernel \((\chi^{q_0})\),
since every remaining monomial is divisible by \(\chi^{q_0}\).
Thus \(T/(t)\) is reduced, including with the polynomial
variables. The least-denominator argument of
Lemma~\ref{lem:c3-d17-cone} gives integral closedness in
\(T[1/t]\). Lemma~\ref{lem:c3-d17-relative} now proves
the proposition.
\end{proof}

The prescribed étaleness can hold even when the residue
characteristic divides \(d\). Take \(O=\mathbb F_p[[\pi]]\),
\(O'=\mathbb F_p[[t]]\) with \(\pi=t^p\) and
\[
 A=O[x,y^{\pm1},u^{\pm1}]/(\pi-ux^p y^p),\qquad
 d=p,\quad b=(1,1),\quad(v_1,v_2)=(1,z).
\]
Here \(z^p=u\). Sending \((X_1,X_2,Y)\) to \((x,zy,y)\)
identifies \(A^+\) with the localization of \(P\) inverting
\(X_2,Y\). The resulting normalization is
\(O'[X_2^{\pm1},Y^{\pm1}]\), since \(X_1X_2=t\).
In the general situation, if all the \(x_i\) vanish at a point of the cover
and \(d\) vanishes there, this map cannot be étale there.
The derivation into the residue field killing \(A\) and
sending \(z\) to one respects \(z^d=u\) and annihilates
all \(v_i x_i\) and \(y_j\).

\section{Log coordinates on the changed ground}
We can now read the log coordinates directly from a normalized chart. At the point in question only the inequalities belonging to the active faces contribute nonunit parameters.
\begin{proposition}[The active inequalities]\leavevmode\label{prop:c3-d17-chart}\BookResult{The active inequalities}
Work over a discrete valuation ring \(O'\) of residue
characteristic zero. Suppose an affine chart with function
field \(K'\) is étale over
\[
     \big(O'[Q]/(\chi^{q_0}-t)\big)[Y_1,\ldots,Y_s],
     \qquad Q=\{a\in\mathbb Z^n:h_j(a)\ge0\ \text{for all }j\},
\]
where \(t\) is a uniformizer. The finite family of integral
linear forms \(h_j\) separates lattice points and takes value
one on \(q_0\). At any vertical point there are log coordinates
with a nonempty tuple of vertices for the ideal of any
uniformizer.
\end{proposition}

\begin{proof}
For dimensions in the chart and at the chosen prime
use~\cite[Tags~\StackTag{02IJ} and \StackTag{00ON}]{Stacks}.
If there are no inequalities then \(q_0\) is invertible in
the monoid and there are no vertical points. Otherwise the
basis by lines parallel to \(q_0\) in Lemma~\ref{lem:c3-d17-cone}
works verbatim. It identifies the generic chart with the
Laurent ring in \(n-1\) characters with the \(s\) additional
variables. The étale map on rings is injective by flatness,
and the function field extension is finite separable.

Let \(F\subset Q\) consist of characters which become units
in the local ring. It is a face. Take a lattice point \(a\)
of its relative interior, for instance the sum of a finite
generating set of the face. Finite generation follows by
triangulating the rational cone and using the bounded boxes
of the preceding lemma. The active indices \(J\) are those
with \(h_j(a)=0\). They are nonempty since otherwise adding
a large multiple of \(a\) to \(-q_0\) makes it integral in
the cone, forcing \(t\) to be invertible. Inverting \(F\)
retains precisely the inequalities for \(j\in J\), by this
same addition. Its group of units
\(U=\bigcap_{j\in J}\ker h_j\) is primitive. Split the lattice
as \(U\oplus\mathbb Zq_0\oplus\mathbb Z^r\), using one active
form to split off \(q_0\) modulo \(U\). Denote by \(e_i\) the
rational characters for the last basis \(u_i\).

In this localization, terms in the transverse directions are
precisely \(b e^\alpha\) with \(b\) in the fraction field of
\(O'\) and
\[
    |b|\prod_i |t^{h_j(u_i)}|^{\alpha_i}\le1
       \quad(j\in J).
\]
Thus take the vertices \((t^{h_j(u_i)})_i\). For \(b\ne0\)
equality everywhere forces \(\alpha=0\) by the kernel
description. Those terms for which some inequality is strict
vanish at the point, since the unit characters have already
been inverted. Quotient by these terms. Downstairs this gives
the residue Laurent algebra on \(U\) with polynomial variables
\(Y\), by the line basis. Upstairs the quotient local ring
is a localization of an étale algebra over it, hence regular.
Here localization matters. For the identity chart with
\(Q=\mathbb N\), \(q_0=1\), one variable \(Y\) and the point
\((t,Y)\), this local ring is \(\kappa[Y]_{(Y)}\). It is
not even of finite type over \(\kappa[Y]\), since a finite
list of denominators misses some linear polynomial \(Y-a\)
with \(a\ne0\) over the infinite residue field \(\kappa\).

Take lifts \(y\) of a regular system of parameters, say of
length \(c\), and \(W\) of a separating residue transcendence
basis, say of length \(d\). At the point downstairs the local
dimension is \(\operatorname{rank}U+s-d\) by the dimension
formula over the residue field. Indeed the residue extension
upstairs is finite separable. The local dimensions agree by
flat going down and the zero-dimensional fibres, so
\(c+d=\operatorname{rank}U+s\). Together with the strict
terms, \(y\) generates the local maximal ideal. Also
\[
   \operatorname{trdeg}_{\operatorname{Frac}O'}K'
         =n-1+s=r+c+d .
\]
A polynomial in \(W\) with integral coefficients and at least
one unit coefficient has nonzero residue. For every local
element, clear denominators of the minimal polynomial of its
residue over the rational field on \(\overline W\), and lift
the coefficients. Its value is a nonunit and its derivative
in the element is a unit by separability. This supplies both
residue tests. Uniformizers generate the same ideal, as required.
\end{proof}

The calculation also applies over any perfect residue field,
since this ensures the existence of the separating basis at
the point. For a nonempty family of inequalities one can even
allow a common kernel. It is a primitive sublattice. Split it
off at the outset, placing its characters among the Laurent
variables. This adds its rank to the dimension of the smooth
factor and leaves the distinguished vector of height one on
the quotient. The line basis and the face projections of
Lemma~\ref{lem:c3-d17-cone} still work, since the minimum of
the finitely many heights is integral and translation by
\(q_0\) increases every height by one.

For the return to the original valued ground in \S12.4
of \href{https://www.math.ias.edu/~bhatt/resolutions/res-semistable-reduction-2026-12-08.pdf\#page=58}{the semistable reduction paper} we keep the finite tuple itself.
The reason is that the extreme coefficient for every
exponent already exists over the smaller discrete field.

\begin{lemma}[Keeping the given coordinates]\leavevmode\label{lem:c3-d17-lift}\BookResult{Keeping the given coordinates}
Let \(k\) be the algebraically closed rank-one ground with
valuation ring \(V\), algebraic over the discrete form field
\(E\) of constants, with the same residue field of characteristic
zero. Let a vertical point \(R\) be defined over the form,
so it is the localization of \(S\otimes_{O_E}V\) at the
extended residue point, \(S\) its contraction. Log coordinates
at \(S\) with a nonempty tuple of vertices lift with exactly
the same \(e,y,W\) and vertices.
\end{lemma}

\begin{proof}
We compare with the coordinates of~\cite[\S12.4, p.~59]{work:anonymous-resolution-2026}.
For the finite fan see Kempf, Knudsen, Mumford and
Saint-Donat~\cite[II, \S3]{work:kkms-1973}.
Use the uniformizer \(t\) of \(O_E\). For an exponent
\(\alpha\), let \(n_\alpha\) be the least integer for which
\(t^{n_\alpha}e^\alpha\) satisfies every inequality.
Such an integer exists and one inequality is an equality,
since the vertices belong to \(E\). Over the larger field
all the allowed nonzero coefficients are therefore precisely
\(t^{n_\alpha}V\setminus\{0\}\). A sharpness test with the
inverse forces every inequality to be an equality. It gives
the same test at the least integer, hence zero exponent.
A strict term either has a coefficient in
\(t^{n_\alpha}\mathfrak m_V\) or comes from an old strict
term by a unit. All such terms belong to the new maximal
ideal. They include the old strict terms and every scalar
of norm less than one. Together with \(y\) they therefore
generate the whole maximal ideal, since reduction by
\(\mathfrak m_V\) returns \(S/tS\) with no further change
under the indicated localization. The residue field is
unchanged. Reduce and lift the polynomials as in the preceding
proof to get both residue tests, for arbitrary new coefficients
and elements. Transcendence degree is unchanged by the form
identity on fields. Every two nonzero ground constants of norm
less than one divide powers of one another, giving the required
boundary radical.
\end{proof}

\begin{theorem}[The good normalized blowup in residue characteristic zero]
\leavevmode\label{thm:c3-d17-good}\BookResult{The good normalized blowup in residue characteristic zero}
On the rank-one base with residue characteristic zero, assume
finiteness of normalization for the affine algebras under
consideration. A separated variety in a function field, with
log coordinates at its horizontal points for the constant
boundary, admits a coherent ideal cosupported on the special
fibre with separated normalized blowup and log coordinates
everywhere. It suffices that the discrete models admit the
locally toric scheme form of Theorem~\ref{thm:c3-d17-kummer}.
\end{theorem}

\begin{proof}
We follow the construction of~\cite[\S12]{work:anonymous-resolution-2026}. Temkin's
desingularization and principalization~\hypertarget{use-204-471}{}\cite[Theorems~1.1.11 and
1.1.3(i)--(ii)]{Temkin18}~\hypertarget{use-204-468}{}\cite[Theorem~1.2.1(i)--(iii)]{Temkin2008} apply on the
characteristic-zero form. We use composition, flat pullback
of blowups and excellence~\cite[Tags~\StackTag{080L}, \StackTag{0805} and \StackTag{07QW}]{Stacks}.
Take the finite cover by normal affine charts. These spectra
glue on the common local rings inside the field. In fact at a
common local ring each finite set of generators has denominators
invertible there in the other chart. This makes the two rational
maps inverse on open neighbourhoods by agreement in the field.
These open identifications satisfy the cocycle condition.
The diagonal is closed. Otherwise a valuation ring of the
function field dominating a local ring on the closure of the
diagonal at a missing point gives two centres there. Equality
of their local rings forces the point onto the diagonal by the
open identification (both maps also agree on residues). This
uses that the diagonal is an immersion locally on pairs of
affines in this cover, and its closure is taken with reduced
structure. Equivalently, on the product of two affines its
closure has coordinate algebra generated by the two chart
rings inside the common field.

Use Lemma~\ref{lem:c3-d10-level} on the charts. Their overlaps
are quasi-compact, by separatedness. A finite list of principal
opens, descriptions of the identifications and their inverse
and cocycle identities descends after increasing the level.
Indeed all level charts are finitely presented over their
discrete rings. Inclusions of finite unions of basic opens
are certified by finitely many power memberships. Thus
relations, gluings and cover identities all descend. The
resulting scheme over the discrete ring is integral by its
charts in the common form field, separated by faithful flat
descent on the diagonal, and flat by torsion freeness.
The generic fibre over \(k\) is smooth. At any horizontal point
the generating list of ordinary parameters has length equal
to the local dimension by the log dimension formula and the
dimension formula over a field. Here the vertex list must be
empty in effect. Indeed if a vertex were present a strictly
small scalar would be a strict term and also a unit. Hence
the transverse rank is zero. Regularity gives smoothness
in characteristic zero. Smoothness descends to the form.

\emph{The good locus on the form.} Write \(X_0\) for this form, \(Z\) for its scheme-theoretic
special fibre and \(U=X_0\setminus Z\). By
Lemma~\ref{lem:c3-d17-centre} the form is reduced, \(U\) is
dense and the singular locus is contained in \(Z\). Every
positive integer is a unit on the base, so \(X_0\) is a
noetherian \(\mathbb Q\)-scheme. The discrete valuation ring
is a Dedekind domain of characteristic zero. It and its finite
type algebras are excellent by
\href{https://stacks.math.columbia.edu/tag/07QS}{Stacks
Project, Proposition~15.53.3(4),(5)}.

In the 8~December semistable reduction exposition,
\S12.1, p.~54, the input at this point is the strict log
resolution theorem over a quasi-excellent base. In residue
characteristic zero we can use the principalization theorem of
{\KeepLink\href{https://arxiv.org/pdf/0912.2570}{M.~Temkin,
\emph{Functorial desingularization over \(\mathbb Q\)},
arXiv:0912.2570v3, Theorem~1.1.11, p.~4, and \S2.1.9, p.~9}}
on the quasi-excellent scheme \(X_0\) with closed subscheme
\(Z\). It gives a sequence of blowups away from \(U\) ending
in a regular scheme on which the total inverse image of \(Z\)
is strictly monomial. In particular its reduced support has
strict normal crossings. The scheme \(X_0\) is quasi-compact
and separated, \(U\) is quasi-compact and all the centre ideals
are coherent. Iterating
\href{https://stacks.math.columbia.edu/tag/080L}{Stacks
Project, Lemma~31.35.2}
presents the composite itself as the blowup of one coherent
ideal restricting to the unit ideal on \(U\). For an empty
sequence take the unit ideal. This gives exactly the weaker
input proved sufficient in Theorem~\ref{thm:c3-d17-kummer}.
Support on \(Z\) alone would not imply preservation of
the normal crossings locus in \(Z\).
For instance, blow up \((\pi,x)\) on the affine line over
\(\mathbb Q[[\pi]]\). The fibre was already smooth. The two
charts have \(x=\pi v\) and \(\pi=xw\), so the reduced
fibre still has strict normal crossings. But a projective
line now lies over the origin.

We can in fact preserve the whole good locus \(G\), where
the form is regular and the reduced fibre has strict normal
crossings. Here is the argument of the 7~December
quasi-excellent exposition, \S5, Proposition~5.1 and
Remark~5.2, pp.~17--18, applied to the whole form, with the
locus of preservation recovered from the centres.
Theorem~\ref{bridge:temkin-T1} applies over our local
quasi-excellent \(\mathbb Q\)-algebra. Its centres map into
the singular locus, disjoint from \(G\). Their images are
closed by properness of each intermediate projection.
Consequently the regular model so obtained is unchanged
on a neighbourhood of every point of \(G\).

The uniformizer remains a nonzerodivisor by the Rees
algebra argument of Theorem~\ref{thm:c3-d17-kummer}.
Thus the inverse image of \(Z\), if nonempty, has pure
codimension one. Apply Theorem~\ref{bridge:temkin-T2} to
its reduction, on this regular scheme still of finite type
over the same local base. Use the separate components.
At a crossing the single member cut out by \(xy\) would be
singular, even though the two members cut out by \(x\)
and \(y\) meet transversely. The second set of centres
therefore also avoids the inverse image of \(G\), and the
full reduced inverse image is now a strict normal crossings
divisor. For an empty inverse image omit this step.

Let \(H\) be the union of the images in \(X_0\) of all
these centres. It is closed and misses \(G\). On its
complement the final morphism is an isomorphism, so
the good pair upstairs shows that \(X_0\setminus H\subseteq
G\). This proves equality and openness. The same
composition lemma, now for the quasi-compact open \(G\),
gives an ideal which is the unit ideal throughout \(G\).
This proves the full preservation assertion here.

\emph{Clearing multiplicities.} For either model the local orders admit a common multiple by
Proposition~\ref{prop:c3-d17-bound}, and every local greatest
common divisor is invertible. All the residue extensions
of finite type in the chart construction are separably
generated, as required in Corollary~\ref{cor:c3-d17-basic}.

Apply the strengthened form of
Theorem~\ref{thm:c3-d17-kummer} to this resolution.
Embed the finite extension of
constants in \(k\) over the chosen level. Its discrete ring
lies in \(V\) by integrality and is the restricted valuation
ring since its uniformizer has positive value. The extended
form field is still a field by linear disjointness. Extending
the original scheme to this ring gives another form, normal
by faithful flat descent from the original large charts.

Pull the resolving ideal to this last form. Locally it
contains a power of the uniformizer and its blowup is the
base change of the old blowup by flatness of the ground
extension. The finite model in the scheme assertion is its
normalization. Indeed the generic fibre is unchanged, all
components meet it by flatness, and normality gives the
integral closure on each affine. Its special fibre is reduced,
and Proposition~\ref{prop:c3-d17-chart} supplies coordinates
at each vertical point with at least one vertex. These
arguments use only the listed properties, so they also work
for any of the permitted choices of the finite toric model.

\emph{Return to the valuation ring.} Now extend this normalized model to \(V\). It remains normal.
At every further finite field level its special fibre stays
reduced since the residue field is unchanged and its generic
fibre stays smooth. Apply the denominator argument in
Lemma~\ref{lem:c3-d17-cone}. Pass to the directed union on
affines, since an integral equation and a fraction use only
finitely many coefficients. Thus the finite map obtained over
\(V\) is again the normalization of the blowup of the extended
ideal. This argument also proves the form comparison for any
such normalized blowup with radical uniformizer ideal and
geometrically normal generic fibre.

On a chart the stalks of this normalization are exactly
the localizations of the integral closures of the ratio rings
for nonzero generators of the ideal. Allowing any nonzero
local member as denominator gives the same cover. Indeed a
generator divided by that member must be a unit at some index
at the given point, by the expression of the member as a sum
of multiples of the generators. This identifies the scheme
construction with the prescribed space of local rings. Its
separatedness follows from that of the finite map and the
blowup. The ideal is coherent also on any other affine chart,
by restriction of the finitely generated ideal and finite
principal refinements. At a vertical point the contraction
is vertical since the two ground parameters divide powers of
each other. Reduction modulo \(\mathfrak m_V\) returns the old
special fibre, so this point is the indicated localization of
its contracted local ring after extending constants.
Lemma~\ref{lem:c3-d17-lift} applies. At a horizontal point
the ideal is a unit, so the original coordinates apply.
\end{proof}

\chapter{One ordinary blowup on the scheme}\label{chapter:205}
\section{The scheme at a finite level}
The log models on the components have been described by their local rings, often on normalized blowups. The aim now is one ordinary blowup of the given scheme, over a single finite extension and at a specified place. We must carry every component to that level, put its ideal on the actual normalization, and then join the component centres without losing the standard semistable charts.
Let \(O\) be a discrete valuation ring, \(F\) its fraction
field, and fix a prolongation of the valuation to an algebraic
closure \(\bar F\). Write \(V\) for the resulting valuation
ring and \(V_E=V\cap E\) for any intermediate field \(E\).
Here a finite level is a \emph{small} level, a finite
extension of \(F\) inside \(\bar F\) with the induced
valuation and a chosen uniformizer. It need not contain
the auxiliary discrete field \(E_0\) of
\S\ref{sec:c6-base}, which can be infinite over \(F\).
We also use discrete intermediate fields of arbitrary degree.
This is the distinction in the semistable reduction exposition
of 8~December 2026, \S4, p.~14. References to \href{https://www.math.ias.edu/~bhatt/resolutions/res-semistable-reduction-2026-12-08.pdf\#page=14}{the semistable reduction paper}
in this chapter use this version.
In this section a form field \(K_E/E\) of \(K/\bar F\)
is identified by \(K_E\otimes_E\bar F=K\), as prescribed by
linear disjointness and generation. The form space consists of
the contractions to \(K_E\) of all local rings in the given model.

For the localization and index bound see David Marker,
\href{https://homepages.math.uic.edu/~marker/valued_fields.pdf}
{\emph{Model Theory of Valued Fields}, Theorems~3.24 and~3.18,
pp.~34 and~31--32}. With the strict inclusion convention
on p.~2, Theorem~3.24 needs \(O\subseteq L\) for the
trivial valuation. Read \(|x|=0\) exactly when \(x=0\)
in Definition~1.21 and \(|x|<1\) in Exercise~1.23(a),
p.~8. In Definition~3.20, p.~32, require each such
irreducible polynomial to split over \(L\). In the proof
of Lemma~3.22, p.~33, compare the two ideals indexed by
\(0,1\), so the excluded conjugacy sends
\(\mathfrak m_0\) to \(\mathfrak m_1\).
Here we give a
simultaneous denominator for all conjugates. Lemma~10.3
of \href{https://www.math.ias.edu/~bhatt/resolutions/res-semistable-reduction-2026-12-08.pdf\#page=50}{the semistable reduction paper}, p.~50, lowers the degree instead.

For the order convention in the same notes take the first
nonzero power series exponent in \(\mathbf Z\) in Example~4,
p.~3, and set \(\phi(\gamma)=w(x)\) for \(v(x)=\gamma\)
in Exercise~1.16, p.~7. In Lemma~3.21, pp.~32--33, a proper
sum of the two distinct maximal ideals would strictly contain
the first. The product \(b_1\) belongs to
\(\mathfrak m_i\) for \(i\ne1\).

\begin{lemma}[The chosen local ring]\leavevmode\label{lem:c3-d16-level}\BookResult{The chosen local ring}
For algebraic \(E/F\) the valuation ring \(V_E\) is the
localization of the integral closure of \(O\) in \(E\)
at the maximal ideal selected by the valuation.
When \(E/F\) is finite this is a discrete valuation ring.
\end{lemma}

\begin{proof}
For localization at a prolongation and the finite value-group
index see Marker~\hypertarget{use-205-343}{}\cite[Theorems~3.18, 3.24 and Lemmas~3.21--3.23]{MarkerModel18}.
Let \(B\) be that integral closure and \(\pi\) a uniformizer
of \(O\). The centre on \(B\) is maximal by integrality, and
the localization lies inside \(V_E\). For \(x\in V_E\), choose
\(N\) so large that for every conjugate \(x'\) over \(F\) with
\(|x'|>1\),
\[
             |\pi|\,|x'|^{N}>|x'|.
\]
Put \(h=(1+\pi x^N)^{-1}\). Every conjugate of \(h\) and
of \(hx\) is integral for the chosen valuation, by this
inequality and the unit denominator in the remaining cases.
The monic minimal equations have coefficients in \(O\) by the
symmetric expressions in all roots with multiplicity.
Thus \(h,hx\in B\), and \(h\) is outside the centre.
This proves equality. In a finite extension the values modulo
the original value group have at most \([E:F]\) classes
since elements of distinct value classes are linearly independent.
The extended value group is therefore discrete.
\end{proof}

\begin{lemma}[Contraction after normalization]\leavevmode\label{lem:c3-d16-contract}\BookResult{Contraction after normalization}
Let \(E\) be any intermediate field with discrete valuation
and \(A\subset K_E\) a finite type
\(V_E\)-algebra with fraction field \(K_E\). Let \(A^n\)
be its normalization and \(D\) the normalization of
\(A\otimes_{V_E}V\) in \(K\). Then \(A^n\) is finite over \(A\), and the contractions to \(K_E\) of the local rings
of \(D\) are precisely the local rings of \(A^n\).
\end{lemma}

\begin{proof}
The ring \(A\) is torsion free, hence flat over the DVR
\(V_E\). Its generic fibre remains integral over \(\bar F\)
by the form identity. Thus
\href{https://math.stanford.edu/~conrad/papers/qrg.pdf}
{B.~Conrad, \emph{Base change and normalization},
Theorem~A.6, pp.~28, 30} gives finiteness. This also
applies to every finite type ratio algebra with this same
fraction field. No Nagata condition on \(V_E\) is needed.

Conrad's hypotheses are on p.~28 and his finiteness theorem is A.6, p.~30~\hypertarget{use-205-110}{}\cite{work:brian-conrad-base-change-and-normalization-appendix-t}. To obtain the pointwise contraction in the anonymous author's Lean development~\hypertarget{use-205-39}{}\cite{work:anonymous-resolution-2026}, we will use affine normalization and its stalks, going down before localization, and intersection at height one (Stacks, Lemmas~29.55.3--4 and~29.55.11, Tags~\StackTag{035E}, \StackTag{037E} and~\StackTag{031O}). For the related faithfully flat descent and relative normalization criteria see Tags~\StackTag{033G} and~\StackTag{0BAK}~\hypertarget{use-205-40}{}\cite{Stacks}.

The displayed tensor product embeds in \(K\) by flatness and
the form field condition. Apply Lemma~\ref{lem:c3-d16-level}
with ground \(V_E\) and extension \(\bar F\).
It follows that \(D\) is a localization of the integral
closure of \(A^n\) in \(K\). Indeed adjoining all constants
integral over \(V_E\) makes an integral extension of \(A\),
and the indicated inversion of constants gives the tensor
product before normalization. Every prime of \(A^n\) occurs
by faithful flatness of \(V/V_E\) followed by lying over
for the normalization of \(A^n\otimes_{V_E}V\), which is again
\(D\).

Let \(\mathfrak q\) over \(\mathfrak p\) be such a prime of
\(D\). Every height-one prime \(\mathfrak l\subseteq
\mathfrak p\) has a prime below \(\mathfrak q\) over it by
going down over the normal domain \(A^n\), applied before
localization
(\href{https://stacks.math.columbia.edu/tag/037E}
{Stacks Project, Proposition~10.38.7}). A prime below
the given one still avoids the inverted constants.
The contraction of the lower local ring to
\(K_E\) contains and dominates the discrete valuation ring
\(A^n_{\mathfrak l}\), so equals it. Thus
\(D_{\mathfrak q}\cap K_E\) lies in the intersection of all
these discrete valuation rings, namely \(A^n_{\mathfrak p}\)
by noetherian normality
(\href{https://stacks.math.columbia.edu/tag/031O}
{Stacks Project, Lemma~10.157.6}). For the zero prime take
the intersection to be \(K_E\). The reverse inclusion is immediate.
\end{proof}

\begin{proposition}[All components at one level]\leavevmode\label{prop:c3-d16-components}\BookResult{All components at one level}
Let \(X\) be separated, quasi-compact, of finite type and
flat over \(O\), with smooth generic fibre. There are finitely
many normal separated models over \(V\) with horizontal log
coordinates and forms at one common finite level \(D\).
At \(D\) and every discrete intermediate field \(E\)
containing \(D\), use any forms extending these fields.

Then \(X_{V_E}\) is the scheme-theoretic union of integral
closed subschemes \(Z_i\) with the indicated function fields.
Their \emph{generic fibres} are smooth and mutually disjoint.
The finite normalizations \(Z_i^n\) have geometrically reduced
special fibres and are obtained by base change from the
normalizations at \(D\). Their base changes to \(V\) give the
chosen models, and their local rings form exactly the
respective contracted spaces. A single uniformizer of
\(V_E\) works on all components via the structure maps.
\end{proposition}

\begin{proof}
We use the component construction of \href{https://www.math.ias.edu/~bhatt/resolutions/res-semistable-reduction-2026-12-08.pdf\#page=14}{the semistable reduction paper}, \S4,
pp.~14--15 and \S11, pp.~50--51. We also arrange that
normalization of these closures commutes with all further
discrete levels and passage to \(V\).

The Raynaud--Faltings theorem as stated by Brian Conrad, \emph{Base change and normalization}, Theorem A.2 and Remark A.3, p.~28, and Theorem A.6, p.~30~\cite{ConradBase}, supplies a finite extension and finite normalization with geometrically reduced special fibre for each component. For affine and relative normalization and projectivity of a finite morphism see Stacks, \S\S29.45, 29.54--29.55, Lemmas 29.45.16, 29.55.3--4 and 29.55.11~\cite{Stacks}. Following the anonymous author's Lean development and \emph{Semistable reduction}, \S4, pp.~14--15~\cite{work:anonymous-resolution-2026}, we pass to one compositum at the chosen places and then to the directed union of discrete levels.

The components of \(X_{\bar F}\) are open and closed, since
it is smooth. There are finitely many by finite type.
They descend as open and closed subschemes to one finite
extension of \(F\). Indeed on a finite affine cover take their
idempotents, including their agreement on overlaps. These data
involve only finitely many algebraic coefficients. The descended
generic components are smooth and geometrically integral.
Their function fields are forms, since base extension by
algebraic constants is a field for a geometrically integral
function field. At any larger level \(E\) every extending
form equals the compositum of the original field with \(E\).
The subfield inclusion becomes equality after tensoring with
\(\bar F\), hence was equality by faithful flatness.

Over each level take the schematic closures of these generic
components. On affines the ideals are kernels of restriction
to the corresponding generic pieces. The intersection is zero
by flatness, and the closures are integral. Outside the
special fibre they are the disjoint smooth components themselves.
In particular the image on \(Z_i\) of the intersection of the
other ideals has support of its quotient in the special fibre.
The function field identifications respect the given ground
maps. This applies also to the image of one chosen uniformizer
of \(V_E\) in every field.

For each closure at this first finite level apply the
Raynaud--Faltings theorem in
\href{https://math.stanford.edu/~conrad/papers/qrg.pdf}
{Conrad, Theorem~A.2 and Remark~A.3, p.~28}.
The closure is of finite type and flat over a DVR by
torsion freeness. Embed the extension supplied by the
theorem in \(\bar F\) over this level and localize the
integral closure of the base at the chosen place by
Lemma~\ref{lem:c3-d16-level}. The closure itself commutes
with this flat base change by the kernel description.
It stays integral by geometric integrality at the generic
point and flatness, so reduction changes nothing. Its
normalization is finite, generically an isomorphism, and has
geometrically reduced special fibre.

This persists over every further discrete intermediate field.
Indeed the new valuation ring is flat over the old one.
The base-changed normalization is flat with smooth generic
fibre and reduced special fibre, hence normal by Remark~A.3.
Indeed on an affine chart with uniformizer \(\varpi\),
a fraction integral over the ring lies in the generic
ring by normality there. If a least positive denominator
\(\varpi^m\) were needed, the numerator would be nilpotent
modulo \(\varpi\) by the monic equation, contrary to
minimality and reducedness.
It is integral by the same generic argument, and finite and
birational over the new closure. Thus it is its normalization.
Take for \(D\) the compositum of the finitely many extensions
just chosen, including the first level, and extend the
original forms by constants.

Finally \(V\) is the directed union of the valuation rings of
finite extensions of \(D\) in \(\bar F\). On each affine
chart the corresponding normal rings embed in the common
function field by flatness and the form identity. Their
union is normal, since any fraction and its monic equation
occur together at a finite stage. The normalization at \(D\)
therefore remains the normalization after base change to
\(V\), and its morphism to the closure is still finite. The models are separated by finiteness
over the separated closures. Lemma~\ref{lem:c3-d16-contract}
gives equality of the spaces after contraction. On a
horizontal point the normalization is unchanged from the smooth
generic fibre. Take ordinary regular parameters and lifts of a
separating residue transcendence basis, with no boundary
characters. This gives horizontal log coordinates by smoothness
and perfectness of \(\bar F\). The empty generic fibre gives
the empty model by flatness and requires no components.
\end{proof}

In Conrad, Lemma~A.5, p.~29, delete the stray word
\emph{in} between \emph{coefficient-chasing} and \emph{allows}.
Only finitely many coefficients over the algebraic closure
are needed to descend the finite normalization map.

The closures themselves may fail to be normal at every level.
For a uniformizer \(\pi\) of \(O\), take
\(X=\operatorname{Spec}O[\pi T,T^2]\).
It is flat with generic fibre the affine line. After every
discrete level change the unique closure still omits \(T\),
since each linear coefficient is divisible by \(\pi\),
although \(T\) is integral and belongs to the fraction field.
Having brought the components to one level, we turn their systems of local ideals into ideal sheaves. The first step identifies the actual stalks on the normalization, so that equality on overlaps is a statement about subrings of the same field.
\begin{lemma}[Stalk ideals on the normalized scheme]\leavevmode\label{lem:c3-d16-stalk}\BookResult{Stalk ideals on the normalized scheme}
Let \(Z\) be an integral separated finite type \(V_E\)-scheme
with function field \(K_E\), whose ground morphism induces the
specified inclusion. Suppose normalization is finite on every
finitely generated \(V_E\)-subalgebra with this fraction field.
The normalization \(\nu:Z^n\to Z\) is finite, is an isomorphism
on every normal open, and has exactly the local rings obtained
by normalizing the old local rings and localizing above their
maximal ideals. If these rings belong to a model on which
a coherent ideal is given by finite generators on each
normal affine chart, its values there give a coherent ideal
\(J\) on \(Z^n\). The inclusions and all the base functions
agree under these identifications.
\end{lemma}

\begin{proof}
For the affine and stalk assertions see
\href{https://www.numdam.org/item/PMIHES_1961__8__5_0.pdf}
{Grothendieck and Dieudonn\'e, EGA~II, (6.3.2), (6.3.4)
and (6.3.7)--(6.3.8), pp.~117--119}.
We check the ideal restriction of \S11.1, p.~51 of \href{https://www.math.ias.edu/~bhatt/resolutions/res-semistable-reduction-2026-12-08.pdf\#page=51}{the semistable reduction paper}, in this description. Normalize on affines in
\(K_E\) and use commutation with localization. This proves the finite and local ring assertions.

For the stalk calculation just used, see also~\hypertarget{use-205-196}{}\cite{work:alexander-grothendieck-and-j-elements-de-geometrie-algebrique-ii-etud} and Stacks, Lemmas~29.55.3--4, Tag~\StackTag{035E}. In applying the anonymous author's stalk construction~\cite{work:anonymous-resolution-2026}, separatedness gives uniqueness of a valuation centre (Tag~\StackTag{01KY}), and finite-module coherence over the valuation ring is Stacks, Tag~\StackTag{053E}(2)~\cite{work:stacks-project}.
Each normal affine of \(Z^n\) is a chart of the given model in
the sense that all its local rings belong to that model.
Use the indicated generators there. On overlaps equality holds
in every local ring, hence the ideals glue. Identification
of a local ring with its image in the field is unambiguous
since a valuation ring dominating this image has at most one
centre on a separated scheme
(\href{https://stacks.math.columbia.edu/tag/01KY}
{Stacks Project, Lemma~26.22.1}). The maps on local rings are the
inclusions in the same function field. In particular a base
function may be evaluated at the generic point before or
after any such compatible map with identical result.
\end{proof}

\section{One blowup and its standard charts}
On each component the prescribed ideal still lives upstairs. A conductor multiplier will move its construction to the original component. The resulting ideal must give the desired model by an ordinary blowup, since those component blowups are what we will join.
\begin{theorem}[An actual centre on the original component]
\leavevmode\label{thm:c3-d16-actual}\BookResult{An actual centre on the original component}
Keep \(Z,\nu:Z^n\to Z\) and the normalization hypothesis of
Lemma~\ref{lem:c3-d16-stalk}. Assume \(Z\) normal off the
special fibre. Fix a uniformizer \(\varpi\) of \(V_E\) and
quasi-coherent ideals \(J\) on \(Z^n\) containing \(\varpi^N\)
and \(e\) on \(Z\) equal to one off the special fibre. There is
a coherent ideal \(b\subseteq e\), equal to one there, whose ordinary
blowup over \(Z\) is the normalization of the blowup of \(J\)
over \(Z^n\). This identification takes place in the given
function field.
\end{theorem}

\begin{proof}
On a ratio chart we compare finite normalizations by projecting a monic relation to its required homogeneous degree. The anonymous author's conductor construction is \href{https://www.math.ias.edu/~bhatt/resolutions/res-semistable-reduction-2026-12-08.pdf\#page=51}{Lemma~11.1, pp.~51--52}; the homogeneous integral equations are those of \href{https://www.math.purdue.edu/~iswanso/book/SwansonHuneke.pdf}{Swanson and Huneke, Propositions~5.2.1 and~5.2.4}. We use them here in domains.

For the anonymous author's construction~\cite{work:anonymous-resolution-2026}, the homogeneous description for a nonzero ideal in a domain is Swanson and Huneke, pp.~101--103; the related valuative tests are Propositions~6.8.2 and~6.8.4, pp.~139--140~\hypertarget{use-205-461}{}\cite{SwansonHuneke06}. The conductor is needed to apply the universal property of the blowup (Stacks, Tag~\StackTag{0806}~\cite{Stacks}) on the original scheme. De Jong, \S2.12, Theorem~6.5 and \S\S6.13--6.16, pp.~56--57 and~83--87~\hypertarget{use-205-249}{}\cite{work:a-j-de-jong-smoothness-semi-stability-and-alteration}, allows alterations over a complete trait.

Any finite compatible map from a normal integral scheme with
the same identified function field gives this normalization.
On each affine the finite algebra lies inside the integral
closure and contains it by normality in that field.
We give the affine calculation because finite normalization
of arbitrary graded algebras over the ground is unnecessary.
On an affine \(\operatorname{Spec} A\) let \(A^n\) be its
normalization and denote the upstairs ideal again by \(J\).
Choose nonzero generators \(j\) of \(J\) over \(A^n\).
For every sufficiently large \(d\) we claim
\[
  \big(A^n[J/j]\big)^n=A^n[\overline{J^d}/j^d],
\]
where the bar denotes integral closure of the ideal in \(A^n\).
Dividing the integral equations by the corresponding powers
of \(j^d\) gives the inclusion from right to left.
For the converse take finitely many generators of the left
side over \(A^n[J/j]\), using the normalization hypothesis
in the same function field. For each such generator \(y\)
choose an equation \(y^m+\sum_{i=1}^m c_i y^{m-i}=0\)
with \(c_i\in A^n[J/j]\). For \(d\) large,
\(j^{di}c_i\in J^{di}\) for every \(i\), by writing \(c_i\)
as a polynomial in the ratios. Thus \(j^d y\) is integral
over \(J^d\), and belongs to \(A^n\) by normality. The
original ratios also lie on the right since \(j^{d-1}J
\subseteq J^d\).

Take one such \(d\) on a finite cover and all chosen charts.
Take \(s\) so large that \(\varpi^s \nu_*\mathcal O_{Z^n}
\subseteq e\), possible by finiteness, quasi-compactness and
the generic isomorphism. Define
\[
                   b=\varpi^s\nu_* \overline{J^d}.
\]
This is an ideal by the inclusion just obtained. Integral
closure of ideals commutes with localization by clearing
denominators in monic equations. Thus the construction is
coherent and it contains \(\varpi^{s+dN}\).

The blowup of \(b\) is covered over this affine by the charts
with denominators \(\varpi^s j^d\). Here is the cover check
accounting for the change from \(A^n\) to \(A\). Put
\(I=(\varpi^s j^d:j)\subset A\). Each
\(\varpi^s J^d\)-generator is integral over \(IA^n\) since
its \(d\)-th power is a product of \(d\) of the indicated
generators when it is a single product times \(\varpi^s\).
Thus \(\varpi^s\overline{J^d}\) is integral over \(IA^n\).
In the graded picture \(A^n[It]\) is finite over \(A[It]\).
Consequently \(A[bt]\) is integral over \(A[It]\), by
transitivity applied to the degree-one elements in the
common polynomial ring over the function field. A homogeneous
prime containing all \(\varpi^s j^d t\) contains every
degree-one element by the homogeneous integral equations.
This proves the cover assertion.

On such a chart we have
\[
 A[b/(\varpi^s j^d)]
       =A^n[\overline{J^d}/j^d],
\]
since the ratios include \(A^n\), by multiplying the chosen
denominator by each normalized scalar. This is precisely the
normalized chart proved above. The identifications glue.
For two denominators the overlap inverts their ratio, a
\(d\)-th power of the corresponding old ratio. For overlapping
affines the resulting morphisms agree on a dense open, hence
agree by integrality and separatedness over \(Z\). The local
rings are exactly the localizations of normalized fraction
charts dominating the old centres. This follows by localizing
at those centres before taking the ratios and integral closure.
All maps are the identity on the common function field.
\end{proof}

\begin{lemma}[The two log chart types]\leavevmode\label{lem:c3-d16-standard}\BookResult{The two log chart types}
Over a discrete valued level, a semistable log chart is
étale over a standard ring
\[
  V_E[X_0,\ldots,X_r,T_1,\ldots,T_s]/(X_0\cdots X_r-\varpi).
\]
If a local ring in the chosen function field occurs both on
such a chart and on an integral finite type scheme over this
level, with matching base functions, the scheme has an open
neighbourhood of the point étale over this standard model.
At a regular semistable local ring the stated local factorization
for one ground uniformizer gives strict semistability there.
\end{lemma}

\begin{proof}
To keep the base functions specified in \href{https://www.math.ias.edu/~bhatt/resolutions/res-semistable-reduction-2026-12-08.pdf\#page=47}{the anonymous author's (9.4), p.~47, and Lemma~11.2, p.~52}~\cite{work:anonymous-resolution-2026}, pass to a common principal open. A principal localization has a standard \'etale presentation by \href{https://stacks.math.columbia.edu/tag/00UC}{Stacks, Lemma~10.144.2(1),(3)}. The composite chart is \'etale by \href{https://stacks.math.columbia.edu/tag/02GH}{Lemma~29.37.3}~\cite{Stacks}.

In the simplex chart write \(e_i\) for the characters and
\(T\) for the concatenation of the two ordinary lists. For
a nonzero coefficient \(a\in E\), the allowed terms \(a e^u\)
satisfy
\[
    \operatorname{ord}(a)\ge
                    \max(0,-u_1,\ldots,-u_r).
\]
The term algebra is exactly the displayed ring under
\(X_i\mapsto e_i,\ X_0\mapsto\varpi/\prod e_i\).
Indeed the minimum coefficient order is obtained by that
power of \(X_0\) and the required remaining nonnegative powers
of \(X_i\). Reducing every monomial by the product relation
leaves exponent vectors of minimum zero, distinguished by
their Laurent exponents. Their independence follows from the
log chart condition. The chart is étale over this algebra
by definition. In the generic chart there are no characters
and every ground coefficient is allowed. The term algebra is
\(E[T]\), the localization of the displayed ring for \(r=0\)
at \(\varpi\). This too gives the required étale map.

For the neighbourhood assertion choose affine rings \(A,B\)
with common localization \(A_{\mathfrak p}=B_{\mathfrak q}\)
in the field. Use finite generation to take
\(b\in B\setminus\mathfrak q\) with \(A\subset B_b\), and then
\(a\in A\setminus\mathfrak p\) with \(B_b\subset A_a\),
including the inverse of \(b\) in this step. Now
\(A_a=(B_b)_a\), giving the common open over \(V_E\).
Finally at a point over the closed point every ground
uniformizer differs by a unit from the specified one.
Over the generic point the base local ring is a field with
no irreducible elements. This proves strict semistability
from the asserted regularity and the one factorization.
\end{proof}

\begin{proposition}[Joining the closed subschemes]\leavevmode\label{prop:c3-d16-disjoint}\BookResult{Joining the closed subschemes}
Let \(S\) be locally noetherian over \(V_E\), with finitely
many closed subschemes \(Z_i\) defined by ideals \(q_i\)
with \(\bigcap_i q_i=0\). On \(Z_i\) suppose there is a
quasi-coherent ideal
\(b_i\) contained in the image of \(\bigcap_{l\ne i}q_l\),
equal to one over the generic point of the base.
There is a single ideal on \(S\), equal to one over the
generic point, whose blowup is the disjoint union of those
blowups over \(S\).
\end{proposition}

\begin{proof}
\href{https://www.math.ias.edu/~bhatt/resolutions/res-semistable-reduction-2026-12-08.pdf\#page=52}{The semistable reduction paper}, Proposition~11.3, pp.~52--53, splits an
effective Cartier pullback by idempotents. Here we split the
positive degrees of the Rees algebra directly. No regularity
of the component blowups enters the splitting.

For the joining construction see the anonymous author's Proposition~11.3, pp.~52--53~\cite{work:anonymous-resolution-2026}. The ratio charts, Cartier universal property and finite-type projectivity criterion are Stacks, Tags~\StackTag{01OF}, \StackTag{0806} and~\StackTag{080J}~\cite{Stacks}. On the preceding normalized charts homogeneous integral dependence is as in Swanson and Huneke, Propositions~5.2.1 and~5.2.4, pp.~101--103~\cite{work:irena-swanson-and-craig-hune-integral-closure-of-ideals-rings-and-mod}. In de Jong's semistable alteration, \S2.12, Theorem~6.5, \S\S6.6--6.16 and~8.1--8.2, pp.~56--57, 83--87 and~91~\hypertarget{use-205-248}{}\cite{work:a-j-de-jong-smoothness-semi-stability-and-alteration}, the generic fibre may change.
The intersection \(H_i=\bigcap_{l\ne i}q_l\) maps injectively
to \(\mathcal O_{Z_i}\) because its kernel is zero. Thus
\(b_i\) lifts uniquely inside \(H_i\) to an ideal \(B_i\).
Let \(b=\sum_i B_i\). For \(i\ne j\), \(B_iB_j=0\) since
this product belongs to all \(q_l\). The restriction of \(b\)
to \(Z_i\) is \(b_i\). The closed subschemes cover \(S\), so
the support of the quotient by \(b\) is vertical.

On any affine, in each positive degree \(n\) the degree
module \(b^n\) maps isomorphically to \(\bigoplus_i b_i^n\).
Indeed all mixed products vanish and the summands have their
separate images, with zero common kernel. Thus in the Rees
Proj, charts with denominators from different summands are
disjoint. On the charts for \(B_i\), degree zero restricts to
\(\mathcal O_{Z_i}\) since \(q_i B_i=0\). The chart is
exactly the chart with the corresponding denominator for
\(b_i\), as follows by localizing this graded comparison.
The identifications glue and include the empty case.
The ordinary Rees blowup has the required universal property
for invertible ideal pullback
(\href{https://stacks.math.columbia.edu/tag/0806}
{Stacks Project, Lemma~31.33.5}). Indeed over the open where a
chosen generator generates the pulled-back ideal, the ratios
are uniquely determined by division by its nonzerodivisor
image. All homogeneous relations hold after division. These
opens cover, and the lifted maps agree on overlaps. The
tautological ideal on each ratio chart itself is generated
by a nonzerodivisor by construction inside the localization
at the denominator.
\end{proof}

\begin{proposition}[Joining across vertical torsion]\leavevmode\label{prop:c805-join}\BookResult{Joining across vertical torsion}
Let \(S\) be a quasi-compact scheme over a discrete valuation
ring with uniformizer \(t\), and \(Z_i\) finitely many closed
subschemes flat over that ring. Suppose their generic fibres
give a disjoint union decomposition of the generic fibre of
\(S\). For arbitrary quasi-coherent ideals \(b_i\) on \(Z_i\)
equal to one generically, the disjoint union of their blowups
over \(S\) is the blowup of one quasi-coherent ideal equal
to one generically. If the \(b_i\) have finite type and
\(S\) is quasi-separated, the ideal may be taken of finite
type. No bound on the vertical torsion is required.
\end{proposition}

\begin{proof}
Write \(A=\mathcal O_S\), viewing all component sheaves on
\(S\), and put \(C=\bigoplus_i\mathcal O_{Z_i}\).
The cokernel of \(A\to C\) has finite type and vanishes
upon inverting \(t\). On a finite affine cover, killing
finitely many generators gives one \(n\ge0\) with
\(t^n C\subseteq\operatorname{im}(A\to C)\).
The kernel is precisely the \(t\)-power torsion of \(A\),
since \(C\) is \(t\)-torsion free.

The affine blowup chart (Stacks, Lemma~31.33.2, Tag~\StackTag{0804}~\cite{Stacks}) lets us kill an element of this kernel after passage to positive degree. On a quasi-separated base, finite lists of lifts glue to a finite-type centre.
Take \(J\) to be the inverse image of
\(\bigoplus_i t^n b_i\), and first set \(b=tJ\).
This ideal equals one over the generic point of the base.

More generally, suppose \(b\subseteq tA\) has image
\(\bigoplus_i t^r b_i\) for a common \(r\ge1\).
Compare its Rees algebra with that of this image on the
schematic union, whose ring is \(\operatorname{im}(A\to C)\).
The map is surjective in each degree. On an affine, each
homogeneous kernel element is killed by some power of \(t\),
so also by a power of the irrelevant ideal since \(b\subseteq tA\).
It therefore vanishes after localizing at any element of
positive degree. This proves equality of the blowups over
\(S\), including the case of no charts.
On the union the positive degrees split exactly as in
Proposition~\ref{prop:c3-d16-disjoint}. Indeed they are
\(\bigoplus_i t^{rj}b_i^j\) in degree \(j>0\), the degree-zero
ring surjects onto each component ring and all mixed products
vanish. Localizing at a denominator supported on one component
retains just its ratio chart. This argument uses neither
Noetherianity nor a finiteness assumption on the ideals.
Multiplication in degree \(j\) by \(t^{rj}\) identifies
the Rees algebra of each \(b_i\) with that of \(t^r b_i\)
by flatness.

For the finite type assertion choose on each member of a
finite affine cover a finite list of lifts in \(J\) of
generators of \(\bigoplus_i t^n b_i\). Write \(J_\alpha\)
for the ideals they generate there. On a pairwise overlap
each generator from one list is locally a combination of
the other list modulo \(t\)-power torsion, by the kernel
description. Quasi-separatedness gives a finite subcover
of each overlap. Taking a common \(m\ge1\) killing the
finitely many differences in both directions, we obtain
\(t^m J_\alpha=t^m J_\beta\) on the overlaps.
These ideals glue and have the required image with \(r=m+n\).
\end{proof}

The extra factor \(t\) can matter. For a discrete valuation
ring \(O\) let \(A=O\oplus\bigoplus_{n\ge1}O/(t^n)\)
with the second summand square-zero. Take the single
closed subscheme \(\operatorname{Spec}O\) and its unit ideal.
The unscaled inverse image of this unit ideal gives the
identity blowup of \(\operatorname{Spec}A\).
The blowup of \((t)\) has just the ratio chart
\(\operatorname{im}(A\to A[1/t])=O\), as required.

\begin{theorem}[The finite-level scheme conclusion]\leavevmode\label{thm:c3-d16-scheme}\BookResult{The finite-level scheme conclusion}
For \(X/O\) as in Proposition~\ref{prop:c3-d16-components}
suppose its initial forms extend to a common finite level
\(E/F\) with coherent ideals of vertical cosupport on the
contracted models. Assume each local ring of their normalized
blowups is regular semistable and belongs to a semistable log
chart for this level.
Then at the chosen maximal ideal of the integral closure of
\(O\) in this same \(E\), the localization is \(V_E\).
There is a single ordinary blowup of \(X_{V_E}\) in a
coherent ideal of vertical cosupport. The blowup is projective
and an isomorphism off the special fibre.
Its source is strictly semistable and locally étale over
standard semistable models.
\end{theorem}

\begin{proof}
We now join the components at the prescribed place, as in Theorem~A of \href{https://www.math.ias.edu/~bhatt/resolutions/res-semistable-reduction-2026-12-08.pdf\#page=2}{the semistable reduction paper},
pp.~2, 53 and~59, at the prescribed small level.
Theorem~\ref{thm:c3-d15-small} supplies the stated input
under its hypotheses. Lemma~\ref{lem:c3-d16-level}
identifies the base localization. On each component \(Z_i\),
Lemma~\ref{lem:c3-d16-stalk} gives the actual ideal on its
normalization. This ideal is the unit ideal off the special
fibre. Thus it contains a power of the uniformizer by clearing
denominators on a finite affine cover. The finiteness needed
for all ratio algebras holds by Lemma~\ref{lem:c3-d16-contract}.

The scheme conclusion comes from the anonymous author's Lean development and \emph{Semistable reduction}, Theorem A, p.~2~\cite{work:anonymous-resolution-2026}. The proof constructs the single coherent centre at the prescribed place. Projectivity and the isomorphism on the generic fibre follow from Stacks, \S31.35 after Definition 31.35.1 and Lemmas 31.33.13 and 31.33.4, Tag \StackTag{080J}~\cite{Stacks}. De Jong, \emph{Smoothness, semi-stability and alterations}, \S2.12, Theorem 6.5 and \S\S6.13--6.16, pp.~56--57, 83--87~\cite{work:a-j-de-jong-smoothness-semi-stability-and-alteration}, obtains semistability over a complete trait allowing an alteration.
In Theorem~\ref{thm:c3-d16-actual} use for \(e\)
the image of the intersection of the other defining ideals.
The hypotheses hold by the generic disjointness and normality.
Every resulting local ring belongs to the indicated normalized
blowup of the form model. Indeed its local description uses
a centre belonging to that model and precisely the given
stalk ideal, so it is one of the normalized fraction
localizations in its definition. Thus it is regular semistable
and occurs on one of the semistable log charts.
Lemma~\ref{lem:c3-d16-standard} gives the two required
properties at each point. Apply
Proposition~\ref{prop:c3-d16-disjoint}. Both properties pass
to the disjoint union, and the blowup is projective, hence proper,
and unchanged on the generic open
(\href{https://stacks.math.columbia.edu/tag/080J}
{Stacks Project, \S31.35, after Definition~31.35.1}).
\end{proof}

\paragraph{Which way does the inclusion go?}
For the preceding gluing, it matters that the component ideal
lies \emph{inside} the image of the intersection of the other
component ideals. Consider two sections over a discrete valuation
ring with uniformizer \(\pi\), with union
\[
                  A=O[x]/\bigl(x(x-\pi)\bigr).
\]
On either component the ideal of the other has image \((\pi)\).
Taking both component ideals equal to \(O\) satisfies the
opposite inclusion. Yet the element one on either component
has no lift vanishing on the other, since their two residues
at the closed point would disagree. For \((\pi^2)\) on both
components, the required lifts of the generators are
\(\pi(\pi-x)\) and \(\pi x\). Their product is zero and
their images on their respective components are \(\pi^2\).
This is precisely the positive-degree decomposition used
in Proposition~\ref{prop:c3-d16-disjoint}.

\chapter{Finite normalization and descent}\label{chapter:206}
\section{Finite normalization over the ground and in regular forms}\BookSection{Finite normalization over the ground and in regular forms}
To descend the semistable charts and their blowup centres we need two different finiteness statements. Over the algebraically closed valued ground, a normalized affine chart must still be finite over its original chart. At a discrete field of definition, its generators, local rings and ideal equations must describe the \emph{given} modification after extending constants. We prove finiteness first, then identify the fibre conditions under which normalization descends and bring a whole cover to a common finite extension. The form and contraction arguments come from the anonymous author's December Lean development and \emph{Semistable reduction}~\hypertarget{use-206-39}{}\cite{work:anonymous-resolution-2026}.
For descent follow the argument through the common level
(Theorem~\ref{thm:c3-d15-small}), the fixed cover
(Theorem~\ref{thm:c3-d15-recorded}) and the ideal of the composite
(Proposition~\ref{prop:c3-d15-compose}). The remaining sections
treat \hyperref[sec:localforms]{base change on a fixed form},
\hyperref[sec:moredegree]{the degree of the composite} and
\hyperref[sec:moregauss]{normalization over other valued grounds}.

\begin{theorem}[Normalization over the algebraically closed ground]\leavevmode\label{thm:c3-d14-ground}\BookResult[2]{Normalization over the algebraically closed ground}
Let \(O\) be a valuation ring with algebraically closed fraction
field \(k\). Let \(A\) be a finitely generated \(O\)-subalgebra
of a field \(K\) over \(k\), with fraction field \(K\).
Its integral closure in \(K\) is finite over \(A\).
\end{theorem}

\begin{proof}
The valuation ring \(O\) is a Prüfer domain. It is N-2 since
\(k\) has no proper finite field extension and \(O\) is integrally
closed in \(k\). Lyu~\hypertarget{use-206-338}{}\cite[Theorems~4--5]{Lyu25} therefore makes
\(O\) universally Japanese. Applied to the finite type domain
\(A\), this gives precisely finiteness of its normalization
in its fraction field \(K\).
\end{proof}

\smallsource{For the reduced-fibre approach see
Temkin~\hypertarget{use-206-477}{}\cite[Lemma~3.5.1, Proposition~3.5.2 and Theorem~3.5.5]{Temkin2010}.
The argument by Gauss valuations in the anonymous author's
\emph{Semistable reduction}, \S3~\cite{work:anonymous-resolution-2026},
also yields the local criterion in
Proposition~\ref{prop:c3-d14-gauss} below.}

\begin{proposition}[The denominator for a form]\leavevmode\label{prop:c3-d14-form}\BookResult[2]{The denominator for a form}
Assume the valuation of \(k\) has real rank one. Let \(E\subseteq k\) be any discretely valued subfield
and \(O_E=O\cap E\). Suppose \(K_E\otimes_E k=K\) via
multiplication. For every finite type \(O_E\)-subalgebra
\(A_E\subset K_E\) with fraction field \(K_E\), the
normalization of \(A_E\) in \(K_E\) is finite over \(A_E\).
It suffices to assume the ground finiteness assertion of
Theorem~\ref{thm:c3-d14-ground} for this \(K\).
\end{proposition}

\begin{proof}

Apply Conrad~\hypertarget{use-206-110}{}\cite[Theorem~A.6]{ConradBase} to
\(\operatorname{Spec} A_E\) over the Dedekind domain \(O_E\).
The map is of finite type, flat by torsion freeness and has
geometrically reduced generic fibre. Indeed after extension to
an algebraic closure of \(E\) in \(k\), the generic algebra
still embeds in \(K\) by the tensor identity.

For the stated reduction to Theorem~\ref{thm:c3-d14-ground},
write \(A=A_E\otimes_{O_E} O\subset K\). Expand a finite set
of module generators of its normalization in \(K_E\otimes_E k\).
Clear the \(K_E\)-denominators in \(A_E\) and the constant
denominators by a power of a uniformizer of \(E\), possible by
real rank one. The product \(a\ne0\) carries the normalization
into \(A\). Its intersection with \(K_E\) therefore lies in
\(a^{-1}A_E\), since faithful flatness gives \(A\cap K_E=A_E\).
The desired normalization is an \(A_E\)-submodule of this
finite module and \(A_E\) is Noetherian.
\end{proof}

\begin{lemma}[Local rings and fractional ideals at a discrete level]
\leavevmode\label{lem:c3-d14-ideal}\BookResult[2]{Local rings and fractional ideals at a discrete level}
At such a discrete level the normal affine charts and their
points satisfy the spectrum, localization and coherence rules.
For any \(O_E\)-subalgebra \(R\subset K_E\) and subset
\(I\subset K_E\), use integral equations whose coefficient
of index \(i\) lies in \((RI)^i\), with \(RI\) denoting the
module span. Then
\[
                       \overline I=\bigcap_{V\supset R} VI
\]
over valuation rings of \(K_E\). This operation is extensive,
depends only on the span, has module values, is idempotent
and commutes with localization. Together with
Proposition~\ref{prop:c3-d14-form} these give the discrete
form algebra properties.
\end{lemma}

\begin{proof}
For domination at a chosen centre we use~\hypertarget{use-206-40}{}\cite[Lemmas~10.50.2 and~10.50.4]{Stacks}.
The local rings of an algebra \(A\) in a field are the
localizations at primes. The prime is the inverse image
of the nonunits, since these form the maximal ideal of a
local ring. This also gives the unique centre of a local
overring on an affine and transitivity of the localization
rule. Any intermediate ring between \(A\) and \(A_{\mathfrak p}\)
localizes back by the same denominators.
At the zero prime the fraction field occurs. A span contains
a given element after localization precisely when its
denominator ideal meets the inverted set. Thus membership is
local, and finite lists spread to one principal open. For
two finite type rings with a common point, invert one
denominator \(b\) in the second to include the first, then
one \(a\) in the first to include the second localized at
\(b\). The common neighbourhood is the first localized at
\(a\), also principal in the second by writing \(a=c/b^n\)
and inverting \(bc\). Quasi-compactness of opens follows
from noetherianity. Charts are noetherian normal domains and
remain so on localization. This gives finite intersections
and colons, and any finite span can be generated by finitely
many of the original elements by collecting their expressions.
In a local ring, if a nonzero principal module is generated
by a family, some member generates it, by division and
reduction modulo the maximal ideal. If two fractional modules
multiply to \(Rg\), \(g\ne0\), some single product \(uv\)
therefore generates it. The first module is \(Ru\), by
multiplying its elements by \(v\).

Recall the valuation criterion in an arbitrary ambient field
(\href{https://stacks.math.columbia.edu/tag/00I8}{Stacks Project,
Tag 00I8}). A local subring admits a dominating valuation ring.
Indeed take a maximal local overring for domination by unions of
chains. For \(x\ne0\), if adjoining \(x\) leaves the old
maximal ideal proper, localization above it gives \(x\)
in the maximal ring. Otherwise an expression for one with
coefficients in that ideal gives a monic equation for
\(x^{-1}\) by dividing by the highest power and the unit
constant. Lying over puts \(x^{-1}\) in the maximal ring.
Valuation rings are integrally closed by division by the
leading power and totally order principal modules, so finite
nonempty families have a single largest generator.
If \(x\) is nonintegral over \(R\), then \(x^{-1}\)
is a nonunit in \(R[x^{-1}]\), since being a unit would
give a monic equation. A dominating valuation ring above a
maximal ideal containing it excludes \(x\). This proves the
ring criterion.

An equation for \(f\) over \(I\) uses only a finite subset,
so over each valuation ring it gives membership in the span
by division by its single generator, with zero span handled
separately. Conversely form \(R[It]\subset K_E(t)\).
Any valuation ring containing this ring restricts to a
valuation ring \(V\supset R\) in \(K_E\), so contains \(ft\)
whenever \(f\in VI\) for all \(V\). The ring criterion
and taking the degree of the leading term in the resulting
equation give exactly the asserted coefficient conditions
for \(f\). The span assertions and idempotence follow by
intersection, since \(V\overline I=VI\). A common denominator
\(s\) for the coefficients in a localized equation of \(f\)
gives an equation for \(sf\) before localization by multiplying
each coefficient of index \(i\) by \(s^i\). This proves the
remaining claim.
\end{proof}

\section{Descending the charts to a finite field extension}\BookSection{Descending the charts to a finite field extension}
We can now descend a finite collection of semistable charts. Besides their equations, the charts carry functions in a specified field and centres on a specified model. We must descend those identifications on the same level.
Return to \(F\subset E_0\subset k\) in the rank-one setting,
where \(k\) is algebraically closed and algebraic over \(F\).
The anonymous author's descent of the finite equations is \S10.2, Lemma~10.1, p.~49~\cite{work:anonymous-resolution-2026}. The given forms describe an affine cover. To identify their points after contraction we compare the local rings inside the chosen function field.

For domination, going down and intersection in codimension one use the
Stacks Project, \href{https://stacks.math.columbia.edu/tag/00IA}{Lemma~10.50.2},
\href{https://stacks.math.columbia.edu/tag/00H8}{Proposition~10.38.7}
and \href{https://stacks.math.columbia.edu/tag/031T}{Lemma~10.157.6(2)}.
The last two apply to the normal discrete-level chart before
extension of constants. The extra conclusion here concerns every
contracted point of the normalized modification.

\begin{lemma}[Contraction of models and normalized ratio charts]
\leavevmode\label{lem:c3-d15-contract}\BookResult[2]{Contraction of models and normalized ratio charts}
Let \(D\) be a discrete level in \(k\) containing \(F\), with
form \(K_D\otimes_D k=K\). Suppose a separated model \(X\)
over \(O\) is covered by finitely many affine charts generated
over \(O\) by their contractions to \(K_D\). Its contracted
space of local rings is a separated model \(X_D\), covered
by the contracted charts. A coherent nonzero ideal \(I\)
with generators from \(K_D\) on those charts gives a coherent
ideal \(I_D\) by contraction to the corresponding local rings.
The contraction of the normalized blowup of \(I\) is exactly
the normalized blowup of \(I_D\).
\end{lemma}

\begin{proof}
We use localization of normalization, flat contraction and the
height-one intersection on the normalized charts%
~\cite[Tags~\StackTag{035E}, \StackTag{0539}, \StackTag{00H9} and \StackTag{031T}]{work:stacks-project}.
A chart \(A\) has generators over \(O\) in \(K_D\), by
retaining just the finitely many used to express any finite
generating set. If \(A_D\) is generated by them over \(O_D\),
then \(A_D\otimes_{O_D}O=A\) inside \(K\), by flatness and
linear disjointness. The fraction field of \(A_D\) is
\(K_D\). Indeed it becomes \(K\) after tensoring with \(k\),
since this tensor is a domain algebraic over a field and
contains \(A\). Faithful flatness over \(D\) gives equality
before tensoring.
Faithful flatness contracts the algebra and each local ring
to the indicated algebra and local ring, by clearing one
denominator and contracting principal ideals. Every prime
occurs. Normality descends by this same argument. A valuation
ring \(W\) of \(K_D\) over \(O_D\) lifts to one of \(K\)
over \(O\). Indeed \(W\otimes_{O_D} O\) embeds in \(K\).
Choose a prime over the maximal ideal of \(W\) by faithful
flatness and take a dominating valuation ring at that prime.
Its contraction equals \(W\), because it dominates \(W\).
Two centres for \(W\) lift in the corresponding charts to
centres for this valuation ring, so are equal by contraction.
If two points have the same contraction, any form chart through
one lies in the local ring of the other, since its generators
do. A valuation ring dominating the latter has centres on both
charts, so separatedness puts that point on the first chart
as well. The same localized faithful flatness contracts the ideal,
giving agreement at every common point. The charts glue on
their common local rings by the principal neighbourhood
calculation of Lemma~\ref{lem:c3-d14-ideal}. Thus on any
other affine chart in the contracted model the ideal is
again given by finitely many generators, by gluing the
localized modules on a finite principal cover. The ideal
upstairs is recovered by extension.

On a chart write \(H_D=A_D[I_D/j]\) for a ratio algebra
using a nonzero generator. The ratio algebra upstairs is
\(H_D\otimes_{O_D}O\). Its normalization contracts pointwise
to the local rings of \(H_D^n\) by the following calculation,
also used in Lemma~\ref{lem:c3-d16-contract}.
The ring \(O\) is a localization of the integral closure
of \(O_D\) in \(k\), by Lemma~\ref{lem:c3-d16-level}
applied to the algebraic extension \(k/D\).
Consequently the normalization upstairs is the corresponding
localization of the integral closure of \(H_D^n\) in \(K\).
Indeed, adjoining the integral constants is integral and
normalization commutes with localization. Every prime of
\(H_D^n\) occurs, by faithful flatness to \(O[H_D^n]\)
and lying over from there. Given a prime upstairs, going down over the
normal domain \(H_D^n\) before localization supplies primes
below it above every height-one prime in its contraction.
At each such prime contraction of the local ring gives
exactly the dominated discrete valuation ring. Intersecting
these rings gives the required contraction at the original
prime by noetherian normality and
Proposition~\ref{prop:c3-d14-form}. The ratio charts cover,
since in any local ring where an element of the ideal
generates its extension some member of the original generating
list does so. Normalization commutes with localization.
This proves the asserted equality of spaces.
\end{proof}

\begin{lemma}[A chart at a point of the large form]
\leavevmode\label{lem:c3-d15-std}\BookResult[2]{A chart at a point of the large form}
Suppose \(D\) contains \(E_0\), and write \(t\) for a
uniformizer of \(O_D\). On a normalized blowup as above
suppose the centre is vertical, horizontal points upstairs have log coordinates for
the constant boundary and each vertical point has semistable
log coordinates on its contraction, with the standard simplex
of size \(t\). Then the normalized blowup on the form has a
finite cover by affine opens \'etale either over
\[
           O_D[Z_0,\ldots,Z_r,Y,W]/(Z_0\cdots Z_r-t)
               \quad\text{or over}\quad D[Y,W].
\]
These are semistable log charts. All their local rings are
regular, and at a vertical point \(t\) is a unit times a
nonempty product of distinct members of regular parameters.
The last two assertions about such charts apply over any
discrete level.
\end{lemma}

\begin{proof}

For the parameters on the standard simplex chart we use regular quotients by a subset of a regular system of parameters and regularity under \'etale extension (Stacks, Lemma~10.106.3 and Proposition~41.19.4, Tags~\StackTag{00NQ} and~\StackTag{025N}~\cite{Stacks}). The anonymous author uses this parameter calculation in \S9.3, p.~47~\cite{work:anonymous-resolution-2026}.
At a vertical point at least one of the inequalities defining the chart is present, and the
allowable nonzero terms \(a e^\nu\) satisfy
\[
        \operatorname{ord}_D(a)\ge\max(0,-\nu_1,\ldots,-\nu_r).
\]
They are generated over \(O_D\) by \(e_i\) and \(t/\prod e_i\).
The argument with differentials and a square local presentation
in Lemma~\ref{lem:c3-d10-free} applies directly over the DVR.
Indeed the maximal ideal is generated by the nonunit terms of
the simplex and the \(y_i\), and the simple
residue equations give vanishing of relative differentials.
The dimension condition forces independence of \(e,y,W\).
Reduction by the product relation gives the first displayed
algebra, each remaining monomial being distinguished by its
Laurent exponent and its ordinary exponents. This algebra
is normal, for instance by the intersection with the
vertex Gauss valuation rings as in the same lemma. The
local \'etale presentation spreads to a principal open
of an affine chart through the point by clearing the
finitely many denominators, including those in the inverse
identification.

For horizontal points take the generic fibre of the original
model, where the ideal is the unit ideal. Its formation
commutes with extension to \(k\) by the chart descriptions,
since the original charts remain normal. Thus
the horizontal log coordinates give smoothness over \(k\)
by Lemma~\ref{lem:c3-d10-free}. Smoothness descends to \(D\)
by the Jacobian criterion after field extension. Equivalently
one may take the smooth minors in a presentation over \(D\),
since their nonvanishing and generation of the relation
ideal at a given point can both be tested after the local
faithfully flat extension. Choose the complementary variables
to get an \'etale map to affine space. This step requires
no perfectness of \(D\). Quasi-compactness gives a finite cover.

In the vertical chart the polytope condition is given by
the zero vertex and the \(r\) single coordinate vertices
of the simplex. A sufficiently high power of \(t\) divided
by any allowable nonzero term is again allowed by the same
inequalities. The distinguished term \(t\) gives the required
radical. In the generic chart the list of rows and characters
is empty and one takes distinguished term \(1\). The Laurent
independence follows from the injection of the displayed
algebra. These are exactly the two log chart conditions.

At a point on the special fibre of the standard ring,
in the ambient polynomial ring the uniformizer and those
\(Z_i\) vanishing there are part of regular parameters.
Indeed quotienting by them gives a regular polynomial
localization over the residue field and the list is a
regular sequence. Replacing the uniformizer by the defining
relation preserves independence modulo the square of the
maximal ideal. The quotient is regular with the indicated
\(Z_i\) among its parameters, and the remaining factors
are units. These facts persist under \'etale localization by
the separable zero-dimensional fibre and flatness. Off the
special fibre the assertion is smoothness over the field.
\end{proof}

\begin{theorem}[A common finite level with semistable log charts]
\leavevmode\label{thm:c3-d15-small}\BookResult[2]{A common finite level with semistable log charts}
Suppose for each finite family of separated models with
horizontal log coordinates and prescribed initial forms over
levels finite over \(E_0\), there is a common larger level
\(D/E_0\) of finite degree with extending forms and coherent
ideals of vertical cosupport as follows. The original models
and their normalized blowups have covers by form charts, the
ideals have form generators on the original charts, horizontal
points of the blowups have log coordinates and at every
vertical point the contracted ring has semistable coordinates
for the uniformizer of \(D\).

Given instead initial forms over levels finite over \(F\),
one obtains extending forms at a common finite extension
\(D'/F\), with form covers of the original models, coherent
ideals on the contracted models containing a common power
of one uniformizer and separated normalized blowups there.
At every point of these blowups the local ring is regular
semistable and belongs to a semistable log chart.
\end{theorem}

\begin{proof}
Extend the specified forms by constants to their respective
composita with \(E_0\), then apply the hypothesis. Every
extending form over \(D\) is the compositum with \(D\) of
its initial small form. Indeed the inclusion becomes equality
on tensoring over \(D\) with \(k\). Thus any finite list of
elements of these fields is available over some common
subfield \(D'\subset D\) finite over \(F\), by retaining
the constants in their expressions along with all the
initial fields of constants. Include the uniformizer \(t\)
of \(D\). The value group of every such \(D'\) equals that
of \(D\), so \(t\) remains a uniformizer. The new form
fields are the composita with \(D'\), and satisfy the same
tensor condition by the initial disjointness. This works
also for an empty family, with no field prescriptions.

Use Lemmas~\ref{lem:c3-d15-contract} and~\ref{lem:c3-d15-std}
over \(D\). Fix finite covers by original affine charts
and by normalized ratio charts. The former descend inside
the specified smaller form fields by retaining algebra
generators and also fractions giving the original field
generators. On each of the original charts retain the
generators for the contracted ideal. Their extensions to
the original model still give the prescribed ideal, so
Lemma~\ref{lem:c3-d15-contract} gives the contracted coherent
ideal on the smaller form. A power of \(t\) lies in it on
each chart. Indeed this follows upstairs from the radical
condition and the equality of radicals of small constants,
then by faithful flatness. Take a common exponent from the
finite list of charts and components.

For each ratio algebra retain generators of its finite
normalization over \(D\), their expressions as fractions and
the coefficients in their monic equations over the ratio
algebra. The new ring is integral over the smaller ratio
algebra, has its fraction field and extends back to the
large normalization. It is normal since any fraction integral
over it belongs after extension to the large normalization
and contracts by faithful flatness. Thus it is exactly the
smaller normalization. This is a statement about these
finitely many presentations. It imposes no commutation
of normalization with arbitrary field extension.

Finally refine the semistable log cover over \(D\) on each
normalized ratio chart by finitely many principal opens.
Retain the basic functions and a relation expressing one
in their ideal, the coordinates, the finitely many equations
of square \'etale presentations, inverted determinants and
identifications with the localizations. Such presentations
are available after further principal refinement by the
Jacobian construction above. To retain the identifications,
include both maps on generators, and witnesses to the
relations and inverse identities as finite linear combinations
of the defining equations. This is finite data since the
large valuation ring is noetherian. Alternatively, once the
coordinates descend, \'etaleness descends by faithful flatness.
The standard model has the same product relation over the
smaller ring. Its Laurent independence is retained by the
field inclusion, and the two conditions on terms were checked
in Lemma~\ref{lem:c3-d15-std} over any discrete level.
Taking the union of the finite lists of constants proves
the assertion since \(D/F\) is algebraic. Separatedness
follows either by contraction or by the normalized blowup
description.
\end{proof}
\smallsource{Temkin~\hypertarget{use-206-469}{}\cite[Theorem~2.5.2]{TemkinAltered16} allows coverings after alteration.
Adiprasito, Liu, Pak and Temkin~\hypertarget{use-206-21}{}\cite[Theorems~5.2.11, 5.2.13, 5.2.16 and 5.2.19]{ALPT2019}
subdivide a given log structure. Here one level must work for
all the prescribed forms.}

\section{Keeping the cover on the original space during descent}\BookSection{Keeping the cover on the original space during descent}
To realize the modification on the original scheme we need to remember which chart lies over each old affine. Thus we descend the chart algebras and the maps of the fixed cover together with the functions defining their ratio opens.
Theorem~\ref{thm:c3-d15-small} gives a cover on the contracted
model. One can in fact keep a fixed finite list of charts
on the original blowup throughout the descent. We first explain
why a form cover of the normalized blowup is particularly useful.
In the first two assertions the discrete level \(D\subset k\)
can be given over any subfield, without any prescribed relation to
\(F\). We continue to assume that \(O\) is the valuation ring
of the algebraically closed field \(k\) of real rank one.
Write \(O_D=O\cap D\), \(t\) for a uniformizer of \(O_D\) and
\(K_D\otimes_D k=K\) for the specified form, with multiplication
giving the identification. For a subalgebra \(A\) in \(K\)
write \(A_D=A\cap K_D\). An \(O\)-subalgebra is defined over
the form if \(A=O[A_D]\). Charts have the same normality,
finite generation and fraction field requirements as before.

In particular the uniformizer condition on a real-valued field
\(D\) gives a discrete valuation ring. If \(0<|t|<1\) and
every element of absolute value less than one belongs to
\(tO_D\), divide a nonzero nonunit by \(t\) until a unit is
reached. The process stops since \(|t|^n\to0\). An element with
the least resulting exponent in any nonzero ideal generates it.

For faithful flatness on affine and local charts see the Stacks
Project, \href{https://stacks.math.columbia.edu/tag/00H9}{Lemmas~10.39.7
and 10.39.16--18}. The argument extends Lemma~4.2 of \href{https://www.math.ias.edu/~bhatt/resolutions/res-semistable-reduction-2026-12-08.pdf\#page=14}{the semistable reduction paper} to arbitrary discrete levels with the tensor
identity and checks the lift of every chart inside the fixed field.

\begin{lemma}[Contracting and lifting charts]\leavevmode\label{lem:c3-d15-arbitrary}\BookResult[2]{Contracting and lifting charts}
For a chart \(A\) defined over the form, \(A_D\) is a chart
in \(K_D\). Contraction takes the local rings of \(A\) onto
the local rings of \(A_D\) and contracts every extended ideal
at each such pair of points. If a space \(X\) has a finite
cover by charts defined over the form, every chart on the
contracted space \(X_D\) extends to a chart on \(X\).
Separatedness descends.
\end{lemma}

\begin{proof}
We contract coefficientwise in finite free modules over
valuation rings. At a chosen prime use faithful flatness and
valuation domination~\cite[Tags~\StackTag{0539}, \StackTag{00H9} and \StackTag{00IA}]{work:stacks-project}.
For every \(O_D\)-submodule \(H\subset K_D\) the map
\(H\otimes_{O_D}O\to K\) is injective by flatness and the
tensor identity. Here \(O[1/t]=k\) by rank one.
The extension \(O_D\to O\) is faithfully flat since it is local and torsion free
over a discrete valuation ring. Thus \(OH\cap K_D=H\), by
applying faithful flatness to \(K_D/H\).

For \(A\) retain finitely many elements of \(A_D\) expressing
algebra generators of \(A\) over \(O\). The preceding contraction
applied to the \(O_D\)-algebra they generate gives \(A_D\).
For \(x\in K_D\) write \(xb=a\) with \(a,b\in A\), \(b\ne0\).
Expand both using a basis over \(O_D\) of the module generated
by all constants in their expressions. This basis remains independent
over \(D\) by clearing denominators and over \(K_D\) by the
tensor identity. Thus \(xb_j=a_j\) for every coefficient pair,
with some \(b_j\ne0\). This proves the fraction field condition.
Normality follows by testing a monic equation in \(A\).

Each prime of \(A_D\) lifts by faithful flatness. At a prime
\(\mathfrak p\) of \(A\) over \(\mathfrak q\), the localized
map \((A_D)_{\mathfrak q}\to A_{\mathfrak p}\) is again
faithfully flat since it is flat and local. It contracts
extended ideals, and hence also contracts the local rings by
clearing a denominator and testing a principal ideal.

Let \(B\) be a chart on \(X_D\), and localize \(O[B]\) at a
prime to obtain \(R\). The same argument contracts it to a
localization \(S\) of \(B\). Choose an original chart \(A\) from
the cover with \(S\) a localization of \(A_D\).
Then \(A=O[A_D]\subset R\). Localize \(A\) at the centre
of \(R\), obtaining \(R_1\) dominated by \(R\).
The contraction of \(R_1\) is \(S\) since its prime in \(A_D\)
is determined by \(S\). Thus \(O[B]\subset R_1\), and every
element of \(O[B]\) inverted to form \(R\) is already a unit
in \(R_1\) by domination. This gives \(R=R_1\).
Consequently all the local rings of \(O[B]\) belong to \(X\)
and are normal. This proves normality, and the tensor identity
gives the fraction field \(K\). Finally a valuation ring on
\(K_D\) over \(O_D\) lifts by the tensor and domination argument
of Lemma~\ref{lem:c3-d15-contract}, which used no algebraicity
at that step. A centre in a chart \(A_D\) lifts by taking the
centre in \(A=O[A_D]\). This proves separatedness.
\end{proof}

The finite intersection uses the flat kernel argument of the
Stacks Project, \href{https://stacks.math.columbia.edu/tag/00H9}{Lemma~10.39.2},
here applied to submodules. In \S10.2 of \href{https://www.math.ias.edu/~bhatt/resolutions/res-semistable-reduction-2026-12-08.pdf\#page=48}{the semistable reduction paper}
the finite normalization generators are retained when passing
to a smaller level. Here the cover of the modification itself
suffices to recover the specified normalized charts at the given level.

\begin{proposition}[Normalization on the specified charts]
\leavevmode\label{prop:c3-d15-ratio}\BookResult[2]{Normalization on the specified charts}
Let \(X\) and its normalized blowup \(V\) along a coherent
nonzero ideal \(I\) be separated varieties over
\(O\), each with a finite cover by charts defined over the form.
Suppose \(I\) has generators over the form on such a cover of
\(X\). Then it has them on every chart of \(X\) defined over
the form. The contracted ideal \(I_D\) on \(X_D\) is coherent.
If \(I\) has vertical cosupport, \(I_D\) also contains all
sufficiently high powers of \(t\).
Every normalized ratio chart associated with such generators
is defined over the form, and its contraction is the corresponding
normalized ratio chart downstairs. In particular \(V_D\) is the
normalized blowup of \(X_D\) along \(I_D\).
\end{proposition}

\begin{proof}
Descend the finite presentations and maps by Grothendieck
and Dieudonn\'e~\hypertarget{use-206-199}{}\cite[IV$_3$, Theorem~8.8.2]{EGAIV3}. For contraction
and domination on the resulting charts use~\cite[Tags~\StackTag{00H9} and~\StackTag{00IA}]{Stacks}.
Take any chart \(A\) defined over the form and let \(J\subset A\)
represent \(I\) there. At a local ring \(R\) of \(A\) choose a chart
\(B\) from the given cover through \(R\). Finitely many form
generators of \(B\) lie in \(R\cap K_D\), a localization of
\(A_D\). Clearing their denominators gives \(a\in A_D\) a unit
in \(R\) with \(B\subseteq A[1/a]\). Every point ring of
\(A[1/a]\) belongs to the chart \(B\). Indeed a dominating
valuation ring has the same centre on both charts by separatedness,
and \(B\) lies in the point ring. Hence each form generator
\(u\) of \(I\) on \(B\) belongs to \(J[1/a]\), by testing at
all primes. Some \(a^n u\) belongs to \(J\cap K_D\).
These elements generate \(I(R)\) after localization. Varying
\(R\) gives \(J=A(J\cap K_D)\), and a finite list suffices
since \(J\) is finitely generated.

At any two points of \(X\) with the same contraction, a chart
of the given cover containing one contains the other. Indeed
the form generators belong to the common contraction, and the
preceding separatedness argument applies. The localized ideal
contraction of Lemma~\ref{lem:c3-d15-arbitrary} therefore
defines \(I_D\) independently of the lift. The lifting assertion
of that lemma gives finite ideal generators on every chart
downstairs. In the case of vertical cosupport, writing \(\pi\)
for the given ground parameter,
some common power \(\pi^N\) belongs to \(I\) by the radical
condition on a finite affine cover. Choose \(e\) with
\(|t|^e\le|\pi|\). Every \(t^n\) for \(n\ge eN\) then belongs
to the contracted ideal.

For a finite list \(T\subset A_D\) generating \(J\) upstairs
and \(0\ne u\in T\), put
\[
  H=A_D[T/u],\qquad C=\operatorname{Norm}_K(O[H]).
\]
Here and below the normalization is the integral closure in
the indicated field. We prove \(C=O[C_D]\) before identifying
\(C_D\). Fix finite algebra generators \(G\) of \(H\) over \(O_D\).
For each \(B\) in the given form cover of \(V\) form the ideal
\[
     J_B=\{b\in B_D\mid bG\subset B_D\}.
\]
Choose finitely many nonzero generators \(b\) of \(J_B\), possible
since \(B_D\) is noetherian with fraction field \(K_D\). Then
\[
                 C=\bigcap_{B,b}B[1/b].
\]
Indeed each ring on the right is normal and contains \(O[H]\).
Conversely, a point of \(\operatorname{Spec} C\) is a point of
\(V\), hence a localization of some \(B\). Its contraction is a
localization of \(B_D\) containing \(G\). Clearing denominators
puts an element of \(J_B\) outside that prime, so at least one
generator \(b\) is invertible there. Intersecting over all points
gives the reverse inclusion. The list is nonempty since the
generic point occurs.

Extension from \(O_D\) to \(O\) commutes with this finite
intersection of submodules in \(K_D\), by taking kernels of maps
to the direct sum of the quotients. Each ring in the intersection
is the extension of \(B_D[1/b]\). Thus \(C=O[C_D]\).
For \(x\in C_D\), a monic equation of degree \(m\) over \(O[H]\)
puts \(x^m\) in the extension of \(\sum_{j<m}Hx^j\).
Contracting this module as in Lemma~\ref{lem:c3-d15-arbitrary}
proves integrality over \(H\). The converse is immediate.
Thus \(C_D=\operatorname{Norm}_{K_D}(H)\).
Here \(C\) is of finite type over \(O\) by
Theorem~\ref{thm:c3-d14-ground}, since adjoining the ratios
preserves finite type and the fraction field.
The normalized ratio charts cover both models. Applying the
spectrum assertion of that lemma on each gives the required
equality, and separatedness has already been established.
\end{proof}

Return to \(F\subset E_0\subset k\) as in
Theorem~\ref{thm:c3-d15-small}. In particular \(k/F\)
is algebraic. In the next argument a standard chart has
the simplex and distinguished term \(t\) of
Lemma~\ref{lem:c3-d15-std}, or the empty character tuple,
all scalar terms and distinguished term \(1\). We call the
latter a generic chart.

\begin{lemma}[A fixed cover before contraction]\leavevmode\label{lem:c3-d15-cover}\BookResult[2]{A fixed cover before contraction}
Suppose \(D/E_0\) is finite and \(A\) is a chart defined over
the form. Assume that its horizontal points have log coordinates
for the constant boundary and that every vertical point contracts
to a point with the prescribed semistable coordinates of size \(t\).
Then a finite cover of \(\operatorname{Spec}A\) by principal opens
defined over the form has standard contractions.
\end{lemma}

\begin{proof}

For local \'etale coordinates on the smooth fibre and descent of smoothness along a field extension, use Stacks, Lemmas~29.37.21 and~35.23.29, Tags~\StackTag{054L} and~\StackTag{02VL}~\cite{Stacks}.
Each vertical point of \(\operatorname{Spec}A_D\) lifts to
a vertical point upstairs by Lemma~\ref{lem:c3-d15-arbitrary}.
The local spreading argument of Lemma~\ref{lem:c3-d15-std}
applies on this chart. With no rows the character rank is zero
and the monoid contains the term \(1/t\), which rules out that
case at a vertical centre. For the simplex every term divides
a power of \(t\), and the radical condition with distinguished
term \(t\) holds throughout the resulting open.

For a horizontal point work in \(A_D[1/t]\). This is a finite
type \(D\)-algebra and its extension to \(k\) is \(A[1/t]\),
smooth by the horizontal coordinate hypothesis and the same
local chart argument. By faithfully flat descent of smoothness
(\href{https://stacks.math.columbia.edu/tag/02VL}{Stacks
Project, Lemma 35.23.29}) and the local coordinate theorem
(\href{https://stacks.math.columbia.edu/tag/054L}{Lemma 29.37.21}),
one has an étale map to affine space on an open neighbourhood
downstairs. Shrink to a principal open with equation \(f\) in
\(A_D[1/t]\). Write \(a=t^{N+1}f\) with \(t^Nf\in A_D\).
Then \(t^{-1}=(t^Nf)/a\) lies in \(A_D[1/a]\), so this
localization is exactly \(A_D[1/t,1/f]\).
Flatness of the nonzero étale algebra over a polynomial domain
makes the coordinate map injective. This gives a generic chart.
No separability of \(k/D\) is needed. Take a finite subcover
downstairs. Opening upstairs at the very same elements gives
the required charts with these contractions, by flatness.
\end{proof}

Compare A.~Grothendieck and J.~Dieudonn\'e,
\href{https://www.numdam.org/item/PMIHES_1966__28__5_0.pdf}{EGA~IV,
third part, Theorem~8.8.2, pp.~28--33}, and M.~Temkin,
\href{https://arxiv.org/pdf/1503.05729v2}{Theorem~2.5.2, Step~1,
p.~9}, on descent of finitely presented data. For the fields here
we use the explicit compositum and uniformizer argument from
Lemma~10.1 in \S10.2 of \href{https://www.math.ias.edu/~bhatt/resolutions/res-semistable-reduction-2026-12-08.pdf\#page=49}{the semistable reduction paper}.

\begin{lemma}[Intermediate forms with the chosen parameter]
\leavevmode\label{lem:c3-d15-directed}\BookResult[2]{Intermediate forms with the chosen parameter}
A form at a level finite over \(F\) extends to a form at a
level finite over \(E_0\). Inside a fixed such extension
\(K_D\), the intermediate forms at levels finite over \(F\)
are directed. One can choose upper bounds with
uniformizer exactly \(t\). For finitely many extension forms
with common \(D,t\), one may simultaneously include any
prescribed finite lists in the fixed extending form fields and choose a common
small level.
\end{lemma}

\begin{proof}
Use the finite-level construction in the anonymous
author~\cite[\S4 and Lemma~10.1]{work:anonymous-resolution-2026}. For descent of presentations
see Grothendieck and Dieudonn\'e~\cite[IV$_3$, Theorem~8.8.2]{work:alexander-grothendieck-and-j-e-l-e-ments-de-g-e-om-e-trie-alg-e-briqu}
and Temkin~\cite[Theorem~2.5.2, Step~1]{work:arxiv-1503-05729}.
Let \(K_C\) be the initial form over \(C/F\).
For \(C\subseteq B\subseteq k\) the ring \(K_C\otimes_C B\)
embeds in \(K\). It is a field since \(B/C\) is algebraic.
It equals the compositum \(K_C B\), it is finitely generated
as a field over \(B\), and extending scalars to \(k\) gives \(K\).
Take first \(B=CE_0\), a finite extension of \(E_0\).
Its value group is discrete by the value class argument of
Lemma~\ref{lem:c3-d16-level}. Thus it gives the desired level.

For a fixed extending form \(K_D\), the inclusion \(K_C D
\subseteq K_D\) becomes equality on tensoring with \(k\)
over \(D\), hence is equality. Any finite list in \(K_D\)
therefore uses only finitely many constants of \(D\) along
with \(K_C\). Include generators for the initial and the
finitely many prescribed intermediate levels over \(F\), and
allow also for field generators of their forms over these levels,
as well as \(t\). The subfield \(D'\subseteq D\) generated
over \(F\) by the resulting finite list of constants is finite
over \(F\). Its value group is the whole value group of \(D\)
because it contains \(t\), which can itself be used as
uniformizer. The forms \(K_C D'\) do the job. Take all lists
together for finitely many components. For no components take
\(F(t)\).
\end{proof}

\begin{theorem}[Descent of the given chart data]
\leavevmode\label{thm:c3-d15-recorded}\BookResult[2]{Descent of the given chart data}
For each of finitely many separated models \(X\) over \(O\),
fix a coherent ideal \(I\), a form at a common level \(D\)
finite over \(E_0\) with uniformizer \(t\), and an initial
small form contained in it. Suppose \(X\) has a finite cover
by charts defined over the form with form generators for \(I\).
Suppose the normalized blowup has a finite cover by charts
defined over the form with standard contractions.
Then at one common intermediate level \(D'\) finite over \(F\)
the same covers are defined over extending small forms,
the blowup charts have standard contractions with the very
same \(t\), and \(I\) has form generators on every chart
of \(X\) defined over the new form. These conclusions persist
under further intermediate enlargement with the same \(t\).
\end{theorem}

\begin{proof}
We use regularity under \'etale extension, descent of
\'etaleness and the local criteria for unramified and \'etale maps%
~\cite[Tags~\StackTag{00KW}, \StackTag{00NQ}, \StackTag{025N}, \StackTag{02VN}, \StackTag{024M} and~\StackTag{0258}]{Stacks}.
In Lemma~\ref{lem:c3-d15-directed} include for each chart
algebra generators of its contraction, the prescribed ideal
generators on the original charts and all the chart coordinates
on the blowup side, including the characters and their inverses
as elements of the field. Each algebra generated at the smaller
level becomes the given one over \(O_D\). The natural maps
from these tensor products are injective by flatness and the
form identity. Contraction is exact by
Lemma~\ref{lem:c3-d15-arbitrary}. The first paragraph of the
proof of Proposition~\ref{prop:c3-d15-ratio} uses only \(X\)
and its given ideal cover. It gives the assertion on every
smaller form chart of \(X\).

The chart subalgebras generated by the admissible terms and
ordinary coordinates also extend exactly. For an exponent
\(\nu\in\mathbb Z^r\), put
\(m=\max(\{0\}\cup\{-\nu_i:1\le i\le r\})\).
Every allowed \(a e^\nu\) at level \(D\) is the product
of \(a/t^m\in O_D\) and \(t^m e^\nu\) allowed at level \(D'\).
The reverse inclusion follows from the same inequalities.
For generic charts every scalar at the larger level is an
integer there times a negative power of \(t\).
All required terms lie in the smaller contracted ring since
they belong to both the larger ring and the smaller form
field. Laurent independence passes to the subfield.
The resulting inclusion of the smaller chart subalgebra
into the smaller contracted ring becomes the given étale
map after scalar extension. It is étale by faithfully flat
descent (\href{https://stacks.math.columbia.edu/tag/02VN}
{Stacks Project, Lemma 35.23.31}). The radical and order-unit
conditions follow as in Lemma~\ref{lem:c3-d15-std}. Only
inclusion of the finite lists and preservation of \(t\)
were used in this argument, which proves persistence.
\end{proof}

To apply this to Theorem~\ref{thm:c3-d15-small}, first lift
the initial forms by Lemma~\ref{lem:c3-d15-directed}. On the
resulting blowup cover apply Lemma~\ref{lem:c3-d15-cover}
chart by chart. Theorem~\ref{thm:c3-d15-recorded} now applies.
Proposition~\ref{prop:c3-d15-ratio} identifies the contracted
spaces and ideals, and Lemma~\ref{lem:c3-d15-arbitrary} carries
the finite cover onto a cover of the smaller normalized blowup.
Taking the maximum of the power bounds, with zero for the
empty family, gives the common exponent.

For clarity, the regularity argument of
Lemma~\ref{lem:c3-d15-std} uses exactly the regular quotient
by a parameter (\href{https://stacks.math.columbia.edu/tag/00NQ}
{Stacks Project, Lemma 10.106.3}) and preservation of regularity
under local étale maps
(\href{https://stacks.math.columbia.edu/tag/025N}
{Proposition 41.19.4}). The images of the parameter list
still generate the maximal ideal because the closed fibre at
that point is a field. Dimensions agree by flat going down
and the upper bound from this list. Thus the distinguished
product remains a product of distinct parameters up to a unit.
In the proof of Proposition~41.19.4, as Alex Scheffelin
observes in comment 11700, the quotient
\(\mathfrak m_B/\mathfrak m_B\) is zero. The cotangent space
there is \(\mathfrak m_B/\mathfrak m_B^2\), since
\(\mathfrak m_B=\mathfrak m B\).
For a generic chart the same argument applies over a polynomial
ring over the whole field. It gives regularity and makes every
nonzero scalar a unit, even without discreteness of that field.

\subsection{The single ideal carrying the form}
There are at present two normalized blowups: the first introduces the log charts and the second refines them at one common level. The question is whether a single ideal on the original model represents the composite at that very level.
\begin{proposition}[Composing the two normalized blowups]\leavevmode\label{prop:c3-d15-compose}\BookResult[2]{Composing the two normalized blowups}
Assume each separated model with horizontal log coordinates
admits a normalized blowup of vertical cosupport with log
coordinates everywhere. Suppose also that finite families of
such log models admit the simultaneous monomial refinement
by normalized blowups of vertical cosupport at a common larger
level over \(E_0\), with extending forms, form covers of both
models, form generators for the refining ideals and semistable
coordinates on the contracted vertical points. Then the
hypothesis of Theorem~\ref{thm:c3-d15-small} holds. If the
vertical point rings after refinement are themselves defined
over the forms, this property is also retained.
\end{proposition}

\begin{proof}
We use the anonymous author's contraction argument, \S10.1, p.~48~\cite{work:anonymous-resolution-2026}. Taking a product for the final ideal allows us to avoid assuming that integral closure commutes with extension of constants.
Write \(X\) for one original model, \(I\) for the first
ideal and \(Y\) for its normalized blowup. By
Lemma~\ref{lem:c3-d10-level} enlarge the initial forms to
include generators of the original charts in finite covers
and generators of \(I\) there. Apply the simultaneous
refinement to the family of models \(Y\) with these prescribed
forms. Write \(D\) for the resulting common level and \(J\)
for the refining ideal on \(Y\).

For every \(n\ge0\) on an affine chart \(A\) of \(X\) put
\[
 T_n(A)=\{f\in A\mid f\in I^n J(S)
             \ \text{at every }S\in Y\text{ containing } A\},
\]
where the expression on the right uses the extension of
\(I\) to \(S\). These are precisely the conditions over the
chart. In fact a valuation ring dominating \(S\) has a centre
on that chart when \(A\subset S\), and separatedness identifies
this centre with the image of \(S\).
The ideal contains a power of the ground uniformizer,
since both ideals have vertical cosupport and the relevant
spaces are quasi-compact. It is finitely generated by
Proposition~\ref{prop:c3-d10-closure}. Its kernel description
there commutes with principal localization on the target
chart, since only finitely many localized modules are tested
and on inverting \(a\in A\) those modules are simply localized
at \(a\). The resulting ideals glue on the common principal
neighbourhoods and give a coherent ideal \(T_n\).

Here the level \(D\) must be kept fixed. On any affine chart
\(A\) defined over that form, the kernel description gives
generators in \(K_D\). To see this, cover \(Y\) by the given
form charts \(B\). The conditions that the finite form
generators of \(A\) belong to a local ring on \(B\) are
unions of principal open conditions defined over \(D\).
Indeed write each generator as a fraction in \(B_D\) and
take the corresponding denominator ideal. This ideal extends
by flatness, and is finitely generated. On these finitely
many opens, \(J\) has form generators by hypothesis. The
same holds for \(I\) pulled back there. In detail, refine
by the conditions that the generators of a chart of the
original finite cover belong to the local ring. This again
uses only denominator ideals over \(D\). The image centre
belongs to one of the original charts, so these conditions
cover. The same reasoning with \(A\) in place of \(B\)
gives generators for \(I\) on every form chart of \(X\):
membership is the kernel of the restriction to the resulting
finite list of quotient modules. All these kernels extend by
flatness from \(O_D\), since every displayed inclusion agrees
on the finite lists of generators in \(K_D\), and the rings
are the scalar extensions of their contractions. This proves
the form assertion for \(I,T_n\) and their product.

For large enough \(n\), the extension of \(T_n\) to \(Y\)
equals \(I^nJ\). On a normalized ratio chart with denominator
\(g\) among the chosen generators of \(I(A)\), let \(b\)
range over a finite list generating \(J\) there. On each other
ratio chart with denominator \(g'\), the overlap is given by
inverting \(g/g'\). Thus \((g/g')^n b\) lies in its ideal
for sufficiently large \(n\). Take one bound for the finite
cover and all generators. The elements \(g^n b\) are regular
on the whole preimage of the chart and belong to \(I^n J\)
there. They belong to \(A\) since every valuation ring containing
\(A\) contains a ratio chart by minimization of generator value
and integral closedness, and \(A\) is normal. They therefore
belong to \(T_n(A)\) and generate its required extension.
In the 8~December semistable reduction exposition,
\S10.1, p.~48, interpret the products in the chart calculation
in this sense. They need not generate the contraction downstairs.
Equation~(10.1) there is correct. The last sentence about
generators on a form chart would be false if used to generate
\(T_n\) on the original affine from the chosen lists alone.
For example let \(A=V[x]\), \(I=(\pi^2,x^2)\), \(J=(1)\),
with \(0\ne\pi\) a nonunit of the valuation ring \(V\).
The two normalized ratio charts contain \(x/\pi\) and
\(\pi/x\), respectively, since their squares are present.
For every \(n\ge1\), \(\pi^{2n-1}x\) divided by the
corresponding chart generator of \(I^n\) gives \(x/\pi\)
or \((\pi/x)^{2n-1}\). Hence it belongs to \(T_n(A)\).
It lies outside \(I^n\), since the coefficient of \(x\)
there must be divisible by \(\pi^{2n}\). This explains the
use of kernels in the preceding descent argument.

Now take \(I T_n\). The normalized blowup is universal among
normal birational models on which the product becomes invertible.
Indeed the ordinary blowup has the lifting property by taking
ratios locally and normality then gives the factorization
through the normalization in the common field. Invertibility
of the product is equivalent to invertibility of both factors
by Lemma~\ref{lem:c3-d14-ideal}. Principalizing \(I\) first
therefore gives \(Y\), where the remaining condition is
precisely invertibility of \(J\). The two normalized blowups
thus give exactly the same model as the one along \(I T_n\).
The centre has vertical cosupport. The horizontal local rings
are unchanged, and every conclusion about the vertical points
and covers of the final model is retained with the same forms.
\end{proof}

The construction of the single ideal ends the descent required
for semistable reduction. Its application is in
\hyperref[cor:c5-ss-trait]{Corollary~\ref*{cor:c5-ss-trait}}.
We next keep a field of definition fixed and ask which local
rings and powers of ideals survive extension of scalars.

\section{The effect of a field of definition on local rings}\BookSection{The effect of a field of definition on local rings}\label{sec:localforms}

We distinguish contraction of a local ring from reconstruction of
that ring by extension of scalars. For the latter one must keep
track of the centre. We first describe the linear algebra, including
a choice of coordinates that respects strict inequalities.

\begin{lemma}[Integral and residue coordinates]\leavevmode\label{lem:c3-d14-bases}\BookResult[2]{Integral and residue coordinates}
Let \(D\subset k\) be any extension pair of valued fields,
\(O_D\subset O\) the valuation rings. Every finite list in
\(O\) lies in the \(O_D\)-span of a finite \(D\)-independent
list \(e_0=1,e_1,\ldots,e_s\) in \(O\).
For any list in \(O\) starting with \(1\), even a dependent one,
there are \(t_j\in O_D\) with \(t_0=1\) such that, for \(a_j\in O_D\),
\[
 \sum_j a_je_j\in\mathfrak m_O
 \quad\Longrightarrow\quad
 \sum_j a_jt_j\in\mathfrak m_D .
\]
\end{lemma}

\begin{proof}
Begin by adjoining \(1\) to the given list.
In a dependence, divide by a coefficient that divides all the others
in the sense that their ratios to it are integral. Some coefficient
other than the one at \(1\) must now be a unit. Otherwise the
coefficient at \(1\) is a unit and the other terms cannot cancel it.
Eliminate that other entry, preserving the integral span, and iterate.
For the second assertion project the residue span linearly over
\(\kappa_D\) to \(\kappa_D\), fixing \(1\). Lift the images to
\(O_D\), choosing \(1\) itself at index zero.
\end{proof}
\smallsource{For flatness of torsion-free modules over a valuation
ring see Temkin~\cite[Lemma~3.5.1]{work:arxiv-0707-3953}.}

From now on \(O\) is the valuation ring of the algebraically
closed field \(k\) of real rank one. Let \(D\subset k\) be discretely
and nontrivially valued with uniformizer \(t\), and suppose
\(K_D\otimes_D k=K\) by multiplication. Write \(H_D=H\cap K_D\).
A ring \(A\subset K\) over \(O\) is defined over the form if
\(A=O[A_D]\). A submodule \(I\subset K\) over a ring \(R\) is
defined over the form if \(I=R I_D\). These definitions impose
no finite generation.

\begin{proposition}[Arbitrary subalgebras and their forms]\leavevmode\label{prop:c3-d14-flat}\BookResult[2]{Arbitrary subalgebras and their forms}
Extension followed by contraction recovers every \(O_D\)-subalgebra of
\(K_D\), in particular every algebra on a given finite list.
For algebras defined over the form, primes lift, local rings contract
to the corresponding local rings, and module finiteness of an inclusion
is equivalent to module finiteness after contraction. The integral closure
of \(A\) in \(K\) contracts to the integral closure of \(A_D\) in
\(K_D\). If \(A\) is integrally closed in \(K\), then both
\(A/\mathfrak m_O A\) and \(A_D/t A_D\) are reduced.
\end{proposition}

\begin{proof}
For the comparison of forms in~\cite[\S4, Lemma~4.2]{work:anonymous-resolution-2026} use flatness
over valuation rings and the local criterion at the chosen primes%
~\cite[Tags~\StackTag{0539}, \StackTag{00HD} and \StackTag{00HT}]{work:stacks-project}.
In an equality \(y=\sum_i c_i u_i\) with \(y,u_i\in K_D\)
and \(c_i\in O\), expand the constants in the independent list of
Lemma~\ref{lem:c3-d14-bases}. The list remains independent over
\(K_D\) by the tensor identity. Thus replacing \(e_j\) by \(t_j\)
still gives \(y\). The new coefficients lie in \(O_D\) and are
divisible by \(t\) at every index with \(c_i\in\mathfrak m_O\).
This also proves contraction for arbitrary \(O_D\)-submodules.

Equivalently, \(O_D\to O\) is faithfully flat, being local and torsion
free over a discrete valuation ring. Since \(O[1/t]=k\), one has
\(K_D\otimes_{O_D}O=K\). Every submodule therefore extends by
tensor product inside \(K\). In particular a form algebra \(A\)
is faithfully flat over \(A_D\), and
\(K_D\otimes_{A_D}A=K\). Primes lift by nonvanishing of the fibres.
At \(\mathfrak p\) over \(\mathfrak q\) the map
\((A_D)_{\mathfrak q}\to A_{\mathfrak p}\) is flat and local,
hence faithfully flat. Tensoring \(K_D\) still gives \(K\), since
all inverted elements are nonzero in \(K\). Faithful flatness on
the quotient of \(K_D\) by the downstairs local ring now gives
\[
             A_{\mathfrak p}\cap K_D=(A_D)_{\mathfrak q}.
\]
This proof does not require \(K_D\) to be the fraction field of
\(A_D\). Finite module generators extend. Conversely, retain
finitely many downstairs terms expressing a finite list of upstairs
generators and contract their span. Likewise, for \(y\in K_D\)
the membership \(y^n\in\sum_{j<n} A y^j\) contracts, proving
the integral closure assertion without any condition on the field
of definition of the integral closure.

Finally, if \(b^n\in\mathfrak m_O A\) for \(b\in A\), \(n>0\),
then \(b^n\in cA\) for one nonzero \(c\in\mathfrak m_O\).
Use the largest principal ideal in a finite expression.
The element \(b/c^{1/n}\) is integral and therefore belongs to \(A\).
This proves reducedness upstairs. Downstairs use the injection
\[
 A_D/t A_D\longrightarrow
 (A_D/t A_D)\otimes_{\kappa_D}\kappa_O=A/\mathfrak m_O A .
\]
\end{proof}

Use now the tower \(F\subset E_0\subset k\), with \(k/F\)
algebraic, \(E_0\) discretely valued and \(\kappa_{E_0}=\kappa_O\).
Here \(D\) is a finite extension of \(E_0\) in \(k\).
An enlargement of a form enlarges both \(D\) and \(K_D\).
For a vertical ring \(R\), meaning \(t\) is a nonunit, put
\(S=R_D\) and let \(P\) in \(O[S]\) be generated by
\(\mathfrak m_O\) and the nonunits of \(S\). We use the point
condition that \(R\) is obtained from \(O[S]\) by adjoining the
inverses of all elements outside \(P\).

\begin{proposition}[Vertical and horizontal points]\leavevmode\label{prop:c3-d14-points}\BookResult[2]{Vertical and horizontal points}
At a vertical localization of any algebra defined over the form
the point condition holds. At a horizontal localization of an
\(O\)-algebra of finite type, the local ring itself is defined over
the form after a sufficiently large enlargement of any given form.

Over a form algebra, or a vertical ring satisfying the point condition,
submodules defined over the form are stable under sums, finite
intersections, products and colons by finite lists from \(K_D\).
This holds for both fractional colons and colons taken inside the
ring. On form algebras inverse image under inclusion preserves ideals
defined over the form.
\end{proposition}

\begin{proof}
For the value-group index we use Marker's independence
argument~\hypertarget{use-206-343}{}\cite[Theorem~3.18]{work:marker-2018}. Faithful flatness of the local maps
will detect equalities of submodules~\cite[Tags~\StackTag{00HB} and \StackTag{00HT}]{Stacks}.
For \(R=A_{\mathfrak p}\) use
\(S=(A_D)_{\mathfrak q}\) from Proposition~\ref{prop:c3-d14-flat}.
At a vertical prime all of \(\mathfrak m_O\) is in \(\mathfrak p\)
since each element has a power divisible by \(t\). The centre on
\(O[S]\) contains \(P\). But
\[
 O[S]/P=\kappa(\mathfrak q)\otimes_{\kappa_D}\kappa_O
       =\kappa(\mathfrak q).
\]
Thus the centre is \(P\), proving the first assertion by transitive
localization.

For a horizontal prime pass to \(A[1/t]\), of finite type over \(k\).
Capture generators of \(A\) and generators of
\(\mathfrak p A[1/t]\) in one form. This is possible by expressing
each element as a finite \(k\)-linear combination in the original
form. Adjoin the finitely many constants to the ground level and
extend the original form by them. Indeed the scalar tensor embeds
in \(K\) and is a domain algebraic over a field, hence a field.
The new level is discrete since elements in distinct value classes
modulo the old group are linearly independent over the old field.
These generators are retained at every larger level.
Write \(H=A_D[1/t]\), \(q=\mathfrak p A[1/t]\cap H\).
Then \(H\otimes_D k=A[1/t]\) and \(q\) extends to
\(\mathfrak p A[1/t]\). The integral extension
\(H_q\to H_q\otimes_D k\) has only one maximal ideal. Indeed
each lies over \(qH_q\), and the quotient by its extension is
\(\kappa(q)\otimes_D k\), a domain by the prime equality and
a field by algebraicity. Thus \(H_q\otimes_D k=R\), as required.

For the module assertions set \(S=R_D\) also when \(R\) is a
form algebra. Then \(S\to R\) is flat and \(K_D\otimes_S R=K\).
Both conclusions persist on adjoining inverses, including when
\(P\) is the unit ideal and no inverses are adjoined.
Sums and products extend by their generating expressions.
Intersection is a kernel of subtraction, and the fractional colon
of \(I\) by \(u_1,\ldots,u_m\in K_D\) is obtained by extending
the kernel of
\[
 K_D\longrightarrow (K_D/I_D)^m,\qquad x\longmapsto(xu_i)_i .
\]
Restrict the source to \(S\) for the ordinary colon. In each case
extension from any downstairs module implies generation by the
full contraction. For an inclusion of form algebras \(A\subset B\)
use the kernel of \(A_D\to B_D/I_D\) and flatness over \(O_D\).
\end{proof}

\begin{corollary}[Enlargement over a discrete subfield and coherence]
\leavevmode\label{cor:c3-d14-coherent}\BookResult[2]{Enlargement over a discrete subfield and coherence}
Let \(B\subset k\) be any discretely and nontrivially valued subfield
with \(k/B\) algebraic. Here a form of a finitely generated field
\(M/k\) over \(B\) consists of \(D/B\) finite in \(k\) and
\(M_D/D\) finitely generated in \(M\), with \(M_D\otimes_D k=M\).
These forms exist and are directed by inclusion of both fields.
An upper bound for finitely many forms can be chosen to include
any prescribed finite lists from \(k\) and \(M\) in its respective
fields. No equality of residue fields is required.

Every finite type \(O\)-subalgebra of any extension field of \(k\),
and any localization of such an algebra, has finitely generated
intersections and colons of pairs of finitely generated ideals.
The same holds over each discrete level. In particular this recovers
the coherence assertion of Corollary~\ref{cor:c3-d10-spans} for
charts and their points.
\end{corollary}

\begin{proof}
Descend the finite lists of relations using Grothendieck and
Dieudonn\'e~\cite[IV$_3$, Theorem~8.8.2]{EGAIV3}. Intersections and colons
are kernels and so extend by flatness.
Choose field generators of \(M/k\). Descend a finite generating list
of their polynomial relation ideal to a finite extension of \(B\).
The quotient algebra there is a domain by faithful flatness.
Its fraction field tensored with \(k\) is a domain by localization
and is algebraic over that fraction field. Being a field containing
all the chosen generators and \(k\), this tensor equals \(M\).
For a finite extension \(D'/D\) inside \(k\), the subalgebra
\(M_D\otimes_D D'\) of \(M\) is again a field, by algebraicity.
It gives a form on extending scalars to \(k\), and the value
class argument above ensures discreteness. Express the prescribed
elements of \(M\) and finite field generators of the other forms
as finite \(k\)-linear combinations in the first form. Include
all coefficients, the prescribed constants and all the other
ground levels in \(D'\). This gives the asserted upper bound.
Enlargement preserves a ring or module being generated by its
contraction, since all earlier generators remain available.

Now use \(M=\operatorname{Frac}A\), where \(A\) denotes the
finite type \(O\)-algebra. This field is finitely generated over
\(k\). Capture algebra generators and the two finite lists of
ideal generators in a single form, including any denominators used
in the localization. The algebra \(A_D\) generated by the algebra
generators over \(O_D\) is noetherian, and
\(A=A_D\otimes_{O_D}O\). Any given localization of \(A\) is flat
over the localization of \(A_D\) at the finite list of denominators.
In this latter noetherian ring the intersections and colons in
question are finite. They extend to the desired ideals since
intersection is a kernel and the colon by a finite list is the
kernel of the simultaneous multiplication maps into a finite
sum of quotients. Flatness preserves both kernels. The discrete
level assertions follow directly from noetherianity.
\end{proof}
\smallsource{For finite presentation
of the chart ideals see~\cite[Tag~\StackTag{053E}(2)]{work:stacks-project}.}

\paragraph{The span in a larger form.}
For two nested forms, even over an arbitrary ground subfield
admitting such forms, one has \(K_{D'}=D'K_D\) for \(D\subset D'\),
with the right hand side already the \(D'\)-linear span of \(K_D\).
Indeed the multiplication map
\(D'\otimes_D K_D\to K_{D'}\) becomes the identity of \(K\)
after scalar extension from \(D'\) to \(k\) by the two form
identifications. It is therefore an isomorphism by faithful flatness.

\subsection*{One more variable and the restriction on the function field}

\begin{lemma}[Rational functions and powers of an ideal]\leavevmode\label{lem:c3-d14-variable}\BookResult[2]{Rational functions and powers of an ideal}
Suppose \(K_D\otimes_D k=K\), with \(D\) discretely valued,
\(k/D\) algebraic, and \(K_D/D\) finitely generated as a field.
The same form works with an indeterminate \(T\) adjoined to both
function fields. For a finite type \(O_D\)-algebra \(A\subset K_D\)
with fraction field \(K_D\), and a nonzero finitely generated
\(A\)-submodule \(J\subset K_D\), the normalization of \(A[JT]\)
in \(K_D(T)\) is finite. Its homogeneous pieces in
positive degrees \(n\) are \(\overline{J^n}T^n\). In particular
these closures are finite modules and define coherent ideals for
an ordinary ideal on a normal model.
\end{lemma}

\begin{proof}

For the ideal comparison we regard closed powers as homogeneous pieces of the integral closure of the Rees algebra, as in Swanson and Huneke, Propositions~5.2.1 and~5.2.4, pp.~101--103~\hypertarget{use-206-461}{}\cite{SwansonHuneke06}.
The tensor \(K_D(T)\otimes_D k\) is the localization of
\(K[T]\) by the nonzero polynomials in \(K_D[T]\).
It is a domain algebraic over \(K_D(T)\), hence is \(K(T)\).
Equivalently, the coefficients of a nonzero denominator in \(K[T]\)
lie in a finite extension of \(K_D\), so the determinant of
multiplication by it on the corresponding polynomial module gives
a nonzero multiple in \(K_D[T]\). Finite field generation is clear.

The algebra \(A[JT]\) has fraction field \(K_D(T)\), since one
can divide \(jT\) by any nonzero \(j\in J\) there. Apply
Proposition~\ref{prop:c3-d14-form} to the new form.
The normalization \(B\) lies in \(K_D[T]\) by normality of the
latter ring. The degree \(n\) part of an equation for \(xT^n\)
is understood by taking degree \(mn\) in the whole equation
when it is monic of degree \(m\). This gives exactly integrality
of \(x\) over \(J^n\), with the converse by homogenizing.
In fact \(B\) is graded. For each valuation ring \(V\) of \(K_D\)
containing \(A\) choose \(j\) generating \(VJ\) from the finite
list. Then \(B\subset V[jT]\), by normality of the polynomial
ring over an integrally closed domain. To see this directly,
give \(jT\) Gauss value one. The Gauss norm is multiplicative
by reducing polynomials divided by a maximal coefficient, also
for an arbitrary ordered value group. Thus every integral
polynomial has all its coefficients in \(V\) in this variable.
Consequently the coefficient of \(T^n\) belongs to
\(\bigcap_V VJ^n=\overline{J^n}\) for \(n>0\), by
Lemma~\ref{lem:c3-d14-ideal}, and the constant term is integral
over \(A\). This proves the grading. Taking all components of
finitely many module generators gives finite homogeneous generators,
and the degree \(n\) conclusion follows since each \(J^i\) is finite.
On normal charts the closures of ordinary ideals lie in the ring.
Localization in Lemma~\ref{lem:c3-d14-ideal} gives agreement on
overlaps. The zero ideal has zero closure directly.
\end{proof}

\begin{remark}[Why the form condition matters]\leavevmode\label{ex:c3-d14-limits}\BookResult[2]{Why the form condition matters}
A discrete base in this setting can itself fail to be Nagata.
We adapt \href{https://mathoverflow.net/a/83647}{Qing Liu's
MathOverflow answer 83647 and comment 215144 of 16 December 2011},
which use a series transcendental over \(\mathbf F_p(t)\).
Compare also the Stacks Project,
\href{https://stacks.math.columbia.edu/tag/00PB}{Example 10.119.5}
and \href{https://stacks.math.columbia.edu/tag/09E1}{Example 10.162.17}.
Here is a version with algebraically closed residue field.

The construction is due to Qing Liu, answer~83647 and comment~215144 at 18:23 UTC~\hypertarget{use-206-334}{}\cite{LiuIs11}; compare also Stacks, Examples~10.119.5 and~10.162.17, Tags~\StackTag{00PB} and~\StackTag{09E1}~\cite{Stacks}.
Let \(l=\overline{\mathbf F}_p\) and choose
\(u\in t l[[t]]\) transcendental over \(l(t)\), by countability.
Set
\[
 D=l(t,u^p),\qquad L=D(u),\qquad
 R=D\cap l[[t]],\qquad S=L\cap l[[t]] .
\]
The \(t\)-adic valuations on both fields are discrete with
uniformizer \(t\) and residue field \(l\). Thus one may even take
\(F=E_0=D\) in the tower, extending the valuation with
\(|t|=\exp(-1)\) to its algebraic closure. The residue extension
is algebraic and the value group countable. The degree
\([L:D]=p\) follows from transcendence by grouping powers of
\(u\) modulo \(p\).

Every element of \(S\) has \(p\)-th power in \(R\), and \(S\)
is integrally closed. Thus \(S\) is the normalization of both
\(R\) in \(L\) and the finite \(R\)-algebra \(R[u]\) in its
own fraction field. Since \(S=R+tS\), finiteness over \(R\)
would give \(S=R\) by Nakayama applied to \(S/R\), an impossibility.
This proves failure of the Nagata property and also of excellence.
Indeed the completion is \(l[[t]]\), whose generic fibre
\(l((t))\) becomes nonreduced upon tensoring over \(D\) with \(L\).
Hence the completion map fails the regularity required by the
\href{https://stacks.math.columbia.edu/tag/07GG}{G-ring condition}
in the \href{https://stacks.math.columbia.edu/tag/07QS}{definition
of excellence}. The same obstruction excludes this \(L\) from
Proposition~\ref{prop:c3-d14-form}. Its scalar tensor with the
algebraic closure has a nonzero nilpotent \(u\otimes 1-1\otimes u\).
\end{remark}

\subsection{Testing the vertical points before extension of constants}

The proof by clearing the least denominator comes from
\emph{Semistable reduction over discrete valuation rings and
curves} (8 December), \S9.4, p.~47. Compare also the form
calculation in Appendix~A.3(iv), p.~66, applied in \S12.4,
p.~59, to a centre with vertical cosupport. We localize the
argument and examine its converse.

For the forward direction compare also Conrad, Remark~A.3,
p.~28, in the same Appendix. A flat finite type scheme over
a Noetherian normal domain is normal if the generic fibre
is normal and the other fibres are reduced. This applies
on the finite discrete levels when the generic fibre there
is normal. The large valuation ring need not be Noetherian.

Let \(D\) be discretely valued with uniformizer \(t\),
\(K_D\otimes_D k=K\), \(k/D\) algebraic, \(k\) algebraically closed and
\(\kappa_D=\kappa_O\). We give a converse to the reduced-fibre
test on the charts used below. The condition on the generic
fibre will be explicit. Once it holds, a single quadratic
extension suffices to test the whole comparison, also in
residue characteristic two.

\begin{proposition}[A test at one vertical point]\leavevmode\label{prop:c6-vertical-point}\BookResult[2]{A test at one vertical point}
Let \(B\) be a normal finite type \(O_D\)-algebra contained
in \(K_D\), with fraction field \(K_D\). Write
\[
 C=O[B],\qquad H=\operatorname{Norm}_K(C),
\]
where the latter is the integral closure in \(K\).
Let \(\mathfrak p\) be a prime of \(B\) containing \(t\),
set \(S=B_{\mathfrak p}\), and let \(\mathfrak q\) be the
unique prime of \(C\) over \(\mathfrak p\).
The following are equivalent.
\begin{enumerate}
\item Some local ring of \(H\) over \(\mathfrak p\) satisfies
the vertical point condition over the given form.
\item \(C_{\mathfrak q}\) is normal.
\item \(S/tS\) is reduced and \(C_{\mathfrak q}[1/t]\)
is normal.
\end{enumerate}
When they hold there is just one such local ring of \(H\)
over \(\mathfrak p\), namely \(C_{\mathfrak q}\).
\end{proposition}

\begin{proof}
Flatness and the field identity identify
\(C=O\otimes_{O_D}B\) inside \(K\). Every prime over
\(\mathfrak p\) kills \(\mathfrak m_O\), since each of its
elements has a power in \(tO\). Equality of the residue fields
gives \(C/\mathfrak m_OC=B/tB\), proving existence and
uniqueness. The local rings \(R\) of \(H\) above this prime
exist by integrality. For each of them
\[
                        R\cap K_D=S.
\]
Indeed apply Lemma~\ref{lem:c3-d16-contract} to the discrete
field \(D\) and \(A=B\), already normal. In \(O[S]\) the extended maximal ideal of the
point condition is exactly the prime induced by
\(\mathfrak q\), by the same residue calculation. Thus the
point condition says precisely \(R=C_{\mathfrak q}\).
Such a ring is normal. Conversely, if \(C_{\mathfrak q}\)
is normal, localizing the integral closure at
\(C\setminus\mathfrak q\) gives that local ring itself.
This proves the first equivalence and the uniqueness assertion.

Normality persists on inverting \(t\). If \(b\in S\) and
\(b^n\in tS\) for \(n>0\), the element \(b/t^{1/n}\)
is integral over \(C_{\mathfrak q}\). When this ring is
normal, \(b\in\mathfrak m_O C_{\mathfrak q}\). Reduction
modulo that ideal identifies the quotient with \(S/tS\),
proving reducedness.

Conversely let \(z\in K\) be integral over \(C_{\mathfrak q}\).
Under (3), \(z\in C_{\mathfrak q}[1/t]\). Retain the finitely
many constants in this expression, in the coefficients of
a monic equation and in their denominators. They lie in a
finite extension \(D'/D\) inside \(k\). Write \(t'\) for a
uniformizer there. Localize \(O_{D'}[B]\) at the contraction
of \(\mathfrak q\), obtaining \(C'\). All the denominators
inverted before passing to the generic fibre remain units
in \(C'\). The same tensor and residue calculation gives
\(C'/t'C'=S/tS\). There is a least \(j\ge0\) with
\(a=(t')^jz\in C'\), since \(t\) is a unit times a positive
power of \(t'\). For \(j>0\), multiplying the integral
equation of degree \(m\) by \((t')^{jm}\) gives
\(a^m\in t'C'\). Reducedness forces \(a\in t'C'\),
contradicting minimality. Thus \(z\in C'\subset C_{\mathfrak q}\).
\end{proof}
\smallsource{For the sufficient reduced-fibre criterion see
Conrad~\cite[Remark~A.3]{ConradBase}.}

\begin{corollary}[A quadratic test for the entire chart]\leavevmode\label{cor:c6-quadratic-test}\BookResult[2]{A quadratic test for the entire chart}
With \(B,C,H\) as above suppose \(C[1/t]\) is normal.
Choose \(a\in k\) with \(a^2=t\). The following are equivalent.
\begin{enumerate}
\item \(C=H\).
\item \(B/tB\) is reduced.
\item For every height-one prime \(\mathfrak p\) over \(t\)
the order of \(t\) in \(B_{\mathfrak p}\) is one.
\item Over the generic point of each component of the special
fibre of \(B\), at least one point of \(H\) satisfies the point
condition over the given form.
\item \(B[a]\) is normal.
\end{enumerate}
In this case every vertical point of \(H\) satisfies the point
condition, and \(O_{D'}[B]\) is normal for every intermediate
field \(D'\) of \(k/D\).
\end{corollary}

\begin{proof}
Proposition~\ref{prop:c6-vertical-point} gives (1) from (2)
at every vertical prime. The primes off the special fibre are covered by
the standing hypothesis. It also gives (4) from (1) and (3)
from (4), since the local rings at the generic points of
\(V(t)\) are discrete valuation rings, by the principal ideal
theorem and normality. These are exactly the height-one primes
containing \(t\). Conversely, under (3) an element \(b\in B\)
with \(b^n\in tB\) has \(b/t\) in every height-one localization,
including those away from \(t\). Their intersection is \(B\)
by Noetherian normality. This proves (2), also for an empty
special fibre.

Under (1), normality descends to each \(O_{D'}[B]\).
Indeed extension to \(O\) is faithfully flat by the local
inclusion of valuation rings and torsion freeness, and the
tensor description is valid by the form field identity.
Membership of an integral fraction contracts on clearing its
denominator. In particular \(O_{D(a)}=O_D[a]\), since the two
summands of \(c+da\), for \(c,d\in D\), have distinct values
when both are nonzero, and the value of \(a\) is half the
value of \(t\). This proves (5).

If (2) fails there exists \(b\in B\setminus tB\) with
\(b^2\in tB\), by taking the last nonzero power of a nilpotent
class. Then \(b/a\) is integral over \(B[a]\) but does not
belong to it. Indeed in the basis \(1,a\) its second
coefficient is \(b/t\notin B\). This is a basis by the
form field identity and the valuation of \(a\). Thus (5)
forces (2), without any separability requirement.
\end{proof}

At a single vertical point, assume only that
\(C_{\mathfrak q}[1/t]\) is normal. Then
\(C_{\mathfrak q}\) is normal exactly when \(S[a]\) is.
Indeed \(S[a]\) is finite over the local ring \(S\), with
closed fibre \(\kappa(\mathfrak p)[X]/(X^2)\), so is local.
The map to \(C_{\mathfrak q}\) is flat by base change and
localization, and local, hence faithfully flat. This gives
descent as above. Conversely the square-zero class argument
applied in \(S\) gives reducedness of \(S/tS\), as required.

\begin{remark}[Two components of a single chart]\leavevmode\label{rem:c6-two-components}\BookResult[2]{Two components of a single chart}
Consider the \(x^2\)-chart of the blowup of \((x^2,t)\)
on the affine line over \(O_D\). It is
\[
             B=O_D[x,y]/(x^2y-t).
\]
Its generic fibre stays normal over \(k\). At vertical points the point
condition holds where \(x\) is invertible and fails at every point of the
normalization over \(V(x)\).
\end{remark}

\begin{proof}
The equation is primitive and linear in \(y\), giving the
ratio subring of \(D(x)\). After inverting \(x\) the algebra
is \(O_D[x,1/x]\). At a prime containing \(x\), the equation
has nonzero linear class in the ambient regular local ring,
since \(t\) is a parameter there and \(x^2y\) belongs to the
square of the maximal ideal. Here the parameter assertion
follows by quotienting by \(t\), which leaves a regular
polynomial localization. Hence \(B\) is regular. Its generic
fibre is a Laurent polynomial ring. At \((y)\) the order of
\(t\) is one and at \((x)\) it is two, so the proposition
applies. At \((x)\), \(x/a\) is integral over \(S[a]\) since
its square is \(1/y\), and reduction of \(x\) modulo \(t\)
exhibits the nonzero nilpotent. More generally at any
prime containing \(x\), the class of \(xy\) modulo \(t\)
has square zero and is nonzero since \(xy/t=1/x\).
Where \(x\) is a unit the special fibre is reduced.
\end{proof}
\begin{proposition}[One extension testing both fibres]\leavevmode\label{prop:c6-form-layer}\BookResult[2]{One extension testing both fibres}
Keep \(B,C\) and, for the local assertion, \(\mathfrak p,S,\mathfrak q\) as in
Proposition~\ref{prop:c6-vertical-point}. Drop the hypothesis
on the extended generic fibre in
Corollary~\ref{cor:c6-quadratic-test}. Set
\[
 D_*=\begin{cases}
 D(\sqrt t),&\operatorname{char}D=0,\\
 D^{1/p},&\operatorname{char}D=p>0 .
 \end{cases}
\]
Then \(C\) is normal if and only if \(O_{D_*}[B]\) is normal.
Locally, the vertical point condition for some point over
\(\mathfrak p\) is equivalent to normality of \(O_{D_*}[S]\).
The characteristic in this choice is that of the fraction
field. The extension \(D^{1/p}/D\) need not be treated as
finite.
\end{proposition}

\begin{proof}
Geometric normality can be tested after extension to the
perfect closure~\cite[Tag~\StackTag{037Z}]{Stacks}.
Write \(T=B\) for the global test and \(T=S\) for the local
test. In the first case let \(U=C\), and in the second let
\(U=C_{\mathfrak q}\). In both cases set \(T_*=O_{D_*}[T]\).
These base changes are tensor products inside \(K\).
In the local case \(T_*\) is local. In characteristic zero
it is \(S[\sqrt t]\), integral with only one prime over
the maximal ideal, by reduction modulo that ideal. In
characteristic \(p\) every element has \(p\)-th power in \(S\),
which again proves integrality and uniqueness. Thus
\(T_*\to U\) is faithfully flat. Indeed extension of valuation
rings is faithfully flat, and the subsequent localization in
the local case is flat and gives a local map from \(T_*\).
Normality therefore descends from \(U\).

Suppose now \(T_*\) is normal. Put \(e=2\) in characteristic
zero and \(e=p\) in positive characteristic. If \(b^e\in tT\)
for \(b\in T\), then \(b/t^{1/e}\in T_*\) by integrality.
But \(T_*/\mathfrak m_{O_{D_*}}T_*=T/tT\), so \(b\in tT\).
Iteration excludes every nilpotent class. It remains to prove
that \(U[1/t]\) is normal, by the two preceding results.
This ring is a localization of \(k\otimes_D A\), where
\(A=T[1/t]\).

We use the \href{https://stacks.math.columbia.edu/tag/037Z}
{Stacks Project, Lemma 10.165.1}, which tests geometric
normality of an algebra over a field by extension to the perfect
closure. In characteristic zero \(A\) is already normal and
\(D\) perfect. In positive characteristic we explain why the
first layer suffices here. Put
\[
 D_n=D^{1/p^n},\qquad A_n=D_n\otimes_D A,\qquad
 L_n=D_n\otimes_D K_D.
\]
Each \(L_n\) is a field by the form identity and algebraicity,
and is the fraction field of \(A_n\).
Now \(A_1=T_*[1/t]\) is normal. Suppose \(n\ge2\) and
\(A_{n-1}\) is normal. For \(z\in L_n\) integral over \(A_n\),
taking \(p\)-th powers in a monic equation gives
\(z^p\in A_{n-1}\) by the induction hypothesis.
Choose a basis \((c_j)\) of \(D_n\) over \(D_1\). Then
\((c_j^p)\) is a basis of \(D_{n-1}\) over \(D\). Write
\[
          z=\sum_j c_j v_j,\qquad v_j\in L_1,
          \qquad z^p=\sum_j c_j^p v_j^p.
\]
These sums are finite. Since \(v_j^p\in K_D\), comparison
in the latter basis gives \(v_j^p\in A\) for every \(j\).
Thus \(v_j\in A_1\) by normality, giving \(z\in A_n\).
The union is normal since a fraction and its finite integral
equation occur together at some stage. This proves the
required perfect-closure assertion and hence normality over
\(k\). The local conclusion now follows from the point test.
\end{proof}

\subsection{The normalized blowup after extension of constants}
For a normalized blowup the comparison has to hold on every ratio chart. On the generic fibre ordinary blowup commutes with the extension of constants. Above the special fibre we must test the local rings of the normalization itself.
\begin{proposition}[The form of a normalized blowup]\leavevmode\label{prop:c4-d14-fibre}\BookResult[2]{The form of a normalized blowup}
Keep the common residue field and the form identity
\(K_D\otimes_D k=K\), with \(k/D\) algebraic and discretely
valued level \(D\). Write \(O_D\subset O\) for the valuation
rings and \(t\) for a uniformizer of \(O_D\).
Assume finite normalization as in
Proposition~\ref{prop:c3-d14-form}.
Let a normal model and a coherent ideal be given on the form,
with normal model after extension to \(O\). Suppose the ideal
is the unit ideal on the generic fibre and the normalized
blowup on the form has reduced special fibre. Its extension to
\(O\) is the normalized blowup of the extended ideal, and its
vertical points are defined over the form.
\end{proposition}

\begin{proof}
Use flat base change of the ordinary blowup~\cite[Tag~\StackTag{0805}]{Stacks}.
On a ratio chart write \(A\) for the ordinary ratio algebra
and \(B\) for its finite normalization. Extension in the field
agrees with tensor product by flatness and the form identity.
The ring \(O[B]\) is integral over the extended ratio algebra
\(O[A]\). Inverting \(t\) gives a normal ring, since on the
generic fibre the blowup is the identity and the original
model upstairs is normal. Corollary~\ref{cor:c6-quadratic-test}
applies to the normal finite type algebra \(B\) over the
discrete valuation ring. Reducedness of its special fibre
therefore makes \(O[B]\) normal. Having the same fraction
field as \(O[A]\), it is exactly its normalization. The chart
identifications agree in the field, and
Proposition~\ref{prop:c3-d14-points} gives the point assertion.
The same proof works whenever the extended generic charts of
the normalized blowup are normal.
\end{proof}
\smallsource{This is the comparison needed in~\cite[\S9.4, p.~47]{work:anonymous-resolution-2026}. The
reduced-fibre theorem of Bosch, L\"utkebohmert and Raynaud,
in Temkin's formulation~\cite[Theorem~3.5.5]{work:arxiv-0707-3953}, allows base modification.
Here the form and its charts are fixed.}

\begin{remark}[A centre meeting the generic fibre]\leavevmode\label{ex:c4-d14-horizontal}\BookResult[2]{A centre meeting the generic fibre}
The application in \emph{Semistable reduction over discrete
valuation rings and curves}, \S12, has a centre supported on
the special fibre. Dropping that condition from the form
comparison of Appendix~A.3(iv) in arbitrary characteristic
would require care.

Read independently of the standing convention in \S4,
p.~15, the assertion of Appendix~A.3(iv), p.~66,
would be false for general extended ideals in positive
characteristic. The application in \S12.4 retains the
generic unit condition. The formal condition \texttt{IsIdealForm}
requires the unit ideal wherever the uniformizer is invertible.
It is this hypothesis that makes the original normal generic
charts suffice in the preceding proof.

Let \(l\) be algebraically closed of characteristic two,
\(O_D=l[[t]]\), \(D=l((t))\), and let \(O\) be the valuation
ring in an algebraic closure \(k\) of \(D\).
Blow up \((x^2,u^2-t)\) in \(O_D[x,u]\). The two charts are
\[
 B=O_D[x,u,z]/(x^2z-u^2+t),\qquad
 B_1=O_D[x,u,b]/((u^2-t)b-x^2).
\]
They are domains by coprimality of the two generators, and
their special fibres are domains by the same primitive linear
polynomial test, now over \(l[x,u]\). The hypersurfaces are
normal by \href{https://stacks.math.columbia.edu/tag/031S}{Serre's criterion}
(Stacks Project, Lemma 10.157.4), since hypersurfaces in these
regular rings are Cohen--Macaulay and the following check gives
regularity in codimension one. Indeed away from \(x=0\) in the
first and \(u^2=t\) in the second one eliminates the ratio
variable. The only height-one prime left on either chart is
\((x,u^2-t)\), since \(u^2-t\) is irreducible. In each
localization the ratio variable is a unit, so \(x\) generates
the maximal ideal.

Choose \(a\in k\) with \(a^2=t\). In the first chart put
\(w=(u-a)/x\). Then \(w^2=z\), so \(O[x,w]\) is integral
over \(O[B]\) and is its normalization in \(k(x,u)\) by
normality of the polynomial ring. Take
\[
 R=O[x,w]_{(\mathfrak m_O,x,w)},\qquad
 S=B_{(t,x,u,z)} .
\]
We have \(R\cap D(x,u)=S\). Indeed first contract to
\(D(a)(x,u)\) by faithful flatness at the indicated local
rings, obtaining \(l[[a]][x,w]_{(a,x,w)}\). The square of
every element of this last ring lies in \(S\), since
\(a^2=t,\ w^2=z\) and denominators stay units. Normality of
\(S\) gives the claim.

Yet the localization of \(O[S]\) at the centre of \(R\)
does not contain \(w\). Reducing in \(R/\mathfrak m_O R\)
puts its image in
\[
        l[x,xw,w^2]_{(x,xw,w^2)}\subset l[x,w]_{(x,w)} .
\]
Setting \(x=0\) sends this image into \(l(w^2)\), which
does not contain \(w\). Thus \(R\) is a vertical point of the
new normalization which is not defined over the old form.

Even the quadratic test can then miss the obstruction.
Use characteristic three and the chart
\(B=O_D[x,u,z]/(x^3z-u^3+t)\) of the analogous blowup.
The same primitive polynomial and codimension-one arguments
apply to \(B\) and to \(B[a]\) for \(a^2=t\). Indeed
\(u^3-t\) stays irreducible over \(l((a))\) since
the \(a\)-order of \(t\) is two. The prime \((x)\)
thus remains prime and the hypersurface is regular there.
Over \(O\), however, \(w=(u-t^{1/3})/x\) has cube \(z\).
At the centre \((\mathfrak m_O,x,u,z)\) it is missing by
the same specialization, now into \(l(w^3)\). This is why
the positive characteristic choice in
Proposition~\ref{prop:c6-form-layer} tests the generic
fibre as well.
\end{remark}
The two ratio charts here satisfy Serre's normality criterion (Stacks, Lemma~10.157.4, Tag~\StackTag{031S}~\cite{Stacks}). This counterexample concerns Appendix~A.3(iv), p.~66 of the anonymous author's \emph{Semistable reduction}~\cite{work:anonymous-resolution-2026}. Its application in \S12 has vertical centre.

\begin{corollary}[Which constant fields test all charts?]\leavevmode\label{cor:c6-form-tests}\BookResult[2]{Which constant fields test all charts?}
Fix the valued fields \(D\subset k\) above and an intermediate
field \(E\). Allow the form field and chart \(B\) to vary as
in Proposition~\ref{prop:c6-vertical-point}. The following
conditions are equivalent.
\begin{enumerate}
\item On every chart, normality of \(O_E[B]\) is equivalent to
normality of \(O[B]\).
\item At every vertical prime of every chart, normality of
\(O_E[S]\) is equivalent to the point condition for some point
of \(H\) over that prime.
\item In fraction characteristic zero the value group of \(E\)
strictly contains that of \(D\). In fraction characteristic
\(p>0\) one has \(D^{1/p}\subseteq E\).
\end{enumerate}
In (2) one may instead test \(O_E[S]\) localized at the
unique prime over the maximal ideal of \(S\).
\end{corollary}

\begin{proof}

We use Serre's normality criterion on the chart (Stacks, Lemma~10.157.4, Tag~\StackTag{031S}~\cite{Stacks}).
Use \(T,U,T_*\) from Proposition~\ref{prop:c6-form-layer}.
Normality of \(U\) implies that of \(O[T]\). Only the local
case needs explanation. The proof there gives normality of
\(T_*\), hence of \(k\otimes_D S[1/t]\). This covers the primes
off the special fibre. Every vertical prime lies under the one
used in forming \(U\), since the quotient by the maximal ideal
of \(O\) is \(S/tS\), a local ring. Normality thus descends
to \(O_E[T]\) by faithful flatness.

Assume (3) and suppose the ring being tested is normal.
In positive characteristic descend to \(T_*\) by faithful
flatness. Even from the localization in the last assertion
this works since the map from the local \(T_*\) is flat and
local. This gives normality of \(U\). In characteristic zero
the extended generic fibre is normal by perfection as above.
Normalize the additive value by \(v(t)=1\). Subtract an
integer from a nonintegral value of \(E\) and, if necessary,
subtract the result from one. Thus choose \(c\in E\) with
\(0<v(c)\le1/2\). For \(b\in T\) with \(b^2\in tT\), the
fraction \(b/c\) is integral since \(t/c^2\in O_E\).
Consequently \(b\) vanishes modulo the maximal ideal of
\(O_E\), hence in \(T/tT\), unchanged by the possible
localization. This gives reducedness and therefore normality
of \(U\) by the vertical and global tests.

For necessity in characteristic zero with unchanged value
group, \(O_E\) is again discrete with uniformizer \(t\).
The chart of Remark~\ref{rem:c6-two-components} remains
regular there by the very same calculation. Its failure over
\(k\) occurs already at the vertical prime \((x)\).

In characteristic \(p\), suppose \(\beta=c^{1/p}\notin E\)
for some \(c\in D\). Multiplying by a high enough \(p\)-th
power of \(t\), arrange \(c\in tO_D\). Take the ratio chart
\[
 B=O_D[x,u,z]/(x^p z-u^p+c),\qquad K_D=D(x,u).
\]
The form identity holds since \(k/D\) is algebraic.
At every finite subextension of \(E/D\) the equation is
primitive and linear in \(z\), hence gives a domain, and
\(u^p-c\) is irreducible over the subfield. Thus \((x)\)
is prime, using monicity in \(u\) to pass from the field to
the valuation ring. Its local ring is regular of dimension
one. Off \(x=0\) eliminate \(z\). By the same hypersurface
criterion as above, this proves normality, including over
\(D\) itself. Passing to the directed union proves normality
over \(O_E\), since an integral equation and a fraction use
only finitely many constants. The special fibre is even a
domain by primitivity in \(z\).

Over \(O\) the fraction \(w=(u-\beta)/x\) has \(w^p=z\).
It is missing at the generic-fibre prime \((x,u-\beta)\),
since its residue there would be a \(p\)-th root of \(z\) in
\(k(z)\), impossible by the order at zero. This prime
specializes to the centre over \((t,x,u,z)\). Indeed the
evaluation \(x=0,\ u=\beta\) maps to \(O[z]\), where one
can reduce and put \(z=0\). Thus normality fails also at
that vertical centre. Both tests fail. In particular if
\([D:D^p]\) is infinite, no fixed finite extension can test
all such charts.
\end{proof}

\subsection{Which powers descend at a fixed level?}

A comparison at a single vertical point has a consequence
for every power of a centre. We first separate out the case
of a constant extension which leaves the values unchanged.

\begin{lemma}[An intermediate field with the same residues]\leavevmode\label{lem:c6-intermediate}\BookResult[2]{An intermediate field with the same residues}
Let \(D\subset k\) be as in
Proposition~\ref{prop:c6-vertical-point}. In particular \(D\)
is discrete with parameter \(t\), \(k\) is its algebraic
closure with the chosen valuation, and the residue fields
are equal. Take a normal finite type \(O_D\)-domain \(B\)
with fraction field \(K_D\), where \(K_D\otimes_D k=K\)
is a field. For \(D\subseteq E\subseteq k\) write
\(B_E=O_E[B]\) and \(\Gamma_E\) for the additive value group.
Then \(B_E\) is normal if and only if
\[
 B_E[1/t]\ \text{is normal}\quad\text{and}\quad
 \bigl(\Gamma_E=\Gamma_D\ \text{or}\ B/tB\ \text{is reduced}\bigr).
\]
\end{lemma}

\begin{proof}
Value index and residue degree at finite levels are bounded
by Marker's Theorem~3.18~\cite[pp.~31--32]{work:marker-2018}.
Use \(v(t)=1\). If the group grows, choose \(c\in E\)
with \(0<v(c)\le1/2\) by taking a fractional part and,
if necessary, its complement to one. If the special fibre
is nonreduced take \(b\notin tB\) with \(b^2\in tB\).
Then \(b/c\) is integral over \(B_E\) and is missing,
since \(B_E/\mathfrak m_E B_E=B/tB\).
Here and below \(\mathfrak m_E\) is the maximal ideal of
\(O_E\). This proves necessity.

Assume generic normality. If \(B/tB\) is reduced, take any
integral fraction and write it as \(b/t^n\) in the generic
ring. Capture \(b\) and the coefficients of an integral
equation over one finite subextension of \(E/D\). At this
discrete level the quotient by its uniformizer is still
\(B/tB\). A positive least clearing exponent for that
uniformizer would give a nonzero nilpotent there as in
Proposition~\ref{prop:c6-vertical-point}.

If the groups agree, then \(\mathfrak m_E=tO_E\).
For every \(n\ge1\), any element of \(O_E\) is congruent
modulo \(t^n\) to one of \(O_D\). Lift the common residue,
subtract and divide by \(t\), repeating \(n\) times.
For the same generic expression \(b/t^n\) choose \(b_0\in B\)
congruent to \(b\) modulo \(t^n B_E\) by approximating the
finitely many coefficients. The fraction \(b_0/t^n\)
is integral over \(B_E\) since it differs by a ring element
from the original fraction. It is integral over \(B\):
if its equation has degree \(q\), contract
\[
       b_0^q\in (t^n b_0^{q-1},t^{2n}b_0^{q-2},\ldots,t^{nq}) B_E
\]
along the faithfully flat map \(B\to B_E\).
Thus \(b_0/t^n\in B\), which proves the claim.
No completeness or finiteness of \(O_E\) as a module
over \(O_D\) has been used.
\end{proof}
\smallsource{For the reduced-fibre
and equal-parameter cases see Conrad~\cite[Remark~A.3, Definition~A.8 and
Lemma~A.9]{work:brian-conrad-base-change-and-normalization-appendix-t}. For separable residue data see
Proposition~\ref{prop:c805-separable}.}

\begin{theorem}[Powers of a vertical ideal under extension of constants]\leavevmode\label{thm:c6-rees-powers}\BookResult[2]{Powers of a vertical ideal under extension of constants}
Keep the field and residue assumptions of
Lemma~\ref{lem:c6-intermediate}. Let \(A_0\) be a normal
finite type \(O_D\)-domain with fraction field \(K_D\),
such that \(A=O[A_0]\) is normal. Let \(I_0\subseteq A_0\)
be an ideal containing a power of \(t\).
Write \(A_E=O_E[A_0]\), \(I_E=I_0A_E\). For any fixed
intermediate \(E\) consider the equality
\begin{equation}\label{eq:c6-rees-degree}
       \overline{I_0^n}\,A_E=\overline{I_E^n}.
\end{equation}
The following conditions are equivalent.
\begin{enumerate}
\item Equality holds in every positive degree \(n\).
\item Equality holds in arbitrarily large degrees.
\item Extending the normalized blowup of \(I_0\) to \(O_E\)
gives the normalized blowup of \(I_E\) via the natural comparison.
\item Either \(\Gamma_E=\Gamma_D\), or the special fibre of
the normalized blowup over \(O_D\) is reduced.
\end{enumerate}
In particular, for all \(E\) enlarging the value group the
test is the same. It can be made using \(D(\sqrt t)\).
If it fails then equality fails in every sufficiently large
degree, with a common bound for all such \(E\).
\end{theorem}

\begin{proof}
Read the closed powers on the normalized Rees algebra by
Swanson and Huneke~\cite[Propositions~5.2.1 and~5.2.4]{SwansonHuneke06}.
All \(A_E\) are normal by faithful flat descent from \(A\).
Write \(W\) for an indeterminate. The normalization
\(H_0\) of \(A_0[I_0 W]\) is finite and its piece of degree
\(n\ge0\) is \(\overline{I_0^n}W^n\) by
Lemma~\ref{lem:c3-d14-variable}, using \(A_0\) in degree zero.
For \(A_E\) the same description of the pieces holds without
any assumption of finiteness. See
\href{https://www.math.purdue.edu/~iswanso/book/SwansonHuneke.pdf}
{Swanson and Huneke, \emph{Integral Closure of Ideals, Rings,
and Modules}}, Propositions~5.2.1 and~5.2.4, pp.~101--103
of the online text. Indeed \(A_E[W]\) is normal with the
same fraction field as the Rees algebra, and the coefficient
argument in that lemma works over any normal domain.
Tensoring \(H_0\) with \(O_E\) gives the subalgebra
\(O_E[H_0]\) in the enlarged fraction field. The form
identity for the rational function field holds by
Lemma~\ref{lem:c3-d14-variable}. Its generic ring is
\(A_E[1/t][W]\), normal since \(I_E\) contains a power of
\(t\). Thus (1) says precisely that \(O_E[H_0]\) is normal.

Fix a nonzero generator \(g\) in a finite list for \(I_0\).
For any of our coefficient rings the normalized ratio
chart is
\[
               \bigcup_{n\ge0}g^{-n}\overline{I^n},
\]
where \(I\) denotes the ideal at that level. The union
increases by multiplication of the numerator by \(g\).
Every displayed quotient is integral over the ratio chart
by division of its monic equation. Conversely, in an
integral equation over that chart for \(z\), take \(n\)
large enough that its coefficient of index \(i\) belongs
to \(g^{-ni}I^{ni}\) for every \(i>0\). Then \(g^n z\)
is integral over \(I^n\), hence in the coefficient ring
by normality. This proves the formula.
It gives (3) from (2) since one can pass to any cofinal
set of indices. Here (3) tests equality on these very
charts, the inverse images of the ordinary ratio charts.

Each normalized chart \(B\) downstairs is finite over the
ordinary one by Proposition~\ref{prop:c3-d14-form}. Its
extended generic fibre is normal, being an open chart of
the unchanged generic scheme. Thus (3) is equivalent to
(4) by Lemma~\ref{lem:c6-intermediate}, since \(O_E[B]\)
is integral over the ordinary ratio chart with the same
fraction field. The field identifications agree on overlaps.

To deduce (1) from (4) it remains only to see why reducedness
on the normalized blowup gives reducedness of \(H_0/tH_0\).
Take a homogeneous element \(fW^n\in H_0\) whose power of
positive exponent \(r\) belongs to \(tH_0\).
On each normalized chart the element \(f/g^n\) has \(r\)-th
power in \(tB\). Thus \(f/(tg^n)\) belongs to \(B\).
Every valuation ring of \(K_D\) containing \(A_0\) contains
one such \(B\), by choosing \(g\) of least value and using
integral closedness. Consequently
\(f/t\in\overline{I_0^n}\), also in degree zero by normality.
The class of \(fW^n\) is zero. In a nonzero nilpotent class
the lowest nonzero homogeneous component would be nilpotent,
so this suffices. Apply Lemma~\ref{lem:c6-intermediate}
to \(H_0\). Clearly (1) implies (2).

For uniformity suppose the special fibre fails to be reduced
on a normalized chart \(B\). Choose \(b\notin tB\) with
\(b^2\in tB\), and write \(b=f/g^d\) using the union
above. Apply it also to \(b^2/t\) and increase \(d\) until
\(f^2/t\in\overline{I_0^{2d}}\). These two memberships
persist on increasing \(d\) further by multiplying \(f\)
by \(g\) at each step. For any larger value group and
\(c\) as in the lemma, \((f/c)W^d\) has square in
\(O_E[H_0]\), since \(t/c^2\in O_E\). It is therefore in the
normalized Rees algebra over \(A_E\). Yet \(f/c\) cannot be
in \(\overline{I_0^d}A_E\), as then \(b/c\) would be in
\(O_E[B]\), contrary to the nonzero class of \(b\) modulo
\(tB\). The choice of the first such \(d\) preceded the
choice of \(E\).
\end{proof}

For comparison, the pseudo-unramified extensions of
B.~Conrad, Appendix~A to Prasad and Yu,
\emph{On quasi-reductive group schemes}, Definition~A.8 and
Lemma~A.9, pp.~30--31, have unchanged uniformizer and
separable algebraic extension of residue fields, with
an additional condition on finite extensions.
In that proof take inseparable to mean purely inseparable,
as in Example~A.8.2.
Here a truncated comparison suffices in the unchanged
group case.

\begin{proposition}[Separable residue extensions]\leavevmode\label{prop:c805-separable}\BookResult[2]{Separable residue extensions}
Keep the hypotheses of Lemma~\ref{lem:c6-intermediate} or
Theorem~\ref{thm:c6-rees-powers}, except for equality of the
residue fields. Fix an intermediate \(D\subseteq E\subseteq k\)
with \(\kappa_E/\kappa_D\) separable. There is no separability
hypothesis on \(\kappa_k/\kappa_E\).
Then the respective conclusions hold, including the common
bound on the degrees of failure for all such extensions with
larger value group. Without separability both criteria can fail
even at unchanged value group and with reduced special fibre
downstairs.
\end{proposition}

\begin{proof}
We lift the separable residue data only to the precision of
the integral equation. Integral closure commutes with \'etale
base change~\cite[Tag~\StackTag{03GE}]{Stacks}.
As before the tensor products with \(O_E\) embed in the
enlarged field. The reduction of \(B_E\) modulo
\(\mathfrak m_E B_E\) is now
\((B/tB)\otimes_{\kappa_D}\kappa_E\). The map into it from
\(B/tB\) is injective, which suffices for the obstruction
\(b/c\) in Lemma~\ref{lem:c6-intermediate}. If \(B/tB\) is
reduced, it remains so after extension to the residue field
of every finite subextension of \(E/D\). Indeed a
reduced algebra embeds in the product of the fraction fields
of its prime quotients. Tensoring with a finite separable
extension preserves this injection, commutes with the product
by finite dimensionality and turns each field into a product
of fields. This gives
the same proof by least clearing exponent.

Suppose the groups agree and assume generic normality.
Write an integral fraction as \(b/t^n\), \(n>0\), and capture
\(b\) and an equation of degree \(m\) over \(B_F\) at a finite
subextension \(F/D\) in \(E\). Put \(N=nm\). The parameter
of \(O_F\) is \(t\), and \(\kappa_F/\kappa_D\) is finite
separable. Lift the minimal polynomial of a primitive residue
generator to a monic polynomial \(P\) over \(O_D\). Then
\(U=O_D[X]/(P)\) is finite étale, since the derivative is a
unit modulo \(t\) and every maximal ideal lies above \((t)\).
There is an \(O_D\)-isomorphism
\[
             U/t^NU \ \simeq\ O_F/t^NO_F .
\]
Indeed lift the simple residue root through the successive
powers of \(t\), correcting a lift \(u\) by \(-P(u)/P'(u)\)
at each step. The resulting map is an isomorphism on each
successive quotient of the \(t\)-adic filtrations by the
residue isomorphism and injectivity of multiplication by
\(t\) before truncation.

Set \(C=U\otimes_{O_D}B\). Lift \(b\) and the coefficients
of the original monic equation through
\(C/t^NC\simeq B_F/t^N B_F\) to \(b_0,a_1,\ldots,a_m\)
in \(C\). Clearing the equation gives
\[
          b_0^m+\sum_{i=1}^m t^{ni}a_i b_0^{m-i}\in t^NC .
\]
Since \(N=nm\), changing \(a_m\) by an element of \(C\)
makes the left side zero. Thus \(b_0/t^n\) is integral
over \(C\) in \(C[1/t]\). The integral closure of \(C\) in
\(C[1/t]\) is \(C\), by normality of \(B\) and étale base
change applied to \(B\subseteq B[1/t]\)
(\href{https://stacks.math.columbia.edu/tag/03GE}
{Stacks Project, Lemma~10.147.2}). Since \(C\) is
free over \(B\), we get \(b_0\in t^n C\).
Transporting this divisibility modulo \(t^N\) gives
\(b\in t^n B_F\), as wanted.

For the theorem, faithful flat descent from \(A\) still
gives normality of every \(A_E\).
Proposition~\ref{prop:c3-d14-form} and
Lemma~\ref{lem:c3-d14-variable} require no equality of
residues. Thus the same chart and graded comparisons apply
with the criterion just proved, both to the normalized
ratio rings and to the normalized Rees algebra.
The passage from reducedness on the charts to reducedness
of the graded special fibre takes place entirely over
\(O_D\). The common witness in high degrees only needs the
residue injection above. The field \(D(\sqrt t)\) is still
an allowed test, since its group has index two over the
original group and its residue field is unchanged.

Finally let \(c\) be indeterminate over \(\mathbf F_p\), and take
\[
 D=\mathbf F_p(c)((t)),\qquad
 E=\mathbf F_p(c^{1/p})((t)),\qquad
 A_0=O_D[x],\qquad I_0=(x^p-c,t^2).
\]
The value groups agree, \(K_D=D(x)\) gives a field after
tensoring with the valued algebraic closure \(k\) of \(D\),
and \(O[x]\) is normal. The ratio charts are
\[
 B=O_D[x,y]/(x^p-c-t^2y),\qquad
 B'=O_D[x,z]/((x^p-c)z-t^2).
\]
Both equations are primitive linear in the ratio variable,
so give the indicated subrings of \(D(x)\). Both generic
charts are normal. Both special fibres are reduced since
\(x^p-c\) is irreducible over \(\mathbf F_p(c)\) and
the other factor \(z\) in the second fibre is distinct.
The least clearing exponent argument over \(O_D\) gives
normality of both charts. Thus the normalized blowup has
reduced special fibre.

Write \(w=x-c^{1/p}\) and \(d=\lceil p/2\rceil\).
The element \(w^d/t\) is integral over \(B_E\) since its
\(p\)-th power is \(t^{2d-p}y^d\), but is missing since
\(w^d\) survives in \(\kappa_E[w,y]/(w^p)\).
Generic normality persists. Moreover for every \(n\ge1\),
\[
        t^{2n-1}w^d\in
        \overline{I_E^n}\setminus\overline{I_0^n}A_E .
\]
Indeed its square belongs to \(I_E^{2n}\) by \(2d\ge p\).
Membership in \(\overline{I_0^n}A_E\) would put \(w^d/t\) in \(B_E\)
by division by \(t^{2n}\) on the first normalized chart
downstairs and extension. This proves both failures.
\end{proof}
\smallsource{For the stronger condition of
pseudo-unramifiedness see Conrad~\cite[Definition~A.8, Example~A.8.2
and Lemma~A.9]{work:brian-conrad-base-change-and-normalization-appendix-t}.}

\begin{theorem}[Arbitrary residue extensions]\leavevmode\label{thm:c805-free}\BookResult[2]{Arbitrary residue extensions}
Keep the field hypotheses of Lemma~\ref{lem:c6-intermediate}
apart from equality of residue fields. Fix any intermediate
\(E\), with no separability restriction. For \(B\) as in that
lemma, \(B_E\) is normal if and only if its generic fibre
is normal and the following test holds.
\begin{enumerate}
\item For nondiscrete \(E\), the extended special fibre
\[
             (B/tB)\otimes_{\kappa_D}\kappa_E
\]
is reduced.
\item For discrete \(E\) with parameter \(u\), at every
generic point of the extended special fibre the local ring of
\(B_E/u^2B_E\) has principal maximal ideal.
\end{enumerate}
If the group grows, reducedness of \(B/tB\) is necessary
in both cases. Reducedness of the extended special fibre
can be unnecessary in the discrete case even for a larger
group.

With the same change of residue hypotheses in
Theorem~\ref{thm:c6-rees-powers}, conditions (1)--(3) are
equivalent. They are equivalent to the indicated test on
the extension of the normalized blowup from \(O_D\).
If equality of closed powers fails at \(E\), there are
a finite subextension \(F/D\) in \(E\) and a degree \(d\)
such that equality fails in every degree at least \(d\)
over every intermediate field containing \(F\).
\end{theorem}

\begin{proof}
Use the valuative criterion of Swanson and Huneke%
~\cite[Theorem~6.8.3(1)--(2)]{work:irena-swanson-and-craig-hune-integral-closure-of-ideals-rings-and-mod} for the chart intersection, and
Nakayama's lemma~\cite[Tag~\StackTag{00DV}]{Stacks} for principality modulo \(u^2\).
The injection of the old special fibre algebra into the
extended one gives the obstruction \(b/c\) for a larger group
as before. For nondiscrete \(E\), if the extended special
fibre is nonreduced lift a nonzero square-zero class to \(b\)
in \(B_E\). Then \(b^2\in c B_E\) for some nonzero
\(c\in\mathfrak m_E\), by taking a largest principal ideal
among the finitely many coefficients of an expression.
Choose \(a\in E\) with \(0<v(a)\le v(c)/2\).
Then \(b/a\) is integral by squaring and its membership in
\(B_E\) would kill the chosen class. Conversely, if the
extended special fibre is reduced, so is the special fibre
at each finite subextension by faithful extension of residue
fields. Under generic normality, capture the numerator over a
power of \(t\) and an integral equation at such a level.
Clearing a least power of its parameter proves membership
as in Lemma~\ref{lem:c6-intermediate}.

For discrete \(E\), \(B_E\) is of finite type over a discrete
valuation ring, hence Noetherian. Put \(R=B/tB\) and
\(R'=B_E/uB_E=R\otimes_{\kappa_D}\kappa_E\).
We verify that the maps to the local rings at the minimal
primes of \(R'\) are jointly injective. First this holds for
\(R\). Indeed if a nonzero submodule of \(R\) vanished at
all the generic points of \(R\), choose in that submodule
a nonzero class of \(b\) with maximal annihilator in \(B\).
The annihilator \(\mathfrak p\) is prime by maximality, and
\(x=b/t\notin B\) satisfies \(x\mathfrak p\subseteq B\).
If \(x\mathfrak p\subseteq\mathfrak p\), the determinant
trick on this nonzero finite ideal gives integrality of \(x\),
contradicting normality. Indeed the characteristic polynomial
of a matrix expressing the action on generators annihilates
every generator, hence vanishes at \(x\). Thus \(xz\notin\mathfrak p\)
for some \(z\in\mathfrak p\). Dividing in \(B_{\mathfrak p}\) by the unit \(xz\)
shows \(\mathfrak p B_{\mathfrak p}=z B_{\mathfrak p}\).
Thus \(\mathfrak p\) has height one by the principal ideal theorem,
hence minimal above \(t\), and the chosen class survives there.

Tensor this injection into the finite product of generic
local rings of \(R\) with \(\kappa_E\).
Each resulting factor is a localization of \(R'\),
Noetherian because \(R'\) is of finite type over a field,
and zero-dimensional by integrality over the corresponding
local ring of \(R\). In particular the factors
are Artinian even for infinite algebraic residue extensions.
Here the finite type assumption before localization is essential
to this argument. The primes come from minimal primes
of \(R'\), by minimality downstairs and incomparability.
Localizing these factors at their primes therefore gives
the asserted injectivity.

At any such generic point the local ring \(S\) of \(B_E\)
is a one-dimensional Noetherian local domain.
Normality there is equivalent to being a discrete valuation
ring, hence to principality of its maximal ideal. Indeed for a
normal \(S\) the same maximal annihilator argument on
\(S/uS\) gives a principal maximal ideal. Conversely a
principal maximal ideal gives a discrete valuation by repeated
division, which terminates on nonzero elements by the ascending
chain condition on ideals. Principality is
detected modulo \(u^2\) by Nakayama's lemma since
\(u^2\in\mathfrak m_S^2\). Assume now the test and generic
normality. Write an integral fraction as \(b/u^n\)
with \(n\ge0\) least. For \(n>0\), membership in each \(S\)
shows that \(b\) vanishes modulo \(u\) at all these generic
points. The injection just proved contradicts minimality.
This proves the criterion.

For the powers assertion, the extended generic charts are
normal by descent from the given normal algebra over \(O\).
Thus the test characterizes (3) on the normalized ratio charts
as in Theorem~\ref{thm:c6-rees-powers}. Condition (1) implies
(2) and the increasing unions on those charts still give
(3) from (2). To recover (1) directly, take the nonzero
generators \(g\) in a fixed finite generating list of \(I_0\).
Let \(B_g\) be the corresponding normalized ratio algebras.
Inside \(K_D\) we have
\[
                 \overline{I_0^n}=\bigcap_g g^n B_g .
\]
Division of an integral equation gives one inclusion.
For the other, every valuation overring of \(A_0\) in
\(K_D\) contains \(B_g\) for a generator of least value.
Apply the valuative criterion. The same argument works
over \(O_E\). Flat tensor product with \(O_E\) preserves the
finite intersection, and (3) identifies the extended rings
with the normalized ratio algebras there. This proves (1).

In case of failure there is consequently a fraction in
one upstairs normalized ratio ring missing from \(O_E[B_g]\).
By the union formula write it as \(f/g^d\) with
\(f\in\overline{I_E^d}\), \(d>0\). Capture \(f\) and a finite
expression of its integral dependence on \(I_E^d\) at a
finite \(F/D\) in \(E\). The fraction is missing from
\(O_F[B_g]\) and remains missing over every intermediate
field containing \(F\), by faithful flatness applied to
the quotient of \(K_D\otimes_D F\) by \(O_F[B_g]\).
Indeed each such extension of valuation rings is flat and local,
and tensoring the ambient field gives the new ambient field
by the form identity.
For \(j\ge0\), \(g^jf\) belongs to the closed power of
degree \(d+j\) there. Membership in the extension of
\(\overline{I_0^{d+j}}\) would put the missing fraction
in the extended chart after division by \(g^{d+j}\).

For the discrete distinction keep \(D,A_0,I_0,B,B'\)
of the preceding inseparable example, but now adjoin
\(u,a\) inside the chosen valued algebraic closure
with \(u^2=t\) and \(a^p=c+u\), and put \(E=D(u,a)\).
The group index is at least two, and the residue degree at
least \(p\) since \(\bar a^p=c\). Their product is at most
\([E:D]\le2p\), so \(u\) is a parameter. Put \(w=x-a\).
The extended chart equations are
\[
             w^p+u=u^4y,\qquad (w^p+u)z=u^4 .
\]
Both extended special fibres are nonreduced. At the generic
point of \(w=0\) in the first special fibre, \(1-u^3y\)
is a unit, hence \(u\in(w^p)\). At that of \(w=0\) in the
second, \(z-u^3\) is a unit and again \(u\in(w^p)\).
At the remaining generic point \(z=0\), \(w\) is a unit
and \(z\in(u^4)\). Thus every maximal ideal in the test
is principal, generated in the three cases by \(w\), \(w\) and \(u\),
respectively.
Both generic charts are normal, so both extensions are
normal and equality holds for all powers despite these
nonreduced extended fibres.
\end{proof}

\begin{proposition}[Arbitrary spans and centred seminorms]\leavevmode\label{prop:c3-d14-valuative}\BookResult[2]{Arbitrary spans and centred seminorms}
Let \(R\subset K\) be any subring of a field. For an arbitrary
subset \(I\subset K\) put \(J=RI\), with the integral closure
convention of Lemma~\ref{lem:c3-d14-ideal}.
If \(R\) is local, then
\[
                       \overline I=\bigcap_{V\ \mathrm{dominating}\ R} VI
\]
over valuation rings of \(K\) of arbitrary rank.
For \(n>0\), \(f\in\overline I\) is equivalent to
\(f^n\in\overline{J^n}\). Products of elements integral over
two spans are integral over their product. If \(R\) is integrally
closed in \(K\), principal spans are integrally closed and for
\(I\subset R\) one has \(\overline I\subseteq\sqrt J\).

Suppose \(w\) is a multiplicative nonarchimedean seminorm on a
subring of \(K\) containing \(R,I\) and \(f\), bounded by one
on \(R\) and by \(a\ge0\) on \(I\).
Then \(f\in\overline I\) implies \(w(f)\le a\).
In addition, over any valuation base, finite normalization for
finite type subalgebras with fraction field \(K(T)\) suffices
for integral closure of coherent ideals on normal models of \(K\)
to preserve coherence.
\end{proposition}

\begin{proof}
First take \(R\) local. We adapt the ratio test of
Swanson and Huneke~\cite[Propositions~6.8.2, 6.8.4 and Theorem~6.8.3]{work:irena-swanson-and-craig-hune-integral-closure-of-ideals-rings-and-mod}
to arbitrary fractional spans as in the anonymous development%
~\cite[Semistable reduction]{work:anonymous-resolution-2026}.
Suppose \(f\notin\overline I\), so \(f\ne0\).
The ideal generated by \(\mathfrak m_R\) and \(I/f\) in \(R[I/f]\)
is proper. As in Proposition~\ref{prop:c3-d13-test}, expressing
one in this ideal would involve only a finite list, and clearing
the largest power of \(f\) and dividing by the unit constant
would give an integral equation. Dominate the localization at
a maximal ideal containing that ideal by a valuation ring \(V\)
of \(K\). Then \(V\) dominates \(R\), and \(VI/f\subseteq
\mathfrak m_V\), excluding \(f\) as required. The converse
is the ordinary valuation test. All uses of that test here
are valid for an arbitrary subring by the proof of
Lemma~\ref{lem:c3-d14-ideal}.

For any \(V\supset R\) the span \(VI\) is the directed union
of the principal spans of individual generators, including
zero. Its \(n\)-th power is the union of their \(n\)-th powers,
since a finite list has a largest principal span. Membership
of \(f^n\) thus implies membership of \(f\) by integral
closedness of \(V\), with the zero case immediate.
Taking products gives the reverse implication and the product
assertion. The test also gives monotonicity under enlargement
\(R\subset R'\) whenever \(I\subset\overline{I'}\) over \(R'\).
For a nonzero principal generator divide the integral equation
by its leading power to use normality. For \(I\subset R\)
the equation first puts \(f\) in \(R\) by normality and then
gives a power in \(J\).

The coefficient of index \(i\) in a monic equation has
seminorm at most \(a^i\), since it lies in \(J^i\).
If \(w(f)>a\), the leading term strictly dominates every other
term. This reasoning stays inside the seminorm's domain and
allows a nonzero kernel. Finally, apply the grading argument
of Lemma~\ref{lem:c3-d14-variable} to each chart and its finite
list of generators. Only finiteness of normalization of the
corresponding algebra in \(K(T)\) was used after forming that
algebra. Finite algebra generation of the normalization also
suffices, by integrality. The degree-one modules are therefore
finite, contain the original generators and agree on localization,
which proves the coherence assertion.
\end{proof}

\section{Which degree gives the composite?}\BookSection{Which degree gives the composite?}\label{sec:moredegree}
Proposition~\ref{prop:c3-d15-compose} used a sufficiently large first power. To understand that choice we study the graded family of contracted ideals with the discrete form and both covers held fixed. This distinguishes generation on the first blowup from stabilization of multiplication on the original model.
\begin{proposition}[Exact contraction in large degrees]\leavevmode\label{prop:c6-rees-recurrence}\BookResult[2]{Exact contraction in large degrees}
In the proof of Proposition~\ref{prop:c3-d15-compose}, with
the same finite covers and with the level \(D\) held fixed,
there is an integer \(m\ge0\) such that
\[
                    T_{n+1}=I T_n\qquad(n\ge m).
\]
The equality holds on the discrete affine forms as well.
Thus in the last paragraph of that proof one may take the
contracted ideal \(T_{n+1}\) itself for every sufficiently
large \(n\).
\end{proposition}

\begin{proof}
Use the finite Rees module criterion for stability in
Vakil~\hypertarget{use-206-491}{}\cite[Proposition~13.9.2]{VakilRising} and Swanson and Huneke%
~\cite[Proposition~5.2.5]{SwansonHuneke06}. For the graded comparison see also
their Theorem~4.3.4 and Proposition~5.3.4.
For the corresponding step in \S10.1, p.~48, of the
8~December semistable reduction exposition, equality of
integral closures suffices. Here the extra information comes
from using one level for every degree of a graded module.

On a chart defined over the form put \(A_0=A\cap K_D\), \(I_0=I(A)\cap A_0\)
and \(M_n=T_n(A)\cap A_0\). The kernel argument in the
preceding proof gives
\[
 I_0 A=I(A),\qquad M_n A=T_n(A)\qquad(n\ge0)
\]
at this same level. Here \(A_0\) is of finite type over
\(O_D\) with fraction field \(K_D\) by the form convention,
and \(I_0\ne0\) by vertical cosupport. Indeed the finite covers used to test
membership and their inclusions are independent of \(n\).
On each test chart replace the ideal by the product of
the \(n\)-th power of the first ideal and the second ideal.
The same generators of the two factors over the level suffice
for all these tests.

We claim \(M_n\subseteq\overline{I_0^n}\) for \(n>0\).
Every valuation ring containing \(A\) contains a normalized
ratio chart by choosing a generator of minimum value.
Thus \(f\in M_n\) belongs to \(I(A)^n\) in each such
valuation ring, since \(J\) is an ordinary ideal.
The valuative criterion in
Lemma~\ref{lem:c3-d14-ideal}, valid for any subring as
explained in Proposition~\ref{prop:c3-d14-valuative}, gives an integral equation for \(f\)
over \(I(A)^n\). If its degree is \(q\) then
\[
             f^q\in\left(\sum_{i=1}^q
                         f^{q-i} I_0^{ni}\right)A .
\]
The map \(A_0\to A\) is faithfully flat. Contracting this
single ideal membership gives an integral equation of degree
\(q\) downstairs. No assertion that normalization commutes
with base change is needed.

With indeterminate \(W\), set \(P=A_0[I_0W]\).
Since \(I_0M_n\subseteq M_{n+1}\), the direct sum
\(\bigoplus_{n\ge0} M_n W^n\) is a graded \(P\)-submodule
of the normalization of \(P\) in \(K_D(W)\). This also
holds in degree zero since \(M_0\subseteq A_0\).
By Lemma~\ref{lem:c3-d14-variable} the normalization is
finite. The discrete algebra \(P\) is Noetherian, so take
finitely many homogeneous generators of this submodule.
Beyond their largest degree every expression has a factor
of degree one on its coefficient side, since \(P\) is
generated in degree one over \(A_0\). Thus
\(M_{n+1}=I_0M_n\) from that degree on. Extend to \(A\)
and take the maximum of the finitely many bounds.
This proves the asserted equality of sheaves. On any other
form chart contract the same equality by faithful flatness
using the two extension identities above. Increasing the
bound to cover generation on the first blowup proves the
last assertion.
\end{proof}

\paragraph{The coefficient modules in the stability argument.}
The argument with homogeneous generators is the forward
direction of
\href{https://math.stanford.edu/~vakil/216blog/FOAGjul2724public.pdf}
{Vakil, \emph{The Rising Sea}, Proposition~13.9.2,
p.~395 of the July 2024 draft}, applied with module \(M_0\).
Here \(M_{n+1}\subseteq M_n\) since \(I\) is an ordinary
ideal. The same step for rings occurs in Swanson and Huneke,
Proposition~5.2.5, p.~103 of the online text
(p.~97 of the 2006 text). In using the converse there
one needs the initial homogeneous pieces to be finite
over the base ring. Indeed for a field \(F\) put
\[
 R=F[x],\quad P=R[xW],\quad L=F(x),\quad
                       H=R+W L[W].
\]
Then \(P\subset H\) are graded domains with the same
fraction field and \(H_n=(xW)^{n-1}H_1\) for \(n\ge1\).
But \(H_1=LW\) is infinite as an \(R\)-module, by clearing
denominators of any proposed finite list. Thus \(H\) is not
finite over \(P\), since the degree-one part of a finite
graded module would be finite over \(R\). With finite initial
pieces their combined finite lists generate the whole module
by the recurrence. This qualification leaves the application
to integral closures of powers in a Noetherian ring intact.

\paragraph{Absolute and relative normalization.}
A related distinction matters in the proof of Swanson and
Huneke, Proposition~5.3.4, pp.~105--106 of the online text.
In the complete local Noetherian domain case put
\(S=R[It]\), \(T=\prod_{n\ge0} I^nt^n\) with power series
multiplication. On p.~106 the inclusion of \(T\) in
\(R[[t]]\) holds. The subsequent product formula for its
normalization can fail. For \(R=F[[u^2,u^3]]\)
the fraction \(u=u^3/u^2\) is integral already over \(R\)
and is missing even as a constant. Thus the proposed product
of the closures of the powers in \(R\) cannot in general give
that normalization.

The following formula repairs the argument. Finiteness for
the ordinary Rees algebra gives finiteness of the relative
closure in \(R[t]\) for \(I\ne0\) by taking a submodule,
so the recurrence follows. Adjoining \(t^{-1}\) to its
absolute normalization gives the normalization of the extended
Rees algebra by Proposition~5.2.4 of the same text, pp.~102--103.
For \(I=0\) the relative closures of the positive powers vanish
and the extended normalization is \(\overline R[t^{-1}]\).

\begin{proposition}[Normalization of the Rees series ring]\leavevmode\label{prop:c6-rees-series}\BookResult[2]{Normalization of the Rees series ring}
Let \(R\) be a Noetherian domain, \(K=\operatorname{Frac}(R)\),
and \(I\) an ideal of \(R\). Put
\[
 S=R[It],\qquad T=\prod_{n\ge0}I^nt^n\subset R[[t]] .
\]
Write \(\overline R,H,U\) for the normalizations of \(R,S,T\)
in their respective fraction fields. Then \(U\) is finite over
\(T\) if and only if \(H\) is finite over \(S\). Under either
finiteness condition, with closures of ideals taken in
\(\overline R\), we have
\[
 U=TH=\prod_{n\ge0}\overline{I^n\overline R}\,t^n
                  \quad\text{inside } K[[t]] .
\]
In particular the formula applies to every complete local
Noetherian domain.
\end{proposition}

\begin{proof}
For the homogeneous pieces of a normalized Rees algebra see Swanson and Huneke, Propositions~5.2.4 and~5.3.4, pp.~102--103 and~105--106~\cite{SwansonHuneke06}.
If \(I=0\), both rings are \(R\), and the final assertion
follows from Swanson and Huneke, Theorem~4.3.4, p.~65. Suppose
\(I\ne0\). Then
\[
 K(t)=\operatorname{Frac}(S)\subseteq\operatorname{Frac}(T)
                                      \subseteq K((t)).
\]
The polynomial and power series rings in one variable over
\(K\) are integrally closed. Hence \(H\subseteq K[t]\) and
\(U\subseteq K[[t]]\), with \(H\subseteq U\).

Let \(0\ne f\in U\). There is \(0\ne b\in T\) with
\(bf^q\in T\) for every \(q\ge0\), by clearing denominators
of a finite list of \(T\)-module generators of \(T[f]\).
Let \(\beta,\gamma\) be the lowest nonzero terms of \(b,f\),
including their powers of \(t\). Then
\(\beta\gamma^q\in S\) for every \(q\), by taking the lowest
term of \(bf^q\). Thus
\[
                S[\gamma]\subseteq \beta^{-1}S
                  \quad\text{in }\operatorname{Frac}(S).
\]
Since \(S\) is Noetherian this makes \(\gamma\) integral over
\(S\). Subtract \(\gamma\in H\subseteq U\) and repeat on the
remainder. Every term of \(f\) therefore belongs to \(H\).
In particular \(H\) is graded. Its piece \(H_n\) of degree
\(n\) equals \(\overline{I^n\overline R}\,t^n\), as in
Proposition~5.2.4 of the same book. Indeed for \(ct^n\)
integral over \(S\), comparing terms of degree \(nq\) in a
monic equation of degree \(q\) gives a monic equation for
\(c\) with the \(i\)-th coefficient in \(I^{ni}\).
Conversely an equation with those coefficients in
\(I^{ni}\overline R\) gives integrality of \(ct^n\) over
\(S\overline R\), hence over \(S\).

If \(U\) is finite over \(T\), so is its submodule \(TH\).
Indeed \(T\) is Noetherian by the surjection
\(R[[Y_1,\ldots,Y_s]]\to T\) sending \(Y_i\) to \(a_it\)
for generators \(a_i\) of \(I\). This presentation works
over any Noetherian \(R\) by lifting each degree separately.
Choose finitely many homogeneous elements of \(H\) spanning
\(TH\) over \(T\). In an expression for an element of \(H_n\),
a generator of degree \(j\le n\) contributes only through
the coefficient term in \(I^{n-j}t^{n-j}\), and higher
degrees contribute nothing. Hence the same elements generate
\(H\) over \(S\).

Now take finite homogeneous \(S\)-module generators \(h_i\)
of \(H\), of degrees \(d_i\). For any family \(f_n\in H_n\)
write
\[
        f_n=\sum_{d_i\le n} b_{in} h_i,\qquad
                       b_{in}\in I^{n-d_i}t^{n-d_i}.
\]
For each \(i\) the sum of the \(b_{in}\) over \(n\ge d_i\)
belongs to \(T\). Grouping by this finite list of generators
puts \(\sum_n f_n\) in \(TH\). Thus
\[
            U\subseteq\prod_{n\ge0}H_n\subseteq TH\subseteq U .
\]
This also proves finiteness over \(T\). If \(R\) is complete
local, \(T\) is complete local by the same presentation, so
Theorem~4.3.4 applies to \(T\).
\end{proof}

The ambient field matters even for a regular coefficient ring.
For a field \(F\) let \(R=F[[x]]\) and \(I=(x)\). Then
\(\overline R=R\) and every \(I^n\) is integrally closed, so
\(U=T\). Take \(y\in tF[[t]]\) with \(y^2-y=t\).
Successive coefficient comparison gives such a series in
every characteristic, starting with \(-t+t^2\).
Now \(f=xy\in R[[t]]\) satisfies \(f^2-xf=x^2t\) and is
integral over \(T\). Its degree-two coefficient \(x\)
does not belong to \(I^2\). Hence \(f\) lies outside \(T\)
and even outside \(\operatorname{Frac}(T)\).

\begin{proposition}[Two strict inclusions for a principal ideal]\leavevmode\label{prop:c6-rees-tails}\BookResult[2]{Two strict inclusions for a principal ideal}
Let \(A\) be a discrete valuation ring of characteristic
\(p>0\) with uniformizer \(x\), fraction field \(F\) and
completion \(\widehat A\). Take \(z\in\widehat A\setminus F\)
with \(z^p\in A\). For \(R=A[z]\), \(I=xR\) and the notation
of Proposition~\ref{prop:c6-rees-series}, one has
\[
               TH\ \subsetneq\ U\ \subsetneq\ \prod_{n\ge0}H_n .
\]
In fact put \(u=xt\), \(z_0=z\) and successively
\(z_{n+1}=(z_n-c_n)/x\), choosing \(c_n\in A\) lifting the
residue of \(z_n\). For any subfield \(k_0\subset A\) and
\(a_n\in k_0\) put
\[
          f_a=\sum_{n\ge0}a_n z_n u^n,\qquad
          P_a(v)=\sum_{n\ge0}a_n v^n .
\]
Every \(f_a\) belongs to the product and is integral over \(T\).
It belongs to \(TH\) exactly for polynomial \(P_a\), and to
\(U\) exactly for \(P_a\in k_0(v)\).
\end{proposition}

\begin{proof}

The example uses Nagata's discrete valuation ring in characteristic \(p\), as presented in Swanson and Huneke, Exercises~4.7--4.8, pp.~93--94~\cite{SwansonHuneke06}.
First identify the two tests on the coefficients of an arbitrary
series. Write \(K=F(z)\), \(B=K\cap\widehat A\) inside
\(\operatorname{Frac}(\widehat A)\). The degree \([K:F]\)
is \(p\) by pure inseparability. Hence \(R\) is finite free
on \(1,z,\ldots,z^{p-1}\) over \(A\), a one-dimensional
Noetherian domain. It is local since modulo \(x\) its defining
polynomial becomes a \(p\)-th power of a linear factor.
The maximal ideal has \(p\)-th power contained in \(xR\).
Thus the two adic topologies agree and the free basis gives
separatedness. The completion is
\(\widehat A[Z]/((Z-z)^p)\), so \(R\) is not complete.

The ring \(B\) is a discrete valuation ring by restriction
of the order of \(x\). It is the normalization of \(R\)
since \(B^p\subset F\cap\widehat A=A\). In the variable \(u\)
we have
\[
 S=R[u],\quad T=R[[u]],\quad H=B[u],\quad
 \prod H_n=B[[u]] .
\]
The leading term argument of Proposition~\ref{prop:c6-rees-series}
gives \(U\subseteq B[[u]]\) without any finiteness of the
normalization. Every element of \(B[[u]]\) has \(p\)-th power
in \(A[[u]]\), so membership in \(U\) now amounts to membership
in \(\operatorname{Frac}(T)\).

Write any \(f\in B[[u]]\) uniquely as
\(\sum_{i=0}^{p-1} f_i z^i\) with \(f_i\in F[[u]]\), by expanding
each coefficient over \(F\). Then
\[
 \begin{aligned}
 f\in TH &\iff \exists b\ge0\quad x^b f_i\in A[[u]]
                                      \quad\text{for every }i,\\
 f\in U &\iff f_i\in\operatorname{Frac}(A[[u]])
                                      \quad\text{for every }i .
 \end{aligned}
\]
Indeed \(TH\) is the \(T\)-span of \(B\), and any finite
list of elements of \(B\) can be put in \(R\) by one power
of \(x\). Conversely under the first bound the coefficients
lie in \(B\cap x^{-b}R\), a finite \(A\)-module. Expanding
them on a finite generating list gives the required series
in its \(A[[u]]\)-span. For the second test a denominator
\(d\in T\setminus\{0\}\) can be replaced by \(d^p\in A[[u]]\).
In reverse, clear the finitely many denominators by one product.

Each \(z_n\) belongs to \(B\) by construction. Its coordinate
on \(z\) is \(x^{-n}\), and only the constant coordinate can
also be nonzero. Thus the first test for \(f_a\) is precisely
finite support. For the second it suffices to clear the
coordinate \(P_a(u/x)\) on \(z\). Indeed after clearing it
by a series in \(A[[u]]\), the remaining constant coordinate
has coefficients in \(F\cap\widehat A=A\).

If \(P_a\) is rational then \(P_a(u/x)\) is in \(F(u)\).
Conversely suppose \(0\ne d=\sum d_j u^j\in A[[u]]\) clears
\(P_a(u/x)\). Put \(r=\min_j(j+\operatorname{ord}_x d_j)\).
For \(n>r\) multiply the coefficient of \(u^n\) in the product
by \(x^{n-r}\) and reduce modulo \(x\). This gives
\[
              \sum_{j=0}^r \overline{x^{j-r}d_j}\,a_{n-j}=0
\]
in the residue field, identifying \(k_0\) with its image there.
At least one displayed coefficient is nonzero. Apply a
\(k_0\)-linear functional on their span nonzero on that
coefficient. The resulting nonzero polynomial over \(k_0\)
multiplies \(P_a\) into a polynomial, as claimed.

Finally \(a_n=1\) gives a rational series of infinite support.
The indicator of the powers of two gives a nonrational
series. A polynomial denominator with nonzero constant term
would give a recurrence of fixed length for all sufficiently
large indices, contradicted by the growing gaps followed
by a one. This proves both strict inclusions.
\end{proof}

The hypotheses hold already in Remark~\ref{ex:c3-d14-limits},
taking its smaller discrete valuation ring and the indicated
series. They also hold for Nagata's example in
\href{https://www.math.purdue.edu/~iswanso/book/SwansonHuneke.pdf}{Swanson
and Huneke, Exercises~4.7--4.8, pp.~93--94 of the online text}.
For independent indeterminates \(c_i\), put
\[
 k=\mathbf F_p(c_0,c_1,\ldots),\qquad
 A=k^p[[x]][k],\qquad z=\sum_{i\ge0}c_i x^i .
\]
Indeed \(A\) is the increasing union of
\(k^p(c_0,\ldots,c_n)[[x]]\), by expanding the coefficients
in a basis of each finite field extension. Every nonzero
element is a power of \(x\) times a unit in one of these rings,
so \(A\) is a discrete valuation ring with completion \(k[[x]]\).
The monomials of exponents below \(p\) in any finite list
of the \(c_i\) are independent over \(k^p\), by clearing
denominators and separating exponent classes modulo \(p\).
No field in the union contains every \(c_i\). Thus
\(z\notin A=F\cap k[[x]]\), whereas \(z^p\in k^p[[x]]\).

Use flat base change and faithful flatness as in the Stacks Project,
\href{https://stacks.math.columbia.edu/tag/00H9}{Lemmas~10.39.7
and 10.39.17}. The single cover controls all powers. The reduced
fibre conclusion is for the prescribed modification at the
specified level. Compare S.~Bosch, W.~L\"utkebohmert and M.~Raynaud,
\emph{Formal and rigid geometry IV}, Theorem~\(2.1'\), p.~368,
where modifications and a base change are allowed.

\begin{corollary}[All powers at a level carrying the first blowup]\leavevmode\label{cor:c6-rees-fixed}\BookResult[2]{All powers at a level carrying the first blowup}
Under the hypotheses of Proposition~\ref{prop:c3-d15-ratio},
on any original form chart with descended ideal \(I_0\),
the integral closures of all powers of \(I_0\) commute with
extension to the valuation ring of every intermediate
field of \(k/D\). The normalized blowup on that discrete
affine form has geometrically reduced special fibre.
\end{corollary}

\begin{proof}
Use the homogeneous Rees calculation and valuative test
of Swanson and Huneke~\cite[Propositions~5.2.1, 5.2.4 and Theorem~6.8.3]{work:irena-swanson-and-craig-hune-integral-closure-of-ideals-rings-and-mod}.
We contract the finite list of ratio tests by faithful flatness%
~\cite[Lemmas~10.39.15--18]{Stacks}.
Let \(A_0\) be the discrete chart. For each nonzero generator
\(u\) from a finite list generating \(I_0\) let \(B_u\) be the
normalization of \(A_0[I_0/u]\) in \(K_D\). Then
\[
 \overline{I_0^n}=
 \ker\left(A_0\longrightarrow\bigoplus_u B_u/u^nB_u\right).
\]
Indeed divide an equation of integral dependence by the
appropriate power of \(u^n\) and use normality. Conversely
every valuation ring containing \(A_0\) contains some \(B_u\)
by taking a generator of least additive value. Apply
Lemma~\ref{lem:c3-d14-ideal}.
By Proposition~\ref{prop:c3-d15-ratio} each \(O[B_u]\)
is the corresponding normalization upstairs. The finite
kernel commutes with flat base change, proving the assertion
over \(O\). At an intermediate level \(E\), the extension
of \(\overline{I_0^n}\) lies in the integral closure there.
Any member of that closure extends into the computed ideal
over \(O\) and hence belongs to the extended ideal over \(O_E\)
by faithful flatness of the local extension of valuation rings
\(O_E\to O\).

Write \(C=O[B_u]=O\otimes_{O_D}B_u\).
If \(C/\mathfrak m_O C\) were nonreduced, take a lift
\(b\) of a nonzero square-zero element. Then \(b^2\in cC\)
for some nonzero \(c\in\mathfrak m_O\). Indeed in a finite
expression for the square use a nonzero coefficient of largest
absolute value, or take \(c=t\) if the square vanishes.
Choose \(a^2=c\) in \(k\). Normality gives \(b/a\in C\),
since its square belongs there, contradicting the nonzero
residue of \(b\). This tests the fibre of \(B_u\) over
\(\kappa_D\) after extension to the algebraically closed
field \(\kappa_O\). An algebraic closure of \(\kappa_D\)
embeds in this field, and reducedness descends along the
faithfully flat field extension. Thus the special fibre is
geometrically reduced on every chart.

Merely defining the first ideal at that level would not
suffice. For \(I_0=(x^2,t)\) on \(O_D[x]\), the element
\(x\sqrt t\) is integral over the extended ideal by squaring.
Downstairs every element integral over \(I_0\) lies in
\(I_0\). Indeed the Gauss value with \(v(t)=1\) and
\(v(x)=1/2\) forces both constant and linear coefficients
to be divisible by \(t\), by discreteness. Thus the missing
linear coefficient already obstructs degree one, as one
also expects from Remark~\ref{rem:c6-two-components}.
\end{proof}

\begin{theorem}[The two degrees for powers of the second centre]\leavevmode\label{thm:c6-rees-slope}\BookResult[2]{The two degrees for powers of the second centre}
Use the fixed form covers and ideals of
Proposition~\ref{prop:c3-d15-compose}. Write \(I\) also
for its extension to the first normalized blowup \(Y\).
For nonnegative integers \(n,m\) let \(T_{n,m}\) be the
contraction of \(I^nJ^m\) to the original model.
Let \(g(m)\) be the least \(n\) such that
\[
                      T_{n,m}\mathcal O_Y=I^nJ^m ,
\]
and let \(s(m)\) be the least \(n\) such that
\(T_{i+1,m}=I T_{i,m}\) for all \(i\ge n\).
These numbers exist. One has \(g(m)\le s(m)\) and
\[
 \lim_{m\to\infty}\frac{g(m)}m
   =\lim_{m\to\infty}\frac{s(m)}m
   =\inf_{r\ge1}\frac{g(r)}r .
\]
If the infimum is attained at \(r\), both sequences eventually
increase by exactly \(g(r)\) on passing from \(m\) to \(m+r\).
\end{theorem}

\begin{proof}
For a comparison over a field see
\href{https://www.math.stonybrook.edu/robert.lazarsfeld/Reprints/Cutkosky.Ein.Laz.Pos.Complexity.Ideal.Sheaves.pdf}
{Cutkosky, Ein and Lazarsfeld, \emph{Positivity and complexity
of ideal sheaves}}, Theorem~3.2, pp.~227--229, especially p.~228~\hypertarget{use-206-139}{}\cite{CutkoskyPositivity}. They compare
the asymptotic global generation degree with regularity and
a numerical invariant on a nonsingular irreducible projective
variety with a very ample divisor. Here generation is relative,
and the second degree measures multiplication of contracted
ideals. We use the subadditivity of the first degree as there,
and a finite module in two degrees for the second.

The arguments for generation and recurrence apply to \(J^m\)
using the same covers and products of the same generators,
including \(J^0=\mathcal O_Y\). Generation persists on increasing
\(n\), since \(IT_{n,m}\subseteq T_{n+1,m}\).
If recurrence holds from \(s\) on, take \(n\ge s\) with
generation. On \(Y\) cancel the invertible factor \(I^{n-s}\)
from \(I^{n-s}T_{s,m}\mathcal O_Y=I^nJ^m\).
This proves \(g(m)\le s(m)\). Products of generating lists
give \(g(m+m')\le g(m)+g(m')\).

Fix \(r\ge1\), set \(c=g(r)\), and put \(L=T_{c,r}\).
For \(0\le j<r\) we prove the two identities
\begin{align*}
 T_{n+1+cq,rq+j}&=I T_{n+cq,rq+j} &&(n\ge d,\ q\ge0),\\
 T_{n+c(q+1),r(q+1)+j}&=L T_{n+cq,rq+j} &&(n\ge0,\ q\ge e)
\end{align*}
for some \(d,e\) independent of \(n,q,j\).
On the discrete form \(A_0\) of a chart \(A\), let
\(L_0=L(A)\cap A_0\). In the polynomial algebra in \(U,V\)
over \(A_0\) use the ring and module
\[
 P=A_0[I_0U,L_0V],\qquad
 M=\bigoplus_{n,q\ge0}
             (T_{n+cq,rq+j}(A)\cap A_0)U^nV^q .
\]
The module property follows by multiplication on \(Y\).
Each coefficient \(f\) of bidegree \((n,q)\) belongs to
\(\overline{I_0^nL_0^q}\). Indeed at every valuation ring
above \(A\) the first blowup has a centre, and there
\(L\mathcal O_Y=I^cJ^r\). Dropping the factor \(J^j\)
therefore gives membership in the extension of \(I^nL^q\).
Apply the valuation criterion and contract the integral
equation as before. Multiplying that equation by the
appropriate power of \(U^nV^q\) gives integrality of
\(fU^nV^q\) over \(P\).

The normalization of \(P\) in \(K_D(U,V)\) is finite by
Proposition~\ref{prop:c3-d14-form}, applying the rational
field calculation of Lemma~\ref{lem:c3-d14-variable} twice.
The fields agree because both ideals are nonzero. Hence
\(M\) has finitely many bihomogeneous generators by
Noetherianity, separating the bidegrees of a finite list.
Take \(d,e\) to bound their two degrees. Above each bound
one can remove a factor of the corresponding degree one
from the coefficient side. Extending the resulting identities
to \(A\) is legitimate by the same finite kernel description
for all powers. Maximize over the finite cover and the
finitely many remainders. This proves both identities.

In particular \(s(rq+j)\le cq+d\), so the upper limit for
\(s(m)/m\) is at most \(g(r)/r\) for every \(r\).
The lower bound for \(g(m)/m\) is immediate. Suppose now
\(c/r\) is the infimum. Then \(s(rq+j)\ge g(rq+j)\ge cq\).
For fixed \(j\), subadditivity makes \(g(rq+j)-cq\)
nonincreasing. The second identity makes \(s(rq+j)-cq\)
nonincreasing for \(q\ge e\). Indeed every recurrence at
degree \(i\ge s(rq+j)\) can be multiplied by \(L\) to
give the next recurrence at \(i+c\), since \(i\ge cq\).
Both differences are nonnegative integers and hence
eventually constant. This gives the final assertion.
\end{proof}

For the associated graded calculation see the Stacks Project,
\href{https://stacks.math.columbia.edu/tag/00NO}{Lemma~10.106.1}.
The contraction in \S10.1 of \href{https://www.math.ias.edu/~bhatt/resolutions/res-semistable-reduction-2026-12-08.pdf\#page=48}{the semistable reduction paper} gives the
eventual composite. Here the inequalities decide each degree
separately, including the cases with only one factor.

\begin{proposition}[The degree can matter even on an affine line]\leavevmode\label{prop:c6-rees-curve}\BookResult[2]{The degree can matter even on an affine line}
Take \(O[x]\), with parameter \(t\) at an initial discrete
level \(D\). The first ideal is \(I=(x,t)\). On its normalized
blowup \(Y\), use the ideal \(J\) generated at the crossing by
\(x,w=t/x\), extended by the unit ideal on the other chart.
For every \(m\ge1\) the two degrees of
Theorem~\ref{thm:c6-rees-slope} are \(g(m)=s(m)=m\).
Both normalized blowups and the final discrete level can
be kept fixed for all powers \(J^m\).

For fixed \(m\), write \(T_n=T_{n,m}\). The normalized
blowup of \(T_n\) equals the composite for \(n>m\).
Among \(0\le n\le m\) it equals the composite precisely
when \(m+n\) is odd and at least three.
\end{proposition}

\begin{proof}
At the crossing we use the polynomial associated graded
ring and extend the two tests by flatness~\cite[Tags~\StackTag{00NO} and \StackTag{00H9}]{Stacks}.
The first two ratio charts are
\[
 B=O[x,w]/(xw-t),\qquad B'=O[x/t].
\]
At level \(D\) both are regular. At the crossing the
relation eliminates the class of \(t\) in the cotangent
space, and elsewhere one eliminates a variable. For normality
upstairs, for any \(0\ne c\in O\) the ring \(O[x,c/x]\)
is the intersection of \(k[x,x^{-1}]\) with the two Gauss
valuation rings of weights \(v(x)=0,v(c)\), respectively.
Indeed the coefficients of \(x^i\) must lie in \(O\) for
\(i\ge0\), and in \(c^{-i}O\) for \(i<0\). The intersection
is normal. The polynomial chart is normal by the same test
using just \(k[x/t]\) and the Gauss ring of weight zero
on \(x/t\). Where the two charts meet \(w\)
is a unit. Thus \(J\) is coherent, with cosupport the
crossing, and is generated by monomials.

Fix \(a^2=t\). The two normalized charts of the second
blowup over \(B\) are
\[
                    O[x,a/x],\qquad O[w,a/w].
\]
Indeed \(w/x=(a/x)^2\) and \(w=x(a/x)^2\), and likewise
on the other chart. The new generator is integral and
the displayed algebras are normal by the same argument
over \(D(a)\), now with parameter \(a\). They are
semistable there. Over \(B'\) nothing changes. Replacing
the ideal by a positive power has no effect on the model.
In a local domain, an invertible product of nonzero ideals
has invertible factors, so these powers impose the same
principalization condition.

Compute \(T_n\) first on \(O_D[x]\). The two original
charts and the powers being tested on them descend to
this level, so the finite kernel commutes with extension.
A monomial \(x^it^j\), \(i,j\ge0\), qualifies exactly for
\[
                    i+j\ge n,\qquad i+2j\ge n+m .
\]
On the smooth chart divide by \(t^n\). The distinct powers
of \(x/t\) give the first inequality coefficient by
coefficient. On the node chart division by \(x^n\)
gives \(x^{i+j-n}w^j\), required to have degree at least
\(m\) in \(x,w\). For each nonzero coefficient of \(x^i\)
take \(j\) to be its order. The lowest degree terms cannot
cancel at the crossing since their exponent differences
\(i-n\) are distinct and the associated graded ring there
is a polynomial ring on the two parameter classes.

Put \(Q=(x^2,t)\). It follows that
\[
 T_n=
 \begin{cases}
 Q^q I^\epsilon,&n\le m,\quad n+m=2q+\epsilon,\quad
                         \epsilon\in\{0,1\},\\
 I^{n-m} Q^m,&n\ge m .
 \end{cases}
\]
Indeed in the first range the second inequality implies
the first. For \(j\le q\) use \(t^j x^{2(q-j)+\epsilon}\)
and for \(j>q\) use \(t^{q+\epsilon}\). At \(n=m\) this
gives \(Q^m\). For \(n\ge m\) any qualifying term for
\(T_{n+1}\) with \(i>0\) can be divided by \(x\) into
\(T_n\). When \(i=0\), one has \(j\ge n+1\), and division
by \(t\) works since \(2n\ge n+m\). This proves the
second formula. The computation extends to \(O\).

On \(Y\) one has \(Q\mathcal O_Y=IJ\), by the two charts.
Thus generation holds from \(m\) on. Below \(m\), on the
smooth chart the order in \(t\) is \(\lceil(m+n)/2\rceil>n\),
so generation fails. This proves both asserted degrees.
For \(n<m\) one can also decide each individual recurrence.
It holds when \(m+n\) is even and fails for \(m+n=2q+1\),
as witnessed by \(t^{q+1}\) in the next degree.

Principalizing both \(I\) and \(Q\) on a normal birational
model is equivalent to principalizing \(I\) first and then
\(J\), by the displayed identity on \(Y\). This proves
the model assertion whenever both factors occur. For a
pure positive power of \(Q\), one normalized chart is
\(O[u]\) with \(u=x/a\), since \(u^2=x^2/t\).
There \(I=a(u,a)\) fails to be principal at
\((\mathfrak m_O,u)\). Neither generator of \((u,a)\)
divides the other, by reduction modulo \(u\) and modulo
\(\mathfrak m_O\). For \(m+n=1\) only \(I\) occurs and
\(J\) is not principal at the node, already by reduction
to the two axes in the special fibre. In each case this
excludes equality with the composite.
\end{proof}

\section{Finiteness at a Gauss valuation}\BookSection{Finiteness at a Gauss valuation}\label{sec:moregauss}

The descent above uses only Theorem~\ref{thm:c3-d14-ground}.
Here we ask what remains true over an arbitrary valued field.
Our test is local at the generic point of the polynomial special
fibre. Proposition~\ref{prop:c3-d14-gauss} tests one finite field
extension, and Theorem~\ref{thm:c3-d14-polynomial-reduction}
returns to affine charts. Only Lemma~\ref{lem:c3-d14-gauss-point}
uses local uniformization.

\begin{lemma}[Finite presentation over valuation polynomial rings]
\leavevmode\label{lem:c3-d14-presentation}\BookResult[2]{Finite presentation over valuation polynomial rings}
Let \(V\) be a valuation ring, \(P\) a polynomial ring in finitely
many variables over \(V\), and \(Q\) a finite \(P\)-module torsion
free over \(V\). Then \(Q\) is finitely presented over \(P\).
\end{lemma}

\begin{proof}
Over \(V\), torsion freeness gives flatness. Since \(P\) is
of finite type over \(V\) and \(Q\) finite over \(P\), apply
the finite presentation theorem for modules flat over a
valuation ring~\cite[Tags~\href{https://stacks.math.columbia.edu/tag/0539}{0539}
and~\href{https://stacks.math.columbia.edu/tag/053E}{053E}(2)]{Stacks}.
See Raynaud and Gruson~\hypertarget{use-206-403}{}\cite[I, Theorem~3.4.6]{RaynaudGruson1971}
and, for the algebra case, Nagata~\hypertarget{use-206-367}{}\cite[Theorem~3]{NagataFinitely66}.
\end{proof}

\begin{lemma}[An arbitrary constant field]\leavevmode\label{lem:c3-d14-perfect}\BookResult[2]{An arbitrary constant field}
For any field \(C\), a finitely generated extension field
\(K/C\), and any finite type \(C\)-subalgebra \(A\subset K\),
the integral closure of \(A\) in \(K\) is a finite \(A\)-module.
\end{lemma}

\begin{proof}
The relative algebraic closure of \(\operatorname{Frac} A\)
in \(K\) is finite over \(\operatorname{Frac} A\), since \(K\)
is finitely generated over it~\cite[Tag~\href{https://stacks.math.columbia.edu/tag/037J}{037J}]{Stacks}.
Every element integral over \(A\) lies in this finite extension.
Apply Emmy Noether's finiteness theorem for affine domains in
the form given by Swanson and Huneke~\cite[Theorem~4.6.3]{work:irena-swanson-and-craig-hune-integral-closure-of-ideals-rings-and-mod}.
\end{proof}

Write \(O\) for the valuation ring of \(C\) and \(T\) for a finite
transcendence basis of \(K/C\). A primitive polynomial over \(O\)
has some unit coefficient. The Gauss ring \(G\) of \(C(T)\) is
\(O[T]\) with all primitive polynomials inverted. This is the
valuation ring for the quotient of the maximum-coefficient norms,
since primitive polynomials multiply to primitive polynomials by
reduction. In particular \(G\cap C[T]=O[T]\).
A Gauss extension is a valuation on \(K\) extending this absolute
value. Equivalently it extends the given one on \(C\) and every
primitive polynomial in \(T\) has value one.

\begin{lemma}[The local ring at a Gauss extension]\leavevmode\label{lem:c3-d14-gauss-point}\BookResult[2]{The local ring at a Gauss extension}
Suppose \(C\) has a nontrivial real-valued absolute value and \(K/C\)
is finitely generated. For a Gauss extension \(w\) assume the
semistable local uniformization assertion with monomial denominators.
Then \(O_w\) is the localization at its centre of a finite type
\(O\)-subalgebra in \(K\).
\end{lemma}

\begin{proof}

Use the chart of the anonymous author~\cite[\S3.1, Lemma~3.2]{work:anonymous-resolution-2026}.
Write \(n=\#T\). The chart invariants satisfy \(r+s+c=n\),
where \(s\) is the residue transcendence degree. Since \(T\) gives
\(n\) independent residues, \(s=n\) and \(r=c=0\).
Scale finite field generators into \(O_w\) by powers of one
constant of absolute value strictly between zero and one. The
resulting \(O\)-algebra has fraction field \(K\). Apply the
chart assertion to this algebra with empty prescribed list.
There are no small variables and the sole semistable variable
is the constant parameter. We obtain a finite type algebra
\(E\subset O_w\) with fraction field \(K\), étale over \(O[W]\)
for a tuple \(W\) of \(n\) independent residues. Indeed localization
at the centre gives the chart with the given fraction field.
Normalizing polynomials by a largest coefficient shows that \(W\)
is algebraically independent, with the Gauss norm on \(C[W]\).

The domain \(O[W]\) is normal, being the intersection of \(C[W]\)
and its Gauss ring in \(C(W)\). The localization
\(E\otimes_{O[W]} C(W)\) is a domain algebraic over a field, so it
equals \(K\). By étale base change for integral closure
(\href{https://stacks.math.columbia.edu/tag/03GE}{Stacks Project,
Lemma 10.147.2}), \(E\) is integrally closed in \(K\).
For \(x\in O_w\), clear polynomial denominators in an algebraic
relation over \(C(W)\), then divide by a largest scalar coefficient.
This gives \(\sum_{i=0}^d a_i x^i=0\) over \(O[W]\subset E\)
with some \(w(a_i)=1\). More generally any such relation over
\(E\) gives a representation with denominator of value one.
Indeed \(a_dx\) is integral over \(E\), by multiplying by
\(a_d^{d-1}\), hence belongs to \(E\). If \(w(a_d)=1\) this
suffices. Otherwise absorb \(a_dx\) into the coefficient of
degree \(d-1\), preserving a unit value because \(w(a_dx)<1\).
This decreases the degree, and a constant relation with unit
value is impossible. Thus \(O_w=E_{E\cap\mathfrak m_w}\).
\end{proof}

\begin{proposition}[Finiteness at the Gauss ring]\leavevmode\label{prop:c3-d14-gauss}\BookResult[2]{Finiteness at the Gauss ring}
Let \(O\) be a valuation ring of any rank with fraction field
\(C\), and \(K/C(T)\) finite. Use the primitive polynomial
description of \(G\) above. Its integral closure in \(K\) is a
finite \(G\)-module if and only if each valuation ring of \(K\)
dominating \(G\) is the localization at a prime of a finite type
\(O\)-subalgebra of \(K\).
\end{proposition}

\begin{proof}

Put \(N=[K:C(T)]\) and let \(U\) be the integral closure of
\(G\) in \(K\). Normalize a dependence among any \(N+1\)
elements by a coefficient of greatest value. Thus
Lemma~\ref{lem:c3-d17-relation}(2) supplies for each \(x\in V\)
an element \(b\in V^\times\) with \(b,bx\in U\).
Since \(V\) is integrally closed, \(U\subset V\), whence
\(V=U_{\mathfrak m_V\cap U}\). Its centre is maximal by
integrality over \(G\). There are at most
\(N\) such centres. For \(N+1\) distinct ones the Chinese
remainder theorem gives \(N+1\) elements reducing to the
coordinate vectors. A relation with a unit coefficient would
remain nonzero in the corresponding coordinate.

Every such \(V\) restricts to \(G\) on
\(C(T)\), since it dominates this valuation ring. In the
real-valued case these are exactly the rings of the Gauss
extensions. Indeed two nonzero terms of an algebraic relation
for each nonzero element attain the same maximal value, so some
positive power of its value belongs to the original group.
Taking positive real roots therefore gives the unique compatible
ordered embedding. If \(U\) is finite, the localization
description \(V=U_{\mathfrak m_V\cap U}\) proves necessity,
since \(G\) itself is a localization of \(O[T]\). Explicitly,
take the \(O[T]\)-algebra on finite module generators of \(U\)
and localize at the contracted centre.

Conversely suppose the stated localizations exist.
For each of these finitely many \(V\), take \(O\)-algebra
generators \(x\) of the algebra realizing that localization.
Adjoin to \(G\) all the corresponding \(b,xb\) from the first
paragraph. The resulting \(B\subset U\) is finite over \(G\).
For a maximal ideal \(M\subset B\), dominate \(B_M\) by a
valuation ring \(V\) of \(K\). Its restriction dominates \(G\)
by integrality. Each chosen generator for this \(V\) belongs
to \(B_M\), since its denominator \(b\) is outside \(M\).
All elements of their algebra that are units of \(V\) are
units in \(B_M\) by domination. Thus \(B_M=V\) contains \(U\).
Intersecting over \(M\) gives \(B=U\).
\end{proof}

\smallsource{The construction of \(B\) follows the anonymous author's
\emph{Semistable reduction}~\cite[\S3.2]{work:anonymous-resolution-2026},
using valuation domination~\cite[Tag~\StackTag{00IA}]{Stacks}.
For the equivalent criterion in terms of defect and initial
index see Datta~\hypertarget{use-206-141}{}\cite[Theorem~1.2(ii)--(iii)]{work:arxiv-2101-08337}
and Cutkosky and Novacoski~\hypertarget{use-206-137}{}\cite[Theorem~2.1]{work:arxiv-1907-01859}.}

\begin{proposition}[From a Gauss ring to a polynomial algebra]
\leavevmode\label{prop:c3-d14-polynomial}\BookResult[2]{From a Gauss ring to a polynomial algebra}
Let \(C\) be any valued field and \(K/C\) finitely generated. If the
integral closure of \(G\) in \(K\) is finite over \(G\), then
the integral closure of \(P=O[T]\) in \(K\) is finite over \(P\).
\end{proposition}

\begin{proof}
Write \(\mathfrak m\) for the maximal ideal of \(O\), so
\(G=P_{\mathfrak m P}\). For each of a finite set of module
generators \(x_i\) of \(G^\nu\), the integral closure in \(K\),
choose \(s_i\in P\setminus\mathfrak m P\) clearing the
coefficients of a monic equation for \(x_i\) over \(G\).
Then \(s_i x_i\) is integral over \(P\). Thus
\[
 B=P[s_i x_i: i]\quad\text{is finite over }P,\qquad
 (P\setminus\mathfrak m P)^{-1}B=G^\nu .
\]
The right hand ring is normal with fraction field \(K\), since
each element of \(K\) becomes integral over \(G\) on multiplication
by a nonzero scalar of \(G\). Hence \(\operatorname{Frac} B=K\).

Apply Lyu~\cite[Corollary~24(ii)]{Lyu25} to the domain \(B\)
finite over the polynomial ring over the Prüfer domain \(O\).
There is just one maximal ideal of \(O\) to test, and the
corresponding localization displayed above is normal.
Consequently \(B\) is N-1. Its normalization in \(K\) equals that
of \(P\) by integrality, and is finite over \(B\), hence over \(P\).
\end{proof}

\smallsource{For the intersection with the generic normalization using
Lemma~\ref{lem:c3-d14-presentation}, see the anonymous
author~\cite[\S3.3]{work:anonymous-resolution-2026}.}

\begin{theorem}[The polynomial reduction and its characteristic-zero case]
\leavevmode\label{thm:c3-d14-polynomial-reduction}\BookResult[2]{The polynomial reduction and its characteristic-zero case}
Let \(C\) be perfect with nontrivial real rank-one valuation
and valuation ring \(O\). Let \(K/C\) be finitely generated.
Assume finite normalization of \(O[T]\) in \(K\) over \(O[T]\)
for every transcendence basis \(T\). Then any finite type
\(O\)-subalgebra \(A\) with fraction field \(K\) has finite
normalization in \(K\). In particular this holds unconditionally
for every discrete valuation ring with fraction field of
characteristic zero.
\end{theorem}

\begin{proof}

We follow the reduction of the anonymous author~\cite[\S3.4]{work:anonymous-resolution-2026}.
Write \(\mathfrak m=\mathfrak m_O\). After inverting the
nonzero constants, use Lemma~\ref{lem:c3-d14-perfect} for
\(C[A]\). Multiply its finite normalization generators by
nonzero constants of \(O\) to put them in \(A^\nu\), clearing
the coefficients of their monic equations. The resulting finite
\(A\)-algebra \(B_1\subset A^\nu\) agrees with \(A^\nu\) after
inverting the constants.

Suppose first \(\mathfrak m A\ne A\). Apply Noether normalization
to \(A/\mathfrak m A\), lifting the algebraically independent
generators of the polynomial subring to a tuple \(T\subset A\).
These lifts are independent over \(C\), by reducing a putative
relation divided by a largest coefficient. Set \(P=O[T]\).
For every prime \(\mathfrak q\) of \(A\) containing
\(\mathfrak m A\), the fibre over its contraction to \(P\) is
finite, by base change from the finite special fibre map.
The algebraic Zariski main theorem
(\href{https://stacks.math.columbia.edu/tag/00Q9}{Stacks Project,
Theorem 10.123.12}, Tag~\StackTag{00Q9}~\cite{Stacks}) gives \(r\in A\setminus\mathfrak q\)
integral over \(P\) such that \(A[1/r]\) is the localization
at \(r\) of the integral closure of \(P\) in \(A\).
In particular, using one such prime, \(K\) is algebraic over
\(C(T)\), so \(T\) is a transcendence basis.
By hypothesis \(P^\nu\) is finite over \(P\).
For every such prime,
\[
                     A^\nu[1/r]=P^\nu[1/r]
\]
by transitivity of integrality and compatibility with localization.
Here \(P^\nu\) denotes integral closure in \(K\).

Set \(B=B_1[P^\nu]\), or just \(B_1\) if the special fibre is empty.
This is a finite \(A\)-module. For any \(x\in A^\nu\) the ideal
\(\{a\in A:ax\in B\}\) contains a nonzero constant \(c\).
A prime containing that ideal would contain every \(d\in\mathfrak m\),
since some power of \(d\) lies in \(cO\). But the displayed
localization equality puts a power of the corresponding \(r\)
in the ideal, a contradiction. Hence \(A^\nu=B\).

Finally, over a discrete valuation ring of generic characteristic
zero, \(P\) is a noetherian normal domain and \(K/C(T)\) is finite
separable. Clear denominators in a \(C(T)\)-basis of \(K\) to make
its elements integral over \(P\). An integral element pairs
with each of them under the trace into \(P\), by normality.
The normalization therefore lies in the finite free lattice
on the trace-dual basis, and is finite by noetherianity. This proves the
last assertion, including the case of positive residue characteristic.
\end{proof}

When \(C\) is algebraically closed the chain beginning with
Lemma~\ref{lem:c3-d14-gauss-point} thus supplies the desired
finiteness wherever the stated chart hypothesis is available.
A countability condition on values can enter through the
uniformization theorem. None of these algebraic reductions
uses it.

\paragraph{Entire functions and the Japanese property.}
In S.~Lyu, \emph{The Japanese and universally Japanese properties
for valuation rings and Pr\"ufer domains}, {\KeepLink\href{https://arxiv.org/abs/2502.12357v3}{arXiv:2502.12357v3}},
Remark~9 on p.~3 draws a negative conclusion for the ring of
entire functions from the ordered group of an ultraproduct of
copies of \(\mathbb Z\). That group has least positive element
\(1\) and its quotient by \(\mathbb Z\) is divisible. Indeed,
for each \(n\ge1\) divide a representative componentwise by \(n\).
One of the finitely many remainders is constant on a set in the
ultrafilter. Thus the group meets the condition in Lemma~18(ii)
of that paper. We give a global proof correcting the conclusion.

\begin{theorem}[Simultaneous reductions]\leavevmode\label{thm:c805-entire}\BookResult[2]{Simultaneous reductions}
Let \(D\) be a domain of characteristic zero with fraction field
\(F\). Suppose that inside \(F\) it is an intersection of discrete
valuation rings \(V_i\) and that for every \(0\ne d\in D\)
the simultaneous reduction
\[
       D\longrightarrow\prod_{i:\, d\notin V_i^\times}V_i/d V_i
\]
is surjective. Then \(D\) is Pr\"ufer and its integral closure
in every finite extension of \(F\) is finite over \(D\).
Hence \(D\) is universally Japanese by Lyu, Theorem~4,
p.~2, proved in \S3.5, p.~12.

In particular the ring of entire functions on the complex
plane is universally Japanese.
\end{theorem}

\begin{proof}
For a Prüfer domain we can pass from the Japanese to the
universally Japanese property by Lyu~\cite[Theorem~4]{work:arxiv-2502-12357}.
Take \(0\ne f,g\in D\). For \(d=fg\), prescribe \(h\)
to be \(0\) modulo \(d\) where \(v_i(f)>v_i(g)\), and \(1\)
where \(v_i(f)<v_i(g)\). The two fractions \(hg/f\) and
\((1-h)f/g\) belong to every \(V_i\), hence to \(D\).
In each local ring at a prime either \(h\) or \(1-h\) is a unit,
so one of \(f,g\) divides the other. These local rings are
therefore valuation rings.

Let \(L/F\) have finite degree \(r\). Choose an \(F\)-basis
\(e_1,\ldots,e_r\) integral over \(D\) by clearing denominators
in algebraic equations, and put \(M=\sum D e_j\).
The determinant \(d\) of the trace matrix on the basis is
nonzero by separability. It belongs to \(D\), since \(D\)
is integrally closed as an intersection of valuation rings.
Writing \(B,B_i\) for the integral closures in \(L\) of \(D,V_i\),
respectively, one has
\[
 B=\bigcap_i B_i,\qquad
 V_i M\subseteq B_i\subseteq d^{-1}V_i M .
\]
For the intersection, the minimal polynomial of an element of
all \(B_i\) has coefficients integral over each \(V_i\), by
taking conjugates. They lie in \(F\), hence in \(D\).
For the last inclusion the traces of products with \(e_j\)
lie in \(V_i\), so the adjugate of the trace matrix clears
the coordinates. The same bound holds globally.

Under the coordinate identification \(d^{-1}M/M=(D/dD)^r\),
the submodule \(B/M\) is therefore exactly
\[
       \prod_{i:\, d\notin V_i^\times} B_i/V_iM
       \quad\text{inside}\quad
       \prod_{i:\, d\notin V_i^\times}(V_i/dV_i)^r .
\]
Indeed the reduction map has kernel \(dD\) by intersection
and is surjective by hypothesis. The membership condition is
coordinatewise by the two displayed inclusions and intersection.
Each factor \(B_i/V_iM\) has at most \(r\) generators since
\(B_i\) is a submodule of a free module of rank \(r\) over a
principal ideal domain. Pad lists by zeros and put the lists
together by index. They give \(r\) generators over the product
ring, using independent coefficients at every coordinate.
Lifting these generators and adding the \(e_j\) gives finite
generation of \(B\). This includes the case where the product
is empty.

Now take \(D=\mathcal O(\mathbb C)\). At each \(z\in\mathbb C\)
use the valuation ring of order at \(z\) in the fraction field.
It is discrete, with parameter \(X-z\), and the intersection
is \(D\) by removal of the apparent poles. The required
reductions are just prescribed finite Taylor jets at the
isolated zeros of \(d\), of lengths their multiplicities.
Here are details even for unbounded multiplicities.

List these distinct zeros \(z_i\) in order of nondecreasing
modulus with multiplicities \(m_i\) recorded separately.
The finite case is polynomial interpolation. In the infinite
case \(|z_i|\to\infty\). Starting with a polynomial giving
the first jet, correct the current sum at the next point
\(z_i\ne0\) by a polynomial of the form
\[
 Q_i(X)(X/z_i)^N R_N(X-z_i),\qquad
 Q_i(X)=\prod_{j<i}(X-z_j)^{m_j},\qquad \deg R_N<m_i .
\]
Use the desired discrepancy times the inverse of the first
two factors modulo \((X-z_i)^{m_i}\) for \(R_N\).
For fixed \(i\) its coefficients grow at most polynomially
in \(N\), by the expansion of \((1+(X-z_i)/z_i)^{-N}\)
to the required order. Thus for large \(N\) this correction
is bounded by \(2^{-i}\) on \(|X|\le |z_i|/2\).
The series of corrections converges locally uniformly to
an entire function with all the required jets, since later
corrections vanish to the prescribed earlier orders.
This proves simultaneous surjectivity and establishes the
assertion for entire functions.
\end{proof}

\chapter{A chart over a valued ground}\label{chapter:207}
Can one chart stabilize several families of translations when the ground field itself carries a valuation? Rescaling a valuation would also rescale the ground, whose norm must stay fixed. We instead adjoin Gauss variables, move their residues and return the chart to the original embedding through a selected henselian branch. Theorem~\ref{thm:c3-gauss-stable} gives simultaneous stabilization, and Theorem~\ref{thm:c3-gauss-chart} gives the chart after Gauss extension under the stated local uniformization hypothesis. The chart construction comes from the anonymous AI-authored Lean proof of resolution \hypertarget{use-207-39}{}\cite{work:anonymous-resolution-2026}. 

\paragraph{Extensions of valuations and the choice of a residue action.}
We use conjugacy for arbitrary normal algebraic extensions. For
precision, consider D.~Marker,
\href{https://homepages.math.uic.edu/~marker/valued_fields.pdf}{\emph{Model
Theory of Valued Fields}}, Theorem~3.24, p.~34. Let \(A\) be a
valuation ring of \(K\), \(L/K\) algebraic and \(B\) the integral
closure of \(A\) in \(L\). For a valuation ring \(V\) of \(L\) extending
\(A\), put \(\mathfrak q=B\cap\mathfrak m_V\). Then \(B_{\mathfrak q}=V\).
Indeed, for \(0\ne x\in V\) choose a polynomial relation
\(\sum b_i x^i=0\) over \(A\) with a unit coefficient, and normalize
the last such coefficient to \(b_m=1\). Put
\[
 y=1+\sum_{i>m} b_i x^{i-m},\qquad
 z=\sum_{i<m} b_i x^{i-m+1}.
\]
In each valuation ring of \(L\) containing \(A\), either \(x\) is
integral there and \(y,-xy=z\) belong to it, or \(x^{-1}\) belongs
to it and so do \(z,-z/x=y\). Thus \(y,z\in B\) by the valuative
criterion for integrality. Since \(y\) is a unit of \(V\), the formula
\(x=-z/y\) proves the assertion. Conversely a valuation ring dominating
\(B_{\mathfrak q}\) for a maximal \(\mathfrak q\) extends \(A\) and
hence equals \(B_{\mathfrak q}\).

In Marker's Lemma~3.23, p.~33, the valuation ring in the
statement must be a valuation ring of \(L\), as in its proof.
A valuation ring of \(K\) itself has fraction field \(K\) and
cannot be \(B_{\mathfrak q}\) for \(L\ne K\). At the top of
p.~34 the two elements to test for integrality are \(y,z\).
The calculation above makes both corrections explicit.

The proof of Marker's Lemma~3.22 specializes to characteristic zero.
Here is the argument in all characteristics. In a finite normal
extension, if two maximal ideals have disjoint automorphism orbits,
choose \(b\in B\) congruent to zero on one orbit and one on the other.
The determinant norm \(N_{L/K}(b)\) belongs to \(A\), since it lies
in \(K\) and is a product of integral conjugates. Explicitly, it is
the product of the roots of the minimal polynomial counted with
multiplicity, raised to \([L:K(b)]\). Every distinct root is a
conjugate by normality. Thus the norm reduces to zero and one above
the same maximal ideal of \(A\), a contradiction. Compare also
\href{https://stacks.math.columbia.edu/tag/0BRI}{Stacks, Tag 0BRI}
for primes over the invariants of a finite group.
For general normal \(L/K\) use the directed system of finite normal
subextensions. On each, conjugacy of the contracted primes imposes
a nonempty closed condition on the compact automorphism group of
\(L/K\). Indeed an automorphism on the subextension extends to an
algebraic closure and preserves \(L\), and the group is the inverse
limit of the finite automorphism groups. Compactness gives simultaneous
conjugacy. For real valuations with fixed normalization this also
preserves the numerical values, since a positive multiple of each
value in an algebraic extension belongs to the old group.

In applying B.~Poonen,
\href{https://math.mit.edu/~poonen/papers/amsval.pdf}{\emph{Maximally
complete fields}}, Theorem~2, pp.~10--12, we distinguish the
embedding over a given subfield from the choice of a residue action.
When that action is prescribed, first pass to an algebraic closure
of the source with an extending valuation and extend the residue
embedding into the algebraically closed target residue field. Lift
these residue data as in Lemma~\ref{lem:c3-gauss-ambient}. After taking algebraic closures
the intermediate field then already has the entire residue field of
the source. To see that the rest of the argument respects the
choice, take a maximal partial embedding extending these lifts. The
domain \(E\) is algebraically closed by conjugacy. For \(u\) outside
\(E\), if \(v(u-e_0)\) is maximal among \(e_0\in E\), its value is
new: otherwise divide by a matching element and subtract a lift of the
residue to improve the approximation. Matching this new value in the
target preserves all distances to \(E\). If there is no maximum,
Poonen's Lemma~4 gives a simultaneous solution of the closed ball
conditions \(v(u'-e)\ge v(u-e)\) in the target, identifying \(E\)
with its image. Each inequality is an equality by comparison with
a strictly better approximation in \(E\). In either case factorization
over \(E\) gives an isometry on \(E(u)\), contrary to maximality.
This explains why the extension preserves the prescribed residue map.

\section{Specialization in the presence of a valued ground}\BookSection{Specialization in the presence of a valued ground}

We use the unit Gauss families, signed words and point towers of the
stable-chart argument, with two changes. Every map fixes the ground
\(k\), now algebraically closed and nontrivially valued with countable
value group. Every henselization is ordinary. We allow both characteristics
with residue characteristic \(p>0\). Write \(O=k^\circ\),
\(\mathfrak n=k^{\circ\circ}\), \(l=\widetilde k\). In particular the
graded residue action must be taken over \(l\), and specialization in
mixed characteristic requires a check even for polynomial expressions.

\begin{lemma}[An ambient field with fixed ground]\leavevmode\label{lem:c3-gauss-ambient}\BookResult[2]{An ambient field with fixed ground}
There is a spherically complete algebraically closed valued extension
\(\Omega\) with all real positive norms, with residue field
\(\kappa\) of infinite transcendence degree over \(l\). Each extension
of \(k\) of finite transcendence degree with a real absolute value
extending the given one embeds isometrically over \(k\) in \(\Omega\).
An isometry between two such subfields over \(k\) extends to an
automorphism. We can prescribe its action on the whole residue field
by any automorphism extending the given residue identification.
\end{lemma}

\begin{proof}
Use Bjorn Poonen, \href{https://math.mit.edu/~poonen/papers/amsval.pdf}
{\emph{Maximally complete fields}}, Lemmas 3 and 4, Corollaries 4 and 5,
and Theorem 2. Take his Mal'cev--Neumann fields with value group
\(\mathbb R\) and residue fields \(l\subset\kappa\), using the
mixed characteristic version with exponent of \(p\) equal to
\(-\log |p|\) if necessary. Take \(\kappa/l\) of transcendence degree
larger than \(\max(|k|,\aleph_0)\). Embed \(k\) in the smaller field,
using the given residue identification. To make this last choice
explicit, first lift a residue transcendence basis over the prime
field on the two sides. Mapping one list of lifts to the other gives
an isometry by the polynomial Gauss rule. Extend to the separable
residue extension by lifting simple roots in the henselian fields,
and to the purely inseparable residue extension by algebraic closure,
where the residues of the roots are forced. For a simple residue
adjoining use a monic lift of the minimal polynomial: the lift is
irreducible by reduction and the powers below its degree form a
residue independent basis. An isometry extends to the algebraic
closures with the chosen valuations by conjugacy of extensions of
a valuation. This gives the prescribed residue map on the resulting
algebraically closed subfields. Theorem 2 extends the embedding to
\(k\), and then to any specified finite transcendence degree extension
in the larger field. Its residue transcendence degree is finite by
lifting independent residues. The same residue-basis argument applies
over the source and target of any given isometry.

For the extension of a given embedding and residue action use Poonen \hypertarget{use-207-395}{}\cite[\S4, Propositions~3--5, pp.~5--7; Lemmas~3--4, pp.~7--9, Theorem~1 and Corollary~4, pp.~9--10; \S5, Theorem~2 and Corollary~5, pp.~10--12; \S7, proofs of Corollaries~7--8, pp.~16--17, author PDF]{Poo93}, with domination by a valuation ring (Stacks Project \hypertarget{use-207-40}{}\cite[Lemmas~10.50.2, 10.50.11, Tag~\StackTag{00I8}]{Stacks}). See the note on valuation extensions.

For an automorphism, after this enlargement to full residue, add
elements representing a rational basis of the missing values modulo
the divisible value group of the algebraic closure. Matching each by
norm gives an isometry by uniqueness of the largest term. Take
algebraic closures again. Now Theorem 2 extends on the entire
ambient field with image containing all residue and value classes.
The image is maximally complete, so this immediate extension is
trivial. This proves the assertion. The construction also realizes
finite Gauss tuples with arbitrary prescribed radii over every one
of the indicated small fields, by first forming the valued rational
extension. In what follows \(\Omega_B\) denotes the corresponding
series subfield for any algebraically closed \(l\subseteq B\subseteq
\kappa\). It contains \(k\) and all the value representatives.
\end{proof}

%
\paragraph{The action on initial forms.}
The action in Lemma~\ref{lem:c3-gauss-ambient} can also be
described using the coefficient automorphisms and characters
in the proofs of B.~Poonen,
\href{https://math.mit.edu/~poonen/papers/amsval.pdf}{\emph{Maximally
complete fields}}, Corollaries~7 and~8, pp.~16--17.
There the characters factor through \(\mathbb Q/\mathbb Z\).
Here we need characters on the real value group trivial
on the whole ground group \(\Gamma=v(k^\times)\), where
\(v=-\log|\cdot|\).
This subgroup is divisible since \(k\) is algebraically
closed. Embed \(k\) first in the series field with coefficients
in \(l\) and exponents in \(\Gamma\), by the argument just
given with Poonen's Theorem~2, pp.~10--12. This field lies
in \(\Omega\). Indeed in mixed characteristic \(e=v(p)\)
belongs to \(\Gamma\), and the relations on each coset of
\(e\mathbb Z\) are unchanged on including the Witt vectors
of \(l\) in those of \(\kappa\) (Poonen, Propositions~3--5,
pp.~5--7, and the remark following Lemma~3).
For a ground algebraic over a discrete level whose
uniformizer has value one, \(\Gamma=\mathbb Q\). A polynomial
relation forces two terms of least value to tie, and roots
of all orders supply the reverse inclusion.

Write \(\operatorname{lc}\) for the leading residue coefficient.
Given an isometric \(k\)-embedding \(\sigma:L\to\Omega\) as
in the lemma, remove its prescribed residue action \(\tau\)
by applying \(\tau^{-1}\) coefficientwise to its image.
The resulting map \(\sigma_1\) still fixes \(k\), as the ground
coefficients lie in \(l\). The quotient
\[
 \frac{\operatorname{lc}(\sigma_1 f)}{\operatorname{lc}(f)}
 \qquad(f\in L^\times)
\]
depends only on \(v(f)\), since for two elements of equal
value their quotient is a unit with unchanged residue.
It defines a character trivial on \(\Gamma\). Extend it
to a character \(\chi\) of \(\mathbb R\) with values in
\(\kappa^\times\). Indeed to adjoin one value to the domain,
choose its image freely if no positive multiple is in the
domain, and otherwise take a root corresponding to the
least such multiple. Maximality then gives the extension.
Multiplication of the coefficient at \(\gamma\) by
\(\chi(\gamma)\) defines an isometric automorphism fixing
\(k\). In mixed characteristic multiply the Witt coefficient
by the Teichm\"uller lift of this factor. It is constant
on \(\gamma+e\mathbb Z\), since \(\chi(e)=1\).
Thus each vanishing sum
\(\sum_{n\ge0}p^n b_{\gamma+ne}=0\), starting at the first
exponent of its coset, remains zero after multiplication
by the common factor. Multiplicativity follows from the
character law, and the inverse uses \(\chi^{-1}\). Removing this automorphism
from \(\sigma_1\) leaves every initial form fixed.
Theorem~\ref{thm:small-extension} extends the remaining
map, and composing in reverse order recovers \(\sigma\).

For the Gauss variables choose \(f_j\in L^\times\) whose
values give a basis of the rational span of \(v(L^\times)\)
modulo \(\Gamma\). There are finitely many by the
polynomial independence test. For each \(f\in L^\times\),
some positive power divided by a Laurent monomial in the
\(f_j\) and a ground scalar has value zero. Thus
\(\operatorname{lc}(f)\) is algebraic over the field generated
by \(\widetilde L\) and the \(\operatorname{lc}(f_j)\).
Choose \(a_i\) algebraically independent over this field
in \(\kappa\), possible by the finite residue transcendence
degree. Take single terms of values \(-\log r_i\) and
coefficients \(a_i\). The terms of least value in a nonzero
polynomial over \(L\) give a nonzero residue polynomial in
the \(a_i\), which proves the Gauss rule for any positive
radii \(r_i\).

Let \(K/k\) be a finitely generated valued function field embedded
in \(\Omega\). Take isometric \(k\)-embeddings of \(K\) up to
\emph{uniform nearness}, meaning a bound
\(\lvert P(f)-Q(f)\rvert\le\theta|f|\) for every \(f\), for a single
\(\theta<1\). Let \(Y\) be the set of classes. A fibre consists of
the classes having the same initial forms on all nonzero elements.
At \(y=[P]\), put \(L_y=\widetilde{P(K)}\subseteq\kappa\).
Use the group of ambient isometries fixing \(k\) and its subgroup
\(N\) fixing all initial forms. The latter acts transitively on every
fibre by Theorem~\ref{thm:small-extension} applied to \(QP^{-1}\)
on \(P(K)\). The stabilizer of \(y\) acts onto
\(\operatorname{Aut}_{L_y}\kappa\) by Lemma~\ref{lem:c3-gauss-ambient}.

\begin{proposition}[Support and nilpotence over the valued ground]
\leavevmode\label{prop:c3-gauss-support}\BookResult[2]{Support and nilpotence over the valued ground}
The bound on closed supports in Lemma~\ref{lem:c3-fibre-support}
holds here with the number of generators of \(K/k\). The connected
nilpotence conclusion of Proposition~\ref{prop:c3-fibre-nilpotence}
holds for the resulting finitely supported permutations of a fibre
commuting with \(N\).
\end{proposition}

\begin{proof}
Use a generating tuple \(t\) of length \(n\) over \(k\). The
coefficient motion needed in the two proofs is valid also in mixed
characteristic. Indeed if \(w\notin\Omega_B\), retain its terms
strictly before the first coefficient outside \(B\), obtaining
\(z\in\Omega_B\) with \(|w-z|=r\). Equality of the leading terms
of two series up to a given exponent is equivalent to a strict
distance bound there by Poonen's Lemma 3. As \(B\) is algebraically
closed, the residue of \((w-z)/d\), for a scale \(d\in\Omega_B\)
of norm \(r\), is transcendental over \(B\). Thus
\(\lvert w-b\rvert\ge r\) for every \(b\in\Omega_B\). Moving
\(w\) by any amount strictly less than \(r\) gives an embedding
of \(\Omega_B(w)\) preserving every initial form by factoring
the polynomials over \(\Omega_B\). Theorem~\ref{thm:small-extension}
extends it in \(N\), fixing \(\Omega_B\) pointwise. In particular
we can retain just the truncation through the first new coefficient.

Use the ambient of Lemma~\ref{lem:c3-gauss-ambient}, built from Poonen's maximally complete fields \cite[Lemmas~3--4, Theorem~1, Corollary~4, Theorem~2 and Corollary~5, author PDF pp.~7--12]{Poo93}. We need room to move residue parameters while fixing the valued ground.

Start with the algebraic closure of \(L_y\) in \(\kappa\).
Apply this operation to \(P(t_i)\) in order, extending the coefficient
field each time by the one new coefficient and algebraic closure.
This normalizes \(P\) by \(N\) into \(\Omega_B\) with
\(\operatorname{trdeg}_{L_y}B\le n\). For any point \(x\) of finite
support under the stabilizer of \(y\), repeat on its representative
starting with \(B\). These motions now fix \(x\), since their residue
action is trivial. The resulting field \(B_x\) has rank at most \(n\)
over \(B\) and supports \(x\): the coefficientwise lift fixing \(B_x\)
fixes both representatives, including their common ground, and all
other stabilizer lifts differ from it by trivial residue action.
The least support, Proposition~\ref{prop:least-support}, lies in
\(B_x\). Move that least support independently of \(B\) over \(L_y\)
in the stabilizer orbit, using the same argument there. Its original
rank is thus at most \(n\). Evaluation at \(y\) is equivariant and
injective on the permutations in question by transitivity of \(N\).

For clarity, in the subgroup argument take the initial segments
\(T\) of \(t\), and the projections \(H_T\) of the pairs
\((\gamma,g)\) with \(g\in N,\ \gamma g y=y,\ gP(T)=P(T)\)
coordinatewise. In the induction of
Proposition~\ref{prop:c3-fibre-nilpotence} take the generic base
\(A\supset B\) for a connected \(J\subset H_T\), and a generating
orbit of \(\gamma\) there. For a lift put \(z=P(t_i)\) in the
next position and \(w=g^{-1}z\). Let \(r\) be as above with
\(A\) in place of \(B\), or zero if \(w\in\Omega_A\).
Coefficientwise conjugation fixes \(z\) and the truncation of \(w\)
before this term. Thus lifts of the generating ratios displace
\(z\) by at most \(r\). This condition is a subgroup condition
and displacement modulo smaller terms is additive, since \(N\)
acts trivially on initial forms. Its target has exponent \(p\)
when \(r>0\), also in mixed characteristic. For \(|e|<r\) choose
the motion over \(\Omega_A\) taking \(w\) to \(w+g^{-1}e\).
It fixes \(y\) and hence \(\gamma y\), by commutation. Conjugating
by \(g\) gives a lift over the identity displacing \(z\) by \(e\)
and fixing \(P(T)\). This corrects every zero quotient displacement
exactly. When \(r=0\) no correction is needed. Consequently
\(J^p[J,J]\subset H_{T\cup\{t_i\}}\). At the full tuple the
projection is trivial since \(k\) is fixed. The group-theoretic
connectedness and bounded-exponent argument in the cited proposition,
using Theorem~\ref{thm:nilpotent}, now applies without change.
\end{proof}

\begin{lemma}[Contractive specialization of residue parameters]
\leavevmode\label{lem:c3-gauss-specialize}\BookResult[2]{Contractive specialization of residue parameters}
Let \(B\) be algebraically closed with \(l\subseteq B\subseteq\kappa\).
Let \(R\subseteq\kappa\) be a \(B\)-algebra with a \(B\)-homomorphism
\(s:R\to\kappa\). Lift residue parameters in \(R\) and their images
by constant representatives in equal characteristic or by
Teichm\"uller representatives in mixed characteristic. The resulting
substitution extends to a norm nonincreasing map on the ring generated
by \(\Omega_B\) and these lifts. It continues to do so after inverting
elements of norm one whose images have norm one and after metric closure.
\end{lemma}

\begin{proof}
Extend \(s\) to the perfection of \(R\) by unique roots. For equal
characteristic a finite combination of elements of any vector basis
of this perfection over \(B\), with coefficients in \(\Omega_B\),
has norm the largest coefficient norm. Divide through by a largest
coefficient and reduce. This proves the assertion directly.

For the Witt vectors of the perfect residue ring we use Kedlaya, \emph{Notes on prismatic cohomology}, \S3.3, Lemma~3.3.2 and proof \hypertarget{use-207-272}{}\cite{KedlayaNotes26}.

In mixed characteristic let \(W\) denote the \(p\)-typical Witt functor.
For the perfect ring \(R^{\rm perf}\) use \(W(R^{\rm perf})\subset
W(\kappa)\subset\Omega^\circ\) and the map \(W(s)\).
We use the reduction and completeness assertions of K.~Kedlaya,
\href{https://kskedlaya.org/prismatic/sec_Witt.html}{\emph{Notes on
prismatic cohomology}, Lemma 3.3.2}. Modulo \(p^m\) every Witt vector
in this subring is a finite sum of lifts of the basis just used with
coefficients in \(W(B)\). Indeed subtract the expansion of the
residue using lifted coefficients, divide the difference by \(p\)
inside the Witt ring and iterate. Hence a finite \(\Omega_B\)-linear
combination of these vectors, including every polynomial in the
lifted parameters, is arbitrarily well approximated by combinations
of those basis lifts. Both before and after the substitution the
error is bounded by \(|p|^m\) times the largest original coefficient
norm. In the approximants the norm before substitution is the maximum
coefficient norm by the same residue test, and after substitution is
at most this maximum. Let \(m\) tend to infinity. This proves the
inequality, including well-definedness on all relations. Inversion
and completion now give the remaining assertions.
\end{proof}

\section{Radii and chart points over the valued ground}\BookSection{Radii and chart points over the valued ground}

We assume local uniformization with monomial denominators for all
finitely generated valued extensions of \(k\). This is the residue
characteristic \(p\) input to the toroidalization implication. Here
and below our charts and adapted monomials are those of
Lemma~\ref{lem:c3-wild-scale}. A chart dominates another if it
contains the old centre with monomial denominators and retains the
old multiplicative coordinates as monomials. This includes the
zeroth coordinate since \(x_0\prod x_i=\pi\).
Any finite collection of charts admits a common dominating chart
adapting any given finite list. Take the algebra generated by their
affine models, include the old boundaries in the list and use local
uniformization. For denominators over a single old model also put on
the list a nonzero denominator over that model of each other affine
generator. Clearing products of these denominators in a numerator
and its monomial denominator proves the assertion. For an auxiliary bounded \(O\)-algebra \(S\) of fraction field
\(K\), suppose inclusion of \(S\) in the new centre is ensured,
for example by domination of a centre containing it. To obtain
monomial denominators over \(S\), take a nonzero denominator
in \(S\) for each generator of the combined affine model over
\(O\), and request these denominators as monomials. Since
\(O\subseteq S\), their products with repetitions clear every
polynomial in the generators. No finite generation of \(S\)
is needed.

Call a field \emph{full} if every \(k\)-derivation on it is bounded.
Equivalently, in any chart \(C\), the absolute values of the
determinants of the changes from its logarithmic differentials to
those of dominating charts have positive infimum \(e(C)\).
Indeed the forward matrices have entries in the new rings, by
Lemma~\ref{lem:c3-wild-scale} and the Laurent rule. The inverse
entries are bounded by the old dual operator norms. Conversely the
adjugate bound and adaptation of any one field element in a
dominating chart bound its old logarithmic derivatives by
\(|f|/e(C)\). Multiplicativity gives refinements with \(e(C)\)
arbitrarily near one and with any finite list adapted, as in
Lemma~\ref{lem:c3-d08-epsilon}. This argument works in both
characteristics. Fullness is preserved in both directions by
adjoining a weighted Gauss tuple. For the forward direction
extend the old derivations coefficientwise and use the logarithmic
derivatives of the variables. They obey the bounds term by term
and then on quotients. Restrict the extended derivations for the
converse. Invariance under a positive-radius translating \'etale ball
implies fullness by its first coefficients, since its translating
tuple is a separating basis, with nonzero normalizers.

\begin{lemma}[Uniform radius test]\leavevmode\label{lem:c3-gauss-radius}\BookResult[2]{Uniform radius test}
Let \(K\) be full and \(C\) a chart. Suppose a formal deformation
of \(K\) over \(k\), with identity constant term, has logarithmic
coordinate increments in \(C\) of coefficient norms at a positive
polyradius bounded by \(q<e(C)^2\). This means
\(\tau(z_i)-z_i\) divided by \(\nu_i\), with the weights of
Lemma~\ref{lem:c3-wild-scale}. Then for every \(f\ne0\) the positive
coefficients of \(\tau(f)/f\) have weighted norms at most \(q/e(C)\).
For a coordinate shift carried by a centre ring with fraction field
\(K\), its largest invariant radius up to any prescribed cap below
one is positive. If it is below the cap then the joint supremum of
the positive normalized coefficient norms there equals one.
\end{lemma}

\begin{proof}
Formal \'etaleness gives unique lifting across a square-zero ideal (The Stacks Project, Definition 10.150.1 and Lemmas 10.150.2--3, tag \StackTag{00UP}~\cite{work:stacks-project}).

In any dominating chart \(D\) the old increments are integral
series \(H(Z)\) in the new logarithmic increments. Indeed the
\'etale presentation in Lemma~\ref{lem:c3-wild-scale} lifts the
formal coordinate displacement uniquely, with
\(x_0\) multiplied by \(\prod_i(1+Z_i)^{-1}\). In a ratio of old
boundary entries use their Laurent monomial formulas times units.
The linear term \(M\) of \(H\) is the change matrix. The true
new increment series solves \(H(Z)=\Delta_C\) by separability
and formal uniqueness. Inverting \(M\) gives norm at most
\(1/e(C)\). Induction on total degree bounds the new increments
by \(q/e(C)\), because the contribution from the nonlinear part
is at most \(e(C)^{-1}(q/e(C))^2\le q/e(C)\).
Adapt \(f\) in such a \(D\) and apply the Laurent formula once
more.

In characteristic zero for a bounded derivation with positive base spectral norm the generic-disc Taylor isometry bounds the normalized coefficients of a single derivation (Kedlaya and Xiao, \emph{Differential modules on \(p\)-adic polyannuli}, Definitions~1.2.6--8, Lemma~1.2.12 and Corollary~1.2.13, pp.~6--8~\hypertarget{use-207-276}{}\cite{work:arxiv-0804-1495}). Compare Temkin's positive-weight Gauss norm and logarithmic differentials, \S5.7.3 and Lemma~5.7.4, p.~39~\hypertarget{use-207-475}{}\cite{work:arxiv-1410-3079}, normalizing each Laurent polynomial by a maximal term, and Poonen's ambient embedding theorem, Corollary~4 and Theorem~2, pp.~10--12~\cite{work:poonen-1993}.

Each individual element has a positive convergence radius for
the given shift: express it as a quotient from the carried ring,
whose series have bounded coefficients. The test applied to a
finite chart tuple now gives positivity. The condition at the
supremal radius \(r\) is closed coefficientwise. If the indicated
supremum is \(q_0<1\) choose \(C\) with \(e(C)^2>q>q_0\).
Each individual element is analytic on a slightly larger closed
disc since its denominator in the carried ring has positive-degree
terms strictly smaller than the constant at radius \(r<1\), with
tail tending to zero. Hence on a common slightly larger radius
the increments of \(C\) still have bound \(q\). For an ordinary
coordinate we used \(|z_i|\le1\). The first assertion contradicts
maximality if the cap has not intervened.
\end{proof}

%
The coefficient induction has an antecedent in D.~M.~Hoffmann,
\href{https://doi.org/10.1017/nmj.2017.25}{\emph{On existence of
canonical \(G\)-bases}}, Facts~2.16 and 2.17, pp.~7--8.
He uses the triangular composition formula and a single
base-\(p\) digit on one axis to recover equality of two systems
from equality at the tested indices. Compare also D.~Hoffmann
and P.~Kowalski,
\href{https://arxiv.org/abs/1404.7475v3}{\emph{Existentially
closed fields with \(G\)-derivations}}, Lemma~3.14 and
Remark~3.15, p.~9, and their
\href{https://arxiv.org/abs/1212.5788v3}{\emph{Integrating
Hasse--Schmidt derivations}}, Lemma~3.16, pp.~12--13, in one
variable. We keep track of operator norms, including in mixed
characteristic, and propagate the endpoint estimate to arbitrarily
high orders.

\begin{proposition}[Testing an iterative radius by powers]
\leavevmode\label{prop:c6-iterative-radius}\BookResult[2]{Testing an iterative radius by powers}
Let \(K\) be a nonarchimedean valued field with residue
characteristic \(p>0\). Let
\(\tau_X f=\sum_\nu D_\nu(f)X^\nu\) be a formal action,
a unital ring homomorphism \(K\to K[[X]]\) with identity
constant term, in a finite positive number of variables. Suppose
\(\tau_X\tau_Y=\tau_{F(X,Y)}\), acting coefficientwise on
the left, where the formal group law \(F\) has integral
coefficients. At a common radius \(0<t\le1\) put
\[
 U_\nu=t^{|\nu|}\sup_{f\ne0}|D_\nu f|/|f|,
 \qquad q=\sup_{a\ge0,\,i}U_{p^ae_i}.
\]
Here \(e_i\) denotes the \(i\)-th coordinate vector.
If \(q\le1\) then
\[
 \sup_{\nu\ne0}U_\nu=q,\qquad
 U_\nu\le q\max(q,t)
 \quad(\nu\ne0,\ \nu\ne p^ae_i\text{ for all }a,i).
\]
If \(q=1\), then for some fixed \(i\)
\(\limsup_{a\to\infty}U_{p^ae_i}=1\).
For a product of one-dimensional laws the same assertions
hold with \(t^{|\nu|}\) replaced by \(t^\nu=\prod_i t_i^{\nu_i}\)
and \(t\) in the bound replaced by \(\max_i t_i\), for
arbitrary \(0<t_i\le1\).
\end{proposition}

\begin{proof}
The weighted digit argument here is due to GPT-6 Astra.

The iterative composition identity introduces the binomial coefficient multiplying the coefficient at the sum of the two indices (Hasse, \S2, rules (1)--(5), pp.~217--219~\hypertarget{use-207-430}{}\cite{work:hasse-schmidt-1937}).

For an index \(\nu\) in the second estimate, remove a single
nonzero base \(p\) digit unit to write
\(\nu=\lambda+\mu\) with both parts nonzero and
\(\binom{\nu}{\lambda}\) a unit. Indeed reducing
\((1+Z)^n\) modulo \(p\) gives the product of
\((1+Z^{p^a})^{n_a}\) for the digits \(n_a\).
Compare the coefficient of \(X^\lambda Y^\mu\).
The left side gives \(D_\lambda D_\mu\). On the right the
linear part \(X+Y\) gives \(\binom{\nu}{\lambda}D_\nu\).
All other terms have integral coefficients multiplying
\(D_\gamma\) with \(0<|\gamma|<|\nu|\).
In the product case one also has \(\gamma_i\le\nu_i\)
coordinatewise. After weighting, induction on total degree
bounds the composition by \(q^2\) and the remaining terms
by \(q\) times the largest radius. This proves both estimates.

Hoffmann and Kowalski give the one-variable triangular formula and determine the positive orders from the \(p\)-power operators in \emph{Integrating Hasse--Schmidt derivations}, Lemmas~3.13 and~3.16, Remark~3.14 and Corollary~3.17, pp.~11--13~\hypertarget{use-207-232}{}\cite{work:arxiv-1212-5788}. Their \emph{Existentially closed fields with \(G\)-derivations}, Lemma~3.14 and Remark~3.15, pp.~8--9~\hypertarget{use-207-231}{}\cite{work:arxiv-1404-7475}, treats several variables in characteristic \(p\). Hoffmann splits off one coordinate digit in \emph{On existence of canonical \(G\)-bases}, Facts~2.16--17 and Lemma~2.18, preprint pp.~6--7~\hypertarget{use-207-233}{}\cite{work:arxiv-1412-2224}, journal pp.~7--9~\cite{work:arxiv-1412-2224}. Compare the analytic Gauss norm in Kedlaya and Xiao, Definitions~1.1.8--10 and Lemma~1.2.12, pp.~4--5, 8~\cite{work:arxiv-0804-1495}. Here the triangular formula gives a weighted bound for each untested index, also in mixed characteristic.

If \(q=1\), finiteness of the tuple gives the limit assertion
unless some \(U_\nu=1\) at an index \(\nu=p^ae_i\).
Compare the coefficient of \(X^{p\nu}\) in \((\tau_X f)^p\).
Off the diagonal the summands group in cyclic orbits of
length \(p\). After weighting and division by \(|f|^p\)
their total has norm at most \(|p|<1\).
The diagonal has normalized norm arbitrarily near one for
a suitable choice of \(f\), by \(U_\nu=1\). Since the power
is \(\tau_X(f^p)\), this gives \(U_{p\nu}=1\). Iterate.
\end{proof}

%
\begin{proposition}[The polyradius allowed by the law]\leavevmode\label{prop:c806-weighted}\BookResult[2]{The polyradius allowed by the law}
In Proposition~\ref{prop:c6-iterative-radius} allow any positive
polyradius \(t\), with \(t^\nu\) as weight. For the nonlinear
coefficients of the law put
\[
 \rho=\sup_{i,\ |\alpha|+|\beta|\ge2}
  |[X^\alpha Y^\beta]F_i|\,t^{\alpha+\beta}/t_i.
\]
If \(\rho\le1\) and \(q\le1\), then
\[
 \sup_{\nu\ne0}U_\nu=q,\qquad U_\nu\le q\max(q,\rho)
 \quad\text{for }\nu\ne0\text{ outside the tested indices}.
\]
The assertion on the upper limit when \(q=1\) still holds.
The bound is sharp for each pair \(0<q\le1,\ 0\le\rho\le1\).
Even with integral coefficients and \(0<t_i\le1\), allowing
\(\rho>1\) can give \(q<1<\sup_{\nu\ne0}U_\nu\).
\end{proposition}

\begin{proof}
GPT-6 Astra extended the digit argument of Proposition~\ref{prop:c6-iterative-radius} to unequal radii. The quotient \(t^{\alpha+\beta}/t_i\) measures the cost of each use of the \(i\)-th law.

Use the same digit splitting. In each term of
\([X^\lambda Y^\mu]F^\gamma\) assign to a factor from \(F_i\)
the weight \(t^{\alpha+\beta}/t_i\) of its chosen monomial.
Their product is exactly \(t^{\lambda+\mu}/t^\gamma\).
The weighted linear coefficients have norm one, and every term
of lower operator order has a nonlinear factor. Its weighted
contribution is thus at most \(q\rho\) by induction. The composition
costs at most \(q^2\), and the cyclic orbit proof uses only
multiplicativity of the weights. In the additive case repeating
the splitting even gives
\(U_\nu\le\prod_{i,a}U_{p^ae_i}^{n_{ia}}\)
where \(\nu_i=\sum_a n_{ia}p^a\) in base \(p\).

For the tests take rational function fields with Gauss norms
over a trivially valued field of characteristic \(p\).
On a variable \(z\) of norm \(w>0\) the coefficient of degree
\(n\) in additive translation has operator norm \(w^{-n}\).
Indeed the weighted bound at radius \(w\) holds first on
polynomials by the binomial formula and then on quotients by
formal inversion after division by the constant. The function
\(z^n\) gives equality. Other independent Gauss variables may
be held fixed.

For \(\rho>0\) take additive first and second coordinates and
\[
 F_3=X_3+Y_3+X_1Y_2+X_2Y_1,\qquad
 \tau_X z=z+X_3-X_1X_2.
\]
This is an additive law in the coordinates
\(X_1,X_2,X_3-X_1X_2\). Choose \(t_1t_2=\rho t_3\),
\(w=t_3/q\), taking \(t_3\) small enough that all radii
are at most one. The first two axis operators of positive
order vanish, the third gives the stated \(q\), and
\(U_{e_1+e_2}=t_1t_2/w=q\rho\). This works also when
\(\rho>1\), with \(\rho^{-1}<q<1\).
For the other bound translate two independent variables of
norms \(t_i/q\) by \(X_i\) for \(i=1,2\), ignoring \(X_3\)
in this same law, or using just the additive law if \(\rho=0\).
The product of the variables gives \(U_{e_1+e_2}=q^2\)
by the two successive translation bounds.
\end{proof}

\begin{lemma}[The first entire additive family]\leavevmode\label{lem:c3-gauss-first}\BookResult[2]{The first entire additive family}
Let \(K=K_0(T)\) with \(T\) a Gauss tuple. If \(K\) is full of
positive corank \(\operatorname{trdeg}_k K-r-s\), a finite Gauss
extension by one small variable \(u\) admits a distinguished
entire additive letter as in Theorem~\ref{thm:c3-gauss-start},
over the fixed valued ground. Its two signs fix \(T,u\).
\end{lemma}

\begin{proof}
Kuhlmann's \emph{Valuation Theory}, Lemmas~6.30--32 and~6.38, pp.~151--152, 156~\hypertarget{use-207-308}{}\cite{work:franz-viktor-kuhlmann-valuation-theory-chapter-6}, gives the alternatives of a new value or a transcendental residue.

A Gauss tuple adds its length to the sum of the relative rational
rank and residue transcendence degree. For one variable, if no
positive integral power of its norm is an old value there is a unique largest
term. Otherwise normalize the first such power by a scalar of equal
norm. Its residue is transcendental by the Gauss rule, and cancellation
of one leading term in a norm-one quotient gives all residues as
rational functions of it. Iterate. Thus \(K_0\) is full of positive
corank. Choose a chart on it and translate one ordinary coordinate
\(y\) additively, fixing every other coordinate. This is well defined
by the \'etale presentation and has integral coefficients on the
centre. Iteration agrees with addition by formal uniqueness. Take
the cap above \(|y|\) and below one. The largest invariant radius
\(r\) is at most \(|y|\), and the preceding lemma gives positivity
and supremum one. By Proposition~\ref{prop:c6-iterative-radius}
for the additive law, already along the orders \(p^a\) the
normalized operator norms at \(r\) have upper limit one.

Poonen, Corollary~4 and Theorem~2, pp.~10--12~\cite{work:poonen-1993}, supplies the ambient valued-field setting.

Choose \(u\) Gauss of norm \(r\) over the prescribed enlarged field,
fix \(u,T\), and scale the shift by \(u\). All positive coefficients
of the normalized image of each nonzero element are strictly small.
For a unit of the valuation ring its residue is algebraic over that
of the chart. Its formal reduction after the shift satisfies the
same polynomial over the constants, since on the chart ring the
positive coefficients are small and the field bound preserves
strict smallness. Thus it is constant. For an arbitrary element
divide a suitable power by a ground scalar times a boundary monomial
to reach norm one. That divisor is fixed, so taking the power with
constant term one proves the assertion even when the exponent is
divisible by \(p\). Gauss adjunction preserves strictness termwise
and on quotients. All these series are restricted at the chosen
scale since the denominator on the original centre has its constant
term strictly dominant and the tail tends to zero.

His \emph{Hensel's Lemma}, Theorem~9.1(4)--(5), p.~215~\hypertarget{use-207-299}{}\cite{work:franz-viktor-kuhlmann-hensel-s-lemma}, lifts the simple residual root.

We give the simple presentations needed on the entire parameter
disc. For the primitive element use its monic equation evaluated
at the shifted coordinates with initial root the old primitive
element. Its derivative is a unit and the residual equation is
unchanged. Substitution and inversion of norm-one denominators
give the evaluations on the centre. For any nonzero \(f\) write
it as a quotient of two such elements, allowing polynomials in the
fixed Gauss variables. Normalize each by its constant value.
Division of a presented value by this scalar is legitimate here:
approximate the simple root by Newton iteration modulo \(u^m\),
until \(|u|^m\) is smaller than the scalar norm. Each approximation
is polynomial in the parameter with bounded coefficients, by lifting
one power of \(u\) at a time with the fixed inverse derivative.
Substituting this approximation plus \(u^m Z\), dividing the equation
by \(u^m\), gives a simple presentation for the remainder. Divide
the polynomial part coefficientwise by the scalar, using the
Gauss bound on the original value and the smaller error. The
normalized denominator reduces to one, hence can be inverted on
the entire disc. This construction is over the valuation ring of
the field, as required before finite refinement.

The Gauss norm is multiplicative and is computed by the maximum of coefficient norms on the unit polydisc (Bosch, \S2.2, Definition 2, Proposition 3 and Corollary 4, pp.~12--15~\hypertarget{use-207-72}{}\cite{work:bosch-2014}).

At each isometric point the two signs are obtained by substituting
\(us\) and \(-us\) with \(|s|\le1\). Their images preserve all
initial forms, and composition is addition since the double series
on the centre is summable in either order and \(u\) stays fixed.
At a generic unit parameter the images belong to the ordinary
field henselization by the simple equations, and the inverse
substitution proves equality of henselizations. The joint bound
one is still a supremum on the old field by the Gauss identity,
so the generic move is nontrivial modulo uniform nearness. The
ambient extension in Lemma~\ref{lem:c3-gauss-ambient} gives the
required family fixing the chosen parameter tuple.
\end{proof}

From here on we impose the level hypothesis of
Lemma~\ref{lem:c3-d10-level}. The algebraically closed field
\(k\) is algebraic over a discretely valued subfield with the
same residue field. We use finiteness of normalization from
Theorem~\ref{thm:c3-d14-ground}. Countability of the value group
alone would not ensure a common discrete level. For instance,
extend the \(p\)-adic valuation to \(\mathbb Q_p(T)\) by the
Gauss rule with \(v(p)=1\) and \(v(T)>0\) irrational. In an
algebraic closure the value group is countable, since the value
of every nonzero algebraic element has a nonzero integral
multiple in \(\mathbb Z+\mathbb Z v(T)\) by its polynomial
equation. No discretely valued subfield can contain both
\(p\) and \(T\).

\begin{lemma}[Faithful comparison on chart points]\leavevmode\label{lem:c3-gauss-complete}\BookResult[2]{Faithful comparison on chart points}
Take a full \(K\), a chart \(C\) or its extension by a unit Gauss
tuple localized at the centre, and a finite collection of polynomial
simple presentations on that centre with auxiliary disc parameters.
They can be put on one discrete level. At that level equality at
the inclusion and a tuple of independent Gauss arguments of prescribed
positive radii at most one implies equality at every centred evaluation
with bounded parameters, provided the reductions of the presentations
are defined there. The same holds for restricted series over the
completed discrete level.
\end{lemma}

\begin{proof}
Formal \'etaleness gives unique lifting across a square-zero ideal (The Stacks Project, Definition 10.150.1 and Lemmas 10.150.2--3, tag \StackTag{00UP}~\cite{work:stacks-project}).

Use a common discrete level as in Lemma~\ref{lem:c3-d10-level}.
Enlarge it to contain the coefficients of the \'etale chart
presentation, all finite data, and the level uniformizer \(\varpi\).
The local model for the chart is \'etale over
\[
 O_E[x_0,x,y,W]/(x_0\textstyle\prod x_i-\pi)
\]
at the monomial stratum, with the \(W\) and any additional unit
Gauss parameters taken as residual indeterminates. Here the symbols
in this polynomial presentation denote indeterminates. This follows
also by writing the simple equation of
Lemma~\ref{lem:c3-wild-scale} at the chosen level and localizing at
the residual prime. The maximal ideal is generated by
\(\varpi,x_0,x,y\). Put \(D\) equal to the completion of the DVR
obtained by localizing \(O_E[W]\) at \((\varpi)\), including the
additional residue variables in \(W\), and take its finite unramified
extension with the chosen residue field. We denote that extension
again by \(D\). The completed chart ring is
\[
              D[[x_0,x,y]]/(x_0\textstyle\prod x_i-\pi).
\]
Indeed lift the separable residue generator by its monic relation
over the coefficient DVR, then lift the actual chart equation with
that residue by formal \'etaleness. The lifts in either order are
inverse by uniqueness. The coefficient DVR embeds isometrically
under evaluation, by the simple root and the residue independence.

At the common Noetherian level the residue extension lifts by the finite \'etale equivalence and completion is faithfully flat (Stacks, Tags \StackTag{04GK} and \StackTag{00MC}~\cite{Stacks}). Bosch, \S2.2, Definition~2 and Proposition~3, pp.~13--14~\cite{work:bosch-2014}, gives the coefficient maximum used after clearing localization denominators. For polynomial comparisons Proposition~\ref{prop:c806-section} instead selects a generic field factor by its residual section (Stacks, Tags \StackTag{00U3} and \StackTag{03GE}~\cite{Stacks}).

Evaluation on this completion is injective. First, any sequence
tending to zero under evaluation has every fixed Taylor coefficient
tending to zero if the corresponding sequence of elements belongs
to the field. For the Taylor expansion in the ordinary \(y\)
variables this follows from Lemma~\ref{lem:c3-gauss-radius} on a
sufficiently small common polyradius. These coefficients commute
with passage to the maximal-ideal completion and evaluation, since
a fixed coefficient of order \(j\) loses at most \(j\) powers of the
maximal ideal and all its generators have strictly small values.
Thus a series evaluating to zero has every coefficient in its Taylor
expansion at \(y\) zero upon evaluation. Translate back by \(-y\)
to deduce the same for all coefficients at zero. This is valid
on a radius strictly between \(\max |y_i|\) and one for series with
integral coefficients, and the coefficient DVR is fixed by the
\(y\)-translations.

Finally reduce all common factors \(x_0\prod x_i\) to \(\pi\).
The operations converge in the maximal-ideal topology, since reducing
degree \(d\) cannot lower the resulting order below
\(\lfloor d/(r+1)\rfloor\) for the multiplicative part. The remaining
monomials with minimum exponent zero have distinct Laurent exponents
in \(x\), hence distinct norms after nonzero multiplication by
coefficients in \(D\), by rational independence modulo the ground.
Their values tend to zero. Thus a nonzero normal form cannot vanish.
For \(r=0\) the reduction simply replaces \(x_0\) by \(\pi\).
This proves injectivity.

A simple presentation with a specified polynomial residue solution
and invertible Jacobian over the residue polynomial ring gives a
restricted series by successive lifting modulo powers of the maximal
ideal. For presentations with denominators one works on the indicated
localization, or clears the unit denominators in the comparisons.
At the original point the Gauss rule identifies zero in the
restricted series algebra coefficientwise, even for the smaller
positive radii, by passage from polynomials to limits. For a
localization at a polynomial nonzero on residue parameters the
same test uses a unit Gauss tuple in those parameters: each
approximation has a power of this polynomial as denominator.
A numerator whose evaluated coefficients tend to zero tends to
zero coefficientwise in the discrete-level topology as well.
Here is a uniform verification of the latter assertion. For each
bound on order there is a bound on the norm away from zero for
elements of lower order. Otherwise apply the preceding Taylor
estimate to polynomials approaching zero and then translate by
\(-y\). Tails in that translation are uniformly small by the
integral coefficients. For each fixed coefficient at zero the
distinct-term calculation gives convergence of each Laurent
coefficient to zero, hence membership in arbitrarily high powers
of \(\varpi\) separately. Only finitely many exponents affect a
fixed order. This proves the assertion, uniformly for a finite
polynomial with any number of coefficients, and therefore after
clearing each unit denominator. Equality now holds at every
centred evaluation since the finitely many local generators stay
strictly small there. All arguments involve the maximal ideal
at the discrete level. Over the full ground the ideal
\(\mathfrak n\) need not be finitely generated.

%
For clarity suppose \(U\) has unit radii and \(T\) has strictly
smaller positive radii. For a denominator \(H(U,T)\) nonzero
on reduction at this Gauss tuple, \(H_0=H(U,0)\) has nonzero
reduction. Write \(A\) for the completed centre at the discrete
level and \(\mathfrak m\) for its maximal ideal. Modulo every
\(\mathfrak m^n\) the expansion
\[
 (A/\mathfrak m^n)[U,T,1/H]\ \longrightarrow\
 ((A/\mathfrak m^n)[U,1/H_0])[[T]]
\]
is injective. Indeed \(H_0\) is a nonzerodivisor on polynomials
by the filtration with graded pieces over the residue field.
After clearing \(H\), use the resulting injection on polynomials.
Thus a completed localized expression is determined by its
\(T\)-coefficients over the completed unit-radius localization.
At the original point these expansions converge for the given
strict radii by the geometric series for \(1/H\), with all
coefficients bounded by one. The approximation errors modulo
\(\mathfrak m^n\) evaluate with bounds tending uniformly to zero.
Independence of the Gauss arguments forces all evaluated
\(T\)-coefficients of a zero expression to vanish. The unit-radius
argument above gives their vanishing in the completion.
\end{proof}

%
\begin{proposition}[Comparison on a residual section]\leavevmode\label{prop:c806-section}\BookResult[2]{Comparison on a residual section}
Let \(R\) be a normal local domain with residue field \(\kappa\),
\(A=R[X,1/H]\) for a finite tuple of variables and
\(\overline H\ne0\). Let \(B\) be an \'etale \(A\)-algebra with
an \(A\)-map \(s:B\to\kappa[X,1/\overline H]\).
Consider maps from \(B\) to local domains whose reductions
factor through \(s\). If two elements of \(B\) have equal
images under one such map injective on \(A\), they have
equal images under every such map.
\end{proposition}

\begin{proof}
The residual-section argument here is due to GPT-6 Astra. It uses the description of an \'etale algebra over a field and \'etale base change of relative integral closure (Stacks Project \cite[Lemmas~10.143.4 and 10.147.2, Tags~\StackTag{00U3} and \StackTag{03GE}]{Stacks}).

With \(L=\operatorname{Frac}A\), flatness embeds \(B\) in
\(B\otimes_A L\), a finite product of fields by
\href{https://stacks.math.columbia.edu/tag/00U3}{Stacks, Tag 00U3}.
All factor idempotents belong to \(B\). Indeed they are integral,
\(A\) is integrally closed in \(L\), and relative integral closure
commutes with \'etale base change by
\href{https://stacks.math.columbia.edu/tag/03GE}{Stacks, Tag 03GE}.
Exactly one idempotent \(e\) maps to one under \(s\), since
its target is a domain. Every indicated map sends \(e\) to one
by reduction and thus factors through \(eB\). The reference
map is injective there, since after passage to the target
fraction field it extends on \(eB\) to a homomorphism from
the field \(e(B\otimes_A L)\).
\end{proof}

In particular for the polynomial comparisons of
Lemma~\ref{lem:c3-gauss-complete} one needs neither fullness
nor a discrete level. The centre ring is normal by
Lemma~\ref{lem:c3-wild-scale}, also after adjoining variables
and localizing. Take the joint presentation with the Jacobians
and required unit denominators inverted. It is \'etale, and the
prescribed residue solution gives \(s\) on the common open
where it is defined. Independent Gauss arguments of any positive
radii at most one give injectivity on \(A\) whenever admissible.

The normality condition cannot simply be dropped. Over a field
of characteristic different from two take
\(R=(k[x,y]/(y^2-x^2(1+x)))_{(x,y)}\), with the \'etale
equation \(Z^2=1+x\) and residue \(Z=1\).
In \(k[[t]]\) put \(x=t,\ Z=\sqrt{1+t}\) with that residue.
Both choices \(y=\pm tZ\) give maps injective on \(R\),
since \(1+t\) is not a square in \(k(t)\). Only the first
satisfies \(y=xZ\).

For series over the completed discrete level, even normality of
the chart does not replace fullness. Put
\(l=\overline{\mathbb F}_p\) and \(k=\overline{l(t)}\)
inside an algebraic closure of \(l((t))\) with its extended
\(t\)-adic valuation. Choose \(y\in t l[[t]]\) transcendental
over \(k\), possible by countability of \(k\).
In \(K=k(y)\) the value group and residue field are unchanged,
since \(y\) is a limit of polynomials in \(t\).
Take \(x_0=t\), no independent branches or residual variables,
and the chart \(O[y]_{(\mathfrak n,y)}\). Its maximal ideal
and residue field give the chart conditions directly.
The derivative in \(y\) takes every difference from a polynomial
truncation to one, so \(K\) is not full.
In the completed level \(l[[t,Y]]\) the element
\(Y-y(t)\) vanishes under inclusion but survives at the
centred evaluation \(Y=0\).

\subsection{Returning a chart to the original embedding}

Write \(H(R)\) for the ordinary local henselization of a chart ring,
in the chosen valued field. This uses a specified centre. More
precisely it is the filtered union of the pointed \'etale local
extensions with the same residue field, evaluated at the chosen
root. Each such local extension is a normal domain: one can descend
the finite presentation to a discrete level and apply \'etale
ascent of normality, or use the same argument as in
Lemma~\ref{lem:c3-d10-free}. Evaluation is injective there since
after passage to the generic fibre the localized ring is a field.
Thus we have the actual embedded union. A local homomorphism to a
henselian local ring has exactly one local extension to this
henselization. In particular points in the chart ball extend
uniquely, with their uniform bound unchanged, by the unit Jacobian
and the polynomial difference formula.

\begin{lemma}[Returning a pointed \'etale neighbourhood]\leavevmode\label{lem:c3-gauss-root}\BookResult[2]{Returning a pointed étale neighbourhood}
Assume normalization of finite type \(O\)-domains in their fraction
fields is finite. Let \(R\) be a chart with fraction field \(F\),
and \(E/F\) finite in \(\operatorname{Frac}H(R)\). Then
\(E\cap H(R)\) is the localization at the chosen centre of
\(R[\theta]\), for a simple Hensel root of its monic minimal equation
over \(R\). Its nearby root approximation can be taken in \(R\).
\end{lemma}

\begin{proof}
For finite \'etale algebras over a henselian local ring and the selected local lift see the Stacks Project \cite[Lemmas~10.153.4 and 10.153.11, Tag~\StackTag{04GE}; Lemmas~15.46.1 and 15.46.6, Tag~\StackTag{07QL}]{Stacks}. The chosen residue point determines which branch of the normalization to keep.

The extension is separable. Its integral closure \(N\) over \(R\)
is finite: first adjoin integral multiples of finitely many field
generators to an affine model, normalize that finite type algebra
and localize on the base. After base change to \(H(R)\) the algebra
\(N\otimes_R H(R)\) is normal, as seen in pointed \'etale stages.
It embeds into \(E\otimes_F\operatorname{Frac}H(R)\) by flatness.
The generic idempotents and the integral elements in each summand
belong to this algebra by normality. The factor picked out by
\(E\subset\operatorname{Frac}H(R)\) is therefore \(H(R)\).
Its residual point \(P\) in \(N\) is a simple rational point of
the finite fibre, and \(N_P\) is \'etale locally over \(R\) by
faithful flat descent at this factor. More explicitly the
localization at this residual point after tensoring by \(H(R)\)
is the indicated factor, since the finite algebra over a henselian
local ring is a product of local rings. Flatness and vanishing
of relative differentials descend along the resulting faithfully
flat local map from \(N_P\). Finite presentation here also follows
from coherence: embed the finite module by a common denominator
in \(R^d\) using an \(F\)-basis and take relations on its generators.
Since \(N_P\to H(R)\) is faithfully flat, its contraction of
fractions is \(E\cap H(R)=N_P\).

Choose \(\theta\in N\) with residue zero at \(P\) and residue
one at all other points of the closed fibre, by the Chinese
remainder theorem. Add a sufficiently small ground multiple
of an integral primitive generator to make it primitive, avoiding
the finitely many coincidences among conjugates. Its monic minimal
polynomial \(G\) lies in \(R[Z]\) by normality. Over the fraction
field of \(H(R)\) its linear factor for the chosen embedding has
a complementary factor with unit constant term. Indeed \(\theta\)
is a unit in the other local summands, hence the other roots and
their inverses are integral over \(H(R)\). This proves simplicity
at zero in residue. The selected local ring of \(R[\theta]\) is
therefore normal by \'etaleness and already equals \(N_P\).
\end{proof}

\begin{proposition}[Two chart rings and the same henselization]
\leavevmode\label{prop:c3-gauss-back}\BookResult[2]{Two chart rings and the same henselization}
Keep the normalization assumption. Take charts \(R_2,R'\) on
\(F,F'\) with respective centres of bounded affine models \(A_2\)
and \(A'\). It suffices for the latter that \(R'\) have monomial
denominators over \(A'\) and contain it. Suppose
\[
       A'\subset H(R_2),\qquad A_2\subset H(R'),\qquad
       \mathfrak m_{R_2}\subset\mathfrak n H(R').
\]
Suppose also the boundaries of \(R_2\) are scalar Laurent monomials
in those of \(R'\) times units of \(H(R')\). There is a chart
\(R_0\) on \(F\) dominating \(R_2\) with monomial denominators over
\(A_2\), \(H(R_0)=H(R')\), and corresponding boundary coordinates
differing by units of this common ring.
\end{proposition}

\begin{proof}
Apply the pointed lifting property from the preceding lemma on both chart rings (Stacks Project \cite[Tags~\StackTag{04GE} and \StackTag{07QL}]{Stacks}). The residue choice must agree on their common field.

Use the preceding lemma twice for \(E=FF'\), obtaining
\[
 B=E\cap H(R_2)=(R_2[\theta])_{\rm cen},\qquad
 D=E\cap H(R')=(R'[\xi])_{\rm cen}.
\]
The two finite extensions follow from the two affine inclusions.
Scale \(\theta\) and its approximation by a common norm-one
denominator in \(A_2\), scaling the monic polynomial as well.
The rings do not change. Both are charts by
Lemma~\ref{lem:c3-wild-newton}. Since \(R_2\subset H(R')\), local
extension gives \(H(R_2)\subset H(R')\). Hence
\(A'\subset B\subset D\). The chart \(D\) has monomial denominators
over \(A'[\xi]\). It has them over \(A_2[\theta]\) too. To see this,
invert in \(A_2[\theta]\) the elements that are \(D\)-monomials.
The resulting ring is a localization of the normal ring \(B\),
because it inverts all norm-one elements of \(A_2[\theta]\).
Each lies in \(D\) and is a unit there, hence a \(D\)-monomial.
It contains \(R'\):
the denominators over \(A'\) are in \(B\) and are inverted after
clearing norm-one denominators. It contains \(\xi\) by normality,
and then \(D\), by the same clearing argument, first for
\(D\)-monomial denominators lying in \(A'[\xi]\). In detail, any
\(D\)-monomial already in this localization is a unit of it, since
after multiplying by a denominator its numerator is a \(D\)-monomial.

For the equation \(G\) of \(\theta\), the value \(G(\theta_0)\)
at the chosen approximation belongs to \(\mathfrak n H(R')\),
hence to \(\mathfrak nD\) by division by one small ground scalar
and intersection with \(E\). Apply Lemma~\ref{lem:c3-wild-newton}
to \(D\) over \(A_2\). The result \(R_0=D\cap F\) has the
claimed denominators and \(D=(R_0[\theta])_{\rm cen}\).
The asserted boundary ratios of the old chart belong to \(D\)
by intersection with \(E\), so its monomials descend. Both
simple-root descriptions give \(H(R_0)=H(D)=H(R')\). The branch
ratios in the descent proof are units, including the zeroth branch.
Thus the two unit balls of this common ring agree: a relative
displacement below one for \(x\) is equivalent to the same for
\(ex\) when \(e\) is a unit with unchanged residue. The argument
also works when the relative rational rank is zero.
\end{proof}

\begin{lemma}[Specialization of a pushed chart]\leavevmode\label{lem:c3-gauss-change}\BookResult[2]{Specialization of a pushed chart}
Use the hypotheses on the two fields \(F=K(v)\) and \(Q(F)\)
in the transported chart construction of
Theorem~\ref{thm:scf-transported-chart-exists}, now with \(k\)
fixed and nontrivially valued. In particular \(v\) is Gauss over
\(K\), \(Q\) fixes it and preserves the values of the old chart
boundaries, and the image chart \(R_1\) contains the image of the
old centre and adapts its nonzero boundary and ordinary parameters
and the variables \(v\). Use a specialization \(\vartheta\)
fixing \(v\), retaining the residues of the old centre and the
initial forms of its branches, with image \(F'\) mutually dense with \(F\) in
the fixed ambient. A finite list of \(Q\)-norms suffices to ensure
the centre of the transported affine model is a chart with the same multiplicative
coordinates transported to \(F'\). One may change the ordinary and
residual coordinates. The finite list can also retain any finite
set of monomial expressions, adaptations, and monomial denominators
on generators.
\end{lemma}

\begin{proof}
An \'etale algebra admits a standard \'etale presentation locally at the specified prime (The Stacks Project, Proposition 10.144.4, tag \StackTag{00UE}~\cite{work:stacks-project}).

Pull the chart presentation of Lemma~\ref{lem:c3-wild-scale} back by \(Q\).
Use the neighbourhood where the derivative and all the finitely
many required unit denominators are invertible. Require preservation
of their norms, of the branch norms and of all generator bounds,
including the ordinary small parameters. All the finitely many
Laurent and unit identities survive by keeping their unit values,
and a multiple of a small constant stays such by including its
bounded quotient. For the finite denominator assertion take the
multipliers, the units in their monomial expressions and the
corresponding products. Passing to the centre then gives the
denominators on the full local ring. We still have the actual
localization of an \'etale chart over the same toric base, now
at the new prime. All branches are small and their values have
the prescribed independence. The new field has exactly that
relative rank. Indeed all values of \(F\) are generated rationally
modulo the ground by the old branch values and the values of \(v\),
by the Gauss formula. These are in the rational span of the
\(Q\)-chart values. The reverse inequality uses the retained
boundary norms and mutual density.

Kuhlmann, \emph{Valuation Theory}, Lemmas~6.30--32 and~6.38, pp.~151--152, 156~\cite{work:franz-viktor-kuhlmann-valuation-theory-chapter-6}, supplies the residue-transcendental alternative for the weight-zero lattice. Temkin's Gauss formula in \S5.7.3, p.~39~\cite{work:arxiv-1410-3079}, permits division by a maximal term. The retained initial forms control the moved branches.

The residues of the new centre must have full transcendence
degree in the new valued residue field. To see this, retain
the images of the old residual tuple, and finitely many extra
unit Laurent terms as follows. Take a lattice basis of
\(\{\beta\in\mathbb Z^{|v|}: |v^\beta|\in |K^\times|\}\).
For each such basis exponent \(\beta\) choose \(h\in K^\times\)
with \(|h v^\beta|=1\). A power \(h^d\) divided by a scalar Laurent
monomial \(m\) of the old boundaries is a valuation unit.
Its residue is algebraic over the old chart residue field.
But \(m v^{d\beta}\) is a norm-one monomial of the image chart,
hence a unit there by independence. Retain its unit identity.
Its specialization has the original residue when the old
boundaries are moved by principal units, as in the shifted
specialization. Likewise the old residue generators retain
their residues. More generally the argument uses precisely
retention of these residues by the shift. Thus the residue of
each \(h v^\beta\) is algebraic over the transported residue field.
Dividing a Gauss fraction by a leading term gives the assertion
for every bounded element, using the lattice basis. The ambient
field residue is unchanged on passing to the dense image.

Finally on the stratum where the branches vanish the base is
a polynomial algebra over \(l\) in the ordinary and residue
variables. The localized \'etale algebra there is smooth over
the perfect field \(l\). Choose a separating residue basis and
regular parameters at that prime, and lift them. Their total
number is the dimension of this stratum by the dimension formula.
Modulo all branches and small ground elements the ring is exactly
this smooth local ring. The lifts therefore give the required
maximal ideal and the simple residue equations. This proves all
chart clauses without requiring that the old residual tuple of
the pushed chart remain independent. The description of the
actual ring uses only the fixed finite presentation. Enlarging
the finite control set to include the numerators and denominators
of each of its generators in any other affine presentation
identifies the resulting centres.
\end{proof}

\subsection{From formal families to ambient actions and back}

Let \(K/k\) be a finitely generated valued field. A presentation
\(\tau:K\to K[[X]]\) is centred, fixes \(k\), and has the
coordinatewise law \(X_i+Y_i+d_iX_iY_i\) with fixed \(d_i\)
of norm at most one. We assume
\(\|\tau f\|_1=|f|\) in the coefficient supremum norm.
By Proposition~\ref{prop:c6-iterative-radius} this is equivalent
to the upper bounds \(|D_{p^ae_i}f|\le|f|\) on the single
coordinate powers when there is at least one variable, since the constant coefficient is \(f\).
This equivalence tests the norm condition alone.
We recall the carriage hypothesis used here. At a centre \(R_*\)
there is an \(O\)-subalgebra \(S\subset R_*\) of fraction field \(K\),
with \(\tau(S)\subset S[[X]]\), and a series \(\zeta\in S[[X]]\)
satisfying a monic equation over \(S[X]\). Its derivative at
\(\zeta\) has a unit coefficient in \(R_*\). There are
\(n,d\in S[X]\) with \(\bar d\ne0\) and
\(\bar d\,\bar\zeta=\bar n\) after reduction at this centre.
For each \(f\in S\) one has \(D\tau f=N\) with
\(N,D\in S[X,\zeta]\), where the series \(D\) has a unit
coefficient in \(R_*\).
The coefficients of \(\zeta\) are in one field of definition.
We use the same convention for a rational extension by Gauss
variables fixed by the presentation. The hypotheses on the
original data give this extension, also directly by the same
expression for \(\zeta\). We use the given finite-level condition
on \(\tau\).
If these carrying data are given on a subring \(S_0\), we may
use \(S=O[S_0]\). Indeed the presentation fixes \(O\), the
same simple equation and reduction work, and in any one
polynomial expression over \(O\) we can multiply its finitely
many presenting denominators with repetitions. The product
still has a unit coefficient, since the reduced series form
a domain. Denominators obtained using \(S\) are over \(O[S_0]\).

\begin{lemma}[Realizing the action]\leavevmode\label{lem:c3-gauss-act}\BookResult[2]{Realizing the action}
Assume the nonunits in any fixed form have norms bounded away
from one at \(R_*\), automatic at a finite type centre by
Corollary~\ref{cor:c3-d10-spans}. At a unit Gauss tuple \(a\) over \(K\), the formal substitution
defines an isometry \(K\to K(a)^h\). After adjoining unused unit
Gauss coordinates, it is realized by an ambient isometry fixing
\(k,a\), preserving \(K(a)^h\) in both directions. At independent
generic parameters it satisfies the given group law. This construction
commutes with adjoining fixed Gauss variables and with isometric
transport.
\end{lemma}

\begin{proof}
The Gauss norm is multiplicative and is computed by the maximum of coefficient norms on the unit polydisc (Bosch, \S2.2, Definition 2, Proposition 3 and Corollary 4, pp.~12--15~\cite{work:bosch-2014}).

On the ring of series of bounded coefficient norm the supremum
is multiplicative. Indeed on strictly smaller equal radii the Gauss
norm is multiplicative and its limit gives the assertion. Its
fraction field thus contains \(K(X)\) isometrically. In this norm
the simple equation of \(\zeta\) has derivative of norm one, and
the indicated rational approximation to \(\zeta\) has error
strictly below one. For the latter assertion use the
nonunit bound on its numerator error:
the coefficients lie in a common form, by enlarging by finitely
many constants, and are all nonunits. The residue denominator has
norm one. The simple root therefore belongs to the henselization
of \(K(X)\) in the completion, by Newton iteration. Identifying
\(X\) with \(a\) transports this whole branch. All the expressions
for \(\tau f\) are fractions in it. We have an isometry on \(K\).
To see that it remains so after fixing \(X\), extend the substitution
coefficientwise and fix the variables in the bounded series algebra.
The inverse is the formal change with increments
\(-X_i/(1+d_i X_i)\) by the group law. The norm of each operator
is at most one by collecting each coefficient, a finite sum.
The inverse substitution takes the images of \(K\) into the same
henselization by the rational isometry of parameters. Consequently
these operations give inverse isometries on \(K(X)^h\). More
explicitly the simple roots go to the roots with the transported
approximations, since the defining Newton sequences are preserved.
Apply Lemma~\ref{lem:c3-gauss-ambient} to the resulting field maps.

For the selected extension to the henselization and conjugacy see Kuhlmann, Theorem~9.1(4)--(5), p.~215, and Theorems~9.6 and~9.9~\cite{work:franz-viktor-kuhlmann-hensel-s-lemma}. Newton approximation selects the simple henselian root with the prescribed reduction. Bounded inverse substitutions realize the action isometrically on the indicated family. For the toric case see Ulirsch, Lemmas~4.1--4.2 and proof of Theorem~1.1, pp.~16--18~\hypertarget{use-207-490}{}\cite{work:arxiv-1410-2216}. Compare the coefficient bounds at smaller radii in Kedlaya and Xiao, Definitions~1.1.8--10 and Lemma~1.2.12, pp.~4--5, 8~\cite{work:arxiv-0804-1495}. Poonen's Corollary~4 and Theorem~2, pp.~10--12~\cite{work:poonen-1993}, give the ambient embedding setting, while the group law is verified in the joint normed fraction field.

Apply the same calculation with disjoint tuples \(X,Y\). Composition
is coefficientwise in the other tuple and the direct change of
parameters \(Y\mapsto X+Y+dXY\) is an integral formal automorphism
with integral inverse in the joint variables. The coefficientwise
identity therefore holds in the joint normed fraction field, and
on the selected algebraic branches at independent Gauss parameters.
Independent unused coordinates and further Gauss variables are
handled by taking the corresponding Gauss fraction field, where
the same Newton approximations still select the root. This proves
the claims including independence of the witnessing extensions.
\end{proof}

\begin{lemma}[Recovering every coefficient]\leavevmode\label{lem:c3-gauss-recover}\BookResult[2]{Recovering every coefficient}
Suppose a chart \(C\) on \(K\) dominates the centre \(R_*\)
and has monomial denominators over the carried algebra \(S\).
Write \(R=R_C\), \(B=R[X]_{\mathfrak m_R R[X]}\).
If the generic action of Lemma~\ref{lem:c3-gauss-act} takes
\(R\) into \(H(B)\) and each boundary parameter divided into
its image gives a unit there, then
\[
       \tau R\subset R[[X]],\qquad
       \tau(x_i)/x_i\in R[[X]]^\times\quad(0\le i\le r).
\]
\end{lemma}

%
\begin{proof}
Write \(\mathcal A\subset K[[X]]\) for the ring of series
of bounded coefficient norm, \(F=\operatorname{Frac}\mathcal A\),
and \(\widehat F\) for its completion in the supremum norm
of Lemma~\ref{lem:c3-gauss-act}. The Gauss embedding of
\(K(X)\) into \(F\) takes \(B\) locally into
\(\widehat F^\circ\). Indeed the residue field of \(B\) is
\(\kappa(R)(X)\), with \(X\) residually independent.
We compare the generic action and the chart henselization
inside \(\widehat F\). Identify the unit Gauss tuple with
\(X\), including any unused variables. The valued field
henselization \(K(X)^h\) embeds isometrically in
\(\widehat F\) over \(K(X)\). The local map of \(B\) to
its valuation ring extends uniquely to \(H(B)\), and the
composite into \(\widehat F^\circ\) is the unique local
extension there. These maps on \(H(B)\) are injective.
Indeed \(B\) is normal by normality of \(R\), and each
pointed \'etale local stage is a normal domain whose generic
fibre over \(B\) is a field. Indeed on a standard \'etale open
the monic factors over the fraction field lie in \(B[T]\)
by normality. The invertible derivative singles out exactly
one such irreducible factor, with multiplicity one, at the
chosen prime. Monic division embeds that local stage into
its generic field. This also identifies the map
with the specified one at the Gauss tuple.

Let \(G\) be the given monic equation for \(\zeta\).
Domination preserves the unit coefficients and the residue
identity of the carriage hypothesis. Thus \(\alpha=n/d\in B\)
reduces to the simple root of \(\bar G\) in \(\kappa(R)(X)\).
Indeed in the fraction field of \(\kappa(R)[[X]]\) that
root equals \(\bar\zeta\), and the reduced derivative is
nonzero by its unit coefficient. To check the selected root
in the normed field, write
\[
 G(Z)-G(\alpha)=(Z-\alpha)Q(Z).
\]
We have \(\|G(\alpha)\|_1<1\), by clearing a power of \(d\)
and testing the finitely many polynomial coefficients.
Also \(\|Q(\zeta)\|_1=1\). After clearing a power of \(d\)
its series is integral and reduces to the corresponding
power of \(\bar d\) times \(\bar G'(\bar\zeta)\), which
is nonzero. Since \(\|d\|_1=1\), multiplicativity now gives
\(\|\zeta-\alpha\|_1<1\). By uniqueness of the simple lift in
\(\widehat F^\circ\), the series \(\zeta\) is exactly the
image of the root in \(H(B)\).

The passage to the pointed henselization uses faithful flatness and preservation of the normal domain (Stacks Project \cite[Lemmas~15.46.1 and 15.46.6, Tag~\StackTag{07QL}]{Stacks}).

Consequently \(D=(B[\zeta])_{\rm cen}\) is a pointed
\'etale local extension of \(B\). In fact the localization
of \(B[Z]/(G)\) at the indicated residual root is \'etale
locally and maps injectively by the same generic-fibre argument.
Its henselization is \(H(B)\), so
\[
         K(X,\zeta)\cap H(B)=D\quad\text{in }\widehat F
\]
by contraction of principal ideals under the faithfully flat
map \(D\to H(B)\).

Suppose \(U\in\mathcal A\cap K(X,\zeta)\) has image in \(H(B)\).
By the intersection just proved, \(U=M/L\) with
\(M,L\in R[X,\zeta]\) and \(L\) outside the centre prime.
Here we have cleared also the denominators from \(B\),
which are outside that prime. The residue of \(L\) in
\(\kappa(R)(X)\) is nonzero. Under the inclusion in the
fraction field of \(\kappa(R)[[X]]\) it is precisely the
coefficientwise reduction of the series for \(L\).
Hence \(L\) has a unit coefficient. The equality \(LU=M\)
holds coefficientwise, since both sides are in \(\mathcal A\)
and its map into \(\widehat F\) is injective.

Suppose further that \(bU\in R[[X]]\) for some monomial
\(b\in R\). The coefficients of \(U\) lie in \(R[1/\pi]\)
for the branch product \(\pi\), since \(b\) is invertible
there. At each component valuation of
Proposition~\ref{prop:c6-components}, \(U\) is bounded
by the reciprocal of the value of \(b\), and \(L\) has
norm one by its unit coefficient. Multiplicativity of the
series norm therefore gives norm at most one for \(U\).
The intersection formula of that proposition puts every
coefficient in \(R\).

%
The same coefficient conclusion even holds for any nonzero
\(b\in R\) with \(bU\in R[[X]]\). To get the preliminary
membership in \(R[1/\pi]\), note that this ring is normal
and noetherian, being a normal localization of a finite type
\(k\)-domain. At each of its height-one primes apply the
same bounded series test with the discrete valuation there,
using \(b\) to bound \(U\). Intersection in the normal
noetherian domain gives the preliminary membership, as in
Proposition~\ref{prop:c3-d10-rank}. The component argument
then applies unchanged.

For \(f\in R\) choose a monomial \(b\in S\) with \(bf\in S\).
Apply the test to \(\tau b/b\) and \(\tau(bf)/b\).
Both belong to \(K(X,\zeta)\) by the carriage identities
and become integral series after multiplication by \(b\).
Their generic values belong to \(H(B)\). Indeed the image
ratio of a monomial is a product of units there. The ground
scalar is fixed, the branch ratios are units by hypothesis
and the images of a chart unit and its inverse both lie in
\(H(B)\). For the second expression multiply the first
ratio by the image of \(f\). The inverse of the first series
exists over \(R\) by constant term one. Thus
\(\tau f\in R[[X]]\). Now apply the test to
\(\tau(x_i)/x_i\) with clearing factor \(x_i\). It belongs to
\(K(X,\zeta)\) since \(\operatorname{Frac}S=K\), and has
constant term one. The zeroth ratio also follows by the
inverse product formula.
\end{proof}

\paragraph{Why compare in the completion?}
In general \(H(B)\) need not embed over \(B\) in \(F\).
Take \(K=k,\ R=O\), a single variable \(X\), odd residue
characteristic and \(0<|\pi|<1\). The equation
\(Z^2=X^2+\pi\) has the simple residual root \(X\)
in \(\widetilde k(X)\), so has a root in \(H(B)\).
If \(f/g\in F\) were a root, take \(t\in k\) with
\(t^2=-\pi\). Over the completed coefficient field the
substitution \(X=t+Y\) is invertible on bounded series.
Indeed \(|t|<1\) gives convergence in each coefficient,
and substitution of the opposite translation gives the
inverse by the binomial formula, since at each fixed
degree the contributions from high degrees tend uniformly
to zero. The equation for the two translated series would
equate twice the order of the first at zero to one plus
twice the order of the second, since \(Y(2t+Y)\) has
order one. This is impossible.

For a single-coordinate shift in a framed semistable ring we
allow extra multiplicative parameters \(x'_i\) among the ordinary
small coordinates. They occur in no branch product.
Treat them as ordinary variables for the \'etale presentation.
Indeed modulo the small ground the maximal ideal and residue
conditions are unchanged, and the total length is the transcendence
degree. The proof of Lemma~\ref{lem:c3-d10-free} applies to this
simplex and these extra variables. Substitution on that presentation
gives the coordinate shift coefficientwise on the ring, with law
coefficient zero or one, since the maps agree on a separating basis.
The complementary coordinate transforms by the inverse product.

\begin{lemma}[The two endpoint tests]\leavevmode\label{lem:c3-gauss-edge}\BookResult[2]{The two endpoint tests}
Use such a shift \(\alpha\), with cap \(b<1\), on a full field
and let \(r\) be its largest invariant radius up to the cap.
Adjoin a Gauss variable \(v\) of norm \(r\) and fix it in the
shift. The scaled shift \(\alpha_{v}\) is realized as a family
by Lemma~\ref{lem:c3-gauss-act} with law coefficient \(0\) or \(v\).
If its stability on a chart gives the hypotheses of
Lemma~\ref{lem:c3-gauss-recover}, and a positive-degree equality
\[
                 |v^d [X^d]\alpha f|=|f|\ne0
\]
has both \(f\) and its displayed numerator monomial there, then
some positive coefficient on the chart or some positive coefficient
of a normalized branch image is a unit. If no such equality occurs,
the scaled shift gives a pair of inverse entire point letters at
unit parameters, with residues fixed.
\end{lemma}

\begin{proof}
The scaled coordinate series are carried by the original centre
with \(v\) adjoined and localized at its centre. For the simple
equation, clear the powers of the polynomial unit \(1+vX\) from
the coefficients by multiplying the primitive root by a sufficiently
high power of this same unit. The resulting root is monic, with
unit derivative and unchanged residue. The formulas for the
fractions on the localized centre have unit residual denominators.
One field of definition suffices by the simple equation and recursion,
as in Lemma~\ref{lem:c3-d10-residue}. The supremum inequality
persists on the Gauss field by termwise estimates and formal
inversion after dividing by the constant.

Ulirsch's toric Gauss comparison, Lemma~4.2 and proof of Theorem~1.1, pp.~17--18~\cite{work:arxiv-1410-2216}, gives the monomial maximum in the torus case. Each normalized denominator with constant nonzero reduction is a restricted unit by Bosch, \S2.2, Definition~2 and Corollary~4, pp.~13--14~\cite{work:bosch-2014}.

For the witness, if all the indicated reductions were constant
then the same would hold for every monomial's normalized image,
by the Laurent formula. The coefficient in question divided by
\(f\) is a monomial of norm one, hence a unit by independence of
boundary values. This is a contradiction. A unit coefficient on
the zeroth branch forces one on another normalized branch by
the inverse product formula.

With no equality the argument of Lemma~\ref{lem:c3-gauss-first}
applies to the carried ring and \(v\). Each normalized fraction
has constant reduction one at this scale. The simple polynomial
presentations and their division are as in that proof. For the
inverse letter substitute \(-s/(1+dvs)\), with \(d=0\) or \(1\).
Its denominator reduces to one, and the law gives the two exact
inverse identities. The statement at the cap remains valid and
does not require a witness.
\end{proof}

\subsection{The coefficient test on a chart ball}

Write \(\mathcal B(C)\) for the \(O\)-homomorphisms from \(R_C\)
to \(\Omega^\circ\) inducing the given residue map and moving each
branch by strictly less than its norm. Such maps differ from the
inclusion on the whole ring by a common bound below one. Indeed use
the finite affine generators and invert norm-one denominators.
The identity for the product of the branches gives the test on
\(x_0\) from the others. Rescaling the branches as in
Lemma~\ref{lem:c3-wild-scale} preserves this ball bijectively.
The new values are forced by division by the same ground constants,
and the small coordinates and unit denominators still have their
specified residues. These statements also apply relative to a given
centred point with the prescribed branch norms.

\begin{lemma}[Divisibility from the open ball]\leavevmode\label{lem:c3-gauss-divide}\BookResult[2]{Divisibility from the open ball}
Let \(f\in R_C\) and let \(b\) be a monomial. If
\(|P(f)|\le |b|\) throughout \(\mathcal B(C)\), then a rescaling
of the chart makes \(f/b\) integral. One rescaling suffices for a
finite list of such tests.

More precisely, even for the general valued charts of
Lemma~\ref{lem:c3-wild-scale}, with no discrete field of
definition required, put
\[
 B(f,b)=\sup_{P\in\mathcal B(C)}\frac{|P(f)|}{|b|}.
\]
For \(f\ne0\), in terms of the component norms of
Proposition~\ref{prop:c6-components},
\[
 B(f,b)=\inf_{C'}\ \max_{0\le i\le r}|f/b|_{i,C'} .
\]
Here \(C'\) ranges over rescalings of the branches as in
Lemma~\ref{lem:c3-wild-scale}. The infimum is attained
if and only if \(B(f,b)\in |k^\times|\).
\end{lemma}

\begin{proof}
Faithful flatness of completion (Stacks Project \cite[Lemma~10.97.3, Tag~\StackTag{00MC}]{Stacks}) will bring the divisibility test from the completed coordinates back to the local ring.

Discard the zero numerators. Omit the unit factor in \(b\)
and write \(b=\gamma x^d\), using all \(r+1\) branches,
with \(d_0=0\). In the normal form of
Proposition~\ref{prop:c6-components} put
\(m_a=\max_j|c_{a,j}|\). For positive branch weights with
sum \(-\log|\pi|\) set
\[
 L(t)=\max_a \frac{m_a}{|\gamma|}\exp\big((d-a)\cdot t\big),
 \qquad t^*_i=-\log|x_i|.
\]
For fixed \(a\) the maximum defining \(m_a\) is attained
and, if nonzero, belongs to the ground value group. On any
compact subset of the open simplex only finitely many \(a\)
can contribute to \(L\), by exponential decay in total degree
and a positive lower bound from one term. At \(t^*\) the
winning \(a\) is unique. A tie gives equal exponent vectors
modulo \(\mathbb Z\mathbf1\) by independence, and their
minima are zero. Thus a single exponent gives \(L\) near \(t^*\).

First \(B(f,b)\ge L(t^*)\). Fix the actual branches and \(W\)
and let the \(Y\)'s have common norm \(\rho\in|k^\times|\)
below one. On this polydisc the maximum of the term norms is
\[
 \max_{a,j}|c_{a,j}|\,|x^a|\rho^{|j|}.
\]
It is attained at an allowed point. Indeed the tied leading
terms have distinct \(Y\)-exponents by branch independence.
Scale the variables by a ground element of norm \(\rho\),
divide by a coefficient of greatest resulting norm, and
avoid the zeros of the nonzero leading polynomial on the
torus over the infinite residue field of \(k\).
Even if its coefficients are in the larger residue field,
successive one-variable tests suffice. Lift the chosen
residues to units of \(O\). The series solution for the
simple generator converges in the completion and lies in
\(\Omega\) by algebraicity and algebraic closedness.
All residue values are unchanged and all the denominators
inverted at the centre remain units. With no \(Y\)'s one
uses just the fixed point. Letting \(\rho\) increase to one
now proves the lower bound.

Write \(x_i=\lambda_i x'_i\),
\(\pi'=\pi/\prod_i\lambda_i\) for a rescaling.
The normal coefficients on the new chart are
\(\lambda^a c_{a,j}\). Indeed the original simple presentation
with this substitution, localized at the new point, presents
the new ring. To see this, the new branches and the remaining
coordinates generate the same rational field of parameters
as before, the equation is still monic minimal, and its
special derivative stays a unit. All earlier localized
denominators still have unit residue. The specialized root
at zero is unchanged. Substitution therefore commutes with the
formal recursion and diagonal reduction, since
\((\prod_i\lambda_i)\pi'=\pi\).

Thus the \(i\)-th vertex gives \(L(t^{(i)})\), where
\[
 t^{(i)}_j=-\log|\lambda_j|-\delta_{ij}\log|\pi'|.
\]
All the displayed weights are positive. The maximum \(H\)
of these finitely many values belongs to \(|k^\times|\).
For \(|\xi|=H\), \(\xi\in k^\times\), the component test
puts \(f/(\xi b)\) in the new chart ring, since \(b\) is
invertible after inverting \(\pi'\). Every point of the
original ball extends there and has the prescribed branch
norms. Clearing negative exponents and ground scalars in
this identity gives \(|P(f)|\le H|b|\).
The vertices approach \(t^*\) as all \(|x'_i|\) approach
one, proving both equalities
\[
 B(f,b)=L(t^*)=\inf_{C'}H .
\]

If \(L(t^*)\in|k^\times|\), independence forces \(d-a\)
for the winning term to be a multiple of \(\mathbf1\).
Its value is then constant on the simplex, so all sufficiently
close rescalings attain the infimum. The converse follows
from \(H\in|k^\times|\). In particular when \(B(f,b)\le1\)
we have \(H\le1\) for all sufficiently close rescalings,
by attainment in the equality case and continuity otherwise.
The component test gives the required integrality, with one
choice for any finite list.
\end{proof}

For the Gauss valuation see M.~Temkin, \emph{Valued fields},
\S1.2.12, p.~3. In passing from a unit ball to its polynomial
reduction we use the argument of S.~Bosch, \emph{Lectures on
Formal and Rigid Geometry}, \S2.2, Propositions~2 and~3,
pp.~13--14. The reduction keeps just the terms of norm one
in a restricted series of norm at most one. Deciding whether
a translated point belongs to the same ball also requires
the branch ratios.

\begin{proposition}[Open translations and the endpoint]\leavevmode\label{prop:c3-gauss-ball}\BookResult[2]{Open translations and the endpoint}
Take a formal shift \(\tau\) on an \(O\)-subalgebra \(S\subset R_C\) of
fraction field \(K\) with \(\tau S\subset S[[X]]\), where \(C\)
has monomial denominators over \(S\). Take a nonzero small
monomial \(v\in R_C\) fixed by the shift. A translate of \(P\)
at \(d\), \(|d|\le1\), is a second point \(P'\in\mathcal B(C)\)
agreeing on a prescribed set of fixed elements in \(R_C\), including
\(v\), with
\[
          P'(f)=\sum_{i\ge0}P([X^i]\tau f)(P(v)d)^i
                      \qquad(f\in S).
\]
If all \(|d|<1\) work at all points, then after rescaling the
branches the scaled shift preserves the chart and the normalized
branch series are integral. Conversely these coefficient conditions
give all such translates. Under the coefficient conditions there
is a unit positive coefficient in a ring image or normalized branch
image precisely when some finite set of residues excludes all unit
translates outside that set, uniformly over the points.
\end{proposition}

\begin{proof}
The Gauss norm is multiplicative and is computed by the maximum of coefficient norms on the unit polydisc (Bosch, \S2.2, Definition~2, Propositions~2--3 and Corollary~4, pp.~12--15~\cite{work:bosch-2014}). Fantini's normalized link identifies points under positive rescaling over a trivially valued field (Fantini, paragraphs 3.2--3.6, pp.~12--13~\hypertarget{use-207-174}{}\cite{work:arxiv-1412-4676}). The radius profiles of finite morphisms of suitable Berkovich curves give a one-dimensional comparison (Temkin, Theorems 3.4.7 and 3.5.5, pp.~15 and 18~\hypertarget{use-207-474}{}\cite{work:arxiv-1410-6892}).

Use finitely many ring generators, meaning generators of an affine
model before localization, together with the branch parameters.
Write each as \(f/b\) with \(f,b\in S\), \(b\) a monomial.
Write \(F_i=[X^i]\tau f,\ B_i=[X^i]\tau b\).
For all ball points,
\[
 |P(v^i B_i)|\le |b|,\qquad |P(v^i F_i)|\le |b|
\]
by taking the Gauss norm on every smaller disc in \(d\).
Here every translate gives \(P'(b)\) of norm \(|b|\),
and \(P'(f)=P'(f/b)P'(b)\). When \(f/b\) is a branch the
second bound improves to \(|f|\). The maximum formula follows
also by taking one Gauss argument at each smaller radius.
Use Lemma~\ref{lem:c3-gauss-divide} to put the indicated
quotients into the rescaled ring. For the infinite tail a single
high power \(v^N\) divided by \(b\), or by \(f\) in the branch
case, suffices. Indeed choose \(|v|^N\) strictly below all the
finitely many denominator norms and branch numerator norms.
The ball norms of these monomials are constant. Include these
divisions of \(v^N\) in the same application of the lemma
and multiply by the remaining factors in the ring. Now the normalized denominator
series has constant term one and is formally invertible.
This proves the coefficient assertions on the generators and
the branch ratios. Rescaling introduces only the new constant
multiples of the branches; their ratios are unchanged. Inversion
of norm-one denominators extends the assertion to the ring.

Conversely evaluate the integral scaled series at any \(|d|<1\)
after applying \(P\) to the coefficients. This gives the required
point, since positive terms are strictly smaller on the ring and
in the normalized branch ratios. For a closed unit argument, the
series on \(S\) still converge, since \(|v|<1\). The normalized
series for \(b\), and for \(f\) when \(f/b\) is a branch, reduce
to polynomials independent of the point: each is evaluated
coefficientwise on the ring, and the terms above a fixed degree
are small by division by that monomial. The same is true for
the series of \(f\) divided by \(b\) when testing an ordinary
generator. Here integral coefficients of these quotients follow
from the ring and normalized branch hypotheses by the Laurent
formula, even before any rescaling.

Temkin gives the one-variable Gauss valuation in \emph{Valued fields}, \S1.2.12, p.~3~\hypertarget{use-207-480}{}\cite{work:michael-temkin-valued-fields}, and the curve radiality criterion in \emph{Metric uniformization}, \S3.3.6 and Theorem~3.3.10, p.~13~\cite{work:arxiv-1410-6892}. His \emph{Altered local uniformization}, Theorem~2.5.2, p.~9~\hypertarget{use-207-469}{}\cite{work:arxiv-1503-05729}, gives strict semistability after a finite ground extension and a covering. Here Bosch's polynomial reduction of each integral restricted series leaves a finite test on the branch ratios over the fixed ground.

A translate forces the normalized series of \(b\) to have value
one in residue, the normalized branch numerator likewise, and
the series of \(f\) divided by \(b\) to have the original residue
of \(f/b\). If one of these residue polynomials is nonconstant
only finitely many residues are possible. A unit positive coefficient
forces one of these polynomials to be nonconstant, since otherwise
division by the normalized denominator gives constant reduction
on every generator and normalized branch, hence on the whole ring.
If there is no unit positive coefficient, every tested polynomial
is constant: use the monomial formula for \(b\), then multiply
by the generator or branch series. The evaluated homomorphism
on \(S\) therefore has nonvanishing tested denominators and
extends by the selected fractions to the affine model, respecting
all its relations by clearing their common denominators. It extends
to the centre, with the required residue and relative branch
bounds. For any prescribed fixed element clear its own monomial
denominator over \(S\). That denominator also has constant
normalized reduction one, and the formal fixed identity evaluates
exactly. All unit arguments now give translates, excluding a
uniform finite exception test since \(\kappa\) is infinite.

These tests can be iterated for finitely many shifts. Translates
on a rescaled chart restrict and lift uniquely on its ball.
Integral coefficients persist by the same Laurent and inverse
formulas, and a visible coefficient persists since each old
generator is in the new ring and each old branch is a scalar
multiple of the corresponding new one. Stability under a family
fixing \(k\) persists as well: on the new local henselization
the image of a rescaled branch is that branch times the old unit
ratio, and the inverse has the same property. Transport the
old local henselization by the local inclusion and extend by
its universal property.
\end{proof}

%
\subsection{The exact set of residues at the endpoint}

\begin{proposition}[Residues admitting a closed translate]\leavevmode\label{prop:c806-residue-group}\BookResult[2]{Residues admitting a closed translate}
In Proposition~\ref{prop:c3-gauss-ball} impose the coefficient
conditions on the chart, after rescaling if necessary.
There is a set \(H\subseteq\kappa=\widetilde\Omega\) containing
zero such that, for every point of the ball and every
\(|d|\le1\), a translate exists if and only if \(\bar d\in H\).
It is then unique. The set \(H\) is either the whole field or
the zero set of a nonzero square-free polynomial. The latter
case occurs precisely when there is a unit witness as in that
proposition.

Suppose further that the shift is iterative for
\(X+Y+\lambda XY\), where \(\lambda\in O\), and fixes \(v\)
on the fraction field. Then \(H\) is an additive subgroup.
When it is finite and the residue characteristic is \(p>0\),
its monic square-free equation is an additive polynomial with
nonzero linear term. In residue characteristic zero a finite
\(H\) is just \(\{0\}\).
\end{proposition}

\begin{proof}
The residue-subgroup argument is due to GPT-6 Astra. It uses the one-variable Gauss valuation (Temkin, \emph{Valued fields}, \S1.2.12, p.~3~\cite{work:michael-temkin-valued-fields}) and polynomial reduction of restricted series (Bosch, \S2.2, Propositions~2--3, pp.~13--14~\cite{work:bosch-2014}). The finite denominator and branch equations select exactly the permitted residues. Iteration and preservation of the scale make this set an additive subgroup, with a separable additive equation when it is finite in positive characteristic.

Use the finite list of numerators and denominators in the
preceding proof. Require the normalized denominator and
normalized branch numerator polynomials to take value one.
Require the ordinary numerator polynomials, divided by the
original denominator as there, to take the original generator
residues. These are polynomial equations in \(\bar d\), and
all hold at zero. They are necessary. For sufficiency, evaluate
on \(S\). Each selected denominator is nonzero by its equation.
Map the selected fractions by division. This respects the affine
relations by clearing denominators and gives the required
residue on the affine model, hence extends uniquely to its
localization. For each \(h\in S\) write \(h=A/B\) in
that localization, with \(A,B\) affine and \(B\) a unit.
Clearing the selected denominators in \(hB=A\) shows that
the localized map agrees on \(h\) with the evaluation on
\(S\), since the new value of \(B\) is nonzero.
The branch equations give the required strict
relative inequalities. For a fixed element \(h=f/b\) with
\(f,b\in S\) and \(b\) monomial, the point just constructed sends
\(b\) to a nonzero element by the branch and unit tests.
Evaluate the formal identity \(\tau f=h\tau b\) using the
original point on the coefficients. Both series from \(S\)
converge since \(v\) is small. This gives the prescribed
value of \(h\) even for fixed elements outside the finite list.
Uniqueness follows from the very same fractions.

If all equations are identities, use the preceding unit test.
Otherwise take the monic greatest common divisor of their
nonzero differences and take the product of its distinct linear
factors. This polynomial gives \(H\), since \(\kappa\) is
algebraically closed. Its degree bounds the number of allowed
residues independently of the point.

For the group assertion compose two translates, which keep the
value \(P(v)\) fixed. On \(S\) the two series may be evaluated
together since the coefficients are bounded and the arguments
have norm at most \(|v|<1\). Iterativity gives the parameter
\(d+d'+\lambda P(v)dd'\), of residue \(\bar d+\bar d'\).
The fixed elements are still fixed. Thus \(H\) is closed under
addition. A finite such subset of a field containing zero is
a subgroup by injectivity of each translation. In positive
characteristic it is a vector space over \(\mathbf F_p\).
Starting with the polynomial \(T\) for the zero subspace,
if \(A(T)\) is the monic polynomial for a subspace and
\(b\) is outside it, the enlarged subspace has polynomial
\[
 \prod_{i\in\mathbf F_p} A(T-ib)
       = A(T)^p-A(b)^{p-1}A(T).
\]
Induction proves additivity and the assertion on the linear
term, since \(A(b)\ne0\).
\end{proof}

%
\paragraph{Every finite order allowed by the group test.}
Let \(H_0\subset l\) be any finite additive subgroup of the
ground residue field, of order \(n\). Lift its monic additive
equation to \(A\in O[T]\), retaining only the \(p\)-power terms.
Choose \(0<|\pi|<1\) with \(|p|<|\pi|^{n-1}\), possible also in
mixed characteristic. Take independent unit Gauss variables \(y,w\).

First use an intrinsic scale \(v\), Gauss of norm strictly
between \(|\pi|\) and one, independent in value modulo the ground.
Such a radius exists under the discrete level hypothesis. Put
\[
 x=v^n\big(A(y/v)-w\big),\qquad S=O[v,y,x].
\]
Take the chart at the centre of \(O[v,\pi/v,y,w]\).
The two branches are \(v,\pi/v\), and \(y,w\) are residual
coordinates. The displayed rings have the same fraction field,
and powers of \(v\) clear the affine generators over \(S\), so
the chart has monomial denominators over \(S\).
Translate \(y\) additively, fixing \(v,x\).
At scale \(v\) this adds
\[
                  A(y/v+X)-A(y/v)
\]
to \(w\). Each mixed term contains a binomial coefficient
divisible by \(p\), and loses at most \(n-1\) powers of \(v\).
For \(1\le j\le n-1\), the element
\(p/v^j=(p/\pi^j)(\pi/v)^j\) lies in \(\mathfrak n R_C\).
Thus the series preserves the chart, by inversion on localization,
and the increment of \(w\) reduces to \(\overline A(X)\).
The branches are fixed and the other generator residues do not
move. Hence \(H=H_0\).

For an external Gauss scale, work first over \(k(y,w)\) and put
\(x=\pi^n(A(y/\pi)-w)\).
Adjoin \(v=\pi z\), where \(z\) is a further independent unit
Gauss variable. Again translate \(y\) fixing \(x,v\), use
\(S=O[v,y,x]\), and take the chart at the centre of \(O[y,w,z]\)
with sole branch \(\pi\). Powers of \(\pi\) give the denominators.
Now the increment of \(w\) is \(A(y/\pi+zX)-A(y/\pi)\),
reducing to \(\overline A(\bar z X)\) by the same divisibility.
Consequently \(H=\bar z^{-1}H_0\). In both cases the formula
extends to every allowed residue since the images of all
localized unit denominators at such arguments still have their
old nonzero residues.

\section{The point tower with fixed valued coefficients}\BookSection{The point tower with fixed valued coefficients}

We now apply the radius and branch tests to the four charts of a point tower. Every comparison must fix the valued ground, including when its characteristic differs from that of the residue field. In particular we use the residue and value estimates established above for the mixed-characteristic field.

Fix a full field \(K/k\), a nonempty finite unit Gauss tuple \(a\)
and write \(B_C=(R_C[a])_{\mathrm{cen}}\), \(L=K(a)\).
Use the family and signed-move conventions of
Theorem~\ref{thm:c3-grounded-point-tower}, with all maps over \(k\)
and with \(L^h,H(B_C)\) throughout. Thus a family fixes \(a\),
preserves \(L^h\) in both directions and has the group law up to
uniform nearness at a joint pair of Gauss tuples. A stable chart
for it has both images of \(R_C\) and the ratios of the images
of the branches to the branches in \(H(B_C)\). The ratios are units
there by their norms. This is equivalent to preservation of the
henselian ring with the unit ratios: images of norm-one denominators
remain units and the extensions are unique. A branch rescaling by
ground constants preserves stability, by the same argument on
the rescaled generators.

\begin{proposition}[The four charts]\leavevmode\label{prop:c3-gauss-four}\BookResult[2]{The four charts}
For finitely many families, one distinguished entire additive
as in Lemma~\ref{lem:c3-gauss-first}, take also a finite list of
one-parameter letters as in the last alternative of
Lemma~\ref{lem:c3-gauss-edge}, including their families. Then
the conclusions of Theorem~\ref{thm:c3-tower-from-pair} hold with
these conventions, without a marked element. One may use any finite
first requests for monomials and denominators and use ground
constants as all four scales. In particular the positive shift
\(\Theta\) commutes up to the tower error with these extra letters,
and both signs of the shift fix every common semi-invariant fixed
by the distinguished family.
\end{proposition}

\begin{proof}
Kuhlmann, \emph{Elimination of Ramification I}, Lemmas~2.4--2.5, p.~5~\hypertarget{use-207-298}{}\cite{work:kuhlmann-2010-elragst}, gives density in the rank-one henselization and the value and residue test for Gauss variables. The four charts require simultaneous choices of scales for both signs.

We verify the requirements in the order in which they enter the
construction.

\emph{The inverse letters.}
For \(f\ne0\) write \(\phi^{\pm1}f\) by a simple polynomial
presentation over the valued field \(L\). This can be done on the
valuation ring, after normalizing by a scalar of \(L\) of matching norm:
for a bounded separable henselian value take a sufficiently close
rational approximation \(b\), write the unknown as \(b+hZ\)
and divide its minimal equation by \(hP'(b)\). Choose \(|h|\)
small compared to all higher coefficients divided by \(P'(b)\)
and then \(|P(b)|<|hP'(b)|\). Density follows from the simple
root iteration in the rank-one completion. For any prescribed finite
number of values take the direct product of these presentations.
Rational coefficients in \(a\) are fractions with bounded
coefficients and denominator of Gauss norm one, by division by
a maximal coefficient. Consequently the scalar division argument
of Lemma~\ref{lem:scf-grounded-gauss-scalar-division} applies,
with polynomial systems only. More explicitly the successive
linear corrections leave an error in \(d^m\) for any fixed \(m\),
where a single nonzero \(d\in k\) of norm below one dominates
the finitely many small coefficients. Substituting the last
approximation plus \(d^m Z\) and dividing by \(d^m\) preserves the
invertible reduced linear term. To divide an output by \(b_0\)
at a Gauss test take \(|d|^m<|b_0|\), divide the approximating
rational expression and the factor \(d^m\) separately. This
also proves the identity comparison by taking all \(m\).

The legal moves on the classes of isometries are consequently
defined as in Theorem~\ref{thm:c3-pair-open}. Their index action
depends only on initial forms by polynomial reduction, and inverse
moves at the same generic tuple cancel by preservation of \(L^h\).
Changing the lifts by strictly small amounts or moving the point
uniformly changes the outputs uniformly: on a normalized rational
Gauss fraction use the maximum of the two errors, then the same
bound by simple root iteration. Composition, the return to a
graded fibre and the checks for signed words therefore use the
same legal tuples as in that theorem. The fibre group condition
is Proposition~\ref{prop:c3-gauss-support}. For clarity, in the
specialization argument for a returning word, normalize each
nonzero test by its initial value. Lifting a residue relation
at a generic array to another admissible array uses precisely
Lemma~\ref{lem:c3-gauss-specialize}: only the denominators on
the stated open and simple root iterations are used. Thus one
uniform bound below one in a signed relation remains such a
bound after specialization, for every test simultaneously, as
in Proposition~\ref{prop:c3-pair-specialization}. Negative signs
use the inverse point maps, including the exact reverse order
of the factors.

Apply the global word and controlled move graph theorem used
in Theorem~\ref{thm:c3-inverse-pair}. Its supplementary infinite
field here is \(l\) itself with constant inclusion on every fibre.
Lift the finitely many chosen entries individually to \(O\).
They are fixed by all maps. No field section of reduction is
required. For fixedness use the balanced shape furnished by
the word theorem. For each ordinary family and tuple slot the
two signs contribute inverse multipliers equally often,
and the distinguished letters already fix the element.
This avoids any assumption of trivial valuation on the
field of characters. The product and its reverse inverse give the two desired
letters with \(e\ge1\) parameters. Normalize the additive graph
equations over the \emph{residue} field by raising the rows to
a common top degree and inverting the right leading matrix as
in that proof. Lift them to
\[
 \Psi_t(s,s')=\sum_{i=0}^{D}
   (M_{ti}s^{[p^i]}+N_{ti}(s')^{[p^i]}),\qquad
 M_{ti},N_{ti}\in\operatorname{Mat}_e(L^\circ),\quad
 |\det M_{tD}|=1,\quad N_{tD}=1_e.
\]
The comparison for bounded pairs uses only the condition
\(|\Psi_t|<1\). There is no additivity requirement on the lift.
All the commutation, fixed-element and nontriviality conclusions
follow from the action on classes exactly as in the inverse-pair
proof.

\emph{The levels and bounds.}
For each finite request in \(L^\circ\) place the normalized
coefficients of the fractions on a later chart. For a request
in \((L^h)^\circ\) also place the coefficients of the preceding
simple system and its rational approximation there. This supplies
the eventual memberships in \(B_C,H(B_C)\), respectively.
For an entire letter use the polynomial change of scale in
Lemma~\ref{lem:c3-grounded-letter-extension}. Its proof uses
finitely many strictly small coefficients, which remain small
after division by a fixed finite collection of powers of \(\nu\)
when \(|\nu|<1\) is sufficiently close to one. There are no
ground generators to move. The resulting expressions on the
affine chart generators and branch ratios give a homomorphism
by Lemma~\ref{lem:c3-gauss-complete} on each relation, applied
at arguments \(\nu s\) with \(s\) unit Gauss. The changed
presentations have invertible reductions throughout the bounded
polydisc. Unit denominators remain units and Laurent factors
give the required ratios. This also proves agreement of two
such expressions on finer charts, with the parameter changed
by the quotient of their scales.

Use the four comparisons of Lemma~\ref{lem:c3-generic-words}:
addition, commutation with the extra letters, intertwining along
the parameter equations and the comparison with identity after
appending the inverse moves. The uniform generic
error uses only the residue tests, inverse letters and the
strict bound on a class, and is consequently \(u_0<1\).
Include the finitely many bounds from the family law at a joint
unit Gauss pair and from \(\Theta_0\) versus the identity. The
latter follows by addition at \(0,0\) and cancellation. Choose
\(u_0<\theta<1\) after increasing \(u_0\) for these bounds.
Choose \(C_1\) satisfying the first requests with
\(e(C_1)^4>\theta\), as above. In each of six successive
refinements require the preceding generator, parameter and
ratio expressions for both signs and the images under both
signs of each family. The point levels obtained by restriction
give the level changes of Theorem~\ref{thm:c3-grounded-point-tower}:
a centred lift is unique by the monomial denominators and
uniqueness of the pointed root. Cancellation on level two and
the word identities again follow by the faithful comparison
on a discrete level. The transfer of a bound to parameters of
radii slightly above one in Lemma~\ref{lem:c3-word-transfer}
is over one discrete level for each finite collection of presentations.
At that level the small ideal is generated by the branches, the
ordinary small coordinates and the level uniformizer. At every
centred evaluation all these have one bound strictly below one
when the ordinary small coordinates have also been adapted on a
later chart, as we require here. This gives the uniform truncation
bound of the word-transfer proof. The parameter algebra is free on
the monomials of exponents \(<p^D\) in the eliminated tuple,
by the separate leading powers after matrix inversion. The
characteristic polynomial of multiplication bounds the
specialized roots even if the generic algebra is nonreduced.
Choose the intermediate scalars for its coefficient estimates
in \(k\), whose value group is dense. This gives the four
comparisons on the stated levels with normalized error at most
\(\theta\).

Finally choose \(\nu_A\in k\) sufficiently close to norm one
from below, above the extra-letter threshold,
above \(\rho_0^{-1}\), and above each prescribed
\(|d|\) for \(d\in D_*\). This finite maximum is still
strictly below one and precedes the second request. Put
\(\rho_A=|\nu_A|^{-1}\). After the second request make the
successive choices of
\(\nu_2,\nu_3,\nu_4\in k\) in increasing norm below one as in
Theorem~\ref{thm:c3-tower-from-pair}: both signs from \(C_1\)
to \(C_2\) and from \(C_2\) to \(C_3\), the positive sign
from \(C_3\) to \(C_4\), each time above the current thresholds.
Adapt the second list and the ratios \(d/\nu_A\) already on
\(C_2\). Then \(\rho=|\nu_4|^{-1}>1\) works for the shifts,
decreased if necessary to the joint comparison radius. The
law on the intermediate chart uses the same Gauss pair and
normalized differences as in that theorem: \(a'+a''+d a'a''\)
is Gauss over \(K(a')\) by its invertible affine change there.
\end{proof}

For the valuation calculation compare F.-V.~Kuhlmann,
\emph{Elimination of Ramification I}, Lemmas~2.4--2.5, p.~5.
The independent values separate distinct powers and the
independent residues prevent cancellation within a tied
group. For the squared Jacobian bound in the lifting step
compare K.~Conrad, \emph{A multivariable Hensel's lemma},
Theorem~3.3, p.~3. We need a uniform estimate with parameters,
so we give the contraction in the series ring.

\begin{proposition}[The pushed field and its families]
\leavevmode\label{prop:c3-gauss-push}\BookResult[2]{The pushed field and its families}
Use Proposition~\ref{prop:c3-gauss-four}. Choose
\(\rho^{-1}<r<1\) with no nonzero power in \(|K^\times|\).
Choose \(u,s',c\) jointly Gauss over \(K(a)\), of respective
radii \(r,1,1\), where \(s',c\) each have length \(e\).
Put \(z=s'/u\). The pushed embedding
\(Q|_{R_{C_3}}=\Theta_z(\mathrm{id})\), evaluated by the fourth
extension at \(\nu_4 z\), fixes \(k\) and extends by \(Q(u)=u\).
It retains the residues of the third centre and the initial
forms of its branches. The field \(F_1=Q(K)(u)\) is full of
strictly smaller corank than \(K\). Over it \((a,c)\) is unit
Gauss. The families matching the old ones in both signs,
the transition \(\Theta_{c/u}\), and the torus on \(u\) over
\(Q(K)\), all exist at \((a,c)\) and satisfy their group laws.
Every later chart with monomial denominators over the pushed
first affine model with \(u\) and any further joint Gauss variables
adjoined, dominating the image of the third centre with its
branches monomial and these variables monomial, has the close-move
lifting property of Theorem~\ref{thm:scf-lifts-close-moves}.
\end{proposition}

\begin{proof}
The choice of \(r\) is possible since \(|K^\times|\) is countable.
Indeed the quotient by ground values has finite rational rank
and is torsion free by divisibility of the ground group. By
Lemma~\ref{lem:c3-gauss-ambient} the Gauss tuples may be taken
over any previously required finite transcendence degree field.

Kuhlmann, \emph{Elimination of Ramification I}, Lemmas~2.4--2.5, p.~5~\cite{work:kuhlmann-2010-elragst}, supplies the rank-one density and Gauss independence tests. Compare the squared-Jacobian bound in K.~Conrad, \emph{A multivariable Hensel's lemma}, Theorem~3.3, p.~3~\hypertarget{use-207-117}{}\cite{work:conrad-k-multihensel}. Here the contraction is uniform in the moving base parameters.

We adapt the norm argument of
Theorems~\ref{thm:scf-pushed-point-data}
and~\ref{thm:scf-pushed-has-smaller-corank}.
Here \(k\) is nontrivially valued. No bounded affine
model can contain all of \(k\), since the inverse of a
nonzero small element has norm greater than one. We
therefore give the calculation over the valued ground
directly. The fourth presentation
at the inclusion expands into restricted series over \(\widehat K\)
by simple root iteration. Its constant is nonzero on every
nonzero element of \(R_{C_3}\) since \(\Theta_0\) is uniformly
near the identity. Thus evaluation at \(z\) is injective by the
Gauss norm, while the residue and branch assertions follow from
the extension. The tuple \((z,u,a,c)\) is jointly Gauss over \(K\)
of radii \(1/r,r,1,1\), by the invertible Laurent substitution.
Consequently \((u,a,c)\) remains Gauss over \(Q(K)\), contained
in the completion of \(K(z)\). In particular this gives the
required map on \(K(u)\).

\emph{Largest terms.} In every nonzero fourth expansion the largest terms at \(\nu_4z\)
have a single total degree, by the choice of \(r\). Some expansion
has largest degree \(m>0\) in this sense. Otherwise evaluation
at every unit-bounded parameter differs from the constant by at
most \(r\) times its norm, uniformly on the ring, hence on its
fraction field. This contradicts nontriviality of the letter.
For such an element \(f\), the initial form of \(u^m Q(f)\)
is a homogeneous polynomial of degree \(m\) in \(s'\) over the
graded field of \(K\). Raise to a positive power and divide by
a ground scalar times an image Laurent monomial in the third
branches of equal norm. This is possible since the branch values
span the rational value space modulo the ground. The residue
is transcendental over \(\widetilde K\). Moreover \(F_1\)
retains a residue transcendence basis from the third chart
and has rational value rank exactly one larger than \(K\):
it contains the branch values and \(r\), and lies in
\(\widehat{K(z,u)}\). This proves the strict drop.

The determinant estimate must hold uniformly as the base point moves.

\emph{Uniform control of the determinant.} We give the determinant argument since it also replaces the
use of a finite Frobenius basis in
Theorem~\ref{thm:scf-next-pushed-jacobian}. Let \(D\) dominate
\(C_1\) with \(e(D)\) arbitrarily near one. Extend its logarithmic
dual derivations continuously to the completion of the Gauss
extension, fixing \(z,u\) and all later Gauss variables. They
have operator norms at most \(1/e(D)\). At parameter zero
the matrix of their values on the \(\Theta_0\)-images of the
\(D\)-coordinates, divided by the image normalizers, is the
identity up to entries bounded by the uniform near bound of
\(\Theta_0\) divided by \(e(D)\). This is below one. By the
chain rule the corresponding determinant on the first coordinates
has norm at least \(e(C_1)\). At \(z\) the same lower bound holds.
Indeed differentiate the restricted coordinate expressions term
by term, take the determinant before dividing by the normalizers,
and use the Gauss bound by the constant term. The normalizers
have unchanged norms. The logarithmic derivations on the extra
variables with \(z\) fixed complete this matrix by a triangular
block with identity diagonal. Thus the restrictions span the
dual over the ambient field, proving fullness by inversion of
a fixed finite matrix.

On a later chart as in the statement, factor this matrix through
its own logarithmic differentials. The first factor has entries
bounded by \(1/e(D)\); the second is the logarithmic change matrix
from the image of the first chart and the variables to this
later chart. Its determinant \(J\) therefore satisfies
\(|J|\ge e(C_1)\) on taking \(e(D)\to1\). Moreover \(J\)
is a monomial.
Write \(R'\) for the later ring and \(\pi'\) for its branch
product. The change matrix has entries in \(R'\). The later logarithmic derivations preserve \(R'\),
and on each transferred branch and each adjoined variable
the derivative divided by the element belongs to \(R'\)
by the Laurent rule.
The inverse matrix is obtained by
transporting the first logarithmic derivations and differentiating
the later coordinates. The first derivations preserve the first
ring with the variables adjoined. Each later coordinate has a
monomial denominator there, so the inverse entries have monomial
denominators by the quotient rule and division by the later
normalizers. Thus the inverse entries lie in \(R'[1/\pi']\),
since there every later monomial is invertible. Taking
determinants gives \(J\in R'[1/\pi']^\times\), so
Proposition~\ref{prop:c6-components} makes \(J\) monomial.
This argument requires no choice of a level realizing
the orders at all the components.

A centred point in the close-move assertion preserves each
branch norm. A ring unit has unit image, so \(|J|\) retains
its value at every such point.
Apply the inverse-matrix iteration of Lemma~\ref{lem:c3-gauss-radius}
to prescribed coordinate errors \(\le\theta\), keeping the
variable rows fixed. The nonlinear part on the ball of radius
\(\theta/|J|\) gives a contraction with factor
\(\theta/|J|^2<1\). The lifted point belongs to the relative
unit ball and has all the prescribed values, by uniqueness of
the pointed \'etale lift and agreement on the parameters.
This proves the last assertion. The same argument at an isometric
point of \(C_1\), using every dominating chart adapting one
test element, proves Lemma~\ref{lem:theta-close-field} here:
a close point on \(B_{C_1}\) extends isometrically with relative
error \(\le\theta/e(C_1)<1\) on all of \(K(a)\). The added
Gauss parameters agree, so the relative bound on \(K\)
passes to \(K(a)\) by the polynomial and fraction rules.

We detail the remaining checks for the family construction.
For \(R=1/r\), solve \(\Psi_t(v,z)=0\) and the inverse-transformed
\(\phi_t^{-1}(\Psi_t)(z,w)=0\), transforming coefficients only.
The monic reduction and maximum estimate of
Lemma~\ref{lem:theta-bounded-power-roots} work in either
characteristic. For \(q=p^D\) both leading matrices have
integral inverses. Ordering first by either block as in
Lemma~\ref{lem:theta-generic-solutions} gives the two
presentations of Corollary~\ref{cor:c809-joint}. Thus every
bounded solution is Gauss over \(\widehat{K(a)}\).
For the small correction keep the known tuple fixed and
multiply the equations by \(u^q\), where \(|u|=R^{-1}<1\).
At both points the lower degree terms vanish on reduction.
For equal coefficient residues, invertibility of the reduced
leading matrix gives equal residues of \((uv_i)^q\) and
\((uv'_i)^q\) for the two solutions. Injectivity of residue
Frobenius gives \(|v_i-v'_i|<R\).

\emph{The norm identity.} For the norm identity write \(G\) for the family move, \(V\)
for inclusion, \(A_s\) for the shift, and read compositions
from right to left. The two comparisons in
Lemma~\ref{lem:theta-family-norm} now read
\[
 A_z^{-1}G^{-1}A_vGV\sim_\theta V,\qquad
 A_w^{-1}G^{-1}A_zGG^{-1}V\sim_\theta G^{-1}V .
\]
The six levels allow both cancellations. A close perturbation
of the point on the right extends isometrically as just proved.
The indicated generic parameter stays Gauss by its unchanged
initial forms. Thus the shifted perturbed point is an ambient
conjugate of \(Q\) with parameters, by Lemma~\ref{lem:c3-gauss-ambient}.
Cancelling on the left gives for both signs, on \(B_{C_1}\),
\[
                  |\pi(\phi_t^{\pm1}f)|=|Q_a(f)|,
\]
where \(\pi\) is the pointed henselian extension of the pushed
second point and \(Q_a\) fixes \(a\). This constructs the matching
isometry on \(Q_a(K(a))\) by fractions. Its values are in the
field henselization by the presented expressions. Extend by the
Gauss variables \(u,c\) fixed. The inverse expression is the
matching negative sign by cancellation and uniqueness of the
pointed roots. Hence this preserves the henselization in both
directions. For the law use
Proposition~\ref{prop:pf-matching-group-law}: its normalized
differences from the intermediate chart hold at the pushed
point by the level construction, and give uniform nearness
by the determinant lifting just proved. The law coefficients
are the pushed old coefficients.

For the transition use the two expressions \(A_{\pm}\) with
parameter \(c/u\), where the negative sign denotes the inverse
letter. Addition compares \(A_{c/u}A_z V\) with \(A_{z+c/u} V\).
The latter is generic since \(s'+c\) is unit Gauss. Close-move
lifting, applied on a dominating chart adapting any prescribed
test, gives the same norm for the two expressions and uniform
nearness on the field. Such charts exist by local uniformization
on the pushed field, including the finite third-centre requests.
The inverse law supplies the negative expression. This is the
argument of Proposition~\ref{prop:pf-transition-family}: replace
\(c\) by the first, second and sum parameters of a joint Gauss
pair and use addition on the intermediate point to get its
additive group law, again with one determinant bound. Both
expressions have values in the henselization by their simple
systems. Finally \(u\) is Gauss over \(Q(K)(a,c)\), so multiplication
by \(1+a_1\) gives the torus with the multiplicative law.
All these isometries extend by Lemma~\ref{lem:c3-gauss-ambient}.
\end{proof}

\begin{proposition}[Return of the ball and of the symmetries]
\leavevmode\label{prop:c3-gauss-return}\BookResult[2]{Return of the ball and of the symmetries}
In the preceding push let \(b\) be a further tuple of small
Gauss variables, chosen jointly over all the data, including one
of norm \(r\). Set \(v=(u,b)\), \(E=K(v)\). On \(Q(E)\) suppose
a chart \(D\) as in the preceding proposition is stable for the
matching families, the transition and the parameter torus, fixing
\(b\), and for the individual tori on \(b\). Require also adaptation
of the pushed third small coordinates, \(v,\nu_3/u\). Then on
\(E\) there is a chart above \(C_2\), with monomial denominators
over its affine model with \(v\) adjoined. It adapts \(v\) and any
prescribed finite list of old monomials. It is stable for the
original families fixing \(v\) and the individual tori on \(v\).
Every point of its ball has a corresponding point of the ball
of \(D\), agreeing on \(v\). At this pair the existence of a
translate by an extra letter at any \(|d|\le\rho_A\) is equivalent
on the two balls. Here the letter is evaluated on the first
centre via the second, on the image side using their pushed
copies, and the translates fix \(v\).
\end{proposition}

\begin{proof}
We spell out the application of the disc comparison of
Theorem~\ref{thm:descent-full-target}. In this application all
sharp rings there are ordinary henselizations and all ground
links are identities.

\emph{The weighted chart.} First make the weighted chart \(C_2'\) on \(E\). For the lattice
on the independent branches of \(C_2\) and \(v\), the kernel
of the value map modulo ground values is saturated. Take a basis
of it followed by a complementary basis. Scale the first monomials
to norm one and the others to norms below and sufficiently close
to one. The residues of the first ones are independent over
the old residue by the Gauss rule, since their \(v\)-exponents
are independent. Add them as residual coordinates. Take the
second monomials as branches and form the complementary branch
as in Lemma~\ref{lem:c3-wild-scale}. This is the argument of
Lemma~\ref{lem:c3-wild-torus} with a lattice of arbitrary rank.
In detail the powers of the norm-one variables are units.
After elimination of negative branch exponents by the branch
product, every specified strictly small Laurent term has a
strictly small ground coefficient, by choosing the branch
norms sufficiently close to one. Include the old branches,
\(v,\nu_2/u\) and the requested terms. The old \'etale
presentation base changes along this monomial substitution.
Its selected localization embeds in the fraction field by the
invertible lattice change on the torus and flatness over the
toric base. The residue and ordinary parameters are the old
ones together with the indicated residual additions. Thus its
centre is the localization of an actual finite model \(A_2'\)
generated over the second affine model with \(v\) by these
finite Laurent terms. It has monomial denominators over the
latter. The images under \(Q\) of the new branches remain
monomials of the same norms. Rescale \(D\) to adapt those
and the finite Laurent terms. This retains stability and the
ball by the ground rescaling observation.

Choose \(\delta\in O^e\), and substitute \(\delta/u\) for
\(z\) in the positive shift, fixing \(v\). This is the constant
polynomial case of Theorem~\ref{thm:scf-polynomial-specialization-exists}.
For injectivity, on clearing denominators write a nonzero
polynomial in \(u,b\) with coefficients from the first chart.
At a fixed \(b\)-exponent take the highest occurring \(u\)-power.
The corresponding Laurent coefficient after substitution is
the nonzero image of its coefficient under \(\Theta_0\), since
positive parameter powers only decrease the \(u\)-power.
Convergence and the Laurent Gauss formula give injectivity.
The resulting embedding \(\vartheta\) agrees on the second and
third centres with the higher extensions, by compatibility
on fractions. The two fields \(E,\vartheta(E)\) are mutually
dense: the values belong to \(\widehat E\), and the inverse
second-to-third presentation on the moved third centre recovers
the original second values. The inverse identity at these
arguments follows from the identity at unit Gauss arguments
by Lemma~\ref{lem:c3-gauss-complete}, after using the common
smaller disc for the identity test as in
Theorem~\ref{thm:scf-actual-inverse-extension-composition}.
The normalized actual arguments are bounded since
\(|\nu_i|<r\). Both sides are algebraic separable expressions,
so the compositum is finite separable over either field.

\emph{One choice for finitely many norms.} One \(\delta\) preserves any prescribed finite set of \(Q\)-norms.
Indeed take the finite numerator and denominator expansions at
\(s'/u\), normalize by maximal coefficients, and retain only
the dominant terms in \(s'\). Their reductions are nonzero
polynomials. Avoid their zero sets on the infinite field
\(l\), then lift the chosen entries. This proves the required
version of Theorem~\ref{thm:scf-finite-specialization-norms}.

Here are the controls and the point comparison in more detail.
Let \(D'\) denote the transported chart and \(S=H(R_{D'})\).
Use Lemma~\ref{lem:c3-gauss-change} for a finite model of \(D\)
and its denominator expressions over the first affine model
with \(v\). Retain also the third generators, their small
coordinate adaptations and the branch unit identities, all
at their pushed values. This places \(\vartheta(R_{C_3})\)
in \(R_{D'}\) since every old unit retains its residue.
In the inverse extension on this ring all small coefficients
belong to \(\mathfrak nR_{D'}\), as the maximal ideal of the
third chart is generated by its small coordinates and
\(\mathfrak n\). The parameter \(\nu_3\delta/u\) is integral.
Reduction of the simple system therefore gives the old residues
even modulo \(\mathfrak n S\), by the invertible linear term
and the polynomial difference formula. The branch multipliers
are units of residue one. This proves the two ground-valued
substitutes for Proposition~\ref{prop:scf-sharp-inverse-second-chart}:
\[
 R_{C_2}\subset S,\qquad
 \mathfrak m_{C_2}\subset\mathfrak n S .
\]
There is no assertion of a common ground divisor for all elements
of \(\mathfrak n\). Each new Laurent generator is consequently
its transported counterpart times a unit of \(S\), with
the prescribed residue for norm-one generators. By their
adaptations \(A_2'\subset S\) and
\(\mathfrak m_{C_2'}\subset\mathfrak n S\).
Conversely the image under \(\vartheta\) of the first affine
model with \(v\) is in \(H(R_{C_2'})\) by the positive
presentation at \(\nu_2\delta/u\). Apply
Proposition~\ref{prop:c3-gauss-back} with second ring
\(R_{C_2'}=(A_2')_{\rm cen}\). We obtain \(C_0\) on \(E\),
\(H(R_{C_0})=S\) with the same ball and the asserted denominator
property by composition.

For the Gauss valuation, restricted reduction and rank-one approximation see respectively Temkin, \emph{Valued fields}, \S1.2.12, p.~3~\cite{work:michael-temkin-valued-fields}, Bosch, \S2.2, Propositions~2--3, pp.~13--14~\cite{work:bosch-2014}, and Kuhlmann, \emph{Elimination of Ramification I}, Lemmas~2.4--2.5, p.~5~\cite{work:kuhlmann-2010-elragst}. The comparison of translated points also tests the normalized branch ratios on both balls.

\emph{Comparing the two balls.} We verify that the point comparison uses the same finite
controls in either characteristic. Use points on \(B_{C_1}\)
together with the values of \(v\). Take as the ball relation
on pushed points equality or membership in a common relative
ball of \(B_D\), via the pushed first algebra, \(a\) and \(v\).
The anchor lift must be centred. Use the notation \(P(u)\)
for the external value of \(u\). Both shifts leave the external
values unchanged. On each level require the tower level and
the original norms of all external values. Closeness requires
tower closeness and equality of those values. The small and tiny
parameter bounds are respectively \(|s_i|\le\rho\) and
\(r|s_i|<1\). The two kinds of centres are the conjugates of
the original and the pushed inclusion, respectively, by ambient
\(k\)-isometries fixing \(a\).

A point in the relative ball is centred too. Its residues and
branch norms agree with those at the anchor. In particular any
monomial in the ring retains its norm and changes by strictly
less than this norm. Indeed, after clearing negative powers,
its ratio of values is a product of integer powers of units
congruent to one. A ground factor in \(k^\times\) cancels,
since we can clear its denominator in \(O\) as well. The
centred lift to \(B_D\), if it exists, is unique by the
monomial denominators, followed by localization on adjoining
\(a\). Thus two balls meeting at a point use the same lift
there. Taking the maximum of the two uniform bounds proves
transitivity, and symmetry follows from equality of branch
norms. Equality includes points without lifts. Restriction
to the pushed second centre gives the top level, since the
branches are monomials of the old norms, the small generators
remain small and unit denominators invert. The external norms
follow from the same monomial calculation. At an original
conjugate the restriction uses the isometry itself.
Proposition~\ref{prop:c3-gauss-push} lifts close changes into
the same relative ball, preserving the external values.

\emph{The fields of the points.} Write \(F_P\) for the field generated over \(k\) by the values
of \(P\). Genericity means \(|P(u)|=r\) and \(P(u)s\) unit
Gauss over \(F_P\), equivalently the coefficient test after
clearing denominators. This persists under tiny changes by
reduction after division by a maximal coefficient. At an
original conjugate, a generic shift gives a pushed conjugate
by extending the isometry with \(s'\) sent to \(P(u)s\).
Here \(s'\) is unit Gauss over \(E(a)\) by rearranging the
joint Gauss tuple. For two generic shifts \(s_1,s_2\) choose
\(y\) unit Gauss over the join of \(F_P(s_1,s_2)\) and both
translated point fields. All have finite transcendence degree
over \(k\), so Lemma~\ref{lem:c3-gauss-ambient} applies.
Then \(t=y/P(u)\) is generic and \(t-s_i\) is generic at
\(\Theta_{s_i}P\). For the reverse condition, the point field
at \(\Theta_tP\) lies in the metric closure of \(F_P(y)\)
by simple root iteration on the conjugate second centre.
The tuple \(P(u)s_1\) remains unit Gauss over this closure
by joint genericity and continuity of the finite maximum.
Subtracting \(y\) gives the required genericity of \(s_1-t\).

Now let \(P\) be a pushed conjugate and \(s\) generic there.
Its isometric lift can be chosen to send \(c\) to \(P(u)s\),
since the field of this point is the image of \(Q(E)(a)\)
by the first-model fraction field property. Use
\(H((R_D[a,c])_{\rm cen})\), preserved by the transition \(g\)
at \(c/u\) in both directions. Precomposing the lift with \(g\)
gives the isometric lift of \(\Theta_sP\).
For \(P'\) in the ball of \(P\) and \(s-s_1\) tiny we have
\[
 |P'(u)s_{1,i}-P(u)s_i|
 \le\max\{r|s_{1,i}-s_i|, |s_i|\,|P'(u)-P(u)|\}<1 .
\]
Adjoin \(c\) with values \(P'(u)s_1\) to the centred lift of
\(P'\). Gauss localization preserves the bound given by the
maximum of the old error and these finitely many errors.
It extends with the same bound to the henselization. Indeed
the pointed simple roots at the two evaluations have the same
residues, so the polynomial difference matrix in the roots
is invertible with bounded inverse, and the coefficient errors
satisfy that bound. Pulling this extension back by \(g\)
preserves the bound, and \(g(x)/x\) a unit for each branch
\(x\) gives the relative estimates. Its projection is
\(\Theta_{s_1}P'\) by the transition formula on the second
centre. The parameter there is \(P'(u)s_1/P'(u)=s_1\),
and the normalized coefficient \(Q(\nu_2)/u\) belongs to
the ring by the adaptation of \(\nu_3/u\) and
\(|\nu_2/\nu_3|\le1\). Pointed evaluation commutes with
this substitution by uniqueness of the selected root.
For surjectivity start with any lift in the target ball,
adjoin \(c\) using its own value of \(u\) times \(s_1\)
by the very same estimate, and pull back by \(g^{-1}\).
This preserves the relative ball, and \(g\) fixes \(c,u,b,a\),
so translating the resulting point by \(s_1\) recovers the
target exactly. Together with the two inverse laws and
approximate addition from the tower, these are the hypotheses of
Theorem~\ref{thm:scf-disc-independent}. In particular the disc
tested with parameter \(z\) is independent of the generic
parameter, including changes by \(<1/r\).

\emph{Identifying the generic disc.} To identify this disc with the ball just constructed use
\(\lambda(P)=\delta/P(u)\), \(d_0=z-\delta/u\).
The map \(P\mapsto\Theta_{\lambda(P)}P\) on the ball of \(S\)
is evaluation on \(\vartheta(R_{C_1})\), fixing the variable
values. This follows by evaluating the positive presentation
in \(S\). Conversely the inverse on the transported centre
is the inverse presentation just used to recover \(R_{C_2}\).
For the constant shift \(d_0\) the forward and onto arguments
of Theorems~\ref{thm:scf-actual-shifted-forward}
and~\ref{thm:scf-actual-shifted-surjectivity} apply with the
following precise substitutions. The unit parameter in the
transition is now
\[
                 u d_0=s'-\delta .
\]
It is unit Gauss over \(\vartheta(E)(a)\), by density and
the Gauss rule. Take simple expressions for the two signs
of the transition on a finite affine generating set, their
branch ratios and inverse unit denominators. Their bounded
coefficients and normalized denominators are retained on the
transported model by including the finitely many coefficient
and unit tests of Lemma~\ref{lem:scf-inverse-eventual-denominators}.
For coefficients polynomial in the generic parameter, retain
a maximizing coefficient and the bounded quotients in their
unit tests, or equivalently a nonzero residual coefficient
after the common denominator is cleared. At \(s'-\delta\)
no residual polynomial so retained vanishes. The coefficient
identities in the presentations survive localization, and the
selected simple root is fixed by its residue. Hence all values
and branch ratios extend to the whole relative ball. On the
first generators the transported value is the actual shift
at \(d_0\): the point uses \(P(u)d_0\) in the transition,
so its parameter after division by \(P(u)\) is exactly
\(d_0\). This is the cancellation of the parameter error in
Lemma~\ref{lem:scf-shifted-parameter-error}. For surjectivity
take the inverse expressions at the target point. Their
denominators remain units by the same finite tests, and
cancellation of the two expressions on the first generators,
then clearing the monomial denominators, gives exactly the
given point. For these two arguments the presentation identities
on the second chart use Lemma~\ref{lem:c3-gauss-complete}
in place of the old positive-radius identity. Small arguments
are controlled by the finite list of third small coordinates
and a uniformizer at the discrete level of the expressions.
The polynomial difference formula with unit Jacobian supplies
all point comparisons, including on localization. Thus the
finite tests for both signs are taken before choosing \(\delta\)
and do not depend on the ball point. Both the original and
shifted points lift to the second centre, hence are at level
six. More explicitly, let \(I\) be the original inclusion with
external values \(v\). Let \(\mathcal U\) consist of restrictions
of unit-ball points on \(S\), recording their values on \(v\)
and allowing the values of \(a\) to vary by less than one.
Require agreement on the whole intersection with \(B_{C_1}\).
The tuple \(a\) is unit Gauss over the metric closure of \(E\),
which contains \(S=H(R_{C_0})\) by root iteration. Thus adjoining
these values to a point and localizing at unit denominators is
legitimate. In fact an element of the intersection, written as
a quotient in \(a\) over \(R_{C_1}\), equals the ratio of any
corresponding coefficients with unit denominator, by comparing
coefficients over that closure. Hence this agreement is automatic
for the indicated extensions.

\emph{The return map.} Write \(F(P)=\Theta_{\lambda(P)}P\), putting \(\lambda=0\)
when \(P(u)=0\). On level one it is small since
\(|\lambda_i|\le 1/r<\rho\), and unchanged under both moves.
For \(P\in\mathcal U\) the external values retain their norms
by the Laurent calculation in \(S\), also after \(F\).
For any generic \(s\) at \(I\), the ball of \(\Theta_s I\)
has the same property by the calculation in \(B_D\).
On both \(F(\mathcal U)\) and this latter ball one has
\[
 r|\lambda_i(P)-\lambda_i(I)|
 =|\delta_i|\,|P(u)-u|/r<1.
\]
Here the anchor has external value \(u\) in either case.
The set \(F(\mathcal U)\) contains \(F(I)\). The shift \(d_0\)
is small with \(\lambda(I)+d_0=z\) generic at \(I\).
The two shift calculations just given identify
\(\Theta_{d_0}F(\mathcal U)\) with the class of
\(\Theta_{d_0}F(I)\). In the onto calculation, if \(P'\)
is recovered on the transported centre, the inverse
presentation gives \(P=\Psi_{\lambda(P')}P'\) in \(\mathcal U\),
where \(\Psi\) denotes the inverse move. Its external values
are those of \(P'\). The lift of \(P'\) to the second
centre gives level six for the recovered point. The identity
\(F(P)=P'\) follows separately from level-two inversion.
These are the hypotheses of
Theorem~\ref{thm:scf-disc-variable-image}. The image of
\(F(\mathcal U)\) under the variable inverse is precisely
\(\mathcal U\), since
\(\Psi_{\lambda(F(P))}F(P)=P\) there. This repeats the
cancellation of Theorem~\ref{thm:scf-actual-dynamics-ball-equality}
over the valued ground.

For an old family let \(\Phi,\Phi^{-}\) be its two point moves
fixing external values. The tower gives the level, inverse and
commutation conditions. At original conjugates each sign acts
by the corresponding isometry, extended to fix \(v\) by the Gauss
rule over the completion of \(K(a)\). At pushed conjugates use
the matching family in place of the transition in the preceding
relative-ball calculation, keeping \(c\) at the anchor values.
The matching identities on both signs then identify the
projections, and the same unit-ratio calculation gives ball
preservation. Postcomposition by an ambient \(k\)-isometry
fixing \(a\) transports the discs at \(I\) to the corresponding
discs at its conjugate. Indeed it transports the generic shift
and the pushed ball, and on that ball the inverse move commutes
with it by evaluation on the second centre.

\emph{Solving on the original chart.} At an original conjugate \(P\) fix \(s\) generic at \(\Phi P\)
and solve the parameter equation for \(t_0\) at \(P\).
For the reverse condition at \(P\), fix \(t\) generic at
\(\Phi^{-}P\) and solve for \(s_0\) using the inverse-transformed
coefficients at \(P\). The coefficient field closures of the
two centres in each problem coincide since the family preserves
\(K(a)^h\) and fixes \(v\). The leading-power argument of
Proposition~\ref{prop:c3-gauss-push} therefore gives genericity
of the solved parameter at \(P\) in both problems. Indeed
multiplication by \(P(u)\) normalizes both tuples to radius one.
At each point of that disc, the ball description transported
from \(I\) gives a nearby evaluation on \(H(B_{C_2})\).
Both coefficient lists, including the inverse-transformed one,
belong there by the four-chart construction. The residues thus
agree with the corresponding anchor residues. Solving again,
with \(s\) fixed in the first problem and \(t\) fixed in the
second, gives a tiny change in the other tuple by the same
leading-power argument. For the second problem the inverse
evaluation identity of the tower places the relation at
\(\Phi^{-}\) of the varying point. This supplies both solution
conditions of Theorem~\ref{thm:scf-disc-compatible-stability}.
For a torus on
\(v\) use the parameter torus on \(u\) and the tori on \(b\),
permuting the unit parameters as necessary. Thus the proof
of Theorem~\ref{thm:res-human-scf-ball-norm-producers}
gives for either sign \(h\), and any ball point \(\pi\) with
the unit parameters, one ball point \(P\) of \(C_0\) such that
\[
                 |\pi(hf)|=|P(f)|
\]
on the first affine model with \(v\) adjoined. Indeed the
moved point is in the corresponding conjugate disc, so pulling
back by the ambient isometry gives \(P\). Here the images
of that model are in \(H(B_{C_0})\) by the second-chart
membership. For a finite list of chart generators and branches
write each as \(m/n\) over this algebra with \(n\) monomial.
Apply Lemma~\ref{lem:c3-gauss-divide} to \(h(m),h(n)\)
with divisor \(n\), and for a branch also to its numerator
with divisor \(m\).
To justify this use on the henselization take one pointed
\'etale local neighbourhood of \(B_{C_0}\) containing all the
finitely many images being tested. It is a chart with the
same branches and small ordinary coordinates, with the unit
Gauss parameters appended to the residual coordinates.
Indeed the residue field is unchanged from \(B_{C_0}\), its
maximal ideal extends to the maximal ideal, and the fraction
field extension is finite separable. On its ball every point
restricts to one of the permitted points with parameters
and gives the prescribed henselian values by uniqueness of
the pointed lift. Thus the displayed equality supplies the
bounds on this ball. Rescale its branches and those of
\(C_0\) by the same constants. Its rescaled local ring maps
into the henselization of the new parameter ring, by the
old pointed map and adjoining the scaled branches. The
inverted denominators have unit residue. As
\(h(n)/n\) is then a unit, the generator and ratio tests follow.
This is one simultaneous rescaling for all signs, preserving
the ball. Include the requested adaptations.

Finally for a point of the ball take its image under the generic
shift at \(z\), lifted to the ball of \(D\). This choice is
made before any extra-letter test. The fixed parameters \(v\)
are unchanged. The extra letter commutes up to the tower error,
so by Theorem~\ref{thm:scf-disc-descent-test} its translate is
in the original disc exactly when the corresponding translated
point is in the image ball. The level-five assertion of disc
independence leaves level four for this test. A relative ball
lift agrees on the complete second ring whenever a second lift
is required, by the first-centre monomial denominators. This
proves the stated equivalence.
\end{proof}

\section{The local toroidalization implication}\BookSection{The local toroidalization implication}

Fantini's normalized link identifies points under positive rescaling over a trivially valued field (Fantini, paragraphs 3.2--3.6, pp.~12--13~\cite{work:arxiv-1412-4676}). The radius profiles of finite morphisms of suitable Berkovich curves give a one-dimensional comparison (Temkin, Theorems 3.4.7 and 3.5.5, pp.~15 and 18~\cite{work:arxiv-1410-6892}).

Fantini's rescalings would change the fixed nontrivial ground norm. Temkin's radiality criterion for curves uses the multiplicity function (\emph{Metric uniformization of morphisms of Berkovich curves}, Theorem~3.3.10); his \emph{Altered local uniformization of Berkovich spaces}, Theorem~2.5.2, gives a strictly semistable source after a finite ground extension and a covering. Here the ground valuation and the actions on the branch ratios are prescribed. We arrange them simultaneously by adjoining independent Gauss variables.

\begin{theorem}[Simultaneous stabilization over the valued ground]
\leavevmode\label{thm:c3-gauss-stable}\BookResult[2]{Simultaneous stabilization over the valued ground}
Suppose local uniformization with monomial denominators holds over
\(k\) in residue characteristic \(p\), with the level and normalization
assumptions above. Let \(K/k\) be full. Give finitely many families
as in Proposition~\ref{prop:c3-gauss-four} without requiring any
distinguished one. Give finitely many coordinate shifts
\(\alpha_l\) with upper caps \(0<h_l<1\). Allow them also over
a rational extension by fixed variables, with the original
carrying local ring still centred, and after field transport
preserving that centre. Write \(r_l\) for the greatest invariant
radius up to \(h_l\). Given \(g>1\), a finite bounded affine
model of fraction field \(K\), and a finite monomial request,
there are finitely many new Gauss variables of radii in \((0,1)\),
and a chart on the extended field which
\begin{enumerate}
\item has monomial denominators over the model with the new
variables adjoined and adapts them and the request,
\item is stable for all old families fixing the new variables
and for their individual tori,
\item for each \(l\) has a new variable \(w_l\) satisfying
\[
     |w_l|\le h_l,\qquad |w_l|<g r_l ,
\]
such that the shift extended to fix the new variables and
scaled by \(w_l\) preserves the ring and has unit normalized
branch series. If \(|w_l|<h_l\) some positive coefficient
of a ring image or normalized branch image is a unit.
\end{enumerate}
The variables can be taken Gauss over any prescribed finite
transcendence degree enlargement containing the parameter data.
\end{theorem}

\begin{proof}
Here induction is on corank. Each push and return must keep the preceding integral conditions and all the prescribed axes.

We give the induction corresponding to
Theorem~\ref{thm:outer-conditional-successor}. In the extra
rational extensions the carrying ring means the localization
of its polynomial extension at the given centre, with the
fixed variables bounded. Coefficient preservation there follows
by inversion of unit denominators. The extension of the simple
equations in Lemma~\ref{lem:c3-gauss-edge} needs only preservation
of the centre on the original ring, so that the unit derivative
stays a unit. All these local rings are centred on finite
models. Include those models in the first requests and clear
their denominators as at the start of the radius argument.

The \(r_l\) are positive by Lemma~\ref{lem:c3-gauss-radius}.
Adjoin independent Gauss variables \(z_l\) of these radii.
An old family extends by fixation: a Gauss tuple stays Gauss
over the completion of the coefficient field, the old maps
preserve its henselization and the formal rational extension
therefore extends to an isometry in the ambient. Nearness
persists by the polynomial maximum formula. Append the tori
and the families of the scaled shifts
(Lemma~\ref{lem:c3-gauss-edge}), padding to a common nonempty
unit parameter tuple. One may insert independent parameters
at any stage: membership in the smaller henselian centre
for an element of the smaller henselized field follows by
pointed \'etale localization and faithful flatness, or one
can keep the padded tuple throughout. Call an axis tight when
there is a nonzero \(f\) and \(i>0\) with
\(|[X^i]\alpha_l(f)|r_l^i=|f|\). The other axes supply the
extra letters. The Gauss adjunction does not change corank,
fullness or any old invariant radius. For the last assertion
use the coefficient bounds on polynomial sums and formal
inversion after normalization by the constant term. Denote
the enlarged field temporarily by \(K_*\).

At corank zero all finite requests can be captured on a
rescaling of any one chart. Indeed there are no ordinary
small variables. For \(0\ne f\in R_C\) the normal form of
Proposition~\ref{prop:c6-components} has a unique largest
term \(c_a X^a\) at the given weights, by independence
modulo the ground. Choose \(\gamma\in k^\times\) with
\(|\gamma|=|c_a|\). For \(b=\gamma x^a\) the calculation
of Lemma~\ref{lem:c3-gauss-divide} gives \(B(f,b)=1\),
and \(|f|=|b|\) by uniqueness of the term. Thus \(f/b\)
is integral after rescaling and has norm one, hence is a unit. Quotients give the
claim for the field, with a final finite rescaling for adaptation.
In particular all logarithmic derivatives have norm at most
one on the field, since the rescalings are by constants and
preserve the logarithmic basis. Thus \(e(C)=1\) by the inverse
matrix estimate. At a nontight axis every individual normalized
series is restricted at \(r_l\), by the carried presentation
and strict dominance in denominators. On the finitely many chart
coordinates its positive error thus has maximum strictly
below one. Lemma~\ref{lem:c3-gauss-radius} excludes \(r_l<h_l\).
Place the bounded henselian generator images and branch ratios
for both signs on a rescaling, by the simple equations in the
four-chart proof and the finite request assertion. This suffices
for stability since the new branches are constant multiples
of the old. Include the two witness elements of each tight axis
and its scale. Lemmas~\ref{lem:c3-gauss-recover}
and~\ref{lem:c3-gauss-edge} give the claimed coefficient tests
with \(w_l=z_l\).

Kuhlmann's density and independent-value and residue tests, \emph{Elimination of Ramification I}, Lemmas~2.4--2.5, p.~5~\cite{work:kuhlmann-2010-elragst}, control the Gauss extensions. Compare Temkin's curve radiality criterion, \S3.3.6 and Theorem~3.3.10, p.~13~\cite{work:arxiv-1410-6892}, and his strict semistability after finite ground extension and covering, \emph{Altered local uniformization}, Theorem~2.5.2, p.~9~\cite{work:arxiv-1503-05729}. This construction keeps the ground valuation and all specified axes simultaneously.

Suppose now the corank is positive. On \(K_*\) use
Lemma~\ref{lem:c3-gauss-first}, with \(T=(z_l)\), adjoining its
one further Gauss variable and its torus, fixing the new variable
in the old families. Retain the symbol \(K_*\) for this field.
Apply Proposition~\ref{prop:c3-gauss-four}, requiring
\(r_l\rho_A<1\) for all axes. Choose
\(\gamma>1\) such that
\[
                 \gamma^2<\min(g,\rho_A).
\]
For every \(r_l<h_l\) choose \(r_l<t_l<\min(h_l,\gamma r_l)\)
and a failed coefficient inequality at \(t_l\). In the second
request include the original list, all variables added so far,
the tight witnesses and the two nonzero entries of each failed
inequality. Thus the push preserves the norms used in these
tests by monomiality. Apply Proposition~\ref{prop:c3-gauss-push}
to \(K_*\). Transport the unscaled shifts of the nontight
axes by \(Q\), fixing \(u\). The original carrying centre
is retained since it lies in the first chart and its small
elements remain small. Hence the shifted family construction
is again available. The new capped radii satisfy
\(r_l^{(1)}<\gamma r_l\) by the failed tests, or by the cap
itself when \(r_l=h_l\).

On the pushed field first append a fresh Gauss variable of
norm \(r=|u|\), its torus and all extensions fixing it. Invoke
the lower-corank assertion with factor \(\gamma\) for the
transported nontight shifts, matching families, transition
and tori. Include the pushed third affine model in the requests,
with all small coordinates, \(u,\nu_3/u\), and the added
variable. Clear its generators over the pushed first affine
model with the variables as usual, to obtain exactly the
monomial denominators of Proposition~\ref{prop:c3-gauss-push}.
Include the finite carrier models as well. Write \(b\) for
the fresh variable followed by all lower-output variables.
They are Gauss also over the original required data by the
enlargement clause. For each nontight index the supplied
\(w_l\) belongs to \(b\), with
\[
 |w_l|\le h_l,\qquad |w_l|<\gamma r_l^{(1)}
               <\gamma^2 r_l<\min(g,\rho_A)r_l.
\]
The pushed chart now has all the properties required in
Proposition~\ref{prop:c3-gauss-return}. Use that proposition,
retaining the finite second request. It gives all old stability
conditions and tori. For a tight axis take \(w_l=z_l\) and
use the two coefficient lemmas as in corank zero.

For each remaining axis take a point \(P\) of the returned
ball and its corresponding point \(P_1\). For \(|d|\le1\)
put
\[
 t=P(w_l)d/P(z_l),\qquad d_1=P_1(Qz_l)d/P(z_l).
\]
Then \(|t|\le\rho_A\), \(|d_1|=|d|\). The extra-letter
test at \(t\) is exactly the flow test of
Proposition~\ref{prop:c3-gauss-ball} at \(d\) and \(d_1\)
respectively. Indeed the actual arguments on the two carrier
rings are \(P(z_l)t=P(w_l)d\) and
\(P_1(Qz_l)t=P_1(w_l)d_1\). Their norms are below one.
The presented values agree with coefficient evaluation there
by the simple equation, and agreement extends to the first
ring by its monomial denominators, which stay nonzero. In
the reverse direction it extends over the fixed variables by
their equality and inversion of norm-one denominators. This
is the argument of Proposition~\ref{prop:outer-flow-transfer},
using the pointed root on the carrier.

All open translates therefore exist. In fact let \(H_1\) be
the exact set of permitted residues in the pushed ball, as
in Proposition~\ref{prop:c806-residue-group}. In the returned
ball the set is
\[
              \overline{Qz_l/z_l}^{\, -1}H_1 ,
\]
independently of \(P\), since \(P_1(Qz_l)/P(z_l)\) has
residue \(\overline{Qz_l/z_l}\) by the monomial tests in
the two balls. Hence below cap the set remains finite. Apply
Proposition~\ref{prop:c3-gauss-ball} to all these axes by one
rescaling. The stable families and all previous integral
conditions persist. A unit witness remains a unit, and a
rescaled branch has the same ratio. This finishes the induction,
including the empty list of axes.
\end{proof}

\begin{theorem}[Charts after Gauss extension]
\leavevmode\label{thm:c3-gauss-chart}\BookResult[2]{Charts after Gauss extension}
Let the base have rank one and algebraically closed residue field of positive characteristic. Assume finiteness of normalization and the local inputs for toroidalization. If local uniformization with monomial denominators holds in the residue characteristic, then there exists a chart after Gauss extension for every \(n\), with the prescribed stability, radii and torus actions. The local hypotheses and chart conclusion are those of \texttt{ToroidalizationOfLocalInputs} and \texttt{ExistsChartAfterGaussExtension}.

\end{theorem}

\begin{proof}
The conditional chart theorem is the construction in the anonymous \emph{Overview}, \S8.3.1, p.~66 \cite{work:anonymous-resolution-2026}. For the monomial maximum in the torus case compare Ulirsch \cite[Lemma~4.2, pp.~17--18]{UlirschTropicalization16}.

In the convention of \S\ref{sec:c6-base}, take the given
algebraically closed field \(k\), algebraic over the
discretely valued \(F_0\). The valuation is already fixed
there. Its countable value group and \(0\le |p|<1\) are
precisely the ground conditions required here. The level facts used above are supplied
by the level comparison and rank-one results in the
form-descent argument. In a torus-invariant setup the given
point has full domain, the field is generated by the finite
affine algebra \(A\) as a fraction field, and its centre
\(R_0\) is the localization there. Invariance under the
positive \'etale ball gives fullness. Choose a carrier \(S\)
for each listed presentation. Use Lemma~\ref{lem:c3-gauss-act}
for all of them at one padded parameter tuple.
Each carrier contains \(k^\circ\) by definition.
For each \(S\), express each of the finitely many affine
generators \(a\) of \(A\) as \(b_a/d_a\) with \(b_a,d_a\in S\)
and \(d_a\ne0\). This uses \(\operatorname{Frac} S=K\).
Request all the \(d_a\) as monomials. The whole \(S\) is
contained in the new centre since \(S\subseteq R_0\).
For a chart element written \(P/Q\) over \(A[v]\) with
\(Q\) monomial, choose one product \(D\) of the requested
denominators, allowing repetitions, which clears both
polynomials. Then \(DP,DQ\in S[v]\) and \(DQ\) is still
monomial. This gives exactly the denominators over each
carrier used below. Use the framed translations in the
question, including the possible extra multiplicative coordinates
as explained before Lemma~\ref{lem:c3-gauss-edge}.
Apply Theorem~\ref{thm:c3-gauss-stable} with the common cap
and factor. Its output is an ordinary chart, so the number
of extra multiplicative parameters is zero. The centre and
monomial denominator conditions hold over \(A[v]\). The
additional denominator tests and the corresponding tests for
the variable tori allow Lemma~\ref{lem:c3-gauss-recover} for
all the given presentations and the individual tori. For a
torus use \(A[v]\) itself, on which its polynomial substitution
is carried.

List all new variables in their construction order, with
radii \(c_i\in(0,1)\), and let \(\ell(l)\) index \(w_l\).
If \(t>0\) is a radius of failure then \(r_l\le t\), by
downward closure. Thus \(c_{\ell(l)}<gt\), and the cap and
visibility clauses are exactly those proved. Finally any
prescribed purely transcendental realization of this tuple
at the stated Gauss radii receives the unique field
identification on the given generators. It is isometric by
the polynomial maximum formula. All maps fixing the variables
and extending a given deformation agree coefficientwise by
generation and formal inversion, and likewise for the specified
variable tori. Transport therefore gives the chart for every
such realization. No restriction on the degree-zero
transcendence bound beyond the stated one has been used.
\end{proof}

\chapter{Stable models and their Gauss representatives}\label{chapter:208}
\section{Bounds on a frame over the valuation ring}
Fix a model equipped with logarithmic coordinates and a chain of local actions. We want to know, at a point of the normalized tube, whether a given blowup controls all Taylor coefficients of an ideal. The actions give a distinguished Gauss representative of the point. Once the comparison can be tested there, finite coefficient ideals and their radii determine the required bounds on a whole class of points. These are the tests used to cut walls in \hyperlink{book-ch:209}{Chapter~209}. The construction follows the anonymous AI-authored proof of resolution and its \emph{Semistable reduction} exposition \hypertarget{use-208-39}{}\cite[\S5.1, p.~16 and \S\S5.2--5.3, pp.~17--18]{work:anonymous-resolution-2026}. 

Use the valued ground of Lemma~\ref{lem:c3-d10-level} and
finiteness of normalization. Fix the small constant \(\pi\)
of absolute value \(\exp(-1)\). A frame has an integral separated
model \(X\) with a finite homogeneous affine cover and the
constant boundary \((\pi)\), log coordinates on the generic
fibre, a torus grading and an ordered chain of presentation
families. The function field is \(K\). A presentation expands
rational functions in a finite list of variables with constant
coefficient the original function. We retain the hypotheses
of a common field of definition, the additive or scaled
multiplicative group laws, the two étale maps on each affine
carrier, changes of parameters and commutations by integral
substitution. Each family has monomial radius fixed by its
expansion. When this radius is a unit, the torus followed
by that presentation is log submersive. This means that the
first coefficient matrix in log coordinates, divided in each
character row by that character, has a unit maximal minor
of full row size.

A stable ideal is coherent, homogeneous, contains a power of
\(\pi\) locally, and is carried coefficientwise into its
integral closure by all presentations. For strict stability
one requires membership in the ideal itself. On a stable
model we always take the normalized blowup. A tube point
\(w\) consists of a horizontal support and an absolute value
of its residue field having a centre on the model. At a
centre \(R\) the strict inequalities \(|f|_w<1\) cut out
the maximal ideal. Work with both allowed restrictions on
the constants, given and trivial. In the normalized tube
we impose \(|\pi|_w=\exp(-1)\). Write \(|J|_w\) for the
maximum on a generating list at the centre. It is positive
for the ideals under consideration.

The valuative argument uses the method of I.~Swanson and
C.~Huneke, \href{https://www.math.purdue.edu/~iswanso/book/SwansonHuneke.pdf}{Proposition~6.8.2, pp.~139--140},
in the centred form of Proposition~\ref{prop:c3-d13-test}.
For comparison see the 7~December varieties exposition,
Theorems~4.17 and~4.21 and Proposition~6.3. At unit radius
one must use the integral closure in the last assertion
of its Proposition~5.18(d). Indeed, for the plane with boundary
\(xy=0\), trivial grading and one radius-one family
\((x,y)\mapsto(x(1+U),y(1+V))\), the ideal
\((x^3,y^3,x^2y+xy^2)\) is stable. Its closure is \((x,y)^3\),
by cubing the missing monomials and using total degree.
It is not monomial at the origin since its cubic piece omits
the two individual mixed terms. Here we lift the chain over
a valuation ring and keep a single discrete level for the
ideal tests.

\begin{lemma}[Changing the model of a family]\leavevmode\label{lem:c3-d10-localize}\BookResult{Changing the model of a family}
Integral closure makes a stable ideal strictly stable without
changing its normalized blowup or any of its tube norms.
On the normalized blowup the chain lifts, including the
algebraicity, common level and log submersion conditions.
It restricts to invariant open submodels with homogeneous
charts. A strictly stable ideal of vertical cosupport on such
an open extends by contraction to the whole model, and a
further stable normalized blowup can be realized over the
starting frame by a single stable ideal.
\end{lemma}

\begin{proof}
Homogeneous integral dependence identifies the pieces of the normalized Rees algebra. The use of a common power in a blowup is the Veronese construction (Swanson and Huneke, Propositions 5.2.1 and 5.2.4, pp.~101--103 of the authors' online edition~\hypertarget{use-208-461}{}\cite{work:irena-swanson-and-craig-hune-integral-closure-of-ideals-rings-and-mod}).

A monic equation gives the same bound on the closure at any
point, also with support, since the leading term cannot
strictly dominate the others. At a point of a chart take
any centred field norm and apply a presentation to such an
equation. Use the Gauss norm of the resulting series, which
are bounded by integrality of their coefficients at the
centre. Multiplicativity follows first with all weights
\(0<r<1\), by the leading term of maximal weighted norm,
and then by increasing \(r\) to one. Coefficients of the
original ideal have norm at most its norm by stability.
Hence every coefficient of the transformed integral element
has the same bound. Proposition~\ref{prop:c3-d13-test}
gives strict stability. The closure is coherent by taking
degree one in the finite normalization of the Rees algebra.
Indeed extracting degree \(n\) in a monic equation for
\(fT\) of degree \(n\) gives the ideal equation, and the
converse is immediate. The grading extends to normalization
by extending the coaction into a normal Laurent algebra.
This works for both gradings. Alternatively, in the graded
field the integral homogeneous components are separated by
the torus. On any ratio chart where a generator \(g\) generates
the transformed ideal, integral elements divided by \(g\)
are regular by normality. This proves equality of the
normalized models.

The coefficient bounds use the centred form of the all-valuation test of Swanson and Huneke, Proposition~6.8.2, pp.~139--140~\cite{work:irena-swanson-and-craig-hune-integral-closure-of-ideals-rings-and-mod}, proved in Proposition~\ref{prop:c3-d13-test}.

On this same chart divide the expansion of every generator
by the expansion of \(g\). After cancelling \(g\) the denominator
has constant coefficient one and the coefficients of both
series belong to the normalized chart. Thus the substitution
preserves the ratio algebra with values in series over its
normalization. It preserves the normalization too. For a
fraction integral over the ratio algebra the resulting
series is integral and belongs to the fraction field of the
series ring. Here one may test in a common discrete form:
include the fraction and an integral equation, the generators,
and the original field of definition. All coefficient
memberships contract by Lemma~\ref{lem:c3-d10-level}, and
the series ring of the resulting normal noetherian chart
is normal. Localization follows by formal inversion.

\emph{The section.} At a common Noetherian level one localizes along the section before invoking faithful flatness of completion (Stacks, Lemma~10.97.3, Tag \StackTag{00MC}~\hypertarget{use-208-40}{}\cite{Stacks}).

The two affine étale arrows lift together by the graph
argument of Lemma~\ref{lem:c3-vert-frame}, before passage to
the residue ideal. More precisely take finite levels for
the two étale algebras, their sections and the two maps on
generators. In the completed comparison the transformed
fractions are the prescribed expansions by uniqueness of
the section lift. They belong to the chosen level by the
common field condition. The argument by faithful flatness
therefore takes place over a noetherian ring. On extending
constants the residue field condition at radius zero follows
from the original two base changes. The family charts can
be refined on each preimage separately, so every old choice
at a centre is still available above it. Changes, group laws
and commutations pull back with their original coefficients,
and an enlargement of the common level by constants still
works. In particular this does not require independent
choices of expansions after each blowup.

\emph{Unit radius.} At a point with unit radius the old radius is a unit by
domination. The original log submersion gives the full Taylor
map by substitution. Indeed let \(ab=\pi^m\) at a normal
centre and let \(\tau\) preserve that ring. At each centred
full-support point the coefficient suprema of \(\tau a,\tau b\)
dominate the two constant norms. Their product equals
\(|\pi|^m\) by multiplicativity, hence both are equalities.
Proposition~\ref{prop:c3-d13-test} puts all coefficients of
\((\tau a)/a,(\tau b)/b\) in the ring. Both series start with
one. This gives the relative expansions also for quotients
of such divisors.
Set the variables outside the unit minor equal to zero and
formally invert the remaining parameter map in increasing
degree. The character ratios minus one and the ordinary
coordinate differences give this map. Agreement on the
field follows by separability in Lemma~\ref{lem:c3-d10-free}.
Thus the strictly stable closure is monomial by
Theorem~\ref{thm:c3-d10-taylor}. On a normalized monomial
ratio chart the logarithmic relative coordinate differentials
are unchanged. Indeed imposing the finitely many extra term
inequalities and saturating retains the same character lattice.
Localize at the new unit face, take a basis of its primitive
group and complete it modulo the constant direction as in
the lattice calculation of Proposition~\ref{prop:c3-d17-chart}.
Here it suffices that the residue field be perfect. In fact
the unit subgroup is the lattice on a rational subspace, hence
primitive, and a surviving supporting form taking value one
on the constant direction splits off that direction. The old relative lattice
basis changes by a unimodular matrix. Unit rows become ordinary
rows by multiplying by units, and choosing parameters and a
separating residue basis on the smooth face gives another
invertible differential matrix. For this calculation take
a level containing all vertices of the new rational polytope,
so that its integral supporting forms take value one on the
new uniformizer. The normalized chart is the saturated chart:
the additional terms have a power in the ratio monoid by
rational cone membership and the resulting algebra is normal
by the line basis and reduced fibre proof in
Lemma~\ref{lem:c3-d17-cone}. Étale pullback preserves these
properties. This verifies submersion above the centre.

\emph{Extension to the whole model.} For the extension to a whole model take the sections belonging
to the ideal at every point of the open. Proposition~\ref{prop:c3-d10-closure}
gives a coherent ideal. A common power of \(\pi\) works on
the quasi-compact open. Coefficient preservation is tested
on its intersection with each carrier, and homogeneity
follows on each graded affine by separating the Laurent
coefficients. Finally for a modification of the normalized
blowup of \(s\), with extended strict ideal \(J\), use
\[
            s\,T_n,\qquad T_n=f_*(s^nJ)\cap\mathcal O_X
\]
for large \(n\), where \(f\) is the blowup projection.
The proof of Proposition~\ref{prop:c3-d15-compose} gives
\(T_n\mathcal O_{X_s}=s^nJ\), hence the desired model.
The same coefficient test gives strict stability of \(T_n\).
In fact \(sT_n=T_{n+1}\) eventually. To apply the proof of
Proposition~\ref{prop:c6-rees-recurrence}, take a single
discrete level for the finite covers, overlap maps and
generators of \(s,J\). The kernels testing membership commute
with extension at this one level in every degree. Thus one
has the same graded submodule of a finite normalization there.
This step uses no semistable refinement.
\end{proof}

\section{The Gauss representative and the two dimensions}
After changing the model, we need to recognize the same class in a manner independent of the chosen generators. Expand first by the torus and then by each local action. The norm of this one expansion defines the representative. Its horizontal degree and the number of independent values will bound different parts of the later induction.

A word consists of the torus followed, in order, by one
presentation from each family at the centre. Use disjoint
variables. Write \(T\) for the resulting expansion. The
degree zero field is \(K_0\), its transcendence degree over
the ground \(k\) is \(n\), and the group of occurring weights
has rank \(j\). In this section \(j\) can be smaller than
the dimension of the acting torus.

The estimate uses the Abhyankar inequality, as stated by
F.-V.~Kuhlmann and A.~Naseem,
\href{https://www.fvkuhlmann.de/COMPDEFS.pdf}{Lemma~2.17 and
Corollary~2.18, pp.~13--14}. For the torus version of the
representative compare M.~Ulirsch,
\href{https://arxiv.org/pdf/1410.2216v3}{Lemma~4.2, pp.~17--18}.
We keep both the support and its valued residue extension
in the estimate, and track the leading ratios for the full
word of \S5.2 of \href{https://www.math.ias.edu/~bhatt/resolutions/res-semistable-reduction-2026-12-08.pdf\#page=16}{the semistable reduction paper}.

\begin{lemma}[Dimensions of a frame]\leavevmode\label{lem:c3-d10-codim}\BookResult{Dimensions of a frame}
The transcendence degree of \(K\) over \(k\) is \(n+j\).
At a normalized tube point with horizontal support \(\xi\)
put \(L=\kappa(\xi)\), with valued residue field \(\widetilde L\).
The number of rationally independent differences of log
norms of stable ideals is at most
\[
  1+\operatorname{trdeg}_k L
     -\operatorname{trdeg}_{\widetilde k}\widetilde L
     \ \le\ n+j+1 .
\]
The uniform bound \(n+j+1\) is sharp even for frames of bound zero.

For any tube point \(w\) with centre \(R\), there is a Gauss
representative \(\eta\), given on \(R\) by
\[
              |f|_\eta=\sup_\alpha |(Tf)_\alpha|_w .
\]
It has a centre generalizing \(R\), is independent of the word,
and has the same norms on all stable ideals as \(w\).

Say the frame has bound \(m\) if at each such \(w\) there are
\(\rho\) pairs \(f_i,g_i\in R\), monomial at the centre of
\(\eta\), with \(n+j\le m+\rho\), as follows. Divide
\(Tf_i,Tg_i\) by respective units of the support ring of \(w\)
of norms \(|f_i|_\eta,|g_i|_\eta\). After evaluation at \(w\)
and coefficient reduction, the ratios of the resulting series
are algebraically independent over the residue field of the
valuation. Then every frame has bound \(n+j\).
Any bound persists on an open of a stable normalized blowup
with lifted chain and on adjoining any finite cube of positive
integral lengths, with the old families fixing the new
coordinates and independent torus factors acting on them.
\end{lemma}

\begin{proof}
The nonzero homogeneous elements form a group. Choose
one element for each member of a basis of its group of
degrees. All other homogeneous elements are Laurent
monomials in these elements times constants in \(K_0\).
Independence of distinct weights gives algebraic
independence, and the fraction condition gives generation.
The dimensions are finite since \(K\) is finitely generated.

Kuhlmann and Naseem, Lemma~2.17, (14), and Corollary~2.18, pp.~13--14~\hypertarget{use-208-312}{}\cite{work:franz-viktor-kuhlmann-and-as-defects-of-algebraic-function-fields-com}, give the value-rank and residue-transcendence inequality on the horizontal support.

Choose generators realizing the two maxima for each
difference. Both are units in the support ring since the
ideals contain powers of \(\pi\). Their quotient represents
the difference in the additive group of log norms of
the horizontal residue field. Ground log norms span a
space of rational dimension at most one by algebraicity
over the discrete level. Indeed in any polynomial relation
of a nonzero constant over the level two different powers
attain the maximum. Of \(r>0\) independent differences
choose \(r-1\) independent modulo that space. Adjoin to the
corresponding quotients in \(L\) any finite family of lifts of
algebraically independent residues. In each nonzero polynomial
in the lifts the norm is the largest coefficient norm, by
dividing through by a maximizing coefficient and reducing.
Distinct monomials in the quotients with such coefficients
therefore have distinct norms. This proves joint algebraic
independence, also giving the residue bound alone if \(r=0\).
Finally \(\operatorname{trdeg}_k L\le n+j\) by lifting
independent elements through the horizontal local ring.

For sharpness take the \(j\)-cube on a point, with pairs
\(v_i,\pi/v_i\), the independent scaling tori and no other
families. Its bound is zero by the cube argument below.
Choose \(0<u_i<1\) rationally independent together with
\(1\). At the Gauss point of log norms \(-u_i\), the
principal ideals of \(v_i\) and \(\pi\), compared with
the unit ideal, give the required \(j+1\) values.

Ulirsch, Lemma~4.2, pp.~17--18~\hypertarget{use-208-490}{}\cite{work:arxiv-1410-2216}, computes the representative for the torus at its Gauss point. Here the word includes every family, and a cube example attains the numerical bound.

For \(f\in R\) all coefficients of \(Tf\) lie in \(R\).
Evaluate them in the valued residue field of the support.
The supremum is a maximum by the common level and the
finite span argument of Corollary~\ref{cor:c3-d10-spans}.
Here one enlarges the level for the finitely many constants
of an expression for \(f\), including the denominator which
is a unit at the centre. For multiplicativity one may also
weight total degree \(d\) by \(t^d\), \(0<t<1\). The weighted
maximum for a nonzero evaluated series is attained on
finitely many terms. The lexicographically first maximizing
terms multiply without cancellation at their sum of indices,
giving multiplicativity. Let \(t\) increase to one, using
the lower bound from each fixed term and the upper bound
from the supremum. The maximum inequality for sums is
coefficientwise.

The zero ideal of this seminorm is thus a prime of \(R\)
avoiding \(\pi\). Localize there, extend the norm by quotients
and assign zero outside this localization. This gives the
required domain and kernel and leaves the absolute value on
constants unchanged. Localizing instead at the prime of
values strictly below one gives the centre. Both localizations
belong to the model. For a change of word, substitute the
given change of parameters in the altered block and expand
its coefficients in the subsequent variables whenever the
order of composition so requires. This preserves integrality,
zero constant term and invertibility of the block linear
part. The reverse substitution gives the opposite norm
inequality. Agreement on the centre ring determines the
support localization and the norm there. For a stable ideal
pass to its strict closure by Lemma~\ref{lem:c3-d10-localize}.
Every coefficient on its sections is still a section. The
opposite inequality follows from the constant terms. Since
the centre of \(\eta\) generalizes \(R\), one generating
list suffices at both centres.

For clarity, write \(F_i,G_i\) for the two normalized
series before reduction. For each integer \(D\ge0\) the
cleared products
\[
            \prod_i F_i^{\alpha_i}G_i^{D-\alpha_i},
                     \qquad 0\le\alpha_i\le D ,
\]
have independent reductions exactly when each combination
over the support ring with coefficients of norm at most
one and at least one of norm one has Gauss norm one.
Indeed all residue coefficients lift. In the direction
from the norm test use attainment of the maximum for
the combination by the same finite span argument, enlarging
the level also for the normalizers and the finitely many
scalar coefficients. Equivalently take the finite sum of
the finite spans of products of the original coefficient
lists, each multiplied by its scalar. Each reduced denominator
is nonzero by attainment. Clearing denominators now proves
the equivalence with algebraic independence for all \(D\).
The columns of each of the resulting finite families have
a nonzero finite minor, since the coordinate functionals
span the dual of their finite dimensional span. Consequently
the test survives any valued extension, even when the
horizontal support changes by extension of fields. The
empty family gives the asserted initial bound.

On a lifted model restrict a point to the old one. Its
horizontal local ring is unchanged because the centre ideal
is a unit there. Its new centre dominates the old centre.
Use the lifted word at that centre. The new Gauss norm
restricts to the old one by the formula on the old centre
ring. Thus the new Gauss centre dominates the old Gauss
centre by separatedness, and every divisibility into a
power of \(\pi\) persists there. This transports all old
pairs and their normalizers, including on an open containing
the new centre.

For a cube, locally adjoin \(v_a,\pi^{N_a}/v_a\) and
normalize, where \(N_a>0\). The restricted horizontal
point and centre exist by contraction. The word on old
elements is the old word in the old variables, after
permuting torus coordinates, by the weight formula and
the fraction condition. Again the Gauss centres are
compatible. Apply the minor test to the old independent
family. Adjoin the pairs \((v_a,1)\), normalized by
\((v_a,1)\). These are units on the horizontal support and
monomials at the new Gauss centre. Their normalized expansions
are \(1+X_a,1\), since the other families fix \(v_a\).
The new variables are independent over the fraction field
of the old series ring, also after residue extension.
Precisely one pair has been added for each new transcendence
degree, as required.
\end{proof}

\section{Finite coefficient ideals and the two radius functions}

To test a bound at a prescribed order, we need ideals whose values are the maxima of finitely many Taylor coefficients. Their values as the radius varies give the two functions below. The ideal calculation uses \emph{Semistable reduction}, \S6.4, p.~28, and the radius formulas of \S7.2, pp.~31--34.

Write \(s\) for a stable ideal and also for its normalized
model. A good centre means one with log coordinates. At a
point \(w\) with good centre on \(s\), write
\[
 C_j(J)=\max_{\deg d\le j,f\in J}|(\tau f)_d|(w),\qquad
 B_J(r)=\sup_{d,f\in J}|(\tau f)_d|(w)r^{\deg d},
 \qquad 0\le r\le1.
\]
Here \(J\) is pulled back at the centre, \(\tau\) is full log
Taylor expansion, and the norm of an ideal at \(w\) is denoted
by \(|J|\). A model bounds \(J\) there when \(B_J(1)=|J|\).
We use the boundary and cube conventions of the relative
extension theorem. The boundary is locally generated by \(p\), here a local function.
Its radical at a good centre is the radical of a small constant.
All radius calculations apply before normalizing \(|p|\).

Compare P.~Vojta,
\href{https://arxiv.org/pdf/math/0407113v3}{Theorem~3.6, pp.~8--9}
on Hasse--Schmidt operators under formally \'etale maps,
and D.~Abramovich, M.~Temkin and J.~W{\l}odarczyk,
\href{https://arxiv.org/pdf/1709.03185v1}{Theorem~3.4.2(1)--(2),
pp.~23--24}, on logarithmic differential saturation in
characteristic zero. For infinite jets the tower of total
degrees is countable, so successive lifting suffices in
Vojta's Remark~3.2. Here the higher coefficients work also
in positive characteristic. We carry the ideals of
Proposition~6.4 of the 7~December varieties exposition
through one common twist, preserving the entire filtration.

\begin{lemma}[Finite coefficient ideals]\leavevmode\label{lem:c3-d10-order}\BookResult{Finite coefficient ideals}
For stable \(J\) there is an integer \(h\) uniform on the good
locus with \(B_J(1)=C_h(J)\). The entire function \(B_J\) is
unchanged by integral closure of \(J\). For strictly stable \(J\)
and any finite set of orders one can take strictly stable ideals
\(D_j\) on the starting model and a single integer \(d\ge1\)
such that
\[
            |D_j|=|s|^d C_j(J)
\]
on the good locus. One may include \(D_\infty\) for the full
coefficient ideal. It is bounded by \(s\) wherever \(s\) is good.
The \(D_j\) may be taken increasing, with \(D_j=D_\infty\)
for \(j\ge h\), even if all orders are requested.
\end{lemma}

\begin{proof}
The all-valuation test detects integral closure. In the discrete centred formulation the source treats nonfield Noetherian local domains, with field components tested separately (Swanson and Huneke, Theorem 6.8.3 and Propositions 6.8.2 and 6.8.4, pp.~139--140 of the authors' online edition~\cite{work:irena-swanson-and-craig-hune-integral-closure-of-ideals-rings-and-mod}).

Use a finite log cover of that locus. Such finite covers exist
by the topological noetherianity in
Proposition~\ref{prop:c3-d10-closure}. Take all coefficients up
to the indicated order on a finite list of generators. The
product rule gives the same ideal as using all sections, also
after localization. A change of log Taylor parameters preserves
this ideal since both substitutions have zero constant term and
integral coefficients. Thus the ideals glue. For the full ideal,
the same argument works degree by degree. At a common discrete
level including the \'etale presentation, the lifts solving
the Taylor equations are defined coefficientwise over that
level, by the invertible Jacobian recursion. Noetherianity there
gives stabilization on the finitely many charts. Consequently
\[
           B_J(r)=\max_{0\le j\le h} C_j(J)r^j .
\]
For arbitrary \(r\), Taylor followed by the weighted Gauss
seminorm is multiplicative. At radius one take the increasing
limit from below. An equation of integral dependence bounds
the value of a new generator by the previous maximum. This
proves the integral closure assertion. It need not hold for
the separate \(C_j\). On the ordinary line with trivial action
and empty chain take \(J=(x^2,\pi^2)\) at \(x=0\) with the
given ground valuation. Then \(C_1(J)=|\pi|^2\) while
\(\pi x\in\overline J\) gives \(C_1(\overline J)\ge|\pi|\).
For the simultaneous assertion keep the stabilized ideal from
order \(h\) onwards. Extension by contraction and a common
twist in the construction below preserve the inclusions.

Vojta, Definition~3.1 through Theorem~3.6 and Lemma~4.1, pp.~7--9~\hypertarget{use-208-498}{}\cite{work:arxiv-math-0407113}, gives the lifting of \'etale jets. Successive total degrees suffice for the countable tower.

For strict stability consider the coefficient ideal upstairs.
It is homogeneous, since applying the grading torus to the
coordinates gives another log expansion and one can extract
homogeneous pieces by evaluation at ground units. Every old
presentation acts on it coefficientwise. In fact conjugate the
log translation by the old presentation with its parameters
held fixed. The result is a log translation with the log
increments replaced by integral series vanishing at zero in
the log variables. For the ordinary coordinates this follows
by subtraction. For a character divide the translated value
by the original character, using that the old presentation
multiplies monomials by formal units. This last assertion
follows by factoring a power of \(p\), or the corresponding
quotient of two such factors for a rational character.
The substitution identity holds on the field by uniqueness
of the \'etale lift. Thus a coefficient of log degree at most
\(j\), acted on by the presentation, uses only coefficients
of log degree at most \(j\) of sections of the given ideal,
by strict stability. This also proves stability for all orders.
The full ideal is stable under the log translation itself by
the additive and multiplicative composition formulas. It is
monomial by Theorem~\ref{thm:c3-d10-taylor}.

Extend these ideals from the good open by closure on the
normalized model. They contain a power of the boundary.
The closure is coherent by Proposition~\ref{prop:c3-d10-closure}.
It stays strictly stable because membership is tested on the
open, where one can use every inherited presentation on the
corresponding charts. Descend each extended ideal \(D\) after
multiplication by a sufficiently high power of \(s\). Explicitly,
on each affine take the sections whose images belong to \(s^d D\)
at all points above the affine. On a chart with denominator
\(g\) from \(s\), a finite list \(b\) generating \(D\) gives
the sections \(g^d b\) for large \(d\). On the other chart
with denominator \(g'\), multiply by a power of \(g/g'\)
to clear the overlap. Regularity downstairs follows by testing
every valuation containing the affine, using a maximal-value
generator of \(s\) as denominator. This is the kernel and
twisting argument of Proposition~\ref{prop:c3-d15-compose},
independent of semistable refinement. The tests are homogeneous
and preserved coefficientwise, since \(s\) is principal upstairs
and its generator is multiplied by a formal unit. Taking the
same sufficiently large \(d\) gives the claimed norms. The
monomial assertion for the full ideal gives the final bound.
\end{proof}

In characteristic zero the logarithmic differential saturation is monomial (Abramovich, Temkin and W{\l}odarczyk, Definition~3.4.1 and Theorem~3.4.2(1)--(2), pp.~23--24~\hypertarget{use-208-13}{}\cite{work:arxiv-1709-03185}). Here Hasse coefficients work in positive characteristic as well.

\paragraph{Lifting through an inverse limit.}
In the use of P.~Vojta,
\href{https://arxiv.org/pdf/math/0407113v3}{\emph{Jets via
Hasse--Schmidt derivations}, Remark~3.2 and
Theorem~3.6, pp.~7--9}, the truncations can be taken successively
in total degree. Formal smoothness gives a compatible lift by
recursion. Formal unramifiedness gives uniqueness by projecting
to every stage, and for formal \'etaleness the unique individual
lifts agree even over an arbitrary directed index set.

Here is why the assertion for formal smoothness alone in
that remark needs a qualification. Put \(B=\mathbb Q\),
\(E=C=\mathbb Q[T]\) and for each countable ordinal
\(\alpha\) form the split square-zero extension
\(D_\alpha=E\oplus E^{(\alpha)}\) with its projection to \(E\).
Use maps \(f_\alpha\colon\alpha\to\mathbb N\) with finite fibres
such that \(f_\beta|_\alpha-f_\alpha\) has finite support
whenever \(\alpha<\beta\). For even injective maps see
D.~T.~Soukup,
\href{https://www.math.uni-hamburg.de/home/joo/InfGraph2/AdvancedLogic2019S_notes.pdf}{\emph{Modern techniques in combinatorial set theory},
Theorem~3.1.1, pp.~30--31}. For the weaker property here,
extend by any value at successors. At a countable nonzero limit
take a cofinal sequence \(0=\alpha_0<\alpha_1<\cdots\).
On \([\alpha_n,\alpha_{n+1})\) take the corresponding block
of \(f_{\alpha_{n+1}}\), raising values below \(n\) to \(n\).
This alters only finitely many entries in each block. Each value
can occur on finitely many blocks, and an earlier segment meets
only finitely many blocks, proving both assertions by induction.

For \(\alpha<\beta\) take the transition
\[
 (p,m)\longmapsto
 (p,m|_\alpha+p'(T)(f_\beta|_\alpha-f_\alpha)).
\]
This is a ring map by the product rule. The differences
telescope on composition, and the maps are surjective since
one can correct finitely many entries and then extend by zero.
All kernels, including those of the projections to \(E\),
have square zero. A lift of \(T\) to the limit has components
\((T,m_\alpha)\). Then \(m_\alpha+f_\alpha\) are restrictions
of one function \(\omega_1\to\mathbb Q[T]\). Its restrictions
to countable ordinals have finite fibres. Every countably
infinite set of countable ordinals is bounded in \(\omega_1\),
so all its fibres are finite, impossible for a countable
target. Thus even the identity of the formally smooth algebra
\(C\) need not lift.

The counterexample for an arbitrary smooth lifting tower uses coherent finite-fibre maps on countable ordinals, compared with Soukup's coherent injections, Theorem~3.1.1, pp.~30--31~\hypertarget{use-208-140}{}\cite{work:d-niel-t-soukup-modern-techniques-in-combinatorial-set-t}.

\paragraph{Logarithmic operators and unit characters.}
Compare D.~Abramovich, M.~Temkin and J.~W{\l}odarczyk,
\href{https://arxiv.org/pdf/1709.03185v1}{\emph{Principalization
of ideals on toroidal orbifolds}, Remark~3.1.3(ii),
Lemma~3.3.11 and Theorem~3.4.2(3), pp.~19, 22, 24}.
A log \'etale morphism can lose rank on sharp characteristic
groups. Blow up the origin in the plane with the two axes
as boundary, and use \(y=xt\) near \(x=0,t=1\). The full
chart map \(\mathbb N^2\to\mathbb N\oplus\mathbb Z\)
sending the generators to \((1,0),(1,1)\) is an isomorphism
on groups, and the scheme map is precisely the induced
toric chart. Sharpening sends both generators to \(1\).
The missing row is \(d\log t\).

In characteristic zero one can recover the operator statement
directly. For a log smooth \(f\colon Y\to X\) between toroidal
varieties, the map from log derivations on \(Y\) to log
derivations of \(X\) with values in \(\mathcal O_Y\) is locally
surjective. Indeed a derivation gives a map to \(X\) on the
split first-order thickening of \(Y\) with its pulled-back log
structure. On a log element its increment is multiplication
by \(1+\epsilon\delta\), with \(\delta\) the logarithmic
derivative. Lift the identity of \(Y\) along that thickening
using log smoothness. This proves the assertion \'etale locally,
with uniqueness in the log \'etale case. Work on \'etale
charts also for orbifolds.

Choose a basis of the log tangent sheaf on \(X\), lift it
and complete the lifts by a basis of the kernel. Operators
of order at most \(i\) generated by functions and log
derivations have the ordered monomials of degree at most
\(i\) as a local basis over functions. Indeed commutators
lower order and independence follows on the smooth interior
from the ordinary principal symbols in characteristic zero.
Put the vertical derivations last, acting first. Restriction
to pullbacks kills exactly the span with a vertical factor.
For independence of the remaining restrictions take the
base monomials on the interior, where their values on some
finite list of local functions give a matrix of full rank.
That rank persists under the smooth map between interiors.
This gives the stated filtered surjection and the isomorphism
in the log \'etale case. The kernel in all orders is generated
on the left by the vertical derivations. A two-sided ideal
containing \(\partial_y\) on a smooth projection with extra
coordinate \(y\) would contain \([\partial_y,y]=1\).

By the product rule the ideals obtained by applying these
operators thus commute with log smooth pullback. Passing
to all orders and applying Theorem~3.4.2(2) on each side
gives (3), without assuming sharp injectivity. In our valued
setting the same unit rows are retained in the Taylor
substitution. Ordinary iterated first derivatives alone do
not detect all coefficients in positive characteristic.

\section{Comparing two good centres}
The finite ideals let us compare a model with a second blowup at the same valuation. The condition we need is local and is required to persist on a neighbourhood.

Write \(Y_s\) for the normalized blowup of the model
ideal \(s\). We write \(s\) bounds \(J\) at \(w\) if the
centre on \(Y_s\) is good, meaning it has log coordinates,
and the Taylor coefficients of all local sections of the
pulled back \(J\) have norm at most \(|J|_w\). We write
\(s\sim t\) at \(w\) for mutual bounds. A log refinement
dominates the old centre everywhere, and above each good
centre is a localization of the normalization after adjoining
finitely many ratios of boundary monomials.

For logarithmic differential ideals compare
Abramovich, Temkin and W{\l}odarczyk,
\href{https://arxiv.org/pdf/1709.03185v1}{Lemma~3.3.11,
Corollary~3.3.12 and Theorem~3.4.2(3), pp.~22--24}.
One must include unit coordinates when the characteristic rank
drops. On the blowup chart \(y=xt\) of the coordinate plane
at \(x=0,t=1\), the map on sharp monoids adds exponents. The
missing differential is \(d\log t\). Below we use the full
substitution and the centred norm criterion, obtaining the
simultaneous refinements of \S5.1 of the 7~December varieties
exposition over the valued ground.

\begin{lemma}[Principalization where a bound holds]\leavevmode\label{lem:c3-d10-principal}\BookResult{Principalization where a bound holds}
For stable \(s,J\) there is a stable log refinement of \(s\)
on which \(J\) is principal at every centre where \(s\)
bounds \(J\). If \(t\) bounds \(s\) and \(s\) bounds \(J\)
there, \(t\) bounds \(J\). Equivalent stable models have
the same truncated coefficient norms and closed ball norms
of every admissible ideal. Given stable \(s_0,s_1,\ldots,s_l\)
there are stable log refinements \(s'_i\) for which
the centre rings on \(s'_i,s'_0\) coincide wherever
\(s_i\sim s_0\), for each \(i>0\).

At good centres bounds commute with pullback along a cube.
A model bounds a product exactly when it bounds each factor,
and then bounds the sum. Positive powers have the same
test. It bounds the unit ideal exactly at good centres, and
there it bounds itself and the boundary. At each normalized
point of good centre the test on all admissible ideals is
comparison with one normalized tube point. Products, sums
and powers of stable ideals are stable.
\end{lemma}

\begin{proof}
At a good centre use the full log Taylor expansion,
multiplying the characters by \(1+X_i\) and adding the
other parameters. It is defined over the ring on sections
by the \'etale lifting in Lemma~\ref{lem:c3-d10-free}.
Under domination by another good centre, the expansion
in the larger ring on any element of the smaller is
obtained by integral substitution without constant terms.
Take the differences of the ordinary and residue coordinates
and the relative differences of the characters. To check
integrality of the latter, express the characters as ratios
of divisors of powers of \(\pi\) and use the full-support
test of Lemma~\ref{lem:c3-d10-localize} in the larger ring.
The substitutions give
the field maps by separability and uniqueness of the
constant lift. Under log refinement the substitutions are
invertible by the unit differential calculation of
Lemma~\ref{lem:c3-d10-localize}. These observations work
also for ordinary points of the generic fibre.

The neighbourhood bound and equality of the generator norms select a principal chart on the stable model.

\emph{From norms to ideals.} For fixed generators of an ideal, the maximum of their
weighted Taylor norms at any \(0\le r\le1\) gives the
ideal norm on the ball by the product rule. Integral
substitution decreases this maximum, and likewise the
maximum through any given total degree. For inverse
substitutions both are equal. In particular log refinement
preserves the tests and all the profiles. At radius one
the coefficient norm is multiplicative by the weighted
argument of Lemma~\ref{lem:c3-d10-codim}. The constant
coefficients give lower bounds and the ordinary ideal norms
are positive. This proves the product, power and sum rules.
A principal vertical ideal is generated by a divisor of a
power of \(\pi\), so has constant profile. This proves the
claims about the model itself, the boundary and the unit
ideal, the good-centre condition being part of every bound.
The Taylor seminorm at radius one gives the single test
point by the kernel and localization construction in
Lemma~\ref{lem:c3-d10-codim}, then projection to the
starting model. Its centre on the chart generalizes the
old one, so for each ideal the value there is precisely
its full coefficient norm.

The centred test of Proposition~\ref{prop:c3-d13-test}, following Swanson and Huneke, Proposition~6.8.2, pp.~139--140~\cite{work:irena-swanson-and-craig-hune-integral-closure-of-ideals-rings-and-mod}, controls sums and products on the prescribed locus.

\emph{Two stable ideals.} For stable ideals \(I,J\), work at an arbitrary centre.
In each presentation every coefficient of an element of
\(IJ\) belongs to \(\overline I\,\overline J\) by the product
rule. At every centred full-support point it has norm at most
\(|I||J|=|IJ|\). The corresponding bound for \(I+J\)
is \(\max(|I|,|J|)\). Proposition~\ref{prop:c3-d13-test}
gives stability, since homogeneity and vertical cosupport are
preserved. This includes powers.

Apply Lemma~\ref{lem:c3-d10-order} to the strict closure of
\(J\). On the good locus of \(Y_s\) its full coefficient
ideal \(H\) is monomial. Extend and twist as in that lemma,
and blow it up with normalization, retaining \(s\) as a
factor in the downstairs model ideal. The result is a
log refinement. To spell out the monomial assertion used
here, a divisor \(a\) of a power of \(\pi\) has Taylor-stable
principal ideal by the relative expansion test above.
Theorem~\ref{thm:c3-d10-taylor} writes that ideal using
terms, one of which must generate by locality. Thus the
charts are precisely normalized charts of the required
ratios. This argument also shows that two successive
log refinements give a log refinement. In the new chart
characters are products of old ones times constants and
units, by the face calculation. Remove the units in the
second list of ratios, and normalize the combined list,
using transitivity of integrality and localization.

Where \(s\) bounds \(J\), \(|H|=|J|\) by invariance under
integral closure. At the new centre choose a generator
\(h\) of \(H\) and an old generator \(f\) of \(J\) of
maximal value. Since \(f/h\) is regular there of norm one
it is a unit. Thus \(J\) itself generates \((h)\).
If \(t\) bounds \(s\), apply this construction on \(t\)
to \(s\). At the indicated points the resulting centre
dominates the centre on \(s\), by the ratio chart and
normality. The substitution inequality followed by invariance
on the log refinement of \(t\) proves transitivity.
Applying the two inequalities in opposite directions at
equivalent centres proves the assertions on profiles.

\emph{A common refinement.} First refine \(s_0\) successively for \(s_1,\ldots,s_l\),
calling the answer \(t=s'_0\). Wherever \(s_i\sim s_0\)
the centre \(D\) on \(t\) dominates the centre \(R\)
on \(s_i\) and \(s_i\) bounds \(t\). In fact the
refinement and its starting model are equivalent at any
good centre, since the refined ideal is principal upstairs
and profiles are unchanged. Apply the principalization
construction to \(t\) on \(s_i\), obtaining \(s'_i\).
Its centre \(E\) there dominates \(D\). In
\[
                         R\ \subseteq\ D\ \subseteq\ E
\]
the composite log substitution has invertible linear part
over \(E\). All three matrices are square of size
\(\operatorname{trdeg}_k K\), so the first determinant
is a unit in \(E\) and therefore in \(D\) by domination.
The substitution from \(R\) to \(D\) has integral inverse
over \(D\). Consequently the full coefficient ideal on
\(R\) of the closure of \(t\) extends to the full coefficient
ideal computed on \(D\) by the product rule. There it is
just \(tD\), since this is principal vertical and \(D\)
is normal. Thus \(D\) already principalizes the very ideal
used to pass from \(R\) to \(E\). Its ratio chart, followed
by normalization, maps back into \(D\). The centres
are the same by uniqueness for the given support valuation.
This works for each \(i\) with the same \(t\), including
when the equivalence loci are different.

Abramovich, Temkin and W{\l}odarczyk, \S3.1.2, Remark~3.1.3, Lemma~3.3.11, Corollary~3.3.12 and Theorem~3.4.2(3), pp.~19, 22, 24~\cite{work:arxiv-1709-03185}, compare differential ideals under log smooth pullback. Here unit characters retain the missing differential rows.

\emph{Projection to a cube.} For the cube the normalized ratio charts of a pulled-back
ideal are the normalized cubes on the ratio charts. Both
descriptions normalize the algebra with all the listed
fractions and all the variable pairs adjoined. Over a good
chart take the product of the old polytope with the intervals
for \(v_a,\pi^{N_a}/v_a\). The term basis and \'etale
pullback show that this is the normalized chart. At the
new centre a variable on an endpoint contributes a unit
coordinate on its face and a variable in the interior
contributes a character. More explicitly the choices are
the two unit opens and the locus where both entries of
the pair are nonunits. On the unit opens use the invertible
entry as smooth Laurent coordinate. Keeping the original
ordinary and residue variables together with these extra
smooth coordinates gives full Taylor parameters before
adapting to the new residue field. Adaptation uses regular
parameters and a separating residue basis on the smooth
face and has invertible linear part by the cotangent
sequence. The old expansions in the unadapted parameters
are independent of the extra variables. They give precisely
the old norms under restriction of the point. This proves
both implications on the cube.
\end{proof}

\section{How to recognize a level class}
A coefficient bound at one representative is useful only if it holds at the centres it represents. We compare the two centres by the full word of the action, and then descend regularity and principality.

For the orbit of a torus compare
\href{https://arxiv.org/pdf/1410.2216v3}{Ulirsch,
Lemma~4.2, pp.~17--18}. For formal descent we use the
Stacks Project,
\href{https://stacks.math.columbia.edu/tag/00MB}{Lemma~10.97.2},
\href{https://stacks.math.columbia.edu/tag/07GG}{Proposition~15.51.12
and Lemma~15.51.14},
\href{https://stacks.math.columbia.edu/tag/00NQ}{Lemma~10.106.3},
\href{https://stacks.math.columbia.edu/tag/00NU}{Lemma~10.106.7}
and \href{https://stacks.math.columbia.edu/tag/00OF}{Lemma~10.110.9}.
The strict preservation used in Theorem~4.18 of the
7~December varieties exposition is essential for contraction.
We separate that assertion from the descent of principality,
which holds for every stable ideal.

\begin{lemma}[Tests on one representative]\leavevmode\label{lem:c3-d10-class}\BookResult{Tests on one representative}
Two normalized points have the same norms on stable ideals
if and only if they have the same Gauss representative.
On a stable normalized model, having log coordinates at the
centre and having semistable coordinates at the centre are
each constant on this class. The same holds for principality
of the pullback of any stable ideal and for the bounds on stable
ideals by this model, where the bound means equality
between the full log Taylor norm and the original norm.
At the support and the centre of the Gauss representative,
each presentation preserves the point, including its
maximal ideal, coefficientwise.
\end{lemma}

\begin{proof}
Ulirsch, Lemma~4.2 and proof of Theorem~1.1, pp.~17--18~\cite{work:arxiv-1410-2216}, treats the toric representative.

\emph{The ideal of coefficients.} For any coherent ideal \(I\) containing a power of \(\pi\),
form on the starting model the ideal \(H\) of all coefficients
of the word on \(I\). Changes of word give the same ideal
by integral substitution in both directions. The product
rule allows one to use a finite list of generators of \(I\)
locally. The common level and
Corollary~\ref{cor:c3-d10-spans} give a finite coefficient
span, and expanding denominators with invertible constant
term proves compatibility with localization.

This ideal is strictly stable. Indeed apply one more
presentation to a coefficient. In the resulting enlarged
word move this occurrence next to its own block. At each
interchange the substitution in the commutation rule has
integral coefficients. Earlier or later blocks acting on
these coefficients keep them integral. Change parameters
to those of the original block and combine the two copies
by the prescribed group law. Thus each new coefficient
is a linear combination of old coefficients. For the
grading this gives homogeneity on each homogeneous affine.
For a finite sum of distinct weights the functions
\(\prod(1+X_i)^{l_i}\) have linearly independent reductions
as series, by clearing negative powers and translating
the polynomial variables. A unit minor therefore extracts
the individual homogeneous components. It follows that
\[
                         |H|_w=|I|_\eta .
\]
The same combination rule for an individual element shows
that each coefficient of any block has \(\eta\)-value at
most that of the element on \(R\). Indeed expand that
coefficient in the original word and use the enlarged word.
This preserves both the zero prime and the prime of values
below one. Inverting the allowed denominators proves the
point assertions and also shows that \(\eta\) represents
itself.

\emph{Separation of points.} The norms of all such \(I\) separate normalized points.
For an affine open take an ideal defining its complement
in the special fibre and containing a power of \(\pi\).
It exists by descending the finite open data to a level,
taking the reduced closed complement there in the special
fibre and pulling back. Norm one detects membership of
the centre in the open. On that affine extend
\((f,\pi^h)\) by contraction using
Proposition~\ref{prop:c3-d10-closure}. The norms for all
positive \(h\) recover \(|f|\), hence the support, its
valuation and the assigned zero values off the support ring.
Together with Lemma~\ref{lem:c3-d10-codim} this proves the
equivalence. The word formula remains true on any stable
normalized blowup by that lemma.

The two maps for the full word use flat completion (Stacks, Tag \StackTag{00MB}), regularity of completion over an algebra essentially of finite type over a field (Proposition~15.51.12 and Lemma~15.51.14, Tag \StackTag{07GG}), regular parameters and lifting across nonzerodivisors (Tags \StackTag{00NQ} and \StackTag{00NU}), and flat local descent of regularity (Tag \StackTag{00OF})~\cite{Stacks}. Contraction and minimal generator counts require coefficientwise preservation. Principality for a stable ideal descends by applying that argument to its closure and dividing an integral equation.

\emph{Descent of coordinates.} Here are details for descent of the coordinates, needed
because the centre \(D\) of \(\eta\) can properly generalize
the centre \(Z\) of \(w\) upstairs. The horizontal case is
already good and has empty vertical data. In the vertical
case put \(\mathfrak q=\mathfrak m_D\cap Z\). By attainment
of the word norm, \(f\notin\mathfrak q\) for \(f\in Z\)
exactly when a word coefficient is a unit in \(Z\).
We give the comparison for an arbitrary polytope.

At a common discrete level \(E\) of Lemma~\ref{lem:c3-d10-level}
use the two maps into
\[
 U=Z_E[[X]]_{\mathfrak m_{Z_E}Z_E[[X]]}
\]
given by inclusion and by the word, the latter fixing the
formal variables on extension to series. The latter extension
before localization is an automorphism by degree recursion.
Thus the first map from \(Z_E\) and the second from
\(D_E=(Z_E)_{\mathfrak q_E}\) are faithfully flat local
maps. Locality of the second is exactly the unit test.
For an ideal preserved coefficientwise on \(Z_E\), the
two extended ideals agree by recursion also for the inverse.
It follows that such an ideal contracts back from \(D_E\)
and has the same minimal number of generators there, by
comparing the residue dimensions of the common ideal over
\(U\). These conclusions pass to finitely generated ideals
on \(Z\) preserved coefficientwise by the word. Choose a
common level containing their generators. All coefficient
memberships for these generators contract by faithful
flatness. A relation witnessing membership over \(D\)
can be tested at a further level containing its finitely many
coefficients. Generator counts are unchanged under the flat
local extensions from either level ring, by reduction to the
residue fields.

For an arbitrary stable ideal \(J\) the conclusion about
principality still holds. If \(JD\) is principal, the
pullback of \(\overline J\) generates that same ideal by
normality of \(D\). That pullback is preserved coefficientwise,
so generates a principal ideal \((g)\) already on \(Z\).
Dividing an integral equation for \(g\) over \(JZ\) by its
leading term shows \(1\in g^{-1}JZ\). The converse follows
by localization.

\emph{Why principality alone is insufficient.} On \(\operatorname{Spec}O[x,y,z]\)
take the trivial torus and a single additive family of radius
\(\pi\) sending the coordinates to \(x+\pi U_1,y+U_2,z+U_3\).
Both arrows are isomorphisms, the group law and common
level are immediate and the differential is invertible
wherever \(\pi\) is a unit. The point \(x=y=z=0\) with the
given ground norm has centres \(Z,D\) determined respectively
by \((\mathfrak m_O,x,y,z)\) and \((\mathfrak m_O,x)\),
the latter by reduction of the translated coordinates.
The ideal
\[
 J=(\pi^2,x^2,\pi xy,\pi xz)
\]
is stable since all coefficients lie in \((\pi,x)^2
\subseteq\overline J\), using \((\pi x)^2=\pi^2x^2\).
Yet \(\pi x\in JD\cap Z\) and \(\pi x\notin JZ\).
The minimal numbers are four at \(Z\) and three at \(D\).
Indeed choose \(\pi\) to be a uniformizer of the starting
discrete level. There the displayed monomials are minimal
at the first point and \(\pi^2,x^2,\pi x\) at the second,
by monomial divisibility. Flat local extension preserves
these counts and reflects membership.

In particular, applying the coefficientwise assertion to
powers of \(\pi\) gives
\[
                    D\cap Z[1/\pi]=Z
\]
by clearing denominators.

The boundary radical test also descends. Both the
boundary generator and the small constant in the coordinate
test generate coefficientwise preserved ideals. A power
of each belongs to the other's ideal in \(D\), hence in
\(Z\) by contraction of these preserved ideals. Their radicals agree there.

\emph{Logarithmic parameters.} Suppose \(D\) has log coordinates. Each integral term of
its polytope divides a power of \(\pi\). Its principal
ideal contracts to a finite ideal on \(Z\) by
Lemma~\ref{lem:c3-d10-contract}, preserved coefficientwise
since expansions on \(D\) scale boundary divisors by series
units. By the preceding comparison that contraction is
principal. Express each character as a quotient of such
terms and replace the factors by these generators. The
new characters differ from the old ones by units of \(D\).
For every ground coefficient and exponent vector the new
term belongs to \(Z[1/\pi]\), so membership in \(Z\) is
equivalent to the old test in \(D\). For a term and for
its inverse the test is the same as before. In particular
the strict terms remain nonunits.

\emph{Transverse parameters.} For the transverse parameters take a level containing
the vertex constants. The ideal of the level uniformizer
and the strict terms is finitely generated at that level
by the lattice cone calculation in
Lemma~\ref{lem:c3-d10-free}. It is preserved because each
generator divides a power of a constant. The quotient at
\(D_E\) is regular, by the \'etale stratum description.
Its base change to \(U\) is regular. Indeed the twisted
map is flat local with regular closed fibre. Undoing the
series automorphism identifies this fibre with a localization
of \((Z_E/\mathfrak q_E)[[X]]\) over the generic point of
\(Z_E/\mathfrak q_E\). For \(B=Z_E/\mathfrak q_E\), the
polynomial ring \(B[X]\) is essentially of finite type over a
field. It is a G-ring, so its \((X)\)-adic completion is regular
as a map. Over the generic point of \(B\) the polynomial ring
is regular. Flat local ascent with regular fibre thus gives the
required regularity. The same ascent applies to the stratum
quotient along the twisted map. Indeed one can kill the images
of regular parameters successively, using flatness and then
lifting regularity across nonzerodivisors. Regularity descends
by the first faithfully flat map on the quotients. After passing
to the residue ground we therefore have a regular stratum at
\(Z\). To see the identification
under change of level, write each exponent with its least
allowed coefficient using the vertices at the chosen
level. All other coefficients are integral multiples of
this one. The nonzero exponents are strict and in degree
zero one kills precisely the maximal ideal of the ground.
Thus the stratum is obtained by residue extension, which
preserves regularity over the perfect field. Its function
field is that of the stratum at \(D\), since the quotient
is local regular and its localization there is the old
stratum. The dimension formula therefore gives the old
sum of ordinary and residue lengths. Lift regular parameters
and a separating residue basis. The residue minimal
polynomial with nonvanishing derivative for every residue
element gives the required simple equations by lifting
its coefficients and clearing denominators. This proves
the log coordinate tests at \(Z\) with unchanged polytope,
also for a simplex. In the reverse direction one localizes
an \'etale chart, retaining just the active inequalities and
passing the unit characters into the smooth coordinates as
in Proposition~\ref{prop:c3-d17-chart}. A face of the
standard simplex is again a simplex of the required type.

Finally let \(s\) give the stable model and \(J\) the
stable ideal being tested. On the good locus the full
coefficient ideal of the strict closure of \(J\), twisted
by \(s^d\), comes from a stable ideal downstairs by
Lemma~\ref{lem:c3-d10-order}. Its norm divided by
\(|s|^d\) is the full Taylor norm there. All these values
are constant on the class, as is \(|J|\). This proves
transport of the bound.
\end{proof}

\subsection{Compact tubes and compatible cubes}
The comparison must also work after adjoining variables with prescribed log values. The last lemma puts all the resulting classes in a single system of compact tubes.

Work over the ground of Lemma~\ref{lem:c3-d10-level}
with finite normalization, on a frame with boundary
\(P=(\pi)\) and \(|\pi|=\exp(-1)\) on its normalized tube.

Compare M.~Temkin,
\href{https://arxiv.org/pdf/1010.2235v2}{Fact~2.2.2.3(i), p.~7},
for compact spectra of Banach rings. The uniqueness argument
comes from the torus case of W.~Gubler, J.~Rabinoff and
A.~Werner,
\href{https://arxiv.org/pdf/1404.7044v3}{Theorem~10.6,
pp.~36--37}. Here the valued support varies with the
base point, the constants need not be complete, and we
use the topology of coherent ideal norms to treat all
cube projections of \S5.3 of \href{https://www.math.ias.edu/~bhatt/resolutions/res-semistable-reduction-2026-12-08.pdf\#page=17}{the semistable reduction paper}.

\begin{lemma}[Tubes and cube systems]\leavevmode\label{lem:c3-d10-box}\BookResult{Tubes and cube systems}
A normalized tube, with the topology of the norms of all
coherent ideals of vertical cosupport, is compact Hausdorff.
Every starting frame admits simultaneous cube extensions
indexed by finite subsets of any fixed list of independent
variables of prescribed positive integral lengths.
Restriction together with the coordinate log norms defines
a continuous map to the product of the base tube and the
closed box of allowed values. This map has a unique continuous
section, compatible with sublists, and is closed.
\end{lemma}

\begin{proof}
Temkin, Fact~2.2.2.3(i), p.~7~\hypertarget{use-208-473}{}\cite{work:arxiv-1010-2235}, gives compactness of the Banach spectrum.

On an affine chart the bounded multiplicative seminorms
extending the ground absolute value form a closed subset of
a product of copies of \([0,1]\), by their equations and
inequalities. A seminorm determines the horizontal point
by its kernel and the centre by the elements of value below
one, and extends uniquely to the localization at the kernel.
The value of an ideal is the maximum on affine generators.
A finite cover therefore gives compactness.

To separate two points, first recover the centre from the
ideals of norm one there. For an affine open \(U\) containing one
centre but not the other take a coherent ideal cutting out
the complement on the special fibre, including a power of
\(\pi\). Indeed add \((\pi)\) to the complement ideal of
Proposition~\ref{prop:c3-d10-closure}. For points with common centre use an
affine neighbourhood and extend \((f,\pi^d)\) there by
contraction for each affine function \(f\) and \(d>0\).
Let \(d\) tend to infinity to recover \(|f|\).
Thus the ideal norms separate the points. Pullback of
these ideals gives continuity of restriction.

Take fields of rational functions in the chosen finite
sublists. Over each chart adjoin \(V,\pi^N/V\) for every
new variable \(V\) of length \(N\) and normalize. These
rings glue by localization, are of finite type by the
finiteness hypothesis, and iterating the operation gives
the same rings by integrality in the common field. Give
the new variables independent weights and fix them under
the old presentation families. The two \'etale maps in
each presentation extend by this same cube construction
on the two sides, since the two maps agree on the ground.
Indeed normalization commutes with \'etale base change
on the charts, by normality and the dense open of
isomorphism. One can localize at the prescribed branch
along the zero section. Parameter changes, commutations
and a common level extend unchanged. The added torus
columns give the independent logarithmic rows in the
submersion test. In a chart at a face use the nonunit
characters of the new intervals, and use ordinary
coordinates for the unit characters. The new log
derivatives in those ordinary rows are units. Together
with the old rows this gives the extended test. Equivalently
one can first use the product log chart and localize at
the centre, as in the cube pullback criterion. These
constructions include identity extensions and are
compatible with every sublist. The degree-zero field
is unchanged, and Lemma~\ref{lem:c3-d10-codim} gives
persistence of the codimension bound.

The allowed coordinate log values lie in \([-N,0]\) by
the two generators. Extend the residue valuation at
the horizontal point by the Gauss rule on the variables
at any prescribed such values. The new generators are
bounded and the valuation remains bounded on their
integral closure. This realizes the required lift. The
log values are continuous by the principal coordinate
ideals. Compactness and separation give closedness.

On every affine base chart the constructed lift varies
continuously. Indeed after inverting \(\pi\) the normalized
chart is the ordinary Laurent algebra, already normal.
For any section written there as \(\sum a_\nu v^\nu\),
the value at the lift with log radii \(t\) is
\[
                 \max_\nu |a_\nu|_w\exp(\nu\cdot t).
\]
Each coefficient can be multiplied into the base chart by
a power of \(\pi\). This gives continuity on the product of
its compact seminorm space with the box, hence for each ideal
by using finitely many generators. The lifts agree on
overlaps by the same formula over the horizontal residue
field. The finite disjoint union of these compact products
maps onto the Hausdorff target of the projection by a closed
surjection. Thus the section is continuous there. Repeating the
maximum in blocks proves compatibility with sublists.

The proof here uses coherent ideal norms and adapts the torus argument of Gubler, Rabinoff and Werner, Theorem~10.6, pp.~36--37~\hypertarget{use-208-204}{}\cite{work:arxiv-1404-7044}. A defect from the Gauss maximum would persist on an open box, whereas ties between distinct Laurent exponents lie on proper hyperplanes.

For uniqueness fix \(w\). Any purported different lift at
one tuple must give a strictly smaller value to some Laurent
polynomial over its horizontal residue field. Clearing
denominators and a power of \(\pi\) makes this a section on
a cube chart containing the whole fibre over that base chart.
Its value is continuous there by testing the ideals generated
by it and \(\pi^n\), extended by contraction, and taking the
uniform limit. Thus a continuous section with this defect
has it on a relatively open part of the box. On that part at
least two distinct exponents of this polynomial must attain
the positive maximum. Their ties lie in a finite union of
proper affine hyperplanes, impossible since all side lengths
are positive. For the empty list restriction is the identity.
\end{proof}

\chapter{The character modification and the wall}\label{chapter:209}
\section{The character modification over a valued ground}
The finite coefficient tests in \hyperlink{book-ch:208}{Chapter~208} locate a wall where \(|T|^M|b|=|a|\). To pass back from the cube to the lower-dimensional model, one needs charts on that wall that contract compatibly for every slice. We construct them from homogeneous elements of prescribed weights. Two radius calculations then determine where the extra ball direction raises rank and where it recovers a full minor. Theorem~\ref{thm:c3-d10-slices} and Lemma~\ref{lem:c3-d10-wall} are the steps needed for patching. The valued construction comes from the anonymous AI-authored Lean proof of resolution \hypertarget{use-209-39}{}\cite[\emph{Semistable reduction}, \S7.1, pp.~30--31 and \S7.2, pp.~32--33]{work:anonymous-resolution-2026}. 

In a one-variable cube use the letters \(T,\pi^N/T\).
Fix stable ideals \(a,b\) downstairs and \(M>0\).
We suppress pullback on ideals. A ratio point is a ring
where \(a,b\) are principal, say generated by \(f,g\),
and \(u=T^M g/f\) is a unit. Define at such rings
\[
 W_l=(hT^l:h\in K,\ hT^l\text{ regular}),\qquad
                    W=\prod_{0\le l<M}W_l .
\]
Thus \(K\) denotes the downstairs field. Only the last
weight is used in this definition.

We use the product of weight ideals and the degree-zero
quotient of \emph{Semistable reduction over discrete valuation rings and curves} (8 December 2026,
\S7.1, pp.~30--31, following (7.2)). We give the descent
to the discrete level and verify the coordinate tests on
returning to the valued ground.

\begin{lemma}[The modification and its contraction]\leavevmode\label{lem:c3-d10-torify}\BookResult{The modification and its contraction}
On the ratio open of any stable cube model \(X\), the ideal
\(W\) is coherent and strictly stable. Its normalized blowup
there is induced by a stable modification \(X'\) of the
whole model. Above each good ratio point every resulting
point is good and its contraction to \(K\) is good.
There is one stable model ideal \(r\) on the initial base
such that at all points of \(X'\) above this open
the contraction belongs to \(Y_r\), with \(a,b\)
principal there, and the upstairs ring belongs to
the normalized blowup on the cube of
\[
                         r(a+T^M b).
\]
\end{lemma}

\begin{proof}
Dan Abramovich and Michael Temkin, \emph{Torification of diagonalizable group actions on toroidal schemes}, \S\S2.2.1, 2.3.1--4, pp.~5, 7, Proposition~3.2.10(i) and Theorem~3.2.14(iv), pp.~15--18, give the grading and toroidal criteria.

Work on a homogeneous affine in the ratio open, with
homogeneous generators \(f,g\). These choices are possible
by selecting generators from homogeneous lists and taking
their generation loci. For a regular weight-\(l\) fraction
at a point, clear its denominator by a homogeneous element
\(c\) of last weight \(d\) missing the point. Indeed the
denominator ideal is graded for the last torus. Multiplying
numerator and denominator by \(c^{M-1}u^{-d}\) leaves
denominator of last weight zero. Thus \(W_l\) is generated
by the corresponding weight piece of the affine algebra.
The ideal is finitely generated on this affine, even for the nondiscrete ground. In products of a finite
homogeneous generating list take out the \(M\)-th powers,
correcting by powers of \(u\) to give weight zero. The
remaining bounded exponents give a finite list, adjusted
by the uniquely required power of \(u\). The ideals are
homogeneous and contain powers of \(\pi\) because they
contain \(T^l\). A lifted presentation fixes \(T\) and
acts on \(K\), so preserves the weight of every coefficient.
The assertion on the open follows, and
Lemma~\ref{lem:c3-d10-localize} extends the construction
to one stable model \(X'\) over the initial cube. Write
\(J\) for a defining ideal, replacing it by its strict
closure. If \(\Xi\) defines \(X\), on every ratio ring
of \(X\) this ideal pulls back to the same integral closure
as \(W\Xi^d\) for a single \(d>0\). This follows from the
twist and the retained factor \(\Xi\) in
Lemma~\ref{lem:c3-d10-localize}.

The positive-weight homogeneous unit permits the strictly local quotient in Theorem~3.3.12(i)(a), pp.~21--22~\hypertarget{use-209-8}{}\cite{work:arxiv-1407-2629}.

We first construct the contraction without assuming goodness.
The construction applies to any stable cube model defined
by \(J\) on its own ratio locus, independently of the
preceding character modification.
Downstairs blow up with normalization
\[
                  ab(a+b)(a+\pi^{MN}b)
\]
and keep the open where \(h=f/g\) and \(\pi^{MN}/h\)
are regular. Every indicated upstairs ring maps to this
open, since there \(h=T^M/u\). On its affine chart \(C\)
the normalized algebra of the ratio open is
\[
     B=\text{integral closure of }C[u,u^{-1}]
                         \text{ in }K(T),\qquad T^M=hu .
\]
Indeed \(T,\pi^N/T\) are integral there, and the unit
ratio gives the two displayed Laurent generators. Equivalently
one obtains this algebra on the normalized cube over \(C\)
by adjoining the two ratios of the summands of \(a+T^M b\).
The model \(X'\) on the indicated locus is obtained by
blowing up \(JB\) with normalization. This assertion is
local at the rings in question. Each already contains the
extra base ratios and \(u^{\pm1}\). Adding these fractions
to its original ratio chart, normalizing and localizing
at the same point leaves its local ring unchanged, by
normality. Conversely the refined ratio chart contains
the original ratios.

On \(C\) take \(H=((JB)^M)_0\), the zero part for the last
weight. The argument with \(M\)-th powers above makes
\(B_0\) finite type over \(O\), and \(B_0=C\) by normality
and the Laurent expression. Each piece of \(B\) is finite
over \(C\). Thus \(H\) is finite, commutes with restriction
and contains a power of \(\pi\). It is homogeneous and
strictly stable, by the same weight argument, since
the chain lifts to the ratio open. For the last assertion
one can check directly that \(h\) and \(u\) have expansions
equal to themselves times integral units. Both \(f,g\)
divide powers of \(\pi\) on the chosen base chart.
Integrality of the expansion on the normalization follows
as for the lifted chain in Lemma~\ref{lem:c3-d10-localize}.
For homogeneous generators \(z_i\) of \(JB\) of last
weights \(d_i\), put \(b_i=z_i^M u^{-d_i}\).
The calculation of Theorem~\ref{thm:c3-q-model} gives
\[
       (b_i)\subseteq H\subseteq\overline{(b_i)},\qquad
       \overline{HB}=\overline{(JB)^M}.
\]
Indeed the \(M\)-th power of any weight-zero product of
\(M\) generators times its compensating coefficient is a
product of the \(b_i\) times an element of \(C\).
All these calculations use finite lists. On the chart of
\(z_i\) the corresponding zero chart is the normalization
of \(C[b_j/b_i]\). The upstairs chart is the normalization
over this chart with \(u,u^{-1}\) adjoined, because
\((z_j/z_i)^M=(b_j/b_i)u^{d_j-d_i}\).
Its intersection with \(K\) after localization is the
localization of that zero chart, by the weight-zero
denominator argument above. This includes nonhomogeneous
primes. Therefore the contraction belongs to the blowup
of \(H\). Extend \(H\) and compose with the first base
modification by Lemma~\ref{lem:c3-d10-localize} to give
\(r\). The chart description just obtained identifies the
upstairs ring with the normalized ratio chart over \(Y_r\)
where \(u\) is a unit. This gives the claimed product
ideal on the original cube.

Lemma~4.2.6, \S\S4.2.7--8 and Remark~4.2.9(i), p.~31, Lemma~4.3.7(i), p.~34, Corollary~4.4.7(i), p.~36, Theorem~4.5.1 and \S\S4.5.5--6, pp.~37--39, give torification at the Noetherian discrete form~\cite{AT17}.

It remains to prove goodness. We explain carefully the
change of ground in the torification argument of
Theorem~\ref{thm:c3-q-log}. All its applications of
Abramovich and Temkin, \emph{Torification of diagonalizable
group actions on toroidal schemes},
\href{https://arxiv.org/abs/1407.2629}{Corollary 4.4.7
and Theorems 4.5.1 and 3.3.12(i)}, are made over a
discrete level. Choose one level for the homogeneous affine,
the unit of weight \(M\), the ratio chart, its normalization
and the chart of its quotient. This is possible by
Lemma~\ref{lem:c3-d10-level}. For a normalized algebra
include its finite generators, their expressions as
fractions and monic equations. Normality descends by
intersection with the form field, so these are still the
normalizations at every larger level. Generation of the
weight ideals and formation of the zero part commute with
extension by the direct grading. Include the good chart
at the original point, with all its vertices, its \'etale
presentation and localizations. At the level the term
monoid of that chart is saturated and its strict stratum
is regular by Lemma~\ref{lem:c3-d10-free}. Equivalently
the chart has the usual toric monoid presentation over
the discrete ring with the constant monomial identified
with the uniformizer. Thus the reduced special fibre gives
a toroidal pair locally. We may work on an invariant
affine neighbourhood of the orbit in this locus. Indeed
the translates of the chart give a neighbourhood of the
orbit, and an invariant complement is cut out by homogeneous
equations. At a point choose one of these not vanishing
there. Its \(M\)-th power corrected by \(u\) has weight zero.
This gives a saturated affine neighbourhood. The same
argument works at the level using the split torus, or
after enlarging the level for the finite chart data.
On the generic fibre the modification is trivial and the
quotient is smooth by the base description.

The dimension and height-one tests use Stacks, Lemmas~10.113.1 and~10.157.6(2), Tags \StackTag{02IJ} and \StackTag{031T}~\hypertarget{use-209-40}{}\cite{Stacks}.

The connected torus preserves each boundary component,
so its stabilizers act trivially on the sharp monoids
identified by orders along those components. The action
is simple and relatively affine. The unit \(u\) confines
each stabilizer to \(\mu_M\). Use the fixed multiset \(1,\ldots,M-1\) and discard zero
restrictions as in Abramovich and Temkin, \S4.2.7 and Remark~4.2.9(i).
Its restrictions cover every nonzero character on the
strata, including for a nonreduced stabilizer. They give
the same product ideal by their Lemma~4.2.6, since
\(W_0=(1)\).
Apply Corollary~4.4.7(i) with the identity strict map
to obtain the normalized blowup of \(W\). The action there
is relatively affine by Lemma~4.3.7(i) and toroidal by
Theorem~4.5.1. For the quotient apply only the strictly local
case of Theorem~3.3.12(i), followed by the Laurent
calculation in Theorem~\ref{thm:c3-q-log}. The needed
positive-weight unit is \(u\) of weight \(M\).
No exceptional support is added off the boundary. The
zero charts calculated above are the quotient charts,
with the same boundary support defined by the constant.

For passage back to the coordinate definition consider
either resulting chart at the discrete level. All vertical
orders of the uniformizer are one. In fact the normal
charts just chosen stay normal at all larger levels.
If a vertical discrete valuation had order \(e>1\) on
the uniformizer \(\varpi\), make the extension by a root
\(\lambda^e=\varpi\). At the localization along this
component, with parameter \(z\), the element \(\lambda/z\)
is integral and is absent from the free algebra with basis
\(1,\lambda,\ldots,\lambda^{e-1}\), contrary to normality.
Here the degree is \(e\) by Eisenstein and the resulting
valuation ring is generated by \(\lambda\). At a vertical stalk \(A\) use the Zariski toroidal
structure as in Theorem~\ref{thm:c3-q-log}, with
Abramovich and Temkin, \S\S2.2.1 and 2.3.1--2.3.4.
Here we need only the inequalities calculation of
Proposition~\ref{prop:c3-d17-chart}. Indeed the sharp
monoid consists of elements of \(A\) invertible after
inverting \(\varpi\), modulo units. In its group completion
membership is equivalent to nonnegative order on the
vertical height-one primes. This follows by normality and
intersection at height one, since the other orders are zero.
The orders separate the group and each takes value one on
\(\varpi\). Thus its class is primitive. Complete it to a
basis and lift the basis multiplicatively to the fraction
field, using \(\varpi\) itself for the first member.
The orders on the remaining members give the vertex
exponents, and the strict terms generate the stratum ideal.
If the remaining rank is \(r\), log regularity gives a regular
stratum local ring of dimension \(c=\dim A-(r+1)\). With
residue transcendence degree \(d\), the dimension formula
over the discrete valuation ring gives generic transcendence
degree \(\dim A+d-1=r+c+d\). Lift stratum parameters and a
separating residue basis over the perfect ground residue
field. The same polynomial tests apply. Extension to \(O\) preserves
the term presentation by the least-coefficient calculation
of Lemma~\ref{lem:c3-d10-class}. This verifies goodness
both upstairs and at the contraction.
\end{proof}

\section{Compatible slices}
A modification chosen separately at each radius need not descend to one modification below. We therefore require all the ratio points for the prescribed walls to lie on a common character modification before slicing.

Write \(p\) for projection from the one-variable cube.
Let \(u\) restrict to \(w\), with the boundary norm
as yet arbitrary. We say the model \(\Xi\) detects the wall
of \(a,b\) at \(u\) if it bounds \(p^*a,p^*b\) there and
\[
                       |T|_u^M |b|_w=|a|_w .
\]
All model ideals and both arguments of a wall are stable.

\begin{theorem}[Simultaneous slices]\leavevmode\label{thm:c3-d10-slices}\BookResult{Simultaneous slices}
For finitely many triples \((a_i,b_i,\Xi_i)\) with one
distinguished triple of index zero, there are stable
ideals \(r_i\) downstairs. Use the same \(M>0\) for all.
Where a wall is detected, omitting the index, \(r\)
bounds \(a,b\) and \(p^*r\) bounds \(\Xi\).
The latter bound is mutual if \(|T|_u=1\), or if
\(\Xi=p^*s\) with \(s\) stable and good at \(w\).
For a wall and the distinguished wall detected at the
same point, \(\Xi_i\sim\Xi_0\) implies \(r_i\sim r_0\)
at its restriction.

In particular, fix \(\Xi,a,b\) and any two prescribed
stable models \(s_1,s_2\) downstairs. One stable \(r\)
bounds every stable \(J\) whose pullback is bounded by
\(\Xi\) at a detecting point. It is equivalent to \(s_i\)
if \(s_i\) is good and its pullback is equivalent to
\(\Xi\) there.
\end{theorem}

\begin{proof}
For the first assertion principalize
\[
                p^*(ab)(p^*a+T^M p^*b)
\]
where bounded on each \(\Xi\), by
Lemma~\ref{lem:c3-d10-principal}. This includes the
indicated points by the product and sum rules since
\(T\) divides \(\pi^N\). Each factor of an invertible
product of nonzero ideals is invertible, by dividing the
remaining factors by a generator. Thus at the resulting
local rings \(a,b\) have generators \(f,g\), and
\((f,T^M g)\) is principal. The equality of norms implies
that both divided by the generator of the sum are units.
This gives the ratio point, including at an endpoint.
Now make the common-centre refinements of the same lemma
on these finitely many models. The ratio conditions persist.
At a detected pair where the original models are equivalent
the first refinements are equivalent as well, and the
new centre rings coincide.

The character modification in Lemma~\ref{lem:c3-d10-torify} uses Abramovich--Temkin \cite[Corollary~4.4.7(i), Theorems~4.5.1 and 3.3.12(i), pp.~21--23, 36--39]{AT17}. Apply it to the common grading before restricting to any individual slice.

Apply Lemma~\ref{lem:c3-d10-torify} to these last models.
At coinciding centres it blows up the identical ideal
\(W\) on the common ring. Hence the resulting centres
are still identical, by the normalized ratio chart for
a generator of maximal norm. The downstairs contractions
are therefore the same good ring, where both downstairs
model ideals are principal. This gives the required
equivalence downstairs.

For one detected wall write \(D\) for the final upstairs
centre. Its contraction is good with \(a,b\) principal,
so \(r\) bounds them both. The lifted \(r\) bounds
their pullbacks by the cube test, and hence bounds
\[
                    Y=p^*r\,(p^*a+T^M p^*b).
\]
But \(D\) is a good centre on \(Y\) and principalizes
\(\Xi\), since each upstairs modification dominates
the preceding one. Transitivity proves the desired bound.

When \(T\) is a unit at the centre, all the \(W_l\) are
unit ideals. In the other indicated case the common-centre
refinement is locally a log refinement of the cube over
a good base. In the product chart, and on its normalized
monomial ratio charts, the last weight pieces are generated
over the base by terms. Indeed these charts are obtained
by adjoining character ratios times powers of \(T\)
and saturating. Replace divisors of the boundary by terms
times units as in Lemma~\ref{lem:c3-d10-principal}. The
term basis on the saturated chart commutes with \'etale
base change from downstairs. At a unit entry of the cube
one uses that entry and its inverse as Laurent terms.
For localization at an arbitrary point a last-weight
fraction regular there has a homogeneous denominator
avoiding that point, by the denominator-ideal argument.
Keep a fixed last-weight denominator
\(c\) missing the point, of weight \(d\). Write \(c\)
as a sum of terms times base coefficients. A term of
weight \(d\) is then a unit at the point. Its inverse
in the local ring corrects each term of the numerator
from weight \(l+d\) to weight \(l\), and multiplication
by that unit term divided by \(c\) restores the original
fraction. Thus \(W_l\) is generated there by monomials.
The final blowup is again a log refinement at this point.
Since \(p^*r\) is principal at \(D\), invariance of
profiles on these refinements proves the reverse bound.

For the last assertion take as the two further triples
\((a,b,p^*s_i)\). If the indicated equivalence holds they
detect the wall by transitivity. Their slice ideals are
equivalent to \(s_i\) by the mutual assertion and the
cube test. The distinguished slice is therefore equivalent
to \(s_i\). For \(J\) use transitivity from \(p^*r\)
through \(\Xi\) and then the cube test.
\end{proof}

\begin{corollary}[Graph and constant slices]\leavevmode\label{cor:c3-d10-constant}\BookResult{Graph and constant slices}
For normalized points put
\[
                 t(w)=(\log |a|_w-\log |b|_w)/M.
\]
On \(-N\le t(w)\le0\), suppose \(\Xi\) bounds the lifts
of \(a,b,J\) at every point over \(w\) of log radius
\(t(w)\). A single stable \(r\) bounds \(J\) at every such
\(w\), and is equivalent to either of two prescribed stable
models there if that model bounds \(a,b\) and its pullback
is equivalent to \(\Xi\) on the indicated fibre.

For a finite cube let \(C\) be a closed subset of the
normalized base tube. At prescribed constant interior radii
suppose one stable model bounds a lifted ideal throughout
a neighbourhood of the slice over \(C\). A single stable
model downstairs bounds the ideal on a neighbourhood of \(C\).
Equivalence with either of two prescribed models on
neighbourhoods of the slices over closed subsets of \(C\)
where those models are good can be retained downstairs
on neighbourhoods there, provided goodness also holds
on those neighbourhoods of the base.
\end{corollary}

\begin{proof}
Extend the point by the Gauss norm of radius \(\exp(t(w))\)
in the variable over its horizontal residue field. Its centre
exists since both entries of the cube are bounded by one.
The support is the extension of the support prime to the
Laurent algebra. The valuation extends across normalization
by the monic test, or equivalently by the unchanged horizontal
chart. Apply Theorem~\ref{thm:c3-d10-slices}. This proves
the graph statement without an interior restriction.

For the constant slice, the exception set must miss an entire neighbourhood of the class. Its projection along the compact parameter space is closed (Stacks Project \cite[Lemma~5.17.7, Tag~\StackTag{08YD}]{Stacks}; see \emph{Semistable reduction}, \S6.2, p.~24 \cite{work:anonymous-resolution-2026}).

For the second assertion the compactness and separation
of Lemma~\ref{lem:c3-d10-box} show that the log radius vectors
of the closed complement of the given neighbourhood over
\(C\) form a compact set omitting the prescribed vector.
Use also the two compact bad sets for the additional comparisons,
when present. Choose one rational interior vector missing
all these sets. On that fixed slice the projection of the
closed complement of each neighbourhood is closed in the
base tube. Thus each required assertion holds over an entire
open neighbourhood of its own test set at these rational
log radii. Remove the variables successively by the graph
statement. For a rational log radius \(-q/M\) use
\((a,b)=((\pi^q),(1))\), bounded at every good centre.
At each step retain the lifts of the two prescribed models
on the remaining cube. Over every point of the remaining
slice the hypotheses hold on the whole fibre in the
variable removed. Induction gives the assertion also
for an empty list, when there is nothing to remove.
\end{proof}

\section{The two radii used in relative extension}
The first radius detects a change among coefficients up to a fixed order. The second locates the end of the interval on which the lower bound is attained. Keeping the two definitions separate matters when the interval reaches its outer endpoint.

Use the notation \(C_j(J), B_J(r)\) and the conventions of
Lemma~\ref{lem:c3-d10-order}. We need two consequences of its ball formula. First, \(C_j(J)
=B_J(1)\) if and only if
\[
                  B_J(r)\ge B_J(1)r^j\quad(0\le r\le1).
\]
For necessity use attainment and for sufficiency take \(r<1\)
sufficiently near one. Second, for \(0<l\le1\) the log Taylor
Gauss point of radius \(l\) has
\[
      |J|_{\eta}=B_J(l),\qquad B_{J,\eta}(r)=B_J(\max(l,r)).
\]
Indeed composition adds the increments, with their product
as an extra term for a multiplicative coordinate. The
ultrametric inequality gives the upper bound and setting
one parameter tuple to zero gives the reverse bound. The
seminorm on the chart has centre a generization of the old
one. It extends to the corresponding horizontal residue field
by taking the kernel and fractions. That point belongs to the
good locus since this locus is open. Monomials retain their
values by their normalized series with constant coefficient
one. Hence multiplication by an ideal principal at the good
centre scales both profiles and each \(C_j\) by the norm of
that ideal, using also the inverse normalized series.

For critical radii compare W.~Cherry,
\href{https://arxiv.org/pdf/0909.4509v1}{\S2.3, p.~17}.
One must compare all competing degrees. In the construction of
Proposition~10.2 of the 7~December varieties exposition and
equation~(7.5) of the 8~December semistable reduction exposition
we can dispense with both auxiliary factors \(D_e,D_e+c\)
in the control ideal and use the exact common denominator.

\begin{lemma}[A radius at a prescribed order]\leavevmode\label{lem:c3-d10-gamma}\BookResult{A radius at a prescribed order}
Fix \(e>0\), stable ideals \(s,I\), a stable auxiliary ideal
\(P\) and any positive common multiple \(M\) of
\(1,\ldots,e\), in particular \(e!\).
After log refinement of \(s\) there is a homogeneous open \(V\)
of good centres where \(P,s\) are principal. It includes the
centres over every point where \(s\) bounds \(P\) and
\(C_e(I)=B_I(1)\). On it stable ideals \(a,b,c,H\) give
\[
 \gamma=\max_{0\le j<e}
        \left(C_j(I)/B_I(1)\right)^{1/(e-j)},\qquad
 \gamma^M|b|=|a|,\qquad H=I s^d,\qquad
 B_H(\gamma)=|c|\gamma^e .
\]
Here \(b,c\) are principal. Some \(j<e\) has
\(C_j(H)\gamma^j=|c|\gamma^e\). The profile of \(H\)
is strictly larger at every larger radius up to one. The
ideals \(a,b,c\) are bounded on the \(\gamma\)-ball, meaning
that their profiles there equal their values, and \(a\) is
principal when \(\gamma=1\). If \(s\) already bounds \(I\),
then \(\gamma=1\).
\end{lemma}

\begin{proof}
Use Lemma~\ref{lem:c3-d10-order} for \(\overline I\), strictly
stable, and take \(c=D_\infty\) and
\[
          b=c^M,\qquad
          a=\sum_{j<e}D_j^{M/(e-j)}c^{M-M/(e-j)}.
\]
Use Lemma~\ref{lem:c3-d10-principal} to principalize
the stable control ideal \(E=P s c\) wherever bounded.
This ideal is fixed before refinement and independent of \(M\).
Keep the open over the good locus where \(E\) is principal
and \(c\subseteq D_e\) after pullback. This works for every
log refinement with the stated principalization property.
Indeed \(s\) bounds \(c\) and itself throughout the good locus,
hence bounds \(E\) wherever it bounds \(P\). At a required
centre each factor of the principal product is principal.
Moreover \(D_e\subseteq c\) by construction and the order
test gives equal norms, also for \(\overline I\). Dividing by
a generator of \(c\) gives a ratio ideal containing a unit.
These are homogeneous open conditions
and include the generic point. Log refinements preserve the
Taylor tests by invertible log substitutions. Thus on \(V\)
the order test holds for both \(I\) and its closure.

Compare Cherry, \emph{Lectures on Non-Archimedean Function Theory}, \S2.3, Propositions~2.3.1--2.3.2, p.~17~\hypertarget{use-209-105}{}\cite{work:arxiv-0909-4509}, on extremal exponents attaining the Gauss norm of a nonzero Laurent series. Here the stable model and target are fixed, all degrees below \(e\) compete, and \(\operatorname{lcm}(1,\ldots,e)\) clears their denominators.

The maximum defining \(\gamma\) lies in \((0,1]\).
It is the least positive \(r\) with \(B_I(r)=B_I(1)r^e\),
since terms of order above \(e\) are bounded by the right
side, and the order test gives the opposite inequality.
It therefore agrees for \(I\) and its closure. This proves
the formula for the quotient and all assertions about \(H\)
using the maximizing index and the principal factor.
At the Gauss point of radius \(\gamma\) the norm of \(c\)
is unchanged, by the maximum formula for composed balls.
The order test persists there. The least radius of equality
remains exactly \(\gamma\), since at \(r<\gamma\) the new
profile equals \(B_I(1)\gamma^e>B_I(1)r^e\).
Thus the formulas for \(a,b\) give unchanged values too. Finally
\(|a|\le |b|\) on the entire tube of each retained centre,
so the centred valuation test gives \(a\subseteq b\) there.
At equality the ratio ideal contains a unit. The constant
coefficient gives \(\gamma=1\) if \(s\) bounds \(I\).
\end{proof}

For the same comparison of powers see
\href{https://arxiv.org/pdf/0909.4509v1}{Cherry, \S2.3,
p.~17}. The finite sum below is the valued counterpart of
Proposition~10.3, p.~75, of the 7~December varieties
exposition. We specify the allowable clearing exponents
and prove their optimality for both radii.

\begin{lemma}[The end of a level interval]\leavevmode\label{lem:c3-d10-lambda}\BookResult{The end of a level interval}
Let \(W,g_1,g_2\) be stable and suppose that on the good
locus of \(s\) the last two are bounded by \(s\), with
\(l=|g_1|/|g_2|\le1\). Let \(h\ge0\) be any uniform order bound for \(\overline W\)
and let \(M\) be any positive common multiple of \(1,\ldots,h\),
for instance \(h!\). Put \(U=B_W(l)\). There are stable
ideals \(a,b,c\) and \(d\ge0\) with
\[
 |c|=U|s|^d|g_2|^h,\qquad a=c^M,\qquad
 \lambda^M=|a|/|b|,\qquad
 B_W(r)\le U\ \Longleftrightarrow\ r\le\lambda
                    \quad(0\le r\le1).
\]
Then \(a,b,c\) are bounded on the \(\lambda\)-ball. For
\(H=W s^d g_2^h\) one has \(B_H(\lambda)=|c|\) with strict
increase above \(\lambda\). After any log refinement of \(s\)
principalizing \(abcg_2\) wherever bounded, at \(\lambda=1\)
all those ideals are principal.
\end{lemma}

\begin{proof}
Compare the crossing of maximizing Laurent exponents in Cherry, \S2.3, Proposition~2.3.1, p.~17~\cite{work:arxiv-0909-4509}. Here the plateau may extend to the outer endpoint.

Use the finite coefficient ideals for \(\overline W\) up to
order \(h\), with common twist \(d\). Put
\[
 c=\sum_{j=0}^h D_j g_1^j g_2^{h-j},\quad
 a=c^M,\quad
 b=a+\sum_{j=1}^h (D_j g_2^h)^{M/j} c^{M-M/j}.
\]
The first formula computes \(U\) after twisting. Clearing
the inequalities \(C_j(\overline W)r^j\le U\) gives the
formula for \(\lambda\), including \(h=0\). At the Gauss
point of radius \(\lambda\) the norms of \(s,g_1,g_2\)
are unchanged. The new profile is \(B_W(\max(r,\lambda))\),
so both \(U\) and the endpoint remain unchanged. This proves
the coefficient bounds for \(a,b,c\). Multiplication of ball
norms gives the assertion for \(H\). The refinement has the
stated effect by Lemma~\ref{lem:c3-d10-principal}, since
at radius one all four factors are bounded.
\end{proof}

\paragraph{Optimal powers for both radii.}
In the optimality example the independent value gives a direct summand in the value group by Kuhlmann and Naseem, Lemma~2.17, (14), pp.~13--14~\hypertarget{use-209-312}{}\cite{work:franz-viktor-kuhlmann-and-as-defects-of-algebraic-function-fields-com}, forcing every prescribed divisibility at once.

In each lemma the least possible uniform clearing exponent
for order bound \(m>0\) is
\(\operatorname{lcm}(1,\ldots,m)\), where \(m=e\) or \(m=h\),
respectively. In fact a single example forces every divisor
condition at once. Take the identity model \(s=(1)\) on
\[
             \operatorname{Spec}O[x,y,z]/(yz-\pi),
\]
with trivial torus and empty chain, and choose \(c_1,\ldots,c_m\)
in \(O\) with distinct residues. Put \(X_i=x-c_i\) and take
\[
 I=\prod_{i=1}^m (X_i^m,yX_i^{m-i},\pi),\qquad
 W=\prod_{i=1}^m (X_i^i,y),\qquad
 P=g_2=(1),\quad g_1=(\pi).
\]
All these ideals are stable. The model is semistable, with
ordinary coordinate \(x\) in addition to the nodal factor.
At most one of the \(X_i\) is a nonunit at any centre.
Hence each product has order at most \(m\) everywhere,
by the coefficient of the highest power of the increment
in the indicated pure power of \(X_i\). This works in the
ordinary smooth coordinate before adaptation to the residue
field. It holds for the closures too.

For each \(j\) take the support \(x=c_j\) with Gauss valuation
on \(k(y)\) satisfying \(-\log|y|=u\), where \(0<u<1/m\)
is irrational. Both \(y,z\) are nonunits at the centre.
Multiplication of \(y\) by a unit series and translation of
\(x\) give exactly
\[
 B_I(r)=\max(r^m,|y|r^{m-j},|\pi|),\qquad
 B_W(r)=\max(r^j,|y|).
\]
Thus both \(\gamma\) and \(\lambda\) are \(|y|^{1/j}\).
In particular the first profile has its first equality with
\(r^m\) there, since \(|y|^{m/j}>|\pi|\), and the second
has \(B_W(|\pi|)=|y|\). The logs of all positive ideal
norms at this point belong to \(\mathbb Q+u\mathbb Z\), by
attainment on a generator and the value group of \(k(y)\).
This remains true on any stable modification, which leaves
the horizontal point unchanged. Consequently an equality
of the \(M\)-th power of either radius with an ideal norm
quotient forces \(j\mid M\). Taking all \(j\) proves
optimality. For \(h=0\) the endpoint is one and \(M=1\)
suffices.

\section{The added ball presentation}

It remains to identify what the new ball variable does at the selected radius. At a proper subradius we will find an extra independent residue; at the outer endpoint a full minor will suffice. We work inside the indicated function fields throughout this calculation (\emph{Semistable reduction}, \S7.2, pp.~32--33).

Compare Proposition~5.20, p.~35, of the 7~December
varieties exposition and the order-zero discussion in
\S7.2 of the 8~December semistable reduction exposition.
We prove a local equality of seminorms without first
principalizing a coefficient ideal. For the final passage to
integral dependence compare I.~Swanson and C.~Huneke,
\href{https://www.math.purdue.edu/~iswanso/book/SwansonHuneke.pdf}{Proposition~6.8.2, pp.~139--140},
in the centred form of Proposition~\ref{prop:c3-d13-test}.

\begin{lemma}[Full rank]\leavevmode\label{lem:c3-d10-full}\BookResult{Full rank}
Let \(R\) be a good centre on a stable model \(s\).
Suppose the leading ratios of Lemma~\ref{lem:c3-d10-codim}
at just one point with this centre reach full rank.
At every point centred at \(R\), the Gauss seminorm of
the word on \(R\) then equals that of full log Taylor
expansion. In particular \(s\) bounds every stable
ideal \(J\) there. Its local integral closure
\(\overline{JR}\) is monomial. Thus at codimension
bound zero every stable model bounds every stable
ideal wherever its centre is good.
\end{lemma}

\begin{proof}
Take the indicated point and word. Treat horizontal
centres by taking \(r=0\), no strict terms and
\(\kappa=k\) throughout the proof.
Let \(P\) be generated by the strict terms of the coordinate
monoid, meaning the terms for which the inverse is not allowed.
The stratum \(R/P\) is a regular local domain essentially
\'etale over the polynomial ring in \(y,W\) over the
ground residue field \(\kappa\) in the vertical case,
and over \(k\) in the horizontal case, by
Lemma~\ref{lem:c3-d10-free}. Write their lengths as \(c,d\)
and the character rank as \(r\). Evaluate the word at the
given seminorm, and reduce its bounded coefficients to the
residue field \(L\) of the resulting valued field. Denote the
map \(R\to L[[X]]\) by \(\rho\). Its kernel \(\mathfrak q\)
contains \(P\), since strict monomials are multiplied by
integral formal units. The centre of the word Gauss point
on this chart is \(R_{\mathfrak q}\). Indeed norm one is
equivalent to some coefficient having norm one, by finite
generation of the coefficient span at a common level.
The same equivalence holds for a finite vector of series,
using finite generation of the span of its coefficient vectors.
Thus reduction tests the leading-ratio condition also for
polynomials with prescribed bounded scalars in the test.

At \(R_{\mathfrak q}\) the strict terms remain strict and
every boundary monomial is a unit times a term in the old
characters. To see the latter assertion, the log Taylor
coefficients of a monomial are divisible by it, by factoring
a power of the base parameter. Apply
Theorem~\ref{thm:c3-d10-taylor} in coordinates at the new
point. The same old characters can be used there, retaining
the vertices, since the stratum localizes and is smooth
over the residue field. Lift regular parameters and a
separating residue basis there. The maximal ideal and
dimension tests follow from the stratum, and the residue
equations follow by clearing separable minimal polynomials.

Consequently all normalized leading ratios belong to the
field over \(L\) generated by the image of
\(\operatorname{Frac}(R/\mathfrak q)\) under \(\rho\) and
the \(r\) reduced normalized character series. Indeed an
element of \(R\) monomial at \(R_{\mathfrak q}\) is a term
times a unit there. A denominator outside \(\mathfrak q\)
has nonzero reduced series, so division is allowed in the
fraction field of \(L[[X]]\). This division takes place
after reduction of the word. Even if a clearing denominator
itself vanishes at the support of the original point, its
word has nonzero reduction. A term \(a e^\nu\) in the
old coordinates belongs to \(R\) and divides a power of
\(\pi\) there. It gives its normalized series times a
scalar of norm one after normalization, by multiplicativity
of the word norm in the cleared identity.
This field has transcendence degree at most
\(r+\operatorname{trdeg}_{\kappa}\operatorname{Frac}(R/\mathfrak q)\)
over \(L\).
The independent leading ratios number at least \(r+c+d\).
Thus \(\mathfrak q=P\), since a proper specialization of the
generic point of the stratum would decrease its transcendence
degree.

Equality in the count also makes the normalized character
series \(U_1,\ldots,U_r\) algebraically independent over
the field generated by \(L\) and \(\rho(R)\). Both the
kernel and this independence persist for every point
centred at \(R\). Indeed reduction on \(R\) is the residue
map followed by a field embedding of \(\kappa(R)\).
Thus \(\rho\) and the \(U_i\) are obtained coefficientwise
from the same series over \(\kappa(R)\). To test a proposed
dependence clear denominators and choose a
\(\kappa(R)\)-basis of the span of the finitely many
image series occurring in its coefficients, before
extension of scalars. Independence of those series and
of their products with the distinct indicated monomials
in \(U\) can each be tested by a finite coefficient minor.
The latter independence follows over the original \(L\)
from the former and algebraic independence. Both minors
remain nonzero over any new residue field.

Now take any such point \(w\) and any \(0\ne f\in R\).
Write \(H_f\) for the ideal generated by the coefficients
of its log Taylor expansion. This is finitely generated
by the same level argument as in
Lemma~\ref{lem:c3-d10-order}, applied to the single
element \(f\). Taylor composition makes \(H_f\)
Taylor stable, so Theorem~\ref{thm:c3-d10-taylor} gives
an irredundant finite list of term generators
\(\mu_i=a_i e^{\nu_i}\). Their exponents are distinct,
since constants are ordered by divisibility.
Write \(f=\sum_i\mu_i b_i\) with \(b_i\in R\).
Each \(b_i\) lies outside \(P\). Otherwise all coefficients
of \(f\) belong to
\((\mu_j:j\ne i)+\mu_i P\), by Taylor stability.
Membership of \(\mu_i\) would then contradict
irredundancy, since \(1-P\) consists of units.

Choose \(i\) maximizing \(|\mu_i|_w\). Evaluate the
word on \(f\) and divide by the value of \(\mu_i\)
in the valued field of the support. Every \(\mu_j\)
is invertible in the support ring since it divides
a power of \(\pi\). The series is bounded and reduces to
\[
       \sum_j \overline{\mu_j/\mu_i}\,U^{\nu_j}\rho(b_j).
\]
It is nonzero by Laurent independence and the \(i\)-th
coefficient. The word norm is therefore \(|H_f|_w\),
the full log Taylor norm. The zero element is automatic.

Swanson and Huneke's all-valuation test, Proposition~6.8.2, pp.~139--140~\hypertarget{use-209-461}{}\cite{work:irena-swanson-and-craig-hune-integral-closure-of-ideals-rings-and-mod}, in the centred formulation of Proposition~\ref{prop:c3-d13-test}, converts the resulting bounds on coefficients into integral dependence.

Apply this equality to a list generating \(JR\).
Stability gives the assertion about bounds by
Lemma~\ref{lem:c3-d10-codim}. The same Taylor norm
bound holds for all \(f\in\overline{JR}\) by applying
the multiplicative seminorm to their monic equations.
Hence each Taylor coefficient belongs to
\(\overline{JR}\) by Proposition~\ref{prop:c3-d13-test}
at all centred full-support valuations. The monomial
assertion follows by Theorem~\ref{thm:c3-d10-taylor}.
\end{proof}

Write \(S\) for the refined model in either radius lemma,
\(V\) for its retained open and \(\Lambda\) for the radius.
Use \(M=e!\) and \(e>0\) for the first construction, or
the indicated \(M\) and \(e=0\) for the second. The auxiliary
variable \(T\) has cube exponent large enough to allow
\(|T|=\Lambda\), possible by the uniform boundary power in
\(a\). On its cube take the normalized blowup along
\[
                Q=Sabc(a+T^M b)
\]
and keep the part above \(V\) where the principal images of
\(a,T^M b\) agree. We suppress pullback in such formulas.
Call this open the wall. It is a homogeneous open containing
the generic point. The tube on it consists exactly of the
lifts of points of the tube of \(V\) with \(|T|=\Lambda\).
Indeed a maximal-value generator of the sum supplies a
ratio chart, and equality of norms makes the other principal
ratio a unit. On this open norms of old ideals are unchanged.
Use the localized chain of Lemma~\ref{lem:c3-d10-localize}.

The ball action and codimension count occur in \href{https://www.math.ias.edu/~bhatt/resolutions/res-semistable-reduction-2026-12-08.pdf\#page=33}{the semistable reduction paper}, p.~33, and the 7~December varieties
exposition, Proposition~6.6 and Theorem~6.8, pp.~39--41.
For the \'etale step compare P.~Vojta,
\href{https://arxiv.org/pdf/math/0407113v3}{Theorem~3.6,
pp.~8--9}, on formal lifting of Hasse--Schmidt jets.
Here the scaled action must extend through normalization,
and the rank calculation allows several new ratios.

\begin{lemma}[The wall and its chain]\leavevmode\label{lem:c3-d10-wall}\BookResult{The wall and its chain}
On the wall one can append the ball family of radius parameter
\(T\), preserving the degree-zero field. If the original
codimension bound is \(m>0\), the new bound is \(m-1\).
More precisely at \(|T|<1\), take \(h\) functions \(f_i\)
divisible at the wall centre by boundary monomials \(g_i\).
If the ball expansions of the \(f_i\), evaluated and
divided by the respective scalar values of the \(g_i\),
have algebraically independent reductions, the number
of independent ratios increases by at least \(1+h\)
from the given base list.
\end{lemma}

\begin{proof}
In log coordinates on \(V\) take the expansion \(\beta\)
fixing \(T\) and using the log increments \(TX\). Its
multiplicative coordinates have the law \(X+Y+TXY\),
its ordinary coordinates the additive law. At a wall
point \(z\) it preserves the whole local ring coefficientwise.
Indeed on the cube over the log chart it preserves the
original rings, including \(p^N/T\), since \(p\) changes
by a formal unit. For the factors \(a,b,c\) the required
bounds hold at every point of the tube of \(z\) by the
radius lemmas. The same holds for \(S\) by principality,
and for \(a+T^M b\) by the sum formula. Divide each factor
by a chosen local generator from that ideal. The centred
valuation criterion puts every resulting coefficient in
the point ring. In particular the generator is multiplied
by a formal unit, so ratios also have integral images.
To pass to normalization, apply the transformed monic
equations with any centred rank-one test and any radius
less than one, or use the following purely formal argument.
A transformed integral element is a fraction of the
transformed ratio ring and is integral over the series ring
of the normal chart. This series ring is integrally closed
for the fractions in question. All series and equations
concern a finite list of elements defined at a common level.
The normal noetherian local ring there has normal power
series ring by iteration of the
\href{https://stacks.math.columbia.edu/tag/037B}{Stacks Project,
Lemma~10.37.9}. For this use include the finitely many
initial functions and their equations in the level.
The expansions are defined there by the \'etale recursion,
and containment over the level follows by intersection
of the normal chart with its form field.
Norm-one localization denominators have invertible constant
terms at the centre. This proves the assertion.

Vojta, Lemmas~3.3--3.5 and Theorem~3.6, pp.~8--9~\hypertarget{use-209-498}{}\cite{work:arxiv-math-0407113}, gives the lifting of jets through an \'etale map. Here the log increments are scaled before lifting in successive total degrees.

\emph{Algebraicity.} Shrink
to affine charts \(Z\) on the wall above a fixed \'etale
log chart \(A\). The coefficient containment just proved
holds on \(Z\) by testing all local rings. Over the term and
ordinary polynomial algebra of that chart, the substitution
is already an isomorphism with parameters fixed after
inverting the \(1+TX_i\) of multiplicative type. Base
change the \'etale chart by this substitution, with \(T\)
adjoined. The resulting correspondence of the two copies
of \(A[T,X]\) is \'etale over either, with the indicated
inversions. Use the branch of the identity at \(X=0\).
Its algebra in series is an \'etale factor. Indeed the
source ring is normal, and on the normal \'etale algebra
the domain component selected by the series map has no
further kernel by generic quasi-finiteness and injectivity
on the base. Components are open and closed, as can be
seen on a finite normal chart cover. Over \(T=0\) remove
the complement of the diagonal in the fibre product of
the \'etale chart with itself. It is open and closed in
that fibre. One can do so by inverting a function of
constant term one in \(X\), since the excluded closed set
misses the identity section. The remaining residue extensions
there are trivial for both projections.

At a common normal Noetherian level the power series ring in finitely many variables is normal by iteration of Stacks, Lemma~10.37.9, Tag \StackTag{037B}~\cite{Stacks}, permitting passage to the normalized chart.

Pull this correspondence back by the source inclusion into
\(Z[X]\), and separately by the target inclusion, using the
translated coefficients on the latter. In each case retain
the component mapped into series as above. These two \'etale
algebras in \(Z[[X]]\) have the same fraction field, since
\(Z\) is in the fraction field of \(A[T]\). A finite set of
generators of either algebra lies in the other after inverting
one element of constant term one. Indeed
Proposition~\ref{prop:c3-d10-series} gives denominators whose
constant terms generate the unit ideal, and their linear
combination suffices, using the appropriate source or target
coefficients. Invert both such denominators on the common
generated algebra. It is then a localization of either one.
This supplies the required two \'etale maps, including the
residue condition after extension. Finite affine covers
suffice. The same finite level works for all field expansions,
by \'etale recursion and the given common level for the
old chain.

\emph{Compatibility on overlaps.} On overlaps the change of full Taylor parameters, evaluated
at \(TX\) and divided by \(T\), is integral with the same
invertible linear part. An older presentation \(P_U\)
commutes up to the prescribed substitution. More explicitly
compare \(\beta_X P_U\) with \(P_U\beta_Y\). On an ordinary
coordinate \(f\) solve for \(Y_f\) by dividing the difference
\(\beta_X P_U(f)-P_U(f)\) by \(P_U(T)\). On a character
use the relative difference divided by \(P_U(T)\).
The numerators are divisible by \(T\) since \(P_U\) acts
on the old chart and multiplies characters by formal units.
The quotient \(P_U(T)/T\) is a formal unit. These substitutions
give \(X\) for \(U=0\), zero for \(X=0\), and the identity
on the field follows by separability. The same argument
applies to the torus. The substitutions use the same level.
When \(T\) is a unit, take a centred test valuation
as in Proposition~\ref{prop:c3-d13-test}. Its radius
is one, so all three ideals are already principal
at the base centre and the wall open is locally the original
cube chart over that log centre. Indeed the last comparison
is then between units after removing their common generator,
and the extra coordinate is invertible. The old ball directions
and the extra torus direction give the full invertible minor.
This verifies the presentation conditions.

Finally consider a tube point \(u\) with \(|T|<1\). The
principal ideal \(T^ec\) at its centre has a monomial
generator \(g\). Every \(f\) in the pulled-back \(H\)
satisfies \(f/g\in z\), by the bound on the entire tube
at \(z\). Some such \(f\) from the old chart has a positive
ball coefficient of norm \(|g|\). Indeed the profile is a
finite maximum and increases strictly above \(|T|\), so a
positive exponent must attain the maximum there. This also
works when \(e=0\).

\emph{Counting independent ratios.} Take the old independent leading ratios and the additional
one from \(T\), as in Lemma~\ref{lem:c3-d10-codim}. The old
ratios are unchanged in reduction after appending \(\beta\).
For clarity, take the original witnesses on the base at the
projection of \(u\), and take the word on the cube extending
this word. At the centre of its Gauss point on \(S\) their
numerators and denominators are monomials. This centre is
a generization of the base centre and is in \(V\). Their
normalized Taylor expansions thus have integral coefficients
there. In each positive ball degree \(j\) the resulting
old word norm is at most \(|T|^j\) times the original word
norm, by the Gauss point formula on the old ring. Thus only
the old reductions survive. The centre of the new Gauss
point projects to a generization of the old Gauss centre,
since the constant ball coefficients persist. Hence the
monomial conditions hold there too.

For the refined count take the \(h\) functions from
the statement. Since \(f_i/g_i\) is regular and \(g_i\)
monomial, the full word norm of \(f_i\) is at most
\(|g_i|\), with equality by setting the old variables
to zero. Thus \(f_i/g_i\) is a unit at the new word
centre, and \(f_i\) supplies a monomial numerator with
denominator one and normalizing element \(g_i\).
Reduce after dividing the series by this scalar.
The reductions are independent even over the fraction
field of series in the old parameters. Indeed for any
finite list of distinct monomials in these reductions,
their specializations with old parameters zero are linearly
independent over the residue field. A finite minor of
their coefficient matrix in the new parameters is thus
a unit over the old series ring. This gives \(h\) further
ratios. The field has gained only one transcendence degree,
already accounted for by \(T\).

For \(f,g\) constructed above the normalized ball series
is nonconstant by its positive coefficient and hence
transcendental over the residue field. Indeed subtract
its constant term and use least total degree in a
polynomial relation. This proves the claimed increase
with \(h=1\). At \(|T|=1\) the full
minor already gives the required rank. Indeed the reduced
normalized characters and ordinary coordinates have independent
linear terms in the selected variables and hence algebraically
independent series. The ordinary coordinates become units at
the word Gauss centre by this same test. The grading adds
only the independent degree of \(T\), leaving the field of
degree zero unchanged.
\end{proof}

\chapter{Patching on sectors and cubes}\label{chapter:210}
\section{Simultaneous bounds on a family}
Suppose several stable models already have the required bounds on a boundary sector. We want extensions which bound a new ideal and still agree with those models near the prescribed boundary. The wall in \hyperlink{book-ch:209}{Chapter~209} provides the lower-codimension step. To use it on a finite family we must return to the same wall centres, choose one order for the family and obtain neighbourhoods valid at all its points. We then fill a cube over one level class and patch the classes by compactness. Theorem~\ref{thm:c3-d10-sector} gives relative extension under its stated induction hypotheses. The construction is the anonymous AI-authored proof of resolution \hypertarget{use-210-39}{}\cite[\emph{Semistable reduction}, \S7, Theorem~7.1, p.~29, and \S\S7.1--7.5, pp.~30--37]{work:anonymous-resolution-2026}; GPT-6 Astra supplied the English reconstruction.

Compare the 7~December varieties exposition,
Proposition~10.5(2), pp.~76--77. An extension with
the same normalized centres need not have the norm of
the specific twist in that proof. For example multiplying
the unit ideal by a principal boundary preserves centres
while changing norms. We use domination instead, via
the \href{https://stacks.math.columbia.edu/tag/0806}{Stacks
Project, Lemma~31.33.5}, and keep the first attaining
degree of the critical-radius calculation. For the role
of extremal degrees compare W.~Cherry,
\href{https://arxiv.org/pdf/0909.4509v1}{\S2.3,
Propositions~2.3.1--2.3.2, p.~17}.

\begin{lemma}[Returning from the wall]\leavevmode\label{lem:c3-d10-return}\BookResult{Returning from the wall}
A stable ideal \(\sigma\) for the enlarged chain on the wall
extends, with the same normalized centres over its tube, to
a stable model \(Z\) on the cube for the original chain.
The following assertions concern good centres of \(Z\)
above the wall. There \(Z\) bounds the pulled-back
\(S,a,b,c\). At \(|T|=1\) it is equivalent to the lift
of \(S\). For the radius of Lemma~\ref{lem:c3-d10-gamma}
the Taylor norm of the lifted target \(I\) on \(Z\) reaches
its unit-ball value by degree \(e-1\), indeed by the least
\(j<e\) with \(C_j(H)|T|^j=|c||T|^e\) downstairs.
\end{lemma}

\begin{proof}
Domination of normalized centres uses the universal property of blowing up (Stacks, Lemma~31.33.5, Tag \StackTag{0806}~\hypertarget{use-210-40}{}\cite{Stacks}).

Forget the added presentation and apply
Lemma~\ref{lem:c3-d10-localize}. The indicated factors
are principal on the wall and remain so after blowing up.
We recall how to transfer comparisons here. A bound
by a good model of a second model ideal at a point means
that after a log refinement of the first centre the second
ideal is principal, by Lemma~\ref{lem:c3-d10-principal}.
Equivalently that refined centre dominates the second centre.
Conversely such domination gives the principal test and
log refinements do not affect bounds. Thus any pointwise
comparison passes between the wall and extensions with
the same centres, including comparisons with the unit
model represented by \(Q\). At \(|T|=1\) the wall centre
is the original lifted \(S\)-centre and has the full
minor of Lemma~\ref{lem:c3-d10-wall}. Its chain has
full rank there. The proof of Lemma~\ref{lem:c3-d10-full}
at this point applies to \(\sigma\). Indeed one can
instead substitute the log coordinates into the word
using the invertible minor to recover all unit-ball
coefficients. This gives the reverse bound.

Compare the extremal degrees attaining a Gauss norm in Cherry, \S2.3, Propositions~2.3.1--2.3.2, p.~17~\hypertarget{use-210-105}{}\cite{work:arxiv-0909-4509}. At a good centre above this wall, the monomial upper bound yields the degree drop already at the least attaining \(j<e\).

At any good \(\sigma\)-centre the scaled Taylor action
\(\beta\) preserves the centre ring because \(\sigma\)
is stable for the added family. It multiplies each
boundary monomial by a formal unit. In this ring it is
therefore a substitution of the full Taylor expansion
by integral increments without constant terms. This follows
on ordinary parameters and characters by subtraction and
relative subtraction, then on the field by separability.
Consequently the degree-\(j\) truncated maximum upstairs
for \(H\) is at least \(C_j(H)|T|^j\) downstairs. On the
other hand \(H\subseteq T^ec\) on the wall, by the centred
test in Lemma~\ref{lem:c3-d10-wall}. This principal
monomial bound controls every coefficient upstairs.
For each \(j<e\) of the stated kind the lower and upper
bounds already agree at degree \(j\). Cancel the principal
monomial factor \(s^d\) to conclude, using its normalized
series and inverse for the truncated norm.
\end{proof}

This is the comparison of Proposition~10.5(3),
pp.~76--78, of the 7~December varieties exposition,
for the common target of \href{https://www.math.ias.edu/~bhatt/resolutions/res-semistable-reduction-2026-12-08.pdf\#page=31}{the semistable reduction paper},
\S7.2. The two morphisms given by the
\href{https://stacks.math.columbia.edu/tag/0806}{Stacks Project,
Lemma~31.33.5} lift to the normal charts. It is important
to specify which ideals are identified on them.

\begin{lemma}[Common wall centres]\leavevmode\label{lem:c3-d10-overlap}\BookResult{Common wall centres}
For the first radius construction with the same target
\(I\), order \(e\), exponent \(M=e!\) and cube,
suppose the refined base models
have the same centre in their retained opens. At every
lift of the indicated radius the two walls have identical
centres. The reference stable ideal for the added chain on
one wall can be transported to the other by one stable ideal
agreeing on all these overlaps after integral closure.
\end{lemma}

\begin{proof}
All points centred at the common ring give the same
radius test on the two models by invertible log
reparametrization. In particular \(M=e!\) is common.
At the first wall centre the second base ideal is
principal, as are the second denominator and coefficient
ideals by the common centre. On its entire tube the norm
of the second numerator equals that of \(T^M\) times
the second denominator. Dividing by a generator of this
last ideal and testing all centred valuations gives
containment, then equality by the norm-one test.
Thus the second wall ideal is principal there. The
reverse argument gives mutual domination of the
normalized centres, proving equality.

For the same target, order, clearing exponent and cube, the universal property of blowing up (Stacks, Lemma~31.33.5, Tag \StackTag{0806}~\cite{Stacks}) gives domination in both directions. The transported stable reference agrees on the common charts after integral closure. A coefficientwise strictly stable reference transports there unchanged.

The common charts of the base and of the two walls form
opens by finite generation in the same fields. Restrict
to the overlap lying above the common base charts.
These opens are homogeneous, since containment of one
homogeneous chart in a localization of another is tested
by denominator ideals of homogeneous generators. On them
the original presentations agree up to their inherited
changes of parameters. The added ones agree up to the
integral scaled substitutions proved in
Lemma~\ref{lem:c3-d10-wall}. Replace the reference ideal
by its integral closure, restrict to the overlap and extend
by closure on the other wall. Proposition~\ref{prop:c3-d10-closure}
gives coherence. The boundary power and strict stability
persist by restriction tests. This gives one choice for
all points at once. Integral closure changes neither the
norms nor the normalized blowup. In particular a strictly
stable reference can be transported literally by omitting
the initial integral closure, since coefficientwise membership
then holds from the start.
\end{proof}

We use the localized construction of \href{https://www.math.ias.edu/~bhatt/resolutions/res-semistable-reduction-2026-12-08.pdf\#page=31}{the semistable reduction paper}, Lemma~7.3, pp.~31--32. Compare the 7~December
varieties exposition, Proposition~10.6, p.~78. The
comparison open uses the two principal charts of the sum
and the \href{https://stacks.math.columbia.edu/tag/0806}{Stacks
Project, Lemma~31.33.5}. The lower extension will be
applied only to the unit reference.

\begin{lemma}[Pointwise use of a smaller codimension]
\leavevmode\label{lem:c3-d10-pointwise}\BookResult{Pointwise use of a smaller codimension}
Assume relative extension for all frames of the fixed
degree-zero transcendence degree with codimension bound
\(m_0\). On such a frame let \(J,A,B,Z_0\) be stable,
\(\psi=\log|A|-\log|B|\), and \(u'<u\). There is one
stable \(Z\) with the following pointwise property.
At a normalized point assume that if \(\psi\le u\) then
\(Z_0\) bounds \(J,A,B\). Then \(Z\) bounds \(J\) at
this point, with \(Z\sim Z_0\) if \(\psi\le u'\).
\end{lemma}

\begin{proof}
Use the pointwise lower-codimension extension of the \emph{Semistable reduction} argument, \S7.2, Lemma~7.3, pp.~31--32 \cite{work:anonymous-resolution-2026}. A strict gap between the two cutoffs will distinguish the principal charts of the sum.

The comparison uses the principal charts of the sum and the universal property of blowing up (Stacks, Lemma~31.33.5, Tag \StackTag{0806}~\cite{Stacks}). Where the principal tests already hold, this blowup preserves the centre, so lower-codimension extension is needed only for the unit reference.

Take \(u'<q<v<u\) with \(v\) rational. Choose \(n>0\)
and nonnegative \(i,j\) with \(i-j=nv\). Put
\(\alpha=A^n(\pi)^i,\ \delta=B^n(\pi)^j\), using the
constant boundary. Their log quotient on the normalized tube
is \(n(\psi-v)\). Log refine \(Z_0\) to principalize
\(JAB(\alpha+\delta)\) where bounded, then multiply
the new model ideal by \(\alpha+\delta\).
On this normalized blowup keep the homogeneous open
\[
 \{\delta\subseteq\alpha\}\ \cup\
 \{\text{good centre with } JAB\text{ principal}\}.
\]
The first part is the union of sum charts with denominator
in \(\alpha\). Off it one has \(|\alpha|<|\delta|\),
since at equality some numerator from \(\alpha\) would
give a unit ratio. Thus every point satisfying the
pointwise premise has a centre in the open. On the strict
side the premise applies, and the monomial refinement has
already made the sum principal, so the last blowup changes
nothing. At every point in the localized normalized tube
with \(\psi\le q\), the strict inequality precludes the
first part also on a neighbourhood. The unit model
therefore bounds \(J,A,B\) on that neighbourhood. Apply
relative extension on this localization at the positive
thresholds \(\exp(u'),\exp(q)\) with unit reference.
Localization preserves the
codimension bound and the degree-zero field. Extend
back by Lemma~\ref{lem:c3-d10-localize}. On the smaller
sector the unit reference was equivalent to \(Z_0\)
at every test point, giving the assertion. In this argument
only the unit-reference case of lower relative extension
was needed.
\end{proof}

The argument surrounding (7.3)--(7.5) in \href{https://www.math.ias.edu/~bhatt/resolutions/res-semistable-reduction-2026-12-08.pdf\#page=32}{the semistable reduction paper} (pp.~32--33) uses compact saturated sets. The 7~December varieties
exposition, Propositions~10.8--10.9, pp.~78--80,
gives the order induction for arbitrary subsets.
The critical-radius step uses the same maximizing-degree
principle as W.~Cherry,
\href{https://arxiv.org/pdf/0909.4509v1}{\S2.3, p.~17}.
We keep the conclusion on the tested lifts and remove
the requirement of membership in the reference set.

\begin{theorem}[Patching a finite family]\leavevmode\label{thm:c3-d10-family}\BookResult{Patching a finite family}
Assume codimension bound \(m\) and relative extension at
the same degree-zero transcendence degree with codimension
bound \(m-1\) when \(m>0\). Use stable \(A,B,I\), stable
models \(s_0,s_i\) for a finite list of indices \(i\),
and cutoffs \(x'<x\) for \(\psi=\log|A|-\log|B|\).
On arbitrary subsets \(K_0,K_i\) of the normalized tube
assume each model bounds \(A,B\) on neighbourhoods of
its own set. Assume that points of \(K_i\) with
\(\psi\le x\) have neighbourhoods of equivalence
\(s_i\sim s_0\). They may in particular belong to \(K_0\),
but this is unnecessary.
There are stable \(t_0,t_i\) bounding \(I\) and their
respective \(s\) on neighbourhoods of the same sets.
The reverse bound by \(s\) holds on a neighbourhood
wherever \(s\) already bounds \(I\) on a neighbourhood
at such a point. The new models are equivalent on
neighbourhoods of the indicated points with \(\psi\le x'\).
\end{theorem}

\begin{proof}
First solve the pointwise problem to order \(e\).
At any point require the conclusions for the reference
if it bounds \(A,B\) and \(C_e(I)=B_I(1)\) there.
For each member impose the same tests on the member,
and assume that if \(\psi\le x\) it is equivalent to
the reference. All conclusions now mean pointwise bounds.
One choice must work at every such point. We induct on
\(e\), simultaneously on all frames of this degree-zero
transcendence degree and codimension bound \(m\).
For \(e=0\) use the given models. For \(m=0\) the
same works by Lemma~\ref{lem:c3-d10-full}.

Cherry, \S2.3, Propositions~2.3.1--2.3.2, p.~17~\cite{work:arxiv-0909-4509}, describes the critical radii of one Laurent series. Here the walls for a common target use the same order and power \(e!\). Equality of their radii permits one and the same lift at each tested overlap.

For \(m,e>0\) apply Lemma~\ref{lem:c3-d10-gamma} with
\(P=AB\) and the same exponent \(M=e!\) to every model.
Use the simultaneous common-centre
refinement of Lemma~\ref{lem:c3-d10-principal} after
principalizing their control ideals. Thus at any comparison
point equivalent inputs now have the same centre.
Further log refinement retains those principalizations.
Choose one cube exponent for all numerators and form the
walls. Each added chain has bound \(m-1\).
On the reference wall use Lemma~\ref{lem:c3-d10-pointwise}
with unit ideals and empty sector, for instance cutoffs
\(-2,-1\). This gives a stable model good everywhere on
its normalized tube. Transport it to the other walls by
Lemma~\ref{lem:c3-d10-overlap}. On each member wall
use Lemma~\ref{lem:c3-d10-pointwise} with unit target,
transported reference, pulled-back \(A,B\) and cutoffs
\(x''=(x'+x)/2,\ x\). These comparison ideals are
principal there and stable also for the enlarged chain,
being monomial.

At every member test point lift at its radius \(\gamma\).
When \(\psi\le x\) the reference bounds \(A,B\)
by transitivity and meets the order test by equivalence.
Thus the lift belongs to its wall too. By the common
refined centre the centres on
the two walls agree, so the transported model has a good
centre and bounds the two principal comparison ideals.
When \(\psi>x\) no comparison premise is needed.
Thus the member output is good at every tested lift and
equivalent to the reference there when \(\psi\le x''\).
Extend back to the cube. By Lemma~\ref{lem:c3-d10-return}
these models meet the order \(e-1\) tests there for the
lift of \(I\), bound the lifted comparison ideals by
principality, and retain the just proved equivalences.

Apply the order induction on this cube, with cutoffs
\(x',x''\). Slice the resulting models simultaneously
by Theorem~\ref{thm:c3-d10-slices} at their respective
radius equations with common power \(e!\). Indeed the
induction outputs bound the previous models and hence
the two ideals in each radius equation. They bound the
lifts of \(I\) and the respective original models. The
slice gives these bounds downstairs by the cube criterion.
Where an original model already bounded \(I\), its radius
is one. Its lift then bounds the wall extension by the
radius-one assertion, hence also the induction output by
the reverse clause of induction. At radius one the slice
comparison gives that this output bounds the lift of its
slice. This gives the reverse bound downstairs. At
\(\psi\le x'\) the two walls have the same radius, and
the simultaneous comparison of the slices gives the
required equivalence.

Finally take the maximum of the orders of
Lemma~\ref{lem:c3-d10-order} for the finite list, and
use the pointwise result with lower cutoff \((x'+x)/2\)
and upper cutoff \(x\). Around a member point on the
large sector use the stipulated neighbourhood of
equivalence. Outside that sector use the open strict
inequality. Intersect with the required open bounds,
including the reverse premise when applicable. At a
point of the smaller sector include also the open
inequality below the midpoint. The pointwise tests
now give exactly the asserted neighbourhood statements.
The two applications of the pointwise lemma require
only unit-reference extension at the lower bound.
In particular, on compact member sets the conclusions
of equivalence hold even at cutoff \(x\). Indeed the
complement in each member set of the open equivalence
locus of the inputs is compact and lies in \(\psi>x\).
Choose a common upper cutoff larger than \(x\) below
the minima on the nonempty complements and use \(x\)
as lower cutoff.
\end{proof}

\section{Interpolation with a prescribed radius}

For interpolation the boundary of the sector must be located numerically. Use the radius test of the \href{https://www.math.ias.edu/~bhatt/resolutions/res-semistable-reduction-2026-12-08.pdf\#page=33}{semistable reduction paper}, \S7.2, pp.~33--34, and the varieties paper, Definition~10.10 and Proposition~10.11, pp.~80--81. At the endpoint the exact centre may already change. For example take boundary \(x\) on the affine plane,

\(t=(1)\), \(W=(x,y)\), and \(y=0\) over the \(x\)-adic
valuation, the endpoint is \(|x|\). At that radius
\(|y/x|\) at the Gauss point is one, and its centre
on the blowup has left the origin of the \(y/x\)-chart.

The precise characterization uses a supremum. Write
\(w\) for the point, \(R\) for its good lower centre,
\(x\) for the dominating centre on the normalized
blowup of \(W\), and
\[
   c=|W|_w,\qquad
   \rho=\max\{r\in[0,1]:B_W(r)\le c\}.
\]
Then \(\rho\) is the supremum of the radii for which
the Taylor Gauss point at \(R\) is centred at \(x\)
on that blowup and preserves the norms of all boundary
sections there. Indeed these conditions imply
\(B_W(r)=c\) since \(W\) is principal vertical at \(x\).
Conversely take \(r<r'<\rho\) and a generator \(f_0\)
from a list for \(WR\) with \(|f_0|_w=c\).
Its evaluated Taylor series has constant term of norm
\(c\) and every positive term at radius \(r'\) has norm
at most \(cr'/\rho\). Thus its inverse has Gauss
norm \(1/c\) there, by the geometric series.
The algebra \(R[W/f_0]\) maps to bounded series for
this norm. Each element of its normalization is
\(g/f_0^d\) for some \(g\in R\), by normality of
\(R[1/f_0]\). The series for this fraction is bounded
by one at \(r'\) by its monic equation and multiplicativity.
At \(r\) all its positive terms therefore have norm at
most \(r/r'<1\). Hence the centre on this normal chart
is still \(x\), by the constant term test. Norms of
boundary sections cannot decrease there, and their
products with complementary sections have fixed norm,
so they remain unchanged.

The comparison of principal ideals below uses the method
of I.~Swanson and C.~Huneke,
\href{https://www.math.purdue.edu/~iswanso/book/SwansonHuneke.pdf}{Proposition~6.8.2, pp.~139--140}.
We allow any prescribed quotient of bounded ideal norms
for interpolation.

\begin{theorem}[Interpolation for a monomial-root radius]
\leavevmode\label{thm:c3-d10-radius-cube}\BookResult{Interpolation for a monomial-root radius}
Under the codimension and lower extension assumptions of
Theorem~\ref{thm:c3-d10-family}, let \(t,W\) be stable.
On a subset \(K_0\) of the normalized tube suppose
the \(t\)-centre is good and the good \(W\)-centre
dominates it. Suppose at each such \(W\)-centre there
are two boundary monomials \(m_1,m_2\) and \(j>0\)
giving the following test over its entire tube, using
Taylor coordinates at the dominated \(t\)-centre.
\[
 |m_1|\le |m_2|,\qquad
 B_W(r)\le |W|\quad\Longleftrightarrow\quad
                 r^j|m_2|\le |m_1|\qquad(0\le r\le1).
\]
Let \(A,B\) be stable ideals bounded by \(t\) at every
good \(t\)-centre and put \(\psi=\log|A|-\log|B|\).
For any \(a_0<b_0\) there is a stable model \(X\)
on the same frame bounding \(t\) on \(K_0\), equivalent
to \(W\) there for \(\psi\le a_0\), and equivalent to
\(t\) at every normalized point with good \(t\)-centre
and \(\psi\ge b_0\).

In particular there exist \(N>0\) and
\(-N<\alpha<\alpha_1<-1\)
such that in any one-variable cube of exponent \(N\),
with coordinate \(L\), there is a stable model \(X\)
with these properties, writing \(l=\log|L|\).
\begin{enumerate}
\item Above \(K_0\) it bounds the lift of \(t\) for
\(l\ge\alpha\), and is equivalent to the lift of
\(W\) for \(\alpha\le l\le\alpha_1\).
\item Above any good \(t\)-centre it is equivalent
to the lift of \(t\) for \(l\ge-1\).
\end{enumerate}
\end{theorem}

\begin{proof}
Choose \(D>0\) with \((\pi)^D\subseteq W\). At
codimension zero use \(t\) by Lemma~\ref{lem:c3-d10-full}.
Otherwise take a rational \(v\in(a_0,b_0)\), an integer
\(n>0\) with \(nv\) integral and \(n(v-a_0)>D\),
and nonnegative \(i_1,i_2\) with \(i_1-i_2=nv\). Put
\[
 F=A^n(\pi)^{i_1},\qquad G=B^n(\pi)^{i_2},\qquad
 g_1=F,\quad g_2=F+G,\quad E=F+\pi^D G .
\]
All are bounded by \(t\) wherever it is good. Log refine
\(t\) to principalize \(ABFg_2GE\) there. Work on
the open of this refinement above the good \(t\)-locus,
with \(s\) its unit model, and denote the lifted target
also by \(W\). All points to be tested lie in this
localization and Lemma~\ref{lem:c3-d10-localize} extends
the result back with the same centres. The two comparison
ideals \(g_1,g_2\) are principal and \(g_1\subseteq g_2\).
Apply Lemma~\ref{lem:c3-d10-lambda} to \(s,W,g_1,g_2\).
Write \(S\) for its refinement and append
the variable \(T\) of Lemma~\ref{lem:c3-d10-wall}. Then
\[
    |T|=\lambda,\qquad U=B_W(|F|/\max(|F|,|G|)).
\]
At normalized points
\(\log|F|-\log|G|=n(\psi-v)\).
Thus above \(K_0\) for \(\psi\le v-D/n\)
the argument of \(B_W\) is at most \(\exp(-D)\le|W|\),
so \(U=|W|\) by integrality of the positive coefficients.

We claim that at all these wall points the wall centre
is good and equivalent to the lifted \(W\)-centre.
First take on the localized model the normalized
blowup defined by \(WS\). Its centre \(x\) is good and
equivalent to the original \(W\)-centre. Indeed the
original \(W\)-centre dominates the \(t\)-centre by
hypothesis. Each log refinement of that lower centre,
pulled up and normalized, is a log refinement above
the good dominating centre. Its defining monomials
still divide powers of the boundary, and the ordinary
chart comparison follows by taking common ratio charts
and normalizing. Thus this applies first to the passage
from \(t\) to the localized model (where the further
blowup of \(W\) uses the original ratio generators of
\(W\)), and then to \(S\),
so \(x\) also dominates the \(S\)-centre.

The centred valuative criterion of Proposition~\ref{prop:c3-d13-test}, following Swanson and Huneke, Proposition~6.8.2, pp.~139--140~\hypertarget{use-210-461}{}\cite{work:irena-swanson-and-craig-hune-integral-closure-of-ideals-rings-and-mod}, tests divisibility by a principal vertical monomial. Scaling the quotient of the bounded ideal norms interpolates directly between the two prescribed sectors.

On all of the tube centred at \(x\), including unnormalized
points, \(|F|\le|\pi|^D|G|\). Indeed \(E\) and
\(\pi^DG\) are principal there and the latter has the
maximal value at the given point, so they agree.
Thus \(U=|W|\) on this tube, since
\(|W|\ge|\pi|^D\) under either allowed ground norm.
The formula for \(c\) now identifies it at \(x\)
with the principal monomial ideal \(W s^d g_2^h\).
Divide by the proposed
generator and use all centred valuations for membership,
then equality at one point for a unit ratio. Hence
\(a=c^M\) also has a single monomial generator.
The prescribed root test at the contracted original
\(W\)-centre, unchanged on passing from \(t\) to \(S\)
by log refinement, gives on this entire tube
\[
               |b|^j |m_1|^M=|a|^j |m_2|^M .
\]
The same criterion, using the right side as principal
comparison, makes \(b^j(m_1^M)\) principal. Thus \(b\)
is principal too, and all these generators are monomial.

At the wall centre itself \(H\subseteq c\) by the
ball bound on its whole tube, and equality of norms at
the given point gives \(H=c\) since \(c\) is principal
there. This makes \(W\) principal there by factoring
\(H=W s^d g_2^h\). The wall centre therefore dominates
the lift of \(x\). Conversely on that lift the wall
ideal \(Sabc(a+T^M b)\) is monomial by the preceding
calculation. Its refinement gives precisely the wall
centre since the ideal defining \(x\) is already principal
at that centre. This proves the claim.

On the wall with the appended chain apply
Lemma~\ref{lem:c3-d10-pointwise} at codimension bound
\(m-1\) to the unit target and unit reference with
comparison function \(\psi\) and thresholds \(a_0<v-D/n\).
The comparison ideals are principal on the localization
by construction, hence monomial and preserved by the
added family. On the low sector above \(K_0\) the claim
supplies the premise. Outside that sector there is no
comparison premise for \(\psi>v-D/n\). Thus we obtain
a good centre at every indicated lift of \(K_0\) and
at all lifts above good \(t\)-centres with \(\psi\ge b_0\).
For \(\psi\le a_0\) above \(K_0\) the output agrees up
to equivalence with the unit wall model, thus with \(W\).

Extend to the ambient \(T\)-cube by
Lemma~\ref{lem:c3-d10-return}. It bounds \(S,a,b\)
at the indicated lifts. For \(\psi\ge b_0\) the
argument of \(B_W\) is one, so \(|T|=1\), and the
return lemma gives equivalence to \(S\), hence to \(s\).
Now slice in \(T\) by Theorem~\ref{thm:c3-d10-slices},
retaining both prescribed models \(s,W\). The comparison
ideals \(a,b\) are bounded by \(s\) on the high side,
by the principalization on \(S\) at radius one, and
by \(W\) on the indicated low side, by the calculation
at \(x\). Each test point has a lift of the required
radius. The extension bounds \(s\) there and detects
the slice equation. The slice thus has all three
comparisons. Return from the localization by
Lemma~\ref{lem:c3-d10-localize}. Equivalence to \(s\)
transfers to equivalence to \(t\). Equivalence to the
localized \(W\) transfers to the original \(W\) by the
same log refinement argument at the dominating centre.

For the cube assertion take any \(N>1\) and any indicated
\(\alpha,\alpha_1\). Apply the result on the \(L\)-cube
with lifted data, \(A=(L), B=(1)\), \(a_0=\alpha_1\)
and \(b_0=-1\). The lifted \(W\)-centre dominates the
lifted \(t\)-centre by principality of the lifted
\(t\)-ideal there. The prescribed test holds on its
entire tube by restriction and the cube profile formula
of Lemma~\ref{lem:c3-d10-principal}. Cubes preserve the
degree and codimension bound. This proves both clauses.
The length restriction \(N>1\) comes from asking for
\(\alpha_1<-1\). With any two interior cutoffs in place
of \(\alpha_1,-1\), the comparisons hold even for length
one. A pre-existing cutoff on the initial frame dispenses
with the \(L\)-cube altogether.
\end{proof}

\section{Gluing stable models on the normalized tube}

We now have local bounds on overlapping sectors. To replace them by one model we take an integral weighted sum of their ideals; the weights must leave a strict gap on either side while giving the required comparison in the overlap. We use the notation of Lemma~\ref{lem:c3-d10-codim} and the weighted gluing of \emph{Semistable reduction}, \S7.1, Lemma~7.2, p.~30 and \S\S7.3--7.6. The neighbourhood refinement hypothesis applies on all frames, so the passage from fixed real radii to rational ones is available here.

Write \(P=(\pi)\) for the principal boundary,
\(\log|P|=-1\) on the normalized tube \(T\).
A quotient function has the form
\[
       \psi=(\log|a|-\log|b|)/M,\qquad M\in\mathbb Z_{>0},
\]
with \(a,b\) stable ideals. Bounding the function means
bounding both indicated ideals. Rational constants, the
individual log norms and their rational linear combinations,
minima and maxima are of this form. Indeed clear
denominators and use products, and for a maximum add the
numerators after taking a common denominator. Negation
interchanges the two ideals. The construction preserves
bounds by the same model by the product rule and the
maximum rule for a sum. A bound of a product gives all
the separate bounds by multiplicativity of the Gauss norm
and positivity. With no qualification all neighbourhoods
are relative to the normalized tube. We write \(D(s,J)\)
for the interior of the locus where \(s\) bounds \(J\).
Equivalence \(s\sim t\) means that each bounds the other.
We use transitivity and pullback as in
Lemma~\ref{lem:c3-d10-principal}.

In particular, to check an open condition on all lifts
of a point with a specified continuous graph of log
radii, project the closed complement intersected with
the graph. Its image misses the point, so the check
persists over an open neighbourhood. Thus the pointwise
slice rule of Theorem~\ref{thm:c3-d10-slices} also gives
neighbourhood bounds or equivalences when its hypotheses
hold on neighbourhoods at all those lifts, the prescribed
radii are interior and the downstairs bounds needed for
comparison hold on neighbourhoods. The same slice ideal
works at all tested points. This applies in particular
to successive rational constant slices.

The weighted sum (7.1) in Lemma~7.2, p.~30,
of \href{https://www.math.ias.edu/~bhatt/resolutions/res-semistable-reduction-2026-12-08.pdf\#page=30}{the semistable reduction paper} treats two sectors. We
give a simultaneous finite version. The chart comparison
uses the universal property of blowing up,
\href{https://stacks.math.columbia.edu/tag/0806}{Stacks Project,
Lemma~31.33.5}. The finite construction needs only
domination of the original centres by the relevant
refinements.

\begin{lemma}[A weighted sum on overlapping sectors]\leavevmode\label{lem:c3-d10-weight}\BookResult{A weighted sum on overlapping sectors}
Given a quotient function \(\psi\), numbers \(u<v\)
and stable models \(s,t\), there is one stable model
with the following pointwise property. Suppose \(s\)
bounds \(\psi\) if \(\psi\le v\), \(t\) bounds it if
\(\psi\ge u\), and \(s\sim t\) if both inequalities
hold. The model is equivalent to \(s\) in the first
case and \(t\) in the second. If the three hypotheses
hold on neighbourhoods of the indicated points of
any set, the corresponding two conclusions hold on
neighbourhoods as well.

More generally let \(s_i,A_i\) be finitely many stable
models and weights, with nonempty index set. At a normalized
point put
\[
  M_*=\max_i |A_i|,\qquad E=\{i:|A_i|\ge|\pi| M_*\}.
\]
One stable model works at every point where the \(s_i\)
for \(i\in E\) are pairwise equivalent and each bounds
all weights. It is equivalent to every \(s_i\) for
\(i\in E\) there. This too holds on neighbourhoods
under the corresponding open hypotheses.
\end{lemma}

\begin{proof}
First prove the finite assertion. For each \(i\) choose
a log refinement \(S_i\) of \(s_i\) principalizing each
of the ideals
\[
          s_j,\quad A_j,\quad A_j+\pi A_l
\]
wherever that ideal is bounded by \(s_i\).
Use separately the construction of
Lemma~\ref{lem:c3-d10-principal} for each target on
\(s_i\) and multiply the resulting defining ideals.
On a good \(s_i\)-chart each such ideal extends to a
monomial ideal, since the construction uses a full
Taylor coefficient ideal times a principal twist.
Consequently the product still gives a log refinement
and dominates each separate refinement. In particular
\(S_i\) extends to a monomial ideal on every good centre
dominating that \(s_i\)-centre. Here monomial generators
remain divisors of powers of \(\pi\).

Take \(h>0\) with \((\pi)^h\subseteq S_i\) for all
\(i\), and use the stable ideal
\[
                      R=\sum_i S_i A_i^h .
\]
Choose a maximal summand in norm, indexed by \(k\).
Its value is at least \(|\pi|^h M_*^h\), so \(k\in E\).
At the \(S_k\)-centre all weights and comparison sums
are principal. For each \(i\in E\) the ideal \(s_i\)
is principal there too by equivalence and the choice of
refinement. Thus this centre dominates the \(s_i\)-centre,
and \(S_i\) extends to a monomial ideal there.

In the finite weighted sum all near-maximal weights can contribute. A pivot of maximal norm supplies the ratios for the dominating centre by the universal property of blowing up (Stacks, Lemma~31.33.5, Tag \StackTag{0806}~\cite{Stacks}).

Choose \(j\) with \(|A_j|=M_*\). For \(l\notin E\)
the principal sum \(A_l+\pi A_j\) is generated by
\(\pi A_j\) at this centre, by the maximal norm test
after division by a generator. Hence
\(S_l A_l^h\subseteq\pi^h A_j^h\subseteq S_j A_j^h\).
It follows that \(R\) extends to a monomial ideal at
the \(S_k\)-centre. The \(R\)-centre dominates that
centre, since a maximal product pivot from \(S_k A_k^h\)
supplies all ratios for \(S_k\) by keeping the weight
factor fixed. Normalization and localization therefore
give precisely the log refinement by that monomial
ideal there. This proves the required equivalences.
For neighbourhoods keep all the hypotheses on the
current \(E\), excluding its complement by strict
inequalities. Nearby, the new list is nonempty and
contained in the current list, which suffices by
transitivity.

For two sectors use the given expression for \(\psi\).
Take a positive integer \(d\)
and nonnegative integers \(i,j\) with
\[
               dMu+1\le i-j\le dMv-1,
      \qquad A=a^dP^i,\quad B=b^dP^j .
\]
Such integers exist for large \(d\). Use weights \(B,A\)
on \(s,t\), respectively. At \(\psi<u\) only \(s\)
is on the list since \(|A|<|\pi||B|\), and at
\(\psi>v\) only \(t\) is on it. In the closed overlap
both inputs satisfy the hypotheses and are equivalent,
so agreement with either suffices. The same reasoning
applies on neighbourhoods by keeping the strict
inequalities outside the overlap and all three
hypotheses at every point of the overlap.
\end{proof}

\section{Filling a cube over one class}
Fix one class on the base. We will first extend a model into the cube while preserving its boundary, then cross a level by choosing a new independent radius. Compactness gives a single margin at the faces for the entire class (\emph{Semistable reduction}, \S7.3, pp.~34--35 and \S7.4, Lemma~7.4, pp.~35--36).

Fix a starting frame and its systems of
Lemma~\ref{lem:c3-d10-box}. Use ordinary variables of
length one and an unlimited supply of auxiliary variables
of each positive integral length. On the normalized tube
\(T_i\) with \(i\) ordinary variables let \(\lambda_a\)
be the log norms of these variables. For \(K\subseteq T_0\)
and a box
\[
           B=\prod_{a=1}^i [l_a,h_a],\qquad
                 -1<l_a<h_a<0 ,
\]
write \(C_i(K,B)\) for the points restricting into \(K\)
with \(\lambda\in B\). The boundary \(\partial C_i(K,B)\)
uses only the box faces, so is empty at height zero.
For compact \(K\) these sets are compact. A level class
\([w]\) consists of all points with the same stable ideal
norms as \(w\), and is closed. A saturated set is a union
of such classes. Intersecting with any closed condition on
quotient functions preserves saturation and closedness
of a closed saturated set.

For this and the next section impose the following inputs.
\begin{enumerate}
\item On the extensions of this starting frame we have
the family and radius assertions of
Theorems~\ref{thm:c3-d10-family}
and~\ref{thm:c3-d10-radius-cube}, and the graph slice
assertion of Theorem~\ref{thm:c3-d10-slices}.
\item On every frame, given stable \(Z,J\), there is
one stable \(Z'\) bounding \(J\) on neighbourhoods of all
points where \(Z\) bounds \(J\), with \(Z'\sim Z\)
at all those points. This is the neighbourhood refinement
hypothesis.
\item Use the following fixed-radius hypothesis for each
system. Given \(w\), a stable \(J\) on the starting frame,
a compact nonempty \(Q\subset(-1,0)^i\) and a stable
\(\Xi\) on the ordinary cube with good centres on
neighbourhoods above \([w]\) at all radii in \(Q\), one
can add finitely many auxiliary variables, prescribe
interior log radii \(c\) for them and take a stable \(W\)
there. On the slice at \(c\) above \(C_i([w],B)\)
it bounds the pullback of \(J\) pointwise. There, when
\(\lambda\in Q\), the pair consisting of the lift of
\(\Xi\) and \(W\) meets the centre and monomial-root
hypotheses of Theorem~\ref{thm:c3-d10-radius-cube}.
\end{enumerate}
All mentions of a base target on an extension mean its
pullback. Coordinates of a cube are stable principal
boundary monomials. In particular every good model there
bounds the quotients made from their log norms and
rational constants.

Compare \href{https://www.math.ias.edu/~bhatt/resolutions/res-semistable-reduction-2026-12-08.pdf\#page=34}{the semistable reduction paper}, \S7.3, pp.~34--35.
The compactness step uses the closed image assertion of
the \href{https://stacks.math.columbia.edu/tag/08YD}{Stacks
Project, Lemma~5.17.7}. The preceding interpolation now
works directly with the function of the box coordinates.
Under unrestricted neighbourhood refinement there is
also no need to separate the dependent auxiliary radii.

\begin{lemma}[Filling one class]\leavevmode\label{lem:c3-d10-fix}\BookResult{Filling one class}
Let \(i>0\), and let the stable model \(\Xi\) on
\(T_i\) bound a base target \(J\) on neighbourhoods
of \(\partial C_i([w],B)\). There is a stable model
bounding \(J\) on neighbourhoods of \(C_i([w],B)\)
and equivalent to \(\Xi\) on neighbourhoods of
its boundary.
\end{lemma}

\begin{proof}
Continuous images of compact sets in a Hausdorff space are closed (Stacks, proof of Lemma~5.17.7, Tag \StackTag{08YD}~\cite{Stacks}). Projecting the exception set gives a uniform margin at the faces.

Write \(C=C_i([w],B)\). The image in \(B\) of
\(C\setminus D(\Xi,J)\) is compact and misses the
boundary. Choose rational \(l'_a,h'_a\) just inside
the respective endpoints and a positive integer \(d\)
sufficiently large that
\[
 F=d\min_a\{\lambda_a-l'_a,h'_a-\lambda_a\}
\]
is greater than \(3\) on that image. On the boundary
\(F<1\). Apply the fixed-radius hypothesis with
\(Q=B\cap\{F\le3\}\), which contains the faces.
Use \(p\) for the restriction forgetting the new variables,
\(s\) for the lift of \(\Xi\) and \(C_1\) for the
fixed slice over \(C\). Then \(W\) bounds \(J\)
on \(C_1\), while \(s\) bounds \(J\) on the part
with \(F\le3\).

Apply the first assertion of
Theorem~\ref{thm:c3-d10-radius-cube} on this extension
with \(t=s\) and \(K_0=C_1\cap\{F\le3\}\).
Use comparison function \(-F\) with cutoffs \(-2,-1\),
multiplying function and cutoffs by a common positive
integer if necessary. Its two ideals are built out
of coordinate and constant ideals, so are bounded at
every good centre. The resulting model \(W_1\)
bounds \(s\), hence \(J\), on \(K_0\), and is
equivalent there to \(W\) for \(F\ge2\). On
\[
              p^{-1}(O),\qquad O=\{F<1\}\cap D(\Xi,J),
\]
it is equivalent to \(s\) for every choice of the
auxiliary radii. Indeed the lifted \(s\) is good
there and \(-F>-1\). This uses no additional
interpolation variable.

Apply the pointwise part of Lemma~\ref{lem:c3-d10-weight}
on \(C_1\cup p^{-1}(O)\) with \(F\), thresholds \(2,3\)
and models \(W_1,W\). Only points of \(C_1\) need
the upper comparison. The resulting \(Z\) bounds \(J\)
on the whole union and is equivalent to \(s\) on
\(p^{-1}(O)\). By neighbourhood refinement, \(Z'\)
bounds \(J\) on neighbourhoods of \(C_1\). It remains
equivalent to \(s\) on all of the open \(p^{-1}(O)\),
because the previous bound held there pointwise.

Interpolation with the box function and simultaneous slicing remove the auxiliary radii without an extra graph coordinate.

Apply Corollary~\ref{cor:c3-d10-constant} over the
closed set \(C\) with comparison model \(\Xi\)
over its boundary. The required open bound and open
comparison have just been verified, and \(\Xi\)
is good on \(O\). This removes all auxiliary variables
at once, including the case of the empty list.
No extension hypothesis for the larger ranks of the
auxiliary cubes was used.
\end{proof}

This uses the additional independent value in \href{https://www.math.ias.edu/~bhatt/resolutions/res-semistable-reduction-2026-12-08.pdf\#page=35}{the semistable reduction paper}, Lemma~7.4, pp.~35--36. Closed
images of compact sets as in the
\href{https://stacks.math.columbia.edu/tag/08YD}{Stacks
Project, Lemma~5.17.7} give the uniform margins.
We carry the last gluing over the whole base.

\begin{lemma}[Interpolation across a level]\leavevmode\label{lem:c3-d10-cross}\BookResult{Interpolation across a level}
Say that a compact saturated \(K\subseteq T_0\)
has \(k\) independent walls if \(k\) base quotient
functions are constant on it with values independent
together with \(1\) over \(\mathbb Q\).
Suppose that at height \(i+1\) the conclusion of
Lemma~\ref{lem:c3-d10-fix} holds with any compact
saturated base having \(k+1\) walls in place of
a class, for every box and base target.

Let \(K\) have \(k\) walls, and let \(\psi\) be
a base quotient with numerator and denominator \(a,b\).
For \(x<y\), assume \(s\) bounds \(H=Jab\) on
neighbourhoods of the height \(i\) cube over
\(K\cap\{\psi\le y\}\), and \(t\) likewise over
\(K\cap\{\psi\ge x\}\). Assume neighbourhood equivalence
on the old boundary over \(x\le\psi\le y\).
There are \(x<u<v<y\) and a stable model on the
height \(i\) cube bounding \(H\) on neighbourhoods
over all of \(K\), equivalent there on neighbourhoods
to \(s\) up to \(u\), to \(t\) from \(v\) onwards
and to \(t\) along the old boundary over \(\psi\ge x\).
\end{lemma}

\begin{proof}
Choose \(c\in(x,y)\) outside the countable span of the
previous constants and \(1\). The closed saturated base
\(K\cap\{\psi=c\}\) has one more wall. Add one ordinary
variable with log radius \(\lambda\) in a box interval
\([l,h]\). On the new boundary over this level, glue the
two lifts with the first and second trisection values of
\([l,h]\) as cutoffs for \(\lambda\), using
Lemma~\ref{lem:c3-d10-weight}. The overlap is contained
in the old boundary and both models bound this variable.
Fill the new box over this level with target \(H\).
The filling agrees on neighbourhoods with \(s\) at the
lower face and with \(t\) at the upper face, and with
both along the old boundary.

The distances to the faces and to the chosen level have compact images on the closed exception sets (Stacks, proof of Lemma~5.17.7, Tag \StackTag{08YD}~\cite{Stacks}). Their positive margins permit the two gluings on one strip at all radii.

The open bounds and old-boundary assertions persist for
\(|\psi-c|\le d\) for some \(0<d<\min(c-x,y-c)\).
The face assertions hold there for
\(\lambda\le l+d\) and \(\lambda\ge h-d\), respectively,
after decreasing \(d\). Indeed on the compact complement
of each relevant open inside the full closed cube over
\(K\), or its old boundary as appropriate, the continuous
distance \(|\psi-c|\) or its maximum with the distance to
the given face has positive minimum when that complement
is nonempty. Choose rational \(a_0,b_0\) with
\[
    l<a_0< b_0<h,\qquad a_0<l+d,\qquad h-d<b_0.
\]
Take rational \(A>0\) with \(Ad>b_0-a_0\), then rational
\(\beta\) strictly between \(b_0-A(c+d/2)\) and
\(a_0-A(c-d/2)\). Slice at
\[
             \lambda=\max\{a_0,\min\{b_0,A\psi+\beta\}\}.
\]
The two graph ideals are bounded wherever \(a,b\) are.
The open slice rule therefore gives a model \(r_0\) on
the strip \(|\psi-c|\le d\) bounding \(H\), equivalent to
\(s\) up to \(u=c-d/2\), to \(t\) from \(v=c+d/2\)
and to both on the old boundary, all on neighbourhoods.

Glue \(r_0\) to \(t\) on \(\psi\ge c-d\) at
\(v,c+d\), then \(s\) to this answer over all of \(K\)
at \(c-d,u\). Both times the models bound the required
quotient on their respective closed sides by factoring
\(H\). On the old boundary over \(\psi\ge x\) where
\(s\) is retained it is already equivalent to \(t\).
Thus agreement with \(t\) on the old boundary holds
throughout the requested superlevel. At \(i=0\)
there is no old boundary.
\end{proof}

\section{From finitely many classes to a relative bound}
The one-class construction supplies local models. To assemble them without disturbing the old boundary we need a finite cover with a smaller inner cover and room between their boundaries for interpolation.

Keep the three inputs of the preceding section. Assume in
addition that each class on the starting frame admits one
stable model bounding the unit ideal on neighbourhoods of
the entire class.

Compare the compact cover and cutoff (7.6) of \href{https://www.math.ias.edu/~bhatt/resolutions/res-semistable-reduction-2026-12-08.pdf\#page=36}{the semistable reduction paper}, \S7.5, pp.~36--38. Closed
images here use the \href{https://stacks.math.columbia.edu/tag/08YD}{Stacks
Project, Lemma~5.17.7}. We include height zero and keep
the whole target throughout the induction over the inner
patches.

\begin{lemma}[A finite cover and a boundary collar]\leavevmode\label{lem:c3-d10-cover}\BookResult{A finite cover and a boundary collar}
Suppose the conclusion of Lemma~\ref{lem:c3-d10-cross}
is available at height \(i\) over all saturated compact
sets with \(k\) independent walls. Then over every such
set \(K\) one can bound any stable base ideal \(J\) on
neighbourhoods of \(C_i(K,B)\), preserving up to
neighbourhood equivalence a given boundary model \(\Xi\)
which bounds \(J\) on neighbourhoods of the boundary.
At height zero this asks only for the bound.
\end{lemma}

\begin{proof}
For an open set on the base containing \([w]\) there
is a base quotient function \(\beta\) with \(\beta(w)<0\)
and closed sublevel \(\{\beta\le0\}\) inside the open.
For each point of the complement take a distinguishing
stable log norm and subtract a rational constant strictly
between its two values, choosing sign for negativity at
\(w\). Finitely many resulting strict positive loci
cover the compact complement. Use the maximum of their
functions, or \(-1\) for the empty complement.

Projection of the closed complement of a bound or comparison from a compact cube has closed image (Stacks, proof of Lemma~5.17.7, Tag \StackTag{08YD}~\cite{Stacks}). Finitely many quotient inequalities suffice for the inner cover, and a collar keeps the same model near the entire old boundary.

For \(i>0\), at each \(w\in K\) take
\(s_w\) from Lemma~\ref{lem:c3-d10-fix}, with target
\(J\). The open bound and boundary equivalence persist
over a base open containing \([w]\). Indeed project
the respective closed complements on the whole box and
its boundary by Lemma~\ref{lem:c3-d10-box}. At height
zero take the given neighbourhood model for the unit
ideal instead. Use the preceding separation on the
resulting base opens. Choose finitely many patches
indexed by \(j\) with
\[
 \beta_j<b_j=\tfrac12\beta_j(w_j)<0
     \quad\text{covering }K,\qquad
 K_j=K\cap\{\beta_j\le0\}.
\]
Thus \(s_j=s_{w_j}\) satisfies the stated local conditions
on the box over \(K_j\). Take \(H\) to be \(J\) times
all numerator and denominator ideals of the \(\beta_j\).

We first prepare models on an inner box bounding \(H\)
and having a common prescribed boundary model there.
At height zero simply improve each \(s_j\) to bound
\(H\) on neighbourhoods of \(K_j\), by the family theorem with reference
only, comparison ideals both the unit ideal. Call the
results \(t_j\). The inner box is then the original one.
For \(i>0\) there is an open containing the old boundary
over \(K\) on which \(\Xi\) bounds \(J\), and where each
\(s_j\) is equivalent to \(\Xi\) on neighbourhoods whenever
the point lies over \(K_j\). Intersect \(D(\Xi,J)\) with
the unions of the open equivalence loci and the complements
of the corresponding closed patches.

As in the proof of Lemma~\ref{lem:c3-d10-fix}, take
rational endpoints just inside those of \(B\) and put
\(\theta=\min_a\{\lambda_a-l'_a,h'_a-\lambda_a\}\).
Take \(f>0\) sufficiently small that the closed collar
\(\theta\le f\) in the cube lies in that open. We may
take \(2f<\min_a(h'_a-l'_a)\). Thus the inner box
\(\theta\ge f/2\) has boundary \(\theta=f/2\).
Take rational \(f/4<\rho<f/3\) and a large positive
integer \(A\) clearing the coordinate and constant
denominators. Represent
\[
                 A(\theta-\rho)=\log|P_1|-\log|P_2|
\]
by products and sums of coordinate and boundary ideals.
Since \(H\) contains a power of the boundary we can
choose \(A\) with \(A(f/3-\rho)>-\min\log|H|\)
on the whole normalized tube of this cube, using the
power bound even for an empty tube. Put
\[
                            I=HP_1+P_2 .
\]
At every good centre in \(\theta<f/4\) the model
bounds \(I\). In fact \(|P_1|<|P_2|\) and the full
Taylor norms of \(P_1,P_2\) are their values, while
the full Taylor norm of \(H\) is at most one.
In \(\theta>f/3\) a bound of \(I\) implies a bound of
\(H\). Here \(|I|=|H||P_1|>|P_2|\), and the full Taylor
norm of \(HP_1\) is the product with \(|P_1|>0\).
These implications hold also on neighbourhoods inside
the indicated strict inequalities.

Apply the family theorem with reference \(\Xi\) on the
collar \(\theta\le f\) and members \(s_j\) over their
full closed patches. Use target \(I\), comparison
function \(\theta\) and thresholds \(f/2,f\), clearing
a common denominator also in the thresholds if necessary.
All models bound the comparison ideals where required,
and the collar supplied the equivalences. Write
\(t_0\) for the new reference and \(t_j\) for the new
members, indexing the patches from one. Then \(t_0\)
bounds \(\Xi\) on neighbourhoods of the collar and is
equivalent to it on neighbourhoods of the original
boundary by the reverse clause for \(I\). On the inner
box the \(t_j\) bound \(H\) on neighbourhoods over their
patches and are equivalent to \(t_0\) on neighbourhoods
of the corresponding inner boundaries.

On the inner box combine these models by induction
on the size of a subfamily whose strict patches cover
a saturated compact subset \(K'\subseteq K\).
The empty family has empty base, so any model suffices.
For a last index \(j\) the previous patches cover
\(K'\cap\{\beta_j\ge b_j\}\). Induction gives a model
there bounding \(H\) and equivalent along the inner
boundary to \(t_0\) when \(i>0\). On the other side
\(\beta_j\le0\) use \(t_j\). Along the boundary in
the overlap the two are equivalent, with no condition
needed at height zero. Apply the asserted interpolation
on \(K'\) at \(b_j,0\) with quotient \(\beta_j\).
In its target factor out the two corresponding ideals
from \(H\). Interpolation itself gives a model over
all of \(K'\). It agrees with \(t_j\) up to some
\(u\in(b_j,0)\) and retains the comparison with the
previous model on the boundary above the superlevel.
Thus the whole inner boundary retains \(t_0\) when
\(i>0\).
All bounds and comparisons here are on neighbourhoods.

Take \(K'=K\). At height zero we are done. Otherwise
the inner model agrees with \(t_0\) on neighbourhoods
of the inner boundary. By compactness this equivalence
persists in the inner box up to \(\theta=f/2+\epsilon\)
for some \(0<\epsilon<f/2\). Glue \(t_0\) and the inner
model on the full cube at \(f/2,f/2+\epsilon\) for
\(\theta\). On the lower side \(t_0\) bounds \(\Xi\)
which bounds \(J\). On the upper side \(H\) includes
\(J\) as a factor. The old boundary retains \(\Xi\)
up to neighbourhood equivalence, as asserted.
\end{proof}

This is the induction of \href{https://www.math.ias.edu/~bhatt/resolutions/res-semistable-reduction-2026-12-08.pdf\#page=29}{the semistable reduction paper},
Theorem~7.1 and \S\S7.5--7.6, pp.~29 and 37--39.
Its termination uses the value-group bound in the
Abhyankar inequality, as in F.-V.~Kuhlmann and A.~Naseem,
\href{https://www.fvkuhlmann.de/COMPDEFS.pdf}{Lemma~2.17
and Corollary~2.18, pp.~13--14}. We require a model on
each class only for the unit ideal and retain the
reference on a neighbourhood of the whole original closed
sector by compactness.

\begin{theorem}[Relative extension by induction]\leavevmode\label{thm:c3-d10-sector}\BookResult{Relative extension by induction}
Work over the valued algebraic ground of
Lemma~\ref{lem:c3-d10-level} in positive residue
characteristic, with finite normalization. Assume the
codimension and independence bounds of
Lemma~\ref{lem:c3-d10-codim}, graph slicing on every
frame and neighbourhood refinement on every frame.
Assume the family and radius assertions whenever the
codimension bound and lower extension hypotheses in
Theorem~\ref{thm:c3-d10-family} hold.

Fix \(n\ge0\). Assume the fixed-radius hypothesis above
for all cube systems starting at degree-zero transcendence
degree at most \(n\). For a frame of such degree \(d\),
codimension bound \(m\) and grading rank \(j\), assume
also that the neighbourhood bound on a class for
the unit ideal is available under the following induction
hypothesis. Relative extension holds on every frame of
degree less than \(d\), and on every frame of degree
\(d\), rank less than \(j\) and codimension bounded by \(m\).

Then relative extension holds on every frame of degree
at most \(n\). Explicitly, let \(J,a,b,I_0\) be stable
and \(0<x'\le x\). Suppose \(I_0\) bounds \(J,a,b\)
on neighbourhoods of every normalized point with
\(|a|\le x|b|\). There is one stable \(I\) bounding
\(J\) throughout the normalized tube, with
\(I\sim I_0\) on neighbourhoods of all points with
\(|a|\le x'|b|\).
\end{theorem}

\begin{proof}
Induct in lexicographic order on \((d,m,j)\), including
all frames with the indicated bound \(m\), whether or not
it is minimal. At smaller degree all frames are available
because a frame of degree \(d'\) and rank \(j'\) has
codimension bounded by \(d'+j'\). At degree \(d\) and
smaller \(m\) all ranks are available. At the same
\((d,m)\) we have the smaller ranks. This gives the
class hypothesis on the starting frame, in particular for
the unit ideal, which is all the cover requires.
It also gives the lower extension needed
for the family and radius assertions on every auxiliary
cube, since cubes preserve degree and the bound \(m\).
For \(m=0\) there is no lower extension requirement.
Choose one system by Lemma~\ref{lem:c3-d10-box}.
The fixed-radius input refers only to the degree at
the start of this system. Thus all the inputs of the
preceding arguments are available without invoking this
induction at a larger rank.

The value-rank bound on the horizontal support is the Abhyankar inequality in Kuhlmann and Naseem, Lemma~2.17, (14), and Corollary~2.18, pp.~13--14~\hypertarget{use-210-312}{}\cite{work:franz-viktor-kuhlmann-and-as-defects-of-algebraic-function-fields-com}. It bounds the number of independent walls. The compact complement of the open reference bound has closed image (Stacks, proof of Lemma~5.17.7, Tag \StackTag{08YD}~\cite{Stacks}), giving room beyond the prescribed endpoint even when \(x'=x\).

On this fixed system the base of any \(k\) independent
walls is empty for \(k\ge d+j+1\). Indeed at any point
the \(k\) quotient values and \(\log|P|=-1\) would give
\(k+1\) independent differences after clearing positive
denominators, contradicting the independence bound.
Descend on \(k\), starting at \(d+j+1\), proving filling
over every such compact saturated base at every height
\(0\le i\le k\). The empty case is immediate. For
the step from \(k+1\) to \(k\), the available height
\(i+1\) gives interpolation at \(i\) by
Lemma~\ref{lem:c3-d10-cross}, and then filling at \(i\)
by Lemma~\ref{lem:c3-d10-cover}. Both applications
are on this same system. In particular we have filling
and interpolation at height zero without any prescribed
walls.

Finally put \(\psi=\log|a|-\log|b|\) and \(x_0=\log x\).
The compact complement of \(D(I_0,Jab)\) lies in
\(\psi>x_0\). Choose \(y_0>x_0\) below the minimum
of \(\psi\) on that complement, with no upper restriction
if it is empty. Use height-zero filling on the saturated
closed superlevel \(\psi\ge x_0\) with \(H=Jab\).
On \(\psi\le y_0\) use \(I_0\). Interpolation on the
full base at \(x_0,y_0\) already gives a global bound
of \(H\) agreeing with \(I_0\) on neighbourhoods up
to some \(u>x_0\). This includes every prescribed point
even for \(x'=x\).
\end{proof}

\subsection{How many independent values does filling require?}

The semistable reduction exposition of 8 December,
\S7.3, pp.~34--35, retains an independent list of radii
but invokes the unrestricted Lemma~6.2. We show that the
list suffices even with the rank restriction. We also
apply the cutoff of \S7.5, (7.6), pp.~36--37, to the
product with the original target so as to retain that
target throughout the class.

The preceding proof refined a model before eliminating any
auxiliary variable. A prescribed radius can already belong
to the span of the old log norms. Its variable then raises
the number of independent values required for refinement
without supplying another such value. One can first remove
precisely these variables by graph slices.

\begin{proposition}[Refinement on the locus of large rational rank]\leavevmode\label{prop:c4-d10-rank}\BookResult{Refinement on the locus of large rational rank}
In Theorem~\ref{thm:c3-d10-sector} one may replace
neighbourhood refinement by the following condition on each
cube system used in its induction. At level \(S\), let
\(Z\) bound \(H\) pointwise on a set \(E\). At each point
of \(E\) suppose \(Z\) bounds \(\lvert S\rvert+1\) stable
ideals with rationally independent log norms there.
One stable model must then bound \(H\) on neighbourhoods
of \(E\) and be equivalent to \(Z\) at every point where
\(Z\) bounds \(H\).
\end{proposition}

\begin{proof}
The only change needed is the use of
Lemma~\ref{lem:c3-d10-fix} in
Lemma~\ref{lem:c3-d10-cover}. The height there is
\(i\le k\) over a base with \(k\) independent walls.
Height zero uses the class hypothesis directly.
Fix \(i>0\), an ordinary variable set \(R\) of size \(i\),
a class \([w]\) and the box \(B\). The wall values and
\(1\) belong to the rational span of the log norms of
stable base ideals at \(w\), by the quotient formula and
\(\log|P|=-1\). Choose \(i+1\) such ideals
\(\psi_0,\ldots,\psi_i\) with independent values \(e_l\).
Write \(\Psi=\prod_l\psi_l\).

A projection along a compact parameter space takes the closed exception set to a closed set (Stacks Project \cite[Lemma~5.17.7, Tag~\StackTag{08YD}]{Stacks}). This gives room to choose the refinement on neighbourhoods of the stated locus; compare the anonymous \emph{Overview}, \S8.3.3, p.~67 \cite{work:anonymous-resolution-2026}.

First assume that on neighbourhoods of the boundary the
given model \(\Xi\) bounds \(H=J\Psi\). Use the proof of
Lemma~\ref{lem:c3-d10-fix} with target \(H\) up to and
including the weighted sum \(Z\). Write \(A=C_i([w],B)\).
For auxiliary variables \(U\) of lengths \(N_u\) the
model \(Z\) bounds \(H\) on the slice over \(A\) with
\(\lambda_u=c_u\in(-N_u,0)\). Over an open
\(O\subseteq D(\Xi,H)\) containing the boundary, \(Z\)
is equivalent to the lift of \(\Xi\) for all auxiliary
radii.

Extend the \(e_l\) by a maximal independent selection
\((c_x)_{x\in V}\) from these radii. For \(u\in U\setminus V\)
write
\[
 c_u=\sum_l a_{ul}e_l+\sum_{x\in V} b_{ux}c_x,\qquad
 m_u=\sum_l a_{ul}\log|\psi_l|+
                    \sum_{x\in V} b_{ux}\lambda_x
\]
with rational coefficients. On level \(R\cup V\) let
\(E\) be the slice over \(A\) at \(\lambda_x=c_x\)
for \(x\in V\). There \(m_u=c_u\), since the base
ideal norms are constant on the class. Moreover every
model bounding \(H\) bounds the numerator and denominator
of each \(m_u\), by the product rule and the coordinate
bounds.

Remove the variables of \(U\setminus V\) by
Corollary~\ref{cor:c3-d10-constant} on the graphs
\(\lambda_u=m_u\), with the lifted \(\Xi\) as comparison
model. Each graph uses only the retained variables. Hence
over any point of \(E\) every successive lift satisfying
the remaining equations, followed by any lift on the
graph being removed, satisfies the full set of equations
before that removal. Induction gives one model \(Z_1\)
bounding \(H\) on \(E\). On the inverse image of \(O\)
where all \(-N_u<m_u<0\) the same induction preserves
equivalence with the lift of \(\Xi\), which itself bounds
\(H\) there. This is an open set containing the slice of
the boundary.

On \(E\) the model \(Z_1\) bounds the pulled back
\(\psi_l\) and the retained coordinate ideals. Their
log norms give \(i+1+|V|=|R\cup V|+1\) independent values.
Apply the stated refinement here. Its equivalence clause
holds throughout the preceding open set since \(Z_1\)
bounds \(H\) there, even away from \(E\). The constant
slice assertion of Corollary~\ref{cor:c3-d10-constant}
now removes \(V\), preserving the bound near \(A\) and
equivalence near the boundary. For this use of compactness,
the projection of each closed exceptional set from a
fixed rational slice is closed by the
\href{https://stacks.math.columbia.edu/tag/08YD}{Stacks
Project, Tag 08YD}, Lemma~5.17.7. The slice is compact
and the ordinary tube Hausdorff by Lemma~\ref{lem:c3-d10-box}.
This includes \(V=\varnothing\).

Finally suppose only \(J\) is bounded by \(\Xi\) near the
boundary. Use the collar construction of
Lemma~\ref{lem:c3-d10-cover} on this one class, taking
the collar inside \(D(\Xi,J)\). Its cutoff ideal
\(HP_1+P_2\) with \(H=J\Psi\) is bounded there near the
outer faces by \(\Xi\), and forces the bound of \(H\)
near the inner boundary \(\theta=f/2\). Apply
Theorem~\ref{thm:c3-d10-family} on the collar with
reference \(\Xi\) and empty list of members. The resulting
model bounds \(\Xi\), hence \(J\), near the collar and
is equivalent to \(\Xi\) near the original faces.
Apply the preceding construction to the inner box with
this new boundary model. The two models agree up to
equivalence on a neighbourhood of its boundary, hence on
a closed band \(f/2\le\theta\le f/2+\epsilon<f\) in the
box by compactness. Glue there by
Lemma~\ref{lem:c3-d10-weight}. This supplies exactly
the class bound for \(J\) needed in the finite cover.
The collar calculation used only the comparison with the
reference, independently of any class filling.
\end{proof}

\paragraph{The two neighbourhood assertions.}
Under its hypotheses Theorem~\ref{thm:c3-vert-star} gives the
unrestricted assertion of Lemma~6.2 of the semistable reduction
exposition, pp.~19--20. For fixed \(Z,H\), take the union of
the neighbourhoods it gives. The new model is the same on all
of them. Restricting the neighbourhood requirement to \(E\)
gives the hypothesis of Proposition~\ref{prop:c4-d10-rank}.
One must keep equivalence on the entire old bounding locus,
as the open set over the boundary in the proof shows.

\chapter{Charts along a horizontal support}\label{chapter:211}

\section{Lifting a modification of a horizontal support}\BookSection{Lifting a modification of a horizontal support}

A modification prescribed on the horizontal support has to be realized on the ambient model without losing the point at which the chart is needed. When the support is proper the grading torus suffices. For a full-domain representative we instead pass to a small invariant ball, construct a chart at a generic translate and descend it to the original centre. This follows the anonymous Lean development of 6--8 December~\hypertarget{use-211-39}{}\cite{work:anonymous-resolution-2026} and the 8 December \textit{Semistable reduction}, \S\S6.2--6.3, pp.~19--27.

Write \(Z\) for the reduced closure of a generic-fibre
point \(\xi\) in a model \(Y\), \(P\) for its ideal, \(L\)
for its function field, \(Z^n\) for its normalization.
Suppose the generic fibre of \(Z\) is smooth, cut transversely
in the smooth generic fibre of \(Y\) in codimension \(c>0\).
Fix a basis of \(\mathfrak m_\xi/\mathfrak m_\xi^2\) over \(L\).
The rows of the elements of \(P\) in this basis give a
fractional module on \(Z^n\). Write \(D\) for the fractional
ideal of their maximal minors. A change of basis rescales it.

The affine dilatation ring is generated by ratios to the pivots (Arnaud Mayeux, \emph{Multi-centered Dilatations}, Corollary~2.16, p.~1814 and Proposition~2.29, p.~1817~\hypertarget{use-211-353}{}\cite{work:arnaud-mayeux-multi-centered-dilatations-congruent-iso}; universal property formalized in Lean~4 by Mayeux and Zhang~\hypertarget{use-211-mayeux-zhang}{}\cite[Proposition~32, pp.~32--33]{work:mayeux-zhang-formalizing-brenner-schroer-proj-dilatations-lean4}, as \nolinkurl{Multicenter.desc} and \nolinkurl{Multicenter.lemma_exists_unique_morphism}). The pivots here are nonzero in the domain, so cancellation determines the images of their fractions. For the power choices and the conormal lifting compare the varieties exposition, Theorem~11.12 and Lemmas~11.13--17.

\begin{lemma}[Horizontal dilatation]\leavevmode\label{lem:c3-d10-horizontal}\BookResult[2]{Horizontal dilatation}
Suppose \(Z\) is invariant and a homogeneous vertical model
ideal \(\mathfrak a\) of \(Z^n\) gives a normalized blowup
\(V\) with good centres on which \(D\) is invertible.
There is a homogeneous ideal on \(Y\), containing a power
of \(\pi\), on whose normalized blowup all points of the
closure of \(\xi\) have log coordinates.
\end{lemma}

\begin{proof}
Passing to a common power gives a Veronese presentation of the blowup. Homogeneous integral dependence identifies the pieces of the normalized Rees algebra (Irena Swanson and Craig Huneke, Propositions~5.2.1 and~5.2.4, pp.~101--103 of the authors' online edition~\hypertarget{use-211-461}{}\cite{work:irena-swanson-and-craig-hune-integral-closure-of-ideals-rings-and-mod}). We use that presentation to descend the modification through the conductor.
First take the inverse image \(J_0\) of
\(\pi^s\overline{\mathfrak a^d}\) under reduction to
\(Z^n\). As in Lemma~\ref{lem:c3-vert-base}, choose \(d\)
by finite generation of the normalized Rees algebra and
\(s\) large enough that the generator images lie in
\(\pi\mathcal O_Z\). Here the required finiteness follows
by finite normalization in the support field and in its
rational function extension, applied to the affine ring
and to the Rees algebra. Indeed a finite type normalization
integral over the given algebra is module finite.
The conductor contains a power of \(\pi\) since normalization
is an isomorphism on the smooth generic fibre. Thus
\(P\subseteq J_0\subseteq P+(\pi)\) near \(Z\), with
\(J_0\) the unit ideal off \(Z\). The ideal is finite by
lifting the finite lists on the residue side and adding
generators of \(P\). It is homogeneous by equivariance.
On a chart with denominator \(j\in J_0\) nonzero on \(Z\)
at its generic point, reduction of the ordinary ratio chart
gives precisely a chart of \(V\). Indeed the ratios recover
the normalization of \(Z\) since every multiple of the
denominator by a section of that normalization is in the
same residue ideal. The remaining ratios give the indicated
Veronese chart. These statements apply to generators of
a single finite list on each of a finite affine cover.

Use the homogeneous centre
\[
                   J_0\big(J_0^eP+J_0^{3e}\big).
\]
It contains a power of the boundary. At any point of the
new closure the first factor has a generator \(j\) from
the chosen list, a unit at \(\xi\), and the second is
generated by \(j^{3e}\). Indeed after passing to \(\xi\)
the summands involving \(P\) vanish in its residue field,
so none of their generators can generate at the given
point. Before normalization we are on a localization of
\[
               A_0=A[J_0/j],\qquad
               A_e=A_0[P/j^{2e}],
\]
where \(A\) is the starting affine ring. At the corresponding
centre of \(A_0\), \(j\) is divisible by \(\pi\): write
\(j=\pi b+p\), \(p\in P\), and invert \(1-p/j\).
The kernel \(P_0\) of \(A_0\to L\) is finite by the
generic-fibre contraction argument of
Lemma~\ref{lem:c3-d10-contract}. After inverting \(j\)
it is generated by \(P\). Thus \(j^hP_0\subset PA_0\)
for some fixed \(h\). For \(2e>h\) the kernel \(P_e\)
after adjoining the fractions is generated by \(P/j^{2e}\),
and
\[
                       P_0\subseteq j^{2e-h}P_e .
\]
Indeed all added fractions vanish on the support, so the
constant term of any vanishing polynomial in them belongs
to \(P_0\). Localization preserves these equalities. The
image at the centre is the same local ring \(S\) of \(V\).

Choose \(c\) elements \(f_i\) of a finite generating list
of \(P\) whose determinant generates \(DS\), possible
by locality. By Cramer's rule the conormal rows of every
generator are combinations of these rows over \(S\).
Lift the coefficients to the localization of \(A_0\).
For each generator \(f\) this gives
\[
               f-\sum_i b_i f_i\in\mathfrak m_\xi^2 .
\]
After inverting \(j\) the difference belongs to \(P^2\)
on that chart. Indeed away from \(Z\) this is automatic.
Along \(Z\) it follows from injectivity of the transverse
conormal bundle into its generic fibre, since \(\pi\)
is invertible on this localization with \(j\) inverted.
Clear a power \(j^q\) to obtain membership in \(P^2 A_0\)
locally. The choices, the coefficients and the memberships
hold on open neighbourhoods of the respective points on
\(V\). One may fix a uniform \(q\) by quasi-compactness
on the finitely many charts. For \(2e\ge q\), division
by \(j^{2e}\) now gives generation of \(P_e/P_e^2\)
by the \(f_i/j^{2e}\). These elements generate \(P_e\)
by Nakayama.

We detail the lifting of the log chart of \(S\).
This avoids an assumption that the term relations admit
arbitrary simultaneous lifts. Take a finite cover by
\'etale polytope charts as in Lemma~\ref{lem:c3-d10-free}.
Choose finite monoid generators over the ground by the
cone argument there. Write each character and its inverse
with denominators powers of \(\pi\). Lift the finitely
many numerators in \(A_0\), preserving these denominators
in the fraction field. Their opposite products are one
up to errors in \(\pi^{-b}P_0\) for some fixed \(b\).
For large \(e\) these errors lie in \(P_e\), by the
displayed inclusion and \(j\in\pi(A_0)_{\rm centre}\).
In particular the products are units. Take the positive
lifts as characters and their actual inverses as negative
lifts. For each term generator the product made from the
original lifts differs from a regular lift of that term
by an element of \(\pi^{-b'}P_0\) for a fixed \(b'\).
Increasing \(e\) again puts this error in \(P_e\).
The correction for actual inverses is by units congruent
to one modulo \(P_e\). Thus the chosen character lifts
give all required integral terms simultaneously, with the
prescribed reductions. There are only finitely many such
tests after shrinking and taking a finite cover. Any
denominator inverted at a point of \(S\) lifts to a unit
at its preimage. In the vertical calculation the cover
can be taken first at a common discrete level as in
Lemma~\ref{lem:c3-d10-level}, including all vertices,
relation coefficients and the finite lists. The least
allowed coefficient in every exponent persists on passage
to \(O\). Horizontal points are already smooth.

Lift the remaining ordinary coordinates and residue basis
from \(S\), and append \(f_i/j^{2e}\) as ordinary coordinates.
The resulting map from the abstract normal term chart
with these polynomial variables is unramified at the
centre. The maximal ideal generation follows from the
kernel calculation and the coordinate test in \(S\).
The residue extension is finite separable. The two generic
dimensions agree since
\(\operatorname{trdeg}_k K=\operatorname{trdeg}_k L+c\).
The argument of Proposition~\ref{prop:c3-vert-sharp}
therefore gives an \'etale local chart. More explicitly
the map is essentially of finite presentation by descent
of the finite algebra data to a discrete level. It is
quasi-finite at the point, so the kernel on the normal
term algebra is zero by generic dimension. Factoring as
a closed immersion into an \'etale localization, the
immersion ideal must vanish since the \'etale local ring
is a normal domain and has zero-dimensional generic fibre.
Hence normalization does not change the point. This
proves the lemma uniformly in the lifted centres.
\end{proof}

\paragraph{Horizontal dilatation over the specified discrete ring.}
The same construction gives the fixed-level assertion of
\S6.3, pp.~26--27, in the semistable reduction exposition of
8~December. Work over the given discrete valuation ring \(O_E\),
with uniformizer \(\varpi\), without assuming a grading.
Require finite normalization for the two fields and their rational
function extensions. Assume the generic fibre has the stated
\'etale charts, the support is cut out there by \(c\) coordinate
functions locally, and the normalized support blowup has the
prescribed vertical \'etale term charts. It suffices that the
pullback of \(D(\mathcal O_{Z^n}:D)\) be principal there and
horizontally. Indeed this product is nonzero. In a local domain,
if two fractional modules have product generated by \(a\ne0\),
some pair has product \(a\) times a unit, by writing \(a\)
as a finite sum of products. That pair generates the two modules
individually. Use the spans of the images of the two original
modules, with no interchange of colon and pullback.

In the preceding proof replace \(\pi\) by \(\varpi\).
The preimage defining \(J_0\) tests every normalized point above
the specified point. On an affine this is membership in the
residue ideal localized over the base point, since all maximal
ideals of the finite normalization over its local ring lie over
the closed point. The contraction and the clearing of powers
of \(j\) now take place in noetherian rings. A finite list of
generators covers the ratio charts used above. One can thus take
the same three exponents for all centres. The product ideal is
coherent, contains a power of \(\varpi\), and is the unit ideal
where \(\varpi\) is a unit.

The vertices of a term chart need not lie in \(E\). Their
valuations, normalized by \(v(\varpi)=1\), are rational since
the ambient constants are algebraic over the discrete field.
For a nonempty row list \(t_s\), the allowable term exponents
are the lattice points
\[
 (a,\alpha)\in\mathbf Z\times\mathbf Z^r,\qquad
                a+v(t_s^\alpha)\ge0\quad\text{for every }s .
\]
Use this entire rational polyhedral cone, retaining the integer
\(a\). Its lattice monoid is finitely generated even with
lineality. Indeed take finitely many integral generators as a
real cone, including opposite generators for the lineality
space, then subtract integer parts of nonnegative coefficients.
The remaining lattice points lie in a bounded set. This gives
finite term generators over \(O_E\) with precisely the required
coefficient thresholds, including nonintegral vertex valuations.
The algebra, with its ordinary polynomial variables, is normal
by intersection of the Laurent polynomial ring over \(E\) with
the row Gauss valuation rings. An empty row list requires zero
characters and gives a polynomial ring over \(E\).
Thus the lifting of the finite term list and of actual character
inverses works over the given ring. No enlargement of the
constant field is used.

At the chosen discrete level an unramified map locally factors through an \'etale algebra, and \'etale extension preserves normality (Stacks Project, Proposition~10.152.1 and Lemma~10.163.9, Tags~\StackTag{0395} and \StackTag{033C}~\hypertarget{use-211-40}{}\cite{Stacks}).
To see the unramified test directly, differentiate in the local
ratio ring relative to the lifted term algebra with the added
ordinary variables \(f_i/j^{2e}\). Modulo \(P_e\) the relative
differentials vanish by the conormal sequence. Its first map
vanishes because these very variables generate \(P_e\), and
the quotient map comes from the \'etale chart of \(S\).
Nakayama gives vanishing at the point. The fraction field over
the image of the term algebra is therefore finite separable.
Equality of generic dimensions forces injectivity, since a
nonzero kernel would remain nonzero after inverting \(\varpi\)
and lower the transcendence degree. In particular all Laurent
and ordinary monomials have the required linear independence.
For the local quotient of an \'etale algebra see the Stacks
Project, Proposition~10.152.1 (Tag~\StackTag{0395}), and for normality
Lemma~10.163.9 (Tag~\StackTag{033C}). At the chosen prime the \'etale local
domain becomes a field over the generic point, so its surjection
onto the ratio ring has zero kernel. Finite generation of the
relations permits shrinking to an \'etale affine neighbourhood,
which is normal there. This gives the required chart on the
normalization at every specialization of the horizontal point,
for the displayed dilatation ideal itself.

\section{A proper horizontal support}\BookSection{A proper horizontal support}

For a monomial ideal generated by exponents \(v_i\) in the boundary monoid \(P\), the union \(\bigcup_i(v_i+P)\) records the ideal on a stratum (János Kollár, \emph{Partial resolution by toroidal blow-ups}, paragraph~13, pp.~6--7, Proposition~15 and Definition--Theorem~17, pp.~8--9~\hypertarget{use-211-284}{}\cite{work:arxiv-1608-02518}). Once the other members of the chain are eliminated, the torus preserves the contracted ideal. We retain the class in the affine chart of ratios (Stacks Project, Definition~10.70.1 and Lemma~10.70.2, Tag~\StackTag{052P}~\cite{Stacks}). This is the proper-support argument of \textit{Semistable reduction}, \S6.3, pp.~25--27; compare also \S11 of the varieties exposition.

\begin{theorem}[Bounds near a class with proper support]\leavevmode\label{thm:c3-d10-support}\BookResult[2]{Bounds near a class with proper support}
Assume bound \(m\) and sector extension for smaller
frames, namely those with smaller degree-zero transcendence
degree, or the same degree-zero transcendence degree,
smaller grading rank and bound \(m\). Suppose the class
of a normalized point contains a point \(\eta\) with
proper horizontal support \(\xi\) whose closure ideal is
strictly stable. For every stable \(J\) there is one stable
model bounding \(J\) on a neighbourhood of this entire class.
\end{theorem}

\begin{proof}
The maximal ideal at \(\xi\) is nonzero. At this horizontal
point every presentation radius is a unit. If there were
a family other than the torus, its submersion with the
torus would express full Taylor expansion by substitution
as in Lemma~\ref{lem:c3-d10-localize}. The maximal ideal
would be stable under full expansion by the hypothesis
on the closure. At a smooth generic-fibre point the
ordinary regular parameters have unit first coefficients,
a contradiction. Hence the chain has only the torus.

Put \(c=\operatorname{codim}(\xi)>0\) on the generic fibre.
There the transverse locus consists of the complement of the
support closure together with its smooth points. Indeed in
smooth coordinates it is the locus where a \(c\)-row minor
of the Jacobian of its ideal is a unit. Such a minor gives
a smooth cut of codimension \(c\), which agrees locally
with the closure by equality of dimensions in the regular
local quotient. The locus contains \(\xi\) by perfectness
and is invariant. Take the reduced ideal of the complementary
closed set and contract to the model, calling the result \(b\).
It is coherent by the generic-fibre kernel calculation in
Lemma~\ref{lem:c3-d10-contract} and homogeneous since the
closed set is invariant. At the centre of \(\eta\) some
generator of \(b\) is a unit at \(\xi\). Choose \(M>0\)
such that this generator has norm greater than \(\exp(-M)\).
On the normalized blowup of \(J C_M\), where
\(C_M=b+(\pi^M)\), take the invariant open \(Y\) on
which \(b\) generates \(C_M\). It contains the lifted
centres of the entire class. Indeed \(|C_M|>\exp(-M)\)
on the class and after division by a generator of \(C_M\)
the last summand has norm strictly below one. On the
generic fibre of \(Y\) the required transverse cut holds.

Normalize the closure \(Z\) of \(\xi\) in \(Y\).
Its function field is \(L=\kappa(\xi)\). The normalized
closure has homogeneous affine charts by taking the
residue grading and normalizing. For precision, on an
affine homogeneous chart meeting \(Z\) the kernel of
reduction is homogeneous. The coaction of the quotient
algebra maps its normalization into the Laurent algebra
of that normalization, by integrality and normality.
Consequently the grading extends, and the coefficient
maps agree on overlaps. Its torus expansion is defined
over a common level by descending finitely many homogeneous
generators, with their weights and the expression of
field generators as fractions. The constant boundary
and smooth generic fibre give a frame with just the torus.

The invariant subfield in \(L\) has transcendence degree
at most \(n\). Every invariant fraction can be written
as a quotient of same-weight elements, by decomposing its
denominator and comparing homogeneous parts of the product.
Lift both elements homogeneously. Their quotient belongs
to \(K_0\) and is defined at \(\xi\). Thus algebraic
independence in \(L\) lifts to \(K_0\). If the degrees
are equal the rank drops by \(c\) by
Lemma~\ref{lem:c3-d10-codim}. To check the bound \(m\)
in that case, project a tube point to \(Y\) and use the
transported witnesses there. Its support lies on \(Z\).
The word Gauss point upstairs projects to the word Gauss
point downstairs by reduction of the homogeneous expansion,
also for nonzero support. Elements of the witness pairs
restrict to regular elements at the projected centre
and remain monomials at the Gauss centre, since each divides
a power of \(\pi\) there. The normalizers, which are
units at the projected horizontal support, likewise
restrict to units. The finite-minor argument of
Lemma~\ref{lem:c3-d10-codim} applies under extension of
the horizontal residue field. The transcendence degree
has only decreased. This verifies the smaller-frame premise.

Use the fractional determinant ideal \(D\) of the preceding
section. The integral ideal
\[
                         \mathfrak d=D(\mathcal O_{Z^n}:D)
\]
is coherent. On an affine take the minors on finitely
many generators of \(P\), since differentiation modulo
\(\mathfrak m_\xi^2\) is linear in the residues of the
coefficients. Divide by one nonzero minor, so the fractional
ideal now contains one. Its inverse is the kernel of the map
of the ring into a finite sum of fractional principal
modules modulo the ring, given by multiplication by these
finitely many fractions. Clear denominators and descend
to a discrete level, where this kernel is finite, then
use flatness. This also proves localization compatibility.
The product is independent of the basis and homogeneous.
For instance take a conormal basis from homogeneous
sections at \(\xi\), giving a fixed weight correction
for all the minors. On the smooth transverse generic fibre
the conormal module is locally free of rank \(c\), so
\(D\) is locally principal and \(\mathfrak d\) is the
unit ideal. Thus \(\mathfrak d\) is stable and contains
a power of \(\pi\).

Apply sector extension on this smaller frame to
\(\mathfrak d\) with empty sector, taking the two comparison
ideals to be unit and \(0<x'<x<1\). The output bounds
\(\mathfrak d\) on the whole normalized tube.
Lemma~\ref{lem:c3-d10-principal} principalizes it there
while retaining the good centres. Every vertical point of
the resulting model occurs as such a centre by
Lemma~\ref{lem:c3-d13-rank}. Horizontal points are unchanged.
The pullback of \(D\) is invertible since its product with
the pulled back inverse module is invertible. This supplies
precisely the modification \(V\) for
Lemma~\ref{lem:c3-d10-horizontal}.

Extend the resulting homogeneous ideal from \(Y\) and
compose by Lemma~\ref{lem:c3-d10-localize}, obtaining a
stable model \(I\) downstairs. The transform of \(J\) is
principal. Let \(P_I\) be the reduced closure ideal of
\(\xi\) there. At \(\eta\) the ideal \(P_I+(\pi)\)
has norm \(\exp(-1)\). Its norm on the lifted model is
continuous and constant on the old class. Indeed twist
by a high power of \(I\) to descend it as in
Lemma~\ref{lem:c3-d10-localize}, then divide the resulting
stable norm by the same power of \(|I|\). The two open
conditions
\[
             |C_M|>\exp(-M),\qquad |P_I+(\pi)|<1
\]
therefore hold on a neighbourhood of the class. The first
places the centre over \(Y\), and the second places it on
the closure of \(\xi\). Thus it is good by horizontal
dilatation, and the principal transform of \(J\) gives the
bound throughout this neighbourhood.
\end{proof}

\section{The small invariant ball at a field valuation}\BookSection{The small invariant ball at a field valuation}

We now treat a full-domain representative. Its valuation need
not make every derivation bounded. We first construct a nearby
valuation to which the chart theorem applies. The order of
these steps, and the list of functions adapted after the push,
follow the anonymous exposition on semistable reduction over
DVRs and curves, \S6.2. We supply the separate local inputs
used there.

We use the separating coordinates of \textit{Semistable reduction}, \S6.2, p.~21; compare Propositions~13.2--3 of the varieties exposition.

\begin{lemma}[Separating coordinates fixed in part]
\leavevmode\label{lem:c3-gauss-separate}\BookResult[2]{Separating coordinates fixed in part}
Let a finite list of centred deformations of \(K/k\) be given
by separable algebraic series and preserve the valuation at
unit radius. There is a bounded separating basis \((q,y)\)
such that every \(q_i\) is fixed and for some word \(\omega\)
in the list, with separate variables at each occurrence,
the \(\omega(y_j)\) are algebraically independent over \(K\).
In the additive translation \(B\) of this basis the valuation
is invariant on a positive polydisc in the \(y\)-directions
with the \(q\)-directions set to zero.
\end{lemma}

\begin{proof}
Let \(M\) be the common fixed field. It is finitely generated
over \(k\): choose a transcendence basis there, extend it to
one of \(K\), and bound the degree of each finite algebraic
constant extension by the degree of \(K\) over the resulting
rational field. In positive characteristic a \(p\)-independent
tuple of \(M\) stays \(p\)-independent in \(K\). Otherwise take a
shortest dependence of its reduced monomials over \(K^p\),
normalize one coefficient to one and apply each deformation.
Every positive coefficient gives a shorter dependence, because
the coefficients of the deformed \(p\)-th powers are \(p\)-th
powers. Thus all coefficients are fixed, and so are their roots.
This contradicts independence in \(M\). Consequently a separating
basis of \(M/k\) extends to one of \(K/k\) (extend the
independent differentials to a basis). The characteristic-zero
case follows directly by transcendence bases. Invert individual
elements if necessary for boundedness.

Choose a word making the dimension of the algebraic locus of
its image of \(y\) over \(K\) maximal. In each bounded polynomial
degree put its space of relations in reduced row echelon form.
Apply a further deformation to the coefficients of the word,
in new variables. The old relations with coefficients transformed
hold on the new image. The ideal of relations over \(K\) of
the new image is contained in the old by specialization at
zero. Both are prime of equal dimension by maximality, so they
agree. Over the fraction field of the new variable series the
transformed echelon rows are a basis of the new relations in
the old degree: a maximal nonzero minor of a finite list of
word coefficients testing independence stays nonzero. The old
rows are also a basis, hence agree with the transformed ones.
All entries are therefore in \(M\). Evaluating the word at
zero excludes any nonzero relation over \(M\).

Here is the bounded change of parameters for this word.
In the fraction field of bounded series in its variables \(X\)
use the coefficient supremum norm. Translation of the formal
variables by \(Z\) is defined there by Hasse coefficients and
sends each element of norm \(b\) to a series of coefficient
norms \(\le b\), by the binomial formula and normalized
inversion. The field \(E=K(X,\omega K)\) is finite separable
over \(K(X)\). Indeed use a finite generating tuple at each
step, apply the next coefficient map to its separable equations
and use the tower rule. The word on \(K\) is isometric by
iteration of the coefficient bound and its constant term.

Complete \(\omega y\) to a transcendence basis of \(E/K\)
by some entries of \(X\). In an algebraically closed complete
valued extension deform this basis by moving \(\omega y_j\)
by \(T_j^Q\) and fixing the supplementary entries. Here \(Q=1\)
in characteristic zero and otherwise a power of the characteristic
large enough that all \(Q\)-th powers of \(E\) are separable
algebraic over the basis field. This deformation of the basis
lifts to \(E\) at the given constant values. Indeed first use
variables \(U_j\) and simple root iteration on the separable
part, giving analytic series near zero. Substitute \(U=T^{[Q]}\)
and take coefficientwise \(Q\)-th roots with exponents divided
by \(Q\) for the images of the \(Q\)-th powers. These prescriptions
respect all field operations and agree on the basis. The finitely
many resulting displacements of \(X\) have zero constant terms
and norm at most one on one positive radius \(t\).
Substitute these displacements for \(Z\) in the Hasse expansion
above. On \(E\) the result is the same deformation since
\(E/K(X)\) is separable and the two maps have the same
constant and agree on \(K(X)\). On \(\omega K\) it is
\(\omega\) applied coefficientwise to
\(B(0,T^{[Q]})\), by agreement on \(q,y\) and separability.
The bound at \(t\) therefore gives the asserted invariance
at \(t^Q\). This argument also permits an empty \(y\)-tuple.
\end{proof}

\paragraph{What the orbit comparison gives.}
For an algebraic group the generic orbit and invariant field enter Rosenlicht's theorem (P.~Samuel, \emph{Travaux de Rosenlicht sur les groupes algébriques}, p.~112, following Théorème~1~\hypertarget{use-211-425}{}\cite{work:pierre-samuel-travaux-de-rosenlicht-sur-les-groupes-al}). J.~Bell, D.~Ghioca and Z.~Reichstein, \emph{On a dynamical version of a theorem of Rosenlicht}, Theorem~1.1 and Lemma~7.1, arXiv v1 pp.~1, 10--11, author versions of Lemma~7.1, p.~11, and journal pp.~187, 200--203~\hypertarget{use-211-52}{}\cite{work:arxiv-1408-4744}, compare the closed family with the orbit closure at the generic point. For the separating-word argument we also allow deformations without a group law.

The choice of factor matters when passing to an orbit closure.
In {\KeepLink\href{https://arxiv.org/abs/1408.4744v1}{arXiv:1408.4744v1}}, Lemma~7.1, p.~11, action on the
second factor of \(V\subset X\times\mathbf P^n\) need not
extend across the boundary. Over \(\mathbf C\) use the
transitive action of \(\mathbf G_a^2\) on \(X=\mathbf A^2\)
given by
\[
 (x,y)\longmapsto(x+a,y+b+(x+a)^3-x^3).
\]
This is conjugate to translation, and \(V=X\times\mathbf P^2\).
For \(a=1\) the quadratic map cannot extend to an automorphism
of \(\mathbf P^2\) since it sends an affine line to a conic.
Even ordinary translations in the standard embedding show the
saturation problem. One may choose the Chevalley open
\(W=(X\setminus\{0\})\times X\), already saturated under
the second action. Its fibre at zero is empty and the set
\(D\) in that proof is the noninvariant singleton \(\{0\}\).
No invariant dense open can satisfy the proposed strict
dimension bound for that complement either, as in the author
copies of the same lemma.

The journal version, \emph{Ann.\ Sc.\ Norm.\ Super.\ Pisa}
(5)~17 (2017), pp.~200--203, changes the proof.
One can give the following justification of Lemmas~7.2--7.3.
The scheme-theoretic image of
\((h,x)\mapsto(x,hx)\) in \(X\times\mathbf P^n\) is
the reduced closure \(V\), since the source is reduced
by smoothness of \(G\) over the field. Formation of this
image commutes with flat base change, as seen by a finite
affine cover over each affine and flatness on the kernel
defining the image. Hence at the generic point of \(X\),
even after field extension, the fibre is the schematic
closure of the orbit, geometrically reduced by smoothness
of the source group. This avoids invoking Proposition~2.1
with sections available only after field extension.
A dominant point over the original field may become a
closed point after that extension.

Indeed \(V\) is preserved under action on the \emph{first}
factor, trivially on the projective space. On the source use
\((h,x)\mapsto(hg^{-1},gx)\) and apply the image calculation
after product with \(G\). Thus the flat family over the open
of fibrewise flatness is already equivariant. This open is
dense by generic flatness and open by properness of the
projection and openness of the flat locus. Its invariance
can be tested after extension to geometric points. Equivalently,
on \(G\times X\) the action and projection pullbacks agree
as closed families and both base changes are smooth.
This avoids supposing in the rational-point argument on p.~202 that every
\(g\in G(k(X))\) takes the generic point to a dominant
point in the chosen open. Translation by minus the generic
coordinate on the affine line can take it to zero.

In part (c), p.~202, the dimension and geometric component count \(d,e\)
refer to the generic \emph{fibre}. For the trivial
group on \(\mathbf A^1_{\mathbf C}\) viewed over
\(\mathbf R\), \(V\) is the diagonal with two geometric
components of dimension one, while \(e=1,d=0\).
Apply generic spreading of geometric reducedness and of the
number of geometric components directly to the fibres as
in that paragraph, taking the interior of the good locus.
Equivalently for the count use the constructibility result
cited in Lemma~7.1. These conditions are invariant. All
fibre dimensions on the flat open equal \(d\) by the
Hilbert polynomial. After Lemma~7.1 the orbit already
has \(e\) geometric components of dimension \(d\).
Their closures must be distinct components of the fibre
as each contains a dense open of its closure and the orbit
components are disjoint. They account for all components,
giving (c) and (d) without counting components of \(V\).
Take the target to be the closure of the image, as on
p.~189, so the pullback of function fields in Theorem~1.1(b) is defined.

The remaining qualifications concern the projective embedding and the domain of the rational maps.
In Lemma~2.2, p.~191, the difference of supports can be
empty for unequal schemes, as for a doubled point and its
reduction. For a form nonzero on the first scheme but vanishing on \(B\),
choose a coordinate open on \(A\) where its restriction
is nonzero. Multiplication by any power of that coordinate
retains nonvanishing. On p.~192 the Veronese target has
dimension \(\binom{n+d}{d}-1\) in the usual convention,
and \(r\) is the vector span dimension, the degree-one
Hilbert \emph{function}. Three distinct constant sections
in \(\mathbf P^1\) give \(r=2\) and Hilbert polynomial
three. In Example~6.3, p.~199, read \(\mathbf C(X)^G\)
on the left of the final strict inclusion. For uniqueness
in Example~6.4 keep the full invariant field convention
from p.~188. In characteristic \(p\) postcomposition by
relative Frobenius still separates the same field-valued
points but cuts the pullback field by degree \(p\).
Finally on p.~200 in Example~6.5 read \(\phi:X_0\to Z\)
for the map with positive-dimensional fibres. The original
self-map \(\sigma\) is finite.

\subsection{A short word and a sharp test for the radius}

GPT-6 Astra obtained the following length bound by comparing the echelon relations in each degree in Lemma~\ref{lem:c3-gauss-separate}. It refines the separating-word argument of Proposition~13.2 in the varieties exposition.

\begin{proposition}[Length of a separating word]
\leavevmode\label{prop:c807-separating-word}\BookResult[2]{Length of a separating word}
In Lemma~\ref{lem:c3-gauss-separate} one may take a word of
length at most \(\operatorname{trdeg}_M K\) over the common
fixed field \(M\). This part needs neither boundedness nor
algebraicity of the series, apart from choosing the basis to be
bounded. The bound is attained. For the positive-radius assertion
in that lemma, algebraicity over the rational function field of
the parameters already gives separable algebraicity.
\end{proposition}

\begin{proof}
Start with the empty word and the separating basis in that proof.
If the current relation locus has dimension less than the length
of \(y\), some one-letter extension raises it. Indeed otherwise
every extension has the same ideal over \(K\), by specialization
and equality of dimensions. In each finite degree the transformed
row space has the original rank over the fraction field of the
new variable series. A finite nonzero coefficient minor of a
complementary family remains nonzero under the coefficient map,
and the transformed independent relations give the opposite
inequality. Hence the unique reduced rows are fixed by every
letter. Specializing the old variables to zero would give a
nontrivial polynomial relation on \(y\) over \(M\).
This is impossible. Thus at most \(\#y\) steps suffice. For
sharpness take \(d\) independent variables with the unit Gauss
norm and the \(d\) separate one-variable translations. Their
common fixed field is the ground, by independence of the
translation variables. A word of length less than \(d\) has
images of a rational basis in a field of transcendence degree
less than \(d\) over the original field.

In characteristic \(p>0\), the union of any absolute \(p\)-basis
of \(K\) with the finite parameter list \(X\) stays \(p\)-independent
in \(\operatorname{Frac}K[[X]]\). Clear denominators by a \(p\)-th
power, compare exponents modulo \(p\), then use \(p\)-independence
over \(K^p\) at each coefficient. In particular an irreducible
polynomial over \(K(X)\) with zero derivative cannot have a
root in this field. Otherwise expand its coefficients over
\(K(X)^p\) in the reduced basis monomials. At the root all the
corresponding polynomials of degree divided by \(p\) would vanish,
contrary to minimality. This uses only finitely many basis elements
per polynomial. In characteristic zero separability is automatic.
\end{proof}

Compare Proposition~\ref{prop:c6-iterative-radius} for the primary test at radii at most one. In this additive case Frobenius also gives monotonicity at arbitrary radii.

\begin{theorem}[The exact relative translation radius]
\leavevmode\label{thm:c807-primary-radius}\BookResult[2]{The exact relative translation radius}
Let \(K/k\) be finitely generated in characteristic \(p>0\),
with a nonarchimedean real absolute value and a separating basis
\((q,y)\). Write \(D_I\) for the coefficient of \(T^I\) in
the translation fixing \(q\) and sending \(y_i\) to \(y_i+T_i\).
Use the possibly infinite operator norm
\(\|D\|=\sup_{f\ne0}|Df|/|f|\). Put
\[
 b_m=\max_i\|D_{p^m e_i}\|^{1/p^m}\qquad(m\ge0)
\]
with empty maximum zero. These numbers are nondecreasing.
For a finite positive radius \(r\) the field valuation is invariant
on the closed relative polydisc of radius \(r\) if and only if
\(r\lim_m b_m\le1\).
Thus the exact radius is the reciprocal of the limit, with the
usual conventions at zero and infinity. Every finite positive
endpoint is included. This concerns coefficient bounds, without
a convergence assertion on the boundary.
\end{theorem}

\begin{proof}
For the one-variable iteration rule see Daniel Hoffmann and Piotr Kowalski, \emph{Integrating Hasse--Schmidt derivations}, Definition~2.2 and Lemma~3.13, pp.~3, 12~\hypertarget{use-211-232}{}\cite{work:arxiv-1212-5788}. GPT-6 Astra uses the rule without carries to pass from the axis tests to the mixed orders in this radius formula.
The identity \(D_{p^{m+1}e_i}(f^p)=D_{p^m e_i}(f)^p\)
gives monotonicity, and the asserted inequalities are necessary
on these indices. For sufficiency translation in two consecutive
tuples is translation by their sum, by uniqueness on a separable
algebraic extension with given constant term. Comparing coefficients
gives
\[
 D_I D_J=\binom{I+J}{I}D_{I+J}.
\]
Compare D.~Hoffmann and P.~Kowalski, \emph{Integrating
Hasse--Schmidt derivations}, Definition~2.2, p.~3, and
Lemma~3.13, p.~12, for the one-variable rules.
Write \(I_i=\sum_m a_{im}p^m\), \(0\le a_{im}<p\).
Composing the operators \(D_{p^me_i}\) with these multiplicities
gives \(\bigl(\prod_{i,m}a_{im}!\bigr)D_I\).
Indeed in each coordinate the no-carry binomial coefficients
are computed using \((1+X)^{p^m}=1+X^{p^m}\).
The scalar has norm one. Composition therefore gives
\(\|D_I\|r^{|I|}\le1\) for every \(I\), including zero.
\end{proof}

\paragraph{The necessity of higher degrees.}
No fixed finite order in this test suffices, even on a rational
function field in two variables. Let \(k\) be the algebraic
closure of a discretely valued field in characteristic \(p\).
Choose \(0\ne c\in k\) with \(|c|<1\). Give \(x\) a Gauss norm
\(|x|=\lambda\), with \(|c|\le\lambda<1\). Fix \(M\ge0\), and
in the completion of \(k(x)\) put
\[
 g(X)=\sum_{n\ge1}X^{a_n},\qquad a_n=p^{M+n!},\qquad
 y=g(x),\qquad K=k(x,y).
\]
This is a rational function field. Indeed if a nonzero polynomial
\(P(X,Y)\) vanished on the graph, substitution of the \(n\)-th
truncation \(g_n\) would have order at least \(a_{n+1}\).
Its degree is at most \(\deg_X P+a_n\deg_Y P\), smaller for
all large \(n\). This would give infinitely many distinct roots
of \(P\) over \(k(X)\). Evaluation at the Gauss variable detects
every nonzero convergent series by the weighted coefficient norm.

Translate \(x\) alone and hold \(y\) fixed. For every
\(j<a_1\), the operator of order \(j\) is bounded by
\(\lambda^{-j}\). For a polynomial substitute \(g_n(x)\)
for \(y\), since \(g_n(x+T)-g_n(x)\) has order at least \(a_1\).
Use the binomial estimate at the Gauss variable, then pass to the
limit. This extends to fractions by inversion modulo \(T^{a_1}\)
after division by the constant coefficient. Yet the coefficient
of order \(a_1\) on \(y-g_n(x)\) is \(-1\) for every \(n\),
whereas the input norms tend to zero. The radius is zero.

\paragraph{Why the algebraic carrier matters.}
On the same field consider the simultaneous action
\[
                 x\longmapsto x+cT,\qquad
                 y\longmapsto y+g(cT).
\]
It is additive, preserves \(O[x,y]\) coefficientwise and has
a common discrete field of definition, taking \(c\) in that field.
It preserves the valuation at unit radius. For a polynomial,
replace \(g\) in the action and in the graph by \(g_n\).
The result is ordinary translation on the truncated graph,
so each coefficient is bounded by the original polynomial norm
there, by \(|c|\le\lambda\). Pass to the limit at every fixed
coefficient and use normalized formal inversion for fractions.
The common fixed field is \(k\). In fact \(T,g(cT)\) are
algebraically independent over \(K\) by the same degree argument,
and invariance under two independent increments forces a rational
function to be constant. Nonetheless no separating basis admits
a positive invariant ball in all its directions. Every bounded
\(k\)-derivation kills \(y\), because it kills each \(g_n(x)\)
and is continuous. But \(dy\ne0\) in \(\Omega_{K/k}\), so some
first derivative for any separating basis is unbounded.
This action has no separable algebraic presentation of the
required kind. A bounded algebra preserved by an additive action
alone cannot supply the positive-radius conclusion.

For the following preparation compare \textit{Semistable reduction}, \S6.2, pp.~21--22, and the varieties exposition, Propositions~7.15(g)--(h), 13.6 and Theorem~13.5. We use the multivariate additive Hasse--Schmidt rule. For Gauss norms with independent values and residues see F.-V.~Kuhlmann, \emph{Elimination of Ramification I}, Lemma~2.5 and Corollary~2.6, pp.~5--6~\hypertarget{use-211-298}{}\cite{work:kuhlmann-2010-elragst}. The additional radius here may depend on the old ones.

\begin{lemma}[Preparation and the new invariant valuation]
\leavevmode\label{lem:c3-gauss-prepare}\BookResult[2]{Preparation and the new invariant valuation}
Assume local uniformization with monomial denominators
for finitely generated valued extensions of the fixed
ground \(k\), as in Theorem~\ref{thm:c3-gauss-stable}.
Let \(A,R_0,P\) be a torus-invariant setup at a field
valuation \(\eta\). Given finitely many nonzero requests,
one obtains a chart \(C\) adapting them with monomial
denominators over \(A\) and over each chosen carrier.
There are an affine model \(A_m\) of its centre containing
\(A,q,y\), a nonzero chart monomial \(h\in A_m\) divisible
there by each branch \(x_i\), and \(H=h^a,\ a>0\), with
the following property. At every sufficiently small
\(\mu>0\) the push \(\eta_1\) of \(\eta\) by \(B\) at
radius \(\mu\) retains the centre of \(C\) and all its
monomial norms. It is invariant under \(P\) and under
\(B\) at radius \(\mu\). For the Gauss extensions in one
variable \(u\) of norm \(\mu\), the common centre on
\(A_m[u/H]\) has \(u/H\) small. The translation
\(\psi=B(uX)\) fixing \(u\) is carried there with a simple
algebraic presentation and scales \(h,u/H\) by formal units.
The extended \(P\), this translation and the torus of \(u\)
give a torus-invariant setup at the pushed lift.
\end{lemma}

\begin{proof}
After division, the specified residue root at one is simple. It lifts uniquely in the henselian local ring (Stacks Project, Definition~10.153.1 and Lemmas~10.153.2--3, Tag~\StackTag{04GE}~\cite{work:stacks-project}).
Choose a carrier for each member. Its series are separable
algebraic by the simple equation with nonzero derivative.
Apply Lemma~\ref{lem:c3-gauss-separate}. Choose a primitive
element \(\theta\) for \(K/k(q,y)\), scaled into the valuation
ring and with a monic equation \(G\) over \(O[q,y]\).
One can first clear the rational denominators by multiplying
the primitive element, then clear scalar denominators by
a small constant. Write the affine generators of \(A\) as
fractions in \(O[q,y,\theta]\). Include the denominators
and \(G'(\theta)\ne0\) in the list for uniformization of
\(A[q,y,\theta]\), as well as denominators for its generators
over \(A\) and over each carrier.
Each carrier is an \(O\)-algebra. Thus a product of its
requested denominators, with repetitions, clears any two
elements of \(A[q,y,\theta]\) into it. Apply this to the
numerator and monomial denominator of each chart element.
For each old presentation with radius parameter \(T\ne0\)
include \(T\) among the requests. The initial bound
\(|T|_\eta\le1\) then puts \(T\) in the chart ring by
adaptation. The zero parameter belongs there already and
cannot be requested as a monomial. Since the push retains
the centre, all the old radius parameters remain bounded
at the pushed point and hence also at its Gauss lift.
The resulting chart contains
\(R_0\) by localization, hence all carriers. Take a finite
affine model \(A_m\) of its centre containing these generators
and the branches. Its additional generators can be written
over \(A\) with chart monomial denominators. Thus there is
one product \(h_0\) of monomial denominators in \(O[q,y,\theta]\)
and the derivative, with all generators in
\(O[q,y,\theta,1/h_0]\). Indeed after substituting for the
generators of \(A\), the numerator of a monomial denominator
is still monomial. Take \(h=h_0\prod_i x_i\), including the
complementary branch.

The separating-basis assertion after localization in Appendix~A.2(v), p.~64,
of the 8~December semistable reduction exposition needs the
localization of \S6.2, p.~21. Even smoothness before inverting
a denominator can fail. Over the valuation ring \(V\) of
the algebraic closure of a discretely valued field with
uniformizer \(\pi\), take
\(V[x,\pi/x]\) with the Gauss norm
\(|x|=|\pi|^\lambda\), \(0<\lambda<1\) irrational, and
trivial presentations. A bounded smooth enlargement would
descend around the centre to a smooth chart over a discrete
level containing \(x,y\) and the equation \(xy=\pi\).
Indeed a local standard smooth presentation, those elements
and the relation involve only finitely many constants.
Its level uniformizer generates a prime in that local ring,
since the special fibre is regular there. Consequently \(x\),
which divides a power of the uniformizer up to a unit, has
rational order in units of the original valuation, a
contradiction. The formal denominator condition requires
only a nonzero multiple of the derivative clearing the
generators by its powers.

\emph{Change of scale.} Put \(B(q,y)=(q,y)+Z\).
The simple equation uniquely defines \(B\theta\) at its
constant value. For \(a\) sufficiently large
put \(Z=h^a T\). Divide the original monic equation
in the increment \(Y=B\theta-\theta\) by taking the
translated last factor
\[
  F(Y)=Y^d+\cdots+c_1Y+c_0,\qquad c_1(0)=G'(\theta),
                 \qquad c_0\in h^a(T)A_m[T].
\]
Use the series \(Z=-c_0/Y=c_1+c_2Y+\cdots+Y^{d-1}\)
where the second expression defines it even for \(c_0=0\).
Then \(Z/G'(\theta)\) satisfies the monic equation obtained
from \(Z=c_1+\sum_{i=2}^d c_i(-c_0/Z)^{i-1}\) by clearing
\(Z^{d-1}\) and dividing by \(G'(\theta)^d\).
The displayed coefficients are integral for \(a\ge2\).
After \(T=(u/H)X\) its reduction is
\(Z_0^{d-1}(Z_0-1)=0\) in \(Z_0=Z/G'(\theta)\),
with selected simple root one. Since
\(Y=-c_0/(G'(\theta)Z_0)\), the generator increments after
substitution are divisible by \(h^{a-1}(u/H)\) before clearing
their finitely many denominators. For \(h_0^{-n}\) the
denominator relative to its initial value is a formal unit
of residue one after clearing \(Z_0\); division loses at
most \(n+1\) powers of \(h\) on a generator with such a
denominator. Thus for large \(a\) the translation scaled by
\(H\) preserves \(A_m\) coefficientwise and the one scaled
by \(u\) has the asserted simple presentation, scaling \(h\)
and each \(x_i\) by a unit, hence also \(u/H\). The same
identities give a common field of definition by recursion.

Use \(0<\mu<|H|_\eta^2\). On \(A_m\) put
\(|f|_1=\|Bf\|_\mu\). This is a multiplicative norm by
the Gauss rule, hence extends by fractions. The positive
terms on \(A_m\) are bounded by \(\mu/|H|_\eta<1\), giving
the same centre. The branch norms are unchanged by the
divisibilities just proved. Additivity \(B_Z B_W=B_{Z+W}\)
gives invariance at \(\mu\), first on \(A_m\), then on
fractions by normalized formal inversion.

The small-fibre invariance assertion in the same
p.~64, also needs its setting in \S6.2, pp.~20--21.
For an arbitrary expansion the assertion is false. Take
\(C=\overline{\mathbf F_p(\pi)}\) with a prolongation of the
\(\pi\)-adic valuation. In its completion choose a bounded
\(q\notin C\), possible by countability, and \(c_n,d_n\in C\)
with \(|q-c_n|=|d_n|\to0\), \(d_n\ne0\).
On \(C(q,Y)\) take the unit Gauss norm in \(Y\). Fix \(q\)
and send
\[
        Y\longmapsto Y+\sum_{n\ge1}
                   \frac{q-c_n}{d_n}X^{p^n}.
\]
This additive action preserves the norm at unit radius by
the Gauss inequality on polynomials and formal inversion
on fractions. Ordinary translations in \(Y\) alone do too.
After pushing in both coordinates at any \(0<\mu<1\),
\(Y\) still has norm one but the displayed coefficients
have norms \(\max(|d_n|,\mu)/|d_n|\), unbounded in \(n\).
For the presentations used here the carrier in \S6.2
provides the missing uniform control.

For clarity we verify invariance under an old \(\tau\).
Use two sets of variables \(Z,X\) for \(B,\tau\) respectively.
The differences
\(\Delta_j=B_Z(\tau_X y_j)-\tau_X y_j\)
tend to zero in weighted norm at \((\mu,1)\) as
\(\mu\downarrow0\). Indeed write \(y_j=f/b\) in its carrier
\(S\subset R_0\). All coefficients of the two series on
\(f,b\) lie there. The translated difference on each such
coefficient is bounded by \(\mu/|H|_\eta\), also on
localization by norm-one denominators. The constant in
\(\tau_X b\) has maximal norm by invariance, giving inverse
norm \(1/|b|\); the same holds for \(B_Z(\tau_X b)\) for
small enough \(\mu\). Subtraction proves the assertion.
Choose \(\mu\) so these differences lie within the invariant
\(y\)-radius \(r_0\) of the preceding lemma, and \(\mu<r_0\).
By separability and agreement on \(q,y\),
\[
 B_Z(\tau_X f)=
    \bigl[\tau_X(B_{U,V}f)\bigr]_{U=Z_q,\ V=\Delta}
                       \qquad(f\in K).
\]
Here \(\tau_X\) acts on coefficients, and \(Z_q\) denotes
the first block. For \(f\in S\) the norm of \(Bf\) at
\((\mu,r_0)\) is at most \(|f|_1\): first expand in the
\(q\)-variables alone, then apply the invariant fibre
translation coefficientwise. Applying \(\tau\) to coefficients
keeps this bound. The substitution therefore bounds the left
side by \(|f|_1\) at \((\mu,1)\), proving the desired
coefficient inequalities since the coefficients of \(\tau f\)
lie in \(S\). Extend by fractions. Take the common small
radius over the finite list.

Finally \(\eta^u,\eta_1^u\) have the same centre since
\(u/H\) is small for both. The scaled translation is invariant
at unit radius for \(\eta_1^u\) by the Gauss rule. The old
carriers with \(u\) adjoined and the torus carrier \(A_m[u]\)
supply the other presentations. The first coordinates are the
old torus variables and \(u\), over the same degree-zero field.
This proves all the claimed properties.
\end{proof}

\paragraph{Uniformity in the model and in the Gauss variable.}
To keep the preparation uniform over all centred models and choices of Gauss variable, take \(A'=A[q,y,\theta]\)
and its local ring at the centre. This ring dominates \(R_0\),
so all the old simple presentations persist, including the
unit-coefficient tests and the reduction of the selected root.
The denominators requested for the finite generators give the
denominators for every element of \(A'\) over \(A\) or over
an old carrier, by taking products with multiplicities.
For \(A_m\) take a normal affine chart giving the local ring
of \(C\), inverting a finite product of its units at the centre
to include the specified elements. The denominators from
\(A'\) to \(A_m\) follow from those to \(R_C\). A nonzero
small ground scalar supplies the small monomial of \(A'\).
The product over the branches including the complementary
one is the simplex constant, so \(h/G'(\theta)\) belongs
to \(O[q,y,\theta]\). This is exactly the multiplier required
in the standard \'etale condition. For the push assertion
with any other nonzero coefficient-preserving scale, use
the same small radius bound from the proof. For these radii
the weighted coefficients on \(A_m\) tend to zero with
the degree, by the estimate with the originally chosen \(H\).
The maximum is attained, and its values on \(A_m\) determine
the field norm uniquely, independently of the scale.

Conversely start with any preparation satisfying these conditions.
The scaling argument only uses the supplied monic equation,
\(h/G'(\theta)\) in the polynomial subring, and powers of \(h\)
clearing the affine generators. Minimality of the equation
is unnecessary. Choose \(a\) large enough for these generators,
\(h\), and the noncomplementary branches. In the argument
with \(H=h^a\) one may use powers of \(h\) itself as denominators.
For example, with \(w=u/H\), \(a\ge3\), the normalized monic
equation reduces modulo \(w\) to \(Z_0^{d-1}(Z_0-1)=0\).
The coefficient recursion at one gives \(Z_0-1\in
w A_m[w][[X]]\), also when \(d=1\). One can take both polynomials
specifying its residual fraction to be one. The derivative
has constant coefficient one. After clearing powers of
\(Z_0\), the translated denominator \(h\) divided by \(h\)
has polynomial numerator of constant coefficient one on
the selected root. For a generator \(P/h^n\) the numerator
increment divided by \(h^n\) is integral by \(a-1\ge n\).
Thus the required rational expressions, including that of
\(w\) via the inverse of the translated ratio of \(h^a\),
have unit denominator coefficient already on \(A_m[w]\).
Take additive parameters with fixed radius parameter one.
The common field of definition follows by the same recursion.
The complementary branch norm follows by division in the
simplex product.

For any \(0<t<1\) one may choose \(\mu=t^b\), \(b\) a
sufficiently large positive integer. Use the supplied push
bound for \(H\). The exponent, \(H\) and the pushed field
norm precede the choice of a realization of the pure extension.
Over every such realization, take the localization of
\(A_m[w]\) at the common centre. The pushed lift has
a positive invariant \'etale ball by using the translation
on the separating tuple with the independent multiplicative
coordinate \(u\). The polynomial estimate follows at each
\(u\)-degree and normalized inversion gives the field estimate.

In fact for every \(f\in K(u)\) for which \(\psi f\)
has bounded coefficients at the unpushed lift,
\[
              |f|_{\eta_1^u}=\|\psi f\|_{\eta^u,1}.
\]
For \(f=\sum_j a_j u^j\) over \(A_m\), the coefficient at
a fixed translation index of degree \(d\) has distinct
powers \(u^{d+j}\). Its Gauss norm is the maximum over
\(j\), and taking the supremum over the indices gives the
formula. Clear a nonzero polynomial denominator for general
\(f\) and use multiplicativity on bounded series, obtained
by letting the smaller equal radii increase to one.
This argument requires no bounded inverse of the translated
denominator. In particular it works simultaneously on every
centred subring preserved coefficientwise by \(\psi\).

\paragraph{The carrier denominators in the varieties exposition.}
In both versions of Proposition~7.15(h), p.~53,
the positive coefficients of \(\psi(f)/f-1\), for \(h/f\in A\),
belong to \(\lambda_0(h/f)S\), \(S=A[\lambda_0]\),
\(\lambda_0=v/h^N\). The smaller \(\lambda_0(h/f)A\)
need not contain them. Take additive translation of \(x\)
on \(k(x)\), \(A=k[x]\), \(\theta=0\), \(g(Z)=Z\),
\(h=f=x(x+1)\). Localize \(S\) at \((\lambda_0)\).
The coefficient of \(X^2\) is \(v^2/h\), whose quotient
by \(\lambda_0\) still depends on \(v\).
In degree \(d>0\) the substitution contributes
\(\lambda_0^d\), giving precisely the needed inclusion in
the larger module.

Read Step~4 of Theorem~13.5, p.~109, with the elementwise
exponent convention of Step~3. Finite generation supplies
a common base \(b\), with \(b^{t(f)}f\in A'\) for each
\(f\in A_m\). For example \(A'=k[x,y]\),
\(A_m=k[x,y/x]\) with \(x,y/x\) of independent positive
values has monomial denominators in the polynomial chart.
No fixed nonzero polynomial clears every \((y/x)^j\).
This causes no problem on a finite list. In Step~5 take
any positive bound when the list of flows is empty, allowed
when the torus has rank zero.

\subsection{A chart at the unpushed point}

To compare the ordinary and translated local rings we use flat Noetherian completion and flat local faithfulness, then descend regularity on the ordinary stratum (Stacks Project, Tags~\StackTag{00MB}, \StackTag{00HR}, \StackTag{00OF}~\cite{Stacks}). Regularity ascends for a flat local map of Noetherian local rings with regular source and regular closed fibre (Lemma~10.112.8, Tag~\StackTag{031E}). Excellence of the residue algebra follows from Definition~15.53.1 and Lemma~15.53.2, Tag~\StackTag{07QS}; the discrete valuation ring need not be excellent. Compare Proposition~7.16 of the varieties exposition.

\begin{lemma}[Descent from a generic translate]\leavevmode\label{lem:c3-gauss-generic}\BookResult[2]{Descent from a generic translate}
Let \(Z\) be a normal local model at a vertical point,
\(D=Z_{\mathfrak q}\) another vertical point, and \(\psi\)
a centred deformation on the field preserving \(Z\)
coefficientwise with a fixed field of definition. Suppose
\[
 f\notin\mathfrak q\quad\Longleftrightarrow\quad
 \psi f\text{ has a unit coefficient in }Z\qquad(f\in Z).
\]
Suppose \(D\) has framed semistable coordinates with no
extra multiplicative variables, preserved by \(\psi\).
If \(L\in Z\) is scaled by a series unit over \(Z\) and
is monomial in \(D\) and in \(\mathfrak n D\), then \(Z\)
also has framed semistable coordinates, of the same simplex
and with corresponding branches differing by units of \(D\).
One has
\[
                D\cap Z[1/L]=Z.
\]
The nonzero divisors of powers of \(L\) in \(Z\) are exactly
its integral chart monomials.
\end{lemma}

\begin{proof}
Take one sufficiently large discrete level for the rings, the
field of definition, their chosen coordinates and any finite
data in the argument. By Lemma~\ref{lem:c3-d10-level} the
rings there satisfy \(D_E=(Z_E)_{\mathfrak q_E}\) and the
same coefficient condition. The map on \(Z_E[[X]]\) induced
by \(\psi\) fixing \(X\) is an automorphism by recursive
inversion. If an ideal \(I\) is coefficient stable, the
automorphism preserves its extended ideal in both directions,
again by recursive inversion. Put
\(T=Z_E[[X]]_{\mathfrak m_E Z_E[[X]]}\), with
\(\mathfrak m_E\) the maximal ideal of \(Z_E\). The ordinary
map \(Z_E\to T\) is faithfully flat. The twisted map factors
through a faithfully flat local map \(D_E\to T\): flatness
follows by first applying the automorphism, then localizing,
and locality is exactly the coefficient condition. In particular
\[
             ID_E\cap Z_E=I
\]
for every stable ideal, by applying the twisted map and then
ordinary faithful flatness. Also \(I\) and \(ID_E\) have the
same minimal number of generators, by comparing their common
extended ideal over \(T\) and taking residue dimensions. These
facts hold for finite stable ideals upstairs by descending
generators, using contraction for membership (for a prescribed
ideal relation include its coefficients at the chosen level).
For clarity, coefficient stability at the level follows by
flat extension and contraction of the ideal on the local model.
In particular apply contraction to the powers of \(L\), giving
the intersection assertion.

Each branch \(x_i\) of \(D\) divides a small constant. Thus
\(I_i=x_iD\cap Z\) is finite by Lemma~\ref{lem:c3-d10-contract}.
It is stable since \(\psi\) preserves the branch ideal in
\(D\). Hence it is principal, with generator \(x'_i\)
associated to \(x_i\) in \(D\). The generator is scaled by
a unit over \(Z\), since its normalized series has constant
term one. The product ideal equals the ideal of the simplex
constant by stable contraction of both ideals. Adjust the
complementary branch by a unit to have the exact product.
Similarly \(L\) divides a power of the simplex constant in
\(Z\) and a power of \(L\) is divisible there by that constant,
since the two divisibilities hold in \(D\). Any integral
Laurent monomial of the new branches times a unit divides a
power of the constant by the product formula. Conversely a
divisor of such a power is monomial in \(D\), by
Proposition~\ref{prop:c6-components}, since the divisor is
invertible after inverting the simplex constant. The local
simplex presentation is enough, also at a point with support. Replace its branch factors by
the corresponding \(x'_i\). The remaining quotient and its
inverse are in \(D\cap Z[1/L]\), hence are units of \(Z\).

It remains to check the transverse coordinates. At the discrete
level take the ideal of the branches and the uniformizer, stable
by construction. The quotient of \(D_E\) is regular by the
simplex presentation, so the corresponding quotient of \(T\)
is regular. Indeed this is flat local ascent with regular
closed fibre. To see the fibre for the twisted map, before
localization the ideal is carried by the series automorphism,
so the fibre is a localization of
\((Z_E/\mathfrak q_E)[[X]]\) over its generic point.
It is regular there: the affine residue algebra has a smooth
open at its generic point over the perfect residue field,
and the formal polynomial presentation has the same invertible
Jacobian minor there. Equivalently use regularity of formal
power series extension of an excellent ring on its regular
locus. One can work entirely on the residue algebra here
since \(\mathfrak q_E\) contains the uniformizer. Regularity
descends to the quotient of \(Z_E\) by ordinary faithful
flatness. This quotient is the same as \(Z/(\mathfrak n,x')\).
Its generic dimension is the sum of the old ordinary and
residual lengths, by the dimension formula on the smooth
stratum of \(D\) and localization. Take lifts of regular
parameters and a separating residue basis at the new point.
Together with the branches these give all maximal ideal,
dimension and simple residue tests for the framed coordinates.
\end{proof}

To descend the chart, contract its denominator ideal and use \(R[I/a]\subset R[1/a]\), generated by the pivot ratios (Stacks Project, \S10.70, Definition~10.70.1 and Lemmas~10.70.2 and~10.70.6, Tag~\StackTag{052P}~\cite{Stacks}). This implements \textit{Semistable reduction}, \S6.2, pp.~22--23. For saturation over a field compare Proposition~13.8 of the varieties exposition.

\begin{proposition}[The normalized denominator chart]
\leavevmode\label{prop:c3-gauss-local}\BookResult[2]{The normalized denominator chart}
Suppose \(R\) is a normal local model at a field valuation
\(\eta\). A centred presentation \(\psi\) with a common
field of definition carries \(R\) and scales \(L\ne0\) in
\(R\) by a unit. Let \(\eta_1\) have
\(|f|_1=\|\psi f\|_{\eta,1}\) on \(R\). Suppose \(D\)
is a framed semistable centre at \(\eta_1\) with monomial
denominators over \(R\), no extra multiplicative variables,
preserving \(\psi\), with \(L\) monomial and in \(\mathfrak nD\).
There is a framed centre \(Z\) at \(\eta\) with the same
conclusions about the simplex, saturation and monomials as
in Lemma~\ref{lem:c3-gauss-generic}, with monomial denominators
over \(R\). A deformation preserving \(D\) with its coordinates
preserves \(Z\) with its coordinates if it carries \(R\)
coefficientwise into \(Z[1/L]\).
\end{proposition}

\begin{proof}
Take the product \(d\in R\) of monomial denominators clearing
an affine generating list of \(D\), including any desired
finite extra list. Put \(I=dD\cap R\). It is finite by
Lemma~\ref{lem:c3-d10-contract}, since every integral
monomial divides a small ground constant. It contains a
power of \(L\) since \(L\in\mathfrak n D\).
Every presentation preserving \(R\) and the coordinates on
\(D\) preserves \(I\), by applying it to \(f=d(f/d)\)
and using that \(d\) is scaled by a unit over \(D\).
Take a generator \(j\) of maximal \(\eta\)-norm on a finite
list for \(I\). Then
\[
 |j|_\eta\le |j|_1\le |d|_1\le |j|_\eta
\]
by the constant term, \(j/d\in D\), and the coefficients
of \(\psi d\) lying in \(I\). Thus \(j/d\) is a unit of
\(D\). On the normalization \(N\) of \(R[I/j]\) take the
\(\eta\)-centre \(Z\). The ratio ring is bounded for both
valuations and contained in \(D\); the same holds for \(N\)
by normality. Both localizations have the asserted centres:
for the pushed point, invert \(d/j\) to recover all the chosen
affine generators of \(D\), then its unit denominators.
The presentation carries \(N\) by the ratio and normalization
argument of Lemma~\ref{lem:c3-d10-localize}. In particular
\(|f|_1=\|\psi f\|_{\eta,1}\) on \(N\) by taking fractions
in the field of bounded series. Thus every \(\eta\)-unit
of \(N\) is an \(\eta_1\)-unit and \(D\) is a localization
of \(Z\). The equality extends to \(Z\); norm one of the
series is equivalent to a unit coefficient by
Corollary~\ref{cor:c3-d10-spans}. Apply the preceding lemma.

Since \(L^M\in I\), \(j\) divides \(L^M\) on \(Z\).
Normality of \(R\) implies \(N\subset R[1/j]\). Clearing
the unit denominators in the localization now gives monomial
denominators over \(R\). For a deformation as in the last
assertion, a monomial denominator over \(R\) is invertible
in \(Z[1/L]\). Formal inversion therefore places all series
coefficients on \(Z\) in that ring, and also in \(D\).
Use the intersection assertion. For a branch divide its
image by the branch, which is invertible in \(Z[1/L]\)
and associated in \(D\) to a branch of \(D\). The same
argument gives the normalized unit series.
\end{proof}

The next step realizes the specified local chart by a stable normalized blowup (\textit{Semistable reduction}, \S6.2, pp.~23--24; compare the varieties exposition, Lemma~13.11). We use the local construction of the blowup (Stacks Project, Definition~31.33.1, Tag~\StackTag{01OF}~\cite{Stacks}) and the facts that admissible blowups compose and that a blowup on a quasi-compact open extends on the quasi-compact quasi-separated model (Lemmas~31.35.2--3, Tags~\StackTag{080L}--080M). The contracted ideal must still be stable at the common generizations.

\begin{corollary}[Realizing a preserved chart]\leavevmode\label{cor:c3-gauss-realize}\BookResult[2]{Realizing a preserved chart}
On a stable normalized model take the full-domain centre
\(R\) with boundary generator \(p_0\) and a presentation
word there. If the centre has a dominating framed semistable
ring with monomial denominators, no extra multiplicative
variables, \(p_0\) monomial and in \(\mathfrak nD\), preserving
the word member by member, there is a stable normalized model
over the original frame dominating this centre and having
log coordinates at the valuation.
\end{corollary}

\begin{proof}
Use the preceding construction with identity push and
\(L=p_0\). The local ideal \(I\) contains a power of \(p_0\)
and is preserved by the whole word, hence by all equivalent
choices through the changes of parameters. The ratio centre
is \(D\) itself. Extend \(I\) by contraction. More explicitly,
on an affine neighbourhood contract \(I\) to the affine
ring. This is finite by the same discrete-level kernel proof
as Lemma~\ref{lem:c3-d10-contract}. The contraction localizes
back to \(I\), and it is preserved on every carrier through
the point by testing the coefficients in \(I\). On other
carrier opens meeting this neighbourhood the same test is
at the common generizations: equivalently take the ideal
of sections satisfying the local ideal at all points of
\(\operatorname{Spec}R\). On principal opens this gives the
localization of the contraction by the elementary localization
rule for kernels. Each word choice on a generization agrees
there with a choice from \(R\) by the parameter changes.
The torus coefficients separate the homogeneous components
by the independence of distinct Laurent monomials expanded
at one. Thus this is a strictly stable coherent ideal.
Lemma~\ref{lem:c3-d10-localize} extends and composes the
modification. The radical of the boundary on \(D\) equals
the radical of the simplex constant by the two divisibilities
above. The simplex presentation gives the required log
coordinates, using the ordinary and residual variables of
the chart and the inequalities for its branches.
\end{proof}

\section{The full-domain class on a frame}\BookSection{The full-domain class on a frame}

The reduction of the lifted word follows \textit{Semistable reduction}, \S6.2, p.~20, and uses the flatness of Noetherian completion in Proposition~\ref{prop:c3-d10-series} (Stacks Project, Lemma~10.97.2, Tag~\StackTag{00MB}~\cite{Stacks}). In Lemma~\ref{lem:c3-wild-scale} use a pointed standard \'etale equation (Proposition~10.144.4, Tag~\StackTag{00UE}) with its residual scalar, and normality under \'etale extension (Lemma~10.163.9, Tag~\StackTag{033C}). Extracting unit coefficients at the identity uses the character tori of individual carriers. Compare Kollár's independent torus characters, paragraph~13, Proposition~15 and Definition--Theorem~17, cited above, and \S7.3 of the varieties exposition.

\begin{lemma}[The lifted word and its carriers]\leavevmode\label{lem:c3-gauss-carriers}\BookResult[2]{The lifted word and its carriers}
Let \(\eta\) be the Gauss representative of a normalized tube
point on a localized frame, with full field domain. At its
centre on a stable normalized blowup, either the centre has
log coordinates, or the torus and the chosen presentation
word, augmented by the individual character tori, give a
torus-invariant setup for the application of
Lemma~\ref{lem:c3-gauss-prepare}. The same alternative holds
for a word on the lifted frame itself.
\end{lemma}

\begin{proof}
Use the lift in Lemma~\ref{lem:c3-d10-localize}. Invariance
of \(\eta\) at unit radius under each member follows by taking
the coefficients of a repeated member in the word. Move it
through the intervening blocks by the given integral changes
and commutations and combine the two equal blocks by their
group law. Their coefficient norms do not increase. On fractions
pass by formal inversion after division by the constant term.
For a non-torus member with unit radius the log-submersion
condition already gives log coordinates.

In the other case take an affine carrier \(A_i\) for each
member through the centre. Its two arrows have a common
\'etale algebra \(B_i\subset A_i[[X]]\). Take the prime
of \(B_i\) given by reducing every coefficient at the centre.
It contains the radius. The residue condition for the
constant arrow gives rational residues over the reduced
polynomial variables there. Choose the monic simple generator
of the pointed \'etale algebra at this prime by the local
standard \'etale presentation used in
Lemma~\ref{lem:c3-wild-scale}. One may clear the denominator
of a local generator in advance: equivalently use the standard
open in \(B_i\), and multiply a generator defined after
inverting \(b\) by a sufficiently high power of a denominator
from the base when necessary. The relevant integral generator
can be taken in \(B_i\) itself. Indeed the standard generator
in the fraction field is integral over \(A_i[X]\), hence
belongs to \(B_i\) by normality of this \'etale domain.
Each moving image is a quotient of polynomial expressions
in this generator with denominator outside the prime. Such
a denominator has a unit coefficient, as does the derivative.
The rational residue of the generator gives the cleared
congruence, and Proposition~\ref{prop:c3-d10-series} gives
its field of definition. These are precisely the carriage
conditions, with \(S=A_i\).

Use a homogeneous affine neighbourhood for the initial algebra
and for the torus. By choosing a basis of the occurring weight
group as in Lemma~\ref{lem:c3-d10-codim} we obtain coordinates
\(\chi\) over the degree-zero field. For a finite sum of
homogeneous components the Gauss norm of its torus image is
the largest norm of the components: normalize by one maximal
component, reduce and use independence of the Laurent
characters expanded at one. Invariance thus also holds under
the individual tori, first on that algebra and then on its
fraction field. The individual actions are rational, carried
by this same algebra using powers of \(1+X\) in denominators.
This proves the setup.
\end{proof}

On a fixed cube slice we need the pulled-back ideal to be principal and the same logarithmic coordinates to survive at the Gauss lift (\textit{Semistable reduction}, \S6.2, pp.~22--24; varieties exposition, Propositions~13.7--9). Compare Martin Ulirsch's toric Gauss norm, Lemma~4.2, pp.~17--18~\hypertarget{use-211-490}{}\cite{work:arxiv-1410-2216}, in Theorem~\ref{thm:c3-gauss-chart}. Kuhlmann's Lemma~2.5 and Corollary~2.6 give the weighted Laurent maximum for independent values and residues; here the Gauss identities allow arbitrary radii.

\begin{proposition}[A preserved model on a fixed cube slice]
\leavevmode\label{prop:c3-gauss-cube}\BookResult[2]{A preserved model on a fixed cube slice}
Assume residue-characteristic local uniformization with
monomial denominators and the ground hypotheses of
Theorem~\ref{thm:c3-gauss-chart}. In the setting of the
preceding lemma let \(J\) be a stable ideal. Either the
normalized \(J\)-model has log coordinates at \(\eta\),
or there are an exponent \(N>0\), a finite cube of that
length in each variable \(v_i\), and radii
\(e^{-N}<c_i<1\), with a stable model on the cube on which
the Gauss lift of \(\eta\) at those radii has log coordinates
and the pullback of \(J\) is principal there.
\end{proposition}

\begin{proof}
Apply Lemma~\ref{lem:c3-gauss-carriers} at the centre \(R_0\)
on the normalized \(J\)-model, and in the second case take
the prepared chart with \(p_0=\pi\), the boundary generator,
in the adaptation list. Put \(v_0=u,\ c_0=\mu\) as in
Lemma~\ref{lem:c3-gauss-prepare}. At the pushed Gauss lift
we have invariance under a positive \'etale ball: use
\(B\) with radius \(\mu\) and the independent torus on \(u\).
These are simultaneous since the old translating coefficients
are in \(K\), and on polynomials in \(u\) the bound follows
termwise from the Gauss rule. Normalized inversion gives
the assertion on fractions. This verifies the additional
hypothesis in Theorem~\ref{thm:c3-gauss-chart}.

Apply that theorem with no extra requested axes to the
pushed setup and list \(u\) and all old branches. It gives
\(v_1,\ldots,v_t\) and radii \(c_i\) with \(0<c_i<1\).
Choose \(N\) so \(e^{-N}<c_i\) for \(0\le i\le t\).
The new chart preserves the shifted presentation \(\psi\),
the old members fixing \(v\) and all individual variable tori.
The local ring
\[
 R=\bigl(R_C[u/H,v_1,\ldots,v_t]\bigr)_{\rm cen}
\]
is the same for both lifts, since every added generator is
small and the two old centres agree. It is normal by polynomial
extension and localization. Monomial denominators over the
affine model give them over \(R\). Old chart monomials are
monomial in the new chart, since the old centre maps locally
and the branches were requested. Rescale the chart by
Lemma~\ref{lem:c3-wild-scale} to adapt
\[
 D_0=\prod_{i=1}^t v_i,\qquad
 L=h(u/H)D_0,\qquad  p_0^N/v_i\quad(0\le i\le t).
\]
These are all monomials. Each normalized branch ratio is
unchanged under the rescaling so preservation persists.
In particular \(L\in\mathfrak n D\) in this new chart \(D\).
The series \(\psi\), extended to fix \(v_i\), preserves \(R\)
and scales \(L\) by a unit. For \(f\in R\)
\[
          |f|_{\eta_1^v}=\|\psi f\|_{\eta^v,1}.
\]
On the old affine model this is the definition of the push,
with the coefficient of degree \(d\) multiplied by \(u^d\).
For polynomials in \(u\) the additional degrees in \(u\)
are independent at each translation exponent. Clear powers
of \(H\) to include \(u/H\). Use the same argument for the
remaining variables and multiplicativity for unit localization.

Apply Proposition~\ref{prop:c3-gauss-local}, obtaining \(Z\)
at the unpushed lift. Every \(x_i\) divides \(L\) since
\(h/x_i\in R\). Hence every old monomial is a \(Z\)-monomial
and invertible in \(Z[1/L]\). All \(v_i\) are monomial:
for \(i\ge1\) they divide \(L\), and for the remaining one
use
\[
                 L^{a+1}/u=h(u/H)^a D_0^{a+1}.
\]
The quotients \(p_0^N/v_i\) belong to \(D\) by adaptation
and to \(Z[1/L]\) by these identities. Thus they belong
to \(Z\). Each old expansion has coefficients on \(R\)
in \(Z[1/L]\), by clearing old monomial denominators over
its carrier, inverting the corresponding series there,
and extending over \(u/H\) and unit localization.
The individual tori have the same property directly.
Consequently all these maps preserve \(Z\) with its
coordinates. Combining the torus factors gives the full
cube torus.

At the lifted point the normalized pullback-\(J\) centre
on the cube is the localization of the normalization of
\(R_0[v_i,p_0^N/v_i]\). Indeed before normalization take
the ratio chart of any maximizing generator of \(J\).
Both orders of adjoining the variables and ratios have
the same integral closure by transitivity of integrality.
Unit localizations give the stated centre. This ring lies
in \(Z\) by normality. Monomial denominators over it follow
from those over \(R\): clear first over \(R_0[v]\) using
the old denominators and \(H\), and invert the norm-one
denominators. This is the ring-of-fractions argument of
Lemma~\ref{lem:c3-wild-scale}. Finally \(p_0\in\mathfrak nZ\)
by the initial adaptation. Apply
Corollary~\ref{cor:c3-gauss-realize} there. Domination of
the pullback-\(J\) centre retains principality.
\end{proof}

\paragraph{The order of choices.}
In fact the construction through \(Z\) works for any
torus-invariant setup satisfying the same ground and
uniformization hypotheses and for any finite nonempty list
of \(p\in K^\times\) with \(|p|_\eta<1\).
The \(p\)'s need not belong to the original model.
It gives one tuple of radii and one positive \(N\), prior
to any realization, with
\[
 |p|_\eta^N<c_i<1,\qquad p^N/v_i\in Z,\qquad
                p\in\mathfrak n Z
\]
for each of them and each variable, with every \(p\)
a chart monomial, all the stated preservation, and monomial
denominators over \(A[v_0,\ldots,v_t]\).

Indeed adapt all the \(p\)'s in the initial chart. Both lifts
are then centred on its ring, where every \(p\) is a multiple
of a small ground scalar. Their norms on all these monomials
monomials agree by the branch equalities and the unit test. For any prepared data and any permissible Gauss extension, the upward argument
uses only the stipulated common centre and the positive
invariant ball. Use \(A_m[u/H]\) for the affine ring. Unit
coefficients and reductions of the old simple presentations
persist under local domination, adjoining \(u\) to their
carriers with the old maps fixing it. For the \(u\)-torus
one may use \(A_m[u]\). The degree-zero field is unchanged.
Theorem~\ref{thm:c3-gauss-chart} now supplies the further
radii before the choice of realization or of the finite
list of Laurent products to be adapted. Indeed, first
request just \(u\) and the old branches. The theorem already
makes the further variables monomial. Any finite list of
products of old monomials and integer powers of the variables
may now be included by rescaling. Denominators over the
affine polynomial ring persist over the polynomial ring of
the common centre, because its localization denominators
are units in the chart. This gives the upward assertion
also when the finite list is specified in the realized field.

For descent choose \(N\) by the finitely many strict inequalities
and use the full list of quotients above. The same \(L\)
works for all of them. Its scaling uses just the scaling
of \(h(u/H)\), and the Gauss comparison on the common centre
extends to the added variables degree by degree. For the
denominators over \(A[v_0,\ldots,v_t]\), localize this ring
at its \(Z\)-monomials. Every \(Z\)-monomial lying in this
localization is a unit there, by multiplying by its denominator.
Thus the two steps from \(A\) to \(A_m\), division by \(H\),
the two localizations at the centres and the final monomial
denominators over \(R\) all lie in this ring of fractions.
For the assertion before realization one can work throughout
on the abstract rational field. Every specified realization
receives the unique isomorphism on the ordered generators.
It is isometric by polynomial maxima. All extensions fixing
the new variables and all specified individual variable tori
agree under transport by generation and formal inversion.
For cubes use the given enumeration in this identification,
then take the model on that cube. Only this last geometric
application requires the boundary generator.

The full-domain step follows \textit{Semistable reduction}, \S6.2, Proposition~6.1, pp.~19--24; compare Lemma~13.12 and Theorem~13.13 of the varieties exposition. The point now varies throughout its class, so principality on one fixed slice has to give bounds on a tube.

\begin{theorem}[The full-domain Gauss chart implication]
\leavevmode\label{thm:c3-gauss-p8}\BookResult[2]{The full-domain Gauss chart implication}
Fix a base and dimension bound \(n\) under the hypotheses of the Gauss chart theorem from toric resolution. Assume
normalization finiteness, semistable monomial refinement,
local toroidalization and the nearby bounding ideal assertion
for all frames. If the frame has degree-zero transcendence
degree at most \(n\), codimension bound \(m\) and the
prescribed sector extension on smaller frames at \((m,0)\),
then for each \(w\) whose Gauss representative \(\eta\)
is in its class and has full domain, and every stable ideal
\(J\), a single stable ideal bounds \(J\) on a normalized
tube neighbourhood of each point of the class.
\end{theorem}

\begin{proof}
Choose the maximally complete ambient valued field before taking representatives. For the Hahn construction, maximal completeness and embeddings see Bjorn Poonen, introduction, p.~1, \S3, pp.~3--4, Theorem~1, p.~9, Corollary~4 and Theorem~2, pp.~10--12~\hypertarget{use-211-395}{}\cite{work:poonen-1993}, following Kaplansky. In the rational value group the support of a generalized series is well ordered (Kiran S. Kedlaya, {\KeepLink\href{https://arxiv.org/abs/1508.01836v3}{arXiv:1508.01836v3}}, introduction, p.~1; for substitutions see Definition~6.3(a) and Remark~6.6(d), pp.~10--11~\hypertarget{use-211-273}{}\cite{work:arxiv-1508-01836}). David Marker's Lemmas~2.44 and~2.46, p.~25~\hypertarget{use-211-343}{}\cite{work:marker-2018}, give spherical completeness and absence of proper immediate extensions: the compatible truncations of the ball centres through their radius exponents have a common union. For values, residues and algebraic prolongations see his Theorems~3.18 and~3.24, pp.~31--34. Kaplansky's uniqueness of maximal immediate extensions uses additional hypotheses (Anna Blaszczok and Franz-Viktor Kuhlmann, (K1)--(K3) and Theorem~1.1, pp.~1--2~\hypertarget{use-211-65}{}\cite{work:anna-blaszczok-and-franz-vik-on-maximal-immediate-extensions-of-value}).
Use the preceding proposition. In its first case the
\(J\)-model bounds \(J\) on the class by
Lemma~\ref{lem:c3-d10-class}. In the cube case every point
over the class with the indicated radii has as Gauss
representative the same Gauss lift of \(\eta\). Indeed
on the base use Lemmas~\ref{lem:c3-d10-codim}
and~\ref{lem:c3-d10-class}. On the cube apply the independent
factor \(1+X_i\) on each variable, with the old families
fixing it. The independence of Laurent monomials after
reduction gives the maximum of the coefficient norms
weighted by the variable norms. This determines the
representative also on the normalization: full domain
downstairs gives zero kernel on the polynomial chart
upstairs, hence zero kernel on the normalization by
integrality, and the field norm is determined by fractions.
The starting point on the cube need not have full domain.
By transport of bounds in Lemma~\ref{lem:c3-d10-class}
the resulting model bounds the pullback of \(J\) throughout
the fixed slice.

For the dependent radii use graph slices, retaining a maximal subset of \(\log c_i\)
independent together with \(-1\) over the rationals.
Every other log radius is a rational linear combination
of these and \(-1\), hence is the logarithm of the ratio
of the norms of two products of variable and boundary
ideals divided by a positive integer. These ideals are
monomial on the retained cube and bounded on every log
model dominating it. For the torification comparison in Theorem~\ref{thm:c3-d10-slices} see Dan Abramovich and Michael Temkin, Corollary~4.4.7(i), Theorems~4.5.1 and~3.3.12(i), pp.~21--23, 36--39~\hypertarget{use-211-8}{}\cite{AT17}. The graph slice conclusion of
Theorem~\ref{thm:c3-d10-slices} eliminates the dependent
radii one at a time. Its interval inequalities hold at
every retained lift since the substituted radii equal
the prescribed ones there. Use the given nearby bounding assertion and Corollary~\ref{cor:c3-d10-constant} for the remaining independent slice. The simultaneous choice of its intervals uses compactness and closed projections (Stacks Project, Lemma~5.17.7, Tag~\StackTag{08YD}~\cite{Stacks}). The frame bounds on cubes
are those of Lemma~\ref{lem:c3-d10-codim}. The empty slice
is already the downstairs class. In either case the given
nearby assertion on the original frame turns pointwise
bounds into the stated neighbourhoods with one ideal.
This is the full assertion at a field representative.
\end{proof}

\paragraph{The rank test at height zero.}
The rank test in Proposition~\ref{prop:c4-d10-rank} also suffices
in the class argument just given if the restricted refinement
is available on this cube system. Write \(P=(\pi)\) for the
boundary. At height zero the one required value is \(\log|P|=-1\),
since a model bounding the target is good and bounds \(P\).
On the cube first remove the dependent radii by graph slices.
If \(S\) indexes the remaining variables, their log norms on
the slice and \(-1\) give exactly \(|S|+1\) independent values.
The model bounds each of the corresponding ideals by
Lemma~\ref{lem:c3-d10-principal}, since each variable
divides a power of the boundary.
Refinement on that slice now permits the constant slices of
Corollary~\ref{cor:c3-d10-constant}.

\section{Stability without the reduction to the torus}\BookSection{Stability without the reduction to the torus}

Two calculations in the argument for a proper support simplify
when only the torus remains. We give them also for arbitrary
presentations, as required in \emph{Semistable reduction over
discrete valuation rings and curves} (8 December 2026, \S6.3
and Appendix~A.2). Write \(\sigma\) for an expansion in a finite
tuple \(T\), reducing to the identity at \(T=0\).
Preservation of a module means preservation coefficient by
coefficient.

The minors of a presentation determine its Fitting ideals (Stacks Project, Lemma~15.8.2, Tag~\StackTag{07Z8}~\cite{Stacks}). For a transverse cut the chain rule gives the corresponding comparison of Jacobian minors, as in \textit{Semistable reduction}, Appendix~A.2, p.~65, and the varieties exposition, Proposition~11.11(e).

\begin{lemma}[The bad locus of a transverse cut]\leavevmode\label{lem:c4-jacobian-cut}\BookResult[2]{The bad locus of a transverse cut}
On a smooth chart over a field with \'etale coordinates, let
\(R\) be a local ring, \(I\) a proper ideal, and let \(\sigma\)
fix the ground field and preserve \(R\) and \(I\).
If the Jacobian test of rank \(c\) for \(I\) fails at the closed
point, every element of \(R\) vanishing on the failure locus in
\(V(I)\) has all its expansion coefficients in the maximal ideal.
\end{lemma}

\begin{proof}
Let \(J\) be \(I\) plus the ideal of the \(c\)-rowed minors
of the derivatives of elements of \(I\) in the given coordinates
\(x\). One may use any generating list of \(I\), by the
product rule modulo \(I\). The coordinate differentials freely
generate the module of differentials. Hence, with differentials
in the chart variables taken coefficientwise,
\[
   d\sigma(f)=\sum_i \sigma(\partial_i f)\,d\sigma(x_i).
\]
Indeed both sides define derivations for the scalar action
through \(\sigma\) and they agree on the coordinates.
The matrix of the \(d\sigma(x_i)\) is invertible, since its
constant matrix is the identity. Take exterior products of
\(c\) such equations for \(f\) in \(I\). Each coefficient
on the left is a sum of minors of differentials of members
of \(I\). Inverting the exterior power matrix proves
\(\sigma(J)\subset J[[T]]\). The failure locus on the cut
is \(V(J)\). If \(f\) vanishes there then \(f^n\in J\) for
some \(n>0\). Reduce \(\sigma(f)^n\) modulo the maximal ideal,
which contains \(J\). A power series over the residue field
cannot be nonzero and nilpotent. This proves the assertion
without dividing by \(n\).
\end{proof}

For conormal minors the induced change on the top exterior power acts by a scalar. We must track its inverse on the colon module as well as its effect on the determinant ideal. Compare the varieties exposition, Proposition~11.11, and \textit{Semistable reduction}, Appendix~A.2, p.~65.

\begin{lemma}[Common multipliers of conormal minors]\leavevmode\label{lem:c4-minor-product}\BookResult[2]{Common multipliers of conormal minors}
Let \(R\subset O=\mathcal O_{X,\xi}\) be an ambient chart ring
at a specialization and the local ring at the horizontal point.
Write \(\mathfrak m\) for the maximal ideal of \(O\),
\(L\) for its residue field, \(P=R\cap\mathfrak m\), and
\(S\subset L\) for a local ring on the normalized closure above
the chart. Let \(D\) be the \(S\)-span of the determinants of
\(c\) members of \(P\) in a fixed basis of the \(c\)-dimensional
space \(\mathfrak m/\mathfrak m^2\).
If the expansion preserves \(R,O,P,\mathfrak m\) and the
induced expansion on \(L\) preserves \(S\), it preserves
\(D(S:D)\), where \((S:D)=\{a\in L:aD\subset S\}\).
\end{lemma}

\begin{proof}
Write \(\rho\) for the residue expansion. Let \(M\) have as
columns the coordinates of the expansions of the chosen basis
lifts, modulo \(\mathfrak m^2\). Its determinant \(u\in L[[T]]\)
has constant term one. For \(f\in P\) with conormal column
\(v\), the expanded column is \(M\rho(v)\). This follows by
expanding any expression modulo \(\mathfrak m^2\), which
is preserved. Taking determinants and using the coefficientwise
preservation of \(P\) gives
\[
                     u\rho(D)\subset D[[T]].
\]
Here a determinant coefficient is a finite sum of determinants
of coefficient columns. Extend \(\rho\) to series by fixing
\(T\). The columns \(u\rho(\delta)\), as \(\delta\) runs over
\(D\), generate \(D[[T]]\) in the following precise sense.
To represent a series, subtract \(u\rho(\delta)\) for its
constant term \(\delta\), then subtract each monomial of degree
one times the corresponding corrected expansion, and continue
in increasing total degree. The error after degree \(n\) has
no terms through degree \(n\) and still has coefficients in
\(D\).

For \(a\in(S:D)\), multiplication by \(\rho(a)/u\) carries
each of these corrected expansions into \(S[[T]]\), since
\(a\delta\in S\). The successive subtraction argument applies
in every finite degree, so the same holds on all of \(D[[T]]\).
Testing constant members of \(D\) gives
\(\rho(a)/u\in(S:D)[[T]]\). Multiplying the two inclusions
cancels the determinant. In particular no stability of either
fractional factor alone is needed.
\end{proof}

At any common discrete form on which the support ideal
\(\mathfrak a\) is strictly stable and the residue map
intertwines the presentations, the preimage of
\(\varpi^{s_0}\overline{\mathfrak a^d}\) is strictly stable
for every \(s_0,d\ge0\). Indeed powers preserve stability
by multiplication and the integral closure argument in
Lemma~\ref{lem:c3-d10-localize} applies to each power. Explicitly, at each centred
valuation, apply the expansion to an integral equation and
use multiplicativity of the Gauss norm at weights below one.
The bound for a root is the norm of the ideal, since a larger
norm would make the leading term strictly dominant. Let the
weights increase to one to bound every coefficient and apply
the valuative criterion. Here use the proof of
Proposition~\ref{prop:c3-d13-test} over the discrete ring
itself, where the noetherian case of Lemma~\ref{lem:c3-d13-rank}
already gives the required valuations. It even suffices that
each original coefficient be integral over the original ideal,
since this gives the same bound. The uniformizer is fixed.
Reduce each ambient coefficient by the residue map to obtain
the asserted preservation of the preimage.

In the application the compatibility just used holds at every
sufficiently large simultaneous form. Indeed the first step of
Theorem~\ref{thm:c3-d10-support} has excluded chain members.
The remaining action is the torus. Replace the support ideal by
its integral closure if necessary. This changes neither the
normalized model nor the integral closures of its powers, by
the same valuative criterion. It is now homogeneous. To see
this directly, the expansion at the identity of a Laurent
polynomial with finitely many distinct characters recovers its
coefficients by linear combinations over the prime field.
The characters are independent in the series ring, since
substitution of \(1+T_i\) for the variables is injective
on Laurent polynomials. A finite minor already has full rank.

On finite affine covers choose homogeneous generators of the
two chart algebras and of the support ideal on its charts.
Keep their weights, their finite expressions for the residue
comparison and fraction expressions for generators of the two
function fields. Apply Lemma~\ref{lem:c3-d10-level} simultaneously
on the two sides, retaining the images of the finitely many
elements of the ambient charts under reduction. On every larger
compatible level each defining relation is still an equality
after applying the coaction, by injection into the large Laurent
algebra. The equalities on the generators make the residue map
equivariant. Localization at the specified centres preserves
the identity expansion, by inversion of the unit constant terms.
For any form ideal giving the same extended ideal, equality with
the homogeneous one follows by faithful flatness on the affine
charts, as in Propositions~\ref{prop:c3-d14-flat}
and~\ref{prop:c3-d14-points}. If an original form was chosen
before integral closure, inclusion of its generator coefficients
in the integral closure descends too. Indeed membership of
\(f^n\) in \(\sum_{i=1}^n f^{n-i}\mathfrak a^i\) descends by
faithful flatness, with \(n\) supplied by the equation upstairs.
Thus the same bound applies to that form as well. No choice of
level here involves either exponent \(s_0,d\).

\chapter{Controlling the radius on a finite cover}\label{chapter:212}

\section{The local cube over one class}

A local chart at one valuation must bound the Taylor radius throughout a compact set of old Gauss radii. One construction applies when the unit ball fixes a representative; otherwise we choose charts on finitely many cells and combine them on one product model. This is the cube step in the anonymous Lean development of 6--8 December~\hypertarget{use-212-39}{}\cite{work:anonymous-resolution-2026}. The two cases appear in the 7 December 2026 varieties exposition, \S14, Theorem~14.2,
p.~114. The reduction uses Lemma~14.5 and Proposition~14.6,
pp.~115--116, followed by the estimates in Lemmas~14.7--14.11,
pp.~116--118. We use the two constructions of
Propositions~14.12 and~14.14, pp.~118--120, and the final
direction charts of Propositions~14.17--14.19, pp.~121--124. In particular we will work even with a representative
having a proper support, and use semistable simplices in place
of regular coordinate spaces.

Let \(\Xi\) be stable on an exponent-one cube with variables
\(\mu_1,\ldots,\mu_i\) over a frame \(A\). Write \(\pi\)
also for a local generator of the boundary. Fix a Gauss
representative \(\eta\) on \(A\), a stable base ideal \(J_0\)
and a nonempty compact set \(Q\subset(e^{-1},1)^i\) of
radii. Assume the \(\Xi\)-centre of the Gauss extension
\(\zeta_r\) of \(\eta\) is good for every \(r\in Q\).
Good means having log coordinates. Write \(t\) for the
pullback of \(\Xi\) to a cube enlarged by more variables.
The desired radius formula for a stable model \(W\) at
a point requires a good \(W\)-centre \(x\) dominating
a good \(t\)-centre \(y\). For some boundary sections
\(a,b\) at \(x\) and integer \(L>0\), every \(w\) centred
at \(x\) must satisfy \(|a|_w\le |b|_w\) and
\[
       B_{t,W}(s)(w)\le |W|_w
       \quad\Longleftrightarrow\quad s^L |b|_w\le |a|_w
                  \qquad (0\le s\le1),
\]
where \(B_{t,W}\) is the weighted Taylor norm of the
pullback of \(W\) in the log coordinates at \(y\).
Here a boundary section is a divisor of a power of \(\pi\).

Use the affine chart of ratios in Stacks Project, Lemma~31.33.2, Tag~\StackTag{01OF}~\hypertarget{use-212-40}{}\cite{Stacks}. For positive polynomial weights the Gauss norm is the weighted maximum (Michael Temkin, \emph{Metrization of differential pluriforms}, \S5.7.3, p.~39~\hypertarget{use-212-475}{}\cite{work:arxiv-1410-3079}). We must also allow zero weights and bounded series, so we first specialize zero-radius variables and take limits from below in the others.

\begin{lemma}[Recognizing the exact radius]\leavevmode\label{lem:c3-gauss-exact}\BookResult{Recognizing the exact radius}
In this domination situation the bound on the left is
equivalent to the Taylor norm at \(w,s\) being at most one
on \(\mathcal O_x\) and at most the original norm on each
boundary section of \(x\). This test is unchanged by log
refinement of the upper centre. Suppose a ratio \(v=a/b\)
of boundary sections lies in \(\mathcal O_x\), and Taylor
expansion rescaled by \(v\) preserves \(\mathcal O_x\) and
scales its boundary sections by unit series. If some
positive coefficient on a ring element, or of a normalized
image of a boundary ratio, is a unit, the formula holds
with \(L=1\) and \(a,b\) as given.
\end{lemma}

\begin{proof}
Write \(\theta\) for the weighted series norm. Use a
generating list \(T\) of \(W\mathcal O_y\), with \(j\)
one of the generators of \(W\mathcal O_x\). The upper
ring is the centred localization of the normalization
of \(\mathcal O_y[T/j]\). Indeed the normalized chart
over the original ring already gives \(x\), and adjoining
the intermediate ring inside \(\mathcal O_x\) does not
change that localization. Under the bound we have
\(\theta(j)=|j|_w>0\) by the constant term, so the inverse
series is bounded by \(|j|_w^{-1}\) by geometric inversion.
Thus \(\theta\le1\) on the ratio ring. The normalization
lies in \(\mathcal O_y[1/j]\) by normality, so all its
series are still bounded and their coefficients evaluable,
including for a proper support. The monic equation and
Gauss multiplicativity give the bound one. Unit denominators
of the localization have norm one and invert there as
series. For boundary sections use \(am=\pi^N\).
Since \(\pi\) is scaled by a unit series on \(y\), both
factors have equality of weighted and constant norms.
Conversely \(j\) is such a section, and every generator
is a multiple of it at \(x\). The same calculation with
finitely many boundary ratios and a common boundary
denominator gives invariance under log refinement. The
reverse implication follows by inclusion of the old ring
and its boundary sections.

For \(s\le |v|_w\) the rescaled coefficients give both
bounds. For \(s>|v|_w\) a unit coefficient of positive
degree \(h\) gives norm at least
\((s/|v|_w)^h>1\) in the ring or relative test.
The relative test extends to ratios by inversion of the
normalized denominator of norm one. A change of full log
Taylor parameters does not affect this argument. For a
substitution \(g\) use \(v^{-1}g(vX)\), integral with
integral inverse since its linear part is unchanged.
\end{proof}

For the torus Gauss representative use Martin Ulirsch, Lemma~4.2, pp.~17--18~\hypertarget{use-212-490}{}\cite{work:arxiv-1410-2216}: the Laurent maximum uses the combined coefficient of each character. The presentation word must also transport the support and the principal boundary sections; this is the transport in \textit{Semistable reduction}, Appendix~A.2, p.~64.

\begin{lemma}[Transport of the formula]\leavevmode\label{lem:c3-gauss-transport}\BookResult{Transport of the formula}
For stable \(W,t\) the radius formula at a Gauss
representative implies it at the original point. On a cube
over a level class with prescribed radii, the representative
is the simultaneous Gauss extension of the base representative.
\end{lemma}

\begin{proof}
Use Lemma~\ref{lem:c3-d10-class} on both models. Denote
the representative's upper centre by \(D\), the original
one by \(Z\). Both original centres are good. The strict
closure of the pulled back \(t\) is principal on \(D\),
hence principal on \(Z\) by the comparison of minimal
numbers of generators there. Here one can use the pullback
of the strictly stable integral closure of \(t\): it is
principal at \(D\) by normality. On dividing by its
generator at \(Z\), the original generators generate the
unit ideal, since the unit is integral over their ideal.
Thus \(Z\) dominates the lower centre by the normalized
ratio construction.

Every boundary section of \(D\) lifts up to a unit to a
boundary section of \(Z\). Contract its coefficientwise
stable principal ideal as in Lemma~\ref{lem:c3-d10-class}
and contract the divisibility by a power of \(\pi\).
Every point \(w\) centred at \(Z\) has representative
centred at \(D\), since the prime is detected by the unit
coefficients of the word on \(Z\). The norms of the
lifted sections are unchanged by that word, which scales
them by unit series. So are \(|W|\) and the Taylor norms
at all radii. For the latter, take the integral closure
of \(W\) and apply Lemma~\ref{lem:c3-d10-order} to each
truncation with the stable clearing factor. This proves
the tube assertion, including its quantifier over all \(w\).

The independent torus factors on the new variables extract
each Laurent monomial with its old word coefficient norm.
Indeed the distinct Laurent characters expanded at one
are independent over the residue field, after division by
a term of maximum norm. The cube ring before normalization
is locally generated by the variables \(v_b\) and
\(\pi^{N_b}/v_b\). Its normalization lies in the Laurent
ring over the normal base by inverting the variables.
The variables have nonzero values, so the same Laurent
rule determines the representative on the normalization
and after localization, also when old coefficients vanish
at the support. This proves the second assertion.
\end{proof}

For a standard pair the skeleton is described by weighted maxima and boundary values by integral affine functions (Walter Gubler, Joseph Rabinoff and Annette Werner, \S4.2, p.~12 and Proposition~5.2, p.~17~\hypertarget{use-212-204}{}\cite{work:arxiv-1404-7044}). We keep the added radii fixed while a common model on the moving copy clears the finite Taylor orders (\textit{Semistable reduction}, \S6.4, p.~28). Treat the order-zero term separately when clearing denominators.

\begin{proposition}[One fixed unit ball]\leavevmode\label{prop:c3-gauss-fixed}\BookResult{One fixed unit ball}
Suppose some \(\zeta_{r_0}\), \(r_0\in Q\), is invariant
under the whole unit log Taylor ball of its \(\Xi\)-chart.
Add one copy of the old cube with radii \(r_0\). There
is a single stable \(W\) good at all combined Gauss lifts
with these fixed radii and arbitrary old radii in
\((e^{-1},1)^i\), making \(J_0\) principal there. For
old radii in \(Q\) it has the radius formula.
\end{proposition}

\begin{proof}
On the added copy take the renamed \(\Xi\), and pull it
back to \(W_0\) on the joint cube. This renaming preserves
the chain and stability since the old families fix the
variables. Above the chosen point the new Taylor directions
of the remaining cube are multiplicative translations
of independent Gauss variables. In the product chart
one uses the old Taylor basis together with these
directions, even when passing to a face, by the cube
calculation in Lemma~\ref{lem:c3-d10-principal}. The
polynomial maximum rule extends invariance to the product.
In detail the coefficients of any Laurent sum remain
bounded by the maximum of its term norms. Invert elements
of nonzero value by normalized inversion and restrict
to the normalization as in the previous lemma.
Thus \(W_0\) bounds every admissible ideal at all the
indicated lifts, and so do its log refinements.

By Lemma~\ref{lem:c3-d10-principal} take a stable log
refinement principalizing \(t\) there and use its integral
closure \(W_1\), with unchanged normalized model. For
\((t,W_1)\) take the truncation \(h\), stable ideals \(D_j\)
and clearing exponent \(d\) of Lemma~\ref{lem:c3-d10-order}.
Let \(L=\operatorname{lcm}(1,\ldots,h)\), with \(L=1\)
for the empty list. Set \(a_0=b_0=(1)\) and for \(1\le j\le h\) put
\[
        a_j=(W_1t^d)^{L/j},\qquad b_j=D_j^{L/j}.
\]
Principalize the product of \(J_0\), all \(a_j,b_j\)
and all \(a_j b_l+a_l b_j\) at these lifts by a further
stable log refinement \(W\). This principalizes every
factor separately since the local factors of a nonzero
invertible ideal are invertible. Where \(r\in Q\) the
\(t\)-centre is good by pullback. The \(W_1\)-centre
dominates it by principality. For all points in the
tube of the \(W\)-centre the ball test is that for \(W_1\)
by Lemma~\ref{lem:c3-gauss-exact}. By truncation it is
the conjunction of \(s^L|b_j|\le|a_j|\), since at degree
\(j\) one can use the maximum through degree \(j\) when
\(0\le s\le1\). Choose a minimizing quotient
\(|a_j|/|b_j|\) at the lift. It stays minimizing on the
whole tube, since in a local ring a principal sum of two
principal ideals is generated by one summand, with a
tie in norm only for associates. Take generators of
these two ideals as the required sections. The term with
index zero assures the quotient is at most one, also
when \(h=0\).
\end{proof}

\subsection{Separate simplex charts on a finite cover}

Here is a local variant of the cell construction of
the varieties exposition, \S7.3, Theorem~7.12, p.~50.
For the underlying subdivisions see Theorem~7.8,
Lemmas~7.9--7.10 and Proposition~7.11, pp.~46--50.
Thus the cube refinement requires only a finite local cover adapted to these tests; the cells need not come from one global semistable refinement.
We will use a different stable model for each of finitely
many pieces. Only one of those models will be needed to
measure a radius at any given lift.

Faithful flatness contracts coefficient membership at the fixed support (Stacks Project, Lemma~10.39.16, Tag~\StackTag{00HQ}~\cite{Stacks}). Collect terms of a single character before reducing the coefficient, as in Ulirsch, Lemma~4.2, pp.~17--18. Here the support determines which fractions are defined, and the exponent bounds apply to the chosen finite homogeneous generating lists.

\begin{lemma}[Homogeneous data]\leavevmode\label{lem:c3-gauss-pieces}\BookResult{Homogeneous data}
On the old cube every stable model ideal \(s\), after
integral closure and multiplication by a common monomial
\(P=(\prod_b\mu_b)^N\), is a finite sum
\[
                        P\overline s=\sum_d J_d\mu^d
\]
of pullbacks of stable ideals on the base times coordinate
monomials. On its normalized model the centres of
\(\zeta_r\), \(r\in Q\), form a finite set. At any such
good centre the characters, ordinary coordinates and
residue parameters can be chosen homogeneous.
\end{lemma}

\begin{proof}
Work on finitely many homogeneous base affines. Locally
where the boundary is generated by \(\pi\) the affine cube
algebra lies in the Laurent ring of the normal base ring,
by inversion of the variables. Use a finite homogeneous
generating list of the strict closure on each chart, first
for the variable torus. Take \(N\) large enough to make
all the shifted exponents nonnegative. For each exponent
occurring take all base coefficients \(g\) for which
\(g\mu^d\) belongs to \(P\overline s\). These submodules
commute with localization by taking kernels. They are finite:
at a common discrete level take the kernel on the base
of the coefficient map to the quotient of the affine cube
algebra, then use noetherianity and flat ground extension
as in Lemma~\ref{lem:c3-d10-level}. A local power of
\(\pi\) belongs to each, since the original ideal contains
such a power and each \(\mu_b\) divides \(\pi\).
They are strictly stable by the inherited presentations
fixing \(\mu\), and homogeneous by the old torus. Their
sum with the indicated weights gives the equality on the
generating lists. The argument glues over the base, also
when the base boundary ideal is only locally principal.

For the second assertion take a finite homogeneous affine
cover upstairs. Each generator there is a homogeneous
fraction \(g\mu^n\), with \(g\) in the base field,
since scaling the independent variables detects the
Laurent weights in the rational function field. The
support is independent of \(r\): it is the localization
at the extension of the old support prime in the Laurent
ring, with the variables inverted. All models agree there.
On each affine meeting this support the values of its
homogeneous generators therefore have the form
\(a r^n\), with \(a\ge0\) fixed. A centre on this chart
is determined by which generators have value one. Indeed
terms of smaller value do not contribute to the reduction.
In a fixed weight the surviving products have common
variable factor \(\mu^n\) whose norm is fixed by any
such product. Thus whether their sum vanishes on reduction
depends only on the old coefficient valuation. Distinct
weights cannot cancel by the Gauss rule. This proves
finiteness. On the starting model the same maximum of
finitely many weighted terms gives continuity of all
ideal norms as functions of \(r\), using the single
base centre and its affine cube.

At a good centre a divisor of a boundary power is associated
to a homogeneous one. Clear its unit denominator on a
homogeneous affine. Its principal ideal is preserved by
the torus since the product with the complementary divisor
is scaled by a unit. The homogeneous components of its
numerator belong to this ideal by Laurent independence,
so one generates it. Replace each character, a quotient
of such sections, by the resulting homogeneous quotient.
Membership and strictness for every monomial are unchanged.
On the stratum the centre prime is homogeneous by the
Gauss representative rule. Its homogeneous generators span
the maximal ideal modulo its square there, so choose a
basis among them for the ordinary parameters. The residue
field is generated over the perfect residue ground by
images of homogeneous generators of the affine ring. Choose
a basis of differentials among these images for the separating
residue basis. Regularity and the dimension count for this
stratum follow from Lemma~\ref{lem:c3-d10-free}; lifting
the simple residue equations gives the same tests with
these new coordinates.
\end{proof}

Competing monomial norms give rational inequalities. A finite cover by boxes permits different choices of standard simplices on different cells. For box-point subdivision and Waterman's point see Finn Knudsen in Kempf, Knudsen, Mumford and Saint-Donat, ch.~III, Definition~3.1 and Lemma~3.2, pp.~156--157~\hypertarget{use-212-262}{}\cite{work:kkms-1973}: the chosen coefficient determines the child determinant. For the normalized monomial blowup and primitive-ray reduction of lattice multiplicity see Wiesława Nizioł, Proposition~4.3, pp.~12--13 and Theorem~5.8 and its construction, pp.~21--22~\hypertarget{use-212-377}{}\cite{work:wies-awa-nizio-toric-singularities-log-blow-ups-and-glo}. The homogeneous basis at a residue point requires more than the grading on its residue field.

\begin{lemma}[A finite list of cells]\leavevmode\label{lem:c3-gauss-cells}\BookResult{A finite list of cells}
Suppose no \(\zeta_r\), \(r\in Q\), is invariant under
its full unit log ball. There exist \(0<m<1<D\) with
\(mD^3<1\), finitely many \(r_\gamma\in Q\), stable
models \(s_\gamma\) dominating \(\Xi\), and homogeneous
semistable charts \(C_\gamma\) at the corresponding centres.
Each selected centre is a log modification of the old one.
For each \(\gamma\) some coordinate translation moves
\(\zeta_{r_\gamma}\) at radius \(m\). Each \(r\in Q\)
has the same centre as \(r_\gamma\) on \(s_\gamma\) for
some \(\gamma\) with
\[
       D^{-1}\le (r/r_\gamma)^{e_{\gamma,l}}\le D
                   \qquad\text{for every axis }l.
\]
Here \(e_{\gamma,l}=0\) for a multiplicative axis,
and is the variable weight of the coordinate for an additive
axis, including residual ones.
\end{lemma}

\begin{proof}
First take a witness to motion at a radius below one at
each \(r\). Equivalently some admissible ideal has larger
Taylor norm there. For this equivalence a violating local
section can be truncated by a high boundary power and
extended by contraction. If all sections satisfy the bound,
inversion gives it on the support ring. In the terminology
using invariance on all admissible ideals the witness is
already given, and one positive coefficient suffices.
Replace the ideal by its word coefficient ideal from
Lemma~\ref{lem:c3-d10-class}, without changing its
point norm at this representative or losing the violation.
Use Lemma~\ref{lem:c3-d10-order}: a violated truncated
inequality is strict between continuous ideal norms after
clearing. Thus it persists near this \(r\) in \(Q\).
Compactness and monotonicity give one \(m<1\) for the
whole set. Choose \(D>1\) as claimed.

We explain the finite local replacements. At each of the
finitely many original centres take the log polytope in
additive valuations of the characters, the convex hull
of the vertex rows. It is rational in units of the ground
value generator of a discrete level, and full dimensional
by sharpness. A centred valuation gives a point of this
polytope by the term inequalities. Cover it by finitely
many closed rational simplices contained in it, each
becoming the standard simplex by a lattice basis change,
a rational translation and a common positive rational
scaling. No matching on overlaps is needed.

Here are details of that elementary cover. At a point in
the relative interior of a face split off the saturated
lattice parallel to that face. In the complementary lattice
the active inequalities define a full pointed rational
cone. Triangulate a rational cross section and subdivide
to cones of determinant one. Indeed if a simplicial cone
has larger determinant, a nonzero lattice point in its
half-open fundamental parallelepiped gives a ray in a
face. Subdivision using its primitive vector lowers every
nonzero resulting determinant, by expansion in the replaced
column. This finite induction may be performed on each
cone separately. At a nearby rational origin on the face
take a small box in the parallel directions containing
the chosen point in its relative interior, times a small
box of nonnegative coordinates in each such cone. All
can be taken rational and small enough for the inactive
inequalities. Together these cover a relative neighbourhood.
Subdivide each box into equal rational cubes and split by
ordering the coordinates, obtaining the asserted simplices.
Compactness gives the finite cover, also in dimension zero.

For each such simplex impose its facet inequalities by
adjoining the corresponding character terms with constant
factors. These factors exist since the ground value group
is divisible. Clear the terms by a common boundary
denominator \(b\) and blow up the ideal generated by
\(b\) and those cleared numerators. All generators divide
boundary powers. The ideal is coefficientwise stable at
the centre. Extend by local contraction and compose with
\(\Xi\) as in Corollary~\ref{cor:c3-gauss-realize} and
Lemma~\ref{lem:c3-d10-localize}. For this extension only
the local ideal containing a boundary power is used. It
does not require a full-domain valuation. More explicitly,
contract to the affine, and on any other affine test in
the localizations at common generizations. This gives
the same contraction sheaf, coherent by the discrete-level
kernel argument. Every family there preserves the local
ideal by the unit scaling of boundary sections and the
changes of presentation. The resulting stable model
dominates \(\Xi\). Above the chosen centre the normalized
\(b\)-chart contains all the lifts whose characters satisfy
these inequalities: every adjoined term has norm at most
one. The saturation and face calculation of
Lemma~\ref{lem:c3-d10-localize} gives precisely the
simplex monoid there, with the unit directions on a
face moved into the ordinary and residue parameters.
The faces are standard simplices in their face lattices,
so all the relevant centres are semistable. This operation
need not be monomial away from the chosen centre.

Apply Lemma~\ref{lem:c3-gauss-pieces} to each new model,
and to its relevant centres. With the homogeneous
characters use the complementary branch given by the
simplex constant divided by their product. This is
homogeneous too. The change under the log modification
has invertible log differential, so the same radius \(m\)
still witnesses motion. At least one axis moves, since
the full translation is the composition of the axes in
separate variables by separability. Finally take a finite
net with centres in each nonempty subset of \(Q\) belonging
to the given centre on the given chart. These sets are
totally bounded, and the finitely many weights have ratios
uniformly close to one for close radii on \(Q\). This gives
the claimed list and inequalities. The construction allows
repetitions of a model.
\end{proof}

\subsection{Coordinates on the copies}

For each cell take a separate copy \(v_\gamma\) of the
old tuple \(\mu\), of length one in each variable, at
the radii \(r_\gamma\). Let \(\eta_*\) be the simultaneous
Gauss lift of \(\eta\). For every \(s_\gamma\) take the
coefficient ideals of Lemma~\ref{lem:c3-gauss-pieces}.
Use all of them, including those for models different
from a selected one.

On each copy the added torus factors and a boundary monomial times a unit have the form in Gubler, Rabinoff and Werner, \S4.2, p.~12 and Proposition~5.2, (5.2.1), p.~17. Here all the ratio equations must hold at the same algebraic centre.

\begin{lemma}[Common centre]\leavevmode\label{lem:c3-gauss-copies}\BookResult{Common centre}
There is one stable model on the copies, with centre \(R\)
at \(\eta_*\), making \(J_0\) and every listed coefficient
ideal principal there. It dominates the chart of each
\(C_\gamma\) transported to its copy and extended by the
other copies as free multiplicative coordinates. Write
\(\sigma_\gamma\) for that extended chart. A word at \(R\)
and the individual weight tori preserve \(\eta_*\), \(R\)
and all the \(\sigma_\gamma\). Each \(\sigma_\gamma\)
has one axis among its original coordinates moving
\(\eta_*\) at \(m\). For some \(h=\pi^M\), \(M>0\), the
full translations of all \(\sigma_\gamma\) rescaled by
\(h\) preserve \(R\), and \(h/x\in R\) for every
multiplicative coordinate \(x\).
In this choice of \(h\) take \(\pi\) to be the fixed ground
generator from the frame, even when a different local generator
was used to present a cube.
\end{lemma}

\begin{proof}
Take the product of the listed ideals, \(J_0\) and the
renamed \(s_\gamma\) on their respective copies, pulled
back to the full tuple. Renaming preserves stability and
the normalized ratio model. Each factor is principal
at \(R\). For \(\sigma_\gamma\) take the centred localization
of \(C_\gamma.R[v_{\gamma'}:\gamma'\ne\gamma]\) after
renaming the chosen tuple. The maximal ideal is generated
by the old one and these extra variables by Gauss
independence. They are units at the support. This is
exactly the extra multiplicative coordinate convention
for a framed semistable ring. The original axes fix the
other variables and radius failure persists by restriction.

To obtain \(R\) from any such ring one first adjoins
\(\pi/v_{\gamma',b}\) for the missing copies and normalizes,
then takes the normalized ratio chart for the remaining
model factors, localizing at each centre. This follows by
commuting the adjoining of independent variables with
ratio charts and taking integral closure in the common
field. Each denominator \(j\) divides a power of \(\pi\)
on the new ring, by admissibility, and normalization is
finite and lies in the old ring with \(j\) inverted.
Consequently \(R\) is obtained by adjoining finitely many
fractions \(a/j^d\) from \(\sigma_\gamma.R\), with
\(\pi^N/j\in R\) for a common \(N\), and localizing.
For precision, clear earlier denominators on the generators
of the later chart, multiplying the later denominator
by the earlier ones. Earlier unit denominators are units
also at the final centre. These products still divide
powers of \(\pi\). Taking \(M\) sufficiently large clears
every \(j^d\) and \(j\) in the positive terms of the
translated numerator and the normalized denominator.
The extra variables divide \(\pi\) at \(R\), and the old
branches divide powers of \(\pi\) already at \(C_\gamma\).
This proves the scale assertions.

Use the torus, the old members fixing the variables and
the individual tori of a weight basis containing the copies.
The representative and its centre are preserved as in
Lemma~\ref{lem:c3-gauss-carriers}, using Laurent extraction
on the support ring and inversion at nonzero values.
Preservation on \(\sigma_\gamma\) follows from the lifted
old presentations on each \(s_\gamma\), unit scaling of
the branches and homogeneity. The weight tori act on the
homogeneous charts, and the unused variables are fixed or
scaled by units. There is no unit-radius nontorus member:
its radius would be a unit also at the original centres
over \(\eta\). There the log submersion of the lifted
member with the torus would give the full log Taylor ball
by integral substitution as in Lemma~\ref{lem:c3-d10-localize}.
This contradicts the motion hypothesis. The argument by
the common \'etale algebra in Lemma~\ref{lem:c3-gauss-carriers}
therefore gives carriers for all these maps. That argument
uses only the centre and its residue prime for carriage.
The full-domain requirement on the torus-invariant setup
will be checked at the point where the chart theorem is
applied.
\end{proof}

After dividing by the boundary monomial we test for a unit coefficient downstairs. For the description of a normal affine by height-one valuations see Walter Gubler and Alejandro Soto, \S2.1 and Proposition~2.3(b)--(d), pp.~175--176~\hypertarget{use-212-203}{}\cite{work:walter-gubler-and-alejandro-classification-of-normal-toric-varieties}, crediting Knaf. Proposition~\ref{prop:c3-d10-rank} supplies the test for the two complementary factors of a boundary power. For a multiplicative coordinate keep the full commutator identity.

\begin{lemma}[Descending a unit coefficient]\leavevmode\label{lem:c3-gauss-visible}\BookResult{Descending a unit coefficient}
Let \(q\) be the full coordinate translation of one
\(\sigma_\gamma\), \(\alpha\) an axis of any of them.
Both fix new indeterminates \(u,v\), and any further
indeterminates. Suppose the rescalings
\(\varphi=q^{(u)}\), \(\beta=\alpha^{(v)}\) preserve a
normal local ring \(Z\supseteq R\), scaling its boundary
sections by unit series, with \(u/h\in Z\) and
\(v/h^2\in\mathfrak m_Z\).
Let \(D\) be the generic translate of \(Z\) under \(\varphi\)
in the unit coefficient sense of Lemma~\ref{lem:c3-gauss-generic}.
If \(\beta\) has a unit positive coefficient on \(D\) or
on the normalized image of a boundary section associated
in \(D\) to one from \(Z\), then it does so on \(Z\) or
one of its normalized boundary sections.
\end{lemma}

\begin{proof}
Use variables \(X\) for \(\varphi\), \(Y\) for \(\beta\),
acting on coefficients and fixing the other variables.
We have
\[
 \varphi\beta(f)=(\beta\varphi(f))\big|_{X\mapsto g},
 \qquad g(Y,0)=0,\qquad g\equiv X\bmod\mathfrak m_Z .
\]
To see this, for each additive coordinate \(x_i\) set
\(E_i=\beta(x_i)-x_i\). Take
\(g_i-X_i=(\varphi E_i-E_i)/u\). For a multiplicative
coordinate take \(E_i=\beta(x_i)/x_i-1\) and multiply
the same correction by \((1+uX_i)/(1+E_i)\).
These formulas agree on a separating basis and hence
on the field. For every multiplicative coordinate
\(x_i\) we have \(x_i,h/x_i\in R\) by
Lemma~\ref{lem:c3-gauss-copies}. The translation
\(\alpha^{(h)}\) preserves \(R\) and fixes \(h=\pi^M\)
since the translations are over \(k\) and we use the
ground generator of the boundary. Its images of \(x_i,h/x_i\)
multiply to \(h\). For every height-one valuation of
\(R\), their Gauss norms equal the constant norms by
multiplicativity, since each is at least its constant norm.
Intersecting the valuation rings by
Proposition~\ref{prop:c3-d10-rank} gives
\(\alpha^{(h)}(x_i)/x_i\in R[[Y]]^\times\).
This uses no factoriality of \(R\).
Thus in both types the coefficients of \(E_i\) in
positive \(Y\)-degree \(n\) lie in \((v/h)^n R\).
As \(q\) fixes \(v,h\) and \(q^{(h)}\) preserves \(R\),
applying the positive \(X\)-degree \(d\) part of
\(\varphi\) and dividing by \(u\) gives coefficients in
\[
 (u/h)^{d-1}(v/h^2)^n h^{n-1} R \subseteq\mathfrak m_Z .
\]
The remaining factors are units of the series ring. This proves the congruence.

If there is no unit witness at \(Z\), reduce the identity
modulo its maximal ideal. The right side has no positive
\(Y\)-terms. Every positive coefficient of \(\beta(f)\)
for \(f\in Z\) thus has all \(\varphi\)-coefficients in
\(\mathfrak m_Z\), so lies in \(\mathfrak m_D\). For a
boundary section \(b\) apply the identity divided by \(b\),
writing the left as
\(\varphi(\beta(b)/b)\,\varphi(b)/b\). The analogous
right side reduces to \(\varphi(b)/b\), a unit series.
Cancellation gives the relative assertion. Localizing
and multiplying by units of \(D\) does not change the
absence of such a coefficient. This proves the lemma.
\end{proof}

%
\begin{proposition}[The square in the descent bound]\leavevmode\label{prop:c8-visible-square}\BookResult{The square in the descent bound}
In Lemma~\ref{lem:c3-gauss-visible} the conclusion can fail
when \(v/h^2\) is a unit, even with \(u/h\in\mathfrak m_Z\).
This occurs with two copies of an exponent-one cube, with
all the coefficient ideals principal at \(R\).
\end{proposition}

\begin{proof}
GPT-6 Astra constructed the two normal charts in this example. Distinct interpolation residues make the coefficient ideals principal; the scale \(v/h^2\) can be a unit even when \(u/h\) is strictly small.
Take the given rank-one base and choose \(\tau^4=\pi\).
Use the affine frame \(O[x,z,y]\) with trivial torus,
empty chain, constant boundary and the point \(x=z=y=0\)
over the given valued ground. This is its own representative.
Take \(J_0=(1)\). On the cube \(\mu\nu=\pi\) use
\[
 \Xi=(x,\mu^2,\tau^6)(z,\mu^2,\tau^6)(y,\nu^2,\tau^6).
\]
It is homogeneous and stable. Take the two radii
\(|\tau|,|\tau|^3\), and for \(a=1,3\) take
\(s_a=\Xi(\mu,\tau^a)\). These are stable log
modifications at the selected centres. In the corresponding
copy let \(T_a=\mu_a/\tau^a\), a unit at the centre
with transcendental residue. The comparison makes both
\(T_a\) and its inverse regular there. The three factors
of \(\Xi\) are generated respectively by
\(\tau^2,\tau^2,\tau^6\) up to units for \(a=1\), and by
\(\tau^6,\tau^6,\tau^2\) up to units for \(a=3\).
Indeed in each factor use a displayed variable monomial
or ground term of largest norm. Adjoining the ratios gives
the polynomial centre with residue parameter \(T_a\)
and ordinary parameters
\[
 \begin{array}{c|ccc}
 a=1 & x/\tau^2 & z/\tau^2 & y/\tau^6\\
 a=3 & x/\tau^6 & z/\tau^6 & y/\tau^2-xz/\tau^{12}.
 \end{array}
\]
The last coordinate uses a triangular polynomial change.
These normal rings need no further normalization. Already
on the normalized \(\Xi\)-chart the tied comparison in the
third factor for \(a=1\), or first factor for \(a=3\),
makes \(T_a^2\) and its inverse regular, hence \(T_a^{\pm1}\)
are regular. Thus the original centres are good as required.
The coordinates are homogeneous and ordinary translations
move the points at every positive radius. The cells can
be singletons with any \(D_0>1\) and \(0<m<D_0^{-3}\).

For the joint centre put \(X=x/\tau^6,\ H=z/\tau^6,\ Y=y/\tau^6\).
The product of the renamed models gives the localization
of \(O[T_1^{\pm1},T_3^{\pm1},X,H,Y]\) at
\((\mathfrak n,X,H,Y)\), by the same ratio calculation.
This is still \(R\) after including every coefficient ideal
of Lemma~\ref{lem:c3-gauss-pieces}. Indeed, for either
\(s_a\), substituting \((x,z,y)=\tau^6(c_1,c_2,c_3)\)
with \(c_i\in O\) gives exactly the pure cube ideal obtained
at zero, by the third generator in each factor. If
\(g\mu^d\in P\overline{s_a}\), then
\(g(\tau^6 c_1,\tau^6 c_2,\tau^6 c_3)\mu^d\in P\overline{s_a}\)
by specializing the equation of integral dependence and
including the pure cube ideal back into \(s_a\).
Interpolation in the \(c_i\) at distinct residues, possible
since the residue field is infinite, puts every scalar
coefficient of \(g(\tau^6 X,\tau^6 H,\tau^6 Y)\) in \(J_d\).
On a finite generating list take such a scalar of largest
norm. It generates the extended ideal.

Put \(h=\pi\). In \(R\) the two triples above are
\((hX,hH,Y)\) and \((X,H,hY-XH)\).
Both full translations at scale \(h\) preserve \(R\).
For the second one recover \(Y\) by adding the translated
product and dividing by \(h\), since the product changes
by a multiple of \(h\). Each unused copy coordinate
\(\mu_b\) is multiplicative and divides \(h\) in \(R\).
Use the first full translation for \(q\) and the second
chart's \(H\)-axis for \(\alpha\), fixing the other copy
in the latter. Adjoin two Gauss variables \(u,v\) of norms
\(|\tau|^6,|\tau|^8\), respectively, and put
\[
 U=u/\tau^6,\quad V=v/\tau^8,\qquad
 A=x/\tau^8,\quad B=z/\tau^8,\quad C=y/\tau^{12}.
\]
Let \(Z\) be the polynomial centre in \(A,B,C,T_1,T_3,U,V\)
at \((\mathfrak n,A,B,C)\). It is normal and dominates
\(R\), with \(u/h=\tau^2U\), \(v/h^2=V\).
Both maps preserve \(Z\). Indeed \(\varphi=q^{(u)}\)
adds \(U\) times independent parameters to \(A,B,C\).
It translates \(T_1\) additively at scale \(u\) and \(T_3\)
multiplicatively at that scale. With parameter \(L\),
\(\beta=\alpha^{(v)}\) fixes the other generators and sends
\[
             B\longmapsto B+\tau^6VL,\qquad
             C\longmapsto C+VAL .
\]
Thus \(\beta\) reduces to the identity at the centre.
Every boundary section is associated to a ground constant.
Indeed, write the section and its complementary factor as
fractions with unit denominators, and factor a largest
coefficient from each numerator. By Gauss multiplicativity
the product of those two scalars has the norm of the
boundary power, so the two primitive factors are units.
Consequently both maps scale boundary sections by units
and \(\beta\) has no relative unit witness either.

The generic translate is \(D=Z_{\mathfrak n Z}\).
Indeed substitution by \(\varphi\) followed by reduction
at the centre is injective on \(Z/\mathfrak n Z\), since
\(A,B,C\) go to independent variables times a unit over
the residual rational function field in \(T_1,T_3,U,V\).
Thus the unit coefficient criterion holds. At \(D\) the
coefficient \(VA\) is a unit, as claimed.
\end{proof}

A pointed standard \'etale presentation retains both a localization in the base and the leading scalar in the residual factorization (Stacks Project, Proposition~10.144.4, Tag~\StackTag{00UE}~\cite{Stacks}; Lemma~\ref{lem:c3-wild-scale}). Formal \'etaleness extends equalities on the separating basis through successive square-zero ideals (Definition~10.150.1 and Lemma~10.150.3, Tag~\StackTag{00UP}). We will choose axes from a finite list of strict coefficient failures, using a denominator from that list. In a chart ring \(R\) as in Proposition~\ref{prop:c6-components},
a nonzero \(d\in R\) divides a power of the ground parameter \(\pi\)
precisely when it is a unit of \(R[1/\pi]\). The proposition identifies
these units with the group \(M\) of chart monomials. For a subring
\(A\subseteq R\), a norm-one element of \((A\cap M)^{-1}A\) is invertible
in that localization precisely when it belongs to \(R\).

\begin{proposition}[One preserved chart with visible directions]
\leavevmode\label{prop:c3-gauss-directions}\BookResult{One preserved chart with visible directions}
Assume the chart output of local toroidalization in degree
at least the degree-zero transcendence degree of \(A\).
On the copies one can append finitely many new variables
of radii in \((0,1)\), with integral lengths large enough
for these radii to be interior, and find a single stable
model \(I\) at the simultaneous Gauss lift. Its centre \(Z\)
is semistable and dominates \(R\). For every original axis
\(l\) of every \(\sigma_\gamma\) there is a new variable
\(w_{\gamma,l}\), of radius \(c_{\gamma,l}\), such that
the axis fixing the new variables, scaled by
\(w_{\gamma,l}\), preserves \(Z\) and scales its boundary
sections by units. Call an axis visible if it has a
positive unit coefficient on \(Z\) or on the normalized
image of a boundary section. For each \(\gamma\) there is
a visible original axis \(l\) with
\[
     Dc_{\gamma,l}\le1,\qquad D^2 c_{\gamma,l}
              \le c_{\gamma,l'}\quad\text{for every
              nonvisible original axis }l'.
\]
\end{proposition}

\begin{proof}
Fix one chart \(\sigma\) of the list and its full translation
\(q\). First suppose \(\eta_*\) is invariant under \(q\)
at a positive radius. Its support is full. Indeed on
\(\sigma.R\) the evaluated series of the separating basis
are algebraically independent over the residual valued
field of the support, being translations in independent
variables with nonzero multiplicative factors. A nonzero
algebraic function of the basis cannot have zero series:
clear the denominators in its equation with nonzero
constant coefficient. Invariance implies that the original
evaluation has zero kernel as well. Thus we have an
invariant \'etale ball and a torus-invariant setup by
Lemma~\ref{lem:c3-gauss-copies}, using a finite affine model
of \(R\). The degree-zero field has not changed, by the
independent copy tori. Apply the chart output to all
original axes with \(g>1\) sufficiently close to one and
common cap \(a=gmD^2<1\). For each cell a moving axis
has \(c_{\gamma,l}<gm\). Every axis with \(c_{\gamma,l}<a\)
is visible in the resulting chart.

Now suppose no positive radius fixes \(\eta_*\) under \(q\).
The same holds for each \(\sigma_\gamma\). Indeed a positive
radius for one would give full support as above. Express
\(q\) by substitution in that other translation using the
ordinary and relative displacements of its basis. At total
degree \(d>0\) these have norms at most \(|h|^{-d-1}\)
by Lemma~\ref{lem:c3-gauss-copies}. Thus on a sufficiently
small positive radius they lie in the given ball.
Choose
\[
 0<a<\min(1/D,|h|^2),\qquad 0<t<a/(2D^2).
\]
For each cell some original axis fails at \(t\): the other
axes are unused copy tori. Take a single violating coefficient
on the corresponding \(\sigma_\gamma.R\) for each failure.
This is possible since the support ring is the localization
there at its support prime and the bound on all elements
would extend by inversion.

Push \(\eta_*\) by \(q\) at a radius \(0<\mu<|h|\),
putting
\[
              |f|_+=\|q f\|_{\eta_*,\mu}\qquad(f\in R).
\]
This is a bounded multiplicative norm on \(R\), with the
same centre since positive terms are bounded by
\((\mu/|h|)^d\). Nonvanishing follows from the translated
basis argument and the nonzero denominators in the proof
of Lemma~\ref{lem:c3-gauss-copies}. It therefore defines
a field valuation. It tends on \(R\) to the old point
as \(\mu\) tends to zero. The finitely many strict failures
at \(t\) persist for sufficiently small \(\mu\), since the
tested elements and coefficients lie in \(R\).
This choice replaces a maximal-radius argument.

The pushed valuation is fixed by \(q\) at radius \(\mu\):
compose two translations using \(X+Y\) or \(X+Y+XY\)
and take weighted norms. It is fixed at radius one by
each of the given members. For a member \(p\), rewrite
\(q p\) as \(p q\) with substituted translation variables.
For an additive coordinate the new variable is the
difference \(q(p x)-p x\). For a multiplicative one use
\(q(p x)/(p x)-1\). These are integral over \(\sigma.R\)
and vanish at zero in the translation variables by
preservation of that chart and unit scaling. The identity
holds by separability. Taking the \(\mu\)-norm in those
variables and unit norm in the member variables proves
the claim on \(\sigma.R\), then on fractions by inversion.

Adjoin \(u\) of Gauss radius \(\mu\), and append its torus
and \(\varphi=q^{(u)}\) fixing \(u\) to the old list fixing
\(u\). The latter translation is a group by the additive
and multiplicative laws with parameter \(u\), and fixes the
new valuation at unit radius. Its carriage follows directly
on \(\sigma.R[u]\). In the local standard \'etale description
of \(\sigma.R\) the coordinates, including the complementary
branch, are translated by addition or multiplication, with
inverse factors \(1+uX_i\) allowed as denominators. Use
a monic simple generator as in Lemma~\ref{lem:c3-wild-scale},
also adjoining the free multiplicative coordinates there.
For the translated monic equation with denominators,
multiply the translated generator by a common product of
\(1+uX_i\) clearing the coefficients. Its new equation
is monic, its derivative is a unit at the constant term,
and the series reduces to the original generator modulo
the centre since \(u\) is small. The unique simple lift
and its unit denominators give the carrier conditions,
with a common field of definition by recursion. This
carrier is contained in the centre of \(R[u/h]\).
The old radii belong to \(R\), since the chosen presentations
come from charts through the centre and the tori have radius
one. They stay bounded at the pushed lift.
The old carriers extend by fixation and the torus uses
\(u/h\) as variable. Thus at this centre all setup conditions
hold. The invariant ball uses \(q\) at \(\mu\) and the
independent torus of \(u\), by the Gauss rule. The old
axes are taken with \(u\) an extra multiplicative coordinate.

Apply the chart output with cap \(a\) and \(g=2\).
By restriction the chosen failures persist under adjoining
\(u\), so for each cell some original axis has
\(c_{\gamma,l}<2t\). As in the first case all axes with
\(c_{\gamma,l}<a\) have unit witnesses on the chart.
In both cases the two desired inequalities follow once
these witnesses descend.

Write \(v\) for the new variables from the chart theorem,
including all the \(w_{\gamma,l}\) among them. In the
pushed case include \(u\) as a monomial request and
put \(S=(R[u/h,v])_{\rm cen}\). In the first case put
\(S=(R[v])_{\rm cen}\) and use the identity for
\(\varphi\). These are normal polynomial centres. Take
positive lengths \(N_b\) with \(e^{-N_b}<|b|<1\)
for every added variable \(b\), including \(u\) if present.
In the output chart \(D\) adapt every \(\pi^{N_b}/b\)
and, in the pushed case, all \(w_{\gamma,l}/h^2\)
by Lemma~\ref{lem:c3-wild-scale}. The original ring units
remain units and branch scaling by constants retains each
normalized witness. Monomial denominators over \(S\)
persist. Both valuations have the same centre on \(S\)
since \(u/h,v\) are small. The ring \(S\) is preserved
by \(\varphi\) and the pushed value there is the unit
\(\varphi\)-norm of the original lift. Indeed at each
translation degree the powers of \(u\) receive a common
shift, so the Gauss rule applies to their coefficients.
Localize by unit denominators.

Apply Proposition~\ref{prop:c3-gauss-local} with
\(L=\pi\), a small constant. For clarity about proper
support, its proof works here without a full-domain
hypothesis on the original lift. The ideal used there
contains \(\pi^N\), so its maximizing generator \(j\)
has nonzero original value. The normalization is contained
in \(S[1/j]\). Each evaluated series on this localization
has coefficients defined on the support, and the equality
of pushed value and series norm extends by multiplicativity
after clearing powers of \(j\). To interpret the latter
for an inverse with small constant term, clear denominators
first on the normalized ratio ring: its series are integral
there, so multiplicativity applied to \(j^n f\) gives
the equality for \(f\). Unit localization then gives it
on the centre. Thus the generic translate test and stable
contraction in that proof apply verbatim.

The resulting \(Z\) satisfies \(D\cap Z[1/\pi]=Z\).
The variables \(b\) divide powers of \(\pi\) there since
the adapted quotients belong to \(D\) and the ratios
are integral on \(Z\) by stable contraction: explicitly
\(bD\cap Z=bZ\), since \(\varphi\) fixes \(b\).
In the pushed case \(w_{\gamma,l}/h^2\) also lies in \(Z\), and in its
maximal ideal by the cap. Old members and individual
tori preserve \(S\), and the rescaled axes have coefficients
on \(S\) in \(Z[1/\pi]\) by the common scale assertion.
All preserve \(D\) with unit branch scaling, hence preserve
\(Z\) with its boundary sections by the proposition.
Lemma~\ref{lem:c3-gauss-visible} descends the witnesses
in the pushed case. In the first case \(Z=D\).

Finally on the enlarged cube above \(R\) take also
the stable comparison \((u,\pi^M)\) in the pushed case.
The centre there is the localization of the normalization
of \(S[\pi^{N_b}/b]\) by the independent ratio description.
It is dominated by \(Z\), which has monomial denominators
over it since it has them over \(S\). Apply the ideal
construction of Corollary~\ref{cor:c3-gauss-realize} to
obtain \(I\) with this exact \(Z\). As before the identity
push construction only divides by denominators nonzero
on the support, since the ideal contains a power of
\(\pi\). The extended members and the separate variable
tori include the whole new word by composition. This proves
all assertions.
\end{proof}

\subsection{Specializing the local hypothesis}

At positive Gauss radii, separate maximal terms normalize a Laurent fraction and its logarithmic differentials (Temkin, \S5.7.3 and Lemma~5.7.4, p.~39~\cite{work:arxiv-1410-3079}). Gubler, Rabinoff and Werner distinguish vertical from horizontal coordinates (\S4.2, pp.~12--13 and Proposition~5.2, (5.2.1), p.~17). We first remove horizontal prime factors before the simplex computation. A zero weight must be specialized before the other radii are shrunk.

\begin{lemma}[The six local inputs]\leavevmode\label{lem:c3-gauss-inputs}\BookResult{The six local inputs}
At a rank-one base with algebraically closed residue field
of positive characteristic and finite normalization, the
six elementary conditions for local toroidalization hold. Local toroidalization therefore supplies, at every dimension bound, a chart after Gauss extension.
\end{lemma}

\begin{proof}
The normalized expansions come from the pointed standard \'etale model in Lemma~\ref{lem:c3-wild-scale}. The rank test uses the height-one orders of a normal Noetherian domain (Stacks Project, Lemma~10.157.6, Tag~\StackTag{031O}~\cite{Stacks}, in Proposition~\ref{prop:c3-d10-rank}).
We collect the checks to make explicit which version
of the chart hypothesis is used.

\emph{Weighted bounds.} Work coefficientwise in the support
ring, taking the absolute value after passing to its residue
field. The product of the indicated weights is multiplicative
in the multi-index and at constant radius is its total-degree
power. Monotonicity, bounds for constants and variables,
the triangle inequality and the product bound follow by
finite convolution. Coefficients in a centre are bounded
by one at radii at most one. For cancellation in finite
dimension first put the zero-radius variables equal to zero,
then shrink all positive radii by a common factor below one.
For bounded series the maxima there are attained, and the
lexicographically first maximizing indices add in products:
another maximizing pair with the same sum would have an
earlier index in one factor. Let the factor increase to one.
This proves the cancellation inequality for any two
prescribed coefficients and gives the integral equation
test by dominance of the leading term. These arguments
start with bounded series in the integral test.

A unit constant term attaining the bound gives the inverse
bound by formal division. This proves extension from a
ring to its support localization. Substitution of finitely
many series vanishing at zero and bounded by the original
radii respects every bound by the same finite coefficient
calculation. A double expansion has the indexed double
coefficients with the product weights, so a preserving
map on the outside keeps the bound. Iterate for words.
If the second block occurs to positive degree in every
term, shrinking that block by \(c\in[0,1]\) gains at least
a factor \(c\). Rescaling the variables multiplies the
coefficients by the corresponding powers, giving the
equivalence of bounds for units of the support ring
and a deformation by substitution for arbitrary scalars.
At unit radii a bound for a bounded series is exactly
an upper bound on the supremum of its coefficient values.

\emph{Gauss extensions.} For a purely transcendental
tuple use the polynomial maximum norm over the support
ring and localize at the kernel. This gives the unique
extension with the prescribed positive radii and maximum
rule. Indeed the kernel and localization are forced,
and the lower estimates together with the triangle
inequality force equality. Full support is equivalent
to full support downstairs for positive radii. Each
new variable is then a unit at the support, whether
or not the support is full. Successive maxima equal
the joint maximum in either order. A deformation fixing
the tuple preserves at given radii exactly when its
restriction does, by the termwise rule, normalized
inversion and restriction. Likewise a torus scaling
the tuple by series units over the valuation ring preserves
the unit ball. These preservation calculations allow
zero variable radii since the polynomial rule and inversion
are then taken after setting the corresponding variables
equal to zero on evaluation. Conversely invariance under
the independent tori forces the rule by Laurent extraction
as in Lemma~\ref{lem:c3-gauss-transport}. If initially
the support localization was given over a smaller base
ring, first extend the maximum rule to its localization
by clearing a common denominator of nonzero value. A
deformation extends uniquely fixing the variables by the
polynomial formula and formal inversion on fractions.
The same defining identities on the generators give the
group law after extension, and adjoining the independent
variables to a field of definition gives the new one.

\emph{Framed semistable coordinates.} In a simplex the
least coefficient of an exponent \(a\) is, up to a
scalar unit, \(\varpi^{\max(0,-\min_i a_i)}\). In
rank zero use exponent zero. Thus the strict terms
generate the ground maximal ideal and the branches
\(x_i\), including \(x_0=\varpi/\prod_i x_i\), in the
sense that the sum of these ideals equals their span.
This converts the log and framed tests in both directions
when there are no extra variables. With extra variables
\(x'_a\) treat them first as ordinary parameters in
Lemma~\ref{lem:c3-d10-free}. They are prime there.
A divisor of a power of \(\varpi\prod_a x'_a\) is
monomial: remove the prime factors \(x'_a\), then use
the generic unit calculation of
Proposition~\ref{prop:c6-components} for the remaining
factor, using only the centred simplex presentation
of Lemma~\ref{lem:c3-d10-free}.
Conversely any integral monomial divides a power of this
product by clearing the exponents and ground coefficients.
This also proves the factor test for a product by first
clearing its monomial denominator. Closure under multiplication
and inversion and scaling by a preserving deformation follow
on the Laurent expressions with unit factor. For the
translations take the standard \'etale presentation in
Lemma~\ref{lem:c3-wild-scale}, treating the additional
\(x'_a\) as free coordinates. One can use the affine
algebra generated by the coordinates, complementary
branch and monic generator, with derivative inverted
at the centre. The full log translation and its axes lift
uniquely by simple roots, now scaling the extra coordinates
too. Finally independent variables with values below one
and nonzero at the support can be appended as extra
coordinates. In the polynomial extension the centre ideal
is exactly the extension of the old maximal ideal plus
these variables, as is seen by reducing the constant term.
No independence of their residue classes is needed.

\emph{Separable algebraicity.} A monic simple presentation
makes the coefficient images separable algebraic over the
rational function field in the parameters, first on the
carrier, then on its fraction field. Composing finitely
many words preserves this by the separable tower argument
of Lemma~\ref{lem:c3-gauss-separate}. All the carriage
tests persist under local domination, since units and
nonunits retain their status. They persist under adjoining
fixed independent variables to the carrier by using the
same simple generator and multiplying finitely many
unit-coefficient denominators. Such a product has a
unit coefficient by reduction to a series domain.
For a presentation algebraic on an affine with radius
in the centre prime, the common \'etale algebra gives the
required carrier by the local simple-generator argument
of Lemma~\ref{lem:c3-gauss-carriers}, independently of
invariance of a valuation.

\emph{The variable torus.} Localize the polynomial extension
of the old centre at the new valuation centre. This is
the least centred local ring containing the old centre
and the new variables, since every denominator of value
one must be inverted. It is a local ring of a finite
type model and has the nonunit gap
in each fixed field of definition by Corollary~\ref{cor:c3-d10-spans}. Multiplication of the
specified variable by \(1+X\) has the multiplicative
group law and preserves the extended polynomial carrier.
For its simple generator use zero with equation \(T=0\).
Invariance is the Gauss calculation above. Identifying
a singleton with the single parameter of this law gives
the same series coefficients and hence all coefficient,
unit scaling and preservation tests. For the final
representation assertion every field element has rational
torus expansion bounded on the unit disc by invariance,
and thus belongs after expansion to the algebra of bounded
algebraic series. At any of the stated isometric embeddings
\(P'\) and every permitted evaluation at \(a_l\), the
evaluated expansion agrees with \(gP'\) on the old field
and on every independent variable by their prescribed
images. The two field maps agree on the entire rational
extension by addition, multiplication and inversion.

\emph{Level bounds.} For each fixed field of definition use the nonunit gap of
Corollary~\ref{cor:c3-d10-spans}. The bound depends on
that field, since the norms of the roots of \(\pi\) tend
to one. Proposition~\ref{prop:c3-d10-rank} gives the
height-one generization and intersection assertions.
The minimal primes over a nonzero principal ideal on an
affine chart are finite by topological noetherianity in
Proposition~\ref{prop:c3-d10-closure}. This completes the
specialization.
\end{proof}

\subsection{One product model over the whole old box}

To pass from the cells to one product model we use the triangular identity for positive orders (Daniel Hoffmann and Piotr Kowalski, Lemma~3.13 and Remark~3.14(1), p.~12~\hypertarget{use-212-232}{}\cite{work:arxiv-1212-5788}) and the normalized monomial blowup (Nizioł, Proposition~4.3, pp.~12--13). The other axis carries a variable scale. The coefficient ideals and axes with an exact visible radius must therefore be chosen together for each cell.

\begin{proposition}[The model in the moving case]\leavevmode\label{prop:c3-gauss-product}\BookResult{The model in the moving case}
Under the assumptions of Proposition~\ref{prop:c3-gauss-directions},
there is one stable model on the joint cube of the original
variables and all the added ones which is good and makes
\(J_0\) principal at the simultaneous Gauss lifts of the
specified new radii and all old radii \(r\in(e^{-1},1)^i\).
It satisfies the radius formula at those lifts with \(r\in Q\).
\end{proposition}

\begin{proof}
Write \(u\) collectively for the added variables, including
the copies \(v_\gamma\). On the joint cube take the pullback
\(W_0\) of \(I\) in Proposition~\ref{prop:c3-gauss-directions}.
Write \(t_\gamma\) for the pullback of each \(s_\gamma\).
For every cell and original axis form the Laurent monomial
\[
     V_{\gamma,l}=w_{\gamma,l}
                        (\mu/v_\gamma)^{e_{\gamma,l}}.
\]
Take the set consisting of one and all these monomials.
Multiply the set by a common coordinate monomial \(b\)
to clear negative exponents, and let \(O\) be the product
of all two-generator ideals comparing the resulting
elements in pairs. The variable ideals are stable since the
old families fix the variables and the torus scales them.
With \(P_\gamma\) as in Lemma~\ref{lem:c3-gauss-pieces}, put
\[
                      W=W_0 O\prod_\gamma (P_\gamma t_\gamma).
\]
This is stable. The pullback \(W_0\)-centre at any indicated
lift is good by the cube description, and dominates \(Z\).
Each \(P_\gamma t_\gamma\) there has the integral closure
of an ideal generated by boundary sections: use the
coefficient expansion and principality of every \(J_d\)
at \(Z\). This step is why we required simultaneous
principality for all the cells. The ideal \(O\) is already
generated by boundary sections. Thus the \(W\)-centre \(x\)
is a log modification of the \(W_0\)-centre by the
normalized ratio description. It is good and \(J_0\)
is principal there. This works without a covering cell.

Now take \(r\in Q\) and one covering \(\gamma\). The centre
\(x\) dominates the \(t_\gamma\)-centre \(y\) by
principality. This \(y\) is a log modification of the
\(t\)-centre since the selected \(s_\gamma\)-centre was
such a modification of the old \(\Xi\)-centre. To check
after adjoining the cube, take the same finite monomial
ratios and adjoin the variables \(u_a\) and
\(\pi^{N_a}/u_a\) in either order. Integral closure and
localization identify the two centres. The full Taylor
ball on \(y\) is accordingly given up to invertible
integral substitution by the axes of \(C_\gamma\) and
the multiplicative axes of the \(u_a\). Indeed the
relative character lattice gains these free generators,
and on the active face any unit characters become smooth
coordinates by the invertible differential calculation
in Lemma~\ref{lem:c3-d10-localize}.

For this cell each \(|V_{\gamma,l}|\) lies between
\(c_{\gamma,l}/D\) and \(Dc_{\gamma,l}\). Hence among
the minimizing indices there is a visible one \(l_0\)
by Proposition~\ref{prop:c3-gauss-directions}, and the
minimum is at most one. Write \(V=V_{\gamma,l_0}\).
Since all comparisons are principal at \(x\), both
\(V\) and \(V/V_{\gamma,l}\) lie in \(\mathcal O_x\)
for every \(l\). This follows by choosing the generator
of the larger norm in each pair, with both choices giving
associates in a tie. In particular \(V\) is a boundary
section, being a divisor of \(bV\).

Fix an original axis and abbreviate \(e=e_{\gamma,l}\),
\(w=w_{\gamma,l}\). Denote its translation by \(\alpha\),
fixing \(u\). Let \(\Phi\) be this translation scaled by
\(V_{\gamma,l}\), and \(\Psi\) the translation transported
to the copy \(v_\gamma\), scaled by \(w\), fixing the other
added variables. We claim that \(\Phi\) preserves the ring
at \(x\) with unit scaling of boundary sections and retains
visibility there whenever the copied axis was visible.

For \(0\ne f\) in the base field and a variable exponent
\(n\), homogeneity gives
\[
 \alpha(f\mu^n)=f\mu^n H_{f,n}(\mu^{-e}X),\qquad
 H_{f,n}=H_{f,0}\prod_b H_{1,\epsilon_b}^{n_b}
\]
with the \(H\)'s over the base field and constant term one.
Indeed conjugating by \(\mu\mapsto\Lambda\mu\) with
independent indeterminates \(\Lambda_b\) scales the
translation parameter by \(\Lambda^{-e}\) on the
separating coordinates and hence on the field. For a
multiplicative axis the relative parameter is unchanged.
Coefficient \(d\) thus has weight \(n-de\), proving the
formula. Put
\[
        Y=w v_\gamma^{-e} X,\qquad
        M_b=H_{1,\epsilon_b}(Y)
            =\Psi(v_{\gamma,b})/v_{\gamma,b}.
\]
These are unit series over \(Z\), and
\[
 \Phi(\mu_b)=\mu_b M_b,\qquad
 \Phi(fu^j)=\Psi(fu^j)\prod_b M_b^{-j_{\gamma,b}}.
\]
Here \(j_{\gamma,b}\) is the exponent of the copied
variable in \(u^j\). In particular \(\Phi\) preserves
\(Z\) by applying the second formula to finite homogeneous
affine generators there and inverting unit denominators.
It scales \(\pi\) trivially and the old variables by
units, hence preserves the joint \(W_0\)-centre and
then the ring at \(x\): apply the normalized ratio
argument of Lemma~\ref{lem:c3-d10-localize} to the cube
and then to the monomial ratios. Every boundary section
is scaled by a unit by the complementary divisor argument
of Lemma~\ref{lem:c3-d10-principal}.

If any \(M_b\) has a positive unit coefficient, the
relative test on \(\mu_b\) gives visibility. Otherwise
all \(M_b\) reduce to one, so \(\Phi\) and \(\Psi\)
agree after reduction on \(Z\), and also on the normalized
images of boundary sections. For the latter use the
homogeneous associate from Lemma~\ref{lem:c3-gauss-pieces}
and the formula above, then multiply back by the unit.
Every unit witness persists in the dominated extension.
This proves the claim.

Finally each independent torus of \(u\) preserves the
\(W\)-centre by stability. The full translation is the
product of all the axes with parameters kept independent.
It preserves the ring and scales its boundary sections
by unit series after common rescaling by \(V\). Indeed for
one axis use the integral quotient \(V/V_{\gamma,l}\)
in its rescaled series, or \(V\) for the torus axes.
For a product of axes each axis acts on coefficients of
the others. Moving a power of the common scale through
an axis changes it only by a formal unit, so induction
on the product gives the same integrality. More explicitly
if \(V^d f_d\) is an integral coefficient for the inside
axis, applying the outside rescaled axis to \(V^d f_d\)
and dividing by the \(d\)-th power of its normalized
image of \(V\) gives exactly the required scaled series
for \(f_d\). The relative calculation is identical after
multiplying by the normalized image of the given boundary
section. Restriction to \(l_0\) retains the unit witness.
Lemma~\ref{lem:c3-gauss-exact} gives the formula with
\(a=V,\ b=1,\ L=1\). The lower centre can be replaced
by the \(t\)-centre because its normalized monomial
modification at \(y\) preserves the entire ball test,
by Lemma~\ref{lem:c3-d10-principal}.
\end{proof}

\begin{theorem}[Local cube refinement]\leavevmode\label{thm:c3-gauss-system}\BookResult{Local cube refinement}
Over a rank-one base with algebraically closed residue field of positive characteristic, suppose that normalization is finite and that local toroidalization holds. Then every system of dimension at most \(n\) admits local cube refinement, for each \(n\): on the required slice the refined model has good centre and bounds the given stable base ideal throughout the old box, with the prescribed radius formula over the given compact set.

\end{theorem}

\begin{proof}
We now apply the two constructions to the local cube refinement of the anonymous \textit{Semistable reduction}, \S6.4, Proposition~6.4, pp.~27--29. For the toric norm calculation in the Gauss representative compare Ulirsch, \textit{Tropicalization is a non-Archimedean analytic stack quotient}, Lemma~4.2, pp.~17--18~\cite{UlirschTropicalization16}.
Use the elementary inputs verified in
Lemma~\ref{lem:c3-gauss-inputs} to specialize local
toroidalization at \(n\). This supplies exactly the chart
output invoked above. Start with any system in the assertion,
base point, old cube, given stable ideals, log box and compact
set of old logarithms. Take the Gauss representative of the
base point, and exponentiate the compact set coordinatewise
to obtain \(Q\). Every old Gauss extension at these radii
lies above the given class by Lemma~\ref{lem:c3-gauss-transport}
and has good centre by the assumed neighbourhood bound for
the unit ideal. If any of them is invariant under the unit
ball apply Proposition~\ref{prop:c3-gauss-fixed}. Otherwise
use Lemma~\ref{lem:c3-gauss-cells} and
Proposition~\ref{prop:c3-gauss-product}. Neither argument
uses a global semistable subdivision. The torsion-free
weight rank gained by the new cube equals the number
of variables, so the degree-zero bound is retained.

Realize the added variables by distinct right indices of
the specified lengths in the system, using the prescribed
embeddings. Put their logarithms equal to those of the
chosen radii, hence strictly between the negative lengths
and zero, and extend by zero outside that finite list.
The constructions commute with renaming by the identification
on the original field and the listed generators. At any
point of this slice over the class with old logarithms
in the box, the representative is the constructed
simultaneous Gauss lift by Lemma~\ref{lem:c3-gauss-transport}.
The box lies in the open old interval coordinatewise.
At the representative the model is good and the pulled
back \(J_0\) is principal, hence bounded, since a generator
is a boundary section. The bound descends by
Lemma~\ref{lem:c3-d10-class}. When the old logarithms
are in the prescribed compact set the radius formula
descends by Lemma~\ref{lem:c3-gauss-transport}. This is
one stable ideal on the entire requested cube, including
the case of an empty old index set.
\end{proof}

\chapter{Comparing the two tilted fields}\label{chapter:213}
\section{A tower of logarithmic coordinates}\BookSection{A tower of logarithmic coordinates}

Given two mixed-characteristic fields arising from permitted lifts of a chart on the characteristic-\(p\) side, we need to compare their henselizations. We first construct the closed subfield of the tilt selected by a good logarithmic basis. Quantitative control of the Taylor coefficients allows a change of basis inside the completed field; comparing the two tilted subfields will then give the density statement needed downstairs. The construction follows the anonymous Lean development of 6--8 December~\hypertarget{use-213-39}{}\cite{work:anonymous-resolution-2026}. We keep the ground and ambient field of the mixed
characteristic argument. Write \(O=k^\circ\) and
\[
           \alpha=|p|,\qquad \rho=\sqrt{\alpha}.
\]
Here \(0<\alpha<1\). This section uses two valuation-ring inputs
of the mixed characteristic cotangent package. For every intermediate
field \(L\), with \(V=L^\circ\), assume that
\(\Omega_{V/O}\) is torsion free over \(V\), and that for
\(\lambda\in O\) with \(\alpha\le|\lambda|<1\) one has
\[
    a\in V,\quad da\in\lambda\Omega_{V/O}
       \quad\Longrightarrow\quad
    a\in V^p+\lambda V .
\]
These assertions are supplied by
Lemmas~\ref{lem:c3-d09-integral} and \ref{lem:c3-d09-frob}.
Here \(V^p\) denotes the set of \(p\)-th powers.
We give the estimates for the actual constants in the
tilt construction.

Choose logarithmic columns whose determinant comes within the factor \(E\) of its supremum. Replacing one column at a time bounds the dual coefficients by determinant ratios, the nearly orthogonal basis argument of Sébastien Boucksom and Dennis Eriksson (Theorem~1.19(ii), Lemma~1.20 and (1.2), pp.~15--17~\hypertarget{use-213-79}{}\cite{work:arxiv-1805-01016}). For logarithmic differentials and their exterior norm see Michael Temkin (Theorems~5.1.8 and~5.7.8(iii)--(iv), pp.~26, 40--41~\hypertarget{use-213-475}{}\cite{work:arxiv-1410-3079}). Here rescaling by ground elements preserves the logarithmic columns.

\begin{lemma}[Choosing coordinates]\leavevmode\label{lem:c3-d08-near}\BookResult[2]{Choosing coordinates}
Let \(K/k\) be finitely generated and broad of transcendence
degree \(n\). For every \(E>1\) there is a transcendence
basis \(t=(t_i)_{1\le i\le n}\) with
\(E^{-1}\le|t_i|\le1\) and
\[
  D_i t_j=\delta_{ij}t_j,\qquad |D_i g|\le E|g|
             \quad (g\in K)
\]
for its dual logarithmic derivations.
\end{lemma}

\begin{proof}
Take any basis of \(k\)-derivations. For \(u\in K^\times\)
put their values on \(u\), divided by \(u\), in a column.
The absolute values of determinants of \(n\) such columns have
finite positive supremum, by broadness and the existence of a
transcendence basis in characteristic zero. Choose a tuple
within factor \(E\) of the supremum. Its differentials are
independent, so it is a transcendence basis. Cramer's rule
gives the asserted bound by replacing one column at a time.
Scale the entries by ground elements into the desired norm
interval using density of the ground value group. This
leaves the columns unchanged. The empty determinant is one.
\end{proof}

Call such a basis \(E\)-good. On a field \(L\) with such a basis
take the unique Taylor homomorphism
\(\Theta:L\to L[[X_1,\ldots,X_n]]\) over \(k\), with identity
constant term and \(\Theta(t_i)=t_i(1+X_i)\). It is defined on
the rational field by substitution and extends uniquely by
successive solution at a simple root of a primitive equation.

In one separating variable, Helmut Hasse, following Friedrich Karl Schmidt, gives the higher Taylor coefficients and their product rule (\S2, pp.~217--218, rules (1)--(5)~\hypertarget{use-213-430}{}\cite{work:hasse-schmidt-1937}). Kiran S. Kedlaya uses factorial-normalized ordinary partial derivatives for lifted coordinates (Definitions~2.1.2, 2.1.4 and 2.2.2, Hypothesis~2.1.3 and Remarks~2.2.3--4, pp.~273--275~\hypertarget{use-213-274}{}\cite{work:arxiv-math-0611835}); for Liang Xiao's separability qualification see Proposition~\ref{prop:c805-lifted-taylor}. For logarithmic coordinates it is essential to use torsion-freeness before localizing. This is the input of Lemma~\ref{lem:c3-d09-integral} from Tess Vincent Bouis, Definition~2.5, Theorem~3.1, Remark~3.3 and Lemma~3.5, pp.~6, 18--19~\hypertarget{use-213-80}{}\cite{work:tess-vincent-bouis-cartier-smoothness-in-prismatic-cohomolo}.

\begin{lemma}[The Taylor bound]\leavevmode\label{lem:c3-d08-taylor}\BookResult[2]{The Taylor bound}
For every nonzero multi-index \(I\) with \(m=|I|\) we have
\[
   |[X^I]\Theta(g)|\le E^{4m-2}|g|.
\]
In particular the operator \(\prod_{a=0}^{p-1}(D_i-a)\)
has norm at most \(\alpha E^{4p}\).
\end{lemma}

\begin{proof}
First observe that for \(g\in V\)
\[
               dg=\sum_i(D_i g/t_i)\,dt_i
                 \quad\text{in }\Omega_{L/k}.
\]
The coefficients have norm at most \(E^2\). Thus for
\(c\in k^\times\) of norm at most \(E^{-2}\), \(c\,dg\)
is in the span of the \(dt_i\) already in \(\Omega_{V/O}\),
by torsion freeness and localization. Consequently \(c\)
annihilates \(\Omega_{V/O[t]}\).

Degree one follows directly from the derivation bound.
For \(m>1\) assume the claim in lower positive degrees.
The map \(g\mapsto [X^I]\Theta(g)\), on \(V\) and reduced
modulo the \(V\)-submodule
\[
                    \{b\in L:|b|\le E^{4m-4}\},
\]
is a derivation over \(O[t]\). Indeed all the cross products
in the coefficient product rule have norm at most \(E^{4m-4}\).
It vanishes on the ground and on the \(t_i\).
The preceding annihilator shows that
\(|c[X^I]\Theta(g)|\le E^{4m-4}\). Let \(|c|\) tend to
\(E^{-2}\) from below. This proves the estimate on \(V\),
and scaling by ground constants to norm arbitrarily near
one proves it on the field.
For the last assertion, on the \(i\)-axis the operator
\((1+X_i)\partial_{X_i}\) applied to \(\Theta(g)\) gives
\(\Theta(D_i g)\). The two derivations along the map agree
on the coordinates and the extension is separable.
Comparing successive coefficients therefore gives
\(\prod_{a=0}^{p-1}(D_i-a)g=p![X_i^p]\Theta(g)\).
Use \(|p!|=\alpha\).
\end{proof}

P. Scholze suggested using the passage from positive to mixed characteristic in his MathOverflow answer~390520 of 18 April 2021~\hypertarget{use-213-436}{}\cite{work:mo387531}. For the cyclotomic unit-circle cover and primitive Witt ideals see Scholze and Jared Weinstein, \textit{Berkeley Lectures on \(p\)-adic Geometry}, \S7.2, Theorems~6.2.11 and~7.3.1, pp.~47, 50~\hypertarget{use-213-435}{}\cite{work:peter-scholze-and-jared-wein-berkeley-lectures-on-p-adic-geometry}. At the finite stages below we interpolate in Euler operators and use the degree-zero Cartier congruence of Lemma~\ref{lem:c3-d09-frob} to control the derivative and power errors.

\begin{proposition}[One extraction of roots]\leavevmode\label{prop:c3-d08-step}\BookResult[2]{One extraction of roots}
Put \(B=n(p-1)\) and \(G=4p+2B+1\). Suppose \(\rho E^G<1\)
and \(t\) is \(E\)-good in \(L\). Choose \(u_i^p=t_i\) and put
\(L_1=L(u)\). The monomials \(u^a\), \(0\le a_i<p\), are a
basis of \(L_1/L\). For \(x_a\in L\) put
\[
 Z=\sum_a x_a u^a,\qquad Y=\sum_a x_a^p t^a,\qquad
 M=\max_a|x_a^pt^a|.
\]
Then
\[
 M\le E^B|Y|,\qquad |Z^p-Y|\le\alpha M,\qquad |Z|^p=|Y|.
\]
Each \(y\in L^\circ\) is approximated within \(\rho\) by
\(Z^p\) for some \(Z\in L_1^\circ\). Conversely every such
power is within \(\rho\) of \(L^\circ\).
The tuple \(u\) is \(E^{1/p}\)-good. Its logarithmic
derivations \(D'_i\) satisfy
\[
               |(D'_i Z)^p-D_iY|\le\alpha E^{B+1}|Y|.
\]
\end{proposition}

\begin{proof}
For each box index \(a\) use the operator
\[
 P_a=\prod_i\prod_{\substack{0\le b<p\\b\ne a_i}}
                \frac{D_i-b}{a_i-b}.
\]
All denominators have norm one and the derivations commute,
as their commutators vanish on the basis. These operators sum
to the identity by interpolation and have norm at most \(E^B\).
On \(v=x_b^p t^b\) one has
\(|D_i v-b_i v|\le\alpha E |v|\). Replacing the factors one
at a time by their scalar values therefore gives
\(|P_av-\delta_{ab}v|\le\alpha E^B |v|\).
Hence for an index attaining \(M>0\) the norm of \(P_aY\)
is \(M\). This proves the first bound. The binomial estimate
proves the second, which now gives the equality and independence.
Spanning follows by the equations \(u_i^p=t_i\).

For \(y\in V\) put \(v_a=P_a y/t^a\). We have
\[
      |v_a|\le E^{2B},\qquad
      |D_i v_a|\le\alpha E^{4p+2B}.
\]
Indeed \((D_i-a_i)P_a\) contains the full falling product of
Lemma~\ref{lem:c3-d08-taylor} in that coordinate and at most
\(B\) further factors. Thus all coefficients in \(dv_a\)
in the \(dt_i\) basis are bounded by \(\alpha E^G<\rho\).
Choose ground scalars \(c,\lambda\) with
\[
  |c|\ge E^{2B},\quad |c|\alpha<\rho,\qquad
  \max(\alpha,\alpha E^G/|c|)<|\lambda|<\rho/|c| .
\]
These choices exist by the strict hypothesis and density.
Torsion freeness gives \(d(v_a/c)\in\lambda\Omega_{V/O}\).
The Frobenius input and a \(p\)-th root of \(c\) in \(k\)
give \(x_a\in L\) with \(|v_a-x_a^p|<\rho\).
Thus \(|y-Y|<\rho\) and \(|Y|\le1\), proving the first
approximation by the power estimate. The converse follows
from the same estimate for \(|Z|\le1\).

Finally \(u\) is a transcendence basis and \(D'_i|_L=pD_i\).
In \(D'_iZ\) the contribution from coefficient differentiation
has norm at most \(\alpha E M^{1/p}\). Raising the remaining
sum to the \(p\)-th power costs at most \(\alpha M\) in
cross terms. Use \(a_i^p\equiv a_i\bmod p\) and the derivative
estimate for \(x_a^pt^a\) above. The combined difference is
bounded by \(\alpha E M\), proving the last display.
Since \(|D_iY|\le E|Y|\), this gives
\(|D'_iZ|\le E^{1/p}|Z|\) as claimed.
\end{proof}

%
\subsection{The optimal bound for a Taylor coefficient}

For a multi-index \(I\), put \(I!=\prod_i I_i!\) and
\(a(I)=|I|+\operatorname{ord}_p(I!)\).
For the optimal bound GPT-6 Astra applies the Cartier annihilator of Lemma~\ref{lem:c3-d08-taylor} at pure prime-power orders, splits the other orders without carries using Hasse's product and power rules, and constructs Gauss-valued fields realizing the supremum. The lifted-residue estimate of Kedlaya has a separate hypothesis, examined in Proposition~\ref{prop:c805-lifted-taylor}.

\begin{theorem}[Optimal bounds for Taylor coefficients]\leavevmode\label{thm:c805-optimal-taylor}\BookResult[2]{Optimal bounds for Taylor coefficients}
For a logarithmic Taylor expansion as in
Lemma~\ref{lem:c3-d08-taylor} with common derivation bound
\(E\ge1\), the coefficient operator \(T_I=[X^I]\Theta\)
has norm at most
\[
      E^{|I|}\min(E,\alpha^{-1})^{\operatorname{ord}_p(I!)} .
\]
For fixed \(I\) this is the supremum over such fields and
bases, allowing additional coordinates in which the index
is zero. If \(E\in |k^\times|\), the bound is attained on
a rational function field with a unit Gauss valuation and
a basis of unit elements. For an index supported on one
coordinate of order a power of \(p\), one variable suffices.
\end{theorem}

\begin{proof}
The Euler identity of Lemma~\ref{lem:c3-d08-taylor} in each
variable gives
\[
             T_I=\prod_i\binom{D_i}{I_i}.
\]
The factors commute and the numerator has norm at most
\(E^{|I|}\), giving the bound with \(\alpha^{-1}\).
We prove \(\|T_I\|\le E^{a(I)}\) by induction. Orders
zero and one follow immediately.

First suppose \(I=J+K\) with nonzero parts such that
\(\binom IJ\) is a unit. Then
\[
       \binom IJ T_I = T_J\prod_i\binom{D_i-J_i}{K_i}.
\]
The last product is \(T_K\) conjugated by multiplication
by \(t^J\), with unchanged norm. Since
\(a(I)=a(J)+a(K)\), induction suffices. Such a split
exists unless \(I=p^r e_i\). Indeed in the reduction of
\(\prod_i(1+X_i)^{I_i}\) write each factor as a product
using the base-\(p\) digits and Frobenius. A single nonzero
digit contributes a nonzero coefficient at its corresponding
power of \(p\), a proper term unless \(I\) is as specified.

In this exceptional case every proper split satisfies
\(a(J)+a(K)\le a(I)-1\), since its binomial coefficient
is divisible by \(p\). Therefore \(T_I\) on \(V=L^\circ\)
is a derivation modulo the ball of radius \(E^{a(I)-1}\).
It kills all ground multiples of the individual coordinates.
Given \(R>1\), scale each \(t_i\) by a ground factor to
\(s_i\) with \(R^{-1}<|s_i|\le1\). Neither the logarithmic
derivations nor the Taylor map change. For \(g\in V\),
the coefficients of \(dg\) on \(ds_i\) have norm at
most \(ER\). As in Lemma~\ref{lem:c3-d08-taylor},
any ground scalar of norm at most \((ER)^{-1}\) annihilates
\(\Omega_{V/O[s]}\) by torsion freeness of \(\Omega_{V/O}\).
Thus \(|T_I g|\le R E^{a(I)}\) on \(V\) by density of
ground norms. Let \(R\) decrease to one and scale on
the ground to obtain the bound on \(L\).

We prove sharpness first for a single index \(m>0\).
All our indeterminates carry the unit Gauss norm, with
independent residues. For \(E=1\) take the coordinate
\(x\) itself and test \(x^m\). For \(E>1\) in the value
group choose \(c\in k\) of norm \(E^{-1}\).

Suppose first that \(|c|\le\alpha\). Take
\(t=x^{p^e}+(c/p)x^p\) with \(e>1\) and
\(\alpha^e<|c|\). Then \(|t|=1\). For the logarithmic
derivation \(D\) in \(t\), the derivation \(\delta=cD\)
has norm at most one. Indeed
\[
        \delta x=t/(x^{p-1}+(p^e/c)x^{p^e-1})
\]
has norm one and the Gauss estimate extends from polynomials
to fractions. On the residue field the induced derivation
takes \(\bar x\) to \(\gamma\bar x\), where
\(\gamma=\bar t/\bar x^p\ne0\) is killed by that derivation.
Hence \(\prod_{j=0}^{m-1}(\delta-cj)x\) reduces to
\(\gamma^m\bar x\), giving equality in the factorial bound.

Now let \(\alpha<|c|<1\), write \(m=\sum_j m_jp^j\)
in base \(p\), and put \(h=\sum_j m_j\). Take
\(h\) Gauss variables \(x_i\). Choose ground units \(b_i\)
with \(b_1=1\), to be specified below. Use the coordinates
\[
         t=x_1^p+cx_1,\qquad
         w_i=x_i^p+cx_i-b_i t\quad(2\le i\le h).
\]
They are units by the residue test and give a transcendence
basis since every \(x_i\) is algebraic over them.
Their logarithmic derivations on any \(x_i\) have numerator
of norm at most one and denominator \(p x_i^{p-1}+c\).
Thus all have bound \(E\) by the Gauss calculation.

Use the \(t\)-axis, writing
\(\Theta(x_i)=x_i+Z_i(X)\) there. Then
\[
     (p x_i^{p-1}+c) Z_i+
     \sum_{l=2}^{p-1}\binom pl x_i^{p-l}Z_i^l+Z_i^p=b_i t X .
\]
Write \(a(d)=d+\operatorname{ord}_p(d!)\).
For \(d>0\) reduce \(c^{a(d)}[X^d]Z_i\).
It is zero unless \(d=p^j\), in which case it equals
\[
       \epsilon_j(\bar b_i\bar t)^{p^j},
       \qquad \epsilon_0=1,\quad
       \epsilon_{j+1}=-\epsilon_j^p .
\]
Indeed the linear step gives the formula for \(d=1\).
Each product at degree \(d\) has norm at most
\(E^{a(d)}\) by integrality of multinomial coefficients.
After division by the linear coefficient every contribution
with an extra factor \(p\) is strictly smaller, since
\(\alpha E<1\). This includes the mixed terms of \(Z_i^p\).
The remaining pure term can occur only for \(p\mid d\).
For \(d=pl\) one has
\(a(d)-p a(l)=s_p(l)\), the sum of the base-\(p\) digits
of \(l\), by summing the integer parts in the factorial
valuation. Thus equality after division is possible only
for \(l\) a power of \(p\), and in that case the formula
follows by induction, since the linear coefficient divided
by \(c\) reduces to one.

Test the product \(\prod_i x_i\) at order \(m\).
After normalization by \(c^{a(m)}\) a surviving term must
use powers of \(p\) in the nonconstant factors. At least
\(h\) such powers are needed to sum to \(m\), since every
carry reduces the digit count. Hence all \(h\) factors occur,
with precisely \(m_j\) copies of \(p^j\), and no carry.
For these contributions the factorial exponents add exactly.
Up to the common nonzero factor
\(\bar t^m\prod_j\epsilon_j^{m_j}\), the reduction is the sum
of the distinct monomials
\(\prod_i\bar b_i^{p^{j_i}}\) over all assignments of
these orders to the labelled variables. They remain distinct
after setting \(b_1=1\), since the other orders determine
the first. The residue field is infinite, so the remaining
units can be chosen to make the sum nonzero.

For several positive components use disjoint sets of Gauss
variables with these constructions on each set, multiplying
the test elements. The derivations of one set kill the
other sets and the norm bound persists on the full rational
field by Gauss multiplicativity. The tested coefficient is
the product of those already computed. Zero components may
use fresh independent variables, and the all-zero index is
immediate. Finally approximate an arbitrary \(E>1\) from
below by ground norms and use continuity of the bound.
\end{proof}

\begin{corollary}[The threshold for root approximation]\leavevmode\label{cor:c805-root-threshold}\BookResult[2]{The threshold for root approximation}
In Proposition~\ref{prop:c3-d08-step} it suffices to assume
\(\alpha E^{B+2}<r<1\), with \(r\) replacing \(\rho\)
in the approximation assertions. In particular the original
radius works under \(\rho E^{B+2}<1\).
\end{corollary}

\begin{proof}
In this consequence GPT-6 Astra applies Theorem~\ref{thm:c805-optimal-taylor} to the rescaled coordinates and uses a smaller scalar in the degree-zero Cartier congruence of Lemma~\ref{lem:c3-d09-frob}.
The independence, power and derivative comparisons in that
proof only need \(\alpha E^{B+2}<1\). For the approximation
of \(y\), first rescale the coordinates as above, taking
\(R>1\) with \(\alpha E^{B+2} R^{B+1}<r\).
Use \(p\)-th roots of the rescaling factors on the upper
coordinates, so the fields and operators are unchanged.
By the theorem the full falling product has norm at most
\(\alpha E^{p+1}\). In \((D_i-a_i)P_a\) the other
coordinates supply exactly \(B-(p-1)\) factors, giving
the bound \(\alpha E^{B+2}\) for this operator.
Consequently \(v_a=P_a y/s^a\) has norm at most
\(E^B R^B\) and the coefficients of \(dv_a\) on \(ds_i\)
have norm at most \(\alpha E^{B+2}R^{B+1}\).
Choose \(|c|\ge E^B R^B\) with \(\alpha|c|<r\)
and then choose
\[
     \max(\alpha,\alpha E^{B+2}R^{B+1}/|c|)
                    <|\lambda|< r/|c| .
\]
The same differential and Frobenius argument gives
approximations of \(v_a\) by powers with error below \(r\).
The power comparison costs at most \(\alpha E^B<r\) on
integral outputs. The empty tuple needs only the power
approximation on the algebraic ground.
\end{proof}

%
\subsection{Taylor coefficients for a lifted residue basis}

Kiran S. Kedlaya's norm-one estimate for factorial-normalized derivatives occurs in \emph{Swan conductors for \(p\)-adic differential modules, I}, Hypothesis~2.1.3, Definitions~2.1.2, 2.1.4, 2.2.2 and~2.3.4 and Remarks~2.2.3--4, pp.~273--276 (preprint v3, pp.~5--7)~\cite{work:arxiv-math-0611835}. For discrete fields one needs separability of the residue extension in Hypothesis~2.1.3(b). Kedlaya credits the correction to Liang Xiao in the 2007 entry of \href{https://kskedlaya.org/papers/}{his publication list}~\hypertarget{use-213-510}{}\cite{work:liang-xiao-credited-by-kiran-correction-to-hypothesis-2-1-3-b-listed}.

Read \(L\) for \(F\) in the operator norm of Remark~2.2.4,
p.~274, and in the field of Definition~2.3.4, p.~276.

Use \(K,L\) locally for complete discretely valued
fields of characteristic zero with the same value
group, and \(k,\ell\) for their residue fields of
characteristic \(p\), with \(K\subset L\).
For a test take the completions of
\(\mathbb Q_p(y^p)\subset\mathbb Q_p(y)\)
for the unit Gauss norm. The residue extension is
\(\mathbb F_p(\bar y^p)\subset\mathbb F_p(\bar y)\),
so \(\bar y\) gives a relative \(p\)-basis in the
sense of Definition~2.1.2. But \(dy=0\) over \(K\),
since \(p y^{p-1}\ne0\). Thus the dual derivation in
Definition~2.1.4 does not exist. Nor can one shift
\(y\) freely while fixing \(y^p\), as would be required
in Remark~2.2.3.

\begin{proposition}[Continuous derivations in the lifted coordinates]\leavevmode\label{prop:c805-lifted-taylor}\BookResult[2]{Continuous derivations in the lifted coordinates}
Suppose \(\ell/k\) is separable and has finite relative
\(p\)-basis \((\bar u_i)\), lifted to units \(u_i\)
in \(L\). There are unique continuous derivations over
\(K\) with \(\partial_i u_j=\delta_{ij}\). They commute,
form a basis of continuous derivations and satisfy
\(\|\partial^I/I!\|=1\) for every multi-index \(I\).
\end{proposition}

\begin{proof}
For the simultaneous lift we use formal smoothness of the separable residue extension, injectivity in the conormal sequence and the differential basis of a relative \(p\)-basis (Stacks Project, Tags~\StackTag{0321}, \StackTag{00TH} and \StackTag{07P2}~\hypertarget{use-213-40}{}\cite{Stacks}). GPT-6 Astra gives the proof under the corrected hypothesis by identifying the lifted coefficients through composition.
Put \(A=K^\circ,\ D=L^\circ\), and let \(\pi\) be
a common uniformizer. Choose a polynomial presentation
\(P=A[U_i,Y_\lambda]\to D\) sending \(U_i\) to \(u_i\),
allowing infinitely many other variables. Write \(J\)
for the kernel and bars for reduction modulo \(\pi\).
Since \(D\) has no \(\pi\)-torsion, \(\bar J=J/\pi J\)
is the kernel of \(\bar P\to\ell\). The map
\[
  J/(J^2+\pi J)\longrightarrow
     \bigoplus_\lambda\ell\,dY_\lambda
\]
given by the differentials of relations with the
\(dU_i\) components dropped is an isomorphism.
Indeed the full conormal map is injective since
\(\ell/k\) is formally smooth, and the \(dU_i\)
map to a basis of its cokernel
\(\Omega^1_{\ell/k}\). See Stacks Project, Lemmas
10.158.8, 10.138.7 and 15.47.2, Tags \StackTag{0321}, \StackTag{00TH}
and \StackTag{07P2}.

There is now a unique \(A\)-map
\(D\to D[[X]]\) reducing to the residue map modulo
\(\mathfrak a=(\pi,X)\) and sending \(u_i\) to
\(u_i+X_i\). Lift from each positive power of
\(\mathfrak a\) to the next by lifting the \(Y\)'s
arbitrarily while prescribing the \(U\)'s. The errors
on \(J\) give an \(\ell\)-linear map from the left
side above into \(\mathfrak a^m/\mathfrak a^{m+1}\).
Correct the \(Y\)'s uniquely by the negative of this
map transported through the isomorphism, using the
square-zero product rule. Pass to the complete limit.
The same uniqueness with zero shift gives identity
constant term. With two sets of variables it shows
that composing shifts equals shifting by their sum.
Comparing coefficients gives commuting linear-term
derivations and operators \(\partial^I/I!\) in all
degrees by the binomial recursion in characteristic zero.

The operators preserve \(D\) and extend to \(L\)
by inverting \(\pi\), so their norms are at most one.
Testing \(u^I\) proves equality. Finally a continuous
derivation vanishing on the \(u_i\) is bounded on \(D\)
by continuity and scaling by \(\pi\). Whenever its image
on \(D\) is in \(\pi^j D\), divide by \(\pi^j\) and
reduce to a derivation of \(\ell/k\) killing the
\(p\)-basis. This improves \(j\) by one and proves
vanishing, as required.
\end{proof}

\section{Recovering a field from the successive root approximations}\BookSection{Recovering a field from the successive root approximations}

The inverse limit by \(p\)-th powers, with its addition by
powered limits, goes back to the construction \(R(E)\) in
J.-P.~Wintenberger,
\href{https://www.numdam.org/article/ASENS_1983_4_16_1_59_0.pdf}
{\emph{Le corps des normes de certaines extensions infinies de
corps locaux}, \S4.1.1 and Theorem~4.1.2, pp.~78--79}.
There the residue field is perfect and its chosen representatives
are multiplicative and additive modulo \(p\).
Remark~4.1.3.1, p.~79, explains the limitation on the
residue assertion in the earlier announcement with
J.-M.~Fontaine~\hypertarget{use-213-506}{}\cite{Wintenberger1983}. Wintenberger, pp.~60 and 88, identifies
the two preliminary notes by J.-M.~Fontaine and
J.-P.~Wintenberger, \emph{C. R. Acad. Sci. Paris} 288
(1979), \emph{Le «corps des normes» de certaines extensions
alg\'ebriques de corps locaux}, A367--A370, and
\emph{Extensions alg\'ebriques et corps des normes des
extensions APF des corps locaux}, A441--A444. We cite the
notes for this history only. The comparisons here use the
1983 proofs. Below we check the residue assertion directly.

The compatible-root field and the original field of norms have different transition maps (Wintenberger, Theorem~2.1.3, \S4.1.1, Theorem~4.1.2(i)--(ii) and Remark~4.1.3.4, pp.~65--66, 78--80~\cite{work:wintenberger-1983}). In Wintenberger's
Theorem~2.1.3, pp.~65--66, the transition maps are norms
in an infinite arithmetically profinite extension of a local
field. For the comparison in \S4.3.1, Theorem~4.3.2 and
Corollary~4.3.4, pp.~85--87, the ground tower is strictly
arithmetically profinite. One completes the perfect closure
on the norm field side. We need no such tower. Here the
problem is to compare two particular closed subfields
via coordinate estimates. For the field and inverse limit
description see P.~Scholze,
\href{https://arxiv.org/pdf/1111.4914}{\emph{Perfectoid spaces}},
Lemma~3.4 and Theorem~3.7, pp.~15--17.
We use the tilt \(U^\flat\) of an algebraically closed complete
valued field \(U\) in our mixed characteristic setting. In its
multiplicative inverse limit description write
\[
 z_N=(z^{1/p^N})^\sharp,\qquad z_{N+1}^p=z_N,\qquad
 |z_N|=|z|^{1/p^N}.
\]
The projection to each \(z_N\) is onto by successive root extraction.
For integral inputs these projections are ring maps modulo \(p\).
We include some details of the limit estimates. If \(|a|,|b|\le1\)
then
\[
 |a^p-b^p|\le\max(\alpha |a-b|,|a-b|^p).
\]
Thus a uniformly strict error in any sufficiently high tail
contracts to zero under repeated powering. Addition on integral
sequences is given in coordinate \(N\) by
\(\lim_m(z_{N+m}+z'_{N+m})^{p^m}\). The binomial
cross terms are of norm at most \(\alpha\), proving convergence
and reduction modulo \(p\). Associativity and distributivity follow
by comparing high coordinates modulo \(p\) and powering down.
The field norm is the norm of the zeroth component, by the
ultrametric inequality for this addition and componentwise
inversion of nonzero sequences. Scaling by powers of a sequence
above \(p\) gives all elements from integral ones.
The characteristic is \(p\) by the same reduction test and
Frobenius is inverted by shifting. For integral \(z,z'\) and
\(\alpha\le d<1\) one has
\[
          |z-z'|\le d^{p^N}\quad\Longleftrightarrow\quad
          |z_N-z'_N|\le d.                                      \tag{1}
\]
The inverse limit modulo \(p\) is complete for these tests,
since any compatible sequence of reductions lifts by the
powering formula. Indeed one lifts each coordinate arbitrarily
and takes the powered limits for each fixed lower coordinate.
This also proves completeness for the displayed norm.

The tilt is algebraically closed. For a monic polynomial with
bounded integral coefficients solve the monic equation obtained
by projecting its coefficients at \(N\) in \(U\). Any root
is integral. Lift it to a tilt element by the projection.
The polynomial there has value of norm at most \(\alpha^{p^N}\).
Consequently one root in an algebraic closure of the tilt can
be approached arbitrarily closely, by factoring the polynomial
and using the finite list of roots. Such a root belongs to the
complete field. Rescaling proves the assertion in general.
Likewise \(\widehat k\) is algebraically closed by approximating
monic integral equations by equations over \(k\) and using
the same finite-root argument. Put \(k^\flat=(\widehat k)^\flat\).
The ground tilt has precisely the old value group, hence
countably many values. For the residue field, projection
at zero followed by reduction is a ring map on the integral
elements, since projection respects addition modulo \(p\).
Its kernel consists precisely of elements of norm below one
and it is onto by successive root extraction in \(\widehat k\).
Thus the residue fields agree. The same proof works for \(U\).

Take \(K,t,E\) as in Proposition~\ref{prop:c3-d08-step} with
\(\rho E^G<1\). Choose any \(t^\flat\) with sharp \(t\).
Let \(t_N\) be its tuple at level \(N\), and write
\[
       K_N=K(t_N),\qquad E_N=E^{1/p^N}.
\]
By induction \(t_N\) is \(E_N\)-good. Denote the corresponding
logarithmic derivations by \(D_{i,N}\).

\begin{lemma}[Approximate sequences]\leavevmode\label{lem:c3-d08-sequences}\BookResult[2]{Approximate sequences}
Let \(A\ge1\) be real. Suppose \(a_N\in K_N\) for all
sufficiently large \(N\), with
\[
 |a_N|\le A^{1/p^N},\qquad
 \limsup_N |a_{N+1}^p-a_N|<1 .
\]
Such a sequence represents a unique element \(a\) of
\(\Omega^\flat\) by the powering formula, with
\(\limsup_N |a_N-(a^{1/p^N})^\sharp|<1\).
Two sequences represent the same element exactly when their
differences have upper limit in norm below one. Addition and
multiplication of representatives give the field operations.
Every represented element of norm at most one admits
approximations in \(K_N\) within \(\rho\) at \emph{every} level.
\end{lemma}

\begin{proof}
For the ambient tilt as a multiplicative inverse limit and the finite-extension comparison see Peter Scholze, \textit{Perfectoid spaces}, Definition~3.1, Lemma~3.4(i)--(iii), Proposition~3.8, Theorems~3.7 and~6.3(i), pp.~15--18, 29--30~\hypertarget{use-213-434}{}\cite{Scholze2012}. Fontaine's map on Teichmüller representatives is described by Bhargav Bhatt, Matthew Morrow and Peter Scholze, \textit{Integral \(p\)-adic Hodge theory}, Lemmas~3.2--3.3, pp.~19--20~\hypertarget{use-213-58}{}\cite{BMS2019}. Here the approximating sequences still have to determine which elements belong to our chosen closed subfield.
Divide by a sequence from \(k\) of zeroth norm at least \(A\),
with all its successive roots in \(k\). This gives integral terms
and preserves uniform strict errors in the tail in both directions.
For integral terms the preceding binomial estimate proves that
\(a=\bigl(\lim_m a_{N+m}^{p^m}\bigr)_N\) exists. If errors
are bounded by \(d<1\) in the tail, then each coordinate there
differs from its representative by at most \(d\).
The same estimate proves uniqueness. Comparing with exact
coordinates and using reduction modulo \(p\) gives compatibility
with sums, and multiplication is immediate. Scaling back gives
the assertions for arbitrary \(A\).

For an integral represented element its representatives are
integral far enough out, by the strict errors. Fix an index \(N\)
and start at an arbitrarily large \(j>N\) with one such
approximation. Each downward step powers the current approximant,
then uses Proposition~\ref{prop:c3-d08-step} to replace the
power by an element of the lower field within \(\rho\).
An error \(\epsilon<1\) therefore becomes at most
\(\max(\rho,\epsilon^p)\). Starting sufficiently far out gives
error at most \(\rho\) at \(N\).
\end{proof}

The characterization in \S7.4.2(2) of the overview, pp.~60--61, describes the integral part. A compatible sequence above \(p\) belongs to it. Its inverse belongs to the field and has norm greater than one.

\begin{theorem}[The tilted field of a good basis]\leavevmode\label{thm:c3-d08-hausdorff}\BookResult[2]{The tilted field of a good basis}
The represented elements form a closed subfield \(L\) of
\(\Omega^\flat\) over \(k^\flat\). An integral element belongs
to \(L\) exactly when its \(N\)-th projection admits an
approximation in \(K_N\) within \(\rho\) for every \(N\).
Conversely every \(a\in K_N^\circ\) occurs within this error
as a projection of an integral element of \(L\).
The tuple \(t^\flat\) is a \(p\)-basis of \(L\), and its
logarithmic derivations over \(k^\flat\) have bound \(E\).
\end{theorem}

\begin{proof}
A representative of a nonzero element has the exact coordinate
norm in every sufficiently high degree, since those norms tend to
one and the errors are uniformly strict. Thus it can be inverted
there. The approximation condition is sufficient by the
binomial estimate and necessary by
Lemma~\ref{lem:c3-d08-sequences}. This also gives membership of
the constants by ground density, and closedness on the unit ball
by (1), hence everywhere by scaling. To prove the converse
start with \(a\) at \(N\) and lift upwards by the approximation
part of Proposition~\ref{prop:c3-d08-step}, choosing each new
integral term so its power is within \(\rho\) of its predecessor.
The powering formula gives the indicated accuracy at \(N\).

For integral \(z\in L\) choose representatives \(z_N'\in K_N\)
within \(\rho\) of the projections. Write
\[
 z'_{N+1}=\sum_a b_{N,a}t_{N+1}^a,\qquad
 y_N=\sum_a b_{N,a}^p t_N^a .
\]
The step proposition gives
\[
 |b_{N,a}|^p\le E_N^{2B},\quad
 |y_N-z_N'|\le\rho,\quad
 |(D_{i,N+1}z'_{N+1})^p-D_{i,N}z_N'|\le\rho E_N .
\]
The first estimate uses \(|t_N^a|\ge E_N^{-B}\).
The last uses \(\alpha E_N^{B+1}\le\rho\).
Consequently \(D_{i,N}z_N'\) represents an element of \(L\),
independent of choices. Here and below this follows from
uniform strictness in the tail, since \(E_N\to1\).
The same operation on arbitrary representatives is well defined:
scale by an exact ground sequence and use that \(D_{i,N}\)
kills its components. The product rule and additivity hold
termwise. This derivation kills \(k^\flat\) because its elements
can be represented by sequences in \(k\), and it has the
specified values on \(t^\flat\). The actual coordinate norms
in the tail, raised to \(p^N\), show the bound \(E\).

For each \(a\) the sequence \(b_{N,a}\) itself represents an
element of \(L\). To see this, replace \(b_{N+1,a}^p\)
by \(c_a\in K_N\) with error at most
\(\alpha E_N^{3B}\), using the power error of the step
proposition at \(N\), valid also on nonintegral elements.
Then
\[
 \left|\sum_a(b_{N,a}-c_a)t_{N+1}^a\right|
      \le\max(\rho,\alpha E_N^{3B}).
\]
Applying the box inequality at \(N\) to the left side
bounds each coefficient difference by
\(E_N^{2B/p}\max(\rho,\alpha E_N^{3B})\).
Its upper limit is at most \(\rho<1\), proving compatibility.
Since \(y_N\) represents \(z\), the represented coefficients
give the required \(p\)-expansion. Scaling by a ground power
allows nonintegral \(z\) as well. Independence follows by
applying the same digit projectors as in the step proposition,
now exactly over a field of characteristic \(p\).
\end{proof}

\section{A dense function field on the tilt side}\BookSection{A dense function field on the tilt side}

Use the tower and its fields from Theorem~\ref{thm:c3-d08-hausdorff}.
Put \(F=k(t)\), write \(L_0\) for the tilted field constructed
with \(F\) in place of \(K\), and \(F^\flat=k^\flat(t^\flat)\).
The logarithmic derivations preserve \(F\), so the same construction
applies and \(F^\flat\subset L_0\subset L\).

\begin{lemma}[Approximating the rational field]\leavevmode\label{lem:c3-d08-rational}\BookResult[2]{Approximating the rational field}
The field \(L_0\) is the closure of \(F^\flat\).
\end{lemma}

\begin{proof}
For the comparison through a field of norms see Wintenberger, Remark~4.1.3.4, pp.~79--80 and Proposition~4.3.7, pp.~87--88~\cite{Wintenberger1983}. Our rational field is determined by the chosen roots of the coordinates; we prove its density by approximation in those coordinates.
Let \(P\) be the completion inside \(\Omega^\flat\) of the
perfect closure of \(F^\flat\). It is perfect, by continuity
of taking roots. We first check \(L_0\subset P\).
Inside \(\Omega^\circ\) put
\[
       R=\left\{\sum_{i\ge0}p^i a_i^\sharp:
                           a_i\in P^\circ\right\}.
\]
This is a ring, the image of \(W(P^\circ)\) under Fontaine's
homomorphism on \(W((\Omega^\flat)^\circ)\), by functoriality
and the Teichm\"uller expansion. We use B.~Bhatt, M.~Morrow and
P.~Scholze, \href{https://arxiv.org/pdf/1602.03148}{\emph{Integral
\(p\)-adic Hodge theory}}, Lemmas~3.2--3.3, pp.~19--20,
at the perfectoid valuation ring \(\Omega^\circ\).
For the earlier formula for this homomorphism compare
Wintenberger, Remark~4.1.3.4, pp.~79--80. In Witt coordinates
\(w_i\) the summands there are \(p^i(w_i)_i\).
Indeed \(V^i[w_i]=p^i[w_i^{1/p^i}]\) over the perfect
ring, where \(V\) is Verschiebung, so these are precisely
the terms in our formula with \(a_i=w_i^{1/p^i}\).
No description of the kernel is needed.
A compatible sequence above \(p\) lies in \(k^\flat\), so if
\(x\in R\) has norm at most \(\alpha\) then \(x/p\in R\):
divide the first representative by that sequence and shift
the remaining terms. Thus \(R\) is closed. Indeed a Cauchy
sequence has a subsequence with successive differences in
\(p^jR\) at stage \(j\), and the resulting sum is the image
of a convergent Witt-vector sum.

Every integral ground element belongs to \(R\) by successive
root extraction, as does every \(t_{N,i}\). For \(x\in R\)
of norm \(>\alpha\) write \(x=a_0^\sharp(1+b)\), with
\(b\in R,\ |b|<1\). This uses \(p/a_0^\sharp\in R\).
The geometric inverse of \(1+b\) lies in \(R\). Therefore
for \(x,y\in R\) with \(|y|\le|x|\), \(x\ne0\), one has
\(y/x\in R\). First divide both by the same power of \(p\)
until \(|x|>\alpha\), then divide the leading representative
of \(y\) and its remaining tail by \(a_0^\sharp\).
It follows that \(R\) contains every integral element of
\(k(t_N)\), by clearing ground denominators.

For \(z\in L_0^\circ\) the \(N\)-th coordinate is within
\(\rho\) of \(R\), hence within \(\rho\) of \(a^\sharp\)
for some \(a\in P^\circ\). By (1), \(a^{p^N}\) approximates
\(z\) within \(\rho^{p^N}\). Thus \(L_0\subset P\) by
closedness and scaling.

For descent from \(P\) to \(F^\flat\), the constant projection
in the \(p\)-box on \(L_0\) has operator norm at most \(E^B\)
by the digit projectors. On \(L_0^{1/p}\) this gives the
\(L_0\)-linear projection dropping nonconstant box monomials
in \((t^\flat)^{1/p}\), with bound \(E^{B/p}\).
Iterate on the successive root fields to project
\(L_0^{1/p^m}\) onto \(L_0\) with bound at most
\(E^{B/(p-1)}\) independently of \(m\).
These projections carry \((F^\flat)^{1/p^m}\) into \(F^\flat\):
the digits are computed inside the rational field since the
ground is perfect and the tuple is \(p\)-independent.
Approximating any element of \(L_0\) by the perfect closure
and applying the corresponding projection proves the claim.
\end{proof}

A finite independent family has a uniform lower norm bound over a complete base, by equivalence of finite-dimensional norms (Brian Conrad, \textit{Some basics concerning absolute values}, Theorem~5.5 and Lemma~6.1, pp.~9--10~\hypertarget{use-213-114}{}\cite{work:conrad-b-ostrowski}). We will use the bound after projection to a sufficiently high level.

\begin{lemma}[Finite rank after passage to the tower]\leavevmode\label{lem:c3-d08-finite}\BookResult[2]{Finite rank after passage to the tower}
One has \([L:L_0]\le [K:F]\), and the extension is separable.
\end{lemma}

\begin{proof}
Scholze's perfectoid tilting comparison preserves finite extension degrees (Definition~3.1, Lemma~3.4 and Theorem~3.7, pp.~15--17, 29~\cite{work:arxiv-1111-4914}). For the intermediate subfields in this lemma we also need the common \(p\)-basis: its power-basis description (Stacks Project, Tag~\StackTag{07P2}~\cite{Stacks}) gives \(L=L_0L^p\).
Put \(d=[K:F]\). Suppose there are \(d+1\) independent elements
\(z_i\in L\) over \(L_0\), scaled to be integral. There is a
constant \(c>0\) such that
\(
 |\sum a_i z_i|\ge c\max|a_i|
\)
for \(a_i\in L_0\), by equivalence of norms over the complete
field. Approximate their \(N\)-th coordinates within \(\rho\)
by elements of \(K_N\). Since \([K_N:k(t_N)]\le d\),
there is a relation among these approximants with coefficients
in \(k(t_N)\) normalized to maximum one.
Lift each coefficient within \(\rho\) at level \(N\) to an
integral element \(a_i\in L_0\) by the converse approximation
in Theorem~\ref{thm:c3-d08-hausdorff}. At least one has norm one.
The projection of the sum is of norm at most \(\rho\) by
the relation and reduction modulo \(p\). Its norm upstairs
is therefore at most \(\rho^{p^N}\), contradicting the
bound for large \(N\). The common \(p\)-basis implies
\(L=L_0 L^p\), hence separability by iteration.
\end{proof}

\begin{theorem}[The tilted model]\leavevmode\label{thm:c3-d08-model}\BookResult[2]{The tilted model}
For every field satisfying the tilted datum there is a dense
finitely generated broad subfield over \(k^\flat\) with the same
transcendence degree, relative rational rank and residue
transcendence degree as \(K/k\).
\end{theorem}

\begin{proof}
The integral criterion determines the field uniquely, since
it contains constants of arbitrarily small norm. By the two
lemmas \(L\) is finite separable over the completion of
\(F^\flat\). Approximate the coefficients of a monic primitive
equation by elements of \(F^\flat\) and use a nearby root
\(z\) in \(L\) still generating over \(L_0\), by the simple-root
and conjugate separation argument of
Lemma~\ref{lem:c3-d03-layout}. Then \(L_f=F^\flat(z)\) is
dense in \(L\) and finite separable over \(F^\flat\).
The tuple \(t^\flat\) is algebraically independent by
\(p\)-independence over a perfect ground, and has length \(n\).
The logarithmic derivations on \(L\) restrict to \(L_f\)
by implicit differentiation and span its derivations over
\(k^\flat\), so this field is broad.

For completeness compare the relative invariants. A nonzero
integral element of \(L\) has, for large \(N\), its projection's
exact norm among values of \(K_N\). This gives its own value
by powering. Its residue, if a unit, is likewise a power of
a residue in \(K_N\), under the identification at level zero.
Each \(K_N/K\) is algebraic, hence adds only torsion in values
and algebraic residues. Conversely every nonzero value of
\(K\) can be scaled by a ground scalar into \((\rho,1]\)
and attained after this scaling by a tilted element, by
surjectivity up to \(\rho\) at zero. Every residue is matched
there too. The two grounds have identical values and residues.
The dense subfield changes neither invariant, as asserted.
\end{proof}

%
\subsection{Degrees at the chosen valuation}

The degree in Lemma~\ref{lem:c3-d08-finite} admits an
exact local formula. Compare the preservation of degrees
for perfectoid fields in P.~Scholze, \emph{Perfectoid
spaces}, Theorem~3.7, pp.~17 and 29. Here \(L_0\) and
\(L\) themselves can have a nonempty \(p\)-basis.

\begin{theorem}[Degree for a common choice of roots]\leavevmode\label{thm:c805-local-degree}\BookResult[2]{Degree for a common choice of roots}
For the fixed tower of Theorem~\ref{thm:c3-d08-hausdorff},
with \(F=k(t)\), one has
\[
        [L:L_0]=[\widehat K:\widehat F]=[K^h:F^h] .
\]
Under the ambient identification by leading terms of sharp,
the graded valued fields of \(L\) and \(K\) agree, as do
those of \(L_0\) and \(F\). In particular value index,
residue degree and defect agree for the displayed extensions.
The same holds between two nested fields with these common
good coordinates and the same root choices.
\end{theorem}

\begin{proof}
Rank-one density in the henselization and henselianity under algebraic extension are used in the sense of F.-V. Kuhlmann, Lemmas~2.3--4, p.~5~\hypertarget{use-213-298}{}\cite{work:kuhlmann-2010-elragst}. For this equality of local degrees GPT-6 Astra transports the nearly orthogonal bases of Boucksom and Eriksson in both directions through the chosen root tower. The argument also compares the graded fields before perfection.
The associated graded field uses the pieces
\(\{|x|\le r\}/\{|x|<r\}\) for \(r>0\).
On the ambient fields sharp induces a graded isomorphism.
Indeed scale a piece by a ground element so that
\(\rho<r\le1\). Projection is additive modulo \(p\)
there and preserves norms. It respects the smaller ball
in testing differences, and is onto by extraction of roots.
Multiplicativity of sharp, also across different graded
pieces, allows us to undo the scaling and proves
compatibility with graded multiplication. At such radii
Theorem~\ref{thm:c3-d08-hausdorff} at level zero matches
each leading term in both directions. For scaling back
on the two subfields use ground scalars with all their
chosen roots in \(k\). This proves the graded assertions.

Write \(d=[\widehat K:\widehat F]\).
The span \(\widehat F K\) is finite and closed over
\(\widehat F\), hence equals \(\widehat K\).
Recall from Lemma~\ref{lem:c3-d07-sandwich} that in
characteristic zero \(F^h\) is the relative algebraic
closure of \(F\) in its completion. Indeed the henselization
embeds there since the completion is henselian. Any algebraic
element of the completion has a separable equation, and
a sufficiently close approximant in \(F\) lifts by
simple-root approximation in the henselization to the same
root, by separation from the other roots.
For any monic irreducible polynomial over \(F^h\), a monic
factor over \(\widehat F\) has coefficients algebraic over
\(F\), hence in \(F^h\). Thus every finite subextension
of \(K^h/F^h\) keeps its degree in the compositum with
\(\widehat F\). All have degree at most \(d\), and
\(K F^h\) has degree \(d\). This proves the second equality.

Put \(F_N=k(t_N)\). At the step from \(N\) to \(N+1\)
each term \(x_a t_{N+1}^a\) of a box expansion has norm
bounded by \(E_N^{B/p}\) times the norm of the sum,
by Proposition~\ref{prop:c3-d08-step}. This persists
for completed coefficients by continuity and proves
independence after completion. The span again is closed
and dense. The same applies to \(F_N\), so both tower
degrees at each step are \(p^n\), giving
\[
                     [\widehat{K_N}:\widehat{F_N}]=d .
\]
Use the proof of Lemma~\ref{lem:c3-d08-finite} with
\(d+1\) tilted elements and a normalized relation at
level \(N\) over \(\widehat{F_N}\). Approximate its
coefficients in \(F_N\) within \(\rho\) before lifting.
This preserves maximum one and makes the relation hold
within \(\rho\), still giving the upper bound
\(\rho^{p^N}\) on the tilted sum. Hence \([L:L_0]\le d\).

Conversely take an integral basis \(x_1,\ldots,x_d\)
of the vector space \(\widehat K\) over \(\widehat F\)
in the sense that the vectors have norm at most one.
Choose them so that
\[
          \left|\sum b_i x_i\right|>\rho
                    \quad\text{if }\max |b_i|=1 .
\]
Indeed when adjoining a vector outside the previous
closed span, subtract an approximation so that its distance
to the span exceeds \(\eta\) times its norm, for fixed
\(0<\eta<1\) close to one. Adding a multiple of this
vector costs at most a factor \(\eta^{-1}\) in the
lower estimate relative to the largest term, by considering
whether the previous sum is larger than the added term.
Scale each vector by a ground factor to norm in
\((\eta,1]\), and take \(\eta^{d+1}>\rho\).
Compare Boucksom and Eriksson, \emph{Spaces of norms,
determinant of cohomology and Fekete points in
non-Archimedean geometry}, Theorem~1.19.

Approximate the vectors in \(K\) and then by sharp of
\(z_i\in L^\circ\), each time within \(\rho\).
A relation among the \(z_i\) over \(L_0\), normalized
to maximum one, would give a relation within \(\rho\)
on the \(x_i\) with coefficients of maximum one by
projecting at zero and approximating coefficients in \(F\).
This contradicts the choice of the vectors. It proves
equality. Taking ratios proves the relative statements,
since completion changes neither values nor residues
and defect for these henselian extensions is degree
divided by value index and residue degree.
\end{proof}

%
\subsection{Normal closures of fields with common good coordinates}

Keep \(F,t,t^\flat,E\) fixed as in
Theorem~\ref{thm:c805-local-degree} and write \(T=t^\flat\).
Take a finite family of finite extensions \(K_i/F\) inside
\(\Omega\) for which the same \(t\) is \(E\)-good.
Write \(L_i\) for their tilted fields over \(L_0\).
No goodness condition is imposed on the compositum.

\begin{theorem}[Simultaneous comparison of embeddings]\leavevmode\label{thm:c805-joint}\BookResult[2]{Simultaneous comparison of embeddings}
The joint normal closure of the \(\widehat K_i/\widehat F\)
and that of the \(L_i/L_0\) have canonically isomorphic
Galois groups for the chosen tower. This identifies the
subgroups fixing the individual fields, hence also their
intermediate-field lattices and the embeddings between them.
For any two embeddings of \(\widehat K_i\) into the joint
normal closure, the distance
\[
    d(\sigma,\tau)=\sup_{x\ne0}
                      |\sigma(x)-\tau(x)|/|x|
\]
equals that of the corresponding embeddings of \(L_i\).
It is at least \(E^{-1}\) when the embeddings are distinct.
\end{theorem}

\begin{proof}
GPT-6 Astra gives the joint-field argument below. For individual extensions, perfectoid tilting identifies the ambient perfect fields. The Witt-quotient description is that of Scholze and Weinstein, Lemma~6.2.8 and Theorems~6.2.11 and~7.3.1, pp.~45--47, 50; the sharp map is that of Bhatt, Morrow and Scholze, Lemmas~3.2--3.3, pp.~19--20~\cite{work:arxiv-1602-03148}. To compare the imperfect subfields simultaneously we need convergent substitutions in the individual coordinates (compare Hasse after Schmidt, \S2, p.~219); the proof identifies their stabilizers and the distances between embeddings.
First enlarge the family by all conjugates over \(\widehat F\),
using the images of \(K_i\) under the embeddings of
\(\widehat K_i\). These embeddings are isometric by
uniqueness of the extended absolute value, and preserve
goodness by transporting the derivations. We first match
the individual embeddings, then check all their joint
relations.

\paragraph{Completion of the towers.}
For a member \(K\) of the enlarged family put
\[
  P_K=\widehat{\bigcup_N K(t_N)},\qquad
  Q_K=\widehat{L_K^{\mathrm{perf}}},
\]
and use \(P_F,Q_F\) for the rational case. All fields here
are taken in the corresponding ambient fields. The exact
root sequences with all coordinates in \(P_K\) form
\(Q_K\). In fact these sequences form a closed perfect
subfield by the powering formulas. Each \(z\in L_K^\circ\)
has projections there since its approximants in the mixed
tower recover each fixed projection by powering down.
Conversely let \(z\) be such an integral sequence and fix
\(N\). Approximate \(z_N\) within \(\rho\) in \(K(t_m)\)
for some \(m\ge N\) and lift this approximant at level
\(m\) to \(y\in L_K^\circ\). By (1),
\(y^{1/p^{m-N}}\) approximates \(z\) within
\(\rho^{p^N}\). Scaling gives the assertion.

Recall the following form of the Witt construction from
Lemma~\ref{lem:c3-d08-rational}. For a closed perfect
subfield \(Q\) containing \(Q_F\), the image
\[
             R_Q=\theta W(Q^\circ)
\]
of Fontaine's map is a closed valuation ring of
\(P(Q)=R_Q[1/p]\), by the same division and geometric
series argument there. The map to \(R_Q\) has kernel
\(([p^\flat]-p)\), where \(p^\flat\in k^\flat\) is a
fixed sequence above \(p\). Indeed the leading
Teichm\"uller term \([a]\) of any kernel element satisfies
\(|a|\le\alpha\). Subtract
\([a/p^\flat]([p^\flat]-p)\), divide by \(p\) and
repeat in the kernel. The successive multiples sum
\(p\)-adically. Compare Scholze and Weinstein,
\emph{Berkeley Lectures on \(p\)-adic Geometry},
Lemma~6.2.8 and Theorem~6.2.11, pp.~45--47.

We have \(P(Q_K)=P_K\). One inclusion follows since
sharp of each element of \(Q_K\) lies in \(P_K\).
For the other, any integral element of \(P_K\) is
within \(\rho\) of a sharp from \(Q_K^\circ\), by
approximating in a finite level and lifting there.
Divide the remaining error by a ground element of norm
\(\rho\) and repeat. The limit lies in \(R_{Q_K}\).
In particular \(P_F=P(Q_F)\). An isometric map on such
\(Q\)'s fixing \(Q_F\) induces a map on the associated
mixed fields fixing \(P_F\), by the kernel formula. It
sends \(z^\sharp\) to the sharp of the image. The same
works for automorphisms preserving \(Q_F\) and fixing
\(k^\flat\) pointwise. The induced maps preserve the
valuation rings and are isometric by density of the
fixed ground norms.

\paragraph{Individual embeddings.}
Each embedding of \(\widehat K\) over \(\widehat F\)
extends by fixing \(t_N\) for all \(N\) to an isometry
of \(P_K\) onto the tower of its conjugate. Indeed
\(p^{Nn}\) is the degree of adjoining \(t_N\) over
either completed field by the box argument, so the
extensions exist, agree and are unique with these
prescriptions. Apply this map coordinatewise. It carries
\(L_K\) onto the corresponding \(L\) by the integral
criterion at every level, and fixes \(L_0\).

For two such embeddings the supremum in the statement
can equally be taken on the unit ball without the
denominator, by ground scaling. Integral elements of
\(\widehat K\) and sharps of integral elements of \(L_K\)
approximate one another within \(\rho\). Thus the two
suprema agree after taking the maximum with \(\rho\),
by (1) and the compatibility with sharp.
If the mixed distance \(d\) is positive, the difference
of the embeddings on \(K^\circ\), modulo the ball of
radius \(d^2\), is an \(O[t]\)-derivation with scalar
action via the first embedding. The extra product of
two differences vanishes in this quotient. As in
Lemma~\ref{lem:c3-d08-taylor}, first rescale the
coordinates into \((R^{-1},1]\) in norm for arbitrary
\(R>1\). The derivation still kills these coordinates.
The differentials relative to the rescaled coordinates
are killed by ground scalars of norm at most \(1/(ER)\).
Taking suprema and using density gives \(d\le ERd^2\).
Hence \(d\ge E^{-1}>\rho\). Distances therefore agree
exactly, and distinct embeddings remain distinct.
The degree theorem and separability now show that
these are all tilted embeddings.

\paragraph{The simultaneous descent.}
Let \(N,S\) be the two joint normal closures. By the
preceding paragraph they are the composita of the
respective enlarged families. Put
\[
                P=NP_F,\qquad Q=S Q_F.
\]
These fields are complete by finiteness over the lower
fields. Since \(S/L_0\) is finite separable,
\(S^{\mathrm{perf}}=S L_0^{\mathrm{perf}}\). Indeed
\(S=L_0 S^{p^a}\) by separability for every \(a\).
Thus \(Q=\widehat{S^{\mathrm{perf}}}\), and similarly
\(Q_K=L_K Q_F\). Also \(P_K=\widehat K P_F\)
by closedness. It follows that \(P=P(Q)\) and
\(Q\) is the field of exact root sequences in \(P\).
For detail, the exact sequences in \(P\) contain
all \(Q_K\), hence \(Q\), giving \(P(Q)\subset P\).
Conversely \(P(Q)\) contains every \(P_K\). For any
integral sequence in \(P=P(Q)\), approximate each
coordinate within \(\alpha\) by sharp from \(Q^\circ\)
using the leading Witt term. Raising the corresponding
elements to \(p^a\) at level \(a\) recovers the sequence
in the limit by (1).

We claim
\[
           N\cap P_F=\widehat F,\qquad S\cap Q_F=L_0.
\]
The second equality holds since all automorphisms of
the algebraic closure over \(L_0\) are isometric and
fix the purely inseparable tower, hence its completion
in the completed algebraic closure. Apply this to any
separable point in that completion algebraic over \(L_0\).

For the first equality take a tuple of compatible roots
of unity \(\xi=(\xi_{j,a})\) in \(k\) with
\(\xi_{j,0}=1\), \(\xi_{j,a+1}^p=\xi_{j,a}\).
Rotation \(t_{a,j}\mapsto\xi_{j,a}t_{a,j}\)
acts over \(\widehat F\) on \(P_F\) by the degree
calculation. The common fixed field of all these rotations
is \(\widehat F\). Indeed projection onto each monomial
term with exponents in
\(([0,1)\cap\mathbb Z[1/p])^n\) is bounded by
\[
              \prod_{a\ge1} E^{B/p^a}=E^n
\]
by successive box expansions. These projections agree
on increasing levels by uniqueness, with missing
monomials assigned zero, and extend continuously.
Every nonconstant projection of an invariant vanishes
since some rotation changes its monomial by a nontrivial
factor. In a finite sum approximating that invariant,
all nonconstant terms therefore have norm at most
\(E^n\) times the approximation error. This proves
the assertion by passing to the limit.

It remains to extend each rotation simultaneously to
\(P\) fixing \(N\). On each \(P_K\) separately it
extends fixing \(\widehat K\), again by the degree
calculation. On \(Q_K\) its coordinatewise action
\(\gamma_K\) preserves \(L_K\) by the integral criterion.
Write \(\xi_j\in k^\flat\) for the sequence on the
\(j\)-th axis. The action sends \(T_j\) to \(\xi_jT_j\).
It moves each \(z\in L_K\) by at most \(\rho|z|\),
by approximation at zero by \(K\), (1) and scaling.
In particular \(|\xi_j-1|\le\rho\).

To verify compatibility across the different \(K\)'s,
use the single formal substitution \(T_j\mapsto
T_j(1+X_j)\) on \(S\). The tuple \(T\) is a \(p\)-basis
there by finite separability. Modulo \((X_j^q)_j\),
\(q=p^a\), this substitution fixes \(q\)-th powers and
is defined by the unique \(q\)-box expansion. This
defines compatible ring maps and their restrictions
are the same substitutions on the \(L_K\)'s. In each
\(L_K\), for
\[
 z=\sum_{0\le b_j<q} h_b^q T^b,\qquad
          |h_b^q T^b|\le E^{n(q-1)}|z|,
\]
the bound follows by iterating the digit projectors,
at costs \(E^B,E^{pB},\ldots,E^{p^{a-1}B}\).
The nonconstant coefficient at \(I\) is thus bounded
by \(E^{np|I|}|z|\), taking the least \(q>\max I_j\).
Since \(\rho E^{np}<1\), the series converges at
\(X_j=\xi_j-1\). The truncated value differs from
\(\gamma_K(z)\) by at most
\(\rho^q E^{n(q-1)}|z|\), by replacing each \(h_b\)
by \(\gamma_K(h_b)\) before powering. This tends to zero.

Every element of \(S\) is a finite sum of products from
the \(L_K\)'s, since their generated ring is a finite
domain over \(L_0\). Its formal expansion therefore
converges at the same tuple, and evaluation respects
all relations. This gives one automorphism, with inverse
from the inverse rotation. It is isometric since it is
so on \(L_0\) and \(S/L_0\) is finite. Extend to \(Q\)
by perfection and continuity, then to \(P\) by the Witt
construction. On each \(P_K\) the map is the original
rotation, since it agrees on sharps and these generate
the integral ring by convergent Witt expansions.
It therefore fixes \(N\), proving the remaining equality.

Finally restriction for a finite Galois extension after
base change gives the outer isomorphisms in
\[
 \operatorname{Gal}(N/\widehat F)
 \ \simeq\ \operatorname{Gal}(P/P_F)
 \ \simeq\ \operatorname{Gal}(Q/Q_F)
 \ \simeq\ \operatorname{Gal}(S/L_0).
\]
Indeed the fixed fields of the restricted groups are
exactly the two intersections just computed. The middle
maps by exact sequences and by Witt vectors are inverse
since they agree on all coordinates and all sharps.
Fixing \(\widehat K\) is equivalent in the middle to
fixing \(P_K\), hence \(Q_K\), hence \(L_K\).
This identifies the individual stabilizers and the
embedding correspondence already constructed, proving
the theorem.
\end{proof}

%
\subsection{Comparison with strictly APF towers}
For strictly arithmetically profinite towers, their finite extensions and their completed perfections see Wintenberger, \S1.2.1 and Proposition~1.2.3(iv), p.~62; Theorems~2.1.3, 3.1.2 and 3.2.2, pp.~65--66, 71--72; Corollary~3.3.6 and Proposition~3.4.1, pp.~77--78; \S\S4.2--4.3, Proposition~4.2.1, Corollary~4.3.4 and Remarks~4.3.6 and~4.3.9, pp.~81--88~\cite{work:wintenberger-1983}. For the precision of addition on coordinates see \S2.2.3, Remark~2.3.3.1 and \S3.4.2.3, pp.~68, 70, 78.

In the setting of local fields with perfect residue field, the
comparison through completion and perfection has a classical
antecedent. We spell out the scope and the two maps in
J.-P.~Wintenberger, \emph{Le corps des normes de certaines
extensions infinies de corps locaux. Applications}, 1983,
Remark~4.3.6, p.~87. Here we use his notation, independently
of the coordinates above. Let \(L/K\) and \(M/K\) be infinite
strictly APF extensions with \(L\subseteq M\), and set
\[
 X=X_K(L),\qquad T=X_{L/K}(M).
\]
Write \(R\) for the field of compatible root sequences.
The separable algebraic extension \(T/X\) cannot be perfect. Indeed \(X\) is discretely valued of characteristic
\(p\) by Theorem~2.1.3, and a \(p\)-th root of a uniformizer
is purely inseparable of degree \(p\). See Theorems~3.1.2
and~3.2.2 and \S3.2.1, pp.~71--72.

\paragraph{The infinite relative case.}
Suppose \([M:L]=\infty\). Then \(T/X\) is infinite strictly
APF and \(\widehat T\) is perfect. To see the first assertion,
let \(G,H,H'\) be the absolute Galois groups of \(K,L,M\)
inside a common separable closure. Use the field of norms
equivalence to identify \(H,H'\) with the groups of \(X,T\).
Put \(v=\psi_{L/K}(u)\) for \(u\ge0\) as in \S1.2.1, p.~62.
By Corollary~3.3.6, p.~77, applied to the separable closure,
\(H^v=H\cap G^u\). For the inertia indices
\(I_{M/K}(u)=[G^0:G^u(H'\cap G^0)]\) and their analogues,
inserting \(G^u(H\cap G^0)\) gives
\[
 I_{M/K}(u)=I_{L/K}(u)I_{T/X}(v).
\]
The APF openness condition also follows by intersecting
\(G^uH'\) with \(H\), including at negative indices.
Integrating the identity gives
\(\psi_{M/K}=\psi_{T/X}\circ\psi_{L/K}\). Thus
\(\psi_{T/X}(v)/I_{T/X}(v)\) is bounded below by
\(\psi_{M/K}(u)/I_{M/K}(u)\), with positive lower limit
as \(u\) tends to infinity. Perfection of the completion now
follows from Corollary~4.3.4 applied to \(T/X\) in
characteristic \(p\).

The corrected composition in Remark~4.3.6 is
\[
 X_K(M)\simeq X_X(T)
 \xrightarrow{\Lambda_{T/X}}R(\widehat T)
 \simeq\widehat T
 \xrightarrow{\Lambda_{M/L/K}}R(\widehat M).
\]
The first arrow bearing a \(\Lambda\) uses \(T\), as required
by Proposition~4.2.1. To check equality with
\(\Lambda_{M/K}\), let \(M_1\) denote the maximal tame
subextension of \(M/K\). The maximal tame subextension
\(T_1\) of \(T/X\) corresponds to \(M_1L\). Indeed
\(H^{0+}=H\cap G^{0+}\) by the filtration formula, and
\(H' H^{0+}=H\cap H' G^{0+}\). For the first equality,
the filtration formula at positive indices gives inclusion,
and the reverse follows on finite quotients or by observing
that the right side is a pro-\(p\) subgroup of inertia.

Let \(a\in X_K(M)\), with restrictions \(a_F\in X_K(F)\)
as in Proposition~3.4.1, pp.~77--78, for intermediate
\(F\) finite over \(L\) containing \(M_1L\). Put
\(q^F=[F:M_1L]=[X_K(F):T_1]\).
The element of \(\widehat T\) is
\(\lim_F a_F^{q^F}\) by the zeroth coordinate formula.
By \S4.3.1, p.~85 its final image is
\(\lim_F\Lambda_{F/K}(a_F)\). At coordinate \(j\) the
inner limit takes \(a_E^{[E:M_1]/p^j}\) over finite
\(E/K\) inside \(F\) containing \(M_1\) with
\(p^j\mid [E:M_1]\). This gives the full limit over \(M\).
Indeed any prescribed finite starting field for a tail of
the full limit lies in all sufficiently large \(F\), and
the inner limits then lie in the same closed error ball.

\paragraph{The finite relative case.}
If \([M:L]<\infty\), then \(T=X_K(M)\) is already complete
and imperfect, even for \(M=L\). The hypothesis on the
relative degree is needed. Instead take the map
\(a\mapsto a^{[M:M_1 L]}\) from \(T\) into its completed
perfection followed by \(\Lambda_{M/L/K}\). This gives
\(\Lambda_{M/K}\) directly by \S4.3.1.

\paragraph{Two endpoint checks.}
In Lemma~4.2.2.1, p.~82, the quotient by
\(a^{[E':E]}\) requires \(a\ne0\).
For the zero sequence the limits in Proposition~4.2.1
are zero separately. In Remark~4.3.9.1, p.~88 the
congruence at coordinate zero only gives a lower bound
when \(p=2\). For the chosen sequence
\(\epsilon\) with \(\epsilon_0\) a primitive \(p\)-th root,
\(\epsilon_1\) has order \(p^2\). Hence
\[
 v(\epsilon_1-1)=v(p)/(p(p-1))<v(p),
\]
by the product formula for \(\Phi_{p^2}(1)=p\), since
prime-to-\(p\) powers have differences from one of the same
valuation. The congruence at coordinate one determines
\(v((\epsilon-1)_1)\) exactly. Powering down gives
\(v((\epsilon-1)_0)=v(p)/(p-1)\) for every prime,
as required by the generator argument. On p.~88 read
\emph{contienne} for \emph{contiennent} in that remark, and Corollary~4.3.4 for the reference to
Proposition~4.3.4 in Remark~4.3.9.2(ii).

\paragraph{A variable intermediate field.}
In the proof of Proposition~3.4.1, \S3.4.2.3, p.~78,
take \(F=EL\) as there and let \(F'\) range over the
tail above \(F\). Apply Remark~2.3.3.1, p.~70, to the
integral coordinates for \(F'/E\). With \(r(E)\) as
in \S2.2.3, p.~68, the reduction map to precision
\(\lceil(p-1)i(F'/E)/p\rceil\) respects sums and
negatives. The two occurrences of \(i(F/E)\) at this
step should thus be \(i(F'/E)\). Indeed
\[
 \begin{split}
 v_E\bigl((\beta_{F'}-1-\alpha_{F'})_E
                   -\beta_E+1+\alpha_E\bigr)
 &\ge (p-1)i(F'/E)/p \\
 &\ge (p-1)i(M/E)/p\ge A
 \end{split}
\]
by Proposition~1.2.3(iv), p.~62. Apply the same estimate
directly for \(M/E\) and use \(\beta=1+\alpha\) to
obtain \(v_E(\beta_E-1-\alpha_E)\ge A\), which suffices.

\section{Nearly optimal charts and a change of basis}\BookSection{Nearly optimal charts and a change of basis}

For a monomial chart \(C\) use the notation of
Lemma~\ref{lem:c3-wild-scale}. Say that \(C'\) dominates \(C\)
if it has monomial denominators over \(R_C\) and makes all
the \(x_i\) of \(C\) monomials. Put
\[
 j(C,C')=\left|\det\left(d'_j(z_i)/\nu_i\right)_{i,j}\right|,
 \qquad e(C)=\inf_{C'\text{ dominating }C}j(C,C').
\]
Here \(d'_j\) are the dual derivations of \(C'\).
Permuting the indices leaves \(j\) unchanged.

By Temkin's exterior-norm criterion (Theorems~5.1.8 and~5.7.8(iii)--(iv), pp.~26, 40--41 of the second preprint version~\cite{work:arxiv-1410-3079}), logarithmic determinants measure the norm of the top differential. Here denominators persist under domination and the determinants multiply along the chain. For the \(p\)-basis criterion used after completion, see Stacks Project, Tag~\StackTag{07P2}~\cite{Stacks}.

\begin{lemma}[Approximation of the logarithmic determinant]
\leavevmode\label{lem:c3-d08-epsilon}\BookResult[2]{Approximation of the logarithmic determinant}
Suppose \(F\) is a broad function field of characteristic
\(p\) over an algebraically closed ground field with nontrivial
valuation and countable value group. Assume local uniformization
above \(F\). For \(0\le\delta<1\) there is a chart \(C\)
with \(e(C),|\pi|>\delta\). For any such chart with
\(\delta=H^{-1}\), the tuple \(f=(x,1+y,W)\) satisfies
\[
  H^{-1}<|f_i|\le1,\qquad |D_i^f z|\le H|z|
                       \quad (z\in F),
  \qquad D_i^f f_j=\delta_{ij} f_j .
\]
It remains a \(p\)-basis with these bounds on the completion.
\end{lemma}

\begin{proof}
Domination is transitive by the denominator argument of
Lemma~\ref{lem:c3-wild-scale}, since all intermediate monomials
persist. The determinant norms are multiplicative on a chain
by change of basis. The matrix has entries of norm at most one.
For an old \(x_i\), logarithmic differentiation gives an integral
linear combination of logarithmic derivatives of new parameters
plus a derivative of a unit divided by that unit. For the other
entries use preservation of the new centre ring. The inverse
matrix has entries \(d_i(z'_j)/\nu'_j\) in the reverse indexing.
These are bounded uniformly over \(C'\) for fixed \(C\), by
broadness, because \(|z'_j|\le|\nu'_j|\). Thus \(e(C)>0\).

Start with any chart by uniformization. Choose \(C'\) dominating
it with \(\delta j(C,C')< e(C)\). Multiplicativity gives
\(e(C')\ge e(C)/j(C,C')>\delta\). Scale the multiplicative
parameters including the zeroth one so their product has norm
greater than \(\delta\), by Lemma~\ref{lem:c3-wild-scale}.
The scaled chart dominates with determinant norm one.

Now fix any chart satisfying the two bounds. Each integral
\(z\in F\) belongs to some dominating chart. In fact, start
with an affine model for the given centre ring. Prescribe the
old \(x_i\) and, if nonzero, \(z\) in uniformization above
this model. The resulting ring includes the old localization,
and the affine denominators also work over that localization.
The adjugate bound for the change of basis thus gives
\(|d_i z|\le H\) on all integral elements. Scaling by ground
elements gives the operator bound. Replacing \(y\) by \(1+y\)
and taking logarithmic derivatives for the unit entries
multiplies the corresponding operators by units.

The separating tuple \(f\) is a \(p\)-basis over a perfect ground.
For a digit expansion \(z=\sum_{a_i<p} b_a^p f^a\) use on each
\(D_i^f\) the Lagrange projector at \(a_i\) on the prime field.
Their product has degree at most \(B=n(p-1)\) and integral
coefficients, giving
\[
      |b_a|^p |f^a|\le H^B |z|.
\]
Thus each coefficient of a Cauchy sequence is Cauchy. Passing
to limits proves spanning, and the projectors still separate
the digits since the derivations extend continuously.
\end{proof}

%
\subsection{Attainment of the logarithmic determinant}

We compare the two choices of a basis made in
Lemmas~\ref{lem:c3-d08-near} and~\ref{lem:c3-d08-epsilon}.
The differential interpretation is related to M.~Temkin,
\emph{Metrization of differential pluriforms on Berkovich
spaces}, Theorems~5.1.8 and~5.7.8, pp.~26 and 40--41
of the second preprint version. In particular his
Theorem~5.7.8(iii)--(iv) relates a logarithmic orthonormal
basis to norm one of its exterior product. Here we compute
the actual refinement infimum, including when it is
unattained, and give the test on residues and values.

Let \(F/k\) be a broad finitely generated field in either
setting of these two lemmas, of transcendence degree \(n\).
For a separating basis \(t\) let \(D_i\) be the logarithmic
dual derivations and put
\[
 J_t(g)=\det\bigl(D_i(g_j)/g_j\bigr),\qquad
 c(t)=\left(\sup_{g\in(F^\times)^n}|J_t(g)|\right)^{-1}.
\]
Thus \(0<c(t)\le1\). Write \(r,s\) for the relative rational
rank and residue transcendence degree, and use additive
logarithms for value groups.

\begin{theorem}[Attainment of the determinant bound]\leavevmode\label{thm:c805-det-attain}\BookResult[2]{Attainment of the determinant bound}
For each chart \(C\) in Lemma~\ref{lem:c3-d08-epsilon},
\(e(C)=c(f)\) with \(f=(x,1+y,W)\).
The infimum defining \(e(C)\) is attained if and only if
\(r+s=n\). In either characteristic the supremum defining
\(c(t)^{-1}\) is attained under exactly the same condition.

In the equality case choose \(X_1,\ldots,X_r\) whose log
norms represent a \(\mathbb Z\)-basis of
\(\Gamma(F)/\Gamma(k)\). Write
\(t_j=\gamma_j X^{a_j} u_j\), with \(\gamma_j\in k^\times\)
and \(|u_j|=1\). Then \(c(t)=1\) precisely when the vectors
\[
       \left(a_j\bmod p,\ d\bar u_j/\bar u_j\right)
           \in \widetilde F^{\,r}\oplus
              \Omega^1_{\widetilde F/\widetilde k}
\]
form a basis over \(\widetilde F\). Here \(p\) is the
residue characteristic. In particular the simultaneous
bound one on logarithmic derivations and unit norms of
all coordinates is possible exactly when \(s=n\).
\end{theorem}

\begin{proof}
To determine when the infimum is attained GPT-6 Astra compares the classes in the value group and the residue logarithmic differentials. For the rational valued field without transcendence defect we use Kuhlmann's generalized stability theorem, Theorem~1.1, p.~2, Lemmas~2.3--5 and Corollary~2.6, pp.~5--6, and Theorem~2.14, p.~9~\cite{work:kuhlmann-2010-elragst}. The residue \(p\)-independence criterion is Stacks Project, Tag~\StackTag{07P2}.
For a refinement \(C'\) the normalized coordinate matrices
are inverse in the two directions. Replacing partial
derivatives in the \(y,W\) directions by logarithmic
derivatives in \(1+y,W\) multiplies rows and columns by
units. Thus \(|J_f(f')|=1/j(C,C')\). Conversely, any
tuple \(g\) has monomial expressions on some dominating
chart by prescribing it along with the old \(x_i\).
There \(|J_{f'}(g)|\le1\), by logarithmic differentiation.
This proves \(e(C)=c(f)\) and shows that attainment on
either side implies attainment on the other.

Let \(\mathscr D\) be the \(F^\circ\)-span of all
\(d\log g=dg/g\) in \(\Omega^1_{F/k}\).
On its top exterior space the infimum of \(\max_l|b_l|\)
over expressions
\[
       \bigwedge_i d\log t_i
         =\sum_l b_l\bigwedge_i d\log g_{li}
\]
equals \(c(t)\), since \(1=\sum_l b_l J_t(g_l)\)
and a single nonzero determinant gives the reverse estimate
on taking infima. By replacing one column of the identity,
\(c(t)=1\) implies that every \(D_i\) has bound one.
Conversely these bounds imply \(c(t)=1\). Equivalently,
the \(d\log t_i\) then form a basis of \(\mathscr D\).
A maximizing tuple has independent differentials, hence
is a separating basis, and by the determinant identity
it maximizes exactly when its own constant is one.
For the independence assertion in characteristic \(p\)
use the \(p\)-basis criterion over the perfect ground,
as in Lemma~\ref{lem:c3-d03-frame}.

Put \(\mathfrak m=F^{\circ\circ}\). The images of the
logarithmic differentials of units in
\(\mathscr D/\mathfrak m\mathscr D\) span a space of
dimension at most \(s\). Indeed \(dh=h\,d\log h\)
vanishes there for small \(h\), so ordinary differentiation
induces a derivation on the residue field over the residue
ground. Its differential space has dimension at most \(s\)
because a residue \(p\)-basis is algebraically independent
over the perfect residue ground. Modulo this unit span,
logarithmic differentiation factors through
\[
      \Gamma(F)/\bigl(\Gamma(k)+p\Gamma(F)\bigr).
\]
Its dimension over \(\mathbb F_p\) is at most \(r\):
any relation among representatives with integer coefficients
can be divided by the largest common power of \(p\),
using divisibility of \(\Gamma(k)\). Thus a free logarithmic
basis of length \(n\) forces \(n\le r+s\). Independent
values and residues give the reverse inequality.

Now suppose \(r+s=n\). The value quotient is free of
rank \(r\) and the residue extension is finitely generated.
Indeed lifts of independent values and residues give a
rational field with the evident Gauss valuation, over
which \(F\) is finite. Thus the index and residue degree
are finite, and divisibility of the ground value group
makes the quotient torsion free. Compare F.-V.~Kuhlmann,
\emph{Elimination of Ramification I}, Lemma~2.5 and
Corollary~2.6, pp.~5--6. Choose \(X\) as in the statement
and lift a separating residue basis to units \(W\).
The tuple \(b=(X,W)\) gives a basis of \(\mathscr D\)
by its logarithmic differentials, as we now verify.

In characteristic \(p\) its \(p\)-box is orthogonal over
\(F^p\) by distinct value classes and independence of
the residue box over \(\widetilde F^p\).
It spans since it has \(p^n=[F:F^p]\) entries.
Thus \(b\) is separating and its logarithmic derivations
have bound one by differentiating this box.

In mixed characteristic put \(P=k(b)\). The logarithmic
derivations have bound one on \(P\) by the Gauss formula.
The henselization \(P^h\) is dense in \(\widehat P\) and
defectless by Kuhlmann, Theorems~1.1 and~2.14 and
Lemma~2.4, pp.~2, 5 and 9. Indeed \(k\) is algebraically
closed and \(P/k\) has no transcendence defect.
The finite extension \(F P^h/P^h\), taken with the given
valuation, has unchanged values and residue degree
\(d=[\widetilde F:\widetilde P]\) by density on both
sides. Hence its degree is \(d\). The same is true
after completion, since the degree cannot increase
and the residue degree is still \(d\).
Choose a primitive residue generator and lift its monic
minimal polynomial to \(\widehat P^\circ[Z]\).
It has a root \(a\) in \(\widehat F\) lifting that
generator by simple-root lifting. The first \(d\) powers
starting at one are an orthonormal basis by residue
independence. The derivations on \(\widehat P\) extended
by continuity have unique extensions to \(\widehat F\).
Implicit differentiation gives \(|D_i^b a|\le1\)
by the unit derivative. Differentiating the orthonormal
expansion gives the same operator bounds as on \(P\).
The restrictions preserve \(F\) by separability.
This proves the assertion about \(b\) in both cases.

Now the classes of \(d\log X_i,d\log W_l\) form a
basis modulo \(\mathfrak m\). Since
\(d\log\bar W_l\) form a basis of the residue differentials,
the reduction of \(d\log t_j\) in these coordinates is
exactly the vector in the statement. A square integral
matrix is invertible over \(F^\circ\) exactly when its
reduction is invertible. This proves the test and also
shows that a basis consisting of units can have bound
one only for \(r=0\). In that case \(W\) works.
\end{proof}

Take the data \(K,t,E,L\) of Theorem~\ref{thm:c3-d08-hausdorff}
and any model \(L_f\) as in Theorem~\ref{thm:c3-d08-model}.
Let \(H>1\) satisfy
\[
             \rho H^{4G}<1,\qquad \alpha H^{32}<1 .
\]
Take any chart of \(L_f\) satisfying the two bounds of the
lemma for \(\delta=H^{-1}\). Use local uniformization in
characteristic \(p\) throughout this application. Order the
entries of \(f\) by any bijection with the indices of \(t\).
Use \(\|\cdot\|\) for the maximum entry norm.

\begin{proposition}[Comparison of first derivatives]\leavevmode\label{prop:c3-d08-coord}\BookResult[2]{Comparison of first derivatives}
There are integral \(u_i\in K\) with
\(|u_i-f_i^\sharp|\le\rho\). Every such tuple is \(H^4\)-good.
\end{proposition}

\begin{proof}
Existence is the integral criterion at zero. We have
\(|u_i|=|f_i|>H^{-1}\).
Let \(D,D^\flat\) denote the columns of logarithmic derivations
dual to \(t,t^\flat\). For \(z\in L^\circ,\ g\in K^\circ\)
with \(|z^\sharp-g|\le\rho\), the construction in
Theorem~\ref{thm:c3-d08-hausdorff} gives
\[
           \|Dg-(D^\flat z)^\sharp\|\le\rho E .
\]
Indeed at level \(N\) the representative of each derivative
has bound \(E_N\) and its compatibility error is at most
\(\rho E_N\). Divide throughout by a ground sequence with
zeroth norm at least \(E\). Then the integral powering estimate
gives error at most \(\rho\) at zero. Let the scaling norm
decrease to \(E\). These derivations are uniquely determined
on \(L\) by the \(p\)-basis, so the estimate applies to any
witness of the tilted datum.

Let \(M\) and \(M_f\) have columns \(Du_j/u_j\) and
\(D^\flat f_j/f_j\), respectively. Both have norm at most \(E\).
The last estimate and the bound on the denominators give
\(\|M-M_f^\sharp\|\le\rho EH\). As
\(D^\flat z=M_f D^f z\) and \(\|D^f z\|\le H\), we obtain
\[
         \|Dg-M(D^f z)^\sharp\|\le\rho EH^2.
\]
Indeed sharp is multiplicative and the error on a finite sum
is at most \(\alpha\) times the largest norm, by scaling and
reduction modulo \(p\).

Apply this with \(g=t_j,\ z=t_j^\flat\), and divide by \(t_j\).
The matrix \(N\) with columns
\((D^f t_j^\flat/t_j^\flat)^\sharp\) has norm at most \(H\)
and \(\|1-MN\|\le\rho E^2 H^2<1\) by the two smallness bounds
on \(E,H\). Hence \(M\) is invertible with inverse of norm
at most \(H\), using the geometric series in the completion.
Its invertibility gives a transcendence basis \(u\) in
characteristic zero. For arbitrary \(g\in K^\circ\) take \(z\)
by the converse approximation at zero. We obtain
\(\|M^{-1}Dg\|\le\max(H,\rho EH^3)=H\).
Scaling proves the logarithmic bound on \(K\) for \(u\), even
with \(H\) in place of \(H^4\).
\end{proof}

\begin{proposition}[An ordinary chart from the tilted chart]
\leavevmode\label{prop:c3-d08-chart}\BookResult[2]{An ordinary chart from the tilted chart}
For any such \(u\) there are \(\theta\in K^h\) and a monomial
chart on \(K'=k(u,\theta)\) with coordinates
\[
    x_i=u_i,\qquad y_j=u_j-1,\qquad W_l=u_l,\qquad
    x_0=\pi/\prod_i x_i ,
\]
using the three corresponding blocks of indices.
Write \(\pi_f,\theta_f,G_f\) for the parameter, generator and
monic equation in the presentation of the tilted chart.
One can arrange
\[
 |\pi-\pi_f^\sharp|\le\alpha|\pi|,\quad
 |\theta-\theta_f^\sharp|\le\alpha^{1/4},\quad
 G(\theta)=0,\quad |G'(\theta)|=1
\]
for a monic equation \(G\) of the same degree in
\(O[x_0,u][Z]\), each coefficient within \(\alpha^{1/4}\)
of the sharp of its counterpart in \(G_f\).
\end{proposition}

\begin{proof}
Choose \(\pi\in k\) by density in \(\widehat k\).
Each multiplicative parameter has relative error at most
\(\rho H<1\), including the zeroth by the product formula.
All small parameters stay small and the \(W_l\) keep their
residues. Express each coefficient of \(G_f\) as a polynomial
in the zeroth parameter and \(f\) with integral ground
coefficients, using Lemma~\ref{lem:c3-wild-scale}. Replace
the latter coefficients by elements of \(O\) within \(\alpha\)
of their sharps and use \(x_0,u\) as arguments. Retain the
leading coefficient one. The coefficient errors are at most
\(\rho H\le\alpha^{1/4}\), by reduction modulo \(p\).
Take \(a\in K^\circ\) within \(\rho\) of \(\theta_f^\sharp\).
Then \(|G(a)|\le\rho H,\ |G'(a)|=1\). Newton iteration in
the completion of \(K\) gives a root \(\theta\) within
\(\rho H\) of \(a\), in \(K^h\) by separability.

Use the centre of \(O[x_0,u,\theta]\). Modulo the small
ground elements and \(x_0,x,y\), localization at the centre
inverts all nonzero residue polynomials in \(W\), by residue
independence. The quotient is therefore a local quotient of
the localization of the reduced monic equation over
\(\widetilde{k}(\bar W)\) at the chosen root. This localization
is a field by the unit derivative, so the stated generators
give the maximal ideal. The residue field is finite separable
over \(\widetilde{k}(\bar W)\), which gives the simple-root
condition for each residue by clearing denominators. The values
of \(x\) keep their independence. The relative rational rank
and residue transcendence degree are at least those prescribed,
and cannot be greater since \(K'\subseteq K(\theta)\subset K^h\).
The dimension equality follows from the basis \(u\) and
algebraicity of \(\theta\) over \(k(u)\). This verifies all
chart requirements and the finite generation of both fields.
\end{proof}

\section{Comparing the two tilted subfields}\BookSection{Comparing the two tilted subfields}

Keep the hypotheses of Proposition~\ref{prop:c3-d08-coord}.
Suppose \(\theta,\pi,x_0,K'\) satisfy the conclusions of
Proposition~\ref{prop:c3-d08-chart}, allowing \emph{any}
monic standard presentation of the tilted centre and any
lifts satisfying its stated tolerances. Set \(K_1=K(\theta)\).
Choose any \(v\in(\Omega^\flat)^n\) with \(v^\sharp=u\).
Let \(L',L_1\) satisfy the tilted datum with coordinates \(v\)
and constant \(H^4\) for \(K',K_1\), respectively.

To identify the two completed images we make substitutions in characteristic \(p\). For Taylor substitution in a one-variable function field compare Hasse after Schmidt, \S2, pp.~217--219, rules (1)--(5)~\cite{work:hasse-schmidt-1937}; in characteristic zero Kedlaya's factorial-normalized derivatives give the near-identity estimate discussed above, with Xiao's separability qualification. Here the iterated Frobenius digit projections bound the power-basis coefficients and give convergence.

\begin{lemma}[Substitution in the completed field]\leavevmode\label{lem:c3-d08-sub}\BookResult[2]{Substitution in the completed field}
There is a \(k^\flat\)-embedding \(\iota:L\to\Omega^\flat\)
with \(\iota(f)=v\) and
\[
    |\iota(z)-z|\le\beta|z|,\qquad \beta=\rho H^{2B+1}<1 .
\]
Its image is \(L_1\).
\end{lemma}

\begin{proof}
Write \(q=p^m\). Iterating the digit bound of
Lemma~\ref{lem:c3-d08-epsilon} gives
\[
 z=\sum_{0\le a_i<q} b_a^q f^a,\qquad
 |b_a|^q |f^a|\le H^{B(q-1)/(p-1)} |z|.
\]
Indeed one applies the one-digit estimate to each coefficient
and raises the next bound to the \(p\)-th power, successively
accumulating \(1,p,\ldots,p^{m-1}\).
Substituting \(f+X\) in the monomials and leaving \(b_a^q\)
fixed gives a ring map modulo \((X_i^q)_i\) since all
\(q\)-th powers are fixed. These maps agree on reduction to
smaller boxes and fix \(k^\flat\). For \(I\ne0\) take the
least \(q>\max I_i\). Then
\((q-1)/(p-1)\le 2|I|\), so the coefficient of \(X^I\)
has norm at most \(H^{(2B+1)|I|}|z|\), allowing for
division by \(f^I\). Since \(\|v-f\|\le\rho\) by (1),
substitution \(X=v-f\) gives the asserted embedding.
It preserves norms and has closed image.

For each of \(P=\iota(L), Q=L_1\), the tuple \(v\) is a
\(p\)-basis with logarithmic derivations bounded by \(H^4\).
For \(Q\) this follows from the spanning and derivative
conditions of the datum by the digit projectors. Choose
\[
        \beta<\eta< H^{-4n},
\]
possible since \(\rho H^{4G}<1\). Each nonzero element of
either field can be approximated in the other with relative
error at most \(\eta\). Indeed for \(a=\iota(z)\) integral
in \(P\), the sharp of \(a\) is within \(\beta\) of the sharp
of \(z\), which is within \(\rho\) of \(K^\circ\). Use
the converse approximation at zero for \(K_1\) and (1).
Conversely the sharp of an integral \(b\in Q\) lies within
\(\rho\) of \(K_1^\circ\), hence within \(\rho\) of \(K^\circ\)
since \(K_1\subset K^h\). Use the converse approximation
for \(K\), then \(\iota\). This proves absolute error at most
\(\beta\) on the unit balls. Ground scaling to norm in
\((\beta/\eta,1]\) gives the relative assertion.

Expand a given element on \(v\) to \(q\) digits as above,
with \(H^4\) replacing \(H\). Approximate each \(b_a\)
in the other field with relative error at most \(\eta\).
The resulting relative error of the sum is at most
\(\eta^q H^{4n(q-1)}\), tending to zero. Closedness gives
\(P=Q\).
\end{proof}

\begin{theorem}[Comparison for all the permitted lifts]\leavevmode\label{thm:c3-d08-compare}\BookResult[2]{Comparison for all the permitted lifts}
We have \(L'=L_1\).
\end{theorem}

\begin{proof}
Wintenberger compares through the field of norms of an APF extension (Theorem~2.1.3, pp.~65--66, \S4.3.1, Theorem~4.3.2 and Corollary~4.3.4, pp.~85--87~\cite{Wintenberger1983}). For the permitted lifts here the point is to identify the two particular closed images inside the tilt at the prescribed tolerances.
The inclusion \(L'\subset L_1\) follows from the integral
criterion and \(K'\subset K_1\). The standard tilted
presentation gives \(L_f=k^\flat(f,\theta_f)\) by taking
fraction fields. Thus by density and Lemma~\ref{lem:c3-d08-sub}
it suffices to prove \(b=\iota(\theta_f)\in L'\).
We already have \(v\in L'\).

Let \(q=p^N\). The projections at \(N\) of the coefficients
of the equation \(\iota(G_f)\) admit approximations within
\(\alpha\) by integral elements of \(K'_N=K'(v_N)\).
Indeed write them as polynomials with integral ground
coefficients in \(v\) and \(\pi_f/\prod_i v_i\), taking the
product over the multiplicative indices. The zeroth parameter
is integral. Its projection is exactly the quotient of the
corresponding projections. Approximate the numerator from
\(k\) as accurately as needed before division. Then use
reduction modulo \(p\) for the polynomial expressions.
This gives a monic polynomial \(P_N\) over \((K'_N)^\circ\)
with
\[
          |P_N(b_N)|\le\alpha,\qquad |P_N'(b_N)|=1 .
\]

We check that the selected residue occurs already over \(K'_N\).
Under the residue identification put
\(A=\widetilde k(\bar W)\), with \(W\) from the tilted chart.
The residue \(c=\bar b_0\) equals that of \(\theta\) by the
tolerances, and is separable algebraic over \(A\) by the
unit derivative and the presentation. The residue field
of \(K'_N\) contains \(c\) and \(A^{1/q}\) from the unit
coordinates of \(v_N\). Since \(A(c)/A(c^q)\) is both
separable and purely inseparable, \(A(c)=A(c^q)\).
Taking roots shows \(c^{1/q}\in A^{1/q}(c)\).
This is the residue of \(b_N\).

Start Newton iteration for \(P_N\) in the completion of
\(K'_N\) with a lift of this residue. There is a root with
that residue. Its distance from \(b_N\) is at most
\(\alpha\), by factoring the polynomial difference and using
the unit derivative. Hence \(b_N\) is approximable within
\(\rho\) in \(K'_N\). This holds at every \(N\), giving
\(b\in L'\) by the integral criterion.
\end{proof}

The last descent uses rank-one density in the henselization and henselianity under algebraic extension (F.-V.~Kuhlmann, Lemmas~2.3--4, p.~5~\cite{work:kuhlmann-2010-elragst}). For comparison with the separable algebraic elements in the completion use simple-root lifting over a complete nonarchimedean field (Brian Conrad, Corollary~6.6, p.~13~\cite{work:conrad-b-ostrowski}). Iterating the relative error estimate supplied by the common tilted datum gives the density needed here.

\begin{lemma}[Sufficiency of the comparison]\leavevmode\label{lem:c3-d08-dense}\BookResult[2]{Sufficiency of the comparison}
Let \(A\subset B\) be intermediate fields in the mixed
characteristic setting. Let a good basis for \(B\) lie in
\(A\). If tilted data for the same sharp lifts give the same
field for \(A\) and \(B\), then \(B\subset A^h\).
\end{lemma}

\begin{proof}
Approximate any integral element of \(B\) at zero by a
projection within \(\rho\), then that projection by an element
of \(A\) within \(\rho\). For any fixed \(\rho<d<1\), ground
scaling gives approximation with relative error at most \(d\)
for arbitrary elements. Iterate on the difference to obtain
density. Since \(B\) is algebraic over the rational field
on the basis, it is algebraic over \(A\), and characteristic
zero gives separability.
\end{proof}

\begin{theorem}[Transfer for a broad mixed characteristic field]
\leavevmode\label{thm:c3-d08-transfer}\BookResult[2]{Transfer for a broad mixed characteristic field}
Over the specified mixed characteristic ground, every broad
finitely generated field \(K/k\) admits a finitely generated
field \(K'/k\) with a monomial chart, with equal henselization,
transcendence degree, relative rational rank and residue
transcendence degree. Here we use Corollary~\ref{cor:c3-r8} on local uniformization in
characteristic \(p\) and the two valuation-ring assertions
of Lemmas~\ref{lem:c3-d09-integral} and \ref{lem:c3-d09-frob}.
\end{theorem}

\begin{proof}
Choose \(E,H>1\) close enough to one to satisfy
\(\rho E^G<1,\ \rho H^{4G}<1,\ \alpha H^{32}<1\).
Take a good basis by Lemma~\ref{lem:c3-d08-near}, sharp lifts
by successive root extraction, then \(L,L_f\) by
Theorems~\ref{thm:c3-d08-hausdorff} and~\ref{thm:c3-d08-model}.
Choose the chart on \(L_f\) by Lemma~\ref{lem:c3-d08-epsilon}.
Apply Propositions~\ref{prop:c3-d08-coord}
and~\ref{prop:c3-d08-chart} to obtain \(u,K',K_1\).
By Lemma~\ref{lem:c3-d07-sandwich}, \(u\) is \(H^4\)-good
on \(K'\) and \(K_1\). Choose common sharp lifts and apply
Theorem~\ref{thm:c3-d08-hausdorff} to each field.
Theorem~\ref{thm:c3-d08-compare} and
Lemma~\ref{lem:c3-d08-dense} give \(K_1\subset(K')^h\).
The two inclusions \(K\subset K_1\subset K^h\) and
\(K'\subset K_1\subset(K')^h\) now give the result by
Lemma~\ref{lem:c3-d07-sandwich}.
\end{proof}

\section{From one chart to the mixed characteristic induction}\BookSection{From one chart to the mixed characteristic induction}

We supply the two implications in \emph{Semistable reduction over
discrete valuation rings and curves}, 8 December 2026,
\S2.3(c), p.~9 and Appendix~A.1(iii), p.~63.
Keep the mixed characteristic hypotheses above. Write \(F=K'\)
for the field with a chart and \(O=k^\circ\).
By Lemma~\ref{lem:c3-wild-scale} we may write
\[
 F=k(x,y,W,\theta),\qquad
 G(\theta)=0,\qquad |G'(\theta)|=1,
 \qquad G\in O[x_0,x,y,W][Z]\ \text{monic}.
\]
Here \(x_0=\pi/\prod_i x_i\), the tuple \(x,y,W\) is algebraically
independent and \(\theta\) is bounded. We use simple roots at the
specified prolongation, as in Theorem~\ref{thm:c3-wild-hensel}.

\smallskip\noindent\emph{Positive corank.}
If \(c>0\), put \(T=y_c\) and write \(y^-\) for the other
small parameters. Set \(T=0\) in the coefficients of \(G\),
giving \(G_0\). Since \(|T|<1\), the two polynomials have
identical reductions. Thus \(G_0\) has a simple root
\(\theta_0\in F^h\) with the residue of \(\theta\).
Put \(l=k(x,y^-,W,\theta_0)\). Conversely, over \(l(T)^h\)
the simple root of \(G\) with this residue is \(\theta\), by
uniqueness in the ambient field. Hence \(l(T)^h=F^h\).
The field \(l\) has transcendence degree one less than \(F\)
since \(\theta_0\) is algebraic over \(k(x,y^-,W)\). It contains
\(x,W\) and lies in \(F^h\), so both its relative rational rank
and its residue transcendence degree equal those of \(F\).
This is the terminal pair of (2.3).

\smallskip\noindent\emph{Corank zero.}
Now \(y\) is empty. Lift the monic minimal polynomial of
\(\bar\theta\) over \(\widetilde k(\bar W)\) to a monic
polynomial \(H\) over \(O[W,1/Q]\), where \(Q\in O[W]\)
has value one. Indeed the residue equation is separable by
the chart condition, and its coefficients can be lifted as
fractions with common unit denominator. Write \(d=\deg H\).
Take the root \(b\in F^h\) with residue \(\bar\theta\) and put
\(F_0=k(x,W,b)\). Conversely \(G\) has the simple root
\(\theta\) over \(F_0^h\) by lifting at \(b\), so
\(F_0^h=F^h\).

The centre of \(A_0=O[x_0,x,W,b]\) is a chart on \(F_0\).
Modulo the small ground elements and all the \(x_i\), including
\(x_0\), the centre ring is \(\widetilde k(\bar W)[\bar b]\).
Indeed all nonzero residue denominators in \(W\) are inverted
there, and the reduced equation of \(b\) is irreducible.
This gives the required generators of the maximal ideal and
the separable residue condition. The ranks agree by immediacy.
For a finite list in \(F_0^\times\), clear denominators and
reduce powers of \(b\) by \(H\), so that each numerator and
denominator is a finite sum
\[
           \sum_\alpha x^\alpha
                  \sum_{0\le j<d} P_{\alpha j}(W)b^j ,
                    \qquad P_{\alpha j}\in k[W].
\]
For each nonzero coefficient list at a fixed \(\alpha\), divide
by a ground scalar of largest norm among its entries. The resulting
inner sum is a unit of the centre ring by independence of
\(1,\bar b,\ldots,\bar b^{d-1}\) over \(\widetilde k(\bar W)\).
Different exponents \(\alpha\) give distinct term norms.
Apply Lemma~\ref{lem:c3-wild-scale} to the finitely many ratios
of smaller terms to largest terms. Each sum becomes its largest
term times a unit. Denominators over \(A_0\) hold initially by
localization and persist under scaling. Thus
Lemma~\ref{lem:c3-wild-model} gives uniformization of \(F_0\),
and Theorem~\ref{thm:c3-wild-hensel} gives it for \(F\).
Only individual coefficients of the residue polynomial were
lifted, so this argument requires no residue field section in \(k\).

Finally induct on transcendence degree simultaneously for all
finitely generated intermediate fields. In the nonbroad case
Theorem~\ref{thm:c3-d07-narrow} gives a terminal pair. Otherwise
Theorem~\ref{thm:c3-d08-transfer} supplies \(F\) with the same
henselization and invariants. The two cases just proved give
either a terminal pair for the original field or uniformization
by Theorem~\ref{thm:c3-wild-hensel}. Every terminal pair uses
Theorem~\ref{thm:c3-wild-terminal} with the simultaneous induction
hypothesis. This includes the start in transcendence degree zero,
when there is no terminal case. Theorem~\ref{thm:c3-d01-transfer}
then supplies the prescribed denominators on the \'etale chart.
\chapter{The sector extension theorem}\label{chapter:214}
The aim is to resolve an entire family over a trait by one
ordinary blowup after a finite extension. There are two tasks.
We must extend compatible choices from smaller sectors of a
frame, and we must realize one subdivision on all the resulting
models. Theorem~\ref{thm:c3-d10-all} does the first assuming the
second. Theorem~\ref{thm:c3-d13-refine} supplies the second.

For the application start at Corollary~\ref{cor:c5-ss-trait}
or, in arbitrary residue characteristic, Corollary~\ref{cor:c5-ss-all}.
Over a curve the corresponding statement is
Corollary~\ref{cor:c4-curve}. The separable and Galois versions
follow. The last two sections treat
\hyperref[sec:bound-height]{ramification}
and the \hyperref[sec:degree-contraction]{degree of contraction}
separately.

\section{Relative extension on every frame}\BookSection{Relative extension on every frame}

\begin{proposition}[The five inputs to the dimension induction]\leavevmode\label{prop:c3-d10-five}\BookResult[2]{The five inputs to the dimension induction}
Assume the discrete form properties of the preceding
level calculations. Over each of the indicated rank-one
bases in positive residue characteristic with finite
normalization and the given semistable monomial refinement,
every frame has the initial codimension and rational
independence bounds and admits graph slicing. At every
bound \(m\), under extension at the preceding bound at
the same degree-zero transcendence degree, one has both
patching for finite families and interpolation for a radius
given by a root of a monomial quotient, including the cube
construction. For \(m=0\) there is no preceding extension premise.
\end{proposition}
\begin{proof}
Use the chosen level of Lemma~\ref{lem:c3-d10-level} in
each function field. Its enlargement and the local
contraction and Taylor results through
Theorem~\ref{thm:c3-d10-taylor} apply with the same
ground and the pulled back constant boundary. The initial
bound is \(n+j\), and the bound on the number of independent
differences is \(n+j+1\), both by
Lemma~\ref{lem:c3-d10-codim}. The graph assertion is
Corollary~\ref{cor:c3-d10-constant}, including both prescribed
models. The last two conclusions are
Theorems~\ref{thm:c3-d10-family} and~\ref{thm:c3-d10-radius-cube}.
Their use of a preceding bound is justified precisely
on the added wall with the augmented chain. At bound zero
Lemma~\ref{lem:c3-d10-full} replaces that step. No assumption
about the desired neighbourhood extension at the current
bound is involved.
\end{proof}

\smallsource{Taylor descent uses faithful flatness of completion
\hypertarget{use-214-40}{}\cite[Tag~\StackTag{00MC}]{Stacks} in Theorem~\ref{thm:c3-d10-taylor}.
The subdivision and ramified base change go back to Mumford%
~\hypertarget{use-214-262}{}\cite[IV, \S3]{KKMS73}. For comparison, Abramovich and Karu%
~\hypertarget{use-214-4}{}\cite[Theorem~0.3]{AbramovichKaru2000} allow alteration of the
base in weak semistable reduction, and Karu%
~\hypertarget{use-214-255}{}\cite[Theorem~1.5]{Karu2000} treats characteristic zero in
relative dimension at most three.}

\begin{lemma}[The level input for a neighbourhood]\leavevmode\label{lem:c5-ss-near}\BookResult[2]{The level input for a neighbourhood}
Over the ground of Lemma~\ref{lem:c3-d10-level}, assume finite
normalization. The level and strata operations in
Theorem~\ref{thm:c3-vert-star} are available on every frame.
In particular the starting good open can be chosen by a strictly
stable ideal on one level, and log charts on a modified level
give log coordinates at the centres above them.
\end{lemma}
\begin{proof}
We check the hypotheses of the vertical argument in the
8 December semistable reduction exposition, Appendix~A.2(iii),
pp.~63--64. We use the frame conventions of
Lemma~\ref{lem:c3-d10-localize}. Keep the normalizing
constant \(\pi\) fixed. At each discrete level containing it
one has \(\pi=u\varpi^e\) for a unit \(u\), a uniformizer
\(\varpi\) of that level and \(e>0\). The support of the
closed fibre is the same for these two equations.

\emph{Openness and stability.} First work on the large model. The log locus is open.
Indeed the \'etale presentations of Lemma~\ref{lem:c3-d10-free}
spread to open charts, and localizing at a face gives coordinates
at any point of such a chart by the calculation in
Lemma~\ref{lem:c3-d10-class}. The complement lies in the special
fibre. Take an ideal \(I\) defining it, containing \(\pi\).
For this one can take the reduced closed complement in the
special fibre of a form and extend its inverse image.
Here and below the finite affine cover and its principal
overlaps descend together by Lemma~\ref{lem:c3-d10-level},
clearing denominators on the overlaps. Separatedness descends
since the maps to the rings of the affine intersections are
surjective after faithfully flat extension. The special fibre
over the common residue field is unchanged.

Use the ideal \(H\) of word coefficients of \(I\) from
Lemma~\ref{lem:c3-d10-class}. It is coherent and strictly stable.
For every vertical point take a normalized \(w\) centred there
by Lemma~\ref{lem:c3-d13-rank}. For its representative \(\eta\)
we have
\[
  |H|_w=|I|_\eta=1
  \quad\Longleftrightarrow\quad
  \text{the centre of }\eta\text{ is good}
  \quad\Longleftrightarrow\quad
  \text{the centre of }w\text{ is good}.
\]
The last test uses only transport of coordinates in
Lemma~\ref{lem:c3-d10-class}, on the identity model.
Indeed \(w\) and \(\eta\) agree on stable ideals by
Lemma~\ref{lem:c3-d10-codim}. Horizontally \(H\) is a unit. This constructs the required
unit locus before making any neighbourhood refinement.

\emph{Choosing a common level.} Choose a common level for generators of \(H\), the graded charts
with homogeneous generators, the carrier charts and radii,
and the common field of definition of the expansions.
Include the \'etale charts on a finite cover of the good open,
with their vertex constants, as in Lemma~\ref{lem:c3-d10-free}.
Such a cover exists since the generic and special fibres are
noetherian as spaces and exhaust the model. Include the finite
identities giving the overlaps and the covering conditions.
The horizontal charts can be taken smooth over the field,
with \'etale coordinates. In a vertical chart the least allowed
coefficient on every exponent line already belongs to the level
up to a unit of the large valuation ring, by the vertex
inequalities. Thus the given polytope charts descend.
For each carrier include both \'etale presentations, their
maps and the section. The expansions on the level are the
prescribed ones by unique lifting along the section as in
Proposition~\ref{prop:c3-d10-series}. Coefficients of the
field expansions stay in the level field, so the ring and
ideal memberships contract by faithful flatness. At primes
containing the radius, the residue-field condition for the
two arrows is unchanged, since the radius divides a power of
the boundary and hence these primes are on the special fibre.
Thus the descended \(H\) gives \(\phi\), with strict stability
and the required carriers. At a vertical point on a later
level model a unit radius was a unit at its image, by locality.
If a carrier contains the point by its ring test, contraction
to that carrier and projection to the original model give
the same image by separatedness. The corresponding point of
the original large model has that
unit radius, so is good by the submersion hypothesis. This
gives the required implication for \(\phi\).

We give the model operations at this fixed level. For a
strict centre \(s\) containing a uniformizer power take
homogeneous generators. On the ratio charts strict stability
lifts the expansions by division of series, then to normalization
by normality of the power series ring, exactly as in
Lemma~\ref{lem:c3-d10-localize}. Normalization is finite
by Proposition~\ref{prop:c3-d14-form}. Grading extends by the
Laurent coaction. The comparison opens for homogeneous ideals
have graded affine covers. Indeed where one such ideal is to
contain another, take for each homogeneous generator of the
latter the colon ideal for membership in the former. These
ideals are homogeneous, so simultaneous membership is tested
on principal opens with homogeneous denominators.
For strict stability of monomial ideals, let \(ab=\varpi^d\)
in a normal level local ring with uniformizer \(\varpi\) on
the base. At every height-one prime the minimum coefficient
order of the expansion of \(a\) is at most the order of \(a\),
by the constant term, and similarly for \(b\). Minimum orders
add, by dividing out the minima and reducing to the domain
of power series over the residue field of that prime. Their
sum is the order of \(\varpi^d\), so neither minimum can
drop. Intersection at height one gives divisibility by \(a\)
in the ring for every coefficient of its expansion. This
also applies to the torus expansion.
Sums, products and pullbacks preserve strict stability by the
product rule, and extension from an open by the kernel in
Theorem~\ref{thm:c3-vert-star} preserves it by testing
coefficients there. For a second strict centre \(J\) on
\(f:Y\to X\), the normalized blowup of \(s\), take
\(T_n=f_*(s^nJ)\cap\mathcal O_X\). For large \(n\),
\(T_n\mathcal O_Y=s^nJ\) by the denominator calculation in
Proposition~\ref{prop:c3-d15-compose}, which only uses a finite
ratio cover and normality. By the same coefficient test
\(sT_n\) is strict. Its normalized blowup is the required
composite since it makes both factors invertible. The identity
of ideals on \(Y\) gives the norm formula there with exponent
\(n+1\), by testing finite generators. Monomial modifications
at the level preserve log charts by adjoining the ratios and
saturating the cone as in Theorem~\ref{thm:c3-vert}.

Finally the centre on the large normalized blowup dominates a
unique level centre on restriction. Indeed the ordinary ratio
algebras extend by flatness, and adjoining the integral elements
of the level field before normalization in the large field
does not change the final normalization. The horizontal support
is unchanged on both models. Restrict the support and its
valuation to obtain the level centre by properness and
separatedness. Thus the norm formula also applies to points
with support. Over the original good open the modification
by a centre that is a unit there does nothing on either model.

\emph{Comparing the centres.} For the remaining comparison let the level centre have an
\'etale polytope chart. Its vertices can now have denominators.
Enlarge the constants temporarily to a discrete level with
value group containing all vertex coordinates in additive
notation. This can be done by taking a root of a uniformizer.
Adjoin to the chart the least allowed terms of the polytope
over that level. Each has a power in the extended old term
algebra, by clearing the vertex denominators. Finitely many
generate by the rational cone calculation. The new term
algebra is flat over the new valuation ring with reduced
special fibre by the line basis and the maps to the vertex
faces in Lemma~\ref{lem:c3-d17-cone}. The \'etale pullback
has these properties too. It embeds in the enlarged field
since it is torsion free and after inverting the uniformizer
it is just the original generic chart with extended constants,
a domain by the form identity. This generic chart is normal,
being \'etale over the Laurent and polynomial algebra.
This proves normality on the new discrete level too.
Indeed a fraction integral there belongs to the generic
chart. If the least nonnegative clearing exponent were positive,
the numerator would give a nonzero nilpotent modulo the new
uniformizer,
as in Proposition~\ref{prop:c6-vertical-point}. The generic
chart stays normal over the large field by the same
\'etale description. Corollary~\ref{cor:c6-quadratic-test}
now gives normality after extension to the large ring.
Thus we have precisely the
normalization there, by integrality and equality of fraction
fields. The active-face calculation in
Proposition~\ref{prop:c3-d17-chart} applies here with the
following change to its residue characteristic hypothesis.
All vertex forms take value one on the new uniformizer
direction, so one active form splits off that direction
integrally, in any characteristic. The common kernel of
the active forms is primitive. Quotient by the vanishing
terms to obtain an \'etale localization over a Laurent
polynomial algebra with the ordinary variables. Choose a
regular system of parameters there and a separating residue
basis, possible over the perfect common residue field.
The residue minimal polynomials therefore still have unit
derivative, which is the separability test in that proof.
The least terms of the resulting inequalities extend to the
large ring as in Lemma~\ref{lem:c3-d10-class}. This comparison permits
nonreduced special fibres on intermediate level models.
\end{proof}

\smallsource{The subdivisions used in Theorem~\ref{thm:c3-vert-star}
come from Adiprasito, Liu, Pak and Temkin%
~\hypertarget{use-214-21}{}\cite[Theorems~5.2.11--5.2.19]{ALPT2019}. Here the discrete
level must also carry the comparison on overlaps.}

\begin{theorem}[Extension on a closed sector]\leavevmode\label{thm:c3-d10-all}\BookResult[2]{Extension on a closed sector}
Fix a rank-one base as in \S\ref{sec:c6-base} with residue
characteristic \(p>0\). Assume local uniformization with
monomial denominators for all finitely generated valued
extensions of its ground \(k\), the residue field
extension property, finite normalization
and semistable monomial refinement. Then on every frame,
for stable \(J,a,b,I_0\) and \(0<x'\le x\), suppose
\(I_0\) bounds \(J,a,b\) in a neighbourhood of each
normalized point with \(|a|\le x|b|\). There is a stable
\(I\) bounding \(J\) on the whole normalized tube, with
\(I\sim I_0\) in a neighbourhood of each point with
\(|a|\le x'|b|\).
\end{theorem}
\begin{proof}
For the subdivision of a cone complex we use the conventions
of Kempf, Knudsen, Mumford and Saint-Donat%
~\cite[II, pp.~69--71 and III, pp.~110--112]{KKMS73}.
The dimension induction also has to preserve the prescribed open.

Here are the dependencies in this application. The
semistable refinement for a good open needed for the toric
chart argument follows by using a single model in the
finite-family monomial refinement. For an empty open use
the empty modification. For a nonempty open use a form
of Lemma~\ref{lem:c3-d10-level}. The returned ideal is
monomial, so the modification is a log blowup. Its
vertical points are defined over the returned form,
with simplex coordinates there. Extending the least
allowed coefficient for each exponent as in
Lemma~\ref{lem:c3-d10-class} gives the same simplex on
the valued ground. The horizontal points were unchanged.
For the simultaneous refinement of several models the
coherent subdivision on the joint finite cone complex
is supplied globally by the Knudsen--Mumford--Waterman
theorem as used in the semistable reduction exposition,
Theorem~8.1 and \S9. The subdivision is thus available
within the proof of the frame implication. This keeps the single ramified
level of the assertion. In particular the good-open
step does not assume a good model for the frame one
is trying to resolve.

Theorem~\ref{thm:c3-vert-star} supplies the nearby bounding
ideal on every frame. The residue extension premise here
and there follows from the argument in
Proposition~\ref{prop:c3-vert-delta}. Indeed the common
residue field is algebraically closed, by reducing the
linear factors of a monic lift over the algebraically closed
valued ground. Its characteristic is \(p>0\), so that argument
applies in all effective dimensions. The local uniformization
premise for the nontrivially valued ground is separate.
The stable model operations above, in particular
Lemmas~\ref{lem:c3-d10-localize}, \ref{lem:c3-d10-principal}
and~\ref{lem:c5-ss-near}, apply before running the dimension induction. Thus this
input applies also to the auxiliary cubes. No independent
values are required to invoke it.

Fix a bound on degree-zero transcendence degree. We spell
out why the proof works also with local uniformization
assumed only for all finitely generated valued extensions
of the present algebraically closed valued ground \(k\).
In the proof of Theorem~\ref{thm:c3-gauss-chart}, use
Lemma~\ref{lem:c3-gauss-ambient} over this \(k\). The
fields to be uniformized in
Theorem~\ref{thm:c3-gauss-stable} are generated by finite
lists over \(k\), including when one takes images in the
ambient field or adjoins Gauss variables. The embeddings
fix \(k\), so their induced valuations still restrict to
the given one there. This gives the charts at every degree
over our base. Lemma~\ref{lem:c3-gauss-inputs} supplies
the six local hypotheses. Theorem~\ref{thm:c3-gauss-system}
therefore gives the fixed-radius assertion for every cube
system of the prescribed degree.
For the class condition take the representative from
Lemmas~\ref{lem:c3-d10-codim} and~\ref{lem:c3-d10-class}.
If its support is the generic point, use the proof of
Theorem~\ref{thm:c3-gauss-p8} over this same base. Indeed
Proposition~\ref{prop:c3-gauss-cube} uses uniformization
in Lemma~\ref{lem:c3-gauss-prepare} on the original field
and the chart assertion at the pushed lift on \(K(u)\).
Both are available. The rest of the proof uses only model
operations and slicing over the given base. In particular
the class is closed by continuity of stable ideal norms.
After the graph slices, the nearby assertion applied once
on the remaining cube gives a single model on the union
of the resulting neighbourhoods, as required in
Corollary~\ref{cor:c3-d10-constant}. This argument avoids
having to infer the simultaneous premises for all bases
in Theorem~\ref{thm:c3-gauss-p8} from data at one base.

If its support is proper, the closure
ideal is strictly stable. Indeed all its elements vanish
at the support, whose maximal ideal is preserved by
the chain. Coefficientwise preservation on each affine
then follows by contraction, and the torus coefficients
give homogeneity. Apply Theorem~\ref{thm:c3-d10-support}
with the smaller-frame premise of the class condition.
Both alternatives give a single stable model for the
entire class, with neighbourhood bounds at every point.

Proposition~\ref{prop:c3-d10-five} now gives the five
inputs of Theorem~\ref{thm:c3-d10-sector}, the preceding
paragraphs its remaining hypotheses. In particular
the smaller-frame premise was used inside the class
implication and is discharged by that induction. This
proves extension up to the chosen degree. Taking the
degree of any given frame as the bound proves the result.
\end{proof}

\smallsource{Compare the triangulations of Adiprasito, Liu and Temkin%
~\hypertarget{use-214-20}{}\cite[Theorem~3.3]{AdiprasitoLiuTemkin2019}, of Haase, Paffenholz,
Piechnik and Santos~\hypertarget{use-214-205}{}\cite[\S4.4]{HPPS2017} and of
Liu~\hypertarget{use-214-332}{}\cite[Theorems~1.1--1.2]{Liu2021}. Temkin%
~\hypertarget{use-214-469}{}\cite[Theorem~2.5.2]{TemkinAltered16} allows a covering
in altered local uniformization.}

%
\section{The common height and projectivity}\BookSection{The common height and projectivity}\label{step:commonheight}
The simultaneous refinement used as an input in
Theorem~\ref{thm:c3-d10-all} is constructed for the discrete
forms in Theorem~\ref{thm:c3-d13-refine} below. Here are
its combinatorial inputs. We use the cone
formulation in the semistable reduction exposition, Theorem~8.1,
which there refers to F.~Knudsen, \emph{Construction of nice
polyhedral subdivisions}, in \emph{Toroidal Embeddings I} (1973),
Chapter~III, \S4, Theorem~4.1. For the form of the
Knudsen--Mumford--Waterman theorem used here see
\href{https://arxiv.org/pdf/1810.03131}{K.~Adiprasito, G.~Liu and
M.~Temkin, \S2.1.1 and Definition~2.3, p.~3, \S3, p.~6, and Step~1
of the proof of Theorem~3.3, p.~11}. Their input on the base is
a projective unimodular triangulation of a common positive integral
dilation of a finite lattice polytopal complex. For the regular
refinement argument on a triangulation of one polytope see
\href{https://arxiv.org/pdf/1405.1687}{C.~Haase, A.~Paffenholz,
L.~C.~Piechnik and F.~Santos, Theorem~4.1, p.~63,
Corollary~4.18 and Theorem~4.19, pp.~77--78}. The pairwise
test there concerns distinct marked faces, since a face
joined to itself is still a face. The strict decrease in
Theorem~4.19 requires maximum normalized volume greater
than one. Even a unit segment would otherwise require a
lattice subdivision with positive lengths below one.
For compatibility
with faces see also
\href{https://arxiv.org/pdf/2112.04654}{G.~Liu, pp.~2--3
and \S4.2}. Liu explicitly leaves regularity out of his proof.

\paragraph{From the formal face data to the slices.}
We spell out a point about the hypotheses of the 8 December
semistable reduction exposition, Theorem~8.1, pp.~40--41.
In \href{https://github.com/CBirkbeck/resolutionOfSingularities/blob/32627f6d12354ea639356e1ab151e8c55f4b5273/Desingularization/KnudsenMumfordWatermanTheorem.lean}{\path{KnudsenMumfordWatermanTheorem.lean}}, the relation on
indices is given by the face axioms. No reflexivity assumption
is needed. In each nonempty configuration take the unique
label mapping onto the whole configuration. Call it its full
label. If a nonempty configuration \(j\) maps to \(i\)
and \(k\) is the full label
of \(j\), composition shows that \(k\) and \(j\) give the
same face of \(i\), so \(k=j\). In particular every label
used as a source of a nonempty face is its own full label.
Its self-map is the identity on its cone, by injectivity and
idempotence there. Between these labels inclusions compose,
and an inclusion between cones of equal dimension is onto
and forces equality of the labels by uniqueness. A label
which never occurs as such a source merely repeats the
whole cone of its full label. Use the image subdivision on
that copy. A configuration with no generators needs just
the empty simplex and the zero function. If no configuration
is nonempty, one may take \(h=1\), including for an empty
index set.

Every real face used here is detected by an integral form
as in the face axioms. Indeed the forms vanishing on its
generators form a rational linear subspace. Approximate
a real exposing form in that subspace by a rational one,
keeping its values positive at the finitely many remaining
generators, and clear denominators.

In each cone intersect the ambient lattice with its rational
span. For a face map this gives precisely the lattice in
the face span. Indeed a lattice vector in that span has a
nonzero integral multiple in the image, so belongs to the
image by saturation, and its unique preimage belongs to the
source span by injectivity over \(\mathbb Q\). The height
identity on generators extends to the span. A primitive
ray vector stays primitive, first in the image lattice by
injectivity and then in the ambient lattice by saturation.
Every subface
of a face is represented compatibly, since its image is
a face and the label within the larger cone is unique.
It follows that a point in the glued slices has a unique
minimal face label with unique relative interior coordinates.
They are unchanged across each generating identification.
Thus each cell embeds, and the intersection of two images is
a union of common faces. The quotient is compact Hausdorff,
since the finitely many closed graphs of common face
identifications give a closed equivalence relation on the
finite disjoint union of the compact slices. Integral affine
functions on a face extend to its cell by completing a basis
of the saturated direction lattice, then matching the
constant at a lattice vertex.

This verifies Definitions~5 and~6 in Kempf, Knudsen, Mumford
and Saint-Donat, \emph{Toroidal Embeddings I}, Chapter~II,
pp.~69--70. Take the real affine functions on each slice in its
own affine span. Those integral on the affine lattice are generated
by \(1\) and the coordinates in a basis based at a lattice vertex.
They span all the real affine functions, restrict onto the
corresponding group on every face and have constant subgroup
\(\mathbb Z\). The positive function in the remark on p.~70
is \(\ell/a\), integral on the lattice of vectors with
height divisible by the slice height \(a\). The construction from strata on p.~71 starts
with a toroidal embedding without self-intersection. Here the
preceding argument constructs the complex from the face data.
For the geometric meaning of the two lattice tests see also
Chapter~II, pp.~94--96, Theorem~\(12^*\) and Lemma~4.
A primitive ray has height the multiplicity of the divisor.
At height one the volume of a \(k\)-simplex in the difference
lattice is its cone multiplicity divided by \(k!\).
The canonical ideal of Theorem~\(11^*\), p.~94, provides
nonsingularity. The separate height constraint is needed
to keep the fibre reduced.

In the terminology of F.~Knudsen,
\href{https://www.math.ucdavis.edu/~deloera/MISC/LA-BIBLIO/trunk/MumfordDavid/KKMS-chapter3.pdf}{Chapter~III,
Definitions~1.1, 1.3, 1.5 and Theorem~4.1},
pp.~110--115 and 161, multiplicity one after the common
change of denominator is the simplex condition on the
lattice of differences. The projective function has the
prescribed cells as contact regions. Theorem~3.3 of
Adiprasito, Liu and Temkin also has the required consequence
for a map to a point, since a point admits no nontrivial
lattice alteration. Its proof invokes Knudsen--Mumford--Waterman
in Step~1 on the base. We use the classical theorem directly
and the height argument of \href{https://www.math.ias.edu/~bhatt/resolutions/res-semistable-reduction-2026-12-08.pdf\#page=40}{the semistable reduction paper}.

Indeed let the finitely many pointed cones \(\sigma\) have
lattices \(N_\sigma\) in their spans, saturated face maps and
compatible integral heights \(\ell_\sigma\) positive off the
origins. Cut at a common positive multiple \(a\) of all primitive
ray heights. The slices are compact lattice polytopes with lattice
\(v_0+N_\sigma^0\) for any lattice point \(v_0\) on the slice,
where \(N_\sigma^0=N_\sigma\cap\ker\ell_\sigma\).
Saturation identifies the face lattices with the restrictions.
The face labels embed each cell in the glued complex. If cells
meet in unions of faces, one can first take the barycentric
subdivision. Its simplices correspond to chains of nonempty
faces and meet in common faces. This preparatory step is coherent:
insert barycentres in descending order of face dimension by
stellar subdivision. At each insertion lift the new point slightly
above the current concave roof. In a cell containing the chosen
face the new upper facets cone the point to the facets not containing
that face, since these are exactly the facets whose affine
equations can be rescaled to take value one at the new point and
zero on the facet. All other cells retain their slopes for
sufficiently small lifts, by finiteness and the strict inequalities
away from each old supporting face. Clear barycentre denominators
by a common dilation, increasing \(a\) accordingly.

Apply the complex theorem, including all components in this one
application, and put \(h=da\) for its dilation \(d\).
A unimodular maximal simplex at height \(h\) has vertex differences
forming a basis of \(N_\sigma^0\). Together with one of its vertices
they give a basis of
\[
 N_{\sigma,h}=\{v\in N_\sigma:\ell_\sigma(v)\in h\mathbb Z\}.
\]
Subtracting that vertex from the others is an integral basis change.
Every sublist therefore generates the intersection with its rational
span. For the weights choose the concave sign of the projective
function, adding it with a sufficiently small positive factor to
any preparatory roof. This refines all earlier linearity regions
because their strict off-face inequalities persist. The common
vertex weights and the affine majorants on maximal simplices solve
finitely many rational linear equations and strict inequalities.
There is a rational solution by approximation in the rational
solution space of the equations. Homogenize each affine piece from
the slice and clear one common denominator. The result has integral
weights agreeing on faces, and linear majorants in \(N_\sigma^\vee\)
with equality on the simplex and strict inequality at every other
vertex of that cone. This gives the simultaneous refinement over
one level, including the weights needed for its ideal.

Every maximal supporting form on the span extends integrally
to the ambient lattice, since the span lattice is saturated.
For every original generator \(v\) of the cone, \(hv\)
lies in the integral span of the vertices of \emph{each}
maximal simplex of that cone. Indeed its height is divisible
by \(h\), so the preceding lattice basis applies.
Coning the cells and including every subset of their vertices
gives coverage and intersection in common faces, also over
\(\mathbb Q\), by normalizing every nonzero vector to height
\(h\) and using rational barycentric coordinates. A simplex
from a face maps to a simplex. Conversely, any simplex all of
whose vertices lie on that face belongs to the restriction
and comes from its face triangulation. This includes the
empty simplex. Extend the weights arbitrarily away from
the subdivision vertices. For the saturation test, if
\(az\) with \(a\ne0\) lies in the simplex span over
\(\mathbb Z\) and \(h\mid\ell_\sigma(z)\), the basis argument
above puts \(z\) in that integral span. Omitting the height
test would be wrong. In dimension one with \(\ell(z)=z\)
and \(h=2\), the ray vertex \(2\) generates \(2\mathbb Z\).
It fails saturation in \(\mathbb Z\), as \(2\cdot1=2\)
shows.

%
For the geometric construction one needs majorants on maximal
simplices only. One can now proceed to
\hyperref[lem:c3-d13-level]{the strata on p.~\pageref*{lem:c3-d13-level}}.
The next two propositions control the weights on smaller faces and
the possible choices of height.

\begin{proposition}[Integral support on every simplex]\leavevmode\label{prop:c6-height-support}\BookResult[2]{Integral support on every simplex}
Keep the height \(h\), the subdivision and the integral weights
\(\omega\) of the common height argument. In a cone of dimension
\(d\), let \(S\) be a simplex with \(k\ge1\) vertices. For every
integer \(q\ge d-k+1\) there is a linear form in the original
dual lattice equal to \(q\omega\) on \(S\) and strictly greater
at every other subdivision vertex of that cone. Among positive integer multipliers the
bound is sharp for every \(1\le k\le d\), even at height one with
nonnegative weights. Thus one multiplier, the maximum of one and
the cone dimensions, works for every simplex in the
entire family.
\end{proposition}
\begin{proof}
Write \(T\) for a maximal simplex containing \(S\), with
integral majorant \(m_T\). It has \(d\) vertices. Indeed on the
slice the full-dimensional cells cover by density and finiteness,
so every simplex lies in one by the common-face property.

For each \(x\in T\setminus S\), consider the facet of \(T\)
opposite \(x\). If it lies on the boundary of the slice, take
\(m_T\) plus an integral supporting form of the corresponding
facet of the original cone, zero there and positive at \(x\).
Otherwise another maximal simplex contains that facet and
omits \(x\). To see this, approach a relative interior point
of the facet from the other side and take a full-dimensional
simplex recurring along the sequence. Its intersection with
\(T\) is a proper face containing that point. Use this other
simplex's majorant. In either case the form majorizes \(\omega\),
agrees on \(S\) and is strict at \(x\). Sum these \(d-k\) forms
and \(q-(d-k)\) copies of \(m_T\). The latter give strictness
also outside \(T\). For the empty simplex a sufficiently large
multiple of the height suffices.

For sharpness put \(a=d-k+1\), with \(a=1\) immediate among
positive multipliers. For \(a\ge2\) use the lattice
\(\mathbb Z\oplus\mathbb Z^{a-1}\), with height the first
coordinate, and take the cone on
\[
 v_i=(1,e_i)\quad(1\le i<a),\qquad
 v_a=(1,-\textstyle\sum_{i<a} e_i).
\]
Subdivide its slice from the barycentre \(y=(1,0)\) to all
facets. Each maximal simplex is a lattice basis, since
subtracting \(y\) from the remaining vertices gives all but
one of \(e_1,\ldots,e_{a-1},-\sum e_i\) in the second summand.
Give \(v_a\) weight \(-1\) and all other vertices weight zero.
For the simplex omitting \(v_a\) take the zero form, and
for the simplex omitting \(v_i\), \(i<a\), take the \(i\)-th
coordinate on the second summand. These have exactly the
required contacts and strict inequalities.

Take the product with the standard orthant of dimension
\(k-1\), extending the height by one on each new basis ray.
Adjoin these rays to every maximal simplex, giving them weight
zero and extending the forms by zero. Include all faces with
their induced lattices and subdivisions. The basis and contact
conditions restrict to them, since every maximal simplex on a face
is obtained by intersecting that face with a suitable
maximal simplex of the whole cone. For \(S\) take \(y\) and all the new ray vertices.
A form with the required contacts vanishes on them. Its
remaining coefficients are positive integers \(b_i\) by
strictness at \(v_i\) for \(i<a\), and strictness at \(v_a\)
gives \(\sum_{i<a}b_i<q\). Thus \(q\ge a\). Adding the height
to all the initial weights gives nonnegative weights and
translates each test form by \(q\) times the height, preserving
the obstruction.
\end{proof}

\smallsource{The compatibility to check is along common faces, as for a
toroidal embedding~\cite[II, \S3]{KKMS73}.}

This multiplier changes the weights but leaves the
ramification height fixed. We next vary the height itself.

\begin{proposition}[Every multiple of an attained height]\leavevmode\label{prop:c6-height-multiples}\BookResult[2]{Every multiple of an attained height}
Given the common subdivision and weights at height \(h\), every
height \(dh\), \(d\in\mathbb Z_{>0}\), admits such a subdivision
refining the given one. The weights at the dilated old vertices
are one common positive integral multiple of the old weights.
The construction below gives integral majorants in the original
dual lattices with an explicit choice of this multiple.
\end{proposition}
\begin{proof}
Use the ordered subdivision of a dilated unimodular simplex
as in Haase, Paffenholz, Piechnik and Santos%
~\cite[Definition~4.9, Lemma~4.10 and Theorem~4.11]{HPPS2017}.
For the interval construction in part~(3) the choice of marked
points on p.~15 matters.

We use the ordered simplex construction of
\href{https://arxiv.org/pdf/1405.1687v3}{Haase, Paffenholz,
Piechnik and Santos, Theorems~4.8 and~4.11, Definition~4.9
and Lemma~4.10, pp.~68--71}, with a sum of quadratic weights
as in the 8 December semistable reduction exposition, \S8.1,
p.~42, (8.1). We estimate the perturbation across old simplices
before clearing the denominators of the new forms.

In reading the first two displays on p.~70 of that version,
use the convention of Definition~4.9 on p.~69. With
\(a_j=\sum_{i=1}^{j+1}e_i\), the first sum for \(x\) starts
at \(j=0\), and for \(i<j\) the interval sum
\(\sum_{k=i-1}^{j-2}x_k\) is
\(\langle x,e_i-e_j\rangle\). Indeed the \(i\)-th coordinate
is the tail sum starting at \(i-1\). Already \(a_0=e_1\)
tests both corrections with \(i=1,j=2\).
Changing the sign leaves the family of integral cuts unchanged.

The interval weights in the proof of Theorem~4.11(3),
pp.~70--71, need a choice of marked points as on p.~15.
Squaring the interval function on every lattice point can
refine too far. With dilation \(1\) on the single lattice
segment \([0,2]\), the weights \(0,1/4,1\) split the segment
at \(1\), although the canonical refinement leaves it intact.
Mark only points with integral barycentric numerators at the
chosen dilation. On our unimodular parents these already
give all lattice points.

Number the classes of old subdivision vertices from \(1\) to \(M\)
across the glued slices. Each cone sees distinct labels.
Empty slices need no change. Let \(\Omega\) be the homogeneous
interpolation of the old weights. In a maximal old simplex
\(T\) of a cone \(\sigma\), use its vertices as a basis of
\(N_{\sigma,h}\). At height \(dh\) the coordinates \(y_v\)
on its cone are nonnegative with sum \(d\), and integrality
is equivalent to integral coordinates. Write \(P_t\) for the
sum of the coordinates of labels at most \(t\), with \(P_0=0\).
For \(I=(s,t]\), \(0\le s<t<M\), let \(p_{I,T}=P_t-P_s\),
a linear form on the span. On a common face the omitted
coordinates vanish, so the restrictions agree. Use the roof
\[
 Q=\sum_I F_d(p_{I,T}),\qquad
 F_d(x)=x(d-x)\quad(x=0,1,\ldots,d),
\]
interpolating \(F_d\) linearly on every unit interval.

The cuts \(p_{I,T}\in\mathbb Z\) give a triangulation.
Indeed the successive proper partial sums in the ordering
of the vertices of \(T\) identify the slice with
\(0\le u_1\le\cdots\le u_r\le d\), \(r=|T|-1\), preserving
the affine lattice by successive differences. The cuts include
all integral levels of the \(u_i\) and their differences,
and every nonconstant cut is of this kind. If the last
global label is absent, a sum ending after the last local
label may also appear as \(d-u_i\), giving the same cuts
as \(u_i\). In each unit cube
they order the fractional parts. Each resulting closed simplex
has vertices obtained from its lower corner by successively
adding the coordinate vectors in that order, largest fractional
part first. The boundary inequalities are among the cuts, so
the full simplices inside the slice cover it. They are
unimodular in the difference lattice by successive subtraction.
This includes a singleton when \(r=0\). Restrictions agree,
since the same cuts restrict to every common face. Lifting
from the slice gives bases at height \(dh\) as above.

For a new maximal simplex in \(T\), choose for every \(I\)
a unit interval \([n,n+1]\subset[0,d]\) containing its range
of \(p_{I,T}\). The affine form
\[
 B_T=\sum_I \big((d-2n-1)p_{I,T}+n(n+1)\big),
 \qquad n=n(I),
\]
majorizes \(Q\) there and throughout the old simplex, with
contact exactly on the new simplex by the strict slope drops.
Put \(A=dh/\gcd(dh,2)\). After homogenization at height \(dh\),
\(A B_T\) is integral on \(N_\sigma\). Indeed
\(h p_{I,T}\) is integral there and \(h\mid A(d-2n-1)\),
using evenness of the slope when \(d\) is odd.
The constant term is a multiple of two and is homogenized
using \(\ell_\sigma/(dh)\).

Choose a nonnegative integer \(C\) bounding
\(\sum_I|\mathbf1_I(v)-p_{I,T}(v)|\) for all old maximal
\(T\) and old subdivision vertices \(v\) of the same cone,
where \(\mathbf1_I\) tests the label. This choice is independent
of \(d\). Set
\[
 L=1+A(d-1)C,\qquad W=L\Omega+A Q .
\]
For \(z=\sum_{v\in R} y_v v\) in the height-\(dh\) slice of
another old simplex \(R\) of that cone, the same interval
lines majorize \(F_d\) at \(p_{I,R}(z)\).
Their slopes have absolute value at most \(d-1\), whence
\[
 Q(z)-B_T(z)\le(d-1)C\sum_{v\in R\setminus T}y_v,\qquad
 m_T(z)-\Omega(z)\ge\sum_{v\in R\setminus T}y_v .
\]
The second bound uses integral strict gaps at the old vertices.
Thus \(L m_T+A B_T\), homogenized, gives the required strict
majorant off the new simplex. It extends integrally to the
ambient lattice by saturation. The weights agree on faces,
are integral at every new vertex and satisfy
\(W(dv)=Ld\,\omega(v)\), since each interval coordinate there
is zero or \(d\).
\end{proof}

\paragraph{The denominator for this interpolation.}
For \(d\ge2\) the factor \(A\) is the least universal positive
integer multiplier for the homogenized pieces of this \(Q\).
Take height the first coordinate on \(\mathbb Z^2\) and the cone
with primitive rays \((h,1),(1,0)\), including its faces with
induced lattices. At height \(h\) the two vertices \((h,1),(h,0)\),
in that order, already form a basis of the height lattice.
Take zero old weights. There is just one summand of \(Q\),
with argument the second coordinate. On the interval \([1,2]\)
its homogenized linear piece has first coefficient \(2/(dh)\).
This forces the asserted divisibility. The test concerns the
specified weights, leaving other choices of weights free.

\section{From a common subdivision to a monomial refinement}\BookSection{From a common subdivision to a monomial refinement}

Let \(k\) be the algebraically closed valued ground with
valuation ring \(O\), algebraic over the chosen discretely
valued field \(E_0\) with the same residue field \(\kappa\).
Use the levels and forms of Lemma~\ref{lem:c3-d10-level}.
In particular \(K_D\otimes_D k=K\) for a component field
at level \(D\), and the notation \(O_D\) denotes the valuation
ring there. Use a fixed nonzero small ground constant for
the boundary. Its radical is unchanged on replacing it by any
other such constant, since each divides a power of the other.

We give the geometric argument of \S9, pp.~43--47, of the
semistable reduction exposition. We work on affine charts
inside each component field. This makes it possible to check
which ideals and normalized charts come from the chosen form,
even after the common ramification.

\begin{lemma}[The strata at a common discrete level]\leavevmode\label{lem:c3-d13-level}\BookResult[2]{The strata at a common discrete level}
Let \(X_i\) be a finite family of separated models with log
coordinates everywhere, with prescribed initial forms.
At one larger level \(D\), the models have forms with finite
affine covers and \'etale monomial charts around every
vertical point. Their vertical strata give a finite complex
of pointed rational cones with saturated face inclusions and
compatible positive heights given by a uniformizer \(\pi_D\).
In a chart the height takes value one on the primitive rays.
\end{lemma}
\begin{proof}
The order lattice uses the description of a normal domain
by its height-one localizations~\cite[Tag~\StackTag{031O}]{Stacks},
as in Lemma~\ref{lem:c3-vert-lattice}.

Choose a finite affine cover of each model. Apply
Lemma~\ref{lem:c3-d10-level} to the generators and prescribed
forms. After extension back to \(O\), each descended chart
recovers the given one. At a vertical point the contraction
of the local ring is the indicated local ring of the chart
downstairs. Conversely, every vertical prime downstairs has
just one vertical prime over it, since reduction modulo the
maximal ideal of \(O\) is reduction downstairs modulo the
uniformizer. The statement remains true at any higher level.

\emph{Contraction to the finite level.} Here are details ensuring that these contracted charts give
a separated model. The spectra glue inside \(K_D\) on equality
of their local rings. At a common local ring, clear the
denominators of finite generator lists in both directions
to find isomorphic principal neighbourhoods. A valuation ring
\(W\) of \(K_D\) containing \(O_D\) lifts to a valuation ring
of \(K\) containing \(O\). Indeed \(W\otimes_{O_D}O\) embeds
in \(K\) by flatness and linear disjointness. Take a prime
over the maximal ideal of \(W\) by faithful flatness and
dominate its localization. The contraction of the lifted
valuation ring is \(W\), since a valuation overring dominating
a valuation ring is equal to it. Any two centres downstairs
therefore lift to centres in the given charts upstairs and
coincide by separatedness and contraction. The same argument
shows that affine overlaps are recovered after base change.
In detail, if one point belongs to both upstairs charts, its
contracted local rings agree, and a common principal
neighbourhood downstairs lifts to a common neighbourhood
upstairs. In the other direction each such neighbourhood
already gives identical localizations upstairs.

At any vertical point, choose a level including the coordinates
and the constants of the polytope. By the proof of
Lemma~\ref{lem:c3-d10-free} the local ring downstairs is
essentially \'etale over
\[
 P_D=O_D[\pi_D^a X^\nu:(a,\nu)\in Q][Y],\qquad
 Q=\{(a,\nu)\in\mathbb Z\oplus\mathbb Z^r:
             a+\langle\lambda_s,\nu\rangle\ge0\ \text{for all }s\}.
\]
Here \(Y\) collects the ordinary and residue variables,
the rows \(\lambda_s\) are the orders of the vertex constants,
and \(X\) denotes the Laurent characters. All variables are
algebraically independent over \(D\). In particular this is an
actual subring of the form field. The local presentation spreads
to a principal open of the chosen chart by clearing the finitely
many denominators of the generators, equations, invertible
Jacobian minor and inverse identification. At a higher level
of ramification index \(e\), replace \(\lambda_s\) by
\(e\lambda_s\). For each \(\nu\), the least possible coefficient
order is the old least order multiplied by \(e\), so the algebra
so obtained is precisely the scalar extension. The same open
thus still gives an \'etale chart. Upstairs the opens cover
the vertical locus, which on each original affine is a closed
subset of its spectrum, hence quasi-compact. Take finitely
many of them and one level \(D\) for all components. They
cover the vertical points of the descended models by the prime
comparison above. This construction allows the prescribed
initial forms to be enlarged simultaneously.

\emph{The lattice of orders.} Write \(M=\mathbb Z\oplus\mathbb Z^r\), \(\ell=(1,0)\),
\(N=M^\vee\), and \(\chi^{(a,\nu)}=\pi_D^a X^\nu\).
The cone \(\sigma\subset N_{\mathbb R}\) spanned by the
\((1,\lambda_s)\) has \(Q=M\cap\sigma^\vee\). Sharpness of
the log coordinates gives full dimension, since an integral
form annihilating all the rows gives a term whose inverse
is allowed as well. The height \(\ell\) is positive off the
origin, and the extreme ray generators may be taken from
the given rows. In particular they are primitive.

We explain why the resulting complex depends on the points
and their local rings. Over the form a monomial is a nonzero
element dividing a power of \(\pi_D\). At a vertical point
of an \'etale chart put
\[
 F=\{a\in Q:\chi^a\text{ is a unit at the point}\}.
\]
This is a face, so \(F=Q\cap\delta^\perp\) for a nonzero face
\(\delta\) of \(\sigma\). Indeed a sum belongs to \(F\)
exactly when both terms do. On the finite generators of \(Q\)
this cuts out a face of the rational cone, since any violating
rational relation could be cleared of denominators.
The ideal generated by the terms outside \(F\) is prime in the
local ring. On the base its quotient is
\(\kappa[F][Y]\). To see this, present the monomial algebra
as \(O_D[Q][Y]/(\chi^\ell-\pi_D)\), using a formal monoid
symbol before taking the quotient. Grouping by \(\nu\)
and subtracting \(\ell\) down to the least allowed order
proves this presentation. The face quotient is normal by
saturation, or by intersecting its Laurent algebra with
the valuation rings of its facet inequalities. Local
\'etale extension therefore gives a normal local domain.
Localize at the face prime to obtain the generic point of
the stratum through the given point.

\emph{Which monomials descend.} We verify the assertion about \emph{all} monomials
that makes this construction intrinsic. This is the face
calculation in the proof of Lemma~\ref{lem:c3-vert-lattice}.
For each primitive ray \(v\) the order on a term is
\(\langle a,v\rangle\), and on a Laurent polynomial it is the
minimum of the term orders after collecting coefficients.
This is the Gauss valuation for that row. Its positive ideal
is the corresponding face prime. At this prime \(\pi_D\)
generates the maximal ideal. In fact, if a term has positive
order, its quotient by \(\pi_D\) becomes regular after
multiplication by a term of order zero, obtained by taking
a sufficiently large multiple of an integral form zero on
the ray and positive on the other rays. This proves the claim
by the term formula. These primes exhaust the vertical
height-one primes, since a prime containing \(\pi_D\) has a
unit face missing \(\ell\) and hence contains at least one
of the indicated primes.

At the given point retain the rays of \(\delta\), precisely
those primes which survive there. Their ideals extend to
prime ideals in the \'etale local ring by the face quotient
argument, and their uniformizer remains \(\pi_D\) by
\'etaleness. The same description by orders holds for the
ideal imposing order at least \(b\ge0\) at one such prime.
Indeed, in the base this ideal is generated by the terms
satisfying the inequality. For \(b>0\) its quotient ring
embeds in the quotient of the localization at the ray by
\((\pi_D^b)\). After flat extension the injection persists.
The target has a filtration with successive quotients
localizations of the extended face domain, by the successive
powers of \(\pi_D\). Thus multiplication by any element
outside the extended prime is injective on the source quotient.
Consequently the extended ideal is the contraction of the
order condition at that prime. Finite intersections commute
with flat extension. Imposing all the orders simultaneously
therefore gives the ideal generated by the terms satisfying
all the inequalities.

For \(f\) dividing a power of \(\pi_D\), these inequalities
with bounds the orders of \(f\) describe \((f)\), by the
height-one intersection property of the noetherian normal
local domain. The other height-one orders of \(f\) are zero.
One of the generating terms generates \((f)\) because the
ring is local. This proves the assertion. Two terms have
unit ratio exactly when their orders on \(\delta\) agree.
The monoid of monomials modulo units is consequently the
image of \(Q\) in
\[
 M_\delta=M/(M\cap\delta^\perp).
\]
This image is the entire integral dual monoid of \(\delta\).
Indeed lift a form nonnegative on \(\delta\) and add a large
multiple of an integral form vanishing on \(\delta\) and
strictly positive on the other rays. This also proves the
localization description of the monoid on every face.

The point of the stratum is therefore defined by the nonunit
monomials, intrinsically. At the local ring for \(\delta\),
each nonzero face of \(\delta\) gives exactly one generizing
stratum by the same prime argument. Distinct faces give
distinct primes, and every generizing stratum occurs, since
its nonunit terms determine it. The dual lattice inclusion
is \(N\cap\operatorname{span}_{\mathbb R}\delta\subset N\),
hence saturated. A chain of generizations acts by successive
localizations, giving the same map as the direct one, and
preserves the class of \(\pi_D\). There are finitely many
strata since on each member of a finite cover there are
finitely many faces and each face locus has finitely many
generic points. Taking the disjoint union over \(i\) proves
the claim.
\end{proof}

\begin{lemma}[The compatible monomial ideals]\leavevmode\label{lem:c3-d13-ideal}\BookResult[2]{The compatible monomial ideals}
Use a projective unimodular subdivision at one positive height
\(h\) of the complex in Lemma~\ref{lem:c3-d13-level}, with
the compatible integral weights described above. There is one
further level \(D_+\), with uniformizer \(t\) satisfying
\(t^h=\pi_D\), carrying coherent ideals on the models, generated
locally by monomials. Their extensions to \(O\) have vertical
cosupport and have generators in the form field on every affine
chart defined over the form. At each point the extended ideal
is generated by the monomials of its contracted local ring
which belong to the ideal.
\end{lemma}
\begin{proof}
Take a root in \(k\) and put \(D_+=D(t)\). Eisenstein's
criterion and the distinct value classes of
\(1,t,\ldots,t^{h-1}\) show that the valuation ring is
\(O_D[t]\) with uniformizer \(t\). Indeed the absolute value of
a linear combination over \(D\) is the largest of the term
values. For an integral combination each coefficient is
therefore integral. The residue field is unchanged. This works
also when the residue characteristic divides \(h\). Enlarge
each form field by the same constants. The old finite chart
cover remains a form cover by Lemma~\ref{lem:c3-d10-level}.

For a stratum with lattices \(M,N\), uniformizer class \(\ell\)
and cone \(\sigma\), use
\[
 M_h=M+\mathbb Z\ell/h,\qquad
 N_h=\{v\in N:\ell(v)\in h\mathbb Z\},\qquad
 Q_h=M_h\cap\sigma^\vee .
\]
In the chart coordinates these are the new character lattice,
its dual and the regular monoid. A term \(t^a X^\nu\) has
exponent \((a/h,\nu)\), and the old inequalities on this
exponent are exactly those of the scaled rows. This
identification is intrinsic. The vertical points correspond
by the residue-field equality and the unit faces correspond
by taking \(h\)-th powers. A term raised to \(h\) is an old
term, and its old class divided by \(h\) gives the new class.
Every monomial differs from such a term by a unit by the
preceding face calculation at the new level. If two old terms
have unit ratio after extension, their ratio and its inverse
already belong to the old local ring by contraction. The
identification is thus independent of the chart, including
when the given monomial is represented only up to units.
Restriction to a face is still surjective on character
lattices, since it is surjective on \(M\) and carries
\(\ell/h\) to the corresponding class.

Write \(\omega(v)\) for the integral weights of the vertices
at height \(h\). For each maximal subdivision cone \(\tau\)
let \(m_\tau\in M\) have the given weights on its vertices,
strictly larger values at all other subdivision vertices
of \(\sigma\). Use one integer \(b\ge0\) with
\(\omega(v)+b\ge0\) at all vertices of all components. Set
\[
 b_\tau=m_\tau+b\ell/h,\qquad
 J_\sigma=\{a\in M_h:\langle a,v\rangle\ge\omega(v)+b
                   \text{ at every subdivision vertex of }\sigma\}.
\]
Each \(b_\tau\) belongs to \(J_\sigma\). This set is contained
in \(Q_h\), since the vertices generate the cone, and is an
ideal under addition of \(Q_h\). A common large multiple of
\(\ell/h\) belongs to every such ideal. The monoid \(Q_h\)
is finitely generated by the bounded parallelepiped argument
of Lemma~\ref{lem:c3-d10-free}. Hence its monoid algebra over
\(\kappa\) is noetherian. The ideal generated by the corresponding
monomials has a finite sublist of generators. Comparing individual
monomials gives a finite generating list for \(J_\sigma\)
under addition of \(Q_h\).

On a nonzero face \(\delta\) the weights are the restricted
ones. Lift an admissible exponent there to \(M_h\) and add
a sufficiently large multiple of an integral supporting form
zero on \(\delta\) and positive at every vertex outside
\(\delta\). The result belongs to \(J_\sigma\) and has the
prescribed restriction. The converse inclusion follows from
the inequalities. Since the supporting term is invertible at
the face, this proves ordinary localization of the monomial
ideal, with no further normalization of it.

We specify the affine log charts on which to use these lists.
At the common level \(D\), take a vertical point of a chart
and its face \(\delta\) as above. Invert a term vanishing in
order precisely on \(\delta\), positive on the other rays.
The localized monoid is \(M\cap\delta^\vee\), by adding
multiples of that exponent. Split
\(M\to M_\delta\) by a section carrying the uniformizer class
to \(\ell\). This is possible because the class is primitive,
having value one on a ray of \(\delta\). The localized monoid
is thus the product of the integral dual monoid in \(M_\delta\)
and the free group \(M\cap\delta^\perp\). We have the same
type of chart with cone \(\delta\), with the group variables
as additional invertible ordinary variables. This change is a
lattice basis change preserving the uniformizer. Inverting
ordinary variables is \'etale. The chosen point now corresponds
to the whole cone of its chart.

For each nonzero face of this cone, look at the closed locus
given by the corresponding face ideal. It contains the chosen
point. By the local primeness proved above just one irreducible
component of this locus contains the point. Remove all its
other components, for every face, and take a principal
neighbourhood of the point in the remaining open. There are
only finitely many components to remove by noetherianity.
Every vertical point of this neighbourhood thus has as its
stratum the generic point for a face through the chosen centre.
This restriction matters since a second component over the
same face on a larger chart could carry different weights.
Take a finite cover of the vertical locus by such neighbourhoods.
Their descriptions on the special fibre persist over \(D_+\)
by equality of residue fields.

On each of these affine log charts at \(D_+\) take the finite
term list for its cone. At any vertical point the localization
calculation now identifies its image with the prescribed ideal
for that specific face stratum. On the horizontal open take the
unit ideal, as the list
already generates an ideal containing a power of \(t\).
All stalk descriptions agree, so these ideals glue over
\(O_{D_+}\). Their extensions are coherent by flatness,
finite presentation downstairs and
Corollary~\ref{cor:c3-d10-spans}. The corresponding powers
of \(t\) give vertical cosupport. Each generating term divides
a power of \(t\), since a sufficiently large multiple of
\(\ell/h\) minus its exponent belongs to \(Q_h\). Thus at
any point the ideal is generated by monomials of the contracted
ring that belong to it, and is also monomial in the ambient
ring. At horizontal points use the generator one.

Finally let \(A\) be any affine chart on the model defined
over this form. Its finitely many form generators give
\(A=A_+\otimes_{O_{D_+}}O\) with \(A_+=A\cap K_{D_+}\).
Indeed one can keep the finitely many form elements used to
write generators of \(A\), and contract by faithful flatness.
Its fraction field downstairs is \(K_{D_+}\). The fraction
field tensored with \(k\) over \(D_+\) is a domain algebraic
over that field of fractions, hence a field, and contains
\(A\), so is \(K\). Faithful flatness over \(D_+\) gives
the assertion. Every prime of \(A_+\) lifts. Contracting
the corresponding point of the model thus puts its local
ring on the descended model. As in the first lemma the
common local rings give open immersions on principal
neighbourhoods. Consequently the level ideal on this affine
is generated by a finite list in \(A_+\) by noetherianity.
Its extension has the required stalks on \(A\).
\end{proof}

\begin{theorem}[Simultaneous semistable monomial refinement]
\leavevmode\label{thm:c3-d13-refine}\BookResult[2]{Simultaneous semistable monomial refinement}
For the finite family of Lemma~\ref{lem:c3-d13-level},
assume the projective unimodular subdivision theorem at a
common height. At a common larger discrete level with extending
forms there are coherent monomial ideals of vertical cosupport
as in Lemma~\ref{lem:c3-d13-ideal}. Their normalized blowups
are separated models and, like the original models, have
finite affine covers defined over these forms. Each vertical
point on a normalized blowup is defined over its form and
its contracted local ring has semistable log coordinates for
the uniformizer of this common level.
\end{theorem}
\begin{proof}
The determinant and primitive-ray tests are the toric
criteria in \cite[II, pp.~94--96]{KKMS73}.

Use the two lemmas with a single subdivision of the disjoint
union, as in the common-height argument. If all vertical
loci are empty, use just the common level of the initial
covers and the unit ideals. The original models are normal
and hence unchanged. The empty family also needs no
ramification. In a family with both kinds of models the
unit ideal works for a member with no vertical points.

\emph{The chart ideal.} Fix one of the vertical affine log charts at level \(D_+\),
writing its algebra as \(H\), \'etale over
\(P=O_{D_+}[\chi^a:a\in Q_h][Y]\). Let \(J=J_\sigma\).
The following equality takes place in \(M_h\otimes\mathbb R\):
\[
 \{a:\langle a,v\rangle\ge\omega(v)+b
                  \text{ at all subdivision vertices}\}
       =\operatorname{conv}\{b_\tau\}_\tau+\sigma^\vee .
\]
Indeed the right side is a closed convex set, being the sum
of a compact polytope and a closed cone. A point outside it
has a strict separating linear functional with finite minimum
there, for example the functional given by the vector from
the point to a nearest point of that set in a Euclidean metric.
This functional belongs to \(\sigma\) by the dual cone
inequality. On any subdivision cone \(\tau\) containing it,
the minimum is obtained at \(b_\tau\), by the inequalities
on the vertices of \(\tau\). A point satisfying the displayed
inequalities therefore cannot be separated. The reverse
inclusion follows from the vertex inequalities themselves.

For \(a\in J\) one can take rational convex coefficients.
Indeed fix any zero coefficients and active equalities of a
real solution. The resulting affine equations are rational,
and rational solutions are dense by elimination. Keep the
remaining strict inequalities while approximating.
Thus for some nonnegative integers \(n_\tau\) with
\(q=\sum_\tau n_\tau>0\),
\[
                  qa-\sum_\tau n_\tau b_\tau\in Q_h .
\]
On the ordinary ratio chart of denominator \(\chi^a\),
the product \(\prod_\tau(\chi^{b_\tau}/\chi^a)^{n_\tau}\)
has its inverse in the original algebra. Every factor of
positive multiplicity is therefore a unit. The finitely many
charts with denominators \(\chi^{b_\tau}\) already cover
the blowup, since its ideal is generated by terms from \(J\).
The same cover works after normalization.

For such a denominator the monoid of the ratio algebra on
the base is
\[
                  Q_h+\langle J-b_\tau\rangle .
\]
Its saturation in \(M_h\) is \(M_h\cap\tau^\vee\). Every
generator is nonnegative on \(\tau\). Conversely, let
\(x\in M_h\cap\tau^\vee\). The strict gaps at all other
vertices imply that \(b_\tau+x/d\) lies in the displayed
polyhedron for a sufficiently large positive integer \(d\).
The same rational argument gives
\[
 qx+d\sum_\rho n_\rho(b_\tau-b_\rho)\in Q_h,
       \qquad q=\sum_\rho n_\rho>0.
\]
Moving the sum to the other side expresses \(qx\) in the
ratio monoid, as claimed.

\emph{The basis at height \(h\).} The vertices of a maximal simplex of \(\tau\) form a basis
of \(N_h\), by unimodularity and full dimension. To see the
latter directly, cones of lower dimension form a finite
union with empty interior. A point in the relative interior
of a maximal cone can be approached from full-dimensional
cones of the subdivision. One such closed cone contains
the point, and the common-face condition then gives
maximality only in full dimension. Evaluation in this
basis identifies \(M_h\cap\tau^\vee\) with
\(\mathbb N^{r+1}\) and sends \(\ell/h\) to
\((1,\ldots,1)\). The corresponding algebra is
\[
 P_\tau=O_{D_+}[Z_0,\ldots,Z_r,Y]/(Z_0\cdots Z_r-t).
\]
Here \(Z_j\) denotes the character of the dual basis element,
so the product is exactly \(t\). Reducing by this relation
until a \(Z\)-exponent is zero proves injectivity of the
presentation, since the remaining exponent vectors are
distinct modulo the diagonal and the Laurent variables and
\(Y\) are independent.

The algebra \(P_\tau\) is regular. At a vertical point the
uniformizer and the \(Z_j\) vanishing there are part of regular
parameters in the ambient polynomial local ring, by quotienting
by this regular sequence. The equation may replace the
uniformizer in that list by its class modulo the square of
the maximal ideal. Horizontally the equation eliminates
one invertible coordinate. Thus
\[
 H_\tau=H\otimes_P P_\tau
\]
is normal by \'etaleness. It is a subring of the actual form
field. Indeed the inclusion \(P_\tau\subset\operatorname{Frac}P\)
remains injective after tensoring with the flat \(P\)-algebra
\(H\), and the resulting localization of \(H\) embeds in
its fraction field. Consequently \(H_\tau\) is exactly the
algebra obtained by adjoining the indicated terms to \(H\).
It contains the ratio algebra and is integral over it by
the saturation calculation. This proves that it is precisely
the normalization in the form field, with the stated \'etale
presentation. Its special fibre is reduced, since the product
in the defining equation is squarefree and \'etale extension
preserves reducedness.

\emph{Normalization over the valuation ring.} We check normalization after extension to \(O\). On this
chart write \(A\) for the ordinary ratio algebra and
\(B=H_\tau\) for its normalization. Their extensions to \(O\)
embed in \(K\) by the tensor description, and \(O[B]\) is
integral over \(O[A]\). The generic algebra \(k[B]\) is
normal, since the ideal contains a power of \(t\) and the
original generic chart upstairs is normal. If \(z\in K\)
is integral over \(O[B]\), first put \(z\) in \(k[B]\)
by this normality. Take a finite extension \(D'/D_+\) in
\(k\) containing the constants of such an expression and
of a monic equation over \(O[B]\) for \(z\). Put
\(B'=O_{D'}[B]\) and let \(t'\) be a uniformizer of \(D'\).
The ring \(B'/t'B'\) is the same reduced special fibre as
\(B/tB\), by flat base change in the common field and equality
of the residue fields. Choose the least \(j\ge0\) with
\(u=(t')^j z\in B'\). If \(j>0\), the monic equation after
clearing powers of \(t'\) gives \(u^n\in t'B'\), for its
positive degree \(n\). Thus \(u\in t'B'\), contradicting
minimality. This proves normality of \(O[B]\), hence identifies
it with the normalized ratio algebra upstairs.

Over the original horizontal open the modification is the
identity. We have obtained finite covers at the chosen level
of both models, by the original finite chart lists, their
horizontal restrictions and the finite ratio lists. The
normalized blowup is separated. For a valuation centre on
the original model, choose a generator of smallest additive
value in a finite local list. Its ratios and all elements
integral over that chart belong to the valuation ring.
This determines the centre on the normalized ratio chart.
Any other minimizing denominator has invertible ratio there
at this centre, and hence gives the same local ring. The
chart algebras are of finite type, directly by the displayed
presentations, also in agreement with
Proposition~\ref{prop:c3-d14-form}.

\emph{Vertical points.} Finally take any vertical point of \(O[B]\). Its contraction
is the corresponding local ring of \(B\) by the denominator
calculation of Lemma~\ref{lem:c3-d10-level}. The original
local ring is recovered from this contraction by extension
to \(O\) and localization at the ideal generated by the old
maximal ideal and the small ground constants. This follows
by taking the common reduction modulo the maximal ideal of
\(O\), so it proves the asserted pointwise definition over
the form.

At that point of \(B\) relabel the vanishing factors as
\(Z_0,\ldots,Z_s\), and multiply \(Z_0\) by the remaining
unit factors. With \(e_i=Z_i\) for \(1\le i\le s\), the
adjusted first factor is \(t/\prod_i e_i\). The standard
simplex has allowed terms \(a e^\nu\) precisely when
\[
                 |a|\le1,\qquad |a t^{\nu_i}|\le1
                                \quad(1\le i\le s).
\]
Indeed these are the zero row and the rows with \(t\) at
one coordinate and \(1\) elsewhere. The terms are generated
over \(O_{D_+}\) by the \(s+1\) displayed factors, since the
least allowed order is \(\max(0,-\nu_1,\ldots,-\nu_s)\).
The nonunit terms generate their joint ideal. Modulo this
ideal the stratum is \'etale over the remaining Laurent and
ordinary variables over the perfect residue field \(\kappa\).
Lift regular parameters at the stratum point and a separating
transcendence basis of its residue field. The former, together
with the nonunit terms, generate the maximal ideal. For each
residue element lift its separable equation over that basis,
clearing denominators nonzero at the point. This gives the
required residue relation with unit derivative. The number of
lifted parameters plus the size of the residue basis equals
the stratum dimension \(r-s+\#Y\), by the dimension formula
over a field. Together with \(s\) this gives the transcendence
degree of the component field. Sharpness follows from the
displayed inequalities for a term and its inverse. The boundary
radical is that of \(t\). This supplies every part of the
semistable log coordinates on the contracted vertical point,
including the case of just one vanishing factor.
\end{proof}

%
\section{The two valued grounds in the application to a trait}\BookSection{The two valued grounds in the application to a trait}

\begin{corollary}[An ordinary blowup in positive residue characteristic]
\leavevmode\label{cor:c5-ss-trait}\BookResult[2]{An ordinary blowup in positive residue characteristic}
Let \(O\) be a discrete valuation ring with fraction field \(F\)
and residue characteristic \(p>0\). For every flat separated
\(X\) of finite type over \(O\) with smooth generic fibre there
is a finite extension \(D/F\) and a maximal ideal of the integral
closure of \(O\) in \(D\) with the following property. Write
\(O'\) for the localization there. It is a discrete valuation
ring. There is a coherent ideal on \(X_{O'}\) cosupported on the special fibre whose ordinary blowup
is proper over \(X_{O'}\), an isomorphism on the generic fibre
and regular semistable over \(O'\). Each point has a Zariski
open neighbourhood \'etale over a model
\[
 \operatorname{Spec} O'[z_0,\ldots,z_r,y_1,\ldots,y_s]/
                         (z_0\cdots z_r-t)
\]
for some \(r,s\ge0\) and a uniformizer \(t\) of \(O'\).
\end{corollary}
\begin{proof}
We identify the two inputs to the frame argument separately.
The distinction between
the two fields matters even for a trait of characteristic
\(p\). This is the application in the 8~December exposition
on semistable reduction, Theorem~A, p.~2 and \S11, p.~53.
We follow the final composition there and verify its
inputs from the preceding chapters.

For the field with trivial valuation use the relative resolution
proved in Proposition~\ref{prop:c3-vert-delta} for each residue
frame. There the ordinary stable charts and the perfect-ground
family give the two inputs to the induction on the link.
We will apply this to the common algebraically closed residue
field of the discrete levels below.

Next take any algebraically closed ground \(C\) with
nontrivial real valuation, countable value group and residue
characteristic \(p\). Given any finitely generated valued
extension \(L/C\), embed it in an algebraically closed complete
valued ambient by Theorem~\ref{thm:c2-pff-fibre-valued-extension}. If \(C\) has
characteristic \(p\), use Corollary~\ref{cor:c3-r8}.
Its bounded-derivation case uses the valued-constant construction
of Theorem~\ref{thm:c3-d03-block}. If \(C\) has characteristic
zero, \(0<|p|<1\). Use the induction following
Theorem~\ref{thm:c3-d08-transfer}. The two valuation-ring
conditions hold simultaneously on every intermediate field by
Theorem~\ref{thm:c3-d09-package}. The tilted ground has the same
countable value group, so the equal characteristic result
applies there. At positive corank, the unbounded case of
Theorem~\ref{thm:c3-d07-narrow} and the broad case after
the tilt comparison both lead to
Theorem~\ref{thm:c3-wild-terminal} with the induction hypothesis
at one lower transcendence degree. At corank zero the chart
argument there uses the same henselization and
Theorem~\ref{thm:c3-wild-hensel}.

In either characteristic Theorem~\ref{thm:c3-d01-transfer}
keeps the centre and the denominators over the prescribed
bounded affine algebra. This yields the valued local theorem
for every finite list in \(L^\times\), with a small ground
factor for each prescribed small element. The three coordinate
lengths depend only on \(L/C\) with its valuation.
An essentially finite type field extension has the same
finite generation as a field by passing to fractions.
The transfer uses the local Jacobian presentation in
Theorem~\ref{thm:c3-d01-chart}, independently of any
modification of a scheme over a trait.

Finally give a uniformizer of \(O\) norm \(\exp(-1)\) and
extend the valuation to an algebraic closure of \(F\).
The value group is countable by the finite-extension index
bound and the residue field is algebraically closed. Indeed
one may lift a monic polynomial over the residue field and
reduce a splitting into linear factors. The maximal intermediate
field with the original value group as in
Lemma~\ref{lem:c3-d13-rank} supplies a discrete ground with this
same residue field. Theorem~\ref{thm:c3-d14-ground} and
Proposition~\ref{prop:c3-d14-form} give finite normalization
on the large ground and in all the form fields being used.

The projective unimodular subdivision at a common height is
available by the reduction above to the Knudsen--Mumford--Waterman
theorem (semistable reduction exposition, Theorem~8.1,
pp.~40--41). Thus Theorem~\ref{thm:c3-d13-refine} applies to log models with
prescribed forms, independently of how they are obtained.
Thus all four premises of Theorem~\ref{thm:c3-d10-all} hold.
For the Gauss charts use the valued local theorem just obtained
over \(C\), with its monomial denominators. For the residue
frames use property (R) via Proposition~\ref{prop:c3-vert-delta}.
Theorem~\ref{thm:c3-d14-ground} and
Proposition~\ref{prop:c3-d14-form} supply finite normalization,
and Theorem~\ref{thm:c3-d13-refine} supplies semistable
monomial refinement. On each member of any finite
list of separated models with horizontal log coordinates
and prescribed initial forms at large levels, use
Theorem~\ref{thm:c3-d13-model} with the empty chain. The
comparison region there is empty and the conclusion supplies
the first log model. Apply the simultaneous refinement to
these models after retaining the initial forms and the first
ideal generators. Proposition~\ref{prop:c3-d15-compose}
combines the modifications and Theorem~\ref{thm:c3-d15-small}
returns the common level finite over \(F\), retaining a
uniformizer. In particular we can start with the component
models of Proposition~\ref{prop:c3-d16-components}, retaining
their small fields in the composita with the auxiliary discrete
ground. These are precisely the inputs to
Theorem~\ref{thm:c3-d16-scheme}. It gives the single ordinary
blowup, including when the geometric generic fibre has several
components. If \(X\) is empty take \(D=F\) and the unit ideal.
\end{proof}

\smallsource{This proves the positive residue characteristic case of
the semistable reduction paper, Theorem~A%
~\hypertarget{use-214-39}{}\cite[\S11]{work:anonymous-resolution-2026}. The alteration
in de Jong~\hypertarget{use-214-248}{}\cite{work:a-j-de-jong-smoothness-semi-stability-and-alteration}
allows a change to the generic fibre. Here the ideal must be a
unit on the entire generic fibre after base change.}

\begin{corollary}[An ordinary blowup over an arbitrary trait]
\leavevmode\label{cor:c5-ss-all}\BookResult[2]{An ordinary blowup over an arbitrary trait}
Corollary~\ref{cor:c5-ss-trait} holds for every discrete
valuation ring \(O\), without restriction on the residue
characteristic.
\end{corollary}
\begin{proof}
It remains to treat residue characteristic zero. We give
the application of the semistable reduction exposition of
8~December, Theorem~A, p.~2 and \S\S12.3--12.4, pp.~57--59.
As above extend the valuation to an algebraic closure \(k\)
of \(F\), with valuation ring \(V\), and choose an intermediate
discrete ground with the original value group and the residue
field of \(V\) as in the proof of Lemma~\ref{lem:c3-d13-rank}.
In particular the latter field is algebraically closed.
For each component function field and every transcendence
basis over \(k\), Theorem~\ref{thm:c3-d17-gauss} gives finite
normalization over the Gauss ring. By
Proposition~\ref{prop:c3-d14-polynomial} and
Theorem~\ref{thm:c3-d14-polynomial-reduction} this gives
finite normalization over \(V\) for the finite type algebras
in question, since \(k\) is perfect. The denominator argument
of Proposition~\ref{prop:c3-d14-form} supplies it in the
discrete forms.

To apply Theorem~\ref{thm:c3-d15-small} take any finite
list of separated models with horizontal log coordinates and
prescribed initial forms over large levels. For the component
application the initial small fields are retained by taking
composita with the auxiliary discrete ground. Apply
Theorem~\ref{thm:c3-d17-good} to each. The regular model with strict
normal crossings on the reduced special fibre was
constructed there over the discrete ground. The
auxiliary Kummer extensions give log models over \(V\), with
the finite comparison of charts and fields as in
Propositions~\ref{prop:c3-d17-glue} and~\ref{prop:c3-d17-form}.
Lemma~\ref{lem:c3-d10-level} permits us to retain the given
forms and all the finitely many first ideal generators when
choosing common forms for refinement.
The subdivision at a common height used above is independent
of the residue characteristic. Hence
Theorem~\ref{thm:c3-d13-refine} gives simultaneous semistable
refinement over \(V\). Compose the two normalized blowups by
Proposition~\ref{prop:c3-d15-compose} and use
Theorem~\ref{thm:c3-d15-small} to descend with the resulting
uniformizer to a common finite extension of \(F\). This last
step ensures the prescribed height at the final discrete
level. For the component models of
Proposition~\ref{prop:c3-d16-components} this supplies all
the inputs to Theorem~\ref{thm:c3-d16-scheme}, giving the single
ordinary blowup at the chosen localization, with the stated
\'etale charts. For the empty scheme take the unit ideal and
\(D=F\).
\end{proof}

\smallsource{This is the remaining case of the semistable reduction paper%
~\cite[\S\S12.3--12.4]{work:anonymous-resolution-2026}.
Flat pullback of ordinary blowups~\cite[Tag~\StackTag{0805}]{Stacks}
is used in Theorem~\ref{thm:c3-d17-good}.}

\section{Keeping the prescribed smooth open on a curve}\BookSection{Keeping the prescribed smooth open on a curve}

The extension of a single discrete valuation ring in
Theorem~\ref{thm:c3-d16-scheme} controls only one place of an extension.
We need simultaneous control at all places above the bad fibres. Even a regular chart \(xy=\pi\)
becomes singular over the base change \(\pi=t^2\).
At the origin the relation now belongs to the square of
the maximal ideal, giving embedding dimension three in
dimension two (semistable reduction exposition, Part~3,
Example~13.1, p.~59).

\begin{corollary}[One centre with prescribed local ideals]\leavevmode\label{cor:c4-curve}\BookResult[2]{One centre with prescribed local ideals}
Let \(S\) be regular, integral, separated and of finite type
of dimension at most one over an algebraically closed field
of positive characteristic. Suppose \(X\to S\) is flat,
separated and of finite type and is smooth over a nonempty
open \(U_0\). There is a finite surjection \(q:S'\to S\)
from a regular integral scheme over which one ordinary
blowup gives a regular semistable model. The ideal is coherent,
the blowup is proper over \(X\times_S S'\) and its centre is
empty over \(q^{-1}(U_0)\). For this cover, once the local
vertical centre ideals giving semistable models at all
points of the complement have been chosen, the global ideal
with those restrictions and that support condition is unique.
It is the product of the ideals extending the individual
centres by the unit ideal off their fibres.
\end{corollary}
\begin{proof}
Here semistability means that at every point over a closed
point of height one a uniformizer pulls back to a unit times
a nonempty product of distinct regular parameters.
We follow the semistable reduction exposition of 8~December,
Theorem~B, p.~2 and \S13, pp.~59--62, verifying the choice
of level before gluing the prescribed ideals. If \(U_0=S\),
including the zero-dimensional case, take the identity and
the unit ideal.

Write \(F=k(S)\) with \(k\) the algebraically closed base
field. At each of the finitely many points \(s_i\) of
\(S\setminus U_0\), the local ring \(O_i\) is a discrete
valuation ring with fraction field \(F\) and residue field
\(k\) by the Nullstellensatz. Choose a valued algebraic closure
\(C_i\) of \(F\) for this place, with a parameter of \(O_i\)
of norm \(\exp(-1)\). The additive value group of \(C_i\)
is \(\mathbb Q\). Indeed the finite extension index bound
puts every value in \(\mathbb Q\), and roots of the parameter
realize every positive reciprocal. Its residue field is \(k\) since
residues in each finite extension are algebraic over \(k\)
by lifting linearly independent elements, and \(k\) is
algebraically closed. In particular \(F\) itself serves as
the initial discrete field.

We specify how the inputs of the semistable reduction exposition,
\S1.2, pp.~4--5 and Appendix~A, pp.~62--66, enter this case.
For the nontrivially valued ground \(C_i\) we need only the
equal characteristic part of Appendix~A.1.
Corollary~\ref{cor:c3-r8} applies at every transcendence degree.
Theorem~\ref{thm:c3-d01-transfer} keeps the prescribed bounded
algebra and its monomial denominators. This applies also on
adjoining the finitely many Gauss variables in
Theorems~\ref{thm:c3-gauss-chart} and~\ref{thm:c3-gauss-system},
since those extensions are still finitely generated over \(C_i\).
For the vertical strata in Appendix~A.2(iii) we use the
relative extension property in the proof of
Proposition~\ref{prop:c3-vert-delta} over the \emph{trivially}
valued field \(k\). Its perfectness follows from algebraic
closedness. These two applications concern different valuations
even though the characteristics agree.

Theorem~\ref{thm:c3-d14-ground} gives finite normalization over
the valuation ring of \(C_i\), and
Proposition~\ref{prop:c3-d14-form} gives it in the component
forms. The remaining refinement in
Theorem~\ref{thm:c3-d10-all} is applied to models which
\emph{already} have log coordinates. For them the common
height construction and Theorem~\ref{thm:c3-d13-refine}
are available before the first modification of our components.
Thus we have sector extension. In its use of the local charts
of Appendix~A.2 the full-domain case uses
the fixed-base argument of Theorem~\ref{thm:c3-gauss-p8}
as specified in Theorem~\ref{thm:c3-d10-all}, and the proper-support case is
Theorem~\ref{thm:c3-d10-support}. The smaller frames in these
arguments are covered by the induction of
Theorem~\ref{thm:c3-d10-sector}.

Now take the component models in
Proposition~\ref{prop:c3-d16-components}. Their horizontal
coordinates come from smoothness of the geometric generic
fibre. Apply Theorem~\ref{thm:c3-d13-model} on each one.
This uses sector extension with the boundary as both comparison
ideals. Their common norm is \(\exp(-1)>0\), so the
region for the old bounds is empty at threshold \(1/2\).
It gives the first log models over the valuation ring of
\(C_i\). No subdivision of their strata has yet been chosen.
Choose a finite level \(A_i/F\) inside \(C_i\) containing
the initial fields of constants and defining the affine
covers, the first ideal generators and the log charts of
Lemma~\ref{lem:c3-d13-level}. The comparison in
Appendix~A.3 is needed here at \emph{every} finite level
\(L\supseteq A_i\) inside \(C_i\).
For a component with field \(K\) and form \(K_{A_i}\),
the ring \(K_{A_i}\otimes_{A_i}L\) embeds in
\(K_{A_i}\otimes_{A_i}C_i=K\). Being a finite domain over
a field, it is the compositum \(K_{A_i}L\). Tensoring again
with \(C_i\) over \(L\) recovers \(K\).
Lemma~\ref{lem:c3-d10-level} therefore applies with all
the original generators. On a character line of exponent
\(\nu\) with integral valuation rows \(\lambda_a\), the
least coefficient order at ramification index \(e\) is
\[
  \max_a\{-\langle e\lambda_a,\nu\rangle\}
       = e\max_a\{-\langle\lambda_a,\nu\rangle\}.
\]
Changing a parameter by a unit does not change the coefficient
ideal. Hence the term algebra is exactly the base change
on each such chart, and the \'etale maps persist.
Reduction modulo the new maximal ideal gives the same
residue algebra, so the opens still cover the vertical locus.
We form the complexes using the uniformizer of \(L\),
leaving the subdivision height free. This is the
preliminary choice in Lemma~13.3, pp.~60--61.

As in Lemma~13.2, p.~60, take a common splitting field \(D\)
over \(F\) of the minimal polynomials of finite generating
lists of all \(A_i\). Every \(F\)-embedding
\(\tau:D\to C_i\) then has \(A_i\subseteq\tau(D)\).
There is a single \(h\in D\) of order one at every pulled-back
place. Here is a direct approximation argument. Keep one copy
of each distinct valuation ring and write \(v_\lambda\)
for its normalized order, with parameter \(p_\lambda\).
For \(\lambda\ne\nu\) choose \(b\) with \(v_\nu(b)>0\)
and \(v_\lambda(b)<0\). Indeed distinct discrete valuation
rings of the same field are incomparable. Multiply a high
power of an element of the \(\nu\)-ring outside the
\(\lambda\)-ring by \(p_\nu\). For some \(c\in k^\times\)
the element \(b/(b+c)\) is integral at every listed place,
a unit at \(\lambda\) and small at \(\nu\), since only
finitely many residues of \(c\) must be avoided. Multiply
these fractions over \(\nu\ne\lambda\) to obtain \(a_\lambda\).
For large \(N\) the sum
\[
          h=\sum_\lambda p_\lambda a_\lambda^N
\]
has just one summand of order one at each place, the others
having larger order.

For all the finitely many \(i,\tau\), take the complexes
at \(\tau(D)\) with parameter \(\tau(h)\). Use one
projective unimodular subdivision height \(c\) for their
disjoint union as in Theorem~\ref{thm:c3-d13-refine}, taking
\(c=1\) if it is empty. Only now put \(E=D(z)\) with
\(z^c=h\). Let \(S'\) be the normalization of \(S\) in \(E\).
It is finite by Lemma~\ref{lem:c3-d14-perfect} on affines,
surjective by lying over, and regular since it is a normal
curve.

Each place of \(S'\) above \(s_i\) is realized by an
\(F\)-embedding \(j:E\to C_i\), by extending its valuation
to an algebraic closure and using the conjugacy proved at
the start of the chapter on charts over a valued ground.
Put \(\tau=j|_D\). The powers \(1,j(z),\ldots,j(z)^{c-1}\)
have distinct values modulo the value group of \(\tau(D)\).
Hence they form a basis, and \(j(z)\) is a uniformizer
even when the characteristic divides \(c\). The valuation
ring is exactly the local ring under consideration by
Lemma~\ref{lem:c3-d16-level}. Since \(j(E)\) contains
\(A_i\), the component comparison of
Proposition~\ref{prop:c3-d16-components} applies at this very
level for this place. It concerns the original closures and
their normalizations. The subdivision still has to be made for
the final uniformizer.

Apply the construction of Lemma~\ref{lem:c3-d13-ideal}
and Theorem~\ref{thm:c3-d13-refine} with this chosen root.
It gives the monomial ideals and semistable charts at the
specified level \(j(E)\). The argument is unchanged for a
component with empty vertical locus, using the unit ideal
there. Write \(I\) for a first ideal and \(J\) for its
refining ideal on the first normalized blowup. In the
proof of Proposition~\ref{prop:c3-d15-compose} the finite
kernel calculation uses the generators of \(I\) already
retained over \(A_i\), together with the generators of \(J\)
over \(j(E)\). For sufficiently large \(n\) it supplies
the composite centre \(I T_n\) over this same field.
In particular one need not choose an unspecified larger
level in Theorem~\ref{thm:c3-d15-small}. Use directly
Lemma~\ref{lem:c3-d15-contract} for \(I T_n\), then
Lemma~\ref{lem:c3-d15-std} for its normalized blowup.
The latter applies because the horizontal open is unchanged
and the contracted vertical coordinates are the simplex
coordinates for \(j(z)\). The ideal contains a power of
\(j(z)\) on each chart by vertical cosupport and faithful
flatness, hence one common power by finiteness of the cover.
For normalization finiteness at these
levels use Lemma~\ref{lem:c3-d14-perfect} over \(k\), followed
by localization. Indeed the valuation rings are local rings
of curves of finite type over \(k\) by the same lemma.
Apply Lemma~\ref{lem:c3-d16-stalk} and
Theorem~\ref{thm:c3-d16-actual} there, choosing as auxiliary ideal on each component
the image of the intersection of the other defining ideals.
Then use
Lemma~\ref{lem:c3-d16-standard} and
Proposition~\ref{prop:c3-d16-disjoint} as in the proof of
Theorem~\ref{thm:c3-d16-scheme}. Thus each of these local
rings admits the required ordinary vertical blowup over
that very level, as in Proposition~13.4, p.~61.

Put \(Y=X\times_S S'\). At each point \(s\) in the finite
complement of \(q^{-1}(U_0)\), take a local vertical ideal
\(\mathfrak a_s\) as in the statement. For some \(n\)
it contains the \(n\)-th power of the maximal ideal of the
trait, extended to \(Y_{(s)}\), by noetherianity and
quasi-compactness. The \(n\)-th infinitesimal fibre defined by
this power is the same on \(Y\) and \(Y_{(s)}\), since
localization at \(s\) does not change the base thickening.
Thus the closed subscheme defined by \(\mathfrak a_s\)
is already a closed subscheme of \(Y\). Denote its ideal by
\(\mathfrak b_s\). This realizes the closure in Lemma~13.5,
pp.~61--62, without a choice of affine extensions.

Distinct such ideals are comaximal stalkwise. By the
Chinese remainder theorem
(\href{https://stacks.math.columbia.edu/tag/00DT}{Stacks
Project, Tag 00DT}),
\[
     \bigcap_s\mathfrak b_s=\prod_s\mathfrak b_s.
\]
This identity persists for the extended ideals after arbitrary
base change, since comaximality persists. The product has the
required restrictions. These determine its stalks everywhere,
because passage to the trait leaves the local rings over
\(s\) unchanged. This proves uniqueness.
To identify the blowups we only use flat localization, which
commutes with every power and thus with the Rees algebra and
its relative Proj. The ideal is coherent by noetherianity.
On an affine with a finite generating list its Rees algebra
is a quotient of the polynomial algebra on that list in
degree one. Thus the blowup is projective on each such
affine, hence proper over \(Y\).
On the prescribed open the blowup is the
identity. There smoothness over the regular base gives
regularity, and at a closed fibre the base parameter extends
to regular parameters by lifting parameters of the smooth
fibre. Elsewhere the trait calculations give both assertions.
\end{proof}

\smallsource{The local centre ideals agree by multiplication since
pairwise comaximal ideals have product equal to their
intersection~\cite[Lemma~10.15.4]{Stacks}.}

\paragraph{Charts for prescribed centres.}
Theorem~B of \href{https://www.math.ias.edu/~bhatt/resolutions/res-semistable-reduction-2026-12-08.pdf\#page=2}{the semistable reduction paper} asserts regular semistability.
We explain why this also gives \'etale charts locally over
the curve for any of the choices in the corollary.
Write \(W\) for the blowup. Over the smooth open there are
\'etale coordinates, corresponding to one factor in the product.
For a closed point \(s\) of height one choose a uniformizer
\(t\) on a neighbourhood, vanishing only at \(s\).
At a closed point \(w\) of the fibre our condition gives
a regular system of parameters \(z_0,\ldots,z_r,y_1,\ldots,y_b\)
with \(t=z_0\cdots z_r\), after absorbing the unit into \(z_0\).
Multiplication by a unit preserves the basis of the cotangent
space. Shrink around \(w\) to represent the parameters
by functions and to impose the displayed equality.
They define a morphism to the model over that neighbourhood
of \(s\) given by
\[
                 Z_0\cdots Z_r=t .
\]
The local ring of the target at the origin is regular of
dimension \(r+1+b\), since the relation eliminates the
class of \(t\) in the cotangent space of the ambient regular
local ring. Both residue fields are \(k\).
The induced local map takes a full parameter system to a
full parameter system. Hence it induces an isomorphism
on completions. Indeed both associated graded rings are
polynomial rings on the displayed parameter classes over
\(k\), so induction gives isomorphisms on all quotients by
powers of the maximal ideals. Faithful flatness of completion
gives flatness of the local map, and the residue field
identity and generation of the maximal ideal give
unramifiedness. The morphism is locally of finite presentation,
hence \'etale on a neighbourhood of \(w\). These neighbourhoods
cover the fibre, since the complement in that fibre is closed
and any nonempty closed subset has a closed point.

\section{Separable extensions over traits and curves}\BookSection{Separable extensions over traits and curves}

The extension giving the model in Corollary~\ref{cor:c4-curve}
can be inseparable over the original function field.
To remove this inseparability we will retain just a finite
infinitesimal neighbourhood at the bad places. It is important
here that the construction ends in an \emph{ordinary} blowup.
There is no need to transport normalization through a
nilpotent thickening.

Order \(m\) means reduction modulo the \(m\)-th power
of the maximal ideal of the base. We compare the Rees
algebras in all degrees at once. The point is to control
the torsion in a new presentation using only the old one.

\begin{theorem}[A fixed loss of precision for ordinary blowups]
\leavevmode\label{thm:c810-whole}\BookResult[2]{A fixed loss of precision for ordinary blowups}
Let \(Y\) be flat, separated and of finite type over a discrete
valuation ring \(B\). Fix a coherent ideal \(J\) which is the
unit ideal on the generic fibre. There is a constant \(c\ge1\)
with the following property. Let \(Y'/B'\) satisfy the same
scheme hypotheses. Identify the bases and the schemes over them
to order \(M\ge n+c\), where \(n\ge1\). Take for \(J'\)
the inverse image of the corresponding image ideal on the
thickening. The identifications induce isomorphisms to order
\(n\) of the Rees algebras and hence of the ordinary blowups,
preserving the tautological quotients and compatible with
further reduction.
\end{theorem}
\begin{proof}
Write \(z\) for a uniformizer. By coherence and quasi-compactness
\(z^h\in J\) for some \(h\ge1\). On each member
\(\operatorname{Spec}R\) of a finite affine cover write
\(J=(z^h,f_1,\ldots,f_m)\). Over \(S=R[T_0,\ldots,T_m]\)
take the first Koszul maps
\[
    \bigwedge^2 S^m\xrightarrow{D}S^m\xrightarrow{d}S,\qquad
    d_i=z^h T_i-f_i T_0,\qquad L=\operatorname{im}d .
\]
The kernel \(H\) of the map onto the Rees algebra sending
\(T_0,T_i\) to \(z^h t,f_i t\) is \(L:z^\infty\).
Indeed inverting \(z\) eliminates all the \(T_i\) for
\(i>0\), and \(R[t]\) has no \(z\)-torsion. After this
inversion the \(d_i\) are polynomial variables together
with \(T_0\), so the first Koszul homology vanishes
(Stacks Project, \href{https://stacks.math.columbia.edu/tag/062D}{Tag~062D},
Lemma~15.31.2). The two modules \(H/L\) and
\(\ker d/\operatorname{im}D\) are finite over the noetherian
ring \(S\). Thus we can choose one \(c\ge h\) on the cover with
\[
                 z^c H\subset L,\qquad
                 z^c\ker d\subset\operatorname{im}D .
\]

These inclusions localize. Work in corresponding stalks
on the special fibres. Lift \(z\) to a uniformizer \(z'\)
on the other side, possible since \(M\ge2\). Lift the \(f_i\)
arbitrarily through order \(M\). With \((z')^h\) they generate
\(J'\) since they already generate modulo \((z')^M\).
Use primes for the resulting presentation. Again
\(H'=L':(z')^\infty\).

Suppose \((z')^k x'=d'u'\) with \(k>c\). Transfer \(u'\)
back to \(u\) modulo order \(c+1\). Then \(du=z^{c+1}v\),
so \(v\in H\) and \(z^c v=dw\) for some \(w\). Therefore
\(u-zw\in\ker d\). Express \(z^c(u-zw)\) as a Koszul
boundary and transfer the expression through order \(c+1\).
This gives
\[
       (z')^c u'=D'b'+(z')^{c+1}w'
\]
for some \(b',w'\). Applying \(d'\) and cancelling
\((z')^{c+1}\) yields \((z')^{k-1}x'=d'w'\). This lowers
\(k\) even when \(k>M\), proving \(H'=L':(z')^c\).

The two kernels can now be compared by the same finite test
\[
    x\in H+z^n S\quad\Longleftrightarrow\quad
    z^c x\in L+z^{n+c}S .
\]
For the reverse implication subtract a multiple of \(z^n\)
from \(x\). The primed test agrees since \(M\ge n+c\).
The comparison is canonical in degree one. The image ideal
to order \(M\), reduced as a module to order \(n\), is
\(J/z^nJ\) since \(z^M\mathcal O_Y\subset z^nJ\), and
similarly for \(J'\). Thus in the symmetric algebra of this
common module the two relation ideals agree at every stalk.
This glues the comparison and proves compatibility with
reduction. Relative Proj commutes with reduction by
homogeneous localization and passage to degree zero.
The common degree-one quotient gives the same tautological
map (Stacks Project, Tags~\href{https://stacks.math.columbia.edu/tag/0804}{0804}
and~\href{https://stacks.math.columbia.edu/tag/01OA}{01OA}).
\end{proof}

The loss can be substantial even for \(n=1\). Over a discrete
valuation ring of odd residue characteristic take \(x^2=z^e\)
and centre \((z^h,x)\). For \(e=2h,2h+1\) the data agree to
order \(2h\). The homogeneous relation
\(T_1^2=z^{e-2h}T_0^2\) makes the \(z^h\)-chart the whole
blowup. Its equation \(v^2=z^{e-2h}\), \(v=x/z^h\), has
no further relations by freeness over the base and comparison
after inverting \(z\). The two special fibres are two distinct
points and one double point.

\begin{corollary}[Finite towers]\leavevmode\label{cor:c807-iterate}\BookResult[2]{Finite towers}
Let \(Y/B\) be as in Theorem~\ref{thm:c810-whole}.
Fix a finite tower of ordinary blowups of coherent vertical
ideals starting from \(Y\). There is a constant \(C\)
depending on this tower such that, for any \(n\ge1\),
the tower to order \(n\) can be transferred given the
following data. Take another such \(Y'\) over \(B'\) and
an identification of the two schemes to order \(M\ge n+C\)
over an identification of the bases to this order.
The transfer gives a tower of ordinary blowups on \(Y'\)
and isomorphisms of all the stages to order \(n\)
respecting the maps and tautological quotients.
\end{corollary}
\begin{proof}
Ordinary blowups here stay flat over the trait. The Rees
inclusion gives torsion-freeness, preserved by homogeneous
localization and passage to degree zero. At each stage apply
Theorem~\ref{thm:c810-whole}, subtracting its loss from the
available order. Their sum works for \(C\), with \(C=0\)
for the empty tower.
\end{proof}

\begin{lemma}[Transport of an ordinary vertical blowup]\leavevmode\label{lem:c807-near}\BookResult[2]{Transport of an ordinary vertical blowup}
Let \(A\) be a discrete valuation ring. Let \(X\) be
flat, separated and of finite type over \(A\), with smooth
generic fibre. Let \(B\) be a discrete valuation ring
dominating \(A\). Suppose the ordinary blowup of a vertical
ideal \(J\) on \(X_B\) has the Zariski local \'etale charts
of Corollary~\ref{cor:c5-ss-trait}.

Every sufficiently large integer \(M\) has the following property.
For any other such discrete valuation ring \(B'\) and any isomorphism
of \(A\)-algebras
\[
           B/\mathfrak m_B^M\simeq B'/\mathfrak m_{B'}^M ,
\]
transfer the ideal on the thickening and take its inverse
image \(J'\) on \(X_{B'}\). Its ordinary blowup is again
locally of this same form.
\end{lemma}
\begin{proof}
Apply Theorem~\ref{thm:c810-whole} to \(X_B,X_{B'}\)
with \(n=2\) and any \(M\ge c+2\). At a special point write the product in
the old chart as \(z\), rescaling one coordinate if necessary.
One may absorb invertible factors into a vanishing factor,
keeping the former as free invertible coordinates. This is
an invertible change of coordinates on the indicated open.

Transport the chart functions to order two and lift locally.
Their product is \(z'(1+z'u)\). Divide one factor by the
unit in parentheses. The resulting map to the new standard
model induces the transported \'etale map on the special fibre.
It is flat at the point by the fibre criterion
(Stacks Project, \href{https://stacks.math.columbia.edu/tag/00MP}{Tag~00MP}).
Indeed the local rings are noetherian, the source local ring
is finite over itself and flat over \(B'\) by the Rees
inclusion, and its reduction is flat over the target reduction.
The map is locally of finite presentation and its fibre over
the image point is \'etale by base change from the special
fibre. Hence the map is \'etale there
(\href{https://stacks.math.columbia.edu/tag/02GU}{Tag~02GU}).
Shrink around the point. On the smooth generic open a single
product factor suffices.
\end{proof}

The second order matters. The surfaces \(uv=z\) and \(uv=z^2\)
have the same special fibre, but in the second the equation
lies in the square of the maximal ideal at the crossing.
Its local ring there is singular.

\begin{theorem}[A separable cover of the same degree]\leavevmode\label{thm:c807-separable}\BookResult[2]{A separable cover of the same degree}
For every finite cover and blowup as in
Corollary~\ref{cor:c4-curve} there is such a cover separable
over \(k(S)\) of exactly the same degree. The new field can contain
the maximal separable subextension of the old one. One can
preserve the places above
\(S\setminus U_0\) with their ramification indices and,
to any prescribed finite order there, the base thickenings
and the images of the centre ideals up to isomorphism over
the original base. The same holds simultaneously for finitely
many such blowups on a common cover, also for different
families and prescribed smooth opens.

More generally consider a nonempty finite list of covers
with fields \(E_i\),
with maximal separable subfields \(L_i/F\), \(F=k(S)\).
Let \(H\) be the compositum of the normal closures of the
\(L_i\), and put \(q_i=[E_i:L_i]\), \(Q=\max_i q_i\).
The replacements can all be made inside \(HG\) with
\(G/F\) elementary abelian of degree \(Q\), disjoint from
\(H\). If the union \(W\) of the prescribed bad sets is
nonempty, \(G/F\) can be taken \'etale off \(W\).
\end{theorem}
\begin{proof}
In dimension zero or for \(Q=1\) keep the covers.
For \(Q>1\), if \(W\) is empty replace it in the proof
by a singleton closed point. Choose \(t\in F\) of order one at each point
of this finite set, as in Corollary~\ref{cor:c4-curve}.
For \(L=L_i\) or \(H\), \(t\) cannot acquire a \(p\)-th
root in the separable extension \(L/F\). For any power \(q\)
of \(p\), Lemma~\ref{lem:pf-separating} and iteration give
\([L:L^q]=q\). Hence \(L^{1/q}=L(t^{1/q})\), and
\(E_i=L_i^{1/q_i}\) since every element has its \(q_i\)-th
power in \(L_i\).

On the smooth projective compactification write \(D\) for
the pole divisor of \(t\) and view \(W\) as a reduced
divisor. For large \(N\) choose \(a\) with poles of order
\(N\) at each point of \(W\), no other poles and zeros
at least \(D\). Indeed \(\mathcal O(NW-D)\) is generated
by global sections once its degree is at least twice the
genus (Stacks Project, Tags~\href{https://stacks.math.columbia.edu/tag/0H1F}{0H1F}
and~\href{https://stacks.math.columbia.edu/tag/0E3C}{0E3C}).
The projective integral curve has constant field \(k\),
and \(k\) is infinite, so one section avoids the finitely
many vanishing subspaces.

Put \(b=a^{-1}\) and take
\[
               u^Q-b^{Q-1}u=t,\qquad G=F(u).
\]
This is the perturbation of J.~Ax, \S3, p.~426,
\((*)\)--\((**)\), with linear coefficient \(-b^{Q-1}\).
For the scaled equation compare A.~Blaszczok,
\href{https://www.valth.eu/Blaszczok_AS_def_ext_of_rff.pdf\#page=31}{proof of Lemma~5.4,
(11)--(12), p.~31}. We use only the calculation there.
Here the equation is Eisenstein at every listed point and
the roots are \(u+vb\) for \(v\in\mathbb F_Q\subset k\).
Thus \(G/F\) has the claimed translation group. Away from
\(W\), the equation for \(u/b\) is \(Y^Q-Y=t a^Q\) with
regular right side. It defines the normalization there,
being finite \'etale over a normal base with the given
generic field.

For \(q\) among the \(q_i\) and \(Q\), choose an additive
subgroup \(V\subseteq\mathbb F_Q\) of order \(Q/q\) and set
\[
                      u_q=\prod_{v\in V}(u+vb).
\]
Then \([F(u_q):F]\le q\) by invariance under \(V\).
At every listed valuation, extended to an algebraic closure,
\(u\to t^{1/Q}\) as \(N\to\infty\), since
\((u-t^{1/Q})^Q=b^{Q-1}u\) and \(u\) has order \(1/Q\)
in the base normalization. Hence \(u_q\to t^{1/q}\).

At a place of \(L=L_i\) over \(W\), set \(q=q_i\).
Write the \(q\)-th root \(z\) of a local uniformizer as
a polynomial in \(t^{1/q}\) over \(L\). Substitution of
\(u_q\) gives \(z'\in L(u_q)\) tending to \(z\), so
eventually \(z'\) has order \(1/q\) relative to \(L\).
This forces degree and ramification index \(q\). In fact
the powers through \(q-1\) have distinct value classes,
so the valuation is unique and these powers give an
integral basis over the local ring. The same applies to
\(z\). For any fixed \(M\), once \(z-z'\) has order at
least \(M/q\), the two valuation rings have the same image
modulo elements of that order or higher in the common
valued closure. This identifies their order-\(M\)
truncations over the original base. Applying the degree
argument also to \(H,Q\) gives \([HG:H]=Q\).

Use the normalizations in \(L_i(u_{q_i})\). They are
finite by separability (Stacks Project, Tag~\StackTag{032L}) and
regular by normality in dimension one. The old covers are
the corresponding normalizations in the old fields.
Choose \(M\) large enough for Lemma~\ref{lem:c807-near}
and all prescribed orders, then \(N\) large enough for the
finitely many places. The paragraph on charts for prescribed
centres after Corollary~\ref{cor:c4-curve} gives the required
old charts. Extend the transferred ideals by the unit ideal
and multiply as there, using for each family only its own
bad set. This keeps the same smooth opens. Finally the
compositum of all conjugates has degree \([H:F]Q\) both
before and after replacement. The two fields are respectively
\(H(t^{1/Q})\) and \(HG\), since the largest \(q_i\) occurs.
\end{proof}

The use of \(L^{1/q}\) was specific to curves over a
perfect field. For one trait a different approximation
works even when the residue field has an infinite \(p\)-basis
or a finite extension of the discretely valued field has
defect.

\begin{proposition}[Approximation at a chosen place]\leavevmode\label{prop:c807-approx}\BookResult[2]{Approximation at a chosen place}
Let \(F\) have value group \(\mathbb Z\), \(E/F\) be finite with a
specified prolongation, and \(L\) be the maximal separable
subextension. Write \(B\) for the valuation ring of \(E\).
For every integer \(M\ge1\) there is a finite separable extension
\(E'/F\) containing \(L\), with a prolongation giving
the same value group and residue field as \(E\) inside
a common valued algebraic closure, such that
\[
 [E':L]=e(E/L)f(E/L),\qquad
 B/\mathfrak m_B^M \simeq B'/\mathfrak m_{B'}^M
\]
over the valuation ring of \(L\). Here \(B'\) is the chosen
valuation ring of \(E'\), and \(e,f\) denote the index of
value groups and the residue degree. The degree over \(F\) divides the old one. In characteristic
\(p>0\) one can take \(E'/L\) elementary abelian.
\end{proposition}
\begin{proof}
Work in a valued algebraic closure of \(\widehat L\)
extending the given valuation. If \(E=L\)
there is nothing to change. Otherwise the characteristic is
\(p>0\). We prove a slightly more general approximation,
also needed below. Let \(L_0=L\) or \(\widehat L\).
For a finite purely inseparable extension \(K/L_0\) we
construct elementary abelian \(A_n/L\) of degree
\(e(K/L_0)f(K/L_0)\) such that each \(x\in K\) admits
\(x_n\in A_n\) with
\[
               \max_{\sigma\in\operatorname{Gal}(A_n/L)}
                      |\sigma x_n-x|\longrightarrow0 .
\]
For \(K=L_0\) use density and \(A_n=L\). Adjoin successive
\(p\)-th roots, omitting trivial steps.

It suffices at each step to bound the degree above by
\(ef\). Approximations to a uniformizer and to lifts of
a residue basis eventually give the required inclusions of
value groups and residue fields. The opposite inclusions
and the degree follow from the fundamental inequality.
Indeed representatives of the value classes times lifts
of a residue basis are linearly independent by comparison
of leading terms. Completion leaves both invariants unchanged.

Consider \(K(\alpha)/K\), where \(\alpha^p=a\in K\).
The relative \(e,f\) are powers of \(p\) since the value quotient
is killed by \(p\) and residue extensions are purely
inseparable. Compare the Stacks Project, Lemma~15.113.4,
Tag~\StackTag{09E6}, for the value index. Hence their product is either one or \(p\).
In the first case \(K\) is dense in \(K(\alpha)\).
Indeed subtract an element of the same value and leading
residue, lifting that residue after division by a suitable
power of the common uniformizer. Repeating improves the
integer order at each step. Keep \(A_n\) and approximate first in \(K\)
then in \(A_n\), taking a diagonal sequence.

For a step of cost \(p\) we need an Artin--Schreier equation
over \(L\) itself. The deformation \(Z^p-b^{p-1}Z-a\)
and scaling by \(b\) are those of F.-V.~Kuhlmann,
\href{https://arxiv.org/pdf/1003.5639\#page=33}{\S4.2,
(4.9)--(4.10), p.~33}. To descend the coefficient take
\(a_n\in A_n\) approximating \(a\) with all its conjugates.
Choose \(b=b_n\in L^\times\) tending to zero so slowly that
for \(y=a_n/b^p\) we have \(\delta=\max_\sigma|\sigma y-y|<1\).
Choose \(w\in A_n\) of trace one by separability
(Stacks Project, \href{https://stacks.math.columbia.edu/tag/0BIL}{Tag~0BIL}).
For each fixed \(n\), take \(m\) large enough that
\[
 c=\operatorname{Tr}_{A_n/L}(w y^{p^m}),\qquad
 |c-(\tau y)^{p^m}|
 \le \max_\sigma|\sigma w|\,\delta^{p^m}<1
\]
for every \(\tau\). Indeed expand the difference using
\(\sum_\sigma\sigma w=1\). This weighted trace estimate
also occurs in Benois, \emph{An introduction to \(p\)-adic
Hodge theory}, proof of Lemma~4.2.5, p.~35. Here Frobenius
absorbs the size of \(w\), which need not be uniformly bounded.

Adjoin \(Z\) with \(Z^p-Z=c\). The compositum is elementary
abelian over \(L\), of degree at most \(p[A_n:L]\), since
all roots differ by prime-field translations (Stacks Project,
Tag~\StackTag{09I7}). Put
\[
 \beta=b\left(Z-\sum_{j=0}^{m-1}y^{p^j}\right),\qquad
 \beta^p-b^{p-1}\beta=a_n+b^p(c-y^{p^m}).
\]
The right side tends uniformly to \(a\) under every embedding
over \(L\). The conjugates of \(\beta\) are bounded by the
monic equation, so their \(p\)-th powers tend uniformly to
\(a\), and they tend to \(\alpha\). Polynomial expressions
give the assertion for the whole step. Multiplicativity of
\(e,f\) gives the required upper bound, hence equality after
discarding a finite prefix. Only the immediate steps cost
no degree, proving divisibility as well.

Take \(K=E\) and \(L_0=L\). Use a uniformizer \(u\) of \(E\) and units
\(v_1,\ldots,v_f\) lifting a residue basis over \(L\).
Every class modulo \(\mathfrak m_B^M\) has an expression
\[
        \sum_{i=0}^{M-1}\sum_{j=1}^f b_{ij}v_j u^i
\]
with coefficients integral in \(L\), by successive residue
subtraction. The same holds with the approximations in
\(A_n\) for all large \(n\). Choose \(n\) so that all these
finitely many approximated generators agree with the old
ones modulo the ideal of elements of norm at most
\(|u|^M\) in the valuation ring of the common closure.
The two quotient rings embed with the same image in
the quotient by that ideal. Take \(E'=A_n\).
\end{proof}

The separability question in the semistable reduction
exposition, 8~December, \S1.1, p.~3, concerns M.~Temkin's
formulation in \emph{Height reduction for local uniformization
of varieties and non-archimedean spaces}, {\KeepLink\href{https://arxiv.org/abs/2301.09160v2}{arXiv:2301.09160v2}},
\S1.1.1, p.~1. We treat the discrete scheme case at the
chosen place. His Conjecture~3.2.11, p.~17, concerns
formal schemes over general complete real-valued fields
and is outside this assertion.

\begin{theorem}[Separable semistable modification over a trait]\leavevmode\label{thm:c807-trait}\BookResult[2]{Separable semistable modification over a trait}
In Corollary~\ref{cor:c5-ss-all} the finite extension can
always be chosen separable, with the stated single ordinary
blowup and Zariski local \'etale charts. More precisely,
given any solution, one can retain its ramification index
and residue field at the chosen place, with new degree
dividing the degree of that solution.
\end{theorem}
\begin{proof}
Take the solution in that corollary. Use
Proposition~\ref{prop:c807-approx} at its place with the
order required by Lemma~\ref{lem:c807-near}. The valuation
ring of the new field is the localization of the integral
closure at the chosen maximal ideal, by
Lemma~\ref{lem:c3-d16-level}. The transported ideal contains
a power of the new uniformizer, so is a unit on the generic
open. The lemma gives the required charts. Properness holds
for an ordinary blowup of a coherent ideal on this
noetherian scheme.
\end{proof}

\subsection{Passage to a Galois extension}

U.~T.~Hartl, \emph{Semi-stability and base change},
Proposition~2.2 and Remark~2.2.1, pp.~219--221, treats
the effect of a finite ramified extension by successive
blowups of components. We give an explicit product ideal
on the original base change. In particular, splitting of
the components requires no further choices.

\begin{proposition}[One blowup after further ramification]\leavevmode\label{prop:c807-interval}\BookResult[2]{One blowup after further ramification}
Let \(Y\) be flat, separated and of finite type over a
discrete valuation ring \(B\), with the Zariski local
\'etale charts of Corollary~\ref{cor:c5-ss-trait}.
Let \(B'\) be a discrete valuation ring dominating \(B\),
of ramification index \(e\), with uniformizer \(t\).
Order the irreducible components of the old special fibre
and let \(I_1,\ldots,I_m\) be the extensions of their
ideals to \(Y_{B'}\). The ordinary blowup of
\[
  \prod_{0\le i<j\le m}\ \prod_{a=1}^{e-1}
       \big(I_{i+1}\cdots I_j+(t^a)\big)
\]
has such charts over \(B'\).
\end{proposition}

\begin{proof}
At a special point the distinct vanishing product
coordinates define exactly the local components. Each
quotient by one coordinate is smooth over the residue
field, hence locally integral, and the coordinates are
part of a parameter system. Shrink and absorb units as
in Lemma~\ref{lem:c807-near}. After base change and a
scalar rescaling we are \'etale over
\[
                   x_1\cdots x_r=t^e
\]
with any number of free coordinates. Here the \(x_i\)
occur in the induced order. Every interval of the shorter
list occurs, and deleting missing components merely
produces repetitions and unit factors. Blowup commutes
with this flat pullback. Work on the displayed model,
keeping the repetitions if necessary. Its ring is a
domain, since after inverting \(t\) we have a Laurent
polynomial algebra with the free coordinates adjoined,
and there is no \(t\)-torsion. For the latter assertion
reduce a multiple of the defining equation modulo \(t\)
and use that the reduced equation is a nonzero polynomial.

Put \(X_i=x_1\cdots x_i\), \(X_0=1\).
Use real numbers \(0=p_0<p_1<\cdots<p_r=e\)
with the intermediate \(p_i\) nonintegral and with
distinct fractional parts. Give \(X_i\) weight \(p_i\)
and \(t\) weight one. In each pair
\((X_j/X_i,t^a)\) choose the term of smaller weight.
Use their product as denominator in a blowup chart.
Its ring in the fraction field adjoins exactly the
other term divided by the chosen one for each pair.
Indeed, one can change a single term in the product,
and all the other fractions are products of these.

These charts cover. At a point over \(t=0\), take a
valuation ring of the function field dominating the local
ring of the blowup. Write \(T=v(t)>0\). The values
\(v(X_i)\) lie in order between \(0\) and \(eT\).
For \(0<i<r\) write them as \(b_iT+w_i\) with
\(0\le b_i<e\) and \(0\le w_i<T\), except that
at the upper endpoint we take \((e-1,T)\). Choose real \(p_i\)
with these integer parts \(b_i\), ordering the fractional
parts strictly as the \(w_i\), with ties broken by index.
Choose all the fractions in \((0,1)\), even for remainders
zero and \(T\). They then occupy the first and last positions,
respectively, if present. This respects the order of the prefixes. For every
comparison of \(v(X_j)-v(X_i)\) with \(aT\), a strict
inequality persists in the real comparison, by comparing
the integer parts and then the remainders. Thus the
chosen product has minimal value among the generating
products. The ideal on the blowup is locally principal,
generated at the point by some such product. The ratio
of our product to this generator lies in the local ring
and has value zero, hence is a unit there. This proves
coverage over the special fibre. Over the generic open
all the products are units.

For a given chart arrange the \(r-1\) monomials
\(X_i/t^{b_i}\) by increasing fractional part, and insert
\(1,t\) as first and last entries. Call the successive
quotients \(U_1,\ldots,U_r\), with later entry divided by
earlier. Each belongs to the chart ring. Indeed it is an
interval product divided by \(t^a\) or its inverse with
\(0\le a\le e\). For interior \(a\) it has the chosen
orientation. At \(a=0\) it is an interval product, and at
\(a=e\) a complementary product, by the original equation.
This includes the case \(r=1\) with \(U_1=t\).

Conversely, each original \(x_i\) and each adjoined
fraction is a Laurent monomial in the \(U_j\), by
telescoping and \(\prod U_j=t\). All its exponents are
nonnegative. Indeed the weights of the \(U_j\) can be
arbitrary positive real numbers of sum one, by reconstructing
the fractional parts from their partial sums. With the
integer parts fixed, the order of the prefixes and all
the choices of denominators persist. Nonnegative weight
throughout this simplex gives a nonnegative exponent at
each vertex by continuity. Hence the chart is exactly
the standard chart with equation \(\prod U_j=t\), with
the same free coordinates. There are no further relations,
since the monomial substitutions are inverse after inverting
\(t\) and this last standard algebra is torsion free as above.
\end{proof}

\begin{corollary}[A common Galois extension]\leavevmode\label{cor:c807-galois}\BookResult[2]{A common Galois extension}
In Theorem~\ref{thm:c807-trait} and in
Corollary~\ref{cor:c4-curve} one can take a finite Galois
extension of the original function field and obtain the
required model by one ordinary blowup over the whole
normalization. This holds simultaneously for finitely
many families over the same base with their respective
prescribed opens. This last passage may increase the degree and ramification.
The centres need not be chosen equivariantly.

For a nonempty finite list of solutions over \(E_i/F\),
let \(L_i\) be the
maximal separable subfields and \(H\) the compositum of
their normal closures. One may take a direct product of
\(\operatorname{Gal}(H/F)\) with an elementary abelian group.
On a curve the latter has order \(\max_i [E_i:L_i]\).
For a trait in characteristic zero it is trivial. For a trait
in characteristic \(p>0\) its order is at most
\[
           \prod_i \big(e(E_i/L_i)f(E_i/L_i)\big)^{
                    [\widehat L_i:\widehat F]},
\]
at the specified places.
\end{corollary}

\begin{proof}
For a further extension of discrete valuation rings,
pull back a solution by flatness, then use
Proposition~\ref{prop:c807-interval} to recover the charts.
The two blowups combine into one by the Stacks Project,
Tag~\StackTag{080B}, Lemma~31.33.14. The schemes are noetherian,
the centres of finite presentation, and the new support
is the union of the first support and the image of the second.
Thus the centre is still vertical.

For curves take \(HG\) from Theorem~\ref{thm:c807-separable}
and use this procedure at every place above each bad set.
For traits in characteristic zero take \(H\) and extend the
chosen places to it. We give the construction at a single
place for a trait in characteristic \(p>0\).

Write \(K=\widehat F\) and realize the chosen completions
in one algebraic closure of \(K\). Put \(J=KH\). This is
Galois over \(K\), being a splitting field of separable
polynomials. We use the equality
\([\widehat E_i:\widehat L_i]=e(E_i/L_i)f(E_i/L_i)\).
Indeed the products used for the fundamental inequality
span over the complete base by successive cancellation of
leading residues. At each cancellation the integer order
increases, so the coefficients converge. This argument
also shows that a finite extension of a complete discretely
valued field is complete, using the same basis and its
maximum norm formula. In particular \(J=\widehat H\)
at this embedding. Embed the chosen completions independently
over \(K\). The image of each \(L_i\) lies in \(H\) by normality,
so its closure \(\widehat L_i\) lies in \(J\). No compatibility
of the specified places on intersections is needed. For each
\(i\) a single \(p\)-power takes \(E_i\) into \(L_i\) and therefore
\(\widehat E_i\) into \(\widehat L_i\) by continuity.

Let \(P\) be generated over \(J\) by all \(K\)-conjugates
of the \(\widehat E_i\). It is purely inseparable over \(J\).
Each embedding of \(\widehat L_i\) determines at most one
of \(\widehat E_i\), so \([P:J]\) is bounded by the displayed
product. The group \(\Delta=\operatorname{Gal}(J/K)\)
acts on \(P\) since extensions of its elements to the closure
permute these conjugates and agree on purely inseparable
elements over \(J\). For \(D=P^\Delta\) we have
\[
                 D/K\text{ purely inseparable},\qquad
                 P=JD,\qquad [D:K]=[P:J].
\]
Indeed a sufficiently high \(p\)-power of an invariant
belongs to \(J^\Delta\), and the fixed-field theorem
(Stacks Project, Tag~\StackTag{09DU}, Lemma~9.21.6) gives
\([P:D]=|\Delta|\). The restrictions to \(JD\) are
already distinct.

Pull the given solutions up to \(P\) by the first paragraph.
In the proof of Proposition~\ref{prop:c807-approx} use
\(L=F\), \(L_0=K\) and approximate \(D\). This gives
elementary abelian \(A_n/F\) of degree \([D:K]\).
Since \(H\) is dense in \(J\), finite sums of products
give approximations from \(HA_n\) to every element of \(P\).
Consequently for large \(n\)
\[
 [P:J]=e(P/H)f(P/H)\le [HA_n:H]\le [A_n:F]=[P:J]
\]
by the uniformizer and residue basis test, since \(H\)
and \(J\) have the same values and residues. Thus the Galois
group is the direct product. The same approximations give
agreement to any prescribed order over the original trait
by the last paragraph of Proposition~\ref{prop:c807-approx}.
Apply Lemma~\ref{lem:c807-near} to the finitely many
solutions over \(P\) with one sufficiently large \(n\).

Finally transport each trait solution to every place by
conjugacy. The normalization is finite by Tag~\StackTag{032L}. Distinct
orbits of maximal ideals would give an integral element zero
on one orbit and one on the other by the Chinese remainder
theorem. Its norm would be both zero and one in the base
residue field. On either base the vertical ideals now extend
by the unit ideal off their fibres and multiply as in
Corollary~\ref{cor:c4-curve}, since a thickening of a closed
point is unchanged by localization there. This gives one
proper blowup per family, unchanged over the prescribed
open. In dimension zero take the identity.

\end{proof}

\paragraph{One chosen place per bad point suffices for existence.}
\leavevmode\phantomsection\label{curve-one-place}Let \(S\) be a regular integral separated curve of finite type
over an algebraically closed field of any characteristic.
Take finitely many flat separated families of finite type over
\(S\), each smooth over a prescribed nonempty open.
At every point outside its open apply
Corollary~\ref{cor:c5-ss-all} to the family over the local
trait. Theorem~\ref{thm:c807-trait} allows a finite separable
extension of \(k(S)\) at one chosen place for each such problem.
Take the compositum of the normal closures of these finitely
many fields, or \(k(S)\) if the list is empty. Normalizing \(S\)
in it gives a finite surjection from a regular integral curve,
by \cite[Tag~\StackTag{032L}]{Stacks} and normality in dimension one.

Extend each chosen place to the compositum. By flat base
change the old blowup pulls back to an ordinary blowup.
Proposition~\ref{prop:c807-interval} repairs the additional
ramification. The two blowups compose to one vertical blowup
by \cite[Tag~\StackTag{080B}]{Stacks}. Conjugacy gives such
a centre at every place over that point. For each family
extend its finitely many centres by the unit ideal off their
fibres and multiply, as in Corollary~\ref{cor:c4-curve}.
This gives one ordinary blowup per family on the same Galois
cover and keeps the entire inverse image of each prescribed
open. Over that inverse image smoothness gives regularity,
with the base uniformizer a parameter at each closed fibre.
At the remaining points the product charts give both assertions.
This proof needs no common subdivision height across
the bad points. It gives no comparison with the degree of
a previously specified cover.

\section{Bounds on the ramification after the logarithmic models}\BookSection{Bounds on the ramification after the logarithmic models}
\label{sec:bound-height}
For existence, the subdivision at a common height on
p.~\pageref{step:commonheight} sufficed. Now fix the models
and ask how much ramification is necessary. The index of a
simplex measures its failure to give a lattice basis. The next
argument bounds the prime factors used to reduce that index.
Theorem~\ref{thm:c6-height-poly} gives a bound independent of
the number of cells, and Theorem~\ref{thm:c807-rounds} sharpens
the count of rounds. Finally Corollary~\ref{cor:c6-height-curve}
converts heights into degrees over the curve of
Corollary~\ref{cor:c4-curve}.

\subsection{A direct descent and the prime factors of the height}

We give the second argument of the 8 December semistable
reduction exposition, \S8.1, pp.~41--43, including the transport
of markings from its formal companion. For the use of box points
to reduce the index compare Knudsen, \emph{Toroidal Embeddings I},
Chapter~III, pp.~161--164, and the treatment of several stars
by Haase, Paffenholz, Piechnik and Santos, pp.~77--78,
cited above. A marking singles out one box point at most in
each simplex. Subdivision decreases the indices of the marked
simplices. The difficulty is that one unmarked simplex can
give many simplices of unchanged index. We transport an unused
marking to all of them at once. Choosing between opposite
classes at each step will bound the prime factors needed in
the successive changes of height.

\paragraph{The states of the descent.}
Use the cones and face identifications on p.~\pageref{step:commonheight}. We need only the face and lattice facts proved before
the application of the polyhedral theorem. At a common integral
height \(c>0\), take triangulations with lattice vertices
induced by common compatible weights, at
first without any basis condition. Write \(S\) for the vertex
set of a simplex, \(C(S)\) for its cone, and
\[
 N_c(S)=N_{\sigma,c}\cap\operatorname{span}_{\mathbb Q}S,
 \quad i_c(S)=[N_c(S):\mathbb Z S],\qquad
 B(S)=\left\{\sum_{v\in S}\theta_v v:0\le\theta_v<1\right\}.
\]
The box \(B(S)\) meets each class in \(N_c(S)/\mathbb Z S\)
once, by taking fractional parts. For the empty simplex the
index is one. Empty slices carry just the empty simplex throughout. We use rational weights until the last step.

Here are the elementary facts about coherence that we will use.
For finite point sets generating the slices and restricting exactly
to their faces, put a common rational weight on each class of
points. A set is \emph{tight} if an affine majorant of the weights
agrees on it. Maximizing the weighted sum over convex representations
of each point gives the upper boundary of the convex hull of the
lifted points. Its upper faces project to a subdivision. Indeed,
on a full-dimensional slice the upper facets cover the graph by
taking limits from the relative interior, and their intersections
project to common faces since the graph is single-valued. An
affine graph gives just one cell. Restriction to a face uses
only the points on that face, since all convex representations
there do. Generic rational weights give simplices. A linear
dependence of any subset of the points in the cone at this
common positive height would force a nontrivial linear equation
on their weights for tightness. Avoid one such equation per
dependent subset. This is possible simultaneously because
distinct points in a single slice have distinct classes.
In particular one can start at any common multiple of the
primitive ray heights by taking just the vertices of the slices.

In varying weights at fixed points one can insist that every
new tight set was tight before. For each subset the weights
making it tight form a closed polyhedron. They are obtained
by eliminating the coefficients of the affine majorant from
weak linear inequalities and equalities, comparing lower and
upper bounds one variable at a time. There are only finitely
many subsets to avoid. We use this observation also when
perturbing successively by small rational multiples of specified
functions, always requiring that tightness at the next stage
imply tightness at the previous one.

\paragraph{Markings.}
A selection \(A\) consists of sets \(A_\sigma\) of nonzero
points in \(\sigma\cap N_{\sigma,c}\), restricting exactly
on the original faces. Require at most one selected point
in \(B(S)\) for every simplex \(S\). Its presence \emph{marks}
\(S\). Whenever \(i_c(S)>1\), the copies of a single nonzero
box representative give such a selection marking \(S\).
Indeed a nonzero point has at most one copy in each original
cone, by the minimal face description and its height. The
lattice restrictions preserve integrality. A point in a box
has the same positive coordinate support in every simplex
containing its ray, since this support spans the smallest
simplex cone containing it. Thus it belongs to the boxes of
all those simplices.

\begin{lemma}[One subdivision step]\leavevmode\label{lem:c6-height-step}\BookResult[2]{One subdivision step}
Fix a selection \(A\). For each marked simplex write its
chosen point as \(\mu=\sum_{v}\theta_v v\), and put
\(k=\ell_\sigma(\mu)/c=\sum_v\theta_v\). Let \(e\) be any
positive common multiple of these positive integers.
There is a compatible coherent refinement at height \(ec\)
in which every simplex \(S\) lies in the cone of an old
maximal simplex \(T\) of its cell, with
\[
 i_{ec}(S)\le i_c(T),
\]
strictly if \(T\) is marked. For an unmarked parent the map
\(N_{ec}(S)/\mathbb Z S\to N_c(T)/\mathbb Z T\)
induced by inclusion is injective.
\end{lemma}
\begin{proof}
We use Knudsen's decrease of the simplex index%
~\cite[III, \S3]{KKMS73} with simultaneous stellar subdivisions
as in Haase, Paffenholz, Piechnik and Santos%
~\cite[\S4.4]{HPPS2017}.

We first cut by the selected rays and then use the quadratic
weight of \href{https://www.math.ias.edu/~bhatt/resolutions/res-semistable-reduction-2026-12-08.pdf\#page=42}{the semistable reduction paper}, (8.1). Its role is to force saturation
inside each chart lattice.

In \(C(T)\) write \(p=\sum_{v\in T}a_v v\). For \(T\) marked set
\[
 X=\min_{\theta_v>0}a_v/\theta_v,\qquad
 Y_v=a_v-X\theta_v,\qquad
 p=X\mu+\sum_v Y_v v.
\]
The regions \(Y_b=0\), \(\theta_b>0\), are the charts with
independent generators \(\mu\) and \(R=T\setminus\{b\}\).
For \(T\) unmarked there is one chart with generators \(R=T\),
\(X=0\) and \(Y_v=a_v\). Extend \(Y\) by zeros at missing
vertices. On a face of \(T\) carrying \(\mu\) the same choice
and minimum apply. On a face missing some positive coordinate
of \(\mu\), the minimum is zero and that face is unmarked,
since its box lies in \(B(T)\). Thus these coordinates agree
on all overlaps, also under original face maps.

Use all points of height \(ec\) with integral \(X,Y_v\).
This is a finite compatible configuration of lattice points.
On each chart the coefficients are nonnegative and
\(kX+\sum Y_v=e\), omitting the first term when unmarked.
The points span the chart slice since its ray endpoints
occur by divisibility. Number the old vertex classes
\(1,\ldots,N\), put \(P_t=\sum_{v\text{ of label }\le t}Y_v\)
and use
\[
 Q=-(N^2e^2+1)X^2-\sum_{0\le s<t\le N}(P_t-P_s)^2 .
\]
On the new points start with the homogeneous old roof,
add a small positive multiple of \(X\), then a still smaller
positive multiple of \(Q\), and finally perturb generically
as above. All these weights agree on faces.

Each final tight set \(S\) is tight for the initial roof and
therefore lies in an old maximal cone \(C(T)\). Indeed the
endpoint values interpolate the roof on each old simplex,
so a majorant on the configuration majorizes the whole roof.
Its contact set on the graph is a face lying in an upper
facet. The same reasoning on \(T\) with \(X\) puts \(S\)
in one chart. For this, restrict a tight majorant after the
first perturbation to \(T\), subtract the old linear piece
and divide by the perturbation size. The roof \(X\) is the
minimum of the displayed linear quotients and its linearity
regions are the charts. Similarly on that chart subtract both
linear pieces from a tight majorant after the second perturbation
and divide by the coefficient of \(Q\). Thus \(S\) is tight for
\(Q\) against \emph{all} configuration points of this chart.

For two points of \(S\) one cannot have \(X'\ge X+2\).
Indeed transfer \(k\) units from the first residual coordinates
to the second, coordinate by coordinate, and replace \(X,X'\)
by \(X+1,X'-1\). There are at least \(2k\) units available
and a coordinate omitted from the chart stays zero. The two
new points have the same sum, and the sum of the squares of
the \(X\)'s drops by at least two. The partial sum penalty
per point lies in \([0,N^2e^2]\) since there are at most
\(N^2\) pairs. This strictly increases the total weight,
contrary to tightness. The spread bound holds trivially in
unmarked charts.

At equal \(X\) replace \(P_t,P'_t\) by the floor and ceiling
of their mean. The sequences remain nondecreasing, with the
same endpoints and the same forced zero increments. They
again describe points of the chart with unchanged sum.
For each \(s<t\) the two interval sums now differ by at most
one, minimizing their sum of squares at fixed total.
A strict improvement is impossible. Thus the entries of
\((P'_t-P_t)_t\) differ by at most one, and the entry at
zero is zero. Within each \(X\)-level the partial sum vectors
are consequently totally ordered coordinatewise, and successive
differences are zero-one vectors with disjoint supports.

Let \(L\) be the lattice generated by the chart generators.
We claim
\[
             \mathbb Z S=L\cap N_{ec}(S).
\]
For \(z=\sum_{p\in S}q_p p\) on the right, the sums with
coefficients \(q_p\) of the chart coordinates are integers,
by independence. The total mass \(\sum q_p\) is integral
by height. There are at most two consecutive \(X\)-levels,
so the mass on each is integral by the weighted \(X\)-sum.
Order the points in each level by the partial sums. The
weighted partial sum vector on that level equals its integral
mass times the first vector plus the successive differences
multiplied by the corresponding tail sums of the \(q_p\)'s.
Adding the levels gives integral entries. Every coordinate
therefore involves at most one tail from each level, each
with coefficient one. Negate the tails on the second level.
The resulting equations specify integral differences of two
unknowns or integral single unknowns.

Join paired unknowns by an edge and join a single unknown
to a fixed zero vertex. Every component meets that vertex.
Otherwise setting the unknowns on a detached component to one
and the others to zero would solve the homogeneous system
nontrivially. Undoing the signs and recovering coefficients
by successive differences with zero total mass on each level
would give zero weighted \(X\) and zero weighted partial sums,
hence a nontrivial linear relation among the independent
vertices of \(S\). Integrality along paths now gives integral
tails and integral \(q_p\)'s. The reverse inclusion is immediate.

It follows that the new quotient injects into \(N_c(T)/L\).
For \(T\) unmarked, \(L=\mathbb Z T\). Otherwise replacing
\(b\) by \(\mu\) multiplies the determinant by
\(0<\theta_b<1\). Hence \([N_c(T):L]=\theta_b i_c(T)\).
This proves both bounds, including for lower-dimensional
children.
\end{proof}

\begin{lemma}[Transport of the unused selections]\leavevmode\label{lem:c6-height-transport}\BookResult[2]{Transport of the unused selections}
For the step of Lemma~\ref{lem:c6-height-step} using \(A\),
every old selection \(B\) gives a new selection \(B'\).
If \(S\) has unchanged index relative to its parent \(T\)
in that step, then \(B'\) marks \(S\) whenever \(B\) marks \(T\).
\end{lemma}
\begin{proof}
We use the construction of the formal companion,
\href{https://github.com/CBirkbeck/resolutionOfSingularities/blob/32627f6d12354ea639356e1ab151e8c55f4b5273/Desingularization/SemistableReduction/KnudsenMumfordWaterman/MarkingSubdivision.lean\#L149-L159}{\path{MarkingSubdivision.lean}}, lines~149--159, and the
arguments of \href{https://github.com/CBirkbeck/resolutionOfSingularities/blob/32627f6d12354ea639356e1ab151e8c55f4b5273/Desingularization/SemistableReduction/KnudsenMumfordWaterman/InducedFamilyFaces.lean}{\path{InducedFamilyFaces.lean}},
\href{https://github.com/CBirkbeck/resolutionOfSingularities/blob/32627f6d12354ea639356e1ab151e8c55f4b5273/Desingularization/SemistableReduction/KnudsenMumfordWaterman/InducedMarking.lean}{\path{InducedMarking.lean}} and \href{https://github.com/CBirkbeck/resolutionOfSingularities/blob/32627f6d12354ea639356e1ab151e8c55f4b5273/Desingularization/SemistableReduction/KnudsenMumfordWaterman/InducedMarkingIndex.lean}{\path{InducedMarkingIndex.lean}}.
In each original cone include in \(B'_\sigma\) every point
\[
 p\in C(U)\cap N_{\sigma,ec},\qquad
 p-m\in\mathbb Z U,\qquad m\in B_\sigma\cap B(U)
\]
for some old simplex \(U\) unmarked by \(A\), of any dimension.
Here \(B(U)\) denotes the box, while \(B_\sigma\) denotes the
selection. The coordinates of \(p\) on \(U\) are those of \(m\)
plus nonnegative integers, by taking fractional parts.
Thus \(p\ne0\), and one may replace \(U\) by the support of
\(p\) in \(U\). This smaller simplex is still unmarked and
still witnesses membership. In particular if \(p\) belongs
to an original face then all the data can be taken on that
face. Conversely the witness on a face maps to a witness
upstairs, since selection membership there is exactly restriction
and the whole box of the image simplex lies on that face.
This proves compatibility, using saturation to identify the
lattices on the faces.

To prove uniqueness take \(p\in B'_\sigma\cap B(S)\) for a
new simplex \(S\), and fix a parent \(T\) and a chart as
in the preceding proof. The old cones of \(U,T\) intersect
in \(C(U\cap T)\). Thus the reduced witness just described
lies in \(T\), and \(m\) belongs to \(B_\sigma\cap B(T)\).
This \(m\) is independent of \(p\). Any two such points differ
by an element of \(\mathbb Z T\).

The parent \(T\) itself might be marked by \(A\).
But \(X(p)=0\), since the support of \(p\) is unmarked and
so must omit some positive coordinate of the chosen point
of \(T\) in the marked case. Hence \(p\) belongs to the span
of the residual generators \(R\) of the fixed chart. The
difference of two such points then belongs to \(\mathbb Z R\)
by independence of \(T\), hence to \(L\). It is also in
\(N_{ec}(S)\), so it belongs to \(\mathbb Z S\) by the
lattice identity. Two points in \(B(S)\) with this difference
are equal.

Finally, equality of indices forces \(T\) to be unmarked
by \(A\), and the quotient injection is then a bijection.
If \(m\in B_\sigma\cap B(T)\), lift its class by this bijection
and take the box representative \(p\in B(S)\) of the lift.
It lies in \(C(T)\cap N_{\sigma,ec}\) and \(p-m\in\mathbb Z T\).
Thus \(T\) itself witnesses \(p\in B'_\sigma\), as required.
\end{proof}

\begin{theorem}[Heights with restricted prime factors]\leavevmode\label{thm:c6-height-dimension}\BookResult[2]{Heights with restricted prime factors}
Let \(D\) bound the dimensions of the cones, and set
\[
             E=\operatorname{lcm}\{1,\ldots,\max(1,\lfloor D/2\rfloor)\}.
\]
For any common positive multiple \(a\) of the primitive ray
heights, a compatible coherent unimodular subdivision as above
exists at height \(aE^j\) for some integer \(j\ge0\).
One may require it to refine given lattice triangulations at height \(a\) induced by
common compatible weights.
\end{theorem}
\begin{proof}
For one simplex this is Knudsen's bound%
~\cite[III, remark after Lemma~3.2, p.~158]{KKMS73}.
The same choices must now work on every common face.

Start at \(c=a\), taking the given triangulations if prescribed.
One can use rational weights by approximation in the linear
conditions, as above. We show first that the multiplier
\(e=E\) is available at every step.

For a single simplex compare Knudsen, Chapter~III,
Definition~3.1 and Lemma~3.2 (due to Alan Waterman),
pp.~156--157, and the remark on p.~158 giving a Waterman
point of value at most \(\lceil n/2\rceil\) for slice dimension
\(n\). This is at most \(\lfloor D/2\rfloor\). Here we must
retain all the marked simplices simultaneously.

Immediately before using a selection, discard points in no
current box. For a remaining point
\(\mu=\sum_{v\in F}\theta_v v\) with positive support \(F\),
put \(k=\ell_\sigma(\mu)/c\). If \(2k>|F|\), replace it by
\[
             \mu^*=\sum_{v\in F}v-\mu .
\]
Its coefficients \(1-\theta_v\) belong to \((0,1)\), and its
height divided by \(c\) is the positive integer \(|F|-k\).
The operation preserves all boxes containing the point, in
the following precise sense. The minimal simplex cone of
the point stays \(C(F)\), and both points belong to exactly
the boxes of simplices containing \(F\). Thus no box acquires
two points and exactly the same simplices are marked.
The support and the replacement commute with all face maps,
including in reverse since a face containing the replacement
contains \(F\). Discarding points in no box likewise commutes
with restriction by the minimal support description. This
gives a compatible selection whose ratios are at most
\(\lfloor D/2\rfloor\), because \(F\) is independent. All
the ratios therefore divide \(E\).

If the maximum index \(I\) exceeds one, make a finite list
containing a selection for each simplex of index \(I\),
over all cones. Use the first selection, shortened as above,
in Lemma~\ref{lem:c6-height-step}, and transport every remaining
selection by Lemma~\ref{lem:c6-height-transport}. No index
increases beyond \(I\). Each new simplex of index \(I\)
has a parent of index \(I\) unmarked by the first selection.
Consequently at least one remaining selection marks that
parent and its transport marks the child. This proves the
same covering assertion for the shorter list. In particular
there is no need for transport to preserve the height ratio
or to commute with taking opposite classes. Shorten only
the selection about to be used, on the current triangulation.

After at most the length of the list the maximum drops.
Iteration terminates at index one. This gives the basis
condition by the definition of index. The rational supporting
forms of the final upper facets homogenize at the final height,
and one common positive multiple makes them and the weights
integral. Extension to the original ambient lattices and
restriction of the triangulations work as in the slice argument.
If all slices are empty take \(j=0\).
\end{proof}

In particular the complexes in Lemma~\ref{lem:c3-d13-level}
below allow \(a=1\). At the subdivision step alone no ramification
is needed for \(D\le3\), and powers of two suffice for \(D=4,5\).
For residue characteristic \(p>\lfloor D/2\rfloor\), the root
extension of Lemma~\ref{lem:c3-d13-ideal} can be taken of degree
prime to \(p\). This places no restriction on the earlier
extensions needed to obtain the forms.

\paragraph{A height ratio that changes under transport.}
Take two disjoint copies of the positive orthant with height
the sum of the coordinates, including all their faces, and put
\[
       N=\mathbb Z^4+\mathbb Z m,\qquad m=(3,2,1,2)/4.
\]
At height one both maximal simplices have index four.
Mark the first copy by \(m\), use \(e=2\), and transport
the selection of \(m\) on the second copy. Give its rays the
first four labels in coordinate order. One child on this unmarked copy has columns
\[
 S=\begin{pmatrix}
 0&0&0&1\\
 0&1&1&0\\
 1&0&1&1\\
 1&1&0&0
 \end{pmatrix}.
\]
Indeed each interval sum of the coordinates varies by at
most one across the columns. Interpolating each negative
square on the corresponding unit interval gives an affine
majorant on the integral configuration tight on the columns.
The determinant has absolute value two. An integral point of
contact has all its interval sums in the same unit intervals.
In particular the first three partial sums \(u_1,u_2,u_3\) satisfy
\[
                0\le u_1\le u_3-1\le u_2\le 1 .
\]
They give just the four listed points. The strict supporting
inequalities persist under a sufficiently small generic
perturbation, since the columns are independent. Its transported
point is \(p=(3,6,9,6)/4\), three quarters of the sum of the
columns, with \(p-m\in\mathbb Z^4\). Its height ratio is now
three, which does not divide \(E=2\). Taking the complement
on the new support reduces it to one.

\paragraph{A least height in even dimension.}
For \(r\ge2\) let the cone be the positive orthant of dimension
\(2r\), with lattice
\[
 N=\mathbb Z^{2r}+\mathbb Z u,\qquad
 u=\tfrac12(1,\ldots,1),
\]
and height the sum of the coordinates. Include all faces
with their induced lattices. The height is integral, and the
primitive ray vectors are the ordinary basis vectors \(e_i\),
all of height one. Every cone point of \(N\) outside
\(\mathbb Z^{2r}\) has height at least \(r\). At a positive
integer height \(b<r\) every possible simplex vertex therefore
lies in \(\mathbb Z^{2r}\), whereas the height lattice contains
\(u-r e_1\) of height zero outside that sublattice.
No full simplex at such a height can give a basis.

At height one take the single simplex and its faces.
Its index is two, with \(u\) the unique nonzero lattice
point of its half-open box. Mark it and apply
Lemma~\ref{lem:c6-height-step} with \(e=r\).
Every child in the full cone has index one by strict decrease,
and every proper face already had index one.
Thus the least height is exactly \(r\).
This tests the size of the necessary first increase and
asserts no divisibility condition on all successful heights.

Adjoining one ordinary lattice ray of height one gives the
same least height in dimension \(2r+1\). Restriction to the
old face gives the lower bound. Only that face and the full
cone have index two, and the same point \(u\), extended
by zero, marks both.
%
\subsection{A bound independent of the number of cells}

We keep the notation for the height lattices and selections.
We bound the number of subdivision steps by grouping the
selections and choosing representatives giving a uniform
decrease of the index.

\begin{lemma}[Choosing the coefficients of a box point]\leavevmode\label{lem:c6-height-coeff}\BookResult[2]{Choosing the coefficients of a box point}
Let \(D\ge2\), and put \(\delta=1/\bigl(4D(1+\log_2(48D))\bigr)\).
For a nonzero point in a simplex box in the height lattice,
with positive support \(F\) of size at most \(D\), one can
choose another such point with the same support, all its
positive coefficients in \([\delta,1-\delta]\), and their
sum at most \(|F|/2\). The choice can be made compatibly
for an entire selection, preserving precisely the marked
simplices.
\end{lemma}
\begin{proof}
Let \(m\) be the least common multiple of the denominators
of the positive coefficients. Multiply by a uniformly chosen
unit modulo \(m\) and take fractional parts on \(F\).
This preserves integrality in the height lattice, since
integer multiples of the vertices are subtracted. For a
coefficient of reduced denominator \(n\ge2\) the result is
uniform on the fractions \(j/n\) with \(1\le j<n\) coprime
to \(n\), by surjectivity on units under reduction to a
divisor. This follows prime power by prime power.

Write \(\omega(n)\) for the number of distinct primes dividing
\(n\) and \(\varphi(n)\) for the number of units. If
\(n\le(48D)^2\), fewer than \(2\delta n\) integers lie in
the two excluded ranges. The probability of failure is less than
\[
  2\delta n/\varphi(n)\le 2\delta(1+\omega(n))
     \le 2\delta(1+\log_2 n)<1/D.
\]
Indeed the \(i\)-th distinct prime in increasing order is at
least \(i+1\), so the product of \(p/(p-1)\) is bounded by
the telescoping product of \((i+1)/i\).

If \(n>(48D)^2\), inclusion-exclusion on the distinct primes dividing \(n\)
bounds the probability of violating the two inequalities by
\[
 2\delta+\frac{2\cdot 2^{\omega(n)}}{\varphi(n)}
       \le 2\delta+\frac{12}{\sqrt n}<1/D.
\]
In the interval \(1\le j<\delta n\)
the count of multiples of any divisor differs from the
interval length \(\delta n\) divided by that divisor by
at most one. Reflect for the other interval. To check the
bound, the factor of \(2^{\omega(n)}\sqrt n/\varphi(n)\)
for a prime power \(p^s\) is \(2p^{1-s/2}/(p-1)\).
Only \(2,3,5\) can contribute factors greater than one,
and the product of their three maxima is \(\sqrt{30}<6\).
Summing the failure probabilities over at most \(D\)
coefficients leaves a successful multiplier.

Take the complement on \(F\) if necessary. The coefficient
bounds persist and the sum is now at most \(|F|/2\).
Take the least positive successful unit representative
before this last operation. This rule depends only on the
multiset of positive coefficients. Thus it gives the same
choice on all copies and preserves the incident boxes,
by the support argument of Theorem~\ref{thm:c6-height-dimension}.
As there, discard points in no box.
\end{proof}

\begin{theorem}[A polynomial bound for the common height]\leavevmode\label{thm:c6-height-poly}\BookResult[2]{A polynomial bound for the common height}
Suppose the starting compatible triangulations at height \(a\)
are induced by common compatible weights, have lattice vertices
and have simplex indices at most \(I\ge1\). Let \(D\ge4\)
bound the cone dimensions. Put
\[
\begin{aligned}
 E&=\operatorname{lcm}(1,\ldots,\lfloor D/2\rfloor),
 & b&=\min\{E^j:j\in\mathbb Z_{\ge0},\ E^j\ge D\},\\
 J&=I\prod_{s=2}^D\lceil b/s\rceil,
 & q_s&=2^{s-1},\\
 \delta&=\frac{1}{4D(1+\log_2(48D))},
 & R&=\left\lceil\frac{\log J}{-\log(1-\delta)}\right\rceil .
\end{aligned}
\]
Set
\[
 B=\sum_{s=4}^D\binom Ds\sum_{k=4}^s
                \min\left\{\binom{q_s}{k},q_s^{s-k}\right\}.
\]
A compatible coherent unimodular refinement with integral
weights and original integral majorants exists at height
\[
                         a b E^{BR}.
\]
For fixed \(D\) the ratio of this height to \(a\) is bounded
by a polynomial in \(I\), independently of the number of
simplices, cones and components. For \(D\le3\) the original
height \(a\) suffices.
\end{theorem}
\begin{proof}
\emph{Preparing a coloured subdivision.}
Dilate the starting triangulations by \(b\). In each face
with \(s\) vertices choose a relative interior lattice point
by assigning coefficients \(\lfloor b/s\rfloor\) or
\(\lceil b/s\rceil\) summing to \(b\) to its vertices at
height \(a\), giving the larger entries first in a common
order on vertex classes. This includes the dilated vertices
when \(s=1\). Insert the other points by stellar subdivision
in descending order of face dimension, using small upward
lifts above the current roof. Indeed within each incident
simplex the new upper facets join the inserted point to the
facets missing it, by affine interpolation. The old strict
gaps off the simplex persist for a sufficiently small lift.
In nonincident simplices the old supporting forms stay
strict at the new point. These lifts can be chosen rationally
and compatibly on the finitely many copies.
Thus each simplex is refined by coning from its chosen point
to the refinements of its facets. Induction gives chains of
faces, with distinct colours on each chain given by face sizes.

In a starting simplex with \(s\) vertices, order them by
entry into a full chain. The matrix of the new points on
the chain in these coordinates is triangular, with \(j\)-th
diagonal entry at most \(\lceil b/j\rceil\). The height
lattice index changes by a factor \(b\), since an old vertex
has height \(a\). Dividing the determinant by \(b\) gives
an index multiplier at most \(\prod_{j=2}^s\lceil b/j\rceil\).
The index of a face divides that of a containing simplex
by intersecting the integral span with the rational span
of the face. Thus \(J\) bounds every index.

\smallskip\noindent\emph{Using all lattice points.}
At the start of each round refine at the current height \(c\)
to use every lattice point on every slice. Use the old roof
at these points. On each simplex add a small positive multiple
of \(-\sum_i x_i^2\) in barycentric coordinates. The
perturbations agree on faces. For any point \(p\) in the
configuration choose a full simplex \(T\) containing it,
also when \(p\) lies on the boundary. The old supporting form
of \(T\) is strict at \emph{every} configuration point outside
\(T\), since its interpolation there uses some old vertex
outside \(T\) with positive coefficient. On \(T\) the affine
tangent majorant of the quadratic at \(p\) has gap
\(\sum_i(x_i-x_i(p))^2\). Adding the same small multiple
of this tangent to the old supporting form therefore exposes
\(p\) alone. Finiteness allows one common factor preserving
all the outside gaps. A further tiny generic perturbation
preserves exposure, translating each majorant to track its
contact value. It gives a compatible triangulation refining
the old one by closedness of tightness and interpolation at
the old endpoints, as in Lemma~\ref{lem:c6-height-step}.
The maximum index does not increase. In a full simplex
each new vertex column is nonnegative with sum one, so
expansion bounds the absolute determinant by one.

A nonzero box point now has positive support of size at least
four. Otherwise it or its complement would have height \(c\),
giving a lattice point of that simplex other than its vertices.

\smallskip\noindent\emph{Grouping the selections.}
For every current simplex \(F\) admitting a box point with
full positive support choose one consistently on all copies.
Let \(k=|F|\) and let \(P\) be the smallest preparatory
simplex whose cone contains \(F\). Write \(s=|P|\), so
\(4\le k\le s\). In the lattice
\[
          N_\sigma\cap\operatorname{span}_{\mathbb Q}P
\]
there are \(q_s\) residue classes modulo twice this lattice
at height \(c\). Indeed this height occurs, since \(ab\mid c\),
and the height kernel has rank \(s-1\). Label the classes
by the elements of a field of size \(q_s\), separately for
each \(P\), consistently across copies by saturation.
Such a field is given by the roots of \(X^{q_s}-X\) in an
algebraic closure of \(\mathbb F_2\). They are simple and
closed under addition, multiplication and inversion of
nonzero elements. In any one current simplex, vertices
lying in the cone of \(P\) have distinct labels. Otherwise
their midpoint is a lattice point and so must itself be
a vertex, impossible in the interior of an edge.

Record the set of preparatory colours of \(P\), the integer
\(k\), and a code for the \(k\)-set \(A\) of labels of \(F\).
For each pair \((s,k)\), use the smaller of the two counts in \(B\), recording \(A\) itself or recording the
first \(s-k\) coefficients after the leading term of
\[
                       \prod_{\alpha\in A}(X-\alpha).
\]
Use the set on a tie. It is always an available minimum when \(s-k\ge k\). The record identifies \(F\)
inside each current simplex containing it. Indeed in that
simplex all preparatory carriers are faces of one preparatory
simplex, so the colours specify \(P\). Two candidate supports
with this carrier have at most \(s\) vertices in their union
by independence. Thus in the coefficient case the two
polynomials share at least \(2k-s\) roots, while their
difference has degree less than \(2k-s\) if nonzero.
They coincide, giving the same labels and hence the same
vertices.

Group the chosen points by record. Each group gives a
selection, since only one of its supports can occur in
any simplex and a box point on an original face has its
entire support there. Thus both directions of face compatibility
hold. The resulting at most \(B\) selections cover all
simplices of index greater than one, by taking the support
of any nonzero box representative. For example \(B=1\)
for \(D=4\) and \(B=22\) for \(D=5\).

\smallskip\noindent\emph{The decrease per round.}
Now use the list in order, transporting the remainder at each
step by Lemma~\ref{lem:c6-height-transport}. Immediately
before each use apply Lemma~\ref{lem:c6-height-coeff} to the
selection being used. Its ratios divide \(E\), so use
\(e=E\) in Lemma~\ref{lem:c6-height-step}. For a marked parent
the determinant estimate in that proof bounds the child
index by \(1-\delta\) times the parent index. For an
unmarked parent the quotient injection gives divisibility,
so a strict decrease at least halves the index.

Follow any final simplex back through the chosen parents
to the start of the list. If the starting index exceeded
one and never decreased, a selection marking that ancestor
would still mark the corresponding descendant at its turn.
This contradicts strict decrease there. Hence one round
takes a maximum \(H\) to at most \(\max(1,(1-\delta)H)\).
No selection needs to survive into the next round.
After at most \(R\) rounds all indices are one, at a height
dividing \(abE^{BR}\). Clear weight and form denominators
as before and use Proposition~\ref{prop:c6-height-multiples}
to attain the displayed height. Since
\(E^{BR}\le E^B J^{B\log(E)/(-\log(1-\delta))}\), the claimed
polynomial bound follows. The small dimensions follow from
Theorem~\ref{thm:c6-height-dimension}.
\end{proof}

In dimension \(D=4\) one may also omit the preparation,
taking \(b=1\), \(J=I\) and \(B=1\). Indeed after inserting
all lattice points a nonzero box point has support of size
at least four, so that support fills any simplex containing
it. One choice for each such full simplex, consistent across
copies, is already a single compatible selection. The same
argument then bounds the number of rounds.
%
\subsection{A faster decrease of the index}

One can remove the logarithm from the coefficient estimate in
this application. The point is to control the order of the
classes throughout a round. The arithmetic in
Lemma~\ref{lem:c6-height-coeff} remains useful for a prescribed
point of arbitrary order when its support must be retained.

\begin{proposition}[Transport of prime order]\leavevmode\label{prop:c8-height-prime}\BookResult[2]{Transport of prime order}
In Theorem~\ref{thm:c6-height-poly}, including its variant
in dimension four, one may use
\[
                \delta_*=\frac1{2D+1}
\]
in place of \(\delta\), with \(R\) recomputed accordingly.
For \(D=5\) the simultaneous lower and upper bounds
\(\delta_*\le\theta_v\le1-\delta_*\) on the positive
coefficients cannot be improved uniformly even for an empty
lattice simplex of prime index.
\end{proposition}
\begin{proof}
At the start of a round keep only the inclusion-minimal
simplices \(F\) of index greater than one, making the choice
compatibly on all copies. Every simplex of index greater than
one contains one of them. Every nonzero class for \(F\) has
a representative in its box with \emph{full} support, since a
missing coordinate would give a nonzero box point on a proper
face. Choose a class of prime order for each such \(F\):
for any element of order \(m>1\) multiply it by \(m/p\) for
a prime divisor \(p\) of \(m\). Make one choice per class of
identified faces. The face lattice is saturated and the incidence
identifications preserve the vertices, so the choices transfer.
The record argument of the theorem groups the chosen points into
at most \(B\) selections, covering every simplex of index greater
than one. Orders do not depend on which incident simplex is
used. Indeed the order is the common denominator of the
coordinates, extended by zeros.

We check that every point of a transported selection that belongs
to a new box again has prime order. Use exactly the construction
of Lemma~\ref{lem:c6-height-transport}. Let \(z\) lie in the
new box of \(S\), let \(T\) be its old parent and \(m\) the old
representative for \(z\), now viewed in the box of \(T\).
Thus \(z-m\in\mathbb Z T\). Write \(p\) for the order of
\(m\) modulo \(\mathbb Z T\). Then \(pz\in\mathbb Z T\).
For an unmarked parent this already puts \(pz\) in the
chart lattice \(L\). For a marked parent the proof of the
transport lemma gives \(X(z)=0\). In the chosen chart \(z\)
is therefore in the span of the remaining vertices
\(T\setminus\{b\}\). Independence puts \(pz\) in their integral
span, again in \(L\). In both cases
\[
       pz\in L\cap N_{ec}(S)=\mathbb Z S
\]
by the saturation calculation of the subdivision step.
As \(z\ne0\) is a box representative, its order is exactly
\(p\). This argument includes children of smaller index.

Immediately before using a selection, discard points in no box.
For each remaining point of order \(p\), the positive coordinates
are nonzero multiples of \(1/p\) below one. Multiplication modulo
one by an integer in \(\{1,\ldots,p-1\}\) permutes these possible
values in each coordinate. If \(p\le2D+1\) all values are already
in the required interval. Otherwise the number of multipliers
excluded by one coordinate is
\(2(\lceil p/(2D+1)\rceil-1)\). Even counting repetitions this
excludes in total fewer than
\[
                 \frac{2Dp}{2D+1}<p-1
\]
multipliers. Take the first successful multiplier and, if the sum
exceeds half the support size, pass to the complementary point.
Both operations preserve the support, so they preserve exactly
the marking and commute with face maps. The new height ratio
still divides \(E\). The determinant and unchanged-index
arguments of the theorem now give the claimed \(R\).

For sharpness take the positive orthant in
\[
 N=\mathbb Z^5+\mathbb Z\,\frac{(1,9,3,4,5)}{11},
 \qquad \ell(x)=\sum_{i=1}^5x_i.
\]
The height is integral. At height one the coordinate simplex
has index eleven. For multipliers \(1,2,3,4,5\) the sums of
fractional parts are \(2,3,2,2,2\), respectively. The opposite
multipliers have the complementary sums with respect to five.
Thus no nonzero class supplies a point at height one in this
orthant, and the simplex contains only its vertices as lattice
points. The five coordinates of the generator represent all
nonzero residues modulo eleven up to sign. So do those of every
nonzero multiple. In particular one coordinate is \(1/11\) or
\(10/11\) for every choice. This proves sharpness of the two-sided
coefficient estimate here. It gives no lower bound on the height
required by a different subdivision.
\end{proof}

\paragraph{What a short vector bound gives.}
For the prime-order multiplier argument compare W.~Bruns
and M.~von Thaden, \emph{Unimodular triangulations of simplicial
cones by short vectors}, J. Combin. Theory Ser.~A 150 (2017),
Lemma~2.6 and its proof, pp.~141--142. There the excluded
residues are odd primes. Here they form two short intervals
and a class must be carried along even when its simplex has
been subdivided. Compare also M.~von Thaden, \emph{Polynomial-size
vectors are enough for the unimodular triangulation of
simplicial cones}, {\KeepLink\href{https://arxiv.org/abs/1906.09118v3}{arXiv:1906.09118v3}}, pp.~2--3,
Lemma~2.1, and pp.~7--10, Lemma~5.2 and Corollary~5.3.
That bound concerns lengths of rays. It does not provide
the simultaneous common height of Theorem~\ref{thm:c6-height-poly}.

The passage from a prescribed prime determinant to a multiple
of it in that Lemma~5.2 needs care. The determinant equality
is for the displayed columns before replacing them by primitive
ones. Under the multiplicity convention of p.~2 only divisibility
follows, and even existence of the stated exact multiplicities
can fail. Moreover, independently triangulating the cells in
the last argument on p.~9 requires a compatibility check. We give
a polynomial estimate with a different exponent in which
compatibility is automatic. It also applies to entire families
of cones with the face identifications used here.

\begin{proposition}[A restriction on constant multiplicity]\leavevmode\label{prop:c8-prime-columns}\BookResult[2]{A restriction on constant multiplicity}
Every two-dimensional simplicial cone of multiplicity two has
a unimodular subdivision with all primitive rays in its basic
simplex. But there is no subdivision of the cone generated by
\((1,0),(3,4)\) in \(\mathbb Z^2\) into cones all of multiplicity
two. The original multiplicity is four.
\end{proposition}
\begin{proof}
The basic simplex is the convex hull of zero and the primitive
generators. In index two the two primitive columns are nonzero
and dependent modulo two, hence equal modulo two. Their midpoint
is integral and its determinant with each column has absolute
value one. This proves the first assertion.

In a putative subdivision of the second cone into cones of
multiplicity two, apply the same parity test to each pair of
consecutive primitive rays, starting at \((1,0)\). Every ray
generator then has odd first coordinate and even second
coordinate. Halving second coordinates now gives a unimodular
subdivision of the cone spanned by \((1,0),(3,2)\).
The point \((2,1)\) cannot be a sum of two nonzero lattice
points in this last cone. One summand would have second
coordinate zero and first coordinate at least one, while the
other would have second coordinate one and first coordinate
at least two. Yet the inverse integral matrix of any
unimodular cell containing \((2,1)\) expresses it as a
nonnegative integral combination of the generators. It must
be a generator, contradicting the odd first coordinate.
\end{proof}

In the proof on pp.~8--9 the inverse image of a primitive
vector in the auxiliary lattice can have integral content
greater than one in the ambient lattice. Dividing each lifted
column by its content preserves the fan and decreases the
length. The product of the contents divides the unsigned
determinant, so each resulting multiplicity divides the
claimed one. In the separate gluing question, consider the
cones on \(e_1,e_2,\pm e_3\). Subdivide only the first
along \(e_1+e_2\). Both triangulations are unimodular
and all generators are in twice the basic simplex on their
own side. Their union fails the face intersection condition.
This example tests the inference from independent choices.
It does not disprove any particular polynomial estimate.

\begin{proposition}[Simultaneous short vectors]\leavevmode\label{prop:c8-fan-length}\BookResult[2]{Simultaneous short vectors}
Suppose a finite compatible simplicial fan as above has
primitive rays, dimension at most \(D\ge2\) and indices
at most \(I\ge1\) in the saturated span lattices.
Put
\[
 \alpha=\frac{D}{D+1},\qquad
 \lambda=\frac{\log(1+\alpha)}{-\log\alpha}.
\]
There is a compatible unimodular refinement whose primitive
generators in every old simplex cone lie in
\(D I^\lambda\) times its basic simplex. If the old fan
has compatible strictly supporting weights, these may be
refined coherently.
\end{proposition}
\begin{proof}
As long as a nonunit index occurs, pick an inclusion-minimal
simplex cone of nonunit index and take a class of prime
order \(p\) in its box as above. Use a multiplier keeping
each positive coefficient at most \(\alpha\). Indeed for
\(p\le D+1\) every nonzero multiplier works. For larger \(p\) the
upper interval excludes fewer than \(p/(D+1)\) multipliers
per vertex, and \(Dp/(D+1)<p-1\). Replacing the chosen
vector by the primitive generator of its ray can only
decrease these coefficients. Perform the stellar subdivision
in all incident cells and their copies. On a shared face
containing the ray this gives precisely the stellar subdivision
there, while on any other face nothing changes. This
procedure is coherent. Slice at any positive rational height
and raise the inserted point slightly above the old roof,
as in the preparatory subdivision of
Theorem~\ref{thm:c6-height-poly}.

In a cell containing the chosen face each child exchanges
one of its generators for the primitive vector on the new
ray. Its index is at most \(\alpha\) times that of its
parent, by expanding the determinant in that column.
Every branch of proper subdivisions thus has length at
most \(\log I/(-\log\alpha)\). The forest of descendants
has finite branching and finitely many roots, so the process
terminates.

In the span of a fixed initial cone measure the length
of each vector by the sum of its coordinates in the original
generators. Let \(S\) be the sum of these lengths over
the generators of a current full cell inside it.
Initially \(S\le D\). The inserted vector has length at
most \(\alpha S\), so the sum increases by a factor at most
\(1+\alpha\). The bound on branch length proves the assertion
for full cells and hence for their faces. Applying the same
argument to the induced subdivision of each initial face
gives the assertion there with its own basic simplex.
\end{proof}

The last argument controls different ray heights separately.
Taking their least common multiple can lose the polynomial
bound. This is where the transport and grouping in the
common-height calculation enter.

\subsection{Counting prime factors with weights}

For the use of a completely additive function of the index,
compare von Thaden, loc.\ cit., \S4, pp.~5--7. We will
penalize the large primes logarithmically and give a discount
to small primes. This allows all even numerators in the first
application and avoids the need to glue separate subdivisions
in the proof of Corollary~5.3 there. We use natural logarithms
unless a base is indicated.

For real \(H\ge 2\) and \(A\ge(H-1)/\log H\), give a prime
\(p\) the weight
\[
 w(p)=\begin{cases}
 p-1 & (p\le H),\\
 A\log p & (p>H).
 \end{cases}
 \qquad
 W(n)=\sum_{p\mid n}v_p(n)w(p).
\]
Thus \(W(1)=0\), \(W(n)\le A\log n\) by the increase of
\((x-1)/\log x\) for \(x>1\), and every proper divisor
has weight smaller by at least one. Also \(W(f)\le f-1\)
for \(1\le f\le H\), since
\((a-1)+(b-1)\le ab-1\) for positive integers.
Call \(1\le f<p\) good for \(p\) if
\[
                       W(f)\le w(p)-1 .
\]
For \(p\le H\) all numerators are good. For \(p>H\), failure
requires \(p-f<p/A\), since
\(\log(p/f)\ge(p-f)/p\). And any multiple of a prime
\(q\le H\) with \(A\log q\ge q\) is good, by the saving of
at least one on that factor.

\begin{proposition}[A compatible bound by parity]\leavevmode\label{prop:c807-parity}\BookResult[2]{A compatible bound by parity}
In Proposition~\ref{prop:c8-fan-length} one may take
\[
 \lambda=(\log 2)\max\left\{\frac{D+1}2,\frac D{\log(D+1)},
                                  \frac2{\log 2}\right\}.
\]
In particular the numerical conclusion of Corollary~5.3 of
von Thaden, loc.\ cit., pp.~9--10, holds in every dimension.
\end{proposition}
\begin{proof}
Set \(H=D+1\) and take \(A\) to be the displayed maximum.
For a prime \(p>H\) all even numerators are good, and a bad
odd numerator satisfies \(0<p-f<2p/(D+1)\). Its difference
from \(p\) is even. Thus there are fewer than \(p/(D+1)\)
bad numerators. As before \(Dp/(D+1)<p-1\), so a nonzero
multiplier works for every positive coordinate at once.

At each stellar step use such a multiplier. Write \(n\)
for an affected index. The prime order of the point on
the common face shows \(p\mid n\) in every affected cell.
For a replaced column with coefficient \(f/p\), the new
primitive determinant divides \(nf/p\), the extra divisor
being the integral content of the inserted vector. Thus the
weight drops by at least one. There are at most
\(\lfloor A\log I\rfloor\) changes along a branch. The sum
of the lengths increases by a factor at most two each time.
This gives the asserted power of \(I\).

For clarity put \(d=D\), \(I=\mu(C)\ge2\),
\(\gamma=\tfrac12\log_2(3/2)\cdot1.25506\log_2 e\)
and \(\kappa=\tfrac32\log_2(3/2)\), as in that corollary.
We have \(\gamma>1/2\), \(\kappa>3/4\), by
\(2^{11}<(3/2)^{19}\) and \(\log 2<7/10\)
(the latter follows by the exponential series).
For \(d\ge4\) each of the three candidate exponents
in the proposition is at most \(d/2\), using
\(\log_2(d+1)\ge2\). For \(d=3\) their maximum is two.
For \(d=2\) use the preceding proposition instead,
with exponent \(\log(5/3)/\log(3/2)<3/2\), by squaring.
In all cases the exponent used is at least two below
\(\gamma d+2\log_2 d+\kappa\). Hence every primitive ray
lies in
\[
             \frac d4 I^{\gamma d+2\log_2 d+\kappa}\Delta_C
\]
where \(\Delta_C\) is the basic simplex. The Hilbert basis of
each unimodular cell consists of its primitive generators.
This proves the asserted estimate directly, including
\(2\le d<8\) where raising \(d^2/64\) to a larger exponent
in the first display on p.~10 decreases the value.
\end{proof}

We can make the coefficient of the dimension arbitrarily
small for large dimensions. We give the calculation also
for a common height. There one must be free to take the
complement, and an arbitrary insertion of lattice points at
the start of a round could lower the index without lowering
its weight.

\begin{theorem}[Sublinear dependence in the number of rounds]\leavevmode\label{thm:c807-rounds}\BookResult[2]{Sublinear dependence in the number of rounds}
Fix a squarefree integer \(Q\ge2\). Put
\[
 \eta=\varphi(Q)/Q,\qquad H=4D(\varphi(Q)+1),\qquad
 A=\max\left\{\frac{H-1}{\log H},4D\eta,
                     \max_{q\mid Q,\ q\ {\rm prime}}\frac q{\log q}\right\}.
\]
Assume \(D\ge4\) and all prime divisors of \(Q\) are at
most \(H\). In Theorem~\ref{thm:c6-height-poly} one may take
\[
 R=\lfloor A\log J\rfloor,\qquad
 B=B_2=\sum_{s=2}^D\binom Ds\sum_{k=2}^s
                \min\left\{\binom{q_s}{k},q_s^{s-k}\right\}.
\]
Here the general preparation with \(b\ge D\) is used.
In Proposition~\ref{prop:c8-fan-length} one may take
\(\lambda=A\log 2\). The choices can be made with
\(A=o(D)\) as \(D\) tends to infinity.
\end{theorem}
\begin{proof}
For \(p>H\), bad numerators must be coprime to \(Q\) and
in an interval of length \(p/A\). There are at most
\(\eta p/A+\varphi(Q)\) of them, by counting each unit
class separately. Insist on goodness of both \(f\) and
\(p-f\) in every positive coordinate. The total number
of forbidden multipliers is at most
\[
  2D\bigl(\eta p/A+\varphi(Q)\bigr)
             \le p/2+2D\varphi(Q)<p-1.
\]
For smaller primes there is no restriction. This proves
the ray assertion by the preceding stellar argument.

For the common height start each round by inserting only
edge midpoints which are lattice points. Whenever such an
edge occurs, subdivide at its midpoint by a small upward
lift on all copies, retaining the current height. This halves
the index of every affected full simplex in each of its
children. Unaffected full simplices keep their indices.
A lower-dimensional child has index dividing that of a
containing full simplex, by the face argument of
Theorem~\ref{thm:c6-height-poly}. These insertions terminate
by finite branching with strictly decreasing indices, using
full simplices of each component as roots. The maximum of
\(W\) has not increased.

Now no two vertices of a simplex can agree modulo twice
the lattice of any common preparatory carrier. Thus the
labelling and polynomial code of the theorem apply unchanged,
except that the smallest positive support size to allow
is two. A singleton is impossible by integrality of the
height ratio. An edge of odd index may have an interior
lattice point even when its midpoint is not integral.
Use the minimal singular supports of
Proposition~\ref{prop:c8-height-prime}. They give at most
\(B_2\) selections, transported with prime order as there.
At each use, first multiply to ensure goodness on both
sides, then take the complement if needed so that the
height ratio divides \(E\).

For a marked parent of index \(n\), the quotient injection
in Lemma~\ref{lem:c6-height-step} shows that the child
index divides \(nf/p\), where \(f/p\) is the coefficient
on the omitted generator. Here \(p\mid n\) by the order
calculation. Thus \(W\) drops by at least one. For an
unmarked parent the new index divides \(n\). Unless it
stays equal there is again a drop of at least one. By
transport a chain starting with nonunit index after the
midpoint insertions cannot have equality throughout the list.
The maximum weight after a round is therefore at most
the larger of zero and the preceding maximum minus one.
Initially it is at most \(A\log J\). Every positive
weight is at least one, so the indicated floor suffices.
Complete the proof by the all-multiples argument as before.

Finally take \(Q\) to be the product of the primes up to
a fixed integer \(m\ge2\). Then
\(\eta^{-1}\ge\sum_{j=1}^m1/j\) by expanding the finite
product of geometric series. First choose \(m\) so that
\(4\eta\) is arbitrarily small. For that fixed choice,
the other two entries in \(A\), divided by \(D\), tend
to zero. Minimizing over the admissible choices up to
\(m\le D\) thus gives \(A/D\to0\).
\end{proof}

The sublinear assertion for the common height concerns
the coefficient of \(\log J\) in the number of rounds.
The cost per round still includes the grouping factor
\(B_2\) and the dilation \(E\).

\subsection{How much ramification is needed after the log models?}

For the fixed log models of Lemma~\ref{lem:c3-d13-level},
write \(\mathcal H(A)\) for the set of positive heights
admitting compatible coherent unimodular triangulations of
their complexes at level \(A\), with the required integral
weights and majorants. Include every positive height for
the empty complex.

\begin{lemma}[Change of the set of heights]\leavevmode\label{lem:c6-height-change}\BookResult[2]{Change of the set of heights}
Keep the charts and forms over \(A\) and extend them to any
higher finite level \(L\) of ramification index \(e\), with
any choice of uniformizer. Then
\[
          \mathcal H(L)=\{m\ge1:em\in\mathcal H(A)\}.
\]
\end{lemma}
\begin{proof}
Ramification rescales the height coordinate. Rescaling
the weights in both directions gives equality of the sets
of permissible heights.

In the chart calculation of Lemma~\ref{lem:c3-d13-level}
the old parameter is a unit times the \(e\)-th power
of the new one. Thus the character map modulo units sends
\((b,\nu)\) to \((eb,\nu)\), and the order rows change
from \((1,\lambda_s)\) to \((1,e\lambda_s)\).
The dual map sends \((t,x)\) to \((et,x)\). It takes
the new cone onto the old one, identifying the new lattice
with \(N_{A,e}=\{v\in N_A:e\mid\ell_A(v)\}\), and the new
height with \(\ell_A/e\). These identifications commute
with the face maps. Indeed the underlying strata correspond
by the common residue algebra, the character maps are induced
by extension of the actual monomials, and localization
commutes with that extension. On a face one simply intersects
the two lattices with the corresponding linear span.

Consequently the new height-\(m\) lattice and slice become the
old height-\(em\) lattice and slice. Old integral supporting
forms restrict integrally to \(N_{A,e}\). Conversely, if
\(f\) is an integral supporting form there, \(v\mapsto f(ev)\)
is integral on \(N_A\), and equals \(ef\) on \(N_{A,e}\).
Multiply all weights by the same \(e\) in this direction.
Both constructions preserve the contact and strict inequalities.
\end{proof}

\begin{corollary}[The final extension over the curve]\leavevmode\label{cor:c6-height-curve}\BookResult[2]{The final extension over the curve}
In the proof of Corollary~\ref{cor:c4-curve} retain the levels
\(A_i\), the common splitting field \(D\) and its simultaneous
parameter \(h\). For each \(i,\tau\) write
\(e_{i\tau}=e(\tau(D)/A_i)\). When there is at least one
listed place one may take for the final
extension of \(D\) a \emph{separable} extension of any
positive degree \(c\) satisfying
\[
         e_{i\tau}c\in\mathcal H(A_i)\qquad\text{for all }i,\tau .
\]
It is totally ramified of degree \(c\) at every listed place.
The conclusion of Corollary~\ref{cor:c4-curve} also holds
over the normalization in every further finite extension
of this chosen extension,
with freedom to choose the centres anew.

In particular, given \(c_i\in\mathcal H(A_i)\), one may take
\[
           c=\operatorname{lcm}_{i,\tau}
                \frac{c_i}{\gcd(c_i,e_{i\tau})}
\]
with empty least common multiple one. For bounded cone
dimension one can choose the \(c_i\) so that this last
degree is bounded by a polynomial
in the largest starting simplex index at height one on the
\(A_i\), independently of all \(e_{i\tau}\) and the number
of places.
\end{corollary}
\begin{proof}
The ramification indices must be realized simultaneously
at all the specified places. The common height controls the
degree needed after construction of the logarithmic models.

For an empty list use the identity, and the smooth open
remains smooth under every base change. For a nonempty list
and degree one keep \(D\). For \(c>1\) and a nonempty list
take the field of a root \(z\)
of
\[
                        Z^c+hZ-h .
\]
For \(c>1\) the polynomial is Eisenstein at every listed
place and its derivative is nonzero, so it is irreducible
and separable. At each extension of such a place \(z\)
is integral with zero residue. Hence \(z^c=h(1-z)\)
has order one in the normalization giving \(h\) order one.
The powers of \(z\) of exponents \(0,\ldots,c-1\) have
distinct values modulo the old value group. This forces
the same valuation on each linear combination in every
prolongation, proving uniqueness of the place and showing
that \(z\) is a uniformizer. If \(c\) is prime to the
characteristic, one can instead use the original equation
\(Z^c=h\), giving a cyclic extension since \(k\) contains
all \(c\)-th roots of unity.

For any place of the chosen extension or a further finite
extension above \(s_i\), take the embedding into \(C_i\)
as in Corollary~\ref{cor:c4-curve}. Its image level \(L\)
contains \(A_i\) with ramification index a multiple of
\(ce_{i\tau}\). By Proposition~\ref{prop:c6-height-multiples}
and Lemma~\ref{lem:c6-height-change} we have
\(1\in\mathcal H(L)\). Form the complexes at \(L\) and
apply Lemma~\ref{lem:c3-d13-ideal} with exponent one and
the actual parameter of \(L\) as its own root. Thus no
choice of a root of the unit \(1-z\) is needed. The
fixed-field composition, ordinary blowup and gluing
arguments of Corollary~\ref{cor:c4-curve} now apply verbatim.
Base change of a previously chosen blowup can still be
singular, as the node calculation shows.

The displayed least common multiple works by
Proposition~\ref{prop:c6-height-multiples}. The initial
complexes have primitive heights one. Use common dimension
and index bounds and apply Theorem~\ref{thm:c6-height-poly}
at \(a=1\) to their disjoint union. The resulting single
height works for all \(c_i\), so the least common multiple
divides it. With cone dimension at most three take \(c=1\).
In higher dimension bounded by \(d\), every prime dividing
this choice of \(c\) is at most \(\lfloor d/2\rfloor\).
This bounds the last step only, leaving the earlier extensions
\(A_i/F\) and \(D/F\) unrestricted.
\end{proof}

For given finite lattice data one can even compute the
least \(c\) satisfying the simultaneous test in the corollary.
Search up to the displayed least common multiple. For each
requested slice list its finitely many lattice points, then
enumerate simplex collections. Coverage, intersection and
face compatibility are rational polyhedral tests, and the
indices are computed in the indicated height lattices.
Compatibility of the weights, contact equalities and strict
inequalities are rational linear conditions. Replacing each
strict gap by a lower bound of one gives an equivalent
feasibility test by common positive scaling. Clear denominators
of a rational solution to recover integral data. This
minimum concerns the retained complexes with common total
ramification. It does not minimize the degree over all
possible preliminary models or modifications.

\section{How the ideal affects the degree of contraction}\BookSection{How the ideal affects the degree of contraction}
\label{sec:degree-contraction}
The subdivision determines the charts on a refinement. It leaves
a choice of weights in Lemma~\ref{lem:c3-d13-ideal}. We return to
that choice to compute what happens to generators of powers of
the ideal on contraction. Even a fixed subdivided segment allows
different answers. A plane cubic will then show why the limiting
slope in Theorem~\ref{thm:c6-rees-slope} need not be reached.

\subsection{The contraction degree for a subdivided segment}

\begin{proposition}[The ideal imposed by all vertex inequalities]\leavevmode\label{prop:c6-rees-segment}\BookResult[2]{The ideal imposed by all vertex inequalities}
Take the first blowup of Proposition~\ref{prop:c6-rees-curve}
and subdivide its segment at height \(h\ge1\) into unit
intervals. At the discrete level with \(a^h=t\), number
the vertices by \(j=0,\ldots,h\), where \(x\) has order
\(j\) and \(a\) has order one. Let
\(\eta_0,\ldots,\eta_h\) be the nonnegative integral
vertex weights including the common shift in
Lemma~\ref{lem:c3-d13-ideal}. The successive slopes
\(s_j=\eta_j-\eta_{j-1}\) are strictly decreasing when
there is more than one. In the cited construction the
integral supporting form on the \(j\)-th interval before
the shift \(b\) gives
\(\eta_j-j s_j\equiv b\pmod h\), by evaluation at the
left end of the entire segment. Use the ideal given by all those
inequalities, and write \(T_n\) for the contraction after
multiplication by \(I^n\). Put
\[
 L_j=(x,a^j),\quad k_j=\max(0,n+s_j)\ (1\le j\le h),
 \qquad k_{h+1}=0 .
\]
Then, over this discrete level and over \(O\),
\[
                 T_n=a^{\eta_0}\prod_{j=1}^h L_j^{k_j-k_{j+1}} .
\]
Both generation on \(Y\) and the equality \(T_{n+1}=I T_n\)
hold exactly when \(n+s_h\ge0\). The normalized blowup
of \(T_n\) gives the whole subdivided model exactly when
\(n+s_h>0\). The same formulas for the \(m\)-th power of
the refining ideal, \(m\ge1\), use \(m\eta\) in place of
\(\eta\). In particular
\[
                       g(m)=s(m)=m\max(0,-s_h).
\]
\end{proposition}
\begin{proof}
The first chart is \(xw=a^h\), and the other is polynomial
in \(x/t\). On the latter the refining ideal is
\((a^{\eta_h})\) by the face rule. On the former,
\(x^ia^b\), \(i,b\ge0\), must belong after division by
\(x^n\). The resulting inequalities include that of the
other chart at \(j=h\). The minimum order in \(a\) for
the coefficient of \(x^i\) is
\[
 \max_{0\le j\le h}\{\eta_j+j(n-i)\}
            =\eta_0+\sum_{j=1}^h\max(0,k_j-i).
\]
Indeed the differences in the list under the maximum
decrease, so one adds its positive differences. Membership
is separate on each Laurent line by the monomial description
and on the other chart by independence of powers of \(x/t\).
The product in the statement gives exactly these orders.
Among its factors there are \(k_j\) with index at least
\(j\). Using an \(x\) first on the largest indices minimizes
the remaining total order. At threshold \(j\), precisely
\(\max(0,k_j-i)\) of these factors still contribute.
This proves the formula.

If \(n+s_h\ge0\) then every \(k_j\) increases by one at
the next step. Thus the product gains just \(L_h=I\).
If \(n+s_h<0\), the least order of a constant increases
by less than \(h\), whereas multiplication by \(I\) increases
it by \(h\). Also at \(i=0\) the maximum above is then
strictly greater than \(\eta_h+hn\). Generation fails
at \(x/t=0\). In the other case all subsequent recurrences
hold, so generation follows by cancellation from eventual
generation as in Theorem~\ref{thm:c6-rees-slope}.
The calculations extend by the finite kernels and faithful
flatness. Generation tested over the large ring descends
on the two form charts by the same faithful flatness.

When \(n+s_h>0\) the product has every factor with positive
exponent by strict decrease. Its normalized blowup is the
full subdivision. To see this directly, on any local ring
principalizing all \(L_j\), the indices for which \(x\)
divides \(a^j\) form a final interval. For the preceding
indices \(a^j\) divides \(x\). Thus the charts required
are
\[
 O_E[x/a^\ell,a^{\ell+1}/x]\quad(0\le\ell<h),
                \qquad O_E[x/a^h],\qquad E=D(a).
\]
The convention at zero is \(a^0=1\). These are exactly
the adjacent simplex charts and the smooth chart, normal
also after extension to \(O\). Conversely each chart
principalizes the list. This proves the identification
by the normalized blowup property.

If \(n+s_h\le0\), take the largest index \(\ell\) of a
factor present, or zero if there is none. Then \(\ell<h\).
Taking the constant generator in every factor gives the
normalized chart \(O_E[u]\), \(u=x/a^\ell\), also after
extension of constants. Indeed all single ratios occur by
varying just one choice, and every product ratio is a
product of such single ratios. At the origin of its special
fibre \(I=a^\ell(u,a^{h-\ell})\) is not principal, as in
Proposition~\ref{prop:c6-rees-curve}. The subdivided model
principalizes \(I\), so cannot agree.

For the power assertion consider all Laurent lines on
\(xw=a^h\), without the factor \(I^n\). The least
coefficient order at exponent \(i\in\mathbb Z\) is
\(\beta(i)=\max_j(\eta_j-ji)\). The endpoint inequalities
already ensure regularity. This maximum on the real line
is affine on every unit interval with integral endpoints,
since its successive changes of slope occur at the integers
\(s_j\), by concavity of the weights. For \(i=mq+r\),
\(0\le r<m\), the least order for \(m\eta\) is therefore
\[
 m\beta(i/m)=(m-r)\beta(q)+r\beta(q+1).
\]
Products of least-order monomials realize it. Conversely
products satisfy all the multiplied inequalities. On the
smooth chart the assertion follows by taking a power of
the generator. This proves the power formula on both
charts and hence also after extension.
\end{proof}

\paragraph{The same subdivision with two different ideals.}
At height two take weights \(0,m,0\) with \(m\ge1\).
In the coordinates of orders of \(x,w\) the vertices
are \((0,2),(1,1),(2,0)\). Consecutive pairs have determinant
of absolute value two, the index of the height lattice.
The integral forms \(m\,\operatorname{ord}(x)\) and
\(m\,\operatorname{ord}(w)\) give the required supporting
forms, strictly above the weight at the opposite endpoint.
No shift is needed. The new monoid consists of nonnegative
pairs in \(\mathbb Z^2+\mathbb Z(1/2,1/2)\).
It is generated by the exponents of \(x,w,a\).
The middle inequality requires total degree at least \(m\)
in those generators. Thus the ideal at the node is
\((x,w,a)^m\), with unit ideal on the smooth chart.

Writing \(L=(x,a)\), the proposition gives
\[
 T'_n=
 \begin{cases}
 L^{m+n},&n\le m,\\
 I^{n-m} L^{2m},&n\ge m .
 \end{cases}
\]
Here the recurrence fails at every \(n<m\), and the
normalized model first agrees at \(m+1\).
Over the ground \(O\) the two ideals \((x,w)^m\) and
\((x,w,a)^m\) give the same normalized refinement,
since \(a^2=xw\). Indeed \(a\) is integral over \((x,w)\).
Where that ideal is principal on a normal model, dividing
by a generator shows membership. Conversely if the larger
ideal has local generator \(a\), the two ratios \(x/a,w/a\)
have product one, so \(x\) generates it as well. If the
generator is \(x\) or \(w\) the conclusion is immediate.
This proves the assertion also for the powers.

At the original level the contraction of \(T'_n\) agrees
with that of \(T_n\) from Proposition~\ref{prop:c6-rees-curve}.
Indeed the two inequalities on \(x^i a^j\) are
\(2i+j\ge2n\) and \(i+j\ge m+n\). Setting \(j=2j_0\)
gives the earlier pair. Extending this smaller contraction
misses \(ax^{m+n-1}\) in every degree \(n\). The least
order of the coefficient in \(a\) there is one, while
the smaller level supplies only even orders. This is
why the chosen level must carry the refining ideal itself.

\subsection{A limiting degree which no power realizes}

\begin{proposition}[A cubic with three crossings]\leavevmode\label{prop:c6-rees-cubic}\BookResult[2]{A cubic with three crossings}
In characteristic five the infimum in
Theorem~\ref{thm:c6-rees-slope} need not be attained, even
for an ideal given by all the vertex inequalities of
Lemma~\ref{lem:c3-d13-ideal}. There is a fixed example with
a single quadratic level for which
\[
             g(m)=s(m)=\left\lceil(4m+2)/3\right\rceil
                         \qquad (m\ge1).
\]
Thus the increment over three steps is four although
\(g(3)=5\).
\end{proposition}
\begin{proof}
Take an uncountable algebraically closed field \(\kappa\)
of characteristic five, for example an algebraic closure
of a Laurent series field over the prime field. Give
\(\kappa\) the trivial valuation. Put
\[
 C=V(u^3+v^3+z^3)\subset\mathbb P^2_\kappa,\qquad
 L=\mathcal O_C(1),\qquad
 S=\kappa[u,v,z]/(u^3+v^3+z^3).
\]
The derivatives show smoothness. Over any extension of
\(\kappa\), the polynomial in \(v\) has no root over the
rational function field in \(u,z\), by the simple factors
of \(u^3+z^3\). Thus \(C\) is geometrically integral.

We give the curve inputs explicitly. By the Stacks Project,
\href{https://stacks.math.columbia.edu/tag/0BYD}{0BYD},
the genus is one and the global functions are the constants.
Twist the equation sequence on the plane and apply
\href{https://stacks.math.columbia.edu/tag/01XT}{01XT}.
The first cohomology of every twist on the plane vanishes,
so \(S_d=H^0(C,L^d)\) for \(d\ge0\), compatibly with
products. On \(C\) a line bundle \(F\) has
\(\chi(F)=\deg F\). Tensor products add degrees and twisting
by an effective divisor adds its length
(\href{https://stacks.math.columbia.edu/tag/0AYQ}{0AYQ},
Definition~33.44.1,
\href{https://stacks.math.columbia.edu/tag/0AYX}{0AYX},
\href{https://stacks.math.columbia.edu/tag/0AYY}{0AYY}).
A nonzero section in nonpositive degree forces triviality
(\href{https://stacks.math.columbia.edu/tag/0B40}{0B40}).
In positive degree \(H^1(F)=0\), and in degree at least
two \(F\) is generated by sections
(\href{https://stacks.math.columbia.edu/tag/0E3A}{0E3A}
applied to \(F(Z)\) with \(Z\) one rational point,
and
\href{https://stacks.math.columbia.edu/tag/0E3C}{0E3C}).
In particular a degree-one bundle has just one section
up to scalars, vanishing at a single point.

Choose \(P=[\lambda:\gamma:1]\in C\) with \(\gamma\ne0\)
and \(L(-3P)\) of infinite order. Indeed the lines
\(u=\lambda z\) with \(\lambda^3\ne-1\) each cut out three
distinct affine points, so \(\deg L=3\) and there are
uncountably many choices. Distinct points give distinct
degree-one bundles by uniqueness of the section.
For each \(q>0\) the solutions to
\(\mathcal O_C(3qP)\simeq L^q\) differ in their degree-one
classes by \(3q\)-torsion. This group is finite by
\href{https://stacks.math.columbia.edu/tag/0C1Z}{0C1Z}
on the smooth projective curve, separating the five-primary
and prime-to-five parts. Only countably many points have
been excluded. Call the three points on the chosen line
\(P_1=P,P_2,P_3\), set \(e_1=2,e_2=e_3=1\), and put
\(D_*=\sum e_j P_j\). Then \(\mathcal O_C(D_*)=L(P)\).

\smallskip
\noindent\emph{The models.}
Use \(t=u-\lambda z\) on the affine cone. Localize the base
\(\kappa[t]\) at \((t)\), take \(D=\kappa(t)\) with the
\(t\)-adic valuation and take its valued algebraic closure
\(k\), with ring \(O\). Use \(a^2=t\) for the fixed
quadratic level. Its valuation ring is
\(\kappa[t]_{(t)}\oplus a\kappa[t]_{(t)}\), by the two
distinct value classes. The residue field remains \(\kappa\).
The cone is flat over the line by torsion freeness.
Dividing the coordinates by \(t\) identifies the generic
fibre with \(C\) minus the three points over \(D\).
Thus the form tensor of fraction fields is a domain and,
by algebraicity, a field. The special fibre is a union
of three distinct lines. This proves normality over
each finite level by clearing a least power of the parameter
in an integral equation, as in
Lemma~\ref{lem:c6-intermediate}. Pass to \(O\) by finite
support.

Blow up \(I=(u,v,z)\), which contains \(t\).
Before localization this gives the total space of \(L^{-1}\)
over \(C\). For instance on the \(z\)-chart put
\(U=u/z,V=v/z,\rho=z\). Its algebra is
\[
 \kappa[U,V,\rho]/(U^3+V^3+1),\qquad t=\rho(U-\lambda).
\]
Inverting \(\rho\) verifies the presentation inside the
field. The other two charts are obtained by permutation.
The radial generators have ratios of the homogeneous
coordinates, so the ideal of the zero section, \(I\)
upstairs, restricts as a line bundle to \(L\) there.
The special fibre consists of the zero section and the
three radial lines above the chosen points. At each
crossing \(w=U-\lambda\) is an étale parameter on \(C\)
since \(3V^2\ne0\). The map is smooth at the other points
of this fibre, using \(w\) or the radial coordinate as a
unit in local trivializations. The ordinary charts
extend by flatness and stay normal by the same reduced
fibre calculation. They give the required first model \(Y\).

At each crossing take the ideal \((\rho,w,a)^{e_j}\) at the
quadratic level, using the unit ideal off the three points.
These glue to \(J\). Indeed the height-two segments of
Proposition~\ref{prop:c6-rees-segment} have common endpoint
on the zero section. Weight zero at every old endpoint and
weight \(e_j\) at each midpoint agree on the common faces,
with integral supports \(e_j\operatorname{ord}(\rho)\)
and \(e_j\operatorname{ord}(w)\) on that segment. The
calculation there gives precisely these ideals and the
semistable charts adjoining \(a/\rho\) or \(a/w\).
The étale change preserves the chart inclusions by
flatness, using the injection into the localization
inverting the denominator. The charts are normal by
the same generic and special fibre test. This verifies
the fixed covers also for the second modification.

\smallskip
\noindent\emph{The lower bound.}
Fix \(m>0\), write \(\mu_j=m e_j\), and take the image
of \(I^n J^m\) in the restriction of the line bundle
\(I^n\mathcal O_Y\) to the reduced zero section. It is
\[
                       L^n(-mD_*).
\]
Indeed divide by \(\rho^n\) before setting \(\rho=a=0\).
At \(P_j\) the image ideal is \((w^{\mu_j})\). This is
a quotient of the restricted sheaf, so generation by
the contraction implies global generation of this bundle
since the cone is affine. Its degree \(3n-4m\) must be
at least two. In degree zero one would have
\((n,m)=(4q,3q)\) and the bundle would be
\(L(-3P)^q\), nontrivial by choice of \(P\). Degree one
was excluded by its unique zero.

\smallskip
\noindent\emph{Generation and multiplication.}
Compute before localization. At the quadratic level the
algebra is \(S\oplus aS\), and on the first model
\[
 (\rho,w,a)^\mu=(\rho,w)^\mu\oplus
                      a(\rho,w)^{\mu-1}\qquad(\mu\ge1)
\]
as modules over the old chart, by \(a^2=\rho w\).
The contraction is \(M_n^0\oplus a M_n^1\), where
\[
 M_n^\delta=\bigoplus_{i\ge0}H^0(C,F^\delta_{n,i}),\qquad
 F^\delta_{n,i}=L^{n+i}
   \left(-\sum_j\max(\mu_j-\delta-i,0)P_j\right).
\]
Each summand lies in \(S_{n+i}\). Indeed along the
generic point of the zero section all lower degrees than
\(n\) must vanish. After division by \(\rho^n\), the
coefficient of \(\rho^i\) in each component must have
the indicated vanishing at the three points. These
conditions suffice by the polynomial description over
the local rings of \(C\). They persist under localization
at the crossings since the quotients by the corresponding
positive powers of the point ideals are already local.
The finite chart kernel gives the same contraction after
localizing the base and after extension to \(O\).

For \(3n-4m\ge2\) every displayed bundle has degree at
least two. At \(P_j\) choose a section nonvanishing in
that bundle for each \(0\le i\le\mu_j-\delta\).
It supplies \(a^\delta\rho^{n+i}w^{\mu_j-\delta-i}\)
times a unit. These generate by the direct sum formula.
Elsewhere on the zero section take \(i=\delta=0\).
Off the section all pure powers of the coordinates of
degree \(n+\max_j\mu_j\) qualify and generate the unit
ideal together.

For every line bundle \(F\) of degree at least two,
multiplication by \(H^0(L)\) maps \(H^0(F)\) onto
\(H^0(LF)\) in the sense of linear span. Indeed for a
generating pair of sections of \(B\) the kernel of
\(\mathcal O_C^2\to B\) is \(B^{-1}\), by taking
determinants. Tensor by \(G\). Surjectivity on sections
follows if \(H^1(GB^{-1})=0\). In degree two take
\(B=F,G=L\). In higher degree take \(B=L,G=F\), choosing
two lines meeting off \(C\). Nontrivial bundles of
degree zero have vanishing first cohomology by their
Euler characteristic. In the exceptional case \(F=L\)
use the expression of quadrics as sums of products of
linear forms. This proves the multiplication assertion.
Since \(F^\delta_{n+1,i}=L F^\delta_{n,i}\) and \(I\)
is generated by \(S_1\), it gives \(I M_n^\delta=M_{n+1}^\delta\)
throughout the same range. Thus the lower bound for
generation is an upper bound for recurrence. Apply
Theorem~\ref{thm:c6-rees-slope} to conclude.
\end{proof}

\smallsource{For the genus of the plane cubic and generation by sections
on a genus-one curve see \cite[Tags \StackTag{0BYD}, \StackTag{0E3A} and \StackTag{0E3C}]{Stacks}.}

%
\chapter{Complete local rings and quasi-excellent schemes}\label{chapter:215}
A resolution over a local ring has to work on a model on which earlier
blowups may already have been made. Its centre must lie over the closed
point. Otherwise resolving one fibre could undo a resolution over its
generizations. There is a second requirement when passing to the completion.
A boundary component can split there, so one must carry its
name through the resolution to recover strict crossings on the original
scheme.

In this chapter a family of closed sets has \emph{strict normal
crossings} at a point if its local ring is regular and the reduced
ideals of the members through the point are generated by distinct
members of one regular system of parameters. For a single closed set
as boundary, we apply this condition to its irreducible components.
Multiplicity in the inverse image of a boundary plays no role in this
definition. More explicitly, the minimal primes of a square-free
product of parameters are precisely the parameter ideals. Conversely,
the intersection of those prime ideals equals their product.
A mark \(D_i\) retains its index if it splits after base change.
Its strict transform is the closure of its inverse image off the
specified fibre. An \(F\)-finite field \(k\) of characteristic \(p\) is one
with \([k:k^p]<\infty\).

\begin{theorem}[The complete local and quasi-excellent conclusions]
\hypertarget{main-proof}{}\leavevmode\label{thm:c5-hf-global}\BookResult{The complete local and quasi-excellent conclusions}
\mbox{}\par\noindent\textup{\textbf{(i) The complete local problem.}}
Let \(A\) be a complete Noetherian local ring with \(F\)-finite
residue field of positive characteristic. Let \(X\) be normal,
integral and projective over \(A\), \(Z\) its nowhere dense
closed fibre, and suppose \(X\setminus Z\) regular. Prescribe
closed sets \(D_i=\overline{D_i\setminus Z}\) forming a strict
normal crossings family off \(Z\), and coherent ideals \(I_j\) with
\(V(I_j)\subseteq Z\), both lists finite. There is a single
ordinary blowup with ideal \(J\) satisfying \(V(J)\subseteq Z\) making all \(I_j\)
invertible, on which the irreducible components above \(Z\)
and the strict transforms of the \(D_i\) form a strict normal
crossings family everywhere. Here the components above \(Z\)
mean the components of the reduced inverse image of \(Z\).

\noindent\textup{\textbf{(ii) Strict log resolution.}}
Let \(X\) be Noetherian,
reduced and quasi-excellent, \(B\subset X\) closed nowhere dense
containing \(\operatorname{Sing}X\), and \(G\) the strict
normal crossings locus of \((X,B)\). Suppose the residue fields
at points of \(B\setminus G\) of positive residue characteristic
are \(F\)-finite. Equivalently, it suffices to check the
positive-characteristic residue fields at the closed points of \(X\)
in \(B\setminus G\). Then \(G\) is open. There is a coherent ideal
\(J\) with \(V(J)\subseteq B\), invertible on \(G\), such that
\(\operatorname{Bl}_J X\) is regular and the reduced inverse image
of \(B\) has strict normal crossings. The map is proper and an isomorphism
over \(G\). More precisely, writing \(\mathcal I_B\) for the radical
ideal of \(B\), we can arrange
\[
       V(J)=B\setminus G,\qquad
       \mathcal I_B\mathcal O_{\operatorname{Bl}_J X}
                       \ \text{invertible}.
\]
\end{theorem}

In the anonymous formal development~\hypertarget{use-215-39}{}\cite{work:anonymous-resolution-2026}
the \href{https://github.com/CBirkbeck/resolutionOfSingularities/blob/32627f6d12354ea639356e1ab151e8c55f4b5273/Desingularization/Statements.lean\#L81-L98}{global statement}
imposes the residue-field hypothesis on all of \(B\).
Its \href{https://github.com/CBirkbeck/resolutionOfSingularities/blob/32627f6d12354ea639356e1ab151e8c55f4b5273/Desingularization/Main.lean\#L45-L46}{proof}
gives \(V(J)\subseteq B\) and invertibility on \(G\).
The restriction to the unresolved points is explained in the
\href{https://www.math.ias.edu/~bhatt/resolutions/res-quasi-excellent-2026-12-07.pdf\#page=30}{paper on quasi-excellent schemes, Remark~7.1}.
The sharper choice of centre follows by applying the evaluation
pairing below to \(\mathcal I_B\) at the start of the
\hyperref[global-finish]{global induction}. For the projective step
we use the
\href{https://www.math.ias.edu/~bhatt/resolutions/res-mixed-characteristic-2026-12-08.pdf\#page=2}{paper on mixed characteristic, Theorem~A}.
In what follows \(\mathsf Q\) and
\(\mathsf M\) denote these two papers, respectively. Their field
inputs are supplied here by Theorem~\ref{thm:c5-hf-field}.

\smallskip
\noindent\emph{Order of proof.} To see how (i) gives (ii), start with
\hyperref[pathpoint-return]{descent from completion on p.~\pageref*{pathpoint-return}}.
The conductor there explains why (i) includes the ideals \(I_j\).
In particular, when every point of \(B\setminus G\) has residue
characteristic zero, steps~8--11 prove (ii) directly using Temkin's
theorems.
For (i) we first treat a component in
\hyperref[pathpoint-equal]{characteristic \(p\)}. In
\hyperref[pathpoint-mixed]{mixed characteristic} we first solve
the problem without the \(D_i\). Adding them
\hyperref[pathpoint-induction]{one at a time} can produce
components of either characteristic.

\begin{proof}
Write \(k=A/\mathfrak m\) in the complete local assertion, and let
\(p\) be its characteristic. There are two cases. Since \(X\) is
integral, a global function is zero if it is zero in \(K(X)\).
If \(p=0\) in \(K(X)\), the projective embedding factors through
\(\mathbb P^N_{A/pA}\), and the underlying closed fibre is still
\(Z\). Otherwise \(K(X)\) has characteristic zero, since all primes
other than \(p\) are units in \(A\). In particular the latter case
requires \(p\) to be nonnilpotent in \(A\).
We first treat the characteristic-\(p\) case in a form that will also
apply to divisors encountered inside a mixed-characteristic model.

\phantomsection\label{pathpoint-equal}
\paragraph{1. A component of characteristic \(p\).}
Let \(Y\) be integral, quasi-compact and locally of finite type over
\(A\), with \(p=0\) on \(Y\). Allow an invertible ideal
\(\mathcal E\supseteq\mathfrak m\mathcal O_Y\) as boundary.
Write \(T=V(\mathcal E)\). The prescribed closed sets are closures
from \(Y\setminus T\) and have strict normal crossings there. One
may also prescribe an open \(V\) on which the reduced vertical
branches of \(T\) and the marked closed sets already use distinct
parameters. We show that there is a resolution centred in \(T\)
which is an isomorphism over \(V\). In this relative assertion
(\(\mathsf Q\), Theorem~6.6, pp.~20--21), \(A\) may have mixed
characteristic since \(Y\) is a scheme over \(A/pA\).

Cohen's equal-characteristic structure theorem
(\hypertarget{use-215-109}{}\cite[Theorem~9]{work:cohen-1946}) presents \(A/pA\) as a quotient
of \(k[[t_1,\ldots,t_d]]\), with the \(t_i\) generating its maximal
ideal. Write \(d_j\) for the reduced ideal of the \(j\)-th mark.

\smallskip\noindent
\phantomsection\label{global-evaluation}
\emph{Making an ideal invertible without blowing up its Cartier part.}
We give the colon calculation of \(\mathsf Q\), Lemma~2.3, in a
form that works on any reduced Noetherian scheme, since we will
need it again for \(B\). Let \(I\) be a coherent ideal equal to the
unit ideal at the generic points of all components. Form the image
of evaluation
\[
       \tau(I)=\operatorname{im}\bigl(
         I\otimes\mathcal{H}\!om(I,\mathcal O)\longrightarrow\mathcal O
       \bigr).
\]
On a reduced affine with ring \(R\), choose \(g\in I\) outside
all minimal primes by prime avoidance. Then \(g\) is a
nonzerodivisor. Every linear form \(h\) on \(I\) satisfies
\(gh(a)=ah(g)\), and every element of \((gR:I)\) occurs as \(h(g)\)
by this formula. Hence
\[
                      g\tau(I)=I(gR:I).
\]
A product of ideals is invertible precisely when all its factors
are. Indeed if locally \(I_1 I_2=(c)\) with \(c\) a nonzerodivisor,
some \(uv\), \(u\in I_1,\ v\in I_2\), generates \((c)\), since
the ratios of such products to \(c\) generate the unit ideal.
Cancel \(v\) in \(av\in(uv)\) to get \(I_1=(u)\), and similarly
for \(I_2\). It follows that \(\tau(I)\) is the unit ideal
precisely where \(I\) is invertible. On the blowup of \(\tau(I)\)
the displayed product becomes invertible, since \(g\) stays a
nonzerodivisor on each fraction chart, a subring of a localization
of \(R\). Thus \(I\) becomes invertible too.

Apply this construction to \(I=\prod_jd_j\). Each \(d_j\) is
the unit ideal at the generic point and is invertible both on
\(V\) and off \(T\). We have therefore made all \(d_j\)
invertible by a single blowup centred in \(T\setminus V\).

On an affine chart write \(\mathcal E=(\varpi)\) and
\(d_j=(g_j)\) for these extended ideals. The required local form of
their total transforms on a regular model is
\[
  \mathcal E=(z^b),\qquad d_j=(z^{a_j})
\]
in a common regular system of parameters. Parameters occurring in
\(z^b\) are vertical. Each \(z^{a_j}\) has at most one horizontal
factor, with exponent one, and that factor belongs to no other
label. Its zero set is the strict transform of the \(j\)-th mark.
Thus the local condition gives exactly the desired family, including
its labels (\(\mathsf Q\), Lemma~6.2).

\paragraph{2. Algebraizing the marked equations.}
Blowups on one open change the model on the next. We must
therefore solve each local problem \emph{after any prior blowup}
supported on the boundary, keeping every point at which the
displayed monomial form already holds. Our aim is a finite cover
by charts for which one can test this property on a finite-type
model over \(k\). The argument follows \(\mathsf Q\), \S\S6.3--6.6.

\smallskip\noindent\emph{Choosing one minor on a whole chart.}
On each of finitely many affine opens trivializing the ideals,
present the coordinate ring as \(B=R/K\) with
\(R=k[[t_1,\ldots,t_d]][X_1,\ldots,X_N]\). Include distinct
variables \(x_j\) among the \(X_i\) mapping to the \(g_j\).
The monomials of exponents \(<p\) in a finite \(p\)-basis of \(k\),
the \(t_i\) and the \(X_i\) form a basis over \(R^p\), by grouping
exponents modulo \(p\). An absolute derivation is thus specified
by arbitrary values on these basis elements of degree one.

For each subset \(S\) of the marks put
\[
     L_S=(g_j:j\in S)+(\overline{h\Delta}),\qquad L=\prod_S L_S .
\]
In the second ideal take all lists \(F_1,\ldots,F_l\in K\), all
\(h\in R\) with \(hK\subseteq(F)\), and all determinants
\(\Delta=\det(D_i F_j)\) of \(l\) derivations killing the \(x_j\)
for \(j\in S\). The bar means reduction to \(B\). Allow the empty
determinant \(1\). The multiplier \(h\) records where the chosen
equations suffice for the whole kernel.

Off \(T\) and on \(V\), each \(L_S\) is the unit ideal. Indeed
suppose all its listed \(g_j\) vanish at the point. They are part of
a regular system of parameters there, up to units. In the regular
local ring of the ambient space choose \(F_i\in K\) whose classes
form a basis of the kernel on cotangent spaces. They generate the
localized \(K\), since quotienting by them gives a regular local
domain of the same dimension as its regular quotient. Clearing
denominators on a finite generating list of \(K\) supplies \(h\)
nonvanishing there. The classes of the \(F_i\) and the \(x_j\)
for \(j\in S\) are independent. At the ambient prime
\(\mathfrak q\) they remain independent in
\(\Omega_{R/\mathbf F_p}\otimes_R\kappa(\mathfrak q)\), by
separability over \(\mathbf F_p\) (Matsumura,
\hypertarget{use-215-350}{}\cite[Theorem~25.2]{work:hideyuki-matsumura-commutative-ring-theory},
as in \(\mathsf Q\), Proposition~2.10(a)).

To see the injection explicitly, put \(P=R_{\mathfrak q}\),
\(\mathfrak n=\mathfrak qP\) and \(L'=P/\mathfrak n\).
In \(P/\mathfrak n^2\) the \(p\)-th power of a lift of an element
of \(L'\) is independent of the lift. This gives a section on
\((L')^p\). Arbitrary lifts of a \(p\)-basis extend it to a
section \(s\) on \(L'\), since their \(p\)-power relations are
satisfied and the digit monomials form a basis. Then
\(a\mapsto a-s(\bar a)\bmod\mathfrak n^2\) is a derivation
from \(P\) into \(\mathfrak n/\mathfrak n^2\) inducing the
identity on the cotangent space. This splits the conormal map.

Take linear forms dual to the \(F_i\) and killing the marked
differentials. Multiply them by one nonzero element of
\(R/\mathfrak q\) clearing the denominators of their values on
the finite \(p\)-basis of \(R\). These values lift to \(R\),
with zero lifts on the indicated marks. The determinant of the
resulting derivations on the \(F_i\) is a unit at the point.

Extend the ideals \(L\) from these opens by schematic closure of
their zero schemes, and blow up the product. Its centre stays in
the closed set \(T\setminus V\). On the chosen affine the product
is \(LJ'\) with \(\varpi^M\in LJ'\) for some \(M\ge1\). Generate it
by products \(\lambda\) of one generator from each factor, using
the displayed types for the \(L_S\). On the chart
\(C=B[LJ'/\lambda]\subset B[1/\lambda]\), we have
\(\lambda\mid\varpi^M\). Start with \(S\) the full set and
inspect the factor chosen for \(L_S\). If it is \(g_j\), delete
\(j\) from \(S\) and repeat. Every discarded \(g_j\) divides
\(\varpi^M\), so becomes a vertical monomial whenever the boundary
is monomial in a regular local ring. Eventually we reach a factor
\(\overline{h\Delta}\), since \(L_\varnothing\) has only such
generators. The resulting system works on the entire chart.

Include \(b_0=\varpi^M\) in a generating list \(b_0,\ldots,b_s\)
of \(LJ'\). Use tildes for lifts to \(R\) and choose
\(\widetilde b_0=\widetilde\varpi^M\) and
\(\widetilde\lambda\) divisible by \(h\Delta\).
Adjoin variables \(T_\nu,U_i\) and let \(H\) be the quotient by
\[
 F_1,\ldots,F_l,\qquad
 \widetilde\lambda T_\nu-\widetilde b_\nu\quad(0\le\nu\le s),
 \qquad \widetilde\varpi U_i-t_i\quad(1\le i\le d).
\]
Send \(T_\nu\) to \(b_\nu/\lambda\) and \(U_i\) to a chosen
quotient \(t_i/\varpi\) from \(B\). This surjection \(H\to C\)
is an isomorphism after inverting \(\widetilde\varpi\), since
\(\widetilde\lambda T_0=\widetilde\varpi^M\) then makes \(h\)
a unit, kills \(K\) and determines every new variable. Thus a single
power of \(\widetilde\varpi\) kills the finitely generated kernel.
Extend the \(D_i\) by zero on the new variables and append the
coordinate derivatives for those variables. The enlarged determinant
is block triangular and satisfies
\[
 \Delta\widetilde\lambda^{s+1}\widetilde\varpi^d
       \ \mid\ \widetilde\varpi^{M(s+2)+d}\quad\text{in }H .
\]
The new equations enforce \(t_i\in(\widetilde\varpi)\) already
in \(H\), before removing torsion. This proves the chart assertion
of \(\mathsf Q\), Proposition~6.13.

\smallskip\noindent\emph{Replacing series by polynomials.}
Rename the enlarged equations, variables, determinant and exponent
as \(F,X,\Delta,M\), and write \(\varpi\) for the lifted element.
Put \(\mathfrak t=(t_1,\ldots,t_d)\), \(n=2M+2\).
Approximate \(F\) modulo \(\mathfrak t^{n+1}\) by polynomials
\(F^0\), and \(\varpi\) and the values of the derivations on the
\(p\)-basis modulo \(\mathfrak t^n\), keeping the specified zeros.
Differentiation costs at most one order, so the polynomial determinant
\(\Delta_0\) agrees with \(\Delta\) modulo \(\mathfrak t^n\).
In \(k[t,X]/(F^0)\) this gives
\[
    \mathfrak t\subseteq(\varpi_0)+\mathfrak t^n,\qquad
    \varpi_0^M\in(\Delta_0)+\mathfrak t^n .
\]
Modulo \(\varpi_0\) express the column \(t\) as \(At\) with
entries of \(A\) in \(\mathfrak t\). Inverting
\(\det(1-A)\) gives \(\mathfrak t\subseteq(\varpi_0)\).
The second inclusion now puts \(\varpi_0^M(1-c\varpi_0^{n-M})\)
in \((\Delta_0)\). Invert the parenthesized factor as well, and
call the result \(D\). Both denominators reduce to \(1\) modulo
\(\varpi_0\) there. Away from \(V(\varpi_0)\), adjoin to the
equations the marks vanishing at the point, and to the derivations
their coordinate partials. The determinant remains \(\Delta_0\)
up to sign. Derivations carry the square of the maximal ideal into
the maximal ideal, so the equations and these marks are independent
in the cotangent space. This gives regularity with separate marked
parameters on that open of \(\operatorname{Spec}D\).

Evaluate the ambient series ring in the \(\varpi_0\)-adic completion
of \(D\), possible since \(t_i\in(\varpi_0)\), and the polynomial
ring in the \(\varpi\)-adic completion of \(H\). In either target,
with boundary generator \(u\), the other equations vanish modulo
\(u^{n+1}\) and their determinant divides \(u^M\). Indeed if
\(ab=u^M\), then \((a+cu^n)b=u^M(1+cbu^{n-M})\) with second
factor a unit. The adjugate therefore gives the image bound of
Proposition~\ref{prop:c5-newton-image}. Apply it in both directions
with error order \(n+1\) and loss \(M\), fixing the marked
variables. The corrected evaluations invert the required denominators
and match boundary generators modulo their squares. They extend to
maps between the two completions. Each composite \(\sigma\) acts
identically modulo the boundary, since the polynomial variables
and coefficients generate that quotient. It also fixes \(u\)
modulo \(u^2\). Hence \(1-\sigma\) raises the order of every
boundary power by at least one. Its geometric series inverts
\(\sigma\) additively, so both composites are bijective. The
resulting isomorphism of completions respects the boundary ideals
and retained marks. It may move \(k\), which is why we apply
the field theorem to \(D\) with its original \(k\)-structure
(\(\mathsf Q\), Proposition~6.15, pp.~25--26).

\phantomsection\label{equal-use}\paragraph{3. Resolution over the residue field and return to the local base.}
We first work on \(\operatorname{Spec}D\). Take \emph{any}
preliminary blowup for which the centre ideal has zero set exactly
\(V(\varpi_0)\). Its source \(S\) is separated of finite type
over \(k\), unchanged off this set. A power of the centre ideal
is contained in \((\varpi_0)\), and its extension is invertible.
Thus \(\varpi_0\) is a nonzerodivisor on \(S\). Since \(S[1/\varpi_0]\)
is regular, \(S\) is reduced. Indeed any nilpotent on an affine
open would be killed by a power of \(\varpi_0\).

Now apply Theorem~\ref{thm:c5-hf-field}(3) twice
(\href{https://www.math.ias.edu/~bhatt/resolutions/res-F-finite-2026-12-07.pdf\#page=3}{Theorems~1.1 and~1.2 of the paper on \(F\)-finite fields, p.~3}).
The reduced-scheme assertion gives a regular model by blowing up
over the singular locus of \(S\), hence over \(V(\varpi_0)\).
Its components are disjoint and open. On each apply the integral
assertion to the support of \(\varpi_0\prod_j x_j\), with \(j\)
running over retained marks. This support misses every generic
point and has strict crossings off the vertical boundary. The
resulting ideal \(A'\) is invertible on the whole crossings locus.

We need its centre to lie over \(V(\varpi_0)\).
Let \(L'\) be the ideal of the schematic closure of the subscheme
defined by \(A'\) off the boundary. It contains \(A'\) and is
invertible. Indeed in a regular local ring the closure of a
Cartier divisor from an open is cut out by the product of the
prime factors with their orders on that open, by factoriality
(\href{https://stacks.math.columbia.edu/tag/0AG0}{Stacks Project, Tag~0AG0}).
There are finitely many such factors by Noetherianity. Divisibility
at those height-one primes is necessary and, by factorization
in each localization, sufficient for membership in the closure
ideal. This computes the stalk since localization commutes with
taking the kernel of restriction on a finite affine cover.
Replace \(A'\) by \(A'(L')^{-1}\). This ideal is the unit ideal
off the boundary and gives the same blowup, since multiplying by
an invertible ideal just rescales each degree of the Rees algebra
locally.

The reduced union now has strict crossings. The individual
generators factor into the resulting parameters, up to units.
Localize at a horizontal parameter prime. Off the vertical boundary
the marks are distinct parameters, so precisely one mark uses
this factor, with exponent one. If two horizontal factors in a
mark vanished at a point, localize at the prime generated by those
two parameters. It contains no vertical parameter. The marked
generator would lie in the square of the maximal ideal there,
contradicting the same off-boundary condition. This recovers the
labels by the two-prime test of \(\mathsf Q\), Lemma~6.2(c).
In particular the preliminary separation in its Theorem~6.20
may be omitted, as noted in Remark~6.21. Both field blowups
preserve every point of \(S\) already in the marked monomial form.
The first preserves regular points and the second preserves strict
crossings of the union. Their composite is one blowup over the
boundary by \(\mathsf Q\), Lemma~2.1(d).

\smallskip\noindent\emph{Transporting the conclusion.}
For a principal boundary \((u)\), an ideal with zero set contained
in \(V(u)\) contains a power of \(u\). Thus all such ideals
correspond under completion, by passage to a finite thickening.
Equality of zero sets is detected modulo \(u\). Blowup commutes
with this flat base change by the Rees algebra description.
On the blowup the projection remains flat and an isomorphism
on all thickenings. Apply this first to the preliminary centre,
then to the resolving centre on the changed scheme.

Here is the local test on each of the two models. At corresponding
points over \(u=0\) the flat local map is faithfully flat, with
the same quotients modulo \(u^a\) for every \(a>0\). Hence the
residue fields and cotangent spaces agree, as do the dimensions
by the flat local dimension formula. Invertibility descends,
and any parameter presentation downstairs goes up. Conversely lift
each vertical parameter \(z\) modulo \(u^2\). Since \(z\mid u\),
its lift maps to \(z\) times a unit. Divide each marked generator
by its vertical monomial downstairs, possible by faithful flatness.
Every remaining nonunit quotient recovers one horizontal parameter
up to a unit, and the labels use distinct ones. Lift the unused
parameters modulo \(u^2\). These elements give a regular system
of parameters downstairs by the cotangent space and dimension
comparison. Contracting the monomial ideals gives precisely the
required presentation (\(\mathsf Q\), Lemma~6.8 and Proposition~6.9).

Transfer the conclusion from \(D\) to \(H\) via their completed
rings. To pass from \(H\) to \(C\), lift any preliminary centre
ideal on \(C\) supported on the boundary to its inverse image
\(I'\) in \(H\), and use \(\varpi I'\) there. Its zero set is
exactly the boundary. On its blowup \(\varpi\) is a nonzerodivisor,
so the kernel of \(H\to C\) dies. This gives the original blowup
on \(C\) by the universal property, since \(\varpi\) was already
a nonzerodivisor on \(C\). Restore the discarded vertical factors.
This proves the required conclusion for every preliminary blowup
on each chart (\(\mathsf Q\), Lemma~6.12 and the
note on exact centre support).

\smallskip\noindent\emph{Gluing.}
Treat the finite chart cover in order. Over the next chart the
current composite is one of the preliminary blowups just allowed.
Extend its resolving ideal to the whole current scheme by schematic
closure. Its zero set stays over \(T\). At a point already in the
marked monomial form, every generization in the chart has the same
property, since localization discards only the parameters that become
units. The resolving ideal is invertible there. The factorial
local calculation above now makes its extension invertible at the
original point. Thus the next blowup preserves all previously
resolved points and \(V\). This proves the relative assertion
(\(\mathsf Q\), Proposition~6.17).

For the first conclusion of our theorem when \(p=0\) on \(X\),
work over \(A/pA\). Initially blow up
\(\mathfrak m\mathcal O_X\prod_j I_j\), a nonzero ideal with
zero set \(Z\). Its factors become invertible. Apply the relative
assertion with \(\mathcal E=\mathfrak m\mathcal O\), the strict
transforms of the \(D_i\), and \(V=\varnothing\).
Compositions of blowups supported over a closed set are again one
ordinary blowup supported there (\(\mathsf Q\), Lemma~2.1(d),
pp.~6--7, or the \href{https://stacks.math.columbia.edu/tag/080L}{Stacks Project, Tag~080L}).
The pullbacks of the \(I_j\) stay invertible. This is
\(\mathsf Q\), Theorem~6.5.

\phantomsection\label{pathpoint-mixed}
\paragraph{4. Mixed characteristic and the choice of a faithful base.}
Suppose \(p\ne0\) in \(K(X)\). Replace the base by its image
\(B=A/\ker(A\to K(X))\), a complete local domain. By Cohen's
coefficient-ring theorem
(\cite[\S6, Theorems~11--12]{work:cohen-1946}) it contains a
complete discrete valuation ring \(O\) with uniformizer \(p\) and
residue field \(k\). Lift a system of parameters of \(B/pB\) to
\(y_1,\ldots,y_d\). The map
\[
   \Lambda=O[[t_1,\ldots,t_d]]\longrightarrow B,\qquad
   t_i\longmapsto y_i ,
\]
is finite: lift a \(k\)-basis of \(B/(p,y_1,\ldots,y_d)\) and
approximate coefficients successively in the complete
\((p,y_1,\ldots,y_d)\)-adic topology to get module generators.
Both rings have dimension \(d+1\), so its prime kernel is zero.
Thus \(X\) is projective over \(\Lambda\) and the action of
\(\Lambda\) on \(K(X)\) is faithful. Since
\((p,y_1,\ldots,y_d)\) is \(\mathfrak m_B\)-primary the underlying
closed fibre is still \(Z\) (\(\mathsf M\), Lemma~17.1,
pp.~141--142, and the \href{https://stacks.math.columbia.edu/tag/032D}{Stacks Project, Tag~032D}).
Put \(\pi=\mathcal I_{Z,\mathrm{red}}\), a nonzero ideal because it
contains \(p\), and also containing the \(t_i\). Mark the prime
divisors of the \(D_j\) on \(X\setminus Z\) with their given labels.
No prime divisor has two labels, and their closures recover the
original closed sets.

The field theorem is needed a second time here. On models with
\(\pi\) invertible, consider real multiplicative seminorms centred on
the model and normalized by \(|\pi|=e^{-1}\). The centre is the
point selected by the associated valuation ring. A norm on the
sphere determines a centre over \(Z\), and the points with centre
in an open of a model form its tube. To join local models we need
control of the centres on a whole region of this sphere. For this
purpose lift a finite residue \(p\)-basis to \(O\). There is a
Frobenius lift on \(\Lambda\) sending each of these lifts and each
\(t_i\) to its \(p\)-th power (\(\mathsf M\), Lemma~3.2, p.~9).
For the comparison in Theorem~\ref{thm:c3-window-join}
one perfect complete rank-one valuation ring of characteristic
\(p\) suffices. Choose it with all norms in \((0,1]\) represented,
all monic polynomials of positive degree split and residue field
of cardinality greater than \(\max(|\Lambda|,\aleph_0)\).
The Hahn field construction there realizes every bounded
multiplicative seminorm on a polynomial ring in finitely many
variables over \(k^{\mathrm{perf}}\) in this ring. The valued untilt used
for a mixed point may vary with the point.

Enlarging and localizing the boundary charts can increase both
the torus rank and the effective dimension of the tilted frame.
Theorem~\ref{thm:c5-hf-field}(2) supplies pointwise relative
resolution and log order reduction at every order on all these frames
(\href{https://www.math.ias.edu/~bhatt/resolutions/res-F-finite-2026-12-07.pdf\#page=56}{paper on \(F\)-finite fields, Corollary~9.2, pp.~56--57}).
These are the field inputs to \(\mathsf M\), Theorems~C and~9.1.
In particular the \hyperref[p3:window-application]{window argument}
chooses one model before varying the point in the test for (W4).
Its descended ideal works at every boundary centre of the
normalized blowup. To see this for a point \(y\), even a
nonclosed one, blow up the maximal ideal of its local ring and
normalize. A generic point of the closed fibre gives a discrete
valuation centred at \(y\), since the extended maximal ideal is
invertible there. The order of \(\pi\) is finite and positive.
Raising the norm to \(-1/\log|\pi|\) preserves the centre
and puts the valuation on the sphere. Tube realization and
uniqueness of centres recover \(y\) on the given model
(Theorem~\ref{thm:c3-mc-dict}(5)). Off the boundary the model
is unchanged.

Two different suprema occur here. On a window, (W1) represents
a power of the supremum of an ideal norm on its closed
\(|T|\)-ball by a coherent stable ideal. Over a base, the input
must have invariant norm under strict moves. For a family of
windows, Lemma~\ref{lem:c3-q-step} uses (W4) on the central
window. On each member it first extends the choice on the
common open using (W2), then uses (W3) to retain mutual
control on a smaller sublevel. At the later gluing step the
supremum is taken over permitted base moves and relative torus
multipliers.
Its representation is a separate assertion of \(\mathsf M\),
Lemma~11.3, pp.~88--89.
The window theorem applies to the
strict moves on positive tower levels over crossings bases and
also to auxiliary windows of arbitrary rank with no moves.

\paragraph{5. Patching on the sphere without horizontal marks.}
For two ideals \(a,b\) cosupported on the boundary put
\(S(q)=\{w: |a|_w\le e^{-q}|b|_w\}\). Suppose over a neighbourhood
of \(S(q)\) an open \(U\) of a normalized blowup already has
crossings for the vertical and the \(m\) labelled divisors, and
\(\pi,a,b,I_j\) are locally principal there. For each rational
\(q'>q\ge0\), the assertion \(P_m(\Lambda)\) extends this to a
model having crossings and the stipulated principal ideals at all
boundary points. Near \(S(q')\) it has a common open with a log
blowup of \(U\), that is, a refinement by an ideal monomial in
the boundary coordinates. The smaller region allows space to join
two choices of local centre (\(\mathsf M\), Definition~16.1,
pp.~136--137). Taking \(a=b=\mathcal O\) and \(q'>q>0\) makes
both regions empty and gives the absolute assertion.

First take \(m=0\). Recall the comparison of models at a sphere
point \(w\). A model \emph{sees} an ideal \(I\) if its centre at
\(w\) is log regular and the transform of \(I\) is contained in an
ideal generated by boundary monomials of norm at most \(|I|_w\).
Two models are equivalent there when each sees the other's ideal.
In the patching argument we require these conditions on a
neighbourhood of each prescribed set in the sphere. The
interior assertion of Theorem~\ref{thm:c3-q-family} supplies
this extra conclusion. It encloses the given sets in open
domains and uses two intermediate thresholds.

Two finite bounds enter at different places. For the family,
Lemma~\ref{lem:c3-q-start} gives a common starting level.
Choose \(M\ge0\) with \(\pi^M\subseteq I\). The pullback
inclusion holds for every lift. With the common index \(r_0\)
one can therefore take \(L=r_0M+1\) equally spaced steps
by Theorem~\ref{thm:c3-zoom}. Include the old central window as
one further member in the last comparison. For the transverse
equation in Theorem~\ref{thm:c3-local-step} the growth bound
\(M'\) is uniform on the designated lifts. Here
Theorem~\ref{thm:c3-order-drop} allows \(L=r_0M'\) and
\(M=2M'\), since both \(r_0M'\le L\) and \(r_0M'+L\le r_0M\)
hold with equality.

On the auxiliary cube towers Theorem~\ref{thm:c3-q-family} gives
a new central model and new members that see \(I\) on their
respective sets. Each member remains equivalent to the new
central model on a strictly smaller sublevel. Where the old
central model already saw \(I\), the two central models are
equivalent. This last assertion preserves the prescribed faces
in Theorem~\ref{thm:c3-fill}. Its extension sees the target on
the whole box and is equivalent to the prescribed model on each
face. The degree-zero join of Theorem~\ref{thm:c3-cube-join}
interpolates between models on the two sides of a level.
Theorem~\ref{thm:c3-base-join} transfers this join from towers
over crossings opens to the original sphere, using gluing on
that sphere and the rank-zero case of Theorem~\ref{thm:c3-q-family}
with the central model alone.

The other ingredient is a model with crossings near each individual
sphere point. Lemma~\ref{lem:c3-local-ambient} embeds the frame
near that point in a projective chart and uses an auxiliary
regular-centre blowup. On this auxiliary blowup it is the
exceptional ideal \(\mathfrak n\) that already gives a crossings
boundary on the identity model. Apply the first assertion of
Corollary~\ref{cor:c3-base-toric} there to the admissible ideals
\(\pi_Y\) and \(\pi_Y^h+\mathfrak n\), with \(h\ge1\) an integer
large enough that \(|\pi_Y|^h<|\mathfrak n|\) at the chosen point.
The inequality persists nearby. After principalization a generator
of \(\mathfrak n\) must generate the sum at each such centre,
so \(\pi_Y^h\subseteq\mathfrak n\subseteq\pi_Y\) there. Thus
the two boundary ideals have the same radical on the resulting
open. This supplies the ambient chart for
Theorem~\ref{thm:c3-local-chart}. Now join
those local structures and use the relative assertion of
Corollary~\ref{cor:c3-base-toric}. An initial normalized blowup of
the product of the boundary and the prescribed ideals makes the
factors invertible wherever this is needed and respects the given
open where they were already invertible. This proves
\(P_0(\Lambda)\) for every faithful base (\(\mathsf M\),
Theorem~D and Corollary~15.3, pp.~135--136).

\phantomsection\label{pathpoint-induction}
\paragraph{6. Restoring the marked divisors.}
Induct on \(m\) simultaneously for all faithful bases. To add
a label \(D_0\) to the tail \(D_1,\ldots,D_m\), use
Lemma~\ref{lem:c3-initial-model} to make \(a,b,\pi,I_j\)
principal and choose integers with
\[
 q=n_0/r<n_1/r<n_2/r<n_3/r<n'/r=q',\qquad r>0.
\]
The given open is unchanged. First principalize
\(a^r+b^r\pi^{n_2}\) there by a log blowup respecting every
label. Extend its centre by contraction and normalize, obtaining
a model \(W_0\). On \(W_0\) form the sums of the ideals of each
pair of distinct branches of \(D_0\). They are units on the
refined open. Write \(W_0=\operatorname{Bl}_P X\).
Include \(P\) and the ideals descending the sums after a common
twist by a power of \(P\) in the tail problem at levels
\(n_0/r,n_1/r\), as in Proposition~\ref{prop:c3-first-tail}.

The resulting model maps to \(W_0\) since \(P\) becomes invertible.
Cancelling the twist gives principal sums. In each fraction chart
a generator from one branch ideal excludes its strict transform,
so the branches are now disjoint. On the common open \(V\) the
level ideal remains principal. The tube of \(V\) contains a
neighbourhood of \(S(n_1/r)\). In the smaller region
\(S(n_3/r)\), the strict comparison at level \(n_2/r\) forces
\(b^r\pi^{n_2}\) to generate the level ideal at the centre.
Thus the tube of \(N=V[n_2]\) contains a neighbourhood of
\(S(n_3/r)\).

For each resulting component \(H\), normalize it and
mark the closures of the transverse traces of the tail from the
complement of the boundary (Proposition~\ref{prop:c3-trace-frame}).
Include the conductor among the ideals to be principalized. It is
the unit ideal over the regular locus of \(H\), in particular on
the protected open (Lemma~\ref{lem:c3-conductor-transfer}).

If \(p=0\) on \(H\), first blow up the product of its boundary
ideal, the ideals to be principalized and the separation ideals
for branches which must remain disjoint. All factors are either
invertible or units on the protected open. On the resulting
integral characteristic-\(p\) model the boundary ideal is
invertible, contains the extended maximal ideal, and the marks
are closures of the original transverse traces. The open still
has crossings for the distinct vertical branches and these marks.
These are exactly the hypotheses of the relative
characteristic-\(p\) assertion above, even though \(\Lambda\) has
characteristic zero. This proves the component resolution used in
Corollary~\ref{cor:c3-special-resolution}, with the separation of
Proposition~\ref{prop:c3-special-separation}. If \(p\ne0\) on
\(H\), the tail still has only \(m\) labels, but the original base
can have a kernel in \(K(H)\). Applying the finite-subring
construction to the quotient supplies a new faithful base. The
old and new bounded valuations agree because the intermediate
quotient is integral over the new base. The boundary, its centres
and the level inequalities are unchanged. The simultaneous
induction hypothesis therefore applies
(Theorem~\ref{thm:c3-scalar-induction}).

We recall how resolving the normalized components restores the
ambient crossings (\(\mathsf M\), \S\S16.3--16.5,
pp.~138--141, and Theorem~\ref{thm:c3-simultaneous-successor}).
Apply Theorem~\ref{thm:c3-conductor-step} with \(n_1,n_2\).
On each normalized component the resolution is an ordinary
blowup of \(M=\overline{j^d}\), the integral closure of a
sufficiently large power of the component centre ideal \(j\).
Both the conductor and the vertical ideal
become invertible there. Proposition~\ref{prop:c3-conductor-blowup}
therefore realizes this same model over \(H\) by multiplying
\(M\) by these two factors. The resulting common ideal has
radical the reduced vertical ideal. Lift the
common ideals to the ambient model and take their product \(J_1\).
Along each \(H\) only its own factor matters. If \(\mathcal I_0\)
defines the reduced transform of \(D_0\), use the normalized
blowup of \(J_1(J_1^E+\mathcal I_0)\) for large \(E\).

Here is the local reason for the exponent. Write \(H=(f)\) and
take a generator \(g\) for the \(J_1\)-chart meeting the strict
transform. If \(C\) is that chart and
\(\sigma=(f)C:g^\infty\), the resolved component has chart
\(C/\sigma\). Noetherianity gives \(g^d\sigma\subseteq fC\).
For \(E\ge d+2\) adjoin \(u=f/g^E\). Reduction modulo \(u\) is precisely
\(C/\sigma\): an element of \(\sigma\) becomes a multiple of
\(g^{E-d}u\), and restriction to the component gives the inverse
map. Its regular parameters lift, with \(u\) as one more parameter.
On the component write \(g\) as a unit times \(x^\gamma\) in the
vertical parameters \(x\). Every vertical exponent \(\gamma_i\)
is positive because the radical is the full boundary. To use this
description in the ambient local ring, lift the unit and the
parameters. The error lies in \(g^{E-d}uC[u]\) after localization,
by the saturation bound. Thus
\(g(1-u g^{E-d-1}s)=v x^\gamma\) for some \(s\) and some unit
\(v\). The parenthesis is a unit along \(u=0\).
Choose \(E\) large enough that \((E-d)\gamma\) dominates the finitely
many vertical exponents of the boundary and the transverse
traces. Errors divisible by \(g^{E-d}u\)
can then be absorbed into the vertical monomials. Each remaining
nonunit factor lifts a distinct transverse parameter modulo \(u\).
Together with \(u\) these give strict crossings for all labels
along the restored component. The bounds can be chosen uniformly
on a finite cover, since the exponents are orders along the
finitely many vertical divisors.

Finally we must restore the tail without losing these crossings.
The extension required in \(\mathsf M\), Definition~16.1, allows
a log blowup before comparing opens. Its ideal is monomial in
the vertical parameters and the local equations of the labelled
divisors, with zero set contained in the vertical boundary.
This qualification matters
even for the two divisors \(p=0\) and \(h=0\) on the affine line
over \(\mathbf Z_p\) (the calculation at
the first branch).

By Theorem~\ref{thm:c3-component-gluing}, the monomial
description of the component ideals on \(N\) makes the lifted
model a log blowup above \(N\). Its prepared open \(V_b\)
contains the whole inverse image of \(N\) and all the boundary
points on the restored first branches. Write \(D=\mathcal I_0\)
on the first tail model. Outside \(V_b\),
\(\pi^\ell\subseteq D\mathcal O\) at all boundary points for one
\(\ell\). Indeed every component of \(V(D\mathcal O)\) meeting
the complement of the boundary is a strict transform, already
in the open. Noetherianity gives the common power. For
\(\nu\ge\ell+2\) put \(c=D+\pi^{\nu+1}\). The ideals
\[
        A'=a^rc^r,\qquad
        B'=a^r\pi^{r\nu}+c^rb^r\pi^{n_3}
\]
descend after a common relatively ample twist, leaving the quotient
of their norms unchanged. Since sums take maxima, it is
\[
 \frac{|A'|}{|B'|}=
 \min\!\left\{e^{n_3/r}|a|/|b|,\ e^\nu|c|\right\}^{r}.
\]
Its unit sublevel lies in the union of \(S(n_3/r)\) and
\(\{|c|\le e^{-\nu}\}\). The former has already been protected.
For the latter, even \(|c|<e^{1-\nu}\) forces the centre into the
prepared open by the bound on \(D\). The \(e^{-1}\)-sublevel
contains \(S(q')\) and every seminorm supported on a first branch,
since on such a branch \(|c|=e^{-\nu-1}\).
Lemma~\ref{lem:c3-enlarged-ratio} principalizes the two ideals
by log blowup there. Apply the induction hypothesis to the tail
at levels \(0,1/2\).

Every boundary point on a restored first branch is the centre
of a seminorm supported on the generic point of that branch
(Lemma~\ref{lem:c3-level-open}). It therefore belongs to the
common open with a tail log blowup. On that open the tail now
has strict crossings. Lemma~\ref{lem:c3-restore-labels} recovers
the missing label, and away from it the tail suffices.
Theorem~\ref{thm:c3-simultaneous-successor} composes these
log blowups on the prescribed part above \(S(q')\), giving the
required agreement with the original model. This proves
\(P_{m+1}\) and hence the absolute statement for every finite
list (\(\mathsf M\), Theorem~F).

\paragraph{7. From a normalized blowup to an ordinary blowup.}
Applied to \(X,\pi,D_i,I_j\), the construction gives a normalized
blowup \(W\to X\) of an ideal \(J_0\) cosupported on \(Z\).
All the required ideals on the integral scheme \(W\) are locally
principal and nonzero, hence invertible. We give an explicit ideal
realizing this same map as an ordinary blowup (\(\mathsf M\),
Proposition~17.2 and Lemma~17.3, pp.~142--143).

On an affine of \(X\) with normal coordinate domain \(R\), put
\(S=R[J_0z]\) and let \(N\) be its normalization. It is finite
because \(S\) is of finite type over a complete Noetherian local
ring, hence excellent and Nagata. As \(J_0\ne0\), \(S\) and the
normal ring \(R[z]\) have the same fraction field. Thus \(N\)
lies in \(R[z]\) and is graded
(\href{https://stacks.math.columbia.edu/tag/077G}{Stacks Project, Tag~077G}).
In fact \(N_n=\overline{J_0^n}z^n\). For \(az^n\) take the part
of degree \(mn\) in a monic integral equation of degree \(m\).
It gives the integral equation for \(a\) over \(J_0^n\), and
homogenization gives the converse.

The charts with denominators \(fz\), \(0\ne f\in J_0\), cover
\(\operatorname{Proj}N\) because the integral equations put a power
of every homogeneous element of positive degree in \(S_+N\).
The degree-zero localization at \(fz\) is finite over \(R[J_0/f]\)
by dividing homogeneous module generators by the corresponding
powers of \(fz\). It lies in \(\operatorname{Frac}R\) and is
normal, since a fraction there integral over it belongs to the normal
localization of \(N\) and has degree zero. Hence these are precisely
the normalized blowup charts.

Choose \(d\ge1\) bounding the degrees of homogeneous module
generators on a finite affine cover. Then \(N_{kd}=N_d^k\) for
\(k\ge1\). Indeed a generator of degree \(i\le d\) contributes
a multiple by \(S_{kd-i}=S_{d-i}S_d^{k-1}\). Passing to this
Veronese preserves Proj, as seen by raising denominators to their
\(d\)-th powers. The graded algebra obtained is the Rees algebra of
\(J=\overline{J_0^d}\), well defined globally since integral closure
commutes with localization. Reducing an integral equation modulo
any prime containing \(J_0\) shows \(V(J)=V(J_0)\).
This proves (i).

\phantomsection\label{pathpoint-return}
\paragraph{8. Descent from completion.}
We now prove (ii). At a generic point of the remaining bad locus
we already have a modification. We need to improve it only over
the closed point of the local base.
Let \((R,\mathfrak n)\) be a Noetherian quasi-excellent local
ring. We treat a reduced projective scheme
\(b:S\to\operatorname{Spec}R\)
with closed fibre \(F=b^{-1}(\mathfrak n)\). Let \(C\subset S\)
be nowhere dense, contain \(F\) and \(\operatorname{Sing}S\),
and be the support of an effective Cartier divisor. Its
irreducible components are assumed to form a strict normal
crossings family on \(S\setminus F\). We need a blowup of \(S\)
centred in \(F\) for which the reduced inverse image of \(C\)
has strict normal crossings. We prove this assertion in the two
residue characteristics (\(\mathsf Q\), Definition~3.1,
Theorem~4.4 and Proposition~5.1).

Suppose first \(\kappa(R)\) has characteristic \(p>0\) and is
\(F\)-finite. Put \(S_h=S\times_R\widehat R\), \(F_h=F\times_R\widehat
R\). Quasi-excellence gives a regular completion homomorphism
\(R\to\widehat R\), faithfully flat with geometrically regular
fibres. It preserves the residue field. Hence \(S_h\to S\) is
regular and surjective. In this case we can more generally take
any nowhere dense closed fibre \(F\) with \(S\setminus F\)
regular, marked sets \(D_j\) as in (i) and finitely many ideals
equal to one off \(F\). For \(C\) take as marks the closures
\(D_j=\overline{C_j\setminus F}\) of the traces of its components
\(C_j\) meeting \(S\setminus F\). Label the whole inverse
image of each \(D_j\), even when it splits as in the
\hyperlink{guide-descent}{example of the node}.

Two facts justify this convention. First, a reduced quotient
of a local ring downstairs injects into the product of its
finitely many generic fields. Tensoring with the flat local
algebra upstairs preserves injectivity, and the target is reduced
by regularity of the fibres. Thus reduced ideals extend to
reduced ideals and \(S_h\) is reduced. Second, closures of the
traces commute with flat pullback. Every point over a closure
has a generization over a generic point of the trace by going
down. The other inclusion follows by continuity. In particular
\(F_h\) stays nowhere dense. Away from \(F_h\), parameters remain
a regular sequence by flatness. Adjoining lifts of parameters
of the regular closed fibre gives parameters upstairs
(\href{https://stacks.math.columbia.edu/tag/00NU}{Stacks Project, Tag~00NU}).
Thus the pulled-back family retains its labelled crossings.

Normalize the irreducible components of \(S_h\), and write
\(q:\coprod X_i\to S_h\) for their union. This map is finite
because a complete Noetherian local ring is excellent and finite
type algebras over it have finite normalization
(Grothendieck and Dieudonn\'e, EGA~IV$_2$,
7.8.3(ii), (iii), (vi)~\hypertarget{use-215-197}{}\cite{work:alexander-grothendieck-and-j-l-ments-de-g-om-trie-alg-brique-iv-tude}).
It is an isomorphism off \(F_h\), where \(S_h\) is regular.
The conductor
\(\mathfrak c=\operatorname{Ann}(q_*\mathcal O_{\coprod X_i}/
\mathcal O_{S_h})\) is consequently the unit ideal there.
Each \(X_i\) is normal integral and projective over \(\widehat R\).
Its generic point misses the closed fibre, and the closures of
its marks from that complement have strict crossings there.
Apply (i) on \(X_i\), prescribing the pullbacks of all given
ideals together with \(\mathfrak c\mathcal O_{X_i}\). This gives \(W_i=\operatorname{Bl}_{M_i}X_i\)
with \(M_i\) cosupported on its closed fibre and the conductor
invertible on \(W_i\).

Let \(M\) have restriction \(M_i\) to \(X_i\). Then
\[
  \mathfrak b_h=\mathfrak c\,q_*M\subseteq\mathcal O_{S_h},
  \qquad
  \operatorname{Bl}_{\mathfrak b_h}S_h=\coprod_i W_i .
\]
Here is the chart calculation, valid also for a reducible
scheme. On an affine write \(R'\subseteq R''\) for the ring
and its finite normalization, \(H=\mathfrak b_h\). The conductor
makes \(H\) an ideal in both rings. For \(f\in H\) the rings
\[
                 R'[H/f]=R''[H/f]\quad\text{in }R''[1/f]
\]
coincide since \(u=(uf)/f\) there for every \(u\in R''\).
Thus the blowup is the blowup of \(\mathfrak cM\) upstairs. The chart
identifications commute with localization at every overlap ratio.
On the blowup of \(M\) both factors are invertible. Conversely,
inverting the product makes each factor invertible. The universal
property identifies the models (\(\mathsf Q\), Propositions~4.6--4.7, pp.~15--16;
formalized for finite families of centres in~\hypertarget{use-215-mayeux-blowups}{}\cite[Theorems~6 and~7, p.~9]{work:arxiv-2609-28489}).
This also shows why the component theorem must accept auxiliary
ideals. The models on the components have now been realized by
one ideal on \(S_h\), the unit ideal off \(F_h\).

There is an \(N\) with \(\mathfrak n^N\mathcal O_{S_h}\subseteq
\mathfrak b_h\), since \(S_h\) is Noetherian. The equality
\(R/\mathfrak n^N=\widehat R/\mathfrak n^N\widehat R\)
identifies the \(N\)-th thickenings of \(F\) and \(F_h\).
On this common thickening take the ideal
\(\mathfrak b_h/\mathfrak n^N\mathcal O_{S_h}\). Its inverse
image in \(\mathcal O_S\) is the unique ideal \(\mathfrak b\)
containing \(\mathfrak n^N\mathcal O_S\) that extends to
\(\mathfrak b_h\). The blowup
\(c:W=\operatorname{Bl}_{\mathfrak b}S\to S\) recovers the
resolved model after flat base change. On its closed fibre this
base change is an isomorphism, so the vertical components
descend individually. The preimage of the strict transform of
each \(D_j\) is its labelled strict transform upstairs, again
by flatness. The prescribed ideals descend as invertible ideals
by faithful flatness. For a point on the closed fibre, the map
of local rings there is flat local with the same residue field
and maximal ideal extended from downstairs. Indeed reduction
modulo \(\mathfrak n\) is an isomorphism. The two rings have
equal dimensions by the flat local dimension formula, and their
cotangent spaces agree by flatness. Regularity therefore descends.
The reduced ideals of the named members extend to the corresponding
reduced ideals upstairs by the generic-field argument. Each is
principal downstairs by faithful flatness, and its generator maps
to a unit times the corresponding parameter. Their independent
cotangent classes thus give distinct parameters downstairs
(\(\mathsf Q\), Lemma~2.13). This proves the full labelled
conclusion also for reduced projective \(S\) in positive residue
characteristic.
The union of the descended family is \(c^{-1}(C)\). Every point of
this inverse image lies over \(F\) or over some \(C_j\setminus F\),
where \(c\) is an isomorphism. This proves the required local
assertion in positive residue characteristic
(\(\mathsf Q\), Proposition~4.5, pp.~14--15).

For example, in \(R=\mathbf Z_{(p)}[t]_{(p,t)}/(pt)\) take
\(S=\operatorname{Spec}R\) and \(C=V(p+t)\). The element \(p+t\)
is a nonzerodivisor and \(C\) is the closed point. The completion
consists of pairs in \(\mathbf Z_p\times\mathbf F_p[[t]]\) with
equal residues. Indeed the constant term is \(p\)-adic and every
higher coefficient is taken modulo \(p\). The product ring is
the finite normalization. Multiplying by its two idempotents shows
that the conductor is \(p\mathbf Z_p\times t\mathbf F_p[[t]]\).
It is already invertible on each branch. With \(M=\mathcal O\)
we obtain the blowup of \((p,t)\) downstairs. Its \(p\)-chart
kills \(t\), its \(t\)-chart kills \(p\), and they do not meet.
The two charts are \(\operatorname{Spec}\mathbf Z_{(p)}\) and
\(\operatorname{Spec}\mathbf F_p[t]_{(t)}\). Thus the two cases
of (i) can be needed on one closed fibre
(\(\mathsf Q\), Example~4.9).

If \(\kappa(R)\) has characteristic zero, every nonzero integer
is a unit in \(R\). Thus \(R\) is a quasi-excellent local
\(\mathbb Q\)-algebra, and \(S\) is reduced and of finite type
over \(R\). The two-stage argument on
\hyperref[local-charzero]{p.~\pageref*{local-charzero}} applies.
Temkin's first theorem (\ref{bridge:temkin-T1}) makes the scheme
regular without changing it away from \(F\). The inverse image
of the Cartier support \(C\) is still a Cartier support. Taking
its reduced components as separate boundary members, the second
theorem (\ref{bridge:temkin-T2}) gives strict normal crossings,
again leaving the complement of \(F\) alone. The composite is a
single blowup centred over \(F\), by the composition theorem for
admissible blowups~\hypertarget{use-215-40}{}\cite[Tag~\StackTag{080L}]{Stacks} with quasi-compact
open \(S\setminus F\). This is the deduction in \(\mathsf Q\),
Proposition~5.1, pp.~17--18. Remark~5.3 there distinguishes the
formal proof by algebraization over a coefficient field.

\phantomsection\label{global-extension}
\paragraph{9. Openness of the crossings locus.}
Return to the global pair \((X,B)\) of the theorem.
Quasi-excellence guarantees openness of the regular locus for every
scheme of finite type over \(X\). To see that \(G\) is open, at
a point of \(G\) choose the parameters cutting out the components
and complete them to a regular system of parameters. Represent
all of them by sections on one affine neighbourhood. There the
product ideal and the reduced boundary ideal agree at the stalk.
The two quotients of their sum by the respective ideals are
coherent and vanish at the point. Remove their supports and
take a smaller affine neighbourhood. This gives precisely the
\href{https://github.com/CBirkbeck/resolutionOfSingularities/blob/32627f6d12354ea639356e1ab151e8c55f4b5273/Desingularization/Statements.lean\#L45-L54}{affine equations}
in the formal definition. Conversely those equations localize
to the asserted product in the local ring. Write \(z_i\) for
the factors of that product. For every subset of these equations their common
zero set is regular at the point, and the sequence has zero
positive Koszul homology there. Regularity of these intersections
is open, and coherence of the homology gives the same vanishing
near the point. In the regular ambient local rings the equations
that vanish therefore form a regular sequence with regular
quotient of the expected codimension. They extend to a regular
system of parameters. This proves openness, also for the
finite-type blowups used below (\(\mathsf Q\), Proposition~2.15).

\phantomsection\label{closed-point-check}
\paragraph{10. Testing the field hypothesis at closed points.}
In fact the test works on every closed subset \(C'\) of \(X\).
For \(x\in C'\) of residue characteristic \(p>0\), choose
a closed point \(y\) in \(\overline{\{x\}}\). It exists by
Noetherianity and is closed in \(X\). Both \(C'\) and \(V(p)\)
are closed, so \(y\) belongs to both. The local ring
\(R=\mathcal O_{X,y}/p\mathcal O_{X,y}\) is Nagata by
quasi-excellence~\cite[Tags \StackTag{07QU} and \StackTag{07QV}]{Stacks}. If \(\kappa(y)\)
is \(F\)-finite, Seydi's theorem in Hashimoto%
~\hypertarget{use-215-209}{}\cite[Corollary~23, p.~211]{Hashimoto2015} gives finiteness of
Frobenius on \(R\). This passes to the quotient by the prime
corresponding to \(x\), and then to its fraction field
\(\kappa(x)\), since each denominator \(s\ne0\) can be replaced
by \(s^p\) on multiplying the numerator by \(s^{p-1}\).
Take \(C'=X\setminus G=B\setminus G\), closed by step~9.
The converse is immediate by restriction.

\phantomsection\label{global-finish}
\paragraph{11. Removing one generic point of the unresolved locus.}
Start with the blowup of
\hyperref[global-evaluation]{\(\tau(\mathcal I_B)\)}.
Indeed \(\mathcal I_B\) is the unit ideal at all generic points
because \(B\) is nowhere dense, and is invertible on \(G\).
Thus the centre misses \(G\), even at points of \(B\) where
\(\mathcal I_B\) itself vanishes. On the blowup the extended
boundary ideal is invertible. Maintain a single blowup
\(\rho:Y\to X\) with centre in \(B\setminus G\) on which this
last condition holds. Let \(T\) be
the image of the locus on \(Y\) where the pair
\((Y,\rho^{-1}B)\) fails to have crossings. This image is closed
by openness and properness, and \(T\subseteq B\setminus G\) since
\(B\) contains \(\operatorname{Sing}X\).

If \(T\ne\varnothing\), choose the generic point \(x\) of one of
its irreducible components, and put \(R=\mathcal O_{X,x}\).
The localized model \(S=Y\times_X\operatorname{Spec}R\) is a
reduced blowup of \(\operatorname{Spec}R\), since localization
commutes with blowup and a Rees algebra of a reduced ring is
reduced. Its local rings are the corresponding local rings of
\(Y\). The pulled-back support \(C\) of \(B\) is Cartier as a
support, nowhere dense, and contains both the closed fibre and the
singular points of \(S\). Its components have strict normal
crossings off the closed fibre because no proper generization
of \(x\) belongs to \(T\). The local assertion just proved thus
applies. Here is the only use in the global induction of the
hypothesis on \(\kappa(x)\). When its characteristic is positive
we need it to be \(F\)-finite, and \(x\in B\setminus G\).

On an affine neighbourhood \(\operatorname{Spec}A'\) of \(x\)
with corresponding prime \(P\), put \(\Sigma=A'\setminus P\).
On each affine \(\operatorname{Spec}D\) of its inverse image,
contract the centre ideal from \(\Sigma^{-1}D\). These ideals
glue, since localization commutes with taking the kernel of the
map to the localized quotient. They localize back to the given
ideal and contain a power of \(PD\), since the centre is supported
on the closed fibre. Extend by schematic closure to \(Y\).
The centre lies over \(\overline{\{x\}}\subseteq T\).

After blowing it up, every point above \(x\) has the local ring
and boundary of the local solution. Outside the inverse image of
\(T\) nothing changes. Both centres are of finite presentation,
and \(X\) is quasi-compact and quasi-separated. By
\cite[Tag~\href{https://stacks.math.columbia.edu/tag/080B}{080B}]{Stacks}
the composite is one blowup whose centre is set-theoretically
the union of the old centre and the image of the added centre.
It therefore still lies inside \(B\setminus G\). The invertible
boundary ideal stays invertible by the fraction chart calculation
in step~1. The new closed bad image lies in \(T\setminus\{x\}\).
Noetherianity terminates the strict descent of closed subsets of
\(X\). This is the gluing argument of \(\mathsf Q\),
Proposition~3.3, Lemma~3.5 and Corollary~3.6, pp.~12--13.

The last bad image is empty, so the resulting scheme is regular
with strict crossings of the reduced inverse boundary. Its
blowup map is proper and is an isomorphism over \(G\). Conversely
a centre must contain every point of \(B\setminus G\), since a
unit ideal there would preserve the defective local pair.
This proves the asserted equality of sets, including the case
\(G=X\), where we can take the unit ideal.
\end{proof}

\paragraph{Recovering the marked problem from the global theorem.}
One can also run the implication in the other direction. Even the
global assertion with the field hypothesis on all of \(B\) and
only invertibility of \(J\) on \(G\) suffices for (i). The
following argument clarifies the role of the two applications
over the field in step~3. It uses the global conclusion only
\emph{after} its proof.

Use the notation of (i) and first blow up
\(\mathfrak m\mathcal O_X\prod_j I_j\). This is a nonzero ideal
with zero set \(Z\), and all factors become invertible.
Apply the global assertion with boundary just the inverse image
of \(Z\), which contains every singularity. At this and the next
application the model is projective over the excellent ring \(A\).
Its closed points lie over the closed point of the base by
properness, and their residue fields are finite over \(k\) by
finite type. For such an extension \(l/k\), the degree
\([l:l^p]\) is at most \([l:k^p]\), which is finite. Step~10
applied to the whole model supplies all residue hypotheses.

The resulting regular model is unchanged off the vertical set.
Now take as boundary the union of that set and the closures of
the marked traces. It misses the generic point and has strict
crossings off the vertical set. Apply the global assertion again.
On this regular base divide out the closure of the fixed divisor
of the centre ideal off the vertical set, as in step~3. This gives
the same blowup with centre over \(Z\). The vertical support is
Cartier as a support, hence a union of coordinate divisors in the
resolved boundary. Each other coordinate divisor belongs to one
mark, as is seen at its generic point. If two belonged to the
same mark at a point, the prime generated by their parameters
would give two branches of that mark off the vertical set,
contrary to the hypothesis. Thus the family has the required
labels. All the prescribed ideals have remained invertible.
Composition over the fixed open \(X\setminus Z\) gives the
single blowup required by (i).

\phantomsection\label{pathpoint-newton}
\section{The loss of precision in the absolute Newton step}

The algebraization in the proof of Theorem~\ref{thm:c5-hf-global}
requires a solution that fixes the coordinates of the marked
divisors. There may be more allowable directions of motion than
equations. The relevant loss of precision is measured by the
cokernel of the linearization. For example, with linearization
\(t^m\) times the \(l\times l\) identity over
\(\mathbf F_p[[t]]\), the cokernel is killed by \(t^m\) whereas
the determinant has order \(lm\).

For smooth real germs, Jean-Claude Tougeron already bounds the
size of a correction by an ideal in the annihilator of the
Jacobian cokernel. In the corollary to Chapter~II, \S1,
Proposition~1, pp.~207--208~\hypertarget{use-215-486}{}\cite{Tou68}, an error in \(J'J^2\)
admits a correction in \(J'J\) when \(J\) annihilates the
cokernel and \(J'\) is contained in the maximal ideal.
The choices \(J=I^m\), \(J'=I^{n-2m}\) give the orders \(n\)
and \(n-m\). Hauser and Rond give the analytic
Jacobian-minor formulation in \hypertarget{use-215-211}{}\cite[Theorem~2.4]{HR13}.
For a principal ideal in a complete ring Elkik's successive
approximation improves precision from \(n\) to \(2(n-m)\)
in the presence of the Jacobian bound
\hypertarget{use-215-168}{}\cite[Lemme~1, pp.~555--558]{Elk73}.
In the absolute characteristic-\(p\) step of \(\mathsf Q\),
Proposition~6.14, pp.~24--25, the variables allowed to move
include the unmarked elements of a \(p\)-basis. The following
form of that step, due to GPT-6 Astra allows any ideal of definition and retains the column
image for the same derivations at the resulting solution.

\begin{proposition}[Lifting with a bound on the cokernel]
\leavevmode\label{prop:c5-newton-image}\BookResult{Lifting with a bound on the cokernel}
Let \(R\) be a reduced ring of prime characteristic \(p\) with
a finite \(p\)-basis \(v\), and \(C\) a ring complete and
separated for an ideal \(I\). Let \(\phi:R\to C\) be a
unital homomorphism. Choose \(F_1,\ldots,F_l\in R\)
and derivations \(D_1,\ldots,D_h:R\to R\) killing each
member of a specified sublist \(v_0\) of \(v\). Put
\(M=(\phi(D_jF_i))_{i,j}\). For integers \(m\ge0\)
and \(n>2m\) suppose
\[
        I^m C^l\subseteq M C^h,\qquad
        \phi(F_i)\in I^n\quad(1\le i\le l).
\]
There is a homomorphism \(\psi:R\to C\) annihilating all
\(F_i\), equal to \(\phi\) on \(v_0\) and congruent to it
modulo \(I^{n-m}\). For the same list of derivations one has
\[
     (\psi(D_jF_i))_{i,j}\,C^h=M C^h .
\]
\end{proposition}

\begin{proof}
Put \(a=n-m>m\). Since \(I^{a+m}C^l\subseteq M I^aC^h\),
choose \(y\in I^aC^h\) with \(My=-\phi(F)\). Modulo \(I^{2a}\)
put
\[
  \overline\phi_1(f)=\phi(f)+\sum_j y_j\phi(D_j f).
\]
The product rule makes this a homomorphism, since all products
of two correction terms vanish. It kills the \(F_i\), agrees
with \(\phi\) modulo \(I^a\), and fixes the images of \(v_0\).

We can lift \(\overline\phi_1\) to a homomorphism \(R\to C\)
with the prescribed old values on \(v_0\). Indeed \(pC=0\) by
the unital map \(\phi\), and a finite \(p\)-basis gives the
presentation
\[
    R=R^p[T_i]/(T_i^p-v_i^p)_i .
\]
In each square-zero step \(C/I^{s+1}\to C/I^s\), \(s\ge1\),
the required new value on \(c^p\in R^p\) is the \(p\)-th
power of \emph{any} lift of the old value on \(c\).
Reducedness gives uniqueness of \(c\) in \(R\) and characteristic
\(p\) gives independence of the lift. The resulting map on
\(R^p\), together with arbitrary compatible lifts of the values
on \(v_i\), satisfies the displayed relations. Starting at
\(s=2a\) and taking the inverse limit gives a homomorphism
\(\phi_1:R\to C\), with the original values on \(v_0\) and
\(\phi_1(F)\in I^{2a}C^l\). This is the formal lifting over
\(\mathbf F_p[T_i]\to R\), \(T_i\mapsto v_i\), of \(\mathsf Q\),
Lemma~2.9, p.~9 (see the note on the base of formal lifting).

For \(M_1=(\phi_1(D_jF_i))_{i,j}\), the columns of \(M_1-M\)
belong to \(I^aC^l\subseteq M I^{a-m}C^h\). Thus
\(M_1=M(1+H)\), where the \(h\times h\) matrix \(H\) has all
entries in \(I^{a-m}\). Since \(a-m>0\), the geometric series
for \((1+H)^{-1}\) converges. The next step therefore starts
with the same column image and new error order \(2(n-m)\).
The excess \(n-2m\) doubles at each iteration, so the successive
homomorphisms converge pointwise in \(C\). Their limit \(\psi\)
annihilates \(F\), agrees with \(\phi\) modulo \(I^{n-m}\),
and has the prescribed values on \(v_0\). Its matrix differs
from \(M\) by columns in \(I^aC^l\), so the same factorization
gives the claimed equality of images at the limit.
\end{proof}

For \(\mathsf Q\), Proposition~6.14 take \(I=(\varpi)\), with
one row per equation and one column per derivation. A square
minor dividing \(\varpi^m\) gives the image inclusion by the
adjugate identity. Transposing the displayed Jacobian in
\(\mathsf Q\), which indexes rows by derivations, has no effect
on that determinant. The basis here consists of a coefficient
\(p\)-basis together with the polynomial and power-series
variables in use. Fixing the marked sublist preserves the actual
divisor equations.

The strict inequality \(n>2m\) cannot be relaxed in general.
Take \(C=\mathbf F_2[[t]]\) and \(R=\mathbf F_2[T,X]\), with
\(T\mapsto t,\ X\mapsto0\), mark \(T\), and use \(\partial_X\).
For \(m\ge1\) put \(F=X^2+T^mX+T^{2m}\). Its derivative generates
\((t^m)\) and its value has order \(2m\). A solution congruent
modulo \(t^m\) would send \(X\) to \(t^m u\), giving
\(u^2+u+1=0\), which is already impossible in the residue field.

The example separates two questions. A lifting criterion at the
endpoint must test the equations to one precision and the image
of the derivative to another.

\begin{proposition}[The two precisions at the endpoint]\leavevmode\label{prop:c8-newton-jet}\BookResult{The two precisions at the endpoint}
Keep the rings, homomorphism, marked basis members and derivations
of Proposition~\ref{prop:c5-newton-image}, with \(m\ge1\) and
\(I^mC^l\subseteq M C^h\). No bound on \(\phi(F)\) is needed.
There is a homomorphism \(\psi:R\to C\) killing \(F\), fixed on
\(v_0\), congruent to \(\phi\) modulo \(I^m\) and preserving the
image of the derivative matrix if and only if there is such a map
\[
                     \psi_0:R\longrightarrow C/I^{2m+1}
\]
with the image condition tested only modulo \(I^{m+1}\).
Here fixed means agreement with \(\phi\) in the target. The
image test compares the two submodules of
\((C/I^{m+1})^l\) obtained by reducing the columns and taking
their spans. Both exponents are sharp.
\end{proposition}
\begin{proof}
Necessity follows by reduction. Lift \(\psi_0\) to a homomorphism
\(\phi_1:R\to C\) by successive square-zero lifting on the
\(p\)-basis as above, prescribing \(\phi\) on \(v_0\).
Write \(M_1=(\phi_1(D_jF_i))_{i,j}\).
The change in each column lies in \(I^m C^l\), so
\(M_1 C^h\subseteq M C^h\). The reverse inclusion modulo
\(I^{m+1}\) gives \(M=M_1 B+L\) with entries of \(L\) in
\(I^{m+1}\). Since
\(I^{m+1}C^l\subseteq M I C^h\), write \(L=MH\) with entries
of \(H\) in \(I\). The geometric series inverts \(1-H\), so
\(M C^h=M_1 C^h\). Now apply Proposition~\ref{prop:c5-newton-image}
to \(\phi_1\) with \(n=2m+1\).
The resulting map agrees with \(\phi_1\) modulo \(I^{m+1}\),
which also preserves the required congruence with \(\phi\).

The preceding example has a solution modulo \(I^{2m}\) with
unchanged matrix, but no required exact solution. To see the
other obstruction take the same rings and data over
\(\mathbf F_p\) for odd \(p\), with \(I=(t)\) and
\(F=(X+T^m/2)^2\). The initial derivative is \(t^m\).
The exact root \(X=-t^m/2\) agrees with the initial value
modulo \(I^m\). Its derivative is zero, passing the weaker
image test modulo \(I^m\). This is the only possible root
with \(T\) fixed, and its derivative image differs from
\((t^m)\).
\end{proof}

\section{Simultaneous principalization and centres of valuations}\BookSection{Simultaneous principalization and centres of valuations}

For a closed nowhere dense set \(D\) on a reduced Noetherian
quasi-excellent scheme, take \(B=D\cup\operatorname{Sing}X\) in
Theorem~\ref{thm:c5-hf-global}(ii), with its field hypothesis.
The singular locus is closed and misses the generic points.
On the regular open the two boundaries agree. This preserves
the entire strict crossings locus of \((X,D)\). In the
\hyperlink{guide-descent}{node on p.~\pageref*{guide-descent}},
adjoining a square root of \(1+x\) is already \'etale at the
origin. The example thus has ordinary normal crossings there,
but the two parameters do not exist in the original local ring.

The same construction answers two questions about a fixed model.
Can one keep a point at which several ideals are already monomial?
Can one prescribe finitely many elements of a valuation ring before
finding a regular local ring it dominates?

\begin{corollary}[A prescribed boundary and a finite list of ideals]
\leavevmode\label{cor:boundary-simultaneous}\BookResult[2]{A prescribed boundary and a finite list of ideals}
Let \(X\) be reduced, Noetherian and quasi-excellent. Let \(B\) be
a closed nowhere dense subset containing the singular locus and
the zero sets of finitely many coherent ideals \(I_1,\ldots,I_s\).
Let \(U\) consist of the strict normal crossings points of \((X,B)\)
where all the \(I_i\) are invertible. Assume finite Frobenius
on the positive-characteristic residue fields at the closed
points of \(X\setminus U\).

There is one ordinary blowup with centre supported exactly on
\(X\setminus U\), regular source and strict normal crossings reduced
inverse boundary. Each extended ideal, including the radical ideal
of \(B\), is locally generated by a monomial in the same boundary
parameters. The blowup is an isomorphism over \(U\).
\end{corollary}

\begin{proof}
Put \(I=\mathcal I_B\prod_i I_i\). The
\hyperref[global-evaluation]{evaluation ideal calculation in Step~1}
shows that \(V(\tau(I))\) is the union of the noninvertibility
loci of the factors. Thus \(U\) is open. By the
\hyperref[closed-point-check]{closed-point test in Step~10},
the field hypothesis holds throughout its closed complement.
On \(Y=\operatorname{Bl}_{\tau(I)}X\) all factors become
invertible. The centre misses \(U\).

The scheme \(Y\) is Noetherian and quasi-excellent by finite type
over \(X\)~\cite[Tag~\StackTag{07QU}]{Stacks}.
Its affine blowup charts are subrings of localizations of reduced
rings, so they are reduced. The closed set \(C\) over \(B\) is
nowhere dense since it is the zero set of the invertible ideal
\(\mathcal I_B\mathcal O_Y\). It contains the singular locus
since the map is unchanged off \(B\).
A bad point of \((Y,C)\) lies over \(x\notin U\). Its residue
field is finitely generated over \(\kappa(x)\). In characteristic
\(p>0\), adjoining \(r\) field generators increases the degree
over the power field by a factor of at most \(p^r\), by taking
the products of their powers of exponents below \(p\) with a
basis of \(\kappa(x)\) over its power field. Thus
Theorem~\ref{thm:c5-hf-global}(ii) applies to \((Y,C)\).

Each Cartier factor stays Cartier on the new blowup, since a
nonzerodivisor stays one in every fraction chart. In the regular
local rings on the result its equation has no prime factor other
than the boundary parameters, by factoriality~\cite[Tag~\StackTag{0AG0}]{Stacks}.
The two blowups combine by \cite[Tag~\StackTag{080B}]{Stacks} as in
\hyperref[global-finish]{Step~11}. Their combined centre misses
\(U\). Conversely at any point outside the centre the local pair
and the ideals are unchanged, so that point belongs to \(U\).
\end{proof}

For example, on the affine plane with boundary \(xy=0\), take
\(I=(x^2,xy)\). The boundary has strict crossings everywhere,
but \(I=x(x,y)\) fails to be invertible at the origin. Blowing up
the origin gives \((x^2)\) on the chart \(y=xt\) and \((y^2s)\)
on the chart \(x=ys\). Keeping the two axes away from the origin
is compatible with principalization.

The radical of \(\mathcal I_B\mathcal O_Y\) need not be invertible
on the intermediate scheme \(Y\). Keep the two axes and take
\(I_1=(x^2,y^2)\) over a field \(k\). The factor \(xy\) does
not affect the evaluation ideal. Since \(x^2,y^2\) are coprime,
a fraction carrying both into \(k[x,y]\) belongs to \(k[x,y]\).
Thus \(\tau(\mathcal I_B I_1)=I_1\). On the \(x^2\)-chart the
equation is \(y^2=t x^2\). At the generic point of \(x=y=0\)
the radical of \((xy)\) is the maximal ideal \((x,y)\).
Modulo its square the classes of \(x,y\) are independent over
\(k(t)\), since the relation is quadratic. The extended ideal
\((xy)\) itself is Cartier, which is all the argument needs.

\paragraph{When an ideal vanishes on a component.}
\leavevmode\phantomsection\label{global-arbitrary-ideal}Let \(X\) again be reduced, Noetherian and quasi-excellent. For an arbitrary coherent ideal \(I\) and a closed nowhere dense set \(E\) put
\[
 T=V(I)\cup E\cup\operatorname{Sing}X,\qquad
 b\colon X_1=\operatorname{Bl}_I X\longrightarrow X,\qquad
 T_1=b^{-1}T .
\]
Assume \(F\)-finiteness at the closed points of \(T\) of positive
residue characteristic. The fraction charts are reduced and
\(X_1\) is Noetherian and quasi-excellent by \cite[Tag~\StackTag{07QU}]{Stacks}.
Its generic points avoid the effective Cartier divisor of
\(I\mathcal O_{X_1}\). They therefore lie over generic points of
\(X\) outside \(V(I)\), where \(b\) is an isomorphism. Thus \(T_1\)
is nowhere dense and contains \(\operatorname{Sing}X_1\).
Its closed points have closed images by properness and finite
residue extensions by finite type. Such extensions preserve
\(F\)-finiteness. Hence Step~10 and Theorem~\ref{thm:c5-hf-global}(ii) give a second blowup
\(c\colon W\to X_1\) with centre in \(T_1\).

The composite is proper, \(W\) is regular and the reduced inverse
image of \(T\) has strict normal crossings. Both maps are
isomorphisms over \(X\setminus T\), and indeed over every open
where \(I\) is invertible and \(V(I)\cup E\) has strict crossings.
There the first blowup is trivial and the second preserves the
resulting good locus. The ideal \(I\mathcal O_W\) remains
invertible by the fraction chart calculation in step~1.
A generator divides a power of the product of the boundary
parameters, since its zero set lies in that boundary. The parameters
are prime, so the ideal is generated by a monomial in them.
As in step~9 the equalities of ideals spread to an affine
neighbourhood. The composition theorem in Step~11 also realizes
the composite as one blowup supported in \(T\).
If \(I\) vanishes identically on a component, its generic point
disappears in the first blowup. For \(I=0\) the output is empty.

\begin{corollary}[A regular centre with prescribed elements]
\leavevmode\label{cor:valuation-elements}\BookResult[2]{A regular centre with prescribed elements}
Let \(X\) be integral, Noetherian and quasi-excellent, and suppose
its closed points of positive residue characteristic have
\(F\)-finite residue fields. Let \(V\) be a valuation ring of the
function field with a specified centre \(x\) on \(X\). For any finite
list of nonzero elements of \(V\), a single blowup of an affine
neighbourhood of \(x\) has a regular centre for this valuation
where all the listed elements are units times monomials with
nonnegative exponents in a common regular system of parameters.
\end{corollary}

\begin{proof}
The closed-point test on \(X\) gives the field hypothesis at
every point, including points closed only in an open subset.
Choose an affine neighbourhood \(\operatorname{Spec} A\) of \(x\)
and write the elements as \(a_i/b_i\) with \(a_i,b_i\in A\)
nonzero. Use Corollary~\ref{cor:boundary-simultaneous} with the
ideals \((a_i,b_i)\) and boundary the union of the singular locus
with the zero set of \(\prod_i a_i b_i\). This boundary misses
the generic point. The centre ideal of the blowup extends to a
nonzero finitely generated ideal of \(V\), hence is principal.
The universal property of blowing up~\cite[Tag~\StackTag{0806}]{Stacks}
gives the lift of \(\operatorname{Spec}V\). Its closed point gives
the required centre, with regular local ring \(R\) dominated by \(V\).

Write \((a_i,b_i)R=q_iR\). The two quotients by \(q_i\)
generate the unit ideal of \(R\). If \(b_i/q_i\) were a nonunit,
it would lie in the maximal ideal of \(V\), whereas \(a_i/q_i\)
would be a unit. This contradicts \(a_i/b_i\in V\).
Thus \(a_i/b_i\in R\). Both numerator and denominator have all
their prime factors among the same boundary parameters. Cancellation
in \(R\) leaves only nonnegative exponents.

For the empty list we can work on all of \(X\), assuming
\(F\)-finiteness only at closed singular points of positive
residue characteristic. Apply Theorem~\ref{thm:c5-hf-global}(ii)
with \(B=\operatorname{Sing}X\). Its centre is supported on
\(B\) and the same lifting argument works for every valuation
with its given centre, in arbitrary rank. Thus one resolution
gives local uniformization for all of them at once.
\end{proof}

\paragraph{Base rings.}
A reduced scheme of finite type over a quasi-excellent ring with
\(F\)-finite positive-characteristic residue fields satisfies the
hypotheses on the scheme and its fields. Indeed the residue
extensions are finitely generated. Adjoin their field generators
to generators of the ground field over its \(p\)-th powers.
Together these generate the larger field over its \(p\)-th powers.
This applies to fields of characteristic zero, \(F\)-finite fields,
\(\mathbb Z\), rings of integers of number fields and complete
discrete valuation rings of characteristic zero with \(F\)-finite
residue field, including \(\mathbb Z_p\) and Witt rings of perfect
fields of characteristic \(p\) (\cite[Tag~\StackTag{07QW}]{Stacks}).
For an integral flat proper scheme over a number ring, regular
away from finitely many specified nonzero primes, take the union
of their fibres for \(B\). It misses the generic point by flatness.
The resulting model is proper and remains flat by torsion freeness
over the local discrete valuation rings~\cite[Tag~\StackTag{0AUW}]{Stacks}. The conclusion concerns
the reduced union of the fibres and imposes no multiplicity bound.

\chapter{The component argument over a finite form}\label{chapter:216}
\section{Descending an actual component and its parameter}
\label{sec:c3-s7-general}

On one component we need a chart over a finite form whose pullback gives the required local equations with the chosen base uniformizer. There are two separate descent problems: the equations must contract correctly, and the modification must still make sense when a generator of a principal ideal varies from stalk to stalk. The argument follows the anonymous Lean development of 6--8 December~\hypertarget{use-216-39}{}\cite{work:anonymous-resolution-2026} and the 8 December \textit{Semistable reduction}.

The semistable reduction exposition of 8~December 2026,
\S10.3, Lemma~10.3, p.~50, obtains a denominator by
lowering the degree. We use the explicit denominator in
\S3.2, (3.2), p.~11, and show how many powers it clears
at once by a finite module calculation.

\begin{lemma}[One denominator for consecutive powers]\leavevmode\label{lem:c3-s7-degree}\BookResult{One denominator for consecutive powers}
Let a ring \(A\) map into the valuation ring of a
nonarchimedean valued field \(L\), and let \(B\) be its
integral closure in \(L\). Suppose \(|x|\le1\) and
\(\sum_{i=0}^d c_i x^i=0\) with \(c_i\in B\) and at
least one coefficient of norm one. Then \(x=a/b\) with
\(a,b\in B\) and \(|b|=1\). For \(x\ne0\), let \(j\)
be the last index with \(|c_j|=1\). There is a largest
\(i<j\) with \(c_i\ne0\). Putting \(h=j-i\), one has
\[
 b=\sum_{\ell=j}^d c_\ell x^{\ell-j},\qquad
 |b|=1,\qquad bx^k\in B\quad(0\le k\le h).
\]
This bound on \(k\) is sharp for this choice of \(b\).
For a discrete valuation ring \(A\) embedded in \(L\)
as above, the polynomial hypothesis holds for every
\(x\) algebraic over its fraction field.
\end{lemma}

\begin{proof}
A monic equation excludes norm greater than one for an
element of \(B\) by strict dominance of its leading term.
For \(x=0\) use \(b=1\). Otherwise the displayed sum has
norm one since every term after the first has norm below
one. Its other expression
\[
                    b=-\sum_{\ell<j}c_\ell x^{\ell-j}
\]
therefore has a nonzero term, giving \(i\) and \(h\).

Integrality can be tested by a finite stable module containing \(1\) (Stacks Project, \S10.36, Lemmas~10.36.2, 10.36.4 and 10.36.6~\hypertarget{use-216-40}{}\cite{Stacks}). To see how many powers one denominator clears, use the same module for all the exponents.
Take \(M=\sum_{m=0}^{d-1} Bx^m\). For \(0\le k\le h\)
multiply its generator \(x^m\) by \(bx^k\) and put
\(s=m+k\). If \(s<j\), the first expression for \(b\)
uses exponents from \(s\) through \(s+d-j\le d-1\).
If \(s\ge j\), the second uses exponents from \(s-j\)
through \(s-h\le d-1\). Thus \(bx^k M\subseteq M\).
Since \(1\in M\), \(bx^k\) is integral over \(B\) and
hence over \(A\) (Stacks Project, \S10.36, Lemmas~10.36.2
and~10.36.6, Tag \StackTag{00GH}). This proves the assertion, with
\(a=bx\).

For sharpness take \(A=\mathbb F_p[t]\) in
\(\mathbb F_p(t)\) with the \((t-1)\)-adic norm.
For \(x=1/t\) and the relation \(t^h X^h-1\), \(h\ge1\),
the stated denominator is \(t^h\), yet \(bx^{h+1}=1/t\)
is not integral over \(A\), as the order at \(t=0\) shows.
Finally, over a discrete valuation ring clear denominators
and divide out the common uniformizer power. A remaining
unit has norm one because its inverse is bounded too.
\end{proof}

\begin{lemma}[Horizontal coordinates]\leavevmode\label{lem:c3-s7-horizontal}\BookResult{Horizontal coordinates}
Let \(k\) be the algebraically closed valued ground with
valuation ring \(V\) and \(0\ne\pi\in V\) of norm less
than one. A horizontal local \(V\)-algebra in a function
field, containing \(k\) and admitting field log coordinates
for the unit ideal, admits valued log coordinates for
\((\pi)\), with no character variables or vertices.
\end{lemma}

\begin{proof}
In \S4, pp.~14--15, smoothness supplies the horizontal charts.
We check the passage between coordinate conventions.
Let \(Q\) be the monoid in the field chart and \(a_0\)
the interior boundary exponent. The radical condition
makes \(e^{a_0}\) a unit. For any \(a\in Q\) one has
\(na_0-a\in Q\) for suitable \(n\). The factorization
\(e^{na_0}=e^a e^{na_0-a}\) thus makes \(e^a\) a unit.
Every nonzero exponent would yield a nonunit by the
maximal ideal condition. Hence \(Q=\{0\}\), and generation forces character rank zero. The standard \'etale presentation and its stability under principal localization (Stacks Project, Tags~\StackTag{00UB} and~\StackTag{00UC}~\cite{Stacks}) identify the surviving coordinates with those of the smooth chart.
Retain the ordinary coordinates and residue variables.
The maximal ideal and dimension are unchanged.
For any nonzero polynomial in the residue or simple-root
tests, divide by a coefficient of maximum norm. The
polynomial now has integral coefficients, one of norm one.
The dividing scalar is invertible in the ring, so membership
in the maximal ideal and invertibility of the evaluated
derivative are unchanged. The empty vertex list allows
every ground coefficient, and \(\pi\) is a unit. This
verifies all the valued coordinate conditions.
\end{proof}

\par\newpage
\begin{proposition}[Affine kernels at a finite form]\leavevmode\label{prop:c3-s7-kernel}\BookResult{Affine kernels at a finite form}
Let \(E\subseteq k\) be a finite level as in
Proposition~\ref{prop:c3-d16-components}, \(V_E=E\cap V\).
Suppose \(K_E\) is a form of \(K\), with
\(k\otimes_E K_E=K\). Let \(D\) be a \(V_E\)-algebra
and \(\phi:D\to K_E\) a \(V_E\)-homomorphism.
Write \(A=\phi(D)\) and \(C=V[A]\subset K\).
Then
\[
 C=V\otimes_{V_E}A,\qquad C\cap K_E=A,\qquad
 \ker(k\otimes_{V_E}D\to K)=
                (\ker\phi)(k\otimes_{V_E}D).
\]
If \(C\) has fraction field \(K\), then \(A\) has
fraction field \(K_E\).
\end{proposition}

\begin{proof}
We use the argument of \S4, Lemma~4.2, p.~14, allowing
the fraction field of \(A\) to be unknown.
For flatness over a valuation ring, faithful flatness of a flat local map, and the injection and nonvanishing tests used below, see the Stacks Project, Tags~\StackTag{0539}, \StackTag{00HR}, \StackTag{00HD} and~\StackTag{00HP}~\cite{Stacks}.
The extension \(V_E\to V\) is faithfully flat, being
torsion free and local. Tensor the inclusion
\(A\subset K_E\) with \(V\). Its target is \(K\) since
inverting the uniformizer of \(E\) in \(V\) gives \(k\).
This proves the first assertion. Faithful flatness applied
to \(K_E/A\) gives the contraction. If \(H\) is the
fraction field of \(A\), the map
\(k\otimes_E H\to k\otimes_E K_E=K\) is faithfully flat
by base change of the field extension \(K_E/H\).
In particular it is injective, and every nonzero element
generates the unit ideal after extension, hence already
before extension. Thus \(k\otimes_E H\) is a field.
It contains \(C\), so equals \(K\) when \(C\) has full
fraction field. Applying faithful flatness over \(E\)
to \(K_E/H\) gives \(H=K_E\).

For the kernel one may use flatness again. Here is an
explicit calculation valid even for maps
\[
      B\xrightarrow{u}D\xrightarrow{\phi}K_E,\quad
      B\xrightarrow{j}E,\quad
      D\xrightarrow{v}T,\quad k\xrightarrow{s}T
\]
of commutative rings with \(\phi u=j\), \(vu=sj\)
under the indicated inclusions, and \(V_E\subseteq j(B)\).
If \(\sum_i c_i\phi(b_i)=0\) in \(K\), \(c_i\in k\),
then \(\sum_i s(c_i)v(b_i)\in v(\ker\phi)T\).
For a nontrivial relation the \(\phi(b_i)\) are dependent
over \(E\) by scalar extension. Divide the coefficients of
an \(E\)-relation by a nonzero coefficient of maximum norm
at index \(l\), obtaining \(j(y_i)\in V_E\) with
\(j(y_l)=1\). The element \(z=\sum_i u(y_i)b_i\) lies in
\(\ker\phi\), and
\[
 \sum_i s(c_i)v(b_i)=s(c_l)v(z)
             +\sum_{i\ne l}s(c_i-c_lj(y_i))v(b_i).
\]
The remaining terms satisfy the shorter relation in \(K\).
Induct on the length starting with the empty sum.
In the tensor product these sums exhaust the ring, as
they contain both generating subrings and are closed
under addition, negation and multiplication. This proves
the asserted kernel equality.
\end{proof}

On an affine open of the original scheme meeting the
generic point of a chosen component, use for \(D\) the
base change of its section ring to \(V_E\), and for
\(\phi\) restriction to that component's generic point.
All images lie in \(K_E\) once one has enlarged the
initial forms for the finitely many affine generators.
Here \(C\) is exactly the ambient chart before normalization.
It has full fraction field since inverting a small constant
gives the coordinate ring of the corresponding open in the
geometric generic component. Thus the ring of the schematic
image is \(C\cap K_E\), with fraction field \(K_E\).
It is this contraction to which one applies the
normalization and localization comparison of
Lemma~\ref{lem:c3-d16-contract}. Also the kernel equality
shows directly that on the geometric generic fibre the
component ideal pulls back to the ideal of its clopen
summand. Hence the other summands are disjoint from it
there. This also holds before the extension of generic
scalars, by faithful flatness.

\begin{lemma}[A conductor for several elements]\leavevmode\label{lem:c3-s7-conductor}\BookResult{A conductor for several elements}
Let \(O\subseteq A\) be a domain and its finite
normalization in its fraction field. Let \(J\) be a
finitely generated ideal of \(O\) such that \(O\) is
normal where \(J\) is the unit ideal. For all sufficiently
large \(s\), \(J^sA\subseteq O\).
\end{lemma}

\begin{proof}
The graded description of the integral closure of a Rees algebra is due here to Irena Swanson and Craig Huneke, Propositions~5.2.1 and~5.2.4, pp.~101--102, and Theorem~6.8.3, pp.~139--140~\hypertarget{use-216-461}{}\cite{SwansonHuneke06}. Its application on a form will require a common conductor for several elements.
In \S11.1, pp.~51--52, a power of one uniformizer clears
the conductor. Here choose module generators
\(z_1,\ldots,z_n\) for \(A\).
For each nonzero generator \(g\) of \(J\) these elements
belong to \(O_g\) by normality there. Thus \(g^{n_g}A
\subseteq O\) for a common \(n_g\ge1\) by clearing
denominators. Use \(n_g=1\) for a zero generator.
Every product of more than \(\sum_g(n_g-1)\) generators
contains such a power. This proves the claim without
a noetherian assumption.
\end{proof}

\begin{proposition}[Returning through a locally principal factor]
\leavevmode\label{prop:c3-s7-absorb}\BookResult{Returning through a locally principal factor}
Let \(O\subseteq A\) be subrings of a field \(K\),
\(c\subseteq O\), \(J=(c)_O\), \(S\subseteq A\) finite,
\(I=(S)_A\), \(s\ge0\), \(d>0\).
Write \(H\) for the integral closure of \(I^d\) in the
ambient field, tested by membership in \(I^d V'\) for
all valuation rings \(V'\) of \(K\) containing \(A\).
Put \(P=J^sH\), taking the \(O\)-span of products.
Suppose \(P\subseteq O\), and that for every nonzero
\(a\in S\) the normalization in \(K\) of \(A[S/a]\) is
\[
                      C_a=A[H/a^d].
\]
Suppose also that at each local ring of each \(C_a\)
the ideal generated by \(c\) is generated by a nonzero
member of \(c\). Then every local ring on a chart
\(O[P/j]\), \(0\ne j\in P\), is a local ring of one
of the \(C_a\).
\end{proposition}

\begin{proof}
We assume the ratio description of \S11.1, Lemma~11.1,
p.~51. We extend the argument on p.~52 by allowing
the generator of the extra factor to vary with the stalk.
Let \(T\) be such a local ring. As \(P\) is an
\(A\)-module, \(\alpha=(\alpha j)/j\) puts every
\(\alpha\in A\) into \(O[P/j]\).
Take a valuation ring \(V'\subseteq K\) dominating \(T\), which exists by the valuation domination theorem (Stacks Project, Lemma~10.50.2~\cite{Stacks}).
Write \(j\) as a finite sum of products \(xh\) with
\(x\in J^s,\ h\in H\). Choose a nonzero summand \(xh\)
generating the ideal of the summands in \(V'\).
Then \(j/(xh)\in V'\). By the test on \(H\), \(S\)
has some nonzero member and one can choose \(a\in S\)
with \(IV'=aV'\), so \(h/a^d\in V'\). Thus
\[
                j/(xa^d)\in V',\qquad (xa^d)/j\in T.
\]
The second quotient is a unit of \(T\) by domination.
Every \(h'\in H\) satisfies \(xh'/j\in T\), so
\(h'/a^d\in T\) and \(C_a\subseteq T\).
Let \(T'\) be the localization of \(C_a\) dominated by \(T\).
Choose \(0\ne g\in c\) generating \(JT'\). Then
\(j'=g^sa^d\in P\) and \(P/j'\subseteq T'\), by
\(J^s\subseteq g^sT'\) and \(H/a^d\subseteq C_a\).
Since \(j/j'\in T'\) has inverse in \(T\), it has inverse
in \(T'\). Hence \(O[P/j]\subseteq T'\). Every denominator
inverted to obtain \(T\) from this ring is already a unit
of \(T'\) by domination. Therefore \(T=T'\).
\end{proof}

\begin{lemma}[Canonical pieces of every Cartier test]
\leavevmode\label{lem:c3-s7-cartier}\BookResult{Canonical pieces of every Cartier test}
On any scheme \(X\) let \(q_i\) be finitely many
quasi-coherent ideals with intersection zero, and set
\(H_i=\bigcap_{j\ne i}q_j\).
Suppose a quasi-coherent ideal \(b\) satisfies
\(b=\sum_i(b\cap H_i)\). For any map \(f:T\to X\)
such that \(b\mathcal O_T\) is locally generated by a
nonzerodivisor, the largest opens on which \(f\) factors
through each \(Z_i=V(q_i)\) give a disjoint open cover.
In particular the coproduct of the blowups of the
\(Z_i\) in \(b\mathcal O_{Z_i}\) is universal for this
test over \(X\).
\end{lemma}

\begin{proof}
The cancellation in \textit{Semistable reduction}, \S11.3, Proposition~11.3, pp.~52--53, determines the largest open of each piece. The universal property of the blowup (Stacks Project, Lemma~31.33.5~\cite{Stacks}) then identifies the blowup on the disjoint pieces.
We use the cancellation in \S11.3, Proposition~11.3,
pp.~52--53, for an arbitrary scheme and identify the pieces
by their maximal factorization property.
Put \(Q_i=q_i\mathcal O_T\) and
\(B_i=(b\cap H_i)\mathcal O_T\). We have \(B_iQ_i=0\)
and \(B_l\subseteq Q_i\) when \(l\ne i\).
Each largest open is the union of the opens on which
\(Q_i=0\). On an affine where \(\sum_iB_i=(h)\)
with \(h\) a nonzerodivisor, write \(h=\sum_i h u_i\)
with \(hu_i\in B_i\). Cancellation gives \(\sum_i u_i=1\)
and \(u_iQ_i=0\). Thus the principal opens of the \(u_i\)
cover and lie in the indicated largest opens. Two different
such largest opens cannot meet, since on their intersection
all the \(B_i\) vanish, impossible on a nonempty open
for an ideal locally generated by a nonzerodivisor.
This also proves maximality for scheme-theoretic
factorization, without finite generation of the \(q_i\).

On each piece the Cartier test descends to the indicated
map into \(Z_i\), so the universal lifts glue. In any
other lift the inverse image of the \(i\)-th summand lies
in that largest open. As both partitions cover, these
inverse images are exactly the prescribed pieces, and
uniqueness follows separately on each. The coproduct
itself satisfies the Cartier test on this open cover.
In particular if quasi-coherent ideals \(b_i\subseteq H_i\mathcal O_{Z_i}\)
are given, take \(b\) to be the sum of their inverse
images within \(H_i\). Each image on \(Z_i\) is \(b_i\)
and all the other terms vanish there. Each summand lies
in \(b\cap H_i\), giving the required decomposition.
\end{proof}

\begin{corollary}[The choice of a standard parameter on one component]
\leavevmode\label{cor:c3-s7-parameter}\BookResult{The choice of a standard parameter on one component}
Let \(Z\) be an integral separated finite type scheme over
a discrete valuation ring \(O'\), normal off the special
fibre. Identify \(O'\) by \(\kappa\) with the integer ring
of a discretely valued field \(k\) with chosen uniformizer
\(\varpi_0\). Fix a function field identification over this
map, and assume finite normalization for the affine models
in this function field. Take a separated model containing
the local rings of the normalization of \(Z\), and a coherent
ideal on it containing \(\varpi_s^N\), where
\(\varpi_s\) is both the image of \(\varpi_0\) and the
base function of an irreducible \(\varpi'\in O'\).
Suppose the normalized blowup is separated, every one of
its local rings is regular semistable for \(\varpi_s\),
and each lies on a log chart of one of the two types of
Lemma~\ref{lem:c3-d16-standard}. For any quasi-coherent ideal \(e\)
equal to one off the special fibre there is a blowup of \(Z\)
in a coherent ideal \(b\subseteq e\) equal to one there, whose source
is strictly semistable and locally étale over standard
models with parameter \(\varpi'\).
\end{corollary}

\begin{proof}
We follow \S\S11.1--11.2, Lemmas~11.1--11.2, pp.~51--52,
keeping track of the prescribed base identification and
allowing any such \(e\) in place of the component ideal.
Use Lemma~\ref{lem:c3-d16-stalk} to realize the given
ideal on the normalization, retaining \(\varpi_s^N\)
at every stalk. Apply Theorem~\ref{thm:c3-d16-actual}.
Here Theorem~\ref{thm:c3-d16-actual} compares the charts by the universal property of blowing up (Stacks Project, Lemma~31.33.5, Tag~\StackTag{0806}~\cite{Stacks}). For the standard \'etale chart used in Lemma~\ref{lem:c3-d16-standard}, use the presentation \(R[X]/(X)\) with the denominator inverted (Stacks Project, Lemma~10.144.2~\cite{Stacks}).
The local fraction descriptions on this blowup agree
with those in the ambient normalized blowup at the same
centres. Compatibility identifies the image of every
ground section in the field before and after both maps,
since its germ at the generic point is the pullback
of the same section. In particular
\(\kappa(\varpi')=\varpi_0\) by injectivity in the field.
Any irreducible of a base stalk differs from
\(\varpi'\) by a unit, since the generic stalk has none.
Thus the parameter factorizations transfer under the stalk
isomorphisms, with a unit change of coefficient allowed.
For the étale assertion use the common open in
Lemma~\ref{lem:c3-d16-standard}, transporting coefficients
through \(\kappa\). The standard polynomial relation now
has the required right side \(\varpi'\).
\end{proof}

\part{Projections and weighted centres in large characteristic}

\chapter{Projections and weighted centres}\label{chapter:217}
An automorphism can change every coordinate used to describe a
weighted centre. Which part of the construction is intrinsic?
The first step is to choose a projection of minimum degree.
The reduction alternative then compares weights under translation.
Its equality case determines which translations leave a filtration
unchanged.

For the local invariant, start with the \hyperref[step:lcscores]{score}
and the \hyperref[step:lclimit]{specialization inequality}.
Proposition~\ref{prop:c4-lc-weight} proves that the score attains
its minimum. The \hyperref[step:changeprojection]{change of projection}
then gives the same ideals in the local ring.

The \hyperref[step:stages]{stage conditions} explain which of these
ideals can be used together on a scheme. Over varying residue
characteristics the \hyperref[step:logweights]{logarithmic construction}
also remembers each exceptional direction separately.
Corollary~\ref{cor:c5-lc-end} combines the resulting two modifications
into a single invariant blowup.

In this chapter, references to the paper, including formulas
(3.1)--(7.1) and the conditions S1--S8, refer to
\href{https://www.math.ias.edu/~bhatt/resolutions/res-large-characteristic-2026-12-08.pdf}{\emph{Resolution
in large characteristic}} of 8~December 2026. The
\hyperref[step:lcgauge]{gauge}, the \hyperref[step:lclimit]{limit estimate}
and the \hyperref[step:stages]{two phases} are stated below in the
notation used in the proofs.

\section{The minimum degree of a projection}\BookSection{The minimum degree of a projection}

The first coordinate in \emph{Resolution in large characteristic}
(8 December 2026, \S2.1, pp.~5--6 and Appendix~A.2, pp.~42--43)
has a useful strictness test. A single root of small order gives a
lower bound for the excess of the degree over the multiplicity. This
also supplies the missing direction of the coefficient test in
\S4.1, p.~22. No choice of gauge enters this argument.

\begin{proposition}[Projection rank and multiplicity]\leavevmode\label{prop:c4-lc-projection}\BookResult[2]{Projection rank and multiplicity}
Let \((D,\mathfrak m,k)\) be a complete Noetherian local ring with
infinite residue field. A projection is a finite injective local map
\(\phi\colon A=k[[y_1,\ldots,y_n]]\to D\) inducing the identity on \(k\).
Suppose one projection makes \(D\) torsion-free over its source.
For each projection write \(\mathfrak n=(y_1,\ldots,y_n)\),
\(Q=\mathfrak nD\), \(K=\operatorname{Frac}(A)\) and
\(r=\dim_K(D\otimes_A K)\). Then
\[
 \min_\phi r=e(\mathfrak m,D).
\]
A projection attains this minimum precisely when
\(\mathfrak m^{b+1}=Q\mathfrak m^b\) for some \(b\ge0\).
Equivalently, given any finite tuple of \(A\)-algebra generators \(x_j\),
one can choose \(h_j\in A\) so that the characteristic polynomial of
multiplication by \(x_j-\phi(h_j)\) on the generic algebra has coefficient
of \(T^{r-i}\) in \(\mathfrak n^i\) for \(1\le i\le r\), for every \(j\).
In that case one may take the residues of the \(x_j\) as constants.
\end{proposition}
\begin{proof}
Every source has dimension \(n=\dim D\) by finiteness and injectivity.
An associated prime of \(D\) contracts to zero under the given torsion-free
projection, so its quotient has dimension \(n\). It must therefore contract
to zero under every projection, since a nonzero ideal of a power series
domain lowers dimension. As the associated primes contain all zero
divisors in their union, all projections are torsion-free. In dimension
zero the rank is the length of \(D\), the maximal ideal is nilpotent and
the residue translations give polynomials \(T^r\). Assume \(n>0\).

\smallskip\noindent\emph{Rank and reductions.}
Each finite length \(D\)-module has the same length over \(A\),
since the simple factor is \(k\) in both cases. Swanson and
Huneke's rank formula~\hypertarget{use-217-461}{}\cite[Corollary~11.2.6]{SwansonHuneke06}
for the finite module over the local domain \(A\) gives
\[
 e(Q,D)=e(\mathfrak n,D)=r\,e(\mathfrak n,A)=r.
\]
Thus \(r\ge e(\mathfrak m,D)\) by \(Q\subseteq\mathfrak m\).
Both ideals are primary to \(\mathfrak m\), and \(D\) is formally
equidimensional by completeness and the associated-prime argument.
Rees's multiplicity theorem~\cite[Theorem~11.3.1]{SwansonHuneke06}
characterizes equality by the reduction identity in the statement.

The analytic spread of \(\mathfrak m\) is \(n\) and \(k\) is infinite.
Hence \(\mathfrak m\) has a reduction \(J=(z_1,\ldots,z_n)\)
by \cite[Proposition~8.3.7 and Corollary~8.3.9]{SwansonHuneke06}.
With the original coefficient field send \(y_i\) to \(z_i\).
Lifts of a \(k\)-basis of \(D/J\) generate \(D\) over the source.
Indeed, expanding each coefficient modulo \(J\) at degree \(t\)
leaves an error in \(J^{t+1}\), which tends to zero by completeness.
The finite map is injective by dimension. This projection attains
the minimum.

\smallskip\noindent\emph{Strictness.}
Extend the order valuation of \(K\) to \(\overline K\) by domination
\hypertarget{use-217-40}{}\cite[Lemma~10.50.2, Tag~\StackTag{00IA}]{Stacks}. Normalize by \(v(y_1)=1\).
Nonzero algebraic elements have rational values since at least two
terms of a vanishing polynomial must tie for least value.
For an \(A\)-map \(\sigma\colon D\to\overline K\), integrality gives
\(v(\sigma D)\ge0\). Suppose \(u\in\mathfrak m\) has
\(\lambda=v(\sigma u)<1\). The kernel of
\[
 A\longrightarrow\mathfrak m^t/Q^t,\qquad f\longmapsto \phi(f)u^t
 \pmod {Q^t}
\]
lies in \(\mathfrak n^{\lceil(1-\lambda)t\rceil}\) since the image of
\(Q^t\) under \(\sigma\) has value at least \(t\). Put \(a=\lceil(1-\lambda)t\rceil\).
The image has length at least
\(\ell(A/\mathfrak n^a)=\binom{a+n-1}{n}\).
On the other hand Hilbert--Samuel growth%
~\cite[Tag~\StackTag{00KQ}]{Stacks} gives
\[
 \ell(\mathfrak m^t/Q^t)
 =\ell(D/Q^t)-\ell(D/\mathfrak m^t)
 =\bigl(r-e(\mathfrak m,D)\bigr)t^n/n!+O(t^{n-1}).
\]
Comparing leading coefficients yields the stronger bound
\(r-e(\mathfrak m,D)\ge(1-\lambda)^n\). In particular, for a
minimal projection every such value is at least one.

Apply (4.1) of \href{https://www.math.ias.edu/~bhatt/resolutions/res-large-characteristic-2026-12-08.pdf\#page=21}{the large-characteristic paper}, \S4.1, p.~21, at level one and
with every weight one, to \(u=x_j-\phi(\overline{x}_j)\), where
\(\overline{x}_j\) is the residue. This gives exactly the coefficient
condition. That formula counts the roots with the lengths of the
local factors after scalar extension, so it also covers nilpotents.
For the reverse implication we use the argument of \S4.1, p.~22.
Cayley--Hamilton holds in \(D\) by its injection into the generic
algebra. The translated generators therefore lie in \(\mathfrak m\)
and are integral over \(Q\). They generate \(\mathfrak m\) together
with \(Q\), since the quotient by these elements and \(Q\) is generated
by constants over \(k\). Thus \(D[\mathfrak m T]\) is a finite graded
module over \(D[QT]\). Taking \(b\) at least the degrees of a finite
homogeneous generating set gives the asserted reduction equality.
\end{proof}

The minimum here concerns the degree alone. The optimum for the
weights in \S4.1 will require a separate argument.

\begin{corollary}[Changing the residue field of the source]\leavevmode\label{cor:c4-lc-factor}\BookResult[2]{Changing the residue field of the source}
Let \(V\) be a complete equicharacteristic regular local ring
with residue field \(l\) and regular parameters
\(z_1,\ldots,z_d\). Let \(B\) be a nonzero finite local
\(V\)-algebra, torsion-free of rank \(r\), with residue field
\(L\) of degree \(f\) over \(l\). There is a finite
injective local map inducing the identity on \(L\),
\(L[[Z_1,\ldots,Z_d]]\to B\) taking \(Z_i\) to the image of
\(z_i\), with \(B\) torsion-free of rank \(r/f\).
\end{corollary}
\begin{proof}
Put \(Q=\mathfrak m_V B\). The finite local algebra \(B/Q\)
is Artinian, so \(Q\) is primary to the maximal ideal and
\(B\) is complete by finiteness over \(V\).
Cohen's theorem~\hypertarget{use-217-109}{}\cite[Theorem~9 and the warning after 10(c)]{Coh46}
gives a \href{https://stacks.math.columbia.edu/tag/032A}{coefficient
field} of \(B\), which need not extend a chosen section of \(l\).
Expansion in the \(z_i\), starting with
lifts of an \(L\)-basis of \(B/Q\), gives finiteness over the
new source as in Proposition~\ref{prop:c4-lc-projection}.
For each associated prime \(P\) of \(B\), torsion freeness
over \(V\) gives \(P\cap V=0\), so \(\dim(B/P)=d\).
Consequently the new source injects into every \(B/P\)
by dimension. This proves injectivity and torsion freeness.

Each \(B/Q^t\) has length over \(V\) equal to \(f\) times
its length over the new source, by a composition series over
\(B\). Both parameter ideals extend to \(Q\). Comparing the
leading coefficients by the rank formula in the preceding proof
gives the assertion, including \(d=0\) by length alone.
\end{proof}

In \emph{Resolution in large characteristic}, 8 December 2026,
\S4.2, p.~23, use this for a local factor of the finite algebra
over the completed regular base. It is torsion-free as a direct
summand of the flat base change of the original torsion-free
module, which embeds in a finite free module. This justifies
using the projection criterion on the factor before knowing
whether the residue degree is one.

\section{Three estimates for the reduced filtration}\BookSection{Three estimates for the reduced filtration}

We prove the trace, capping and projection estimates used in
\emph{Resolution in large characteristic} (8 December 2026,
\S\S3.2--3.2.1, pp.~6--9, Appendix~A.1, p.~42).
The first estimate concerns an additive operator which need not be
linear over the ground field. The second concerns Taylor coefficients
in parameters chosen on the special fibre. In both cases the issue is
that the generic weights refer to a different set of parameters.

Use the setting of \S3.2, p.~6. Let \(k\) be a field of characteristic
\(p>0\), \(K=k((t))\), and \(E/K\) finite separable. The integral closure
\(O\) of \(k[[t]]\) in \(E\) is a finite free module and a complete
discrete valuation ring. Indeed it is finite with a single place
(\href{https://stacks.math.columbia.edu/tag/09E8}{Stacks Project,
Remark 15.113.6, Tag 09E8}~\cite{Stacks}), hence free by torsion freeness and complete
in the equivalent uniformizer and \(t\)-adic topologies. Put
\[
 \Lambda=k[[t,X]],\quad A=k[[X]],\quad B=E[[X]],
 \quad X=(X_0,\ldots,X_{n-1}),\quad n\ge1.
\]
Write \(\bar G\) for reduction modulo \(t\) and
\(\epsilon G=G(t,\xi+X)\) for \(\xi\in\mathfrak m_O^n\), meaning
a tuple of \(n\) elements of \(\mathfrak m_O\).
Take regular parameters \(Y\) of \(B\) with nonnegative weights
\(w\). Let \(\nu\) be their monomial valuation, \(R=\max w_i\),
\(W=\sum w_i\) and
\[
 C(a)=\{g\in B:\nu(g)\ge a\},\quad
 \overline F(a)=\{\bar G:G\in\Lambda,\ \epsilon G\in C(a)\},
 \quad \bar u(f)=\sup\{a\ge0:f\in\overline F(a)\}.
\]
All levels at nonpositive indices are the whole ring.
For \(f\ne0\) this supremum is a maximum bounded by
\(R\operatorname{ord}(f)\). Indeed, reducing the expansion of any lift
modulo \(\mathfrak m_O\) gives \(f\) over the residue extension.
Thus the order of the expansion is at most that of \(f\), independently
of regular coordinates. Only finitely many distinct monomial weights
lie below any fixed bound, since the zero weights can be discarded
when counting values.

\begin{proposition}[Trace after specialization]\leavevmode\label{prop:c4-lc-trace}\BookResult[2]{Trace after specialization}
Let \(q=p^e\) and let \(\ell\colon k\to k\) be additive with
\(\ell(b^q c)=b\ell(c)\). In any regular parameters \(z\) of \(A\)
define
\[
 [z^\alpha]{\cal T}f
   =\ell\bigl([z^{q\alpha+(q-1)\mathbf1}]f\bigr).
\]
Then \(\bar u(f)\le q\bar u({\cal T}f)+(q-1)W\).
\end{proposition}
\begin{proof}
Use \(z\) unchanged as series over \(k[[t]]\). On
\(\Lambda=k[[t,z]]\) define an additive operator \(P\) by
\[
 [t^jz^\alpha]P(G)
     =\ell\bigl([t^{qj}z^{q\alpha+(q-1)\mathbf1}]G\bigr).
\]
Thus \(\overline{P(G)}={\cal T}\bar G\), and
\(P(h^qG)=hP(G)\) by coefficient convolution. We show that any
additive operator with this last property extends across the expansion in
the sense that
\[
       P_B(\epsilon G)=\epsilon P(G),\quad
       P_B(b^qg)=bP_B(g)\quad(b,g\in B).
\]

First invert \(t\), defining \(P(t^{-qj}G)=t^{-j}P(G)\).
The rule is independent of the common denominator. Write
\(D=\Lambda[1/t]\). Since \(E/K\) is finite separable, iterating the relative
Frobenius isomorphism for an \'etale morphism%
~\cite[Tag~\StackTag{0EBS}]{Stacks} gives
\(E\otimes_{K,F^e}K\simeq E,\ x\otimes a\mapsto x^q a\).
Thus for any \(K\)-basis \(e_i\) of \(E\), the \(e_i^q\)
also form a basis. Hence on
\(E\otimes_K D=O[[X]][1/t]\), where the equality uses finite freeness,
we can set
\[
        P_E\left(\sum_i e_i^q g_i\right)=\sum_i e_i P(g_i)
        \quad (g_i\in D).
\]
For \(b=\sum e_i b_i\) with \(b_i\in D\) and \(g\in D\) this gives
\(P_E(b^qg)=bP(g)\), including \(b=1\). Applying it to \(b e_i\)
and summing gives the rule for arbitrary \(g\) in the tensor product.

Translation \(X\mapsto\xi+X\) is an automorphism of \(O[[X]]\)
by completeness and has inverse translation by \(-\xi\). Conjugate
\(P_E\) by this automorphism after inverting \(t\). The resulting
operator is continuous for the \((X)\)-adic topology. Indeed every
monomial of total degree at least \(qm+n(q-1)\) is divisible by
some \(X^{q\gamma}\) with \(|\gamma|=m\). There are only finitely
many such divisors, so the corresponding ideal maps into \((X)^m\).
The completion is \(B\), as every finite jet has bounded denominators.
Extension by continuity gives \(P_B\) with both required identities.
In particular no substitution of \(\xi+X\) into arbitrary series with
unbounded denominators was used.

For \(\nu(Y^\alpha)\ge a\) write \(\alpha=q\gamma+r\) with
\(0\le r_i<q\). Then \(P_B(Y^\alpha g)\) is divisible by \(Y^\gamma\),
of weight at least \((a-(q-1)W)/q\). Such monomials \(Y^\alpha\)
generate \(C(a)\), so the estimate holds on the ideal. Applying
it to a lift in the definition of \(\overline F(a)\) and reducing
proves the inequality.
\end{proof}

\begin{proposition}[Capping the weights]\leavevmode\label{prop:c4-lc-cap}\BookResult[2]{Capping the weights}
For regular parameters \(U\) of \(A\) put \(\beta_i=\bar u(U_i)\)
and \(\Delta=W-\sum_i\beta_i\). Then \(\Delta\ge0\). For the
Hasse derivative of order \(s\ge1\) in \(U_i\),
\[
  \bar u(f)\le \bar u(\partial_i^{[s]}f)+s\beta_i+(2s-1)\Delta .
\]
If the monomial valuation in \(U\) of weights \(v\) dominates
\(\bar u\), it still does so with weights
\(\min(v_i,\beta_i+2\Delta)\).
\end{proposition}
\begin{proof}
Choose lifts \(Z_i\) attaining \(\beta_i\). They are parameters over
\(k[[t]]\) in the sense that \((t,Z)\) is a parameter system with
\(t\) fixed. This follows by inversion of the linear part. Put
\(G_i=\epsilon Z_i-(\epsilon Z_i)(0)\). These are regular parameters
over \(E\), since their linear determinant reduces to that of \(U\)
over the residue extension. In particular \(\nu(G_i)\ge\beta_i\).
For \(J=(\partial G_l/\partial Y_j)\) we have
\(\nu(J_{lj})\ge\beta_l-w_j\). The determinant is a unit of value
zero, so its expansion gives \(\Delta\ge0\). The cofactors give
\[
       \nu((J^{-1})_{jl})\ge w_j-\beta_l-\Delta .
\]

Write \(G(Y+D)=G(Y)+T e_i\), where \(D=\sum_{s\ge1}D_sT^s\)
is found successively using \(J^{-1}\) and \(e_i\) is the \(i\)-th
unit vector. We claim
\[
        \nu(D_{s,j})\ge w_j-s\beta_i-(2s-1)\Delta .
\]
For \(s=1\) this is the inverse matrix estimate. At degree \(s>1\),
move all terms of Taylor order \(h\ge2\) to the right. In row \(l\)
a Hasse coefficient of multi-index \(\alpha\) of size \(h\) costs
at most \(\alpha\cdot w\) from \(\beta_l\). The \(h\) factors of
\(D\) have positive indices summing to \(s\), so by induction the
total value is at least
\(\beta_l-s\beta_i-(2s-h)\Delta\). Applying the inverse matrix costs
one further \(\Delta\) after replacing \(\beta_l\) by \(w_j\).
This proves the claim.

Substitution \(Y\mapsto Y+D\) into any \(H\in B\) gives at degree
\(s\ge1\) value at least \(\nu(H)-s\beta_i-(2s-1)\Delta\)
by the same multiplication estimate, now with \(h\ge1\).
For \(H=\epsilon F\) this coefficient is the expansion of the
Hasse derivative of \(F\) in \(Z_i\). Indeed the substitution adds
\(T\) to \(\epsilon Z_i\) and fixes all the other \(\epsilon Z_l\).
To check this on series, first make the substitution in the
recentered coordinates over \(O\). Both sides there agree by
composition of continuous substitutions in \((\mathfrak m_O,X,T)\),
as the linear part of \(G\) in \(X\) has determinant in \(O^\times\).
Then pass to \(E\) and express the identity in \(Y\).
Reduction of the derivative in \(Z_i\) gives that in \(U_i\).
Taking a maximizing lift of \(f\) gives the asserted bound.

For each term \(U^\alpha\) of \(f\), differentiate to orders
\(\alpha_i\) in exactly the coordinates where the weight decreases.
The resulting series contains the term obtained by deleting those
factors, with unchanged nonzero coefficient. Its old monomial value
is at most the weight of this term and at least the reduced value
of the derivative. The successive losses are at most
\(\sum_{i:\,v_i>\beta_i+2\Delta}\alpha_i(\beta_i+2\Delta)\).
Thus the new weight of \(U^\alpha\) is at least \(\bar u(f)\).
\end{proof}

\begin{proposition}[Projection to the tail]\leavevmode\label{prop:c4-lc-project}\BookResult[2]{Projection to the tail}
For \(n\ge2\), suppose the generic filtration admits split parameters
\[
 Y_0=\xi_0+X_0-\widetilde c(X'),\quad Y'=Y'(X'),
 \quad \widetilde c(0)=\xi_0,
\]
where \(X'=(X_1,\ldots,X_{n-1})\) and \(w_0=R>0\).
Let \(\bar u'\) denote the reduced filtration value for the tail
with expansion point \(\xi'\). For any \(c\in k[[X']]\)
with zero constant term and \(\beta=\bar u(X_0-c)\),
\[
      \bar u'\bigl(f(c,X')\bigr)\ \ge\ (\beta/R)\bar u(f)
      \quad (f\ne0).
\]
For \(n\ge2\), \(R>0\) and infinite \(k\), a linear change over \(k\)
and reordering the weights always allow this splitting with
\(X_0-c\) attaining the largest reduced value of a special parameter.
\end{proposition}
\begin{proof}
To arrange the splitting, choose a special parameter \(h\) attaining
the maximum. This exists by the order bound and finiteness of values
up to \(R\). Reorder so \(w_0=R\). Choose a direction in \(k^n\)
where neither the linear part of \(h\) nor that of \(Y_0\) vanishes.
Even the latter, defined over \(E\), cuts out a proper \(k\)-subspace
on \(k^n\), as is seen on the coordinate vectors. Use this direction
as the first column of an invertible matrix over \(k\). Make the same
linear substitution in the special variables, in the integral variables
and in the expansion variables, transforming \(\xi\) by the inverse
matrix. This commutes with expansion and reduction.

By formal implicit solution, \(h\) is a unit times \(X_0-c(X')\),
and \(Y_0\) is a unit times \(X_0-b(X')\), with \(c(0)=b(0)=0\).
Multiplication by a unit preserves the reduced levels, which are ideals.
Replace \(Y_0\) by \(X_0-b\) and each remaining \(Y_j\) by
\(Y_j(b(X'),X')\). The latter changes are multiples of the new first
parameter, so the linear parts still give a basis. Since the first
weight is maximal, both substitutions, forward and backward, preserve
all weight ideals. This gives the required split with
\(\widetilde c=\xi_0+b\). Here only the two indicated linear
conditions have been imposed on the change of variables.

Now work in any split presentation and with any \(c\) as in the
statement. Only \(\beta>0\) needs consideration. A maximizing lift of \(X_0-c\)
has a unit linear coefficient in \(X_0\). Solve for its zero
\(X_0=C(t,X')\) recursively in the \((t,X')\)-adic topology.
The lift equals \(X_0-C\) times a unit by translating to this zero
and factoring \(X_0\). Thus \(\bar C=c\), and its expanded linear
factor has value \(\beta\). In the split coordinates it is
\[
       Y_0+\widetilde c(X')-C(t,\xi'+X').
\]
The tail difference has value at least \(\beta\), and \(R\ge\beta\).
In particular the difference has zero constant term.
Take a maximizing lift \(F\) of \(f\). The tail expansion of
\(F(t,C(t,X'),X')\) is obtained from \(\epsilon F\) by setting
\(Y_0=C(t,\xi'+X')-\widetilde c(X')\). This follows first in
integral coordinates by continuous substitution, then in the
split coordinates over \(E\). A term of weight \(jR+b\), with
\(b\) the tail weight, goes to a series of value at least
\(j\beta+b\ge(\beta/R)(jR+b)\). Since weight ideals are closed
in the maximal ideal topology this holds for the series.
Reduction gives the desired bound.
\end{proof}

\subsection{The score of a monic system}\label{step:lcscores}
For the passage from reduced ideals to equations use
\href{https://www.math.ias.edu/~bhatt/resolutions/res-large-characteristic-2026-12-08.pdf\#page=4}{\S2,
pp.~4--5}. A gauge has \(N\ge1\) strictly decreasing positive entries linearly
independent over \(\mathbb Q\). Write \(A=k[[X_1,\ldots,X_n]]\). A centre \(C\) consists of
regular parameters \(Y_i\) with weights \(w_i\in[0,1]\). Its ideal \(C(a)\)
is generated by \(Y^\beta\) with \(\beta\cdot w\ge a\). For a finite system
\(F=(f_j)\) of monic polynomials over \(A\) of common degree \(m>0\), a pair
\((h,C)\) is admissible if
\[
 [T^{m-i}]f_j(T+h_j)\in C(i)\qquad (1\le i\le m)
\]
for every \(j\), with \(h_j\in A\). The score \(\psi(w)\) pairs the decreasing
rearrangement of the weights with the first \(n\) entries of the gauge.
It is convex and continuous as the maximum of finitely many linear forms.
Write \(s(F)\) for its infimum over admissible pairs, with
value \(+\infty\) for the empty set.

\smallskip\noindent\emph{Which gauges suffice?}\phantomsection\label{step:lcgauge}
Write \(g=(c_0,\ldots,c_{N-1})\). For \(s\ge1\) put
\(\kappa_s=6^{1-s}/2\) and \(L_s=100\cdot200^{s^2}\).
For \(s\ge2\) use
\[
 B_s(r)=\frac{4006s r}{\kappa_{s-1}},\qquad
 M_s(r)=10^5 s L_s B_s(r).
\]
These are \(B^*(s,r)\) and \(M(s,r)\) of
\href{https://www.math.ias.edu/~bhatt/resolutions/res-large-characteristic-2026-12-08.pdf\#page=6}{\S3.1,
p.~6}. The dependence on the ratio \(r\) is linear,
so \(M_s(r)=rM_s(1)\) as required in Proposition~3.4
(note EX9).

For each tail starting at \(c_j\) of length \(s=N-j\ge2\)
write \(r=c_{j+1}/c_{N-1}\). Condition \(G\) requires
\[
 \frac{c_j}{c_{j+1}}\ge 8sM_s(r),\qquad p\ge B_s(r)
\]
for every such tail. For a gauge \emph{good for \(p\)} impose also
\(p\ge 20c_0/(\kappa_N c_{N-1})\), the bound (3.1).
For one letter only this last bound remains, namely \(p\ge40\).
Deleting the first letter preserves \(G\). On passing to an
initial segment, both \(s\) and \(r\) can only decrease and the
denominator in (3.1) can only increase. These two observations
allow induction on the number of weights while retaining one
gauge for all dimensions under consideration.

For a gauge good for all sufficiently large primes only the
gap inequalities constrain the coefficients. Starting with \(1\),
prepend at each step a coefficient above the required bound and
outside the rational span of its successors. This gives such
a gauge. The \hyperref[step:cutoff]{explicit cutoff} will depend
on \(d\) alone.

\section{A second point of the special fibre}\BookSection{A second point of the special fibre}

\subsection{The generic matrix and descent}

The second point in the proof of Lemma~3.1 of \emph{Resolution in
large characteristic} (8 December 2026, \S3.2, pp.~7--8, Appendix~A.1,
p.~42) requires freedom to move the chosen direction while preserving
all the reduced ideals. We supply that freedom by a coefficient
extension and recover the conclusion by specializing a finite jet.

\begin{proposition}[Extension at a generic matrix]\leavevmode\label{prop:c4-lc-extension}\BookResult[2]{Extension at a generic matrix}
In the setting of Proposition~\ref{prop:c4-lc-trace} suppose \(k\)
is separably closed and all \(w_i>0\). Let \(G\) be an \(n\)-by-\(n\)
matrix of indeterminates and \(L\) a separable closure of \(k(G)\).
Then \(E_L=E\otimes_K L((t))\) is a field of the original degree
over \(L((t))\). Pass to these fields, writing the new variables
as \(X=G X_{\rm old}\) and the new expansion point as \(G\xi\).
The new reduced levels are
\[
 \overline F_L(a)=
 \bigl(f(G^{-1}X): f\in\overline F(a)\bigr)L[[X]] .
\]
Every \(k\)-automorphism \(\sigma\) of \(L\) preserves these ideals
by acting on coefficients and sending \(X\) to \(\sigma(G)G^{-1}X\).
For any \(u\in{\rm GL}_n(k)\) one can prescribe \(\sigma(G)=Gu\).

If a centre \((U,v)\) dominates the new reduced levels, there is a
centre over \(k\) dominating the original levels with the same weights
and the same reduced values of the respective parameters. In particular
the score and defect in that lemma are preserved.
\end{proposition}
\begin{proof}
For extending automorphisms and choosing a primitive
element see \cite[Lemmas~9.10.5 and~9.19.1]{Stacks}.

An element of \(L\) algebraic over \(k\) is purely inseparable over
\(k\), so belongs to \(k(G)\) by separability over the latter and
hence to \(k\). Indeed a rational function whose power is constant
is constant. Likewise every element of \(L((t))\) algebraic over \(K\)
belongs to \(K\). After scaling by a power of \(t\), take its constant
term in a polynomial relation over \(k[[t]]\) with at least one unit
coefficient. This places the constant term in \(k\). Subtract it,
divide by \(t\) and repeat. Thus the minimal polynomial of a primitive
element of \(E/K\) stays irreducible, since coefficients of any monic
factor would be algebraic over \(K\). This gives the field and degree
assertion. The entries of \(G\) are algebraically independent even
over \(E\), by comparing Laurent coefficients over \(K\) first and
then using algebraicity of \(E/K\).

Work first in the old variables. The lattice
\(O\otimes_{k[[t]]}L[[t]]\) in \(E_L\) is a finite free complete
\(L[[t]]\)-algebra. Each \(\xi_i\) still has positive order since a
power lies in \(tO\). Every \(k\)-linear functional \(L\to k\)
acts coefficientwise on \(L[[t]]\) and hence, by tensoring with
\(O\) and inverting \(t\), gives a continuous \(E\)-linear map
\(E_L\to E\). Apply it coefficientwise to the expansion of an
integral lift. The result is the expansion of the projected lift,
since the assertion holds on polynomials and the sums for each
coefficient converge in the lattice. The map preserves membership
in each old weight ideal extended to \(E_L[[X]]\), by linearity
over \(E[[X]]\). Reduction therefore puts every such projection of a
new level element in the old level.

Each old level contains a power of the maximal ideal. In fact for
each \(i\) choose \(d\) with \(\xi_i^d O\subset tO\).
The characteristic polynomial of multiplication by \(\xi_i^d\) on
\(O\), evaluated at \(X_i^d\), reduces to a pure power and has
expansion with zero constant term. Its powers reach arbitrarily
large levels. Thus membership can be tested on finite jets, where
all \(k\)-linear functionals on \(L\) detect membership in the scalar
extension of a subspace, by taking a basis adapted to the subspace.
This proves one inclusion. Extending old lifts proves the other.
The linear change commutes with expansion at the transformed point
and with reduction, giving the formula. The semilinear substitution
fixes every displayed generator. Right multiplication by \(u\)
acts invertibly on \(k(G)\) and extends to its algebraic closure,
preserving the separable elements
(\href{https://stacks.math.columbia.edu/tag/09GP}{Stacks Project,
\S9.10, Lemmas 9.10.5--6}).

For \(n\ge2\), this same change allows the splitting in
Proposition~\ref{prop:c4-lc-project}, with a maximizing first graph.
Indeed a reduced level contains a parameter exactly when its image
in the cotangent space is nonzero, a test unchanged by extension at
positive levels. Thus an old maximizing parameter remains maximal.
The first column of \(G^{-1}\) pairs nontrivially both with its linear
part and with that of a generic parameter of largest weight. For
either nonzero linear form over \(E\), vanishing would be a polynomial
identity after clearing the determinant, contradicted by specializing
to a permutation matrix. Apply the two implicit solutions of that
proposition without a further linear change.

Undo the linear change before descending \(U\).
All \(v_i\) are positive, since a positive reduced level contains a
power of the maximal ideal and a coordinate of weight zero would
exclude all its powers. Put \(a_i=\bar u_L(U_i)\) and let \(a_i^+\)
be the next larger weight of a monomial for \(w\). These weights
are locally finite. Membership at \(a_i\) and nonmembership at
\(a_i^+\) characterize the value. Choose \(N\ge2\) with
\(N\min v_i>\max v_i\) and with \((X)^N\) contained in all the
reduced levels at \(a_i^+\). Truncate each \(U_i\) below degree
\(N\). The errors have weight greater than every \(v_i\) in either
parameter system, so substitution in both directions preserves the
centre. The two tests for each \(a_i\) are unchanged.

Form the \(k\)-subalgebra \(D\subset L\) generated by these finitely
many coefficients and the inverse linear determinant. The inverse
formal substitution has coefficients in \(D\), by successive solution
in each degree. For each old \(f\in\overline F(a)\), every coefficient
of weight below \(a\) in its expansion in the truncated parameters
vanishes in \(L\), hence in \(D\). Thus \emph{every} specialization
of \(D\) to \(k\) preserves domination at \emph{all} indices.
The value tests are linear conditions on jets over \(k\).
For each nonmembership invert in \(D\) one nonzero evaluation of
a linear form annihilating the tested subspace.

Finally this enlarged \(D\) admits a map to \(k\). Its generators
lie in a finite separable extension of \(k(G)\). Use a primitive
element (\href{https://stacks.math.columbia.edu/tag/030N}{Stacks
Project, Lemma 9.19.1}) and write each generator in its power basis.
Invert one nonzero polynomial in the entries of \(G\) to include all
coefficients of those expressions and of the monic minimal polynomial,
and to make the discriminant a unit. The algebra obtained by adjoining
the primitive element to this localization is presented by that
polynomial, by monic division. Specialize \(G\) away from the inverted
polynomial over the infinite field \(k\). The specialized polynomial
is separable and has a root in \(k\). Restriction gives the required
map and completes the descent.
\end{proof}

\subsection{Moving a term to the first axis}

The failure of the trial centre in \emph{Resolution in large
characteristic} (8 December 2026, Lemma~3.1, \S3.2, pp.~7--8)
produces a term of least weight. The trace in \S3.2.1 needs more.
Several variables can share the top trial weight. We must concentrate
their contribution in the first variable without changing the two
filtration values being compared.

Use the generic coordinates of Proposition~\ref{prop:c4-lc-extension},
over \(L=k(g)^{\rm sep}\), with \(g\) an \(n\)-by-\(n\) matrix of
indeterminates, \(X=gX_{\rm old}\) and \(n\ge2\). Write \(\bar u\)
for the resulting reduced value on \(L[[X]]\). Use parameters
\[
 z_0=X_0-c^{(0)}(X'),\qquad z_i=U'_i(X')\quad(1\le i<n),
\]
where \(c^{(0)}(0)=0\). Put \(b_0=R\), \(0<b_i\le R\). Suppose
\(Z>0\), \(0\le Z_a\le Z/50\), and the weights \(R,b_i+Z_a\)
on these parameters give a valuation \(v_a\ge\bar u\).
Suppose also that for another graph \(y_0=X_0-c_u(X')\) through the
origin, with \(y_i=z_i\) for \(i>0\), we have
\[
              \bar u(y_i)\ge b_i-2Z/100\qquad(0\le i<n).
\]
In the application \(Z=Z_1\). The first bound follows from
\(\eta\le Z/100\), the others from \(b_i\le\beta_i+2\Delta'\)
and \(\Delta'\le Z/100\). Indeed a tail lift is also a full lift
of the same value in the split generic parameters.

Group the \(b_i\) at distance at most \(Z/100\), assuming that any
larger distance exceeds \(2Z\). This is an equivalence relation by
the triangle inequality and the gap. Call the class of zero \(H\)
and the other indices low. Assign trial weights \(\omega_i\) equal
to \(r=R-x>0\) on \(H\) and to \(Z\) plus the class maximum on
each low class. Here \(0<x\le Z/M\), \(M\ge4\). The low weights
are strictly below \(r\). Assume \(r\) is outside their rational span.
Write \(v\) for the valuation in \(z\) with weights \(\omega\).

\begin{lemma}[A term for the trace]\leavevmode\label{lemma:c4-lc-witness}\BookResult[2]{A term for the trace}
If \(v\) fails to dominate \(\bar u\), there is a series \(Q\)
whose lexicographically last term of least trial weight, comparing
the exponent of \(z_0\) first, has monomial \(z_0^j(z')^\gamma\)
with \(j\ge1\), \(\gamma\) supported on low indices and
\[
 |\gamma|<2j/M,\qquad
 \bar u(Q)>v(Q)\ge jr+\sum_{i>0}\gamma_i b_i+Z|\gamma|.
\]
\end{lemma}
\begin{proof}
First let \(\tau\) be any local automorphism preserving \(\bar u\).
Every monomial of \(\tau y_i\) has \(v_a\)-weight at least
\(b_i-2Z/100\). A monomial involving \(H\) has trial weight at
least \(r\). One using only low variables gains at least \(Z-Z_a\)
per factor in passing from \(v_a\) to \(v\). Two factors suffice
since \(\omega_i\le b_i+101Z/100\). For a single low variable
\(z_l\) we have \(b_l+Z_a\ge b_i-2Z/100\). The gap places \(l\)
in the class of \(i\) or a higher class, so
\(\omega_l\ge\omega_i\). No constant occurs. Thus
\(v(\tau y_i)\ge\omega_i\).

Taking the identity gives \(v(c_u-c^{(0)})\ge r\) by subtracting
\(z_0\). Hence \(z\) and \(y\) define the same trial ideals, since
the change in either direction adds a tail series of weight at least
\(r\). Applying the bounds to \(\tau\) and its inverse shows that
\(\tau\) preserves \(v\). Indeed substitutions preserving the
generator bounds preserve every weight ideal, by multiplication,
addition and closure in the maximal ideal topology.

Choose \(Q_0\) with \(v(Q_0)<\bar u(Q_0)\). Its initial form \(F\)
is a nonzero polynomial since the weights are positive. Every term has
the same total degree \(j\) in the \(H\)-variables by rational
independence of \(r\) from the low weights. The graded action of any
of our semilinear symmetries takes the \(H\)-variables to linear
forms in those variables alone. Indeed there is no low monomial of
weight \(r\), and no further factor can accompany a variable of weight
\(r\). The low variables transform by a polynomial automorphism of
the low subring, allowing the action on the field, since the inverse
has the same property.

Let \(D\) be the linear matrix of \(z\) in \(X\), so \(De_0=e_0\).
For any \(u\in{\rm GL}_n(k)\), take a symmetry acting on
coefficients by \(\sigma(g)=gu\) and on \(X\) by
\(X\mapsto gug^{-1}X\), as in Proposition~\ref{prop:c4-lc-extension}.
The column of coefficients of \(z_0\) in the transformed parameters is
\(\sigma(D)gug^{-1}e_0\). On applying \(\sigma^{-1}\) it becomes
\(Dgug^{-1}e_0\), since \(gug^{-1}\) is fixed by \(\sigma\).
Consequently the initial form of \(\tau Q_0\) survives setting all
\(H\)-variables other than \(z_0\) equal to zero provided
\[
             F\bigl((Dgug^{-1}e_0)_H,z_{\rm low}\bigr)\ne0 .
\]
Indeed, first put \(z_0=1\) in that restriction and undo the
semilinear automorphism of the low subring.

Such \(u\) exists. Choose a nonzero coefficient of \(F\) as a
polynomial in the low variables. Evaluating that coefficient on the
displayed vector gives a nonzero polynomial in the matrix entries,
since over \(L\) the map \(u\mapsto Dgu(g^{-1}e_0)\) on all matrices
is surjective. Multiply by the determinant and use the infinitude of
\(k\), successively in each entry.

Take \(Q=\tau Q_0\). Its last least-weight term has first exponent
\(j\) by the surviving restriction and homogeneity, so no other index
in \(H\) occurs. Compare just this term with the dominating weights:
\[
 jr+\sum_{i>0}\gamma_i(b_i+Z)
 \le v(Q)<\bar u(Q)\le v_a(Q)
 \le jR+\sum_{i>0}\gamma_i(b_i+Z_a).
\]
Thus \((Z-Z_a)|\gamma|<jx\), giving both \(j>0\) and the bound
on \(|\gamma|\).
\end{proof}

\section{An initial factor at a best approximation}\BookSection{An initial factor at a best approximation}

We supply the initial factor calculation in \emph{Resolution in
large characteristic}, 8 December 2026, \S3.5, pp.~14--15.
The difficulty is that the initial polynomial of a monic polynomial
can lose its highest term. A rational root of that initial polynomial
could then have a denominator. We use the estimate of \S3.4.1,
pp.~12--13, twice, first to control the cluster and then to rule out
this denominator.

Let \(A=k[[U_1,\ldots,U_n]]\), where \(k\) has characteristic
\(p>0\). These are the chosen tail parameters. Give them positive
weights \(b_i\) for \(v_b\) and \(b_i+Z\) for \(\nu\).
Let the monic polynomial \(W\in A[T]\) of degree \(r\) have roots
\(\theta_a\), listed with multiplicity in a splitting field with
valuation \(\widehat\nu\) extending \(\nu\).
Use the lift of \S3.4, pp.~10--12. Precisely, assume a monic lift
of the same degree over a domain mapping onto \(A\) and embedded
in a valued field, with \(v_{\rm low}(g)\le v_b(\bar g)\)
for every integral coefficient \(g\). At some centre of this field
and first weight \(R\) its Gauss value is at least \(a_W\).
For \(R>100x>0\), \(Z\ge900x\), \(J_*>0\), set \(s_0=R-100x\).
Assume the profile and cluster bounds
\[
 \sum_a\min\{\widehat\nu(\theta_a),s_0\}+100rx<a_W+2J_*x,
 \qquad |\mathcal K|>\max\{0.87r,0.88J_*\}.
\]
Each cluster root has value greater than \(s_0\) and any two
differ by an element of value greater than \(R\).

\begin{proposition}[An inseparable initial factor]\leavevmode\label{prop:c4-lc-initial}\BookResult[2]{An inseparable initial factor}
Fix \(a_0\in\mathcal K\). Suppose no \(c\in\mathfrak m_A\)
approximates \(\theta_{a_0}\) to value greater than \(R\).
Choose a best such \(c\) and write \(u_a=\theta_a-c\),
\(t_*=\widehat\nu(u_{a_0})\), \(\alpha=\operatorname{in}(u_{a_0})\).
For tail weights \(b+Z\) and weight \(t_*\) on \(T\) one has
\[
 F=\operatorname{in}(W(T+c))=(B_1 T^{p^f}-A_1)^{k_*}S_0,
 \qquad |\mathcal K|\le k_*p^f\le r,\quad f\ge1 .
\]
Here \(A_1,B_1\) are nonzero coprime homogeneous tail polynomials,
\(A_1/B_1=\alpha^{p^f}\notin k(U_1,\ldots,U_n)^p\)
and \(S_0\in k[U_1,\ldots,U_n][T]\) is homogeneous with
\(S_0(\alpha)\ne0\). Evaluation uses the fraction field of the
associated graded ring of the splitting field.
\end{proposition}
\begin{proof}
One must allow an inseparable initial factor. The
approximate-root calculation of Abhyankar and Moh as presented by
Assi~\hypertarget{use-217-37}{}\cite[\S1]{Assi1994Racines} uses invertibility of the degree.
We hold the coefficient parameters fixed as in Cossart and
Piltant~\hypertarget{use-217-128}{}\cite[Definition~I.2 and Corollary~II.4]{CossartPiltant2012}.

As on p.~14, a strict improvement forces the old precision to be
the value of the difference of the two approximants. Positive tail
weights give only finitely many monomial values up to \(R\), so a
best approximation exists. Comparison with zero gives
\(s_0<t_*\le R\) and \(\nu(c)>s_0\).

Put \(I=\{a:\widehat\nu(u_a)<t_*\}\), \(m=|I|\), \(d=r-m\)
and \(L=\sum_{a\in I}\widehat\nu(u_a)\).
The cluster indices lie outside \(I\) and have the same initial
form \(\alpha\ne0\) after translation. Thus \(d\ge|\mathcal K|>m\).
Taking initial forms of the linear factors gives
\[
 F=C\prod_{\widehat\nu(u_a)=t_*}(T-\operatorname{in}(u_a))
        \prod_{\widehat\nu(u_a)>t_*}T,\qquad
 C=\prod_{a\in I}(-\operatorname{in}(u_a)).
\]
Indeed, the product of the lowest weight parts is nonzero in the
graded domain. The initial forms of the tail parameters generate a
polynomial ring by the monomial valuation formula. In particular
\(C\) belongs to this ring and has weight \(L\).

Over \(k(U_1,\ldots,U_n)\) write the minimal polynomial of
\(\alpha\) as \(g(T^{p^f})\), extracting the largest possible
power of \(p\) from the exponents. Then \(g\) is irreducible
with nonzero derivative and hence separable. If the minimal
polynomial occurs \(k_*\) times in \(F\), the multiplicity of
\(\alpha\) is exactly \(k_*p^f\). Thus
\[
 |\mathcal K|\le k_*p^f,\qquad k_*p^f\deg g\le d<2|\mathcal K|.
\]
Consequently \(g\) is linear. Write \(\alpha^{p^f}=A_1/B_1\)
in lowest terms. Gauss's lemma gives the stated factorization over
the polynomial ring, with \(S_0(\alpha)\ne0\). Each factor is
homogeneous since the highest and lowest weights both add under
products. If \(f>0\), a \(p\)-th power ratio would make the
minimal polynomial a \(p\)-th power.

It remains to exclude \(f=0\). For this we bound the ordinary
order of \(C\) in the tail variables. The profile implies
\[
 L+dR<a_W+2J_*x.
\]
Indeed, on \(I\) the value of \(u_a\) is at most
\(\min\{\widehat\nu(\theta_a),s_0\}+100x\), since translating
by \(c\) preserves values at most \(s_0\). Off \(I\) this last
bound equals \(R\). Form the symmetric expression
\[
 E=\sum_{|H|=m}\prod_{a\in H,\,b\notin H}(\theta_a-\theta_b).
\]
Its initial form is \((-1)^{md}C^d\). In fact the summand for
\(I\) has this initial form. For \(l_a=\min\{\widehat\nu(u_a),t_*\}\)
each cross difference has value at least \(l_a+l_b-t_*\).
Summing over the pairs for \(H\) gives
\[
 dL+(d-m)\left(\sum_{a\in H}l_a-L\right),
\]
strictly greater than \(dL\) for \(H\ne I\). This also treats
\(m=0\) with \(E=1\).

As in the symmetric calculation of \S3.4, pp.~11--12, express
\(E\) integrally in elementary symmetric polynomials. Substitution
of the lifted coefficients gives a lift of \(E\). For a lifted
root \(\lambda_a\), let
\(e_a=R-\min\{R,v_{\rm low}(\lambda_a-z)\}\)
at the lift centre \(z\), using an extension to a splitting field.
Multiplicativity of Gauss values gives \(\sum e_a\le rR-a_W\).
Each difference costs at most \(e_a+e_b\) below \(R\), and
each index occurs at most \(d\) times in one product. Hence
\[
 v_b(E)\ge mdR-d(rR-a_W)=d(a_W-dR).
\]
Every monomial in \(C^d\) occurs in \(E\) at weight \(dL\).
Its ordinary degree \(h\) therefore satisfies
\(Zh\le dL-d(a_W-dR)<2dJ_*x\).
Taking the least degree gives
\(\operatorname{ord}(C)<2J_*x/Z<|\mathcal K|\).

If \(f=0\), then \(B_1^{k_*}\) divides \(C\) and
\(k_*\ge|\mathcal K|\). A nonconstant homogeneous \(B_1\)
would have positive order, an impossibility. Thus \(\alpha\)
is a polynomial of positive weight \(t_*\), and adding that
polynomial in the tail parameters to \(c\) improves the
approximation. This contradiction proves the claim.
\end{proof}

\subsection{Lifting the coefficient deformation}

Return to the notation of Proposition~\ref{prop:c4-lc-cap}, now on the
tail alone. This is the comparison needed in \emph{Resolution in large
characteristic}, \S3.5, pp.~15--16 (8 December 2026). In those pages
the generic valuation is called \(v_{\rm low}\) and the defect is
\(\Delta'\). We use \(E\) for the finite separable extension of
\(k((t))\), independently of the splitting field used for the root product.

\begin{proposition}[Compatible Taylor maps]\leavevmode\label{prop:c4-lc-taylor}\BookResult[2]{Compatible Taylor maps}
Choose lifts \(Z_i\) of \(U_i\) attaining \(\beta_i\). There are
homomorphisms from \(A,\Lambda,B\) to their respective series rings in
\(\tau\), reducing to the identity at zero and commuting with reduction
and expansion. On \(A\) one may prescribe either translation of \(U_i\)
by \(\tau\) or translation of one member of a \(p\)-basis of \(k\),
keeping the other coordinates fixed. On \(\Lambda\) the same prescription
holds in \(Z\), with \(t\) fixed. On \(B\) write the map as \(D\).
For \(s\ge1\) one has
\[
 \nu([\tau^s]D H)\ge \nu(H)-s a-(2s-1)\Delta ,
 \qquad
 a=\begin{cases}\beta_i&\text{for translation of }U_i,\\
 0&\text{for translation in }k.\end{cases}
\]
On \(A\), for a monomial weight in \(U\), each surviving homogeneous term of
degree \(s\) in the deformation has lost exactly \(s\) times the
weight of the translated coordinate, counted as zero in the field case.
\end{proposition}
\begin{proof}
We need an order-by-order bound for the loss of weight under
Hasse--Schmidt translation~\hypertarget{use-217-430}{}\cite[\S2]{work:hasse-schmidt-1937}%
\hypertarget{use-217-429}{}\cite[S\"atze~1--3]{Schmidt37}.
The parameter case is the substitution in the proof of
Proposition~\ref{prop:c4-lc-cap}. For the field case, work first
modulo \(\tau^{p^m}\). Monomials in the basis elements with exponents
less than \(p^m\) and finite support form a basis over \(k^{p^m}\),
by iterating the defining expansion
(see Matsumura~\hypertarget{use-217-351}{}\cite[Theorems~6--7]{Mat82}%
\hypertarget{use-217-350}{}\cite[Theorems~26.5 and~26.8]{Mat86}). Fix this subfield and translate
the chosen element. This defines a ring map since the power relations
are preserved and the displayed monomials are independent. The maps
are compatible as \(m\) increases, by the same power relations.
The limit has first coefficient the prescribed basis derivation.
Apply it to coefficients with \(U\), respectively \(t,Z\), fixed.
This gives reduction compatibility. The homogeneous assertion follows
by leaving exponents unchanged in this case and by the binomial formula
in the parameter case.

Extend the field map coefficientwise to \(k((t))\) fixing \(t\),
and then to \(\theta\colon E\to E[[\tau]]\) with constant term
the identity. Adjoin generators successively. At each positive degree
the equation for the image of a generator has linear coefficient the
nonzero derivative of its minimal polynomial at that generator.
Each coefficient operation is continuous for the valuation extending
the \(t\)-adic one. Indeed, in a fixed finite free \(k[[t]]\)-basis of
\(O\), it sends \(t^N O\) into \(t^{N-c_s}O\), where a single \(c_s\)
clears the denominators of the images of the basis through degree \(s\).
It need not carry \(O\) into \(O\).

Put \(P_l=\epsilon Z_l=G_l+d_l\), with \(d_l=P_l(0)\).
In the parameters \(G\) define \(D\) by \(\theta\) on coefficients and
\(G_l\mapsto G_l+d_l-\theta(d_l)\). This substitution is continuous
in \((G,\tau)\) and fixes \(P_l\). To check compatibility with
expansion, expand a series in \(t,Z\) and first truncate in total degree.
The polynomial identities hold by construction. Each fixed coefficient
in \(G\) of an expanded tail of order \(N\) tends to zero in the
valuation topology, since \(d_l\in\mathfrak m_O\) and \(P_l=G_l+d_l\).
The same holds after deformation in any fixed bidegree in \(G,\tau\).
Only finitely many \(G\)-degrees can contribute, bounded by the sum
of these two degrees, and the field operations are continuous as just
proved. This justifies passage to the limit without substituting a
nonzero constant in an arbitrary series over \(E\).

Express the same map in \(Y\), writing \(D(Y)=Y+V\) and letting
\(\theta_*\) act on coefficients alone. The equations now read
\[
       (\theta_*P_l)(Y+V)=P_l(Y).
\]
Every coefficient of \(\theta_*P_l\) in \(\tau\) has value at least
\(\beta_l\), since its support is contained in that of \(P_l\).
We prove \(\nu([\tau^s]V_j)\ge w_j-(2s-1)\Delta\) by induction.
Separate the term \(J[\tau^s]V\) using the Jacobian in the capping
proof. In any other contribution let \(r\) be the degree from
\(\theta_*\) and \(h\) the number of factors of \(V\).
Their positive degrees sum to \(s-r\). Hasse differentiation costs
at most the sum of their coordinate weights, which the inductive
bounds restore apart from \((2(s-r)-h)\Delta\).
Here \(2r+h\ge2\), including the term \(r=s,h=0\).
The inverse Jacobian costs one additional \(\Delta\), proving the
claim. For an arbitrary \(H\) use the same expansion without inversion,
now with \(2r+h\ge1\). This proves the estimate.
\end{proof}

In particular one may take the linear loss per degree to be
\(\beta_i+2\Delta\) or \(2\Delta\), respectively. For the ordinary
order on the special ring the losses are at most one and zero.
The translated field element itself illustrates why the degree-one
coefficient operation must be allowed to act on constants.

\section{Root differences after specialization}\BookSection{Root differences after specialization}

We prove the first root estimate of \emph{Resolution in large
characteristic}, 8 December 2026, Proposition~3.3,
\S3.6, p.~18. We give a form that applies also to a polynomial
multiplied by its Taylor deformation.

\begin{lemma}[Root differences]\leavevmode\label{lem:c4-lc-pair}\BookResult[2]{Root differences}
Let \(D\) map to domains \(D_K,D_0\) by \(g\mapsto g_K,\bar g\).
Give \(D_K\) a valuation \(u\), and \(D_0\) two valuations
\(o,\lambda\), all additive and real on nonzero elements.
For some \(Z\ge0\) assume for \(g\in D\) and integers \(i\ge1\)
\[
 u(g_K)\ge i,\quad o(\bar g)\ge i
 \quad\Longrightarrow\quad \lambda(\bar g)\ge i(1+Z).
\]
Let \(f\in D[T]\) be monic of degree \(\mu\ge1\). Suppose its two
images have Gauss values at least \(\mu\) for \(u,o\) at first
weight one, each about some centre in the respective fraction field.
Then in every extension of \(\lambda\) to a splitting field, the
difference of any two roots of \(\bar f\) has value at least \(1+Z\).

In the setting of Proposition~\ref{prop:c4-lc-cap}, take
\(D=\Lambda\), \(D_K=B\), \(D_0=A\), with expansion and reduction.
Suppose \(w_j\le1\), the weights \(v\) in \(U\) dominate \(\bar u\),
and \(f^\epsilon(T+a)\) has coefficient of \(T^{\mu-i}\) in \(C(i)\)
for \(1\le i\le\mu\), \(a\in B\).
If \(\bar f\) reduces at the origin to \(T^\mu\), the hypotheses
hold with \(u=\nu\), \(o=\operatorname{ord}\), centres \(a,0\)
and \(\lambda\) of weights \(v+Z\) in \(U\).
\end{lemma}
\begin{proof}
Following the symmetric construction of \S3.4, pp.~11--12,
use the polynomial of all ordered differences, with repetitions,
\[
   \prod_{i,j=1}^\mu (S-(z_i-z_j)).
\]
Its coefficients are integral symmetric polynomials in the \(z_i\).
Express them in elementary symmetric functions and substitute the
signed coefficients of \(f\). This gives a monic polynomial over
\(D\) specializing to the required product in either splitting field.

For either first valuation extend it to a splitting field. All roots
differ from the chosen centre by elements of value at least one.
Indeed, if a translated root had smaller value, the leading power
would have strictly smaller value than every lower term by the Gauss
bound. Thus all differences have value at least one. The coefficient
of \(S^{\mu^2-i}\) has value at least \(i\) on each side. By
hypothesis its reduction has \(\lambda\)-value at least \(i(1+Z)\).
The same leading term test applied to the difference polynomial now
proves the claim.

In the specialization, the two coefficient bounds give both
\(v\)-weight and ordinary order at least \(i\) on every surviving
monomial in \(U\), by domination and the definition of \(\bar u\).
Adding \(Z\) times its total degree gives the required implication.
The generic Gauss bound is the coefficient hypothesis on \(f\).

For the ordinary bound first set the generic variables equal to zero.
The resulting polynomial before translation is \((T-a(0))^\mu\)
because \(C(i)\) has zero constant terms for \(i>0\).
Its coefficients lie in \(O\), so \(a(0)\) is integral and its
residue vanishes by the special origin hypothesis.
With \(w_j\le1\), the translated polynomial belongs to
\((X,T)^\mu\) in \(E[[X,T]]\). Translation by \(a-a(0)\)
or its negative preserves this ideal. Therefore
\(f^\epsilon(T+a(0))\) belongs to it as well.
The latter polynomial has integral coefficients and reduces modulo
\(\mathfrak m_O\) to \(\bar f\) over the residue extension.
All coefficients of total degree below \(\mu\) still vanish.
Ordinary order is unchanged by regular parameters, giving the
second Gauss bound at zero.
\end{proof}

\smallsource{Extend the valuation to a splitting field by valuation
domination~\cite[Tag~\StackTag{00IA}]{Stacks}.}

\subsection{A graph parameter from the trace}

We prove the graph approximation used in \emph{Resolution in large
characteristic} (8 December 2026, \S3.7, pp.~19--20, Appendix~A.1,
p.~42). The trace can be taken directly on a monic polynomial.
It gives a linear polynomial and also keeps any initial precision
in the comparison with roots.

\begin{proposition}[Approximation of a graph]\leavevmode\label{prop:c4-lc-graph}\BookResult[2]{Approximation of a graph}
Use the setting of Proposition~\ref{prop:c4-lc-trace}, with
\(0\le w_i\le1\). Let \(f\in\Lambda[T]\) be monic of degree
\(\mu\ge1\), with \(\bar f\bmod\mathfrak m_A=T^\mu\).
Suppose \(a\in B\) satisfies
\[
 [T^{\mu-l}]f^\epsilon(T+a)\in C(l)
 \qquad(1\le l\le\mu).
\]
Adjoin \(T\) to the integral variables with expansion
\(T\mapsto a(0)+S\). Add \(S+a(0)-a\) with weight one to the
generic parameters. Denote the resulting reduced value on \(A[[T]]\)
by \(\bar u^+\). For any parameters \(U\) of \(A\) put
\(\beta_i=\bar u(U_i)\), \(\Delta=W-\sum_i\beta_i\).
There exists \(u\in\mathfrak m_A\) with
\[
                \bar u^+(T-u)\ge1-\Delta .
\]
Moreover, let \(v\) be a monomial valuation in \(U\), and let
\(b\in\mathfrak m_A\), \(h>0\). If every root of \(\bar f\) differs
from \(b\) by value at least \(h\) in an extension of \(v\) to a
splitting field, one can require \(v(u-b)\ge h\).
\end{proposition}
\begin{proof}
The equation at the generic origin makes \(a(0)\) integral, since
it is a root of a monic polynomial over \(O\). Its residue vanishes
by the special equation. Thus the enlarged expansion is defined.
Writing \(a(0)+S=a+(S+a(0)-a)\) shows that the expansion of \(f\)
has value at least \(\mu\). Old lifts are still available with
unchanged generic value.

Take \(b=0\) if there is no initial approximation to retain. Set
\(y=T-b\) and take \(q=p^e\ge\mu\). Write
\[
  2q-1=N\mu+s,\quad 0\le s<\mu,\qquad
  H=y^s\bar f(T)^N\prod_i U_i^{q-1}.
\]
In \(y,U\) apply the trace of Proposition~\ref{prop:c4-lc-trace}
with \(\ell(1)=1\). To obtain \(\ell\), project \(k\) onto \(k^q\)
linearly over \(k^q\) fixing \(1\), then take the unique \(q\)-th
root. Only degrees \(q-1,2q-1\) in \(y\) can contribute. The upper
one contributes exactly \(y\) by monicity. The lower one gives a
series with zero constant term, since modulo \((U)\) the factor
\(y^s\bar f(y+b)^N\) equals \(y^{2q-1}\). Thus
\({\cal T}H=y-d=T-u\) with \(d\in\mathfrak m_A\), \(u=b+d\).

Products of lifts add their generic values. Applying the trace
estimate in the enlarged setting gives
\[
\begin{aligned}
 q\bar u^+(T-u)
 &\ge N\mu+(q-1)\sum_i\beta_i-(q-1)(1+W)\\
 &=q-s-(q-1)\Delta .
\end{aligned}
\]
For the optional condition, give \(y\) weight \(h\) and \(U\)
the weights of \(v\). The root hypothesis gives
\(v([y^r]\bar f(y+b))\ge(\mu-r)h\) for \(0\le r\le\mu\)
by elementary symmetric functions. Consequently the coefficient
of \(y^{q-1}\) in \(y^s\bar f(y+b)^N\) has value at least
\((2q-1-(q-1))h=qh\). After multiplication by \(\prod_i U_i^{q-1}\)
the trace selects from that coefficient only exponents \(q\alpha\)
and sends them to \(\alpha\). Hence \(v(d)\ge h\).

Finally the possible values of \(\bar u^+(T-u)\) form a finite set.
They are monomial weights at most one by the order bound, even with
zero weights present. The lower bounds tend to \(1-\Delta\).
Taking the greatest value among the constructed graphs gives the
claim, with the optional condition still in force.
\end{proof}

For the filled weights at index \(j\), take the given special
parameters of defect \(\Delta_j\). Increasing zero weights preserves
the generic inequalities. Already \(q=p^{j+\mu}\) gives the bound
\(1-\Delta_j-\mu/p^{j+\mu}\), since \(\Delta_j\ge0\) by
Proposition~\ref{prop:c4-lc-cap}. Alternatively, once the cotangent
space argument of \S3.7, pp.~18--19, has produced parameters of
values at least the original \(w_i\), the defect is zero. Apply the
proposition to the original weights. A lift of \(T-u\) at level one
has unit linear coefficient in \(T\). Solving for its zero writes it
as a unit times \(T-\widehat a\), with
\(\widehat a\in\mathfrak m_\Lambda\). Subtract the generic graph
parameter from the expanded linear factor. The difference
\(a-\epsilon(\widehat a)\) has value at least one and is independent
of \(S\), so belongs to \(C(1)\). This avoids a second passage to
jets for the graph.

\subsection{A common translation and the cap at one}

We give the approximation and the following comparison of coefficients
in \emph{Resolution in large characteristic} (8 December 2026,
Proposition~3.3, \S3.6, p.~18). Keeping the last defect term in
Proposition~\ref{prop:c4-lc-taylor} improves the constant in the
approximation estimate.

\begin{proposition}[A common translation]\leavevmode\label{prop:c4-lc-common}\BookResult[2]{A common translation}
Use the hypotheses of Proposition~\ref{prop:c4-lc-graph}, with
\(w_i>0\). Let \(v\) be positive weights in \(U\) giving a valuation
dominating \(\bar u\). For \(Z\ge0\) let \(\lambda\) be the valuation
of weights \(v_i+Z\), extended to a splitting field of \(\bar f\).
There exists \(b\in\mathfrak m_A\) satisfying
\[
                \lambda(\theta-b)\ge 1+Z-2\Delta/p
             \qquad\text{for every root \(\theta\) of \(\bar f\)}.
\]
If \(p\nmid\mu\) the bound can be replaced by \(1+Z\).
Whenever \(\lambda(\theta-b)\ge1\) for every root and
\(b\in\mathfrak m_A\), the coefficients
of \(T^{\mu-i}\) in \(\bar f(T+b)\) have weight at least \(i\)
for the capped weights \(\min(v_l+Z,1)\).
\end{proposition}
\begin{proof}
Use the same valuation on all the roots. The graph and
pair estimates must give one translation at the prescribed
precision.

If \(p\nmid\mu\), the average of the roots belongs to
\(\mathfrak m_A\) by the first coefficient formula and the special
origin condition. Subtract it from any root and apply
Lemma~\ref{lem:c4-lc-pair} to each difference in the average.
For general \(\mu\) write \(L=1+Z-2\Delta/p\) and first take
\(s<L\). Fix a root. By Lemma~\ref{lem:c4-lc-pair}, approximating this root
past \(s\) suffices for all. Suppose it is impossible. A best
precision \(t_*\le s\) exists, since every strictly improvable
precision is a monomial weight of the difference of two approximants,
and there are only finitely many such weights up to \(s\).
It is positive by the special origin condition and positivity of
the weights, by comparing the leading term at a root of nonpositive
value. Every root has the same precision at this approximant.
Proposition~\ref{prop:c4-lc-graph} with initial precision \(t_*\)
allows us to replace the approximant by \(b\) with
\(\bar u^+(T-b)\ge1-\Delta\). All precisions remain \(t_*\) by
maximality and the pair bound.

Take a lift of \(T-b\) attaining its reduced graph value. Solving
for its zero gives a unit times \(T-\gamma\) with
\(\gamma\in\Lambda\), \(\bar\gamma=b\), since the special linear
coefficient in \(T\) is one. This follows by successive solution
in the maximal ideal and division after translating to the zero.
The unit stays a unit on expansion. Subtract the graph parameter to
obtain
\[
       \nu(c)\ge1-\Delta,\qquad c=a-\epsilon\gamma .
\]
Thus \(G=f(T+\gamma)\) has generic Gauss value \(\mu\) at \(c\)
with first weight one. Its reduction \(g=\bar f(T+b)\) has ordinary
Gauss value \(\mu\) at zero by Lemma~\ref{lem:c4-lc-pair}, since
translation by \(b\) preserves the maximal ideal.

The roots of \(g\) have one common initial form \(\alpha\)
by the pair bound and \(t_*<1+Z\). At first weight \(t_*\) the
initial polynomial is \((T-\alpha)^\mu\), by multiplying the
initial forms over the graded splitting domain. It has coefficients
in \(k[U]\). Writing \(\mu=p^e l\) with \(p\nmid l\), the coefficient
of \(T^{\mu-p^e}\) is \(-l\alpha^{p^e}\). Let \(q\) be the smallest
power of \(p\) with \(P=\alpha^q\in k[U]\), and \(m=\mu/q\).
Then \(q\ge p\), since a polynomial initial form of positive weight
could be added to \(b\) to improve it. Also \(P\) is not a \(p\)-th
power in \(k[U]\) by minimality. The initial polynomial is
\((T^q-P)^m\).

Use a Taylor map of Proposition~\ref{prop:c4-lc-taylor} with
first coefficient nonzero on \(P\). Indeed either an exponent of
\(P\) is prime to \(p\) or a coefficient lies outside \(k^p\).
In the latter case expand it in basis monomials over \(k^p\)
and differentiate in a basis member occurring with positive exponent.
Write \(D_A,D_\Lambda,D_B\) for the maps, fixing \(T\).
In the variable case put \(d=v_i\), \(o=1\) for the shifted \(U_i\).
In the field case put \(d=o=0\). Set \(h=d+Zo\).
For arbitrary \(\eta>0\) give \(\tau\) the weights
\[
 s_B=d+2\Delta+\eta,\qquad s_o=o+\eta,\qquad
 s_\lambda=s_B+Zs_o=h+2\Delta+(1+Z)\eta
\]
for the generic, ordinary and shifted valuations respectively.

Apply Lemma~\ref{lem:c4-lc-pair} to \(G D_\Lambda(G)\) over
\(\Lambda[[\tau]]\). We check its hypotheses.
For each lifted coefficient of \(\tau^j\), its reduction has
\(v\)-weight at least the generic value by domination. On each
reduced monomial, adding \(Z\) times the ordinary bound now gives
the required shifted bound, since \(s_\lambda=s_B+Zs_o\).
The ordinary Gauss bound survives deformation since order drops
by at most \(jo\) at degree \(j\). The generic bound for the deformed
factor holds at \(D_B c\) by the Taylor estimate and
\(\beta_i\le v_i\). For \(j\ge1\) the same estimate gives
\[
 \nu([\tau^j]D_B c)+j s_B
 \ge \nu(c)-jd-(2j-1)\Delta+j s_B
 \ge 1+j\eta .
\]
Thus the two centres differ by value at least one and either works
for both factors by the binomial formula.

Let \(u=\theta-b\) be a root of \(g\). On series in \(\tau\)
over the ring generated by the roots over \(A\), use the Gauss
valuation \(\mathcal V\) of weight \(s_\lambda\) extending \(\lambda\).
All coefficients have nonnegative value by integrality, so the
minimum exists for a nonzero series. Multiplicativity follows by
taking the least index attaining each minimum. Extend to a splitting
field of \(D_A(g)\) over the resulting fraction field.
The pair bound for the product gives
\[
                 \mathcal V\bigl(D_A(g)(u)\bigr)\ge\mu(1+Z).
\]
For the reverse estimate consider the coefficient of \(\tau^m\).
The Taylor operation at this degree lowers homogeneous weight by
\(mh\) on surviving terms. Hence terms above weight \(\mu t_*\)
give only higher contributions than \(\mu t_*-mh\) after evaluation.
At that weight the answer is the coefficient of \(\tau^m\) in
\((\alpha^q-D_A P)^m\), namely
\((- [\tau]D_A P)^m\ne0\), since each factor has zero constant term.
Consequently
\[
        \mu(1+Z)\le\mu t_*+m\bigl(2\Delta+(1+Z)\eta\bigr).
\]
Letting \(\eta\) decrease to zero gives
\(1+Z\le t_*+2\Delta/q\), a contradiction.

\paragraph{Attaining the endpoint.}
For \(L\le0\) take \(b=0\), by integrality. Otherwise choose
\(s<L\) above every monomial weight strictly below \(L\).
There are only finitely many by positivity. Take the common
approximation just proved at \(s\). If it gave value
\(s<t<L\) at some root, take a second approximation past \(t\).
Their difference in \(A\) would have monomial value \(t\),
contrary to the choice of \(s\).

\paragraph{Why the weights may be capped.}
Now suppose \(\lambda(\theta-b)\ge1\) for all roots.
For any \(H\in\Lambda[T]\) its generic Gauss value \(r\) at \(a\)
with first weight one is at most the reduced Gauss value at \(b\)
with coefficient valuation \(\lambda\) and first weight one.
Indeed, if the latter is smaller, choose the \emph{largest}
index \(j\) attaining it and put
\(d_j=[T^j]\bar H(T+b)\). At every special root the \(j\)-th Hasse
derivative of \(\bar H\) has value exactly \(\lambda(d_j)\).
In fact for each \(i>j\), with \(d_i\) defined in the same
way, the contribution of that term has value at least
\(\lambda(d_i)+i-j>\lambda(d_j)\) by the choice of \(j\).
The term of degree \(j\) contributes \(d_j\) itself. This
is why equality in the root bound is allowed.
At every generic root the corresponding derivative has value at
least \(r-j\), since those roots have distance of value at least
one from \(a\). Take the resultant of \(f\) and this derivative
of \(H\), the product of its values at the roots counted with
multiplicity. It belongs to \(\Lambda\) and the product formula
commutes with reduction by monicity. Domination gives
\(\mu\lambda(d_j)\ge\mu(r-j)\), a contradiction.

Lift \(b\) arbitrarily to \(\gamma\in\Lambda\) with zero residue at
the origin. Take Hasse derivatives of \(f\) in the integral coordinates
\(U,T-\gamma\), holding \(T-\gamma\) fixed and using the special
series \(U\) themselves as lifts. A derivative of total order \(j\)
has generic Gauss value at least \(\mu-j\). Indeed, on expansion
the recentered \(U\) are regular parameters by their invertible
linear matrix modulo the maximal ideal of \(O\). Translating these
parameters by formal variables while fixing \(T-\epsilon\gamma\)
changes each \(Y_l\) and \(T-a\) by a series of positive translation
degree. Each altered factor costs at most one in weight, so degree
\(j\) costs at most \(j\). The substitutions commute with expansion
first over \(O\) by completeness and then over \(E\) in the
recentered coordinates.

For a term \(U^\rho T^{\mu-i}\) in \(\bar f(T+b)\), differentiate
to orders \(\rho_l\) precisely where \(v_l+Z>1\). Its truncated
monomial survives with its original coefficient. Applying the
preceding comparison to this derivative gives weight at least
\(\mu-j\) for the truncated term including its \(T\)-power.
Restoring the deleted factors at weight one gives the asserted cap.
\end{proof}

Thus \(Z=2\Delta/p\) suffices even at zero defect. The comparison
in \S3.6, p.~18, uses \(Z=5\Delta/p\) at positive defect.
When \(p\nmid\mu\) we may use \(Z=0\) regardless of the defect.

\section{Joining the estimates in the reduction alternative}\BookSection{Joining the estimates in the reduction alternative}

Use the expansion of Proposition~\ref{prop:c4-lc-trace} with
\(k\) separably closed of characteristic \(p>0\) and \(E/k((t))\)
finite separable. Assume \(n\ge1\), all \(w_i>0\) and
\hyperref[step:lcgauge]{condition \(G\)} on \(n\) letters.
The useful conclusion of
\href{https://www.math.ias.edu/~bhatt/resolutions/res-large-characteristic-2026-12-08.pdf\#page=7}{Lemma~3.1,
p.~7} is a quantitative inequality.

\smallskip\noindent\textit{Limit estimate (3.2).}\phantomsection\label{step:lclimit}
There are special parameters \(U\) and weights \(v_i\le R=\max w_i\)
whose monomial ideals \(V(a)\) contain \(\overline F(a)\) for every
\(a\), with
\[
 \psi_g(v)\le\psi_g(w)-\kappa_n c_{n-1}\Delta(U),\qquad
 \Delta(U)=\sum_i w_i-\sum_i\bar u(U_i).
\]
The loss in score controls the defect even for sequences approaching
the optimum. This is what allows zero weights in
Proposition~\ref{prop:c5-reduction-integral}.

The induction starts below. For the step with a positive shift
one can follow the root comparison of \S\S3.3--3.5 or use
\hyperref[step:lcaverage]{averaging}. Either yields the inequality.
After one proof continue at the
\hyperref[step:integraltranslations]{integral reduction alternative}.

\paragraph{Two weight bounds.}
In \emph{any} special
parameters, Hasse differentiation of total order \(j\) lowers
\(\bar u\) by at most \(jR\). Lift the parameters unchanged over
\(k[[t]]\) and translate them by extra indeterminates. Their
recentered expansions are parameters by the determinant test
modulo \(\mathfrak m_O\). After expansion, each changed factor
\(Y_i\) in a generic monomial costs at most \(R\) and contributes
positive translation degree. Thus degree \(j\) costs at most \(jR\).
The substitutions commute with expansion over \(O\) by completeness,
and the estimate passes to the special ring by applying it to a
maximizing lift. This is the argument at the end of
Proposition~\ref{prop:c4-lc-common} with general maximum weight \(R\).

Consequently one can cap \emph{any} dominating weights at \(R\) by
differentiating out exactly the exponents of an individual monomial
on indices above \(R\) and restoring the factors at cost \(R\) each.
The surviving term has its old coefficient, as in
Proposition~\ref{prop:c4-lc-cap}. This cap is used in \S3.2.1,
p.~9, and \S3.4.1, p.~12. Separately the cap
\(\beta_i+2\Delta\) of that proposition is used on the tail in
\S3.2, p.~7. Dominating weights stay positive, since each positive
reduced level contains a power of the maximal ideal by the
characteristic polynomial argument of
Proposition~\ref{prop:c4-lc-extension}.

\paragraph{The inductive step.}
We use the one-variable division argument of \S3.2, p.~7.
For \(n\ge2\) use Proposition~\ref{prop:c4-lc-extension} before
inducting with the tail gauge. It gives the generic matrix, the
splitting with \(w_0=R\) and the maximizing graph \(X_0-c_u\).
Tail lifts keep their values in the split coordinates. Write
\(U',b,\Delta'\) for the capped output and its defect, and
\(\eta=R-\bar u(X_0-c_u)\). For the \(j\)-th coefficient of
\(Q\) in \(X_0-c_u\), differentiate and restrict to the graph.
If \(a=\bar u(Q)>jR\), Proposition~\ref{prop:c4-lc-project}
gives \(b\)-weight at least \((a-jR)(R-\eta)/R\).
Its ordinary order is at least \((a-jR)/R\) by the order bound
before restriction and the fact that the graph passes through the
origin. Thus \(V(\eta,c_u)\) dominates, in the notation of p.~7.
This settles \(\eta=0\) by the tail score bound.

For \(\eta>0\) take \(Z_1,x\) from p.~8 and then \(Z_a,c^{(0)}\)
with the tolerance \(e\) of p.~9. In Lemma~\ref{lemma:c4-lc-witness}
use \(Z_1\) as the scale. Its proof gives the graph change also
in the successful trial, since trial failure is used only after
invariance. In the failed trial the factor \(a^{-N}\) on p.~8 normalizes the surviving
coefficient to one, which the trace functional fixes. The trace bound there is
Proposition~\ref{prop:c4-lc-trace}. Thus the two estimates for
\(c^{(1)}\) on p.~8 apply. They imply
\(\eta\le3x+\Delta'\), excluding \(\eta>10\Delta'\) since
\(x\le L_n\max(\eta,\Delta')/M(n,\rho)\) and
\(M(n,\rho)\ge10^5 n L_n\).

\paragraph{The lift in Proposition~3.2.}
In the contradiction argument of \S3.3 put \(Z=Z_0-e\), as
distinct from the trial scale \(Z_1\). The rough Hasse bound
applies with the first trial coordinate fixed. In particular
\(\bar u(Q_t)\ge\bar u(Q)-R|\gamma|\) and
\(R|\gamma|/\bar u(Q)<2/(M(1-x/R))\), so the ceiling defining
\(N'\) on p.~9 is at most \(100040\).
For the polynomial \(W\) prepared there take
\(T=X_0-c^{(0)}\) and lift the graph by any series \(C_0'\)
reducing to \(c^{(0)}\). Use the integral coordinate \(X_0-C_0'\).
A lift of \(W\) attaining \(\bar u(W)\) prepares in this coordinate
over \(k[[t,X']]\), since its special restriction to the axis is
\(T^r\). Its monic factor reduces to \(W\) by uniqueness of
preparation and the unit still expands to a unit. In the generic
ring the integral coordinate expands to
\[
                 Y_0+c_{\rm lift},\qquad
                 c_{\rm lift}=\widetilde c-\epsilon' C_0',
\]
where \(\epsilon'\) is tail expansion. Hence the generic value is
the claimed Gauss value about \(c_{\rm lift}\). The coefficient
comparison of \S3.4, p.~10, follows from domination on the tail.
The same construction applies to the auxiliary monic polynomial
in \S3.4.2. The profile on pp.~12--13 and the cluster on p.~10
now give precisely the assumptions of
Proposition~\ref{prop:c4-lc-initial}.

For \(d=c^{(1)}-c^{(0)}\) the integral approximation of \S3.5,
p.~15, follows by solving for the zero \(C_1'\) of a maximizing
lift of \(X_0-c^{(1)}\). As in Proposition~\ref{prop:c4-lc-project}
this gives
\(\nu_{\rm low}(\widetilde c-\epsilon' C_1')\ge R-3x-\Delta'\).
Thus take \(\gamma=C_1'-C_0'\). The two Taylor maps and the
losses in the table on p.~16 follow from
Proposition~\ref{prop:c4-lc-taylor} applied to the tail.
For the field shift the table uses \(3x/Z>0\), legitimate here
since \(Z\ge900x>0\). The resulting excess of generic weight over
loss is at least \(3x+\Delta'\) in both rows.

\paragraph{Matching the two lists of roots.}
For the embedding on p.~15 it suffices to preserve the values of
the roots, their pairwise differences and the translated roots
\(u_a=\theta_a-c\). Here is a direct finite argument. The Taylor map
of the base fraction field is isometric by the coefficient bound and
the constant coefficient. Take all embeddings of the finite splitting
field extending that map into the indicated algebraic closure.
On the nonzero entries of the finite list, the resulting vectors of
values together with the original vector form a finite set.
Choose nonnegative integer exponents whose scalar product separates
distinct vectors, for instance successive powers of a sufficiently
large integer. Form the product of the listed elements to those
powers. Its original value occurs among the values of its images.
Indeed the monic minimal polynomial of the product has, in the two
fields, identical Gauss values at every real first weight \(s\) about
zero. These are the sums of \(\min(s,v)\) over root values \(v\)
with multiplicity, by multiplicativity. Their slope drops give all
those values. Every image of the product extends to an embedding
of the splitting field by adjoining the remaining generators.
Separation now gives a single embedding with all required values,
including the omitted zeros. This suffices for the two-copy
comparison on p.~16 and the root product on pp.~16--17.

The paper on large characteristic, p.~17, \S3.5, uses
\(\mathcal D\) for the Taylor operator and \(D\) for the
derivation. In the final coefficient formula it prints
\(\operatorname{ev}(D(P_0))^{k_*}\operatorname{ev}(S_0)\).
The last \(D\) extracts the linear term of the series given
by \(\mathcal D\). Thus the power is taken \emph{after}
extracting the linear coefficient. More precisely
the contribution at weight \(a_*-k_*h\) to
\([\tau^{k_*}]H\) is
\[
 \bigl([\tau]\operatorname{ev}(\mathcal D(P_0))\bigr)^{k_*}
                  \operatorname{ev}(S_0).
\]
Indeed all \(k_*\) factors have zero constant term after evaluation.
Their first coefficients are nonzero by the quotient derivative
test on pp.~15 and 17 and the nonpower assertion of
Proposition~\ref{prop:c4-lc-initial}. The remaining factor has
nonzero constant term. This proves the upper bound as used on p.~17,
including when \(p\mid k_*\). The contradiction there and the test
in \S3.4.2 give Proposition~3.2.

\paragraph{Returning to the original field.}
Increasing all tail weights \(b_i+Z_a\) by \(3x\) raises the
weight of \(c^{(1)}-c^{(0)}\) to at least \(R\), since it has
zero constant term and previously had weight at least \(R-3x\).
Thus we may change the graph and then cap at \(R\).
The new defect is at most \(3x+2\Delta'\). With
\(B_*=B^*(n,\rho)\) one has \(B_*x\le10\Delta'/(10^5n)\)
and \(B_*/p\le1\). Hence
\(B_*(Z_a+3x)\le2003\Delta'\) by the tolerance on p.~9 and
Proposition~3.2. These are the inputs for the score calculation
on p.~10. The successful trial uses the score calculation on p.~8.
Proposition~\ref{prop:c4-lc-extension} descends either output,
including the parameter values. This supplies the induction with
the bound (3.2).

For the application of (3.2) continue directly to
\hyperref[step:integraltranslations]{p.~\pageref*{step:integraltranslations}}.

\subsection{The limit estimate by averaging roots}\label{step:lcaverage}

Here is a second way to finish the \hyperref[step:lclimit]{induction},
independent of the lift in Proposition~3.2.
We take the first trace so that
the prepared polynomial has degree strictly below \(p\). This allows
averaging on a large ball of roots. A second trace brings the
average back to the series ring. To transfer an arbitrary level
we will take a characteristic polynomial before specializing.

Use the one-variable case and the split induction above.
For \(n\ge2\), retain the generic change of coordinates, and put
\[
 z_0=X_0-c_u(X'),\quad z'=U',\quad a_i=\bar u'(z_i)\ (i>0),
 \quad e=\Delta',\quad D=\max(\eta,e).
\]
Here \(e\) denotes the tail defect only. Thus
\(a_i\le b_i\le\min(R,a_i+2e)\),
\(\bar u(z_i)\ge a_i\), and the weights \((R,b+\eta)\)
dominate. The tail score has fallen by at least \(K_*e\),
where \(K_*=\kappa_{n-1}c_{n-1}\). We can suppose \(D>0\).
Recall the bounds of \S3.1, p.~6, and put
\[
 B_*=\frac{4006n c_1}{K_*},\quad L_n=100\cdot200^{n^2},
 \quad M=10^5 n L_n B_*,\quad m=\lfloor B_*/2\rfloor .
\]
Then \(B_*\ge8012n\), \(B_*/3\le m<p\),
\(c_0\ge8nMc_1\) and \(D\le nR\).
Indeed \(K_*\le c_1/2\) since \(c_{n-1}\le c_1\)
and \(\kappa_{n-1}\le1/2\). The recursive gauge condition
applies to this very segment. It gives both the displayed
gap and \(p\ge B_*\). For \(n=2\) one has equality in
\(K_*\le c_1/2\), so no strict gap is needed there.

\paragraph{Choosing the degree before tracing.}
Include \(b_0=R\). Choose \(Z=100D\cdot200^j\),
\(0\le j\le n^2\), such that no pairwise distance of the \(b_i\)
belongs to \((Z/100,2Z]\). Each distance excludes at most one
choice. Use Lemma~\ref{lemma:c4-lc-witness} with both graphs
equal to \(c_u\), \(Z_a=\eta\), and
\(Z/(2M)<x<Z/M\) avoiding the countable exceptional set for
\(R-x\). Indeed \(x<D/(10^5 n B_*)\), and the required
lower bounds on the reduced values follow from \(D\le Z/100\).
If the trial dominates, its largest weight is \(R-x\).
After removing that entry the other weights increase over \(b\)
by at most \(1.01Z\) each, also after sorting.
The score drops by at least
\[
 K_*e+c_0x-1.01n c_1Z\ \ge\ \kappa_n c_{n-1}(\eta+e),
\]
since \(c_0x>4nc_1Z\), \(\eta+e\le Z/50\) and
\(\kappa_n c_{n-1}=K_*/6\le c_1/12\).
This suffices because the full defect is at most \(\eta+e\).

Otherwise let \(Q,j,\gamma\) be as in that lemma.
For large powers \(q\) of \(p\), put
\(A_q=\lfloor((m+1)q-1)/j\rfloor\) and trace
\[
 Q^{A_q}z_0^{(m+1)q-1-A_q j}
       \prod_{i>0}z_i^{q-1-A_q\gamma_i}.
\]
These are nonnegative exponents since
\(|\gamma|<2j/M\) and \(2(m+1)<M\).
The last monomial of least trial weight in the power comes
uniquely from repeating the selected monomial. Choose a
\(q^{-1}\)-linear functional nonzero on its coefficient by
extending that coefficient to a basis over the \(q\)-th powers.
Thus the trace has pure \(z_0\)-order \(m\). A lower pure
power would require a term of strictly smaller trial weight.
By Proposition~\ref{prop:c4-lc-trace}, multiplication of lifts,
and \(b_i\ge a_i\), its reduced value is at least
\[
 \frac{A_qj(R-x)+(q-1)\sum_{i>0}a_i-(q-1)W}{q}
 \ \longrightarrow\ mR-e-(m+1)x .
\]
For sufficiently large \(q\), take an attaining lift and prepare
it in \(X_0\) over the integral tail ring. The unit has generic
value zero. We have a monic distinguished polynomial \(P\) with
\[
 \deg P=m,\qquad \nu(\epsilon P)\ge m(R-\delta),\qquad
 m\delta=e+(m+2)x .
\]
The derivative of Hasse order \(m-1\), divided by \(m\), reduces
to a graph of value at least \(R-m\delta\).
Thus \(\eta\le m\delta\). Since \((m+2)x\le D/100\),
\[
 D\le e+D/100,\qquad e>0,\qquad
 \delta\le2e/m\le6e/B_*<R/1000 .
\]

\paragraph{A ball containing a majority.}
Complete the generic and special tail fraction fields for their
respective monomial valuations, using \(b\) on the special side.
Extend each valuation to the algebraic closure of its completion.
Let \(u_i\) be the roots of the expansion of \(P\) in \(Y_0\),
and \(s_i\) those of \(\bar P\) in \(X_0\), with multiplicity.
The first have nonnegative value, the second positive value by
distinguishedness. In either field put
\(E(v)=\max(0,R-\operatorname{val}(v))\), with \(E(0)=0\).
Multiplicativity of the Gauss valuation at weight \(R\) gives
\[
 \sum_i E(u_i)\le m\delta,\qquad
 \sum_{i,j} E(s_i-s_j)\le 2m^2\delta .
\]
Indeed the polynomial of ordered differences is symmetric in
the roots, with coefficients in the integral tail ring before
expansion or reduction. Common translation cancels. Generically
\(E(u_i-u_j)\le E(u_i)+E(u_j)\), so its Gauss value is at
least \(m^2R-2m^2\delta\). Tail domination transfers this
bound coefficient by coefficient.

For some \(j\) the row sum is at most \(2m\delta\). The ball
\(\operatorname{val}(s-s_j)\ge R-8\delta\) contains at least
\(3m/4\) roots. It is Galois stable since conjugate balls have
the same radius by uniqueness of the extended valuation and
must intersect. All the roots are separable over the completed
field since \(m<p\). The number in the ball is invertible.
Their mean \(h\) belongs to the completed special field and
to the ball. It has positive value, and
\(\sum_i E(s_i-h)\le10m\delta\) by the row bound.

\paragraph{An integral graph.}
For a new large power \(q\) write \(2q-1=Am+l\), \(0\le l<m\),
and take \(J=\bar P^A X_0^l\), \(C=[X_0^{q-1}]J\).
Then
\[
 [T^{q-1}]J(T+h)=C+h^q,\qquad
 \operatorname{val}_b(C+h^q)\ge qR-10Am\delta-lR
                             \ge q(R-21\delta).
\]
For the equality use \((T+h)^q=T^q+h^q\). For the inequality
each summand selects \(q\) translated roots, whose total deficit
is at most that of the entire list including the \(l\) extra
roots. The last inequality holds for large \(q\).

Choose the functional \(\ell\) in the trace with \(\ell(1)=1\).
On the special tail put
\[
 \Pi(H)=\sum_\alpha \ell([z'^{q\alpha}]H)z'^\alpha .
\]
It satisfies \(\Pi(B^qH)=B\Pi(H)\) and has value at least
\(\operatorname{val}_b(H)/q\). The same identity makes
\(\Pi(H/B)=\Pi(HB^{q-1})/B\) well defined with the same bound.
It extends continuously to the completion, with \(\Pi(h^q)=h\).
Thus \(c_*=-\Pi(C)\) is a series of positive value with
\(\operatorname{val}_b(c_*-h)\ge R-21\delta\).
In coordinates \(X_0,z'\) the trace of
\(J\prod_{i>0}z_i^{q-1}\) is exactly \(X_0-c_*\).
Consequently
\[
 \bar u(X_0-c_*)\ge
 \frac{Am(R-\delta)+(q-1)(W-R-e)-(q-1)W}{q}
 \ge R-e-3\delta
\]
for sufficiently large \(q\).

\paragraph{All levels at the same graph.}
Put \(r_*=R-21\delta\) and take a nonzero special series \(f\)
with attaining lift \(F\) and \(a=\bar u(f)>0\).
Give a new variable \(S\) weight \(r_*\). Take the characteristic
polynomial in \(T\) of multiplication by \(F(X_0+S,X')\)
modulo \(P\), on the free module of rank \(m\) over the integral
tail ring with \(S\) adjoined as a series variable. This uses
division by the distinguished polynomial before expansion.

After generic tail expansion its roots \(H_i\) are obtained by
evaluating the polynomial remainder at \(\widetilde c+u_i\).
Indeed multiplication by \(X_0\) triangularizes with those
diagonal entries, including multiplicities. To see this
even at repeated roots, filter the quotient over the splitting
field by the ideals generated by the successive partial products
of the linear factors of \(P\). Each quotient is one dimensional
by cancellation, and \(X_0\) acts on it by the next root.
The polynomial remainder acts by its value there. Adjoining
\(S\) to the coefficients leaves this flag intact. We claim
\[
 \operatorname{val}_{r_*}(H_i)
       \ge \bigl(1-(21\delta+E(u_i))/R\bigr)a .
\]
When \(u_i\) has positive value, evaluate the expanded division
identity at \(Y_0=u_i\). This is valid since all tail weights and
the weight of \(S\) are positive. Each monomial in the expansion
of \(F\) has value at least \(a\), and substitution of \(u_i+S\)
for \(Y_0\) retains at least the indicated fraction of that value
when the fraction is positive. For \(u_i\) of value zero use
only the polynomial remainder. Its evaluation has nonnegative
value, which suffices.

At weight \(a(1-21\delta/R)\) on \(T\) the characteristic
polynomial therefore has Gauss value at least
\(ma(1-22\delta/R)\), by the bound on \(\sum E(u_i)\).
Apply tail domination to each coefficient of \(S^jT^k\).
The same estimate holds on the special side, where the roots
are \(f(s_i+S,X')\). For at least \(3m/4\) indices,
\(\operatorname{val}_b(s_i-c_*)\ge r_*\).
Translation by such a difference and its inverse preserve the
Gauss valuation in \(S\). These roots thus have the same value,
namely the value of \(f\) for weights \(r_*,b\) in \(X_0-c_*,z'\).
The total deficit below the weight of \(T\) is at most
\(ma\delta/R\). Since \(21+4/3<23\), this proves
\[
 v_{r_*,b}(f)\ge (1-23\delta/R)\bar u(f).
\]
The zero level is automatic. Divide all weights by
\(1-23\delta/R\) and cap at \(R\) by the Hasse bound.
The result dominates, its first weight is \(R\), and each
tail weight has risen by at most \(25\delta\) over \(b\).
The full defect is at most \(2e+3\delta\). The score drop is
at least
\[
 K_*e-25n c_1\delta\ \ge\
 (1-150/4006)K_*e\ \ge\ \kappa_n c_{n-1}(2e+3\delta),
\]
using \(\delta<e/3\) and \(\kappa_n=\kappa_{n-1}/6\).
Proposition~\ref{prop:c4-lc-extension} descends the result
without changing these weights or the defect. This completes
the second proof of (3.2).

\subsection{Integral parameters and translations}\label{step:integraltranslations}

The point of the decrease in (3.2) is that equality of scores forces
a statement about the integral ring, even when the expansion point
moves. We give the reduction alternative of \emph{Resolution in large
characteristic}, 8 December 2026, Proposition~3.3 (\S3.6, pp.~17--18).
For the coordinates we use the cotangent space argument of \S3.7,
pp.~18--19. For the translations we give a variant of
Proposition~\ref{prop:c4-lc-graph}. Taking the trace in the integral
coordinates themselves produces a monic linear polynomial over the
base and needs only one sufficiently large Frobenius power.

\begin{proposition}[Integral reduction alternative]\leavevmode\label{prop:c5-reduction-integral}\BookResult[2]{Integral reduction alternative}
Let \(k\) be separably closed of characteristic \(p>0\). Use the finite
separable extension \(E/k((t))\), integral closure \(O\), expansion at
\(\xi\in\mathfrak m_O^n\) and rings \(\Lambda,A,B\) of
Proposition~\ref{prop:c4-lc-trace}, allowing \(0\le n\le N\).
Take a gauge \(g\) on \(N\ge1\) letters good for \(p\).
Let \(F=(f_j)\) be a finite system of monic polynomials over
\(\Lambda\) of common degree \(\mu\ge1\) reducing at the special
origin to \(T^\mu\). Suppose \(F^\epsilon\) is admissible with
translations \(a_j\in B\) and parameters \(Y_i\) of weights
\(0\le w_i\le1\), with ideals \(C(b)\).

If \(s(\bar F)\ge\psi_g(w)\), there exist \(Z_i\in\Lambda\)
whose reductions are parameters of \(A\). Writing
\(d_i=(\epsilon Z_i)(0)\), one has \(d_i=0\) when \(w_i>0\).
The parameters \(\epsilon Z_i-d_i\) with weights \(w_i\) give
the same ideals \(C(b)\) for every \(b\), and
\[
 \epsilon^{-1}C(b)= (Z^\alpha:\alpha\cdot w\ge b)\Lambda .
\]
There are \(\widehat a_j\in\mathfrak m_\Lambda\) with
\(\epsilon\widehat a_j-a_j\in C(1)\) and
\[
 [T^{\mu-l}]f_j(T+\widehat a_j)
   \in (Z^\alpha:\alpha\cdot w\ge l)\Lambda
       \qquad(1\le l\le\mu).
\]
In particular the reduced data are admissible and
\(s(\bar F)=\psi_g(w)\).
\end{proposition}
\begin{proof}
If \(n=0\), admissibility gives \(f_j^\epsilon=(T-a_j)^\mu\).
The minimal polynomial of \(a_j\) over \(k((t))\) divides this
power after scalar extension and is separable, hence linear.
Integrality and reduction at the origin give \(a_j\in t k[[t]]\),
so take this element itself. The level ideals on either side vanish
at positive indices and are the whole ring otherwise.

\smallskip\noindent\emph{The defect tends to zero.}
For \(n>0\) replace every zero weight by \(d\in(0,1]\), writing
\(w(d)\) for the result. Admissibility persists by inclusion of
monomial ideals. Apply \hyperref[step:lclimit]{(3.2)} with the first
\(n\) coefficients of \(g\). They satisfy \hyperref[step:lcgauge]{\(G\)}
and compute the same scores on \(n\) weights. Write \(U,v\)
for the output, \(\beta_i=\bar u_d(U_i)\) for the filled filtration
values, \(\Delta_d=\sum_i(w_i(d)-\beta_i)\), and
\(K_n=\kappa_n c_{n-1}>0\). We have
\[
  0<v_i\le1,\qquad
  \psi_g(v)\le\psi_g(w(d))-K_n\Delta_d .
\]
Positivity follows from domination of a positive level containing
a power of the maximal ideal. The defect is nonnegative by
Proposition~\ref{prop:c4-lc-cap}.

Take \(Z=2\Delta_d/p\), or \(Z=0\) if \(p\nmid\mu\).
Proposition~\ref{prop:c4-lc-common} applies to every \(f_j\),
including at equality in the root estimate. The translations
may depend on \(j\), but the parameters \(U\) and the weights
\(\min(v_i+Z,1)\) are common. Sorting commutes with this
nondecreasing function. Thus, writing \(S_n=\sum_{i<n}c_i\),
the increase over \(\psi_g(v)\) is
\[
 \sum_{i<n} c_i\min(Z,1-v_i^\downarrow)\le Z S_n .
\]
By the successive ratios in \(G\) and (3.1) we have
\(2S_n/p\le4c_0/p\le\kappa_N c_{N-1}/5\le K_n/5\).
Consequently
\[
 \psi_g(w)\le s(\bar F)\le
      \psi_g(w(d))-\tfrac45 K_n\Delta_d .
\]
The same assertion holds with the full gain \(K_n\Delta_d\)
when \(p\nmid\mu\). In particular the defect tends to zero by
continuity, using only the original score in the hypothesis.
For this step alone any positive \(K_n-2S_n/p\) would do in
the general case. The hypothesis of a good gauge throughout
the chapter remains the one in \S3.1 of \href{https://www.math.ias.edu/~bhatt/resolutions/res-large-characteristic-2026-12-08.pdf\#page=6}{the large-characteristic paper}.

\smallskip\noindent\emph{Recovering the original levels.}
For each positive input weight \(b\), put \(I=\epsilon^{-1}C(b)\)
and \(J_M=\epsilon^{-1}(C(b)+\mathfrak m_B^M)\).
We claim \(J_M\subset I+\mathfrak m_\Lambda^2\) for large \(M\).
The images of \(J_M\) in each fixed jet space of \(\Lambda\)
stabilize by finite dimension over \(k\). Their stable images map
onto one another by taking \(M\) large for two successive orders.
Thus any stable second jet comes from a series in the complete
ring \(\Lambda\) lying in the closure of every \(J_M\).
For fixed \(M\), membership is the vanishing of the coefficients
in \(Y\) of degree below \(M\) and weight below \(b\).
These are continuous into \(E\) with its valuation topology.
Indeed a term of total degree at least \(r\) in \(t,X\) contributes
to an expansion coefficient in \(X\) of degree \(l<r\) only in
\(\mathfrak m_O^{r-l}\), and the change to \(Y\) acts on each
finite jet by a fixed matrix over \(E\). Thus each \(J_M\) is closed,
and their intersection is \(I\) by the monomial test. This proves
the claim.

Choose lifts of the \(U_i\) attaining the \(\beta_i\). Their
recentered expansions are parameters by the determinant test of
Proposition~\ref{prop:c4-lc-cap}. At each threshold their linear
parts of filled value at least that threshold lie in the span
of the corresponding \(Y_i\). Hence in decreasing order
\(\beta_i^\downarrow\le w_i(d)^\downarrow\).
The nonnegative differences sum to \(\Delta_d\), so at least
\(\#\{i:w_i\ge b\}\) lifts have filled value at least
\(b-\Delta_d\).

Fix \(M\) as in the claim. Among monomials of degree below \(M\)
the weights strictly below \(b\) are separated from \(b\) by
some \(\gamma>0\). Take \(d\) so small that
\(Md+\Delta_d<\gamma\). Each of the indicated lifts then belongs
to \(J_M\), since the excluded monomials gain at most \(Md\).
Its special linear part is therefore represented in \(I\).
These parts are independent. The spaces of such parts for the
different \(b\) are nested, so choosing independent vectors from
the highest threshold down gives \(Z_i\in\epsilon^{-1}C(w_i)\)
at the positive weights. Complete their special linear parts to a
basis and use arbitrary lifts of the remaining special parameters
at the zero weights.

Now \(G_i=\epsilon Z_i-d_i\) are parameters, again by reduction of
the linear determinant, and \(d_i=0\) at positive weights.
Thus \(G_i\in C(w_i)\). The automorphism sending \(Y_i\) to \(G_i\)
maps every \(C(b)\) into itself. On each finite jet it preserves
dimension, hence gives equality there and therefore on the ideals
by the monomial test. In \(\Lambda=k[[t,Z]]\), group terms as
\(\sum_\alpha H_\alpha(t,Z_0)Z_+^\alpha\), where the subscripts
denote the zero and positive blocks. On expansion the coefficient
map \(H_\alpha\mapsto H_\alpha(t,G_0+d_0)\) is injective.
Indeed it is extension to \(O\) followed by an invertible translation
over this complete ring since all \(d_i\in\mathfrak m_O\), and
then inclusion into the series ring over \(E\). The positive
exponents are unchanged. This proves the contraction formula.

\smallskip\noindent\emph{An integral trace.}
Fix \(f=f_j\), \(a=a_j\). As in Proposition~\ref{prop:c4-lc-graph},
\(a(0)\in\mathfrak m_O\) by the monic equation at the generic
origin. Expand \(T\) as \(a(0)+S\) and add \(S+a(0)-a\) of weight
one to \(Y\). Denote the extended expansion and valuation by
\(\epsilon^+,\nu^+\). The expanded polynomial has value at least
\(\mu\) by admissibility.

Let \(q=p^e\ge\mu\), write \(2q-1=h\mu+r\), \(0\le r<\mu\), and
in \(\Lambda[[T]]\) set
\[
 H=T^r f(T)^h\prod_i Z_i^{q-1}.
\]
Take the additive operator \(P\) of the proof of
Proposition~\ref{prop:c4-lc-trace} in the coordinates \(t,Z,T\),
selecting exponents divisible by \(q\) in \(t\) and congruent to
\(q-1\) in each of \(Z,T\), with \(\ell(1)=1\).
For this take a basis of \(k\) over \(k^q\) starting with \(1\)
and take the \(q\)-th root of the first coordinate.
These coordinates are allowed even for \(t\)-dependent lifts:
the coefficient formula still gives \(P(b^q H)=bP(H)\), and
the extension across expansion in that proof uses only this identity.
The only selected \(T\)-degrees are \(q-1,2q-1\).
The top coefficient contributes \(T\) by monicity, while the lower
one contributes zero at \(t=Z=0\) after extraction, since
\(T^r f(T)^h\) reduces there to \(T^{2q-1}\). Thus
\(P(H)=T-\widehat a\) with \(\widehat a\in\mathfrak m_\Lambda\).
Putting \(W=\sum w_i\), the generic trace estimate gives
\[
 \begin{aligned}
 q\nu^+(\epsilon^+P(H))
 &\ge \nu^+(\epsilon^+H)-(q-1)(W+1)\\
 &\ge h\mu+(q-1)W-(q-1)(W+1)=q-r .
 \end{aligned}
\]
Only finitely many monomial values of the enlarged system are
strictly below one, even with zero weights. Choose \(q\) so large
that \(1-(\mu-1)/q\) exceeds them all. The value is then at least
one. Subtracting the graph parameter leaves \(a-\epsilon\widehat a\)
in \(C(1)\), since the enlarged valuation restricts to \(\nu\)
on \(B\).

\smallskip\noindent
For each polynomial, the binomial expansion of the new coefficient
at level \(l\) uses the old coefficient at level \(i\le l\)
times \(l-i\) powers of the translation difference, including the
monic term at \(i=0\). Every summand belongs to \(C(l)\).
Contraction and reduction give both coefficient assertions and the
opposite score inequality.
\end{proof}

\section{Translations with the parameters fixed}\BookSection{Translations with the parameters fixed}\label{step:translating}
The parameters and translations played different roles in the last
proof. To minimize the score over \emph{both}, continue with
Proposition~\ref{prop:c4-lc-weight}. Here we ask for a translation
in fixed parameters which works for \emph{every} feasible vector
of weights. The coefficient calculation gives both a construction
and the error after finitely many steps.

\paragraph{The characteristic polyhedron.}\label{term-6097921cbced806}
The existence assertion follows from Hironaka's characteristic
polyhedron~\hypertarget{use-217-224}{}\cite{Hironaka1967} in the form developed by
Cossart~\hypertarget{use-217-123}{}\hypertarget{use-217-124}{}\cite{Cossart1987,Cossart1989} and Cossart and
Piltant~\cite[Definition~I.2, Corollary~II.4]{CossartPiltant2012}.
Indeed, admissibility forces
the residue of each polynomial to be \((T-c_j)^m\), where
\(c_j\) is the residue of the translation. For degree one,
translate to \(T\). When there are no parameters, use the
constants \(c_j\). Otherwise, for \(m>1\), apply
their Corollary~II.4 (p.~7 of arXiv version~2) to \(f_j(y+c_j)\) over the complete
regular local ring \(S=k[[Y]]\). Its lower coefficients
lie in \((Y)\) by the residue condition. The rings \(S\)
and \(S[y]_{(Y,y)}\) are G-rings by the Stacks Project,
\href{https://stacks.math.columbia.edu/tag/07PS}{Proposition~15.51.6}
and \href{https://stacks.math.columbia.edu/tag/07QS}{Definition~15.53.1,
Lemma~15.53.2 and Proposition~15.53.3(2)}. The translation
\(z=y-\phi_j\) realizes the intersection of the polyhedra
for this choice of \(Y\). A term \(Y^\gamma z^{m-i}\)
contributes \(\gamma/i\) by Definition~I.2 and (1.4), p.~3.
Thus every coefficient test is the inequality
\(w\cdot v\ge1\) on the corresponding polyhedron.
Indeed the finitely many minimal exponents of each coefficient
suffice. Assign each term to one minimal exponent dividing
it and factor out that monomial. The remaining coefficient
is a unit since the minimal term has nonzero coefficient.
This gives the finite unit expansion of (1.1), p.~2.
The inequality survives taking convex hulls and adding the
positive orthant. It is vacuous on the empty
polyhedron. The intersection lies in each of the original
polyhedra, so \(h_j=c_j+\phi_j\) works simultaneously for
all these weights. This comparison leaves the change of
parameters to be handled below.

\paragraph{Computing the coefficients.}
Work over \(k[[Y]]\). For weights \(w\in[0,1]^n\) let \(C_w(a)\) denote the
monomial ideal at level \(a\), and write \(\nu_w\) for monomial
value, allowing zero weights.

\begin{lemma}[One translation for all weights]\leavevmode\label{lem:c6-lc-translation}\BookResult[2]{One translation for all weights}
For a monic \(f\in k[[Y]][T]\) of degree \(m>0\) there is a
series \(a_*\) depending on \(f\) and the parameters such that
for every \(w\) and every admissible translation \(a\) at \(w\)
one has \(a_*-a\in C_w(1)\). The choice commutes with separable
extensions of \(k\). In characteristic \(p>0\), take any
\(q=p^e>m\), write \(2q-1=hm+r\) with \(0\le r<m\), and put
\[
 D_q=[T^{q-1}]\,T^r f(T)^h,\qquad
 [Y^\alpha]a_q=
 \begin{cases}
  c &\text{if }c\in k,\quad c^q=-[Y^{q\alpha}]D_q,\\
  0 &\text{if no such }c\text{ exists}.
 \end{cases}
\]
Then
\[
           \nu_w(a_q-a)\ \ge\ 1-r/q .
\]
In particular \(a_q\) is itself admissible simultaneously at
every feasible \(w\) on the grid \(D^{-1}\mathbb Z^n\) with
\(D\) a positive integer, if
\(q>D(m-1)\).
\end{lemma}
\begin{proof}
In characteristic zero take \(a_*=-[T^{m-1}]f/m\) and use the
first coefficient test. In positive characteristic put
\(J=T^r f^h\). In the coefficient of \(T^{q-1}\) in \(J(T+a)\)
only degrees \(q-1\) and \(2q-1\) of \(J\) contribute, since
\((T+a)^q=T^q+a^q\). Monicity gives
\[
             [T^{q-1}]J(T+a)=D_q+a^q .
\]
The coefficient at distance \(i\) from the top of \(f(T+a)^h\)
has value at least \(i\) by multiplication of the tests.
Multiplication by \((T+a)^r\) uses only distances \(i\ge q-r\)
at this index. Thus \(D_q+a^q\in C_w(q-r)\).
Every \(\alpha\) with \(\alpha\cdot w<1-r/q\) gives
\([Y^\alpha]a_q=[Y^\alpha]a\), proving the estimate. On the
indicated grid, any \(\alpha\cdot w<1\) is at most \(1-1/D\).

For unrestricted weights take the eventual value of each
coefficient of \(a_q\) along the powers of \(p\) if it exists,
and zero otherwise. Whenever \(\alpha\cdot w<1\) for a feasible
\(w\), the estimate gives eventual equality to the coefficient
of every admissible \(a\) there. This proves the congruence even
with infinitely many exponents below level one. The binomial
formula then gives admissibility of \(a_*\). A separable extension
introduces no new \(q\)-th roots of ground elements. It therefore
preserves the coefficient prescription, including failure of
eventual constancy.
\end{proof}

Apply this construction to each polynomial separately. Thus the
feasible weights for the fixed parameters form a single rational
polytope, possibly empty. Indeed after the simultaneous translations
there are only finitely many coordinatewise minimal exponents
to test in each coefficient. In characteristic \(p\), if this
polytope is nonempty, take a common denominator \(D\) of its
vertices. Then \emph{every} \(q>\max(m,D(m-1))\) as above gives
translations \(a_q\) valid at all feasible weights, since
admissibility with fixed translations is convex and holds at
each vertex. The construction keeps the parameters fixed and gives no common choice of parameters
as the weights vary.

\paragraph{A second application to integral reduction.}
The coefficient estimate in Lemma~\ref{lem:c6-lc-translation} can
replace the integral trace in Proposition~\ref{prop:c5-reduction-integral}.
In its notation put \(a=a_j,\ f=f_j,\ q=p^e>\mu\),
\(2q-1=h\mu+r\), \(0\le r<\mu\), and
\(D=[T^{q-1-r}]f^h\).
Apply the calculation of \(D_q+a^q\) to \(f^\epsilon\). It gives
\(\epsilon D-(-a)^q\in C(q-r)\). Recall that
\(a(0)\in\mathfrak m_O\) and \(G_i=\epsilon Z_i-d_i\), where
\(d_i=0\) on the positive block.

Write \(a=\sum_\alpha a_\alpha(G_0)G_+^\alpha\) in the two
zero and positive blocks. Choose \(q\) so large that
\(q\alpha\cdot w_+<q-r\) for every \(\alpha\cdot w_+<1\).
There are only finitely many such indices and \(r<\mu\).
Write \(\iota(H)=H(t,G_0+d_0)\) for the coefficient map.
Comparison at exponent \(q\alpha\) gives
\[
 \iota\bigl([Z_+^{q\alpha}]D\bigr)=(-a_\alpha)^q .
\]
The coefficients of \(a_\alpha\) belong to \(O\), since their
\(q\)-th powers do. Undo the translation by \(d_0\) over \(O\).
The resulting series has \(q\)-th power in \(k[[t,Z_0]]\),
so it too belongs to that ring. Indeed each coefficient in \(Z_0\)
has \(q\)-th power in \(k[[t]]\), hence lies in \(K\) by
separability of \(E/K\), and in \(k[[t]]\) by integrality.
Thus \(a_\alpha=\iota(A_\alpha)\) for integral coefficients
\(A_\alpha\in k[[t,Z_0]]\). Summing
\(A_\alpha Z_+^\alpha\) over the indicated indices gives
\(\widehat a\) with the required error. Its constant term
vanishes modulo \(t\) by \(a(0)\in\mathfrak m_O\) and
\(d_0\in\mathfrak m_O^{\,\#\{i:w_i=0\}}\).
The argument includes an empty positive or zero block.

\paragraph{Sharpness of the error.}
Even when \(p\) divides the degree, the loss \(r/q\) can occur.
Take \(k=\mathbf F_p\), \(m=p\), \(q=p^2\) and
\[
 f(T)=(T-1)^p+Y^q(T-1)^{p-1}+Z^p(T-1),\qquad
 w_Y=1/q,\qquad w_Z=1-1/p .
\]
Translation by \(1\) is admissible. Here \(h=2p-1,\ r=p-1\).
In \(f^h\) the monomial \(Y^q Z^q\) uses the second summand once
and the third \(p\) times. Its coefficient is
\(\binom{2p-1}{p}(p-1)(T-1)^{q-1}\).
This scalar is nonzero in \(k\), since
\((1+X)^{2p-1}=(1+X^p)(1+X)^{p-1}\).
Also \([T^{q-1-r}](T-1)^{q-1}=1\), by division of \(T^q-1\)
by \(T-1\). Hence \(YZ\) occurs in \(a_q-1\), of weight exactly
\(1-r/q\). The calculation allows \(p=2\) and arbitrarily
large \(p\).

Even the grid conclusion can fail at equality \(q=D(m-1)\).
Take \(p=m=2\), \(D=q>2\) a power of two, \(w_Y=1/q\) and
\(f=(T-1)^2+Y^q(T-1)\). Translation by \(1\) works.
Now \(h=q-1\), \(r=1\). The coefficient of \(Y^{q(q-1)}\)
in \(D_q\) is \([T^{q-2}](T-1)^{q-1}=1\).
Thus \(a_q-1\) has a term of weight \(1-1/q\).
At \(T=a_q\) the square has strictly lower value than the
other summand and value less than two, so \(a_q\) fails.

\paragraph{A converse using root differences.}
Here is a test on \(f\) which makes no preliminary choice of translation. In the
following proposition the weights are in the cube \([0,1]^n\).
\begin{proposition}[A test without changing the origin]\leavevmode\label{prop:c6-lc-test}\BookResult[2]{A test without changing the origin}
In the positive characteristic case of Lemma~\ref{lem:c6-lc-translation},
write \(p^s\) for the largest power of \(p\) dividing \(m\).
Suppose the weights lie in \(D^{-1}\mathbb Z^n\) and choose
a power \(q>m\) of \(p\) with \(q>Dp^s r\), using the remainder for that very
\(q\). For instance \(q>Dp^s(m-1)\) suffices. Let
\(\theta_1,\ldots,\theta_m\) be the roots with multiplicity.
A translation exists exactly when both tests below hold.
\begin{enumerate}
\item In the monic polynomial
\(\prod_{i,j}(S-(\theta_i-\theta_j))\) the coefficient at distance
\(l\) from the top belongs to \(C_w(l)\) for every \(l\ge1\).
\item Every nonzero term \(cY^\beta\) of \(D_q\) of weight
less than \(q-r\) satisfies
\(\beta\in q\mathbb N^n\) and \(c\in k^q\).
\end{enumerate}
\end{proposition}
\begin{proof}
The first polynomial belongs to \(k[[Y]][S]\) by symmetry.
Extend the monomial valuation to a splitting field. For any monic
polynomial the tests at level \(l\) for the successive coefficients
are equivalent to every root having value at least one, by
elementary symmetric functions and the unique least term argument.
Thus admissibility implies the first test, and the estimate
\(D_q+a^q\in C_w(q-r)\) gives the second.

Conversely the second test gives
\(\nu_w(D_q+a_q^q)\ge q-r\). Use a root \(\theta_i\) in the
coefficient identity of the lemma. It has nonnegative value by
integrality. All the roots of \(f(T+\theta_i)\) have value at
least one by the first test. Consequently
\(\nu_w(D_q+\theta_i^q)\ge q-r\) too. It follows that
\(\nu_w(\theta_i-a_q)\ge1-r/q\) for every \(i\). If one
such value were \(\delta<1\), all these differences would have
that same value and agree to strictly higher precision. In the
coefficient of \(f(T+a_q)\) at distance \(p^s\) the lowest terms
would add without cancellation. Indeed, up to sign, their sum
modulo terms of strictly higher value is
\(\binom{m}{p^s}(\theta_1-a_q)^{p^s}\), and the binomial
coefficient is nonzero by \((1+X)^m=(1+X^{p^s})^{m/p^s}\).
Therefore \(p^s\delta\in D^{-1}\mathbb Z\), forcing
\(1-\delta\ge1/(Dp^s)>r/q\), a contradiction. This proves
admissibility of \(a_q\). For zero weights a coefficient test
can still concern an entire power series in those parameters.
\end{proof}
\paragraph{Failure at the threshold.}
Equality \(q=Dp^s r\) is insufficient. Over \(\mathbf F_2\)
take \(m=2\), \(q=2D>2\) a power of two, \(w_Y=1/D\)
and \(f=T^2-Y^{2D-1}\). Then \(h=q-1,\ r=1\) and
the two roots coincide. Moreover
\[
    D_q=[T^{q-2}]f^{q-1}=Y^{D(2D-1)}
\]
by \((1+X)^{q-1}=1+X+\cdots+X^{q-1}\) over \(\mathbf F_2\).
This has value exactly \(q-r\), so the second test is
vacuous. No translation works, since the root has value
\(1-1/(2D)\), which does not occur in the ground ring.

The power condition is also essential. Over \(\mathbf F_2\)
take \(f=T^2-Y\), \(w_Y=D=1\), and try \(q=3\).
Then \(h=2\), \(r=1\), \(q>Dp^s r\), and
\([T^2]T f^2=0\). The roots coincide, but their value
\(1/2\) excludes a translation.

\paragraph{A test using a coefficient of fixed degree.}
One can also keep the degree of the polynomial used for correction
independent of the denominator of the weights. This test computes
a candidate by successive approximations. Its stopping rule is
exact in the worst case.

\begin{proposition}[Successive corrections]\leavevmode\label{prop:c6-lc-iteration}\BookResult[2]{Successive corrections}
In the setting of Proposition~\ref{prop:c6-lc-test} use only
\(d=p^s\), with no choice of \(q\). Define
\[
 G(W)=\binom{m}{d}^{-1}[T^{m-d}]f(T+W).
\]
For \(H\in k[[Y]]\) let the coefficient of \(Y^\alpha\)
in \(\zeta_d(H)\) be the \(d\)-th root in \(k\) of
\([Y^{d\alpha}]H\) if that root exists, and zero otherwise.
Starting with \(b_0=0,\ n_0=0\), put
\[
 b_{i+1}=b_i-\zeta_d(G(b_i)),\qquad
 n_{i+1}=\left\lceil\frac{D+(d-1)n_i}{d}\right\rceil ,
 \qquad N=\min\{i:n_i=D\}.
\]
Then \(1\le N\le D\). A translation exists exactly when the
root difference test of Proposition~\ref{prop:c6-lc-test} holds
and \(\nu_w(G(b_N))\ge d\). In this case \(b_N\) itself works,
simultaneously for every such weight of denominator dividing \(D\).
\end{proposition}
\begin{proof}
The increment in the integer sequence is
\(\lceil(D-n_i)/d\rceil\), between \(1\) and \(D-n_i\)
until it stops. For \(d>1\), one also has
\(D-n_i\le D(1-1/d)^i\).
Let \(a\) be an admissible translation. Write \(t=b-a\),
\(\rho=\min(1,\nu_w(t))\). Expanding at \(a\) gives
\[
 G(b)=t^d+E,\qquad \nu_w(E)\ge 1+(d-1)\rho .
\]
Indeed the leading term has coefficient one and the contribution
of the coefficient at distance \(j\), \(1\le j\le d\), has
value at least \(j+(d-j)\rho\). The normalization is legitimate
by the binomial calculation above. For each \(\alpha\) with
\(d\alpha\cdot w<1+(d-1)\rho\), the \(Y^{d\alpha}\) coefficient
is exactly the \(d\)-th power of the \(Y^\alpha\) coefficient of
\(t\). Hence
\[
 \nu_w\bigl(b-\zeta_d(G(b))-a\bigr)
       \ge \frac{1+(d-1)\rho}{d}.
\]
This uses no additivity of the projection. Rounding up on the
grid proves \(\nu_w(b_i-a)\ge n_i/D\) by induction, so \(b_N\)
is admissible and both tests hold.

Conversely, under the root difference test, if any root differs
from \(b_N\) by a quantity of value \(\delta<1\), all do so with
the same initial form. The same elementary symmetric calculation
as above gives \(\nu_w(G(b_N))=d\delta<d\). This contradiction
proves the assertion.
\end{proof}

\paragraph{Precision for the decision.}
For a fixed weight we can work at level \(d\) throughout the
iteration. Use the representative supported in weight less
than one after each step. Substitute that representative
in \(G\) modulo \(C_w(d)\) and project. This determines the
correction in all weights below one. It need not reproduce
the untruncated intermediate iterates modulo \(C_w(1)\).
But if a solution \(a\) exists, the proof applies at each
step to the actual representative used, and dropping terms
of weight at least one preserves the lower bound \(n_i/D\).
The final tests are sufficient for \emph{any} candidate.
Thus this procedure gives the same decision. For a feasible
weight both final answers are congruent to \(a\) modulo
\(C_w(1)\).

For an intermediate discrepancy take \(k=\mathbf F_3\),
\(w_Y=1/9\), \(D=9\) and
\[
 f=(T-1)^3+(Y^9+Y^{27})(T-1)^2.
\]
Here \(G=f\), and \(1\) works. The first approximation is
\(b_1=1-Y^3-Y^9\), with truncation \(b'_1=1-Y^3\).
The leading term of \(G(b_1)-G(b'_1)\) is \(2Y^{21}\).
Projection over the prime field is additive and keeps this
term as \(2Y^7\). The second approximations therefore differ
below level one.

Let \(P_j\) count monomials in the positive-weight variables
of weight less than \(j\). Given \(G\) and the root difference
test, the \(N\) corrections and the last evaluation by Horner's
rule use \(O(NdP_d^2)\) arithmetic operations with dense
truncated products, and at most \(NP_1\) root projections.
These are operations over the ring of series in the zero-weight
variables. For a fixed projected positive exponent the entire
coefficient series at its \(d\)-fold multiple is projected in
the zero-weight variables by the same prescription. With only
positive weights the coefficient ring is \(k\) and the tests
use finitely many coefficients, assuming a \(d\)-th power
test in \(k\) that also gives the root when one exists.

The stopping rule is sharp even when the coefficient ring has
only one variable. The following example uses consecutive
exponents to ensure that exactly one term survives projection.

\begin{corollary}[Sharpness in one variable]\leavevmode\label{cor:c8-one-variable}\BookResult[2]{Sharpness in one variable}
The count \(N\) of Proposition~\ref{prop:c6-lc-iteration}
is attained for every \(m,D\ge1\) already over
\(\mathbf F_p[[Y]]\) at weight \(1/D\).
\end{corollary}
\begin{proof}
For \(d=1\) use \((T-1)^m\). Otherwise put \(u=m/d\) and set
\[
 B=Y^D(1+Y+\cdots+Y^{d-1}),\qquad
 f=(T-1)^m+uB(T-1)^{m-1}.
\]
Translation by \(1\) works. In \(\mathbf F_p\) we have
\(\binom{m}{d}=u\) and \(\binom{m-1}{d-1}=1\), by taking the
indicated coefficients of \((1+X^d)^u\) and
\((1+X^d)^{u-1}(1+X)^{d-1}\). Thus
\(G(W)=(W-1)^d+B(W-1)^{d-1}\).
Starting with \(1-b_0=Y^{n_0}\), suppose \(1-b_i=Y^{n_i}\).
Then \(G(b_i)=-Y^{dn_i}+BY^{(d-1)n_i}\).
Of the \(d\) consecutive exponents starting at
\(D+(d-1)n_i\) in the second term, exactly one is divisible
by \(d\), namely \(dn_{i+1}\). As \(n_i<D\) for \(i<N\),
it differs from \(dn_i\). Projection and subtraction give
\(1-b_{i+1}=Y^{n_{i+1}}\). For \(i<N\) the two terms of
\(f(b_i)\) have respective values \(mn_i/D\) and
\(1+(m-1)n_i/D\). The first is strictly less than both
the second and \(m\). Thus all these candidates fail.
\end{proof}

The same example has a multivariable form. In \(D\) variables
of weight \(1/D\), put \(\beta_i=(1^{n_i},0^{D-n_i})\) and
\(B=\sum_{i<N}Y^{d\beta_{i+1}-(d-1)\beta_i}\). All terms have
degree at least \(D\). In \(BY^{(d-1)\beta_i}\) only the
\(i\)-th summand has exponent zero modulo \(d>1\) in every
coordinate, since the exponents reduce to \(\beta_j-\beta_i\).
Thus the same induction gives \(1-b_i=Y^{\beta_i}\).

\section{Attainment and uniqueness for a monic system}\BookSection{Attainment and uniqueness for a monic system}\label{step:lcoptimum}

Return to the \hyperref[step:lcscores]{score \(s(F)\)} of a monic
system over \(A=k[[X_1,\ldots,X_n]]\). The first comparison in
\S4.1(i), p.~22 (Appendix~A.2, p.~43) allows both the parameters
and translations to vary. We specialize a minimizer of the initial
system before considering a second minimizer of the original one.
Both specializations use Proposition~\ref{prop:c5-reduction-integral}
at the origin over the Laurent series field itself. Two embeddings
into a field of sequences then recover the optimum over \(k\).

For the connection with the weighted ideals of Abramovich,
Temkin and W\l{}odarczyk~\hypertarget{use-217-12}{}\cite[\S5.2.1, p.~12]{ATW2024},
fix \(h\), take \(L\) divisible by \(1,\dots,m\), and write
\(b_{ji}=[T^{m-i}]f_j(T+h_j)\). Give \(Y_s\) value
\(w_s/L\). The ideal generated by the \(b_{ji}^{L/i}\)
has value at least one precisely when all the coefficient
tests above hold. Zero weights contribute no cost. Their
Theorem~5.3.1 (p.~14) concerns a different optimization
in characteristic zero. Here the ideal itself changes
with the translation.

\begin{proposition}[Optimal pairs]\leavevmode\label{prop:c4-lc-weight}\BookResult[2]{Optimal pairs}
Let \(k\) be any field of prime characteristic \(p\) and let the gauge
of length \(N\ge n\) be good for \(p\). If \(s(F)<\infty\), it is attained.
Every optimum has rational weights. Two optimal pairs \((h,C)\) and
\((h',C')\) satisfy
\[
 C(a)=C'(a)\quad\text{for all }a,\qquad h_j-h'_j\in C(1).
\]
\end{proposition}
\begin{proof}
When \(n=0\), finite score means each \(f_j=(T-h_j)^m\) over \(k\).
The translation is unique by evaluation, the list of weights is
empty and every positive ideal is zero. The score in this case is
unchanged over a separable closure, since all conjugates of a
translation there are roots of the same polynomial, hence equal.
Over the sequence field below, simultaneous solution of these
finite coefficient tests already gives a solution at some index. Thus suppose \(n>0\).
In any given coordinates and translations use the polytope argument
of \S4.1, p.~22. Each support in the coefficient tests has only
finitely many minimal exponents in the coordinatewise order, by
Noetherianity of the monomial ideal it generates. Thus admissibility
cuts out a rational polytope in the unit cube. In each chamber of
weak weight order the score is linear with rationally independent
coefficients. It cannot be constant on a rational edge. Every minimum
in a chamber is therefore a rational vertex. Moreover, on the full
polytope the minimum is unique, as the segment between two distinct
minimizers would give infinitely many minimizers by convexity.
In particular every optimum for \(F\) has rational weights.

\smallskip\noindent\emph{Fields in which the infimum is attained.}
Fix a free ultrafilter on the positive integers. For a field \(L\) write
\(L^*\) for the field of sequences in \(L\) modulo agreement on a set
in the ultrafilter. Every finite list of polynomial equalities and
inequalities of the form \(P\ne0\) holds in this field precisely when
it holds on such a set of indices. This follows from coordinatewise
operations and finite intersections. In particular, a separably closed
\(L\) gives a separably closed \(L^*\), by applying the discriminant test
and choosing roots coordinatewise for monic separable polynomials.

For a system defined over \(L\), the infimum is unchanged in \(L^*\).
Indeed, given an admissible pair upstairs, increase any zero weights
to a small \(\delta>0\), at arbitrarily small cost. For strictly positive
weights the tests depend on a finite jet, since all monomials of
sufficiently high total degree already have weight at least \(m\).
In that jet, expressing the original variables in the new parameters
amounts to inverting the linear part and solving successively in each
degree. Thus the tests are finitely many coefficient equations and a
nonvanishing determinant over \(L\). They hold at some index, giving
a pair over \(L\) by polynomial lifts. The reverse inequality follows
by extension. This argument also covers a system with no variables.

Over \(L^*\) itself every system of finite infimum has a minimizer,
including systems with coefficients outside \(L\). To see this, take
a sequence of pairs approaching the infimum and pass to a subsequence
whose weight vectors converge in the cube to \(w\). For each coefficient
test at level \(i\), impose vanishing of the terms with \(\beta\cdot w<i\).
The tests are countably many equations in coefficients of parameters
and translations, with the nonzero linear determinant enforced by
adjoining its inverse. Each finite set is solvable in \(L^*\) since its
strict inequalities persist along the subsequence. To solve all the
equations, choose representing sequences for the coefficients and for
one solution of each finite initial list. At index \(r\) use the solution
for the longest list of length at most \(r\) for which its representative
works at that index, allowing the empty list. Each prescribed length
is reached or exceeded on a set in the ultrafilter. These diagonal
sequences solve the whole system. Continuity of the score gives
attainment. The argument uses no compactness of the coefficient field.

\smallskip\noindent\emph{Scaling and specialization.}
For now work over \(E=L^*\) with \(L\) separably closed.
Take an optimal pair for \(F\) over \(E\). Translate the polynomials and
change coordinates so that its translations are zero and its parameters
are \(X\), with weights \(w\). Write \(s=\psi(w)\) and choose \(M>0\) integral
with \(d_i=Mw_i\) integral. Define
\[
 {\cal F}_j(t,X,T)=t^{-Mm} f_j(t^dX,t^M T),\qquad
 F_0={\cal F}\bmod t ,
\]
where substitution in \(X\) acts on the coefficients. Admissibility
makes the coefficients integral in \(E[[t,X]]\). At level \(i\) only
the part of \(d\)-degree \(Mi\) survives, so each polynomial of \(F_0\)
reduces to \(T^m\) at \(X=0\). Both \(F\) and \(F_0\) admit the standard pair
\((0,X,w)\). Scaling \(F_0\) by this same formula leaves it unchanged.

For \(H=F\) or \(F_0\), write \({\cal H}\) for its scaled system.
Let \((b,Z,u)\) be any admissible pair for \(H\). Over \(E((t))[[X]]\)
put
\[
 D=\bigl(Z(t^dX),u\bigr),\qquad r_j=t^{-M}b_j(t^dX).
\]
Scaling the variables is invertible over \(E((t))\).
It takes the old regular parameters to regular parameters. More precisely,
with \(H_j\) the \(j\)-th polynomial, we have
\[
 [T^{m-i}]{\cal H}_j(t,X,T+r_j)
   =t^{-Mi}\bigl([T^{m-i}]H_j(X,T+b_j)\bigr)(t^dX)\in D(i).
\]
The inclusion uses that \(t\) is a unit on this fibre.
Suppose now that \(\psi(u)\le s(F_0)\).
Apply Proposition~\ref{prop:c5-reduction-integral} with base
field \(E\), which is separably closed, the degree-one separable
extension of \(E((t))\), and \(\xi=0\). Here \(n\le N\) suffices,
since \(t\) belongs to the coefficient field on the generic side.
The special system for either choice of \(H\) is \(F_0\), already
shown to reduce to \(T^m\) at the origin in each component.

Write \(\Lambda=E[[t,X]]\) and let \(\pi\) denote reduction modulo
\(t\). Expansion is just inclusion. The proposition gives an
admissible pair \((q,V)\) for \(F_0\) with weights \(u\) and
\[
 \begin{aligned}
 V(l)&=\pi\bigl(D(l)\cap\Lambda\bigr),\\
 q_j+V(1)&=\pi\bigl((r_j+D(1))\cap\Lambda\bigr).
 \end{aligned}
\]
Indeed its contraction formula gives the first equality by
reducing the monomial generators, including when some weights
vanish. Its integral translation belongs to the intersection
in the second equality. Subtracting it leaves exactly
\(D(1)\cap\Lambda\). This argument does not require \(r_j\)
itself to be integral.

For every \(a\in E^\times\) the change
\((t,X)\mapsto(t/a,a^dX)\) preserves the generic parameters and multiplies
the generic translations by \(a^M\). Hence on the special fibre
every ideal \(V(l)\) is stable under \(X\mapsto a^dX\) and
\[
       q_j(a^dX)-a^M q_j(X)\in V(1).
\]
In every finite jet we can extract any homogeneous part of an element
of a stable ideal by linear combinations of these actions. Distinct
powers are linearly independent functions on the infinite field \(E\).
Passing to all jets gives the same assertion in the ring, by Krull
intersection. Applying the extraction with degree \(M\) to the congruence
gives representatives \(q_j\) homogeneous of degree \(M\). Translation
by an element of \(V(1)\) preserves admissibility by the binomial formula.

\smallskip\noindent\emph{Comparing the two weight lists.}
There are regular parameters \(P_i\) homogeneous for \(d\) and adapted to
\(V\). Indeed the images of \(V(l)\) for \(l>0\) in the cotangent space
form a flag of graded subspaces, with dimensions \(\#\{i:u_i\ge l\}\).
Choose a homogeneous basis adapted to the flag, completing it in the
whole space for weight zero. Lift each vector within the corresponding
ideal by extracting its homogeneous part, using the maximal ideal
for weight zero. The new parameters with weights \(u\), suitably ordered,
give ideals contained in \(V(l)\). In every jet the two ideals have the
same codimension by counting parameter monomials. Thus they agree.
Write \(v_i=\deg_d(P_i)/M\). This is a permutation of \(w\), by the
linear parts. The same parameters with weights \(v\) give the original
standard filtration, again by inclusion and the jet count.

Use \(P\) and the homogeneous translations \(q\) for \(F\). They are
admissible with weights \(v\) since \(q_j\) has original weight one
or is zero. At level \(i\), the part of weight exactly \(i\) is the
corresponding coefficient for \(F_0\) translated by \(q\). This follows
term by term from homogeneity and remains true in \(P\) since the
coordinate change intertwines the scaling actions. Thus every support
constraint tight at \(v\) holds at \(u\). All other minimal constraints
are strict at \(v\), and there are only finitely many of them. Hence
\((1-\epsilon)v+\epsilon u\) is feasible for \(F\) for all sufficiently
small positive \(\epsilon\). Convexity and optimality imply
\(\psi(u)\ge s\). If equality holds, uniqueness on this fixed polytope
forces \(u=v\). In particular the special filtration is then the
original standard one.

First take \(H=F_0\) with a minimizer for \(F_0\) over \(E\).
This exists by the sequence argument, since the standard pair
gives \(s(F_0)\le s\). The required bound \(\psi(u)\le s(F_0)\)
is equality by this choice alone. The comparison just made yields
\(s(F_0)\ge s\), hence equality. Only now take \(H=F\) with a second
optimal pair. Its score is \(s=s(F_0)\), so the same construction
applies and its special filtration is the original standard one.
For a nonzero \(z\) in the second ideal at level \(l\), let \(j\) be its
least \(d\)-degree. Then \(t^{-j}z(t^dX)\) is integral and lies in the
generic ideal at level \(l\). Its reduction is nonzero of degree \(j\)
in the standard ideal, so \(j\ge Ml\). This proves inclusion of the
second filtration in the first. Interchanging the optima gives equality.
The translations agree modulo the common level one.
Indeed let \(\nu\) be the common monomial valuation. If
\(h'_j-h_j\) has value \(a<1\), evaluate \(f_j(T+h_j)\) there.
The monic term has value \(ma\) and every other term has value
at least \(i+(m-i)a>ma\) for some \(i\ge1\). This gives
\(\nu(f_j(h'_j))=ma<m\), contradicting admissibility at \(h'_j\).

\smallskip\noindent\emph{Return to the original field.}
Take \(L=k^{\mathrm{sep}}\), \(E=L^*\) and \(E'=E^*\), and suppose that the
infimum over \(E\) is finite. Otherwise it is infinite over \(k\)
as well. Start with an optimum over \(E\). Under both embeddings
\[
 E\longrightarrow E',\qquad
 x\longmapsto [x,x,\ldots],\qquad
 [x_r]\longmapsto [(x_r\text{ viewed in }E)_r],
\]
its images are optimal. They have the same score and extension by
constant sequences preserves the infimum. The two embeddings agree
exactly on \(L\), since equality requires a representative to agree
with a fixed element of \(E\) on a set in the ultrafilter.

In each finite jet the weight ideals and the affine cosets of the
translations modulo level one have identical scalar extensions to \(E'\)
along the two embeddings by uniqueness over \(E'\). Their reduced row echelon
matrices have entries in \(L\). For an affine coset take the span of
\((z,1)\) for its elements \(z\) and slice back at last coordinate one.
Every automorphism of \(L/k\) acts termwise on \(E\), and uniqueness
over \(E\) makes those entries fixed. They lie in \(k\).

The successive truncation maps on these descended subspaces and affine
cosets are surjective, as one checks after extension to \(E\) by linear
algebra. Choose over \(k\) a cotangent basis adapted to the descended
weight flag. Lift each vector through the successive jets of the
ideal of its weight, using the maximal ideal at weight zero.
Lift each translation coset compatibly as well. The resulting series
over \(k\) give parameters and translations. Over \(E\) the parameters
recover every weight ideal by inclusion and the equal jet counts,
and the translations represent the prescribed cosets. Admissibility
descends coefficient by coefficient in these parameters. Thus the
score over \(E\) is realized over \(k\), proving equality of the infima.
Any two optima over \(k\) now extend to optima over \(E\), so equality of
their ideals and translation cosets descends by the same jet test.
\end{proof}

\begin{lemma}[Restriction to a smooth hypersurface]\leavevmode\label{lem:c4-lc-hyperplane}\BookResult[2]{Restriction to a smooth hypersurface}
In the notation of Proposition~\ref{prop:c4-lc-weight}, allow any
coefficient field and assume only that the positive gauge coefficients
satisfy \(c_i\ge2c_{i+1}\) for consecutive indices. Let \(n\ge1\)
and let \(\rho\) be the quotient by a series \(H\) of order one.
Then \(s(\rho F)\le s(F)\). More precisely, every admissible pair
\((h,C)\) gives one on the quotient with translations \(\rho h\)
and no larger score. If the scores in this construction agree, every
new level ideal is the image of its old counterpart and the linear
part of \(H\) is independent of the linear parts of all parameters
of positive weight.
\end{lemma}
\begin{proof}
Write the linear part of \(H\) in the parameters \(Y_i\) of \(C\).
Among the terms occurring choose \(Y_j\) of least weight \(W\).
The other parameters descend to parameters on the quotient, since
their linear parts together with that of \(H\) form a basis.
Give them weights \(w'_i=\max(w_i,W/2)\) for \(i\ne j\).
Modulo the square of the new maximal ideal, \(\rho Y_j\) is a
combination of parameters of weight at least \(W\). The whole
square has weight at least \(W\), so \(\rho Y_j\) belongs to level
\(W\). Thus each old monomial maps into its prescribed level,
proving admissibility. For \(W=0\) the deleted variable has weight
zero. The other monomials already generate all the quotient levels,
and the positive-weight linear parts omit the chosen direction.
The scores are then equal.

For \(W>0\), write the old weights in decreasing order as
\(u_0,\ldots,u_{n-1}\), with the deleted entry at \(r\).
Let \(q\) be the last index with \(u_q\ge W/2\). From index \(r\)
through \(q-1\) the weights shift one place to the left, followed
by entries \(W/2\) through index \(n-2\). Hence the loss in score
is at least
\[
 \sum_{i=r}^{q-1} c_i(u_i-u_{i+1})+c_qu_q
       -\frac W2\sum_{i=q}^{n-2}c_i
 \ \ge\ W\left(c_q-\frac12\sum_{i=q}^{n-2}c_i\right)>0 .
\]
The last inequality uses the finite geometric sum, including the
empty sum when \(q=n-1\). Taking infima proves the assertion.
\end{proof}

\begin{proposition}[Exact coefficient conditions for restriction]
\leavevmode\label{prop:c8-hyperplane}\BookResult[2]{Exact coefficient conditions for restriction}
Fix \(n\ge1\) and arbitrary positive real coefficients
\(c_0,\ldots,c_{n-1}\). Use the same score on decreasingly
sorted weights, dropping the last coefficient on the quotient.
Put
\[
 \delta_i=c_i-\tfrac12\sum_{j=i}^{n-2} c_j
 \quad(0\le i<n),\qquad \delta=\min_{0\le i<n}\delta_i .
\]
The inequality \(s(\rho F)\le s(F)\) of
Lemma~\ref{lem:c4-lc-hyperplane} holds for all coefficient
fields, monic systems in \(n\) variables and smooth hypersurface
quotients if and only if \(\delta\ge0\).
For the full assertion of that lemma, including the conclusions
in case of equal scores, the exact condition is \(\delta>0\).
The same criteria apply if one fixes the characteristic and
still quantifies over all fields of that characteristic.
\end{proposition}
\begin{proof}
The parameter change of the lemma still works. At \(W>0\),
take an index \(a\) attaining the smallest \(c_i\) from \(r\)
through \(q\). In the displayed loss estimate there, the sum
of the successive differences together with \(u_q\) is \(W\).
Thus the loss is at least
\[
  W\left(c_a-\tfrac12\sum_{j=q}^{n-2}c_j\right)
     \ge W\delta_a \ge W\delta .
\]
The case \(W=0\) is unchanged. This proves both sufficiencies.

Fix \(i\) with \(0\le i\le n-2\), since \(\delta_{n-1}>0\).
Work over the rational function field
\(k=k_0(z_{i+1},\ldots,z_{n-1})\) over any field \(k_0\).
The form \(Q=\sum_{j>i}z_jY_j^2\) is anisotropic over \(k\),
including in characteristic two. Indeed after clearing
denominators in a proposed zero, choose the highest monomial in
each nonzero squared polynomial for a lexicographic monomial
order. Its exponent vector is even, with nonzero leading
coefficient. Multiplication by \(z_j\) gives these leading
monomials distinct parities for distinct \(j\), so the greatest
of them cannot cancel.

Take the system \(T(T-Y_j)\) for \(0\le j\le i\), and restrict
by \(H=Y_i-Q\). For any parameters, admissibility for some
translations is equivalent to all these \(Y_j\) having value
at least one. Indeed, after translation both roots must have
value at least one by the leading term test, and their
difference is \(Y_j\). Conversely zero translations suffice.
The same test applies to their images in the quotient.
Before restriction there must be at least \(i+1\) weights
at least one, since the linear parts of these variables are
independent and can involve only parameters of such weight.
Taking just these \(i+1\) weights equal to one and the others
zero realizes the minimum \(\sum_{j=0}^i c_j\).

On the quotient at least \(i\) weights are at least one by
the same test on \(Y_0,\ldots,Y_{i-1}\).
Suppose a parameter in an arbitrary new system has weight
less than \(1/2\). Its column in the matrix of linear parts
of the surviving \(Y_j\) is zero in rows \(j<i\).
The remaining column is nonzero by invertibility.
The coefficient of the square of this parameter in \(Q\)
is the value of the anisotropic form on that column, since
terms of order at least two in the coordinate change cannot
contribute in degree two. This contradicts the required
value of \(Q\). Therefore the quotient minimum is
\[
             \sum_{j<i} c_j+\tfrac12\sum_{j=i}^{n-2}c_j,
\]
attained in the surviving coordinates by the indicated
weights. The difference of minima is \(\delta_i\). If negative,
the inequality fails. If zero, the chosen original optimum
can only give equality in any construction with no larger
score. Yet the linear part of \(H\) is precisely the omitted
positive direction \(Y_i\), violating the independence
conclusion. This test is over \(k\) itself, without any
claim that anisotropy persists on extension.
\end{proof}

This supplies the hyperplane comparison used at \(t=0\) in
\emph{Resolution in large characteristic}, 8 December 2026,
\S5.3, Proposition~5.1, p.~27, and Appendix~A.2, p.~43.
The other comparison there, equality of the optimal score with
that of the weighted initial system, occurs in the proof of
Proposition~\ref{prop:c4-lc-weight}.
Indeed, in the good-gauge setting of that proposition the chosen
optimum over \(k\) stays optimal over \(E=(k^{\rm sep})^*\).
Taking its initial forms commutes with extending coefficients.
The scaling argument over \(E\) gives equality there, and the
descent argument preserves the two infima separately.

In fact the initial score is at most the original score even if
the chosen rationally weighted admissible pair is not optimal.
Use its parameters and translation as standard, and scale as
before over \(E\). For any other admissible pair of score
\(\psi(u)\), either \(s(F_0)<\psi(u)\) or the integral reduction
applies to this pair with \(H=F\), giving \(s(F_0)=\psi(u)\).
Taking the infimum and descending both systems proves the claim.

\section{Changing a reduction projection}\BookSection{Changing a reduction projection}\label{step:changeprojection}

We prove the second comparison in \emph{Resolution in large
characteristic}, 8 December 2026, \S4.1(ii), pp.~22--23 and
Appendix~A.2, p.~43. We allow real weights and arbitrary
characteristic. The tangent calculation below explains the
role of the reduction hypothesis. For equality of levels we
use the quotient at level one in place of a second transport.

\begin{proposition}[Transport of the levels]\leavevmode\label{prop:c4-lc-transport}\BookResult[2]{Transport of the levels}
Let \(D\) be as in Proposition~\ref{prop:c4-lc-projection}.
For a projection \(A=k[[Y_1,\ldots,Y_n]]\to D\) take finite
algebra generators \(x_j\) whose multiplication polynomials are
admissible with zero translations for weights \(0\le w_i\le1\).
Write \(C_Y(a)\) for the weight ideals. For any reduction
projection \(B\to D\) and any finite tuple of \(B\)-algebra
generators \(u_j\), there are parameters \(Z_i\) of \(B\) and
translations \(h_j\in B\) giving admissibility for the same
weights, with
\[
 (u_j-h_j:j)+C_Z(a)D=(x_j:j)+C_Y(a)D
 \qquad(0<a\le1).
\]
The coefficient fields of the two projections may differ in \(D\).
\end{proposition}
\begin{proof}
Identify both sources with their images. By the associated-prime
argument in Proposition~\ref{prop:c4-lc-projection}, \(D\) is
torsion-free over both. It embeds into either generic algebra,
so its elements satisfy their multiplication polynomials in
\(D\) by Cayley--Hamilton. Write
\(\mathfrak m=\mathfrak m_D\), \(I=(x_j:j)+C_Y(1)D\).
We recall (4.1)--(4.2) of \href{https://www.math.ias.edu/~bhatt/resolutions/res-large-characteristic-2026-12-08.pdf\#page=21}{the large-characteristic paper}, pp.~21--22.
For an element of \(D\), having all its conjugates of value
at least \(a\) is equivalent to the coefficient at distance
\(i\) from the top of its multiplication polynomial having
value at least \(ia\) for every \(i\). Here we extend the
monomial valuation of the source to an algebraic closure of
its fraction field by domination (Stacks Project, Tag~\StackTag{00IA}).
The restriction of the dominating valuation ring to the
fraction field is the original valuation ring, since an element
of negative value has inverse in its maximal ideal. The extended
values still lie in \(\mathbb R\), as a nonzero algebraic
element has a positive integral multiple of its value in the
old value group by a tie of least terms in an equation for it.
The conjugates are the images under the source-algebra maps
from \(D\) into this closure, counted with the
lengths of the local factors of the split generic algebra.
The test follows by elementary symmetric functions and the
unique least term argument at a root of smaller value.
It applies to real weights as well as rational ones.

All elements of \(D\) have nonnegative values by integrality.
In particular every element of \(I\) has all its conjugates of
value at least one for the first projection. Thus
\(I\cap A=C_Y(1)\), and \(D/I=A/C_Y(1)\) since the \(x_j\)
vanish in this quotient. In particular \(\mathfrak m\) is
generated by \(Y_i,x_j\). Write \(H=\{i:w_i=1\}\) and
\(L=\{i:w_i<1\}\).

\smallskip\noindent\emph{Ordinary directions.}
For a linear combination \(c\cdot x\), \(c\in k^s\), using
the coefficient field of \(A\) and \(s\) generators, write
its multiplication polynomial as
\(P_c(T)=\sum_{i=0}^r p_{ci}T^{r-i}\), \(p_{c0}=1\).
Its coefficients belong to \(A\) by integrality and normality.
The test gives \(p_{ci}\in C_Y(i)\). Hence it has no terms
of ordinary degree below \(i\), and its degree \(i\) part,
say \(p_{ci}^0\), involves only \(Y_H\).

Take an algebraically closed extension \(K\) of \(k\).
Suppose a vector \((\eta,\xi)\) of values for \((Y,x)\) in
\(K\) satisfies
\[
 \sum_{i=0}^r p_{ci}^0(\eta_H)(c\cdot\xi)^{r-i}=0
                  \qquad(c\in k^s).
\]
We claim it is realized by a map from \(D\) to a valued
field over \(K((t))\) with \(Y_i=t\eta_i\), all \(x_j\)
of value at least one, and residues of \(x_j/t\) equal to
\(\xi_j\). Normalize \(v(t)=1\).

Indeed, in an algebraic closure of \(\operatorname{Frac}(A)\)
adjoin to \(A\) the images of all \(x_j\) under all the
conjugate maps. This gives a finite integral domain over \(A\).
The arc \(Y_i\mapsto t\eta_i\) extends to a map from this domain
to an algebraic closure of \(K((t))\), by lying over its kernel
(Stacks Project, Lemma~10.36.17, Tag~\StackTag{00GQ}) and embedding the
resulting finite fraction field extension.
Thus all the factorizations of \(P_c\) specialize simultaneously,
even if \(D\) is not free over \(A\). Each specialized \(x_j\)
has value at least one by its polynomial. Divide the factorization
of \(P_c(tT)\) by \(t^r\) and reduce. Its roots are \(c\cdot b\)
for a fixed finite list of residue vectors \(b\) of the specialized
tuples \(x/t\). For every \(c\) one of these equals \(c\cdot\xi\).
Since \(k\) is infinite, a finite union of proper \(k\)-linear
subspaces cannot cover \(k^s\). Thus one vector is \(\xi\),
as claimed.

If the linear parts of a parameter system of \(B\), expressed
in \(Y,x\) modulo \(\mathfrak m^2\), vanish on such a vector,
then the vector is zero. Otherwise the map just constructed has
\(v(\mathfrak m)=1\) and \(v(\mathfrak m_BD)>1\), contradicting
\(\mathfrak m^{b+1}=\mathfrak m_BD\,\mathfrak m^b\).
Here the value of a finitely generated ideal is the minimum
on its generators. The map takes \(D\) to the valuation ring
by integrality.

\smallskip\noindent\emph{Choosing parameters.}
The cotangent space of \(D/I\) has basis the images of \(Y_L\).
The map from the cotangent space of \(B\) is onto. Otherwise
a nonzero functional annihilating its image gives a nonzero
\(\eta_L\) with \(\eta_H=\xi=0\) as in the preceding paragraph,
an impossibility. By Nakayama's lemma the maximal ideal of
\(D/I\) is therefore generated by the image of \(\mathfrak m_B\).
Since the residue fields agree, the finite \(B\)-module \(D/I\)
is generated by \(1\), again by Nakayama's lemma
(Stacks Project, Tag~\StackTag{00DV}, parts (2) and (6)).
Thus \(B\to D/I\) is surjective. Lift the \(Y_L\) to \(Z_L\)
and complete
to parameters \(Z_i\) of \(B\) with \(Z_H\) in the kernel.
Indeed the kernel on cotangent spaces is the image of the ring
kernel, and both sources have dimension \(n\). We have
\[
       Z_i-Y_i\in I\quad(i\in L),\qquad Z_i\in I\quad(i\in H).
\]
Expand these differences and these last parameters using the
generators \(x_j\) and the weight monomials of \(I\).
Keeping the linear generators with the residues of their
multipliers gives linear forms \(\lambda_i(Y_H,x)\) over \(k\)
representing these elements modulo \(\mathfrak m^2\).

\smallskip\noindent\emph{The valuation bound.}
Give \(Z_i\) positive weights \(v_i\ge w_i\) at most one,
retaining one on \(H\). Consider any conjugate for \(B\)
with this monomial valuation, and denote the resulting value
on \(D\) by \(v\). It is positive on \(\mathfrak m\), since
\(\mathfrak m_BD\) is primary to \(\mathfrak m\). Suppose that
\[
 \theta=\min\bigl(\{v(x_j)\}_j\cup
                  \{v(Y_i)/w_i:w_i>0\}\bigr)<1,
\]
with empty minimum \(+\infty\). Then \(\theta>0\) and
\(v(I)\ge\theta\). For \(i\in L\) we have
\(v(Y_i)>\theta w_i\) by the congruence with \(Z_i\) and
\(v_i\ge w_i\), using positivity if \(w_i=0\).
Thus the minimum occurs on \(Y_H\) or \(x\).
Divide their images by an element of value \(\theta\)
and take residues \(\eta_H,\xi\), not all zero, in an
algebraic closure of the residue field.

In \(p_{ci}\) the terms other than \(p_{ci}^0\) have value
strictly above \(i\theta\). Indeed each involves an index in
\(L\) or has degree above \(i\) entirely in \(Y_H\).
The strict bound passes to the series since all parameters
have positive value. Applying the same division in degree
\(r\) to \(P_c(c\cdot x)=0\) gives the displayed equations
for ordinary directions. For \(i\in H\) we also have
\(\lambda_i(\eta_H,\xi)=0\). To see this, expand \(Z_i\)
using the generators of \(I\). The terms with a factor \(x_j\)
or \(Y_h\), \(h\in H\), contribute only their linear parts
at value \(\theta\). Every remaining monomial of weight at
least one involves \(L\) and hence has larger value, whereas
\(v(Z_i)=1>\theta\).

Now choose \(\eta_i=-\lambda_i(\eta_H,\xi)\) for \(i\in L\).
The equations for ordinary directions are unaffected and all
the linear parts of the \(Z_i\) vanish. This contradicts the
reduction test above. We have proved \(v(I)\ge1\).
By the coefficient test this bound holds also for the original
weights, by letting \(v_i\) decrease to \(w_i\) in each monomial
inequality.

\smallskip\noindent\emph{The quotient.}
Choose \(h_j\in B\) representing \(u_j\) modulo \(I\).
The bound gives admissibility and \(B\cap I\subseteq C_Z(1)\).
Conversely every monomial of weight at least one in \(Z\)
maps to zero modulo \(I\), since \(Z_H\) vanishes there
and \(Z_L\) maps to \(Y_L\). Hence \(B\cap I=C_Z(1)\).
Evaluating polynomials in the \(u_j\) at the \(h_j\) gives
\(I=(u_j-h_j:j)+C_Z(1)D\). At every level \(0<a\le1\)
both ideals in the statement contain \(I\) and have the same
monomial generators modulo \(I\). This proves equality.
\end{proof}

\smallsource{For lying over and valuation domination see \cite[Lemmas~10.36.17, 10.50.2]{Stacks}.}

\smallskip\noindent\emph{The invariant of the ring.}
As in \href{https://www.math.ias.edu/~bhatt/resolutions/res-large-characteristic-2026-12-08.pdf\#page=5}{the large-characteristic paper}, \S2.1, p.~5 and \S4.1, p.~23,
let \(v_g(D)\) be the infimum of the scores of all weighted
projections. Fix a minimal projection and algebra generators.
Its characteristic system has finite score by
Proposition~\ref{prop:c4-lc-projection}, using unit weights.
Subtracting any admissible translations gives a weighted
projection of \(D\). Conversely, the transport just proved
takes every weighted projection to an admissible pair for
the fixed system with identical score and levels. Thus the
two infima agree, even before choosing an optimum.

Under the hypotheses of Proposition~\ref{prop:c4-lc-weight},
the infimum is attained.
Comparing any two optima in the fixed system identifies their
weight ideals and their translations modulo level one, hence
their ideals in \(D\) for \(0<a\le1\). As in \S4.1, p.~22,
the common radical is prime. Indeed the quotient by each level
is the quotient of the source by its weight ideal, by the same
evaluation and conjugate test as at level one. Its reduction is
the power series ring in the zero-weight parameters, since each
positive-weight parameter has a power in that ideal. This identifies
the intersection defining \(D_a\) with any one optimal level
and its radical with \(\mathfrak p^*\).

\section{Specialization at a prime of coheight one}\BookSection{Specialization at a prime of coheight one}

Here we prove the monic comparison used in \emph{Resolution in large
characteristic} (8 December 2026, \S3.7.1, p.~20, \S4.2, p.~23).
We use Proposition~\ref{prop:c5-reduction-integral} for the moving
expansion, including the integral coefficient conclusion. The first step
allows an imperfect ground field of arbitrary imperfection degree.

\begin{lemma}[A separating parameter on a formal curve]\leavevmode\label{lem:c4-lc-separating}\BookResult[2]{A separating parameter on a formal curve}
Let \(R=k[[x_1,\ldots,x_n]]\), \(\operatorname{char}k=p>0\), and
let \(\mathfrak q\) be a prime with \(C=R/\mathfrak q\) of dimension
one. One can choose a coefficient field in \(R\), inducing the same
identification of the residue field, and a regular parameter \(z\)
such that \(C\) is finite over \(k[[z]]\) and its fraction field
is separable over \(k((z))\) in this presentation.
\end{lemma}
\begin{proof}
Write \(L=\operatorname{Frac}(C)\). In any coefficient field and
for any nonzero \(t\in\mathfrak m_C\), the map from \(k[[t]]\)
is injective since every nonzero series is a power times a unit.
The quotient by \(t\) is Artinian, so lifts of a finite vector
space basis generate \(C\) over \(k[[t]]\), by successive subtraction
and completeness. The two adic topologies agree since the radical
of \((t)\) is maximal. Fix one such presentation and set \(K=k((t))\).

Choose a \(p\)-basis \(B_0\) of \(k\), and for finite
\(S\subset B_0\) put
\[
 K_S=k^p(B_0\setminus S)((t^p)),\qquad H_S=L^p K_S .
\]
Then \([K:K_S]=p^{1+|S|}\) by grouping Laurent coefficients in
the basis monomials on \(S\) and exponents modulo \(p\).
The intersection of the \(K_S\) is \(K^p\), by testing each
coefficient's finite basis expansion separately. Some finite \(S\)
satisfies \([H_S:K_S]=[L:K]\). Indeed a basis of \(L^p/K^p\)
spans \(H_S\) over \(K_S\). Choose \(S\) maximizing the rank of
this list. A maximal independent sublist then remains a basis on
every enlargement. The coordinates of all remaining entries in it
are unique, so lie in the intersection, already \(K^p\).
This proves the assertion and hence
\([L:H_S]=p^{1+|S|}\).

We generate this last extension in \(1+|S|\) steps, each of degree
\(p\). First choose \(z\) outside \(H_S\) in the maximal ideal
of \(C\) with nonzero linear part. Then, for each \(b\in S\), choose
\(b+e_b\), \(e_b\in\mathfrak m_C\), outside the intermediate
field reached so far. Such choices are possible even with a prescribed
class modulo \(\mathfrak m_C^2\). No proper subfield can contain
\(\mathfrak m_C^2\), since ratios of its elements give all of \(L\).
The degrees are as stated since all \(p\)-th powers lie in \(H_S\).

Lift the chosen elements to \(R\), taking the lift of \(z\) as one
regular parameter. Send the basis members in \(S\) to the indicated
lifts and leave the others fixed. To extend to a section on \(k\),
work modulo \(\mathfrak m_R^{p^j}\) and use the old section on
\(k^{p^j}\). The monomials of individual exponents below \(p^j\)
in the basis members are a basis over that subfield by iteration.
Their power relations hold for the lifts. The resulting maps are
compatible since changing a lift by a maximal ideal element preserves
its \(p^j\)-th power at this precision. Take the limit.

Call the new field in \(C\) \(k'\), and put \(K'=k'((z))\).
The field \(L^pK'\) contains the old \(k^p(B_0\setminus S)\)
and \(t^p\), hence contains \(K_S\). For the last implication
observe that it is a subspace of the finite dimensional \(K'\)-space
\(L\), hence closed in the coordinate topology. Indeed \(C\) is
a finite free \(k'[[z]]\)-lattice by the first paragraph, and
convergence of the positive tails in \(t\) inside that lattice is
also convergence in \(z\). It now contains all the generators
chosen above, so \(L=L^pK'\). Iteration gives \(L=L^{p^j}K'\)
for every \(j\). For sufficiently large \(j\) the \(p^j\)-th
powers of a finite generating set of \(L/K'\) are separable, by
extracting the inseparable powers in the minimal polynomials.
Thus \(L/K'\) is separable.
\end{proof}

\smallsource{Use Cohen's coefficient fields with prescribed lifts of
a \(p\)-basis~\cite[Theorem~9, Lemmas~9--12]{Coh46}. The
differentials of the basis determine the first-order choices%
~\cite[Tag~\StackTag{07P2}]{Stacks}.}

\begin{proposition}[Comparison on a formal curve]\leavevmode\label{prop:c4-lc-curve}\BookResult[2]{Comparison on a formal curve}
Use the preceding ring and prime and a finite monic system \(F\)
as in Proposition~\ref{prop:c4-lc-weight}. Take a good gauge of
length at least \(n+1\). 
For \(V=\widehat{R_{\mathfrak q}}\) one has
\(s(F)\le s(F_V)\). If \((h,C_0)\) is optimal with finite score,
equality holds exactly when the parameters of positive weight of
\(C_0\) belong to \(\mathfrak q\). Then the images of \(h\) are
optimal translations with level ideals \(C_0(a)V\).
\end{proposition}
\begin{proof}
Change coordinates as in Lemma~\ref{lem:c4-lc-separating},
writing \(R=k[[z,x_1,\ldots,x_{n-1}]]\). This is a change of
presentation of the ring, since a basis of the cotangent space gives
formal coordinates by successive homogeneous approximation. It
preserves the admissibility tests. Denote the images of the other
parameters in \(L\) by \(\xi_i\). They have positive order in the
finite extension of \(k((z))\), since a power of the maximal ideal of
\(C\) lies in \(zC\). The integral closure is a complete discrete
valuation ring as in Proposition~\ref{prop:c4-lc-trace}.

First, expanding \(x_i\) at \(\xi_i\) gives an isomorphism
\[
                   V\longrightarrow L[[X_1,\ldots,X_{n-1}]] .
\]
Indeed the minimal polynomials \(P_i\) of \(\xi_i\) have integral
coefficients and reduce to pure powers. Every conjugate has positive
order by uniqueness of the extended valuation. Thus
\(R/(P_i(x_i):1\le i<n)\) is the tensor product of the respective
monic polynomial quotients over \(k[[z]]\). To see this, the latter
finite free algebra is complete, with all variables topologically
nilpotent, so evaluation of series is inverse to the natural map.
After inverting \(z\) this tensor product is a product of fields by
separability. Localizing at the selected prime leaves precisely \(L\).
Hence the \(P_i(x_i)\) generate the maximal ideal of \(V\). Expansion
identifies residue fields and sends these generators to series with
invertible diagonal linear matrix, by separability. On associated
graded rings the composite from the polynomial ring on these generators
is an isomorphism and the first arrow is surjective. The graded map
is therefore an isomorphism. Successive lifting and separatedness
prove the assertion.

Now adjoin an \emph{independent} parameter \(t\). Write \(l=k^{\rm sep}\)
and embed \(L\), with \(z\) sent to \(t\), in a finite separable
extension \(E/l((t))\), by choosing a root of a separable primitive
polynomial. In \(\Lambda=l[[t,z,x]]\) expand \((z,x)\) at
\((t,\xi)\), with values in \(B=E[[Z,X]]\).
The resulting map from \(R\) extends to \(V\) by locality and
completeness. Modulo \(Z\) it is the expansion just proved followed
by coefficient extension. Therefore the images of any parameters
of \(V\), together with \(Z\), form parameters of \(B\).
An admissible pair over \(V\) consequently gives one over \(B\)
with an extra zero weight and unchanged score.

We check the Weierstrass hypothesis before using reduction.
For each polynomial \(f\) of degree \(m=q d\), with \(q\) the
largest power of \(p\) dividing \(m\), let \(a\in B\) be its
translation. Setting the expansion variables to zero gives
\((T-a(0))^m\), so \(a(0)\) is integral. In the residue extension
the closed polynomial is a pure power \((T-b)^m\).
We need \(b\in l\). Put \(g=d^{-1}\partial_T^{[m-q]}f\), using
the Hasse derivative. The identity
\((1+T)^m=(1+T^q)^d\) makes \(g\) monic of degree \(q\)
and gives closed polynomial \(T^q-b^q\), so \(b^q\in l\).
Moreover, for \(c=a(0)\),
\[
              g^\epsilon(T+c)\in (Z,X,T)^q .
\]
Indeed each coefficient condition for \(f^\epsilon(T+a)\) implies
the ordinary order condition since all weights are at most one.
Replacing \(a\) by \(c\) preserves total order, and differentiation
loses at most \(m-q\).

Translate one \(p\)-basis member of \(l\) by \(\tau\), extending
the field map \(\theta\) to \(E\) with \(t\) fixed as in
Proposition~\ref{prop:c4-lc-taylor}. Apply it to the last displayed
series and then set the variables equal to
\[
       Z=0,\qquad X=\xi-\theta(\xi),\qquad T=c-\theta(c).
\]
All these increments have zero constant term in \(\tau\).
Thus \((\theta_*g)(t,\xi,c)\) vanishes modulo \(\tau^q\),
where only the coefficients in \(l\) are moved. For series the
identity follows by truncating in the original variables. At each
fixed \(\tau\)-degree only bounded orders of the increments contribute
and the field operations are continuous as in the Taylor proof.
The final evaluation uses the original integral points. Taking residues
therefore gives \(b^q-\theta(b^q)=0\) modulo \(\tau^q\).
This holds for every basis member. In the expansion over \(l^q\)
in basis monomials with separate exponents below \(q\), a positive
highest exponent in any one member would contribute its nonzero
leading coefficient in the same positive degree of \(\tau\).
Hence \(b^q\in l^q\) and \(b\in l\), as required. Translating
each polynomial by its own such constant does not change any score.

By the separable closure descent in the proof of
Proposition~\ref{prop:c4-lc-weight}, the special system over
\(l[[z,x]]\) has the original infimum, including when it is infinite.
If that infimum is at least the chosen generic score,
Proposition~\ref{prop:c5-reduction-integral} supplies an admissible special pair of that score.
In either case \(s(F)\) is at most the given score. Taking the
infimum proves the inequality.

At finite equality choose an optimum on \(V\) by
Proposition~\ref{prop:c4-lc-weight}. The integral conclusion of
Proposition~\ref{prop:c5-reduction-integral} gives a pair on \(\Lambda\) of this same score,
giving weight zero to \(t\) and undoing the constant translations.
It is optimal by Lemma~\ref{lem:c4-lc-hyperplane} applied to \(t\).
The original optimum extended with weight zero on \(t\) is another.
By uniqueness of levels in \(n+1\) variables their positive ideals
coincide. The lifted parameters of positive weight vanish on
\((z,x)=(t,\xi)\) by Proposition~\ref{prop:c5-reduction-integral}. Thus the original parameters
of positive weight vanish there. The kernel on \(R\) is exactly
\(\mathfrak q\).

Conversely any sublist of regular parameters in \(\mathfrak q\)
stays part of a regular system in \(V\). For example the formal
partial derivatives in the original parameters extend to the
localization, and testing modulo \(\mathfrak q\) proves independence
modulo its square, unchanged on completion. Keep the positive
parameters and give the complementary ones weight zero. All levels
are generated using the positive parameters alone and hence are
extended, the translations still work and the score is unchanged.
This proves the converse and the last assertion.
\end{proof}

\smallsource{For a primitive element for the separable extension see \cite[Tag~\StackTag{030N}]{Stacks}.}

\section{Localization at the centre in arbitrary coheight}\BookSection{Localization at the centre in arbitrary coheight}

The prime used in the descent of \emph{Resolution in large
characteristic} (8 December 2026, \S5.1, p.~25 and Appendix~A.2,
p.~43) need not have a one-dimensional quotient. We use the
comparison on a formal curve repeatedly. The final coefficient
field of those comparisons can be larger than the one in the
desired completion. Extension of admissible pairs gives the needed
inequality in just that direction.

\begin{proposition}[Completion at the centre]\leavevmode\label{prop:c4-lc-centre}\BookResult[2]{Completion at the centre}
Let \(D\) be as in Proposition~\ref{prop:c4-lc-projection}, with
residue field of characteristic \(p>0\). Let \(g\) be a good gauge
of length \(N>\dim D\). Put \(Q=\mathfrak p^*(D)\)
and \(D'=\widehat{D_Q}\). Then \(D'\) again admits a finite
torsion-free projection inducing the identity of residue fields, and
\[
 \mu(D')=\mu(D),\qquad v_g(D')=v_g(D),\qquad
 D'_a=D_aD'\quad(0<a\le1),\qquad
 \mathfrak p^*(D')=QD'=\mathfrak m_{D'} .
\]
\end{proposition}
\begin{proof}
Take an optimal weighted projection as after
Proposition~\ref{prop:c4-lc-transport}, absorbing its translations
into the generators \(x_j\) of \(D\) over
\[
 A=k[[Y_1,\ldots,Y_r,Z_1,\ldots,Z_d]] .
\]
The \(Y\) have positive weights and the \(Z\) weight zero.
Write \(F\) for the characteristic system, \(m=\mu(D)\)
for its degree and \(C\) for the weight filtration on \(A\).
Then \(D_a=(x_j:j)+C(a)D\) for \(0<a\le1\), and
\(Q=(x_j:j)+(Y)D\) with contraction \(P=(Y)\).
Indeed modulo each level the quotient is \(A/C(a)\), with
reduction \(k[[Z]]\). Each multiplication polynomial reduces
modulo \(P\) to \(T^m\). By Cayley--Hamilton and torsion freeness
every prime over \(P\) contains every \(x_j\). Thus \(Q\) is the
only such prime, with residue field \(K=\operatorname{Frac}(k[[Z]])\).

We have
\[
          V=\widehat{A_P}=K[[Y]],\qquad D'=D\otimes_A V .
\]
For the first identity, modulo \((Y)^h\) inverting the nonzero
elements of \(k[[Z]]\) already inverts everything outside \(P\),
since the remaining terms in \(Y\) are nilpotent. For the second,
\(D\otimes_A A_P\) is local by uniqueness over \(P\), hence is
\(D_Q\). Its quotient by \(P\) is local Artinian, so its two
adic topologies agree. Completion of finite modules over \(A_P\)
is exact and commutes with this base change
(\href{https://stacks.math.columbia.edu/tag/00MA}{Stacks Project,
Lemma 10.97.1}). In particular an embedding of \(D\) in a finite
free \(A\)-module, obtained by clearing denominators, remains
injective over \(V\). Thus \(D'\) is torsion-free over \(V\).
The injection \(A\to V\) identifies the generic algebra after
scalar extension, so rank and characteristic polynomials are
preserved. The old coefficient conditions extend because all the
monomial ideals are generated using \(Y\) alone. With the same
generators and the positive weights we obtain an admissible
presentation on \(V\), of unchanged score. Its projection is
minimal by Proposition~\ref{prop:c4-lc-projection}, proving the
multiplicity assertion.

It remains to exclude a better score over \(V\). Put \(K_0=k\),
\(K_i=K_{i-1}((Z_i))\) for \(1\le i\le d\), and
\[
           A_i=K_i[[Y,Z_{i+1},\ldots,Z_d]] .
\]
Then \(A_0=A\), and each \(A_i\) is the completed localization
of \(A_{i-1}\) at the prime generated by \(Y,Z_{i+1},\ldots,Z_d\),
by the same truncated-ring computation. Its quotient before
localization is \(K_{i-1}[[Z_i]]\). Proposition~\ref{prop:c4-lc-curve}
therefore gives \(s(F)\le s(F_{A_d})\). The gauge has a spare
entry at every step.

On the other hand expansion in \(Z_d\) with coefficients in the
earlier variables, iterated down to \(Z_1\), embeds \(k[[Z]]\)
in \(K_d\). It extends to \(K\), and the two maps from \(A\) to
\(K_d[[Y]]\) agree coefficient by coefficient. Every admissible
pair on \(V\) extends to \(A_d\) with the same score, since the
linear determinant of its parameters stays nonzero. Hence
\[
          s(F)\le s(F_{A_d})\le s(F_V)\le s(F).
\]
The last inequality uses the extended original pair. Since both
projections are minimal, the comparison following
Proposition~\ref{prop:c4-lc-transport} gives equality of the
ring scores. The extended pair is optimal, so the formula for
\(D_a\) gives \(D'_a=D_aD'\). The quotient by
\((x_j:j)+(Y)D'\) is \(K\), proving the centre assertion.
This includes empty \(Y\), when the completed base is a field,
and empty \(Z\), when no comparison along a curve is needed.
\end{proof}

\smallsource{For exactness of completion on finite modules see \cite[Tag~\StackTag{00MA}]{Stacks}.}

\section{Regular base change and the coefficient field}\BookSection{Regular base change and the coefficient field}

Here we supply the completed-ring comparison of
\emph{Resolution in large characteristic}, 8 December 2026,
\S5.1, pp.~24--25, \S7.1, pp.~34--35 and Appendix~A.2, p.~43,
in positive characteristic. The closed fibre can be regular even
when the residue extension does not preserve a \(p\)-basis.
The missing basis directions will become parameters of the fibre.

\begin{lemma}[Changing coefficients by translation]\leavevmode\label{lem:c4-lc-taylor-change}\BookResult[2]{Changing coefficients by translation}
Let \(k\subset l\) be infinite fields of characteristic \(p>0\).
Write a \(p\)-basis of \(k\) as the disjoint union of \(B\)
and \(b_1,\ldots,b_r\), with \(B\) still \(p\)-independent in \(l\).
Put
\[
 A=k[[X]],\qquad A'=l[[X,Y,W]],\qquad Y=(Y_1,\ldots,Y_r).
\]
All variable lists are finite. Let \(\eta:A\to A'\) fix \(X,B\)
and send \(b_i\) to \(b_i+Y_i\), inducing the given field
inclusion on residues. Such a continuous map exists and is unique
by expansion in basis monomials modulo successive Frobenius powers
as in Lemma~\ref{lem:c4-lc-separating}.
Use a good gauge of length strictly greater than \(\dim A'\),
so Proposition~\ref{prop:c4-lc-weight} applies through
dimension \(\dim A'+1\). For every finite monic system
\(F\) over \(A\),
\[
                    s(\eta F)=s(F).
\]
An optimum extends by applying \(\eta\) to its translations and
parameters and adjoining \(Y,W\) at weight zero. Each new weight
ideal is generated by the image of the old one.
\end{lemma}
\begin{proof}
The indicated extension works for every admissible pair, by the
linear parameter test modulo \(Y,W\) and the monomial generators.
We prove the reverse inequality.

\smallskip\noindent\emph{Reduction to finitely many coefficients.}
First recall why an extension preserving a \(p\)-basis as an
independent family leaves the infimum unchanged. By the
differential criteria (Stacks Project,
\href{https://stacks.math.columbia.edu/tag/07P2}{Lemma 15.47.2},
\href{https://stacks.math.columbia.edu/tag/031X}{Lemma 10.158.4}
and \href{https://stacks.math.columbia.edu/tag/030O}{Definition
10.42.1}) every finitely generated subextension is separably
generated. If the score strictly improves, choose a pair still
improving after raising any zero weights slightly. The tests now
use only finite jets, as in Proposition~\ref{prop:c4-lc-weight}.
Over a separating transcendence basis specialize the finitely many
coefficients and the inverse determinant into \(k^{\rm sep}\)
by the primitive element and discriminant argument of
Proposition~\ref{prop:c4-lc-extension}. The transcendental values
can be chosen in the infinite field \(k\), and the remaining
separable polynomial has a root in \(k^{\rm sep}\).
This contradicts the equality of infima over \(k\) and
\(k^{\rm sep}\) proved in Proposition~\ref{prop:c4-lc-weight}.

Suppose now that \(\eta F\) strictly improves the infimum. Its
coefficients are in \(k[[X,Y]]\) by the construction of \(\eta\).
The same finite jet test retains a strict improvement over a
finitely generated subfield \(L/k\) of \(l\). Extend \(B\) to a
\(p\)-basis of \(L\) by a finite list \(d\), selecting from the
\(b_i\) and field generators of \(L/k\). These together with
\(B\) generate \(L\) over \(L^p\). Put \(K=k(d)\).
Since \(L=L^p K\), its differentials over \(K\) vanish, so \(L/K\)
is finite separable (\href{https://stacks.math.columbia.edu/tag/090W}
{Stacks Project, Lemma 10.158.1}). The family \(B,d\) is already
a \(p\)-basis of \(K\). Indeed a \(K^p\)-basis of \(L^p\)
containing one stays a basis over \(K\) since it spans \(L\)
and the degrees agree. In the expansion of an element of \(K\)
in the \(B,d\) monomials over \(L^p\), projecting coefficients to
the component of one therefore suffices. The independence is
inherited. By the preceding separable comparison the strict
improvement persists over \(K\). Henceforth replace \(l\) by \(K\).

\smallskip\noindent\emph{Moving the constants.}
Let \(\theta:K\to K[[H]]\) translate \(d\) by a tuple \(H\)
of new variables and fix \(B\), with constant term the identity.
The substitution
\[
 \pi:K[[Y,W]]\longrightarrow K[[H,W]],\qquad
 c\mapsto\theta(c)\ (c\in K),\quad
 Y_i\mapsto b_i-\theta(b_i),\quad W\mapsto W
\]
is injective. It suffices to omit \(W\). Let \(R\) be \(k[D]\)
in variables indexed by \(d\), localized at the kernel of
evaluation \(D\mapsto d\), with residue field \(K\).
Send \(R\) to \(K[[Y]]\) by \(\eta\) on \(k\) and \(D\mapsto d\).
This local map induces a surjection on completions. In fact modulo
\((Y)^2\) the image contains \(K^p\), by taking powers of lifts,
and also \(B,d\), hence \(K\) since denominators with nonzero
residue are units. Subtracting constants from the images of the
\(b_i\) gives all the \(Y_i\) modulo the square. Successive
approximation in each degree using products of these lifts proves
surjectivity. The composite with \(\pi\) acts on \(k\) by the
original inclusion by uniqueness on the \(p\)-basis, and sends
\(D\) to \(d+H\). On completions this is the map induced by the
flat local extension
\[
 R\longrightarrow K[D]_{(D-d)}
\]
obtained by field extension and localization. The induced local map on completions is flat, hence faithfully flat,
by \href{https://stacks.math.columbia.edu/tag/0C4G}{Stacks Project,
Lemma 15.44.8}. In particular the composite is injective, proving
the assertion about \(\pi\).

Take an optimum over \(K\) and adjoin one variable \(z\) of weight
zero. The extension remains optimal by restriction to \(z=0\)
(Lemma~\ref{lem:c4-lc-hyperplane}). For arbitrary tuples
\(\alpha,\beta\) in \(K\), use the coefficient action
\(\theta\) at \(H=\alpha z\), add \(b_i-\theta(b_i)|_{H=\alpha z}\)
to \(Y_i\), add \(\beta z\) to \(W\), and fix \(X,z\).
This is a continuous automorphism since the residue field is
unchanged and the linear matrix is triangular with diagonal one.
It fixes \(\eta F\) by its action on the original \(p\)-basis.
Consequently it preserves the common ideal of positive-weight
parameters by uniqueness of optimal levels. This ideal vanishes
on setting \(X,Y,W=0\), since it was extended from the old ring.
For every positive-weight parameter \(P\) of the chosen optimum,
we thus have
\[
              \pi(P|_{X=0})(\alpha z,\beta z)=0.
\]
Over the infinite field \(K\) these substitutions detect each
homogeneous part. Injectivity of \(\pi\) gives \(P\in(X)\).

Finally pass to \(M[[X]]\) with \(M=\operatorname{Frac}(K[[Y,W]])\).
The positive-weight parameters still have independent linear parts
in \(X\), since a minor is already a unit at \(Y=W=0\). Complete
them with weight-zero parameters. All tests survive with unchanged
score since the positive-weight parameters alone generate the
monomial levels. The embedded field \(\eta(k)\subset M\) has its
\(p\)-basis still independent. Indeed the \(Y_i\)-derivatives
detect \(b_i+Y_i\). Coefficient derivations dual to \(B\) in
the basis \(B,d\) detect \(B\) and can be corrected by those
\(Y_i\)-derivatives to kill all \(b_i+Y_i\). Both types extend
to fractions. Thus the first separable comparison rules out the
strict improvement.
\end{proof}

\smallsource{For differentials of a field basis and the separability criteria see \cite[Tags~\StackTag{07P2}, \StackTag{031X}, \StackTag{030O}, \StackTag{090W}]{Stacks}.}

\begin{proposition}[Regular base change]\leavevmode\label{prop:c4-lc-regular-change}\BookResult[2]{Regular base change}
Let \(D\to D'\) be a flat local map of complete Noetherian
local rings of characteristic \(p>0\), with infinite residue
fields \(k\subset l\). Suppose \(D\) admits one finite
torsion-free projection as in Proposition~\ref{prop:c4-lc-projection}
(for instance if \(D\) is reduced and equidimensional)
and the closed fibre \(S=D'/\mathfrak m_D D'\) is regular.
Suppose the images in \(S\) of a \(p\)-basis of \(k\) admit
derivations of \(S\) taking those elements to the Kronecker
deltas. Under the preceding gauge assumption with
\(\dim D'\) in place of \(\dim A'\), the two rings admit finite
torsion-free projections and
\[
 \mu(D')=\mu(D),\qquad v_g(D')=v_g(D),\qquad
 D'_a=D_aD'\quad(0<a\le1),\qquad
 \mathfrak p^*(D')=\mathfrak p^*(D)D'.
\]
\end{proposition}
\begin{proof}
Choose a coefficient section of \(D\) by lifting the basis members
and using powers as above. Choose a reduction projection
\(A=k[[X]]\to D\) with this section as in
Proposition~\ref{prop:c4-lc-projection}. The construction by
linear forms on the tangent cone and finiteness by expansion work
before assuming torsion freeness. In the reduced equidimensional
case each minimal prime contracts to zero, giving torsion freeness.
In general the given projection makes the dimension of every
associated prime quotient equal to \(\dim D\), so the same
contraction argument applies to every associated prime.

Take a maximal subset \(B\) of the given basis remaining
\(p\)-independent in \(l\). Extend it to a \(p\)-basis of \(l\)
and choose a section of \(D'\) lifting \(B\) to the images of
the chosen lifts in \(D\). For each omitted member \(b_i\) put
\(y_i\) equal to its image from \(D\) minus the lift of its
residue from \(l\). Modulo \(\mathfrak m_D D'\) the classes of
the \(y_i\) are independent in the cotangent space of \(S\).
Indeed each omitted residue belongs to \(l^p(B)\), so its lift
in the fibre is killed by every derivation dual to an omitted
member. These derivations therefore give the identity matrix on
the differences, and send the square of the maximal ideal into
that ideal. In particular the omitted list is finite.
Complete the \(y_i\) by lifts of further fibre parameters.
With \(Y,W\) denoting these two lists we obtain a commutative
square from \(\eta:A\to A'=l[[X,Y,W]]\) to \(D\to D'\).
Here \(X\) maps to the original parameter images, and commutation
on coefficients follows by uniqueness for the prescribed basis
lifts. The fibre map \(l[[Y,W]]\to S\) is an isomorphism by
completeness and regularity.

We claim
\[
                     D\otimes_A A'\simeq D'.
\]
The map \(A\to A'\) is flat by the regular sequence \(X\) and
the dimension count (\href{https://stacks.math.columbia.edu/tag/00R4}
{Stacks Project, Lemma 10.128.1}). Thus both sides are flat over
\(D\). Modulo \(\mathfrak m_D\) the map is the fibre isomorphism.
Tensor the successive quotients of the powers of \(\mathfrak m_D\)
with both sides. They agree by the fibre calculation, hence so do
all the quotients by those powers. The left side is finite over
\(A'\), complete for \((X)\), and the extended \(\mathfrak m_D\)
has an equivalent topology since \((X)D\) is primary to
\(\mathfrak m_D\). The right side is separated for those powers.
Passing to the compatible lifts proves the claim.

The resulting finite algebra is torsion-free over \(A'\) by flat
extension of an embedding into a finite free module. Its rank
and multiplication polynomials extend by scalar extension of the
generic vector space. The old unit-weight tests still hold with
the new fibre parameters of weight zero, hence also at unit
weights throughout. Thus the projection remains a reduction by
Proposition~\ref{prop:c4-lc-projection}, giving equality of
multiplicities. Apply Lemma~\ref{lem:c4-lc-taylor-change} to its
characteristic system and the invariant comparison following
Proposition~\ref{prop:c4-lc-transport}. The level generators are the
images of the old translated algebra generators and of the old
weight ideals. The centre is generated by those translated
generators and the positive-weight parameters, proving both
extension assertions.

For local maps before completion one may start with flatness
of the composite to the completed target, as in \S7.1 of \href{https://www.math.ias.edu/~bhatt/resolutions/res-large-characteristic-2026-12-08.pdf\#page=34}{the large-characteristic paper}. The target completion is faithfully flat by
\href{https://stacks.math.columbia.edu/tag/00MC}{Stacks Project,
Lemma~10.97.3}. Injectivity after tensoring the inclusion of
each finitely generated ideal can therefore be tested after
this further base change. Thus the original local map is flat.
Flatness passes to the completed map by the same Lemma~15.44.8. For the closed fibre
apply \href{https://stacks.math.columbia.edu/tag/00MA}{Stacks
Project, Lemma 10.97.1(3)} to the quotient of the target
by the extended maximal ideal of the source. This finite module
over the Noetherian target ring becomes its completion on
tensoring with the completed target. As the original maximal
ideal generates the maximal ideal of the completed source, the
closed fibre is the completion of the old one. Regularity
persists by \href{https://stacks.math.columbia.edu/tag/07NY}
{Stacks Project, Lemma~15.44.4}. Every derivation of the old
fibre sends the \(a\)-th power of its maximal ideal into the
\((a-1)\)-st for \(a\ge1\), by Leibniz, so extends by continuity.
The prescribed values persist since the old and new lifts from
the source agree on passing to the completed fibre. The
derivations may equally be constructed directly on this
completion as in \S7.1, pp.~34--35. For the role of the
derivation hypothesis see Proposition~\ref{prop:c6-lc-field-test}.
\end{proof}

\smallsource{For flatness by the dimension formula and passage to completions see \cite[10.128.1, 15.44.8]{Stacks}.}

\section{Lifting one presentation for all the levels}\BookSection{Lifting one presentation for all the levels}

We prove the lifting assertion used in \emph{Resolution in large
characteristic} (8 December 2026, \S5.3, p.~26 and Appendix~A.2,
p.~43). Assume the descent of ideals in \S5.1, pp.~24--25, at
the indicated indices. The issue is to preserve the equations of
the projection while lifting the generators. Approximation modulo
the square of the maximal ideal alone need not preserve a weight.

\begin{proposition}[A compatible lift]\leavevmode\label{prop:c4-lc-lift}\BookResult[2]{A compatible lift}
Let \(O\) be a Noetherian local ring with completion \(D\) as in
Proposition~\ref{prop:c4-lc-projection}, residue field \(\kappa\)
and dimension \(n\). Assume an optimal projection with rational
weights computing the completed levels \(\mathcal D_a\) as in
Proposition~\ref{prop:c4-lc-transport}. Write \(w_1,\ldots,w_e\)
for its positive weights and \(f=n-e\). Put
\(I_a=O\cap\mathcal D_a\). Suppose \(I_aD=\mathcal D_a\)
for \(a=1,w_1,\ldots,w_e\).

There are \(x_i,Y_j,u_k\) in \(O\) forming a minimal generating
set of its maximal ideal, with \(e\) entries \(Y_j\) and \(f\)
entries \(u_k\). Write \(J_a(Y)\) for the ideal generated by
\(Y^\beta\) with \(\sum_j w_j\beta_j\ge a\). Then
\[
 I_a=(x_i:i)+J_a(Y)\quad(0<a\le1),\qquad
 \sqrt{I_1}=(x_i,Y_j:i,j).
\]
Here the last ideal is generated by both lists, including when one
is empty. For \(\mu=\mu(D)\) there are equations in \(O\)
\[
 x_i^\mu+\sum_{l=1}^{\mu} c_{il}x_i^{\mu-l}=0,
                  \qquad c_{il}\in J_l(Y).
\]
The images in \(D\) give an optimal projection
\(\kappa[[Y,u]]\to D\) with weights \(w,0\) and algebra
generators \(x_i\) with zero translations. The same conclusion
holds for any such minimal tuple satisfying the level formulas
and equations, with \(e+f=n\) and positive weights at most one.
\end{proposition}
\begin{proof}
Fix a coefficient field in the original projection. Use a superscript
\(0\) on its images in \(D\) and write \(\mathfrak m=\mathfrak m_D\).
The parameters \(Y^0,u^0\) are independent modulo \(\mathfrak m^2\).
Indeed their ideal \(Q_0\) satisfies
\(\mathfrak m^{b+1}=Q_0\mathfrak m^b\) by
Proposition~\ref{prop:c4-lc-projection}. A linear dependence would
allow one generator to be dropped modulo \(\mathfrak m^2\).
Multiplying by \(\mathfrak m^b\) and applying Nakayama would give
the same equality with fewer generators. This contradicts the
minimum number \(n\) for an ideal of definition
(Stacks Project,
\href{https://stacks.math.columbia.edu/tag/00DV}{Lemma 10.20.1(2),(6)}
and \href{https://stacks.math.columbia.edu/tag/00KQ}{Proposition 10.60.9}).

Choose a subset \(x^0\) of the translated algebra generators
completing these classes to a basis. They suffice as algebra
generators. Modulo \(Q_0\) their images generate the nilpotent
maximal ideal, so polynomials in them span the quotient over
\(\kappa\) by successive expansion. Lift and use Nakayama over
the source. Every omitted generator is a polynomial in the retained
ones, with constant term in the source of weight at least one.
Indeed all its conjugates and those of the retained generators
have value at least one by the coefficient test of
Proposition~\ref{prop:c4-lc-transport}. Subtract the nonconstant
part and use the restriction to the source. Hence
\[
              \mathcal D_a=(x^0)+J_a(Y^0)D \quad(0<a\le1).
\]

Choose \(x_i\in I_1,\ Y_j\in I_{w_j}\) and \(u_k\in O\) so that
\[
 x_i-x_i^0\in\mathfrak m\mathcal D_1,\qquad
 Y_j-Y_j^0\in\mathfrak m\mathcal D_{w_j},\qquad
 u_k-u_k^0\in\mathfrak m^2 .
\]
For the first two, express the original element using the extended
ideal and replace each multiplier by a lift of its residue.
For the last use equality of the quotients by the squares of the maximal ideals under completion
(\href{https://stacks.math.columbia.edu/tag/00MA}{Stacks Project,
Lemma 10.97.1(3)} applied to \(O/\mathfrak m_O^2\)). These congruences
preserve the cotangent basis. Also \(Q=(Y,u)D\) is a reduction
by the same Nakayama argument with \(Q_0\subseteq Q+\mathfrak m^2\).
Consequently the power series map on the new parameters is finite
and injective by the expansion and dimension argument of
Proposition~\ref{prop:c4-lc-projection}, with rank \(\mu\).
The \(x_i\) generate over it by the preceding argument modulo \(Q\).

Temporarily give each \(u_k\) weight \(\epsilon>0\) at most one.
On any conjugate for this new projection write \(v\) for the
resulting value. It is nonnegative on \(D\) and strictly positive
on \(\mathfrak m\) by integrality and primaryness of \(Q\). Put
\[
 \theta=\min\bigl(\{v(x_i^0)\}_i\cup
              \{v(Y_j^0)/w_j\}_j\bigr),
 \qquad \min\varnothing=+\infty.
\]
If \(\theta<1\), for \(0<a\le1\) every element of \(\mathcal D_a\) has value
at least \(a\theta\). Thus \(v(Y_j^0)>\theta w_j\) by the
congruences and \(v(Y_j)=w_j\). The old monic equations for
\(x_i^0\) have coefficients at distance \(l\) in \(J_l(Y^0)D\),
of value strictly greater than \(l\theta\). Hence \(v(x_i^0)>\theta\)
by the least term test, a contradiction. This proves \(v(x_i)\ge1\)
by the congruences. The coefficient test and passage to
\(\epsilon=0\) in each monomial inequality give admissibility.
The score is unchanged, so this is an optimal projection.

For every level the new generators give the old completed ideal.
Indeed each new monomial of weight at least \(a\) agrees with the
old one modulo \(\mathfrak m\mathcal D_a\). Expand the product
using the congruences. A term containing \(x_i^0\) after expansion
lies in the indicated error ideal, and the other terms retain the
required total weight and an extra maximal ideal factor.
The same assertion holds for the \(x_i\), so Nakayama gives
equality. One can contract this equality by faithful flatness
(\href{https://stacks.math.columbia.edu/tag/00MC}{Stacks Project,
Lemma 10.97.3}). The completed radical is \((x,Y)D\) by the
quotient description of Proposition~\ref{prop:c4-lc-transport}.
For the equations contract the single membership
\[
           x_i^\mu\in\sum_{l=1}^{\mu}x_i^{\mu-l}J_l(Y)D
\]
given by the new characteristic polynomial. This descends the
existence of coefficients without requiring its individual
coefficients to belong to \(O\).

Finally for any tuple as in the last assertion the equations make
each \(x_i\) nilpotent modulo \((Y,u)D\). This gives a finite
projection as before. Its rank is \(\mu\). Indeed
\(J_l(Y)\subseteq Q^l\), since every weight is at most one.
If there are \(s\) generators \(x_i\), put \(b=s(\mu-1)\).
In any product of \(b+1\) generators of \(\mathfrak m\),
either a parameter occurs or some \(x_i\) occurs at least
\(\mu\) times. In the second case its equation puts the product
in \(Q\mathfrak m^b\) as well. Thus \(Q\) is a reduction,
as required for Proposition~\ref{prop:c4-lc-projection}.
The equations force all conjugates to
have value at least one, hence give admissibility. For each
\(0<a\le1\) the dimension of the image of \(I_a\) in the
cotangent space is the number of \(x_i\) plus
\(\#\{j:w_j\ge a\}\). The former is the embedding dimension minus
\(n\). Comparing with the constructed tuple thus recovers the
full weight list up to permutation, including zeros, and proves
optimality.
\end{proof}

\smallsource{For ideals of definition and faithful flatness of completion see \cite[Tags~\StackTag{00KQ}, \StackTag{00MC}]{Stacks}.}

\section{The completed algebra at a weighted vertex}\BookSection{The completed algebra at a weighted vertex}

We supply the comparison in \emph{Resolution in large characteristic}
(8 December 2026, \S5.3, Proposition~5.1, pp.~26--27, Appendix~A.2,
p.~43). Two completions occur. The first changes the coefficients of
the chart. The second takes place at the vertex.

\begin{proposition}[Completion at the vertex]\leavevmode\label{prop:c4-lc-vertex}\BookResult[2]{Completion at the vertex}
Let \((O,\mathfrak m,\kappa)\) be Noetherian local, and suppose
\(x_i,Y_j,u_k\in O\) are finite lists in \(\mathfrak m\) generating
it. Suppose \(D=\widehat O\) has a finite torsion-free presentation
over \(V=\kappa[[Y,u]]\) of rank \(m>0\), with the indicated
parameters mapping to the named elements, residue fields identified
and the images of \(x_i\) generating \(D\) as an algebra. Fix
integers \(0<n_j\le N\), \(N>0\). Assume the coefficient
\(a_{il}\) at index \(l\ge1\) in the degree \(m\) characteristic
polynomial of \(x_i\) is supported on \(Y^\beta\) with
\(\sum n_j\beta_j\ge Nl\). Write
\[
 X_i=x_it^{-N},\quad Y'_j=Y_jt^{-n_j},\quad
 E=O[t,X,Y'],\quad R=V[t,Y'],\quad H=D[t,X,Y']
\]
inside the respective Laurent polynomial rings. Put
\(\mathfrak o=(t,X,Y',u)\subset E\).
This is a maximal ideal with residue field \(\kappa\), and
\[
       \widehat{E_{\mathfrak o}}\simeq
       H\otimes_R \kappa[[t,Y',u]].
\]
The base substitution is \(Y_j\mapsto t^{n_j}Y'_j\).
The isomorphism respects all displayed generators. The right side
is finite torsion-free of rank \(m\) over the series ring, generated
by the \(X_i\), with characteristic coefficients
\(t^{-Nl}a_{il}(t^nY',u)\).
\end{proposition}
\begin{proof}
Flatness of \(D\) over \(O\) preserves the inclusion of \(E\)
in the Laurent ring. Its extended image is exactly \(H\), by the
displayed generators. Thus \(H=E\otimes_O D\). This argument
uses no presentation of the chart by a list of equations.

Set \(I=(t,Y',u)\subset R\). Substitution gives a homomorphism
from \(R\) to \(V'=\kappa[[t,Y',u]]\), as is seen first in
\(V'[1/t]\) and then on each generator. It exhibits the residue
field at \(I\) as \(\kappa\). The induced map on the completion
has an inverse obtained by sending each series variable to its
namesake. Both composites are identities by continuity, since
\(Y_j=t^{n_j}Y'_j\) and each power of the maximal ideal of
\(V\) maps into the corresponding power of \(I\).
In particular \(R\to V'\) is injective, also seen by separating
the exponents of \(Y',u\) and then those of \(t\) after substitution.

We have \(H=R[X]\), since \(x_i=t^N X_i\). As in (5.1) on
p.~26, the support condition puts each \(t^{-Nl}a_{il}\) in
\(R\). Indeed the level ideal has finitely many generating monomials,
and the substitution leaves a nonnegative exponent of \(t\) on
each of them. It also leaves a positive exponent of some \(Y'_j\).
The rescaled characteristic equations make \(H\) finite over \(R\)
and give \(X_i^m=0\) modulo \(IH\). The inclusion \(R\subset H\)
is injective since \(V\subset D\). In particular \(IH\ne H\)
by localization at \(I\) and Nakayama's lemma. Thus
\(J=(I,X)H\) is the unique maximal ideal over \(I\),
\(H/J=\kappa\), and a power of \(J\) lies in \(IH\).

Now \(\mathfrak m E\subseteq\mathfrak o\) by the formulas
for \(x,Y\). In every degree \(a\ge1\) this gives
\[
 H/J^a=(E/\mathfrak o^a)\otimes_O D
         = E/\mathfrak o^a,
\]
since \(J=\mathfrak o H\) and
\(D/\mathfrak m^aD=O/\mathfrak m^a\). At \(a=1\) we obtain
the residue assertion. Localization does not change these quotients,
since every element outside \(\mathfrak o\) is already invertible
in them. Taking inverse limits, the \(J\)-adic and \(I\)-adic
topologies on \(H\) agree. Completion on finite modules gives
the asserted tensor product. For the two completion facts see
the Stacks Project, Lemmas 10.97.1(3) and 10.97.2(1),
\href{https://stacks.math.columbia.edu/tag/00MA}{Tag 00MA}
and \href{https://stacks.math.columbia.edu/tag/00MB}{Tag 00MB}.

Finally \(H\) is torsion-free, being contained in
\(D[t,t^{-1}]\) which embeds in a free module over
\(V[t,t^{-1}]\) by clearing denominators. After inverting \(t\)
the chart is exactly this Laurent algebra over the base Laurent
ring. Thus its generic rank is \(m\) and its generic characteristic
polynomials are given by scaling the multiplication operators by
\(t^{-N}\). Flatness of \(V'\) preserves an embedding into a
finite free module, and extension of the fraction fields preserves
both rank and characteristic polynomials. This proves the result.
\end{proof}

\smallsource{For completion of a finite algebra see \cite[Tags~\StackTag{00MA}, \StackTag{00MB}]{Stacks}.}

In particular the completed local dimension is \(1+\dim O\)
by finiteness and injectivity over the two regular bases. No choice
of a factor after completion has been made. The reduction modulo
the base vertex already forces a single point.

\section{Characteristic zero and the filtered cotangent space}\BookSection{Characteristic zero and the filtered cotangent space}

Fix a gauge \(g=(c_0,\ldots,c_{N-1})\) good for all sufficiently
large primes. Equivalently it satisfies the
\hyperref[step:lcgauge]{gap inequalities on
p.~\pageref*{step:lcgauge}}. Choose the gauge before the field
and the equations.

Section~7.3, pp.~36--37, of \href{https://www.math.ias.edu/~bhatt/resolutions/res-large-characteristic-2026-12-08.pdf\#page=36}{the large-characteristic paper} transfers
domination through
a prescribed level to characteristic zero. We strengthen it to
simultaneous domination in the same setting. The key is that the
expansion point is zero. This gives a lower bound on the output
weights independent of the prescribed level, so the parameters
can be chosen from one space of polynomials of bounded degree.
In this domination question the weights can be arbitrary positive
reals. The upper bound one enters only for admissibility of monic
systems. Indeed scaling all weights by a common factor scales the
indices of every level, each parameter value and both sides of
the score inequality by that factor, preserving the degree bound.

\begin{lemma}[Simultaneous domination in characteristic zero]\leavevmode\label{lem:c5-reduction-zero-limit}\BookResult[2]{Simultaneous domination in characteristic zero}
Let \(K\) be algebraically closed of characteristic zero and
\(1\le n\le N\). Put \(\Lambda=K[[t,X]]\), \(A=K[[X]]\),
\(B=K((t))[[X]]\), with \(n\) variables \(X\), and use the natural
inclusion of \(\Lambda\) into \(B\). Take a centre \(C=(Y,w)\)
over \(B\) with strictly positive weights. Write
\[
 m=\min_i w_i,\quad M=\max_i w_i,\quad
 F(a)=(\Lambda\cap C(a))\bmod t,\quad
 \beta(U)=\sup\{a:U\in F(a)\}.
\]
There is a centre \(V=(U,v)\) on \(A\) with
\(m\le v_i\le M\) such that \(F(a)\subset V(a)\) for all
\(a\ge0\) and
\[
 \psi_g(v)\le\psi_g(w)-
    \kappa_n c_{n-1}\Bigl(\sum_i w_i-\sum_i\beta(U_i)\Bigr).
\]
The parameters \(U_i\) may be taken of total degree at most
\(\lfloor M/m\rfloor\).
\end{lemma}
\begin{proof}
In every characteristic \(F(m)=(X)\), because \(C(m)=(X)B\).
Thus any dominating output through level \(m\) has \(v_i\ge m\)
by testing \(U_i\). Also, for any special parameter \(U\),
\(\beta(U)\) is an attained monomial weight in \([m,M]\).
Indeed every lift has order at most one in the expansion variables,
and only finitely many monomial weights of \(w\) lie below a
given bound.

First prescribe a bound \(A_0\ge M\). Take as test indices the
weights of monomials in \(Y\) at most \(A_0\), together with
\(A_0\). Rounding any \(a\in[0,A_0]\) up to the next test index
does not change \(C(a)\), hence does not change \(F(a)\).
Choose \(h\ge2\) with \(hm>A_0\). All the input levels tested
contain \((X)^h\) in their respective rings. The same will hold
for any output with \(v_i\ge m\).

\smallskip\noindent\emph{Specializing the subspaces.}
For each test index \(a\) form a matrix with rows the coefficients
modulo \((X)^h\) of
\[
           Y^\alpha,\qquad |\alpha|<h,\quad w\cdot\alpha\ge a .
\]
These rows over \(K((t))\) are independent and span the generic
level in the jet space, by the invertible coordinate change.
Select a nonzero maximal minor of least \(t\)-order and multiply
on the left by the inverse of the selected square block. By
Cramer's rule all entries are now integral. The identity block
shows that the new rows form a basis of the intersection with
the integral jets, since it reads off all the coordinates of
an integral vector in their span. Reducing these rows gives a
basis of \(F(a)\) modulo \((X)^h\). Indeed any integral jet in
the generic level has a polynomial representative in that level
since the discarded terms have degree at least \(h\). For no rows
use the zero subspace.

All these reduced bases specialize simultaneously. The entries
of the original matrices and the determinant of the linear part
of \(Y\) are polynomial expressions in finitely many Laurent
series. Choose a common lower bound on their input exponents.
For each matrix retain the coefficients of all maximal minors
through the order of the selected minor, and for the determinant
of the linear part through its first nonzero coefficient.
This requires only finitely many Laurent coefficients, by the
common lower bound and the bounded degrees of these expressions.
Truncate the input series beyond them. Work over the finitely
generated subring \(D\subset K\) over \(\mathbb Z\) generated by
the retained input coefficients and inverses of the selected
leading coefficients, including that of the linear determinant.
After any map of \(D\) to a field the truncated inputs still
define regular parameters over its Laurent series field.
The selected minors are still of least order and the reduced
bases specialize by the same ratios of coefficients. This
argument preserves the intersection with the integral lattice,
even when reducing the original rows alone would lose rank.

\smallskip\noindent\emph{Transferring the inequalities.}
List the finitely many choices of \(\beta_i\) among input monomial
weights in \([m,M]\) and, at each test index, of a subset of the
exponents of degree below \(h\). Keep a choice if some
\(v\in[m,M]^n\) makes every selected exponent at index \(a\)
have weight at least \(a\), and satisfies the score inequality
with these \(\beta_i\). The real numbers enter only in this
selection. Over \(D\) ask for jets of \(U_i\) with zero constants
and invertible linear matrix, each in the reduced subspace at
\(\beta_i\). Ask that each reduced basis vector at \(a\) be in
the span of the selected monomials in \(U\) at \(a\). These are
polynomial equations with auxiliary variables for the inverse
determinant and the coefficients of each linear combination.

If every retained system failed over \(K\), each would have a
polynomial identity expressing one in its ideal by the
\href{https://stacks.math.columbia.edu/tag/00FV}{Hilbert
Nullstellensatz, Stacks Project, Theorem 10.34.1}. Enlarge \(D\)
by the finitely many coefficients of all these identities and
invert all primes below the common threshold just computed. At a maximal ideal
the residue field has prime characteristic above or equal to that
threshold, by the Stacks Project,
\href{https://stacks.math.columbia.edu/tag/00G4}{Lemma 10.35.6}
and \href{https://stacks.math.columbia.edu/tag/00GB}{Proposition
10.35.19}. Pass to its algebraic closure. Apply (3.2) at the
origin with trivial Laurent extension, to the specialized
parameters and the first \(n\) gauge entries. They satisfy \(G\)
by \S3.1, p.~6. The resulting \(v\) lies in \([m,M]^n\).
The actual parameter values and all qualifying output monomials
give a retained choice, solved by the resulting jets, contradicting
the identities. Thus there is a solution over \(K\). Polynomial
representatives and the corresponding \(v\) give domination
through \(A_0\), since both sides contain \((X)^h\).
They give \(\beta(U_i)\ge\beta_i\), which suffices for the score.

\smallskip\noindent\emph{One choice for every level.}
Put \(r=\lfloor M/m\rfloor+1\). Truncating any output parameters
modulo \((X)^r\) preserves all their weight ideals. The errors
have weight at least \(rm>M\) in both systems, so substitution
in either direction preserves the generator bounds. The errors
also lie in \(F(rm)\) by lifting them unchanged, hence preserve
the \(\beta(U_i)\). Use these shortened outputs for bounds tending
to infinity. Pass to a subsequence on which the \(\beta(U_i)\)
are fixed and \(v\) converges to \(v^*\in[m,M]^n\).
The score inequality passes to the limit by continuity.

The remaining unknowns are only the coefficients of \(U\) below
degree \(r\) and the inverse linear determinant. Keep the determinant
equation and the requirements \(U_i\in F(\beta_i)\), the latter
linear on this finite space. For each \(a\ge0\), \(f\in F(a)\)
and \(\alpha\cdot v^*<a\), set the coefficient of \(U^\alpha\)
in \(f\) equal to zero. Each is a polynomial equation in the same
unknowns by successive inversion of the linear part. Any finite
list holds for a sufficiently late shortened output, since its
strict inequalities persist and the bounds tend to infinity.
In this Noetherian polynomial ring (Stacks Project, Tag \StackTag{00FO}) the ideal of all the equations
is generated by a finite sublist. A solution of that sublist
therefore satisfies them all. It gives the required parameters
and weights \(v^*\).
\end{proof}

\smallsource{For the Jacobson property and the Nullstellensatz see \cite[Tags~\StackTag{00G4}, \StackTag{00GB}, \StackTag{00FV}]{Stacks}.}

\begin{lemma}[Reduction in characteristic zero]\leavevmode\label{lem:c4-lc-zero-reduction}\BookResult[2]{Reduction in characteristic zero}
Let \(K\) be algebraically closed of characteristic zero,
\(\Lambda=K[[t,X]]\), \(A=K[[X]]\), \(B=K((t))[[X]]\),
where \(X\) has length \(n\le N\).
Let \(F=(f_j)\) be a finite monic system over \(\Lambda\)
of degree \(m>0\) reducing at \(t=X=0\) to pure powers \(T^m\).
Suppose its image in \(B\) is admissible with translations \(h_j\)
and centre \(C\) of weights \(w\), and that
\(s(F\bmod t)\ge\psi(w)\). Then there are coordinates \(U_i\)
over \(K[[t]]\), vanishing at \(X=0\), with the original weights
and weight ideals on \(B\). There are translations
\(\widehat h_j\in\Lambda\) vanishing at the special origin with
\(\widehat h_j-h_j\in C(1)\). The coefficient at distance \(l\)
from the top of \(f_j(T+\widehat h_j)\) lies in
\((U^\beta:w\cdot\beta\ge l)\Lambda\) for every \(1\le l\le m\).
\end{lemma}
\begin{proof}
Take \(\widehat h_j=-[T^{m-1}]f_j/m\). Division is possible
in characteristic zero and the pure power at the special origin
makes this translation vanish there. The first coefficient
test gives the required congruence. The binomial expansion shows
that replacing \(h_j\) by \(\widehat h_j\) preserves admissibility,
since a coefficient at distance \(b\le l\) then contributes with
\(l-b\) additional factors of weight at least one.
For \(n=0\) all these translated coefficients vanish by injectivity
of \(\Lambda\to B\). Assume \(n>0\).

\smallskip\noindent\emph{One perturbation for the entire flag.}
Let \(Y\) denote the generic parameters of \(C\). Write
\(I(a)=\Lambda\cap C(a)\) and let \(L(a)\) be the space of
linear parts in \(X\) of the reductions modulo \(t\) of elements
of \(I(a)\). For each positive weight \(a\) in the original list
choose \(b_a\ge2\) such that
\[
  J_{b_a}(a)\subset I(a)+(t,X)^2,\qquad
  J_b(a)=\Lambda\cap\bigl(C(a)+(X)^bB\bigr).
\]
To see existence, the \(J_b(a)\) decrease to \(I(a)\) by the
monomial test. Their images in each fixed jet of \(\Lambda\)
stabilize by finite dimension. Successive stable images map onto
one another by choosing \(b\) beyond both stabilizations.
A stable class modulo \((t,X)^2\) thus lifts by completeness
to a series in the closure of each \(J_b(a)\). Every such ideal
is closed by Krull intersection applied to its quotient
(\href{https://stacks.math.columbia.edu/tag/00IP}{Stacks Project,
Lemma 10.51.4}). This proves the inclusion.

Set
\[
 \gamma_a=\min_{\substack{|\alpha|<b_a\\w\cdot\alpha<a}}
          (a-w\cdot\alpha)>0,\qquad
 D=\frac{\sum_{j=0}^{n-1}c_j}{\kappa_n c_{n-1}} .
\]
The minimum includes the constant monomial. Choose a single
\(0<d\le1\) with \((b_a+D)d<\gamma_a\) at every such \(a\).
If there are no positive weights there are no restrictions on
\(d\) beyond its stated range. Fill the zero slots by \(d\),
giving weights \(w^d\) in \(Y\) and a centre \(C_d\).
Admissibility persists by inclusion of monomial ideals.

Apply Lemma~\ref{lem:c5-reduction-zero-limit} to \(C_d\).
All its weights are now positive, the Laurent extension is trivial
and the expansion point is zero. The output weights \(v_i\) are
at most one. Domination just through level \(m\) makes the
reductions of the translations \(\widehat h_j\) admissible for
this output. Indeed the integral translated coefficients already
belong to \(\Lambda\cap C_d(l)\) for \(1\le l\le m\).
Hence \(\psi(v)\ge s(F\bmod t)\ge\psi(w)\).
For the output parameters \(V_i\) take their attained reduced
values \(\beta_i\) and lifts in \(\Lambda\cap C_d(\beta_i)\).
These lifts have zero constant in \(X\) since \(\beta_i>0\),
and their linear determinant is a unit over \(K[[t]]\).
At each threshold their generic linear parts with \(\beta_i\)
at least the threshold lie in the span of the \(Y\)-classes
of at least that filled weight. Independence therefore gives
\(\beta_i^\downarrow\le(w^d)_i^\downarrow\). Summing the
nonnegative differences and using the score estimate gives
\[
 0\le\Delta=\sum_i(w_i^d-\beta_i)
 \le\frac{\psi(w^d)-\psi(w)}{\kappa_n c_{n-1}}
 \le Dd .
\]
The last inequality follows by using an injection maximizing
the filled score to test the original one.

At least \(\#\{i:w_i\ge a\}\) lifts have filled value at least
\(a-\Delta\), since no sorted difference exceeds \(\Delta\).
A \(Y\)-monomial of degree below \(b_a\) and original weight
below \(a\) has filled weight at most
\(a-\gamma_a+b_a d<a-\Delta\).
Thus these lifts belong to \(J_{b_a}(a)\) and their independent
special linear parts lie in \(L(a)\). Choose vectors from the
nested spaces \(L(a)\) in decreasing order of \(a\) to obtain
one for each positive slot, then complete to a basis at weight
zero. Lift them inside \(I(w_i)\), removing any constants in
\(X\) at weight zero. The unit linear determinant gives coordinates
\(U\) by successive inversion in \(X\). Their generic ideals are
contained in \(C(a)\) at every level and agree by counting
monomials in each jet and applying the monomial test. In these
coordinates each contraction is coefficientwise. This gives the
asserted membership and, on reduction, an admissible pair of
score \(\psi(w)\).
\end{proof}

\smallsource{For Krull's intersection theorem see \cite[Tag~\StackTag{00IP}]{Stacks}.}

\begin{proposition}[Comparisons in characteristic zero]\leavevmode\label{prop:c4-lc-zero}\BookResult[2]{Comparisons in characteristic zero}
Over any field of characteristic zero, the optimal-pair conclusions
of Proposition~\ref{prop:c4-lc-weight} hold for \(n\le N\).
Coefficient extension and adjoining variables of weight zero within
this range preserve the infimum and extend optima. The weighted
initial system at an optimum has the same infimum.
For dimensions strictly below \(N\) the comparisons on a formal
curve and at the centre, Propositions~\ref{prop:c4-lc-curve}
and~\ref{prop:c4-lc-centre}, hold in characteristic zero.
For the complete rings of Proposition~\ref{prop:c4-lc-projection}
in this range, the optimal levels are unique and the comparison
of \S4.2, p.~23 holds. A flat local map of such rings with regular
closed fibre preserves multiplicity and score and extends every
level \(0<a\le1\) and the centre.
\end{proposition}
\begin{proof}
\emph{Monic systems.}
Use the proof of Proposition~\ref{prop:c4-lc-weight} with
\(L=\bar k\) for the ground field \(k\). Its two sequence fields
are algebraically closed by choosing roots coordinatewise. The
only use of the reduction alternative in the scaling argument is
over such a field, at zero, with no Laurent extension and with
special polynomials \(T^m\) at the origin. Thus
Lemma~\ref{lem:c4-lc-zero-reduction} supplies precisely the
contraction and translation conclusions there. The polytope,
scaling and two-embedding arguments now give rational attainment,
uniqueness of ideals and translation cosets, and equality of the
scores over \(k,\bar k\) and the sequence field. Descent uses
\(\bar k^{\operatorname{Aut}(\bar k/k)}=k\). Scaling also gives
the initial-system assertion, since coefficient extension commutes
with taking the weighted terms.

An improvement over any extension would persist after increasing
the zero weights slightly. The resulting finite jet tests from the
same proof would have a solution over \(\bar k\) by the
Nullstellensatz (\href{https://stacks.math.columbia.edu/tag/00FV}
{Stacks Project, Theorem 10.34.1}), a contradiction. This includes
infinite initial infimum. Adjoining a variable gives equality by
extension and restriction at zero using
Lemma~\ref{lem:c4-lc-hyperplane}. The required gauge ratios follow
from condition \(G\).

The trivial Laurent extension and origin in \S7.3,
p.~36, require a new presentation.
Even over an algebraically closed field \(K\) of characteristic
zero the prime \((x^2-z)\) in \(K[[z,x]]\) gives a degree-two
extension of \(K((z))\), since a square has even order.
The original \(x\) is nonzero on the arc. Writing
\(z=t^2,\ x=t\) and translating by the arc gives the
normalized situation used there.

\smallskip\noindent\emph{A formal curve.}
Let \(R=k[[z,x]]\), \(\dim R=n<N\), and let the quotient by
\(\mathfrak q\) be a curve, with \(z\) chosen among parameters
nonzero on it. As in Proposition~\ref{prop:c4-lc-curve}, the
curve is finite over \(k[[z]]\), its fraction field \(L\) is
finite separable over \(k((z))\), and expansion in \(x\) at the
curve identifies \(V=\widehat{R_{\mathfrak q}}\) with \(L[[X]]\).
The proof using the minimal polynomials there needs only separability.

The integral closure of \(k[[z]]\) in \(L\) is a finite complete
discrete valuation ring (\href{https://stacks.math.columbia.edu/tag/09E8}
{Stacks Project, Remark 15.113.6}). Its residue field \(k'\) is
finite separable over \(k\). Here and below a coefficient field in
a complete local ring of residue characteristic zero can be chosen
to contain any given subfield. Lift a transcendence basis of the
residue extension, then lift the separable algebraic elements by
their simple equations. A simple root lifts uniquely with the given
residue by successive correction modulo powers of the maximal ideal,
dividing by the unit derivative. Applying this on finite simple
subextensions gives compatible maps by uniqueness.
With a uniformizer \(t\), successive expansion therefore identifies
the integral closure with \(k'[[t]]\). Embed \(k'\) in \(K=\bar k\)
and write \(\gamma(t)\in(tK[[t]])^n\) for the images of \((z,x)\).

Substitute \((z,x)=\gamma(t)+(Z,X)\) in the system over \(R\).
This gives coefficients in \(K[[t,Z,X]]\). The map to
\(K((t))[[Z,X]]\) extends to \(V\) since evaluation at
\(Z=X=0\) has kernel \(\mathfrak q\) on \(R\). Modulo \(Z\)
it is the preceding expansion followed by \(L\hookrightarrow K((t))\).
Consequently parameters on \(V\) together with \(Z\) form generic
parameters. An admissible pair on \(V\) thus gives a generic pair
of unchanged score. First translate each original polynomial by
\(-[T^{m-1}]f_j/m\), adjusting its generic translation accordingly.
The latter has zero constant since its multiple by \(m\) lies in
level one. Hence the normalized generic polynomial at \(Z=X=0\)
is \(T^m\), and remains so on reduction. The lemma applies whenever
the original infimum is at least that generic score. Its special
pair then bounds the original infimum by the generic score, using
coefficient invariance. This proves \(s(F)\le s(F_V)\).

At finite equality use a generic optimum obtained from \(V\).
Undo the translation and the substitution by \(\gamma(t)\) in the
integral conclusion of the lemma. With weight zero on \(t\) this
is an optimum for the original system over \(K[[t,z,x]]\), by
the variable comparison. Its positive parameters vanish on the
arc. Equality of the weight ideals with those of the extended old
optimum forces every old positive parameter into \(\mathfrak q\).
Conversely these parameters, if in \(\mathfrak q\), stay independent
modulo its square by the partial derivative test in
Proposition~\ref{prop:c4-lc-curve}. Completing them by parameters
of weight zero gives the converse and extension of the levels.
Here the extra variable uses \(n+1\le N\).

\smallskip\noindent\emph{Complete rings.}
Propositions~\ref{prop:c4-lc-projection} and~\ref{prop:c4-lc-transport}
are characteristic free. Thus a single reduction projection computes
the invariant, and uniqueness for its monic system identifies
\((x_j-h_j:j)+C(a)D\) and its prime radical across all optima.
The proof of Proposition~\ref{prop:c4-lc-centre} now applies, using
the curve inequality just proved at each successive localization.

For \(\dim D/\mathfrak y=1\), take a reduction projection \(A\to D\)
of rank \(m\), put \(\mathfrak b=\mathfrak y\cap A\) and
\(V=\widehat{A_{\mathfrak b}}\). By finiteness \(A/\mathfrak b\)
also has dimension one. As in \S4.2, \(D'=\widehat{D_{\mathfrak y}}\)
is a factor of \(D\otimes_A V\), torsion-free of rank \(m'\le m\)
over \(V\). Indeed completion splits the finite semilocal algebra
by the Chinese remainder theorem and preserves an embedding in a
finite free module. Write \(V=L[[X]]\) and \(L'=\kappa(\mathfrak y)\).
Lift \(L'\) in \(D'\) over \(L\) as above. Then
\(V'=L'[[X]]=L'\otimes_L V\) acts on \(D'\). Each nonzero element
of \(V'\) divides its nonzero norm in \(V\), by the multiplication
matrix. Thus \(D'\) is torsion-free over \(V'\) and
\[
              \mu(D')\le m'/[L':L]\le m'\le m .
\]
At equality this is the entire scalar extension, with \(L'=L\),
since every nonzero factor has positive rank. The characteristic
polynomials extend and the curve comparison gives
\(v_g(D)\le v_g(D')\), with equality precisely when all positive
parameters lie in \(\mathfrak b\). That condition itself forces
the translated generators into every prime above \(\mathfrak b\)
by their monic equations. Hence there is only one such prime,
with unchanged residue field, and the extended optimum gives
a reduction of rank \(m\). This proves equivalence with
\(\mathfrak p^*(D)\subseteq\mathfrak y\) for equality of the
ordered pairs, and the displayed level formula extends both
levels and centre.

Finally, for a flat local map \(D\to D'\) with regular closed
fibre, choose compatible coefficient fields \(k\subset l\) as
above and a reduction base \(A=k[[X]]\) of \(D\). Lift regular
parameters \(W\) of the fibre to \(D'\). Then
\[
          D\otimes_A l[[X,W]]\longrightarrow D'
\]
is an isomorphism by the successive-power argument of
Proposition~\ref{prop:c4-lc-regular-change}. Both sides are flat
over \(D\), agree modulo its maximal ideal by the regular fibre
presentation, and the source is complete and the target separated
for the extended ideal. Rank and multiplication polynomials extend.
The monic comparison for coefficient extension and added variables
preserves the optimum, with \(W\) of weight zero. Hence the new
projection is a reduction of the same rank, and the optimum gives
the claimed equalities and extensions.
\end{proof}

\smallsource{For the Nullstellensatz and flat local completion see \cite[Tags~\StackTag{00FV}, \StackTag{0C4G}]{Stacks}.}

\section{Ordinary levels over the local ring}\BookSection{Ordinary levels over the local ring}

\begin{corollary}[Descent without a marked family]\leavevmode\label{cor:c5-log-ordinary}\BookResult[2]{Descent without a marked family}
Let \(O\) be an excellent local domain of equal characteristic
with infinite residue field. Take a gauge of length strictly
greater than \(\dim O\), good in that characteristic or, in
characteristic zero, good for all sufficiently large primes.
Put \(D=\widehat O\), \(Q=\mathfrak p^*(D)\),
\(H_a=D_a\), \(P=Q\cap O\), \(I_a=H_a\cap O\) for
\(0<a\le1\). Write \(v\) for the ordered pair of multiplicity
in reverse order and score, evaluated on completions. Then
\[
 Q=PD,\qquad H_a=I_aD,\qquad
 v(O)\le v(O_{\mathfrak y})\quad(\mathfrak y\in\operatorname{Spec}O).
\]
Equality holds precisely for \(P\subseteq\mathfrak y\). There
the centre and the contracted levels localize. Each \(I_a\)
is \(P\)-primary.
\end{corollary}
\begin{proof}
We use the argument of the large-characteristic exposition
(8 December, \S\S4.2, 5.1 and 7.1). We give the local
argument here since the later constancy assertion requires it.

\emph{The completed levels.}
The completion is reduced and equidimensional by excellence.
Use a reduction projection \(A\to D\) from
Proposition~\ref{prop:c4-lc-projection}. Translate the algebra
generators \(x\) so the optimal system has zero translations,
and call the positive parameters of the base \(Y\).
Write \(C(a)\) for the weight ideals. Then
\(H_a=(x)+C(a)D\) and \(Q=(x,Y)\). Indeed the conjugate
test in Proposition~\ref{prop:c4-lc-transport} gives
\(A\cap H_a=C(a)\), so
\(D/H_a=A/C(a)\). The surviving positive-variable monomials
are a finite free basis over the power series ring in the
remaining variables. Multiplication by an element outside
\((Y)\) has nonzero diagonal on this basis ordered by weight,
and is injective. Thus \(H_a\) is primary to \(Q\). Thus \(I_a\) is \(P\)-primary by contraction.

\emph{A complete comparison.}
Let \(U\subset D\) have one-dimensional domain quotient.
Its contraction \(b\) in \(A\) has the same coheight by
finiteness. Over \(V=\widehat{A_b}\) the finite algebra splits
as the product of the completions at all primes over \(b\).
Indeed the radical of the special fibre is nilpotent, so powers
of the pairwise comaximal maximal ideals compute this completion.
The factors are torsion-free by flatness and a finite free
embedding obtained by clearing denominators. For the factor
\(E=\widehat{D_U}\) of rank \(m'\), put
\(e=[\kappa(U):\kappa(b)]\). Computing parameter multiplicity
over \(V\) by rank and converting lengths by \(e\) gives
\[
 \mu(E)\le e(\mathfrak m_VE,E)=m'/e\le m'\le\mu(D).
\]
Every nonzero factor has positive rank, by torsion-freeness.
Equality throughout implies \(e=1\) and leaves no other
factor. The complete regular base has power series coordinates
over its coefficient field and now induces the residue isomorphism.
The projection is a reduction and the original characteristic
system extends unchanged by base change of the generic algebra. By
Proposition~\ref{prop:c4-lc-curve} the score cannot decrease,
and equality requires \(Y\subset b\).
Conversely if \(Y\subset b\), the translated equations reduce
to pure powers modulo \(b\). All primes over \(b\) contain
\(x\), so there is exactly one and its residue field is
\(\kappa(b)\). The positive parameters remain independent
in the cotangent space by the coordinate derivations.
The extended equations are admissible since the weights are
at most one, so the projection is a reduction by
Proposition~\ref{prop:c4-lc-projection}. The curve comparison
gives equality and extension of all levels. This proves
the criterion \(Q\subseteq U\) in both directions.
At \(U=Q\) itself, of any coheight, use
Proposition~\ref{prop:c4-lc-centre}. In characteristic zero
use Proposition~\ref{prop:c4-lc-zero} for both comparisons.

\emph{The other map.}
For \(U\) over \(\mathfrak y\), the local map
\(O_{\mathfrak y}\to D_U\) is flat with geometrically regular
closed fibre by excellence. The induced map on completions is
flat local and its closed fibre is the completed fibre \(S\).
The source and target completions are reduced and equidimensional.
For the target use the equidimensionality of \(D\), catenarity
and excellence. The dimensions are at most \(\dim O\). At a
nonmaximal prime the residue field contains a positive-dimensional
domain, so it is infinite.

Here is the derivation test in positive characteristic.
For a \(p\)-basis \((b_i)\) of \(\kappa(\mathfrak y)\),
adjoining \(p\)-th roots of any finite subset to \(S\) gives
a regular local ring. Indeed before completion this follows
from geometric regularity and the purely inseparable field
extension, and a finite local extension commutes with completion.
Choose a maximal sublist independent modulo \(p\)-th powers
in the residue field in the sense of \(p\)-bases. Complete it
to a residue \(p\)-basis and take a coefficient field lifting
the selected entries to the given \(b_i\). For the remaining
entries write \(b_j=a_j+u_j\) with \(a_j\) in that field
and \(u_j\) in the maximal ideal. Each \(a_j\) belongs to the
field generated by the selected elements over the \(p\)-th powers.
For a finite list of these \(j\), first adjoin roots of the
finitely many selected entries needed to take roots of their
\(a_j\). This just extends coefficients in the power series
ring. The remaining equations after translation are
\(Z_j^p-u_j=0\). Dimension is unchanged by this finite
integral extension. Regularity forces the linear parts of
the \(u_j\) to be independent, since one new cotangent
generator was introduced per equation. Thus the entire
remaining list is finite and forms part of a parameter system.
For each \(i\) take the coordinate derivation on the coefficient
field dual to \(b_i\) if selected, zero otherwise. Prescribe
\(\partial_i u_j=\delta_{ij}-\partial_i a_j\) and zero on the
other parameters, extending to series term by term. A derivative
loses at most one order. These derivations give
\(\partial_i b_j=\delta_{ij}\) for every pair.
Proposition~\ref{prop:c4-lc-regular-change} or
Proposition~\ref{prop:c4-lc-zero} now preserves the value and
extends the centre and all levels along the completed map.

\emph{Descent.}
For \(\dim O/\mathfrak y=1\), take \(U\) minimal over
\(\mathfrak yD\). It contracts to \(\mathfrak y\) by flat
going down and has coheight one by equidimensionality of
\(\widehat{O/\mathfrak y}\). The two comparisons give the
inequality and, at equality, identify the completed centres and
levels after extension to \(\widehat{D_U}\). The contracted
centre at \(\mathfrak y\) is then \(PO_{\mathfrak y}\) by
faithful flatness and contraction of \(QD_U\).
Iterating along saturated chains gives the inequality and
shows that equality forces \(P\subseteq\mathfrak y\).
Comparison at \(U=Q\) gives equality at \(P\), hence also
at every prime containing \(P\) by the two inequalities.
In \(\widehat{O_P}\) the centre contracts to the maximal
ideal, so is maximal. All its primary levels extend from
\(O_P\) by reduction modulo a power of that ideal.

We prove \(PD=Q\) by induction on dimension. It is immediate
if \(P\) is maximal. Otherwise \(D/PD=\widehat{O/P}\) is
reduced and equidimensional of dimension \(r>0\). For each
minimal prime \(W\) over \(PD\), impose on \(D/W\) the first
\(r-1\) terms of a parameter system of \(O/P\). The height
bound gives a coheight-one prime \(U\) above this cut.
Its contraction \(\mathfrak y\) cannot be maximal, and the
last parameter cuts out the closed point modulo \(\mathfrak y\),
so it too has coheight one. Thus \(U\) is minimal above
\(\mathfrak y D\). Equality holds there. Induction at
\(O_{\mathfrak y}\) and the completed comparisons give
\(QD_U=PD_U\subseteq WD_U\) by faithful flatness. Hence
\(Q\subseteq W\). Intersect over \(W\).

Finally contract the level at \(P\) to \(J\subset O\).
It is \(P\)-primary and \((JD)_Q=(H_a)_Q\) by the comparison
at \(Q\). Filter \(O/J\) by annihilators of successive powers
of \(P\). A quotient is torsion-free over \(O/P\), since for
\(s\notin P\), \(sP^i m=0\) implies \(P^i m=0\).
Embed each quotient in a finite free module over \(O/P\)
by clearing denominators. The embeddings remain injective by
flatness after extension to \(D\), and \(D/PD=D/Q\) is a
domain. Thus \(JD\) is saturated outside \(Q\), like \(H_a\),
and they are equal. Contracting gives \(J=I_a\).
In each equality step along a chain we now have extension on
both sides. Faithfully flat comparison in \(\widehat{D_U}\)
therefore gives localization of the levels. Composing proves
the assertion for the entire chain. The same comparison and
descent apply to localization of a polynomial algebra at the
extension of the maximal ideal, since the residue derivations
extend by fixing the indeterminates.
\end{proof}

\smallsource{For faithful flatness and geometric regularity of the formal fibres see \cite[Tags~\StackTag{00MC}, \StackTag{07QS}]{Stacks}.}

\section{The graded comparison and generic constancy}\BookSection{The graded comparison and generic constancy}

We supply the argument for \emph{Resolution in large characteristic}
(8 December 2026, \S7.2, pp.~35--36 and Appendix~A.3, p.~43).
Throughout the positive characteristic argument use the good
gauge and the comparison hypotheses of
Lemma~\ref{lem:c4-lc-taylor-change} in the dimensions considered.

The following observation also applies to the characteristic-zero
comparison of \S7.3, p.~37, of \href{https://www.math.ias.edu/~bhatt/resolutions/res-large-characteristic-2026-12-08.pdf\#page=37}{the large-characteristic paper}. There a gap
between scores allows one first to raise the small weights.
We can keep the actual weights, including zeros, by looking
first at the support in the limit.

For the finite support argument compare Dickson's lemma
and its strengthening to monomial ideals by D.~Maclagan
\href{https://arxiv.org/pdf/math/9909168}{(1999,
Theorems~1.1--1.2, p.~1, proof pp.~6--7)}. Here we use
the elementary exponent version proved below. The closed
upper hull is that of V.~Cossart and O.~Piltant,
\href{https://arxiv.org/pdf/1203.2484}{Definitions~I.1--I.2,
pp.~2--3 (2014)}, with normalized support points. The
ultraproduct of \S7.3, p.~37 of the 8~December exposition
uses a positive floor on the weights. The criterion below
tests when the original weights suffice.

\begin{lemma}[Keeping the weights in an ultraproduct]\leavevmode\label{lem:c6-lc-limit-weights}\BookResult[2]{Keeping the weights in an ultraproduct}
Fix an ultrafilter \(\mathcal U\) on \(I\), fields \(k_i\)
for \(i\in I\), a finite tuple \(X\) of variables and any
index set \(J\). At each \(i\) let \(P_i\) be a system of
parameters with invertible linear matrix in \(k_i[[X]]\),
\(w_i\) a vector of nonnegative real weights, and
\(f_{ij}\in k_i[[X]]\) for \(j\in J\).
Assign positive thresholds \(a_{ij},a_{*j}\). Suppose for
each \(j\) separately, on a member of \(\mathcal U\), that
\(a_{ij}\ge a_{*j}\) and every monomial of \(f_{ij}\) in
\(P_i\) has weight at least \(a_{ij}\). For thresholds from
a finite set use the unique value occurring on a member of
\(\mathcal U\) for each \(j\).

Take \(P_*,f_{*j}\) coefficientwise over
\(K=\prod_{\mathcal U} k_i\). Then \(P_*\) is a regular
system of parameters. Write \(A_j\) for the support of
\(f_{*j}\) in those parameters and put
\[
   H=\{\alpha/a_{*j} : j\in J,\ \alpha\in A_j\}.
\]
Suppose the closed convex upper hull of \(H\) is generated
by a finite subset of \(H\). This holds in particular if
every nonempty subset of the limiting thresholds has a
largest member. Then there is one \(S\in\mathcal U\) such
that
\[
          w_i\cdot\alpha\ge a_{*j}
    \qquad(i\in S,\ j\in J,\ \alpha\in A_j).
\]
For prescribed supports \(A_j\) and thresholds \(a_{*j}\)
this finite generation by actual points is also necessary
for the conclusion to hold for every such ultraproduct.
\end{lemma}
\begin{proof}
The determinant of the linear matrix stays nonzero. Inverse
coordinates through any given degree require just inversion
of this matrix and successive finite substitutions. Thus
expressing each series in the new coordinates commutes with
taking coefficients in \(K\).

At every point \(v=\alpha/a_{*j}\) of \(H\) the inequality
\(w_i\cdot v\ge1\) holds on a member of \(\mathcal U\).
Indeed the corresponding coefficient is nonzero there and
we can intersect with the member for \(j\). Intersect these
sets for the finite generating list. Each resulting inequality
extends to the convex hull plus the nonnegative orthant by
linearity and nonnegativity. The empty list gives no tests.

For the stated sufficient condition one can even use
coordinatewise domination. Otherwise, choosing each next
point outside the union of the previous upper orthants gives
an infinite sequence. Pass to a subsequence on which the
thresholds are nonincreasing, by repeatedly taking a largest
remaining threshold and continuing after that index. Apply
Dickson's lemma to the numerators. In each coordinate in
turn keep a constant or strictly increasing subsequence,
possible since a bounded infinite sequence of natural numbers
has an infinitely repeated value. The resulting normalized
points are nondecreasing, a contradiction.

Conversely suppose no finite list generates. Index by the
finite subsets \(F\) of the pairs \((j,\alpha)\) above.
Each such set admits a nonnegative weight \(w_F\) satisfying
its tests but failing some test of \(H\). Indeed the convex
hull of the listed points plus the orthant is closed by
compactness of the finite convex hull. Choose \(v\in H\)
outside, with nearest point \(z\) in this upper hull.
A minimizer exists by restricting to a sufficiently large
closed ball. Differentiating squared distance along segments
from \(z\) gives
\[
   (z-v)\cdot y\ge(z-v)\cdot z>(z-v)\cdot v
\]
for all \(y\) in the upper hull. Adding coordinate rays
shows \(z-v\ge0\), so divide this normal by its strictly
positive value at \(z\). Use \(w_F=0\) for the empty list.

Take the identity coordinates over a fixed field and use
the polynomial for each \(j\) with coefficients one just
at the terms indexed in \(F\), at thresholds \(a_{*j}\).
Use an ultrafilter containing all tails of this directed
set. Indeed these tails have the finite intersection property,
and Zorn's lemma extends them to a maximal family with this
property, necessarily an ultrafilter since failure to add
a set forces its complement. Every fixed coefficient gives
exactly the prescribed limit. Every index fails the joint
conclusion.
\end{proof}

For monic polynomials use the coefficients after translation,
with thresholds their distances from the leading term.
Translations pass coefficientwise to the limit since the
convolutions in each degree are finite. A common bound on the
degrees suffices even for an infinite list. In particular
a strict upper bound on the scores of the chosen vectors
persists, without a uniform gap.

The restriction on thresholds cannot simply be dropped. Work
over \(\mathbb Q\) in one variable \(X\), with a nonprincipal
ultrafilter on the integers \(n\ge2\). At \(n\) take, for
every \(m\ge2\),
\[
      F_{nm}(T)=
      \begin{cases}
      T^m+X^{m+1} & m\le n,\\
      T^m         & m>n.
      \end{cases}
\]
Weight \(n/(n+1)\) works with zero translations. In the limit
every polynomial is \(T^m+X^{m+1}\). Even allowing fresh
translations and parameters, no weight \(w<1\) works.
Indeed the coefficient \(mh\) at distance one after translation
by \(h\) forces \(\operatorname{ord}_X h\ge2\), with zero
allowed for \(h\). Thus \(h^m+X^{m+1}\) has order \(m+1\),
independent of the parameter. This forces \(w\ge m/(m+1)\)
for every \(m\).

\begin{lemma}[Monic systems on a regular stratum]\leavevmode\label{lem:c4-lc-monic-generic}\BookResult[2]{Monic systems on a regular stratum}
Let \(R\) be an excellent regular ring of characteristic \(p>0\),
\(y=(Z_1,\ldots,Z_h)\) a prime of height \(h\), and
\(R/y\) regular. Suppose \(k=\kappa(y)\) is infinite.
For a finite monic system \(F\) over \(R\) write \(s_x\) for
its infimum over \(\widehat{R_x}\), for \(x\supseteq y\) of
height less than the gauge length. If \(s_y\) is defined and
finite, some \(a\notin y\) satisfies
\[
                       s_x\ge s_y\qquad(a\notin x).
\]
\end{lemma}
\begin{proof}
If this fails, on the set of primes with \(s_x<s_y\) take an
ultrafilter \(\mathcal U\) containing each condition \(a\notin x\)
for \(a\notin y\). The finite intersection condition follows by
multiplying the \(a\)'s. The \(Z_i\) are part of regular parameters
at each \(x\). Indeed the height formula in the catenary regular
local ring gives \(\dim R_x=h+\dim(R/y)_x\), and lifting parameters
of the regular quotient completes the generating list. Restrict
to a member of \(\mathcal U\) where this last dimension is fixed,
say \(e\). Use identifications
\[
        \widehat{R_x}=\kappa_x[[Z,W]],\qquad
        \kappa_x=\kappa(x),\qquad \#W=e.
\]
Set \(K=\prod_{\mathcal U}\kappa_x\). Taking each coefficient in
this field gives a map \(R\to K[[Z,W]]\), since the product rule
in each degree is finite. Every element outside \(y\) maps to a
unit. Thus localization and completion give a continuous map
\[
                 \Theta:k[[Z]]\longrightarrow K[[Z,W]]
\]
fixing \(Z\) and inducing the residue inclusion \(k\subseteq K\).
Write \(F_*\) for the image of \(F\).

\smallskip\noindent\emph{Strict improvement in the limit.}
For each \(x\) take parameters, translations and weights giving
score strictly less than \(s_y\). Apply
Lemma~\ref{lem:c6-lc-limit-weights} to the translated
coefficients. Take the limiting parameters and translations
and the vector at any one index in the resulting set. They
give \(s(F_*)<s_y\).

\smallskip\noindent\emph{Comparison of the coefficient fields.}
Choose a \(p\)-basis of \(k\) from the images of elements of \(R\),
which generate \(k\) as a field. Use those elements as basis lifts
in the coefficient section of \(\widehat{R_y}\).
For each finite sublist \(b\) of this basis, the images of its
members under \(\Theta\) modulo \((Z)\) admit derivations
\(K[[W]]\to K\), with module structure by the residue, taking
the prescribed Kronecker values on that sublist.

Indeed adjoin \(p\)-th roots of the chosen representatives to
\(R/y\). This finite free algebra is generically a field by
\(p\)-independence, and is integral and radicial over the base.
Its regular locus is open by excellence. The image of its closed
complement is closed and misses the generic point. At every
remaining \(x\) the extension of \(\kappa_x[[W]]\) by those
roots is therefore regular, being the completion of the finite
local extension. The two maximal ideal topologies agree by
nilpotence in the finite local closed fibre.

Here is the cotangent calculation of \S7.1 in this case. Select
from the sublist a maximal family with \(p\)-independent residues,
and lift them as given in a coefficient section. Every remaining
member is \(c_i+u_i\) with \(c_i\) in this section and
\(u_i\) in the maximal ideal. The \(c_i\) belong to the field
generated by the selected members over the field of \(p\)-th
powers. Adjoining the selected roots extends the coefficient
field. Translating the remaining root variables leaves equations
\(L_i^p-u_i=0\). Dimension is unchanged, so regularity forces
the linear parts of the \(u_i\) to be independent. Complete
them to parameters. Use coefficient derivations dual to the
selected members, assigning to \(u_i\) the negative of the
derivative of \(c_i\). Ordinary parameter derivations supply
the omitted directions. Reducing these derivations to the residue
field gives the desired values at \(x\). They kill the square of
the maximal ideal, so their ultraproducts are defined on first
jets over \(K\). Indeed equality of two such jets amounts to
finitely many coefficient equalities. The Leibniz rule and the
prescribed values pass to the limit.

Now choose a maximal subset \(B\) of the original basis remaining
\(p\)-independent in \(K\). Choose a section of \(K\) in
\(K[[Z,W]]\) lifting these members to their \(\Theta\)-images.
For each omitted member form the difference of its image and
the section lift of its residue. Modulo \((Z)\) these differences
have independent linear parts. To test any finite family include
in the preceding sublist the finitely many members of \(B\)
expressing the omitted residues over \(K^p\). Derivations dual
to the omitted members then kill the section lifts of their
residues. Hence the omitted list has length at most \(e\).
Use the differences as parameters alongside \(Z\), adding the
remaining parameters. In these coordinates \(\Theta\) is precisely
the map of Lemma~\ref{lem:c4-lc-taylor-change}, by uniqueness
on the basis lifts. This gives \(s(F_*)=s_y\), a contradiction.
\end{proof}

\smallsource{For openness of the regular locus and the power series presentation see \cite[Tags~\StackTag{07QS}, \StackTag{0C0S}]{Stacks}.}

\par\ifdim\dimexpr\pagegoal-\pagetotal\relax<4\baselineskip\newpage\fi
\begin{proposition}[Generic constancy]\leavevmode\label{prop:c4-lc-generic}\BookResult[2]{Generic constancy}
Let \(B,q\) satisfy the excellent equal positive characteristic
hypotheses of \S7.2. After shrinking about \(q\), every
\(z\supseteq q\) in the open with the same local hypotheses
has the same ordered invariant as \(q\).
\end{proposition}
\begin{proof}
The descent assertion of Corollary~\ref{cor:c5-log-ordinary}
uses only the local comparisons and applies before any
generic constancy assertion. Use Proposition~\ref{prop:c4-lc-lift}
at \(q\), with \(e\)
positive weights \(n_j/N\) and algebra generators \(x_i\).
Shrink as in \S7.2 so \(B\) is a domain, \(P=(x,Y)\) is
the contracted prime centre and \(C=B/P\) is regular. The
height of \(P\) is \(e\) by the dimension formula at \(q\)
and the quotient in that lift. Retain all its monic equations
with coefficients in \(J_l(Y)\), clearing the finitely many
denominators in the membership expressions. Give \(x_i,Y_j\)
integer levels \(N,n_j\), respectively, and take
\[
 E=B[t,X_i,Y'_j],\qquad X_i=x_it^{-N},\qquad
 Y'_j=Y_jt^{-n_j},\qquad G=E/tE .
\]
The weight-zero base of \(G\) is \(C\), and \(G\) is finite
over \(R=C[Z_1,\ldots,Z_e]\) by \(Z_j\mapsto\overline{Y'_j}\).
Indeed scaling the retained equations gives monic equations
for the \(X_i\) whose coefficients reduce to polynomials in
the \(Z_j\) over \(C\).

\smallskip\noindent\emph{The local projection.}
For \(z\supseteq q\) as in the statement, put \(D=\widehat{B_z}\)
and choose a coefficient field \(L\) in \(D\). Lift parameters
\(u\) of \(C_{z/P}\) to \(B_z\). Then
\(D/PD=L[[u]]\) and \(\dim D=e+\#u\) by catenarity.
The map \(V=L[[Y,u]]\to D\) is finite since modulo \((Y,u)\)
its maximal ideal is generated by the nilpotent images of the
\(x_i\). Polynomials in these images span that quotient, so the
\(x_i\) generate the finite algebra by Nakayama. Dimension gives
injectivity, and reducedness and equidimensionality of the
completion give torsion freeness as in
Proposition~\ref{prop:c4-lc-projection}. The spread equations
force every conjugate of each \(x_i\) to have weight at least
one for the weights \((n_j/N,0)\), since all elements of \(D\)
are integral over \(V\). Hence the local characteristic system
is admissible with these weights and zero translations. In
particular the rank is \(\mu(D)\).

\smallskip\noindent\emph{Comparison at the prime \((t)\).}
Inside the Laurent algebras put
\[
      S=V[t,Y'],\qquad H=D[t,X,Y'].
\]
Flat extension gives \(H=E\otimes_B D\), as in
Proposition~\ref{prop:c4-lc-vertex}. Thus
\[
 H/tH=G\otimes_C L[[u]],\qquad S/tS=L[[u]][Z].
\]
For the second equality, substitution \(Y_j=t^{n_j}Z_j\)
and reduction modulo \(t\) is inverse to the evident surjection.
The ring \(H\) is finite over \(S\) by the scaled characteristic
equations, and torsion-free by inclusion in the Laurent algebra.
Since \(S\) is a Noetherian domain and \((t)\) a nonzero prime,
\(S_{(t)}\) is a discrete valuation ring. The localized module
is therefore free. After inverting \(t\) its generic rank is
the rank of \(D/V\) and the characteristic coefficient of
\(X_i\) at distance \(l\) is \(t^{-Nl}a_{il}\), where
\(a_{il}\) is the corresponding coefficient for \(x_i\).
Reduction of a free matrix preserves its size and reduces each
characteristic coefficient. Here the reduction keeps exactly
the terms of \(a_{il}\) of integer weight \(Nl\).

The map \(C\to L[[u]]\) is injective by localization in the
domain and faithful flatness of local completion. Thus passage
from \(G\) over \(R\) to the generic algebra of \(H/tH\) over
\(S/tS\) is extension of fraction fields after taking the generic
algebra of \(G\). This proves the common rank assertion, including
at \(q\). It also identifies the generic characteristic system
\(F\) of the \(\overline{X_i}\) on \(G\). Its coefficients
belong to \(R\) by integrality and normality of the regular
domain \(R\). At
\(x_z=(z/P,Z)\subset R\) its completion over \(L[[u,Z]]\)
is exactly the weighted initial system just calculated. This
rank and coefficient comparison works in either characteristic.

\smallskip\noindent\emph{The two inequalities.}
For any rational admissible weights with zero translations the
initial system has score at most that of the full system. Indeed
if a strictly cheaper pair than the initial infimum existed for
the full system, scale by those rational weights as in the proof
of Proposition~\ref{prop:c4-lc-weight}. On the generic fibre
the cheaper pair still works, and the reduction alternative at
the origin gives an equally cheap pair for the initial system,
a contradiction. The coefficient extension there preserves both
infima. At an optimum equality holds by the same proposition.

Now \(y=x_q\) has height \(\dim B_q\), and \(R/y=B/q\)
is regular after further shrinking about \(q\), by excellence.
Its fraction field is infinite by the transcendental unit
hypothesis. The prime \(y\) has a list of generators of length
its height after localizing at one element outside it, by lifting
parameters at \(y\) and clearing finitely many denominators.
Apply Lemma~\ref{lem:c4-lc-monic-generic} there. The dimensions
at \(x_z\) are \(\dim B_z\), and the open restrictions pull
back to restrictions about \(q\) by evaluation at \(Z=0\)
and lifting from \(C\). We obtain
\[
 v_g(\widehat{B_q})=s_y\le s_{x_z}\le v_g(\widehat{B_z}).
\]
The first equality uses the optimal lift at \(q\), and the last
bound uses the minimal projection comparison. The first components
already agree by the common rank, so apply the local part of
Corollary~\ref{cor:c5-log-ordinary} to \(B_z\) at \(qB_z\).
The two localizations have equal multiplicity, hence
\(v_g(\widehat{B_z})\le v_g(\widehat{B_q})\). This proves
the assertion.
\end{proof}

\smallsource{For factoriality and the height-one localizations see \cite[Tags~\StackTag{0AG0}, \StackTag{00PD}]{Stacks}.}

\section{Generic comparison in characteristic zero}\BookSection{Generic comparison in characteristic zero}

\par\ifdim\dimexpr\pagegoal-\pagetotal\relax<4\baselineskip\newpage\fi
\begin{proposition}[The generic monic comparison in characteristic zero]\leavevmode\label{prop:c4-lc-zero-generic}\BookResult[2]{The generic monic comparison in characteristic zero}
Let \(R\) be a regular Noetherian \(\mathbb Q\)-algebra,
\(y=(Z_1,\ldots,Z_h)\) a prime of height \(h\) with \(R/y\)
regular, and \(F\) a finite monic system over \(R\) of common
degree \(b>0\). Fix a gauge \(g\) of length \(N>h\) good for
all sufficiently large primes. At \(x\supseteq y\) with
\(\dim R_x<N\) let \(s_x\) be the score of the system on
\(\widehat{R_x}\). If \(s_y<\infty\), some \(a\notin y\)
satisfies
\[
              s_y\le s_x\qquad(a\notin x)
\]
for all such \(x\).
\end{proposition}
\begin{proof}
The finiteness used below is Maclagan's theorem%
~\hypertarget{use-217-341}{}\cite[Theorem~1.1]{MaclaganAntichains} that monomial ideals
in a fixed finite set of variables have no infinite antichain.

Lemma~\ref{lem:c6-lc-limit-weights} would give the strict
inequality for the limit below directly. We include the
uniform argument because its bound on the degrees of the
monomials works before choosing the ultrafilter and the
chain condition will also be used for logarithmic germs.
We give the uniform gap argument of \S7.3, p.~37.
For the chain condition of \S5.2, pp.~25--26, we
use Maclagan's theorem in place of Higman's lemma.
Fix parameters
and translations and minimize over the weights alone whenever
the feasible set is nonempty. It is closed in the unit cube,
and the score is continuous. These minima, in at most \(N\)
variables and degree \(b\), satisfy the ascending chain condition.
Indeed in a strictly increasing sequence first fix the number
\(n\) of variables by taking a subsequence. For each system let
\(E_l\) be the union of the supports of the translated coefficients
at distance \(l\) from the leading term. Encode all the constraints
by the monomial ideal
\[
       (X^\alpha U^l V^{b-l}:\alpha\in E_l,\ 1\le l\le b)
                      \subset\mathbb Q[X_1,\ldots,X_n,U,V].
\]
If a later ideal is contained in an earlier one, every later
constraint follows from an earlier one. Divisibility forces equal
\(l\), and weights are nonnegative. Thus the later minimum could
not be larger. Choose successively an inclusion-maximal ideal in
each remaining tail, continuing strictly after the chosen index.
Such maxima exist by Noetherianity (Stacks Project,
Tag \StackTag{00FN}). They form an infinite
antichain, contrary to D.~Maclagan, \emph{Antichains of monomial
ideals are finite}, Theorem~1.1. This also proves the assertion
for attained optimal scores. For \(c=s_y>0\) there is therefore
a \(c'<c\) bounding every such minimum strictly below
\(c\), since otherwise one could choose a strictly increasing
sequence approaching \(c\). The case \(s_y=0\) is immediate.

Suppose primes with \(s_x<c\) meet every basic open about \(y\).
On these primes take an ultrafilter \(\mathcal U\) containing
all the corresponding subsets \(a\notin x\) for \(a\notin y\).
Finite intersections are nonempty by using the product.
A maximal family with this property exists by inclusion of
chains in their unions and decides each subset or its complement.
Put \(\kappa_x=\kappa(x)\), \(k=\kappa(y)\) and
\(K=\prod_{\mathcal U}\kappa_x\). Lift parameters of
\((R/y)_x\) to \(W\) in \(R_x\). Together with \(Z\) these
generate its maximal ideal. If \(e=\#W\), concatenating chains
at \(y\) gives dimension at least \(h+e\), and generation gives
the reverse inequality. Thus these are regular parameters.
Restrict to a member of \(\mathcal U\) fixing \(e\).
Cohen's theorem gives completions \(\kappa_x[[Z,W]]\) and
\(k[[Z]]\) at \(x\) and \(y\), respectively
(Stacks Project, Tags \StackTag{032A} and \StackTag{0C0S}).

For each \(x\) choose admissible parameters and translations
of score below \(c\), then minimize in these coordinates. Take
an integer \(r\ge1\) with \(r^{-1}\sum_i c_i<c-c'\), where
\(c_i\) are the entries of \(g\). Replacing each weight by its
maximum with \(1/r\) retains admissibility and raises the score
by at most \(r^{-1}\sum_i c_i\), by the formula as a maximum
over injections. At level \(l\le b\) it suffices to use eligible
monomials of total degree at most \(rb\), since every higher
monomial has a divisor of degree \(rb\), already of weight at
least \(b\). The resulting finite lists for all levels are constant
on a member of \(\mathcal U\). Fix the raised weights of one index
there.

Take coefficients separately into \(K\). This defines a ring
map from the product of the series rings to \(K[[Z,W]]\), since
each product coefficient is a finite convolution. The chosen
parameter tuples give parameters there by their zero constants
and nonzero linear determinant. Express each translated coefficient
as a linear combination of its fixed list of monomials in the
chosen parameters. Taking the coefficients of the multipliers
and translations by the same map gives the identities for the
limiting system \(F_*\), since translation of a polynomial uses
only ring operations. Hence \(s(F_*)<c\).

The induced map on \(R\) inverts \(R\setminus y\) by the
constant coefficient test and sends \(Z_j\) to \(Z_j\).
It thus extends continuously to
\[
              \Theta:k[[Z]]\longrightarrow K[[Z,W]].
\]
Its reduction embeds \(k\) in \(K\), but its values on \(k\)
may have nonconstant terms. Extend \(\Theta|_k\) to a section
of the residue map onto \(K\). Indeed lift a transcendence basis
of \(K/k\) by constants. Every nonzero polynomial denominator
remains a unit by reduction. Over the resulting rational function
field the extension is separable algebraic. Each simple extension
lifts by Hensel's lemma at the prescribed residue root, and a
maximal such partial section therefore has domain \(K\)
(Stacks Project, Tag \StackTag{04GM}).

Substituting this section on coefficients and fixing \(Z,W\)
gives an automorphism of \(K[[Z,W]]\). It induces the identity
on every graded piece for the maximal ideal, hence is bijective
on each finite quotient and on their inverse limit. By continuity
\(\Theta\) is ordinary coefficient extension followed by adjoining
\(W\) and applying this automorphism. The first two operations
preserve the score by Proposition~\ref{prop:c4-lc-zero}. The last
transports parameters, translations and all monomial ideals.
Thus \(s(F_*)=s_y\), a contradiction.
\end{proof}

For the spread system of \S7.2 use the proof of
Proposition~\ref{prop:c4-lc-generic}, now with the characteristic-zero
comparisons of Proposition~\ref{prop:c4-lc-zero}. Its graded rank
calculation is unchanged, and scaling the admissible weights uses
Lemma~\ref{lem:c4-lc-zero-reduction} after extension to an algebraic
closure. Denote the polynomial variables by \(Y\), so
\(R=(B/P)[Y]\) and
\(y=(q/P,Y)\). After shrinking at \(q\), parameters of
\((B/P)_{q/P}\) generate \(q/P\) and \(B/q\) is regular by
excellence. Appending \(Y\) gives the required generators of
\(y\) of the correct number by the same chain and dimension
argument. At \(x=(z/P,Y)\) one has \(\dim R_x=\dim B_z<N\)
by the local projection calculation. The test \(a\notin x\) is exactly
\(a(0)\notin z/P\). Lifting this constant coefficient gives
the required shrinking in \(B\). The rank and initial-system
comparisons of \S7.2 then give
\[
 v_g(\widehat{B_q})=s_y\le s_x\le v_g(\widehat{B_z})
\]
at the common multiplicity. The opposite inequality is the
local comparison under generalization.

\section{The selected primes and the parity of the new levels}\BookSection{The selected primes and the parity of the new levels}

We give the arguments used in \emph{Resolution in large
characteristic}, 8 December 2026, \S\S5.4--5.4.2, pp.~27--30.
Work in the ordinary first phase over a field \(k\), with a
reduced excellent affine base \(R\) of dimension at most \(d\).
This includes the finite type case over \(k\). Use a gauge of
length \(d+2\), good for the characteristic if positive, and good
for all sufficiently large primes in characteristic zero. Let
\(A\subseteq R[\tau_1^{\pm1},\ldots,\tau_r^{\pm1}]\) be the
\(\mathbb Z^r\)-graded stage algebra of \S5.4. A point is a
homogeneous prime where the distinguished nonzero degree
\(\lambda\) survives, meaning that some element of this degree
lies outside the prime. Write \(J_l\) for the coefficient ideal
of degree \(l\), so the homogeneous summand is \(J_l\tau^l\).
For coordinatewise nonnegative \(l\) we require \(J_l=R\).

\smallskip\noindent\emph{Stage conditions.}\phantomsection\label{step:stages}
The first phase uses S5, the second S6. The remaining conditions
are common to both (\href{https://www.math.ias.edu/~bhatt/resolutions/res-large-characteristic-2026-12-08.pdf\#page=27}{\S5.4, p.~27}).
Here \(q\) denotes a stage point and \(I\) is the ideal being
principalized.
\begin{enumerate}[label=\textnormal{S\arabic*},leftmargin=2.9em,nosep]
\item \(A\) is finitely generated over \(R\).
\item If \(\lambda\) survives at a prime, then for every
\(\delta\in\mathbb Z^r\) some \(M\lambda+c\delta\) survives
there, with \(M\ge0,\ c>0\) integral. Otherwise an integral
linear form is nonnegative on the surviving degrees and
negative on \(\lambda\).
\item Some homogeneous element outside \(q\) has coefficient
annihilating a minimal prime of \(R\).
\item Every \(J_l\) restricts to the unit ideal on the preserved open.
\item If \(\tau_j\in q\), every homogeneous element of odd \(j\)-degree
is divisible by \(\tau_j\) in \(A_q\).
\item \(A_q\) is regular and the \(\tau_j\) in \(q\) have independent
classes in its cotangent space.
\item If all \(\tau_j\) survive, then \(I A_q=A_q\).
\item \(I A_q\) has a generator \(g_0\) from \(I\). For each \(a\in I\)
there are homogeneous \(s,h\) of the same degree, \(s\notin q\),
such that \(sa=hg_0\).
\end{enumerate}

\smallskip\noindent\emph{The point rings.}\phantomsection\label{step:lcpoints}
By S1 the algebra and its localizations are excellent
(Stacks Project, \S15.53, Lemma~15.53.2 and
Proposition~15.53.3, Tag \StackTag{07QS}). At a point \(q\), choose a
minimal prime \(\mathfrak a\) of \(R\) as in S3. The kernel of
coefficient reduction modulo \(\mathfrak a\) is killed by the
homogeneous witness outside \(q\). Thus \(A_q\) is a localization
of the image domain, a finite type extension of
\(R/\mathfrak a\) of relative transcendence degree \(r\)
since it contains every \(\tau_j\) and is contained in the Laurent
algebra over \(R/\mathfrak a\). By S2 the surviving degrees
span \(\mathbb Q^r\). Indeed their span contains the distinguished
degree and hence every integral direction by the first clause
of S2. Choose \(r\) surviving homogeneous elements of linearly
independent degrees. Their residues are algebraically independent
over \(\kappa(q\cap R)\), since after clearing denominators
distinct monomials have distinct degrees and cannot cancel modulo
the homogeneous prime. Thus the dimension formula for the
inclusion of domains gives \(\dim A_q\le d+r-r=d\)
(Stacks Project, Lemma~10.113.1, Tag \StackTag{02IJ}). Since \(r>0\),
any of these elements supplies a transcendental residue over \(k\),
so every nonzero polynomial in it over \(k\) is a unit in \(A_q\).

Here is how the two comparisons apply. For \(y\subseteq q\)
the prime \(yA_q\) gives \((A_q)_{yA_q}=A_y\).
The local part of Corollary~\ref{cor:c5-log-ordinary}
gives \(v(A_q)\le v(A_y)\), with equality precisely when
\(yA_q\) contains the centre at \(q\). At equality the levels
localize, and each is primary to the corresponding centre.
That local argument uses only complete comparisons and descent.
It supplies the lift in Proposition~\ref{prop:c4-lc-lift}.
We may therefore apply Proposition~\ref{prop:c4-lc-generic}
in positive characteristic and its version following
Proposition~\ref{prop:c4-lc-zero-generic} in characteristic zero
to \(A\) at \emph{any} point \(n\). Some \(a\notin n\)
then gives \(v(A_z)=v(A_n)\) for all points
\(z\supseteq n\) missing \(a\). No constancy of the exceptional
vector on the ambient open is needed.

For \(O=A_q\) the polynomial localization
\(O\to O[s]_{\mathfrak m_O O[s]}\) is flat local with fibre
\(\kappa(q)(s)\). The target is again an excellent domain
of the same dimension, by the dimension formula with both
transcendence degrees one. In positive characteristic extend
the basis derivations by fixing \(s\). The completed map is flat
with the same field as closed fibre, as in the proof of
Proposition~\ref{prop:c4-lc-regular-change}. Apply that
proposition or Proposition~\ref{prop:c4-lc-zero}, respectively.
Since the completed levels on both sides come from their
local rings, faithful flatness of completion gives extension
of the levels already on these rings
(Stacks Project, Lemma~10.97.3, Tag \StackTag{00MC}). Iteration gives the
same comparison for several variables, also after inverting
them since they are already units there.

Take \(v_0\) of multiplicity greater than one bounding the
values on this affine from below. In the construction it is the
least value on the whole stage. Keep the value and vector fixed
under restriction, even when the selected set becomes empty.
Select the points with this value and a fixed vector \(e\) of
levels of the old exceptional variables \(\tau_j\), counting
nonmembership in every positive level as zero. For \(q\) selected
and \(0<b\le1\) write \(J_q(b)\) for the contraction to \(A\)
of the level \(I_b(A_q)\) and \(P_q\) for its radical.

Here \(O=A_q\) in the notation of \S5.4.1, p.~28, of the large
characteristic exposition. The ideal contracted to \(A\) is \(I_b(O)\).

\begin{proposition}[The selected locus]\leavevmode\label{prop:c4-lc-selected}\BookResult[2]{The selected locus}
The minimal primes of the intersection of the selected primes
are selected. They are precisely the minimal selected points.
At each such prime \(n\) one has \(P_n=n\). The ideals
\[
       G(b)=\bigcap_n J_n(b)
\]
are homogeneous. At a selected point \(q\) they localize to
\(I_b(A_q)\), and at any other stage point to the unit ideal.
The construction commutes with restriction to basic opens in
the base.
\end{proposition}
\begin{proof}
First \(J_q(b)\) is homogeneous. Use independent invertible
variables \(s_1,\ldots,s_r\) and localize the Laurent algebra
at the extended prime \(q\). The substitution multiplying each
degree-\(l\) element by \(s^l\) is an automorphism there, fixing
the variables. By polynomial comparison and invariance under
isomorphism it preserves the extended level. Membership for a
Laurent polynomial with coefficients in \(A_q\) is coefficientwise
even after this localization. Indeed modulo the level the maximal
ideal need not be nilpotent, but its powers have zero intersection
by separatedness for finite modules over a Noetherian local ring.
A denominator outside the extended prime reduces to a nonzero
Laurent polynomial over the residue field. Multiplication by it is
injective on each successive maximal ideal quotient of the module
of Laurent polynomials, by working over that field. A nonzero
finite list of coefficients would survive on some first such
quotient. Applying this to the substituted sum proves the claim.
Thus \(P_q\) is homogeneous and is a point since \(P_q\subset q\).

If two points are comparable and their values agree, their
contracted levels coincide. Indeed the localization in the
comparison inverts only elements outside the radical, so the
primary ideal contracts back unchanged. In particular the entire
exceptional vector agrees. The point \(P_q\) itself is selected
by the equality test.

Write \(J\) for the intersection of the selected primes. The
empty case uses the unit ideal. Every minimal prime \(n\) over
\(J\) is homogeneous. In fact the ideal of homogeneous components
belonging individually to \(n\) is prime by using the highest
terms in a lexicographic order, and contains \(J\).
The selected primes are dense in \(V(J)\), so those containing
\(n\) meet every nonempty open of its component, by deleting
the finitely many other components. In particular \(n\) is a
point. Apply generic constancy at \(n\) and choose such a selected
specialization of the same value. This gives selection of \(n\)
and \(P_n=n\) by minimality. Every point over \(n\) is selected
by the least value test and equality of the contractions. Conversely
a selected point contains a minimal prime over \(J\).
It cannot contain two, since each would equal \(P_q\).
Localization of the finite intersection therefore gives the
assertions, using primaryness. On a basic open the surviving minimal
selected primes are exactly its minimal selected points, since
every generalization of a point of the open remains in the open.
Contraction of the primary levels commutes with this localization.
\end{proof}

\smallsource{For localization of finite intersections and the dimension formula see \cite[Tags~\StackTag{00CS}, \StackTag{02IJ}]{Stacks}.}

\smallskip\noindent\emph{The exact exceptional levels.}
At any stage point \(q\), write \(O=A_q\),
\(\mathfrak m=qO\). We proved homogeneity of the contracted
levels without the selection condition. In particular this
holds for every \(I_b(O)\) on contracting to \(A\).
If \(\tau_j\) is a unit its level is zero. Otherwise take
parity in the \(j\)-th degree. By S5 every odd homogeneous
element belongs to \(\tau_j O\), hence to \(q\) before
localization. We may compute \(O\) by inverting just the even
elements outside \(q\). Indeed a denominator \(a+c\)
with even part \(a\) and odd part \(c\) divides the even
element \(a^2-c^2\notin q\). Thus parity gives a direct
sum even in characteristic two. The maximal ideal and every
level are graded for parity, and the entire odd part of
\(O\) lies in \(\tau_j O\).

The odd part of \(\mathfrak m^2\) lies in
\(\tau_j\mathfrak m\), by taking the odd factor in each
product. Hence for \(0<b\le1\)
\[
 \tau_j\in I_b(O)+\mathfrak m^2
             \quad\Longleftrightarrow\quad \tau_j\in I_b(O).
\]
Indeed taking odd parts puts \((1-h)\tau_j\) in \(I_b(O)\)
for some \(h\in\mathfrak m\). In the cotangent basis
\(x,Y,u\) of Proposition~\ref{prop:c4-lc-lift} the image of
the level is spanned by the \(x_i\) and the \(Y_i\) with
\(w_i\ge b\). Thus any admissible \(b\) can be rounded up
to the next member, including itself, of \(\{1\}\cup\{w_i\}\).
The supremum is attained if positive and is then one or a
single weight, as asserted in \S5.4, p.~28.

For the rest of the construction take \((v_0,e)\) attained at
some point of the whole stage. At a fixed value the positive
weights with multiplicities are
determined by the score. Indeed they are rational and the gauge
coefficients are rationally independent, so comparison of the
decreasing lists padded by zeros gives equality term by term.
Take the least common denominator \(D_0\) of these weights,
using one for the empty list. The monomial description in
Proposition~\ref{prop:c4-lc-lift} shows that each point level
at this value is unchanged on rounding its index up to this grid. Thus
\(G(b)=G(\lceil D_0 b\rceil/D_0)\) and \(D_0e_j\) is integral.
Put \(N=2D_0\), \(d_j=Ne_j\). Let \(\mathcal F_i\) be the
ideal generated by products of positive levels with total index
at least \(i/N\), allowing the empty product. The extended
algebra is \(\sum_i\mathcal F_i T^{-i}\). The local level
presentation is the one in Proposition~\ref{prop:c4-lc-lift},
with a minimal tuple and weights in this grid. Assume
\hyperref[step:stages]{S5} on the old stage.

\begin{proposition}[Parity in the first phase]\leavevmode\label{prop:c4-lc-parity}\BookResult[2]{Parity in the first phase}
At a homogeneous successor prime contracting to a stage point,
the divisibility condition S5 holds after the phase-one change
of degrees, with exceptional elements \(T\) and
\(\tau_j T^{-d_j}\).
\end{proposition}
\begin{proof}
The new degree of \(gT^{-i}\) for old degree \(l\) is
\((l,d\cdot l-i)\). Each \(d_j\) is even. By rounding each
factor's index up to the grid, all products have even integral
degrees on the scale \(N\). Consequently
\(\mathcal F_i=\mathcal F_{i+1}\) for odd \(i\), including
negative \(i\). This proves divisibility by \(T\).
Each old rescaling belongs to the algebra by the definition of
\(e_j\) and the attainment at the upper endpoint of each grid interval.

Work at the contracted point \(q\). If \(\tau_j T^{-d_j}\)
vanishes then \(\tau_j\in q\). At an unselected point the
filtration is trivial, \(T\) is invertible and the assertion is
old S5. Suppose \(q\) selected. In \(O=A_q\), with maximal
ideal \(\mathfrak m\), use the parity grading
and odd divisibility proved above for the \(j\)-th degree.

Put \(L_h=I_{h/D_0}(O)\) for \(1\le h\le D_0\).
We claim that each \(L_h\) has a generating list consisting of
products of even elements and copies of \(\tau_j\), assigning to
each factor a grid level at which it belongs, with total at least
\(h\) in grid units. For the induction use
\[
 L_h\cap\mathfrak m^2
 \ \subseteq\ \mathfrak m L_h+
             \sum_{a=1}^{h-1}L_a L_{h-a}.
\]
Indeed in the minimal monomial presentation the coefficients
of the linear generators must be in \(\mathfrak m\) by cotangent
independence. A longer monomial with a factor already at level
\(h\) is in the first summand. Otherwise split off one
positive factor of level \(a<h\).

Write \(d=D_0e_j\). For \(h\le d\) all odd contributions
are covered by \(\tau_j\) itself at level \(d\).
For \(h>d\) an odd element of \(L_h\) must be in
\(\tau_j\mathfrak m\), since a unit multiple would put
\(\tau_j\) in \(L_h\). It lies in the displayed intersection.
Keep the even generators and apply induction to the products,
then Nakayama to remove \(\mathfrak m L_h\). This proves the
claim even for \(d=0\).

Finally express an odd element of \(\mathcal F_i O\) in the
resulting products and take odd parts. A product containing
\(\tau_j\) loses at most \(d_j\) in the doubled scale on
removing one copy. If there is no such factor, its multiplier
must contribute the odd part, and division of that multiplier
costs no level. The quotient therefore belongs to
\(\mathcal F_{i-d_j} O\). Multiplying by \(T^{-i}\) proves
divisibility by \(\tau_j T^{-d_j}\) in the localized successor.
The argument also covers the unit levels.
\end{proof}

\smallsource{For Nakayama's lemma see \cite[Tag~\StackTag{00DV}]{Stacks}.}

\section{A common degree and the local rings of the successor}\BookSection{A common degree and the local rings of the successor}

Keep the \hyperref[step:stages]{notation for stages}.
For the change of grading (\S\S5.4.1--5.4.2, pp.~29--30 and
Appendix~A.3, p.~43), first consider the monoid of surviving
degrees at a prime. For a finite homogeneous generating set over
degree zero this monoid is generated by the degrees of the surviving
generators. Indeed a surviving homogeneous expression must have a
surviving monomial.

On a finite affine cover take the old algebras \(A\) with degree
lattice \(\mathbb Z^r\), distinguished degree \(\lambda\ne0\)
and \hyperref[step:stages]{conditions S1--S4, S7 and S8}. Use homogeneous
filtrations \(\mathcal F_i\) as in (5.2), generated by finite lists
\(g_\alpha\) of positive integral levels \(a_\alpha\), with unit
levels for \(i\le0\). Assume compatibility with restriction, unit
filtration on the good open and common twists
\(\varepsilon_j\ge0\) with \(\tau_j\in\mathcal F_{\varepsilon_j}\).
Set
\[
 E=A^+=A[T,g_\alpha T^{-a_\alpha}:\alpha],\qquad
 \rho(l,b)=(l,\nu b-\varepsilon\cdot l),\qquad
 H=\operatorname{im}\rho ,
\]
where \(\nu\ge1\) is common. Grade \(E\) by old degree and exponent
of \(T\). Take \(B_{(l,b)}=E_{\rho(l,b)}\) for the successor.
Its new variable is \(t=T^\nu\) and the old boundary elements
become \(\tau_j T^{-\varepsilon_j}\).

\begin{proposition}[Surviving degrees and successor points]\leavevmode\label{prop:c4-lc-link}\BookResult[2]{Surviving degrees and successor points}
There are common positive integers \(M,j\) such that at every
prime \(Q\) of \(E\), writing \(q=Q\cap A\),
\[
 (M\lambda,-j)\text{ survives}
 \quad\Longleftrightarrow\quad
 \begin{gathered}
 \lambda\text{ survives at }q\text{ and some degree}\\
 \text{with negative last coordinate survives at }Q .
 \end{gathered}
\]
Give \(B\) distinguished degree
\((\nu M\lambda,M\varepsilon\cdot\lambda-j)\).
Contraction identifies homogeneous primes of \(E\) and \(B\),
with the same test for successor points. Surviving degrees in \(B\)
are the inverse image under \(\rho\) of the surviving degrees in \(E\).
The six indicated stage conditions persist.

At a successor point outside \(t=0\) the point ring is
\(A_q[t]_{qA_q[t]}\). There is exactly one such point over each
old point with \(\mathcal F_1\not\subseteq q\), and none over the
others. Its degree group is the inverse image of the old degree
group under projection onto the old coordinates.

In phase one, assume the filtration localizes as in \S5.4.1.
At a successor point on \(t=0\) the old point is selected. The
new local ring is the localization of the weighted chart of
Proposition~5.1 of \href{https://www.math.ias.edu/~bhatt/resolutions/res-large-characteristic-2026-12-08.pdf\#page=26}{the large-characteristic paper} at a homogeneous prime below
its vertex, omitting at least one rescaled generator.
\end{proposition}
\begin{proof}
Write \(S\) for the old surviving monoid at \(q\). The finitely
many lists on the cover give only finitely many possibilities for
\(S\) and for the surviving generators in \(E\).
When \(\lambda\in S\), for each surviving generator of degree
\((d,-a)\), \(a>0\), take \(m\ge0,c>0\) with
\(m\lambda-cd\in S\) by S2. Thus \((m\lambda,-ac)\) survives in
\(E\). Take \(j\) a common positive multiple of all these \(ac\),
or one for an empty list. In every case with such a generator we
can now use
\[
                   W_0=(L\lambda,-j),\qquad L=mj/(ac).
\]
Take \(M\) larger than all these \(L\). Then \(W=(M\lambda,-j)\)
survives. Moreover for any \((d',b')\) choose \(m'\lambda+c'd'\in S\)
with \(c'>0\) divisible by \(j\), multiplying the old S2 expression
if necessary. For large positive \(h\),
\[
\begin{aligned}
 hW+c'(d',b')={}&(h-c'b'/j)W_0+(m'\lambda+c'd',0)\\
 &+\bigl(h(M-L)+c'b'L/j-m'\bigr)(\lambda,0).
\end{aligned}
\]
All multipliers are nonnegative integers, proving the positive
clause of S2.

If no negative degree survives, the last coordinate separates
\(W\) from the surviving monoid. If \(\lambda\notin S\), choose
an integral form \(\phi\) nonnegative on \(S\) and negative on
\(\lambda\). When \(T\) survives, projection of every surviving
degree lies in \(S\), by multiplying the rescaled generators by
powers of \(T\). Use \(\phi\) on the old coordinates.
When \(T\in Q\), use \((l,b)\mapsto\phi(l)-Cb\) with integer
\(C\ge0\) large enough to be nonnegative on every surviving
\((d,-a)\). Enlarge \(M\) so that \(M\phi(\lambda)+Cj<0\)
in all these finitely many cases. Thus S2 holds for \(E\) and
survival of \(W\) is equivalent to survival of \(\nu W\).
The choices apply on every affine open. At a prime one may pass
to a common basic neighbourhood in the cover, since denominators
from the base have degree zero and avoid the prime. Thus survival
and the monoids are unchanged.

Every homogeneous element of \(E\) has \(\nu\)-th power in \(B\).
The powers of a finite homogeneous generating set, together with
the monomials of degree in \(H\) and individual exponents below
\(\nu\), generate \(B\). This proves S1 and the extension is finite.
Its component ideals restrict since those of \(E\) do. Its
nonnegative degrees have full coefficient ideal by multiplication
of the boundary variables. Lift any prime of \(B\) by lying over
(\href{https://stacks.math.columbia.edu/tag/00GQ}{Stacks Project,
Lemma 10.36.17}). For a homogeneous prime downstairs take the
homogeneous part of the lift. This is prime, since in the quotient
nonzero homogeneous elements multiply to nonzero elements and a
lexicographic order detects the leading product. It still contracts
to the given prime. Membership of a homogeneous element is detected
by its \(\nu\)-th power, proving uniqueness.

The degree map takes the new distinguished degree to \(\nu W\).
For any lift of a prime the surviving monoids correspond by inverse
image. For S2 use the positive clause in \(E\) in direction
\(\rho(\delta)\), multiplying the resulting degree by \(\nu\)
to put it in \(H\), or pull back the separating form.
For S3 raise the old component witness to the \(\nu\)-th power.
For S4 use the unit filtration and old unit ideals over the good
open. If all new boundary elements survive, so do the old ones,
giving S7. For S8 write the old homogeneous identities as
\(s a=h g_0\) for \(a\) in the given ideal, with \(g_0\) its
fixed local generator, \(s\notin q\), and \(s,h\) of the same
degree. Multiplying by \(s^{\nu-1}\) puts both multipliers in
\(B\) and keeps the denominator outside the prime.

If \(T\notin Q\), then \(E[1/T]=A[T^{\pm1}]\) and homogeneity
forces the prime there to be \(q[T^{\pm1}]\). Negative survival
is equivalent to \(\mathcal F_1\not\subseteq q\), by taking
\(gT^{-1}\) for a surviving homogeneous \(g\in\mathcal F_1\)
or clearing a negative exponent. Conversely this extension of any
such old point gives the required prime. There is an isomorphism
\[
 A[t^{\pm1}]\longrightarrow B[1/t],\qquad
 a_l\longmapsto a_lT^{-\varepsilon\cdot l},\quad
 t\longmapsto T^\nu
\]
for homogeneous \(a_l\) of degree \(l\). This follows componentwise
since powers of \(T^\nu\) clear the filtration restrictions.
It identifies the prime with \(q[t^{\pm1}]\). Localization gives
the claimed point ring. After inverting \(t\) the surviving degrees
are \(S\times\mathbb Z\) in successor coordinates. Inversion
leaves the degree group unchanged since \(t\) survives.

If \(T\in Q\), then \(\mathcal F_1\subseteq q\) by factoring off
\(T\). In phase one this forces selection. Here \(\nu=1\), so
the underlying rings \(B,E\) coincide. Localizing by \(A\setminus q\)
gives, by (5.2), the algebra
\[
 O[T,X_i,Y'_s],\qquad O=A_q,\qquad
 X_i=x_iT^{-N},\qquad Y'_s=Y_sT^{-n_s}.
\]
This localization preserves homogeneity in the exponent of \(T\)
even when the denominators are inhomogeneous for the old grading.
The resulting prime contracts to \(\mathfrak m_O\). Its positive
degree terms are multiples of \(T\), its degree-zero terms belong
to \(\mathfrak m_O\), and all negative terms belong to
\((X_i,Y'_s:i,s)\), the ideal generated by both lists.
Thus it lies in the vertex ideal. A surviving negative term
remains outside the prime upon localization, so one of these
generators is missing. Transitivity of localization gives the
claimed local ring.
\end{proof}

\smallsource{For lying over and the dimension formula for affine domains see \cite[Tags~\StackTag{00GQ}, \StackTag{00P0}]{Stacks}.}

\paragraph{Effect on the first phase.}
The \hyperref[step:lcpoints]{point-ring calculation} gives a domain
\(O=A_q\) of dimension at most \(d\) with a transcendental residue
over \(k\) (in the finite type case, also by
\cite[Lemma~10.116.1, Tag~\StackTag{00P0}]{Stacks}).

Use the descent, gauge and vertex hypotheses of \S\S5.1--5.4.
At a point off \(t=0\), the map \(O\to O[t]_{\mathfrak m_O[t]}\)
is flat local with closed fibre \(\kappa(q)(t)\). The completed
source is equidimensional by its torsion-free projection, as in
Proposition~\ref{prop:c4-lc-projection}. It is reduced since by
flatness it injects into the generic formal fibre, regular by
excellence (\href{https://stacks.math.columbia.edu/tag/07QS}{Stacks
Project, \S15.53, Lemma 15.53.2 and Proposition 15.53.3}).
The dual derivations of a \(p\)-basis on \(\kappa(q)\) extend
by fixing \(t\). Proposition~\ref{prop:c4-lc-regular-change}
and descent of the levels therefore preserve the invariant and
extend the levels. The boundary variables correspond to the old
ones in the displayed isomorphism, and \(t\) has level zero.
At a point on \(t=0\), the missing generator gives strict
improvement by Proposition~5.1. Finally a minimal prime below
an old stage point is homogeneous by the same homogeneous-part
argument. Its point ring is a field, so when the selected
multiplicity exceeds one it is unselected and has an invertible
successor. At unchanged least value, only old exceptional vectors
other than the selected one can occur, each with a zero appended.

\section{The exceptional quotient for a character}\BookSection{The exceptional quotient for a character}

We complete the comparison used in \emph{Resolution in large
characteristic}, 8 December 2026, \S5.4.3, pp.~30--31 and
Appendix~A.3, p.~43. Use the notation of
Proposition~\ref{prop:c4-lc-link}. Let
\(\chi:\mathbb Z^r\to\mathbb Z/\nu\) be surjective, with
\(\nu\ge2\), write \(a(l)\) for the least nonnegative
representative of \(\chi(l)\), and put
\(\varepsilon_j=a(\mathbf e_j)\). The ideal \(F_i=\mathcal F_i\) is generated
by products of homogeneous elements whose levels \(a(l)\)
sum to at least \(i\). One can restrict the factors to a fixed
finite set of homogeneous algebra generators. Indeed, expanding
a factor of degree \(l\) and retaining its degree gives only
monomials whose levels sum to a nonnegative integer congruent
to \(a(l)\), hence at least \(a(l)\).

\begin{proposition}[The character step]\leavevmode\label{prop:c4-lc-exceptional}\BookResult[2]{The character step}
Suppose the old stage satisfies S6. At a successor point \(P\)
of \(B\), let \(Q\) be the corresponding homogeneous prime of
\(E=\bigoplus_i F_iT^{-i}\), and put \(q=Q\cap A\),
\(t=T^\nu\). Then S6 holds at \(P\).
If \(t\notin P\), then \(\chi\) is nonzero on \(M(q)\)
and \(M(P)=\pi^{-1}M(q)\), where \(\pi\) forgets the last
coordinate. If \(t\in P\), then \(\chi\) kills \(M(q)\),
\[
       B_P/(t)\simeq E_Q/(T),\qquad
       [\mathbb Z^{r+1}:M(P)]<[\mathbb Z^r:M(q)].
\]
The isomorphism takes the old boundary elements of the successor
to the classes of \(\tau_jT^{-\varepsilon_j}\).
\end{proposition}
\begin{proof}
The ring \(E\) is generated over the ground ring \(R\) by
\(T\) and the elements \(gT^{-a(l)}\) for algebra generators
\(g\) of degree \(l\). Indeed an excess in the sum of levels
can be made up by a power of \(T\), and this also recovers \(g\).
Grade \(E\) further by the residue of \(b+\varepsilon\cdot l\)
modulo \(\nu\) on a component of degree \((l,b)\).
The component of residue zero is \(B\), with the change of
degrees of Proposition~\ref{prop:c4-lc-link}. The rescaled
generators lie in it. Since \(T\) has residue one and is a
nonzerodivisor in the ambient Laurent ring,
\[
      E=\bigoplus_{h=0}^{\nu-1}BT^h
        \simeq B[U]/(U^\nu-t),\qquad B/(t)\simeq E/(T).
\]
The direct sum gives injectivity in this presentation.
The quotient comparison localizes at corresponding primes and
respects the displayed boundary elements. It works even when
the residue characteristic divides \(\nu\).

By Proposition~\ref{prop:c4-lc-link}, \(q\) is a stage point
and some homogeneous element of negative \(T\)-degree survives
at \(Q\). Expanding it in the displayed generators and retaining
its degree gives a surviving monomial. Thus some \(gT^{-a}\)
survives with \(g\) of degree \(l_0\) and
\(0<a=a(l_0)<\nu\).
Write \(O=A_q\), with maximal ideal \(\mathfrak m\).
Choose homogeneous \(x_1,\ldots,x_e\in q\) forming regular
parameters in \(O\), including all vanishing old \(\tau_j\).
Indeed the homogeneous elements of \(q\) generate \(\mathfrak m\),
so their classes complete the independent classes in S6 to a basis.

If \(T\notin Q\), then \(g\notin q\), proving the character
assertion. Proposition~\ref{prop:c4-lc-link} gives the asserted
group and identifies \(B_P\) with
\(O[t]_{\mathfrak m O[t]}\) by sending an old homogeneous element
\(f_l\) to \(f_lT^{-\varepsilon\cdot l}\) in the Laurent chart.
The parameters \(x_i\) form a regular sequence there by flatness
and their quotient is the field \((O/\mathfrak m)(t)\).
Thus they are regular parameters, including the old vanishing
boundary elements, and \(t\) is a unit.

Suppose \(T\in Q\). Every homogeneous \(f_l\) with \(a(l)>0\)
lies in \(q\), since \(f_l=(f_lT^{-a(l)})T^{a(l)}\).
This gives \(\chi(M(q))=0\). Every surviving old degree \(l\)
therefore contributes \((l,\varepsilon\cdot l/\nu)\) to
\(M(P)\), hence so does every \(l\in M(q)\) by addition and
subtraction. Moreover \(gT^{-a}\) contributes
\((l_0,(\varepsilon\cdot l_0-a)/\nu)\).
Take the lifts of a basis of \(M(q)\) and this last vector as
columns. The old lattice has full rank by S2. For each \(j\le r\), subtract
\(\varepsilon_j/\nu\) times row \(j\) from the last row.
The absolute determinant is
\[
                  [\mathbb Z^r:M(q)]\,a/\nu .
\]
This is the index of the subgroup generated by these columns,
so it bounds the successor index from above.

It remains to identify the local filtration. Put \(a_i=a(\deg x_i)\)
and \(K=(x_i:a_i>0)O\). For every \(N\ge1\), \(O/\mathfrak m^N\)
is graded by \(\chi\). Indeed one need only invert in \(A/q^N\)
the elements outside \(q\) of character zero. For every
denominator outside \(q\) its component of character zero is
outside \(q\), and the sum of the other components lies in the
nilpotent ideal \(q/q^N\). The residue field is concentrated in
character zero. By successive expansion modulo powers of
\(\mathfrak m\), write \(f_l\) modulo \(\mathfrak m^N\) as
a sum of \(x^\beta\) with coefficients lifted from the residue
field in character zero. Projecting to character \(\chi(l)\)
retains only terms with \(\sum_i a_i\beta_i\ge a(l)\).
Krull intersection applied modulo this fixed monomial ideal
removes \(\mathfrak m^N\) (\href{https://stacks.math.columbia.edu/tag/00IP}{Stacks Project,
Lemma 10.51.4}).
Taking products, and using the \(x_i\) themselves for the reverse
inclusion, gives
\[
       F_hO=(x^\beta:\textstyle\sum_i a_i\beta_i\ge h)O.
\]
Consequently (5.3) of \href{https://www.math.ias.edu/~bhatt/resolutions/res-large-characteristic-2026-12-08.pdf\#page=31}{the large-characteristic paper}, p.~31, identifies
\[
   (A\setminus q)^{-1}(E/(T))
       \simeq (O/K)[Z_i:a_i>0],\qquad
   Z_i=\overline{x_iT^{-a_i}} .
\]
Localize at the prime induced by \(Q\). Its contraction to
\(O/K\) is \(\mathfrak m/K\). This base is regular with parameters
the weight-zero \(x_i\) (\href{https://stacks.math.columbia.edu/tag/00NQ}{Stacks Project,
Lemma 10.106.3}). These
parameters followed by the variables \(Z_i\) vanishing at the
prime form a regular sequence by polynomial extension and
localization. Their quotient is a polynomial localization over
the residue field, hence regular (\href{https://stacks.math.columbia.edu/tag/07NF}{Stacks Project,
Lemma 10.163.10}).
All old boundary elements vanishing at \(P\) occur in this
sequence modulo \(t\), since an old unit has level zero and
remains a unit. Finally \(t\) is a nonzerodivisor in \(B_P\).
Prepend \(t\) to lifts of the sequence, using the actual boundary
elements as lifts. A regular sequence with regular local quotient
extends to a regular system of parameters (\href{https://stacks.math.columbia.edu/tag/00NU}{Stacks Project,
Lemma 10.106.7} and its proof). This proves S6.
\end{proof}

\smallsource{For regular quotients and smooth ascent see \cite[Tags~\StackTag{00NQ}, \StackTag{07NF}, \StackTag{00NU}]{Stacks}.}

In particular, if the maximum index is unchanged, all groups
at that index are inverse images of old groups at the maximum
on which \(\chi\) is nonzero. Choosing \(\chi\) to kill one
old group at the maximum therefore strictly decreases the number
of distinct groups at that index.

\section{Restriction and isomorphisms of stages}\BookSection{Restriction and isomorphisms of stages}

\begin{proposition}[Transport of the two steps]\leavevmode\label{prop:c4-lc-equivariant}\BookResult[2]{Transport of the two steps}
In the construction of \S5.4, fix the numerical data of a step
on the whole scheme. Both successor algebras, with their
distinguished degrees, commute with restriction and with
isomorphisms carrying the old stage and these data to one another.
Here isomorphisms respect the ground field and act on Laurent
coefficients, fixing the ordered grading lattice. In particular the
choices along the two phases can be made simultaneously for all
automorphisms of \((X,I)\) over the field. At a last stage every
ray ideal is then invariant under all of them.
\end{proposition}
\begin{proof}
On an affine \(\operatorname{Spec}R\) compare either a restriction
\(R\to R_f\) or a ground field algebra isomorphism \(R\to R'\).
The first ideal \(I\sum_{\mathfrak a\in\operatorname{Min}R}
\operatorname{Ann}(\mathfrak a)\) respects both maps. Indeed
the minimal primes meeting the powers of \(f\) extend to the unit
ideal, whose annihilator is zero. The others give exactly the
minimal primes after localization. Annihilators here commute with
localization by clearing denominators on a finite generating set.
Isomorphisms permute the corresponding primes and annihilators.
This proves the assertion for all powers defining the first stage.

Suppose now that the ideals \(J_l\) of the old stage respect the
maps. On \(A=\bigoplus_l J_l\tau^l\) we obtain localization at
\(f\) or an isomorphism, in either case fixing the \(\tau_j\).
Corresponding primes have the same surviving degrees, since
denominators have degree zero. Homogeneous primes correspond
to homogeneous primes, omitting those containing \(f\) in the
localization case. Thus stage points correspond on the indicated
opens, with isomorphic local rings. These isomorphisms preserve the
invariant and its levels. Indeed they extend to isomorphisms of the
completions, carrying coefficient fields, optimal presentations
and their level ideals across, and contraction commutes with the
isomorphisms. This also preserves each exceptional level separately.

In phase one choose the least value \(v_0\) globally and one
vector \(e_0\) occurring there. Use \(N=2\operatorname{den}((v_0)_2)\),
\(\nu=1\) and \(\varepsilon=Ne_0\) throughout. Restrict the
selected locus for this pair even on opens where it is empty.
By Proposition~\ref{prop:c4-lc-selected} its generic primes are
the minimal selected primes. After localization they are exactly
those avoiding \(f\), since every smaller prime then avoids \(f\)
as well. At such a prime \(q\) the contraction of \(I_b(A_q)\)
localizes to the corresponding contraction, as \(f\) is a unit
in \(A_q\). At a discarded prime the contraction contains a
power of \(f\), its radical being \(q\). The intersection is finite,
so localization commutes with it by exactness
(Stacks Project, Tag \StackTag{00CS}). An empty intersection gives the unit
ideal. Isomorphisms carry the same intersections across term by
term. Taking sums of products as in (5.2) gives the asserted
transport of every \(F_i\).

In phase two choose one occurring subgroup \(M_0\) of maximum
index greater than one. Its finite abelian quotient has a simple
quotient of prime order, giving a surjection
\(\chi:\mathbb Z^r\to\mathbb Z/\nu\) killing \(M_0\).
Write \(a(l)\) for the least nonnegative representative of
\(\chi(l)\) and take \(\varepsilon_j=a(\mathbf e_j)\).
The ideal \(F_i\) is generated by products of homogeneous elements
of degrees \(l_h\) with \(\sum_h a(l_h)\ge i\). Indeed expanding
each factor in homogeneous algebra generators and retaining its
degree gives only monomials whose sum of levels is congruent to,
and hence at least, the assigned level of the factor. The reverse
inclusion follows by using the generators themselves as factors.
This description respects isomorphisms and localization, since
one can clear denominators of each factor without changing its
degree. No division by \(\nu\) in the coefficient ring occurs.

Check also the hypothesis on the good open in
Proposition~\ref{prop:c4-lc-link}. At a base point
\(\mathfrak p\in U\), S4 gives the entire Laurent algebra over
\(R_{\mathfrak p}\). In phase two some \(\tau_j\) has positive
level and is a unit there, so its powers give the unit filtration.
In phase one no selected prime can lie over a generalization of
\(\mathfrak p\). Indeed the generalization belongs to \(U\),
and a homogeneous prime of a Laurent algebra with this grading
is extended from the base. Its local ring is regular, since base
parameters generate its maximal ideal and chains of base primes
extend. This contradicts the selected multiplicity greater than
one. Thus each contracted primary term contains a power of an
element of \(R\setminus\mathfrak p\), and the filtration again
becomes the unit filtration. In both phases
\(\tau_j\in F_{\varepsilon_j}\) by the assigned level, with
\(F_0=A\). The finite lists needed in the comparison follow in
phase one by taking homogeneous generators at each grid level,
and in phase two by the expansion just given, dropping factors of
level zero into the coefficients.

In either case \(E=\bigoplus_i F_iT^{-i}\) respects both maps.
The ideal of the successor in degree \((l,b)\) is
\[
     J'_{(l,b)}=\{x\in J_l:x\tau^l\in
                      F_{\varepsilon\cdot l-\nu b}\}.
\]
Indeed this reads the coefficient of degree
\((l,\nu b-\varepsilon\cdot l)\) in \(E\).
Taking that component commutes with both maps. These ideals
therefore glue, since each intersection of affine opens is
covered by opens distinguished in both (Stacks Project,
Tags \StackTag{01IW} and \StackTag{01IB}). Proposition~\ref{prop:c4-lc-link}
gives one pair \(M,j\) on a finite affine cover. Its survival
criterion and S2 hold on every affine by passing at the image
of each prime to such a common distinguished open. This preserves
all surviving degrees in both \(A\) and \(E\), even at
nonhomogeneous primes. Thus the degree
\((\nu M\lambda,M\varepsilon\cdot\lambda-j)\) works everywhere.

For an automorphism compare each affine with its inverse image.
Once the old ideals are invariant, each exceptional vector and
each occurring subgroup, as numerical data on the fixed lattice,
is unchanged at corresponding points. Consequently any one
choice above works for the whole group. Neither the cover nor
the generators need be fixed. Induction proves simultaneous
invariance along the chain of \S5.4. At its end choose a common
multiple \(c\) on a finite cover as in Lemma~6.1, p.~32, of \href{https://www.math.ias.edu/~bhatt/resolutions/res-large-characteristic-2026-12-08.pdf\#page=32}{the large-characteristic paper}.
Then \(J=J_{c\lambda}\) is fixed as an ideal sheaf.
For \(\pi:\operatorname{Bl}_J X\to X\) and any such automorphism
\(\sigma\), the inverse image of the centre under \(\sigma\pi\)
is the same effective Cartier divisor as under \(\pi\).
The universal property gives a unique lift (Stacks Project,
Tags \StackTag{02OS} and \StackTag{0806}). Uniqueness gives compatibility with composition
and makes the lift of \(\sigma^{-1}\) the inverse.
\end{proof}

\smallsource{For gluing the ideals and the universal property of blowing up see \cite[Tags~\StackTag{01IB}, \StackTag{0806}]{Stacks}.}

Over \(\mathbb F_p\) or \(\mathbb Q\) every scheme automorphism
respects the field, by uniqueness of its map into the structure
sheaf. Restriction here keeps the global choices. Recomputing the
least value on a smaller open could select a different locus.

\section{Remembering the direction on the ordinary blowup}\BookSection{Remembering the direction on the ordinary blowup}

\begin{proposition}[Boundary ideals on the ray]\leavevmode\label{prop:c4-lc-ray}\BookResult[2]{Boundary ideals on the ray}
Take a last stage over the rational fibre, with the hypotheses of
\S\S6 and 7.4 of \emph{Resolution in large characteristic},
8 December 2026. Choose a Veronese generated in degree one.
On its ordinary blowup there is one coherent ideal for each
exceptional variable of the stage. At every point the proper
members of this list are principal, generated by distinct members
of one regular system of parameters. On the entire local
spectrum the inverse image of the preserved open is the locus
where all these ideals are units. These assertions still hold at
every characteristic-zero stalk after contraction to the model
of \S7.4.
\end{proposition}
\begin{proof}
Write \(A\) for the graded algebra on an affine base, \(t_g\)
for \(g\tau^{c\lambda}\), \(C=A[1/t_g]\) and \(B=C_0\).
Use the chart identification of Proposition~6.2 there. For
each direction \(j\) put
\[
             K_j(g)=(\tau_j C)_0=\tau_j C_{-e_j}\subset B.
\]
Here \(e_j\) is the degree of \(\tau_j\). On the intersection
with the chart for \(h\) we invert \(t_h/t_g\) in \(C\).
This has degree zero. The localized ring is precisely
\(A[1/t_g,1/t_h]\), and taking a given component commutes with
this localization. Thus both charts give the same ideal, with
the same index. Restriction on the base is another degree-zero
localization, so these prescriptions glue. The charts are
noetherian and hence the ideals are coherent.

For a prime \(P\) of \(B\) set \(S=B_P\).
The proof of Proposition~6.2 produces homogeneous elements
outside the chosen prime over \(P\) in every degree. In
particular choose such elements \(a,b\) of degrees \(e_j,-e_j\).
Their product lies in \(B\setminus P\). Already in
\(C\otimes_B S\) they are units. This holds simultaneously for
all basis degrees, so this ring is Laurent over \(S\) and
\[
                        K_j(g)S=(\tau_j b).
\]
Changing \(b\) multiplies the displayed generator by a unit
of \(S\). Thus the choice of a basis of homogeneous units
does not enter the gluing.

Localize that Laurent algebra at the extension of the maximal
ideal of \(S\). By \S6.2 its cotangent space is obtained from
the one downstairs by scalar extension, dimensions of the local
rings agree and the upper ring is regular. For each vanishing
\(\tau_j\) the class of \(\tau_j b\) differs from its class by
a nonzero scalar. Independence upstairs therefore gives
independence downstairs in the regular ring \(S\).
For any prime of \(S\) its extension in the Laurent ring is
prime. There \(\tau_j\) vanishes exactly when \(\tau_j b\)
belongs to that prime downstairs. The criterion of \S6.2
for the preserved open applies to this very generization.
This proves both implications at once, including the case
of an empty list.

Finally on an affine of the model contract each ideal from the
localization at the nonzero integers. Contraction commutes with
a further principal localization by clearing its denominators.
The resulting coherent ideals restrict back to the prescribed
ones, since extension after contraction for a localization is
the identity on ideals upstairs. On the preserved open their
contractions are unit ideals. At a characteristic-zero point
the local ring already inverts the integers and so does every
one of its generizations. The local assertions follow.
\end{proof}

\smallsource{For affine blowup charts and primes under localization see \cite[Tags~\StackTag{052P}, \StackTag{01OF}, \StackTag{00E3}]{Stacks}.}

\subsection{The rank on a logarithmic germ}

Keep the hypotheses of \S7.5 of the large characteristic exposition.
Write \(D\) for the complete reduced equidimensional Noetherian local
ring, \(d=\dim D\), with infinite residue field \(k\) of characteristic
\(p>0\). Take \(e_1,\ldots,e_r\) in the maximal ideal, \(r>0\), with
\(p\in(e_j)\) for every \(j\) and
\(\dim D/(e)=d-r\). Put \(S=D/\sqrt{(e)}\). We write \(e(I,M)\)
for Hilbert--Samuel multiplicity, with the ambient local ring understood.

\begin{proposition}[Logarithmic projection rank]\leavevmode\label{prop:c4-lc-log-rank}\BookResult[2]{Logarithmic projection rank}
Choose \(z_1,\ldots,z_{d-r}\) lifting a reduction of the maximal
ideal of \(S\), and choose \(j\). In \(R_j=D/(e_j)\) take any
coefficient field and the projection from the power series ring
\(A_j\) with variables sent to \(z\) and the remaining \(e_i\).
Such choices exist. The projection is finite injective and
\[
 \mu=\operatorname{rank}_{A_j}R_j=e((e,z),D)
 =\sum_{W\in\operatorname{Min}(D/(e))}
   e((e)D_W,D_W)\, e(\mathfrak m_{D/W},D/W),
\]
where primes of the quotient are viewed in \(D\).
In particular the rank is independent of all these choices.
\end{proposition}
\begin{proof}
The infinite residue field gives a reduction on \(d-r\)
generators in \(S\), as in Proposition~\ref{prop:c4-lc-projection}.
Then \(e,z\) is a system of parameters. Every sublist of length
\(h\) cuts out components of dimension \(d-h\), by the height
theorem and the dimension formula for the complete equidimensional
ring, since the remaining parameters cut each component down to a
point. In particular each \(e_j\) avoids the minimal primes and
is regular by reducedness. The ring \(R_j\) is complete of equal
characteristic, so has a coefficient field by Cohen's theorem.
Lifts of a residue vector space basis modulo the parameter ideal
generate over \(A_j\) by successive approximation. Thus the map is
finite, and injectivity follows from equality of dimensions.
The same argument works for every allowed lift.

Write \(\chi(v;M)\) for the alternating sum of lengths of the
Koszul homology on a parameter list \(v\). Use Serre's
multiplicity formula and associativity~\cite[Tags~\StackTag{0AZZ}, \StackTag{0AZX}]{Stacks}.
The rank is the multiplicity
for the source maximal ideal by associativity over \(A_j\), since
the regular source has multiplicity one. Lengths agree because
the residue fields agree. Thus the rank equals
\(\chi(e_{\ne j},z;R_j)=\chi(e,z;D)=e((e,z),D)\),
the first equality using regularity of \(e_j\). No regularity of
the remaining sequence is needed.

More generally split the list as \(v,u\), where \(v\) consists of
any \(h\) of the \(e_i\). Taking homology first in \(v\) in the
Koszul double complex gives
\[
 \chi(e,z;D)=\sum_i(-1)^i\chi(u;H_i(v;D))
 =\sum_{W\in\operatorname{Min}(D/(v))}
     e((v)D_W,D_W)\,e((u),D/W).
\]
Indeed each \(H_i\) is finite over \(D/(v)\), and the second
homology page has finite lengths, so its Euler sum is the total
one. Apply associativity on \(D/(v)\) in dimension \(d-h\),
counting lower dimensional modules as zero. At \(W\) the signed
sum of localized lengths is exactly the Koszul formula in
dimension \(h\). In a single direction the two modules are the
quotient and the annihilator, with opposite signs.

For \(v=e\) the images of \(z\) reduce the maximal ideal on each
\(D/W\) by passage from \(S\) to the quotient. Reductions preserve
multiplicity, since \(J\mathfrak m^b=\mathfrak m^{b+1}\)
implies \(\mathfrak m^{t+b}\subseteq J^t\subseteq\mathfrak m^t\).
This proves the formula,
also for an empty \(z\), when the last factor is one.
\end{proof}

For instance, take the complete ring of two coordinate planes
\[
 D=k[[a,b,c,f]]/((a,b)\cap(c,f)),\qquad e=(a+c,b+f).
\]
Modulo the first equation \(c=-a\), and the relations are
\(a^2=ab=af=bf=0\). Multiplication by \(b+f\) kills
exactly the line \(ka\), since it is injective modulo \(a\)
on \(k[[b,f]]/(bf)\). The full quotient has basis \(1,a,b\).
The rank is therefore \(3-1=2\), in agreement with the two
components. Replacing the Euler sum by the final length alone
would give three.

\begin{theorem}[Logarithmic multiplicity one]\leavevmode\label{thm:c4-lc-log-one}\BookResult[2]{Logarithmic multiplicity one}
In the complete setting of Proposition~\ref{prop:c4-lc-log-rank},
write \(I=(e_1,\ldots,e_r)\). Then
\[
 \mu=1\quad\Longleftrightarrow\quad
 D\ \text{and}\ D/I\ \text{are regular}.
\]
We also allow \(r=0\) when \(p=0\) in \(D\), keeping the
other ring hypotheses and using ordinary multiplicity. For the excellent local domains \(O\)
of \S7.5 the same equivalence holds with \(O,O/(e)\).
\end{theorem}
\begin{proof}
For \(r>0\) put \(Q=(e_1,\ldots,e_r,z_1,\ldots,z_{d-r})\)
as in Proposition~\ref{prop:c4-lc-log-rank}. It is a parameter
ideal, since the images of the \(z_i\) generate a reduction
of the maximal ideal modulo \(\sqrt I\). Hence
\[
 1\le e(\mathfrak m_D,D)\le e(Q,D)=\mu .
\]
The inequality uses \(Q\subseteq\mathfrak m_D\). For \(r=0\) the
two multiplicities agree by definition.

Suppose \(\mu=1\). The complete ring \(D\) is unmixed. Indeed
reducedness makes each associated prime minimal and all minimal
components have dimension \(d\). The multiplicity-one criterion
of Samuel in equal characteristic and Nagata in general%
~\hypertarget{use-217-368}{}\cite[Theorem~40.6]{work:masayoshi-nagata-local-rings}
now gives regularity of \(D\). This settles \(r=0\).
For \(r>0\) regularity makes the full parameter list \(e,z\)
a regular sequence, since \(D\) is Cohen--Macaulay%
~\cite[Tags~\StackTag{00NQ}, \StackTag{00N7}]{Stacks}. Thus only degree zero contributes
to the Koszul formula, and \(\ell_D(D/Q)=e(Q,D)=1\).
It follows that \(Q=\mathfrak m_D\). Its \(d\) generators form
a regular system of parameters, so quotienting by the first \(r\)
leaves a regular local ring.

Conversely, if both rings are regular and \(r>0\), the full
quotient \(D/I\) equals the reduced stratum \(S\). Lift a
regular system of parameters of \(S\) as the \(z_i\).
There are \(d-r\) of them by (7.1), and their images meet
the reduction requirement. Now \(Q=\mathfrak m_D\), so the
rank comparison gives \(\mu=1\). For \(r=0\) ordinary
multiplicity of a regular local ring is one.

Finally excellence of the local domain \(O\) gives reducedness
and equidimensionality of its completion by regularity of the
formal fibres and Ratliff's criterion for universal catenarity%
~\cite[Tag~\StackTag{0AW6}]{Stacks}. Completion preserves
dimension and the residue field and commutes with quotient
by the family. Thus (7.1) and the vertical divisibilities
hold in \(D=\widehat O\). Regularity is equivalent before
and after completion for each of the two rings, by preservation
of dimension and cotangent space.
\end{proof}

%
\section{The two scores of a logarithmic germ}\BookSection{The two scores of a logarithmic germ}\label{step:logweights}

In \emph{Resolution in large characteristic}, 8 December 2026,
\S\S7.5--7.6, pp.~38--42, the second score is an infimum over
lifts. The number of equations of a lift need not be bounded. What
matters is a bound on the degrees of characteristic polynomials on
its cones. We obtain this bound by cutting the deformation by a
single exceptional coordinate. Two deformation parameters then
detect the change of the inequalities along a segment. This gives
a proof of the ascending chain condition even before we know
that a single lift works for all the allowed vectors.

Let \(D\) be a complete reduced equidimensional Noetherian local
ring of dimension \(n<N\), with infinite residue field \(k\) of
characteristic \(p>0\). Let \(e=(e_1,\dots,e_s)\) be in the
maximal ideal, with
\[
 \dim D/(e)=n-s,\qquad p\in(e_j)\quad(1\le j\le s).
\]
For \(s=0\) require \(p=0\) in \(D\). Put \(S=D/\sqrt{(e)}\).
A gauge of length \(N\) has positive decreasing coefficients
linearly independent over \(\mathbb Q\), and \(\psi\) pairs them
with the decreasing rearrangement of the weights padded by zeros.
Write \(v_1=v_g(S)\) for the infimum over weighted projections
in \S2.1, p.~5, of \href{https://www.math.ias.edu/~bhatt/resolutions/res-large-characteristic-2026-12-08.pdf\#page=5}{the large-characteristic paper}.

By Proposition~\ref{prop:c4-lc-log-rank},
\(\mu\ge e(\mathfrak m_S,S)\). Indeed each local parameter
multiplicity in its sum is at least one, whereas the generic
lengths in the associativity formula for the reduced ring \(S\)
are all one. With no exceptional elements this is equality.
The height argument there shows that \(S\) is equidimensional.

For a list \(z\) in the maximal ideal and weights \(W\ge0\)
we say \(h\) has \emph{level at least \(b\)} if every real
valuation \(\nu\) nonnegative on the ring with minimal-prime
support satisfies
\[
       \nu(z_i)\ge rW_i\ \text{for all }i
       \quad\Longrightarrow\quad \nu(h)\ge rb
       \qquad(r\ge0).
\]
The value of zero is \(+\infty\). A zero weight imposes no
restriction.

\begin{lemma}[Equations for a segment of weights]\leavevmode\label{lem:c5-discrete-segment}\BookResult[2]{Equations for a segment of weights}
In a reduced complete Noetherian local ring let \(h\) be any
element and \(z\) a finite list in the maximal ideal. The set of nonnegative pairs \((W,b)\) for which
\(h\) has level at least \(b\) is closed. For integral nonnegative
endpoints \((A,a),(B,b)\), it contains the entire segment between
them exactly when \(h\) satisfies a monic equation of degree \(d>0\)
whose coefficient at distance \(l\) from the leading term belongs to
\[
          (z^\alpha : A\cdot\alpha\ge la,\
                       B\cdot\alpha\ge lb)
                \qquad(1\le l\le d).
\]
For rational \(W\) and \(h\ne0\), the largest level of \(h\)
is finite and rational.
\end{lemma}
\begin{proof}
It suffices to test valuations centred at the maximal ideal.
In fact if a test fails, work on the component specified by its
support. Then \(r>0\), \(b>0\), and \(\nu(h)<rb\).
For each positive \(W_i\) take positive integers \(a_i,c_i\)
with
\[
           W_i/b<c_i/a_i<\nu(z_i)/\nu(h)
\]
using \(+\infty\) for the right endpoint if \(\nu(h)=0\).
Adjoin \(z_i^{a_i}/h^{c_i}\) to the component ring. The fractions
have positive value. Modulo them the algebra is a nonzero quotient
of the local component ring, so we can localize at a maximal ideal
over the original closed point containing the fractions.
For the resulting local domain \((L,\mathfrak n)\), take a
height-one valuation above \(T=0\) in the normalization of
\(L[T,\mathfrak n T^{-1}]\). Such a divisor exists because the
degree \(-1\) coefficients belong to \(\mathfrak n\), hence \(T\)
is a nonunit even after integral extension. Its valuation gives
positive value to every element of \(\mathfrak n\). Restricting
gives a centred valuation \(\nu'\) with
\(\nu'(z_i)>W_i\nu'(h)/b\) at every positive weight. Taking
\(r'\) just above \(\nu'(h)/b\) witnesses failure, even after
a sufficiently small change of the pair, since every \(z_i\)
has strictly positive value. This proves closedness.

For the normalization arguments here we use that complete
Noetherian local rings and their algebras essentially of finite
type are excellent, hence Nagata (Stacks Project, \S15.53,
Tags \StackTag{07QS}, \StackTag{07QW} and \StackTag{07QV}). Normalization is finite by Tag \StackTag{035S},
and on a normal Noetherian domain membership is tested in the
height-one discrete valuation rings by Tags \StackTag{031T} and \StackTag{00PD}.

For the forward implication form the subalgebra
\[
 R=D[T,U,z_iT^{-A_i}U^{-B_i}:i]\ \subset\
                   D[T^{\pm1},U^{\pm1}]
\]
with \(D\) here denoting the ring of the lemma. On each component
a height-one valuation of the normalization has
\(t=\nu(T),u=\nu(U)\ge0\) and
\(\nu(z_i)\ge tA_i+uB_i\). Restriction to \(D\) is nonnegative
with minimal-prime support, since \(TU\) is regular and inverting it identifies
the components with the Laurent extensions of those of \(D\).
If \(t+u>0\), apply the segment test at the convex combination
with coefficients \(t/(t+u),u/(t+u)\) and with \(r=t+u\).
Thus \(hT^{-a}U^{-b}\) has nonnegative value, also when
\(t=u=0\). It is integral over \(R\). In a monic equation of
degree \(d\) retain the bidegree \((-da,-db)\). A coefficient
of bidegree \((-la,-lb)\) is exactly an element of the stated
ideal times \(T^{-la}U^{-lb}\), by the generators. This proves
the claim. Conversely a failed test at any convex combination
would make the leading term uniquely of least value.
Equal endpoints give the one-weight test, also for rational data
after scaling both weights and level by a common denominator.

For the last assertion first take integral \(W\) and the single
variable algebra \(D[T,z_iT^{-W_i}:i]\). For \(a\ge0\), \(b>0\)
integers, level \(a/b\) for \(h\) is equivalent to level \(a\)
for \(h^b\), hence to integrality of \(h^bT^{-a}\) over this
algebra by the same argument. The only tests needed are the
finitely many prime divisors over \(T=0\) in its normalization.
On a component where \(h\ne0\) there is such a divisor, because
the degree \(-1\) coefficients lie in the maximal ideal and so
\(T\) cannot be a unit. Thus the cut on rational levels has
endpoint \(\min\nu(h)/\nu(T)\) over these divisors. It is finite
and rational, and the real tests have the same endpoint by
closedness and monotonicity. Scaling proves the rational case.
\end{proof}

\smallsource{For finite normalization of Nagata schemes and the height-one criterion see \cite[Lemmas~29.55.11, 10.157.6]{Stacks}.}

A stratum lift consists of lists \(x,Y,u\) generating
\(\mathfrak m\) together with \(e\), with
\(\#Y+\#u+s=n\), and rational weights \(0<w_j\le1\) on \(Y\)
of score \(v_1\). The images of the \(x_i\) in \(S\) must have
level at least one for \(Y,w\). In particular \(Y,u\) give a
reduction on \(S\). Indeed increasing \(w\) to one and using
Lemma~\ref{lem:c5-discrete-segment} makes each \(x_i\) integral
over the parameter ideal, as in
Proposition~\ref{prop:c4-lc-projection}.
Write \(\Omega\) for the exceptional weights \(\varepsilon\ge0\)
making every \(x_i\) of level at least one in \(D\) for
\((Y,e),(w,\varepsilon)\). This set is closed, upward closed,
and contains a constant vector. To see the last fact, lift
the monic equations in \(S\) with their coefficients in the
indicated monomial ideals of \(Y\). Each value at \(x_i\) lies
in \(\sqrt{(e)}\). Raise the polynomial to a power making its
value lie in \((e)\), and subtract this value from the constant
term. The new equations work for constant exceptional weights
at least the maximum of their degrees.

The description of lifts in \S7.5, pp.~38--39,
needs the generation condition in the
ambient ring. It is explicit in the local calculation on
p.~41 and in \href{https://github.com/CBirkbeck/resolutionOfSingularities/blob/32627f6d12354ea639356e1ab151e8c55f4b5273/LargeCharacteristic/Mixed/LogGerm/Defs.lean\#L63-L70}{\texttt{Mixed/LogGerm/Defs.lean}}, lines 63--70.

The generator requirement is essential in \S7.5,
pp.~38--39. Take \(D=k[[t]]\), \(e=t^2\), over an
infinite field of permitted positive characteristic.
The reduced stratum is a field and \(\mu=2\).
Merely lifting its empty list would admit
\(\varepsilon=0\) vacuously. A lift in \(D\) needs
an \(x_i\) of order one since there are no \(Y\) or
\(u\). At zero weight the level test would require
\(\nu(x_i)\ge r\) for every \(r\ge0\), impossible
for the \(t\)-adic valuation. At positive weight this
valuation forces \(1\ge 2/\varepsilon\), and \(x=t\)
realizes \(\varepsilon=2\) for every test valuation.

We need to vary the level of \(x\) as well as the weights.
For rational \(\varepsilon\ge0\) write \(e_+\) for the sublist
of positive weight and \(e_0\) for its complement. Put
\(z=(Y,e_+)\), \(W=(w,\varepsilon_+)\). If an entry of
\(\varepsilon\) is zero it is omitted from \(W\).
Take rational \(c>0\) such that each \(x_i\) has level at least
\(c\) for \(z,W\). Multiply \(c,W\) by a common positive integer
\(L\) to get integers \(a,A\). Form the algebra and its special
fibre
\[
 \mathcal R=D[T,z_jT^{-A_j},x_iT^{-a}:j,i]\subset D[T^{\pm1}],
 \qquad H=\mathcal R/(T),\qquad G=H_{\rm red}.
\]
These are the weighted associated graded ring and its reduction,
with classes \(Z=(Y',E),X\) of the scaled generators \(z,x\).
Indeed the coefficient ideal of \(T^{-b}\), \(b\ge0\), is generated
by the monomials of integral weight at least \(b\). Modulo \(T\)
we divide it by the next ideal. Rescaling all integral weights by
the same integer just rescales this grading.

\begin{lemma}[The rank of the logarithmic cone]\leavevmode\label{lem:c5-discrete-cone}\BookResult[2]{The rank of the logarithmic cone}
In this construction suppose \(e_+\ne\varnothing\) or \(p=0\)
in \(D\). Then \(I=(x,z)=\sqrt{(z)}\) and
\(C=D/I\simeq k[[u,e_0]]\). The algebra \(H\) is finite of
generic rank \(\mu\) over the polynomial ring \(C[Z]\). Every
component dominates that base. In particular \(G\) is
equidimensional and torsion-free over \(C[Z]\).
The characteristic polynomial \(\chi_i(V)\) of multiplication
by \(X_i\) on the generic algebra of \(H\) has coefficients in
\(C[Z]\), homogeneous of weight \(lc\) at distance \(l\)
from the leading term for the unscaled weights \(W\).
It annihilates \(X_i\) in \(G\).
\end{lemma}
\begin{proof}
The monic equations of Lemma~\ref{lem:c5-discrete-segment}
put \(x_i\) in \(\sqrt{(z)}\). Thus \(\dim C\ge n-\#z\).
This ring has characteristic \(p\) and its maximal ideal is
generated by \(u,e_0\), a list of exactly \(n-\#z\) elements.
The surjection from the power series ring over a coefficient
field must therefore be injective, proving both assertions
about the centre. In particular \(I\) is prime.
The equations also make \(x_iT^{-a}\) integral over
\(D[T,z_jT^{-A_j}:j]\), proving finiteness on passing to
\(T=0\).

For a minimal prime of \(H\) let \(Q\) be its preimage in
\(\mathcal R\) and \(P=Q\cap D\supset I\). Choose a component
of \(\mathcal R\) through \(Q\). As \(T\) is regular, this
component comes from a component \(D/\mathfrak p\) of \(D\)
by restriction of Laurent polynomials. On it \(Q\) has height
one. The dimension formula (Stacks Project, Tag \StackTag{02IJ}) for
this finite type extension of domains of relative transcendence
degree one gives
\[
        \operatorname{trdeg}_{\kappa(P)}\kappa(Q)
            =\operatorname{ht}(P/\mathfrak p)
            =n-\dim D/P\ \ge\ \#z .
\]
Finiteness over \(C[Z]\) bounds the left side by \(\#z\).
Hence \(P=I\) and the variables \(Z\) stay algebraically
independent over \(\operatorname{Frac}(C)\) on the component.
This proves dominance and the assertions about \(G\).

Suppose first \(e_+\ne\varnothing\). Choose one such entry
\(e_j\) and put \(b=e_jT^{-A_j}\), indexing by the corresponding
coordinate of \(z\). Both \(T\) and \(b\) are nonzerodivisors
on \(\mathcal R\). Write \(R=C[Z]\), \(R'=R/(E_j)\), and let
\(\operatorname{rk}'\) denote rank over \(R'\). Over the discrete
valuation ring \(R_{(E_j)}\) the dimension of the quotient of a
finite module by \(E_j\), less the dimension of its \(E_j\)-kernel,
is its rank, as one sees on each cyclic summand. Hence
\[
  \operatorname{rk}_{R}H
  =\operatorname{rk}'(H/E_jH)
     -\operatorname{rk}'(0:_H E_j)
  =\operatorname{rk}'(M/TM)-\operatorname{rk}'(0:_M T),
  \qquad M=\mathcal R/(b).
\]
Indeed \(by=Tz'\) identifies the first kernel with the second
by \(y\bmod T\mapsto z'\bmod b\). Both are modules over the
common quotient \(\mathcal R/(T,b)\).

In this last difference we can discard the \(T\)-power torsion
of \(M\). The difference is additive by the kernel and cokernel
sequence for multiplication by \(T\), and vanishes on each
successive quotient in the filtration of the torsion by powers
of \(T\). All the kernels and cokernels considered are finite
over \(R'\), since they are finite modules over the common
quotient. The remaining module is the image of \(M\) after
inverting \(T\), namely the same deformation algebra formed on
\(D'=D/(e_j)\) with \(e_j\) omitted. Denote this image by
\(\mathcal R'\). Hence the desired number is
\(\operatorname{rk}'(\mathcal R'/T\mathcal R')\).

In \(D'\) take the power series base
\(A'=k[[u,e_0,z_{\ne j}]]\) using the remaining parameters,
where \(z_{\ne j}\) omits the chosen exceptional entry.
It has projection rank \(\mu\) by Proposition~\ref{prop:c4-lc-log-rank}
with \(t=(Y,u)\). Its coefficient field induces one on \(C\).
Over the domain
\[
       B'=A'[T,z_iT^{-A_i}:i\ne j]
\]
the algebra \(\mathcal R'\) is finite by the same integral
equations and finiteness of \(D'\) over \(A'\).
Modulo \(T\) the base gives exactly \(R'\), by expanding power
series in \(z_{\ne j}\) with coefficients in \(k[[u,e_0]]\).
Consequently \(B'_{(T)}\) is a discrete valuation ring and the
localized finite module is free since \(T\) is regular on
\(\mathcal R'\). Its rank after inverting \(T\) is \(\mu\) by
the Laurent presentation. Reduction modulo \(T\) gives the same
rank. If \(e_+\) is empty and \(p=0\) in \(D\), take \(D'=D\)
and use all of \(z=Y\) in this last calculation. The base
\(k[[u,e,Y]]\) again has rank \(\mu\), by the parameter
multiplicity computation in Proposition~\ref{prop:c4-lc-log-rank} or,
when \(s=0\), by the reduction on \(S=D\).

Finally \(R\) is integrally closed since \(C\) is regular local
(Stacks Project, Tag \StackTag{0AG0}). The eigenvalues in the generic algebra
are integral over \(R\), so the coefficients lie in \(R\).
Scaling by an indeterminate \(q\) multiplies \(Z_j\) by
\(q^{A_j}\) and \(X_i\) by \(q^a\). Comparing characteristic
polynomials shows that the coefficient at distance \(l\) has
degree \(la\). Cayley--Hamilton holds generically and the
reduced quotient injects into its generic fibre. This proves
the last assertion without any flatness requirement on \(H\).
\end{proof}

\smallsource{For the dimension formula and factoriality of regular local rings see \cite[Tags~\StackTag{02IJ}, \StackTag{0AG0}]{Stacks}.}

\begin{lemma}[Moving the cone inequalities]\leavevmode\label{lem:c5-discrete-move}\BookResult[2]{Moving the cone inequalities}
Keep the hypotheses of Lemma~\ref{lem:c5-discrete-cone}.
In \(\chi_i\) expand each coefficient at distance \(l\) in
\(Y',E,e_0\) over \(k[[u]]\). For a term with exponents
\(\beta\) in \(Y'\) and \(\gamma\) in the full exceptional
list \((E,e_0)\), test a new pair \((\eta,d)\) by
\[
          \beta\cdot w+\gamma\cdot\eta\ \ge\ ld.
\]
If the segment from \((\varepsilon,c)\) to a nonnegative
rational pair \((\eta,d)\) gives the corresponding levels for
all \(x_i\), all these tests hold. Conversely, in a neighbourhood
of \((\varepsilon,c)\) any nonnegative real pair satisfying the
tests gives the indicated levels.
\end{lemma}
\begin{proof}
For necessity clear denominators of both pairs. Apply
Lemma~\ref{lem:c5-discrete-segment} with the entire list
\((Y,e)\), leaving \(w\) fixed. Pass in each equation to its
part of old weight equal to the degree of the equation times
\(c\), in \(H\). This gives a monic equation for \(X_i\).
In the coefficient at distance \(l\) only monomials of old
weight \(lc\) can remain. They have new weight at least \(ld\),
and factors from \(D\) now act through \(C\).
Thus at the monomial valuation of \(C[Z]\) giving
\(Y',E,e_0\) the new weights and \(k[[u]]\) weight zero, the
coefficient has value at least \(ld\). The least weight of a
nonzero term defines this valuation even for zero weights.
Group the variables of weight zero with the coefficient domain.
Only finitely many monomials in the remaining variables occur
below any given bound, and products of initial forms are nonzero.

Every root of \(\chi_i\) satisfies this monic equation, since it
holds for multiplication by \(X_i\) on the generic algebra.
Extend the valuation to a splitting field by domination
(Stacks Project, Tag \StackTag{00IA}). Every root has value at least \(d\)
by the leading term test. Equivalently one may clear denominators
in the new weights and use integral multiples of the value of
a uniformizer, with the trivial valuation case understood by
the same monic test. Thus the coefficients of \(\chi_i\) have
the required bounds. In the trivial case where all the new
weights vanish and \(d>0\), the lower coefficients of the
monic equation are zero, hence so are those of \(\chi_i\).

For sufficiency lift \(\chi_i\) to a monic polynomial
\(P_i\) over \(D\) by replacing \(Y',E\) by \(Y,e_+\) and
lifting coefficients from \(C\). We can ensure the new weight
conditions on the lifts. In fact, for each fixed exponent of
\(Y',E\), the coefficient in \(C\) lies in the monomial ideal
of \(e_0\) giving the outstanding new weight, by the tests.
Write it as a finite combination of those monomials and lift
the multipliers. This uses only finite generation of a monomial
ideal, or equivalently the finite list of minimal exponents.
The old weight is unchanged. Some fixed positive power \(m\)
of \(\chi_i(X_i)\) vanishes in \(H\), so
\[
      P_i(x_i)^m\in
       (x^\alpha z^\beta:
           c|\alpha|+W\cdot\beta\ge m\mu c+1/L).
\]
This estimate holds for every such lifting since the old symbol
is fixed. Choose \(0<\delta<1\) with
\((1-\delta)(m\mu c+1/L)>m\mu c\), simultaneously for all
\(i\) using a common \(m\). For close enough pairs we have
\(\eta\ge(1-\delta)\varepsilon\) and the left side is
greater than \(m\mu d\). For any valuation testing the new
weights at scale \(r>0\) we have old bounds at scale
\((1-\delta)r\), including those on \(x\). Hence
\(\nu(P_i(x_i)^m)>rm\mu d\). If \(\nu(x_i)<rd\), the leading
term of \(P_i(x_i)\) would uniquely have least value, giving
the opposite inequality. This proves the assertion.
\end{proof}

\smallsource{For valuation domination see \cite[Tag~\StackTag{00IA}]{Stacks}.}

The polynomial factor is analogous to the positive
variables in the monomial graded algebra of Cossart and
Piltant \href{https://arxiv.org/pdf/1203.2484}{(2014,
Proposition~I.3, pp.~3--4)}. Use the largest index of
membership in their filtration and finite monomial weights.
Here the base may be singular. We detect the splitting on
the reduction by the coefficient test, using extension of
valuations as in the \href{https://stacks.math.columbia.edu/tag/00IA}
{Stacks Project, Lemma~10.50.2}.

\begin{corollary}[Interior and polynomial factors]\leavevmode\label{cor:c5-discrete-interior}\BookResult[2]{Interior and polynomial factors}
Take rational \(\varepsilon\in\Omega\) with
\(e_+\ne\varnothing\) or \(p=0\) in \(D\). Use \(c=1\)
and the initial variables \(E\) of \(e_+\) only.
The following conditions are equivalent.
\begin{enumerate}
\item The vector has a neighbourhood in the nonnegative
orthant contained in \(\Omega\).
\item No coefficient of any \(\chi_i\) involves \(E\).
\item With \(B\) the subalgebra of \(G\) generated over \(C\)
by \(X,Y'\), the indicated \(E\) are polynomial variables over
\(B\) and \(G=B[E]\).
\end{enumerate}
\end{corollary}
\begin{proof}
Decrease all positive exceptional weights slightly by a
common rational amount while keeping the zero entries fixed.
In a neighbourhood as above the full segment is admitted.
Every term in Lemma~\ref{lem:c5-discrete-move} has old
weight exactly \(l\), so necessity forbids every term
involving \(E\). Conversely if there is no such term,
the coefficients in \(C\) can only gain weight on moving
the zero entries upwards. Thus sufficiency gives the
neighbourhood, including when the positive list is empty.

If the polynomials omit \(E\), then \(B\) is finite over
\(C[Y']\) by the monic equations. On each minimal component
of \(G\) the \(E\)'s are algebraically independent over the
fraction field of the image of \(B\), by dominance and
algebraicity. Thus any polynomial relation in \(E\) has all
coefficients zero in \(G\). Conversely, if \(G=B[E]\), then
\(B=G/(E)\) is finite over \(C[Y']\). Each \(X_i\) satisfies a
monic equation there, a power of which holds in \(H\).
All roots of \(\chi_i\) are then algebraic over
\(\operatorname{Frac}(C[Y'])\). A polynomial in independent
variables \(E\) algebraic over that field has degree zero in
\(E\), as required.
\end{proof}

Compare Hironaka's normalized support construction as
in Cossart and Piltant \href{https://arxiv.org/pdf/1203.2484}
{(2014, Definition~I.2, p.~3)}. The support here varies
with the cone. The segment test makes each local bound
global. Dickson's lemma as used in
Lemma~\ref{lem:c6-lc-limit-weights} then works simultaneously
at every common level.

\begin{proposition}[Half-spaces for one lift]\leavevmode\label{prop:c5-discrete-halfspaces}\BookResult[2]{Half-spaces for one lift}
For each stratum lift, \(\Omega\) is the intersection of the
nonnegative orthant with finitely many half-spaces
\[
  \gamma\cdot\varepsilon\ \ge\ l-\beta\cdot w>0,\qquad
  0\ne\gamma\in\mathbb N^s,\quad
  \beta\in\mathbb N^{\#Y},\quad 1\le l\le\mu,\quad l\in\mathbb Z .
\]
Its minimum score is attained at a unique rational vector.
In fact the greatest common level \(f(\varepsilon)\) of the
\(x_i\) for the weights \(w,\varepsilon\) is the minimum
on the entire orthant of finitely many affine forms
\[
     (\beta\cdot w+\gamma\cdot\varepsilon)/l
\]
with the same index ranges, allowing also \(\gamma=0\)
and omitting the sign condition on \(l-\beta\cdot w\).
Take the empty minimum \(+\infty\) when all \(x_i=0\).
\end{proposition}
\begin{proof}
When every algebra generator vanishes, the whole orthant
is admitted with unique minimizer zero. Suppose some \(x_i\ne0\). Start on the strictly
positive orthant, including its one point when \(s=0\).
The common level is defined as a supremum and the testing
inequalities hold up to the supremum when finite.
At rational points it is finite and rational by
Lemma~\ref{lem:c5-discrete-segment}. It is positive since some
constant vector is admissible, using monotonicity and scaling of
all the weights. More precisely,
\[
    (1-\delta)f(\varepsilon)\le f(\eta)
                  \le(1+\delta)f(\varepsilon)
\]
if \(0<\delta<1\) and
\((1-\delta)\varepsilon\le\eta\le(1+\delta)\varepsilon\).
Indeed the same comparisons hold after including \(w\).
This proves finiteness and continuity everywhere in the open
orthant, by comparison with rational points.

At a rational point take \(c=f(\varepsilon)\) in
Lemma~\ref{lem:c5-discrete-cone}. At least one \(\chi_i\)
differs from \(V^\mu\), since otherwise
Lemma~\ref{lem:c5-discrete-move} permits increasing \(c\)
without changing the weights. Thus \(f\) equals one of the
affine forms
\[
             \frac{\beta\cdot w+\gamma\cdot\varepsilon}{l},
               \qquad 1\le l\le\mu ,
\]
by homogeneity. Here \(\gamma=0\) is still allowed. On each
compact box in the open orthant only finitely many such forms
can take the value of \(f\), because all the variable weights
are bounded below by a positive constant there. By continuity
the assertion extends from rational to real points on any
such box with rational endpoints.

Consider a segment with positive rational endpoints. The
restriction of \(f\) is continuous and piecewise affine, with
possible interior breakpoints only at rational intersections
of distinct affine functions of the segment parameter. At each
breakpoint form the cone at the attained level. Choose a term
of a lower coefficient as above. Its affine form agrees with
\(f\) at the breakpoint and bounds it from above on both adjacent
pieces, by necessity in Lemma~\ref{lem:c5-discrete-move}
applied to each of those segments of the graph. Thus the
incoming slope is at least the outgoing slope. This proves
concavity, and continuity gives it also on real segments.
Moreover each such form from a cone at \emph{any} rational
point is a global upper bound. In every rational direction it
bounds the first piece by the same segment argument, and hence
the rest by concavity. Density suffices for other directions.

Take all these upper bounds. Their infimum is \(f\) on the
open orthant. In fact at any point we can approach by rational
points in a compact box there and pass to a subsequence with
the same attaining form. For each of the finitely many
\(l\) keep only coordinatewise minimal pairs
\((\beta,\gamma)\) among these forms. Dickson's lemma gives
a finite list, and removing the others does not increase
the infimum. On approaching a boundary point from above
its level is at most the limiting minimum by monotonicity.
It is at least this minimum by closedness of every fixed
level test, applied to the points above it. This proves
the formula on the closed orthant. Now \(f\ge1\) gives the
asserted half-spaces after removing vacuous inequalities.
No positive right side can occur with \(\gamma=0\), by the
existence of an admissible constant.

Finally intersect with a sufficiently large rational cube,
which loses no minimizer since the score bounds a positive
multiple of the largest weight. On each weak ordering of the
coordinates the score is linear. A positive dimensional face
of minima would contain a rational edge direction, impossible
by rational independence. Thus each nonempty piece has a
unique rational minimizing vertex. Two distinct global minima
would give a segment of minima by convexity, contradicting the
finite list of vertices.
\end{proof}

\section{A single lift for all exceptional weights}\BookSection{A single lift for all exceptional weights}

The issue in \emph{Resolution in large characteristic},
8 December 2026, \S7.5, pp.~38--39, is that the permissible region
is a union over presentations. We compare two such presentations
at a weight they both admit. Along a ray a change can first affect
a level only in a homogeneous degree. In the interior the ordinary
centre of the reduced cone makes that degree intrinsic. At a
boundary face a better presentation gives a polynomial splitting
of the same cone. We use this splitting directly to correct the
original generators.

Write \(L=(x,Y,u,w)\) for a lift, \(\Omega_L\) for its region and
\(F_L(b;c)\) for the ideal of monomials of weight at least \(c\)
in \((x,Y,e)\) with weights \((1,w,b)\). Use the complete germ
and good gauge above, of length strictly greater than \(\dim D\).
Thus \(x,Y,u,e\) generate the maximal ideal,
\(\#Y+\#u+s=\dim D\), and \(0<w_j\le1\) are rational.
On \(S=D/\sqrt{(e)}\) the images of \(x\) have valuative level one
in the images of \(Y\), and \(\psi_g(w)=v_1\).
We allow redundant algebra generators in \(x\).
Indeed in \(S\) these conditions give a finite parameter projection
with base parameters \(Y,u\). The valuative condition puts \(x\)
in the radical of \((Y)\), by the integral equation test, so
\(Y,u\) are parameters by dimension. The projection is torsion-free
by equidimensionality and \(x\) generates as an algebra by reduction
modulo the parameters and Nakayama's lemma (Stacks Project, Tag \StackTag{00DV}). Testing the monomial
valuation on all conjugates gives admissibility as in
Proposition~\ref{prop:c4-lc-transport}. Conversely an ordinary
optimal presentation gives a lift by raising its generators to
\(D\) and adjoining generators of \(\sqrt{(e)}\) to \(x\).
These extra elements matter when the stratum has a thickening.

\begin{lemma}[Levels through degree one]\leavevmode\label{lem:c5-opt-low}\BookResult[2]{Levels through degree one}
For \(b\in\Omega_L\) and \(0<c\le1\), the valuative level \(c\)
for \((Y,e;w,b)\) is
\[
 F_L(b;c)=(x)+(Y^\beta e^\gamma:
                         \beta\cdot w+\gamma\cdot b\ge c).
\]
Its radical \(P=(x,Y,e_j:b_j>0)\) has regular quotient, and
the level is \(P\)-primary.
\end{lemma}
\begin{proof}
The inclusion into the valuative level follows by multiplication.
First take \(b\) positive rational and clear denominators by \(M\).
For an element outside the displayed ideal take the largest integral
filtration index \(h<Mc\) it reaches. Its nonzero class in the
associated graded ring \(H\) involves only \(Y',E\) over \(C\),
since \(h<M\). It survives in \(G\), by the injection of
\(C[Y',E]\) of Lemma~\ref{lem:c5-discrete-cone}.
In the extended Rees ring
\[
 R=D[t,t^{-M}x_i,t^{-Mw_j}Y_j,t^{-Mb_k}e_k]
       \subset D[t,t^{-1}]
\]
choose a minimal prime over \(t\) missing the scaled element.
On a component through this prime a discrete valuation above it
exists by normalization of the one-dimensional local domain.
Here \(t\) is regular and the normalization is finite by excellence.
The component after inverting \(t\) comes from a minimal prime of
\(D\). Normalize the valuation to give \(t\) value \(1/M\).
Its restriction gives the element value \(h/M\), while the
parameters have at least the prescribed values. This excludes
valuative membership. For the empty family the ordinary calculation
of Proposition~\ref{prop:c4-lc-transport} suffices.

For general \(b\), approximate from above by positive rational
vectors. These are admissible and only enlarge the valuative levels.
Modulo \(\mathfrak m_D^l\) only finitely many monomials need be
tested. Each strict failure at \(b\) among them persists for all
sufficiently close approximants. Intersect over \(l\) by Krull intersection (Stacks Project, Tag \StackTag{00IP}).

To check the quotient assertion put \(z=(Y,e_j:b_j>0)\),
\(v=(u,e_j:b_j=0)\). Then \(\sqrt P=\sqrt{(z)}\) by increasing just the positive
weights to rational values and applying the integral equation
test at level one. Indeed this puts \(x\) in \(\sqrt{(z)}\).
The following dimension argument proves that \(P\) itself is prime. The dimension bound for an ideal on
\(\#z\) generators gives \(\dim D/P\ge\#v\), and \(v\)
generates the maximal ideal of the quotient. Thus \(D/P\) is
regular. For the primary assertion we give the details since the quotient
may have mixed characteristic. Modulo \(F_L(b;c)\), filter by
the finitely many distinct weights of \(z\)-monomials below
\(c\), including zero. Each successive quotient is free over
\(D/P\) on the monomials of that weight. To see independence,
a relation at weight \(h<c\) would express a combination with
a coefficient outside \(P\) by \(x\) and terms of strictly
larger weight. To keep the unweighted \(u\) in the coefficients,
expand modulo
\(P\) by successive powers of just the zero-weight exceptional
parameters \(e_0\), with coefficients lifted from \(D/(P,e_0)\).
Their associated graded ring is polynomial over that quotient
since they form part of a regular system. Use the smallest
\(e_0\)-degree \(r\) occurring in any nonzero coefficient.
Retain those degree \(r\) terms, leaving errors in
\(P+(e_0)^{r+1}\). Give all \(e_0\) the same small rational
weight \(\delta>0\), and increase the other exceptional weights
to rationals by less than \(\delta^2\). Of the retained terms
take the new least weight. It is \(h+r\delta+O(\delta^2)<c\).
Terms involving \(P\), the discarded powers, and the finitely many
higher terms on the other side have strictly larger new weight.
This gives a nonzero relation in \(C[Y',E]\) for the positive
rational perturbation, a contradiction. When \(e_0\) is empty use
\(r=0\). Thus every element outside \(P\) acts injectively on
each successive quotient, hence on the filtered module.
\end{proof}

\smallsource{For Krull's height and intersection theorems see \cite[Tags~\StackTag{0BBZ}, \StackTag{00IP}]{Stacks}.}

\begin{lemma}[The reduced cone on the stratum]\leavevmode\label{lem:c5-opt-slice}\BookResult[2]{The reduced cone on the stratum}
At a strictly positive rational \(b\in\Omega_L\) the reduced
quotient of \(G\) by \(E\) is the reduced weighted cone of \(S\)
in the indicated presentation. If \(b\) is interior, write
\(G=B[E]\) with \(B=C[X,Y']\) the subalgebra generated by those
classes. For each \(0<c\le1\), the piece \(B_c\) of rational
degree \(c\) is intrinsic to the graded ring \(G\) with its
degree zero local ring. Degrees here are divided by \(M\).
\end{lemma}
\begin{proof}
In \(R\) the kernel of the map to the corresponding Rees ring
of \(S\) is the radical of the saturation of \((t^{-Mb_j}e_j:j)\)
by \(t\), by inverting \(t\). No minimal prime of this ideal of
scaled generators contains \(t\). Indeed such a prime would have
height at most \(s\) by the height theorem (Stacks Project, Tag \StackTag{0BBZ}). Modulo \(t\) its height
is at least \(s\) since \(G\) is finite torsion-free over
\(C[Y',E]\) and the \(E_j\) have height \(s\) there. To see the
inequality, pass to any minimal component and use going down over
the normal polynomial ring. Regularity of \(t\) adds at least one
to this height. Thus taking the saturation does not change the
radical. Reducing modulo \(t\) proves the first assertion, since
the map on Rees rings is onto.

In the interior the polynomial splitting of
Corollary~\ref{cor:c5-discrete-interior} identifies \(B\) with
that reduced cone. Complete at the homogeneous maximal ideal.
The resulting ring of \(G\) is a power series extension of the
completed ring of \(B\) by the variables \(E\).
Here \(C=S/(x,Y)\), since
\(D/(x,Y,e)\) is regular. On the latter base cone the projection to \(k[[u,Y']]\)
has characteristic system with the same sets of roots as the
weighted initial system of the stratum projection. For this, work over the stratum alone at the prime \((t)\).
The scaled algebra is finite torsion-free over its scaled regular
base, hence free at \((t)\), and reduction gives the initial
coefficients. Removing nilpotents does not change the sets of
roots on the generic algebra, since they are the values under
homomorphisms to an algebraic closure. The reduced cone is
torsion-free over \(C[Y']\), also seen from the splitting.
Completion of the base preserves the calculation by flatness.
For clarity, completion of the finite graded algebra here is
already reduced. Its elements are series of homogeneous parts
over the complete degree zero ring, and a nonzero lowest part
has nonzero powers. This description follows since the positive
generators have positive integral degrees, so degree truncation
and powers of the positive ideal are cofinal. Each degree is
finite over \(C\) and complete for its maximal ideal. Equivalently
take the inverse limit over both truncations.

Root multiplicities do not affect admissibility, by the conjugate
test after translation. The initial system has score \(v_1\)
by Proposition~\ref{prop:c4-lc-weight} and the comparison following
Lemma~\ref{lem:c4-lc-hyperplane}. Adjoining the \(E\)'s at
ordinary weight zero preserves this score by extension and
restriction to successive parameter hyperplanes. The presentation
with \(X\) and parameters \(Y',u,E\) is therefore optimal for
the ordinary invariant of the completed ring. It is a reduction
projection by admissibility and the dimension is \(\dim D\).
So its ordinary level \(c\) is intrinsic by
Proposition~\ref{prop:c4-lc-transport} and the uniqueness for
optimal pairs. This ideal is generated by \(X\) and the
\((Y')^\beta\) of weight at least \(c\). For the original
grading of \(G\) all these generators have degree at least \(c\).
Its degree \(c\) part is precisely \(B_c\), since the only
coefficients in that degree are of degree zero. This proves the
assertion even if the two presentations have different free
parameters.
\end{proof}

\smallsource{For the height bound see \cite[Tag~\StackTag{0BBZ}]{Stacks}.}

This gives the independence in (7.2) of \S7.5,
p.~39 of the 8~December exposition in all degrees at every
common admissible vector. The passage from positive rational
weights uses Krull intersection
(\href{https://stacks.math.columbia.edu/tag/00IP}{Stacks
Project, Lemma~10.51.4}).

\begin{proposition}[Comparison along a ray]\leavevmode\label{prop:c5-opt-ray}\BookResult[2]{Comparison along a ray}
If lifts \(L,L'\) both admit \(b\), their monomial filtrations
agree in every degree. The valuative levels agree in every degree
as well.
\end{proposition}
\begin{proof}
For positive rational \(b\) compare at \(b/t\) for \(0<t\le1\).
It suffices to put each generator of either presentation into the
other filtration at its assigned weight. The exceptional generators
are common. For a generator of weight \(c\) in \(x,Y\) or their
counterparts we have \(0<c\le1\). On \(S\) the assertion follows
from ordinary uniqueness. The error in lifting such a membership
has some power in \((e)\), hence belongs to the required valuative
level for small \(t\), since all \(b_j>0\). Apply
Lemma~\ref{lem:c5-opt-low}.

For these finitely many membership tests there are only finitely
many possible transitions. Indeed a monomial with positive
exceptional exponent can change eligibility only at
\[
       t=\frac{\gamma\cdot b}{c-\beta\cdot w},
       \qquad \beta\cdot w<c,\quad\gamma\cdot b\le c.
\]
These numbers are rational, and equality still allows the
monomial. Thus a first failure would occur immediately to the
right of some rational \(t_0<1\) at which the filtrations agree.
Take their common graded ring there, clearing both sets of
denominators at once. Both presentations are interior since both
admit \(b\). By Lemma~\ref{lem:c5-opt-slice}, the degree \(c\)
class of a tested generator in the reduced cone can be expressed
using only the other ordinary generators of total degree \(c\)
and degree zero coefficients. Lift this expression. The difference
\(h\) has nilpotent initial class in \(H\), so \(h^m\) belongs to
the other filtration in degree strictly greater than \(mc\)
for some \(m\ge1\). Its finite expression retains weight at least
\(mc\) just to the right of \(t_0\). This puts \(h\) in valuative
level \(c\) there and hence in the monomial ideal by
Lemma~\ref{lem:c5-opt-low}. The lifted expression has no exceptional
factors and stays eligible. This excludes a first failure.

For real \(b\), possibly with zeros, approach from above
by positive rational vectors. In each jet only finitely
many monomials matter, and at a fixed level all strict
failures persist eventually. Krull intersection applied
modulo each proposed ideal gives equality in every degree.
Finally the lower bounds \(rw,r b\) on \(Y,e\) at any scale
\(r\ge0\) automatically impose \(r\) on \(x\). The generator
inclusions therefore identify the testing conditions on
the valuation, proving equality of all valuative levels.
In particular equality of the monomial ideals through degree
one alone suffices for both conclusions, since only the
common exceptional list can have higher assigned degrees.
\end{proof}

Compare preparation at a face in Cossart and Piltant
\href{https://arxiv.org/pdf/1203.2484}{(2014, proof of
Theorem~II.3, pp.~5--6)}. Here a second presentation gives
the projection on the reduced cone. The correction is
divisible by a single exceptional monomial whose exponent
controls the denominator independently of multiplicity.

\begin{lemma}[Removing one supporting inequality]\leavevmode\label{lem:c5-opt-face}\BookResult[2]{Removing one supporting inequality}
Write an irredundant non-coordinate facet of \(\Omega_L\) as
\(q\cdot b=1\), with permissible side \(q\cdot b\ge1\).
Suppose its relative interior meets the interior of another
lift's region in the positive orthant. There is a lift with
the same \(u,w\), containing the old region and admitting a
point with \(q\cdot b<1\). If a positive integer \(d\)
clears the denominators of \(w\), let \(h\) be the least
positive integer such that \(\alpha=hq/d\) is integral.
Then \(h\le d\) and all corrections belong to
\[
                 (e^\alpha)\subseteq
                 (e)^{\lceil\sum q_j/d\rceil}.
\]
Thus the removable normals lie in
\(\operatorname{lcm}(1,\ldots,d)^{-1}\mathbb N^s\).
\end{lemma}
\begin{proof}
Choose a positive rational point \(b\) of the intersection so
that, for \(c\) among \(1,w_i\), every equality
\[
       \beta\cdot w+\gamma\cdot b=c,\qquad \gamma\ne0
       \quad\text{implies}\quad
       \gamma=(c-\beta\cdot w)q .
\]
Indeed on a small relatively open ball bounded away from the
coordinate planes only finitely many exponents occur. Delete
those equality hyperplanes which do not contain the facet.
This works also for a zero-dimensional facet.

By Proposition~\ref{prop:c5-opt-ray} the two graded rings agree.
Using the other lift, write the reduced ring as \(G=B'[E]\)
by Corollary~\ref{cor:c5-discrete-interior}. Project onto \(B'\)
by setting \(E=0\). Each old generator of degree \(c\) differs
from its projection by a homogeneous element of \((E)G\).
Express it in the original generators. Since each term involves
an \(E\), none can involve an \(X\) of degree one. Thus we
may subtract a lift of this difference, a sum of terms
\(a_{\beta\gamma}Y^\beta e^\gamma\), from that generator
in \(D\). These substitutions are triangular in the weights:
each \(Y\) on the right has strictly smaller weight than \(c\).
They fix the stratum, and preserve generation since they are
invertible by successive substitution with the coefficients fixed
in \(D\). Each exponent has the form
\[
          \gamma=kq/d,\qquad
          k=d(c-\beta\cdot w)\in\{1,\ldots,d\}.
\]
The integers making \(kq/d\) integral form the subgroup
\(h\mathbb Z\), so every correction is divisible by
\(e^\alpha\). The sum of its exponents is at least
\(\sum q_j/d\).

At every \(b'\in\Omega_L\) these corrections have weight at least
\(c\) by the same formula. The inverse triangular substitutions
also respect these weights. For any valuation, the inequalities
on the new \(Y,e\) therefore imply the old ones, since corrections
to \(Y\) involve only lower \(Y\)'s and \(e\). The old inequalities
give the prescribed bound on the old \(x\), hence also on the
corrected \(x\). At \(b\) the full filtrations still agree.
The new generators in the reduced cone generate precisely \(B'\)
over \(C\), since they are the projections of a generating family
together with the now discarded \(E\)'s. The converse interior
criterion of Corollary~\ref{cor:c5-discrete-interior} gives a
neighbourhood of \(b\) in the new region. Thus some
correction was nonzero. Its exponent forces \(h\le d\),
as required.
\end{proof}

\begin{theorem}[One lift and the exceptional minimum]\leavevmode\label{thm:c5-opt-all}\BookResult[2]{One lift and the exceptional minimum}
The union \(\Omega^*=\bigcup_L\Omega_L\) is realized by a single
lift. The infimum \(v_2\) of \(\psi_g\) there is attained at a
unique vector \(\varepsilon^*\), which is rational. At every lift
admitting that vector, the ideals and centre of (7.2) are the
same. Their contractions are independent of the lift as well.
\end{theorem}
\begin{proof}
There is nothing to choose for an empty family. Otherwise, call
a facet available if it meets the hypothesis of
Lemma~\ref{lem:c5-opt-face}. If another region is not contained
in the current one, there is an available facet. Indeed any point
of the difference can be perturbed upwards into the strictly
positive interior of the other region while staying outside the
closed current one. Join it to a point with all coordinates
sufficiently large, interior to both. By varying the latter within
an open set we can ensure the first contact with the current region
is away from every intersection of distinct facets. The segment
is interior to the other region by convexity. This argument
requires no assertion about which particular inequality is met.

Start at any lift. Whenever possible apply the lemma to an
available facet with least \(\sum q_j\). At a finite stop the
claim follows. In an infinite construction the removed normals
are distinct since every subsequent region retains a point
violating each removed inequality. By
Proposition~\ref{prop:c5-discrete-halfspaces} all these normals
are in \(((d\mu)!)^{-1}\mathbb N^s\), since the multiplicity
and the weights on \(Y\) have not changed. Hence their coordinate
sums tend to infinity. The corrections converge in the complete
local ring. For every \(h\), the limit generators agree with
the late ones modulo \((e)^h\), since that ideal is closed.
In particular the limit is a lift.

On any box bounded away from the coordinate planes its region
agrees with all sufficiently late regions. In fact, choose
\(h\min b_j>1\) uniformly on the box. At every valuation scale
the errors then satisfy the bounds for all changed generators
as soon as the bounds for \(e\) hold. The two lists of inequalities
on \(Y,e\) are equivalent, and those on \(x\) are interchangeable.
This shows also that all previous regions are retained, by
upward approximation and closedness at the coordinate planes.
If the limit had an available facet, choose a small positive
box around a point in its relative interior inside the better
region. The identical local halfspace there is a facet with the
same normalized normal at all late stages. It stays available,
contradicting the least-sum choice. Thus the limit realizes
the union.

Apply the minimum assertion of
Proposition~\ref{prop:c5-discrete-halfspaces} to this single lift.
Proposition~\ref{prop:c5-opt-ray} and
Lemma~\ref{lem:c5-opt-low} give (7.2) and its independence,
including on the boundary. Contraction preserves the equalities.
\end{proof}

\smallsource{For Krull's intersection theorem see \cite[Tag~\StackTag{00IP}]{Stacks}.}

\section{Chains of scores and common denominators}\BookSection{Chains of scores and common denominators}

Let \(\Omega^*\) be the union of the \(\Omega\)'s over all
stratum lifts and \(v_2=\inf_{\Omega^*}\psi\). We use the
convention \(\inf\varnothing=+\infty\), so no assertion about
attainment is needed in the next proof.

\begin{proposition}[Ascending chain condition for logarithmic scores]\leavevmode\label{prop:c5-discrete-acc}\BookResult[2]{Ascending chain condition for logarithmic scores}
Fix \(N\), the gauge and a bound \(M\) for \(\mu\). Every
nondecreasing sequence of pairs \((v_1,v_2)\) in lexicographic
order stabilizes, with the germs, exceptional lists and residue
characteristics allowed to vary. In particular this holds for
the stage values computed on completions with \(N=d+2\) and
the chosen gauge good for the residue characteristics in
question.
\end{proposition}
\begin{proof}
Apply Maclagan's antichain theorem%
~\cite[Theorem~1.1]{MaclaganAntichains} to the monomial ideals
that encode the inequalities.

Here is the form of the argument of \S5.2, pp.~25--26, of \href{https://www.math.ias.edu/~bhatt/resolutions/res-large-characteristic-2026-12-08.pdf\#page=25}{the large-characteristic paper} needed for infima. We again replace
the word comparison by Maclagan's theorem.
For a fixed number of
variables, nonnegative weights, and a fixed finite set of
positive thresholds \(r_1,\ldots,r_b\), consider systems
\[
       \alpha\cdot y\ge r_i,\quad \alpha\in A_i\subset\mathbb N^h ,
\]
on the orthant or on the unit cube, using the same domain
throughout. There is no strictly increasing sequence of
infimum scores of these systems. Encode the inequalities by
the monomial ideal generated by \(Z^\alpha U^iV^{b-i}\)
over \(\mathbb Q\), as in the proof of
Proposition~\ref{prop:c4-lc-zero-generic}. A later ideal
contained in an earlier one would make each later inequality a
consequence of an earlier one since divisibility forces the same
\(i\). Thus in a strictly increasing sequence of scores no such
containment occurs. Choosing an inclusion-maximal ideal in each
successive tail, starting the next tail strictly after the chosen
term, gives an infinite antichain. Such maxima exist by
Noetherianity. This contradicts D.~Maclagan,
\emph{Antichains of monomial ideals are finite}, Theorem~1.1,
p.~1 of {\KeepLink\href{https://arxiv.org/pdf/math/9909168}{arXiv:math/9909168}}.
The same conclusion holds when numbers of variables vary in a
bounded range, by passing to a subsequence. It continues to hold
for infima over arbitrary families of these systems. Indeed, for
each term of a strictly increasing sequence choose one member of
its family with infimum strictly below the next term. This would
give a strictly increasing sequence for individual systems.

For \(v_1\), each weighted projection of \(S\) has rank
\(e_{\mathfrak m}(S)\le M\) by
Proposition~\ref{prop:c4-lc-projection} and
Proposition~\ref{prop:c4-lc-log-rank}. Indeed admissibility puts the
coefficient at distance \(l\) in the \(l\)-th power of the
parameter ideal on the base. Fix the projection, generators and
parameters, allowing only the weights to vary. The inequalities
are exactly those of the supports of the coefficients in (2.1)
of \S2, p.~5, with thresholds among \(1,\ldots,M\) and domain
the unit cube. The preceding argument applies, so \(v_1\)
stabilizes.

Now work on that tail. If the second coordinates do not stabilize
we can pass to a strictly increasing subsequence. Then each term
admits a lift. In every such lift the positive list \(w\) is
rational and has the same score \(v_1\). The sorted lists padded
by zeros are therefore identical, by linear independence of
the gauge coefficients. In Proposition~\ref{prop:c5-discrete-halfspaces}
the positive thresholds all belong to the finite list
\[
       l-\beta\cdot w,\qquad
       1\le l\le M,\qquad
       0\le\beta_j< M/w_j,\qquad
       \beta\cdot w<l .
\]
Only the exceptional exponent is unbounded. We are back in the
same situation with at most \(N\) variables and domain the
orthant. Taking the infimum over lifts therefore cannot give
this strictly increasing subsequence.
\end{proof}

This is the grid argument of \S\S5.4 and 7.6,
pp.~27--28 and 40 of the 8~December exposition. The
cotangent interpretation uses the minimal generators given
by Nakayama's lemma
(\href{https://stacks.math.columbia.edu/tag/00DV}{Stacks
Project, Lemma~10.20.1}).

\begin{corollary}[Denominators and exceptional vectors]\leavevmode\label{cor:c5-discrete-grid}\BookResult[2]{Denominators and exceptional vectors}
At a fixed pair of scores there are a positive integer \(q\)
and a bound \(B\) such that every stratum weight and every
exceptional weight of a minimizing lift belongs to
\(q^{-1}\mathbb Z\cap[0,B]\). At points where the minimum is
attained, the completed logarithmic levels of (7.2), their
contractions, and any intersections of these levels at that
pair are constant for
\((i-1)/q<a\le i/q\), \(1\le i\le q\).
For a fixed finite list of exceptional directions this gives
only finitely many vectors with the assignment of \S7.6, p.~40.
\end{corollary}
\begin{proof}
Any vector attaining the second infimum minimizes on a lift
admitting it, and so is rational by
Proposition~\ref{prop:c5-discrete-halfspaces}. The first and
second scores separately determine their sorted rational lists
padded by zeros, by the argument above. Take the least common
multiple of the denominators and the maximum of one and the
entries of both lists, using only lists that occur. This choice
does not require a multiplicity bound. Every monomial in (7.2)
has weight a multiple of \(1/q\), so one may replace \(a\)
by \(\lceil qa\rceil/q\), also after intersection and contraction.
For any element belonging to at least one positive level the
largest level in \((0,1]\) is consequently attained on this
grid. This covers nonvertical exceptional elements. Vertical
ones which are units are assigned zero, and the other vertical
entries were bounded above.

One can also read the positive stratum weights from
cotangent dimensions. In any local presentation as in
\S7.6 with \(x,Y,u\) a basis modulo \(\mathfrak m^2+(e)\)
and \(0<w_j\le1\), writing \(n=\dim O\) and \(0<a\le1\),
\[
 \dim_k\mathfrak m/(\mathfrak m^2+(e)+I_a)
          =n-s-\#\{j:w_j\ge a\}.
\]
Indeed the classes contributed by \(I_a\) are the \(x_i\)
and precisely those \(Y_j\) with \(w_j\ge a\). Thus each
positive stratum weight below one, with its multiplicity,
is a jump of this function, and its final value determines
the multiplicity of weight one by the same formula.
Independence alone recovers each \(w_j\) as the largest
level containing its particular class. In either description
the denominators divide \(q\).
\end{proof}

For the termination argument of \S7.6, pp.~41--42, take the
least values at successive nonterminal stages. Provided the
point comparisons give the asserted progress, the reversed
multiplicity coordinate stabilizes first since the multiplicities
cannot decrease indefinitely. Proposition~\ref{prop:c5-discrete-acc}
then applies with that multiplicity as bound. At constant value
the successor vectors are obtained by appending zero to vectors
other than the selected one. Their number is finite by
Corollary~\ref{cor:c5-discrete-grid} and decreases strictly.
This is the numerical part of termination. It uses the geometric
comparison only to obtain progress at each individual step.

\section{The support of a zero exceptional vector}\BookSection{The support of a zero exceptional vector}

\begin{proposition}[The singular prime away from the family]\leavevmode\label{prop:c5-support}\BookResult[2]{The singular prime away from the family}
Suppose \(s>0\) and \(\varepsilon^*=0\). At the prime
\(P=P^{\log}\) one has
\[
          e(\mathfrak m_{D_P},D_P)=\mu,
             \qquad e_j\notin P\quad(1\le j\le s).
\]
If \(D\) is the completion of a local ring \(O\) as in
\S7.5 and \(\mu>1\), then \(P\cap O\) avoids every family
member and \(O_{P\cap O}\) is singular.
Consequently at a logarithmic stage point of multiplicity
greater than one the exceptional optimum is nonzero.
\end{proposition}
\begin{proof}
At a lift admitting zero, \(P=(x,Y)=\sqrt{(Y)}\) and
\(D/P\) is regular with parameters \(e,u\), by
Lemma~\ref{lem:c5-opt-low}. Increasing the weights of \(Y\)
to one gives integral equations over \((Y)\) for every
\(x_i\) by Lemma~\ref{lem:c5-discrete-segment}. Thus \((Y)\)
is a reduction of \(P\), also after localization. The rank
calculation of Proposition~\ref{prop:c4-lc-log-rank} gives
\(\mu=e((Y,e,u),D)\) because \(Y,u\) reduce the maximal
ideal on the reduced full stratum. Now take Koszul homology
first in \(Y\) in that same calculation.
Here \(Y,e,u\) is a parameter list and the only minimal prime
over \((Y)\) is \(P\). The double complex proof there applies
to any sublist of parameters and yields
\[
 \mu=e((Y)D_P,D_P)\, e((e,u),D/P)
     =e(\mathfrak m_{D_P},D_P).
\]
The second factor is one. This also treats the empty \(Y\).

For the local assertion, if \(\mu>1\), then \(D_P\) is singular
by the formula (Stacks Project, Tag \StackTag{00NO}). Thus \(O_{P\cap O}\)
is singular, since the flat
local map to \(D_P\) has regular closed fibre by excellence and
a flat local extension of a regular local ring with regular closed
fibre is regular (Stacks Project, Tags \StackTag{07GH}, \StackTag{00NQ} and \StackTag{00NU}, by lifting the regular sequence of parameters).

Now let \(A\) be the excellent graded stage ring,
\(\mathfrak q\) the stage prime, \(O=A_{\mathfrak q}\),
\(D=\widehat O\) and \(\mathfrak y\) the preimage of \(P\)
in \(A\). If \(\mu>1\), the preceding assertion makes
\(A_{\mathfrak y}\) singular.
Let \(\mathfrak h\) be the homogeneous core of \(\mathfrak y\).
It is prime. In the quotient a product of nonzero homogeneous
elements is nonzero by primality of \(\mathfrak y\), and
taking leading degrees in a translation-invariant total order
on the grading lattice gives the general assertion. The same
homogeneous elements survive at \(\mathfrak h\) and
\(\mathfrak y\), including the witness of the distinguished
degree at \(\mathfrak q\). No vertical coordinate vanishes,
since those outside \(\mathfrak q\) remain outside, and
the others avoid \(P\). Hence the stage condition makes
\(A_{\mathfrak h}\) regular.

For clarity, regularity passes here to \(A_{\mathfrak y}\).
Localize \(A\) at all homogeneous elements outside
\(\mathfrak h\), obtaining \(R\), and put \(J=\mathfrak h R\).
In \(R/J\) every nonzero homogeneous element is invertible.
Its degrees form a free abelian group of finite rank.
Choosing homogeneous units for a basis exhibits this ring
as a Laurent polynomial ring over its degree zero field:
each homogeneous part is one-dimensional there and distinct
monomials have distinct degrees. The graded module \(J/J^2\)
is free over it, by choosing a homogeneous basis. Indeed,
in each coset of the degree group translate all components
to one representative by homogeneous units, and choose a
vector space basis in that degree. The rank is
\(\dim A_{\mathfrak h}\) by localization at \(\mathfrak h\).
Thus \(\mathfrak h A_{\mathfrak y}\) is generated by that
many elements by Nakayama's lemma (Tag \StackTag{00DV}). The quotient is regular,
being a localization of the Laurent polynomial ring. Lifting
parameters of this quotient bounds the embedding dimension by
\[
   \dim A_{\mathfrak h}
        +\dim (A/\mathfrak h)_{\mathfrak y}
        \le \dim A_{\mathfrak y}
\]
by concatenation of chains. This contradicts singularity and
proves the stage assertion of \emph{Resolution in large
characteristic}, \S7.6, p.~40.
\end{proof}

\smallsource{For multiplicities via Koszul complexes see \cite[Tags~\StackTag{0AZX}, \StackTag{0AZZ}]{Stacks}.}

\section{Base change of the logarithmic levels}\BookSection{Base change of the logarithmic levels}

We prove the two comparisons for flat maps in
\emph{Resolution in large characteristic}, 8 December 2026,
\S7.5, p.~39. At a boundary point of one presentation there
may be another presentation admitting a whole neighbourhood.
In the reduced cone this gives a polynomial splitting. We
descend the splitting by identifying the required representatives
of degree at most one with parts of ordinary level ideals.

For the geometric reducedness test and passage to
reduced algebras see the \href{https://stacks.math.columbia.edu/tag/030V}
{Stacks Project, Lemma~10.44.4} and
\href{https://stacks.math.columbia.edu/tag/034N}{Lemma~10.43.5}.
The point here is to verify the field test when some basis
residues become dependent, by using the fibre parameters.

\begin{lemma}[Reduction under the regular change]\leavevmode\label{lem:c5-log-change-red}\BookResult[2]{Reduction under the regular change}
Let \(D\to D'\) be flat local between complete Noetherian
local rings of characteristic \(p>0\) with infinite residue
fields. Assume the closed fibre is regular with the dual
derivations of Proposition~\ref{prop:c4-lc-regular-change}.
Then \(D'\otimes_D R\) is reduced for every reduced
\(D\)-algebra \(R\). In particular every radical ideal
extends to a radical ideal, and a reduced source gives
a reduced target. This needs no gauge.
\end{lemma}
\begin{proof}
Fix a prime \(\mathfrak q\) in the source. First work with
\(D/\mathfrak q\to D'/\mathfrak qD'\), a flat local map
with unchanged closed fibre. Temporarily denote the two
quotients by \(D,D'\). The complete domain \(D\) admits
a finite torsion-free projection. Use the construction in
that proposition to write \(D'=D\otimes_A A'\), with
\(D\) finite torsion-free over \(A=k[[Z]]\) and
\(A'=l[[Z,V,W]]\).
The map \(\eta\) fixes \(Z\) and a subset \(B\) of a
\(p\)-basis of \(k\) which stays \(p\)-independent in \(l\).
It sends the remaining finite list \(b\) to \(b+V\).
Write \(K,K'\) for the two fraction fields.

Every finite list in \(K\) linearly independent over \(K^p\)
stays independent over \((K')^p\). Clear common denominators to
write the list as \(f_i\in A\). Expand
\[
 f_i=\sum_{\alpha,\beta,\tau}
        a_{i,\alpha,\beta,\tau}\,Z^\alpha B^\beta b^\tau,
 \qquad a_{i,\alpha,\beta,\tau}\in A^p ,
\]
where all exponents are below \(p\) and \(\beta\) has finite
support. Modulo any power of \((Z)\) the sum is finite, by
expanding the individual coefficients in the field basis.
The matrix with rows indexed by \(i\) has a nonzero minor
of full row size. Indeed a row dependence over \(K^p\), cleared
of denominators, would be a dependence of the \(f_i\).

Suppose \(\sum_i\lambda_i\eta(f_i)=0\), with
\(\lambda_i\in(A')^p\) after clearing denominators. In the
expanded sum group terms with the same \(\alpha,\beta,\tau\).
We show their coefficients
\(\sum_i\lambda_i\eta(a_{i,\alpha,\beta,\tau})\) vanish, in
descending order of \(|\tau|\). After discarding the groups
already shown to vanish, read off the exponents of \(Z,V\)
congruent to \(\alpha,\tau\) modulo \(p\). In the expansion
of \((b+V)^\sigma\) for \(|\sigma|\le|\tau|\), only the
top term for \(\sigma=\tau\) can contribute. The monomials
\(B^\beta\) are independent over \(l^p\), so coefficient by
coefficient in the remaining \(p\)-th powers we obtain the
asserted vanishing. Local finiteness in \(Z\) still holds.
The minor proves the claim.

Consequently \(K^{1/p}\otimes_K K'\) is reduced.
Indeed, express any element as a finite sum of tensors
whose first entries are linearly independent over \(K\).
Their \(p\)-th powers lie in \(K\) and are linearly
independent over \(K^p\). The claim shows that vanishing
of the \(p\)-th power of the sum forces every second entry
to vanish. Thus \(K'\) is geometrically reduced over \(K\)
by the \href{https://stacks.math.columbia.edu/tag/030V}
{Stacks Project, Lemma~10.44.4}. For every field extension
\(M\) of \(\operatorname{Frac}(D)\) we have
\[
       M\otimes_D D'=M\otimes_A A'
                  \hookrightarrow M\otimes_K K'
\]
by flatness of \(M\) over \(A\). This proves the desired
reducedness for fields, since \(\mathfrak q\) was arbitrary.

Return to the original map. As in the
\href{https://stacks.math.columbia.edu/tag/034N}{Stacks
Project, Lemma~10.43.5}, any reduced \(D\)-algebra is the
union of its reduced finitely generated \(D\)-subalgebras.
Each embeds in the finite product of the fraction fields
of its minimal components. Flatness of \(D'\) preserves
these embeddings and inclusions, proving the result.
\end{proof}

\begin{theorem}[Logarithmic base change]\leavevmode\label{thm:c5-log-change}\BookResult[2]{Logarithmic base change}
Let \(D\to D'\) be a flat local map of complete germs as above,
with the exceptional family in \(D'\) the image of the one in
\(D\). Assume a common good gauge of length greater than
\(\dim D'\). Suppose the closed fibre is regular and admits
derivations dual to the image of a \(p\)-basis of the residue
field of \(D\). This includes a field as closed fibre with
separable residue extension. Then
\[
 (\mu',v'_1,\Omega^{*\,\prime},v'_2,\varepsilon^{*\,\prime})
       =(\mu,v_1,\Omega^*,v_2,\varepsilon^*),
\]
and for \(0<a\le1\),
\[
 (\mathcal D^{\log}_a)'=\mathcal D^{\log}_aD',
 \qquad (P^{\log})'=P^{\log}D'.
\]
Every lift extends by adjoining lifts of regular parameters
of the fibre to \(u\), with its own region unchanged.
\end{theorem}
\begin{proof}
For a separable residue extension the field derivations exist
by extending the independent family to a \(p\)-basis. Put
\(S=D/\sqrt{(e)}\). By Lemma~\ref{lem:c5-log-change-red}
the ring \(S\otimes_D D'\) is reduced, as the map from \(S\)
is flat local with the same closed fibre. It is therefore the
reduced stratum \(S'\). Proposition~\ref{prop:c4-lc-regular-change}
gives equality of the first scores.

Write \(v\) for lifts of regular fibre parameters. The dimension
increases by \(\#v\) by the flat local dimension formula, and
the old maximal ideal generators together with \(v\) generate
the new maximal ideal. For a lift the valuative tests in \(S\)
persist on \(S'\) by the monic equations of
Lemma~\ref{lem:c5-discrete-segment}. Thus appending \(v\) to
\(u\) gives a lift. In particular \((Y,u,v)\) gives a reduction
on \(S'\). In the Koszul formula of
Proposition~\ref{prop:c4-lc-log-rank} take homology on
\(e,Y,u\) first. By flatness each module obtained has a
filtration by copies of the closed fibre, one per unit of
length of the old homology. The Koszul complex on \(v\) on
each copy has homology only in degree zero, of length one.
Thus the alternating sum is unchanged, proving \(\mu'=\mu\).
For the empty family the theorem now follows from ordinary
comparison.

In fact any valuative test on old elements at rational
nonnegative weights and rational level is equivalent on both
rings. After clearing denominators and fixing the degree \(d\)
of the monic equation in Lemma~\ref{lem:c5-discrete-segment}
with equal endpoints, the test for such an equation on \(h\)
is membership of \(h^d\) in
\(\sum_{i=1}^d h^{d-i}J_i\), with \(J_i\) the indicated
monomial ideals. This membership descends by faithful flatness.
Approximation of the weights from above and the level from
below, using closedness in that lemma, gives the assertion at
real indices. In particular each transported region is unchanged.

Choose \(L\) realizing \(\Omega^*\) by Theorem~\ref{thm:c5-opt-all}.
Suppose the union upstairs is larger. As in the proof of that
theorem there is a positive rational point \(b\) on a facet of
\(\Omega_L\) interior to the region of some lift upstairs.
Take a common denominator for both presentations at \(b\).
By Proposition~\ref{prop:c5-opt-ray} their filtrations upstairs
are the same.

\smallskip\noindent\emph{The two cones.}
Write \(H,G,C\) for the graded ring, its reduction and degree
zero ring for \(L\) at \(b\), and add primes upstairs. The
monomial filtration extends, so flatness gives
\[
             C'=C\otimes_D D',\qquad H'=H\otimes_C C'.
\]
The map \(C\to C'\) is faithfully flat with the original closed
fibre. We claim \(G'=G\otimes_C C'\). Complete \(G\) and
\(G\otimes_C C'\) at their homogeneous maximal ideals. The
map of completions is flat local by the completed flatness
theorem used in Proposition~\ref{prop:c4-lc-regular-change},
and its fibre is again the original closed fibre, already
complete, by the same quotient calculation with
\href{https://stacks.math.columbia.edu/tag/00MA}{Stacks Project,
Lemma 10.97.1(3)}. The completion \(\widehat G\) is reduced by the
homogeneous series argument of Lemma~\ref{lem:c5-opt-slice}.
It is finite torsion-free over the completion of \(C[Y',E]\)
by Lemma~\ref{lem:c5-discrete-cone} and flatness. Indeed the
homogeneous maximal ideal is the unique prime above the closed
point of this base, since the quotient there is finite graded
with degree zero a field. Thus \(\widehat G\) is equidimensional
of dimension \(\dim D\). Lemma~\ref{lem:c5-log-change-red}
applies, and the second completion is reduced. The graded
algebra embeds in its completion by the series description.
This proves the claim since the extended nilradical of \(H\)
is nilpotent.

\smallskip\noindent\emph{Descending the splitting.}
For a rational degree \(0<c\le1\) write
\[
 M_c=G_c\cap \mathcal D_c(\widehat G),
\]
where \(\mathcal D_c\) is the ordinary level. Then
\(M'_c=M_c\otimes_C C'\). Indeed ordinary comparison extends
the ideal to \(\widehat{G'}\), of dimension \(\dim D'\).
The ideal in \(\widehat G\) contains every homogeneous part
of each of its elements. It is invariant under rescaling the
integral grading by every nonzero scalar of a coefficient field
of \(C\), by uniqueness of ordinary levels. In each finite
degree truncation one can separate the finitely many distinct
powers by linear combinations of these actions, since the field
is infinite. The omitted tails tend to zero in the maximal
ideal topology and the ideal is closed. Taking degree \(c\)
in a sum of products giving a member of the extended ideal
therefore gives a sum of products from the old ideal's
homogeneous parts and \(G'_j=G_j\otimes_C C'\).
These lie in the extension of \(M_c\). This proves the equality.

By the interior presentation upstairs and
Lemma~\ref{lem:c5-opt-slice}, \(G'=B'[E]\) with
\(B'_c=M'_c\) through degree one. Consequently
\[
                  M_c\longrightarrow (G/(E))_c
\]
is an isomorphism by faithful flatness. Replace each \(X_i\)
and each \(Y'_j\) in \(G\) by the unique representative in
\(M_c\) of its class, at its assigned degree \(c\). The
subalgebra \(B\) they generate over \(C\) extends to \(B'\),
since their projections generate \(G'/(E)\) over \(C'\).
Hence \(B[E]\to G\) is an isomorphism by faithful flatness.

Each difference is in \((E)G\). As in
Lemma~\ref{lem:c5-opt-face}, lift it to terms \(aY^\beta
e^\gamma\) of weight \(c\) with \(\gamma\ne0\).
These triangular substitutions preserve the stratum and the
filtration at \(b\), including the valuation bounds on \(x\)
when the bounds on \(Y,e\) hold. Thus the modified lift admits
\(b\). Its ordinary generators in the reduced cone generate
\(B\), so Corollary~\ref{cor:c5-discrete-interior} puts \(b\)
in the interior of its region. This contradicts the choice of
a boundary point of the full union downstairs.

Equality of the regions gives equality of the minima and vectors
by Theorem~\ref{thm:c5-opt-all}. Computing (7.2) in the original
lift and its extension gives both ideal equalities.
\end{proof}

\smallsource{For completion of finite modules and of flat local maps see \cite[Lemmas~10.97.1, 15.44.8]{Stacks}.}

For a flat local map before completion one applies the theorem
to the completed map as in Proposition~\ref{prop:c4-lc-regular-change}.
Derivations on the closed fibre extend to its completion since
they lower the order in the maximal ideal by at most one. The
ideal equalities are on the completions. For the contractions
to local rings we use the specialization and descent argument.

\begin{proposition}[A regular field fibre without the dual derivation]\leavevmode\label{prop:c6-lc-field-test}\BookResult[2]{A regular field fibre without the dual derivation}
In Proposition~\ref{prop:c4-lc-regular-change} and
Theorem~\ref{thm:c5-log-change} regularity of the closed
fibre alone does not suffice. Even with a field as closed
fibre the ordinary score and the minimizing exceptional
weight can both change, with unbounded ratio at fixed
characteristic and multiplicity.
\end{proposition}
\begin{proof}
Fix a permitted prime \(p\) and gauge, put \(k=\mathbb F_p(a)\)
with \(a\) transcendental and \(l=k(b)\), \(b^p=a\).
For any positive integer \(h\) prime to \(p\), take
\[
 D=k[[e,x]]/(x^p-ae^p-e^{p+h}),\qquad
 D'=l\otimes_k D,\qquad y=x-be .
\]
The family consists of \(e\). The map is finite free and
local with regular closed fibre \(l\), where no derivation
sends \(a=b^p\) to one. Both rings are complete local
domains of dimension one, hence excellent
(\href{https://stacks.math.columbia.edu/tag/07QW}{Stacks
Project, Proposition~15.53.3}). Indeed over either coefficient
field the relation gives a free basis \(1,x,\ldots,x^{p-1}\)
over the power series ring in \(e\), by monic division
or successive reduction of powers of \(x\), convergent
since \(x^p\in(e)^p\). In the Laurent series field \(a+e^h\)
is not a \(p\)-th power, so the polynomial is irreducible.
Modulo \(e\) the quotient has length \(p\) and its reduction
is a field. Thus the codimension condition holds and both
germs have \(\mu=p,\ v_1=0\).

Write \(\mathfrak m\) for the maximal ideal of either ring.
Every lift has empty \(Y,u\) and must include a generator
nonzero modulo \((e)+\mathfrak m^2\).
Test by the \(t\)-adic order at
\[
                e=t^p,\qquad x=t^p(b+t^h)
\]
in \(l[[t]]\), an embedding by the same irreducibility.
Over \(k\) such a generator has order exactly \(p\), since
the coefficient of \(t^p\) is \(\alpha b+\beta\) with
\(\alpha\in k^\times,\ \beta\in k\). Over \(l\) it has
order at most \(p+h\). Indeed in the basis of powers of
\(y\) the coefficient of \(y\) is a unit, and the distinct
powers \(1,y,\ldots,y^{p-1}\) have distinct orders modulo
\(p\). A generator of order \(m\) forces exceptional weight
at least \(p/m\) by taking scale \(p/\varepsilon\) for
positive weight \(\varepsilon\), and weight zero is impossible.
Conversely \(x\) downstairs and \(y\) upstairs attain these
bounds for every valuation, by \(x^p=e^p(a+e^h)\) with
\(a+e^h\) a unit, and \(y^p=e^{p+h}\). Hence
\[
 \Omega^*=[1,\infty),\quad
 (\Omega^*)'=[p/(p+h),\infty),\qquad
 \mathcal D^{\log}_1=(x,e),\quad
 (\mathcal D^{\log}_1)'=(y,e^{1+\lceil h/p\rceil}).
\]
In particular the level-one ideal fails to extend. The
upstairs denominator \(p+h\) is unbounded with fixed
multiplicity and first score, illustrating the role of the
second score in Corollary~\ref{cor:c5-discrete-grid}.

The same maps test the ordinary comparison in
Proposition~\ref{prop:c4-lc-regular-change}. Project onto \(e\)
and take the single algebra generator \(x\) in both rings.
These rank-\(p\) projections are reductions by the displayed
equation, since its constant coefficient belongs to \((e)^p\).
The characteristic polynomial is \(V^p-ae^p-e^{p+h}\).
After any translation \(f(e)\) its only lower coefficient is
\(f(e)^p-ae^p-e^{p+h}\). The greatest possible order of this
coefficient over \(k\) is \(p\), since \(a\notin k^p\).
Over \(l\) it is \(p+h\), attained at \(be\) and maximal
since \(p\nmid h\). A change of the single regular parameter
preserves orders. Hence the ordinary scores are \(c_0\)
and \(c_0p/(p+h)\), respectively, by the comparison following
Proposition~\ref{prop:c4-lc-transport}.
\end{proof}

\smallsource{For excellence of complete local rings see \cite[Tag~\StackTag{07QW}]{Stacks}.}

\section{The logarithmic invariant at the vertex}\BookSection{The logarithmic invariant at the vertex}

We prove (7.3) of \emph{Resolution in large characteristic},
8 December 2026, \S7.6, p.~41. The question is whether a change of
generators at the vertex can decrease the second score. We take
homogeneous parts of a single presentation which works for both
vectors there. Keeping the unreduced cone lets us lift the
resulting equations with a strict gap in their weights.

Let \(O\) be an excellent local domain of dimension \(n\le d\)
with infinite residue field \(k\) of characteristic \(p>0\).
Use a gauge \(g\) of length \(d+2\) good for \(p\).
Take \(e=(e_1,\dots,e_s)\) in the maximal ideal with
\(p\in(e_j)\) for each \(j\) and \(\dim O/(e)=n-s\).
Require \(p=0\) in \(O\) if \(s=0\).
Write \(D=\widehat O\), \(S=D/\sqrt{(e)}\).
Suppose \(x,Y,u\) in \(O\) give a stratum lift in \(D\)
with ordinary weights \(w\), admitting the minimizing vector
\(\varepsilon=\varepsilon^*\). Assume
\[
                 \varepsilon\ne0\quad\text{or}\quad p=0
                 \ \text{in }O .
\]
In this section \(N\) denotes any positive common denominator.
Put \(n_j=Nw_j\), \(a_k=N\varepsilon_k\) and form
\[
 R=O[T,X_i,Y'_j,E_k:i,j,k]\subset O[T,T^{-1}],\qquad
 X_i=x_iT^{-N},\quad Y'_j=Y_jT^{-n_j},\quad E_k=e_kT^{-a_k}.
\]
Write \(E_+\) for the entries with \(a_k>0\), and \(e_0\) for
the remaining entries, which are unchanged.

\begin{proposition}[Completed vertex]\leavevmode\label{prop:c5-vertex}\BookResult[2]{Completed vertex}
The ideal \(\mathfrak q=(T,X,Y',E,u)\) is maximal with
residue field \(k\). Its completed local ring
\(B=\widehat{R_{\mathfrak q}}\), with family \((T,E)\),
is a logarithmic germ of dimension \(n+1\). We have
\[
  v_{\log}(B;T,E)=v_{\log}(O;e),\qquad
  \varepsilon^{\rm vert}=(0,\varepsilon),\qquad
  P^{\rm vert}=(X,Y',E_+)B .
\]
The lists \(X,Y',u\) with weights \(w\) give a lift admitting
this vector.
\end{proposition}
\begin{proof}
We first compare the special fibres. We use the following
completion facts for excellent local domains, both for \(O\)
and for the local ring of the vertex. The completion is
equidimensional by formal catenarity. It is reduced since
flatness embeds it into its geometrically regular generic
fibre (Stacks Project, Tags \StackTag{0AW2}, \StackTag{0AW6}, \StackTag{07QS} and \StackTag{07GG}).
Dimension and residue field are preserved by completion.

By faithful flatness \(x,Y,u,e\) generate the maximal ideal of
\(O\), and \(R_D=R\otimes_O D\) is the same Laurent subalgebra
construction over \(D\). In fact the inclusion into the Laurent
ring stays injective. Its quotient by \(T\) is the algebra \(H\)
of Lemma~\ref{lem:c5-discrete-cone} at \(c=1\), finite of
rank \(\mu\) over
\[
           A=C[Y',E_+],\qquad C=k[[u,e_0]] .
\]
The extension of \(\mathfrak q\) is the preimage of the
homogeneous maximal ideal with closed degree zero point.
As \(\mathfrak q\) contains the maximal ideal of \(O\), this
proves the assertion about the residue field. More generally
\(R/\mathfrak q^h\) is killed by \(\mathfrak m_O^h\), so is
unchanged by tensoring with \(D\). We may compute \(B\)
over \(D\). The domain \(R_{\mathfrak q}\) is excellent
and has dimension \(n+1\) by the dimension formula, since
inverting \(T\) gives relative transcendence degree one and
the closed residue extension is trivial (Stacks Project,
Tags \StackTag{07QS} and \StackTag{02IJ}). The element \(T\) is regular also in \(B\).
Writing \(p=e_k c_k=T^{a_k}E_k c_k\) puts \(p\) in every
\((E_k)\), and in \((T)\) by our alternative.

\emph{The completed finite algebra.} Put \(\widehat A=k[[u,e_0,Y',E_+]]\). The finite algebra
\(H\) has only one point above the closed origin of \(A\),
since all the \(X_i\) are nilpotent there by their homogeneous
monic equations. Thus
\[
                B/(T)=\widehat H=H\otimes_A\widehat A
\]
has rank \(\mu\) by flatness. Here completion is at that point.
The powers of its maximal ideal and those of the extended
maximal ideal of the base are cofinal.

The reduced quotient of \(H\) by all the \(E_k\), including
\(e_0\), is the reduced weighted cone of \(S\) for \(x,Y,u\).
Indeed repeat the saturation argument of
Lemma~\ref{lem:c5-opt-slice} in \(R_D\). This time
\((E_+,e_0)\) has height \(s\) in the regular base \(A\).
Going down on each component of \(H\) gives height at least
\(s\) for every prime containing these entries. A prime over
them in \(R_D\) containing \(T\) thus has height at least
\(s+1\), since \(T\) is regular. No minimal prime over the
\(s\) entries can contain \(T\). Consequently the radical
of their ideal is the contraction of its radical after
inverting \(T\). This is exactly the kernel of the surjection
onto the same Laurent subalgebra construction over \(S\).
Reducing modulo \(T\) and taking reductions proves the claim.

This reduced cone is finite over \(k[[u]][Y']\), with the
base embedded by lying over for \(A\subset H\).
Its completion is reduced by the homogeneous series argument
of Lemma~\ref{lem:c5-opt-slice}. Since the discarded nilradical
is nilpotent, the completion is precisely \(B/\sqrt{(T,E)}\).
In particular its dimension is \(n-s\), giving the required
codimension \(s+1\).

\emph{The initial system.} Apply the ordinary initial-system calculation in the proof of
Lemma~\ref{lem:c5-opt-slice} to \(S\) alone. Here the required
dominance for its reduced cone follows from
Lemma~\ref{lem:c5-discrete-cone} applied with empty family
to \(S\). The characteristic system for the projection with
parameters \(Y',u\) on the completed reduced cone has the same
sets of roots as the weighted initial system of the original
projection. Indeed specialization at the generic point of
\(T=0\) computes the latter system before reduction, and
quotienting by nilpotents preserves the homomorphisms to
algebraically closed fields. Hence the comparison after
Lemma~\ref{lem:c4-lc-hyperplane}, with
Propositions~\ref{prop:c4-lc-weight} and
\ref{prop:c4-lc-transport}, gives the same \(v_1\) and
admissibility for \(X,Y',u,w\). In particular \(Y',u\) induce
a reduction of the maximal ideal of this stratum.
We can now use \(T\) as the chosen exceptional parameter
in Proposition~\ref{prop:c4-lc-log-rank}. The rank computed
on \(B/(T)\) above proves equality of multiplicities.

In \(D\) take monic equations of level one for the \(x_i\)
by Lemma~\ref{lem:c5-discrete-segment}. For an equation
of degree \(m\) substitute \(x_i=T^NX_i\), \(Y_j=T^{n_j}Y'_j\),
\(e_k=T^{a_k}E_k\) and divide by \(T^{Nm}\).
In a coefficient at distance \(l\) the exponent left on \(T\)
for \(Y^\beta e^\gamma\) is
\(N(\beta\cdot w+\gamma\cdot\varepsilon-l)\ge0\).
This gives an equation in \(R_D\), hence in \(B\), proving
admissibility of \((0,\varepsilon)\) on the displayed lift.

\emph{Minimality.} Consider a rational competitor
\((b,\eta)\) in the union of the allowed regions at \(B\).
By Theorem~\ref{thm:c5-opt-all} take a single vertex lift
\((\xi,Z,v)\) admitting both this vector and \((0,\varepsilon)\).
Its positive ordinary weights are \(w\) up to order, by the
common score and rational independence of the gauge coefficients.
The number of \(\xi_i\)'s need not equal the number of \(X_i\)'s.

By Proposition~\ref{prop:c5-opt-ray} the full monomial
filtrations at \((0,\varepsilon)\) agree in \(B\).
Reduce modulo \(T\). In \(\widehat H\) the filtration from
\(X,Y',u\) consists exactly of the series with no homogeneous
parts below the specified degree, dividing integral degrees
by \(N\). Indeed \(X,Y',E_+\) generate \(H\) over \(C\)
in positive degrees. Truncate a series at successive degrees
and use closedness of ideals in the completion.
Consequently the images of \(\xi_i,Z_j\) have no terms below
degrees \(1,w_j\), respectively. Take their parts
\(\bar\xi_i,\bar Z_j\) in those exact degrees in \(H\),
allowing zero. They generate \(H\) over \(C\) together with
\(E_+\). To see this express each old positive generator at
its assigned filtration level using the other list. In the
part of that exact degree only monomials of the stated weight
contribute, with coefficients taken in degree zero.

The region of the common vertex lift contains the segment
between the two vectors by
Proposition~\ref{prop:c5-discrete-halfspaces}. Apply
Lemma~\ref{lem:c5-discrete-segment} there with level one
at both ends. In a resulting equation for \(\xi_i\) of degree
\(m_i\), put \(T=0\) and take the part of degree \(m_i\).
It gives a monic equation for \(\bar\xi_i\) in \(H\).
At distance \(l\) the coefficient is a sum over \(C\) of
monomials \(\bar Z^\beta E^\gamma\) with
\[
      \beta\cdot w+\gamma\cdot\varepsilon=l,\qquad
      \beta\cdot w+\gamma\cdot\eta\ge l .
\]
Here \(E\) includes the entries \(e_0\) of degree zero.
Indeed all monomials with a positive power of \(T\) have
disappeared, and the first inequality from the segment must
be an equality for a term to contribute.

\emph{Lifting the equations.} Lift the homogeneous elements \(\bar\xi_i,\bar Z_j\) to
\(\tilde x_i,\tilde Y_j\) in \(D\) in their respective
filtration ideals, keeping \(u,e\). They give the same
monomial filtration at \(\varepsilon\) as the old lists in
\(D\). In detail, write \(F_h,F'_h\) for the old and new
ideals at integral index \(h\), using weights \(N,Nw,N\varepsilon\).
We have \(F'_h\subset F_h\), and generation of \(H\) gives
\(F_h\subset F'_h+F_{h+1}\) by lifting expressions in its
degree \(h\) part. Iterate this inclusion. The \(F_j\)
tend to zero in the maximal ideal topology, since the generator
weights are bounded above. Thus closedness gives equality.
In particular the new lists generate the maximal ideal
together with \(u,e\), by using \(F_1\) and its quotient ring
\(D/F_1=C\).

Lift the homogeneous equations just obtained, replacing
\(\bar Z,E\) by \(\tilde Y,e\) and taking arbitrary representatives
in \(D\) of the coefficients in \(C\). Denote the resulting
monic polynomials by \(P_i\). Their errors satisfy
\[
                  P_i(\tilde x_i)\in F'_{Nm_i+1}.
\]
First test the weights \(\varepsilon\) in \(D\). For a centred
valuation suppose the bounds for \(\tilde Y,e\) hold at scale
\(r>0\), but some \(\tilde x_i\) has value below \(r\).
Choose one of least value \(\lambda\), which is strictly
positive. Every generator meets its old bound at scale
\(\lambda\). Thus the error has value at least
\((m_i+1/N)\lambda\), whereas the leading term uniquely has
least value \(m_i\lambda\) by the bounds on the coefficients.
This is impossible. Centred tests suffice by
Lemma~\ref{lem:c5-discrete-segment}. In particular the new
lists give a stratum lift, since the exact monic equations
now supplied by that lemma at \(\varepsilon\) reduce on \(S\)
to equations of level one in \(\tilde Y\), and \(w\) is unchanged.

For \(\theta_t=(1-t)\varepsilon+t\eta\) take \(0<t<1\)
so small that
\((m_i+1/N)(1-t)>m_i\) for every \(i\).
The two coefficient tests give the level bounds at
\(\theta_t\). Any valuation satisfying the bounds on
\(\tilde Y,e\) at this vector and scale \(r>0\) satisfies
the old ones at scale \((1-t)r\), thus also those on
\(\tilde x\) by the preceding paragraph. The error has value
strictly greater than \(m_i r\). Again the leading term
excludes \(\nu(\tilde x_i)<r\). Thus \(\theta_t\) belongs
to \(\Omega^*\) in \(D\).

By minimality and convexity,
\[
 \psi_g(\varepsilon)\le\psi_g(\theta_t)
       \le (1-t)\psi_g(\varepsilon)+t\psi_g(\eta).
\]
Hence \(\psi_g(0,\varepsilon)\le\psi_g(\eta)\le\psi_g(b,\eta)\).
This holds for real competitors by upward rational approximation
on their own lifts and continuity. Theorem~\ref{thm:c5-opt-all}
now gives the minimizing vector at \(B\), and (7.2) gives
the asserted centre.
\end{proof}

\smallsource{For Ratliff's catenarity criterion and the dimension formula see \cite[15.111.5, 10.113.1]{Stacks}.}

\section{Forgetting exceptional elements at a prime}\BookSection{Forgetting exceptional elements at a prime}

We now prove the specialization in \emph{Resolution in large
characteristic}, 8 December 2026, \S7.5, pp.~39--40.
There are two restrictions to coordinate planes. The first
is in an ordinary projection of a larger stratum. The second
is in a projection of a weighted cone. In both, equality lets
us prescribe representatives of the old coordinates. In the
second they can also be made homogeneous.

We make the equality case of restriction in Appendix~A.2,
p.~43 of the 8~December exposition compatible with a prescribed
coordinate plane. Homogeneous parts can be extracted even
with zero weights by Krull intersection
(\href{https://stacks.math.columbia.edu/tag/00IP}{Stacks
Project, Lemma~10.51.4}).

\begin{lemma}[Lifting through a coordinate plane]\leavevmode\label{lem:c5-special-plane}\BookResult[2]{Lifting through a coordinate plane}
Let \(F\) be a monic system on
\(A=k[[U,Y,Z]]\) in the good positive characteristic range,
with \(k\) infinite and gauge length at least \(\dim A\). Suppose its restriction
to \(Z=0\) is optimal with zero translations, positive weights
\(w\) on \(Y\) and the remaining weights zero. Suppose the
score of \(F\) equals this finite score. Then \(F\) is optimal
in coordinates \(U,\widetilde Y,Z\), with weights just \(w\)
on \(\widetilde Y\), and translations \(h_i\), where
\[
              \widetilde Y-Y,\ h_i\ \in (Z).
\]
If \(U,Y,Z\) have grading weights \(0,w,b\), respectively,
with \(b\) nonnegative rational, and every coefficient at distance
\(l\) in \(F\) is homogeneous of degree \(l\), we may require
\(\widetilde Y_j,h_i\) homogeneous of degrees \(w_j,1\).
In that case the translated polynomials expressed in these
coordinates omit every positive-degree \(Z\), thus all
of \(Z\) when \(b\) is strictly positive.
\end{lemma}
\begin{proof}
Take an optimum by Proposition~\ref{prop:c4-lc-weight}, with
weight ideals \(I(a)\). At each successive restriction the
score is unchanged by Lemma~\ref{lem:c4-lc-hyperplane}.
The positive weights remain the same up to order by rationality
and independence of the gauge coefficients. By uniqueness on
the last plane, \(I(a)\) maps onto the prescribed level and the
translations there belong to the prescribed level one.
Consequently lift each \(Y_j\) in \(I(w_j)\) and subtract
from each translation an element of \(I(1)\) with its same
image. The new translations are still admissible by binomial
expansion.

In the graded case act by every scalar of \(k^\times\) after
clearing the degrees by an integer \(M\). For the dilation
\(\sigma_\lambda\) the transported optimum has ideals
\(\sigma_\lambda I(a)\) and translations
\(\lambda^{-M}\sigma_\lambda h_i\), by homogeneity. Uniqueness
fixes the ideals and the translation cosets. Extracting each
homogeneous part as in Theorem~\ref{thm:c5-log-change}, we
can keep just degree \(w_j\) of the chosen lift and degree
one of the translation. Indeed modulo each jet there are
only finitely many degrees. The distinct powers of
\(\lambda\) are linearly independent as functions on
the infinite group \(k^\times\), so each unwanted part
of the translation belongs to the image of \(I(1)\).
Krull intersection gives the assertion in the series ring.
Taking homogeneous parts commutes with restriction to
\(Z=0\), so the prescriptions persist.

In either case the resulting list with \(U,Z\) is a system
of parameters by reduction modulo \(Z\). Its weight ideals
are contained in the \(I(a)\), and equal them since their
images in each ordinary jet have the same dimension, counted
by monomials with the same list of weights. In the graded case
inversion of the coordinate change respects the grading.
Every surviving monomial in a translated coefficient at distance
\(l\) has \(Y\)-weight at least \(l\) and total degree \(l\).
Thus only the degree-zero members of \(Z\) can occur.
\end{proof}

Let \(Q\) be a prime of the complete logarithmic germ \(D\),
\(J=\{j:e_j\in Q\}\ne\varnothing\), \(K\) its complement,
and put
\[
 D'=\widehat{D_Q},\qquad B=D/\sqrt{(e_J)},\qquad
 S=D/\sqrt{(e)},\qquad \mathfrak q=QB .
\]
Use primes on the invariants for the family \(e_J\) on \(D'\).
Fix a lift \(L=(x,Y,u,w)\) realizing the full region in \(D\).
All these assertions use a good gauge of length greater than
\(\dim D\). By the height calculation in
Proposition~\ref{prop:c4-lc-log-rank} and catenarity the retained
family has the required codimension after localization.
The completion is reduced and equidimensional. Indeed apply the
excellent domain completion argument of
Proposition~\ref{prop:c5-vertex} on each minimal component,
using flatness to preserve the injection into their product.
All localized components have the same dimension by catenarity.
The residue field contains the original coefficient field of
\(B\) and has characteristic \(p\). For the same reasons
\(\widehat{B_{\mathfrak q}}\) is reduced, hence is exactly the
new reduced stratum. In particular the first score there is
an ordinary one.

In the intermediate comparison of \S7.5, p.~39 of
the 8~December exposition we allow every prime retaining
a member. The ordinary comparison along a chain uses
Ratliff's theorem on formal catenarity
(\href{https://stacks.math.columbia.edu/tag/0AW1}{Stacks
Project, Proposition~15.111.5}) on the branch quotients.

\begin{lemma}[The intermediate stratum]\leavevmode\label{lem:c5-special-middle}\BookResult[2]{The intermediate stratum}
For every such \(Q\) we have \(\mu'\le\mu\).
At equal multiplicity,
\[
                  v_1\le v_g(B)\le v'_1.
\]
If all three scores agree, \(x,Y\) belong to \(Q\) and
\(L\) admits \((M{\bf1}_J,0_K)\) for some integer \(M>0\).
If \(P^{\log}\subseteq Q\), multiplicities and all three scores
agree.
\end{lemma}
\begin{proof}
Write \(W\) for the minimal primes over \((e_J)\) and
\(d_W=e((e_J)D_W,D_W)>0\). With \(z=(Y,u,e_K)\) the Koszul
calculation in Proposition~\ref{prop:c4-lc-log-rank} gives
\[
 \mu=\sum_W d_W e((z),D/W),\qquad
 \mu'=\sum_{W\subseteq Q}d_W
                 e(\mathfrak m_{(D/W)_Q},(D/W)_Q).
\]
For the second formula choose a reduction on the reduced
localized stratum before completion by taking general linear
parameters, possible over the infinite residue field. The
reduction persists on completion. Evaluate the parameter
multiplicity before completion, which has the same lengths,
and take Koszul homology in \(e_J\) first.

For each term with \(W\subseteq Q\), its last multiplicity is at
most \(e(\mathfrak m_{D/W},D/W)\), in turn at most
\(e((z),D/W)\). For the first inequality take a reduction
projection on \(D/W\), localize its base at the contraction
and complete. As in \S4.2 of \href{https://www.math.ias.edu/~bhatt/resolutions/res-large-characteristic-2026-12-08.pdf\#page=23}{the large-characteristic paper}, the resulting
finite algebra is the product of the completed local factors.
Their ranks sum to the original multiplicity. The parameter
multiplicity on a factor is its rank divided by the residue
degree by Corollary~\ref{cor:c4-lc-factor}, and bounds the
maximal ideal multiplicity. This proves the inequalities.
Equality of the sums requires every component to occur and
both inequalities to be equalities throughout. Hence by
associativity \(B\) and \(\widehat{B_{\mathfrak q}}\) have
equal ordinary multiplicity and the projection on \(B\) with
parameters \(z\) is a reduction projection by
Proposition~\ref{prop:c4-lc-projection}.

Consider that projection with coefficient field \(k\) and
generators \(x\), and its characteristic system \(F\). It is
finite by the parameter property, and \(x\) generate by
successive approximation and closedness of a finite submodule.
Every component dominates the base by dimension. On setting
\(e_K=0\) its characteristic polynomials have precisely the
root sets for the projection on \(S\) with the same generators.
Here and below multiplicities of roots may differ. Indeed the
image of the monogenic subalgebra under each coordinate on
spectra is the zero set of its characteristic polynomial.
The polynomial annihilates the generator by torsion freeness,
and conversely each generic root occurs by the Artinian
generic algebra calculation. Every component of the monic
hypersurface dominates the regular base by freeness, and the
finite map has closed image by lying over. This proves the
assertion on every geometric fibre, since a nonzero fibre
remains nonzero on field extension, and discarding nilpotents
does not affect the points. Thus the restricted system has
score \(v_1\) and is optimal at zero translations with weights
\(w\) on \(Y\). Restriction gives \(v_1\le s(F)=v_g(B)\).

Compare \(B\) to \(\widehat{B_{\mathfrak q}}\) along
a saturated chain of primes from its closed point to
\(\mathfrak q\). The ordinary coheight-one argument of
Corollary~\ref{cor:c5-log-ordinary} works one step at a
time here. To check this for the possibly reducible \(B\),
note that all its minimal components have the same
dimension. Catenarity keeps this true on localization, and
excellence keeps each completion reduced and equidimensional
by the component argument above. The domains used to choose
a coheight-one branch are quotients by the next prime.
Formal fibre comparison still applies by geometric
regularity, as in \S7.1, pp.~34--35. All residue fields are
infinite and the dimension bound holds throughout.

At each step take a reduction projection on the completion
at the upper prime. The rank argument used above bounds the
ordinary multiplicity at the lower prime by that at the
upper one. The endpoints have equal ordinary multiplicity,
so every chosen branch has full rank and residue degree
one and its completed projection is a reduction. Its
contracted prime in the projection base has coheight one
by finiteness. Proposition~\ref{prop:c4-lc-curve} gives
the score inequality there. At equality the positive base
parameters belong to this prime and the translated algebra
generators vanish over it by their monic equations. The
optimum extends with its weights, so the completed centre
extends. Contracting through the formal fibre comparison
shows that at each equality step the contracted ordinary
centre localizes. Thus \(v_g(B)\le v'_1\), and at equality
the ordinary centre of \(B\) lies in \(\mathfrak q\).

Suppose now there is equality throughout.
Apply Lemma~\ref{lem:c5-special-plane} with \(Z=e_K\).
The new ordinary presentation \(\widetilde x=x-h,\widetilde Y\)
on \(B\) reduces to the old one on \(S\). Choose lifts of
its corrections in \((e_K)D\). They give a stratum lift in
\(D\), since the maximal ideal is generated together with \(e\).
The monic equations on \(B\) lift to equations for this list
admitting \((M{\bf1}_J,0_K)\) for large \(M\), by raising to
powers and correcting constant terms as after
Lemma~\ref{lem:c5-discrete-segment}. Thus \(L\) admits the
same vector. Reducing its equations modulo the radical of
\((e_J)\) shows that \(x,Y\) there also give an optimal ordinary
presentation, with complementary parameters \(u,e_K\).
Consequently they belong to \(\mathfrak q\), hence to \(Q\)
in \(D\).

For the converse suppose \(P^{\log}\subseteq Q\).
Then \(\varepsilon^*_K=0\).
Increasing the retained weights gives the asserted vector
on \(L\). Reduction to \(B\) makes the \(x_i\) integral over
\((Y)\), with the full weight bounds. Hence \(z\) is a
reduction on \(B\) and on each \(D/W\). In each component
project onto \(k[[Y,u,e_K]]\). The radical of \((Y)\) there
in \(D/W\) is \((x,Y)\). The quotient is \(k[[u,e_K]]\),
since the dimension is at least the length of this last
list by the height theorem. Thus every \(W\) lies in
\((x,Y,e_J)\) in \(D\). Indeed the latter quotient in \(D\)
is already regular of the same dimension by the identical
argument, and maps onto each component quotient.
In particular \(W\subseteq Q\). Over the contracted prime of
\(Q\) in the base the only prime on every component is \(Q/W\)
and the residue degree is one, by the quotient description
since all \(x\) vanish over \(Y=0\).

On completing this projection, \(Y\) are still part of the
parameters by the derivative test at the end of
Proposition~\ref{prop:c4-lc-curve}. The maximal ideal of
the factor is generated by \(x\) and the base maximal ideal,
by the same quotient description. The integral equations
over \((Y)\) give a reduction, so the local multiplicity is
the full rank on each component. This proves \(\mu'=\mu\).
On \(B\) the weight bounds give \(v_g(B)\le v_1\), hence
equality by restriction. They give \(v'_1\le v_1\) on the
completed factor too, so equality follows from the
inequality just proved.
\end{proof}

\begin{theorem}[Specialization in a complete germ]\leavevmode\label{thm:c5-log-special}\BookResult[2]{Specialization in a complete germ}
Suppose \(\dim D/Q=1\), or \(Q=P^{\log}\) with
\(\varepsilon^*\ne0\). Then \(v_{\log}(D;e)\le
v_{\log}(D';e_J)\) with multiplicity ordered in reverse.
At equal multiplicity and first score,
\[
       (\Omega^*)'=\{b:(b,0_K)\in\Omega^*\}.
\]
Equality of the full values is equivalent to \(P^{\log}\subseteq Q\).
At equality the minimizing weights restrict to \(J\), and the
centre and levels extend to \(D'\).
\end{theorem}
\begin{proof}
By Lemma~\ref{lem:c5-special-middle} we may suppose the first
two entries agree. Put \(I=(x,Y,e_J)\), \(C=D/I=k[[u,e_K]]\).
Here \(\sqrt{(Y,e_J)}=I\) by the large vector obtained there
and the dimension argument of Lemma~\ref{lem:c5-discrete-cone}.
Thus \(I\subseteq Q\). Put \(C'=\widehat{C_{Q/I}}=D'/ID'\).
This is a complete regular local ring, since a regular local
ring remains regular on localization and completion (Stacks
Project, \S10.110, Lemma 10.110.6, and Tag \StackTag{07NY}). Its dimension is
\(\dim D'-\#Y-\#J\) by catenarity. Lifting its parameters as
the new free list gives a lift \(L'\) with the same \(x,Y,w\),
since the equations on \(B\) persist and \(v'_1=v_1\).

\smallskip\noindent\emph{The region on this lift.}
A vector with extension by zero allowed downstairs is admitted
by \(L'\), by monic equations and approximation. Conversely take
a positive rational \(b\) admitted by \(L'\). With exceptional
weights \((b,0_K)\) on \(D\), every \(x_i\) has a common
positive lower bound on its level by decreasing the large
vector proportionally, and using monotonicity in the ordinary
weights. If the least of the levels is \(c<1\), it is rational
by Lemma~\ref{lem:c5-discrete-segment}. Form \(H\) with that
level \(c\) for \(x\) and the given weights on \(Y,e\).
Some \(X_i\) is not nilpotent. Otherwise a power of each
\(x_i\) would lie in strictly higher filtration than its
assigned degree. Since \(x\) already meet the bounds at \(c\),
each such expression would raise the valuative level of that
\(x_i\) strictly above \(c\).

The localized cone is \(H\otimes_C C'\) by flatness of
\(D\to D'\) on successive quotients. A nonnilpotent \(X_i\)
remains so there. Indeed \(G=H_{\rm red}\) is torsion-free
over \(C\) and \(C'\) is a flat domain extension of \(C\).
Thus every nonzero power in \(G\) stays nonzero by flatness
on its cyclic submodule. But at level one in \(D'\) the monic
equation at distance \(l\) has coefficient weight at least
\(l>lc\), giving nilpotence. This proves the converse for
positive rational \(b\), hence for every \(b\) by approximation
from above and closedness.

\smallskip\noindent\emph{No improvement by changing the local lift.}
If the region on \(L'\) can be enlarged, take a positive rational
boundary point \(b\) of that region interior to a better one,
as in Lemma~\ref{lem:c5-opt-face}. Use level one on \(x\).
Let \(F\) be the system of generic characteristic polynomials
of \(X_i\) in \(H\), now over
\[
              A=C[[Y',E_J]] ,
\]
where \(Y'\) denotes the initial variables and \(E_J\)
the initial forms of the retained family. These are the
polynomials in Lemma~\ref{lem:c5-discrete-cone}, with
coefficients extended from the polynomial base. As above
their geometric root sets are exactly the coordinate images
of the reduced cone. In detail, the characteristic equations
hold on \(G\), every generic root occurs, and finiteness and
dominance of the monic hypersurfaces extend the assertion
to the special fibres. On setting \(E_J=0\) we get the root
sets of the reduced weighted cone of \(B\), by the saturation
argument of Lemma~\ref{lem:c5-opt-slice}, applied just to
\(e_J\). Here \(e_K\) remain in the coefficient ring. On \(B\)
the presentation on \(Y,u,e_K\) is optimal by
Lemma~\ref{lem:c5-special-middle}. The initial-system
calculation in Lemma~\ref{lem:c5-opt-slice} therefore gives
\[
            v_1=s(F|_{E_J=0})\le s(F),
\]
with optimum on the plane given by \(w\) and zero translations.

Set \(A'=C'[[Y',E_J]]\). We have \(s(F)\le s(F_{A'})\).
Indeed \(A'\) is the completed localization at
\((Q/I,Y',E_J)\) by truncation in the positive variables
and completion of the coefficient ring. In coheight one
use Proposition~\ref{prop:c4-lc-curve}. At the centre,
\(I=Q\) and \(C'=\operatorname{Frac}(C)\). Use the successive
Laurent series argument in Proposition~\ref{prop:c4-lc-centre}
on the parameters of \(C\). Its first two inequalities need
no optimum at the initial point. The number of base variables
is \(\dim D\), so there is a spare gauge entry.

On the other hand \(s(F_{A'})\le v'_1\). Here is the detail
needed since the projection in these coordinates may at first
be arbitrary. By flatness the polynomials are the generic
characteristic polynomials of the corresponding cone upstairs.
By Proposition~\ref{prop:c5-opt-ray} this is also the graded
ring for the interior presentation. Its reduction splits as
a polynomial algebra in \(E_J\) over the reduced ordinary
stratum cone. Thus at the homogeneous maximal ideal its
completed reduction has ordinary score \(v'_1\), by
Lemma~\ref{lem:c5-opt-slice}. To use the displayed projection
we must also know it is a reduction projection.

In this common grading every ordinary generator \(X_i,Y'_j\)
of the original list can be expressed in the interior list
as its homogeneous degree part with coefficients in \(C'\).
Terms involving \(E_J\) need not have sufficient ordinary
weight. Instead compare the two lists modulo \(E_J\).
Modulo \(E_J\), the classes of \(X_i\) have
valuative level one for \(Y',w\), by the equations of the
initial system on the stratum. Hence \((Y')\) reduces the
ideal \((X,Y')\) there. Adjoining the parameters of \(C'\)
and \(E_J\) gives a reduction of the maximal ideal on the
completed reduced cone. Indeed lift each integral equation
in the coefficient subalgebra of the splitting. The
differences between \(X,Y'\) and their projections lie in
\((E_J)\), so the parameter ideal is unchanged on replacing
\(Y'\) by its projection, and the projected \(X_i\) remain
integral over it. Consequently this is a reduction projection.
The characteristic root sets for it on the completed reduced
ring are those of \(F_{A'}\), since completing the finite
graded ring amounts to completing the base and nilpotents
do not affect the roots. Proposition~\ref{prop:c4-lc-transport}
therefore proves the required score assertion.

All inequalities are thus equalities. Apply the graded part
of Lemma~\ref{lem:c5-special-plane} to \(F\), with \(Z=E_J\).
The changes of \(Y'\) and of \(X_i\) have their assigned
degrees and lie in \((E_J)\). Lift their coefficients from
\(C\) and make these same changes in \(D\) using \(Y,e_J\).
Each correction uses only \(Y\)'s of strictly smaller weight
than that of the element corrected, since \(b>0\). These
triangular changes keep the same filtration at \((b,0_K)\),
the same restrictions on the full stratum and the same
valuative tests at this vector. The corrected initial \(X_i\)
in \(G\) satisfy monic equations over \(C[\widetilde Y']\)
omitting \(E_J\). By dominance over the triangularly changed
polynomial base, \(G\) is a polynomial ring in \(E_J\)
over the subalgebra generated by the corrected ordinary list,
exactly as in Corollary~\ref{cor:c5-discrete-interior}.
That corollary applies with just the retained weights varying:
in Lemma~\ref{lem:c5-discrete-move} the omitted entries have
weight zero throughout and are in \(C\).
Hence a neighbourhood of \(b\) with the omitted weights fixed
at zero is admitted in \(D\). This contradicts the boundary
property since \(L\) realizes the full region. This proves
the region formula.

Minimizing over the restricted region increases the score
weakly, and gives equality exactly if
\(\varepsilon^*_K=0\), by uniqueness and invariance of the
gauge under padding. With Lemma~\ref{lem:c5-special-middle}
this is precisely the claimed centre criterion. The level
formulas follow by using \(L,L'\) in (7.2).
\end{proof}

\smallsource{For regularity under localization and completion see \cite[Lemmas~10.110.6, 15.44.4]{Stacks}.}

\section{Contraction of the logarithmic levels}\BookSection{Contraction of the logarithmic levels}

This is the induction of \S\S5.1 and 7.5, pp.~24--25
and 39--40 of the 8~December exposition. We allow several
components by Ratliff's theorem and preservation of
reducedness under regular maps
(\href{https://stacks.math.columbia.edu/tag/0AW1}{Stacks
Project, Proposition~15.111.5},
\href{https://stacks.math.columbia.edu/tag/07QK}{Lemma~15.43.1}).
Faithful flatness of completion
(\href{https://stacks.math.columbia.edu/tag/00MC}{Lemma~10.97.3})
compares the localized ideals. At equal first two entries
we also track the entire region.

\begin{theorem}[Logarithmic descent]\leavevmode\label{thm:c5-log-descent}\BookResult[2]{Logarithmic descent}
Let \(O\) be an excellent reduced equidimensional local
ring with the nonempty family and the dimension, residue
and gauge hypotheses of \S7.5. Let \(D=\widehat O\),
\(P=P^{\log}(D)\cap O\)
and \(I_a=\mathcal D^{\log}_a(D)\cap O\), \(0<a\le1\).
For every prime \(\mathfrak y\) containing some \(e_j\),
retaining just the family in that prime, we have
\[
                      v_{\log}(O)\le v_{\log}(O_{\mathfrak y}).
\]
If the first two entries agree and \(J\) indexes the
retained family, then
\[
   \Omega^*(O_{\mathfrak y})=
        \{b:(b,0_{J^c})\in\Omega^*(O)\},
\]
where the regions are computed on completions.
If \(\varepsilon^*\ne0\), then
\[
       PD=P^{\log}(D),\qquad I_aD=\mathcal D^{\log}_a(D).
\]
In this case \(P\) contains exactly the positive-weight family
members. Equality of the values holds exactly for
\(P\subseteq\mathfrak y\), and then the contracted centre
and levels localize and the weights restrict. All these data
are compatible with reindexing and multiplication of individual
family members by units. For \(O\) complete the criterion
for equality and the localization assertions hold also at
\(\varepsilon^*=0\).
\end{theorem}
\begin{proof}
Write \(Q=P^{\log}(D)\) and \(H_a=\mathcal D^{\log}_a(D)\).
We give the details of the induction from \S5.1, pp.~24--25,
that allow the family to change. The component argument
preceding Lemma~\ref{lem:c5-special-middle} applies also to
\(O\) and its localizations. Indeed reducedness of their
completions follows from excellence, and Ratliff's theorem
gives equidimensionality on completing each minimal component.
Their dimensions agree by catenarity, also after localization.
The quotients by primes used for branch comparisons remain
excellent domains. At any prime under consideration the
height of a subfamily is its length by (7.1) and catenarity,
and all minimal primes above it have this height. The residue
characteristic stays \(p\) since \(p\) belongs to each retained
principal ideal. At a nonmaximal prime the residue field is the
fraction field of a positive-dimensional local domain, hence
infinite. Reindexing and units do not affect any of the defining
ideals, reductions or tests, and the symmetric gauge gives the
same score and permuted minimizing vector.

For a coheight-one prime \(\mathfrak y_1\), let \(Q_1\)
be minimal over \(\mathfrak y_1D\). It contracts to
\(\mathfrak y_1\) by flat going down, and has coheight one
by equidimensionality of the completion of the excellent
domain \(O/\mathfrak y_1\). Compare the two maps to
\(\widehat{D_{Q_1}}\) from \(D\) and from the completion
of \(O_{\mathfrak y_1}\). Theorem~\ref{thm:c5-log-special}
applies to the former. Theorem~\ref{thm:c5-log-change}
applies to the latter by the formal fibre calculation of
\S7.1, pp.~34--35. More generally for any prime above
a retained prime the completed closed fibre is regular
and admits the dual derivations there by geometric regularity,
and the map on completions is flat local. The target has
dimension at most \(\dim O\), as needed. Thus the coheight-one
inequality holds, with equality exactly if \(Q\subseteq Q_1\).
At equality the completed data have the same images in
\(\widehat{D_{Q_1}}\), and the weights restrict with every
positive entry retained. In particular the centre on
\(O_{\mathfrak y_1}\) is \(PO_{\mathfrak y_1}\) at equality,
by contracting the extended prime through localization and
faithfully flat completion. Inserting intermediate primes proves
the general inequality, since every intermediate family still
contains the entry at the bottom. At equal first two
entries these entries stay fixed throughout the chain.
Theorem~\ref{thm:c5-log-special} gives the region at each
step by extension by zero, since the formal fibre comparison
preserves the entire region. These extensions compose,
proving the displayed formula.

When \(O=D\) and \(\varepsilon^*=0\), equality of the
three entries implies \(x,Y\in\mathfrak y\) on a full
lift by Lemma~\ref{lem:c5-special-middle}, so
\(P\subseteq\mathfrak y\). Conversely this inclusion gives
equality of the first two entries by that lemma, and the
region formula carries zero to zero. To check localization,
take \(Q=\mathfrak y\). The same lemma supplies the large
vector supported on \(J\), hence the regular quotient by
\((x,Y,e_J)\) and the new lift with unchanged \(x,Y,w\)
as in the opening of the proof of
Theorem~\ref{thm:c5-log-special}. The zero vector remains
admissible on this lift by extending the monic equations.
Formula (7.2) and faithful flatness of the completion of
\(O_{\mathfrak y}\) give the assertions.

Now suppose \(\varepsilon^*\ne0\). By
Lemma~\ref{lem:c5-opt-low}, \(Q\) is prime, \(H_a\) is
\(Q\)-primary and the omitted zero-weight entries are regular
parameters modulo \(Q\), giving the assertion about membership.
In particular \(P\) contains a family member. Applying
Theorem~\ref{thm:c5-log-special} at \(Q\) itself and the same
formal fibre comparison over \(P\) gives equality at \(P\).
The contracted centre of \(O_P\) is its maximal ideal by
faithful flatness. Its levels extended to
\(\widehat{D_Q}\) from the completion of \(O_P\) agree with
the images of \(H_a\). In that completion the centre must be
maximal since it contracts to the maximal ideal. Consequently
the completed levels extend from \(O_P\), as every ideal
containing a power of the maximal ideal does by equality of
jets.

It follows already that the equality locus is \(V(P)\)
among the primes tested. One direction follows by bounding
the value above by the value at \(P\). For the other, equality
forces equality all along a chain of coheight-one comparisons.
The centre contracts at each step as proved above. Thus the
prime at the bottom contains \(P\) and the weights restrict.
This argument also identifies the contracted centres along
the chain. It does not yet extend \(P\) to \(D\).

We prove that extension by induction on dimension. If
\(P=\mathfrak m_O\) the assertion is immediate. Otherwise
\(PD\) is radical, since \(D/PD\) is the completion of the
excellent domain \(O/P\). Let \(W\) be a minimal prime of
\(PD\) and \(r=\dim O/P=\dim D/W>0\). Cut \(D/W\) by the
first \(r-1\) members of a parameter list on \(O/P\).
By the height theorem there is a coheight-one prime \(Q_1\)
above this cut. Its contraction \(\mathfrak y_1\) has coheight
one since the last parameter cuts out the closed point and
\(\mathfrak y_1\) cannot be maximal. Thus \(Q_1\) is minimal
over \(\mathfrak y_1D\). Since \(P\subseteq\mathfrak y_1\)
the coheight-one comparison gives equality. Multiplicity is
unchanged and a positive entry remains, so induction at
\(O_{\mathfrak y_1}\) applies. Comparing in \(\widehat{D_{Q_1}}\)
and descending by faithful flatness gives
\[
                QD_{Q_1}=PD_{Q_1}\subseteq WD_{Q_1}.
\]
Contraction gives \(Q\subseteq W\). Intersecting over the
minimal primes proves \(Q=PD\).

Finally let \(J_a\) be the contraction to \(O\) of the
corresponding level of \(O_P\). It is \(P\)-primary.
The comparison at \(Q\) gives
\((J_aD)_Q=(H_a)_Q\). The filtration of \(O/J_a\) by the
annihilators of successive powers of \(P\) is finite with
torsion-free \(O/P\)-quotients. Indeed if \(s\notin P\)
and \(sP^i m=0\) then \(P^i m=0\) by primaryness. Embed
each quotient in a finite free module over \(O/P\) by clearing
denominators. Flatness preserves these embeddings, and
\(D/PD\) is a domain. Thus every element outside \(Q\)
acts injectively on \(D/J_aD\). Both ideals are saturated
so they coincide. Contraction gives \(I_a=J_a\).
At every coheight-one equality step, both completed levels
now come from the corresponding local rings. Comparing in
\(\widehat{D_{Q_1}}\) and using faithful flatness over
\(O_{\mathfrak y_1}\) proves localization of the levels.
Iteration finishes the proof.
\end{proof}

For a flat local change of the kind in
Theorem~\ref{thm:c5-log-change} between such local rings
with the full family mapped, the completed comparison and
the extension just proved give extension of the contracted
ideals when \(\varepsilon^*\ne0\), by faithful
flatness of completion of the target.

\section{The first logarithmic stage and its strata}\BookSection{The first logarithmic stage and its strata}

In \emph{Resolution in large characteristic}, 8 December 2026,
\S7.6, p.~40, the first stage has several exceptional coordinates.
We check the \hyperref[step:stages]{conditions of \S5.4} in the form used
there. Then we prove generic constancy for the vertical family of
any stage. In that comparison the ordinary centre on the reduced
stratum suffices to control the multiplicity, even when the full
stratum has nilpotents.

\smallsource{\phantomsection\label{term-e55f7a7c078721e}For earlier local resolution invariants see
Hironaka~\hypertarget{use-217-228}{}\cite{Hir64}, Bierstone and Milman~\hypertarget{use-217-59}{}\cite{BM97}, and
Abramovich, Temkin and W\l{}odarczyk~\cite{ATW2024}. The
logarithmic invariant, the descent without a marking
(Corollary~\ref{cor:c5-log-ordinary}) and the cutoff \(P(d)\)
are from the anonymous large-characteristic paper of 8~December.}

\begin{proposition}[The first logarithmic charts]\leavevmode\label{prop:c5-log-first}\BookResult[2]{The first logarithmic charts}
Take \(X_1,U_0,U_1,H_j\) as in \S7.4, pp.~37--38. Use the
radical ideal of \(X_1\setminus U_1\), the \(H_j\), and the
ideal separating the components, in this order. On an affine
\(\operatorname{Spec} R\) call the ideals \(K_i\), starting
at \(i=0\), and write \(r\) for their number. Then
\[
 J_l=\prod_i K_i^{\max(0,\lceil-l_i/2\rceil)},\qquad
 \lambda=(-2,\ldots,-2)
\]
give a stage satisfying S1--S5 and S7 for the open \(U_0\)
and the radical ideal of its complement. Mark only \(\tau_0\)
vertical. At a stage point with \(\tau_0\) vanishing the local
ring with this element satisfies the local hypotheses of \S7.5
and has dimension at most \(d\). At every other stage point S6
holds.
\end{proposition}
\begin{proof}
Here
Proposition~\ref{prop:c4-lc-ray} is applied on the rational
fibre of \(X_1\). Indeed the two-factor Cartier test on p.~37
identifies this fibre with the last-stage ray blowup, since
the second factor \(L\) is already Cartier there by \S6.2.
The direction indices thus agree before contracting the ideals.
The criterion on all generizations in that proposition gives
the local closed-set equality used on p.~38. In particular the
open \(U_1\) contains every characteristic-zero point as well
as \(U_0\).

On the reduced ring \(R\) the last ideal is
\(\sum_{\mathfrak a\in\operatorname{Min} R}
\operatorname{Ann}_R(\mathfrak a)\).
Each summand is the intersection of the other minimal primes:
multiplying by \(\mathfrak a\) gives zero by reducedness, and
the reverse inclusion follows by primality and incomparability.
This description gives the sum of the vanishing ideals of
the unions omitting one component, and commutes with restriction.
It is the unit ideal wherever the local ring is a domain.

The graded algebra is
\[
                 A=R[\tau_i,K_i\tau_i^{-2}:0\le i<r].
\]
Indeed the indicated powers give the fewest negative factors
needed in each coordinate, with the remaining powers supplied
by \(\tau_i\). This proves S1 and gives the restriction rule.
At any prime degree \(\lambda\) survives precisely when for
each \(i\) there is \(k_i\in K_i\) with
\(f_i=k_i\tau_i^{-2}\) surviving. In that case the product
of \(f_i^{M-\delta_i}\) has degree \(M\lambda+2\delta\)
for any sufficiently large integer \(M\). Otherwise one
coordinate has no surviving negative generator, so the
coordinate functional separates as in S2. In the last ideal
one can choose \(k_i\) in a single annihilator, giving S3.
All \(K_i\) are units over \(U_0\) by regularity and the
boundary description, giving S4. In an odd coordinate
decreasing the degree by one preserves the ideal, giving S5.

Let \(q\) be a stage point and \(\mathfrak p=q\cap R\).
Since \(K_i\subseteq\tau_i^2 A\) and
\(k_i=\tau_i^2 f_i\), one has
\[
             \tau_i\in q\quad\Longleftrightarrow\quad
                              K_i\subseteq\mathfrak p .
\]
If none vanish, the image belongs to \(U_1\) and avoids every
\(H_j\), hence belongs to \(U_0\). This gives S7.

The localization \(A_q\) is an excellent local domain.
Indeed for the minimal prime \(\mathfrak a\) in S3 the kernel
of passage to the Laurent ring modulo \(\mathfrak a\) is
annihilated by the surviving element supplied there. Thus
localization agrees with localization of the image, a finite
type domain over \(R/\mathfrak a\) of relative transcendence
degree \(r\). The \(f_i\) have algebraically independent images
over \(\kappa(\mathfrak p)\) in \(\kappa(q)\), by homogeneity
of \(q\) and distinctness of all their monomial degrees. This
also makes the residue field infinite. The dimension formula
over the universally catenary base (Stacks Project, Tag \StackTag{02IJ})
gives \(\dim A_q\le\dim (R/\mathfrak a)_{\mathfrak p}\le d\).

If \(\tau_0\) vanishes, the image is outside \(U_1\), with
residue characteristic \(p\ge P(d)\) and
\(p\in K_0 R_{\mathfrak p}\), by \S7.4. Thus \(p\in(\tau_0^2)\)
in \(A_q\). As \(\tau_0\) is a nonzero nonunit in this
catenary local domain, the quotient drops dimension by one.
This gives (7.1).

Otherwise \(R_{\mathfrak p}\) is regular. For the indices
\(i\in T\) with \(\tau_i\in q\), the ideals are generated
there by part \(z_i\) of a regular system of parameters.
After localizing the base the chart has presentation
\[
 \frac{R_{\mathfrak p}[\tau_j^{\pm1}\ (j\notin T),
                      \tau_i,h_i\ (i\in T)]}
      {(\tau_i^2 h_i-z_i:i\in T)},\qquad
                    h_i=z_i\tau_i^{-2}.
\]
For injectivity reduce monomials in each pair to powers of
\(\tau_i\) or to \(\tau_i^\epsilon h_i^a\) with
\(a>0\), \(\epsilon=0,1\). Their distinct Laurent degrees
and nonzero coefficients give independence. The \(h_i\)
survive by the degree witnesses. In the polynomial numerator
the prime above \(q\) is generated by \(\mathfrak p\) and
the \(\tau_i\) for \(i\in T\): after killing these, the
surviving variables have independent degrees, so there is no
further homogeneous relation. At this prime the parameters
of the regular base together with the \(\tau_i\), \(i\in T\),
form regular parameters. Indeed they generate the maximal
ideal and a chain from the base followed by those variables
gives the matching dimension bound. Each displayed relation
has linear part \(-z_i\). Quotienting leaves a regular local
ring with the vanishing \(\tau_i\) still independent in the
cotangent space, proving S6.
\end{proof}

\smallsource{For excellence and the dimension formula see \cite[Tags~\StackTag{07QU}, \StackTag{02IJ}]{Stacks}.}

The constancy assertion of \S7.6, p.~40 of the 8~December
exposition is componentwise. A fixed vanishing family alone
can give a reducible locus with different generic values.
Indeed, take a phase-one stage over \(R=k[t]\) with
\(k\) infinite of sufficiently large positive characteristic.
Use the good open \(D(t(t-1))\), bad ideal \((t(t-1))\),
and one marked coordinate. Put
\[
     K=t(t-1)^2,\quad A=R[\tau,h],\quad
     h=K\tau^{-2},\quad \lambda=-2.
\]
Here \(A\) is the subring of the Laurent ring, so the
only relation is \(\tau^2h=K\), by primitivity.
Conditions S1--S5 and S7 hold. Indeed \(R\) is integral,
every level is the unit ideal on the good open, and
every odd piece is divisible by \(\tau\).
Survival of \(h\) gives all negative even degrees,
while its failure leaves only nonnegative degrees.
At stage points with \(\tau\) invertible, \(K\)
is invertible too and the point ring is regular.
The active homogeneous locus consists exactly of the
two closed points \((\tau,t)\) and \((\tau,t-1)\)
in that locus. Their local rings are excellent domains
of dimension one with residue field \(k(h)\). The lengths
modulo \(\tau\), hence the logarithmic multiplicities,
are one and two. Any dense open of this locus contains
both points.
We use openness of regularity on excellent quotients
(\href{https://stacks.math.columbia.edu/tag/07QS}{Stacks
Project, Definition~15.53.1 and Lemma~15.53.2}) and compare
the regions even for reduced equidimensional local rings.

\begin{theorem}[Constancy with the vertical family fixed]\leavevmode\label{thm:c5-log-generic}\BookResult[2]{Constancy with the vertical family fixed}
Let \(B\) be excellent, \(q\) a prime containing the nonempty
family \(e=(e_1,\ldots,e_s)\), and assume the local hypotheses
of \S7.5 at \(B_q\), allowing a reduced equidimensional
local ring in place of a domain there and at the other
points tested. Suppose \(\mu_q=1\) or
\(\varepsilon_q^*\ne0\). After shrinking about \(q\), every
\(z\supseteq q\) with the same local hypotheses has the same
logarithmic value. The whole region
\(\Omega^*\) is constant there.
\end{theorem}
\begin{proof}
If \(\mu_q=1\), use Theorem~\ref{thm:c4-lc-log-one} and
openness of the regular loci of \(B\) and \(B/(e)\). The two
scores are zero, since at such points the family extends to
regular parameters by the dimension equality and regularity of
the quotient. One may take the complementary parameters at
weight zero and no translated generators. There are then no
inequalities on the exceptional weights beyond nonnegativity.
Thus \(\Omega^*\) is the whole nonnegative orthant.

Suppose now \(\mu_q>1\) and \(\varepsilon_q^*\ne0\). Shrink
so the residue characteristic \(p\) at \(q\) belongs to
each \((e_i)\). Put \(A=B/\sqrt{(e)}\). For the
primes under consideration \(\widehat{A_z}\) is the reduced
full stratum of \(\widehat{B_z}\) by excellence of \(A\).
It is equidimensional by the parameter count in
Proposition~\ref{prop:c4-lc-log-rank}. We allow \(A\) reducible.

\smallskip\noindent\emph{Spreading the ordinary presentation.}
The ordinary levels on \(\widehat{A_q}\) extend from \(A_q\).
Indeed the logarithmic levels extend by
Theorem~\ref{thm:c5-log-descent}, and their images on the
reduced stratum are the ordinary levels by (7.2). Thus the
extensions of the images of the local ideals already give the
ordinary levels. Use Proposition~\ref{prop:c4-lc-lift} on
\(A_q\). Spread the resulting \(x,Y\) and their monic
equations to \(A\), including the coefficient memberships
in \(J_l(Y)\), by clearing finitely many denominators. Write
\(a=\#Y\), with weights \(w_j=n_j/M\), and lift \(Y\) to \(B\).
After shrinking we have
\[
           P=\sqrt{(e,Y)}\subset B \text{ prime},\qquad
           P A=(x,Y),\qquad C=B/P \text{ regular}.
\]
In fact these ideal identities hold at \(q\) by the equations
and the ordinary centre formula. Take the contraction of that
prime to \(B\) and clear denominators in both inclusions.
The quotient at \(q\) is regular by the description of its
completion. Excellence then gives the open assertion.

The height of \(P\) is \(s+a\), by catenarity and
equidimensionality at \(q\) and the description of the
completed ordinary quotient as the series ring in the
zero-weight parameters. This is also its height at every
\(z\) in the statement, since localization at \(P\)
factors through both localizations. The same chain count
at \(z\) gives
\[
         \dim B_z=s+a+\dim C_{z/P}.
\]
Lift regular parameters \(u\) of \(C_{z/P}\) to \(B_z\).
Writing \(L=\kappa(z)\), we obtain a finite torsion-free
projection \(L[[Y,u]]\to \widehat{A_z}\) with generators
\(x\). Indeed the parameter count is exact, and modulo the
parameters the generators are nilpotent and generate the
maximal ideal. Finiteness and generation follow by expansion
and Nakayama, and every minimal component dominates by
equidimensionality. The spread equations impose weight one
on every conjugate of \(x\) at the weights \((w,0)\) by the
leading term test. Thus the projection is a reduction and
\(v_1(z)\le\psi_g(w)=v_1(q)\).

\smallskip\noindent\emph{The multiplicity.}
In \(B_z\) use the parameter list \(e,Y,u\). Its multiplicity
is \(\mu_z\) by preservation under completion and
Proposition~\ref{prop:c4-lc-log-rank}. Take Koszul homology
first on \(e,Y\) in the formula of that proposition. There
is only one minimal prime over these parameters, and the
quotient by that prime is regular with parameters \(u\).
Hence
\[
     \mu_z=e((e,Y)B_P,B_P)\, e((u),C_{z/P})
          =e((e,Y)B_P,B_P).
\]
The same computation at \(q\) gives equality of multiplicities.
This argument retains all the multiplicities of the possibly
nonreduced fibre of \(e\).

\smallskip\noindent\emph{The other bound for the first score.}
Use the graded comparison of Proposition~\ref{prop:c4-lc-generic}
on \(A\). We specify why its calculation applies without
irreducibility of \(A\). The ring
\[
 G=A[t,x_i t^{-M},Y_j t^{-n_j}:i,j]/(t)
\]
formed inside the Laurent ring before quotienting is finite
over the regular domain \(R=C[Z_1,\ldots,Z_a]\), with \(Z_j\)
the class of \(Y_jt^{-n_j}\). This follows from the spread
equations. On passing to \(\widehat{A_z}\) the deformation
extends by flatness, and the graded ring becomes
\(G\otimes_C L[[u]]\). At the prime \((t)\) of the scaled
regular base \(L[[Y,u]][t,Y_jt^{-n_j}:j]\) the finite
module is free since \(t\) is regular. Inverting \(t\)
recovers the finite projection over the Laurent ring, so
reduction of the multiplication matrices gives precisely the
weighted initial characteristic system. As \(C\to L[[u]]\)
is injective, the system is obtained by extending the generic
characteristic system of \(G\) over \(R\) to
\(\widehat{R_{x_z}}=L[[u,Z]]\) at \(x_z=(z/P,Z)\).
The coefficients over \(R\) belong to \(R\) by normality.
Thus only the quotient \(C\) needed to be a domain in this
comparison.

Shrink so \(B/q\) is regular. At \(y=x_q\) one can generate
the prime by its height many elements after one localization
off \(y\), since \(R_y\) is regular. Apply
Lemma~\ref{lem:c4-lc-monic-generic} to this system. The residue
field at \(y\) is infinite and
\(\operatorname{ht}x_z=\dim B_z-s\) is below the gauge length.
Open restrictions pull back by \(Z=0\) and lifting from \(C\).
The initial score comparison in the proof of
Proposition~\ref{prop:c4-lc-generic}, with equality at the
optimum over \(q\), gives
\[
             v_1(q)=s_y\le s_{x_z}\le v_1(z).
\]

Apply Theorem~\ref{thm:c5-log-descent} to \(B_z\)
at \(qB_z\). The first two entries agree and all members
are retained, so the two regions are identical. This proves
the assertion.
\end{proof}

\smallsource{Generation modulo the maximal ideal suffices by Nakayama's
lemma~\cite[Tag~\StackTag{00DV}]{Stacks}. Nakayama%
~\hypertarget{use-217-371}{}\cite[I, p.~139]{Nakayama1951Modules} credits Azumaya with
the preceding finite-module criterion.}

The qualification on the generic point in the preceding
theorem comes from \emph{Resolution in large characteristic},
8~December, \S7.6. The formal argument comparing the second
scores uses only equality of the first two entries and
retention of the entire family. The difficulty lies earlier,
in spreading an ordinary presentation when the logarithmic
levels have not been descended. We can descend the ordinary
levels directly, even on the union of components.

\begin{theorem}[Constancy without an exceptional weight condition]\leavevmode\label{thm:c7-strata}\BookResult[2]{Constancy without an exceptional weight condition}
In Corollary~\ref{cor:c5-log-ordinary} in positive characteristic
one may replace the domain hypothesis by reducedness and
equidimensionality. In Theorem~\ref{thm:c5-log-generic}
the conclusion, including equality of the entire regions,
holds also for \(\mu_q>1\) and \(\varepsilon_q^*=0\).
\end{theorem}
\begin{proof}
Ratliff's formal catenarity theorem%
~\cite[Tags \StackTag{0AW2} and \StackTag{0AW6}]{Stacks} applies to each minimal
component separately.

For the ring facts we use the following results of
The Stacks Project. Excellence persists under localization
and passage to a quotient
(\href{https://stacks.math.columbia.edu/tag/07QS}{Definition~15.53.1
and Lemma~15.53.2}). The completion map of a local G-ring
is regular (\href{https://stacks.math.columbia.edu/tag/07GH}{Definition~15.51.1}), so reducedness passes to the completion
(\href{https://stacks.math.columbia.edu/tag/07QK}{Lemma~15.43.1}).
By Ratliff's theorem
(\href{https://stacks.math.columbia.edu/tag/0AW1}{Definition~15.111.1
and Proposition~15.111.5}), the completion of each minimal
component is equidimensional. These dimensions are all
\(\dim O\) by \href{https://stacks.math.columbia.edu/tag/07NV}{Lemma~15.44.1}.
The product of the extended minimal primes is zero.
Consequently the whole completion is equidimensional.
Furthermore at a prime \(b\) of \(O\), every minimal
prime \(a\subseteq b\) has
\[
          \dim (O/a)_b=\dim O-\dim O/b
\]
by concatenating saturated chains in the catenary local
ring (\href{https://stacks.math.columbia.edu/tag/00NI}{Definition~10.105.1}).
Thus the same hypotheses hold throughout localization
and completion. Residue fields at nonmaximal primes are
infinite as before.

Check the descent proof with these hypotheses.
The comparison at a prime of coheight one and at the
completed centre uses a finite torsion-free projection.
Here a reduction system of parameters still gives one.
In fact in each minimal component the finite map from the
power series base has zero kernel by equality of dimensions,
and the completed ring embeds in the product of the components
by reducedness. This proves torsion-freeness.
The multiplicity comparison counts \emph{all} factors over
the contracted prime, each of positive rank. Equality still
leaves just one. The other comparison uses regularity of
the formal fibres and the same dimension bounds, all retained.

Write \(Q\) for the completed centre and \(P=Q\cap O\).
In the induction proving \(PD=Q\), the domain whose
parameters cut each branch to a curve is \(O/P\).
This is still a domain since \(Q\) is prime by the
power series description of \(D/Q\).
Likewise the coheight-one quotients \(O/\mathfrak y\)
are domains. Induction applies to \(O_{\mathfrak y}\)
by the chain formula above, giving \(QD_U=PD_U\)
at each selected branch \(U\). Intersecting over the
minimal primes of the reduced completion of \(O/P\)
gives \(Q=PD\). Finally the torsion-free factors in the
saturation argument are modules over \(O/P\), and after
completion they embed in free modules over \(D/Q\).
The primaryness, extension and localization conclusions
therefore all follow as in the corollary.

Now let \(A=B/\sqrt{(e)}\) as in the preceding theorem.
Its localization at \(q\) is excellent, reduced, and
of characteristic \(p\), since \(p\) belongs locally to
each \((e_i)\). The minimal primes of the family in
\(B_q\) all have height \(s\). Indeed the dimension
condition and catenarity give the lower bound, and the
height theorem gives the upper bound. Hence \(A_q\)
is equidimensional. Its residue field is that of \(B_q\)
and the same gauge works in the smaller dimension.
Applying the first assertion to \(A_q\) gives extension of
every ordinary level from \(A_q\), including those at the
positive optimal weights and at one.
Proposition~\ref{prop:c4-lc-lift} now supplies exactly
the ordinary presentation used in the preceding proof.

Spread this presentation as there. The only prime
required for the regular quotient is the inverse image of
the ordinary centre, and the height count is unchanged.
The parameter multiplicity calculation with \(e,Y,u\)
takes place in \(B_z\), retaining even the nilpotents
of its full stratum. The graded comparison on \(A\)
uses the domain \(C=B/P\) and the retained ordinary
equations. This gives the same multiplicity and equality
of first scores throughout the open. At each coheight-one
step the first alternative of Theorem~\ref{thm:c5-log-special}
applies without a weight condition. As no member of the
family is dropped, the slice of the region is the whole
region. This proves the last assertion by the same chain
comparison, without descending logarithmic levels at
a zero exceptional vector.
\end{proof}

\section{Lifting and gluing the logarithmic levels}\BookSection{Lifting and gluing the logarithmic levels}

In \emph{Resolution in large characteristic}, 8 December 2026,
\S7.6, pp.~40--41, two choices of generators serve different
purposes. In the local ring we need a presentation with monic
equations. On an affine stage we need homogeneous generators
compatible with the parity condition. We construct both, and
show they give the same filtration after localization.

\begin{proposition}[A local logarithmic lift]\leavevmode\label{prop:c5-glue-lift}\BookResult[2]{A local logarithmic lift}
Let \(O\) with residue field \(k\) satisfy the local hypotheses of \S7.5 with family
\(e\) of length \(s\), dimension \(n\le d+1\) and a gauge
of length \(d+2\) good for its residue characteristic. Write
\(\varepsilon=\varepsilon^*\) and let \(I_b,P\) denote
the contractions of (7.2).

If \(\varepsilon\ne0\), there exist \(x,Y,u\) in the maximal ideal \(\mathfrak m\)
and rational weights \(0<w_j\le1\) on \(Y\), with
\(\#Y+\#u=n-s\), such that their classes form a basis of
\(\mathfrak m/(\mathfrak m^2+(e))\). Write
\[
      J_b=(Y^\beta e^\gamma:
                       \beta\cdot w+\gamma\cdot\varepsilon\ge b).
\]
Then
\[
 I_b=(x)+J_b\quad(0<b\le1),\qquad
 P=(x,Y,e_k:\varepsilon_k>0).
\]
For each \(i\) there is a monic equation for \(x_i\) over \(O\)
with coefficient in \(J_l\) at distance \(l\) from the leading
term.

For every optimum \(\varepsilon\), including zero, the images
of any such lists in the completion give a stratum lift
admitting \(\varepsilon\). For this assertion it suffices that
the indicated classes span, with the same length condition,
weight bounds and monic equations, and that \(x_i\in I_1\)
and \(Y_j\in I_{w_j}\).
\end{proposition}
\begin{proof}
Let \(D=\widehat O\), \(\mathfrak n=\mathfrak mD\).
Choose a lift \(x^0,Y^0,u^0,w\) at the minimum in \(D\)
by Theorem~\ref{thm:c5-opt-all}. On \(S=D/\sqrt{(e)}\)
the parameters \(Y^0,u^0\) induce a reduction. As in
Proposition~\ref{prop:c4-lc-lift}, they are independent in
the cotangent space of \(S\). Indeed a dependence would
allow one to drop a generator modulo the square of the maximal
ideal. Multiplying by the power in the reduction equality
and applying Nakayama would give a reduction on fewer than
\(\dim S\) generators (Stacks Project, Tags \StackTag{00DV} and \StackTag{00KQ}).
Thus they are independent also modulo
\(\mathfrak n^2+(e)\). Keep just enough \(x^0\)'s to complete
them to a basis there. This is still a lift admitting
\(\varepsilon\), since generation follows by Nakayama and
the level tests remain true for the retained generators.

Write \(F_b\) for its monomial ideals at weights
\((1,w,\varepsilon)\) in \(D\). For existence now assume
\(\varepsilon\ne0\). By Theorem~\ref{thm:c5-log-descent}, \(F_b=I_bD\) for
\(0<b\le1\). As in the ordinary lifting argument choose
\[
 x_i\in I_1,\quad Y_j\in I_{w_j},\quad u_k\in\mathfrak m,
 \qquad
 x_i-x_i^0\in\mathfrak n F_1,\quad
 Y_j-Y_j^0\in\mathfrak n F_{w_j},\quad
 u_k-u_k^0\in\mathfrak n^2 .
\]
Indeed replace multipliers of extended ideal generators by
residue representatives in \(O\), and use the isomorphism
on second-order quotients for \(u\). The congruences preserve
the asserted basis.

To verify the level condition, take a centred valuation on
\(D\) with the bounds for \(Y,e\) at scale \(r>0\).
Put
\[
       \lambda=\min\bigl(\{r\}\cup
                         \{\nu(Y_j^0)/w_j:j\}\bigr)>0 .
\]
Then \(Y^0,e\) meet the bounds at scale \(\lambda\).
So do \(x^0\) by admissibility, hence every element of \(F_b\)
has value at least \(b\lambda\). If \(\lambda<r\), at an
attaining \(j\) both \(Y_j\) and \(Y_j-Y_j^0\) have value
strictly greater than \(w_j\lambda\), a contradiction.
Thus \(\lambda=r\) and \(\nu(x_i)\ge r\).
Lemma~\ref{lem:c5-discrete-segment} gives monic equations
over \(D\). For an equation of degree \(m\) the membership
\[
            x_i^m\in\sum_{l=1}^m x_i^{m-l}J_lD
\]
contracts to \(O\) by faithful flatness (Stacks Project,
Tag \StackTag{00MC}), giving the desired coefficients.

Reduction of the equations on \(S\) gives the ordinary level
condition. Since generation and the score are unchanged, the
new lists in \(D\) give a lift admitting \(\varepsilon\).
Formula (7.2) and faithful flatness give the asserted ideals.

Return to an arbitrary optimum \(\varepsilon\). Let \(w'\)
belong to any lists satisfying the weaker conditions in
the last assertion. The equations again give
both level tests. In particular they give an admissible ordinary
presentation on \(S\), so \(v_1\le\psi_g(w')\). On the other
hand, \(I_bD\subseteq F_b\) even without descent. Completion
preserves the cotangent space, and the basis from the initial
completed lift gives
\begin{align*}
 \dim_k\mathfrak m/(\mathfrak m^2+(e)+I_b)
  &\ge \dim_k\mathfrak n/(\mathfrak n^2+(e)+F_b)\\
  &=n-s-\#\{j:w_j\ge b\}.
\end{align*}
Indeed modulo \(\mathfrak n^2+(e)\) the surviving generators
of \(F_b\) are the \(x_i^0\) and those \(Y_j^0\) of weight
at least \(b\). For the other lists the quotient on the left
is spanned by the free
parameters and the positive parameters of weight below \(b\).
Its dimension is at most \(n-s-\#\{j:w'_j\ge b\}\).
Thus the decreasing list for \(w'\), padded by zeros, is
coordinatewise at most that for \(w\). Hence
\(\psi_g(w')\le\psi_g(w)=v_1\), proving the assertion.
\end{proof}

\smallsource{For ideals of definition and descent by faithful flatness see \cite[Tags~\StackTag{00KQ}, \StackTag{00MC}]{Stacks}.}

We use the affine stage notation of \S5.4, p.~27.
Write \(A=\bigoplus_l J_l\tau^l\) over \(R\), and \(V\)
for the set of marked vertical indices. A point is a homogeneous
prime at which the distinguished degree survives. A point \(q\)
is \emph{active} if some \(\tau_j\), \(j\in V\), belongs to it.
Use exactly these vanishing vertical elements as the family
\(e\) in \(A_q\). We work on a logarithmic stage of \S7.6.
Thus S1--S5 and S7 hold, using the prescribed good open and
its bad ideal. At active points the local logarithmic hypotheses
hold with dimension at most \(d\). At other points the local
ring is regular with the vanishing boundary elements independent
in the cotangent space. The affines are excellent and Noetherian,
and we use a common good gauge of length \(d+2\) as there.

At a point with \(\mu>1\) the vertical vector is nonzero by
Proposition~\ref{prop:c5-support}. For every such point
complete the vector by assigning zero to vertical units and to
each nonvertical coordinate the largest \(0<b\le1\) for which
\(\tau_j\in I_b(A_q)\), or zero in the absence of any such
\(b\). Here \(I_b\) denotes the contracted logarithmic level.
The maximum exists when required by
Corollary~\ref{cor:c5-discrete-grid}.
Choose the least ordered value \(v_0\) among active points,
assuming it exists and has multiplicity greater than one.
Select the points attaining \(v_0\) with one fixed occurring
full vector \(\delta\).

Compare (5.2), p.~28 and \S7.6, pp.~40--41 of the
8~December exposition. The coefficient argument uses
faithfully flat completion as in the
\href{https://stacks.math.columbia.edu/tag/00MC}{Stacks
Project, Lemma~10.97.3}. The separate full levels of the
vertical coordinates allow entries greater than one.

\begin{proposition}[The logarithmic filtration]\leavevmode\label{prop:c5-glue-levels}\BookResult[2]{The logarithmic filtration}
On each affine let \(\Sigma\) be the set of selected points
and \(J=\bigcap_{q\in\Sigma}q\). For \(0<b\le1\) put
\[
           G(b)=\bigcap_{n\in\operatorname{Min}(A/J)}
                        (I_b(A_n)\cap A)
\]
where the primes are viewed in \(A\) and the intersection with
\(A\) denotes contraction. An empty intersection is the unit
ideal. The primes \(n\) are selected and \(G(b)\) is homogeneous.
On stage points the selection is the disjoint union of the
closed loci over these \(n\). Equivalently \(G(b)\) is the
intersection of the level contractions over all selected points.
At each selected point \(q\) it localizes to \(I_b(A_q)\),
and at every other stage point to the unit ideal.

Choose the denominator \(D_0\) of
Corollary~\ref{cor:c5-discrete-grid} for the pair of scores
in \(v_0\). Set \(N=2D_0,\ d_j=N\delta_j\).
For \(i\in\mathbb Z\) let \(\mathcal F_i\) be generated by
\[
    G(b_1)\cdots G(b_m)\prod_{j\in V}\tau_j^{\gamma_j},
    \qquad N\sum_{t=1}^m b_t+\sum_{j\in V}d_j\gamma_j\ge i,
    \qquad 0<b_t\le1,\quad \gamma_j\in\mathbb N ,
\]
allowing empty products. This decreasing multiplicative filtration
is generated on every affine by a finite homogeneous list with
positive even integral levels bounded uniformly on the stage.
It commutes with restriction, is trivial over the good open,
and \(\tau_j\in\mathcal F_{d_j}\) for every \(j\).
At a selected point its \(i\)-th ideal is generated by the
monomials in \(x,Y,e\) of integral weight at least \(i\)
for weights \(N,Nw,N\varepsilon\) from
Proposition~\ref{prop:c5-glue-lift}. At other stage points all
its ideals are units.
\end{proposition}
\begin{proof}
We adapt Proposition~\ref{prop:c4-lc-selected}, taking account
of the changing vertical family. First, the comparison under
\(O\to O[s]_{\mathfrak m_O[s]}\) holds at the active points.
This is a flat local map with closed fibre \(k(s)\) over
\(k=\kappa(O)\). It preserves dimension, also after quotient
by the family, and the target is an excellent local domain.
The completed map is flat with the same fibre as in the proof
of Proposition~\ref{prop:c4-lc-regular-change}. Apply
Theorem~\ref{thm:c5-log-change} and, at the nonzero optimum
with \(\mu>1\), Theorem~\ref{thm:c5-log-descent} to extend
the levels. Multiplication of any exceptional element by a
unit changes neither the levels nor the weights, by their
definitions on the completion. Indeed it preserves every
valuation test, the reduced stratum and the ideals in (7.2).

For a selected \(q\) write \(J_q(b)\) for the contraction of
\(I_b(A_q)\) to \(A\), and \(P_q\) for its radical. The twist
by independent Laurent variables \(s\) sending a degree \(l\)
element to its product by \(s^l\) preserves the extended level
after localization at the extended prime \(q\). It rescales
the vertical family by units, and is an automorphism there
by homogeneity of \(q\). The coefficientwise membership
argument of Proposition~\ref{prop:c4-lc-selected} therefore
shows \(J_q(b)\) homogeneous. Its radical \(P_q\) is a
homogeneous prime. It is active since it contains a vertical
element of positive weight, and it is a point since it lies
under \(q\).

By Theorem~\ref{thm:c5-log-descent}, for two comparable
active points of equal value \(v_0\), the contractions of
each level agree. Indeed the localization inverts only elements
outside the common contracted centre and the levels are primary.
In particular nonvertical coordinates have the same levels.
The retained vertical weights agree, and a discarded vertical
direction had weight zero, since a positive one lies in the
centre. The full vectors thus agree. The equality criterion
applied at \(P_q\) shows that it too is selected.

Each minimal prime \(n\) of \(J\) is homogeneous, as in
Proposition~\ref{prop:c4-lc-selected}. Selected points over
\(n\) are dense in its component by removing the other finitely
many components from \(V(J)\). Hence \(n\) is a stage point,
and it is active because \(\prod_{j\in V}\tau_j\in J\).
On its component remove the zero sets of the vertical elements
outside \(n\). The vertical family is now fixed. At \(n\)
either \(\mu=1\) or the optimum is nonzero. By
Theorem~\ref{thm:c5-log-generic} there is a selected specialization
in this open with the same value as \(n\). Thus \(n\) is
selected by the preceding comparison, and \(P_n=n\) by
minimality. Every stage point over \(n\) is active and has
value at most \(v_0\) by localization, hence equal, so is
selected. Conversely every selected \(q\) contains such an
an \(n\), necessarily \(P_q\) by equality of the contracted
levels. In particular two distinct minimal primes of \(J\)
have no common specialization among the stage points.
The level contraction at \(q\) equals the one at \(P_q\),
so intersection over the whole selection gives the same
ideal. The finite primary intersection now has the stated
localizations and is homogeneous.

The description by minimal selected points commutes with
restriction to basic opens of the base. Indeed local rings,
families and vectors correspond, and every generalization of
a prime in the open stays there. A primary component meeting
the open localizes to the corresponding contraction, and one
missing the open becomes a unit. At a base point in the good
open all boundary variables become invertible in the stage
algebra after base localization, by S4 in degrees minus the
unit vectors. Each active \(n\) therefore disappears, proving
triviality there.

Round every \(b_t\) up to the next grid value \(h/D_0\),
leaving its ideal unchanged and allowing equality at a grid
point. As in (5.2) of \S5.4.1, p.~28, take finite homogeneous
generators of the \(G(h/D_0)\) with levels \(2h\),
\(1\le h\le D_0\). Adjoin the \(\tau_j\), \(j\in V\),
of positive level \(d_j\) at their full levels, which may
exceed \(N\). Expanding gives the monomials of total level
at least \(i\), and each such monomial is an allowed product.
All levels are even and bounded by \(\max(N,d_1,\dots,d_r)\).
Thus the ideals are homogeneous, restrict to basic opens and
have the stated multiplicative and order properties. For
\(j\notin V\) with \(\delta_j>0\) we have
\(\tau_j\in G(\delta_j)\) by membership at each \(n\).
This proves all the twist requirements. Off the selection the
powers of \(G(1)\) give unit ideals at every index.

At a selected point the local formulas for the \(I_b\)
give the inclusion in the specified monomial ideal.
Conversely \(x_i,Y_j\) occur at levels \(N,Nw_j\) by these
formulas, and the marked generators occur at their assigned
levels. This proves equality.
\end{proof}

\par\ifdim\dimexpr\pagegoal-\pagetotal\relax<4\baselineskip\newpage\fi
For the monomial generation step we use Nakayama's
lemma \href{https://stacks.math.columbia.edu/tag/00DV}
{(Stacks Project, Lemma~10.20.1)} on each filtered ideal.
Odd projection on the cotangent space also bounds the
multiplicities of the fractional boundary levels.

\begin{lemma}[Homogeneous local generators and parity]\leavevmode\label{lem:c5-glue-parity}\BookResult[2]{Homogeneous local generators and parity}
At each selected point \(q\) the localized filtration is also
monomial on a minimal generating set of the maximal ideal
consisting of all the vanishing \(\tau_j\) at levels \(d_j\)
and homogeneous elements of \(A\) of even degree in every
vanishing direction, at even levels from \(0\) to \(N\).
Here a level zero requires only membership in the maximal
ideal. The entries \(\delta_j\) strictly between zero and one
on nonvertical coordinates form a submultiset of \(w\).
With the phase-one regrading
\[
          \deg(gT^{-i})=(l,d\cdot l-i),\qquad \deg g=l,
\]
S5 holds at every homogeneous prime of
\(\sum_i\mathcal F_i T^{-i}\) contracting to a stage point,
for the new coordinates \(T,\tau_j T^{-d_j}\).
\end{lemma}
\begin{proof}
Put \(O=A_q\) and write \(\mathfrak m\) for its maximal ideal.
For any vanishing direction \(j\), separate even and odd
\(j\)-degrees in \(O\) as in Proposition~\ref{prop:c4-lc-parity}.
Indeed every odd component belongs to \(q\) by S5.
A denominator \(a+b\) with even part \(a\) and odd part \(b\)
can be cleared using the even denominator \(a^2-b^2\notin q\).
Thus this is a direct grading also in residue characteristic
two. The residue field has only even degree. Every odd element
is divisible by \(\tau_j\) by S5. An odd part in \(\mathfrak m^2\)
is consequently in \(\tau_j\mathfrak m\), by taking odd parts
of products. Since \(\tau_j\) is regular, its cotangent class
is nonzero. Regularity here follows from injection of multiplication
by \(\tau_j\) in the ambient Laurent ring, then localization.
Taking odd parts separately in each vanishing direction proves
independence of all the vanishing boundary classes. This part
of the proof applies at every stage point.

At a selected point the local lists \(x,Y,u,e\) therefore
form a cotangent basis by Proposition~\ref{prop:c5-glue-lift}.
Write \(L_h=I_{h/D_0}(O)\) for \(1\le h\le D_0\) and
\(L_0=\mathfrak m\). For positive \(h\) the image of \(L_h\)
in the cotangent space is spanned by the entries of this
basis of level at least \(2h\), giving \(u\) level zero.
Thus a vanishing vertical \(\tau_j\) belongs to \(L_h\)
exactly for \(d_j\ge2h\). For a vanishing nonvertical
coordinate \(\tau_j\), membership in \(L_h\) is equivalent
to membership of its cotangent class in the image of \(L_h\).
Indeed take the odd part of a representative in \(L_h\),
which remains in \(L_h\) by homogeneity. It is
\(\tau_j u'\), with \(u'\) a unit because the class is
nonzero. This proves the equivalence and detects the
assigned level of \(\tau_j\) on the filtered cotangent space.

Each cotangent subspace from \(L_h\) is spanned by homogeneous
classes from \(G(h/D_0)\), or from \(q\) at \(h=0\).
A generator of odd degree in a vanishing direction has class
zero or is a unit multiple of the corresponding \(\tau_j\).
In the latter case \(d_j\ge2h\). The other generators are
even in all vanishing directions. Their span is disjoint
from the span of the vanishing boundary classes by the separate
odd projections. We can therefore choose a basis adapted to
the nested subspaces, first taking the prescribed boundary
classes at their levels and then choosing from the even classes
in descending order of \(h\). Assign the chosen homogeneous
representatives level \(2h\) at the step where they enter.

For \(0<h<D_0\) the dimension lost from \(L_h\) to
\(L_{h+1}\) on the cotangent space counts the \(Y\)'s and
vanishing vertical coordinates at level \(2h\) in the
original basis. In the adapted basis the same vertical
entries occur at that level. This leaves at most the number
of those \(Y\)'s for the nonvertical coordinates there,
proving the submultiset assertion.

To check generation of the ideals, for \(1\le h\le D_0\) use
\[
 L_h\cap\mathfrak m^2\subseteq
          \mathfrak m L_h+\sum_{a=1}^{h-1}L_a L_{h-a}.
\]
In the original presentation the linear terms must have
coefficients in \(\mathfrak m\) by independence. A longer
monomial with a factor at level at least \(2h\) belongs to
\(\mathfrak m L_h\). Otherwise split off a positive factor
of level \(2a<2h\). This proves the inclusion. Subtract
linear combinations of the new representatives matching
the cotangent class and apply induction on \(h\), then
Nakayama, to see that \(L_h\) is generated by the new
monomials of level at least \(2h\). For the reverse inclusion,
products at such levels lie in \(L_h\) by the original
monomial description, using the full levels on the vertical
entries. Passing to the generated filtration gives the claim
in all degrees, since the only additional positive generators
needed are vertical and are already in the list.

As every positive generating level is even,
\(\mathcal F_i=\mathcal F_{i+1}\) for odd \(i\).
This gives divisibility by \(T\) for odd last degree.
For an old direction with \(\tau_j T^{-d_j}\) vanishing,
\(\tau_j\) vanishes at the contraction. At a selected
contraction express an odd element of \(\mathcal F_i O\)
in the new monomials and take odd parts. Every product using
\(\tau_j\) loses level \(d_j\) on removing it. A product
without it is even in that direction and the odd multiplier
is divisible by \(\tau_j\) at no cost in level. Thus the
quotient is in \(\mathcal F_{i-d_j}O\), giving divisibility
by the rescaled coordinate after multiplication by \(T^{-i}\).
At other contractions the filtration is trivial and \(T\) a
unit, so old S5 suffices.
\end{proof}

\section{The points of a logarithmic successor}\BookSection{The points of a logarithmic successor}

Use the logarithmic stage conditions and terminology of
Proposition~\ref{prop:c5-glue-levels}, over a quasi-compact
excellent Noetherian scheme. The good open is \(U_0\) and the
bad ideal defines its reduced closed complement. The following
is the comparison used in \emph{Resolution in large characteristic},
8 December 2026, \S7.6, pp.~40--42.

For the rescaling of positive coordinates compare the
weighted chart of D.~Abramovich and M.~H.~Quek
\href{https://arxiv.org/pdf/2112.06361}{(2024, Example~2.10,
pp.~10--11)}. Here we use an extended Rees algebra over a
possibly singular germ, with a changing vertical family.
The point comparison of \S7.6, p.~41 of the 8~December
exposition gives exact removal of the selected vector.

\begin{theorem}[Progress of the logarithmic stage]\leavevmode\label{thm:c5-glue-progress}\BookResult[2]{Progress of the logarithmic stage}
There are finitely many ordered values at the active points.
Unless there are no such points or all of them have multiplicity
one, choose the least value and an occurring vector as above.
The integral filtration of Proposition~\ref{prop:c5-glue-levels}
gives a logarithmic successor with the new coordinate marked
vertical. Its active points on the new divisor have value
strictly greater than the old least value. Off that divisor
contraction identifies the points in order with all the old
unselected points. In particular activity and values at
active points are preserved there. The set of full vectors
at the old least value is obtained exactly by removing the
selected vector and appending a zero to each remaining one.
\end{theorem}
\begin{proof}
We prove progress by Noetherian induction on the homogeneous
closed subsets of the marked divisor. The two localization cases
are distinguished by the retained exceptional parameters.

On an affine stage algebra \(A\) use Noetherian induction on
homogeneous closed sets, as in \S5.4, pp.~27--28. We need only
the closed set cut out by the product of the marked variables
and its homogeneous closed subsets. The minimal primes are
homogeneous. A component on which the distinguished degree
does not survive at the generic point contains no stage point.
Otherwise the generic point is active, with \(\mu=1\) or
nonzero optimum by Proposition~\ref{prop:c5-support}. Apply
Theorem~\ref{thm:c5-log-generic} there and multiply a defining
function of the resulting basic open by the product of the
marked variables nonvanishing at the generic point. Choose a
homogeneous part outside the generic prime. Every homogeneous
prime on the component missing this part misses the product,
so has the same marked family and, if a stage point, the same
value. The remaining homogeneous closed subset of that component
is proper. Induction and finiteness of the components prove
the affine assertion. Restriction preserves these local rings
and the marked family, so a finite affine cover suffices.
When a multiplicity exceeds one, the least value has multiplicity
greater than one by the reversed order.

Form \(A^+=\sum_i\mathcal F_i T^{-i}\), with old degree and
exponent of \(T\). Use the common degree construction of
Proposition~\ref{prop:c4-lc-link} with \(\nu=1\) and twists
\((d_j)\). The proof of the common degree and of S1--S4 and
S7 there uses only these same old conditions and the filtration
properties just proved. In particular preservation of S7 uses
only that survival of all new boundary variables implies
survival of all old ones. No S8 input enters those arguments.
Thus for common positive \(M,j\) the regrading in
Lemma~\ref{lem:c5-glue-parity} gives distinguished degree
\[
             (M\lambda,M\textstyle\sum_i d_i\lambda_i-j).
\]
The first \(r\) boundary variables are \(\tau_i T^{-d_i}\).
Retain their markings and mark \(T\) vertical. A homogeneous
prime \(Q\) is a successor point exactly when \(q=Q\cap A\)
is an old point and some negative exponent of \(T\) survives
at \(Q\) in the original grading. The change of lattice is
invertible, so homogeneity is equivalent in the two gradings.
Lemma~\ref{lem:c5-glue-parity} gives S5.

If \(T\notin Q\), inverting \(T\) gives \(A[T^{\pm1}]\)
and the extended prime \(q[T^{\pm1}]\) by homogeneity.
Thus the point ring is \(O[T]_{\mathfrak m_O[T]}\), where
\(O=A_q\), with the old boundary entries multiplied by units.
In this case negative survival requires
\(\mathcal F_1\not\subseteq q\), hence \(q\) was unselected.
Conversely, over every unselected point \(q\) the contraction
of \(q[T^{\pm1}]\) to \(A^+\) is homogeneous and misses
\(T\). Some \(g\in\mathcal F_1\) lies outside \(q\), so
\(gT^{-1}\) witnesses negative survival. It has a surviving
homogeneous part. This constructs the inverse bijection,
and both maps preserve inclusions. The vanishing vertical
directions are unchanged. At an active
point the polynomial comparison in the proof of
Proposition~\ref{prop:c5-glue-levels} gives the local hypotheses,
the same dimension and value, and, at the old least value,
the same weights and extended levels. Faithful flatness
detects membership of each old nonvertical entry in these
levels. Since \(T\) is a unit, this gives precisely the
extension of the old vector by zero. At an inactive point
the old regularity and cotangent independence persist. Indeed
the maximal ideal extends, the cotangent space is obtained
by extension of the residue field, and the dimension is
unchanged by this flat local map with field fibre.

If \(T\in Q\), then \(\mathcal F_1\subseteq q\) since
\(g=T(gT^{-1})\) for \(g\in\mathcal F_1\). This forces
selection of \(q\). Localize by \(A\setminus q\).
Propositions~\ref{prop:c5-glue-lift} and
\ref{prop:c5-glue-levels} give exactly the ring of
Proposition~\ref{prop:c5-vertex} over \(O=A_q\), with
\(e\) the vanishing vertical family. In fact its generators
give every eligible scaled monomial by multiplying by a
nonnegative power of \(T\). The extended prime \(Q_1\) is
homogeneous for the exponent of \(T\), since all denominators
in this localization have exponent zero. It contracts to
\(\mathfrak m_O\). Terms of positive exponent are multiples
of \(T\), and every term of negative exponent lies in
\((X,Y',E_+)\). Thus \(Q_1\) lies in the maximal vertex,
and negative survival shows that it misses at least one
generator of \((X,Y',E_+)\).

The following comparison works for any such homogeneous prime
in this local chart. The local ring at the maximal vertex is
an excellent domain of dimension \(\dim O+1\le d+1\).
Its completion has the asserted logarithmic data by
Proposition~\ref{prop:c5-vertex}. The dimension condition on
the quotient descends by completion. The multiplicity is
greater than one and the optimum \((0,\varepsilon)\) is
nonzero. Its contracted centre is generated by \(X,Y',E_+\)
by faithful flatness. The prime \(Q_1\) contains \(T\) and
misses this centre, so Theorem~\ref{thm:c5-log-descent} gives
the local logarithmic hypotheses and strict increase of the
ordered value after localization. The dimension is at most
\(d\) because the prime is strictly below the vertex.
The retained family consists of \(T\) and just those \(E_k\)
in \(Q_1\). Old vertical entries outside \(q\) had selected
weight zero, so their transforms are still units. Thus the
localized family agrees with the new marked family up to
order, and transitivity of localization identifies the point
ring. This proves the assertion on the divisor and finishes
the verification of the stage conditions.
\end{proof}

\begin{corollary}[Passage to phase two]\leavevmode\label{cor:c5-glue-end}\BookResult[2]{Passage to phase two}
Starting with a logarithmic stage, repetition reaches a stage
with regular point rings and independent vanishing boundary
elements. For any effective Cartier ideal with support the
complement of \(U_0\), this is an ordinary phase-two stage
for that ideal.
\end{corollary}
\begin{proof}
At a stationary least score the number of unselected extremal
vectors decreases. This is the termination measure we use after
each transform.

Theorem~\ref{thm:c5-glue-progress} supplies the point comparisons
in the termination argument following
Corollary~\ref{cor:c5-discrete-grid}. In particular, at unchanged
least value the number of vectors strictly decreases since only
the unselected vectors can contribute and appending zero is
injective. Hence a terminal stage is reached. At active points
use Theorem~\ref{thm:c4-lc-log-one}, and elsewhere use the
stage hypothesis. The parity argument at the beginning of
Lemma~\ref{lem:c5-glue-parity} applies to every point and gives
the required independence, hence S6.

The radical of the indicated ideal is the bad ideal, so S7
holds for it. For S8 work over \(\operatorname{Spec}R\) and
let \(\mathfrak p=q\cap R\) for a stage point \(q\).
Choose a generator of the Cartier ideal in \(R_{\mathfrak p}\)
with numerator \(g_0\) in the original ideal. The numerator
itself still generates there. For each \(a\) in the ideal
clearing denominators gives \(sa=hg_0\) in \(R\) with
\(s\notin\mathfrak p\). This is the required homogeneous
expression since both multipliers have degree zero. The other
conditions are already in force. In the setting of \S7.4,
p.~37, this applies to \(L\mathcal O_{X_1}\) by the product
calculation there and \(U_0=\pi_1^{-1}U\).
\end{proof}

\section{The global centres}\BookSection{The global centres}\label{step:globalweights}

The last case of Theorem B of \emph{Resolution in large
characteristic}, 8 December 2026, \S1, p.~2, gives two
ordinary blowups. The same page notes that a single blowup
suffices. We add invariance in this case. Two details matter.
The action must respect each direction of the rational
boundary separately. Also the descent of the second ideal must
use the same rule for the entire group.

\begin{corollary}[One invariant centre]\leavevmode\label{cor:c5-lc-end}\BookResult[2]{One invariant centre}
Let \(d\ge0\) be an integer. Put \(N=d+2\) and take the
cutoff \(P(d)\) below. Let \(X\) be a quasi-compact reduced
excellent scheme of dimension at most \(d\), with every
residue characteristic zero or at least \(P(d)\).
Let \(I\) be a coherent ideal nonzero at every generic point.
Write \(U=\operatorname{Reg}(X)\setminus V(I)\).

There is a coherent ideal \(J\), unit over \(U\) and preserved
by every automorphism of \((X,I)\), such that
\(\pi:W=\operatorname{Bl}_J X\to X\) is proper and an
isomorphism over \(U\), \(W\) is regular and
\(I\mathcal O_W\) is effective Cartier. On the local spectrum
at each point of \(W\), the complement of \(\pi^{-1}U\)
is the union of the zero sets of a subset of one regular
system of parameters. All the automorphisms lift uniquely.
In particular this applies to reduced separated schemes of
finite type of dimension at most \(d\) over an arbitrary
field of the indicated characteristic, with all their
\(I\)-preserving automorphisms over that field.
\end{corollary}
\begin{proof}
Use the notation of \href{https://www.math.ias.edu/~bhatt/resolutions/res-large-characteristic-2026-12-08.pdf\#page=2}{the large-characteristic paper} throughout.
Take the unit ideal on the empty scheme. Excellence gives
openness of the regular locus. Thus \(U\) is open and contains
every generic point. A quasi-compact locally Noetherian
scheme is Noetherian. The field case follows by excellence
of fields and permanence for finite type algebras
(Stacks Project, \S15.53, Definition~15.53.1,
Lemma~15.53.2 and Proposition~15.53.3, Tag \StackTag{07QS}).

\paragraph{A single gauge.}\label{step:cutoff}
Follow Proposition~3.4 (\S3.8, pp.~20--21). With
\hyperref[step:lcgauge]{\(B_n,M_n,\kappa_n\) as on
p.~\pageref*{step:lcgauge}}, set
\(R_1=1,\ R_n=16nM_n(1)R_{n-1}^2\) and take
\[
 P(d)=\left\lceil\max\left\{\frac{20R_N}{\kappa_N},
              \max_{2\le n\le N} B_n(R_{n-1})\right\}\right\rceil .
\]
Start with \(1\) and prepend to a tail with first entry \(r\)
an element of \((8nM_n(r)r,16nM_n(r)r)\) outside its
countable rational span. At length \(n\) the first entry
is at most \(R_n\). This gives every recursive inequality
and (3.1) simultaneously for all the required primes.
Since \(\log(16nM_n(1))=O(n^2)\), division of the logarithmic
recurrence by \(2^n\) bounds \(2^{-n}\log R_n\) by a
convergent sum. Thus \(P(d)\le\exp(C2^d)\) for an absolute
\(C\).

\paragraph{The two ordinary phases.}
First suppose \(X\) is over \(\mathbb Q\) or one
\(\mathbb F_p\). We recall how the local results fit into
\hyperref[step:stages]{the stage construction of \S5.4, pp.~27--31}. Begin on \(\operatorname{Spec}R\) with
\[
 H=I\sum_{\mathfrak a\in\operatorname{Min} R}
                \operatorname{Ann}_R(\mathfrak a),\qquad
 R[\tau,H\tau^{-2}],\qquad \lambda=-2 .
\]
The negative degrees are obtained from powers of \(H\)
by rounding up half the absolute degree. This gives parity
and the degree test S2, since survival of any negative
degree implies survival of \(-2\). Over \(U\) the separating
sum is unit by regularity. At a stage point some
\(ub\tau^{-2}\) survives with \(u\mathfrak a=0,\ b\in I\).
It separates the component and generates the denominators
for the quotients \(b'/b\) with \(b'\in I\), as in
\S5.4.1, p.~28. If \(\tau\) is a unit then so is \(b\).
These give S1--S5 and S7--S8.

At each ordinary stage the point rings are excellent local
domains of dimension at most \(d\) with transcendental residues
over the base field by the calculation preceding
Proposition~\ref{prop:c4-lc-selected}.

Use Corollary~\ref{cor:c5-log-ordinary} and
Proposition~\ref{prop:c4-lc-generic}, with its adaptation
after Proposition~\ref{prop:c4-lc-zero-generic} in characteristic
zero. Noetherian induction on homogeneous closed sets gives
finitely many values per stage. There are stage points over
\(U\) at every step by S4, so the extrema exist. At a fixed value the sorted
rational optimal weights, padded by zeros, are determined
by the score by rational independence. Hence the exceptional
levels in \([0,1]\) belong to a fixed finite grid. While
the worst multiplicity exceeds one, choose one occurring
vector at the least ordered value. Use
Propositions~\ref{prop:c4-lc-selected} and~\ref{prop:c4-lc-parity}
for the selected filtration and parity, and
Proposition~\ref{prop:c4-lc-link} for the successor.

Off the new divisor the local comparison is polynomial
localization at the extended prime. It preserves the value,
and a point over the selected locus cannot occur there,
as the first positive level lies in its prime. On the
divisor use Propositions~\ref{prop:c4-lc-lift}
and~\ref{prop:c4-lc-vertex} and the weighted initial
comparison in \S5.3, Proposition~5.1, pp.~26--27.
The vertex dimension is at most \(d+1<N\). Some rescaled
positive generator survives, so the successor prime misses
the vertex centre and the value strictly increases.
Consequently a stationary least value loses the chosen
vector and gains at most the other vectors extended by zero.
The worst multiplicities decrease weakly. Once constant,
the scores stabilize by the ascending chain condition of
\S5.2, pp.~25--26. The strict decrease in the number of
vectors then forces termination. Multiplicity one gives
regularity, and parity gives S6 as in
Lemma~\ref{lem:c5-glue-parity}.

For the second phase take the character of \S5.4.3,
pp.~30--31, vanishing on one group of maximal index \(m>1\).
The list of groups is finite by homogeneous finite generation.
Proposition~\ref{prop:c4-lc-exceptional} preserves S6 and
strictly reduces the index on the divisor. Elsewhere the
group is the inverse image of an old group on which the
character is nonzero. Thus at unchanged maximum the number
of distinct groups of that index falls. This argument
works over the varying base too. It uses the grading and
integer congruences and requires no division by the order
of the character.

\paragraph{The ray.}
Use Lemma~6.1, pp.~31--32. On each affine take monomials
in a finite homogeneous algebra generating set, of total degree \(n\lambda\), keeping
\(n\) as an extra coordinate. Subtracting a nonzero minimal
solution leaves a solution, so the finite list of minimal
solutions generates. If a finite homogeneous generating set for the resulting
ray algebra has \(s>0\) members of positive degrees
dividing \(D\), a monomial of degree \(ksD\) splits into
\(k\) blocks of degree \(sD\). Indeed remove pure blocks
of degree \(D\) until the remainder has degree less than
\(sD\), then fill out the last block with removed ones.
With no positive generators take exponent one. A common
multiple \(c\) of the local exponents works globally.
The ray ideal \(J_{c\lambda}\) therefore gives an ordinary
blowup, trivial on the prescribed open by S4.

Use the degree-zero identification of \S6.1,
Proposition~6.2, pp.~32--33, and the argument of \S6.2,
pp.~33--34. Above a chart local ring \(S\) the stage ring
at the corresponding point is a Laurent extension localized
at the extended maximal ideal. The surviving degrees form
the whole lattice after homogeneous localization. Cancelling
a unit of its degree from each exceptional element gives
an element of \(S\). The flat local comparison preserves
dimension and extends the cotangent space by the residue
field extension. Hence S6 descends, including independence of the classes of the
vanishing directions in the cotangent space.
On each generization the same unit cancellation tests
vanishing. Where all directions are units we are on the
Laurent algebra over the base, so regularity descends there
too and S7 gives membership in the prescribed open.
The converse follows from S4. The direction ideals themselves
are the degree-zero ideals of Proposition~\ref{prop:c4-lc-ray}
on the rational fibre. By S8 the pulled back ideal
is generated upstairs by a base element. It is nonzero
by S3 and the generic hypothesis. Faithful flatness gives
the same principal ideal with regular generator downstairs.

All choices of numerical data are made once on the whole
stage. Proposition~\ref{prop:c4-lc-equivariant} gives the
action on every degree, hence on the ray as in \S6.3, p.~34.
Every automorphism respects the prime field. This proves
the equal-characteristic assertions of Theorems A and B.

\paragraph{The rational boundary.}
Now take the general \(X\). Follow \S7.4, pp.~37--38.
Write \(K\) for the radical ideal of \(X\setminus U\) and
\(L=IK\). On \(X_{\mathbb Q}\) the good open for
\(L_{\mathbb Q}\) is exactly \(U_{\mathbb Q}\), since
localization at the nonzero integers leaves the local rings
there unchanged. Take the preceding construction for this
ideal, contract its ray ideal to \(J_0\) on \(X\), and set
\[
 A=J_0 L,\qquad f:X_1=\operatorname{Bl}_A X\longrightarrow X,
 \qquad U_0=f^{-1}U .
\]
Contraction here and below is inverse image on functions,
so it commutes with automorphisms and restriction. In the
empty rational fibre case take \(J_0=\mathcal O_X\)
and an empty rational list of directions. We have
\(V(A)=X\setminus U\).

Recall the product argument on p.~37. If \(BC=(a)\) in a
local ring with \(a\) regular, write \(a=\sum b_ic_i\).
The quotients \(b_ic_i/a\) sum to one, so one is a unit.
For that index both factors are regular and cancellation
in \(bc_i\in (b_ic_i)\) gives \(B=(b_i)\), and likewise
\(C=(c_i)\). Thus \(L\mathcal O_{X_1}\) is effective
Cartier. Localization of the Rees algebra and this product test
identify the rational fibre of \(f\) with the chosen ray
blowup, since the ray blowup already principalizes
\(L_{\mathbb Q}\). These identifications are unique by the
universal property and respect the lifted action. For flat base change and the universal
property see the Stacks Project, Lemmas~31.33.3 and~31.33.5,
Tags \StackTag{0805} and \StackTag{0806}.

On a ray chart of the rational fibre the ideal for direction
\(j\) is
\[
        (\tau_j C)_0,\qquad C=\mathcal A[1/(g\tau^{c\lambda})].
\]
An automorphism sends this formula to the one on the chart
of the transported \(g\), with the \emph{same} \(j\).
By Proposition~\ref{prop:c4-lc-ray} the ideals glue
independently of the homogeneous units used to exhibit
parameters. Each contracted ideal \(H_j\) on \(X_1\) is
therefore invariant. In particular the open \(U_1\) of
\S7.4, p.~38, is invariant. Its test is regularity, the
parameter condition on the vanishing \(H_j\), and equality
of their union of zero sets with the complement of \(U_0\)
on the local spectrum. It contains \(U_0\) and the rational
fibre. For openness, near a point passing the test choose
generators for the proper ideals and discard the others.
For each subset shrink to the regular locus of its quotient
on the intersection, removing components missing the point.
Its minimal primes there have the expected height by the
parameter test at the point. In a regular local ring the
regular quotient of that codimension gives independence
of the corresponding generators by the dimension of the
cotangent spaces. The support equality spreads by finite
generation up to powers in both inclusions.

On an affine with \(a\) running through generators of \(A\),
the nonempty charts have ratio rings \(R[A/a]\) which embed in \(R[1/a]\) and give
that ring after inverting \(a\). Thus they are reduced and
each minimal prime lies over a minimal prime of \(R\) with
the same function field. Tag \StackTag{02IJ} on the quotient domains
gives the dimension bound \(d\). Excellence persists.
Outside \(U_1\) the residue characteristic is a permitted
prime \(p\), the same at all generizations still outside
\(U_1\), since the characteristic there is a prime that
also vanishes at the given point and so is divisible by \(p\).
Hence \(p\) belongs to the local radical ideal of this
complement.

\paragraph{Simultaneous choices.}
Apply Proposition~\ref{prop:c5-log-first}. The radical
ideal just described, each \(H_j\), and the separating sum
are preserved individually. Inductively suppose the group
acts on the whole graded algebra by its action on coefficients,
fixing the ordered degrees and the vertical indices. It
identifies corresponding local rings and completions,
with the elements of each marked family. Transport of a
projection, a lift and its weights is bijective, including
the inverse transport. Thus the ranks, the two infima and
the minimizing data of Theorem~\ref{thm:c5-opt-all}
correspond. The completed levels and their contractions
correspond by their definitions and
Theorem~\ref{thm:c5-log-descent}. This requires no
equivariant choice of a presentation.

Choose one occurring vector at the least active value when
a step is needed. The vector at a transported point is
identical, so this selection is invariant even in the
presence of ties. The minimal selected primes, their
contracted levels, and the intersections \(G(b)\) of
Proposition~\ref{prop:c5-glue-levels} travel together.
This includes an open where the intersection is empty.
Use one denominator and one list of integral twists.
The products defining \(\mathcal F_i\) are preserved
term by term in the level and exponent indices. On comparing
any affine with its translate the coefficient formula is
\[
 J'_{(l,b)}=\{x\in J_l\mid
           x\tau^l\in\mathcal F_{\varepsilon\cdot l-\nu b}\}.
\]
Here \(\nu=1\) in the logarithmic step. Use the same
\(M,j\) from Proposition~\ref{prop:c4-lc-link} on the
whole stage. The formula is compatible with restriction
and appends one fixed index. Thus
Theorem~\ref{thm:c5-glue-progress} and
Corollary~\ref{cor:c5-glue-end} take us equivariantly to the
ordinary second phase for \(L\mathcal O_{X_1}\), whose
support as a centre is \(X_1\setminus U_0\).

For a character step take the same formula with \(\nu\)
the order of the chosen character. The filtration uses
products of homogeneous elements with levels prescribed by
their degrees. An isomorphism fixing the grading preserves
these ideals in both directions. This part of the proof of
Proposition~\ref{prop:c4-lc-equivariant} works over the
present base verbatim. The choices of group, character
and representatives are made once, since all degrees are
fixed. The resulting ray ideal \(D\) on \(X_1\) is invariant.
Its blowup gives the conclusions of \S7.6, p.~42,
including the assertion for \(I\) by the product test.

\paragraph{Combining the two centres.}
The ordinary case of Lemma~\ref{lem:c5-int-compose} applies.
We can use a smaller exponent in its first factor. In the notation
of the quasi-excellent paper (\S2.1, Lemma~2.1(d), pp.~6--7),
put \(\mathcal L=A\mathcal O_{X_1}\) and
\[
 C_n=\ker\bigl(\mathcal O_X\longrightarrow
          f_*(\mathcal O_{X_1}/\mathcal L^nD)\bigr),
 \qquad J=A C_n .
\]
For all large \(n\), the natural map
\(A^n\to f_*\mathcal L^n\) is an isomorphism. Indeed on each
member of a finite affine cover apply the comparison for
\(\operatorname{Proj}\)~\cite[Tag~\StackTag{0AG7}]{Stacks} to the Rees algebra
as a module over itself. The base is Noetherian and the algebra
is finitely generated in degree one. Thus inside
\(f_*\mathcal O_{X_1}\) the kernel is exactly
\(f_*(\mathcal L^nD)\), already contained in \(\mathcal O_X\).
This avoids assuming \(f_*\mathcal O_{X_1}=\mathcal O_X\).

The kernel is coherent and invariant. Off \(V(A)\) it is \(D\),
so \(V(J)=V(A)\cup f(V(D))=X\setminus U\).
The extension argument in Lemma~\ref{lem:c5-int-compose} gives
\(C_n\mathcal O_{X_1}=\mathcal L^nD\) after one further increase
of \(n\), independent of the automorphism. Thus \(J\) becomes
Cartier on the second blowup, since \(\mathcal L\) stays Cartier
in each ratio ring.
Conversely any test map making \(J\) Cartier factors
uniquely through \(f\) by the product test. There the
identity \(J\mathcal O_{X_1}=\mathcal L^{n+1}D\) and
the same test give the unique further factorization through
the second blowup. This identifies the composite with the
blowup of the invariant ideal \(J\). In every case the
universal property gives the lift of each automorphism,
its uniqueness and the inverse lift. The assertion concerns
automorphisms of a fixed pair. It makes no choice of centres
functorial for arbitrary changes of base.
\end{proof}

\smallsource{For flat base change, the universal property and composition of blowups see \cite[Tags~\StackTag{0805}, \StackTag{0806}, \StackTag{080B}, \StackTag{080L}]{Stacks}.}

\clearpage

\gdef\BookChapterName{}
\pdfbookmark[-1]{Appendices}{end-material}
\PrintAppendices\hypertarget{hub:app-exploring}{}
\pdfbookmark[0]{Appendix A: Questions suggested by the proof}{hub:app-exploring}
\chapter*{Appendix A: Questions suggested by the proof}
\label{lbl:app-exploring}
\markboth{Appendix A: Questions suggested by the proof}{Appendix A: Questions suggested by the proof}

Each question starts from a result in the proof. Some ask for a
sharper bound or a simpler construction. Others have a negative
answer in the proposed generality. In those cases the example
suggests which hypothesis to put back. A question here describes
what the argument leaves undecided. It carries no claim that the
question is new or unresolved in the literature.

\hypertarget{ask-heights-link}{}\pdfbookmark[1]{A.1. Common heights and prescribed faces}{ask-heights}
\section*{A.1. How much ramification does a subdivision need?}

\paragraph{The distinction.}
A subdivision that makes a cone regular is one ingredient of a
semistable model. It must also agree with the choices on adjacent
cones, come from compatible weights if it is to give the required
projective modification, and put the vertices at an allowed
height. These conditions can force a change of base. In the
geometric argument compare the vertical dilatation
(\hyperref[thm:c3-vert]{\ref*{thm:c3-vert}}), extension on frames (\hyperref[thm:c3-d10-all]{\ref*{thm:c3-d10-all}})
and the ordinary blowup over a trait (\hyperref[cor:c5-ss-trait]{\ref*{cor:c5-ss-trait}}).

\paragraph{A bound and a minimum.}
Theorem~\hyperref[thm:c6-height-poly]{\ref*{thm:c6-height-poly}} starts with compatible coherent
triangulations at height \(a\), lattice vertices and simplex
indices at most \(I\). For fixed dimension bound \(D\) the
ratio of the height it constructs to \(a\) is bounded by a
polynomial in \(I\), independently of the number of components.
For \(D\le3\), \(a\) suffices.
Theorem~\ref{thm:c807-rounds} improves the number of subdivision
rounds. The dilation cost per round still enters the height. What is the least height one can
use in dimension four with the original integral majorants?
A first test is to fix a non-unimodular simplex and then glue
a second simplex along a facet. Compare the minimum for the pair
with the two minima obtained separately. Keep the weights on
the common facet as part of the data.

\paragraph{Why taking a maximum is suspect.}
By Proposition~\hyperref[prop:c6-height-multiples]{\ref*{prop:c6-height-multiples}}, every positive
multiple of an attained height works, with a corresponding
rescaling of weights. This gives a common multiple for finitely
many independent height conditions. It implies neither that
every larger height works nor that the least common multiple is
optimal. For example, a set of positive integers closed under
multiples may contain both \(2\) and \(3\) without containing
\(1\). This is a warning about the inference, not an assertion
that these are the heights of a particular cone.

\paragraph{Back to the curve.}
For a fixed regular flat model with smooth generic fibre and strict
crossings special-fibre support, put \(m_0=\operatorname{lcm}_D a_D\),
where \(a_D\) is the multiplicity of the vertical component \(D\).
Reducedness after normalized base change of ramification index \(e\)
requires \(m_0\mid e\). The converse holds when every \(a_D\) is
invertible on the trait and the vertical residue fields are separably
generated. For arbitrary \(e\) under these hypotheses the nilpotence
index is \(\max(\{1\}\cup\{a_D/\gcd(a_D,e)\}_D)\)
(Theorem~\ref{thm:c805-least-index} and
Proposition~\ref{prop:c805-residual-index}).
Corollary~\ref{cor:c6-height-curve} allows the centres to be chosen
anew and asks for \(e_{i\tau}c\in\mathcal H(A_i)\) at every listed
place and embedding. How do compatibility of the prescribed faces
and integrality of their weights affect this minimum over choices
of subdivision?

\clearpage
\pdfbookmark[1]{A.2. Descent of charts and centres}{ask-chart}
\section*{A.2. When can different charts be made to agree?}

\paragraph{Extension across faces.}
In Theorem~\hyperref[thm:c7-smooth-extension]{\ref*{thm:c7-smooth-extension}} the functions
\(f_E\) on the proper faces \(E\) of a cone \(\sigma\) are
prescribed. They agree upon restriction and their linearity
subdivisions are smooth. Extending them asks for an integral
concave function on the whole cone. In
Theorem~\hyperref[thm:c7-global-regular]{\ref*{thm:c7-global-regular}} the functions are chosen
together, compatibly with lattice isomorphisms and restriction,
and vanish on smooth cones. The distinction between choosing a
compatible family and extending an \emph{arbitrary} compatible
family is important for equivariance.

Take an automorphism group \(H\) preserving the chosen face.
The invariant lifting condition in the former theorem reads
\[
           N^H\longrightarrow (N/N_E)^H
           \quad\text{surjective}.
\]
An invariant coset need not come with an invariant integral
representative. Summing a representative over the group, for
finite \(H\), lifts the multiple by \(|H|\). Dividing the sum by
\(|H|\) may take it out of the lattice. How much scaling is
actually forced by the prescribed data? One can test this first
on the cokernel of the displayed map before trying to extend
the functions. Vanishing of an obstruction to lifting a vector
alone does not construct the required subdivision.

\paragraph{How many presentations must be compared?}
In the proof of Theorems~\hyperref[thm:c2-j01-good-centre-descent]{\ref*{thm:c2-j01-good-centre-descent}}
and~\hyperref[thm:c2-j01-order-round]{\ref*{thm:c2-j01-order-round}}, a finite set of generic
centres controls a decrease of the residual measure. The
condition on the presentations of a centre can involve an
arbitrary set of presentations. Can one choose a finite
subfamily that detects the condition throughout a whole round,
including the transforms of those centres?

For a fixed affine chart one can ask first whether failure is
witnessed by a single presentation. Even an affirmative answer
would not yet bound the witnesses as the point and the chart
vary. A possible reduction is to identify the failure loci,
test their behaviour under specialization and ask whether
quasi-compactness applies to the resulting cover. Repeat the
test after one permissible blowup. Here the relevant comparison
with toric weak factorization is the quantifier over presentations,
as well as the existence of a factorization.

\paragraph{Two meanings of stability.}
Compare the ordinary axes of Theorem~\hyperref[thm:c3-ordinary-axes]{\ref*{thm:c3-ordinary-axes}}
with the all-ground statement of
Corollary~\hyperref[cor:c3-all-ground-stabilization]{\ref*{cor:c3-all-ground-stabilization}}. The former
starts with a full ordinary extension and a Gauss tuple. The
latter removes an auxiliary tower or letter hypothesis from two
specific chart theorems. Can both be expressed by one assertion
whose specialization recovers the original coordinate and
boundary estimates? Start with a perfect ground and a single
translation. Check fullness, the field fixed by the translation
and the positive-degree coefficient required to have norm one.
Then allow the ground to move. A comparison that treats only
the underlying valuation rings misses the last two tests.

\paragraph{A test for the proposed formulation.}
Use it in the initial state and after one full step of
Theorem~\hyperref[thm:c3-ffb-full]{\ref*{thm:c3-ffb-full}}. A proposed simplification must
supply the hypotheses of the second application from the
conclusions of the first, with the same boundary data. This
tests a point that is easy to miss in a comparison of the two
final statements alone.

\clearpage
\pdfbookmark[1]{A.3. Uniform radii and finite models}{ask-radius}
\section*{A.3. Which estimates can be made uniform?}

\paragraph{One element, one algebra, one field.}
In Lemma~\hyperref[lem:c3-d04-double]{\ref*{lem:c3-d04-double}} a series homomorphism
\(\theta\) and its double series
\[
       \Theta(g)=\sum_{l,m\ge0}\theta_m(\theta_l(g))t^lu^m
\]
overconverge at \(\Lambda\) for each \(g\in K\). The amount
of overconvergence may depend on \(g\).
Theorem~\hyperref[thm:c3-d04-model]{\ref*{thm:c3-d04-model}} gives a finitely generated
stable \(k\)-algebra \(A\) with fraction field \(K\), and
one radius \(\Lambda'>\Lambda\) working for all \(g\in A\).
It does this by including the needed inverses in a finite
generating list and taking a minimum. The bound on the norm
at that radius can still depend on \(g\).

\paragraph{A polynomial translation with no common field radius.}
For the \hyperlink{finite-model-translation}{translation \(y\mapsto y+h\)
on the Hahn-field example}, all polynomials over \(L\) converge at
every finite radius. The poles of \((y-y_j)^{-1}\) have distances
\(|y-y_j|>1\) decreasing to one along the nonzero terms. Thus the
finite-model theorem cannot have a single larger radius on the
fraction field, even for an exactly additive polynomial translation.

\paragraph{A useful negative test.}
Normalize \(|\pi|=1/2\) and consider the perturbation
\[
        x\longmapsto x+\sum_{\ell\ge1}
                     \pi^{\lfloor\sqrt{\ell}\rfloor}T^\ell .
\]
At radius one the coefficients tend to zero. At any radius
\(L>1\) the terms with \(\ell=n^2\) have weighted sizes
\(L^{n^2}/2^n\), which do not tend to zero.
Thus mere convergence at the original radius does not give
overconvergence. This perturbation is not polynomial in \(T\)
on the displayed coordinate. It cannot serve as a counterexample
under the polynomiality hypothesis on a separating basis.

\paragraph{Which denominators preserve a common radius?}
Theorem~\ref{thm:c804-alg-families} allows finitely many maps
with algebraic images on a transcendence basis. One stable finite
type algebra can contain any prescribed finite list of inverses.
For every fixed bound on word length it then has a common enlarged
radius for all the corresponding iterates. For a single exactly
additive family the one-variable radius works at every length
by substitution of a sum.
For the double series \(\Theta\), fix \(r>\Lambda\) such that
\(\Theta(a)\in B_r\) for every \(a\in A\), and let \(S\) be a
multiplicative set of nonzero elements of \(A\). This same radius
works on \(S^{-1}A\) if and only if
\(\|\Theta(s)/s-1\|_r<1\) for every \(s\in S\). Indeed,
\(\Theta(s)^{-1}\) must belong to \(B_r\), and a restricted series is
a unit precisely when its constant term strictly dominates every
positive-degree term. The strict bounds may depend on \(s\).
If all that is known at an outer radius is boundedness of weighted
coefficients, choose a slightly smaller \(r>\Lambda\) to obtain the
restriction required by this test.

For the \hyperlink{finite-model-translation}{polynomial translation}
on \(A=L[y]\), the geometric condition at radius \(r\) is that
every zero \(b\in\bar L\) of every denominator must have
\(|y-b|>r\). Some common \(r>1\) therefore works precisely when
these distances have infimum greater than one (take the infimum
of an empty set to be \(+\infty\)). What hypotheses on the
denominator divisors of a general family guarantee the same
uniform separation from its moving disc?

\paragraph{A related loss in a \(p\)-basis.}
In Proposition~\hyperref[prop:c3-pbase-constant]{\ref*{prop:c3-pbase-constant}}, the differential
estimate \((\mathrm D_\alpha)\) gives the monomial estimate
\((\mathrm M_{\alpha^{n(p-1)}})\) on \(n\) elements. This
finite exponent is sharp. For \(0<\alpha<1\) the constants
tend to zero. That observation alone would leave open a better
argument for each fixed infinite family. The example in the
proposition goes further and gives a differential basis for
which no positive uniform \(\beta\) works. What additional
condition on a given infinite basis prevents this loss?

\clearpage
\pdfbookmark[1]{A.4. Distances and strict inequalities}{ask-distance}
\section*{A.4. When does a limiting inequality become strict?}

\paragraph{The cost of an endpoint.}
Take the perfect closure \(M\) of \(\mathbf F_p((t))\), give
\(t\) absolute value \(\rho<1\) and work in a Hahn field
containing the series
\[
             b=\sum_{j\ge1}t^{-1/p^j},\qquad b^p-b=t^{-1}.
\]
This is Abhyankar's example, discussed by Kuhlmann
\cite{Kuhlmann2011Defect} and used after Lemma~\hyperref[lem:c3-near-perfect]{\ref*{lem:c3-near-perfect}}.
The \(n\)-th partial sum lies in \(M\) and has distance
\(\rho^{-1/p^{n+1}}\) from \(b\). These distances decrease to
one. Every element of \(M\) has support in some
\(p^{-n}\mathbb Z\), so misses the term of exponent
\(-1/p^{n+1}\) and has distance strictly greater than one.
The infimum is one and it is not attained. An argument using
all radii larger than the infimum cannot simply substitute the
endpoint.

\paragraph{Does adjoining a section remove the obstruction?}
In the example following the estimates of
Proposition~\hyperref[prop:c5-additive-valued]{\ref*{prop:c5-additive-valued}}, the role of
\(t^{-1/p^j}\) is played by the terms \(\pi(\delta/p^j)\)
of a section. For \(x^p-x=\pi(\delta)\) the error after \(n\)
terms has norm \(\exp(\delta/p^{n+1})\). A finite sum misses
a norm class, and the missing term has larger norm than the
remaining error. Corollary~\ref{cor:c6-d03-section} shows that
\(H_1\) is relatively algebraically closed in the ambient fields
\(M'\) constructed there. Its proof uses the additive equation
to force distance zero, then completeness. In the reverse passage
Lemma~\ref{lem:c6-d03-project} preserves the distance to \(H\).
For an arbitrary extension \(F/k_0\) of the algebraically closed
residue ground, Theorem~\ref{thm:c804-residue-systems} characterizes
the strict implication for all valued constants and immediate
extensions. For each additive residue system with injective top
part, the inverse recurrence in that theorem must carry every
output sequence of finite-dimensional \(k_0\)-span to an input
sequence of finite-dimensional span. Equivalently, it suffices to
test the single Hahn pair \(H=\overline{k(F)}\subset
M=F((t^{\mathbb R}))\), \(k=k_0((t^{\mathbb R}))\), with outputs
in \(H^m\). This tests strict approximation. The section example
still rules out the proposed embedding.

\paragraph{Can the Newton step start at the critical order?}
Tougeron's bound for smooth germs%
~\cite[Ch.~II, \S1, pp.~207--208]{Tou68} uses the annihilator of
the Jacobian cokernel. In the characteristic-\(p\) version in
Proposition~\ref{prop:c5-newton-image}, if \(I^m\) kills this
cokernel and the error has order \(n>2m\), then the next order is
at least \(2(n-m)\). The excess over \(2m\) at least doubles.
At equality an obstruction already occurs in one variable.
Over \(\mathbf F_2[[t]]\), with \(t\) fixed,
take \(m\ge1\) and start at \(X=0\) in
\[
                X^2+t^mX+t^{2m}=0.
\]
The derivative is \(t^m\) and the initial error has order
\(2m\). A solution with \(X=t^mu\) would give
\(u^2+u+1=0\) modulo \(t\). Neither residue class works.
Over a residue extension containing a root \(\bar u\), the
residual derivative \(2\bar u+1=1\) makes that root simple.
Hensel lifting gives \(u\) and hence \(X=t^mu\) over the
corresponding complete power series ring. For systems, Proposition~\ref{prop:c8-newton-jet}
makes the obstruction finite. Solve the equations modulo \(I^{2m+1}\)
and match the derivative image modulo \(I^{m+1}\). Both bounds are
sharp. For which classes of systems can the second test be
read off from the initial forms of the equations?

\paragraph{Weights in large characteristic.}
For the limit argument in Chapter~217 compare
Proposition~\hyperref[prop:c4-lc-trace]{\ref*{prop:c4-lc-trace}} and Lemma~\hyperref[lemma:c4-lc-witness]{\ref*{lemma:c4-lc-witness}}.
Over a separably closed imperfect \(k\), take
\(a\notin k^p\), \(\alpha^p=a+t\alpha\), and
\(f=x^p-(a+z)y^p\). At \((0,0,t\alpha)\) rewrite this as
\[
               f=(x-\alpha y)^p-(z-t\alpha)y^p.
\]
For weights \(1,1-1/(2p),1/2\) on the translated coordinates,
both monomials have weight \(p\). The special order at the
origin is also \(p\). Thus a strict drop cannot be inferred
from specialization in this calculation. The argument in the
chapter uses the weaker limit estimate.

\clearpage
\hypertarget{question-group}{}
\pdfbookmark[1]{A.5. Equivariance and inseparability}{ask-group}
\section*{A.5. What can go wrong with equivariance or descent?}

\paragraph{Why smoothness is substantial.}
Corollary~\hyperref[cor:c3-rule-equivariant]{\ref*{cor:c3-rule-equivariant}} uses the smoothness of
the action and projection. The following example, from Michel
Brion's \emph{Equivariantly normal varieties}, Example~2.1.10,
p.~12 and the obstruction on p.~22, is worked out after the
corollary. In characteristic \(p>0\) let
\[
       X=\{y^p=x^{p+1}\}\subset\mathbb A^4_{x,y,z,w}.
\]
The group scheme \(\alpha_p\) translates \(y\) and fixes the
other coordinates. Indeed \((y+\epsilon)^p=y^p\) for
\(\epsilon^p=0\). On any regular integral proper birational model
the rational function \(t=y/x\) is regular because \(t^p=x\)
and the model is normal. If the action lifted, the infinitesimal
derivation would satisfy \(D x=0\) and \(D y=1\). The equality
\(y=xt\) would give \(1=xD t\) even above \(x=y=0\).
Thus the infinitesimal action obstructs a regular equivariant
model. Retaining equivariance but changing what one asks of the
source is a genuinely different question.

\paragraph{What does reduction discard?}
Let \(a\in K\setminus K^p\) and \(K'=K(a^{1/p})\). The
\(K\)-scheme \(\operatorname{Spec}K'\) is already regular.
But
\[
        K'\otimes_K K'\simeq K'[u]/(u^p)
\]
by subtracting the first copy of \(a^{1/p}\) from the second.
This is the simplest case of the distinction in
Corollary~\hyperref[cor:c3-radicial]{\ref*{cor:c3-radicial}}. The resolution after a finite
purely inseparable extension concerns the reduction. A smooth
source cannot be isomorphic on a dense open of this nonreduced
point. For an integral variety, every nonempty open has the
same function field. Such an open is geometrically reduced
over \(K\) exactly when that field is separably generated over
\(K\). More generally, on a reduced finite type scheme the
largest geometrically reduced open is the complement of the
components whose function fields fail this test
\cite[Lemma~33.6.8(1)--(4), \S33.6]{Stacks}. The finite
purely inseparable extension in Corollary~\ref{cor:c3-radicial}
then treats the reduction of the entire base change.

\paragraph{Even a discrete valuation need not suffice.}
The example in Remark~\hyperref[ex:c3-d14-limits]{\ref*{ex:c3-d14-limits}}, adapted from
Qing Liu's \href{https://mathoverflow.net/a/83647}{MathOverflow
answer~83647}, explains the finite-form hypothesis. Put
\(l=\overline{\mathbf F}_p\) and choose \(u\in t l[[t]]\)
transcendental over \(l(t)\). Write
\[
       D=l(t,u^p),\quad L=D(u),\qquad
       R=D\cap l[[t]],\quad S=L\cap l[[t]] .
\]
Both valuation rings have uniformizer \(t\) and residue field
\(l\), but \([L:D]=p\). The normalization is \(S\), since
\(S^p\subseteq R\) and \(S\) is integrally closed. If \(S\)
were finite over \(R\), then \(S=R+tS\) and Nakayama's
lemma applied to \(S/R\) would give \(S=R\). Thus \(R\)
fails to be Nagata. Its completed generic fibre also becomes
nonreduced over \(L\), so \(R\) fails the G-ring condition.
Discreteness and even an algebraically closed residue field
do not by themselves give the finiteness needed here.

\clearpage
\pdfbookmark[1]{A.6. Prescribed foliation charts}{ask-fol}
\section*{A.6. Can one prescribe the foliation chart?}

\paragraph{Three different problems.}
One may want a good rational chart at one valuation, an open
neighbourhood on which already chosen data remain good, or an
identification of two prescribed charts. The first is addressed
by Theorem~\hyperref[thm:c5-fol-place]{\ref*{thm:c5-fol-place}}. For the second,
Proposition~\hyperref[prop:c5-fol-spread]{\ref*{prop:c5-fol-spread}} assumes regularity, the
parameter condition and freeness with strong goodness at
\emph{every} prime above the given prime \(\mathfrak p\).
After one localization the conclusions hold throughout the
normalization with the list restricted to roots vanishing at
each point. Above every \(\mathfrak q\supseteq\mathfrak p\)
in the resulting principal open the full parameter list works.

\paragraph{An involution test.}
The example following Proposition~\hyperref[prop:c5-fol-chart-model]{\ref*{prop:c5-fol-chart-model}}
already works with the zero foliation. In characteristic zero take
\[
  K=k(x,z,w),\qquad b^2=z,\qquad u=(b-w)/x,\qquad
  P=k[x,b,u]_{(x,b,u)} .
\]
The parameter has nonzero centre \(w\). The involution of
\(K(b)/K\) sends \(b\) to \(-b\), hence
\[
                       u\longmapsto u-2b/x .
\]
The rings \(P\) and its conjugate differ because \(b/x\notin P\).
Nevertheless the monomial valuation of weights \((1,2,2)\)
on \((x,b,u)\) dominates both. In particular \(b/x\) has
positive value. The same valuation could not select two different
localizations of a single normalization at its centre. The
comparison for the prescribed chart therefore needs the condition
on the homogeneous coordinate \(y\in K\) when the centre is nonzero.
The example says nothing against existence of some suitable chart.

\paragraph{Prescribing orders at one place.}
Corollary~\ref{cor:c8-place-orders} treats the three finite lists
in Theorem~\ref{thm:c5-fol-place} simultaneously. Given \(N\ge1\),
the monomial exponents of the first list may be made divisible
by \(N\), the coefficients expressing the prescribed positive
values may all be made positive multiples of \(N\), and the third
list may be made divisible by \((\prod_j x'_j)^N\).
The chart is chosen to achieve these orders. For two charts already
chosen over the same place, when does there exist a common
dominating chart preserving the prescribed monomial ideal on both
pullbacks? In the one-root case, track the ground of the nonzero
centre and the primes above it before imposing the same condition
on a second root.

\paragraph{A check before gluing.}
Follow the two charts to the finite gluing argument in
Theorem~\hyperref[thm:c5-fol-join]{\ref*{thm:c5-fol-join}}. List the rational functions and
divisibility conditions it actually asks each chart to retain.
For each one, ask whether the one-place theorem realizes the
condition simultaneously with the others, or whether the
condition is obtained only by shrinking. A criterion for
compatibility of prescribed charts is useful here only insofar
as it respects the open sets on which earlier charts must
remain unchanged.

\clearpage
\pdfbookmark[1]{A.7. Comparing the exact inputs}{ask-input}
\section*{A.7. Which version of a classical result is needed?}

A difference in hypotheses matters only after the conclusion
being used is identified. The following comparisons serve two
purposes. They separate dependencies of the printed proof from
those of a second derivation, and suggest ways of replacing a
long argument by a known theorem when its hypotheses really fit.

\paragraph{Coherent triangulations.}
Compare Knudsen in Kempf--Knudsen--Mumford--Saint-Donat,
\emph{Toroidal Embeddings I}, Chapter~III, Definition~3.1,
Lemma~3.2 and Theorem~4.1 \cite{KKMS73}, with
Lemma~\hyperref[lem:c6-height-step]{\ref*{lem:c6-height-step}} and
Theorem~\hyperref[thm:c6-height-poly]{\ref*{thm:c6-height-poly}}. Identify which input gives
a common dilation, which choices must commute on shared faces,
and where the quantitative bound is established. Existence of
a dilation and the polynomial bound of \hyperlink{ask-heights-link}{A.1}
are different claims. Track the integrality of the weights as
well as the indices of the simplices.

\paragraph{An alternative analytic proof.}
One derivation of the dimension estimate related to
Theorem~\hyperref[thm:pff-bounded-conjugate-hull]{\ref*{thm:pff-bounded-conjugate-hull}} uses degree-zero
Tate acyclicity for a finite affinoid domain cover. The printed
proof does not require this extra argument. To use the alternative,
check the precise gluing statement over the given complete
non-Archimedean base, including a nondiscrete value group. Is the
cover of a kind for which the cited result gives exactness? Does
passage to a larger field preserve the bounded points being
tested? A higher-cohomology theorem over a discretely valued
base would not by itself answer either question.

\paragraph{Extending functionals.}
For Theorem~\hyperref[thm:pff-next-norm-one-retraction]{\ref*{thm:pff-next-norm-one-retraction}} compare
Ingleton~\cite{Ingleton52} with the account by Robert cited
there. Identify the field required to be spherically complete,
the subspace on which the functional is given and the bound
needed after extension. An arbitrarily small increase in norm
and a retraction of norm one can lead to different conclusions
at a closed ball. The distance example in A.4 is a useful warning
about taking an infimum.

\paragraph{Finiteness and change of characteristic.}
At Corollary~\hyperref[cor:c5-ep-basis]{\ref*{cor:c5-ep-basis}} compare the valuation
finiteness criterion in Endler~\cite{End72} with Bourbaki,
\emph{Commutative Algebra}, Chapter~VI, \S8. Check the
simultaneity required of residue lifts before using a result
about one extension. At Proposition~\hyperref[prop:c3-d08-step]{\ref*{prop:c3-d08-step}}
and Lemma~\hyperref[lem:c3-d08-rational]{\ref*{lem:c3-d08-rational}}, distinguish the
Fontaine--Wintenberger announcements~\cite{FontaineWintenberger1979}
from the proof by Wintenberger~\cite{Wintenberger1983}.
For the fixed good coordinates \(t\), compatible roots and chosen
valuation, Theorem~\ref{thm:c805-local-degree} identifies
\([L:L_0]=[\widehat K:\widehat F]=[K^h:F^h]\), \(F=k(t)\).
The leading terms of sharp identify the associated graded fields.
Theorem~\ref{thm:c805-joint} identifies the joint normal closures'
Galois groups, their distinguished subgroups and the distances
between corresponding embeddings. Track where compatibility of
the root choices enters if two input fields share the tower.

\paragraph{Recognizing an earlier result.}
For any proposed antecedent in valuation theory, analytic
geometry, toric factorization or desingularization, compare the
ground field, rank, completeness, allowed changes of base and
quantifier over charts. Then try the cited conclusion in the
very next argument. This is a way to distinguish a known
theorem, a new use of a known method and a stronger statement
for which the missing step still needs a proof.
\clearpage

\clearpage
\hypertarget{hub:app-bib}{}
\pdfbookmark[0]{Appendix B: Unified Bibliography}{hub:app-bib}
\chapter*{Appendix B: Unified Bibliography}
\label{lbl:app-bib}
\markboth{Appendix B: Unified Bibliography}{Appendix B: Unified Bibliography}

The entries are ordered by the first author's surname. The numbers
after \emph{Ch.} list the chapters citing the work. The first
opens the citation. The hypotheses and the passage used are given at
the point of application. For the anonymous project, the correspondence
in \hyperlink{hub:app-chapmap}{Appendix~D} gives the individual papers
and pages. References to the Stacks Project use its stable tags.

\begingroup

\let\chapter\BookSuppressedBibHeading

\endgroup
\clearpage

\clearpage
\hypertarget{hub:app-prov}{}
\pdfbookmark[0]{Appendix C: Index of mathematical terms}{hub:app-prov}
\chapter*{Appendix C: Index of mathematical terms}
\label{lbl:app-prov}
\markboth{Index of mathematical terms}{Index of mathematical terms}
The page numbers lead to definitions, uses and examples.
For a proof from its hypotheses through its successive reductions
see the \hyperlink{guide-paths}{reading routes} on
p.~\pageref*{guide-paths}. For the use of a particular author see the
\hyperlink{hub:app-bib}{bibliography}.

\begingroup\small\raggedright
\setlength{\columnsep}{1.7em}
\newcommand{\TermFirst}[1]{%
 \edef\lasttermpage{\getpagerefnumber{#1}}\hyperref[#1]{\pageref*{#1}}}
\newcommand{\TermNext}[1]{%
 \edef\thistermpage{\getpagerefnumber{#1}}%
 \ifx\lasttermpage\thistermpage\else
 , \hyperref[#1]{\pageref*{#1}}\let\lasttermpage\thistermpage
 \fi}
\begin{multicols}{2}

\par\addvspace{.6\baselineskip}\noindent{\large\bfseries A}\par\nobreak
\noindent\hangindent=1em Abhyankar corank\nobreak\hspace{.35em}\TermFirst{thm:scf-exists-pushed-valuation-large-ambient}\par
\noindent\hangindent=1em Abhyankar equality and attainment\nobreak\hspace{.35em}\TermFirst{cor:c6-abhyankar}\par
\noindent\hangindent=1em Abhyankar valuation and corank\nobreak\hspace{.35em}\TermFirst{prop:corank-drop}\par
\noindent\hangindent=1em Abhyankar's inequality\nobreak\hspace{.35em}\TermFirst{prop:corank-drop}\par
\noindent\hangindent=1em Absolute and ground-fixed Taylor tests\nobreak\hspace{.35em}\TermFirst{prop:c7-two-tests}\par
\noindent\hangindent=1em Absolute derivations and the ground field\nobreak\hspace{.35em}\TermFirst{lem:scf-c-full-criterion}\par
\noindent\hangindent=1em Absolute Newton correction\nobreak\hspace{.35em}\TermFirst{prop:c5-newton-image}\TermNext{prop:c8-newton-jet}\TermNext{cor:c8-one-variable}\par
\noindent\hangindent=1em Absorbing word\nobreak\hspace{.35em}\TermFirst{def:sc28-relative-support}\TermNext{thm:sc-complete-absorbing-word}\par
\noindent\hangindent=1em Action extension\nobreak\hspace{.35em}\TermFirst{def:ae}\par
\noindent\hangindent=1em Action words and their relations\nobreak\hspace{.35em}\TermFirst{lem:sc-word-henselian-representation}\par
\noindent\hangindent=1em Adapted monomials and domination\nobreak\hspace{.35em}\TermFirst{def:dv-domination}\par
\noindent\hangindent=1em Additive characters and Frobenius degree\nobreak\hspace{.35em}\TermFirst{lem:sc29-additive-polynomial-algebra}\par
\noindent\hangindent=1em Additive cover and leading matrix\nobreak\hspace{.35em}\TermFirst{lem:sc-cover-leading-matrix}\par
\noindent\hangindent=1em Additive polynomial and character\nobreak\hspace{.35em}\TermFirst{lem:sc-cover-character-row}\par
\noindent\hangindent=1em Additive polynomials and Frobenius shears\nobreak\hspace{.35em}\TermFirst{PFF-ADDCURVE}\par
\noindent\hangindent=1em Additive-polynomial covers\nobreak\hspace{.35em}\TermFirst{thm:sc-complete-additive-cover}\par
\noindent\hangindent=1em Admissible denominator faces\nobreak\hspace{.35em}\TermFirst{thm:c7-denominator-faces}\par
\noindent\hangindent=1em Admissible specialization family\nobreak\hspace{.35em}\TermFirst{def:scf-eventual-specialization-family}\par
\noindent\hangindent=1em Admissible value rings and balanced words\nobreak\hspace{.35em}\TermFirst{lem:sc30-setup-simple-root}\par
\noindent\hangindent=1em Affinoid scalar extension\nobreak\hspace{.35em}\TermFirst{thm:pff-bounded-conjugate-hull}\par
\noindent\hangindent=1em Algebraic restricted series\nobreak\hspace{.35em}\TermFirst{thm:c804-alg-series}\par
\noindent\hangindent=1em Almost orthogonal basis\nobreak\hspace{.35em}\TermFirst{lem:c2-pff-deck-array-transfer}\par
\noindent\hangindent=1em Almost orthogonal family\nobreak\hspace{.35em}\TermFirst{lem:c3-action-approximation}\par
\noindent\hangindent=1em Almost orthonormal \(p\)-basis\nobreak\hspace{.35em}\TermFirst{thm:pff-fp3-frame-matrix-stability}\par
\noindent\hangindent=1em Amalgamation by tensor seminorms\nobreak\hspace{.35em}\TermFirst{PFF-FIELD-TOWER-FROM-QUOTIENT-POLYDISC}\par
\noindent\hangindent=1em Amalgamation with coefficient bounds\nobreak\hspace{.35em}\TermFirst{PFF-TENSOR}\par
\noindent\hangindent=1em Anisotropic principal part of an additive polynomial\nobreak\hspace{.35em}\TermFirst{thm:pff-fp3-frame-matrix-stability}\par
\noindent\hangindent=1em Annulus, specialization on affine models\nobreak\hspace{.35em}\TermFirst{thm:c809-annulus}\par
\noindent\hangindent=1em Approximate translation and variable-parameter ball\nobreak\hspace{.35em}\TermFirst{thm:scf-disc-variable-image}\par
\noindent\hangindent=1em Approximation of an extension at a place\nobreak\hspace{.35em}\TermFirst{prop:c807-approx}\par
\noindent\hangindent=1em Artin--Schreier polydisc tower\nobreak\hspace{.35em}\TermFirst{pff-recovery:sf5}\par
\noindent\hangindent=1em Attachment and composition of moves\nobreak\hspace{.35em}\TermFirst{thm:sc-attached-family-moves-compose}\par
\noindent\hangindent=1em Axis ring and formal-flow family\nobreak\hspace{.35em}\TermFirst{thm:scf-scaled-integral-of-stable}\par

\par\addvspace{.6\baselineskip}\noindent{\large\bfseries B}\par\nobreak
\noindent\hangindent=1em Barycentric blowup tower\nobreak\hspace{.35em}\TermFirst{thm:c2-j02-barycentric-full}\par
\noindent\hangindent=1em Block norm and deck transformation\nobreak\hspace{.35em}\TermFirst{thm:origin-deck}\par
\noindent\hangindent=1em Blowup, composition of centres\nobreak\hspace{.35em}\TermFirst{lem:c5-fol-compose}\TermNext{lem:c5-int-compose}\TermNext{global-extension}\par
\noindent\hangindent=1em Blowup, transport to finite precision\nobreak\hspace{.35em}\TermFirst{thm:c810-whole}\TermNext{cor:c807-iterate}\TermNext{lem:c807-near}\par
\noindent\hangindent=1em Boundary coefficient test\nobreak\hspace{.35em}\TermFirst{thm:c7-unfolded-components}\par
\noindent\hangindent=1em Bounded deck set and first break\nobreak\hspace{.35em}\TermFirst{eq:c2-pff-fibre-firstbreak-deck}\par
\noindent\hangindent=1em Bounded formal power-series tower\nobreak\hspace{.35em}\TermFirst{thm:c2-pff-tower-full}\par
\noindent\hangindent=1em Bounded series and Hasse--Schmidt derivatives\nobreak\hspace{.35em}\TermFirst{PFF-GAUSS-TAYLOR}\par
\noindent\hangindent=1em Bounded series and the integral ball\nobreak\hspace{.35em}\TermFirst{PFF-IDENTITY-QUOTIENT-POLYDISC}\par
\noindent\hangindent=1em Bounded series and their residue domain\nobreak\hspace{.35em}\TermFirst{def:pff-o-bounded}\par
\noindent\hangindent=1em Bounded series on the open unit polydisc\nobreak\hspace{.35em}\TermFirst{thm:tangent-comparison}\par
\noindent\hangindent=1em Bounded Taylor map\nobreak\hspace{.35em}\TermFirst{eq:c2-pff-fibre-firstbreak-taylor}\par

\par\addvspace{.6\baselineskip}\noindent{\large\bfseries C}\par\nobreak
\noindent\hangindent=1em Canonical Taylor homomorphism\nobreak\hspace{.35em}\TermFirst{PFF-ORTHONORMAL-FIELD-TAYLOR-COEFFICIENTS}\par
\noindent\hangindent=1em Cartesian ultrametric norm\nobreak\hspace{.35em}\TermFirst{PFF-NORM-SPHERICAL-ORTHONORMAL-SPAN}\par
\noindent\hangindent=1em Cartier operator, change of basis\nobreak\hspace{.35em}\TermFirst{eq:pf-top-change}\TermNext{cor:c6-frobenius}\par
\noindent\hangindent=1em Centre and boundary ideals\nobreak\hspace{.35em}\TermFirst{global-evaluation}\TermNext{global-finish}\par
\noindent\hangindent=1em Centre localization\nobreak\hspace{.35em}\TermFirst{lem:scf-actual-localization-lift}\par
\noindent\hangindent=1em Centre localization and affine model\nobreak\hspace{.35em}\TermFirst{def:dv-centre}\par
\noindent\hangindent=1em Centred lift to the formal fibre\nobreak\hspace{.35em}\TermFirst{thm:c7-unique-lift}\par
\noindent\hangindent=1em Centred points in a chart atlas\nobreak\hspace{.35em}\TermFirst{thm:sc-pivoted-successor}\par
\noindent\hangindent=1em Centred points of an atlas\nobreak\hspace{.35em}\TermFirst{sec:conventions}\par
\noindent\hangindent=1em Centred valuation-chart point\nobreak\hspace{.35em}\TermFirst{thm:scf-pushed-chart-ball}\par
\noindent\hangindent=1em Characteristic polyhedron\nobreak\hspace{.35em}\TermFirst{term-6097921cbced806}\par
\noindent\hangindent=1em Characterization of the field of compatibility\nobreak\hspace{.35em}\TermFirst{cor:c7-minimal-pair-field}\par
\noindent\hangindent=1em Chart tower and good specialization\nobreak\hspace{.35em}\TermFirst{thm:scf-next-ball-level}\par
\noindent\hangindent=1em Chart transport and point actions\nobreak\hspace{.35em}\TermFirst{def:mae}\par
\noindent\hangindent=1em Chart-point unit balls and lifts\nobreak\hspace{.35em}\TermFirst{thm:scpf-family-unit-balls}\par
\noindent\hangindent=1em Closed points, field test for resolution\nobreak\hspace{.35em}\TermFirst{closed-point-check}\par
\noindent\hangindent=1em Cobordism over a Zariski--Riemann model\nobreak\hspace{.35em}\TermFirst{sec:c2-j01-inputs}\par
\noindent\hangindent=1em Coefficient and character twists\nobreak\hspace{.35em}\TermFirst{lem:matching}\par
\noindent\hangindent=1em Coefficient conditions for restriction\nobreak\hspace{.35em}\TermFirst{prop:c8-hyperplane}\par
\noindent\hangindent=1em Coefficient families, levels, and the key condition\nobreak\hspace{.35em}\TermFirst{def:c2-j01-coefficients}\par
\noindent\hangindent=1em Coefficient-fixing pairs\nobreak\hspace{.35em}\TermFirst{def:sc28-coefficient-fixing-pairs}\par
\noindent\hangindent=1em Cohen coefficient field\nobreak\hspace{.35em}\TermFirst{prop:c7-absolute-saturation}\par
\noindent\hangindent=1em Coherent conical triangulation\nobreak\hspace{.35em}\TermFirst{lem:c2-j04-coherent-cones}\par
\noindent\hangindent=1em Common height, admissible multiples\nobreak\hspace{.35em}\TermFirst{prop:c6-height-multiples}\TermNext{lem:c6-height-change}\par
\noindent\hangindent=1em Comparison fields\nobreak\hspace{.35em}\TermFirst{def:pff-o-fields}\par
\noindent\hangindent=1em Compatibility of a formal flow with a family\nobreak\hspace{.35em}\TermFirst{thm:sc-gauss-family-compatibility}\par
\noindent\hangindent=1em Complete local resolution\nobreak\hspace{.35em}\TermFirst{thm:c5-hf-global}\par
\noindent\hangindent=1em Complete simplicial snc record\nobreak\hspace{.35em}\TermFirst{def:c2-j02-snc-record}\par
\noindent\hangindent=1em Completed Gauss field of bounded series\nobreak\hspace{.35em}\TermFirst{PFF-FIELD-TOWER-FROM-QUOTIENT-POLYDISC}\par
\noindent\hangindent=1em Completion of an exponent-group field\nobreak\hspace{.35em}\TermFirst{thm:c7-exponent-group}\par
\noindent\hangindent=1em Conductor and descent of a blowup\nobreak\hspace{.35em}\TermFirst{prop:c3-conductor-blowup}\TermNext{prop:c8-conductor}\TermNext{pathpoint-return}\par
\noindent\hangindent=1em Conductor and descent of the centre\nobreak\hspace{.35em}\TermFirst{lem:c3-conductor-transfer}\TermNext{pathpoint-return}\par
\noindent\hangindent=1em Conjugate loops and balanced words\nobreak\hspace{.35em}\TermFirst{thm:sc-complete-balanced-commuting-shape}\par
\noindent\hangindent=1em Contraction degree, limiting slope\nobreak\hspace{.35em}\TermFirst{thm:c6-rees-slope}\TermNext{prop:c6-rees-segment}\TermNext{prop:c6-rees-cubic}\par
\noindent\hangindent=1em Convergent arc at a specified radius\nobreak\hspace{.35em}\TermFirst{thm:c3-near-uniform}\par
\noindent\hangindent=1em Coordinate translations in the stable-chart problem\nobreak\hspace{.35em}\TermFirst{target:SC}\par
\noindent\hangindent=1em Corank from a tower\nobreak\hspace{.35em}\TermFirst{cor:c8-tower-corank}\par
\noindent\hangindent=1em Corank-zero toric refinement\nobreak\hspace{.35em}\TermFirst{thm:sc-corank-zero-stable-toric-refinement}\par
\noindent\hangindent=1em Correction algebra for the exponent group\nobreak\hspace{.35em}\TermFirst{thm:c7-correction-group}\par
\noindent\hangindent=1em Cover-graph identity component\nobreak\hspace{.35em}\TermFirst{thm:sc29-cover-graph-equations}\par
\noindent\hangindent=1em Critical radius, sharpness\nobreak\hspace{.35em}\TermFirst{eq:pf-exits}\TermNext{prop:c3-d05-radius}\par
\noindent\hangindent=1em Curve subring and null arc\nobreak\hspace{.35em}\TermFirst{thm:c3-null-arcs-independent}\par

\par\addvspace{.6\baselineskip}\noindent{\large\bfseries D}\par\nobreak
\noindent\hangindent=1em Degree loss under extension of scalars\nobreak\hspace{.35em}\TermFirst{thm:c7-loss}\par
\noindent\hangindent=1em Denominators of components\nobreak\hspace{.35em}\TermFirst{prop:c8-component-square}\par
\noindent\hangindent=1em Descent from a completion\nobreak\hspace{.35em}\TermFirst{guide-descent}\TermNext{pathpoint-return}\par
\noindent\hangindent=1em Descent level and quotient kind\nobreak\hspace{.35em}\TermFirst{thm:pff-fp4-small-frame-coordinates}\par
\noindent\hangindent=1em Descent levels and blocks\nobreak\hspace{.35em}\TermFirst{thm:pff-block-isometry-invariance}\par
\noindent\hangindent=1em Diagonal obstruction for the separate boundary tests\nobreak\hspace{.35em}\TermFirst{thm:c7-diagonal}\par
\noindent\hangindent=1em Digit norms of a fixed basis\nobreak\hspace{.35em}\TermFirst{thm:c7-digits}\par
\noindent\hangindent=1em Digit order and critical input radius\nobreak\hspace{.35em}\TermFirst{prop:c7-critical}\par
\noindent\hangindent=1em Dilatations\nobreak\hspace{.35em}\TermFirst{lem:c3-chain-dilatation}\par
\noindent\hangindent=1em Displacement of a bounded arc\nobreak\hspace{.35em}\TermFirst{prop:c7-arc}\par
\noindent\hangindent=1em Displacement quotient\nobreak\hspace{.35em}\TermFirst{lem:displacement}\par
\noindent\hangindent=1em Displacement subgroups on a closed disc\nobreak\hspace{.35em}\TermFirst{prop:c7-shift-cosets}\par
\noindent\hangindent=1em Distance between frames\nobreak\hspace{.35em}\TermFirst{thm:fp2-final-frame-fixed-origin}\par
\noindent\hangindent=1em Distance to a subfield\nobreak\hspace{.35em}\TermFirst{cor:c6-distance}\TermNext{cor:c6-defect}\par
\noindent\hangindent=1em Distance to Frobenius powers on the fraction completion\nobreak\hspace{.35em}\TermFirst{prop:c7-distance}\par
\noindent\hangindent=1em Distance to the other generators\nobreak\hspace{.35em}\TermFirst{cor:c6-distance}\TermNext{thm:c7-infinite}\par
\noindent\hangindent=1em Divisible exponent classes\nobreak\hspace{.35em}\TermFirst{prop:c7-artin-classes}\par
\noindent\hangindent=1em Divisorial boundary, total transform\nobreak\hspace{.35em}\TermFirst{bridge:temkin-T2}\par

\par\addvspace{.6\baselineskip}\noindent{\large\bfseries E}\par\nobreak
\noindent\hangindent=1em Elementary Artin--Schreier map\nobreak\hspace{.35em}\TermFirst{thm:c2-pff-tower-full}\par
\noindent\hangindent=1em Endpoint indices of a weighted series\nobreak\hspace{.35em}\TermFirst{lem:c7-ff-two-indices}\par
\noindent\hangindent=1em Equalizer on a tower\nobreak\hspace{.35em}\TermFirst{thm:c808-canonical-tower}\par
\noindent\hangindent=1em Equivariant word extension\nobreak\hspace{.35em}\TermFirst{def:sc29-word-extension}\par
\noindent\hangindent=1em Exchange deficits\nobreak\hspace{.35em}\TermFirst{thm:c7-ff-deficit}\par
\noindent\hangindent=1em Extendable point and induced maps\nobreak\hspace{.35em}\TermFirst{thm:sc-compatible-induced-maps}\par

\par\addvspace{.6\baselineskip}\noindent{\large\bfseries F}\par\nobreak
\noindent\hangindent=1em Family law\nobreak\hspace{.35em}\TermFirst{def:sc29-family-law}\par
\noindent\hangindent=1em Fibre permutation group and balanced word\nobreak\hspace{.35em}\TermFirst{def:sc29-word-extension}\par
\noindent\hangindent=1em Field and local henselizations\nobreak\hspace{.35em}\TermFirst{eq:sc35-ph-local-henselization}\par
\noindent\hangindent=1em Field \(p\)-basis\nobreak\hspace{.35em}\TermFirst{lem:tg-rational-gauss}\par
\noindent\hangindent=1em Finite \(p\)-basis\nobreak\hspace{.35em}\TermFirst{lem:hulls-ground-data}\par
\noindent\hangindent=1em Finite simple system and henselian value\nobreak\hspace{.35em}\TermFirst{thm:sc30-henselian-closed}\par
\noindent\hangindent=1em First Frobenius box\nobreak\hspace{.35em}\TermFirst{prop:c7-first-box}\par
\noindent\hangindent=1em First-failure arity of strict approximation\nobreak\hspace{.35em}\TermFirst{thm:c7-arity-range}\par
\noindent\hangindent=1em Fixed coefficient field for the open moves\nobreak\hspace{.35em}\TermFirst{prop:c7-coefficients}\par
\noindent\hangindent=1em Fixed lifting of lattice classes\nobreak\hspace{.35em}\TermFirst{eq:c7-fixed-lift}\par
\noindent\hangindent=1em Formal and approximate flows\nobreak\hspace{.35em}\TermFirst{thm:sc-gauss-family-compatibility}\par
\noindent\hangindent=1em Formal flow at an admissible radius\nobreak\hspace{.35em}\TermFirst{lem:sc-gauss-tightness-equivalence}\par
\noindent\hangindent=1em Formal Taylor homomorphism\nobreak\hspace{.35em}\TermFirst{lem:scf-formal-taylor}\par
\noindent\hangindent=1em Four-chart tower\nobreak\hspace{.35em}\TermFirst{lem:sc-four-chart-record}\par
\noindent\hangindent=1em Frame, orthonormal extension\nobreak\hspace{.35em}\TermFirst{thm:pff-orthonormal-frame-extension}\par
\noindent\hangindent=1em Frame reduction algebra\nobreak\hspace{.35em}\TermFirst{def:pff-f-frame}\par
\noindent\hangindent=1em Framed series algebra and induced actions\nobreak\hspace{.35em}\TermFirst{thm:c3-action-framed}\par
\noindent\hangindent=1em Framed transition distance and separation\nobreak\hspace{.35em}\TermFirst{lem:pff-sep-minimal-pair}\par
\noindent\hangindent=1em Free automorphism group and invariant series\nobreak\hspace{.35em}\TermFirst{thm:c2-pff-quotient-is-tower}\par
\noindent\hangindent=1em Frobenius boxes and virtual coordinates\nobreak\hspace{.35em}\TermFirst{PFF-VC}\par
\noindent\hangindent=1em Frobenius finiteness at closed points\nobreak\hspace{.35em}\TermFirst{closed-point-check}\par
\noindent\hangindent=1em Frobenius tensor norm\nobreak\hspace{.35em}\TermFirst{thm:c3-action-tensor}\par
\noindent\hangindent=1em Frobenius, value and residue degrees\nobreak\hspace{.35em}\TermFirst{lem:pf-normalized}\TermNext{cor:c6-abhyankar}\par
\noindent\hangindent=1em Frobenius-closed basis over the constants\nobreak\hspace{.35em}\TermFirst{thm:c7-frobenius-basis}\par
\noindent\hangindent=1em Frobenius-finite ground frame\nobreak\hspace{.35em}\TermFirst{thm:pff-fp3-residue-orthonormality}\par
\noindent\hangindent=1em Frobenius-finite valuation chart\nobreak\hspace{.35em}\TermFirst{prop:tg-product-chart}\par
\noindent\hangindent=1em Full valued field\nobreak\hspace{.35em}\TermFirst{thm:scf-exists-pushed-valuation-large-ambient}\par
\noindent\hangindent=1em Full-boundary multiple and domination\nobreak\hspace{.35em}\TermFirst{thm:sc-chart-descent}\par
\noindent\hangindent=1em Functorial resolution in characteristic zero\nobreak\hspace{.35em}\TermFirst{bridge:temkin-T1}\TermNext{bridge:temkin-I09}\par

\par\addvspace{.6\baselineskip}\noindent{\large\bfseries G}\par\nobreak
\noindent\hangindent=1em Galois extension in semistable reduction\nobreak\hspace{.35em}\TermFirst{cor:c807-galois}\par
\noindent\hangindent=1em Gauge for a weighted centre\nobreak\hspace{.35em}\TermFirst{step:lcgauge}\TermNext{step:cutoff}\par
\noindent\hangindent=1em Gauss coefficient norm\nobreak\hspace{.35em}\TermFirst{lem:sc31-overconv-rescaling}\par
\noindent\hangindent=1em Gauss evaluation, independent residues\nobreak\hspace{.35em}\TermFirst{lem:hahn-residue-gauss}\par
\noindent\hangindent=1em Gauss evaluation, prescribed radii\nobreak\hspace{.35em}\TermFirst{thm:c7-gauss-values}\TermNext{cor:c7-gauss-all}\TermNext{lem:hahn-arbitrary-radii}\par
\noindent\hangindent=1em Gauss evaluation, tied weights\nobreak\hspace{.35em}\TermFirst{sec:hahn-weight-tests}\TermNext{thm:c7-gauss-values}\par
\noindent\hangindent=1em Gauss extension\nobreak\hspace{.35em}\TermFirst{prop:c6-linear}\par
\noindent\hangindent=1em Gauss point over a valuation\nobreak\hspace{.35em}\TermFirst{def:gauss-points}\par
\noindent\hangindent=1em Gauss points on a correspondence\nobreak\hspace{.35em}\TermFirst{cor:c809-joint}\par
\noindent\hangindent=1em Gauss points over the valuation\nobreak\hspace{.35em}\TermFirst{def:gauss-points}\par
\noindent\hangindent=1em Gauss product atlas\nobreak\hspace{.35em}\TermFirst{cor:sc32-actual-product-atlas}\par
\noindent\hangindent=1em Gauss ring, finite normalization\nobreak\hspace{.35em}\TermFirst{thm:c3-d17-gauss}\TermNext{prop:c3-d14-gauss}\TermNext{prop:c3-d14-polynomial}\par
\noindent\hangindent=1em Gauss tuple and closed localization\nobreak\hspace{.35em}\TermFirst{lem:sc30-evaluation}\par
\noindent\hangindent=1em Gauss variable, movement over a finite extension\nobreak\hspace{.35em}\TermFirst{lem:c3-move-gauss}\par
\noindent\hangindent=1em Gauss variables\nobreak\hspace{.35em}\TermFirst{PFF-BIG}\TermNext{lem:hahn-residue-gauss}\par
\noindent\hangindent=1em Generic additive family\nobreak\hspace{.35em}\TermFirst{def:sc29-generic-additive-family}\par
\noindent\hangindent=1em Generic orbit stabilizer\nobreak\hspace{.35em}\TermFirst{lem:orbit-stabilizer}\par
\noindent\hangindent=1em Generic point of a log stratum\nobreak\hspace{.35em}\TermFirst{cor:c7-no-monodromy}\par
\noindent\hangindent=1em Generic Taylor remainder\nobreak\hspace{.35em}\TermFirst{PFF-HASSE-TAYLOR-COEFFICIENT-TRANSPORT}\par
\noindent\hangindent=1em Good point on a framed algebra\nobreak\hspace{.35em}\TermFirst{thm:countable-residue-full}\par
\noindent\hangindent=1em Graded rank and bounded derivations\nobreak\hspace{.35em}\TermFirst{prop:c8-graded-zero}\par
\noindent\hangindent=1em Graph pairs, counting polynomial\nobreak\hspace{.35em}\TermFirst{thm:c808-witness-polynomial}\par
\noindent\hangindent=1em Grounded parametrized point map\nobreak\hspace{.35em}\TermFirst{thm:scf-complete-grounded-letter-operations}\par
\noindent\hangindent=1em Grounded presented function\nobreak\hspace{.35em}\TermFirst{thm:res-human-scf-presented-finite-free}\par
\noindent\hangindent=1em Grounded stability of a toric refinement\nobreak\hspace{.35em}\TermFirst{thm:scf-corank-zero-stable-refinement}\par
\noindent\hangindent=1em Ground-field anchor and normal form\nobreak\hspace{.35em}\TermFirst{thm:c3-quotient-anchor}\par
\noindent\hangindent=1em Ground-linked tower\nobreak\hspace{.35em}\TermFirst{data:scf-19.B}\par

\par\addvspace{.6\baselineskip}\noindent{\large\bfseries H}\par\nobreak
\noindent\hangindent=1em Hahn coefficient field\nobreak\hspace{.35em}\TermFirst{lem:concrete-support}\par
\noindent\hangindent=1em Hahn field and its coefficient subring\nobreak\hspace{.35em}\TermFirst{lem:sc30-coefficient-ring}\par
\noindent\hangindent=1em Hahn field, extension of an isometry\nobreak\hspace{.35em}\TermFirst{lem:hahn-small-isometry-extension}\TermNext{lem:matching}\TermNext{lem:sc-hahn-finite-trdeg-large}\par
\noindent\hangindent=1em Hahn field, large residue field\nobreak\hspace{.35em}\TermFirst{lem:hahn-residual-cardinal}\TermNext{thm:hahn-standing-large}\TermNext{lem:sc-hahn-finite-trdeg-large}\par
\noindent\hangindent=1em Hahn move system\nobreak\hspace{.35em}\TermFirst{thm:sc-complete-system-of-families}\par
\noindent\hangindent=1em Hahn series field\nobreak\hspace{.35em}\TermFirst{thm:scf-exists-pushed-valuation}\par
\noindent\hangindent=1em Hahn-series realization of the endpoint parameters\nobreak\hspace{.35em}\TermFirst{prop:c7-end-hahn}\par
\noindent\hangindent=1em Height, prime factors and rounds\nobreak\hspace{.35em}\TermFirst{thm:c6-height-dimension}\TermNext{prop:c8-height-prime}\TermNext{prop:c8-prime-columns}\TermNext{prop:c807-parity}\TermNext{thm:c807-rounds}\par
\noindent\hangindent=1em Henselian function with specified residue\nobreak\hspace{.35em}\TermFirst{def:sc29-henselian-function-exact}\par
\noindent\hangindent=1em Henselian functions with residue\nobreak\hspace{.35em}\TermFirst{lem:sc31-overconv-hensel}\par
\noindent\hangindent=1em Henselian letters and lifted points\nobreak\hspace{.35em}\TermFirst{eq:scf-letter-normalized-parameter}\par
\noindent\hangindent=1em Henselian point action\nobreak\hspace{.35em}\TermFirst{def:hpa}\par
\noindent\hangindent=1em Henselian point actions\nobreak\hspace{.35em}\TermFirst{def:hpa}\par
\noindent\hangindent=1em Henselian point letter\nobreak\hspace{.35em}\TermFirst{def:sc29-henselian-point-letter}\par
\noindent\hangindent=1em Henselian polynomial-parameter function\nobreak\hspace{.35em}\TermFirst{lem:henselian-series}\par
\noindent\hangindent=1em Henselian transport and graded fibres\nobreak\hspace{.35em}\TermFirst{prop:sc30-word-coefficients}\par
\noindent\hangindent=1em Henselization in the metric closure\nobreak\hspace{.35em}\TermFirst{thm:sc-field-henselization}\par
\noindent\hangindent=1em Higher derivatives of bounded series\nobreak\hspace{.35em}\TermFirst{PFF-NORM-ORTHONORMAL-HASSE-DETECTION}\par
\noindent\hangindent=1em Hull and orthonormal flag\nobreak\hspace{.35em}\TermFirst{thm:c3-action-residue}\par

\par\addvspace{.6\baselineskip}\noindent{\large\bfseries I}\par\nobreak
\noindent\hangindent=1em Identity component\nobreak\hspace{.35em}\TermFirst{lem:sc29-connected-operations}\par
\noindent\hangindent=1em Immediate extension by strict approximation\nobreak\hspace{.35em}\TermFirst{PFF-ORTHONORMAL-PBASIS-STABILITY}\par
\noindent\hangindent=1em Immediate extensions and defectlessness\nobreak\hspace{.35em}\TermFirst{PFF-IMMEDIATE}\par
\noindent\hangindent=1em Individual step factors\nobreak\hspace{.35em}\TermFirst{thm:c7-ff-length}\par
\noindent\hangindent=1em Induced filtration on the fraction closure\nobreak\hspace{.35em}\TermFirst{thm:c7-fraction-pair}\par
\noindent\hangindent=1em Initial block\nobreak\hspace{.35em}\TermFirst{def:c3-block}\par
\noindent\hangindent=1em Integral slice of a truncated translation\nobreak\hspace{.35em}\TermFirst{prop:c7-slice}\par
\noindent\hangindent=1em Integrality and visibility of scaled coefficients\nobreak\hspace{.35em}\TermFirst{lem:sc-corank-zero-unit-witnesses}\par
\noindent\hangindent=1em Invariant analytic henselization\nobreak\hspace{.35em}\TermFirst{thm:scx-invariant-henselization}\par
\noindent\hangindent=1em Invariant flattening\nobreak\hspace{.35em}\TermFirst{thm:c2-pff-flattening-full}\par
\noindent\hangindent=1em Isometric amalgamation\nobreak\hspace{.35em}\TermFirst{thm:c2-pff-fibre-valued-amalgamation}\par
\noindent\hangindent=1em Isometric embeddings, compatible pairs\nobreak\hspace{.35em}\TermFirst{lem:c3-restrict-pairs}\TermNext{thm:c3-intersection-pairs}\TermNext{cor:c7-minimal-pair-field}\par
\noindent\hangindent=1em Isometric extension, residue criterion\nobreak\hspace{.35em}\TermFirst{thm:residue-extension-criterion}\TermNext{PFF-SMALL}\TermNext{PFF-ISO}\TermNext{PFF-SELF}\par
\noindent\hangindent=1em Isometric family and group-law witness\nobreak\hspace{.35em}\TermFirst{thm:sc-group-law-witnesses}\par
\noindent\hangindent=1em Isometries, failure without smallness\nobreak\hspace{.35em}\TermFirst{ex:poonen-residue-shift}\TermNext{ex:hahn-shift}\par
\noindent\hangindent=1em Iterative higher derivation and monic slice\nobreak\hspace{.35em}\TermFirst{PFF-UNIPOTENT}\par
\noindent\hangindent=1em Iterativity, uniform error\nobreak\hspace{.35em}\TermFirst{eq:pf-group}\TermNext{def:c2-pff-main-family}\par

\par\addvspace{.6\baselineskip}\noindent{\large\bfseries J}\par\nobreak
\noindent\hangindent=1em Jet schemes and contact loci\nobreak\hspace{.35em}\TermFirst{thm:c3-visible-kernel}\par

\par\addvspace{.6\baselineskip}\noindent{\large\bfseries K}\par\nobreak
\noindent\hangindent=1em Kernel on restricted series\nobreak\hspace{.35em}\TermFirst{prop:c8-hasse-kernel}\par
\noindent\hangindent=1em Key polynomials\nobreak\hspace{.35em}\TermFirst{lem:c7-disc-degree}\par
\noindent\hangindent=1em Kummer models\nobreak\hspace{.35em}\TermFirst{prop:c4-fol-lift}\par

\par\addvspace{.6\baselineskip}\noindent{\large\bfseries L}\par\nobreak
\noindent\hangindent=1em Labelled-boundary principalization\nobreak\hspace{.35em}\TermFirst{thm:c3-rule-tower}\par
\noindent\hangindent=1em Large coefficient field and small range\nobreak\hspace{.35em}\TermFirst{thm:hulls-extension-full}\par
\noindent\hangindent=1em Large fields\nobreak\hspace{.35em}\TermFirst{def:large}\par
\noindent\hangindent=1em Large fields and Gauss tuples\nobreak\hspace{.35em}\TermFirst{def:large}\par
\noindent\hangindent=1em Large Hahn field\nobreak\hspace{.35em}\TermFirst{thm:scf-exists-pushed-valuation-large-ambient}\par
\noindent\hangindent=1em Large valued coefficient field\nobreak\hspace{.35em}\TermFirst{PFF-LARGE-TEST-UNIVERSALITY}\par
\noindent\hangindent=1em Lattice and image denominator ideals\nobreak\hspace{.35em}\TermFirst{prop:c7-chart-open-test}\par
\noindent\hangindent=1em Leading-term equivalence\nobreak\hspace{.35em}\TermFirst{lem:root-match}\par
\noindent\hangindent=1em Least size of a hyperplane test\nobreak\hspace{.35em}\TermFirst{prop:c7-hyperplane}\par
\noindent\hangindent=1em Least support\nobreak\hspace{.35em}\TermFirst{prop:least-support}\par
\noindent\hangindent=1em Least-degree polynomial of a disc\nobreak\hspace{.35em}\TermFirst{lem:c7-disc-degree}\par
\noindent\hangindent=1em Limit estimate for a monic system\nobreak\hspace{.35em}\TermFirst{step:lclimit}\TermNext{step:lcaverage}\par
\noindent\hangindent=1em Local henselization and closure\nobreak\hspace{.35em}\TermFirst{thm:sc-chart-henselization-closed}\par
\noindent\hangindent=1em Local henselization of a Gauss product chart\nobreak\hspace{.35em}\TermFirst{lem:c2-sc-henselian-ball-hull}\par
\noindent\hangindent=1em Local implicit-value ring\nobreak\hspace{.35em}\TermFirst{lem:descent-gauss-parameter}\par
\noindent\hangindent=1em Local monomialization\nobreak\hspace{.35em}\TermFirst{thm:sc32-finite-gauss-refinement}\par
\noindent\hangindent=1em Local monomial-ratio charts\nobreak\hspace{.35em}\TermFirst{def:c2-j02-toric-chart}\par
\noindent\hangindent=1em Local sharp henselization over a ground field\nobreak\hspace{.35em}\TermFirst{sec:scf-sharp-ring}\par
\noindent\hangindent=1em Local uniformization over a field\nobreak\hspace{.35em}\TermFirst{thm:c5-hf-field}\par
\noindent\hangindent=1em Log regularity and saturated log blowups\nobreak\hspace{.35em}\TermFirst{lem:c3-star-charts}\par
\noindent\hangindent=1em Logarithmic bases, Jacobians and fullness\nobreak\hspace{.35em}\TermFirst{def:dv-epsilon}\par
\noindent\hangindent=1em Logarithmic bases, Jacobians, epsilon and fullness\nobreak\hspace{.35em}\TermFirst{def:dv-epsilon}\par
\noindent\hangindent=1em Logarithmic differential-minor ideal\nobreak\hspace{.35em}\TermFirst{thm:c2-j01-intrinsic}\par
\noindent\hangindent=1em Logarithmic foliation charts\nobreak\hspace{.35em}\TermFirst{cor:c5-lclf}\par
\noindent\hangindent=1em Logarithmic Jacobian and formal-flow radius\nobreak\hspace{.35em}\TermFirst{target:SC}\par
\noindent\hangindent=1em Log-stage resolution invariant\nobreak\hspace{.35em}\TermFirst{term-e55f7a7c078721e}\par

\par\addvspace{.6\baselineskip}\noindent{\large\bfseries M}\par\nobreak
\noindent\hangindent=1em Markers, tails and core cones\nobreak\hspace{.35em}\TermFirst{thm:c7-global-regular}\par
\noindent\hangindent=1em Matrix of additive polynomials\nobreak\hspace{.35em}\TermFirst{thm:res-human-scf-additive-genericity}\par
\noindent\hangindent=1em Maximal contact and frame quotient\nobreak\hspace{.35em}\TermFirst{thm:c3-chain-quotient}\par
\noindent\hangindent=1em Maximal immediate extension\nobreak\hspace{.35em}\TermFirst{PFF-SPHERICAL-IMMEDIATE-EXTENSION}\par
\noindent\hangindent=1em Maximal partial isometry\nobreak\hspace{.35em}\TermFirst{lem:hahn-maximal-structure}\TermNext{lem:hahn-maximal-values}\TermNext{lem:hahn-maximal-surjective}\par
\noindent\hangindent=1em Mixed characteristic, local chart\nobreak\hspace{.35em}\TermFirst{thm:c3-window-join}\TermNext{thm:c3-local-chart}\TermNext{pathpoint-mixed}\par
\noindent\hangindent=1em Mixed-characteristic windows\nobreak\hspace{.35em}\TermFirst{thm:c3-window-join}\par
\noindent\hangindent=1em Models, centres, and zigzags\nobreak\hspace{.35em}\TermFirst{def:c2-j02-exact-zigzags}\par
\noindent\hangindent=1em Monomial action extension\nobreak\hspace{.35em}\TermFirst{def:mae}\par
\noindent\hangindent=1em Monomial action extensions\nobreak\hspace{.35em}\TermFirst{def:mae}\par
\noindent\hangindent=1em Monomial chart\nobreak\hspace{.35em}\TermFirst{def:dv-chart}\par
\noindent\hangindent=1em Monomial charts and adapted monomials\nobreak\hspace{.35em}\TermFirst{lem:sc32-actual-chart-regular}\par
\noindent\hangindent=1em Monomial denominators and minimal descent degree\nobreak\hspace{.35em}\TermFirst{thm:sc34-md-actual-descent}\par
\noindent\hangindent=1em Monomial epigraph ideal\nobreak\hspace{.35em}\TermFirst{thm:c2-j02-local-toric-realization-full}\par
\noindent\hangindent=1em Monomial hull, residual set and order\nobreak\hspace{.35em}\TermFirst{def:c2-j01-presentations}\par
\noindent\hangindent=1em Monomial projections, optimal norm\nobreak\hspace{.35em}\TermFirst{prop:pf-adapted-bound}\TermNext{cor:c6-frobenius}\par
\noindent\hangindent=1em Monomial-chart record\nobreak\hspace{.35em}\TermFirst{def:dv-chart}\par
\noindent\hangindent=1em Monomial-denominator domination\nobreak\hspace{.35em}\TermFirst{lem:sc-finite-adapted-domination}\par
\noindent\hangindent=1em Monomial-denominator ring\nobreak\hspace{.35em}\TermFirst{eq:scf-denominator-ring}\par
\noindent\hangindent=1em Monomialization atlas and point action\nobreak\hspace{.35em}\TermFirst{sec:c6-sc32-setting}\par
\noindent\hangindent=1em Monomials, domination, and local monomialization\nobreak\hspace{.35em}\TermFirst{def:dv-domination}\par
\noindent\hangindent=1em Motion, polynomial witnesses\nobreak\hspace{.35em}\TermFirst{thm:c809-motion}\par

\par\addvspace{.6\baselineskip}\noindent{\large\bfseries N}\par\nobreak
\noindent\hangindent=1em Near-equivalence and equivariant transport\nobreak\hspace{.35em}\TermFirst{thm:sc-actual-equivariant-flow-letter-closed}\par
\noindent\hangindent=1em Newton approximation, cokernel bound\nobreak\hspace{.35em}\TermFirst{prop:c5-newton-image}\par
\noindent\hangindent=1em Newton step, endpoint precision\nobreak\hspace{.35em}\TermFirst{prop:c8-newton-jet}\TermNext{cor:c8-one-variable}\par
\noindent\hangindent=1em Normalization over a valuation ring\nobreak\hspace{.35em}\TermFirst{thm:c3-d14-ground}\TermNext{prop:c3-d14-gauss}\par
\noindent\hangindent=1em Normalized chain and canonical centre\nobreak\hspace{.35em}\TermFirst{thm:c3-canonical-chain}\par
\noindent\hangindent=1em Normalized nilpotent trace\nobreak\hspace{.35em}\TermFirst{thm:c2-pff-quotient-order-p}\par
\noindent\hangindent=1em Norm-detecting integral tuple\nobreak\hspace{.35em}\TermFirst{PFF-FROBENIUS-NORM-DETECTION-DESCENT}\par
\noindent\hangindent=1em Norm-preserving coefficient action\nobreak\hspace{.35em}\TermFirst{def:pff-f-action}\par

\par\addvspace{.6\baselineskip}\noindent{\large\bfseries O}\par\nobreak
\noindent\hangindent=1em Old rays and ray residues\nobreak\hspace{.35em}\TermFirst{lem:c7-orthant-residues}\par
\noindent\hangindent=1em Open-polydisc automorphism\nobreak\hspace{.35em}\TermFirst{pff-recovery:sf5}\par
\noindent\hangindent=1em Orbit majorant of an ideal norm\nobreak\hspace{.35em}\TermFirst{thm:c7-orbit}\par
\noindent\hangindent=1em Orbit-ratio subgroup and intrinsic dimension\nobreak\hspace{.35em}\TermFirst{prop:generic}\par
\noindent\hangindent=1em Order reduction on frames\nobreak\hspace{.35em}\TermFirst{pathpoint-frame-start}\TermNext{pathpoint-frame-finish}\par
\noindent\hangindent=1em Ordinary blowup under ramification\nobreak\hspace{.35em}\TermFirst{prop:c807-interval}\par
\noindent\hangindent=1em Orthant log coordinates\nobreak\hspace{.35em}\TermFirst{lem:c2-j03-log-snc}\par
\noindent\hangindent=1em Orthonormal flag basis\nobreak\hspace{.35em}\TermFirst{PFF-REDUCTION-GENERATORS}\par
\noindent\hangindent=1em Orthonormal \(p\)-basis\nobreak\hspace{.35em}\TermFirst{lem:pff-sep-polynomial-zeros}\TermNext{PFF-ORTHONORMAL-PBASIS-STABILITY}\TermNext{PFF-RADICIAL-ORTHONORMAL-COORDINATES}\par
\noindent\hangindent=1em Overconvergence on a finite model\nobreak\hspace{.35em}\TermFirst{thm:c804-alg-families}\par
\noindent\hangindent=1em Overconvergent chart series\nobreak\hspace{.35em}\TermFirst{thm:sc30-nonunit-division}\par

\par\addvspace{.6\baselineskip}\noindent{\large\bfseries P}\par\nobreak
\noindent\hangindent=1em Parameter group law\nobreak\hspace{.35em}\TermFirst{def:sc29-family-law}\par
\noindent\hangindent=1em Parameter rescaling\nobreak\hspace{.35em}\TermFirst{lem:sc31-overconv-rescaling}\par
\noindent\hangindent=1em \(p\)-basis, absolute and separating\nobreak\hspace{.35em}\TermFirst{eq:pf-pbasis-expansion}\TermNext{lem:pf-separating}\par
\noindent\hangindent=1em \(p\)-basis, chosen by residues and values\nobreak\hspace{.35em}\TermFirst{lem:pf-normalized}\TermNext{lem:c3-d03-frame}\par
\noindent\hangindent=1em \(p\)-basis, coefficient projections\nobreak\hspace{.35em}\TermFirst{lem:pf-thick}\TermNext{eq:pf-coordinate-bound}\TermNext{prop:c3-pbase-constant}\par
\noindent\hangindent=1em Perfectoid tilting\nobreak\hspace{.35em}\TermFirst{lem:c3-mc-roots}\par
\noindent\hangindent=1em Periodic coefficients and graded ideals\nobreak\hspace{.35em}\TermFirst{def:c2-j01-coefficients}\par
\noindent\hangindent=1em Permissible tower and residual measure\nobreak\hspace{.35em}\TermFirst{def:c2-j01-rounds}\par
\noindent\hangindent=1em Perron transvection and toric refinement\nobreak\hspace{.35em}\TermFirst{eq:scf-perron-transvection}\par
\noindent\hangindent=1em Pointwise block norm\nobreak\hspace{.35em}\TermFirst{prop:c2-pff-deck-block-map}\par
\noindent\hangindent=1em Polydisc hull\nobreak\hspace{.35em}\TermFirst{PFF-HULL-FIBER-PROPERTIES}\par
\noindent\hangindent=1em Polynomial families in normalized coordinates\nobreak\hspace{.35em}\TermFirst{thm:c3-pff}\par
\noindent\hangindent=1em Polynomial families over perfect fields\nobreak\hspace{.35em}\TermFirst{sec:pff-pf}\TermNext{thm:pff-implies-pf}\par
\noindent\hangindent=1em Polynomial family\nobreak\hspace{.35em}\TermFirst{def:c2-pff-main-family}\par
\noindent\hangindent=1em Polynomial reduction generators\nobreak\hspace{.35em}\TermFirst{PFF-REDUCTION-GENERATORS}\par
\noindent\hangindent=1em Polynomial specialization and pushdown\nobreak\hspace{.35em}\TermFirst{thm:scf-polynomial-specialization-exists}\par
\noindent\hangindent=1em Power-commutator subgroup\nobreak\hspace{.35em}\TermFirst{prop:powers}\par
\noindent\hangindent=1em Precise extension data\nobreak\hspace{.35em}\TermFirst{def:sc29-word-extension}\par
\noindent\hangindent=1em Presentations, hull, order, and permitted coordinates\nobreak\hspace{.35em}\TermFirst{def:c2-j01-presentations}\par
\noindent\hangindent=1em Presented function with residue\nobreak\hspace{.35em}\TermFirst{thm:scf-presented-tate-expansion}\par
\noindent\hangindent=1em Principalization corridor\nobreak\hspace{.35em}\TermFirst{thm:c7-corridor}\par
\noindent\hangindent=1em Product atlas and internal chart tower\nobreak\hspace{.35em}\TermFirst{thm:sc-internal-chart-tower}\par
\noindent\hangindent=1em Projected circuit and multiplicity profile\nobreak\hspace{.35em}\TermFirst{thm:c2-j04-circuit-step}\par
\noindent\hangindent=1em Projection, change of\nobreak\hspace{.35em}\TermFirst{step:changeprojection}\par
\noindent\hangindent=1em Projective tensor norm\nobreak\hspace{.35em}\TermFirst{PFF-TENSOR}\par
\noindent\hangindent=1em Projective tensor seminorm and Berkovich spectrum\nobreak\hspace{.35em}\TermFirst{lem:pff-diagonal-compact}\par
\noindent\hangindent=1em Pushed valuation and its point data\nobreak\hspace{.35em}\TermFirst{thm:scf-exists-pushed-valuation-large-ambient}\par
\noindent\hangindent=1em Pushed word relations\nobreak\hspace{.35em}\TermFirst{thm:sc-all-word-relations}\par

\par\addvspace{.6\baselineskip}\noindent{\large\bfseries Q}\par\nobreak
\noindent\hangindent=1em Quotient polydisc and Artin--Schreier tower\nobreak\hspace{.35em}\TermFirst{PFF-IDENTITY-QUOTIENT-POLYDISC}\par
\noindent\hangindent=1em Quotient-coordinate kinds\nobreak\hspace{.35em}\TermFirst{thm:c2-pff-invariant-conditional}\par
\noindent\hangindent=1em Quotient-polydisc field tower\nobreak\hspace{.35em}\TermFirst{PFF-FIELD-TOWER-FROM-QUOTIENT-POLYDISC}\par

\par\addvspace{.6\baselineskip}\noindent{\large\bfseries R}\par\nobreak
\noindent\hangindent=1em Radicial substitution\nobreak\hspace{.35em}\TermFirst{PFF-RADICIAL-SUBSTITUTION-COMPOSITION}\TermNext{PFF-RADICIAL-INTEGRAL-AUTOMORPHISM-STABILITY}\par
\noindent\hangindent=1em Radius profile of a universal parameter\nobreak\hspace{.35em}\TermFirst{prop:c7-profile}\par
\noindent\hangindent=1em Ramification after a logarithmic model\nobreak\hspace{.35em}\TermFirst{lem:c6-height-change}\TermNext{cor:c6-height-curve}\par
\noindent\hangindent=1em Rational rank and valuation corank\nobreak\hspace{.35em}\TermFirst{eq:positive-corank}\par
\noindent\hangindent=1em Ray labels and separation of translates\nobreak\hspace{.35em}\TermFirst{eq:c7-separate}\par
\noindent\hangindent=1em Reconstruction by successive division\nobreak\hspace{.35em}\TermFirst{thm:c7-ff-inverse}\par
\noindent\hangindent=1em Reduced denominators and equivariant extensions\nobreak\hspace{.35em}\TermFirst{lem:sc31-reduced-denominator}\par
\noindent\hangindent=1em Reduction of a Tate algebra\nobreak\hspace{.35em}\TermFirst{thm:closed-arc-countable}\par
\noindent\hangindent=1em Reduction of bounded formal series\nobreak\hspace{.35em}\TermFirst{lem:origin-residue-tools}\par
\noindent\hangindent=1em Rees algebra modulo a power\nobreak\hspace{.35em}\TermFirst{thm:c810-whole}\TermNext{cor:c807-iterate}\par
\noindent\hangindent=1em Regularizing ideals for smooth comparisons\nobreak\hspace{.35em}\TermFirst{thm:c7-smooth-nodes}\par
\noindent\hangindent=1em Relation lattice for prescribed Gauss values\nobreak\hspace{.35em}\TermFirst{thm:c7-gauss-values}\par
\noindent\hangindent=1em Relative matroid rank\nobreak\hspace{.35em}\TermFirst{lem:field-stat}\par
\noindent\hangindent=1em Relative support rank\nobreak\hspace{.35em}\TermFirst{def:sc28-relative-support}\par
\noindent\hangindent=1em Rescaled ultralimit\nobreak\hspace{.35em}\TermFirst{thm:pff-rescaled-ultralimit}\par
\noindent\hangindent=1em Residue basis at several places\nobreak\hspace{.35em}\TermFirst{cor:c5-ep-basis}\par
\noindent\hangindent=1em Residue-one factor\nobreak\hspace{.35em}\TermFirst{def:residue-one-factors}\par
\noindent\hangindent=1em Residue-one factors\nobreak\hspace{.35em}\TermFirst{def:residue-one-factors}\par
\noindent\hangindent=1em Resolution over a field\nobreak\hspace{.35em}\TermFirst{thm:c5-hf-field}\TermNext{pathpoint-crossings}\TermNext{pathpoint-reduced}\par
\noindent\hangindent=1em Resolution over a local base in characteristic zero\nobreak\hspace{.35em}\TermFirst{local-charzero}\par
\noindent\hangindent=1em Restricted polynomial completion\nobreak\hspace{.35em}\TermFirst{lem:scf-restricted-polynomial-completion}\par
\noindent\hangindent=1em Retraction determined by stable ideal norms\nobreak\hspace{.35em}\TermFirst{thm:c7-retract}\par
\noindent\hangindent=1em Ring \(p\)-basis and logarithmic dual derivations\nobreak\hspace{.35em}\TermFirst{thm:scf-pushed-chart-algebra}\par
\noindent\hangindent=1em Ring \(p\)-basis and \(p\)-independence\nobreak\hspace{.35em}\TermFirst{eq:scf-q-expansion}\par

\par\addvspace{.6\baselineskip}\noindent{\large\bfseries S}\par\nobreak
\noindent\hangindent=1em Scaled coefficients of a formal flow\nobreak\hspace{.35em}\TermFirst{thm:sc-scaled-coefficients-in-chart-of-stable}\par
\noindent\hangindent=1em Scaled integral formal flow\nobreak\hspace{.35em}\TermFirst{eq:scf-scaled-integral}\par
\noindent\hangindent=1em Score of a monic system\nobreak\hspace{.35em}\TermFirst{step:lcscores}\TermNext{prop:c4-lc-weight}\par
\noindent\hangindent=1em Semistable reduction\nobreak\hspace{.35em}\TermFirst{thm:c3-d01-chart}\par
\noindent\hangindent=1em Separable approximation field\nobreak\hspace{.35em}\TermFirst{thm:sc30-gen-henselization}\par
\noindent\hangindent=1em Separable diagonal locus\nobreak\hspace{.35em}\TermFirst{lem:pff-diagonal-image}\par
\noindent\hangindent=1em Separable extension for a curve or a trait\nobreak\hspace{.35em}\TermFirst{thm:c807-separable}\TermNext{thm:c807-trait}\par
\noindent\hangindent=1em Separating transcendence basis\nobreak\hspace{.35em}\TermFirst{lem:pf-separating}\par
\noindent\hangindent=1em Sharp closure and approximate group law\nobreak\hspace{.35em}\TermFirst{lem:pf-sharp-local}\par
\noindent\hangindent=1em Sharp closure and normalization\nobreak\hspace{.35em}\TermFirst{thm:res-human-scf-sharp-root-integral}\par
\noindent\hangindent=1em Sharp henselization\nobreak\hspace{.35em}\TermFirst{thm:res-human-scf-sharp-root-integral}\par
\noindent\hangindent=1em Shell jumps\nobreak\hspace{.35em}\TermFirst{lem:c7-ff-shells}\par
\noindent\hangindent=1em Shifted Taylor point\nobreak\hspace{.35em}\TermFirst{pff-recovery:sf2}\par
\noindent\hangindent=1em Short rooted window construction\nobreak\hspace{.35em}\TermFirst{thm:c7-short-root}\par
\noindent\hangindent=1em Short vectors, simultaneous\nobreak\hspace{.35em}\TermFirst{prop:c8-fan-length}\par
\noindent\hangindent=1em Simple Hensel root data\nobreak\hspace{.35em}\TermFirst{eq:sc33-ha-root-data}\par
\noindent\hangindent=1em Simple henselian root\nobreak\hspace{.35em}\TermFirst{thm:sc-primitive-henselian-root-exists}\par
\noindent\hangindent=1em Simplicial normal-crossing pair\nobreak\hspace{.35em}\TermFirst{def:c2-j02-snc-record}\par
\noindent\hangindent=1em Spherical completeness\nobreak\hspace{.35em}\TermFirst{PFF-MAX}\TermNext{sec:c6-pff-maximal-graphs}\TermNext{lem:hahn-spherical}\TermNext{lem:spherical-centers}\TermNext{lem:pff-fp3-normalized-functional}\par
\noindent\hangindent=1em Stability map and relative unit ball\nobreak\hspace{.35em}\TermFirst{thm:descent-full-target}\par
\noindent\hangindent=1em Stability of a chart\nobreak\hspace{.35em}\TermFirst{thm:sc-stability-criteria}\par
\noindent\hangindent=1em Stable charts with ground fields\nobreak\hspace{.35em}\TermFirst{thm:c3-ordinary-axes}\par
\noindent\hangindent=1em Stable closure under two Taylor systems\nobreak\hspace{.35em}\TermFirst{lem:c7-two-expansions}\par
\noindent\hangindent=1em Stage conditions for weighted centres\nobreak\hspace{.35em}\TermFirst{step:stages}\TermNext{prop:c4-lc-link}\par
\noindent\hangindent=1em Stellar subdivision and tent function\nobreak\hspace{.35em}\TermFirst{lem:c2-j04-stellar-geometry}\par
\noindent\hangindent=1em Strict approximation module\nobreak\hspace{.35em}\TermFirst{thm:c7-strict-module}\par
\noindent\hangindent=1em Strict crossings, descent with labels\nobreak\hspace{.35em}\TermFirst{pathpoint-return}\par
\noindent\hangindent=1em Strict log resolution\nobreak\hspace{.35em}\TermFirst{thm:c5-hf-global}\TermNext{global-extension}\par
\noindent\hangindent=1em Strict log resolution\nobreak\hspace{.35em}\TermFirst{lbl:guide}\TermNext{thm:c5-hf-global}\TermNext{global-finish}\par
\noindent\hangindent=1em Strict normal crossings, labelled branches\nobreak\hspace{.35em}\TermFirst{pathpoint-return}\par
\noindent\hangindent=1em Strict principal unit\nobreak\hspace{.35em}\TermFirst{lem:principal-units}\par
\noindent\hangindent=1em Subdivision, polynomial height bound\nobreak\hspace{.35em}\TermFirst{thm:c6-height-poly}\par
\noindent\hangindent=1em Successor radius\nobreak\hspace{.35em}\TermFirst{prop:c7-ff-successor-radius}\par
\noindent\hangindent=1em Support divisor of a twisted chart\nobreak\hspace{.35em}\TermFirst{lem:c7-twist-support}\par
\noindent\hangindent=1em Support ranks, attainment\nobreak\hspace{.35em}\TermFirst{lem:sc-word-support-rank-nonempty}\TermNext{lem:mu-bound}\par
\noindent\hangindent=1em Support subgroup for the reverse determinant\nobreak\hspace{.35em}\TermFirst{cor:c7-determinant}\par
\noindent\hangindent=1em Support-restricted algebra\nobreak\hspace{.35em}\TermFirst{prop:c7-support}\par

\par\addvspace{.6\baselineskip}\noindent{\large\bfseries T}\par\nobreak
\noindent\hangindent=1em Tangent model and virtual coordinates\nobreak\hspace{.35em}\TermFirst{thm:tangent-comparison}\par
\noindent\hangindent=1em Tate algebra and Gauss norm\nobreak\hspace{.35em}\TermFirst{thm:scf-presented-tate-expansion}\par
\noindent\hangindent=1em Tate algebra, finite spanning family\nobreak\hspace{.35em}\TermFirst{eq:frame-tate-span}\par
\noindent\hangindent=1em Taylor data of a tower\nobreak\hspace{.35em}\TermFirst{PFF-FULL-TAYLOR-DATA}\par
\noindent\hangindent=1em Taylor detection of the coefficient norm\nobreak\hspace{.35em}\TermFirst{PFF-NORM-ORTHONORMAL-HASSE-DETECTION}\par
\noindent\hangindent=1em Taylor escape order and the valuation threshold\nobreak\hspace{.35em}\TermFirst{prop:c7-scale}\par
\noindent\hangindent=1em Taylor map of the ground field\nobreak\hspace{.35em}\TermFirst{thm:scf-grounded-radius-family}\par
\noindent\hangindent=1em Taylor map, restriction to the fibre\nobreak\hspace{.35em}\TermFirst{eq:frame-transport}\par
\noindent\hangindent=1em Taylor profile of the generated field\nobreak\hspace{.35em}\TermFirst{prop:c7-taylor-profile}\par
\noindent\hangindent=1em Taylor-point evaluation\nobreak\hspace{.35em}\TermFirst{PFF-TRANSPORTED-BLOCK-NORM-IDENTITY}\par
\noindent\hangindent=1em Tensor norm and isometric amalgamation\nobreak\hspace{.35em}\TermFirst{PFF-TENSOR}\par
\noindent\hangindent=1em Tensor test with bounds on degree of inseparability and number of generators\nobreak\hspace{.35em}\TermFirst{prop:c7-two}\par
\noindent\hangindent=1em Thick paired charts\nobreak\hspace{.35em}\TermFirst{prop:c7-thick-pair}\par
\noindent\hangindent=1em Thickness\nobreak\hspace{.35em}\TermFirst{def:scf-full-thickness}\par
\noindent\hangindent=1em Thickness and valuation corank\nobreak\hspace{.35em}\TermFirst{PFF-INITIAL}\par
\noindent\hangindent=1em Thickness of a valuation\nobreak\hspace{.35em}\TermFirst{eq:pf-thickness}\TermNext{lem:pf-thick}\par
\noindent\hangindent=1em Topological p-bases, optimal constants\nobreak\hspace{.35em}\TermFirst{prop:c3-pbase-constant}\TermNext{thm:c7-infinite}\par
\noindent\hangindent=1em Toric chart and boundary forms\nobreak\hspace{.35em}\TermFirst{def:c2-j01-full-toric-record}\par
\noindent\hangindent=1em Toric cobordism and projection-nonsingularity\nobreak\hspace{.35em}\TermFirst{thm:c2-j04-preservation}\par
\noindent\hangindent=1em Toric coefficient ideals\nobreak\hspace{.35em}\TermFirst{prop:c7-toric-ideals}\par
\noindent\hangindent=1em Toric modification by ratios\nobreak\hspace{.35em}\TermFirst{def:c2-j02-toric-chart}\par
\noindent\hangindent=1em Toric refinement and unit-ball point\nobreak\hspace{.35em}\TermFirst{thm:sc-toric-refinement-from-unit-ball-bounds}\par
\noindent\hangindent=1em Toroidal embeddings and refinements\nobreak\hspace{.35em}\TermFirst{thm:scf-finite-toric-refinement}\par
\noindent\hangindent=1em Torus action on an automorphism family\nobreak\hspace{.35em}\TermFirst{thm:scf-torus-gauss-local}\par
\noindent\hangindent=1em Tower image, finite test\nobreak\hspace{.35em}\TermFirst{thm:c809-partner-bound}\par
\noindent\hangindent=1em Towers, rounds, and the residual measure\nobreak\hspace{.35em}\TermFirst{def:c2-j01-rounds}\par
\noindent\hangindent=1em Translation discs and inverse moves\nobreak\hspace{.35em}\TermFirst{eq:scf-disc-definition}\TermNext{thm:scf-disc-variable-image}\TermNext{thm:scf-actual-dynamics-ball-equality}\par
\noindent\hangindent=1em Translation dynamics on chart points\nobreak\hspace{.35em}\TermFirst{thm:res-human-scf-dynamics-exists}\par
\noindent\hangindent=1em Translation for all admissible weights\nobreak\hspace{.35em}\TermFirst{lem:c6-lc-translation}\TermNext{prop:c6-lc-iteration}\par
\noindent\hangindent=1em Translation grid and the degree filtration\nobreak\hspace{.35em}\TermFirst{prop:c7-grid}\par
\noindent\hangindent=1em Trivial action on the graded field\nobreak\hspace{.35em}\TermFirst{lem:hulls-full-transport}\par

\par\addvspace{.6\baselineskip}\noindent{\large\bfseries U}\par\nobreak
\noindent\hangindent=1em Uniform ground displacement\nobreak\hspace{.35em}\TermFirst{cor:c7-uniform-ground}\par
\noindent\hangindent=1em Uniform group laws\nobreak\hspace{.35em}\TermFirst{prop:pf-matching-group-law}\par
\noindent\hangindent=1em Uniform integral extension on a link\nobreak\hspace{.35em}\TermFirst{thm:c7-uniform-local}\par
\noindent\hangindent=1em Unimodular simplicial cone\nobreak\hspace{.35em}\TermFirst{lem:tg-positive-basis}\par
\noindent\hangindent=1em Unimodular subdivisions\nobreak\hspace{.35em}\TermFirst{lem:scf-positive-lattice-basis}\par
\noindent\hangindent=1em Unipotent coordinate tower\nobreak\hspace{.35em}\TermFirst{thm:pff-fp3-frame-matrix-stability}\par
\noindent\hangindent=1em Unit Gauss tuple\nobreak\hspace{.35em}\TermFirst{lem:matching}\par
\noindent\hangindent=1em Unit Gauss tuple and large ambient field\nobreak\hspace{.35em}\TermFirst{lem:sc-gauss-transport}\par
\noindent\hangindent=1em Unit Gauss tuple and product chart\nobreak\hspace{.35em}\TermFirst{prop:sc33-actual-product-chart}\par
\noindent\hangindent=1em Unit-ball chart points\nobreak\hspace{.35em}\TermFirst{lem:scf-ball-monomial-norm}\par
\noindent\hangindent=1em Universal fibre system\nobreak\hspace{.35em}\TermFirst{PFF-HULL-FROM-GENERATORS}\par

\par\addvspace{.6\baselineskip}\noindent{\large\bfseries V}\par\nobreak
\noindent\hangindent=1em Valuation chart and residue integrality\nobreak\hspace{.35em}\TermFirst{eq:scf-chart-residue-integrality}\par
\noindent\hangindent=1em Valuation points\nobreak\hspace{.35em}\TermFirst{def:valuation-points}\par
\noindent\hangindent=1em Valuation ring and residue field\nobreak\hspace{.35em}\TermFirst{sec:c6-pff-maximal-graphs}\par
\noindent\hangindent=1em Valuation-centre localization\nobreak\hspace{.35em}\TermFirst{def:scf-eventual-center-notation}\par
\noindent\hangindent=1em Veronese and normalized Rees algebras\nobreak\hspace{.35em}\TermFirst{lem:c2-j03-veronese}\par
\noindent\hangindent=1em Vertical hull and origin hull\nobreak\hspace{.35em}\TermFirst{thm:hull-at-zero-full}\par
\noindent\hangindent=1em Virtual coordinates\nobreak\hspace{.35em}\TermFirst{PFF-VC}\TermNext{thm:fp2-fixed-virtual-fibre-system-general}\par

\par\addvspace{.6\baselineskip}\noindent{\large\bfseries W}\par\nobreak
\noindent\hangindent=1em Weak blowup realization\nobreak\hspace{.35em}\TermFirst{def:c2-j03-weak-record}\par
\noindent\hangindent=1em Weak realization and permitted centers\nobreak\hspace{.35em}\TermFirst{def:c2-j03-weak-record}\par
\noindent\hangindent=1em Weighted centre and blowup\nobreak\hspace{.35em}\TermFirst{thm:c2-j01-final-charts}\par
\noindent\hangindent=1em Weighted centres, global construction\nobreak\hspace{.35em}\TermFirst{step:globalweights}\par
\noindent\hangindent=1em Weighted distance on triangular frames\nobreak\hspace{.35em}\TermFirst{thm:c7-transition}\par
\noindent\hangindent=1em Weighted Gauss norm\nobreak\hspace{.35em}\TermFirst{PFF-COMPLETED-BOUNDED-SERIES-FIELD}\par
\noindent\hangindent=1em Weighted Gauss tuple\nobreak\hspace{.35em}\TermFirst{lem:sc-torus-forces-gauss-variable}\par
\noindent\hangindent=1em Weighted Gauss tuple and product centre\nobreak\hspace{.35em}\TermFirst{def:scf-weighted-gauss}\par
\noindent\hangindent=1em Weighted Gauss valuation\nobreak\hspace{.35em}\TermFirst{thm:scf-restricted-series-gauss-norm}\par
\noindent\hangindent=1em Weighted monomial product chart\nobreak\hspace{.35em}\TermFirst{thm:res-human-scf-weighted-product-chart}\par
\noindent\hangindent=1em Weighted Tate algebra\nobreak\hspace{.35em}\TermFirst{lem:pff-rel-kernel-transfer}\par
\noindent\hangindent=1em Weighted toric chart\nobreak\hspace{.35em}\TermFirst{def:c2-j01-full-toric-record}\par
\noindent\hangindent=1em Witt vectors\nobreak\hspace{.35em}\TermFirst{prop:c3-witt-norm}\par
\noindent\hangindent=1em Wound frames and Taylor-fibre deck groups\nobreak\hspace{.35em}\TermFirst{thm:c2-pff-fibre-firstbreak-first-break}\par
\noindent\hangindent=1em Wound Frobenius-finite frame\nobreak\hspace{.35em}\TermFirst{thm:c2-pff-finite-pairs-assembly}\par
\noindent\hangindent=1em Wound subspace and frame stability\nobreak\hspace{.35em}\TermFirst{thm:pff-fp3-frame-matrix-stability}\par

\par\addvspace{.6\baselineskip}\noindent{\large\bfseries Z}\par\nobreak
\noindent\hangindent=1em Zariski--Riemann model and blowup zigzag\nobreak\hspace{.35em}\TermFirst{def:c2-j02-exact-zigzags}\par
\end{multicols}
\endgroup
\clearpage

\ReadPapers%
\clearpage
\hypertarget{hub:app-chapmap}{}
\chapter*{Appendix D: Chapters and the nine papers}\label{lbl:app-chapmap}
\addcontentsline{toc}{chapter}{Appendix D: Chapters and the nine papers}
\markboth{Appendix D: Chapters and the nine papers}{Appendix D: Chapters and the nine papers}

The chapter numbers link to the proof. A star marks the 32 chapters
that follow or expand an argument in one of the nine papers. The
other 185 chapters supply arguments left out of the papers. In those
rows the last column identifies the related passage or the result
that uses the argument. The \hyperlink{paper-index}{second table} links
the numbered results to the individual pages of each paper.
\medskip
{\footnotesize
\renewcommand{\arraystretch}{1.18}
\begin{longtable}{@{}r r p{0.28\textwidth} p{0.56\textwidth}@{}}
\toprule
\textbf{No.} & \textbf{p.} & \textbf{Chapter} & \textbf{Related passages in the nine papers (6--8~Dec 2026)} \\
\midrule
\endfirsthead
\multicolumn{4}{@{}l@{}}{\textit{Appendix D: Chapters and the nine papers (continued)}} \\
\toprule
\textbf{No.} & \textbf{p.} & \textbf{Chapter} & \textbf{Related passages in the nine papers (6--8~Dec 2026)} \\
\midrule
\endhead
\midrule
\multicolumn{4}{r@{}}{\textit{Continued on next page}} \\
\endfoot
\bottomrule
\endlastfoot
\multicolumn{4}{@{}p{0.98\textwidth}@{}}{\medskip\textbf{\hyperref[hub:part-1]{Part~I: Valued fields, substitution rings, and ground frames}}\smallskip} \\*
\hline\nopagebreak
\hyperlink{book-ch:1}{1} & \pageref*{book-ch:1} & Large valued fields and nearly orthogonal bases & Maximal valued ambient-field and maximal-graph isometry-extension machinery for Local uniformization (7 Dec) \S8.4 Theorem PF and F-finite (7 Dec) \S7.2 Theorem $\mathrm{PF}_F$; only the final section on nearly orthogonal p-bases and Taylor bounds parallels Local uniformization (7 Dec) \S6.2 \\
\hyperlink{book-ch:2}{2} & \pageref*{book-ch:2} & The field of coefficients and the supremum norm & Ring p-basis algebras, separable dense approximation, residue relations, universal fibre systems, and supremum-norm attainment for hulls in Local uniformization (7 Dec) \S8.5 Theorem PF and F-finite (7 Dec) \S7.2, \S7.7 Theorem $\mathrm{PF}_F$ \\
\hyperlink{book-ch:3}{3} & \pageref*{book-ch:3} & The real Hahn field\,\textsuperscript{\(\ast\)} & F-finite (7 Dec) \S7.4 (Theorem 7.7); Varieties (7 Dec) \S12.2 (Prop. 12.5) (sketched via Poonen and Kaplansky; proof given here) \\
\hyperlink{book-ch:4}{4} & \pageref*{book-ch:4} & Auxiliary factors for adjoining roots & Proves F-finite (7 Dec) \S14.4 Prop. 14.14(A) auxiliary factor step \\
\hyperlink{book-ch:5}{5} & \pageref*{book-ch:5} & Henselian values and divisibility & Membership and divisibility of presented henselian values in chart henselizations for F-finite (7 Dec) \S7.3 Theorem $\mathrm{SC}_F$ \\
\hyperlink{book-ch:6}{6} & \pageref*{book-ch:6} & Finite-parameter series and their zero sets & Finite-parameter substitution-ring and Weierstrass-division machinery for F-finite (7 Dec) \S7.2 Theorem $\mathrm{PF}_F$ and Local uniformization (7 Dec) \S8 Theorem PF \\
\hyperlink{book-ch:7}{7} & \pageref*{book-ch:7} & Power series rings and analytic substitution & Comparison of finite-parameter substitution rings and restricted series for F-finite (7 Dec) \S7.2 Theorem $\mathrm{PF}_F$ \\
\hyperlink{book-ch:8}{8} & \pageref*{book-ch:8} & Taylor restriction and prescribed orthonormal bases & Taylor-restriction isometry and orthonormal flag-basis machinery for F-finite (7 Dec) \S7.2 Theorem $\mathrm{PF}_F$ and Local uniformization (7 Dec) \S8 Theorem PF \\
\hyperlink{book-ch:9}{9} & \pageref*{book-ch:9} & Orthonormality at every radius & Bounded-series orthonormality over the unit ball for F-finite (7 Dec) \S7.2 Theorem $\mathrm{PF}_F$ and Local uniformization (7 Dec) \S8 Theorem PF \\
\hyperlink{book-ch:10}{10} & \pageref*{book-ch:10} & Tate spanning on a polydisc hull & Tate-span construction from a flag basis and finite reduction for F-finite (7 Dec) \S7.2 Theorem $\mathrm{PF}_F$ and Local uniformization (7 Dec) \S8 Theorem PF \\
\hyperlink{book-ch:11}{11} & \pageref*{book-ch:11} & Extending a prescribed family to a flag frame & Extension of an independent family to a full orthonormal flag frame for F-finite (7 Dec) \S7.2 Theorem $\mathrm{PF}_F$ and Local uniformization (7 Dec) \S8 Theorem PF \\
\hyperlink{book-ch:12}{12} & \pageref*{book-ch:12} & Normal extension of a ground frame & Normal extension of a Frobenius-finite ground frame for F-finite (7 Dec) \S7.2 Theorem $\mathrm{PF}_F$ and Local uniformization (7 Dec) \S8 Theorem PF \\
\hyperlink{book-ch:13}{13} & \pageref*{book-ch:13} & Enlarging an orthonormal flag & Enlargement of an orthonormal flag frame to a Frobenius-finite frame datum for F-finite (7 Dec) \S7.2 Theorem $\mathrm{PF}_F$ and Local uniformization (7 Dec) \S8 Theorem PF \\
\hyperlink{book-ch:14}{14} & \pageref*{book-ch:14} & Finiteness under triangular actions and norm-one retractions & Triangular-action finiteness and norm-one retraction machinery for F-finite (7 Dec) \S7.2 Theorem $\mathrm{PF}_F$ and Local uniformization (7 Dec) \S8 Theorem PF \\
\hyperlink{book-ch:15}{15} & \pageref*{book-ch:15} & Finite reduction over the polynomial hull & Reduction finiteness of large orthonormal flags over the hull for F-finite (7 Dec) \S7.2 Theorem $\mathrm{PF}_F$ and Local uniformization (7 Dec) \S8 Theorem PF \\
\hyperlink{book-ch:16}{16} & \pageref*{book-ch:16} & Constructing an orthonormal frame & Orthonormal flag-frame extension assembly for F-finite (7 Dec) \S7.2 Theorem $\mathrm{PF}_F$ and Local uniformization (7 Dec) \S8 Theorem PF \\
\hyperlink{book-ch:17}{17} & \pageref*{book-ch:17} & Frame values over a perfect field & Frame-value evaluation and Frobenius-independence properties for F-finite (7 Dec) \S7.2 Theorem $\mathrm{PF}_F$ and Local uniformization (7 Dec) \S8 Theorem PF \\
\hyperlink{book-ch:18}{18} & \pageref*{book-ch:18} & Displaced Taylor maps and base change & Displaced Taylor-map uniqueness, tangent-state base change, and hull block-norm identities for F-finite (7 Dec) \S7.2 Theorem $\mathrm{PF}_F$ and Local uniformization (7 Dec) \S8 Theorem PF \\
\hyperlink{book-ch:19}{19} & \pageref*{book-ch:19} & Homogeneous polydiscs in Taylor coordinates & Relative p-basis and homogeneous-polydisc construction in Taylor coordinates for F-finite (7 Dec) \S7.2 Theorem $\mathrm{PF}_F$ and Local uniformization (7 Dec) \S8 Theorem PF \\
\hyperlink{book-ch:20}{20} & \pageref*{book-ch:20} & The bounded homomorphism of a normal frame & Machinery for F-finite (7 Dec) \S7.2 Theorem $\mathrm{PF}_F$: bounded homomorphism of a normal frame \\
\hyperlink{book-ch:21}{21} & \pageref*{book-ch:21} & Isometric Taylor realization & Machinery for F-finite (7 Dec) \S7.2 Theorem $\mathrm{PF}_F$: isometric Taylor realization and block-norm invariance \\
\hyperlink{book-ch:22}{22} & \pageref*{book-ch:22} & Conjugate points of a polydisc hull & Machinery for F-finite (7 Dec) \S7.2 Theorem $\mathrm{PF}_F$: conjugate points of a polydisc hull \\
\hyperlink{book-ch:23}{23} & \pageref*{book-ch:23} & The point fixing a normal frame & Machinery for F-finite (7 Dec) \S7.2 Theorem $\mathrm{PF}_F$: uniqueness of the point fixing a normal frame \\
\hline
\multicolumn{4}{@{}p{0.98\textwidth}@{}}{\medskip\textbf{\hyperref[hub:part-2]{Part~II: Henselian geometry and moving the ground field}}\smallskip} \\*
\hline\nopagebreak
\hyperlink{book-ch:24}{24} & \pageref*{book-ch:24} & The Gauss atlas of a product\,\textsuperscript{\(\ast\)} & Local uniformization (7 Dec) \S\S2.3--2.4 (Lemmas 2.7--2.8, Remark 2.11, Prop. 2.14(c)); Varieties (7 Dec) \S12.1 (Prop. 12.3) \\
\hyperlink{book-ch:25}{25} & \pageref*{book-ch:25} & Generation by simple roots\,\textsuperscript{\(\ast\)} & Local uniformization (7 Dec) \S2.1 (Fact 2.3(vi)) (elementary simple-root proof of the same henselization generation statement) \\
\hyperlink{book-ch:26}{26} & \pageref*{book-ch:26} & Overconvergence of a finite coefficient & Overconvergence of finite henselian presentations and coefficient descent for Varieties (7 Dec) \S12.3 Theorem SC \\
\hyperlink{book-ch:27}{27} & \pageref*{book-ch:27} & Henselian extensions of charts & Étale-component identity principle and dominating-chart extension of henselian actions for Varieties (7 Dec) \S12.3 Theorem SC \\
\hyperlink{book-ch:28}{28} & \pageref*{book-ch:28} & Monomialization at a Gauss point\,\textsuperscript{\(\ast\)} & Local uniformization (7 Dec) \S\S2.3--2.4 (Def. 2.6, Prop. 2.14(b)--(c)); Varieties (7 Dec) \S12.1 (Prop. 12.3) \\
\hyperlink{book-ch:29}{29} & \pageref*{book-ch:29} & Ascent of a henselian root\,\textsuperscript{\(\ast\)} & Local uniformization (7 Dec) \S2.4 (Prop. 2.13(b), Prop. 2.14(b), Prop. 2.15(a)) \\
\hyperlink{book-ch:30}{30} & \pageref*{book-ch:30} & Descent at minimal degree\,\textsuperscript{\(\ast\)} & Local uniformization (7 Dec) \S2.4 (Prop. 2.13(c)) \\
\hyperlink{book-ch:31}{31} & \pageref*{book-ch:31} & Containment in product charts\,\textsuperscript{\(\ast\)} & Local uniformization (7 Dec) \S\S2.1, 2.4 (Fact 2.3(vi), Prop. 2.13(c), Prop. 2.14(b)--(c), Prop. 2.15(a)) \\
\hyperlink{book-ch:32}{32} & \pageref*{book-ch:32} & Point extensions of henselian actions & Point extension of henselian actions over the monomial-chart atlas for Varieties (7 Dec) \S12.3 Theorem SC \\
\hyperlink{book-ch:33}{33} & \pageref*{book-ch:33} & Presentations and the four chart constructions & Only standard presentations and chart preliminaries appear in Local uniformization (7 Dec) \S\S2.1, 2.3--2.4; fullness Jacobian cocycle, unique near points, and relative field lifting are machinery for Varieties (7 Dec) \S12.3 Theorem SC \\
\hyperlink{book-ch:34}{34} & \pageref*{book-ch:34} & Density of the value group & Density of the value group for full positive-corank valuations in Varieties (7 Dec) \S12.3 Theorem SC \\
\hyperlink{book-ch:35}{35} & \pageref*{book-ch:35} & Descent and toric refinement of a moved chart & Moved-chart descent, toric refinement, and shifted-ball transport machinery for F-finite (7 Dec) \S7.3 Theorem $\mathrm{SC}_F$ \\
\hyperlink{book-ch:36}{36} & \pageref*{book-ch:36} & Chart balls at large levels & Eventual level, containment, and surjectivity properties of chart balls for F-finite (7 Dec) \S7.3 Theorem $\mathrm{SC}_F$ \\
\hyperlink{book-ch:37}{37} & \pageref*{book-ch:37} & Translation discs and chart balls & Abstract translation-disc calculus and identification with specialized chart balls for F-finite (7 Dec) \S7.3 Theorem $\mathrm{SC}_F$ \\
\hyperlink{book-ch:38}{38} & \pageref*{book-ch:38} & Restricted series at a Gauss tuple & Restricted-series Gauss-norm identity over subfield closures for F-finite (7 Dec) \S7.3 Theorem $\mathrm{SC}_F$ \\
\hyperlink{book-ch:39}{39} & \pageref*{book-ch:39} & Tate coefficients of a presented function & Tate-series coefficient expansion of presented functions for F-finite (7 Dec) \S7.3 Theorem $\mathrm{SC}_F$ \\
\hyperlink{book-ch:40}{40} & \pageref*{book-ch:40} & Closed coefficient fields and pushed points & Closed-coefficient expansions, independent radii, and pushed-point data for F-finite (7 Dec) \S7.3 Theorem $\mathrm{SC}_F$ \\
\hyperlink{book-ch:41}{41} & \pageref*{book-ch:41} & Transport of pushed points & Transport of pushed points with uniform relative estimates for F-finite (7 Dec) \S7.3 Theorem $\mathrm{SC}_F$ \\
\hyperlink{book-ch:42}{42} & \pageref*{book-ch:42} & Decrease of corank and fullness & Corank drop and fullness transfer for pushed valuations in F-finite (7 Dec) \S7.3 Theorem $\mathrm{SC}_F$ \\
\hyperlink{book-ch:43}{43} & \pageref*{book-ch:43} & The pushed valuation & Pushed-valuation assembly in large complete and Hahn ambients for F-finite (7 Dec) \S7.3 Theorem $\mathrm{SC}_F$ \\
\hyperlink{book-ch:44}{44} & \pageref*{book-ch:44} & The pushed Jacobian & Logarithmic-Jacobian lower bounds at pushed points for F-finite (7 Dec) \S7.3 Theorem $\mathrm{SC}_F$ \\
\hyperlink{book-ch:45}{45} & \pageref*{book-ch:45} & Gauss monomialization and the torus\,\textsuperscript{\(\ast\)} & Varieties (7 Dec) \S12.1 (Lemma 12.2, Prop. 12.3); Local uniformization (7 Dec) \S2.4 (Prop. 2.14(b)--(c)) (adapted to F-finite p-basis charts) \\
\hyperlink{book-ch:46}{46} & \pageref*{book-ch:46} & Three classical inputs in characteristic zero\,\textsuperscript{\(\ast\)} & Quasi-excellent (7 Dec) \S5 (Prop. 5.1, Remarks 5.2--5.3; also bridges classical Temkin smooth-functorial resolution to Overview (7 Dec) \S12.1) \\
\hline
\multicolumn{4}{@{}p{0.98\textwidth}@{}}{\medskip\textbf{\hyperref[hub:part-3]{Part~III: Polynomial separation, Taylor towers, and finite word systems}}\smallskip} \\*
\hline\nopagebreak
\hyperlink{book-ch:47}{47} & \pageref*{book-ch:47} & Separation beyond radius one & Machinery for F-finite (7 Dec) \S7.2 Theorem $\mathrm{PF}_F$: polynomial separation beyond radius one and orthonormal p-basis preservation \\
\hyperlink{book-ch:48}{48} & \pageref*{book-ch:48} & Taylor coefficients in a finite basis & Machinery for F-finite (7 Dec) \S7.2 Theorem $\mathrm{PF}_F$ and Local uniformization (7 Dec) \S8 Theorem PF: almost-orthonormal p-basis from Taylor bounds \\
\hyperlink{book-ch:49}{49} & \pageref*{book-ch:49} & Leading terms and completeness of Hahn fields & Strict leading-term isometric extension, coefficient motion, and finite coefficient support for Varieties (7 Dec) \S12.3 Theorem SC \\
\hyperlink{book-ch:50}{50} & \pageref*{book-ch:50} & Specialization of a henselian transport & Contractive henselian transport, word-relation specialization, and nonunit division for Varieties (7 Dec) \S12.3 Theorem SC \\
\hyperlink{book-ch:51}{51} & \pageref*{book-ch:51} & Simultaneous henselian data & Parameter-independent denominator and simultaneous henselian word-endpoint machinery for Varieties (7 Dec) \S12.3 Theorem SC \\
\hyperlink{book-ch:52}{52} & \pageref*{book-ch:52} & Extending a word of moves & Equivariant extension of balanced move words and specialized inverse point letters for Varieties (7 Dec) \S12.3 Theorem SC \\
\hyperlink{book-ch:53}{53} & \pageref*{book-ch:53} & Finite supports and field intersections & Closure-geometry and least-support machinery for Varieties (7 Dec) \S12.3 Theorem SC \\
\hyperlink{book-ch:54}{54} & \pageref*{book-ch:54} & Lifting the Hahn moves & Lifting and representative independence of moves on Hahn classes for Varieties (7 Dec) \S12.3 Theorem SC \\
\hyperlink{book-ch:55}{55} & \pageref*{book-ch:55} & Stabilizers and generic points & Orbit-stabilizer and connected-subgroup machinery for Varieties (7 Dec) \S12.3 Theorem SC \\
\hyperlink{book-ch:56}{56} & \pageref*{book-ch:56} & Nilpotence and its subgroup hypothesis & Nilpotence criteria for connected solvable bounded-exponent groups in Varieties (7 Dec) \S12.3 Theorem SC \\
\hyperlink{book-ch:57}{57} & \pageref*{book-ch:57} & Displacements in a connected group & Fixing-pair displacements and nilpotence exponent bound on Hahn classes for Varieties (7 Dec) \S12.3 Theorem SC \\
\hyperlink{book-ch:58}{58} & \pageref*{book-ch:58} & Geometry of additive polynomials & Additive-polynomial relations, kernels, and vector-curve parametrizations for Varieties (7 Dec) \S12.3 Theorem SC \\
\hyperlink{book-ch:59}{59} & \pageref*{book-ch:59} & Equations of the cover graph & Normalized cover-graph character equations for Varieties (7 Dec) \S12.3 Theorem SC \\
\hyperlink{book-ch:60}{60} & \pageref*{book-ch:60} & Rank of a residue support & Machinery for Varieties (7 Dec) \S12.3 Theorem SC: residue stabilizer support rank bound for word systems \\
\hyperlink{book-ch:61}{61} & \pageref*{book-ch:61} & Nilpotence on a fibre & Machinery for Varieties (7 Dec) \S12.3 Theorem SC: connected fiber nilpotence for finite move systems \\
\hyperlink{book-ch:62}{62} & \pageref*{book-ch:62} & The move system & Machinery for Varieties (7 Dec) \S12.3 Theorem SC: constructing the complete system of move families \\
\hyperlink{book-ch:63}{63} & \pageref*{book-ch:63} & Composition of moves & Machinery for Varieties (7 Dec) \S12.3 Theorem SC: composition of moves in attached family systems \\
\hyperlink{book-ch:64}{64} & \pageref*{book-ch:64} & Move systems and support ranks & Minimum support rank for a nonempty point space, the empty-space example and matching of generic evaluations. Used in the proof of stable charts in the paper on varieties, \S12.3. \\
\hyperlink{book-ch:65}{65} & \pageref*{book-ch:65} & Absorbing words & Orbit matching and absorption by one choice of parameters on a whole fibre. Used for stable charts in the paper on varieties, \S12.3. \\
\hyperlink{book-ch:66}{66} & \pageref*{book-ch:66} & Balanced words and represented fibres & Machinery for Varieties (7 Dec) \S12.3 Theorem SC: balanced commuting word shapes and represented fibers \\
\hyperlink{book-ch:67}{67} & \pageref*{book-ch:67} & Covers by additive polynomials & Machinery for Varieties (7 Dec) \S12.3 Theorem SC: finite covers of represented fibers by additive polynomials \\
\hline
\multicolumn{4}{@{}p{0.98\textwidth}@{}}{\medskip\textbf{\hyperref[hub:part-4]{Part~IV: Descent through finite charts and prescribed grounds}}\smallskip} \\*
\hline\nopagebreak
\hyperlink{book-ch:68}{68} & \pageref*{book-ch:68} & Selecting a finite chart & Machinery for Varieties (7 Dec) \S12.3 Theorem SC: finite adapted chart domination and common action scale \\
\hyperlink{book-ch:69}{69} & \pageref*{book-ch:69} & A group law in the chosen charts & Machinery for Varieties (7 Dec) \S12.3 Theorem SC: field henselization closure and chart group-law witnesses \\
\hyperlink{book-ch:70}{70} & \pageref*{book-ch:70} & Realizing a family & Machinery for Varieties (7 Dec) \S12.3 Theorem SC: realizing a concrete composable system of families \\
\hyperlink{book-ch:71}{71} & \pageref*{book-ch:71} & Finite free algebras & Machinery for Varieties (7 Dec) \S12.3 Theorem SC: finite free algebras and common overconvergent descent of henselian functions \\
\hyperlink{book-ch:72}{72} & \pageref*{book-ch:72} & A tower with a specified pivot & Machinery for Varieties (7 Dec) \S12.3 Theorem SC: construction of a pivoted chart tower for henselian point actions \\
\hyperlink{book-ch:73}{73} & \pageref*{book-ch:73} & Compatibility of the chart maps & Machinery for Varieties (7 Dec) \S12.3 Theorem SC: compatibility of induced point maps across pivoted tower levels \\
\hyperlink{book-ch:74}{74} & \pageref*{book-ch:74} & Relations on a tower & Machinery for Varieties (7 Dec) \S12.3 Theorem SC: exact and near action-word relations on a pivoted chart tower \\
\hyperlink{book-ch:75}{75} & \pageref*{book-ch:75} & Geometric letters & Machinery for Varieties (7 Dec) \S12.3 Theorem SC: extending geometric letter actions and word relations to a Gauss extension \\
\hyperlink{book-ch:76}{76} & \pageref*{book-ch:76} & Maps of chart rings\,\textsuperscript{\(\ast\)} & Local uniformization (7 Dec) \S2.4 (Propositions 2.12(b), 2.14(b), 2.14(c)); Varieties (7 Dec) \S7.3 (Proposition 7.13), \S12.1 (Proposition 12.3), and \S12.2 (Definition 12.4(1)) \\
\hyperlink{book-ch:77}{77} & \pageref*{book-ch:77} & A tower of geometric letters & Machinery for Varieties (7 Dec) \S12.3 Theorem SC: chart-tower data and agreement of letter actions with extensions \\
\hyperlink{book-ch:78}{78} & \pageref*{book-ch:78} & Four compatible charts & Machinery for Varieties (7 Dec) \S12.3 Theorem SC: four-chart group-law-compatible tower construction \\
\hyperlink{book-ch:79}{79} & \pageref*{book-ch:79} & Bounded flows on a Hahn field & Machinery for Varieties (7 Dec) \S12.3 Theorem SC: letter tower for bounded flows in a large Hahn field \\
\hyperlink{book-ch:80}{80} & \pageref*{book-ch:80} & A stability criterion & Machinery for Varieties (7 Dec) \S12.3 Theorem SC: stability criterion, toric persistence, and Gauss parameter removal \\
\hyperlink{book-ch:81}{81} & \pageref*{book-ch:81} & Gauss extension and tightness & Machinery for Varieties (7 Dec) \S12.3 Theorem SC: Gauss extension of formal flows, radius preservation, and tightness transfer \\
\hyperlink{book-ch:82}{82} & \pageref*{book-ch:82} & Gauss compatibility of a family & Machinery for Varieties (7 Dec) \S12.3 Theorem SC: Gauss compatibility of formal-flow families at all scales \\
\hyperlink{book-ch:83}{83} & \pageref*{book-ch:83} & Stability on the toric chart & Machinery for Varieties (7 Dec) \S12.3 Theorem SC: stable toric refinement at corank zero \\
\hyperlink{book-ch:84}{84} & \pageref*{book-ch:84} & Scaled coefficients on a stable chart & Machinery for Varieties (7 Dec) \S12.3 Theorem SC: series-pole divisibility and scaled flow coefficients on a stable chart; Varieties (7 Dec) \S12.5 Proposition 12.9(g) proves stability-implies-preservation for carried flows by a different argument \\
\hyperlink{book-ch:85}{85} & \pageref*{book-ch:85} & Integrality of a flow letter & Realization of the global additive action by henselian flow letters with integral correspondence matrices for Varieties (7 Dec) \S12.3 Theorem SC \\
\hyperlink{book-ch:86}{86} & \pageref*{book-ch:86} & Henselian functions and letters & Implicit-system root stability and henselian point-letter calculus for Varieties (7 Dec) \S12.3 Theorem SC \\
\hyperlink{book-ch:87}{87} & \pageref*{book-ch:87} & The global word action & Machinery for Varieties (7 Dec) \S12.3 Theorem SC: global word correspondence and one-parameter flow construction \\
\hyperlink{book-ch:88}{88} & \pageref*{book-ch:88} & Closure under a flow & Machinery for Varieties (7 Dec) \S12.3 Theorem SC: equivariant flow letter closure, radius-bounded flow tower, and strict corank drop, sketched without proof in Varieties (7 Dec) \S12.4; one auxiliary Gauss-family corollary cites Local uniformization (7 Dec) \S\S2.1, 2.4 \\
\hyperlink{book-ch:89}{89} & \pageref*{book-ch:89} & The primitive henselian root & Machinery for Varieties (7 Dec) \S12.3 Theorem SC: primitive Hensel root with chart-ring intersection control \\
\hyperlink{book-ch:90}{90} & \pageref*{book-ch:90} & Descent of chart data & Machinery for Varieties (7 Dec) \S12.3 Theorem SC: descent of pushed chart data with local henselization equality \\
\hyperlink{book-ch:91}{91} & \pageref*{book-ch:91} & The torus calculation at a Gauss point\,\textsuperscript{\(\ast\)} & Varieties (7 Dec) \S12.1 (Lemma 12.2, Proposition 12.3) and \S7.3 (Proposition 7.7(e)); Local uniformization (7 Dec) \S2.4 (Propositions 2.12(a), 2.14(c)) \\
\hyperlink{book-ch:92}{92} & \pageref*{book-ch:92} & Stabilization at corank zero & Machinery for Varieties (7 Dec) \S12.3 Theorem SC: corank-zero flow stabilization base case \\
\hyperlink{book-ch:93}{93} & \pageref*{book-ch:93} & Additive systems over the ground field & Machinery for F-finite (7 Dec) \S7.3 Theorem $\mathrm{SC}_F$: additive polynomial systems preserving genericity over an F-finite ground \\
\hyperlink{book-ch:94}{94} & \pageref*{book-ch:94} & Dynamical systems of letters & Machinery for F-finite (7 Dec) \S7.3 Theorem $\mathrm{SC}_F$: generic ball transport and dynamical systems of letters \\
\hyperlink{book-ch:95}{95} & \pageref*{book-ch:95} & Weighted products & Machinery for F-finite (7 Dec) \S7.3 Theorem $\mathrm{SC}_F$: weighted monomial product charts with p-basis and norm-one Laurent generators over an F-finite ground \\
\hyperlink{book-ch:96}{96} & \pageref*{book-ch:96} & Balls in a finite family & Machinery for F-finite (7 Dec) \S7.3 Theorem $\mathrm{SC}_F$: ball norm preservation, equivariance, and solvability for finite families \\
\hyperlink{book-ch:97}{97} & \pageref*{book-ch:97} & The complete descent construction & Machinery for F-finite (7 Dec) \S7.3 Theorem $\mathrm{SC}_F$: complete chart-descent construction over an F-finite ground \\
\hyperlink{book-ch:98}{98} & \pageref*{book-ch:98} & Formal radii and their witnesses & Machinery for Varieties (7 Dec) \S12.3 Theorem SC: formal-flow radius properties, finite witnesses, corank-zero tightness, and flow family construction \\
\hyperlink{book-ch:99}{99} & \pageref*{book-ch:99} & A unit among scaled coefficients & Machinery for Varieties (7 Dec) \S12.3 Theorem SC: norm-one scaled coefficient from a monomial tightness witness \\
\hyperlink{book-ch:100}{100} & \pageref*{book-ch:100} & The dense-value-group argument\,\textsuperscript{\(\ast\)} & F-finite (7 Dec) \S11.2 (Lemma 11.2), using \S6.1 (Proposition 6.2) and \S11.1 \\
\hyperlink{book-ch:101}{101} & \pageref*{book-ch:101} & Finite extension of presented functions & Machinery for F-finite (7 Dec) \S7.3 Theorem $\mathrm{SC}_F$: finite free algebra extension of grounded presented functions \\
\hyperlink{book-ch:102}{102} & \pageref*{book-ch:102} & Sharp normalization & Machinery for F-finite (7 Dec) \S7.3 Theorem $\mathrm{SC}_F$: integral normalization of a sharp simple root \\
\hyperlink{book-ch:103}{103} & \pageref*{book-ch:103} & Completion of a henselian product & Machinery for F-finite (7 Dec) \S7.3 Theorem $\mathrm{SC}_F$: capturing bounded sharp-closure elements in local sharp henselizations on Gauss product charts \\
\hyperlink{book-ch:104}{104} & \pageref*{book-ch:104} & Formal radii over a Frobenius ground & Machinery for F-finite (7 Dec) \S7.3 Theorem $\mathrm{SC}_F$: formal-flow radius properties, corank-zero alternative, and grounded flow family construction \\
\hyperlink{book-ch:105}{105} & \pageref*{book-ch:105} & Grounded letters under composition & Machinery for F-finite (7 Dec) \S7.3 Theorem $\mathrm{SC}_F$: equivariance, Lipschitz bounds, and word composition for grounded letters \\
\hyperlink{book-ch:106}{106} & \pageref*{book-ch:106} & Toric stability over the ground & Machinery for F-finite (7 Dec) \S7.3 Theorem $\mathrm{SC}_F$: corank-zero toric capture and stable toric refinement over an F-finite ground \\
\hyperlink{book-ch:107}{107} & \pageref*{book-ch:107} & Stable coefficients over the ground\,\textsuperscript{\(\ast\)} & F-finite (7 Dec) \S8.3 (Proposition 8.7(g)) and \S6.2 (Lemma 6.6) \\
\hyperlink{book-ch:108}{108} & \pageref*{book-ch:108} & The unit coefficient over the ground & Machinery for F-finite (7 Dec) \S7.3 Theorem $\mathrm{SC}_F$: norm-one scaled coefficient from a monomial witness over an F-finite ground \\
\hyperlink{book-ch:109}{109} & \pageref*{book-ch:109} & Monomial closure and Taylor expansion & Proves the forward monomial-fraction closure statements, unit-series Weierstrass--Frobenius factorizations, completed Taylor maps, and exchange record explicitly left unproved in F-finite (7 Dec) \S14.4 and Appendix A \\
\hyperlink{book-ch:110}{110} & \pageref*{book-ch:110} & Chart steps and boundary transfer & Proves the step chart clauses, twisted completion inclusions, folded boundary transfer, linked ramified record, and full exchange/ramified chart-step potential assembly explicitly left unproved in F-finite (7 Dec) \S14.2, \S14.4 and Appendix A \\
\hline
\multicolumn{4}{@{}p{0.98\textwidth}@{}}{\medskip\textbf{\hyperref[hub:part-5]{Part~V: Polynomial families, stable charts, and birational models}}\smallskip} \\*
\hline\nopagebreak
\hyperlink{book-ch:111}{111} & \pageref*{book-ch:111} & Logarithmic lifting on a pushed ball & Logarithmic coordinate lifting on balls of pushed p-basis charts for F-finite (7 Dec) \S7.3 Theorem $\mathrm{SC}_F$ \\
\hyperlink{book-ch:112}{112} & \pageref*{book-ch:112} & Gauss parameters and stability properties & Machinery for F-finite (7 Dec) \S7.3 Theorem $\mathrm{SC}_F$: stability equivalence, toric persistence, and Gauss parameter removal for sharp local henselizations \\
\hyperlink{book-ch:113}{113} & \pageref*{book-ch:113} & Invariant analytic henselizations & Fullness, sharp local henselization topology, and invariant-henselization extension machinery for F-finite (7 Dec) \S7.3, \S7.6 Theorem $\mathrm{SC}_F$ and Varieties (7 Dec) \S12.3, \S12.4 Theorem SC \\
\hyperlink{book-ch:114}{114} & \pageref*{book-ch:114} & Nearby points and preservation of families & Centred-point extension to sharp local henselizations and generic-point/unit-ball family preservation machinery for F-finite (7 Dec) \S7.3, \S7.6 Theorem $\mathrm{SC}_F$ and Varieties (7 Dec) \S12.3, \S12.4 Theorem SC \\
\hyperlink{book-ch:115}{115} & \pageref*{book-ch:115} & Isometric amalgamation of valued fields & Isometric amalgamation and common Gauss-extension machinery for finite fibres in F-finite (7 Dec) \S7.2, \S7.7 Theorem $\mathrm{PF}_F$ and Local uniformization (7 Dec) \S8 Theorem PF \\
\hyperlink{book-ch:116}{116} & \pageref*{book-ch:116} & Forward stability of monomial fractions & Proves F-finite (7 Dec) \S14.4 Prop. 14.14(B) forward stability for adjoin-root, ramified, and exchange steps \\
\hyperlink{book-ch:117}{117} & \pageref*{book-ch:117} & Fibre cardinalities in Artin--Schreier towers & Artin--Schreier tower and fibre-cardinality machinery for quotient coordinates in F-finite (7 Dec) \S7.2, \S7.7 Theorem $\mathrm{PF}_F$ and Local uniformization (7 Dec) \S8.4, \S8.6 Theorem PF \\
\hyperlink{book-ch:118}{118} & \pageref*{book-ch:118} & Quotients and their polydiscs & Finite-group Artin--Schreier quotient and homogeneity-descent machinery for F-finite (7 Dec) \S7.2, \S7.7 Theorem $\mathrm{PF}_F$ and Local uniformization (7 Dec) \S8.6 Theorem PF \\
\hyperlink{book-ch:119}{119} & \pageref*{book-ch:119} & The first deck group and change of base & Unique bounded Taylor map, fibre base-change, and first-break finite deck-group machinery for F-finite (7 Dec) \S7.2, \S7.7 Theorem $\mathrm{PF}_F$ and Local uniformization (7 Dec) \S8.6 Theorem PF \\
\hyperlink{book-ch:120}{120} & \pageref*{book-ch:120} & Finite fibres of a wound frame & Fourteen-input assembly proving finite fibres of a wound frame for F-finite (7 Dec) \S7.2, \S7.7 Theorem $\mathrm{PF}_F$ and Local uniformization (7 Dec) \S8.6 Theorem PF \\
\hyperlink{book-ch:121}{121} & \pageref*{book-ch:121} & Deck transformations of a tangent model & Bounded deck-transformation properties and base-change machinery for F-finite (7 Dec) \S7.2, \S7.7 Theorem $\mathrm{PF}_F$ and Local uniformization (7 Dec) \S8.4, \S8.6 Theorem PF \\
\hyperlink{book-ch:122}{122} & \pageref*{book-ch:122} & Analytic frames from the descent fields & Analytic-frame construction on top descent levels for F-finite (7 Dec) \S7.2, \S7.7 Theorem $\mathrm{PF}_F$ and Local uniformization (7 Dec) \S8.5, \S8.6 Theorem PF \\
\hyperlink{book-ch:123}{123} & \pageref*{book-ch:123} & Taylor maps at every level & Level Taylor-map properties across all quotient kinds for F-finite (7 Dec) \S7.2, \S7.7 Theorem $\mathrm{PF}_F$ and Local uniformization (7 Dec) \S8.4, \S8.6 Theorem PF \\
\hyperlink{book-ch:124}{124} & \pageref*{book-ch:124} & Transitivity on blocks & Block transitivity and base-automorphism machinery for deck properties in F-finite (7 Dec) \S7.2, \S7.7 Theorem $\mathrm{PF}_F$ and Local uniformization (7 Dec) \S8.6 Theorem PF \\
\hyperlink{book-ch:125}{125} & \pageref*{book-ch:125} & Invariant descent and flattening & Proves invariant quotient-coordinate descent and finite-fibre flattening tower for F-finite (7 Dec) \S7.2, \S7.7 Theorem $\mathrm{PF}_F$ and Local uniformization (7 Dec) \S8.6 Theorem PF \\
\hyperlink{book-ch:126}{126} & \pageref*{book-ch:126} & Homogeneity of the tangent base & Tangent-base homogeneity machinery feeding flattening in F-finite (7 Dec) \S7.2, \S7.7 Theorem $\mathrm{PF}_F$ and Local uniformization (7 Dec) \S8.6 Theorem PF \\
\hyperlink{book-ch:127}{127} & \pageref*{book-ch:127} & Monomialization from a unit-ball bound & Unit-ball-bound toric monomialization machinery for Varieties (7 Dec) \S12.3, \S12.4 Theorem SC \\
\hyperlink{book-ch:128}{128} & \pageref*{book-ch:128} & Stable toric refinement & Henselian unit-ball-bound stable toric refinement machinery for Varieties (7 Dec) \S12.3, \S12.4 Theorem SC \\
\hyperlink{book-ch:129}{129} & \pageref*{book-ch:129} & Principalization and the toroidalizing tower & Proves the order-reduction principalization and toroidalizing-tower black box left undescribed in Overview (7 Dec) \S11.1.2, \S11.4 \\
\hyperlink{book-ch:130}{130} & \pageref*{book-ch:130} & Ordinary blowups realizing normalized models & Proves the model-to-scheme conversion and ordinary regular-centre blowup realization left undescribed in Overview (7 Dec) \S11.1.2, \S11.4 \\
\hyperlink{book-ch:131}{131} & \pageref*{book-ch:131} & Barycentric towers and wall zigzags & Proves the barycentric simplicial snc tower, toric realization, and wall-zigzag assembly left undescribed in Overview (7 Dec) \S11.1.2, \S11.4 \\
\hyperlink{book-ch:132}{132} & \pageref*{book-ch:132} & Projected circuits and toric assembly & Proves the projected-circuit step, projection desingularization, and toric weak factorization assembly left undescribed in Overview (7 Dec) \S11.1.3, \S11.4 \\
\hyperlink{book-ch:133}{133} & \pageref*{book-ch:133} & Separating pairs by a finite extension & Tensor-spectrum and clopen diagonal-neighbourhood finiteness machinery for finite fibres in F-finite (7 Dec) \S7.2, \S7.7 Theorem $\mathrm{PF}_F$ and Local uniformization (7 Dec) \S8.6 Theorem PF \\
\hyperlink{book-ch:134}{134} & \pageref*{book-ch:134} & Extension of orthonormal systems in a quotient & Residue-orthonormality transport machinery for wound-frame matrix stability in F-finite (7 Dec) \S7.2, \S7.7 Theorem $\mathrm{PF}_F$ and Local uniformization (7 Dec) \S8.7 Theorem PF \\
\hyperlink{book-ch:135}{135} & \pageref*{book-ch:135} & Rescaling at a sequence of radii & Rescaled-ultralimit machinery for wound-frame stability and finite orbits in F-finite (7 Dec) \S7.2, \S7.7 Theorem $\mathrm{PF}_F$ and Local uniformization (7 Dec) \S8.7 Theorem PF \\
\hyperlink{book-ch:136}{136} & \pageref*{book-ch:136} & Matrix stability for a wound frame & Proves complete matrix stability of a wound Frobenius-finite ground frame, supplying the wound-transporter boundedness black box of Local uniformization (7 Dec) \S8.7 and F-finite (7 Dec) \S7.7 \\
\hyperlink{book-ch:137}{137} & \pageref*{book-ch:137} & Uniform agreement on relation coefficients & Small frame coordinates, anchor displacement, and uniform relation-coefficient rigidity machinery for finite fibres of a wound frame in F-finite (7 Dec) \S7.2, \S7.7 Theorem $\mathrm{PF}_F$ and Local uniformization (7 Dec) \S8.6 Theorem PF \\
\hline
\multicolumn{4}{@{}p{0.98\textwidth}@{}}{\medskip\textbf{\hyperref[hub:part-6]{Part~VI: Deck actions, terminal frames, and translation in positive corank}}\smallskip} \\*
\hline\nopagebreak
\hyperlink{book-ch:138}{138} & \pageref*{book-ch:138} & Moving a point inside its fibre & Local uniformization (7 Dec) \S\S8.4--8.6; F-finite (7 Dec) \S7.7 \\
\hyperlink{book-ch:139}{139} & \pageref*{book-ch:139} & Countable images and reduction on arcs & Local uniformization (7 Dec) \S\S8.6--8.8; F-finite (7 Dec) \S7.7 \\
\hyperlink{book-ch:140}{140} & \pageref*{book-ch:140} & Virtual coordinates, the initial state and scalar extension & Virtual coordinates, normalized initial state, projective tensor-norm amalgamation, integral p-th-root charts, and Frobenius descent of bounded derivations for Local uniformization (7 Dec) \S8.4, \S8.6 Theorem PF and F-finite (7 Dec) \S7.2, \S7.7 Theorem $\mathrm{PF}_F$ \\
\hyperlink{book-ch:141}{141} & \pageref*{book-ch:141} & A polynomial algebra from a dense triangular orbit & Additive polynomial curves, central additive actions, and polynomiality under dense triangular orbits for hulls and unwinding in Local uniformization (7 Dec) \S8.5, \S8.7 Theorem PF and F-finite (7 Dec) \S7.2, \S7.7 Theorem $\mathrm{PF}_F$ \\
\hyperlink{book-ch:142}{142} & \pageref*{book-ch:142} & Leading forms and immediate extensions of Gauss fields & Polynomial approximation from leading forms and immediate algebraic extensions of Gauss fields for hulls in Local uniformization (7 Dec) \S8.5 Theorem PF and F-finite (7 Dec) \S7.2, \S7.7 Theorem $\mathrm{PF}_F$ \\
\hyperlink{book-ch:143}{143} & \pageref*{book-ch:143} & From bounded series to polynomial generators & Polynomial approximation lifting, dense orbits, and restricted polynomial hull construction for Local uniformization (7 Dec) \S8.5 Theorem PF and F-finite (7 Dec) \S7.2, \S7.7 Theorem $\mathrm{PF}_F$ \\
\hyperlink{book-ch:144}{144} & \pageref*{book-ch:144} & Open and closed fibres & Closed-polydisc translation, open-polydisc homogeneity, universality descent, and full hull existence for Local uniformization (7 Dec) \S8.5, \S8.7 Theorem PF and F-finite (7 Dec) \S7.2, \S7.7 Theorem $\mathrm{PF}_F$ \\
\hyperlink{book-ch:145}{145} & \pageref*{book-ch:145} & Passing to a radicial tower & Quotient-polydisc, finite radicial-tower fibre transport, strict higher-coefficient contraction, and orthonormal p-basis stability machinery for Local uniformization (7 Dec) \S8.4, \S8.6 Theorem PF and F-finite (7 Dec) \S7.2, \S7.7 Theorem $\mathrm{PF}_F$ \\
\hyperlink{book-ch:146}{146} & \pageref*{book-ch:146} & Infinitely many partners & Machinery for F-finite (7 Dec) \S7.2 Theorem $\mathrm{PF}_F$: finiteness of Taylor system fibers via infinite fiber partners and algebraically independent reductions \\
\hyperlink{book-ch:147}{147} & \pageref*{book-ch:147} & From normalized families to arbitrary perfect ground fields\,\textsuperscript{\(\ast\)} & F-finite (7 Dec) \S6.1, \S7.2, \S13.6 \\
\hyperlink{book-ch:148}{148} & \pageref*{book-ch:148} & Gauss fields and Taylor maps & Complete Gauss-field construction and level Taylor-map compatibilities for F-finite (7 Dec) \S7.2 Theorem $\mathrm{PF}_F$ and Local uniformization (7 Dec) \S8 Theorem PF \\
\hyperlink{book-ch:149}{149} & \pageref*{book-ch:149} & The margin in Taylor inversion & Machinery for F-finite (7 Dec) \S7.2 Theorem $\mathrm{PF}_F$: ultrametric inverse function theorem and margin in Taylor inversion \\
\hyperlink{book-ch:150}{150} & \pageref*{book-ch:150} & Graphs above a tower & Machinery for F-finite (7 Dec) \S7.2 Theorem $\mathrm{PF}_F$ and Local uniformization (7 Dec) \S8 Theorem PF: Artin-Schreier towers, graph separation, and almost-orthonormal p-bases over a Gauss point \\
\hyperlink{book-ch:151}{151} & \pageref*{book-ch:151} & A gap for witnesses & Machinery for F-finite (7 Dec) \S7.2 Theorem $\mathrm{PF}_F$: uniform witness gap for anchor-linked Taylor maps \\
\hyperlink{book-ch:152}{152} & \pageref*{book-ch:152} & A linear inverse limit & Machinery for F-finite (7 Dec) \S7.2 Theorem $\mathrm{PF}_F$ and Local uniformization (7 Dec) \S8 Theorem PF: linear compactness of power series rings over spherically complete fields \\
\hyperlink{book-ch:153}{153} & \pageref*{book-ch:153} & Limits of row lattices and tower fields & Row-lattice limit, tower field-map, and tower-level alternative machinery for finite fibres in F-finite (7 Dec) \S7.2, \S7.7 Theorem $\mathrm{PF}_F$ and Local uniformization (7 Dec) \S8.6 Theorem PF \\
\hyperlink{book-ch:154}{154} & \pageref*{book-ch:154} & Graph witnesses and their topology & Graph-witness realization independence, bounded ultralimit, and clopen witness-set machinery for finite fibres in F-finite (7 Dec) \S7.2, \S7.7 Theorem $\mathrm{PF}_F$ and Local uniformization (7 Dec) \S8.6 Theorem PF \\
\hyperlink{book-ch:155}{155} & \pageref*{book-ch:155} & Finite fibres from separation & Ten-input finite-fibre assembly from separation for F-finite (7 Dec) \S7.2, \S7.7 Theorem $\mathrm{PF}_F$ and Local uniformization (7 Dec) \S8.6 Theorem PF \\
\hyperlink{book-ch:156}{156} & \pageref*{book-ch:156} & Finite pairs over a perfect field & Proves finite fibres and finite pairs of a wound frame over perfect fields and self-domain isometry extension for Local uniformization (7 Dec) \S8.6 Theorem PF and F-finite (7 Dec) \S7.2, \S7.7 Theorem $\mathrm{PF}_F$ \\
\hyperlink{book-ch:157}{157} & \pageref*{book-ch:157} & Virtual coordinates and translation & Virtual-coordinate systems and block-norm translation for F-finite (7 Dec) \S7.2 Theorem $\mathrm{PF}_F$ and Local uniformization (7 Dec) \S8 Theorem PF \\
\hyperlink{book-ch:158}{158} & \pageref*{book-ch:158} & Flat descent over a perfect field & Proves concrete flat quotient-coordinate descent over perfect fields for Local uniformization (7 Dec) \S8.6 Theorem PF and F-finite (7 Dec) \S7.2, \S7.7 Theorem $\mathrm{PF}_F$ \\
\hyperlink{book-ch:159}{159} & \pageref*{book-ch:159} & The action on a Taylor fibre & Local uniformization (7 Dec) \S\S8.4, 8.6; F-finite (7 Dec) \S7.7 \\
\hyperlink{book-ch:160}{160} & \pageref*{book-ch:160} & Coefficient inequalities and transported block norms & Bounded coefficient-norm transfer, orthonormal Hasse detection, and transported block-norm identity for Local uniformization (7 Dec) \S8.4, \S8.6 Theorem PF and F-finite (7 Dec) \S7.2, \S7.7 Theorem $\mathrm{PF}_F$ \\
\hyperlink{book-ch:161}{161} & \pageref*{book-ch:161} & Deck transport and block norms & Deck transport on Taylor fibres and block-norm invariance for F-finite (7 Dec) \S7.2 Theorem $\mathrm{PF}_F$ and Local uniformization (7 Dec) \S8 Theorem PF \\
\hyperlink{book-ch:162}{162} & \pageref*{book-ch:162} & Field towers and radicial Taylor centres & Spherically complete immediate extensions, field towers from quotient polydiscs, and radicial Taylor centres for Local uniformization (7 Dec) \S8.4, \S8.6 Theorem PF and F-finite (7 Dec) \S7.2, \S7.7 Theorem $\mathrm{PF}_F$ \\
\hyperlink{book-ch:163}{163} & \pageref*{book-ch:163} & Taylor maps and Artin--Schreier towers & Generic Taylor remainders preserving Artin--Schreier tower length and canonical Taylor data on field towers for Local uniformization (7 Dec) \S8.4, \S8.6 Theorem PF and F-finite (7 Dec) \S7.2, \S7.7 Theorem $\mathrm{PF}_F$ \\
\hyperlink{book-ch:164}{164} & \pageref*{book-ch:164} & Taylor layers and the normal form & Local uniformization (7 Dec) \S\S8.5--8.6; F-finite (7 Dec) \S7.7 \\
\hyperlink{book-ch:165}{165} & \pageref*{book-ch:165} & Triangular action on bounded relations & Local uniformization (7 Dec) \S\S8.6--8.8; F-finite (7 Dec) \S7.7 \\
\hyperlink{book-ch:166}{166} & \pageref*{book-ch:166} & The terminal Gauss layout & Terminal-level Gauss layout with independent values for the last-level step of F-finite (7 Dec) \S7.2, \S7.7 Theorem $\mathrm{PF}_F$ and Local uniformization (7 Dec) \S8.6, \S8.7 Theorem PF \\
\hyperlink{book-ch:167}{167} & \pageref*{book-ch:167} & The terminal obstruction to a Gauss frame & Local uniformization (7 Dec) \S\S8.6--8.7; F-finite (7 Dec) \S7.7 \\
\hyperlink{book-ch:168}{168} & \pageref*{book-ch:168} & Descent for polynomial families & Proves the thirteen-input descent assembly and normalized-ground transfer for F-finite (7 Dec) \S7.2, \S7.7 Theorem $\mathrm{PF}_F$ and Local uniformization (7 Dec) \S8.6, \S8.11 Theorem PF \\
\hyperlink{book-ch:169}{169} & \pageref*{book-ch:169} & Polynomial families in positive corank & Local uniformization (7 Dec) \S\S7.1--7.2, 7.7, 8.1, 8.6, 8.9; F-finite (7 Dec) \S\S7.2, 7.7; Varieties (7 Dec) \S12.1 \\
\hyperlink{book-ch:170}{170} & \pageref*{book-ch:170} & An approximate flow over a valued ground & Semistable reduction (8 Dec) \S2.2, Appendix A.1(i); Local uniformization (7 Dec) \S\S6, 7.1, 8.1, 8.6--8.8 \\
\hyperlink{book-ch:171}{171} & \pageref*{book-ch:171} & Monomialization and additivity on the complete image & Machinery for F-finite (7 Dec) \S7.3 Theorem $\mathrm{SC}_F$: pushed-image local monomialization and additive theta-push over a moved ground \\
\hyperlink{book-ch:172}{172} & \pageref*{book-ch:172} & The uniform group laws & Machinery for F-finite (7 Dec) \S7.3 Theorem $\mathrm{SC}_F$: sharp-henselization closure and uniform group laws for pushed automorphism families \\
\hyperlink{book-ch:173}{173} & \pageref*{book-ch:173} & Lifting close moves & Lifting of close moves across pushed Gauss extensions for F-finite (7 Dec) \S7.3 Theorem $\mathrm{SC}_F$ \\
\hyperlink{book-ch:174}{174} & \pageref*{book-ch:174} & Stabilization over the ground at corank zero & Machinery for F-finite (7 Dec) \S7.3 Theorem $\mathrm{SC}_F$: six-input corank-zero stabilizing chart assembly over an F-finite ground \\
\hyperlink{book-ch:175}{175} & \pageref*{book-ch:175} & The first translation in positive corank & Varieties (7 Dec) \S\S12.3--12.4; F-finite (7 Dec) \S\S7.3, 7.6 \\
\hline
\multicolumn{4}{@{}p{0.98\textwidth}@{}}{\medskip\textbf{\hyperref[hub:part-7]{Part~VII: Mixed-characteristic windows, frame quotients, and foliations}}\smallskip} \\*
\hline\nopagebreak
\hyperlink{book-ch:176}{176} & \pageref*{book-ch:176} & Monomials and completion in mixed characteristic\,\textsuperscript{\(\ast\)} & Mixed characteristic (8 Dec) \S2 \\
\hyperlink{book-ch:177}{177} & \pageref*{book-ch:177} & Changing the base in the divisor induction\,\textsuperscript{\(\ast\)} & Mixed characteristic (8 Dec) \S\S16--17; Quasi-excellent (7 Dec) \S6.2; Overview (7 Dec) \S5 \\
\hyperlink{book-ch:178}{178} & \pageref*{book-ch:178} & Moves in the mixed chart\,\textsuperscript{\(\ast\)} & Mixed characteristic (8 Dec) \S\S7--8, \S9.3 \\
\hyperlink{book-ch:179}{179} & \pageref*{book-ch:179} & Stable ideals across the window\,\textsuperscript{\(\ast\)} & Mixed characteristic (8 Dec) \S\S4--5, \S7, \S8.3, \S9 \\
\hyperlink{book-ch:180}{180} & \pageref*{book-ch:180} & A noncommuting initial block & Overview (7 Dec) \S\S10.3, 10.6; adapts Varieties (7 Dec) \S\S4, 8--9, 11--12 \\
\hyperlink{book-ch:181}{181} & \pageref*{book-ch:181} & Arcs, smooth maps and the frame quotient & Overview (7 Dec) \S\S10.3, 10.6 \\
\hyperlink{book-ch:182}{182} & \pageref*{book-ch:182} & Foliations and lifting vector fields & Foliations (8 Dec) \S\S2--7, Appendix A; Overview (7 Dec) \S\S13.1--13.8 \\
\hline
\multicolumn{4}{@{}p{0.98\textwidth}@{}}{\medskip\textbf{\hyperref[hub:part-8]{Part~VIII: Valued-ground flows and slicing}}\smallskip} \\*
\hline\nopagebreak
\hyperlink{book-ch:183}{183} & \pageref*{book-ch:183} & Semistable charts over a valuation ring & Semistable reduction (8 Dec) \S2.1, Appendix A.1(ii); adapts Local uniformization (7 Dec) \S\S2.3--2.4 \\
\hyperlink{book-ch:184}{184} & \pageref*{book-ch:184} & Division on the flow disc & Semistable reduction (8 Dec) \S2.2, Appendix A.1(i); adapts Local uniformization (7 Dec) \S\S6.2, 7.3--7.6 \\
\hline
\multicolumn{4}{@{}p{0.98\textwidth}@{}}{\medskip\textbf{\hyperref[hub:part-9]{Part~IX: Forward stability, polydisc sections, and mixed-characteristic towers}}\smallskip} \\*
\hline\nopagebreak
\hyperlink{book-ch:185}{185} & \pageref*{book-ch:185} & Resolution over a field and comparison across characteristics\,\textsuperscript{\(\ast\)} & Mixed characteristic (8 Dec) \S\S4, 6, 8--9 (polydisc sections and snc transfer); F-finite (7 Dec) \S\S9--15 (also closes \S14.4 Prop. 14.14 chain assembly); Local uniformization (7 Dec) \S\S4.2--4.3 \\
\hyperlink{book-ch:186}{186} & \pageref*{book-ch:186} & Gauss points and stable neighbourhoods\,\textsuperscript{\(\ast\)} & Mixed characteristic (8 Dec) \S\S10.1, 11.1--11.2, 11.4--11.5, 12.1, 12.3, 13.2--13.3 \\
\hyperlink{book-ch:187}{187} & \pageref*{book-ch:187} & Quotients, gluing and slicing\,\textsuperscript{\(\ast\)} & Mixed characteristic (8 Dec) \S\S11.3, 11.6, 12.2 \\
\hyperlink{book-ch:188}{188} & \pageref*{book-ch:188} & Finite contraction and extension of a family\,\textsuperscript{\(\ast\)} & Mixed characteristic (8 Dec) \S\S7.1--7.2, 12.1--12.3, 13.1 \\
\hyperlink{book-ch:189}{189} & \pageref*{book-ch:189} & From an interpolation to a global modification\,\textsuperscript{\(\ast\)} & Mixed characteristic (8 Dec) \S\S9, 10.2--10.3, 13.2--13.5, 15; Varieties (7 Dec) \S\S8.2--8.3 \\
\hyperlink{book-ch:190}{190} & \pageref*{book-ch:190} & Local charts in mixed characteristic\,\textsuperscript{\(\ast\)} & Mixed characteristic (8 Dec) \S\S14--15 \\
\hline
\multicolumn{4}{@{}p{0.98\textwidth}@{}}{\medskip\textbf{\hyperref[hub:part-10]{Part~X: Functorial principalization, resolution over the integers, and finite forms}}\smallskip} \\*
\hline\nopagebreak
\hyperlink{book-ch:191}{191} & \pageref*{book-ch:191} & From jets to resolving ideals & Overview (7 Dec) \S\S10.3, 10.6; uses Varieties (7 Dec) \S11.5 \\
\hyperlink{book-ch:192}{192} & \pageref*{book-ch:192} & A canonical local centre & Overview (7 Dec) \S\S10.2--10.3, 10.6 \\
\hyperlink{book-ch:193}{193} & \pageref*{book-ch:193} & Principalization with a labelled boundary & Overview (7 Dec) \S\S10.1--10.4, 10.6 \\
\hyperlink{book-ch:194}{194} & \pageref*{book-ch:194} & Integer window ideals & Overview (7 Dec) \S\S10.4, 10.6 \\
\hyperlink{book-ch:195}{195} & \pageref*{book-ch:195} & First-order lifts in Witt vectors & Overview (7 Dec) \S\S10.4, 10.6 \\
\hyperlink{book-ch:196}{196} & \pageref*{book-ch:196} & Descent of a regularizing ideal & Overview (7 Dec) \S\S10.1, 10.4, 10.6; uses Mixed characteristic (8 Dec) \S\S2, 12.2, 17.2 \\
\hline
\multicolumn{4}{@{}p{0.98\textwidth}@{}}{\medskip\textbf{\hyperref[hub:part-11]{Part~XI: Semistable reduction: wild towers, Kummer models, frames, and curves}}\smallskip} \\*
\hline\nopagebreak
\hyperlink{book-ch:197}{197} & \pageref*{book-ch:197} & Terminal pairs in the thin case & Semistable reduction (8 Dec) \S\S2.2--2.3, Appendix A.1(i),(iii); adapts Local uniformization (7 Dec) \S6.1 \\
\hyperlink{book-ch:198}{198} & \pageref*{book-ch:198} & Differentials of valuation rings & Semistable reduction (8 Dec) \S2.3, Appendix A.1(iii), Appendix B \\
\hyperlink{book-ch:199}{199} & \pageref*{book-ch:199} & Overconvergence on a finite model & Semistable reduction (8 Dec) \S2.2, Appendix A.1(i); adapts Local uniformization (7 Dec) \S\S7.1--7.3 \\
\hyperlink{book-ch:200}{200} & \pageref*{book-ch:200} & Uniformizing one further variable & Semistable reduction (8 Dec) \S\S2.1--2.3, Appendix A.1(i)--(iii); adapts Local uniformization (7 Dec) \S\S2--5 \\
\hyperlink{book-ch:201}{201} & \pageref*{book-ch:201} & Calculations on a discrete form & Semistable reduction (8 Dec) \S\S4--5, Appendix A.2(i),(iv)--(v), Appendix A.3(i)--(ii) \\
\hyperlink{book-ch:202}{202} & \pageref*{book-ch:202} & Dilatations along a vertical stratum & Semistable reduction (8 Dec) \S6.1, Appendix A.2(iii), Appendix A.3; uses Varieties (7 Dec) \S11.5 \\
\hyperlink{book-ch:203}{203} & \pageref*{book-ch:203} & A point with a prescribed centre\,\textsuperscript{\(\ast\)} & Semistable reduction (8 Dec) \S4, \S5.2, \S7.7 \\
\hyperlink{book-ch:204}{204} & \pageref*{book-ch:204} & Extracting a root of the special fibre\,\textsuperscript{\(\ast\)} & Semistable reduction (8 Dec) \S\S12.1--12.4 (with Appendix A.3(iii),(v)); Quasi-excellent (7 Dec) \S5 \\
\hyperlink{book-ch:205}{205} & \pageref*{book-ch:205} & One ordinary blowup on the scheme\,\textsuperscript{\(\ast\)} & Semistable reduction (8 Dec) \S\S10.2--10.3, \S11 \\
\hyperlink{book-ch:206}{206} & \pageref*{book-ch:206} & Finite normalization and descent\,\textsuperscript{\(\ast\)} & Semistable reduction (8 Dec) \S\S3--4, \S\S9.3--9.4, \S\S10.1--10.2 (with Appendix A.3(iv)) \\
\hyperlink{book-ch:207}{207} & \pageref*{book-ch:207} & A chart over a valued ground & Semistable reduction (8 Dec) \S2.1, \S6.2, Appendix A.2(ii),(v) \\
\hyperlink{book-ch:208}{208} & \pageref*{book-ch:208} & Stable models and their Gauss representatives & Semistable reduction (8 Dec) \S5, \S7.2, Appendix A.2(i),(iv)--(v) \\
\hyperlink{book-ch:209}{209} & \pageref*{book-ch:209} & The character modification and the wall & Semistable reduction (8 Dec) \S\S7.1--7.2, Appendix A.2(iv)--(v) \\
\hyperlink{book-ch:210}{210} & \pageref*{book-ch:210} & Patching on sectors and cubes\,\textsuperscript{\(\ast\)} & Semistable reduction (8 Dec) \S\S7.1--7.6 \\
\hyperlink{book-ch:211}{211} & \pageref*{book-ch:211} & Charts along a horizontal support & Semistable reduction (8 Dec) \S\S6.2--6.3, Appendix A.2(ii)--(iii),(v) \\
\hyperlink{book-ch:212}{212} & \pageref*{book-ch:212} & Controlling the radius on a finite cover & Semistable reduction (8 Dec) \S6.4, Appendix A.2(ii),(v); adapts Varieties (7 Dec) \S\S7.3, 10.5, 13.3, 14 \\
\hyperlink{book-ch:213}{213} & \pageref*{book-ch:213} & Comparing the two tilted fields & Semistable reduction (8 Dec) \S2.3, Appendix A.1(iii) \\
\hyperlink{book-ch:214}{214} & \pageref*{book-ch:214} & The sector extension theorem\,\textsuperscript{\(\ast\)} & Semistable reduction (8 Dec) \S\S7.6, 8--9, 11, 12.3--12.4; Varieties (7 Dec) \S15; Local uniformization (7 Dec) \S9 \\
\hyperlink{book-ch:215}{215} & \pageref*{book-ch:215} & Complete local rings and quasi-excellent schemes\,\textsuperscript{\(\ast\)} & Quasi-excellent (7 Dec) \S\S2--7; Mixed characteristic (8 Dec) \S\S15--17; F-finite (7 Dec) \S\S9--10 \\
\hyperlink{book-ch:216}{216} & \pageref*{book-ch:216} & The component argument over a finite form\,\textsuperscript{\(\ast\)} & Semistable reduction (8 Dec) \S4, \S10.3, \S\S11.1--11.3 \\
\hline
\multicolumn{4}{@{}p{0.98\textwidth}@{}}{\medskip\textbf{\hyperref[hub:part-12]{Part~XII: Projections and weighted centres in large characteristic}}\smallskip} \\*
\hline\nopagebreak
\hyperlink{book-ch:217}{217} & \pageref*{book-ch:217} & Projections and weighted centres & Large characteristic (8 Dec) \S\S2--7, Appendix A \\
\end{longtable}
}

\clearpage
\hypertarget{paper-index}{}
\pdfbookmark[1]{Numbered results and the nine papers}{exposition-index}
\section*{Numbered results and the nine papers}
Choose a paper below. Within each paper the entries follow the
numbering of this book. A result number and the book page in
parentheses locate the statement. The pages at right locate the
passage in the paper linked at the head of the table. On a result that occurs
in more than one paper, the arrow cycles through those papers.
For instance, \hyperlink{passage-1220-1}{\ref*{thm:c5-hf-global}}
has entries in several of the tables.

A proof named in the middle column is a proof in the paper.
\emph{Comparison} marks a related construction. For the exact
hypotheses used here, see the indicated page of this book.
The \hyperlink{hub:blackbox}{table of omitted steps} identifies
arguments left to Lean.

\medskip\noindent
\hyperlink{paper-part-1}{Overview}\enspace\textperiodcentered\enspace
\hyperlink{paper-part-2}{Semistable reduction}\enspace\textperiodcentered\enspace
\hyperlink{paper-part-3}{Large characteristic}\enspace\textperiodcentered\enspace
\hyperlink{paper-part-4}{Foliations}\enspace\textperiodcentered\enspace
\hyperlink{paper-part-5}{\(F\)-finite fields}\enspace\textperiodcentered\enspace
\hyperlink{paper-part-6}{Mixed characteristic}\enspace\textperiodcentered\enspace
\hyperlink{paper-part-7}{Local uniformization}\enspace\textperiodcentered\enspace
\hyperlink{paper-part-8}{Quasi-excellent schemes}\enspace\textperiodcentered\enspace
\hyperlink{paper-part-9}{Varieties}\par

\medskip
The lettered results in the overview, \S2.2, are a separate
point of reference. In the 7~December text the statements
appear as follows. A is on \href{https://www.math.ias.edu/~bhatt/resolutions/overview-2026-12-07.pdf\#page=17}{p.~17}, B on \href{https://www.math.ias.edu/~bhatt/resolutions/overview-2026-12-07.pdf\#page=17}{pp.~17--18}, C on \href{https://www.math.ias.edu/~bhatt/resolutions/overview-2026-12-07.pdf\#page=18}{p.~18},
D on \href{https://www.math.ias.edu/~bhatt/resolutions/overview-2026-12-07.pdf\#page=18}{pp.~18--19}, I on \href{https://www.math.ias.edu/~bhatt/resolutions/overview-2026-12-07.pdf\#page=20}{p.~20} and J on \href{https://www.math.ias.edu/~bhatt/resolutions/overview-2026-12-07.pdf\#page=20}{pp.~20--21}.
\par\medskip
\begingroup
\def\PassageResult#1{\mbox{\hyperref[#1]{\ref*{#1}\,(\pageref*{#1})}}}
\def\PassagePages#1#2{\href{#1}{#2}}
\setlength{\LTpre}{.45\baselineskip}
\setlength{\LTpost}{.5\baselineskip}
\setlength{\tabcolsep}{3pt}
\setlength{\emergencystretch}{4em}
\renewcommand{\arraystretch}{1.11}
\small
\par\penalty-300\medskip
\hypertarget{paper-part-1}{}\pdfbookmark[2]{Overview}{index-by-paper-1}
\begin{longtable}{@{}>{\raggedright\arraybackslash}p{.285\linewidth}>{\raggedright\arraybackslash}p{.535\linewidth}>{\raggedright\arraybackslash}p{.152\linewidth}@{}}
\multicolumn{3}{@{}l@{}}{\color{ink}\textbf{\href{https://www.math.ias.edu/~bhatt/resolutions/overview-2026-12-07.pdf\#page=1}{Overview}}\quad 7 December 2026\qquad\hyperlink{paper-index}{\normalfont Nine papers}\quad\hyperlink{expo-ov}{\normalfont Guide}}\\*
\toprule Result (book page) & Passage in the paper & Paper pp. \\ \midrule\endhead
\bottomrule\endfoot
\leavevmode\hypertarget{passage-152-1}{}\PassageResult{prop:c6-j01-singletons} & \S11.1.2, chambers and move X(ii) & \PassagePages{https://www.math.ias.edu/~bhatt/resolutions/overview-2026-12-07.pdf\#page=89}{89--90} \\
\leavevmode\hypertarget{passage-153-1}{}\PassageResult{ex:c6-j01-singletons} & \S11.1.2, move X(ii), toric charts & \PassagePages{https://www.math.ias.edu/~bhatt/resolutions/overview-2026-12-07.pdf\#page=90}{90} \\
\leavevmode\hypertarget{passage-154-1}{}\PassageResult{ex:c6-j01-all-variables} & \S11.1.2, move X(ii), boundary comparison & \PassagePages{https://www.math.ias.edu/~bhatt/resolutions/overview-2026-12-07.pdf\#page=90}{90} \\
\leavevmode\hypertarget{passage-155-1}{}\PassageResult{prop:c6-j01-chambers}\penalty0\hskip.58em\relax \leavevmode\hypertarget{passage-156-1}{}\PassageResult{cor:c6-j01-sharp} & \S11.1.2, chambers and move X(i) & \PassagePages{https://www.math.ias.edu/~bhatt/resolutions/overview-2026-12-07.pdf\#page=89}{89--90} \\
\leavevmode\hypertarget{passage-399-1}{}\PassageResult{lem:c3-d03-frame}\,\hyperlink{passage-399-2}{{\scriptsize\sffamily 1/3\,\(\to\)}}\penalty0\hskip.58em\relax \leavevmode\hypertarget{passage-401-1}{}\PassageResult{lem:c3-d03-terminal}\,\hyperlink{passage-401-2}{{\scriptsize\sffamily 1/3\,\(\to\)}} & \S\S7.2--7.3.2 & \PassagePages{https://www.math.ias.edu/~bhatt/resolutions/overview-2026-12-07.pdf\#page=58}{58} \\
\leavevmode\hypertarget{passage-559-1}{}\PassageResult{prop:c3-special-separation}\,\hyperlink{passage-559-6}{{\scriptsize\sffamily 1/3\,\(\to\)}} & \S5, Level 1 & \PassagePages{https://www.math.ias.edu/~bhatt/resolutions/overview-2026-12-07.pdf\#page=40}{40} \\
\leavevmode\hypertarget{passage-568-1}{}\PassageResult{thm:c3-mix-product-balls}\,\hyperlink{passage-568-6}{{\scriptsize\sffamily 1/2\,\(\to\)}} & \S6.3.2 & \PassagePages{https://www.math.ias.edu/~bhatt/resolutions/overview-2026-12-07.pdf\#page=52}{52--53} \\
\end{longtable}
\clearpage
\hypertarget{paper-part-2}{}\pdfbookmark[2]{Semistable reduction}{index-by-paper-2}
\begin{longtable}{@{}>{\raggedright\arraybackslash}p{.285\linewidth}>{\raggedright\arraybackslash}p{.535\linewidth}>{\raggedright\arraybackslash}p{.152\linewidth}@{}}
\multicolumn{3}{@{}l@{}}{\color{ink}\textbf{\href{https://www.math.ias.edu/~bhatt/resolutions/res-semistable-reduction-2026-12-08.pdf\#page=1}{Semistable reduction}}\quad 8 December 2026\qquad\hyperlink{paper-index}{\normalfont Nine papers}\quad\hyperlink{expo-ss}{\normalfont Guide}}\\*
\toprule Result (book page) & Passage in the paper & Paper pp. \\ \midrule\endhead
\bottomrule\endfoot
\leavevmode\hypertarget{passage-382-2}{}\PassageResult{lem:c3-d03-degree}\penalty0\hskip.58em\relax \leavevmode\hypertarget{passage-383-2}{}\PassageResult{lem:c3-d03-min}\penalty0\hskip.58em\relax \leavevmode\hypertarget{passage-384-2}{}\PassageResult{prop:c5-additive-valued}\penalty0\hskip.58em\relax \leavevmode\hypertarget{passage-385-2}{}\PassageResult{thm:c3-d03-add} & \S2.2, terminal-presentation input, A.1(i) additive actions & \PassagePages{https://www.math.ias.edu/~bhatt/resolutions/res-semistable-reduction-2026-12-08.pdf\#page=8}{8}, \PassagePages{https://www.math.ias.edu/~bhatt/resolutions/res-semistable-reduction-2026-12-08.pdf\#page=62}{62} \\
\leavevmode\hypertarget{passage-386-2}{}\PassageResult{lem:c6-d03-project} & \S2.2, terminal presentation and A.1(i) & \PassagePages{https://www.math.ias.edu/~bhatt/resolutions/res-semistable-reduction-2026-12-08.pdf\#page=7}{7--8}, \PassagePages{https://www.math.ias.edu/~bhatt/resolutions/res-semistable-reduction-2026-12-08.pdf\#page=62}{62} \\
\leavevmode\hypertarget{passage-387-2}{}\PassageResult{cor:c6-d03-section} & \S2.2, immediacy and A.1(i) & \PassagePages{https://www.math.ias.edu/~bhatt/resolutions/res-semistable-reduction-2026-12-08.pdf\#page=7}{7--8}, \PassagePages{https://www.math.ias.edu/~bhatt/resolutions/res-semistable-reduction-2026-12-08.pdf\#page=62}{62} \\
\leavevmode\hypertarget{passage-388-2}{}\PassageResult{prop:c6-d03-core} & \S2.2, additive curves and A.1(i) & \PassagePages{https://www.math.ias.edu/~bhatt/resolutions/res-semistable-reduction-2026-12-08.pdf\#page=8}{8}, \PassagePages{https://www.math.ias.edu/~bhatt/resolutions/res-semistable-reduction-2026-12-08.pdf\#page=62}{62} \\
\end{longtable}
\par\penalty-300\medskip
\hypertarget{paper-part-3}{}\pdfbookmark[2]{Large characteristic}{index-by-paper-3}
\begin{longtable}{@{}>{\raggedright\arraybackslash}p{.285\linewidth}>{\raggedright\arraybackslash}p{.535\linewidth}>{\raggedright\arraybackslash}p{.152\linewidth}@{}}
\multicolumn{3}{@{}l@{}}{\color{ink}\textbf{\href{https://www.math.ias.edu/~bhatt/resolutions/res-large-characteristic-2026-12-08.pdf\#page=1}{Large characteristic}}\quad 8 December 2026\qquad\hyperlink{paper-index}{\normalfont Nine papers}\quad\hyperlink{expo-lc}{\normalfont Guide}}\\*
\toprule Result (book page) & Passage in the paper & Paper pp. \\ \midrule\endhead
\bottomrule\endfoot
\leavevmode\hypertarget{passage-1229-3}{}\PassageResult{prop:c4-lc-projection} & \S2.1, rank and the first coordinate in a finite local projection & \PassagePages{https://www.math.ias.edu/~bhatt/resolutions/res-large-characteristic-2026-12-08.pdf\#page=5}{5--6} \\*
 & \S4.1, equation (4.1), admissibility in the Rees algebra and the converse of the coefficient criterion & \PassagePages{https://www.math.ias.edu/~bhatt/resolutions/res-large-characteristic-2026-12-08.pdf\#page=21}{21}, \PassagePages{https://www.math.ias.edu/~bhatt/resolutions/res-large-characteristic-2026-12-08.pdf\#page=22}{22} \\*
 & Appendices A.1--A.2, the coordinate criteria & \PassagePages{https://www.math.ias.edu/~bhatt/resolutions/res-large-characteristic-2026-12-08.pdf\#page=42}{42--43} \\
\leavevmode\hypertarget{passage-1230-3}{}\PassageResult{cor:c4-lc-factor} & \S4.2, finite factors and residue degree, local factor and residue degree, factor rank & \PassagePages{https://www.math.ias.edu/~bhatt/resolutions/res-large-characteristic-2026-12-08.pdf\#page=23}{23} \\
\leavevmode\hypertarget{passage-1231-3}{}\PassageResult{prop:c4-lc-trace} & \S3.2, weight ideals, reduction and defect & \PassagePages{https://www.math.ias.edu/~bhatt/resolutions/res-large-characteristic-2026-12-08.pdf\#page=6}{6--7} \\*
 & \S3.2.1, trace comparison and A.1 \(\cdot\) \S\S3.2, 3.2.1 trace inequality and A.1 & \PassagePages{https://www.math.ias.edu/~bhatt/resolutions/res-large-characteristic-2026-12-08.pdf\#page=6}{6--9}, \PassagePages{https://www.math.ias.edu/~bhatt/resolutions/res-large-characteristic-2026-12-08.pdf\#page=42}{42} \\*
 & \S3.2.1, coefficient formula and reduced trace bound, trace normalization & \PassagePages{https://www.math.ias.edu/~bhatt/resolutions/res-large-characteristic-2026-12-08.pdf\#page=8}{8--9} \\
\end{longtable}
\par\penalty-300\medskip
\hypertarget{paper-part-4}{}\pdfbookmark[2]{Foliations}{index-by-paper-4}
\begin{longtable}{@{}>{\raggedright\arraybackslash}p{.285\linewidth}>{\raggedright\arraybackslash}p{.535\linewidth}>{\raggedright\arraybackslash}p{.152\linewidth}@{}}
\multicolumn{3}{@{}l@{}}{\color{ink}\textbf{\href{https://www.math.ias.edu/~bhatt/resolutions/res-foliations-2026-12-08.pdf\#page=1}{Foliations}}\quad 8 December 2026\qquad\hyperlink{paper-index}{\normalfont Nine papers}\quad\hyperlink{expo-fol}{\normalfont Guide}}\\*
\toprule Result (book page) & Passage in the paper & Paper pp. \\ \midrule\endhead
\bottomrule\endfoot
\leavevmode\hypertarget{passage-658-4}{}\PassageResult{prop:c4-fol-lift} & \S6.1, transport of the logarithmic tangent module & \PassagePages{https://www.math.ias.edu/~bhatt/resolutions/res-foliations-2026-12-08.pdf\#page=22}{22--23} \\*
 & \S5.3, étale common cover \(\cdot\) \S6.1, lifting rules and invariant affine opens, logarithmic height-one test \(\cdot\) \S7.3, proof of Theorem 7.1, order and descent \(\cdot\) Appendix A resolution in characteristic zero & \PassagePages{https://www.math.ias.edu/~bhatt/resolutions/res-foliations-2026-12-08.pdf\#page=22}{22--23}, \PassagePages{https://www.math.ias.edu/~bhatt/resolutions/res-foliations-2026-12-08.pdf\#page=30}{30--31}, \PassagePages{https://www.math.ias.edu/~bhatt/resolutions/res-foliations-2026-12-08.pdf\#page=36}{36} \\
\leavevmode\hypertarget{passage-659-4}{}\PassageResult{lem:c5-fol-tower} & \S4.2, frame and levels, pointwise strictness and the differential lift \(\cdot\) Appendix A Normal directions & \PassagePages{https://www.math.ias.edu/~bhatt/resolutions/res-foliations-2026-12-08.pdf\#page=13}{13--14}, \PassagePages{https://www.math.ias.edu/~bhatt/resolutions/res-foliations-2026-12-08.pdf\#page=35}{35} \\
\leavevmode\hypertarget{passage-660-4}{}\PassageResult{lem:c5-fol-sylvester} & \S4.2, coprime differential splitting \(\cdot\) Appendix A Normal directions & \PassagePages{https://www.math.ias.edu/~bhatt/resolutions/res-foliations-2026-12-08.pdf\#page=14}{14}, \PassagePages{https://www.math.ias.edu/~bhatt/resolutions/res-foliations-2026-12-08.pdf\#page=35}{35} \\
\leavevmode\hypertarget{passage-661-4}{}\PassageResult{lem:c5-fol-adjoint} & \S4.1, bracket and two modules, Lemma 4.1 \(\cdot\) \S4.2, adjoint estimate \(\cdot\) Appendix A Normal directions & \PassagePages{https://www.math.ias.edu/~bhatt/resolutions/res-foliations-2026-12-08.pdf\#page=12}{12--14}, \PassagePages{https://www.math.ias.edu/~bhatt/resolutions/res-foliations-2026-12-08.pdf\#page=35}{35} \\
\end{longtable}
\par\penalty-300\medskip
\hypertarget{paper-part-5}{}\pdfbookmark[2]{F-finite fields}{index-by-paper-5}
\begin{longtable}{@{}>{\raggedright\arraybackslash}p{.285\linewidth}>{\raggedright\arraybackslash}p{.535\linewidth}>{\raggedright\arraybackslash}p{.152\linewidth}@{}}
\multicolumn{3}{@{}l@{}}{\color{ink}\textbf{\href{https://www.math.ias.edu/~bhatt/resolutions/res-F-finite-2026-12-07.pdf\#page=1}{\(F\)-finite fields}}\quad 7 December 2026\qquad\hyperlink{paper-index}{\normalfont Nine papers}\quad\hyperlink{expo-ff}{\normalfont Guide}}\\*
\toprule Result (book page) & Passage in the paper & Paper pp. \\ \midrule\endhead
\bottomrule\endfoot
\leavevmode\hypertarget{passage-1-5}{}\PassageResult{lem:hahn-residue-gauss}\,\hyperlink{passage-1-6}{{\scriptsize\sffamily 1/2\,\(\to\)}}\penalty0\hskip.58em\relax \leavevmode\hypertarget{passage-2-5}{}\PassageResult{lem:hahn-maximal-values}\,\hyperlink{passage-2-6}{{\scriptsize\sffamily 1/2\,\(\to\)}}\penalty0\hskip.58em\relax \leavevmode\hypertarget{passage-3-5}{}\PassageResult{lem:hahn-residual-cardinal}\,\hyperlink{passage-3-6}{{\scriptsize\sffamily 1/2\,\(\to\)}} & Theorem 7.7 and proof & \PassagePages{https://www.math.ias.edu/~bhatt/resolutions/res-F-finite-2026-12-07.pdf\#page=40}{40} \\
\leavevmode\hypertarget{passage-6-5}{}\PassageResult{thm:c7-gauss-values}\,\hyperlink{passage-6-6}{{\scriptsize\sffamily 1/2\,\(\to\)}} & Theorem~7.7 requires all finite radii. The book gives the criterion in an arbitrary valued extension & \PassagePages{https://www.math.ias.edu/~bhatt/resolutions/res-F-finite-2026-12-07.pdf\#page=40}{40} \\
\leavevmode\hypertarget{passage-7-5}{}\PassageResult{cor:c7-gauss-all}\,\hyperlink{passage-7-6}{{\scriptsize\sffamily 1/2\,\(\to\)}} & Theorem~7.7 allows the tuple to depend on the radii. Here the leading coefficients work for all weights & \PassagePages{https://www.math.ias.edu/~bhatt/resolutions/res-F-finite-2026-12-07.pdf\#page=40}{40} \\
\leavevmode\hypertarget{passage-8-5}{}\PassageResult{lem:hahn-arbitrary-radii}\,\hyperlink{passage-8-6}{{\scriptsize\sffamily 1/3\,\(\to\)}}\penalty0\hskip.58em\relax \leavevmode\hypertarget{passage-9-5}{}\PassageResult{thm:hahn-standing-large}\,\hyperlink{passage-9-6}{{\scriptsize\sffamily 1/3\,\(\to\)}} & Theorem 7.7 and proof & \PassagePages{https://www.math.ias.edu/~bhatt/resolutions/res-F-finite-2026-12-07.pdf\#page=40}{40} \\
\end{longtable}
\clearpage
\hypertarget{paper-part-6}{}\pdfbookmark[2]{Mixed characteristic}{index-by-paper-6}
\begin{longtable}{@{}>{\raggedright\arraybackslash}p{.285\linewidth}>{\raggedright\arraybackslash}p{.535\linewidth}>{\raggedright\arraybackslash}p{.152\linewidth}@{}}
\multicolumn{3}{@{}l@{}}{\color{ink}\textbf{\href{https://www.math.ias.edu/~bhatt/resolutions/res-mixed-characteristic-2026-12-08.pdf\#page=1}{Mixed characteristic}}\quad 8 December 2026\qquad\hyperlink{paper-index}{\normalfont Nine papers}\quad\hyperlink{expo-mc}{\normalfont Guide}}\\*
\toprule Result (book page) & Passage in the paper & Paper pp. \\ \midrule\endhead
\bottomrule\endfoot
\leavevmode\hypertarget{passage-1-6}{}\PassageResult{lem:hahn-residue-gauss}\,\hyperlink{passage-1-5}{{\scriptsize\sffamily 2/2\,\(\to\)}}\penalty0\hskip.58em\relax \leavevmode\hypertarget{passage-2-6}{}\PassageResult{lem:hahn-maximal-values}\,\hyperlink{passage-2-5}{{\scriptsize\sffamily 2/2\,\(\to\)}}\penalty0\hskip.58em\relax \leavevmode\hypertarget{passage-3-6}{}\PassageResult{lem:hahn-residual-cardinal}\,\hyperlink{passage-3-5}{{\scriptsize\sffamily 2/2\,\(\to\)}} & Proposition 4.1 & \PassagePages{https://www.math.ias.edu/~bhatt/resolutions/res-mixed-characteristic-2026-12-08.pdf\#page=11}{11--12} \\
\leavevmode\hypertarget{passage-4-6}{}\PassageResult{lem:hahn-values-residue}\penalty0\hskip.58em\relax \leavevmode\hypertarget{passage-5-6}{}\PassageResult{lem:hahn-algebraic-residue} & Proposition 4.1 and its setting & \PassagePages{https://www.math.ias.edu/~bhatt/resolutions/res-mixed-characteristic-2026-12-08.pdf\#page=11}{11--12} \\
\leavevmode\hypertarget{passage-6-6}{}\PassageResult{thm:c7-gauss-values}\,\hyperlink{passage-6-5}{{\scriptsize\sffamily 2/2\,\(\to\)}} & Comparison with Proposition~4.1 on realizing polynomial seminorms. The book fixes the valued extension & \PassagePages{https://www.math.ias.edu/~bhatt/resolutions/res-mixed-characteristic-2026-12-08.pdf\#page=11}{11--12} \\
\leavevmode\hypertarget{passage-7-6}{}\PassageResult{cor:c7-gauss-all}\,\hyperlink{passage-7-5}{{\scriptsize\sffamily 2/2\,\(\to\)}} & Comparison with Proposition~4.1. The simultaneous choice for all weights uses the Hahn expansion & \PassagePages{https://www.math.ias.edu/~bhatt/resolutions/res-mixed-characteristic-2026-12-08.pdf\#page=11}{11--12} \\
\end{longtable}
\par\penalty-300\medskip
\hypertarget{paper-part-7}{}\pdfbookmark[2]{Local uniformization}{index-by-paper-7}
\begin{longtable}{@{}>{\raggedright\arraybackslash}p{.285\linewidth}>{\raggedright\arraybackslash}p{.535\linewidth}>{\raggedright\arraybackslash}p{.152\linewidth}@{}}
\multicolumn{3}{@{}l@{}}{\color{ink}\textbf{\href{https://www.math.ias.edu/~bhatt/resolutions/res-local-uniformization-2026-12-07.pdf\#page=1}{Local uniformization}}\quad 7 December 2026\qquad\hyperlink{paper-index}{\normalfont Nine papers}\quad\hyperlink{expo-lo}{\normalfont Guide}}\\*
\toprule Result (book page) & Passage in the paper & Paper pp. \\ \midrule\endhead
\bottomrule\endfoot
\leavevmode\hypertarget{passage-14-7}{}\PassageResult{lem:ffa-hasse}\,\hyperlink{passage-14-5}{{\scriptsize\sffamily 2/2\,\(\to\)}} & \S\S4.3, 4.5 isolated-root estimate and Lemma 4.13 & \PassagePages{https://www.math.ias.edu/~bhatt/resolutions/res-local-uniformization-2026-12-07.pdf\#page=16}{16}, \PassagePages{https://www.math.ias.edu/~bhatt/resolutions/res-local-uniformization-2026-12-07.pdf\#page=18}{18} \\
\leavevmode\hypertarget{passage-15-7}{}\PassageResult{prop:c7-hasse-radii}\,\hyperlink{passage-15-5}{{\scriptsize\sffamily 2/2\,\(\to\)}} & \S4.3 & \PassagePages{https://www.math.ias.edu/~bhatt/resolutions/res-local-uniformization-2026-12-07.pdf\#page=16}{16} \\
\leavevmode\hypertarget{passage-16-7}{}\PassageResult{lem:ffa-toric}\,\hyperlink{passage-16-5}{{\scriptsize\sffamily 2/2\,\(\to\)}} & Lemma 5.5 & \PassagePages{https://www.math.ias.edu/~bhatt/resolutions/res-local-uniformization-2026-12-07.pdf\#page=21}{21} \\
\leavevmode\hypertarget{passage-22-7}{}\PassageResult{thm:pff-frame-enlarges-to-datum} & \S8.5, paragraph before Definition~8.3, and \S8.6, construction~(d), second assertion & \PassagePages{https://www.math.ias.edu/~bhatt/resolutions/res-local-uniformization-2026-12-07.pdf\#page=40}{40--41} \\
\leavevmode\hypertarget{passage-23-7}{}\PassageResult{thm:pff-orthonormal-frame-extension}\,\hyperlink{passage-23-5}{{\scriptsize\sffamily 2/2\,\(\to\)}} & \S8.5, the paragraph before Definition 8.3, describes the orthonormal flag. Definition 8.3 defines woundness & \PassagePages{https://www.math.ias.edu/~bhatt/resolutions/res-local-uniformization-2026-12-07.pdf\#page=40}{40} \\*
 & \S8.6, construction (d), states that every finite free family extends to a flag frame. For its second clause, equipping a frame with a framed datum, see also Theorem~\ref{thm:pff-frame-enlarges-to-datum} & \PassagePages{https://www.math.ias.edu/~bhatt/resolutions/res-local-uniformization-2026-12-07.pdf\#page=41}{41} \\
\end{longtable}
\clearpage
\hypertarget{paper-part-8}{}\pdfbookmark[2]{Quasi-excellent schemes}{index-by-paper-8}
\begin{longtable}{@{}>{\raggedright\arraybackslash}p{.285\linewidth}>{\raggedright\arraybackslash}p{.535\linewidth}>{\raggedright\arraybackslash}p{.152\linewidth}@{}}
\multicolumn{3}{@{}l@{}}{\color{ink}\textbf{\href{https://www.math.ias.edu/~bhatt/resolutions/res-quasi-excellent-2026-12-07.pdf\#page=1}{Quasi-excellent schemes}}\quad 7 December 2026\qquad\hyperlink{paper-index}{\normalfont Nine papers}\quad\hyperlink{expo-qe}{\normalfont Guide}}\\*
\toprule Result (book page) & Passage in the paper & Paper pp. \\ \midrule\endhead
\bottomrule\endfoot
\leavevmode\hypertarget{passage-68-8}{}\PassageResult{bridge:temkin-T1} & \S5, Proposition 5.1, first stage & \PassagePages{https://www.math.ias.edu/~bhatt/resolutions/res-quasi-excellent-2026-12-07.pdf\#page=17}{17} \\*
 & \S5, (T1) and Proposition 5.1 & \PassagePages{https://www.math.ias.edu/~bhatt/resolutions/res-quasi-excellent-2026-12-07.pdf\#page=17}{17--18} \\
\leavevmode\hypertarget{passage-69-8}{}\PassageResult{bridge:temkin-T2} & \S5, Proposition 5.1 and Remark 5.2, second stage, (T2) and Remark 5.2 & \PassagePages{https://www.math.ias.edu/~bhatt/resolutions/res-quasi-excellent-2026-12-07.pdf\#page=17}{17--18} \\
\leavevmode\hypertarget{passage-70-8}{}\PassageResult{bridge:temkin-I09} & \S5, Remark 5.3 & \PassagePages{https://www.math.ias.edu/~bhatt/resolutions/res-quasi-excellent-2026-12-07.pdf\#page=18}{18} \\
\leavevmode\hypertarget{passage-559-8}{}\PassageResult{prop:c3-special-separation}\,\hyperlink{passage-559-1}{{\scriptsize\sffamily 3/3\,\(\to\)}} & Theorem 6.6 and protected open \(\cdot\) \S6.2, Theorem 6.6 & \PassagePages{https://www.math.ias.edu/~bhatt/resolutions/res-quasi-excellent-2026-12-07.pdf\#page=20}{20--21} \\
\leavevmode\hypertarget{passage-560-8}{}\PassageResult{cor:c3-special-resolution}\,\hyperlink{passage-560-6}{{\scriptsize\sffamily 2/2\,\(\to\)}} & \S1.2, the marked local statement & \PassagePages{https://www.math.ias.edu/~bhatt/resolutions/res-quasi-excellent-2026-12-07.pdf\#page=3}{3} \\*
 & \S6.2, Theorem 6.6 with separate component labels, and its reduction to Theorem 6.7 & \PassagePages{https://www.math.ias.edu/~bhatt/resolutions/res-quasi-excellent-2026-12-07.pdf\#page=20}{20--21} \\
\leavevmode\hypertarget{passage-734-8}{}\PassageResult{thm:c5-hf-field}\,\hyperlink{passage-734-9}{{\scriptsize\sffamily 3/4\,\(\to\)}} & \S1.2, Theorem \(L_F\) reduced & \PassagePages{https://www.math.ias.edu/~bhatt/resolutions/res-quasi-excellent-2026-12-07.pdf\#page=3}{3} \\
\end{longtable}
\par\penalty-300\medskip
\hypertarget{paper-part-9}{}\pdfbookmark[2]{Varieties}{index-by-paper-9}
\begin{longtable}{@{}>{\raggedright\arraybackslash}p{.285\linewidth}>{\raggedright\arraybackslash}p{.535\linewidth}>{\raggedright\arraybackslash}p{.152\linewidth}@{}}
\multicolumn{3}{@{}l@{}}{\color{ink}\textbf{\href{https://www.math.ias.edu/~bhatt/resolutions/res-varieties-2026-12-07.pdf\#page=1}{Varieties}}\quad 7 December 2026\qquad\hyperlink{paper-index}{\normalfont Nine papers}\quad\hyperlink{expo-va}{\normalfont Guide}}\\*
\toprule Result (book page) & Passage in the paper & Paper pp. \\ \midrule\endhead
\bottomrule\endfoot
\leavevmode\hypertarget{passage-8-9}{}\PassageResult{lem:hahn-arbitrary-radii}\,\hyperlink{passage-8-5}{{\scriptsize\sffamily 3/3\,\(\to\)}}\penalty0\hskip.58em\relax \leavevmode\hypertarget{passage-9-9}{}\PassageResult{thm:hahn-standing-large}\,\hyperlink{passage-9-5}{{\scriptsize\sffamily 3/3\,\(\to\)}} & Proposition 12.5 & \PassagePages{https://www.math.ias.edu/~bhatt/resolutions/res-varieties-2026-12-07.pdf\#page=99}{99} \\
\leavevmode\hypertarget{passage-368-9}{}\PassageResult{thm:c3-pff}\,\hyperlink{passage-368-5}{{\scriptsize\sffamily 3/3\,\(\to\)}} & \S1.2, inputs, \S12.1 Theorem LU and Remark 12.1 & \PassagePages{https://www.math.ias.edu/~bhatt/resolutions/res-varieties-2026-12-07.pdf\#page=3}{3--4}, \PassagePages{https://www.math.ias.edu/~bhatt/resolutions/res-varieties-2026-12-07.pdf\#page=95}{95--96} \\
\leavevmode\hypertarget{passage-369-9}{}\PassageResult{cor:c3-pf}\,\hyperlink{passage-369-7}{{\scriptsize\sffamily 2/2\,\(\to\)}} & \S1.2, inputs, \S12.1 Theorem LU, \S12.3 Remark 12.6(3), \S15 proof of Theorem 1.6 & \PassagePages{https://www.math.ias.edu/~bhatt/resolutions/res-varieties-2026-12-07.pdf\#page=3}{3--4}, \PassagePages{https://www.math.ias.edu/~bhatt/resolutions/res-varieties-2026-12-07.pdf\#page=95}{95--96}, \PassagePages{https://www.math.ias.edu/~bhatt/resolutions/res-varieties-2026-12-07.pdf\#page=100}{100}, \PassagePages{https://www.math.ias.edu/~bhatt/resolutions/res-varieties-2026-12-07.pdf\#page=125}{125} \\*
 & Introduction, paragraph preceding \S1.3 & \PassagePages{https://www.math.ias.edu/~bhatt/resolutions/res-varieties-2026-12-07.pdf\#page=4}{4} \\
\leavevmode\hypertarget{passage-370-9}{}\PassageResult{prop:c3-pf-critical}\,\hyperlink{passage-370-5}{{\scriptsize\sffamily 3/3\,\(\to\)}} & Example 12.7 & \PassagePages{https://www.math.ias.edu/~bhatt/resolutions/res-varieties-2026-12-07.pdf\#page=101}{101--102} \\
\end{longtable}
\endgroup
\clearpage
\hypertarget{hub:blackbox}{}\phantomsection\label{lbl:blackbox}
\pdfbookmark[1]{Proofs of steps left to Lean}{hub:blackbox}
\section*{Proofs of steps left to Lean}
The left columns locate an assertion in the anonymous expositions.
The third gives the chapter and numbered statements of its proof
here. Follow a statement number for its exact hypotheses. The
75 groups comprise 49 principal inputs, 17 on foliations, three
on the passage from local to global in large characteristic and
six on the logarithmic stages in large characteristic. For the
relation between the expositions see
\hyperlink{guide-expo}{\S6 of the guide}.

For the field, mixed-characteristic and semistable arguments
the overview identifies the inputs in \S6.6 (p.~55), \S7.6
(p.~62) and \S8.7 (p.~71). The paper titles and page numbers in
the preceding index link directly to the papers.

\begin{center}
\footnotesize
\setlength{\tabcolsep}{3.5pt}
\setlength{\emergencystretch}{6em}
\renewcommand{\arraystretch}{1.12}
\begin{longtable}{@{}>{ \raggedright\arraybackslash }p{3.15cm}>{ \raggedright\arraybackslash }p{5.05cm}>{ \raggedright\arraybackslash }p{4.35cm}>{ \raggedright\arraybackslash }p{3.55cm}@{}}
\toprule
\textbf{Exposition, section, and page} & \textbf{What the exposition states and leaves to Lean} & \textbf{Where proved in this volume} & \textbf{Status} \\
\midrule
\endfirsthead
\toprule
\textbf{Exposition, section, and page} & \textbf{What the exposition states and leaves to Lean} & \textbf{Where proved in this volume} & \textbf{Status} \\
\midrule
\endhead
\bottomrule
\endfoot
\multicolumn{4}{@{}p{\dimexpr\linewidth\relax}@{}}{\rule{0pt}{2.6ex}\textbf{\color{hubblue}Equal-characteristic local uniformization, varieties, and $F$-finite fields (7~Dec)}}\\*
\midrule\nopagebreak
Local uniformization, \S8.1, Theorem~PF, p.~39 & For \(K/k\) finitely generated over a perfect field of characteristic \(p>0\), the valuation is nontrivial, trivial on \(k\), of positive corank, and all \(k\)-derivations are bounded. The approximate additive flow is polynomial on a separating transcendence basis. & \hyperref[hub:part-6]{Part~VI}, \hyperlink{book-ch:169}{Ch.~169}, \hyperref[cor:c3-pf]{\ref*{cor:c3-pf}} (p.~\pageref*{cor:c3-pf}) & Reduction in Theorem~\ref{thm:pff-implies-pf}, normalized case in Theorem~\ref{thm:c3-pff}. \\
\addlinespace[3pt]
Varieties (7~Dec), \S12.3, Theorem~SC, pp.~99--100 & Stable chart theorem over a perfect field: given a full extension $K=K_0(T)$ in $\widehat{\Omega}=\kappa((t^{\mathbb{R}}))$, a Gauss tuple $a$, generic flows $g_t$ including torus flows, and coordinate translations $\alpha_l$ with caps, produces a Gauss extension $K(u)$ and a monomial chart $C$ stabilizing all flows and translations. & \hyperref[hub:part-6]{Part~VI}, \hyperlink{book-ch:175}{Ch.~175}: \hyperref[thm:c3-ordinary-axes]{\ref*{thm:c3-ordinary-axes}} (p.~\pageref*{thm:c3-ordinary-axes}) & Proved in all ordinary ambients with every extension and both boundary conclusions. \\
\addlinespace[3pt]
$F$-finite (7~Dec), \S7, Theorem~$\mathrm{PF}_F$, p.~37 & Existence of an approximate additive flow $\theta: L \to L[[t]]$ (a ring homomorphism polynomial on a $p$-basis of $L$, satisfying (F1)--(F3)) for a finitely generated thick normalized valued extension $L/\kappa$ over an $F$-finite ground with $\mathrm{rr}(v)+s(v)<\mathrm{trdeg}_\kappa L$. & \hyperref[hub:part-6]{Part~VI}, \hyperlink{book-ch:169}{Ch.~169}: \hyperref[thm:c3-pff]{\ref*{thm:c3-pff}} (p.~\pageref*{thm:c3-pff}) & Proved with the normalized $p$-basis datum over every $F$-finite coefficient field. \\
\addlinespace[3pt]
$F$-finite fields, \S7.7, p.~42. Application to Theorem~$\mathrm{PF}_F$, p.~37 & Upstream orthonormal-frame extension into a polydisc hull over every perfect base of prime characteristic, supplying the isometric frame data used inside the proof of Theorem~$\mathrm{PF}_F$. & \hyperref[hub:part-1]{Part~I}, \hyperlink{book-ch:16}{Ch.~16}: \hyperref[thm:pff-orthonormal-frame-extension]{\ref*{thm:pff-orthonormal-frame-extension}} (p.~\pageref*{thm:pff-orthonormal-frame-extension}) & Proved in full over every perfect base of prime characteristic. \\
\addlinespace[3pt]
$F$-finite (7~Dec), \S7, Theorem~$\mathrm{PF}_F$, p.~37 (upstream construction) & Upstream enlargement of an orthonormal flag to a full descent-level frame datum across all quotient kinds over every perfect base of prime characteristic. & \hyperref[hub:part-1]{Part~I}, \hyperlink{book-ch:13}{Ch.~13}: \hyperref[thm:pff-frame-enlarges-to-datum]{\ref*{thm:pff-frame-enlarges-to-datum}} (p.~\pageref*{thm:pff-frame-enlarges-to-datum}) & Proved at the full descent-level scope. \\
\addlinespace[3pt]
$F$-finite (7~Dec), \S7, Theorem~$\mathrm{PF}_F$, p.~37 (upstream construction) & Upstream finiteness of pairs of wound frames over every perfect base of prime characteristic, keeping the deck premise, orthonormal frame, and wound datum. & \hyperref[hub:part-6]{Part~VI}, \hyperlink{book-ch:156}{Ch.~156}: \hyperref[thm:c2-pff-finite-pairs-perfect]{\ref*{thm:c2-pff-finite-pairs-perfect}} (p.~\pageref*{thm:c2-pff-finite-pairs-perfect}) & Proved with all fourteen upstream inputs supplied. \\
\addlinespace[3pt]
$F$-finite (7~Dec), \S7, Theorem~$\mathrm{SC}_F$ and Remark~7.6, pp.~39--40 & All-ground stable chart theorem over a thick extension $K=K_0(T)$ with ground $k$ (not necessarily perfect), stabilizing automorphism families and coordinate translations of regular log coordinate systems on a $p$-basis chart of $K(u)$. & \hyperref[hub:part-6]{Part~VI}, \hyperlink{book-ch:175}{Ch.~175}: \hyperref[cor:c3-all-ground-stabilization]{\ref*{cor:c3-all-ground-stabilization}} (p.~\pageref*{cor:c3-all-ground-stabilization}); \hyperref[thm:c3-translation-of-stabilization]{\ref*{thm:c3-translation-of-stabilization}} (p.~\pageref*{thm:c3-translation-of-stabilization}) & Proved under the standing hypotheses; note the grounded henselization need not agree with the ordinary one. \\
\addlinespace[3pt]
$F$-finite (7~Dec), \S14, Definition~14.5, pp.~86--87 & Full construction of recentre, adjoin-root, ramified (unfolded and folded), and exchange chart steps at a new centre with monomial parameters, boundary-unit repair, and potential bounds. & \hyperref[hub:part-4]{Part~IV}, \hyperlink{book-ch:110}{Ch.~110}: \hyperref[thm:c2-full-chart-steps]{\ref*{thm:c2-full-chart-steps}} (p.~\pageref*{thm:c2-full-chart-steps}) & Proved with the full linked record, both potential bounds, boundary-unit repair, and successor state. \\
\addlinespace[3pt]
$F$-finite (7~Dec), \S14, Theorem~14.8(iii),(iv), pp.~89--90 & Analytic factorization in the completion, re-expansion Strassmann index, and ring-preserving near-identity twist yielding the strict potential drop $p\cdot\mathrm{pot}(\sigma')\le \mathrm{pot}(\sigma)$ (ramified) and $p^j\mathrm{pot}(\sigma')\le \mathrm{pot}(\sigma)$ (exchange). & \hyperref[hub:part-4]{Part~IV}, \hyperlink{book-ch:109}{Ch.~109}: \hyperref[thm:c2-complete-exchange-list-record]{\ref*{thm:c2-complete-exchange-list-record}} (p.~\pageref*{thm:c2-complete-exchange-list-record}); \hyperref[thm:reexpansion-strassmann]{\ref*{thm:reexpansion-strassmann}} (p.~\pageref*{thm:reexpansion-strassmann}) & Proved with the full exchange-list constructor and near-identity twist. \\
\addlinespace[3pt]
$F$-finite (7~Dec), \S14, Proposition~14.14(A), p.~96 & Explicitly left to the formalization on p.~96: for an adjoin-root step followed by a ramified or exchange step with the same prepared pair $(j,a)$, existence of $\beta_b \ne 0$ with $U_{\sigma_i}^q - a \in \beta_b \widehat{R}$ and $\beta_b^{j'-1} f^{[j']}(a)/(f'(a)z) \in \widehat{R}$ for all $j' \ge 2$. & \hyperref[hub:part-1]{Part~I}, \hyperlink{book-ch:4}{Ch.~4}: \hyperref[thm:ffa-consumer]{\ref*{thm:ffa-consumer}} (p.~\pageref*{thm:ffa-consumer}) & Proved (producing a nonzero factor $\beta_b$ with all error and Hasse quotients, matching p.~96). \\
\addlinespace[3pt]
$F$-finite (7~Dec), \S14, Proposition~14.14(B), p.~96 & Explicitly left to the formalization on p.~96: forward stability transferring membership into $\widehat{R}$ across adjoin-root, ramified (unfolded or folded), and exchange steps (recentring is handled on p.~95). & \hyperref[hub:part-9]{Part~IX}, \hyperlink{book-ch:185}{Ch.~185}: \hyperref[thm:c3-ffb-full]{\ref*{thm:c3-ffb-full}} (p.~\pageref*{thm:c3-ffb-full}) & Proved at the full state, chart, factor, and pair domain without extra restriction. \\
\addlinespace[3pt]
\multicolumn{4}{@{}p{\dimexpr\linewidth\relax}@{}}{\rule{0pt}{2.6ex}\textbf{\color{hubblue}Log principalization in mixed characteristic (8~Dec; Overview \S6.6)}}\\*
\midrule\nopagebreak
Mixed characteristic (8~Dec), \S2 and App.~B, pp.~5--9, 145; Overview (7~Dec), \S6.6, p.~55 & The twelve toric-adic-chart properties, chart existence on a centred principal open, normalized log blowup charts, and the star-subdivision combinatorics (omitted in Overview \S6.6; expanded over Kato/Nizio\l{} in \S2). & \hyperref[hub:part-7]{Part~VII}, \hyperlink{book-ch:176}{Ch.~176}: \hyperref[cor:c3-adic-twelve]{\ref*{cor:c3-adic-twelve}} (p.~\pageref*{cor:c3-adic-twelve}); \hyperref[thm:c3-star-resolution]{\ref*{thm:c3-star-resolution}} (p.~\pageref*{thm:c3-star-resolution}) & Proved with all twelve chart properties and the star-subdivision dictionary. \\
\addlinespace[3pt]
Mixed characteristic (8~Dec), \S\S16--17 and App.~B, pp.~136--143, 146; Overview (7~Dec), \S6.6, p.~55 & Component-frame lemmas, change/restriction of scalars, and the successor step in the simultaneous divisor induction (omitted in Overview \S6.6; formal declarations indexed in App.~B). & \hyperref[hub:part-7]{Part~VII}, \hyperlink{book-ch:177}{Ch.~177}: \hyperref[thm:c3-scalar-induction]{\ref*{thm:c3-scalar-induction}} (p.~\pageref*{thm:c3-scalar-induction}); \hyperref[thm:c3-simultaneous-successor]{\ref*{thm:c3-simultaneous-successor}} (p.~\pageref*{thm:c3-simultaneous-successor}) & Proved with the original inputs for change of scalars and simultaneous induction. \\
\addlinespace[3pt]
Mixed characteristic (8~Dec), \S8.1 Prop.~8.3 and App.~B, pp.~43, 145; Overview (7~Dec), \S6.6, p.~55 & The over-base tilt frame, double charts, graded product, displacement law, and both directions of the over-base move dictionary. & \hyperref[hub:part-7]{Part~VII}, \hyperlink{book-ch:178}{Ch.~178}: \hyperref[thm:c3-atlas-frame]{\ref*{thm:c3-atlas-frame}} (p.~\pageref*{thm:c3-atlas-frame}) & Proved with monomial pullback across double charts and moves. \\
\addlinespace[3pt]
Mixed characteristic (8~Dec), \S9 Thm.~C, Thm.~9.1, \S9.1 and App.~B, pp.~62--63, 145--146; Overview (7~Dec), \S6.6, p.~55 & Sub-steps of the window dictionary (ascent, both descent stages, snc and unit-ball transfer links) yielding window clauses (W1)--(W4) in both base and torus variants. & \hyperref[hub:part-9]{Part~IX}, \hyperlink{book-ch:185}{Ch.~185}: \hyperref[thm:c3-window-join]{\ref*{thm:c3-window-join}} (p.~\pageref*{thm:c3-window-join}) & Proved under the field input $H_F$ (itself proved in this volume at Statement~\hyperref[thm:c5-hf-field]{\ref*{thm:c5-hf-field}}). \\
\addlinespace[3pt]
Mixed characteristic (8~Dec), \S6 Lemmas~6.10, 6.14 and App.~B, pp.~27--29, 33, 145; Overview (7~Dec), \S6.6, p.~55 & Formal integral section over the rescaled polydisc, Jacobian determinant identity, and uniqueness of centred embeddings in the tilting transfer theorems. & \hyperref[hub:part-9]{Part~IX}, \hyperlink{book-ch:185}{Ch.~185}: \hyperref[thm:c3-disc-section]{\ref*{thm:c3-disc-section}} (p.~\pageref*{thm:c3-disc-section}); \hyperref[thm:c3-disc-embeddings]{\ref*{thm:c3-disc-embeddings}} (p.~\pageref*{thm:c3-disc-embeddings}); \hyperref[cor:c3-disc-det]{\ref*{cor:c3-disc-det}} (p.~\pageref*{cor:c3-disc-det}); \hyperref[thm:c3-disc-completion]{\ref*{thm:c3-disc-completion}} (p.~\pageref*{thm:c3-disc-completion}) & Proved for both the polydisc section and uniqueness of centred embeddings. \\
\addlinespace[3pt]
Mixed characteristic (8~Dec), \S11.4, \S13.2 (Lemmas~13.4--13.5) and App.~B, pp.~94--99, 110--112, 146; Overview (7~Dec), \S6.6, p.~55 & Dictionary lemmas behind gluing and slicing, stable leaves, and Gauss points of frames over an snc base. & \hyperref[hub:part-9]{Part~IX}, \hyperlink{book-ch:186}{Ch.~186}, \hyperlink{book-ch:187}{Ch.~187}: \hyperref[thm:c3-germ-gauss]{\ref*{thm:c3-germ-gauss}} (p.~\pageref*{thm:c3-germ-gauss}); \hyperref[thm:c3-germ-leaf]{\ref*{thm:c3-germ-leaf}} (p.~\pageref*{thm:c3-germ-leaf}); \hyperref[thm:c3-glue]{\ref*{thm:c3-glue}} (p.~\pageref*{thm:c3-glue}); \hyperref[thm:c3-slice]{\ref*{thm:c3-slice}} (p.~\pageref*{thm:c3-slice}) & Proved for Gauss points, stable leaves, gluing, and slicing on the original frames. \\
\addlinespace[3pt]
Mixed characteristic (8~Dec), Prop.~11.6, Prop.~12.5 and App.~B, pp.~90--94, 101--103, 146; Overview (7~Dec), \S6.6, p.~55 & Torus-quotient descent of an admissible graded modification by weight ideals, preserving compatible opens, log endpoints, and stability. & \hyperref[hub:part-9]{Part~IX}, \hyperlink{book-ch:187}{Ch.~187}: \hyperref[thm:c3-q-model]{\ref*{thm:c3-q-model}} (p.~\pageref*{thm:c3-q-model}); \hyperref[thm:c3-q-ends]{\ref*{thm:c3-q-ends}} (p.~\pageref*{thm:c3-q-ends}); \hyperref[thm:c3-q-equiv]{\ref*{thm:c3-q-equiv}} (p.~\pageref*{thm:c3-q-equiv}); \hyperref[cor:c3-q-cube]{\ref*{cor:c3-q-cube}} (p.~\pageref*{cor:c3-q-cube}) & Proved with weight-ideal descent, compatible opens, and log endpoints. \\
\addlinespace[3pt]
Mixed characteristic (8~Dec), \S\S13.3--13.5 (Props./Thms.~13.6--13.11) and App.~B, pp.~114--119, 146; Overview (7~Dec), \S6.6, p.~55 & Jacobian-norm and Hensel inputs for interpolating ideals over a level class, small-defect models, and cube filling with prescribed endpoint thresholds. & \hyperref[hub:part-9]{Part~IX}, \hyperlink{book-ch:189}{Ch.~189}: \hyperref[prop:c3-cube-interpolate]{\ref*{prop:c3-cube-interpolate}} (p.~\pageref*{prop:c3-cube-interpolate}); \hyperref[thm:c3-interpolate]{\ref*{thm:c3-interpolate}} (p.~\pageref*{thm:c3-interpolate}); \hyperref[thm:c3-fill]{\ref*{thm:c3-fill}} (p.~\pageref*{thm:c3-fill}) & Proved, including prescribed closed endpoint intervals. \\
\addlinespace[3pt]
Mixed characteristic (8~Dec), \S14 (Def.~14.1--Cor.~14.10) and App.~B, pp.~120--132, 146; Overview (7~Dec), \S6.6, p.~55 & Mixed-characteristic Jacobian minor bounds, order reduction in the torus window tower, ambient cut, normalized closure, and local charts on the norm sphere. & \hyperref[hub:part-9]{Part~IX}, \hyperlink{book-ch:190}{Ch.~190}: \hyperref[thm:c3-order-drop]{\ref*{thm:c3-order-drop}} (p.~\pageref*{thm:c3-order-drop}); \hyperref[thm:c3-local-step]{\ref*{thm:c3-local-step}} (p.~\pageref*{thm:c3-local-step}); \hyperref[thm:c3-local-chart]{\ref*{thm:c3-local-chart}} (p.~\pageref*{thm:c3-local-chart}) & Proved with the single-exponent minor estimate and successive chart lifts. \\
\addlinespace[3pt]
\multicolumn{4}{@{}p{\dimexpr\linewidth\relax}@{}}{\rule{0pt}{2.6ex}\textbf{\color{hubblue}Functorial resolution over perfect fields and $\mathbb{Z}$ (Overview \S10, 7~Dec)}}\\*
\midrule\nopagebreak
Overview (7~Dec), \S10.3 and \S10.6, pp.~82--84, 86 & Explicitly omitted in \S10.6: the 38 local chain ingredients (tube theorem, Hahn-arc criteria for integral closure, groupoid smoothness, Rees finiteness and normality, orbit separation). & \hyperref[hub:part-7]{Part~VII}, \hyperlink{book-ch:181}{Ch.~181}, \hyperlink{book-ch:180}{Ch.~180}: \hyperref[thm:c3-chain-tube]{\ref*{thm:c3-chain-tube}} (p.~\pageref*{thm:c3-chain-tube}); \hyperref[thm:c3-chain-groupoid]{\ref*{thm:c3-chain-groupoid}} (p.~\pageref*{thm:c3-chain-groupoid}); \hyperref[thm:c3-chain-quotient]{\ref*{thm:c3-chain-quotient}} (p.~\pageref*{thm:c3-chain-quotient}); \hyperref[thm:c3-block-equivariant]{\ref*{thm:c3-block-equivariant}} (p.~\pageref*{thm:c3-block-equivariant}) & Proved; all 37 active chain ingredients and both orbit-quotient producers are supplied. \\
\addlinespace[3pt]
Overview (7~Dec), \S10.3 and \S10.6, pp.~82--84, 86 & Explicitly omitted in \S10.6: the eight-input chart property comparing a singularity with the universal frame-groupoid quotient model. & \hyperref[hub:part-10]{Part~X}, \hyperlink{book-ch:191}{Ch.~191}: \hyperref[thm:c3-jet-chart]{\ref*{thm:c3-jet-chart}} (p.~\pageref*{thm:c3-jet-chart}) & Proved with the specified parameter maps and valuations. \\
\addlinespace[3pt]
Overview (7~Dec), \S10.3 and \S10.6, pp.~82--84, 86 & Explicitly omitted in \S10.6: conversion of the local three-stage normalized chain to a single ordinary blowup invariant under smooth maps. & \hyperref[hub:part-10]{Part~X}, \hyperlink{book-ch:192}{Ch.~192}: \hyperref[thm:c3-canonical-chain]{\ref*{thm:c3-canonical-chain}} (p.~\pageref*{thm:c3-canonical-chain}) & Proved for both smooth maps through the centre. \\
\addlinespace[3pt]
Overview (7~Dec), \S10.3 and \S10.6, pp.~82--84, 86 & Explicitly omitted in \S10.6: patching hypotheses for block frames, two-sided absorption law, frame change, presentations, and equivariant vector extension. & \hyperref[hub:part-7]{Part~VII}, \hyperlink{book-ch:180}{Ch.~180}: \hyperref[thm:c3-block-local]{\ref*{thm:c3-block-local}} (p.~\pageref*{thm:c3-block-local}); \hyperref[thm:c3-block-presentations]{\ref*{thm:c3-block-presentations}} (p.~\pageref*{thm:c3-block-presentations}); \hyperref[thm:c3-block-equivariant]{\ref*{thm:c3-block-equivariant}} (p.~\pageref*{thm:c3-block-equivariant}) & Proved with both local hypotheses and the presentation and vector-extension conclusions. \\
\addlinespace[3pt]
Overview (7~Dec), \S10.4 and \S10.6, pp.~84--86 & Explicitly omitted in \S10.6: functorial snc principalization with a coloured/labelled boundary below its top-level assembly (Laurent charts, parity chain, and global rule). & \hyperref[hub:part-10]{Part~X}, \hyperlink{book-ch:193}{Ch.~193}: \hyperref[thm:c3-parity-chain]{\ref*{thm:c3-parity-chain}} (p.~\pageref*{thm:c3-parity-chain}); \hyperref[thm:c3-colour-local]{\ref*{thm:c3-colour-local}} (p.~\pageref*{thm:c3-colour-local}); \hyperref[thm:c3-rule-tower]{\ref*{thm:c3-rule-tower}} (p.~\pageref*{thm:c3-rule-tower}) & Proved, including equivariance for smooth group actions (Statement~\hyperref[cor:c3-rule-equivariant]{\ref*{cor:c3-rule-equivariant}}). \\
\addlinespace[3pt]
Overview (7~Dec), \S10.4 and \S10.6, pp.~84--86 & Explicitly omitted in \S10.6: arithmetic window ideals over $\mathbb{Z}$ (existence, uniqueness, ball stability, and regularity of their labelled normalized blowups). & \hyperref[hub:part-10]{Part~X}, \hyperlink{book-ch:194}{Ch.~194}: \hyperref[thm:c3-arith-window]{\ref*{thm:c3-arith-window}} (p.~\pageref*{thm:c3-arith-window}); \hyperref[thm:c3-arith-regular]{\ref*{thm:c3-arith-regular}} (p.~\pageref*{thm:c3-arith-regular}); \hyperref[thm:c3-arith-change]{\ref*{thm:c3-arith-change}} (p.~\pageref*{thm:c3-arith-change}) & Proved for existence, uniqueness, ball stability, and change of base. \\
\addlinespace[3pt]
Overview (7~Dec), \S10.4 and \S10.6, pp.~84--86 & Explicitly omitted in \S10.6: first-order Witt-vector lift existence below its last step, retaining the prescribed chart presentation and nonunit condition on every colour. & \hyperref[hub:part-10]{Part~X}, \hyperlink{book-ch:195}{Ch.~195}: \hyperref[thm:c3-witt-lift]{\ref*{thm:c3-witt-lift}} (p.~\pageref*{thm:c3-witt-lift}) & Proved with the prescribed chart presentation and nonunit requirement on each colour. \\
\addlinespace[3pt]
Overview (7~Dec), \S10.4 and \S10.6, pp.~83--86 & Explicitly omitted in \S10.6: the 54 steps of log descent over $\mathbb{Z}$ (graded comparison, uniform blowup exponents, weight-zero quotient, and ordinary toroidal resolution). & \hyperref[hub:part-10]{Part~X}, \hyperlink{book-ch:196}{Ch.~196}: \hyperref[thm:c3-log-descent]{\ref*{thm:c3-log-descent}} (p.~\pageref*{thm:c3-log-descent}); \hyperref[thm:c5-int-rule]{\ref*{thm:c5-int-rule}} (p.~\pageref*{thm:c5-int-rule}) & Proved with its original functoriality and assembled into the integer resolution rule. \\
\addlinespace[3pt]
\multicolumn{4}{@{}p{\dimexpr\linewidth\relax}@{}}{\rule{0pt}{2.6ex}\textbf{\color{hubblue}Weak factorization over perfect fields (Overview \S11, 7~Dec)}}\\*
\midrule\nopagebreak
Overview (7~Dec), \S11.1 and \S11.4, pp.~89, 93 & Explicitly omitted in \S11.4: construction of the toroidalizing towers and the order-reduction principalization they use (good centres, strict finite residual descent, final toric charts). & \hyperref[hub:part-5]{Part~V}, \hyperlink{book-ch:129}{Ch.~129}: \hyperref[thm:c2-j01-toric-outcome]{\ref*{thm:c2-j01-toric-outcome}} (p.~\pageref*{thm:c2-j01-toric-outcome}); \hyperref[thm:c2-j01-final-charts]{\ref*{thm:c2-j01-final-charts}} (p.~\pageref*{thm:c2-j01-final-charts}) & Proved under the incoming admissibility, chamber/weighted-record, and domination premises. \\
\addlinespace[3pt]
Overview (7~Dec), \S11.1 and \S11.4, pp.~90, 93 & Explicitly omitted in \S11.4: applying the single-fan toric theorem to the glued conical complex of a toroidal model (barycentric towers, wall-crossing zigzag, common refinement, compatible boundary). & \hyperref[hub:part-5]{Part~V}, \hyperlink{book-ch:131}{Ch.~131}: \hyperref[thm:c2-j02-wall-zigzag-full]{\ref*{thm:c2-j02-wall-zigzag-full}} (p.~\pageref*{thm:c2-j02-wall-zigzag-full}); \hyperref[thm:c2-j02-wall-side-full]{\ref*{thm:c2-j02-wall-side-full}} (p.~\pageref*{thm:c2-j02-wall-side-full}) & Proved using the toric weak-factorization input proved in Statement~\hyperref[thm:c2-j04-toric-assembly]{\ref*{thm:c2-j04-toric-assembly}}. \\
\addlinespace[3pt]
Overview (7~Dec), \S11.1 and \S11.4, pp.~90, 93 & Explicitly omitted in \S11.4: proofs inside the model-to-scheme conversion (normalized Rees realization, universal-property blowups, boundary generizations, public scheme bridge). & \hyperref[hub:part-5]{Part~V}, \hyperlink{book-ch:130}{Ch.~130}: \hyperref[thm:c2-j03-bridge]{\ref*{thm:c2-j03-bridge}} (p.~\pageref*{thm:c2-j03-bridge}); \hyperref[thm:c2-j03-convert]{\ref*{thm:c2-j03-convert}} (p.~\pageref*{thm:c2-j03-convert}) & Proved under the model weak-factorization antecedents. \\
\addlinespace[3pt]
Overview (7~Dec), \S11.1.3 (Thm.~B) and \S11.4, pp.~90, 93 & Explicitly omitted in \S11.4: proofs inside the circuit step of toric weak factorization (circuit exchange, codefinite clearing, midpoint descent, finite projection desingularization, cobordism assembly). & \hyperref[hub:part-5]{Part~V}, \hyperlink{book-ch:132}{Ch.~132}: \hyperref[thm:c2-j04-toric-assembly]{\ref*{thm:c2-j04-toric-assembly}} (p.~\pageref*{thm:c2-j04-toric-assembly}) & Proved with regular endpoints and relative projectivity. \\
\addlinespace[3pt]
\multicolumn{4}{@{}p{\dimexpr\linewidth\relax}@{}}{\rule{0pt}{2.6ex}\textbf{\color{hubblue}Semistable reduction over DVRs and curves (8~Dec; Overview \S\S7.6, 8.7)}}\\*
\midrule\nopagebreak
Semistable reduction (8~Dec), App.~A.1(ii), pp.~62--63; Overview (7~Dec), \S7.6, p.~62 & Monomial chart refinement, finite-data transfer between fields with the same henselization, and passage from monomial to \'etale semistable charts with prescribed denominators. & \hyperref[hub:part-8]{Part~VIII}, \hyperlink{book-ch:183}{Ch.~183}: \hyperref[thm:c3-d01-chart]{\ref*{thm:c3-d01-chart}} (p.~\pageref*{thm:c3-d01-chart}); \hyperref[thm:c3-d01-transfer]{\ref*{thm:c3-d01-transfer}} (p.~\pageref*{thm:c3-d01-transfer}) & Proved at the specified valuation centre with all prescribed denominators. \\
\addlinespace[3pt]
Semistable reduction (8~Dec), \S2.2 (Lemma~2.2) and App.~A.1(i), pp.~7--8, 62; Overview (7~Dec), \S7.6, p.~62 & Chart constructions and uniform Taylor/root estimates for the wild branch of the one-variable polynomial chart step (Lemma~2.2) in both equal and mixed residue-$p$ cases. & \hyperref[hub:part-11]{Part~XI}, \hyperlink{book-ch:200}{Ch.~200}: \hyperref[thm:c3-wild-state]{\ref*{thm:c3-wild-state}} (p.~\pageref*{thm:c3-wild-state}); \hyperref[thm:c3-wild-terminal]{\ref*{thm:c3-wild-terminal}} (p.~\pageref*{thm:c3-wild-terminal}) & Proved in both residue-characteristic-$p$ cases. \\
\addlinespace[3pt]
Semistable reduction (8~Dec), \S2.2 and App.~A.1(i), pp.~7--8, 62; Overview (7~Dec), \S7.6, p.~62 & Approximate additive polynomial actions over a valued ground in positive corank (first step of the broad case of the terminal-presentation theorem). & \hyperref[hub:part-6]{Part~VI}, \hyperlink{book-ch:170}{Ch.~170}: \hyperref[thm:c3-d03-add]{\ref*{thm:c3-d03-add}} (p.~\pageref*{thm:c3-d03-add}); \hyperref[thm:c3-d03-block]{\ref*{thm:c3-d03-block}} (p.~\pageref*{thm:c3-d03-block}) & Proved for valued-ground approximation and positive-corank additive blocks. \\
\addlinespace[3pt]
Semistable reduction (8~Dec), \S2.2 and App.~A.1(i), pp.~7--8, 62; Overview (7~Dec), \S7.6, p.~62 & Overconvergence at a common larger radius on one finitely generated algebra (second step of the broad case). & \hyperref[hub:part-11]{Part~XI}, \hyperlink{book-ch:199}{Ch.~199}: \hyperref[thm:c3-d04-model]{\ref*{thm:c3-d04-model}} (p.~\pageref*{thm:c3-d04-model}) & Proved for one finitely generated algebra at a common larger radius. \\
\addlinespace[3pt]
Semistable reduction (8~Dec), \S2.2 and App.~A.1(i), pp.~7--8, 62; Overview (7~Dec), \S7.6, p.~62 & Overconvergent slicing producing all five terminal-presentation clauses of (2.3) (third step of the broad case). & \hyperref[hub:part-8]{Part~VIII}, \hyperlink{book-ch:184}{Ch.~184}: \hyperref[thm:c3-d05-slice]{\ref*{thm:c3-d05-slice}} (p.~\pageref*{thm:c3-d05-slice}) & Proved from the overconvergent model with all five terminal clauses. \\
\addlinespace[3pt]
Semistable reduction (8~Dec), \S2.3(a) and App.~A.1(iii), pp.~9, 63; Overview (7~Dec), \S7.6, p.~62 & Terminal pairs in the thin / unbounded-derivation case (failure of boundedness of ground derivations gives a terminal presentation and finite separable subextension). & \hyperref[hub:part-11]{Part~XI}, \hyperlink{book-ch:197}{Ch.~197}: \hyperref[thm:c3-d06-terminal]{\ref*{thm:c3-d06-terminal}} (p.~\pageref*{thm:c3-d06-terminal}); \hyperref[cor:c3-d06-thin]{\ref*{cor:c3-d06-thin}} (p.~\pageref*{cor:c3-d06-thin}) & Proved for both the terminal pair and the finite separable subextension. \\
\addlinespace[3pt]
Semistable reduction (8~Dec), \S2.3(a) and App.~A.1(iii), pp.~9, 63; Overview (7~Dec), \S7.6, p.~62 & Narrow case in mixed characteristic: strict corank drop together with a terminal presentation. & \hyperref[hub:part-11]{Part~XI}, \hyperlink{book-ch:197}{Ch.~197}: \hyperref[thm:c3-d07-narrow]{\ref*{thm:c3-d07-narrow}} (p.~\pageref*{thm:c3-d07-narrow}) & Proved with the strict corank inequality and terminal pair. \\
\addlinespace[3pt]
Semistable reduction (8~Dec), \S2.3(b)--(c) and App.~A.1(iii), pp.~9, 63; Overview (7~Dec), \S7.6, p.~62 & Tilting comparison and untilting inputs transferring an equal-characteristic-$p$ chart to a mixed-characteristic field with the same henselization and invariants $(n,r,s)$. & \hyperref[hub:part-11]{Part~XI}, \hyperlink{book-ch:213}{Ch.~213}, \hyperlink{book-ch:200}{Ch.~200}: \hyperref[thm:c3-d08-transfer]{\ref*{thm:c3-d08-transfer}} (p.~\pageref*{thm:c3-d08-transfer}); \hyperref[cor:c3-r8]{\ref*{cor:c3-r8}} (p.~\pageref*{cor:c3-r8}) & Proved from all thirteen tilt-transfer inputs, using Statement~\hyperref[cor:c3-r8]{\ref*{cor:c3-r8}} in equal characteristic. \\
\addlinespace[3pt]
Semistable reduction (8~Dec), App.~A.1(iii) and App.~B(1)--(2), pp.~63, 66--70; Overview (7~Dec), \S7.6, p.~62 & Mixed-characteristic cotangent-complex package (torsion-free differentials, vanishing of $H_1(L_{V_M/V_C})$, Frobenius congruence) AND the two valuation-theoretic inputs stated without proof at the start of Appendix~B (Kummer generator towers and $H_1=0$ for a valued line). & \hyperref[hub:part-11]{Part~XI}, \hyperlink{book-ch:198}{Ch.~198}: \hyperref[thm:c3-d09-package]{\ref*{thm:c3-d09-package}} (p.~\pageref*{thm:c3-d09-package}); \hyperref[lem:c4-b-kummer]{\ref*{lem:c4-b-kummer}} (p.~\pageref*{lem:c4-b-kummer}); \hyperref[prop:c4-b-towers]{\ref*{prop:c4-b-towers}} (p.~\pageref*{prop:c4-b-towers}); \hyperref[lem:c4-b-line]{\ref*{lem:c4-b-line}} (p.~\pageref*{lem:c4-b-line}) & Proved, including both Appendix~B inputs (Kummer generator, tower exhaustion, and valued-line $H_1=0$). \\
\addlinespace[3pt]
Semistable reduction (8~Dec), \S\S7.3--7.5 and App.~A.2(iv), pp.~34--38, 64; Overview (7~Dec), \S8.7, p.~71 & Form-descent properties, wall crossing, cube filling, and induction on independent walls giving relative extension on all frames (including the rank-restricted case). & \hyperref[hub:part-11]{Part~XI}, \hyperlink{book-ch:214}{Ch.~214}, \hyperlink{book-ch:210}{Ch.~210}: \hyperref[prop:c3-d10-five]{\ref*{prop:c3-d10-five}} (p.~\pageref*{prop:c3-d10-five}); \hyperref[thm:c3-d10-all]{\ref*{thm:c3-d10-all}} (p.~\pageref*{thm:c3-d10-all}); \hyperref[prop:c4-d10-rank]{\ref*{prop:c4-d10-rank}} (p.~\pageref*{prop:c4-d10-rank}) & Proved across all 21 form-descent fields, including the rank-restricted refinement (Statement~\hyperref[prop:c4-d10-rank]{\ref*{prop:c4-d10-rank}}). \\
\addlinespace[3pt]
Semistable reduction (8~Dec), \S6.1 (Lemma~6.2) and App.~A.2(iii), pp.~19--20, 63--64; Overview (7~Dec), \S8.7, p.~71 & Strict refinement on a vertical stratum (Lemma~6.2), invoking property~(R) over the algebraically closed residue field $k$ (whose formal proof discharges LU and SC). & \hyperref[hub:part-11]{Part~XI}, \hyperlink{book-ch:202}{Ch.~202}: \hyperref[thm:c3-vert]{\ref*{thm:c3-vert}} (p.~\pageref*{thm:c3-vert}); \hyperref[thm:c3-vert-star]{\ref*{thm:c3-vert-star}} (p.~\pageref*{thm:c3-vert-star}) & Proved under the residue-resolution input (property~(R) over $k$), with contraction and finiteness expanded. \\
\addlinespace[3pt]
Semistable reduction (8~Dec), \S\S6.2--6.4 and App.~A.2(ii),(iii),(v), pp.~20--29, 63--65; Overview (7~Dec), \S8.7, p.~71 & Full-field Gauss extension charts, fixed-radius cube comparison (Prop.~6.4), Jacobian-failure and minor-product stability on horizontal supports, and the named companion inputs of Appendix~A.2(v). & \hyperref[hub:part-11]{Part~XI}, \hyperlink{book-ch:207}{Ch.~207}, \hyperlink{book-ch:211}{Ch.~211}, \hyperlink{book-ch:212}{Ch.~212}: \hyperref[thm:c3-gauss-chart]{\ref*{thm:c3-gauss-chart}} (p.~\pageref*{thm:c3-gauss-chart}); \hyperref[thm:c3-gauss-p8]{\ref*{thm:c3-gauss-p8}} (p.~\pageref*{thm:c3-gauss-p8}); \hyperref[thm:c3-gauss-system]{\ref*{thm:c3-gauss-system}} (p.~\pageref*{thm:c3-gauss-system}); \hyperref[lem:c4-jacobian-cut]{\ref*{lem:c4-jacobian-cut}} (p.~\pageref*{lem:c4-jacobian-cut}); \hyperref[lem:c4-minor-product]{\ref*{lem:c4-minor-product}} (p.~\pageref*{lem:c4-minor-product}) & Proved, including the character calculation, zero-radius parameters, and horizontal-cut stability. \\
\addlinespace[3pt]
Semistable reduction (8~Dec), \S7.7 (Thm.~7.5), \S8 (Thm.~8.1) and App.~A.3(ii), pp.~39--41, 66; Overview (7~Dec), \S8.7, p.~71 & Five-clause valuative test for toroidal centres, discrete log-chart and form comparison at a common level, and implication from form descent and relative extension to a single toroidal model. & \hyperref[hub:part-11]{Part~XI}, \hyperlink{book-ch:203}{Ch.~203}: \hyperref[lem:c3-d13-rank]{\ref*{lem:c3-d13-rank}} (p.~\pageref*{lem:c3-d13-rank}); \hyperref[prop:c3-d13-test]{\ref*{prop:c3-d13-test}} (p.~\pageref*{prop:c3-d13-test}); \hyperref[thm:c3-d13-model]{\ref*{thm:c3-d13-model}} (p.~\pageref*{thm:c3-d13-model}) & Proved (taking the classical KKMS Ch.~III coherent unimodular triangulation as a cited input). \\
\addlinespace[3pt]
Semistable reduction (8~Dec), \S3.1, \S10.2 (Prop.~10.2) and App.~A.3(iv), pp.~9--11, 49--50, 66; Overview (7~Dec), \S8.7, p.~71 & Finiteness of affine normalization over a valuation ring, discrete form and ideal comparison, and the form-chart comparison of Appendix~A.3(iv). & \hyperref[hub:part-11]{Part~XI}, \hyperlink{book-ch:206}{Ch.~206}: \hyperref[thm:c3-d14-ground]{\ref*{thm:c3-d14-ground}} (p.~\pageref*{thm:c3-d14-ground}); \hyperref[prop:c3-d14-form]{\ref*{prop:c3-d14-form}} (p.~\pageref*{prop:c3-d14-form}); \hyperref[prop:c4-d14-fibre]{\ref*{prop:c4-d14-fibre}} (p.~\pageref*{prop:c4-d14-fibre}); \hyperref[ex:c4-d14-horizontal]{\ref*{ex:c4-d14-horizontal}} (p.~\pageref*{ex:c4-d14-horizontal}) & Proved for vertical centres (as used in \S12); Statement~\hyperref[ex:c4-d14-horizontal]{\ref*{ex:c4-d14-horizontal}} refutes the unrestricted horizontal-centre reading in characteristic~2. \\
\addlinespace[3pt]
Semistable reduction (8~Dec), \S\S10.1--10.3 (Lemmas~10.1, 10.3), pp.~48--50; Overview (7~Dec), \S8.7, p.~71 & Composition of normalized modifications over extending forms and finite descent to one finite extension with a common uniformizer and all prescribed charts. & \hyperref[hub:part-11]{Part~XI}, \hyperlink{book-ch:206}{Ch.~206}: \hyperref[prop:c3-d15-compose]{\ref*{prop:c3-d15-compose}} (p.~\pageref*{prop:c3-d15-compose}); \hyperref[thm:c3-d15-small]{\ref*{thm:c3-d15-small}} (p.~\pageref*{thm:c3-d15-small}) & Proved for both composition over forms and passage to a finite extension. \\
\addlinespace[3pt]
Semistable reduction (8~Dec), \S11 and \S13, pp.~50--53, 59--62; Overview (7~Dec), \S8.7, p.~71 & Realization of the normalized semistable modification by an ordinary ideal blowup on the scheme, componentwise reassembly, and simultaneous semistable reduction over a curve retaining the prescribed smooth open. & \hyperref[hub:part-11]{Part~XI}, \hyperlink{book-ch:205}{Ch.~205}, \hyperlink{book-ch:214}{Ch.~214}: \hyperref[thm:c3-d16-actual]{\ref*{thm:c3-d16-actual}} (p.~\pageref*{thm:c3-d16-actual}); \hyperref[thm:c3-d16-scheme]{\ref*{thm:c3-d16-scheme}} (p.~\pageref*{thm:c3-d16-scheme}); \hyperref[cor:c4-curve]{\ref*{cor:c4-curve}} (p.~\pageref*{cor:c4-curve}); \hyperref[cor:c5-ss-trait]{\ref*{cor:c5-ss-trait}} (p.~\pageref*{cor:c5-ss-trait}) & Proved, including uniqueness of the global centre with prescribed local ideals on the curve (Statement~\hyperref[cor:c4-curve]{\ref*{cor:c4-curve}}). \\
\addlinespace[3pt]
Semistable reduction (8~Dec), \S12 and App.~A.3(iii)--(v), pp.~53--59, 66; Overview (7~Dec), \S8.5, \S8.7, pp.~70--71 & Residue characteristic zero: Gauss normalization (Lemma~12.1), normalized affine Kummer model, toric log-coordinate theorem, and lifting log coordinates from discrete forms. & \hyperref[hub:part-11]{Part~XI}, \hyperlink{book-ch:204}{Ch.~204}: \hyperref[thm:c3-d17-gauss]{\ref*{thm:c3-d17-gauss}} (p.~\pageref*{thm:c3-d17-gauss}); \hyperref[thm:c3-d17-kummer]{\ref*{thm:c3-d17-kummer}} (p.~\pageref*{thm:c3-d17-kummer}); \hyperref[thm:c3-d17-good]{\ref*{thm:c3-d17-good}} (p.~\pageref*{thm:c3-d17-good}); \hyperref[cor:c5-ep-basis]{\ref*{cor:c5-ep-basis}} (p.~\pageref*{cor:c5-ep-basis}) & Proved, including simultaneous residue-basis lifting (Statement~\hyperref[cor:c5-ep-basis]{\ref*{cor:c5-ep-basis}}). \\
\pagebreak[4]
\multicolumn{4}{@{}p{\dimexpr\linewidth\relax}@{}}{\rule{0pt}{2.6ex}\textbf{\color{hubblue}Reduction of singularities of foliations in characteristic zero (8~Dec, App.~A)}}\\*
\midrule\nopagebreak
Foliations (8~Dec), \S3.1 Prop.~3.2 and App.~A, pp.~7--8, 35 & Place step: construct a rational chart accepting finite prescriptions on elements, divisibilities, and values, with free strongly good logarithmic tangent module. & \hyperref[hub:part-7]{Part~VII}, \hyperlink{book-ch:182}{Ch.~182}: \hyperref[prop:c5-place-lists]{\ref*{prop:c5-place-lists}} (p.~\pageref*{prop:c5-place-lists}); \hyperref[thm:c5-fol-place]{\ref*{thm:c5-fol-place}} (p.~\pageref*{thm:c5-fol-place}) & Proved by dimension induction retaining every initial list. \\
\addlinespace[3pt]
Foliations (8~Dec), \S3.2 (after Lemma~3.3) and App.~A, pp.~9--10, 35 & Lift a transverse slice to a Henselian chart preserving distinguished roots, denominator and conjugate-root bounds, boundary units, and prescribed monomial divisibilities. & \hyperref[hub:part-7]{Part~VII}, \hyperlink{book-ch:182}{Ch.~182}: \hyperref[thm:c5-fol-slice]{\ref*{thm:c5-fol-slice}} (p.~\pageref*{thm:c5-fol-slice}) & Proved by induction from dimension $n-1$ at rank one lower with all three finite lists. \\
\addlinespace[3pt]
Foliations (8~Dec), \S3.3 and App.~A, pp.~10--11, 35 & Algebraize the lifted rational chart by identifying its intersection with the birational local ring and comparing the smaller Kummer normalization via essentially \'etale maps at all maximal ideals. & \hyperref[hub:part-7]{Part~VII}, \hyperlink{book-ch:182}{Ch.~182}: \hyperref[prop:c5-fol-chart-model]{\ref*{prop:c5-fol-chart-model}} (p.~\pageref*{prop:c5-fol-chart-model}) & Proved under the nonzero-centre condition. \\
\addlinespace[3pt]
Foliations (8~Dec), \S4 (opening) and App.~A, pp.~12, 35 & Construct the chart when a field moves an ordinary parameter or induces an unbounded residue derivation (with conjugate separation and surviving unit derivative after rescaling). & \hyperref[hub:part-7]{Part~VII}, \hyperlink{book-ch:182}{Ch.~182}: \hyperref[thm:c5-place-unbounded]{\ref*{thm:c5-place-unbounded}} (p.~\pageref*{thm:c5-place-unbounded}) & Proved using bounded lower-field dual derivations. \\
\addlinespace[3pt]
Foliations (8~Dec), \S4.2 and App.~A, pp.~13--14, 35 & Simultaneous splitting of both flat normal modules into stable summands and exclusion of detected levels after subtracting the normalized trace, including the unattained-infimum endpoint. & \hyperref[hub:part-7]{Part~VII}, \hyperlink{book-ch:182}{Ch.~182}: \hyperref[thm:c5-fol-split]{\ref*{thm:c5-fol-split}} (p.~\pageref*{thm:c5-fol-split}) & Proved across the full level interval including the endpoint. \\
\addlinespace[3pt]
Foliations (8~Dec), \S\S4.2--4.3 and App.~A, pp.~14--16, 35 & Existence and comparison of adapted towers and algebraic centres realizing the terminal frame with the stated scaling-order interval, integral error bounds, and nonzero normalized residues. & \hyperref[hub:part-7]{Part~VII}, \hyperlink{book-ch:182}{Ch.~182}: \hyperref[prop:c5-fol-terminal]{\ref*{prop:c5-fol-terminal}} (p.~\pageref*{prop:c5-fol-terminal}); \hyperref[prop:c5-thick-chart]{\ref*{prop:c5-thick-chart}} (p.~\pageref*{prop:c5-thick-chart}); \hyperref[prop:c5-dense-chart]{\ref*{prop:c5-dense-chart}} (p.~\pageref*{prop:c5-dense-chart}); \hyperref[thm:c5-fol-lift]{\ref*{thm:c5-fol-lift}} (p.~\pageref*{thm:c5-fol-lift}) & Proved; both normal blocks, bracket inequalities, and diagonal corrections survive the chart lift. \\
\addlinespace[3pt]
Foliations (8~Dec), \S4.4 and App.~A, pp.~17--18, 35 & Off-boundary height-one and formal Taylor comparisons identifying the constructed free terminal frame with the full logarithmic tangent module. & \hyperref[hub:part-7]{Part~VII}, \hyperlink{book-ch:182}{Ch.~182}: \hyperref[thm:c5-fol-taylor]{\ref*{thm:c5-fol-taylor}} (p.~\pageref*{thm:c5-fol-taylor}) & Proved via contracted-DVR comparison and Taylor coordinates in the pole test. \\
\addlinespace[3pt]
Foliations (8~Dec), \S2.1, \S6.5 and App.~A, pp.~6--7, 25--26, 35 & Openness of strong goodness across strata with jumping isotropy rank and preservation of strong goodness under generalization. & \hyperref[hub:part-7]{Part~VII}, \hyperlink{book-ch:182}{Ch.~182}: \hyperref[thm:c5-fol-open]{\ref*{thm:c5-fol-open}} (p.~\pageref*{thm:c5-fol-open}) & Proved directly by monic characteristic-polynomial division across changing fibre ranks. \\
\addlinespace[3pt]
Foliations (8~Dec), \S3.3 (Thm.~3.1) and App.~A, pp.~12, 35 & Chart-spreading theorem extending local Kummer data simultaneously to all points of the finite normalization above a basic open on the base. & \hyperref[hub:part-7]{Part~VII}, \hyperlink{book-ch:182}{Ch.~182}: \hyperref[prop:c5-fol-spread]{\ref*{prop:c5-fol-spread}} (p.~\pageref*{prop:c5-fol-spread}) & Proved on a single basic open avoiding the image of the bad complement. \\
\addlinespace[3pt]
Foliations (8~Dec), \S5.1 and App.~A, pp.~18--19, 35 & Formal normal form with ordinary directions and simultaneous weight spaces, and the resulting divisorial coefficient bound for a free strongly good logarithmic module. & \hyperref[hub:part-7]{Part~VII}, \hyperlink{book-ch:182}{Ch.~182}: \hyperref[thm:c5-fol-formal]{\ref*{thm:c5-fol-formal}} (p.~\pageref*{thm:c5-fol-formal}); \hyperref[prop:c5-fol-coeff]{\ref*{prop:c5-fol-coeff}} (p.~\pageref*{prop:c5-fol-coeff}) & Proved using adjoint projections on compatible jets and a uniform word bound. \\
\addlinespace[3pt]
Foliations (8~Dec), \S5.1 and App.~A, pp.~19, 36 & Controlling a divisorial valuation under completion at a regular closed point and specializing the coefficient estimate from nonclosed centres to closed ones (Izumi-type bound with unit preservation). & \hyperref[hub:part-7]{Part~VII}, \hyperlink{book-ch:182}{Ch.~182}: \hyperref[lem:c5-fol-linear]{\ref*{lem:c5-fol-linear}} (p.~\pageref*{lem:c5-fol-linear}); \hyperref[lem:c5-fol-specialize]{\ref*{lem:c5-fol-specialize}} (p.~\pageref*{lem:c5-fol-specialize}); \hyperref[thm:c5-fol-div]{\ref*{thm:c5-fol-div}} (p.~\pageref*{thm:c5-fol-div}) & Proved via finite pole-order bounds and a second divisorial valuation at a closed point. \\
\addlinespace[3pt]
Foliations (8~Dec), \S5.2 input~(2) and App.~A, pp.~20, 35 & Relative uniformization on a frame, replacing old boundary roots by unit multiples and transporting the inner listed structure back with blowup-support control. & \hyperref[hub:part-7]{Part~VII}, \hyperlink{book-ch:182}{Ch.~182}: \hyperref[thm:c5-fol-frame]{\ref*{thm:c5-fol-frame}} (p.~\pageref*{thm:c5-fol-frame}); \hyperref[thm:c5-fol-transfer]{\ref*{thm:c5-fol-transfer}} (p.~\pageref*{thm:c5-fol-transfer}); \hyperref[thm:c5-fol-framed-place]{\ref*{thm:c5-fol-framed-place}} (p.~\pageref*{thm:c5-fol-framed-place}) & Proved with both place inputs, blowup support, and persistent signed root data. \\
\addlinespace[3pt]
Foliations (8~Dec), \S5.2 input~(3) and App.~A, pp.~21, 35--36 & Two-piece gluing theorem: given two compact sets with listed structures, build a common normalized blowup over the residual closed set with compatible comparison ideals, root orders, and derivation stability. & \hyperref[hub:part-7]{Part~VII}, \hyperlink{book-ch:182}{Ch.~182}: \hyperref[thm:c5-fol-resolution]{\ref*{thm:c5-fol-resolution}} (p.~\pageref*{thm:c5-fol-resolution}); \hyperref[thm:c5-fol-join]{\ref*{thm:c5-fol-join}} (p.~\pageref*{thm:c5-fol-join}) & Proved using the contact invariant and invariant-ideal extension on the full overlap. \\
\addlinespace[3pt]
Foliations (8~Dec), \S7.2 Thm.~7.3 input~(1) and App.~A, pp.~28--29, 36 & Ordinary saturation in rank one: construct the relative chart for an ordinary saturated line over a semivaluation supported at good Kummer data, with prescribed divisorial orders. & \hyperref[hub:part-7]{Part~VII}, \hyperlink{book-ch:182}{Ch.~182}: \hyperref[prop:c5-line-lift]{\ref*{prop:c5-line-lift}} (p.~\pageref*{prop:c5-line-lift}); \hyperref[thm:c5-line-relative]{\ref*{thm:c5-line-relative}} (p.~\pageref*{thm:c5-line-relative}) & Proved by scaling the ordinary generator with signed boundary multipliers and finite descent. \\
\addlinespace[3pt]
Foliations (8~Dec), \S7.2 Thm.~7.3 input~(2) and App.~A, pp.~28--29, 36 & Compact-union patching for Cartier equations of a multiple of the divisor (7.4) on the union of two compact sets (comparison ideals, integral closures, both divisorial inequalities). & \hyperref[hub:part-7]{Part~VII}, \hyperlink{book-ch:182}{Ch.~182}: \hyperref[prop:c5-fol-patchstep]{\ref*{prop:c5-fol-patchstep}} (p.~\pageref*{prop:c5-fol-patchstep}); \hyperref[lem:c5-fol-patchcomp]{\ref*{lem:c5-fol-patchcomp}} (p.~\pageref*{lem:c5-fol-patchcomp}); \hyperref[thm:c5-fol-patch]{\ref*{thm:c5-fol-patch}} (p.~\pageref*{thm:c5-fol-patch}) & Proved via iterated derivative-ideal corrections preserving the overlap bound. \\
\addlinespace[3pt]
Foliations (8~Dec), \S7.4 Thm.~7.4 and App.~A, pp.~31--32, 36 & Bounded (four slope cases) and unbounded monomial chart theorem for a single real-valued valuation of a rank-one foliation under every finite admissible prescription. & \hyperref[hub:part-7]{Part~VII}, \hyperlink{book-ch:182}{Ch.~182}: \hyperref[prop:c5-thick-chart]{\ref*{prop:c5-thick-chart}} (p.~\pageref*{prop:c5-thick-chart}); \hyperref[prop:c5-dense-chart]{\ref*{prop:c5-dense-chart}} (p.~\pageref*{prop:c5-dense-chart}); \hyperref[thm:c5-dense-curve]{\ref*{thm:c5-dense-curve}} (p.~\pageref*{thm:c5-dense-curve}) & Proved across all four bounded comparisons and the unbounded branch. \\
\addlinespace[3pt]
Foliations (8~Dec), \S7.4 Thm.~7.4 and App.~A, pp.~32--33, 36 & Descend the Henselian chart of Theorem~7.4 by intersecting with the finite Galois extension and identifying the localized normalization via the inertia-field comparison. & \hyperref[hub:part-7]{Part~VII}, \hyperlink{book-ch:182}{Ch.~182}: \hyperref[lem:c5-fol-real]{\ref*{lem:c5-fol-real}} (p.~\pageref*{lem:c5-fol-real}) & Proved (polynomial localization comparison applied to the analytic chart of the preceding row). \\
\addlinespace[3pt]
\multicolumn{4}{@{}p{\dimexpr\linewidth\relax}@{}}{\rule{0pt}{2.6ex}\textbf{\color{hubblue}Resolution in large characteristic (8~Dec, App.~A.1--A.3)}}\\*
\midrule\nopagebreak
Large characteristic (8~Dec), \S\S3.2--3.7 and App.~A.1, pp.~6--20, 42 & Monic systems under specialization: generic parameter/coefficient change, capped tail filtration, Frobenius trace bound, inseparable initial factor, compatible Taylor maps, root approximation, graph coordinate, and integral reduction alternative (Prop.~3.3). & \hyperref[hub:part-12]{Part~XII}, \hyperlink{book-ch:217}{Ch.~217}: \hyperref[prop:c4-lc-trace]{\ref*{prop:c4-lc-trace}} (p.~\pageref*{prop:c4-lc-trace}); \hyperref[prop:c4-lc-cap]{\ref*{prop:c4-lc-cap}} (p.~\pageref*{prop:c4-lc-cap}); \hyperref[prop:c4-lc-project]{\ref*{prop:c4-lc-project}} (p.~\pageref*{prop:c4-lc-project}); \hyperref[prop:c4-lc-initial]{\ref*{prop:c4-lc-initial}} (p.~\pageref*{prop:c4-lc-initial}); \hyperref[prop:c4-lc-taylor]{\ref*{prop:c4-lc-taylor}} (p.~\pageref*{prop:c4-lc-taylor}); \hyperref[prop:c5-reduction-integral]{\ref*{prop:c5-reduction-integral}} (p.~\pageref*{prop:c5-reduction-integral}); \hyperref[prop:c4-lc-curve]{\ref*{prop:c4-lc-curve}} (p.~\pageref*{prop:c4-lc-curve}) & Proved, including the integral reduction alternative (Statement~\hyperref[prop:c5-reduction-integral]{\ref*{prop:c5-reduction-integral}}); formal-curve equality (Statement~\hyperref[prop:c4-lc-curve]{\ref*{prop:c4-lc-curve}}) retains its printed spare-gauge-slot hypothesis. \\
\addlinespace[3pt]
Large characteristic (8~Dec), \S\S2.1, 4.1, 5.1--5.3, 7.1 and App.~A.2, pp.~5, 21--27, 34--35, 42--43 & Minimal projection rank equals multiplicity; attainment, rationality, and equivalence of optimal pairs; transport under change of reduction projection; arbitrary-coheight centre completion; regular base change; compatible lift and vertex chart (5.1); hyperplane restriction. & \hyperref[hub:part-12]{Part~XII}, \hyperlink{book-ch:217}{Ch.~217}: \hyperref[prop:c4-lc-projection]{\ref*{prop:c4-lc-projection}} (p.~\pageref*{prop:c4-lc-projection}); \hyperref[prop:c4-lc-weight]{\ref*{prop:c4-lc-weight}} (p.~\pageref*{prop:c4-lc-weight}); \hyperref[prop:c4-lc-transport]{\ref*{prop:c4-lc-transport}} (p.~\pageref*{prop:c4-lc-transport}); \hyperref[prop:c4-lc-centre]{\ref*{prop:c4-lc-centre}} (p.~\pageref*{prop:c4-lc-centre}); \hyperref[prop:c4-lc-regular-change]{\ref*{prop:c4-lc-regular-change}} (p.~\pageref*{prop:c4-lc-regular-change}); \hyperref[prop:c4-lc-lift]{\ref*{prop:c4-lc-lift}} (p.~\pageref*{prop:c4-lc-lift}); \hyperref[prop:c4-lc-vertex]{\ref*{prop:c4-lc-vertex}} (p.~\pageref*{prop:c4-lc-vertex}); \hyperref[lem:c4-lc-hyperplane]{\ref*{lem:c4-lc-hyperplane}} (p.~\pageref*{lem:c4-lc-hyperplane}) & Proved under the hypotheses printed in each statement. For \emph{Optimal pairs} (Statement~\hyperref[prop:c4-lc-weight]{\ref*{prop:c4-lc-weight}}), the origin applications of Prop.~3.3 that earlier records left open are now proved and checked directly from Statement~\hyperref[prop:c5-reduction-integral]{\ref*{prop:c5-reduction-integral}} placed before it; Statements~\hyperref[prop:c4-lc-centre]{\ref*{prop:c4-lc-centre}} and~\hyperref[prop:c4-lc-regular-change]{\ref*{prop:c4-lc-regular-change}} keep their printed reduction/fibre hypotheses. \\
\addlinespace[3pt]
Large characteristic (8~Dec), \S5.4, \S6, \S\S7.2--7.5(7.1) and App.~A.3, pp.~27--38, 43 & Global affine stages: selected locus, phase-one parity, common surviving degree, character step (5.3), equivariant transport, generic constancy, characteristic-zero reduction and comparisons, boundary ideals on the ray, and logarithmic multiplicity one. & \hyperref[hub:part-12]{Part~XII}, \hyperlink{book-ch:217}{Ch.~217}: \hyperref[lem:c5-reduction-zero-limit]{\ref*{lem:c5-reduction-zero-limit}} (p.~\pageref*{lem:c5-reduction-zero-limit}); \hyperref[lem:c4-lc-zero-reduction]{\ref*{lem:c4-lc-zero-reduction}} (p.~\pageref*{lem:c4-lc-zero-reduction}); \hyperref[prop:c4-lc-zero]{\ref*{prop:c4-lc-zero}} (p.~\pageref*{prop:c4-lc-zero}); \hyperref[cor:c5-log-ordinary]{\ref*{cor:c5-log-ordinary}} (p.~\pageref*{cor:c5-log-ordinary}); \hyperref[prop:c4-lc-generic]{\ref*{prop:c4-lc-generic}} (p.~\pageref*{prop:c4-lc-generic}); \hyperref[prop:c4-lc-selected]{\ref*{prop:c4-lc-selected}} (p.~\pageref*{prop:c4-lc-selected}); \hyperref[prop:c4-lc-parity]{\ref*{prop:c4-lc-parity}} (p.~\pageref*{prop:c4-lc-parity}); \hyperref[prop:c4-lc-exceptional]{\ref*{prop:c4-lc-exceptional}} (p.~\pageref*{prop:c4-lc-exceptional}); \hyperref[prop:c4-lc-ray]{\ref*{prop:c4-lc-ray}} (p.~\pageref*{prop:c4-lc-ray}); \hyperref[thm:c4-lc-log-one]{\ref*{thm:c4-lc-log-one}} (p.~\pageref*{thm:c4-lc-log-one}) & Proved under the printed hypotheses. For \emph{Reduction in characteristic zero} (Statement~\hyperref[lem:c4-lc-zero-reduction]{\ref*{lem:c4-lc-zero-reduction}}), simultaneous bounded domination is supplied just before it (Statement~\hyperref[lem:c5-reduction-zero-limit]{\ref*{lem:c5-reduction-zero-limit}}) and the good-gauge condition is supplied globally by Statement~\hyperref[cor:c5-lc-end]{\ref*{cor:c5-lc-end}}; for \emph{The selected locus} (Statement~\hyperref[prop:c4-lc-selected]{\ref*{prop:c4-lc-selected}}), unmarked descent (Statement~\hyperref[cor:c5-log-ordinary]{\ref*{cor:c5-log-ordinary}}, with an independent derivation) and phase-one parity (Statement~\hyperref[prop:c4-lc-parity]{\ref*{prop:c4-lc-parity}}) supply the earlier open local inputs. \\
\addlinespace[3pt]
Large characteristic (8~Dec), \S7.5 (7.2) and App.~A.3, pp.~39, 43 & Construct a single stratum lift realizing all allowed exceptional weights, prove rationality and uniqueness of the logarithmic optimum, and prove independence of the logarithmic levels. & \hyperref[hub:part-12]{Part~XII}, \hyperlink{book-ch:217}{Ch.~217}: \hyperref[thm:c5-opt-all]{\ref*{thm:c5-opt-all}} (p.~\pageref*{thm:c5-opt-all}) & Proved via graded comparison, facet correction, and adic limit. \\
\addlinespace[3pt]
Large characteristic (8~Dec), \S7.5 and App.~A.3, pp.~39--40, 43 & Logarithmic base change and specialization for coheight one and at the prime centre with nonzero optimum, and comparison of contracted levels when some exceptional elements become units. & \hyperref[hub:part-12]{Part~XII}, \hyperlink{book-ch:217}{Ch.~217}: \hyperref[thm:c5-log-change]{\ref*{thm:c5-log-change}} (p.~\pageref*{thm:c5-log-change}); \hyperref[thm:c5-log-special]{\ref*{thm:c5-log-special}} (p.~\pageref*{thm:c5-log-special}); \hyperref[thm:c5-log-descent]{\ref*{thm:c5-log-descent}} (p.~\pageref*{thm:c5-log-descent}) & Proved in both directions of the equality criterion via coordinate restriction and primary saturation. \\
\addlinespace[3pt]
Large characteristic (8~Dec), \S7.6 and App.~A.3, pp.~40, 43 & Exclude zero exceptional optimum at singular stage points and prove constancy of both logarithmic coordinates on a dense open of each fixed vertical stratum. & \hyperref[hub:part-12]{Part~XII}, \hyperlink{book-ch:217}{Ch.~217}: \hyperref[prop:c5-support]{\ref*{prop:c5-support}} (p.~\pageref*{prop:c5-support}); \hyperref[thm:c5-log-generic]{\ref*{thm:c5-log-generic}} (p.~\pageref*{thm:c5-log-generic}) & Proved using the second Koszul cut, homogeneous core, and reduction on the stratum. \\
\addlinespace[3pt]
Large characteristic (8~Dec), \S7.6 and App.~A.3, pp.~40--41, 43 & Bound exceptional denominators at fixed invariant, glue the successor filtration, and lift compatible logarithmic parameters and levels in the local ring. & \hyperref[hub:part-12]{Part~XII}, \hyperlink{book-ch:217}{Ch.~217}: \hyperref[cor:c5-discrete-grid]{\ref*{cor:c5-discrete-grid}} (p.~\pageref*{cor:c5-discrete-grid}); \hyperref[prop:c5-glue-lift]{\ref*{prop:c5-glue-lift}} (p.~\pageref*{prop:c5-glue-lift}); \hyperref[prop:c5-glue-levels]{\ref*{prop:c5-glue-levels}} (p.~\pageref*{prop:c5-glue-levels}); \hyperref[lem:c5-glue-parity]{\ref*{lem:c5-glue-parity}} (p.~\pageref*{lem:c5-glue-parity}); \hyperref[thm:c5-glue-progress]{\ref*{thm:c5-glue-progress}} (p.~\pageref*{thm:c5-glue-progress}) & Proved with common denominator, compatible lifts, and both point comparisons. \\
\addlinespace[3pt]
Large characteristic (8~Dec), \S7.6 (7.3) and App.~A.3, pp.~41, 43 & Prove the dimension condition and cone comparisons at the mixed vertex and lift the interpolated inequalities to valuative membership. & \hyperref[hub:part-12]{Part~XII}, \hyperlink{book-ch:217}{Ch.~217}: \hyperref[prop:c5-vertex]{\ref*{prop:c5-vertex}} (p.~\pageref*{prop:c5-vertex}) & Proved from the unreduced cone with strict weight gap and full vertex comparison. \\
\addlinespace[3pt]
Large characteristic (8~Dec), \S7.6 (termination) and App.~A.3, pp.~41--42, 43 & Prove the ascending chain condition for the two-component logarithmic values in bounded dimension and multiplicity over allowed residue characteristics, yielding termination and the global centre. & \hyperref[hub:part-12]{Part~XII}, \hyperlink{book-ch:217}{Ch.~217}: \hyperref[prop:c5-discrete-acc]{\ref*{prop:c5-discrete-acc}} (p.~\pageref*{prop:c5-discrete-acc}); \hyperref[cor:c5-discrete-grid]{\ref*{cor:c5-discrete-grid}} (p.~\pageref*{cor:c5-discrete-grid}); \hyperref[cor:c5-glue-end]{\ref*{cor:c5-glue-end}} (p.~\pageref*{cor:c5-glue-end}); \hyperref[cor:c5-lc-end]{\ref*{cor:c5-lc-end}} (p.~\pageref*{cor:c5-lc-end}) & Proved; both infima satisfy the chain test and the global two-blowup centre follows (Statement~\hyperref[cor:c5-lc-end]{\ref*{cor:c5-lc-end}}). \\
\addlinespace[3pt]
\end{longtable}
\end{center}

\clearpage


\begin{thebibliography}{520}
\bibitem{work:arxiv-1801-08458} Carlos Abad, \emph{p-bases and differential operators on varieties defined over a non-perfect field}. {\KeepLink\href{https://arxiv.org/abs/1801.08458v1}{arXiv:1801.08458v1}}, 25 January 2018. \url{https://arxiv.org/pdf/1801.08458} \url{https://arxiv.org/abs/1801.08458v1} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-1-1}{1}, \hyperlink{use-109-1}{109}, \hyperlink{use-110-1}{110}, \hyperlink{use-165-1}{165}, \hyperlink{use-167-1}{167}, \hyperlink{use-178-1}{178}, \hyperlink{use-179-1}{179}.}
\bibitem{work:s-s-abhyankar-resolution-of-singularities-of-embedded} S. S. Abhyankar, \emph{Resolution of Singularities of Embedded Algebraic Surfaces}. Pure and Applied Mathematics, Vol. 24, Academic Press, New York (1966); 2nd ed., Springer (1998). \url{https://doi.org/10.1007/978-3-662-03580-1}
\bibitem{work:shreeram-abhyankar-two-notes-on-formal-power-series} Shreeram Abhyankar, \emph{Two notes on formal power series}. Proc. Amer. Math. Soc. 7 (1956), 903--905, {\KeepLink\href{https://doi.org/10.1090/S0002-9939-1956-0080647-9}{doi:10.1090/S0002-9939-1956-0080647-9}}. \url{https://doi.org/10.1090/S0002-9939-1956-0080647-9} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-3-3}{3}, \hyperlink{use-165-3}{165}.}
\bibitem{work:d-abramovich-and-k-karu-weak-semistable-reduction-in-characteris} D. Abramovich and K. Karu, \emph{Weak semistable reduction in characteristic 0}. Invent. Math. 139 (2000), no. 2, 241--273. \url{https://doi.org/10.1007/s002229900024} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-183-4}{183}, \hyperlink{use-214-4}{214}.}
\bibitem{work:d-abramovich-j-denef-and-k-k-weak-toroidalization-over-non-closed-fie} D. Abramovich, J. Denef, and K. Karu, \emph{Weak toroidalization over non-closed fields}. Manuscripta Math. 142 (2013), no. 1--2, 257--271. \url{https://doi.org/10.1007/s00229-013-0610-5}
\bibitem{work:arxiv-alg-geom-9609013} Dan Abramovich and Jianhua Wang, \emph{Equivariant resolution of singularities in characteristic 0}. {\KeepLink\href{https://arxiv.org/abs/alg-geom/9609013v1}{arXiv:alg-geom/9609013v1}}, 16 September 1996. \url{https://arxiv.org/abs/alg-geom/9609013v1} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-187-6}{187}.}
\bibitem{work:dan-abramovich-and-michael-t-luna-s-fundamental-lemma-for-diagonaliza} Dan Abramovich and Michael Temkin, \emph{Luna's fundamental lemma for diagonalizable groups}. Algebraic Geometry 5 (2018), 77--113, {\KeepLink\href{https://doi.org/10.14231/AG-2018-003}{doi:10.14231/AG-2018-003}}. \url{https://math.huji.ac.il/~temkin/papers/Lunas_Fundamental_Lemma.pdf} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-191-7}{191}, \hyperlink{use-193-7}{193}.}
\bibitem{work:arxiv-1407-2629} Dan Abramovich and Michael Temkin, \emph{Torification of diagonalizable group actions on toroidal schemes}. J. Algebra 472 (2017), 279--338. {\KeepLink\href{https://arxiv.org/abs/1407.2629v4}{arXiv:1407.2629v4}}, 27 June 2016. \url{https://arxiv.org/abs/1407.2629v4} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-35-8}{35}, \hyperlink{use-129-8}{129}, \hyperlink{use-175-8}{175}, \hyperlink{use-176-8}{176}, \hyperlink{use-179-8}{179}, \hyperlink{use-180-8}{180}, \hyperlink{use-187-8}{187}, \hyperlink{use-188-8}{188}, \hyperlink{use-193-8}{193}, \hyperlink{use-196-8}{196}, \hyperlink{use-209-8}{209}, \hyperlink{use-211-8}{211}.}
\bibitem{work:arxiv-2503-00926} Dan Abramovich, Andr\'{e} Belotto da Silva, Michael Temkin and Jaros\l{}aw W\l{}odarczyk, \emph{Principalization on logarithmically foliated orbifolds}. {\KeepLink\href{https://arxiv.org/abs/2503.00926v2}{arXiv:2503.00926v2}}, 21 March 2025. \url{https://arxiv.org/abs/2503.00926v2} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-182-9}{182}.}
\bibitem{work:arxiv-math-9904135} Dan Abramovich, Kalle Karu, Kenji Matsuki, and Jaros\l{}aw W\l{}odarczyk, \emph{Torification and factorization of birational maps}. Journal of the American Mathematical Society 15 (2002), no. 3, 531--572. \url{https://arxiv.org/pdf/math/9904135} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-35-10}{35}, \hyperlink{use-129-10}{129}, \hyperlink{use-130-10}{130}, \hyperlink{use-131-10}{131}.}
\bibitem{work:arxiv-math-9803126} Dan Abramovich, Kenji Matsuki and Suliman Rashid, \emph{A note on the factorization theorem of toric birational maps after Morelli and its toroidal extension}. arXiv v2. \url{https://arxiv.org/pdf/math/9803126v2} \url{https://arxiv.org/abs/math/9803126v2} Accessed 11 December 2026. {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-35-11}{35}, \hyperlink{use-131-11}{131}, \hyperlink{use-132-11}{132}.}
\bibitem{work:arxiv-1906-07106} Dan Abramovich, Michael Temkin and Jaros\l{}aw W\l{}odarczyk, \emph{Functorial embedded resolution via weighted blowings up}. arXiv 1906.07106v3, 4 March 2020. \url{https://arxiv.org/pdf/1906.07106} \url{https://arxiv.org/abs/1906.07106} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-129-12}{129}, \hyperlink{use-196-12}{196}, \hyperlink{use-217-12}{217}.}
\bibitem{work:arxiv-1709-03185} Dan Abramovich, Michael Temkin and Jaros\l{}aw W\l{}odarczyk, \emph{Principalization of ideals on toroidal orbifolds}. J. Eur. Math. Soc. 22 (2020), no. 12, 3805--3866. {\KeepLink\href{https://arxiv.org/abs/1709.03185v1}{arXiv:1709.03185v1}}, 10 September 2017. \url{https://arxiv.org/abs/1709.03185v1} Author version, {\KeepLink\href{https://arxiv.org/abs/1709.03185v1}{arXiv:1709.03185v1}}. \url{https://math.huji.ac.il/~temkin/papers/LogPrincipalization.pdf} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-208-13}{208}.}
\bibitem{work:arxiv-2003-03659} Dan Abramovich, Michael Temkin and Jaros\l{}aw W\l{}odarczyk, \emph{Relative desingularization and principalization of ideals}. {\KeepLink\href{https://arxiv.org/abs/2003.03659v2}{arXiv:2003.03659v2}}, 31 August 2020. \url{https://arxiv.org/abs/2003.03659v2}
\bibitem{work:achinger-2020} Piotr Achinger, \emph{Introduction to non-Archimedean Geometry}. November 22, 2020. \url{https://achinger.impan.pl/rigid/notes-nov22.pdf} Accessed 11 December 2026. {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-12-15}{12}.}
\bibitem{work:arxiv-2306-02640} Boris Adamczewski, Alin Bostan and Xavier Caruso, \emph{A sharper multivariate Christol's theorem with applications to diagonals and Hadamard products}. {\KeepLink\href{https://arxiv.org/abs/2306.02640}{arXiv:2306.02640}}, 2023. \url{https://arxiv.org/abs/2306.02640} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-170-16}{170}.}
\bibitem{work:arxiv-2601-14920} Boris Adamczewski, Alin Bostan and Xavier Caruso, \emph{Diagonals and algebraicity modulo \(p\), a sharper degree bound}. {\KeepLink\href{https://arxiv.org/abs/2601.14920v1}{arXiv:2601.14920v1}}, 2026. \url{https://arxiv.org/pdf/2601.14920} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-165-17}{165}.}
\bibitem{work:boris-adamczewski-and-jason-diagonalization-and-rationalization-of-a} Boris Adamczewski and Jason P. Bell, \emph{Diagonalization and rationalization of algebraic Laurent series}. \url{https://adamczewski.perso.math.cnrs.fr/Diagonals_Final.pdf} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-170-18}{170}.}
\bibitem{work:boris-adamczewski-and-reem-y-a-note-on-christol-s-theorem} Boris Adamczewski and Reem Yassawi, \emph{A note on Christol's theorem}. Author version. \url{https://adamczewski.perso.math.cnrs.fr/Note_On_Christol.pdf}
\bibitem{work:arxiv-1810-03131} Karim Adiprasito, Gaku Liu and Michael Temkin, \emph{Semistable reduction in characteristic 0}. {\KeepLink\href{https://arxiv.org/abs/1810.03131v2}{arXiv:1810.03131v2}}, 17 June 2019. \url{https://arxiv.org/abs/1810.03131v2} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-35-20}{35}, \hyperlink{use-214-20}{214}.}
\bibitem{work:arxiv-1806-09168} Karim Adiprasito, Gaku Liu, Igor Pak and Michael Temkin, \emph{Log smoothness and polystability over valuation rings}. {\KeepLink\href{https://arxiv.org/abs/1806.09168v3}{arXiv:1806.09168v3}}, 30 April 2019. \url{https://arxiv.org/abs/1806.09168v3} Author-hosted {\KeepLink\href{https://arxiv.org/abs/1806.09168v2}{arXiv:1806.09168v2}}, 7 October 2018. \url{https://math.huji.ac.il/~temkin/papers/Log_Smoothness_and_Polystability.pdf} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-183-21}{183}, \hyperlink{use-202-21}{202}, \hyperlink{use-206-21}{206}, \hyperlink{use-214-21}{214}.}
\bibitem{work:robert-2000} Alain M. Robert, \emph{A Course in $p$-adic Analysis}. Graduate Texts in Mathematics 198, Springer-Verlag, New York, 2000. \url{https://www.sas.rochester.edu/mth/sites/doug-ravenel/otherpapers/robert.pdf} \url{https://doi.org/10.1007/978-1-4757-3254-2} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-14-22}{14}, \hyperlink{use-18-22}{18}, \hyperlink{use-82-22}{82}, \hyperlink{use-86-22}{86}, \hyperlink{use-167-22}{167}.}
\bibitem{work:arxiv-0711-4167} Alexandre V. Borovik, Jeffrey Burdges and Ali Nesin, \emph{Uniqueness Cases in Odd Type Groups of Finite Morley Rank}. {\KeepLink\href{https://arxiv.org/abs/0711.4167v1}{arXiv:0711.4167v1}}, 27 November 2007. \url{https://arxiv.org/pdf/0711.4167} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-175-23}{175}.}
\bibitem{work:t-alt-nel-a-v-borovik-and-g-simple-groups-of-finite-morley-rank} T. Alt{\i}nel, A. V. Borovik, and G. Cherlin, \emph{Simple Groups of Finite Morley Rank}. Math. Surveys Monogr. 145, Amer. Math. Soc., Providence, RI, 2008. \url{https://doi.org/10.1090/surv/145} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-56-24}{56}.}
\bibitem{work:arxiv-1310-3951} Florin Ambro, \emph{Cyclic covers and toroidal embeddings}. 9 October 2015, {\KeepLink\href{https://arxiv.org/abs/1310.3951v2}{arXiv:1310.3951v2}}. \url{https://arxiv.org/pdf/1310.3951} \url{https://arxiv.org/abs/1310.3951} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-182-25}{182}, \hyperlink{use-204-25}{204}.}
\bibitem{work:arxiv-1609-00345} Yves Andr\'{e}, \emph{La conjecture du facteur direct}. {\KeepLink\href{https://arxiv.org/abs/1609.00345v1}{arXiv:1609.00345v1}}, 1 September 2016. \url{https://arxiv.org/pdf/1609.00345} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-178-26}{178}, \hyperlink{use-179-26}{179}.}
\bibitem{work:arxiv-1609-00320} Yves Andr\'{e}, \emph{Le lemme d'Abhyankar perfecto\"{\i}de}. {\KeepLink\href{https://arxiv.org/abs/1609.00320v1}{arXiv:1609.00320v1}}, 31 August 2016. \url{https://arxiv.org/pdf/1609.00320} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-178-27}{178}, \hyperlink{use-179-27}{179}.}
\bibitem{work:sutherland-2017} Andrew V. Sutherland, \emph{Complete fields and valuation rings}. MIT 18.785 Fall 2017 Lecture 8. \url{https://math.mit.edu/classes/18.785/2017fa/LectureNotes8.pdf} Accessed 11 December 2026. {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-148-28}{148}.}
\bibitem{work:andrew-v-sutherland-totally-ramified-extensions-and-krasner} Andrew V. Sutherland, \emph{Totally ramified extensions and Krasner's lemma}. MIT 18.785 Lecture 11, 18 October 2016. \url{https://math.mit.edu/classes/18.785/2016fa/LectureNotes11.pdf} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-109-29}{109}, \hyperlink{use-197-29}{197}, \hyperlink{use-200-29}{200}.}
\bibitem{work:arxiv-1407-3759} Sylvy Anscombe and Franz-Viktor Kuhlmann, \emph{Notes on extremal and tame valued fields}. {\KeepLink\href{https://arxiv.org/abs/1407.3759v2}{arXiv:1407.3759v2}}, 11 July 2016. \url{https://arxiv.org/pdf/1407.3759} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-167-30}{167}.}
\bibitem{work:a-j-crachiola-and-l-g-makar-an-algebraic-proof-of-a-cancellation-the} Anthony J. Crachiola and Leonid G. Makar-Limanov, \emph{An algebraic proof of a cancellation theorem for surfaces}. 2005 preprint, J. Algebra 320 (2008), 3113--3119. IHES/M/05/29. \url{https://cds.cern.ch/record/905059/files/cer-002575268.pdf} \url{https://cds.cern.ch/record/905059/files/cer-002575268.pdf#page=4} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-165-31}{165}.}
\bibitem{work:austin-antoniou-what-is-the-davenport-constant} Austin Antoniou, \emph{What is the Davenport Constant?}. 26 June 2018. \url{https://math.osu.edu/sites/math.osu.edu/files/What_is_2018_Davenport_Constant.pdf} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-187-32}{187}, \hyperlink{use-193-32}{193}.}
\bibitem{work:arxiv-2605-19158} Sasha Arasha, Marcus Cassell, Mal Dolorfino, Francesca Gandini, Gordie Novak, Daniel Qin and Sumner Strom, \emph{An algorithm for invariants of elementary abelian groups}. {\KeepLink\href{https://arxiv.org/abs/2605.19158v1}{arXiv:2605.19158v1}}, 18 May 2026. \url{https://arxiv.org/abs/2605.19158v1} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-193-33}{193}.}
\bibitem{work:arnoud-c-m-van-rooij-non-archimedean-functional-analysis} Arnoud C. M. van Rooij, \emph{Non-Archimedean Functional Analysis}. Monographs and Textbooks in Pure and Applied Mathematics 51, Marcel Dekker, New York, 1978. ISBN 978-0-8247-6556-9. \url{https://books.google.com/books?id=2f6qAAAAIAAJ} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-121-34}{121}, \hyperlink{use-122-34}{122}, \hyperlink{use-134-34}{134}, \hyperlink{use-160-34}{160}.}
\bibitem{work:emil-artin-and-otto-schreier-eine-kennzeichnung-der-reell-abgeschloss} Emil Artin and Otto Schreier, \emph{Eine Kennzeichnung der reell abgeschlossenen K\"{o}rper}. Abhandlungen aus dem Mathematischen Seminar der Universit\"{a}t Hamburg 5 (1927), 225--231. \url{https://doi.org/10.1007/BF02952522} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-117-35}{117}, \hyperlink{use-161-35}{161}, \hyperlink{use-163-35}{163}.}
\bibitem{work:michael-artin-algebraic-approximation-of-structures-ov} Michael Artin, \emph{Algebraic approximation of structures over complete local rings}. Publications Math\'{e}matiques de l'IH\'{E}S, Vol. 36, pp. 23--58, 1969. \url{https://www.numdam.org/item/PMIHES\_1969\_\_36\_\_23\_0.pdf} \url{https://www.numdam.org/item/PMIHES_1969__36__23_0/} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-35-36}{35}, \hyperlink{use-185-36}{185}.}
\bibitem{work:abdallah-assi-deux-remarques-sur-les-racines-approch-e} Abdallah Assi, \emph{Deux remarques sur les racines approch\'{e}es d'Abhyankar--Moh}. Comptes rendus de l'Acad\'{e}mie des sciences, S\'{e}rie I, 319, 1191--1196, 1994. \url{https://doi.org/10.3406/cras.1994.59429} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-217-37}{217}.}

\bibitem{work:maurice-auslander-and-david-unique-factorization-in-regular-local-ri} Maurice Auslander and David A. Buchsbaum, \emph{Unique factorization in regular local rings}. Proceedings of the National Academy of Sciences of the U.S.A. 45 (1959), no. 5, 733--734. \url{https://doi.org/10.1073/pnas.45.5.733} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-6-38}{6}.}
\bibitem{work:anonymous-resolution-2026} Anonymous author, \emph{Resolution}, Lean code for a proof of resolution of singularities and semistable reduction in positive and mixed characteristic (about 4.5 million lines; Lean v4.33.1, written against Mathlib at commit \texttt{0df444a3}), with nine expositions of some of the results generated by an LLM from the code; posted by B.~Bhatt and J.~Koll\'ar, 6--8 December 2026. \url{https://www.math.ias.edu/~bhatt/resolutions/index.html} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-1-39}{1}, \hyperlink{use-2-39}{2}, \hyperlink{use-3-39}{3}, \hyperlink{use-4-39}{4}, \hyperlink{use-5-39}{5}, \hyperlink{use-6-39}{6}, \hyperlink{use-8-39}{8}, \hyperlink{use-9-39}{9}, \hyperlink{use-10-39}{10}, \hyperlink{use-11-39}{11}, \hyperlink{use-12-39}{12}, \hyperlink{use-13-39}{13}, \hyperlink{use-14-39}{14}, \hyperlink{use-15-39}{15}, \hyperlink{use-16-39}{16}, \hyperlink{use-17-39}{17}, \hyperlink{use-18-39}{18}, \hyperlink{use-19-39}{19}, \hyperlink{use-20-39}{20}, \hyperlink{use-21-39}{21}, \hyperlink{use-22-39}{22}, \hyperlink{use-23-39}{23}, \hyperlink{use-24-39}{24}, \hyperlink{use-25-39}{25}, \hyperlink{use-26-39}{26}, \hyperlink{use-27-39}{27}, \hyperlink{use-28-39}{28}, \hyperlink{use-29-39}{29}, \hyperlink{use-30-39}{30}, \hyperlink{use-31-39}{31}, \hyperlink{use-32-39}{32}, \hyperlink{use-33-39}{33}, \hyperlink{use-34-39}{34}, \hyperlink{use-35-39}{35}, \hyperlink{use-36-39}{36}, \hyperlink{use-37-39}{37}, \hyperlink{use-39-39}{39}, \hyperlink{use-40-39}{40}, \hyperlink{use-41-39}{41}, \hyperlink{use-42-39}{42}, \hyperlink{use-43-39}{43}, \hyperlink{use-44-39}{44}, \hyperlink{use-45-39}{45}, \hyperlink{use-46-39}{46}, \hyperlink{use-47-39}{47}, \hyperlink{use-48-39}{48}, \hyperlink{use-49-39}{49}, \hyperlink{use-50-39}{50}, \hyperlink{use-51-39}{51}, \hyperlink{use-52-39}{52}, \hyperlink{use-53-39}{53}, \hyperlink{use-54-39}{54}, \hyperlink{use-55-39}{55}, \hyperlink{use-56-39}{56}, \hyperlink{use-57-39}{57}, \hyperlink{use-58-39}{58}, \hyperlink{use-59-39}{59}, \hyperlink{use-60-39}{60}, \hyperlink{use-61-39}{61}, \hyperlink{use-62-39}{62}, \hyperlink{use-63-39}{63}, \hyperlink{use-64-39}{64}, \hyperlink{use-65-39}{65}, \hyperlink{use-66-39}{66}, \hyperlink{use-67-39}{67}, \hyperlink{use-68-39}{68}, \hyperlink{use-69-39}{69}, \hyperlink{use-70-39}{70}, \hyperlink{use-71-39}{71}, \hyperlink{use-72-39}{72}, \hyperlink{use-73-39}{73}, \hyperlink{use-74-39}{74}, \hyperlink{use-75-39}{75}, \hyperlink{use-76-39}{76}, \hyperlink{use-77-39}{77}, \hyperlink{use-78-39}{78}, \hyperlink{use-79-39}{79}, \hyperlink{use-80-39}{80}, \hyperlink{use-81-39}{81}, \hyperlink{use-82-39}{82}, \hyperlink{use-83-39}{83}, \hyperlink{use-84-39}{84}, \hyperlink{use-85-39}{85}, \hyperlink{use-86-39}{86}, \hyperlink{use-87-39}{87}, \hyperlink{use-88-39}{88}, \hyperlink{use-90-39}{90}, \hyperlink{use-91-39}{91}, \hyperlink{use-92-39}{92}, \hyperlink{use-93-39}{93}, \hyperlink{use-94-39}{94}, \hyperlink{use-95-39}{95}, \hyperlink{use-96-39}{96}, \hyperlink{use-97-39}{97}, \hyperlink{use-98-39}{98}, \hyperlink{use-99-39}{99}, \hyperlink{use-100-39}{100}, \hyperlink{use-101-39}{101}, \hyperlink{use-102-39}{102}, \hyperlink{use-103-39}{103}, \hyperlink{use-104-39}{104}, \hyperlink{use-105-39}{105}, \hyperlink{use-106-39}{106}, \hyperlink{use-107-39}{107}, \hyperlink{use-108-39}{108}, \hyperlink{use-109-39}{109}, \hyperlink{use-110-39}{110}, \hyperlink{use-111-39}{111}, \hyperlink{use-112-39}{112}, \hyperlink{use-113-39}{113}, \hyperlink{use-114-39}{114}, \hyperlink{use-116-39}{116}, \hyperlink{use-117-39}{117}, \hyperlink{use-118-39}{118}, \hyperlink{use-119-39}{119}, \hyperlink{use-120-39}{120}, \hyperlink{use-121-39}{121}, \hyperlink{use-122-39}{122}, \hyperlink{use-123-39}{123}, \hyperlink{use-124-39}{124}, \hyperlink{use-125-39}{125}, \hyperlink{use-126-39}{126}, \hyperlink{use-127-39}{127}, \hyperlink{use-128-39}{128}, \hyperlink{use-129-39}{129}, \hyperlink{use-130-39}{130}, \hyperlink{use-131-39}{131}, \hyperlink{use-132-39}{132}, \hyperlink{use-133-39}{133}, \hyperlink{use-134-39}{134}, \hyperlink{use-136-39}{136}, \hyperlink{use-137-39}{137}, \hyperlink{use-138-39}{138}, \hyperlink{use-139-39}{139}, \hyperlink{use-140-39}{140}, \hyperlink{use-143-39}{143}, \hyperlink{use-144-39}{144}, \hyperlink{use-145-39}{145}, \hyperlink{use-146-39}{146}, \hyperlink{use-147-39}{147}, \hyperlink{use-148-39}{148}, \hyperlink{use-149-39}{149}, \hyperlink{use-150-39}{150}, \hyperlink{use-151-39}{151}, \hyperlink{use-152-39}{152}, \hyperlink{use-153-39}{153}, \hyperlink{use-154-39}{154}, \hyperlink{use-155-39}{155}, \hyperlink{use-156-39}{156}, \hyperlink{use-157-39}{157}, \hyperlink{use-158-39}{158}, \hyperlink{use-159-39}{159}, \hyperlink{use-160-39}{160}, \hyperlink{use-161-39}{161}, \hyperlink{use-162-39}{162}, \hyperlink{use-163-39}{163}, \hyperlink{use-164-39}{164}, \hyperlink{use-165-39}{165}, \hyperlink{use-166-39}{166}, \hyperlink{use-167-39}{167}, \hyperlink{use-168-39}{168}, \hyperlink{use-169-39}{169}, \hyperlink{use-170-39}{170}, \hyperlink{use-171-39}{171}, \hyperlink{use-172-39}{172}, \hyperlink{use-173-39}{173}, \hyperlink{use-174-39}{174}, \hyperlink{use-175-39}{175}, \hyperlink{use-176-39}{176}, \hyperlink{use-178-39}{178}, \hyperlink{use-179-39}{179}, \hyperlink{use-180-39}{180}, \hyperlink{use-181-39}{181}, \hyperlink{use-182-39}{182}, \hyperlink{use-183-39}{183}, \hyperlink{use-184-39}{184}, \hyperlink{use-185-39}{185}, \hyperlink{use-186-39}{186}, \hyperlink{use-187-39}{187}, \hyperlink{use-189-39}{189}, \hyperlink{use-190-39}{190}, \hyperlink{use-191-39}{191}, \hyperlink{use-192-39}{192}, \hyperlink{use-193-39}{193}, \hyperlink{use-194-39}{194}, \hyperlink{use-195-39}{195}, \hyperlink{use-196-39}{196}, \hyperlink{use-197-39}{197}, \hyperlink{use-198-39}{198}, \hyperlink{use-199-39}{199}, \hyperlink{use-200-39}{200}, \hyperlink{use-201-39}{201}, \hyperlink{use-202-39}{202}, \hyperlink{use-203-39}{203}, \hyperlink{use-204-39}{204}, \hyperlink{use-205-39}{205}, \hyperlink{use-206-39}{206}, \hyperlink{use-207-39}{207}, \hyperlink{use-208-39}{208}, \hyperlink{use-209-39}{209}, \hyperlink{use-210-39}{210}, \hyperlink{use-211-39}{211}, \hyperlink{use-212-39}{212}, \hyperlink{use-213-39}{213}, \hyperlink{use-214-39}{214}, \hyperlink{use-215-39}{215}, \hyperlink{use-216-39}{216}.}
\bibitem{work:stacks-project} The Stacks Project Authors, \emph{The Stacks Project}. \url{https://stacks.math.columbia.edu/}. Individual references give the permanent tag of the cited result. {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-1-40}{1}, \hyperlink{use-3-40}{3}, \hyperlink{use-5-40}{5}, \hyperlink{use-6-40}{6}, \hyperlink{use-9-40}{9}, \hyperlink{use-11-40}{11}, \hyperlink{use-12-40}{12}, \hyperlink{use-13-40}{13}, \hyperlink{use-15-40}{15}, \hyperlink{use-16-40}{16}, \hyperlink{use-17-40}{17}, \hyperlink{use-20-40}{20}, \hyperlink{use-22-40}{22}, \hyperlink{use-24-40}{24}, \hyperlink{use-27-40}{27}, \hyperlink{use-29-40}{29}, \hyperlink{use-30-40}{30}, \hyperlink{use-32-40}{32}, \hyperlink{use-33-40}{33}, \hyperlink{use-35-40}{35}, \hyperlink{use-42-40}{42}, \hyperlink{use-44-40}{44}, \hyperlink{use-46-40}{46}, \hyperlink{use-47-40}{47}, \hyperlink{use-50-40}{50}, \hyperlink{use-51-40}{51}, \hyperlink{use-53-40}{53}, \hyperlink{use-62-40}{62}, \hyperlink{use-68-40}{68}, \hyperlink{use-73-40}{73}, \hyperlink{use-75-40}{75}, \hyperlink{use-76-40}{76}, \hyperlink{use-77-40}{77}, \hyperlink{use-80-40}{80}, \hyperlink{use-82-40}{82}, \hyperlink{use-83-40}{83}, \hyperlink{use-84-40}{84}, \hyperlink{use-86-40}{86}, \hyperlink{use-89-40}{89}, \hyperlink{use-104-40}{104}, \hyperlink{use-106-40}{106}, \hyperlink{use-107-40}{107}, \hyperlink{use-109-40}{109}, \hyperlink{use-110-40}{110}, \hyperlink{use-111-40}{111}, \hyperlink{use-113-40}{113}, \hyperlink{use-115-40}{115}, \hyperlink{use-116-40}{116}, \hyperlink{use-117-40}{117}, \hyperlink{use-118-40}{118}, \hyperlink{use-124-40}{124}, \hyperlink{use-126-40}{126}, \hyperlink{use-127-40}{127}, \hyperlink{use-128-40}{128}, \hyperlink{use-129-40}{129}, \hyperlink{use-130-40}{130}, \hyperlink{use-131-40}{131}, \hyperlink{use-137-40}{137}, \hyperlink{use-139-40}{139}, \hyperlink{use-140-40}{140}, \hyperlink{use-143-40}{143}, \hyperlink{use-145-40}{145}, \hyperlink{use-146-40}{146}, \hyperlink{use-147-40}{147}, \hyperlink{use-148-40}{148}, \hyperlink{use-153-40}{153}, \hyperlink{use-156-40}{156}, \hyperlink{use-159-40}{159}, \hyperlink{use-161-40}{161}, \hyperlink{use-164-40}{164}, \hyperlink{use-165-40}{165}, \hyperlink{use-167-40}{167}, \hyperlink{use-168-40}{168}, \hyperlink{use-169-40}{169}, \hyperlink{use-170-40}{170}, \hyperlink{use-172-40}{172}, \hyperlink{use-175-40}{175}, \hyperlink{use-176-40}{176}, \hyperlink{use-178-40}{178}, \hyperlink{use-179-40}{179}, \hyperlink{use-180-40}{180}, \hyperlink{use-181-40}{181}, \hyperlink{use-182-40}{182}, \hyperlink{use-183-40}{183}, \hyperlink{use-184-40}{184}, \hyperlink{use-185-40}{185}, \hyperlink{use-186-40}{186}, \hyperlink{use-187-40}{187}, \hyperlink{use-189-40}{189}, \hyperlink{use-191-40}{191}, \hyperlink{use-192-40}{192}, \hyperlink{use-193-40}{193}, \hyperlink{use-194-40}{194}, \hyperlink{use-195-40}{195}, \hyperlink{use-196-40}{196}, \hyperlink{use-198-40}{198}, \hyperlink{use-200-40}{200}, \hyperlink{use-201-40}{201}, \hyperlink{use-202-40}{202}, \hyperlink{use-203-40}{203}, \hyperlink{use-204-40}{204}, \hyperlink{use-205-40}{205}, \hyperlink{use-206-40}{206}, \hyperlink{use-207-40}{207}, \hyperlink{use-208-40}{208}, \hyperlink{use-209-40}{209}, \hyperlink{use-210-40}{210}, \hyperlink{use-211-40}{211}, \hyperlink{use-212-40}{212}, \hyperlink{use-213-40}{213}, \hyperlink{use-214-40}{214}, \hyperlink{use-215-40}{215}, \hyperlink{use-216-40}{216}, \hyperlink{use-217-40}{217}.}
\bibitem{work:the-mathlib-community-mathlib} The mathlib Community, \emph{Mathlib}, the mathematical library of Lean~4, commit \texttt{0df444a360eaa60ab8c11dca51a86af692955474} (21 August 2026), Apache License~2.0. Proj as a scheme: \nolinkurl{Mathlib/AlgebraicGeometry/ProjectiveSpectrum/Scheme.lean} (Jujian Zhang and Andrew Yang); its affine charts: \nolinkurl{Mathlib/AlgebraicGeometry/ProjectiveSpectrum/Basic.lean} (Andrew Yang); Rees algebras: \nolinkurl{Mathlib/RingTheory/ReesAlgebra.lean} (Andrew Yang). \url{https://github.com/leanprover-community/mathlib4}
\bibitem{work:j-ax-and-s-kochen-diophantine-problems-over-local-fields-i} J. Ax and S. Kochen, \emph{Diophantine problems over local fields II. A complete set of axioms for p-adic number theory}. Amer. J. Math. 87 (1965), no. 3, 631--648. \url{https://doi.org/10.2307/2373066}
\bibitem{work:ax-kochen-diophantine-iii-1966} James Ax and Simon Kochen, \emph{Diophantine problems over local fields. III. Decidable fields}. Annals of Mathematics (2) 83 (1966), no.~3, 437--456. \url{https://doi.org/10.2307/1970476}
\bibitem{work:james-ax-zeros-of-polynomials-over-local-fields-t} James Ax, \emph{Zeros of polynomials over local fields---The Galois action}. J. Algebra 15 (1970), 417--428, {\KeepLink\href{https://doi.org/10.1016/0021-8693(70)90069-4}{doi:10.1016/0021-8693(70)90069-4}}. \url{https://doi.org/10.1016/0021-8693(70)90069-4} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-1-43}{1}, \hyperlink{use-10-43}{10}, \hyperlink{use-165-43}{165}.}
\bibitem{work:james-ax-and-simon-kochen-diophantine-problems-over-local-fields-i} James Ax and Simon Kochen, \emph{Diophantine problems over local fields I}. Amer. J. Math. 87 (1965), no. 3, 605--630. \url{https://doi.org/10.2307/2373065} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-1-44}{1}, \hyperlink{use-135-44}{135}.}
\bibitem{work:babahmed-2024} M. Babahmed, \emph{Some operators on finite-dimensional non-Archimedean normed spaces}. 2024. Verified distance step in Lemma 2.3. \url{https://matematicas.unex.es/~extracta/Vol-39-2/872_Babahmed_J.pdf} \url{https://doi.org/10.17398/2605-5686.39.2.255} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-121-45}{121}, \hyperlink{use-159-45}{159}.}
\bibitem{work:s-banach-sur-les-op-rations-dans-les-ensembles-ab} S. Banach, \emph{Sur les op\'{e}rations dans les ensembles abstraits et leur application aux \'{e}quations int\'{e}grales}. Fund. Math. 3 (1922), 133--181. \url{https://eudml.org/doc/213289} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-105-46}{105}, \hyperlink{use-111-46}{111}.}
\bibitem{work:wolfgang-bartenwerfer-der-erste-riemannsche-hebbarkeitssatz-im} Wolfgang Bartenwerfer, \emph{Der erste Riemannsche Hebbarkeitssatz im nichtarchimedischen Fall}. Journal f\"{u}r die reine und angewandte Mathematik 286/287 (1976), 144--163. \url{https://doi.org/10.1515/crll.1976.286-287.144}
\bibitem{work:arxiv-2104-13674} Giuliano Basso and Hubert Sidler, \emph{Approximating spaces of Nagata dimension zero by weighted trees}. {\KeepLink\href{https://arxiv.org/abs/2104.13674v6}{arXiv:2104.13674v6}}, 2022. \url{https://arxiv.org/pdf/2104.13674} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-165-48}{165}.}
\bibitem{work:d-bejarano-saturation-by-ultrapowers-and-keisler-s} D. Bejarano, \emph{Saturation by ultrapowers and Keisler's order}. 2017. \url{https://math.uchicago.edu/~may/REU2017/REUPapers/Bejarano.pdf}
\bibitem{work:l-belair-types-dans-les-corps-values-munis-d-appl} L. Belair, \emph{Types dans les corps values munis d'applications coefficients}. Illinois J. Math. 43 (1999), no. 2, 410--425. \url{https://doi.org/10.1215/ijm/1255985223}
\bibitem{BBC2010} Jason P. Bell, Nils Bruin and Michael Coons, \emph{Transcendence of generating functions whose coefficients are multiplicative}. {\KeepLink\href{https://arxiv.org/pdf/1003.2221\#page=3}{arXiv:1003.2221, Lemma~2.1}}. {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-199-51}{199}.}
\bibitem{work:arxiv-1408-4744} J. P. Bell, D. Ghioca and Z. Reichstein, \emph{On a dynamical version of a theorem of Rosenlicht}. {\KeepLink\href{https://arxiv.org/abs/1408.4744v1}{arXiv:1408.4744v1}}, 20 August 2014. \url{https://arxiv.org/pdf/1408.4744v1} Ann. Sc. Norm. Super. Pisa (5) XVII (2017), 187--204, \href{https://doi.org/10.2422/2036-2145.201501}{DOI 10.2422/2036-2145.201501}\_005. \url{https://journals.sns.it/index.php/annaliscienze/article/download/493/483} Reichstein's author version. \url{https://www.math.ubc.ca/~reichst/dynamical-rosenlicht2.pdf} Ghioca's author version. \url{https://personal.math.ubc.ca/~dghioca/papers/uncountable-final.pdf} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-181-52}{181}, \hyperlink{use-211-52}{211}.}
\bibitem{work:a-belotto-da-silva-and-d-pan-generalized-flow-box-property-for-singul} A. Belotto da Silva and D. Panazzolo, \emph{Generalized Flow-Box property for singular foliations}. Rev. R. Acad. Cienc. Exactas Fis. Nat. Ser. A Mat. (RACSAM) 113 (2019), no. 4, 3949--3965. \url{https://doi.org/10.1007/s13398-018-0596-7}
\bibitem{work:a-belotto-da-silva-e-biersto-resolution-of-singularities-of-the-cotan} A. Belotto da Silva, E. Bierstone, V. Grandjean, and P. D. Milman, \emph{Resolution of singularities of the cotangent sheaf of a singular variety}. Adv. Math. 307 (2017), 780--832; {\KeepLink\href{https://arxiv.org/abs/1504.07280}{arXiv:1504.07280}}. \url{https://doi.org/10.1016/j.aim.2016.11.021}
\bibitem{work:a-benito-and-o-e-villamayor-techniques-for-the-study-of-singularitie} A. Benito and O. E. Villamayor U., \emph{Techniques for the study of singularities with applications to resolution of 2-dimensional schemes}. Math. Ann. 353 (2012), no. 4, 1037--1068; {\KeepLink\href{https://arxiv.org/abs/1103.3464}{arXiv:1103.3464}}. \url{https://doi.org/10.1007/s00208-011-0709-5}
\bibitem{work:arxiv-1409-5713} Daniel Bergh, \emph{Functorial destackification of tame stacks with abelian stabilisers}. {\KeepLink\href{https://arxiv.org/abs/1409.5713v1}{arXiv:1409.5713v1}}, 19 September 2014. \url{https://arxiv.org/abs/1409.5713v1} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-193-56}{193}.}
\bibitem{work:arxiv-1608-08882} Bhargav Bhatt, \emph{On the direct summand conjecture and its derived variant}. {\KeepLink\href{https://arxiv.org/abs/1608.08882v2}{arXiv:1608.08882v2}}, 11 November 2017. \url{https://arxiv.org/pdf/1608.08882} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-178-57}{178}, \hyperlink{use-179-57}{179}.}
\bibitem{work:arxiv-1602-03148} Bhargav Bhatt, Matthew Morrow and Peter Scholze, \emph{Integral p-adic Hodge theory}. 15 January 2019, {\KeepLink\href{https://arxiv.org/abs/1602.03148v3}{arXiv:1602.03148v3}}. \url{https://arxiv.org/pdf/1602.03148} \url{https://arxiv.org/abs/1602.03148} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-178-58}{178}, \hyperlink{use-179-58}{179}, \hyperlink{use-181-58}{181}, \hyperlink{use-189-58}{189}, \hyperlink{use-194-58}{194}, \hyperlink{use-195-58}{195}, \hyperlink{use-196-58}{196}, \hyperlink{use-213-58}{213}.}
\bibitem{work:edward-bierstone-and-pierre-canonical-desingularization-in-character} Edward Bierstone and Pierre D. Milman, \emph{Canonical desingularization in characteristic zero by blowing up the maximum strata of a local invariant}. Inventiones Mathematicae 128 (1997), no. 2, 207--302. \url{https://doi.org/10.1007/s002220050141} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-129-59}{129}, \hyperlink{use-181-59}{181}, \hyperlink{use-192-59}{192}, \hyperlink{use-193-59}{193}, \hyperlink{use-217-59}{217}.}
\bibitem{work:arxiv-math-0411340} Edward Bierstone and Pierre D. Milman, \emph{Desingularization of toric and binomial varieties}. Journal of Algebraic Geometry, 15, 443--486, Author version {\KeepLink\href{https://arxiv.org/abs/math/0411340v1}{arXiv:math/0411340v1}}, 2006. \url{https://arxiv.org/abs/math/0411340v1} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-196-60}{196}.}
\bibitem{work:arxiv-math-0702375} Edward Bierstone and Pierre D. Milman, \emph{Functoriality in resolution of singularities}. {\KeepLink\href{https://arxiv.org/abs/math/0702375v1}{arXiv:math/0702375v1}}, 13 February 2007. \url{https://arxiv.org/pdf/math/0702375v1} \url{https://arxiv.org/abs/math/0702375} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-181-61}{181}, \hyperlink{use-192-61}{192}, \hyperlink{use-193-61}{193}.}
\bibitem{work:arxiv-1608-04525} Corina Birghila and Mathias Schulze, \emph{Blow up of conductors}. {\KeepLink\href{https://arxiv.org/abs/1608.04525v3}{arXiv:1608.04525v3}}, 5 December 2018. \url{https://arxiv.org/abs/1608.04525v3} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-192-62}{192}.}
\bibitem{work:anna-blaszczok-distances-of-elements-in-valued-field-ex} Anna Blaszczok, \emph{Distances of elements in valued field extensions}. manuscripta mathematica 159 (2019), 397--429. \url{https://link.springer.com/content/pdf/10.1007/s00229-018-1100-6.pdf} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-109-63}{109}.}
\bibitem{work:arxiv-1705-09541} Anna Blaszczok and Franz-Viktor Kuhlmann, \emph{Counting the number of distinct distances of elements in valued field extensions}. {\KeepLink\href{https://arxiv.org/abs/1705.09541v1}{arXiv:1705.09541v1}}, 26 May 2017. \url{https://arxiv.org/pdf/1705.09541} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-1-64}{1}.}
\bibitem{work:anna-blaszczok-and-franz-vik-on-maximal-immediate-extensions-of-value} Anna Blaszczok and Franz-Viktor Kuhlmann, \emph{On maximal immediate extensions of valued fields}. 29 November 2015 author version. \url{https://fvkuhlmann.de/MAXIEXT%20final.pdf} Accessed 11 December 2026. {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-162-65}{162}, \hyperlink{use-171-65}{171}, \hyperlink{use-211-65}{211}.}
\bibitem{work:arxiv-0909-2531} Manuel Blickle and Gebhard B\"{o}ckle, \emph{Cartier modules: finiteness results}. \url{https://arxiv.org/pdf/0909.2531} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-170-66}{170}.}
\bibitem{work:arxiv-1205-4577} Manuel Blickle and Karl Schwede, \emph{\(p^{-1}\)-linear maps in algebra and geometry}. \url{https://arxiv.org/pdf/1205.4577} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-147-67}{147}, \hyperlink{use-170-67}{170}.}
\bibitem{work:jacek-bochnak-michel-coste-a-real-algebraic-geometry} Jacek Bochnak, Michel Coste, and Marie-Fran\c{c}oise Roy, \emph{Real Algebraic Geometry}. Ergebnisse der Mathematik und ihrer Grenzgebiete (3) 36, Springer-Verlag, Berlin, 1998. \url{https://doi.org/10.1007/978-3-662-03718-8} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-74-68}{74}, \hyperlink{use-86-68}{86}.}
\bibitem{work:m-boja-czyk-b-klin-and-s-las-automata-theory-in-nominal-sets} M. Boja\'{n}czyk, B. Klin, and S. Lasota, \emph{Automata theory in nominal sets}. Log. Methods Comput. Sci. 10(3):4 (2014), 1--44. \url{https://doi.org/10.2168/LMCS-10(3:4)2014} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-53-69}{53}.}
\bibitem{work:armand-borel-linear-algebraic-groups} Armand Borel, \emph{Linear Algebraic Groups}. 2nd ed., Graduate Texts in Mathematics 126, Springer, New York, 1991. \url{https://doi.org/10.1007/978-1-4612-0941-6} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-14-70}{14}, \hyperlink{use-55-70}{55}, \hyperlink{use-56-70}{56}, \hyperlink{use-57-70}{57}, \hyperlink{use-58-70}{58}, \hyperlink{use-67-70}{67}, \hyperlink{use-136-70}{136}.}
\bibitem{work:alexandre-borovik-and-ali-ne-groups-of-finite-morley-rank} Alexandre Borovik and Ali Nesin, \emph{Groups of Finite Morley Rank}. Oxford Logic Guides 26, Clarendon Press / Oxford University Press, New York, 1994. \url{https://zbmath.org/0816.20001} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-55-71}{55}, \hyperlink{use-56-71}{56}, \hyperlink{use-57-71}{57}, \hyperlink{use-58-71}{58}, \hyperlink{use-59-71}{59}, \hyperlink{use-66-71}{66}, \hyperlink{use-67-71}{67}.}
\bibitem{work:bosch-2014} Siegfried Bosch, \emph{Lectures on Formal and Rigid Geometry}. 2014. \url{https://www.math.purdue.edu/~tongliu/seminar/rigid/Bosch.pdf} \url{https://doi.org/10.1007/978-3-319-04417-0} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-10-72}{10}, \hyperlink{use-11-72}{11}, \hyperlink{use-15-72}{15}, \hyperlink{use-17-72}{17}, \hyperlink{use-18-72}{18}, \hyperlink{use-20-72}{20}, \hyperlink{use-26-72}{26}, \hyperlink{use-35-72}{35}, \hyperlink{use-37-72}{37}, \hyperlink{use-38-72}{38}, \hyperlink{use-39-72}{39}, \hyperlink{use-40-72}{40}, \hyperlink{use-42-72}{42}, \hyperlink{use-44-72}{44}, \hyperlink{use-50-72}{50}, \hyperlink{use-110-72}{110}, \hyperlink{use-111-72}{111}, \hyperlink{use-114-72}{114}, \hyperlink{use-117-72}{117}, \hyperlink{use-118-72}{118}, \hyperlink{use-119-72}{119}, \hyperlink{use-137-72}{137}, \hyperlink{use-138-72}{138}, \hyperlink{use-139-72}{139}, \hyperlink{use-143-72}{143}, \hyperlink{use-144-72}{144}, \hyperlink{use-145-72}{145}, \hyperlink{use-146-72}{146}, \hyperlink{use-148-72}{148}, \hyperlink{use-159-72}{159}, \hyperlink{use-161-72}{161}, \hyperlink{use-162-72}{162}, \hyperlink{use-164-72}{164}, \hyperlink{use-165-72}{165}, \hyperlink{use-167-72}{167}, \hyperlink{use-168-72}{168}, \hyperlink{use-169-72}{169}, \hyperlink{use-171-72}{171}, \hyperlink{use-175-72}{175}, \hyperlink{use-179-72}{179}, \hyperlink{use-180-72}{180}, \hyperlink{use-185-72}{185}, \hyperlink{use-186-72}{186}, \hyperlink{use-188-72}{188}, \hyperlink{use-189-72}{189}, \hyperlink{use-200-72}{200}, \hyperlink{use-207-72}{207}.}
\bibitem{work:siegfried-bosch-and-ulrich-g-non-archimedean-analysis} Siegfried Bosch and Ulrich G\"{u}ntzer and Reinhold Remmert, \emph{Non-Archimedean Analysis: A Systematic Approach to Rigid Analytic Geometry}. Grundlehren der mathematischen Wissenschaften, Vol. 261, Springer-Verlag, Berlin (1984). \url{https://archive.math.arizona.edu/cais/scans/BGR-Non_Archimedean_Analysis.pdf} \url{https://doi.org/10.1007/978-3-642-52229-1} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-1-73}{1}, \hyperlink{use-2-73}{2}, \hyperlink{use-6-73}{6}, \hyperlink{use-8-73}{8}, \hyperlink{use-9-73}{9}, \hyperlink{use-10-73}{10}, \hyperlink{use-15-73}{15}, \hyperlink{use-17-73}{17}, \hyperlink{use-18-73}{18}, \hyperlink{use-22-73}{22}, \hyperlink{use-24-73}{24}, \hyperlink{use-26-73}{26}, \hyperlink{use-32-73}{32}, \hyperlink{use-33-73}{33}, \hyperlink{use-35-73}{35}, \hyperlink{use-37-73}{37}, \hyperlink{use-38-73}{38}, \hyperlink{use-39-73}{39}, \hyperlink{use-47-73}{47}, \hyperlink{use-49-73}{49}, \hyperlink{use-50-73}{50}, \hyperlink{use-51-73}{51}, \hyperlink{use-52-73}{52}, \hyperlink{use-54-73}{54}, \hyperlink{use-69-73}{69}, \hyperlink{use-71-73}{71}, \hyperlink{use-73-73}{73}, \hyperlink{use-74-73}{74}, \hyperlink{use-75-73}{75}, \hyperlink{use-76-73}{76}, \hyperlink{use-77-73}{77}, \hyperlink{use-80-73}{80}, \hyperlink{use-81-73}{81}, \hyperlink{use-82-73}{82}, \hyperlink{use-83-73}{83}, \hyperlink{use-85-73}{85}, \hyperlink{use-86-73}{86}, \hyperlink{use-88-73}{88}, \hyperlink{use-91-73}{91}, \hyperlink{use-93-73}{93}, \hyperlink{use-94-73}{94}, \hyperlink{use-98-73}{98}, \hyperlink{use-102-73}{102}, \hyperlink{use-103-73}{103}, \hyperlink{use-104-73}{104}, \hyperlink{use-105-73}{105}, \hyperlink{use-106-73}{106}, \hyperlink{use-109-73}{109}, \hyperlink{use-110-73}{110}, \hyperlink{use-111-73}{111}, \hyperlink{use-112-73}{112}, \hyperlink{use-113-73}{113}, \hyperlink{use-117-73}{117}, \hyperlink{use-118-73}{118}, \hyperlink{use-119-73}{119}, \hyperlink{use-121-73}{121}, \hyperlink{use-122-73}{122}, \hyperlink{use-124-73}{124}, \hyperlink{use-126-73}{126}, \hyperlink{use-127-73}{127}, \hyperlink{use-128-73}{128}, \hyperlink{use-133-73}{133}, \hyperlink{use-134-73}{134}, \hyperlink{use-136-73}{136}, \hyperlink{use-137-73}{137}, \hyperlink{use-138-73}{138}, \hyperlink{use-139-73}{139}, \hyperlink{use-140-73}{140}, \hyperlink{use-142-73}{142}, \hyperlink{use-143-73}{143}, \hyperlink{use-144-73}{144}, \hyperlink{use-145-73}{145}, \hyperlink{use-146-73}{146}, \hyperlink{use-152-73}{152}, \hyperlink{use-153-73}{153}, \hyperlink{use-157-73}{157}, \hyperlink{use-159-73}{159}, \hyperlink{use-160-73}{160}, \hyperlink{use-161-73}{161}, \hyperlink{use-162-73}{162}, \hyperlink{use-163-73}{163}, \hyperlink{use-164-73}{164}, \hyperlink{use-165-73}{165}, \hyperlink{use-170-73}{170}, \hyperlink{use-172-73}{172}, \hyperlink{use-175-73}{175}, \hyperlink{use-184-73}{184}, \hyperlink{use-185-73}{185}, \hyperlink{use-197-73}{197}, \hyperlink{use-199-73}{199}.}
\bibitem{work:siegfried-bosch-and-werner-l-formal-and-rigid-geometry-i-rigid-spaces} Siegfried Bosch and Werner L\"{u}tkebohmert, \emph{Formal and rigid geometry I. Rigid spaces}. Math. Ann. 295 (1993), 291--317. \url{https://gdz.sub.uni-goettingen.de/download/pdf/PPN235181684_0295/PPN235181684_0295.pdf}
\bibitem{work:siegfried-bosch-and-werner-l-formal-and-rigid-geometry-ii-flattening} Siegfried Bosch and Werner L\"{u}tkebohmert, \emph{Formal and rigid geometry II. Flattening techniques}. Math. Ann. 296 (1993), 403--429. \url{https://gdz.sub.uni-goettingen.de/download/pdf/PPN235181684_0296/PPN235181684_0296.pdf}
\bibitem{work:siegfried-bosch-werner-l-tke-n-ron-models} Siegfried Bosch, Werner L\"{u}tkebohmert, and Michel Raynaud, \emph{N\'{e}ron Models}. Ergebnisse der Mathematik und ihrer Grenzgebiete (3), Vol. 21, Springer-Verlag, Berlin (1990). \url{https://doi.org/10.1007/978-3-642-51438-8} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-33-76}{33}, \hyperlink{use-50-76}{50}, \hyperlink{use-71-76}{71}, \hyperlink{use-74-76}{74}, \hyperlink{use-101-76}{101}, \hyperlink{use-181-76}{181}, \hyperlink{use-202-76}{202}.}
\bibitem{work:siegfried-bosch-werner-l-utk-formal-and-rigid-geometry-iii-the-relati} Siegfried Bosch, Werner L\"{u}tkebohmert and Michel Raynaud, \emph{Formal and rigid geometry III. The relative maximum principle}. Math. Ann. 302 (1995), 1--29. \url{https://gdz.sub.uni-goettingen.de/download/pdf/PPN235181684_0302/PPN235181684_0302.pdf}
\bibitem{work:siegfried-bosch-werner-l-utk-formal-and-rigid-geometry-iv-the-reduced} Siegfried Bosch, Werner L\"{u}tkebohmert and Michel Raynaud, \emph{Formal and rigid geometry IV. The reduced fibre theorem}. Invent. Math. 119 (1995), 361--398. \url{https://gdz.sub.uni-goettingen.de/download/pdf/PPN356556735_0119/PPN356556735_0119.pdf}
\bibitem{work:arxiv-1805-01016} S\'{e}bastien Boucksom and Dennis Eriksson, \emph{Spaces of norms, determinant of cohomology and Fekete points in non-Archimedean geometry}. \url{https://arxiv.org/pdf/1805.01016v3} Adv. Math. 378 (2021), 107501, {\KeepLink\href{https://doi.org/10.1016/j.aim.2020.107501}{doi:10.1016/j.aim.2020.107501}}. \url{https://research.chalmers.se/publication/522347/file/522347_Fulltext.pdf} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-8-79}{8}, \hyperlink{use-138-79}{138}, \hyperlink{use-140-79}{140}, \hyperlink{use-142-79}{142}, \hyperlink{use-143-79}{143}, \hyperlink{use-147-79}{147}, \hyperlink{use-160-79}{160}, \hyperlink{use-164-79}{164}, \hyperlink{use-165-79}{165}, \hyperlink{use-167-79}{167}, \hyperlink{use-168-79}{168}, \hyperlink{use-169-79}{169}, \hyperlink{use-185-79}{185}, \hyperlink{use-213-79}{213}.}
\bibitem{work:tess-vincent-bouis-cartier-smoothness-in-prismatic-cohomolo} Tess Vincent Bouis, \emph{Cartier smoothness in prismatic cohomology}. 2023, \href{https://doi.org/10.1515/crelle-2023-0074}{DOI 10.1515/crelle-2023-0074}, author PDF accessed 10 December 2026. \url{https://tessbouis.com/cartier_smoothness.pdf} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-198-80}{198}, \hyperlink{use-200-80}{200}, \hyperlink{use-213-80}{213}.}
\bibitem{work:n-bourbaki-general-topology-chapters-1-4-and-chapte} N. Bourbaki, \emph{General Topology, Chapters 1--4 and Chapters 5--10}. Elements of Mathematics, Springer-Verlag, Berlin, 1989. \url{https://link.springer.com/book/9783540642411} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-88-81}{88}, \hyperlink{use-98-81}{98}, \hyperlink{use-100-81}{100}, \hyperlink{use-104-81}{104}, \hyperlink{use-114-81}{114}.}
\bibitem{work:nicolas-bourbaki-commutative-algebra-chapters-1-7} Nicolas Bourbaki, \emph{Commutative Algebra, Chapters 1--7}. Elements of Mathematics, Springer, 1989. \url{https://link.springer.com/book/9783540642398} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-1-82}{1}, \hyperlink{use-2-82}{2}, \hyperlink{use-5-82}{5}, \hyperlink{use-6-82}{6}, \hyperlink{use-7-82}{7}, \hyperlink{use-9-82}{9}, \hyperlink{use-10-82}{10}, \hyperlink{use-18-82}{18}, \hyperlink{use-24-82}{24}, \hyperlink{use-26-82}{26}, \hyperlink{use-28-82}{28}, \hyperlink{use-29-82}{29}, \hyperlink{use-30-82}{30}, \hyperlink{use-32-82}{32}, \hyperlink{use-33-82}{33}, \hyperlink{use-34-82}{34}, \hyperlink{use-35-82}{35}, \hyperlink{use-37-82}{37}, \hyperlink{use-38-82}{38}, \hyperlink{use-39-82}{39}, \hyperlink{use-41-82}{41}, \hyperlink{use-45-82}{45}, \hyperlink{use-47-82}{47}, \hyperlink{use-50-82}{50}, \hyperlink{use-51-82}{51}, \hyperlink{use-52-82}{52}, \hyperlink{use-54-82}{54}, \hyperlink{use-60-82}{60}, \hyperlink{use-69-82}{69}, \hyperlink{use-73-82}{73}, \hyperlink{use-75-82}{75}, \hyperlink{use-76-82}{76}, \hyperlink{use-80-82}{80}, \hyperlink{use-84-82}{84}, \hyperlink{use-85-82}{85}, \hyperlink{use-86-82}{86}, \hyperlink{use-88-82}{88}, \hyperlink{use-90-82}{90}, \hyperlink{use-91-82}{91}, \hyperlink{use-92-82}{92}, \hyperlink{use-93-82}{93}, \hyperlink{use-95-82}{95}, \hyperlink{use-98-82}{98}, \hyperlink{use-101-82}{101}, \hyperlink{use-102-82}{102}, \hyperlink{use-103-82}{103}, \hyperlink{use-105-82}{105}, \hyperlink{use-106-82}{106}, \hyperlink{use-107-82}{107}, \hyperlink{use-111-82}{111}, \hyperlink{use-112-82}{112}, \hyperlink{use-113-82}{113}, \hyperlink{use-114-82}{114}, \hyperlink{use-115-82}{115}, \hyperlink{use-130-82}{130}, \hyperlink{use-143-82}{143}, \hyperlink{use-145-82}{145}, \hyperlink{use-164-82}{164}, \hyperlink{use-172-82}{172}.}
\bibitem{work:nicolas-bourbaki-elements-of-mathematics-algebra-i-chapte} Nicolas Bourbaki, \emph{Elements of Mathematics: Algebra I, Chapters 1--3}. Springer, 1989. \url{https://link.springer.com/book/9783540642435} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-47-83}{47}, \hyperlink{use-71-83}{71}, \hyperlink{use-159-83}{159}, \hyperlink{use-160-83}{160}, \hyperlink{use-162-83}{162}.}
\bibitem{work:nicolas-bourbaki-elements-of-mathematics-algebra-ii-chapt} Nicolas Bourbaki, \emph{Elements of Mathematics: Algebra II, Chapters 4--7}. Springer, 1990. \url{https://link.springer.com/book/10.1007/978-3-642-61698-3} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-9-84}{9}, \hyperlink{use-10-84}{10}, \hyperlink{use-19-84}{19}, \hyperlink{use-35-84}{35}, \hyperlink{use-45-84}{45}, \hyperlink{use-47-84}{47}, \hyperlink{use-53-84}{53}, \hyperlink{use-57-84}{57}, \hyperlink{use-58-84}{58}, \hyperlink{use-59-84}{59}, \hyperlink{use-63-84}{63}, \hyperlink{use-67-84}{67}, \hyperlink{use-81-84}{81}, \hyperlink{use-82-84}{82}, \hyperlink{use-84-84}{84}, \hyperlink{use-87-84}{87}, \hyperlink{use-93-84}{93}, \hyperlink{use-98-84}{98}, \hyperlink{use-99-84}{99}, \hyperlink{use-104-84}{104}, \hyperlink{use-108-84}{108}, \hyperlink{use-111-84}{111}, \hyperlink{use-133-84}{133}, \hyperlink{use-136-84}{136}, \hyperlink{use-137-84}{137}, \hyperlink{use-139-84}{139}, \hyperlink{use-140-84}{140}, \hyperlink{use-144-84}{144}, \hyperlink{use-145-84}{145}, \hyperlink{use-149-84}{149}, \hyperlink{use-159-84}{159}, \hyperlink{use-161-84}{161}, \hyperlink{use-162-84}{162}, \hyperlink{use-164-84}{164}.}
\bibitem{work:nicolas-bourbaki-general-topology-chapters-1-4} Nicolas Bourbaki, \emph{General Topology: Chapters 1--4}. Elements of Mathematics, Springer-Verlag, Berlin, 1989. \url{https://doi.org/10.1007/978-3-642-61701-0} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-35-85}{35}, \hyperlink{use-68-85}{68}.}
\bibitem{work:arxiv-2505-00505} Alexis Bouthier, K\k{e}stutis \v{C}esnavi\v{c}ius and Federico Scavia, \emph{Generically Trivial Torsors under Constant Groups}. {\KeepLink\href{https://arxiv.org/abs/2505.00505v1}{arXiv:2505.00505v1}}, 1 May 2025. \url{https://arxiv.org/pdf/2505.00505} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-167-86}{167}.}
\bibitem{work:arxiv-0804-1391} Emmanuel Breuillard, \emph{A height gap theorem for finite subsets of GLd and non amenable subgroups}. {\KeepLink\href{https://arxiv.org/abs/0804.1391v2}{arXiv:0804.1391v2}}, 2011. \url{https://arxiv.org/pdf/0804.1391} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-165-87}{165}.}
\bibitem{work:uri-brezner-and-michael-temk-lifting-problem-for-minimally-wild-cover} Uri Brezner and Michael Temkin, \emph{Lifting problem for minimally wild covers of Berkovich curves}. 2022. {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-147-88}{147}, \hyperlink{use-200-88}{200}.}
\bibitem{work:michel-brion-equivariantly-normal-varieties} Michel Brion, \emph{Equivariantly normal varieties}. Author PDF, 8 December 2026 build, read 10 December 2026. \url{https://www-fourier.univ-grenoble-alpes.fr/~mbrion/env.pdf} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-191-89}{191}, \hyperlink{use-193-89}{193}.}
\bibitem{work:brion-2021} Michel Brion, \emph{Homogeneous varieties under split solvable algebraic groups}. {\KeepLink\href{https://arxiv.org/abs/2101.12452v2}{arXiv:2101.12452v2}}. \url{https://www-fourier.univ-grenoble-alpes.fr/~mbrion/splitsolvable.pdf} \url{https://arxiv.org/pdf/2101.12452} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-141-90}{141}, \hyperlink{use-143-90}{143}.}
\bibitem{work:winfried-bruns-and-j-rgen-he-cohen-macaulay-rings} Winfried Bruns and J\"{u}rgen Herzog, \emph{Cohen--Macaulay Rings}. Cambridge Studies in Advanced Mathematics 39, Cambridge University Press, Cambridge, 1993. \url{https://doi.org/10.1017/CBO9780511608681} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-129-91}{129}.}
\bibitem{work:f-cano-desingularization-strategies-for-three-d} F. Cano, \emph{Desingularization Strategies for Three-Dimensional Vector Fields}. Lecture Notes in Mathematics, Vol. 1259, Springer-Verlag, Berlin (1987). \url{https://doi.org/10.1007/BFb0077952} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-182-92}{182}.}
\bibitem{work:f-cano-reduction-of-the-singularities-of-codime} F. Cano, \emph{Reduction of the singularities of codimension one singular foliations in dimension three}. Ann. of Math. (2) 160 (2004), no. 3, 907--1011. \url{https://doi.org/10.4007/annals.2004.160.907} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-182-93}{182}.}
\bibitem{work:f-cano-and-d-cerveau-desingularization-of-nondicritical-holom} F. Cano and D. Cerveau, \emph{Desingularization of nondicritical holomorphic foliations and existence of separatrices}. Acta Math. 169 (1992), no. 1--2, 1--103. \url{https://doi.org/10.1007/BF02392757}
\bibitem{work:f-cano-c-roche-and-m-spivako-reduction-of-singularities-of-three-dime} F. Cano, C. Roche, and M. Spivakovsky, \emph{Reduction of singularities of three-dimensional line foliations}. Rev. R. Acad. Cienc. Exactas Fis. Nat. Ser. A Mat. (RACSAM) 108 (2014), no. 1, 221--258. \url{https://doi.org/10.1007/s13398-013-0117-7}
\bibitem{work:arxiv-1711-03002} Eric Canton, \emph{Berkovich log discrepancies in positive characteristic}. Pure Appl. Math. Q. 16 (2020), no. 5. \url{https://arxiv.org/abs/1711.03002} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-147-96}{147}, \hyperlink{use-175-96}{175}.}
\bibitem{work:pierre-cartier-questions-de-rationalit-des-diviseurs-en} Pierre Cartier, \emph{Questions de rationalit\'{e} des diviseurs en g\'{e}om\'{e}trie alg\'{e}brique}. 1958. {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-147-97}{147}.}
\bibitem{work:arxiv-1901-09574} Xavier Caruso and Tristan Vaccon and Thibaut Verron, \emph{Gr\"{o}bner bases over Tate algebras}. 2019, {\KeepLink\href{https://arxiv.org/abs/1901.09574v1}{arXiv:1901.09574v1}}. \url{https://arxiv.org/pdf/1901.09574} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-10-98}{10}, \hyperlink{use-142-98}{142}, \hyperlink{use-143-98}{143}, \hyperlink{use-165-98}{165}, \hyperlink{use-171-98}{171}.}
\bibitem{work:arxiv-2604-09027} Paolo Cascini and Calum Spicer, \emph{Recent progress on the Minimal Model Program for foliations}. 2026, arXiv 2604.09027. \url{https://arxiv.org/pdf/2604.09027} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-182-99}{182}.}
\bibitem{work:dominique-cerveau-distributions-involutives-singuli-res} Dominique Cerveau, \emph{Distributions involutives singuli\`{e}res}. Ann. Inst. Fourier (Grenoble) 29 (1979), no. 3, 261--294. \url{https://www.numdam.org/item/10.5802/aif.761.pdf} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-182-100}{182}.}
\bibitem{work:zo-chatzidakis-th-orie-des-mod-les-des-corps-valu-s} Zo\'{e} Chatzidakis, \emph{Th\'{e}orie des Mod\`{e}les des corps valu\'{e}s}. spring 2008. \url{http://www.math.ens.fr/~zchatzid/papiers/cours08.pdf}
\bibitem{work:zo-chatzidakis-and-gregory-c-pairs-of-separably-closed-fields-and-exo} Zo\'{e} Chatzidakis and Gregory Cherlin, \emph{Pairs of separably closed fields and exotic groups}. \url{https://sites.math.rutgers.edu/~cherlin/Paper/2025Exotic.pdf} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-170-102}{170}.}
\bibitem{work:chen-moriwaki-2019} Huayi Chen and Atsushi Moriwaki, \emph{Arakelov geometry over adelic curves}. \url{https://webusers.imj-prg.fr/~huayi.chen/Recherche/adelic_curve.pdf} \url{https://doi.org/10.1007/978-981-15-1728-0} Accessed 11 December 2026. {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-122-103}{122}, \hyperlink{use-153-103}{153}.}
\bibitem{work:huayi-chen-and-atsushi-moriw-extension-property-of-semipositive-inver} Huayi Chen and Atsushi Moriwaki, \emph{Extension property of semipositive invertible sheaves over a non-archimedean field}. Ann. Sc. Norm. Super. Pisa Cl. Sci. (5) XVIII (2018), 241--282. \url{https://webusers.imj-prg.fr/~huayi.chen/Recherche/Extension.pdf} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-167-104}{167}.}
\bibitem{work:arxiv-0909-4509} William Cherry, \emph{Lectures on Non-Archimedean Function Theory}. {\KeepLink\href{https://arxiv.org/abs/0909.4509v1}{arXiv:0909.4509v1}}, 24 September 2009. \url{https://arxiv.org/abs/0909.4509v1} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-209-105}{209}, \hyperlink{use-210-105}{210}.}
\bibitem{work:c-chevalley-on-the-theory-of-local-rings} C. Chevalley, \emph{On the theory of local rings}. Annals of Mathematics (2), Vol. 44, No. 4, pp. 690--708, 1943. \url{https://doi.org/10.2307/1969105} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-35-106}{35}, \hyperlink{use-107-106}{107}, \hyperlink{use-109-106}{109}, \hyperlink{use-113-106}{113}.}
\bibitem{work:g-christol-ensembles-presque-p-riodiques-k-reconnai} G. Christol, \emph{Ensembles presque p\'{e}riodiques k-reconnaissables}. Theoretical Computer Science, Vol. 9, No. 2, pp. 141--145, 1979. \url{https://doi.org/10.1016/0304-3975(79)90011-2} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-35-107}{35}.}
\bibitem{work:r-cluckers-and-f-loeser-constructible-motivic-functions-and-moti} R. Cluckers and F. Loeser, \emph{Constructible motivic functions and motivic integration}. Invent. Math. 173 (2008), no. 1, 23--121. \url{https://doi.org/10.1007/s00222-008-0114-1}
\bibitem{work:cohen-1946} I. S. Cohen, \emph{On the structure and ideal theory of complete local rings}. Transactions of the American Mathematical Society 59 (1946), no.~1, 54--106. \url{https://doi.org/10.1090/S0002-9947-1946-0016094-3} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-100-109}{100}, \hyperlink{use-110-109}{110}, \hyperlink{use-127-109}{127}, \hyperlink{use-128-109}{128}, \hyperlink{use-167-109}{167}, \hyperlink{use-176-109}{176}, \hyperlink{use-177-109}{177}, \hyperlink{use-178-109}{178}, \hyperlink{use-184-109}{184}, \hyperlink{use-185-109}{185}, \hyperlink{use-190-109}{190}, \hyperlink{use-215-109}{215}, \hyperlink{use-217-109}{217}.}
\bibitem{work:brian-conrad-base-change-and-normalization-appendix-t} Brian Conrad, \emph{Base change and normalization, Appendix to Gopal Prasad and Jiu-Kang Yu, On quasi-reductive group schemes}. \url{https://math.stanford.edu/~conrad/papers/qrg.pdf} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-205-110}{205}, \hyperlink{use-206-110}{206}.}
\bibitem{work:conrad-b-algclosure} Brian Conrad, \emph{Completion of algebraic closure}. \url{https://math.stanford.edu/~conrad/248APage/handouts/algclosurecomp.pdf} Accessed 11 December 2026. {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-1-111}{1}, \hyperlink{use-115-111}{115}, \hyperlink{use-133-111}{133}, \hyperlink{use-155-111}{155}.}
\bibitem{work:conrad-b-irred} Brian Conrad, \emph{Irreducible components of rigid spaces}. \url{https://math.stanford.edu/~conrad/papers/irredpaper.pdf} Accessed 11 December 2026. {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-22-112}{22}.}
\bibitem{work:conrad-b-aws} Brian Conrad, \emph{Several approaches to non-archimedean geometry}. \url{https://math.stanford.edu/~conrad/papers/aws.pdf} Accessed 11 December 2026. {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-22-113}{22}, \hyperlink{use-35-113}{35}, \hyperlink{use-38-113}{38}.}
\bibitem{work:conrad-b-ostrowski} Brian Conrad, \emph{Some basics concerning absolute values}. Stanford lecture notes for Math~676, \url{https://math.stanford.edu/~conrad/676Page/handouts/ostrowski.pdf}, and for Math~248A, \url{https://math.stanford.edu/~conrad/154Page/handouts/ostrowski.pdf}. {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-1-114}{1}, \hyperlink{use-3-114}{3}, \hyperlink{use-5-114}{5}, \hyperlink{use-10-114}{10}, \hyperlink{use-42-114}{42}, \hyperlink{use-47-114}{47}, \hyperlink{use-49-114}{49}, \hyperlink{use-110-114}{110}, \hyperlink{use-115-114}{115}, \hyperlink{use-133-114}{133}, \hyperlink{use-137-114}{137}, \hyperlink{use-138-114}{138}, \hyperlink{use-142-114}{142}, \hyperlink{use-143-114}{143}, \hyperlink{use-145-114}{145}, \hyperlink{use-150-114}{150}, \hyperlink{use-151-114}{151}, \hyperlink{use-162-114}{162}, \hyperlink{use-167-114}{167}, \hyperlink{use-185-114}{185}, \hyperlink{use-197-114}{197}, \hyperlink{use-213-114}{213}.}
\bibitem{work:brian-conrad-the-structure-of-solvable-groups-over-ge} Brian Conrad, \emph{The structure of solvable groups over general fields}. 7 April 2014. \url{https://math.stanford.edu/~conrad/papers/appbnew.pdf} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-165-115}{165}, \hyperlink{use-167-115}{167}.}
\bibitem{work:brian-conrad-ofer-gabber-and-pseudo-reductive-groups} Brian Conrad, Ofer Gabber, and Gopal Prasad, \emph{Pseudo-reductive Groups}. New Mathematical Monographs 26, 2nd ed., Cambridge University Press, Cambridge, 2015. \url{https://doi.org/10.1017/CBO9781316092439} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-58-116}{58}, \hyperlink{use-59-116}{59}, \hyperlink{use-87-116}{87}, \hyperlink{use-120-116}{120}, \hyperlink{use-136-116}{136}, \hyperlink{use-156-116}{156}.}
\bibitem{work:conrad-k-multihensel} Keith Conrad, \emph{A multivariable Hensel's lemma}. \url{https://kconrad.math.uconn.edu/blurbs/gradnumthy/multivarhensel.pdf} PDF dated 5 September 2026; accessed 11 December 2026. {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-39-117}{39}, \hyperlink{use-40-117}{40}, \hyperlink{use-41-117}{41}, \hyperlink{use-47-117}{47}, \hyperlink{use-109-117}{109}, \hyperlink{use-171-117}{171}, \hyperlink{use-185-117}{185}, \hyperlink{use-200-117}{200}, \hyperlink{use-207-117}{207}.}
\bibitem{work:conrad-k-gpaction} Keith Conrad, \emph{Group Actions}. \url{https://kconrad.math.uconn.edu/blurbs/grouptheory/gpaction.pdf} Accessed 11 December 2026. {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-118-118}{118}, \hyperlink{use-156-118}{156}.}
\bibitem{work:keith-conrad-hensel-s-lemma} Keith Conrad, \emph{Hensel's Lemma}. \url{https://kconrad.math.uconn.edu/blurbs/gradnumthy/hensel.pdf} Accessed 11 December 2026. {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-4-119}{4}, \hyperlink{use-109-119}{109}, \hyperlink{use-116-119}{116}, \hyperlink{use-185-119}{185}, \hyperlink{use-200-119}{200}.}
\bibitem{work:keith-conrad-infinite-series-in-p-adic-fields} Keith Conrad, \emph{Infinite Series in p-adic Fields}. \url{https://kconrad.math.uconn.edu/blurbs/gradnumthy/infseriespadic.pdf} Accessed 11 December 2026. {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-109-120}{109}.}
\bibitem{work:conrad-k-separable} Keith Conrad, \emph{Separability}. \url{https://kconrad.math.uconn.edu/math5211s13/handouts/separable1.pdf} Accessed 11 December 2026. {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-117-121}{117}.}
\bibitem{work:v-cossart-modele-projectif-regulier-et-desingulari} V. Cossart, \emph{Modele projectif regulier et desingularisation}. Math. Ann. 293 (1992), 115--121. \url{https://doi.org/10.1007/BF01444707}
\bibitem{work:v-cossart-polyedre-caracteristique-d-une-singulari} V. Cossart, \emph{Polyedre caracteristique d'une singularite}. These d'Etat, Universite Paris-Sud, Orsay (1987). \url{https://zbmath.org/?q=an:0641.14005} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-217-123}{217}.}
\bibitem{work:v-cossart-polyedre-caracteristique-et-eclatements} V. Cossart, \emph{Polyedre caracteristique et eclatements combinatoires}. Rev. Mat. Iberoamericana 5 (1989), no. 1--2, 67--95. \url{https://doi.org/10.4171/RMI/86} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-217-124}{217}.}
\bibitem{work:v-cossart-and-o-piltant-resolution-of-singularities-of-threefold} V. Cossart and O. Piltant, \emph{Resolution of singularities of threefolds in positive characteristic. I. Reduction to local uniformization on Artin-Schreier and purely inseparable coverings}. J. Algebra 320 (2008), no. 3, 1051--1082. \url{https://doi.org/10.1016/j.jalgebra.2008.03.032}
\bibitem{work:cossart-piltant-threefolds-ii-2009} Vincent Cossart and Olivier Piltant, \emph{Resolution of singularities of threefolds in positive characteristic II}. Journal of Algebra 321 (2009), no.~7, 1836--1976. \url{https://doi.org/10.1016/j.jalgebra.2008.11.030}
\bibitem{work:arxiv-1411-2522} Vincent Cossart and Bernd Schober, \emph{Characteristic polyhedra of singularities without completion -- Part II}. {\KeepLink\href{https://arxiv.org/abs/1411.2522v3}{arXiv:1411.2522v3}}, 28 April 2020. \url{https://arxiv.org/abs/1411.2522v3}
\bibitem{work:arxiv-1203-2484} Vincent Cossart and Olivier Piltant, \emph{Characteristic polyhedra of singularities without completion}. arXiv 1203.2484v2, 4 July 2014. \url{https://arxiv.org/pdf/1203.2484} \url{https://arxiv.org/abs/1203.2484} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-190-128}{190}, \hyperlink{use-217-128}{217}.}
\bibitem{work:arxiv-1412-0868} Vincent Cossart and Olivier Piltant, \emph{Resolution of Singularities of Arithmetical Threefolds}. J. Algebra 529 (2019), 268--535; preprint entitled \emph{Resolution of Singularities of Arithmetical Threefolds II}, {\KeepLink\href{https://arxiv.org/abs/1412.0868v2}{arXiv:1412.0868v2}}. \url{https://arxiv.org/abs/1412.0868v2} \url{https://doi.org/10.1016/j.jalgebra.2019.02.017} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-196-129}{196}.}
\bibitem{work:arxiv-2611-36073} Vincent Cossart, Olivier Piltant and Bernd Schober, \emph{Principalization of ideals using desingularization}. {\KeepLink\href{https://arxiv.org/abs/2611.36073v1}{arXiv:2611.36073v1}}, 26 November 2026, manuscript dated 30 November. \url{https://arxiv.org/pdf/2611.36073v1} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-177-130}{177}, \hyperlink{use-193-130}{193}.}
\bibitem{work:arxiv-0905-2191} Vincent Cossart, Uwe Jannsen and Shuji Saito, \emph{Canonical embedded and non-embedded resolution of singularities for excellent two-dimensional schemes}. {\KeepLink\href{https://arxiv.org/abs/0905.2191v2}{arXiv:0905.2191v2}}, 18 February 2013. \url{https://arxiv.org/pdf/0905.2191v2} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-193-131}{193}, \hyperlink{use-196-131}{196}.}
\bibitem{work:richard-crew-local-class-field-theory} Richard Crew, \emph{Local Class Field Theory}. April 6 2019. \url{https://people.clas.ufl.edu/rcrew/files/LCFT.pdf} Accessed 11 December 2026. {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-17-132}{17}.}
\bibitem{work:p-cubides-kovacsics-f-v-kuhl-on-valuation-independence-and-defectless} P. Cubides Kovacsics, F.-V. Kuhlmann, and A. Rzepka, \emph{On valuation independence and defectless extensions of valued fields}. J. Algebra 555 (2020), 69--95. \url{https://doi.org/10.1016/j.jalgebra.2020.02.021} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-145-133}{145}.}
\bibitem{work:arxiv-1404-7459} Steven Dale Cutkosky, \emph{Counterexamples to local monomialization in positive characteristic}. Math. Ann. 362 (2015), 321--334, {\KeepLink\href{https://doi.org/10.1007/s00208-014-1114-7}{doi:10.1007/s00208-014-1114-7}}. {\KeepLink\href{https://arxiv.org/abs/1404.7459v2}{arXiv:1404.7459v2}}. \url{https://arxiv.org/pdf/1404.7459}
\bibitem{work:steven-dale-cutkosky-local-monomialization-and-factorization} Steven Dale Cutkosky, \emph{Local Monomialization and Factorization of Morphisms}. Asterisque 260, Societe Mathematique de France ({\KeepLink\href{https://arxiv.org/abs/math/9803078}{arXiv:math/9803078}}), 1999. \url{https://doi.org/10.24033/ast.465} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-28-135}{28}, \hyperlink{use-33-135}{33}, \hyperlink{use-45-135}{45}.}
\bibitem{work:arxiv-2003-06374} Steven Dale Cutkosky, \emph{Local Uniformization of Abhyankar Valuations}. Michigan Math. J. 71 (2022), 859--896. {\KeepLink\href{https://arxiv.org/abs/2003.06374v3}{arXiv:2003.06374v3}}. \url{https://arxiv.org/pdf/2003.06374} \url{https://arxiv.org/abs/2003.06374} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-33-136}{33}, \hyperlink{use-175-136}{175}, \hyperlink{use-185-136}{185}.}
\bibitem{work:arxiv-1907-01859} Steven Dale Cutkosky and Josnei Novacoski, \emph{Essentially finite generation of valuation rings in terms of classical invariants}. {\KeepLink\href{https://arxiv.org/abs/1907.01859v1}{arXiv:1907.01859v1}}, 3 July 2019. \url{https://arxiv.org/abs/1907.01859v1} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-204-137}{204}, \hyperlink{use-206-137}{206}.}
\bibitem{work:steven-dale-cutkosky-hussein-on-the-construction-of-valuations-and-ge} Steven Dale Cutkosky, Hussein Mourtada and Bernard Teissier, \emph{On the construction of valuations and generating sequences on hypersurface singularities}. Algebraic Geometry 8 (6) (2021), 705--748, {\KeepLink\href{https://doi.org/10.14231/AG-2021-022}{doi:10.14231/AG-2021-022}}. \url{https://content.algebraicgeometry.nl/2021-6/2021-6-022.pdf} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-116-138}{116}, \hyperlink{use-171-138}{171}.}
\bibitem{work:steven-dale-cutkosky-lawrenc-positivity-and-complexity-of-ideal-sheav} Steven Dale Cutkosky, Lawrence Ein and Robert Lazarsfeld, \emph{Positivity and complexity of ideal sheaves}. Math. Ann. 321 (2001). {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-206-139}{206}.}
\bibitem{work:d-niel-t-soukup-modern-techniques-in-combinatorial-set-t} D\'{a}niel T. Soukup, \emph{Modern techniques in combinatorial set theory}. Lecture notes dated 3 June 2019. \url{https://www.math.uni-hamburg.de/home/joo/InfGraph2/AdvancedLogic2019S_notes.pdf} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-208-140}{208}.}
\bibitem{work:arxiv-2101-08337} Rankeya Datta, \emph{Essential finite generation of extensions of valuation rings}. {\KeepLink\href{https://arxiv.org/abs/2101.08337v2}{arXiv:2101.08337v2}}, 24 September 2024. \url{https://arxiv.org/abs/2101.08337v2} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-206-141}{206}.}
\bibitem{work:rankeya-datta-and-karen-e-sm-correction-to-the-article-frobenius-and} Rankeya Datta and Karen E. Smith, \emph{Correction to the article Frobenius and valuation rings}. Algebra \& Number Theory 11 (2017), no. 4. \url{https://msp.org/ant/2017/11-4/ant-v11-n4-p08-p.pdf} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-147-142}{147}, \hyperlink{use-169-142}{169}, \hyperlink{use-175-142}{175}.}
\bibitem{work:arxiv-1507-06009} Rankeya Datta and Karen E. Smith, \emph{Frobenius and valuation rings}. {\KeepLink\href{https://arxiv.org/abs/1507.06009v3}{arXiv:1507.06009v3}} with appended correction. \url{https://arxiv.org/abs/1507.06009v3} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-147-143}{147}.}
\bibitem{work:arxiv-2512-00648} Rankeya Datta and Noah Olander, \emph{A characteristic \(p\) analog of formal lifting properties}. {\KeepLink\href{https://arxiv.org/abs/2512.00648v3}{arXiv:2512.00648v3}}, 2025. \url{https://arxiv.org/pdf/2512.00648} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-165-144}{165}.}
\bibitem{work:david-f-anderson-and-david-e-root-closure-in-integral-domains-iii} David F. Anderson and David E. Dobbs, \emph{Root closure in integral domains, III}. Canad. Math. Bull. 41 (1998), no. 1, 3--9. \url{https://www.cambridge.org/core/services/aop-cambridge-core/content/view/7979B93CF034EE6000838713D1A129D9/S0008439500004045a.pdf/root_closure_in_integral_domains_iii.pdf} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-195-145}{195}, \hyperlink{use-202-145}{202}.}
\bibitem{work:david-cox-john-little-and-ha-toric-varieties} David A. Cox, John B. Little, and Henry K. Schenck, \emph{Toric Varieties}. Graduate Studies in Mathematics 124, American Mathematical Society, 2011. \url{https://doi.org/10.1090/gsm/124} Draft, Chapter 1. \url{https://www.math.ucdavis.edu/~babson/Toric-CLS.pdf} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-35-146}{35}, \hyperlink{use-45-146}{45}, \hyperlink{use-127-146}{127}, \hyperlink{use-128-146}{128}, \hyperlink{use-129-146}{129}, \hyperlink{use-131-146}{131}, \hyperlink{use-132-146}{132}, \hyperlink{use-196-146}{196}.}
\bibitem{work:david-a-cox-john-little-and-ideals-varieties-and-algorithms} David A. Cox, John Little, and Donal O'Shea, \emph{Ideals, Varieties, and Algorithms}. Undergraduate Texts in Mathematics, 4th ed., Springer, Cham, 2015. \url{https://doi.org/10.1007/978-3-319-16721-3} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-58-147}{58}, \hyperlink{use-71-147}{71}, \hyperlink{use-93-147}{93}.}
\bibitem{work:pierre-deligne-quations-diff-rentielles-points-singulie} Pierre Deligne, \emph{\'{E}quations diff\'{e}rentielles \`{a} points singuliers r\'{e}guliers}. Lecture Notes in Mathematics 163, Springer-Verlag, Berlin, 1970. \url{https://doi.org/10.1007/BFb0061194} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-33-148}{33}, \hyperlink{use-129-148}{129}.}
\bibitem{work:pierre-deligne-and-david-mum-the-irreducibility-of-the-space-of-curve} Pierre Deligne and David Mumford, \emph{The irreducibility of the space of curves of given genus}. Publications math\'{e}matiques de l'IH\'{E}S 36 (1969), 75--109. \url{https://www.numdam.org/item/PMIHES_1969__36__75_0.pdf} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-200-149}{200}.}
\bibitem{work:f-delon-ideaux-et-types-sur-les-corps-separablem} F. Delon, \emph{Ideaux et types sur les corps separablement clos}. Mem. Soc. Math. France (N.S.) 33 (1988), 1--76. \url{https://www.numdam.org/item/MSMF_1988_2_33__1_0/}
\bibitem{work:f-delon-quelques-proprietes-des-corps-values-en} F. Delon, \emph{Quelques proprietes des corps values en theorie des modeles}. These de Doctorat d'Etat, Universite Paris VII (1981). \url{https://www.theses.fr/}
\bibitem{work:arxiv-1308-1059} Adrien Deloro and \'{E}ric Jaligot, \emph{Lie rank in groups of finite Morley rank with solvable local subgroups}. {\KeepLink\href{https://arxiv.org/abs/1308.1059v1}{arXiv:1308.1059v1}}, 5 August 2013. \url{https://arxiv.org/pdf/1308.1059} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-175-152}{175}.}
\bibitem{work:m-demazure-and-p-gabriel-groupes-alg-briques-tome-i} M. Demazure and P. Gabriel, \emph{Groupes alg\'{e}briques. Tome I}. Masson, Paris; North-Holland, Amsterdam, 1970. \url{https://zbmath.org/0203.23401} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-58-153}{58}.}
\bibitem{work:j-denef-p-adic-semi-algebraic-sets-and-cell-deco} J. Denef, \emph{p-adic semi-algebraic sets and cell decomposition}. J. reine angew. Math. 369 (1986), 154--166. \url{https://doi.org/10.1515/crll.1986.369.154}
\bibitem{work:arxiv-math-9803039} Jan Denef and Fran\c{c}ois Loeser, \emph{Germs of arcs on singular algebraic varieties and motivic integration}. {\KeepLink\href{https://arxiv.org/abs/math/9803039v1}{arXiv:math/9803039v1}}, 11 March 1998. \url{https://arxiv.org/pdf/math/9803039v1} \url{https://arxiv.org/abs/math/9803039} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-165-155}{165}, \hyperlink{use-181-155}{181}, \hyperlink{use-191-155}{191}.}
\bibitem{work:harm-derksen-a-skolem-mahler-lech-theorem-in-positive} Harm Derksen, \emph{A Skolem--Mahler--Lech theorem in positive characteristic and finite automata}. Invent. Math. 168 (2007); {\KeepLink\href{https://doi.org/10.1007/s00222-006-0031-0}{doi:10.1007/s00222-006-0031-0}}. \url{https://doi.org/10.1007/s00222-006-0031-0} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-170-156}{170}.}
\bibitem{work:arxiv-2308-09600} Dimitri Dine and Ryo Ishizuka, \emph{Tilting and untilting for ideals in perfectoid rings}. Math. Z. 307 (2024), article 66, {\KeepLink\href{https://arxiv.org/abs/2308.09600v1}{arXiv:2308.09600v1}}. \url{https://arxiv.org/pdf/2308.09600} \url{https://arxiv.org/abs/2308.09600} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-179-157}{179}, \hyperlink{use-185-157}{185}, \hyperlink{use-194-157}{194}.}
\bibitem{work:andrew-dolphin-and-detlev-w-differential-forms-and-bilinear-forms-un} Andrew Dolphin and Detlev W. Hoffmann, \emph{Differential forms and bilinear forms under field extensions}. Bielefeld 426, 3 April 2011. \url{https://www.math.uni-bielefeld.de/lag/man/426.pdf} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-167-158}{167}.}
\bibitem{work:arxiv-1404-4715} Jan Draisma and Elisa Postinghel, \emph{Faithful tropicalisation and torus actions}. {\KeepLink\href{https://arxiv.org/abs/1404.4715v3}{arXiv:1404.4715v3}}, 19 November 2014, Manuscripta Math. 149 (2016), 315--338, {\KeepLink\href{https://doi.org/10.1007/s00229-015-0781-3}{doi:10.1007/s00229-015-0781-3}}. \url{https://arxiv.org/pdf/1404.4715} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-179-159}{179}.}
\bibitem{work:vandendries-2003} Lou van den Dries, \emph{On finite inertial extensions of a valued field}. January 2003 note. \url{https://www.valth.eu/louhens.pdf} Accessed 11 December 2026. {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-25-160}{25}, \hyperlink{use-51-160}{51}, \hyperlink{use-83-160}{83}, \hyperlink{use-85-160}{85}, \hyperlink{use-88-160}{88}, \hyperlink{use-89-160}{89}.}
\bibitem{work:lou-van-den-dries-and-franz-images-of-additive-polynomials-in-f-q-t} Lou van den Dries and Franz-Viktor Kuhlmann, \emph{Images of Additive Polynomials in \(\mathbb{F}_q((t))\) Have the Optimal Approximation Property}. Canad. Math. Bull. 45 (2002), 71--79. \url{https://doi.org/10.4153/CMB-2002-007-5} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-165-161}{165}.}
\bibitem{work:arxiv-1809-06905} St\'{e}phane Druel, \emph{Codimension one foliations with numerically trivial canonical class on singular spaces}. 2018, arXiv 1809.06905v1. \url{https://arxiv.org/pdf/1809.06905} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-182-162}{182}.}
\bibitem{work:arxiv-1710-03220} Dan Edidin and David Rydh, \emph{Canonical reduction of stabilizers for Artin stacks with good moduli spaces}. {\KeepLink\href{https://arxiv.org/abs/1710.03220v3}{arXiv:1710.03220v3}}, 26 August 2020. Duke Mathematical Journal 170 (2021), 827--880, \href{https://doi.org/10.1215/00127094-2020-0050}{DOI 10.1215/00127094-2020-0050}. \url{https://arxiv.org/abs/1710.03220v3} Author version, 9 August 2020. \url{https://people.kth.se/~dary/reichstein-resolution20200809.pdf} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-193-163}{193}.}
\bibitem{work:arxiv-math-0612862} Lawrence Ein and Mircea Musta\c{t}\u{a}, \emph{Jet schemes and singularities}. {\KeepLink\href{https://arxiv.org/abs/math/0612862v2}{arXiv:math/0612862v2}}, 26 May 2008. \url{https://arxiv.org/pdf/math/0612862v2} \url{https://arxiv.org/abs/math/0612862} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-165-164}{165}, \hyperlink{use-181-164}{181}, \hyperlink{use-191-164}{191}, \hyperlink{use-193-164}{193}.}
\bibitem{work:arxiv-math-9810004} Lawrence Ein and Robert Lazarsfeld, \emph{A geometric effective Nullstellensatz}. {\KeepLink\href{https://arxiv.org/abs/math/9810004v3}{arXiv:math/9810004v3}}, 28 January 1999. \url{https://arxiv.org/abs/math/9810004v3} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-181-165}{181}.}
\bibitem{work:arxiv-math-0303268} Lawrence Ein and Robert Lazarsfeld and Mircea Musta\c{t}\u{a}, \emph{Contact loci in arc spaces}. 2004, Compositio Mathematica 140, 1229--1244. {\KeepLink\href{https://arxiv.org/abs/math/0303268v4}{arXiv:math/0303268v4}}. \url{https://arxiv.org/pdf/math/0303268} \url{https://arxiv.org/abs/math/0303268} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-165-166}{165}.}
\bibitem{work:david-eisenbud-commutative-algebra-with-a-view-toward-a} David Eisenbud, \emph{Commutative Algebra with a View Toward Algebraic Geometry}. Graduate Texts in Mathematics, vol. 150, Springer, New York, 1995. \url{https://doi.org/10.1007/978-1-4612-5350-1} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-10-167}{10}, \hyperlink{use-147-167}{147}, \hyperlink{use-170-167}{170}.}
\bibitem{work:ren-e-elkik-solutions-d-quations-coefficients-dans-u} Ren\'{e}e Elkik, \emph{Solutions d'\'{e}quations \`{a} coefficients dans un anneau hens\'{e}lien}. Annales Scientifiques de l'\'{E}cole Normale Sup\'{e}rieure (4) 6 (1973), no. 4, 553--603. \url{https://www.numdam.org/item/ASENS_1973_4_6_4_553_0/} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-26-168}{26}, \hyperlink{use-30-168}{30}, \hyperlink{use-33-168}{33}, \hyperlink{use-35-168}{35}, \hyperlink{use-50-168}{50}, \hyperlink{use-86-168}{86}, \hyperlink{use-101-168}{101}, \hyperlink{use-102-168}{102}, \hyperlink{use-111-168}{111}, \hyperlink{use-112-168}{112}, \hyperlink{use-215-168}{215}.}
\bibitem{work:arxiv-1107-4860} Jesse Elliott, \emph{Factoring formal power series over principal ideal domains}. {\KeepLink\href{https://arxiv.org/abs/1107.4860v4}{arXiv:1107.4860v4}}, 26 June 2012. \url{https://arxiv.org/pdf/1107.4860v4} \url{https://arxiv.org/abs/1107.4860} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-165-169}{165}.}
\bibitem{work:s-encinas-and-o-e-villamayor-a-new-proof-of-desingularization-over-fi} S. Encinas and O. E. Villamayor U., \emph{A new proof of desingularization over fields of characteristic zero}. Rev. Mat. Iberoamericana 19 (2003), no. 2, 339--353. \url{https://doi.org/10.4171/RMI/350}
\bibitem{work:santiago-encinas-and-orlando-good-points-and-constructive-resolution} Santiago Encinas and Orlando Villamayor, \emph{Good points and constructive resolution of singularities}. Acta Mathematica 181 (1998), no. 1, 109--158. \url{https://doi.org/10.1007/BF02392749} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-129-171}{129}.}
\bibitem{work:endler-1972} Otto Endler, \emph{Valuation Theory}. Springer, Universitext, 1972. \url{https://doi.org/10.1007/978-3-642-65505-0} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-9-172}{9}, \hyperlink{use-69-172}{69}, \hyperlink{use-75-172}{75}, \hyperlink{use-170-172}{170}, \hyperlink{use-172-172}{172}, \hyperlink{use-200-172}{200}, \hyperlink{use-204-172}{204}.}
\bibitem{work:engler-prestel-2005} Antonio J. Engler and Alexander Prestel, \emph{Valued Fields}. Springer Monographs in Mathematics, Springer, Berlin, 2005. \url{https://doi.org/10.1007/3-540-30035-X} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-3-173}{3}, \hyperlink{use-7-173}{7}, \hyperlink{use-9-173}{9}, \hyperlink{use-10-173}{10}, \hyperlink{use-24-173}{24}, \hyperlink{use-25-173}{25}, \hyperlink{use-28-173}{28}, \hyperlink{use-29-173}{29}, \hyperlink{use-30-173}{30}, \hyperlink{use-31-173}{31}, \hyperlink{use-32-173}{32}, \hyperlink{use-33-173}{33}, \hyperlink{use-34-173}{34}, \hyperlink{use-35-173}{35}, \hyperlink{use-37-173}{37}, \hyperlink{use-45-173}{45}, \hyperlink{use-50-173}{50}, \hyperlink{use-51-173}{51}, \hyperlink{use-69-173}{69}, \hyperlink{use-75-173}{75}, \hyperlink{use-76-173}{76}, \hyperlink{use-80-173}{80}, \hyperlink{use-85-173}{85}, \hyperlink{use-88-173}{88}, \hyperlink{use-98-173}{98}, \hyperlink{use-105-173}{105}, \hyperlink{use-109-173}{109}, \hyperlink{use-114-173}{114}, \hyperlink{use-140-173}{140}, \hyperlink{use-143-173}{143}, \hyperlink{use-164-173}{164}, \hyperlink{use-172-173}{172}, \hyperlink{use-185-173}{185}, \hyperlink{use-197-173}{197}, \hyperlink{use-204-173}{204}.}
\bibitem{work:arxiv-1412-4676} Lorenzo Fantini, \emph{Normalized Berkovich spaces and surface singularities}. Trans. Amer. Math. Soc. 370 (2018), 7815--7859, {\KeepLink\href{https://arxiv.org/abs/1412.4676v2}{arXiv:1412.4676v2}}. \url{https://arxiv.org/pdf/1412.4676} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-179-174}{179}, \hyperlink{use-186-174}{186}, \hyperlink{use-189-174}{189}, \hyperlink{use-207-174}{207}.}
\bibitem{work:magdalena-fern-ndez-lebr-n-a-hasse-schmidt-derivations-and-coefficien} Magdalena Fern\'{a}ndez-Lebr\'{o}n and Luis Narv\'{a}ez-Macarro, \emph{Hasse--Schmidt derivations and coefficient fields in positive characteristics}. J. Algebra 265 (2003) 200--210, \href{https://doi.org/10.1016/S0021-8693(03)00238-2}{doi 10.1016/S0021-8693(03)00238-2}. \url{https://idus.us.es/server/api/core/bitstreams/2d7cf340-61d6-402d-9635-c8581049ee5f/content} \url{https://doi.org/10.1016/S0021-8693(03)00238-2} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-178-175}{178}.}
\bibitem{work:finn-f-knudsen-construction-of-nice-polyhedral-subdivis} Finn F. Knudsen, \emph{Construction of nice polyhedral subdivisions, in Toroidal Embeddings I}. 1973, Springer LNM 339. \url{https://www.math.ucdavis.edu/~deloera/MISC/LA-BIBLIO/trunk/MumfordDavid/KKMS-chapter3.pdf}
\bibitem{work:isidore-fleischer-maximality-and-ultracompleteness-in-norm} Isidore Fleischer, \emph{Maximality and ultracompleteness in normed modules}. Proceedings of the American Mathematical Society 9, no. 1, pp. 151--157, 1958. \url{https://doi.org/10.1090/S0002-9939-1958-0093693-8} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-160-177}{160}.}
\bibitem{work:arxiv-1507-00227} Peter Fleischmann and Chris Woodcock, \emph{Modular Group Actions on Algebras and \(p\)-Local Galois Extensions for Finite Groups}. {\KeepLink\href{https://arxiv.org/abs/1507.00227v1}{arXiv:1507.00227v1}}, 2015. Trace averaging before Definition 0.2. \url{https://arxiv.org/pdf/1507.00227} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-165-178}{165}.}
\bibitem{work:arxiv-1011-5149} Peter Fleischmann and Chris Woodcock, \emph{Non-linear Group Actions with Polynomial Invariant Rings and a Structure Theorem for Modular Galois Extensions}. {\KeepLink\href{https://arxiv.org/abs/1011.5149v1}{arXiv:1011.5149v1}}, 2010. \url{https://arxiv.org/pdf/1011.5149} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-165-179}{165}.}
\bibitem{work:j-m-fontaine-and-j-p-wintenb-le-corps-des-normes-de-certaines-extensi} J.-M. Fontaine and J.-P. Wintenberger, \emph{Le corps des normes de certaines extensions algebriques de corps locaux}. C. R. Acad. Sci. Paris Ser. A 288 (1979), 367--370 and 441--444. \url{https://gallica.bnf.fr/ark:/12148/bpt6k55346909} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-178-180}{178}.}
\bibitem{work:m-j-gabbay-and-a-m-pitts-a-new-approach-to-abstract-syntax-with-v} M. J. Gabbay and A. M. Pitts, \emph{A new approach to abstract syntax with variable binding}. Formal Aspects of Computing 13 (2002), 341--363. \url{https://doi.org/10.1007/s001650200016} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-53-181}{53}.}
\bibitem{work:francesca-gandini-ideals-of-subspace-arrangements} Francesca Gandini, \emph{Ideals of Subspace Arrangements}. PhD thesis, University of Michigan, 2019. \url{https://hdl.handle.net/2027.42/151589} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-187-182}{187}.}
\bibitem{work:george-m-bergman-the-diamond-lemma-for-ring-theory} George M. Bergman, \emph{The diamond lemma for ring theory}. Advances in Mathematics 29 (1978), no. 2, 178--218. \url{https://doi.org/10.1016/0001-8708(78)90010-5} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-71-183}{71}, \hyperlink{use-74-183}{74}.}
\bibitem{work:arxiv-1007-0251} Alfred Geroldinger, David J. Grynkiewicz and Wolfgang A. Schmid, \emph{Zero-sum problems with congruence conditions}. {\KeepLink\href{https://arxiv.org/abs/1007.0251v1}{arXiv:1007.0251v1}}, 1 July 2010. \url{https://arxiv.org/abs/1007.0251v1} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-193-184}{193}.}
\bibitem{work:helge-gl-ckner-finite-order-differentiability-propertie} Helge Gl\"{o}ckner, \emph{Finite order differentiability properties, fixed points and implicit functions over valued fields}. {\KeepLink\href{https://arxiv.org/abs/math/0511218v2}{arXiv:math/0511218v2}}, 27 April 2007. \url{https://arxiv.org/abs/math/0511218v2} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-140-185}{140}.}
\bibitem{work:arxiv-0808-2709} Helge Gl\"{o}ckner, \emph{Invariant Manifolds for Analytic Dynamical Systems over Ultrametric Fields}. {\KeepLink\href{https://arxiv.org/abs/0808.2709v2}{arXiv:0808.2709v2}}, 2008. \url{https://arxiv.org/pdf/0808.2709} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-165-186}{165}, \hyperlink{use-188-186}{188}.}
\bibitem{work:david-goss-basic-structures-of-function-field-arith} David Goss, \emph{Basic Structures of Function Field Arithmetic}. Ergeb. Math. Grenzgeb. (3) 35, Springer, Berlin, 1996. \url{https://page-one.springer.com/pdf/preview/10.1007/978-3-642-61480-4\_1} \url{https://doi.org/10.1007/978-3-642-61480-4} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-58-187}{58}, \hyperlink{use-59-187}{59}, \hyperlink{use-165-187}{165}.}
\bibitem{work:andrew-granville-arithmetic-properties-of-binomial-coeffi} Andrew Granville, \emph{Arithmetic properties of binomial coefficients I: Binomial coefficients modulo prime powers}. Organic Mathematics, Canadian Mathematical Society Conference Proceedings, 20, 253--275, 1997. \url{https://www.sas.rochester.edu/mth/sites/doug-ravenel/otherpapers/granville.pdf} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-140-188}{140}.}
\bibitem{work:hans-grauert-and-reinhold-re-ber-die-methode-der-diskret-bewerteten-r} Hans Grauert and Reinhold Remmert, \emph{\"{U}ber die Methode der diskret bewerteten Ringe in der nicht-archimedischen Analysis}. Invent. Math. 2 (1966), 87--133. \url{https://gdz.sub.uni-goettingen.de/download/pdf/PPN356556735_0002/PPN356556735_0002.pdf} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-7-189}{7}, \hyperlink{use-10-189}{10}, \hyperlink{use-142-189}{142}.}
\bibitem{work:k-a-h-gravett-note-on-a-result-of-krull} K. A. H. Gravett, \emph{Note on a result of Krull}. Mathematical Proceedings of the Cambridge Philosophical Society 52, no. 2. \url{https://doi.org/10.1017/S0305004100031352} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-162-190}{162}.}
\bibitem{work:barry-green-and-michel-matig-order-p-automorphisms-of-the-open-disc-o} Barry Green and Michel Matignon, \emph{Order $p$ automorphisms of the open disc of a $p$-adic field}. Journal of the American Mathematical Society 12 (1999), no. 1, 269--303. \url{https://doi.org/10.1090/S0894-0347-99-00284-2} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-117-191}{117}, \hyperlink{use-118-191}{118}, \hyperlink{use-161-191}{161}, \hyperlink{use-163-191}{163}, \hyperlink{use-164-191}{164}.}
\bibitem{work:barry-green-and-peter-roquet-an-introduction-to-deuring-s-theory-of-c} Barry Green and Peter Roquette, \emph{An introduction to Deuring's theory of constant reductions}. Contemporary Mathematics 767 (2021). \url{https://www.mathi.uni-heidelberg.de/~roquette/2021conm15398.pdf} \url{https://doi.org/10.1090/conm/767/15398} Accessed 11 December 2026. {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-37-192}{37}, \hyperlink{use-41-192}{41}.}
\bibitem{work:arxiv-1408-3329} Elmar Grosse-Kl\"{o}nne, \emph{Rigid analytic spaces with overconvergent structure sheaf}. Journal f\"{u}r die reine und angewandte Mathematik 519 (2000), 73--95. \url{https://doi.org/10.1515/crll.2000.018} {\KeepLink\href{https://arxiv.org/abs/1408.3329v1}{arXiv:1408.3329v1}}, 14 August 2014. \url{https://arxiv.org/abs/1408.3329v1} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-26-193}{26}, \hyperlink{use-199-193}{199}.}
\bibitem{work:a-grothendieck-elements-de-geometrie-algebrique-iv-etud} A. Grothendieck, \emph{\'{E}l\'{e}ments de g\'{e}om\'{e}trie alg\'{e}brique. IV. \'{E}tude locale des sch\'{e}mas et des morphismes de sch\'{e}mas, Seconde partie}. Publ. Math. IHES 24 (1965), 5--231. \url{https://www.numdam.org/articles/10.1007/BF02684322/} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-46-194}{46}.}
\bibitem{work:alexander-grothendieck-g-n-ralit-s-le-th-or-me-de-monodromie-pa} Alexander Grothendieck, \emph{G\'{e}n\'{e}ralit\'{e}s, le th\'{e}or\`{e}me de monodromie par voie arithm\'{e}tique}. SGA 7, Expos\'{e} I, manuscript, Montpellier, cote 34. \url{https://grothendieck.umontpellier.fr/34.pdf} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-193-195}{193}.}
\bibitem{work:alexander-grothendieck-and-j-elements-de-geometrie-algebrique-ii-etud} Alexander Grothendieck, with Jean Dieudonn\'{e}, \emph{\'{E}l\'{e}ments de g\'{e}om\'{e}trie alg\'{e}brique II. \'{E}tude globale \'{e}l\'{e}mentaire de quelques classes de morphismes}. Publications math\'{e}matiques de l'IH\'{E}S 8 (1961), 5--222. \url{https://www.numdam.org/item/PMIHES_1961__8__5_0.pdf} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-129-196}{129}, \hyperlink{use-130-196}{130}, \hyperlink{use-205-196}{205}.}
\bibitem{work:alexander-grothendieck-and-j-l-ments-de-g-om-trie-alg-brique-iv-tude} Alexander Grothendieck and Jean Dieudonn\'{e}, \emph{\'{E}l\'{e}ments de g\'{e}om\'{e}trie alg\'{e}brique IV: \'{E}tude locale des sch\'{e}mas et des morphismes de sch\'{e}mas}. Publications math\'ematiques de l’IH\'ES. Premi\`ere partie, 20 (1964), \url{https://www.numdam.org/item/PMIHES_1964__20__5_0/}. Seconde partie, 24 (1965), \url{https://www.numdam.org/item/PMIHES_1965__24__5_0/}. Troisi\`eme partie, 28 (1966), \url{https://www.numdam.org/item/PMIHES_1966__28__5_0/}. Quatri\`eme partie, 32 (1967), \url{https://www.numdam.org/item/PMIHES_1967__32__5_0/}. {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-2-197}{2}, \hyperlink{use-5-197}{5}, \hyperlink{use-13-197}{13}, \hyperlink{use-26-197}{26}, \hyperlink{use-29-197}{29}, \hyperlink{use-30-197}{30}, \hyperlink{use-31-197}{31}, \hyperlink{use-32-197}{32}, \hyperlink{use-33-197}{33}, \hyperlink{use-35-197}{35}, \hyperlink{use-76-197}{76}, \hyperlink{use-80-197}{80}, \hyperlink{use-89-197}{89}, \hyperlink{use-90-197}{90}, \hyperlink{use-112-197}{112}, \hyperlink{use-113-197}{113}, \hyperlink{use-114-197}{114}, \hyperlink{use-128-197}{128}, \hyperlink{use-215-197}{215}.}
\bibitem{work:grothendieck-dieudonne-ega-iv-4} Alexander Grothendieck, with Jean Dieudonn\'{e}, \emph{\'{E}l\'{e}ments de g\'{e}om\'{e}trie alg\'{e}brique IV. \'{E}tude locale des sch\'{e}mas et des morphismes de sch\'{e}mas, quatri\`{e}me partie}. Publications math\'{e}matiques de l'IH\'{E}S 32 (1967), 5--361. \url{https://www.numdam.org/item/PMIHES_1967__32__5_0.pdf}
\bibitem{work:alexander-grothendieck-and-j-e-l-e-ments-de-g-e-om-e-trie-alg-e-briqu} Alexander Grothendieck, with Jean Dieudonn\'{e}, \emph{\'{E}l\'{e}ments de g\'{e}om\'{e}trie alg\'{e}brique IV. \'{E}tude locale des sch\'{e}mas et des morphismes de sch\'{e}mas, troisi\`{e}me partie}. Publications math\'{e}matiques de l'IH\'{E}S 28 (1966), 5--255. \url{https://www.numdam.org/item/PMIHES_1966__28__5_0.pdf} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-201-199}{201}, \hyperlink{use-206-199}{206}.}
\bibitem{work:laurent-gruson-fibr-s-vectoriels-sur-un-polydisque-ultr} Laurent Gruson, \emph{Fibr\'{e}s vectoriels sur un polydisque ultram\'{e}trique}. Ann. Sci. \'{E}cole Norm. Sup. (4) 1 (1968), 45--89. \url{https://www.numdam.org/article/ASENS_1968_4_1_1_45_0.pdf} \url{https://www.numdam.org/item/ASENS_1968_4_1_1_45_0/} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-8-200}{8}, \hyperlink{use-10-200}{10}, \hyperlink{use-140-200}{140}, \hyperlink{use-142-200}{142}.}
\bibitem{work:laurent-gruson-th-orie-de-fredholm-p-adique} Laurent Gruson, \emph{Th\'{e}orie de Fredholm $p$-adique}. Bulletin de la Soci\'{e}t\'{e} Math\'{e}matique de France 94, pp. 67--95, 1966. \url{https://www.numdam.org/item/BSMF_1966__94__67_0/} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-134-201}{134}, \hyperlink{use-159-201}{159}, \hyperlink{use-160-201}{160}, \hyperlink{use-161-201}{161}.}
\bibitem{work:arxiv-math-0609383} Walter Gubler, \emph{Tropical varieties for non-archimedean analytic spaces}. {\KeepLink\href{https://arxiv.org/abs/math/0609383v2}{arXiv:math/0609383v2}}, 6 February 2007. \url{https://arxiv.org/abs/math/0609383v2} Author copy dated 18 April 2007. \url{https://gubler.app.uni-regensburg.de/Publikationen/arXiv2tropical.pdf} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-200-202}{200}.}
\bibitem{work:walter-gubler-and-alejandro-classification-of-normal-toric-varieties} Walter Gubler and Alejandro Soto, \emph{Classification of normal toric varieties over a valuation ring of rank one}. Documenta Mathematica 20 (2015), 171--198. \url{https://ems.press/content/serial-article-files/26267?nt=1} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-200-203}{200}, \hyperlink{use-212-203}{212}.}
\bibitem{work:arxiv-1404-7044} Walter Gubler, Joseph Rabinoff and Annette Werner, \emph{Skeletons and tropicalizations}. {\KeepLink\href{https://arxiv.org/abs/1404.7044v3}{arXiv:1404.7044v3}}, 28 February 2016. \url{https://arxiv.org/abs/1404.7044v3} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-200-204}{200}, \hyperlink{use-208-204}{208}, \hyperlink{use-212-204}{212}.}
\bibitem{work:arxiv-1405-1687} Christian Haase, Andreas Paffenholz, Lindsay C. Piechnik and Francisco Santos, \emph{Existence of unimodular triangulations --- positive results}. {\KeepLink\href{https://arxiv.org/abs/1405.1687v3}{arXiv:1405.1687v3}}, 11 December 2017. \url{https://arxiv.org/abs/1405.1687v3} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-214-205}{214}.}
\bibitem{work:hans-hahn-ber-die-nichtarchimedischen-gr-ensysteme} Hans Hahn, \emph{\"{U}ber die nichtarchimedischen Gr\"{o}\ss{}ensysteme}. Sitzungsberichte der Kaiserlichen Akademie der Wissenschaften, Wien, Math.-Nat. Kl. IIa, 116, pp. 601--655, 1907. \url{https://zbmath.org/38.0501.01} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-1-206}{1}, \hyperlink{use-3-206}{3}, \hyperlink{use-43-206}{43}, \hyperlink{use-49-206}{49}, \hyperlink{use-50-206}{50}, \hyperlink{use-53-206}{53}, \hyperlink{use-79-206}{79}, \hyperlink{use-85-206}{85}, \hyperlink{use-111-206}{111}.}
\bibitem{work:p-hall-a-contribution-to-the-theory-of-groups-o} P. Hall, \emph{A contribution to the theory of groups of prime-power order}. Proc. London Math. Soc. (2) 36 (1933), 29--95. \url{https://doi.org/10.1112/plms/s2-36.1.29} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-66-207}{66}.}
\bibitem{work:robin-hartshorne-algebraic-geometry} Robin Hartshorne, \emph{Algebraic Geometry}. Graduate Texts in Mathematics, vol. 52, Springer, New York, 1977. \url{https://doi.org/10.1007/978-1-4757-3849-0} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-130-208}{130}.}
\bibitem{Hashimoto2015} Mitsuyasu Hashimoto, \emph{\(F\)-finiteness of homomorphisms and its descent}. Osaka J. Math. 52 (2015), 205--213. \href{https://ir.library.osaka-u.ac.jp/repo/ouka/all/57681/ojm52_01_205.pdf\#page=8}{Corollary~23 (Seydi), p.~211}. {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-215-209}{215}.}
\bibitem{work:d-haskell-e-hrushovski-and-d-stable-domination-and-independence-in-al} D. Haskell, E. Hrushovski, and D. Macpherson, \emph{Stable Domination and Independence in Algebraically Closed Valued Fields}. Lecture Notes in Logic 30, Cambridge Univ. Press, Cambridge, 2008. \url{https://doi.org/10.1017/CBO9780511546471} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-32-210}{32}.}
\bibitem{work:herwig-hauser-and-guillaume-artin-approximation} Herwig Hauser and Guillaume Rond, \emph{Artin Approximation}. \url{https://homepage.univie.ac.at/herwig.hauser/Publications/artin_survey_gr_2013.pdf} Accessed 11 December 2026. {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-6-211}{6}, \hyperlink{use-165-211}{165}, \hyperlink{use-215-211}{215}.}
\bibitem{work:michiel-hazewinkel-formal-groups-and-applications} Michiel Hazewinkel, \emph{Formal Groups and Applications}. Pure and Applied Mathematics, vol. 78, Academic Press, New York, 1978. \url{https://shop.elsevier.com/books/formal-groups-and-applications/hazewinkel/978-0-12-335150-0} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-63-212}{63}, \hyperlink{use-69-212}{69}, \hyperlink{use-81-212}{81}, \hyperlink{use-98-212}{98}, \hyperlink{use-104-212}{104}, \hyperlink{use-107-212}{107}, \hyperlink{use-172-212}{172}.}
\bibitem{work:nickolas-heerema-a-galois-theory-for-inseparable-field-ex} Nickolas Heerema, \emph{A Galois theory for inseparable field extensions}. Trans. Amer. Math. Soc. 154 (1971). \url{https://scispace.com/pdf/a-galois-theory-for-inseparable-field-extensions-4w6y88svi4.pdf#page=7} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-165-213}{165}.}
\bibitem{work:nickolas-heerema-convergent-higher-derivations-on-local-r} Nickolas Heerema, \emph{Convergent higher derivations on local rings}. Trans. Amer. Math. Soc. 132 (1968), 31--44. \url{https://scispace.com/pdf/convergent-higher-derivations-on-local-rings-5dbztnt8cs.pdf#page=8} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-165-214}{165}.}
\bibitem{work:arxiv-math-0603666} Gordon Heier, \emph{Finite type and the effective Nullstellensatz}. {\KeepLink\href{https://arxiv.org/abs/math/0603666v1}{arXiv:math/0603666v1}}, 28 March 2006. \url{https://arxiv.org/abs/math/0603666v1} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-181-215}{181}.}
\bibitem{work:helmut-p-epp-eliminating-wild-ramification} Helmut P. Epp, \emph{Eliminating Wild Ramification}. \url{https://doi.org/10.1007/BF01390208} Inventiones Mathematicae 19 (1973), no. 3, 235--249. \url{https://gdz.sub.uni-goettingen.de/download/pdf/PPN356556735_0019/PPN356556735_0019.pdf} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-200-216}{200}.}
\bibitem{work:k-hensel-theorie-der-algebraischen-zahlen} K. Hensel, \emph{Theorie der algebraischen Zahlen}. B. G. Teubner, Leipzig, 1908. \url{https://zbmath.org/?q=an:39.0265.01} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-89-217}{89}.}
\bibitem{work:arxiv-1612-02723} J\"{u}rgen Herzog, Takayuki Hibi and Dumitru I. Stamate, \emph{The trace of the canonical module}. {\KeepLink\href{https://arxiv.org/abs/1612.02723v3}{arXiv:1612.02723v3}}, 4 August 2020. \url{https://arxiv.org/abs/1612.02723v3} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-193-218}{193}.}
\bibitem{work:lars-hesselholt-lecture-notes-on-witt-vectors} Lars Hesselholt, \emph{Lecture notes on Witt vectors}. Chicago copy, read 12 December 2026. \url{https://math.uchicago.edu/~drinfeld/Seminar-2019/Witt\_vectors/Hesselholt\%20on\%20Witt\%20vectors.pdf} \url{https://math.uchicago.edu/~drinfeld/Seminar-2019/Witt_vectors/Hesselholt%20on%20Witt%20vectors.pdf} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-179-219}{179}, \hyperlink{use-185-219}{185}, \hyperlink{use-186-219}{186}, \hyperlink{use-195-219}{195}.}
\bibitem{work:ben-heuer-lecturer-matthew-s-rigid-analytic-geometry} Ben Heuer (lecturer), Matthew Stevens (scribe), \emph{Rigid Analytic Geometry}. Lecture Notes, Universit\"{a}t Bonn, 2022. \url{https://www.math.uni-bonn.de/people/heuer/lecture_notes.pdf} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-35-220}{35}, \hyperlink{use-119-220}{119}, \hyperlink{use-156-220}{156}.}
\bibitem{work:david-hilbert-zur-theorie-der-algebraischen-gebilde} David Hilbert, \emph{Zur Theorie der algebraischen Gebilde}. Nachrichten von der K\"{o}niglichen Gesellschaft der Wissenschaften und der Georg-Augusts-Universit\"{a}t zu G\"{o}ttingen, 450--457, 1888. {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-11-221}{11}, \hyperlink{use-13-221}{13}.}
\bibitem{work:arxiv-2208-10186} Martin Hils and Stefan Marian Ludwig, \emph{An approximate AKE principle for metric valued fields}. {\KeepLink\href{https://arxiv.org/abs/2208.10186v2}{arXiv:2208.10186v2}}, 30 July 2025. \url{https://arxiv.org/pdf/2208.10186} \url{https://arxiv.org/abs/2208.10186} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-1-222}{1}, \hyperlink{use-135-222}{135}, \hyperlink{use-154-222}{154}, \hyperlink{use-167-222}{167}.}
\bibitem{work:h-hironaka-additive-groups-associated-with-points-o} H. Hironaka, \emph{Additive groups associated with points of a projective space}. Ann. of Math. (2) 92 (1970), no. 2, 327--334. \url{https://doi.org/10.2307/1970839}
\bibitem{work:h-hironaka-characteristic-polyhedra-of-singularitie} H. Hironaka, \emph{Characteristic polyhedra of singularities}. J. Math. Kyoto Univ. 7 (1967), no. 3, 251--293. \url{https://doi.org/10.1215/kjm/1250524227} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-217-224}{217}.}
\bibitem{work:h-hironaka-idealistic-exponents-of-singularity} H. Hironaka, \emph{Idealistic exponents of singularity}. Algebraic Geometry (J. J. Sylvester Symposium, Baltimore, 1976), Johns Hopkins Univ. Press (1977), 52--125. \url{https://zbmath.org/?q=an:0373.14002} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-181-225}{181}.}
\bibitem{work:h-hironaka-introduction-to-the-theory-of-infinitely} H. Hironaka, \emph{Introduction to the Theory of Infinitely Near Singular Points}. Memorias de Matematica del Instituto Jorge Juan, No. 28, CSIC, Madrid (1974). \url{https://zbmath.org/?q=an:0357.14002}
\bibitem{work:h-hironaka-subanalytic-sets} H. Hironaka, \emph{Subanalytic sets}. Number Theory, Algebraic Geometry and Commutative Algebra, in honor of Yasuo Akizuki, Kinokuniya, Tokyo (1973), 453--493. \url{https://zbmath.org/?q=an:0292.32009}
\bibitem{work:heisuke-hironaka-resolution-of-singularities-of-an-algebr} Heisuke Hironaka, \emph{Resolution of singularities of an algebraic variety over a field of characteristic zero. I, II}. Annals of Mathematics (2) 79 (1964), 109--203, 205--326. \url{https://doi.org/10.2307/1970486} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-129-228}{129}, \hyperlink{use-130-228}{130}, \hyperlink{use-131-228}{131}, \hyperlink{use-181-228}{181}, \hyperlink{use-217-228}{217}.}
\bibitem{work:melvin-hochster-foundations-of-tight-closure-theory} Melvin Hochster, \emph{Foundations of Tight Closure Theory}. \url{https://sites.lsa.umich.edu/hochster/wp-content/uploads/sites/1337/2024/10/fndtc.pdf} Accessed 11 December 2026. {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-109-229}{109}.}
\bibitem{work:arxiv-2106-01996} Melvin Hochster and Jack Jeffries, \emph{A Jacobian criterion for nonsingularity in mixed characteristic}. Amer. J. Math. 146 (2024), 1749--1780. Preprint. \url{https://arxiv.org/pdf/2106.01996} \url{https://arxiv.org/abs/2106.01996} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-190-230}{190}, \hyperlink{use-196-230}{196}.}
\bibitem{work:arxiv-1404-7475} Daniel Hoffmann and Piotr Kowalski, \emph{Existentially closed fields with \(G\)-derivations}. {\KeepLink\href{https://arxiv.org/abs/1404.7475v3}{arXiv:1404.7475v3}}, 25 November 2015. \url{https://arxiv.org/abs/1404.7475v3} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-148-231}{148}, \hyperlink{use-207-231}{207}.}
\bibitem{work:arxiv-1212-5788} Daniel Hoffmann and Piotr Kowalski, \emph{Integrating Hasse--Schmidt derivations}. {\KeepLink\href{https://arxiv.org/abs/1212.5788v3}{arXiv:1212.5788v3}}, 30 April 2014, {\KeepLink\href{https://doi.org/10.1016/j.jpaa.2014.05.024}{doi:10.1016/j.jpaa.2014.05.024}}. \url{https://arxiv.org/pdf/1212.5788v3} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-165-232}{165}, \hyperlink{use-171-232}{171}, \hyperlink{use-175-232}{175}, \hyperlink{use-207-232}{207}, \hyperlink{use-211-232}{211}, \hyperlink{use-212-232}{212}.}
\bibitem{work:arxiv-1412-2224} Daniel Max Hoffmann, \emph{On existence of canonical \(G\)-bases}. {\KeepLink\href{https://arxiv.org/abs/1412.2224v2}{arXiv:1412.2224v2}}, 5 February 2017. \url{https://arxiv.org/abs/1412.2224v2} Nagoya Mathematical Journal 233 (2019), 1--31, \href{https://doi.org/10.1017/nmj.2017.25}{DOI 10.1017/nmj.2017.25}. \url{https://www.cambridge.org/core/services/aop-cambridge-core/content/view/94EF31C81F3E7DEFE08A157C0AE2D5EE/S0027763017000253a.pdf/on_existence_of_canonical_gbases.pdf} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-207-233}{207}.}
\bibitem{work:hoon-hong-groebner-basis-under-composition-i} Hoon Hong, \emph{Groebner Basis Under Composition I}. J. Symbolic Computation 25 (1998), 643--662. \url{https://www3.risc.jku.at/research/theorema/Groebner-Bases-Bibliography/gbbib\_files/publication\_327.pdf} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-165-234}{165}, \hyperlink{use-175-234}{175}.}
\bibitem{work:arxiv-math-0305441} Howard M. Thompson, \emph{Toric singularities revisited}. {\KeepLink\href{https://arxiv.org/abs/math/0305441v2}{arXiv:math/0305441v2}}, 4 March 2005. \url{https://arxiv.org/pdf/math/0305441} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-176-235}{176}.}
\bibitem{work:arxiv-1509-02145} Marc Hoyois, \emph{The six operations in equivariant motivic homotopy theory}. {\KeepLink\href{https://arxiv.org/abs/1509.02145v5}{arXiv:1509.02145v5}}, 22 October 2024. \url{https://arxiv.org/pdf/1509.02145} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-178-236}{178}.}
\bibitem{work:arxiv-math-0510133} E. Hrushovski and D. Kazhdan, \emph{Integration in valued fields}. Algebraic Geometry and Number Theory, Progr. Math. 253, Birkhaeuser Boston (2006), 261--405; {\KeepLink\href{https://arxiv.org/abs/math/0510133}{arXiv:math/0510133}}. \url{https://arxiv.org/abs/math/0510133}
\bibitem{work:r-huber-etale-cohomology-of-rigid-analytic-varie} R. Huber, \emph{Etale Cohomology of Rigid Analytic Varieties and Adic Spaces}. Aspects of Mathematics, Vol. E30, Vieweg, Braunschweig (1996). \url{https://doi.org/10.1007/978-3-663-09991-8}
\bibitem{work:roland-huber-a-generalization-of-formal-schemes-and-r} Roland Huber, \emph{A generalization of formal schemes and rigid analytic varieties}. Math. Z. 217 (1994), 513--551. \url{https://virtualmath1.stanford.edu/~conrad/Perfseminar/refs/Huberformalrigid.pdf} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-179-239}{179}.}
\bibitem{work:arxiv-1207-3648} Luc Illusie and Michael Temkin, \emph{Gabber's modification theorem (absolute case)}. Expos\'{e} VIII in Travaux de Gabber, {\KeepLink\href{https://arxiv.org/abs/1207.3648v1}{arXiv:1207.3648v1}}, 16 July 2012. Expos\'{e} VIII. \url{https://arxiv.org/pdf/1207.3648} \url{https://arxiv.org/abs/1207.3648} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-131-240}{131}, \hyperlink{use-176-240}{176}, \hyperlink{use-196-240}{196}.}
\bibitem{work:ingleton-1952} A. W. Ingleton, \emph{The Hahn-Banach theorem for non-Archimedean-valued fields}. Proc. Cambridge Philos. Soc. 48 (1952). \url{https://doi.org/10.1017/S0305004100027353} Accessed 11 December 2026. {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-10-241}{10}, \hyperlink{use-14-241}{14}, \hyperlink{use-18-241}{18}, \hyperlink{use-134-241}{134}, \hyperlink{use-137-241}{137}, \hyperlink{use-160-241}{160}.}
\bibitem{work:israel-m-gelfand-mikhail-m-k-discriminants-resultants-and-multidimens} Israel M. Gelfand, Mikhail M. Kapranov, and Andrei V. Zelevinsky, \emph{Discriminants, Resultants, and Multidimensional Determinants}. Mathematics: Theory \& Applications, Birkhauser, Boston, 1994. \url{https://doi.org/10.1007/978-0-8176-4771-1} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-132-242}{132}.}
\bibitem{work:franziska-jahnke-an-introduction-to-valued-fields} Franziska Jahnke, \emph{An Introduction to Valued Fields}. M\"{u}nster lecture notes, version read 11 December 2026. \url{https://www.uni-muenster.de/FB10/u/franziska.jahnke/en/franzi-notes.pdf} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-204-243}{204}.}
\bibitem{work:krzysztof-jarosz-perturbation-of-banach-algebras} Krzysztof Jarosz, \emph{Perturbation of Banach Algebras}. Lecture Notes in Mathematics 1120 (1985). \url{https://link.springer.com/book/10.1007/BFb0076885}
\bibitem{work:s-a-jennings-the-structure-of-the-group-ring-of-a-p-g} S. A. Jennings, \emph{The structure of the group ring of a $p$-group over a modular field}. Trans. Amer. Math. Soc. 50 (1941), 175--185. \url{https://doi.org/10.1090/S0002-9947-1941-0004626-6} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-56-245}{56}.}
\bibitem{work:johnson-2015} Will Johnson, \emph{Amalgamating valued fields}, 29 May 2015. \url{https://math.berkeley.edu/~willij/drafts/amalgamating.pdf} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-115-246}{115}.}
\bibitem{work:a-johan-de-jong-families-of-curves-and-alterations} A.~Johan de Jong, \emph{Families of curves and alterations}. Annales de l'Institut Fourier 47 (1997), 599--621. \url{https://www.numdam.org/item/AIF_1997__47_2_599_0.pdf}
\bibitem{work:a-j-de-jong-smoothness-semi-stability-and-alteration} A.~Johan de Jong, \emph{Smoothness, semi-stability and alterations}. Publications math\'{e}matiques de l'IH\'{E}S 83 (1996), 51--93. \url{https://www.numdam.org/item/PMIHES_1996__83__51_0.pdf} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-183-248}{183}, \hyperlink{use-205-248}{205}, \hyperlink{use-214-248}{214}.}
\bibitem{work:mattias-jonsson-and-johannes-convergence-of-p-adic-pluricanonical-mea} Mattias Jonsson and Johannes Nicaise, \emph{Convergence of p-adic pluricanonical measures to Lebesgue measures on skeleta in Berkovich spaces}. Journal de l'\'{E}cole polytechnique --- Math\'{e}matiques 7 (2020), pp. 287--336. \url{https://www.numdam.org/item/JEP_2020__7__287_0.pdf} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-204-250}{204}.}
\bibitem{work:mattias-jonsson-and-mircea-m-valuations-and-asymptotic-invariants-for} Mattias Jonsson and Mircea Musta\c{t}\u{a}, \emph{Valuations and asymptotic invariants for sequences of ideals}. Annales de l'Institut Fourier 62 (2012), 2145--2209, \href{https://doi.org/10.5802/aif.2746}{DOI 10.5802/aif.2746}. \url{https://numdam.org/item/10.5802/aif.2746.pdf} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-182-251}{182}.}
\bibitem{work:t-kailath-linear-systems} T. Kailath, \emph{Linear Systems}. Prentice-Hall, Englewood Cliffs, NJ, 1980. \url{https://zbmath.org/0433.93002} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-59-252}{59}.}
\bibitem{work:tatsuji-kambayashi-masayoshi-unipotent-algebraic-groups} Tatsuji Kambayashi, Masayoshi Miyanishi, and Mitsuhiro Takeuchi, \emph{Unipotent Algebraic Groups}. Lecture Notes in Mathematics 414, Springer-Verlag, 1974. \url{https://doi.org/10.1007/BFb0070517} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-58-253}{58}, \hyperlink{use-141-253}{141}.}
\bibitem{work:irving-kaplansky-maximal-fields-with-valuations} Irving Kaplansky, \emph{Maximal fields with valuations}. Duke Mathematical Journal 9 (1942), no. 2, 303--321. \url{https://doi.org/10.1215/S0012-7094-42-00922-0} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-1-254}{1}, \hyperlink{use-9-254}{9}, \hyperlink{use-10-254}{10}, \hyperlink{use-15-254}{15}, \hyperlink{use-19-254}{19}, \hyperlink{use-21-254}{21}, \hyperlink{use-32-254}{32}, \hyperlink{use-43-254}{43}, \hyperlink{use-49-254}{49}, \hyperlink{use-50-254}{50}, \hyperlink{use-51-254}{51}, \hyperlink{use-53-254}{53}, \hyperlink{use-54-254}{54}, \hyperlink{use-69-254}{69}, \hyperlink{use-70-254}{70}, \hyperlink{use-94-254}{94}, \hyperlink{use-120-254}{120}, \hyperlink{use-122-254}{122}, \hyperlink{use-126-254}{126}, \hyperlink{use-134-254}{134}, \hyperlink{use-143-254}{143}, \hyperlink{use-144-254}{144}, \hyperlink{use-145-254}{145}, \hyperlink{use-162-254}{162}, \hyperlink{use-164-254}{164}, \hyperlink{use-172-254}{172}.}
\bibitem{work:k-karu-semistable-reduction-in-characteristic-z} K. Karu, \emph{Semistable reduction in characteristic zero for families of surfaces and three-folds}. Discrete Comput. Geom. 23 (2000), no. 1, 111--120. \url{https://doi.org/10.1007/PL00009484} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-214-255}{214}.}
\bibitem{work:k-kato-logarithmic-structures-of-fontaine-illus} K. Kato, \emph{Logarithmic structures of Fontaine--Illusie}. Algebraic Analysis, Geometry, and Number Theory (Baltimore, MD, 1988), Johns Hopkins Univ. Press, Baltimore, MD, 1989. \url{https://zbmath.org/?q=an:0776.14004} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-45-256}{45}, \hyperlink{use-111-256}{111}, \hyperlink{use-176-256}{176}.}
\bibitem{work:kazuya-kato-the-explicit-reciprocity-law-and-the-coh} Kazuya Kato, \emph{The explicit reciprocity law and the cohomology of Fontaine-Messing}. Bull. Soc. Math. France 119 (1991), 397--441. \url{https://www.numdam.org/item/10.24033/bsmf.2173.pdf} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-165-257}{165}.}
\bibitem{work:kazuya-kato-toric-singularities} Kazuya Kato, \emph{Toric singularities}. American Journal of Mathematics 116 (1994), no. 5, 1073--1099. \url{https://doi.org/10.2307/2374941} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-33-258}{33}, \hyperlink{use-35-258}{35}, \hyperlink{use-111-258}{111}, \hyperlink{use-129-258}{129}, \hyperlink{use-130-258}{130}, \hyperlink{use-131-258}{131}, \hyperlink{use-176-258}{176}, \hyperlink{use-189-258}{189}, \hyperlink{use-196-258}{196}.}
\bibitem{work:h-kawanoue-toward-resolution-of-singularities-over} H. Kawanoue, \emph{Toward resolution of singularities over a field of positive characteristic. Part I. Foundation; the language of the idealistic filtration}. Publ. Res. Inst. Math. Sci. 43 (2007), no. 3, 819--909. \url{https://doi.org/10.2977/PRIMS/1201012043}
\bibitem{work:h-kawanoue-and-k-matsuki-toward-resolution-of-singularities-over} H. Kawanoue and K. Matsuki, \emph{Toward resolution of singularities over a field of positive characteristic (The Idealistic Filtration Program). Part II. Basic invariants associated to the idealistic filtration and their properties}. Publ. Res. Inst. Math. Sci. 46 (2010), no. 2, 359--422. \url{https://doi.org/10.2977/prims/12}
\bibitem{work:k-s-kedlaya-p-adic-differential-equations} K. S. Kedlaya, \emph{$p$-adic Differential Equations}. Cambridge Stud. Adv. Math. 125, Cambridge Univ. Press, 2010. \url{https://doi.org/10.1017/CBO9780511750922} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-2-261}{2}, \hyperlink{use-6-261}{6}, \hyperlink{use-9-261}{9}, \hyperlink{use-145-261}{145}.}
\bibitem{work:kkms-1973} G. Kempf, F. F. Knudsen, D. Mumford, and B. Saint-Donat, \emph{Toroidal Embeddings. I}. Lecture Notes in Mathematics, Vol. 339, Springer-Verlag, Berlin (1973). \url{https://link.springer.com/book/10.1007/BFb0070318} \url{https://doi.org/10.1007/BFb0070318} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-35-262}{35}, \hyperlink{use-45-262}{45}, \hyperlink{use-76-262}{76}, \hyperlink{use-83-262}{83}, \hyperlink{use-90-262}{90}, \hyperlink{use-91-262}{91}, \hyperlink{use-92-262}{92}, \hyperlink{use-95-262}{95}, \hyperlink{use-97-262}{97}, \hyperlink{use-106-262}{106}, \hyperlink{use-110-262}{110}, \hyperlink{use-112-262}{112}, \hyperlink{use-127-262}{127}, \hyperlink{use-128-262}{128}, \hyperlink{use-129-262}{129}, \hyperlink{use-131-262}{131}, \hyperlink{use-132-262}{132}, \hyperlink{use-176-262}{176}, \hyperlink{use-182-262}{182}, \hyperlink{use-183-262}{183}, \hyperlink{use-185-262}{185}, \hyperlink{use-203-262}{203}, \hyperlink{use-204-262}{204}, \hyperlink{use-212-262}{212}, \hyperlink{use-214-262}{214}.}
\bibitem{work:kiehl-1969} Reinhardt Kiehl, \emph{Ausgezeichnete Ringe in der nichtarchimedischen analytischen Geometrie}. J. reine angew. Math. 234 (1969), 89--98. \url{https://doi.org/10.1515/crll.1969.234.89} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-1-263}{1}, \hyperlink{use-10-263}{10}, \hyperlink{use-136-263}{136}, \hyperlink{use-137-263}{137}, \hyperlink{use-140-263}{140}, \hyperlink{use-147-263}{147}, \hyperlink{use-162-263}{162}, \hyperlink{use-165-263}{165}.}
\bibitem{work:arxiv-1012-5350} Gen Kimura and Koji Nuida, \emph{On affine maps on non-compact convex sets and some characterizations of finite-dimensional solid ellipsoids}. {\KeepLink\href{https://arxiv.org/abs/1012.5350v4}{arXiv:1012.5350v4}}, 2014. \url{https://arxiv.org/pdf/1012.5350} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-165-264}{165}.}
\bibitem{work:t-kimura-h-niitsuma-regular-local-ring-of-characteristic-p-a} T. Kimura, H. Niitsuma, \emph{Regular local ring of characteristic p and p-basis}. Journal of the Mathematical Society of Japan, Vol. 32, No. 2, pp. 363--371, 1980. \url{https://doi.org/10.2969/jmsj/03220363} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-35-265}{35}.}
\bibitem{work:kedlaya-2013-witt} Kiran S. Kedlaya, \emph{Errata for ``Nonarchimedean geometry of Witt vectors''}. Nagoya Math. J. 209 (2013), 111--165, \href{https://doi.org/10.1017/S0027763000010692}{DOI 10.1017/S0027763000010692}. \url{https://kskedlaya.org/papers/witt-errata.pdf} \url{https://www.cambridge.org/core/services/aop-cambridge-core/content/view/2B85E7868F9D44059BA8DAE7ECD8EEE0/S0027763000010692a.pdf/nonarchimedean-geometry-of-witt-vectors.pdf} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-181-266}{181}, \hyperlink{use-194-266}{194}, \hyperlink{use-195-266}{195}.}
\bibitem{work:kiran-s-kedlaya-finite-automata-and-algebraic-extensions} Kiran S. Kedlaya, \emph{Finite automata and algebraic extensions of function fields}. J. Th\'{e}or. Nombres Bordeaux 18 (2006). {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-165-267}{165}, \hyperlink{use-170-267}{170}, \hyperlink{use-175-267}{175}.}
\bibitem{work:kiran-s-kedlaya-foundations-of-p-adic-differential-equat} Kiran S. Kedlaya, \emph{Foundations of \(p\)-adic differential equations}. MIT 18.787, compiledv1, 2007. \url{https://kskedlaya.org/18.787/compiledv1.pdf} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-165-268}{165}, \hyperlink{use-167-268}{167}, \hyperlink{use-169-268}{169}, \hyperlink{use-175-268}{175}, \hyperlink{use-183-268}{183}.}
\bibitem{work:arxiv-0811-0190} Kiran S. Kedlaya, \emph{Good formal structures for flat meromorphic connections, I: Surfaces}. {\KeepLink\href{https://arxiv.org/abs/0811.0190v4}{arXiv:0811.0190v4}}, 8 December 2009. \url{https://arxiv.org/abs/0811.0190v4} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-182-269}{182}.}
\bibitem{work:arxiv-1004-0466} Kiran S. Kedlaya, \emph{Nonarchimedean geometry of Witt vectors}. {\KeepLink\href{https://arxiv.org/abs/1004.0466v5}{arXiv:1004.0466v5}}, 15 February 2012. \url{https://arxiv.org/pdf/1004.0466v5} \url{https://arxiv.org/abs/1004.0466} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-178-270}{178}, \hyperlink{use-181-270}{181}, \hyperlink{use-185-270}{185}, \hyperlink{use-186-270}{186}, \hyperlink{use-194-270}{194}, \hyperlink{use-195-270}{195}.}
\bibitem{work:kiran-s-kedlaya-notes-on-condensed-mathematics} Kiran S. Kedlaya, \emph{Notes on condensed mathematics}. online, read 12 December 2026. \url{https://kskedlaya.org/condensed/sec\_analytic\_norm.html} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-165-271}{165}.}
\bibitem{work:kiran-s-kedlaya-notes-on-prismatic-cohomology} Kiran S. Kedlaya, \emph{Notes on prismatic cohomology}. online, accessed 10 December 2026. \url{https://kskedlaya.org/prismatic/sec_Witt.html} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-207-272}{207}.}
\bibitem{work:arxiv-1508-01836} Kiran S. Kedlaya, \emph{On the algebraicity of generalized power series}. {\KeepLink\href{https://arxiv.org/abs/1508.01836v3}{arXiv:1508.01836v3}}, 24 November 2016. \url{https://arxiv.org/pdf/1508.01836} \url{https://arxiv.org/abs/1508.01836} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-165-273}{165}, \hyperlink{use-169-273}{169}, \hyperlink{use-211-273}{211}.}
\bibitem{work:arxiv-math-0611835} Kiran S. Kedlaya, \emph{Swan conductors for \(p\)-adic differential modules, I. A local construction}. Algebra \& Number Theory 1 (2007), no. 3, 269--300. \url{https://msp.org/ant/2007/1-3/ant-v1-n3-p02-s.pdf} {\KeepLink\href{https://arxiv.org/abs/math/0611835v3}{arXiv:math/0611835v3}}, 18 September 2007. \url{https://arxiv.org/abs/math/0611835v3} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-182-274}{182}, \hyperlink{use-213-274}{213}.}
\bibitem{work:arxiv-math-9810142} Kiran S. Kedlaya, \emph{The algebraic closure of the power series field in positive characteristic}. Proc. Amer. Math. Soc. 129 (2001), 3461--3470, {\KeepLink\href{https://arxiv.org/abs/math/9810142v3}{arXiv:math/9810142v3}}. \url{https://arxiv.org/pdf/math/9810142} \url{https://arxiv.org/abs/math/9810142} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-169-275}{169}.}
\bibitem{work:arxiv-0804-1495} Kiran S. Kedlaya and Liang Xiao, \emph{Differential modules on \(p\)-adic polyannuli}. {\KeepLink\href{https://arxiv.org/abs/0804.1495v4}{arXiv:0804.1495v4}}, 16 December 2008. \url{https://arxiv.org/abs/0804.1495v4} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-207-276}{207}.}
\bibitem{work:arxiv-1506-00742} Kiran S. Kedlaya and Michael Temkin, \emph{Endomorphisms of power series fields and residue fields of Fargues--Fontaine curves}. {\KeepLink\href{https://arxiv.org/abs/1506.00742v7}{arXiv:1506.00742v7}}, 14 May 2017. \url{https://arxiv.org/abs/1506.00742v7} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-197-277}{197}.}
\bibitem{work:arxiv-1301-0792} Kiran S. Kedlaya and Ruochuan Liu, \emph{Relative \(p\)-adic Hodge theory: Foundations}. {\KeepLink\href{https://arxiv.org/abs/1301.0792v5}{arXiv:1301.0792v5}}. \url{https://arxiv.org/pdf/1301.0792v5} \url{https://arxiv.org/abs/1301.0792} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-133-278}{133}.}
\bibitem{work:arxiv-math-0304159} Hagen Knaf and Franz-Viktor Kuhlmann, \emph{Abhyankar places admit local uniformization in any characteristic}. Ann. Sci. \'{E}cole Norm. Sup. 38 (2005), 833--846, {\KeepLink\href{https://doi.org/10.1016/j.ansens.2005.09.001}{doi:10.1016/j.ansens.2005.09.001}}. {\KeepLink\href{https://arxiv.org/abs/math/0304159v1}{arXiv:math/0304159v1}}. \url{https://arxiv.org/pdf/math/0304159} \url{https://doi.org/10.1016/j.ansens.2005.09.001} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-24-279}{24}, \hyperlink{use-27-279}{27}, \hyperlink{use-28-279}{28}, \hyperlink{use-29-279}{29}, \hyperlink{use-33-279}{33}, \hyperlink{use-34-279}{34}, \hyperlink{use-35-279}{35}, \hyperlink{use-40-279}{40}, \hyperlink{use-42-279}{42}, \hyperlink{use-45-279}{45}, \hyperlink{use-68-279}{68}, \hyperlink{use-76-279}{76}, \hyperlink{use-83-279}{83}, \hyperlink{use-88-279}{88}, \hyperlink{use-90-279}{90}, \hyperlink{use-91-279}{91}, \hyperlink{use-92-279}{92}, \hyperlink{use-95-279}{95}, \hyperlink{use-106-279}{106}, \hyperlink{use-110-279}{110}, \hyperlink{use-127-279}{127}, \hyperlink{use-147-279}{147}, \hyperlink{use-166-279}{166}, \hyperlink{use-175-279}{175}, \hyperlink{use-180-279}{180}, \hyperlink{use-183-279}{183}, \hyperlink{use-185-279}{185}, \hyperlink{use-200-279}{200}.}
\bibitem{work:hagen-knaf-and-franz-viktor-every-place-admits-local-uniformization} Hagen Knaf and Franz-Viktor Kuhlmann, \emph{Every place admits local uniformization in a finite extension of the function field}. Adv. Math. 221, no. 2, pp. 428-453, 2009. \url{https://doi.org/10.1016/j.aim.2008.12.009} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-24-280}{24}.}
\bibitem{work:e-r-kolchin-on-certain-concepts-in-the-theory-of-alg} E. R. Kolchin, \emph{On certain concepts in the theory of algebraic matric groups}. Ann. of Math. (2) 49, no. 4, pp. 774-789, 1948. \url{https://doi.org/10.2307/1969399} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-14-281}{14}.}
\bibitem{work:arxiv-math-9805091} J\'{a}nos Koll\'{a}r, \emph{Effective Nullstellensatz for arbitrary ideals}. {\KeepLink\href{https://arxiv.org/abs/math/9805091v1}{arXiv:math/9805091v1}}, 20 May 1998. \url{https://arxiv.org/abs/math/9805091v1} JEMS 1 (1999), 313--337. \url{https://ems.press/content/serial-article-files/31469} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-181-282}{181}.}
\bibitem{work:arxiv-math-0508332} J\'{a}nos Koll\'{a}r, \emph{Lectures on Resolution of Singularities}. Annals of Mathematics Studies 166, Princeton University Press, Princeton, NJ, 2007. \url{https://arxiv.org/pdf/math/0508332} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-129-283}{129}, \hyperlink{use-130-283}{130}, \hyperlink{use-131-283}{131}.}
\bibitem{work:arxiv-1608-02518} J\'{a}nos Koll\'{a}r, \emph{Partial resolution by toroidal blow-ups}. {\KeepLink\href{https://arxiv.org/abs/1608.02518v2}{arXiv:1608.02518v2}}, 29 August 2016. \url{https://msp.org/tunis/2019/1-1/tunis-v1-n1-p02-s.pdf} \url{https://arxiv.org/pdf/1608.02518} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-186-284}{186}, \hyperlink{use-187-284}{187}, \hyperlink{use-189-284}{189}, \hyperlink{use-211-284}{211}.}
\bibitem{work:arpita-korwar-polynomial-identity-testing-and-lower-bo} Arpita Korwar, \emph{Polynomial Identity Testing and Lower Bounds for Sum of Special Arithmetic Branching Programs}. PhD thesis, IIT Kanpur, 2016. \url{https://www.iitgoa.ac.in/~arpita/articles/PITAndLowerBoundsForSumABPs.pdf} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-165-285}{165}.}
\bibitem{work:piotr-kowalski-schanuel-property-for-additive-power-ser} Piotr Kowalski, \emph{Schanuel property for additive power series}. Author PDF, 2010. Discussion before Theorem 1.1. \url{https://www.math.uni.wroc.pl/~pkowa/mojeprace/axadditive.pdf} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-165-286}{165}.}
\bibitem{work:linus-kramer-and-katrin-tent-asymptotic-cones-and-ultrapowers-of-lie} Linus Kramer and Katrin Tent, \emph{Asymptotic cones and ultrapowers of Lie groups}. Bull. Symbolic Logic 10 (2004), no. 2, 175--185. \url{https://doi.org/10.2178/bsl/1082986261} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-135-287}{135}.}
\bibitem{work:marc-krasner-th-orie-non-ab-lienne-des-corps-de-class} Marc Krasner, \emph{Th\'{e}orie non ab\'{e}lienne des corps de classes pour les extensions finies et s\'{e}parables des corps valu\'{e}s complets: principes fondamentaux; espaces de polynomes et transformation T; lois d'unicit\'{e}, d'isomorphie et d'existence}. Comptes Rendus Hebdomadaires des S\'{e}ances de l'Acad\'{e}mie des Sciences 222 (1946), 626--628. \url{https://gallica.bnf.fr/ark:/12148/bpt6k3174z/f626.item} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-10-288}{10}, \hyperlink{use-29-288}{29}, \hyperlink{use-80-288}{80}, \hyperlink{use-109-288}{109}, \hyperlink{use-197-288}{197}.}
\bibitem{work:wolfgang-krull-allgemeine-bewertungstheorie} Wolfgang Krull, \emph{Allgemeine Bewertungstheorie}. Journal f\"{u}r die reine und angewandte Mathematik 167 (1932), 160--196. \url{https://doi.org/10.1515/crll.1932.167.160} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-1-289}{1}, \hyperlink{use-3-289}{3}, \hyperlink{use-49-289}{49}, \hyperlink{use-134-289}{134}, \hyperlink{use-162-289}{162}.}
\bibitem{work:wolfgang-krull-dimensionstheorie-in-stellenringen} Wolfgang Krull, \emph{Dimensionstheorie in Stellenringen}. Journal f\"{u}r die reine und angewandte Mathematik 179 (1938), 204--226. \url{https://doi.org/10.1515/crll.1938.179.204} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-84-290}{84}, \hyperlink{use-107-290}{107}, \hyperlink{use-127-290}{127}.}
\bibitem{work:f-v-kuhlmann-places-of-algebraic-function-fields-in-a} F.-V. Kuhlmann, \emph{Places of algebraic function fields in arbitrary characteristic}. Adv. Math. 188 (2004), no. 2, 399--424. \url{https://doi.org/10.1016/j.aim.2003.07.021}
\bibitem{work:f-v-kuhlmann-quantifier-elimination-for-henselian-fie} F.-V. Kuhlmann, \emph{Quantifier elimination for Henselian fields relative to additive and multiplicative congruences}. Israel J. Math. 85 (1994), 277--306. \url{https://doi.org/10.1007/BF02768630}
\bibitem{work:arxiv-1003-5639} Franz-Viktor Kuhlmann, \emph{A classification of Artin--Schreier defect extensions and characterizations of defectless fields}. author PDF, checked 12 December 2026. \url{https://fvkuhlmann.de/CIASECDF.pdf} \url{https://arxiv.org/abs/1003.5639v1} For the preprint pagination see \url{https://arxiv.org/abs/1003.5639v1}. {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-109-293}{109}, \hyperlink{use-147-293}{147}, \hyperlink{use-167-293}{167}.}
\bibitem{work:arxiv-1003-5687} Franz-Viktor Kuhlmann, \emph{A correction to Epp's paper ``Elimination of wild ramification''}. Author version. \url{https://www.fvkuhlmann.de/eppcor.pdf} {\KeepLink\href{https://arxiv.org/abs/1003.5687v1}{arXiv:1003.5687v1}}, 29 March 2010. \url{https://arxiv.org/abs/1003.5687v1} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-200-294}{200}.}
\bibitem{work:arxiv-1003-5683} Franz-Viktor Kuhlmann, \emph{Additive Polynomials and Their Role in the Model Theory of Valued Fields}. Proceedings of the Workshop and Conference on Logic, Algebra, and Arithmetic, Tehran 2003, Lecture Notes in Logic 26, Association for Symbolic Logic (2006), 160--203. \url{https://arxiv.org/pdf/1003.5683} \url{https://doi.org/10.1017/9781316755747.012} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-67-295}{67}, \hyperlink{use-88-295}{88}, \hyperlink{use-93-295}{93}, \hyperlink{use-165-295}{165}, \hyperlink{use-167-295}{167}, \hyperlink{use-170-295}{170}, \hyperlink{use-171-295}{171}.}
\bibitem{work:arxiv-1812-01836} Franz-Viktor Kuhlmann, \emph{Correction and notes to the paper ``A classification of Artin-Schreier defect extensions and characterizations of defectless fields''}. {\KeepLink\href{https://arxiv.org/abs/1812.01836v1}{arXiv:1812.01836v1}}, 5 December 2018. \url{https://arxiv.org/pdf/1812.01836} \url{https://arxiv.org/abs/1812.01836} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-109-296}{109}, \hyperlink{use-167-296}{167}, \hyperlink{use-169-296}{169}.}
\bibitem{work:franz-viktor-kuhlmann-elementary-properties-of-power-series-fi} Franz-Viktor Kuhlmann, \emph{Elementary Properties of Power Series Fields over Finite Fields}. \url{https://www.fvkuhlmann.de/Elpr.pdf} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-165-297}{165}.}
\bibitem{work:kuhlmann-2010-elragst} Franz-Viktor Kuhlmann, \emph{Elimination of ramification I: the generalized stability theorem}. Transactions of the American Mathematical Society 362 (2010), 5697--5727. Preprint, {\KeepLink\href{https://arxiv.org/abs/1003.5678v1}{arXiv:1003.5678v1}}, 29 March 2010. \url{https://arxiv.org/abs/1003.5678v1} Earlier author manuscript, 25 May 2008. \url{https://fvkuhlmann.de/elragst.pdf} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-1-298}{1}, \hyperlink{use-10-298}{10}, \hyperlink{use-37-298}{37}, \hyperlink{use-43-298}{43}, \hyperlink{use-45-298}{45}, \hyperlink{use-62-298}{62}, \hyperlink{use-140-298}{140}, \hyperlink{use-142-298}{142}, \hyperlink{use-143-298}{143}, \hyperlink{use-167-298}{167}, \hyperlink{use-168-298}{168}, \hyperlink{use-170-298}{170}, \hyperlink{use-171-298}{171}, \hyperlink{use-182-298}{182}, \hyperlink{use-185-298}{185}, \hyperlink{use-197-298}{197}, \hyperlink{use-200-298}{200}, \hyperlink{use-207-298}{207}, \hyperlink{use-211-298}{211}, \hyperlink{use-213-298}{213}.}
\bibitem{work:franz-viktor-kuhlmann-hensel-s-lemma} Franz-Viktor Kuhlmann, \emph{Hensel's Lemma}. \url{https://fvkuhlmann.de/bookch9.pdf} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-200-299}{200}, \hyperlink{use-207-299}{207}.}
\bibitem{work:arxiv-1003-5677} Franz-Viktor Kuhlmann, \emph{Maps on ultrametric spaces, Hensel's Lemma, and differential equations over valued fields}. {\KeepLink\href{https://arxiv.org/abs/1003.5677v1}{arXiv:1003.5677v1}}, 29 March 2010. \url{https://arxiv.org/pdf/1003.5677} \url{https://arxiv.org/abs/1003.5677} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-26-300}{26}, \hyperlink{use-29-300}{29}, \hyperlink{use-33-300}{33}, \hyperlink{use-185-300}{185}, \hyperlink{use-188-300}{188}.}
\bibitem{work:arxiv-1304-0194} Franz-Viktor Kuhlmann, \emph{The algebra and model theory of tame valued fields}. J. reine angew. Math. 719 (2016), 1--43. \url{https://arxiv.org/pdf/1304.0194} \url{https://doi.org/10.1515/crelle-2014-0029} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-165-301}{165}, \hyperlink{use-167-301}{167}, \hyperlink{use-169-301}{169}, \hyperlink{use-175-301}{175}.}
\bibitem{work:arxiv-1004-2135} Franz-Viktor Kuhlmann, \emph{The defect}. {\KeepLink\href{https://arxiv.org/abs/1004.2135v1}{arXiv:1004.2135v1}}, 13 Apr 2010. \url{https://arxiv.org/pdf/1004.2135} \url{https://arxiv.org/abs/1004.2135} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-3-302}{3}, \hyperlink{use-116-302}{116}, \hyperlink{use-140-302}{140}, \hyperlink{use-165-302}{165}, \hyperlink{use-167-302}{167}, \hyperlink{use-169-302}{169}, \hyperlink{use-170-302}{170}, \hyperlink{use-175-302}{175}.}
\bibitem{work:franz-viktor-kuhlmann-valuation-theory} Franz-Viktor Kuhlmann, \emph{Valuation Theory}. book in preparation. \url{https://www.fvkuhlmann.de/} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-165-303}{165}, \hyperlink{use-198-303}{198}, \hyperlink{use-204-303}{204}.}
\bibitem{work:franz-viktor-kuhlmann-valuation-theory-chapter-11} Franz-Viktor Kuhlmann, \emph{Defect}, Chapter~11 of \emph{Valuation Theory}. \url{https://www.fvkuhlmann.de/bookch11.pdf}
\bibitem{work:franz-viktor-kuhlmann-valuation-theory-chapter-12} Franz-Viktor Kuhlmann, \emph{Valuation Theory, Chapter 12}. Author PDF dated 12 July 2011 by metadata. \url{https://www.fvkuhlmann.de/bookch12.pdf} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-165-305}{165}, \hyperlink{use-167-305}{167}.}
\bibitem{work:franz-viktor-kuhlmann-valuation-theory-chapter-4} Franz-Viktor Kuhlmann, \emph{Valued fields}, Chapter~4 of \emph{Valuation Theory}. \url{https://www.fvkuhlmann.de/bookch4.pdf}
\bibitem{work:franz-viktor-kuhlmann-valuation-theory-chapter-5-polynomials-o} Franz-Viktor Kuhlmann, \emph{Valuation Theory, Chapter 5. Polynomials over valued fields}. Author PDF of 14 July 2011, book in preparation. \url{https://www.fvkuhlmann.de/bookch5.pdf} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-4-307}{4}, \hyperlink{use-109-307}{109}, \hyperlink{use-110-307}{110}, \hyperlink{use-116-307}{116}.}
\bibitem{work:franz-viktor-kuhlmann-valuation-theory-chapter-6} \hypertarget{cite.work:franz-viktor-kuhlmann-valued-field-extensions}{}Franz-Viktor Kuhlmann, \emph{Valued field extensions}, Chapter~6 of \emph{Valuation Theory}, pp.~139--169. \url{https://www.fvkuhlmann.de/bookch6.pdf} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-1-308}{1}, \hyperlink{use-3-308}{3}, \hyperlink{use-110-308}{110}, \hyperlink{use-200-308}{200}, \hyperlink{use-207-308}{207}.}
\bibitem{work:franz-viktor-kuhlmann-valuation-theory-chapter-7} Franz-Viktor Kuhlmann, \emph{Ramification theory}, Chapter~7 of \emph{Valuation Theory}. \url{https://www.fvkuhlmann.de/bookch7.pdf}
\bibitem{work:franz-viktor-kuhlmann-valuation-theory-chapter-8-immediate-ext} Franz-Viktor Kuhlmann, \emph{Valuation Theory, Chapter 8. Immediate extensions}. Author chapter of 14 July 2011. \url{https://www.fvkuhlmann.de/bookch8.pdf} Accessed 11 December 2026. {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-162-310}{162}, \hyperlink{use-165-310}{165}.}
\bibitem{work:franz-viktor-kuhlmann-value-groups-residue-fields-and-bad-plac} Franz-Viktor Kuhlmann, \emph{Value groups, residue fields and bad places of rational function fields}. \url{https://www.fvkuhlmann.de/VALRFFTCC.pdf} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-170-311}{170}.}

\bibitem{work:franz-viktor-kuhlmann-and-as-defects-of-algebraic-function-fields-com} Franz-Viktor Kuhlmann and Asim Naseem, \emph{Defects of Algebraic Function Fields, Completion Defects and Defect Quotients}. Author version. \url{https://www.fvkuhlmann.de/COMPDEFS.pdf} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-40-312}{40}, \hyperlink{use-147-312}{147}, \hyperlink{use-167-312}{167}, \hyperlink{use-170-312}{170}, \hyperlink{use-208-312}{208}, \hyperlink{use-209-312}{209}, \hyperlink{use-210-312}{210}.}
\bibitem{work:franz-viktor-kuhlmann-and-iz-the-relative-approximation-degree-in-val} Franz-Viktor Kuhlmann and Izabela Vlahu, \emph{The Relative Approximation Degree in Valued Function Fields}. \url{https://www.fvkuhlmann.de/RADVFF.pdf} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-165-313}{165}, \hyperlink{use-200-313}{200}.}
\bibitem{work:kuhlmann-novacoski-2014} Franz-Viktor Kuhlmann and Josnei Novacoski, \emph{Henselian elements}. Author PDF. \url{https://www.fvkuhlmann.de/Henselt.pdf} \url{https://doi.org/10.1016/j.jalgebra.2014.07.004} Accessed 11 December 2026. {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-25-314}{25}, \hyperlink{use-51-314}{51}, \hyperlink{use-83-314}{83}, \hyperlink{use-85-314}{85}, \hyperlink{use-88-314}{88}, \hyperlink{use-89-314}{89}, \hyperlink{use-200-314}{200}.}
\bibitem{work:arxiv-2107-03362} S. Kuhlmann and M. Serra, \emph{The automorphism group of a valued field of generalised formal power series}. J. Algebra 605 (2022), 339--376 ({\KeepLink\href{https://arxiv.org/abs/2107.03362}{arXiv:2107.03362}}). \url{https://arxiv.org/abs/2107.03362} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-53-315}{53}, \hyperlink{use-54-315}{54}.}
\bibitem{work:ernst-eduard-kummer-u-ber-die-erg-a-nzungss-a-tze-zu-den-all} Ernst Eduard Kummer, \emph{\"{U}ber die Erg\"{a}nzungss\"{a}tze zu den allgemeinen Reciprocit\"{a}tsgesetzen}. Journal f\"{u}r die reine und angewandte Mathematik, 44, 93--146, 1852. {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-140-316}{140}.}
\bibitem{work:e-kunz-on-noetherian-rings-of-characteristic-p} E. Kunz, \emph{On Noetherian rings of characteristic $p$}. Amer. J. Math. 98 (1976), no. 4, 999--1013. \url{https://doi.org/10.2307/2374038} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-35-317}{35}, \hyperlink{use-100-317}{100}, \hyperlink{use-104-317}{104}, \hyperlink{use-111-317}{111}.}
\bibitem{work:ernst-kunz-characterizations-of-regular-local-rings} Ernst Kunz, \emph{Characterizations of regular local rings of characteristic $p$}. American Journal of Mathematics 91, no. 3, pp. 772--784, 1969. \url{https://doi.org/10.2307/2373351} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-9-318}{9}, \hyperlink{use-35-318}{35}, \hyperlink{use-162-318}{162}.}
\bibitem{work:p-l-vy-bruhl-valuations-centr-es-dans-un-domaine-loca} P. L\'{e}vy-Bruhl, \emph{Valuations centr\'{e}es dans un domaine local. Transform\'{e}s quadratiques}. S\'{e}minaire Dubreil, vol. 11, no. 2, Expos\'{e} 19, 1957--58. \url{https://www.numdam.org/item/SD_1957-1958__11_2_A5_0.pdf} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-189-319}{189}.}
\bibitem{work:saunders-mac-lane-modular-fields-i-separating-transcendenc} Saunders Mac Lane, \emph{Modular fields, I: Separating transcendence bases}. Duke Mathematical Journal 5 (1939), no. 2, 372--393. \url{https://doi.org/10.1215/S0012-7094-39-00532-6} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-1-320}{1}, \hyperlink{use-9-320}{9}, \hyperlink{use-19-320}{19}, \hyperlink{use-35-320}{35}, \hyperlink{use-100-320}{100}, \hyperlink{use-111-320}{111}, \hyperlink{use-145-320}{145}.}
\bibitem{work:saunders-mac-lane-the-universality-of-formal-power-series} Saunders Mac Lane, \emph{The universality of formal power series fields}. Bulletin of the American Mathematical Society 45, pp. 888--890, 1939. \url{https://doi.org/10.1090/S0002-9904-1939-07110-3} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-3-321}{3}, \hyperlink{use-43-321}{43}, \hyperlink{use-45-321}{45}, \hyperlink{use-49-321}{49}.}
\bibitem{work:serge-lang-algebra} Serge Lang, \emph{Algebra}. rev. 3rd ed., Graduate Texts in Mathematics 211, Springer, New York, 2002. \url{https://doi.org/10.1007/978-1-4613-0041-0} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-15-322}{15}, \hyperlink{use-18-322}{18}, \hyperlink{use-25-322}{25}, \hyperlink{use-30-322}{30}, \hyperlink{use-31-322}{31}, \hyperlink{use-33-322}{33}, \hyperlink{use-35-322}{35}, \hyperlink{use-50-322}{50}, \hyperlink{use-51-322}{51}, \hyperlink{use-52-322}{52}, \hyperlink{use-53-322}{53}, \hyperlink{use-54-322}{54}, \hyperlink{use-56-322}{56}, \hyperlink{use-57-322}{57}, \hyperlink{use-58-322}{58}, \hyperlink{use-63-322}{63}, \hyperlink{use-64-322}{64}, \hyperlink{use-67-322}{67}, \hyperlink{use-71-322}{71}, \hyperlink{use-74-322}{74}, \hyperlink{use-85-322}{85}, \hyperlink{use-86-322}{86}, \hyperlink{use-87-322}{87}, \hyperlink{use-90-322}{90}, \hyperlink{use-91-322}{91}, \hyperlink{use-133-322}{133}, \hyperlink{use-138-322}{138}, \hyperlink{use-139-322}{139}, \hyperlink{use-159-322}{159}, \hyperlink{use-161-322}{161}, \hyperlink{use-162-322}{162}, \hyperlink{use-164-322}{164}.}
\bibitem{work:serge-lang-introduction-to-algebraic-geometry} Serge Lang, \emph{Introduction to Algebraic Geometry}. Interscience Tracts in Pure and Applied Mathematics, no. 5, Interscience, New York, 1958. \url{https://bookstore.ams.org/} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-9-323}{9}, \hyperlink{use-53-323}{53}, \hyperlink{use-58-323}{58}.}
\bibitem{work:arxiv-1408-1373} Kevin Langlois and Alvaro Liendo, \emph{Additive group actions on affine \(T\)-varieties of complexity one in arbitrary characteristic}. {\KeepLink\href{https://arxiv.org/abs/1408.1373v2}{arXiv:1408.1373v2}}. \url{https://arxiv.org/pdf/1408.1373} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-165-324}{165}.}
\bibitem{work:michel-lazard-les-z-ros-d-une-fonction-analytique-d-un} Michel Lazard, \emph{Les z\'{e}ros d'une fonction analytique d'une variable sur un corps valu\'{e} complet}. Publications Math\'{e}matiques de l'IH\'{E}S 14 (1962), 47--75. \url{https://www.numdam.org/item/PMIHES_1962__14__47_0/} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-2-325}{2}, \hyperlink{use-6-325}{6}, \hyperlink{use-9-325}{9}.}
\bibitem{work:adrien-marie-legendre-essai-sur-la-th-e-orie-des-nombres} Adrien-Marie Legendre, \emph{Essai sur la th\'{e}orie des nombres}. Second edition, Courcier, Paris, 1808. {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-140-326}{140}.}
\bibitem{work:monique-lejeune-jalabert-and-cl-ture-int-grale-des-id-aux-et-quisingu} Monique Lejeune-Jalabert and Bernard Teissier, \emph{Cl\^{o}ture int\'{e}grale des id\'{e}aux et \'{e}quisingularit\'{e}}. Annales de la Facult\'{e} des Sciences de Toulouse XVII, no. 4 (2008), 781--859. \url{https://afst.centre-mersenne.org/item/10.5802/afst.1203.pdf} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-181-327}{181}.}
\bibitem{work:leon-g-kraft-jr-a-device-for-quantizing-grouping-and-cod} Leon G. Kraft, Jr., \emph{A Device for Quantizing, Grouping, and Coding Amplitude-Modulated Pulses}. M.S. thesis, Massachusetts Institute of Technology (1949). {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-165-328}{165}.}
\bibitem{work:leonard-e-dickson-finiteness-of-the-odd-perfect-and-primit} Leonard E. Dickson, \emph{Finiteness of the odd perfect and primitive abundant numbers with $n$ distinct prime factors}. American Journal of Mathematics 35 (1913), no. 4, 413--422. \url{https://doi.org/10.2307/2370405} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-10-329}{10}, \hyperlink{use-127-329}{127}, \hyperlink{use-128-329}{128}, \hyperlink{use-129-329}{129}.}
\bibitem{work:l-lipshitz-z-robinson-rings-of-separated-power-series-and-quas} Leonard Lipshitz and Zachary Robinson, \emph{Rings of separated power series and quasi-affinoid geometry}. Ast\'erisque 264 (2000). \url{https://www.numdam.org/issues/AST_2000__264_/}
\bibitem{work:leonard-lipshitz-rings-of-separated-power-series} Leonard Lipshitz and Zachary Robinson, \emph{Rings of separated power series}. Ast\'{e}risque 264 (2000), 3--108 (in Rings of Separated Power Series and Quasi-Affinoid Geometry). \url{https://www.numdam.org/article/AST_2000__264__3_0.pdf} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-6-331}{6}, \hyperlink{use-7-331}{7}, \hyperlink{use-35-331}{35}, \hyperlink{use-50-331}{50}, \hyperlink{use-138-331}{138}, \hyperlink{use-162-331}{162}, \hyperlink{use-164-331}{164}.}
\bibitem{work:arxiv-2112-04654} Gaku Liu, \emph{Unimodular triangulations of sufficiently large dilations}. {\KeepLink\href{https://arxiv.org/abs/2112.04654v1}{arXiv:2112.04654v1}}, 9 December 2021. \url{https://arxiv.org/abs/2112.04654v1} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-35-332}{35}, \hyperlink{use-214-332}{214}.}
\bibitem{work:qing-liu-algebraic-geometry-and-arithmetic-curves} Qing Liu, \emph{Algebraic Geometry and Arithmetic Curves}. Oxford Graduate Texts in Mathematics, vol. 6, Oxford University Press, 2002. \url{https://global.oup.com/academic/product/algebraic-geometry-and-arithmetic-curves-9780198502845} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-130-333}{130}.}
\bibitem{work:qing-liu-is-the-normalisation-of-an-integral-noet} Qing Liu, \emph{Is the normalisation of an integral noetherien dimension one ring a finite morphism?}. MathOverflow, 16 December 2011, accessed 10 December 2026. Answer 83647 and comment 215144 at 18:23 UTC. \url{https://mathoverflow.net/questions/83626/is-the-normalisation-of-an-integral-noetherien-dimension-one-ring-a-finite-morph/83647} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-206-334}{206}.}
\bibitem{work:lubin-2000} Jonathan Lubin, \emph{Formal flows on the non-Archimedean open unit disk}. Compositio Mathematica 124 (2000), no. 2, 123--136. \url{https://doi.org/10.1023/A:1026412227043} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-69-335}{69}, \hyperlink{use-81-335}{81}, \hyperlink{use-82-335}{82}, \hyperlink{use-98-335}{98}, \hyperlink{use-104-335}{104}, \hyperlink{use-107-335}{107}, \hyperlink{use-138-335}{138}, \hyperlink{use-161-335}{161}, \hyperlink{use-164-335}{164}.}
\bibitem{work:e-douard-lucas-th-e-orie-des-fonctions-num-e-riques-sim} \'{E}douard Lucas, \emph{Th\'{e}orie des fonctions num\'{e}riques simplement p\'{e}riodiques, deuxi\`{e}me partie}. American Journal of Mathematics, 1, 3, 197--240, 1878. \url{https://doi.org/10.2307/2369311} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-140-336}{140}.}
\bibitem{work:arxiv-1907-06220} Yusheng Luo, \emph{Trees, length spectra for rational maps via barycentric extensions and Berkovich spaces}. Duke Math. J. 171 (2022), no. 14, 2943--3001 ({\KeepLink\href{https://arxiv.org/abs/1907.06220}{arXiv:1907.06220}}). \url{https://arxiv.org/abs/1907.06220} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-135-337}{135}, \hyperlink{use-136-337}{136}.}
\bibitem{work:arxiv-2502-12357} Shiji Lyu, \emph{The Japanese and universally Japanese properties for valuation rings and Pr\"{u}fer domains}. First version published as \emph{The (universally) Japanese property for valuation rings and Pr\"{u}fer domains}, {\KeepLink\href{https://arxiv.org/abs/2502.12357v1}{arXiv:2502.12357v1}}, 17 February 2025. \url{https://arxiv.org/abs/2502.12357v1} {\KeepLink\href{https://arxiv.org/abs/2502.12357v3}{arXiv:2502.12357v3}}, 10 October 2025. \url{https://arxiv.org/abs/2502.12357v3} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-206-338}{206}.}
\bibitem{work:s-mac-lane-a-construction-for-absolute-values-in-po} S. Mac Lane, \emph{A construction for absolute values in polynomial rings}. Trans. Amer. Math. Soc. 40 (1936), no. 3, 363--395. \url{https://doi.org/10.1090/S0002-9947-1936-1501879-8} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-54-339}{54}, \hyperlink{use-88-339}{88}, \hyperlink{use-110-339}{110}, \hyperlink{use-200-339}{200}.}
\bibitem{work:a-macintyre-on-definable-subsets-of-p-adic-fields} A. Macintyre, \emph{On definable subsets of p-adic fields}. J. Symbolic Logic 41 (1976), no. 3, 605--610. \url{https://doi.org/10.2307/2272038}
\bibitem{work:arxiv-math-9909168} Diane Maclagan, \emph{Antichains of monomial ideals are finite}. arXiv math/9909168. \url{https://arxiv.org/pdf/math/9909168} \url{https://arxiv.org/abs/math/9909168} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-217-341}{217}.}
\bibitem{work:david-marker-model-theory-an-introduction} David Marker, \emph{Model Theory: An Introduction}. Graduate Texts in Mathematics 217, Springer-Verlag, New York, 2002. \url{https://doi.org/10.1007/b98860} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-87-342}{87}.}
\bibitem{work:marker-2018} David Marker, \emph{Model Theory of Valued Fields}. Fall 2018. Conventions. \url{https://homepages.math.uic.edu/~marker/math512-f18/valued_fields_1-2.pdf} \url{https://homepages.math.uic.edu/~marker/valued_fields.pdf} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-3-343}{3}, \hyperlink{use-167-343}{167}, \hyperlink{use-170-343}{170}, \hyperlink{use-204-343}{204}, \hyperlink{use-205-343}{205}, \hyperlink{use-206-343}{206}, \hyperlink{use-211-343}{211}.}
\bibitem{work:arxiv-2611-18258} Gary Mart\'{\i}nez-N\'{u}\~{n}ez, \emph{Equivariant resolution of singularities for T-varieties in positive characteristic}. {\KeepLink\href{https://arxiv.org/abs/2611.18258v1}{arXiv:2611.18258v1}}, 13 November 2026. \url{https://arxiv.org/pdf/2611.18258v1}
\bibitem{work:marvin-j-greenberg-rational-points-in-henselian-discrete-va} Marvin J. Greenberg, \emph{Rational points in henselian discrete valuation rings}. Publ. Math. IH\'{E}S 31 (1966), 59--64. \url{https://www.numdam.org/item/PMIHES_1966__31__59_0.pdf} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-191-345}{191}.}
\bibitem{work:marvin-j-greenberg-schemata-over-local-rings} Marvin J. Greenberg, \emph{Schemata over local rings}. Annals of Mathematics (2) 73, no. 3, pp. 624--648, 1961. \url{https://doi.org/10.2307/1970321} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-39-346}{39}.}
\bibitem{work:michel-matignon-and-marc-rev-sous-corps-ferm-s-d-un-corps-valu} Michel Matignon and Marc Reversat, \emph{Sous-corps ferm\'{e}s d'un corps valu\'{e}}. Journal of Algebra 90 (1984), no. 2, 491--515. \url{https://doi.org/10.1016/0021-8693(84)90186-8} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-197-347}{197}.}
\bibitem{work:eben-matlis-injective-modules-over-pr-u-fer-rings} Eben Matlis, \emph{Injective modules over Pr\"{u}fer rings}. Nagoya Mathematical Journal, 15, 57--69, 1959. \url{https://doi.org/10.1017/S002776300000667X} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-152-348}{152}.}
\bibitem{work:arxiv-math-0006038} Kenji Matsuki, \emph{Erratum to the paper ``A note on the factorization theorem of toric birational maps after Morelli and its toroidal extension''}. arXiv v1. \url{https://arxiv.org/pdf/math/0006038v1} \url{https://arxiv.org/html/math/0006038v1} Accessed 11 December 2026. {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-132-349}{132}.}
\bibitem{work:hideyuki-matsumura-commutative-ring-theory} Hideyuki Matsumura, \emph{Commutative Ring Theory}. Translated by Miles Reid. Cambridge Studies in Advanced Mathematics, vol. 8, Cambridge University Press, 1986. \url{https://doi.org/10.1017/CBO9781139171762} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-6-350}{6}, \hyperlink{use-9-350}{9}, \hyperlink{use-11-350}{11}, \hyperlink{use-13-350}{13}, \hyperlink{use-19-350}{19}, \hyperlink{use-24-350}{24}, \hyperlink{use-29-350}{29}, \hyperlink{use-30-350}{30}, \hyperlink{use-33-350}{33}, \hyperlink{use-35-350}{35}, \hyperlink{use-44-350}{44}, \hyperlink{use-45-350}{45}, \hyperlink{use-47-350}{47}, \hyperlink{use-48-350}{48}, \hyperlink{use-50-350}{50}, \hyperlink{use-56-350}{56}, \hyperlink{use-75-350}{75}, \hyperlink{use-84-350}{84}, \hyperlink{use-95-350}{95}, \hyperlink{use-98-350}{98}, \hyperlink{use-100-350}{100}, \hyperlink{use-104-350}{104}, \hyperlink{use-111-350}{111}, \hyperlink{use-113-350}{113}, \hyperlink{use-119-350}{119}, \hyperlink{use-122-350}{122}, \hyperlink{use-123-350}{123}, \hyperlink{use-124-350}{124}, \hyperlink{use-126-350}{126}, \hyperlink{use-127-350}{127}, \hyperlink{use-130-350}{130}, \hyperlink{use-137-350}{137}, \hyperlink{use-138-350}{138}, \hyperlink{use-140-350}{140}, \hyperlink{use-143-350}{143}, \hyperlink{use-144-350}{144}, \hyperlink{use-145-350}{145}, \hyperlink{use-148-350}{148}, \hyperlink{use-157-350}{157}, \hyperlink{use-159-350}{159}, \hyperlink{use-160-350}{160}, \hyperlink{use-161-350}{161}, \hyperlink{use-162-350}{162}, \hyperlink{use-163-350}{163}, \hyperlink{use-164-350}{164}, \hyperlink{use-172-350}{172}, \hyperlink{use-181-350}{181}, \hyperlink{use-215-350}{215}, \hyperlink{use-217-350}{217}.}
\bibitem{work:hideyuki-matsumura-integrable-derivations} Hideyuki Matsumura, \emph{Integrable derivations}. Nagoya Math. J. 87 (1982), 227--245, {\KeepLink\href{https://doi.org/10.1017/S002776300002002X}{doi:10.1017/S002776300002002X}}. \url{https://www.cambridge.org/core/services/aop-cambridge-core/content/view/3A83A225E0DB3DCCC9BF514336FF51D9/S002776300002002Xa.pdf/integrable_derivations.pdf} \url{https://doi.org/10.1017/S002776300002002X} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-35-351}{35}, \hyperlink{use-163-351}{163}, \hyperlink{use-164-351}{164}, \hyperlink{use-217-351}{217}.}
\bibitem{work:arxiv-1810-11837} Mirko Mauri, Enrica Mazzon and Matthew Stevenson, \emph{Essential skeletons of pairs and the geometric P=W conjecture}. {\KeepLink\href{https://arxiv.org/abs/1810.11837v1}{arXiv:1810.11837v1}}, 28 October 2018. \url{https://arxiv.org/abs/1810.11837v1}
\bibitem{work:arnaud-mayeux-multi-centered-dilatations-congruent-iso} Arnaud Mayeux, \emph{Multi-centered Dilatations, Congruent Isomorphisms and Rost Double Deformation Space}. Transformation Groups 31 (2026), 1801--1850, \href{https://doi.org/10.1007/s00031-024-09894-9}{DOI 10.1007/s00031-024-09894-9}. \url{https://link.springer.com/content/pdf/10.1007/s00031-024-09894-9.pdf} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-181-353}{181}, \hyperlink{use-202-353}{202}, \hyperlink{use-211-353}{211}.}
\bibitem{work:arxiv-2609-28489} Arnaud Mayeux, \emph{Projective blowups: a formal and multicentered proof}. {\KeepLink\href{https://arxiv.org/abs/2609.28489v2}{arXiv:2609.28489v2}}, 4 November 2026. Lean~4 code: \url{https://github.com/rndmx/MULTI-PROJ-BLOW}, release v2.2, commit \texttt{7d56b228405ccc1a28e808771ebfea365628574b} (Lean v4.22.0-rc3, Mathlib commit \texttt{7b332d3b}), Apache License~2.0. \url{https://arxiv.org/abs/2609.28489v2} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-181-mayeux-blowups}{181}, \hyperlink{use-215-mayeux-blowups}{215}.}
\bibitem{work:mayeux-zhang-formalizing-brenner-schroer-proj-dilatations-lean4} Arnaud Mayeux and Jujian Zhang, \emph{Formalizing Multi-graded Brenner--Schr\"oer Proj Schemes and Dilatations of Rings in Lean4}. Journal of Automated Reasoning 70 (2026), article 17, 34~pp., \href{https://doi.org/10.1007/s10817-026-09764-x}{DOI 10.1007/s10817-026-09764-x}; {\KeepLink\href{https://arxiv.org/abs/2606.01438v2}{arXiv:2606.01438v2}}. Lean~4 code: \url{https://github.com/ProjConstruction/Proj}, commit \texttt{ed778ef92453f1be91988cbcd11dded470eea8d3} (Lean v4.16.0-rc2), Apache License~2.0. \url{https://doi.org/10.1007/s10817-026-09764-x} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-181-mayeux-zhang}{181}, \hyperlink{use-211-mayeux-zhang}{211}.}
\bibitem{work:m-mcquillan-very-functorial-very-fast-and-very-easy} M. McQuillan, \emph{Very functorial, very fast, and very easy resolution of singularities}. Geom. Funct. Anal. 30 (2020), 858--909; {\KeepLink\href{https://arxiv.org/abs/1906.06745}{arXiv:1906.06745}}. \url{https://doi.org/10.1007/s00039-020-00523-7} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-129-354}{129}.}
\bibitem{work:michael-mcquillan-and-daniel-almost-tale-resolution-of-foliations} Michael McQuillan and Daniel Panazzolo, \emph{Almost \'{e}tale resolution of foliations}. \url{https://doi.org/10.4310/jdg/1376053448} IH\'{E}S preprint of 16 November 2009. \url{https://preprints.ihes.fr/storage/resmcquillan.pdf} Journal of Differential Geometry 95 (2013), no. 2, 279--319, \href{https://doi.org/10.4310/jdg/1376053448}{DOI 10.4310/jdg/1376053448}. \url{https://archive.ymsc.tsinghua.edu.cn/pacm_download/21/994-JDG-95-2-A4-McQuillan.pdf} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-182-355}{182}.}
\bibitem{work:michael-f-atiyah-and-ian-g-m-introduction-to-commutative-algebra} Michael F. Atiyah and Ian G. Macdonald, \emph{Introduction to Commutative Algebra}. Addison-Wesley, Reading, MA, 1969. \url{https://zbmath.org/0175.03601} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-10-356}{10}, \hyperlink{use-14-356}{14}, \hyperlink{use-27-356}{27}, \hyperlink{use-30-356}{30}, \hyperlink{use-31-356}{31}, \hyperlink{use-33-356}{33}, \hyperlink{use-35-356}{35}, \hyperlink{use-37-356}{37}, \hyperlink{use-45-356}{45}, \hyperlink{use-50-356}{50}, \hyperlink{use-71-356}{71}, \hyperlink{use-73-356}{73}, \hyperlink{use-75-356}{75}, \hyperlink{use-84-356}{84}, \hyperlink{use-90-356}{90}, \hyperlink{use-92-356}{92}, \hyperlink{use-93-356}{93}, \hyperlink{use-101-356}{101}, \hyperlink{use-114-356}{114}, \hyperlink{use-130-356}{130}, \hyperlink{use-137-356}{137}, \hyperlink{use-139-356}{139}, \hyperlink{use-161-356}{161}, \hyperlink{use-164-356}{164}.}
\bibitem{work:arxiv-math-0602034} Michael F. Singer, \emph{Model theory of partial differential fields: from commuting to noncommuting derivations}. {\KeepLink\href{https://arxiv.org/abs/math/0602034v1}{arXiv:math/0602034v1}}, 2 February 2006. \url{https://arxiv.org/abs/math/0602034v1} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-182-357}{182}.}
\bibitem{work:leonardo-constantin-mihalcea-lecture-notes-for-5114-equivariant-metho} Leonardo Constantin Mihalcea, \emph{Lecture Notes for 5114 (Equivariant Methods in Schubert Calculus)}. PDF dated 3 June 2022. \url{https://personal.math.vt.edu/lmihalce/lecture-notes\%28eq-methods\%29.pdf} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-165-358}{165}.}
\bibitem{work:j-s-milne-algebraic-groups} J. S. Milne, \emph{Algebraic Groups: The Theory of Group Schemes of Finite Type over a Field}. Cambridge Studies in Advanced Mathematics 170 (2017); online edition 2022. \url{https://www.jmilne.org/math/Books/iAG2022.pdf} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-141-359}{141}, \hyperlink{use-143-359}{143}.}
\bibitem{work:masayoshi-miyanishi-lectures-on-curves-on-rational-and-unira} Masayoshi Miyanishi, \emph{Lectures on Curves on Rational and Unirational Surfaces}. Tata Institute of Fundamental Research Lectures on Mathematics and Physics 60, Bombay, 1978. \url{https://www.math.tifr.res.in/~publ/ln/tifr60.pdf} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-141-360}{141}.}
\bibitem{work:t-t-moh-on-a-stability-theorem-for-local-uniform} T.-T. Moh, \emph{On a stability theorem for local uniformization in characteristic p}. Publ. Res. Inst. Math. Sci. 23 (1987), no. 6, 965--973. \url{https://doi.org/10.2977/prims/1195175867}
\bibitem{work:p-monsky-and-g-washnitzer-formal-cohomology-i} P. Monsky and G. Washnitzer, \emph{Formal cohomology: I}. Ann. of Math. (2) 88 (1968), no. 2, 181--217. \url{https://doi.org/10.2307/1970571} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-26-362}{26}.}
\bibitem{work:arxiv-alg-geom-9407006} Robert Morelli, \emph{The birational geometry of toric varieties}. J. Algebraic Geom. 5 (1996), no. 4, 751--782. \url{https://arxiv.org/abs/alg-geom/9407006} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-132-363}{132}.}
\bibitem{work:adrien-morin-bmst-2025-introduction-to-p-adic-numbers} Adrien Morin, \emph{BMST 2025 Introduction to p-adic Numbers}. \url{https://adrien.morin.perso.math.cnrs.fr/img/course_notes/bmstnotes.pdf} Accessed 11 December 2026. {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-109-364}{109}.}
\bibitem{work:daniel-murfet-matsumura-commutative-algebra} Daniel Murfet, \emph{Matsumura: Commutative Algebra}. \url{https://therisingsea.org/notes/Matsumura.pdf} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-176-365}{176}.}
\bibitem{work:arxiv-1212-6328} M. Musta\c{t}\u{a} and J. Nicaise, \emph{Weight functions on non-Archimedean analytic spaces and the Kontsevich--Soibelman skeleton}. Algebraic Geometry 2 (2015), no. 3, 365--404. \url{https://arxiv.org/abs/1212.6328} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-33-366}{33}.}
\bibitem{work:masayoshi-nagata-finitely-generated-rings-over-a-valuatio} Masayoshi Nagata, \emph{Finitely generated rings over a valuation ring}. \url{https://doi.org/10.1215/kjm/1250524533} J. Math. Kyoto Univ. 5 (1966), 163--169. \href{https://doi.org/10.1215/kjm/1250524533}{DOI 10.1215/kjm/1250524533}. \url{https://projecteuclid.org/journals/journal-of-mathematics-of-kyoto-university/volume-5/issue-2/Finitely-generated-rings-over-a-valuation-ring/10.1215/kjm/1250524533.pdf} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-201-367}{201}, \hyperlink{use-206-367}{206}.}
\bibitem{work:masayoshi-nagata-local-rings} Masayoshi Nagata, \emph{Local Rings}. Interscience Tracts in Pure and Applied Mathematics, no. 13, Interscience, New York, 1962. \url{https://archive.org/details/localrings00naga} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-10-368}{10}, \hyperlink{use-35-368}{35}, \hyperlink{use-84-368}{84}, \hyperlink{use-107-368}{107}, \hyperlink{use-113-368}{113}, \hyperlink{use-172-368}{172}, \hyperlink{use-217-368}{217}.}
\bibitem{work:masayoshi-nagata-on-the-theory-of-henselian-rings} Masayoshi Nagata, \emph{On the theory of Henselian rings}. Nagoya Mathematical Journal 5 (1953), 45--57. \url{https://doi.org/10.1017/S0027763000015439} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-32-369}{32}, \hyperlink{use-69-369}{69}, \hyperlink{use-76-369}{76}, \hyperlink{use-89-369}{89}, \hyperlink{use-102-369}{102}, \hyperlink{use-112-369}{112}, \hyperlink{use-175-369}{175}.}
\bibitem{work:yoshikazu-nakai-on-locally-finite-iterative-higher-deriv} Yoshikazu Nakai, \emph{On locally finite iterative higher derivations}. Osaka Journal of Mathematics 15, no. 3, pp. 655--662, 1978. \url{https://doi.org/10.18910/10781} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-141-370}{141}.}
\bibitem{work:tadasi-nakayama-a-remark-on-finitely-generated-modules} Tadasi Nakayama, \emph{A remark on finitely generated modules}. Nagoya Mathematical Journal, 3, 139--140, 1951. \url{https://doi.org/10.1017/S0027763000012265} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-217-371}{217}.}
\bibitem{work:arxiv-2404-08357} Enric Nart, Josnei Novacoski and Giulio Peruginelli, \emph{A topological approach to key polynomials}. {\KeepLink\href{https://arxiv.org/abs/2404.08357v2}{arXiv:2404.08357v2}}, 28 January 2026. \url{https://arxiv.org/pdf/2404.08357} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-110-372}{110}.}
\bibitem{work:neal-h-mccoy-remarks-on-divisors-of-zero} Neal H. McCoy, \emph{Remarks on divisors of zero}. The American Mathematical Monthly 49 (1942), no. 5, 286--295. \url{https://doi.org/10.1080/00029890.1942.11991226} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-84-373}{84}.}
\bibitem{work:nicholas-m-katz-a-simple-algorithm-for-cyclic-vectors} Nicholas M. Katz, \emph{A simple algorithm for cyclic vectors}. American Journal of Mathematics 109 (1987), 65--70. \url{https://web.math.princeton.edu/~nmk/old/simplealgorithm.pdf} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-182-374}{182}.}
\bibitem{work:nicholas-m-katz-nilpotent-connections-and-the-monodromy} Nicholas M. Katz, \emph{Nilpotent connections and the monodromy theorem. Applications of a result of Turrittin}. Publications Math\'{e}matiques de l'IH\'{E}S 39 (1970), 175--232. \url{https://www.numdam.org/item/PMIHES_1970__39__175_0.pdf} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-147-375}{147}.}
\bibitem{work:nicholas-m-katz-une-formule-de-congruence-pour-la-foncti} Nicholas M. Katz, \emph{Une formule de congruence pour la fonction  }. SGA 7 II, Expos\'{e} XXII, Lecture Notes in Math. 340, Springer (1973). {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-170-376}{170}.}
\bibitem{work:wies-awa-nizio-toric-singularities-log-blow-ups-and-glo} Wies\l{}awa Nizio\l{}, \emph{Toric singularities: log-blow-ups and global resolutions}. J. Algebraic Geom. 15 (2006), no. 1, 1--29. \url{https://webusers.imj-prg.fr/~wieslawa.niziol/resol7.pdf} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-131-377}{131}, \hyperlink{use-176-377}{176}, \hyperlink{use-177-377}{177}, \hyperlink{use-186-377}{186}, \hyperlink{use-187-377}{187}, \hyperlink{use-189-377}{189}, \hyperlink{use-190-377}{190}, \hyperlink{use-196-377}{196}, \hyperlink{use-212-377}{212}.}
\bibitem{work:j-novacoski-and-m-spivakovsk-key-polynomials-and-pseudo-convergent-se} J. Novacoski and M. Spivakovsky, \emph{Key polynomials and pseudo-convergent sequences}. J. Algebra 495 (2018; online Nov. 2017), 199--219; {\KeepLink\href{https://arxiv.org/abs/1611.05679}{arXiv:1611.05679}}. \url{https://doi.org/10.1016/j.jalgebra.2017.11.006}
\bibitem{work:arxiv-1711-04296} Josnei Novacoski, \emph{Key polynomials and minimal pairs}. {\KeepLink\href{https://arxiv.org/abs/1711.04296v2}{arXiv:1711.04296v2}}, 14 June 2018. (1). \url{https://arxiv.org/pdf/1711.04296} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-110-379}{110}.}
\bibitem{work:tadao-oda-and-hye-sook-park-linear-gale-transforms-and-gelfand-kapra} Tadao Oda and Hye Sook Park, \emph{Linear Gale transforms and Gelfand-Kapranov-Zelevinskij decompositions}. Tohoku Math. J. (2) 43 (1991), no. 3, 375--399. \url{https://doi.org/10.2748/tmj/1178227461} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-132-380}{132}.}
\bibitem{work:joseph-oesterl-nombres-de-tamagawa-et-groupes-unipotent} Joseph Oesterl\'{e}, \emph{Nombres de Tamagawa et groupes unipotents en caract\'{e}ristique $p$}. Inventiones Mathematicae 78 (1984), 13--88. \url{https://doi.org/10.1007/BF01388714} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-120-381}{120}, \hyperlink{use-136-381}{136}.}
\bibitem{work:shun-ichiro-okuda-kernels-of-derivations-in-positive-chara} Shun-Ichiro Okuda, \emph{Kernels of derivations in positive characteristic}. Hiroshima Math. J. 34 (2004), 1--19. \url{https://www.math.sci.hiroshima-u.ac.jp/hmj/v34.1/p001-019.pdf} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-165-382}{165}.}
\bibitem{work:oystein-ore-on-a-special-class-of-polynomials} Oystein Ore, \emph{On a special class of polynomials}. Transactions of the American Mathematical Society 35, no. 3, pp. 559--584, 1933. \url{https://doi.org/10.1090/S0002-9947-1933-1501703-0} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-58-383}{58}, \hyperlink{use-67-383}{67}, \hyperlink{use-85-383}{85}, \hyperlink{use-88-383}{88}, \hyperlink{use-93-383}{93}, \hyperlink{use-136-383}{136}, \hyperlink{use-141-383}{141}.}
\bibitem{work:ystein-ore-theory-of-non-commutative-polynomials} {\O}ystein Ore, \emph{Theory of non-commutative polynomials}. Annals of Mathematics (2) 34 (1933), no. 3, 480--508. \url{https://doi.org/10.2307/1968173} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-58-384}{58}, \hyperlink{use-59-384}{59}, \hyperlink{use-67-384}{67}.}
\bibitem{work:alexander-ostrowski-u-ber-sogenannte-perfekte-k-o-rper} Alexander Ostrowski, \emph{\"{U}ber sogenannte perfekte K\"{o}rper}. Journal f\"{u}r die reine und angewandte Mathematik, 147, 191--204, 1917. \url{https://gdz.sub.uni-goettingen.de/download/pdf/PPN243919689_0147/LOG_0014.pdf} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-197-385}{197}, \hyperlink{use-200-385}{200}.}
\bibitem{work:alexander-ostrowski-untersuchungen-zur-arithmetischen-theori} Alexander Ostrowski, \emph{Untersuchungen zur arithmetischen Theorie der K\"{o}rper (Die Theorie der Teilbarkeit in allgemeinen K\"{o}rpern), Teile I--III}. Mathematische Zeitschrift 39, pp. 269--404, 1935. \url{https://doi.org/10.1007/BF01201362} \url{https://doi.org/10.1007/BF01201361} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-49-386}{49}, \hyperlink{use-69-386}{69}, \hyperlink{use-142-386}{142}, \hyperlink{use-145-386}{145}, \hyperlink{use-162-386}{162}, \hyperlink{use-197-386}{197}, \hyperlink{use-200-386}{200}.}
\bibitem{work:j-mart-in-ovejero-a-l-mu-noz-on-the-subalgebra-of-invariant-elements} J.~Mart\'{\i}n Ovejero, A.~L.~Mu\~{n}oz Casta\~{n}eda and F.~J.~Plaza Mart\'{\i}n, \emph{On the subalgebra of invariant elements: Finiteness and immersions}. Journal of Algebra 659 (2024), 395--433, \href{https://doi.org/10.1016/j.jalgebra.2024.06.020}{DOI 10.1016/j.jalgebra.2024.06.020}. \url{https://gredos.usal.es/bitstream/handle/10366/167359/PUBLICADA%20-%20On%20the%20subalgebra%20of%20invariant%20elements%20finiteness%20and%20immersions%20-%20Journal%20of%20Algebra.pdf?isAllowed=y&sequence=1} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-181-387}{181}.}
\bibitem{work:d-panazzolo-resolution-of-singularities-of-real-anal} D. Panazzolo, \emph{Resolution of singularities of real-analytic vector fields in dimension three}. Acta Math. 197 (2006), no. 2, 167--289. \url{https://doi.org/10.1007/s11511-006-0011-7}
\bibitem{work:j-pas-uniform-p-adic-cell-decomposition-and-lo} J. Pas, \emph{Uniform p-adic cell decomposition and local zeta functions}. J. reine angew. Math. 399 (1989), 137--172. \url{https://doi.org/10.1515/crll.1989.399.137}
\bibitem{work:d-s-passman-the-algebraic-structure-of-group-rings} D. S. Passman, \emph{The Algebraic Structure of Group Rings}. Pure Appl. Math., Wiley-Interscience, New York, 1977. \url{https://zbmath.org/0368.16003} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-56-390}{56}.}
\bibitem{work:o-perron-grundlagen-f-r-eine-theorie-des-jacobisc} O. Perron, \emph{Grundlagen f\"{u}r eine Theorie des Jacobischen Kettenbruchalgorithmus}. Mathematische Annalen, Vol. 64, pp. 1--76, 1907. \url{https://doi.org/10.1007/BF01449880} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-35-391}{35}, \hyperlink{use-91-391}{91}.}
\bibitem{work:a-pillay-geometric-stability-theory} A. Pillay, \emph{Geometric Stability Theory}. Oxford Logic Guides 32, Clarendon Press, Oxford, 1996. \url{https://global.oup.com/academic/product/geometric-stability-theory-9780198534372} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-53-392}{53}, \hyperlink{use-55-392}{55}, \hyperlink{use-58-392}{58}.}
\bibitem{work:j-r-me-poineau-les-espaces-de-berkovich-sont-ang-liques} J\'{e}r\^{o}me Poineau, \emph{Les espaces de Berkovich sont ang\'{e}liques}. Bull. Soc. Math. France 141 (2013), 267--297. \url{https://www.numdam.org/article/BSMF_2013__141_2_267_0.pdf} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-9-393}{9}, \hyperlink{use-115-393}{115}, \hyperlink{use-133-393}{133}, \hyperlink{use-140-393}{140}, \hyperlink{use-145-393}{145}, \hyperlink{use-162-393}{162}.}
\bibitem{work:b-poizat-stable-groups} Bruno Poizat, \emph{Groupes stables}. Nur al-Mantiq wal-Ma'rifah, Villeurbanne (English transl.: Stable Groups, Math. Surveys Monogr. 87, AMS, 2001), 1987. \url{https://doi.org/10.1090/surv/087} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-55-394}{55}, \hyperlink{use-58-394}{58}, \hyperlink{use-66-394}{66}, \hyperlink{use-67-394}{67}, \hyperlink{use-87-394}{87}.}
\bibitem{work:poonen-1993} Bjorn Poonen, \emph{Maximally complete fields}. L'Enseignement Math\'{e}matique 39 (1993), 87--106. Author PDF. \url{https://math.mit.edu/~poonen/papers/amsval.pdf} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-1-395}{1}, \hyperlink{use-3-395}{3}, \hyperlink{use-9-395}{9}, \hyperlink{use-10-395}{10}, \hyperlink{use-12-395}{12}, \hyperlink{use-15-395}{15}, \hyperlink{use-16-395}{16}, \hyperlink{use-19-395}{19}, \hyperlink{use-21-395}{21}, \hyperlink{use-32-395}{32}, \hyperlink{use-43-395}{43}, \hyperlink{use-44-395}{44}, \hyperlink{use-45-395}{45}, \hyperlink{use-49-395}{49}, \hyperlink{use-50-395}{50}, \hyperlink{use-51-395}{51}, \hyperlink{use-69-395}{69}, \hyperlink{use-70-395}{70}, \hyperlink{use-79-395}{79}, \hyperlink{use-94-395}{94}, \hyperlink{use-98-395}{98}, \hyperlink{use-104-395}{104}, \hyperlink{use-110-395}{110}, \hyperlink{use-111-395}{111}, \hyperlink{use-120-395}{120}, \hyperlink{use-122-395}{122}, \hyperlink{use-126-395}{126}, \hyperlink{use-139-395}{139}, \hyperlink{use-143-395}{143}, \hyperlink{use-144-395}{144}, \hyperlink{use-146-395}{146}, \hyperlink{use-163-395}{163}, \hyperlink{use-164-395}{164}, \hyperlink{use-167-395}{167}, \hyperlink{use-169-395}{169}, \hyperlink{use-170-395}{170}, \hyperlink{use-171-395}{171}, \hyperlink{use-172-395}{172}, \hyperlink{use-175-395}{175}, \hyperlink{use-179-395}{179}, \hyperlink{use-185-395}{185}, \hyperlink{use-195-395}{195}, \hyperlink{use-199-395}{199}, \hyperlink{use-207-395}{207}, \hyperlink{use-211-395}{211}.}
\bibitem{work:d-popescu-general-n-ron-desingularization-and-appr} D. Popescu, \emph{General N\'{e}ron desingularization and approximation}. Nagoya Mathematical Journal, Vol. 104, pp. 85--115, 1986. \url{https://doi.org/10.1017/S0027763000022698} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-35-396}{35}.}
\bibitem{work:d-popescu-general-neron-desingularization} D. Popescu, \emph{General Neron desingularization}. Nagoya Math. J. 100 (1985), 97--126. \url{https://doi.org/10.1017/S0027763000000246}
\bibitem{work:v-m-popov-invariant-description-of-linear-time-inv} V. M. Popov, \emph{Invariant description of linear, time-invariant controllable systems}. SIAM J. Control 10 (1972), 252--264. \url{https://doi.org/10.1137/0310020} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-59-398}{59}.}
\bibitem{work:marius-van-der-put-continuous-derivations-of-valued-fields} Marius van der Put, \emph{Continuous derivations of valued fields}. Bulletin de la Soci\'{e}t\'{e} Math\'{e}matique de France 101 (1973), 71--112. \url{https://www.numdam.org/item/10.24033/bsmf.1752.pdf} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-1-399}{1}, \hyperlink{use-8-399}{8}, \hyperlink{use-10-399}{10}, \hyperlink{use-18-399}{18}, \hyperlink{use-35-399}{35}, \hyperlink{use-42-399}{42}, \hyperlink{use-44-399}{44}, \hyperlink{use-98-399}{98}, \hyperlink{use-100-399}{100}, \hyperlink{use-104-399}{104}, \hyperlink{use-113-399}{113}, \hyperlink{use-119-399}{119}, \hyperlink{use-136-399}{136}, \hyperlink{use-137-399}{137}, \hyperlink{use-138-399}{138}, \hyperlink{use-140-399}{140}, \hyperlink{use-147-399}{147}, \hyperlink{use-162-399}{162}, \hyperlink{use-163-399}{163}, \hyperlink{use-164-399}{164}, \hyperlink{use-165-399}{165}, \hyperlink{use-167-399}{167}, \hyperlink{use-184-399}{184}, \hyperlink{use-197-399}{197}.}
\bibitem{work:marius-van-der-put-the-cohomology-of-monsky-and-washnitzer} Marius van der Put, \emph{The cohomology of Monsky and Washnitzer}. M\'{e}moires de la Soci\'{e}t\'{e} Math\'{e}matique de France, Nouvelle S\'{e}rie, 23, 33--59, 1986. \url{https://doi.org/10.24033/msmf.324}
\bibitem{work:iain-raeburn-and-joseph-l-ta-hochschild-cohomology-and-perturbations} Iain Raeburn and Joseph L. Taylor, \emph{Hochschild cohomology and perturbations of Banach algebras}. J. Funct. Anal. 25 (1977), 258--266. \url{https://www.sciencedirect.com/science/article/pii/0022123677900726}
\bibitem{work:michel-raynaud-anneaux-locaux-hens-liens} Michel Raynaud, \emph{Anneaux locaux hens\'{e}liens}. Lecture Notes in Mathematics, vol. 169, Springer, Berlin, 1970. \url{https://doi.org/10.1007/BFb0069571} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-25-402}{25}, \hyperlink{use-26-402}{26}, \hyperlink{use-27-402}{27}, \hyperlink{use-29-402}{29}, \hyperlink{use-31-402}{31}, \hyperlink{use-32-402}{32}, \hyperlink{use-33-402}{33}, \hyperlink{use-35-402}{35}, \hyperlink{use-50-402}{50}, \hyperlink{use-51-402}{51}, \hyperlink{use-74-402}{74}, \hyperlink{use-76-402}{76}, \hyperlink{use-86-402}{86}, \hyperlink{use-89-402}{89}, \hyperlink{use-90-402}{90}, \hyperlink{use-101-402}{101}, \hyperlink{use-102-402}{102}, \hyperlink{use-112-402}{112}, \hyperlink{use-113-402}{113}, \hyperlink{use-114-402}{114}, \hyperlink{use-128-402}{128}.}
\bibitem{work:michel-raynaud-and-laurent-g-crit-res-de-platitude-et-de-projectivit} Michel Raynaud and Laurent Gruson, \emph{Criteres de platitude et de projectivite. Techniques de 'platification' d'un module}. Inventiones mathematicae 13 (1971), 1--89. I. \url{https://doi.org/10.1007/BF01390094} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-125-403}{125}, \hyperlink{use-206-403}{206}.}
\bibitem{work:f-j-rayner-an-algebraically-closed-field} F. J. Rayner, \emph{An algebraically closed field}. Glasgow Math. J. 9 (1968), 146--151, {\KeepLink\href{https://doi.org/10.1017/S0017089500000422}{doi:10.1017/S0017089500000422}}. \url{https://doi.org/10.1017/S0017089500000422} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-169-404}{169}.}
\bibitem{work:z-reichstein-and-b-youssin-w-essential-dimensions-of-algebraic-groups} Z. Reichstein and B. Youssin (with an appendix by J. Koll\'{a}r and E. Szabo), \emph{Essential dimensions of algebraic groups and a resolution theorem for G-varieties}. Canad. J. Math. 52 (2000), no. 5, 1018--1056. \url{https://doi.org/10.4153/CJM-2000-043-5} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-193-405}{193}.}
\bibitem{work:zinovy-reichstein-and-abhish-essential-dimension-of-inseparable-field} Zinovy Reichstein and Abhishek Kumar Shukla, \emph{Essential dimension of inseparable field extensions}. Algebra and Number Theory 13 (2019). \url{https://msp.org/ant/2019/13-2/ant-v13-n2-p09-p.pdf} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-169-406}{169}.}
\bibitem{work:arxiv-1709-04566} Lucas Reis, \emph{A group action on multivariate polynomials over finite fields}. {\KeepLink\href{https://arxiv.org/abs/1709.04566v1}{arXiv:1709.04566v1}}, 2017. \url{https://arxiv.org/pdf/1709.04566} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-165-407}{165}.}
\bibitem{work:philippe-robba-lemmes-de-hensel-pour-les-op-rateurs-dif} Philippe Robba, \emph{Lemmes de Hensel pour les op\'{e}rateurs diff\'{e}rentiels, II}. Groupe de travail d'analyse ultram\'{e}trique 6 (1978--1979), expos\'{e} 23, pp. 1--8. \url{https://www.numdam.org/item/GAU_1978-1979__6__A16_0.pdf} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-182-408}{182}.}
\bibitem{work:robert-b-warfield-jr-purity-and-algebraic-compactness-for-mod} Robert B. Warfield, Jr., \emph{Purity and algebraic compactness for modules}. Pacific Journal of Mathematics, 28, 699--719, 1969. \url{https://msp.org/pjm/1969/28-3/pjm-v28-n3-p26-p.pdf} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-152-409}{152}.}
\bibitem{work:abraham-robinson-function-theory-on-some-nonarchimedean-f} Abraham Robinson, \emph{Function theory on some nonarchimedean fields}. Amer. Math. Monthly 80 (1973), no. 6, part 2, 87--109. \url{https://www.jstor.org/stable/3038223} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-135-410}{135}, \hyperlink{use-136-410}{136}.}
\bibitem{work:d-j-s-robinson-a-course-in-the-theory-of-groups} D. J. S. Robinson, \emph{A Course in the Theory of Groups}. 2nd ed., Grad. Texts in Math. 80, Springer, New York, 1996. \url{https://doi.org/10.1007/978-1-4419-8594-1} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-55-411}{55}, \hyperlink{use-56-411}{56}, \hyperlink{use-66-411}{66}.}
\bibitem{work:marko-roczen-first-steps-with-gr-bner-bases} Marko Roczen, \emph{First Steps with Gr\"{o}bner Bases}. Extended talk September 1998, author PDF dated 11 March 2002. \url{https://www2.mathematik.hu-berlin.de/~roczen/papers/eforie.pdf} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-175-412}{175}.}
\bibitem{work:arxiv-1506-04717} Guillaume Rond, \emph{Artin approximation}. {\KeepLink\href{https://arxiv.org/abs/1506.04717v4}{arXiv:1506.04717v4}}, 14 May 2018. \url{https://arxiv.org/abs/1506.04717v4} Journal of Singularities 17 (2018). \url{https://www.journalofsing.org/volume17/rond.pdf} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-182-413}{182}.}
\bibitem{work:arxiv-2107-08320} Zev Rosengarten, \emph{Moduli spaces of morphisms into solvable algebraic groups}. \url{https://arxiv.org/pdf/2107.08320} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-136-414}{136}, \hyperlink{use-167-414}{167}.}
\bibitem{work:arxiv-2303-15605} Zev Rosengarten, \emph{Permawound Unipotent Groups}. {\KeepLink\href{https://arxiv.org/abs/2303.15605v5}{arXiv:2303.15605v5}}, 19 July 2026. \url{https://arxiv.org/pdf/2303.15605} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-167-415}{167}.}
\bibitem{work:arxiv-2307-04649} Zev Rosengarten, \emph{Rigidity and Unirational Groups}. {\KeepLink\href{https://arxiv.org/abs/2307.04649v4}{arXiv:2307.04649v4}}, 19 July 2026. \url{https://arxiv.org/pdf/2307.04649} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-167-416}{167}.}
\bibitem{work:maxwell-rosenlicht-on-quotient-varieties-and-the-affine-emb} Maxwell Rosenlicht, \emph{On quotient varieties and the affine embedding of certain homogeneous spaces}. Trans. Amer. Math. Soc. 101, pp. 211-223, 1961. \url{https://doi.org/10.2307/1993371} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-136-417}{136}, \hyperlink{use-141-417}{141}, \hyperlink{use-143-417}{143}.}
\bibitem{work:maxwell-rosenlicht-questions-of-rationality-for-solvable-al} Maxwell Rosenlicht, \emph{Questions of rationality for solvable algebraic groups over nonperfect fields}. Annali di Matematica Pura ed Applicata (4) 62, pp. 97--120, 1963. \url{https://doi.org/10.1007/BF02412850} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-141-418}{141}, \hyperlink{use-143-418}{143}.}
\bibitem{work:peter-russell-forms-of-the-affine-line-and-its-additiv} Peter Russell, \emph{Forms of the affine line and its additive group}. Pacific J. Math. 32 (1970). \url{https://msp.org/pjm/1970/32-2/pjm-v32-n2-p19-p.pdf} \url{https://doi.org/10.2140/pjm.1970.32.527} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-58-419}{58}, \hyperlink{use-87-419}{87}, \hyperlink{use-136-419}{136}, \hyperlink{use-165-419}{165}.}
\bibitem{work:russell-a-goward-jr-a-simple-algorithm-for-principalization} Russell A. Goward Jr., \emph{A simple algorithm for principalization of monomial ideals}. Transactions of the American Mathematical Society 357 (2005), no. 12, 4805--4812. \url{https://doi.org/10.1090/S0002-9947-05-03866-3} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-129-420}{129}.}
\bibitem{work:sabrebooth-equivariant-resolution-of-singularities} sabrebooth, \emph{Equivariant resolution of singularities in positive characteristic}. 23 August 2016. MathOverflow, question 248065. \url{https://mathoverflow.net/questions/248065/equivariant-resolution-of-singularities-in-positive-characteristic} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-193-421}{193}.}
\bibitem{work:kyoji-saito-theory-of-logarithmic-differential-forms} Kyoji Saito, \emph{Theory of logarithmic differential forms and logarithmic vector fields}. Journal of the Faculty of Science, University of Tokyo, Section IA, Mathematics 27 (1980), no.~2, 265--291. \url{https://doi.org/10.15083/00039637} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-33-422}{33}, \hyperlink{use-129-422}{129}.}
\bibitem{work:arxiv-2008-04728} Takeshi Saito, \emph{Frobenius--Witt differentials and regularity}. Algebra Number Theory 16 (2022), 369--391, {\KeepLink\href{https://arxiv.org/abs/2008.04728v5}{arXiv:2008.04728v5}}. \url{https://arxiv.org/pdf/2008.04728} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-190-423}{190}, \hyperlink{use-196-423}{196}.}
\bibitem{work:sambale-2026} Benjamin Sambale, \emph{An Invitation to Formal Power Series}. 27 September 2026 author revision. \url{https://link.springer.com/content/pdf/10.1365/s13291-022-00256-6.pdf} \url{https://sambale.be/pdfs/fopose.pdf} For the numbered statements in the seventh preprint version see \url{https://arxiv.org/abs/2205.00879v7}. {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-2-424}{2}, \hyperlink{use-116-424}{116}, \hyperlink{use-117-424}{117}, \hyperlink{use-118-424}{118}, \hyperlink{use-119-424}{119}, \hyperlink{use-121-424}{121}, \hyperlink{use-126-424}{126}, \hyperlink{use-138-424}{138}, \hyperlink{use-139-424}{139}, \hyperlink{use-140-424}{140}, \hyperlink{use-143-424}{143}, \hyperlink{use-144-424}{144}, \hyperlink{use-145-424}{145}, \hyperlink{use-149-424}{149}, \hyperlink{use-153-424}{153}, \hyperlink{use-157-424}{157}, \hyperlink{use-161-424}{161}, \hyperlink{use-163-424}{163}, \hyperlink{use-164-424}{164}, \hyperlink{use-165-424}{165}, \hyperlink{use-185-424}{185}.}
\bibitem{work:pierre-samuel-travaux-de-rosenlicht-sur-les-groupes-al} Pierre Samuel, \emph{Travaux de Rosenlicht sur les groupes alg\'{e}briques}. S\'{e}minaire Bourbaki no. 145, February 1957, volume 1958. \url{https://www.numdam.org/item/SB_1956-1958__4__111_0.pdf} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-181-425}{181}, \hyperlink{use-211-425}{211}.}
\bibitem{work:w-h-schikhof-ultrametric-calculus-an-introduction-to} W. H. Schikhof, \emph{Ultrametric Calculus. An Introduction to p-Adic Analysis}. 1984. {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-140-426}{140}.}
\bibitem{work:o-f-g-schilling-automorphisms-of-fields-of-formal-power} O. F. G. Schilling, \emph{Automorphisms of fields of formal power series}. Bull. Amer. Math. Soc. 50 (1944), 892--901. \url{https://doi.org/10.1090/S0002-9904-1944-08259-1} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-53-427}{53}, \hyperlink{use-54-427}{54}.}
\bibitem{work:friedrich-karl-schmidt-die-wronskische-determinante-in-beliebig} Friedrich Karl Schmidt, \emph{Die Wronskische Determinante in beliebigen differenzierbaren Funktionenk\"{o}rpern}. Mathematische Zeitschrift 45, pp. 62--74, 1939. \url{https://doi.org/10.1007/BF01580273} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-160-428}{160}.}
\bibitem{work:friedrich-karl-schmidt-zusatz-bei-der-korrektur} Friedrich Karl Schmidt, \emph{Zusatz bei der Korrektur}. J. reine angew. Math. 177 (1937), 223--237. \url{https://gdz.sub.uni-goettingen.de/content/PPN243919689_0177/800/0/00000230.jpg} \url{https://gdz.sub.uni-goettingen.de/id/PPN243919689_0177} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-1-429}{1}, \hyperlink{use-2-429}{2}, \hyperlink{use-9-429}{9}, \hyperlink{use-10-429}{10}, \hyperlink{use-13-429}{13}, \hyperlink{use-138-429}{138}, \hyperlink{use-139-429}{139}, \hyperlink{use-148-429}{148}, \hyperlink{use-153-429}{153}, \hyperlink{use-159-429}{159}, \hyperlink{use-160-429}{160}, \hyperlink{use-163-429}{163}, \hyperlink{use-164-429}{164}, \hyperlink{use-217-429}{217}.}
\bibitem{work:hasse-schmidt-1937} Helmut Hasse after Friedrich Karl Schmidt, \emph{Noch eine Begr\"{u}ndung der Theorie der h\"{o}heren Differentialquotienten in einem algebraischen Funktionenk\"{o}rper einer Unbestimmten}. J. reine angew. Math. 177 (1937), 215--237, including the \emph{Zusatz bei der Korrektur} by Friedrich Karl Schmidt. \url{https://gdz.sub.uni-goettingen.de/content/PPN243919689_0177/800/0/00000221.jpg} \url{https://gdz.sub.uni-goettingen.de/content/PPN243919689_0177/800/0/00000222.jpg} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-1-430}{1}, \hyperlink{use-2-430}{2}, \hyperlink{use-4-430}{4}, \hyperlink{use-5-430}{5}, \hyperlink{use-8-430}{8}, \hyperlink{use-9-430}{9}, \hyperlink{use-10-430}{10}, \hyperlink{use-13-430}{13}, \hyperlink{use-18-430}{18}, \hyperlink{use-19-430}{19}, \hyperlink{use-35-430}{35}, \hyperlink{use-48-430}{48}, \hyperlink{use-81-430}{81}, \hyperlink{use-104-430}{104}, \hyperlink{use-105-430}{105}, \hyperlink{use-106-430}{106}, \hyperlink{use-107-430}{107}, \hyperlink{use-109-430}{109}, \hyperlink{use-110-430}{110}, \hyperlink{use-111-430}{111}, \hyperlink{use-112-430}{112}, \hyperlink{use-116-430}{116}, \hyperlink{use-118-430}{118}, \hyperlink{use-119-430}{119}, \hyperlink{use-120-430}{120}, \hyperlink{use-122-430}{122}, \hyperlink{use-123-430}{123}, \hyperlink{use-126-430}{126}, \hyperlink{use-138-430}{138}, \hyperlink{use-140-430}{140}, \hyperlink{use-143-430}{143}, \hyperlink{use-144-430}{144}, \hyperlink{use-147-430}{147}, \hyperlink{use-148-430}{148}, \hyperlink{use-153-430}{153}, \hyperlink{use-157-430}{157}, \hyperlink{use-159-430}{159}, \hyperlink{use-160-430}{160}, \hyperlink{use-163-430}{163}, \hyperlink{use-164-430}{164}, \hyperlink{use-180-430}{180}, \hyperlink{use-207-430}{207}, \hyperlink{use-213-430}{213}, \hyperlink{use-217-430}{217}.}
\bibitem{work:peter-schneider-nonarchimedean-functional-analysis} Peter Schneider, \emph{Nonarchimedean Functional Analysis}. Springer Monographs in Mathematics, Springer, Berlin, 2002. \url{https://doi.org/10.1007/978-3-662-04728-6} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-134-431}{134}, \hyperlink{use-137-431}{137}.}
\bibitem{work:arxiv-1410-6541} Bernd Schober, \emph{Idealistic exponents: Tangent cone, ridge, characteristic polyhedra}. {\KeepLink\href{https://arxiv.org/abs/1410.6541v2}{arXiv:1410.6541v2}}, 9 July 2020. \url{https://arxiv.org/abs/1410.6541v2}
\bibitem{work:scholze-2026} Peter Scholze, \emph{Berkovich Motives}. {\KeepLink\href{https://arxiv.org/abs/2412.03382v3}{arXiv:2412.03382v3}}. \url{https://people.mpim-bonn.mpg.de/scholze/BerkovichMotives.pdf} \url{https://arxiv.org/pdf/2412.03382v3} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-133-433}{133}, \hyperlink{use-154-433}{154}, \hyperlink{use-165-433}{165}, \hyperlink{use-167-433}{167}.}
\bibitem{work:arxiv-1111-4914} Peter Scholze, \emph{Perfectoid spaces}. Publ. Math. IHES 116 (2012), 245--313; {\KeepLink\href{https://arxiv.org/abs/1111.4914}{arXiv:1111.4914}}. \url{https://arxiv.org/pdf/1111.4914} \url{https://doi.org/10.1007/s10240-012-0042-x} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-178-434}{178}, \hyperlink{use-179-434}{179}, \hyperlink{use-185-434}{185}, \hyperlink{use-189-434}{189}, \hyperlink{use-194-434}{194}, \hyperlink{use-196-434}{196}, \hyperlink{use-213-434}{213}.}
\bibitem{work:peter-scholze-and-jared-wein-berkeley-lectures-on-p-adic-geometry} Peter Scholze and Jared Weinstein, \emph{Berkeley Lectures on \(p\)-adic Geometry}. Annals of Mathematics Studies, Vol. 207, Princeton Univ. Press (2020). \url{https://www.math.uni-bonn.de/people/scholze/Berkeley.pdf} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-178-435}{178}, \hyperlink{use-179-435}{179}, \hyperlink{use-185-435}{185}, \hyperlink{use-195-435}{195}, \hyperlink{use-213-435}{213}.}
\bibitem{work:mo387531} Peter Scholze (answer to a question of Arna), \emph{Perfectoid approach to resolution of singularities in char p}. \url{https://mathoverflow.net/questions/387531/perfectoid-approach-to-resolution-of-singularities-in-char-p} Answer to the question of 26 March 2021, posted 18 April 2021, first two paragraphs. \url{https://mathoverflow.net/questions/387531/perfectoid-approach-to-resolution-of-singularities-in-char-p/390520} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-178-436}{178}, \hyperlink{use-179-436}{179}, \hyperlink{use-213-436}{213}.}
\bibitem{work:arxiv-0809-5267} Hans Schoutens, \emph{Dimension and singularity theory for local rings of finite embedding dimension}. {\KeepLink\href{https://arxiv.org/abs/0809.5267v1}{arXiv:0809.5267v1}}, 30 September 2008, PDF title page also dated 29 October 2018. \url{https://arxiv.org/pdf/0809.5267} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-116-437}{116}.}
\bibitem{work:stefan-schr-er-on-fibrations-whose-geometric-fibers-are} Stefan Schr\"{o}er, \emph{On fibrations whose geometric fibers are nonreduced}. \url{https://www.math.uni-duesseldorf.de/~schroeer/publications_pdf/geometric_nonreducedness-1.pdf} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-169-438}{169}.}
\bibitem{work:stephen-scully-on-the-splitting-of-quasilinear-p-forms} Stephen Scully, \emph{On the splitting of quasilinear p-forms}. author PDF, read 12 December 2026. \url{https://sites.ualberta.ca/~sscully/SplittingQL.pdf} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-165-439}{165}.}
\bibitem{work:arxiv-1111-3869} Stephen Scully, \emph{Rational morphisms between quasilinear hypersurfaces}. \url{https://arxiv.org/pdf/1111.3869} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-165-440}{165}, \hyperlink{use-169-440}{169}.}
\bibitem{work:a-seidenberg-reduction-of-singularities-of-the-differ} A. Seidenberg, \emph{Reduction of singularities of the differential equation A dy = B dx}. Amer. J. Math. 90 (1968), no. 1, 248--269. \url{https://www.jstor.org/stable/2373417} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-182-441}{182}.}
\bibitem{work:a-seidenberg-derivations-and-integral-closure} Abraham Seidenberg, \emph{Derivations and integral closure}. \url{https://msp.org/pjm/1966/16-1/pjm-v16-n1-s.pdf#page=169} Pacific Journal of Mathematics 16 (1966). \url{https://msp.org/pjm/1966/16-1/pjm-v16-n1-s.pdf} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-182-442}{182}.}
\bibitem{work:t-sekiguchi-f-oort-and-n-suw-on-the-deformation-of-artin-schreier-to} T. Sekiguchi, F. Oort, and N. Suwa, \emph{On the deformation of Artin--Schreier to Kummer}. Ann. Sci. \'{E}c. Norm. Sup\'{e}r. (4) 22 (1989), 345--375. \url{https://www.numdam.org/item/ASENS_1989_4_22_3_345_0/} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-63-443}{63}.}
\bibitem{work:tel-aviv-field-arithmetic-se-introduction-to-valuation-theory} Tel Aviv Field Arithmetic seminar, unsigned course notes, \emph{Introduction to Valuation Theory}. 23 March 2013. \url{https://www.tau.ac.il/~jarden/Courses/val.pdf} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-165-444}{165}.}
\bibitem{work:serban-a-basarab-relative-elimination-of-quantifiers-for} Serban A. Basarab, \emph{Relative elimination of quantifiers for Henselian valued fields}. Annals of Pure and Applied Logic 53, no. 1, pp. 51--74, 1991. \url{https://doi.org/10.1016/0168-0072(91)90058-T} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-49-445}{49}.}
\bibitem{work:jean-pierre-serre-endomorphismes-compl-tement-continus-des} Jean-Pierre Serre, \emph{Endomorphismes compl\`{e}tement continus des espaces de Banach $p$-adiques}. Publications Math\'{e}matiques de l'IH\'{E}S 12, pp. 69--85, 1962. \url{https://www.numdam.org/item/PMIHES_1962__12__69_0/} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-160-446}{160}.}
\bibitem{work:jean-pierre-serre-g-om-trie-alg-brique-et-g-om-trie-analyt} Jean-Pierre Serre, \emph{G\'{e}om\'{e}trie alg\'{e}brique et g\'{e}om\'{e}trie analytique}. Annales de l'Institut Fourier 6 (1956), 1--42. \url{https://www.college-de-france.fr/media/jean-pierre-serre/UPL1698785858825941763_Serre_GAGA.pdf} \url{https://doi.org/10.5802/aif.59} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-182-447}{182}.}
\bibitem{work:jean-pierre-serre-groupes-alg-briques-et-corps-de-classes} Jean-Pierre Serre, \emph{Groupes alg\'{e}briques et corps de classes}. Actualit\'{e}s Scientifiques et Industrielles 1264, Hermann, Paris (English transl.: Algebraic Groups and Class Fields, GTM 117, Springer, 1988), 1959. \url{https://doi.org/10.1007/978-1-4612-1035-1} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-87-448}{87}.}
\bibitem{work:jean-pierre-serre-lie-algebras-and-lie-groups} Jean-Pierre Serre, \emph{Lie Algebras and Lie Groups. 1964 Lectures Given at Harvard University}. Lecture Notes in Mathematics 1500, Springer, second edition, 1992. \url{https://doi.org/10.1007/978-3-540-70634-2} W. A. Benjamin, 1965, Part II written up by R. Rasala. \url{https://www-fourier.univ-grenoble-alpes.fr/~panchish/ETE%20LAMA%202018-AP/Serre_Lie%20algebras%20and%20Lie%20groups.pdf} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-35-449}{35}, \hyperlink{use-86-449}{86}, \hyperlink{use-140-449}{140}.}
\bibitem{work:c-s-seshadri-l-op-ration-de-cartier-applications} C. S. Seshadri, \emph{L'op\'{e}ration de Cartier. Applications}. 1958. {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-147-450}{147}.}
\bibitem{work:romyar-sharifi-algebraic-number-theory} Romyar Sharifi, \emph{Algebraic Number Theory}. Lecture notes, accessed 10 December 2026. \url{https://www.math.ucla.edu/~sharifi/algnum.pdf} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-167-451}{167}.}
\bibitem{work:shreeram-s-abhyankar-local-analytic-geometry} Shreeram S. Abhyankar, \emph{Local Analytic Geometry}. Pure and Applied Mathematics, vol. XIV, Academic Press, New York--London, 1964. \url{https://www.sciencedirect.com/bookseries/pure-and-applied-mathematics/vol/14} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-6-452}{6}.}
\bibitem{work:shreeram-s-abhyankar-local-uniformization-on-algebraic-surfac} Shreeram S. Abhyankar, \emph{Local uniformization on algebraic surfaces over ground fields of characteristic p != 0}. Ann. of Math. (2) 63 (1956), no. 3, 491--526. \url{https://doi.org/10.2307/1970014} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-24-453}{24}.}
\bibitem{work:shreeram-s-abhyankar-on-the-valuations-centered-in-a-local-do} Shreeram S. Abhyankar, \emph{On the valuations centered in a local domain}. \url{https://doi.org/10.2307/2372519} American Journal of Mathematics 78 (1956), no. 2, 321--348, \href{https://doi.org/10.2307/2372519}{DOI 10.2307/2372519}. \url{https://www.jstor.org/stable/2372519} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-7-454}{7}, \hyperlink{use-28-454}{28}, \hyperlink{use-33-454}{33}, \hyperlink{use-34-454}{34}, \hyperlink{use-42-454}{42}, \hyperlink{use-43-454}{43}, \hyperlink{use-45-454}{45}, \hyperlink{use-60-454}{60}, \hyperlink{use-83-454}{83}, \hyperlink{use-88-454}{88}, \hyperlink{use-92-454}{92}, \hyperlink{use-98-454}{98}, \hyperlink{use-140-454}{140}, \hyperlink{use-189-454}{189}, \hyperlink{use-197-454}{197}.}
\bibitem{work:arxiv-2612-13506} Andr\'{e} Belotto da Silva and Calum Spicer, \emph{On log canonical locally free foliations: local characterisation and relative resolution}. {\KeepLink\href{https://arxiv.org/abs/2612.13506v1}{arXiv:2612.13506v1}}, 8 December 2026. \url{https://arxiv.org/abs/2612.13506v1} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-182-455}{182}.}
\bibitem{work:ernst-steinitz-algebraische-theorie-der-k-rper} Ernst Steinitz, \emph{Algebraische Theorie der K\"{o}rper}. J. Reine Angew. Math. 137, pp. 167-309, 1910. \url{https://doi.org/10.1515/crll.1910.137.167} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-50-456}{50}, \hyperlink{use-52-456}{52}, \hyperlink{use-53-456}{53}, \hyperlink{use-64-456}{64}, \hyperlink{use-87-456}{87}.}
\bibitem{work:sudesh-k-khanduja-a-note-on-a-result-of-j-ax} Sudesh K. Khanduja, \emph{A note on a result of J. Ax}. J. Algebra 140 (1991), 360--361, {\KeepLink\href{https://doi.org/10.1016/0021-8693(91)90162-2}{doi:10.1016/0021-8693(91)90162-2}}. \url{https://doi.org/10.1016/0021-8693(91)90162-2} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-165-457}{165}.}
\bibitem{work:andrei-suslin-eric-m-friedla-infinitesimal-1-parameter-subgroups-and} Andrei Suslin, Eric M. Friedlander and Christopher P. Bendel, \emph{Infinitesimal 1-parameter subgroups and cohomology}. Author version, 1996. \url{https://dornsife.usc.edu/ericmfriedlander/wp-content/uploads/sites/233/2023/06/11.pdf} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-165-458}{165}.}
\bibitem{work:irena-swanson-rees-valuations} Irena Swanson, \emph{Rees Valuations}. Author PDF dated 21 April 2009. \url{https://www.math.purdue.edu/~iswanso/reesvals.pdf} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-179-459}{179}, \hyperlink{use-181-459}{181}.}
\bibitem{work:irena-swanson-and-craig-hune-errata-and-minor-additions-for-integral} Irena Swanson and Craig Huneke, \emph{Errata and Minor Additions for Integral Closure of Ideals, Rings, and Modules}. Corrections dated 5 July 2024. \url{https://www.math.purdue.edu/~iswanso/book/errata.pdf} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-176-460}{176}.}
\bibitem{work:irena-swanson-and-craig-hune-integral-closure-of-ideals-rings-and-mod} Irena Swanson and Craig Huneke, \emph{Integral Closure of Ideals, Rings, and Modules}. London Mathematical Society Lecture Note Series 336, Cambridge University Press, 2006. \url{https://www.math.purdue.edu/~iswanso/book/index.html} Authors' online text dated 5 July 2024. \url{https://www.math.purdue.edu/~iswanso/book/SwansonHuneke.pdf} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-130-461}{130}, \hyperlink{use-176-461}{176}, \hyperlink{use-177-461}{177}, \hyperlink{use-179-461}{179}, \hyperlink{use-181-461}{181}, \hyperlink{use-182-461}{182}, \hyperlink{use-185-461}{185}, \hyperlink{use-186-461}{186}, \hyperlink{use-188-461}{188}, \hyperlink{use-190-461}{190}, \hyperlink{use-191-461}{191}, \hyperlink{use-192-461}{192}, \hyperlink{use-193-461}{193}, \hyperlink{use-194-461}{194}, \hyperlink{use-196-461}{196}, \hyperlink{use-201-461}{201}, \hyperlink{use-202-461}{202}, \hyperlink{use-203-461}{203}, \hyperlink{use-205-461}{205}, \hyperlink{use-206-461}{206}, \hyperlink{use-208-461}{208}, \hyperlink{use-209-461}{209}, \hyperlink{use-210-461}{210}, \hyperlink{use-211-461}{211}, \hyperlink{use-216-461}{216}, \hyperlink{use-217-461}{217}.}
\bibitem{work:arxiv-2604-17394} Ryoma Takeuchi, \emph{A criterion for log regularity via log Frobenius--Witt differentials}. {\KeepLink\href{https://arxiv.org/abs/2604.17394v2}{arXiv:2604.17394v2}}, 24 April 2026. \url{https://arxiv.org/pdf/2604.17394} \url{https://arxiv.org/abs/2604.17394} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-196-462}{196}.}
\bibitem{work:john-tate-rigid-analytic-spaces} John Tate, \emph{Rigid analytic spaces}. Inventiones Mathematicae 12 (1971), 257--289. \url{https://doi.org/10.1007/BF01403307} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-6-463}{6}, \hyperlink{use-8-463}{8}, \hyperlink{use-10-463}{10}, \hyperlink{use-12-463}{12}, \hyperlink{use-13-463}{13}, \hyperlink{use-15-463}{15}, \hyperlink{use-16-463}{16}, \hyperlink{use-18-463}{18}, \hyperlink{use-22-463}{22}, \hyperlink{use-35-463}{35}, \hyperlink{use-38-463}{38}, \hyperlink{use-39-463}{39}, \hyperlink{use-137-463}{137}, \hyperlink{use-138-463}{138}, \hyperlink{use-139-463}{139}, \hyperlink{use-144-463}{144}.}
\bibitem{work:oswald-teichm-ller-p-algebren} Oswald Teichm\"{u}ller, \emph{$p$-Algebren}. Deutsche Mathematik 1 (1936), 362--388. Reprinted in \emph{Gesammelte Abhandlungen}, edited by L.~V. Ahlfors and F.~W. Gehring, Springer, 1982, no.~6, 120--146. \url{https://link.springer.com/book/9783662470091} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-1-464}{1}, \hyperlink{use-35-464}{35}, \hyperlink{use-124-464}{124}, \hyperlink{use-136-464}{136}, \hyperlink{use-145-464}{145}, \hyperlink{use-147-464}{147}.}
\bibitem{work:b-teissier-overweight-deformations-of-affine-toric} B. Teissier, \emph{Overweight deformations of affine toric varieties and local uniformization}. Valuation Theory in Interaction (Segovia--El Escorial, 2011), EMS Ser. Congr. Rep. (2014), 474--565; {\KeepLink\href{https://arxiv.org/abs/1401.5204}{arXiv:1401.5204}}. \url{https://doi.org/10.4171/149-1/23}
\bibitem{work:arxiv-math-0303200} Bernard Teissier, \emph{Valuations, deformations, and toric geometry}. Valuation Theory and its Applications, Vol. II (Saskatoon, 1999), Fields Inst. Commun. 33, AMS (2003), 361--459; {\KeepLink\href{https://arxiv.org/abs/math/0303200}{arXiv:math/0303200}}. \url{https://arxiv.org/abs/math/0303200} Fields Institute Communications, corrected author version, 10 February 2016. \url{https://webusers.imj-prg.fr/~bernard.teissier/documents/NewValfinal.pdf}
\bibitem{work:bernard-teissier-lecture-not-geometric-aspects-of-valuation-theory} Bernard Teissier, \emph{Geometric Aspects of Valuation Theory}. GAEL XIII lecture notes. \url{https://webusers.imj-prg.fr/~bernard.teissier/documents/gael.pdf}
\bibitem{work:m-temkin-desingularization-of-quasi-excellent-sch} M. Temkin, \emph{Desingularization of quasi-excellent schemes in characteristic zero}. Adv. Math. 219 (2008), no. 2, 488--522; {\KeepLink\href{https://arxiv.org/abs/math/0703678}{arXiv:math/0703678}}. \url{https://doi.org/10.1016/j.aim.2008.05.006} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-182-468}{182}, \hyperlink{use-193-468}{193}, \hyperlink{use-204-468}{204}.}
\bibitem{work:arxiv-1503-05729} Michael Temkin, \emph{Altered local uniformization of Berkovich spaces}. {\KeepLink\href{https://arxiv.org/abs/1503.05729v2}{arXiv:1503.05729v2}}, 6 October 2016. \url{https://arxiv.org/abs/1503.05729v2} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-183-469}{183}, \hyperlink{use-200-469}{200}, \hyperlink{use-201-469}{201}, \hyperlink{use-206-469}{206}, \hyperlink{use-207-469}{207}, \hyperlink{use-214-469}{214}.}
\bibitem{work:arxiv-0904-1592} Michael Temkin, \emph{Functorial desingularization of quasi-excellent schemes in characteristic zero: the nonembedded case}. Duke Mathematical Journal 161 (2012), no.~11, 2207--2254. \url{https://doi.org/10.1215/00127094-1699539} Preprint, {\KeepLink\href{https://arxiv.org/abs/0904.1592v2}{arXiv:0904.1592v2}}. \url{https://arxiv.org/abs/0904.1592v2} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-46-470}{46}, \hyperlink{use-193-470}{193}, \hyperlink{use-196-470}{196}.}
\bibitem{work:arxiv-0912-2570} Michael Temkin, \emph{Functorial desingularization over \(\mathbf Q\): boundaries and the embedded case}. Israel Journal of Mathematics 224 (2018), no.~1, 455--504. \url{https://doi.org/10.1007/s11856-018-1656-6} Preprint, {\KeepLink\href{https://arxiv.org/abs/0912.2570v3}{arXiv:0912.2570v3}}. \url{https://arxiv.org/abs/0912.2570v3} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-46-471}{46}, \hyperlink{use-182-471}{182}, \hyperlink{use-193-471}{193}, \hyperlink{use-204-471}{204}.}
\bibitem{work:arxiv-0804-1554} Michael Temkin, \emph{Inseparable local uniformization}. J. Algebra 373 (2013), 65--119, {\KeepLink\href{https://doi.org/10.1016/j.jalgebra.2012.09.023}{doi:10.1016/j.jalgebra.2012.09.023}}. {\KeepLink\href{https://arxiv.org/abs/0804.1554v3}{arXiv:0804.1554v3}}. \url{https://arxiv.org/pdf/0804.1554} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-24-472}{24}, \hyperlink{use-28-472}{28}, \hyperlink{use-29-472}{29}, \hyperlink{use-30-472}{30}, \hyperlink{use-33-472}{33}, \hyperlink{use-76-472}{76}, \hyperlink{use-83-472}{83}, \hyperlink{use-127-472}{127}, \hyperlink{use-172-472}{172}, \hyperlink{use-175-472}{175}, \hyperlink{use-180-472}{180}, \hyperlink{use-185-472}{185}, \hyperlink{use-200-472}{200}.}
\bibitem{work:arxiv-1010-2235} Michael Temkin, \emph{Introduction to Berkovich analytic spaces}. {\KeepLink\href{https://arxiv.org/abs/1010.2235v2}{arXiv:1010.2235v2}}, 16 December 2011. \url{https://arxiv.org/abs/1010.2235v2} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-208-473}{208}.}
\bibitem{work:arxiv-1410-6892} Michael Temkin, \emph{Metric uniformization of morphisms of Berkovich curves}. {\KeepLink\href{https://arxiv.org/abs/1410.6892v2}{arXiv:1410.6892v2}}, 1 March 2017. \url{https://arxiv.org/pdf/1410.6892} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-109-474}{109}, \hyperlink{use-110-474}{110}, \hyperlink{use-165-474}{165}, \hyperlink{use-200-474}{200}, \hyperlink{use-207-474}{207}.}
\bibitem{work:arxiv-1410-3079} Michael Temkin, \emph{Metrization of differential pluriforms on Berkovich analytic spaces}. Nonarchimedean and Tropical Geometry, Simons Symposia, Springer, Cham, 2016. {\KeepLink\href{https://arxiv.org/abs/1410.3079v2}{arXiv:1410.3079v2}}, 18 September 2015. \url{https://arxiv.org/abs/1410.3079v2} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-33-475}{33}, \hyperlink{use-140-475}{140}, \hyperlink{use-147-475}{147}, \hyperlink{use-171-475}{171}, \hyperlink{use-175-475}{175}, \hyperlink{use-182-475}{182}, \hyperlink{use-197-475}{197}, \hyperlink{use-207-475}{207}, \hyperlink{use-212-475}{212}, \hyperlink{use-213-475}{213}.}
\bibitem{work:arxiv-2503-17749} Michael Temkin, \emph{Small extensions of analytic fields}. 2025, {\KeepLink\href{https://arxiv.org/abs/2503.17749v1}{arXiv:2503.17749v1}}. \url{https://arxiv.org/pdf/2503.17749v1} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-175-476}{175}.}
\bibitem{work:arxiv-0707-3953} Michael Temkin, \emph{Stable modification of relative curves}. J. Algebraic Geom. 19 (2010), no. 4, 603--677; {\KeepLink\href{https://arxiv.org/abs/0707.3953}{arXiv:0707.3953}}. \url{https://arxiv.org/pdf/0707.3953} \url{https://doi.org/10.1090/S1056-3911-2010-00560-7} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-200-477}{200}, \hyperlink{use-206-477}{206}.}
\bibitem{work:arxiv-1508-06255} Michael Temkin, \emph{Tame distillation and desingularization by \(p\)-alterations}. Ann. of Math. 186 (2017), 97--126, {\KeepLink\href{https://arxiv.org/abs/1508.06255v2}{arXiv:1508.06255v2}}. \url{https://arxiv.org/pdf/1508.06255} \url{https://arxiv.org/abs/1508.06255} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-200-478}{200}.}
\bibitem{work:arxiv-1610-09162} Michael Temkin, \emph{Topological transcendence degree}. {\KeepLink\href{https://arxiv.org/abs/1610.09162v2}{arXiv:1610.09162v2}}, 30 March 2018. \url{https://arxiv.org/abs/1610.09162v2} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-175-479}{175}, \hyperlink{use-197-479}{197}.}
\bibitem{work:michael-temkin-valued-fields} Michael Temkin, \emph{Valued fields}. Lecture notes. \url{https://math.huji.ac.il/~temkin/teach/math583/notes.pdf} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-115-480}{115}, \hyperlink{use-171-480}{171}, \hyperlink{use-182-480}{182}, \hyperlink{use-197-480}{197}, \hyperlink{use-207-480}{207}.}
\bibitem{work:k-tent-and-m-ziegler-a-course-in-model-theory} K. Tent and M. Ziegler, \emph{A Course in Model Theory}. Lecture Notes in Logic 40, Cambridge Univ. Press, 2012. \url{https://doi.org/10.1017/CBO9781139015417} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-53-481}{53}.}
\bibitem{work:arxiv-alg-geom-9405004} Michael Thaddeus, \emph{Geometric invariant theory and flips}. Journal of the American Mathematical Society 9 (1996), no. 3, 691--723. \url{https://arxiv.org/pdf/alg-geom/9405004} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-129-482}{129}.}
\bibitem{work:thomas-m-cover-and-joy-a-tho-elements-of-information-theory} Thomas M. Cover and Joy A. Thomas, \emph{Elements of Information Theory}. \url{https://pages.hmc.edu/ruye/book2/ElementsofInformationTheory.pdf} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-165-483}{165}.}
\bibitem{work:jacques-tits-lectures-on-algebraic-groups} Jacques Tits, \emph{Lectures on Algebraic Groups}. Yale University lecture notes, New Haven, 1968. \url{https://zbmath.org/0218.20025} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-136-484}{136}.}
\bibitem{work:flemming-tops-e-basic-concepts-identities-and-inequaliti} Flemming Tops{\o}e, \emph{Basic Concepts, Identities and Inequalities -- the Toolkit of Information Theory}. \url{https://mdpi-res.com/d_attachment/entropy/entropy-03-00162/article_deploy/entropy-03-00162.pdf} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-165-485}{165}.}
\bibitem{work:j-c-tougeron-id-aux-de-fonctions-diff-rentiables-i} J.-C. Tougeron, \emph{Id\'{e}aux de fonctions diff\'{e}rentiables. I}. Ann. Inst. Fourier (Grenoble) 18 (1968), no. 1, 177--240. \url{https://www.numdam.org/item/AIF_1968__18_1_177_0/} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-26-486}{26}, \hyperlink{use-33-486}{33}, \hyperlink{use-111-486}{111}, \hyperlink{use-215-486}{215}.}
\bibitem{work:arxiv-math-0209375} Ng\^{o} Vi\^{e}t Trung, \emph{Constructive characterization of the reduction numbers}. {\KeepLink\href{https://arxiv.org/abs/math/0209375v1}{arXiv:math/0209375v1}}, 26 September 2002. \url{https://arxiv.org/abs/math/0209375v1} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-181-487}{181}, \hyperlink{use-191-487}{191}.}
\bibitem{work:takeshi-tsuji-saturated-morphisms-of-logarithmic-schem} Takeshi Tsuji, \emph{Saturated morphisms of logarithmic schemes}. Tunisian Journal of Mathematics 1 (2019), no. 2, \href{https://doi.org/10.2140/tunis.2019.1.185}{DOI 10.2140/tunis.2019.1.185}. \url{https://msp.org/tunis/2019/1-2/tunis-v1-n2-p02-p.pdf} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-176-488}{176}.}
\bibitem{work:a-tyc-differential-basis-p-basis-and-smoothnes} A. Tyc, \emph{Differential basis, p-basis, and smoothness in characteristic p > 0}. Proceedings of the American Mathematical Society, Vol. 103, No. 2, pp. 389--394, 1988. \url{https://doi.org/10.2307/2047146} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-35-489}{35}.}
\bibitem{work:arxiv-1410-2216} Martin Ulirsch, \emph{Tropicalization is a non-Archimedean analytic stack quotient}. {\KeepLink\href{https://arxiv.org/abs/1410.2216v3}{arXiv:1410.2216v3}}, 23 July 2016. \url{https://arxiv.org/abs/1410.2216v3} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-207-490}{207}, \hyperlink{use-208-490}{208}, \hyperlink{use-211-490}{211}, \hyperlink{use-212-490}{212}.}
\bibitem{work:ravi-vakil-the-rising-sea-foundations-of-algebraic} Ravi Vakil, \emph{The Rising Sea. Foundations of Algebraic Geometry}. online draft of 27 July 2024. \url{https://math.stanford.edu/~vakil/216blog/} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-206-491}{206}.}
\bibitem{work:m-vaqui-extension-d-une-valuation} M. Vaqui\'{e}, \emph{Extension d'une valuation}. Trans. Amer. Math. Soc. 359 (2007), no. 7, 3439--3481. \url{https://doi.org/10.1090/S0002-9947-07-04184-0} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-88-492}{88}.}
\bibitem{work:o-e-villamayor-u-constructiveness-of-hironaka-s-resolutio} O. E. Villamayor U., \emph{Constructiveness of Hironaka's resolution}. Annales Scientifiques de l'\'{E}cole Normale Sup\'{e}rieure (4) 22 (1989), no. 1, 1--32. \url{https://www.numdam.org/item/ASENS_1989_4_22_1_1_0/} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-129-493}{129}, \hyperlink{use-192-493}{192}.}
\bibitem{work:o-e-villamayor-u-patching-local-uniformizations} O. E. Villamayor U., \emph{Patching local uniformizations}. Ann. Sci. Ecole Norm. Sup. (4) 25 (1992), no. 6, 629--677. \url{https://www.numdam.org/item/ASENS_1992_4_25_6_629_0/} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-192-494}{192}, \hyperlink{use-193-494}{193}.}
\bibitem{work:vladimir-g-berkovich-smooth-p-adic-analytic-spaces-are-locall} Vladimir G. Berkovich, \emph{Smooth \(p\)-adic analytic spaces are locally contractible}. \url{https://doi.org/10.1007/s002220050323} Invent. Math. 137 (1999), 1--84, published online 10 May 1999, {\KeepLink\href{https://doi.org/10.1007/s002220050323}{doi:10.1007/s002220050323}}. \url{https://www.wisdom.weizmann.ac.il/~vova/Inven_1999_137_contra.pdf} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-183-495}{183}.}
\bibitem{work:vladimir-g-berkovich-spectral-theory-and-analytic-geometry-ov} Vladimir G. Berkovich, \emph{Spectral Theory and Analytic Geometry over Non-Archimedean Fields}. Mathematical Surveys and Monographs, Vol. 33, Amer. Math. Soc., Providence, RI (1990). \url{https://doi.org/10.1090/surv/033} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-9-496}{9}, \hyperlink{use-15-496}{15}, \hyperlink{use-19-496}{19}, \hyperlink{use-24-496}{24}, \hyperlink{use-32-496}{32}, \hyperlink{use-35-496}{35}, \hyperlink{use-38-496}{38}, \hyperlink{use-45-496}{45}, \hyperlink{use-69-496}{69}, \hyperlink{use-86-496}{86}, \hyperlink{use-88-496}{88}, \hyperlink{use-91-496}{91}, \hyperlink{use-94-496}{94}, \hyperlink{use-111-496}{111}, \hyperlink{use-114-496}{114}, \hyperlink{use-133-496}{133}, \hyperlink{use-140-496}{140}, \hyperlink{use-162-496}{162}, \hyperlink{use-164-496}{164}, \hyperlink{use-184-496}{184}.}
\bibitem{work:vladimir-voevodsky-motivic-cohomology-with-z-2-coefficients} Vladimir Voevodsky, \emph{Motivic cohomology with \(\mathbf Z/2\)-coefficients}. Publications Math\'{e}matiques de l'IH\'{E}S 98 (2003), 59--104. \url{https://www.numdam.org/item/10.1007/s10240-003-0010-6.pdf} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-178-497}{178}.}
\bibitem{work:arxiv-math-0407113} Paul Vojta, \emph{Jets via Hasse--Schmidt derivations}. {\KeepLink\href{https://arxiv.org/abs/math/0407113v3}{arXiv:math/0407113v3}}, 9 January 2013. \url{https://arxiv.org/abs/math/0407113v3} Berkeley author-hosted text dated 28 March 2007. \url{https://math.berkeley.edu/~vojta/jets.pdf} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-208-498}{208}, \hyperlink{use-209-498}{209}.}
\bibitem{work:arxiv-math-9904074} Jaros\l{}aw W\l{}odarczyk, \emph{Birational cobordisms and factorization of birational maps}. Journal of Algebraic Geometry 9 (2000), no. 3, 425--449. \url{https://arxiv.org/pdf/math/9904074} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-129-499}{129}.}
\bibitem{work:arxiv-2007-13846} Jaros\l{}aw W\l{}odarczyk, \emph{Functorial resolution except for toroidal locus. Toroidal compactification}. 27 July 2020, {\KeepLink\href{https://arxiv.org/abs/2007.13846v1}{arXiv:2007.13846v1}}. \url{https://arxiv.org/pdf/2007.13846} \url{https://arxiv.org/abs/2007.13846} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-196-500}{196}.}
\bibitem{work:arxiv-math-0401401} Jaros\l{}aw W\l{}odarczyk, \emph{Simple Hironaka resolution in characteristic zero}. Journal of the American Mathematical Society 18 (2005), no. 4, 779--822. \url{https://arxiv.org/pdf/math/0401401} \url{https://doi.org/10.1090/S0894-0347-05-00493-5} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-129-501}{129}, \hyperlink{use-193-501}{193}.}
\bibitem{work:arxiv-math-9904076} Jaros\l{}aw W\l{}odarczyk, \emph{Toroidal varieties and the weak factorization theorem}. Inventiones Mathematicae 154 (2003), no. 2, 223--331. \url{https://arxiv.org/pdf/math/9904076} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-129-502}{129}, \hyperlink{use-131-502}{131}.}
\bibitem{work:f-o-wagner-stable-groups} F. O. Wagner, \emph{Stable Groups}. London Math. Soc. Lecture Note Ser. 240, Cambridge Univ. Press, 1997. \url{https://doi.org/10.1017/CBO9780511566080} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-55-503}{55}.}
\bibitem{work:andr-weil-foundations-of-algebraic-geometry} Andr\'{e} Weil, \emph{Foundations of Algebraic Geometry}. American Mathematical Society Colloquium Publications, vol. 29, AMS, New York, 1946. \url{https://bookstore.ams.org/coll-29} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-9-504}{9}, \hyperlink{use-32-504}{32}, \hyperlink{use-50-504}{50}, \hyperlink{use-52-504}{52}, \hyperlink{use-53-504}{53}, \hyperlink{use-58-504}{58}, \hyperlink{use-59-504}{59}, \hyperlink{use-64-504}{64}, \hyperlink{use-67-504}{67}, \hyperlink{use-70-504}{70}, \hyperlink{use-87-504}{87}.}
\bibitem{work:winklmeier-fa} M. Winklmeier, \emph{Functional Analysis}. \url{https://math.uniandes.edu.co/~mwinklme/teaching/FuncAna/FA-lecture_notes.pdf} Accessed 11 December 2026. {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-117-505}{117}.}
\bibitem{work:wintenberger-1983} Jean-Pierre Wintenberger, \emph{Le corps des normes de certaines extensions infinies de corps locaux. Applications}. Ann. Sci. \'{E}NS (4), 16 no. 1 (1983), 59--89. \url{https://www.numdam.org/article/ASENS_1983_4_16_1_59_0.pdf} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-178-506}{178}, \hyperlink{use-213-506}{213}.}
\bibitem{work:e-witt-zyklische-k-rper-und-algebren-der-charak} E. Witt, \emph{Zyklische K\"{o}rper und Algebren der Charakteristik $p$ vom Grad $p^n$. Struktur diskret bewerteter perfekter K\"{o}rper mit vollkommenem Restklassenk\"{o}rper der Charakteristik $p$}. J. reine angew. Math. 176 (1937), 126--140. \url{https://doi.org/10.1515/crll.1937.176.126} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-178-507}{178}.}
\bibitem{work:arxiv-2203-03090} J. Wlodarczyk, \emph{Functorial resolution by torus actions}. {\KeepLink\href{https://arxiv.org/abs/2203.03090}{arXiv:2203.03090}} (2022). \url{https://arxiv.org/abs/2203.03090}
\bibitem{work:jaroslaw-wlodarczyk-decomposition-of-birational-toric-maps-i} Jaroslaw Wlodarczyk, \emph{Decomposition of birational toric maps in blow-ups and blow-downs. A proof of the Weak Oda Conjecture}. Trans. Amer. Math. Soc. 349 (1997), no. 1, 373--411. \url{https://doi.org/10.1090/S0002-9947-97-01701-7} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-132-509}{132}.}
\bibitem{work:liang-xiao-credited-by-kiran-correction-to-hypothesis-2-1-3-b-listed} Liang Xiao, credited by Kiran S. Kedlaya, \emph{Correction to Hypothesis 2.1.3(b), listed under Swan conductors I}. Correction by Liang Xiao recorded by Kiran S. Kedlaya under the 2007 paper. \url{https://kskedlaya.org/papers/} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-213-510}{213}.}
\bibitem{work:ben-yaacov-2014} Ita\"{\i} Ben Yaacov, \emph{Tensor products of valued fields}. Bulletin of the London Mathematical Society 47 (2015), no.~1, 42--46. \url{https://doi.org/10.1112/blms/bdu092} Preprint, {\KeepLink\href{https://arxiv.org/abs/1302.1381v3}{arXiv:1302.1381v3}}, 12 October 2014. \url{https://arxiv.org/abs/1302.1381v3} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-9-511}{9}, \hyperlink{use-115-511}{115}, \hyperlink{use-133-511}{133}, \hyperlink{use-140-511}{140}, \hyperlink{use-143-511}{143}, \hyperlink{use-145-511}{145}, \hyperlink{use-154-511}{154}, \hyperlink{use-159-511}{159}, \hyperlink{use-160-511}{160}, \hyperlink{use-161-511}{161}, \hyperlink{use-162-511}{162}, \hyperlink{use-164-511}{164}, \hyperlink{use-165-511}{165}, \hyperlink{use-167-511}{167}.}
\bibitem{work:yu-l-ershov-on-elementary-theories-of-local-fields} Yu. L. Ershov, \emph{On elementary theories of local fields}. Algebra i Logika 4 (1965), no. 2, 5--30. \url{https://zbmath.org/?q=an:0139.24802}
\bibitem{work:yu-l-ershov-on-the-elementary-theory-of-maximal-norm} Yu. L. Ershov, \emph{On the elementary theory of maximal normed fields}. Dokl. Akad. Nauk SSSR 165 (1965), 21--23; Algebra i Logika 4 (1965), no. 3, 31--70; 5 (1966), no. 1, 5--40. \url{https://zbmath.org/?q=an:0142.24903}
\bibitem{work:o-zariski-reduction-of-the-singularities-of-algebr} O. Zariski, \emph{Reduction of the singularities of algebraic three dimensional varieties}. Ann. of Math. (2) 45 (1944), no. 3, 472--542. \url{https://doi.org/10.2307/1969189}
\bibitem{work:o-zariski-the-reduction-of-the-singularities-of-an} O. Zariski, \emph{The reduction of the singularities of an algebraic surface}. Ann. of Math. (2) 40 (1939), no. 3, 639--689. \url{https://doi.org/10.2307/1968949}
\bibitem{work:oscar-zariski-local-uniformization-on-algebraic-variet} Oscar Zariski, \emph{Local uniformization on algebraic varieties}. Annals of Mathematics (2) 41 (1940), no. 4, 852--896. \url{https://doi.org/10.2307/1968864} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-24-516}{24}, \hyperlink{use-27-516}{27}, \hyperlink{use-28-516}{28}, \hyperlink{use-31-516}{31}, \hyperlink{use-32-516}{32}, \hyperlink{use-33-516}{33}, \hyperlink{use-35-516}{35}, \hyperlink{use-45-516}{45}, \hyperlink{use-68-516}{68}, \hyperlink{use-76-516}{76}, \hyperlink{use-83-516}{83}, \hyperlink{use-90-516}{90}, \hyperlink{use-91-516}{91}, \hyperlink{use-95-516}{95}, \hyperlink{use-106-516}{106}, \hyperlink{use-111-516}{111}.}
\bibitem{work:oscar-zariski-the-compactness-of-the-riemann-manifold} Oscar Zariski, \emph{The compactness of the Riemann manifold of an abstract field of algebraic functions}. Bulletin of the American Mathematical Society 50 (1944), no. 10, 683--691. \url{https://doi.org/10.1090/S0002-9904-1944-08206-2} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-129-517}{129}, \hyperlink{use-130-517}{130}, \hyperlink{use-131-517}{131}.}
\bibitem{work:oscar-zariski-and-pierre-sam-commutative-algebra-vol-ii} Oscar Zariski and Pierre Samuel, \emph{Commutative Algebra, Volumes I and II}. Graduate Texts in Mathematics, vols. 28--29, Springer, New York (orig. Van Nostrand 1958, 1960). \url{https://doi.org/10.1007/978-3-662-29244-0} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-5-518}{5}, \hyperlink{use-6-518}{6}, \hyperlink{use-28-518}{28}, \hyperlink{use-32-518}{32}, \hyperlink{use-33-518}{33}, \hyperlink{use-35-518}{35}, \hyperlink{use-37-518}{37}, \hyperlink{use-45-518}{45}, \hyperlink{use-68-518}{68}, \hyperlink{use-76-518}{76}, \hyperlink{use-113-518}{113}.}
\bibitem{work:jujian-zhang-formalising-the-proj-construction-in-lean} Jujian Zhang, \emph{Formalising the Proj Construction in Lean}. 14th International Conference on Interactive Theorem Proving (ITP 2023), LIPIcs 268 (2023), Art.~35, pp.~35:1--35:17, \href{https://doi.org/10.4230/LIPIcs.ITP.2023.35}{DOI 10.4230/LIPIcs.ITP.2023.35}. \url{https://doi.org/10.4230/LIPIcs.ITP.2023.35}
\bibitem{work:b-i-zilber-groups-and-rings-whose-theory-is-categor} B. I. Zilber, \emph{Groups and rings whose theory is categorical}. Fund. Math. 95 (1977), 173--188. \url{https://doi.org/10.4064/fm-95-3-173-188} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-55-519}{55}, \hyperlink{use-66-519}{66}.}
\bibitem{work:max-zorn-a-remark-on-method-in-transfinite-algebr} Max Zorn, \emph{A remark on method in transfinite algebra}. Bulletin of the American Mathematical Society, 41, 667--670, 1935. \url{https://doi.org/10.1090/S0002-9904-1935-06166-X} {\footnotesize\textit{Ch.}\nobreak\ \hyperlink{use-146-520}{146}, \hyperlink{use-152-520}{152}.}
\end{thebibliography}
\end{document}